\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[vmargin=1.08in,hmargin=.97in,headheight=14pt]{geometry}
\usepackage{fancyhdr,needspace,xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,
            urlcolor=blue,filecolor=blue,linktoc=all,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\makeatletter
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\erhparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\erhparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{4.3em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.9em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathrm W}
\newcommand{\OO}{\mathcal O}
\newcommand{\src}[1]{\texttt{\small #1}}
\DeclareMathOperator{\ord}{ord}

\newcommand{\papertitle}{An effective $abc$ inequality over number fields}
\title{\papertitle}
\author{Baiying Liu}
\date{}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={An effective abc inequality over number fields}}
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We reconstruct the argument of Alp\"oge, Anonymous and Claude for the effective $abc$ inequality over number fields. For $[F:\Q]=d$, $x\in F\setminus\{0,1\}$ and $n\ge0$, the fixed-degree bound is
\[
 h(x)\le\left(1+\frac1{n+1}\right)
 \left(N(x)+\frac{\log|D_F|}{d}\right)
 +2^{2^{((d+3)!)^{160}(n+2)^2}}.
\]
Here $N(x)$ counts the primes at which $x$ reduces to $0$, $1$ or $\infty$, with weight $d^{-1}\log N\mathfrak p$.
The relative inequality follows from an approximation theorem for tangent vectors. The estimate uniform in the degree follows from a radical inequality for binary forms. Both arguments use the same prime selection theorem.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:statements}
\sectionopening{In this paper we present a reconstruction of the number field argument in project~13 of Alp\"oge, Anonymous and Claude~\cite{AAC}. The inequalities are stated in \S\ref{nf:heading2}. The central question is how to bound the height of $x$ when the prime divisors of $x$ and $1-x$ are counted without multiplicity. Over a fixed field the coefficient of this truncated count can be made arbitrarily close to one. When the field varies, we must also keep track of its discriminant.}

Theorems~\ref{th:fixed} and~\ref{th:relative} give the same coefficient for the radical and the normalized logarithmic discriminant. In Theorem~\ref{th:alldeg} we allow a larger coefficient for the discriminant in order to control the dependence on the degree.
We give the normalizations and the three statements first. Section~\ref{sec:outline} explains the two proofs.

The rational argument in project~11 is treated separately in~\cite{abcQ}. Both constructions use an auxiliary polynomial in Witt coordinates. In the relative argument the successive minima of a lattice of tangent vectors determine a chain of ideals along which vanishing is propagated.

\subsection{Heights and radicals}\label{nf:heading1}
We normalize heights and radicals as in \cite{AAC} for the inequalities in \S\ref{nf:heading2}.

Let $F$ be a number field, $d=[F:\Q]$, $\mathcal O_F$ its ring of integers and $D_F$ its discriminant. For a place $v$ of $F$ let $\|\cdot\|_v$ be the normalized absolute value, so that $\prod_v\|x\|_v=1$ for $x\in F^\times$, with $\|x\|_v=|\sigma(x)|^{d_v}$, $d_v\in\{1,2\}$, at an archimedean place given by an embedding $\sigma$, and $\|x\|_{\mathfrak p}=N\mathfrak p^{-\operatorname{ord}_{\mathfrak p}x}$ at a prime $\mathfrak p$. Put
\begin{align}
 h(x)&=\frac1d\sum_v\log\max(1,\|x\|_v), \label{eq:height}\\
 N(x)&=\frac1d\sum_{\substack{\mathfrak p\subset\mathcal O_F\\ \operatorname{ord}_{\mathfrak p}x\ne0\ \text{or}\ \operatorname{ord}_{\mathfrak p}(x-1)\ne0}}\log N\mathfrak p,\label{eq:radical}\\
 \delta_F&=\frac{\log|D_F|}{d}.\notag
\end{align}
Thus $h$ is the absolute logarithmic Weil height of $(x:1)\in\mathbb P^1(F)$; $h$ does not change when $F$ is replaced by a finite extension containing $x$; $N$ may decrease at primes that ramify in the extension, and $\delta_F$ does not decrease. The set in \eqref{eq:radical} consists of the primes at which $x$ meets $0$, $1$ or $\infty$ modulo $\mathfrak p$ on $\mathbb P^1$; $N(x)$ is the truncated counting function of $x$ with respect to $\{0,1,\infty\}$.

Write $T_0(y)=y$, $T_{i+1}(y)=2^{T_i(y)}$ for integers $y\ge0$.

\subsection{The three forms}\label{nf:heading2}
We state the main results. Theorem~\ref{th:fixed} is the sharpest form in fixed degree; Theorem~\ref{th:alldeg} is uniform in the degree; Theorem~\ref{th:relative} contains Theorem~\ref{th:fixed} (take $k=\Q$). Theorem~\ref{th:alldeg} is not a special case of it. Theorem~\ref{th:relative} is proved in Section~\ref{sec:reduction} from Theorem~\ref{th:B}; Theorem~\ref{th:alldeg} is proved in \S\ref{ssec:red-alldeg} from the prime selection of Section~\ref{sec:primes}, through Proposition~\ref{inp:red-cubic} (Section~\ref{sec:cubic}).

\begin{theorem}[Fixed degree]\label{th:fixed}
Let $d\ge1$, $n\ge0$ be integers and put
\[
 C_1(d,n)=T_2\bigl(((d+3)!)^{160}(n+2)^2\bigr).
\]
For every number field $F$ of degree $d$ and every $x\in F\setminus\{0,1\}$,
\[
 h(x)\le\Bigl(1+\frac1{n+1}\Bigr)\bigl(N(x)+\delta_F\bigr)+C_1(d,n).
\]
\end{theorem}

\begin{theorem}[Uniform in the degree]\label{th:alldeg}
Let $t\ge0$ be an integer. For every number field $F$ of degree $d$ and every $x\in F\setminus\{0,1\}$,
\[
 h(x)\le\Bigl(1+\frac1{t+1}\Bigr)N(x)+T_2\bigl(2^{16}(t+2)\bigr)\Bigl(\delta_F+(1+\log d)^{T_1(2^{13}(t+2))}\Bigr).
\]
\end{theorem}

\begin{theorem}[Relative form]\label{th:relative}
Let $r\ge1$, $n\ge0$ be integers and put $y=((r+3)!)^{160}(n+2)^2$. Let $k\subset F$ be number fields with $[F:k]=r$. For every $x\in F\setminus\{0,1\}$,
\[
 h(x)\le\Bigl(1+\frac1{n+1}\Bigr)\bigl(N(x)+\delta_F\bigr)+T_2(y)\Bigl(\delta_k+\bigl(1+\log[k:\Q]\bigr)^{T_1(y)}\Bigr).
\]
The same holds with $T_2(y)$, $T_1(y)$ replaced by $T_3(y')$, $T_2(y')$, $y'=((r+3)!)^{80(r+1)}(n+2)^{r+1}$.
\end{theorem}

Theorem~\ref{th:fixed} is Theorem~\ref{th:relative} with $k=\Q$, $r=d$: then $\delta_k=0$ and $\log[k:\Q]=0$, so the error term is $T_2(y)\cdot1^{T_1(y)}=C_1(d,n)$. With $k=\Q$ the weaker constants give
\[
 h(x)\le\Bigl(1+\frac1{n+1}\Bigr)\bigl(N(x)+\delta_F\bigr)+T_3\bigl(((d+3)!)^{80(d+1)}(n+2)^{d+1}\bigr),
\]
which is also stated in \cite{AAC}.

\subsection{Consequences}\label{nf:heading3}
We specialize the inequalities of \S\ref{nf:heading2} to obtain the classical forms.

\begin{corollary}[$abc$ over $\Q$]\label{cor:Q}
Let $a,b,c$ be coprime positive integers with $a+b=c$ and let $n\in\Z_{\ge0}$. Then
\[
 c\le\exp\bigl(T_2(24^{160}(n+2)^2)\bigr)\operatorname{rad}(abc)^{1+1/(n+1)}.
\]
\end{corollary}
\begin{proof}
Put $x=a/c$. Since $\gcd(a,c)=\gcd(b,c)=1$,
\[
 \operatorname{ord}_p(x)\ne0\iff p\mid ac,\qquad
 \operatorname{ord}_p(x-1)\ne0\iff p\mid bc.
\]
Thus
\[
 h(x)=\log c,\qquad N(x)=\log\operatorname{rad}(abc),\qquad \delta_\Q=0.
\]
Apply Theorem~\ref{th:fixed} with $d=1$ and $(d+3)!=24$.
\end{proof}

\begin{corollary}[$abc$ over a number field]\label{cor:F}
Let $F$ be a number field of degree $d$ and $\varepsilon>0$. There is an effectively computable $C(F,\varepsilon)$ such that for all $a,b,c\in F^\times$ with $a+b=c$,
\[
 H_F(a:b:c)\le C(F,\varepsilon)\operatorname{rad}_F(a,b,c)^{1+\varepsilon},
\]
where, writing $\nu_{\mathfrak p}=\operatorname{ord}_{\mathfrak p}$, we put
\[
 H_F(a:b:c)=\prod_v\max(\|a\|_v,\|b\|_v,\|c\|_v),\qquad
 \operatorname{rad}_F(a,b,c)=
 \prod_{\substack{\mathfrak p\\
 \#\{\nu_{\mathfrak p}(a),\nu_{\mathfrak p}(b),\nu_{\mathfrak p}(c)\}>1}}N\mathfrak p.
\]
\end{corollary}
\begin{proof}
Put $x=a/c$, so $1-x=b/c$ and $x\ne0,1$. Then
\[
 \begin{gathered}\max(\|a\|_v,\|b\|_v,\|c\|_v)=\|c\|_v\max(\|x\|_v,\|1-x\|_v,1),\\ \max(\|x\|_v,\|1-x\|_v,1)\le 2^{d_v[v\mid\infty]}\max(1,\|x\|_v).\end{gathered}
\]
At each finite prime $\mathfrak p$, writing $\nu=\nu_{\mathfrak p}$, we have
\[
 (\nu(x),\nu(1-x))=(\nu(a)-\nu(c),\nu(b)-\nu(c)).
\]
Hence, by the product formula and the definition of $N(x)$,
\[
 \log H_F(a:b:c)\le d h(x)+d\log 2,\qquad
 dN(x)=\log\operatorname{rad}_F(a,b,c).
\]
Take $n=\lceil1/\varepsilon\rceil$. Since $1/(n+1)\le\varepsilon$ and $d\delta_F=\log|D_F|$, Theorem~\ref{th:fixed} gives the assertion with
\[
 C(F,\varepsilon)=2^d|D_F|^{1+\varepsilon}\exp\bigl(d\,C_1(d,n)\bigr).\qedhere
\]
\end{proof}

\begin{remark}
Theorem~\ref{th:fixed} is Vojta's conjecture for $\mathbb P^1\setminus\{0,1,\infty\}$ over number fields of bounded degree with truncated counting function and the discriminant term in its conjectured form, with slope $1+\varepsilon$ on $\delta_F$. The constants are effective; they are not optimized.
\end{remark}

\subsection*{Acknowledgments} OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing. Recenctly, there is another lean proof on the effective abc conjecture over number fields posted by the anonymous
author {\it constantterm} (\url{https://github.com/constantterm/gln/blob/main/Results/Main.lean}). It would interesting to see the difference between these two proofs.

\section{Notation and preliminaries}\label{sec:notation}
\sectionopening{We distinguish the absolute values used in the product formula from those used to measure a tangent vector at an archimedean place. We also record the polynomial size and the iteration bounds used in the descent. The normalizations agree with those in \S\ref{nf:heading1}.}

\subsection{Places and polynomials}\label{nf:heading5}
We use the absolute values of \S\ref{nf:heading1} to define the local norms of polynomials.

Let $M_F^\infty$, $M_F^0$ be the archimedean and the non-archimedean places of $F$. For $v\in M_F^\infty$ put $m_v=d_v\in\{1,2\}$ and $|\cdot|_v=|\sigma_v(\cdot)|$; for $w\in M_F^0$ with prime $\mathfrak p_w$ put $m_w=1$ and $|x|_w=N\mathfrak p_w^{-\ord_w x}$. Then $\prod_v|x|_v^{m_v}=1$ for $x\in F^\times$ and
\[
 h(x)=\frac1d\sum_v m_v\log^+|x|_v ,\qquad \log^+t=\log\max(1,t).
\]
For $B\ge1$ put
\[
 \delta_F(B)=(1+\log d)^B+\delta_F .
\]
For a polynomial $P$ with integer coefficients we say that $P$ has \emph{size at most $g$} if
\[
 \deg P\le g,\qquad \|P\|_1:=\sum_\alpha|P_\alpha|\le 2^g .
\]
For a finite family $c=(c_\gamma)$ in $F$ put $H(c)=1+\sum_\gamma h(c_\gamma)$.

\subsection{Growth functions}\label{nf:heading6}
We define the growth functions used to express the constants in \S\ref{nf:heading2}.

For $a\in\N$ let $G_a(b)=(a+b+2)^{(a+10)^2}$, and write $G_a^{[i]}$ for its $i$-th iterate and $\mathcal G_{a,i}=G_a^{[9^i]}$. By induction on $i$,
\begin{equation}\label{eq:Giter}
 G_a^{[i]}(b)\le(a+b+2)^{(a+11)^{2i}},\qquad \mathcal G_{a,2}(b)\le(a+b+2)^{(a+11)^{162}} .
\end{equation}
Indeed, put $Y=a+b+2$. For $i=0$, $G_a^{[0]}(b)=b\le Y$; for $i=1$, $G_a(b)=Y^{(a+10)^2}\le Y^{(a+11)^2}$. For $i\ge1$ let $E=(a+11)^{2i}$ and $G^{[i]}_a(b)\le Y^E$. Since $a+2\le Y\le Y^E$,
\[
 G_a^{[i+1]}(b)\le(2Y^E)^{(a+10)^2}\le Y^{(E+1)(a+10)^2}\le Y^{E(a+11)^2},
\]
the last step because $E(2a+21)\ge(a+11)^2\ge(a+10)^2$.
For $x,y\ge0$ the iterates satisfy $x\le G_a^{[i]}(b)+a+2,\ e\le(a+10)^2\Rightarrow x^e\le G_a^{[i+1]}(b)$, and $1000(x+y+xy+1)\le G^{[i+1]}_a(b)$ for $x,y\le G^{[i]}_a(b)$. We also use that $G_a$ is increasing with $2b+2\le G_a(b)$.

\section{Outlines of the proofs}\label{sec:outline}
\sectionopening{The relative argument replaces differentiation in Mason's proof~\cite{Mason} by a tangent vector with controlled logarithmic derivatives. The uniform argument works directly with the three factors of $XY(X-Y)$. We describe the reduction in each case and then the common choice of a prime. We follow the order of the main results in \S\ref{nf:heading2}.}

\subsection{The relative inequality}\label{nf:heading8}
Let $k\subset F$, $[F:k]=r$ and $x_0\in F\setminus\{0,1\}$. Write
\[
 P_a(X)=\operatorname{charpoly}_{F/k}(x_0)=X^r+\sum_{l<r}a_lX^l,
 \qquad m=[F:k(x_0)].
\]
The multiplicity of $x_0$ is $m$. For the velocity $u$ of an arc as in~\eqref{eq:red-xprime}, put $U=\sum_{l<r}u_lX^l$. In terms of Hasse derivatives,
\[
 x_0'(u)=-\frac{D^{(m-1)}U(x_0)}{mD^{(m)}P_a(x_0)}.
\]
For $m=1$ this is $-U(x_0)/P_a'(x_0)$. The use of arcs ensures that the relations defining the multiplicity stratum are preserved.

At a prime $\mathfrak P$ of $F$ above $w$ of $k$ the local estimate of Lemma~\ref{lem:red-prime} separates the contribution of the radical from that of ramification. In particular,
\[
 \sum_{\mathfrak P}(e_{\mathfrak P/w}-1)\log N\mathfrak P
 \le \log|D_F|.
\]
Lemma~\ref{lem:red-errsum} also accounts for the primes above rational primes $q\le r$. A determinant of independent root velocities allows us to apply the product formula over $k$.

Theorem~\ref{th:B} supplies a nonzero tangent direction of logarithmic size at most $J/k'$ for a prescribed integer $k'$ and sufficiently large $J$. Here $k'$ denotes the integer parameter called $k$ in that theorem. If the coefficient point lies on an additional equation, the descent of \S\ref{ssec:red-descent} lowers the dimension. Elimination bounds the height at dimension zero. The constants are evaluated in \S\ref{ssec:red-const}.

\subsection{The inequality uniform in the degree}\label{nf:heading9}
Write $x=a/b$ with $a,b\in\OO_F$ and $ab(a-b)\ne0$. At a prime $\mathfrak p$ put $u=\min(\ord_{\mathfrak p}a,\ord_{\mathfrak p}b)$. Then
\[
 \ord_{\mathfrak p}(ab(a-b))>3u
 \quad\Longleftrightarrow\quad
 \ord_{\mathfrak p}x\ne0\quad\text{or}\quad
 \ord_{\mathfrak p}(1-x)\ne0.
\]
Thus Proposition~\ref{inp:red-cubic} gives Theorem~\ref{th:alldeg} by \S\ref{ssec:red-alldeg}. Its proof in Section~\ref{sec:cubic} treats the squarefree binary form $XY(X-Y)$ by Proposition~\ref{prop:cb-binary}.

\subsection{The approximation theorem and prime selection}\label{nf:heading10}
Suppose that no tangent vector satisfies the required bound. The successive minima then give the proximity inequalities of \S\ref{ss:prox}. The counting argument of \S\ref{ss:aux} produces an auxiliary polynomial, and the chain construction of \S\ref{ss:chainproofs} supplies the successive vanishing conditions.

The arithmetic reduction and the comparison of lengths give
\[
 \text{Proposition~\ref{prop:engine}}
 \Longrightarrow \text{Proposition~\ref{prop:lengthnf}}
 \Longrightarrow \text{Proposition~\ref{inp:ratnf}}
 \Longrightarrow \text{Proposition~\ref{prop:primes}}.
\]
The last implication includes the choice of coordinates, balancing and rescaling in \S\S\ref{ssec:ratcoord}--\ref{ssec:mainprime}. The selected prime must satisfy all the conditions simultaneously. At that prime extrapolation and the height bounds give the contradiction of Proposition~\ref{prop:final}.

\subsection{Order of the constructions}\label{nf:heading11}
Parts~\ref{part:red} and~\ref{part:witt} reduce the relative theorem to prime selection and extrapolation.
Part~\ref{part:prime} states the comparison required of the characteristic-zero and characteristic-$p$ constructions.
Parts~\ref{part:zero}--\ref{part:finite} construct the characteristic-zero model. Parts~\ref{part:residue}--\ref{part:ladder} treat reduction, realization and the simultaneous choice of the data at each prime.
Part~\ref{part:end} completes both proofs.

Proposition~\ref{inp:red-cubic} is proved in Section~\ref{sec:cubic}; Proposition~\ref{inp:ratnf} in \S\ref{ssec:engine} from Propositions~\ref{inp:engchar0} and~\ref{inp:qchar0}; Propositions~\ref{inp:engparams}, \ref{inp:monbasis}, \ref{inp:numerics} and~\ref{inp:engq} in \S\ref{ss:engineaux}; Proposition~\ref{inp:qchar0} follows from the conditional Proposition~\ref{c0:prop:qchar0}, whose hypotheses are proved in this text; Proposition~\ref{bt:inp:building} is Proposition~\ref{bt:prop:building}; Proposition~\ref{c0:inp:model} is Theorem~\ref{pm:thm:premodel}; the items of Proposition~\ref{inp:engchar0} are proved in \S\S\ref{ss:char0} and~\ref{ss:building} for the data of Definition~\ref{c0:def:char0data}.

The complete list of statements used in the proof of Proposition~\ref{inp:ratnf} is given by Corollary~\ref{cor:ratnf}, and the thresholds are bounded in Proposition~\ref{inp:numerics}; each of them is proved at the place indicated after its statement. \S\ref{sec:source} lists the corresponding statements of \cite{AAC}.

\clearpage
\paperpart{Tangent vectors and the relative inequality}\label{part:red}
\medskip\noindent Theorem~\ref{th:B} is the only approximation statement used in the descent. We first specify its local conditions and then apply them to the coefficients of a characteristic polynomial.

\section{The approximation theorem}\label{sec:approx}
\sectionopening{We state the Diophantine approximation theorem from which Theorem~\ref{th:relative} is deduced in Section~\ref{sec:reduction}. It asserts that a point of large height on a variety étale over affine space has a tangent vector of unexpectedly small logarithmic size. Its proof occupies Sections~\ref{sec:nf}--\ref{sec:final}.}

\subsection{Systems and admissible points}\label{nf:heading13}
We describe the systems of equations and the admissible points in the approximation theorem of \S\ref{nf:heading15}.

\begin{definition}\label{def:system}
Let $s,r\ge1$. A \emph{system} $\mathcal L$ consists of a finite set $\gamma$ of parameters and polynomials
\[
 \rho_i\in\Z[\gamma,X_1,\dots,X_s,X_{s+1},\dots,X_{s+r}]\qquad(1\le i\le r).
\]
We say that $\mathcal L$ has \emph{size at most $g$} if $|\gamma|\le g$ and all $\rho_i$ have size at most $g$.
\end{definition}

For $c\in F^\gamma$ let $X_c\subset\mathbb G_m^{s+r}$ be the subscheme $\rho_1(c,\cdot)=\dots=\rho_r(c,\cdot)=0$, and write $J_\rho=\det(\partial\rho_i/\partial X_{s+j})_{i,j\le r}$.

\begin{definition}\label{def:admissible}
Let $\mathcal L$ be a system and $c\in F^\gamma$. A pair $(x,V)$ with $x\in(F^\times)^{s+r}$, $V\in F^{s\times(s+r)}$ is \emph{admissible} if
\begin{enumerate}
\item $\rho_i(c,x)=0$ for $i\le r$ and $J_\rho(c,x)\ne0$;
\item $V_{ij}=\delta_{ij}$ for $j\le s$, and every covector of $V$ is tangent to $X_c$ at $x$:
\[
 \sum_{l=1}^{s+r}\frac{\partial\rho_i}{\partial X_l}(c,x)\,V_{jl}=0\qquad(i\le r,\ j\le s).
\]
\end{enumerate}
\end{definition}

Thus $X_c$ is étale over $\mathbb A^s$ at $x$ by (1), and by (2) the covectors of $V$ form the basis of $T_xX_c\cong F^s$ dual to the projection on the first $s$ coordinates.

\subsection{Logarithmic size of tangent vectors}\label{nf:heading14}
We define the logarithmic size of a tangent vector at an admissible point of \S\ref{nf:heading13}.

\begin{definition}\label{def:logsize}
Let $x\in(F^\times)^{n}$ and $X\in\R$. A vector $v\in F^n$ has \emph{logarithmic size at most $X$ at $x$} if
\begin{enumerate}
\item for every $w\in M_F^0$ there is $c_w\in F$ with $\ord_w c_w\ge-1$ and
\[
 \frac{v_l}{x_l}-c_w\ord_w(x_l)\in\OO_w\qquad(1\le l\le n);
\]
\item for every $v'\in M_F^\infty$ and every $l$, $|v_l/x_l|_{v'}\le e^X$.
\end{enumerate}
We write $\mathrm{LS}(x,V,X)$ if some $v=aV$ with $a\in F^s\setminus\{0\}$ has logarithmic size at most $X$ at $x$.
\end{definition}

The vector $(v_l/x_l)_l$ is the value of $(\mathrm d\log x_l)_l$ on $v$. Condition (1) allows a pole of order one along the direction $(\ord_w x_l)_l$. Put $a=(\ord_w x_l)_l$, $O=\OO_w$ and let $\pi$ be a uniformizer. The additional logarithmic directions in the ambient space form
\[
 (O^n+\pi^{-1}Oa)/O^n\simeq
 \begin{cases}0,&a\in\pi O^n,\\ O/\pi O,&a\notin\pi O^n.\end{cases}
\]
Indeed the quotient is generated by the class of $a/\pi$, which is killed by $\pi$. Restriction to the tangent space can only decrease the index. Thus the logarithmic contribution is at most $\log N\mathfrak p_w$ and vanishes if every $\ord_w x_l$ is divisible by the residue characteristic.
 
The set of $aV$ $(a\in F^s)$ satisfying (1) at every $w\in M_F^0$ is an $\OO_F$-lattice in $T_xX_c$, and $\mathrm{LS}(x,V,X)$ states that its first successive minimum for $\max_{v',l}\log|v_l/x_l|_{v'}$ ($v'\in M_F^\infty$) is at most $X$.

\subsection{Statement}\label{nf:heading15}
We state the approximation theorem using the size defined in \S\ref{nf:heading14}.

Put
\begin{equation}\label{eq:Mconst}
 M(K,k,L,s)=10^{25}\,k\,(K+1)^7\,2^s(s+2)!\,(L+1).
\end{equation}

\begin{theorem}\label{th:B}
Let $K,k,L,s,r$ be integers and $J$ real, with
\[
 0<k\le 2^L,\qquad s,r\ge1,\qquad s+r\le K,\qquad J>0.
\]
Let $\mathcal L$ be a system of size at most $2^{2^L}$, $c\in F^\gamma$, and $(x,V)$ admissible. Put $M=M(K,k,L,s)$ and suppose
\begin{equation}\label{eq:Bhyp}
 2^{2^M}\bigl(H(c)+\delta_F(2^M)\bigr)\le J,\qquad \sum_{l=1}^{s+r}h(x_l)\le KJ .
\end{equation}
Then $\mathrm{LS}(x,V,J/k)$.
\end{theorem}

\begin{remark}
A tangent vector of logarithmic size $O(J)$ is obtained by clearing denominators in one covector of $V$: Lemma~\ref{lem:minkowski} gives $m\in\OO_F\setminus\{0\}$ with $mV_a$ of logarithmic size at most $\sum_l h(V_{al}/x_l)+2\delta_F(1)$. Theorem~\ref{th:B} improves $J$ to $J/k$ for arbitrary $k$, at the expense of the threshold $2^{2^M}$. This is the arithmetic analogue of the fact that over a function field the derivation $d/dt$ has logarithmic size zero.
\end{remark}

\section{From the approximation theorem to the abc inequality}\label{sec:reduction}
\sectionopening{We deduce Theorem~\ref{th:relative} from Theorem~\ref{th:B}. The notation is that of Section~\ref{sec:notation}; Theorem~\ref{th:B}, Definitions~\ref{def:system}, \ref{def:admissible}, \ref{def:logsize} and the constant \eqref{eq:Mconst} are taken from Section~\ref{sec:approx}. We reformulate the failure of the inequality (\S\ref{ssec:red-reform}), replace $x_0$ by the coefficient vector of its characteristic polynomial over the base field (\S\ref{ssec:red-coord}), prove a local estimate for the motion of the root at every place (\S\ref{ssec:red-local}), combine the local estimates by a determinant and the product formula (\S\ref{ssec:red-datum}), prove the elimination and height lemmas (\S\ref{ssec:red-elim}), apply Theorem~\ref{th:B} (\S\ref{ssec:red-step}), descend in dimension (\S\ref{ssec:red-descent}), and evaluate the constants (\S\ref{ssec:red-const}). The second form of Theorem~\ref{th:relative} follows from the first by monotonicity (\S\ref{ssec:red-const}); \S\ref{ssec:red-alldeg} treats Theorem~\ref{th:alldeg}. A radical inequality for a cubic form (Proposition~\ref{inp:red-cubic}, only for Theorem~\ref{th:alldeg}) is proved in Section~\ref{sec:cubic}.}

Throughout, $k\subset F$ are number fields, $r=[F:k]$, $d_k=[k:\Q]$, $d_F=[F:\Q]$; as in Section~\ref{sec:statements}, $D_F$ denotes the discriminant of $F$. In this section the letter $k$ denotes the base field; the integer called $k$ in Theorem~\ref{th:B} is called $\kappa$. For a place $w$ of $k$ and a place $\mathfrak P$ of $F$ above $w$ we write $\mathfrak P\mid w$; then $|z|_{\mathfrak P}=|z|_w^{e_{\mathfrak P}f_{\mathfrak P}}$ for $z\in k$, where $e_{\mathfrak P},f_{\mathfrak P}$ are the ramification index and residue degree of $\mathfrak P$ over $w$. Put
\[
 \Phi(x_0)=h(x_0)-N(x_0)-\delta_F,\qquad S_r=((r+3)!)^6 .
\]

\subsection{The reformulated inequality}\label{ssec:red-reform}
We record the form in which the failure of Theorem~\ref{th:relative} is used.

\begin{lemma}\label{lem:red-bad}
Let $n\ge0$, $Y\ge0$ and $x_0\in F\setminus\{0,1\}$ with
\[
 \Bigl(1+\frac1{n+1}\Bigr)\bigl(N(x_0)+\delta_F\bigr)+Y<h(x_0).
\]
Then
\begin{equation}\label{eq:red-bad}
 \frac{h(x_0)}{n+2}\le\Phi(x_0)\qquad\text{and}\qquad Y<h(x_0).
\end{equation}
\end{lemma}
\begin{proof}
Since $N(x_0)+\delta_F\ge0$ and $Y\ge0$, the hypothesis gives
\[
 \frac{n+2}{n+1}(N(x_0)+\delta_F)\le h(x_0),\qquad Y<h(x_0).
\]
The first inequality is equivalent to $N(x_0)+\delta_F\le\frac{n+1}{n+2}h(x_0)$, that is, to $\frac{h(x_0)}{n+2}\le h(x_0)-N(x_0)-\delta_F$.
\end{proof}

\subsection{Coefficient coordinates and presentations}\label{ssec:red-coord}
For the local estimate in \S\ref{ssec:red-local}, we introduce the point $a(x_0)$, the varieties on which it is studied, and the universal family of polynomials whose logarithmic derivatives control the root.

For $x_0\in F$ let $a=a(x_0)=(a_0,\dots,a_{r-1})\in k^r$ be defined by
\[
 P_a(X)=X^r+\sum_{i<r}a_iX^i=\det\bigl(X-m_{x_0}\bigr),
\]
where $m_{x_0}$ is multiplication by $x_0$ on the $k$-vector space $F$. If $\sigma_1,\dots,\sigma_r$ are the $k$-embeddings of $F$ into an algebraic closure $\bar k$, then $P_a=\prod_i(X-\sigma_ix_0)$.

\begin{definition}\label{def:presentation}
A \emph{presentation} $\mathcal P$ in $r$ variables consists of a finite set $\gamma$ of parameters, an integer $t\ge0$ (the \emph{dimension}), an injection $e:[t]\to[r]$ and polynomials $R_i\in\Z[\gamma,X_1,\dots,X_r]$, $i\in[r]$. It has \emph{size at most $g$} if $|\gamma|\le g$ and all $R_i$ have size at most $g$. For $c\in k^\gamma$ and $a\in k^r$ we say that $a$ is a \emph{smooth point} of $(\mathcal P,c)$, and write $a\in Y_{\mathcal P,c}$, if
\[
 R_i(c,a)=0\ \ (i\notin e[t]),\qquad
 \Bigl(v\in k^r,\ v|_{e[t]}=0,\ \sum_l\frac{\partial R_i}{\partial X_l}(c,a)v_l=0\ (i\notin e[t])\Bigr)\Rightarrow v=0 .
\]
\end{definition}

Thus near $a$ the variety $Y_{\mathcal P,c}=\{R_i(c,\cdot)=0,\ i\notin e[t]\}$ is smooth of dimension $t$, and the coordinates $X_{e(1)},\dots,X_{e(t)}$ are local parameters. For $a=a(x_0)$ the variable $X_l$ $(l\in[r])$ of a presentation corresponds to the coordinate $a_{l-1}$; accordingly $\Z[\gamma,X_0,\dots,X_{r-1}]$ is identified with $\Z[\gamma,X_1,\dots,X_r]$ via $X_l\mapsto X_{l+1}$.

\begin{lemma}[Initial presentation]\label{lem:red-start}
For every $r$ there is a presentation $\mathcal P_0$ with $\gamma=\emptyset$, $t=r$, $e=\mathrm{id}$, $R=0$, of size $0$; every $a\in k^r$ is a smooth point, and $H(c)=1$.
\end{lemma}
\begin{proof}
Size: $|\gamma|=0$, and each $R_i=0$ has $\deg R_i\le0$ and $\|R_i\|_1=0\le2^0$. As $e[t]=[r]$, there are no equations $R_i(c,a)=0$ $(i\notin e[t])$, and $v|_{[r]}=0$ means $v=0$; so every $a\in k^r$ is a smooth point. For the empty family $c\in k^\emptyset$, $H(c)=1+\sum_{\gamma\in\emptyset}h(c_\gamma)=1$.
\end{proof}

\begin{lemma}[Tangent basis]\label{lem:red-tangent}
Let $a\in Y_{\mathcal P,c}$ with $t\ge1$. There is a unique $v\in k^{t\times r}$ with
\[
 v_{b,e(j)}=\delta_{bj},\qquad \sum_l\frac{\partial R_i}{\partial X_l}(c,a)\,v_{bl}=0\quad(i\notin e[t],\ b\le t).
\]
\end{lemma}
\begin{proof}
Let $T^c=[r]\setminus e[t]$. The unknowns $v_{bl}$, $l\in T^c$, satisfy the square linear system $\sum_{l\in T^c}\partial_lR_i(c,a)v_{bl}=-\partial_{e(b)}R_i(c,a)$, $i\in T^c$. Its matrix $(\partial_lR_i(c,a))_{i,l\in T^c}$ is injective by smoothness, hence invertible.
\end{proof}

We call the vectors $v_1,\dots,v_t$ the \emph{tangent basis} at $a$. For $u\in k^r$ and $f\in k[X_1,\dots,X_r]$ put $\partial_uf=\sum_lu_l\,\partial f/\partial X_l$.

\subsubsection*{The universal family}
We define the lists $\Lambda_n(g)$ of polynomials in the coefficients of a monic polynomial $g$ that are used in the descent.
For a monic $g$ of degree $n$ over a $\Q$-algebra let $\Lambda_n(g)$ be the finite list defined recursively by $\Lambda_0(g)=\emptyset$ and
\[
 \Lambda_{n}(g)=\bigl(\text{coefficients of }X^0,\dots,X^{n-1}\text{ in }g\bigr)\ \cup\ \Lambda_{n-1}\bigl(\tfrac1n g'\bigr)\ \cup\ \bigcup_{j=0}^{n-1}\Lambda_{n-1}\bigl(\chi_j(g)\bigr),
\]
where $\chi_j(g)=\det\bigl(X-D^{(j)}g(\mathrm C)\bigr)$, $D^{(j)}$ is the $j$-th Hasse derivative and $\mathrm C$ is the companion matrix of $\frac1ng'$. Over a field, $\chi_j(g)=\prod_{\beta}(X-D^{(j)}g(\beta))$ over the roots $\beta$ of $g'$ with multiplicity. For $t=(t_0,\dots,t_{r-1})$ put
\[
 \mathcal S(t)=\Lambda_r(P_t)\cup\Lambda_r\bigl((-1)^rP_t(1-X)\bigr),
\]
and let $\mathcal S_r=\mathcal S(X_0,\dots,X_{r-1})\subset\Q[X_0,\dots,X_{r-1}]$ be the \emph{universal family}. The entries of $\Lambda_n(g)$ are polynomials over $\Q$ in the coefficients of $g$, so $\mathcal S(\phi(t))=\phi(\mathcal S(t))$ for every homomorphism $\phi$ of $\Q$-algebras.

\begin{lemma}[Size of the universal family]\label{lem:red-family}
$|\mathcal S_r|\le2(r+1)!$, every $f\in\mathcal S_r$ has degree at most $(r!)^2$, and $\xi_f=(r!)^{((r+1)!)^2}f$ has integer coefficients and size at most $S_r$.
\end{lemma}
\begin{proof}
For $f\in\Q[X_0,\dots,X_{r-1}]$ let $\|f\|_1$ be the sum of the absolute values of its coefficients, and call $f$ \emph{$D$-integral} ($D\in\Z_{\ge1}$) if $Df$ has integer coefficients. Then $\|fg\|_1\le\|f\|_1\|g\|_1$, and $f$, $g$ $D$-, $D'$-integral implies $fg$ $DD'$-integral.

\emph{Count.} Let $L_m$ be the length of $\Lambda_m(g)$ for $g$ of degree $m$. Then $L_0=0$ and $L_m=m+L_{m-1}+mL_{m-1}$, i.e.\ $L_m+1=(m+1)(L_{m-1}+1)$. Hence
\[
 L_m=(m+1)!-1,\qquad |\mathcal S_r|\le2L_r<2(r+1)!.
\]

\emph{One step.} Let $m\ge2$, $g=X^m+\sum_{i<m}g_iX^i$ with $\deg g_i\le\delta$, $\|g_i\|_1\le A$, $A\ge1$, and $g_i$ $D$-integral. We claim that every coefficient $h_i$ of $h\in\{\frac1mg',\chi_0(g),\dots,\chi_{m-1}(g)\}$ satisfies
\begin{equation}\label{eq:red-fam-step}
 \deg h_i\le m(m-1)\delta,\qquad \|h_i\|_1\le(4mA)^{3m^2},\qquad h_i\ \text{is}\ (mD)^{m(m-1)}\text{-integral}.
\end{equation}
For $\frac1mg'$ the coefficients are $\frac{i+1}{m}g_{i+1}$, of degree $\le\delta$, norm $\le A$, and $mD$-integral. The entries of the companion matrix $\mathrm C$ of $\frac1mg'$, of order $m-1$, are $0$, $1$ or such coefficients; hence the entries of $\mathrm C^l$ have degree $\le l\delta$, norm $\le(mA)^l$, and are $(mD)^l$-integral. From
\[
 D^{(j)}g(\mathrm C)=\sum_{i=j}^m\binom ij g_i\,\mathrm C^{i-j}\qquad(g_m=1),
\]
the entries of $D^{(j)}g(\mathrm C)$ have degree $\le m\delta$, norm $\le(m+1)2^mA(mA)^m\le(4mA)^{m+1}$, and are $(mD)^m$-integral. The coefficient of $X^{m-1-i}$ in $\chi_j(g)$ is $\pm$ the sum of the $\binom{m-1}i$ principal minors of order $i$, each a sum of $i!$ products of $i$ entries. Hence it has degree $\le(m-1)m\delta$, norm $\le\bigl(m(4mA)^{m+1}\bigr)^{m-1}\le(4mA)^{3m^2}$, and is $(mD)^{m(m-1)}$-integral. This proves \eqref{eq:red-fam-step}.

\emph{Recursion.} Let $g^{(r)}\in\{P_t,(-1)^rP_t(1-X)\}$ with $t=(X_0,\dots,X_{r-1})$. The coefficients of $P_t$ are $X_i$ and $1$; the coefficient of $X^j$ in $(-1)^rP_t(1-X)$ is $\pm\bigl(\binom rj+\sum_{i\ge j}\binom ijX_i\bigr)$, of norm $\le2^{r+1}$.

Every $f\in\mathcal S_r$ is a coefficient of some $g^{(m)}$, $1\le m\le r$, where $g^{(m-1)}\in\{\frac1mg^{(m)\prime},\chi_j(g^{(m)})\}$. By \eqref{eq:red-fam-step} the coefficients of $g^{(m)}$ have degree $\le\delta_m$, norm $\le2^{a_m}$ and are $D_m$-integral, where
\[
 \begin{gathered}\delta_r=1,\ \ \delta_{m-1}=m(m-1)\delta_m;\qquad a_r=r+1,\ \ a_{m-1}=3m^2(a_m+\log_24m);\\ D_r=1,\ \ D_{m-1}=(mD_m)^{m(m-1)} .\end{gathered}
\]
These are nondecreasing in the order $m=r,r-1,\dots,1$ (and $D_m\mid D_{m-1}$), so every $f\in\mathcal S_r$ satisfies the bounds with index $m=1$. Now:
\begin{itemize}
\item $\delta_1=\prod_{m=2}^rm(m-1)=r!\,(r-1)!\le(r!)^2$;
\item $D_m$ is a product of $F_m$ integers in $[1,r]$, where $F_r=0$, $F_{m-1}=m(m-1)(F_m+1)$; so $F_{m-1}+1\le m^2(F_m+1)$, $F_1\le(r!)^2$, and $D_1\mid(r!)^{(r!)^2}\mid(r!)^{((r+1)!)^2}$;
\item with $b_m=a_m+2r$ and $\log_24m\le2m$: $b_{m-1}\le3m^2b_m+2r\le4m^2b_m$ and $b_r\le4r$, so $a_1\le b_1\le r\,4^r(r!)^2$.
\end{itemize}
Hence $\xi_f$ has integer coefficients, $\deg\xi_f\le(r!)^2\le S_r$, and
\[
 \log_2\|\xi_f\|_1\le((r+1)!)^2r\log_2r+r\,4^r(r!)^2\le2((r+3)!)^4\le S_r,
\]
using $r\log_2r\le r^2\le((r+3)!/(r+1)!)^2$ and $r\,4^r\le((r+3)!)^2$.
\end{proof}

For a vector $u\in k^r$ and the point $a$ we call
\[
 \lambda_u(f)=\frac{\partial_uf(a)}{f(a)}\qquad(f\in\mathcal S_r,\ f(a)\ne0)
\]
the \emph{logarithmic derivatives} of $\mathcal S_r$ along $u$.

\subsubsection*{Arcs and the motion of the root}
We describe how the root $x_0$ moves along an arc through $a$ with a given velocity.
An \emph{arc} through $a$ with velocity $u$ is $\gamma\in k[[\epsilon]]^r$ with $\gamma(0)=a$, $\gamma'(0)=u$, such that every $f\in\mathcal S_r$ with $f(a)=0$ satisfies $f(\gamma)=0$ identically. Let $\mu+1$ be the multiplicity of $x_0$ as a root of $P_a$ and $U=\sum_lu_lX^l$. Define
\begin{equation}\label{eq:red-xprime}
 x_0'(u)=-\frac{(D^{(\mu)}U)(x_0)}{(D^{(\mu)}P_a)'(x_0)}\in F .
\end{equation}
The denominator is nonzero: $(D^{(\mu)}P_a)'=(\mu+1)D^{(\mu+1)}P_a$ and $D^{(\mu+1)}P_a(x_0)\ne0$. The map $u\mapsto x_0'(u)$ is $k$-linear.

For $g\in L[[\epsilon]][X]$ write $\bar g\in L[X]$ for its reduction modulo $\epsilon$, and $\varsigma(0)$ for the constant term of $\varsigma\in L[[\epsilon]]$. We use three standard facts. For $G\in L[[\epsilon]][X]$, $\zeta\in L[[\epsilon]]$, $h=\prod_{j<m}(X-b_j)$ over an integral domain $R\supset\Q$ with companion matrix $\mathrm C_h$, and $p\in R[X]$:
\begin{align}
 &G(X)=\sum_{k\ge0}D^{(k)}G(\zeta)\,(X-\zeta)^k; \label{eq:red-taylor}\\
 &\bar G(y)=0,\ \bar G'(y)\ne0\ \Longrightarrow\ \exists\,\eta\in L[[\epsilon]]:\ G(\eta)=0,\ \eta(0)=y; \label{eq:red-hensel}\\
 &\det\bigl(X-p(\mathrm C_h)\bigr)=\prod_{j<m}\bigl(X-p(b_j)\bigr). \label{eq:red-charpoly}
\end{align}
\eqref{eq:red-hensel} is Newton's iteration $\eta_{l+1}=\eta_l-G(\eta_l)/G'(\eta_l)$, $\eta_0=y$, in which $G'(\eta_l)$ is a unit and $G(\eta_l)\equiv0\pmod{\epsilon^{2^l}}$. For \eqref{eq:red-charpoly}, $\mathrm C_h$ is triangular over an algebraic closure of the fraction field of $R$ with diagonal $(b_j)$, since $\det(X-\mathrm C_h)=h$; then $p(\mathrm C_h)$ is triangular with diagonal $(p(b_j))$. In particular, for $g$ monic of degree $n$ with $\frac1ng'=\prod_b(X-\beta_b)$,
\begin{equation}\label{eq:red-chi}
 \chi_j(g)=\prod_{b}\bigl(X-D^{(j)}g(\beta_b)\bigr)\qquad(0\le j<n).
\end{equation}

\begin{lemma}[Power-series splitting]\label{lem:red-split}
Let $L$ be an algebraically closed field of characteristic $0$ and $g\in L[[\epsilon]][X]$ monic of degree $n$ such that
\begin{equation}\label{eq:red-nondeg}
 \varsigma\in\Lambda_n(g),\ \varsigma(0)=0\ \Longrightarrow\ \varsigma=0 .
\end{equation}
Then $g=\prod_{j=1}^{n}(X-\eta_j)$ with $\eta_j\in L[[\epsilon]]$, and
\begin{enumerate}
\item $\eta_j(0)=0\Rightarrow\eta_j=0$, and $\eta_i(0)=\eta_j(0)\Rightarrow\eta_i=\eta_j$;
\item if $\eta\in L[[\epsilon]]$, $g(\eta)=0$ and $\bar g'(\eta(0))=0$, then $g'(\eta)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Induction on $n$; for $n=0$, $g=1$. Let $n\ge1$. The polynomials $\frac1ng'$ and $\chi_j(g)$, $j<n$, are monic of degree $n-1$, and their families $\Lambda_{n-1}$ are contained in $\Lambda_n(g)$. By induction,
\[
 \tfrac1ng'=\prod_{b}(X-\beta_b),\qquad \chi_j(g)=\prod_b(X-\theta_{j,b}),\qquad \theta_{j,b}(0)=0\Rightarrow\theta_{j,b}=0 .
\]
By \eqref{eq:red-chi} and since $L[[\epsilon]]$ is a domain, each $D^{(j)}g(\beta_b)$ is some $\theta_{j,b'}$; hence
\begin{equation}\label{eq:red-hasse0}
 D^{(j)}g(\beta_b)(0)=0\ \Longrightarrow\ D^{(j)}g(\beta_b)=0\qquad(j<n).
\end{equation}
Let $\alpha$ be a root of $\bar g$ of multiplicity $m$. We find $\zeta_\alpha$ with
\[
 \zeta_\alpha(0)=\alpha,\qquad (X-\zeta_\alpha)^m\mid g .
\]
If $m=1$, \eqref{eq:red-hensel} gives a root $\zeta_\alpha$ of $g$ with $\zeta_\alpha(0)=\alpha$. If $m\ge2$, then $\bar g'(\alpha)=0$; reducing $\frac1ng'=\prod_b(X-\beta_b)$ modulo $\epsilon$ gives $b$ with $\beta_b(0)=\alpha$, and we put $\zeta_\alpha=\beta_b$. For $j<m\le n$,
\[
 D^{(j)}g(\zeta_\alpha)(0)=D^{(j)}\bar g(\alpha)=0,
\]
so $D^{(j)}g(\zeta_\alpha)=0$ by \eqref{eq:red-hasse0}, and $(X-\zeta_\alpha)^m\mid g$ by \eqref{eq:red-taylor}.

For $\alpha\ne\alpha'$ the difference $\zeta_\alpha-\zeta_{\alpha'}$ is a unit, so $1=\bigl((X-\zeta_{\alpha'})-(X-\zeta_\alpha)\bigr)/(\zeta_\alpha-\zeta_{\alpha'})$ and the powers $(X-\zeta_\alpha)^{m_\alpha}$ are pairwise coprime. Hence $\prod_\alpha(X-\zeta_\alpha)^{m_\alpha}\mid g$; both sides are monic of degree $\sum_\alpha m_\alpha=n$, so they are equal.

Let $(\eta_j)$ list $\zeta_\alpha$ with multiplicity $m_\alpha$. The second half of (1) holds by construction. If $\eta_j(0)=0$, then $\bar g_0=0$ for the constant coefficient $g_0\in\Lambda_n(g)$, so $g_0=\pm\prod_i\eta_i=0$ by \eqref{eq:red-nondeg}; thus some $\eta_i=0$, and $\eta_j=\eta_i$. For (2), $\eta=\eta_j=\zeta_\alpha$ for some $j$, with $\alpha=\eta(0)$ of multiplicity $m_\alpha\ge2$; so $\zeta_\alpha=\beta_b$ is a root of $g'$.
\end{proof}

\begin{lemma}[Arc lemma]\label{lem:red-arc}
Let $\gamma$ be an arc through $a=a(x_0)$ with velocity $u$, $L$ an algebraically closed field containing $k$, and $\sigma_1,\dots,\sigma_r$ the $k$-embeddings $F\to L$. Then there are $\eta_1,\dots,\eta_r\in L[[\epsilon]]$ with
\[
 P_{\gamma}=\prod_i(X-\eta_i),\qquad \eta_i(0)=\sigma_ix_0,\qquad \eta_i'(0)=\sigma_i\bigl(x_0'(u)\bigr).
\]
\end{lemma}
\begin{proof}
For $\varsigma\in\Lambda_r(P_\gamma)$ we have $\varsigma=f(\gamma)$ for some $f\in\mathcal S_r$ by functoriality, and $\varsigma(0)=f(a)$; so $\varsigma(0)=0$ implies $\varsigma=0$ by the definition of an arc. Lemma~\ref{lem:red-split} gives $P_\gamma=\prod_j(X-\eta_j)$. Reducing modulo $\epsilon$,
\[
 \prod_j(X-\eta_j(0))=P_a=\prod_i(X-\sigma_ix_0),
\]
so after renumbering $\eta_i(0)=\sigma_ix_0$. Fix $i$, put $y=\sigma_ix_0$ and $m=\mu+1$, the multiplicity of $y$ in $P_a$ (it equals that of $x_0$, since $\sigma_i$ is injective). Exactly $m$ of the $\eta_j$ have $\eta_j(0)=y$, and they are all equal to $\eta_i$ by Lemma~\ref{lem:red-split}. Hence $(X-\eta_i)^m\mid P_\gamma$, and therefore
\[
 \bigl(D^{(m-1)}P_\gamma\bigr)(\eta_i)=0 .
\]
Work modulo $\epsilon^2$: $P_\gamma\equiv P_a+\epsilon U$ and $\eta_i\equiv y+\epsilon z$ with $z=\eta_i'(0)$. Then
\[
 0\equiv D^{(m-1)}P_a(y)+\epsilon\Bigl(D^{(m-1)}U(y)+\bigl(D^{(m-1)}P_a\bigr)'(y)\,z\Bigr)\pmod{\epsilon^2}.
\]
The coefficient of $\epsilon$ vanishes, and $(D^{(m-1)}P_a)'(y)=\sigma_i\bigl((D^{(\mu)}P_a)'(x_0)\bigr)\ne0$. Applying $\sigma_i$ to \eqref{eq:red-xprime} gives $z=\sigma_i(x_0'(u))$.
\end{proof}

\begin{lemma}[Nondegeneracy of the root map]\label{lem:red-wronski}
Let $t\ge1$, let $v_1,\dots,v_t\in k^r$ be linearly independent and suppose every $\sum_bc_bv_b$ $(c\in k^t)$ is the velocity of an arc through $a(x_0)$. Then there are a number field $L\supset k$ and $k$-embeddings $\psi_1,\dots,\psi_t:F\to L$ such that
\[
 \mathcal D(v)=\det\bigl(\psi_a(x_0'(v_b))\bigr)_{a,b\le t}\ne0,\qquad \mathcal D(Cv)=\det C\cdot\mathcal D(v)\quad(C\in k^{t\times t}).
\]
\end{lemma}
\begin{proof}
Let $\bar L$ be an algebraic closure of $F$ and $\sigma_1,\dots,\sigma_r$ the $k$-embeddings $F\to\bar L$. For a velocity $u$ write $z_i=\sigma_i(x_0'(u))$. By Lemma~\ref{lem:red-arc} and the identity
\[
 \prod_i\bigl(X-\sigma_ix_0-\epsilon z_i\bigr)\equiv\prod_i(X-\sigma_ix_0)-\epsilon\sum_iz_i\prod_{j\ne i}(X-\sigma_jx_0)\pmod{\epsilon^2},
\]
comparison of the coefficients of $\epsilon$ in $P_\gamma=\prod_i(X-\eta_i)$ gives
\begin{equation}\label{eq:red-recover}
 U=\sum_lu_lX^l=-\sum_i\sigma_i\bigl(x_0'(u)\bigr)\prod_{j\ne i}(X-\sigma_jx_0).
\end{equation}
Hence if $\sum_bg_bx_0'(v_b)=0$ with $g\in k^t$, then applying $\sigma_i$ and \eqref{eq:red-recover} to $u=\sum_bg_bv_b$ (linearity of $x_0'$) gives $\sum_bg_bv_b=0$, so $g=0$. Thus $y_b=x_0'(v_b)$, $b\le t$, are $k$-linearly independent in $F$. Extend them to a $k$-basis $(y_b)_{b\le r}$ of $F$. The matrix $(\sigma_i(y_b))_{b,i\le r}$ is invertible, since the square of its determinant is the discriminant of the basis, which is nonzero.

Hence the vectors $(\sigma_i(y_b))_{i\le r}$, $b\le t$, are linearly independent over $\bar L$, and some $t\times t$ minor, with columns $i_1,\dots,i_t$, is nonzero. Let $L$ be the normal closure of $F/k$ in $\bar L$ and $\psi_a=\sigma_{i_a}$. The transformation rule follows from $x_0'((Cv)_b)=\sum_{b'}C_{bb'}x_0'(v_{b'})$ and multiplicativity of the determinant.
\end{proof}

\subsection{The local estimate}\label{ssec:red-local}
Using the notation of \S\ref{ssec:red-coord}, we bound $|x_0'(u)|$ at each place when the logarithmic derivatives of $\mathcal S_r$ along $u$ are controlled. The $abc$ structure enters here: the bound is $\min(|x_0|,|1-x_0|)$, with an error only at primes dividing $x_0(1-x_0)$ or its denominator, at primes ramified over $k$, and at primes of residue characteristic at most $r$.

For $\varsigma=\varsigma_0+\varsigma_1\epsilon+\dots\in L[[\epsilon]]$ with $\varsigma_0\ne0$ write $\ell(\varsigma)=\varsigma_1/\varsigma_0$, and $\ell(0)=0$.

\begin{lemma}[Coefficients near a simple zero]\label{lem:red-coeff}
Let $L$ be algebraically closed of characteristic $0$ with an absolute value $|\cdot|$, $m\ge1$, and $G=\sum_kG_kT^k\in L[T]$ with $\deg G\le m$, $G(1)=0$, and $|\tau-1|\ge1$ whenever $G'(\tau)=0$. Then for all $k$
\[
 |G_k|\le4^m\max(1,|m!|^{-1})\,|G'(1)|,\qquad\text{and}\qquad |G_k|\le|m!|^{-1}|G'(1)|\ \ \text{if }|\cdot|\text{ is non-archimedean}.
\]
\end{lemma}
\begin{proof}
$G'\ne0$, since otherwise $\tau=1$ violates the hypothesis. Write $G'=c\prod_{i\le p}(T-\tau_i)$, $p<m$; then $G'(1)=c\prod_i(1-\tau_i)$ and the coefficient of $T^j$ in $G'$ is $\pm c\,e_{p-j}(\tau)$. In the archimedean case $|\tau_i|\le1+|1-\tau_i|\le2|1-\tau_i|$, so
\[
 |e_l(\tau)|\le\prod_i(1+|\tau_i|)\le3^p\prod_i|1-\tau_i|,\qquad |[T^j]G'|\le3^{m-1}|G'(1)| .
\]
In the non-archimedean case $|\tau_i|\le\max(1,|1-\tau_i|)=|1-\tau_i|$, so
\[
 |e_l(\tau)|\le\prod_i\max(1,|\tau_i|)\le\prod_i|1-\tau_i|,\qquad |[T^j]G'|\le|G'(1)|.
\]
For $1\le k\le m$, $G_k=[T^{k-1}]G'/k$, and $|k|\ge1$ (archimedean case: $|\cdot|$ restricts to a positive power $\le1$ of the usual absolute value on $\Q$) or $|k|\ge|m!|$ (non-archimedean case: $m!/k\in\Z$). Finally $G_0=-\sum_{k=1}^mG_k$ by $G(1)=0$, so $|G_0|\le m3^{m-1}|G'(1)|\le4^m|G'(1)|$, respectively $|G_0|\le|m!|^{-1}|G'(1)|$.
\end{proof}

\begin{lemma}[Root estimates for power series]\label{lem:red-roots}
Let $L$ be algebraically closed of characteristic $0$ with an absolute value $|\cdot|$, $n\le d$, $A_d=4d\,4^d\max(1,|d!|^{-1})$, and $g\in L[[\epsilon]][X]$ monic of degree $n$ such that for every $\varsigma\in\Lambda_n(g)$: $\varsigma(0)=0\Rightarrow\varsigma=0$, and $|\ell(\varsigma)|\le1$. Let $x\ne0$ be a root of $g$ in $L[[\epsilon]]$. Then
\begin{enumerate}
\item $|\ell(x)|\le A_d^n$;
\item if $|\cdot|$ is non-archimedean and $|d!|=1$, then $|\ell(x)|\le1$;
\item if $|\cdot|$ is non-archimedean, $|q|<1$ for a prime $q>d$, $N>1$, $|\rho|\le1$, and every $\varsigma\ne0$ in $\Lambda_n(g)$ satisfies $|\varsigma(0)|=N^{-e_\varsigma}$ with $e_\varsigma\in\Z$ and $|\ell(\varsigma)-\rho e_\varsigma|<1$, then $|x(0)|=N^{-e}$ for some $e\in\Q$ whose denominator is prime to $q$, and $|\ell(x)-\rho e|<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Induction on $n$; for $n=0$ there is no root. Let $n\ge1$. The hypotheses (and those of (3)) hold for $\frac1ng'$ and $\chi_j(g)$, $j<n$, in degree $n-1$, since their families are contained in $\Lambda_n(g)$; so the lemma and Lemma~\ref{lem:red-split} apply to them, and Lemma~\ref{lem:red-split} applies to $g$. Put $\bar x=x(0)\ne0$ (Lemma~\ref{lem:red-split}(1)) and $M=\max(1,|d!|^{-1})$; for $n\le d$ also $\max(1,|n!|^{-1})\le M$.

In case (3), $|\cdot|$ restricted to $\Q$ is a power of the $q$-adic absolute value; hence $|d!|=1$, and $|\nu|\le1$ for every $\nu\in\Q$ with denominator prime to $q$.

\emph{Step 1 (centre).} Choose $b_0\in\{0\}\cup\{b:\bar g'(b)=0\}$ minimizing $|\bar x-b|$. If $b_0=0$ put $a=0$; otherwise let $a$ be the root of $\frac1ng'$ with $a(0)=b_0$ (Lemma~\ref{lem:red-split} for $\frac1ng'$). Put $y=x-a$, $\bar y=\bar x-b_0$. Then
\begin{equation}\label{eq:red-centre}
 |\bar y|\le|\bar x|,\qquad |\bar y|\le|\bar x-b|\quad(\bar g'(b)=0).
\end{equation}
If $\bar y=0$, then $b_0=\bar x\ne0$ is a root of $\bar g'$, so $x$ is a root of $\frac1ng'$ by Lemma~\ref{lem:red-split}(2), and the assertions for $x$ follow from the induction hypothesis. Let $\bar y\ne0$. Then $\bar g'(\bar x)\ne0$ by \eqref{eq:red-centre}.

\emph{Step 2 (Hasse derivatives at the centre).} Let $h_k=D^{(k)}g(a)$, $0\le k\le n$. Then $h_n=1$, and for $k<n$: if $a=0$, $h_k=g_k\in\Lambda_n(g)$; if $a\ne0$, $h_k$ is a root of $\chi_k(g)$ by \eqref{eq:red-chi}. Hence $h_k(0)=0\Rightarrow h_k=0$, and every $h_k\ne0$ and $a$ (if $a\ne0$) satisfy (1)--(3) with $n-1$ in place of $n$; in particular $|\ell(h_k)|,|\ell(a)|\le A_d^{n-1}$, and under (3) $|h_k(0)|=N^{-e_k}$, $|\ell(h_k)-\rho e_k|<1$, with $e_k\in\Q$ of denominator prime to $q$.

\emph{Step 3 (two identities).} Put $z_k=h_k(0)\bar y^k$ and $E=\sum_kkz_k$. By \eqref{eq:red-taylor}, $0=g(a+y)=\sum_kh_ky^k$. The coefficients of $\epsilon^0$ and $\epsilon^1$ give
\begin{equation}\label{eq:red-two}
 \sum_{k\le n}z_k=0,\qquad E\,\ell(y)+\sum_{k\le n}z_k\,\ell(h_k)=0 .
\end{equation}
Let $G(T)=\sum_kz_kT^k=\bar g(b_0+\bar yT)$. Then $G(1)=\bar g(\bar x)=0$, $G'(1)=E=\bar y\,\bar g'(\bar x)\ne0$, and $G'(\tau)=0$ implies $\bar g'(b)=0$ for $b=b_0+\bar y\tau$, so $|\tau-1|=|b-\bar x|/|\bar y|\ge1$ by \eqref{eq:red-centre}. Lemma~\ref{lem:red-coeff} gives
\begin{equation}\label{eq:red-zk}
 |z_k|\le4^nM|E|,\qquad |z_k|\le|E|\ \ \text{if non-archimedean and }|d!|=1 .
\end{equation}
Finally $x=a+y$ gives
\begin{equation}\label{eq:red-lx}
 \bar x\,\ell(x)=b_0\,\ell(a)+\bar y\,\ell(y)\qquad(\ell(0)=0).
\end{equation}

\emph{Proof of (1).} By \eqref{eq:red-two}, \eqref{eq:red-zk} and $\ell(h_n)=0$, $|\ell(y)|\le n4^nMA_d^{n-1}$. By \eqref{eq:red-centre}, $|b_0|\le2|\bar x|$ and $|\bar y|\le|\bar x|$. So \eqref{eq:red-lx} gives
\[
 |\ell(x)|\le\bigl(2+d\,4^dM\bigr)A_d^{n-1}\le A_d^n .
\]

\emph{Proof of (2).} Now $|z_k|\le|E|$ and $|\ell(h_k)|\le1$, so $|\ell(y)|\le1$; $|b_0|\le\max(|\bar x|,|\bar y|)=|\bar x|$ and \eqref{eq:red-lx} gives $|\ell(x)|\le1$.

\emph{Proof of (3).} (a) Since $z_n=\bar y^n\ne0$ and $\sum_kz_k=0$, there are $i<j$ with $|z_i|=|z_j|=\max_k|z_k|>0$. Then $|\bar y|^{j-i}=|h_i(0)|/|h_j(0)|=N^{e_j-e_i}$, so
\[
 |\bar y|=N^{-f},\qquad f=\frac{e_i-e_j}{j-i},
\]
and the denominator of $f$ is prime to $q$ since $j-i\le n<q$. (b) For $z_k\ne0$, $|z_k|=N^{-\mu_k}$ with $\mu_k=e_k+kf$; let $\mu_\ast=\mu_i=\min_k\mu_k$. By \eqref{eq:red-two},
\[
 E\bigl(\ell(y)-\rho f\bigr)=-\sum_{z_k\ne0}z_k\bigl(\ell(h_k)-\rho e_k\bigr)-\rho\sum_{z_k\ne0}z_k(\mu_k-\mu_\ast).
\]
In the first sum $|z_k(\ell(h_k)-\rho e_k)|<|z_k|\le|E|$. In the second, terms with $\mu_k=\mu_\ast$ vanish and the others satisfy $|z_k(\mu_k-\mu_\ast)|\le|z_k|<N^{-\mu_\ast}\le|E|$ by \eqref{eq:red-zk}. Hence $|\ell(y)-\rho f|<1$. (c) If $a=0$ then $x=y$ and we take $e=f$. Otherwise $|b_0|=N^{-e_a}$ and $|\ell(a)-\rho e_a|<1$ by Step~2.

From $\bar x=b_0+\bar y$ and $|\bar y|\le|\bar x|$ we get $|\bar x|=\max(|b_0|,|\bar y|)$; take $e\in\{e_a,f\}$ with $|\bar x|=N^{-e}$. Then
\[
 \bar x\bigl(\ell(x)-\rho e\bigr)=b_0\bigl(\ell(a)-\rho e_a\bigr)+\bar y\bigl(\ell(y)-\rho f\bigr)+\rho\bigl(b_0(e_a-e)+\bar y(f-e)\bigr).
\]
The first two terms have absolute value $<|\bar x|$. If $|b_0|=|\bar x|$ then $e_a=e$; otherwise $|b_0(e_a-e)|\le|b_0|<|\bar x|$; likewise for $\bar y$. Hence $|\ell(x)-\rho e|<1$.
\end{proof}

\begin{lemma}[Local root estimate]\label{lem:red-root-local}
Let $\gamma$ be an arc through $a=a(x_0)$ with velocity $u$, $x_0\ne0,1$, and let $|\cdot|$ be an absolute value on $F$, either non-archimedean or of the form $|\tau(\cdot)|$ for an embedding $\tau:F\to\mathbb C$. Suppose $|\lambda_u(f)|\le1$ for all $f\in\mathcal S_r$ with $f(a)\ne0$. Then
\begin{enumerate}
\item $|x_0'(u)|\le\bigl(4r\,4^r\max(1,|r!|^{-1})\bigr)^r\min(|x_0|,|1-x_0|)$;
\item if $|\cdot|$ lies over a prime $q>r$, then $|x_0'(u)|\le\min(|x_0|,|1-x_0|)$;
\item if $|\cdot|$ lies over a prime $q>r$ and moreover $N>1$, $\rho\in k$ with $|\rho|\le1$, every $f\in\mathcal S_r$ with $f(a)\ne0$ satisfies $|f(a)|=N^{-e_f}$, $e_f\in\Z$, $|\lambda_u(f)-\rho e_f|<1$, and $|x_0|=1$, then $|x_0'(u)|<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Extend $|\cdot|$ to an algebraically closed field $L\supset F$ and let $\iota:F\to L$ be the inclusion; let $\sigma_1,\dots,\sigma_r$ be the $k$-embeddings $F\to L$, numbered so that $\sigma_{i_0}=\iota$. Lemma~\ref{lem:red-arc} gives roots $\eta_i$ of $g=P_\gamma$ with $\eta_{i_0}(0)=x_0$, $\eta_{i_0}'(0)=x_0'(u)$, and $1-\eta_{i_0}$ is a root of $g^\ast=(-1)^rP_\gamma(1-X)$ with $\ell(1-\eta_{i_0})=-x_0'(u)/(1-x_0)$.

Both $\eta_{i_0}$ and $1-\eta_{i_0}$ are nonzero since $x_0\ne0,1$. Every $\varsigma\in\Lambda_r(g)\cup\Lambda_r(g^\ast)=\mathcal S(\gamma)$ has the form $f(\gamma)$, $f\in\mathcal S_r$, and
\[
 \varsigma(0)=f(a),\qquad \varsigma_1=\partial_uf(a),\qquad \ell(\varsigma)=\lambda_u(f)\ \ (f(a)\ne0),\qquad \varsigma=0\ \ (f(a)=0).
\]
So Lemma~\ref{lem:red-roots} applies to $(g,\eta_{i_0})$ and to $(g^\ast,1-\eta_{i_0})$ with $n=d=r$. Part (1) of Lemma~\ref{lem:red-roots} gives
\[
 \frac{|x_0'(u)|}{|x_0|}\le A,\qquad \frac{|x_0'(u)|}{|1-x_0|}\le A,\qquad A=\bigl(4r4^r\max(1,|r!|^{-1})\bigr)^r,
\]
which is (1). If $|\cdot|$ lies over $q>r$ then $|r!|=1$ and part (2) gives (2) in the same way. Under the hypotheses of (3), part (3) of Lemma~\ref{lem:red-roots} applied to $(g,\eta_{i_0})$ gives $|x_0|=N^{-e}$ and $|x_0'(u)/x_0-\rho e|<1$; since $|x_0|=1$ and $N>1$, $e=0$, so $|x_0'(u)|<1$.
\end{proof}

Now let $w$ be a finite place of $k$, $\pi_w$ a uniformizer, and $\mathfrak P\mid w$ a prime of $F$; put $e_{\mathfrak P}=\ord_{\mathfrak P}\pi_w$. We say that $u$ is \emph{of divisor type at $w$} if there are $c\in k$ with $\ord_wc\ge-1$ and an integer $E\ge0$ such that
\begin{equation}\label{eq:red-divtype}
 \bigl|\lambda_u(f)-c\,\ord_w\bigl((r!)^Ef(a)\bigr)\bigr|_w\le1\qquad(f\in\mathcal S_r,\ f(a)\ne0).
\end{equation}

\begin{lemma}[Local estimate at a prime]\label{lem:red-prime}
Suppose $u$ is of divisor type at $w$ and $\epsilon u$ is the velocity of an arc for every $\epsilon\in k$. Let $\mathfrak P\mid w$ with residue characteristic $q$. Then
\begin{equation}\label{eq:red-prime}
 |x_0'(u)|_{\mathfrak P}\le e^{\varepsilon_{\mathfrak P}}\min\bigl(|x_0|_{\mathfrak P},|1-x_0|_{\mathfrak P}\bigr),
\end{equation}
where
\[
 \varepsilon_{\mathfrak P}=\begin{cases}
 (e_{\mathfrak P}-1)\log N\mathfrak P, & q>r,\ |x_0|_{\mathfrak P}=|1-x_0|_{\mathfrak P}=1,\\
 e_{\mathfrak P}\log N\mathfrak P, & q>r,\ \text{otherwise},\\
 e_{\mathfrak P}\log N\mathfrak P+r\log(4r4^r)-r\log|r!|_{\mathfrak P}, & q\le r.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Put $u^\ast=\pi_wu$, the velocity of an arc, and $\rho=\pi_wc$. Then $\ord_w\rho\ge0$, $x_0'(u^\ast)=\pi_wx_0'(u)$ and $\lambda_{u^\ast}(f)=\pi_w\lambda_u(f)$. Multiplying \eqref{eq:red-divtype} by $\pi_w$,
\[
 \bigl|\lambda_{u^\ast}(f)-\rho\,\ord_w((r!)^Ef(a))\bigr|_w\le|\pi_w|_w<1 .
\]
Since $|\rho|_w\le1$ and the order is an integer, $|\lambda_{u^\ast}(f)|_w\le1$; the same holds for $|\cdot|_{\mathfrak P}=|\cdot|_w^{e_{\mathfrak P}f_{\mathfrak P}}$ on $k$. Lemma~\ref{lem:red-root-local}(1) for $u^\ast$ and $|\cdot|_{\mathfrak P}$, together with $|\pi_w|_{\mathfrak P}=N\mathfrak P^{-e_{\mathfrak P}}$, gives
\[
 |x_0'(u)|_{\mathfrak P}\le N\mathfrak P^{e_{\mathfrak P}}\bigl(4r4^r\max(1,|r!|_{\mathfrak P}^{-1})\bigr)^r\min(|x_0|_{\mathfrak P},|1-x_0|_{\mathfrak P}),
\]
which is the case $q\le r$. Let $q>r$. Then $|r!|_{\mathfrak P}=1$, part (2) gives $|x_0'(u)|_{\mathfrak P}\le N\mathfrak P^{e_{\mathfrak P}}\min(\cdot)$, which is the second case. In the first case apply part (3) with $N=(Nw)^{e_{\mathfrak P}f_{\mathfrak P}}$ and $e_f=\ord_wf(a)$: indeed $|f(a)|_{\mathfrak P}=N^{-\ord_wf(a)}$, and $\ord_w((r!)^Ef(a))=\ord_wf(a)$ because $q\nmid r!$.

Hence $|\pi_wx_0'(u)|_{\mathfrak P}<1$. The values of $|\cdot|_{\mathfrak P}$ on $F^\times$ lie in $N\mathfrak P^{\Z}$, so $|\pi_wx_0'(u)|_{\mathfrak P}\le N\mathfrak P^{-1}$, that is,
\[
 |x_0'(u)|_{\mathfrak P}\le N\mathfrak P^{e_{\mathfrak P}-1}=e^{\varepsilon_{\mathfrak P}}\min(|x_0|_{\mathfrak P},|1-x_0|_{\mathfrak P}).
\]
\end{proof}

\begin{lemma}[The discriminant term]\label{lem:red-different}
Let $s$ be a finite set of primes of $F$ and, for $\mathfrak P\in s$, let $e_{\mathfrak P}\ge1$ be the ramification index of $\mathfrak P$ over the prime of $k$ below it. Then
\[
 \sum_{\mathfrak P\in s}(e_{\mathfrak P}-1)\log N\mathfrak P\le\log|D_F|=d_F\,\delta_F .
\]
\end{lemma}
\begin{proof}
Let $p$ be the rational prime below $\mathfrak P$. Ramification indices are multiplicative in towers, so $e_{\mathfrak P}\le e(\mathfrak P/p)$. By Dedekind's theorem on the different, $\mathfrak P^{e(\mathfrak P/p)-1}$ divides the different $\mathfrak D_{F}$ of $F/\Q$. Distinct primes are coprime, hence $\prod_{\mathfrak P\in s}\mathfrak P^{e_{\mathfrak P}-1}\mid\mathfrak D_F$, and taking norms,
\[
 \prod_{\mathfrak P\in s}N\mathfrak P^{e_{\mathfrak P}-1}\le N\mathfrak D_F=|D_F|.\qedhere
\]
\end{proof}

\begin{lemma}[Total error]\label{lem:red-errsum}
With $\varepsilon_{\mathfrak P}$ as in Lemma~\ref{lem:red-prime}, $\varepsilon_{\mathfrak P}=0$ for all but finitely many $\mathfrak P$, and
\[
 \sum_{\mathfrak P}\varepsilon_{\mathfrak P}\le d_F\bigl(N(x_0)+\delta_F+10(r+1)^3\bigr).
\]
\end{lemma}
\begin{proof}
If $q>r$, $\mathfrak P$ is unramified over $k$ and $x_0,1-x_0$ are $\mathfrak P$-units, then $\varepsilon_{\mathfrak P}=0$; this excludes finitely many $\mathfrak P$. For $q>r$,
\[
 \varepsilon_{\mathfrak P}=(e_{\mathfrak P}-1)\log N\mathfrak P+[\mathfrak P\in\Sigma]\log N\mathfrak P,
\]
where $\Sigma$ is the set of primes with $\ord_{\mathfrak P}x_0\ne0$ or $\ord_{\mathfrak P}(x_0-1)\ne0$. By Lemma~\ref{lem:red-different} and \eqref{eq:radical}, the sum over these primes is at most $d_F\delta_F+d_FN(x_0)$.

Let $q\le r$. Since $e_{\mathfrak P}\le e(\mathfrak P/q)$ and $\sum_{\mathfrak P\mid q}e(\mathfrak P/q)f(\mathfrak P/q)=d_F$,
\[
 \sum_{\mathfrak P\mid q}e_{\mathfrak P}\log N\mathfrak P\le d_F\log q,\qquad
 \sum_{\mathfrak P\mid q}-\log|r!|_{\mathfrak P}=d_F\ord_q(r!)\log q,\qquad \#\{\mathfrak P\mid q\}\le d_F .
\]
Summing over $q\le r$ and using $\sum_{q\le r}\ord_q(r!)\log q=\log r!\le r\log r$, $\log r\le r$, $\log(4r4^r)\le r+1+2r$,
\[
 \sum_{q\le r}\sum_{\mathfrak P\mid q}\varepsilon_{\mathfrak P}\le d_F\bigl(r\log r+r^2\log r+r^2(3r+1)\bigr)\le d_F\cdot10(r+1)^3 .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:red-minsum}
For $y\in F\setminus\{0,1\}$,
\[
 \sum_{v\mid\infty}m_v\log\min(|y|_v,|1-y|_v)+\sum_{\mathfrak P}\log\min(|y|_{\mathfrak P},|1-y|_{\mathfrak P})\le d_F\bigl(2-h(y)\bigr).
\]
\end{lemma}
\begin{proof}
Use $\log\min(\alpha,\beta)=\log\alpha+\log\beta-\log\max(\alpha,\beta)$ and the product formula for $y$ and $1-y$. At a finite place $\max(|y|,|1-y|)\ge\max(1,|y|)$, since $1=y+(1-y)$; at an infinite place $\max(|y|,|1-y|)\ge\frac12\max(1,|y|)$. Hence the left side is at most $-\sum_vm_v\log^+|y|_v+d_F\log2=d_F(\log2-h(y))$.
\end{proof}

\subsection{The approximation datum}\label{ssec:red-datum}
We combine the local estimates. The tangent vectors in Theorem~\ref{th:B} are measured through the coordinates $\xi_f(a)$, $f\in\mathcal S_r$; we therefore formulate the outcome as a lower bound for a sum of local quantities that is tested against arbitrary changes of basis.

\begin{definition}\label{def:datum}
Let $x\in(k^\times)^\iota$ and $V\in k^{t\times\iota}$. A \emph{datum of size $G$} for $(x,V)$ is a finite set $S$ of finite places of $k$ and functions $o$ on finite places, $o'$ on infinite places of $k$, with $o_w=0$ for $w\notin S$,
\[
 d_kG\le\sum_{w\in S}o_w+\sum_{v\mid\infty}m_vo'_v,
\]
such that for every $C\in GL_t(k)$:
\begin{enumerate}
\item if $w$ is finite and each vector $\nu=(CV)_b$, $b\le t$, satisfies $\exists c_w$, $\ord_wc_w\ge-1$, $\nu_l/x_l-c_w\ord_w(x_l)\in\OO_w$ for all $l$, then $o_w\le-\log|\det C|_w$;
\item if $v\mid\infty$ and $|(CV)_{bl}/x_l|_v\le1$ for all $b,l$, then $o'_v\le-\log|\det C|_v$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:red-datum-small}
Let $(x,V)$ with $t=1$ have a datum of size $G$, and suppose the vector $V\in k^{1\times\iota}$ has logarithmic size at most $X\ge0$ at $x$ (Definition~\ref{def:logsize} over $k$). Then $G\le X+1$.
\end{lemma}
\begin{proof}
With $C=(1)$, condition (1) gives $o_w\le0$ for all finite $w$. Let $N=\lceil e^X\rceil$ and $C=(1/N)$. At $v\mid\infty$, $|V_l/(Nx_l)|_v\le e^X/N\le1$, so $o'_v\le\log N$. Hence
\[
 d_kG\le\sum_{v\mid\infty}m_v\log N=d_k\log N,\qquad \log N\le\log(e^X+1)\le X+1 .\qedhere
\]
\end{proof}

\begin{lemma}[Descent of a datum]\label{lem:red-descend}
Let $L\supset k$ be a number field, $x\in(k^\times)^\iota$, $V\in k^{t\times\iota}$, $\mathcal M\in L^\times$, and $\beta$ (finitely supported), $\beta'$ functions on the finite and infinite places of $L$ such that for every $C\in GL_t(k)$: $\beta_W\le-\log|\det C\cdot\mathcal M|_W$ for every finite $W$ above a place $w$ at which the hypothesis of Definition~\ref{def:datum}(1) holds, and $\beta'_W\le-\log|\det C\cdot\mathcal M|_W$ for every infinite $W$ above a place $v$ at which the hypothesis of (2) holds.

If $d_LG\le\sum_W\beta_W+\sum_{W\mid\infty}m_W\beta'_W$, then $(x,V)$ has a datum of size $G$.
\end{lemma}
\begin{proof}
For $z\in k^\times$ and a place $w$ of $k$, $\sum_{W\mid w}m_W\log|z|_W=[L:k]\,m_w\log|z|_w$ (with $m=1$ at finite places). Put
\[
 o_w=\frac1{[L:k]}\sum_{W\mid w}\bigl(\beta_W+\log|\mathcal M|_W\bigr),\qquad
 o'_v=\frac1{[L:k]m_v}\sum_{W\mid v}m_W\bigl(\beta'_W+\log|\mathcal M|_W\bigr).
\]
If the hypothesis of (1) holds at $w$, summing $\beta_W+\log|\mathcal M|_W\le-\log|\det C|_W$ over $W\mid w$ gives $o_w\le-\log|\det C|_w$. If the hypothesis of (2) holds at $v\mid\infty$, then, as $|z|_W=|z|_v$ for $z\in k$ and $W\mid v$, and $\sum_{W\mid v}m_W=[L:k]m_v$,
\[
 \sum_{W\mid v}m_W\bigl(\beta'_W+\log|\mathcal M|_W\bigr)\le-\sum_{W\mid v}m_W\log|\det C|_W=-[L:k]\,m_v\log|\det C|_v,
\]
so $o'_v\le-\log|\det C|_v$. Let $S$ be the set of $w$ below the support of $\beta$ or of $\log|\mathcal M|_W$. By the product formula for $\mathcal M$,
\[
 \sum_wo_w+\sum_vm_vo'_v=\frac1{[L:k]}\Bigl(\sum_W\beta_W+\sum_{W\mid\infty}m_W\beta'_W\Bigr)\ge\frac{d_L}{[L:k]}G=d_kG.\qedhere
\]
\end{proof}

\begin{proposition}[The $abc$ datum]\label{prop:red-datum}
Let $x_0\in F\setminus\{0,1\}$, $a=a(x_0)$, $t\ge1$, and $v_1,\dots,v_t\in k^r$ linearly independent such that every $\sum_bc_bv_b$ is the velocity of an arc through $a$. Let $\iota$ index the $f\in\mathcal S_r$ with $f(a)\ne0$, and put
\[
 x_f=\xi_f(a),\qquad V_{bf}=\partial_{v_b}\xi_f(a).
\]
Then $(x,V)$ has a datum of size $t\,\Phi(x_0)-S_r$.
\end{proposition}
\begin{proof}
Note $V_{bf}/x_f=\lambda_{v_b}(f)$ and $\ord_w(x_f)=\ord_w((r!)^Ef(a))$ with $E=((r+1)!)^2$, so the hypothesis of Definition~\ref{def:datum}(1) for $C$ at $w$ says exactly that each $(Cv)_b$ is of divisor type at $w$ in the sense of \eqref{eq:red-divtype}.

Let $L,\psi_1,\dots,\psi_t$ be as in Lemma~\ref{lem:red-wronski} and $\mathcal M=\mathcal D(v)\ne0$. For a finite place $W$ of $L$ and $a\le t$ let $\mathfrak P_a(W)$ be the prime of $F$ with $|\psi_az|_W=|z|_{\mathfrak P_a(W)}^{m_{a,W}}$, $m_{a,W}\ge1$. Define
\begin{align*}
 \beta_W&=-\sum_{a\le t}m_{a,W}\Bigl(\varepsilon_{\mathfrak P_a(W)}+\log\min\bigl(|x_0|_{\mathfrak P_a(W)},|1-x_0|_{\mathfrak P_a(W)}\bigr)\Bigr),\\
 \beta'_W&=-\log\bigl(t!\,(4r4^r)^{rt}\bigr)-\sum_{a\le t}\log\min\bigl(|\psi_ax_0|_W,|1-\psi_ax_0|_W\bigr)\qquad(W\mid\infty).
\end{align*}
\emph{Local inequalities.} Let $C\in GL_t(k)$ and $W\mid w$ finite with $(Cv)_b$ of divisor type at $w$ for all $b$. By Lemma~\ref{lem:red-prime} applied to $u=(Cv)_b$, the entry $\psi_a(x_0'((Cv)_b))$ of the matrix defining $\mathcal D(Cv)$ has
\[
 |\psi_a(x_0'((Cv)_b))|_W\le\Bigl(e^{\varepsilon_{\mathfrak P_a(W)}}\min(|x_0|_{\mathfrak P_a(W)},|1-x_0|_{\mathfrak P_a(W)})\Bigr)^{m_{a,W}} ,
\]
a bound depending only on the covector $a$. The ultrametric inequality gives $|\mathcal D(Cv)|_W\le\prod_a(\cdots)$, i.e. $\beta_W\le-\log|\det C\cdot\mathcal M|_W$. Let $W\mid v$ be infinite with $|(CV)_{bf}/x_f|_v\le1$, i.e. $|\lambda_{(Cv)_b}(f)|\le1$ for the absolute value $|\psi_a(\cdot)|_W$ on $F$. Lemma~\ref{lem:red-root-local}(1), with $|r!|\ge1$, gives
\[
 |\psi_a(x_0'((Cv)_b))|_W\le(4r4^r)^r\min(|\psi_ax_0|_W,|1-\psi_ax_0|_W),
\]
and expanding the determinant into $t!$ products gives $\beta'_W\le-\log|\det C\cdot\mathcal M|_W$.

\emph{Global sum.} For each $a$, the embedding $\psi_a$ identifies places of $L$ over a place $\mathfrak P$ (resp. $v\mid\infty$) of $F$, and $\sum_{W\mid\mathfrak P}m_{a,W}=[L:F]$, $\sum_{W\mid v}m_W=[L:F]m_v$. Hence, by Lemmas~\ref{lem:red-errsum} and~\ref{lem:red-minsum},
\begin{align*}
 \sum_W\beta_W+\sum_{W\mid\infty}m_W\beta'_W
 &=-d_L\log\bigl(t!(4r4^r)^{rt}\bigr)-t[L:F]\Bigl(\sum_{\mathfrak P}\varepsilon_{\mathfrak P}+\sum_{\text{all }v}m_v\log\min(|x_0|_v,|1-x_0|_v)\Bigr)\\
 &\ge-d_L\log\bigl(t!(4r4^r)^{rt}\bigr)-td_L\bigl(N(x_0)+\delta_F+10(r+1)^3+2-h(x_0)\bigr).
\end{align*}
Since $t\le r$ and
\[
 t\bigl(2+10(r+1)^3+r\log(4r4^r)\bigr)+\log t!\le S_r=((r+3)!)^6,
\]
the right side is at least $d_L(t\Phi(x_0)-S_r)$. Lemma~\ref{lem:red-descend} concludes.
\end{proof}

\subsection{Elimination and heights}\label{ssec:red-elim}
We prove the height bounds for values and roots of integral polynomials, prove an effective elimination lemma, deduce from it the bound at zero-dimensional points and the alternative between relations and arcs, construct the admissible configuration, and compare the heights of $x_0$ and $a(x_0)$. Write $\mathcal G=\mathcal G_{r,3}$ (Section~\ref{sec:notation}).

We say that $t\in k^m$ \emph{satisfies a relation of degree $D$ and height $\eta$} if $Q_0(t)=0$ for some nonzero $Q_0\in k[X_1,\dots,X_m]$ with $\deg Q_0\le D$ and $h(\text{coefficient})\le\eta$ for all coefficients.

\begin{lemma}[Heights of values and roots]\label{lem:polyheight}
Let $w=(w_l)_{l\in\tau}$ be a finite family of algebraic numbers, $W=1+\sum_lh(w_l)$, $g\ge1$, and $P,Q\in\Z[(X_l)_{l\in\tau}]$ of size at most $g$.
\begin{enumerate}
\item $h(P(w))\le g\log2+g\sum_lh(w_l)\le gW$.
\item If $Q(w)\ne0$, then $h\bigl(P(w)/Q(w)\bigr)\le2gW$.
\item Let $R=\sum_{j\le g}R_jY^j$ with $R_j\in\Z[(X_l)_{l\in\tau}]$ of size at most $g$ and $R_j(w)\ne0$ for some $j$. If $x$ is algebraic and $\sum_jR_j(w)x^j=0$, then $h(x)\le(g+1)W$.
\end{enumerate}
In particular each of these heights is at most $G_0(g)W\le\mathcal G_{a,i}(g)W$ for all $a,i$.
\end{lemma}
\begin{proof}
Work in a number field $E$ containing $w$ and $x$, with $D_E=[E:\Q]$, local degrees $n_v$, and $\epsilon_v=1$ for archimedean $v$, $\epsilon_v=0$ otherwise. Each monomial of $P$ has degree at most $g$ in each variable, so
\begin{equation}\label{eq:red-pointwise}
 |P(w)|_v\le\|P\|_1^{\epsilon_v}\prod_l\max(1,|w_l|_v)^g\le2^{g\epsilon_v}\prod_l\max(1,|w_l|_v)^g .
\end{equation}
Taking $\sum_v\frac{n_v}{D_E}\log\max(1,\cdot)$ and $\sum_{v\mid\infty}n_v=D_E$ gives (1). (2) follows from $h(\alpha/\beta)\le h(\alpha)+h(\beta)$. For (3) let $m$ be maximal with $\beta_m=R_m(w)\ne0$, $\beta_j=R_j(w)$, $B_v=\max_{j\le m}|\beta_j|_v\ge|\beta_m|_v$. If $|x|_v>1$, then $|\beta_m||x|^m\le\sum_{j<m}|\beta_j||x|^j$ gives $|x|_v<1+B_v/|\beta_m|_v$ ($v$ archimedean) and $|x|_v\le B_v/|\beta_m|_v$ ($v$ finite). Hence in all cases
\[
 \log\max(1,|x|_v)\le\epsilon_v\log2+\log B_v-\log|\beta_m|_v .
\]
By the product formula $\sum_vn_v\log|\beta_m|_v=0$, and by \eqref{eq:red-pointwise} $\log B_v\le g\epsilon_v\log2+g\sum_l\log\max(1,|w_l|_v)$. Summing,
\[
 h(x)\le(g+1)\log2+g\sum_lh(w_l)\le(g+1)W.
\]
Finally
\[
 2g\le(g+2)^{100}\le G_0(g),\qquad G_0(g)\le G_a(g)\le\mathcal G_{a,i}(g).
\]
\end{proof}

\begin{lemma}[Kernel vectors]\label{lem:red-kernel}
Let $\kappa$ be a field, $p\in\kappa^\pi$, and $A=(A_{\mu l})$ a matrix with first index ranging over a set $\mathcal M$, at most $g'$ columns, and entries $A_{\mu l}\in\Z[(X_j)_{j\in\pi}]$ of size at most $g'$. If $A(p)$ has a nonzero kernel vector in $\kappa$, then there are $Q_l\in\Z[X_\pi]$ of size at most $2g'^2$ with $Q(p)\ne0$ and $A(p)Q(p)=0$.
\end{lemma}
\begin{proof}
Let $\varrho$ be the rank of $M=A(p)$; then $\varrho$ is less than the number of columns. Choose covectors $f_1,\dots,f_\varrho$ and columns $e_1,\dots,e_\varrho$ with $\det M_{f,e}\ne0$ and a column $l_0\notin e$. Let $P=(A_{f_ie_j})_{i,j}$, let $P_k$ be $P$ with its $k$-th column replaced by $(A_{f_il_0})_i$, and put
\[
 Q_{e_k}=\det P_k,\qquad Q_{l_0}=-\det P,\qquad Q_l=0\ \ (l\notin e\cup\{l_0\}).
\]
For a covector $\mu$, Laplace expansion along the last covector gives
\[
 \sum_lM_{\mu l}Q_l(p)=-\det\begin{pmatrix}M_{f,e}&M_{f,l_0}\\ M_{\mu,e}&M_{\mu l_0}\end{pmatrix}=0,
\]
since this minor of order $\varrho+1$ of $M$ vanishes (or has two equal covectors). Also $Q_{l_0}(p)=-\det M_{f,e}\ne0$. A determinant of order $\varrho\le g'$ with entries of size at most $g'$ has degree at most $\varrho g'$ and $\ell^1$-norm at most $\varrho!\,2^{\varrho g'}\le2^{\varrho^2+\varrho g'}$, so its size is at most $2g'^2$.
\end{proof}

\begin{lemma}[Elimination]\label{lem:red-elim}
Let $m\le2r$, $T\subset[m]$, $\rho_1,\dots,\rho_m,\theta\in\Z[\gamma,X_1,\dots,X_m]$ of size at most $g$, $c\in k^\gamma$, $K\supset k$ a field, and $x\in K^m$ with
\[
 \rho_i(c,x)=0\ (i\notin T),\qquad\Bigl(v\in K^m,\ v|_T=0,\ \sum_l\frac{\partial\rho_i}{\partial X_l}(c,x)v_l=0\ (i\notin T)\Bigr)\Rightarrow v=0 .
\]
Then there is $P\in\Z[\gamma,Y,(X_l)_{l\in T}]$ of size at most $G_r^{[4]}(g)\le\mathcal G_{r,2}(g)$ such that $P(c;Y,X_T)\ne0$ and $P\bigl(c;\theta(c,x),x_T\bigr)=0$.
\end{lemma}
\begin{proof}
\emph{Step 1 (a polynomial relation).} Let $J=([m]\setminus T)\sqcup\{\ast\}\sqcup T$, $|J|=m+1$, and
\[
 q_i=\rho_i\ (i\notin T),\qquad q_\ast=\theta,\qquad q_t=X_t\ (t\in T),
\]
all of size at most $g+1$. Put
\[
 D=\bigl((m+1)(g+1)+1\bigr)^m,\qquad n=(m+1)D(g+1),\qquad g_K=(D+1)^{m+1}+n .
\]
For $\beta\in\{0,\dots,D\}^J$ the product $q^\beta=\prod_jq_j^{\beta_j}$ has size at most $n$; in particular each exponent of $X$ in it is at most $n$. Let $A_{\mu\beta}\in\Z[\gamma]$ be the coefficient of $X^\mu$ in $q^\beta$, $\mu\in\{0,\dots,n\}^m$. From $n+1\le((m+1)(g+1)+1)(D+1)$,
\[
 (n+1)^m\le D\,(D+1)^m<(D+1)^{m+1},
\]
so the linear system $\sum_\beta A_{\mu\beta}(c)a_\beta=0$ over $k$ has more unknowns than equations. Lemma~\ref{lem:red-kernel} with $g'=g_K$ gives $y_\beta\in\Z[\gamma]$ of size at most $2g_K^2$, not all vanishing at $c$, with $\sum_\beta y_\beta(c)\,q^\beta(c,X)=0$ in $k[X]$. Let
\[
 V=\sum_\beta y_\beta\prod_{j\in J}Z_j^{\beta_j}\in\Z[\gamma,Z_J],\qquad W=V(c;\cdot)\ne0,\qquad W\bigl(q(c,X)\bigr)=0 .
\]
\emph{Step 2 (lowest order term).} Write $W=\sum_{\beta'}W_{\beta'}(Y,Z_T)\,Z_{T^c}^{\beta'}$ with $T^c=[m]\setminus T$, $Y=Z_\ast$, $W_{\beta'}\in k[Y,Z_T]$, and let $d_0$ be the least $|\beta'|$ with $W_{\beta'}\ne0$. Let $\mathfrak m\subset K[X]$ be the ideal of $x$; then $\mathfrak m^d/\mathfrak m^{d+1}$ is the space of forms of degree $d$ in $X-x$.

Put $u_i=\rho_i(c,X)\in\mathfrak m$ and $\ell_i=\sum_l\partial_l\rho_i(c,x)(X_l-x_l)$, so $u_i\equiv\ell_i\pmod{\mathfrak m^2}$, and $w_{\beta'}=W_{\beta'}(\theta(c,x),x_T)\in K$, so $W_{\beta'}(\theta(c,X),X_T)\equiv w_{\beta'}\pmod{\mathfrak m}$. Reducing $0=\sum_{\beta'}W_{\beta'}(\theta(c,X),X_T)\,u^{\beta'}$ modulo $\mathfrak m^{d_0+1}$ gives
\[
 \sum_{|\beta'|=d_0}w_{\beta'}\,\ell^{\beta'}=0\quad\text{in }\mathfrak m^{d_0}/\mathfrak m^{d_0+1}.
\]
By the hypothesis on $x$, the linear forms $\ell_i$ $(i\in T^c)$ and $X_t-x_t$ $(t\in T)$ are linearly independent; hence the monomials $\ell^{\beta'}$ of degree $d_0$ are linearly independent, and $w_{\beta'}=0$ for $|\beta'|=d_0$. Choose $\beta_0$ with $|\beta_0|=d_0$ and $W_{\beta_0}\ne0$, and let $P\in\Z[\gamma,Y,Z_T]$ be the coefficient of $Z_{T^c}^{\beta_0}$ in $V$. Then $P(c;Y,X_T)=W_{\beta_0}\ne0$ and $P(c;\theta(c,x),x_T)=w_{\beta_0}=0$.

\emph{Step 3 (size).} $V$ has degree at most $2g_K^2+(m+1)D$ and $\ell^1$-norm at most $(D+1)^{m+1}2^{2g_K^2}$, so $P$ has size at most $2g_K^2+g_K$. We bound this using $x\le r+b+2,\ e\le(r+10)^2\Rightarrow x^e\le G_r(b)$, $G_r$ increasing, and $2b+2\le G_r(b)$. From $m+1\le2r+1$, $(m+1)(g+1)+1\le(r+g+2)^2$ and $D\le(r+g+2)^{4r}\le G_r(g)$. With $\Lambda=r+G_r(g)+2\ge\max(D+1,m+1,g+1)$,
\[
 g_K\le\Lambda^{2r+1}+\Lambda^3\le\Lambda^{2r+4}\le G_r^{[2]}(g),\qquad 2g_K^2\le G_r(g_K)\ (\text{take }e=4)\le G_r^{[3]}(g),
\]
so the size of $P$ is at most $2G_r^{[3]}(g)\le G_r^{[4]}(g)\le G_r^{[81]}(g)=\mathcal G_{r,2}(g)$.
\end{proof}

\begin{lemma}[Arcs at smooth points]\label{lem:red-formalarc}
Let $K$ be a field, $T\subset[m]$, $\rho_1,\dots,\rho_m\in K[X_1,\dots,X_m]$, and $a\in K^m$ with $\rho_i(a)=0$ $(i\notin T)$ and the injectivity condition of Lemma~\ref{lem:red-elim} at $a$. Let $u\in K^m$ with $\sum_lu_l\,\partial_l\rho_i(a)=0$ $(i\notin T)$. Then there is $\gamma\in K[[\epsilon]]^m$ with $\gamma(0)=a$, $\gamma'(0)=u$ and $\rho_i(\gamma)=0$ for $i\notin T$.
\end{lemma}
\begin{proof}
Let $T^c=[m]\setminus T$. The square matrix $J=(\partial_l\rho_i(a))_{i,l\in T^c}$ is injective, hence invertible. Put $\gamma_l=a_l+\epsilon u_l$ for $l\in T$ and solve $\Phi(z)=(\rho_i(\gamma_T,z))_{i\in T^c}=0$ for $z\in K[[\epsilon]]^{T^c}$. Let $z_0=a_{T^c}+\epsilon u_{T^c}$; by Taylor expansion and the hypothesis on $u$, $\Phi(z_0)\equiv0\pmod{\epsilon^2}$.

For $z\equiv a_{T^c}\pmod\epsilon$ the matrix $D\Phi(z)\equiv J\pmod\epsilon$ is invertible over $K[[\epsilon]]$. Newton's iteration $z_{n+1}=z_n-D\Phi(z_n)^{-1}\Phi(z_n)$ satisfies
\[
 \Phi(z_n)\equiv0\pmod{\epsilon^{2^{n+1}}},\qquad z_{n+1}\equiv z_n\pmod{\epsilon^{2^{n+1}}},
\]
since $\Phi(z_n+\delta)=\Phi(z_n)+D\Phi(z_n)\delta+O(\delta^2)$. The limit $z$ satisfies $\Phi(z)=0$ and $z\equiv z_0\pmod{\epsilon^2}$; put $\gamma_{T^c}=z$.
\end{proof}

\begin{lemma}[Zero-dimensional points]\label{lem:red-zero}
Let $\mathcal P$ be a presentation in $r$ variables of size at most $g$ and dimension $t=0$, $c\in k^\gamma$, and $a\in Y_{\mathcal P,c}$. Then
\[
 \sum_{l<r}h(a_l)+r<\mathcal G(g)\,H(c).
\]
\end{lemma}
\begin{proof}
Let $g_1=\mathcal G_{r,2}(g+1)$. For $l<r$ apply Lemma~\ref{lem:red-elim} with $m=r$, $T=\emptyset$, $\rho=R$, $\theta=X_l$ (all of size at most $g+1$), $K=k$, $x=a$. It gives $P\in\Z[\gamma][Y]$ of size at most $g_1$ with $P(c;Y)\ne0$ and $P(c;a_l)=0$. Lemma~\ref{lem:polyheight}(3) with $w=c$ gives $h(a_l)\le(g_1+1)H(c)$, so with $H(c)\ge1$
\[
 \sum_{l<r}h(a_l)+r\le r(g_1+2)H(c).
\]
Since $G_r$ is increasing, $b<G_r(b)$ and $r(b+2)<(r+b+2)^2\le G_r(b)$,
\[
 \begin{gathered}
 g_1\le\mathcal G_{r,2}(G_r(g))=G_r^{[82]}(g),\\
 r(g_1+2)<G_r^{[83]}(g)\le G_r^{[729]}(g)=\mathcal G(g).
 \end{gathered}
\]
\end{proof}

\begin{lemma}[Relation or arcs]\label{lem:red-dich}
Let $\mathcal P$ be a presentation in $r$ variables of size at most $g$, $c\in k^\gamma$, $a\in Y_{\mathcal P,c}$ of dimension $t\ge1$ with tangent basis $v_1,\dots,v_t$, and let $\xi_1,\dots,\xi_N\in\Z[X_0,\dots,X_{r-1}]$ have size at most $g$.

Then either $(a_{e(1)},\dots,a_{e(t)})$ satisfies a relation of degree $\mathcal G(g)$ and height $\mathcal G(g)H(c)$, or for every $c'\in k^t$ there is $\gamma\in k[[\epsilon]]^r$ with $\gamma(0)=a$, $\gamma'(0)=\sum_bc'_bv_b$, $R_i(c,\gamma)=0$ for $i\notin e[t]$, and $\xi_i(\gamma)=0$ whenever $\xi_i(a)=0$.
\end{lemma}
\begin{proof}
Suppose the first alternative fails, and let $c'\in k^t$, $u=\sum_bc'_bv_b$, $T=e[t]$. By Lemma~\ref{lem:red-tangent}, $u$ annihilates the linearized equations $i\notin T$, so Lemma~\ref{lem:red-formalarc} with $\rho_i=R_i(c,\cdot)$ gives $\gamma$ with $\gamma(0)=a$, $\gamma'(0)=u$, $R_i(c,\gamma)=0$ $(i\notin T)$. Suppose $\xi_i(a)=0$ and $\xi_i(\gamma)\ne0$.

Let $K=k((\epsilon))$ and $x=\gamma\in K^r$. The determinant of $(\partial_lR_i(c,\gamma))_{i,l\notin T}$ reduces modulo $\epsilon$ to that at $a$, which is nonzero by smoothness; so $x$ satisfies the hypotheses of Lemma~\ref{lem:red-elim} with $m=r$, $\rho=R$, $\theta=\xi_i$. We obtain $P$ of size at most $\mathcal G_{r,2}(g)$ with
\[
 \sum_jP_j(\gamma_T)\,\xi_i(\gamma)^j=0,\qquad P(c;Y,X_T)=\sum_jY^jP_j(X_T),\qquad P_j\in k[X_T].
\]
Let $j_0$ be minimal with $P_{j_0}\ne0$. Since $\xi_i(\gamma)\ne0$ and $\xi_i(\gamma)(0)=\xi_i(a)=0$,
\[
 P_{j_0}(\gamma_T)=-\xi_i(\gamma)\sum_{j>j_0}P_j(\gamma_T)\,\xi_i(\gamma)^{j-j_0-1}\in\epsilon\,k[[\epsilon]],
\]
so $P_{j_0}(a_T)=0$. Now $\deg P_{j_0}\le\mathcal G_{r,2}(g)\le\mathcal G(g)$, and each coefficient of $P_{j_0}$ is the value at $c$ of an integral polynomial of size at most $\mathcal G_{r,2}(g)$, of height at most $\mathcal G_{r,2}(g)H(c)\le\mathcal G(g)H(c)$ by Lemma~\ref{lem:polyheight}(1). This contradicts the failure of the first alternative.
\end{proof}

\begin{lemma}[The admissible configuration]\label{lem:red-config}
Let $\mathcal P$ have size at most $g$, $a\in Y_{\mathcal P,c}$ of dimension $t\ge1$ with tangent basis $v$, $a_{e(j)}\ne0$ for all $j$, and $\xi_1,\dots,\xi_N$ of size at most $e$, $1\le e\le g$. Then there are $r'\ge1$, a system $\mathcal L$ (Definition~\ref{def:system}) in $t+r'$ variables with $s=t$, of size at most $2g+1$, parameters $c'$ with $H(c')=H(c)$, an admissible pair $(x,V)$ over $k$ (Definition~\ref{def:admissible}), and an injection $\phi$ from $\{i:\xi_i(a)\ne0\}$ to $[t+r']$ such that
\[
 t+r'\le r+N+1,\qquad x_j=a_{e(j)}\ (j\le t),\qquad x_{\phi(i)}=\xi_i(a),\qquad V_{b,\phi(i)}=\partial_{v_b}\xi_i(a),
\]
and every $x_l$ equals $P_l(a)$ for some $P_l\in\Z[X_0,\dots,X_{r-1}]$ of size at most $e$.
\end{lemma}
\begin{proof}
Index the variables $a$ of $\mathcal P$ by $[r]$, put $T=e[t]$, $I=\{i:\xi_i(a)\ne0\}$, and let the new variables be $X_1,\dots,X_t$ and $Y_\delta$, $\delta\in\Delta=([r]\setminus T)\sqcup\{\ast\}\sqcup I$; so
\[
 r'=|\Delta|=r-t+1+|I|\ge1,\qquad t+r'\le r+N+1.
\]
Let $s_l=1$ if $a_l=0$ and $s_l=0$ otherwise, and let $\sigma$ be the substitution
\[
 X_{e(j)}\mapsto X_j,\qquad X_l\mapsto Y_l-s_l\quad(l\notin T).
\]
Let $\mathcal L$ have parameters $\gamma$, $c'=c$, $s=t$, and
\[
 \rho_l=R_l^\sigma\ (l\notin T),\qquad \rho_\ast=Y_\ast-1,\qquad \rho_i=Y_i-\xi_i^\sigma\ (i\in I).
\]
A monomial of degree at most $g$ becomes under $\sigma$ a polynomial of degree at most $g$ and $\ell^1$-norm at most $2^g$; hence all $\rho_\delta$ have degree at most $g$ and $\ell^1$-norm at most $1+2^{2g}\le2^{2g+1}$, and $\mathcal L$ has size at most $2g+1$. Put
\[
 x_j=a_{e(j)},\qquad x_l=a_l+s_l,\qquad x_\ast=1,\qquad x_i=\xi_i(a),
\]
\[
 V_{bj}=\delta_{bj},\qquad V_{bl}=(v_b)_l,\qquad V_{b\ast}=0,\qquad V_{bi}=\partial_{v_b}\xi_i(a),
\]
and $\phi(i)=i\in\Delta$, where $\Delta$ is identified with $\{t+1,\dots,t+r'\}$. All $x_\delta$ are nonzero, and $x_\delta=P_\delta(a)$ with $P_\delta\in\{X_{e(j)},X_l+s_l,1,\xi_i\}$ of size at most $e$. Evaluating $\sigma$ at $x$ returns $a$. We check Definition~\ref{def:admissible}.
(1) $\rho_l(c,x)=R_l(c,a)=0$, $\rho_\ast(x)=0$, $\rho_i(x)=0$. The Jacobian of $\rho$ with respect to $Y$ is block triangular for the order $[r]\setminus T$, $\ast$, $I$, with diagonal blocks $(\partial_{l'}R_l(c,a))_{l,l'\notin T}$, $1$, $1_I$; so
\[
 J_\rho(c,x)=\det\bigl(\partial_{l'}R_l(c,a)\bigr)_{l,l'\notin T}\ne0
\]
by smoothness (Lemma~\ref{lem:red-tangent}). (2) By the chain rule, $\sum_\mu\partial_\mu\rho_l(c,x)V_{b\mu}=\sum_{l'}\partial_{l'}R_l(c,a)(v_b)_{l'}=0$ by Lemma~\ref{lem:red-tangent}, using $(v_b)_{e(j)}=\delta_{bj}$; $\rho_\ast$ gives $0$; and
\[
 \sum_\mu\partial_\mu\rho_i(c,x)V_{b\mu}=V_{bi}-\sum_l\partial_l\xi_i(a)(v_b)_l=0.
\]
\end{proof}

\begin{lemma}[Heights of coefficients]\label{lem:red-heights}
Let $a=a(x_0)$. Then
\begin{enumerate}
\item $h(x_0)\le\sum_lh(a_l)+r$;
\item if $P\in\Z[X_0,\dots,X_{r-1}]$ has size at most $e$, then $h(P(a))\le e\,r^2(h(x_0)+1)+e$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) From $x_0^r=-\sum_la_lx_0^l$: at a finite place $|x_0|\le\max(1,\max_l|a_l|)\le\prod_l\max(1,|a_l|)$; at an infinite place $|x_0|\le\max(1,\sum_l|a_l|)\le r\prod_l\max(1,|a_l|)$. Sum $m_v\log^+$ over the places of $F$ and divide by $d_F$: $h(x_0)\le\log r+\sum_lh(a_l)$, and $\log r\le r$.
(2) Over a splitting field, $a_l=\pm e_{r-l}(\sigma_1x_0,\dots,\sigma_rx_0)$ and $h(\sigma_ix_0)=h(x_0)$, so $h(a_l)\le r\,h(x_0)+r\log2$. Each monomial of $P$ has degree at most $e$ in each variable, so $|P(a)|_v\le\|P\|_1^{[v\mid\infty]}\prod_l\max(1,|a_l|_v)^e$ and
\[
 h(P(a))\le e\log2+e\sum_lh(a_l)\le e\log2+e r\bigl(rh(x_0)+r\log2\bigr)\le er^2(h(x_0)+1)+e .\qedhere
\]
\end{proof}

\begin{lemma}[Cutting]\label{lem:red-cut}
Let $\mathcal P$ have size at most $g$, $a\in Y_{\mathcal P,c}$ of dimension $t\ge1$, and suppose $(a_{e(1)},\dots,a_{e(t)})$ satisfies a relation of degree $g$ and height $\eta$. Then there are a presentation $\mathcal P'$ of dimension $t-1$ and size at most $(g+2)^{r+3}$ and $c'$ with $a\in Y_{\mathcal P',c'}$ and
\[
 H(c')\le H(c)+(g+1)^r\eta .
\]
\end{lemma}
\begin{proof}
Let $Q_0\ne0$ be the relation, regarded as a polynomial in the free coordinates $X_{e(1)},\dots,X_{e(t)}$. We claim there are free coordinates $X_{\ell_1},\dots,X_{\ell_m}$, $m<\deg Q_0$, and $j_0$ such that $D=\partial_{\ell_1}\cdots\partial_{\ell_m}Q_0$ satisfies
\[
 D(a)=0,\qquad \partial_{e(j_0)}D(a)\ne0 .
\]
Induction on $\deg Q_0$: $\deg Q_0\ge1$ since $Q_0(a)=0$, $Q_0\ne0$. If some first derivative of $Q_0$ is nonzero at $a$ take $m=0$. Otherwise choose $i$ with $\partial_iQ_0\ne0$ (characteristic $0$); then $\partial_iQ_0(a)=0$ and $\deg\partial_iQ_0<\deg Q_0$, so the claim for $\partial_iQ_0$ gives $\ell_2,\dots,\ell_m$ with $m-1<\deg\partial_iQ_0\le\deg Q_0-1$ and $j_0$ with $D=\partial_{\ell_2}\cdots\partial_{\ell_m}\partial_iQ_0$, $D(a)=0$, $\partial_{e(j_0)}D(a)\ne0$; put $\ell_1=i$, so $m<\deg Q_0$.

Let $\mathcal P'$ have free coordinates $e[t]\setminus\{e(j_0)\}$, the old equations $R_i$, $i\notin e[t]$, and the new equation $R_{e(j_0)}=D$. Then $a$ satisfies all equations. Let $v\in k^r$ vanish on $e[t]\setminus\{e(j_0)\}$ and annihilate all linearized equations.

Since $D$ involves only free coordinates,
\[
 \sum_l\partial_lD(a)v_l=\partial_{e(j_0)}D(a)\,v_{e(j_0)}=0,
\]
so $v_{e(j_0)}=0$; then $v$ vanishes on $e[t]$ and $v=0$ by smoothness for $\mathcal P$. So $a\in Y_{\mathcal P',c'}$.

To keep the equations integral, write $Q_0=\sum_\alpha h_\alpha X^\alpha$ over $\alpha\in\N^t$, $|\alpha|\le g$, add new parameters $Y_\alpha$ with values $h_\alpha$, and let $D=\partial_{\ell_1}\cdots\partial_{\ell_m}\sum_\alpha Y_\alpha X^\alpha$. There are at most $(g+1)^t\le(g+1)^r$ new parameters, each of height at most $\eta$, which gives the bound for $H(c')$.

The new equation has degree at most $g+1$ and $\ell^1$-norm at most $(g+1)^r g^g$, and the number of parameters is at most $g+(g+1)^r$; all of these are at most $(g+2)^{r+3}$ and $2^{(g+2)^{r+3}}$ respectively.
\end{proof}

\subsection{The step}\label{ssec:red-step}
We apply Theorem~\ref{th:B} over the field $k$ and show that a nondegenerate point with large height contradicts \eqref{eq:red-bad}. For $L\ge0$ put
\begin{equation}\label{eq:red-ML}
 M(L)=M\bigl(S_r^3,\ 2(n+2),\ L+8(r+3),\ r\bigr),\qquad g_L=\mathcal G\bigl(2^{2^{L+8(r+3)}}\bigr),
\end{equation}
with $M(K,\kappa,L,s)$ as in \eqref{eq:Mconst}.

\begin{proposition}\label{prop:red-step}
Let $x_0\in F\setminus\{0,1\}$ satisfy \eqref{eq:red-bad}, $a=a(x_0)$, and let $\mathcal P$ be a presentation of size at most $2^{2^L}$ and dimension $t\ge1$ with $a\in Y_{\mathcal P,c}$. Assume $L\ge r+n+2$ and
\begin{equation}\label{eq:red-stephyp}
 2^{2^{M(L)}}\bigl(H(c)+\delta_k(2^{M(L)})\bigr)\le h(x_0).
\end{equation}
Then $(a_{e(1)},\dots,a_{e(t)})$ satisfies a relation of degree $g_L$ and height $g_L\,H(c)$.
\end{proposition}
\begin{proof}
Write
\[
 h=h(x_0),\qquad S=S_r,\qquad L'=L+8(r+3),\qquad M=M(L).
\]
Since $H(c)+\delta_k(2^M)\ge1$, \eqref{eq:red-stephyp} gives
\begin{equation}\label{eq:red-hbig}
 h\ge2^{2^M}\ge M+1 .
\end{equation}
If $a_{e(i)}=0$ for some $i$, the polynomial $X_i$ is a relation of degree $1$ and height $0$. Assume $a_{e(i)}\ne0$ for all $i$, and let $v$ be the tangent basis (Lemma~\ref{lem:red-tangent}).

\emph{Step 1 (universal family).} Let $\xi_f$, $f\in\mathcal S_r$, be as in Lemma~\ref{lem:red-family}; $N=|\mathcal S_r|\le S$ and each $\xi_f$ has size at most $S$. From $(r+3)!\le2^{(r+3)^2}$ and $6(r+3)^2\le2^{4(r+3)}$,
\[
 S\le2^{6(r+3)^2}\le2^{2^{L+4(r+3)}}\le2^{2^{L'}} .
\]
\emph{Step 2 (relation or arcs).} Apply Lemma~\ref{lem:red-dich} with $g=2^{2^{L'}}$. In the first alternative the conclusion holds, since $\mathcal G(2^{2^{L'}})=g_L$. Assume the second alternative: every $\sum_bc'_bv_b$ is the velocity of an arc through $a$ in the sense of \S\ref{ssec:red-coord}, because $\xi_f$ is a nonzero multiple of $f$.

\emph{Step 3 (configuration).} Lemma~\ref{lem:red-config} with $g=2^{2^{L+4(r+3)}}$ and $e=S$ gives $\mathcal L$, $c'$, $(x,V)$, $\phi$. The size of $\mathcal L$ is at most $2\cdot2^{2^{L+4(r+3)}}+1\le2^{2^{L'}}$, and
\[
 t+r'\le r+N+1\le2S\le S^3 .
\]
By Lemma~\ref{lem:red-heights}(2), the bound $4(r^2+1)\le S$ and $h\ge1$,
\[
 \sum_lh(x_l)\le2S\bigl(Sr^2(h+1)+S\bigr)\le2S\cdot2S(r^2+1)h\le S^3h .
\]
\emph{Step 4 (Theorem~\ref{th:B}).} Apply Theorem~\ref{th:B} over $k$ with $K=S^3$, $\kappa=2(n+2)$, the integer $L'$, $s=t$, $J=h$. The hypotheses hold: $0<\kappa=2(n+2)\le2^{L+1}\le2^{L'}$ since $n+2\le L<2^L$; $s+r'\le K$; the system has size at most $2^{2^{L'}}$; and since $M(K,\kappa,L',t)\le M(K,\kappa,L',r)=M$ and $H(c')=H(c)$,
\[
 2^{2^{M(K,\kappa,L',t)}}\bigl(H(c')+\delta_k(2^{M(K,\kappa,L',t)})\bigr)\le2^{2^M}\bigl(H(c)+\delta_k(2^M)\bigr)\le h,\qquad\sum_lh(x_l)\le Kh .
\]
Hence there is $u\in k^t\setminus\{0\}$ such that $uV$ has logarithmic size at most $h/(2(n+2))$ at $x$.

\emph{Step 5 (one direction).} Put $v^\ast=\sum_ju_jv_j\in k^r$; $v^\ast\ne0$ since $v^\ast_{e(j)}=u_j$. Every multiple of $v^\ast$ is the velocity of an arc by Step 2. By Step 3,
\[
 (uV)_{\phi(i)}=\sum_ju_j\partial_{v_j}\xi_i(a)=\partial_{v^\ast}\xi_i(a),\qquad x_{\phi(i)}=\xi_i(a).
\]
Restricting Definition~\ref{def:logsize} to the coordinates $\phi(i)$, the vector $(\partial_{v^\ast}\xi_i(a))_i$ has logarithmic size at most $h/(2(n+2))$ at $(\xi_i(a))_i$. Proposition~\ref{prop:red-datum} with $t=1$ gives a datum of size $\Phi(x_0)-S$ for this pair, and Lemma~\ref{lem:red-datum-small} gives
\[
 \Phi(x_0)-S\le\frac h{2(n+2)}+1 .
\]
\emph{Step 6 (contradiction).} By \eqref{eq:red-bad},
\[
 \frac h{2(n+2)}=\frac h{n+2}-\frac h{2(n+2)}\le\Phi(x_0)-\frac h{2(n+2)}\le S+1,
\]
so $h\le2(n+2)(S+1)$. But $M\ge\kappa(K+1)\ge2(n+2)(S+1)$ by \eqref{eq:Mconst}, and $h\ge M+1$ by \eqref{eq:red-hbig}, a contradiction. Hence the first alternative of Step 2 holds.
\end{proof}

\subsection{Descent in dimension}\label{ssec:red-descent}
We iterate Proposition~\ref{prop:red-step} and Lemma~\ref{lem:red-cut} until the dimension is $0$, where Lemma~\ref{lem:red-zero} applies. Put $\Delta_r=8(r+3)+1460(r+11)$ and define
\begin{align*}
 F_0(L)&=\mathcal G\bigl(2^{2^L}\bigr), & F_{t+1}(L)&=2^{2^{M(L)}}(g_L+1)^{r+1}F_t(L+\Delta_r),\\
 E_0(L)&=1, & E_{t+1}(L)&=\max\bigl(2^{M(L)},E_t(L+\Delta_r)\bigr).
\end{align*}

\begin{lemma}\label{lem:red-gL}
$b\le\mathcal G(b)$, $\mathcal G$ is increasing, and $(g_L+2)^{r+3}\le2^{2^{L+\Delta_r}}$.
\end{lemma}
\begin{proof}
$G_r(b)\ge b+2$ and $G_r$ is increasing; iterate. By \eqref{eq:Giter} with $9^3$ iterations, $\mathcal G(b)\le(r+b+2)^{(r+11)^{1458}}$. Let $B=2^{L+8(r+3)}$ and $b=2^B$. Then $r+b+2\le2^{B+r+2}$, $g_L+2\le2^{(B+r+3)(r+11)^{1458}}$ and
\[
 (g_L+2)^{r+3}\le2^{(B+r+3)(r+11)^{1458}(r+3)}.
\]
Using $B+r+3\le2^{L+8(r+3)+r+2}$, $r+11\le2^{r+10}$, $r+3\le2^{r+2}$, the exponent is at most $2^{L+8(r+3)+(r+2)+1458(r+10)+(r+2)}\le2^{L+\Delta_r}$.
\end{proof}

\begin{lemma}[One descent step]\label{lem:red-onestep}
Let $x_0$ satisfy \eqref{eq:red-bad}, $\mathcal P$ have size at most $2^{2^L}$ and dimension $t+1$, $a(x_0)\in Y_{\mathcal P,c}$, $L\ge r+n+2$, and $2^{2^{M(L)}}(H(c)+\delta_k(2^{M(L)}))\le h(x_0)$. Then there are $\mathcal P'$ of dimension $t$ and size at most $2^{2^{L+\Delta_r}}$, and $c'$ with $a(x_0)\in Y_{\mathcal P',c'}$ and $H(c')\le(g_L+1)^{r+1}H(c)$.
\end{lemma}
\begin{proof}
Proposition~\ref{prop:red-step} gives a relation of degree $g_L$ and height $g_LH(c)$. Lemma~\ref{lem:red-cut} with $g=g_L$ (the size of $\mathcal P$ is at most $2^{2^L}\le g_L$, since $b\le\mathcal G(b)$ by Lemma~\ref{lem:red-gL}), $\eta=g_LH(c)$ gives $\mathcal P'$ of size at most $(g_L+2)^{r+3}\le2^{2^{L+\Delta_r}}$ (Lemma~\ref{lem:red-gL}) and
\[
 H(c')\le H(c)(1+(g_L+1)^rg_L)\le(g_L+1)^{r+1}H(c).
\]
\end{proof}

\begin{proposition}\label{prop:red-descent}
Let $x_0$ satisfy \eqref{eq:red-bad}, and let $\mathcal P$ have size at most $2^{2^L}$ and dimension $t$, with $a(x_0)\in Y_{\mathcal P,c}$ and $L\ge r+n+2$. Then
\[
 F_t(L)\bigl(H(c)+\delta_k(E_t(L))\bigr)>h(x_0).
\]
\end{proposition}
\begin{proof}
Induction on $t$, for all $L,\mathcal P,c$. Suppose $F_t(L)(H(c)+\delta_k(E_t(L)))\le h(x_0)$.

$t=0$: by Lemma~\ref{lem:red-heights}(1) and Lemma~\ref{lem:red-zero},
\[
 h(x_0)\le\sum_lh(a_l)+r<\mathcal G(2^{2^L})H(c)\le F_0(L)\bigl(H(c)+\delta_k(1)\bigr)\le h(x_0).
\]
$t\to t+1$: put $A=2^{2^{M(L)}}$, $B=(g_L+1)^{r+1}$, $F'=F_t(L+\Delta_r)\ge1$, $X=H(c)+\delta_k(E_{t+1}(L))$. Since $E_{t+1}(L)\ge2^{M(L)}$ and $\delta_k(\cdot)$ is increasing,
\[
 A\bigl(H(c)+\delta_k(2^{M(L)})\bigr)\le AX\le ABF'X=F_{t+1}(L)X\le h(x_0).
\]
Lemma~\ref{lem:red-onestep} gives $\mathcal P'$, $c'$. Since $E_t(L+\Delta_r)\le E_{t+1}(L)$ and $B\ge1$,
\[
 F'\bigl(H(c')+\delta_k(E_t(L+\Delta_r))\bigr)\le F'\bigl(BH(c)+B\delta_k(E_{t+1}(L))\bigr)=BF'X\le h(x_0),
\]
contradicting the induction hypothesis for $(t,L+\Delta_r,\mathcal P')$.
\end{proof}

\begin{theorem}\label{th:red-main}
Let $[F:k]=r\ge1$, $n\ge0$, $L_0=r+n+2$. For $x_0\in F\setminus\{0,1\}$,
\[
 h(x_0)\le\Bigl(1+\frac1{n+1}\Bigr)\bigl(N(x_0)+\delta_F\bigr)+2F_r(L_0)\,\delta_k\bigl(E_r(L_0)\bigr).
\]
\end{theorem}
\begin{proof}
Suppose not. Lemma~\ref{lem:red-bad} with $Y=2F_r(L_0)\delta_k(E_r(L_0))$ gives \eqref{eq:red-bad} and, since $\delta_k(\cdot)\ge1$,
\[
 h(x_0)>2F_r(L_0)\delta_k(E_r(L_0))\ge F_r(L_0)\bigl(1+\delta_k(E_r(L_0))\bigr).
\]
This contradicts Proposition~\ref{prop:red-descent} for the presentation of Lemma~\ref{lem:red-start} ($t=r$, size $0$, $H(c)=1$).
\end{proof}

\subsection{The constants}\label{ssec:red-const}
We bound $2F_r(L_0)$ and $E_r(L_0)$ and complete the proof of Theorem~\ref{th:relative}.

\begin{lemma}\label{lem:red-unroll}
For all $t,L$:
\[
 F_t(L)\le2^{2^{M(L+(t+1)\Delta_r)+t+2}},\qquad E_t(L)\le2^{M(L+t\Delta_r)}.
\]
\end{lemma}
\begin{proof}
$M(L)$ is increasing in $L$ and $M(L)\ge L+1$. For $t=0$: $F_0(L)\le g_L\le2^{2^{L+\Delta_r}}\le2^{2^{M(L+\Delta_r)+2}}$ by Lemma~\ref{lem:red-gL}. For $t+1$ put $A=M(L+(t+2)\Delta_r)$. Then $2^{2^{M(L)}}\le2^{2^A}$, $(g_L+1)^{r+1}\le2^{2^{L+\Delta_r}}\le2^{2^A}$, and by induction $F_t(L+\Delta_r)\le2^{2^{A+t+2}}$. Hence
\[
 F_{t+1}(L)\le2^{2^A+2^A+2^{A+t+2}}\le2^{2^{A+t+3}} .
\]
For $E_t$, induction on $t$ (for all $L$): $E_0(L)=1\le2^{M(L)}$, and by the induction hypothesis for $L+\Delta_r$ and monotonicity of $M$,
\[
 E_{t+1}(L)=\max\bigl(2^{M(L)},E_t(L+\Delta_r)\bigr)\le\max\bigl(2^{M(L)},2^{M(L+(t+1)\Delta_r)}\bigr)=2^{M(L+(t+1)\Delta_r)} .
\]
Also $E_0(L)=1$ and $E_{t+1}(L)\ge2^{M(L)}\ge1$; so $E_t(L)\ge1$, and $\delta_k(E_t(L))$ is defined.
\end{proof}

\begin{lemma}\label{lem:red-factorial}
For $r\ge1$, $n\ge0$ and $y=((r+3)!)^{160}(n+2)^2$,
\[
 M\bigl(L_0+(r+1)\Delta_r\bigr)+r+3\le y .
\]
\end{lemma}
\begin{proof}
Let $\varphi=(r+3)!\ge24$, so $r+3\le\varphi$ and $S_r=\varphi^6$. By \eqref{eq:Mconst} and \eqref{eq:red-ML},
\[
 M(L)=10^{25}\cdot2(n+2)\cdot\mathsf A\cdot\mathsf B\cdot\mathsf C,\qquad \mathsf A=(\varphi^{18}+1)^7,\ \mathsf B=2^r(r+2)!,\ \mathsf C=L+8(r+3)+1 .
\]
We have $\mathsf A\le(2\varphi^{18})^7=128\varphi^{126}$; $\mathsf B\le(r+1)!\,(r+2)!\le\varphi^2$ since $2^r\le(r+1)!$; and for $L=L_0+(r+1)\Delta_r$, with $L_0=r+n+2$ and $\Delta_r=1468r+16084$,
\[
 \begin{aligned}
 \mathsf C&=n+(r+1)\Delta_r+9r+27=n+1468r^2+17561r+16111\\
 &\le n+2927(r+3)^2\le(n+2)\cdot2927(r+3)^2,
 \end{aligned}
\]
so $\mathsf C\le6010(n+2)\varphi^2$. Hence, using $10^{25}\cdot2\cdot128\cdot6010\le24^{29}\le\varphi^{29}$,
\[
 M+r+3\le\varphi^{29}\varphi^{130}(n+2)^2+\varphi\le2\varphi^{159}(n+2)^2\le\varphi^{160}(n+2)^2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:relative}, first form]
By Lemmas~\ref{lem:red-unroll} and~\ref{lem:red-factorial}, with $A=M(L_0+(r+1)\Delta_r)$,
\[
 2F_r(L_0)\le2^{2^{A+r+2}+1}\le2^{2^{A+r+3}}\le2^{2^y}=T_2(y),\qquad E_r(L_0)\le2^{M(L_0+r\Delta_r)}\le2^y=T_1(y).
\]
Since $\delta_k(B)=(1+\log d_k)^B+\delta_k$ is increasing in $B$, Theorem~\ref{th:red-main} gives
\[
 h(x_0)\le\Bigl(1+\frac1{n+1}\Bigr)\bigl(N(x_0)+\delta_F\bigr)+T_2(y)\Bigl(\delta_k+(1+\log d_k)^{T_1(y)}\Bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:relative}, second form]
Let $\varphi=(r+3)!\ge24$ and $\ell=1+\log[k:\Q]\ge1$. Since $r\ge1$ and $n+2\ge2$,
\[
 y'=\varphi^{80(r+1)}(n+2)^{r+1}\ge\varphi^{160}(n+2)^2=y .
\]
Each $T_i$ is increasing and $T_i(z)<2^{T_i(z)}=T_{i+1}(z)$, so
\[
 T_2(y)\le T_2(y')\le T_3(y'),\qquad T_1(y)\le T_1(y')\le T_2(y').
\]
With $\delta_k\ge0$ and $\ell\ge1$ this gives
\[
 T_2(y)\bigl(\delta_k+\ell^{T_1(y)}\bigr)\le T_3(y')\bigl(\delta_k+\ell^{T_2(y')}\bigr),
\]
and the first form implies the second. For $k=\Q$, $r=d$ the right-hand side is $T_3(y')$, which gives the absolute form stated after Theorem~\ref{th:relative}.
\end{proof}

\subsection{The inequality uniform in the degree}\label{ssec:red-alldeg}
We deduce Theorem~\ref{th:alldeg}. Its proof does not use the descent of this section; it rests on a radical inequality for the binary cubic form $XY(X-Y)$, deduced from the prime selection of Section~\ref{sec:primes}, stated here as Proposition~\ref{inp:red-cubic} and proved in Section~\ref{sec:cubic}.

For $a,b\in\OO_F$ and a binary form $G\in\OO_F[X,Y]$ homogeneous of degree $q$ put
\[
 N_G(a,b)=\frac1d\sum_{\mathfrak p:\ \ord_{\mathfrak p}G(a,b)>q\min(\ord_{\mathfrak p}a,\ord_{\mathfrak p}b)}\log N\mathfrak p,\qquad v_{E,C}(F)=C\,\delta_F(E).
\]

\begin{proposition}[Radical inequality for a cubic form]\label{inp:red-cubic}
For every integer $t\ge0$ there are integers $1\le E_t\le2^{2^{13}(t+2)}=T_1(2^{13}(t+2))$ and $C_t\le T_2(2^{16}(t+2))$ such that for every number field $F$ of degree $d$ and all $a,b\in\OO_F$ with $b\ne0$ and $ab(a-b)\ne0$:
\[
 h(a/b)\ge v_{E_t,C_t}(F)\ \Longrightarrow\ \Bigl(1-\frac1{t+2}\Bigr)h(a/b)\le N_{XY(X-Y)}(a,b).
\]
\end{proposition}
\begin{proof}Proved in Section~\ref{sec:cubic}: Proposition~\ref{inp:red-cubic} is the case $q=3$, $G=XY(X-Y)$, $H=0$ of Proposition~\ref{prop:cb-binary}, with $t+1$ in place of $t$; the bounds on $E_t$, $C_t$ are Proposition~\ref{cb:constants}.\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:alldeg}]
Let $x\in F\setminus\{0,1\}$ and write $x=a/b$ with $a,b\in\OO_F$, $b\ne0$; then $a\ne0$, $a\ne b$. If a prime $\mathfrak p$ is not counted in $N(x)$, then $\ord_{\mathfrak p}a=\ord_{\mathfrak p}b=\ord_{\mathfrak p}(a-b)=\mu$, so $\ord_{\mathfrak p}(ab(a-b))=3\mu$ and $\mathfrak p$ is not counted in $N_{XY(X-Y)}(a,b)$. Hence $N_{XY(X-Y)}(a,b)\le N(x)$. If $h(x)<v_{E_t,C_t}(F)$, then, as $N(x)\ge0$ and $\delta_F(E_t)=(1+\log d)^{E_t}+\delta_F$,
\[
 h(x)<C_t\,\delta_F(E_t)\le\Bigl(1+\frac1{t+1}\Bigr)N(x)+C_t\bigl((1+\log d)^{E_t}+\delta_F\bigr).
\]
Otherwise Proposition~\ref{inp:red-cubic} and
\[
 \Bigl(1+\frac1{t+1}\Bigr)\Bigl(1-\frac1{t+2}\Bigr)=1
\]
give $h(x)\le(1+\frac1{t+1})N(x)$. In both cases
\[
 h(x)\le\Bigl(1+\frac1{t+1}\Bigr)N(x)+C_t\bigl((1+\log d)^{E_t}+\delta_F\bigr),
\]
and $C_t((1+\log d)^{E_t}+\delta_F)\le T_2(2^{16}(t+2))\bigl(\delta_F+(1+\log d)^{T_1(2^{13}(t+2))}\bigr)$ because $1+\log d\ge1$ and $\delta_F\ge0$.
\end{proof}

\begin{remark}
In Theorem~\ref{th:alldeg} the slope on $\delta_F$ is the large constant $T_2(2^{16}(t+2))$, whereas in Theorem~\ref{th:relative} it is $1+\frac1{n+1}$. In the proof of Theorem~\ref{th:relative} the term $\delta_F$ arises only from Lemma~\ref{lem:red-different}, through the loss $\mathfrak P^{e_{\mathfrak P}-1}$ in Lemma~\ref{lem:red-prime} at primes ramified over $k$; the terms in $k$ arise only from the threshold \eqref{eq:Bhyp} of Theorem~\ref{th:B} applied over $k$.
\end{remark}

\section{The number field construction and the proof of Theorem~\ref{th:B}}\label{sec:nf}
\sectionopening{We prove Theorem~\ref{th:B} by contradiction. Assuming that $\mathrm{LS}(x,V,J/k)$ fails, we construct local scales and shapes of $x$ at every place (\S\ref{ss:scales}), a reduced basis of the logarithmic tangent lattice with large successive minima (\S\ref{ss:minima}), triangular factorizations at every place (\S\ref{ss:LU}), and from these a family of elements $\beta_{j,f}\in F^\times$ whose proximity sums are at least $dJ$ (\S\ref{ss:prox}). The characteristic $p$ results of Section~\ref{sec:witt}, the prime selection of Section~\ref{sec:primes} and the final contradiction of Section~\ref{sec:final} then exclude such a family (\S\S\ref{ss:used}--\ref{ss:proofB}).}

Throughout, $F$, $K,k,L,s,r$, $\mathcal L$, $c$, $(x,V)$ and $J$ are as in Theorem~\ref{th:B}; we write $n_0=s+r$ and index the coordinates of $x$ by $l\in[n_0]$. The letter $l$ also denotes the integer of \eqref{eq:params}, and $k$ also indexes columns, as in $\sigma_j(k)$; as subscripts of vectors and matrices and as summation indices, $l,k$ are always indices. Except in \S\ref{ss:scales}, in the entries $t_{f,l}$ of the data and in the parameter lists of \S\ref{ss:used}, $t=\mathcal G_{0,2}(g_0)$. We also use
\[
 \delta_F(1)=1+\log d+\delta_F\ \ge1 ,
\]
and, for a matrix $V\in F^{s\times n_0}$, the logarithmic tangent matrix $\nu^0=(V_{al}/x_l)_{l,a}\in F^{n_0\times s}$.

\subsection{A trivial small vector}\label{ss:trivial}
We prove the bound of size $O(J)$ mentioned after Theorem~\ref{th:B}, and deduce that some coordinate of $x$ has height comparable to $J$. We first recall a bound for common denominators.

We use Lemma~\ref{lem:gon}(1) of Section~\ref{sec:final} with $\nu_0=\sum_ih(y_i)+2\delta_F(1)$: for $y_1,\dots,y_n\in F$ there is $m\in\OO_F\setminus\{0\}$ with $my_l\in\OO_F$ and
\begin{equation}\label{eq:denominators}
 \log\max\bigl(1,\max_{v\mid\infty}|m|_v\bigr),\ \ \log\max\bigl(1,\max_{v\mid\infty}|my_l|_v\bigr)\ \le\ \sum_{i=1}^n h(y_i)+2\delta_F(1)\qquad(1\le l\le n).
\end{equation}

\begin{lemma}\label{lem:minkowski}
Let $x\in(F^\times)^{n_0}$ and $V\in F^{s\times n_0}$. For every $a\le s$ there is $m\in\OO_F\setminus\{0\}$ such that $v=mV_a$ has logarithmic size at most
\[
 X_a=\sum_{l=1}^{n_0}h(V_{al}/x_l)+2\delta_F(1)
\]
at $x$, and $v_l/x_l\in\OO_F$ for all $l$. Consequently $\mathrm{LS}(x,V,X)$ holds for every $X\ge\min_aX_a$ (if $s\ge1$).
\end{lemma}

\begin{proof}
Apply \eqref{eq:denominators} to $y_l=V_{al}/x_l$. For the resulting $m\in\OO_F\setminus\{0\}$ put $v=mV_a$. Then
\[
 \frac{v_l}{x_l}=my_l\in\OO_F,\qquad
 \max_{v'\mid\infty}|my_l|_{v'}\le e^{X_a}\qquad(1\le l\le n_0).
\]
Thus condition (1) of Definition~\ref{def:logsize} holds with $c_w=0$.

For $s\ge1$ choose $a$ with $X_a=\min_{a'}X_{a'}$. If $X\ge X_a$, then
\[
 v=(m\mathbf e_a)V,\qquad m\mathbf e_a\ne0,\qquad
 \max_{v'\mid\infty}|v_l/x_l|_{v'}\le e^{X_a}\le e^X.
\]
This proves $\mathrm{LS}(x,V,X)$.
\end{proof}

\begin{lemma}\label{lem:largecoord}
Let $g\ge\max(k,n_0)$ and assume that every entry $V_{al}$ is a quotient $P(c,x)/P'(c,x)$ of integral polynomials of size at most $(g+1)^3$ with $P'(c,x)\neq0$. Suppose $\mathcal G_{0,2}(g)\,(H(c)+\delta_F(1))\le J$ and that $\mathrm{LS}(x,V,J/k)$ fails. Then there is $l_1$ with
\[
 J\le\mathcal G_{0,2}(g)\,h(x_{l_1}).
\]
\end{lemma}

\begin{proof}
Put
\[
 G=\mathcal G_{0,2}(g),\qquad G'=\mathcal G_{0,1}((g+1)^3),\qquad
 B=H(c)+\sum_{j=1}^{n_0}h(x_j).
\]
Suppose $G h(x_l)<J$ for every $l$. Then $GB\le(n_0+1)J$. For each $l$ write $V_{1l}=P_l(c,x)/P'_l(c,x)$. Lemma~\ref{lem:sizeval} gives
\[
 \begin{aligned}
 h(V_{1l})&\le h(P_l(c,x))+h(P'_l(c,x))\le2(g+1)^3B\le G'B,\\
 G h(V_{1l}/x_l)&\le GG' B+G h(x_l)\le\bigl(G'(n_0+1)+1\bigr)J.
 \end{aligned}
\]
Summing over $l$ and using $2G\delta_F(1)\le2J$, we obtain for $X'=X_1$ in Lemma~\ref{lem:minkowski}
\[
 G\,X'\le\bigl(n_0(G'(n_0+1)+1)+2\bigr)J\le \frac{G}{k}\,J ,
\]
because $k\,(n_0(G'(n_0+1)+1)+2)\le\mathcal G_{0,2}(g)$ for $k,n_0\le g$. Indeed, write $G^{[i]}=G_0^{[i]}(g)$, which increases with $i$ since $G_0(y)\ge y$. Then $(g+1)^3\le G_0(g)$ gives $G'\le G^{[10]}$, and the last growth property of Section~\ref{sec:notation} gives
\[
\begin{gathered}
 G'(n_0+1)\le G^{[11]},\qquad n_0\bigl(G'(n_0+1)+1\bigr)+2\le G^{[12]},\\
 k\bigl(n_0(G'(n_0+1)+1)+2\bigr)\le G^{[13]}\le G^{[81]}=\mathcal G_{0,2}(g).
\end{gathered}
\]
Thus $X'\le J/k$, and Lemma~\ref{lem:minkowski} gives $\mathrm{LS}(x,V,J/k)$, a contradiction.
\end{proof}

\subsection{Parameters}\label{ss:params}
We choose the parameters for the local scales in \S\ref{ss:scales} and verify the inequalities needed below. Put $F_s=2^s(s+2)!$ and
\begin{align}
 y_A&=2L+40(K+1)^2, & l&=80k(K+1)^4F_s\,y_A,\notag\\
 D&=l+10K+10, & W&=K\,2^l(l+10K+10),\notag\\
 T&=l+K(10K+15+y_A)+1, & y&=K\bigl(K(10K+15+y_A)+y_A+5\bigr)+3,\notag\\
 \vartheta&=r(l-y_A-4), & g_0&=W+2^{2^L}, \qquad t=\mathcal G_{0,2}(g_0).\label{eq:params}
\end{align}

\begin{lemma}\label{lem:params}
With $0<k\le2^L$, $s,r\ge1$, $s+r\le K$, the integers \eqref{eq:params} satisfy
\begin{gather*}
 2\le K,\quad K^2\le l,\quad 10K+15\le l,\quad y_A+4\le l,\quad D+1\le T\le W,\\
 (K+1)^K\le W,\quad rT+3\le \vartheta+y,\\
 20k(K+1)^2F_s\bigl(y+12(K+1)\bigr)\le T,\quad 2(s+r)^2(D+1)<2^l,\\
 (K+1)(3l+2^L+10K+30)\le2^{y_A}.
\end{gather*}
\end{lemma}

\begin{proof}
Since $s,r\ge1$, $K\ge2$; also $F_s\ge12$, $y_A\ge40(K+1)^2\ge\max(K^2,10K+15)$ and $l\ge80(K+1)^4y_A\ge y_A$. Hence $K^2\le l$, $10K+15\le l$, $y_A+4\le l$ and $l\ge20$. Moreover
\[
 K(10K+15+y_A)+1\le 2Ky_A+1\le80(K+1)^4y_A\le l .
\]
\emph{$D+1\le T\le W$.} $D+1=l+10K+11\le l+K(10K+15+y_A)+1=T$ as $K\ge1$; and
\[
 T\le2l\le2^l\,l\le K2^l(l+10K+10)=W.
\]

\emph{$(K+1)^K\le W$.} $(K+1)^K\le(2^K)^K=2^{K^2}\le2^l\le W$.

\emph{$rT+3\le\vartheta+y$.} Write $l=l'+y_A+4$, so $\vartheta=rl'$. Then, using $r\le K$,
\[
 rT+3=rl'+r\bigl(K(10K+15+y_A)+y_A+5\bigr)+3\le rl'+K\bigl(K(10K+15+y_A)+y_A+5\bigr)+3=\vartheta+y .
\]
\emph{The bound for $T$.} From $K^2(10K+15)\le K^2y_A$ and $17K+15\le y_A$,
\[
 y+12(K+1)=K^2(10K+15)+(K^2+K)y_A+17K+15\le(2K^2+K+1)y_A\le4(K+1)^2y_A ,
\]
so $20k(K+1)^2F_s(y+12(K+1))\le80k(K+1)^4F_sy_A=l\le T$.

\emph{$2(s+r)^2(D+1)<2^l$.} $s+r\le K\le l$ and $D+1=l+10K+11\le2l$, so the left side is at most $4l^3$, and $4l^3<2^l$ for $l\ge20$ by induction on $l$: $4\cdot20^3=32000<2^{20}$, and $4l^3<2^l$ implies $4(l+1)^3\le8l^3<2^{l+1}$, as $(1+\frac1l)^3\le(\frac{21}{20})^3<2$ for $l\ge20$.

\emph{The bound for $2^{y_A}$.} Put $P=2^L\ge\max(k,L+1)$. Then $y_A\le42(K+1)^2P$, so $l\le80P(K+1)^4F_s\cdot42(K+1)^2P=3360(K+1)^6F_sP^2$ and
\[
 3l+P+10K+30\le10121\,(K+1)^6F_s\,P^2 .
\]
Since $F_s\le2^K(K+2)!\le2^K(K+2)^{K+2}\le2^{K+(K+1)(K+2)}$ and $(K+1)^7\le2^{7K}$,
\[
 \begin{aligned}
 (K+1)(3l+P+10K+30)&\le10121(K+1)^7F_sP^2\le2^{14+7K+K+(K+1)(K+2)}\,2^{2L}\\
 &\le2^{40(K+1)^2+2L}=2^{y_A}.
 \end{aligned}\qedhere
\]
\end{proof}

\subsection{Local scales and shapes}\label{ss:scales}
With the parameters of \S\ref{ss:params}, we describe $x$ at every place by a scale $u$ and an integer exponent vector, and we record the radical term. This is the only place where the primes dividing the coordinates of $x$ enter.

\begin{definition}\label{def:shape}
A \emph{shape} is a quadruple $\kappa=(\mathrm{kind},\mathrm{real},e,i_0)$ with $\mathrm{kind}\in\{0,1,2\}$, $\mathrm{real}\in\{\top,\bot\}$, $e\in\Z^{n_0}$, $i_0\in[n_0]$. It is \emph{$W$-bounded} if $|e_l|\le W$, $\mathrm{kind}=0\Rightarrow e=0$, and $\mathrm{kind}=1\Rightarrow e_{i_0}\ne0$. Its weight is
\[
 \omega(\kappa)=0,\qquad D+2\textstyle\sum_l|e_l|+1,\qquad W+\textstyle\sum_l|e_l|
\]
for $\mathrm{kind}=0,1,2$ respectively.
\end{definition}

We next construct elements with prescribed absolute values. For $v\nmid\infty$ write $\mathrm N v=\#\OO_F/\mathfrak p_v$, and recall $\mu_F=2d^2e^{\delta_F}$ from Section~\ref{sec:primes}.

By Corollary~\ref{cor:balancedideal} of Section~\ref{sec:primes} (from the covering Lemma~\ref{lem:covering}), for a nonzero fractional ideal $I$ and $N_v>0$ with $\mathrm NI\le\prod_{v\mid\infty}N_v^{m_v}$ there is $a\in I$ with
\begin{equation}\label{eq:twosided}
 \mu_FN_v\le|a|_v\le3\mu_FN_v\qquad(v\mid\infty).
\end{equation}

\begin{lemma}[Archimedean element]\label{lem:archelement}
For real numbers $n_v\ge0$ ($v\mid\infty$) there is $t\in F^\times$ with
\[
 n_v+1\le-\log|t|_v\le n_v+3\quad(v\mid\infty),\qquad h(t)\le\frac1d\sum_{v\mid\infty}m_vn_v+4\delta_F(1).
\]
\end{lemma}

\begin{proof}
Let $M_0=\frac1d\sum_vm_vn_v$ and $N_v=e^{M_0-n_v}$, so $\prod_vN_v^{m_v}=1=\mathrm N\OO_F$. By \eqref{eq:twosided} there is $a\in\OO_F$ with $\mu_Fe^{M_0-n_v}\le|a|_v\le3\mu_Fe^{M_0-n_v}$. Let $m=\lceil3\mu_Fe^{M_0+1}\rceil$; as $\mu_Fe^{M_0+1}\ge1$, $3\mu_Fe^{M_0+1}\le m\le4\mu_Fe^{M_0+1}$. Put $t=a/m$. Then
\[
 -\log|t|_v=\log m-\log|a|_v\in\bigl[\,n_v+1,\ n_v+1+\log4\,\bigr].
\]
Since $a\in\OO_F$ and $|a|_v\le m$ at every $v\mid\infty$,
\[
 h(a/m)\le\log m\le\log8+2\log d+\delta_F+M_0+1\le M_0+4\delta_F(1).
\]
\end{proof}

\begin{lemma}[Non-archimedean element]\label{lem:finelement}
Let $A\ge1$ be an integer and $n:M_F^0\to\R$ have finite support with $n_w=0$ or $n_w\ge\log\mathrm Nw$ for every $w$. There are $m\in\OO_F\setminus\{0\}$ and a finite $S'\subset M_F^0$ with $\log\max_{v\mid\infty}|m|_v\le\frac3d\sum_wn_w+2\delta_F(1)$ and
\begin{gather*}
 |m|_w<1,\quad n_w\le A\,(-\log|m|_w)\quad(w\in S'),\qquad \sum_{w\in S'}-\log|m|_w\le\frac2A\sum_wn_w,\\
 n_w=0\quad\text{or}\quad\bigl(|m|_w=\mathrm Nw^{-1}\ \text{and}\ n_w\le A\log\mathrm Nw\bigr)\quad(w\notin S').
\end{gather*}
\end{lemma}

\begin{proof}
Let $T_0$ be the support of $n$; if $T_0=\emptyset$ take $m=1$, $S'=\emptyset$. For $w\in T_0$ put $k_w=\lceil n_w/(A\log\mathrm Nw)\rceil\ge1$, so that
\begin{equation}\label{eq:kw}
 A k_w\log\mathrm Nw\ge n_w,\qquad (k_w-1)\log\mathrm Nw<n_w/A,\qquad (k_w+1)\log\mathrm Nw\le3n_w ,
\end{equation}
the last because $n_w\ge\log\mathrm Nw$ and $A\ge1$. By the Chinese remainder theorem there is $y\in\OO_F$ with $\ord_wy=k_w$ for $w\in T_0$. Let
\[
 \mathfrak J=\prod_{w\in T_0}\mathfrak p_w^{k_w+1},\qquad N_0=(\mathrm N\mathfrak J)^{1/d}.
\]
Lemma~\ref{lem:covering} with $I=\mathfrak J$, $N_v=N_0$ and $x=y$ gives $j\in\mathfrak J$ with $|y-j|_v\le\mu_FN_0$. Put $m=y-j$. Then $\ord_wm=k_w$ for $w\in T_0$, so $m\ne0$, and by \eqref{eq:kw}
\[
 \log\max_v|m|_v\le\log\mu_F+\frac1d\sum_{w\in T_0}(k_w+1)\log\mathrm Nw\le2\delta_F(1)+\frac3d\sum_wn_w ,
\]
using $\log\mu_F=\log2+2\log d+\delta_F\le2\delta_F(1)$. Let $S'=\{w\in T_0:k_w\ge2\}$. For $w\in S'$, $-\log|m|_w=k_w\log\mathrm Nw\ge n_w/A$, and $k_w\le2(k_w-1)$ gives $\sum_{w\in S'}-\log|m|_w\le2\sum_wn_w/A$. For $w\in T_0\setminus S'$, $k_w=1$, so $|m|_w=\mathrm Nw^{-1}$ and $n_w\le A\log\mathrm Nw$ by \eqref{eq:kw}. For $w\notin T_0$, $n_w=0$.
\end{proof}

\begin{lemma}[Local scales]\label{lem:scales}
Suppose $x_l\ne0$, $n_0\le K$, $D\le W$, $100(K+1)(W+1)^2\delta_F(1)\le J$ and $\sum_lh(x_l)\le KJ$. Then there are $u_\top,u_\bot\in F^\times$ with $h(u_\bullet)\le(6K+1)J$, a finite set $S\subset M_F^0$, and $W$-bounded shapes $\kappa_v$ ($v\mid\infty$), $\kappa_w$ ($w\in M_F^0$) such that:
\begin{enumerate}
\item for $v\mid\infty$: $\kappa_v$ has kind $2$ and real $=\top$, $|u_\top|_v\le1$, and $|x_lu_\top^{-e_l}|_v\le1$, $|u_\top^{e_l+1}/x_l|_v\le1$;
\item for $w\nmid\infty$: real $=\bot$, kind $0$ if $w\notin S$, $|u_\bot|_w\le1$, $|x_lu_\bot^{-e_l}|_w\le1$, $|u_\bot^{e_l+[\mathrm{kind}=2]}/x_l|_w\le1$, and if the kind is $1$ then $\ord_wu_\bot=1$ and $|e_{i_0}|_w=1$;
\item writing $R'=\sum_{w\in S,\ \mathrm{kind}(\kappa_w)=1}\log\mathrm Nw$,
\begin{equation}\label{eq:scalebound}
 -\Bigl(\sum_{v\mid\infty}m_v\,\omega(\kappa_v)\log|u_\top|_v+\sum_{w\in S}\omega(\kappa_w)\log|u_\bot|_w\Bigr)\le(D+1)R'+10d(K+1)^2J .
\end{equation}
\end{enumerate}
\end{lemma}

Part~(1) gives $e_l\log|u_\top|_v\ge\log|x_l|_v\ge(e_l+1)\log|u_\top|_v$, so $e_l\approx\log|x_l|_v/\log|u_\top|_v$. At kind $1$ places $u_\bot$ is a uniformizer, and $R'$ is a sum of $\log\mathrm N\mathfrak p$ over primes dividing some $x_l$.

\begin{proof}
For a place $v$ put $a_v=\sum_l|\log|x_l|_v|$, and $A_\infty=\sum_{v\mid\infty}m_va_v$, $A_0=\sum_{w\nmid\infty}a_w$. By the product formula $\sum_vm_v\log^+|y^{-1}|_v=d\,h(y)$ for $y\ne0$, so
\begin{equation}\label{eq:Ainfty}
 A_\infty+A_0\le2d\sum_lh(x_l)\le2dKJ .
\end{equation}
\emph{Exponents.} Let $|\cdot|$ be an absolute value, $y_l\ne0$ and $u$ with $\eta=-\log|u|>0$ and $|\log|y_l||\le W\eta$. Then $e_l=\bigl\lfloor-\log|y_l|/\eta\bigr\rfloor$ satisfies $|e_l|\le W$ and $e_l\eta\le-\log|y_l|<(e_l+1)\eta$, i.e.
\begin{equation}\label{eq:floor}
 |y_lu^{-e_l}|\le1,\qquad|u^{e_l+1}/y_l|\le1 .
\end{equation}
For a shape of kind $2$ with $|e_l|\le W$ we have $\omega=W+\sum_l|e_l|\le(n_0+1)W$.

\emph{Archimedean places.} Lemma~\ref{lem:archelement} with $n_v=a_v/W$ gives $u_\top=t$. Since $a_v\le W(-\log|t|_v)$, \eqref{eq:floor} gives $e$, and $\kappa_v=(2,\top,e,i_0)$ satisfies (1). Moreover $|t|_v<1$ and
\[
 \omega(\kappa_v)(-\log|t|_v)\le(n_0+1)W\Bigl(\frac{a_v}W+3\Bigr)=(n_0+1)a_v+3(n_0+1)W .
\]
\emph{Non-archimedean places.} For $w\nmid\infty$, $a_w=\sum_l|\ord_wx_l|\log\mathrm Nw$ is $0$ or at least $\log\mathrm Nw$. Lemma~\ref{lem:finelement} with $n_w=a_w$ and $A=W$ gives $u_\bot=m$ and $S'$; put $S=S'\cup\{w:a_w\ne0\}$. We choose $\kappa_w$ as follows.
\begin{itemize}
\item $w\in S'$: kind $2$, with $e$ from \eqref{eq:floor} for $u=m$; then $\omega(\kappa_w)(-\log|m|_w)\le(n_0+1)W(-\log|m|_w)$.
\item $w\notin S'$, $a_w=0$: kind $0$, $e=0$; all $|x_l|_w=1$ and $\omega=0$.
\item $w\notin S'$, $a_w\ne0$: then $|m|_w=\mathrm Nw^{-1}$, so $\ord_wm=1$; put $e_l=\ord_wx_l$, so
\[
 |e_l|\le W,\qquad |x_lm^{-e_l}|_w=|m^{e_l}/x_l|_w=1.
\]
If $p_w\nmid e_{i_0}$ for some $i_0$ ($p_w$ the residue characteristic), take kind $1$; then $|e_{i_0}|_w=1$ and
\[
 \omega(\kappa_w)\log\mathrm Nw=(D+1)\log\mathrm Nw+2a_w .
\]
Otherwise all $e_l$ are divisible by $p_w$ and some $e_l\ne0$, so $p_w\le W$; take kind $2$ (then $|m^{e_l+1}/x_l|_w=\mathrm Nw^{-1}\le1$), and since $p_w\mid\prod_{p\le W}p$,
\[
 \omega(\kappa_w)\log\mathrm Nw=W\log\mathrm Nw+a_w\le W\Bigl(-\log\Bigl|\prod_{p\le W}p\Bigr|_w\Bigr)+a_w .
\]
\end{itemize}
In all cases $\kappa_w$ is $W$-bounded and (2) holds; $|m|_w\le1$ since $m\in\OO_F$.

\emph{Heights.} By \eqref{eq:Ainfty} and $\delta_F(1)\le J/100$: $h(t)\le A_\infty/d+4\delta_F(1)\le2KJ+J$, and, $m$ being integral, $h(m)\le\log\max(1,\max_v|m|_v)\le3A_0/d+2\delta_F(1)\le6KJ+J$.

\emph{The bound \eqref{eq:scalebound}.} Summing the local estimates, with $\sum_{v\mid\infty}m_v=d$,
\[
 \sum_{w\in S}-\log|\prod_{p\le W}p|_w\le d\log\prod_{p\le W}p\le3dW,
\]
and $W\sum_{w\in S'}-\log|m|_w\le2A_0$, the left side of \eqref{eq:scalebound} is at most
\[
 \begin{aligned}
 &(D+1)R'+(K+1)A_\infty+3d(K+1)W+(K+1)\cdot2A_0+2A_0+3dW^2\\
 &\qquad\le(D+1)R'+(2K+4)\,2dKJ+d\bigl(3(K+1)W+3W^2\bigr).
 \end{aligned}
\]
Since $3(K+1)W+3W^2\le J$ and $(2K+4)2K+1\le10(K+1)^2$, this is at most $(D+1)R'+10d(K+1)^2J$.
\end{proof}

\begin{lemma}\label{lem:radicalterm}
In the situation of Lemma~\ref{lem:scales}, $0\le R'\le 2d\sum_lh(x_l)\le 2dKJ$.
\end{lemma}

\begin{proof}
Let $w\in S$ have kind $1$ and $e=e_{i_0}\neq0$. From $|x_{i_0}u_\bot^{-e}|_w\le1$ and $|u_\bot^{e}/x_{i_0}|_w\le1$ we get $\log|x_{i_0}|_w=e\log|u_\bot|_w$, hence
\[
 \log\mathrm Nw=-\log|u_\bot|_w\le|e|\,|\log|u_\bot|_w|=|\log|x_{i_0}|_w|\le\sum_l|\log|x_l|_w| .
\]
Summing over $w$ and using $\sum_{w\in M_F^0}|\log|y|_w|\le 2d\,h(y)$ for $y\in F^\times$ (apply $\sum_w\log^+|y^{\pm1}|_w\le d\,h(y^{\pm1})=d\,h(y)$) gives the claim.
\end{proof}

\subsection{The reduced basis and the successive minima}\label{ss:minima}
Using the notation of \S\ref{ss:scales}, we choose a reduced basis of the logarithmic tangent lattice adapted to the kind $1$ places, and state the Minkowski inequality for it.

For a shape $\kappa$ and $u\in F^\times$ put
\[
 \Phi_\kappa(u)=\begin{cases}\bigl(\mathbf 1+(e/u-\mathbf e_{i_0})\mathbf e_{i_0}^{\top}\bigr)^{-1}&\mathrm{kind}(\kappa)=1,\\ \mathbf 1&\text{otherwise},\end{cases}
\]
that is, the inverse of the identity matrix with column $i_0$ replaced by $(e_l/u)_l$; and $\Phi_w=\Phi_{\kappa_w}(u_\bot)$. Then $\det\Phi_w=u_\bot/e_{i_0}$ at kind $1$ places, so $|\det\Phi_w|_w=|u_\bot|_w$, and $\Phi_w=\mathbf 1$ for $w\notin S$.

\begin{lemma}[Local lattices]\label{lem:locallattice}
In the situation of Lemma~\ref{lem:scales}, for every $w$ the entries of $\Phi_w$ are $w$-integral, and a vector $v\in F^{n_0}$ with $|(\Phi_w(v_l/x_l)_l)_i|_w\le1$ for all $i$ satisfies condition (1) of Definition~\ref{def:logsize} at $w$.
\end{lemma}

\begin{proof}
If the kind of $\kappa_w$ is $0$ or $2$, then $\Phi_w=\mathbf 1$, and $c_w=0$ works. Let the kind be $1$, $u=u_\bot$, $e=e(\kappa_w)$, and $A=\mathbf 1+a\,\mathbf e_{i_0}^\top$ with $a=e/u-\mathbf e_{i_0}$. Since $1+\mathbf e_{i_0}^\top a=e_{i_0}/u\ne0$,
\[
 \Phi_w=A^{-1}=\mathbf 1-\frac{u}{e_{i_0}}\,a\,\mathbf e_{i_0}^\top=\mathbf 1-\Bigl(\frac{e}{e_{i_0}}-\frac{u}{e_{i_0}}\mathbf e_{i_0}\Bigr)\mathbf e_{i_0}^\top .
\]
Its entries are integral at $w$, because $e_l\in\Z$, $|e_{i_0}|_w=1$ and $|u|_w\le1$ by Lemma~\ref{lem:scales}(2). Let $y=(v_l/x_l)_l$ and $z=\Phi_wy$, integral at $w$. Then
\[
 y=Az=\bigl(z-z_{i_0}\mathbf e_{i_0}\bigr)+c_w\,e,\qquad c_w=\frac{z_{i_0}}{u},\qquad\ord_wc_w\ge-1,
\]
since $\ord_wu=1$. By Lemma~\ref{lem:scales}(2) with kind $1$, $|x_lu^{-e_l}|_w\le1$ and $|u^{e_l}/x_l|_w\le1$, so $\ord_wx_l=e_l$. Hence
\[
 y_l-c_w\ord_w(x_l)=z_l-[l=i_0]z_{i_0}\in\OO_w.
\]
\end{proof}

For $b\in F^s$ put $\|b\|_\infty=\max_{v\mid\infty,\,l}|(\nu^0b)_l|_v$ and let $\Lambda=\{b\in F^s:\ |(\Phi_w\nu^0b)_i|_w\le1\ \forall w,i\}$. The successive minima are taken with respect to $\log\|\cdot\|_\infty$ on $\Lambda$.

We use Minkowski's second theorem over $F$ in the following form. Identify $F\otimes\R$ with $F_\infty=\prod_{v\mid\infty}F_v$, where $r_1$, $r_2$ are the numbers of real and complex places of $F$ and $d=r_1+2r_2$, with Lebesgue measure on $\mathbb R^{r_1}\times\mathbb C^{r_2}$, so that $\OO_F^n\subset F_\infty^n$ has covolume $(2^{-r_2}|D_F|^{1/2})^n$.

\begin{theorem}[Minkowski's second theorem over $F$]\label{th:BV}
Let $n\ge1$, let $\Lambda\subset F^n$ be a finitely generated $\OO_F$-submodule of rank $n$, and let $G_v\in GL_n(F_v)$ for $v\mid\infty$. For $1\le k\le n$ let $\lambda_k$ be the least $\lambda>0$ such that $\{z\in\Lambda:\max_{v,r}|(G_vz)_r|_v\le\lambda\}$ contains $k$ vectors linearly independent over $F$. Then
\[
 (\lambda_1\cdots\lambda_n)^d\le2^{dn}\prod_{v\mid\infty}|\det G_v|_v^{m_v}\,\operatorname{covol}(\Lambda).
\]
\end{theorem}

\begin{proof}
Identify $F_\infty^n$ with $\R^{dn}$ as above. As $\Lambda$ is commensurable with $\OO_F^n$, it is a lattice of rank $dn$ in $\R^{dn}$. The set $K=\{z\in F_\infty^n:\max_{v,r}|(G_vz)_r|_v\le1\}$ is convex, compact and symmetric, and
\[
 \operatorname{vol}(K)=2^{nr_1}\pi^{nr_2}\prod_{v\mid\infty}|\det G_v|_v^{-m_v},
\]
since $z\mapsto G_vz$ multiplies Lebesgue measure on $F_v^n$ by $|\det G_v|_v^{m_v}$ and $\{|y|\le1\}$ has measure $2$ in $\R$ and $\pi$ in $\mathbb C$.

Let $\mu_1\le\dots\le\mu_{dn}$ be the successive minima of $K$ with respect to $\Lambda$ over $\Z$, attained at $\R$-linearly independent $y_1,\dots,y_{dn}\in\Lambda$. By Minkowski's second theorem \cite[Ch.~VIII]{Cassels},
\[
 \mu_1\cdots\mu_{dn}\operatorname{vol}(K)\le2^{dn}\operatorname{covol}(\Lambda).
\]
For $1\le k\le n$, the vectors $y_1,\dots,y_{d(k-1)+1}$ lie in $\mu_{d(k-1)+1}K$ and are linearly independent over $\Q$; an $F$-subspace of $F^n$ of dimension $k-1$ has $\Q$-dimension $d(k-1)$, so their $F$-span has dimension at least $k$, and $\lambda_k\le\mu_{d(k-1)+1}$. As the $\mu_j$ increase,
\begin{align*}
 (\lambda_1\cdots\lambda_n)^d&\le\prod_{k=1}^n\mu_{d(k-1)+1}^d\le\prod_{k=1}^n\prod_{j=d(k-1)+1}^{dk}\mu_j=\mu_1\cdots\mu_{dn}\\
 &\le\frac{2^{dn}\operatorname{covol}(\Lambda)}{\operatorname{vol}(K)}\le2^{dn}\prod_{v\mid\infty}|\det G_v|_v^{m_v}\operatorname{covol}(\Lambda),
\end{align*}
since $2^{nr_1}\pi^{nr_2}\ge1$.
\end{proof}

A sharper form for $\Lambda=\OO_F^n$ is \cite[Theorem~3]{BV}; Minkowski's second theorem over $F$ in adelic form is due to McFeat \cite{McFeat}. We use Theorem~\ref{th:BV} only with the weaker constant $(2n\,2^n)^{dn}$ in place of $2^{dn}$.

\begin{lemma}[Reduced basis and Minkowski inequality]\label{lem:minkowski2}
Assume $V$ is injective on $F^s$ and the $\Phi_w$ are as above. There are $C\in GL_s(F)$ with columns in $\Lambda$ and nondecreasing $L_1\le\dots\le L_s$ such that $\nu=\nu^0C$ satisfies
\begin{enumerate}
\item $|(\Phi_w\nu)_{la}|_w\le1$ for all $w\in M_F^0$, and $|\nu_{la}|_v\le e^{L_a}$ for all $v\mid\infty$;
\item every $b\in\Lambda$ outside the span of the first $a-1$ columns of $C$ has $\log\|b\|_\infty\ge L_a$;
\item for $0\le j\le s$, every finite $\mathcal T\subset M_F^0$ and real numbers $o_w$ ($w\in\mathcal T$), $o'_v$ ($v\mid\infty$) bounding all $j\times j$ minors of the first $j$ columns:
\[
 |\det(\Phi_w\nu)_{I,[j]}|_w\le e^{o_w}\ (w\in\mathcal T),\qquad |\det\nu_{I,[j]}|_v\le e^{o'_v},
\]
one has
\begin{equation}\label{eq:minkowski2}
 d\sum_{a\le j}L_a\le\sum_{w\in\mathcal T}o_w+\sum_{v\mid\infty}m_vo'_v+2d(n_0+1)^2\delta_F(1);
\end{equation}
\item $L_s\le\sum_{a,l}h(V_{al}/x_l)+2\delta_F(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Construction.} $\Lambda$ is an $\OO_F$-module, and $c\,\OO_F^s\subseteq\Lambda\subseteq c^{-1}\OO_F^s$ for some $c\in\OO_F\setminus\{0\}$: the $\Phi_w$ are integral and invertible, $\Phi_w=\mathbf 1$ for $w\notin S$, and $\nu^0$ has a left inverse; so $\Lambda$ is an $\OO_F$-lattice of rank $s$. Since $\nu^0$ is injective, $\|\cdot\|_\infty$ is a norm on $F_\infty^s$, so every set $\{b\in\Lambda:\|b\|_\infty\le X\}$ is finite.

Choose inductively $b_a\in\Lambda$ outside the span of $b_1,\dots,b_{a-1}$ with $\|b_a\|_\infty$ minimal, let $C$ have columns $b_a$ and $L_a=\log\|b_a\|_\infty$. Then (2) holds by construction, $L_a$ is nondecreasing, and (1) is the definition of $\Lambda$ and of $\|\cdot\|_\infty$.

\emph{Reduction to $j$ columns.} Fix $1\le j\le s$ ($j=0$ is trivial since then $o_w,o'_v\ge0$). Put $M=\nu_{\cdot,[j]}\in F^{n_0\times j}$, $\Lambda_j=\{z\in F^j:\Phi_wMz\ \text{integral at }w\ \forall w\}$ and $\|z\|=\max_{v,l}|(Mz)_l|_v$. Since $Mz=\nu^0Cz$, an element $z\in\Lambda_j$ outside $\mathrm{span}(\mathbf e_1,\dots,\mathbf e_{k-1})$ gives $Cz\in\Lambda$ outside $\mathrm{span}(b_1,\dots,b_{k-1})$, so $\log\|z\|\ge L_k$ by (2), with equality for $z=\mathbf e_k$.

Moreover $z\in\Lambda_j$ implies $Cz\in\Lambda\subseteq c^{-1}\OO_F^s$, so $\Lambda_j\subseteq C^{-1}c^{-1}\OO_F^s$; with $\OO_F^j\subseteq\Lambda_j$ (see below), $\Lambda_j$ is a finitely generated $\OO_F$-submodule of rank $j$.

\emph{Square submatrices.} $M$ is injective, so some $j\times j$ submatrix $M_{I,[j]}$ is invertible. At each $v\mid\infty$ choose indices $\tau_v$ with $|\det M_{\tau_v,[j]}|_v$ maximal, and put $G_v=M_{\tau_v,[j]}$. By Cramer's rule every vector $M_{l,\cdot}$ is $\sum_rc_rM_{\tau_v(r),\cdot}$ with $|c_r|_v\le1$, hence $\|z\|\le j\max_{v,r}|(G_vz)_r|_v$. So the minima of Theorem~\ref{th:BV} for $\Lambda_j$ and $(G_v)$ satisfy $\lambda_k\ge e^{L_k}/j$.

\emph{Covolume.} Write $\Lambda_{\mathcal T}=\{z:\Phi_wMz\ \text{integral at }w\in\mathcal T,\ z\ \text{integral at }w\notin\mathcal T\}$. Then $\OO_F^j\subseteq\Lambda_{\mathcal T}\subseteq\Lambda_j$, because $\Phi_wM\mathbf e_k$ is integral at every $w$ by (1). The index is multiplicative over places, and at $w\in\mathcal T$ the elementary divisor theorem over $\OO_w$ for the integral matrix $\Phi_wM$ gives
\[
 [\Lambda_{\{w\}}:\OO_F^j]=\Bigl(\max_I|\det(\Phi_wM)_{I,[j]}|_w\Bigr)^{-1}\ge e^{-o_w},
\]
with $|\cdot|_w$ normalized by $|\pi_w|_w=\mathrm N w^{-1}$. Hence
\[
 \operatorname{covol}(\Lambda_j)\le\frac{\operatorname{covol}(\OO_F^j)}{[\Lambda_{\mathcal T}:\OO_F^j]}\le|D_F|^{j/2}\exp\Bigl(\sum_{w\in\mathcal T}o_w\Bigr).
\]
\emph{Conclusion.} Theorem~\ref{th:BV} with the constant $(2j\,2^j)^{dj}$, $\lambda_k\ge e^{L_k}/j$ and $|\det G_v|_v\le e^{o'_v}$ give
\[
 d\sum_{a\le j}L_a\le\sum_{w\in\mathcal T}o_w+\sum_{v\mid\infty}m_vo'_v+\frac j2\log|D_F|+dj\log(2j^22^j).
\]
Finally $\log|D_F|=d\,\delta_F$, $j\le n_0$, and $\log(2j^22^j)\le(j+1)\log2+2j/e\le1.43j+0.7$, so
\[
 \frac j2\log|D_F|+dj\log(2j^22^j)\le d\bigl((n_0+1)^2\delta_F+2(n_0+1)^2\bigr)\le2d(n_0+1)^2\delta_F(1).
\]
\emph{Item (4).} For $a\le s$ let $m_a$ be the element of Lemma~\ref{lem:minkowski} and $b_a'=m_a\mathbf e_a$. Then $\nu^0b'_a=(m_aV_{al}/x_l)_l$ is integral, so $b'_a\in\Lambda$ ($\Phi_w$ integral, Lemma~\ref{lem:locallattice}), and
\[
 \log\|b'_a\|_\infty\le X_a\le\sum_{a',l}h(V_{a'l}/x_l)+2\delta_F(1).
\]
The $b'_a$ are linearly independent, so some $b'_a$ lies outside the span of the first $s-1$ columns of $C$, and (2) gives $L_s\le\log\|b'_a\|_\infty$.
\end{proof}

\begin{lemma}\label{lem:minimalarge}
If $\mathrm{LS}(x,V,J/k)$ fails, then $L_a>J/k$ for $1\le a\le s$.
\end{lemma}

\begin{proof}
The column $b=Ce_1\in\Lambda$ gives $v=bV$ with $v_l/x_l=(\nu^0b)_l=\nu_{l1}$, so $|(\Phi_w(v_l/x_l))_i|_w\le1$ and $|v_l/x_l|_{v'}\le e^{L_1}$. By Lemma~\ref{lem:locallattice}, $v$ has logarithmic size at most $L_1$; since $b\neq0$ and $V$ is injective, $\mathrm{LS}(x,V,L_1)$ holds. Hence $L_1>J/k$, and $L_a\ge L_1$.
\end{proof}

\subsection{Triangular factorization}\label{ss:LU}
At each place we factor a square matrix built from the reduced basis of \S\ref{ss:minima} into a bounded matrix and an upper triangular matrix whose diagonal consists of ratios of consecutive leading minors.

For $M\in F^{n_0\times n_0}$ and a bijection $\tau:[n_0]\to[n_0]$ (an ordering of the first index) let $\mathrm{lead}_i(M,\tau)$ be the determinant of the $i\times i$ submatrix with first indices $\tau(1),\dots,\tau(i)$ and columns $1,\dots,i$; $\mathrm{lead}_0=1$.

\begin{lemma}[Pivoted factorization]\label{lem:LU}
Let $|\cdot|$ be an absolute value on $F$, $n\ge1$ and $M\in GL_{n}(F)$. There is $\tau$ with $\mathrm{lead}_i(M,\tau)\neq0$ for all $i$ such that, with $c=n!\ (\le2^{n^2})$ if $|\cdot|$ is archimedean and $c=1$ if it is ultrametric,
\[
 |\mathrm{lead}_j(M,\tau')|\le c\,|\mathrm{lead}_j(M,\tau)|\qquad(\text{all }\tau',\ 0\le j\le n),
\]
and $M=YB$ with $B$ upper triangular,
\[
 B_{ii}\,\mathrm{lead}_{i-1}(M,\tau)=\mathrm{lead}_i(M,\tau),\qquad |Y_{li}|\le1,\qquad |B_{ik}|\le c\max_l|M_{lk}| .
\]
The entries of $Y,B$ are quotients of polynomials of size at most $(n+1)^2$ in the entries of $M$.
\end{lemma}

\begin{proof}
For an ordered list $R$ of indices and a list $C$ of columns write $M_{R,C}$ for the corresponding submatrix, $[i]=(1,\dots,i)$, and $\tau[i]=(\tau(1),\dots,\tau(i))$.

\emph{Choice of $\tau$.} Inductively, given $\tau(1),\dots,\tau(i-1)$ with $\mathrm{lead}_{i-1}\ne0$, put $m_i(l)=\det M_{(\tau[i-1],l),[i]}$ and choose $\tau(i)$ with $|m_i(\tau(i))|=\max_l|m_i(l)|$. This maximum is nonzero: otherwise, since the vectors $M_{\tau(a),[i]}$ ($a<i$) are independent, every vector $M_{l,[i]}$ lies in their span, and the first $i$ columns of $M$ would have rank $i-1$. Thus $\mathrm{lead}_i=m_i(\tau(i))\neq0$, and $m_i(l)=0$ for $l\in\tau[i-1]$.

\emph{Factorization.} Put
\[
 B_{ik}=\frac{\det M_{\tau[i],([i-1],k)}}{\mathrm{lead}_{i-1}}\ (k\ge i),\quad B_{ik}=0\ (k<i),\qquad Y_{li}=\frac{m_i(l)}{\mathrm{lead}_i}.
\]
These are the classical determinantal formulas for the factorization $M_\tau=\mathcal L\mathcal U$ of the matrix $M_\tau=(M_{\tau(a)k})_{a,k}$ into a unit lower triangular $\mathcal L$ and an upper triangular $\mathcal U$, valid when all leading minors are nonzero \cite[Vol.~1, Ch.~II, \S4]{Gantmacher}; here $\mathcal U=B$ and $\mathcal L_{ai}=Y_{\tau(a)i}$.

Hence $M=YB$, and $B_{ii}=\mathrm{lead}_i/\mathrm{lead}_{i-1}$. The entries are quotients of minors of $M$; a minor of size at most $n$ has degree at most $n$ and $\ell^1$-norm at most $n!\le2^{(n+1)^2}$.

\emph{Bounds.} $|Y_{li}|\le1$ by the choice of $\tau(i)$. For a list $R$ of $j$ indices, $B_{ik}=0$ for $i>k$ gives $M_{R,[j]}=Y_{R,[j]}B_{[j],[j]}$, so
\[
 \det M_{R,[j]}=\det Y_{R,[j]}\cdot\mathrm{lead}_j(M,\tau),\qquad|\det Y_{R,[j]}|\le\begin{cases}j!&\text{archimedean},\\1&\text{ultrametric},\end{cases}
\]
since the entries of $Y$ are bounded by $1$. This gives the bound for $\mathrm{lead}_j(M,\tau')$. Expanding $\det M_{\tau[i],([i-1],k)}$ along its last column,
\[
 |B_{ik}|\le\sum_{a\le i}|M_{\tau(a)k}|\,\frac{|\det M_{\tau[i]\setminus\tau(a),[i-1]}|}{|\mathrm{lead}_{i-1}|}\le i\,(i-1)!\,\max_l|M_{lk}|
\]
in the archimedean case, and $\le\max_l|M_{lk}|$ in the ultrametric case (there the sum is replaced by a maximum).
\end{proof}

We only use the telescoping identity
\begin{equation}\label{eq:telescope}
 \sum_{i>j}\log|B_{ii}|=\log|\det M|-\log|\mathrm{lead}_j(M,\tau)| .
\end{equation}

\subsection{The data}\label{ss:data}
Using the notation of \S\ref{ss:params}, we define the elements of $F$ that enter the characteristic $p$ argument and verify their identities.

Fix the parameters \eqref{eq:params}, the scales and shapes of Lemma~\ref{lem:scales}, the basis $\nu$ and minima $L_a$ of Lemma~\ref{lem:minkowski2}, and $l_1$ from Lemma~\ref{lem:largecoord} with $g=g_0$. Put
\[
 N=\bigl\lceil\exp\bigl(J/(10KT)\bigr)\bigr\rceil,\qquad \lambda=\log N,\qquad \varpi_\top=N^{-1},\quad\varpi_\bot=1 .
\]
For $0\le j\le s$ and $k\le n_0$ put
\[
 \sigma_j(k)=\begin{cases}\bigl\lceil(\max(L_k,0)+n_0^2\log2)/\lambda\bigr\rceil & k\le j,\ k\le s,\\ \lceil n_0^2\log2/\lambda\rceil&\text{otherwise,}\end{cases}
\]
so that $2^{n_0^2}e^{L_k}N^{-\sigma_j(k)}\le1$. Choose maps $\pi_j$ such that the matrix $M_j$ whose $k$-th column is $\nu_{\cdot k}$ for $k\le j$ and the standard vector $\mathbf e_{\pi_j(k)}$ for $k>j$ is invertible; this is possible since the columns of $\nu$ are independent. For a shape $\kappa$ put
\[
 M_{\kappa,j}=\Phi_\kappa(u_{\mathrm{real}(\kappa)})\,M_j\,\operatorname{diag}\bigl(\varpi_{\mathrm{real}(\kappa)}^{\sigma_j(k)}\bigr)_k .
\]
At a place $v$ let $\tau_{v,j}$ be the ordering of Lemma~\ref{lem:LU} for $M_{\kappa_v,j}$ and $|\cdot|_v$, and $M_{\kappa_v,j}=Y_{v,j}B_{v,j}$ the factorization. Each place $v$ determines $f(v)=(\kappa_v,(\tau_{v,j})_j)$. Put
\[
 \varphi=\{f(v):v\in M_F\};
\]
it is contained in the set of pairs (shape, family of orderings) with $W$-bounded shapes, hence finite with
\[
 |\varphi|\le 6n_0(2W+1)^{n_0}(n_0!)^{s+1}\le 6K\,3^K\,W^K\cdot K^{K(K+1)}\le W^{K-1}\cdot W^K\cdot W^{K+1}\le(W+2)^{4K},
\]
using $n_0\le K$, $(K+1)^K\le W$ (Lemma~\ref{lem:params}), $l=80k(K+1)^4F_sy_A\ge35$ and $2^l\le W$ by \eqref{eq:params}. For $f=(\kappa,(\tau_j)_j)\in\varphi$ the matrix $M_{\kappa,j}$ depends only on $\kappa$, and all leading minors $\mathrm{lead}_i(M_{\kappa,j},\tau_j)$ are nonzero, since $f=f(v)$ for some $v$ and $\tau_j=\tau_{v,j}$ is given by Lemma~\ref{lem:LU}.

Hence the determinantal formulas of the proof of Lemma~\ref{lem:LU} define $Y_{f,j},B_{f,j}$ with $M_{\kappa,j}=Y_{f,j}B_{f,j}$ and $(B_{f,j})_{ii}\ne0$; for $f=f(v)$ they are $Y_{v,j},B_{v,j}$. We write $a(v)=f(v)$ for $v\mid\infty$ and $b(w)=f(w)$ for $w\nmid\infty$.

Define integers $y_j$ and $P_j$ by $y_s=y$,
\[
 y_j=y_{j+1}+(2y_{j+1}+1)(j+2)+1+11(K+1)\quad(j<s),
\]
$j_1=\max\bigl(1,\#\{a:L_a<2KJ\}\bigr)$, and, with $\Sigma_j=\sum_k\sigma_j(k)$, $\mu_j=\max_k\sigma_j(k)$,
\[
 P_j=\begin{cases}\bigl(T\Sigma_j+\mu_j+(y_j+3)\sigma_j(1)-T\sigma_j(1)\bigr)_+& j=j_1,\\ \bigl(T\Sigma_j+\mu_j+y_j\sigma_j(j)-y_{j-1}\sigma_j(j)\bigr)_+&j_1<j\le s,\\ T\Sigma_j+\mu_j&0\le j<j_1 .\end{cases}
\]

\begin{definition}\label{def:data}
For $f=(\kappa,\tau)\in\varphi$ with $u=u_{\mathrm{real}(\kappa)}$, $\varpi=\varpi_{\mathrm{real}(\kappa)}$, and $e',t'\in\N$, put
\begin{align*}
 u'_{f,l}&=x_lu^{-e_l}, & t_{f,l}&=u^{[\mathrm{kind}=2]}/u'_{f,l},\\
 y_{j,f}(l,q)&=\begin{cases}0&\mathrm{kind}=1,\ l=i_0\\ (Y_{f,j})_{lq}&\text{otherwise,}\end{cases} & y_{j,f}(\ast,q)&=\begin{cases}(Y_{f,j})_{i_0q}&\mathrm{kind}=1\\0&\text{otherwise,}\end{cases}
\end{align*}
and
\begin{align}
 \beta_{\ast,f}&=x_{l_1}^{\,e'+t'[e_{l_1}\ge0]}, \label{eq:betanone}\\
 \beta_{j,f}&=\Bigl(\prod_lx_l\Bigr)^D\Bigl(\prod_{i>j}(B_{f,j})_{ii}\Bigr)^{T-2y_j-1}u^{-\omega(\kappa)}\varpi^{-P_j}\qquad(0\le j\le s).\label{eq:betaj}
\end{align}
\end{definition}

\begin{lemma}\label{lem:relations}
For every $f\in\varphi$ and $j$:
\begin{enumerate}
\item $x_lu^{(-e_l)_+}=u^{(e_l)_+}u'_{f,l}$ and $t_{f,l}u'_{f,l}=u^{[\mathrm{kind}=2]}$;
\item $(B_{f,j})_{ik}=0$ for $k<i$, and if $\mathrm{kind}\neq1$ then $y_{j,f}(\ast,\cdot)=0$;
\item for all $l,k$,
\begin{equation}\label{eq:tangentrel}
 u\,\varpi^{\sigma_j(k)}(M_j)_{lk}=\sum_i\bigl(u\,y_{j,f}(l,i)+e_l\,y_{j,f}(\ast,i)\bigr)(B_{f,j})_{ik};
\end{equation}
\item $\beta_{j,f}\,u^{\omega(\kappa)}\varpi^{P_j}=(\prod_lx_l)^D(\prod_{i>j}(B_{f,j})_{ii})^{T-2y_j-1}$;
\item the columns of $\nu$ are tangent to $X_c$ at $x$ after multiplication by $x$: $\sum_l\partial_l\rho_i(c,x)\,x_l\nu_{la}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1), (2), (4) are the definitions and Lemma~\ref{lem:LU}. For (3), $Y_{f,j}=\Phi_\kappa M_j\operatorname{diag}(\varpi^{\sigma_j})B_{f,j}^{-1}$, so $M_j\operatorname{diag}(\varpi^{\sigma_j})=\Phi_\kappa^{-1}Y_{f,j}B_{f,j}$. If the kind is not $1$, $\Phi_\kappa=\mathbf 1$ and \eqref{eq:tangentrel} is this identity multiplied by $u$. If the kind is $1$, $\Phi_\kappa^{-1}$ is the identity with column $i_0$ replaced by $(e_l/u)_l$, so
\[
 u\,(\Phi_\kappa^{-1}Y)_{lq}=u\,Y_{lq}[l\neq i_0]+e_l\,Y_{i_0q}=u\,y_{j,f}(l,q)+e_l\,y_{j,f}(\ast,q),
\]
using $e_{i_0}/u\cdot u=e_{i_0}$ for $l=i_0$. For (5), $x_l\nu_{la}=\sum_bV_{bl}C_{ba}$ and each vector $V_b$ is tangent (Definition~\ref{def:admissible}).
\end{proof}

\begin{lemma}\label{lem:localbounds}
For every $v\mid\infty$, $w\nmid\infty$ and $j$, all of $u_\top$, $u'_{a(v),l}$, $t_{a(v),l}$, $y_{j,a(v)}$, $(B_{a(v),j})_{ik}$, $\varpi_\top$ have $|\cdot|_v\le1$, and the same quantities with $b(w)$, $u_\bot$, $\varpi_\bot$ have $|\cdot|_w\le1$.
\end{lemma}

\begin{proof}
For $u,u',t$ this is Lemma~\ref{lem:scales}; for $y$ it is $|Y|\le1$ in Lemma~\ref{lem:LU}. For $B$, the $k$-th column of $M_{\kappa_v,j}$ has entries of absolute value at most $e^{L_k}N^{-\sigma_j(k)}$ at $v\mid\infty$ (Lemma~\ref{lem:minkowski2}(1), $\Phi=\mathbf 1$), or at most $N^{-\sigma_j(k)}$ for a standard column; by the choice of $\sigma_j(k)$ and $|B_{ik}|_v\le2^{n_0^2}\max_l|M_{lk}|_v$ this is at most $1$. At $w$ the columns of $\Phi_w\nu$ and $\Phi_w\mathbf e_i$ are integral and $c=1$.
\end{proof}

\subsection{The proximity inequality}\label{ss:prox}
Using the notation of \S\ref{ss:scales}, we prove that the elements $\beta_{j,f}$ are small at every place in the sense of the proximity sum
$\Theta(\beta_j;a,b)=-\sum_{v\mid\infty}m_v\log|\beta_{j,a(v)}|_v-\sum_{w}\log|\beta_{j,b(w)}|_w$.

\begin{lemma}\label{lem:none}
Let $x_0\in F^\times$, $e',t'\in\N$, and let $p:\varphi\to\{\text{true},\text{false}\}$ satisfy $p(f(v))\Rightarrow|x_0|_v\le1$ and $\neg p(f(v))\Rightarrow|x_0|_v\ge1$ at every place. Then
\[
 \Theta\bigl(x_0^{e'+t'[p]};a,b\bigr)=t'\,d\,h(x_0).
\]
\end{lemma}

\begin{proof}
Let $v$ be a place and $p=p(f(v))$. If $p$ holds, then $|x_0|_v\le1$ and $\log|x_0|_v=-\log^+|x_0^{-1}|_v$; if $p$ fails, then $|x_0|_v\ge1$ and $\log^+|x_0^{-1}|_v=0$. In both cases
\[
 \log\bigl|x_0^{e'+t'[p]}\bigr|_v=e'\log|x_0|_v+t'[p]\log|x_0|_v=e'\log|x_0|_v-t'\log^+|x_0^{-1}|_v .
\]
Summing with the multiplicities of $\Theta$ (namely $m_v$ at $v\mid\infty$ and $m_w=1$ at $w\nmid\infty$), the first term gives $-e'\sum_vm_v\log|x_0|_v=0$ by the product formula, and the second gives $t'\sum_vm_v\log^+|x_0^{-1}|_v=t'd\,h(x_0^{-1})=t'd\,h(x_0)$, the last equality by the product formula, $\log^+|x_0^{-1}|_v-\log^+|x_0|_v=-\log|x_0|_v$.
\end{proof}

By Lemma~\ref{lem:scales}, $e_{l}\ge0$ implies $|x_l|_v\le|u|_v^{e_l}\le1$ and $e_l<0$ implies $|x_l|_v\ge|u|_v^{e_l+1}\ge1$ at every place. Hence Lemma~\ref{lem:none} applies to \eqref{eq:betanone} with $p(f)=[e_{l_1}\ge0]$.

\begin{lemma}\label{lem:leadbound}
Put
\[
 \Lambda_j=-\sum_{v\mid\infty}m_v\sum_{i>j}\log|(B_{a(v),j})_{ii}|_v-\sum_w\sum_{i>j}\log|(B_{b(w),j})_{ii}|_w.
\]
Then
\[
 \Lambda_j\ge R'+d\Bigl(\sum_{a\le j}L_a+\lambda\sum_{k>j}\sigma_j(k)-n_0^2\log2-2(n_0+1)^2\delta_F(1)\Bigr).
\]
\end{lemma}

\begin{proof}
Write
\[
 \ell_v=\log|\mathrm{lead}_j(M_{\kappa_v,j},\tau_{v,j})|_v,\qquad Q=\sum_{k\le j}\sigma_j(k).
\]
By \eqref{eq:telescope}, $\Lambda_j=\sum m_v\ell_v+\sum_w\ell_w-\Delta$ with
\[
 \Delta=\sum_{v\mid\infty}m_v\log|\det M_{\kappa_v,j}|_v+\sum_w\log|\det M_{\kappa_w,j}|_w .
\]
Since $\det M_{\kappa,j}=\det\Phi_\kappa\cdot\det M_j\cdot\varpi^{\Sigma_j}$, the product formula for $\det M_j\neq0$, $|\varpi_\top|_v=N^{-1}$, and $|\det\Phi_w|_w=|u_\bot|_w$ at kind $1$ places give
\[
 \Delta=-d\lambda\Sigma_j-R' .
\]
For the leading minors: the first $j$ columns of $M_{\kappa,j}$ are those of $\Phi_\kappa\nu$ multiplied by $\varpi^{\sigma_j(k)}$. By the maximality in Lemma~\ref{lem:LU}, every $j\times j$ minor of the first $j$ columns of $\Phi_w\nu$ has $|\cdot|_w\le e^{\ell_w}$, and every such minor of $\nu$ has $|\cdot|_v\le 2^{n_0^2}e^{\ell_v}N^{Q}$.

Applying \eqref{eq:minkowski2} with $o_w=\ell_w$, $o'_v=n_0^2\log2+\ell_v+Q\lambda$ and $\mathcal T=\{w:\ell_w\neq0\}$, which is finite since $\Phi_w=\mathbf 1$ for $w\notin S$ and $\nu$ has rank $j$ on its first $j$ columns, so that $\sum_{w\in\mathcal T}\ell_w=\sum_w\ell_w$,
\[
 d\sum_{a\le j}L_a\le\sum_w\ell_w+\sum_{v\mid\infty}m_v\ell_v+d(n_0^2\log2+Q\lambda)+2d(n_0+1)^2\delta_F(1).
\]
Combining,
\[
 \Lambda_j\ge d\sum_{a\le j}L_a-d(n_0^2\log2+Q\lambda)-2d(n_0+1)^2\delta_F(1)+d\lambda\Sigma_j+R',
\]
and $\Sigma_j-Q=\sum_{k>j}\sigma_j(k)$.
\end{proof}

\begin{lemma}\label{lem:yj}
For $0\le j\le s$,
\[
 (j+2)!\,\bigl(y_j+6(K+1)\bigr)\le2^{s-j}(s+2)!\,\bigl(y+6(K+1)\bigr),
\]
hence, for $1\le j\le s$, $6\bigl(y_j+6(K+1)\bigr)\le F_s\bigl(y+12(K+1)\bigr)$.
\end{lemma}

\begin{proof}
Downward induction on $j$; $j=s$ is trivial. For $j<s$, using $j+3\le K+3\le3(K+1)$,
\[
 y_j+6(K+1)=(2j+5)y_{j+1}+j+3+17(K+1)\le2(j+3)\bigl(y_{j+1}+6(K+1)\bigr),
\]
so $(j+2)!(y_j+6(K+1))\le2\,(j+3)!\,(y_{j+1}+6(K+1))$, and the induction hypothesis gives the claim. Finally, for $j\ge1$, $6\le(j+2)!$ and $2^{s-j}\le2^s$.
\end{proof}

\begin{lemma}\label{lem:numerics}
Assume $0<k\le2^L$, $s,r\ge1$, $s+r\le K$ (so that Lemma~\ref{lem:params} applies), $W\le g$, $\mathcal G_{0,2}(g)(H(c)+\delta_F(1))\le J$, and $L_1\le\dots\le L_s$ with $L_a>J/k$ for all $a$. For $j_1\le j\le s$ and real $R,\Gamma$ with $0\le R\le2KJ$ and
\begin{equation}\label{eq:Gammahyp}
 R+\sum_{a\le j}L_a+\lambda\sum_{k>j}\sigma_j(k)-n_0^2\log2-2(n_0+1)^2\delta_F(1)\le\Gamma,
\end{equation}
one has
\[
 J\le(T-2y_j-1)\,\Gamma-(D+1)R-10(K+1)^2J-P_j\lambda .
\]
\end{lemma}

\begin{proof}
\emph{Preliminaries.} Put $G=\mathcal G_{0,2}(g)$, $P=(g+1)^6$, $N_2=n_0^2\log2$, $c_0=N_2+\lambda$, $E=N_2+2(n_0+1)^2\delta_F(1)$, $Y_0=F_s(y+12(K+1))$, $T'=T-2y_j-1$. Since $G\ge G_0(g)=(g+2)^{100}\ge1000P$ and $H(c)\ge1$, $\delta_F(1)\ge1$,
\[
 1000P\le G\le J,\qquad G\,\delta_F(1)\le J .
\]
Also $K\le g$ (as $(K+1)^K\le W\le g$), $T\le W\le g$, $n_0\le K$, and $j\le s\le K$. With $x=J/(10KT)>0$ and $N=\lceil e^x\rceil$ we have $x\le\lambda=\log N\le\log(e^x+1)\le x+1$, so $\lambda>0$ and $10KT\lambda\le J+10KT$. By Lemmas~\ref{lem:params} and~\ref{lem:yj}, for every $1\le i\le s$,
\begin{equation}\label{eq:Tbig}
 6\bigl(y_i+6(K+1)\bigr)\le Y_0,\qquad k\cdot20(K+1)^2Y_0\le T;
\end{equation}
in particular $2y_i+1\le T$ and $y_i+3\le T$. By definition of $\sigma_j$ and $L_k>0$,
\[
 L_k+N_2\le\sigma_j(k)\lambda\le L_k+N_2+\lambda\ \ (k\le j),\qquad N_2\le\sigma_j(k)\lambda\le N_2+\lambda\ \ (k>j).
\]
Write
\[
 \begin{gathered}
 S_L=\sum_{a\le j}L_a,\qquad Q=\lambda\sum_{k\le j}\sigma_j(k),\qquad U=\lambda\sum_{k>j}\sigma_j(k),\\
 \mu=\lambda\max_k\sigma_j(k).
 \end{gathered}
\]
Then
\begin{equation}\label{eq:QU}
 Q\le S_L+jc_0,\qquad U\le n_0c_0,\qquad \mu\le Q+U .
\end{equation}

\emph{The error terms.} We claim
\begin{equation}\label{eq:errorJ}
 Tjc_0+(2y_j+1)n_0c_0+(j+n_0)c_0+TE\le J .
\end{equation}
Indeed $Tj+(2y_j+1)n_0+j+n_0\le TK+TK+2K\le3KT$, so the left side is at most $3KT(N_2+\lambda)+TN_2+2T(n_0+1)^2\delta_F(1)$. Now $3KT\lambda\le\frac3{10}J+3KT$, $N_2\le n_0^2$, and
\[
 3KTn_0^2+3KT+Tn_0^2\le7P,\qquad T(n_0+1)^2\le P,
\]
since $K,T,n_0+1\le g+1$. Hence the left side is at most $\frac3{10}J+7P+2P\delta_F(1)\le\frac3{10}J+\frac7{1000}J+\frac2{1000}J\le J$.

\emph{Reduction.} In the definition of $P_j$ the expression in $(\cdot)_+$ is nonnegative, because $\sigma_j(1),\sigma_j(j)\le\Sigma_j$ and $y_{j-1}\le T$. Thus
\[
 P_j\lambda=T(Q+U)+\mu+\Delta,\qquad \Delta=\begin{cases}(y_j+3-T)\,\sigma_j(1)\lambda,& j=j_1,\\ -(y_{j-1}-y_j)\,\sigma_j(j)\lambda,& j>j_1.\end{cases}
\]
Put $Z=T'\Gamma-(D+1)R-10(K+1)^2J-P_j\lambda$. Since $T'\ge0$, \eqref{eq:Gammahyp} gives $T'\Gamma\ge T'(R+S_L+U-E)$. Using \eqref{eq:QU} in the form $TQ+\mu\le(T+1)(S_L+jc_0)+U$, then $U\le n_0c_0$, $T'E\le TE$, and \eqref{eq:errorJ},
\begin{align*}
 Z&\ge(T'-D-1)R-(2y_j+2)S_L-(2y_j+2)U-(T+1)jc_0-T'E-10(K+1)^2J-\Delta\\
 &\ge(T'-D-1)R-(2y_j+2)S_L-\bigl(1+10(K+1)^2\bigr)J-\Delta .
\end{align*}
As $D+1\le T$ we have $T'-D-1\ge-(2y_j+1)$, so
\begin{equation}\label{eq:Zlow}
 Z\ge-(2y_j+1)R-(2y_j+2)S_L-\bigl(1+10(K+1)^2\bigr)J-\Delta .
\end{equation}
Let $c_1=\#\{a:L_a<2KJ\}$, so $j_1=\max(1,c_1)$. By monotonicity $L_a<2KJ$ exactly for $a\le c_1$. Hence $L_a\ge2KJ$ for $a>j_1$, and for $a\le j_1$ either $a=1$ or $L_a<2KJ$.

\emph{Case $j>j_1$.} Then $L_j\ge2KJ\ge R$, $S_L\le jL_j$, and $y_{j-1}-y_j=(2y_j+1)(j+1)+1+11(K+1)$ with $-\Delta\ge(y_{j-1}-y_j)L_j$. By \eqref{eq:Zlow},
\[
 \begin{aligned}
 Z&\ge\bigl(-(2y_j+1)-(2y_j+2)j+(2y_j+1)(j+1)+1+11(K+1)\bigr)L_j-\bigl(1+10(K+1)^2\bigr)J\\
 &=\bigl(12+11K-j\bigr)L_j-\bigl(1+10(K+1)^2\bigr)J .
 \end{aligned}
\]
With $j\le K$ and $L_j\ge2KJ$, $Z\ge\bigl(20K^2+24K-1-10(K+1)^2\bigr)J=(10K^2+4K-11)J\ge J$ for $K\ge2$.

\emph{Case $j=j_1$.} Then $L_a\le L_1+2KJ$ for $a\le j$, so $S_L\le K(L_1+2KJ)$; $R\le2KJ$; and
\[
 -\Delta=(T-y_j-3)\sigma_j(1)\lambda\ge(T-y_j-3)L_1.
\]
By \eqref{eq:Zlow}, with $w=y_j+3+(2y_j+2)K$,
\[
 Z\ge(T-w)L_1-\bigl(2K(2y_j+1)+4K^2(y_j+1)+1+10(K+1)^2\bigr)J .
\]
Put $Z_0=20(K+1)^2Y_0$. By \eqref{eq:Tbig},
\[
 \begin{gathered}
 Z_0\ge120(K+1)^2(y_j+6(K+1))\ge w+2K(2y_j+1)+4K^2(y_j+1)+10(K+1)^2+2,\\
 kZ_0\le T.
 \end{gathered}
\]
Since $k\ge1$, $w\ge0$ and $kL_1>J$,
\[
 \begin{aligned}
 (T-w)L_1&\ge(kZ_0-kw)L_1=(Z_0-w)\,kL_1\ge(Z_0-w)J\\
 &\ge\bigl(2K(2y_j+1)+4K^2(y_j+1)+10(K+1)^2+2\bigr)J .
 \end{aligned}
\]
Hence $Z\ge J$.
\end{proof}

\begin{proposition}[Proximity]\label{prop:prox}
In the situation above, assume that $\mathrm{LS}(x,V,J/k)$ fails and $t\,(H(c)+\delta_F(1))\le J$ with $t=\mathcal G_{0,2}(g_0)$ (\eqref{eq:params}). Then for every $e'\in\N$ and $t'=t$:
\[
 dJ\le\Theta(\beta_{\ast};a,b),\qquad dJ\le\Theta(\beta_j;a,b)\quad(j_1\le j\le s).
\]
\end{proposition}

\begin{proof}
For $\beta_\ast$, Lemma~\ref{lem:none} gives $\Theta(\beta_\ast;a,b)=t'd\,h(x_{l_1})\ge dJ$ by Lemma~\ref{lem:largecoord}.

Let $j_1\le j\le s$ and $T'=T-2y_j-1$. Take $\log|\cdot|$ of \eqref{eq:betaj} at $f=a(v)$, resp. $f=b(w)$, where $\mathrm{real}=\top$, resp. $\bot$, and $\kappa_{a(v)}=\kappa_v$, $\kappa_{b(w)}=\kappa_w$:
\begin{align*}
 \log|\beta_{j,a(v)}|_v&=D\log|\textstyle\prod_lx_l|_v+T'\sum_{i>j}\log|(B_{a(v),j})_{ii}|_v-\omega(\kappa_v)\log|u_\top|_v+P_j\lambda,\\
 \log|\beta_{j,b(w)}|_w&=D\log|\textstyle\prod_lx_l|_w+T'\sum_{i>j}\log|(B_{b(w),j})_{ii}|_w-\omega(\kappa_w)\log|u_\bot|_w .
\end{align*}
Summing with multiplicities, the first terms cancel by the product formula, $\sum_vm_v=d$, and $\omega(\kappa_w)=0$ for $w\notin S$:
\[
 \Theta(\beta_j;a,b)=T'\Lambda_j+\Bigl(\sum_{v\mid\infty}m_v\omega(\kappa_v)\log|u_\top|_v+\sum_{w\in S}\omega(\kappa_w)\log|u_\bot|_w\Bigr)-dP_j\lambda .
\]
By \eqref{eq:scalebound},
\[
 \Theta(\beta_j;a,b)\ge T'\Lambda_j-(D+1)R'-10d(K+1)^2J-dP_j\lambda .
\]
Put $R=R'/d\in[0,2KJ]$ (Lemma~\ref{lem:radicalterm}) and $\Gamma=\Lambda_j/d$. Apply Lemma~\ref{lem:numerics} with $g=g_0$: $W\le g_0$ by \eqref{eq:params}, $\mathcal G_{0,2}(g_0)(H(c)+\delta_F(1))\le J$ by hypothesis, $L_a>J/k$ for all $a$ by Lemma~\ref{lem:minimalarge}, $L_1\le\dots\le L_s$ by Lemma~\ref{lem:minkowski2}, and the conditions on $k,L,s,r,K$ are those of Theorem~\ref{th:B}.

Lemma~\ref{lem:leadbound} is the hypothesis \eqref{eq:Gammahyp} of Lemma~\ref{lem:numerics}, whose conclusion multiplied by $d$ is $dJ\le T'\Lambda_j-(D+1)R'-10d(K+1)^2J-dP_j\lambda\le\Theta(\beta_j;a,b)$.
\end{proof}

\subsection{Statements used from Sections~\ref{sec:witt}--\ref{sec:final}}\label{ss:used}
Using the notation of \S\ref{ss:data}, we state one algebraization statement and specify how the propositions of the later sections are applied.

We call the data of \S\ref{ss:data} over $F$ the \emph{number field data}. Replacing $F$ by the Witt ring $\W(S)$ of a field $S\supseteq\overline{\F}_p$, we call \emph{Witt data} a family $(x,\nu,u,\varpi,u',t,y,B,\beta)$ of elements of $\W(S)$ satisfying the identities of Lemma~\ref{lem:relations}(1)--(4) and \eqref{eq:betanone}, i.e. $\beta_{\ast,f}=x_{l_1}^{\,e'+t'[e_{l_1}\ge0]}$ (Definition~\ref{def:wittdata}(2)), for all $f\in\varphi$ and $j$, with $x_l$, $u_\bullet$, $\varpi_\bullet$, $\det M_j$, $B_{ii}$ units.

Write $\mathcal E_{j,f}$ for the entries attached to $(j,f)$: $u$, $\varpi$, $u'_{f,l}$, $t_{f,l}$, $y_{j,f}(\cdot,\cdot)$ and $(B_{f,j})_{ik}$, with $u=u_{\mathrm{real}(\kappa)}$, $\varpi=\varpi_{\mathrm{real}(\kappa)}$ for $f=(\kappa,\tau)$. The \emph{units} of a family of data are $x_l$, $u_\top,u_\bot$, $\varpi_\top$, $\det M_j$, $(B_{f,j})_{ii}$ and $J_\rho(c,x)$.

\begin{lemma}[Algebraization]\label{lem:algebraize}
Let $g\ge s+r+D+W+T+e'+t'+|\varphi|$ with $\sigma_j(k),P_j\le g$ and $\mathcal L$ of size at most $g$. Let $X_l$ $(l\le n_0)$, $N_{la}$ $(a\le s)$, $U_\top,U_\bot$, $\Pi$, $B_{j,f,ik}$ $(i\le k)$ and, for $f$ of kind $1$, $Z_{j,f,i}$ be variables, and let $\iota$ be the set of these variables. Put $\mu=\{\ast\}\sqcup\{0,\dots,s\}$.

Then $|\iota|\le(|\varphi|+1)(n_0+2)^3$, and there is a system $\mathcal A=(D_{\mathcal A},z,\beta,\rho)$ of polynomials in $\Z[\gamma,\iota]$ of size at most $(g+2)^{20}$ indexed by $j\in\mu$, $f\in\varphi$, with $z^{\mathcal A}_{\ast,f,\cdot}=z^{\mathcal A}_{0,f,\cdot}$, such that:
\begin{enumerate}
\item for every commutative ring $R$, every $(c,\xi)\in R^\gamma\times R^\iota$ and $E\in R$ with $D_{\mathcal A}(c,\xi)E=1$, the elements $x=\xi_X$, $\nu=\xi_N$, $u_\bullet=\xi_{U_\bullet}$, $\varpi_\top=\xi_\Pi$, $\varpi_\bot=1$, $u'_{f,l}=Ez_{u',f,l}(c,\xi),\dots$, $\beta_{j,f}=E\beta^{\mathcal A}_{j,f}(c,\xi)$ $(j\in\mu)$ satisfy Lemma~\ref{lem:relations}(1)--(4) and $\beta_{\ast,f}=x_{l_1}^{\,e'+t'[e_{l_1}\ge0]}$; their units are invertible with inverses of the form $E\cdot P(c,\xi)$, $P$ of size at most $(g+2)^{20}$; and $\rho^{\mathcal A}(c,\xi)$ is the vector of values $\rho_i(c,x)$ and $\sum_l\partial_l\rho_i(c,x)\,x_l\nu_{la}$;
\item for every field $F$ and data over $F$ satisfying Lemma~\ref{lem:relations}(1)--(4) with nonzero units, the vector $\xi$ of the entries $x_l$, $\nu_{la}$, $u_\bullet$, $\varpi_\top$, $(B_{f,j})_{ik}$ $(i\le k)$, $y_{j,f}(\ast,i)$ satisfies $D_{\mathcal A}(c,\xi)\ne0$, $\beta_{j,f}=\beta^{\mathcal A}_{j,f}(c,\xi)/D_{\mathcal A}(c,\xi)$, every entry of $\mathcal E_{j,f}$ equals $z^{\mathcal A}_{j,f,i}(c,\xi)/D_{\mathcal A}(c,\xi)$ for the corresponding $i$, and $\rho^{\mathcal A}(c,\xi)$ is as in (1).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Count.} $|\iota|\le n_0+n_0s+3+(s+1)|\varphi|(n_0^2+n_0)\le(|\varphi|+1)(n_0+2)^3$.

\emph{Units and the denominator.} Let $\mathfrak U$ be the list of polynomials
\[
 X_l,\quad U_\top,\ U_\bot,\quad\Pi,\quad\Delta_j=\det M_j(N),\quad B_{j,f,ii},\quad J_\rho(c,X),
\]
where $M_j(N)$ is $M_j$ with $\nu$ replaced by $N$. Put $N_g=3(g+2)^2$ and
\[
 D_{\mathcal A}=\prod_{\mathfrak u\in\mathfrak U}\mathfrak u^{N_g},\qquad \mathrm{fr}(k;a)=a\prod_{\mathfrak u\in\mathfrak U}\mathfrak u^{N_g-k(\mathfrak u)}
\]
for $a\in\Z[\gamma,\iota]$ and $k:\mathfrak U\to[0,N_g]$; thus $E\,\mathrm{fr}(k;a)=a\prod\mathfrak u^{-k(\mathfrak u)}$ whenever $D_{\mathcal A}E=1$. Here $n_0=s+r\le K$, $K^2\le l\le W$ (Lemma~\ref{lem:params}) and $s+1\le n_0$, so
\[
 \begin{gathered}
 (s+1)n_0\le n_0^2\le W,\\
 |\mathfrak U|\le n_0+s+5+(s+1)|\varphi|n_0\le2g+6+W|\varphi|\le2g+6+g^2/4\le2g^2.
 \end{gathered}
\]

\emph{The polynomials.} For $f=(\kappa,\tau)$ with $U=U_{\mathrm{real}(\kappa)}$, $\varpi=\Pi$ or $1$, $e=e(\kappa)$, $\epsilon=[\mathrm{kind}=2]$, let $\mathcal B_{j,f}$ be the upper triangular matrix of the $B_{j,f,ik}$ and $\Psi_{j,f}=U\,M_j(N)\operatorname{diag}(\varpi^{\sigma_j(k)})$. Define
\begin{align*}
 z_{u',f,l}&=\mathrm{fr}\bigl((e_l)_+\,[U];\ X_lU^{(-e_l)_+}\bigr), & z_{t,f,l}&=\mathrm{fr}\bigl([X_l]+(-e_l)_+[U];\ U^{\epsilon+(e_l)_+}\bigr),\\
 z_{y,j,f,(\ast,i)}&=\mathrm{fr}(0;Z_{j,f,i}), & \beta^{\mathcal A}_{\ast,f}&=\mathrm{fr}\bigl(0;X_{l_1}^{e'+t'[e_{l_1}\ge0]}\bigr),
\end{align*}
\begin{align*}
 z_{y,j,f,(l,i)}&=\mathrm{fr}\Bigl([U]+\sum_{i'}[B_{j,f,i'i'}];\ \bigl(\Psi_{j,f}\operatorname{adj}\mathcal B_{j,f}\bigr)_{li}-e_l\,Z_{j,f,i}\prod_{i'}B_{j,f,i'i'}\Bigr),\\
 \beta^{\mathcal A}_{j,f}&=\mathrm{fr}\Bigl(\omega(\kappa)[U]+P_j[\Pi]\,[\mathrm{real}(\kappa)=\top];\ \Bigl(\prod_lX_l\Bigr)^D\Bigl(\prod_{i>j}B_{j,f,ii}\Bigr)^{T-2y_j-1}\Bigr),
\end{align*}
and $z=\mathrm{fr}(0;\cdot)$ of $U$, $\varpi$ and $B_{j,f,ik}$ for the remaining attached entries; the exponent $T-2y_j-1$ is $\ge0$, as $2y_j+1\le(j+2)!\,(y_j+6(K+1))\le F_s(y+12(K+1))\le T$ (the first inequality of Lemma~\ref{lem:yj} and Lemma~\ref{lem:params}); here $[\mathfrak u]$ is the indicator of $\mathfrak u$ and $Z_{j,f,i}=0$ if the kind is not $1$.

Let $\rho^{\mathcal A}$ consist of $\rho_i(c,X)$ and $\sum_l\partial_l\rho_i(c,X)\,X_lN_{la}$. All exponents $k(\mathfrak u)$ are at most $\max(W+1,\ 1+n_0,\ D+2n_0W+1+g)\le N_g$.

\emph{Part (1).} If $D_{\mathcal A}E=1$, each $\mathfrak u\in\mathfrak U$ is invertible with
\[
 \mathfrak u^{-1}=E\,\mathfrak u^{N_g-1}\prod_{\mathfrak u'\ne\mathfrak u}\mathfrak u'^{N_g}.
\]
The first two formulas give Lemma~\ref{lem:relations}(1). Since $\mathcal B$ is upper triangular, $\operatorname{adj}\mathcal B\cdot\mathcal B=\det\mathcal B\cdot\mathbf 1$ and $\det\mathcal B=\prod_iB_{ii}$, so
\[
 \sum_i\bigl(u\,y(l,i)+e_l\,y(\ast,i)\bigr)B_{ik}=\frac{(\Psi\operatorname{adj}\mathcal B\,\mathcal B)_{lk}}{\det\mathcal B}=u\,\varpi^{\sigma_j(k)}(M_j)_{lk},
\]
which is \eqref{eq:tangentrel} for every $l$. (2) and (4) hold by construction, and $E\beta^{\mathcal A}_{\ast,f}=E\,\mathrm{fr}(0;X_{l_1}^{e'+t'[e_{l_1}\ge0]})=x_{l_1}^{e'+t'[e_{l_1}\ge0]}$ since $E\,\mathrm{fr}(0;a)=a$.

\emph{Part (2).} The entries of $\xi$ give $\mathfrak u(c,\xi)\ne0$ for all $\mathfrak u$, so $D_{\mathcal A}(c,\xi)\ne0$. Relations (1)--(4) determine $u'$, $t$, $y(l,\cdot)$ (for every $l$, given $y(\ast,\cdot)$) and $\beta$ uniquely from $\xi$, as $x_l,u,\varpi,\mathcal B$ are invertible; the formulas above solve them, since $E\,\mathrm{fr}(k;a)=a\prod\mathfrak u^{-k(\mathfrak u)}$ with $E=D_{\mathcal A}(c,\xi)^{-1}$.

\emph{Sizes.} We use: $\mathrm{size}(PQ)\le\mathrm{size}P+\mathrm{size}Q$, $\mathrm{size}(P+Q)\le\max+1$, $\mathrm{size}\,\partial_lP\le2\,\mathrm{size}P$, and an $n\times n$ determinant of entries of size $h$ has size at most $n(h+n)$. Each $\mathfrak u$ has size at most $3g^2$ (for $J_\rho$: $r(2g+r)$), and $|\mathfrak U|\le2g^2$ (see above), so $D_{\mathcal A}$ and every factor $\prod\mathfrak u^{N_g-k}$ have size at most $2g^2\cdot N_g\cdot3g^2\le(g+2)^8$.

The polynomials $a$ above have size at most $(g+2)^4$ (degrees at most $(D+T)n_0+g+2n_0^2$ and coefficients bounded by $|e_l|\le W\le2^g$ times $n_0!\,2^{n_0}$). Hence all polynomials, and the inverses of the units, have size at most $(g+2)^{20}$.
\end{proof}

\begin{lemma}[Heights of the data]\label{lem:dataheights}
In the situation of \S\ref{ss:data}, assume $t\,(H(c)+\delta_F(1))\le J$ with $t=\mathcal G_{0,2}(g_0)$, $\sum_lh(x_l)\le KJ$, and that every $V_{al}$ is a quotient of integral polynomials of size at most $(g_0+1)^3$ in $(c,x)$. Then $\sigma_j(k)\le t$ and $P_j\le t$ for all $j,k$, and every $x_l$, $\nu_{la}$, $u_\bullet$, $\varpi_\bullet$, every entry of $\mathcal E_{j,f}$, every $\det M_j$ and every $(B_{f,j})_{ii}$ has height at most $t\,J$.
\end{lemma}

\begin{proof}
Put $P=G_0(g_0)=(g_0+2)^{100}$. Then $P\ge1000$, $P\ge2(g_0+1)^3$, $P\ge g_0\ge W\ge T,K,n_0$, and $P^{16}\le G_0(P)\le t$; moreover $1\le H(c)\le J$ and $\delta_F(1)\le J$. We use $h(ab)\le h(a)+h(b)$, $h(a^n)=|n|h(a)$, $h(\sum_{i\le n}a_i)\le\sum_ih(a_i)+\log n$, and Lemma~\ref{lem:polyheight}(2). Successively:
\begin{enumerate}
\item $h(x_l)\le KJ\le PJ$ and $h(u_\bullet)\le(6K+1)J\le P^2J$ (Lemma~\ref{lem:scales});
\item $h(V_{al})\le2(g_0+1)^3\bigl(1+\sum h(c)+\sum h(x)\bigr)\le P\cdot2PJ\le P^3J$, hence $h(V_{al}/x_l)\le P^4J$;
\item $0<L_a\le\sum_{a',l}h(V_{a'l}/x_l)+2\delta_F(1)\le(sn_0P^4+2)J\le P^7J$ (Lemmas~\ref{lem:minkowski2}(4) and~\ref{lem:minimalarge});
\item $h(\nu_{la})\le L_a+h(u_\bot)\le P^8J$: at $v\mid\infty$, $|\nu_{la}|_v\le e^{L_a}$; at $w\nmid\infty$, $\nu_{\cdot a}=\Phi_w^{-1}z$ with $z$ integral and the entries of $\Phi_w^{-1}$ in $\{0,1\}\cup\{e_l/u_\bot\}$, so $\log^+|\nu_{la}|_w\le\log^+|u_\bot^{-1}|_w$; summing, $d\,h(\nu_{la})\le dL_a+\sum_w\log^+|u_\bot^{-1}|_w\le dL_a+d\,h(u_\bot)$;
\item $h(\varpi_\top)=\lambda\le J/(10KT)+1\le J$, and $h(\varpi_\top^{\sigma_j(k)})=\sigma_j(k)\lambda\le\max(L_k,0)+n_0^2\log2+\lambda\le P^8J$;
\item the entries of $\Phi_\kappa(u)$ lie in $\{0,1,\pm e_l/e_{i_0},u/e_{i_0}\}$, so have height at most $h(u)+2\log W\le P^3J$;
\item the entries of $M_{\kappa,j}$ are sums of $n_0$ products of these with entries of $M_j$ and a power $\varpi^{\sigma_j(k)}$, so have height at most $n_0(P^3J+P^8J)+\log n_0+P^8J\le P^{10}J$;
\item by Lemma~\ref{lem:LU} the entries of $Y_{f,j}$, $B_{f,j}$ are quotients of polynomials of size at most $(n_0+1)^2$ in the $n_0^2$ entries of $M_{\kappa,j}$, so have height at most $2(n_0+1)^2(1+n_0^2P^{10}J)\le P^{14}J$; this covers $y_{j,f}$ and $(B_{f,j})_{ik}$;
\item $\det M_j$ is a polynomial of size at most $n_0(n_0+1)$ in the entries of $\nu$, so $h(\det M_j)\le n_0(n_0+1)(1+n_0sP^8J)\le P^{12}J$;
\item $h(u'_{f,l})\le h(x_l)+|e_l|h(u)\le PJ+WP^2J\le P^4J$ and
\[
 h(t_{f,l})\le h(u)+h(u'_{f,l})\le P^5J.
\]
\end{enumerate}
All these are at most $P^{14}J\le tJ$. Finally, since $\lambda\ge J/(10KT)$ and $J\ge1$,
\[
 \sigma_j(k)\le\frac{P^7J+n_0^2}{\lambda}+1\le10KT(P^7+P^2)+1\le P^{10},\qquad P_j\le(Tn_0+1+T+3)\max_k\sigma_j(k)\le P^{13},
\]
using $y_j\le T$; both are at most $t$.
\end{proof}

Put
\[
 \Gamma_1=\mathcal G_{2^l+2,2}(D+1),\qquad X_1=s+r+D+W+T+\Gamma_1+t+(W+2)^{4K}+2^{2^L},
\]
so that $\Gamma_1$ is the bound $\mathcal G(m,D+1)$ for $e'$ in Proposition~\ref{prop:chain} with $m=2^l$, and
\[
 X_2=(X_1+2)^{20}+10(K+1)(2^{2^L}+1)W+2^{l+1}.
\]
We use Propositions~\ref{prop:auxpoly} and~\ref{prop:chain} of Section~\ref{sec:witt} and Proposition~\ref{prop:final} of Section~\ref{sec:final} with the following specialization of their parameters (left: notation there; right: notation here):
\begin{gather*}
 \text{Prop.~\ref{prop:auxpoly}:}\quad g=K,\quad \delta=2^L,\quad y=y_A,\quad l=l,\quad B=2^l,\quad |\nu|=r,\quad|\sigma|=s,\\
 \rho=\rho(c',\cdot)\ \text{(the $r$ relations of $\mathcal L$ in $X_1,\dots,X_{n_0}$, $\nu$ the last $r$ coordinates)};\\
 \text{Prop.~\ref{prop:chain}:}\quad m=2^l,\quad D=D,\quad B=2^l,\quad t'=t,\quad W,T,\vartheta\ \text{as in \eqref{eq:params}},\quad g=X_2,\quad \text{field}=\overline{\F}_p;\\
 \text{Prop.~\ref{prop:final}:}\quad g=g_*,\quad y=Y,\quad n=2^l+1,\quad L=\mathrm{len},\quad j_\cdot=\iota_*,\quad t=\xi,\quad a_j=a,\ b_j=b .
\end{gather*}
With $g=K$, $\delta=2^L$, $y=y_A$ the integers $D$, $W$, $\vartheta$ of Proposition~\ref{prop:auxpoly} are those of \eqref{eq:params}, its hypotheses are Lemma~\ref{lem:params} together with $|\iota|=n_0\le K$, $\deg\rho\le2^{2^L}$ and $2\cdot2^l\le p$, its constant is $k_0=10(K+1)(2^{2^L}+1)W\le X_2$, and item (2) remains true with $k_0$ replaced by $X_2$, since $E\le k_0\le X_2$ and $\mathcal V(k_0)\subseteq\mathcal V(X_2)$; the bound in its item (4) is $(l+K(10K+15+y_A))b=(T-1)b$. The hypotheses of Proposition~\ref{prop:chain} with $g=X_2$ are $D+1\le T$, $2(s+r)^2(D+1)<2^l$ (Lemma~\ref{lem:params}) and
\[
 2^l+s+r+W+T+2^l+t+\Gamma_1\le X_1+2^{l+1}\le X_2 ;
\]
its conclusion, for $k=g_*\ge(X_2+2)^{100}$, is the zero-estimate chain of Definition~\ref{def:zchain} with $k=g_*$ required in Proposition~\ref{prop:final}.

\subsection{Proof of Theorem~\ref{th:B}}\label{ss:proofB}
We combine \S\S\ref{ss:trivial}--\ref{ss:prox} with Propositions~\ref{prop:auxpoly}, \ref{prop:chain} and~\ref{prop:final}.

Assume the hypotheses of Theorem~\ref{th:B} and that $\mathrm{LS}(x,V,J/k)$ fails. Define \eqref{eq:params}, $\Gamma_1$, $X_1$, $X_2$ as above and
\begin{align*}
 Y&=(2^l+1)\cdot11((K+1)(D+2))^3\\
 &\quad+((W+2)^{4K}+1)\bigl((K+2)^3+5(K+2)(K+1)^2\bigr)+K(K+1),\\
 g_*&=(X_2+2)^{100}+Y .
\end{align*}

\begin{lemma}\label{lem:tower}
With the integers above and $M=M(K,k,L,s)$ from \eqref{eq:Mconst},
\begin{equation}\label{eq:towerbound}
 (g_*+2)^{(Y+2)^{10^{20}}}\le2^{2^M},\qquad (Y+2)^{10^{20}}\le2^M .
\end{equation}
\end{lemma}

\begin{proof}
Say that $a\in\N$ is \emph{$z$-small} if $a+2\le2^{2^z}$. Then: (i) if $a\le2^X$ with $X\ge1$ and $X+1\le2^z$, then $a$ is $z$-small; (ii) if $a,b$ are $z$-small then $a+b$ and $ab$ are $(z+1)$-small, since $a+b+2,\ ab+2\le(a+2)(b+2)\le2^{2^{z+1}}$; (iii) if $a$ is $z$-small and $e+2\le2^{w}$ then $a^e$ is $(z+w)$-small, since $a^e+2\le(a+2)^{e+2}\le2^{2^z(e+2)}$; (iv) $z$-small implies $z'$-small for $z'\ge z$.

By Lemma~\ref{lem:params}, $K\le l$, $10K+15\le l$ and $l\ge20$, so $2l\le2^l$, $D+5\le2^l$, $2l\le W$ and
\[
 W+2\le2^l\bigl(K(l+10K+10)+2\bigr)\le2^l\cdot2(l+1)^2\le2^{3l+1}.
\]
Let $z=163l+L+800$. Each summand of $X_1$ is $z$-small by (i):
\begin{itemize}
\item $s,r,D,T\le W\le2^{3l+1}$ and $3l+2\le2^z$;
\item $\Gamma_1\le(2^l+D+5)^{(2^l+13)^{162}}\le(2^{l+1})^{2^{162(l+1)}}=2^{(l+1)2^{162(l+1)}}$ by \eqref{eq:Giter}, and $(l+1)2^{162(l+1)}+1\le2^{163(l+1)}\le2^z$;
\item $t=\mathcal G_{0,2}(g_0)\le(W+2^{2^L}+2)^{11^{162}}\le2^{(3l+1+2^L)2^{648}}$, and $(3l+1+2^L)2^{648}+1\le2^{3l+L+651}\le2^z$;
\item $(W+2)^{4K}\le2^{(3l+1)4K}$ and $(3l+1)4K+1\le12l^2+4l+1\le32(l+1)^2\le2^{2l+5}\le2^z$;
\item $2^{2^L}$ with $2^L+1\le2^{L+1}$.
\end{itemize}
By (ii) applied eight times, $X_1$ is $(z+8)$-small, $X_1+2$ is $(z+9)$-small, and by (iii) with $20+2\le2^5$, $(X_1+2)^{20}$ is $(z+14)$-small. The terms $10$, $K+1\le W$, $2^{2^L}+1$, $W$, $2^l$ are $z$-small, so $10(K+1)(2^{2^L}+1)W$ is $(z+3)$-small and $X_2$ is $(z+16)$-small, hence $(z+17)$-small by (iv). Then $(X_2+2)^{100}$ is $(z+25)$-small by (iii) with $102\le2^7$.

For $Y$: with $K+1\le2^K$, $K+2\le2^{K+1}$, $2^l+1\le2^{l+1}$ and $(K+1)(D+2)\le2^{K+l}$,
\[
 \begin{gathered}
 (2^l+1)\cdot11((K+1)(D+2))^3\le2^{4l+3K+5},\\
 ((W+2)^{4K}+1)\bigl((K+2)^3+5(K+2)(K+1)^2\bigr)\le2^{(3l+1)4K+1}\cdot2^{3K+6},
 \end{gathered}
\]
and $K(K+1)\le2^{2K}$; all three are at most $2^{12Kl+7K+7}$, so
\[
 Y+2\le2^{12Kl+7K+9}.
\]
Since $12Kl+7K+10\le32(l+1)^2\le2^{2l+5}\le2^z$, $Y$ is $z$-small, and $g_*=(X_2+2)^{100}+Y$ is $(z+26)$-small, i.e. $g_*+2\le2^{2^{z+26}}$. Therefore
\[
 (g_*+2)^{(Y+2)^{10^{20}}}\le2^{2^{z+26}\cdot2^{(12Kl+7K+9)10^{20}}}=2^{2^{z+26+(12Kl+7K+9)10^{20}}} .
\]
It remains to show $z+26+(12Kl+7K+9)10^{20}\le M$, which also gives the second inequality. Put $q=k(K+1)^6F_s(L+1)$ and $R_q=(K+1)q$, so $M=10^{25}R_q$. From $y_A\le42(K+1)^2(L+1)$ we get $l\le3360q$, hence $Kl\le3360R_q$, $l\le3360R_q$, and $L+1\le q\le R_q$, $K+1\le R_q$. Thus
\[
 163l+L+826+(12Kl+7K+9)10^{20}\le\bigl(163\cdot3360+1+826+(12\cdot3360+16)10^{20}\bigr)R_q\le10^{25}R_q=M. \qedhere
\]
\end{proof}

\emph{Step 0: the threshold.} Let $\Gamma_3(y)=(y+2)^{10^{20}}$ be the function of Proposition~\ref{prop:final}. Lemma~\ref{lem:tower} gives \eqref{eq:towerbound}, i.e. $(g_*+2)^{\Gamma_3(Y)}\le2^{2^M}$ and $\Gamma_3(Y)\le2^M$. Since $\delta_F(B)$ is nondecreasing in $B$ and $\delta_F(1)\le\delta_F(2^M)$, \eqref{eq:Bhyp} gives
\begin{equation}\label{eq:Jlarge}
 (g_*+2)^{\Gamma_3(Y)}\bigl(H(c)+\delta_F(\Gamma_3(Y))\bigr)\le J,\qquad t\,\bigl(H(c)+\delta_F(1)\bigr)\le J .
\end{equation}
In particular $100(K+1)(W+1)^2\delta_F(1)\le J$.

\emph{Step 1: number field data.} By Definition~\ref{def:admissible}(2), $V_{ij}=\delta_{ij}$ $(j\le s)$, and the entries $V_{i,s+j}$ solve the linear system with matrix $(\partial\rho_{i'}/\partial X_{s+j}(c,x))_{i',j\le r}$, of determinant $J_\rho(c,x)\ne0$. A derivative of a polynomial of size at most $2^{2^L}$ has size at most $2\cdot2^{2^L}$, and an $r\times r$ determinant of polynomials of size at most $g'$ has size at most $r(g'+r)$ (degree $\le rg'$, $\ell^1$-norm $\le r!\,2^{rg'}\le2^{r^2+rg'}$).

By Cramer's rule, with $r\le K\le W\le g_0$ and $2\cdot2^{2^L}\le2g_0$, every $V_{al}$ is a quotient of integral polynomials in $(c,x)$ of size at most
\[
 r\bigl(2\cdot2^{2^L}+r\bigr)\le3g_0^2\le(g_0+1)^3 ,
\]
with denominator $J_\rho(c,x)\ne0$ or $1$. Since $g_0\ge2^{2^L}\ge2^L\ge k$ and $g_0\ge W\ge K\ge n_0$, Lemma~\ref{lem:largecoord} with $g=g_0$ gives $l_1$. Lemma~\ref{lem:scales} gives the scales and shapes, Lemma~\ref{lem:locallattice} and Lemma~\ref{lem:minkowski2} (whose hypothesis holds: $aV=0$ implies $a=(aV)_{[s]}=0$) the basis $\nu$, and Lemma~\ref{lem:minimalarge} gives $L_a>J/k$.

Take $e'\le \Gamma_1$ from Proposition~\ref{prop:chain} and $t'=t$. \S\ref{ss:data} gives $\varphi$ with $|\varphi|\le(W+2)^{4K}$, the data and the choices $a,b$; Lemma~\ref{lem:relations} gives their identities and Lemma~\ref{lem:localbounds} the local bounds. Proposition~\ref{prop:prox}, whose hypotheses are the assumed failure of $\mathrm{LS}(x,V,J/k)$ and the second inequality of \eqref{eq:Jlarge}, gives
\begin{equation}\label{eq:proxall}
 dJ\le\Theta(\beta_j;a,b)\qquad(j=\ast\ \text{or}\ j_1\le j\le s).
\end{equation}

\emph{Step 2: algebraization.} Lemma~\ref{lem:algebraize} with $g=X_1$ (note $X_1\ge s+r+D+W+T+\Gamma_1+t+|\varphi|$ and $\sigma_j(k),P_j\le t$ by Lemma~\ref{lem:dataheights}) gives $\mathcal A$ over $\iota$ of size at most $(X_1+2)^{20}\le g_*$, and its part (2), applied to the number field data (whose units are nonzero, $J_\rho(c,x)\ne0$ by Definition~\ref{def:admissible}), gives $\xi\in F^\iota$ with $D_{\mathcal A}(c,\xi)\ne0$, $h(\xi_i)\le tJ\le g_*J$ (Lemma~\ref{lem:dataheights}), $\beta_{j,f}=\beta^{\mathcal A}_{j,f}(c,\xi)/D_{\mathcal A}(c,\xi)$, local entries $z^{\mathcal A}/D_{\mathcal A}$ bounded by $1$ at the chosen $f$ (Lemma~\ref{lem:localbounds}), and $\rho^{\mathcal A}(c,\xi)=0$ (Lemma~\ref{lem:relations}(5)).

Moreover $\beta_{j,f}\ne0$: $\beta_\ast$ is a power of $x_{l_1}\ne0$, and $\beta_{j,f}$ is a product of the nonzero $x_l$, $B_{ii}$, $u$, $\varpi$.

\emph{Step 3: characteristic $p$.} Let $p>g_*$ and $c'\in\W(\overline{\F}_p)^\gamma$. The infinite field of characteristic $p$ in Proposition~\ref{prop:chain} is $\overline{\F}_p$, so $\rho(c',\cdot)$ has coefficients in $\W(\overline{\F}_p)$. Given a field $S\supseteq\overline{\F}_p$, a Witt point $\xi\in\W(S)^\iota$ and $E$ with $D_{\mathcal A}(c',\xi)E=1$, Lemma~\ref{lem:algebraize}(1) gives Witt data.

Proposition~\ref{prop:auxpoly} applied to $\rho(c',\cdot)$, whose degree is at most $2^{2^L}$, gives $Q$; the hypotheses hold by Lemma~\ref{lem:params} and $2\cdot2^l<p$. Every entry of the Witt data has the form $E\cdot P(c',\xi)$ with $\deg P\le(X_1+2)^{20}$, hence weight at most $1+(X_1+2)^{20}\le X_2$ over $w=(E,\xi)$ (Proposition~\ref{prop:weights}), since $c'$ is constant; this $w$ is the $w$ of Proposition~\ref{prop:chain}.

The plan $(j_1,\pi_j,\sigma_j,y_j,P_j,l_1,(\kappa_f)_{f\in\varphi})$ of \S\ref{ss:data} is admissible for $(W,T,\vartheta,X_2)$ (Definition~\ref{def:wittplan}):
\begin{itemize}
\item $1\le j_1=\max\bigl(1,\#\{a\le s:L_a<2KJ\}\bigr)\le s$, and $rT+3\le\vartheta+y=\vartheta+y_s$ (Lemma~\ref{lem:params});
\item every $\kappa_f$ is $W$-bounded (Lemma~\ref{lem:scales}); for kind $1$, $0<|e_{i_0}|\le W<p$ since $p>g_*>W$, so $e_{i_0}\ne0$ and $p\nmid e_{i_0}$;
\item $\sigma_j(k),P_j\le t\le X_2$ (Lemma~\ref{lem:dataheights});
\item for $j_1<j\le s$, $P_j\ge T\Sigma_j+\mu_j+y_j\sigma_j(j)-y_{j-1}\sigma_j(j)$ by the definition of $P_j$;
\item for $j=j_1$ take $a=\sigma_{j_1}(1)$: then $P_{j_1}\ge T\Sigma_{j_1}+\mu_{j_1}+(y_{j_1}+3)a-Ta$, and $a\le\sigma_{j_1}(k)$ for $k\le j_1$ because $L_1\le L_k$ (Lemma~\ref{lem:minkowski2}) and $\sigma_{j_1}(k)$ is nondecreasing in $L_k$ for $k\le j_1\le s$.
\end{itemize}
Proposition~\ref{prop:chain}, specialized as in \S\ref{ss:used} with $k=g_*\ge(X_2+2)^{100}$, gives the chain of Definition~\ref{def:zchain} of length $\mathrm{len}$ along $\iota_*$, whose values are $\ast$ or $\ge j_1$.

\emph{Step 4: contradiction.} Apply Proposition~\ref{prop:final} with the specialization of \S\ref{ss:used}. The size condition holds since
\[
 2^l+1+\mathrm{len}+|\iota|+r(s+1)+(s+2)(|\varphi|+1)\bigl(|\zeta|+1\bigr)\le Y,
\]
using $\mathrm{len}\le10(2^l+1)((n_0+1)(D+2))^3$, $|\iota|\le((W+2)^{4K}+1)(K+2)^3$, $|\varphi|\le(W+2)^{4K}$ and $|\zeta|+1\le5(K+1)^2$. Moreover $|\gamma|\le2^{2^L}\le X_1\le g_*$, as $\mathcal L$ has size at most $2^{2^L}$, and $Y\le g_*$. The height condition is \eqref{eq:Jlarge}, the hypotheses on $\xi$ are Step 2, and the chain is Step 3. Proposition~\ref{prop:final} gives $i<\mathrm{len}$ with $dJ>\Theta(\beta_{\iota_*(i)};a,b)$, contrary to \eqref{eq:proxall}. Hence $\mathrm{LS}(x,V,J/k)$ holds. \qed

\begin{remark}
The radical enters only through $R'$ in \eqref{eq:scalebound} and Lemma~\ref{lem:leadbound}: the kind $1$ places contribute $-R'$ to $\log|\det\Phi_w|$, which is compensated in $\Lambda_j$, and $(D+1)R'$ to the scale term. Both contributions are absorbed in Lemma~\ref{lem:numerics} through the term $-(D+1)R$, with $0\le R\le2KJ$ by Lemma~\ref{lem:radicalterm}.
\end{remark}

\clearpage
\paperpart{Witt coordinates and vanishing}\label{part:witt}
\medskip\noindent The index of vanishing is measured in Witt coordinates. The weighted filtration controls the changes of variables in the auxiliary polynomial construction and the degrees in the resulting chain.

\section{Witt coordinates and the auxiliary polynomial}\label{sec:witt}
\sectionopening{We develop the algebra in characteristic $p$ that replaces derivatives and Siegel's lemma in the proof of Theorem~\ref{th:B}. We prove that the natural weight filtrations on Witt vectors are multiplicative (\S\ref{ss:wittfilt}), that Witt-linear changes of variables do not lower the index (\S\ref{ss:wittchange}), an inverse function theorem for power series and for Witt coordinates (\S\S\ref{ss:formalinv}--\ref{ss:wittinv}), and a counting lemma (\S\ref{ss:count}). From these we construct the auxiliary polynomial (Proposition~\ref{prop:auxpoly}, \S\ref{ss:aux}). Finally we state the Nullstellensatz chain in characteristic $p$ (Proposition~\ref{prop:chain}, \S\ref{ss:chain}), which Sections~\ref{sec:nf} and~\ref{sec:final} use. The prime $p$ and the Witt point are supplied by Section~\ref{sec:primes}.}

\subsection{Witt coordinates and weights}\label{ss:wittfilt}
We fix the coordinate rings, the spaces $\mathcal V(\gamma)$, $\mathcal O_x(\gamma)$, $\mathcal R_k(r)$ and the map $\theta$ used in Sections~\ref{sec:witt}--\ref{sec:final}, and prove that the weight filtrations are multiplicative.

Fix a prime $p$, a field $K$ of characteristic $p$, a Witt length $n\ge1$ and put $b=p^{n-1}$. For a finite set $\iota$ let $\mathcal P_\iota=K[X_{l,h}:l\in\iota,\ 0\le h<n]$ and $\mathbf X_l=(X_{l,0},\dots,X_{l,n-1},0,\dots)\in\W(\mathcal P_\iota)$. For $\omega:\iota\to\R$ the weight of $X_{l,h}$ is $\operatorname{wt}_\omega(X_{l,h})=\omega_lp^{h+1-n}$; $\mathcal V_\omega(\gamma)$ is the span of the monomials of $\omega$-weight at most $\gamma$, $\mathcal V(\gamma)=\mathcal V_{\mathbf 1}(\gamma)$ (so $\mathcal V(\gamma)=0$ for $\gamma<0$) and $\mathcal V^{\ge}(1)$ is the span of the monomials of weight at least $1$. Then
\begin{equation}\label{eq:Vmult}
 \mathcal V_\omega(\gamma)\,\mathcal V_\omega(\gamma')\subseteq\mathcal V_\omega(\gamma+\gamma'),\qquad
 0\le\omega\le t_0\ \Longrightarrow\ \mathcal V(\gamma)\subseteq\mathcal V_\omega(t_0\gamma).
\end{equation}
Let $S$ be a commutative $K$-algebra. For $x\in\W(S)^\iota$ let $\operatorname{ev}_x:\mathcal P_\iota\to S$, $X_{l,h}\mapsto x_{l,h}$, and put
\[
 \mathcal O_x(\gamma)=\operatorname{ev}_x\mathcal V(\gamma),\qquad
 \mathcal R_k(r)=\operatorname{ev}_r\bigl(\mathcal V^{\ge}(1)\cap\mathcal V(k)\bigr)\quad(r\in\W(S)^\kappa).
\]
Thus $\mathcal O_x(\gamma)\mathcal O_x(\gamma')\subseteq\mathcal O_x(\gamma+\gamma')$, $1\in\mathcal O_x(0)$, $\mathcal O_x(\gamma)=0$ for $\gamma<0$, and $\mathcal R_k(0)=0$ because every monomial of weight at least $1$ is nonconstant. Let
\[
 \theta:\W(S)\to S,\qquad \theta(w)=w_0^{\,b},
\]
a ring homomorphism since $S$ has characteristic $p$.

For an exponent vector $I=(I_{l,h})$ put
\[
 \operatorname{wt}_l(I)=\sum_hI_{l,h}\,p^h,\qquad |I|=\frac1b\sum_l\operatorname{wt}_l(I),\qquad \lambda(I)=\sum_{l,h}h\,p^h\,I_{l,h},
\]
\[
 \operatorname{ind}_\Gamma(I)=\sum_{l,h}I_{l,h}\,p^h(\Gamma-2h).
\]
Thus $|I|$ is the weight of $X^I$, $\operatorname{wt}_l(I)/b$ its weight in the variable $l$, $\lambda(I)$ its \emph{level weight} and $\operatorname{ind}_\Gamma(I)$ its \emph{index}. For a ring $S\supseteq K$, $x\in\W(S)^\iota$, a matrix $\nu\in\W(S)^{\iota\times\kappa}$ and $Q\in\mathcal P_\iota$ let
\[
 Q(x+\nu\mathbf Y)\in S[Y_{k,h}:k\in\kappa,\ h<n]
\]
be the value of $Q$ at the Witt vectors $x_l+\sum_k\nu_{lk}\mathbf Y_k$ (Witt arithmetic, $\mathbf Y_k$ generic). For $\nu=1$ we write $Q(x+\mathbf Y)=\sum_I(D_IQ)(x)Y^I$; the coefficients $D_IQ$ replace the Hasse derivatives. For an index parameter $\Gamma\in\N$, fixed in each application and stated in each result below, we say that $Q$ \emph{vanishes to index $\vartheta$ at $x$ modulo} a $K$-subspace $\mathfrak B\subseteq S$ if $(D_IQ)(x)\in\mathfrak B$ for all $I$ with $\operatorname{ind}_\Gamma(I)<\vartheta b$.

Let $S$ be a ring of characteristic $p$ and $(F_d)_{d\in\Z}$ an increasing family of additive subgroups of $S$ with $1\in F_0$ and $F_dF_{d'}\subseteq F_{d+d'}$.

\begin{lemma}\label{lem:wittfilt}
Let $\alpha\in\N$ and, for $\gamma\in\Z$,
\[
 \mathcal W^\alpha_\gamma=\{a\in\W(S):\ a_h\in F_{(\gamma+\alpha h)p^h}\ (0\le h<n)\}.
\]
\begin{enumerate}
\item $\mathcal W^\alpha_\gamma$ is an additive subgroup, $\mathcal W^\alpha_\gamma\subseteq\mathcal W^\alpha_{\gamma'}$ for $\gamma\le\gamma'$, $1\in\mathcal W^\alpha_0$ and $\mathcal W^\alpha_\gamma\mathcal W^\alpha_\delta\subseteq\mathcal W^\alpha_{\gamma+\delta}$.
\item If $a_h\in F_{\gamma p^h}$ for all $h$, then $a\in\mathcal W^\alpha_\gamma$; if moreover $a_0=0$, then $a\in\mathcal W^\alpha_{\gamma-\alpha}$.
\item If $a^{(1)},\dots,a^{(N)}\in\mathcal W^\alpha_\gamma$ and $1\le h<n$, then
\[
 \Bigl(\sum_ia^{(i)}\Bigr)_h-\sum_ia^{(i)}_h\in F_{(\gamma-\alpha+\alpha h)p^h}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The case $\alpha=0$ for sums.} The $h$-th Witt addition polynomial $S_h(X_0,\dots,X_h;Y_0,\dots,Y_h)$ has integer coefficients and is isobaric of weight $p^h$ when $X_i,Y_i$ have weight $p^i$, by the ghost identities $\sum_ip^iS_i^{p^{h-i}}=\sum_ip^i(X_i^{p^{h-i}}+Y_i^{p^{h-i}})$.

A monomial $\prod_iX_i^{u_i}Y_i^{v_i}$ with $\sum_i(u_i+v_i)p^i=p^h$, evaluated at $a,a'$ with $a_i,a'_i\in F_{\gamma p^i}$, lies in $F_{\gamma\sum_i(u_i+v_i)p^i}=F_{\gamma p^h}$, as $F_dF_{d'}\subseteq F_{d+d'}$; as $F_{\gamma p^h}$ is an additive subgroup, $(a+a')_h\in F_{\gamma p^h}$.

For negation, the $h$-th Witt negation polynomial $N_h(X_0,\dots,X_h)$ has integer coefficients and is determined by $\sum_{i\le h}p^iN_i^{p^{h-i}}=-\sum_{i\le h}p^iX_i^{p^{h-i}}$, i.e.
\[
 p^hN_h=-\sum_{i\le h}p^iX_i^{p^{h-i}}-\sum_{i<h}p^iN_i^{p^{h-i}} ;
\]
by induction on $h$, $N_i$ is isobaric of weight $p^i$ $(i<h)$, so every term on the right is isobaric of weight $p^h$, and so is $N_h$. A monomial $\prod_iX_i^{u_i}$ with $\sum_iu_ip^i=p^h$, evaluated at $a$, lies in $F_{\gamma p^h}$; so $(-a)_h\in F_{\gamma p^h}$.

\emph{Sums.} Let $a,a'\in\mathcal W^\alpha_\gamma$ and $h<n$. For $i\le h$ we have $(\gamma+\alpha i)p^i\le(\gamma+\alpha h)p^i$, so the case $\alpha=0$ with $\gamma+\alpha h$ gives $(a+a')_h,(-a)_h\in F_{(\gamma+\alpha h)p^h}$.

\emph{Item 3.} If $y_i=0$ for $i<h$, then
\begin{equation}\label{eq:addhigh}
 (z+y)_i=z_i\quad(i<h),\qquad(z+y)_h=z_h+y_h,
\end{equation}
since $S_h-X_h-Y_h$ involves only coordinates of index $<h$ and vanishes at $Y_{<h}=0$. Let
\[
 a^{<h}=(a_0,\dots,a_{h-1},0,\dots),\qquad a^{\ge h}=(0,\dots,0,a_h,a_{h+1},\dots).
\]
Coordinate $h$ of a sum depends only on the coordinates $\le h$ of the summands, and $a^{<h}+a^{\ge h}$ agrees with $a$ in the coordinates $\le h$ by \eqref{eq:addhigh}. Applying \eqref{eq:addhigh} to $a^{\ge h}+a'^{\ge h}$ and then to $(a^{<h}+a'^{<h})+(a^{\ge h}+a'^{\ge h})$ gives
\[
 (a+a')_h-a_h-a'_h=\bigl(a^{<h}+a'^{<h}\bigr)_h .
\]
The summands on the right have coordinate $h$ equal to $0$ and coordinates $a_i,a'_i\in F_{(\gamma+\alpha i)p^i}\subseteq F_{(\gamma-\alpha+\alpha h)p^i}$ for $i\le h-1$, so the case $\alpha=0$ with $\gamma-\alpha+\alpha h$ applies. Induction on $N$, using that $\sum_{i<N}a^{(i)}\in\mathcal W^\alpha_\gamma$, gives item~3.

\emph{Item 2.} $(\gamma+\alpha h)p^h\ge\gamma p^h$, and $(\gamma-\alpha+\alpha h)p^h\ge\gamma p^h$ for $h\ge1$.

\emph{Products.} Let $V$ be the Verschiebung, $\mathrm{Fr}$ the Frobenius and $[\cdot]$ the Teichm\"uller map. Modulo $V^n\W(S)$ we have $a\equiv\sum_{i<n}V^i[a_i]$. Since $S$ has characteristic $p$, $V(w)\,w'=V(w\,\mathrm{Fr}\,w')$ and $\mathrm{Fr}[t]=[t^p]$, whence
\begin{equation}\label{eq:VV}
 V^i[s]\cdot V^k[t]=V^{i+k}\bigl[s^{p^k}t^{p^i}\bigr].
\end{equation}
If $a\in\mathcal W^\alpha_\gamma$ and $a'\in\mathcal W^\alpha_\delta$, then
\[
 a_i^{p^k}a_k'^{p^i}\in F_{(\gamma+\alpha i)p^{i+k}+(\delta+\alpha k)p^{i+k}}=F_{(\gamma+\delta+\alpha(i+k))p^{i+k}},
\]
so each product \eqref{eq:VV} lies in $\mathcal W^\alpha_{\gamma+\delta}$. Summing and using that membership depends only on the coordinates of index $<n$ gives $aa'\in\mathcal W^\alpha_{\gamma+\delta}$. Finally $1=[1]\in\mathcal W^\alpha_0$.
\end{proof}

The proof uses only that each $F_d$ is an additive subgroup, $(F_d)$ is increasing, $1\in F_0$, $F_dF_{d'}\subseteq F_{d+d'}$, the isobaric property of the addition and negation polynomials, and \eqref{eq:VV} (valid as $\operatorname{char}S=p$). Hence Lemma~\ref{lem:wittfilt} holds verbatim for families $(F_d)_{d\in\R}$ indexed by real numbers and for real $\gamma,\delta$; it is applied in this form with $F_d=\mathcal V_\omega(d\,p^{1-n})$ for real weights $\omega$.

Let $S\supseteq K$ be a $K$-algebra and $x\in\W(S)^\eta$. A Witt vector $a\in\W(S)$ has \emph{weight at most $c$ over $x$} if $a_h\in\mathcal O_x(c\,p^{h+1-n})$ for $h<n$.

\begin{proposition}\label{prop:weights}
\begin{enumerate}
\item $\mathcal O_x(\gamma)$ increases with $\gamma$, $1\in\mathcal O_x(0)$ and $\mathcal O_x(\gamma)\mathcal O_x(\gamma')\subseteq\mathcal O_x(\gamma+\gamma')$.
\item Each $x_l$ has weight at most $1$ over $x$, and each $N\in\Z$ and each $w\in\W(K)$ has weight $0$.
\item If $a,a'$ have weight at most $c$ and $c'$ over $x$ $(c,c'\in\N)$, then $a\pm a'$ has weight at most $\max(c,c')$ and $aa'$ weight at most $c+c'$.
\item If every coordinate vector $y_{l'}$ of $y\in\W(S)^{\eta'}$ has weight at most $c$ over $x$ $(c\in\N)$, then $\mathcal O_y(\gamma)\subseteq\mathcal O_x(c\gamma)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Monomials multiply and weights add. (2) $x_{l,h}$ is a monomial of weight $p^{h+1-n}$; the coordinates of $N$ lie in $\F_p\subseteq K$, those of $w$ lie in $K$, and $K=\operatorname{ev}_x(K\cdot1)\subseteq\mathcal O_x(0)$. (3) Put $F_d=\mathcal O_x(d/p^{n-1})$; weight at most $c$ means $a\in\mathcal W^0_c$, and Lemma~\ref{lem:wittfilt} with $\alpha=0$ applies. (4) A monomial $\prod y_{l',h}^{d_{l',h}}$ with $\sum d_{l',h}p^{h+1-n}\le\gamma$ is a product of elements of $\mathcal O_x(c\,p^{h+1-n})$, hence lies in $\mathcal O_x(c\gamma)$ by (1).
\end{proof}

\begin{proposition}\label{prop:filtSY}
Let $\Phi:\Z\to\{K\text{-subspaces of }S\}$ be increasing with $1\in\Phi(0)$ and $\Phi(a)\Phi(a')\subseteq\Phi(a+a')$, and let $\omega$ be an integer weight on the coordinates $Y_{k,h}$, extended additively to exponent vectors. For $\gamma\in\Z$ and $\mathbf a\in\W(S[Y])$ write $N_\gamma(\mathbf a)$ if
\[
 \operatorname{coeff}_{Y^I}(\mathbf a_h)\in\Phi\bigl(\omega(I)-p^h(\gamma-2h)\bigr)\qquad(h<n,\ \text{all }I).
\]
Then $N_\gamma$ is closed under sums and negatives, $N_\gamma(\mathbf a)\wedge N_{\gamma'}(\mathbf a')\Rightarrow N_{\gamma+\gamma'}(\mathbf a\mathbf a')$, and if $N_{\gamma_l}(\boldsymbol\eta_l)$ for $\boldsymbol\eta\in\W(S[Y])^\iota$, then for every monomial $Z^{I'}$ in the coordinates of $\iota$ Witt variables
\[
 \operatorname{coeff}_{Y^I}\bigl(Z^{I'}(\boldsymbol\eta)\bigr)\in\Phi\Bigl(\omega(I)-\sum_{l,h}I'_{l,h}\,p^h(\gamma_l-2h)\Bigr).
\]
\end{proposition}

\begin{proof}
Let $F_d\subseteq S[Y]$ consist of the $f$ with $\operatorname{coeff}_If\in\Phi(\omega(I)+d)$ for all $I$. Since $\operatorname{coeff}_I(ff')=\sum_{I_1+I_2=I}f_{I_1}f'_{I_2}$ and $\omega$ is additive, $F_dF_{d'}\subseteq F_{d+d'}$; also $1\in F_0$ and $F_d$ increases. Now $N_\gamma(\mathbf a)$ means $\mathbf a_h\in F_{(-\gamma+2h)p^h}$, i.e.\ $\mathbf a\in\mathcal W^2_{-\gamma}$.

Lemma~\ref{lem:wittfilt}(1) gives the ring properties. For the monomial, $(\boldsymbol\eta_l)_h\in F_{-(\gamma_l-2h)p^h}$, and the product of the powers lies in $F_d$ with $d=-\sum I'_{l,h}p^h(\gamma_l-2h)$.
\end{proof}

\subsection{Change of variables and the index}\label{ss:wittchange}
Using the notation of \S\ref{ss:wittfilt}, we show that a Witt-linear change of variables raises the index by twice the level weight of the matrix coordinates. This replaces the chain rule for the index of Bombieri and Vojta~\cite{Vojta}.

\begin{proposition}\label{prop:change}
Let $2(n-1)\le\Gamma$ and let $\kappa,\mu$ be finite. There are polynomials $M(I',I)\in K[A_{(i,k),h}]$ in the coordinates of a $\kappa\times\mu$ matrix of Witt vectors, indexed by exponent vectors $I'$ on $\kappa$ and $I$ on $\mu$, with the following properties.
\begin{enumerate}
\item Every monomial $A^{\mathbf b}$ of $M(I',I)$ satisfies
\[
 \sum_k\operatorname{wt}_{(i,k)}(\mathbf b)=\operatorname{wt}_i(I'),\qquad \sum_i\operatorname{wt}_{(i,k)}(\mathbf b)=\operatorname{wt}_k(I),\qquad
 \operatorname{ind}_\Gamma(I')+2\lambda(\mathbf b)\le\operatorname{ind}_\Gamma(I).
\]
\item For every $K$-algebra $S$, $a\in\W(S)^{\kappa\times\mu}$, $x\in\W(S)^\iota$, $\nu\in\W(S)^{\iota\times\kappa}$ and $Q\in\mathcal P_\iota$,
\[
 \operatorname{coeff}_{Z^I}Q(x+\nu a\mathbf Z)=\sum_{I'}\operatorname{coeff}_{Y^{I'}}Q(x+\nu\mathbf Y)\cdot M(I',I)(a),
\]
and the same holds with $\iota=\kappa$, $\nu=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put
\[
 \mathbf r_i=\sum_kA_{ik}\mathbf Z_k,\qquad M(I',I)=\operatorname{coeff}_{Z^I}\prod_{i,h}(\mathbf r_{i,h})^{I'_{i,h}}.
\]
Since $x_l+\sum_k\nu_{lk}\mathbf r_k=x_l+\sum_{k'}(\nu a)_{lk'}\mathbf Z_{k'}$ in $\W$, substituting $\mathbf Y_i\mapsto\mathbf r_i$ in $Q(x+\nu\mathbf Y)$ and specializing $A\mapsto a$ gives~(2).

For (1) fix $r\in\Z^\kappa$, $c\in\Z^\mu$. Grade $K[A]$ by $\deg A_{(i,k),h}=p^h(2h+r_i+c_k)$, let $\Phi(d)$ be the span of the monomials of degree at most $d$, and put $\omega(Z_{k,h})=p^h(\Gamma-2h+c_k)$. The constant Witt vector $A_{ik}$ satisfies $N_{-(r_i+c_k)}$ and $\mathbf Z_k$ satisfies $N_{\Gamma+c_k}$, so $N_{\Gamma-r_i}(\mathbf r_i)$ by Proposition~\ref{prop:filtSY}. Its monomial clause gives, for every monomial $\mathbf b$ of $M(I',I)$,
\[
 2\lambda(\mathbf b)+\sum_ir_i\Bigl(\sum_k\operatorname{wt}_{(i,k)}\mathbf b-\operatorname{wt}_iI'\Bigr)+\sum_kc_k\Bigl(\sum_i\operatorname{wt}_{(i,k)}\mathbf b-\operatorname{wt}_kI\Bigr)\le\operatorname{ind}_\Gamma(I)-\operatorname{ind}_\Gamma(I').
\]
Taking $r=\pm(\operatorname{ind}_\Gamma(I)+1)\mathbf e_{i_0}$, $c=0$, and symmetrically in $c$, forces the two equalities; then $r=c=0$ gives the inequality.
\end{proof}

\subsection{Inverse power series and grid vanishing}\label{ss:formalinv}
We record two elementary statements used in the Nullstellensatz chain (\S\ref{ss:chain}): an inverse function theorem for power series with a coefficient filtration, and a multiplicity form of the Schwartz--Zippel lemma.

\begin{proposition}\label{prop:formalinv}
Let $A$ be a commutative ring and $\Phi:\N\to\{\text{additive subgroups of }A\}$ increasing with $1\in\Phi(0)$ and $\Phi(a)\Phi(a')\subseteq\Phi(a+a')$. Let $h_i\in A[X_\iota]$ $(i\in\iota)$ with $h_i(0)=0$ and all coefficients in $\Phi(c)$, and let $B\in\Phi(c)^{\iota\times\iota}$ satisfy $B\cdot\bigl(\partial h_i/\partial X_j(0)\bigr)=1$. For every $t$ there are $g_i\in A[X_\iota]$ with $g_i(0)=0$,
\[
 \operatorname{coeff}_\alpha g_i\in\Phi(3c|\alpha|),\qquad h(g)\equiv X\equiv g(h)\pmod{\text{monomials of degree}>t}.
\]
\end{proposition}

\begin{proof}
Write $h=LX+h^{\ge2}$ with $L=(\partial h/\partial X)(0)$. Put
\[
 g^{(0)}=0,\qquad g^{(k+1)}=B\bigl(X-h^{\ge2}(g^{(k)})\bigr).
\]
We claim that $g^{(k)}$ has no constant term and $\operatorname{coeff}_\alpha g^{(k)}\in\Phi(3c|\alpha|-2c)$. The linear part $BX$ has coefficients in $\Phi(c)$. A term of $h^{\ge2}$ of degree $q\ge2$ applied to monomials of degrees $d_1,\dots,d_q$ with $\sum d_i=d$ contributes to $\Phi\bigl(c+\sum_i(3cd_i-2c)\bigr)=\Phi(c+3cd-2cq)$, and after multiplication by $B$ to
\[
 \Phi(2c+3cd-2cq)\subseteq\Phi(3cd-2c)\qquad(q\ge2).
\]
Moreover $g^{(k+1)}-g^{(k)}$ has order at least $k+1$, by induction on $k$: $g^{(1)}-g^{(0)}=BX$, and for $k\ge1$
\[
 g^{(k+1)}-g^{(k)}=-B\bigl(h^{\ge2}(g^{(k)})-h^{\ge2}(g^{(k-1)})\bigr),\qquad u^\beta-v^\beta=\sum_{m=1}^{q}u_{i_1}\cdots u_{i_{m-1}}(u_{i_m}-v_{i_m})v_{i_{m+1}}\cdots v_{i_q}
\]
for $X^\beta=X_{i_1}\cdots X_{i_q}$, $q\ge2$; with $u=g^{(k)}$, $v=g^{(k-1)}$ (no constant terms) and $u-v$ of order at least $k$, each summand has order at least $k+(q-1)\ge k+1$. From $BL=1$ we get $LB=1$. Hence $g=g^{(t+1)}$ satisfies, modulo degree $>t$,
\[
 h(g)=Lg+h^{\ge2}(g)=X-h^{\ge2}\bigl(g^{(t)}\bigr)+h^{\ge2}\bigl(g^{(t+1)}\bigr)\equiv X,
\]
since $g^{(t+1)}-g^{(t)}$ has order at least $t+1$ and $h^{\ge2}$ has order $2$. Applying the construction to $g$ and $B^{-1}=L$ with the trivial filtration gives $g'$ with $g(g')\equiv X$; then $h\equiv h(g(g'))\equiv g'$ and $g(h)\equiv g(g')\equiv X$.
\end{proof}

\begin{lemma}\label{lem:grid}
Let $K$ be a field, $A\subseteq K$ finite, $f\in K[X_1,\dots,X_r]$ with $\deg f\le d$, and $rd<|A|\,t$. If all monomials of $f(a+X)$ have degree at least $t$ for every $a\in A^r$, then $f=0$.
\end{lemma}

\begin{proof}
Induction on $r$. For $r=0$, $t\ge1$ and $f=f(0)=0$. Let $r\ge1$ and regard $f\in K(X_r)[X_1,\dots,X_{r-1}]$, still of degree at most $d$. For $a'\in A^{r-1}$ write $f(a'+X',X_r)=\sum_\beta X'^\beta g_{a',\beta}(X_r)$ and $s(a')=\min\{|\beta|:g_{a',\beta}\ne0\}$. If $s(a')<t$, then for $|\beta|=s(a')$ the polynomial $g_{a',\beta}$ vanishes to order at least $t-s(a')$ at every point of $A$, hence
\[
 d\ge\deg g_{a',\beta}\ge|A|\bigl(t-s(a')\bigr)\quad\Longrightarrow\quad s(a')\ge t':=\lceil t-d/|A|\rceil .
\]
So $f$ vanishes to order $t'$ at every point of $A^{r-1}$ over $K(X_r)$, and $(r-1)d<|A|t-d\le|A|t'$. By induction $f=0$.
\end{proof}

\subsection{The Witt inverse function theorem}\label{ss:wittinv}
We eliminate the higher Witt coordinates of a point in favour of its level-zero coordinates and the higher coordinates of its image under a polynomial map. This makes vanishing conditions in one coordinate system transportable to another (\S\ref{ss:aux}).

We write $\lambda(v)=h\,p^h$ for a higher coordinate $v=(i,h)$, $1\le h<n$, and the same $\lambda$ for exponent vectors.

\begin{lemma}\label{lem:taylorwitt}
Let $S$ be a $K$-algebra of characteristic $p$ and $(\Psi_d)_{d\in\Z}$ a family of additive subgroups of $S$ as $(F_d)$ before Lemma~\ref{lem:wittfilt}, with $K\subseteq\Psi_0$; we use $\mathcal W^\alpha_\gamma$ with respect to $(\Psi_d)$. Let $P\in\W(K)[X_1,\dots,X_s]$ have degree at most $g$, and let $\kappa,\alpha,\beta\in\N$, $0\le j$, $j+1<n$.

Let $\mathbf b\in\W(S)^s$ with $\mathbf b_{l,0}\in\Psi_\kappa$, $\mathbf b_{l,h}\in\Psi_{(\alpha h-\beta)p^h}$ for $1\le h\le j$ and $\mathbf b_{l,h}=0$ for $h>j$. Then $P(\mathbf b)_{j+1}\in\Psi_{\mu p^{j+1}}$ for every
\[
 \mu\ge\max\bigl(\kappa g+\alpha j,\ \kappa g-2\beta+\alpha(j+1)\bigr).
\]
\end{lemma}

\begin{proof}
Write $\mathbf b=\mathbf a+\mathbf h$ with $\mathbf a_l=[\mathbf b_{l,0}]$ and $\mathbf h_l=(0,\mathbf b_{l,1},\dots,\mathbf b_{l,j},0,\dots)$. Then $\mathbf a_l\in\mathcal W^0_\kappa$ and $\mathbf h_l\in\mathcal W^\alpha_{-\beta}$; the coefficients of $P$ lie in $\mathcal W^0_0$ since $K\subseteq\Psi_0$.

If $j=0$, then $\mathbf h=0$ and $P(\mathbf b)=P(\mathbf a)\in\mathcal W^0_{\kappa g}$, so $P(\mathbf b)_1\in\Psi_{\kappa gp}$. Let $j\ge1$. Taylor's formula with Hasse derivatives, valid over every commutative ring, gives
\[
 P(\mathbf a+\mathbf h)=P(\mathbf a)+\sum_l(\partial_lP)(\mathbf a)\,\mathbf h_l+\sum_{|\gamma|\ge2}(\partial^{[\gamma]}P)(\mathbf a)\,\mathbf h^\gamma .
\]
The first term lies in $\mathcal W^0_{\kappa g}$, so its coordinate $j+1$ lies in $\Psi_{\kappa gp^{j+1}}$. Each term with $|\gamma|\ge2$ lies in $\mathcal W^\alpha_{\kappa g-2\beta}$ by Lemma~\ref{lem:wittfilt}(1). For the linear terms write $c=(\partial_lP)(\mathbf a)\in\mathcal W^0_{\kappa(g-1)}$ and $\mathbf h_l=\sum_{i=1}^jV^i[\mathbf b_{l,i}]$. Since $c\,V^i[t]=V^i(\mathrm{Fr}^i(c)[t])$, the coordinate $j+1$ of this term is
\[
 c_{j+1-i}^{\,p^i}\,\mathbf b_{l,i}^{\,p^{j+1-i}}\in\Psi_{\kappa(g-1)p^{j+1}}\Psi_{(\alpha i-\beta)p^{j+1}}\subseteq\Psi_{(\kappa g+\alpha j)p^{j+1}}\qquad(i\le j).
\]
More generally, for $1\le i\le j$, $t=\mathbf b_{l,i}$ and $h<n$, as $(\mathrm{Fr}^i(c)[t])_k=c_k^{\,p^i}t^{\,p^k}$,
\[
 \bigl(V^i(\mathrm{Fr}^i(c)[t])\bigr)_h=\begin{cases}0,&h<i,\\ c_{h-i}^{\,p^i}\,t^{\,p^{h-i}}\in\Psi_{\kappa(g-1)p^{h}}\Psi_{(\alpha i-\beta)p^{h}}\subseteq\Psi_{(\kappa g+\alpha h)p^h},&i\le h,\end{cases}
\]
since $\kappa(g-1)+\alpha i-\beta\le\kappa g+\alpha h$ for $i\le h$, $\alpha,\kappa,\beta\ge0$; so $V^i(\mathrm{Fr}^i(c)[t])\in\mathcal W^\alpha_{\kappa g}$. Also $P(\mathbf a)\in\mathcal W^0_{\kappa g}\subseteq\mathcal W^\alpha_{\kappa g}$ (Lemma~\ref{lem:wittfilt}(2)) and $\mathcal W^\alpha_{\kappa g-2\beta}\subseteq\mathcal W^\alpha_{\kappa g}$ (Lemma~\ref{lem:wittfilt}(1), $\beta\ge0$).

All summands lie in $\mathcal W^\alpha_{\kappa g}$, so by Lemma~\ref{lem:wittfilt}(3) the coordinate $j+1$ of their sum differs from the sum of their coordinates by an element of $\Psi_{(\kappa g+\alpha j)p^{j+1}}$.
\end{proof}

\begin{proposition}\label{prop:wittinv}
Let $f_1,\dots,f_s\in\W(K)[X_1,\dots,X_s]$ have degree at most $g$ and let $\bar J=\det\bigl(\overline{\partial f_i/\partial X_l}\bigr)\in K[X_{1,0},\dots,X_{s,0}]$. There are polynomials
\[
 \eta_v\in K[X_{\cdot,0}][Z_{i,h}:\ i\le s,\ 1\le h<n]\qquad(v=(l,h),\ 1\le h<n)
\]
such that every monomial $Z^{\mathbf c}$ of $\eta_v$ has $\lambda(\mathbf c)\le\lambda(v)$, every coefficient of $\eta_v$ has degree at most $4(s+1)(g+1)\lambda(v)$, and for every $K$-algebra $A$ and $x\in\W(A)^s$
\begin{equation}\label{eq:wittinv}
 \bar J(x_{\cdot,0})^{2\lambda(v)}\,x_{l,h}=\eta_v\bigl(x_{\cdot,0};\ (f(x)_{i,h'})_{i,\,h'\ge1}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
If $\bar J=0$ take $\eta_v=0$. Otherwise let $A_0=K[X_{\cdot,0}]$, $\Delta=\bar J$, $\bar{\mathcal J}=\bigl(\overline{\partial f_i/\partial X_l}\bigr)$ (so $\Delta=\det\bar{\mathcal J}$), and work in $\mathcal F[Z]$, $\mathcal F=\operatorname{Frac}A_0$.

\emph{Linearization.} For $\tilde x\in\W(A)^s$ and $t\in A^s$,
\begin{equation}\label{eq:lin}
 f\bigl(\tilde x+V^{k}[t]\bigr)_{k}=f(\tilde x)_{k}+\sum_l\bigl(\overline{\partial_lf}(\tilde x_0)\bigr)^{p^{k}}t_l\qquad(k\ge1).
\end{equation}
Indeed $f(\tilde x+\mathbf u)=f(\tilde x)+\sum_l\partial_lf(\tilde x)\mathbf u_l+O(\mathbf u^2)$ with $\mathbf u=V^k[t]$ and $\mathbf u^2\in V^{2k}\W$; next $c\,V^k[t]=V^k(\mathrm{Fr}^k(c)[t])$ has coordinate $k$ equal to $c_0^{p^k}t$; and adding an element of $V^k\W$ changes coordinate $k$ additively, since $S_k-X_k-Y_k$ only involves coordinates of index $<k$.

\emph{Recursion.} Let $\tilde x^{(k)}=(X_{\cdot,0},\xi_1,\dots,\xi_{k-1},0,\dots)$ and
\[
 \xi_k=\bigl(\operatorname{adj}(\bar{\mathcal J})/\Delta\bigr)^{(p^k)}\Bigl(Z_{\cdot,k}-f\bigl(\tilde x^{(k)}\bigr)_k\Bigr),
\]
where $(\cdot)^{(p^k)}$ raises the entries to the power $p^k$. By \eqref{eq:lin} and induction on $k$, $\xi_k(x_{\cdot,0};f(x)_{\cdot,\ge1})=x_{\cdot,k}$ for every $K$-algebra $A$ and $x\in\W(A)^s$ with $\Delta(x_{\cdot,0})\in A^\times$. Indeed, assume this for all $h<k$ (no assumption for $k=1$) and put $y=(x_{\cdot,0},\dots,x_{\cdot,k-1},0,\dots)$, so that $\tilde x^{(k)}$ specializes to $y$.

By \eqref{eq:addhigh}, $x$ and $y+V^k[x_{\cdot,k}]$ agree in the coordinates $\le k$, and coordinate $k$ of $f(\cdot)$ depends only on these; so \eqref{eq:lin} with $\tilde x=y$, $t=x_{\cdot,k}$ gives
\[
 f(x)_k-f(y)_k=\bar{\mathcal J}(x_{\cdot,0})^{(p^k)}\,x_{\cdot,k},\qquad \bigl(\bar{\mathcal J}^{(p^k)}\bigr)^{-1}=\bigl(\operatorname{adj}(\bar{\mathcal J})/\Delta\bigr)^{(p^k)},
\]
the latter since $r\mapsto r^{p^k}$ is a ring endomorphism in characteristic $p$. Hence $\xi_k(x_{\cdot,0};f(x)_{\cdot,\ge1})=\bigl(\operatorname{adj}(\bar{\mathcal J})/\Delta\bigr)^{(p^k)}(x_{\cdot,0})\bigl(f(x)_k-f(y)_k\bigr)=x_{\cdot,k}$.

\emph{Bounds.} We apply Lemma~\ref{lem:taylorwitt} with $j=k-1$ $(k<n)$ and $\mathbf b=\tilde x^{(k)}$ to three filtrations of $\mathcal F[Z]$, by induction on $k$: the hypothesis on $\mathbf b_{l,h}=\xi_{l,h}$ $(1\le h\le k-1)$ is the induction hypothesis (vacuous for $k=1$), and the lemma applies with
\[
\begin{aligned}
 &\text{(a) }\mu=\max(k-1,k)=k,\qquad\text{(b) }\mu=\max\bigl(2(k-1),2k-2\bigr),\\
 &\text{(c) }\mu=\max\bigl(g+2sg(k-1),\,g-2sg+2sgk\bigr).
\end{aligned}
\]
Here $Z_{\cdot,k}\in\Psi_{kp^k}$ in (a), $Z_{\cdot,k}\in\Psi_0$ in (b) and (c), and $\Psi_d$ increases with $d$.
(a) $\Psi_d$ = span of the monomials $Z^{\mathbf c}$ with $\lambda(\mathbf c)\le d$; $\kappa=0$, $\alpha=1$, $\beta=0$. Inductively $\xi_h\in\Psi_{hp^h}$, the lemma gives $f(\tilde x^{(k)})_k\in\Psi_{kp^k}$, and $Z_{\cdot,k}\in\Psi_{kp^k}$, so $\xi_k\in\Psi_{kp^k}$.
(b) $\Psi_d=\Delta^{-d}A_0[Z]$; $\kappa=0$, $\alpha=2$, $\beta=1$. Inductively $\xi_h\in\Psi_{(2h-1)p^h}$, the lemma gives $f(\tilde x^{(k)})_k\in\Psi_{2(k-1)p^k}$, and the adjugate factor lies in $\Psi_{p^k}$; hence $\xi_k\in\Psi_{(2k-1)p^k}$.
(c) $\Psi_d$ = the set of $r$ with $\Delta^er\in A_0[Z]$ for some $e\ge0$, with all coefficients of degree at most $d+e\deg\Delta$; $\kappa=1$, $\alpha=2sg$, $\beta=sg$. Then $X_{\cdot,0}\in\Psi_1$, $\operatorname{adj}(\bar{\mathcal J})/\Delta\in\Psi_{(s-1)g}$, and inductively $\xi_h\in\Psi_{(2sgh-sg)p^h}$; the lemma gives $f(\tilde x^{(k)})_k\in\Psi_{(g+2sg(k-1))p^k}$ and hence $\xi_k\in\Psi_{(2sgk-sg)p^k}$.

Put $\eta_{(l,k)}=\Delta^{2kp^k}\xi_{l,k}$. By (b) it lies in $A_0[Z]$, by (a) its monomials satisfy $\lambda\le kp^k$, and by (c), comparing $\Delta^e\eta=\Delta^{2kp^k}(\Delta^e\xi)$ in the domain $A_0[Z]$, its coefficients have degree at most $(2sgk-sg)p^k+2kp^k\deg\Delta\le4sg\,kp^k$. Multiplying the identity $\xi_k(\dots)=x_{\cdot,k}$ by $\Delta(x_{\cdot,0})^{2kp^k}$ gives \eqref{eq:wittinv} whenever $\Delta(x_{\cdot,0})\in A^\times$.

In general, let $A_u=K[X_{l,h}]$ and $x=\mathbf X$. Then \eqref{eq:wittinv} holds in $A_u[\Delta^{-1}]$; since $\Delta(X_{\cdot,0})\ne0$ and $A_u$ is a domain, $A_u\to A_u[\Delta^{-1}]$ is injective, so \eqref{eq:wittinv} holds in $A_u$. Both sides are polynomials over $K$ in the coordinates of $x$, so the specialization $\mathbf X\mapsto x$ gives \eqref{eq:wittinv} for every $A$ and $x$.
\end{proof}

\subsection{Counting}\label{ss:count}
We prove the counting lemma used to construct the auxiliary polynomial in \S\ref{ss:aux}. Fix $s\ge1$, $n=2^l+1$, $b=p^{2^l}$, $2\cdot2^l\le p$, and consider exponent vectors $\mathbf c$ on the higher coordinates $(i,h)$, $i\le s$, $1\le h\le2^l$. Let $\zeta\in(0,1)$ with $\zeta^b=\frac12$ and
\[
 Z_\mu=\sum_{\mathbf c}\zeta^{\lambda(\mathbf c)}=\prod_{i,h}\bigl(1-\zeta^{hp^h}\bigr)^{-1},\qquad \mu(\mathcal C)=Z_\mu^{-1}\sum_{\mathbf c\in\mathcal C}\zeta^{\lambda(\mathbf c)} .
\]
Under $\mu$ the $\mathbf c_{i,h}$ are independent with $\mu(\mathbf c_{i,h}\ge q)=2^{-qhp^h/b}$.

\begin{lemma}\label{lem:tails}
For every $i$ and $y\in\N$,
\[
 \mu\bigl\{\operatorname{wt}_i(\mathbf c)>(l+y)b\bigr\}\le2^{-y},\qquad
 \mu\bigl\{\operatorname{wt}_i(\mathbf c)<(l-y-4)b\bigr\}\le e^{-4\cdot2^y}.
\]
\end{lemma}

\begin{proof}
Let $E_1,\dots,E_m$, $m=2^l$, be independent with $E_h$ exponential of rate $h\log2$, put $s_h=p^h/b$ and $\mathbf c_{i,h}=\lfloor E_h/s_h\rfloor$; this has the law above. Then
\[
 \sum_hE_h-\sum_hs_h\le\frac{\operatorname{wt}_i(\mathbf c)}b=\sum_hs_h\mathbf c_{i,h}\le\sum_hE_h,\qquad \sum_{h\le m}s_h\le\frac{1}{1-1/p}\le2 .
\]
By memorylessness, $\sum_hE_h$ has the law of the maximum of $m$ independent exponentials of rate $\log2$. The second event is empty if $l\le y+3$; in general, and for the second bound when $l\ge y+4$,
\[
 \mu\{\operatorname{wt}_i>(l+y)b\}\le m\,2^{-(l+y)}=2^{-y},\qquad
 \mu\{\operatorname{wt}_i<(l-y-4)b\}\le\bigl(1-2^{-(l-y-2)}\bigr)^{2^l}\le e^{-4\cdot2^y}. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:count}
Let $H\in\N$ with $64sH\le2^{2^y}$ and $c=l+10s+10$. There is $w_0\in\N$ such that, writing $\mathcal N(\mathcal C)=\#\{\mathbf c\in\mathcal C:\lambda(\mathbf c)\le w_0\}$,
\[
 \sum_{e\in\Z^s}\sum_{i_0\le s}\mathcal N\{\operatorname{wt}_{i_0}>(c+|e|_1)b\}+H\,\mathcal N\{\exists i:\operatorname{wt}_i<(l-y-4)b\}<\mathcal N\{\forall i:\operatorname{wt}_i\le cb\}.
\]
\end{lemma}

\begin{proof}
For every $\mathcal C$,
\[
 \sum_{w\ge0}\zeta^w\mathcal N_w(\mathcal C)=(1-\zeta)^{-1}\sum_{\mathbf c\in\mathcal C}\zeta^{\lambda(\mathbf c)}=(1-\zeta)^{-1}Z_\mu\,\mu(\mathcal C).
\]
By Lemma~\ref{lem:tails},
\begin{align*}
 \sum_e\sum_{i_0}\mu\{\operatorname{wt}_{i_0}>(c+|e|_1)b\}&\le s\,2^{-10s-10}\sum_{e\in\Z^s}2^{-|e|_1}=s\,2^{-10s-10}3^s\le\tfrac18,\\
 H\sum_i\mu\{\operatorname{wt}_i<(l-y-4)b\}&\le Hs\,e^{-4\cdot2^y}\le\tfrac1{64},\\
 \mu\{\forall i:\operatorname{wt}_i\le cb\}&\ge1-s\,2^{-10s-10}\ge\tfrac12 .
\end{align*}
If the asserted inequality failed for every $w_0$, multiplying by $\zeta^{w_0}$ and summing would give $\frac12\le\frac18+\frac1{64}$.
\end{proof}

\subsection{The auxiliary polynomial}\label{ss:aux}
We construct the auxiliary polynomial. It is the characteristic~$p$ form of Siegel's lemma: a nonzero polynomial in Witt coordinates with prescribed vanishing along $\rho=0$, controlled local forms at places of each kind, and small degree along integral lines. Section~\ref{sec:nf} applies it to the system $\rho$ of Definition~\ref{def:system}.

\begin{definition}\label{def:kinds}
Let $D,W\in\N$. A triple $(e,\varepsilon,N)$ with $e\in\Z^\iota$, $\varepsilon\in\{0,1\}$, $N\in\N$ is \emph{admissible} if
\[
 (e,\varepsilon,N)=(0,0,0),\qquad\text{or}\qquad p\nmid e_l\text{ for some }l,\ \varepsilon=0,\ N=D+2|e|_1,
\]
\[
 \text{or}\qquad\varepsilon=1,\ N=W+|e|_1 .
\]
A polynomial $Q\in\mathcal P_\iota$ has a \emph{local form of type $(D,k,e,\varepsilon,N)$} if there is $R\in K[\text{coordinates of }\mathbf u,\allowbreak\mathbf u'_l,\allowbreak\mathbf t_l]\cap\allowbreak\mathcal V(k)$ such that for every $K$-algebra $A$ and all $x,u'\in\W(A)^\iota$, $u\in\W(A)$, $t\in A^\iota$ with $x_{l,0},u_0$ units,
\[
 t_lu'_{l,0}=u_0^\varepsilon,\qquad x_l\,u^{(-e_l)_+}\equiv u^{(e_l)_+}u'_l\pmod{V^n\W(A)},
\]
one has
\begin{equation}\label{eq:localform}
 u_0^{Nb}\,Q(x)=\Bigl(\prod_lx_{l,0}\Bigr)^{Db}R\bigl(u,u',[t]\bigr).
\end{equation}
\end{definition}

The three cases correspond to the kinds $0,1,2$ of the shapes of Section~\ref{sec:nf}: all $x_l$ are units; $x_l=u^{e_l}u'_l$ with $u$ a uniformizer and $p\nmid e$; and the case in which the inverse unit $t_l=u_0/u'_{l,0}$ is needed.

\begin{proposition}\label{prop:auxpoly}
Let $K$ be a field of characteristic $p$, let $\sigma,\nu$ be finite sets with $\nu\ne\emptyset$, $\iota=\sigma\sqcup\nu$, and let $\rho_i\in\W(K)[X_\iota]$ $(i\in\nu)$ with Jacobian $J_\rho=\det(\partial\rho_i/\partial X_j)_{i,j\in\nu}$. Let $g,\delta,l,y,B\in\N$ satisfy
\[
 |\iota|\le g,\quad\deg\rho_i\le2^\delta,\quad2\cdot2^l\le p,\quad B\le2^l,\quad y+4\le l,\quad(g+1)(3l+\delta+10g+30)\le2^y .
\]
Put
\[
 \begin{gathered}
 n=2^l+1,\qquad b=p^{2^l},\qquad D=l+10g+10,\qquad W=g2^lD,\\
 \vartheta=|\nu|(l-y-4),\qquad k_0=10(g+1)(2^\delta+1)W.
 \end{gathered}
\]
There is $Q\in\mathcal P_\iota$ such that:
\begin{enumerate}
\item $Q\ne0$, and $\operatorname{wt}_l(I)\le(D+1)b$ for every monomial $X^I$ of $Q$ and every $l$;
\item (order along $\rho=0$) there is $E\le k_0$ with
\[
 \bigl(J_\rho(\mathbf X)_0\bigr)^{Eb}\,Q\in\operatorname{ev}_{\rho(\mathbf X)}\bigl(\mathcal V^{\ge}(\vartheta)\cap\mathcal V(k_0)\bigr)\cdot\mathcal V(k_0),
\]
where $\mathcal V^{\ge}(\vartheta)$ is the span of the monomials of weight at least $\vartheta$ in the coordinates of $|\nu|$ Witt vectors; in particular a power of $J_\rho(\mathbf X)_0$ times $Q$ lies in the ideal generated by these values;
\item (local forms) for every admissible $(e,\varepsilon,N)$, $Q$ has a local form of type $(D,\,5W+D+3|e|_1,\,e,\varepsilon,N)$;
\item (degree along lines) for every $a\in\{1,\dots,B\}^\iota$ and every monomial $Y^I$ of $Q(\mathbf X+a\mathbf Y)$, $\mathbf Y$ a single Witt vector,
\[
 \operatorname{wt}(I)\le\bigl(l+g(10g+15+y)\bigr)b .
\]
\end{enumerate}
\end{proposition}

The proof occupies the rest of this subsection. Enumerate $\iota=\{0,\dots,n_0-1\}$, $n_0=|\iota|\le g$, put $m=2^l$, $L_0=l-y-4$, $c=l+10n_0+10$, and consider the maps
\[
 f_\rho=(\mathbf X_\sigma,\rho(\mathbf X)),\qquad f_a=(\mathbf X_0,\ a_0\mathbf X_i-a_i\mathbf X_0\ (i\ne0))\qquad(a\in\{1,\dots,B\}^\iota).
\]
They have degree at most $2^\delta$, and $\bar J_{f_\rho}=J_\rho(\mathbf X)_0$ because $f_\rho$ is block triangular, while $\bar J_{f_a}=a_0^{n_0-1}\ne0$ in $K$ since $1\le a_0\le2^l<p$. Let $\eta^{(f)}$ be given by Proposition~\ref{prop:wittinv}.

For $q=\sum_{\mathbf c}q_{\mathbf c}Y^{\mathbf c}$ with $q_{\mathbf c}\in K[X_{\cdot,0}]$ (variables $Y_{i,h}$, $1\le h\le m$) put
\begin{align}
 Q&=\sum_{\mathbf c}q_{\mathbf c}\prod_iX_{i,0}^{Db-\operatorname{wt}_i\mathbf c}\prod_{(i,h)}X_{i,h}^{\mathbf c_{i,h}},\label{eq:Qdef}\\
 R_f&=\sum_{\mathbf c}q_{\mathbf c}\prod_iX_{i,0}^{Db-\operatorname{wt}_i\mathbf c}\,\bar J_f^{\,2Wb-2\lambda(\mathbf c)}\prod_v\bigl(\eta^{(f)}_v\bigr)^{\mathbf c_v}.\label{eq:Rdef}
\end{align}

\begin{lemma}\label{lem:siegel}
There is $q\ne0$ with
\begin{enumerate}
\item $\deg_{X_{i,0}}q_{\mathbf c}\le b$ for all $i,\mathbf c$;
\item $\operatorname{wt}_i(\mathbf c)\le cb$ for all $i$ and $\mathbf c$ in the support, hence $\lambda(\mathbf c)\le m\sum_i\operatorname{wt}_i(\mathbf c)\le Wb$;
\item for all $e\in\Z^\iota$ and $i_0$, the twisted polynomial $\tau_{e,i_0}q$, obtained by substituting for $(Y_{i,h})_h$ the higher coordinates of $(1,Y_{i_0})^{e_i\bmod b}\cdot(1,Y_i)$ $(i\ne i_0)$, resp.\ of $(1,Y_{i_0})^{e_{i_0}\bmod b}$, where $(1,Y_i)=(1,Y_{i,1},\dots,Y_{i,m})$ is the Witt vector of length $n$ with coordinate $0$ equal to $1$, has $\operatorname{wt}_{i_0}\le(c+|e|_1)b$ on its support;
\item for $f\in\{f_\rho\}\cup\{f_a\}$, every monomial $Z^{\mathbf c}$ of $R_f$ has $\operatorname{wt}_i(\mathbf c)\ge L_0b$ for all $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $H=(7(g+1)(2^\delta+1)W)^{n_0}(B^{n_0}+1)$. Then $64n_0H\le2^{2^y}$: by $7\le2^3$, $g+1\le2^g$, $2^\delta+1\le2^{\delta+1}$, $W\le2^{g+l}D$ and $D\le2^{l+4g+4}$, each of the $n_0$ factors $7(g+1)(2^\delta+1)W$ is at most $2^{2l+\delta+6g+8}$, and $B^{n_0}+1\le2^{ln_0+1}$, so the exponent of $2$ in $64n_0H$ is at most $(g+1)(3l+\delta+10g+30)\le2^y$. Take $w_0$ from Lemma~\ref{lem:count} with $s=n_0$, so that its $c=l+10s+10$ is the present $c$.

\emph{Unknowns.} The coefficients of $q=\sum_{\mathbf c\in\mathcal T}q_{\mathbf c}Y^{\mathbf c}$, where $\mathcal T=\{\mathbf c:\lambda(\mathbf c)\le w_0,\ \operatorname{wt}_i(\mathbf c)\le cb\ \forall i\}$ and $q_{\mathbf c}$ has degree at most $b$ in each variable: a $K$-space of dimension $|\mathcal T|(b+1)^{n_0}$.

\emph{Equations.} The twist does not increase the level weight, because coordinate $h$ of a product of principal units has level weight at most $hp^h$ (Lemma~\ref{lem:principal}(2)), and it preserves the space of coefficients of degree at most $b$. Condition (3) requires, for each $(e,i_0)$ and each $\mathbf c$ with $\lambda(\mathbf c)\le w_0$ and $\operatorname{wt}_{i_0}(\mathbf c)>(c+|e|_1)b$, the vanishing of one coefficient: at most $(b+1)^{n_0}$ scalar equations.

Condition (4) requires, for each $f$ and each $\mathbf c$ with $\operatorname{wt}_i(\mathbf c)<L_0b$ for some $i$, the vanishing of the coefficient of $Z^{\mathbf c}$ in $R_f$. Only $\lambda(\mathbf c)\le w_0$ occurs, since $\lambda$ does not increase under $\eta^{(f)}$. This coefficient has degree less than $T_0=7(g+1)(2^\delta+1)W(b+1)$ in each variable, by Proposition~\ref{prop:wittinv} and $\deg\bar J_f\le n_02^\delta$: at most $T_0^{n_0}$ scalar equations.

By Lemma~\ref{lem:count} the number of equations is less than
\[
 \Bigl(\sum_{e,i_0}\mathcal N\{\operatorname{wt}_{i_0}>(c+|e|_1)b\}+H\,\mathcal N\{\exists i:\operatorname{wt}_i<L_0b\}\Bigr)(b+1)^{n_0}<|\mathcal T|(b+1)^{n_0},
\]
so a nonzero solution exists. Items (1), (2) hold by construction.
\end{proof}

\begin{lemma}\label{lem:wtransport}
For $f\in\{f_\rho\}\cup\{f_a\}$ and every $x\in\W(A)^\iota$ over a $K$-algebra $A$,
\[
 \bar J_f(x_{\cdot,0})^{2Wb}\,Q(x)=R_f\bigl(x_{\cdot,0};\ f(x)_{\cdot,\ge1}\bigr).
\]
\end{lemma}

\begin{proof}
For $\mathbf c$ in the support, $\lambda(\mathbf c)\le Wb$, and by \eqref{eq:wittinv}
\[
 \bar J_f^{\,2Wb}\prod_vx_v^{\mathbf c_v}=\bar J_f^{\,2Wb-2\lambda(\mathbf c)}\prod_v\bigl(\bar J_f^{\,2\lambda(v)}x_v\bigr)^{\mathbf c_v}=\bar J_f^{\,2Wb-2\lambda(\mathbf c)}\prod_v\eta^{(f)}_v(\cdots)^{\mathbf c_v}.
\]
Multiply by $q_{\mathbf c}\prod_iX_{i,0}^{Db-\operatorname{wt}_i\mathbf c}$ and sum.
\end{proof}

The local forms rest on three statements about principal units. If $x_{i,0}$ is a unit, write $x_i=[x_{i,0}]\boldsymbol\xi_i$ with a principal unit $\boldsymbol\xi_i$. Teichm\"uller scaling gives $x_{i,h}=x_{i,0}^{p^h}\boldsymbol\xi_{i,h}$, so \eqref{eq:Qdef} reads
\begin{equation}\label{eq:Qhomog}
 Q(x)=\Bigl(\prod_ix_{i,0}\Bigr)^{Db}q\bigl(x_{\cdot,0};\ \boldsymbol\xi_{\cdot,\ge1}\bigr).
\end{equation}

For a ring $A$ let $\W_n(A)=\W(A)/V^n\W(A)$, and let $\W_n^1(A)=\{w\in\W_n(A):w_0=1\}$ be the group of principal units. For $w\in\W_n(A)$ with $w_0\in A^\times$ put $\tilde w=[w_0^{-1}]w\in\W^1_n(A)$, so that $\tilde w_h=w_hw_0^{-p^h}$.

\begin{lemma}\label{lem:principal}
Let $A$ be a ring of characteristic $p$.
\begin{enumerate}
\item $w\mapsto\tilde w$ is multiplicative, and $w^{b}=1$ for $w\in\W^1_n(A)$.
\item For $w^{(1)},\dots,w^{(N)}\in\W_n^1(A)$ and $1\le h<n$, the coordinate $(w^{(1)}\cdots w^{(N)})_h$ is a polynomial with coefficients in $\F_p$ in the coordinates $w^{(j)}_{h'}$, $1\le h'\le h$, each of whose monomials $\prod_{j,h'}(w^{(j)}_{h'})^{c_{j,h'}}$ satisfies
\[
 \text{(a)}\ \ \sum_{h'}c_{j,h'}p^{h'}\le p^h\quad(\text{each }j),\qquad\text{(b)}\ \ \sum_{j,h'}c_{j,h'}\,h'p^{h'}\le hp^h .
\]
In particular $\sum_{j,h'}c_{j,h'}p^{h'}\le hp^h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $[\cdot]$ is multiplicative. If $w=1+V^hy$ with $h\ge1$, then $(V^hy)^2=V^h(y\,\mathrm{Fr}^hV^hy)=p^hV^h(y^2)\in V^{h+1}\W$ and $p\,V^hy=V^{h+1}\mathrm{Fr}\,y$, since $\mathrm{Fr}V=V\mathrm{Fr}=p$ in characteristic $p$. Hence $w^p\in1+V^{h+1}\W$, and $(1+V\W)^{p^{n-1}}\subseteq1+V^n\W$.

(2) It suffices to treat the universal case $A=\F_p[w^{(j)}_{h'}:\ j\le N,\ 1\le h'<n]$ with $w^{(j)}_0=1$. Coordinate $h$ of a product involves only coordinates of index $\le h$.

(a) The coordinate $h$ of the product of $N$ Witt vectors is a polynomial over $\Z$, homogeneous of weight $p^h$ in the coordinates of each factor separately when $w^{(j)}_{h'}$ has weight $p^{h'}$: replacing $w^{(j)}$ by $[\theta]w^{(j)}$ multiplies the product by $[\theta]$, and $([\theta]w)_{h}=\theta^{p^h}w_h$. Setting $w^{(j)}_0=1$ leaves, in each factor, monomials of weight at most $p^h$ in its higher coordinates.

(b) Let $F_d\subseteq A$ be the span of the monomials $\prod(w^{(j)}_{h'})^{c_{j,h'}}$ with $\sum c_{j,h'}h'p^{h'}\le d$. Then $1\in F_0$ and $F_dF_{d'}\subseteq F_{d+d'}$. Since $w^{(j)}_0=1\in F_0$ and $w^{(j)}_{h'}\in F_{h'p^{h'}}$, Lemma~\ref{lem:wittfilt} with $\alpha=1$ gives $w^{(j)}\in\mathcal W^1_0$, hence $w^{(1)}\cdots w^{(N)}\in\mathcal W^1_0$ by Lemma~\ref{lem:wittfilt}(1), i.e.\ its coordinate $h$ lies in $F_{hp^h}$. The last claim follows from $p^{h'}\le h'p^{h'}$ $(h'\ge1)$.
\end{proof}

\begin{lemma}\label{lem:kinds}
Let $R_1$ be a $K$-algebra, $\mathcal U\subseteq R_1$ a $K$-subspace, $W'\in\N$, and $q\in R_1[Y_{i,h}:i\in\iota,\ 1\le h<n]$ with coefficients in $\mathcal U$ and $\lambda(\mathbf c)\le W'$ on its support. Give the coordinates $u_h,u'_{i,h}$ the weight $p^h$ and $t_i$ the weight $1$. Say that $q$ has property $(\kappa',e,\varepsilon,N')$ if there is a polynomial $q'$ in these coordinates, with coefficients in $\mathcal U$ and monomials of weight at most $\kappa'$, such that
\[
 u_0^{N'}\,q\bigl(\boldsymbol\xi_{\cdot,\ge1}\bigr)=q'(u,u',t)
\]
for every $K$-algebra $A$ with $R_1\to A$ and all $x,u'\in\W(A)^\iota$, $u\in\W(A)$, $t\in A^\iota$ with $x_{i,0},u_0\in A^\times$, $t_iu'_{i,0}=u_0^\varepsilon$ and $x_iu^{(-e_i)_+}\equiv u^{(e_i)_+}u'_i\pmod{V^n}$. Then:
\begin{enumerate}
\item $q$ has property $(2W',0,0,0)$;
\item if $p\nmid e_{i_0}$ and every monomial of $\tau_{e,i_0}q$ has $\operatorname{wt}_{i_0}\le N''$, then $q$ has property $(4W',\allowbreak e,\allowbreak0,\allowbreak\min(N'',W'))$;
\item for every $e$, $q$ has property $(2W',e,1,W')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Coordinate $0$ of the congruence gives $x_{i,0}u_0^{(-e_i)_+}=u_0^{(e_i)_+}u'_{i,0}$, so $u'_{i,0}\in A^\times$. By Lemma~\ref{lem:principal}(1), in $\W^1_n(A)$
\begin{equation}\label{eq:xiprincipal}
 \boldsymbol\xi_i=\tilde u^{\,e_i}\,\tilde u'_i=\tilde u^{\,\bar e_i}\,\tilde u'_i,\qquad \bar e_i\equiv e_i\pmod b,\ 0\le\bar e_i<b,
\end{equation}
with $\tilde u_h=u_hu_0^{-p^h}$ and $\tilde u'_{i,h}=u'_{i,h}u_{i,0}'^{-p^h}$.
Give the higher coordinates of $\tilde u,\tilde u'_i$ of index $h$ the weight $p^h$. By Lemma~\ref{lem:principal}(2) applied to the $\bar e_i+1$ factors in \eqref{eq:xiprincipal}, $\boldsymbol\xi_{i,h}$ is an $\F_p$-combination of monomials of weight at most $hp^h$ in these coordinates. Hence a monomial $Y^{\mathbf c}$ of $q$ becomes, after substitution of \eqref{eq:xiprincipal}, an $\F_p$-combination of monomials of weight
\[
 w\le\sum_{i,h}\mathbf c_{i,h}\,hp^h=\lambda(\mathbf c)\le W'.
\]

(1) Here $e=0$, $\varepsilon=0$, so $t_i=u_{i,0}'^{-1}$, $\boldsymbol\xi_i=\tilde u'_i$ and $\tilde u'_{i,h}=u'_{i,h}t_i^{p^h}$ has weight $2p^h$. Hence each monomial of weight $w$ becomes a monomial of weight $2w\le2W'$.

(3) Here $t_iu'_{i,0}=u_0$, so
\[
 \tilde u'_{i,h}=u_0^{-p^h}\,u'_{i,h}t_i^{p^h},\qquad \tilde u_h=u_0^{-p^h}u_h.
\]
A monomial of weight $w$ in the higher coordinates of $\tilde u,\tilde u'$ equals $u_0^{-w}$ times a monomial of weight at most $2w$ in $(u,u',t)$. Multiplying by $u_0^{W'}$, with $u_0$ of weight $1$, gives weight at most $W'-w+2w\le2W'$.

(2) Here $\varepsilon=0$, so $t_i=u_{i,0}'^{-1}$ and $\tilde u'_{i,h}=u'_{i,h}t_i^{p^h}$ as in (1). Choose $\phi\in\N$ with $\phi\,\bar e_{i_0}\equiv1\pmod b$ and put
\[
 \mathbf z_{i_0}=\tilde u\,\tilde u_{i_0}'^{\,\phi},\qquad \mathbf z_i=\tilde u'_i\,\tilde u_{i_0}'^{\,b-r_i}\quad(i\ne i_0),\qquad r_i\equiv\phi\,\bar e_i\pmod b,\ 0\le r_i<b.
\]
By Lemma~\ref{lem:principal}(1),
\[
 \mathbf z_{i_0}^{\bar e_{i_0}}=\tilde u^{\bar e_{i_0}}\tilde u'_{i_0}=\boldsymbol\xi_{i_0},\qquad \mathbf z_{i_0}^{\bar e_i}\mathbf z_i=\tilde u^{\bar e_i}\tilde u'_i=\boldsymbol\xi_i.
\]
By the definition of $\tau_{e,i_0}$ in Lemma~\ref{lem:siegel}(3),
\[
 q(\boldsymbol\xi_{\cdot,\ge1})=(\tau_{e,i_0}q)\bigl(\mathbf z_{\cdot,\ge1}\bigr).
\]
By Lemma~\ref{lem:principal}(2b) the twist does not increase $\lambda$, so every monomial $Y^{\mathbf c'}$ of $\tau_{e,i_0}q$ has $\lambda(\mathbf c')\le W'$ and $\operatorname{wt}_{i_0}(\mathbf c')\le N''$. Here $\tilde u_h=u_0^{-p^h}u_h$ and $\tilde u'_{i,h}=u'_{i,h}t_i^{p^h}$, of weight $p^h$ and $2p^h$ in $(u,u',t)$.
\begin{itemize}
\item For $i\ne i_0$, $\mathbf z_i$ is a product of $b-r_i+1$ principal units, so by Lemma~\ref{lem:principal}(2) its coordinate $h$ is a polynomial in the $\tilde u'_{\cdot,h'}$ of weight at most $hp^h$, hence a polynomial in $(u',t)$ of weight at most $2hp^h$.
\item $\mathbf z_{i_0}$ is a product of $\phi+1$ principal units, one of which is $\tilde u$. By Lemma~\ref{lem:principal}(2a) for the factor $\tilde u$ and (2b) for the product, its coordinate $h$ is a sum of terms $u_0^{-w_1}M$, with $w_1\le p^h$ the weight contributed by $\tilde u$, $w_1\le hp^h$, and $M$ a monomial in $(u,u',t)$ of weight at most $2hp^h$.
\end{itemize}
Hence $Y^{\mathbf c'}(\mathbf z)$ is a sum of terms $u_0^{-w}M$ with
\begin{align*}
 w&\le\min\Bigl(\sum_h\mathbf c'_{i_0,h}p^h,\ \sum_{i,h}\mathbf c'_{i,h}hp^h\Bigr)=\min\bigl(\operatorname{wt}_{i_0}(\mathbf c'),\lambda(\mathbf c')\bigr)\le\min(N'',W')=N',\\
 \operatorname{wt}(M)&\le2\lambda(\mathbf c')\le2W'.
\end{align*}
Multiplying by $u_0^{N'}$ gives weight at most $(N'-w)+2W'\le3W'\le4W'$.

In all cases the coefficients of $q'$ are $\F_p$-linear combinations of coefficients of $q$, hence lie in $\mathcal U$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:auxpoly}]
Let $q$ be given by Lemma~\ref{lem:siegel} and $Q$ by \eqref{eq:Qdef}.

(1) The map $X_{i,h}\mapsto Y_{i,h}$ $(h\ge1)$, $X_{i,0}\mapsto X_{i,0}$ sends distinct $\mathbf c$ to distinct monomials in the higher coordinates, so $Q\ne0$. Each term of \eqref{eq:Qdef} has $\operatorname{wt}_i=Db+\deg_{X_{i,0}}q_{\mathbf c}\le(D+1)b$.

(2) Apply Lemma~\ref{lem:wtransport} to $f_\rho$ with $x=\mathbf X$, and put $E=2W$. The variables $Z_{i,\cdot}$ of $R_{f_\rho}$ are the higher coordinates of $\mathbf X_i$ for $i\in\sigma$ and of $\rho_i(\mathbf X)$ for $i\in\nu$.

By Lemma~\ref{lem:siegel}(4) every monomial of $R_{f_\rho}$ has weight at least $L_0$ in each $\rho_i$, hence at least $\vartheta$ in $\rho(\mathbf X)$, and at most $\lambda/b\le W\le k_0$. Its coefficient in \eqref{eq:Rdef}, times the $\sigma$-part, has weight at most
\[
 \underbrace{n_0}_{\deg_{X_{i,0}}q_{\mathbf c}\le b}+\underbrace{n_0D}_{X_{i,0}^{Db}}+\underbrace{2Wn_02^\delta}_{\bar J_{f_\rho}^{\,2Wb}}+\underbrace{4(n_0+1)(2^\delta+1)W}_{\text{coefficients of }\eta^{(f_\rho)}}+\underbrace{W}_{\sigma\text{-monomial}}\le8(g+1)(2^\delta+1)W\le k_0 .
\]
Here $\deg\bar J_{f_\rho}\le n_02^\delta$; the coefficients of $\prod_v(\eta^{(f_\rho)}_v)^{\mathbf c_v}$ have degree at most $4(n_0+1)(2^\delta+1)\sum_v\mathbf c_v\lambda(v)=4(n_0+1)(2^\delta+1)\lambda(\mathbf c)$ by Proposition~\ref{prop:wittinv}, and $\lambda(\mathbf c)\le Wb$; the $\sigma$-monomial has $\operatorname{wt}\le\lambda\le Wb$. The last inequality uses $n_0\le g$, $n_0(D+1)\le W$ and $2+2g2^\delta\le4(g+1)(2^\delta+1)$.

(3) Let $(e,\varepsilon,N)$ be admissible and let $x,u,u',t$ be as in Definition~\ref{def:kinds}. Coordinate $0$ of the congruence gives $x_{l,0}=u_0^{e_l}u'_{l,0}$, and by \eqref{eq:Qhomog}
\[
 u_0^{Nb}Q(x)=\Bigl(\prod_lx_{l,0}\Bigr)^{Db}u_0^{Nb}q(\boldsymbol\xi).
\]
Apply Lemma~\ref{lem:kinds} with $\mathcal U$ the polynomials of degree at most $b$ in each $X_{i,0}$ (Lemma~\ref{lem:siegel}(1)), $W'=Wb$ (Lemma~\ref{lem:siegel}(2)), and, for kind $1$, an index $i_0$ with $p\nmid e_{i_0}$ and $N''=(c+|e|_1)b$ (Lemma~\ref{lem:siegel}(3)). This gives $u_0^{N'}q(\boldsymbol\xi)=q'(u,u',t)$ with
\[
 (N',\kappa')=(0,2Wb),\quad\bigl(\min((c+|e|_1)b,Wb),4Wb\bigr),\quad(Wb,2Wb)\qquad\text{for the kinds }0,1,2.
\]
The coefficients of $q'$ are $K$-combinations of monomials $\prod_ix_{i,0}^{d_i}$, $0\le d_i\le b$, and
\[
 u_0^{b|e|_1}\prod_ix_{i,0}^{d_i}=u_0^{\,b|e|_1+\sum_id_ie_i}\prod_iu_{i,0}'^{\,d_i},\qquad0\le b|e|_1+\sum_id_ie_i\le2b|e|_1,\quad\sum_id_i\le n_0b .
\]
So $u_0^{b|e|_1}$ removes the negative powers of $u_0$ coming from $e_i<0$, and adds weight at most $2b|e|_1+n_0b$. Put
\[
 N_0=Nb-N'-b|e|_1,\qquad N_0=0,\quad(D+|e|_1)b-\min\bigl((c+|e|_1)b,Wb\bigr),\quad0\qquad\text{for the kinds }0,1,2,
\]
so that $0\le N_0\le(D+|e|_1)b$, using $c\le D$. Then $u_0^{Nb}q(\boldsymbol\xi)=u_0^{N_0}\cdot u_0^{b|e|_1}q'(u,u',t)$ is a polynomial $R(u,u',[t])$ with $K$-coefficients, of weight at most
\[
 \frac{\kappa'}b+\bigl(2|e|_1+n_0\bigr)+\frac{N_0}b\le4W+2|e|_1+n_0+D+|e|_1\le5W+D+3|e|_1,
\]
using $n_0\le g\le W$. Hence $R\in\mathcal V(5W+D+3|e|_1)$ and \eqref{eq:localform} holds.

(4) Fix $a$ and put $x=\mathbf X+a\mathbf Y$. Change the variables $\mathbf X$ to $\mathbf U$ by $\mathbf U_0=\mathbf X_0$, $\mathbf U_i=a_0\mathbf X_i-a_i\mathbf X_0$ $(i\ne0)$. This is an invertible Witt-linear change in $\mathbf X$ alone ($a_0$ is a unit of $\W(\F_p)$), so it preserves the $\mathbf Y$-exponents of monomials and the total weight in $(\mathbf X,\mathbf Y)$.

Then $f_a(x)_i=\mathbf U_i$ for $i\ne0$ and $f_a(x)_0=\mathbf U_0+a_0\mathbf Y$. Lemma~\ref{lem:wtransport} expresses $a_0^{2(n_0-1)Wb}Q(x)$ through $R_{f_a}$. By Lemma~\ref{lem:siegel}(4) every monomial has weight at least $(n_0-1)L_0b$ in $(\mathbf U_i)_{i\ne0}$, and the coefficients only add weight. Since $Q$ has total weight at most $n_0(D+1)b$ by (1), and Witt sums are isobaric, every monomial $\mathbf U^\alpha Y^I$ of $Q(x)$ has
\[
 \operatorname{wt}(I)\le n_0(D+1)b-(n_0-1)L_0b .
\]
Finally
\[
 n_0(D+1)-(n_0-1)L_0=l+n_0(10g+11)+(n_0-1)(y+4)\le l+g(10g+15+y).
\]
\end{proof}

\subsection{The Nullstellensatz chain in characteristic \texorpdfstring{$p$}{p}}\label{ss:chain}
We state the zero estimate in characteristic $p$ for the data of Section~\ref{sec:nf}: the auxiliary polynomial propagates to a zero-estimate chain of bounded length (Definition~\ref{def:zchain}). We first define plans and Witt data abstractly, then state the result and the steps from which it is assembled.

\begin{definition}\label{def:wittplan}
Let $s,r\ge1$, $n_0=s+r$, $\varphi$ a finite set. A \emph{plan} consists of $j_1\in\N$, maps $\pi_j:\{1,\dots,n_0\}\to\{1,\dots,n_0\}$ and $\sigma_j:\{1,\dots,n_0\}\to\N$ $(0\le j\le s)$, integers $y_j,P_j\ge0$, an index $l_1\in\{1,\dots,n_0\}$, and for each $f\in\varphi$ a shape $\kappa_f=(\mathrm{kind}_f,\mathrm{real}_f,e_f,i_{0,f})$ as in Section~\ref{sec:nf}, with weight $\omega(\kappa)=0$, $D+2|e|_1+1$, $W+|e|_1$ for the kinds $0,1,2$.

The plan is \emph{admissible for $(W,T,\vartheta,g)$} if $1\le j_1\le s$, $rT+3\le\vartheta+y_s$, every shape satisfies $|e_l|\le W$ (kind $0\Rightarrow e=0$, kind $1\Rightarrow e_{i_0}\ne0$), $P_j\le g$ and $\sigma_j(k)\le g$ for all $j,k$, and
\begin{align*}
 &T\textstyle\sum_i\sigma_j(i)+\max_i\sigma_j(i)+y_j\sigma_j(j)\le P_j+y_{j-1}\sigma_j(j)\qquad(j_1<j\le s),\\
 &\exists a:\ a\le\sigma_{j_1}(k)\ (k\le j_1),\quad T\textstyle\sum_i\sigma_{j_1}(i)+\max_i\sigma_{j_1}(i)+(y_{j_1}+3)a\le P_{j_1}+Ta .
\end{align*}
\end{definition}

For a ring $\mathcal S$ and $\nu\in\mathcal S^{n_0\times s}$ let $M_j\in\mathcal S^{n_0\times n_0}$ have $k$-th column $\nu_{\cdot k}$ for $k\le\min(j,s)$ and $\mathbf e_{\pi_j(k)}$ otherwise.

\begin{definition}\label{def:wittdata}
Let a plan be given and $D,W,T,e',t'\in\N$. \emph{Data for the plan} over a commutative ring $\mathcal S$ are $x\in\mathcal S^{n_0}$, $\nu\in\mathcal S^{n_0\times s}$, $u_\bullet,\varpi_\bullet$ $(\bullet\in\{\top,\bot\})$, and for $f\in\varphi$, $0\le j\le s$: $u'_{f,l},t_{f,l}$, $y_{j,f}(l,i),y_{j,f}(\ast,i)$, $B_{j,f}\in\mathcal S^{n_0\times n_0}$ and $\beta_{\ast,f},\beta_{j,f}$, such that $\varpi_\bot=1$ and, with $u=u_{\mathrm{real}_f}$, $\varpi=\varpi_{\mathrm{real}_f}$, $e=e_f$:
\begin{enumerate}
\item $x_lu^{(-e_l)_+}=u^{(e_l)_+}u'_{f,l}$ and $t_{f,l}u'_{f,l}=u^{[\mathrm{kind}=2]}$;
\item $\beta_{\ast,f}=x_{l_1}^{\,e'+t'[e_{l_1}\ge0]}$;
\item $(B_{j,f})_{ik}=0$ for $k<i$, and $y_{j,f}(\ast,\cdot)=0$ unless $\mathrm{kind}_f=1$;
\item $u\,\varpi^{\sigma_j(k)}(M_j)_{lk}=\sum_i\bigl(u\,y_{j,f}(l,i)+e_l\,y_{j,f}(\ast,i)\bigr)(B_{j,f})_{ik}$;
\item $\beta_{j,f}\,u^{\omega(\kappa_f)}\varpi^{P_j}=\bigl(\prod_lx_l\bigr)^D\bigl(\prod_{i>j}(B_{j,f})_{ii}\bigr)^{(T-2y_j-1)_+}$, where $(t)_+=\max(t,0)$.
\end{enumerate}
The \emph{entries attached to $(j,f)$} are $u,u'_{f,\cdot},t_{f,\cdot},y_{j,f},\varpi$ and the entries of $B_{j,f}$. For $\rho_i\in\mathcal S[X_1,\dots,X_{n_0}]$ $(i\le r)$ the \emph{tangency values} are $\rho_i(x)$ and $\sum_l\partial_l\rho_i(x)\,x_l\nu_{la}$ $(a\le s)$; the relation $\rho_i$ is attached to the coordinate $s+i$.
\end{definition}

These are the identities of Lemma~\ref{lem:relations}(1)--(4) together with \eqref{eq:betanone}; over a field $F$ they are verified in Section~\ref{sec:nf}.

\begin{proposition}\label{prop:chain}
Let $\mathcal G(m,d)=\mathcal G_{m+2,2}(d)$. For all $m,D\in\N$ there is $e'\le\mathcal G(m,D+1)$ with the following property. Let $s,r,W,T,\vartheta,B,t',g\in\N$ and an admissible plan for $(W,T,\vartheta,g)$ satisfy
\[
 D+1\le T,\qquad2(s+r)^2(D+1)<B,\qquad m+s+r+W+T+B+t'+\mathcal G(m,D+1)\le g .
\]
There are $\mathrm{len}\le10(m+1)\bigl((s+r+1)(D+2)\bigr)^3$ and $\iota_*:\{0,\dots,\mathrm{len}-1\}\to\{\ast\}\cup\{j_1,\dots,s\}$ such that the following holds for every prime $p>g$, every infinite field $K$ of characteristic $p$, every field $S\supseteq K$, Witt length $n=m+1$ and $b=p^m$.

Let $\rho_i\in\W(K)[X_1,\dots,X_{n_0}]$ $(i\le r)$ have degree at most $g$; in Proposition~\ref{prop:auxpoly} and below, $\sigma=\{1,\dots,s\}$, $\nu=\{s+1,\dots,s+r\}$, $\rho_i$ is indexed by $s+i$, and
\[
 J_\rho=\det\bigl(\partial\rho_i/\partial X_{s+i'}\bigr)_{i,i'\le r}.
\]
Let $Q\in\mathcal P_{\{1,\dots,n_0\}}$ satisfy
\begin{itemize}
\item Proposition~\ref{prop:auxpoly}(1) and~(3) with these $D,W$, and (2) with $\vartheta$ and $k_0=g$,
\item Proposition~\ref{prop:auxpoly}(4) with $B$ and the bound $(T-1)b$.
\end{itemize}
Let $w\in\W(S)^\eta$, and let data for the plan over $\W(S)$ (with $e',t'$) be given such that $x_l,\allowbreak u_\bullet,\allowbreak\varpi_\bullet,\allowbreak\det M_j,\allowbreak(B_{j,f})_{ii}$ and $J_\rho(x)$ are units whose inverses, like themselves, have weight at most $g$ over $w$, and all entries of $x,\nu$ and all attached entries have weight at most $g$ over $w$.

Then for every $k\ge(g+2)^{100}$ there are $K$-subspaces $0=\mathcal C_0,\mathcal C_1,\dots,\mathcal C_{\mathrm{len}}\subseteq S$ with
\begin{gather*}
 \mathcal C_{a+1}\subseteq\mathcal O_w(k),\qquad
 \mathcal C_{a+1}\subseteq K\,\theta\bigl(\beta_{\iota_*(a),f}\bigr)\,\mathcal O_{(j,f)}(k)+\bigl(\mathcal C_a+\mathcal R_k\bigr)\mathcal O_w(k)\quad(f\in\varphi),\\
 1\in\bigl(\mathcal C_{\mathrm{len}}+\mathcal R_k\bigr)\mathcal O_w(k),
\end{gather*}
where $\mathcal O_{(j,f)}(k)$ is $\mathcal O$ of the entries attached to $(\iota_*(a),f)$ (to $(0,f)$ if $\iota_*(a)=\ast$), and $\mathcal R_k$ is $\mathcal R_k$ of the tangency values.
\end{proposition}

We now describe the steps from which Proposition~\ref{prop:chain} is assembled. In the rest of this subsection $n=m+1$, $b=p^m$, $S$ is a commutative $K$-algebra, $\mathfrak B\subseteq S$ a $K$-subspace and $w\in\W(S)^\eta$; each step states its index parameter $\Gamma$ and its range of exponent vectors $I$. Lemmas~\ref{lem:highcoef}, \ref{lem:tangentcoef} and~\ref{lem:frobenius} are proved here; Lemmas~\ref{lem:shapecoef}, \ref{lem:triangular} and~\ref{lem:chainassembly} are proved in \S\ref{ss:chainproofs}.

For a $K$-vector space $\mathcal M$ and variables $Z$, an element of $\mathcal M\otimes_KK[Z]$ is a polynomial with coefficients in $\mathcal M$; substitutions of the variables by polynomials with coefficients in $K$ act on the second factor. For exponent vectors $\gamma$ in the coordinates $Z_{l,h}$ of $\iota$ Witt variables put $\operatorname{wt}(\gamma)=\sum_l\operatorname{wt}_l(\gamma)$.

\begin{lemma}\label{lem:wittgrid}
Let $B<p$, $2|\iota|d<B$, let $\mathcal M$ be a $K$-vector space and $f\in\mathcal M\otimes K[Z_{l,h}:l\in\iota,\ h<n]$ such that every monomial $Z^\gamma$ of $f$ has $2\lambda(\gamma)<b$ and $\operatorname{wt}(\gamma)\le db$. If for every $a\in\{1,\dots,B\}^\iota$ every monomial of $f(a+\mathbf Z)$ has weight at least $b$, then $f=0$.
\end{lemma}

\begin{proof}
Applying $K$-linear functionals on $\mathcal M$ we may assume $\mathcal M=K$. Write $Z_0=(Z_{l,0})_l$ and $Z_+$ for the higher coordinates, and $f=\sum_{\gamma^+}f_{\gamma^+}(Z_0)Z_+^{\gamma^+}$. Order the exponent vectors $\gamma^+$ lexicographically, the variables of level $h$ preceding those of level $h-1$. For an integer $a_l$, $0<a_l<p$, the Witt sum satisfies
\[
 (a+\mathbf Z)_{l,0}=a_l+Z_{l,0},\qquad (a+\mathbf Z)_{l,h}=Z_{l,h}+r_{l,h}(Z_{l,0},\dots,Z_{l,h-1}),
\]
where every monomial of $r_{l,h}$ has weight less than $p^h$, since the addition polynomial is isobaric of weight $p^h$ and every monomial of $S_h(\mathbf a,\mathbf Z)-Z_h$ involves a coordinate of $a$. Expanding $(a+\mathbf Z)^\gamma$, every term other than $(a_\cdot+Z_0)^{\gamma_0}Z_+^{\gamma^+}$ decreases the exponent of some variable of a level $h^*\ge1$, increases only exponents of levels below the highest such $h^*$, and hence has a strictly smaller higher part. Let $\gamma^+_*$ be the largest higher part with $f_{\gamma^+_*}\ne0$. Then
\[
 \operatorname{coeff}_{Z_+^{\gamma^+_*}}f(a+\mathbf Z)=f_{\gamma^+_*}(a+Z_0).
\]
Put $u_*=\operatorname{wt}(\gamma^+_*)\le\lambda(\gamma^+_*)<b/2$. Every monomial of $f_{\gamma^+_*}(a+Z_0)$ has degree at least $b-u_*$, so $f_{\gamma^+_*}$ vanishes to order $b-u_*$ at every point of $\{1,\dots,B\}^\iota\subseteq K^\iota$, and $\deg f_{\gamma^+_*}\le db-u_*$. Since
\[
 |\iota|(db-u_*)\le|\iota|db<\tfrac B2\,b<B(b-u_*),
\]
Lemma~\ref{lem:grid} gives $f_{\gamma^+_*}=0$, a contradiction.
\end{proof}

\begin{lemma}[High coefficients along integral directions]\label{lem:highcoef}
Let $\Gamma\ge2m$, let $Q\in\mathcal P_\iota\cap\mathcal V(d)$ vanish to index $\vartheta$ at $x\in\W(S)^\iota$ modulo $\mathfrak B$, let $B<p$, $2|\iota|d<B$, and let $Q$ satisfy Proposition~\ref{prop:auxpoly}(4) with $B$ and the bound $T'b$. Let $\nu\in\W(S)^{\iota\times\kappa}$ have entries of weight at most $c$ over $w$, and let $I$ satisfy $\operatorname{ind}_\Gamma(I)<(\vartheta+1)b$ and $\operatorname{wt}_k(I)\ge(T'+1)b$ for some $k\in\kappa$. Then
\[
 \operatorname{coeff}_{Y^I}Q(x+\nu\mathbf Y)\in\mathfrak B\cdot\mathcal O_w(cd).
\]
\end{lemma}

\begin{proof}
Let $N=(N_{lk'})$ be a matrix of Witt vectors whose coordinates $N_{lk',h}$ are indeterminates, and
\[
 H(N)=\operatorname{coeff}_{Y^I}Q(x+N\mathbf Y)\in S[N].
\]
Write $Q(x+\mathbf Z)=\sum_{I'}q_{I'}Z^{I'}$. Since the addition polynomials are isobaric and $Q\in\mathcal V(d)$, $q_{I'}\ne0$ implies $|I'|\le d$; by hypothesis $q_{I'}\in\mathfrak B$ if $\operatorname{ind}_\Gamma(I')<\vartheta b$. By Proposition~\ref{prop:change},
\[
 H=\sum_{I'}q_{I'}\,M(I',I)(N),
\]
and every monomial $N^{\beta}$ of $M(I',I)$ has $\operatorname{wt}(\beta)=\sum_i\operatorname{wt}_i(I')=|I'|b\le db$ and $\operatorname{ind}_\Gamma(I')+2\lambda(\beta)\le\operatorname{ind}_\Gamma(I)$. Let $\bar H$ be the image of $H$ in $(S/\mathfrak B)\otimes K[N]$. Only $I'$ with $\operatorname{ind}_\Gamma(I')\ge\vartheta b$ contribute to $\bar H$, so every monomial of $\bar H$ has
\begin{equation}\label{eq:Hbarsupp}
 2\lambda(\beta)<(\vartheta+1)b-\vartheta b=b,\qquad\operatorname{wt}(\beta)\le db .
\end{equation}

Let $Z$ denote the column $(N_{lk})_l$ and regard $\bar H$ as a polynomial in $Z$ with coefficients in $\mathcal M=(S/\mathfrak B)\otimes K[N_{lk'}:k'\ne k]$. Fix $a\in\{1,\dots,B\}^\iota$ and let $N^{(a)}$ be $N$ with column $k$ replaced by $a+Z$. Put
\[
 \tilde X_l=x_l+\sum_{k'\ne k}N_{lk'}\mathbf Y_{k'}+Z_l\mathbf Y_k,\qquad\text{so}\qquad x+N^{(a)}\mathbf Y=\tilde X+a\mathbf Y_k .
\]
Write $Q(\mathbf X+a\mathbf Y')=\sum_Jc_J(\mathbf X)Y'^J$; by Proposition~\ref{prop:auxpoly}(4), $\operatorname{wt}(J)\le T'b$. Substituting $\mathbf X=\tilde X$, $\mathbf Y'=\mathbf Y_k$,
\[
 H(N^{(a)})=\operatorname{coeff}_{Y^I}\sum_Jc_J(\tilde X)\,Y_k^J .
\]
Replacing $\mathbf Y_k$ by $[\lambda]\mathbf Y_k$ and $Z_l$ by $[\lambda^{-1}]Z_l$ leaves $\tilde X$ unchanged; hence every monomial of every coordinate of $\tilde X$ has equal weight in $Y_{k,\cdot}$ and in $Z_{\cdot,\cdot}$, and the same holds for $c_J(\tilde X)$.

A monomial of $c_J(\tilde X)Y_k^J$ with $Y_k$-exponent $I_k$ therefore has $Z$-weight $\operatorname{wt}_k(I)-\operatorname{wt}(J)\ge(T'+1)b-T'b=b$. Thus every monomial of $\bar H(a+Z)$ has $Z$-weight at least $b$.

By \eqref{eq:Hbarsupp} the monomials of $\bar H$ in $Z$ satisfy the hypotheses of Lemma~\ref{lem:wittgrid}, which gives $\bar H=0$. Hence $H\in\mathfrak B\otimes K[N]$, and by \eqref{eq:Hbarsupp}, more precisely by $\operatorname{wt}(\beta)\le db$ for all monomials of $H$, every monomial $N^\beta$ of $H$ has normalized weight at most $d$ and coefficient in $\mathfrak B$.

Specializing $N=\nu$, Proposition~\ref{prop:weights}(1),(4) gives $\nu^\beta\in\mathcal O_w(cd)$, so
\[
 \operatorname{coeff}_{Y^I}Q(x+\nu\mathbf Y)=H(\nu)\in\mathfrak B\cdot\mathcal O_w(cd).
\]
\end{proof}

\begin{lemma}[Tangent directions]\label{lem:tangentcoef}
Let $\iota=\sigma\sqcup\nu$, $\rho_i\in\W(K)[X_\iota]$ $(i\in\nu)$ and $J_\rho$ as in Proposition~\ref{prop:auxpoly}. Let $2m+2\le\Gamma$, $m+\Gamma+\vartheta+|\iota|\le k$, $\deg\rho_i\le k$, and let $Q\in\mathcal V(k)$ satisfy Proposition~\ref{prop:auxpoly}(2) with $(t_1,k)$ in place of $(\vartheta,k_0)$ and vanish to index $\vartheta$ at $x\in\W(S)^\iota$ modulo $\mathfrak B$.

Let $x_l$ and $v_{la}$ $(a\in\kappa)$ have weight at most $c$ over $w$, and let $J_\rho(x)$ be a unit of weight at most $c$ with inverse of weight at most $c$. Let $A\subseteq\kappa$, put $\tau_{ia}=\sum_l\partial_l\rho_i(x)\,v_{la}$, and let $I$ satisfy $\operatorname{ind}_\Gamma(I)<(\vartheta+1)b$ and $\sum_{a\notin A}\operatorname{wt}_a(I)+3b\le t_1b$. Then
\[
 \operatorname{coeff}_{Y^I}Q(x+v\mathbf Y)\in\Bigl(\mathfrak B+\mathcal R_k\bigl(\rho(x),\ (\tau_{ia})_{i\in\nu,\,a\in A}\bigr)\Bigr)\cdot\mathcal O_w\bigl((c+k+2)^{10}\bigr).
\]
\end{lemma}

\begin{proof}
Write $\mathcal W=\W(S)$ and let $\Phi(d)\subseteq\mathcal W$ be the set of Witt vectors of weight at most $d$ over $w$; by Proposition~\ref{prop:weights}, $\Phi$ satisfies the hypotheses of Proposition~\ref{prop:formalinv}. Since $\Gamma-2h\ge2$ for $h\le m$,
\begin{equation}\label{eq:wtind}
 2\operatorname{wt}(I)\le\operatorname{ind}_\Gamma(I)<(\vartheta+1)b\le kb .
\end{equation}

\emph{Step 1: inverse coordinates.} In the polynomial ring $\mathcal W[Z_l:l\in\iota]$ (ordinary variables) put
\[
 F_l(Z)=Z_l\quad(l\in\sigma),\qquad F_i(Z)=\rho_i(x+Z)-\rho_i(x)=\sum_{\beta\ne0}\bigl(\partial^{[\beta]}\rho_i\bigr)(x)Z^\beta\quad(i\in\nu).
\]
The coefficients lie in $\Phi(ck)$, and the inverse of the linear part has blocks $1$, $0$, $J_\rho(x)^{-1}\operatorname{adj}$ and $-J_\rho(x)^{-1}\operatorname{adj}\cdot\partial_\sigma\rho(x)$, which lie in $\Phi(c')$, $c'=c(k+1)^2$. Let $T_0=(\vartheta+1)b$. Proposition~\ref{prop:formalinv} gives $g\in\mathcal W[U]^\iota$ with $g(0)=0$, coefficients of $U^\alpha$ in $\Phi(3c'|\alpha|)$, and
\begin{equation}\label{eq:FgT}
 F(g(U))-U,\ \ g(F(Z))-Z\ \in\ (\text{monomials of degree}>T_0).
\end{equation}
We evaluate polynomials over $\mathcal W$ at Witt vectors over $S$-algebras through $\mathcal W\to\W(S[\cdots])$. Let $\mathbf z$ be a vector of Witt vectors over a polynomial ring such that replacing every variable coordinate $Y_{a,h}$ by $\lambda^{p^h}Y_{a,h}$ multiplies $\mathbf z$ by $[\lambda]$, as for $\mathbf z=\mathbf U$ and $\mathbf z=v\mathbf Y$.

Then this replacement multiplies $\sum_{|\beta|\ge q}c_\beta\mathbf z^\beta$ by $[\lambda]^q$ times a Witt vector with coordinates polynomial in $\lambda$, so its coordinate $h$ has only monomials of variable weight at least $qp^h$.

\emph{Step 2: weights.} For $d\in\Z$ let $\Psi_d\subseteq S[U_{l,h}]$ consist of the $f$ with $\operatorname{coeff}_{U^J}f\in\mathcal O_w\bigl((d+3c'\operatorname{wt}(J))/b\bigr)$ for all $J$. Then $\Psi_d$ increases with $d$, $1\in\Psi_0$ and $\Psi_d\Psi_{d'}\subseteq\Psi_{d+d'}$.

In the notation of Lemma~\ref{lem:wittfilt} with $\alpha=0$, $\mathbf U_l\in\mathcal W^0_{-3c'}$, the coefficients of $g$ at $U^\alpha$ lie in $\mathcal W^0_{3c'|\alpha|}$, and $x_l\in\mathcal W^0_c$.

Hence $g_l(\mathbf U)\in\mathcal W^0_0$, $x+g(\mathbf U)\in(\mathcal W^0_c)^\iota$, and for $P(\mathbf U)=Q(x+g(\mathbf U))=\sum_{I''}q_{I''}\,g(\mathbf U)^{I''}$, where $Q(x+\mathbf Z)=\sum_{I''}q_{I''}Z^{I''}$ and $q_{I''}\ne0$ only for $|I''|\le k$,
\begin{equation}\label{eq:Pweight}
 q_{I''}\in\mathcal O_w(ck),\qquad\operatorname{coeff}_{U^{I'}}g(\mathbf U)^{I''}\in\mathcal O_w(3c'|I'|),\qquad\operatorname{coeff}_{U^{I'}}P\in\mathcal O_w(ck+3c'|I'|).
\end{equation}

\emph{Step 3: low index.} With the trivial filtration ($\Phi'(d)=S$ for $d\ge0$, $0$ otherwise) and $\omega(U_{l,h})=p^h(\Gamma-2h)$, Proposition~\ref{prop:filtSY} shows that $\mathbf U_l$, hence every $\sum_{\alpha\ne0}c_\alpha\mathbf U^\alpha$ with constant $c_\alpha$, satisfies $N_\Gamma$: every monomial $U^J$ of its coordinate $h$ has $\operatorname{ind}_\Gamma(J)\ge p^h(\Gamma-2h)$.

By the monomial clause, $\operatorname{coeff}_{U^{I'}}g(\mathbf U)^{I''}\ne0$ implies $\operatorname{ind}_\Gamma(I'')\le\operatorname{ind}_\Gamma(I')$. Hence, by \eqref{eq:Pweight},
\begin{equation}\label{eq:caseL}
 \operatorname{ind}_\Gamma(I')<\vartheta b\ \Longrightarrow\ \operatorname{coeff}_{U^{I'}}P\in\mathfrak B\cdot\mathcal O_w(3c'|I'|).
\end{equation}

\emph{Step 4: small weight in $\nu$.} By \eqref{eq:FgT}, $\rho_i(x+g(\mathbf U))=\rho_i(x)+\mathbf U_i+R_i$ with every coordinate of $R_i$ of $U$-weight greater than $T_0$. Let $E\le k$, $r_j$, $s_j$ be as in Proposition~\ref{prop:auxpoly}(2), so that $J_\rho(\mathbf X)_0^{Eb}Q=\sum_jr_j(\rho(\mathbf X))s_j(\mathbf X)$ with $r_j\in\mathcal V^{\ge}(t_1)\cap\mathcal V(k)$ and $s_j\in\mathcal V(k)$. Evaluating at $x+g(\mathbf U)$ and discarding $U$-weights greater than $T_0$,
\[
 J_\rho\bigl(x+g(\mathbf U)\bigr)_0^{Eb}\,P\equiv\sum_jr_j\bigl(\rho(x)+\mathbf U_\nu\bigr)\,s_j\bigl(x+g(\mathbf U)\bigr).
\]
Write $J_\rho(x+g(\mathbf U))_0=j_x(1+\delta)$ with $j_x=J_\rho(x)_0$, $j_x^{-1}=(J_\rho(x)^{-1})_0\in\mathcal O_w(c/b)$; since $\deg J_\rho\le k^2$, $\delta\in\Psi_{ck^2+c}$ has no constant term. In $S[[U]]$, $(1+\delta)^{-Eb}=\sum_n\binom{-Eb}{n}\delta^n$, and only $n\le\operatorname{wt}(J)$ contributes to $U^J$; so its coefficient at $U^J$ lies in $\mathcal O_w((ck^2+c+3c')|J|)$, and $j_x^{-Eb}\in\mathcal O_w(Ec)$.

Replace the coordinates of $\rho(x)$ by indeterminates $\Pi_{i,h}$. The coordinate $h$ of $\Pi_i+\mathbf U_i$ is isobaric of weight $p^h$ in $(\Pi,U)$, so every monomial $\Pi^\mu U^{J}$ of $r_j(\Pi+\mathbf U_\nu)$ has $\operatorname{wt}(\mu)+\operatorname{wt}(J)\in[t_1b,kb]$.

If $\sum_{i\in\nu}\operatorname{wt}_i(I')+b\le t_1b$ and $\operatorname{wt}(I')\le T_0$, every such monomial contributing to $U^{I'}$ has $\operatorname{wt}(\mu)\ge b$, so $\rho(x)^\mu\in\mathcal R_k(\rho(x))$. Multiplying the three factors,
\begin{equation}\label{eq:caseO}
 \operatorname{coeff}_{U^{I'}}P\in\mathcal R_k\bigl(\rho(x)\bigr)\cdot\mathcal O_w\bigl(Ec+ck+(ck^2+c+3c')|I'|\bigr).
\end{equation}

\emph{Step 5: return to $Y$.} Put $\mathbf U(Y)=F(v\mathbf Y)$, i.e.\ $\mathbf U_l=(v\mathbf Y)_l$ $(l\in\sigma)$ and $\mathbf U_i=\rho_i(x+v\mathbf Y)-\rho_i(x)$ $(i\in\nu)$. By \eqref{eq:FgT} and Step~1, $g(\mathbf U(Y))=v\mathbf Y+\mathbf E$ with coordinates of $\mathbf E$ of $Y$-weight greater than $T_0$; since a Witt sum differs from the sum of the first summand by terms involving the second, and $\operatorname{wt}(I)\le T_0$ by \eqref{eq:wtind},
\[
 \operatorname{coeff}_{Y^I}Q(x+v\mathbf Y)=\operatorname{coeff}_{Y^I}P(\mathbf U(Y))=\sum_{I'}\operatorname{coeff}_{U^{I'}}P\cdot\operatorname{coeff}_{Y^I}\mathbf U(Y)^{I'} .
\]
Every coordinate $h$ of $\mathbf U_l(Y)$ has $Y$-weight at least $p^h$, so only $I'$ with $\operatorname{wt}(I')\le\operatorname{wt}(I)$ occur. With $\Psi$ defined as in Step~2 with $c$ in place of $3c'$, $\mathbf Y_a\in\mathcal W^0_{-c}$, $v\mathbf Y\in\mathcal W^0_0$ and $\mathbf U_l\in\mathcal W^0_{ck}$, so $\operatorname{coeff}_{Y^I}\mathbf U^{I'}\in\mathcal O_w(c(k+1)|I|)$; by \eqref{eq:wtind}, $|I|\le k$.

If $\operatorname{ind}_\Gamma(I')<\vartheta b$, \eqref{eq:caseL} applies. If $\sum_{i\in\nu}\operatorname{wt}_i(I')\le(t_1-1)b$, \eqref{eq:caseO} applies. It remains to treat $\operatorname{ind}_\Gamma(I')\ge\vartheta b$ and $W_\nu:=\sum_{i\in\nu}\operatorname{wt}_i(I')>(t_1-1)b$, where \eqref{eq:Pweight} bounds the first factor and we show that the second lies in $\mathcal R_k((\tau_{ia})_{a\in A})\cdot\mathcal O_w(c(k+1)k)$.

Replace $\tau_{ia}$ $(a\in A)$ by Witt vectors $\mathbf T_{ia}$ of indeterminates and write, for $i\in\nu$,
\[
 \mathbf U_i=\mathbf L^A_i+\mathbf L^{A^c}_i+\mathbf M_i,\qquad \mathbf L^A_i=\sum_{a\in A}\mathbf T_{ia}\mathbf Y_a,\quad\mathbf L^{A^c}_i=\sum_{a\notin A}\tau_{ia}\mathbf Y_a,\quad\mathbf M_i=\sum_{|\beta|\ge2}\bigl(\partial^{[\beta]}\rho_i\bigr)(x)(v\mathbf Y)^\beta .
\]
The coordinate $h$ of $\mathbf L^A_i$ is homogeneous of $T$-weight $p^h$, and that of $\mathbf L^{A^c}_i$ of $Y_{A^c}$-weight $p^h$, because $(\mathbf T\mathbf Y_a)_h$ is homogeneous of weight $p^h$ in each factor. By Proposition~\ref{prop:filtSY} as in Step~3, now over $S[\mathbf T]$ with the trivial filtration ($\Phi'(d)=S[\mathbf T]$ for $d\ge0$, $0$ otherwise) and $\omega(Y_{a,h})=p^h(\Gamma-2h)$, $\mathbf L^A_i,\mathbf L^{A^c}_i\in N_\Gamma$ and $\mathbf M_i\in N_{2\Gamma}$: the coordinate $h$ of $\mathbf Y_a$ is $Y_{a,h}$, with coefficient $1\in\Phi'(0)$, so $\mathbf Y_a\in N_\Gamma$; every Witt vector $c$ over $S[\mathbf T]$ (in particular $\mathbf T_{ia}$, $\tau_{ia}$, $v_{la}$, $(\partial^{[\beta]}\rho_i)(x)$) has $c_h\in\Phi'(2hp^h)$, so $c\in N_0$; hence $\mathbf T_{ia}\mathbf Y_a,\tau_{ia}\mathbf Y_a\in N_\Gamma$, and a product of $|\beta|\ge2$ factors $(v\mathbf Y)_l\in N_\Gamma$ lies in $N_{|\beta|\Gamma}\subseteq N_{2\Gamma}$, as $\Gamma\ge0$ and $\Phi'$ increases.

The coordinate $h$ of the three-fold Witt sum is a sum of monomials in the coordinates of the summands, of total weight $p^h$. We call such a monomial of type $A$ if it is $(\mathbf L^A_i)_h$, of type $A^c$ if it is $(\mathbf L^{A^c}_i)_h$, and of type $N$ otherwise.

A monomial of type $N$ is either $(\mathbf M_i)_h$, with index at least $p^h(2\Gamma-2h)$, or involves only levels $<h$, with index at least $p^h(\Gamma-2h+2)$. In both cases its $Y$-monomials have index at least $p^h(\Gamma-2h)+2p^h$.

Expand $\mathbf U^{I'}$ by choosing a monomial for each factor $\mathbf U_{l,h}$. Every factor has index at least $p^h(\Gamma-2h)$, so a product contributing to $Y^I$ satisfies
\[
 \vartheta b+2\sum_{\text{type }N}p^h\le\operatorname{ind}_\Gamma(I')+2\sum_{\text{type }N}p^h\le\operatorname{ind}_\Gamma(I)<(\vartheta+1)b .
\]
Also $\sum_{\text{type }A^c}p^h\le\sum_{a\notin A}\operatorname{wt}_a(I)\le(t_1-3)b$. The factors with $l\in\nu$ have total weight $W_\nu$, so the $T$-weight of the product is at least
\[
 W_\nu-\tfrac b2-(t_1-3)b>(t_1-1)b-\tfrac b2-(t_1-3)b\ge b,
\]
and at most $W_\nu\le\operatorname{wt}(I)\le kb$. Specializing $\mathbf T=\tau$, the coefficient lies in $\mathcal R_k((\tau_{ia})_{a\in A})$ times coefficients which, by the weight count above with $\mathbf T$ of weight $0$, lie in $\mathcal O_w(c(k+1)|I|)$.

Collecting the three cases with $|I'|\le|I|\le k$, $E\le k$ and $c'=c(k+1)^2$, all weights are at most $6c(k+1)^4\le(c+k+2)^{10}$.
\end{proof}

\begin{lemma}[Local coordinates of a shape]\label{lem:shapecoef}
Let
\[
 2m+2\le\Gamma,\qquad m+\vartheta+D+N+\varepsilon+|\iota|+|e|_1\le k.
\]
Let $x\in\W(S)^\iota$, $w\in\W(S)^\eta$, let $\mathfrak B\subseteq S$ be a $K$-subspace, and let $Q\in\mathcal P_\iota$ have a local form of type $(D,k,e,\varepsilon,N)$ and vanish to index $\vartheta$ at $x$ modulo $\mathfrak B$. Let $\delta\in\{0,1\}$ with ($\delta=1$, $\varepsilon=0$) or ($\delta=0$, $y(\ast,\cdot)=0$).

Let $u\in\W(S)$ and the $x_l$ be units of weight at most $c$ over $w$ with inverses of weight at most $c$, let $u'_l,t_l,y(l,a),y(\ast,a)\in\W(S)$ $(l\in\iota,\ a\in\kappa)$ with all $y$ of weight at most $c$ over $w$, let $v\in\W(S)^{\iota\times\kappa}$, and suppose
\[
 t_lu'_l=u^\varepsilon,\qquad x_lu^{(-e_l)_+}=u^{(e_l)_+}u'_l,\qquad u\,v_{la}=x_l\bigl(u\,y(l,a)+e_l\,y(\ast,a)\bigr).
\]
Then for every exponent vector $I$ on $\kappa$ with $\operatorname{ind}_\Gamma(I)<(\vartheta+1)b$
\[
 u_0^{(N+\delta)b}\operatorname{coeff}_{Y^I}Q(x+v\mathbf Y)\in K\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\mathcal O_{(u,u',t,y)}\bigl((k+2)^{10}\bigr)+\mathfrak B\,\mathcal O_w\bigl((c+k+2)^{10}\bigr).
\]
\end{lemma}

This is proved in \S\ref{ss:chainproofs}.

\begin{lemma}[Triangular factors]\label{lem:triangular}
Let $a,B'\in\W(S)^{N_0\times N_0}$ (indices $0,\dots,N_0-1$), $\varpi\in\W(S)$ with $\varpi_0\in S^\times$, $a_{ik}\varpi^{\sigma_k}=B'_{ik}$, $B'$ upper triangular, $\sigma_k\le s'$, and let $0\le j\le N_0$ and $T',y',G'\in\N$. Let $I$ be an exponent vector on the entries with $2\sum_vI_v\,h_vp^{h_v}<b$, with $\sum_k\operatorname{wt}_{(i,k)}(I)\le T'b$ for every $i$ and $\sum_i\operatorname{wt}_{(i,k)}(I)\le T'b$ for every $k$, and with
\[
 (N_0-j)T'b\le\sum_{i\ge j}\sum_k\operatorname{wt}_{(i,k)}(I)+y'b,\qquad \sum_k\sigma_k\sum_i\operatorname{wt}_{(i,k)}(I)+s'b\le G'b .
\]
Then
\[
 \varpi_0^{G'b}\operatorname{ev}_a(X^I)\in K\Bigl(\prod_{i\ge j}B'_{ii,0}\Bigr)^{(T'-2y'-1)_+b}\cdot\mathcal O_{(\varpi,B')}(G'+N_0T').
\]
\end{lemma}

This is proved in \S\ref{ss:chainproofs}.

The last step eliminates all coordinates but one level-zero coordinate. Recall $\mathcal G(m,d)=\mathcal G_{m+2,2}(d)$, with $\mathcal G_{a,i}=G_a^{[9^i]}$ and $G_a(y)=(a+y+2)^{(a+10)^2}$ as in Section~\ref{sec:notation}. A polynomial in the Witt coordinates of several vectors is \emph{homogeneous of weight $\gamma$} if all its monomials have normalized weight $\gamma$; equivalently, replacing every vector $\mathbf X_l$ by $[\lambda]\mathbf X_l$ multiplies it by $\lambda^{\gamma b}$.

If $R$ is homogeneous of weight $\gamma$, then $D_IR$ is homogeneous of weight $\gamma-|I|$, because Witt sums are isobaric; it vanishes if $|I|>\gamma$.

The elimination rests on the following homogeneous statement for two vectors, which we prove in the rest of this subsection. Put $\kappa(m,N)=(2n+2)\,N\,(2m)!\,(N+1)^{2m}$, $n=m+1$.

\begin{proposition}[Homogeneous elimination]\label{prop:homelim}
Let $m\ge0$, $N\ge1$, $n=m+1$, $b=p^{m}$, let $p>\kappa(m,N)$ be prime, $K$ a field of characteristic $p$, and $P\ne0$ a polynomial in the Witt coordinates of two vectors $\mathbf X,\mathbf Y$ of length $n$, homogeneous of weight $\gamma\le N$. There is a nonzero homogeneous $h\in K[z_1,z_2]$ of degree $\delta\le\kappa(m,N)$ such that $h(X_0^{\,b},Y_0^{\,b})$ lies in the ideal generated by the $D_IP$ with $|I|\le4m+3$.
\end{proposition}

Let $R_0=K[X_0,\dots,X_m,Y_0,\dots,Y_m]$, graded by normalized weight, and $I_c=(D_IP:|I|\le c)\subseteq R_0$. Since $P$ is homogeneous, $I_c$ is a homogeneous ideal generated by elements of weight at most $N$. For $f\in R_0$ write $\tau f=f(\mathbf X+\mathbf Z_X,\mathbf Y+\mathbf Z_Y)=\sum_J(D_Jf)Z^J$. In Lemmas~\ref{lem:norm}, \ref{lem:remove} and the proof of Proposition~\ref{prop:homelim}, $S$ denotes a set of coordinates, not a $K$-algebra.

\begin{lemma}\label{lem:Ictrans}
$f\in I_c \Longrightarrow D_Jf\in I_{c+|J|}$.
\end{lemma}

\begin{proof}
Since $\tau$ is a ring homomorphism,
\[
 D_J(Af)=\sum_{J_1+J_2=J}D_{J_1}A\cdot D_{J_2}f.
\]
Comparing coefficients of $Z^IZ'^{J}$ in $P((\mathbf X+\mathbf Z)+\mathbf Z')=P(\mathbf X+(\mathbf Z+\mathbf Z'))$ expresses $D_JD_IP$ as a combination of $D_HP$ with $|H|=|I|+|J|$, because Witt sums are isobaric.
\end{proof}

\begin{lemma}\label{lem:normal}
Let $K$ be an infinite field, $L\supseteq K$ a field, $\mathcal A$ an $L$-algebra which is a domain, $V\subseteq\mathcal A$ a finite-dimensional $K$-subspace such that $L[V]$ has transcendence degree at most $l$ over $L$, and $\pi:V\to K^q$ a $K$-linear map of rank at most $l$. Write $V^j$ for the $L$-span of products of $j$ elements of $V$ ($V^0=L$).

There are $z_1,\dots,z_{l'}\in V$, $l'\le l$, with $\pi(z_1),\dots,\pi(z_{l'})$ spanning $\pi(V)$, and $s\in\N$ such that, with $\mathcal L=\sum_iLz_i$,
\begin{equation}\label{eq:normal}
 V^{s+1}\subseteq\mathcal L\,V^s+\sum_{j\le s}V^j .
\end{equation}
\end{lemma}

\begin{proof}
Induction on $d=\dim_KV$. If $d\le l$, take a basis of $V$ and $s=0$. Let $d>l$ and $v_1,\dots,v_d$ be a basis. There is $0\ne F\in L[T_1,\dots,T_d]$ with $F(v)=0$; let $F_{\rm top}$ be its homogeneous part of top degree $a\ge1$. Since $\operatorname{rank}\pi<d$, $\ker\pi\ne0$. Identify $K$-linear forms $\varphi$ on $V$ with $(\varphi(v_j))_j\in K^d$. The conditions
\[
 F_{\rm top}\bigl(\varphi(v_1),\dots,\varphi(v_d)\bigr)\ne0,\qquad \varphi|_{\ker\pi}\not\equiv0
\]
define nonempty Zariski-open subsets of $K^d$ (for the first, expand the coefficients of $F_{\rm top}$ in a $K$-basis of $L$). As $K$ is infinite, some $\varphi$ satisfies both. Choose $v_*\in V$ with $\varphi(v_*)=1$ and let $V'=\ker\varphi$, $c_j=\varphi(v_j)$. Then $V=V'\oplus Kv_*$ and $V'+\ker\pi=V$, so $\pi(V')=\pi(V)$. Writing $v_j=v'_j+c_jv_*$ with $v_j'\in V'$, the identity $F(v'+cv_*)=0$ is a relation
\[
 F_{\rm top}(c)\,v_*^{\,a}=\sum_{j<a}c'_jv_*^{\,j},\qquad c'_j\in\sum_{i\le a-j}V'^{\,i}.
\]
By induction there are $\mathcal L\subseteq V'$ and $s'$ with $V'^{s'+1}\subseteq\mathcal LV'^{s'}+\sum_{j\le s'}V'^j$; multiplying by $V'^{q-s'-1}$ gives $V'^{q}\subseteq\mathcal LV'^{q-1}+\sum_{j<q}V'^j$ for all $q\ge s'+1$. Put $s=s'+a-1$. Using the relation, every product of $s+1$ elements of $V$ is a combination of terms $v_*^{\,e}\,\mu$ with $e<a$ and $\mu$ a product of at most $s+1-e$ elements of $V'$.

Terms with fewer than $s+1$ factors lie in $\sum_{j\le s}V^j$. Otherwise $\mu$ has $s+1-e\ge s'+1$ factors, so
\[
 \mu\in\mathcal LV'^{s+1-e-1}+\sum_{j\le s-e}V'^j,\qquad v_*^e\mu\in\mathcal LV^s+\sum_{j\le s}V^j.
\]
\end{proof}

\begin{lemma}[Elimination with multiplicity]\label{lem:norm}
Let $K$ be algebraically closed and let $S$ be a set of coordinates containing $X_0,Y_0$ and forming an initial segment in each chain; let $Y'_1,\dots,Y'_l$ be the other coordinates, of weights $w_i=p^{h_i}/b$. If $I_c\cap K[S]\ne0$, there are $\rho\ge1$ and $0\ne R\in K[S]\cap I_{c+1}^{\rho}$ with $\deg_{\rm wt}R\le\rho\,N\,l!\,(N+1)^l$.
\end{lemma}

\begin{proof}
Let $U$ be the $K$-span of the $D_IP$, $|I|\le c$, let $\tau'$ be translation by increments $Z_1,\dots,Z_l$ at the omitted coordinates only, and $L=\operatorname{Frac}K[S]$. Since $S$ is an initial segment in each chain, $\tau'$ fixes $K[S]$, and $\tau'Y'_i-Z_i$ has $Z$-weight less than $w_i$; $\tau'$ preserves the combined weight of coordinates and increments. Put $N_1=N+1$ and $a_i=N_1/w_i\in\N$.

\emph{Normal form.} Apply Lemma~\ref{lem:normal}, with $l+1$ in place of $l$, over $L$ in $\mathcal A=L[Y',t']$ ($t'$ an indeterminate, transcendence degree $l+1$) to $V=\operatorname{span}_K\{(Y'_i)^{a_i},\ t'f:f\in U\}$ with $\pi$ the projection to the coefficients of the $(Y'_i)^{a_i}$, of rank $l\le l+1$; it gives at most $l+1$ elements $z_i$.

After Gaussian elimination over $K$, $\mathcal L$ is spanned by $(Y'_i)^{a_i}+t'h_i$ $(i\le l)$ and $t'f_0$, with $h_i,f_0\in U$ ($f_0=0$ is allowed a priori; the determinant step below shows $f_0\ne0$).

\emph{Finiteness.} In $\Lambda_L=L[Y'][Z,t']/\mathfrak G$, $\mathfrak G=(G_1,\dots,G_l,G_0')$, $G_i=Z_i^{a_i}+t'\tau'h_i$, $G'_0=t'\tau'f_0$, give $Z_i$ the order $w_i$ and each $t'\tau'f$ $(f\in U)$ the order $N_1$: fix a $K$-basis $\mathcal B_U$ of $U$, let $F_\omega$ $(\omega\in b^{-1}\N)$ be the $L[Y']$-span of the images of the products $Z^\alpha\prod_{k\le r}t'\tau'f_k$ with $f_k\in\mathcal B_U$ and $w\cdot\alpha+rN_1\le\omega$, and say that an element has order at most $\omega$ (less than $\omega$) if it lies in $F_\omega$ (in $\bigcup_{\omega'<\omega}F_{\omega'}$).

By hypothesis $1=\sum_fc_ff$ with $c_f\in L[Y']$, so $t'=\sum_f\tau'(c_f)\,t'\tau'f$, and $\Lambda_L$ is generated over $L[Y']$ by the $Z_i$ and the $t'\tau'f$. Applying $\tau'$ to \eqref{eq:normal}: $\tau'((Y'_i)^{a_i}+t'h_i)\equiv(\tau'Y_i')^{a_i}-Z_i^{a_i}$ modulo $G_i$ has order less than $N_1$, $\tau'(t'f_0)=G'_0$, and elements of $\tau'V$ have order at most $N_1$.

Hence a product of $s+1$ generators $t'\tau'f$ is congruent to terms of order less than $(s+1)N_1$, and $Z_i^{a_i}\equiv-t'\tau'h_i$ trades $Z$-degree for one generator of the same order. By induction on order (in $b^{-1}\N$) and then on $Z$-degree, $\Lambda_L$ is spanned over $L[Y']$ by the finitely many products $Z^\alpha\prod_{k\le s'}t'\tau'f_k$ with $f_k\in\mathcal B_U$, $\alpha_i<a_i$, $s'\le s$.

By the determinant trick $t'$ satisfies a monic equation over $L[Y']$ in $\Lambda_L$. Clearing denominators by some $0\ne c\in K[S]$ gives $M\in K[S,Y'][t']$ with leading coefficient $c$ and $M\in\mathfrak G$ in $K[S,Y'][Z,t']$.

\emph{Determinant.} Over $\Lambda_0=K[S,Y'][t']$, the monomials $Z^\alpha$, $0\le\alpha_i<a_i$, form a basis of $\Lambda=\Lambda_0[Z]/(G_1,\dots,G_l)$: in a $w$-weighted monomial order the leading term of $G_i$ is $Z_i^{a_i}$, of weight $N_1$, because $\tau'h_i$ has $Z$-weight at most $N<N_1$; these leading terms are pairwise coprime with coefficient $1$.

Let $A=\prod a_i$ and $D_0=\det(G_0'\cdot)$ on $\Lambda$. From $M=B_0G_0'$ in $\Lambda$, $M^A=\det(B_0\cdot)\,D_0$; comparing leading coefficients in $t'$ in the domain $\Lambda_0$, the leading coefficient $R$ of $D_0$ divides $c^A$ in $K[S,Y']$, hence $0\ne R\in K[S]$.

\emph{Bounds.} Division by the $G_i$ does not increase the combined weight, since $Z_i^{a_i}$ has weight $N_1$ and $t'\tau'h_i$ at most $N$. So the entry of $G'_0\cdot$ at position $(\beta,\alpha)$ has coordinate weight at most $N+w\cdot\alpha-w\cdot\beta$, and $\deg_{\rm wt}R\le\sum_\alpha N=NA$. Let $\mathcal J$ be the set of elements of $\Lambda_0[Z]$ whose coefficients at $Z^\gamma$ with $w\cdot\gamma\le1$ lie in $I_{c+1}[t']$; it is an ideal.

By Lemma~\ref{lem:Ictrans}, $\tau'f_0\in\mathcal J$. A division step replaces $Z^\mu$ ($\mu_i\ge a_i$) by $-Z^{\mu-a_ie_i}t'\tau'h_i$, and a resulting monomial of weight at most $1$ uses a coefficient of $\tau'h_i$ of $Z$-weight at most $1$, which lies in $I_{c+1}$. Hence normal forms preserve $\mathcal J$, and every $\beta$ with $w\cdot\beta\le1$ gives entries $(\beta,\alpha)$ in $I_{c+1}[t']$ for all $\alpha$.

Therefore $R\in I_{c+1}^\rho$ with $\rho=\#\{\beta\in\N^l:w\cdot\beta\le1\}$ (such $\beta$ satisfy $\beta_i<a_i$). The unit cubes $\beta+[0,1)^l$ cover the simplex $\{x\ge0:w\cdot x\le1\}$, so $\rho\ge1/(l!\prod_iw_i)$ and
\[
 A=(N+1)^l/\prod_iw_i\le\rho\,l!\,(N+1)^l.
\]
\end{proof}

For a coordinate $(l,h)$ let $D_{l,h}$ be the coefficient of $t$ in $f(\mathbf X+V^h[t])$, translation in chain $l$.

\begin{lemma}\label{lem:Dhp}
$D_{l,h}^{\,p}=D_{l,h+1}$ for $h<m$, and $D_{l,h}=\partial/\partial X_{l,h}+\sum_{h'>h}c_{h,h'}\,\partial/\partial X_{l,h'}$ with $c_{h,h'}\in R_0$.
\end{lemma}

\begin{proof}
The mixed coefficient of $t_1\cdots t_p$ in $f(\mathbf X+\sum_{i\le p}V^h[t_i])$ is $D_{l,h}^pf$. This polynomial is symmetric in the $t_i$; setting $t_i=u$, exponent tuples of sum $p$ other than $(1,\dots,1)$ fall into cyclic orbits of size $p$ with equal coefficients. So the coefficient of $u^p$ is $D^p_{l,h}f$.

On the other hand $\sum_iV^h[u]=pV^h[u]=V^{h+1}[u^p]$, so this coefficient is $D_{l,h+1}f$. The second assertion is the chain rule, since $(\mathbf X+V^h[t])_{h'}=X_{h'}$ for $h'<h$ and $X_h+t$ for $h'=h$.
\end{proof}

\begin{lemma}[Removing one variable]\label{lem:remove}
Let $K$ be algebraically closed, $p>\kappa(m,N)$, $S$ as in Lemma~\ref{lem:norm}, and $y\in S$ the highest coordinate of positive level in one chain. If $I_c\cap K[S]\ne0$, then $I_{c+2}\cap K[S\setminus\{y\}]\ne0$.
\end{lemma}

\begin{proof}
Suppose not. Localizing at the nonzero elements of $K[S\setminus\{y\}]$ and contracting a maximal ideal containing $I_{c+2}$ gives a prime $\mathfrak p\supseteq I_{c+2}$ with $\mathfrak p\cap K[S\setminus\{y\}]=0$. For $0\ne f\in R_0$ let $\nu_{\mathfrak p}(f)$ be the least $Z$-weight of a coefficient of $\tau f$ not in $\mathfrak p$.

It is finite: if all coefficients lay in $\mathfrak p$, substituting $\mathbf Z\mapsto-\mathbf X+\mathbf Z$ would put the coefficients of $f$ in $\mathfrak p\cap K=0$. Since $(R_0/\mathfrak p)[Z]$ is a domain, $\nu_{\mathfrak p}$ is additive, and so is $\deg_{\rm wt}$.

Lemma~\ref{lem:norm} gives $R\in K[S]\cap I_{c+1}^\rho$ with $\deg_{\rm wt}R\le\rho N l!(N+1)^l<p\rho$, where $l\le2m$ is the number of coordinates not in $S$, so that $N l!(N+1)^l\le\kappa(m,N)<p$. A coefficient of $Z$-weight at most $\rho$ of $\tau$ of a product of $\rho$ elements of $I_{c+1}$ involves, in each term, a coefficient of $Z$-weight at most $1$ of some factor, which lies in $I_{c+2}\subseteq\mathfrak p$ by Lemma~\ref{lem:Ictrans}.

Hence $\nu_{\mathfrak p}(R)>\rho>\deg_{\rm wt}R/p$, and by additivity some irreducible factor $F\in K[S]$ of $R$ has $\nu_{\mathfrak p}(F)>\deg_{\rm wt}F/p$. Then $F\in\mathfrak p$, so $F$ involves $y$, and $\deg_{\rm wt}F\ge p/b$.

If $D_{j,0}F=0$ for both chains $j$ (we write $j$ for the chain index, as $l$ is the number of coordinates not in $S$), Lemma~\ref{lem:Dhp} gives $D_{j,h}F=0$ for all $j,h$ and then all partial derivatives of $F$ vanish; so $F$ is a $p$-th power since $K$ is perfect, contradicting irreducibility. Let $j$ be a chain with $G=D_{j,0}F\ne0$.

Coordinate $h$ of $\mathbf X_j+[t]$ depends only on $X_{j,0},\dots,X_{j,h}$ and $t$, and $S$ is an initial segment, so $F(\mathbf X+[t])\in K[S][t]$ and $G\in K[S]$; $G\in\mathfrak p$ since $\nu_{\mathfrak p}(F)>1/b$; and $\deg_{\rm wt}G\le\deg_{\rm wt}F-1/b$, so $F\nmid G$.

By Gauss's lemma $F$ and $G$ are coprime in $\operatorname{Frac}(K[S\setminus\{y\}])[y]$, and clearing denominators in a B\'ezout identity gives $0\ne c'\in K[S\setminus\{y\}]\cap\mathfrak p$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:homelim}]
\emph{Base change.} For fixed $\delta$, the set of homogeneous $h$ of degree $\delta$ with $h(X_0^b,Y_0^b)\in I_{4m+3}$ is a $K$-subspace whose extension to an algebraic closure is the corresponding space there, because the weight-graded pieces of $I_{4m+3}$ commute with base change. So we may assume $K$ algebraically closed.

\emph{Elimination.} $P\in I_0$. Removing the $2m$ coordinates of positive level by Lemma~\ref{lem:remove}, highest first in each chain, gives $I_{4m}\cap K[X_0,Y_0]\ne0$. Lemma~\ref{lem:norm} with $S=\{X_0,Y_0\}$, $l=2m$, gives
\[
 0\ne R_*\in K[X_0,Y_0]\cap J^\rho,\qquad J=I_{4m+1},\qquad\deg_{\rm wt}R_*\le\rho C_0,\quad C_0=N(2m)!(N+1)^{2m}.
\]

\emph{Returning from a power.} Let $U_*$ be a finite-dimensional space generating $J$. Lemma~\ref{lem:normal} over $L=K$ in $R_0[t']$ (transcendence degree $2n+1$), applied to $V=t'U_*$ with $\pi=0$, gives $B'\subseteq U_*$ spanned by at most $2n+1$ elements $g_i$ with $V^{s+1}\subseteq t'B'V^s+\sum_{j\le s}V^j$.

Comparing components of $t'$-degree $s+1$ gives $J^{s+1}\subseteq BJ^s$ for $B=(B')$, hence $J^{s+a}\subseteq B^a$ for $a\ge0$. Let $q'\ge s+\rho$ be a power of $p$ and $v=\lceil(s+(2n+1)q')/\rho\rceil$, so $\rho v\le(2n+2)q'$. Then
\[
 R_*^v\in J^{s+(2n+1)q'}\subseteq B^{(2n+1)q'}\subseteq(g_1^{q'},\dots,g_{2n+1}^{q'}),
\]
since every monomial of degree $(2n+1)q'$ in at most $2n+1$ generators contains a $q'$-th power. Write $R_*^v=\sum_iA_ig_i^{q'}$. Since $K$ is perfect, $R_0=\bigoplus_{0\le\alpha<q'}Z^\alpha R_0^{q'}$ over all coordinates $Z$. Writing $A_i=\sum_\alpha Z^\alpha A_{i\alpha}^{q'}$ and comparing with the unique decomposition of $R_*^v\in K[X_0,Y_0]$ gives $R_*^v=\sum_\alpha Z^\alpha G_\alpha^{q'}$ with $G_\alpha=\sum_iA_{i\alpha}g_i\in B\cap K[X_0,Y_0]$.

Some $G_\alpha\ne0$, and
\[
 q'\deg_{\rm wt}G_\alpha\le v\rho C_0\le(2n+2)q'C_0.
\]
Let $G\ne0$ be a homogeneous component of $G_\alpha$; then $G\in J\cap K[X_0,Y_0]$ and $\deg_{\rm wt}G\le\kappa(m,N)$.

\emph{Frobenius coefficient.} Choose a pair $(a_1,a_2)$, $0\le a_i<b$, maximal for the coordinatewise order among the residues modulo $b$ of exponent pairs of monomials $X_0^{e_1}Y_0^{e_2}$ of $G$. Since $G\in K[X_0,Y_0]$ and coordinate $0$ of a Witt sum is the sum, the translation coefficient $D_JG$ with $J$ the exponent $(a_1,a_2)$ at level $0$ equals $\sum_e g_e\binom{e_1}{a_1}\binom{e_2}{a_2}X_0^{e_1-a_1}Y_0^{e_2-a_2}$.

By Lucas's theorem $\binom{e_i}{a_i}\equiv\binom{e_i\bmod b}{a_i}$, which vanishes unless $e_i\bmod b\ge a_i$; by maximality only residues equal to $(a_1,a_2)$ contribute, with coefficient $1$. Hence $D_JG=h(X_0^b,Y_0^b)$ with $h\ne0$ homogeneous of degree $\delta\le\deg_{\rm wt}G\le\kappa(m,N)$, and $|J|=(a_1+a_2)/b<2$, so $D_JG\in I_{4m+3}$ by Lemma~\ref{lem:Ictrans}.
\end{proof}

\begin{lemma}[Homogenization]\label{lem:homogone}
Let $R\in K[X_0,\dots,X_m]\cap\mathcal V(k)$ be a polynomial in the coordinates of one Witt vector of length $n=m+1$. There is $R'$ in the coordinates of two Witt vectors $(\mathbf x,\mathbf w)$, homogeneous of weight $nk$, such that for every $K$-algebra $A$ and $x,y\in\W(A)$
\begin{equation}\label{eq:homog}
 R'(x,\,yx)=x_0^{\,nkb}\,R(y).
\end{equation}
If $R\ne0$, then $R'\ne0$.
\end{lemma}

\begin{proof}
Over $A_0=K[\mathbf x,\mathbf w][x_0^{-1}]$ write $\mathbf x=[x_0]\tilde{\mathbf x}$. By Lemma~\ref{lem:principal}(1), $\tilde{\mathbf x}^{\,b}=1$ in $\W_n(A_0)$, so $\mathbf x^{-1}=[x_0^{-1}]\tilde{\mathbf x}^{\,b-1}$, and by Lemma~\ref{lem:principal}(2)
\[
 (\mathbf x^{-1})_h=x_0^{-p^h}\bigl(\tilde{\mathbf x}^{\,b-1}\bigr)_h\in x_0^{-(h+1)p^h}K[\mathbf x]\subseteq x_0^{-np^h}K[\mathbf x]\qquad(h\le m),
\]
since $\tilde x_{h'}=x_{h'}x_0^{-p^{h'}}$ and the monomials of $(\tilde{\mathbf x}^{b-1})_h$ have ordinary weight at most $hp^h$. The coordinate $h$ of $\mathbf w\mathbf x^{-1}$ is a sum of monomials in the coordinates $(\mathbf x^{-1})_{h'}$ with $\sum p^{h'}=p^h$, so it lies in $x_0^{-np^h}K[\mathbf x,\mathbf w]$. As $R\in\mathcal V(k)$, $R(\mathbf w\mathbf x^{-1})\in x_0^{-nkb}K[\mathbf x,\mathbf w]$, and
\[
 R'(\mathbf x,\mathbf w):=x_0^{\,nkb}\,R(\mathbf w\mathbf x^{-1})\in K[\mathbf x,\mathbf w].
\]
Replacing $(\mathbf x,\mathbf w)$ by $([\lambda]\mathbf x,[\lambda]\mathbf w)$ fixes $\mathbf w\mathbf x^{-1}$ and multiplies $x_0^{nkb}$ by $\lambda^{nkb}$, so $R'$ is homogeneous of weight $nk$. The identity \eqref{eq:homog} holds over $K[\mathbf x,\mathbf y][x_0^{-1}]$, hence as a polynomial identity, hence for all $A,x,y$. Finally $R'(1,\mathbf y)=R(\mathbf y)$.
\end{proof}

\begin{lemma}[Elimination in one Witt variable]\label{lem:elim}
Let $n\ge1$, $a\ge n+1$ and $k\in\N$. There is $e_0\le\mathcal G_{a,1}(k)$ such that for every prime $p>e_0$, every field $K$ of characteristic $p$, Witt length $n$, $b=p^{n-1}$, and every nonzero $f\in K[X_0,\dots,X_{n-1}]\cap\mathcal V(k)$, there are exponent vectors $J_1,\dots,J_r$ with $|J_i|\le4n$, polynomials $A_i\in\mathcal V(e_0)$, and $h\in K[z]\setminus\{0\}$ with $\deg h\le e_0$ and
\[
 h\bigl(X_0^{\,b}\bigr)=\sum_{i=1}^rA_i\,D_{J_i}f .
\]
\end{lemma}

\begin{proof}
Put
\[
 m=n-1,\qquad N=nk+1,\qquad \kappa=\kappa(m,N),\qquad e_0=\kappa+4n.
\]

\emph{Numerics.} Let $Y=a+k+2\ge m+k+4$. Then $2n+2$, $N$, $N+1\le Y^2$ and $(2m)!\le(2m)^{2m}\le Y^{4m}$, so
\[
 e_0\le Y^2\cdot Y^2\cdot Y^{4m}\cdot Y^{4m}+Y^2\le Y^{8m+5}\le Y^{(a+10)^2}=G_a(k)\le\mathcal G_{a,1}(k),
\]
since $G_a$ is increasing with $G_a(y)\ge y$.

\emph{Homogeneous elimination.} Let $R'$ be the homogenization of $f$ from Lemma~\ref{lem:homogone}; it is nonzero and homogeneous of weight $nk\le N$ in two vectors $(\mathbf x,\mathbf w)$. Since $p>e_0>\kappa$, Proposition~\ref{prop:homelim} gives a nonzero homogeneous $h'(z_1,z_2)$ of degree $\delta\le\kappa$ with
\[
 h'\bigl(x_0^{\,b},w_0^{\,b}\bigr)=\sum_iA'_i\,D_{I_i}R',\qquad|I_i|\le4m+3 .
\]
Taking components of weight $\delta$, we may assume $A'_i$ homogeneous of weight $\delta-nk+|I_i|\le\delta$, using that $D_{I_i}R'=0$ if $|I_i|>nk$.

\emph{Dehomogenization.} Substitute $\mathbf x=1$, $\mathbf w=\mathbf Y$, where $\mathbf Y$ is the generic vector with coordinates $X_0,\dots,X_m$. Then $h(z)=h'(1,z)\ne0$ has degree at most $\delta$, and
\[
 h\bigl(X_0^{\,b}\bigr)=\sum_iA'_i(1,\mathbf Y)\,\bigl(D_{I_i}R'\bigr)(1,\mathbf Y),
\]
with $A'_i(1,\mathbf Y)\in\mathcal V(\delta)$. Over $K[\mathbf Y][[Z]]$, $1+\mathbf Z_x$ is a unit. Apply \eqref{eq:homog} with $x=1+\mathbf Z_x$ and $y=(\mathbf Y+\mathbf Z_w)(1+\mathbf Z_x)^{-1}$, and write $y=\mathbf Y+\mathbf Z'$ with
\[
 \mathbf Z'=(\mathbf Z_w-\mathbf Y\mathbf Z_x)(1+\mathbf Z_x)^{-1}.
\]
This gives
\[
 R'(1+\mathbf Z_x,\mathbf Y+\mathbf Z_w)=(1+Z_{x,0})^{nkb}\sum_J(D_Jf)(\mathbf Y)\,\mathbf Z'^J ,\qquad
 (D_IR')(1,\mathbf Y)=\sum_Jc_{I,J}\,D_Jf,
\]
with
\[
 c_{I,J}=\operatorname{coeff}_{Z^I}\bigl[(1+Z_{x,0})^{nkb}\mathbf Z'^J\bigr]\in K[\mathbf Y].
\]
Replacing $\mathbf Z$ by $[\lambda]\mathbf Z$ multiplies $\mathbf Z'$ by $[\lambda]$ times a unit with coordinates in $K[\mathbf Y][[\lambda Z]]$. Hence the coordinate $h$ of $\mathbf Z'$ has $Z$-weight at least $p^h$, and $c_{I,J}=0$ unless $|J|\le|I|$.

Replacing $(\mathbf Y,\mathbf Z_w)$ by $([\mu]\mathbf Y,[\mu]\mathbf Z_w)$ multiplies $\mathbf Z'$ by $[\mu]$. Hence $\mathbf Z'^J$ is homogeneous of weight $|J|$ in $(\mathbf Y,\mathbf Z_w)$, and $c_{I,J}\in\mathcal V(|J|)$. Therefore
\[
 h\bigl(X_0^{\,b}\bigr)=\sum_i\sum_{|J|\le|I_i|}A'_i(1,\mathbf Y)\,c_{I_i,J}\,D_Jf,
\]
with $|J|\le4m+3\le4n$ and coefficients in $\mathcal V(\delta+4n)\subseteq\mathcal V(e_0)$; also $\deg h\le\delta\le e_0$.
\end{proof}

\begin{lemma}[Frobenius elimination]\label{lem:frobenius}
For all $m,d$ there is $e'\le\mathcal G(m,d)$ with the following property. Let $p>\mathcal G(m,d)$ be prime, $K$ an infinite field of characteristic $p$, $n=m+1$, $S$ a $K$-algebra, $x\in\W(S)^\iota$, $\mathfrak B\subseteq S$ a $K$-subspace, $l\in\iota$ and $t'\in\N$. Let $Q\in\mathcal P_\iota\setminus\{0\}$ with $\operatorname{wt}_i\le db$ on its support for all $i$, and assume $(D_IQ)(x)\in\mathfrak B$ for all $I$ with $|I|\le(|\iota|-1)d+1$. Then
\[
 x_{l,0}^{\,e'b}\in K\,x_{l,0}^{(e'+t')b}\,\mathcal O_{[x_{l,0}]}\bigl(\mathcal G(m,d)(t'+1)\bigr)+\mathfrak B\,\mathcal O_x\bigl(\mathcal G(m,d)(t'+1)\bigr).
\]
\end{lemma}

\begin{proof}
Put $N=4n$, $a=m+2$, and let $e_0\le\mathcal G_{a,1}(Nd)$ be given by Lemma~\ref{lem:elim} with $k=Nd$; we take $e'=e_0$.

\emph{Numerics.} Write $G=G_a$. Since $(a+y+2)^2\ge4(a+2)y$ and $(y+2)^2\ge3y+1$, we have $G(y)\ge4(m+1)y$ and $G(y)\ge3y+1$; moreover $G$ is increasing and $G(y)\ge y$. Hence, with $Y=G^{[10]}(d)$,
\begin{equation}\label{eq:frobnum}
 e_0\le G^{[9]}(Nd)\le G^{[9]}(G(d))=Y,\qquad 2e_0+Nd+1\le3Y+1\le G^{[11]}(d)\le\mathcal G(m,d).
\end{equation}
In particular $p>e_0$ and $e'\le\mathcal G(m,d)$.

\emph{Reduction to one variable.} Write $Q=\sum_Jc_J(\mathbf X_l)\,\mathbf X_{\iota\setminus l}^J$ with $c_J\in K[X_{l,0},\dots,X_{l,m}]$, and order the exponent vectors $J$ lexicographically, variables of higher level first. Let $J^*$ be the largest $J$ with $c_J\ne0$ and $f=c_{J^*}$. Then $f\ne0$, $f\in\mathcal V(d)$ and $|J^*|\le(|\iota|-1)d$.

For $l'\ne l$ the Witt sum satisfies $(x+\mathbf Z)_{l',h}=Z_{l',h}+r_{l',h}$ with $r_{l',h}$ a polynomial in $x_{l'}$ and $Z_{l',0},\dots,Z_{l',h-1}$. As in the proof of Lemma~\ref{lem:wittgrid}, the coefficient of $Z_{\iota\setminus l}^{J^*}$ in $(x+\mathbf Z)_{\iota\setminus l}^{J}$ vanishes unless $J\ge J^*$, and equals $1$ for $J=J^*$. Hence, for every exponent vector $I_l$ in the coordinates of $\mathbf Z_l$,
\[
 \bigl(D_{(I_l,J^*)}Q\bigr)(x)=\operatorname{coeff}_{Z_l^{I_l}}f(x_l+\mathbf Z_l)=\bigl(D_{I_l}f\bigr)(x_l),
\]
and therefore $(D_{I_l}f)(y)\in\mathfrak B$ for $|I_l|\le1$, where $y=x_l$. Since $f\in\mathcal V(d)$ and Witt sums are isobaric, $(D_Jf)(y)\in\mathcal O_y(d)$ for all $J$.

\emph{Powers.} Let $F=f^N\ne0$; then $F\in\mathcal V(Nd)$. For $|J|\le N$,
\[
 (D_JF)(y)=\sum_{J_1+\dots+J_N=J}\ \prod_{i=1}^N(D_{J_i}f)(y),
\]
and in each term some $|J_i|\le1$. Hence $(D_JF)(y)\in\mathfrak B\cdot\mathcal O_y((N-1)d)$.

\emph{Elimination.} Lemma~\ref{lem:elim} applied to $F$ gives $h\ne0$ of degree at most $e_0$ with $h(X_0^b)=\sum_iA_iD_{J_i}F$. Evaluating at $y$, with $A_i(y)\in\mathcal O_y(e_0)$,
\[
 h\bigl(y_0^{\,b}\bigr)\in\mathfrak B\cdot\mathcal O_y\bigl(e_0+(N-1)d\bigr).
\]

\emph{One variable.} Let $e''\le e_0$ be the order of $h$ at $0$, $h(z)=\sum_{j=e''}^{e_0}h_jz^j$, $h_{e''}\ne0$, and $z=y_0^b$. Then
\[
 y_0^{\,e''b}=y_0^{(e''+1)b}\varphi_1+\beta_1,\qquad\varphi_1=-h_{e''}^{-1}\sum_{j>e''}h_jz^{\,j-e''-1},\quad\beta_1=h_{e''}^{-1}h(z),
\]
with $\deg_{y_0}\varphi_1\le e_0b$ and $\beta_1\in\mathfrak B\cdot\mathcal O_y(e_0+(N-1)d)$. Substituting this identity into itself,
\[
 y_0^{\,e''b}=y_0^{(e''+t')b}\varphi_1^{\,t'}+\beta_{t'},\qquad \beta_{t'}=\sum_{s<t'}y_0^{\,sb}\varphi_1^{\,s}\beta_1 ,
\]
and $y_0^{sb}\varphi_1^s\in\mathcal O_y(s(1+e_0))$, since $y_0$ has weight $b^{-1}$. Multiplying by $y_0^{(e_0-e'')b}\in\mathcal O_y(e_0)$,
\[
 y_0^{\,e_0b}\in K\,y_0^{(e_0+t')b}\,\mathcal O_{[y_0]}(t'e_0)+\mathfrak B\cdot\mathcal O_y\bigl(2e_0+Nd+t'(1+e_0)\bigr).
\]
Finally $\mathcal O_y\subseteq\mathcal O_x$, and $t'e_0\le\mathcal G(m,d)(t'+1)$ and $2e_0+Nd+t'(1+e_0)\le(2e_0+Nd+1)(t'+1)\le\mathcal G(m,d)(t'+1)$ by \eqref{eq:frobnum}.
\end{proof}

\begin{lemma}[Assembly]\label{lem:chainassembly}
Propositions~\ref{prop:weights}, \ref{prop:change}, \ref{prop:formalinv}, Lemmas~\ref{lem:wittfilt}, \ref{lem:grid}, \ref{lem:highcoef}, \ref{lem:tangentcoef}, \ref{lem:shapecoef}, \ref{lem:triangular} and~\ref{lem:frobenius} imply Proposition~\ref{prop:chain}.
\end{lemma}

This is proved in \S\ref{ss:chainproofs}.

\begin{proof}[Proof of Proposition~\ref{prop:chain}]
Lemma~\ref{lem:chainassembly}; the results it combines are proved above and in \S\ref{ss:chainproofs}.
\end{proof}

The stages $j=s,s-1,\dots,j_1$ are treated in decreasing order and the stage $\ast$ last. At stage $j$, Proposition~\ref{prop:change} moves the translation of $Q$ to the columns of $M_j$; Lemmas~\ref{lem:tangentcoef} and~\ref{lem:highcoef} treat the tangent and the coordinate columns; Lemmas~\ref{lem:shapecoef} and~\ref{lem:triangular} produce the factor $\theta(\beta_{j,f})$ through identity~(5) of Definition~\ref{def:wittdata}; Lemma~\ref{lem:frobenius} gives the last generator.

The vanishing index rises by one after each pass through the stages and stays below $(\Theta+1)b$ for the constant $\Theta$ of \S\ref{ss:chainproofs}, which bounds $\mathrm{len}$.

\subsection{Proofs of the chain lemmas}\label{ss:chainproofs}
We prove Lemmas~\ref{lem:shapecoef}, \ref{lem:triangular} and~\ref{lem:chainassembly} of \S\ref{ss:chain}; the last one is derived from the statements of \S\S\ref{ss:wittfilt}--\ref{ss:chain} and from the first two. The tools are the filtrations of Lemma~\ref{lem:wittfilt}, applied to coefficient filtrations of polynomial rings, together with Propositions~\ref{prop:weights} and~\ref{prop:change}. Throughout, $n=m+1$, $b=p^m$, $\Gamma\ge2m+2$; recall $\mathcal V(\gamma)=0$, hence $\mathcal O_y(\gamma)=0$ for every $y$, if $\gamma<0$.

\subsubsection{Three auxiliary facts}
We prove Lemmas~\ref{cp:filt2}, \ref{cp:index} and~\ref{cp:inverse} on filtrations indexed by $\Z^2$, on the index filtration and on inverses of Witt vectors.
For an exponent vector $J$ on the coordinates $(o,h)$, $0\le h\le m$, of a family of Witt variables $\mathbf Z_o$ put $\operatorname{wt}(J)=\sum_o\operatorname{wt}_o(J)=\sum_{o,h}J_{o,h}p^h$. Since $\Gamma-2h\ge2$ for $h\le m$,
\begin{equation}\label{eq:cp-indwt}
 \operatorname{ind}_\Gamma(J)\ \ge\ 2\operatorname{wt}(J),\qquad\text{hence}\qquad |J|=\frac{\operatorname{wt}(J)}b\le\frac{\operatorname{ind}_\Gamma(J)}{2b}.
\end{equation}

\begin{lemma}\label{cp:filt2}
Lemma~\ref{lem:wittfilt} holds for filtrations $(F_d)_{d\in\Z^2}$ indexed by $\Z^2$ with the componentwise order, with $\gamma\in\Z^2$ and $\alpha\in\N^2$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:wittfilt} uses only that each $F_d$ is an additive subgroup, that $F$ is increasing and multiplicative with $1\in F_0$, that the Witt addition and negation polynomials are isobaric, identity~\eqref{eq:VV} ($\operatorname{char}S=p$), and $\alpha\ge0$ in the comparisons $(\gamma+\alpha i)p^i\le(\gamma+\alpha h)p^i$ $(i\le h)$, $(\gamma+\alpha i)p^i\le(\gamma-\alpha+\alpha h)p^i$ $(i<h)$, $\gamma p^h\le(\gamma+\alpha h)p^h$ and $\gamma p^h\le(\gamma-\alpha+\alpha h)p^h$ $(h\ge1)$.

Each of these steps is valid verbatim for the index set $\Z^2$ with the componentwise order, as $\alpha\in\N^2$ and multiplication by $p^i$ preserves this order.
\end{proof}

\begin{lemma}\label{cp:index}
Let $S$ be a ring of characteristic $p$ and $\mathbf Z_o$ $(o\in\mathcal I)$ generic Witt vectors of length $n$ over $S[Z]=S[Z_{o,h}]$. Put $H_d=\operatorname{span}_S\{Z^J:\operatorname{ind}_\Gamma(J)\ge-d\}$ and, for $N\in\N$, $\mathfrak a_N=H_{-N}$.
\begin{enumerate}
\item $(H_d)$ satisfies the hypotheses of Lemma~\ref{lem:wittfilt}; $\mathbf Z_o\in\mathcal W^2_{-\Gamma}$ and $\W(S)\subseteq\mathcal W^2_0$ for this filtration.
\item $\mathfrak a_N$ is an ideal, $A_N=S[Z]/\mathfrak a_N$ has the $S$-basis $\{Z^J:\operatorname{ind}_\Gamma(J)<N\}$, and every $Z_{o,h}$ is nilpotent in $A_N$.
\item If $\mathbf a\in\W(S[Z])$ is a product of $q$ factors in $\mathcal W^2_{-\Gamma}$ and of factors in $\mathcal W^2_0$, and $q\Gamma-2m\ge N$, then the coordinates $\mathbf a_h$, $h\le m$, lie in $\mathfrak a_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\operatorname{ind}_\Gamma$ is additive and nonnegative, $H_dH_{d'}\subseteq H_{d+d'}$, $1\in H_0$ and $H_d$ increases. The coordinate $Z_{o,h}$ has index $p^h(\Gamma-2h)$, so $Z_{o,h}\in H_{(-\Gamma+2h)p^h}$. Constants lie in $H_0\subseteq H_{2hp^h}$.
(2) $\mathfrak a_N=H_{-N}$ and $H_0H_{-N}\subseteq H_{-N}$. The monomial $Z_{o,h}^N$ has index at least $N$.
(3) By Lemma~\ref{lem:wittfilt}(1), $\mathbf a\in\mathcal W^2_{-q\Gamma}$, so
\[
 \mathbf a_h\in H_{(-q\Gamma+2h)p^h},\qquad (q\Gamma-2h)p^h\ge q\Gamma-2m\ge N.
\]
\end{proof}

\begin{lemma}\label{cp:inverse}
Let $S$ be a $K$-algebra of characteristic $p$, $u,u_1\in\W(S)$ with $uu_1=1$. Then for $0\le h\le m$
\[
 u_0^{(2h+1)p^h}\,(u_1)_h\in\mathcal O_u\bigl((2h+1)p^h/b\bigr).
\]
\end{lemma}

\begin{proof}
$u_0$ is a unit of $S$. Put $\Psi_d=u_0^{-d}\,\mathcal O_u(d/b)$ for $d\ge0$ and $\Psi_d=\{0\}$ for $d<0$. Since $u_0\in\mathcal O_u(1/b)$, we have $u_0^{-d}o=u_0^{-d-1}(u_0o)$ with $u_0o\in\mathcal O_u((d+1)/b)$, so $\Psi_d\subseteq\Psi_{d+1}$; also $1\in\Psi_0$ and $\Psi_d\Psi_{d'}\subseteq\Psi_{d+d'}$ by Proposition~\ref{prop:weights}(1).

Let $\xi=[u_0^{-1}]\,u$. By Teichm\"uller scaling $\xi_h=u_0^{-p^h}u_h\in\Psi_{p^h}$, and $\xi_0=1$. Hence $1-\xi\in\mathcal W^0_1$ has vanishing coordinate $0$, and Lemma~\ref{lem:wittfilt}(2) gives $1-\xi\in\mathcal W^2_{-1}$. Since $1-\xi\in V\W(S)$,
\[
 \xi\cdot\sum_{i=0}^{m}(1-\xi)^i=1-(1-\xi)^{m+1}\equiv1\pmod{V^{m+1}\W(S)} .
\]
The inverse of $\xi$ is unique, so $u_1=[u_0^{-1}]\xi^{-1}\equiv[u_0^{-1}]\sum_{i\le m}(1-\xi)^i$ modulo $V^{m+1}$. Now $(1-\xi)^i\in\mathcal W^2_{-i}\subseteq\mathcal W^2_0$ and $[u_0^{-1}]\in\mathcal W^2_1$, because $u_0^{-1}\in\Psi_1$. By Lemma~\ref{lem:wittfilt}(1), $(u_1)_h\in\Psi_{(1+2h)p^h}$ for $h\le m$, which is the assertion.
\end{proof}

\subsubsection{Local coordinates of a shape}
We prove Lemma~\ref{lem:shapecoef}.
Fix the data of Lemma~\ref{lem:shapecoef}; write $\vartheta$ for the vanishing index, so $(D_IQ)(x)\in\mathfrak B$ whenever $\operatorname{ind}_\Gamma(I)<\vartheta b$, and put
\[
 \mathfrak n=(\vartheta+1)b+1,\qquad u_1=u^{-1},\qquad \Upsilon=(u,u',t),\qquad \mathcal I=\{\ast\}\sqcup\iota .
\]
Let $\mathbf Z_o$ $(o\in\mathcal I)$ be generic Witt vectors over $S[Z]$, $\mathbf h=\delta\,u_1\mathbf Z_\ast$, and for $e\in\Z$
\[
 (1+\mathbf h)^{[e]}=(1+\mathbf h)^{e_+}\Bigl(\sum_{i<\mathfrak n}(-\mathbf h)^i\Bigr)^{e_-},\qquad e_\pm=\max(\pm e,0).
\]
Then $(1+\mathbf h)^{[e]}=\sum_{i\ge0}a_i(e)\mathbf h^i$ with $a_i(e)\in\Z$, $a_0(e)=1$, $a_1(e)=e$ (as $\mathfrak n\ge2$), and
\begin{equation}\label{eq:cp-geom}
 (1+\mathbf h)^{[e]}(1+\mathbf h)^{[-e]}=\bigl(1-(-\mathbf h)^{\mathfrak n}\bigr)^{|e|}.
\end{equation}
Define the deformed point and the polynomial
\begin{equation}\label{eq:cp-P}
 \tilde x_l=x_l\,(1+\mathbf h)^{[e_l]}(1+\mathbf Z_l),\qquad P=Q(\tilde x)=\sum_JP_JZ^J\in S[Z],
\end{equation}
the matrix $\nu\in\W(S)^{\iota\times\mathcal I}$ and the substitution $g$,
\[
 \nu_{l\ast}=\delta\,e_lu_1x_l,\quad \nu_{ll'}=[l=l']\,x_l;\qquad
 \mathbf g_\ast=\mathbf Z_\ast,\quad \mathbf g_l=(1+\mathbf Z_l+e_l\mathbf h)(1+\mathbf h)^{[-e_l]}-1,
\]
and $M_0(J,I)=\operatorname{coeff}_{Z^I}\prod_{o,h}(\mathbf g_{o,h})^{J_{o,h}}$.

\begin{lemma}\label{cp:sc-sub}
For every $I$ with $\operatorname{ind}_\Gamma(I)<\mathfrak n$,
\[
 \operatorname{coeff}_{Z^I}Q(x+\nu\mathbf Z)=\sum_JP_J\,M_0(J,I).
\]
\end{lemma}

\begin{proof}
Work in $A=A_{\mathfrak n}$ of Lemma~\ref{cp:index}. The coordinates of $\mathbf h^{\mathfrak n}$ are those of a product of $\mathfrak n$ factors $\mathbf Z_\ast$ and of constants, so they vanish in $A$ by Lemma~\ref{cp:index}(3) ($\mathfrak n\Gamma-2m\ge\mathfrak n$). By \eqref{eq:cp-geom}, $(1+\mathbf h)^{[e]}(1+\mathbf h)^{[-e]}=1$ in $\W_n(A)=\W(A)/V^n\W(A)$.

Let $\phi$ be the $S$-algebra map $Z_{o,h}\mapsto\mathbf g_{o,h}$. The coordinates of index $\le m$ of a Witt polynomial expression depend only on the coordinates of index $\le m$ of its arguments, and $\phi(\mathbf h)=\mathbf h$; hence in $\W(A)$, modulo $V^{n}$,
\[
 \W(\phi)(\tilde x_l)=x_l(1+\mathbf h)^{[e_l]}(1+\mathbf Z_l+e_l\mathbf h)(1+\mathbf h)^{[-e_l]}=x_l+x_l\mathbf Z_l+\delta e_lu_1x_l\mathbf Z_\ast=x_l+\sum_o\nu_{lo}\mathbf Z_o .
\]
Applying $Q$ gives $\phi(P)\equiv Q(x+\nu\mathbf Z)$ modulo $\mathfrak a_{\mathfrak n}$, and $\phi(P)=\sum_JP_J\prod_{o,h}\mathbf g_{o,h}^{J_{o,h}}$. Compare the coefficients of $Z^I$, $\operatorname{ind}_\Gamma(I)<\mathfrak n$.
\end{proof}

\begin{lemma}\label{cp:sc-M0}
Assume $\delta\le1$. For all $J,I$: if $M_0(J,I)\ne0$ then $\operatorname{ind}_\Gamma(J)\le\operatorname{ind}_\Gamma(I)$, and for every $a\in\N$ with $\operatorname{ind}_\Gamma(I)\le\operatorname{ind}_\Gamma(J)+a$,
\[
 u_0^{\delta a}\,M_0(J,I)\in\mathcal O_u(a/b).
\]
\end{lemma}

\begin{proof}
Put $\Phi(e)=\{s\in S:u_0^{\delta e}s\in\mathcal O_u(e/b)\}$ for $e\ge0$ and $\Phi(e)=\{0\}$ for $e<0$; it is increasing ($u_0\in\mathcal O_u(1/b)$) and multiplicative, with $1\in\Phi(0)$. On $S[Z]$ let
\[
 F_d=\{f:\ \operatorname{coeff}_{Z^J}f\in\Phi(\operatorname{ind}_\Gamma(J)+d)\ \text{for all }J\}.
\]
By additivity of $\operatorname{ind}_\Gamma$, $F_dF_{d'}\subseteq F_{d+d'}$, and $F$ satisfies the hypotheses of Lemma~\ref{lem:wittfilt}; a constant $s$ lies in $F_d$ iff $s\in\Phi(d)$. With $\alpha=2$:
\begin{itemize}
\item $\mathbf Z_o\in\mathcal W^2_{-\Gamma}$, since $Z_{o,h}$ has index $p^h(\Gamma-2h)$ and $1\in\Phi(0)$;
\item integers lie in $\mathcal W^2_0$, and $u_1\in\mathcal W^2_1$ if $\delta=1$, by Lemma~\ref{cp:inverse};
\item hence $\mathbf h\in\mathcal W^2_{1-\Gamma}$ and, for $i\ge2$, $\mathbf h^i\in\mathcal W^2_{i(1-\Gamma)}\subseteq\mathcal W^2_{-\Gamma}$, $\mathbf Z_l\mathbf h^i\in\mathcal W^2_{-\Gamma}$ ($i\ge1$), because $\Gamma\ge2$.
\end{itemize}
Since $a_1(-e)=-e$,
\[
 \mathbf g_l=\mathbf Z_l+\sum_{i\ge2}\bigl(a_i(-e_l)+e_la_{i-1}(-e_l)\bigr)\mathbf h^i+\sum_{i\ge1}a_i(-e_l)\,\mathbf Z_l\mathbf h^i\in\mathcal W^2_{-\Gamma}
\]
(the linear terms in $\mathbf h$ cancel). Thus $\mathbf g_{o,h}\in F_{(-\Gamma+2h)p^h}$ for all $o,h$, and the monomial $\prod\mathbf g_{o,h}^{J_{o,h}}$ lies in $F_{-\operatorname{ind}_\Gamma(J)}$. Its coefficient of $Z^I$ lies in $\Phi(\operatorname{ind}_\Gamma(I)-\operatorname{ind}_\Gamma(J))$, which is $\{0\}$ if $\operatorname{ind}_\Gamma(I)<\operatorname{ind}_\Gamma(J)$ and is contained in $\Phi(a)$ otherwise.
\end{proof}

Let $\mathsf A\in\W(S)^{\mathcal I\times\kappa}$, $\mathsf A_{\ast a}=y(\ast,a)$, $\mathsf A_{la}=y(l,a)$. Since $u$ is a unit, the hypothesis $u\,v_{la}=x_l(u\,y(l,a)+e_l\,y(\ast,a))$ and the alternative ($\delta=1$, or $y(\ast,\cdot)=0$) give
\begin{equation}\label{eq:cp-vnuA}
 v=\nu \mathsf A .
\end{equation}
Let $M^{\mathrm{ch}}(I',I)$ be the polynomials of Proposition~\ref{prop:change} for $\mathcal I\times\kappa$ matrices, and for $\operatorname{ind}_\Gamma(I)<(\vartheta+1)b$ put
\[
 M(J,I)=\sum_{I'}M_0(J,I')\,M^{\mathrm{ch}}(I',I)(\mathsf A),
\]
and $M(J,I)=0$ otherwise. The sum is finite: by Proposition~\ref{prop:change}(1), $M^{\mathrm{ch}}(I',I)\ne0$ forces $\operatorname{wt}(I')=\operatorname{wt}(I)$.

\begin{lemma}\label{cp:sc-M}
Let $\operatorname{ind}_\Gamma(I)<(\vartheta+1)b$. Then:
\begin{enumerate}
\item $\operatorname{coeff}_{Y^I}Q(x+v\mathbf Y)=\sum_JP_J\,M(J,I)$;
\item $M(J,I)\ne0\Rightarrow\operatorname{ind}_\Gamma(J)\le\operatorname{ind}_\Gamma(I)$;
\item $u_0^{ab}M(J,I)\in\mathcal O_w\bigl(4c(k+1)\bigr)$ for $0\le a\le k+1$;
\item if $\operatorname{ind}_\Gamma(I)<\operatorname{ind}_\Gamma(J)+b$, then $u_0^{\delta b}M(J,I)\in\mathcal O_{(u,y)}(k+2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{eq:cp-vnuA} and Proposition~\ref{prop:change}(2),
\[
 \operatorname{coeff}_{Y^I}Q(x+\nu \mathsf A\mathbf Y)=\sum_{I'}\operatorname{coeff}_{Z^{I'}}Q(x+\nu\mathbf Z)\,M^{\mathrm{ch}}(I',I)(\mathsf A).
\]
 If $M^{\mathrm{ch}}(I',I)\ne0$, then $\operatorname{ind}_\Gamma(I')\le\operatorname{ind}_\Gamma(I)<\mathfrak n$ by Proposition~\ref{prop:change}(1), and Lemma~\ref{cp:sc-sub} applies to $I'$.

(2) A nonzero term has $\operatorname{ind}_\Gamma(J)\le\operatorname{ind}_\Gamma(I')\le\operatorname{ind}_\Gamma(I)$ by Lemma~\ref{cp:sc-M0} and Proposition~\ref{prop:change}(1).

For (3) and (4) fix a nonzero term and put $e'=\operatorname{ind}_\Gamma(I')-\operatorname{ind}_\Gamma(J)\in[0,(\vartheta+1)b)$. Each monomial $\mathsf A^{\mathbf b}$ of $M^{\mathrm{ch}}(I',I)$ has $|\mathbf b|=|I|<(\vartheta+1)/2$ by \eqref{eq:cp-indwt}, and the entries of $\mathsf A$ are coordinates of $y$; so
\begin{equation}\label{eq:cp-Mch}
 M^{\mathrm{ch}}(I',I)(\mathsf A)\in\mathcal O_y\bigl((\vartheta+1)/2\bigr)\cap\mathcal O_w\bigl(c(\vartheta+1)/2\bigr)
\end{equation}
by Proposition~\ref{prop:weights}(4), the $y$ having weight at most $c$ over $w$.

(3) By Lemma~\ref{cp:sc-M0} with $a=e'$, $M_0(J,I')=u_0^{-\delta e'}o$ with $o\in\mathcal O_u(\vartheta+1)\subseteq\mathcal O_w(c(\vartheta+1))$. Since $u$ and $u^{-1}$ have weight at most $c$ over $w$, $u_0^{\pm1}\in\mathcal O_w(c/b)$, and $|ab-\delta e'|\le(k+\vartheta+2)b$. Hence
\[
 u_0^{ab}M_0(J,I')M^{\mathrm{ch}}(I',I)(\mathsf A)\in\mathcal O_w\Bigl(c(k+\vartheta+2)+c(\vartheta+1)+\tfrac c2(\vartheta+1)\Bigr)\subseteq\mathcal O_w\bigl(4c(k+1)\bigr),
\]
using $\vartheta\le k$.

(4) Now $e'\le\operatorname{ind}_\Gamma(I)-\operatorname{ind}_\Gamma(J)<b$, and Lemma~\ref{cp:sc-M0} with $a=b$ gives $u_0^{\delta b}M_0(J,I')\in\mathcal O_u(1)$. With \eqref{eq:cp-Mch}, the term lies in $\mathcal O_{(u,y)}(1+(\vartheta+1)/2)\subseteq\mathcal O_{(u,y)}(k+2)$.
\end{proof}

\begin{lemma}\label{cp:sc-low}
For every $J$ with $\operatorname{ind}_\Gamma(J)<\vartheta b$, $P_J\in\mathfrak B\cdot\mathcal O_w(c\vartheta)$.
\end{lemma}

\begin{proof}
Write $\tilde x_l=x_l+\mathbf R_l$ with $\mathbf R_l=x_l\bigl((1+\mathbf h)^{[e_l]}(1+\mathbf Z_l)-1\bigr)$. Specializing the generic identity $Q(x+\mathbf Y)=\sum_I(D_IQ)(x)Y^I$ along $Y_{l,h}\mapsto\mathbf R_{l,h}$ gives
\begin{equation}\label{eq:cp-taylor}
 P=\sum_I(D_IQ)(x)\,\mathbf R^I,\qquad \mathbf R^I=\prod_{l,h}\mathbf R_{l,h}^{I_{l,h}} .
\end{equation}
\emph{Index.} For the filtration $H$ of Lemma~\ref{cp:index}, $x_l,u_1\in\mathcal W^2_0$ and $\mathbf Z_o,\mathbf h\in\mathcal W^2_{-\Gamma}$. So $(1+\mathbf h)^{[e]}-1=\sum_{i\ge1}a_i(e)\mathbf h^i\in\mathcal W^2_{-\Gamma}$, the identity $(1+\mathbf h)^{[e]}(1+\mathbf Z_l)-1=\bigl((1+\mathbf h)^{[e]}-1\bigr)(1+\mathbf Z_l)+\mathbf Z_l$ gives $\mathbf R_l\in\mathcal W^2_{-\Gamma}$, and $\mathbf R^I\in H_{-\operatorname{ind}_\Gamma(I)}$.

Thus $\operatorname{coeff}_{Z^J}\mathbf R^I\ne0\Rightarrow\operatorname{ind}_\Gamma(I)\le\operatorname{ind}_\Gamma(J)$.

\emph{Weight.} Let $G_d=\{f:\operatorname{coeff}_{Z^J}f\in\mathcal O_w(c(d+\operatorname{wt}J)/b)\ \forall J\}$, a filtration as in Lemma~\ref{lem:wittfilt} by Proposition~\ref{prop:weights}(1). With $\alpha=0$: $x_l,u_1\in\mathcal W^0_1$ (weight at most $c$ over $w$), $\mathbf Z_o\in\mathcal W^0_{-1}$ ($Z_{o,h}$ has $\operatorname{wt}=p^h$), integers lie in $\mathcal W^0_0$, so
\[
 \mathbf h\in\mathcal W^0_0,\qquad (1+\mathbf h)^{[e]}(1+\mathbf Z_l)\in\mathcal W^0_0,\qquad \mathbf R_l\in\mathcal W^0_1.
\]
Hence $\mathbf R^I\in G_{\operatorname{wt}I}$, i.e.
\[
 \operatorname{coeff}_{Z^J}\mathbf R^I\in\mathcal O_w\bigl(c(|I|+|J|)\bigr).
\]
For $\operatorname{ind}_\Gamma(J)<\vartheta b$ only $I$ with $\operatorname{ind}_\Gamma(I)\le\operatorname{ind}_\Gamma(J)<\vartheta b$ contribute to $P_J$ in \eqref{eq:cp-taylor}; for them $(D_IQ)(x)\in\mathfrak B$ and $|I|+|J|<\vartheta$ by \eqref{eq:cp-indwt}.
\end{proof}

\begin{lemma}\label{cp:sc-high}
Assume ($\delta=1$, $\varepsilon=0$) or $\delta=0$, and let $\operatorname{ind}_\Gamma(J)<(\vartheta+1)b$. Then
\[
 u_0^{Nb}P_J\in K\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\mathcal O_\Upsilon(k+\vartheta+1)+\mathfrak B\cdot\mathcal O_w\bigl(c(N+2\vartheta)\bigr).
\]
\end{lemma}

\begin{proof}
Work in $A=A_{\mathfrak n}$; there $\mathbf h^{\mathfrak n}=0$ and every $Z_{o,0}$ is nilpotent (Lemma~\ref{cp:index}). Put
\[
 \tilde u=u+\delta\mathbf Z_\ast=u(1+\mathbf h),\qquad \tilde u'_l=u'_l(1+\mathbf Z_l),\qquad \tilde t_l=t_{l,0}\sum_{i<\mathfrak n}(-Z_{l,0})^i=t_{l,0}(1+Z_{l,0})^{-1}.
\]
\emph{The hypotheses of the local form hold at $(\tilde x,\tilde u,\tilde u',\tilde t)$ over $A$.} The coordinates $\tilde x_{l,0}=x_{l,0}(1+h_0)^{[e_l]}(1+Z_{l,0})$, $h_0=\delta u_0^{-1}Z_{\ast,0}$, and $\tilde u_0=u_0+\delta Z_{\ast,0}$ are units of $A$.

Next $\tilde t_l\tilde u'_{l,0}=t_{l,0}u'_{l,0}=u_0^\varepsilon=\tilde u_0^\varepsilon$, by coordinate $0$ of $t_lu'_l=u^\varepsilon$ and because $\varepsilon=0$ or $\delta=0$. Finally, if $e_l\ge0$, then $x_l=u^{e_l}u'_l$ and
\[
 \tilde x_l=u^{e_l}(1+\mathbf h)^{e_l}u'_l(1+\mathbf Z_l)=\tilde u^{e_l}\tilde u'_l ;
\]
if $e_l<0$, then $x_lu^{-e_l}=u'_l$ and, by \eqref{eq:cp-geom} and $\mathbf h^{\mathfrak n}=0$,
\[
 \tilde x_l\tilde u^{-e_l}=x_lu^{-e_l}\,(1+\mathbf h)^{[e_l]}(1+\mathbf h)^{-e_l}(1+\mathbf Z_l)=u'_l(1+\mathbf Z_l)=\tilde u'_l .
\]
\emph{The local form.} Definition~\ref{def:kinds} gives, in $A$,
\begin{equation}\label{eq:cp-local}
 \tilde u_0^{Nb}\,P=\Bigl(\prod_l\tilde x_{l,0}\Bigr)^{Db}\tilde R,\qquad \tilde R=R\bigl(\tilde u,\tilde u',[\tilde t]\bigr).
\end{equation}
In $A$, $(1+h_0)^{[e]}=(1+h_0)^e$, and since $K$ has characteristic $p$,
\[
 \Bigl(\prod_l\tilde x_{l,0}\Bigr)^{Db}=\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\Xi,\qquad \Xi=(1+h_0^b)^{D\sum_le_l}\prod_l(1+Z_{l,0}^b)^D .
\]
Multiplying \eqref{eq:cp-local} by $\Xi^{-1}$ and expanding $\tilde u_0^{Nb}=u_0^{Nb}(1+h_0^b)^N$ gives
\[
 G\,P=\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\tilde R,\qquad G=u_0^{Nb}(1+h_0^b)^{N-D\sum_le_l}\prod_l(1+Z_{l,0}^b)^{-D}=\sum_{J'}G_{J'}Z^{J'} .
\]
Here $G_0=u_0^{Nb}$, and for $J'\ne0$ the monomial is $Z^{J'}=Z_{\ast,0}^{r_\ast b}\prod_lZ_{l,0}^{r_lb}$ with
\[
 \operatorname{ind}_\Gamma(J')=\Gamma b(r_\ast+\sum_lr_l)\ge\Gamma b,
\]
and $G_{J'}\in\Z\,u_0^{(N-r_\ast)b}$. Since $\operatorname{ind}_\Gamma(J')<(\vartheta+1)b$ for the relevant $J'$, $r_\ast\le\vartheta$, so $G_{J'}\in\mathcal O_w(c(N+\vartheta))$. Comparing coefficients of $Z^J$,
\[
 u_0^{Nb}P_J=\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\tilde R_J-\sum_{J'\ne0}G_{J'}P_{J-J'} .
\]
In the sum,
\[
 \operatorname{ind}_\Gamma(J-J')\le\operatorname{ind}_\Gamma(J)-\Gamma b<\vartheta b,
\]
so Lemma~\ref{cp:sc-low} gives $G_{J'}P_{J-J'}\in\mathfrak B\cdot\mathcal O_w(c(N+2\vartheta))$.

\emph{The coefficient $\tilde R_J$.} On $A$ let $\Phi'_d=\{f:\operatorname{coeff}_{Z^J}f\in\mathcal O_\Upsilon((d+\operatorname{wt}J)/b)\ \forall J,\ \operatorname{ind}_\Gamma(J)<\mathfrak n\}$; it is a filtration as in Lemma~\ref{lem:wittfilt}, because a coefficient of index $<\mathfrak n$ of a product in $A$ only involves coefficients of index $<\mathfrak n$.

With $\alpha=0$: $u,u'_l\in\mathcal W^0_1$, $\mathbf Z_o\in\mathcal W^0_0$, so $\tilde u,\tilde u'_l\in\mathcal W^0_1$; the coefficient of $Z_{l,0}^i$ in $\tilde t_l$ is $\pm t_{l,0}\in\mathcal O_\Upsilon((1+i)/b)$, so $[\tilde t_l]\in\mathcal W^0_1$.

A monomial of normalized weight at most $k$ in the coordinates of $(\tilde u,\tilde u',[\tilde t])$ therefore lies in $\Phi'_{kb}$. As $R\in\mathcal V(k)$ and $|J|<(\vartheta+1)/2$,
\[
 \tilde R_J\in\mathcal O_\Upsilon(k+|J|)\subseteq\mathcal O_\Upsilon(k+\vartheta+1).
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:shapecoef}]
By $u\,v_{la}=x_l(\cdots)$ the hypotheses of Lemmas~\ref{cp:sc-sub}--\ref{cp:sc-high} hold; note $N+\delta\le k+1$ and $\vartheta\le k$. By Lemma~\ref{cp:sc-M}(1),
\[
 u_0^{(N+\delta)b}\operatorname{coeff}_{Y^I}Q(x+v\mathbf Y)=\sum_JP_J\cdot u_0^{(N+\delta)b}M(J,I),
\]
and only $J$ with $\operatorname{ind}_\Gamma(J)\le\operatorname{ind}_\Gamma(I)<(\vartheta+1)b$ occur, by Lemma~\ref{cp:sc-M}(2).

\emph{Case $\operatorname{ind}_\Gamma(J)<\vartheta b$.} By Lemma~\ref{cp:sc-low} and Lemma~\ref{cp:sc-M}(3) with $a=N+\delta$,
\[
 P_J\,u_0^{(N+\delta)b}M(J,I)\in\mathfrak B\cdot\mathcal O_w\bigl(c\vartheta+4c(k+1)\bigr)\subseteq\mathfrak B\cdot\mathcal O_w\bigl((c+k+2)^{10}\bigr).
\]
\emph{Case $\vartheta b\le\operatorname{ind}_\Gamma(J)$.} Then $\operatorname{ind}_\Gamma(I)<\operatorname{ind}_\Gamma(J)+b$. Write $P_Ju_0^{(N+\delta)b}M(J,I)=(u_0^{Nb}P_J)(u_0^{\delta b}M(J,I))$. By Lemma~\ref{cp:sc-high} the first factor is $\alpha+\beta$ with $\alpha\in K(\prod_lx_{l,0})^{Db}\mathcal O_\Upsilon(k+\vartheta+1)$ and $\beta\in\mathfrak B\mathcal O_w(c(N+2\vartheta))$.

By Lemma~\ref{cp:sc-M}(4), $\alpha\,u_0^{\delta b}M(J,I)\in K(\prod_lx_{l,0})^{Db}\mathcal O_{(u,u',t,y)}(k+\vartheta+1+k+2)$; by Lemma~\ref{cp:sc-M}(3) with $a=\delta$, $\beta\,u_0^{\delta b}M(J,I)\in\mathfrak B\cdot\mathcal O_w(c(N+2\vartheta)+4c(k+1))$.

Since $k+\vartheta+1+k+2\le3k+3\le(k+2)^{10}$ and $c(N+2\vartheta)+4c(k+1)\le7c(k+1)\le(c+k+2)^{10}$, the sum over $J$ lies in the asserted space.
\end{proof}

\subsubsection{Triangular factors}
We prove Lemma~\ref{lem:triangular}.
Matrix indices run over $\{0,\dots,N_0-1\}$; we write $r_i=\sum_k\operatorname{wt}_{(i,k)}(I)$, $c_k=\sum_i\operatorname{wt}_{(i,k)}(I)$ and $d_i=\operatorname{wt}_{(i,i)}(I)$, and use the truncated difference $(T'-2y'-1)_+$ as exponent.

\begin{lemma}\label{cp:diag}
Under the hypotheses of Lemma~\ref{lem:triangular}, assume $I_{(i,k),h}=0$ whenever $k<i$. Then for every $i\ge j$
\[
 d_i\ge(T'-2y')b,\qquad I_{(i,i),0}\ge(T'-2y'-1)_+\,b .
\]
\end{lemma}

\begin{proof}
For $k\ge j$ let $c'_k=\sum_{j\le i\le k}\operatorname{wt}_{(i,k)}(I)\le c_k\le T'b$. Since $I$ lives on $k\ge i$, both $\sum_{i\ge j}r_i$ and $\sum_{k\ge j}c'_k$ equal the total weight of the entries $(i,k)$ with $i\ge j$, hence
\[
 \sum_{i\ge j}(T'b-r_i)=\sum_{k\ge j}(T'b-c'_k)\le y'b,
\]
with nonnegative summands. Fix $i_0\ge j$. Then $r_{i_0}\ge T'b-y'b$. The entries $(i,k)$ with $j\le i\le i_0<k$ have total weight
\[
 \sum_{i=j}^{i_0}r_i-\sum_{k=j}^{i_0}c'_k\le(i_0-j+1)T'b-\bigl((i_0-j+1)T'b-y'b\bigr)=y'b,
\]
and they contain the entries $(i_0,k)$, $k>i_0$. Hence
\[
 d_{i_0}=r_{i_0}-\sum_{k>i_0}\operatorname{wt}_{(i_0,k)}(I)\ge(T'-2y')b.
\]
Finally $\sum_{h\ge1}p^hI_{(i_0,i_0),h}\le\lambda(I)<b/2$, so
\[
 I_{(i_0,i_0),0}=d_{i_0}-\sum_{h\ge1}p^hI_{(i_0,i_0),h}>(T'-2y')b-\tfrac b2,
\]
which gives the second inequality.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:triangular}]
Since $\varpi_0\in S^\times$, $\varpi$ is a unit of $\W(S)$ and $a_{ik}=B'_{ik}\varpi^{-\sigma_k}$. If $k<i$, then $a_{ik}=0$; so if $I$ involves a coordinate of such an entry, $\operatorname{ev}_a(X^I)=0$. Assume otherwise, and let $\mathcal O=\mathcal O_{(\varpi,B')}$, $E_0=(T'-2y'-1)_+$.

\emph{Extraction of the diagonal.} Coordinate $0$ is multiplicative, so $a_{ii,0}=B'_{ii,0}\varpi_0^{-\sigma_i}$. By Lemma~\ref{cp:diag} we may write $I=I''+E_0b\sum_{i\ge j}\mathbf e_{(i,i),0}$ with $I''\ge0$, and
\begin{equation}\label{eq:cp-diag}
 \varpi_0^{G'b}\operatorname{ev}_a(X^I)=\Bigl(\prod_{i\ge j}B'_{ii,0}\Bigr)^{E_0b}\cdot\varpi_0^{\mathcal E}\operatorname{ev}_a(X^{I''}),\qquad \mathcal E=G'b-E_0b\sum_{i\ge j}\sigma_i .
\end{equation}
\emph{A two-parameter filtration.} For $(\alpha_1,\varepsilon_1)\in\Z^2$ let $F_{(\alpha_1,\varepsilon_1)}=\varpi_0^{-\alpha_1}\mathcal O((\alpha_1+\varepsilon_1)/b)$. Since $\varpi_0\in\mathcal O(1/b)$ this increases in both entries; it is multiplicative with $1\in F_{(0,0)}$. Lemma~\ref{cp:filt2} applies.

We have $B'_{ik,h}\in\mathcal O(p^h/b)=F_{(0,p^h)}$, and $(\varpi^{-1})_h\in F_{((1+2h)p^h,0)}$ by Lemma~\ref{cp:inverse}. Thus $B'_{ik}\in\mathcal W^{(2,0)}_{(0,1)}$, $\varpi^{-1}\in\mathcal W^{(2,0)}_{(1,0)}$, and
\[
 a_{ik,h}\in F_{((\sigma_k+2h[\sigma_k>0])p^h,\ p^h)}\qquad(\text{for }\sigma_k=0\text{ use }a_{ik}=B'_{ik}\in\mathcal W^{(0,0)}_{(0,1)}).
\]
Multiplying, $\operatorname{ev}_a(X^{I''})\in F_{(\mathcal A,\operatorname{wt}I'')}$ with
\[
 \mathcal A=\sum_k\sigma_kc''_k+2\lambda_+(I''),\qquad c''_k=\sum_i\operatorname{wt}_{(i,k)}(I''),
\]
where $\lambda_+$ is $\lambda$ restricted to the entries of columns with $\sigma_k>0$. Removing the diagonal coordinates $(i,i),0$ does not change $\lambda$, and $c''_k=c_k-E_0b[k\ge j]$. Hence
\[
 \mathcal A=\sum_k\sigma_kc_k-E_0b\sum_{i\ge j}\sigma_i+2\lambda_+(I'').
\]

\emph{Comparison of exponents.} If $\sigma\equiv0$, then $\mathcal A=0\le\mathcal E=G'b$. Otherwise $s'\ge1$ and $2\lambda(I)<b\le s'b$, so the hypothesis $\sum_k\sigma_kc_k+s'b\le G'b$ gives $\mathcal A\le\mathcal E$. In both cases
\[
 \varpi_0^{\mathcal E}\operatorname{ev}_a(X^{I''})\in\varpi_0^{\mathcal E-\mathcal A}\,\mathcal O\bigl((\mathcal A+\operatorname{wt}I'')/b\bigr)\subseteq\mathcal O\bigl((\mathcal E+\operatorname{wt}I'')/b\bigr)\subseteq\mathcal O(G'+N_0T'),
\]
because $\mathcal E\le G'b$ and $\operatorname{wt}I''\le\sum_ir_i\le N_0T'b$. Inserting this into \eqref{eq:cp-diag} proves the claim.
\end{proof}

\subsubsection{Assembly of the Nullstellensatz chain}
We prove Lemma~\ref{lem:chainassembly}.
Fix $m,D$ and let $e'\le\mathcal G(m,D+1)$ be given by Lemma~\ref{lem:frobenius} with $d=D+1$. Fix the data of Proposition~\ref{prop:chain}; matrix indices run over $\{1,\dots,n_0\}$, $n_0=s+r$, as in Definition~\ref{def:wittplan}. Put
\begin{gather*}
 E=(n_0-1)(D+1),\qquad \Gamma_*=2m(E+3)+2,\qquad \Theta=\Gamma_*(E+1),\qquad L=s+1-j_1,\\
 \mathrm{len}=(\Theta+1)L+1,\qquad k_1=m+\Gamma_*+\Theta+(g+1)^3,\qquad K_2=2g+k_1+2 .
\end{gather*}
Since $m,n_0,D+1\le g$ (so $g\ge1$), we have $E\le(g-1)g$, hence $E+1\le g^2$ and $E+3\le g^2+2$, and
\[
 \Gamma_*\le2g(g^2+2)+2\le2(g+1)^3,\qquad \Theta\le2(g+1)^3g^2\le2(g+1)^5,
\]
\[
 k_1\le g+2(g+1)^3+2(g+1)^5+(g+1)^3\le6(g+1)^5\le\bigl((g+1)+1\bigr)^6=(g+2)^6,
\]
the last step by the binomial term $6(g+1)^5$. Then $K_2\le2(g+1)+(g+2)^6\le(g+2)^6+(g+1)(g+2)^6=(g+2)^7$, hence $K_2^{11}\le(g+2)^{77}\le k$. With $X=(n_0+1)(D+2)\ge E+3$ we have $\Gamma_*\le2(m+1)X$, $\Theta+1\le2(m+1)X^2+1$, $L\le X$, so
\[
 \mathrm{len}\le2(m+1)X^3+X+1\le10(m+1)X^3 .
\]
For $j_1\le j\le s$ and $f\in\varphi$ let $N_j=\operatorname{diag}(x)M_j$, $V_{j,f}$ and $a_{j,f}$ be the matrices
\[
 (V_{j,f})_{li}=x_l\bigl(y_{j,f}(l,i)+e_l\,u^{-1}y_{j,f}(\ast,i)\bigr),\qquad (a_{j,f})_{ik}=(B_{j,f})_{ik}\,\varpi^{-\sigma_j(k)},
\]
with $u=u_{\mathrm{real}_f}$, $\varpi=\varpi_{\mathrm{real}_f}$, $e=e_f$. Identity~(4) of Definition~\ref{def:wittdata}, multiplied by $x_lu^{-1}\varpi^{-\sigma_j(k)}$, reads
\begin{equation}\label{eq:cp-factor}
 N_j=V_{j,f}\,a_{j,f}.
\end{equation}
Coordinate $0$ of identity~(5), raised to the power $b$, reads
\begin{equation}\label{eq:cp-beta}
 \theta(\beta_{j,f})\,u_0^{\omega(\kappa_f)b}\,\varpi_0^{P_jb}=\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\Bigl(\prod_{i>j}(B_{j,f})_{ii,0}\Bigr)^{(T-2y_j-1)_+b}.
\end{equation}
For an exponent vector $I$ on $n_0$ Witt variables we say that $I$ is \emph{relevant at stage $j$} if
\begin{align*}
 &(\mathrm C1)\ \ \operatorname{wt}_k(I)\ge Tb\text{ for some }k,\quad\text{or}\quad
 (\mathrm C2)\ \ \sum_{k>j}\operatorname{wt}_k(I)+y_jb<(n_0-j)Tb,\quad\text{or}\\
 &(\mathrm C3)\ \ \sum_k\sigma_j(k)\operatorname{wt}_k(I)+\max_k\sigma_j(k)\,b\le P_jb .
\end{align*}
For $0\le\theta'\le\Theta$ let $\mathcal S_{\theta'}(j)\subseteq S$ be the set of the coefficients $\operatorname{coeff}_{Y^I}Q(x+N_j\mathbf Y)$ with $\operatorname{ind}_{\Gamma_*}(I)<(\theta'+1)b$ and $I$ relevant at stage $j$. The generators of the chain are
\[
 \mathfrak G(a)=\mathcal S_{\lfloor a/L\rfloor}\bigl(s-(a\bmod L)\bigr)\quad(a<(\Theta+1)L),\qquad \mathfrak G\bigl((\Theta+1)L\bigr)=\{x_{l_1,0}^{\,e'b}\},
\]
and $\iota_*(a)=s-(a\bmod L)\in\{j_1,\dots,s\}$ for $a<(\Theta+1)L$, $\iota_*((\Theta+1)L)=\ast$. Thus the level $\theta'=\lfloor a/L\rfloor$ increases, and within a level the stages $j=s,s-1,\dots,j_1$ are traversed in decreasing order. Generator $(\theta',j)$ has number $\theta'L+(s-j)$, so
\begin{equation}\label{eq:cp-order}
 (\theta',j+1)\ \text{and}\ (\theta'-1,j_1)\ \text{precede}\ (\theta',j).
\end{equation}

\begin{lemma}\label{cp:chain}
Let $\mathcal O,\mathcal R$ and $\mathcal F(a,f)$ be $K$-subspaces of a ring $S$ with $1\in\mathcal O$, and let $\mathfrak G(a)\subseteq S$, $a<\mathrm{len}$. Put $\mathcal C_a=\operatorname{span}_K\bigcup_{a'<a}\mathfrak G(a')$.

If $\mathfrak G(a)\subseteq\mathcal O$ and $\mathfrak G(a)\subseteq\mathcal F(a,f)+(\mathcal C_a+\mathcal R)\mathcal O$ for all $a,f$, and $1\in(\mathcal C_{\mathrm{len}}+\mathcal R)\mathcal O$, then $\mathcal C_0=0,\dots,\mathcal C_{\mathrm{len}}$ satisfy the three conditions of Proposition~\ref{prop:chain}.
\end{lemma}

\begin{proof}
$\mathcal C_{a+1}=\mathcal C_a+\operatorname{span}\mathfrak G(a)$, and $\mathcal C_a\subseteq(\mathcal C_a+\mathcal R)\mathcal O$ because $1\in\mathcal O$. Hence $\mathcal C_{a+1}\subseteq\mathcal F(a,f)+(\mathcal C_a+\mathcal R)\mathcal O$, and induction on $a$ gives $\mathcal C_{a+1}\subseteq\mathcal O$.
\end{proof}

\begin{lemma}\label{cp:coeffwt}
Let $x\in\W(S)^\iota$, $\nu\in\W(S)^{\iota\times\kappa}$ have entries of weight at most $c$ over $w$.
\begin{enumerate}
\item If $Q\in\mathcal V(d)$, then $\operatorname{coeff}_{Y^I}Q(x+\nu\mathbf Y)\in\mathcal O_w(cd)$ for all $I$.
\item If $a\in\W(S)^{\kappa\times\mu}$ has entries of weight at most $c$, then $M^{\mathrm{ch}}(I',I)(a)\in\mathcal O_w(c|I|)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $G_d=\{f\in S[Y]:\operatorname{coeff}_{Y^J}f\in\mathcal O_w(cd/b)\ \forall J\}$, a filtration as in Lemma~\ref{lem:wittfilt}. Then $x_l,\nu_{lk}\in\mathcal W^0_1$ and $\mathbf Y_k\in\mathcal W^0_0$, so $x_l+\sum_k\nu_{lk}\mathbf Y_k\in\mathcal W^0_1$, and a monomial of normalized weight at most $d$ in its coordinates lies in $G_{db}$. (2) Every monomial $A^{\mathbf b}$ of $M^{\mathrm{ch}}(I',I)$ has $|\mathbf b|=|I|$ by Proposition~\ref{prop:change}(1); apply Proposition~\ref{prop:weights}(4).
\end{proof}

\begin{lemma}\label{cp:transfer}
Let $\nu\in\W(S)^{\iota\times\kappa}$, $a\in\W(S)^{\kappa\times\kappa'}$ with entries of weight at most $c$ over $w$, $A\subseteq\kappa$, $A'\subseteq\kappa'$ with $a_{ik}=0$ for $i\notin A$, $k\in A'$, $\theta\in\N$ and $d\in\Z$. If $\operatorname{coeff}_{Z^{I'}}Q(x+\nu\mathbf Z)\in\mathfrak B$ whenever $\operatorname{ind}_\Gamma(I')<\theta b$ and $\sum_{i\notin A}\operatorname{wt}_i(I')<d$, then
\[
 \operatorname{coeff}_{Y^I}Q(x+\nu a\mathbf Y)\in\mathfrak B\cdot\mathcal O_w(c\theta)\quad\text{whenever}\quad\operatorname{ind}_\Gamma(I)<\theta b,\ \ \sum_{k\notin A'}\operatorname{wt}_k(I)<d .
\]
In particular ($\nu=1$, $A=\kappa$, $A'=\kappa'$): if $Q$ vanishes to index $\theta$ at $x$ modulo $\mathfrak B$, then $\operatorname{coeff}_{Y^I}Q(x+a\mathbf Y)\in\mathfrak B\cdot\mathcal O_w(c\theta)$ for $\operatorname{ind}_\Gamma(I)<\theta b$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:change}(2) the coefficient is $\sum_{I'}\operatorname{coeff}_{Z^{I'}}Q(x+\nu\mathbf Z)\,M^{\mathrm{ch}}(I',I)(a)$. Consider a monomial $a^{\mathbf b}\ne0$ of $M^{\mathrm{ch}}(I',I)(a)$. Then $\operatorname{ind}_\Gamma(I')\le\operatorname{ind}_\Gamma(I)<\theta b$, $\mathbf b$ avoids the entries $(i,k)$ with $i\notin A$, $k\in A'$, and by Proposition~\ref{prop:change}(1)
\[
 \sum_{i\notin A}\operatorname{wt}_i(I')=\sum_{i\notin A}\sum_{k\notin A'}\operatorname{wt}_{(i,k)}(\mathbf b)\le\sum_{k\notin A'}\operatorname{wt}_k(I)<d .
\]
So the first factor lies in $\mathfrak B$, and $|I|\le\theta/2$ by \eqref{eq:cp-indwt}; Lemma~\ref{cp:coeffwt}(2) gives the weight. For the special case, $Q(x+1\cdot\mathbf Z)=Q(x+\mathbf Z)$.
\end{proof}

\begin{lemma}\label{cp:inv}
\begin{enumerate}
\item For $j_1\le j\le s$, $N_j$ is invertible over $\W(S)$ and the entries of $N_j^{-1}$ have weight at most $(g+2)^3$ over $w$.
\item For every $(j,f)$, $a_{j,f}$ is upper triangular and invertible, and the entries of $a_{j,f}$ and of $a_{j,f}^{-1}$ have weight at most $2n_0(g+g^2)\le K_2^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The entries of $M_j$ are entries of $\nu$, $0$ or $1$, of weight at most $g$. Hence $N_j^{-1}=(\det M_j)^{-1}\operatorname{adj}(M_j)\operatorname{diag}(x)^{-1}$ has entries of weight at most $g+(n_0-1)g+g\le(g+2)^3$ by Proposition~\ref{prop:weights}(3).
(2) By Definition~\ref{def:wittdata}(3), $a=a_{j,f}$ is upper triangular, and $\varpi^{-1}$, $B_{ik}$ have weight at most $g$, $\sigma_j(k)\le g$, so the entries of $a$ have weight at most $g+g^2$; its diagonal entries are units with inverses of weight at most $g+g^2$.

Write $a=\Delta(1+U)$ with $\Delta$ diagonal and $U$ strictly upper triangular with entries of weight at most $2(g+g^2)$. Then $U^{n_0}=0$ and $a^{-1}=\sum_{q<n_0}(-U)^q\Delta^{-1}$ has entries of weight at most $2(n_0-1)(g+g^2)+(g+g^2)$.
\end{proof}

\begin{lemma}\label{cp:rel}
Let $\operatorname{ind}_{\Gamma_*}(I)<(\theta'+1)b$ with $\theta'\le\Theta$.
\begin{enumerate}
\item $\operatorname{wt}(I)\le((n_0-1)T+3)b$, and $I$ is relevant at stage $j_1$.
\item If $j_1\le j<s$ and $I$ satisfies (C2) at stage $j$, then $I$ is relevant at stage $j+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\Gamma_*-2h\ge\Gamma_*-2m=2m(E+2)+2$ for $h\le m$,
\[
 (\Gamma_*-2m)\operatorname{wt}(I)\le\operatorname{ind}_{\Gamma_*}(I)<(\Theta+1)b=(\Gamma_*(E+1)+1)b\le(E+3)(\Gamma_*-2m)b,
\]
so $\operatorname{wt}(I)<(E+3)b\le((n_0-1)T+3)b$ by $D+1\le T$. Suppose (C1) and (C2) fail at $j_1$, and let $a\le\sigma_{j_1}(k)$ $(k\le j_1)$ be as in Definition~\ref{def:wittplan}. Then $Tb-\operatorname{wt}_k(I)>0$ for all $k$ and
\[
 \Delta_0:=\sum_{k\le j_1}\bigl(Tb-\operatorname{wt}_k(I)\bigr)=j_1Tb-\operatorname{wt}(I)+\sum_{k>j_1}\operatorname{wt}_k(I)\ge(T-3-y_{j_1})b .
\]
Hence, writing $\sigma=\sigma_{j_1}$,
\[
 \sum_k\sigma(k)\operatorname{wt}_k(I)=Tb\sum_k\sigma(k)-\sum_k\sigma(k)\bigl(Tb-\operatorname{wt}_k(I)\bigr)\le Tb\sum_k\sigma(k)-a\Delta_0,
\]
and $a\Delta_0\ge a(T-3-y_{j_1})b$ together with the admissibility inequality at $j_1$ gives (C3).
(2) Suppose (C1) and (C2) fail at stage $j+1$. With (C2) at stage $j$,
\[
 \operatorname{wt}_{j+1}(I)+y_jb<(n_0-j)Tb-\sum_{k>j+1}\operatorname{wt}_k(I)\le Tb+y_{j+1}b .
\]
With $\sigma=\sigma_{j+1}$ and $\operatorname{wt}_k(I)<Tb$,
\[
 \sum_k\sigma(k)\operatorname{wt}_k(I)+\max\sigma\,b\le\Bigl(T\sum_k\sigma(k)+\max\sigma+\sigma(j+1)(y_{j+1}-y_j)\Bigr)b\le P_{j+1}b
\]
by the admissibility inequality at $j+1$.
\end{proof}

In the next four lemmas let $\mathfrak A\subseteq S$ be a $K$-subspace and $\theta'\le\Theta$; we write $\Gamma=\Gamma_*\ge2m+2$, $\mathcal R=\mathcal R_{k_1}$ of the tangency values, and $\mathcal O_{j,f}=\mathcal O$ of the entries attached to $(j,f)$.

\begin{lemma}[Next level]\label{cp:shift}
If $\mathcal S_{\theta'}(j_1)\subseteq\mathfrak A$, then $Q$ vanishes to index $\theta'+1$ at $x$ modulo $\mathfrak A\cdot\mathcal O_w(K_2^5)$.
\end{lemma}

\begin{proof}
Let $\operatorname{ind}_\Gamma(I)<(\theta'+1)b$. Since $N_{j_1}N_{j_1}^{-1}=1$, Proposition~\ref{prop:change}(2) gives
\[
 (D_IQ)(x)=\operatorname{coeff}_{Y^I}Q(x+N_{j_1}N_{j_1}^{-1}\mathbf Y)=\sum_{I'}\operatorname{coeff}_{Z^{I'}}Q(x+N_{j_1}\mathbf Z)\,M^{\mathrm{ch}}(I',I)(N_{j_1}^{-1}).
\]
A nonzero term has $\operatorname{ind}_\Gamma(I')\le\operatorname{ind}_\Gamma(I)$, so $I'$ is relevant at $j_1$ by Lemma~\ref{cp:rel}(1) and the first factor lies in $\mathcal S_{\theta'}(j_1)$. The second lies in $\mathcal O_w((g+2)^3(\theta'+1))\subseteq\mathcal O_w(K_2^5)$ by Lemmas~\ref{cp:inv}(1) and~\ref{cp:coeffwt}(2), as $|I|\le\theta'+1$.
\end{proof}

\begin{lemma}[Previous stage]\label{cp:prev}
Let $j_1\le j<s$ and $\mathcal S_{\theta'}(j+1)\subseteq\mathfrak A$. Then $\operatorname{coeff}_{Y^I}Q(x+N_j\mathbf Y)\in\mathfrak A\cdot\mathcal O_w(K_2^5)$ for every $I$ with $\operatorname{ind}_\Gamma(I)<(\theta'+1)b$ satisfying (C2) at stage $j$.
\end{lemma}

\begin{proof}
Let $a=N_{j+1}^{-1}N_j$, so $N_j=N_{j+1}a$, and let $A=\{k\le j\}$. For $k\le j<s$ the $k$-th columns of $M_j$ and $M_{j+1}$ both equal $\nu_{\cdot k}$, so the $k$-th column of $a$ is $\mathbf e_k$ and $a_{ik}=0$ for $i\notin A$, $k\in A$. The entries of $a$ have weight at most $(g+2)^3+2g$ by Lemma~\ref{cp:inv}(1). Put $d=(n_0-j)Tb-y_jb$.

If $\operatorname{ind}_\Gamma(I')<(\theta'+1)b$ and $\sum_{i>j}\operatorname{wt}_i(I')<d$, then $I'$ satisfies (C2) at $j$, hence is relevant at $j+1$ by Lemma~\ref{cp:rel}(2), and
\[
 \operatorname{coeff}_{Z^{I'}}Q(x+N_{j+1}\mathbf Z)\in\mathcal S_{\theta'}(j+1)\subseteq\mathfrak A.
\]
Lemma~\ref{cp:transfer} with $A'=A$ gives the claim, since $((g+2)^3+2g)(\theta'+1)\le K_2^5$.
\end{proof}

\begin{lemma}[Tangent stage]\label{cp:top}
Assume $Q$ vanishes to index $\theta'$ at $x$ modulo $\mathfrak B$. Then $\operatorname{coeff}_{Y^I}Q(x+N_s\mathbf Y)\in(\mathfrak B+\mathcal R)\cdot\mathcal O_w(K_2^{10})$ for every $I$ with $\operatorname{ind}_\Gamma(I)<(\theta'+1)b$ satisfying (C2) at stage $s$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:tangentcoef} with $v=N_s$, $A=\{1,\dots,s\}$, $t_1=\vartheta$, $k=k_1$, $c=2g$. Its hypotheses: $m+\Gamma+\theta'+n_0\le k_1$; $\deg\rho_i\le g\le k_1$; $Q\in\mathcal V(n_0(D+1))\subseteq\mathcal V(k_1)$ since $\operatorname{wt}_l\le(D+1)b$ on the support; Proposition~\ref{prop:auxpoly}(2) holds with $(\vartheta,k_1)$ because it holds with $(\vartheta,g)$ and $\mathcal V(g)\subseteq\mathcal V(k_1)$; the entries of $N_s$ have weight at most $2g$; and by (C2) and $rT+3\le\vartheta+y_s$,
\[
 \sum_{a>s}\operatorname{wt}_a(I)+3b<(rT-y_s+3)b\le\vartheta b .
\]
For $a\le s$ the $a$-th column of $N_s$ is $(x_l\nu_{la})_l$, so the values $\sum_l\partial_l\rho_i(x)(N_s)_{la}$ are tangency values, and the relation space of Lemma~\ref{lem:tangentcoef} is contained in $\mathcal R$.
\end{proof}

\begin{lemma}[Shape and triangular factors]\label{cp:stage}
Let $j_1\le j\le s$, $f\in\varphi$, and assume that $Q$ vanishes to index $\theta'$ at $x$ modulo $\mathfrak B$ and that $\operatorname{coeff}_{Y^{I}}Q(x+N_j\mathbf Y)\in\mathfrak B$ for every $I$ with $\operatorname{ind}_\Gamma(I)<(\theta'+1)b$ satisfying (C2) at stage $j$. Let $\operatorname{ind}_\Gamma(I)<(\theta'+1)b$, $\operatorname{wt}_k(I)<Tb$ for all $k$, and let $I$ satisfy (C3) at stage $j$. Then
\[
 \operatorname{coeff}_{Y^I}Q(x+N_j\mathbf Y)\in K\,\theta(\beta_{j,f})\,\mathcal O_{j,f}(2K_2^{10})+\mathfrak B\cdot\mathcal O_w(2K_2^{10}).
\]
\end{lemma}

\begin{proof}
Write
\[
 \begin{gathered}
 V=V_{j,f},\qquad a=a_{j,f},\qquad u=u_{\mathrm{real}_f},\qquad \varpi=\varpi_{\mathrm{real}_f},\\
 \omega=\omega(\kappa_f).
 \end{gathered}
\]
The entries of $V$ have weight at most $3g$. By \eqref{eq:cp-factor} and Proposition~\ref{prop:change}(2),
\[
 \operatorname{coeff}_{Y^I}Q(x+N_j\mathbf Y)=\sum_{I'}\sum_{\mathbf b}c_{I',\mathbf b}\;\operatorname{coeff}_{Z^{I'}}Q(x+V\mathbf Z)\cdot a^{\mathbf b},\qquad c_{I',\mathbf b}\in K,
\]
over the monomials $A^{\mathbf b}$ of $M^{\mathrm{ch}}(I',I)$; they satisfy $\sum_k\operatorname{wt}_{(i,k)}(\mathbf b)=\operatorname{wt}_i(I')$, $\sum_i\operatorname{wt}_{(i,k)}(\mathbf b)=\operatorname{wt}_k(I)$ and $\operatorname{ind}_\Gamma(I')+2\lambda(\mathbf b)\le\operatorname{ind}_\Gamma(I)$.

Put $\xi_1=\operatorname{coeff}_{Z^{I'}}Q(x+V\mathbf Z)$ and $\xi_2=a^{\mathbf b}$; by Lemmas~\ref{cp:inv}(2) and~\ref{cp:coeffwt}(2), $\xi_2\in\mathcal O_w(K_2^3(\theta'+1))$. We distinguish four cases.

\emph{(a) $\operatorname{ind}_\Gamma(I')<\theta'b$.} Lemma~\ref{cp:transfer} (special case, matrix $V$) gives $\xi_1\in\mathfrak B\cdot\mathcal O_w(3g\theta')$.

\emph{(b) $\operatorname{wt}_i(I')\ge Tb$ for some $i$.} Lemma~\ref{lem:highcoef} with $\nu=V$, $d=n_0(D+1)$, $T'=T-1$, $c=3g$ applies: $B<p$ since $p>g$, $2n_0d<B$ by hypothesis, and Proposition~\ref{prop:auxpoly}(4) holds with the bound $(T-1)b$. So $\xi_1\in\mathfrak B\cdot\mathcal O_w(3gn_0(D+1))$.

\emph{(c) $I'$ satisfies (C2) at stage $j$.} By Lemma~\ref{cp:inv}(2), $V=N_ja^{-1}$ with $a^{-1}$ upper triangular, so $(a^{-1})_{ik}=0$ for $i>j\ge k$. Lemma~\ref{cp:transfer} with $\nu=N_j$, the matrix $a^{-1}$, $A=A'=\{k\le j\}$, $\theta=\theta'+1$ and $d=(n_0-j)Tb-y_jb$ gives $\xi_1\in\mathfrak B\cdot\mathcal O_w(K_2^3(\theta'+1))$.

In (a)--(c), $\xi_1\xi_2\in\mathfrak B\cdot\mathcal O_w(2K_2^{10})$.

\emph{(d) Otherwise.} Then $\theta'b\le\operatorname{ind}_\Gamma(I')<(\theta'+1)b$, so $2\lambda(\mathbf b)<b$; $\sum_k\operatorname{wt}_{(i,k)}(\mathbf b)=\operatorname{wt}_i(I')<Tb$ and $\sum_i\operatorname{wt}_{(i,k)}(\mathbf b)=\operatorname{wt}_k(I)<Tb$; (C2) fails for $I'$; and (C3) holds for $I$.

Lemma~\ref{lem:triangular}, applied with the indices renumbered $0,\dots,n_0-1$ (so that the indices $i>j$ become the indices $\ge j$), $T'=T$, $y'=y_j$, $s'=\max\sigma_j$, $G'=P_j$, $B'=B_{j,f}$, gives
\[
 \varpi_0^{P_jb}\,\xi_2\in K\Bigl(\prod_{i>j}(B_{j,f})_{ii,0}\Bigr)^{(T-2y_j-1)_+b}\mathcal O_{(\varpi,B_{j,f})}(P_j+n_0T).
\]
Lemma~\ref{lem:shapecoef} applies with $c=g$, $k=k_1$, vanishing index $\theta'$, $(e,\varepsilon,N,\delta)=(0,0,0,0)$, $(e_f,0,D+2|e_f|_1,1)$, $(e_f,1,W+|e_f|_1,0)$ for the kinds $0,1,2$: these triples are admissible (for kind $1$, $0<|e_{i_0}|\le W<p$), $N+\delta=\omega$ (for kind $1$ the local form has $N=D+2|e|_1$, and the extra factor $u_0^{b}$ from $\delta=1$ gives $\omega(\kappa_f)=D+2|e|_1+1$, the exponent of $u$ in identity~(5) of Definition~\ref{def:wittdata}), $Q$ has the corresponding local form by Proposition~\ref{prop:auxpoly}(3) since $5W+D+3|e|_1\le k_1$, $m+\theta'+D+N+\varepsilon+n_0+|e|_1\le m+\Theta+3g^2+3g+1\le k_1$ (as $D,W,n_0\le g$ and $|e|_1\le n_0W\le g^2$), $y_{j,f}(\ast,\cdot)=0$ unless kind $1$, and $u\,V_{li}=x_l(u\,y(l,i)+e_l\,y(\ast,i))$. Hence $u_0^{\omega b}\xi_1=\alpha_1+\beta_1$ with
\[
 \alpha_1\in K\Bigl(\prod_lx_{l,0}\Bigr)^{Db}\mathcal O_{j,f}((k_1+2)^{10}),\qquad \beta_1\in\mathfrak B\cdot\mathcal O_w((g+k_1+2)^{10}).
\]
Multiplying and using \eqref{eq:cp-beta},
\[
 u_0^{\omega b}\varpi_0^{P_jb}\,\xi_1\xi_2\in K\,\theta(\beta_{j,f})\,u_0^{\omega b}\varpi_0^{P_jb}\,\mathcal O_{j,f}\bigl((k_1+2)^{10}+P_j+n_0T\bigr)+\beta_1\,\varpi_0^{P_jb}\xi_2 .
\]
Divide by the unit $u_0^{\omega b}\varpi_0^{P_jb}$. The second term becomes $\beta_1\xi_2u_0^{-\omega b}$, and $u_0^{-1}\in\mathcal O_w(g/b)$, $\omega\le D+W+2|e|_1+1\le K_2$, so it lies in $\mathfrak B\cdot\mathcal O_w(K_2^{10}+K_2^3(\theta'+1)+gK_2)\subseteq\mathfrak B\cdot\mathcal O_w(2K_2^{10})$. The first term lies in $K\theta(\beta_{j,f})\mathcal O_{j,f}(2K_2^{10})$.
\end{proof}

\begin{lemma}[One generator]\label{cp:step}
Let $j_1\le j\le s$, $\mathfrak A=\mathcal C_a$ with $a=\theta'L+(s-j)$, and assume that $Q$ vanishes to index $\theta'$ at $x$ modulo $\mathfrak A\cdot\mathcal O_w(K_2^5)$ and that $\mathcal S_{\theta'}(j')\subseteq\mathfrak A$ for $j<j'\le s$. Then for every $f$
\[
 \mathcal S_{\theta'}(j)\subseteq K\,\theta(\beta_{j,f})\,\mathcal O_{j,f}(K_2^{11})+(\mathfrak A+\mathcal R)\cdot\mathcal O_w(K_2^{11}).
\]
\end{lemma}

\begin{proof}
Put $\mathfrak B=(\mathfrak A+\mathcal R)\mathcal O_w(K_2^{10}+K_2^5)$; $Q$ vanishes to index $\theta'$ modulo $\mathfrak B$. First, every coefficient $\operatorname{coeff}_{Y^{I}}Q(x+N_j\mathbf Y)$ with $\operatorname{ind}_\Gamma(I)<(\theta'+1)b$ and (C2) at $j$ lies in $\mathfrak B$: by Lemma~\ref{cp:prev} if $j<s$, and by Lemma~\ref{cp:top} if $j=s$. Now let $\operatorname{coeff}_{Y^I}Q(x+N_j\mathbf Y)\in\mathcal S_{\theta'}(j)$.
If $\operatorname{wt}_k(I)\ge Tb$ for some $k$, Lemma~\ref{lem:highcoef} (with $\nu=N_j$, $c=2g$, $d=n_0(D+1)$, $T'=T-1$) gives membership in $\mathfrak A\cdot\mathcal O_w(K_2^5+2gn_0(D+1))$.
If (C2) holds, membership in $\mathfrak B$ was just shown.
Otherwise all $\operatorname{wt}_k(I)<Tb$ and (C3) holds, and Lemma~\ref{cp:stage} applies with $\mathfrak B$. In all cases the weights are at most $3K_2^{10}+K_2^5\le K_2^{11}$.
\end{proof}

\begin{lemma}[Last stage]\label{cp:frob}
If $Q$ vanishes to index $\Theta+1$ at $x$ modulo $\mathfrak B$, then for every $f$
\[
 x_{l_1,0}^{\,e'b}\in K\,\theta(\beta_{\ast,f})\,\mathcal O_{0,f}(g^3)+\mathfrak B\cdot\mathcal O_w(g^3),
\]
and $x_{l_1,0}^{\,e'b}\,q_*=1$ for some $q_*\in\mathcal O_w(g^2)$.
\end{lemma}

\begin{proof}
$Q\ne0$ and $\operatorname{wt}_i\le(D+1)b$ on its support. If $|I|\le(n_0-1)(D+1)+1=E+1$, then $\operatorname{ind}_\Gamma(I)\le\Gamma|I|b\le\Theta b$, so $(D_IQ)(x)\in\mathfrak B$. Lemma~\ref{lem:frobenius} with $d=D+1$, $l=l_1$, $t'$ and $p>g\ge\mathcal G(m,D+1)$ gives
\[
 x_{l_1,0}^{\,e'b}\in K\,x_{l_1,0}^{(e'+t')b}\,\mathcal O_{[x_{l_1,0}]}\bigl(\mathcal G(m,D+1)(t'+1)\bigr)+\mathfrak B\,\mathcal O_x\bigl(\mathcal G(m,D+1)(t'+1)\bigr).
\]
If $e_{l_1}\ge0$ (with $e=e_f$), then $\theta(\beta_{\ast,f})=x_{l_1,0}^{(e'+t')b}$ by Definition~\ref{def:wittdata}(2), and $x_{l_1,0}=u_0^{e_{l_1}}u'_{f,l_1,0}$ by~(1), so $\mathcal O_{[x_{l_1,0}]}(\gamma)\subseteq\mathcal O_{0,f}((W+1)\gamma)$; also $\mathcal O_x(\gamma)\subseteq\mathcal O_w(g\gamma)$. If $e_{l_1}<0$, then $\theta(\beta_{\ast,f})=x_{l_1,0}^{e'b}$ and the claim is trivial.

Since $\mathcal G(m,D+1)+t'+W\le g$, the weights are at most $g^3$. Finally $x_{l_1}$ and $x_{l_1}^{-1}$ have weight at most $g$, so
\[
 x_{l_1,0}^{\pm e'b}\in\mathcal O_w(e'g)\subseteq\mathcal O_w(g^2).
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:chainassembly}]
Let $\mathrm{len}$ and $\iota_*$ be as above; they depend only on $m,D,s,r$ and the plan. Let $p,K,S,\rho,Q,w$ and the data be as in Proposition~\ref{prop:chain}, $k\ge(g+2)^{100}$, $\mathcal O=\mathcal O_w(k)$, and $\mathcal R_k$ of the tangency values; note $\mathcal R=\mathcal R_{k_1}\subseteq\mathcal R_k$ and $K_2^{11}\le k$. We verify the hypotheses of Lemma~\ref{cp:chain} with $\mathcal F(a,f)=K\theta(\beta_{\iota_*(a),f})\mathcal O_{\iota_*(a),f}(k)$.

\emph{Membership in $\mathcal O$.} By Lemma~\ref{cp:coeffwt}(1) with $c=2g$, $d=n_0(D+1)$, every element of $\mathcal S_{\theta'}(j)$ lies in $\mathcal O_w(2g^3)\subseteq\mathcal O$, and $x_{l_1,0}^{e'b}\in\mathcal O_w(g^2)$.

\emph{Vanishing.} Let $a=\theta'L+(s-j)$. If $\theta'=0$, $Q$ vanishes to index $0$ modulo every space. If $\theta'\ge1$, then $\mathcal S_{\theta'-1}(j_1)=\mathfrak G((\theta'-1)L+(s-j_1))=\mathfrak G(\theta'L-1)$ and $\theta'L-1<a$, so $\mathcal S_{\theta'-1}(j_1)\subseteq\mathcal C_a$ (this is \eqref{eq:cp-order}), and Lemma~\ref{cp:shift} with $\theta'-1$ and $\mathfrak A=\mathcal C_a$ shows that $Q$ vanishes to index $\theta'$ modulo $\mathcal C_a\mathcal O_w(K_2^5)$.

For the top level,
\[
 \mathcal S_{\Theta}(j_1)=\mathfrak G(\Theta L+(s-j_1))=\mathfrak G((\Theta+1)L-1)\subseteq\mathcal C_{(\Theta+1)L},
\]
and Lemma~\ref{cp:shift} with $\theta'=\Theta$ and $\mathfrak A=\mathcal C_{(\Theta+1)L}$ gives vanishing to index $\Theta+1$ modulo $\mathcal C_{(\Theta+1)L}\mathcal O_w(K_2^5)$.

\emph{Generators of stages.} For $a=\theta'L+(s-j)<(\Theta+1)L$, \eqref{eq:cp-order} gives $\mathcal S_{\theta'}(j')\subseteq\mathcal C_a$ for $j'>j$, and Lemma~\ref{cp:step} gives $\mathfrak G(a)\subseteq\mathcal F(a,f)+(\mathcal C_a+\mathcal R_k)\mathcal O$.

\emph{Last generator.} For $a=(\Theta+1)L$, Lemma~\ref{cp:frob} with $\mathfrak B=\mathcal C_a\mathcal O_w(K_2^5)$ gives $x_{l_1,0}^{e'b}\in\mathcal F(a,f)+\mathcal C_a\mathcal O_w(K_2^5+g^3)$.

\emph{The unit.} $x_{l_1,0}^{e'b}\in\mathfrak G(\mathrm{len}-1)\subseteq\mathcal C_{\mathrm{len}}$ and $x_{l_1,0}^{e'b}q_*=1$ with $q_*\in\mathcal O$, so $1\in\mathcal C_{\mathrm{len}}\mathcal O$.

Lemma~\ref{cp:chain} now gives the chain. The values of $\iota_*$ lie in $\{\ast\}\cup\{j_1,\dots,s\}$, and $\mathrm{len}\le10(m+1)((s+r+1)(D+2))^3$.
\end{proof}

\clearpage
\paperpart{Selection of the prime}\label{part:prime}
\medskip\noindent We choose two primes in different orders. The denominator prime $q$ must work for every admissible input. After the input is fixed, one pair $(P,\tau)$ must work for every expression in the finite test list. The prime of reduction is $p=P$.

\section{Counting primes and reducing to rational coordinates}\label{sec:primes}
\sectionopening{We prove Proposition~\ref{prop:primes}. Given algebraic integers $z$ of bounded height that satisfy polynomial relations, it produces a prime $p$ and a ring homomorphism $\sigma:\OO_F\to\W(\overline{\F}_p)$ such that the vanishing spaces $\mathcal W_s$ of Section~\ref{sec:final} (see \eqref{eq:Wrec} below) vanish at $\sigma(z)$. Proposition~\ref{prop:primes} is used in Section~\ref{sec:final}.}

The argument has an arithmetic part and a reduction part.
\begin{itemize}
\item The arithmetic part uses the geometry of numbers of $\OO_F$ (\S\ref{ssec:covering}), the ring homomorphisms $\OO_F\to\W(\overline{\F}_P)$ (\S\ref{ssec:embeddings}), and a counting argument over pairs $(P,\tau)$ (\S\ref{ssec:pairs}).
\item The reduction part (\S\S\ref{ssec:ratcoord}--\ref{ssec:mainprime}) passes from arbitrary nonzero marked values to balanced ones, then to coordinates with a common prime denominator $q$, and finally rescales the parameters.
\end{itemize}
The discriminant enters through the covering radius $\mu_F$, the ramified primes, the remainder in the division of \S\ref{ssec:ratcoord}, and the integer coordinates of Proposition~\ref{inp:monbasis}. Each time it enters only through $\delta_F=\log|D_F|/d$, and this produces the term $\delta_F(B)$ in the hypotheses.

\subsection{Notation}\label{ssec:primesnotation}
We fix the quantities used in this section. The places, $m_v$ and $\delta_F(B)$ are as in Section~\ref{sec:notation}.

For $x\in\OO_F$ let $\overline{|x|}=\max_{v\mid\infty}|x|_v$ be the house, and put
\begin{equation}\label{eq:hnu}
 h_\infty(x)=\log^+\overline{|x|},\qquad \nu(x)=\frac1d\log^+|N_{F/\Q}x| .
\end{equation}
Since $|N_{F/\Q}x|=\prod_{v\mid\infty}|x|_v^{m_v}$ and $\sum_vm_v=d$,
\begin{equation}\label{eq:nuh}
 0\le\nu(x)\le h_\infty(x),\qquad \nu(x^G)=G\,\nu(x)\quad(x\ne0,\ G\in\N).
\end{equation}
Put
\begin{equation}\label{eq:muF}
 \mu_F=2d^2e^{\delta_F}=2d^2|D_F|^{1/d},\qquad \log\mu_F=\log2+2\log d+\delta_F .
\end{equation}
An element $x\in\OO_F$ is \emph{$c$-balanced} if
\[
 \mu_Fc\le|x|_v\le3\mu_Fc\qquad\text{for all }v\mid\infty .
\]
It is \emph{balanced} if $\overline{|x|}\le3|x|_v$ for all $v\mid\infty$.

Let $K=\overline{\F}_p$ and $\W=\W(K)$. For a ring homomorphism $\tau:\OO_F\to\W$ let $\bar\tau:\OO_F\to K$ be its composition with the zeroth coordinate. Throughout, $P$ and $q$ denote rational primes.

\subsection{The covering radius of ideals}\label{ssec:covering}
Using the notation of \S\ref{ssec:primesnotation}, we prove the covering lemma and its consequences. These replace, over $F$, the facts over $\Z$ that every nonzero integer is balanced and that integers admit division with remainder.

Let $F_\R=\prod_{v\mid\infty}F_v$ and give it the Euclidean norm $\|\cdot\|$ of $\R^{r_1}\times\mathbb C^{r_2}=\R^d$.

\begin{lemma}\label{lem:transference}
Let $\Lambda\subset\R^d$ be a lattice and $\rho>0$. Assume $\|y\|\ge1/\rho$ for every nonzero $y$ in the dual lattice $\Lambda^*=\{y:\langle y,\Lambda\rangle\subset\Z\}$. Then every $x\in\R^d$ has some $u\in\Lambda$ with
\[
 \|x-u\|\le\tfrac12d^{3/2}\rho .
\]
\end{lemma}

\begin{proof}
\emph{Reduced basis.} For $i=1,\dots,d$ recursively let $W_i=\langle b_1,\dots,b_{i-1}\rangle$, $\pi_i$ the orthogonal projection onto $W_i^\perp$, and choose $b_i\in\Lambda$ with $\pi_ib_i$ a shortest nonzero vector of $\pi_i\Lambda$. We show by induction on $i$ that
\[
 \Lambda\cap W_i=\Z b_1+\dots+\Z b_{i-1},\qquad \pi_i\Lambda\text{ is a lattice of rank }d-i+1\text{ in }W_i^\perp .
\]
For $i=1$ this is the hypothesis. If it holds for $i$, then $\pi_ib_i$ is primitive in $\pi_i\Lambda$: if $c\,\pi_ib_i\in\pi_i\Lambda$ with $c\notin\Z$, then $(c-\lfloor c\rfloor)\pi_ib_i\in\pi_i\Lambda$ is nonzero and shorter. Let $v\in\Lambda\cap W_{i+1}$; then $\pi_iv=c\,\pi_ib_i\in\pi_i\Lambda$, so $c\in\Z$ and $v-cb_i\in\Lambda\cap W_i=\sum_{k<i}\Z b_k$.

Hence $\Lambda\cap W_{i+1}=\sum_{k\le i}\Z b_k$, a lattice of full rank in $W_{i+1}$, and $\pi_{i+1}\Lambda\cong\Lambda/(\Lambda\cap W_{i+1})$ is free of rank $d-i$. It is discrete: for $v\in\Lambda$, write $v-\pi_{i+1}v=\sum_{k\le i}t_kb_k$ and replace $v$ by $v-\sum_{k\le i}\lfloor t_k\rfloor b_k$, which has the same projection and satisfies $\|v-\pi_{i+1}v\|\le\sum_{k\le i}\|b_k\|$; so the vectors of $\pi_{i+1}\Lambda$ of norm $\le r$ are projections of the finitely many $v\in\Lambda$ with $\|v\|\le r+\sum_{k\le i}\|b_k\|$.

As $\pi_{i+1}\Lambda$ spans $W_{i+1}^\perp$, it is a lattice of rank $d-i$ in $W_{i+1}^\perp$. For $i=d+1$, $W_{d+1}=\R^d$ gives that $b_1,\dots,b_d$ is a basis of $\Lambda$. Let $b_i^*=\pi_ib_i$ be the Gram--Schmidt vectors; $\pi_ib_i,\dots,\pi_ib_d$ is a basis of $\pi_i\Lambda$ with Gram--Schmidt vectors $b_i^*,\dots,b_d^*$, and $b_i^*$ is a shortest nonzero vector of $\pi_i\Lambda$. The lattice $\pi_i\Lambda$ has rank $m=d-i+1$ and covolume $V_i=\prod_{k\ge i}\|b_k^*\|$.

\emph{Bound on each $\|b_i^*\|$.} Minkowski's theorem for $\pi_i\Lambda$ and for its dual gives
\[
 \|b_i^*\|^m\le m^{m/2}V_i,\qquad \|y\|^mV_i\le m^{m/2}\quad\text{for some }0\ne y\in(\pi_i\Lambda)^* .
\]
Since $(\pi_i\Lambda)^*=\Lambda^*\cap\pi_i\R^d\subset\Lambda^*$, we have $\|y\|\ge1/\rho$. Multiplying the two inequalities,
\[
 (\|y\|\,\|b_i^*\|)^m\le m^m\ \Longrightarrow\ \|b_i^*\|\le m\rho\le d\rho .
\]

\emph{Nearest plane.} Rounding successively along $b_d^*,\dots,b_1^*$ gives $u\in\Lambda$ with
\[
 \|x-u\|^2\le\frac14\sum_i\|b_i^*\|^2\le\frac d4(d\rho)^2 .
\]
\end{proof}

\begin{lemma}[Covering]\label{lem:covering}
Let $I$ be a nonzero fractional ideal of $F$ and $N_v>0$ for $v\mid\infty$, with
\[
 N(I)\le\prod_{v\mid\infty}N_v^{m_v}.
\]
For every $x\in F_\R$ there is $u\in I$ with
\[
 |x-u|_v\le\mu_FN_v\qquad\text{for all }v\mid\infty .
\]
\end{lemma}

\begin{proof}
\emph{Scaled lattice.} Let $s:F_\R\to\R^d$ be the isometric identification composed with multiplication by $(N_v^{-1})_v$. Put $\Lambda=s(I)$. Then
\begin{equation}\label{eq:normatplace}
 |y|_v\le N_v\|s(y)\|\qquad(y\in F_\R,\ v\mid\infty).
\end{equation}

\emph{Dual vectors.} Let $0\ne y\in\Lambda^*$ and let $b_1,\dots,b_d$ be a $\Z$-basis of $I$. Since $\langle y,s(b_j)\rangle=m_j\in\Z$, nondegeneracy of the trace form gives $\beta\in F$ with $\operatorname{Tr}_{F/\Q}(\beta b_j)=m_j$ for all $j$. Hence $\beta\in(I\mathfrak D_F)^{-1}$, $\beta\ne0$, and $y_v=c_vN_v\bar\beta_v$ $(v\mid\infty)$, with $c_v=1$ for real and $c_v=2$ for complex $v$. Hence, with $a_v=N_v^2|\beta|_v^2$,
\[
 \|y\|^2=\sum_{v\mid\infty}m_v\,\frac{c_v^2}{m_v}\,N_v^2|\beta|_v^2\ge\sum_{v\mid\infty}m_v\,a_v .
\] The weighted arithmetic--geometric mean inequality $\sum_vm_va_v\ge d\prod_va_v^{m_v/d}$ ($\sum_vm_v=d$), together with $|N_{F/\Q}\beta|\ge N((I\mathfrak D_F)^{-1})=(N(I)|D_F|)^{-1}$, gives
\[
 \|y\|\ge\sqrt d\Bigl(\prod_vN_v^{m_v}|\beta|_v^{m_v}\Bigr)^{1/d}\ge\sqrt d\Bigl(\frac{\prod_vN_v^{m_v}}{N(I)\,|D_F|}\Bigr)^{1/d}\ge\sqrt d\,e^{-\delta_F}.
\]

\emph{Conclusion.} Lemma~\ref{lem:transference} with $\rho=e^{\delta_F}/\sqrt d$ gives $u\in I$ with $\|s(x-u)\|\le\frac d2e^{\delta_F}$. By \eqref{eq:normatplace}, $|x-u|_v\le\frac d2e^{\delta_F}N_v\le\mu_FN_v$.
\end{proof}

\begin{corollary}\label{cor:balancedideal}
Under the hypotheses of Lemma~\ref{lem:covering} there is $u\in I$ with $\mu_FN_v\le|u|_v\le3\mu_FN_v$ for all $v\mid\infty$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:covering} to $x=(2\mu_FN_v)_v$. Then $\bigl||u|_v-2\mu_FN_v\bigr|\le\mu_FN_v$.
\end{proof}

\begin{corollary}[Division with remainder]\label{cor:division}
For $a,u\in\OO_F$ with $u\ne0$ there is $c\in\OO_F$ with
\[
 |a-cu|_v\le\mu_F|u|_v\qquad\text{for all }v\mid\infty .
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:covering} to $I=u\OO_F$, $N_v=|u|_v$ and $x=a$. The hypothesis holds with equality, since $N(I)=|N_{F/\Q}u|=\prod_v|u|_v^{m_v}$.
\end{proof}

\begin{corollary}\label{cor:multiplier}
For $0\ne u\in\OO_F$ there is $0\ne v\in\OO_F$ such that $uv$ is $e^{\nu(u)}$-balanced.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{cor:balancedideal} to $I=u\OO_F$ and $N_v=e^{\nu(u)}=|N_{F/\Q}u|^{1/d}$. Then $\prod_vN_v^{m_v}=N(I)$. The element obtained is $uv$ with $v\in\OO_F$, and $v\ne0$ because $|uv|_v>0$.
\end{proof}

\begin{lemma}\label{lem:balanced}
Let $x\in\OO_F$ be $c$-balanced with $\mu_Fc\ge1$. Then $x$ is balanced, and
\[
 \overline{|x|}\le3\mu_Fc,\qquad \log(\mu_Fc)\le\nu(x)\le\log(3\mu_Fc).
\]
\end{lemma}

\begin{proof}
$\overline{|x|}=\max_v|x|_v\le3\mu_Fc\le3\min_v|x|_v$. Taking the product over $v$ with multiplicities $m_v$ gives $(\mu_Fc)^d\le|N_{F/\Q}x|\le(3\mu_Fc)^d$, and $|N_{F/\Q}x|\ge1$.
\end{proof}

\begin{lemma}[Factorization]\label{lem:factor}
Let $0\ne u\in\OO_F$. There are $U,V,M\in\OO_F$ with $M\ne0$, $Mu=UV$, $U$ balanced, and
\begin{align*}
 \nu(u)&\le\nu(U),\\
 h_\infty(U),\ h_\infty(V)&\le h_\infty(u)+\log(9\mu_F),\\
 h_\infty(M),\ \nu(M)&\le\log(9\mu_F^2).
\end{align*}
\end{lemma}

\begin{proof}
Note $\mu_F\ge2$. Corollary~\ref{cor:multiplier} applied to $u$ gives $v$, and applied to $v$ gives $V$. Put $U=uv$ and $M=vV$; then $Mu=UV$.

\emph{$U$ and $\nu(U)$.} $U$ is $e^{\nu(u)}$-balanced with $\mu_F e^{\nu(u)}\ge1$. By Lemma~\ref{lem:balanced}, $U$ is balanced and $\nu(U)\ge\log\mu_F+\nu(u)\ge\nu(u)$.

\emph{$\nu(v)$ and $M$.} Also
\[
 \nu(u)+\nu(v)=\nu(U)\le\log(3\mu_F)+\nu(u),
\]
hence $e^{\nu(v)}\le3\mu_F$. Therefore
\[
 |M|_v=|vV|_v\le3\mu_F e^{\nu(v)}\le9\mu_F^2,
\]
which gives the bounds for $M$ (using Lemma~\ref{lem:balanced} for $\nu(M)$).

\emph{$V$.} Put $m=\max(1,\overline{|u|})$. Then $\mu_F\le\mu_F e^{\nu(u)}\le|u|_v|v|_v\le m|v|_v$, hence
\[
 \mu_F|V|_v\le m|v|_v|V|_v\le9\mu_F^2m\ \Longrightarrow\ |V|_v\le9\mu_F m .
\]

\emph{$U$.} Since $e^{\nu(u)}\le m$, we have $\overline{|U|}\le3\mu_F e^{\nu(u)}\le3\mu_F m$.
\end{proof}

\begin{lemma}\label{lem:muF}
Let $e_0,k\ge1$, let $B:\N\to\N$, and let $J\ge100k^2(B(8k^2)+1)\,\delta_F(e_0)$. Then
\[
 \log(9\mu_F^2)\le10\,(1+\log d+\delta_F)\le10\,\delta_F(e_0),
\]
and consequently
\[
 k\log(9\mu_F^2)\le J,\qquad B(8k^2)\log(9\mu_F^2)\le2J,\qquad \log(9\mu_F)\le\tfrac J4 .
\]
\end{lemma}

\begin{proof}
By \eqref{eq:muF}, $\log(9\mu_F^2)=\log 9+2\log2+4\log d+2\delta_F$. Use $\log9\le8$, $\log2\le1$, $\delta_F\ge0$, and $1+\log d\le(1+\log d)^{e_0}$:
\[
 \log(9\mu_F^2)\le10+4\log d+2\delta_F\le10(1+\log d+\delta_F)\le10\bigl((1+\log d)^{e_0}+\delta_F\bigr)=10\,\delta_F(e_0).
\]
Since $k\ge1$ and $B(8k^2)\ge0$, the hypothesis on $J$ gives $J\ge100k^2\delta_F(e_0)$ and $J\ge100k^2B(8k^2)\delta_F(e_0)$. Hence
\[
 k\log(9\mu_F^2)\le10k\,\delta_F(e_0)\le J,\qquad B(8k^2)\log(9\mu_F^2)\le10B(8k^2)\,\delta_F(e_0)\le\tfrac{J}{10}\le2J,
\]
and, as $\mu_F\ge1$,
\[
 \log(9\mu_F)\le\log(9\mu_F^2)\le10\,\delta_F(e_0)\le\frac J{10}\le\frac J4.
\]
\end{proof}

\subsection{Ring homomorphisms into Witt vectors}\label{ssec:embeddings}
For the count of pairs in \S\ref{ssec:pairs}, we first count the ring homomorphisms $\OO_F\to\W(\overline{\F}_P)$. This replaces the reduction map $\Z\to\Z_P\subset\W(\overline{\F}_P)$ of the rational case.

\begin{lemma}\label{lem:embeddings}
Let $P$ be a prime and $\W=\W(\overline{\F}_P)$.
\begin{enumerate}
\item Every set of ring homomorphisms $\OO_F\to\W$ has at most $d$ elements.
\item There is a set $s_P$ of ring homomorphisms $\OO_F\to\W$ with
\[
 d\le|s_P|+2v_P(D_F).
\]
\item Let $0\ne a\in\OO_F$, and let $s$ be a set of ring homomorphisms $\tau$ with $\tau(a)\notin\W^\times$. Then $|s|\le v_P(N_{F/\Q}a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\OO_F$ is free of rank $d$ over $\Z$, and $\W$ is a domain of characteristic zero. A ring homomorphism $\OO_F\to\W$ is injective (its kernel is a prime ideal meeting $\Z$ trivially, hence zero) and extends to a field embedding $F\to\operatorname{Frac}\W$; there are at most $[F:\Q]=d$ of these. Hence there are at most $d$ ring homomorphisms $\OO_F\to\W$.

(2) Two facts about Witt vectors are used.
\begin{enumerate}
\item[(a)] For every $\tau$ we have $P\notin(\ker\bar\tau)^2$, and $\tau$ is determined by $\bar\tau$. Indeed, with $\mathfrak q=\ker\bar\tau$ we have $\tau(\mathfrak q)\subseteq P\W$, so $P\in\mathfrak q^2$ would give $P=\tau(P)\in P^2\W$, which is false. Since $P\notin\mathfrak q^2$, $\OO_F\otimes\Z_P$ is étale over $\Z_P$ at $\mathfrak q$, and the uniqueness part of Hensel's lemma (for the $P$-adically complete ring $\W$) shows that $\tau$ is determined by $\bar\tau$.
\item[(b)] Every $\psi:\OO_F\to\overline{\F}_P$ with $P\notin(\ker\psi)^2$ lifts to some $\tau$ with $\bar\tau=\psi$. This is Hensel's lemma for $\OO_F\otimes\Z_P$, which is étale over $\Z_P$ at $\ker\psi$ because $P\notin(\ker\psi)^2$.
\end{enumerate}
Let $\mathfrak q\mid P$ with ramification index $e_{\mathfrak q}=1$ and residue degree $f_{\mathfrak q}$. Then $P\notin\mathfrak q^2$. The $f_{\mathfrak q}$ embeddings $\OO_F/\mathfrak q\hookrightarrow\overline{\F}_P$ lift by (b) to $f_{\mathfrak q}$ distinct $\tau$ with $\ker\bar\tau=\mathfrak q$. Hence some $s_P$ satisfies $|s_P|\ge\sum_{e_{\mathfrak q}=1}f_{\mathfrak q}$. Now
\[
 \sum_{\mathfrak q\mid P}e_{\mathfrak q}f_{\mathfrak q}=d,\qquad \sum_{\mathfrak q\mid P}f_{\mathfrak q}(e_{\mathfrak q}-1)\le v_P(D_F),
\]
the second by Dedekind's discriminant theorem. If $e\ge2$ then $ef\le2f(e-1)$, so $\sum_{e_{\mathfrak q}\ge2}e_{\mathfrak q}f_{\mathfrak q}\le2v_P(D_F)$. This proves (2).

(3) If $\tau(a)\notin\W^\times$, then $\bar\tau(a)=0$, so $a\in\mathfrak p_\tau:=\ker\bar\tau$. By (a), $\tau\mapsto\bar\tau$ is injective. The $\tau$ with $\mathfrak p_\tau=\mathfrak p$ give distinct embeddings of $\OO_F/\mathfrak p$ into $\overline{\F}_P$, so there are at most $f_{\mathfrak p}$ of them. Hence
\[
 P^{\#\{\tau\in s:\mathfrak p_\tau=\mathfrak p\}}\mid N\mathfrak p,\qquad \prod_{\mathfrak p}\mathfrak p\mid a\OO_F\ \Longrightarrow\ P^{|s|}\mid N_{F/\Q}a .
\]
\end{proof}

\subsection{Counting pairs}\label{ssec:pairs}
Using the notation of \S\ref{ssec:embeddings}, we prove the counting statements that make the choice of $(p,\sigma)$ possible. No density theorem for prime ideals is used. The ingredients are:
\begin{itemize}
\item a Chebyshev-type lower bound for rational primes;
\item Lemma~\ref{lem:embeddings};
\item the identity $\sum_Pv_P(n)\log P=\log|n|$.
\end{itemize}

\begin{lemma}\label{lem:bertrand}
Let $y\ge361^2$ and let $n\in\N$ with $y^{10}\le2n$. Then the interval $(n,2n]$ contains at least $y^9$ primes. Consequently, for $J\ge361^2$ the set
\[
 \mathcal P_J=\{P\ \text{prime}:J^{10}\le P\le2J^{10}\}
\]
has at least $J^9$ elements, and $\log P\le11\log J$ for $P\in\mathcal P_J$.
\end{lemma}

\begin{proof}
Put $u=(2n)^{1/20}$, so $y\le u^2$, $u\ge361$ and $\log(2n)\le20u$. Let $\pi$ be the number of primes in $(n,2n]$ and suppose $\pi<y^9\le u^{18}$. Every prime power dividing $\binom{2n}n$ is at most $2n$, primes in $(2n/3,n]$ do not divide it, $\prod_{p\le x}p\le4^x$, and $4^n\le2n\binom{2n}n$. Hence $4^{n}\le(2n)^{\lfloor\sqrt{2n}\rfloor+\pi+1}\,4^{\lfloor2n/3\rfloor}$, and since $\log4\ge1$ and $n-\lfloor2n/3\rfloor\ge n/3$,
\[
 \frac n3\le\bigl(\sqrt{2n}+\pi+1\bigr)\log(2n)\le3u^{18}\cdot20u .
\]
This gives $u^{20}=2n\le360u^{19}$, contradicting $u\ge361$. For the second statement take $n=\lfloor J^{10}\rfloor$; then $(n,2n]\subset[J^{10},2J^{10}]$. Finally $\log P\le\log2+10\log J\le11\log J$.
\end{proof}

We now count pairs $(P,\tau)$, with $\tau:\OO_F\to\W(\overline{\F}_P)$ a ring homomorphism; the letter $\tau$ without index always denotes such a homomorphism, while weights $\tau_l$ carry an index. For a finite set $\mathcal S$ of such pairs put $|\mathcal S|_d=|\mathcal S|/d$. For a property $Q$ of pairs and $m\ge0$, say that \emph{$Q$ holds on $\mathcal S$ outside $m$} if there is a set $\mathcal B$ of pairs with $|\mathcal B|\le md$ such that $Q$ holds on $\mathcal S\setminus\mathcal B$.

\begin{lemma}\label{lem:pairs}
Let $\mathcal P$ be a finite set of primes with $\log P\le\Lambda$ for $P\in\mathcal P$, and let $\mathcal S$ be a set of pairs $(P,\tau)$ with $P\in\mathcal P$.
\begin{enumerate}
\item If $Q_i$ holds on $\mathcal S$ outside $m_i$ for $i\in I$, then $\bigwedge_iQ_i$ holds on $\mathcal S$ outside $\sum_im_i$. If $Q$ holds on $\mathcal S$ outside $m$ and $m<|\mathcal S|_d$, then $Q$ holds at some pair of $\mathcal S$.
\item Let $f\ge0$ on pairs and $g\ge0$ on primes, with $\sum_\tau f(P,\tau)\le d\,g(P)$ for each $P$ and $\sum_{P\in T}g(P)\log P\le X$ for every finite set $T$ of primes. Then for $\varepsilon>0$, $f\le\varepsilon$ holds on $\mathcal S$ outside $2X/\varepsilon$.
\item Let $0\ne u\in\OO_F$ with $\nu(u)\le X$. Then $\tau(u)\in\W^\times$ holds on $\mathcal S$ outside $2X$.
\item Let $q$ be a prime. Then $P\ne q$ holds on $\mathcal S$ outside $1$.
\item Let $\mathcal B_0$ be a set of primes. Then $P\notin\mathcal B_0$ holds on $\mathcal S$ outside $|\mathcal B_0|$.
\item Let $0\ne M\in\OO_F$ with $\nu(M)\le X$. Then the following holds on $\mathcal S$ outside $2X$: for all $u\mid M$ and $G\in\N$,
\[
 G\bigl(\nu(u)-\Lambda\bigr)\le\nu(u^G)-\frac{v_P(N_{F/\Q}u^G)}d\log P .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Take the union of the exceptional sets for the first statement. For the second, the exceptional set has fewer than $|\mathcal S|$ elements.

(2) Let $\mathcal B=\{(P,\tau)\in\mathcal S:f(P,\tau)>\varepsilon\}$. Since $\log P\ge\log2>\frac12$,
\[
 \frac{|\mathcal B|}2\le\sum_{(P,\tau)\in\mathcal B}\log P\le\sum_{P}\log P\sum_\tau\frac{f(P,\tau)}\varepsilon\le\frac d\varepsilon\sum_Pg(P)\log P\le\frac{dX}\varepsilon .
\]

(3) Let $\mathcal B$ be the set of pairs in $\mathcal S$ with $\tau(u)\notin\W^\times$. By Lemma~\ref{lem:embeddings}(3), at most $v_P(N_{F/\Q}u)$ pairs of $\mathcal B$ lie over each $P$. Hence, as in (2),
\[
 \frac{|\mathcal B|}2\le\sum_{(P,\tau)\in\mathcal B}\log P\le\sum_Pv_P(N_{F/\Q}u)\log P=\log|N_{F/\Q}u|=d\,\nu(u)\le dX .
\]

(4) By Lemma~\ref{lem:embeddings}(1) there are at most $d$ pairs with $P=q$.

(5) Likewise, there are at most $d$ pairs over each prime of $\mathcal B_0$.

(6) Apply (2) with $f(P,\tau)=g(P)=v_P(N_{F/\Q}M)/d$ and $\varepsilon=1$. Outside the exceptional set, $v_P(N_{F/\Q}u)\le v_P(N_{F/\Q}M)\le d$ for $u\mid M$. Hence
\[
 \frac{v_P(N_{F/\Q}u^G)}d\log P\le G\Lambda,
\]
and $\nu(u^G)=G\nu(u)$ by \eqref{eq:nuh}.
\end{proof}

\begin{lemma}\label{lem:paircount}
Let $\mathcal P$ be a finite set of primes and $\mathcal S=\{(P,\tau):P\in\mathcal P,\ \tau\in s_P\}$, with $s_P$ as in Lemma~\ref{lem:embeddings}(2). Then
\[
 |\mathcal S|_d\ \ge\ |\mathcal P|-\frac2{\log2}\,\delta_F .
\]
\end{lemma}

\begin{proof}
Summing Lemma~\ref{lem:embeddings}(2) over $\mathcal P$ gives
\[
 |\mathcal P|\,d\le|\mathcal S|+2\sum_{P\in\mathcal P}v_P(D_F).
\]
Since $\prod_PP^{v_P(D_F)}$ divides $D_F$, we have $2^{\sum_Pv_P(D_F)}\le|D_F|$. Divide by $d$.
\end{proof}

\begin{remark}\label{rem:pairs}
Lemmas~\ref{lem:bertrand}--\ref{lem:paircount} are the arithmetic part of the proof of Proposition~\ref{inp:ratnf} below. The lower bound for the number of pairs is Lemma~\ref{lem:engcard}, and the exceptional sets are collected in Step~3 of the proof of Proposition~\ref{prop:engine}.
\end{remark}

\subsection{The vanishing statement}\label{ssec:vanstatement}
We state the vanishing assertion in the generality needed for the induction. We also isolate the analytic step as Proposition~\ref{inp:ratnf}. We apply the vanishing statement in \S\ref{ssec:ratcoord}.

Recall from Sections~\ref{sec:witt} and~\ref{sec:final} the coordinates $X_{l,h}$ $(0\le h<n)$ with weights $\operatorname{wt}_\omega(X_{l,h})=\omega_lp^{h+1-n}$, the spaces $\mathcal V_\omega(\gamma)$, $\mathcal V(\gamma)$, $\mathcal V^{\ge}(1)$, the integer $b=p^{n-1}$ and the map $\operatorname{emb}$. Let $\iota,\kappa$ be finite sets, let $\rho_i\in\W[X_l:l\in\iota]$ $(i\in\kappa)$ have degree at most $k$, and let $\boldsymbol\rho_i=\rho_i(\mathbf X)$.

As in Section~\ref{sec:final}, $\mathcal R^{\rm pol}_k(\rho)$ is the image of $\mathcal V^{\ge}(1)\cap\mathcal V(k)$ under the substitution $Y_{i,h}\mapsto\boldsymbol\rho_{i,h}$, where $\operatorname{wt}(Y_{i,h})=p^{h+1-n}$. Thus $\mathcal R^{\rm pol}_k(\rho)$ is spanned by the products $\prod_{(i,h)}\boldsymbol\rho_{i,h}^{e_{i,h}}$ with $1\le\sum e_{i,h}p^{h+1-n}\le k$, and $\operatorname{ev}_x\mathcal R^{\rm pol}_k(\rho)=\mathcal R_k(\rho(x))$. For $u:\N\to\iota$, $g:\N\to\N$, $\tau:\iota\to\R$ and $\gamma:\N\to\R$ define
\begin{equation}\label{eq:Wrec}
 \mathcal W_0=0,\qquad
 \mathcal W_{j+1}=\mathcal W_j+\Bigl(\mathcal V(k)\cap\mathcal V_\tau(\gamma_j)\cap\bigl(K\operatorname{emb}(X_{u_j})^{g_j}+\mathcal R^{\rm pol}_k(\rho)+\mathcal W_j\bigr)\mathcal V(k)\Bigr).
\end{equation}
For $z\in\W^\iota$ write $\mathcal W_s(\rho,u,g,\tau,\gamma;k)\mid_z=0$ if every element of $\mathcal W_s$ vanishes at the Witt coordinates of $z$.

\begin{definition}\label{def:primestmt}
Let $n,s,k,Q\in\N$, $J>0$, and let $\Omega$ be a property of elements of $\OO_F$. The statement $\mathrm{Van}_\Omega(F,\iota,\kappa,n,s,k,Q,J)$ asserts the following. Let $z\in\OO_F^\iota$, $\rho_i\in\OO_F[X_l:l\in\iota]$ $(i\in\kappa)$, $u$, $g$, $\tau$, $\gamma$ and $0\ne M\in\OO_F$ satisfy
\begin{align*}
 &h_\infty(z_l)\le\tau_lJ,\quad \tau_l\le\tfrac14\quad(l\in\iota);\\
 &\deg\rho_i\le k,\quad Q\,h_\infty(\text{each coefficient of }\rho_i)\le J,\quad \rho_i(z)=0;\\
 &g_j\in\N,\quad g_j\le k,\quad \Omega(z_{u_j}),\quad 0\le\gamma_j,\quad \gamma_j+\tfrac1k\le g_j\,\nu(z_{u_j})/J\quad(j<s);\\
 &\nu(M)\le kJ .
\end{align*}
Then there are a prime $p>k$ and a ring homomorphism $\sigma:\OO_F\to\W(\overline{\F}_p)$ with $\sigma(M)\in\W^\times$ and
\[
 \mathcal W_s(\sigma\rho,u,g,\tau,\gamma;k)\mid_{\sigma(z)}=0 .
\]
We write $\mathrm{Van}_{\ne0}$ for $\Omega(x)=(x\ne0)$ and $\mathrm{Van}_{\rm bal}$ for $\Omega(x)=(x\text{ balanced})$.
\end{definition}

Under these hypotheses $\tau_l\ge0$, since $0\le h_\infty(z_l)\le\tau_lJ$ and $J>0$, and $z_{u_j}\ne0$ for $j<s$, since $\nu(0)=0<\gamma_j+\frac1k$. In particular every marked value in $\mathrm{Van}_{\rm bal}$ is nonzero and balanced.

For a statement $\mathrm{S}$ of this shape, a function $B:\N\to\N$ and integers $E,n,a$, say that \emph{$\mathrm S$ holds above $B$ with exponent $E$ and size $a$} if $\mathrm S(F,\iota,\kappa,n,s,k,B(k),J)$ holds for all $F$, all $\iota,\kappa$ with $|\iota|,|\kappa|\le a$, all $s\le a\le k$, and all $J\ge B(k)\,\delta_F(E)$.

The next assertion is the number field form of the rational coordinate assertion of the rational case. The prime $q$ is chosen first, and the coordinates are then allowed the denominators $q^{e_l}$.

\begin{proposition}\label{inp:ratnf}
Let $0<n\le a$. Put $\lambda_n=84n+94+\max(n,2000)$, $E_n=12000\,n\,(530\lambda_n)^2$ and
\[
 B^{\rm rat}_{n,a}(k)=\bigl(B^{\rm len}_{n,5a^2}(k^\sharp_{a,n}(k))+1\bigr)\,k^\sharp_{a,n}(k),
\]
with $B^{\rm len}$ of Proposition~\ref{prop:lengthnf} and $k^\sharp_{a,n}$ of Lemma~\ref{inp:closing} (these are the values of Corollary~\ref{cor:ratnf}). Then the following holds for all $F$, all $\iota,\kappa$ with $|\iota|,|\kappa|\le a$, all $s\le a\le k$, and all $J\ge B^{\rm rat}_{n,a}(k)\,\delta_F(E_n)$, with $Q=B^{\rm rat}_{n,a}(k)$.

Let $\pi:\N\to\iota$, $w:\N\to\OO_F$, $g:\N\to\N$, $\tau$, $\gamma$ and $0\ne M\in\OO_F$ satisfy
\begin{gather*}
 0\le\tau_l\le\tfrac14,\qquad \nu(M)\le kJ,\\
 g_j\in\N,\quad g_j\le k,\quad w_j\mid M,\quad \nu(w_j)\le\tfrac J4,\quad 0\le\gamma_j,\quad \gamma_j+\tfrac1k\le g_j\,\nu(w_j)/J\quad(j<s).
\end{gather*}
Then there is a prime $q\le2J^{10}$ with the following property. Let $y\in\OO_F^\iota$, $e\in\N^\iota$ and $\rho_i\in\OO_F[X_l:l\in\iota]$ $(i\in\kappa)$ satisfy
\begin{gather*}
 e_l\log q\le\tau_lJ,\qquad Q\bigl(h_\infty(y_l)-e_l\log q\bigr)\le J,\\
 \deg\rho_i\le k,\qquad Q\,h_\infty(\text{coefficients})\le J,\qquad \rho_i\bigl((y_l/q^{e_l})_l\bigr)=0,\\
 y_{\pi(j)}=w_j\quad(j<s).
\end{gather*}
Then there are a prime $p>k$ with $p\ne q$ and a ring homomorphism $\sigma:\OO_F\to\W(\overline{\F}_p)$ with $\sigma(M)\in\W^\times$ such that $\mathcal W_s(\sigma\rho,\pi,g,\tau,\gamma;k)\mid_z=0$ for every $z\in\W^\iota$ with $q^{e_l}z_l=\sigma(y_l)$ $(l\in\iota)$.
\end{proposition}
\begin{proof}Proved in \S\ref{ssec:engine} (Corollary~\ref{cor:ratnf}).\end{proof}

In \S\ref{ssec:engine}, Proposition~\ref{inp:ratnf} is deduced (Corollary~\ref{cor:ratnf}) from a length assertion, which is in turn reduced to an analytic construction; the steps of that construction are proved there and in the subsections that follow it. The arithmetic ingredients of the construction are Lemmas~\ref{lem:embeddings}--\ref{lem:paircount}.

\subsection{Choice of the rational coordinates}\label{ssec:ratcoord}
We deduce $\mathrm{Van}_{\rm bal}$ from Proposition~\ref{inp:ratnf}. The proof follows the rational case. There is one new point: the integer division $q^{N}=w D'+C'$, $0\le C'<w$, is replaced by Corollary~\ref{cor:division}, and balance is what controls the quotient.

Fix $0<n\le a\le k$ and put
\begin{equation}\label{eq:ratparams}
 k'=1000k^8,\qquad J'=4kJ,\qquad B_*=4(n+1)k^2,\qquad a_l=\lceil B_*\tau_l\rceil,\qquad \gamma'_j=\frac{\gamma_j+1/(2k)}{4k}.
\end{equation}

\begin{lemma}[Homogenization]\label{lem:homognum}
Let $\rho_i^*(Z,H)$ be the homogenization of $\rho_i$ with respect to the weights $a_l$ of $Z_l$ and $1$ of $H$. For each $j<s$ introduce variables $A_j,B_j,C_j,D_j$ and the relations
\[
 Z_{u_j}-A_jB_j=0,\qquad C_jH+D_jA_j-1=0 .
\]
Let $z\in\OO_F^\iota$ with $\rho_i(z)=0$ $(i\in\kappa)$ and $z_{u_j}\ne0$ $(j<s)$. Let $(c_j)_{j<s}$ be any elements of $\OO_F$. Let $q$ be a prime, let $h_0\in\N$ and $b_j\in\N$, and suppose $q^{h_0+b_j+1}-c_jz_{u_j}=:r_j$. Then the point
\[
 Z_l=\frac{z_l}{q^{h_0a_l}},\quad H=\frac1{q^{h_0}},\quad A_j=\frac{z_{u_j}}{q^{b_j}},\quad B_j=\frac{q^{b_j}}{q^{h_0a_{u_j}}},\quad C_j=\frac{r_j}{q^{b_j+1}},\quad D_j=\frac{c_j}{q^{h_0+1}}
\]
satisfies $\rho^*_i(Z,H)=0$ $(i\in\kappa)$ and all these relations.
\end{lemma}

\begin{proof}
Homogeneity gives
\[
 \rho_i^*(z/q^{h_0a},q^{-h_0})=q^{-h_0E_i}\rho_i(z)=0,
\]
where $E_i$ is the maximal weighted degree of $\rho_i$. Next, $A_jB_j=z_{u_j}q^{-h_0a_{u_j}}=Z_{u_j}$. Finally
\[
 C_jH+D_jA_j=\frac{r_j+c_jz_{u_j}}{q^{h_0+b_j+1}}=1 .
\]
\end{proof}

\begin{lemma}[Admissible denominators]\label{lem:admissible}
Let $Q'\in\N$ and $J\ge(10^4k^8(Q'+1))^2\,\delta_F(e_0)$ with $e_0\ge1$. Assume:
\begin{itemize}
\item $h_\infty(z_l)\le\tau_lJ$ and $0\le\tau_l\le\frac14$;
\item each $z_{u_j}$ is nonzero and balanced;
\item $q$ is a prime with $q\le2(J')^{10}$;
\item $c_j$ satisfies $|r_j|_v\le\mu_F|z_{u_j}|_v$ for all $v\mid\infty$.
\end{itemize}
Put
\[
 h_0=\Bigl\lceil\frac J{B_*\log q}\Bigr\rceil,\qquad b_j=\bigl\lfloor\log_q\lfloor\overline{|z_{u_j}|}\rfloor\bigr\rfloor .
\]
Let $(y_l,e_l)$ be the numerators and exponents of Lemma~\ref{lem:homognum}:
\begin{center}
\begin{tabular}{c|cccccc}
 & $Z_l$ & $H$ & $A_j$ & $B_j$ & $C_j$ & $D_j$\\ \hline
 $y$ & $z_l$ & $1$ & $z_{u_j}$ & $q^{b_j}$ & $r_j$ & $c_j$\\
 $e$ & $h_0a_l$ & $h_0$ & $b_j$ & $h_0a_{u_j}$ & $b_j+1$ & $h_0+1$
\end{tabular}
\end{center}
Let $\tau'$ be the weights $a_l\xi,\ \xi,\ \frac1{16k},\ a_{u_j}\xi,\ \frac{1/4+\eta}{4k},\ \frac{1/B_*+2\eta}{4k}$ in the order of the table, where $\eta=1/(40k^6)$ and $\xi=(1/B_*+\eta)/(4k)$. Then for every new coordinate
\[
 e_l\log q\le\tau'_lJ',\qquad Q'\bigl(h_\infty(y_l)-e_l\log q\bigr)\le J',
\]
and in addition $k'(Q'+1)\log q\le J'$.
\end{lemma}

\begin{proof}
\emph{Size of $\log q$.} Using $\log x\le\sqrt x$ for $x\ge1$ and $J\ge(10^4k^8(Q'+1))^2$,
\[
 \log q\le\log2+10\log(4kJ)\le21\sqrt{kJ}\le\min\Bigl(\eta J,\ \frac{J'}{k'(Q'+1)}\Bigr),
\]
since $\sqrt J\ge10^4k^8(Q'+1)\ge\max\bigl(840k^{13/2},\,5250k^{15/2}(Q'+1)\bigr)$ and $J'=4kJ$; this gives the last assertion. Moreover
\[
 h_0\log q\le(1/B_*+\eta)J,\qquad b_j\log q\le h_\infty(z_{u_j})\le J/4.
\]

\emph{The exponent bounds.} These follow from $a_l\le B_*\tau_l+1$ and the definitions of $\xi$ and $\eta$.

\emph{Height excesses of $Z_l$, $H$, $A_j$, $B_j$.} Since $a_l\ge B_*\tau_l$ and $h_0\log q\ge J/B_*$,
\[
 h_\infty(z_l)\le\tau_lJ\le h_0a_l\log q ,
\]
so the excess $h_\infty(y_l)-e_l\log q$ is $\le0$ for $Z_l$. For $H$ and $B_j$, since $q^{b_j}\le\lfloor\overline{|z_{u_j}|}\rfloor\le\overline{|z_{u_j}|}$,
\[
 h_\infty(1)=0\le h_0\log q,\qquad h_\infty(q^{b_j})=b_j\log q\le h_\infty(z_{u_j})\le\tau_{u_j}J\le h_0a_{u_j}\log q ,
\]
so these excesses are $\le0$. For $A_j$, $h_\infty(z_{u_j})-b_j\log q\le\log q$, since $\overline{|z_{u_j}|}<q^{b_j+1}$.

\emph{Height excesses of $C_j$ and $D_j$.} Here balance is used. Since $z=z_{u_j}$ is balanced, $|z|_v\ge\overline{|z|}/3\ge q^{b_j}/3$ for every $v$. Hence
\[
 |D_j|_v=|c_j|_v\le\frac{q^{h_0+b_j+1}+\mu_F|z|_v}{|z|_v}\le3q^{h_0+1}+\mu_F,\qquad |C_j|_v=|r_j|_v\le\mu_F|z|_v\le\mu_Fq^{b_j+1}.
\]
Here we used $\overline{|z|}<q^{b_j+1}$. Therefore both excesses are at most $\log(3+\mu_F)\le\log(9\mu_F)$.

\emph{Conclusion.} Every excess is at most $\max(\log q,\log(9\mu_F))$. Multiplied by $Q'$, this is at most $J'=4kJ$. For $\log q$ this is the first step. For $\log(9\mu_F)$, use Lemma~\ref{lem:muF} (which gives $\log(9\mu_F)\le10\,\delta_F(e_0)$) and $J\ge10(Q'+1)\delta_F(e_0)$.
\end{proof}

Over $\Z$ the excesses of $C_j,D_j$ are nonpositive. Over $F$ they are at most $\log(9\mu_F)$, and $\delta_F$ enters through $\mu_F$. Without balance, $|z_{u_j}|_v$ could be small at some $v$, and then $|c_j|_v$ would not be bounded.

\begin{lemma}[Transport]\label{lem:transport}
Let $0<n\le k$, and let $\rho_i\in\W[X_l:l\in\iota]$ $(i\in\kappa)$, $u$, $g$, $\tau$, $\gamma$ satisfy
\[
 \deg\rho_i\le k,\qquad 0\le\tau_l\le\tfrac14,\qquad g_j\le k,\qquad 0\le\gamma_j\le\tfrac{k^2}4 .
\]
Let $E_i\le(n+1)k^3$ bound the $a$-weighted degree of $\rho_i$, let $\rho^*_i(Z,H)$ be the homogenization of degree $E_i$ (weights $a_l$ of $Z_l$, $1$ of $H$), and let $\rho'$ be the system of Lemma~\ref{lem:homognum}:
\[
 \rho^*_i\ (i\in\kappa),\qquad \rho'_{j,0}=Z_{u_j}-A_jB_j,\qquad \rho'_{j,1}=C_jH+D_jA_j-1\qquad(j<s),
\]
in the variables $\iota'=\iota\sqcup\{H\}\sqcup\{A_j,B_j,C_j,D_j\}_{j<s}$. Let $\mathcal W'_s=\mathcal W_s(\rho',A,g,\tau',\gamma';k')$, with $\tau'$ as in Lemma~\ref{lem:admissible} and $k',\gamma'$ as in \eqref{eq:ratparams}. Let $z'\in\W^{\iota'}$ and $m\in\W$ with $m\,z'_H=1$. Then
\[
 \mathcal W'_s\mid_{z'}=0\ \Longrightarrow\ \mathcal W_s(\rho,u,g,\tau,\gamma;k)\mid_{(m^{a_l}z'_{Z_l})_{l\in\iota}}=0 .
\]
In particular, if $\sigma:\OO_F\to\W$ is a ring homomorphism with $\sigma(q)\in\W^\times$ and $q^{e_l}z'_l=\sigma(y_l)$ for the data of Lemma~\ref{lem:homognum}, then $m=\sigma(q)^{h_0}$ gives $m^{a_l}z'_{Z_l}=\sigma(z_l)$, and $\mathcal W'_s\mid_{z'}=0$ implies $\mathcal W_s(\sigma\rho,u,g,\tau,\gamma;k)\mid_{\sigma(z)}=0$.
\end{lemma}

\begin{proof}
All Witt identities below are in $\W_n$ of the polynomial ring, i.e.\ in the coordinates $h<n$. Put
\[
 \eta=\frac1{40k^6},\quad \xi=\frac{1/B_*+\eta}{4k},\quad c_0=(n+1)k^2,\quad L_j=\lceil B_*\gamma_j\rceil+nk,\quad L_*=3B_*k^3,\quad h_*=H_0^b .
\]
Let $\lambda$ be the weight on $\iota'$ with $\lambda(Z_l)=a_l$, $\lambda(H)=1$ and $\lambda=0$ on $A_j,B_j,C_j,D_j$. Then $\tau'=\xi\lambda$ on $Z_l$ and $H$.

\emph{Numerics.} From $\tau_l\le\frac14$, $\gamma_j\le\frac{k^2}4$, $n\le k$ and $B_*=4c_0$:
\begin{gather*}
 B_*\tau_l\le a_l\le B_*\tau_l+1,\quad a_l\le c_0,\qquad B_*\gamma_j+nk\le L_j\le c_0k^2+1+nk,\\
 L_j+2c_0k+2nk\le L_*,\qquad k(c_0k+n)+c_0k+2nk\le L_*,\qquad 4L_*+2k\le96k^6+2k\le k',\\
 \xi L_j\le\frac1{4k}\Bigl(\gamma_j+\frac{1+nk}{B_*}+\eta(B_*\gamma_j+1+nk)\Bigr)\le\frac1{4k}\Bigl(\gamma_j+\frac1{4k}+\frac1{10k}\Bigr)\le\gamma'_j .
\end{gather*}

\emph{Homogenization.} Every monomial has $\lambda$-weight in $b^{-1}\Z$. For $F\in\mathcal V_\lambda(L)$ put $[F]_L=\sum_\alpha F_\alpha H_0^{\,b(L-\operatorname{wt}_\lambda\alpha)}$. Then $[\cdot]_L$ is linear, $[F]_L$ is $\lambda$-homogeneous of degree $L$, and
\begin{equation}\label{eq:homlaw}
 [F]_L[G]_{L'}=[FG]_{L+L'},\qquad [F]_{L+L'}=h_*^{L'}[F]_L,\qquad F\in\mathcal V(d)\Rightarrow[F]_L\in\mathcal V(d+L),
\end{equation}
and $[G|_{H_0=1}]_L=G$ for $G$ $\lambda$-homogeneous of degree $L$.

\emph{The substitution.} Let $\mathbf W=(0,H_1,\dots,H_{n-1})$, so $\mathbf H|_{H_0=1}=1+\mathbf W$ and $\mathbf W^n=0$ in $\W_n$. Put
\[
 \mathbf U^{(N)}=\sum_{v<n}\binom{-N}{v}\mathbf W^v=(1+\mathbf W)^{-N},\qquad \Phi(X_{l,h})=(\mathbf Z_l\mathbf U^{(a_l)})_h ,
\]
and extend $\Phi$ to a $K$-algebra map. The Witt multiplication polynomials in degree $h$ are isobaric of weight $p^h$ in each argument separately, the addition polynomials jointly. Hence $(\mathbf W^v)_h$ is isobaric of weight $vp^h$ in the $H_{h'}$ (of weight $p^{h'}$), and $\mathbf U^{(N)}_h$, a coordinate of the sum of the $\binom{-N}{v}\mathbf W^v$ $(v<n)$, has weight at most $(n-1)p^h$.

This gives $\mathbf U^{(N)}_h\in\mathcal V_\lambda\bigl((n-1)p^{h+1-n}\bigr)\cap\mathcal V\bigl((n-1)p^{h+1-n}\bigr)$, free of $H_0$. Hence:
\begin{enumerate}
\item[($\Phi$1)] $\Phi(X_{l,0})=Z_{l,0}$, so $\Phi\operatorname{emb}(f)=\operatorname{emb}(f(Z))$ for $f\in\W[X_\iota]$;
\item[($\Phi$2)] $P\in\mathcal V(d)\cap\mathcal V_a(e)\Rightarrow\Phi P\in\mathcal V_\lambda\bigl(e+(n-1)d\bigr)\cap\mathcal V(nd)$, and $\Phi P$ involves only $Z_{l,h}$ and $H_h$ $(h>0)$;
\item[($\Phi$3)] if $x\in\W(S)^{\iota'}$, $x_{H,0}=1$ and $vx_H=1$, then $x_H=1+\mathbf W(x)$, so
\[
 \mathbf U^{(a_l)}(x)=v^{a_l},\qquad \operatorname{ev}_x\Phi P=\operatorname{ev}_{(v^{a_l}x_{Z_l})_l}P.
\]
\end{enumerate}
In particular $P\in\mathcal V(k)$ gives $\Phi P\in\mathcal V_\lambda(c_0k+(n-1)k)\cap\mathcal V(nk)$.

\emph{Relations.} Since $\rho^*_i$ is homogeneous, $(\boldsymbol\rho^*_i)_h$ is $\lambda$-homogeneous of degree $E_ip^{h+1-n}$, and
\[
 \Phi(\boldsymbol\rho_i)=\rho_i(\mathbf Z\mathbf U^{(a)})=\mathbf U^{(E_i)}\,\rho^*_i(\mathbf Z,1+\mathbf W)=\mathbf U^{(E_i)}\cdot\boldsymbol\rho^*_i|_{H_0=1}.
\]
By isobaricity, $\Phi(\boldsymbol\rho_{i,h})$ is a sum of terms $\prod_{h'}(\mathbf U^{(E_i)}_{h'})^{\alpha_{h'}}\prod_{h'}(\boldsymbol\rho^*_{i,h'}|_{H_0=1})^{\beta_{h'}}$ with $\sum\beta_{h'}p^{h'}=p^h$. Let $c=\prod\boldsymbol\rho_{i,h}^{e_{i,h}}$ with $1\le w=\sum e_{i,h}p^{h+1-n}\le k$, and $A\in\mathcal V(k)$.

Each term of $\Phi(c)\Phi(A)$ is $\mathcal M\cdot G$, where $\mathcal M$ is a product of the $\boldsymbol\rho^*_{i,h'}|_{H_0=1}$ of weight exactly $w$ in the variables $Y$, $\lambda$-degree $D\le c_0k\cdot k$, and $G\in\mathcal V_\lambda((n-1)k+c_0k+(n-1)k)\cap\mathcal V((n-1)k+nk)$.

Here $[\mathcal M]_D=\prod(\boldsymbol\rho^*_{i,h'})^{\beta_{h'}}$ by \eqref{eq:homlaw}. By the numerics,
\[
 \Phi(cA)\in\mathcal V_\lambda(L_*),\qquad [\Phi(cA)]_{L_*}=\sum[\mathcal M]_D[G]_{L_*-D}\in\mathcal R^{\rm pol}_{k'}(\rho')\cdot\mathcal V(2L_*).
\]
By linearity this holds for every $c\in\mathcal R^{\rm pol}_k(\rho)$.

\emph{Marked coordinates.} Let $A\in\mathcal V(k)$, $j<s$, $g=g_j$, $u=u_j$. By ($\Phi$1), $\Phi(\operatorname{emb}(X_u)^gA)=\operatorname{emb}(Z_u)^g\Phi A$, where $\operatorname{emb}(Z_u)$ is homogeneous of degree $a_u$ and $ga_u\le c_0k$. Hence
\[
 [\Phi(\operatorname{emb}(X_u)^gA)]_{L_*}=\operatorname{emb}(Z_u)^g[\Phi A]_{L_*-ga_u},\qquad [\Phi A]_{L_*-ga_u}\in\mathcal V(nk+L_*).
\]
The zeroth coordinate of $\boldsymbol\rho'_{j,0}$ is $Z_{u,0}-A_{j,0}B_{j,0}$, so
\[
 \operatorname{emb}(Z_u)-\operatorname{emb}(A_j)\operatorname{emb}(B_j)=(\boldsymbol\rho'_{j,0})_0^{\,b}\in\mathcal R^{\rm pol}_1(\rho').
\]
With $\mathcal A=\operatorname{emb}(Z_u)$ and $\mathcal B=\operatorname{emb}(A_j)\operatorname{emb}(B_j)$, $\mathcal A^g-\mathcal B^g=(\mathcal A-\mathcal B)\sum_{i<g}\mathcal A^i\mathcal B^{g-1-i}$ gives
\[
 [\Phi(\operatorname{emb}(X_u)^gA)]_{L_*}\in\bigl(K\operatorname{emb}(A_j)^g+\mathcal R^{\rm pol}_{k'}(\rho')\bigr)\cdot\mathcal V(2L_*).
\]

\emph{Removal of $h_*$.} Let $r=(\boldsymbol\rho'_{j,1})_0=C_{j,0}H_0+D_{j,0}A_{j,0}-1$; then $r^b\in\mathcal R^{\rm pol}_1(\rho')$. In characteristic $p$,
\[
 1=(C_{j,0}H_0+D_{j,0}A_{j,0}-r)^b=C_{j,0}^b\,h_*+D_{j,0}^b\operatorname{emb}(A_j)-r^b ,
\]
with three summands in $\mathcal V(2)$. Raising this to the power $a+G-1$ and expanding gives, for all $a,G\in\N$ with $a+G\ge1$,
\begin{equation}\label{eq:bezout}
 1=h_*^a\alpha+\operatorname{emb}(A_j)^G\beta+r^b\gamma_0,\qquad \alpha,\beta,\gamma_0\in\mathcal V(2(a+G)).
\end{equation}

\emph{Induction.} Let $\mathcal S_j=\mathcal V(k)\cap\mathcal V_\tau(\gamma_j)\cap\bigl(K\operatorname{emb}(X_{u_j})^{g_j}+\mathcal R^{\rm pol}_k(\rho)+\mathcal W_j\bigr)\mathcal V(k)$, so $\mathcal W_{j+1}=\mathcal W_j+\mathcal S_j$. We show by strong induction on $j<s$:
\[
 P\in\mathcal S_j\ \Longrightarrow\ \Phi P\in\mathcal V_\lambda(L_j)\quad\text{and}\quad T_j(P):=[\Phi P]_{L_j}\in\mathcal W'_{j+1}.
\]
Let $P\in\mathcal S_j$ and put $T=T_j(P)$.
\begin{enumerate}
\item For a monomial $\prod X_{l,h}^{e_{l,h}}$ of $P$, with $\epsilon=\sum e_{l,h}p^{h+1-n}\le k$, the bound $a_l\le B_*\tau_l+1$ gives
\[
 \sum a_le_{l,h}p^{h+1-n}\le B_*\gamma_j+\epsilon\le B_*\gamma_j+k.
\]
By ($\Phi$2), $\Phi P\in\mathcal V_\lambda(B_*\gamma_j+nk)\subseteq\mathcal V_\lambda(L_j)$ and $T\in\mathcal V(nk+L_j)\subseteq\mathcal V(k')$.
\item $T$ involves only $Z_{l,h}$ and $H_h$, and is $\lambda$-homogeneous of degree $L_j$. Since $\tau'=\xi\lambda$ there, $T\in\mathcal V_{\tau'}(\xi L_j)\subseteq\mathcal V_{\tau'}(\gamma'_j)$.
\item Put $\mathcal S'=K\operatorname{emb}(A_j)^{g_j}+\mathcal R^{\rm pol}_{k'}(\rho')+\mathcal W'_j$. We claim that $[\Phi(xA)]_{L_*}\in\mathcal S'\mathcal V(2L_*)$ for each generator $xA$ of $\mathcal S_j$, i.e.\ for $A\in\mathcal V(k)$ and $x$ marked, a relation value, or in $\mathcal W_j$. The first two cases were shown above.

For $x=Q\in\mathcal S_{j'}$ with $j'<j$, the induction hypothesis and $\Phi A\in\mathcal V_\lambda(c_0k+(n-1)k)\subseteq\mathcal V_\lambda(L_*-L_{j'})$ give
\[
 [\Phi(QA)]_{L_*}=T_{j'}(Q)\,[\Phi A]_{L_*-L_{j'}}\in\mathcal W'_{j'+1}\,\mathcal V(nk+L_*)\subseteq\mathcal W'_j\,\mathcal V(2L_*).
\]
By linearity and \eqref{eq:homlaw},
\[
 h_*^{L_*-L_j}T=[\Phi P]_{L_*}\in\mathcal S'\mathcal V(2L_*).
\]
\item Multiply \eqref{eq:bezout}, with $a=L_*-L_j$ and $G=g_j\le k$, by $T\in\mathcal V(L_*)$:
\[
 T=\bigl(h_*^aT\bigr)\alpha+\operatorname{emb}(A_j)^{g_j}(\beta T)+r^b(\gamma_0T)\in\mathcal S'\,\mathcal V(4L_*+2k)\subseteq\mathcal S'\,\mathcal V(k').
\]
\end{enumerate}
By (1), (2) and (4), $T\in\mathcal W'_{j+1}$.

\emph{Evaluation.} Let $P\in\mathcal W_s$. Write $P=\sum_{j<s}P_j$ with $P_j\in\mathcal S_j$; then $\operatorname{ev}_{z'}T_j(P_j)=0$. Put $c=(z'_H)_0$; then $m_0c=1$, so $c\ne0$. Define $x$ by $x_{Z_l}=[c^{-a_l}]z'_{Z_l}$, $x_H=[c^{-1}]z'_H$, and $x=z'$ on $A_j,B_j,C_j,D_j$. Since $([t]w)_h=t^{p^h}w_h$ and $T_j(P_j)$ is $\lambda$-homogeneous of degree $L_j$,
\[
 0=\operatorname{ev}_{z'}T_j(P_j)=c^{bL_j}\operatorname{ev}_xT_j(P_j)=c^{bL_j}\operatorname{ev}_x\Phi P_j ,
\]
because $x_{H,0}=1$. The element $v=[c]m$ satisfies $vx_H=1$, and $v^{a_l}x_{Z_l}=m^{a_l}z'_{Z_l}$. By ($\Phi$3), $\operatorname{ev}_{(m^{a_l}z'_{Z_l})}P_j=0$. Summing over $j$ gives the assertion.

For the last statement: $z'_H=\sigma(q)^{-h_0}$ and $z'_{Z_l}=\sigma(z_l)\sigma(q)^{-h_0a_l}$, so $m=\sigma(q)^{h_0}$ gives $m^{a_l}z'_{Z_l}=\sigma(z_l)$.
\end{proof}

\begin{proposition}\label{prop:ratcoord}
Let $0<n\le a$ and $e_0\ge1$. Assume that the assertion of Proposition~\ref{inp:ratnf} holds with $B$ in place of $B^{\rm rat}$, with exponent $e_0$ in place of $E_n$, and for all sizes at most $6a^2$. Then $\mathrm{Van}_{\rm bal}$ holds above
\[
 B^\sharp(k)=\bigl(10^4k^8(B(1000k^8)+1)\bigr)^2
\]
with exponent $e_0$ and size $a$.
\end{proposition}

\begin{proof}
Let the data $(z,\rho,u,g,\tau,\gamma,M)$ satisfy the hypotheses of $\mathrm{Van}_{\rm bal}$ with $J\ge B^\sharp(k)\delta_F(e_0)$.

\emph{Step 1: apply the assumed assertion.} Apply the assertion of Proposition~\ref{inp:ratnf}, with $B$ and $e_0$, to the following data:
\begin{itemize}
\item the variable set $\iota\sqcup\{H\}\sqcup\{A_j,B_j,C_j,D_j\}_{j<s}$, of size at most $a+1+4a\le6a^2$;
\item the relation set of size at most $a+2a$;
\item the parameters $k'$, $J'$, weights $\tau'$ and $\gamma'$ from \eqref{eq:ratparams};
\item marked coordinates $A_j$ with values $w_j=z_{u_j}$, and $M'=M\prod_{j<s}z_{u_j}$.
\end{itemize}
Its hypotheses hold:
\begin{itemize}
\item $\nu(z_{u_j})\le h_\infty(z_{u_j})\le J/4$ by \eqref{eq:nuh};
\item $\nu(M')\le kJ+sJ/4\le k'J'$;
\item the inequalities $\gamma'_j+1/k'\le g_j\nu(w_j)/J'$ follow from $\gamma_j+1/k\le g_j\nu(z_{u_j})/J$ after division by $4k$, with margin $1/(8k^2)\ge1/k'$;
\item the threshold holds: $B(k')\delta_F(e_0)\le J\le J'$;
\item $0\le\tau'\le\frac14$: since $a_l\le c_0=(n+1)k^2$ and $\eta\le\frac1{40k^6}$, the weights $a_l\xi=\frac{a_l/B_*+a_l\eta}{4k}\le\frac{\tau_l+1/B_*+c_0\eta}{4k}\le\frac{1/4+1/B_*+c_0\eta}{4k}\le\frac1{8k}$ (by $a_l\le B_*\tau_l+1$ in the first term and $a_l\le c_0$ in the second), $\xi$, $\frac1{16k}$, $a_{u_j}\xi$, $\frac{1/4+\eta}{4k}$, $\frac{1/B_*+2\eta}{4k}$ are at most $\frac14$;
\item $\deg\rho^*_i\le k+E_i\le k+c_0k=k+(n+1)k^3\le k'$, the two new relations have degree $2$, and the sizes satisfy $6a^2\le6k^2\le k'$;
\item each $z_{u_j}$ is nonzero (remark after Definition~\ref{def:primestmt}) and balanced, as Lemma~\ref{lem:admissible} requires.
\end{itemize}
This yields $q\le2(J')^{10}$.

\emph{Step 2: coordinates.} Choose $c_j$ by Corollary~\ref{cor:division}, with $a=q^{h_0+b_j+1}$ and $u=z_{u_j}$. Lemmas~\ref{lem:homognum} and~\ref{lem:admissible} (with $Q'=B(k')$) show that the numerators, exponents and homogenized relations satisfy the remaining hypotheses of the assumed assertion. The coefficients of $\rho^*_i$ are those of $\rho_i$, and the two new relations have coefficients $\pm1$.

\emph{Step 3: conclusion.} The assumed assertion gives $(p,\sigma)$ with $p>k'>k$, $p\ne q$ and $\sigma(M')\in\W^\times$. Since $p\ne q$, $\sigma(q)\in\W^\times$, and $z'_l=\sigma(q)^{-e_l}\sigma(y_l)$ satisfies $q^{e_l}z'_l=\sigma(y_l)$. The hypotheses of Lemma~\ref{lem:transport} hold: $n\le a\le k$, $E_i\le(n+1)k^3$ since $a_l\le(n+1)k^2$, and $\gamma_j\le g_j\nu(z_{u_j})/J\le k/4\le k^2/4$.

With $m=\sigma(q)^{h_0}$ it gives $\mathcal W_s(\sigma\rho,u,g,\tau,\gamma;k)\mid_{\sigma(z)}=0$. Finally $\sigma(M)\in\W^\times$, because $\sigma(M')=\sigma(M)\prod_j\sigma(z_{u_j})$.
\end{proof}

\subsection{From nonzero to balanced marked values}\label{ssec:balancing}
We remove the balance condition using Lemma~\ref{lem:factor}. Over $\Q$ this step is empty.

\begin{proposition}\label{prop:balancing}
Let $0<n\le a$ and $e_0\ge1$. If $\mathrm{Van}_{\rm bal}$ holds above $B$ with exponent $e_0$ and size $3a$, then $\mathrm{Van}_{\ne0}$ holds above
\[
 B^\flat(k)=100k^2\bigl(B(8k^2)+1\bigr)
\]
with exponent $e_0$ and size $a$.
\end{proposition}

\begin{proof}
Let the data satisfy the hypotheses of $\mathrm{Van}_{\ne0}$ with $J\ge B^\flat(k)\delta_F(e_0)$.

\emph{Step 1: factor the marked values.} For each $j<s$, Lemma~\ref{lem:factor} applied to $z_{u_j}\ne0$ gives $m_jz_{u_j}=U_jV_j$. Form the new data:
\begin{itemize}
\item variables $\iota\sqcup\{U_j\}\sqcup\{V_j\}$ with values $(z,U,V)$;
\item relations $\rho_i$ and $m_jX_{u_j}-X_{U_j}X_{V_j}$;
\item marked coordinates $U_j$;
\item weights $\tau_l/2$ on $\iota$ and $\frac14$ on the new variables;
\item parameters $\gamma_j/2$, $J'=2J$, $k'=8k^2$, $Q'=B(8k^2)$, and $M'=M\prod_jm_j$.
\end{itemize}

\emph{Step 2: check the hypotheses of $\mathrm{Van}_{\rm bal}$.} By Lemmas~\ref{lem:factor} and~\ref{lem:muF}:
\begin{align*}
 h_\infty(U_j),\,h_\infty(V_j)&\le\tfrac J4+\log(9\mu_F)\le\tfrac14J',\\
 Q'\,h_\infty(m_j)&\le B(8k^2)\log(9\mu_F^2)\le J',\\
 \nu(M')&\le kJ+s\log(9\mu_F^2)\le k'J'.
\end{align*}
The marked $U_j$ are balanced. The inequality $\nu(U_j)\ge\nu(z_{u_j})$ gives
\[
 \frac{\gamma_j}2+\frac1{k'}\le\frac12\Bigl(\gamma_j+\frac1k\Bigr)\le g_j\,\frac{\nu(U_j)}{J'} .
\]
The threshold holds: $B(k')\delta_F(e_0)\le2J$. The sizes are at most $a+2a$.

\emph{Step 3: the prime.} $\mathrm{Van}_{\rm bal}$ gives $(p,\sigma)$ with $p>8k^2>k$ and $\sigma(M')\in\W^\times$. Hence $\sigma(M)$ and all $\sigma(m_j)$ are units.

\emph{Step 4: back to the original spaces.} We show that the original $\mathcal W_s$ vanishes at $\sigma(z)$. Polynomials in the coordinates of $\iota$ lie in the larger ring, and
\[
 \mathcal V(k)\subset\mathcal V(k'),\qquad \mathcal V_\tau(\gamma_j)=\mathcal V_{\tau/2}(\gamma_j/2)\ \text{on the coordinates of }\iota .
\]
Let $\beta=\sigma(m_j)$. Then $\beta_0\in K^\times$, and the zeroth coordinate of the relation $\beta\mathbf X_{u_j}-\mathbf X_{U_j}\mathbf X_{V_j}$ is $\beta_0X_{u_j,0}-X_{U_j,0}X_{V_j,0}$. Its $b$-th power is $\beta_0^bX_{u_j,0}^b-X_{U_j,0}^bX_{V_j,0}^b$. It is the value of $Y_{0}^b$ at the coordinates of the relation, and $\operatorname{wt}(Y_0^b)=1$, so it lies in $\mathcal R^{\rm pol}_{k'}$.

With $\mathcal A=\beta_0^b\operatorname{emb}(X_{u_j})$ and $\mathcal B=\operatorname{emb}(X_{U_j})\operatorname{emb}(X_{V_j})$, the identity $\mathcal A^g-\mathcal B^g=(\mathcal A-\mathcal B)\sum_{i<g}\mathcal A^i\mathcal B^{g-1-i}$ gives
\[
 \beta_0^{bg}\operatorname{emb}(X_{u_j})^g\equiv\operatorname{emb}(X_{U_j})^g\operatorname{emb}(X_{V_j})^g\pmod{\mathcal R^{\rm pol}_{k'}\cdot\mathcal V(2k)} .
\]
The multiplier $\operatorname{emb}(X_{V_j})^g$ has weight $g\le k$. Write $\mathcal W_j$ and $\mathcal W'_j$ for the spaces \eqref{eq:Wrec} of the original data $(\sigma\rho,u,g,\tau,\gamma;k)$ and of the new data $(\sigma\rho',U,g,\tau',\gamma/2;k')$, where $\rho'$ is $\rho$ together with the relations $m_jX_{u_j}-X_{U_j}X_{V_j}$ and $\tau'$ is $\tau/2$ on $\iota$ and $\frac14$ on the new variables.

We show $\mathcal W_j\subseteq\mathcal W'_j$ by induction on $j\le s$. For $j=0$ both spaces are $0$. Let $j<s$ with $\mathcal W_j\subseteq\mathcal W'_j$, $g=g_j$, and let $P$ lie in the summand of index $j$ of $\mathcal W_{j+1}$:
\[
 P\in\mathcal V(k)\cap\mathcal V_\tau(\gamma_j),\qquad P=\sum_tx_tA_t,\quad A_t\in\mathcal V(k),\quad x_t\in K\operatorname{emb}(X_{u_j})^{g}\cup\mathcal R^{\rm pol}_k(\sigma\rho)\cup\mathcal W_j .
\]
Then $P\in\mathcal V(k')$, and $P$ involves only coordinates of $\iota$, so $P\in\mathcal V_{\tau'}(\gamma_j/2)$ by the display above. For the products $x_tA_t$:
\begin{itemize}
\item $x_t=\operatorname{emb}(X_{u_j})^g$: by the congruence above, with $R_i\in\mathcal R^{\rm pol}_{k'}(\sigma\rho')$ and $C_i\in\mathcal V(2k)$,
\[
\begin{aligned}
 &x_tA_t=\beta_0^{-bg}\Bigl(\operatorname{emb}(X_{U_j})^g\cdot\operatorname{emb}(X_{V_j})^gA_t+\sum_iR_i\cdot C_iA_t\Bigr),\\
 &\operatorname{emb}(X_{V_j})^gA_t\in\mathcal V(2k),\quad C_iA_t\in\mathcal V(3k),
\end{aligned}
\]
and $2k\le3k\le k'$;
\item $x_t\in\mathcal R^{\rm pol}_k(\sigma\rho)\subseteq\mathcal R^{\rm pol}_{k'}(\sigma\rho')$, as $\rho\subseteq\rho'$ and $k\le k'$;
\item $x_t\in\mathcal W_j\subseteq\mathcal W'_j$ by the induction hypothesis.
\end{itemize}
Hence $P\in\mathcal V(k')\cap\mathcal V_{\tau'}(\gamma_j/2)\cap\bigl(K\operatorname{emb}(X_{U_j})^{g}+\mathcal R^{\rm pol}_{k'}(\sigma\rho')+\mathcal W'_j\bigr)\mathcal V(k')$, the summand of index $j$ of $\mathcal W'_{j+1}$, and $\mathcal W_{j+1}\subseteq\mathcal W'_{j+1}$. For $j=s$, $\mathcal W_s\subseteq\mathcal W'_s$. The elements of $\mathcal W_s$ vanish at $\sigma(z,U,V)$ and do not involve $U,V$; hence they vanish at $\sigma(z)$.
\end{proof}

\subsection{Rescaling and the main statement}\label{ssec:mainprime}
We combine the previous steps, make the thresholds explicit in terms of the growth functions of Section~\ref{sec:notation}, and prove Proposition~\ref{prop:primes}.

Let $B^\flat_{n,a}$ be the threshold obtained from $B^{\rm rat}_{n,54a^2}$ by Propositions~\ref{prop:ratcoord} (size $3a$) and~\ref{prop:balancing} (size $a$):
\begin{equation}\label{pr:eq:Bflat}
 B^\sharp_{n,a}(k)=\bigl(10^4k^8(B^{\rm rat}_{n,54a^2}(1000k^8)+1)\bigr)^2,\qquad B^\flat_{n,a}(k)=100k^2\bigl(B^\sharp_{n,a}(8k^2)+1\bigr).
\end{equation}

\begin{proposition}\label{inp:numerics}
For $0<n\le y\le k$,
\[
 B^\flat_{n,y}(k)\le(k+2)^{(y+2)^{10000}},\qquad E_n\le(y+2)^{10000}.
\]
\end{proposition}
\begin{proof}Proved in \S\ref{ss:engineaux} (Lemma~\ref{ea:lem:numerics}).\end{proof}

The estimate uses the explicit forms of $k^\sharp$ and $A_a$ in Lemmas~\ref{inp:closing} and~\ref{inp:testscale}.

\begin{corollary}\label{cor:Gthreshold}
Let $G$ be monotone with $G\ge G_a^{[9]}$ for some $a$, and let $0<n$ and $|\iota|+|\kappa|+n+s=y\le k$. If
\[
 (k+2)^{G(y)}\,\delta_F(G(y))\le J,
\]
then $\mathrm{Van}_{\ne0}(F,\iota,\kappa,n,s,k,(k+2)^{G(y)},J)$ holds.
\end{corollary}

\begin{proof}
We have $(b+2)^{100}\le G_a(b)$ and $G\ge G_a^{[9]}$, so $(y+2)^{10000}\le G(y)$. By Proposition~\ref{inp:numerics} and the monotonicity of $C\,\delta_F(E)$ in $C$ and $E$,
\[
 B^\flat_{n,y}(k)\,\delta_F(E_n)\le(k+2)^{G(y)}\delta_F(G(y))\le J .
\]
Propositions~\ref{prop:ratcoord} and~\ref{prop:balancing} (with $a=y$), together with Proposition~\ref{inp:ratnf}, give $\mathrm{Van}_{\ne0}$ with $Q=B^\flat_{n,y}(k)$. Increasing $Q$ to $(k+2)^{G(y)}$ only strengthens the coefficient hypothesis.
\end{proof}

\begin{proposition}\label{prop:primes}
Let $a\in\N$ and let $G,G'$ be monotone functions with $G\ge G_a^{[9]}$ and\begin{equation}\label{eq:GGprimehyp}(2x+3)\,G(x)+1\le G'(x)\qquad(x\in\N).\end{equation}Let $\iota,\kappa$ be finite sets, $s\in\N$, $n,k>0$, and $y=|\iota|+|\kappa|+n+s$. Put
\[
 \rho=\frac1{(4k(y+k)+2)^{G(y)}+1},\qquad\text{so that}\qquad 1\le(k+2)^{G'(y)}\rho .
\]
Let $F$ be a number field and $J>0$. Let $z\in\OO_F^\iota$, $r_i\in\OO_F[X_l:l\in\iota]$ $(i\in\kappa)$, $u:\N\to\iota$, $g:\N\to\N$, $\tau:\iota\to\R$, $\gamma:\N\to\R$ and $0\ne M\in\OO_F$ satisfy
\begin{align*}
 &\delta_F(G'(y))\le\rho J,\\
 &h_\infty(z_l)\le\tau_lJ,\quad \tau_l\le k\quad(l\in\iota),\\
 &\deg r_i\le k,\quad h_\infty(\text{each coefficient of }r_i)\le\rho J,\quad r_i(z)=0\quad(i\in\kappa),\\
 &g_j\le k,\quad 0\le\gamma_j,\quad \gamma_j+\tfrac1k\le g_j\,\nu(z_{u_j})/J\quad(j<s),\\
 &\nu(M)\le kJ .
\end{align*}
Then there are a prime $p>k$ and a ring homomorphism $\sigma:\OO_F\to\W(\overline{\F}_p)$ such that $\sigma(M)\in\W(\overline{\F}_p)^\times$ and every element of $\mathcal W_s(\sigma r,u,g,\tau,\gamma;k)$ vanishes at the Witt coordinates of $\sigma(z)$.
\end{proposition}

\begin{proof}
Put $t=y+k$, $c=4k$ and $Q=(ct+2)^{G(y)}$, so $\rho=1/(Q+1)$.

\emph{The normalization of $\rho$.} With $Y=k+2$ and $y\ge n\ge1$, we have
\[
 4k(y+k)+2\le Y^2(4y+2)\le Y^{2y+3}.
\]
By \eqref{eq:GGprimehyp},
\[
 Q+1\le Y^{(2y+3)G(y)}+1\le Y^{(2y+3)G(y)+1}\le Y^{G'(y)},
\]
i.e. $1\le(k+2)^{G'(y)}\rho$. Also $G(y)\le G'(y)$ by \eqref{eq:GGprimehyp}.

\emph{Rescaled data.} Apply Corollary~\ref{cor:Gthreshold} with $G$, with $k$ replaced by $ct=4k(y+k)\ge y$, $J$ by $cJ$, $\tau$ by $\tau/c$ and $\gamma$ by $\gamma/c$. The hypotheses hold, as follows.
\begin{itemize}
\item Threshold: $(ct+2)^{G(y)}\delta_F(G(y))=Q\,\delta_F(G(y))\le(Q+1)\delta_F(G'(y))\le J\le cJ$.
\item Heights: $h_\infty(z_l)\le\tau_lJ=(\tau_l/c)(cJ)$, and $\tau_l/c\le\frac14$.
\item Coefficients: $Q\,h_\infty\le(Q+1)\rho J=J\le cJ$, and $\deg r_i\le k\le ct$.
\item Marked values (vacuous if $s=0$): $z_{u_j}\ne0$, since otherwise $\nu(z_{u_j})=0<\gamma_j+1/k$. Moreover
\[
 \frac{\gamma_j}c+\frac1{ct}\le\frac1c\Bigl(\gamma_j+\frac1k\Bigr)\le g_j\frac{\nu(z_{u_j})}{cJ},\qquad g_j\le k\le ct .
\]
\item $\nu(M)\le kJ\le ct\cdot cJ$.
\end{itemize}

\emph{Conclusion.} This gives $(p,\sigma)$ with $p>ct\ge k$, $\sigma(M)$ a unit, and $\mathcal W_s(\sigma r,u,g,\tau/c,\gamma/c;ct)\mid_{\sigma(z)}=0$. Since
\[
 \mathcal V_{\tau/c}(\gamma_j/c)=\mathcal V_\tau(\gamma_j),\qquad \mathcal V(k)\subset\mathcal V(ct),\qquad \mathcal R^{\rm pol}_k\subset\mathcal R^{\rm pol}_{ct},
\]
induction on $j$ in \eqref{eq:Wrec} gives $\mathcal W_s(\sigma r,u,g,\tau,\gamma;k)\subset\mathcal W_s(\sigma r,u,g,\tau/c,\gamma/c;ct)$: writing $\mathcal W_j$, $\mathcal W'_j$ for the two spaces, $\mathcal W_0=\mathcal W'_0=0$, and $\mathcal W_j\subseteq\mathcal W'_j$ implies
\[
\begin{aligned}
 &\mathcal V(k)\cap\mathcal V_\tau(\gamma_j)\cap\bigl(K\operatorname{emb}(X_{u_j})^{g_j}+\mathcal R^{\rm pol}_k+\mathcal W_j\bigr)\mathcal V(k)\\
 &\subseteq\mathcal V(ct)\cap\mathcal V_{\tau/c}(\gamma_j/c)\cap\bigl(K\operatorname{emb}(X_{u_j})^{g_j}+\mathcal R^{\rm pol}_{ct}+\mathcal W'_j\bigr)\mathcal V(ct),
\end{aligned}
\]
hence $\mathcal W_{j+1}\subseteq\mathcal W'_{j+1}$.
\end{proof}

\begin{remark}\label{rem:discriminantterm}
The hypothesis $\delta_F(G'(y))\le\rho J$ is the only place where $F$ enters Proposition~\ref{prop:primes}, and it does so through $\delta_F=\log|D_F|/d$ and $\log d$. It becomes the summand $\delta_F(B)$ in \eqref{eq:Bhyp}. In the fixed-degree form the degree is absorbed by Minkowski's bound $|D_F|\ge\frac49(3\pi/4)^d$ $(d\ge2)$, which gives $d\le2(1+\log|D_F|)$. Together with
\[
 (1+\log d)^{j}\le j!\,d\qquad\Bigl(\max_{x\ge0}(1+x)^je^{-x}=j^je^{1-j}\le j!\ \text{for } j\ge1,\quad 1+\log d\le d\Bigr)
\]
and $\delta_F\le\log|D_F|$, this yields $C\,\delta_F(j)\le3\,C\,j!\,(1+\log|D_F|)$ $(j\ge1)$.
\end{remark}

\section{Proof of Proposition~\ref{inp:ratnf}}\label{ssec:engine}
We reduce Proposition~\ref{inp:ratnf} to an assertion about lengths of spaces of polynomials in Witt coordinates, and we reduce that assertion in turn to a construction in characteristic zero followed by the choice of a pair $(p,\tau)$ by the counting of \S\ref{ssec:pairs}. The chain of implications is
\[
 \text{Proposition~\ref{prop:engine}}\ \Longrightarrow\ \text{Proposition~\ref{prop:lengthnf}}\ \Longrightarrow\ \text{Proposition~\ref{inp:ratnf}} .
\]
The second implication (\S\ref{sssec:closing}) only uses statements in characteristic $p$; they are the same as in the rational case. The first implication (\S\ref{sssec:engtolength}) compares two lengths. The proof of Proposition~\ref{prop:engine} (\S\ref{sssec:engproof}) is where the number field enters: it uses Lemmas~\ref{lem:embeddings}--\ref{lem:paircount}. Some framework propositions are stated before their proofs; for each of them we say where it is proved.

Throughout, $K=\overline{\F}_p$, $\W=\W(K)$, $n$ is the Witt length, and $h_\infty,\nu$ are as in \eqref{eq:hnu}.

\subsection{Test systems and lengths in characteristic \texorpdfstring{$p$}{p}}\label{sssec:tests}
For the length assertion in \S\ref{sssec:lengthassertion}, we define test systems and the lengths of the associated spaces of polynomials in Witt coordinates.
\begin{definition}\label{def:testsystem}
A \emph{test system} $\mathcal T$ consists of the following data.
\begin{itemize}
\item A finite set $\iota$ of coordinates, with depths $1\le n_l\le n$ and weights $0\le\tau_l\le1$ $(l\in\iota)$, and an integer $k\ge1$.
\item A finite set $V$ of points, with an origin $o\in V$ and a subset $V_{\rm sm}\subset V$ of small points.
\item A finite list of stages $r$. A stage carries a point $z_r\in V$, a weight vector $\omega_r:\iota\to[0,1]$, reals $\gamma_r\ge0$ and $\theta_r>0$, two test expressions $S_r,K_r$, and at most one marked entry $f=(\varpi_f,g_f,P_f)$ with $\varpi_f\in\iota$, a real $g_f\ge0$ and a test expression $P_f$.
\end{itemize}
\emph{Test expressions} are built from the atoms
\[
 \mathrm T(v,S,x)\quad(v\in V,\ S\subset\iota,\ x\in\R),\qquad \mathrm C(\omega,x)\quad(\omega:\iota\to\R_{\ge0},\ x\in\R)
\]
by the two binary operations $\vee$ and $\wedge$. The number of atoms of an expression $\mathsf x$, counted with multiplicity, is denoted $|\mathsf x|$.
\end{definition}

Fix $N>0$. Let $\mathcal P_N$ be the $K$-space of polynomials in the variables $X_{l,h}$ $(l\in\iota,\ 0\le h<n_l)$ spanned by monomials of weight $<N$, where $\operatorname{wt}(X_{l,h})=p^{h+1-n_l}$. For $\omega:\iota\to\R_{\ge0}$ the $\omega$-weight of $X_{l,h}$ is $\omega_lp^{h+1-n_l}$. For $y\in\W^\iota$ and $P\in\mathcal P_N$ let $P(y+\mathbf X)$ be the Witt translate of $P$ by $y$. The \emph{order of $P$ on $S$ at $y$} is the least $1_S$-weight of a monomial of $P(y+\mathbf X)$.

\begin{definition}\label{def:lengthp}
Let $Y:V\to\W^\iota$ and $N>0$. For an atom $\mathsf a$ put
\begin{align*}
 \mathcal P(\mathrm T(v,S,x))&=\{P\in\mathcal P_N:\ \text{the order of $P$ on $S$ at $Y_v$ is $>xN$}\},\\
 \mathcal P(\mathrm C(\omega,x))&=\{P\in\mathcal P_N:\ \text{every monomial of $P$ has $\omega$-weight $<xN$}\},
\end{align*}
and let $\Lambda_N(\mathsf a)\subset\mathcal P_N^*$ be the annihilator of $\mathcal P(\mathsf a)$. Extend by
\[
 \Lambda_N(\mathsf x\vee\mathsf x')=\Lambda_N(\mathsf x)+\Lambda_N(\mathsf x'),\qquad \Lambda_N(\mathsf x\wedge\mathsf x')=\Lambda_N(\mathsf x)\cap\Lambda_N(\mathsf x').
\]
The \emph{length} at scale $N$ is
\begin{equation}\label{eq:lengthp}
 \ell_N(\mathsf x,\mathsf x')=\frac{\dim\bigl(\Lambda_N(\mathsf x)+\Lambda_N(\mathsf x')\bigr)-\dim\Lambda_N(\mathsf x')}{\dim\mathcal P_N}\in[0,1].
\end{equation}
We write $\ell_N^Y$ when the dependence on $Y$ matters.
\end{definition}

For atoms, $\Lambda_N(\mathsf a)+\Lambda_N(\mathsf a')$ is the annihilator of $\mathcal P(\mathsf a)\cap\mathcal P(\mathsf a')$, hence
\[
 \ell_N(\mathsf a,\mathsf a')=\frac{\dim\mathcal P(\mathsf a')-\dim\bigl(\mathcal P(\mathsf a)\cap\mathcal P(\mathsf a')\bigr)}{\dim\mathcal P_N}.
\]
By the dimension formula for subspaces, $\ell_N$ satisfies
\begin{equation}\label{eq:lengthrules}
 \ell_N(\mathsf x,\mathsf x'')\le\ell_N(\mathsf x,\mathsf x')+\ell_N(\mathsf x',\mathsf x''),\qquad \ell_N(\mathsf x\vee\mathsf x',\mathsf x'')\le\ell_N(\mathsf x,\mathsf x'')+\ell_N(\mathsf x',\mathsf x'').
\end{equation}
Indeed, with $A,B,C$ the three subspaces and $D=\dim\mathcal P_N$, $D\ell_N=\dim(A+C)-\dim C$, and $\dim(A+C)-\dim C\le\dim(A+B+C)-\dim C=[\dim(A+B+C)-\dim(B+C)]+[\dim(B+C)-\dim C]\le[\dim(A+B)-\dim B]+[\dim(B+C)-\dim C]$, the last step by $\dim(U+W)-\dim W\le\dim(U+W')-\dim W'$ for $W'\subset W$. For the second rule, with $A,A',C$ attached to $\mathsf x,\mathsf x',\mathsf x''$, $\Lambda_N(\mathsf x\vee\mathsf x')=A+A'$ and $D\ell_N(\mathsf x\vee\mathsf x',\mathsf x'')=[\dim(A+A'+C)-\dim(A'+C)]+[\dim(A'+C)-\dim C]\le[\dim(A+C)-\dim C]+[\dim(A'+C)-\dim C]$, by the same inequality.

For a test expression $\mathsf x$ put $\mathcal P(\mathsf x)=\{P\in\mathcal P_N:\ \phi(P)=0\ \text{for all}\ \phi\in\Lambda_N(\mathsf x)\}$. Since $\mathcal P_N$ is finite-dimensional, $\Lambda_N(\mathsf x)$ is the annihilator of $\mathcal P(\mathsf x)$, so $\mathcal P(\mathsf x\vee\mathsf x')=\mathcal P(\mathsf x)\cap\mathcal P(\mathsf x')$, $\mathcal P(\mathsf x\wedge\mathsf x')=\mathcal P(\mathsf x)+\mathcal P(\mathsf x')$, and
\begin{equation}\label{eq:lengthP}
 \ell_N(\mathsf x,\mathsf x')=\frac{\dim\mathcal P(\mathsf x')-\dim\bigl(\mathcal P(\mathsf x)\cap\mathcal P(\mathsf x')\bigr)}{\dim\mathcal P_N}.
\end{equation}
In particular $\ell_N(\mathsf x,\mathsf x')=0$ if $\mathcal P(\mathsf x')\subset\mathcal P(\mathsf x)$.

The lower bound in the closing argument rests on the following count. For $\theta>0$ let $\mathcal P_{<\theta N}\subset\mathcal P_N$ be the span of the monomials of weight $<\theta N$, and for $F\in K[X_{l,h}]$ and $y\in\W^\iota$ let $F(y)\in K$ be the value of $F$ at the Witt coordinates of $y$.

\begin{lemma}[Lower bound]\label{lem:lowerbound}
Let $Y:V\to\W^\iota$, $v\in V$, $\theta>0$, let $\mathsf x'$ be a test expression, and let $F$ be a polynomial with $F(Y_v)\ne0$ and $FG\in\mathcal P(\mathsf x')$ for all $G\in\mathcal P_{<\theta N}$. Then
\[
 \ell_N\bigl(\mathrm T(v,\iota,\theta),\mathsf x'\bigr)\ge\frac{\dim\mathcal P_{<\theta N}}{\dim\mathcal P_N}.
\]
\end{lemma}

\begin{proof}
Grade $K[X_{l,h}]$ by weight. The Witt addition polynomials are weighted homogeneous: the $h$-th component of $y+\mathbf X$ is $X_{l,h}+y_h+R_h$, where $R_h$ is a polynomial in $y$ and $X_{l,0},\dots,X_{l,h-1}$ whose monomials have $X$-weight smaller than $\operatorname{wt}X_{l,h}$. Hence, for every polynomial $H\ne0$, $H(y+\mathbf X)$ is $H(\mathbf X)$ plus terms of smaller weight, so $H(y+\mathbf X)\ne0$ and
\begin{equation}\label{eq:orderwt}
 \operatorname{ord}_y(H)\le\max\{\operatorname{wt}\mu:\ \mu\ \text{a monomial of}\ H\}.
\end{equation}
Moreover $F(y+\mathbf X)$ has constant term $F(y)$. Since $K[X_{l,h}]$ is a domain, the lowest weight part of a product is the product of the lowest weight parts, so for $y=Y_v$ and $G\ne0$,
\[
 \operatorname{ord}_{Y_v}(FG)=\operatorname{ord}_{Y_v}(G)<\theta N\qquad(G\in\mathcal P_{<\theta N}),
\]
by \eqref{eq:orderwt}. Therefore $U=F\cdot\mathcal P_{<\theta N}$ satisfies $U\subset\mathcal P(\mathsf x')$, $U\cap\mathcal P(\mathrm T(v,\iota,\theta))=0$, and $\dim U=\dim\mathcal P_{<\theta N}$, as multiplication by $F\ne0$ is injective. Both $U$ and $\mathcal P(\mathrm T(v,\iota,\theta))\cap\mathcal P(\mathsf x')$ lie in $\mathcal P(\mathsf x')$ and meet in $0$, so
\[
 \dim\mathcal P(\mathsf x')-\dim\bigl(\mathcal P(\mathrm T(v,\iota,\theta))\cap\mathcal P(\mathsf x')\bigr)\ge\dim U .
\]
Conclude by \eqref{eq:lengthP}.
\end{proof}

\subsection{The length assertion}\label{sssec:lengthassertion}
We state the assertion that Proposition~\ref{prop:engine} provides and from which Proposition~\ref{inp:ratnf} follows. The data $(y,e)$ attached to a test system and a prime $q$ are as follows.

\begin{definition}\label{def:admissibleye}
Let $\mathcal T$ be a test system, $Q\in\N$, $J>0$, $q$ a prime and $0\ne M\in\OO_F$. A pair $y:V\times\iota\to\OO_F$, $e:V\times\iota\to\N$ is \emph{$(Q,J,q,M)$-admissible} if
\begin{align*}
 &y_o=0,\qquad e_v=0\ \ (v\in V_{\rm sm}),\\
 &e_{v,l}\log q\le(\tau_l-\tfrac1k)J,\qquad Q\bigl(h_\infty(y_{v,l})-e_{v,l}\log q\bigr)\le J\qquad(v\in V,\ l\in\iota),\\
 &\omega_r(l)=\tau_l,\ \text{or}\ \omega_r(l)=0\ \text{and}\ y_{z_r,l}=0\qquad(\text{each stage }r,\ l\in\iota),\\
 &y_{z_r,\varpi_f}\mid M,\qquad 2\nu(y_{z_r,\varpi_f})\le(\tau_{\varpi_f}-\tfrac1k)J\qquad(\text{each marked entry }f\text{ of }r).
\end{align*}
Put $d_{v,l}=\nu(y_{v,l})/J$.
\end{definition}

\begin{proposition}[Length assertion]\label{prop:lengthnf}
Let $n\ge1$ and $a\ge n$. Put $E_n=12000\,n\,(530\,\lambda_n)^2$, where $\lambda_n=84n+94+\lambda'_n$ with $\lambda'_n=\max(n,2000)$, and for $k\ge1$ put
\[
 m_{a}(k)=2k\,A_a(k),\qquad B^{\rm len}_{n,a}(k)=(200\,m_a(k)^3)^{E_n},
\]
with the integer $A_a(k)$ of Lemma~\ref{inp:testscale}. Let $\mathcal T$ be a test system with Witt length $n$, $|\iota|\le a$, $\tau_l\le1$, at most one marked entry per stage, and satisfying the structural conditions of Lemma~\ref{inp:testscale}. Let $F$ be a number field and $J\ge B^{\rm len}_{n,a}(k)\,\delta_F(E_n)$, and $Q=B^{\rm len}_{n,a}(k)$.

Then for every $0\ne M\in\OO_F$ with $\nu(M)\le kJ$ there is a prime $q\le2J^{10}$ with the following property. For every $(Q,J,q,M)$-admissible pair $(y,e)$ there are a prime $p$, a ring homomorphism $\sigma:\OO_F\to\W(\overline{\F}_p)$ and a real $N$ with
\[
 p\ne q,\qquad\sigma(M)\in\W^\times,\qquad k<p,\qquad k\le N,\qquad N^3\le p,
\]
such that for every $y':V\times\iota\to\W$ with
\begin{equation}\label{eq:liftcongr}
 q^{e_{v,l}}\,y'_{v,l}=\operatorname{Fr}^{\,n-n_l}\bigl(\sigma(y_{v,l})\bigr)\qquad(v\in V,\ l\in\iota)
\end{equation}
and every stage $r$ of $\mathcal T$, with $\ell=\ell_N^{y'}$,
\begin{equation}\label{eq:arithineq}
 \Bigl(\sum_fd_{z_r,\varpi_f}g_f-\gamma_r\Bigr)\ell(S_r,K_r)\le\sum_fd_{z_r,\varpi_f}g_f\Bigl(\ell(S_r,P_f)+\ell\bigl(S_r,\mathrm T(z_r,\{\varpi_f\},\theta_r)\bigr)\Bigr)+\frac1k .
\end{equation}
Here $\operatorname{Fr}$ is the Witt vector Frobenius, and the sums run over the (at most one) marked entry of $r$.
\end{proposition}

The proof is given in \S\ref{sssec:engtolength}. Inequality~\eqref{eq:arithineq} is the arithmetic inequality of the rational case, with $\log|w|/J$ replaced by $\nu(w)/J$.

\subsection{From the length assertion to Proposition~\ref{inp:ratnf}}\label{sssec:closing}
We deduce Proposition~\ref{inp:ratnf} from Proposition~\ref{prop:lengthnf}. The deduction consists of a construction of a test system from the data of Proposition~\ref{inp:ratnf}, an arithmetic check of admissibility, and a closing statement in characteristic $p$.

\begin{lemma}[Closing statement in characteristic $p$]\label{inp:closing}
Let $0<n\le a\le k$, $|\iota|,|\kappa|\le a$, $0\le s\le a$, and let $g_j\in\N$, $g_j\le k$, $0\le\tau_l\le\frac14$, $0\le\gamma_j$ $(j<s,\ l\in\iota)$. Put
\[
 k^\sharp=k^\sharp_{a,n}(k)=(2k+2)^{P_{a,n}},\qquad P_{a,n}=(4a+14)(2a+3)an+10(a+2).
\]
There is a test system $\mathcal T^\sharp=\mathcal T^\sharp(\iota,\kappa,n,s,k;g,\tau,\gamma)$, depending on $(\iota,\kappa,n,s,k)$ and on $(g,\tau,\gamma)$ only through rounded values of $(g_j,\tau_l,\gamma_j)$ (but not on $\pi$, $\rho$, $z$ or $\chi$ below), with the following properties.
\begin{enumerate}
\item $\mathcal T^\sharp$ has parameter $k^\sharp$ (note $k^\sharp\ge2k$), at most $5a^2$ coordinates, at most one marked entry per stage, and satisfies the structural conditions of Lemma~\ref{inp:testscale}. Its coordinates are $X_l$ $(l\in\iota)$, relation coordinates $Y_c$ $(c\in\kappa)$, copies $C_{j,l}$ $(j<s,\ l\in\iota)$ and one further coordinate $Z_*$, all of depth $n$, and one marked coordinate $U_j$ of depth one for each $j<s$.

Its points are the origin $o$, graph points $v_i$ $(i<s)$ and grid points $(i,x)$ $(i<s,\ x\in\{0,\dots,B_0\}^{\iota})$, with $k\log\bigl((k+1)(B_0+1)\bigr)\le k^\sharp/2$. The origin and the grid points are small. The weights satisfy
\[
 \tau^\sharp\ge\tau_l+\tfrac1{k^\sharp}\ \text{on $X_l$ and on $C_{j,l}$},\qquad \tau^\sharp=1\ \text{on $Y_c$, $U_j$ and $Z_*$}.
\]
Every stage weight $\omega_i$ equals $\tau^\sharp$ or $0$ at each coordinate, and it is $0$ exactly on the inactive copies $C_{j,l}$, $j>i$. If $s=0$, then $\mathcal T^\sharp$ has no stages.
\item Let $p>k^\sharp$ be prime, $z\in\W^\iota$, $\rho_i\in\W[X_l:l\in\iota]$ $(i\in\kappa)$ with $\deg\rho_i\le k$ and $\rho_i(z)=0$, $\pi:\{0,\dots,s-1\}\to\iota$ (the map $u$ of \eqref{eq:Wrec}), and $\chi=(\chi_j)_{j<s}$ reals in $[0,\frac14]$ with
\[
 \gamma_j+\tfrac1k\le g_j\chi_j\qquad(j<s).
\]
Let $k^\sharp\le N$ with $N^3\le p$, and let $Y=Y(z,\rho,\pi)$ be the family of Witt points of $\mathcal T^\sharp$ attached to $z$ ($Y_o=0$, $Y_{v_i}=\Xi_i(z)$, $Y_{(i,x)}=\Xi_i(x)$, with $\Xi_i$ as in \S\ref{ec:sss:system}). Assume that \eqref{eq:arithineq} holds for $\ell=\ell_N^{Y}$, for every stage of $\mathcal T^\sharp$, with $d$ equal to $\chi_j$ at the marked entry of stage $j$, and with $1/k^\sharp$ in place of $1/k$.
\end{enumerate}
Then every element of $\mathcal W_s(\rho,\pi,g,\tau,\gamma;k)$ vanishes at the Witt coordinates of $z$. For $s=0$ this holds trivially, since $\mathcal W_0=0$.
\end{lemma}

Lemma~\ref{inp:closing} involves neither $F$ nor $q$. It is proved in \S\ref{ss:engcharp}; the system $\mathcal T^\sharp$ is constructed there explicitly (\S\ref{ec:sss:system}).

\begin{proposition}\label{prop:ratfromlength}
Proposition~\ref{prop:lengthnf} implies Proposition~\ref{inp:ratnf}, with
\[
 E_n\ \text{as in Proposition~\ref{prop:lengthnf}},\qquad B^{\rm rat}_{n,a}(k)=\bigl(B^{\rm len}_{n,5a^2}(k^\sharp)+1\bigr)k^\sharp .
\]
\end{proposition}

\begin{proof}
Let the data $(\pi,w,g,\tau,\gamma,M)$ of Proposition~\ref{inp:ratnf} be given, with $J\ge B^{\rm rat}_{n,a}(k)\delta_F(E_n)$ and $Q=B^{\rm rat}_{n,a}(k)$.

\emph{Step 1: the test system.} Put $\chi_j=\nu(w_j)/J$. Then $0\le\chi_j\le\frac14$ and $\gamma_j+\frac1k\le g_j\chi_j$ by hypothesis. Let $\mathcal T^\sharp$ be the test system of Lemma~\ref{inp:closing} for $(\iota,\kappa,n,s,k;g,\tau,\gamma)$; it depends only on data fixed in this step. It has at most $5a^2$ coordinates and parameter $k^\sharp$. Since
\[
 B^{\rm len}_{n,5a^2}(k^\sharp)\le B^{\rm rat}_{n,a}(k),
\]
and $C\,\delta_F(E)$ is increasing in $C$, the threshold of Proposition~\ref{prop:lengthnf} holds. Also $\nu(M)\le kJ\le k^\sharp J$.

\emph{Step 2: the prime $q$.} Proposition~\ref{prop:lengthnf} applied to $\mathcal T^\sharp$ and $M$ gives $q\le2J^{10}$. This $q$ depends only on $\mathcal T^\sharp$, $M$ and $J$, hence only on the data fixed before $(y,e,\rho)$.

\emph{Step 3: admissibility.} Let $(y,e,\rho)$ be as in Proposition~\ref{inp:ratnf}. Extend $(y,e)$ to all points of $\mathcal T^\sharp$:
\begin{itemize}
\item at the graph point $v_i$: $(y_l,e_l)$ on $X_l$ and on $C_{j,l}$ $(j\le i)$; $(0,0)$ on $C_{j,l}$ $(j>i)$, on $Y_c$ and on $Z_*$; $(w_j,e_{\pi(j)})$ on $U_j$;
\item at the origin: $(0,0)$;
\item at a grid point $(i,x)$: $(x_l,0)$ on $X_l$ and on $C_{j,l}$ $(j\le i)$; $(0,0)$ on $C_{j,l}$ $(j>i)$ and on $Z_*$; $(\rho_c(x),0)$ on $Y_c$; $(x_{\pi(j)},0)$ on $U_j$.
\end{itemize}
Put $Q'=B^{\rm len}_{n,5a^2}(k^\sharp)$, so that $Q=(Q'+1)k^\sharp\le J$. The conditions of Definition~\ref{def:admissibleye} hold:
\begin{itemize}
\item $y_o=0$, and $e=0$ at the small points by construction. The condition on $\omega_r$ holds since $\omega_r$ vanishes exactly on inactive copies, where $y=0$.
\item Copies of $l\in\iota$: $e_l\log q\le\tau_lJ\le(\tau^\sharp-\frac1{k^\sharp})J$, and
\[
 Q'(h_\infty(y_l)-e_l\log q)\le\max\bigl(0,Q(h_\infty(y_l)-e_l\log q)\bigr)\le J.
\]
\item Marked coordinates: $e_{\pi(j)}\log q\le\frac J4\le(1-\frac1{k^\sharp})J$; $Q'(h_\infty(w_j)-e_{\pi(j)}\log q)\le J$ since $w_j=y_{\pi(j)}$; $w_j\mid M$; and $2\nu(w_j)\le\frac J2\le(1-\frac1{k^\sharp})J$.
\item Grid points: $e=0$, and
\[
 Q'h_\infty(x_l)\le Q'\log B_0\le Q'k^\sharp/2\le J/2,
\]
since $k\log((k+1)(B_0+1))\le k^\sharp/2$ and $J\ge Q\ge Q'k^\sharp$. For the relation coordinates, $\rho_c$ has at most $(k+1)^k$ monomials of degree at most $k$, each coefficient $c'$ has $\overline{|c'|}\le e^{J/Q}$, and $\overline{|\cdot|}$ is subadditive and submultiplicative. Hence
\[
 h_\infty(\rho_c(x))\le\frac JQ+k\log\bigl((k+1)(B_0+1)\bigr)\le\frac JQ+\frac{k^\sharp}2\le\frac J{Q'} .
\]
For the last step: $Q\ge Q'k^\sharp$ and $J\ge Q$ give $\frac J{Q'}-\frac JQ\ge\frac J{Q'}\bigl(1-\frac1{k^\sharp}\bigr)\ge\frac J{2Q'}\ge\frac{k^\sharp}2$.
\end{itemize}

\emph{Step 4: the prime $p$.} Proposition~\ref{prop:lengthnf} gives $(p,\sigma,N)$ with $p\ne q$, $\sigma(M)\in\W^\times$, $k^\sharp<p$, $k^\sharp\le N$ and $N^3\le p$. Let $z\in\W^\iota$ satisfy $q^{e_l}z_l=\sigma(y_l)$. Since $p\ne q$, $\sigma(q)=q\in\W^\times$. Put
\[
 y'_{v,l}=q^{-e_{v,l}}\operatorname{Fr}^{\,n-n_l}\bigl(\sigma(y_{v,l})\bigr).
\]
Then \eqref{eq:liftcongr} holds. At the graph point $v_i$, $y'=z$ on $X$ and on the active copies, $y'=0$ on the inactive copies and on $Z_*$, $y'=0=\sigma\rho_c(z)$ on $Y_c$, because $q^{e}z=\sigma(y)$ and $\rho_c(y/q^e)=0$ in $F$ give $\sigma\rho_c(z)=0$ after applying $\sigma$ and dividing by the unit $q$; and on $U_j$ (depth one) $y'=q^{-e_{\pi(j)}}\operatorname{Fr}^{n-1}\sigma(w_j)=\operatorname{Fr}^{n-1}(z_{\pi(j)})$.

At the grid points, $y'$ is $\operatorname{Fr}^{n-n_l}$ of the integer coordinates. So $Y=y'$ is the family of points of Lemma~\ref{inp:closing} attached to $z$, with the convention that a coordinate of depth $n_l$ enters through $\operatorname{Fr}^{n-n_l}$.

\emph{Step 5: closing.} By Proposition~\ref{prop:lengthnf}, inequality \eqref{eq:arithineq} holds for $\ell_N^{y'}$ at every stage, with $d=\nu(y)/J$. At the marked entry of stage $j$, $d=\nu(w_j)/J=\chi_j$. Lemma~\ref{inp:closing} gives the vanishing of $\mathcal W_s(\sigma\rho,\pi,g,\tau,\gamma;k)$ at $z$. Finally $p>k^\sharp\ge k$.
\end{proof}

\subsection{The comparison of lengths}\label{sssec:engine}
We state Proposition~\ref{prop:engine}. It produces, for the data of Proposition~\ref{prop:lengthnf}, an abstract length function in characteristic zero and a realization of it in characteristic $p$ that agrees with it on a finite list of test expressions. We first describe the two objects.

\emph{Scaling data.} A scaling datum $\mathfrak s=(A_{\mathfrak s},N_{\mathfrak s},\epsilon_{\mathfrak s})$ consists of positive reals. It lifts a test expression $\mathsf x$ of $\mathcal T$ to an expression $\mathsf x^{\mathfrak s}$ in the atoms of the realization: an order atom $\mathrm T(v,S,\theta)$ becomes the step at the threshold $|S|_{\mathcal T}A_{\mathfrak s}-\theta N_{\mathfrak s}$, where $|S|_{\mathcal T}$ is the number of individual Witt coordinates of $S$, and a degree atom $\mathrm C(\omega,\gamma)$ becomes the step at $\gamma N_{\mathfrak s}$ for the weights $\omega$. Write $(\mathcal T,\mathfrak s)\models m$ if
\begin{equation}\label{eq:Tsm}
 \tau_l\le1,\qquad k\le m,\qquad A_{\mathfrak s}\le m,\qquad \epsilon_{\mathfrak s}\le1,\qquad N_{\mathfrak s}\le1\le mN_{\mathfrak s},
\end{equation}
and $\mathcal T$ satisfies the structural conditions of Lemma~\ref{inp:testscale}.

\emph{The test list.} Let $\mathcal X(\mathcal T,\mathfrak s)$ be the list consisting, for every stage $r$ and every marked entry $f$ of $r$, of
\begin{equation}\label{eq:testlist}
 S_r,\qquad S_r\wedge K_r,\qquad S_r\wedge P_f,\qquad S_r\wedge\mathrm T(z_r,\{\varpi_f\},\theta_r),
\end{equation}
lifted by $\mathfrak s$, with $S_r$ and $\mathrm T(z_r,\{\varpi_f\},\theta_r)$ lifted at the stage point, and $K_r$, $P_f$ at the origin (\S\ref{ec:sss:lift}). Its total number of atoms satisfies $\sum_{\mathsf x\in\mathcal X}|\mathsf x|\le49m^3\le100m^3$ when $(\mathcal T,\mathfrak s)\models m$. Indeed, each stage contributes $|S_r|+|S_r\wedge K_r|+|S_r\wedge P_f|+|S_r\wedge\mathrm T(z_r,\{\varpi_f\},\theta_r)|\le5+|K_r|+|P_f|\le5+2|K_r|$ unlifted atoms.

There are at most $k$ stages, since $|K_r|\ge1$ and $\sum_r|K_r|\le k$ by (W2) of \S\ref{ec:sss:lift}. By Lemma~\ref{ec:lem:liftcount}, $\sum_{\mathsf x}|\mathsf x|\le7m^2\cdot7k\le49m^3$.

The single step $\langle\mathsf a\rangle$ of an atom, lifted atoms, atoms based at a point $z_r$ or at the origin, atoms of bounded type, and the coordinate steps of weight one, used in (L4), (L7) and (L8) below, are defined in \S\ref{ec:sss:lift}.

\begin{definition}\label{def:lengthdatum}
Let $\mathcal T$, $\mathfrak s$, $m$ be as above, let $d:V\times\iota\to\R$, $w\in\N$ and $\varepsilon>0$. A \emph{length datum} $\mathcal L$ of type $(\mathcal T,\mathfrak s,m,d,w,\varepsilon)$ consists of a complete lattice $\mathfrak L$ with a monotone function $\lambda:\mathfrak L\to\R$, $\lambda(\bot)=0$, and of
\[
 \operatorname{rel}(A,B)=\lambda(A)-\lambda(A\wedge B),
\]
a map $\mathsf x\mapsto[\mathsf x]$ from lifted test expressions to $\mathfrak L$ compatible with $\vee,\wedge$, functions $\Psi_v:\mathfrak L\to\R$ $(v\in V\cup\{\ast\})$, $\iota_0:\mathfrak L\times\mathfrak L\to[0,\infty]$, and for every stage $r$ and marked entry $f$ a function $\Delta_{r,f}:\mathfrak L\times\mathfrak L\to\R$, such that for all expressions $\mathsf x,\mathsf x'$ in lifted atoms (not only lifts of test expressions) and all $A,A',A''\in\mathfrak L$ the axioms below hold.

Here an atom is \emph{based at $\ast$} if it is based at the origin (\S\ref{ec:sss:lift}), and $\langle\mathsf a\rangle$ denotes the single step attached to a test atom $\mathsf a$ by the lift, as opposed to its lift $[\mathsf a]=[\mathsf a^{\mathfrak s}]$.
\begin{enumerate}
\item[(L1)] $\iota_0([\mathsf x],[\mathsf x'])\ge0$;
\item[(L2)] $\Delta_{r,f}(A,A')\le d_{z_r,\varpi_f}\,g_f\,N_{\mathfrak s}\operatorname{rel}(A,A')$ and $\Delta_{r,f}(A,A'')\le\Delta_{r,f}(A,A')+\Delta_{r,f}(A',A'')$;
\item[(L3)] $\Delta_{r,f}([\mathsf x]\vee[\mathsf x'],A)\le\Delta_{r,f}([\mathsf x],A)+\Delta_{r,f}([\mathsf x'],A)+\iota_0([\mathsf x],[\mathsf x'])$, and the same with $\wedge$ in the second argument;
\item[(L4)] $\Psi_v([\mathsf x])\le\varepsilon$ if all atoms of $\mathsf x$ are of bounded type in the sense of \S\ref{ec:sss:lift} (an atom $\langle(v,\epsilon_0),s,t,b\rangle$ with $s,t\le1$, some value of $s$ or $t$ at least $\frac12$, $|b|\le2m^3$, and $v\in V_{\rm sm}$ if $\epsilon_0=0$) and $|\mathsf x|\le w$;
\item[(L5)] $\Psi_v([\mathsf x])+\Psi_v([\mathsf x'])+\iota_0([\mathsf x],[\mathsf x'])\le\Psi_v([\mathsf x]\vee[\mathsf x'])+\Psi_v([\mathsf x]\wedge[\mathsf x'])+\varepsilon$;
\item[(L6)] $\Psi_v([\mathsf a])\ge-\varepsilon$ for every atom $\mathsf a$ of bounded type based at $v$;
\item[(L7)] $\Delta_{r,f}\bigl(\langle\mathrm T(z_r,\{\varpi_f\},\theta_r)\rangle,\langle\mathrm T(o,\{\varpi_f\},g_f+\theta_r)\rangle\bigr)\le\varepsilon$;
\item[(L8)] (\emph{arithmetic inequality}) for $\mathsf x$ with atoms of bounded type based at $z_r$, $\mathsf x'$ with atoms of bounded type based at the origin, $|\mathsf x|+|\mathsf x'|\le w$, $[\mathsf x]$ below every coordinate step of weight one, and
\[
 \bigl([\mathsf x]\vee[\mathsf x']\bigr)\wedge\langle\mathrm C(\omega_r,\gamma_r)\rangle\le[\mathsf x'],
\]
one has
\[
 \Bigl(\sum_fd_{z_r,\varpi_f}g_fN_{\mathfrak s}-\gamma_rN_{\mathfrak s}\Bigr)\operatorname{rel}([\mathsf x],[\mathsf x'])\le\sum_f\Delta_{r,f}([\mathsf x],[\mathsf x'])-\Psi_{z_r}([\mathsf x])-\Psi_\ast([\mathsf x'])+\varepsilon .
\]
\end{enumerate}
\end{definition}

The functions $\Psi_v$, $\iota_0$, $\Delta_{r,f}$ are auxiliary. Only $\lambda$ on the test list enters the conclusion of Proposition~\ref{prop:engine}. Axiom (L8) is where the arithmetic of $F$ is encoded: the factor $d_{z_r,\varpi_f}=\nu(y_{z_r,\varpi_f})/J$ comes from the norm of the marked value.

\emph{Realizations.} A realization in characteristic $p$ at scale $\sigma>0$ consists of
\begin{itemize}
\item random coordinates $Z:A\times\Omega\to\Z/p^n\Z$, indexed by a finite set $A$, on the product probability space $\Omega$ defined before Lemma~\ref{inp:coordsizes}, jointly uniform: $(Z_a)_{a\in A}$ depends on a finite set of factors of $\Omega$ and is uniformly distributed on $(\Z/p^n\Z)^A$;
\item a nondegenerate matrix $w=(w_{\alpha,a})$ of Witt vectors, with first index ranging over the pairs $\alpha=(\beta,\varepsilon)$, $\beta=(l,h)$ a basic Witt coordinate of $\mathcal T$ and $\varepsilon\in\{0,1\}$, and columns indexed by $A$;
\item a filtration functor $\xi$ (with auxiliary data $\zeta$ at scale $\sigma^2$): to jointly uniform $Z$, a nondegenerate matrix $M$ of Witt vectors and a weight vector $\varpi\ge0$ on (covectors of $M$)$\times\{0,\dots,n-1\}$ it attaches a point $\xi(Z,M,\varpi)$ of the space of points of a filtered space over $K$ (Definition~\ref{c0:def:filtered}; the metric is that of Lemma~\ref{rp:lem:metric}), hence a decreasing filtration $\bigl(\xi(Z,M,\varpi)_x\bigr)_{x\in\R}$ by subspaces.
\end{itemize}
Here a matrix $M=(M_{\alpha,a})$ over $\W$ is \emph{nondegenerate} if its covectors of zeroth Witt components $\bigl((M_{\alpha,a})_0\bigr)_{a}$ are linearly independent over $K$. For $Y:\iota\to\W$ put
\begin{equation}\label{eq:realmatrix}
 M(Y,w)_{(\beta,0)}=w_{(\beta,0)}+Y_l\,w_{(\beta,1)},\qquad M(Y,w)_{(\beta,1)}=w_{(\beta,1)}\qquad(\beta=(l,h)),
\end{equation}
where $w_\alpha$ denotes the covector $\alpha$ of $w$. A lifted atom with point $Y_v$, component weights $(s,t)$ and threshold $b$ is realized as the step
\[
 \xi\bigl(Z,M(Y_v,w),\varpi(s,t)\bigr)_{b\sigma},
\]
where $\varpi(s,t)_{(\beta,0),j}=s_\beta[j=h]$ and $\varpi(s,t)_{(\beta,1),j}=t_\beta[j=h]$ for $\beta=(l,h)$ and $0\le j<n$. In the rational case \eqref{eq:realmatrix} is described as a translation of the two random coordinates attached to each basic index $\beta=(l,h)$, $(X_{\beta,0},X_{\beta,1})\mapsto(X_{\beta,0}+(Y_v)_lX_{\beta,1},X_{\beta,1})$.

Expressions are realized by sums and intersections, and $\lambda_{\mathcal R}(\mathsf x;Y)$ is the normalized dimension of the realized subspace. We put $\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y)=\lambda_{\mathcal R}(\mathsf x;Y)-\lambda_{\mathcal R}(\mathsf x\wedge\mathsf x';Y)$.

The functor $\xi$ is not given by a formula: it is any functor subject to the seven conditions (R1)--(R7) below at the parameter $\kappa=\sigma^2$, and every statement about realizations is derived from these conditions. The existence of such $\xi$ at the primes used in Proposition~\ref{prop:engine} is Proposition~\ref{rp:prop:realization} of \S\ref{ss:redp}, proved there from the propositions listed in Definition~\ref{rp:def:inputs}: (R2), (R3), (R5) and (R6) are derived from the other conditions, and the convexity (R4) from transvection jets (Proposition~\ref{rp:inp:realization}, Proposition~\ref{cv:prop:R4}). We state the conditions.

\emph{Notation for (R1)--(R7).} Let $\mathcal F$ be the metric space of the realization, with origin $0$, sum $\boxplus$, scalar multiplication $t\cdot y$ $(t\ge0)$, steps $y\mapsto y_x$, and
\[
 \|y\|=\operatorname{dist}(y,0),\qquad \langle y,y'\rangle=\tfrac12\bigl(\|y\|^2+\|y'\|^2-\operatorname{dist}(y,y')^2\bigr).
\]
A point $y$ is \emph{normal} if its law is the centred Gaussian of variance $\|y\|^2$. Two points are \emph{$c$-close} if $y_x\subseteq y'_{x-c}$ and $y'_x\subseteq y_{x-c}$ for all $x$. For a weight vector $a=(a_j)_{j<n}\ge0$ and $l\ge0$ put
\[
 a^{\ge l}=\sum_{l\le j<n}a_j,\qquad c_\kappa(a)=\kappa\sum_{j<n}(j+1)a_j,\qquad G_\kappa\bigl((\alpha,j),(\alpha',j')\bigr)=[\alpha=\alpha']\,(\min(j,j')+1)\,\kappa ,
\]
and write $a\bowtie a'$ if $a'^{\ge l}\le a^{\ge l}\le a'^{\ge l}+1$ and $a^{\ge l+1}\le a'^{\ge l}$ for all $l$. For maps $\operatorname{top},\operatorname{bot}:B\to\{\text{covectors of }M\}$ with $\operatorname{top}\sqcup\operatorname{bot}$ injective and $s\in\W$, $T_s M$ is the matrix with covectors
\[
 (T_sM)_\alpha=M_\alpha+s\sum_{\beta:\operatorname{top}\beta=\alpha}M_{\operatorname{bot}\beta}.
\]
For distinct $\bar N_1,\dots,\bar N_k\in\F_p\subset\mathbb P^1(K)$, points $u_1,\dots,u_k\in\mathcal F$ and $\bar s\in\mathbb P^1(K)$ distinct from the $\bar N_v$, $\mathcal I(\bar N,u;\bar s)\in\mathcal F$ is the projective interpolation of the values $u_v$ at the points $\bar N_v$, evaluated at $\bar s$ (a limit of rescaled interpolations, Definition~\ref{rp:def:interp}; it enters only through (R4), (R5)); $\bar s=s_0$ for $s\in\W$. $H(Z)=-\sum_c\Pr(Z=c)\log\Pr(Z=c)$ is the entropy, and $\mathcal G$ is the group of measure preserving bijections of $\Omega$ acting through finitely many factors.

The space $\mathcal F$ carries \emph{partition points}: a map $F$ from the families $\mathcal P$ of \S\ref{md:sss:fdata} to $\mathcal F$ (for the functors of Proposition~\ref{rp:prop:realization}, $F=F_P$ of Definition~\ref{pp:def:FP}). For a finite set $\Delta$ and a map $Z_1:\Omega\to\Delta$ depending on a finite set of factors, $\eta(Z_1)=F([\pi_{Z_1}])$ is the partition point of $Z_1$ (Definition~\ref{mp:def:pspace}), and $\eta_l(Z_1)=l\cdot\eta(Z_1)$ $(l\ge0)$.

A subspace is \emph{standard} if it lies in the closure, for $\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$, of the family generated under $\cap$, $+$, and images and preimages by matrices over $K$, by the steps $F(x)_{\ge a}$ $(x\in\mathcal P,\ a\in\R)$ (Definition~\ref{rp:def:core}). All identities and inequalities below are asserted for jointly uniform $Z$, $Z'$, $E$ and nondegenerate matrices.

\begin{enumerate}
\item[(R1)] (\emph{Exactness of $\zeta$.}) $\kappa>0$; $\zeta(E,a)$ is normal; and there are $\kappa_1\in\R$, $l_1\ge0$ such that $\zeta$ is additive and homogeneous in $a$, satisfies $\langle\zeta(E,a),\zeta(E,a')\rangle=\sum_{x,y}a_xG_\kappa(x,y)a'_y$, the restriction and equivariance identities of (R2) with $M=1$, the invariance $\zeta(E',a)=\zeta(E,a)$ for $E'_\alpha=uE_\alpha+\chi E_\gamma$ ($\alpha\ne\gamma$, $u$ a unit, $a_\alpha^{\ge l}\le a_\gamma^{\ge l}$ for all $l$), and, for one coordinate $E$ (and $E'$) and every $Z_1:\Omega\to\Delta$ as above, independent of $E$,
\[
 \operatorname{dist}\bigl(\zeta(E,a),\zeta(E',a)\bigr)\le4l_1a^{\ge0}\sqrt{H(E-E')},\qquad \bigl\langle\zeta(E,a),\eta_1(E,Z_1)\bigr\rangle=c_{\kappa_1}(a),
\]
where $\eta_1(E,Z_1)$ is $\eta_1$ of the pair $(E,Z_1)$; $\zeta(E+f(Z_1),a)\boxplus\eta_{l_1}(Z_1)=\zeta(E,a)\boxplus\eta_{l_1}(Z_1)$ if $a^{\ge0}\le1$ and $f:\Delta\to\Z/p^n\Z$; $\zeta(E,a)$ has mean zero and its steps are standard; $\zeta$ satisfies the Pythagoras identity $\operatorname{dist}(\zeta(E,a)\boxplus y,\zeta(E,a')\boxplus y')^2=\operatorname{dist}(\zeta(E,a),\zeta(E,a'))^2+\operatorname{dist}(y,y')^2$ for $y,y'$ measurable with respect to a $Z_1$ depending on a finite set of factors and independent of $E$ (a point $y$ is \emph{measurable with respect to $Z_1$} if all its steps are standard subspaces and $g\cdot y=y$ for every $g\in\mathcal G$ with $Z_1\circ g^{-1}=Z_1$), and the tail bound $(t\operatorname{dist}(\zeta(E,a),\zeta(E,a)^{(t)}))^2\le3\|\zeta(E,a)\|^4$ for the truncation $\zeta(E,a)^{(t)}$ at level $t\ge0$ (steps the whole space at levels $\le-t$, unchanged on $(-t,t]$, $0$ above $t$; \S\ref{gm:sss:functor}).

Finally, for every finite set $\mathcal B_0$ of basic indices, every $j:\mathcal B_0\to\N$ with $j<n$ and every jointly uniform $E$ on $\mathcal B_0\times\{0,1\}$ there is a \emph{Frobenius block datum}: for each $\beta\in\mathcal B_0$ a filtered space $\Omega_\beta$ with a base point $o_\beta$, a morphism $\phi_\beta$ from $\Omega_\beta$ to the filtered space underlying $\mathcal F$ preserving normalized length (acting on points as in \S\ref{rp:sss:axioms}), and a family $N\mapsto\zeta_\beta(N)$ of points of $\Omega_\beta$ indexed by the submodules $N$ of $V_{j_\beta}$ (\S\ref{gm:sss:modules}), equivariant for an action of the group $\Gamma_{j_\beta}$ of \S\ref{gm:sss:modules} on $\Omega_\beta$ by automorphisms preserving normalized length ($g\cdot\zeta_\beta(N)=\zeta_\beta(gN)$ for $g\in\Gamma_{j_\beta}$ and admissible $N$, as in (G4) of Definition~\ref{gm:def:model}), with $\langle\phi_\beta\zeta_\beta(N),\phi_{\beta'}\zeta_{\beta'}(N')\rangle=0$ for $\beta\ne\beta'$ and all admissible $N,N'$ and, for $i\le j_\beta$ and $y\in\Z/p^n\Z$ with image $\bar y$ in the Witt vectors of length $j_\beta+1$,
\[
 \phi_\beta\zeta_\beta\bigl(L_{i+1}(e_0+\bar y\,e_1)\bigr)=\zeta\bigl(E_{\beta,0}+yE_{\beta,1},e_i\bigr),\qquad \phi_\beta\zeta_\beta\bigl(L_{i+1}(e_1)\bigr)=\zeta\bigl(E_{\beta,1},e_i\bigr).
\]
\item[(R2)] (\emph{Identities.}) $\xi(E,1,a)=\zeta(E,a)$; $\xi(LZ,M,a)=\xi(Z,ML,a)$ for integer matrices $L$ with $LZ$ jointly uniform; $\xi(Z,M,a+a')=\xi(Z,M,a)\boxplus\xi(Z,M,a')$ and $\xi(Z,M,ta)=t\cdot\xi(Z,M,a)$; $\langle\xi(Z,M,a),\xi(Z,M,a')\rangle=\sum_{x,y}a_xG_\kappa(x,y)a'_y$; $\xi(Z,M,a)=\xi(Z,M\circ\jmath,a\circ\jmath)$ for an injective map $\jmath$ from a finite set $\mathcal B'$ to the covectors if $a$ vanishes outside the covectors $\jmath(\mathcal B')$ (for an inclusion, $M\circ\jmath=M|_{\mathcal B'}$); $g\cdot\xi(Z,M,a)=\xi(Z\circ g^{-1},M,a)$ for $g\in\mathcal G$; $\xi(Z,M,a)$ is normal;
\[
 \xi\bigl(Z,M+p^i\chi\,e_\alpha M_\gamma,a\bigr)=\xi(Z,M,a)\qquad(\alpha\ne\gamma,\ \chi\in\W,\ a_\alpha^{\ge l+i}\le a_\gamma^{\ge l}\ \text{for all }l),
\]
where $e_\alpha M_\gamma$ is the matrix whose covector $\alpha$ is $M_\gamma$ and whose other covectors vanish; and the invariance under scaling of covectors by units:
\begin{equation}\label{eq:Runit}
 \xi\bigl(Z,\operatorname{diag}(u)M,a\bigr)=\xi(Z,M,a)\qquad(u_\alpha\in\W^\times\ \text{for every covector }\alpha).
\end{equation}
\item[(R3)] (\emph{Lipschitz bound.}) $\operatorname{dist}\bigl(\xi(Z,M,a),\xi(Z',M,a)\bigr)\le4\,l\,n\Bigl(\sum_xa_x\Bigr)\sum_\alpha\sqrt{H(Z_\alpha-Z'_\alpha)}$, with the constant $l\ge0$ of the realization.
\item[(R4)] (\emph{Convexity.}) Let $\operatorname{top},\operatorname{bot}:B\to$ covectors, $\operatorname{top}\sqcup\operatorname{bot}$ injective, $a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta}$ for all $\beta$, let $N_1,\dots,N_k\in\Z$ be distinct modulo $p$, $s\in\W$ with $s-N_v\in\W^\times$, and $u_1,\dots,u_k\in\mathcal F$. Then, with $y=\xi(Z,M,a)$,
\[
 \sum_{v=1}^k\|y\|\bigl(\|y\|-\operatorname{dist}(u_v,\xi(Z,T_{N_v}M,a))\bigr)-\sum_{\beta\in B}\bigl(c_\kappa(a_{\operatorname{top}\beta})-c_\kappa(a_{\operatorname{bot}\beta})\bigr)\le\bigl\langle\mathcal I(\bar N,u;\bar s),\xi(Z,T_sM,a)\bigr\rangle .
\]
\item[(R5)] (\emph{Barycentres.}) Let $M$ have two covectors $0,1$, $\operatorname{top}=0$, $\operatorname{bot}=1$, $j<n$, $\varpi^{(j)}_{0,i}=[i=j]$, $\varpi^{(j)}_{1,i}=[i+1=j]$. Let $N_0,\dots,N_{k+1}\in\Z$ be distinct modulo $p$, $s\in\W$ with $s-N_v\in\W^\times$, and $c_v\in[0,1]$ with $c_0=c_1=1$. Then
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(\bar N,(c_v\cdot\xi(Z,T_{N_v}M,\varpi^{(j)}))_v;\bar s\bigr),\Bigl(\sum_vc_v\Bigr)\cdot\xi(Z,T_sM,\varpi^{(j)})\Bigr)\le\sqrt{2\kappa}.
\]
\item[(R6)] (\emph{Transport.}) For $Z$ indexed by $A$, $w$ nondegenerate with covectors $\mathcal B$, and finitely many nondegenerate $L_i$ with columns $\mathcal B$ and weights $a_i$, there is a jointly uniform $E$ indexed by $\mathcal B$ such that for every $\varepsilon>0$ there are maps $\Phi,\Psi:\mathcal F\to\mathcal F$, induced by morphisms of the underlying filtered space that preserve normalized dimensions, with $\Phi(\Psi(y))=y$ for all $y\in\mathcal F$ and $\Phi\,\xi(E,L_i,a_i)$ and $\xi(Z,L_iw,a_i)$ $\varepsilon$-close for all $i$.
\item[(R7)] (\emph{Frobenius.}) For $j$, $E$ as in (R1) there is a Frobenius block datum $(\Omega_\beta,\phi_\beta,\zeta_\beta)_{\beta\in\mathcal B_0}$ whose blocks satisfy
\begin{enumerate}
\item[(B)] $\zeta_\beta$ is the Gaussian datum of a Gaussian model $X_\beta$ of level $j_\beta$ and variance $\kappa$ on $\Omega_\beta$ (Definition~\ref{gm:def:model}) with complete coordinate torus data (automatic by Lemma~\ref{gm:lem:fcalc}(3); its coordinate cell system $C^\beta$ on the Borel sets of $\R^{\N}$ is part of the datum), whose group action is that of (R1), and $o_\beta=\zeta_\beta\langle e_0\rangle$,
\end{enumerate}
such that for all $\beta$ and $z\in\W$ there is $c\in\R$ with: for all large $D$ and all $x\in\W$ with $\operatorname{Fr}^{D+j_\beta}(x)=z$, the point $\phi_\beta\bigl(U_D(x)\cdot o_\beta\bigr)$ and $\xi\bigl(E,e_{\beta,0}+z\,e_{\beta,1},\delta_{j_\beta}\bigr)$ are $c/p^D$-close.
Here $e_{\beta,0}+ze_{\beta,1}$ is the matrix with first index set a singleton and entries $1$, $z$ at $(\beta,0)$, $(\beta,1)$, $\delta_{j}$ is the unit weight at the index $j$, and $U_D(x)$ are the following \emph{elementary unipotent operators} of $\Omega_\beta$. Let $m=j_\beta$, $\mathsf N_0$ the coordinate torus datum of $X_\beta$ at the coordinate $0$ (\S\ref{gm:sss:model}), with cell map $C_0$, and for $w\in\Z$ let $\gamma_w=\gamma_{0,we_1}\in\Gamma_m$ (\S\ref{gm:sss:modules}), $\mathsf N_{\beta,w}=(\gamma_w)_*\mathsf N_0$ the transport by the automorphism $y\mapsto\gamma_w\cdot y$ (a complete torus datum, Lemma~\ref{rp:lem:torus}(2)) and $\tau^w_{D,t}=\tau^{\mathsf N_{\beta,w}}_{D,t}$ (Definition~\ref{rp:def:torus}). For $w\in\Z$ fix $w'\in\Z$ with $2w'\equiv w\pmod{p^{m+1}}$ $(p\ne2)$, and let
\begin{equation}\label{cm:eq:UD}
 U_D(x)=\prod_{r=0}^{m}u_D\bigl(p^r,x_r^{p^{m-r}}\bigr),\qquad u_D(w,0)=1,\quad u_D(w,t)=(\tau^0_{D,t})^{-1}\tau^{w'}_{D,-1}\tau^0_{D,-1}\tau^0_{D,t}\ \ (t\in K^\times),
\end{equation}
the product taken with $r$ increasing from left to right, $x_r$ the Witt components of $x$.
\end{enumerate}
Lemma~\ref{inp:rescale} uses only \eqref{eq:Runit}; Lemma~\ref{inp:testscale} uses (R1)--(R7) through Lemma~\ref{ec:inp:compare}.

\begin{proposition}[Comparison of lengths]\label{prop:engine}
Let $n,m\ge1$ with $n\le m$, let $E_n=12000\,n\,(530\lambda_n)^2$ and $Q_m=(200m^3)^{E_n}$. Let $\mathcal T$ be a test system of Witt length $n$ with at most one marked entry per stage, and $\mathfrak s$ a scaling datum with $(\mathcal T,\mathfrak s)\models m$. Let $F$ be a number field and
\[
 J\ge Q_m\,\delta_F(E_n).
\]
Let $0\ne M\in\OO_F$ with $\nu(M)\le mJ$. Then there is a prime $q\le2J^{10}$ with the following property. For every $(Q_m,J,q,M)$-admissible $(y,e)$ there are
\begin{itemize}
\item a length datum $\mathcal L$ of type $(\mathcal T,\mathfrak s,m,\nu(y)/J,35m^3,1/(1200m^6))$,
\item a prime $p\ne q$ and a ring homomorphism $\tau:\OO_F\to\W(\overline{\F}_p)$ with $\tau(M)\in\W^\times$ (the homomorphism $\tau$ carries no index; the weights of $\mathcal T$ are $\tau_l$, $l\in\iota$),
\item a realization $\mathcal R$ in characteristic $p$ at a scale $\sigma$ with $m\le\sigma$ and $\sigma^3\le p$,
\end{itemize}
such that for every $y':V\times\iota\to\W$ with $q^{e_{v,l}}y'_{v,l}=\tau(y_{v,l})$ and every $\mathsf x\in\mathcal X(\mathcal T,\mathfrak s)$,
\begin{equation}\label{eq:engineapprox}
 \bigl|\lambda([\mathsf x])-\lambda_{\mathcal R}(\mathsf x;y')\bigr|\le\frac{|\mathsf x|}{1200\,m^6}.
\end{equation}
\end{proposition}

The proof is given in \S\ref{sssec:engproof}. The order of choices matters: $q$ depends only on $(\mathcal T,\mathfrak s,m,F,J,M)$, and $(\mathcal L,p,\tau,\mathcal R)$ depend on $(y,e)$.

\subsection{From the comparison to the length assertion}\label{sssec:engtolength}
We prove Proposition~\ref{prop:lengthnf} from Proposition~\ref{prop:engine}. Two lemmas are used: structural facts about the lifted stage expressions (Lemma~\ref{inp:stagestructure}), and the comparison between the realization and the lengths $\ell_N$ (Lemma~\ref{inp:testscale}). Both are proved in \S\ref{ss:engcharp}.

We first derive the arithmetic inequality for the realization from the axioms (L1)--(L8). Three structural facts about the lifted stage expressions are used.

\begin{lemma}[Structure of the lifted stages]\label{inp:stagestructure}
Let $(\mathcal T,\mathfrak s)\models m$, and let $\mathcal L$ be a length datum of type $(\mathcal T,\mathfrak s,m,d,w,\varepsilon)$ with $w\ge35m^3$ and $\varepsilon\ge0$. For every stage $r$ with marked entry $f$ put $O_f=\mathrm T(o,\{\varpi_f\},g_f+\theta_r)$ and $T_f=\mathrm T(z_r,\{\varpi_f\},\theta_r)$. Then:
\begin{enumerate}
\item[(S1)] $|S_r^{\mathfrak s}|\le7m^2$, $|K_r^{\mathfrak s}|\le7m^3$ and $|P_f^{\mathfrak s}|+|O_f^{\mathfrak s}|\le14m^3$; the atoms of $S_r^{\mathfrak s}$ are of bounded type and based at $z_r$, and those of $K_r^{\mathfrak s}$, $P_f^{\mathfrak s}$, $O_f^{\mathfrak s}$ are of bounded type and based at the origin;
\item[(S2)] $[S_r]$ lies below every coordinate step of weight one, $([S_r]\vee[K_r])\wedge\langle\mathrm C(\omega_r,\gamma_r)\rangle\le[K_r]$, and $[P_f]\wedge[O_f]\le[K_r]$;
\item[(S3)] $\Delta_{r,f}([T_f],[O_f])\le7w\varepsilon$.
\end{enumerate}
\end{lemma}

(S1) and (S2) follow from the definition of the lift and of the stage expressions ($K_r$ contains the term $P_f\wedge O_f$); (S3) is obtained from (L7), which concerns the single lifted steps, by comparison with the lifted expressions. The proof is given in \S\ref{ec:sss:stage}, with the lift written out explicitly in \S\ref{ec:sss:lift}. The bound $|S_r^{\mathfrak s}|\le7m^2$ uses that $S_r$ is a single atom, which is part of the structural conditions.

\begin{lemma}\label{lem:Psilower}
Let $\mathcal L$ be a length datum of type $(\mathcal T,\mathfrak s,m,d,w,\varepsilon)$, $\varepsilon\ge0$, and let $\mathsf x$ be a lifted expression whose atoms are of bounded type and based at $v$, with $|\mathsf x|\le w$. Then
\[
 \Psi_v([\mathsf x])\ge-(3|\mathsf x|-2)\varepsilon .
\]
\end{lemma}

\begin{proof}
Induction on $\mathsf x$. For an atom this is (L6). Let $\mathsf x=\mathsf x_1\vee\mathsf x_2$ or $\mathsf x_1\wedge\mathsf x_2$, and let $\mathsf x^\ast$ be the other one of $\mathsf x_1\vee\mathsf x_2$, $\mathsf x_1\wedge\mathsf x_2$. Then $|\mathsf x^\ast|=|\mathsf x|\le w$ and its atoms are of bounded type, so $\Psi_v([\mathsf x^\ast])\le\varepsilon$ by (L4). By (L5) and (L1),
\[
 \Psi_v([\mathsf x])\ge\Psi_v([\mathsf x_1])+\Psi_v([\mathsf x_2])-\varepsilon-\Psi_v([\mathsf x^\ast])\ge-(3|\mathsf x_1|-2)\varepsilon-(3|\mathsf x_2|-2)\varepsilon-2\varepsilon=-(3|\mathsf x|-2)\varepsilon .
\]
\end{proof}

\begin{lemma}\label{lem:iobound}
Let $\mathcal L$ be a length datum of type $(\mathcal T,\mathfrak s,m,d,w,\varepsilon)$, $\varepsilon\ge0$, and let $\mathsf x,\mathsf x'$ be lifted expressions whose atoms are of bounded type and based at the same $v$, with $|\mathsf x|+|\mathsf x'|\le w$. Then $\iota_0([\mathsf x],[\mathsf x'])\le3w\varepsilon$.
\end{lemma}

\begin{proof}
By (L5), (L4) for $\mathsf x\vee\mathsf x'$ and $\mathsf x\wedge\mathsf x'$ (which have $|\mathsf x|+|\mathsf x'|\le w$ atoms), and Lemma~\ref{lem:Psilower},
\[
 \iota_0([\mathsf x],[\mathsf x'])\le2\varepsilon+\varepsilon-\Psi_v([\mathsf x])-\Psi_v([\mathsf x'])\le3\varepsilon+(3|\mathsf x|-2)\varepsilon+(3|\mathsf x'|-2)\varepsilon\le3w\varepsilon .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:S3}
Under the hypotheses of Lemma~\ref{inp:stagestructure}, for every stage $r$ with marked entry $f$,
\[
 \Delta_{r,f}([S_r],[K_r])\le d_{z_r,\varpi_f}g_fN_{\mathfrak s}\bigl(\operatorname{rel}([S_r],[P_f])+\operatorname{rel}([S_r],[T_f])\bigr)+10w\varepsilon .
\]
\end{lemma}

\begin{proof}
(S1)--(S3) are those of Lemma~\ref{inp:stagestructure}. Write $\Delta=\Delta_{r,f}$, $c=d_{z_r,\varpi_f}g_fN_{\mathfrak s}$, $S=[S_r]$, $K=[K_r]$, $P=[P_f]$, $O=[O_f]$, $T=[T_f]$. By the triangle inequality in (L2),
\[
 \Delta(S,K)\le\Delta(S,P\wedge O)+\Delta(P\wedge O,K),
\]
and $\Delta(P\wedge O,K)\le c\operatorname{rel}(P\wedge O,K)=0$ by (L2) and (S2), since $\operatorname{rel}(A,B)=\lambda(A)-\lambda(A\wedge B)=0$ for $A\le B$. By (L3), Lemma~\ref{lem:iobound} and (S1),
\[
 \Delta(S,P\wedge O)\le\Delta(S,P)+\Delta(S,O)+\iota_0(P,O)\le\Delta(S,P)+\Delta(S,O)+3w\varepsilon .
\]
By (L2) and (S3),
\[
 \begin{gathered}
 \Delta(S,O)\le\Delta(S,T)+\Delta(T,O)\le c\operatorname{rel}(S,T)+7w\varepsilon,\\
 \Delta(S,P)\le c\operatorname{rel}(S,P).
 \end{gathered}
\]
\end{proof}

\begin{lemma}[Arithmetic inequality for the realization]\label{lem:abstractineq}
Let $\mathcal L$ be a length datum of type $(\mathcal T,\mathfrak s,m,d,35m^3,1/(1200m^6))$, where $(\mathcal T,\mathfrak s)\models m$, every stage has at most one marked entry, $g_f\le m$, $0\le\gamma_r\le3m^2$, and $0\le d_{z_r,\varpi_f}\le1$. Let $\lambda_{\mathcal R}$ be the normalized dimensions in a realization $\mathcal R$ at fixed points, and assume \eqref{eq:engineapprox} on $\mathcal X(\mathcal T,\mathfrak s)$. Then for every stage $r$,
\[
 \Bigl(\sum_fd_{z_r,\varpi_f}g_f-\gamma_r\Bigr)\operatorname{rel}_{\mathcal R}(S_r,K_r)\le\sum_fd_{z_r,\varpi_f}g_f\Bigl(\operatorname{rel}_{\mathcal R}(S_r,P_f)+\operatorname{rel}_{\mathcal R}\bigl(S_r,\mathrm T(z_r,\{\varpi_f\},\theta_r)\bigr)\Bigr)+\frac1m .
\]
\end{lemma}

\begin{proof}
The test list contains $S_r$ and $S_r\wedge K_r$ only for stages with a marked entry. For a stage without marked entry the assertion reads $-\gamma_r\operatorname{rel}_{\mathcal R}(S_r,K_r)\le\frac1m$, which holds since $\gamma_r\ge0$ and $\operatorname{rel}_{\mathcal R}(S_r,K_r)=\lambda_{\mathcal R}(S_r)-\lambda_{\mathcal R}(S_r\wedge K_r)\ge0$.

Let $r$ have a marked entry. Put $w=35m^3$, $\varepsilon=1/(1200m^6)$, so $w\varepsilon=7/(240m^3)$. Lemma~\ref{inp:stagestructure} applies to $\mathcal L$ and gives (S1)--(S3). Write $S=S_r$, $K=K_r$, $T_f=\mathrm T(z_r,\{\varpi_f\},\theta_r)$, $c=\sum_fd_{z_r,\varpi_f}g_f$ and $N=N_{\mathfrak s}$, so $0\le c\le m$ and $N\ge1/m$ by \eqref{eq:Tsm}.

\emph{Step 1: the inequality for $\mathcal L$.} By (S1), $|S^{\mathfrak s}|+|K^{\mathfrak s}|\le7m^2+7m^3\le w$. By (S1) and (S2) the hypotheses of (L8) hold for $\mathsf x=S$, $\mathsf x'=K$:
\[
 (c-\gamma_r)N\operatorname{rel}([S],[K])\le\sum_f\Delta_{r,f}([S],[K])-\Psi_{z_r}([S])-\Psi_\ast([K])+\varepsilon .
\]
By Lemma~\ref{lem:Psilower}, $-\Psi_{z_r}([S])-\Psi_\ast([K])+\varepsilon\le3(|S^{\mathfrak s}|+|K^{\mathfrak s}|)\varepsilon\le3w\varepsilon$. By Lemma~\ref{lem:S3}, with at most one entry,
\[
 (c-\gamma_r)N\operatorname{rel}([S],[K])\le\sum_fd_{z_r,\varpi_f}g_fN\bigl(\operatorname{rel}([S],[P_f])+\operatorname{rel}([S],[T_f])\bigr)+13w\varepsilon .
\]
Dividing by $N\ge1/m$,
\begin{equation}\label{eq:Lineq}
 (c-\gamma_r)\operatorname{rel}([S],[K])\le\sum_fd_{z_r,\varpi_f}g_f\bigl(\operatorname{rel}([S],[P_f])+\operatorname{rel}([S],[T_f])\bigr)+13mw\varepsilon .
\end{equation}

\emph{Step 2: passage to $\lambda_{\mathcal R}$.} For $\mathsf u\in\{K,P_f,T_f\}$ both $S$ and $S\wedge\mathsf u$ belong to $\mathcal X$ and have at most $w$ atoms. Since $\operatorname{rel}(a,b)=\lambda(a)-\lambda(a\wedge b)$, \eqref{eq:engineapprox} gives
\[
 \bigl|\operatorname{rel}([S],[\mathsf u])-\operatorname{rel}_{\mathcal R}(S,\mathsf u)\bigr|\le(|S|+|S\wedge\mathsf u|)\varepsilon\le2w\varepsilon .
\]
Insert this in \eqref{eq:Lineq}. Since $d_{z_r,\varpi_f}g_f\ge0$, the right side changes by at most $2c\cdot2w\varepsilon$ and the left side by at most $|c-\gamma_r|\,2w\varepsilon$. With $|c-\gamma_r|+2c\le3m^2+2m\le5m^2$, the total error is at most
\[
 13mw\varepsilon+10m^2w\varepsilon\le23m^2\cdot\frac7{240m^3}=\frac{161}{240\,m}<\frac1m .
\]
\end{proof}

\begin{lemma}[Comparison with $\ell_N$]\label{inp:testscale}
Let
\[
 \begin{gathered}
 A_a(k)=100\,\beta aE^3A'\,Y^{2\beta}+100,\qquad \beta=a^2,\quad\kappa=20k^4,\\
 E=100(\beta+1)\kappa\bigl(10^4\beta^2(2\beta)^\beta\kappa+1\bigr),\qquad A'=4a\bigl(5+(\beta+2)E+2\beta\bigr),\\
 H=\bigl(3^{25+\beta}E^{\beta+2}\bigr)^{8a^2},\qquad Y=7aH\beta E^3A'^2 .
 \end{gathered}
\]
Call a test system \emph{structural} if it satisfies conditions (W1)--(W3) of \S\ref{ec:sss:lift}. Then the following holds. Let $\mathcal T$ be a test system with $|\iota|\le a$, $n\le a$, $k\ge1$, satisfying these conditions. Put $\eta=1/(20k^4)$ and $m=2kA_a(k)$.

Then there is a scaling datum $\mathfrak s$ with $(\mathcal T,\mathfrak s)\models m$, and for every prime $p$, realization $\mathcal R$ at scale $\sigma$ with $m\le\sigma$, $\sigma^3\le p$, and every $Y:V\times\iota\to\W$ with $Y_o=0$, there is $l_0>0$ with $A_a(k)\,l_0\ge1$ and
\[
 k<p,\qquad k\le N,\qquad N^3\le p,\qquad\text{where }N=N_{\mathfrak s}\sigma,
\]
such that for every stage $r$ and every expression $\mathsf x\in\{K_r,P_f,\mathrm T(z_r,\{\varpi_f\},\theta_r)\}$,
\[
 \bigl|l_0\,\ell_N^{Y}(S_r,\mathsf x)-\operatorname{rel}_{\mathcal R}(S_r,\mathsf x;Y^{\operatorname{Fr}})\bigr|\le\eta\,l_0,\qquad Y^{\operatorname{Fr}}_{v,l}=\operatorname{Fr}^{\,n_l-1}(Y_{v,l}).
\]
\end{lemma}

Lemma~\ref{inp:testscale} is a statement in characteristic $p$ that does not involve $F$; it is the comparison between the filtered module of the realization and spaces of polynomials of bounded weight. It is proved in \S\ref{ec:sss:testscale}, modulo Lemma~\ref{ec:inp:compare}, which compares the realization with $\ell_N$ for a single pair of expressions.

\begin{lemma}\label{lem:transferineq}
Let $c_f\ge0$ $(f$ in a finite list$)$, $S=\sum_fc_f$, $\gamma\in\R$, $l_0>0$, $\eta\ge0$, $e\ge0$. Let $R,D,a_f,b_f,a'_f,b'_f$ be reals with
\[
 |l_0D-R|\le\eta l_0,\qquad|l_0a'_f-a_f|\le\eta l_0,\qquad|l_0b'_f-b_f|\le\eta l_0,\qquad (S-\gamma)R\le\sum_fc_f(a_f+b_f)+e .
\]
Then
\[
 (S-\gamma)D\le\sum_fc_f(a'_f+b'_f)+\bigl(|S-\gamma|+2S\bigr)\eta+\frac e{l_0}.
\]
\end{lemma}

\begin{proof}
Since $c_f\ge0$, $\sum_fc_f(a_f+b_f)\le l_0\sum_fc_f(a'_f+b'_f)+2S\eta l_0$. Hence
\[
 l_0(S-\gamma)D=(S-\gamma)R+(S-\gamma)(l_0D-R)\le l_0\sum_fc_f(a'_f+b'_f)+2S\eta l_0+e+|S-\gamma|\eta l_0 .
\]
Divide by $l_0>0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lengthnf}]
Let $\mathcal T$, $F$, $J$, $M$ be as in Proposition~\ref{prop:lengthnf}, and let $\mathfrak s$, $m=m_a(k)$ be given by Lemma~\ref{inp:testscale}. Then $(\mathcal T,\mathfrak s)\models m$, $Q_m=B^{\rm len}_{n,a}(k)$, $n\le a\le A_a(k)\le m$, and $\nu(M)\le kJ\le mJ$.

\emph{The prime $q$.} Proposition~\ref{prop:engine} gives $q\le2J^{10}$. Let $(y,e)$ be $(Q_m,J,q,M)$-admissible, and let $(\mathcal L,p,\tau,\mathcal R,\sigma)$ be given by Proposition~\ref{prop:engine}.

\emph{The homomorphism.} Since $K$ is perfect, the Witt vector Frobenius $\operatorname{Fr}$ is a ring automorphism of $\W$, and it fixes $\Z$. Put $\sigma_F=\operatorname{Fr}^{\,1-n}\circ\tau$. Then $\sigma_F(M)\in\W^\times$, and for $y'$ and $Y_{v,l}=\operatorname{Fr}^{\,n_l-1}(y'_{v,l})$,
\[
 q^{e_{v,l}}y'_{v,l}=\operatorname{Fr}^{\,n-n_l}\bigl(\sigma_F(y_{v,l})\bigr)\iff q^{e_{v,l}}Y_{v,l}=\tau(y_{v,l}).
\]

\emph{The scale.} Let $N=N_{\mathfrak s}\sigma$. By Lemma~\ref{inp:testscale}, $k<p$, $k\le N$ and $N^3\le p$.

\emph{The inequality.} Let $y'$ satisfy \eqref{eq:liftcongr} for $\sigma_F$, and let $Y=y'^{\operatorname{Fr}}$ be as above, so that $q^{e_{v,l}}Y_{v,l}=\tau(y_{v,l})$. Since $y_o=0$, $Y_o=q^{-e_{o,l}}\tau(0)=0$ and $y'_{o,l}=\operatorname{Fr}^{\,1-n_l}(Y_{o,l})=0$; so Lemma~\ref{inp:testscale} applies to the points $y'$, and the realization at the points $y'^{\operatorname{Fr}}=Y$ is the one of \eqref{eq:engineapprox}.

At a marked entry,
\[
 d=\nu(y_{z_r,\varpi_f})/J\le\frac12(\tau_{\varpi_f}-\frac1k)\le\frac12.
\]
The structural conditions give $g_f\le3k\le m$ and $0\le\gamma_r\le3k^2\le3m^2$ (as $m=2kA_a(k)\ge2k$). By \eqref{eq:engineapprox} and Lemma~\ref{lem:abstractineq}, for every stage $r$,
\[
 (S-\gamma_r)R\le\sum_fc_f(a_f+b_f)+\frac1m,
\]
where $c_f=d_{z_r,\varpi_f}g_f$, $S=\sum_fc_f$, $T_f=\mathrm T(z_r,\{\varpi_f\},\theta_r)$ and
\[
 R=\operatorname{rel}_{\mathcal R}(S_r,K_r;Y),\qquad a_f=\operatorname{rel}_{\mathcal R}(S_r,P_f;Y),\qquad b_f=\operatorname{rel}_{\mathcal R}(S_r,T_f;Y).
\] Let $D,a'_f,b'_f$ be the corresponding lengths $\ell_N^{y'}$. Lemma~\ref{inp:testscale} gives the hypotheses of Lemma~\ref{lem:transferineq}, with $\eta=1/(20k^4)$ and $e=1/m$. The structural conditions give $g_f\le3k$, at most one marked entry per stage, and $0\le\gamma_r\le3k^2$. Hence $0\le c_f\le3k$, $0\le S\le3k\le3k^2$, and
\[
 |S-\gamma_r|\le3k^2,\qquad |S-\gamma_r|+2S\le9k^2 .
\]
Hence the error of Lemma~\ref{lem:transferineq} is
\[
 \frac{9k^2}{20k^4}+\frac1{m\,l_0}=\frac9{20k^2}+\frac1{2k}\cdot\frac1{A_a(k)l_0}\le\frac1{2k}+\frac1{2k}=\frac1k,
\]
using $9\le10k$ and $A_a(k)l_0\ge1$. This is \eqref{eq:arithineq} for $\ell_N^{y'}$, with $(p,\sigma_F,N)$.
\end{proof}

\subsection{Parameters for the comparison of lengths}\label{sssec:engproof}
We prove Proposition~\ref{prop:engine}. The proof has two parts. First, a prime $q$ and, for each admissible $(y,e)$, a length datum are constructed in characteristic zero; we state the parameters and the local and Arakelov-type data as Propositions~\ref{inp:engparams}, \ref{inp:engq}, \ref{inp:monbasis}, \ref{inp:engchar0}, \ref{inp:qchar0} and~\ref{c0:inp:model} (proved in \S\S\ref{ss:engineaux}--\ref{ss:char0} and \S\ref{pm:sss:asm}), and prove the common denominators (Lemma~\ref{lem:engnum}) and the axioms (L1)--(L3), (L5), (L8) of the length datum (Proposition~\ref{prop:char0datum}).

Second, a pair $(p,\tau)$ is chosen outside a union of exceptional sets, by Lemma~\ref{lem:pairs}; this part is proved in full, given the transfer estimate for atoms and for $\vee,\wedge$ (Propositions~\ref{c0:inp:model}, \ref{rp:inp:realization} and~\ref{rp:inp:model}, Lemmas~\ref{inp:engtransfer}, \ref{inp:localdefect}, \ref{lem:degdefect}, \ref{inp:defectsum}, \ref{inp:redlattice}, \ref{lem:transferprop}), the random coordinates (Lemmas~\ref{inp:coordsizes}, \ref{inp:randcoords}, \ref{inp:engreal}) and the rescaling of the realization (Lemma~\ref{inp:rescale}, a consequence of \eqref{eq:Runit}).

Fix $n\le m$, $\mathcal T$, $\mathfrak s$, $F$, $J$ as in Proposition~\ref{prop:engine}, and put
\begin{equation}\label{eq:engconst}
 Q=100m^3,\qquad\mu=J^6,\qquad \lambda_n=84n+94+\lambda'_n,\quad \lambda'_n=\max(n,2000).
\end{equation}
Then $Q\ge100$, $m\le Q$, $Q^{13}\le Q_m$ (since $E_n\ge13$ and $200m^3\ge Q$), and $\nu(M)\le mJ\le QJ$.

\begin{proposition}[Parameters]\label{inp:engparams}
Let $\lambda'_n=\max(n,2000)$ and $\lambda_n=84n+94+\lambda'_n$, and let $J\ge Q_m\delta_F(E_n)$. There are reals $t,\pi,\Lambda,\sigma,\lambda>0$ and a finite set $\mathcal P$ of primes with
\begin{gather*}
 t^{530\lambda_n}\le J,\qquad \pi=e^{-10t},\qquad Q^{60}\le\lambda,\qquad \tfrac{57}{100}\lambda\le\sigma\le\tfrac{64}{100}\lambda,\\
 \lambda^3\le P\le2J^{10}\ \text{ and }\ \log P\le\Lambda\le J/Q^{60}\quad(P\in\mathcal P),
\end{gather*}
such that the set $\mathcal S=\{(P,\tau):P\in\mathcal P,\ \tau\in s_P\}$, with $s_P$ from Lemma~\ref{lem:embeddings}(2), satisfies $|\mathcal S|_d>Q^{60}\mu$.
\end{proposition}
\begin{proof}Proved in \S\ref{ss:engineaux} (Lemma~\ref{ea:lem:params}, with $\lambda'_n=\max(n,2000)$).\end{proof}

The constants are chosen in the order $t$ (from $J$), then $\lambda,\sigma$, then $\mathcal P$. It is proved in \S\ref{ss:engineaux} (Lemma~\ref{ea:lem:params}) with $\lambda'_n=\max(n,2000)$, $\sigma^2$ the variance $\kappa'$ of \eqref{ea:eq:Lint}, and $\mathcal P=\mathcal P_J\setminus B_{\rm int}$, where $B_{\rm int}$ is the set of at most $\frac1{50}|\mathcal P_J|+J^5$ exceptional primes of the single-interval lifts (Proposition~\ref{sg:inp:interval}; Remark~\ref{sg:rem:primes}).

Lemma~\ref{ea:lem:params} holds for every $B\subseteq\mathcal P_J$ with $|B|\le\frac1{50}|\mathcal P_J|+J^5$; the results from \S\ref{ss:building} on cite it, and not Proposition~\ref{inp:engparams}, for the parameters and the bounds above, so the construction of $B_{\rm int}$ does not use Proposition~\ref{inp:engparams}.

The last condition is the only one that involves $F$ beyond $\delta_F(E_n)$; it follows from Lemmas~\ref{lem:bertrand} and~\ref{lem:paircount} as soon as $\mathcal P$ contains at least $J^9/2$ primes:

\begin{lemma}\label{lem:engcard}
Let $\mathcal P$ be a set of primes with $|\mathcal P|\ge\frac12J^9$, and $\mathcal S$ as in Proposition~\ref{inp:engparams}. \[
 J\ge Q_m\delta_F(E_n) \Longrightarrow |\mathcal S|_d>Q^{60}\mu.
\]
In particular this holds for $\mathcal P=\mathcal P_J\setminus B_{\rm int}$, with $\mathcal P_J$ as in Lemma~\ref{lem:bertrand} and $B_{\rm int}\subseteq\mathcal P_J$ any set with $|B_{\rm int}|\le\frac1{50}|\mathcal P_J|+J^5$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:paircount} and $2/\log2<3$,
\[
 |\mathcal S|_d\ge|\mathcal P|-3\delta_F\ge\frac12J^9-3\delta_F.
\]
Since $\delta_F(E_n)\ge1$ and $200m^3=2Q$,
\[
 J\ge Q_m\,\delta_F(E_n)\ge(2Q)^{E_n}\ge Q^{100},\qquad \delta_F\le\delta_F(E_n)\le J .
\]
Hence $J^3\ge Q^{300}\ge4Q^{60}$, i.e. $Q^{60}J^6\le\frac14J^9$, and $3J<\frac14J^9$. Therefore
\[
 |\mathcal S|_d\ge\tfrac12J^9-3J>\tfrac14J^9\ge Q^{60}J^6=Q^{60}\mu .
\]
For $\mathcal P=\mathcal P_J\setminus B_{\rm int}$: $J\ge Q^{100}\ge361^2$, so Lemma~\ref{lem:bertrand} gives $|\mathcal P_J|\ge J^9$, hence
\[
 |\mathcal P|\ge\frac{49}{50}|\mathcal P_J|-J^5\ge\frac{49}{50}J^9-J^5\ge\frac12J^9.
\]
\end{proof}

\begin{proposition}[Choice of $q$]\label{inp:engq}
Let $0\ne M\in\OO_F$ with $\nu(M)\le QJ$. There are a prime $q\le2J^{10}$ and integers $\epsilon_l\ge0$ $(l\in\iota)$ with
\[
 \tau_lJ\le\epsilon_l\log q\le2J\qquad(l\in\iota),
\]
such that for all $u\mid M$ and $G\in\N$, with $\Lambda=11\log J$ (Lemma~\ref{ea:lem:params}),
\[
 G\bigl(\nu(u)-\Lambda\bigr)\le\nu(u^G)-\frac{v_q(N_{F/\Q}u^G)}d\log q .
\]
\end{proposition}
\begin{proof}Proved in \S\ref{ss:engineaux} (Lemma~\ref{ea:lem:q}).\end{proof}

The displayed inequality is Lemma~\ref{lem:pairs}(6) for the single prime $q$. Lemma~\ref{ea:lem:q} proves only the existence statement of Proposition~\ref{inp:engq}. The prime $q$ and the exponents $\epsilon_l$ used in the proof of Proposition~\ref{prop:engine} are those of Proposition~\ref{inp:qchar0}: they have the properties of Proposition~\ref{inp:engq} and the further properties (Q0)--(Q6) in characteristic zero, and they are constructed in Proposition~\ref{c0:prop:qchar0}, outside the exceptional set of Lemma~\ref{lem:pairs}(6) and of further conditions in characteristic zero.

The characteristic zero construction uses integer coordinates for elements of $\OO_F$ with respect to a spanning family of small height. Put
\begin{equation}\label{eq:ellprime}
 \delta'_F=9(1+\log d)^2+\delta_F .
\end{equation}

\begin{proposition}[Coordinates]\label{inp:monbasis}
There are $r\in\N$ with $2^r\le4d$ and elements $\beta_I\in\OO_F$ $(I\subset\{1,\dots,r\})$ with $\beta_\varnothing=1$ and $h_\infty(\beta_I)\le\delta'_F$, such that every $x\in\OO_F$ can be written
\[
 x=\sum_Ic_I\beta_I,\qquad c_I\in\Z,\qquad |c_I|\le\exp\bigl(\delta'_F+h_\infty(x)\bigr),\qquad c=0\ \text{if }x=0 .
\]
\end{proposition}
\begin{proof}Proved in \S\ref{ea:sss:coords} of \S\ref{ss:engineaux}, from the basis of Lemma~\ref{ea:lem:basis}.\end{proof}

It is proved in \S\ref{ss:engineaux} (Lemma~\ref{ea:lem:basis}) from a reduced integral basis $\omega_1,\dots,\omega_d$ of $\OO_F$ with small basis vectors and small coordinates.

\begin{lemma}[Common denominators]\label{lem:engnum}
Let $q$ and $\epsilon_l$ be as in Proposition~\ref{inp:engq}, and let $(y,e)$ be $(Q^{13},J,q,M)$-admissible. For $v\in V$, $l\in\iota$ let $c^0_{v,l}\in\Z^{\{I\}}$ be coordinates of $y_{v,l}$ as in Proposition~\ref{inp:monbasis}, and put $c_{v,l}=q^{\epsilon_l-e_{v,l}}c^0_{v,l}$. Then $e_{v,l}\le\epsilon_l$ and
\[
 \sum_Ic_{v,l,I}\beta_I=q^{\epsilon_l-e_{v,l}}\,y_{v,l},\qquad |c_{v,l,I}|\le q^{\epsilon_l}\exp\bigl(J/Q^{12}\bigr),\qquad c_{v,l}=0\ \text{if }y_{v,l}=0 .
\]
\end{lemma}

\begin{proof}
\emph{Exponents.} $e_{v,l}\log q\le(\tau_l-\frac1k)J\le\tau_lJ\le\epsilon_l\log q$, so $e_{v,l}\le\epsilon_l$.

\emph{Size of $\delta'_F$.} Since $E_n\ge2$, $9(1+\log d)^2+\delta_F\le9\delta_F(E_n)$. Since $J\ge Q_m\delta_F(E_n)$ and $Q_m=(2Q)^{E_n}\ge9Q^{13}$,
\[
 \delta'_F\le9\delta_F(E_n)\le\frac{9J}{Q_m}\le\frac J{Q^{13}} .
\]

\emph{Size of the coordinates.} By admissibility with $Q^{13}$ in place of $Q$, $h_\infty(y_{v,l})-e_{v,l}\log q\le J/Q^{13}$. Hence, by the bound $|c^0_{v,l,I}|\le\exp(\delta'_F+h_\infty(y_{v,l}))$ of Proposition~\ref{inp:monbasis},
\[
 |c^0_{v,l,I}|\le\exp\Bigl(\frac J{Q^{13}}+h_\infty(y_{v,l})\Bigr)\le q^{e_{v,l}}\exp\Bigl(\frac{2J}{Q^{13}}\Bigr)\le q^{e_{v,l}}\exp\Bigl(\frac J{Q^{12}}\Bigr),
\]
as $Q\ge2$. Multiply by $q^{\epsilon_l-e_{v,l}}$.
\end{proof}

\emph{Local structures.} The length datum in characteristic zero is built from a lattice of subspaces with local data at every prime. We first isolate the part of its axioms that follows from lattice-theoretic properties of these local data.

\subsection{Local lattices and lengths}\label{nf:heading61}
We describe the local lattices used to compute lengths. We use the notation of \S\ref{sssec:tests}.

\begin{definition}\label{def:localstr}
A \emph{system of local lattices} on a lattice $\mathfrak L$ with a function $\lambda:\mathfrak L\to\R$ consists, for every prime $\ell$, of a lattice $\mathfrak L_\ell$ of submodules of a module, closed under $+$ and $\cap$ (so $\vee=+$, $\wedge=\cap$), a function $\operatorname{rel}_\ell:\mathfrak L_\ell\times\mathfrak L_\ell\to[0,\infty]$, a map $S\mapsto S_\ell$ from $\mathfrak L$ to $\mathfrak L_\ell$ and, for every $0\ne a\in\OO_F$, an element $a\,o_\ell\in\mathfrak L_\ell$, such that, for $S,S'\in\mathfrak L$ and $X,Y,Z\in\mathfrak L_\ell$:
\begin{enumerate}
\item[(M)] $\lambda$ is monotone and modular, $\lambda(S\vee S')+\lambda(S\wedge S')=\lambda(S)+\lambda(S')$; and
\[
\begin{gathered}
 \operatorname{rel}_\ell(X,Y)=0\ \ (X\le Y),\qquad \operatorname{rel}_\ell(X,Y)=\operatorname{rel}_\ell(X,X\wedge Y)=\operatorname{rel}_\ell(X\vee Y,Y),\\
 \operatorname{rel}_\ell(X,Z)=\operatorname{rel}_\ell(X,Y)+\operatorname{rel}_\ell(Y,Z)\ \ (Z\le Y\le X);
\end{gathered}
\]
\item[(H)] $S\mapsto S_\ell$ is monotone and $(S\wedge S')_\ell=S_\ell\wedge S'_\ell$;
\item[(Sc)] for $0\ne a\in\OO_F$,
\[
 \operatorname{rel}_\ell(S_\ell,a\,o_\ell)=\frac{v_\ell(N_{F/\Q}a)}d\,\lambda(S).
\]
\end{enumerate}
The \emph{defect} at $\ell$ is $D_\ell(S,S')=\operatorname{rel}_\ell\bigl((S\vee S')_\ell,S_\ell\vee S'_\ell\bigr)\in[0,\infty]$.
\end{definition}

For the length datum of Proposition~\ref{inp:engchar0}, $\mathfrak L=\mathcal D_F(\{1\})$ and $\lambda=\lambda_F$ for the number field model of \S\ref{ss:char0} (Definition~\ref{c0:def:char0data}), $\mathfrak L_\ell=\mathcal D_\ell([d])$, $S_\ell=\operatorname{loc}_\ell(S)$ and $\operatorname{rel}_\ell$ is the local relative length divided by $d$ (Definition~\ref{c0:def:nfmodel}(3)); (M), (H), (Sc) hold for it by Proposition~\ref{c0:prop:localsys}.

In the model case, $\mathfrak L$ consists of subspaces of a finite-dimensional vector space, $\lambda$ is the normalized dimension, $S_\ell$ is the lattice cut out on $S\otimes\Q_\ell$ by a fixed lattice, $a\,o_\ell$ is $a$ times the fixed lattice, and $\operatorname{rel}_\ell(X,Y)$ is the normalized length of $X/(X\cap Y)$, which is infinite unless $X\otimes\Q_\ell\subseteq Y\otimes\Q_\ell$. Property (Sc) says that $S_\ell/(S_\ell\cap a\,o_\ell)=S_\ell/aS_\ell$ has normalized length $v_\ell(N_{F/\Q}a)/d$ per dimension.

For a lattice with a modular monotone $\lambda$ put $\operatorname{rel}(X,Y)=\lambda(X\vee Y)-\lambda(Y)=\lambda(X)-\lambda(X\wedge Y)$. The following rules hold for $\operatorname{rel}$ and, with values in $[0,\infty]$, for $\operatorname{rel}_\ell$; for $\operatorname{rel}$ they extend the rules \eqref{eq:lengthrules} for dimensions and are proved from (M) as below:
\begin{equation}\label{eq:relrules}
\begin{aligned}
 &\operatorname{rel}(X,Y)\ge0,\qquad \operatorname{rel}(X,Y')\le\operatorname{rel}(X,Y)\ \ (Y\le Y'),\qquad \operatorname{rel}(X,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z),\\
 &\operatorname{rel}(X\vee X',Y)\le\operatorname{rel}(X,Y)+\operatorname{rel}(X',Y),\qquad \operatorname{rel}(X,Y\wedge Y')\le\operatorname{rel}(X,Y)+\operatorname{rel}(X,Y').
\end{aligned}
\end{equation}
For the last one: by (M), $\lambda(Y\wedge Y')=\lambda(Y)+\lambda(Y')-\lambda(Y\vee Y')$ and, since $X\vee(Y\wedge Y')\le(X\vee Y)\wedge(X\vee Y')$,
\[
 \lambda\bigl(X\vee(Y\wedge Y')\bigr)\le\lambda(X\vee Y)+\lambda(X\vee Y')-\lambda(X\vee Y\vee Y');
\]
subtracting, $\operatorname{rel}(X,Y\wedge Y')\le\operatorname{rel}(X,Y)+\operatorname{rel}(X,Y')-\operatorname{rel}(X,Y\vee Y')$.

For $\operatorname{rel}_\ell$ we use, besides \eqref{eq:relrules}, for $X,X',Y,Z,a,b,A,B\in\mathfrak L_\ell$:
\begin{equation}\label{eq:relrulesl}
\begin{aligned}
 &\operatorname{rel}_\ell(X\vee Z,Y\vee Z)=\operatorname{rel}_\ell(X,Y\vee Z)\le\operatorname{rel}_\ell(X,Y);\\
 &\operatorname{rel}_\ell(X,Z)=\operatorname{rel}_\ell(X,Y\vee Z)+\operatorname{rel}_\ell(Y,Z)\ \ (Y\le X);\\
 &\operatorname{rel}_\ell(A,a)+\operatorname{rel}_\ell(B,b)=\operatorname{rel}_\ell(A\vee B,a\vee b)+\operatorname{rel}_\ell(A\wedge B,a\wedge b)\ \ (a\le A,\ b\le B).
\end{aligned}
\end{equation}
\emph{Proofs from (M).} Write $r=\operatorname{rel}_\ell$. Monotonicity in the second argument: for $Y\le Y'$, $r(X,Y)=r(X,X\wedge Y)=r(X,X\wedge Y')+r(X\wedge Y',X\wedge Y)\ge r(X,Y')$. Monotonicity in the first argument: for $X'\le X$, $r(X,Y)=r(X\vee Y,Y)=r(X\vee Y,X'\vee Y)+r(X'\vee Y,Y)\ge r(X',Y)$. Triangle: $r(X,Z)\le r(X,X\wedge Y\wedge Z)=r(X,X\wedge Y)+r(X\wedge Y,(X\wedge Y)\wedge Z)=r(X,Y)+r(X\wedge Y,Z)\le r(X,Y)+r(Y,Z)$.

The first identity of \eqref{eq:relrulesl}: $r(X\vee Z,Y\vee Z)=r(X\vee Y\vee Z,Y\vee Z)=r(X,Y\vee Z)$. The second: for $Y\le X$, $Z\le Y\vee Z\le X\vee Z$ gives $r(X,Z)=r(X\vee Z,Z)=r(X\vee Z,Y\vee Z)+r(Y\vee Z,Z)=r(X,Y\vee Z)+r(Y,Z)$. Subadditivity in the first argument: $r(X\vee X',Y)\le r(X\vee X',X\vee Y)+r(X\vee Y,Y)=r(X',X\vee Y)+r(X,Y)\le r(X',Y)+r(X,Y)$.

Subadditivity in the second argument: $r(X,Y\wedge Y')=r(X,X\wedge Y)+r(X\wedge Y,(X\wedge Y)\wedge Y')=r(X,Y)+r(X\wedge Y,Y')\le r(X,Y)+r(X,Y')$. For the last identity of \eqref{eq:relrulesl}, let $a\le A$. By the modular law, $A\wedge(a\vee B)=a\vee(A\wedge B)$, and $a\le a\vee(A\wedge B)\le A$; hence
\[
 r(A,a)=r\bigl(A,A\wedge(a\vee B)\bigr)+r\bigl(a\vee(A\wedge B),a\bigr)=r(A\vee B,a\vee B)+r(A\wedge B,a\wedge B),
\]
using $r(A,a\vee B)=r(A\vee a\vee B,a\vee B)$, $r(a\vee(A\wedge B),a)=r(A\wedge B,a)=r(A\wedge B,A\wedge B\wedge a)$ and $A\wedge a=a$. The same identity for $(B,b,a)$ in place of $(A,a,B)$ reads $r(B,b)=r(B\vee a,b\vee a)+r(B\wedge a,b\wedge a)$. Adding, and using the additivity along $a\vee b\le a\vee B\le A\vee B$ and $a\wedge b\le a\wedge B\le A\wedge B$, gives the identity.

Fix a system of local lattices, the prime $q$, and $0\ne u\in\OO_F$. Put, for $S,S'\in\mathfrak L$,
\begin{equation}\label{eq:iotaDelta}
\begin{aligned}
 \iota_0(S,S')&=\frac1{\sigma J}\sum_{\ell\ne q}\log\ell\cdot D_\ell(S,S'),\\
 \Delta_u(S,S')&=\frac1{\sigma J}\sum_{\ell\mid N_{F/\Q}u,\ \ell\ne q}\log\ell\cdot\operatorname{rel}_\ell\bigl(S_\ell,\ S'_\ell\vee u\,o_\ell\bigr).
\end{aligned}
\end{equation}
Here $\iota_0(S,S')\in[0,\infty]$; it is finite for $S,S'\in\mathfrak L^{\rm st}$ by (Fin) of Proposition~\ref{inp:engchar0}. By (Sc) and the monotonicity in \eqref{eq:relrules}, $\operatorname{rel}_\ell(S_\ell,S'_\ell\vee u\,o_\ell)\le\operatorname{rel}_\ell(S_\ell,u\,o_\ell)<\infty$, so $\Delta_u$ is finite.

\begin{lemma}[Axioms from the local lattices]\label{lem:formalaxioms}
For all $S,S',S'',T\in\mathfrak L$:
\begin{enumerate}
\item $\iota_0(S,S')\ge0$;
\item $\Delta_u(S,S')\le\dfrac{\nu(u)}{\sigma J}\operatorname{rel}(S,S')$ and $\Delta_u(S,S'')\le\Delta_u(S,S')+\Delta_u(S',S'')$;
\item $\Delta_u(S\vee S',T)\le\Delta_u(S,T)+\Delta_u(S',T)+\iota_0(S,S')$ and $\Delta_u(T,S\wedge S')\le\Delta_u(T,S)+\Delta_u(T,S')+\iota_0(S,S')$;
\item (\emph{index}) with $a_u=\nu(u)-\frac1d\,v_q(N_{F/\Q}u)\log q$,
\[
 a_u\operatorname{rel}(S,S')\le\sigma J\bigl(\Delta_u(S,S')+\iota_0(S,S')\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $\ell$, write $r=\operatorname{rel}_\ell$, $W=u\,o_\ell$, $c_\ell=v_\ell(N_{F/\Q}u)/d$, $\Delta_\ell(S,S')=r(S_\ell,S'_\ell\vee W)$ and $f(X)=r(X,W)$. By (Sc), $f(S_\ell)=c_\ell\lambda(S)<\infty$ for $S\in\mathfrak L$. Since $|N_{F/\Q}u|\ge1$,
\begin{equation}\label{eq:nusum}
 \nu(u)=\frac1d\log|N_{F/\Q}u|=\sum_{\ell\mid N_{F/\Q}u}c_\ell\log\ell,\qquad a_u=\sum_{\ell\mid N_{F/\Q}u,\ \ell\ne q}c_\ell\log\ell .
\end{equation}
All four assertions follow by multiplying local inequalities in $[0,\infty]$ by $\log\ell/(\sigma J)\ge0$ and summing over $\ell\ne q$ (over $\ell\mid N_{F/\Q}u$ for the $\Delta_\ell$ terms; the terms $D_\ell\ge0$ for the remaining $\ell$ only enlarge $\iota_0$).

The local inequalities are as follows; we use \eqref{eq:relrules} and \eqref{eq:relrulesl} for $r$, and write $A=S_\ell$, $A'=S'_\ell$, $C=(S\vee S')_\ell$, so that $A\vee A'\le C$, $(S\wedge S')_\ell=A\wedge A'$ by (H), and $D_\ell(S,S')=r(C,A\vee A')$.

(1) $D_\ell\ge0$.

(2) By (H), $A\wedge A'\le A'$, and $A\wedge A'\le A$. By \eqref{eq:relrules}, \eqref{eq:relrulesl} and (Sc),
\[
 \Delta_\ell(S,S')\le r\bigl(A,(A\wedge A')\vee W\bigr)=f(A)-f(A\wedge A')=c_\ell\bigl(\lambda(S)-\lambda(S\wedge S')\bigr)=c_\ell\operatorname{rel}(S,S').
\]
Summing and using $\sum_{\ell\ne q}c_\ell\log\ell\le\nu(u)$ gives the first claim. For the second, by the triangle inequality and \eqref{eq:relrulesl},
\[
 \Delta_\ell(S,S'')\le r(A,A'\vee W)+r(A'\vee W,S''_\ell\vee W)=\Delta_\ell(S,S')+\Delta_\ell(S',S'').
\]

(3) Put $Z=T_\ell\vee W$. By the triangle inequality, monotonicity, \eqref{eq:relrulesl} and subadditivity in the first argument,
\[
\begin{aligned}
 r(C,Z)&\le r(C,A\vee A'\vee Z)+r(A\vee A'\vee Z,Z)\le D_\ell(S,S')+r(A\vee A',Z)\\
 &\le D_\ell(S,S')+\Delta_\ell(S,T)+\Delta_\ell(S',T).
\end{aligned}
\]
For the second inequality put $E=(A\vee W)\wedge(A'\vee W)$ and $G=(A\wedge A')\vee W$; then $W\le G\le E$. By the triangle inequality and subadditivity in the second argument,
\[
 r(T_\ell,G)\le r(T_\ell,E)+r(E,G)\le\Delta_\ell(T,S)+\Delta_\ell(T,S')+r(E,G).
\]
The last identity of \eqref{eq:relrulesl} for $W\le A\vee W$, $W\le A'\vee W$, the identity $r(X\vee W,W)=f(X)$ and additivity along $W\le G\le E$ give
\[
 f(A)+f(A')=f(A\vee A')+r(E,W)=f(A\vee A')+r(E,G)+f(A\wedge A').
\]
All terms are finite, as $f(A),f(A')<\infty$. By (Sc) and (M),
\[
 f(A)+f(A')=c_\ell(\lambda(S\vee S')+\lambda(S\wedge S'))=f(C)+f(A\wedge A'),
\]
and by \eqref{eq:relrulesl} for $A\vee A'\le C$, $f(C)=r(C,A\vee A'\vee W)+f(A\vee A')$. Hence
\[
 r(E,G)=f(C)-f(A\vee A')=r(C,A\vee A'\vee W)\le r(C,A\vee A')=D_\ell(S,S').
\]

(4) By (M), $\operatorname{rel}(S,S')=\lambda(S\vee S')-\lambda(S')$; by (Sc) and \eqref{eq:relrulesl} for $A'\le C$,
\[
\begin{aligned}
 c_\ell\operatorname{rel}(S,S')&=f(C)-f(A')=r(C,A'\vee W)\le r(C,A\vee A'\vee W)+r(A\vee A'\vee W,A'\vee W)\\
 &\le D_\ell(S,S')+\Delta_\ell(S,S'),
\end{aligned}
\]
by the triangle inequality, monotonicity and \eqref{eq:relrulesl}. Multiply by $\log\ell$, sum over $\ell\mid N_{F/\Q}u$, $\ell\ne q$, and use \eqref{eq:nusum}.
\end{proof}

\begin{proposition}[The length datum in characteristic zero]\label{inp:engchar0}
In the situation of Lemma~\ref{lem:engnum}, there are a filtered space $\mathcal M=(\mathcal V,\mathcal D,\operatorname{rel})$ over $F$ in the sense of Definition~\ref{c0:def:filtered}, with lattice $\mathfrak L=\mathcal D(\{1\})$ of $F$-subspaces of $\mathcal V$ and normalized length $\lambda(S)=\operatorname{rel}(S,0)$ (so $\lambda(\mathcal V)=1$), a system of local lattices on $(\mathfrak L,\lambda)$ in the sense of Definition~\ref{def:localstr}, a map $\mathsf x\mapsto[\mathsf x]=\mathcal V(\mathsf x;c)$ from lifted test expressions to $\mathfrak L$ compatible with $\vee,\wedge$ (the subspaces attached to the integer points $c$), a sublattice $\mathfrak L^{\rm st}\subseteq\mathfrak L$ ($\mathfrak L^{\rm st}=\mathrm{St}_F(\{1\})$ of Definition~\ref{c0:def:char0data}) with $[\mathsf x]\in\mathfrak L^{\rm st}$ for every expression $\mathsf x$ in lifted atoms, a function $\deg:\mathfrak L^{\rm st}\to\R$ (an Arakelov-type degree), and functions $\varphi_v:\mathfrak L\to\R$ $(v\in V\cup\{\ast\})$ (relative positions at $q$, see below), such that the following hold.

The data are those of Definition~\ref{c0:def:char0data}, with $[\cdot]$ as in Proposition~\ref{c0:prop:rep} and $\varphi_v$ as in (Q0) of Proposition~\ref{inp:qchar0}. Put
\[
 \Psi_v(S)=\frac{\deg S+\varphi_v(S)}{\sigma J},\qquad \Delta_{r,f}=\Delta_{u_{r,f}},\qquad u_{r,f}=y_{z_r,\varpi_f}^{G_f},\qquad G_f=\lfloor g_fN_{\mathfrak s}\sigma\rfloor,
\]
with $\Delta_u$ and $\iota_0$ as in \eqref{eq:iotaDelta}, $\varepsilon=1/(1200m^6)$, $w=35m^3$.
\begin{enumerate}
\item[(Deg)] For $S,S'\in\mathfrak L^{\rm st}$, with $D_\ell$ as in Definition~\ref{def:localstr},
\[
 \deg S+\deg S'+\sum_\ell\log\ell\cdot D_\ell(S,S')\le\deg(S\vee S')+\deg(S\wedge S')+c_0 .
\]
\item[(Fin)] For $S,S'\in\mathfrak L^{\rm st}$, $\sum_\ell\log\ell\cdot D_\ell(S,S')<\infty$; in particular $D_\ell(S,S')<\infty$ for every $\ell$.
\item[(Pos)] For $S,S'\in\mathfrak L^{\rm st}$ and every $v$,
\[
 \varphi_v(S)+\varphi_v(S')-\log q\cdot D_q(S,S')\le\varphi_v(S\vee S')+\varphi_v(S\wedge S')+c_1 .
\]
\item[(Bd)] The axioms (L4), (L6) and (L7) of Definition~\ref{def:lengthdatum} hold.
\item[(Cls)] The classes of filtrations satisfy (Cl1)--(Cl4) of \S\ref{rp:sss:setting}.
\item[(Rep)] The values $[\mathsf a]$ of the lifted atoms are steps of filtrations $x(s,t)$ at integer levels $l(s,t,b)$ with (Rep1)--(Rep3) of \S\ref{rp:sss:setting}.
\item[(At)] For every atom $\mathsf a$ of an expression of $\mathcal X(\mathcal T,\mathfrak s)$ there are an integer $l$ and a $(\rho_*,D_0)$-bounded filtration $y$ in the sense of (viii) before Proposition~\ref{inp:qchar0} with $[\mathsf a]=y_{\ge l}$; explicitly, $y_{\ge x}\in\mathfrak L^{\rm st}$, $y_{\ge x}=y_{\ge\lceil x\rceil}$ $(x\in\R)$, $y_{\ge-\rho_*}=\mathcal V$, $y_{\ge\rho_*+1}=0$ and
\[
 D(y):=-\sum_{k\in\Z}\deg y_{\ge k}=-\int_\R\deg y_{\ge x}\,dx\le D_0 .
\]
\end{enumerate}
Here $c_0,c_1\ge0$ and $c_0+c_1\le4$. The items (Cls) and (Rep) are stated in \S\ref{ss:redp}, in the notation introduced there (filtrations of class $c$, the relation $\operatorname{Rz}$ of Definition~\ref{rp:def:real}); they are used in the proofs of Lemma~\ref{inp:engtransfer}, of (At) (Lemma~\ref{c0:lem:At}), of the clause $[\mathsf x]\in\mathfrak L^{\rm st}$ below, of Proposition~\ref{prop:degatom}, and of the results of \S\ref{ss:redp} that assume (Cls) (Lemma~\ref{rp:lem:calc}).
\end{proposition}
\begin{proof}The data are those of Definition~\ref{c0:def:char0data} (Proposition~\ref{c0:prop:model}(2)); the system of local lattices is Proposition~\ref{c0:prop:localsys}. (Deg) is Lemma~\ref{c0:lem:Deg} with $c_0=\log24$, and (Fin) follows from (Deg). (Pos) with $c_1=0$ follows from (Q0) of Proposition~\ref{inp:qchar0} and (X3) of Proposition~\ref{bt:prop:building}. (Bd) is Proposition~\ref{c0:prop:bd}; (Cls) is Lemmas~\ref{c0:lem:cls} and~\ref{c0:lem:cl24}; (Rep) is Proposition~\ref{c0:prop:rep}; (At) is Lemma~\ref{c0:lem:At}.

The values $[\mathsf x]$ lie in $\mathfrak L^{\rm st}$: for a lifted atom $\mathsf a$, $[\mathsf a]=y_{\ge l}$ with $y$ of class $1$ (Lemma~\ref{c0:lem:At}), and $y_{\ge l}\in\mathfrak L^{\rm st}$ by Lemma~\ref{c0:lem:cls}; $\mathfrak L^{\rm st}$ is a sublattice. Finally $c_0+c_1=\log24\le4$. The order of these proofs is given after the statement.\end{proof}
Every item of Proposition~\ref{inp:engchar0} is proved in this text. We write
\begin{center}
(E0)\quad the data are those of Definition~\ref{c0:def:char0data}, and (Deg) and (Fin) hold
\end{center}
(Lemma~\ref{c0:lem:Deg}), and ``(E0) of Proposition~\ref{inp:engchar0}'' for this part of Proposition~\ref{inp:engchar0}; it is a statement on the model alone. (E0) holds: the data are those of Definition~\ref{c0:def:char0data} by Proposition~\ref{c0:prop:model}(2), and (Deg), (Fin) hold by Lemma~\ref{c0:lem:Deg}. So a result stated under (E0) holds as stated; (E0) is written as a hypothesis in the results used in the proof of the remaining items of Proposition~\ref{inp:engchar0}, to make the order of the proof visible. The items are proved in the order
\[
 \begin{aligned}
 &\text{(E0)}\ \Rightarrow\ \text{(G), (X) of Proposition~\ref{bt:inp:building} (Proposition~\ref{bt:prop:building})}\ \Rightarrow\ \text{(Cl1), (Cl3), (Cl2), (Cl4)}\\
 &\Rightarrow\ \text{Proposition~\ref{inp:qchar0}}\ \Rightarrow\ \text{(Pos), (Rep)}\ \Rightarrow\ \text{(At)}\ \Rightarrow\ \text{(Bd)},
 \end{aligned}
\]
with (M), (H), (Sc) in Proposition~\ref{c0:prop:localsys}, (Cl1), (Cl3) in Lemma~\ref{c0:lem:cls}, (Pos) from (Q0) and (X3), (Rep) in Proposition~\ref{c0:prop:rep}, (Cl2), (Cl4) in Lemma~\ref{c0:lem:cl24} from Lemma~\ref{bt:lem:dgb} (whose proof uses (E0), Lemma~\ref{c0:lem:locdef}(a),(b) and not Proposition~\ref{inp:qchar0}), (At) in Lemma~\ref{c0:lem:At} from (Rep2), (Rep3), (Cl1), and (Bd) in Proposition~\ref{c0:prop:bd}.

Beyond (E0), (Pos) is used only in Lemma~\ref{lem:L5}, and (At) only in Lemmas~\ref{inp:localdefect}(a),(c), \ref{c0:lem:locdef}(a$'$),(c), \ref{lem:degdefect} and~\ref{inp:defectsum} and in the clause $[\mathsf x]\in\mathfrak L^{\rm st}$ of Proposition~\ref{inp:engchar0}, which are not used in the proofs of (Cls), (Rep), (At).

In \S\ref{c0:sss:atoms}, (Rep), (Cl1), (Cl3), (L4) and (L6) are derived from (Q2), (Q5), the transfer of \S\ref{rp:sss:transfer} and realized filtrations $x(s,t)$ (Propositions~\ref{c0:prop:rep} and~\ref{c0:prop:bd}); the realized filtrations are constructed from short representatives (Proposition~\ref{c0:prop:atoms}, Lemma~\ref{c0:inp:short}, from single-coordinate representatives, Lemma~\ref{c0:inp:single}), and (L7) is proved in \S\ref{c0:sss:L7} (Lemma~\ref{c0:inp:bd}) from barycentres of realized filtrations (Proposition~\ref{c0:L7:inp:bary}).

By (Q0) of Proposition~\ref{inp:qchar0}, $\varphi_v(S)=\log q\cdot b\bigl(S_q;\,g(c_v)\Lambda_q\bigr)$, where $\Lambda_q\in X_q$ is the point of Proposition~\ref{inp:qchar0} in the building of (ii) below, $g(c_v)\in\mathcal G$ is the element attached in (v) below to the coordinates $c_v$ of Lemma~\ref{lem:engnum}, and $b$ is the index of Definition~\ref{bt:def:degfilt}, which measures the relative position of $S_q$ and the point $g(c_v)\Lambda_q$; (Pos) is the corresponding submodularity at $q$; it holds with $c_1=0$ by (Q0) of Proposition~\ref{inp:qchar0} and (X3) of Proposition~\ref{bt:inp:building} (Lemma~\ref{bt:lem:pos} in the finite-dimensional model).

For the degree, (Deg) is the classical inequality for Arakelov degrees of sublattices; see Remark~\ref{rem:degmodel}. For the number field model it follows from the lower bounds (D4), (D5) of the rational degree applied to $S\oplus S'$ and the matrix $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ (Lemma~\ref{c0:lem:Deg}).

The next proposition uses the following objects of the characteristic zero construction. The objects (i) are defined in \S\ref{ss:building}; the building (ii) is defined in \S\ref{bt:sss:Xq}, with the properties of Proposition~\ref{bt:inp:building}, and $b(y;x)$ is defined in \S\ref{ss:building} for simple $y$; (iv)--(viii) are defined in terms of them.
\begin{enumerate}
\item[(i)] $\mathfrak F$ is the space of real filtrations of the characteristic zero space, a metric space with origin $0$; $\|y\|=\operatorname{dist}(y,0)$ and $\langle y,y'\rangle=\frac12(\|y\|^2+\|y'\|^2-\operatorname{dist}(y,y')^2)$. Each $y\in\mathfrak F$ has a mean, and a degree $\deg y=-\int_\R\deg(y_{\ge a})\,da$ if its steps lie in $\mathfrak L$ (so $\deg\mathbf 1_T=-\deg T$); $\bar y$ is $y$ shifted by minus its mean. For a pair $(P,\tau)$, $y_P$ is the reduction of $y$, a point of the corresponding metric space of filtrations in characteristic $P$.
\item[(ii)] $X_q$ is the building at $q$ (Definition~\ref{bt:def:bmod}), with metric $\operatorname{dist}$, origin $o_q$ and level $\lambda_q:X_q\to\R$; $b(y;x)$ $(y\in\mathfrak F$ simple, $x\in X_q)$ is the index of Definition~\ref{bt:def:degfilt}, a Busemann-type function.
\item[(iii)] $\mathcal G$ is the group of measure preserving bijections $g$ of the probability space $\Omega$ defined before Lemma~\ref{inp:coordsizes} that act through finitely many factors (Definition~\ref{md:def:G}, Lemma~\ref{md:lem:G}); it acts on random variables by $g\cdot Y=Y\circ g^{-1}$, and on $\mathfrak F$ (stepwise, by the induced action \eqref{bt:eq:actF} of its action on $\mathfrak L$), on $X_q$ and on the spaces of filtrations in characteristic $P$. The integer $\rho_*$ and the real $D_0$ are $\rho_*=\lfloor J^{1/10}\rfloor$ and $D_0=J^2$. They satisfy $\lambda\le\rho_*\le J$, $8Q^{60}\rho_*\le J$, $\max(J,20\rho_*^2J)\le D_0$, $Q^{80}\rho_*D_0\le Q^{130}\rho_*^2D_0\le\mu$, $Q^{30}\lambda\le\rho_*$ and $4000\,Q^{112}\rho_*\log(4Q^{52}\rho_*)\le J$ (Lemma~\ref{c0:lem:rhoD}).
\item[(iv)] The coordinates. The covectors are the pairs $\alpha=(\beta,\varepsilon)$ of \S\ref{sssec:engine}, and $\mathcal C=\{I\subset\{1,\dots,r\}\}$ with $r,\beta_I$ from Proposition~\ref{inp:monbasis}. The characteristic zero matrix $w^0$ has covectors $\alpha$ and columns $(\alpha',I)$:
\[
 w^0_{(\beta,0),(\alpha',I)}=[\alpha'=(\beta,0)]\,\beta_I,\qquad w^0_{(\beta,1),(\alpha',I)}=[\alpha'=(\beta,1),\ I=\varnothing].
\]
$Z^0=(Z^0_{\alpha,I})$ is a family of independent random integers on $\Omega$, each depending on a finite set, $Z^0_{\alpha,I}$ uniform on $\{-\lfloor e^{z_{\alpha,I}}\rfloor,\dots,\lfloor e^{z_{\alpha,I}}\rfloor\}$ with $z_{\alpha,I}=z_\alpha+2x_0(r-|I|)$, where $x_0\ge0$ and $z_\alpha\ge t^2$ (see Lemma~\ref{inp:coordsizes}).
\item[(v)] Twisting. For $c=(c_{l,I})\in\Z^{\iota\times\mathcal C}$, the family $Z^0$ \emph{twisted by $c$} is $Z^0[c]$ with $Z^0[c]_{(\beta,0),I}=Z^0_{(\beta,0),I}+c_{l,I}Z^0_{(\beta,1),\varnothing}$ $(\beta=(l,h))$ and $Z^0[c]_{(\beta,1),I}=Z^0_{(\beta,1),I}$; thus $w^0Z^0[c]$ is $w^0Z^0$ with the covector $(\beta,0)$ replaced by the covector $(\beta,0)$ plus $\sum_Ic_{l,I}\beta_I$ times the covector $(\beta,1)$, as in \eqref{eq:realmatrix}. Proposition~\ref{inp:qchar0} provides a map $c\mapsto g(c)\in\mathcal G$, with $g(0)=1$.
\item[(vi)] Weights. For $s,t:\{\beta\}\to[0,1]$, $\varpi(s,t)$ is the weight vector of \S\ref{sssec:engine}. For a weight vector $a$ put $\langle a,z\rangle_\sigma=\sigma^2\sum_\alpha\sum_{j<n}(j+1)a_{\alpha,j}z_\alpha$.
\item[(vii)] Closeness. For a pair $(P,\tau)$ and $p_0\ge0$, a \emph{reduction of $Z^0$ with closeness $p_0$} is a family $E=(E_{\alpha,I})$ of random variables on $\Omega$ with values in $\Z/P^n\Z$, jointly uniform, with $\Pr(\exists(\alpha,I):E_{\alpha,I}\ne Z^0_{\alpha,I}\bmod P^n)\le p_0$.
\item[(viii)] Realization in characteristic zero. For $R\in\N$ and $D\in\R$, $y\in\mathfrak F$ is \emph{$(R,D)$-bounded} if its steps lie in $\mathfrak L^{\rm st}$ and
\[
 y_{\ge a}=y_{\ge\lceil a\rceil}\ (a\in\R),\qquad y_{\ge-R}=\mathcal V,\qquad y_{\ge R+1}=0,\qquad \deg y=-\int_\R\deg(y_{\ge a})\,da\le D,
\]
i.e.\ $y\in\mathfrak F^{\rm st}$ is $R$-bounded (Definition~\ref{bt:def:filt}) and $\deg y\le D$ (Definition~\ref{bt:def:degfilt}). Then $\deg y=-\sum_{k=1-R}^{R}\deg(y_{\ge k})$, and $(R,D)$-bounded implies $(R',D')$-bounded for $R\le R'$, $D\le D'$. For a weight vector $a$, $y\in\mathfrak F$ is \emph{realized by $Z^0$ at the weight $a$ with error $e$, closeness $10\pi$ and exceptional measure $Q^{10}\mu$} if $y$ is $(Q^{10}\rho_*,Q^{10}D_0)$-bounded and, on $\mathcal S$ outside $Q^{10}\mu$: the matrix $\tau(w^0)$ is nondegenerate, and $\operatorname{dist}\bigl(y_P,\xi(E,\tau(w^0),a)\bigr)\le e$ for every reduction $E$ of $Z^0$ with closeness $10\pi$, where $\xi=\xi_P$ is the functor of Proposition~\ref{rp:prop:realization}.

Compare Definition~\ref{rp:def:real}, where $\operatorname{Rz}$ is the same notion with class $c$ (i.e.\ $(c\rho_*,cD_0)$-bounded), closeness $i\pi$ and exceptional measure $c\mu$.
\end{enumerate}

\begin{proposition}[Properties of $q$ in characteristic zero]\label{inp:qchar0}
The prime $q$ and the exponents $\epsilon_l$ of Proposition~\ref{inp:engq} can be chosen together with a point $\Lambda_q\in X_q$ with $\lambda_q(\Lambda_q)=0$, a family $Z^0$ and reals $z_\alpha$ as in (iv), a map $c\mapsto g(c)$ as in (v), and an integer $\rho_*$ and a real $D_0$ as in (iii) (with $\lambda\le\rho_*\le J$, $8Q^{60}\rho_*\le J$, $\max(J,20\rho_*^2J)\le D_0$, $Q^{80}\rho_*D_0\le Q^{130}\rho_*^2D_0\le\mu$), such that the following hold, where $\lambda,\sigma,\pi$ are the reals of Lemma~\ref{ea:lem:params} and $\mu$ is as in \eqref{eq:engconst}.

In (Q1)--(Q6), $\lambda$ without argument is this real, and $\lambda(\cdot)$ is the normalized length.
\begin{enumerate}
\item[(Q0)] The functions $\varphi_v$ of Proposition~\ref{inp:engchar0} are $\varphi_v(S)=\log q\cdot b\bigl(S_q;g(c_v)\Lambda_q\bigr)$ $(v\in V)$ and $\varphi_\ast(S)=\log q\cdot b(S_q;\Lambda_q)$, with $c_v$ as in Lemma~\ref{lem:engnum}; i.e.\ $c_\ast=0$ and $g(0)=1$.
\item[(Q1)] $\log q\cdot\operatorname{dist}(\Lambda_q,o_q)\le Q^8\lambda J$.
\item[(Q2)] Let $y\in\mathfrak F$ be $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded and $e\ge0$. Assume that on $\mathcal S$ outside $Q^{10}\mu$, for every reduction $E$ of $Z^0$ with closeness $10\pi$ there is a point $x$ with $h\cdot x=x$ for all $h\in\mathcal G$ with $h\cdot E_{\alpha,I}=E_{\alpha,I}$ for all $(\alpha,I)$, and $\operatorname{dist}(y_P,x)\le e$. Then
\[
 \log q\cdot b(y;\Lambda_q)-\deg y\le\frac{\lambda}{Q^{10}}J\,\|\bar y\|+Q^{11}\lambda Je+\frac{\lambda}{Q^{40}}J .
\]
\item[(Q3)] Let $N\ge1$ be an integer, let $s,t:\{\beta\}\to[0,1]$, and let $y\in\mathfrak F$ be realized by $Z^0$ at the weight $N\varpi(s,t)$ with error $N\lambda/Q^{50}$, closeness $10\pi$ and exceptional measure $Q^{10}\mu$. Then
\[
 N\Bigl(\langle\varpi(s,t),z\rangle_\sigma-\frac{\lambda^2}{Q^9}J\Bigr)\le\log q\cdot b(y;\Lambda_q).
\]
\item[(Q4)] If $c_{l,I}=q^{\epsilon_l}c'_{l,I}$ with $c'_{l,I}\in\Z$, $|c'_{l,I}|\le e^{J/Q^{12}}$, then there is $h\in\mathcal G$ with $\log q\cdot\operatorname{dist}(h\Lambda_q,\Lambda_q)\le\lambda J/Q^{10}$ and $\Pr\bigl(\exists(\alpha,I):(h\cdot Z^0)_{\alpha,I}\ne Z^0[c]_{\alpha,I}\bigr)\le\pi$.
\item[(Q5)] If $c\in\Z^{\iota\times\mathcal C}$ and $|c_{l,I}|\le2q^{\epsilon_l}e^{J/Q^{12}}$, then $\Pr\bigl(\exists(\alpha,I):(g(c)\cdot Z^0)_{\alpha,I}\ne Z^0[c]_{\alpha,I}\bigr)\le\pi$.
\item[(Q6)] For every stage $r$, with $\omega=\omega_r$ (so $\omega_l\in\{\tau_l,0\}$), there is $p_r\in X_q$ with $\lambda_q(p_r)=0$ such that:
 \begin{enumerate}
 \item for every $x\in\mathfrak F$ realized by $Z^0$ at the weight $\varpi(0,\omega)$, $\varpi(0,\omega)_{(\beta,\varepsilon),j}=[\varepsilon=1][j=h]\,\omega_l$, with error $\lambda/Q^{50}$, closeness $10\pi$ and exceptional measure $Q^{10}\mu$,
 \[
 \begin{gathered}
 \log q\cdot\operatorname{dist}(p_r,\Lambda_q)\le J\Bigl(\|\bar x\|+\frac{\lambda}{Q^{10}}\Bigr),\\
 \log q\cdot b(v;\Lambda_q)+J\langle\bar v,\bar x\rangle-\frac{\lambda}{Q^{10}}J\|\bar v\|\le\log q\cdot b(v;p_r)\quad(v\in\mathfrak F^{\rm st}\ \text{simple});
 \end{gathered}
 \]
 \item if $c\in\Z^{\iota\times\mathcal C}$, $|c_{l,I}|\le q^{\epsilon_l}e^{J/Q^{12}}$ and $c_l=0$ whenever $\omega_l\ne\tau_l$, then $\log q\cdot\operatorname{dist}(g(c)p_r,p_r)\le\lambda J/Q^{10}$.
 \end{enumerate}
\end{enumerate}
\end{proposition}
\begin{proof}Proved in \S\ref{c0:sss:q} (Proposition~\ref{c0:prop:qchar0}). The hypotheses of Proposition~\ref{c0:prop:qchar0} hold for $n\ge1$ and $J\ge Q_m\delta_F(E_n)$ as in Lemma~\ref{ea:lem:params}: (E0), including (Deg), by Proposition~\ref{c0:prop:model}(2) and Lemma~\ref{c0:lem:Deg}; (Cl1)--(Cl4), i.e.\ (Cls) of Lemma~\ref{rp:lem:calc}, by Lemmas~\ref{c0:lem:cls} and~\ref{c0:lem:cl24}; (R2) and (R4) for $\xi_P$ by Proposition~\ref{rp:prop:realization}; (N) for every prime $P$ in place of $q$ (the hypothesis of Proposition~\ref{c0:inp:interp}) by Proposition~\ref{bt:prop:nu} and Remark~\ref{bt:rem:anyprime}, the hypotheses of Proposition~\ref{c0:inp:realcalc} being the standing choices of Lemmas~\ref{ea:lem:params} and~\ref{c0:lem:rhoD}. None of these uses Proposition~\ref{inp:qchar0} (the order of proof after Proposition~\ref{inp:engchar0}).\end{proof}
In (Q2)--(Q6) the closeness of (vii) is a bound for a probability of disagreement; the notion ``$\pi$-close'' defined before Lemma~\ref{inp:engtransfer} is closeness $90\pi$ in this sense. Proposition~\ref{inp:engchar0} and Lemma~\ref{inp:liouville} use (Q1)--(Q6) through $\varphi_v(S)=\log q\cdot b(S_q;g(c_v)\Lambda_q)$.

In \S\ref{c0:sss:q}, Proposition~\ref{inp:qchar0} is derived from an auxiliary system and an admissible pair $(q,m)$ (Proposition~\ref{c0:prop:qchar0}): the bounds for $\epsilon_l$ and (Q1)--(Q6) are proved there (Lemmas~\ref{c0:lem:eps}, \ref{c0:lem:Q1}, \ref{c0:lem:Q2}, \ref{c0:lem:Q3}, \ref{c0:lem:Q4}, \ref{c0:lem:Q5}, \ref{c0:lem:Q6a}, \ref{c0:lem:Q6b}), and the auxiliary system and $q$ are constructed there (Proposition~\ref{c0:inp:frame}) from Lemma~\ref{c0:inp:single}, Propositions~\ref{c0:inp:pencil} and~\ref{c0:inp:realcalc} and the homogeneity (H0)--(H2) of Proposition~\ref{c0:prop:model}; (Q0) holds by definition of $\varphi_v$ there.

\begin{remark}\label{rem:degmodel}
Let $L$ be a lattice in a Euclidean space $\mathcal V_\R$, and for a subspace $S$ put $L_S=L\cap S$ and $\deg S=-\log\operatorname{covol}(L_S)$. Then for rational subspaces $S,T$, i.e.\ with $L_S$ of full rank in $S$ and $L_T$ of full rank in $T$ (with $\operatorname{covol}$ computed in $S$, $T$, etc.),
\[
 \deg S+\deg T+\log\,[L_{S+T}:L_S+L_T]\le\deg(S+T)+\deg(S\cap T),
\]
and $\log[L_{S+T}:L_S+L_T]=\sum_\ell\log\ell\cdot\operatorname{length}_{\Z_\ell}\bigl((L_{S+T}/(L_S+L_T))\otimes\Z_\ell\bigr)$. This is (Deg) with $c_0=0$, for unnormalized lengths. Proof: the kernel of $L_S+L_T\to(S+T)/S$ is $L_S+(L_T\cap S)=L_S$, so $\operatorname{covol}(L_S+L_T)=\operatorname{covol}(L_S)\operatorname{covol}(\pi(L_T))$, with $\pi$ the orthogonal projection onto $S^\perp$.

Let $W=(S\cap T)^\perp\cap T$ and $\pi_W$ the orthogonal projection onto $W$. Then $\pi(L_T)=\pi(\pi_W(L_T))$, $\pi|_W$ is injective and does not increase lengths, and $\operatorname{covol}(\pi_W(L_T))=\operatorname{covol}(L_T)/\operatorname{covol}(L_{S\cap T})$. Hence
\[
 \operatorname{covol}(L_{S+T})\,[L_{S+T}:L_S+L_T]=\operatorname{covol}(L_S+L_T)\le\frac{\operatorname{covol}(L_S)\operatorname{covol}(L_T)}{\operatorname{covol}(L_{S\cap T})}.
\]
Take $-\log$.
\end{remark}

\begin{lemma}\label{lem:L5}
(L1) and (L5) hold, provided $\sigma J\ge4800m^6$.
\end{lemma}

\begin{proof}
(L1) is Lemma~\ref{lem:formalaxioms}(1). Let $S=[\mathsf x]$, $S'=[\mathsf x']$; then $S,S'\in\mathfrak L^{\rm st}$ (Proposition~\ref{inp:engchar0}). By (Fin) of Proposition~\ref{inp:engchar0} the sums are finite, and by \eqref{eq:iotaDelta},
\[
 \sigma J\iota_0(S,S')=\sum_\ell\log\ell\cdot D_\ell(S,S')-\log q\cdot D_q(S,S').
\]
Adding (Deg) and (Pos) of Proposition~\ref{inp:engchar0},
\[
 \sigma J\bigl(\Psi_v(S)+\Psi_v(S')+\iota_0(S,S')\bigr)\le\sigma J\bigl(\Psi_v(S\vee S')+\Psi_v(S\wedge S')\bigr)+c_0+c_1,
\]
and $(c_0+c_1)/(\sigma J)\le4/(4800m^6)=\varepsilon$.
\end{proof}

\begin{lemma}\label{lem:L8}
Let $\sigma,J>0$, $0\le X\le1$, $\nu_0\ge0$, $g\ge0$, $\Lambda\ge0$ and $G\in\N$ with $g\sigma\le G+1$. Let $a,\Delta_0,\iota_1,\Gamma,\Psi_1,\Psi_2,e,e',\varepsilon$ be reals with
\begin{align*}
 &G(\nu_0-\Lambda)\le a, &&aX-\Delta_0\le\iota_1, &&\iota_1\le\Gamma\sigma JX-\Psi_1-\Psi_2+e,\\
 &G\Lambda+\nu_0\le e', &&e+e'\le\varepsilon\sigma J .
\end{align*}
Then
\[
 \Bigl(\frac{\nu_0}Jg-\Gamma\Bigr)X\le\frac{\Delta_0-\Psi_1-\Psi_2}{\sigma J}+\varepsilon .
\]
\end{lemma}

\begin{proof}
Since $\nu_0X\ge0$ and $g\sigma\le G+1$,
\[
 \nu_0g\sigma X\le\nu_0(G+1)X=G(\nu_0-\Lambda)X+(G\Lambda+\nu_0)X\le aX+e'\le\Delta_0+\iota_1+e',
\]
using $0\le X\le1$ and $G\Lambda+\nu_0\ge0$. With the third hypothesis,
\[
 \nu_0g\sigma X-\Gamma\sigma JX\le\Delta_0-\Psi_1-\Psi_2+e+e'\le\Delta_0-\Psi_1-\Psi_2+\varepsilon\sigma J .
\]
Divide by $\sigma J>0$.
\end{proof}

The last axiom (L8) rests on a Liouville-type inequality at the auxiliary prime $q$. It is not a product formula argument: it is a linear combination of the submodularity of $\deg+\varphi$ at a suitable point $p_r$ of the building, of upper and lower bounds for $\deg+\log q\cdot b(\,\cdot\,;p_r)$ by the inner product with the filtration $x_r$ that realizes the weight of the degree atom, and of the position of $[\mathsf x]$, $[\mathsf x']$ relative to the steps of $x_r$.

We first fix the notions used, then collect the properties of the filtrations and of the building at $q$ in Proposition~\ref{prop:liouvillebt}, proved in \S\ref{ss:building}, prove the realization of the degree atom (Proposition~\ref{prop:degatom}) with the reduction of box sums (Lemma~\ref{inp:liouvillebt}), and prove the inequality (Lemma~\ref{inp:liouville}) from these and Proposition~\ref{inp:qchar0}.

\emph{Notation.} In addition to (i)--(iii) above (see \S\ref{ss:building} for the definitions): every $y\in\mathfrak F$ has steps $y_{\ge a}$ $(a\in\R)$, decreasing in $a$, and a mean $\operatorname{m}(y)\in\R$, with $\bar y$ the shift of $y$ by $-\operatorname{m}(y)$. For $T\in\mathfrak L$ the filtration $\mathbf 1_T\in\mathfrak F$ has steps
\[
 (\mathbf 1_T)_{\ge a}=\mathcal V\ (a\le0),\qquad(\mathbf 1_T)_{\ge a}=T\ (0<a\le1),\qquad(\mathbf 1_T)_{\ge a}=0\ (a>1).
\]
The group $\mathcal G$ acts on $\mathfrak L$ by lattice automorphisms ((G) of Proposition~\ref{bt:inp:building}, proved in Proposition~\ref{bt:prop:building}); $\mathfrak L^{\rm st}$ is the sublattice of Proposition~\ref{inp:engchar0}. For $n\in X_q$, $T\in\mathfrak L$ and simple $y\in\mathfrak F$ with steps in $\mathfrak L$ put (Definition~\ref{bt:def:degfilt})
\[
 \Phi_n(T)=\deg T+\log q\cdot b(T_q;n),\qquad \tilde\Phi_n(y)=\deg y-\log q\cdot b(y;n),
\]
so that, by (Q0) of Proposition~\ref{inp:qchar0} ($c_\ast=0$), $\sigma J\,\Psi_v(T)=\Phi_{g(c_v)\Lambda_q}(T)$ and, as $g(0)=1$, $\sigma J\,\Psi_\ast(T)=\Phi_{\Lambda_q}(T)$. For a stage $r$ write $\omega=\omega_r$, $\Gamma_r=\gamma_rN_{\mathfrak s}$ and $g_r=g(c_{z_r})$.

\begin{lemma}[Reduction of box sums]\label{inp:liouvillebt}
Assume (E0) of Proposition~\ref{inp:engchar0}, so that Proposition~\ref{rp:inp:model} applies, with $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD}. Let $R\ge1$ be an integer, $y,y'\in\mathfrak F^{\rm st}$ $R$-bounded (Definition~\ref{bt:def:filt}) and $\theta>0$. Then
\[
 \operatorname{dist}\bigl((y\boxplus y')_P,\ y_P\boxplus y'_P\bigr)\le\theta\qquad\text{holds on $\mathcal S$ outside}\quad\frac{16R}{\theta^2}\bigl(\deg y+\deg y'+8R(4R+1)\bigr).
\]
In particular, if $y$ is $(\rho_*,D_0)$-bounded and $y'=k\mathbf 1_T$ with $1\le k\le\rho_*$, $T\in\mathfrak L^{\rm st}$ and $-\deg T\le Q^9D_0$, then $\operatorname{dist}((y\boxplus y')_P,y_P\boxplus y'_P)\le Q^{-60}$ holds on $\mathcal S$ outside $\mu$.
\end{lemma}

Here $y\boxplus y'$ is the sum of step-finite points of \S\ref{rp:sss:points} and $y_P\boxplus y'_P$ the sum of Definition~\ref{rp:def:boxplus}. Lemma~\ref{inp:liouvillebt} is proved in \S\ref{bt:sss:boxred} from (Deg), Lemma~\ref{c0:lem:locdef} and Lemma~\ref{lem:pairs}(2); the special case uses $Q^{130}\rho_*^2D_0\le\mu$ from Lemma~\ref{c0:lem:rhoD}.

\subsection{Degree atoms and filtrations}\label{nf:heading62}
We express the contribution of a degree atom in terms of its filtration. We use the notation of \S\ref{nf:heading61}.

\begin{proposition}[The degree atom]\label{prop:degatom}
Let (Rep) be given by Proposition~\ref{c0:prop:rep} and $\varphi_v$ by (Q0) of Proposition~\ref{inp:qchar0}. For a stage $r$ put $x_r=x(0,\omega_r)$ and $k_r=l(0,\omega_r,\Gamma_r)$. Then there is $y_r\in\mathfrak F$ such that:
\begin{enumerate}
\item[(E)] $x_r$ is realized by $Z^0$ at the weight $\varpi(0,\omega_r)$ with error $\lambda/Q^{50}$, closeness $10\pi$ and exceptional measure $Q^{10}\mu$; the step $\langle\mathrm C(\omega_r,\gamma_r)\rangle$ of (L8) is $(x_r)_{\ge k_r}$ and $\Gamma_r\sigma\le k_r\le\Gamma_r\sigma+2\lambda/Q^4$; $\operatorname{dist}(g_rx_r,x_r)\le2\lambda/Q^{60}+1$; $\operatorname{dist}(x_r,y_r)\le\lambda/Q^{10}$, and $S\le(y_r)_{\ge0}$ for every $S\in\mathfrak L$ below every coordinate step of weight one.
\item[(U1)] $x_r$ has all steps in $\mathfrak L^{\rm st}$ and is $R$-bounded (Definition~\ref{bt:def:filt}) for $R=\rho_*$, $8R\le J/Q^{60}$, and $\|\bar x_r\|\le Q\lambda$.
\item[(U2)] $\deg x_r-\log q\cdot b(x_r;\Lambda_q)\le2\lambda^2J/Q^9$.
\item[(U3)] For $k=\lceil\lambda/Q^4\rceil$, all $\mathsf x,\mathsf x'$ as in (L8) and $T\in\{[\mathsf x]\vee[\mathsf x'],[\mathsf x]\wedge[\mathsf x']\}$, the filtration $x_r\boxplus k\mathbf 1_T$ satisfies the hypotheses of (Q2) with an error $e\le\lambda/Q^{60}+k/Q^{15}+Q^{-60}$.
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:degatom} is proved in \S\ref{bt:sss:E}: (E) collects the realization of the degree atom, the displacement of $x_r$ by $g_r$ and a point $y_r$ adapted to the coordinate steps, and (U1)--(U3) the size of $x_r$, the bound at $\Lambda_q$ for $x_r$, and the approximation of $x_r\boxplus k\mathbf 1_T$ that makes (Q2) applicable; Lemma~\ref{inp:liouvillebt} enters only (U3).

\begin{proposition}[Filtrations and the building at $q$]\label{prop:liouvillebt}
The following hold.
\begin{enumerate}
\item[(F1)] $\langle\bar y,\bar y'\rangle=\langle y,y'\rangle-\operatorname{m}(y)\operatorname{m}(y')$ and $\operatorname{m}(\mathbf 1_T)=\lambda(T)$; $\|\mathbf 1_T\|\le1$ and $\|\bar{\mathbf 1}_T\|\le1$.
\item[(F2)] Let $K\le T$ in $\mathfrak L$, $x\in\mathfrak F$, $c\in\R$. If $T\wedge x_{\ge c}\le K$, then $\langle\mathbf 1_T,x\rangle-\langle\mathbf 1_K,x\rangle\le c\,(\lambda(T)-\lambda(K))$. If $T\le x_{\ge c}$, then $\langle\mathbf 1_T,x\rangle-\langle\mathbf 1_K,x\rangle\ge c\,(\lambda(T)-\lambda(K))$.
\item[(F3)] $\langle\mathbf 1_T,x\rangle-\langle\mathbf 1_T,x'\rangle\le\operatorname{dist}(x,x')$ for $T\in\mathfrak L$ and $x,x'\in\mathfrak F$.
\item[(F4)] For $h\in\mathcal G$: $\lambda(hT)=\lambda(T)$, $h\mathbf 1_T=\mathbf 1_{hT}$, $\langle hy,hy'\rangle=\langle y,y'\rangle$, $\operatorname{m}(hy)=\operatorname{m}(y)$, $\lambda_q(hn)=\lambda_q(n)$; and for $T\in\mathfrak L^{\rm st}$, $hT\in\mathfrak L^{\rm st}$ and $\Phi_{hn}(hT)=\Phi_n(T)$.
\item[(B1)] If $\lambda_q(n)=\lambda_q(n')=0$, then $|\Phi_n(T)-\Phi_{n'}(T)|\le\log q\cdot\operatorname{dist}(n,n')$.
\item[(B2)] If $\lambda_q(n)=0$, then for $S,K\in\mathfrak L^{\rm st}$
\[
 \Phi_n(S)+\Phi_n(K)+\sigma J\,\iota_0(S,K)\le\Phi_n(S\vee K)+\Phi_n(S\wedge K)+4 .
\]
\item[(U)] Let $r$ be a stage and $p\in X_q$ with $\lambda_q(p)=0$ satisfying the conclusion of (Q6)(a) for $x=x_r$ (in place of $p_r$). Then for all $\mathsf x,\mathsf x'$ as in (L8) and $T\in\{[\mathsf x]\vee[\mathsf x'],[\mathsf x]\wedge[\mathsf x']\}$,
\[
 \Phi_p(T)\le J\langle\bar{\mathbf 1}_T,\bar x_r\rangle+\frac{\lambda}{Q^3}J .
\]
\end{enumerate}
Moreover $b(T_q;n)=b(\mathbf 1_T;n)$ and $\deg\mathbf 1_T=-\deg T$, so that (Q6)(a) applies to $v=\mathbf 1_T$.
\end{proposition}

\begin{proof}
(F1)--(F3) are Proposition~\ref{bt:prop:F}; (F4) and (B1) are Proposition~\ref{bt:prop:F4}; (B2) is Proposition~\ref{bt:prop:B2}, which uses (Deg) of Proposition~\ref{inp:engchar0} and the local index inequality (X3) of Proposition~\ref{bt:inp:building}; (U) is Proposition~\ref{bt:prop:U}. The last assertion is Lemma~\ref{bt:lem:bprops}(3).
\end{proof}

\begin{lemma}\label{lem:liouvillecore}
Assume (F1)--(F4), (B1), (B2). Let $S,K\in\mathfrak L^{\rm st}$, $x,x'\in\mathfrak F$, $c\in\R$, $J\ge0$, $n_0,p\in X_q$ with $\lambda_q(p)=0$, $g\in\mathcal G$ and $e_U,e_L,e_g\in\R$ with
\begin{enumerate}
\item[(a)] $(S\vee K)\wedge x_{\ge c}\le K$ and $S\le x'_{\ge0}$;
\item[(b)] $\Phi_p(T)\le J\langle\bar{\mathbf 1}_T,\bar x\rangle+e_U$ for $T\in\{S\vee K,S\wedge K\}$;
\item[(c)] $\Phi_{n_0}(T)+J\langle\bar{\mathbf 1}_T,\bar x\rangle-e_L\le\Phi_p(T)$ for $T\in\{K,g^{-1}S\}$;
\item[(d)] $\log q\cdot\operatorname{dist}(gp,p)\le e_g$.
\end{enumerate}
Then
\[
 \sigma J\,\iota_0(S,K)\le Jc\operatorname{rel}(S,K)-\Phi_{gn_0}(S)-\Phi_{n_0}(K)+4+2e_U+2e_L+e_g+J\bigl(\operatorname{dist}(gx,x)+2\operatorname{dist}(x,x')\bigr).
\]
\end{lemma}

\begin{proof}
By (B2) at $p$ and (b),
\begin{equation}\label{eq:liou1}
 \sigma J\,\iota_0(S,K)\le J\bigl(\langle\bar{\mathbf 1}_{S\vee K},\bar x\rangle+\langle\bar{\mathbf 1}_{S\wedge K},\bar x\rangle\bigr)+2e_U+4-\Phi_p(S)-\Phi_p(K).
\end{equation}
By (F4),
\[
 \begin{gathered}
 g^{-1}S\in\mathfrak L^{\rm st},\qquad \lambda_q(gp)=0,\qquad \Phi_{gp}(S)=\Phi_p(g^{-1}S),\\
 \Phi_{gn_0}(S)=\Phi_{n_0}(g^{-1}S).
 \end{gathered}
\]
Hence, by (B1), (d) and (c),
\[
 \Phi_p(S)\ge\Phi_{gp}(S)-e_g=\Phi_p(g^{-1}S)-e_g\ge\Phi_{gn_0}(S)+J\langle\bar{\mathbf 1}_{g^{-1}S},\bar x\rangle-e_L-e_g,
\]
and by (c), $\Phi_p(K)\ge\Phi_{n_0}(K)+J\langle\bar{\mathbf 1}_K,\bar x\rangle-e_L$. Inserting both in \eqref{eq:liou1},
\[
 \sigma J\,\iota_0(S,K)\le J\Sigma-\Phi_{gn_0}(S)-\Phi_{n_0}(K)+4+2e_U+2e_L+e_g,
\]
\[
 \Sigma=\langle\bar{\mathbf 1}_{S\vee K},\bar x\rangle+\langle\bar{\mathbf 1}_{S\wedge K},\bar x\rangle-\langle\bar{\mathbf 1}_K,\bar x\rangle-\langle\bar{\mathbf 1}_{g^{-1}S},\bar x\rangle,
\]
using $J\ge0$. By (F1) and (F4), $\langle\bar{\mathbf 1}_T,\bar x\rangle=\langle\mathbf 1_T,x\rangle-\lambda(T)\operatorname{m}(x)$ and $\langle\mathbf 1_{g^{-1}S},x\rangle=\langle\mathbf 1_S,gx\rangle$, $\lambda(g^{-1}S)=\lambda(S)$. Since $\lambda(S\vee K)+\lambda(S\wedge K)=\lambda(S)+\lambda(K)$, the terms with $\operatorname{m}(x)$ cancel:
\[
 \Sigma=\bigl[\langle\mathbf 1_{S\vee K},x\rangle-\langle\mathbf 1_K,x\rangle\bigr]+\bigl[\langle\mathbf 1_{S\wedge K},x\rangle-\langle\mathbf 1_S,gx\rangle\bigr].
\]
First bracket: $K\le S\vee K$ and (a), so by (F2), it is $\le c\,(\lambda(S\vee K)-\lambda(K))=c\operatorname{rel}(S,K)$, by modularity. Second bracket:
\[
 \begin{aligned}
 \langle\mathbf 1_{S\wedge K},x\rangle-\langle\mathbf 1_S,gx\rangle={}&\bigl[\langle\mathbf 1_{S\wedge K},x\rangle-\langle\mathbf 1_{S\wedge K},x'\rangle\bigr]-\bigl[\langle\mathbf 1_S,x'\rangle-\langle\mathbf 1_{S\wedge K},x'\rangle\bigr]\\
 &+\bigl[\langle\mathbf 1_S,x'\rangle-\langle\mathbf 1_S,x\rangle\bigr]+\bigl[\langle\mathbf 1_S,x\rangle-\langle\mathbf 1_S,gx\rangle\bigr]\\
 \le{}&\operatorname{dist}(x,x')-0+\operatorname{dist}(x,x')+\operatorname{dist}(gx,x),
 \end{aligned}
\]
by (F3) (with $\operatorname{dist}(x',x)=\operatorname{dist}(x,x')$), and by (F2) with $c=0$ for $S\wedge K\le S\le x'_{\ge0}$. Hence $\Sigma\le c\operatorname{rel}(S,K)+\operatorname{dist}(gx,x)+2\operatorname{dist}(x,x')$; multiply by $J\ge0$.
\end{proof}

\begin{lemma}[Liouville inequality]\label{inp:liouville}
For every stage $r$ (with or without marked entry) and all $\mathsf x,\mathsf x'$ as in (L8), with $X=\operatorname{rel}([\mathsf x],[\mathsf x'])$,
\[
 \sigma J\,\iota_0([\mathsf x],[\mathsf x'])\le\gamma_rN_{\mathfrak s}\sigma J\,X-\sigma J\,\Psi_{z_r}([\mathsf x])-\sigma J\,\Psi_\ast([\mathsf x'])+e,\qquad e\le\frac{\lambda}{Q^2}J\le\frac{\sigma J}{2400m^6}.
\]
\end{lemma}

\begin{proof}
Let $x_r,k_r,y_r$ be as in Proposition~\ref{prop:degatom}, and $p_r$ as in (Q6) for $\omega=\omega_r$; (Q6) applies by (E). By Proposition~\ref{prop:liouvillebt}, (F1)--(F4), (B1), (B2) and (U) hold. By (Q6)(a) with $v=\mathbf 1_T$, adding $\deg T$ and using $b(\mathbf 1_T;n)=b(T_q;n)$ and $\|\bar{\mathbf 1}_T\|\le1$ (F1),
\[
 \Phi_{\Lambda_q}(T)+J\langle\bar{\mathbf 1}_T,\bar x_r\rangle-\frac{\lambda}{Q^{10}}J\le\Phi_{p_r}(T)\qquad(T\in\mathfrak L^{\rm st}),
\]
and by (Q6)(b), $\log q\cdot\operatorname{dist}(g_rp_r,p_r)\le\lambda J/Q^{10}$. Here (Q6)(b) applies to $c=c_{z_r}$: by Lemma~\ref{lem:engnum}, $|c_{z_r,l,I}|\le q^{\epsilon_l}e^{J/Q^{12}}$; and if $\omega_r(l)\ne\tau_l$, then $\omega_r(l)=0$ and $y_{z_r,l}=0$ by Definition~\ref{def:admissibleye}, so $c_{z_r,l}=0$ by Lemma~\ref{lem:engnum}. Apply Lemma~\ref{lem:liouvillecore} with
\[
 S=[\mathsf x],\ K=[\mathsf x'],\ x=x_r,\ x'=y_r,\ c=k_r,\ n_0=\Lambda_q,\ p=p_r,\ g=g_r,\ e_U=\frac{\lambda}{Q^3}J,\ e_L=e_g=\frac{\lambda}{Q^{10}}J .
\]
By Lemmas~\ref{c0:lem:At} and~\ref{c0:lem:cls}, $S,K\in\mathfrak L^{\rm st}$. Hypothesis (a): $(S\vee K)\wedge(x_r)_{\ge k_r}=([\mathsf x]\vee[\mathsf x'])\wedge\langle\mathrm C(\omega_r,\gamma_r)\rangle\le[\mathsf x']$ by (L8) and (E); $[\mathsf x]$ is below every coordinate step of weight one, so $S\le(y_r)_{\ge0}$ by (E). (b) is (U) for $p=p_r$, which satisfies the conclusion of (Q6)(a) for $x=x_r$ by (E). (c) and (d) are the two displays above.

Since $\sigma J\Psi_{z_r}=\Phi_{g_r\Lambda_q}$ and $\sigma J\Psi_\ast=\Phi_{\Lambda_q}$ by (Q0), Lemma~\ref{lem:liouvillecore} and (E) give the assertion with
\[
 e=Jk_rX-\Gamma_r\sigma JX+4+\frac{2\lambda J}{Q^3}+\frac{3\lambda J}{Q^{10}}+J\Bigl(\frac{2\lambda}{Q^{60}}+1+\frac{2\lambda}{Q^{10}}\Bigr).
\]
As $0\le X\le1$, $J\ge0$ and $k_r\le\Gamma_r\sigma+2\lambda/Q^4$, $Jk_rX-\Gamma_r\sigma JX\le2\lambda J/Q^4$. By Proposition~\ref{inp:engparams}, $\lambda\ge Q^{60}$; with $J\ge Q_m\delta_F(E_n)\ge1$ (as $Q_m\ge1$ and $\delta_F(E_n)\ge1$), $4+J\le5\lambda J/Q^{60}$. Hence, as $Q\ge100$,
\[
 e\le\lambda J\Bigl(\frac2{Q^3}+\frac2{Q^4}+\frac5{Q^{10}}+\frac7{Q^{60}}\Bigr)\le\frac{\lambda}{Q^2}J .
\]
Finally $Q^2=10^4m^6$ and $\lambda\le\frac{100}{57}\sigma$, so $\frac{\lambda}{Q^2}\le\frac{\sigma}{5700m^6}\le\frac{\sigma}{2400m^6}$.
\end{proof}

\begin{proposition}\label{prop:char0datum}
The data of Proposition~\ref{inp:engchar0}, with $\iota_0$ and $\Delta_{r,f}$ from \eqref{eq:iotaDelta}, form a length datum of type $(\mathcal T,\mathfrak s,m,\nu(y)/J,35m^3,1/(1200m^6))$.
\end{proposition}

\begin{proof}
Write $d_f=\nu(y_{z_r,\varpi_f})/J$ for a marked entry $f$ of a stage $r$, and $u=u_{r,f}$.

(L1) and (L3) are Lemma~\ref{lem:formalaxioms}(1),(3). (L4), (L6), (L7) are (Bd) of Proposition~\ref{inp:engchar0}. (L5) is Lemma~\ref{lem:L5}, since $\sigma J\ge\frac{57}{100}Q^{60}J\ge4800m^6$ by Proposition~\ref{inp:engparams}.

(L2) By Lemma~\ref{lem:formalaxioms}(2) and \eqref{eq:nuh},
\[
 \nu(u)=G_f\nu(y_{z_r,\varpi_f})\le g_fN_{\mathfrak s}\sigma\cdot Jd_f,
\]
hence $\Delta_{r,f}(A,A')\le d_fg_fN_{\mathfrak s}\operatorname{rel}(A,A')$; the triangle inequality is Lemma~\ref{lem:formalaxioms}(2).

(L8) Let $\mathsf x,\mathsf x'$ be as in (L8) and
\[
 X=\operatorname{rel}([\mathsf x],[\mathsf x'])\in[0,1].
\]
Apply Lemma~\ref{lem:L8} with
\begin{gather*}
 \nu_0=\nu(y_{z_r,\varpi_f}),\quad g=g_fN_{\mathfrak s},\quad G=G_f,\quad\Gamma=\gamma_rN_{\mathfrak s},\quad a=a_u,\quad \Lambda\ \text{as in Proposition~\ref{inp:engparams}},\\
 \Delta_0=\sigma J\Delta_{r,f}([\mathsf x],[\mathsf x']),\quad\iota_1=\sigma J\iota_0([\mathsf x],[\mathsf x']),\\
 \Psi_1=\sigma J\Psi_{z_r}([\mathsf x]),\quad\Psi_2=\sigma J\Psi_\ast([\mathsf x']),\quad e'=\frac J2+\frac{Q\sigma J}{Q^{60}} .
\end{gather*}
The hypotheses: $g\sigma\le G+1$ by definition of $G_f$. $G(\nu_0-\Lambda)\le a_u$ is the inequality of Proposition~\ref{inp:engq} for $y_{z_r,\varpi_f}\mid M$ in place of $u$ and $G=G_f$, since $a_u=\nu(y_{z_r,\varpi_f}^{G_f})-\frac1dv_q(N_{F/\Q}y_{z_r,\varpi_f}^{G_f})\log q$. $a_uX-\Delta_0\le\iota_1$ is Lemma~\ref{lem:formalaxioms}(4).

The third hypothesis is Lemma~\ref{inp:liouville}. Next, $\nu_0\le J/2$ by admissibility ($2\nu(y_{z_r,\varpi_f})\le(\tau_{\varpi_f}-\frac1k)J$), and $G\Lambda\le g_fN_{\mathfrak s}\sigma J/Q^{60}\le Q\sigma J/Q^{60}$, by $\Lambda\le J/Q^{60}$ and since $g_fN_{\mathfrak s}\le Q$ for $(\mathcal T,\mathfrak s)\models m$. Finally, by Proposition~\ref{inp:engparams}, $\sigma\ge\frac{57}{100}Q^{60}$, so
\[
 e+e'\le\frac{\sigma J}{2400m^6}+\frac{J}2+\frac{Q\sigma J}{Q^{60}}\le\frac{\sigma J}{2400m^6}+\frac{\sigma J}{Q^{59}}+\frac{\sigma J}{Q^{59}}\le\frac{\sigma J}{1200m^6},
\]
as $Q^{59}\ge4800m^6$. Lemma~\ref{lem:L8} gives (L8), since $\frac{\nu_0}Jg=d_fg_fN_{\mathfrak s}$. For a stage without marked entry, (L8) reads $-\gamma_rN_{\mathfrak s}X\le-\Psi_{z_r}([\mathsf x])-\Psi_\ast([\mathsf x'])+\varepsilon$; it follows from Lemma~\ref{inp:liouville} divided by $\sigma J$, since $\iota_0\ge0$ and $e\le\varepsilon\sigma J$.
\end{proof}

By Proposition~\ref{rp:inp:model} of \S\ref{ss:redp}, for a pair $(P,\tau)\in\mathcal S$ there is a reduction $A\mapsto A_P$ from $\mathfrak L$ to the lattice of subspaces of the space of the realization modulo $P^n$, preserving normalized dimension:
\begin{equation}\label{eq:reddim}
 \lambda(A_P)=\lambda(A).
\end{equation}
A family $\mathcal Z$ of random coordinates modulo $P^n$ is \emph{$\pi$-close} to the characteristic zero coordinates if it is jointly uniform and differs from their reduction on a set of probability at most $90\pi$.

On a lattice with a monotone modular function $\lambda$ put
\[
 \mathrm d(A,B)=\lambda(A\vee B)-\lambda(A\wedge B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A).
\]

\begin{lemma}\label{lem:symdist}
For all $A,A',B,B',C$:
\begin{enumerate}
\item $|\lambda(A)-\lambda(B)|\le\mathrm d(A,B)$ and $\mathrm d(A,C)\le\mathrm d(A,B)+\mathrm d(B,C)$;
\item $\mathrm d(A\vee A',B\vee B')\le\mathrm d(A,B)+\mathrm d(A',B')$ and $\mathrm d(A\wedge A',B\wedge B')\le\mathrm d(A,B)+\mathrm d(A',B')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\lambda(A\wedge B)\le\lambda(A),\lambda(B)\le\lambda(A\vee B)$. The triangle inequality follows from that for $\operatorname{rel}$ in \eqref{eq:relrules}, applied to $\operatorname{rel}(A,C)$ and $\operatorname{rel}(C,A)$.

(2) First let $A'=B'=C$. For $Y\le X$ and any $Z$, modularity gives
\[
 \lambda(X\vee Z)-\lambda(Y\vee Z)=\lambda(X)-\lambda\bigl(X\wedge(Y\vee Z)\bigr)\le\lambda(X)-\lambda(Y).
\]
With $X=A\vee B$, $Y=A\wedge B$, $Z=C$, and $(A\vee C)\wedge(B\vee C)\ge(A\wedge B)\vee C$,
\[
 \mathrm d(A\vee C,B\vee C)\le\lambda(A\vee B\vee C)-\lambda\bigl((A\wedge B)\vee C\bigr)\le\mathrm d(A,B).
\]
In general, by (1), $\mathrm d(A\vee A',B\vee B')\le\mathrm d(A\vee A',B\vee A')+\mathrm d(B\vee A',B\vee B')\le\mathrm d(A,B)+\mathrm d(A',B')$. The assertion for $\wedge$ is the same assertion in the dual lattice, with the modular monotone function $-\lambda$ for the reversed order, which has the same $\mathrm d$.
\end{proof}

\subsection{Transfer and local defects}\label{nf:heading63}
We compare the local defects before and after transfer. We use the notation of \S\ref{sssec:engine}.

\begin{lemma}[Transfer for atoms]\label{inp:engtransfer}
Let $\mathsf a$ be an atom of a lifted test expression of $\mathcal X(\mathcal T,\mathfrak s)$. Then the following holds on $\mathcal S$ outside $3\mu$: for every $\pi$-close $\mathcal Z$ modulo $P^n$,
\[
 \mathrm d\bigl([\mathsf a]_P,\ \mathcal R(P,\mathcal Z)(\mathsf a;\tau(c))\bigr)\le\frac5{Q^4},
\]
where $\mathcal R(P,\mathcal Z)(\mathsf a;\tau(c))$ is the subspace realizing $\mathsf a$ at the points $\tau(c)$, in the realization $\mathcal R(P,\mathcal Z)=(\mathcal Z,w_P,\xi_P)$ at the scale $\sigma$ built from $\mathcal Z$, with $w_P=\tau(w^0)$ and the functor $\xi_P$ of Proposition~\ref{rp:prop:realization}. The matrix $w_P$ is nondegenerate, so that $\mathcal R(P,\mathcal Z)$ is a realization in the sense of \S\ref{sssec:engine}.
\end{lemma}

\begin{proof}
This is Corollary~\ref{rp:cor:transfer} (from Propositions~\ref{inp:monbasis}, \ref{inp:engchar0}, \ref{inp:qchar0}, \ref{rp:inp:realization}, \ref{rp:inp:model} and (G) of Proposition~\ref{bt:inp:building}), with Lemma~\ref{rp:lem:frames}(4) for the nondegeneracy, proved in \S\ref{ss:redp}.
\end{proof}

The proof in \S\ref{ss:redp} has two steps. First, by (Rep) of Proposition~\ref{inp:engchar0}, the value $[\mathsf a]$ is the step of a characteristic zero filtration $x(s,t)$, translated by $g(c_v)$, at an integer threshold $l$ with $|l-b\sigma|\le h=2\lambda/Q^4$, where $b\sigma$ is the threshold of the realized atom.

Second, the generic representation of $x(s,t)$ at the primes of $\mathcal S$, transported to the translated matrix, gives $\mathrm d\le Q^{-32}$ at the threshold $l$, and by the Gaussian law of the realized point the passage from $l$ to $b\sigma$ adds at most $2h/\lambda$: $\mathrm d\le Q^{-32}+4/Q^4\le5/Q^4$.

Let $\mathfrak L_0\subset\mathfrak L$ be the sublattice generated by the values $[\mathsf a]$ of the atoms of the expressions of $\mathcal X(\mathcal T,\mathfrak s)$. The defects $D_P$ are those of Definition~\ref{def:localstr}; $D_P\ge0$, since $\operatorname{rel}_P$ takes values in $[0,\infty]$.

\begin{lemma}[Local defects]\label{inp:localdefect}
Assume (E0) of Proposition~\ref{inp:engchar0}, so that Proposition~\ref{rp:inp:model} applies, with $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD}, and for (a) and (c) also (At) of Proposition~\ref{inp:engchar0}. Then:
\begin{enumerate}
\item[(a)] $\deg T\le0$ for every $T\in\mathfrak L_0$;
\item[(b)] for all $T,T'\in\mathfrak L_0$ and every prime $P$, the sums over the $\tau$ with $(P,\tau)\in\mathcal S$ satisfy
\[
 \sum_{\tau}\mathrm d\bigl((T\vee T')_P,T_P\vee T'_P\bigr)\le d\,D_P(T,T'),\qquad \sum_\tau\mathrm d\bigl((T\wedge T')_P,T_P\wedge T'_P\bigr)\le d\,D_P(T,T');
\]
\item[(c)] $4-\deg[\mathsf a]\le3D_0$, with $D_0$ as in Lemma~\ref{c0:lem:rhoD}, for every atom $\mathsf a$ of an expression of $\mathcal X(\mathcal T,\mathfrak s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is Lemma~\ref{c0:lem:locdef}, proved in \S\ref{ss:char0}, under the same hypotheses: (a) is Lemma~\ref{c0:lem:locdef}(a$'$) and (c) is Lemma~\ref{c0:lem:locdef}(c), both using (At); for (b), $\mathfrak L_0\subseteq\mathfrak L$, and the first inequality of (b) follows from the inclusion $T_P\vee T'_P\subseteq(T\vee T')_P$ in Lemma~\ref{c0:lem:locdef}(b) and the identity $\mathrm d(A,B)=\overline{\operatorname{rel}}_P(A,B)$ for $B\subseteq A$ stated there, and the second inequality from the same lemma together with \eqref{eq:reddim}.
\end{proof}

Part (a) does not follow from (Deg), (Pos): these are lower bounds for $\deg(S\vee S')+\deg(S\wedge S')$ and carry no sign information on $\deg S$ itself. In the model of Definition~\ref{c0:def:char0data}, $\deg=\deg_F$ is the rational degree of a restriction of scalars divided by $2d$, and $\deg_\Q\le0$ on standard objects is one of the linear conditions defining $\deg_\Q$ (Proposition~\ref{c0:prop:degQ}); it is the analogue of $\deg S=-\log\operatorname{covol}(L_S)\le0$ in the model of Remark~\ref{rem:degmodel} when $L$ is integral, since then $\operatorname{covol}(L_S)^2=\det(\langle e_i,e_j\rangle)\in\Z_{\ge1}$ for a basis $(e_i)$ of $L_S$.

Part (b) splits the reduction modulo $P$ according to the homomorphisms $\bar\tau$; part (c) bounds the degree of a step of a characteristic zero filtration. The two Arakelov-type inequalities for $\vee,\wedge$ follow from (a) and (Deg):

\begin{lemma}[Degrees of sums and intersections]\label{lem:degdefect}
Assume (E0) and (At) of Proposition~\ref{inp:engchar0} and the conclusion (a) of Lemma~\ref{inp:localdefect}. For all $T,T'\in\mathfrak L_0$:
\begin{enumerate}
\item $\sum_{P\in\mathcal B}D_P(T,T')\log P\le4-\deg T-\deg T'$ for every finite set $\mathcal B$ of primes;
\item $\deg T+\deg T'-4\le\deg(T\vee T')$ and $\deg T+\deg T'-4\le\deg(T\wedge T')$.
\end{enumerate}
\end{lemma}

\begin{proof}
By (At) of Proposition~\ref{inp:engchar0} (Lemma~\ref{c0:lem:locdef}(a$'$)), $\mathfrak L_0\subseteq\mathfrak L^{\rm st}$. Let $T,T'\in\mathfrak L_0$ and $\Sigma=\sum_\ell\log\ell\cdot D_\ell(T,T')$, finite by (Fin). By \eqref{eq:relrules}, $D_\ell\ge0$, so
\[
 \Sigma\ge0,\qquad \sum_{P\in\mathcal B}D_P(T,T')\log P\le\Sigma .
\]
By (Deg) with $c_0\le4$, and (a) for $T\vee T',T\wedge T'\in\mathfrak L_0$,
\[
 \deg T+\deg T'+\Sigma\le\deg(T\vee T')+\deg(T\wedge T')+4 .
\]
(1) $\Sigma\le4-\deg T-\deg T'+\deg(T\vee T')+\deg(T\wedge T')\le4-\deg T-\deg T'$.

(2) $\deg T+\deg T'-4\le\deg T+\deg T'+\Sigma-4\le\deg(T\vee T')+\deg(T\wedge T')$, and the right side is at most $\deg(T\vee T')$ and at most $\deg(T\wedge T')$, by (a).
\end{proof}

\begin{lemma}[Defect sums]\label{inp:defectsum}
Assume $J\ge Q^{100}$. Let $\mathsf y_1,\mathsf y_2$ be subexpressions of an expression $\mathsf x\in\mathcal X(\mathcal T,\mathfrak s)$, $T=[\mathsf y_1]$, $T'=[\mathsf y_2]$. Put
\[
 g_{T,T'}(P)=D_P(T,T'),\qquad X_{T,T'}=4-\deg T-\deg T' .
\]
Then $g_{T,T'}\ge0$, $X_{T,T'}\le\mu/(2Q^{60})$, for every prime $P$
\[
 \sum_{\tau}\mathrm d\bigl((T\vee T')_P,T_P\vee T'_P\bigr)\le d\,g_{T,T'}(P),\qquad \sum_\tau\mathrm d\bigl((T\wedge T')_P,T_P\wedge T'_P\bigr)\le d\,g_{T,T'}(P),
\]
the sums over the $\tau$ with $(P,\tau)\in\mathcal S$, and $\sum_{P\in\mathcal B}g_{T,T'}(P)\log P\le X_{T,T'}$ for every finite set $\mathcal B$ of primes.
\end{lemma}

\begin{proof}
Every $[\mathsf y]$, $\mathsf y$ a subexpression of $\mathsf x$, lies in $\mathfrak L_0$. All assertions except $X_{T,T'}\le\mu/(2Q^{60})$ are Lemma~\ref{lem:degdefect}(1) and Lemma~\ref{inp:localdefect}(b) (under (E0) and (At) of Proposition~\ref{inp:engchar0}); $g_{T,T'}\ge0$ by \eqref{eq:relrules}. We show by induction on $\mathsf y$
\begin{equation}\label{eq:degprop}
 4-\deg[\mathsf y]\le3|\mathsf y|D_0 .
\end{equation}
For an atom this is Lemma~\ref{inp:localdefect}(c), which applies by (E0) and (At) of Proposition~\ref{inp:engchar0}. For $\mathsf y=\mathsf y'\vee\mathsf y''$ or $\mathsf y'\wedge\mathsf y''$, Lemma~\ref{lem:degdefect}(2) gives $-\deg[\mathsf y]\le4-\deg[\mathsf y']-\deg[\mathsf y'']$, hence
\[
 4-\deg[\mathsf y]\le\bigl(4-\deg[\mathsf y']\bigr)+\bigl(4-\deg[\mathsf y'']\bigr)\le3(|\mathsf y'|+|\mathsf y''|)D_0=3|\mathsf y|D_0 .
\]
By \eqref{eq:degprop},
\[
 |\mathsf y_i|\le|\mathsf x|\le\sum_{\mathsf x'\in\mathcal X}|\mathsf x'|\le100m^3=Q,
\]
and $12Q^{61}D_0\le Q^{80}\rho_*D_0\le\mu$ by (iii) before Proposition~\ref{inp:qchar0} ($\rho_*\ge\lambda\ge1$),
\[
 X_{T,T'}=\bigl(4-\deg T\bigr)+\bigl(4-\deg T'\bigr)-4\le6QD_0\le\frac{\mu}{2Q^{60}} .\qedhere
\]
\end{proof}

\begin{lemma}[Reduction of sums and intersections]\label{inp:redlattice}
Assume $J\ge Q^{100}$. For $T,T'$ as in Lemma~\ref{inp:defectsum}, each of the two properties
\[
 \mathrm d\bigl((T\vee T')_P,\ T_P\vee T'_P\bigr)\le\frac1{Q^{60}},\qquad \mathrm d\bigl((T\wedge T')_P,\ T_P\wedge T'_P\bigr)\le\frac1{Q^{60}}
\]
holds on $\mathcal S$ outside $\mu$.
\end{lemma}

\begin{proof}
By Lemma~\ref{inp:defectsum}, we may apply Lemma~\ref{lem:pairs}(2) with $f(P,\tau)=\mathrm d((T\vee T')_P,T_P\vee T'_P)\ge0$ (respectively with $\wedge$), $g=g_{T,T'}$, $X=X_{T,T'}$ and $\varepsilon=Q^{-60}$: the property $f\le Q^{-60}$ holds outside $2X_{T,T'}Q^{60}\le\mu$.
\end{proof}

\begin{lemma}[Transfer]\label{lem:transferprop}
Assume the conclusions of Lemmas~\ref{inp:engtransfer} and~\ref{inp:localdefect}, \eqref{eq:reddim}, and $J\ge Q^{100}$. Let $\mathsf x\in\mathcal X(\mathcal T,\mathfrak s)$. Then the following holds on $\mathcal S$ outside $4\mu|\mathsf x|$: for every $\pi$-close $\mathcal Z$ modulo $P^n$,
\[
 \bigl|\lambda([\mathsf x])-\lambda_{\mathcal R(P,\mathcal Z)}(\mathsf x;\tau(c))\bigr|\le|\mathsf x|\Bigl(\frac5{Q^4}+\frac1{Q^{60}}\Bigr).
\]
\end{lemma}

\begin{proof}
Write $R(\mathsf y)=\mathcal R(P,\mathcal Z)(\mathsf y;\tau(c))$ for the realized subspace; $R(\mathsf y\vee\mathsf y')=R(\mathsf y)\vee R(\mathsf y')$ and likewise for $\wedge$, by definition of the realization. We show by induction on the construction of a subexpression $\mathsf y$ of $\mathsf x$ that outside $3\mu|\mathsf y|+\mu(|\mathsf y|-1)$, for every $\pi$-close $\mathcal Z$,
\begin{equation}\label{eq:transferind}
 \mathrm d\bigl([\mathsf y]_P,R(\mathsf y)\bigr)\le\frac{5|\mathsf y|}{Q^4}+\frac{|\mathsf y|-1}{Q^{60}} .
\end{equation}
For an atom this is Lemma~\ref{inp:engtransfer}. Let $\mathsf y=\mathsf y_1\vee\mathsf y_2$, with \eqref{eq:transferind} for $\mathsf y_1,\mathsf y_2$. By Lemma~\ref{lem:pairs}(1), outside $3\mu|\mathsf y|+\mu(|\mathsf y|-2)+\mu$ both instances of \eqref{eq:transferind} hold, and the $\vee$-property of Lemma~\ref{inp:redlattice} holds for $T=[\mathsf y_1]$, $T'=[\mathsf y_2]$. There, by Lemma~\ref{lem:symdist},
\[
 \mathrm d\bigl([\mathsf y]_P,R(\mathsf y)\bigr)\le\mathrm d\bigl(([\mathsf y_1]\vee[\mathsf y_2])_P,[\mathsf y_1]_P\vee[\mathsf y_2]_P\bigr)+\mathrm d\bigl([\mathsf y_1]_P,R(\mathsf y_1)\bigr)+\mathrm d\bigl([\mathsf y_2]_P,R(\mathsf y_2)\bigr),
\]
which is at most $\frac1{Q^{60}}+\frac{5|\mathsf y|}{Q^4}+\frac{|\mathsf y|-2}{Q^{60}}$. The case $\wedge$ is the same. For $\mathsf y=\mathsf x$, $3\mu|\mathsf x|+\mu(|\mathsf x|-1)\le4\mu|\mathsf x|$, and by \eqref{eq:reddim} and Lemma~\ref{lem:symdist}(1), $|\lambda([\mathsf x])-\lambda(R(\mathsf x))|=|\lambda([\mathsf x]_P)-\lambda(R(\mathsf x))|\le\mathrm d([\mathsf x]_P,R(\mathsf x))$.
\end{proof}

The random coordinates in characteristic zero are uniform on intervals, and they live on one fixed probability space. Let
\[
 \Omega=\prod_{(a,b)\in\N^2}\{0,1,\dots,a+1\},
\]
with the product of the uniform probability measures on the factors, and write $\omega=(\omega_{a,b})$. A random variable $Y$ on $\Omega$ \emph{depends on} a finite set $I\subset\N^2$ if $Y(\omega)$ is a function of $(\omega_i)_{i\in I}$. Random variables depending on pairwise disjoint finite sets are independent, and the coordinate $\omega_{a,b}$ is uniform on $\{0,\dots,a+1\}$.

A finite family of random variables depending on a common finite set $I$ is a family on the finite probability space $\prod_{i\in I}\{0,\dots,i_1+1\}$ ($i=(i_1,i_2)$); this is the finite probability space of the realization.

Every factor size $M_0\ge2$ occurs for infinitely many factors, namely $(M_0-2,b)$, $b\in\N$. In particular, for reals $z_\alpha\ge0$ $(\alpha\in\mathcal A$, $\mathcal A$ finite$)$ and a finite set $I$, choosing distinct indices $(2\lfloor e^{z_\alpha}\rfloor-1,b_\alpha)\notin I$ and putting $Z_\alpha=\omega_{2\lfloor e^{z_\alpha}\rfloor-1,b_\alpha}-\lfloor e^{z_\alpha}\rfloor$ gives independent random integers, uniform on $\{-\lfloor e^{z_\alpha}\rfloor,\dots,\lfloor e^{z_\alpha}\rfloor\}$ and depending on a finite set disjoint from $I$. The coordinates of the construction are of this kind:

\subsection{Coordinate bounds and random realizations}\label{nf:heading64}
We bound the coordinates of the random realizations before choosing the reduction prime. We use the notation of \S\ref{nf:heading61}.

\begin{lemma}[Sizes of the coordinates]\label{inp:coordsizes}
In the situation of Proposition~\ref{inp:qchar0}, with $t$ as in Lemma~\ref{ea:lem:params} and $r$ as in Proposition~\ref{inp:monbasis}, let $\mathcal A$ be the set of pairs $(\alpha,I)$, $\alpha=(\beta,\varepsilon)$ a covector and $I\in\mathcal C$, and put $Z_{(\alpha,I)}=Z^0_{\alpha,I}$, $z_{(\alpha,I)}=z_{\alpha,I}$, with $Z^0$, $z_{\alpha,I}$ as in (iv).

Then $(Z_{\alpha'})_{\alpha'\in\mathcal A}$ is a family of independent random integers on $\Omega$, each depending on a finite set, with
\[
 Z_{\alpha'}\ \text{uniform on}\ \{-B_{\alpha'},\dots,B_{\alpha'}\},\quad B_{\alpha'}=\lfloor e^{z_{\alpha'}}\rfloor,\qquad z_{\alpha'}\ge t^2\quad(\alpha'\in\mathcal A),\qquad |\mathcal A|\le Q^{60}2^r .
\]
\end{lemma}

\begin{proof}
Independence, uniformity and dependence on a finite set are (iv). Since $x_0\ge0$ and $|I|\le r$,
\[
 z_{\alpha,I}=z_\alpha+2x_0(r-|I|)\ge z_\alpha\ge t^2 .
\]
Let $b=\sum_{l\in\iota}n_l$ be the number of basic coordinates $\beta=(l,h)$ of $\mathcal T$. Since $(\mathcal T,\mathfrak s)\models m$, \eqref{eq:Tsm} gives $k\le m$, and $\mathcal T$ satisfies condition (W1) of \S\ref{ec:sss:lift}, so $|\iota|\le k$ and $n_l\le n\le k$. With $|\mathcal C|=2^r$ and $Q=100m^3$,
\[
 |\mathcal A|=2b\cdot2^r\le2|\iota|\,n\,2^r\le2k^22^r\le2m^22^r\le Q\,2^r\le Q^{60}2^r .\qedhere
\]
\end{proof}

In the following, $\mathcal A$, $Z_\alpha$, $z_\alpha$ $(\alpha\in\mathcal A)$ are those of Lemma~\ref{inp:coordsizes}.

\begin{lemma}[Coordinates in characteristic zero]\label{inp:randcoords}
Assume $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, and let $t,\pi,\Lambda$ be as in Lemma~\ref{ea:lem:params}. Then:
\begin{enumerate}
\item for every integer $M_0\ge2$, $\Omega$ carries a random variable $U_0$, uniform on $\{0,\dots,M_0-1\}$ and independent of $(Z_\alpha)_{\alpha\in\mathcal A}$;
\item with $X=t^2$,
\[
 X\ge1,\qquad z_\alpha\ge X\quad(\alpha\in\mathcal A),\qquad e^{n\Lambda-X}\,|\mathcal A|\le e^{n\Lambda-X}\,Q^{60}2^r\le\pi .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $I$ be a finite set on which all $Z_\alpha$ depend. Choose $b$ with $(M_0-2,b)\notin I$ and put $U_0=\omega_{M_0-2,b}$. Then $U_0$ is uniform on $\{0,\dots,M_0-1\}$ and depends on $\{(M_0-2,b)\}$, which is disjoint from $I$; hence $U_0$ is independent of $(Z_\alpha)_\alpha$.

(2) $z_\alpha\ge X$ is Lemma~\ref{inp:coordsizes}. By Lemma~\ref{ea:lem:params}, $\pi=e^{-10t}$, $\Lambda=11\log J$, and \eqref{ea:eq:tlower} holds. From $5(2\log J+4)^n\le\sqrt t$ and $n\ge1$,
\[
 10\log J+20\le\sqrt t,\qquad\text{so}\qquad \log J\le\tfrac1{10}\sqrt t,\quad t\ge400,\quad X=t^2\ge1 .
\]
From $10^6(\lambda'_n+1)^3\le t$ and $n\le\lambda'_n$, $n\le t^{1/3}\le\sqrt t$. Hence
\[
 n\Lambda=11n\log J\le\tfrac{11}{10}t,\qquad 60\log Q\le\tfrac{60}{100}\log J\le t,
\]
using $J\ge Q^{100}$ \eqref{ea:eq:Jlarge}. By Proposition~\ref{inp:monbasis}, $2^r\le4d$. Since $J\ge Q_m\delta_F(E_n)\ge(1+\log d)^{E_n}$ and $E_n\ge530\lambda_n$, $1+\log d\le J^{1/(530\lambda_n)}=t$, so $r\log2\le\log4+\log d\le t+1$. With $|\mathcal A|\le Q^{60}2^r$ (Lemma~\ref{inp:coordsizes}),
\[
 \log\Bigl(\frac{e^{n\Lambda-X}|\mathcal A|}{\pi}\Bigr)\le\log\Bigl(\frac{e^{n\Lambda-X}Q^{60}2^r}{\pi}\Bigr)\le\tfrac{11}{10}t-t^2+t+(t+1)+10t\le14t+1-t^2<0,
\]
as $t\ge400$. Hence $e^{n\Lambda-X}|\mathcal A|\le e^{n\Lambda-X}Q^{60}2^r\le\pi$.
\end{proof}

For probability measures $\mu,\nu$ on a finite set $\Gamma$ put $\|\mu-\nu\|=\max_{B\subset\Gamma}|\mu(B)-\nu(B)|=\sum_{c\in\Gamma}(\nu(c)-\mu(c))^+$.

\begin{lemma}\label{lem:tv}
\begin{enumerate}
\item Let $N,L\ge1$, and let $\mu$ be the image in $\Z/N\Z$ of the uniform measure on $L$ consecutive integers, and $\nu$ the uniform measure on $\Z/N\Z$. Then $\|\mu-\nu\|\le N/(4L)$.
\item For probability measures on finite sets, $\|\mu_1\otimes\mu_2-\nu_1\otimes\nu_2\|\le\|\mu_1-\nu_1\|+\|\mu_2-\nu_2\|$.
\item Let $Y$ be a random variable with values in a finite set $\Gamma$ and law $\mu$, let $\nu$ be a probability measure on $\Gamma$, and assume that $\mu$ and $\nu$ take rational values. Then there is an integer $M_0\ge2$ such that, for $U_0$ uniform on $\{0,\dots,M_0-1\}$ and independent of $Y$, there is a function $\phi:\Gamma\times\{0,\dots,M_0-1\}\to\Gamma$ for which $E=\phi(Y,U_0)$ has law $\nu$ and $\Pr(E\ne Y)\le\|\mu-\nu\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $L=kN+r$ with $0\le r<N$. Then $r$ residues have mass $\frac{k+1}L$ and $N-r$ residues have mass $\frac kL$. Since $\frac{k+1}L-\frac1N=\frac{N-r}{NL}\ge0$,
\[
 \|\mu-\nu\|=r\Bigl(\frac{k+1}L-\frac1N\Bigr)=\frac{r(N-r)}{NL}\le\frac N{4L}.
\]
(2) For $B\subset\Gamma_1\times\Gamma_2$,
\[
 |(\mu_1\otimes\mu_2)(B)-(\nu_1\otimes\nu_2)(B)|\le|(\mu_1\otimes\mu_2)(B)-(\nu_1\otimes\mu_2)(B)|+|(\nu_1\otimes\mu_2)(B)-(\nu_1\otimes\nu_2)(B)|,
\]
and the first term is $|\sum_{c_2}\mu_2(c_2)(\mu_1-\nu_1)(B_{c_2})|\le\|\mu_1-\nu_1\|$, with $B_{c_2}=\{c_1:(c_1,c_2)\in B\}$; the second is $|\sum_{c_1}\nu_1(c_1)(\mu_2-\nu_2)(B^{c_1})|\le\|\mu_2-\nu_2\|$, with $B^{c_1}=\{c_2:(c_1,c_2)\in B\}$.

(3) Put
\[
 a(c)=\min(\mu(c),\nu(c)),\qquad t=1-\sum_ca(c)=\|\mu-\nu\|.
\]
Define $\pi_0$ on $\Gamma\times\Gamma$ by $\pi_0(c,c)=a(c)$ and, if $t>0$, $\pi_0(c,b)=(\mu(c)-a(c))(\nu(b)-a(b))/t$ for $c\ne b$ (and $\pi_0(c,b)=0$ for $c\ne b$ if $t=0$). Since $(\mu(c)-a(c))(\nu(c)-a(c))=0$ for every $c$, and $\sum_c(\mu(c)-a(c))=\sum_b(\nu(b)-a(b))=t$,
\[
 \sum_b\pi_0(c,b)=a(c)+(\mu(c)-a(c))=\mu(c),\qquad \sum_c\pi_0(c,b)=a(b)+(\nu(b)-a(b))=\nu(b),
\]
and $\sum_{c\ne b}\pi_0(c,b)=t$. All values $\pi_0(c,b)$ are rational. Let $M_0\ge2$ be a common multiple of the denominators of the rationals $\pi_0(c,b)/\mu(c)$ $(\mu(c)>0)$. For $c$ with $\mu(c)>0$ the integers $n(c,b)=M_0\pi_0(c,b)/\mu(c)\ge0$ satisfy $\sum_bn(c,b)=M_0$; let $\phi(c,\cdot)$ take the value $b$ at exactly $n(c,b)$ points of $\{0,\dots,M_0-1\}$ (and put $\phi(c,u)=c$ if $\mu(c)=0$). By independence,
\[
 \Pr(Y=c,\ E=b)=\mu(c)\frac{n(c,b)}{M_0}=\pi_0(c,b).
\]
Hence $E$ has law $\nu$ and $\Pr(E\ne Y)=\sum_{c\ne b}\pi_0(c,b)=t$.
\end{proof}

\begin{lemma}[Random coordinates]\label{inp:engreal}
Assume $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, and let $t,\pi,\Lambda,\mathcal P$ be as in Lemma~\ref{ea:lem:params}. For every $(P,\tau)\in\mathcal S$ there is a $\pi$-close family $\mathcal Z$ modulo $P^n$: a family $(E_\alpha)_{\alpha\in\mathcal A}$ of random variables on $\Omega$ with values in $\Z/P^n\Z$, jointly uniform, with
\[
 \Pr\bigl(\exists\alpha:\ E_\alpha\ne Z_\alpha\bmod P^n\bigr)\le\pi\le90\pi .
\]
\end{lemma}

\begin{proof}
Let $N=P^n$; by Lemma~\ref{ea:lem:params}, $\log N=n\log P\le n\Lambda$. Let $X$ be as in Lemma~\ref{inp:randcoords}(2). Let $Y=(Z_\alpha\bmod N)_\alpha$, with law $\mu$ on $\Gamma=(\Z/N\Z)^{\mathcal A}$, and $\nu$ the uniform measure on $\Gamma$. By independence $\mu$ is the product of the laws of $Z_\alpha\bmod N$.

Each $Z_\alpha$ is uniform on $L_\alpha=2B_\alpha+1\ge e^{z_\alpha}\ge e^X$ consecutive integers (as $2\lfloor x\rfloor+1\ge x$ for $x\ge0$). By Lemma~\ref{lem:tv}(1),(2),
\[
 \|\mu-\nu\|\le\sum_\alpha\frac N{4L_\alpha}\le\frac{|\mathcal A|\,e^{n\Lambda}}{4e^X}\le\frac\pi4 .
\]
The laws $\mu$ and $\nu$ take rational values. Lemma~\ref{lem:tv}(3) gives $M_0$ and $\phi$; with $U_0$ from Lemma~\ref{inp:randcoords}(1) for this $M_0$, $E=\phi(Y,U_0)$ has law $\nu$, i.e.\ is jointly uniform, and $\Pr(E\ne Y)\le\pi/4$.
\end{proof}

The last step compares the realization at the points $y'$ with the realization at the points $\tau(c)$, which differ coordinatewise by units. Since the Witt coordinates of $uy$ are not those of $y$ multiplied by a scalar, this is not a statement about the points alone; it follows from the invariance \eqref{eq:Runit} of the filtration functor $\xi$.

\begin{lemma}[Rescaling the realization]\label{inp:rescale}
Let $\mathcal R=(\mathcal Z,w,\xi)$ be a realization in characteristic $P$ at scale $\sigma$, and let $u_l\in\W^\times$ $(l\in\iota)$. Define $w'$ by
\[
 w'_{(\beta,0)}=w_{(\beta,0)},\qquad w'_{(\beta,1)}=u_l\,w_{(\beta,1)}\qquad(\beta=(l,h)).
\]
Then $w'$ is nondegenerate, and for all $Y,Y':V\times\iota\to\W$ with $u_l\,Y'_{v,l}=Y_{v,l}$ $(v\in V,\ l\in\iota)$ the realization $\mathcal R'=(\mathcal Z,w',\xi)$ at the points $Y'$ coincides, atom by atom, with $\mathcal R$ at the points $Y$.

In particular $\lambda_{\mathcal R'}(\mathsf x;Y')=\lambda_{\mathcal R}(\mathsf x;Y)$ for every lifted expression $\mathsf x$. This applies to $Y=\tau(c)$ for $(P,\tau)\in\mathcal S$ and integer coordinates $c$, and to $\mathcal R=\mathcal R(P,\mathcal Z)$.
\end{lemma}

\begin{proof}
Put $\vartheta_{(\beta,0)}=1$ and $\vartheta_{(\beta,1)}=u_l$ for $\beta=(l,h)$, so that $w'=\operatorname{diag}(\vartheta)\,w$ and $\vartheta_\alpha\in\W^\times$ for every covector $\alpha$.

\emph{Nondegeneracy.} The zeroth component is multiplicative, $(\vartheta_\alpha w_{\alpha,a})_0=(\vartheta_\alpha)_0(w_{\alpha,a})_0$, and $(\vartheta_\alpha)_0\ne0$ since $\vartheta_\alpha$ is a unit. Hence the covectors of zeroth components of $w'$ are those of $w$ multiplied by nonzero scalars, and remain linearly independent over $K$.

\emph{Translated matrices.} Let $v\in V$ and $\beta=(l,h)$. By \eqref{eq:realmatrix},
\begin{align*}
 M(Y'_v,w')_{(\beta,1)}&=u_l\,w_{(\beta,1)}=\vartheta_{(\beta,1)}\,M(Y_v,w)_{(\beta,1)},\\
 M(Y'_v,w')_{(\beta,0)}&=w_{(\beta,0)}+Y'_{v,l}\,u_l\,w_{(\beta,1)}=w_{(\beta,0)}+Y_{v,l}\,w_{(\beta,1)}=\vartheta_{(\beta,0)}\,M(Y_v,w)_{(\beta,0)} .
\end{align*}
Hence $M(Y'_v,w')=\operatorname{diag}(\vartheta)\,M(Y_v,w)$.

\emph{Nondegeneracy of $M(Y_v,w)$.} The zeroth component of $w_{(\beta,0),a}+Y_{v,l}w_{(\beta,1),a}$ is $(w_{(\beta,0),a})_0+(Y_{v,l})_0(w_{(\beta,1),a})_0$, since the zeroth component is a ring homomorphism $\W\to K$. So the covectors of zeroth components of $M(Y_v,w)$ arise from those of $w$ by adding $(Y_{v,l})_0$ times the covector $(\beta,1)$ to the covector $(\beta,0)$, for each $\beta$.

This is an invertible (unitriangular) operation on the covectors, so they remain linearly independent.

\emph{Conclusion.} $\mathcal Z$ is jointly uniform and $M(Y_v,w)$ is nondegenerate. By \eqref{eq:Runit} with $u=\vartheta$, for every weight vector $\varpi$,
\[
 \xi\bigl(\mathcal Z,M(Y'_v,w'),\varpi\bigr)=\xi\bigl(\mathcal Z,\operatorname{diag}(\vartheta)M(Y_v,w),\varpi\bigr)=\xi\bigl(\mathcal Z,M(Y_v,w),\varpi\bigr).
\]
Taking the step at $b\sigma$, every lifted atom $\langle(v,\epsilon),s,t,b\rangle$ (\S\ref{ec:sss:lift}) has the same realization in $\mathcal R'$ at $Y'$ as in $\mathcal R$ at $Y$. Sums and intersections of equal subspaces are equal, so the realized subspaces of all lifted expressions agree, and so do their normalized dimensions.
\end{proof}

\subsection{Simultaneous choice of the reduction prime}\label{nf:heading65}
We now choose one prime for all the preceding estimates. We use the notation of \S\ref{sssec:engine}.

\begin{proof}[Proof of Proposition~\ref{prop:engine}]
The proof uses Propositions~\ref{inp:engparams}, \ref{inp:engq}, \ref{inp:monbasis}, \ref{inp:engchar0}, \ref{inp:qchar0}, \ref{c0:inp:model}, \ref{rp:inp:realization}, \ref{rp:inp:model} and~\ref{c0:inp:realcalc}, with (Rep) given by Proposition~\ref{c0:prop:rep}. Let $M$ be given, with $\nu(M)\le mJ\le QJ$.

\emph{Step 1: the prime $q$.} Proposition~\ref{inp:qchar0} (with $\nu(M)\le QJ$) gives a prime $q\le2J^{10}$ and exponents $\epsilon_l$ with the properties of Proposition~\ref{inp:engq}, together with $\Lambda_q$, $Z^0$, $z_\alpha$, $g(c)$, $\rho_*$, $D_0$ and (Q0)--(Q6); Steps 2--5 use this $q$. It depends only on $(\mathcal T,\mathfrak s,m,F,J,M)$.

\emph{Step 2: characteristic zero.} Let $(y,e)$ be $(Q_m,J,q,M)$-admissible. Since $Q^{13}\le Q_m$, it is $(Q^{13},J,q,M)$-admissible. Lemma~\ref{lem:engnum}, Proposition~\ref{inp:engchar0} and Proposition~\ref{prop:char0datum} give $c$, $\mathcal V$ and the length datum $\mathcal L$.

\emph{Step 3: exceptional pairs.} Let $\mathcal X=\mathcal X(\mathcal T,\mathfrak s)$, so $\sum_{\mathsf x\in\mathcal X}|\mathsf x|\le100m^3=Q$. Consider the following properties of $(P,\tau)\in\mathcal S$, with the sizes of their exceptional sets in the normalization $|\cdot|_d$:
\begin{enumerate}
\item[(a)] for each $\mathsf x\in\mathcal X$, the conclusion of Lemma~\ref{lem:transferprop} (applicable since $J\ge Q^{100}$, see the proof of Lemma~\ref{lem:engcard}): outside $4\mu|\mathsf x|$;
\item[(b)] $\tau(M)\in\W^\times$: outside $2QJ$, by Lemma~\ref{lem:pairs}(3) and $\nu(M)\le QJ$;
\item[(c)] $P\ne q$: outside $1$, by Lemma~\ref{lem:pairs}(4).
\end{enumerate}
By Lemma~\ref{lem:pairs}(1) all of them hold on $\mathcal S$ outside
\[
 4\mu\sum_{\mathsf x\in\mathcal X}|\mathsf x|+2QJ+1\le4Q\mu+3\mu\le Q^{60}\mu,
\]
using $QJ\le J^2\le\mu$ and $4Q+3\le Q^2$. By Proposition~\ref{inp:engparams}, $Q^{60}\mu<|\mathcal S|_d$, so by Lemma~\ref{lem:pairs}(1) there is $(P,\tau)\in\mathcal S$ with (a)--(c). Put $p=P$.

\emph{Step 4: the realization.} Lemma~\ref{inp:engreal} gives a $\pi$-close $\mathcal Z$ modulo $p^n$. Let $\mathcal R=\mathcal R(p,\mathcal Z)$ at the scale $\sigma$ of Proposition~\ref{inp:engparams}. Then $m\le Q\le\frac12Q^{60}\le\sigma$ and $\sigma^3\le\lambda^3\le p$.

\emph{Step 5: the approximation.} Let $y'$ satisfy $q^{e_{v,l}}y'_{v,l}=\tau(y_{v,l})$. Since $p\ne q$, $\tau(q)\in\W^\times$ by (c). Applying $\tau$ to Lemma~\ref{lem:engnum},
\[
 \tau(c_{v,l}):=\sum_Ic_{v,l,I}\tau(\beta_I)=q^{\epsilon_l-e_{v,l}}\tau(y_{v,l})=q^{\epsilon_l}\,y'_{v,l}.
\]
By Lemma~\ref{inp:rescale} with $u_l=q^{\epsilon_l}$, $Y'=y'$ and $Y=\tau(c)$, there is a nondegenerate $w'$ such that the realization $\mathcal R$ built from $(\mathcal Z,w')$ satisfies $\lambda_{\mathcal R}(\mathsf x;y')=\lambda_{\mathcal R(p,\mathcal Z)}(\mathsf x;\tau(c))$ for every lifted expression $\mathsf x$. We use this $\mathcal R$. By (a), for $\mathsf x\in\mathcal X$,
\[
 \bigl|\lambda([\mathsf x])-\lambda_{\mathcal R}(\mathsf x;y')\bigr|=\bigl|\lambda([\mathsf x])-\lambda_{\mathcal R(p,\mathcal Z)}(\mathsf x;\tau(c))\bigr|\le|\mathsf x|\Bigl(\frac5{Q^4}+\frac1{Q^{60}}\Bigr)\le\frac{6|\mathsf x|}{Q^4}.
\]
Finally $Q^4=10^8m^{12}\ge7200m^6$, so $6/Q^4\le1/(1200m^6)$. This is \eqref{eq:engineapprox}. Together with (b) and (c), this proves Proposition~\ref{prop:engine}.
\end{proof}

\begin{remark}\label{rem:engineNF}
The number field enters the proof of Proposition~\ref{prop:engine} only through:
\begin{itemize}
\item the count $|\mathcal S|_d\ge|\mathcal P|-\frac2{\log2}\delta_F$ of Lemma~\ref{lem:paircount} (see Lemma~\ref{lem:engcard}), which uses the ramification bound of Lemma~\ref{lem:embeddings}(2);
\item the upper bound $2\nu(M)$ for the normalized size of the exceptional set in (b), by Lemma~\ref{lem:embeddings}(3) and the identity $\sum_Pv_P(N_{F/\Q}u)\log P=d\,\nu(u)$;
\item the bound $|\{\tau:(P,\tau)\in\mathcal S\}|\le d$ for (c);
\item the integer coordinates of Proposition~\ref{inp:monbasis}, which replace the integer numerators of the rational case at the price $\delta'_F\le J/Q^{13}$ (Lemma~\ref{lem:engnum}), and the factor $\nu(y)/J$ in (L8).
\end{itemize}
The normalization $|\mathcal S|_d=|\mathcal S|/d$ makes all these counts independent of $d$. No density theorem for prime ideals is used.
\end{remark}

\subsection{Summary and the numerical bounds}\label{sssec:enginesummary}
Using the notation of \S\ref{sssec:closing}, we combine the previous results.

\begin{corollary}\label{cor:ratnf}
Lemmas~\ref{inp:closing}, \ref{inp:stagestructure}, \ref{inp:testscale} (the third through Lemmas~\ref{ec:inp:comparecore} and~\ref{ec:inp:compare}), Lemma~\ref{ea:lem:params} (Proposition~\ref{inp:engparams} with $\lambda'_n=\max(n,2000)$, given the set $B_{\rm int}$ of Proposition~\ref{sg:inp:interval}) and Propositions~\ref{inp:engq}, \ref{inp:monbasis}, \ref{inp:engchar0}, \ref{inp:qchar0}, \ref{c0:inp:model}, \ref{rp:inp:realization}, \ref{rp:inp:model} and~\ref{c0:inp:realcalc} imply Proposition~\ref{inp:ratnf}, with
\[
 E_n=12000\,n\,(530\lambda_n)^2,\qquad B^{\rm rat}_{n,a}(k)=\bigl((200\,m_{5a^2}(k^\sharp)^3)^{E_n}+1\bigr)k^\sharp,\qquad m_{5a^2}(k^\sharp)=2k^\sharp A_{5a^2}(k^\sharp).
\]
\end{corollary}
\begin{proof}
Proposition~\ref{prop:engine} and the listed results give Proposition~\ref{prop:lengthnf}, and Proposition~\ref{prop:ratfromlength} gives Proposition~\ref{inp:ratnf} from Proposition~\ref{prop:lengthnf}. The constants agree: by the definitions in Proposition~\ref{prop:lengthnf}, $B^{\rm len}_{n,5a^2}(k^\sharp)=(200\,m_{5a^2}(k^\sharp)^3)^{E_n}$, so $B^{\rm rat}_{n,a}(k)=\bigl(B^{\rm len}_{n,5a^2}(k^\sharp)+1\bigr)k^\sharp$ as in Proposition~\ref{prop:ratfromlength}.
\end{proof}

Proposition~\ref{inp:numerics} for these values of $E_n$ and $B^{\rm rat}$, with $k^\sharp$ and $A_a(k)$ as in Lemmas~\ref{inp:closing} and~\ref{inp:testscale}, is proved in \S\ref{ss:engineaux}, together with Propositions~\ref{inp:engparams}, \ref{inp:monbasis} and~\ref{inp:engq}.

\section{Parameters and numerical estimates}\label{ss:engineaux}
\sectionopening{We prove Propositions~\ref{inp:engparams}, \ref{inp:monbasis}, \ref{inp:numerics} and~\ref{inp:engq}. The proofs use the prime count of Lemma~\ref{lem:bertrand}, the pair count of Lemma~\ref{lem:engcard}, and the reduced bases from the proofs of Lemmas~\ref{lem:transference} and~\ref{lem:covering} (Section~\ref{sec:primes}). They do not use the analytic construction of \S\ref{sssec:engproof}, except that Proposition~\ref{inp:engparams} is obtained from Lemma~\ref{ea:lem:params} applied with the set $B_{\rm int}$ of Proposition~\ref{sg:inp:interval}, of which only the existence and the cardinality bound are used.}

Throughout, $n\le m$, $Q=100m^3$, $\mu=J^6$, and
\begin{equation}\label{ea:eq:consts}
 \lambda'_n=\max(n,2000),\qquad \lambda_n=84n+94+\lambda'_n,\qquad E_n=12000\,n\,(530\lambda_n)^2,\qquad Q_m=(2Q)^{E_n}.
\end{equation}
Since $\delta_F(E_n)\ge1$, the hypothesis $J\ge Q_m\delta_F(E_n)$ of Proposition~\ref{prop:engine} gives
\begin{equation}\label{ea:eq:Jlarge}
 J\ge(2Q)^{E_n},\qquad E_n\ge12000\cdot(530\cdot2094)^2,\qquad Q^{60}\le J^{1/2},\qquad J\ge Q^{100}\ge10^{200}.
\end{equation}

\subsection{The parameters}\label{ea:sss:params}
We prove Proposition~\ref{inp:engparams} with $\lambda'_n=\max(n,2000)$, given the set $B_{\rm int}$ of Proposition~\ref{sg:inp:interval}. We also prove two lower bounds for $t$, which are among the further conditions on $t$ in the analytic construction, and the numerical inequalities between $t$, $\lambda$, $J$ and the auxiliary integers of the characteristic zero construction (Lemma~\ref{ea:lem:srcnum}).

\begin{lemma}\label{ea:lem:params}
Assume $J\ge Q_m\delta_F(E_n)$. Put
\[
 t=J^{1/(530\lambda_n)},\quad \pi=e^{-10t},\quad \lambda=\lceil t^{\lambda_n}\rceil,\quad \Lambda=11\log J,
\]
and, with $L_t=t^{\lambda_n}$, $\eta_0=t^{-2}$, $h=\log\frac{1+\eta_0/2}{1-\eta_0/4}$ and $N_h=\lfloor h^{-1}\log2\rfloor$,
\begin{equation}\label{ea:eq:Lint}
 \Lambda_{\rm int}=\Bigl\{\frac{L_t\,e^{kh}}{2(1-\eta_0/4)}:\ 0\le k<N_h\Bigr\},\qquad \kappa'=\sum_{l\in\Lambda_{\rm int}}\frac{l^2(1+\eta_0/2)^2-l^2(1-\eta_0/4)^2}2,\qquad \sigma=\sqrt{\kappa'} ,
\end{equation}
and $\mathcal P=\mathcal P_J\setminus B$, where $B\subseteq\mathcal P_J$ is any set of primes with $|B|\le\frac1{50}|\mathcal P_J|+J^5$. Then the conclusions of Proposition~\ref{inp:engparams} hold, $t^{\lambda_n}\le\lambda\le2t^{\lambda_n}=2J^{1/530}$,
\begin{equation}\label{ea:eq:tlower}
 10^6(\lambda'_n+1)^3\le t,\qquad 5\,(2\log J+4)^n\le\sqrt t ,
\end{equation}
and
\begin{equation}\label{ea:eq:kappa}
\begin{gathered}
 |\Lambda_{\rm int}|\le t^2,\qquad l(1+\eta_0/2)\le\lambda\ \ (l\in\Lambda_{\rm int}),\\
 \kappa'=\frac{L_t^2}8\bigl(e^{2N_hh}-1\bigr),\qquad \tfrac38\bigl(1-3t^{-2}\bigr)\lambda^2\le\sigma^2\le\tfrac38\lambda^2 .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
\emph{The conditions on $t,\pi,\lambda,\sigma$.} We have $t^{530\lambda_n}=J$ and $\pi=e^{-10t}$. By \eqref{ea:eq:Jlarge} and $E_n=12000\,n\,(530\lambda_n)^2$,
\begin{equation}\label{ea:eq:tQ}
 \log t=\frac{\log J}{530\lambda_n}\ge12000\cdot530\,n\lambda_n\log(2Q),\qquad\text{so}\qquad t\ge(2Q)^{6\cdot10^6}.
\end{equation}
As $t\ge1$,
\[
 t^{\lambda_n}\le\lambda\le t^{\lambda_n}+1\le2t^{\lambda_n}=2J^{1/530},\qquad Q^{60}\le t\le\lambda.
\]

\emph{The intervals and $\sigma$.} Put $r=e^h=\frac{1+\eta_0/2}{1-\eta_0/4}$ and $a_k=\frac12L_tr^k$. For $l=a_k/(1-\eta_0/4)\in\Lambda_{\rm int}$,
\[
 l(1-\eta_0/4)=a_k,\qquad l(1+\eta_0/2)=a_kr=a_{k+1},
\]
so the sum defining $\kappa'$ telescopes:
\[
 \kappa'=\sum_{k<N_h}\frac{a_{k+1}^2-a_k^2}2=\frac{a_{N_h}^2-a_0^2}2=\frac{L_t^2}8\bigl(r^{2N_h}-1\bigr).
\]
Since $(1+\frac34\eta_0)(1-\frac14\eta_0)\le1+\frac12\eta_0$ and $\log x\le x-1$, $\log(1+\frac34\eta_0)\le h\le\frac{3\eta_0/4}{1-\eta_0/4}\le\eta_0$; as $\eta_0\le10^{-2}$, $h\ge\frac34\eta_0-\frac9{32}\eta_0^2\ge\frac7{10}\eta_0$. Hence
\[
 |\Lambda_{\rm int}|=N_h\le\frac{\log2}h\le\frac{10\log2}7\,t^2\le t^2,\qquad \log2-h<N_hh\le\log2 .
\]
Hence
\[
 l(1+\eta_0/2)\le a_{N_h}=\frac12L_te^{N_hh}\le L_t\le\lambda,\qquad 4e^{-2h}<r^{2N_h}\le4.
\]
With $e^{-2h}\ge1-2h\ge1-2t^{-2}$,
\[
 \tfrac38L_t^2\bigl(1-\tfrac83t^{-2}\bigr)\le\kappa'\le\tfrac38L_t^2 .
\]
As $\lambda\le L_t+1=L_t(1+t^{-\lambda_n})$ and $t^{\lambda_n}\ge6t^2$,
\[
 L_t^2\ge\lambda^2(1-2t^{-\lambda_n})\ge\lambda^2(1-\frac13t^{-2}),
\]
and $(1-\frac83t^{-2})(1-\frac13t^{-2})\ge1-3t^{-2}$. With $L_t\le\lambda$ this is the last inequality of \eqref{ea:eq:kappa}. As $t\ge Q^{60}\ge10^{120}$,
\[
 \bigl(\tfrac{57}{100}\bigr)^2=0.3249\le\tfrac38\bigl(1-3t^{-2}\bigr),\qquad \tfrac38\le0.4096=\bigl(\tfrac{64}{100}\bigr)^2,
\]
hence $\frac{57}{100}\lambda\le\sigma\le\frac{64}{100}\lambda$, and $\frac13\lambda^2\le\sigma^2\le\frac25\lambda^2$.

\emph{The primes.} By \eqref{ea:eq:Jlarge}, $J\ge361^2$. Lemma~\ref{lem:bertrand} gives $|\mathcal P_J|\ge J^9$, $J^{10}\le P\le2J^{10}$ and $\log P\le11\log J=\Lambda$ for $P\in\mathcal P_J$. As $\mathcal P\subseteq\mathcal P_J$ and $|B|\le\frac1{50}|\mathcal P_J|+J^5$,
\[
 |\mathcal P|\ge\tfrac{49}{50}|\mathcal P_J|-J^5\ge\tfrac{49}{50}J^9-J^5\ge\tfrac12J^9,\qquad \lambda^3\le8J^{3/530}\le J^{10}\le P\quad(P\in\mathcal P) .
\]
By \eqref{ea:eq:Jlarge}, $\log J\le J^{1/4}$ and $11J^{1/4}\le J^{1/2}$, hence
\[
 \Lambda=11\log J\le J^{1/2}\le\frac J{Q^{60}} .
\]
Lemma~\ref{lem:engcard} gives $|\mathcal S|_d>Q^{60}\mu$.

\emph{The bounds \eqref{ea:eq:tlower}.} Put $A=1060\lambda_n$ and $u=\log J$. By \eqref{ea:eq:Jlarge} and $\log(2Q)\ge\log200>5$,
\[
 u\ge5E_n=60000\,n(530\lambda_n)^2=15000\,nA^2,\qquad \log t=\frac{2u}A\ge30000\,nA .
\]
Since $\lambda'_n+1\le2\lambda_n\le A$, we get $\log\bigl(10^6(\lambda'_n+1)^3\bigr)\le14+3\log A\le30000\,nA\le\log t$. For the second bound, put $\varphi(x)=x/A-n\log(2x+4)$. Then $\varphi'(x)=1/A-2n/(2x+4)\ge0$ for $x\ge nA$, so $\varphi(u)\ge\varphi(15000nA^2)$. Using $n\le A$ and $\log30001<11$,
\[
 \varphi(15000nA^2)\ge15000\,nA-n(11+3\log A)\ge2>\log5 .
\]
Hence $\log5+n\log(2u+4)\le u/A=\log\sqrt t$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{inp:engparams}]
Lemma~\ref{ea:lem:params}, with $\lambda'_n=\max(n,2000)$, applied with $B=B_{\rm int}$ of Proposition~\ref{sg:inp:interval}. In the comparison theorem, $\mathcal P=\mathcal P_J\setminus B_{\rm int}$ throughout.
\end{proof}

The characteristic zero construction uses, besides $\rho_*=\lfloor J^{1/10}\rfloor$ and $D_0=J^2$ of (iii) before Proposition~\ref{inp:qchar0}, the integer $U$ of \eqref{sg:eq:U} and the auxiliary integers and reals
\[
 \rho_1=\lceil U^9\lambda\rceil,\qquad \rho_0=Q^{45}\rho_1,\qquad k=Q^{122},\qquad D_1=J^{5/4},\qquad \eta_i=\lambda/Q^i .
\]

\begin{lemma}\label{ea:lem:srcnum}
Let $t,\lambda,\sigma$ be as in Lemma~\ref{ea:lem:params}, $\rho_*=\lfloor J^{1/10}\rfloor$, $D_0=J^2$, and $U$ an integer with $Q^{100}\le U$ and $U^{60}\le t$ (as in \eqref{sg:eq:U}). Then
\begin{gather*}
 Q^{60}\le\lambda,\qquad t^{20}\le\lambda,\qquad \lambda t^{29}\le J^{1/10},\qquad \tfrac13\lambda^2\le\sigma^2\le\tfrac25\lambda^2,\qquad \lambda\le\rho_*\le J,\\
 1\le\rho_1,\qquad Q^{45}\rho_1\le\rho_0,\qquad 6\sqrt{\rho_0}\le\eta_{60},\qquad Q^{30}\lambda^2J\le D_1,\\
 Q^{122}\le k,\qquad k\rho_0\le\rho_*,\qquad kD_1\le D_0,\qquad 2k<J^{10},\qquad k\le e^{t^2},\qquad 20\rho_*^2J\le D_0 .
\end{gather*}
\end{lemma}

\begin{proof}
By Lemma~\ref{ea:lem:params}, $Q^{60}\le t\le t^{\lambda_n}\le\lambda\le2t^{\lambda_n}$ and $t^{530\lambda_n}=J$; by \eqref{ea:eq:tQ}, $t\ge(2Q)^{6\cdot10^6}$, so $Q^{170}\le t^{1/30}$ and $J^{1/10}=t^{53\lambda_n}$.

\emph{$\lambda$ and $\sigma$.} $t^{20}\le t^{\lambda_n}\le\lambda$ as $\lambda_n\ge2094$; $\lambda t^{29}\le2t^{\lambda_n+29}\le t^{\lambda_n+30}\le t^{53\lambda_n}=J^{1/10}$; $\frac13\lambda^2\le\sigma^2\le\frac25\lambda^2$ by \eqref{ea:eq:kappa}. As $J^{1/10}\ge2$,
\[
 \rho_*\ge\frac12J^{1/10}\ge\lambda t^{29}/2\ge\lambda,\qquad \rho_*\le J.
\]

\emph{$\rho_1,\rho_0$.} $U^9\lambda\ge1$, so $1\le\rho_1\le2U^9\lambda$ and $\rho_0=Q^{45}\rho_1\le2Q^{45}U^9\lambda$. With $U^9\le t^{3/20}$ and $144\,Q^{165}\le t^{1/2}$,
\[
 36\rho_0\le72\,Q^{45}U^9\lambda\le\frac{\lambda\cdot t}{Q^{120}}\le\frac{\lambda^2}{Q^{120}}=\eta_{60}^2 .
\]
\emph{$D_1$.} $Q^{30}\lambda^2J\le4Q^{30}J^{1+1/265}\le J^{5/4}$, as $J^{1/4-1/265}\ge J^{1/5}\ge(2Q)^{E_n/5}\ge4Q^{30}$ by $J\ge(2Q)^{E_n}$ in \eqref{ea:eq:Jlarge}.

\emph{$k$.} $k\rho_0\le2Q^{167}U^9\lambda\le t\cdot2t^{\lambda_n}\le\frac12t^{53\lambda_n}\le\rho_*$; $kD_1=Q^{122}J^{5/4}\le J^2$ and $2k=2Q^{122}<J^{10}$, as $J^{3/4}\ge(2Q)^{3E_n/4}\ge Q^{122}$ by $J\ge(2Q)^{E_n}$; $k\le t\le e^{t^2}$. Finally $20\rho_*^2J\le20J^{6/5}\le J^2$.
\end{proof}

\subsection{The prime \texorpdfstring{$q$}{q}}\label{ea:sss:q}
We choose $q$ in $\mathcal P_J$ and the exponents $\epsilon_l$ so that the conditions of Proposition~\ref{inp:engq} hold. All but at most $QJ$ primes of $\mathcal P_J$ satisfy its displayed inequality. Lemma~\ref{ea:lem:q} proves only the existence statement of Proposition~\ref{inp:engq}; the prime of the proof of Proposition~\ref{prop:engine} is the prime of Proposition~\ref{inp:qchar0}, constructed in Proposition~\ref{c0:prop:qchar0}.

\begin{lemma}\label{ea:lem:q}
Assume $J\ge Q_m\delta_F(E_n)$, $0\ne M\in\OO_F$ and $\nu(M)\le QJ$. Let $\Lambda=11\log J$, and let $0\le\tau_l\le1$ $(l\in\iota)$. Let $\mathcal E$ be the set of $q\in\mathcal P_J$ with $v_q(N_{F/\Q}M)\log q>d\Lambda$. Then $|\mathcal E|<QJ\le|\mathcal P_J|/2$. Every $q\in\mathcal P_J\setminus\mathcal E$ satisfies
\begin{equation}\label{ea:eq:qineq}
 G\bigl(\nu(u)-\Lambda\bigr)\le\nu(u^G)-\frac{v_q(N_{F/\Q}u^G)}d\log q\qquad(u\mid M,\ G\in\N).
\end{equation}
For every $q\in\mathcal P_J$ the integers $\epsilon_l=\lceil\tau_lJ/\log q\rceil$ satisfy $\tau_lJ\le\epsilon_l\log q\le2J$.
\end{lemma}

\begin{proof}
\emph{Exceptional set.} $|N_{F/\Q}M|\le e^{d\nu(M)}\le e^{dQJ}$. $\mathcal E=\emptyset \Longrightarrow |\mathcal E|=0<QJ$. Otherwise
\[
 |\mathcal E|\,d\Lambda<\sum_{q\in\mathcal E}v_q(N_{F/\Q}M)\log q\le\log|N_{F/\Q}M|\le dQJ ,
\]
so $|\mathcal E|<QJ/\Lambda\le QJ$, because $\Lambda\ge1$. By \eqref{ea:eq:Jlarge} and Lemma~\ref{lem:bertrand}, $2QJ\le J^2\le J^9\le|\mathcal P_J|$.

\emph{The inequality.} Let $q\notin\mathcal E$, $u\mid M$ and $G\in\N$. Then $u\ne0$ and $N_{F/\Q}u$ divides $N_{F/\Q}M$, so
\[
 v_q(N_{F/\Q}u^G)\log q=G\,v_q(N_{F/\Q}u)\log q\le G\,v_q(N_{F/\Q}M)\log q\le Gd\Lambda .
\]
Together with $\nu(u^G)=G\nu(u)$ from \eqref{eq:nuh}, this gives \eqref{ea:eq:qineq}.

\emph{Exponents.} $\tau_lJ\le\epsilon_l\log q<\tau_lJ+\log q\le J+11\log J\le2J$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{inp:engq}]
Choose $q\in\mathcal P_J\setminus\mathcal E$ and $\epsilon_l$ as in Lemma~\ref{ea:lem:q}. Here $\tau_l\le1$ by \eqref{eq:Tsm}, and $q\le2J^{10}$.
\end{proof}

\subsection{Integer coordinates on \texorpdfstring{$\OO_F$}{OF}}\label{ea:sss:coords}
We construct a basis of $\OO_F$ in which both the basis vectors and the coordinates are small, and we deduce Proposition~\ref{inp:monbasis}.

Let $\psi:\OO_F\to F_\R=\R^d$ be the inclusion, with the Euclidean norm of \S\ref{ssec:covering}, and $\Lambda_F=\psi(\OO_F)$. Then
\begin{equation}\label{ea:eq:housenorm}
 \overline{|x|}\le\|\psi(x)\|\le\sqrt d\,\overline{|x|},\qquad \|\psi(x)\|\ge1\quad(0\ne x\in\OO_F),
\end{equation}
because $\prod_v|x|_v^{m_v}=|N_{F/\Q}x|\ge1$ forces $\overline{|x|}\ge1$. The proof of Lemma~\ref{lem:covering} with $I=\OO_F$ and $N_v=1$ shows that $\|y\|\ge\sqrt d\,e^{-\delta_F}$ for $0\ne y\in\Lambda_F^*$. Let $b_1,\dots,b_d$ be the basis of $\Lambda_F$ constructed in the proof of Lemma~\ref{lem:transference}: with $\pi_i$ the orthogonal projection onto $\langle b_1,\dots,b_{i-1}\rangle^\perp$, the Gram--Schmidt vector $b_i^*=\pi_ib_i$ is a shortest nonzero vector of $\pi_i\Lambda_F$. That proof, with $\rho=e^{\delta_F}/\sqrt d$, gives
\begin{equation}\label{ea:eq:GSupper}
 \|b_i^*\|\le d\rho=\sqrt d\,e^{\delta_F}\qquad(1\le i\le d).
\end{equation}

\begin{lemma}\label{ea:lem:GSlower}
For $1\le j\le i\le d$ and $m=i-j+1$,
\[
 \log\|b_j^*\|-\log\|b_i^*\|\le(\log m)^2+2\log m .
\]
In particular $\|b_i^*\|\ge\exp\bigl(-(\log d)^2-2\log d\bigr)$ for every $i$.
\end{lemma}

\begin{proof}
Fix $i$ and put $a_k=\log\|b_k^*\|-\log\|b_i^*\|$ and $g(x)=(\log x)^2+2\log x$. We show $a_j\le g(i-j+1)$ by induction on $m=i-j+1$. For $m=1$, $j=i$ and $a_i=0=g(1)$.

Let $m\ge2$. The lattice $\pi_j(\Z b_j+\dots+\Z b_i)\subseteq\pi_j\Lambda_F$ has rank $m$, Gram--Schmidt vectors $b_j^*,\dots,b_i^*$ and covolume $\prod_{k=j}^i\|b_k^*\|$. Its shortest nonzero vector has length at least $\|b_j^*\|$. Minkowski's theorem gives
\[
 \|b_j^*\|^m\le m^{m/2}\prod_{k=j}^i\|b_k^*\|\ \Longrightarrow\ (m-1)a_j\le\frac m2\log m+\sum_{k=j+1}^{i-1}a_k .
\]
By induction $a_k\le g(i-k+1)$ with $2\le i-k+1\le m-1$. Since $g\ge0$ is increasing on $[1,\infty)$ and $\int_1^mg(x)\,dx=m(\log m)^2$,
\[
 (m-1)a_j\le\frac m2L+mL^2,\qquad L=\log m .
\]
Now $\frac m2L+mL^2\le(m-1)(L^2+2L)$ is equivalent to $L\le\frac32m-2$. This holds since $\log m\le m-1\le\frac32m-2$ for $m\ge2$.

For the last assertion take $j=1$, and use $\|b_1^*\|=\|b_1\|\ge1$ from \eqref{ea:eq:housenorm}.
\end{proof}

\begin{lemma}\label{ea:lem:triangular}
Let $c(d)=d^{\lceil\log_2d\rceil}$. For every lower unitriangular $M\in\R^{d\times d}$ there is a lower unitriangular $U\in\Z^{d\times d}$ such that all entries of $UM$ and of $(UM)^{-1}$ have absolute value at most $c(d)$.
\end{lemma}

\begin{proof}
Induction on $d$; for $d=1$ take $U=(1)$. Let $d\ge2$, $h=\lceil d/2\rceil$, $h'=d-h$, and write
\[
 M=\begin{pmatrix}M_1&0\\ R&M_2\end{pmatrix},\qquad U=\begin{pmatrix}U_1&0\\ YU_1&U_2\end{pmatrix},
\]
where $U_1,U_2$ are given by induction for $M_1,M_2$, so $M'_i=U_iM_i$ have entries and inverse entries bounded by $c(h)$ and $c(h')$. With $Y=-\operatorname{round}(U_2RM_1'^{-1})$ (entrywise) and $\Theta=Y+U_2RM_1'^{-1}$, we have $|\Theta_{ab}|\le\frac12$ and
\[
 UM=\begin{pmatrix}M'_1&0\\ \Theta M'_1&M'_2\end{pmatrix},\qquad (UM)^{-1}=\begin{pmatrix}M_1'^{-1}&0\\ -M_2'^{-1}\Theta&M_2'^{-1}\end{pmatrix}.
\]
The entries of $\Theta M'_1$ and $M_2'^{-1}\Theta$ are at most $\frac h2c(h)$ and $\frac{h'}2c(h')$. Since $h'\le h\le d$ and $\lceil\log_2h\rceil=\lceil\log_2d\rceil-1$,
\[
 \max\Bigl(c(h),\ \frac h2c(h)\Bigr)\le d\cdot d^{\lceil\log_2d\rceil-1}=c(d),
\]
and, as $1\le h'\le h$ and $x\mapsto x^{\lceil\log_2x\rceil}$ is nondecreasing on $[1,\infty)$ (base and exponent are nondecreasing, and the base is $\ge1$),
\[
 \max\Bigl(c(h'),\ \frac{h'}2c(h')\Bigr)\le\max\Bigl(c(h),\ \frac h2c(h)\Bigr)\le c(d).
\]
\end{proof}

\begin{lemma}\label{ea:lem:basis}
There is a $\Z$-basis $\omega_1,\dots,\omega_d$ of $\OO_F$ such that
\[
 \overline{|\omega_j|}\le d\,c(d)\,e^{\delta_F},\qquad x=\sum_jc_j\omega_j\ \Longrightarrow\ |c_j|\le d^{3/2}c(d)\,e^{(\log d)^2+2\log d}\,\overline{|x|}\qquad(x\in\OO_F).
\]
\end{lemma}

\begin{proof}
Write $b_i=\sum_kM_{ik}b_k^*$ with $M$ lower unitriangular. Take $U$ from Lemma~\ref{ea:lem:triangular}, put $M'=UM$, $b'_i=\sum_jU_{ij}b_j=\sum_kM'_{ik}b_k^*$ and $\omega_i=\psi^{-1}(b'_i)$. Since $U$ is unimodular, $(\omega_i)$ is a $\Z$-basis of $\OO_F$.

\emph{Basis vectors.} By orthogonality of the $b_k^*$, \eqref{ea:eq:GSupper} and \eqref{ea:eq:housenorm},
\[
 \overline{|\omega_i|}\le\|b'_i\|=\Bigl(\sum_kM_{ik}'^2\|b_k^*\|^2\Bigr)^{1/2}\le\sqrt d\,c(d)\cdot\sqrt d\,e^{\delta_F}.
\]

\emph{Coordinates.} Let $x\in\OO_F$, $\psi(x)=\sum_k\xi_kb_k^*=\sum_ic_ib'_i$. Then $\xi=M'^{\top}c$, so $c=(M'^{-1})^{\top}\xi$. By Lemma~\ref{ea:lem:GSlower} and \eqref{ea:eq:housenorm},
\[
 |\xi_k|=\frac{|\langle\psi(x),b_k^*\rangle|}{\|b_k^*\|^2}\le\frac{\|\psi(x)\|}{\|b_k^*\|}\le\sqrt d\,e^{(\log d)^2+2\log d}\,\overline{|x|},\qquad |c_i|\le d\,c(d)\max_k|\xi_k| .
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{inp:monbasis}]
Put $L=\log d$. Then $\lceil\log_2d\rceil\le1+L/\log2\le1+\frac32L$, so $\log\bigl(d\,c(d)\bigr)\le2L+\frac32L^2$ and $\log\bigl(d^{3/2}c(d)\bigr)+L^2+2L\le\frac92L+\frac52L^2$. Both are at most $9(1+L)^2$. With $\omega_j$ from Lemma~\ref{ea:lem:basis} and $\overline{|x|}\le e^{h_\infty(x)}$,
\[
 h_\infty(\omega_j)\le9(1+L)^2+\delta_F=\delta'_F,\qquad |c_j|\le e^{9(1+L)^2}e^{h_\infty(x)}\le\exp\bigl(\delta'_F+h_\infty(x)\bigr).
\]
Let $r=\lceil\log_2(d+1)\rceil$. Then $d+1\le2^r\le2d\le4d$. Choose an injection $j\mapsto I_j$ from $\{0,\dots,d\}$ to the subsets of $\{1,\dots,r\}$ with $I_0=\varnothing$. Put $\beta_{I_0}=1$, $\beta_{I_j}=\omega_j$ $(1\le j\le d)$, and $\beta_I=0$ otherwise. Then $h_\infty(\beta_I)\le\delta'_F$. For $x\in\OO_F$ put $c_{I_j}=c_j$ $(j\ge1)$ and $c_I=0$ otherwise. These coordinates are unique, so $c=0$ for $x=0$.
\end{proof}

\subsection{The numerical bound}\label{ea:sss:numerics}
We prove Proposition~\ref{inp:numerics}. The bound uses the explicit values of $k^\sharp$ and $A_a(k)$ with which Lemmas~\ref{inp:closing} and~\ref{inp:testscale} are proved in \S\ref{ss:engcharp}:
\begin{equation}\label{ea:eq:explicit}
\begin{gathered}
 k^\sharp_{a,n}(k)=(2k+2)^{P_{a,n}},\qquad P_{a,n}=(4a+14)(2a+3)an+10(a+2),\\
 A_a(k)=100\,\beta aE^3A'\,Y^{2\beta}+100,\qquad \beta=a^2,\quad\kappa=20k^4,\\
 E=100(\beta+1)\kappa\bigl(10^4\beta^2(2\beta)^\beta\kappa+1\bigr),\qquad A'=4a\bigl(5+(\beta+2)E+2\beta\bigr),\\
 H=\bigl(3^{25+\beta}E^{\beta+2}\bigr)^{8a^2},\qquad Y=7aH\beta E^3A'^2 .
\end{gathered}
\end{equation}
With these values, Corollary~\ref{cor:ratnf} and Propositions~\ref{prop:ratcoord}, \ref{prop:balancing} give
\begin{equation}\label{ea:eq:Bchain}
\begin{gathered}
 B^{\rm len}_{n,b}(K)=\bigl(200(2KA_b(K))^3\bigr)^{E_n},\qquad B^{\rm rat}_{n,a}(k)=\bigl(B^{\rm len}_{n,5a^2}(k^\sharp_{a,n}(k))+1\bigr)k^\sharp_{a,n}(k),\\
 B^\sharp(k)=\bigl(10^4k^8(B^{\rm rat}_{n,54y^2}(1000k^8)+1)\bigr)^2,\qquad B^\flat_{n,y}(k)=100k^2\bigl(B^\sharp(8k^2)+1\bigr).
\end{gathered}
\end{equation}

For $f:\N\to\R_{\ge0}$ and $D\ge1$ write $f\preccurlyeq D$ if $f(k)\le(k+2)^D$ for all $k\in\N$. As $k+2\ge1$, $f\preccurlyeq D$ implies $f\preccurlyeq D''$ for $D''\ge D$.

\begin{lemma}\label{ea:lem:growth}
Let $f\preccurlyeq D$ and $g\preccurlyeq D'$. Then:
\begin{enumerate}
\item a constant $c\ge2$ satisfies $c\preccurlyeq\log_2c$; $1\preccurlyeq1$; and $ck^e\preccurlyeq\lceil\log_2c\rceil+e$ for $c\ge1$, $e\in\N$ with $\lceil\log_2c\rceil+e\ge1$;
\item $f+g\preccurlyeq D+D'$, $fg\preccurlyeq D+D'$, and $f^e\preccurlyeq eD$ for $e\ge1$;
\item if $g$ takes values in $\N$, then $f\circ g\preccurlyeq D(D'+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $k\in\N$ and $X=k+2\ge2$. (1) For $c\ge2$, $\log_2c\ge1$ and $c=2^{\log_2c}\le X^{\log_2c}$; $1\le X$; and for $c\ge1$, $e\in\N$,
\[
 ck^e\le2^{\lceil\log_2c\rceil}X^e\le X^{\lceil\log_2c\rceil+e} .
\]
(2) As $D,D'\ge1$, $a=X^D\ge2$ and $a'=X^{D'}\ge2$, so $a+a'\le aa'$ (i.e.\ $(a-1)(a'-1)\ge1$). Hence
\[
 f(k)+g(k)\le a+a'\le aa'=X^{D+D'},\qquad f(k)g(k)\le aa'=X^{D+D'},\qquad f(k)^e\le a^e=X^{eD}.
\]
(3) As $g(k)\in\N$ and $x\mapsto(x+2)^D$ is increasing on $\R_{\ge0}$, and as $X^{D'}+2\le X^{D'}+X^{D'}(X-1)=X^{D'+1}$ (from $X^{D'}(X-1)\ge2$),
\[
 f(g(k))\le(g(k)+2)^D\le\bigl(X^{D'}+2\bigr)^D\le X^{(D'+1)D}.
\]
\end{proof}

\begin{lemma}\label{ea:lem:numerics}
Let $0<n\le y$ and $Y_0=y+2$. With \eqref{ea:eq:consts}, \eqref{ea:eq:explicit} and \eqref{ea:eq:Bchain},
\[
 E_n\le2^{56}Y_0^3,\qquad B^\flat_{n,y}\preccurlyeq2^{222}Y_0^{43}.
\]
\end{lemma}

\begin{proof}
We use $\log_2(cY_0^e)\le\log_2c+eY_0$ (from $\log_2Y_0\le Y_0-1$) and Lemma~\ref{ea:lem:growth} without further mention.

\emph{$E_n$.} $\lambda_n\le85y+2094\le1047\,Y_0\le2^{11}Y_0$, so $530\lambda_n\le2^{21}Y_0$ and $E_n\le2^{14}Y_0\cdot2^{42}Y_0^2$.

\emph{$A_b$ for $b=5a^2$, $a=54y^2$.} Here $a\le2^6Y_0^2$, $b\le14580\,Y_0^4\le2^{14}Y_0^4$, $\beta=b^2\le2^{28}Y_0^8$ and $\log_2(2\beta)\le29+8Y_0\le18Y_0$. As functions of $K$, with $\kappa=20K^4\preccurlyeq9$:
\begin{align*}
 \log_2\bigl(10^4\beta^2(2\beta)^\beta\bigr)&\le14+(\beta+2)\cdot18Y_0\le2^{33}Y_0^9,\\
 E&\preccurlyeq(36+8Y_0)+9+(2^{33}Y_0^9+9)+1\le2^{34}Y_0^9=:e,\\
 A'&\preccurlyeq(16+4Y_0)+(31+8Y_0)+(29+8Y_0)+e\le2^{35}Y_0^9,\\
 H&\preccurlyeq8\beta\bigl((25+\beta)\log_23+(\beta+2)e\bigr)\le2^{95}Y_0^{25},\\
 Y&\preccurlyeq(45+12Y_0)+2^{95}Y_0^{25}+3e+2\cdot2^{35}Y_0^9\le2^{96}Y_0^{25},\\
 A_b&\preccurlyeq(52+12Y_0)+3e+2^{35}Y_0^9+2\beta\cdot2^{96}Y_0^{25}+7\le2^{126}Y_0^{33}.
\end{align*}
In the bound for $A'$, the term $31+8Y_0$ bounds the exponents of the constant $5$ and of the factor $\beta+2$ together: $\lceil\log_25\rceil+\lceil\log_2(\beta+2)\rceil\le3+28+8Y_0$.

\emph{$B^{\rm len}$ and $B^{\rm rat}$.} $2KA_b(K)\preccurlyeq2+2^{126}Y_0^{33}$, so
\[
 B^{\rm len}_{n,b}\preccurlyeq E_n\bigl(8+3(2+2^{126}Y_0^{33})\bigr)\le2^{56}Y_0^3\cdot2^{128}Y_0^{33}=2^{184}Y_0^{36}.
\]
Next $P_{a,n}\le2^9Y_0^2\cdot2^8Y_0^2\cdot2^6Y_0^3+2^{10}Y_0^2\le2^{24}Y_0^7$ and $2k+2\le(k+2)^2$, so $k^\sharp\preccurlyeq2^{25}Y_0^7$. Hence
\[
 B^{\rm len}_{n,b}\circ k^\sharp\preccurlyeq2^{184}Y_0^{36}(2^{25}Y_0^7+1)\le2^{210}Y_0^{43},\qquad B^{\rm rat}_{n,a}\preccurlyeq2^{210}Y_0^{43}+1+2^{25}Y_0^7\le2^{211}Y_0^{43}.
\]

\emph{$B^\sharp$ and $B^\flat$.} $1000k^8\preccurlyeq18$, $10^4k^8\preccurlyeq22$, $8k^2\preccurlyeq5$ and $100k^2\preccurlyeq9$. Therefore
\[
 B^\sharp\preccurlyeq2\bigl(19\cdot2^{211}Y_0^{43}+1+22\bigr)\le2^{218}Y_0^{43},\qquad B^\flat_{n,y}\preccurlyeq6\cdot2^{218}Y_0^{43}+1+9\le2^{222}Y_0^{43}.
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{inp:numerics}]
Let $0<n\le y\le k$ and $Y_0=y+2\ge3$. Since $2^{222}\le3^{141}\le Y_0^{141}$ and $2^{56}\le Y_0^{36}$, Lemma~\ref{ea:lem:numerics} gives
\[
 B^\flat_{n,y}(k)\le(k+2)^{Y_0^{184}}\le(k+2)^{(y+2)^{10000}},\qquad E_n\le Y_0^{39}\le(y+2)^{10000}.
\]
\end{proof}

\section{Grid interpolation and lengths in characteristic \texorpdfstring{$p$}{p}}\label{ss:engcharp}
\sectionopening{We prove the characteristic $p$ statements used in \S\ref{sssec:closing} and \S\ref{sssec:engtolength}. We prove Lemma~\ref{inp:stagestructure} completely (\S\ref{ec:sss:stage}). We prove Lemma~\ref{inp:closing} completely (\S\S\ref{ec:sss:system}--\ref{ec:sss:closing}): the construction of the test system and the choice of parameters (\S\ref{ec:sss:system}), the interpolation for one Witt vector at integer points (Lemma~\ref{ec:inp:gridone}), the interpolation on an integer grid (Lemma~\ref{ec:inp:grid}) and the membership of products in the stage spaces (Lemma~\ref{ec:inp:member}) (\S\ref{ec:sss:inputs}), and the upper bound, the lower bound and the final count (\S\ref{ec:sss:closing}). We deduce Lemma~\ref{inp:testscale} (\S\ref{ec:sss:testscale}) from a comparison statement for a single pair of expressions (Lemma~\ref{ec:inp:compare}), valid for every realization satisfying the conditions (R1)--(R7) of \S\ref{sssec:engine}; we deduce Lemma~\ref{ec:inp:compare} from its form at a fixed number of basic coordinates (Lemma~\ref{ec:lem:comparegen}), which we reduce to standard realizations, i.e.\ realizations with the identity matrix (Lemma~\ref{ec:inp:comparecore}), by proving that normalized dimensions of realized expressions do not depend on the realization (Lemma~\ref{ec:lem:realindep}); the standard case is proved in \S\ref{ss:compare} using Lemma~\ref{cm:inp:glift} (the form (B) of the blocks of the Frobenius block datum of (R7)) (the interpolation properties (J1)--(J3) and the degeneration property (Dg) are proved, Theorems~\ref{gm:thm:J12}, \ref{gm:thm:J3}, \ref{gm:thm:degen}), from which a joint Gaussian cell system (Proposition~\ref{cm:inp:gauss}), an approximate action of Witt vectors compatible with Frobenius (Proposition~\ref{cm:prop:frob}), a graded lift of $[O,M]$ (Proposition~\ref{cm:prop:glift}), polynomial operators on it (Proposition~\ref{cm:prop:poly}) and the restriction to a good box (Proposition~\ref{cm:inp:model}) are proved there.}

Throughout, $\mathcal T$ is a test system, $\mathfrak s$ a scaling datum, and $\beta=(l,h)$ with $l\in\iota$, $0\le h<n_l$ runs over the \emph{basic coordinates} of $\mathcal T$; $b_{\mathcal T}$ is their number and $e_\beta$ the indicator of $\beta$.

\subsection{The lift and the stage expressions}\label{ec:sss:lift}
We make explicit the lift $\mathsf x\mapsto\mathsf x^{\mathfrak s}$ of \S\ref{sssec:engine} and the structural conditions referred to in Lemmas~\ref{inp:stagestructure} and~\ref{inp:testscale}.

\emph{Lifted atoms.} A lifted atom is a quadruple $\langle u,s,t,x\rangle$ with $u\in V\times\{0,1\}$, $s,t:\{\beta\}\to[0,\infty)$ and $x\in\R$; it is realized as the step of $\xi$ at the point $Y_v$ $(u=(v,\epsilon))$, with weights $(s,t)$ and threshold $x\sigma$. Put $o'=(o,0)$. For each occurrence of a test atom based at a point $v$ in an expression of the test list we use the copy $(v,1)$ when the occurrence belongs to $S_r$ or to $\mathrm T(z_r,\{\varpi_f\},\theta_r)$ (``lifted at the stage point''), and $(v,0)$ otherwise (``lifted at the origin''). With $A=A_{\mathfrak s}$, $N=N_{\mathfrak s}$, $\epsilon=\epsilon_{\mathfrak s}$ and $|S|_{\mathcal T}=\#\{\beta:l\in S\}$ put
\begin{align*}
 \langle\mathrm T(v,S,\theta)\rangle&=\langle(v,\epsilon_0),1_S,0,|S|_{\mathcal T}A-\theta N\rangle,\qquad
 \langle\mathrm C(\omega,\gamma)\rangle=\langle o',0,\omega,\gamma N\rangle,\\
 \mathsf M&=\bigwedge_\beta\bigl(\langle o',e_\beta,e_\beta,A\rangle\wedge\langle o',0,e_\beta,0\rangle\bigr),\\
 \mathsf O&=\mathsf M\wedge\Bigl(\langle o',0,1,N\rangle\vee\bigvee_\beta\langle o',e_\beta,e_\beta,A+\epsilon N\rangle\Bigr),
\end{align*}
where $1_S(\beta)=1$ if $l\in S$ and $0$ otherwise, $\omega(\beta)=\omega_l$, $1(\beta)=1$, and $\epsilon_0\in\{0,1\}$ is the copy just described. The lift of an atom $\mathsf a$ and of an expression is
\begin{equation}\label{ec:eq:lift}
 \mathsf a^{\mathfrak s}=(\mathsf M\wedge\langle\mathsf a\rangle)\vee\mathsf O,\quad(\mathsf x\vee\mathsf x')^{\mathfrak s}=\mathsf x^{\mathfrak s}\vee\mathsf x'^{\mathfrak s},\quad(\mathsf x\wedge\mathsf x')^{\mathfrak s}=\mathsf x^{\mathfrak s}\wedge\mathsf x'^{\mathfrak s}.
\end{equation}
The steps $\langle o',0,e_\beta,0\rangle$ are the \emph{coordinate steps of weight one}, and $\langle\mathsf a\rangle$ is the single step of (L7). In Definition~\ref{def:lengthdatum} the axioms are read for all expressions in lifted atoms (in particular for $\mathsf M$, $\mathsf O$, $\mathsf M\wedge\langle\mathsf a\rangle$).

\emph{Points.} A lifted expression is realized at a family of points $Y:V\times\iota\to\W$; the copy $\epsilon_0$ is forgotten, so an atom with $u=(v,\epsilon_0)$ is realized with the matrix $M(Y_v,w)$ of \eqref{eq:realmatrix}. Throughout, the origin carries the point $0$:
\begin{equation}\label{ec:eq:Yo}
 Y_o=0,\qquad\text{hence}\qquad M(Y_o,w)=w .
\end{equation}
In the applications this holds because $y_o=0$ for admissible $(y,e)$ (Definition~\ref{def:admissibleye}), so that $Y_o=q^{-e_{o,l}}\tau(0)=0$ in Proposition~\ref{prop:engine} and $\operatorname{Fr}^{\,1-n_l}(Y_{o,l})=0$ in the proof of Proposition~\ref{prop:lengthnf}. Under \eqref{ec:eq:Yo}, the atoms of $\mathsf M$, $\mathsf O$ and the steps $\langle\mathrm C(\omega,\gamma)\rangle$, which are attached to $o'$, are realized with the matrix $w$ itself, independently of $Y$, and $\langle\mathrm T(v,S,\theta)\rangle$ is realized at $Y_v$ for either copy.

Thus the lift \eqref{ec:eq:lift}, realized at $Y$, coincides atom by atom with the single-copy lift of Lemma~\ref{ec:inp:compare} realized at $Y$.

\emph{Bounded type and base.} A lifted atom $\langle(v,\epsilon_0),s,t,x\rangle$ is of \emph{bounded type} if $s,t\le1$, some value of $s$ or $t$ is at least $\frac12$, $|x|\le2m^3$, and $v\in V_{\rm sm}$ when $\epsilon_0=0$. It is \emph{based at $z\in V$} if $(v,\epsilon_0)=(z,1)$, or $(v,\epsilon_0)=o'$ and $s\le t$; it is \emph{based at the origin} if $\epsilon_0=0$.

\emph{Structural conditions.} A test atom is of bounded type at level $k'$ if it is $\mathrm T(v,S,\theta)$ with $S\ne\emptyset$, $0\le\theta\le k'$, or $\mathrm C(\omega,\gamma)$ with $\omega\le1$, $\max_l\omega_l\ge\frac12$, $0\le\gamma\le k'$. The structural conditions on $\mathcal T$ are:
\begin{enumerate}
\item[(W1)] $\iota\ne\emptyset$, $k\ge1$, $\frac2k\le\tau_l\le2-\frac1k$, $|\iota|\le k$, $n\le k$, $1\le n_l\le n$, $o\in V_{\rm sm}$, at most one marked entry per stage, and $n_{\varpi_f}=1$ at marked entries;
\item[(W2)] $S_r=\mathrm T(z_r,T_r,\theta_r)$ is a single atom, and with $O_f=\mathrm T(o,\{\varpi_f\},g_f+\theta_r)$,
\[
 K_r=\mathrm C(\omega_r,\gamma_r)\vee\bigvee_f(P_f\wedge O_f),\qquad |K_r|=1+\sum_f(|P_f|+1),\qquad\sum_r|K_r|\le k ;
\]
\item[(W3)] for every $k'\ge k$: $S_r$, $\mathrm C(\omega_r,\gamma_r)$, $O_f$ and $\mathrm T(z_r,\{\varpi_f\},\theta_r)$ are of bounded type at level $k'$, the atoms of $P_f$ are of bounded type at level $k'$ and based at small points, $0\le\gamma_r\le k$ and $0\le g_f\le k$.
\end{enumerate}
In particular $|P_f|+|O_f|\le|K_r|\le k$, and $g_f\le k$, $0\le\gamma_r\le k$ (so the bounds $g_f\le3k$, $\gamma_r\le3k^2$ used in \S\ref{sssec:engtolength} hold).

\subsection{Proof of Lemma~\ref{inp:stagestructure}}\label{ec:sss:stage}
We verify (S1)--(S3) from \eqref{ec:eq:lift} and (W1)--(W3). Assume $(\mathcal T,\mathfrak s)\models m$; thus $k\le m$, $A\le m$, $\epsilon\le1$, $N\le1$, and
\begin{equation}\label{ec:eq:bT}
 1\le b_{\mathcal T}\le|\iota|\,n\le k^2\le m^2 .
\end{equation}

\begin{lemma}\label{ec:lem:liftcount}
For every test expression $\mathsf x$, $|\mathsf x^{\mathfrak s}|=(5b_{\mathcal T}+2)|\mathsf x|\le7m^2|\mathsf x|$, and $[\mathsf x^{\mathfrak s}]\le[\mathsf M]\le[\langle o',0,e_\beta,0\rangle]$ for every $\beta$.
\end{lemma}

\begin{proof}
$|\mathsf M|=2b_{\mathcal T}$ and $|\mathsf O|=|\mathsf M|+1+b_{\mathcal T}$, so $|\mathsf a^{\mathfrak s}|=|\mathsf M|+1+|\mathsf O|=5b_{\mathcal T}+2\le7b_{\mathcal T}\le7m^2$ by \eqref{ec:eq:bT}; the count is additive over atoms.

Since $[\cdot]$ is compatible with $\vee,\wedge$, $[\mathsf M\wedge\langle\mathsf a\rangle]\le[\mathsf M]$ and $[\mathsf O]\le[\mathsf M]$, hence $[\mathsf a^{\mathfrak s}]\le[\mathsf M]$; joins and meets of elements $\le[\mathsf M]$ are $\le[\mathsf M]$. Finally $\mathsf M$ is a meet containing $\langle o',0,e_\beta,0\rangle$.
\end{proof}

\begin{lemma}\label{ec:lem:bounded}
Let $\mathsf a$ be a test atom of bounded type at level $k$. Every atom of $\mathsf a^{\mathfrak s}$ other than $\langle\mathsf a\rangle$ is of bounded type, and so is $\langle\mathsf a\rangle$ if $\mathsf a$ is lifted at a stage point or is a $\mathrm C$-atom or a $\mathrm T$-atom at a small point. If $\mathsf a$ is lifted at the stage point $z_r$, all atoms of $\mathsf a^{\mathfrak s}$ are based at $z_r$.

If $\mathsf a$ is lifted at the origin and is a $\mathrm C$-atom or a $\mathrm T$-atom at a small point, all atoms of $\mathsf a^{\mathfrak s}$ are of bounded type and based at the origin.
\end{lemma}

\begin{proof}
The atoms of $\mathsf M,\mathsf O$ are at $o'$ with $s\le t$, weights in $\{0,1\}$, some weight $1$, thresholds $A,0,N,A+\epsilon N\in[0,m+1]\subset[0,2m^3]$, and $o\in V_{\rm sm}$. For $\mathrm T(v,S,\theta)$: $1_S$ has a value $1$ since $S\ne\emptyset$ and $n_l\ge1$, and
\[
 \bigl||S|_{\mathcal T}A-\theta N\bigr|\le b_{\mathcal T}A+\theta N\le m^3+m\le2m^3 .
\]
For $\mathrm C(\omega,\gamma)$: $\omega\le1$, $\max\omega\ge\frac12$, $0\le\gamma N\le k\le m$, the point is $o'$ and $0\le\omega$. The base assertions follow from the choice of copy, since every atom at $o'$ has $s\le t$.
\end{proof}

\begin{lemma}\label{ec:lem:nonneg}
Let $\mathcal L$ be a length datum and $A\le A'$ in $\mathfrak L$. Then $\Delta_{r,f}(A,A')\le0$.
\end{lemma}

\begin{proof}
$\operatorname{rel}(A,A')=\lambda(A)-\lambda(A\wedge A')=0$; apply (L2).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{inp:stagestructure}]
\emph{(S1).} By (W2), $|S_r|=1$ and $|P_f|+|O_f|\le|K_r|\le k\le m$. Lemma~\ref{ec:lem:liftcount} gives $|S_r^{\mathfrak s}|\le7m^2$, $|K_r^{\mathfrak s}|\le7m^3$ and $|P_f^{\mathfrak s}|+|O_f^{\mathfrak s}|\le7m^3\le14m^3$.

By (W3) at level $k$ and Lemma~\ref{ec:lem:bounded}, the atoms of $S_r^{\mathfrak s}$ are of bounded type and based at $z_r$, and those of $K_r^{\mathfrak s},P_f^{\mathfrak s},O_f^{\mathfrak s}$ are of bounded type and based at the origin; for $K_r$ we use that $\mathrm C(\omega_r,\gamma_r)$, $O_f$ (at $o\in V_{\rm sm}$) and the atoms of $P_f$ (at small points) are of bounded type.

\emph{(S2).} The first assertion is Lemma~\ref{ec:lem:liftcount}. By (W2) and compatibility of $[\cdot]$ with $\vee,\wedge$,
\[
 [K_r]=[\mathrm C(\omega_r,\gamma_r)]\vee\bigvee_f\bigl([P_f]\wedge[O_f]\bigr).
\]
Hence $[P_f]\wedge[O_f]\le[K_r]$. By Lemma~\ref{ec:lem:liftcount}, $[S_r]\vee[K_r]\le[\mathsf M]$, so for the single step $\langle\mathrm C(\omega_r,\gamma_r)\rangle$ of (L8), by \eqref{ec:eq:lift},
\[
 ([S_r]\vee[K_r])\wedge\langle\mathrm C(\omega_r,\gamma_r)\rangle\le[\mathsf M]\wedge\langle\mathrm C(\omega_r,\gamma_r)\rangle\le[\mathrm C(\omega_r,\gamma_r)^{\mathfrak s}]\le[K_r].
\]

\emph{(S3).} Write $\Delta=\Delta_{r,f}$, $M=[\mathsf M]$, $O=[\mathsf O]$, $Y=[\langle T_f\rangle]$, $Y'=[\langle O_f\rangle]$, so that by \eqref{ec:eq:lift}
\[
 [T_f]=(M\wedge Y)\vee O,\qquad [O_f]=(M\wedge Y')\vee O=:X .
\]
By Lemma~\ref{ec:lem:bounded}, the atoms of $\mathsf M\wedge\langle T_f\rangle$ and of $\mathsf O$ are of bounded type and based at $z_r$, and those of $\mathsf M$ and $\langle O_f\rangle$ are of bounded type and based at the origin; in both cases the total number of atoms is at most $7m^2\le w$. Lemma~\ref{lem:iobound} gives
\[
 \iota_0(M\wedge Y,O)\le3w\varepsilon,\qquad\iota_0(M,Y')\le3w\varepsilon .
\]
Now apply (L3) in the first argument, Lemma~\ref{ec:lem:nonneg} with $O\le X$, the triangle inequality of (L2), Lemma~\ref{ec:lem:nonneg} with $M\wedge Y'\le X$, (L3) in the second argument, Lemma~\ref{ec:lem:nonneg} with $M\wedge Y\le M$ and $M\wedge Y\le Y$, and (L7):
\begin{align*}
 \Delta([T_f],X)&\le\Delta(M\wedge Y,X)+\Delta(O,X)+\iota_0(M\wedge Y,O)\le\Delta(M\wedge Y,X)+3w\varepsilon,\\
 \Delta(M\wedge Y,X)&\le\Delta(M\wedge Y,M\wedge Y')+\Delta(M\wedge Y',X)\le\Delta(M\wedge Y,M\wedge Y'),\\
 \Delta(M\wedge Y,M\wedge Y')&\le\Delta(M\wedge Y,M)+\Delta(M\wedge Y,Y')+\iota_0(M,Y')\le\Delta(M\wedge Y,Y')+3w\varepsilon,\\
 \Delta(M\wedge Y,Y')&\le\Delta(M\wedge Y,Y)+\Delta(Y,Y')\le\varepsilon .
\end{align*}
Hence $\Delta_{r,f}([T_f],[O_f])\le(6w+1)\varepsilon\le7w\varepsilon$, as $w\ge1$ and $\varepsilon\ge0$.
\end{proof}

\subsection{Two facts on lengths}\label{ec:sss:lengthfacts}
We record the properties of $\ell_N$ (Definition~\ref{def:lengthp}) used in the closing argument. Fix $N$ and $Y:V\to\W^\iota$; write $\ell=\ell^Y_N$. For a set $S$ of coordinates, $\operatorname{wt}_S$ is the $1_S$-weight.

\begin{lemma}\label{ec:lem:lengthfacts}
\begin{enumerate}
\item $\ell(\mathsf x,\mathsf x')=0$ if $\mathcal P(\mathsf x')\subset\mathcal P(\mathsf x)$, and $\ell(\mathsf x,\mathsf x')\le\ell(\mathsf x'',\mathsf x')$ if $\mathcal P(\mathsf x'')\subset\mathcal P(\mathsf x)$.
\item $\ell(\mathsf x,\mathsf x'\wedge\mathsf x'')\le\ell(\mathsf x,\mathsf x')+\ell(\mathsf x,\mathsf x'')$.
\item Let $v,v'\in V$, $S\subset S'$, $\theta\ge0$, and assume $(Y_v)_l=(Y_{v'})_l$ for $l\in S$. Then $\mathcal P(\mathrm T(v,S,\theta))\subset\mathcal P(\mathrm T(v',S',\theta))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Both follow from \eqref{eq:lengthP}, since $\dim\mathcal P(\mathsf x')-\dim(U\cap\mathcal P(\mathsf x'))$ decreases as $U$ grows.

(2) Put $A=\mathcal P(\mathsf x')$, $B=\mathcal P(\mathsf x'')$, $C=\mathcal P(\mathsf x)$, so $\mathcal P(\mathsf x'\wedge\mathsf x'')=A+B$. The map $A\oplus B\to(A+B)/((A+B)\cap C)$ is onto and vanishes on $(A\cap C)\oplus(B\cap C)$. Hence $\dim(A+B)-\dim((A+B)\cap C)\le(\dim A-\dim A\cap C)+(\dim B-\dim B\cap C)$.

(3) Let $\delta\in\W^\iota$ with $Y_{v'}=Y_v+\delta$; then $\delta_l=0$ for $l\in S$. Let $P\in\mathcal P(\mathrm T(v,S,\theta))$, so every monomial of $P(Y_v+\mathbf X)$ has $\operatorname{wt}_S>\theta N$. By associativity of Witt addition $P(Y_{v'}+\mathbf X)=P(Y_v+(\delta+\mathbf X))$. For $l\in S$ the vector $(\delta+\mathbf X)_l$ is $\mathbf X_l$; for $l\notin S$ it involves only the variables of $l$.

So the substitution sends a monomial of $\operatorname{wt}_S$ equal to $c$ to a combination of monomials of $\operatorname{wt}_S$ equal to $c$. Hence every monomial of $P(Y_{v'}+\mathbf X)$ has $\operatorname{wt}_{S'}\ge\operatorname{wt}_S>\theta N$.
\end{proof}

\begin{lemma}\label{ec:lem:dimratio}
Let $0<c\le1$ and let $m$ be the number of variables $X_{l,h}$. Then $\dim\mathcal P_{<cN}\ge(c/3)^m\dim\mathcal P_N$.
\end{lemma}

\begin{proof}
Monomials correspond to exponent vectors $e\in\N^m$; let $\operatorname{wt}(e)=\sum e_\beta w_\beta$ with $w_\beta\in(0,1]$. Put $\varphi(e)_\beta=\lfloor ce_\beta/2\rfloor$. Then $\operatorname{wt}(\varphi(e))\le\frac c2\operatorname{wt}(e)<cN$ if $\operatorname{wt}(e)<N$, and each fibre of $\varphi$ has at most $\lceil2/c\rceil^m\le(3/c)^m$ elements.
\end{proof}

\subsection{The test system of the closing argument}\label{ec:sss:system}
Using the notation of \S\ref{ea:sss:numerics}, we construct $\mathcal T^\sharp$ and fix its parameters. Let $0<n\le a\le k$, $|\iota|,|\kappa|\le a$, $0\le s\le a$, $\pi:\{0,\dots,s-1\}\to\iota$, $g_j\in\N$, $g_j\le k$, $0\le\tau_l\le\frac14$, $\gamma_j\ge0$ and $0\le\chi_j\le\frac14$ with
\begin{equation}\label{ec:eq:hyp}
 \gamma_j+\tfrac1k\le g_j\chi_j\qquad(j<s).
\end{equation}
In particular $g_j\chi_j>0$, so $g_j\ge1$ (as $g_j\in\N$) and $\chi_j>0$. Put $\Pi=2k+2$ and let $k^\sharp=\Pi^{P_{a,n}}$ be as in \eqref{ea:eq:explicit}; as $P_{a,n}\ge40$ and $\Pi\ge2(k+1)$, $k^\sharp\ge\Pi^5\ge32(k+1)^5\ge\max(2k,12k^3)$.

\emph{The case $s=0$.} Put $\epsilon=\frac1{12k^2}$, $\widehat\tau_l=\max(2,\lceil k^\sharp(\tau_l+\epsilon/k)\rceil)/k^\sharp$ (the formula of \eqref{ec:eq:params}, which does not involve $j$ or $s$) and $B_0=0$. Let $\mathcal T^\sharp$ have the coordinates $X_l$ $(l\in\iota)$, $Y_c$ $(c\in\kappa)$ and $Z_*$, all of depth $n$, the single point $o$ (small), no stages, and the weights $\tau^\sharp=\widehat\tau_l$ on $X_l$ and $\tau^\sharp=1$ on $Y_c$, $Z_*$.

Then (1) of Lemma~\ref{inp:closing} holds: $k^\sharp\ge2k$; there are $|\iota|+|\kappa|+1\le2a+1\le5a^2$ coordinates; $k\log((k+1)(B_0+1))=k\log(k+1)\le k^2\le k^\sharp/2$; by \eqref{ec:eq:round} (which uses only $\epsilon$, $k^\sharp\ge12k^3$ and $\tau_l\le\frac14$), $\tau^\sharp\ge\tau_l+\epsilon/k\ge\tau_l+1/k^\sharp$ on $X_l$ and $2/k^\sharp\le\tau^\sharp\le1$; (W1) at level $k^\sharp$ holds, as the set of coordinates contains $Z_*$, $|\iota|+|\kappa|+1\le k^\sharp$, $n\le k^\sharp$ and $o$ is small; and (W2), (W3) concern stages and are vacuous. The conclusion of Lemma~\ref{inp:closing} holds since $\mathcal W_0=0$ \eqref{eq:Wrec}. From now on $1\le s\le a$.

\emph{Parameters.} For $1\le j\le s$ put
\begin{equation}\label{ec:eq:params}
\begin{gathered}
 \epsilon=\frac1{12k^2},\quad L=k^2+k,\quad a_0=0,\quad a_j=\frac1{4L}\Bigl(\frac\epsilon{k^2}\Bigr)^{s-j},\quad\theta=\frac{a_1\epsilon}{20k^2},\\
 c_j=(1+2(s-j))\theta,\quad h_j=\theta+L\sum_{j<j'\le s}a_{j'},\quad G_j(g)=\max\bigl(0,\,g(a_j-2a_{j-1}-4\theta)-4\theta\bigr),\\
 \widehat\tau_l=\frac{\max(2,\lceil k^\sharp(\tau_l+\epsilon/k)\rceil)}{k^\sharp},\qquad\widehat\gamma_j=\frac{\lceil k^\sharp(\gamma_j+2\epsilon)\rceil}{k^\sharp},\qquad\Gamma_j(\gamma')=a_j\gamma'+c_j+\theta .
\end{gathered}
\end{equation}
The formulas for $c_j$ and $h_j$ in \eqref{ec:eq:params} are also used for $j=0$. Then $a_{j-1}\le a_j\epsilon/k^2$, $\theta\le a_j\epsilon/(20k^2)$, $c_j+\theta\le2s\theta\le2k\theta$, and
\begin{equation}\label{ec:eq:round}
 \tau_l+\tfrac\epsilon k\le\widehat\tau_l\le\tau_l+\tfrac\epsilon k+\tfrac2{k^\sharp}\le1,\qquad\gamma_j+2\epsilon\le\widehat\gamma_j\le\gamma_j+2\epsilon+\tfrac1{k^\sharp}.
\end{equation}

\emph{Coordinates and points.} The coordinates of $\mathcal T^\sharp$ are $X_l$ $(l\in\iota)$, $Y_c$ $(c\in\kappa)$, $U_j$ $(j<s)$, $C_{j,l}$ $(j<s,\ l\in\iota)$ and one more coordinate $Z_*$; all have depth $n$ except $U_j$, which has depth one. For $i<s$ let $T_i$ be the set of all coordinates except $C_{j,l}$ with $j>i$, and $T_*=\{Y_c\}\cup\{Z_*\}$. For $x\in\W^\iota$ and $i<s$ let $\Xi_i(x)$ be the point with
\[
 X=x,\quad Y_c=\rho_c(x),\quad U_j=x_{\pi(j)},\quad C_{j,\cdot}=x\ (j\le i),\quad C_{j,\cdot}=0\ (j>i),\quad Z_*=0,
\]
where a coordinate of depth $n_l$ is entered through $\operatorname{Fr}^{n-n_l}$. Let $M_0=\lceil k/\theta\rceil$ and $B_0=(n-1)!\,(2n|\iota|M_0+1)^n$. The points are the origin $o$, the graph points $v_i$ $(i<s)$, and the grid points $(i,x)$ with $i<s$, $x\in\{0,\dots,B_0\}^\iota$; the small points are $o$ and the grid points. The family attached to $z$ with $\rho(z)=0$ is $Y_o=0$, $Y_{v_i}=\Xi_i(z)$ and $Y_{(i,x)}=\Xi_i(x)$; note that the $Y$-coordinates of $Y_{v_i}$ vanish.

\emph{Stages.} Put $O=\mathrm T(o,T_*,\theta)$ and $H_i=\bigvee_{x}\mathrm T((i,x),T_i,2\theta)$, and define recursively
\begin{align*}
 \operatorname{Pre}_0&=O,\qquad P_i=\operatorname{Pre}_i\wedge H_i\wedge O,\qquad\operatorname{Pre}_{i+1}=\operatorname{Pre}_i\wedge K_i,\\
 K_i&=\mathrm C(\omega_i,\Gamma_{i+1}(\widehat\gamma_i))\vee\bigl(P_i\wedge\mathrm T(o,\{U_i\},G_{i+1}(g_i)+\theta)\bigr),
\end{align*}
where $\omega_i=\widehat\tau_l$ on $X_l$ and on $C_{j,l}$ $(j\le i)$, $\omega_i=0$ on $C_{j,l}$ $(j>i)$, and $\omega_i=1$ on $Y_c,U_j,Z_*$. Stage $i$ has point $v_i$, $S_i=\mathrm T(v_i,T_i,\theta)$, weight vector $\omega_i$, $\gamma=\Gamma_{i+1}(\widehat\gamma_i)$, $\theta_i=\theta$ and one marked entry $(U_i,G_{i+1}(g_i),P_i)$. In terms of spaces,
\begin{align*}
 \mathcal P(P_i)&=\mathcal P(O)+\sum_{j<i}\mathcal P(K_j)+\mathcal P(H_i),\\
 \mathcal P(K_i)&=\mathcal P(\mathrm C(\omega_i,\Gamma_{i+1}))\cap\bigl(\mathcal P(P_i)+\mathcal P(\mathrm T(o,\{U_i\},G_{i+1}+\theta))\bigr).
\end{align*}
The weights on coordinates are $\tau^\sharp=\widehat\tau_l$ on $X_l$ and $C_{j,l}$, and $\tau^\sharp=1$ otherwise.

\begin{lemma}[Margins]\label{ec:lem:margin}
For $i<s$, with $j=i+1$, $G=G_j(g_i)$ and $\Gamma=\Gamma_j(\widehat\gamma_i)$,
\[
 \Gamma+a_j\epsilon\le\chi_iG\le\frac{a_jk^2}3 .
\]
\end{lemma}

\begin{proof}
Write $a=a_j$. By $\chi_ig_i\le\frac k4$, $a_{j-1}\le a\epsilon/k^2$ and $\theta\le a\epsilon/(20k^2)$,
\[
 \chi_iG\ge\chi_ig_ia-\chi_ig_i(2a_{j-1}+4\theta)-4\chi_i\theta\ge\chi_ig_ia-a\epsilon\Bigl(\frac1{2k}+\frac1{20k}+\frac1{20k^2}\Bigr).
\]
By \eqref{ec:eq:hyp}, $\chi_ig_ia\ge a\gamma_i+a/k$. By \eqref{ec:eq:round} and $c_j+\theta\le2k\theta\le a\epsilon/(10k)$,
\[
 \Gamma+a\epsilon\le a\gamma_i+3a\epsilon+\frac a{k^\sharp}+\frac{a\epsilon}{10k}.
\]
Since $3\epsilon=\frac1{4k^2}$, $\epsilon\le\frac1{12k}$ and $k^\sharp\ge4k$, the difference of the two bounds is at least $a\bigl(\frac1k-\frac1{4k}-\frac1{4k}-\frac1{12k}\bigr)>0$. For the upper bound, $G\le g_ia$ and $\chi_ig_i\le\frac k4$.
\end{proof}

\begin{lemma}[Numerics]\label{ec:lem:ksharp}
Let $b^\sharp$ be the number of basic coordinates of $\mathcal T^\sharp$. Then
\[
 \frac3\theta\le\Pi^{4s+6},\qquad M_0\le\Pi^{4s+7},\qquad B_0+1\le\Pi^{n(4a+10)},\qquad b^\sharp+1\le(2a+3)an+1,
\]
and $(4k^4+1)^s(3/\theta)^{b^\sharp+1}<k^\sharp/\Pi$. Moreover $k^\sharp\ge\Pi^5\ge\max\bigl(16k^4,\,24k^3,\,(4k^2+2k+1)k\bigr)$, $\theta k^\sharp\ge3$, and $k\log((k+1)(B_0+1))\le k^\sharp/2$.
\end{lemma}

\begin{proof}
From \eqref{ec:eq:params},
\[
 3/\theta=60k^2/(a_1\epsilon)=2880k^4L(12k^4)^{s-1}.
\]
Since $12k^4\le\Pi^4$ and $2880k^4L\le5760k^6\le\Pi^{10}$ (as $\Pi\ge4$), $3/\theta\le\Pi^{4s+6}$, and $M_0\le k/\theta+1\le\Pi^{4s+7}$. Next $(n-1)!\le k^{n-1}<\Pi^{n}$ (as $n\le k$), so $(n-1)!\le\Pi^n-1$, and $2n|\iota|M_0+1\le\Pi^{4s+9}$, so $B_0\le(\Pi^n-1)\Pi^{n(4s+9)}\le\Pi^{n(4s+10)}-1$, i.e.\ $B_0+1\le\Pi^{n(4s+10)}\le\Pi^{n(4a+10)}$.

The coordinates of depth $n$ number at most $a^2+2a+1$ and those of depth one at most $a$, so
\[
 b^\sharp\le n(a^2+2a+1)+a=(2a+3)an-\bigl(n(a^2+a-1)-a\bigr)\le(2a+3)an .
\] Since $4k^4+1\le\Pi^4$,
\[
 (4k^4+1)^s(3/\theta)^{b^\sharp+1}\le\Pi^{4a+(4a+6)((2a+3)an+1)}\le\Pi^{(4a+14)(2a+3)an+8a+6}\le\Pi^{P_{a,n}-2}.
\]
Since $P_{a,n}\ge40$ and $\Pi\ge2(k+1)$, $k^\sharp\ge\Pi^5\ge32(k+1)^5$, which exceeds $16k^4$, $24k^3$ and $7k^3\ge(4k^2+2k+1)k$. Since $P_{a,n}\ge10(a+2)\ge4s+6$, $\theta k^\sharp\ge3\Pi^{P_{a,n}-4s-6}\ge3$. For the last assertion, by $B_0+1\le\Pi^{n(4a+10)}$, $k+1\le\Pi$, $k\le\Pi$, $\log\Pi\le\Pi$ and $P_{a,n}\ge n(4a+10)+2$,
\[
 k\log\bigl((k+1)(B_0+1)\bigr)\le\Pi\,(n(4a+10)+1)\log\Pi\le\Pi^{n(4a+10)+2}/2\le k^\sharp/2 .
\]
\end{proof}

\subsection{Interpolation on an integer grid and membership}\label{ec:sss:inputs}
We prove the two statements on the spaces $\mathcal P(H_i)$ and $\mathcal P(K_i)$ used in \S\ref{ec:sss:closing}: interpolation on an integer grid (Lemma~\ref{ec:inp:grid}) and membership of products in $\mathcal P(K_i)$ (Lemma~\ref{ec:inp:member}). Both are proved completely. Lemma~\ref{ec:inp:grid} is reduced to the case of one Witt vector at integer points (Lemma~\ref{ec:inp:gridone}), which we prove by the elimination argument of \S\ref{ss:chain} with increments of weight $\delta$ in place of $1$ (Lemmas~\ref{ec:lem:normdelta}, \ref{ec:lem:removedelta}, \ref{ec:lem:powervan}).

\emph{Notation.} A coordinate $l$ of depth $n_l\le n$ carries the Witt vector $\mathbf X_l=(X_{l,0},\dots,X_{l,n_l-1})$ of length $n_l$, and $\operatorname{wt}(X_{l,h})=p^{h+1-n_l}$. For a polynomial $Q$ and a point $y$ define the polynomials $Q_{[I]}$ by
\[
 Q(y+\mathbf X)=\sum_IQ_{[I]}(y)\,X^I ,
\]
and put $\operatorname{wt}_l(I)=\sum_hI_{l,h}p^{h+1-n_l}$ and $\operatorname{wt}_S(I)=\sum_{l\in S}\operatorname{wt}_l(I)$. By definition,
\begin{equation}\label{ec:eq:orderdef}
 \text{the order of $Q$ on $S$ at $y$ is $>\vartheta$}\iff Q_{[I]}(y)=0\ \text{whenever}\ \operatorname{wt}_S(I)\le\vartheta .
\end{equation}
Let $b=p^{n-1}$, and let $A$ be a polynomial ring over $K$ whose variables have weights in $b^{-1}\Z_{>0}$. For $c\in\Z$ and $1\le n'\le n$ let $\mathcal A^{\le}_c(n')$ be the set of $w\in\W_{n'}(A)$ such that every monomial of $w_h$ has weight at most $cp^{h+1-n'}$ $(h<n')$, and define $\mathcal A^{\ge}_c(n')$ with ``at least'' in place of ``at most''.

\begin{lemma}\label{ec:lem:isob}
\begin{enumerate}
\item $\mathcal A^{\le}_c(n')$ and $\mathcal A^{\ge}_c(n')$ are additive subgroups, $\mathcal A^{\le}_c\mathcal A^{\le}_{c'}\subseteq\mathcal A^{\le}_{c+c'}$, $\mathcal A^{\ge}_c\mathcal A^{\ge}_{c'}\subseteq\mathcal A^{\ge}_{c+c'}$, $\mathcal A^{\le}_c\subseteq\mathcal A^{\le}_{c+1}$, $\mathcal A^{\ge}_{c+1}\subseteq\mathcal A^{\ge}_c$, and $\W_{n'}(K)\subseteq\mathcal A^{\le}_0\cap\mathcal A^{\ge}_0$.
\item If $w\in\mathcal A^{\le}_c(n)$ (resp.\ $\mathcal A^{\ge}_c(n)$), then the truncation of $\operatorname{Fr}^{n-n'}w$ to length $n'$ lies in $\mathcal A^{\le}_c(n')$ (resp.\ $\mathcal A^{\ge}_c(n')$).
\item Let $P\in\W[x_1,\dots,x_d]$ have degree at most $e$ and let $c\ge0$. \[
 w\in\mathcal A^{\le}_c(n)^d \Longrightarrow P(w)\in\mathcal A^{\le}_{ec}(n).
\]
\[
 u\in\W_n(K)^d,\quad v\in\mathcal A^{\ge}_1(n)^d \Longrightarrow P(u+v)-P(u)\in\mathcal A^{\ge}_1(n).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $d\in\Z$ let $F_d$ (resp.\ $F'_d$) be the span of the monomials of weight at most $d/b$ (resp.\ at least $-d/b$). Both families are increasing, contain $1$ in index $0$, and satisfy $F_dF_{d'}\subseteq F_{d+d'}$. Since $cp^{h+1-n'}=cp^{n-n'}p^h/b$, in the notation of Lemma~\ref{lem:wittfilt} with $\alpha=0$ and Witt length $n'$,
\[
 \mathcal A^{\le}_c(n')=\mathcal W^0_{cp^{n-n'}}\ \text{for }(F_d),\qquad\mathcal A^{\ge}_c(n')=\mathcal W^0_{-cp^{n-n'}}\ \text{for }(F'_d).
\]
Lemma~\ref{lem:wittfilt}(1) gives the assertions; elements of $K$ have weight $0$.

(2) In characteristic $p$, $(\operatorname{Fr}^{n-n'}w)_h=w_h^{p^{n-n'}}$, and $cp^{h+1-n}\cdot p^{n-n'}=cp^{h+1-n'}$.

(3) For a monomial $x^\mu$ with $|\mu|\le e$, its coefficient lies in $\mathcal A^{\le}_0$ and $w^\mu\in\mathcal A^{\le}_{|\mu|c}\subseteq\mathcal A^{\le}_{ec}$ by (1). Next, $(u+v)^\mu-u^\mu$ is a sum of products of $|\mu|$ factors from $\{u_i,v_i\}$, each containing some $v_i$; by (1) and $u_i\in\mathcal A^{\ge}_0$, each product lies in $\mathcal A^{\ge}_1$.
\end{proof}

\begin{lemma}\label{ec:lem:transl}
For a polynomial $Q$, a point $y$ and an exponent vector $I$,
\[
 Q_{[I]}(y+\mathbf Z)=\sum_JZ^J\sum_Hc_{I,J,H}\,Q_{[H]}(y),\qquad c_{I,J,H}\in\F_p,
\]
where $c_{I,J,H}=0$ unless $\operatorname{wt}_l(H)=\operatorname{wt}_l(I)+\operatorname{wt}_l(J)$ for every coordinate $l$. In particular $\operatorname{wt}(Q_{[I]})\le\operatorname{wt}(Q)-\operatorname{wt}(I)$.
\end{lemma}

\begin{proof}
By associativity of Witt addition, for two families $\mathbf Z,\mathbf Z'$ of increments,
\[
 \sum_IQ_{[I]}(y+\mathbf Z)\,Z'^I=Q\bigl((y+\mathbf Z)+\mathbf Z'\bigr)=Q\bigl(y+(\mathbf Z+\mathbf Z')\bigr)=\sum_HQ_{[H]}(y)\prod_{l,h}(\mathbf Z+\mathbf Z')_{l,h}^{H_{l,h}} .
\]
The coordinate $(\mathbf Z+\mathbf Z')_{l,h}$ is a polynomial with integer coefficients in $Z_{l,h'},Z'_{l,h'}$ $(h'\le h)$, isobaric of weight $p^{h+1-n_l}$ (proof of Lemma~\ref{lem:wittfilt}). Hence every monomial $Z^JZ'^I$ of $\prod(\mathbf Z+\mathbf Z')^{H}$ has $\operatorname{wt}_l(J)+\operatorname{wt}_l(I)=\operatorname{wt}_l(H)$.

Compare the coefficients of $Z'^I$. For the last assertion let $\mathbf Y$ be a generic point (independent Witt variables $Y_{l,h}$ of weight $p^{h+1-n_l}$). Each $(\mathbf Y+\mathbf X)_{l,h}$ is isobaric of weight $p^{h+1-n_l}$ in the $Y_{l,h'},X_{l,h'}$, so for a monomial $Y^A$ of $Q$, $(\mathbf Y+\mathbf X)^A$ is a sum of monomials $Y^HX^I$ with $\operatorname{wt}(H)+\operatorname{wt}(I)=\operatorname{wt}(A)\le\operatorname{wt}(Q)$; hence
\[
 Q(\mathbf Y+\mathbf X)=\sum_IQ_{[I]}(\mathbf Y)X^I\quad\Longrightarrow\quad\operatorname{wt}(Q_{[I]})\le\operatorname{wt}(Q)-\operatorname{wt}(I) .
\]
\end{proof}

\emph{Interpolation for one vector.} The following statement is the case of one vector of the interpolation lemma of the rational case \cite[Lemma~8.2]{abcQ}. We prove it by the elimination of \S\ref{ss:chain} (Lemmas~\ref{lem:norm} and~\ref{lem:remove}), applied to $P=g^k$ with increments of weight $\delta=k\vartheta/(2n)$ in place of $1$.

\begin{lemma}[One Witt vector at integer points]\label{ec:inp:gridone}
Let $n,M\ge1$, $B_1(n,M)=(n-1)!\,(2nM+1)^n<p$ and $\vartheta>0$. Let $g\in K[X_0,\dots,X_{n-1}]$ be a polynomial in the coordinates of one Witt vector of length $n$, of weight at most $M\vartheta$, such that for every integer $0\le a\le B_1(n,M)$ every monomial of $g(a+\mathbf X)$ has weight $>\vartheta$. Then $g=0$.
\end{lemma}

For $n=1$ the weight is the degree and the statement is classical: $\prod_{a\le B_1}(X_0-a)^{\lfloor\vartheta\rfloor+1}$ divides $g$ (the $B_1+1=2M+2$ points $a$ are distinct in $K$ as $B_1<p$), and $(2M+2)(\lfloor\vartheta\rfloor+1)>M\vartheta$. Until the end of the proof of Lemma~\ref{ec:inp:gridone} we use that $K=\overline{\F}_p$ is algebraically closed, as required in Lemmas~\ref{lem:norm} and~\ref{lem:remove}, and we fix $n\ge2$, one Witt vector $\mathbf X=(X_0,\dots,X_{n-1})$ of length $n$, $b=p^{n-1}$, $R_0=K[X_0,\dots,X_{n-1}]$ with $\operatorname{wt}(X_h)=w_h:=p^{h+1-n}$, and a nonzero $P\in R_0$ with $\operatorname{wt}(P)\le N$. In the notation of \S\ref{ss:wittfilt}, $Q_{[I]}=D_IQ$ and $\operatorname{wt}(I)=|I|$. For $c\ge0$ put
\[
 I_c=\bigl(P_{[I]}:\operatorname{wt}(I)\le c\bigr)\subseteq R_0 .
\]
By Lemma~\ref{ec:lem:transl}, $\operatorname{wt}(P_{[I]})\le N$ for all $I$, and the proof of Lemma~\ref{lem:Ictrans} gives
\begin{equation}\label{ec:eq:Ictrans1}
 f\in I_c\ \Longrightarrow\ f_{[J]}\in I_{c+\operatorname{wt}(J)} .
\end{equation}
For $0\le j<n$ let $S_j=\{X_0,\dots,X_j\}$, an initial segment, whose complement consists of the $l=n-1-j$ coordinates $X_h$, $h>j$; their weights satisfy $1/w_h=p^{n-1-h}\in\Z$. For an integer $\Gamma\ge1$ put $a_h=\Gamma/w_h\in\Z$ $(h>j)$.

\begin{lemma}[Elimination with increment $\delta$]\label{ec:lem:normdelta}
Let $0\le j<n$, $l=n-1-j$, $c\ge0$, $\delta>0$ and let $\Gamma$ be an integer with $\Gamma>\max(N,\delta)$. If $I_c\cap K[S_j]\ne0$, there are $\rho\ge1$ and $0\ne R\in K[S_j]\cap I_{c+\delta}^{\rho}$ with
\[
 \operatorname{wt}(R)\le N\prod_{h>j}a_h\le\rho\,N\,l!\,(\Gamma/\delta)^l .
\]
\end{lemma}

\begin{proof}
If $l=0$, take $R=P=P_{[0]}\in I_0\subseteq I_{c+\delta}$ and $\rho=1$. Let $l\ge1$. We run the proof of Lemma~\ref{lem:norm}, which uses neither the homogeneity of $P$ nor the number of vectors, with $S=S_j$, the omitted coordinates $Y'_h=X_h$ $(h>j)$, the weight bound $N$, the integer $\Gamma$ in place of $N_1=N+1$, the exponents $a_h=\Gamma/w_h$, and the increment $\delta$ in place of $1$.

Put $A=\prod_{h>j}a_h=\Gamma^l/\prod_{h>j}w_h$. The elements $h_i\in U$ of Lemma~\ref{lem:norm} are denoted $f_h$ $(h>j)$ here; $U$, $t'$, $\tau'$, $\Lambda_0$, $Z_h$, $G_h$, $G_0'$, the ideal $\mathfrak G$, $c$ and $M$ are as in the proof of Lemma~\ref{lem:norm} (with $h_i\mapsto f_h$). We list the formulas that change.

\emph{Normal form, finiteness.} These steps use only $a_hw_h=\Gamma$: modulo $G_h=Z_h^{a_h}+t'\tau'f_h$,
\[
 \tau'\bigl(X_h^{a_h}+t'f_h\bigr)\equiv(\tau'X_h)^{a_h}-Z_h^{a_h},
\]
which has $Z$-order $<a_hw_h=\Gamma$ because $\tau'X_h-Z_h$ has $Z$-weight $<w_h$. They give $c_0\in K[S_j]\setminus\{0\}$ and $\mathcal M\in K[S_j,Y'][t']$ with leading coefficient $c_0$ and $\mathcal M\in\mathfrak G$ (these are $c$ and $M$ of Lemma~\ref{lem:norm}).

\emph{Determinant.} The leading term of $G_h$ in a $w$-weighted monomial order is $Z_h^{a_h}$, of weight $\Gamma$, because $\tau'f_h$ has $Z$-weight at most $\operatorname{wt}(f_h)\le N<\Gamma$. Hence the monomials $Z^\alpha$, $0\le\alpha_h<a_h$, form a basis, and the leading coefficient $R$ of $D_0=\det(G_0'\cdot)$ satisfies $0\ne R\in K[S_j]$.

\emph{Bounds.} The entry at $(\beta,\alpha)$ has coordinate weight at most $N+w\cdot\alpha-w\cdot\beta$, so $\operatorname{wt}(R)\le\sum_\alpha N=NA$.

\emph{Membership.} Let $\mathcal J_\delta$ be the set of elements of $\Lambda_0[Z]$ whose coefficients at $Z^\gamma$ with $w\cdot\gamma\le\delta$ lie in $I_{c+\delta}[t']$. Since $w\cdot\gamma'\le w\cdot\gamma$ for $\gamma'\le\gamma$, $\mathcal J_\delta$ is an ideal. The coefficient of $Z^\gamma$ in $\tau'f_0$ is $(f_0)_{[J]}$ with $\operatorname{wt}(J)=w\cdot\gamma$, so $\tau'f_0\in\mathcal J_\delta$ by \eqref{ec:eq:Ictrans1}.

A division step replaces $Z^\mu$ $(\mu_h\ge a_h)$ by $-Z^{\mu-a_he_h}t'\tau'f_h$; its monomial $Z^{\mu-a_he_h+\gamma'}$ has weight $\ge w\cdot\gamma'$, so a resulting coefficient at $Z^\gamma$ with $w\cdot\gamma\le\delta$ uses a coefficient of $\tau'f_h$ at $Z^{\gamma'}$ with $w\cdot\gamma'\le\delta$, which lies in $I_{c+\delta}$ by \eqref{ec:eq:Ictrans1}.

Hence normal forms preserve $\mathcal J_\delta$. If $w\cdot\beta\le\delta$, then $\beta_h\le\delta/w_h<\Gamma/w_h=a_h$, so $Z^\beta$ is a basis monomial and all entries $(\beta,\alpha)$ lie in $I_{c+\delta}[t']$. Every term of $D_0$ contains one entry from each such covector, so
\[
 R\in I_{c+\delta}^{\rho},\qquad \rho=\#\{\beta\in\N^l:\ w\cdot\beta\le\delta\}.
\]

\emph{Counting.} If $x\in\R_{\ge0}^l$ and $w\cdot x\le\delta$, then $\beta=\lfloor x\rfloor$ satisfies $w\cdot\beta\le\delta$. So the cubes $\beta+[0,1)^l$ cover the simplex $\{x\ge0:w\cdot x\le\delta\}$ of volume $\delta^l/(l!\prod_hw_h)$, and
\[
 \rho\ge\frac{\delta^l}{l!\prod_hw_h}=\frac{A}{l!}\Bigl(\frac\delta\Gamma\Bigr)^l\quad\Longrightarrow\quad NA\le\rho\,N\,l!\,(\Gamma/\delta)^l. \qedhere
\]
\end{proof}

\begin{lemma}[Removing one variable with increment $\delta$]\label{ec:lem:removedelta}
Let $1\le j<n$, $l=n-1-j$, $c\ge0$, $\delta>0$, let $\Gamma$ be an integer with $\Gamma>\max(N,\delta)$, and assume
\begin{equation}\label{ec:eq:removecond}
 N\,l!\,(\Gamma/\delta)^l\le p\,\delta .
\end{equation}
If $I_c\cap K[S_j]\ne0$, then $I_{c+2\delta}\cap K[S_{j-1}]\ne0$.
\end{lemma}

\begin{proof}
We run the proof of Lemma~\ref{lem:remove} with $y=X_j$, Lemma~\ref{ec:lem:normdelta} in place of Lemma~\ref{lem:norm}, and the increment $\delta$. Suppose $I_{c+2\delta}\cap K[S_{j-1}]=0$. As there, there is a prime $\mathfrak p\supseteq I_{c+2\delta}$ with $\mathfrak p\cap K[S_{j-1}]=0$. For $0\ne f\in R_0$ let $\nu(f)$ be the least $Z$-weight of a coefficient of
\[
 \tau f=f(\mathbf X+\mathbf Z)=\sum_Jf_{[J]}\,Z^J
\]
not in $\mathfrak p$; $\nu$ is finite and additive, and so is $\operatorname{wt}$.

Lemma~\ref{ec:lem:normdelta} gives $0\ne R\in K[S_j]\cap I_{c+\delta}^{\rho}$ with $\operatorname{wt}(R)\le\rho Nl!(\Gamma/\delta)^l\le p\rho\delta$ by \eqref{ec:eq:removecond}. Since $\tau$ is a ring homomorphism, a coefficient of $\tau R$ at $Z^J$ is a sum of terms
\[
 u_{[J_0]}\prod_{i=1}^{\rho}(f_i)_{[J_i]},\qquad u\in R_0,\quad f_i\in I_{c+\delta},\quad\sum_{i\ge0}\operatorname{wt}(J_i)=\operatorname{wt}(J).
\]
If $\operatorname{wt}(J)\le\rho\delta$, some $i\ge1$ has $\operatorname{wt}(J_i)\le\delta$, and $(f_i)_{[J_i]}\in I_{c+2\delta}\subseteq\mathfrak p$ by \eqref{ec:eq:Ictrans1}. Hence
\[
 \nu(R)>\rho\delta\ge\operatorname{wt}(R)/p .
\]
By additivity over a factorization of $R$ in $K[S_j]$, some irreducible factor $F\in K[S_j]$ has $\nu(F)>\operatorname{wt}(F)/p\ge0$. Then $F=F_{[0]}\in\mathfrak p$, so $F\notin K[S_{j-1}]$, $F$ involves $X_j$, and $\operatorname{wt}(F)\ge w_j\ge p/b$. Thus $\nu(F)>1/b$.

Let $G$ be the coefficient of $t$ in $F(\mathbf X+[t])$, a coefficient of $\tau F$ of $Z$-weight $1/b$; so $G\in\mathfrak p$. If $G=0$, Lemma~\ref{lem:Dhp} gives $D_{h}F=D_0^{p^h}F=0$ for all $h$, hence $\partial F/\partial X_h=0$ for all $h$, and $F$ is a $p$-th power because $K$ is perfect, contrary to irreducibility.

So $G\ne0$. Coordinate $h$ of $\mathbf X+[t]$ depends only on $X_0,\dots,X_h,t$, hence $G\in K[S_j]$; and $\operatorname{wt}(G)\le\operatorname{wt}(F)-1/b$, so $F\nmid G$. As $F$ is irreducible of positive degree in $X_j$, Gauss's lemma makes $F,G$ coprime in $\operatorname{Frac}(K[S_{j-1}])[X_j]$, and clearing denominators in a B\'ezout identity gives $0\ne c'\in K[S_{j-1}]\cap\mathfrak p$, a contradiction.
\end{proof}

\begin{lemma}\label{ec:lem:powervan}
Let $y\in\W_n(K)$, $c\ge0$, $\delta>0$ with $P_{[I]}(y)=0$ whenever $\operatorname{wt}(I)\le c+\delta$, and let $R\in I_c^{\rho}$. Then $R_{[J]}(y)=0$ whenever $\operatorname{wt}(J)\le\rho\delta$.
\end{lemma}

\begin{proof}
Every element of $I_{c+\delta}$ is a combination $\sum_Iu_IP_{[I]}$ $(u_I\in R_0)$ with $\operatorname{wt}(I)\le c+\delta$, so it vanishes at $y$. Write $R=\sum u\,f_1\cdots f_\rho$ with $u\in R_0$, $f_i\in I_c$. As in the proof of Lemma~\ref{ec:lem:removedelta} ($\tau$ is a ring homomorphism), $R_{[J]}$ is a sum of terms $u_{[J_0]}\prod_{i=1}^\rho(f_i)_{[J_i]}$ with $\sum_{i\ge0}\operatorname{wt}(J_i)=\operatorname{wt}(J)\le\rho\delta$; so $\operatorname{wt}(J_i)\le\delta$ for some $i\ge1$, hence $(f_i)_{[J_i]}\in I_{c+\delta}$ by \eqref{ec:eq:Ictrans1}. Evaluate at $y$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ec:inp:gridone}]
The case $n=1$ was treated above; let $n\ge2$ and suppose $g\ne0$. Put $e=2nM+1$, so $B_1=(n-1)!\,e^n$, and
\[
 k=\lceil2n/\vartheta\rceil,\qquad P=g^k\ne0,\qquad N=kM\vartheta,\qquad\delta=\frac{k\vartheta}{2n},\qquad\Gamma=\lfloor N\rfloor+1 .
\]
Then $\operatorname{wt}(P)\le N$, $\Gamma>N=2nM\delta\ge\delta$, and, since $k\vartheta\ge2n$,
\begin{equation}\label{ec:eq:gridratios}
 \frac N\delta=2nM<e,\qquad \frac\Gamma\delta\le\frac{N+1}\delta=2nM+\frac{2n}{k\vartheta}\le e .
\end{equation}
Hence for $0\le l\le n-1$
\begin{equation}\label{ec:eq:gridnum}
 N\,l!\,(\Gamma/\delta)^l<\delta\,l!\,e^{l+1}\le\delta\,(n-1)!\,e^n=\delta B_1<p\,\delta .
\end{equation}

\emph{Vanishing of $P$.} For an integer $0\le a\le B_1$, every monomial of $P(a+\mathbf X)=g(a+\mathbf X)^k$ has weight $>k\vartheta=2n\delta$, i.e.
\[
 P_{[I]}(a)=0\qquad(\operatorname{wt}(I)\le2n\delta).
\]

\emph{Elimination.} $0\ne P\in I_0\cap K[S_{n-1}]$. By \eqref{ec:eq:gridnum}, Lemma~\ref{ec:lem:removedelta} applies for $j=n-1,n-2,\dots,1$ (with $l=n-1-j$ and $c=2(n-1-j)\delta$), and gives $I_{2(n-1)\delta}\cap K[X_0]\ne0$. Lemma~\ref{ec:lem:normdelta} with $j=0$, $l=n-1$ and \eqref{ec:eq:gridnum} give $\rho\ge1$ and
\[
 0\ne R\in K[X_0]\cap I_{(2n-1)\delta}^{\rho},\qquad \operatorname{wt}(R)\le\rho N(n-1)!(\Gamma/\delta)^{n-1}<\rho\delta B_1 .
\]

\emph{Count.} Let $0\le a\le B_1$ and let $\bar a\in\F_p$ be the residue of $a$. Since $(2n-1)\delta+\delta=2n\delta$, Lemma~\ref{ec:lem:powervan} gives $R_{[J]}(a)=0$ for $\operatorname{wt}(J)\le\rho\delta$. Since $R\in K[X_0]$ and $(a+\mathbf X)_0=\bar a+X_0$,
\[
 R(\bar a+X_0)=\sum_{i\ge0}R_{[ie_0]}(a)\,X_0^{\,i},\qquad \operatorname{wt}(X_0^{\,i})=i/b ,
\]
so $(X_0-\bar a)^{t}\mid R$ with $t=\lfloor b\rho\delta\rfloor+1>b\rho\delta$. The residues $\bar a$, $0\le a\le B_1<p$, are pairwise distinct. Hence
\[
 b\operatorname{wt}(R)=\deg_{X_0}R\ge(B_1+1)\,t>(B_1+1)\,b\rho\delta\quad\Longrightarrow\quad\operatorname{wt}(R)>\rho\delta B_1 ,
\]
contrary to the bound from the elimination. So $g=0$.
\end{proof}

The bound $(n-1)!(2ndM+1)^n$ for $d$ vectors in Lemma~\ref{ec:lem:gridmulti} is the one of \cite{AAC}. A second argument there, by induction on the number of coordinates, gives a bound without explicit form and is not used here.

\begin{lemma}[Several vectors]\label{ec:lem:gridmulti}
Let $d,n,M\ge1$, $B_0=(n-1)!\,(2ndM+1)^n<p$ and $\vartheta>0$. Let $f$ be a polynomial in the coordinates of $d$ Witt vectors $\mathbf x_1,\dots,\mathbf x_d$ of length $n$, of weight at most $M\vartheta$, such that for every $a\in\{0,\dots,B_0\}^d$ every monomial of $f(a+\mathbf X)$ has weight $>\vartheta$. Then $f=0$.
\end{lemma}

\begin{proof}
Suppose $f\ne0$ and put $\vartheta_1=\vartheta/d$, so that $M\vartheta=(dM)\vartheta_1$ and $B_0=B_1(n,dM)$. We construct $a_r\in\{0,\dots,B_0\}$ and exponent vectors $I_r$ of one vector with $\operatorname{wt}(I_r)\le\vartheta_1$ such that for $0\le r\le d$
\[
 f^{(r)}:=\operatorname{coeff}_{X_1^{I_1}\cdots X_r^{I_r}}f(a_1+\mathbf X_1,\dots,a_r+\mathbf X_r,\mathbf x_{r+1},\dots,\mathbf x_d)\ne0 .
\]
Since the coordinates of $a+\mathbf X$ have weight at most that of the corresponding coordinates of $\mathbf X$, $\operatorname{wt}(f^{(r)})\le\operatorname{wt}(f)\le M\vartheta$. Let $f^{(0)}=f$ and $r<d$. Write $f^{(r)}=\sum_Jg_J(\mathbf x_{r+1})\,\mathbf x_{>r+1}^J$ and choose $J$ with $g_J\ne0$; then $\operatorname{wt}(g_J)\le(dM)\vartheta_1$.

By Lemma~\ref{ec:inp:gridone} with $(n,dM,\vartheta_1)$ there are $a_{r+1}\le B_0$ and $I_{r+1}$ with $\operatorname{wt}(I_{r+1})\le\vartheta_1$ and $\operatorname{coeff}_{X^{I_{r+1}}}g_J(a_{r+1}+\mathbf X)\ne0$. Translation in $\mathbf x_{r+1}$ commutes with taking coefficients in $\mathbf X_1,\dots,\mathbf X_r$, so
\[
 f^{(r+1)}=\sum_{J'}\operatorname{coeff}_{X^{I_{r+1}}}g_{J'}(a_{r+1}+\mathbf X)\cdot\mathbf x_{>r+1}^{J'}\ne0 .
\]
For $r=d$, $f^{(d)}$ is a nonzero coefficient of $X^{(I_1,\dots,I_d)}$ in $f(a+\mathbf X)$ and $\sum_r\operatorname{wt}(I_r)\le\vartheta$, contrary to the hypothesis at $a$.
\end{proof}

\begin{lemma}[Interpolation on an integer grid]\label{ec:inp:grid}
Let $d,n,M\ge1$, $B_0=(n-1)!(2ndM+1)^n<p$, let $\Xi_l$ $(l$ in a finite set of coordinates of depths $n_l\le n)$ be polynomials in $d$ variables with coefficients in $\W$ and degrees at most $e_0$, let $T$ be a set of coordinates, $\vartheta>0$, $\vartheta'\ge0$, and $e_0N'\le M\vartheta$.

Let $Q$ be a polynomial of weight at most $N'$ whose order on $T$ at $\Xi(x)$ is $>\vartheta'+\vartheta$ for every $x\in\{0,\dots,B_0\}^d$, where $\Xi(x)_l$ is the truncation to length $n_l$ of $\operatorname{Fr}^{n-n_l}\Xi_l(x)$. Then the order of $Q$ on $T$ at $\Xi(x)$ is $>\vartheta'$ for every $x\in\W^d$.
\end{lemma}

\begin{proof}
Fix $I$ with $\operatorname{wt}_T(I)\le\vartheta'$. Let $\mathbf x=(\mathbf x_1,\dots,\mathbf x_d)$ be generic Witt vectors of length $n$ and $f_I=Q_{[I]}(\Xi(\mathbf x))$, a polynomial in the coordinates of $\mathbf x$. By \eqref{ec:eq:orderdef} it suffices to show $f_I=0$.

\emph{Weight.} $\mathbf x_i\in\mathcal A^{\le}_1(n)$, so by Lemma~\ref{ec:lem:isob}(3),(2) the coordinate $(l,h)$ of $\Xi(\mathbf x)$ has weight at most $e_0p^{h+1-n_l}=e_0\operatorname{wt}(X_{l,h})$. With Lemma~\ref{ec:lem:transl},
\[
 \operatorname{wt}(f_I)\le e_0\operatorname{wt}(Q_{[I]})\le e_0N'\le M\vartheta .
\]

\emph{Order at the grid.} Let $a\in\{0,\dots,B_0\}^d$, $y=\Xi(a)$, let $\mathbf X''$ be generic increments of $\mathbf x$, and $\boldsymbol\Delta=\Xi(a+\mathbf X'')-y$. By Lemma~\ref{ec:lem:isob}(3) with $u=a$, $v=\mathbf X''\in\mathcal A^{\ge}_1(n)^d$, and by (2), since $\operatorname{Fr}$ and truncation are ring homomorphisms, $\boldsymbol\Delta_l\in\mathcal A^{\ge}_1(n_l)$. Substituting $\mathbf Z=\boldsymbol\Delta$ in Lemma~\ref{ec:lem:transl},
\[
 f_I(a+\mathbf X'')=Q_{[I]}(y+\boldsymbol\Delta)=\sum_J\boldsymbol\Delta^J\sum_Hc_{I,J,H}\,Q_{[H]}(y).
\]
If $\operatorname{wt}_T(J)\le\vartheta$, then $c_{I,J,H}\ne0$ implies
\[
 \operatorname{wt}_T(H)=\operatorname{wt}_T(I)+\operatorname{wt}_T(J)\le\vartheta'+\vartheta,
\]
hence $Q_{[H]}(y)=0$ by hypothesis and \eqref{ec:eq:orderdef}. If $\operatorname{wt}_T(J)>\vartheta$, every monomial of $\boldsymbol\Delta^J$ has weight $\ge\operatorname{wt}(J)\ge\operatorname{wt}_T(J)>\vartheta$. Hence every monomial of $f_I(a+\mathbf X'')$ has weight $>\vartheta$.

Lemma~\ref{ec:lem:gridmulti} gives $f_I=0$; thus $Q_{[I]}(\Xi(x))=f_I(x)=0$ for all $x\in\W^d$.
\end{proof}

\emph{Membership.} By \eqref{eq:Wrec}, $\mathcal W_i=\sum_{j<i}\mathcal N_j$, where
\[
 \mathcal N_j=\mathcal V(k)\cap\mathcal V_\tau(\gamma_j)\cap\bigl(K\operatorname{emb}(X_{\pi(j)})^{g_j}+\mathcal R^{\rm pol}_k(\rho)+\mathcal W_j\bigr)\mathcal V(k)
\]
is the new summand of index $j$, viewed as a space of polynomials in the coordinates $X$ of $\mathcal T^\sharp$, and $m_j=\lfloor a_{j+1}N\rfloor$.

\begin{lemma}[Membership]\label{ec:inp:member}
In the setting of \S\ref{ec:sss:system}, let $p>k^\sharp$, $k^\sharp\le N$, $N^3\le p$, $z\in\W^\iota$ with $\rho(z)=0$, and $Y$ the family attached to $z$. Let $i<s$, let $G_1,\dots,G_{m_i}\in\mathcal N_i$, and let $R\in\mathcal P_N$ have $\operatorname{wt}_{T_i}(R)<c_{i+1}N$ and weight $<h_{i+1}N$. Then $G_1\cdots G_{m_i}R\in\mathcal P(K_i)$.
\end{lemma}

\begin{proof}
\emph{Numerics.} By \eqref{ec:eq:params}, $a_{j-1}\le a_j\epsilon/k^2\le a_j/12$, hence $\sum_{j'\le j}a_{j'}\le2a_j$ and $\sum_{j'\le s}a_{j'}\le2a_s=1/(2L)$. Moreover
\begin{equation}\label{ec:eq:memnum}
 h_{j-1}=h_j+La_j,\quad h_0\le\theta+\tfrac12<1,\quad c_{j-1}=c_j+2\theta,\quad\theta\le\frac{a_j}{240},\quad\theta N\ge3,\quad a_jN\ge720,\quad\frac{2k}{k^\sharp}\le\epsilon,
\end{equation}
by $\theta\le a_j\epsilon/(20k^2)$, $a_1=240k^4\theta$ and Lemma~\ref{ec:lem:ksharp} ($\theta k^\sharp\ge3$, $k^\sharp\ge24k^3$). In particular $h_j$ and $c_j$ decrease in $j$. Put
\[
 \begin{gathered}
 E_i=\operatorname{emb}(X_{\pi(i)})=X_{\pi(i),0}^b,\qquad G'_i=G_{i+1}(g_i),\\
 \Gamma'_i=\Gamma_{i+1}(\widehat\gamma_i),\qquad F=G_1\cdots G_{m_i}R.
 \end{gathered}
\]
By the formulas for $\mathcal P(K_i)$ and $\mathcal P(P_i)$ in \S\ref{ec:sss:system},
\[
 \mathcal P(K_i)=\mathcal P(\mathrm C(\omega_i,\Gamma'_i))\cap\mathcal S_i,\qquad \mathcal S_i=\mathcal P(O)+\sum_{j<i}\mathcal P(K_j)+\mathcal P(H_i)+\mathcal P(\mathrm T(o,\{U_i\},G'_i+\theta)).
\]
We prove the lemma by strong induction on $i$.

\emph{Step 1: the degree atom.} Let $X^I$ be a monomial of some $G_r$. As $G_r\in\mathcal V(k)\cap\mathcal V_\tau(\gamma_i)$, $\omega_i=\widehat\tau$ on $X$, \eqref{ec:eq:round} and \eqref{ec:eq:memnum},
\[
 \operatorname{wt}_{\omega_i}(X^I)\le\sum_l\tau_l\operatorname{wt}_l(I)+\Bigl(\frac\epsilon k+\frac2{k^\sharp}\Bigr)\operatorname{wt}(I)\le\gamma_i+\epsilon+\frac{2k}{k^\sharp}\le\gamma_i+2\epsilon\le\widehat\gamma_i .
\]
As $\omega_i\le1$ and $\omega_i=0$ off $T_i$, $\operatorname{wt}_{\omega_i}\le\operatorname{wt}_{T_i}$ on monomials of $R$. With $m_i\le a_{i+1}N$, every monomial of $F$ has
\[
 \operatorname{wt}_{\omega_i}<a_{i+1}N\widehat\gamma_i+c_{i+1}N<\Gamma'_iN,\qquad \operatorname{wt}\le km_i+\operatorname{wt}(R)<(La_{i+1}+h_{i+1})N=h_iN<N .
\]
Hence $F\in\mathcal P(\mathrm C(\omega_i,\Gamma'_i))$. It remains to show $F\in\mathcal S_i$.

\emph{Step 2: expansion.} Since $\mathcal W_i=\sum_{j<i}\mathcal N_j$ and $\mathcal R^{\rm pol}_k(\rho)$ is spanned by products $\mu=\prod\boldsymbol\rho_{c,h}^{e_{c,h}}$ with $\varphi(\mu)=\sum e_{c,h}p^{h+1-n}\in[1,k]$, each $G_r$ is a sum of products $uA$ with $A\in\mathcal V(k)$ and $u$ of one of the kinds
\[
 \text{(E)}\ u=E_i^{g_i};\qquad\text{(R)}\ u=\mu;\qquad\text{(W)}\ u\in\mathcal N_j\ \text{for some }j<i .
\]
By Lemma~\ref{ec:lem:isob}(3), $\boldsymbol\rho_c\in\mathcal A^{\le}_k(n)$, so $\operatorname{wt}(\mu)\le k\varphi(\mu)\le k^2$; also $\mathcal N_j\subseteq\mathcal V(k)$ and $g_i\le k$. Hence $\operatorname{wt}(uA)\le L$, and $F$ is a sum of terms
\[
 \Theta=R\prod_{r=1}^{m_i}u_rA_r,\qquad\operatorname{wt}(\Theta)\le Lm_i+\operatorname{wt}(R)<h_iN<N .
\]
Every polynomial below obtained from $\Theta$ by an isobaric expansion has weight at most this bound, hence lies in $\mathcal P_N$. Let $r_E,r_R,r_W$ be the numbers of factors of each kind, $r_{W,j}$ the number with $u_r\in\mathcal N_j$, and $\varphi_\Theta=\sum\varphi(u_r)$ over the factors of kind (R). We show $\Theta\in\mathcal S_i$.

\emph{Case A: $\varphi_\Theta>3\theta N$.} The product of the $u_r$ of kind (R) is $\nu(\boldsymbol\rho)$ for a monomial $\nu$ in the coordinates $Y_{c,h}$ with $\operatorname{wt}(\nu)=\varphi_\Theta$. Put $\mathbf D=\boldsymbol\rho-\mathbf Y\in\W_n(\mathcal A)^\kappa$, where $\mathcal A$ is the polynomial ring of $\mathcal T^\sharp$. Since $\boldsymbol\rho=\mathbf Y+\mathbf D$ and Witt addition is isobaric,
\[
 \nu(\boldsymbol\rho)=\sum_{\operatorname{wt}(I)+\operatorname{wt}(J)=\varphi_\Theta}c_{I,J}\,Y^I\,\mathbf D^J ,
\]
so in each term $\operatorname{wt}(I)>\theta N$ or $\operatorname{wt}(J)>2\theta N$; and $\mathbf D\in\mathcal A^{\le}_k(n)^\kappa$ gives $\operatorname{wt}(Y^I\mathbf D^J)\le k\varphi_\Theta$. Let $\Theta'$ be the product of the remaining factors of $\Theta$.
\begin{itemize}
\item $\operatorname{wt}(I)>\theta N$: every monomial of $Y^I\mathbf D^J\Theta'$ has $T_*$-weight $\ge\operatorname{wt}(I)>\theta N$. As $Y_o=0$, it lies in $\mathcal P(O)$.
\item $\operatorname{wt}(J)>2\theta N$: let $x\in\{0,\dots,B_0\}^\iota$ and $y=\Xi_i(x)$, whose $X$- and $Y$-coordinates are $x$ and $\rho(x)$. Then
\[
 \mathbf D(y+\mathbf X')=\bigl(\rho(x+\mathbf X'_X)-\rho(x)\bigr)-\mathbf X'_Y\in\mathcal A^{\ge}_1(n)^\kappa
\]
by Lemma~\ref{ec:lem:isob}(1),(3), in the variables $X'_X,X'_Y$, which lie in $T_i$. Translation is a ring homomorphism and least $T_i$-weights of monomials add under products, so all monomials of $(Y^I\mathbf D^J\Theta')(y+\mathbf X')$ have $T_i$-weight $>2\theta N$. Hence $Y^I\mathbf D^J\Theta'\in\mathcal P(H_i)$.
\end{itemize}

\emph{Case B: $\varphi_\Theta\le3\theta N$ and $r_{W,j}\ge m_j$ for some $j<i$.} Choose $m_j$ factors with $u_r\in\mathcal N_j$, call these $u_r$ $\widetilde G_1,\dots,\widetilde G_{m_j}$, and write $\Theta=\widetilde G_1\cdots\widetilde G_{m_j}\,\Phi\,R$, where $\Phi$ is a polynomial in $X$ with $\operatorname{wt}(\Phi)\le Lm_i$. Let $\mathbf C=\mathbf C_{i,\cdot}$ be the copy of index $i$ and $\mathbf E=\mathbf X-\mathbf C$. Since Witt addition is isobaric,
\[
 \Phi=\Phi(\mathbf C+\mathbf E)=\sum_J\phi_J(\mathbf C)\,\mathbf E^J,\qquad\operatorname{wt}(\phi_J)+\operatorname{wt}(J)\le\operatorname{wt}(\Phi),
\]
where $\mathbf E_{l,h}$ is isobaric of weight $p^{h+1-n}$ in the coordinates of $\mathbf X_l,\mathbf C_{i,l}$.
\begin{itemize}
\item $\operatorname{wt}(J)>2\theta N$: at $y=\Xi_i(x)$ the coordinates $X$ and $C_{i,\cdot}$ both equal $x$, so $\mathbf E(y+\mathbf X')=\mathbf X'_X-\mathbf X'_{C_i}\in\mathcal A^{\ge}_1(n)^\iota$ with all variables in $T_i$. As in Case A the term lies in $\mathcal P(H_i)$.
\item $\operatorname{wt}(J)\le2\theta N$: put $R'=\phi_J(\mathbf C)\mathbf E^JR$. Since $C_{i,\cdot}\notin T_j$ $(j<i)$, $T_j\subseteq T_i$ and \eqref{ec:eq:memnum},
\[
 \operatorname{wt}_{T_j}(R')<2\theta N+c_{i+1}N=c_iN\le c_{j+1}N,\qquad\operatorname{wt}(R')<Lm_i+h_{i+1}N\le h_iN\le h_{j+1}N .
\]
By the induction hypothesis at $j$, $\widetilde G_1\cdots\widetilde G_{m_j}R'\in\mathcal P(K_j)$.
\end{itemize}

\emph{Case C: $\varphi_\Theta\le3\theta N$ and $r_{W,j}<m_j$ for all $j<i$.} Then $r_R\le\varphi_\Theta\le3\theta N$ and $r_W\le\sum_{j<i}m_j\le N\sum_{j'\le i}a_{j'}\le2a_iN$, so
\[
 r_E=m_i-r_R-r_W\ge(a_{i+1}-2a_i-3\theta)N-1 ,
\]
and $\Theta=E_i^v\Psi$ with $v=g_ir_E$. Let $U=U_{i,0}$, of weight $1$. At $y=\Xi_i(x)$ the $U$-coordinate is $x_{\pi(i),0}^b$, so in characteristic $p$
\[
 (E_i-U)(y+\mathbf X')=(x_{\pi(i),0}+X'_{\pi(i),0})^b-x_{\pi(i),0}^b-U'=X'^{\,b}_{\pi(i),0}-U',
\]
whose monomials have weight $1$ and variables in $T_i$. Expand
\[
 \Theta=\sum_{c=0}^v\binom vc\,U^{v-c}(E_i-U)^c\,\Psi .
\]
For $c>2\theta N$ the term lies in $\mathcal P(H_i)$. For $c\le2\theta N$ every monomial of the term has $U_i$-weight $\ge v-2\theta N$; as $Y_o=0$, the term lies in $\mathcal P(\mathrm T(o,\{U_i\},G'_i+\theta))$ once $v>(G'_i+3\theta)N$. If $G'_i>0$, then $G'_i=g_i(a_{i+1}-2a_i-4\theta)-4\theta$ and
\[
 v\ge g_i(a_{i+1}-2a_i-3\theta)N-g_i=(G'_i+4\theta)N+g_i(\theta N-1)>(G'_i+3\theta)N .
\]
If $G'_i=0$, then by \eqref{ec:eq:memnum} $(a_{i+1}-2a_i-3\theta)N\ge a_{i+1}N/2\ge360$, so with $g_i\ge1$,
\[
 v\ge a_{i+1}N/2-1>a_{i+1}N/80\ge3\theta N.
\]

In all cases $\Theta\in\mathcal S_i$ (for $i=0$ there are no factors of kind (W), as $\mathcal W_0=0$). Hence $F\in\mathcal S_i$, and with Step 1, $F\in\mathcal P(K_i)$.
\end{proof}

\subsection{Proof of Lemma~\ref{inp:closing}}\label{ec:sss:closing}
We prove Lemma~\ref{inp:closing} for the system $\mathcal T^\sharp$ of \S\ref{ec:sss:system}, using Lemmas~\ref{ec:inp:grid} and~\ref{ec:inp:member}. The system $\mathcal T^\sharp$ depends on $(\iota,\kappa,n,s,k)$ and on $(g,\tau,\gamma)$ through $(G_{j}(g_j),\widehat\tau,\widehat\gamma)$, but not on $\chi$, $\pi$, $\rho$ or $z$; in the proof of Proposition~\ref{prop:ratfromlength} these data are fixed before $(y,e)$, so the order of choices there is unchanged.

\emph{Properties (1).} By Lemma~\ref{ec:lem:ksharp}, $k^\sharp\ge2k$ and $k\log((k+1)(B_0+1))\le k^\sharp/2$. The number of coordinates is $|\iota|+|\kappa|+s+s|\iota|+1\le5a^2$. By \eqref{ec:eq:round} and $k^\sharp\ge16k^4\ge12k^3$, $\tau^\sharp\ge\tau_l+\epsilon/k\ge\tau_l+1/k^\sharp$ on the copies of $l$; moreover $2/k^\sharp\le\widehat\tau_l\le1\le2-1/k^\sharp$ by \eqref{ec:eq:params} and \eqref{ec:eq:round}, and the set of coordinates is nonempty since it contains $Z_*$.

Every $\omega_i$ equals $\tau^\sharp$ or $0$, and it is $0$ exactly on the inactive copies $C_{j,l}$, $j>i$. The structural conditions (W1)--(W3) at level $k^\sharp$ hold: the number of coordinates is at most $5a^2\le5k^2\le k^\sharp$, $n\le k\le k^\sharp$, $\theta,2\theta\le1$, $G_{j}(g)\le k\le k^\sharp$, $\Gamma_j\le k$, $\widehat\tau\le1$ by \eqref{ec:eq:round}, $\max\omega_i=1$, the points of $P_i$ are $o$ and grid points, $B_0<B_0+1\le\Pi^{n(4a+10)}<k^\sharp$, and by $|K_i|=2+|P_i|$, $|P_i|=|\operatorname{Pre}_i|+(B_0+1)^{|\iota|}+1$, $|\operatorname{Pre}_{i+1}|=|\operatorname{Pre}_i|+|K_i|$, $|\operatorname{Pre}_0|=1$,
\[
 \sum_{i<s}|K_i|\le2^{s+1}\bigl((B_0+1)^{a}+4\bigr)\le\Pi^{s+3+an(4a+10)}\le k^\sharp .
\]

\emph{Notation.} Let $p,z,\rho,\pi,g,\tau,\gamma,\chi,N$ be as in Lemma~\ref{inp:closing}(2), $\ell=\ell^Y_N$, and for $i<s$ put
\[
 \Lambda_i=\ell(S_i,K_i),\qquad G'_i=G_{i+1}(g_i),\qquad\Gamma'_i=\Gamma_{i+1}(\widehat\gamma_i),\qquad D_{i}=\mathrm T(v_i,\{U_i\},\theta).
\]
The hypothesis \eqref{eq:arithineq} at stage $i$ reads
\begin{equation}\label{ec:eq:arith}
 (\chi_iG'_i-\Gamma'_i)\Lambda_i\le\chi_iG'_i\bigl(\ell(S_i,P_i)+\ell(S_i,D_i)\bigr)+\frac1{k^\sharp}.
\end{equation}

\begin{lemma}[Upper bound]\label{ec:lem:upper}
For $i<s$, $\ell(S_i,D_i)=0$, $\ell(S_i,P_i)\le\sum_{j<i}\Lambda_j$, and
\[
 \Lambda_i\le(4k^4+1)^i\,\frac1{a_1\epsilon k^\sharp}.
\]
\end{lemma}

\begin{proof}
\emph{The atoms.} $\{U_i\}\subset T_i$, so Lemma~\ref{ec:lem:lengthfacts}(3) with $v=v'=v_i$ gives $\mathcal P(D_i)\subset\mathcal P(S_i)$ and $\ell(S_i,D_i)=0$. The points $o$ and $v_i$ agree on $T_*\subset T_i$, so $\mathcal P(O)\subset\mathcal P(S_i)$ and $\ell(S_i,O)=0$. For $j<i$, $v_j$ and $v_i$ agree on $T_j\subset T_i$, so $\mathcal P(S_j)\subset\mathcal P(S_i)$; by Lemma~\ref{ec:lem:lengthfacts}(1) and \eqref{eq:lengthrules},
\[
 \ell(S_i,K_j)\le\ell(S_i,S_j)+\ell(S_j,K_j)=\Lambda_j .
\]

\emph{The grid.} Let $Q\in\mathcal P(H_i)$: $Q$ has weight $<N$ and order on $T_i$ $>2\theta N$ at $\Xi_i(x)$ for all $x\in\{0,\dots,B_0\}^\iota$. Apply Lemma~\ref{ec:inp:grid} with $d=|\iota|$, $\Xi=\Xi_i$, $e_0=k$, $M=M_0$, $N'=N$, $\vartheta=\vartheta'=\theta N$; here $kN\le M_0\theta N$, and $B_0<p$ because $B_0<k^\sharp<p$ by Lemma~\ref{ec:lem:ksharp}. Hence $Q$ has order on $T_i$ $>\theta N$ at $\Xi_i(z)=Y_{v_i}$, i.e.\ $Q\in\mathcal P(S_i)$, and $\ell(S_i,H_i)=0$.

\emph{Recursion.} By Lemma~\ref{ec:lem:lengthfacts}(2) applied to $P_i=\operatorname{Pre}_i\wedge H_i\wedge O$ and to the $\wedge$-decomposition of $\operatorname{Pre}_i$, $\ell(S_i,P_i)\le\sum_{j<i}\Lambda_j$. Lemma~\ref{ec:lem:margin} gives
\[
 \chi_iG'_i-\Gamma'_i\ge a_{i+1}\epsilon,\qquad \chi_iG'_i\le a_{i+1}k^2/3.
\]
Dividing \eqref{ec:eq:arith} by $a_{i+1}\epsilon$ and using $k^2/(3\epsilon)=4k^4$ and $a_{i+1}\ge a_1$,
\[
 \Lambda_i\le4k^4\sum_{j<i}\Lambda_j+\delta,\qquad\delta=\frac1{a_1\epsilon k^\sharp}.
\]
By induction on $i$: if $\Lambda_j\le(4k^4+1)^j\delta$ for $j<i$, then
\[
 \Lambda_i\le\bigl(4k^4\sum_{j<i}(4k^4+1)^j+1\bigr)\delta=(4k^4+1)^i\delta.
\]
\end{proof}

\begin{lemma}[Lower bound]\label{ec:lem:lower}
Let $i<s$ and $G\in\mathcal N_i$ with $G(z)\ne0$. Then $\Lambda_i\ge(\theta/3)^{b^\sharp}$.
\end{lemma}

\begin{proof}
Put $F=G^{m_i}$ and $v=v_{s-1}$. The $X$-coordinates of $Y_v$ are $z$, so $F(Y_v)=G(z)^{m_i}\ne0$. Let $R\in\mathcal P_{<\theta N}$. Then $\operatorname{wt}_{T_i}(R)<\theta N\le c_{i+1}N$ and $\operatorname{wt}(R)<\theta N\le h_{i+1}N$, so $FR\in\mathcal P(K_i)$ by Lemma~\ref{ec:inp:member}. Lemma~\ref{lem:lowerbound} and Lemma~\ref{ec:lem:dimratio} with $c=\theta\le1$ give
\[
 \ell\bigl(\mathrm T(v,\mathrm{all},\theta),K_i\bigr)\ge\frac{\dim\mathcal P_{<\theta N}}{\dim\mathcal P_N}\ge\Bigl(\frac\theta3\Bigr)^{b^\sharp}.
\]
The points $v_i$ and $v_{s-1}$ agree on $T_i$, so $\mathcal P(S_i)\subset\mathcal P(\mathrm T(v,\mathrm{all},\theta))$ by Lemma~\ref{ec:lem:lengthfacts}(3), and $\Lambda_i\ge\ell(\mathrm T(v,\mathrm{all},\theta),K_i)$ by Lemma~\ref{ec:lem:lengthfacts}(1).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{inp:closing}]
Property (1) was verified above. Assume (2) and suppose that some element of $\mathcal W_s$ does not vanish at $z$. By \eqref{eq:Wrec}, $\mathcal W_s=\sum_{i<s}\mathcal N_i$, so some $G\in\mathcal N_i$, $i<s$, has $G(z)\ne0$. Lemmas~\ref{ec:lem:lower}, \ref{ec:lem:upper} and \ref{ec:lem:ksharp}, with $a_1\epsilon=20k^2\theta\ge\theta$, give
\[
 \Bigl(\frac\theta3\Bigr)^{b^\sharp}\le\Lambda_i\le\frac{(4k^4+1)^s}{\theta k^\sharp}=\frac{(4k^4+1)^s(3/\theta)^{b^\sharp+1}}{3k^\sharp}\Bigl(\frac\theta3\Bigr)^{b^\sharp}<\Bigl(\frac\theta3\Bigr)^{b^\sharp},
\]
a contradiction.
\end{proof}

\subsection{Proof of Lemma~\ref{inp:testscale}}\label{ec:sss:testscale}
We deduce Lemma~\ref{inp:testscale} from a comparison of the realization with $\ell_N$ for a single pair of expressions. For $a\ge1$ and $\kappa\ge1$ let $A_a[\kappa]$ be the integer defined by the formulas of \eqref{ea:eq:explicit} with $\kappa$ in place of $20k^4$; thus $A_a(k)=A_a[20k^4]$.

Let $\mathcal B$ be the set of covectors $\alpha=(\beta,\varepsilon)$ of \S\ref{sssec:engine} ($\beta=(l,h)$ a basic coordinate, $\varepsilon\in\{0,1\}$), and let $\mathbf 1=(\delta_{\alpha,\alpha'})_{\alpha,\alpha'\in\mathcal B}$ be the identity matrix over $\W$. Its zeroth components form the identity matrix over $K$, so $\mathbf 1$ is nondegenerate.

For $E:\mathcal B\times\Omega\to\Z/p^n\Z$ jointly uniform, $\mathcal R^E=(E,\mathbf 1,\xi)$ is a realization at scale $\sigma$; we call it a \emph{standard realization}. By \eqref{eq:realmatrix}, its lifted atom with point $Y_v$, weights $(s,t)$ and threshold $b$ is $\xi\bigl(E,M(Y_v,\mathbf 1),\varpi(s,t)\bigr)_{b\sigma}$.

\begin{lemma}[Comparison at fixed size]\label{ec:inp:comparecore}
Let $\mathcal T$ satisfy $\iota\ne\emptyset$ and $1\le n_l\le n$, let $b=\sum_ln_l$ be the number of basic coordinates, and let $\kappa\ge1$ be an integer. There are reals $A_*,\varepsilon_*,c_*,\sigma_*$ with
\begin{equation}\label{ec:eq:corenum}
 1\le A_*\le A_{b,n}[\kappa],\quad 0<\varepsilon_*\le1,\quad 1\le A_{b,n}[\kappa]\frac{\varepsilon_*}{A_*},\quad 1\le A_{b,n}[\kappa]\frac{c_*}2,\quad\sigma_*\le A_{b,n}[\kappa],
\end{equation}
such that the scaling datum $\mathfrak s_*=(A_*,\varepsilon_*/A_*,\varepsilon_*)$ has the following property. For every prime $p$, every standard realization $\mathcal R=\mathcal R^E=(E,\mathbf 1,\xi)$ at a scale $\sigma$ with $\sigma_*\le\sigma$ and $\sigma^3\le p$ ($E$ jointly uniform indexed by $\mathcal B$, $\xi$ with its auxiliary data $\zeta$ satisfying (R1)--(R7) of \S\ref{sssec:engine} at the parameter $\sigma^2$) and every $Y:V\times\iota\to\W$, the number $l_0=\operatorname{rel}_{\mathcal R}(\mathsf M,\mathsf O)$ satisfies $l_0\ge c_*/2$ and
\begin{equation}\label{ec:eq:corecmp}
 \bigl|\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})-l_0\,\ell^Y_{N_{\mathfrak s_*}\sigma}(\mathsf x,\mathsf x')\bigr|\le\frac{l_0}\kappa
\end{equation}
for all test expressions $\mathsf x,\mathsf x'$ whose atoms are of bounded type at level $\kappa$ and with $|\mathsf x|+|\mathsf x'|\le\kappa$, the lifts and points being as in Lemma~\ref{ec:inp:compare}.
\end{lemma}

Lemma~\ref{ec:inp:comparecore} is proved in \S\ref{ss:compare} from Lemma~\ref{cm:inp:glift}, the form (B) of the blocks of the Frobenius block datum of (R7); a joint Gaussian cell system (Proposition~\ref{cm:inp:gauss}), an approximate action of Witt vectors compatible with Frobenius (Proposition~\ref{cm:prop:frob}), a graded lift of the interval $[O,M]$ (Proposition~\ref{cm:prop:glift}), polynomial operators on it (Proposition~\ref{cm:prop:poly}) and the restriction of $[O,M]$ to a good box (Proposition~\ref{cm:inp:model}) are proved from it there.

\begin{remark}\label{ec:rem:corestructure}
The proof of Lemma~\ref{ec:inp:comparecore} for $\mathcal R^E$ in \S\ref{ss:compare} is organized as follows: (a) is Lemma~\ref{cm:lem:l0}, (b) is Proposition~\ref{cm:inp:model}, (c) is Lemma~\ref{cm:lem:countcmp} with Corollary~\ref{cm:cor:datum}, and (d) is the assembly of \S\ref{cm:sss:proof}.

Fix Gaussian parameters at scale $\sigma$: $A_*\sigma$, $N=\varepsilon_*\sigma/A_*$, $R=\rho_g\sigma$, $\Delta=\varepsilon_*N$, and $r>0$ with $c_*\le r\operatorname{vol}(B_N)$, where $B_N=\{x\in\R^{\mathcal B_0}:x\ge0,\ \sum_\beta x_\beta<N\}$ is the simplex of \S\ref{ss:compare}.
\begin{enumerate}
\item[(a)] If $R+\Delta+3\le p$, the Frobenius block data of (R1), (R7) for $E$ give a model space with a number $m>0$ such that $l_0=m$ and $|m-r\operatorname{vol}(B_N)|\le10b\varepsilon_*\,r\operatorname{vol}(B_N)$.
\item[(b)] Every realized atom of bounded type at level $\kappa$, at the points $Y^{\operatorname{Fr}}$, is approximated in the model by the corresponding space of polynomials of weight $\le N$.
\item[(c)] If all atoms of $\mathsf x,\mathsf x'$ are approximated, then $|\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})-m\,\ell^Y_N(\mathsf x,\mathsf x')|\le C_b(|\mathsf x|+|\mathsf x'|)\varepsilon_*m$; this rests on lattice-point counts weighted by the Gaussian parameters.
\item[(d)] For $\sigma\ge\max(2,|\rho_g+\varepsilon_*^2/A_*|+2)$ one has $\rho_g+\varepsilon_*^2/A_*+2\le\sigma$ and $\sigma^2\le\sigma^3$, hence $R+\Delta+3=(\rho_g+\varepsilon_*^2/A_*)\sigma+3\le\sigma^2+3-2\sigma\le\sigma^3\le p$ (using $\sigma\ge2$, so $3-2\sigma<0$). Then (a) and $100(b+1)\varepsilon_*\le1$ give $l_0\ge(1-10b\varepsilon_*)c_*\ge c_*/2$, and (c) with $|\mathsf x|+|\mathsf x'|\le\kappa$ and $C_b\kappa\varepsilon_*\le1/\kappa$ gives \eqref{ec:eq:corecmp}.
\end{enumerate}
\end{remark}

Below we prove that \eqref{ec:eq:corecmp} then holds for every realization (Lemma~\ref{ec:lem:comparegen}): normalized dimensions of realized expressions do not depend on $(Z,w)$ (Lemma~\ref{ec:lem:realindep}).

Here $A_{b,n}[\kappa]$ is the integer
\begin{equation}\label{ec:eq:Abnk}
\begin{gathered}
 A_{b,n}[\kappa]=100\,bnE^3A'\,Y^{2b}+100,\qquad E=100(b+1)\kappa\bigl(10^4b^2(2b)^b\kappa+1\bigr),\\
 A'=4n\bigl(5+(b+2)E+2b\bigr),\qquad H=\bigl(3^{25+b}E^{b+2}\bigr)^{8n^2},\qquad Y=7nHbE^3A'^2,
\end{gathered}
\end{equation}
so that $A_a[\kappa]=A_{a^2,a}[\kappa]$ in the notation of \eqref{ea:eq:explicit}. The numbers of Lemma~\ref{ec:inp:comparecore} are fixed in \S\ref{cm:sss:numerics}:
\[
 A_*=4n\max\Bigl(5,\sqrt{(b+2)\log\tfrac1{\varepsilon_*}+b\log3}\Bigr),\qquad c_*=\Bigl(\frac{e^{-A_*^2/2}}{2\pi n}\Bigr)^b\Bigl(\frac{\varepsilon_*^2}{A_*}\Bigr)^b\Bigl(\frac{\varepsilon_*}{bA_*}\Bigr)^b,
\]
$\varepsilon_*=\min\bigl(1,\frac1{100(b+1)},\frac1{\kappa(C_b\kappa+1)}\bigr)$ with $C_b=10^4b^2(2b)^b$, and $\sigma_*=\max(\sigma_1,\sigma_2)$, where $\sigma_1=\max\bigl(3,8A_*/\varepsilon_*^3\bigr)$ is the size from which a family of Gaussian parameters at scale $\sigma$ (with $A=A_*\sigma$, $N=\varepsilon_*\sigma/A_*$) exists, and $\sigma_2=\max\bigl(2,|\rho_g+\varepsilon_*^2/A_*|+2\bigr)$ for an explicit $\rho_g>0$ depending on $b,n,\varepsilon_*$ (Lemma~\ref{cm:lem:params}); the inequalities \eqref{ec:eq:corenum} are Lemma~\ref{cm:lem:numerics}.

\emph{Independence of the realization.} We use the following properties of the filtered spaces of \S\ref{sssec:engine}; they are proved in \S\ref{ss:char0} (Lemma~\ref{c0:lem:V}) from the definition of filtered spaces (Definition~\ref{c0:def:filtered}). Write $\mathfrak L$ for the lattice of subspaces of the underlying space, with sum $+$ and intersection $\cap$, and $\lambda$ for the normalized dimension.
\begin{enumerate}
\item[(V1)] $\lambda$ is monotone and modular: $u\subseteq u'\Rightarrow\lambda(u)\le\lambda(u')$, and $\lambda(u+u')+\lambda(u\cap u')=\lambda(u)+\lambda(u')$.
\item[(V2)] For $y\in\mathcal F$, $x\mapsto y_x$ is decreasing and $y_c=\bigcap_{x<c}y_x$; $\lambda$ is continuous along decreasing families. Hence $\lambda(y_{c-\epsilon})\to\lambda(y_c)$ as $\epsilon\to0^+$.
\item[(V3)] The maps $\Phi$ of (R6) and the action of $g\in\mathcal G$ in (R2) are induced by maps $\Phi:\mathfrak L\to\mathfrak L$ with $(\Phi y)_x=\Phi(y_x)$, $\Phi(u+u')=\Phi u+\Phi u'$, $\Phi(u\cap u')=\Phi u\cap\Phi u'$ and $\lambda(\Phi u)=\lambda(u)$.
\end{enumerate}
For an expression $\mathsf x$ with atoms $1,\dots,k$ (counted with multiplicity) and $u=(u_1,\dots,u_k)\in\mathfrak L^k$, let $\mathsf x(u)\in\mathfrak L$ be its evaluation, $\vee\mapsto+$, $\wedge\mapsto\cap$. Then $u\mapsto\mathsf x(u)$ is monotone in each $u_a$, and $\Phi(\mathsf x(u))=\mathsf x(\Phi u_1,\dots,\Phi u_k)$ by (V3).

\begin{lemma}\label{ec:lem:exprlimit}
Let $u,u'\in\mathfrak L^k$ with $u'_a\subseteq u_a$ for all $a$. Then
\[
 0\le\lambda(\mathsf x(u))-\lambda(\mathsf x(u'))\le\sum_{a=1}^k\bigl(\lambda(u_a)-\lambda(u'_a)\bigr).
\]
In particular, if $y_1,\dots,y_k\in\mathcal F$, $c_1,\dots,c_k\in\R$ and $u(\epsilon)=(y_{a,c_a-\epsilon})_a$, then $\lambda(\mathsf x(u(\epsilon)))\to\lambda(\mathsf x(u(0)))$ as $\epsilon\to0^+$.
\end{lemma}

\begin{proof}
The lower bound is monotonicity. For the upper bound we induct on $\mathsf x$; atoms are trivial. Let $\mathsf x=\mathsf y\vee\mathsf z$, and write $a=\mathsf y(u)$, $a'=\mathsf z(u)$, $b=\mathsf y(u')$, $b'=\mathsf z(u')$; then $b\subseteq a$, $b'\subseteq a'$, $b\cap b'\subseteq a\cap a'$, and by (V1)
\[
 \begin{aligned}
 \lambda(a+a')-\lambda(b+b')&=\bigl(\lambda(a)-\lambda(b)\bigr)+\bigl(\lambda(a')-\lambda(b')\bigr)-\bigl(\lambda(a\cap a')-\lambda(b\cap b')\bigr)\\
 &\le\bigl(\lambda(a)-\lambda(b)\bigr)+\bigl(\lambda(a')-\lambda(b')\bigr).
 \end{aligned}
\]
For $\mathsf x=\mathsf y\wedge\mathsf z$, (V1) and $b+b'\subseteq a+a'$ give
\[
\begin{aligned}
 &\lambda(a\cap a')-\lambda(b\cap b')=\bigl(\lambda(a)-\lambda(b)\bigr)+\bigl(\lambda(a')-\lambda(b')\bigr)-\bigl(\lambda(a+a')-\lambda(b+b')\bigr)\\
 &\le\bigl(\lambda(a)-\lambda(b)\bigr)+\bigl(\lambda(a')-\lambda(b')\bigr).
\end{aligned}
\] The induction hypothesis for $\mathsf y,\mathsf z$ (whose atoms partition those of $\mathsf x$) completes the induction. For the second statement, $u(0)_a\subseteq u(\epsilon)_a$ for $\epsilon>0$ by (V2), and the right side tends to $0$ by (V2).
\end{proof}

For a realization $\mathcal R$ and an expression $\mathsf x$ in lifted atoms, the realized subspace is $\mathsf x(u^{\mathcal R})$ with $u^{\mathcal R}_a=\xi\bigl(Z,M(Y_a,w),\varpi_a\bigr)_{c_a}$, where atom $a$ has point $Y_a\in\W^\iota$, weights $\varpi_a=\varpi(s_a,t_a)$ and threshold $c_a=b_a\sigma$.

\begin{lemma}[Homogeneity of $\Omega$]\label{ec:lem:homog}
Let $\Omega$ be the probability space defined before Lemma~\ref{inp:coordsizes}, $\Gamma$ a finite set, and $E,E':\Omega\to\Gamma$ random variables depending on finite sets with
\[
 \Pr(E=c)=\Pr(E'=c)\qquad(c\in\Gamma).
\]
Then, with $I=I_1\cup I_2$ for finite sets $I_1,I_2\subset\N^2$ on which $E$, respectively $E'$, depend, there is a permutation $e$ of $\Omega_I=\prod_{i\in I}\{0,\dots,i_1+1\}$ such that
\[
 g(\omega)=\bigl(e(\omega_I),\omega_{\N^2\setminus I}\bigr)
\]
is a measure preserving bijection of $\Omega$ acting through the factors in $I$, hence $g\in\mathcal G$, and $E'=E\circ g^{-1}$. In particular, if $E=(E_\alpha)_{\alpha\in\mathcal B}$ and $E'=(E'_\alpha)_{\alpha\in\mathcal B}$ are jointly uniform with values in $\Z/p^n\Z$, i.e.\ the vectors $E,E'$ depend on finite sets and are uniform on $\Gamma=(\Z/p^n\Z)^{\mathcal B}$, there is $g\in\mathcal G$ with $E'_\alpha=E_\alpha\circ g^{-1}$ for all $\alpha\in\mathcal B$.
\end{lemma}

\begin{proof}
Let $E$ depend on $I_1$ and $E'$ on $I_2$, and put $I=I_1\cup I_2$. Then $E=\varepsilon\circ\pi_I$ and $E'=\varepsilon'\circ\pi_I$ with $\pi_I(\omega)=\omega_I$ and $\varepsilon,\varepsilon':\Omega_I\to\Gamma$. The image of the product measure under $\pi_I$ is the uniform measure on the finite set $\Omega_I$, so
\[
 \frac{|\varepsilon^{-1}(c)|}{|\Omega_I|}=\Pr(E=c)=\Pr(E'=c)=\frac{|\varepsilon'^{-1}(c)|}{|\Omega_I|}\quad\Longrightarrow\quad|\varepsilon^{-1}(c)|=|\varepsilon'^{-1}(c)|\qquad(c\in\Gamma).
\]
Choose bijections $e_c:\varepsilon^{-1}(c)\to\varepsilon'^{-1}(c)$. The fibres $\varepsilon^{-1}(c)$, resp.\ $\varepsilon'^{-1}(c)$, $c\in\Gamma$, partition $\Omega_I$, so $e=\bigsqcup_ce_c$ is a permutation of $\Omega_I$ with $\varepsilon'\circ e=\varepsilon$. Define $g$ as above; $g^{-1}(\omega)=(e^{-1}(\omega_I),\omega_{\N^2\setminus I})$. For a finite set $J\supseteq I$ and $A\subseteq\Omega_J$,
\[
 g\bigl(\pi_J^{-1}(A)\bigr)=\pi_J^{-1}\bigl((e\times\mathrm{id}_{\Omega_{J\setminus I}})(A)\bigr),\qquad \bigl|(e\times\mathrm{id})(A)\bigr|=|A|,
\]
so $g$ and $g^{-1}$ preserve the measure of the cylinder sets; these form a $\pi$-system generating the product $\sigma$-algebra, hence $g$ is measure preserving. Finally, for $\omega\in\Omega$,
\[
 E'(g\omega)=\varepsilon'\bigl(e(\omega_I)\bigr)=\varepsilon(\omega_I)=E(\omega)\quad\Longrightarrow\quad E'=E\circ g^{-1}.
\]
For jointly uniform $E,E'$ both laws are uniform on $(\Z/p^n\Z)^{\mathcal B}$, and $E'=E\circ g^{-1}$ holds componentwise.
\end{proof}

\begin{lemma}\label{ec:lem:realindep}
Let $\mathcal R=(Z,w,\xi)$ and $\mathcal R'=(Z',w',\xi)$ be realizations at the same scale $\sigma$ with the same functor $\xi$ (and $\zeta$) satisfying (R1)--(R7) at the parameter $\sigma^2$, with random coordinates on the probability space $\Omega$ defined before Lemma~\ref{inp:coordsizes}. Then $\lambda(\mathsf x(u^{\mathcal R}))=\lambda(\mathsf x(u^{\mathcal R'}))$ for every expression $\mathsf x$ in lifted atoms.

Consequently $\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y)=\operatorname{rel}_{\mathcal R'}(\mathsf x,\mathsf x';Y)$ for all $\mathsf x,\mathsf x',Y$.
\end{lemma}

\begin{proof}
\emph{Step 1: the matrices.} Let $M(Y,\mathbf 1)$ be \eqref{eq:realmatrix} with $w=\mathbf 1$. Comparing covectors,
\[
 \bigl(M(Y,\mathbf 1)\,w\bigr)_{(\beta,0)}=w_{(\beta,0)}+Y_lw_{(\beta,1)},\qquad \bigl(M(Y,\mathbf 1)\,w\bigr)_{(\beta,1)}=w_{(\beta,1)}\quad\Longrightarrow\quad M(Y,w)=M(Y,\mathbf 1)\,w,
\]
and, applying this with $w=M(Y,\mathbf 1)$ and $-Y$ in place of $Y$ (covectors $e_\alpha$ of $\mathbf 1$),
\[
\begin{aligned}
 &\bigl(M(-Y,\mathbf 1)M(Y,\mathbf 1)\bigr)_{(\beta,0)}=\bigl(e_{(\beta,0)}+Y_le_{(\beta,1)}\bigr)-Y_le_{(\beta,1)}=e_{(\beta,0)},\\
 &\bigl(M(-Y,\mathbf 1)M(Y,\mathbf 1)\bigr)_{(\beta,1)}=e_{(\beta,1)},
\end{aligned}
\]
that is, $M(-Y,\mathbf 1)M(Y,\mathbf 1)=\mathbf 1$. As $\W\to K$, $v\mapsto v_0$, is a ring homomorphism, the zeroth components of $M(Y,\mathbf 1)$ form an invertible matrix over $K$, and $M(Y,\mathbf 1)$ is nondegenerate.

\emph{Step 2: $\mathcal R$ and a standard realization.} Apply (R6) to $Z$, $w$ and the matrices $L_a=M(Y_a,\mathbf 1)$ with weights $\varpi_a$ $(a=1,\dots,k)$. It gives a jointly uniform $E$ indexed by $\mathcal B$ and, for every $\epsilon>0$, a map $\Phi$ such that $y_a=\xi(E,L_a,\varpi_a)$ and $y'_a=\xi(Z,L_aw,\varpi_a)=\xi(Z,M(Y_a,w),\varpi_a)$ satisfy, by (V3) and the definition of $\epsilon$-closeness,
\[
 \Phi(y_{a,x})\subseteq y'_{a,x-\epsilon},\qquad y'_{a,x}\subseteq\Phi(y_{a,x-\epsilon})\qquad(x\in\R,\ 1\le a\le k).
\]
With $x=c_a$, monotonicity of $\mathsf x(\cdot)$, $\Phi\circ\mathsf x=\mathsf x\circ\Phi$ and $\lambda\circ\Phi=\lambda$ give
\[
 \lambda\bigl(\mathsf x((y_{a,c_a})_a)\bigr)\le\lambda\bigl(\mathsf x((y'_{a,c_a-\epsilon})_a)\bigr),\qquad \lambda\bigl(\mathsf x((y'_{a,c_a})_a)\bigr)\le\lambda\bigl(\mathsf x((y_{a,c_a-\epsilon})_a)\bigr).
\]
Letting $\epsilon\to0^+$ (the left sides do not depend on $\epsilon$; $E$ does not depend on $\epsilon$) and using Lemma~\ref{ec:lem:exprlimit}, $\lambda(\mathsf x(u^{\mathcal R^E}))=\lambda(\mathsf x(u^{\mathcal R}))$, since $u^{\mathcal R^E}_a=y_{a,c_a}$ and $u^{\mathcal R}_a=y'_{a,c_a}$.

\emph{Step 3: two standard realizations.} Let $E,E'$ be jointly uniform indexed by $\mathcal B$. By Lemma~\ref{ec:lem:homog}, $E'=E\circ g^{-1}$ with $g\in\mathcal G$. By the equivariance in (R2) (applicable since $M(Y_a,\mathbf 1)$ is nondegenerate), $\xi(E',M(Y_a,\mathbf 1),\varpi_a)=g\cdot\xi(E,M(Y_a,\mathbf 1),\varpi_a)$, so $u^{\mathcal R^{E'}}_a=g(u^{\mathcal R^E}_a)$ by (V3), and
\[
 \lambda\bigl(\mathsf x(u^{\mathcal R^{E'}})\bigr)=\lambda\bigl(g(\mathsf x(u^{\mathcal R^E}))\bigr)=\lambda\bigl(\mathsf x(u^{\mathcal R^E})\bigr).
\]

\emph{Conclusion.} Step 2 for $\mathcal R$ and $\mathcal R'$ gives $E$, $E'$ with $\lambda(\mathsf x(u^{\mathcal R}))=\lambda(\mathsf x(u^{\mathcal R^E}))$ and $\lambda(\mathsf x(u^{\mathcal R'}))=\lambda(\mathsf x(u^{\mathcal R^{E'}}))$; Step 3 identifies the right sides.

The last assertion follows from $\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y)=\lambda_{\mathcal R}(\mathsf x;Y)-\lambda_{\mathcal R}(\mathsf x\wedge\mathsf x';Y)$, applied to $\mathsf x$ and $\mathsf x\wedge\mathsf x'$.
\end{proof}

\begin{lemma}\label{ec:lem:comparegen}
Let $\mathcal T$, $b$, $\kappa$ be as in Lemma~\ref{ec:inp:comparecore}, and let $A_*,\varepsilon_*,c_*,\sigma_*$, $\mathfrak s_*$ be given by it. For every prime $p$ and every realization $\mathcal R=(Z,w,\xi)$ at a scale $\sigma$ with $\sigma_*\le\sigma$ and $\sigma^3\le p$ ($Z$ jointly uniform, $w$ nondegenerate with covectors $\mathcal B$, $\xi$ with $\zeta$ satisfying (R1)--(R7) at the parameter $\sigma^2$) and every $Y:V\times\iota\to\W$, the number $l_0=\operatorname{rel}_{\mathcal R}(\mathsf M,\mathsf O)$ satisfies $l_0\ge c_*/2$ and \eqref{ec:eq:corecmp} holds for all $\mathsf x,\mathsf x'$ as in Lemma~\ref{ec:inp:comparecore}.
\end{lemma}

\begin{proof}
By (R6) applied to $Z$, $w$ and the empty family of matrices, there is a jointly uniform $E$ indexed by $\mathcal B$; $\mathcal R^E=(E,\mathbf 1,\xi)$ is a standard realization at the scale $\sigma$ with the same $\xi$. By Lemma~\ref{ec:lem:realindep},
\[
 \operatorname{rel}_{\mathcal R}(\mathsf M,\mathsf O)=\operatorname{rel}_{\mathcal R^E}(\mathsf M,\mathsf O),\qquad \operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})=\operatorname{rel}_{\mathcal R^E}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}}).
\]
Lemma~\ref{ec:inp:comparecore} for $\mathcal R^E$ is therefore the assertion for $\mathcal R$.
\end{proof}

\begin{lemma}[Comparison]\label{ec:inp:compare}
Let $\mathcal T$ satisfy $\iota\ne\emptyset$, $|\iota|\le a$, $n\le a$ and $1\le n_l\le n$, and let $\kappa\ge1$ be an integer. There is a scaling datum $\mathfrak s$ with
\[
 A_{\mathfrak s}\le A_a[\kappa],\qquad\epsilon_{\mathfrak s}\le1,\qquad N_{\mathfrak s}\le1\le A_a[\kappa]N_{\mathfrak s},
\]
such that the following holds for every prime $p$ and every realization $\mathcal R=(Z,w,\xi)$ at a scale $\sigma$ with $A_a[\kappa]\le\sigma$ and $\sigma^3\le p$, that is: $Z$ jointly uniform, $w$ nondegenerate and $\xi$ (with its auxiliary data $\zeta$) any filtration functor satisfying the conditions (R1)--(R7) of \S\ref{sssec:engine} at the parameter $\sigma^2$.

For every $Y:V\times\iota\to\W$, the number $l_0=\operatorname{rel}_{\mathcal R}(\mathsf M,\mathsf O)$ satisfies $A_a[\kappa]\,l_0\ge1$ and
\[
 \bigl|\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})-l_0\,\ell^Y_{N_{\mathfrak s}\sigma}(\mathsf x,\mathsf x')\bigr|\le\frac{l_0}\kappa
\]
for all test expressions $\mathsf x,\mathsf x'$ whose atoms are of bounded type at level $\kappa$ and with $|\mathsf x|+|\mathsf x'|\le\kappa$. Here $\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})$ is computed for the lifts \eqref{ec:eq:lift} with a single copy of $V$: the step $\langle\mathrm T(v,S,\theta)\rangle$ is realized at the point $Y^{\operatorname{Fr}}_v$, $Y^{\operatorname{Fr}}_{v,l}=\operatorname{Fr}^{\,n_l-1}(Y_{v,l})$, and the atoms of $\mathsf M$, $\mathsf O$ and the steps $\langle\mathrm C(\omega,\gamma)\rangle$ at the point $0\in\W^\iota$, i.e.\ with the matrix $w$ itself; in particular $l_0$ does not depend on $Y$.
\end{lemma}

Lemma~\ref{ec:inp:compare} compares the filtered spaces of the realization with spaces of polynomials of bounded weight. It is a statement about all functors $\xi$ satisfying (R1)--(R7). The existence of functors satisfying (R1)--(R7) is a separate statement, used in Proposition~\ref{prop:engine} (\S\ref{sssec:engine}). We deduce it from Lemma~\ref{ec:lem:comparegen}; the deduction removes the dependence on the number $b$ of basic coordinates.

\begin{lemma}\label{ec:lem:Amono}
Let $1\le b\le b'$, $1\le n\le n'$ and $1\le\kappa\le\kappa'$ be integers. Then $1\le A_{b,n}[\kappa]\le A_{b',n'}[\kappa']$.
\end{lemma}

\begin{proof}
Write $E,A',H,Y$ for the quantities of \eqref{ec:eq:Abnk} at $(b,n,\kappa)$ and $E',A'',H',Y'$ at $(b',n',\kappa')$. Since $2b\ge1$, $u\mapsto(2u)^u$ is nondecreasing on integers $u\ge1$, so
\[
 1\le E\le E',\qquad 1\le A'\le A'',\qquad 1\le H\le H',\qquad 1\le Y\le Y',
\]
because each is built from $b,n,\kappa$ and the preceding quantities by sums of nonnegative terms, products, and powers $x^e$ with bases $x\ge1$ and exponents $e\ge0$, all nondecreasing in $(b,n,\kappa)$, and $x^e\le x'^{e'}$ for $1\le x\le x'$, $0\le e\le e'$. Hence $bnE^3A'Y^{2b}\le b'n'E'^3A''Y'^{2b'}$, and $A_{b,n}[\kappa]\le A_{b',n'}[\kappa']$; also $A_{b,n}[\kappa]\ge100$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ec:inp:compare}]
Let $b=\#\{(l,h):l\in\iota,\ 0\le h<n_l\}$. Since $\iota\ne\emptyset$ and $n_l\ge1$, $b\ge1$; since $(l,h)\mapsto(l,h)\in\iota\times\{0,\dots,n-1\}$ is injective,
\[
 1\le b\le|\iota|\,n\le a^2,\qquad 1\le n\le a .
\]
By Lemma~\ref{ec:lem:Amono},
\begin{equation}\label{ec:eq:Amono}
 A_{b,n}[\kappa]\le A_{a^2,a}[\kappa]=A_a[\kappa].
\end{equation}
Let $A_*,\varepsilon_*,c_*,\sigma_*$ and $\mathfrak s=\mathfrak s_*=(A_*,\varepsilon_*/A_*,\varepsilon_*)$ be given by Lemma~\ref{ec:inp:comparecore}. By \eqref{ec:eq:corenum} and \eqref{ec:eq:Amono},
\[
 A_{\mathfrak s}=A_*\le A_a[\kappa],\qquad \epsilon_{\mathfrak s}=\varepsilon_*\le1,\qquad N_{\mathfrak s}=\frac{\varepsilon_*}{A_*}\le1,\qquad 1\le A_{b,n}[\kappa]N_{\mathfrak s}\le A_a[\kappa]N_{\mathfrak s},
\]
using $\varepsilon_*\le1\le A_*$. Let $p$, $\mathcal R$, $\sigma$ be as in the lemma. Then $\sigma_*\le A_{b,n}[\kappa]\le A_a[\kappa]\le\sigma$ and $\sigma^3\le p$, so Lemma~\ref{ec:lem:comparegen} applies to $\mathcal R$ at the scale $\sigma$. It gives the asserted comparison with $N_{\mathfrak s}=N_{\mathfrak s_*}$, and
\[
 A_a[\kappa]\,l_0\ge A_{b,n}[\kappa]\,\frac{c_*}2\ge1
\]
by $l_0\ge c_*/2$, $c_*>0$ (from \eqref{ec:eq:corenum}), \eqref{ec:eq:Amono} and \eqref{ec:eq:corenum}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{inp:testscale}]
Let $\kappa=20k^4$, $A=A_a(k)=A_a[\kappa]$, $m=2kA$, $\eta=1/\kappa$, and let $\mathfrak s$ be given by Lemma~\ref{ec:inp:compare}. Then $k+1\le\kappa$, $k\le m$, $A_{\mathfrak s}\le A\le m$ and $1\le AN_{\mathfrak s}\le mN_{\mathfrak s}$; with $\tau_l\le1$ and (W1)--(W3) this is $(\mathcal T,\mathfrak s)\models m$.

\emph{The points.} Let $Y:V\times\iota\to\W$ with $Y_o=0$. Then $Y^{\operatorname{Fr}}_o=0$, so by \eqref{ec:eq:Yo} and the paragraph following it, the realization at $Y^{\operatorname{Fr}}$ of the lifts \eqref{ec:eq:lift} of test expressions coincides atom by atom with the realization at $Y^{\operatorname{Fr}}$ used in Lemma~\ref{ec:inp:compare}; in particular $\operatorname{rel}_{\mathcal R}(S_r,\mathsf x;Y^{\operatorname{Fr}})$ is the same number for both, and $l_0=\operatorname{rel}_{\mathcal R}(\mathsf M,\mathsf O)$ is computed with the matrix $w$.

\emph{The scale.} Let $m\le\sigma$, $\sigma^3\le p$ and $N=N_{\mathfrak s}\sigma$. Then $\sigma\ge2kA\ge A$, and
\[
 N\ge\frac\sigma A\ge2k\ge k,\qquad N^3\le\sigma^3\le p,\qquad k<2k\le\sigma\le\sigma^3\le p .
\]

\emph{The stages.} By (W2)--(W3), for every stage $r$ the expressions $S_r$, $K_r$, $P_f$, $\mathrm T(z_r,\{\varpi_f\},\theta_r)$ have atoms of bounded type at level $\kappa\ge k$, and $|S_r|=1$, $|K_r|\le k$, $|P_f|\le k$. Hence $|S_r|+|\mathsf x|\le k+1\le\kappa$ for $\mathsf x\in\{K_r,P_f,\mathrm T(z_r,\{\varpi_f\},\theta_r)\}$. Lemma~\ref{ec:inp:compare} gives
\[
 \bigl|l_0\,\ell^Y_N(S_r,\mathsf x)-\operatorname{rel}_{\mathcal R}(S_r,\mathsf x;Y^{\operatorname{Fr}})\bigr|\le\eta\,l_0,\qquad A\,l_0\ge1 .\qedhere
\]
\end{proof}

\clearpage
\paperpart{Filtrations and local degrees}\label{part:zero}
\medskip\noindent The real degree and the local lengths enter the same comparison. We first work with filtrations at $q$, then construct the functions that occur in the arithmetic inequality (L8).

\section{Filtrations and the building at \texorpdfstring{$q$}{q}}\label{ss:building}
\sectionopening{We define the objects (i) of \S\ref{sssec:engproof} (filtrations, their joint laws, metric, inner product, mean and the box sum with an indicator), state the properties of the building at $q$ used in \S\ref{sssec:engproof} as Proposition~\ref{bt:inp:building}, and prove the items (F1)--(F4), (B1), (B2) and (U) of Proposition~\ref{prop:liouvillebt}, which are used in Lemmas~\ref{lem:liouvillecore} and~\ref{inp:liouville}, and Proposition~\ref{prop:degatom} (\S\ref{bt:sss:E}); for (U) we use Propositions~\ref{inp:qchar0} and~\ref{prop:degatom}. We prove Proposition~\ref{bt:inp:building} from (GQ), (GZ) of Proposition~\ref{c0:prop:model} (\S\ref{bt:sss:Xq}), and we prove the reduction of box sums, Lemma~\ref{inp:liouvillebt}, in \S\ref{bt:sss:boxred}. The lattice $\mathfrak L$ is that of a filtered space (Definition~\ref{c0:def:filtered}); no finiteness of dimension is used. In \S\ref{bt:sss:model} we verify Proposition~\ref{bt:inp:building}(X) directly in the finite-dimensional model, where $X_q$ is the space of norms of Goldman and Iwahori.}

\subsection{Setting}\label{bt:sss:setting}
We fix the data of Proposition~\ref{inp:engchar0} used below and isolate the properties of the group $\mathcal G$ and of the building at $q$ that enter.

Let $\mathcal M=(\mathcal V,\mathcal D,\operatorname{rel})$, $\mathfrak L=\mathcal D(\{1\})$, $\lambda$, $\mathfrak L^{\rm st}$, $\deg$ and the system of local lattices be as in Proposition~\ref{inp:engchar0}, and $D_q$ as in Definition~\ref{def:localstr}. By Lemma~\ref{c0:lem:lambda}, $(\mathfrak L,+,\cap)$ is a lattice; $\lambda(0)=0$ by (C2) of Definition~\ref{c0:def:lencat} and $\lambda(\mathcal V)=1$ (Definition~\ref{c0:def:filtered}(1)); and
\begin{equation}\label{bt:eq:lambda}
 \lambda(S+S')+\lambda(S\cap S')=\lambda(S)+\lambda(S'),\qquad S\subsetneq S'\Rightarrow\lambda(S)<\lambda(S'),
\end{equation}
and a monotone sequence $(S_n)$ in $\mathfrak L$ has a greatest lower bound (decreasing case), resp.\ least upper bound (increasing case), $S$ in $\mathfrak L$, with $\lambda(S)=\lim_n\lambda(S_n)$. We write $\vee,\wedge$ for $+,\cap$. If $(S_n)$ is decreasing with greatest lower bound $S$ and $T\in\mathfrak L$, then $S\wedge T$ is the greatest lower bound of $(S_n\wedge T)$: it is a lower bound, and a lower bound $C$ satisfies $C\le T$ and $C\le S_n$ for all $n$, so $C\le S\wedge T$. Modularity gives, for $A,B,C\in\mathfrak L$,
\begin{equation}\label{bt:eq:relmono}
 \lambda(A\wedge C)-\lambda(A\wedge B\wedge C)\le\lambda(A)-\lambda(A\wedge B),
\end{equation}
since $(A\wedge C)\vee(A\wedge B)\le A$ and $(A\wedge C)\wedge(A\wedge B)=A\wedge B\wedge C$.

\begin{proposition}[The group and the building at $q$]\label{bt:inp:act}\label{bt:inp:building}
In the situation of (E0) of Proposition~\ref{inp:engchar0}:
\begin{enumerate}
\item[(G)] the group $\mathcal G$ acts on $\mathfrak L$ by lattice automorphisms $h$ with $\lambda(hS)=\lambda(S)$, $h\mathfrak L^{\rm st}=\mathfrak L^{\rm st}$ and $\deg(hS)=\deg S$ for $S\in\mathfrak L^{\rm st}$;
\item[(X)] the building $X_q$ of (ii) carries, besides $\operatorname{dist}$ and $\lambda_q$, for every $S\in\mathfrak L$ an index $n\mapsto b(S_q;n)$, and $\mathcal G$ acts on $X_q$, such that for $S,S'\in\mathfrak L$, $n,n'\in X_q$ and $h\in\mathcal G$:
 \begin{enumerate}
 \item[(X1)] $b(0_q;n)=0$ and $b(\mathcal V_q;n)=\lambda_q(n)$;
 \item[(X2)] if $\lambda_q(n)=\lambda_q(n')$, then for every simple $y\in\mathfrak F$ (Definition~\ref{bt:def:filt})
 \[
 \Bigl|\int_\R\bigl(b((y_{\ge\beta})_q;n)-b((y_{\ge\beta})_q;n')\bigr)d\beta\Bigr|\le\|\bar y\|\operatorname{dist}(n,n');
 \]
 \item[(X3)] $b(S_q;n)+b(S'_q;n)-D_q(S,S')\le b((S\vee S')_q;n)+b((S\wedge S')_q;n)$;
 \item[(X4)] $b((hS)_q;hn)=b(S_q;n)$, $\lambda_q(hn)=\lambda_q(n)$ and $\operatorname{dist}(hn,hn')=\operatorname{dist}(n,n')$.
 \end{enumerate}
\end{enumerate}
\end{proposition}
\begin{proof}Proved in \S\ref{bt:sss:Xq} (Proposition~\ref{bt:prop:building}).\end{proof}

Proposition~\ref{bt:inp:building} is proved in \S\ref{bt:sss:Xq} (Proposition~\ref{bt:prop:building}) from (GQ), (GZ) of Proposition~\ref{c0:prop:model}: an action of $\mathcal G$ on the rational model preserving relative lengths, standard objects and $\deg_\Q$, and real shifts of the integral objects at $q$ (Definition~\ref{bt:def:bmod}), which define $X_q$, $\operatorname{dist}$, $\lambda_q$ and $b$.

In the finite-dimensional model, where $\mathcal V$ is a finite-dimensional space and $X_q$ the space of norms on $\mathcal V\otimes\Q_q$, (X3) is also verified directly in Lemma~\ref{bt:lem:pos}. Two normalizations follow from Proposition~\ref{c0:prop:model}(2): $\mathfrak L^{\rm st}=\mathrm{St}_F(\{1\})$ contains $0$ and $W_F=W_\Q^{\oplus d}$ (Definition~\ref{c0:def:nfmodel}(2), with $W_\Q\in\mathcal U_\Q$), and
\begin{equation}\label{bt:eq:degnorm}
 0,\mathcal V\in\mathfrak L^{\rm st},\qquad \deg0=\deg\mathcal V=0
\end{equation}
by Lemma~\ref{c0:lem:nfmodel}(3).

\subsection{Filtrations}\label{bt:sss:filt}
Using the notation of \S\ref{sssec:engproof}, we define $\mathfrak F$, the joint law of two filtrations, the metric and the box sum with an indicator, and prove (F1)--(F3).

\begin{definition}\label{bt:def:filt}
A \emph{filtration} is a family $y=(y_{\ge a})_{a\in\R}$ in $\mathfrak L$ with
\[
 y_{\ge a}\supseteq y_{\ge a'}\ (a\le a'),\qquad y_{\ge c}=\bigwedge_{a<c}y_{\ge a}\ (c\in\R),\qquad \bigvee_{a}y_{\ge a}=\mathcal V,\qquad \bigwedge_ay_{\ge a}=0,
\]
with $\int_0^\infty a\lambda(y_{\ge a})\,da<\infty$ and $\int_{-\infty}^0|a|(1-\lambda(y_{\ge a}))\,da<\infty$ (the greatest lower and least upper bounds are those of monotone sequences, e.g.\ $y_{\ge c}$ is the greatest lower bound of $(y_{\ge c-1/k})_k$). $\mathfrak F$ is the set of filtrations and $\mathfrak F^{\rm st}$ the subset of filtrations with all steps in $\mathfrak L^{\rm st}$.

A filtration is \emph{simple} if it takes finitely many values, and \emph{$R$-bounded} ($R\in\N$) if
\[
 y_{\ge a}=y_{\ge\lceil a\rceil}\ (a\in\R),\qquad y_{\ge-R}=\mathcal V,\qquad y_{\ge R+1}=0 .
\]
For $y\in\mathfrak F$, $c\in\R$, $t>0$, $T\in\mathfrak L$ and $h\in\mathcal G$ put
\begin{equation}\label{bt:eq:actF}
 (y+c)_{\ge a}=y_{\ge a-c},\quad (ty)_{\ge a}=y_{\ge a/t},\quad 0\cdot y=0,\quad (hy)_{\ge a}=h(y_{\ge a}),\quad (\mathbf 1_T)_{\ge a}=\begin{cases}\mathcal V&a\le0\\ T&0<a\le1\\ 0&a>1\end{cases}
\end{equation}
where $0\in\mathfrak F$ has $0_{\ge a}=\mathcal V$ for $a\le0$ and $0_{\ge a}=0$ for $a>0$.
\end{definition}

An $R$-bounded filtration is simple, and its steps $y_{\ge k}$, $1-R\le k\le R$, determine it. The filtrations of Definition~\ref{bt:def:filt} are the points of $\mathcal M$ (Definition~\ref{rp:def:points}), and the simple ones are the step-finite points. We use the law $\operatorname{law}(y)$, the coupling $\nu_{x,y}$ of Lemma~\ref{rp:lem:coupling}, with
\[
 \nu_{x,y}\bigl([a,\infty)\times[b,\infty)\bigr)=\lambda(x_{\ge a}\wedge y_{\ge b}),
\]
the metric $\operatorname{dist}(x,y)=(\int(u-v)^2d\nu_{x,y})^{1/2}$, $\|x\|=\operatorname{dist}(x,0)$ and $\langle x,y\rangle=\int uv\,d\nu_{x,y}$ of Lemma~\ref{rp:lem:metric}; these are the objects of (i) in \S\ref{sssec:engproof}.

\begin{definition}\label{bt:def:metric}
The \emph{mean} of $x\in\mathfrak F$ is $\operatorname m(x)=\int u\,d\operatorname{law}(x)$, and $\bar x=x-\operatorname m(x)$.
\end{definition}

The joint laws obey the scaling rule of Lemma~\ref{rp:lem:coupling} and the following translation rule.

\begin{lemma}[Joint laws]\label{bt:lem:joint}
For $x,y\in\mathfrak F$, $c,c'\in\R$ and $h\in\mathcal G$, $\nu_{x+c,y+c'}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(u+c,v+c')$, and $\nu_{hx,hy}=\nu_{x,y}$.
\end{lemma}

\begin{proof}
By the uniqueness in Lemma~\ref{rp:lem:coupling}: the image measure has the quadrant values $\lambda(x_{\ge a-c}\wedge y_{\ge b-c'})=\lambda((x+c)_{\ge a}\wedge(y+c')_{\ge b})$, and $\lambda(hx_{\ge a}\wedge hy_{\ge b})=\lambda(h(x_{\ge a}\wedge y_{\ge b}))=\lambda(x_{\ge a}\wedge y_{\ge b})$ by (G).
\end{proof}

By the Cauchy--Schwarz inequality,
\begin{equation}\label{bt:eq:polar}
 \langle x,y\rangle\le\|x\|\,\|y\|.
\end{equation}
The law of $\mathbf 1_T$ is $(1-\lambda(T))\delta_0+\lambda(T)\delta_1$. For $x\in\mathfrak F$ and $W\in\mathfrak L$ put
\[
 \tau_x(W)=\int_\R\bigl(\lambda(W\wedge x_{\ge a})-[a\le0]\lambda(W)\bigr)da ,
\]
the function $\Upsilon_x$ of Lemma~\ref{rp:lem:superadd}. By Lemma~\ref{rp:lem:superadd}(2), with $\tau_x(\mathcal V)=\operatorname m(x)$,
\begin{equation}\label{bt:eq:innerint}
 \langle y,x\rangle=\int_\R\bigl(\tau_x(y_{\ge\beta})-[\beta\le0]\operatorname m(x)\bigr)d\beta\qquad(x,y\in\mathfrak F),\qquad \tau_x(W)=\langle\mathbf 1_W,x\rangle .
\end{equation}

\begin{proposition}[(F1)--(F3)]\label{bt:prop:F}
For $y,y',x,x'\in\mathfrak F$, $K\le T$ in $\mathfrak L$ and $c\in\R$:
\begin{enumerate}
\item[(F1)] $\langle\bar y,\bar y'\rangle=\langle y,y'\rangle-\operatorname m(y)\operatorname m(y')$, $\operatorname m(\mathbf 1_T)=\lambda(T)$, $\|\mathbf 1_T\|^2=\lambda(T)\le1$, $\|\bar{\mathbf 1}_T\|^2=\lambda(T)(1-\lambda(T))\le1$;
\item[(F2)] if $T\wedge x_{\ge c}\le K$, then $\langle\mathbf 1_T,x\rangle-\langle\mathbf 1_K,x\rangle\le c\,(\lambda(T)-\lambda(K))$; if $T\le x_{\ge c}$, then $\langle\mathbf 1_T,x\rangle-\langle\mathbf 1_K,x\rangle\ge c\,(\lambda(T)-\lambda(K))$;
\item[(F3)] $\langle\mathbf 1_T,x\rangle-\langle\mathbf 1_T,x'\rangle\le\int(u-u')_+\,d\nu_{x,x'}\le\operatorname{dist}(x,x')$.
\end{enumerate}
\end{proposition}

\begin{proof}
(F1) By Lemma~\ref{bt:lem:joint}, $\langle\bar y,\bar y'\rangle=\int(u-\operatorname m(y))(v-\operatorname m(y'))\,d\nu_{y,y'}=\langle y,y'\rangle-\operatorname m(y)\operatorname m(y')$, the marginals being the laws. The law of $\mathbf 1_T$ gives
\[
 \operatorname m(\mathbf 1_T)=\|\mathbf 1_T\|^2=\lambda(T),\qquad \|\bar{\mathbf 1}_T\|^2=\lambda(T)-\lambda(T)^2.
\]

(F2) Put $G(a)=\lambda(T\wedge x_{\ge a})-\lambda(K\wedge x_{\ge a})$ and $g=\lambda(T)-\lambda(K)=G(-\infty)$; $G(+\infty)=0$. For $a<a'$, \eqref{bt:eq:relmono} with $A=T\wedge x_{\ge a}$, $B=K$, $C=x_{\ge a'}$ (so $A\wedge C=T\wedge x_{\ge a'}$, $A\wedge B\wedge C=K\wedge x_{\ge a'}$, $A\wedge B=K\wedge x_{\ge a}$, as $K\le T$) gives $G(a')\le G(a)$; and $G\ge0$ since $\lambda$ is monotone; thus $0\le G\le g$. By \eqref{bt:eq:innerint} and $\int_\R([a\le c]-[a\le0])\,da=c$,
\[
 \langle\mathbf 1_T,x\rangle-\langle\mathbf 1_K,x\rangle-cg=\tau_x(T)-\tau_x(K)-cg=\int_\R\bigl(G(a)-[a\le c]\,g\bigr)da .
\]
If $T\wedge x_{\ge c}\le K$, then $T\wedge x_{\ge a}=K\wedge x_{\ge a}$ for $a\ge c$, so the integrand is $0$ for $a>c$ and $G(a)-g\le0$ for $a\le c$. If $T\le x_{\ge c}$, then $G(a)=g$ for $a\le c$, so the integrand is $0$ for $a\le c$ and $G(a)\ge0$ for $a>c$.

(F3) Let $\nu=\nu_{x,x'}$. By \eqref{bt:eq:innerint} and \eqref{bt:eq:relmono} with $A=x_{\ge a}$, $B=x'_{\ge a}$, $C=T$,
\[
 \langle\mathbf 1_T,x\rangle-\langle\mathbf 1_T,x'\rangle=\int_\R\bigl(\lambda(T\wedge x_{\ge a})-\lambda(T\wedge x'_{\ge a})\bigr)da\le\int_\R\bigl(\lambda(x_{\ge a})-\lambda(x_{\ge a}\wedge x'_{\ge a})\bigr)da,
\]
since $\lambda(T\wedge x'_{\ge a})\ge\lambda(T\wedge x_{\ge a}\wedge x'_{\ge a})$. By Lemma~\ref{rp:lem:metric}(1) with $r=0$, the last integral is $\int(u-u')_+\,d\nu\le(\int(u-u')^2d\nu)^{1/2}$, as $\nu(\R^2)=1$.
\end{proof}

\begin{definition}\label{bt:def:box}
For $x\in\mathfrak F$, $T\in\mathfrak L$ and $k\ge0$, the \emph{box sum} $x\boxplus k\mathbf 1_T$ has steps
\[
 (x\boxplus k\mathbf 1_T)_{\ge c}=x_{\ge c}\vee(T\wedge x_{\ge c-k})\qquad(c\in\R).
\]
\end{definition}

For simple $x$ this is the sum $(x+k\mathbf 1_T)_{\ge c}=\bigvee_ax_{\ge a}\wedge(k\mathbf 1_T)_{\ge c-a}$ of \S\ref{rp:sss:points}, which is $x\boxplus k\mathbf 1_T$ in the sense of Definition~\ref{rp:def:boxplus} (Proposition~\ref{rp:prop:points}(1)): the terms are $x_{\ge a}\le x_{\ge c}$ for $a\ge c$, $x_{\ge a}\wedge T\le x_{\ge c-k}\wedge T$ for $c-k\le a<c$ and $0$ for $a<c-k$, and the bounds are attained.

\begin{lemma}\label{bt:lem:boxind}
Let $x\in\mathfrak F$ be simple, $T\in\mathfrak L$, $k\ge0$ and $z=x\boxplus k\mathbf 1_T$. Then $z$ is a simple filtration, and
\[
 \operatorname m(z)=\operatorname m(x)+k\lambda(T),\qquad \|\bar z\|^2=\|\bar x\|^2+k^2\|\bar{\mathbf 1}_T\|^2+2k\langle\bar{\mathbf 1}_T,\bar x\rangle,\qquad \|\bar z\|\le\|\bar x\|+k .
\]
\[
 x\in\mathfrak F^{\rm st},\quad T\in\mathfrak L^{\rm st} \Longrightarrow z\in\mathfrak F^{\rm st}.
\]
\end{lemma}

\begin{proof}
For $k=0$, $z=x$. For $k>0$, $k\mathbf 1_T$ is simple, and by Lemma~\ref{rp:lem:sum}(3) $z$ is a simple filtration whose law is the image of $\nu_{x,k\mathbf 1_T}$ under $(u,t)\mapsto u+t$, and $\|z\|^2=\|x\|^2+\|k\mathbf 1_T\|^2+2\langle x,k\mathbf 1_T\rangle$. By the scaling in Lemma~\ref{rp:lem:coupling}, $\operatorname m(z)=\operatorname m(x)+k\lambda(T)$ and $\|z\|^2=\|x\|^2+2k\langle x,\mathbf 1_T\rangle+k^2\lambda(T)$.

By (F1) with $y=y'$, $\|\bar z\|^2=\|z\|^2-\operatorname m(z)^2$; expanding and using (F1) gives the formula for $\|\bar z\|^2$. By \eqref{bt:eq:polar} and $\|\bar{\mathbf 1}_T\|\le1$, $\|\bar z\|^2\le(\|\bar x\|+k\|\bar{\mathbf 1}_T\|)^2$. The last assertion holds since $\mathfrak L^{\rm st}$ is a sublattice.
\end{proof}

\subsection{The building at \texorpdfstring{$q$}{q} and the group}\label{bt:sss:Xq}
We define the building $X_q$, its metric, its level and the index $b$ for a lattice with real shifts, construct such a lattice from periodic chains of integral objects at $q$ (Proposition~\ref{bt:prop:chains}), define the action of $\mathcal G$ on $\mathfrak L$ by restriction of scalars from an action on the rational model, and prove Proposition~\ref{bt:inp:building} from (GQ), (GZ) of Proposition~\ref{c0:prop:model} (Proposition~\ref{bt:prop:building}).

\begin{definition}\label{bt:def:bmod}
A \emph{building structure at $q$} consists of a lattice $(\mathfrak B,\vee,\wedge)$ with a function $\operatorname{rel}:\mathfrak B\times\mathfrak B\to[0,\infty]$, an element $o_q\in\mathfrak B$, a map $\mathfrak L\to\mathfrak B$, $S\mapsto S_q$, and lattice automorphisms $s_\varphi$ $(\varphi\in\R)$ of $\mathfrak B$ with $s_0=1$ and $s_\varphi s_\psi=s_{\varphi+\psi}$, such that for $X,Y,Z\in\mathfrak B$, $S,S'\in\mathfrak L$, $\varphi\in\R$ and $t\ge0$:
\begin{enumerate}
\item[(S0)] $\operatorname{rel}(X,Y)=0\iff X\le Y$; $\operatorname{rel}(X,Y)=\operatorname{rel}(X,X\wedge Y)=\operatorname{rel}(X\vee Y,Y)$; $\operatorname{rel}(X,Z)=\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z)$ if $Z\le Y\le X$;
\item[(S1)] $\operatorname{rel}(s_\varphi X,s_\varphi Y)=\operatorname{rel}(X,Y)$, $s_tX\le X$ and $\operatorname{rel}(o_q,s_to_q)=t$;
\item[(S2)] $S\mapsto S_q$ is monotone, $(S\wedge S')_q=S_q\wedge S'_q$, $\mathcal V_q=o_q$, $S_q\le o_q$, $S_q\wedge s_to_q=s_tS_q$ and $\operatorname{rel}(S_q,s_tS_q)=t\,\lambda(S)$;
\item[(S3)] $\operatorname{rel}\bigl((S\vee S')_q,S_q\vee S'_q\bigr)=D_q(S,S')$, with $D_q$ as in Definition~\ref{def:localstr}.
\end{enumerate}
Let $\mathfrak B^{\rm f}=\{X\in\mathfrak B:\operatorname{rel}(X,o_q)<\infty,\ \operatorname{rel}(o_q,X)<\infty\}$ and $\lambda_q(X)=\operatorname{rel}(X,o_q)-\operatorname{rel}(o_q,X)$ for $X\in\mathfrak B^{\rm f}$. For $n,n'\in\mathfrak B$ and $r\ge0$ put
\[
 E_{n,n'}(r)=\operatorname{rel}(n,s_{-r}n')+\operatorname{rel}(n',s_{-r}n),\qquad \operatorname{dist}(n,n')=\Bigl(2\int_0^\infty E_{n,n'}(r)\,dr\Bigr)^{1/2}\in[0,\infty].
\]
The \emph{building} is $X_q=\{n\in\mathfrak B^{\rm f}:\operatorname{dist}(n,o_q)<\infty\}$, with origin $o_q$, metric $\operatorname{dist}$ and level $\lambda_q$. For $S\in\mathfrak L$ and $n\in X_q$,
\[
 b(S_q;n)=\lim_{\varphi\to\infty}\bigl(\varphi\,\lambda(S)-\operatorname{rel}(s_{-\varphi}S_q,n)\bigr).
\]
\end{definition}

\begin{lemma}[Rules]\label{bt:lem:rules}
Let a building structure at $q$ be given. For $X,Y,Z\in\mathfrak B$, $\operatorname{rel}(X,Y)$ is nonincreasing in $Y$ and nondecreasing in $X$, and $\operatorname{rel}(X,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z)$. $\mathfrak B^{\rm f}$ is a sublattice, on which $\operatorname{rel}(X,Y)=\lambda_q(X\vee Y)-\lambda_q(Y)=\lambda_q(X)-\lambda_q(X\wedge Y)$, and $\operatorname{rel}(X,Y)=\lambda_q(X)-\lambda_q(Y)$ if $Y\le X$; $\lambda_q$ is modular and strictly monotone on $\mathfrak B^{\rm f}$.

Moreover $s_\varphi\mathfrak B^{\rm f}=\mathfrak B^{\rm f}$, $\lambda_q(s_\varphi X)=\lambda_q(X)-\varphi$ $(X\in\mathfrak B^{\rm f})$, and $r\mapsto s_{-r}n$ is nondecreasing.
\end{lemma}

\begin{proof}
By (S0), $\operatorname{rel}(X,Y)$ is nonincreasing in $Y$ (as in \eqref{c0:eq:relmono}) and nondecreasing in $X$ (if $X\le X'$, then $\operatorname{rel}(X'\vee Y,Y)=\operatorname{rel}(X'\vee Y,X\vee Y)+\operatorname{rel}(X\vee Y,Y)$), and
\[
 \operatorname{rel}(X,Z)\le\operatorname{rel}(X\vee Y\vee Z,Z)=\operatorname{rel}(X,Y\vee Z)+\operatorname{rel}(Y,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z).
\]
For $X,Y\in\mathfrak B^{\rm f}$ with $Y\le X$, the chains $Y\wedge o_q\le X\wedge o_q\le X$, $Y\wedge o_q\le Y\le X$ and $Y\wedge o_q\le X\wedge o_q\le o_q$ give $\operatorname{rel}(X,Y)=\lambda_q(X)-\lambda_q(Y)$, with finite terms. With the triangle inequality, $\mathfrak B^{\rm f}$ is a sublattice, and on it $\operatorname{rel}(X,Y)=\lambda_q(X\vee Y)-\lambda_q(Y)=\lambda_q(X)-\lambda_q(X\wedge Y)$; so $\lambda_q$ is modular and strictly monotone on $\mathfrak B^{\rm f}$.

By (S1), $s_\varphi\mathfrak B^{\rm f}=\mathfrak B^{\rm f}$, $\lambda_q(s_\varphi o_q)=-\varphi$, and $\lambda_q(s_\varphi X)-\lambda_q(s_\varphi o_q)=\operatorname{rel}(s_\varphi X,s_\varphi o_q)-\operatorname{rel}(s_\varphi o_q,s_\varphi X)=\lambda_q(X)$, i.e.\ $\lambda_q(s_\varphi X)=\lambda_q(X)-\varphi$. By (S1), $r\mapsto s_{-r}n$ is nondecreasing.
\end{proof}

In the finite-dimensional model, $\mathfrak B$ consists of the periodic chains of lattices of $\mathcal V\otimes\Q_q$, $s_\varphi$ is the shift of the chain, and $X_q$ is the space of norms of \S\ref{bt:sss:model}. Below, a building structure is constructed from the integral objects at $q$ of the rational model.

The action of $\mathcal G$ and the integral structure at $q$ used below are (GQ) and (GZ) of Proposition~\ref{c0:prop:model}.

\begin{definition}\label{bt:def:chains}
With the data of Definition~\ref{c0:def:char0data}, write $\operatorname{loc}=\operatorname{loc}_q$,
\[
 O=\operatorname{loc}(W_F)=\operatorname{loc}_q(W_\Q)^{\oplus d}\in\mathcal C_q([d]),
\]
and $q^m=\operatorname{sh}_m$ $(m\in\Z)$ for the bijections of $\mathcal C_q([d])$ in (GZ); for $m\ge0$, $q^mA$ is the image of $A$ under multiplication by $q^m$, since by (GZ) $\operatorname{sh}_m=\operatorname{sh}_1^m$ and $\operatorname{sh}_1A=qA\in\mathcal C_q([d])$. A \emph{chain} is a family $X=(X_r)_{r\in\R}$ in $\mathcal C_q([d])$ with
\[
 X_r\supseteq X_{r'}\ (r\le r'),\qquad X_{r+1}=qX_r,\qquad \operatorname{rel}_q(X_0,X_1)<\infty,\qquad X_c=\bigwedge_jX_{c-1/j}\ (c\in\R),
\]
where $\bigwedge_j$ is the greatest lower bound in $\mathcal D_q([d])$ for inclusion. A chain is a \emph{step chain} if there are reals $r_0<r_1<\dots<r_m=r_0+1$ such that $X$ is constant on each $(r_{i-1},r_i]$. Let $\mathfrak B$ be the set of chains, with $X\le Y$ if $X_r\subseteq Y_r$ for all $r$, $(X\vee Y)_r=X_r+Y_r$, $(X\wedge Y)_r=X_r\cap Y_r$, $(s_\varphi X)_r=X_{r+\varphi}$,
\[
 \operatorname{rel}(X,Y)=\frac1d\int_0^1\operatorname{rel}_q(X_r,Y_r)\,dr,\qquad (S_q)_r=q^{\lceil r\rceil}\operatorname{loc}(S)\ \ (S\in\mathfrak L),\qquad o_q=(q^{\lceil r\rceil}O)_r,
\]
and let $h\in\mathcal G$ act by $(hX)_r=h_{q,[d]}X_r$.
\end{definition}

\begin{lemma}\label{bt:lem:chainrel}
In the situation of Definition~\ref{bt:def:chains}, let $A,B\in\mathcal C_q([d])$, $m\in\Z$, $S'\subseteq S$ in $\mathfrak L$ and $k\ge0$.
\begin{enumerate}
\item $q^m$ is a lattice automorphism of $\mathcal C_q([d])$ and $\operatorname{rel}_q(q^mA,q^mB)=\operatorname{rel}_q(A,B)$.
\item $q\operatorname{loc}(S)\subseteq\operatorname{loc}(S)$, $\operatorname{loc}(S')\cap q^k\operatorname{loc}(S)=q^k\operatorname{loc}(S')$, and $\frac1d\operatorname{rel}_q(\operatorname{loc}S,q^k\operatorname{loc}S)=k\lambda(S)$.
\item Let $\mathcal V=S_1\supseteq S_2\supseteq\dots\supseteq S_K$ in $\mathfrak L$, $S_{K+1}=0$, $\Delta_k=\lambda(S_k)-\lambda(S_{k+1})$, integers $n_1\ge n_2\ge\dots\ge n_K$ and $M=\sum_kq^{n_k}\operatorname{loc}(S_k)$. Then for every $N\in\Z$
\[
 \frac1d\operatorname{rel}_q(M,q^NO)=\sum_k(N-n_k)_+\Delta_k,\qquad \frac1d\operatorname{rel}_q(q^NO,M)=\sum_k(n_k-N)_+\Delta_k .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (GZ), $q^m$ is a bijection of $\mathcal C_q([d])$ with inverse $q^{-m}$, preserving inclusion and $\operatorname{rel}_q$; as $\mathcal C_q([d])$ is closed under $+$ and $\cap$, it preserves $+$ and $\cap$.

(2) By (RM2) with $t=q1_{[d]}$ and $qS=S$, $q\operatorname{loc}(S)\subseteq\operatorname{loc}(S)$; so
\[
 q^k\operatorname{loc}(S')\subseteq\operatorname{loc}(S')\cap q^k\operatorname{loc}(S).
\]
Conversely, if $q^kx\in\operatorname{loc}(S')$ with $x\in\operatorname{loc}(S)$, then by (RM2) with $t=q^k1_{[d]}$ and $t^{-1}S'=S'$,
\[
 x\in\operatorname{loc}(S)\cap t^{-1}\operatorname{loc}(S')=\operatorname{loc}(S\cap S')=\operatorname{loc}(S').
\]
The last assertion is the scalar length formula of (RM2), with $\lambda_\Q=d\lambda_F$.

(3) First let $N\ge n_1$ and write $A_k=\operatorname{loc}(S_k)$, $M_j=\sum_{k\ge j}q^{n_k}A_k$. We show $\frac1d\operatorname{rel}_q(M_j,q^NA_j)=\sum_{k\ge j}(N-n_k)\Delta_k$ for $N\ge n_j$ by descending induction on $j$; for $j=K$ it is (1), (2). For $j<K$, $M_{j+1}\subseteq q^{n_K}A_{j+1}$, and by (1), (2), $q^{n_K}A_{j+1}\cap q^{n_j}A_j=q^{n_K}(A_{j+1}\cap q^{n_j-n_K}A_j)=q^{n_j}A_{j+1}$; so $M_{j+1}\cap q^{n_j}A_j=M_{j+1}\cap q^{n_j}A_{j+1}$. By (C3)--(C5),
\[
 \operatorname{rel}_q(M_j,q^NA_j)=\operatorname{rel}_q(M_{j+1},q^{n_j}A_j)+\operatorname{rel}_q(q^{n_j}A_j,q^NA_j)=\operatorname{rel}_q(M_{j+1},q^{n_j}A_{j+1})+(N-n_j)\,d\lambda(S_j),
\]
and by the induction hypothesis for $j+1$, applied with $N=n_j\ge n_{j+1}$, the first term is $d\sum_{k>j}(n_j-n_k)\Delta_k$. As $\lambda(S_j)=\sum_{k\ge j}\Delta_k$, the sum is $d\sum_{k\ge j}(N-n_k)\Delta_k$. For general $N$, $M+q^NO=\sum_kq^{\min(n_k,N)}A_k$ (the terms with $n_k>N$ lie in $q^NO$), with nonincreasing exponents; by (C5), $\operatorname{rel}_q(M,q^NO)=\operatorname{rel}_q(M+q^NO,q^NO)$, which gives the first formula. For $N'\ge\max(n_1,N)$, $q^{N'}O\subseteq M\subseteq M+q^NO$, and by (C5), (C4),
\[
 \begin{aligned}
 \operatorname{rel}_q(q^NO,M)&=\operatorname{rel}_q(M+q^NO,M)=\operatorname{rel}_q(M+q^NO,q^{N'}O)-\operatorname{rel}_q(M,q^{N'}O)\\
 &=d\sum_k\bigl((N'-\min(n_k,N))-(N'-n_k)\bigr)\Delta_k .
\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}\label{bt:prop:chains}
The set $\mathfrak B$ with $\operatorname{rel}$, $o_q$, $S\mapsto S_q$ and $s_\varphi$ of Definition~\ref{bt:def:chains} is a building structure at $q$, with $D_q=D^F_q$ in (S3). Every $h\in\mathcal G$ acts on $\mathfrak B$ by a lattice automorphism with $\operatorname{rel}(hX,hY)=\operatorname{rel}(X,Y)$, $ho_q=o_q$, $hs_\varphi=s_\varphi h$ and $(hS)_q=h(S_q)$ $(S\in\mathfrak L)$.
\end{proposition}

\begin{proof}
\emph{Rules in $\mathcal D_q([d])$.} By (C2)--(C5), as in the proof of Lemma~\ref{bt:lem:rules} with (C3), (C4) and (C5) for $t=1$ ($\operatorname{rel}_q(A+B,B)=\operatorname{rel}_q(A,B)$) in place of (S0), and with $+$, $\cap$ in place of $\vee$, $\wedge$ (by (C1)), $\operatorname{rel}_q$ is nonincreasing in the second and nondecreasing in the first argument and satisfies the triangle inequality; and for $A,B,C\in\mathcal D_q([d])$
\begin{equation}\label{bt:eq:relsub}
 \operatorname{rel}_q(A,B\cap C)\le\operatorname{rel}_q(A,B)+\operatorname{rel}_q(A,C),\qquad \operatorname{rel}_q(A+B,C)\le\operatorname{rel}_q(A,C)+\operatorname{rel}_q(B,C),
\end{equation}
as $\operatorname{rel}_q(A,B\cap C)=\operatorname{rel}_q(A,A\cap B)+\operatorname{rel}_q(A\cap B,A\cap B\cap C)$ and $\operatorname{rel}_q(A+B,C)=\operatorname{rel}_q(A+B+C,B+C)+\operatorname{rel}_q(B+C,C)=\operatorname{rel}_q(A,B+C)+\operatorname{rel}_q(B,C)$.

By (C6), a decreasing sequence $(A_j)$ with $\sup_j\operatorname{rel}_q(A_0,A_j)<\infty$ has a greatest lower bound $A$ with $\operatorname{rel}_q(A_j,A)\to0$ (if $C\subseteq A_j$ for all $j$, then $\operatorname{rel}_q(C,A)\le\operatorname{rel}_q(A_j,A)\to0$), and an increasing sequence $(A_j)$ with $\sup_j\operatorname{rel}_q(A_j,A_0)<\infty$ has a least upper bound $A$ with $\operatorname{rel}_q(A,A_j)\to0$.

If the $A_j$ lie in $\mathcal C_q([d])$, so does $A$, by (GZ); then $A$ is also the bound in $\mathcal C_q([d])$, and by Lemma~\ref{bt:lem:chainrel}(1), $q^m$ preserves these bounds. For a chain $X$ and $c-1\le r\le c$, $X_c\subseteq X_r\subseteq X_{c-1}$ and
\[
 \operatorname{rel}_q(X_{c-1},X_r)\le\operatorname{rel}_q(X_{c-1},X_c)=\operatorname{rel}_q(X_0,X_1).
\]
Indeed, for $m=\lfloor c\rfloor$ we have
\[
 X_{c-1}\supseteq X_m\supseteq X_c\supseteq X_{m+1},\qquad
 \operatorname{rel}_q(X_c,X_{m+1})=\operatorname{rel}_q(qX_{c-1},qX_m)=\operatorname{rel}_q(X_{c-1},X_m)
\]
by Lemma~\ref{bt:lem:chainrel}(1). Thus (C4) gives
\begin{align*}
 \operatorname{rel}_q(X_{c-1},X_c)
 &=\operatorname{rel}_q(X_{c-1},X_m)+\operatorname{rel}_q(X_m,X_c)\\
 &=\operatorname{rel}_q(X_m,X_c)+\operatorname{rel}_q(X_c,X_{m+1})\\
 &=\operatorname{rel}_q(X_m,X_{m+1})=\operatorname{rel}_q(X_0,X_1).
\end{align*}
The greatest lower bound in the definition therefore exists.

\emph{Lattice.} Let $X,Y\in\mathfrak B$. Meets: $X_r\cap Y_r$ is decreasing, $q(X_r\cap Y_r)=qX_r\cap qY_r$, $\bigwedge_j(X_{c-1/j}\cap Y_{c-1/j})=X_c\cap Y_c$ (the two sides have the same lower bounds), and $\operatorname{rel}_q(X_0\cap Y_0,X_1\cap Y_1)\le\operatorname{rel}_q(X_0,X_1)+\operatorname{rel}_q(Y_0,Y_1)$ by \eqref{bt:eq:relsub}.

Joins: $X_r+Y_r$ is decreasing, $q(X_r+Y_r)=qX_r+qY_r$, $\operatorname{rel}_q(X_0+Y_0,X_1+Y_1)\le\operatorname{rel}_q(X_0,X_1)+\operatorname{rel}_q(Y_0,Y_1)$ by \eqref{bt:eq:relsub}, and $D=\bigwedge_j(X_{c-1/j}+Y_{c-1/j})\supseteq X_c+Y_c$ with
\[
 \operatorname{rel}_q(D,X_c+Y_c)\le\operatorname{rel}_q(X_{c-1/j},X_c)+\operatorname{rel}_q(Y_{c-1/j},Y_c)\longrightarrow0 ,
\]
so $D=X_c+Y_c$. Hence $\mathfrak B$ is a lattice, the step chains form a sublattice, and $s_\varphi$ is a lattice automorphism with $s_\varphi s_\psi=s_{\varphi+\psi}$. For $0\le r\le1$, $X_0\supseteq X_r\supseteq X_r\cap Y_r$, so by (C4) $\operatorname{rel}_q(X_r,Y_r)=\operatorname{rel}_q(X_0,X_r\cap Y_r)-\operatorname{rel}_q(X_0,X_r)$, the difference of a nondecreasing $[0,\infty]$-valued and a nondecreasing finite function.

So the integrand of $\operatorname{rel}(X,Y)$ is measurable, and it has period $1$ by Lemma~\ref{bt:lem:chainrel}(1); hence
\[
 \operatorname{rel}(s_\varphi X,s_\varphi Y)=\frac1d\int_\varphi^{\varphi+1}\operatorname{rel}_q(X_r,Y_r)\,dr=\operatorname{rel}(X,Y).
\]

(S0) The identities hold pointwise by (C3), (C4) and (C5) with $t=1$, and integrate. If $\operatorname{rel}(X,Y)=0$, then $X_r\subseteq Y_r$ for almost every $r$ by (C2); for $c\in\R$ choose such $r_j<c$ with $r_j\uparrow c$; then $X_c\subseteq X_{r_j}\subseteq Y_{r_j}$, so $X_c\subseteq\bigwedge_jY_{r_j}=Y_c$. Hence $X\le Y$.

(S1) $s_tX\le X$ for $t\ge0$ as $X$ is decreasing. By Lemma~\ref{bt:lem:chainrel}(1), (2) with $\lambda(\mathcal V)=1$, $\frac1d\operatorname{rel}_q(q^aO,q^bO)=b-a$ for $b\ge a$; and $\int_0^1(\lceil r+t\rceil-\lceil r\rceil)\,dr=t$. So $\operatorname{rel}(o_q,s_to_q)=t$.

(S2) $S\mapsto S_q$ is monotone, as $\operatorname{loc}$ is, and $S_q\in\mathfrak B$ by Lemma~\ref{bt:lem:chainrel}(2). By (RM2) with $t=1$, $\operatorname{loc}(S\cap S')=\operatorname{loc}(S)\cap\operatorname{loc}(S')$, so $(S\wedge S')_q=S_q\wedge S'_q$ by Lemma~\ref{bt:lem:chainrel}(1). $\mathcal V_q=o_q$ by definition, and $S_q\le o_q$. For $t\ge0$ let $k=\lceil r+t\rceil-\lceil r\rceil\ge0$; by Lemma~\ref{bt:lem:chainrel}(1), (2),
\[
\begin{gathered}
 q^{\lceil r\rceil}\operatorname{loc}(S)\cap q^{\lceil r+t\rceil}O=q^{\lceil r\rceil}\bigl(\operatorname{loc}(S)\cap q^kO\bigr)=q^{\lceil r+t\rceil}\operatorname{loc}(S),\\
 \tfrac1d\operatorname{rel}_q\bigl(q^{\lceil r\rceil}\operatorname{loc}S,q^{\lceil r+t\rceil}\operatorname{loc}S\bigr)=k\lambda(S),
\end{gathered}
\]
so $S_q\wedge s_to_q=s_tS_q$ and $\operatorname{rel}(S_q,s_tS_q)=t\lambda(S)$.

(S3) $(S_q\vee S'_q)_r=q^{\lceil r\rceil}(\operatorname{loc}S+\operatorname{loc}S')$, so by Lemma~\ref{bt:lem:chainrel}(1) the integrand of $\operatorname{rel}((S\vee S')_q,S_q\vee S'_q)$ is the constant $\frac1d\operatorname{rel}_q(\operatorname{loc}(S+S'),\operatorname{loc}S+\operatorname{loc}S')=D^F_q(S,S')$ (Definition~\ref{c0:def:nfmodel}(3)).

The action: by (GZ), $h_{q,[d]}$ is a lattice automorphism of $\mathcal C_q([d])$ preserving $\operatorname{rel}_q$ and commuting with $q^m$, hence preserving the bounds above, so it maps chains to chains and commutes with $s_\varphi$; $\operatorname{rel}(hX,hY)=\operatorname{rel}(X,Y)$; $hO=\operatorname{loc}(h_{[d]}W_F)=O$, so $ho_q=o_q$; and $h_{q,[d]}\operatorname{loc}(S)=\operatorname{loc}(h_{[d]}S)=\operatorname{loc}(hS)$ gives $(hS)_q=h(S_q)$.
\end{proof}

By Proposition~\ref{c0:prop:model}(2), $D^F_q=D_q$ is the defect of Proposition~\ref{inp:engchar0} at $q$. Below, $X_q$, $\operatorname{dist}$, $\lambda_q$ and $b$ are those of Definition~\ref{bt:def:bmod} for this building structure.

\begin{proposition}\label{bt:prop:building}
Assume (E0) of Proposition~\ref{inp:engchar0}. Then $\operatorname{dist}$ is a metric on $X_q$, the limit $b(S_q;n)$ exists for $S\in\mathfrak L$ and $n\in X_q$, $\mathcal G$ acts on $X_q$ by restriction of the action of Proposition~\ref{bt:prop:chains}, and Proposition~\ref{bt:inp:building} holds.
\end{proposition}

\begin{proof}
\emph{Step 0: rules.} We use Lemma~\ref{bt:lem:rules}.

\emph{Step 1: the metric.} For $r,r'\ge0$, by Step 0 and (S1), $\operatorname{rel}(n,s_{-r-r'}n'')\le\operatorname{rel}(n,s_{-r}n')+\operatorname{rel}(n',s_{-r'}n'')$, so $E_{n,n''}(r+r')\le E_{n,n'}(r)+E_{n',n''}(r')$, and the computation in the proof of Lemma~\ref{rp:lem:metric}(3) gives $\operatorname{dist}(n,n'')\le\operatorname{dist}(n,n')+\operatorname{dist}(n',n'')$.

Hence $\operatorname{dist}<\infty$ on $X_q$. Symmetry is clear, and $E_{n,n}=0$ as $n\le s_{-r}n$. If $\operatorname{dist}(n,n')=0$, then $E_{n,n'}(r)=0$ for $r>0$, as $E_{n,n'}$ is nonincreasing; so $\operatorname{rel}(n,n')\le\operatorname{rel}(s_{-r}n',n')=r$ for all $r>0$, i.e.\ $n\le n'$; likewise $n'\le n$. For $n,n'\in X_q$ the nonincreasing integrable functions give
\begin{equation}\label{bt:eq:tails}
 \operatorname{rel}(n,s_{-r}n')=\operatorname{rel}(s_rn,n')\longrightarrow0\qquad(r\to\infty).
\end{equation}

\emph{Step 2: the index.} Let $S\in\mathfrak L$, $P=S_q$, $\kappa=\lambda(S)$, $n\in X_q$ and $\beta_n(\varphi)=\varphi\kappa-\operatorname{rel}(s_{-\varphi}P,n)$; the last term is at most $\operatorname{rel}(s_{-\varphi}P,s_{-\varphi}o_q)+\operatorname{rel}(s_{-\varphi}o_q,n)<\infty$, as $P\le o_q$. For $t\ge0$ put $A=s_{-\varphi-t}P\ge B=s_{-\varphi}P$; by (S1), (S2),
\[
 \operatorname{rel}(A,B)=\operatorname{rel}(P,s_tP)=t\kappa,
\]
and by (S0)
\[
 \operatorname{rel}(A,n)=\operatorname{rel}(A,A\wedge n)\le\operatorname{rel}(A,B\wedge n)=t\kappa+\operatorname{rel}(B,n),
\]
so $\beta_n$ is nondecreasing. By (S2), $s_{-u}P\wedge o_q=s_{-u}(P\wedge s_uo_q)=P$ for $u\ge0$, so
\[
 \operatorname{rel}(s_{-u}P,o_q)=\operatorname{rel}(s_{-u}P,P)=u\kappa,
\]
and for $\varphi\ge0$
\[
 \varphi\kappa=\operatorname{rel}(s_{-\varphi}P,o_q)\le\operatorname{rel}(s_{-\varphi}P,n)+\operatorname{rel}(n,o_q),\qquad\text{i.e.}\quad \beta_n(\varphi)\le\operatorname{rel}(n,o_q).
\]
Hence $b(S_q;n)=\lim\beta_n(\varphi)=\sup_\varphi\beta_n(\varphi)$ exists. For $n,n'\in X_q$ and $r\in\R$, by Step 0 and (S1), $\operatorname{rel}(s_{-\varphi}P,n')\le\operatorname{rel}(s_{-\varphi-r}P,n)+\operatorname{rel}(s_rn,n')$, i.e.\ $\beta_{n'}(\varphi)\ge\beta_n(\varphi+r)-r\kappa-\operatorname{rel}(s_rn,n')$; letting $\varphi\to\infty$,
\begin{equation}\label{bt:eq:bconj}
 b(S_q;n)-b(S_q;n')\le\operatorname{rel}(s_rn,n')+r\,\lambda(S)\qquad(r\in\R).
\end{equation}

\emph{Step 3: (X1).} By (S2) with $\lambda(0)=0$,
\[
 \operatorname{rel}(0_q,s_to_q)=\operatorname{rel}(0_q,s_t0_q)=0,
\]
so $0_q\le s_to_q$ for $t\ge0$. For $\varphi\ge0$ and $u\ge-\varphi$ this gives $s_{-\varphi}0_q\le s_uo_q$, so $0\le\operatorname{rel}(s_{-\varphi}0_q,n)\le\operatorname{rel}(s_uo_q,n)\to0$ $(u\to\infty)$ by \eqref{bt:eq:tails}; hence $b(0_q;n)=0$. By (S2), $\mathcal V_q=o_q$, and by Step 0, for $\varphi\ge0$,
\[
 \operatorname{rel}(s_{-\varphi}o_q,n)=\lambda_q(s_{-\varphi}o_q\vee n)-\lambda_q(n)=\varphi+\operatorname{rel}(n,s_{-\varphi}o_q)-\lambda_q(n),
\]
so $\beta_n(\varphi)=\lambda_q(n)-\operatorname{rel}(n,s_{-\varphi}o_q)\to\lambda_q(n)$ by \eqref{bt:eq:tails}: $b(\mathcal V_q;n)=\lambda_q(n)$.

\emph{Step 4: (X3).} Fix $\varphi\ge0$ and put $X=s_{-\varphi}S_q$, $X'=s_{-\varphi}S'_q$, $Y=s_{-\varphi}(S\vee S')_q$. By (S2), $s_{-\varphi}(S\wedge S')_q=X\wedge X'$, $Y\ge X\vee X'$, and $X,X',Y\le s_{-\varphi}o_q$. By Step 0, (S1) and (S3), $\operatorname{rel}(Y,n)\le\operatorname{rel}(Y,X\vee X')+\operatorname{rel}(X\vee X',n)=D_q(S,S')+\operatorname{rel}(X\vee X',n)$.

For $Z\le s_{-\varphi}o_q$, $Z\vee n\in\mathfrak B^{\rm f}$ and $\operatorname{rel}(Z,n)=\lambda_q(Z\vee n)-\lambda_q(n)$; as $(X\wedge X')\vee n\le(X\vee n)\wedge(X'\vee n)$, modularity of $\lambda_q$ on $\mathfrak B^{\rm f}$ gives
\[
 \operatorname{rel}(X\vee X',n)+\operatorname{rel}(X\wedge X',n)\le\operatorname{rel}(X,n)+\operatorname{rel}(X',n).
\]
With $\lambda(S\vee S')+\lambda(S\wedge S')=\lambda(S)+\lambda(S')$ \eqref{bt:eq:lambda}, the values of $\beta_n(\varphi)$ for $S,S',S\vee S',S\wedge S'$ satisfy the inequality (X3); let $\varphi\to\infty$.

\emph{Step 5: (G) and (X4).} Let $h\in\mathcal G$ and write $h$ for $h_\iota$. By Definition~\ref{c0:def:filtered}(3) and (GQ), $h$ is a lattice automorphism of each $\mathcal D_\Q(\iota)$ preserving $\lambda_\Q$, with inverse $h^{-1}$, and commutes with images and preimages by rational matrices.

For $S\in\mathcal D_F(\iota)$ and $a\in\OO_F$, $(a1_\iota)^\flat hS=h((a1_\iota)^\flat S)\subseteq hS$; so $h$ permutes $\mathcal D_F(\iota)$, preserves $\lambda_F=d^{-1}\lambda_\Q$ and commutes with $t^\flat$ for $t$ over $F$.

For $T\in\mathcal D_\Q(\kappa)$ let $T^{\oplus d}\in\mathcal D_F(\kappa)$ be the set of $x\in W_\Q^{\kappa\times[d]}$ with $(x_{k,j})_k\in T$ for all $j$. Then $(T\cap T')^{\oplus d}=T^{\oplus d}\cap T'^{\oplus d}$, $(T+T')^{\oplus d}=T^{\oplus d}+T'^{\oplus d}$, $(tT)^{\oplus d}=t^\flat T^{\oplus d}$ and $(t^{-1}T)^{\oplus d}=(t^\flat)^{-1}T^{\oplus d}$ for rational $t$, so the family $\mathcal F(\kappa)=\{T\in\mathrm{St}_\Q(\kappa):T^{\oplus d}\in\mathrm{St}_F(\kappa)\}$ satisfies: $0\in\mathcal F(\kappa)$, as $0^{\oplus d}=0$; $\mathcal U_\Q\subseteq\mathcal F(\{1\})$, as $U^{\oplus d}\in\mathrm{St}_F(\{1\})$ by Definition~\ref{c0:def:nfmodel}(2); and for $T,T'\in\mathcal F(\kappa)$, $T''\in\mathcal F(\kappa')$ and rational $t\in\Q^{\kappa'\times\kappa}$,
\[
 (T\cap T')^{\oplus d},\ (T+T')^{\oplus d},\ (tT)^{\oplus d}=t^\flat T^{\oplus d},\ (t^{-1}T'')^{\oplus d}=(t^\flat)^{-1}T''^{\oplus d}\in\mathrm{St}_F ,
\]
since $\mathrm{St}_F$ is closed under $\cap$, $+$ and images and preimages by the matrix $t$ over $F$. By the minimality in Definition~\ref{c0:def:ratmodel}(RM1), $\mathcal F=\mathrm{St}_\Q$, i.e.\ $T^{\oplus d}\in\mathrm{St}_F(\kappa)$ for $T\in\mathrm{St}_\Q(\kappa)$. As $U^{\oplus d}=\sum_j\iota_jU$ for the coordinate inclusions $\iota_j$, $h(U^{\oplus d})=(hU)^{\oplus d}\in\mathrm{St}_F(\{1\})$ for $U\in\mathcal U_\Q$ by (GQ).

The family of $S\in\mathrm{St}_F(\iota)$ with $hS\in\mathrm{St}_F(\iota)$ for all $h$ contains $0$ and these generators and is closed under $\cap$, $+$ and images and preimages by matrices over $F$; so $h\,\mathrm{St}_F=\mathrm{St}_F$. For $S\in\mathrm{St}_F(\iota)$ and $c=1_\iota\otimes C$, $hS\oplus hS=h(S\oplus S)$ and $c\,h(\cdot)=h(c\,\cdot)$, so by Definition~\ref{c0:def:nfmodel}(5), Lemma~\ref{c0:lem:nfmodel}(2) and (GQ),
\[
 \deg_F(hS)=\frac{\deg_\Q\bigl(h\,c(S\oplus S)\bigr)}{2d}=\frac{\deg_\Q\bigl(c(S\oplus S)\bigr)}{2d}=\deg_FS .
\]
By Proposition~\ref{c0:prop:model}(2) this is (G). For (X4): by Proposition~\ref{bt:prop:chains}, $\operatorname{rel}(hX,o_q)=\operatorname{rel}(X,o_q)$ and $\operatorname{rel}(o_q,hX)=\operatorname{rel}(o_q,X)$, so $h\mathfrak B^{\rm f}=\mathfrak B^{\rm f}$ and $\lambda_q(hn)=\lambda_q(n)$; as $h$ commutes with $s_\varphi$, $E_{hn,hn'}=E_{n,n'}$, so
\[
 hX_q=X_q,\qquad \operatorname{dist}(hn,hn')=\operatorname{dist}(n,n').
\]
With $(hS)_q=h(S_q)$ and $\lambda(hS)=\lambda(S)$, the functions $\beta$ for $(hS,hn)$ and $(S,n)$ coincide, so $b((hS)_q;hn)=b(S_q;n)$.

\emph{Step 6: (X2).} Let $n,n'\in X_q$ with $\lambda_q(n)=\lambda_q(n')$ and $H(r)=\operatorname{rel}(s_rn,n')$ $(r\in\R)$. By Step 0, $\lambda_q(s_rn)=\lambda_q(n')-r$, so
\[
 H(r)+r=\lambda_q(s_rn\vee n')-\lambda_q(s_rn)=\operatorname{rel}(n',s_rn),\qquad E_{n,n'}(r)=H(r)+H(-r)-r\quad(r\ge0).
\]
Hence $H\ge0$, $H(r)+r\ge0$, $H(r)\to0$ $(r\to\infty)$ and $H(r)+r\to0$ $(r\to-\infty)$ by \eqref{bt:eq:tails}. Put $F(u)=\inf_{r\in\R}(H(r)+ru)$ for $u\in[0,1]$. Then $F=\inf_r\bigl((1-u)H(r)+u(H(r)+r)\bigr)\ge0$ is concave and upper semicontinuous with $F(0)=F(1)=0$, hence continuous and absolutely continuous: $F(u)=\int_0^uf$ with $f$ nonincreasing and $\int_0^1f=0$. By \eqref{bt:eq:bconj}, $b(S_q;n)-b(S_q;n')\le F(\lambda(S))$. For $r\in\R$, as $f-r$ is nonincreasing,
\[
 \int_0^1(f-r)_+=\sup_u\bigl(F(u)-ru\bigr)\le H(r),\qquad \int_0^1(r-f)_+=\int_0^1(f-r)_++r\le H(r)+r .
\]
As $\int_0^\infty(a-r)_+dr=a_+^2/2$, integrating over $r\ge0$ (the second inequality at $-r$) gives
\begin{equation}\label{bt:eq:fL2}
 \int_0^1f^2\le2\int_0^\infty\bigl(H(r)+H(-r)-r\bigr)dr=\operatorname{dist}(n,n')^2 .
\end{equation}
Let $y\in\mathfrak F$ be simple, $G(\beta)=\lambda(y_{\ge\beta})$ and $Q_y(v)=\sup\{\beta:G(\beta)>v\}$ $(0<v<1)$; under Lebesgue measure on $(0,1)$, $Q_y$ has the law $\operatorname{law}(y)$. Since $F(G)=\int_0^1[v<G]f(v)\,dv=-\int_0^1[v\ge G]f(v)\,dv$ and, for almost every $v$, $v<G(\beta)\iff\beta\le Q_y(v)$, Fubini's theorem, applied with the first form for $\beta\ge0$ and the second for $\beta<0$, gives
\[
 \int_\R F(G(\beta))\,d\beta=\int_0^1f(v)Q_y(v)\,dv=\int_0^1f(v)\bigl(Q_y(v)-\operatorname m(y)\bigr)dv\le\|f\|_2\,\|\bar y\|\le\operatorname{dist}(n,n')\,\|\bar y\| ,
\]
by $\int f=0$, the Cauchy--Schwarz inequality, Lemma~\ref{rp:lem:metric}(5) and \eqref{bt:eq:fL2}. Hence $\int_\R\bigl(b((y_{\ge\beta})_q;n)-b((y_{\ge\beta})_q;n')\bigr)d\beta\le\operatorname{dist}(n,n')\|\bar y\|$, and exchanging $n,n'$ gives (X2).
\end{proof}

\subsection{Degrees and indices of filtrations, (F4), (B1) and (B2)}\label{bt:sss:B}
Using the notation of \S\ref{bt:sss:setting}, we define the degree and the index of a simple filtration and the twisted degrees, and prove (F4), (B1) and (B2).

\begin{definition}\label{bt:def:degfilt}
For a simple $y\in\mathfrak F$, $n\in X_q$ and $T\in\mathfrak L$ put
\[
 \begin{gathered}
 \deg y=-\int_\R\deg(y_{\ge\beta})\,d\beta,\qquad b(y;n)=\int_\R\Bigl(b\bigl((y_{\ge\beta})_q;n\bigr)-[\beta\le0]\,\lambda_q(n)\Bigr)d\beta,\\
 \Phi_n(T)=\deg T+\log q\cdot b(T_q;n),\qquad \tilde\Phi_n(y)=\deg y-\log q\cdot b(y;n).
 \end{gathered}
\]
\end{definition}

The integrands are step functions vanishing outside a bounded interval, by \eqref{bt:eq:degnorm} and (X1). This is the degree of a filtration in (i), (viii) and (Q2) of \S\ref{sssec:engproof}, and the left side of (Q2) is $-\tilde\Phi_{\Lambda_q}(y)$. In \cite{AAC}, $b(y;n)$ is the Busemann function of the ray of $\bar y$ in $X_q$; for simple $y$ and $\lambda_q(n)=0$ it is identified there with the integral of Definition~\ref{bt:def:degfilt}.

Definition~\ref{bt:def:degfilt} defines $b(y;n)$ for simple $y$ and all $n\in X_q$, and every occurrence of $b(y;\cdot)$ has a simple first argument: in Proposition~\ref{inp:qchar0}, (Q2) and (Q3) concern bounded or realized filtrations, which are simple by (viii), and (Q6)(a) concerns simple $v$; in Propositions~\ref{prop:liouvillebt} and~\ref{prop:degatom} the arguments are $x_r$, $x_r\boxplus k\mathbf 1_T$ and $\mathbf 1_T$; in \S\ref{ss:char0} the arguments of (N) and of the change of base point are assumed simple.

\begin{lemma}\label{bt:lem:bprops}
Let $y\in\mathfrak F$ be simple, $n,n'\in X_q$, $T\in\mathfrak L$, $c\in\R$ and $t\ge0$.
\begin{enumerate}
\item If $\lambda_q(n)=0$, then $b(y;n)=\int_\R b((y_{\ge\beta})_q;n)\,d\beta$.
\item $b(y+c;n)=b(y;n)+c\,\lambda_q(n)$ and $b(ty;n)=t\,b(y;n)$; $\deg(y+c)=\deg y$ and $\deg(ty)=t\deg y$.
\item (\emph{index}) $b(t\mathbf 1_T;n)=t\,b(T_q;n)$ and $\deg(t\mathbf 1_T)=-t\deg T$.
\item (\emph{Lipschitz}) If $\lambda_q(n)=\lambda_q(n')$, then $|b(y;n)-b(y;n')|\le\|\bar y\|\operatorname{dist}(n,n')$ and $|b(T_q;n)-b(T_q;n')|\le\operatorname{dist}(n,n')$.
\item If $h\in\mathcal G$, then $b(hy;hn)=b(y;n)$, and $\deg hy=\deg y$ if $y\in\mathfrak F^{\rm st}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is the definition. (2) Substituting $\beta=\beta'+c$,
\[
 b(y+c;n)=\int_\R\bigl(b((y_{\ge\beta'})_q;n)-[\beta'\le-c]\lambda_q(n)\bigr)d\beta'=b(y;n)+\lambda_q(n)\int_\R\bigl([\beta'\le0]-[\beta'\le-c]\bigr)d\beta' ;
\]
for $t>0$ substitute $\beta=t\beta'$; for $t=0$ the integrand of $b(0;n)$ is $\lambda_q(n)-\lambda_q(n)$ on $\beta\le0$ and $0$ on $\beta>0$, by (X1). For the degree, $(y+c)_{\ge\beta}=y_{\ge\beta-c}$ and $(ty)_{\ge\beta}=y_{\ge\beta/t}$ $(t>0)$ give
\[
\begin{aligned}
 &\deg(y+c)=-\int_\R\deg(y_{\ge\beta-c})\,d\beta=\deg y,\\
 &\deg(ty)=-\int_\R\deg(y_{\ge\beta/t})\,d\beta=-t\int_\R\deg(y_{\ge\beta'})\,d\beta'=t\deg y ;
\end{aligned}
\]
for $t=0$, $(0y)_{\ge\beta}\in\{\mathcal V,0\}$ and $\deg\mathcal V=\deg0=0$ by \eqref{bt:eq:degnorm}, so $\deg(0y)=0$. (3) By (2) take $t=1$: by (X1) and \eqref{bt:eq:degnorm} the integrands are $0$ for $\beta\le0$ and $\beta>1$, and $b(T_q;n)$, $-\deg T$ for $0<\beta\le1$. (4) The terms with $\lambda_q$ cancel, so the first claim is (X2); the second is the first for $y=\mathbf 1_T$, by (3) and $\|\bar{\mathbf 1}_T\|\le1$ (F1). (5) $(hy)_{\ge\beta}=h(y_{\ge\beta})$; apply (X4) and (G).
\end{proof}

Since $\deg\mathcal V=\deg0=0$, $b(\mathcal V_q;n)=\lambda_q(n)$ and $b(0_q;n)=0$, Lemma~\ref{bt:lem:bprops} gives, for $t\ge0$, $T\in\mathfrak L$ and simple $y\in\mathfrak F$:
\begin{equation}\label{bt:eq:ind}
 \tilde\Phi_n(t\mathbf 1_T)=-t\,\Phi_n(T),\qquad \tilde\Phi_n(y)=-\int_\R\Phi_n(y_{\ge\beta})\,d\beta\quad(\lambda_q(n)=0).
\end{equation}

\begin{proposition}[(F4), (B1)]\label{bt:prop:F4}
For $h\in\mathcal G$, $T\in\mathfrak L$, $y,y'\in\mathfrak F$ and $n,n'\in X_q$:
\begin{enumerate}
\item[(F4)] $\lambda(hT)=\lambda(T)$, $h\mathbf 1_T=\mathbf 1_{hT}$, $\langle hy,hy'\rangle=\langle y,y'\rangle$, $\operatorname m(hy)=\operatorname m(y)$, $\lambda_q(hn)=\lambda_q(n)$; for $T\in\mathfrak L^{\rm st}$, $hT\in\mathfrak L^{\rm st}$ and $\Phi_{hn}(hT)=\Phi_n(T)$; for simple $y\in\mathfrak F^{\rm st}$, $\tilde\Phi_{hn}(hy)=\tilde\Phi_n(y)$.
\item[(B1)] If $\lambda_q(n)=\lambda_q(n')$, then $|\Phi_n(T)-\Phi_{n'}(T)|\le\log q\cdot\operatorname{dist}(n,n')$.
\item[(B1$'$)] If $\lambda_q(n)=\lambda_q(n')$ and $y$ is simple, then $|\tilde\Phi_n(y)-\tilde\Phi_{n'}(y)|\le\log q\cdot\|\bar y\|\operatorname{dist}(n,n')$.
\end{enumerate}
\end{proposition}

\begin{proof}
(F4) $h\mathbf 1_T=\mathbf 1_{hT}$ by \eqref{bt:eq:actF}, as $h0=0$ and $h\mathcal V=\mathcal V$; $\nu_{hy,hy'}=\nu_{y,y'}$ (Lemma~\ref{bt:lem:joint}) gives the inner product and the mean. By (G), $\lambda(hT)=\lambda(T)$ and $hT\in\mathfrak L^{\rm st}$ for $T\in\mathfrak L^{\rm st}$; by (X4) of Proposition~\ref{bt:inp:building}, $\lambda_q(hn)=\lambda_q(n)$, and for $T\in\mathfrak L^{\rm st}$, by (G) and (X4),
\[
 \Phi_{hn}(hT)=\deg hT+\log q\cdot b((hT)_q;hn)=\deg T+\log q\cdot b(T_q;n)=\Phi_n(T);
\]
for simple $y\in\mathfrak F^{\rm st}$, $hy$ is simple with the same values, and Lemma~\ref{bt:lem:bprops}(5) gives $\tilde\Phi_{hn}(hy)=\deg hy-\log q\cdot b(hy;hn)=\deg y-\log q\cdot b(y;n)=\tilde\Phi_n(y)$. (B1) and (B1$'$): the degree terms cancel; apply Lemma~\ref{bt:lem:bprops}(4).
\end{proof}

\begin{proposition}[(B2)]\label{bt:prop:B2}
For $n\in X_q$ and $S,K\in\mathfrak L^{\rm st}$, with $\iota_0$ as in \eqref{eq:iotaDelta},
\[
 \Phi_n(S)+\Phi_n(K)+\sigma J\,\iota_0(S,K)\le\Phi_n(S\vee K)+\Phi_n(S\wedge K)+c_0\le\Phi_n(S\vee K)+\Phi_n(S\wedge K)+4 .
\]
In particular $\Phi_n(S)+\Phi_n(K)\le\Phi_n(S\vee K)+\Phi_n(S\wedge K)+4$.
\end{proposition}

\begin{proof}
By \eqref{eq:iotaDelta} and (Fin) of Proposition~\ref{inp:engchar0},
\[
 \sigma J\iota_0(S,K)=\sum_\ell\log\ell\cdot D_\ell(S,K)-\log q\cdot D_q(S,K).
\]
Add (Deg) of Proposition~\ref{inp:engchar0} and $\log q$ times (X3) of Proposition~\ref{bt:inp:building}; $c_0\le4$ since $c_0+c_1\le4$ and $c_1\ge0$. The last claim uses $\iota_0\ge0$ (Lemma~\ref{lem:formalaxioms}(1)).
\end{proof}

With $\varphi_v(S)=\log q\cdot b(S_q;g(c_v)\Lambda_q)$ as in (Q0) of Proposition~\ref{inp:qchar0}, (X3) is (Pos) with $c_1=0$, and the constant $c_0$ is the only property of $\deg$ used in (B2).

\subsection{Box sums with an indicator, and (U)}\label{bt:sss:U}
Using the notation of \S\ref{bt:sss:filt}, we prove the subadditivity of $\tilde\Phi_n$ under the box sum with a multiple of an indicator, an upper bound for $\Phi_p$ at a point $p$ satisfying the conclusion of (Q6)(a), and (U).

\begin{lemma}[Box sum with an indicator]\label{bt:lem:box}
Let $n\in X_q$ with $\lambda_q(n)=0$, $x\in\mathfrak F^{\rm st}$ simple with $x_{\ge w_-}=\mathcal V$ and $x_{\ge c}=0$ for $c>w_+$, $T\in\mathfrak L^{\rm st}$ and $k\ge0$. Then $x\boxplus k\mathbf 1_T\in\mathfrak F^{\rm st}$ is simple and
\[
 \tilde\Phi_n(x\boxplus k\mathbf 1_T)\le\tilde\Phi_n(x)+\tilde\Phi_n(k\mathbf 1_T)+4(w_+-w_-)=\tilde\Phi_n(x)-k\,\Phi_n(T)+4(w_+-w_-).
\]
In particular, for $R$-bounded $x$ the error is at most $8R$.
\end{lemma}

\begin{proof}
Write $X_c=x_{\ge c}$ and $Z_c=(x\boxplus k\mathbf 1_T)_{\ge c}=X_c\vee(T\wedge X_{c-k})\in\mathfrak L^{\rm st}$ (Lemma~\ref{bt:lem:boxind}). Put $\Phi=\Phi_n$; $\Phi(\mathcal V)=\Phi(0)=0$ by \eqref{bt:eq:degnorm}, (X1) of Proposition~\ref{bt:inp:building} and $\lambda_q(n)=0$. For $w_-<c\le w_+$, Proposition~\ref{bt:prop:B2} with $S=X_c$, $K=T\wedge X_{c-k}$, $S\wedge K=T\wedge X_c$ (as $X_c\le X_{c-k}$) gives
\[
 \Phi(Z_c)\ge\Phi(X_c)+\Phi(T\wedge X_{c-k})-\Phi(T\wedge X_c)-4 .
\]
For $c\le w_-$, $X_c=X_{c-k}=Z_c=\mathcal V$ and equality holds without the $-4$; for $c>w_+$, $X_c=0$, $Z_c=T\wedge X_{c-k}$ and again equality holds without the $-4$. Let $g(c)=\Phi(T\wedge X_c)$, so $g=\Phi(T)$ on $(-\infty,w_-]$ and $g=0$ on $(w_+,\infty)$. For $A\le w_-$ and $B>w_++k$,
\[
 \int_A^B\bigl(g(c-k)-g(c)\bigr)dc=\int_{A-k}^Ag-\int_{B-k}^Bg=k\,\Phi(T).
\]
Integrating over $c$ and using \eqref{bt:eq:ind},
\[
 -\tilde\Phi_n(x\boxplus k\mathbf 1_T)=\int_\R\Phi(Z_c)\,dc\ge\int_\R\Phi(X_c)\,dc+k\,\Phi(T)-4(w_+-w_-)=-\tilde\Phi_n(x)+k\,\Phi(T)-4(w_+-w_-),
\]
and $\tilde\Phi_n(k\mathbf 1_T)=-k\Phi(T)$ by \eqref{bt:eq:ind}. For $R$-bounded $x$ take $w_\pm=\pm R$.
\end{proof}

\begin{lemma}[Upper bound at a displaced point]\label{bt:lem:upper}
Let $\Lambda,p\in X_q$ with $\lambda_q(\Lambda)=\lambda_q(p)=0$, $J,\delta\ge0$, $x$, $w_\pm$, $T$, $k$ as in Lemma~\ref{bt:lem:box}, and $X,Y\in\R$ with
\begin{enumerate}
\item[(i)] $\log q\cdot\operatorname{dist}(p,\Lambda)\le J(\|\bar x\|+\delta)$;
\item[(ii)] $\log q\cdot b(x;\Lambda)+J\|\bar x\|^2-\delta J\|\bar x\|\le\log q\cdot b(x;p)$;
\item[(iii)] $-\tilde\Phi_\Lambda(x\boxplus k\mathbf 1_T)\le X$ and $\tilde\Phi_\Lambda(x)\le Y$.
\end{enumerate}
Then
\[
 k\,\Phi_p(T)\le X+Y+4(w_+-w_-)+J\Bigl(k\langle\bar{\mathbf 1}_T,\bar x\rangle+\frac{k^2}2+\delta\bigl(2\|\bar x\|+k\bigr)\Bigr).
\]
\end{lemma}

\begin{proof}
Put $y=x\boxplus k\mathbf 1_T$, $a=\|\bar x\|$, $u=\|\bar y\|$, $\epsilon=\|\bar{\mathbf 1}_T\|\le1$, $s=\langle\bar{\mathbf 1}_T,\bar x\rangle$. By Lemma~\ref{bt:lem:boxind}, $u^2=a^2+k^2\epsilon^2+2ks$ and $u\le a+k$. By Lemma~\ref{bt:lem:box} at $p$,
\[
 k\,\Phi_p(T)\le\tilde\Phi_p(x)-\tilde\Phi_p(y)+4(w_+-w_-).
\]
By Definition~\ref{bt:def:degfilt} and (ii), $\tilde\Phi_p(x)=\tilde\Phi_\Lambda(x)-\log q\,(b(x;p)-b(x;\Lambda))\le Y-Ja^2+\delta Ja$. By (B1$'$) of Proposition~\ref{bt:prop:F4}, (i) and (iii),
\[
 -\tilde\Phi_p(y)\le-\tilde\Phi_\Lambda(y)+\log q\cdot u\operatorname{dist}(p,\Lambda)\le X+uJ(a+\delta).
\]
Hence
\[
 k\,\Phi_p(T)\le X+Y+4(w_+-w_-)+J\bigl(-a^2+\delta a+ua+u\delta\bigr).
\]
Finally $ua\le\frac12(u^2+a^2)=a^2+\frac12k^2\epsilon^2+ks\le a^2+\frac{k^2}2+ks$ and $u\delta\le\delta(a+k)$, so $-a^2+\delta a+ua+u\delta\le ks+\frac{k^2}2+\delta(2a+k)$; multiply by $J\ge0$.
\end{proof}

\begin{proposition}[(U)]\label{bt:prop:U}
Let $r$ be a stage, $x_r$ as in Proposition~\ref{prop:degatom}, and $p\in X_q$ with $\lambda_q(p)=0$ satisfying the conclusion of (Q6)(a) for $x=x_r$. Then for all $\mathsf x,\mathsf x'$ as in (L8) and $T\in\{[\mathsf x]\vee[\mathsf x'],[\mathsf x]\wedge[\mathsf x']\}$,
\[
 \Phi_p(T)\le J\langle\bar{\mathbf 1}_T,\bar x_r\rangle+\frac{\lambda}{Q^3}J .
\]
\end{proposition}

\begin{proof}
Put $\delta=\lambda/Q^{10}$, $a=\|\bar x_r\|$, $k=\lceil\lambda/Q^4\rceil$; as $\lambda\ge Q^{60}$, $\lambda/Q^4\le k\le2\lambda/Q^4$. By Lemmas~\ref{c0:lem:At} and~\ref{c0:lem:cls}, $T\in\mathfrak L^{\rm st}$. By (U1), $x_r\in\mathfrak F^{\rm st}$ is $R$-bounded with $8R\le J/Q^{60}$, and $a\le Q\lambda$.

The conclusion of (Q6)(a) at $p$, with $v=x_r$, gives (i) and (ii) of Lemma~\ref{bt:lem:upper} for $\Lambda=\Lambda_q$. Let $y=x_r\boxplus k\mathbf 1_T$ and $u=\|\bar y\|\le a+k$ (Lemma~\ref{bt:lem:boxind}). By (U3) and (Q2), and by (U2),
\[
 -\tilde\Phi_{\Lambda_q}(y)\le X:=J\Bigl(\frac{\lambda}{Q^{10}}(a+k)+Q^{11}\lambda\Bigl(\frac{\lambda}{Q^{60}}+\frac k{Q^{15}}+\frac1{Q^{60}}\Bigr)+\frac{\lambda}{Q^{40}}\Bigr),\qquad \tilde\Phi_{\Lambda_q}(x_r)\le Y:=\frac{2\lambda^2}{Q^9}J .
\]
Lemma~\ref{bt:lem:upper}, with $w_+-w_-\le2R$, gives $k\Phi_p(T)\le kJ\langle\bar{\mathbf 1}_T,\bar x_r\rangle+JE$, where, using $a\le Q\lambda$, $k\le2\lambda/Q^4$ and $\lambda^2/Q^9\le Q^{-5}\lambda k$,
\[
 \begin{aligned}
 E&=\frac{\lambda(a+k)}{Q^{10}}+\frac{\lambda^2+\lambda}{Q^{49}}+\frac{\lambda k}{Q^4}+\frac{\lambda}{Q^{40}}+\frac{2\lambda^2}{Q^9}+\frac1{Q^{60}}+\frac{k^2}2+\frac{\lambda(2a+k)}{Q^{10}}\\
 &\le\frac{5\lambda^2}{Q^9}+\frac{\lambda^2+\lambda}{Q^{49}}+\frac{\lambda}{Q^{40}}+\frac1{Q^{60}}+\lambda k\Bigl(\frac1{Q^4}+\frac1{Q^4}+\frac2{Q^{10}}\Bigr)\\
 &\le\lambda k\Bigl(\frac2{Q^4}+\frac6{Q^5}+\frac2{Q^{10}}+\frac3{Q^{40}}\Bigr)\le\frac{\lambda k}{Q^3},
\end{aligned}
\]
as $k\ge1$ and $Q\ge100$. Divide by $k>0$.
\end{proof}

\subsection{The point of a filtration}\label{bt:sss:nu}
We construct the point $\nu(y)\in X_q$ of a simple filtration in the chain model of Proposition~\ref{bt:prop:chains} and prove (N), (Bo) and (BD) of Proposition~\ref{c0:inp:realcalc} (Proposition~\ref{bt:prop:nu}). Throughout, the data are those of Definition~\ref{c0:def:char0data} (Proposition~\ref{c0:inp:model}); no item of Proposition~\ref{inp:engchar0} is used. The notation is that of Definition~\ref{bt:def:chains}.

\begin{definition}\label{bt:def:nu}
For a simple $y\in\mathfrak F$ with values $\beta_1<\dots<\beta_K$ (the atoms of $\operatorname{law}(y)$) let
\[
 \nu(y)_r=\sum_{k=1}^Kq^{\lceil r-\beta_k\rceil}\operatorname{loc}\bigl(y_{\ge\beta_k}\bigr)\qquad(r\in\R).
\]
\end{definition}

Here $y_{\ge\beta_1}=\mathcal V$, the steps $y_{\ge\beta_k}$ decrease, the exponents $n_k=\lceil r-\beta_k\rceil$ do not increase in $k$, and $\Delta_k=\lambda(y_{\ge\beta_k})-\lambda(y_{\ge\beta_{k+1}})$ is the mass of $\operatorname{law}(y)$ at $\beta_k$. So $\nu(y)$ is a step chain: it is decreasing, $\nu(y)_{r+1}=q\,\nu(y)_r$, constant between consecutive points of $\bigcup_k(\beta_k+\Z)$, and $q^{\lceil r-\beta_1\rceil}O\subseteq\nu(y)_r\subseteq q^{\lceil r-\beta_K\rceil}O$, so $\operatorname{rel}_q(\nu(y)_0,\nu(y)_1)\le\operatorname{rel}_q(q^{\lceil-\beta_K\rceil}O,q^{\lceil1-\beta_1\rceil}O)<\infty$ by Lemma~\ref{bt:lem:chainrel}(1),(2).

Moreover $\nu(0)=o_q$, $\nu(y+c)=s_{-c}\nu(y)$ $(c\in\R)$, and $\nu(y)=\sum_c q^{\lceil r-c\rceil}\operatorname{loc}(y_{\ge c})$ with the sum over all $c\in\R$ (a term with $\beta_{k-1}<c\le\beta_k$ lies in the term of $\beta_k$).

\begin{lemma}\label{bt:lem:nuchain}
Let $y,z\in\mathfrak F$ be simple and $w$ the simple filtration with $w_{\ge c}=y_{\ge c}\wedge z_{\ge c}$. Then for $r\in\R$
\begin{enumerate}
\item $\operatorname{rel}(\nu(y),s_{-r}o_q)=\int(v-r)_+\,d\operatorname{law}(y)$ and $\operatorname{rel}(o_q,s_{-r}\nu(y))=\int(-v-r)_+\,d\operatorname{law}(y)$;
\item $\nu(w)\le\nu(y)\wedge\nu(z)$, $\operatorname{law}(w)$ is the image of $\nu_{y,z}$ under $(u,v)\mapsto\min(u,v)$, and
\[
 \operatorname{rel}(\nu(y),\nu(z))\le\operatorname{rel}(\nu(y),\nu(w))=\int(u-v)_+\,d\nu_{y,z}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For reals $a,b$, $f(r')=\lceil r'-a\rceil-\lceil r'-b\rceil$ has period $1$ and mean $b-a$ over a period, with values in $\{\lfloor b-a\rfloor,\lceil b-a\rceil\}$; hence
\begin{equation}\label{bt:eq:ceilmean}
 \int_0^1\bigl(\lceil r'-a\rceil-\lceil r'-b\rceil\bigr)_+\,dr'=(b-a)_+ .
\end{equation}
(1) By Lemma~\ref{bt:lem:chainrel}(3) with $N=\lceil r'-r\rceil$ and $N=\lceil r'\rceil$, and by \eqref{bt:eq:ceilmean},
\[
 \operatorname{rel}(\nu(y),s_{-r}o_q)=\sum_k\Delta_k\int_0^1\bigl(\lceil r'-r\rceil-\lceil r'-\beta_k\rceil\bigr)_+dr'=\sum_k\Delta_k(\beta_k-r)_+,
\]
\[
 \operatorname{rel}(o_q,s_{-r}\nu(y))=\sum_k\Delta_k\int_0^1\bigl(\lceil r'-r-\beta_k\rceil-\lceil r'\rceil\bigr)_+dr'=\sum_k\Delta_k(-r-\beta_k)_+ .
\]
(2) $w$ is a filtration with finitely many values, and $\lambda(w_{\ge c})=\nu_{y,z}([c,\infty)^2)$, which is the law of $\min(u,v)$. As $\operatorname{loc}$ is monotone,
\[
 \nu(w)_r=\sum_cq^{\lceil r-c\rceil}\operatorname{loc}(y_{\ge c}\wedge z_{\ge c})\subseteq\nu(y)_r\cap\nu(z)_r.
\]
By \eqref{c0:eq:relmono}, $\operatorname{rel}_q(\nu(y)_r,\nu(z)_r)\le\operatorname{rel}_q(\nu(y)_r,\nu(w)_r)$.

For $N$ large, $q^NO\subseteq\nu(w)_r\subseteq\nu(y)_r$ for $r\in[0,1]$, and by (C4), Lemma~\ref{bt:lem:chainrel}(3) and $\int_0^1(N-\lceil r'-\beta\rceil)\,dr'=N-1+\beta$,
\[
 \begin{aligned}
 \operatorname{rel}(\nu(y),\nu(w))&=\frac1d\int_0^1\bigl(\operatorname{rel}_q(\nu(y)_{r'},q^NO)-\operatorname{rel}_q(\nu(w)_{r'},q^NO)\bigr)dr'\\
 &=\operatorname m(y)-\operatorname m(w)=\int\bigl(u-\min(u,v)\bigr)d\nu_{y,z}.
\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}\label{bt:prop:nu}
For simple $x,x',y,z\in\mathfrak F$, $s\ge0$, $h\in\mathcal G$, $T\in\mathfrak L$ and $n\in X_q$ with $\lambda_q(n)=0$:
\begin{enumerate}
\item[(N)] $\nu(x)\in X_q$, $\lambda_q(\nu(x))=\operatorname m(x)$, $\operatorname{dist}(\nu(x),o_q)=\|x\|$, $\operatorname{dist}(\nu(x),\nu(x'))\le\operatorname{dist}(x,x')$, $\nu(hx)=h\,\nu(x)$, $b(T_q;\nu(x))\ge\langle\mathbf 1_T,x\rangle$ and $b(y;\nu(\bar x))\ge\langle y,\bar x\rangle$; in particular $\lambda_q(\nu(\bar x))=0$ and $\operatorname{dist}(\nu(s\bar x),o_q)=s\|\bar x\|$;
\item[(Bo)] $\lambda_q(o_q)=0$, $ho_q=o_q$ and $b(y;o_q)=0$;
\item[(BD)] $b(y;n)+b(z;n)-B_q(y,z)\le b(y\boxplus z;n)$, with $B_q$ as defined in \S\ref{c0:sss:q}.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(N).} By Lemma~\ref{bt:lem:nuchain}(1), $\operatorname{rel}(\nu(x),o_q)$, $\operatorname{rel}(o_q,\nu(x))<\infty$ and
\[
\begin{gathered}
 E_{\nu(x),o_q}(r)=\int\bigl((v-r)_++(-v-r)_+\bigr)d\operatorname{law}(x)=\int(|v|-r)_+\,d\operatorname{law}(x)\quad(r\ge0),\\
 \operatorname{dist}(\nu(x),o_q)^2=\int v^2\,d\operatorname{law}(x)=\|x\|^2 .
\end{gathered}
\]
So $\nu(x)\in X_q$. For $N$ large, $s_No_q\le\nu(x)$, and by Lemma~\ref{bt:lem:rules} and Lemma~\ref{bt:lem:nuchain}(1) with $r=-N$,
\[
 \lambda_q(\nu(x))=\lambda_q(s_No_q)+\operatorname{rel}(\nu(x),s_No_q)=-N+\operatorname m(x)+N.
\]
By $\nu(x'+r)=s_{-r}\nu(x')$, Lemma~\ref{bt:lem:nuchain}(2) and Lemma~\ref{bt:lem:joint},
\[
 E_{\nu(x),\nu(x')}(r)\le\int(u-v-r)_+\,d\nu_{x,x'}+\int(v-u-r)_+\,d\nu_{x,x'}=\int(|u-v|-r)_+\,d\nu_{x,x'},
\]
and integration gives
\[
 \operatorname{dist}(\nu(x),\nu(x'))^2\le\int(u-v)^2d\nu_{x,x'}=\operatorname{dist}(x,x')^2.
\]
By (GZ), $h_{q,[d]}$ commutes with $q^m$ and sums, and $h_{q,[d]}\operatorname{loc}(x_{\ge c})=\operatorname{loc}(h(x_{\ge c}))$, while $hx$ has the same values; so $\nu(hx)=h\,\nu(x)$.

For $T\in\mathfrak L$, $\varphi>0$ and $\psi>0$ large, let $z^{\varphi,\psi}$ be the filtration with steps $\mathcal V$ for $c\le-\psi$, $T$ for $-\psi<c\le\varphi$, and $0$ for $c>\varphi$. Then $s_{-\varphi}T_q\le\nu(z^{\varphi,\psi})$, and by Lemma~\ref{bt:lem:nuchain}(2), with $\nu_{z^{\varphi,\psi},x}(\{\varphi\}\times[b,\infty))=\lambda(T\wedge x_{\ge b})=\nu_{\mathbf 1_T,x}(\{1\}\times[b,\infty))$,
\[
\begin{aligned}
 \operatorname{rel}(s_{-\varphi}T_q,\nu(x))&\le\int(u-v)_+\,d\nu_{z^{\varphi,\psi},x}\\
 &=\int_{\{u=1\}}(\varphi-v)_+\,d\nu_{\mathbf 1_T,x}+\int_{\{u=0\}}(-\psi-v)_+\,d\nu_{\mathbf 1_T,x}=\varphi\lambda(T)-\langle\mathbf 1_T,x\rangle
\end{aligned}
\]
for $\varphi,\psi$ larger than the values of $x$. Hence $\varphi\lambda(T)-\operatorname{rel}(s_{-\varphi}T_q,\nu(x))\ge\langle\mathbf 1_T,x\rangle$ and $b(T_q;\nu(x))\ge\langle\mathbf 1_T,x\rangle$. For $x$ with $\operatorname m(x)=0$, $\lambda_q(\nu(x))=0$, and by Definition~\ref{bt:def:degfilt}, with $\langle\mathbf 1_{y_{\ge\beta}},x\rangle=\int[u\ge\beta]\,v\,d\nu_{y,x}=-\int[u<\beta]\,v\,d\nu_{y,x}$ (as $\int v\,d\nu_{y,x}=\operatorname m(x)=0$) and Fubini's theorem on $\beta\ge0$ and $\beta<0$,
\[
 b(y;\nu(x))\ge\int_\R\langle\mathbf 1_{y_{\ge\beta}},x\rangle\,d\beta=\int\bigl(u_+v-u_-v\bigr)\,d\nu_{y,x}=\langle y,x\rangle .
\]
The simple filtrations $\bar x$ and $s\bar x$ have mean $0$; so the preceding statements give $\lambda_q(\nu(\bar x))=\operatorname m(\bar x)=0$, $b(y;\nu(\bar x))\ge\langle y,\bar x\rangle$ and $\operatorname{dist}(\nu(s\bar x),o_q)=\|s\bar x\|=s\|\bar x\|$ $(s\ge0)$.

\emph{(Bo).} $\lambda_q(o_q)=\operatorname{rel}(o_q,o_q)-\operatorname{rel}(o_q,o_q)=0$, $ho_q=o_q$ by Proposition~\ref{bt:prop:chains}, and $\operatorname{rel}(s_{-\varphi}T_q,o_q)=\varphi\lambda(T)$ for $\varphi\ge0$ (Step~2 of the proof of Proposition~\ref{bt:prop:building}); so $b(T_q;o_q)=0$ for $T\in\mathfrak L$, and $b(y;o_q)=0$.

\emph{(BD).} Let $a_1<\dots<a_m$ be the values of $y$ and fix $c\in\R$. Put $A_i=y_{\ge a_i}\wedge z_{\ge c-a_i}$, $B_i=A_1\vee\dots\vee A_i$, $M_i=y_{\ge a_i}\wedge z_{\ge c-a_{i-1}}$ $(i\ge2)$ and $T=(y\boxplus z)_{\ge c}$. By Lemma~\ref{c0:lem:boxstep}, $T=\bigvee_ay_{\ge a}\wedge z_{\ge c-a}=B_m$, since for $a_{i-1}<a\le a_i$ the term at $a$ lies in $A_i$.

As in Lemma~\ref{bt:lem:defsum}(2), $B_{i-1}\wedge A_i=M_i$: $A_{i'}\le z_{\ge c-a_{i'}}\le z_{\ge c-a_{i-1}}$ $(i'\le i-1)$ gives
\[
 B_{i-1}\wedge A_i\le z_{\ge c-a_{i-1}}\wedge y_{\ge a_i}=M_i,
\]
and $M_i\le A_{i-1}\wedge A_i\le B_{i-1}\wedge A_i$; so by modularity $\lambda(T)=\sum_{i=1}^m\lambda(A_i)-\sum_{i=2}^m\lambda(M_i)$.

Let $J=\bigvee_i(A_i)_q$ in $\mathfrak B$. Then $J\le T_q$, $J_r=q^{\lceil r\rceil}\sum_i\operatorname{loc}(A_i)$, and by Lemma~\ref{bt:lem:chainrel}(1) $\operatorname{rel}(T_q,J)=B_c$, the integrand of $B_q(y,z)$ at $c$. Fix $\varphi\ge0$.

All elements below are $\le s_{-\varphi}o_q$; for such $Z$, $Z\vee n\in\mathfrak B^{\rm f}$ and $\operatorname{rel}(Z,n)=\lambda_q(Z\vee n)-\lambda_q(n)$ (Step~4 of the proof of Proposition~\ref{bt:prop:building}), so $Z\mapsto\operatorname{rel}(Z,n)$ is submodular there and nondecreasing.

With $J_i=\bigvee_{i'\le i}(A_{i'})_q$ and $J_{i-1}\wedge(A_i)_q\ge(M_i)_q$ (as $M_i\le A_{i-1}$, $M_i\le A_i$),
\[
 \operatorname{rel}(s_{-\varphi}J,n)\le\sum_{i=1}^m\operatorname{rel}(s_{-\varphi}(A_i)_q,n)-\sum_{i=2}^m\operatorname{rel}(s_{-\varphi}(M_i)_q,n),
\]
and $\operatorname{rel}(s_{-\varphi}T_q,n)\le\operatorname{rel}(s_{-\varphi}T_q,s_{-\varphi}J)+\operatorname{rel}(s_{-\varphi}J,n)=B_c+\operatorname{rel}(s_{-\varphi}J,n)$. With the functions $\beta$ of Step~2 of that proof and $\varphi\to\infty$,
\[
 b(T_q;n)\ge\sum_{i=1}^mb((A_i)_q;n)-\sum_{i=2}^mb((M_i)_q;n)-B_c .
\]
Write $f_i(s)=b\bigl((y_{\ge a_i}\wedge z_{\ge s})_q;n\bigr)$; it equals $b((y_{\ge a_i})_q;n)$ for $s$ below the values of $z$ and $0$ above them, by (X1). The inequality reads $b(T_q;n)-b((z_{\ge c-a_1})_q;n)\ge\sum_{i\ge2}\bigl(f_i(c-a_i)-f_i(c-a_{i-1})\bigr)-B_c$.

Every term is a step function of $c$ vanishing outside a bounded interval, as $\lambda_q(n)=0$ and $b(\mathcal V_q;n)=0$, $b(0_q;n)=0$ by (X1); and $\int_\R\bigl(f_i(c-a_i)-f_i(c-a_{i-1})\bigr)dc=(a_i-a_{i-1})\,b((y_{\ge a_i})_q;n)$.

Integrating over $c$, with $y_{\ge\beta}=y_{\ge a_i}$ for $a_{i-1}<\beta\le a_i$ and $b(\mathcal V_q;n)=0$,
\[
 b(y\boxplus z;n)-b(z;n)\ge\sum_{i=2}^m(a_i-a_{i-1})\,b((y_{\ge a_i})_q;n)-B_q(y,z)=b(y;n)-B_q(y,z).\qedhere
\]
\end{proof}

\begin{remark}\label{bt:rem:anyprime}
Definitions~\ref{bt:def:chains} and~\ref{bt:def:nu}, Lemma~\ref{bt:lem:chainrel}, the rules \eqref{bt:eq:relsub}, Propositions~\ref{bt:prop:chains}, \ref{bt:prop:building} and~\ref{bt:prop:nu}, and \S\ref{bt:sss:cat} use of $q$ only that it is a prime, through $\operatorname{loc}_q$, (RM2) and (GZ) of Proposition~\ref{c0:prop:model}, which hold for every prime; Step~5 of the proof of Proposition~\ref{bt:prop:building} also uses (GQ), which does not involve $q$.

Hence they hold for every prime $P$ in place of $q$, with $X_P$, $o_P$, $\lambda_P$, $b$, $\nu_P$ and $B_P$ defined by $\operatorname{loc}_P$.
\end{remark}

\section{Geometry and reduction of filtrations}\label{nf:heading87}
\sectionopening{In this section, we use geodesics and Busemann functions to compare the distances between filtrations before and after reduction. We begin in \S\ref{bt:sss:cat} with geodesics and Busemann functions.}

\subsection{Geodesics and Busemann functions}\label{bt:sss:cat}
We construct geodesic points in $X_q$ with the comparison inequality of nonpositive curvature (Proposition~\ref{bt:prop:geo}), identify $b(y;\cdot)$ with the Busemann function of the ray $s\mapsto\nu(s\bar y)$ (Proposition~\ref{bt:prop:busemann}), and prove (IP), (Geo) and (BL) of Proposition~\ref{c0:inp:realcalc} (Proposition~\ref{bt:prop:cat}).

Throughout, the data are those of Definition~\ref{c0:def:char0data} (Proposition~\ref{c0:inp:model}), and no item of Proposition~\ref{inp:engchar0} is used; $X_q$, $\operatorname{dist}$, $\lambda_q$ and $b$ are those of the chain model, and we use the rules of Lemma~\ref{bt:lem:rules}: on $\mathfrak B^{\rm f}$, $\operatorname{rel}(X,Y)=\lambda_q(X)-\lambda_q(X\wedge Y)=\lambda_q(X\vee Y)-\lambda_q(Y)$, $\lambda_q$ is modular and strictly monotone, and $\lambda_q(s_\varphi X)=\lambda_q(X)-\varphi$. By (S0), as in \eqref{bt:eq:relsub}, for $U,V,Z\in\mathfrak B$
\begin{equation}\label{bt:eq:relsubB}
 \operatorname{rel}(Z,U\wedge V)\le\operatorname{rel}(Z,U)+\operatorname{rel}(Z,V),\qquad \operatorname{rel}(U\vee V,Z)\le\operatorname{rel}(U,Z)+\operatorname{rel}(V,Z).
\end{equation}

\begin{lemma}[Completeness]\label{bt:lem:complete}
Let $X^0\le X^1\le\cdots$ and $Z$ be in $\mathfrak B$ with $X^k\le Z$ for all $k$ and $\operatorname{rel}(Z,X^0)<\infty$. Then $(X^k)$ has a least upper bound $X\in\mathfrak B$, and $\operatorname{rel}(X,X^k)\to0$.
\end{lemma}

\begin{proof}
\emph{Pointwise bound.} For $r\in\R$ choose $r'\in(r-1,r)$ with $\operatorname{rel}_q(Z_{r'},X^0_{r'})<\infty$. By the rules of the proof of Proposition~\ref{bt:prop:chains} and $X^0_{r'}\subseteq X^0_{r-1}=q^{-1}X^0_r$,
\[
 \operatorname{rel}_q(Z_r,X^0_r)\le\operatorname{rel}_q(Z_{r'},X^0_{r'})+\operatorname{rel}_q(X^0_{r'},X^0_r)\le\operatorname{rel}_q(Z_{r'},X^0_{r'})+\operatorname{rel}_q(X^0_0,X^0_1)<\infty .
\]
\emph{The bound.} By (C6) and (GZ), $P_r=\bigvee_kX^k_r$ exists and lies in $\mathcal C_q([d])$, $P_r\subseteq Z_r$ and $\operatorname{rel}_q(P_r,X^k_r)\to0$. $P$ is decreasing and $P_{r+1}=qP_r$. For $c\in\R$,
\[
 \operatorname{rel}_q(P_{c-1},P_{c-1/j})\le\operatorname{rel}_q(Z_{c-1},X^0_c)<\infty,
\]
so $X_c=\bigwedge_jP_{c-1/j}$ exists and lies in $\mathcal C_q([d])$; $X_c\supseteq P_c$, $X_{c+1}=qX_c$, $X$ is decreasing, and $X_{c'}\subseteq P_{c''}$ for $c''<c'$.

Hence $\bigwedge_jX_{c-1/j}$ and $\bigwedge_jP_{c-1/j}$ have the same lower bounds, i.e.\ $X_c=\bigwedge_jX_{c-1/j}$. If $W\in\mathfrak B$ and $W\ge X^k$ for all $k$, then $P_r\subseteq W_r$ and $X_c\subseteq\bigwedge_jW_{c-1/j}=W_c$; in particular $X_0\subseteq Z_0$. As $X^0_1\subseteq P_1\subseteq X_1$,
\[
 \operatorname{rel}_q(X_0,X_1)\le\operatorname{rel}_q(Z_0,X^0_1)<\infty.
\]
So $X\in\mathfrak B$, $X\ge X^k$, and $X$ is the least upper bound.

\emph{Convergence.} On $(m-1,m]$ the function $\rho(r)=\operatorname{rel}_q(P_{m-2},P_r)$ is finite and nondecreasing, and $\operatorname{rel}_q(X_c,P_c)\le\operatorname{rel}_q(P_{c'},P_c)=\rho(c)-\rho(c')$ for $c'<c$ by (C4). At the continuity points of $\rho$, i.e.\ for all but countably many $c$, $X_c=P_c$.

For $0\le r\le1$, $\operatorname{rel}_q(P_r,X^k_r)\le\operatorname{rel}_q(Z_0,X^0_1)$, so by dominated convergence $\operatorname{rel}(X,X^k)=\frac1d\int_0^1\operatorname{rel}_q(P_r,X^k_r)\,dr\to0$.
\end{proof}

For $n,n'\in X_q$ and $u,\alpha,\beta\in\R$ put
\[
 k_{n,n'}(u)=\operatorname{rel}(n,s_{-u}n'),\qquad P_{n,n'}(\alpha,\beta)=s_{-\alpha}n\wedge s_{-\beta}n',\qquad \varphi_{n,n'}(u)=\lambda_q\bigl(P_{n,n'}(u,0)\bigr).
\]

\begin{lemma}[Pairs of points]\label{bt:lem:pair}
Let $n,n',z\in X_q$, $\delta=\lambda_q(n)-\lambda_q(n')$, $k=k_{n,n'}$, $k'=k_{n',n}$, $P=P_{n,n'}$.
\begin{enumerate}
\item $k(-u)=k'(u)+\delta+u$; $0\le k(u)-k(u')\le u'-u$ $(u\le u')$; $k(u)\to0$ and $u\,k(u)\to0$ $(u\to\infty)$; $\operatorname{dist}(n,n')^2=2\int_0^\infty(k+k')$.
\item $s_\varphi X_q=X_q$ and $\operatorname{dist}(s_{-c}n,n')^2=\operatorname{dist}(n,n')^2+2c\delta+c^2$ $(c\in\R)$.
\item $n\vee n',n\wedge n'\in X_q$ and $\operatorname{dist}(z,n\vee n')^2+\operatorname{dist}(z,n\wedge n')^2\le\operatorname{dist}(z,n)^2+\operatorname{dist}(z,n')^2$.
\item $P(\alpha,\beta)\in X_q$, $\operatorname{rel}(P(\alpha,\beta),P(\alpha',\beta'))\le(\alpha-\alpha')_++(\beta-\beta')_+$, $\operatorname{dist}(P(\alpha,\beta),P(\alpha',\beta'))\le|\alpha-\alpha'|+|\beta-\beta'|$, $P(\alpha,\beta)=s_{-\beta}P(\alpha-\beta,0)$, and $\varphi_{n,n'}=\lambda_q(n')-k'$ is nondecreasing and $1$-Lipschitz. For $u\in\R$, $\operatorname{dist}(P(u,0),n')^2=2\int_u^\infty k'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{bt:lem:rules}, $k(-u)=\lambda_q(n)-\lambda_q(n\wedge s_un')$, and as $n'\wedge s_{-u}n=s_{-u}(s_un'\wedge n)$, $k'(u)=\lambda_q(n')-\lambda_q(n'\wedge s_{-u}n)=\lambda_q(n')-u-\lambda_q(n\wedge s_un')=k(-u)-\delta-u$.

For $u\le u'$, $s_{-u}n'\le s_{-u'}n'$ and $\operatorname{rel}(s_{-u'}n',s_{-u}n')=u'-u$, so the triangle inequality gives $k(u')\le k(u)\le k(u')+u'-u$. The limit is \eqref{bt:eq:tails}, the last identity is the definition of $\operatorname{dist}$, and $u\,k(u)\le2\int_{u/2}^uk\to0$.

(2) $E_{s_{-c}n,n'}(r)=k(r-c)+k'(r+c)$. For $c\ge0$, by (1),
\[
 2\int_0^\infty k(r-c)\,dr=2\int_0^\infty k+2\int_0^c\bigl(k'(v)+\delta+v\bigr)dv,\qquad 2\int_0^\infty k'(r+c)\,dr=2\int_c^\infty k',
\]
and the sum is $\operatorname{dist}(n,n')^2+2c\delta+c^2$. For $c<0$, $\operatorname{dist}(s_{-c}n,n')=\operatorname{dist}(n,s_cn')$ by (S1), and the case $-c>0$ for $(n',n)$ gives the same expression. With $n'=o_q$, $s_{-c}n\in X_q$; and $s_{-c}\mathfrak B^{\rm f}=\mathfrak B^{\rm f}$ by Lemma~\ref{bt:lem:rules}.

(3) For $H,A,B\in\mathfrak B^{\rm f}$, modularity and $(H\wedge A)\vee(H\wedge B)\le H\wedge(A\vee B)$, $(A\wedge B)\vee H\le(A\vee H)\wedge(B\vee H)$ give
\[
 \begin{gathered}
 \lambda_q(H\wedge A)+\lambda_q(H\wedge B)\le\lambda_q(H\wedge(A\vee B))+\lambda_q(H\wedge A\wedge B),\\
 \lambda_q(A\vee H)+\lambda_q(B\vee H)\ge\lambda_q(A\vee B\vee H)+\lambda_q((A\wedge B)\vee H),
 \end{gathered}
\]
i.e.\ $\operatorname{rel}(H,A\vee B)+\operatorname{rel}(H,A\wedge B)\le\operatorname{rel}(H,A)+\operatorname{rel}(H,B)$ and $\operatorname{rel}(A\vee B,H)+\operatorname{rel}(A\wedge B,H)\le\operatorname{rel}(A,H)+\operatorname{rel}(B,H)$.

With $H=z$, $(A,B)=(s_{-r}n,s_{-r}n')$, and with $H=s_{-r}z$, $(A,B)=(n,n')$, this gives $E_{z,n\vee n'}+E_{z,n\wedge n'}\le E_{z,n}+E_{z,n'}$; integrate. By \eqref{bt:eq:relsubB} and monotonicity, $n\vee n',n\wedge n'\in\mathfrak B^{\rm f}$, and for $z=o_q$ the right side is finite.

(4) $P(\alpha,\beta)=s_{-\beta}(s_{\beta-\alpha}n\wedge n')$ as $s_{-\beta}$ is a lattice automorphism, and $P(\alpha,\beta)\in X_q$ by (2), (3). By \eqref{bt:eq:relsubB} and $\operatorname{rel}(s_{-a}n,s_{-a'}n)=(a-a')_+$,
\[
 \operatorname{rel}(P(\alpha,\beta),P(\alpha',\beta'))\le\operatorname{rel}(s_{-\alpha}n,s_{-\alpha'}n)+\operatorname{rel}(s_{-\beta}n',s_{-\beta'}n')=(\alpha-\alpha')_++(\beta-\beta')_+ .
\]
As $s_{-r}P(\alpha',\beta')=P(\alpha'+r,\beta'+r)$, $E_{P(\alpha,\beta),P(\alpha',\beta')}(r)\le(|\alpha-\alpha'|-r)_++(|\beta-\beta'|-r)_+$, and integration gives $\operatorname{dist}^2\le(\alpha-\alpha')^2+(\beta-\beta')^2$.

By Lemma~\ref{bt:lem:rules}, $\varphi_{n,n'}(u)=\lambda_q(n')-\operatorname{rel}(n',s_{-u}n)$; apply (1) to $k'$. Finally $P(u,0)\le n'\le s_{-r}n'$, so $E_{P(u,0),n'}(r)=\operatorname{rel}(n',s_{-r-u}n\wedge s_{-r}n')=\operatorname{rel}(n',s_{-r-u}n)=k'(r+u)$.
\end{proof}

\begin{proposition}[Geodesic points]\label{bt:prop:geo}
Let $n,n'\in X_q$ and $0\le\tau\le1$. There is $n_\tau\in X_q$ with $\lambda_q(n_\tau)=(1-\tau)\lambda_q(n)+\tau\lambda_q(n')$ and
\begin{equation}\label{bt:eq:CAT}
 \operatorname{dist}(z,n_\tau)^2\le(1-\tau)\operatorname{dist}(z,n)^2+\tau\operatorname{dist}(z,n')^2-\tau(1-\tau)\operatorname{dist}(n,n')^2\qquad(z\in X_q).
\end{equation}
\end{proposition}

\begin{proof}
Write $P=P_{n,n'}$, $P'=P_{n',n}$, $\varphi=\varphi_{n,n'}$, $\varphi'=\varphi_{n',n}$, $k=k_{n,n'}$, $k'=k_{n',n}$, and $T(t)=P(\tau t,-(1-\tau)t)$ $(t\in\R)$.

\emph{Step 1: the point.} $T(t)\le n$ for $t\le0$ and $T(t)\le n'$ for $t\ge0$. Let $(d_i)$ enumerate $\Q$ and $Y_k=T(d_1)\vee\dots\vee T(d_k)\le n\vee n'$. By Lemma~\ref{bt:lem:complete} (with $\operatorname{rel}(n\vee n',Y_1)<\infty$, as $n\vee n'$ and $T(d_1)$ lie in $\mathfrak B^{\rm f}$), $(Y_k)$ has a least upper bound $n_\tau$ with $\operatorname{rel}(n_\tau,Y_k)\to0$.

By Lemma~\ref{bt:lem:pair}(4),
\[
 \operatorname{rel}(T(t),T(t'))\le(\tau(t-t'))_++((1-\tau)(t'-t))_+\le|t-t'|,
\]
so $\operatorname{rel}(T(t),n_\tau)\le\inf_i|t-d_i|=0$ and $T(t)\le n_\tau$ for all $t$. As $n\wedge n'=T(0)\le n_\tau\le n\vee n'$, $n_\tau\in\mathfrak B^{\rm f}$.

\emph{Step 2: finite joins.} Fix $z\in X_q$ and put
\[
 f(t)=\operatorname{dist}(z,T(t))^2,\qquad \Delta(u)=\operatorname{dist}(z,P(u,0))^2,\qquad g(u)=\Delta(u)-2(1-\tau)\Bigl(u\varphi(u)-\int_0^u\varphi\Bigr).
\]
By Lemma~\ref{bt:lem:pair}(4), $f$, $\Delta$, $g$ are continuous, and by Lemma~\ref{bt:lem:pair}(2), (4)
\begin{equation}\label{bt:eq:Pshift}
 \operatorname{dist}(z,P(\alpha,\beta))^2=\Delta(\alpha-\beta)+2\beta\bigl(\varphi(\alpha-\beta)-\lambda_q(z)\bigr)+\beta^2 .
\end{equation}
Let $a\in\R$, $\delta>0$, $k\ge1$, $t_j=a+j\delta$ and $J_j=T(t_0)\vee\dots\vee T(t_j)$. Then $J_{j-1}\wedge T(t_j)=P(\tau t_{j-1},-(1-\tau)t_j)$: as $s_{-u}$ is nondecreasing in $u$, $J_{j-1}\le s_{-\tau t_{j-1}}n$, so the left side is $\le P(\tau t_{j-1},-(1-\tau)t_j)$; and $P(\tau t_{j-1},-(1-\tau)t_j)\le T(t_{j-1})\le J_{j-1}$ and $\le T(t_j)$.

By Lemma~\ref{bt:lem:pair}(3) and \eqref{bt:eq:Pshift} with $\alpha-\beta=t_j$, resp.\ $t_j-\tau\delta$, and $\beta=-(1-\tau)t_j$,
\[
 \begin{aligned}
 \operatorname{dist}(z,J_j)^2-\operatorname{dist}(z,J_{j-1})^2&\le f(t_j)-\operatorname{dist}\bigl(z,P(\tau t_{j-1},-(1-\tau)t_j)\bigr)^2\\
 &=\Delta(t_j)-\Delta(t_j-\tau\delta)-2(1-\tau)t_j\bigl(\varphi(t_j)-\varphi(t_j-\tau\delta)\bigr).
 \end{aligned}
\]
As $\varphi$ is nondecreasing, $\int_{t-\tau\delta}^t\varphi\ge\tau\delta\,\varphi(t-\tau\delta)$, so $g(t)-g(t-\tau\delta)$ is at least the right side at $t=t_j$. Summing,
\begin{equation}\label{bt:eq:grid}
 \operatorname{dist}(z,J_k)^2\le f(a)+\sum_{j=1}^k\bigl(g(t_j)-g(t_j-\tau\delta)\bigr).
\end{equation}

\emph{Step 3: averaging.} Let $a<b$ and $\varepsilon>0$. For $k\ge1$ and $\delta=(b-a)/k$ let $A(a')$ be the right side of \eqref{bt:eq:grid} with $a'$ in place of $a$. Then
\[
 \frac1\delta\int_a^{a+\delta}A=\frac1\delta\int_a^{a+\delta}f+\frac1\delta\int_{b+(1-\tau)\delta}^{b+\delta}g-\frac1\delta\int_{a+(1-\tau)\delta}^{a+\delta}g\longrightarrow f(a)+\tau\bigl(g(b)-g(a)\bigr)\qquad(k\to\infty).
\]
Choose $k$ with $\delta\le\varepsilon$ and the mean at most $f(a)+\tau(g(b)-g(a))+\varepsilon$, and $a'\in[a,a+\delta]$ with $A(a')$ at most the mean. The grid $a'+j\delta$ $(0\le j\le k)$ meets every interval of length $\delta$ in $[a,b]$, and its join $J$ satisfies $\operatorname{dist}(z,J)^2\le f(a)+\tau(g(b)-g(a))+\varepsilon$.

\emph{Step 4: the limit.} For $N\ge1$ let $J^N$ be the join of Step~3 for $a=-N$, $b=N$, $\varepsilon=1/N$. Then $J^N\le n_\tau$, and by \eqref{bt:eq:relsubB} and Step~1, for every $i$,
\[
 \operatorname{rel}(n_\tau,J^N)\le\operatorname{rel}(n_\tau,Y_i)+\sum_{l\le i}\operatorname{rel}(T(d_l),J^N)\le\operatorname{rel}(n_\tau,Y_i)+\sum_{l\le i}\min_j|d_l-a'-j\delta|,
\]
so $\operatorname{rel}(n_\tau,J^N)\to0$. By the triangle inequality and (S1), $|E_{z,X}(r)-E_{z,X'}(r)|\le\operatorname{rel}(X,X')+\operatorname{rel}(X',X)$; so $E_{z,J^N}\to E_{z,n_\tau}$ pointwise, and by Fatou's lemma
\[
 \operatorname{dist}(z,n_\tau)^2\le\liminf_N\bigl(f(-N)+\tau(g(N)-g(-N))\bigr).
\]

\emph{Step 5: the identity.} Put $\Delta'(u)=\operatorname{dist}(z,P'(u,0))^2$. By Lemma~\ref{bt:lem:pair}(1), (4), $\varphi=\lambda_q(n')-k'$, $\varphi'=\lambda_q(n)-k$, $P(-c,0)=s_cP'(c,0)$, so $\varphi(-c)=\varphi'(c)-c$, $\int_0^{-c}\varphi=\frac{c^2}2-\int_0^c\varphi'$, and $\Delta(-c)=\Delta'(c)-2c(\varphi'(c)-\lambda_q(z))+c^2$ by Lemma~\ref{bt:lem:pair}(2).

Let $c>0$, $\ell=\lambda_q(z)$, and write $\varphi,\varphi',\Delta,\Delta'$ for their values at $c$. By \eqref{bt:eq:Pshift} with $(\alpha,\beta)=(-\tau c,(1-\tau)c)$, and by the definition of $g$,
\[
 \begin{aligned}
 f(-c)&=\Delta(-c)+2(1-\tau)c\bigl(\varphi(-c)-\ell\bigr)+(1-\tau)^2c^2\\
 &=\Delta'-2c(\varphi'-\ell)+c^2+2(1-\tau)c(\varphi'-c-\ell)+(1-\tau)^2c^2=\Delta'-2\tau c(\varphi'-\ell)+\tau^2c^2,\\
 g(-c)&=\Delta(-c)+2(1-\tau)\Bigl(c\,\varphi(-c)+\int_0^{-c}\varphi\Bigr)=\Delta'-2c(\varphi'-\ell)+c^2\\&\qquad+2(1-\tau)\Bigl(c\varphi'-\frac{c^2}2-\int_0^c\varphi'\Bigr)\\
 &=\Delta'-2\tau c\varphi'+2c\ell+\tau c^2-2(1-\tau)\int_0^c\varphi',\\
 g(c)&=\Delta-2(1-\tau)\Bigl(c\varphi-\int_0^c\varphi\Bigr).
 \end{aligned}
\]
Hence, the terms $\pm2\tau c\ell$ and $\pm\tau^2c^2$ cancelling,
\[
 f(-c)+\tau\bigl(g(c)-g(-c)\bigr)=(1-\tau)\Delta'+\tau\Delta-2\tau(1-\tau)\Bigl(c(\varphi+\varphi')-\int_0^c(\varphi+\varphi')\Bigr).
\]
As $\varphi+\varphi'=\lambda_q(n)+\lambda_q(n')-(k+k')$ on $\R$, $c(\varphi+\varphi')-\int_0^c(\varphi+\varphi')=\int_0^c(k+k')-c\bigl(k(c)+k'(c)\bigr)$, and so
\[
 f(-c)+\tau\bigl(g(c)-g(-c)\bigr)=(1-\tau)\Delta'(c)+\tau\Delta(c)-2\tau(1-\tau)\Bigl(\int_0^c(k+k')-c\bigl(k(c)+k'(c)\bigr)\Bigr).
\]
By Lemma~\ref{bt:lem:pair}(4), $\Delta(c)\to\operatorname{dist}(z,n')^2$ and $\Delta'(c)\to\operatorname{dist}(z,n)^2$, and by Lemma~\ref{bt:lem:pair}(1) the bracket tends to $\frac12\operatorname{dist}(n,n')^2$. With Step~4 this is \eqref{bt:eq:CAT}.

\emph{Step 6: the level.} By \eqref{bt:eq:CAT} with $z=o_q$, $n_\tau\in X_q$. For $c\in\R$ apply \eqref{bt:eq:CAT} to $s_{-c}z\in X_q$; by Lemma~\ref{bt:lem:pair}(2), $\operatorname{dist}(s_{-c}z,X)^2=\operatorname{dist}(z,X)^2+2c(\lambda_q(z)-\lambda_q(X))+c^2$ for $X\in\{n_\tau,n,n'\}$. The terms $c^2$ and $2c\lambda_q(z)$ cancel, so $-2c\lambda_q(n_\tau)\le-2c\bigl((1-\tau)\lambda_q(n)+\tau\lambda_q(n')\bigr)+C$ with $C$ independent of $c$; $c\to\pm\infty$ gives the level.
\end{proof}

\begin{lemma}[Quadrilaterals]\label{bt:lem:quad}
Let $x,x',y,y'$ be points of a metric space and $Q=\operatorname{d}(x,y')^2+\operatorname{d}(x',y)^2-\operatorname{d}(x,y)^2-\operatorname{d}(x',y')^2$.
\begin{enumerate}
\item If $\operatorname{d}(z,m_{1/2})^2\le\frac12\operatorname{d}(z,x')^2+\frac12\operatorname{d}(z,y)^2-\frac14\operatorname{d}(x',y)^2$ for $z\in\{x,y'\}$, then $Q\le\operatorname{d}(x,x')^2+\operatorname{d}(y,y')^2$.
\item If for every $t\in(0,1)$ there is $m_t$ with $\operatorname{d}(z,m_t)^2\le(1-t)\operatorname{d}(z,x')^2+t\operatorname{d}(z,y)^2-t(1-t)\operatorname{d}(x',y)^2$ for $z\in\{x,y'\}$, then $Q\le2\operatorname{d}(x,x')\operatorname{d}(y,y')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let
\[
 \begin{gathered}
 t\in(0,1),\qquad A=\operatorname{d}(x,m_t),\qquad B=\operatorname{d}(y',m_t),\\
 a=\operatorname{d}(x,x'),\qquad b=\operatorname{d}(y,y').
 \end{gathered}
\]
As $(1-t)A^2+tB^2-t(1-t)(A+B)^2=((1-t)A-tB)^2$,
\[
 \begin{aligned}
 t(1-t)\operatorname{d}(x,y')^2&\le t(1-t)(A+B)^2\le(1-t)A^2+tB^2\\
 &\le(1-t)^2a^2+t^2b^2+t(1-t)\bigl(\operatorname{d}(x,y)^2+\operatorname{d}(x',y')^2-\operatorname{d}(x',y)^2\bigr),
 \end{aligned}
\]
i.e.\ $t(1-t)Q\le(1-t)^2a^2+t^2b^2$. (1) is $t=\frac12$. (2): if $a,b>0$ take $t=a/(a+b)$; if $a=0$ or $b=0$ let $t\to0$ or $t\to1$.
\end{proof}

\begin{proposition}[Busemann functions]\label{bt:prop:busemann}
Let $y\in\mathfrak F$ be simple, $m\in X_q$ with $\lambda_q(m)=0$, and $\gamma_s=\nu(s\bar y)$ $(s\ge0)$. Then
\begin{enumerate}
\item $\operatorname{dist}(m,\nu(\bar y))^2\le\operatorname{dist}(m,o_q)^2+\|\bar y\|^2-2b(y;m)$;
\item $b(y;m)=\lim_{s\to\infty}\frac1{2s}\bigl(\operatorname{dist}(o_q,\gamma_s)^2-\operatorname{dist}(m,\gamma_s)^2\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $x=\bar y$ have values $\beta_1<\dots<\beta_K$, $S_k=x_{\ge\beta_k}$, $\lambda_k=\lambda(S_k)$, $b_k=b((S_k)_q;m)$; so $S_1=\mathcal V$, $b_1=\lambda_q(m)=0$ by (X1), and by Lemma~\ref{bt:lem:bprops}(1), (2) and summation by parts over the masses $\lambda_k-\lambda_{k+1}$ ($\lambda_{K+1}=0$)
\begin{equation}\label{bt:eq:flagdata}
 \begin{gathered}
 b(y;m)=b(x;m)=\sum_{k=2}^K(\beta_k-\beta_{k-1})b_k,\\
 \beta_1+\sum_{k=2}^K(\beta_k-\beta_{k-1})\lambda_k=\operatorname m(x)=0,\qquad \beta_1^2+\sum_{k=2}^K(\beta_k^2-\beta_{k-1}^2)\lambda_k=\|x\|^2 .
 \end{gathered}
\end{equation}
For $S\in\mathfrak L$ put $g_S(\varphi)=\operatorname{rel}(s_{-\varphi}S_q,m)$. By Step~2 of the proof of Proposition~\ref{bt:prop:building}, $\varphi\lambda(S)-g_S(\varphi)\to b(S_q;m)$ $(\varphi\to\infty)$, and $0\le g_S(\varphi)\le\operatorname{rel}(s_{-\varphi}o_q,m)\to0$ $(\varphi\to-\infty)$ by \eqref{bt:eq:tails}. Hence for $a,b\in\R$, as $L\to\infty$ (with oriented integrals),
\begin{equation}\label{bt:eq:gasym}
 \int_{-L}^L\bigl(g_S(c+b)-g_S(c+a)\bigr)dc=\int_{L+a}^{L+b}g_S-\int_{-L+a}^{-L+b}g_S=(b-a)\Bigl(\lambda(S)\Bigl(L+\frac{a+b}2\Bigr)-b(S_q;m)\Bigr)+o(1).
\end{equation}
\emph{The two distances.} Let $G(c)=g_{\mathcal V}(c)$ and $F(c)=\operatorname{rel}(s_{-c}\nu(x),m)$. As $\lambda_q(m)=\lambda_q(o_q)=\lambda_q(\nu(x))=0$ ((N)), Lemma~\ref{bt:lem:rules} gives $\operatorname{rel}(m,s_{-r}o_q)=G(r)-r$, $\operatorname{rel}(o_q,s_{-r}m)=G(-r)$, $\operatorname{rel}(m,s_{-r}\nu(x))=F(r)-r$, $\operatorname{rel}(\nu(x),s_{-r}m)=F(-r)$; so
\[
 \operatorname{dist}(m,o_q)^2=2\int_\R\bigl(G(c)-c_+\bigr)dc,\qquad \operatorname{dist}(m,\nu(x))^2=2\int_\R\bigl(F(c)-c_+\bigr)dc,
\]
with nonnegative integrands.

\emph{The flag bound.} Fix $c$ and put $P_k=s_{-c-\beta_k}(S_k)_q$, $J_k=P_1\vee\dots\vee P_k$, $M_k=s_{-c-\beta_{k-1}}(S_k)_q$ $(k\ge2)$. By Definition~\ref{bt:def:nu}, $s_{-c}\nu(x)=J_K$; $M_k\le P_k$ and
\[
 M_k\le s_{-c-\beta_{k-1}}(S_{k-1})_q=P_{k-1}\le J_{k-1}.
\]
All these elements are $\le s_{-c-\beta_K}o_q$, where $Z\mapsto\operatorname{rel}(Z,m)$ is submodular and nondecreasing (proof of (BD) in Proposition~\ref{bt:prop:nu}); so
\[
 F(c)\le\sum_{k=1}^K\operatorname{rel}(P_k,m)-\sum_{k=2}^K\operatorname{rel}(M_k,m)=G(c+\beta_1)+\sum_{k=2}^K\bigl(g_{S_k}(c+\beta_k)-g_{S_k}(c+\beta_{k-1})\bigr)=:U(c).
\]
\emph{Integration.} By \eqref{bt:eq:gasym} for $S=\mathcal V$, $(a,b)=(0,\beta_1)$ (with $\lambda(\mathcal V)=1$, $b_1=0$), for $S=S_k$, $(a,b)=(\beta_{k-1},\beta_k)$, and by \eqref{bt:eq:flagdata},
\[
 \begin{aligned}
 \int_{-L}^L\bigl(U(c)-c_+\bigr)dc&=\int_{-L}^L\bigl(G(c)-c_+\bigr)dc+\beta_1L+\frac{\beta_1^2}2\\
 &\quad+\sum_{k=2}^K(\beta_k-\beta_{k-1})\Bigl(\lambda_k\Bigl(L+\frac{\beta_k+\beta_{k-1}}2\Bigr)-b_k\Bigr)+o(1)\\
 &=\frac12\operatorname{dist}(m,o_q)^2+\frac12\|x\|^2-b(y;m)+o(1).
 \end{aligned}
\]
As $0\le F(c)-c_+\le U(c)-c_+$, monotone convergence gives (1).

(2) Let $h(s)$ be the expression under the limit; $\operatorname{dist}(o_q,\gamma_s)=s\|\bar y\|$ and $\lambda_q(\gamma_s)=0$ by (N). By (1) for $sy$, with $\overline{sy}=s\bar y$ and $b(sy;m)=s\,b(y;m)$ (Lemma~\ref{bt:lem:bprops}(2)), $h(s)\ge b(y;m)-\operatorname{dist}(m,o_q)^2/(2s)$. If $\bar y=0$, then $\gamma_s=o_q$, $b(y;m)=0$ by \eqref{bt:eq:flagdata} with $K=1$, and $h(s)=-\operatorname{dist}(m,o_q)^2/(2s)\to0$.

Otherwise let $\kappa=\|\bar y\|>0$ and $\beta=b(y;m)/\kappa$. By (N), $b(y;\gamma_s)\ge\langle y,s\bar y\rangle=s\kappa^2$ ($\nu_{y,\bar y}$ is the image of $\nu_{y,y}$ under $(u,v)\mapsto(u,v-\operatorname m(y))$, Lemma~\ref{bt:lem:joint}), and by Lemma~\ref{bt:lem:bprops}(4), $b(y;m)\ge s\kappa^2-\kappa\operatorname{dist}(m,\gamma_s)$. So $\operatorname{dist}(m,\gamma_s)\ge s\kappa-\beta$, and for $s\kappa\ge\beta$
\[
 h(s)\le\frac{s^2\kappa^2-(s\kappa-\beta)^2}{2s}=b(y;m)-\frac{\beta^2}{2s}\le b(y;m).\qedhere
\]
\end{proof}

\begin{proposition}\label{bt:prop:cat}
\begin{enumerate}
\item[(IP)] For points $a,b,c$ of a filtered space over a field, $|\langle a,b\rangle-\langle a,c\rangle|\le\|a\|\operatorname{dist}(b,c)$; in particular (IP) holds in $\mathfrak F$ and in $\mathfrak F_P$.
\item[(Geo)] For $n,n'\in X_q$ with $\lambda_q(n)=\lambda_q(n')=0$ and $0\le t\le1$, the point $n_t$ of Proposition~\ref{bt:prop:geo} satisfies $\lambda_q(n_t)=0$, \eqref{bt:eq:CAT}, and $b(y;n_t)\ge(1-t)b(y;n)+t\,b(y;n')$ for every simple $y\in\mathfrak F$.
\item[(BL)] $|b(y;n)-b(y';n)|\le\operatorname{dist}(\bar y,\bar y')\operatorname{dist}(n,o_q)\le\operatorname{dist}(y,y')\operatorname{dist}(n,o_q)$ for simple $y,y'\in\mathfrak F$ and $n\in X_q$ with $\lambda_q(n)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(IP) Let $s>0$. By Proposition~\ref{rp:prop:points}(1), $(s\cdot a,b)$ has a midpoint $m$ satisfying \eqref{rp:eq:CN}. Lemma~\ref{bt:lem:quad}(1) with $(x,x',y,y')=(0,s\cdot a,b,c)$, Lemma~\ref{rp:lem:metric}(5) and $\langle s\cdot a,v\rangle=s\langle a,v\rangle$ (Lemma~\ref{rp:lem:coupling}) give
\[
 2s\bigl(\langle a,c\rangle-\langle a,b\rangle\bigr)=\|c\|^2+\operatorname{dist}(s\cdot a,b)^2-\|b\|^2-\operatorname{dist}(s\cdot a,c)^2\le s^2\|a\|^2+\operatorname{dist}(b,c)^2 .
\]
If $\|a\|\operatorname{dist}(b,c)>0$, take $s=\operatorname{dist}(b,c)/\|a\|$; otherwise divide by $2s$ and let $s\to\infty$ (if $\|a\|=0$) or $s\to0$ (if $\operatorname{dist}(b,c)=0$). Exchange $b$ and $c$.

(Geo) The level and \eqref{bt:eq:CAT} are Proposition~\ref{bt:prop:geo}. For simple $y$ and $\gamma_s=\nu(s\bar y)$, \eqref{bt:eq:CAT} with $z=\gamma_s$ gives
\[
 \operatorname{dist}(o_q,\gamma_s)^2-\operatorname{dist}(n_t,\gamma_s)^2\ge(1-t)\bigl(\operatorname{dist}(o_q,\gamma_s)^2-\operatorname{dist}(n,\gamma_s)^2\bigr)+t\bigl(\operatorname{dist}(o_q,\gamma_s)^2-\operatorname{dist}(n',\gamma_s)^2\bigr);
\]
divide by $2s$ and apply Proposition~\ref{bt:prop:busemann}(2) to $n_t,n,n'$.

(BL) Let $\gamma_s=\nu(s\bar y)$, $\gamma'_s=\nu(s\bar y')$. By Proposition~\ref{bt:prop:geo}, the hypothesis of Lemma~\ref{bt:lem:quad}(2) holds in $X_q$ for $(x,x',y,y')=(n,o_q,\gamma_s,\gamma'_s)$, so by (N)
\[
 \begin{aligned}
 &\bigl(\operatorname{dist}(o_q,\gamma_s)^2-\operatorname{dist}(n,\gamma_s)^2\bigr)-\bigl(\operatorname{dist}(o_q,\gamma'_s)^2-\operatorname{dist}(n,\gamma'_s)^2\bigr)\\
 &\qquad\le2\operatorname{dist}(n,o_q)\operatorname{dist}(\gamma_s,\gamma'_s)\le2s\operatorname{dist}(n,o_q)\operatorname{dist}(\bar y,\bar y').
 \end{aligned}
\]
Divide by $2s$, apply Proposition~\ref{bt:prop:busemann}(2), and exchange $y,y'$. By Lemma~\ref{bt:lem:joint},
\[
 \operatorname{dist}(\bar y,\bar y')^2=\operatorname{dist}(y,y')^2-(\operatorname m(y)-\operatorname m(y'))^2.
\]
\end{proof}

\subsection{Distances under reduction, the Gram pairing and shears}\label{bt:sss:gram}
We compare distances of bounded filtrations with distances of their reductions (Lemma~\ref{bt:lem:distP}), construct reductions of $\hat Z$ (Lemma~\ref{bt:lem:ex}), derive the clauses of (G) of Proposition~\ref{c0:inp:realcalc} (Lemma~\ref{bt:lem:gram}), and prove the shear bound (Lemma~\ref{bt:lem:shear}).

\begin{lemma}\label{bt:lem:distP}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $R\ge1$ be an integer, $y,y'\in\mathfrak F^{\rm st}$ $R$-bounded, and $(P,\tau)\in\mathcal S$. Then
\[
 \operatorname{dist}(y,y')^2=\operatorname{dist}(y_P,y'_P)^2+2\sum_{a,b=1-R}^R\delta_P(y_{\ge a},y'_{\ge b}),\qquad \delta_P(A,B)=\lambda\bigl((A\vee B)_P\bigr)-\lambda(A_P\vee B_P)\ge0 .
\]
For $\varepsilon>0$, $\operatorname{dist}(y,y')^2\le\operatorname{dist}(y_P,y'_P)^2+2\varepsilon$, hence $\operatorname{dist}(y,y')\le\operatorname{dist}(y_P,y'_P)+\sqrt{2\varepsilon}$, holds on $\mathcal S$ outside $\frac{2}{\varepsilon}\bigl(2R(\deg y+\deg y')+16R^2\bigr)$.
\end{lemma}

\begin{proof}
Put $U=u+R$, $V=v+R$ on the supports of $\nu_{y,y'}$ and $\nu_{y_P,y'_P}$; these are integers in $[0,2R]$, and $U=\sum_{a=1-R}^R[u\ge a]$. By (M2) and the coupling formula,
\[
 \int UV\,d\nu_{y,y'}=\sum_{a,b=1-R}^R\lambda(y_{\ge a}\wedge y'_{\ge b}),\qquad \int UV\,d\nu_{y_P,y'_P}=\sum_{a,b=1-R}^R\lambda\bigl((y_{\ge a})_P\wedge(y'_{\ge b})_P\bigr).
\]
By (M1) and modularity, $\lambda(A_P\wedge B_P)-\lambda(A\wedge B)=\lambda(A_P)+\lambda(B_P)-\lambda(A_P\vee B_P)-\lambda(A)-\lambda(B)+\lambda(A\vee B)=\delta_P(A,B)$, and $\delta_P\ge0$ as $A\mapsto A_P$ is monotone. The marginals of the two couplings coincide (Proposition~\ref{rp:inp:model}), so $\int U^2$, $\int V^2$, $\int U$, $\int V$ agree, and
\[
 \operatorname{dist}(y,y')^2-\operatorname{dist}(y_P,y'_P)^2=\int(U-V)^2d\nu_{y,y'}-\int(U-V)^2d\nu_{y_P,y'_P}=2\sum_{a,b}\delta_P(y_{\ge a},y'_{\ge b}).
\]
By Lemma~\ref{c0:lem:locdef}(b), $\sum_\tau\delta_{(P,\tau)}(A,B)\le d\,D_P(A,B)$, and by (Deg) with $c_0\le4$ and Lemma~\ref{c0:lem:locdef}(a), $\sum_{P\in T}\log P\,D_P(A,B)\le-\deg A-\deg B+4$ for $A,B\in\mathfrak L^{\rm st}$ and finite sets $T$ of primes. Summing over $a,b\in[1-R,R]$, with $\deg y=-\sum_a\deg y_{\ge a}$ \eqref{bt:eq:degnorm},
\[
 \sum_{P\in T}\log P\sum_{a,b}D_P(y_{\ge a},y'_{\ge b})\le2R(\deg y+\deg y')+16R^2 .
\]
Lemma~\ref{lem:pairs}(2) gives $\sum_{a,b}\delta_P(y_{\ge a},y'_{\ge b})\le\varepsilon$ outside the stated measure; there $\operatorname{dist}(y,y')^2\le\operatorname{dist}(y_P,y'_P)^2+2\varepsilon$.
\end{proof}

In the situation of Proposition~\ref{c0:inp:realcalc}, consider the condition
\begin{enumerate}
\item[(Ex)] on $\mathcal S$ outside $\mu$ there is a reduction of $\hat Z$ with closeness $10\pi$ (as in (vii) before Proposition~\ref{inp:qchar0}, with $\hat Z$ in place of $Z^0$).
\end{enumerate}

\begin{lemma}[Uniformization modulo $P^n$]\label{bt:lem:unifred}
Let $n\ge1$, let $\Lambda,\pi$ and $\mathcal S$ be as in Lemma~\ref{ea:lem:params}, $(P,\tau)\in\mathcal S$ and $X\ge1$. Let $(W_x)_{x\in\Sigma'}$ be finitely many independent random integers on $\Omega$, all depending on a finite set $I'\subset\N^2$, $W_x$ uniform on $L_x\ge e^X$ consecutive integers, with $e^{n\Lambda-X}|\Sigma'|\le\pi$, and let $I''\supseteq I'$ be finite.

Then there are $(M_0-2,b)\notin I''$ and a jointly uniform family $E=(E_x)_{x\in\Sigma'}$ modulo $P^n$, depending on $I'\cup\{(M_0-2,b)\}$, with
\[
 \Pr\bigl(\exists x:\ E_x\ne W_x\bmod P^n\bigr)\le\pi/4 .
\]
\end{lemma}

\begin{proof}
Let $N=P^n$; by Lemma~\ref{ea:lem:params}, $\log N\le n\Lambda$. Let $Y=(W_x\bmod N)_x$, with law $\mu$ on $\Gamma=(\Z/N\Z)^{\Sigma'}$, and $\nu$ the uniform measure on $\Gamma$. By independence and Lemma~\ref{lem:tv}(1),(2),
\[
 \|\mu-\nu\|\le\sum_x\frac N{4L_x}\le\frac{|\Sigma'|\,e^{n\Lambda}}{4e^X}\le\frac\pi4 .
\]
The laws $\mu$, $\nu$ take rational values; Lemma~\ref{lem:tv}(3) gives $M_0\ge2$ and $\phi$. Choose $b$ with $(M_0-2,b)\notin I''$ and put $U_0=\omega_{M_0-2,b}$: it is uniform on $\{0,\dots,M_0-1\}$ (by the definition of $\Omega$, \S\ref{sssec:engproof}) and depends on $\{(M_0-2,b)\}$, disjoint from $I'$, so it is independent of $Y$. Then $E=\phi(Y,U_0)$ is jointly uniform, depends on $I'\cup\{(M_0-2,b)\}$, and $\Pr(E\ne Y)\le\pi/4$.
\end{proof}

\begin{lemma}[Reductions of $\hat Z$]\label{bt:lem:ex}
Let $\rho_*$, $D_0$, $\mu$ be as in Lemma~\ref{c0:lem:rhoD}, reductions as in (vii) before Proposition~\ref{inp:qchar0}, and $r$ as in Proposition~\ref{inp:monbasis}. Assume $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, with $t,\pi,\Lambda$ as in Lemma~\ref{ea:lem:params}.

Let $\hat Z=(\hat Z_{x,I})_{x\in\Sigma,I\in\mathcal C}$ be independent random integers on $\Omega$, each depending on a finite set, $\hat Z_{x,I}$ uniform on $\{-\lfloor e^{\hat z_{x,I}}\rfloor,\dots,\lfloor e^{\hat z_{x,I}}\rfloor\}$ with $\hat z_{x,I}\ge t^2$, and $|\Sigma\times\mathcal C|\le Q^{60}2^r$.

Then for every $(P,\tau)\in\mathcal S$ there is a reduction of $\hat Z$ with closeness $\pi$; in particular (Ex) holds.
\end{lemma}

\begin{proof}
Let $I'$ be a finite set on which $\hat Z$ depends. By Lemma~\ref{inp:randcoords}(2), $X=t^2\ge1$ and $e^{n\Lambda-X}|\Sigma\times\mathcal C|\le e^{n\Lambda-X}Q^{60}2^r\le\pi$; each $\hat Z_{x,I}$ is uniform on $2\lfloor e^{\hat z_{x,I}}\rfloor+1\ge e^{\hat z_{x,I}}\ge e^X$ consecutive integers. Lemma~\ref{bt:lem:unifred} with $W=\hat Z$, $I''=I'$ gives a jointly uniform family $E$ modulo $P^n$ with $\Pr(\exists(x,I):E_{x,I}\ne\hat Z_{x,I}\bmod P^n)\le\pi/4\le\pi$.
\end{proof}

\begin{lemma}[Gram pairing]\label{bt:lem:gram}
Assume (E0) of Proposition~\ref{inp:engchar0}, with the parameters and the set $\mathcal S$ of Lemma~\ref{ea:lem:params}, $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD} and reductions as in (vii) before Proposition~\ref{inp:qchar0}, and let $\hat Z$, $\Sigma$, $\epsilon$ satisfy (Ex).

Let $y$ be realized by $\hat Z$ at $a$ with error $e$, closeness $i\pi$ and class $c$, and $y'$ at $a'$ with error $e'$, closeness $i'\pi$ and class $c'$, with $i,i'\ge10$ and $c+c'\le Q^{59}$. Then
\[
 \begin{gathered}
 \bigl|\operatorname{dist}(y,y')-|a-a'|_G\bigr|\le e+e'+\tfrac12,\qquad \bigl|\|\bar y\|-|a|_G\bigr|\le e,\\
 \bigl|\langle\bar y,\bar y'\rangle-\langle a,a'\rangle_G\bigr|\le e|a'|_G+e'(|a|_G+e)+\tfrac18 .
 \end{gathered}
\]
\end{lemma}

\begin{proof}
The reductions are those of Proposition~\ref{rp:inp:model}, and $\xi_P$ has the properties of Proposition~\ref{rp:inp:realization}. Put $R=\max(c,c')\rho_*\le Q^{59}\rho_*$. Then $y,y'$ are $R$-bounded with steps in $\mathfrak L^{\rm st}$, and $\deg y+\deg y'\le(c+c')D_0\le Q^{59}D_0$.

As $20\rho_*^2\le D_0$ (Lemma~\ref{c0:lem:rhoD}), Lemma~\ref{bt:lem:distP} with $\varepsilon=\frac18$ gives $\operatorname{dist}(y,y')\le\operatorname{dist}(y_P,y'_P)+\frac12$ outside $16(2Q^{118}\rho_*D_0+16Q^{118}\rho_*^2)\le Q^{121}\rho_*D_0\le\mu$, by Lemma~\ref{c0:lem:rhoD}.

The realizations hold outside $c\mu$ and $c'\mu$, and (Ex) outside $\mu$; as $(c+c'+2)\mu\le Q^{60}\mu<|\mathcal S|_d$ (Lemma~\ref{ea:lem:params}), Lemma~\ref{lem:pairs}(1) gives a pair $(P,\tau)$ outside all four sets. Let $E$ be a reduction of $\hat Z$ with closeness $10\pi$ there; it has closeness $i\pi$ and $i'\pi$.

Put $M=\tau(\hat w)$, $u=\xi_P(E,M,a)$, $u'=\xi_P(E,M,a')$, so that $\operatorname{dist}(y_P,u)\le e$ and $\operatorname{dist}(y'_P,u')\le e'$. By (R2) and Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(u,u')^2=\|u\|^2+\|u'\|^2-2\langle u,u'\rangle=|a|_G^2+|a'|_G^2-2\langle a,a'\rangle_G=|a-a'|_G^2 .
\]
By the triangle inequality, $|\operatorname{dist}(y_P,y'_P)-|a-a'|_G|\le e+e'$, and $\operatorname{dist}(y_P,y'_P)\le\operatorname{dist}(y,y')\le\operatorname{dist}(y_P,y'_P)+\frac12$ by (M3). This is the first assertion. For the second, $u$ is normal by (R2), so $\operatorname m(u)=0$ and $\|u\|=|a|_G$.

As $\operatorname{law}(y_P)=\operatorname{law}(y)$, $\|\bar y\|=\|\overline{y_P}\|$, and by the translation rule for couplings (the first assertion of Lemma~\ref{bt:lem:joint}, which holds in $\mathfrak F_P$ with the same proof from the uniqueness in Lemma~\ref{rp:lem:coupling}),
\[
 \operatorname{dist}(\overline{y_P},u)^2=\operatorname{dist}(y_P,u)^2-\operatorname m(y_P)^2\le e^2.
\]
Hence
\[
 |\|\bar y\|-\|u\||\le\operatorname{dist}(\overline{y_P},u)\le e,
\]
and likewise $\operatorname{dist}(\overline{y'_P},u')\le e'$.

For the inner products, Lemma~\ref{bt:lem:distP} with $\varepsilon=\frac18$ and (M3) give $0\le\operatorname{dist}(y,y')^2-\operatorname{dist}(y_P,y'_P)^2\le\frac14$ at $(P,\tau)$. By Lemma~\ref{rp:lem:metric}(5), the translation rule (in $\mathfrak F$ and in $\mathfrak F_P$, as above) and the equality of the laws,
\[
 \langle\overline{y_P},\overline{y'_P}\rangle-\langle\bar y,\bar y'\rangle=\tfrac12\bigl(\operatorname{dist}(\bar y,\bar y')^2-\operatorname{dist}(\overline{y_P},\overline{y'_P})^2\bigr)=\tfrac12\bigl(\operatorname{dist}(y,y')^2-\operatorname{dist}(y_P,y'_P)^2\bigr)\in\bigl[0,\tfrac18\bigr].
\]
By (IP) in $\mathfrak F_P$ (Proposition~\ref{bt:prop:cat}) and $\langle u,u'\rangle=\langle a,a'\rangle_G$ (R2),
\[
 \bigl|\langle\overline{y_P},\overline{y'_P}\rangle-\langle a,a'\rangle_G\bigr|\le\|\overline{y_P}\|\operatorname{dist}(\overline{y'_P},u')+\|u'\|\operatorname{dist}(\overline{y_P},u)\le(|a|_G+e)e'+|a'|_Ge .
\]
\end{proof}

\begin{lemma}[Shears]\label{bt:lem:shear}
Assume the hypotheses of Lemma~\ref{bt:lem:gram} for the auxiliary family $\hat Z$ of Proposition~\ref{c0:prop:frame}. Then, for an auxiliary system as in Proposition~\ref{c0:inp:frame}, a stage weight $\omega$ with $\omega_l\in\{\tau_l,0\}$, $c\in\Z^{\iota\times\mathcal C}$ with $c_l=0$ whenever $\omega_l\ne\tau_l$, and $g\in\mathcal G$ with $\Pr(\exists(x,I):(g\cdot\hat Z)_{x,I}\ne\hat Z[c]_{x,I})\le\pi$, where $\hat Z[c]_{((l,h),k_l),I}=\hat Z_{((l,h),k_l),I}+c_{l,I}\hat Z_{((l,h),\ast),\varnothing}$ and $\hat Z[c]_{x,I}=\hat Z_{x,I}$ otherwise,
\[
 \operatorname{dist}\bigl(g\cdot(y_0\boxplus\Theta(\omega)),\,y_0\boxplus\Theta(\omega)\bigr)\le\frac{7\lambda}{Q^{60}} .
\]
\end{lemma}

\begin{proof}
The action of $\mathcal G$ satisfies (G) of Proposition~\ref{bt:inp:building}. Let $\omega$, $c$, $g$ be as in the statement, $x=y_0\boxplus\Theta(\omega)$ and $\hat a=a_0+\theta_\omega$. By Proposition~\ref{c0:prop:frame}(2) and Lemma~\ref{rp:lem:calc}(4), $\operatorname{Rz}(\hat Z,\hat w,\hat a;\,x,e,100,3)$ with $e=2\lambda/Q^{60}+1$.

Let $\phi(v)=v[c]$, with $v[c]_{((l,h),k_l),I}=v_{((l,h),k_l),I}+c_{l,I}v_{((l,h),\ast),\varnothing}$ and $v[c]_x=v_x$ otherwise; $\phi$ is additive and bijective with inverse $v\mapsto v[-c]$, and $\hat Z[c]=\phi(\hat Z)$. For $\beta=(l,h)$ put $\operatorname{top}\beta=(\beta,k_l)$, $\operatorname{bot}\beta=(\beta,\ast)$ and $\chi_\beta=\sum_Ic_{l,I}\beta_I$; the pair $(\operatorname{top},\operatorname{bot})$ is separated. By the definition of $\hat w$,
\[
 (\hat w\phi(v))_{(\beta,k_l)}=(\hat wv)_{(\beta,k_l)}+\chi_\beta(\hat wv)_{(\beta,\ast)},
\]
and the other entries of $\hat w\phi(v)$ are those of $\hat wv$; so the transport of $\hat w$ by $\phi$ is $T_\chi\hat w$. Lemma~\ref{rp:lem:calc}(2) with $i=99$, $i'=1$ gives $\operatorname{Rz}(\hat Z,T_\chi\hat w,\hat a;\,g\cdot x,e,99,3)$.

If $\chi_\beta\ne0$, then $c_l\ne0$, so $\omega_l=\tau_l$, and by Definition~\ref{c0:def:frame}, $\hat a_{(\beta,k_l),j}=p_h(k_l)_j=\hat a_{(\beta,\ast),j}$ $(0\le j<n)$; so Lemma~\ref{rp:lem:calc}(6) gives $\operatorname{Rz}(\hat Z,\hat w,\hat a;\,g\cdot x,e,99,3)$.

Lemma~\ref{bt:lem:gram} with $y=g\cdot x$, $y'=x$, equal weights $\hat a$ and classes $3+3\le Q^{59}$ gives, as $\lambda\ge Q^{60}$,
\[
 \operatorname{dist}(g\cdot x,x)\le2e+\tfrac12=\frac{4\lambda}{Q^{60}}+\frac52\le\frac{7\lambda}{Q^{60}} .\qedhere
\]
\end{proof}

\subsection{Reduction of box sums}\label{bt:sss:boxred}
We prove Lemma~\ref{inp:liouvillebt}: a join chain for the steps of $y\boxplus y'$ bounds the stepwise distance after reduction by local defects (Lemma~\ref{c0:lem:locdef}(b)); the meets of the chain telescope, so that (Deg) bounds the weighted sum of these defects by $\deg y+\deg y'+8R(4R+1)$; Lemma~\ref{lem:pairs}(2) then gives the exceptional set. The same chain gives the box inequality at $q$ and, with Lemma~\ref{bt:lem:distP}, the transfer of distances (Lemma~\ref{bt:lem:dgb}).

\begin{lemma}[Defects of the join chain]\label{bt:lem:defsum}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $R\ge1$ be an integer and $y,y'\in\mathfrak F^{\rm st}$ $R$-bounded. Put $y_i=y_{\ge i}$, $y'_j=y'_{\ge j}$ $(i,j\in\Z)$, $z=y\boxplus y'$, $A_{i,j}=y_i\wedge y'_j$ and $B_{k,i}=\bigvee_{i'=-R}^{i}A_{i',k-i'}$ $(-2R\le k\le2R,\ -R\le i\le R)$. Then:
\begin{enumerate}
\item $z_{\ge k}=\bigvee_{i=-R}^{R}A_{i,k-i}$ $(k\in\Z)$, $z_{\ge c}=z_{\ge\lceil c\rceil}$ $(c\in\R)$, $z$ is $2R$-bounded with steps in $\mathfrak L^{\rm st}$, and $\deg z\ge0$;
\item $B_{k,i}\wedge A_{i+1,k-i-1}=A_{i+1,k-i}$ and $B_{k,i}\vee A_{i+1,k-i-1}=B_{k,i+1}$ $(-R\le i<R)$;
\item for every finite set $\mathcal P'$ of primes,
\[
 \sum_{P\in\mathcal P'}\log P\sum_{k=-2R}^{2R}\sum_{i=-R}^{R-1}D_P(B_{k,i},A_{i+1,k-i-1})\le\deg y+\deg y'-\deg z+8R(4R+1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Proposition~\ref{rp:prop:points}(1) and Lemma~\ref{rp:lem:sum}(3), and since the steps are constant on the intervals $(i-1,i]$,
\[
 z_{\ge k}=\bigvee_{i\in\Z}A_{i,k-i}=\bigvee_{i=-R}^{R}A_{i,k-i}\quad(k\in\Z),\qquad z_{\ge c}=z_{\ge\lceil c\rceil},
\]
as $A_{i,k-i}\le A_{-R,k+R}$ for $i<-R$ ($y_{-R}=\mathcal V$) and $A_{i,k-i}=0$ for $i>R$. So $z$ is $2R$-bounded with steps in $\mathfrak L^{\rm st}$, and $\deg z\ge0$ by Lemma~\ref{c0:lem:locdef}(a).

(2), (3) By the argument in the proof of Lemma~\ref{rp:lem:sum}(1), $B_{k,i}\le y'_{k-i}$ and (2) holds. All these elements lie in $\mathfrak L^{\rm st}$, so (Deg) with $c_0\le4$ and $D_\ell\ge0$ give, for every finite set $\mathcal P'$ of primes,
\[
 \sum_{P\in\mathcal P'}\log P\,D_P(B_{k,i},A_{i+1,k-i-1})\le\deg B_{k,i+1}-\deg B_{k,i}+\deg A_{i+1,k-i}-\deg A_{i+1,k-i-1}+4 .
\]
Sum over $-2R\le k\le2R$ and $-R\le i\le R-1$. The first difference telescopes in $i$ to $\deg z_{\ge k}-\deg y'_{k+R}$ ($B_{k,-R}=y'_{k+R}$), and $\sum_k\deg z_{\ge k}=-\deg z$, $\sum_k\deg y'_{k+R}=-\deg y'$ by \eqref{bt:eq:degnorm}.

For fixed $a=i+1\in[1-R,R]$, the pairs $(a,k-i)$ and $(a,k-i-1)$ run through $b\in[1-2R-a,2R+1-a]$ and $b\in[-2R-a,2R-a]$; so the second difference sums to $\sum_a(\deg A_{a,2R+1-a}-\deg A_{a,-2R-a})=\sum_a(\deg0-\deg y_a)=\deg y$. The constant contributes $4(4R+1)\cdot2R=8R(4R+1)$. This is (3).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{inp:liouvillebt}]
Let $y_i,y'_j,z,A_{i,j},B_{k,i}$ be as in Lemma~\ref{bt:lem:defsum}, and write $X_P$ for the reduction at $(P,\tau)\in\mathcal S$. By Lemma~\ref{bt:lem:defsum}(1), $z$ is $2R$-bounded with steps in $\mathfrak L^{\rm st}$ and $z_{\ge k}=\bigvee_{i=-R}^RA_{i,k-i}$.

By (M1), $\mathcal V_P=\mathcal V$ and $0_P=0$; by (M2), $z_P$, $y_P$, $y'_P$ have the same integer thresholds, and by Lemma~\ref{rp:lem:sum}(3), $U=y_P\boxplus y'_P$ has the steps $U_k=\bigvee_i(y_i)_P\wedge(y'_{k-i})_P$.

Both $z_P$ and $U$ have laws on $\{-2R,\dots,2R\}$ with mean $\operatorname m(y)+\operatorname m(y')$ (by (M1) and Lemma~\ref{rp:lem:sum}(3)); as $\operatorname m=\sum_{k=1-2R}^{2R}\lambda(\cdot_{\ge k})-2R$ for such laws,
\begin{equation}\label{bt:eq:samemean}
 \sum_{k}\lambda\bigl((z_{\ge k})_P\bigr)=\sum_k\lambda(U_k)\qquad(1-2R\le k\le2R).
\end{equation}

\emph{Step 1: the join chain.} For $-2R\le k\le2R$ put $W_k=\bigvee_{i=-R}^{R}(A_{i,k-i})_P$. As $A\mapsto A_P$ is monotone, $W_k\le(z_{\ge k})_P$ and $W_k\le U_k$. By Lemma~\ref{lem:symdist},
\[
\begin{gathered}
 \mathrm d\bigl((B_{k,i+1})_P,W_{k,i+1}\bigr)\le\delta_{k,i}+\mathrm d\bigl((B_{k,i})_P,W_{k,i}\bigr),\\
 \delta_{k,i}=\mathrm d\bigl((B_{k,i}\vee A_{i+1,k-i-1})_P,(B_{k,i})_P\vee(A_{i+1,k-i-1})_P\bigr),
\end{gathered}
\]
with $W_{k,i}=\bigvee_{i'\le i}(A_{i',k-i'})_P$, so
\[
 \mathrm d((z_{\ge k})_P,W_k)\le\sum_{i=-R}^{R-1}\delta_{k,i}.
\]
By the triangle inequality, Lemma~\ref{lem:symdist}(1) for comparable elements and \eqref{bt:eq:samemean},
\[
\begin{aligned}
 \sum_k\mathrm d\bigl((z_{\ge k})_P,U_k\bigr)&\le\sum_k\bigl(2\lambda((z_{\ge k})_P)-2\lambda(W_k)\bigr)+\sum_k\bigl(\lambda(U_k)-\lambda((z_{\ge k})_P)\bigr)\\
 &=2\sum_k\mathrm d\bigl((z_{\ge k})_P,W_k\bigr)\le2\sum_{k,i}\delta_{k,i}.
\end{aligned}
\]
Both laws live on $[-2R,2R]$, so $|u-v|\le4R$ on the support of $\nu_{z_P,U}$, and Lemma~\ref{rp:lem:metric}(1),(2),(4) give $\operatorname{dist}(z_P,U)^2=\int(u-v)^2\,d\nu_{z_P,U}$ and
\begin{equation}\label{bt:eq:distdelta}
 \operatorname{dist}(z_P,U)^2\le4R\int|u-v|\,d\nu_{z_P,U}=4R\sum_k\mathrm d\bigl((z_{\ge k})_P,U_k\bigr)\le8R\sum_{k,i}\delta_{k,i}.
\end{equation}

\emph{Step 2: the defects.} By Lemma~\ref{c0:lem:locdef}(b) and (M1), $\sum_\tau\delta_{k,i}(P,\tau)\le d\,D_P(B_{k,i},A_{i+1,k-i-1})$, and by Lemma~\ref{bt:lem:defsum}(3) and $\deg z\ge0$, for every finite set $\mathcal P'$ of primes,
\[
 \sum_{P\in\mathcal P'}\log P\sum_{k,i}D_P(B_{k,i},A_{i+1,k-i-1})\le X:=\deg y+\deg y'+8R(4R+1).
\]

\emph{Step 3: the exceptional set.} By \eqref{bt:eq:distdelta},
\[
 f(P,\tau)=\operatorname{dist}(z_P,U)^2/(8R),\qquad g(P)=\sum_{k,i}D_P(B_{k,i},A_{i+1,k-i-1})
\]
satisfy the hypotheses of Lemma~\ref{lem:pairs}(2). With $\varepsilon=\theta^2/(8R)$, $\operatorname{dist}(z_P,U)\le\theta$ holds on $\mathcal S$ outside $2X/\varepsilon=16RX/\theta^2$.

\emph{The special case.} Let $y$ be $(\rho_*,D_0)$-bounded and $y'=k\mathbf 1_T$. Then $y'$ has the steps $\mathcal V,T,0\in\mathfrak L^{\rm st}$ at the integer thresholds $0,k$ with $k\le\rho_*$, so both are $\rho_*$-bounded; $\deg y\le D_0$ and $\deg y'=-k\deg T\le\rho_*Q^9D_0$. By Lemma~\ref{c0:lem:rhoD}, $D_0\ge20\rho_*^2$, so $8\rho_*(4\rho_*+1)\le40\rho_*^2\le2D_0$ and $X\le(3+Q^9\rho_*)D_0\le2Q^9\rho_*D_0$.

With $R=\rho_*$ and $\theta=Q^{-60}$, the exceptional set is at most $32Q^{129}\rho_*^2D_0\le Q^{130}\rho_*^2D_0\le\mu$, by Lemma~\ref{c0:lem:rhoD}.
\end{proof}

\begin{lemma}[Box sums at $q$ and transfer]\label{bt:lem:dgb}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $R\ge1$ be an integer, $y,z\in\mathfrak F^{\rm st}$ $R$-bounded, $X=\deg y+\deg z+8R(4R+1)$ and $\tau>0$. Then
\begin{enumerate}
\item with $B_q$ as defined in \S\ref{c0:sss:q}, $B_P$ defined in the same way by $\operatorname{loc}_P$ (Remark~\ref{bt:rem:anyprime}), and the notation of Lemma~\ref{bt:lem:defsum} with $y'=z$: $B_P(y,z)\le\sum_{k,i}D_P(B_{k,i},A_{i+1,k-i-1})$ for every prime $P$, hence, for every finite set $T$ of primes,
\[
 \deg(y\boxplus z)+\sum_{P\in T}\log P\cdot B_P(y,z)\le\deg y+\deg z+8R(4R+1);
\]
in particular $\deg(y\boxplus z)+\log P\cdot B_P(y,z)\le\deg y+\deg z+8R(4R+1)$ for every prime $P$, and $\deg(y\boxplus z)\le\deg y+\deg z+8R(4R+1)$;
\item on $\mathcal S$ outside $\frac{16R}{\tau^2}X+\frac4{\tau^2}\bigl(2R(\deg y+\deg z)+16R^2\bigr)$: $\operatorname{dist}((y\boxplus z)_P,y_P\boxplus z_P)\le\tau$ and $\operatorname{dist}(y,z)\le\operatorname{dist}(y_P,z_P)+\tau$; moreover $(hy)_P=h\cdot y_P$ for $h\in\mathcal G$.
\end{enumerate}
\end{lemma}

\begin{proof}
The reductions are those of Proposition~\ref{rp:inp:model}.

(1) With the notation of Lemma~\ref{bt:lem:defsum} ($y'=z$), the integrand of $B_q(y,z)$ is constant on each interval $(k-1,k]$, with value $B_k=\operatorname{rel}\bigl((z'_{\ge k})_q,\bigvee_i(A_{i,k-i})_q\bigr)$, $z'=y\boxplus z$. Put
\[
 X_i=(B_{k,i})_q,\qquad W_i=\bigvee_{i'\le i}(A_{i',k-i'})_q.
\]
By (S0) and Step~0 of the proof of Proposition~\ref{bt:prop:building}, $\operatorname{rel}(U\vee C,V\vee C)=\operatorname{rel}(U,V\vee C)\le\operatorname{rel}(U,V)$ for $U,V,C\in\mathfrak B$; with the triangle inequality of Step~0 and (S3),
\[
 \operatorname{rel}(X_{i+1},W_{i+1})\le\operatorname{rel}\bigl(X_{i+1},X_i\vee(A_{i+1,k-i-1})_q\bigr)+\operatorname{rel}(X_i,W_i)=D_q(B_{k,i},A_{i+1,k-i-1})+\operatorname{rel}(X_i,W_i),
\]
and $X_{-R}=W_{-R}$; so $B_k\le\sum_iD_q(B_{k,i},A_{i+1,k-i-1})$, and, as $B_k=0$ for $k\notin[1-2R,2R]$ (for $k\le-2R$, $A_{-R,k+R}=\mathcal V=z'_{\ge k}$; for $k>2R$, $A_{i,k-i}=0=z'_{\ge k}$ for $-R\le i\le R$),
\[
 B_q(y,z)=\sum_{k=-2R}^{2R}B_k\le\sum_{k,i}D_q(B_{k,i},A_{i+1,k-i-1}).
\]
This argument uses of $q$ only (S0), (S3) and Step~0 of the proof of Proposition~\ref{bt:prop:building}, which hold at every prime by Remark~\ref{bt:rem:anyprime} (they are verified in Proposition~\ref{bt:prop:building}); so it applies verbatim with a prime $P$ in place of $q$.

Multiplying by $\log P$, summing over $P\in T$ and applying Lemma~\ref{bt:lem:defsum}(3) with $\mathcal P'=T$ gives the display; $T=\{P\}$ gives the single-prime bound, and the last assertion of (1) follows from $B_P\ge0$.

(2) Lemma~\ref{inp:liouvillebt} with $\theta=\tau$, Lemma~\ref{bt:lem:distP} with $\varepsilon=\tau^2/2$ and Lemma~\ref{lem:pairs}(1); the last assertion is (M3).
\end{proof}

\subsection{The degree atom}\label{bt:sss:E}
We prove Proposition~\ref{prop:degatom}: (E) from (Rep), (Q5), the calculus of Lemma~\ref{rp:lem:calc} and (G) of Proposition~\ref{c0:inp:realcalc}, (U1) and (U2) from Proposition~\ref{c0:prop:atoms}, and (U3) from the approximation calculus below, Lemma~\ref{c0:lem:Ex} and Lemma~\ref{inp:liouvillebt}; the point $y_r$ of (E) is constructed from (Rep3) and (G). We use the notation of \S\ref{rp:sss:setting}; $\eta_i=\lambda/Q^i$.

\begin{definition}\label{bt:def:approx}
Let $e,m\ge0$. A filtration $y\in\mathfrak F$ is \emph{approximated with error $e$ outside $m$} if the following holds on $\mathcal S$ outside $m$: for every reduction $E$ of $Z^0$ with closeness $10\pi$ there is a point $x\in\mathfrak F_P$ with $h\cdot x=x$ for every $h\in\mathcal G$ with $h\cdot E_{\alpha,I}=E_{\alpha,I}$ for all $(\alpha,I)$, and $\operatorname{dist}(y_P,x)\le e$.
\end{definition}

Thus $y$ satisfies the hypotheses of (Q2) with error $e$ if and only if $y$ is $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded and approximated with error $e$ outside $Q^{10}\mu$.

\begin{lemma}[Approximation calculus]\label{bt:lem:approx}
Let $y,y'\in\mathfrak F$, $e,e',m,m',m'',\theta\ge0$ and $\vartheta\ge0$.
\begin{enumerate}
\item For $h\in\mathcal G$ and points $u,u'$ of $\mathfrak F_P$: $h\cdot(\vartheta\cdot u)=\vartheta\cdot(h\cdot u)$ and $h\cdot(u\boxplus u')=(h\cdot u)\boxplus(h\cdot u')$.
\item If $\operatorname{Rz}(Z^0,w^0,a;\,y,e,i,c)$ with $i\ge10$, then $y$ is approximated with error $e$ outside $c\mu$.
\item If $y$ is approximated with error $e$ outside $m$, then $\vartheta\cdot y$ is approximated with error $\vartheta e$ outside $m$.
\item If $y$ is approximated with error $e$ outside $m$, $y'$ with error $e'$ outside $m'$, and $\operatorname{dist}((y\boxplus y')_P,y_P\boxplus y'_P)\le\theta$ holds on $\mathcal S$ outside $m''$, then $y\boxplus y'$ is approximated with error $e+e'+\theta$ outside $m+m'+m''$.
\end{enumerate}
\end{lemma}

\begin{proof}
Here $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization}, of which only the equivariance in (R2) is used, and (M3) is that of the reductions of Proposition~\ref{rp:inp:model}.

(1) By ($\Phi$5), $h$ acts stepwise, by a bijective isometry of $\mathcal P(\mathcal M_P)$ with inverse $h^{-1}$, and $h\cdot0=0$. Hence $(h\cdot(\vartheta\cdot u))_{\ge a}=h(u_{\ge a/\vartheta})=(\vartheta\cdot(h\cdot u))_{\ge a}$ for $\vartheta>0$, and both sides are $0$ for $\vartheta=0$. Let $m=m(u,u')$. For a point $z$, \eqref{rp:eq:CN} for $m$ at $h^{-1}\cdot z$ and the isometry give
\[
 \operatorname{dist}(z,h\cdot m)^2\le\tfrac12\operatorname{dist}(z,h\cdot u)^2+\tfrac12\operatorname{dist}(z,h\cdot u')^2-\tfrac14\operatorname{dist}(h\cdot u,h\cdot u')^2,
\]
so $h\cdot m=m(h\cdot u,h\cdot u')$ by Lemma~\ref{rp:lem:midpoint}(2), and $h\cdot(u\boxplus u')=h\cdot(2\cdot m)=2\cdot(h\cdot m)=(h\cdot u)\boxplus(h\cdot u')$ (Definition~\ref{rp:def:boxplus}).

(2) Let $(P,\tau)\in\mathcal S$ lie outside the exceptional set of measure $c\mu$, and $E$ a reduction of $Z^0$ with closeness $10\pi$. Since $10\pi\le i\pi$, $E$ has closeness $i\pi$, so $x=\xi_P(E,\tau(w^0),a)$ satisfies $\operatorname{dist}(y_P,x)\le e$. If $h\cdot E_{\alpha,I}=E_{\alpha,I}$ for all $(\alpha,I)$, then by the equivariance of (R2), $h\cdot x=\xi_P(h\cdot E,\tau(w^0),a)=x$.

(3) At $(P,\tau)$ outside $m$ and for $E$, $x$ as in Definition~\ref{bt:def:approx}, $(\vartheta\cdot y)_P=\vartheta\cdot y_P$ by (M3), $\vartheta\cdot x$ is fixed by every $h$ fixing $E$ by (1), and $\operatorname{dist}(\vartheta\cdot y_P,\vartheta\cdot x)=\vartheta\operatorname{dist}(y_P,x)\le\vartheta e$ by ($\Phi$1) (for $\vartheta=0$ both points are $0$).

(4) By Lemma~\ref{lem:pairs}(1) the union of the three exceptional sets has measure at most $m+m'+m''$. Outside it, for $E$ with closeness $10\pi$ let $x,x'$ be the points for $y,y'$. By (1), $x\boxplus x'$ is fixed by every $h$ fixing $E$, and by ($\Phi$2)
\[
 \operatorname{dist}\bigl((y\boxplus y')_P,x\boxplus x'\bigr)\le\theta+\operatorname{dist}(y_P\boxplus y'_P,x\boxplus x')\le\theta+e+e' .\qedhere
\]
\end{proof}

\begin{lemma}[Size of a box sum]\label{bt:lem:boxbd}
Let $x\in\mathfrak F$ be $(\rho,D)$-bounded ((viii) before Proposition~\ref{inp:qchar0}; in particular the steps of $x$ lie in $\mathfrak L^{\rm st}$), $T\in\mathfrak L^{\rm st}$ with $-\deg T\le D'$, and $k\ge0$ an integer. Then $x\boxplus k\mathbf 1_T$ is $(\rho+k,\ D+kD'+4(2\rho+k))$-bounded.
\end{lemma}

\begin{proof}
Write
\[
 X_c=x_{\ge c},\qquad Z_c=X_c\vee(T\wedge X_{c-k})\in\mathfrak L^{\rm st}.
\]
As $X_c=X_{\lceil c\rceil}$ and $k\in\Z$, $Z_c=Z_{\lceil c\rceil}$; $Z_c=\mathcal V$ for $c\le-\rho$ and $Z_c=0$ for $c>\rho+k$. Since $X_c\le X_{c-k}$, $X_c\wedge(T\wedge X_{c-k})=T\wedge X_c$, and (Deg) of Proposition~\ref{inp:engchar0} with $D_\ell\ge0$ (Definition~\ref{def:localstr}: $\operatorname{rel}_\ell\ge0$) and $c_0\le4$ gives
\[
 -\deg Z_c\le-\deg X_c-g(c-k)+g(c)+4,\qquad g(c)=\deg(T\wedge X_c).
\]
By \eqref{bt:eq:degnorm}, $\deg Z_c=\deg X_c=0$ for $c\notin(-\rho,\rho+k]$, $g=\deg T$ on $(-\infty,-\rho]$ and $g=0$ on $(\rho,\infty)$. Integrating over $(-\rho,\rho+k]$,
\[
\begin{aligned}
 \deg(x\boxplus k\mathbf 1_T)&\le\deg x+\int_{-\rho}^{\rho+k}\bigl(g(c)-g(c-k)\bigr)dc+4(2\rho+k)\\
 &=\deg x-k\deg T+4(2\rho+k)\le D+kD'+4(2\rho+k),
\end{aligned}
\]
as $\int_A^B(g(c)-g(c-k))\,dc=\int_{B-k}^Bg-\int_{A-k}^Ag$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:degatom}]
Here $q$, $Z^0$, $w^0$, $\Lambda_q$ and $g(c)$ are those of Proposition~\ref{inp:qchar0}, the $\beta_I$ those of Proposition~\ref{inp:monbasis}, the parameters those of Lemma~\ref{ea:lem:params} (with $B=B_{\rm int}$), the model that of Definition~\ref{c0:def:char0data} with the reductions of Proposition~\ref{rp:inp:model}, and $\xi_P$ the functors of Proposition~\ref{rp:prop:realization}, with the transvection jets of Proposition~\ref{rp:inp:realization} (used through Lemma~\ref{rp:lem:calc}).

Fix a stage $r$; put $\omega=\omega_r$, $a=\varpi(0,\omega)$, $c=c_{z_r}$ and $g_r=g(c)$. Since $\omega_l\in\{\tau_l,0\}\subseteq[0,1]$, (Rep3) of Proposition~\ref{c0:prop:rep} gives
\begin{equation}\label{bt:eq:Rzx}
 \operatorname{Rz}\bigl(Z^0,w^0,a;\ x_r,\eta_{60},100,1\bigr).
\end{equation}

\emph{(E), realization.} By \eqref{bt:eq:Rzx}, $x_r$ is $(\rho_*,D_0)$-bounded, hence $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded, and outside $\mu\le Q^{10}\mu$, $\tau(w^0)$ is nondegenerate and $\operatorname{dist}((x_r)_P,\xi_P(E,\tau(w^0),a))\le\eta_{60}\le\lambda/Q^{50}$ for every reduction $E$ with closeness $100\pi$, in particular for every reduction with closeness $10\pi$.

\emph{(E), the step.} By \S\ref{ec:sss:lift}, $\langle\mathrm C(\omega,\gamma_r)\rangle=\langle o',0,\omega,\Gamma_r\rangle$. By (Rep2), $c_o=0$ and $g(0)=1$,
\[
 [\langle\mathrm C(\omega,\gamma_r)\rangle]=x(0,\omega)_{\ge l(0,\omega,\Gamma_r)}=(x_r)_{\ge k_r},
\]
and by (Rep1), $\Gamma_r\sigma\le k_r\le\Gamma_r\sigma+2\eta_4$.

\emph{(E), the displacement.} By Lemma~\ref{lem:engnum}, $|c_{l,I}|\le q^{\epsilon_l}e^{J/Q^{12}}$, so by (Q5) of Proposition~\ref{inp:qchar0}, $\Pr(g_r\cdot Z^0\ne Z^0[c])\le\pi$. Let $\phi:\Z^{\mathcal A}\to\Z^{\mathcal A}$, $\phi(v)=v[c]$ as in (v); it is additive and bijective, with inverse $v\mapsto v[-c]$, and $Z^0[c]=\phi(Z^0)$.

For $\beta=(l,h)$ put $\operatorname{top}\beta=(\beta,0)$, $\operatorname{bot}\beta=(\beta,1)$ and $\chi_\beta=\sum_Ic_{l,I}\beta_I\in\OO_F$; the pair $(\operatorname{top},\operatorname{bot})$ is separated. By (iv), for $v\in\Z^{\mathcal A}$,
\[
\begin{gathered}
 (w^0\phi(v))_{(\beta,0)}=\sum_I\beta_I\bigl(v_{(\beta,0),I}+c_{l,I}v_{(\beta,1),\varnothing}\bigr)=(w^0v)_{(\beta,0)}+\chi_\beta(w^0v)_{(\beta,1)},\\
 (w^0\phi(v))_{(\beta,1)}=(w^0v)_{(\beta,1)},
\end{gathered}
\]
so the transport of $w^0$ by $\phi$ is $T_{\chi}w^0$. Lemma~\ref{rp:lem:calc}(2) (with $Z'=Z^0$, $g=g_r$, $i=99$, $i'=1$) and \eqref{bt:eq:Rzx} give $\operatorname{Rz}(Z^0,T_{\chi}w^0,a;\,g_rx_r,\eta_{60},99,1)$. Since $a_{(\beta,0),j}=0$, $a^{\ge j}_{\operatorname{top}\beta}=0\le a^{\ge j}_{\operatorname{bot}\beta}$ $(0\le j<n)$, and Lemma~\ref{rp:lem:calc}(6) gives
\[
 \operatorname{Rz}\bigl(Z^0,w^0,a;\ g_rx_r,\eta_{60},99,1\bigr).
\]
The family $Z^0$, with $\Sigma$ the set of pairs $\alpha=(\beta,\varepsilon)$, $\epsilon(\beta,\varepsilon)=\varepsilon$ and $\hat w=w^0$ satisfies the hypotheses of Proposition~\ref{c0:inp:realcalc}: its sizes are $z_{\alpha,I}\ge t^2$ by (iv), and it has $2b\cdot2^r\le Q^{60}2^r$ entries. By (G), with $y=g_rx_r$, $y'=x_r$, both weights equal to $a$, closeness $99\pi$ and $100\pi$ and classes $1+1\le Q^{59}$,
\[
 \operatorname{dist}(g_rx_r,x_r)\le\bigl|a-a\bigr|_G+2\eta_{60}+\tfrac12\le\frac{2\lambda}{Q^{60}}+1 .
\]

\emph{(E), the point $y_r$.} Put $N=Q^{20}$ and, for $\beta=(l,h)$, $r_\beta=\lfloor N\omega_l\rfloor\in\{0,\dots,N\}$, $x_\beta=x(0,e_\beta)$ and $a_\beta=\varpi(0,e_\beta)$. By (Rep3) and Lemma~\ref{rp:lem:calc}(5), $\operatorname{Rz}(Z^0,w^0,r_\beta a_\beta;\,r_\beta\cdot x_\beta,r_\beta\eta_{60},100,r_\beta+1)$, and $\operatorname{Rz}(Z^0,w^0,Na;\,N\cdot x_r,N\eta_{60},100,N+1)$.

Let $y$ be the box sum of the $r_\beta\cdot x_\beta$ over the $b\le Q$ basic coordinates, taken in some order. By Lemma~\ref{rp:lem:calc}(4), applied $b-1$ times (all classes are at most $b(N+2)\le Q^{22}$),
\[
 \operatorname{Rz}\Bigl(Z^0,w^0,a^\sharp;\ y,\ \sum_\beta r_\beta\eta_{60}+b-1,\ 100,\ b(N+2)\Bigr),\qquad a^\sharp=\sum_\beta r_\beta a_\beta .
\]
The weight $\tilde a=Na-a^\sharp$ is supported on the entries $((\beta,1),h)$, with $\tilde a_{(\beta,1),h}=N\omega_l-r_\beta\in[0,1)$; as $G_\kappa(((\beta,1),h),((\beta,1),h))=(h+1)\kappa\le Q\kappa$, $\kappa=\sigma^2\le\frac{41}{100}\lambda^2$ (Lemma~\ref{ea:lem:params}, $0.64^2\le0.41$) and $b\le Q$, $|\tilde a|_G^2\le Q^2\lambda^2$. By (G) of Proposition~\ref{c0:inp:realcalc} (closeness $100\pi$, classes $N+1+b(N+2)\le Q^{59}$),
\[
 \operatorname{dist}(N\cdot x_r,y)\le Q\lambda+N\eta_{60}+(QN\eta_{60}+Q)+1 .
\]
Put $y_r=N^{-1}\cdot y$. By ($\Phi$1), $\operatorname{dist}(x_r,y_r)=N^{-1}\operatorname{dist}(N\cdot x_r,y)\le\lambda/Q^{19}+(Q+1)\eta_{60}+2Q^{-19}\le\lambda/Q^{10}$, as $\lambda\ge Q^{60}$. For the steps: $(y_r)_{\ge0}=y_{\ge0}$; for step-finite points $(u+u')_{\ge0}\ge u_{\ge0}\wedge u'_{\ge0}$ (take $a=0$ in the definition of the sum), and $(r_\beta\cdot x_\beta)_{\ge0}$ is $(x_\beta)_{\ge0}$ if $r_\beta\ge1$ and $\mathcal V$ if $r_\beta=0$.

Hence $y_{\ge0}\ge\bigwedge_\beta(x_\beta)_{\ge0}$. The coordinate step of weight one at $\beta$ is $[\langle o',0,e_\beta,0\rangle]=(x_\beta)_{\ge l(0,e_\beta,0)}\le(x_\beta)_{\ge0}$, by (Rep2) and $l(0,e_\beta,0)\ge0$ (Rep1). So every $S\in\mathfrak L$ below every coordinate step of weight one satisfies $S\le(y_r)_{\ge0}$.

\emph{(U1), (U2).} By \eqref{bt:eq:Rzx}, $x_r$ is $(\rho_*,D_0)$-bounded: its steps lie in $\mathfrak L^{\rm st}$, $(x_r)_{\ge s}=(x_r)_{\ge\lceil s\rceil}$ $(s\in\R)$, $(x_r)_{\ge-\rho_*}=\mathcal V$ and $(x_r)_{\ge\rho_*+1}=0$; so $x_r$ is $\rho_*$-bounded (Definition~\ref{bt:def:filt}), and $8\rho_*\le J/Q^{60}$ by (iii) before Proposition~\ref{inp:qchar0}.

By Proposition~\ref{c0:prop:atoms}, $\|\bar x_r\|\le Q\lambda$ and $\deg x_r-\log q\cdot b(x_r;\Lambda_q)=\tilde\Phi_{\Lambda_q}(x_r)\le2\lambda^2J/Q^9$.

\emph{(U3).} Let $T$ be as in (U) and $k=\lceil\lambda/Q^4\rceil$; then $1\le k\le\lambda\le\rho_*$. Here $T=[\mathsf y]$ for the expression $\mathsf y=\mathsf x\vee\mathsf x'$ or $\mathsf x\wedge\mathsf x'$, whose atoms are of bounded type, with $|\mathsf y|=|\mathsf x|+|\mathsf x'|\le w\le Q$.

By Lemma~\ref{c0:lem:Ex} with $v=\ast$ (and its parameter $h=1$), $T\in\mathfrak L^{\rm st}$ and $-\deg T\le Q^9D_0$; by Steps~1 and~3 of its proof, on $\mathcal S$ outside $4Q\mu$, for every reduction $E$ of $Z^0$ with closeness $10\pi\le90\pi$, $\operatorname{dist}((\mathbf 1_T)_P,\mathbf 1_{R_{\mathsf y}(E)})\le Q^{-15}$, and $\mathbf 1_{R_{\mathsf y}(E)}$ is fixed by every $g'\in\mathcal G$ fixing $E$.

So $\mathbf 1_T$ is approximated with error $Q^{-15}$ outside $4Q\mu$. Lemma~\ref{bt:lem:boxbd} with $(\rho,D,D')=(\rho_*,D_0,Q^9D_0)$ shows that $z=x_r\boxplus k\mathbf 1_T$ is $(2\rho_*,D_0+Q^9\rho_*D_0+12\rho_*)$-bounded; as $\rho_*,D_0\ge1$ and $Q\ge100$, $z$ is $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded.

By Lemma~\ref{bt:lem:approx}(2) and \eqref{bt:eq:Rzx}, $x_r$ is approximated with error $\eta_{60}$ outside $\mu$; by Lemma~\ref{bt:lem:approx}(3), $k\cdot\mathbf 1_T$ is approximated with error $k/Q^{15}$ outside $4Q\mu$.

The box sum $z$ of Definition~\ref{bt:def:box} is the sum $\boxplus$ of the points $x_r$ and $k\cdot\mathbf 1_T$ (the remark after Definition~\ref{bt:def:box}). The hypotheses of the special case of Lemma~\ref{inp:liouvillebt} hold (above); by it and Lemma~\ref{bt:lem:approx}(4), $z$ is approximated with error $\eta_{60}+k/Q^{15}+Q^{-60}$ outside $(2+4Q)\mu\le Q^{10}\mu$.
\end{proof}

\subsection{The finite-dimensional model}\label{bt:sss:model}
We prove the local index inequality (X3) of Proposition~\ref{bt:inp:building} in the finite-dimensional model (Lemma~\ref{bt:lem:pos}): $\mathcal V$ is a finite-dimensional vector space over $F$, $N=\dim_\Q\mathcal V$, $\lambda(S)=\dim_\Q S/N$ for the $F$-subspaces $S\in\mathfrak L$, and the local lattices come from a lattice $\mathcal V_\Z\subset\mathcal V$ of rank $N$:
\begin{equation}\label{bt:eq:localq}
 \mathcal V_q=\mathcal V\otimes\Q_q,\quad o_q=\mathcal V_\Z\otimes\Z_q,\quad S_q=o_q\cap(S\otimes\Q_q),\quad D_q(S,S')=\frac1N\operatorname{length}_{\Z_q}\frac{(S+S')_q}{S_q+S'_q};
\end{equation}
$\mathcal G$ acts by $\Q$-linear automorphisms $h$ of $\mathcal V$ with $h\mathcal V_\Z=\mathcal V_\Z$ and $h\mathfrak L=\mathfrak L$. Below, subspaces are $\Q$-subspaces of $\mathcal V$ (or $\Q_q$-subspaces of $\mathcal V_q$); $v=v_q$ is the valuation of $\Q_q$ and $S_{\Q_q}=S\otimes\Q_q$.

\emph{Norms.} Let $E$ be a finite-dimensional $\Q_q$-vector space. A \emph{norm} on $E$ is a map $\alpha:E\to\R\cup\{\infty\}$ with $\alpha(u)=\infty\Leftrightarrow u=0$, $\alpha(cu)=v(c)+\alpha(u)$ $(c\in\Q_q)$ and $\alpha(u+u')\ge\min(\alpha(u),\alpha(u'))$. A basis $f$ of $E$ \emph{splits} $\alpha$ if $\alpha(\sum_ic_if_i)=\min_i(v(c_i)+\alpha(f_i))$.

In the model, $X_q$ is the set of norms on $\mathcal V_q$, with $(hn)(u)=n(h^{-1}u)$ and origin $o_q(u)=\max\{t\in\Z:u\in q^to_q\}$; every $\Z_q$-basis of the lattice $o_q$ splits the norm $o_q$, with values $0$.

\begin{lemma}\label{bt:lem:GI}
Let $\alpha,\alpha'$ be norms on $E$ and $E'\subseteq E$ a subspace.
\begin{enumerate}
\item[(a)] Some basis of $E$ splits $\alpha$ \cite{GI}.
\item[(b)] Some basis of $E$ splits $\alpha$ and $\alpha'$ \cite{GI}.
\item[(c)] Some basis of $E$ that splits $\alpha$ contains a basis of $E'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) are proved in \cite{GI}. (c) By (a), $\alpha$ is split by some $f$, so $\alpha$ takes values in the discrete closed set $\bigcup_i(\alpha(f_i)+\Z)$, and $\alpha(u)\to\infty$ if and only if the coordinates of $u$ in $f$ tend to $0$. For $u\notin E'$ the set $\{\alpha(u+u'):u'\in E'\}$ is bounded above: otherwise $u+u'_m\to0$ for some $u'_m\in E'$, and $u\in E'$ as $E'$ is closed.

Hence $\bar\alpha(u+E')=\max_{u'\in E'}\alpha(u+u')$ exists, and $\bar\alpha$ is a norm on $E/E'$. Let $M=\dim E$ and $k=\dim E'$. By (a) choose a basis $h_1,\dots,h_k$ of $E'$ splitting $\alpha|_{E'}$ and a basis $\bar u_{k+1},\dots,\bar u_M$ of $E/E'$ splitting $\bar\alpha$, and lifts $u_j$ with $\alpha(u_j)=\bar\alpha(\bar u_j)$. For $u=\sum_jb_ju_j$,
\[
 \bar\alpha(\bar u)=\min_j(v(b_j)+\alpha(u_j))\le\alpha(u)\le\bar\alpha(\bar u),
\]
so $\alpha(u)=\bar\alpha(\bar u)\ge\alpha(u+w)$ for $w\in E'$. If $\alpha(w)<\alpha(u)$, then $\alpha(u+w)=\alpha(w)$; if $\alpha(w)\ge\alpha(u)$, then $\alpha(u)\le\alpha(u+w)\le\alpha(u)$. In both cases $\alpha(w+u)=\min(\alpha(w),\alpha(u))$, and $\alpha(w)=\min_j(v(a_j)+\alpha(h_j))$ for $w=\sum_ja_jh_j$. Hence $h_1,\dots,h_k,u_{k+1},\dots,u_M$ splits $\alpha$.
\end{proof}

For a norm $\alpha$ on $E$, $k=\dim E$ and $0\ne\omega\in\wedge^kE$ ($\wedge^0E=\Q_q$) put $\operatorname{vol}_\alpha(\omega)=\sum_{j=1}^k\alpha(g_j)+v(c)$, where $\omega=c\,g_1\wedge\dots\wedge g_k$ for a basis $g$ splitting $\alpha$.

\begin{lemma}[Hadamard inequality]\label{bt:lem:hadamard}
For every basis $u$ of $E$ with $\omega=c_u\,u_1\wedge\dots\wedge u_k$, $\sum_j\alpha(u_j)+v(c_u)\le\operatorname{vol}_\alpha(\omega)$, with equality if $u$ splits $\alpha$. In particular $\operatorname{vol}_\alpha$ is well defined, and $\operatorname{vol}_\alpha(c\omega)=v(c)+\operatorname{vol}_\alpha(\omega)$.
\end{lemma}

\begin{proof}
Let $g$ split $\alpha$, $\omega=c_g\,g_1\wedge\dots\wedge g_k$, and $u_j=\sum_iA_{ij}g_i$. Then $\alpha(u_j)=\min_i(v(A_{ij})+\alpha(g_i))$, $c_g=c_u\det A$, and
\[
 v(\det A)\ge\min_\sigma\sum_jv(A_{\sigma(j)j})\ge\min_\sigma\sum_j\bigl(\alpha(u_j)-\alpha(g_{\sigma(j)})\bigr)=\sum_j\alpha(u_j)-\sum_i\alpha(g_i),
\]
the minimum over permutations $\sigma$. Hence
\[
 \sum_j\alpha(u_j)+v(c_u)=\sum_j\alpha(u_j)+v(c_g)-v(\det A)\le\sum_i\alpha(g_i)+v(c_g).
\]
If $u$ splits $\alpha$, exchange $u$ and $g$.
\end{proof}

For $n\in X_q$, a subspace $W\subseteq\mathcal V_q$ of dimension $k$, $0\ne\omega\in\wedge^kW$ and $S\in\mathfrak L$ put
\begin{equation}\label{bt:eq:bW}
 b_W(n)=\frac1N\Bigl(\operatorname{vol}_{n|_W}(\omega)-\operatorname{vol}_{o_q|_W}(\omega)\Bigr),\qquad \lambda_q(n)=b_{\mathcal V_q}(n),\qquad b(S_q;n)=b_{S_{\Q_q}}(n);
\end{equation}
by Lemma~\ref{bt:lem:hadamard} this does not depend on $\omega$, and $b_0(n)=0$, $\lambda_q(o_q)=0$.

\begin{lemma}[Local index inequality]\label{bt:lem:pos}
For subspaces $S,S'$ of $\mathcal V$ and every $n\in X_q$, with $D_q$ as in \eqref{bt:eq:localq},
\[
 b(S_q;n)+b(S'_q;n)-D_q(S,S')\le b\bigl((S+S')_q;n\bigr)+b\bigl((S\cap S')_q;n\bigr).
\]
\end{lemma}

\begin{proof}
Let $A=S_{\Q_q}$, $B=S'_{\Q_q}$; then $A+B=(S+S')_{\Q_q}$ and $A\cap B=(S\cap S')_{\Q_q}$. Call a triple $(c,a,b)$ of families of vectors \emph{admissible} if $c$ is a basis of $A\cap B$, $(c,a)$ a basis of $A$ and $(c,b)$ a basis of $B$; then $(c,a,b)$ is a basis of $A+B$. For a norm $\alpha$ on $\mathcal V_q$ put
\[
 \epsilon_\alpha=\operatorname{vol}_{\alpha|_{A+B}}(c\wedge a\wedge b)+\operatorname{vol}_{\alpha|_{A\cap B}}(c)-\operatorname{vol}_{\alpha|_A}(c\wedge a)-\operatorname{vol}_{\alpha|_B}(c\wedge b),
\]
where $c\wedge a$ is the wedge product of the vectors of $c$ and then of $a$. Another admissible choice is $(cM,\,aM_a+cX,\,bM_b+cY)$ with invertible $M,M_a,M_b$; the four wedge products are multiplied by $\det M\det M_a\det M_b$, $\det M$, $\det M\det M_a$, $\det M\det M_b$, and by Lemma~\ref{bt:lem:hadamard} $\epsilon_\alpha$ does not change. By \eqref{bt:eq:bW},
\[
 N\bigl(b(S_q;n)+b(S'_q;n)-b((S+S')_q;n)-b((S\cap S')_q;n)\bigr)=\epsilon_{o_q}-\epsilon_n .
\]
\emph{$\epsilon_n\ge0$.} By Lemma~\ref{bt:lem:GI}(c) for $n|_A$, choose $(c,a)$ splitting $n|_A$ with $c$ a basis of $A\cap B$; then $c$ splits $n|_{A\cap B}$. By Lemma~\ref{bt:lem:GI}(c) for $n|_B$ choose a basis $(c'',b)$ of $B$ splitting $n|_B$ with $c''=cM$ a basis of $A\cap B$. By Lemma~\ref{bt:lem:hadamard},
\[
 \operatorname{vol}_{n|_B}(c\wedge b)-\operatorname{vol}_{n|_{A\cap B}}(c)=\operatorname{vol}_{n|_B}(c''\wedge b)-\operatorname{vol}_{n|_{A\cap B}}(c'')=\textstyle\sum n(b),
\]
$\operatorname{vol}_{n|_A}(c\wedge a)-\operatorname{vol}_{n|_{A\cap B}}(c)=\sum n(a)$, $\operatorname{vol}_{n|_{A\cap B}}(c)=\sum n(c)$, and $\operatorname{vol}_{n|_{A+B}}(c\wedge a\wedge b)\ge\sum n(c)+\sum n(a)+\sum n(b)$. Hence $\epsilon_n\ge0$.

\emph{$\epsilon_{o_q}=ND_q(S,S')$.} The lattices $o_q\cap A\cap B\subseteq o_q\cap A$, $o_q\cap B$ and $o_q\cap W\subseteq o_q$ $(W\in\{A,B,A\cap B,A+B\})$ are saturated, hence direct summands. Choose a $\Z_q$-basis $c$ of $o_q\cap A\cap B$, and extend it to bases $(c,a)$ of $o_q\cap A$ and $(c,b)$ of $o_q\cap B$. A $\Z_q$-basis of $o_q\cap W$ extends to a basis of $o_q$, so it splits $o_q|_W$ with values $0$.

Hence
\[
 \operatorname{vol}_{o_q|_A}(c\wedge a)=\operatorname{vol}_{o_q|_B}(c\wedge b)=\operatorname{vol}_{o_q|_{A\cap B}}(c)=0.
\]
The basis $(c,a,b)$ spans $L_1=o_q\cap A+o_q\cap B$, a lattice of full rank in $A+B$ contained in $L_2=o_q\cap(A+B)$. If $e$ is a $\Z_q$-basis of $L_2$ and $c\wedge a\wedge b=u\,e_1\wedge\dots$, then $v(u)=\operatorname{length}(L_2/L_1)$ (elementary divisors), so $\operatorname{vol}_{o_q|_{A+B}}(c\wedge a\wedge b)=\operatorname{length}(L_2/L_1)=ND_q(S,S')$ by \eqref{bt:eq:localq}.

Therefore $N(b(S_q;n)+b(S'_q;n)-b((S+S')_q;n)-b((S\cap S')_q;n))=ND_q(S,S')-\epsilon_n\le ND_q(S,S')$.
\end{proof}

In the model, (G) of Proposition~\ref{bt:inp:building} holds if $h\mathfrak L^{\rm st}=\mathfrak L^{\rm st}$ and $\deg$ is $\mathcal G$-invariant on $\mathfrak L^{\rm st}$, and \eqref{bt:eq:degnorm} holds if $0,\mathcal V\in\mathfrak L^{\rm st}$ and $\deg0=\deg\mathcal V=0$; with the Euclidean Arakelov degree of Remark~\ref{rem:degmodel} and $\mathcal G$ acting by isometries preserving $\mathcal V_\Z$, the degree is invariant and $c_0=0$.

\subsection{Values of pencils and barycentres}\label{bt:sss:bary}
We prove the fibre theorem for the pencils of Definition~\ref{c0:L7:def:pencil} (Proposition~\ref{bt:prop:fibre}), which gives (P2) of Proposition~\ref{c0:inp:pencil}, and the realization (B1) of barycentres (Proposition~\ref{bt:prop:bary}), used in \S\ref{c0:sss:L7}. Throughout, $k,R,H\ge1$, the nodes $N_1,\dots,N_k$, the filtrations $z_v=y_v$ and $W_e$, $C(s)$ are as in Definition~\ref{c0:L7:def:pencil}, and $x=kR$. For a matrix $t$ over $\OO_F$ with $|\iota|$ columns and $S\in\mathcal D_F(\iota)$ put, as for integer matrices in \S\ref{c0:sss:L7},
\[
 \delta^F_\ell(t,S)=\frac1d\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(t^\flat S),\,t^\flat\operatorname{loc}_\ell(S)\bigr),\qquad \delta_F(t,S)=\sum_\ell\log\ell\cdot\delta^F_\ell(t,S),
\]
and $h_t=\max_{k,i}h_\infty(t_{ki})$. For a prime $P$ and a ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$ let $\bar\tau(t)$ be the matrix with entries $\bar\tau(t_{ki})$; for integer $t$ it is the reduction of $t$ modulo $P$.

\begin{lemma}[Matrices over $\OO_F$]\label{bt:lem:OFmat}
Let $t\in\OO_F^{\kappa\times\iota}$ and $S\in\mathcal D_F(\iota)$.
\begin{enumerate}
\item If $t$ is injective on $F^\iota$ and $S\in\mathrm{St}_F(\iota)$, then
\[
 \deg_F(tS)\ge\deg_FS-\lambda_F(S)\bigl(8(1+\log d)^2+h_t\bigr)-|\kappa|\log\bigl(1+2d|\iota|\bigr).
\]
\item If $t$ is invertible over $F$ and $t^{-1}$ has entries in $\OO_F$, then $\operatorname{loc}_\ell(tS)=t^\flat\operatorname{loc}_\ell(S)$ for every prime $\ell$.
\item For every prime $P$ and every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$, $\bar\tau(t)\operatorname{red}_\tau(S)\subseteq\operatorname{red}_\tau(tS)$; and, for every prime $P$, with the sum over the $\tau$ with $(P,\tau)\in\mathcal S$,
\[
 \sum_\tau\overline{\operatorname{rel}}_P\bigl(\operatorname{red}_\tau(tS),\,\bar\tau(t)\operatorname{red}_\tau(S)\bigr)\le d\,\delta^F_P(t,S).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $a\in\OO_F$ put $\mathrm L^C_a=C(\mathrm L_a\oplus\mathrm L_a)C^{-1}\in\Z^{2d\times2d}$, and let $t^C\in\Z^{(\kappa\times[2d])\times(\iota\times[2d])}$ have the blocks $\mathrm L^C_{t_{ki}}$. With $\Xi$ as in the proof of Lemma~\ref{c0:L7:lem:degF}, $(1_\kappa\otimes C)(t^\flat\oplus t^\flat)=t^C(1_\iota\otimes C)$, so
\[
 \Xi(tS)=(1_\kappa\otimes C)(t^\flat S\oplus t^\flat S)=t^C\,\Xi(S),
\]
and $t^C$ is injective over $\Q$. By Proposition~\ref{c0:prop:model}(2) and Proposition~\ref{md:prop:basis},
\[
 |t^C|\le e^{8(1+\log d)^2}\max\bigl(1,\max_{k,i}\overline{|t_{ki}|}\bigr),
\]
so $\log|t^C|\le8(1+\log d)^2+h_t$; every covector of $t^C$ has at most $2d|\iota|$ nonzero entries, so $w(t^C)\le2d|\kappa|\log(1+2d|\iota|)$. (D4) for $t^C$ and $\Xi(S)$, $\delta_\Q\ge0$ and \eqref{c0:L7:eq:Xi} give
\[
 2d\deg_F(tS)\ge2d\deg_FS-2d\lambda_F(S)\bigl(8(1+\log d)^2+h_t\bigr)-2d|\kappa|\log(1+2d|\iota|).
\]

(2) $t^\flat$ and $(t^{-1})^\flat=(t^\flat)^{-1}$ are integer matrices. By (RM2),
\[
 \begin{gathered}
 t^\flat\operatorname{loc}_\ell(S)\subseteq\operatorname{loc}_\ell(tS),\\
 (t^\flat)^{-1}\operatorname{loc}_\ell(tS)\subseteq\operatorname{loc}_\ell(t^{-1}tS)=\operatorname{loc}_\ell(S).
 \end{gathered}
\]

(3) Put
\[
 Z'=\operatorname{red}_P(t^\flat S),\qquad Z=t^\flat\operatorname{red}_P(S).
\]
By \eqref{c0:eq:redaxiom} for the integer matrix $t^\flat$, $Z\subseteq Z'$ and
\[
 \overline{\operatorname{rel}}_P(Z',Z)\le\mathrm D^\Q_P(t^\flat,S)=d\,\delta^F_P(t,S).
\]
As in the proof of Lemma~\ref{c0:lem:stable},
\[
 \bigl(\Pi^\kappa_\tau t^\flat\bigr)_{k,(i,j)}=\sum_{j'}\bar\tau(\omega_{j'})(\mathrm L_{t_{ki}})_{j'j}=\bar\tau(t_{ki}\omega_j)=\bigl(\bar\tau(t)\Pi^\iota_\tau\bigr)_{k,(i,j)},
\]
so $\Pi^\kappa_\tau Z=\bar\tau(t)\operatorname{red}_\tau(S)$ and $\Pi^\kappa_\tau Z'=\operatorname{red}_\tau(tS)$; this gives the inclusion, for every ring homomorphism $\tau$. For the inequality, $\tau$ runs over the $\tau$ with $(P,\tau)\in\mathcal S$. By Lemma~\ref{c0:lem:nfmodel}(1), $tS\in\mathcal D_F(\kappa)$, so $\rho_\kappa(a)Z'\subseteq Z'$ by Lemma~\ref{c0:lem:stable}; and $\rho_\kappa(a)t^\flat=(at)^\flat=t^\flat\rho_\iota(a)$ gives $\rho_\kappa(a)Z\subseteq Z$.

By Lemma~\ref{c0:lem:lift} the $\bar\tau$ are pairwise distinct, and Lemma~\ref{c0:lem:eigen} with $\chi_\tau=\bar\tau$, $\Pi_\tau=\Pi^\kappa_\tau$, $\rho=\rho_\kappa$ gives the inequality.
\end{proof}

\begin{lemma}[Division by $X-s$]\label{bt:lem:division}
Let $s\in\OO_F\setminus\{N_1,\dots,N_k\}$ and $e\ge1$.
\begin{enumerate}
\item For $Q_1\in W_F^{[e-1]}$, $(X-s)Q_1\in W_e$ if and only if $Q_1\in W_{e-1}$; and $W_e\cap\operatorname{ev}_s^{-1}(0)=(X-s)W_{e-1}$.
\item $\lambda_F(W_e)=\sum_{j=1}^e\lambda_F(\operatorname{ev}_sW_j)$.
\item Let $\mu=\{(v,j):1\le v\le k,\ 0\le j<2R\}$, $t\in\Z^{\mu\times[2x]}$ the matrix of $P\mapsto(c_j(P;N_v))_{(v,j)}$ and $\Lambda=\bigoplus_{(v,j)\in\mu}(z_v)_{\ge R-j}$. Then $t$ is invertible over $\Q$, $W_{2x}=t^{-1}\Lambda$ and
\[
 \lambda_F(W_{2x})=\sum_{v=1}^k\sum_{b=1-R}^R\lambda_F\bigl((z_v)_{\ge b}\bigr).
\]
\item Let $\sigma\in\OO_F^{[e]\times[e]}$ be the matrix of $P\mapsto P(X+s)$, $\sigma_{ji}=\binom ij s^{i-j}$, and $W^s_e=\sigma W_e$. Then $\sigma^{-1}$ has entries in $\OO_F$, $h_\sigma\le(e-1)(\log2+h_\infty(s))$, $\operatorname{ev}_0W^s_e=\operatorname{ev}_sW_e$, and for $Q_1\in W_F^{[e-1]}$, $XQ_1\in W^s_e$ if and only if $Q_1\in W^s_{e-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $X-s=(N_v-s)+(X-N_v)$, $c_j((X-s)Q_1;N_v)=(N_v-s)c_j(Q_1;N_v)+c_{j-1}(Q_1;N_v)$ $(c_{-1}=0)$. Since $N_v-s\ne0$ and the steps of $z_v$ are $F$-subspaces (Lemma~\ref{c0:lem:nfmodel}(1)), the proof of Lemma~\ref{c0:L7:lem:pencil}(3) applies with $X-s$ in place of $X$. If $P\in W_F^{[e]}$ and $P(s)=0$, then $P=P-P(s)=\sum_ip_i(X^i-s^i)=(X-s)Q_1$ with $Q_1\in W_F^{[e-1]}$.

(2) The matrix of $Q_1\mapsto(X-s)Q_1$ has a left inverse over $F$ (division by $X-s$), so by (1) and Lemma~\ref{c0:lem:lambda}(4) (both ways), $\lambda_F(W_e\cap\operatorname{ev}_s^{-1}0)=\lambda_F(W_{e-1})$. The proof of Lemma~\ref{rp:lem:linalg}(1) uses only (C5) and Lemma~\ref{c0:lem:lambda}(2), and gives $\lambda_F(W_e)=\lambda_F(\operatorname{ev}_sW_e)+\lambda_F(W_{e-1})$ in $\mathcal M_F$. Induct, with $W_0=0$.

(3) If $c_j(P;N_v)=0$ for all $(v,j)\in\mu$, then $\prod_v(X-N_v)^{2R}$ divides each coordinate of $P$, of degree $<2x$; so $P=0$, and the square matrix $t$ is invertible. As $(z_v)_{\ge R-j}=W_F$ for $j\ge2R$, $W_{2x}=t^{-1}\Lambda$. By Lemma~\ref{c0:lem:lambda}(4) for $t$ and $t^{-1}$ and (5),
\[
 \lambda_F(W_{2x})=\lambda_F(\Lambda)=\sum_v\sum_{j<2R}\lambda_F((z_v)_{\ge R-j}),
\]
and $b=R-j$ runs through $(-R,R]$.

(4) $\sigma^{-1}$ is the matrix of $P\mapsto P(X-s)$. $\binom ij\le2^{e-1}$ and $h_\infty(bs^m)\le\log b+m\,h_\infty(s)$ for $b\in\N$. $\operatorname{ev}_0\sigma=\operatorname{ev}_s$. For $Q_1\in W_F^{[e-1]}$, $\sigma^{-1}(XQ_1)=(X-s)\,\sigma^{-1}Q_1$, so by (1), $XQ_1\in W^s_e\iff\sigma^{-1}Q_1\in W_{e-1}\iff Q_1\in W^s_{e-1}$.
\end{proof}

\begin{lemma}[Integral points]\label{bt:lem:intpts}
Let $\mathcal M$ be a filtered space over $K=\overline\F_p$, $r\in\N$ and $y,y'$ $r$-integral points.
\begin{enumerate}
\item If $\operatorname m(y)=\operatorname m(y')$, where $\operatorname m(z)=\int u\,d\operatorname{law}(z)$ as in Definition~\ref{bt:def:metric}, then $\operatorname{dist}(y,y')^2\le4r\sum_{b=1-r}^{r}\operatorname{rel}(y_{\ge b},y'_{\ge b})$.
\item For a node set $N\subseteq\F_p$, $r$-integral points $u=(u_v)_{v\in N}$ and $s\in\mathbb P^1(K)\setminus N$, $\mathcal I(N,u;s)=I(N,u,r;s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\operatorname{law}(y)([a,\infty))=\lambda(y_{\ge a})$ is $1$ for $a\le-r$ and $0$ for $a>r$, and constant on each $(b-1,b]$; so $\operatorname{law}(y)$ and $\operatorname{law}(y')$ live on $\{-r,\dots,r\}$, and $|u-v|\le2r$ $\nu_{y,y'}$-a.e. By Lemma~\ref{rp:lem:metric}(1),
\[
 E:=\sum_{b=1-r}^r\operatorname{rel}(y_{\ge b},y'_{\ge b})=e_{y,y'}(0)=\int(u-v)_+\,d\nu_{y,y'},\qquad e_{y',y}(0)=\int(v-u)_+\,d\nu_{y,y'},
\]
and $e_{y,y'}(0)-e_{y',y}(0)=\int(u-v)\,d\nu_{y,y'}=\operatorname m(y)-\operatorname m(y')=0$. Hence
\[
 \operatorname{dist}(y,y')^2=\int(u-v)^2\,d\nu_{y,y'}\le2r\int|u-v|\,d\nu_{y,y'}=2r\bigl(e_{y,y'}(0)+e_{y',y}(0)\bigr)=4rE .
\]

(2) Let $D\ge r$. As in the proof of Lemma~\ref{rp:lem:nodes}(4), $p^D\cdot u_v$ is $p^Dr$-integral; as $Dp^D\ge p^Dr$, $\varrho_{Dp^D}(p^D\cdot u_v)=p^D\cdot u_v$, so $p^D\cdot u_v^{[D]}=p^D\cdot u_v$. By Lemma~\ref{rp:lem:nodes}(1) and~(4) with $\mathfrak q=p^D$,
\[
 p^{-D}\cdot I\bigl(N,(p^D\cdot u_v^{[D]})_v,Dp^D;\operatorname{Fr}^{-D}(s)\bigr)=p^{-D}\cdot I\bigl(N,p^D\cdot u,p^Dr;\operatorname{Fr}^{-D}(s)\bigr)=I(N,u,r;s).
\]
The sequence of Definition~\ref{rp:def:interp} is constant for $D\ge r$.
\end{proof}

\begin{proposition}[Fibres of pencils]\label{bt:prop:fibre}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $s\in\OO_F\setminus\{N_1,\dots,N_k\}$, and put
\[
 X_s=\sum_{v=1}^k\deg z_v+37x^2\log(2Hx)+4x^2h_\infty(s)+18x(1+\log d)^2 .
\]
For a prime $P$ and a ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$ put
\[
 f_s(P,\tau)=\sum_{e=1}^{2x}\overline{\operatorname{rel}}_P\bigl(\operatorname{red}_\tau(\operatorname{ev}_sW_e),\ \operatorname{ev}_{\bar\tau(s)}\operatorname{red}_\tau(W_e)\bigr),\qquad g_s(P)=\sum_{e=1}^{2x}\delta^F_P(\operatorname{ev}_s,W_e).
\]
\begin{enumerate}
\item $\sum_\tau f_s(P,\tau)\le d\,g_s(P)$ for every prime $P$, with the sum over the $\tau$ with $(P,\tau)\in\mathcal S$.
\item $\deg C(s)+\sum_\ell\log\ell\cdot g_s(\ell)\le X_s$. In particular, $\sum_{P\in T}g_s(P)\log P\le X_s$ for every finite set $T$ of primes, and $C(s)$ is $(x,X_s)$-bounded.
\item Let $P$ be a prime and $\tau:\OO_F\to\W(\overline\F_P)$ a ring homomorphism. If $P>2H$ and $\tau(s)-N_v\in\W^\times$ $(1\le v\le k)$, then, with $\bar N_v\in\F_P$ the image of $N_v$ and the reductions at $(P,\tau)$ of (M2) in Proposition~\ref{rp:inp:model},
\[
 \operatorname{dist}\Bigl(C(s)_P,\ \mathcal I\bigl(\bar N,((z_v)_P)_v;\bar\tau(s)\bigr)\Bigr)^2\le4x\,f_s(P,\tau).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is Lemma~\ref{bt:lem:OFmat}(3) for $t=\operatorname{ev}_s$ and $S=W_e$, summed over $e$; here $\bar\tau(\operatorname{ev}_s)=\operatorname{ev}_{\bar\tau(s)}$.

(2) \emph{Step 1: one step.} Let $1\le e\le2x$, $\sigma$ and $W^s_e$ as in Lemma~\ref{bt:lem:division}(4). By Lemma~\ref{bt:lem:OFmat}(2) for $\sigma$, $\operatorname{loc}_\ell(W^s_e)=\sigma^\flat\operatorname{loc}_\ell(W_e)$; with $\operatorname{ev}_s^\flat=\operatorname{ev}_0^\flat\sigma^\flat$ and $\operatorname{ev}_0W^s_e=\operatorname{ev}_sW_e$,
\[
 \delta^F_\ell(\operatorname{ev}_s,W_e)=\frac1d\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(\operatorname{ev}_0W^s_e),\operatorname{ev}_0^\flat\operatorname{loc}_\ell(W^s_e)\bigr)=\delta^F_\ell(\operatorname{ev}_0,W^s_e).
\]
$W^s_e=\sigma W_e\in\mathrm{St}_F([e])$ by Lemma~\ref{c0:L7:lem:pencil}(1) and the closure of $\mathrm{St}_F$ under images by matrices over $F$ (Definition~\ref{c0:def:nfmodel}(2)). (DF4) for $W^s_e$ with $\iota_1=\{0\}$, Lemma~\ref{bt:lem:division}(4), (DF2) and Lemma~\ref{c0:L7:lem:pencil}(2) give, as in Step~1 of the proof of Lemma~\ref{c0:L7:lem:slope},
\[
 \deg_FW^s_e+\delta_F(\operatorname{ev}_s,W_e)-e\log2\le\deg_FW^s_{e-1}+\deg_FC(s)_{\ge x+1-e}.
\]
Summing over $e$, with $W^s_0=0$ and $\deg C(s)=-\sum_{m=1-x}^x\deg_FC(s)_{\ge m}$,
\begin{equation}\label{bt:eq:fibsum}
 \deg C(s)+\sum_{e=1}^{2x}\delta_F(\operatorname{ev}_s,W_e)\le-\deg_FW^s_{2x}+x(2x+1)\log2 .
\end{equation}
\emph{Step 2: the translation.} By Lemma~\ref{bt:lem:OFmat}(1) for $\sigma$ $(e=2x)$, $\lambda_F(W_{2x})\le2x$ and Lemma~\ref{bt:lem:division}(4),
\[
 -\deg_FW^s_{2x}\le-\deg_FW_{2x}+2x\bigl(8(1+\log d)^2+(2x-1)(\log2+h_\infty(s))\bigr)+2x\log(1+4dx).
\]
By Step~2 of the proof of Lemma~\ref{c0:L7:lem:slope}, $-\deg_FW_{2x}\le\sum_v\deg z_v+8x^2\log(2H)+14x\log2+2x\log(2x+2)$.

\emph{Step 3: constants.} Put $\Lambda_0=\log(2Hx)$. As $H,x\ge1$: $\log2,\log(2H)\le\Lambda_0$, $\log(2x+2)\le2\Lambda_0$, $\log(1+4dx)\le\log d+3\Lambda_0$ and $\log d\le(1+\log d)^2$. Hence the right side of \eqref{bt:eq:fibsum} is at most
\[
 \sum_v\deg z_v+\bigl(8x^2+14x+4x+2x(2x-1)+6x+x(2x+1)\bigr)\Lambda_0+4x^2h_\infty(s)+18x(1+\log d)^2\le X_s ,
\]
as $14x^2+23x\le37x^2$. By (DF1), $\deg C(s)\ge0$ and $\delta_F\ge0$; and $C(s)$ is $x$-bounded with integer steps in $\mathfrak L^{\rm st}$ by Lemma~\ref{c0:L7:lem:pencil}(2). This is (2).

(3) Write $u_v=(z_v)_P$, $\bar s=\bar\tau(s)$, $\mathfrak d=(\bar N,u,R)$, $\bar A_n=A_n(\mathfrak d)$ and $I=I(\mathfrak d;\bar s)$. As $|N_v-N_{v'}|\le2H<P$, $\bar N$ is a node set of $k$ elements, and $\bar s\ne\bar N_v$.

By Lemma~\ref{c0:lem:reddim} and strict monotonicity, $\operatorname{red}_\tau(W_F)=\overline W_P$ and $\operatorname{red}_\tau(0)=0$; so the $u_v$ are $R$-integral, $C(s)_P$ is $x$-integral (Proposition~\ref{rp:inp:model}), and $\mathcal I(\bar N,u;\bar s)=I$ by Lemma~\ref{bt:lem:intpts}(2).

We identify $W_F^{[e]}$ with $P_{e-1}$ over $\overline\F_P$ through $X^i\leftrightarrow X^iY^{e-1-i}$.

\emph{Step 1: $\operatorname{red}_\tau(W_e)\subseteq\bar A_{e-1}$.} Let $T_v\in\Z^{[e]\times[e]}$ be the matrix of $P\mapsto(c_j(P;N_v))_{j<e}$ and $\Lambda_v=\bigoplus_{j<e}(z_v)_{\ge R-j}$, so $W_e=\bigcap_vT_v^{-1}\Lambda_v$.

Since $X^iY^{n-i}=\sum_j\binom ij\bar N_v^{\,i-j}l_v^jm_v^{n-j}$ for $l_v=X-\bar N_vY$, $m_v=Y$, the reduction $\bar T_v$ is the matrix of $f\mapsto(c^{\bar N_v}_j(f))_{j<e}$. By monotonicity, Lemma~\ref{bt:lem:OFmat}(3), Lemma~\ref{c0:lem:nfmodel}(4) and (M2),
\[
 \bar T_v\operatorname{red}_\tau(W_e)\subseteq\bar T_v\operatorname{red}_\tau(T_v^{-1}\Lambda_v)\subseteq\operatorname{red}_\tau(\Lambda_v)=\bigoplus_{j<e}(u_v)_{\ge R-j},
\]
i.e.\ $\operatorname{red}_\tau(W_e)\subseteq C^R_{\bar N_v}(u_v)_{e-1}$ for every $v$.

\emph{Step 2: the steps.} Let $-x<b\le x$ and $e=x+1-b\in[1,2x]$. By Lemma~\ref{c0:L7:lem:pencil}(2), (M2) and Definition~\ref{rp:def:interp} $(\rho=x)$,
\[
 (C(s)_P)_{\ge b}=\operatorname{red}_\tau(\operatorname{ev}_sW_e)\supseteq\operatorname{ev}_{\bar s}\operatorname{red}_\tau(W_e)\subseteq\operatorname{ev}_{\bar s}\bar A_{e-1}=I_{\ge b},
\]
the inclusions by Lemma~\ref{bt:lem:OFmat}(3) and Step~1. As $\operatorname{rel}$ decreases in the second argument, $\operatorname{rel}((C(s)_P)_{\ge b},I_{\ge b})$ is at most the $e$-th term of $f_s(P,\tau)$. For $b\le-x$ and $b>x$ both steps are $\overline W_P$, resp.\ $0$.

\emph{Step 3: the means.} By \eqref{rp:eq:Phiint} with $S'=W$, Lemma~\ref{c0:lem:reddim}, Lemma~\ref{bt:lem:division}(2),(3) and Lemma~\ref{rp:lem:finint}(4) (there $\bar z$ denotes the mean $\operatorname m(z)$, not the centred filtration of Definition~\ref{bt:def:metric}; so $\operatorname m(I)=\sum_v\operatorname m(u_v)$),
\[
 \operatorname m(C(s)_P)=\sum_{e=1}^{2x}\lambda_F(\operatorname{ev}_sW_e)-x=\lambda_F(W_{2x})-x=\sum_v\Bigl(\sum_{b=1-R}^R\overline\lambda_P\bigl((u_v)_{\ge b}\bigr)-R\Bigr)=\sum_v\operatorname m(u_v)=\operatorname m(I) .
\]
Lemma~\ref{bt:lem:intpts}(1) for $(C(s)_P,I)$ and Step~2 give (3).
\end{proof}

\begin{proposition}[Realization of barycentres]\label{bt:prop:bary}\label{c0:L7:inp:bary}
Let the data satisfy (E0) of Proposition~\ref{inp:engchar0} (its item (Bd) is proved later, in \S\ref{c0:sss:L7}, using this proposition), with the notation of \S\ref{c0:sss:L7}: $k_{\rm b}=Q^{122}$ (the integer $k$ of \S\ref{ea:sss:params}), $\rho_0$, $D_1$, $\eta_{60}$ as in \S\ref{ea:sss:params}, $Z^0$, $w^0$ and $\varpi(s,t)$ as in (iv), (vi) of \S\ref{sssec:engproof}, $\operatorname{Rz}$ as in Definition~\ref{rp:def:real}, $w^c_a$ as in \eqref{c0:L7:eq:wa} and pencils as in Definition~\ref{c0:L7:def:pencil}.

Let $\beta_0=(l,0)$ be a basic index with $n_l=1$, $s=1_{\beta_0}$, $\varpi=\varpi(s,0)$, let $y\in\mathfrak F$ be $(\rho_0,D_1)$-bounded with $\operatorname{Rz}(Z^0,w^0,\varpi;y,\eta_{60},100,1)$, and let $c\in\Z^{\iota\times\mathcal C}$ with $|c_{l',I}|\le q^{\epsilon_{l'}}e^{J/Q^{12}}$ for all $(l',I)$.

Put $c^{(v)}=c+v\,e_{l,\varnothing}$, and let $C$ be the pencil of Definition~\ref{c0:L7:def:pencil} with $k=k_{\rm b}$, $R=\rho_0$, $N_v=v$ and $y_v=g(c^{(v)})\cdot y$ $(1\le v\le k_{\rm b})$. Then:
\begin{enumerate}
\item[(B1)] for $a\in\OO_F\setminus\{1,\dots,k_{\rm b}\}$ with $h_\infty(a)\le3J$,
\[
 \operatorname{Rz}\bigl(Z^0,w^c_a,k_{\rm b}\varpi;\ C(a),2k_{\rm b}\eta_{60},99,2\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
The model is that of Definition~\ref{c0:def:char0data}, with the reductions of Proposition~\ref{rp:inp:model}; Proposition~\ref{rp:inp:realization} is used in Lemma~\ref{rp:lem:calcP}, and (I1), (I2) are those of Proposition~\ref{rp:prop:interp}. Let $\beta_0$, $s$, $\varpi$, $y$, $c$, $c^{(v)}$ and $C$ be as in the statement; write $k=k_{\rm b}$, so
\[
 R=\rho_0,\qquad N_v=v,\qquad H=k,\qquad x=k\rho_0.
\]
Let $a\in\OO_F\setminus\{1,\dots,k\}$ with $h_\infty(a)\le3J$.

\emph{Nodes.} By Lemma~\ref{c0:lem:cls}(1), $y_v=g(c^{(v)})\cdot y$ is $(\rho_0,D_1)$-bounded and $\deg y_v=\deg y$. As $|c^{(v)}_{l',I}|\le q^{\epsilon_{l'}}e^{J/Q^{12}}+k\le2q^{\epsilon_{l'}}e^{J/Q^{12}}$, (Q5) of Proposition~\ref{inp:qchar0} gives
\[
 \Pr(g(c^{(v)})\cdot Z^0\ne Z^0[c^{(v)}])\le\pi,\qquad Z^0[c^{(v)}]=\phi_{c^{(v)}}(Z^0).
\]

By Lemma~\ref{rp:lem:frames}(2) and \eqref{c0:L7:eq:wa}, $w^c_v=w^0(c^{(v)})$ is the transport of $w^0$ by $\phi_{c^{(v)}}$. By Lemma~\ref{rp:lem:calcP}(4), at every pair where $y$ is realized by $(Z^0,w^0,\varpi)$ with error $\eta_{60}$ and closeness $100\pi$ (on $\mathcal S$ outside $\mu$), every $y_v$ is realized by $(Z^0,w^c_v,\varpi)$ with error $\eta_{60}$ and closeness $99\pi$.

\emph{Matrices and weights.} Let $\operatorname{top}=(\beta_0,0)$, $\operatorname{bot}=(\beta_0,1)$, $B=\{\ast\}$. Since the pair of Lemma~\ref{rp:lem:frames}(3) is separated, its shears leave the entries indexed by the $(\beta,1)$ unchanged, and $\gamma^c(a)-\gamma^c(0)=a\,e_{\beta_0}$; hence $w^c_a=T_aw^c_0$ for the shear with $c_\ast=a$, and $\tau(w^c_a)=T_{\tau(a)}M$ with $M=\tau(w^c_0)$.

By the definition of $\varpi(s,t)$ in \S\ref{sssec:engine} ($s=1_{\beta_0}$, $t=0$, $\beta_0=(l,0)$), $\varpi_{\operatorname{top},j}=[j=0]$ and $\varpi_{\operatorname{bot},j}=0$; so $\varpi_{\operatorname{top}}\bowtie\varpi_{\operatorname{bot}}$ and
\[
 c_\kappa(\varpi_{\operatorname{top}})-c_\kappa(\varpi_{\operatorname{bot}})=\kappa\le n\kappa.
\]

\emph{Class.} By Lemma~\ref{ea:lem:srcnum}, $x\le\rho_*$, $kD_1\le D_0$, and $\log(2Hx)=\log(2k^2\rho_0)\le\log J^{11}$ (proof of Lemma~\ref{c0:lem:fibre}). As $J\ge\delta_F(E_n)\ge(1+\log d)^2$, Proposition~\ref{bt:prop:fibre}(2) and Lemma~\ref{c0:lem:rhoD} give
\[
 \deg C(a)\le X_a\le kD_1+407\rho_*^2\log J+12\rho_*^2J+18\rho_*J\le D_0+20\rho_*^2J\le2D_0 ,
\]
as $407\log J\le2J$ and $\rho_*\ge3$; and $C(a)$ is $\rho_*$-bounded with integer steps in $\mathfrak L^{\rm st}$; so $C(a)$ is of class $2$.

\emph{Exceptional sets.} Put $\varepsilon=\eta_{60}^2/(4x)$. By Proposition~\ref{bt:prop:fibre}(1),(2) and Lemma~\ref{lem:pairs}(2), $f_a\le\varepsilon$ holds outside $2X_a/\varepsilon=8xX_a/\eta_{60}^2\le16\rho_*D_0$, as $\eta_{60}\ge1$. For $1\le v\le k$,
\[
 \nu(a-v)\le h_\infty(a-v)\le h_\infty(a)+\log(1+k)\le4J,
\]
so $\tau(a)-N_v\in\W^\times$ outside $8J$ each (Lemma~\ref{lem:pairs}(3)).

The primes of $\mathcal S$ exceed $2k=2H$ (proof of Lemma~\ref{c0:lem:fibre}). As $k\le k\rho_0\le\rho_*$ (Lemma~\ref{ea:lem:srcnum}) and $J\le D_0$, $Q^{80}\rho_*D_0\le\mu$ (Lemma~\ref{c0:lem:rhoD}), $16\rho_*D_0+8kJ\le24\rho_*D_0\le\mu$; so all these and the realization of $y$ hold outside $2\mu$.

\emph{At a pair.} Let $(P,\tau)$ be such a pair, $E$ a reduction of $Z^0$ with closeness $99\pi$, $M_u=T_uM$ $(u\in\W)$, and
\[
 u_v=\xi_P(E,M_{N_v},\varpi),\qquad Y=\xi_P(E,M_{\tau(a)},\varpi),\qquad h=\mathcal I\bigl(\bar N,(u_v)_v;\bar\tau(a)\bigr).
\]
The $M_u$ are nondegenerate (Lemmas~\ref{rp:lem:frames}(4), \ref{rp:lem:nondeg}(1)), and $\|\xi_P(E,M',\varpi)\|^2=r^2$ for nondegenerate $M'$ by (R2). As in the proof of Lemma~\ref{c0:lem:fibre}, (R4), (I1), (I2) and Lemma~\ref{rp:lem:inner}(1) give $\operatorname{dist}(h,k\cdot Y)^2\le2kn\kappa$ and $\sqrt{2kn\kappa}\le\frac1{10}k\eta_{60}$ (with $k=k_{\rm b}=Q^{122}$).

Put $Z=\mathcal I(\bar N,((y_v)_P)_v;\bar\tau(a))$. By (I2), the choice of nodes and Proposition~\ref{bt:prop:fibre}(3),
\[
 \operatorname{dist}(Z,h)\le k\eta_{60},\qquad
 \operatorname{dist}(C(a)_P,Z)\le\sqrt{4x\varepsilon}=\eta_{60}.
\]
By (R2), $k\cdot Y=\xi_P(E,\tau(w^c_a),k\varpi)$. Hence
\[
 \operatorname{dist}\bigl(C(a)_P,\xi_P(E,\tau(w^c_a),k\varpi)\bigr)\le\eta_{60}+k\eta_{60}+\tfrac1{10}k\eta_{60}\le2k\eta_{60} .\qedhere
\]
\end{proof}

\section{Length categories and the characteristic zero model}\label{ss:char0}
\sectionopening{We prove the structural properties (V1)--(V3) of filtered spaces used in \S\ref{ss:engcharp} and the three local defect assertions of Lemma~\ref{inp:localdefect} used in \S\ref{sssec:engproof}. Both rest on one notion: a length category, i.e.\ a family of submodules of the powers of a module with a relative length. In \S\ref{c0:sss:length} we derive the lattice properties of the normalized length and prove (V1)--(V3). In \S\ref{c0:sss:model} we describe the rational model of \cite{AAC} and its degree; the existence of a pre-model, from which the model is built, is Proposition~\ref{c0:inp:model}. In \S\ref{c0:sss:degcons} we construct the degree as a solution of a system of linear inequalities. In \S\ref{c0:sss:res} we pass from $\Q$ to $F$ by restriction of scalars. In \S\ref{c0:sss:locdef} we prove Lemma~\ref{inp:localdefect}. In \S\ref{c0:sss:q} we derive Proposition~\ref{inp:qchar0} from an auxiliary system and an admissible pair $(q,m)$, proving (Q1)--(Q6) and the bounds for $\epsilon_l$. In \S\ref{c0:sss:atoms} we construct the integer levels of (Rep) and prove (Cl1), (Cl3), (L4) and (L6) of Proposition~\ref{inp:engchar0}. In \S\ref{c0:sss:L7} we prove (L7), and in \S\ref{c0:sss:locsys} the items (M), (H), (Sc) of the local lattices and (Deg), (Fin), (Cl2), (Cl4), (At) of Proposition~\ref{inp:engchar0}. In \S\ref{c0:sss:P3} we compare the values of a pencil at $0$ and at $P^m$ in the building at $P$, which is (P3) of Proposition~\ref{c0:inp:pencil}. Throughout this section, (F1)--(F4) refer to Proposition~\ref{prop:liouvillebt}, (M1)--(M3) to Proposition~\ref{rp:inp:model} and the remark after it, and ($\Phi$1)--($\Phi$5) to Proposition~\ref{rp:prop:points}.}

For a commutative ring $R$, an $R$-module $W$, finite sets $\iota,\kappa$ and $t\in R^{\kappa\times\iota}$ we write $t:W^\iota\to W^\kappa$, $(tx)_k=\sum_it_{ki}x_i$; for submodules $A\subseteq W^\iota$, $B\subseteq W^\kappa$, $tA$ is the image and $t^{-1}B$ the preimage. Integer matrices act on modules over every ring. For $A\subseteq W^\iota$, $A'\subseteq W^\kappa$, $A\oplus A'\subseteq W^{\iota\sqcup\kappa}$ is the set of pairs $(x,x')$, $x\in A$, $x'\in A'$.

\subsection{Length categories and filtered spaces}\label{c0:sss:length}
We define length categories, derive the calculus of the normalized length, and prove (V1)--(V3) of \S\ref{ss:engcharp}.

\begin{definition}\label{c0:def:lencat}
A \emph{length category} $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over a commutative ring $R$ consists of an $R$-module $W$, for every finite set $\iota$ a set $\mathcal D(\iota)$ of $R$-submodules of $W^\iota$, and functions $\operatorname{rel}:\mathcal D(\iota)\times\mathcal D(\iota)\to[0,\infty]$, such that for all finite $\iota,\kappa$, $t\in R^{\kappa\times\iota}$, $A,B,C\in\mathcal D(\iota)$ and $B'\in\mathcal D(\kappa)$:
\begin{enumerate}
\item[(C1)] $0\in\mathcal D(\iota)$, $A\cap B\in\mathcal D(\iota)$, $A+B\in\mathcal D(\iota)$, $tA\in\mathcal D(\kappa)$, $t^{-1}B'\in\mathcal D(\iota)$;
\item[(C2)] $\operatorname{rel}(A,B)=0\iff A\subseteq B$;
\item[(C3)] $\operatorname{rel}(A,A\cap B)=\operatorname{rel}(A,B)$;
\item[(C4)] $C\subseteq B\subseteq A\Rightarrow\operatorname{rel}(A,C)=\operatorname{rel}(A,B)+\operatorname{rel}(B,C)$;
\item[(C5)] $\operatorname{rel}(tA+B',B')=\operatorname{rel}(A,t^{-1}B')$;
\item[(C6)] if $(A_n)_{n\ge0}$ in $\mathcal D(\iota)$ is increasing and $\sup_n\operatorname{rel}(A_n,A_0)<\infty$, there is $B\in\mathcal D(\iota)$ with $\operatorname{rel}(A_n,B)=0$ for all $n$ and $\operatorname{rel}(B,A_n)\to0$; if $(A_n)$ is decreasing and $\sup_n\operatorname{rel}(A_0,A_n)<\infty$, there is $B\in\mathcal D(\iota)$ with $\operatorname{rel}(B,A_n)=0$ for all $n$ and $\operatorname{rel}(A_n,B)\to0$;
\item[(C7)] $\operatorname{rel}(W,0)<\infty$ for $W\in\mathcal D(\{1\})$.
\end{enumerate}
The \emph{normalized length} is $\lambda(A)=\operatorname{rel}(A,0)$.
\end{definition}

By (C1), $W^\iota=t^{-1}0\in\mathcal D(\iota)$ for the zero matrix $t\in R^{\{1\}\times\iota}$; in particular $W\in\mathcal D(\{1\})$.

\begin{lemma}\label{c0:lem:lambda}
Let $\mathcal M$ be a length category over $R$, $\iota,\kappa$ finite, $t\in R^{\kappa\times\iota}$, $A,B\in\mathcal D(\iota)$ and $A',B'\in\mathcal D(\kappa)$.
\begin{enumerate}
\item $\operatorname{rel}(A,B)\le\lambda(A)\le|\iota|\,\lambda(W)<\infty$ and $\lambda(A)=\operatorname{rel}(A,B)+\lambda(A\cap B)$.
\item $\operatorname{rel}(A,B)=\lambda(A+B)-\lambda(B)=\lambda(A)-\lambda(A\cap B)$ and $\lambda(A+B)+\lambda(A\cap B)=\lambda(A)+\lambda(B)$.
\item $A\subsetneq B\Rightarrow\lambda(A)<\lambda(B)$.
\item $\lambda(A)=\lambda(tA)+\lambda(A\cap t^{-1}0)$; in particular $\lambda(tA)\le\lambda(A)$. Moreover $\operatorname{rel}(tA,tB)\le\operatorname{rel}(A,B)$.
\item $A\oplus A'\in\mathcal D(\iota\sqcup\kappa)$, $\lambda(A\oplus A')=\lambda(A)+\lambda(A')$ and $\operatorname{rel}(A\oplus A',B\oplus B')=\operatorname{rel}(A,B)+\operatorname{rel}(A',B')$.
\item A decreasing sequence $(A_n)$ in $\mathcal D(\iota)$ has a greatest lower bound $\bigwedge_nA_n$ in $\mathcal D(\iota)$ for inclusion, and $\lambda(\bigwedge_nA_n)=\lim_n\lambda(A_n)$. An increasing sequence has a least upper bound $\bigvee_nA_n$ in $\mathcal D(\iota)$, and $\lambda(\bigvee_nA_n)=\lim_n\lambda(A_n)$.
\end{enumerate}
In particular $(\mathcal D(\iota),+,\cap)$ is a lattice and $\lambda$ is strictly monotone and modular on it, so the rules \eqref{eq:relrules} hold for $\operatorname{rel}$ on $\mathcal D(\iota)$.
\end{lemma}

\begin{proof}
First, $\operatorname{rel}$ is decreasing in the second argument: if $B\subseteq B'$, then $A\cap B\subseteq A\cap B'\subseteq A$, and by (C3), (C4)
\begin{equation}\label{c0:eq:relmono}
 \operatorname{rel}(A,B)=\operatorname{rel}(A,A\cap B)=\operatorname{rel}(A,A\cap B')+\operatorname{rel}(A\cap B',A\cap B)\ge\operatorname{rel}(A,B').
\end{equation}

(1) Let $\iota=\{1,\dots,m\}$, $e_k\in R^{\iota\times\{1\}}$ the $k$-th unit column, and $E_k=e_1W+\dots+e_kW\in\mathcal D(\iota)$, so $E_0=0$ and $E_m=W^\iota$. By (C4), (C5) and \eqref{c0:eq:relmono},
\[
 \begin{gathered}
 \lambda(E_k)=\operatorname{rel}(E_k,E_{k-1})+\lambda(E_{k-1}),\\
 \operatorname{rel}(e_kW+E_{k-1},E_{k-1})=\operatorname{rel}(W,e_k^{-1}E_{k-1})\le\operatorname{rel}(W,0)=\lambda(W).
 \end{gathered}
\]
Hence $\lambda(W^\iota)\le m\lambda(W)<\infty$ by (C7). By (C4),
\[
 \lambda(W^\iota)=\operatorname{rel}(W^\iota,A)+\lambda(A)\ge\lambda(A),
\]
and by (C3), (C4),
\[
 \lambda(A)=\operatorname{rel}(A,A\cap B)+\lambda(A\cap B)=\operatorname{rel}(A,B)+\lambda(A\cap B).
\]
All terms are finite, so $\operatorname{rel}(A,B)\le\lambda(A)$.

(2) By (C5) with $t=1$, $\operatorname{rel}(A+B,B)=\operatorname{rel}(A,B)$. By (1) for the pair $(A+B,B)$, $\lambda(A+B)=\operatorname{rel}(A+B,B)+\lambda(B)$. Hence $\operatorname{rel}(A,B)=\lambda(A+B)-\lambda(B)$; the second expression is (1). Equating them gives modularity.

(3) By (1), $\lambda(B)=\operatorname{rel}(B,A)+\lambda(A)$, and $\operatorname{rel}(B,A)>0$ by (C2) if $B\not\subseteq A$.

(4) By (C5) with $B'=0$ and \eqref{c0:eq:relmono},
\[
 \lambda(tA)=\operatorname{rel}(tA+0,0)=\operatorname{rel}(A,t^{-1}0)\le\lambda(A),
\]
and (1) with $B=t^{-1}0$ gives $\lambda(A)=\lambda(tA)+\lambda(A\cap t^{-1}0)$. By (2), (C5) with $B'=tB$, $B\subseteq t^{-1}tB$ and \eqref{c0:eq:relmono},
\[
 \operatorname{rel}(tA,tB)=\lambda(tA+tB)-\lambda(tB)=\operatorname{rel}(tA+tB,tB)=\operatorname{rel}(A,t^{-1}tB)\le\operatorname{rel}(A,B).
\]

(5) Let $j:W^\iota\to W^{\iota\sqcup\kappa}$ and $j':W^\kappa\to W^{\iota\sqcup\kappa}$ be the coordinate inclusions (matrices over $R$). Then $A\oplus A'=jA+j'A'\in\mathcal D(\iota\sqcup\kappa)$ by (C1), $j^{-1}j'A'=0$ and $j'^{-1}0=0$. By (1) and (C5),
\[
 \begin{aligned}
 \lambda(A\oplus A')&=\operatorname{rel}(jA+j'A',j'A')+\lambda(j'A')=\operatorname{rel}(A,j^{-1}j'A')+\operatorname{rel}(j'A'+0,0)\\
 &=\lambda(A)+\operatorname{rel}(A',j'^{-1}0)=\lambda(A)+\lambda(A').
 \end{aligned}
\]
Since $(A\oplus A')\cap(B\oplus B')=(A\cap B)\oplus(A'\cap B')$, (2) gives
\[
 \operatorname{rel}(A\oplus A',B\oplus B')=\lambda(A)+\lambda(A')-\lambda(A\cap B)-\lambda(A'\cap B')=\operatorname{rel}(A,B)+\operatorname{rel}(A',B').
\]

(6) Let $(A_n)$ be decreasing. Then $\operatorname{rel}(A_0,A_n)\le\lambda(A_0)<\infty$, and (C6) gives $B\in\mathcal D(\iota)$ with $B\subseteq A_n$ for all $n$ (by (C2)) and $\operatorname{rel}(A_n,B)=\lambda(A_n)-\lambda(B)\to0$ (by (1)). If $C\in\mathcal D(\iota)$ and $C\subseteq A_n$ for all $n$, then by \eqref{eq:relrules}
\[
 \operatorname{rel}(C,B)\le\operatorname{rel}(C,A_n)+\operatorname{rel}(A_n,B)=\operatorname{rel}(A_n,B)\to0,
\]
so $C\subseteq B$ by (C2). Hence $B=\bigwedge_nA_n$ and $\lambda(B)=\lim\lambda(A_n)$. For increasing $(A_n)$, $\operatorname{rel}(A_n,A_0)\le\lambda(W^\iota)<\infty$, and (C6) gives $B\supseteq A_n$ with $\lambda(B)-\lambda(A_n)=\operatorname{rel}(B,A_n)\to0$; if $C\supseteq A_n$ for all $n$, then
\[
 \operatorname{rel}(B,C)\le\operatorname{rel}(B,A_n)+\operatorname{rel}(A_n,C)=\operatorname{rel}(B,A_n)\to0,
\]
so $B\subseteq C$.

The final assertion is (2), (3); the rules \eqref{eq:relrules} were derived from monotonicity and modularity alone.
\end{proof}

\begin{definition}\label{c0:def:filtered}
Let $K$ be a field.
\begin{enumerate}
\item A \emph{filtered space} over $K$ is a length category $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over $K$ with $\lambda(W)=1$. Its lattice is $\mathfrak L=\mathcal D(\{1\})$, with $+$, $\cap$ and the normalized length $\lambda$.
\item A \emph{filtration} of $\mathcal M$ is a family $y=(y_x)_{x\in\R}$ in $\mathfrak L$ with $y_x\supseteq y_{x'}$ for $x\le x'$, $y_c=\bigwedge_{x<c}y_x$ (greatest lower bound in $\mathfrak L$) for every $c\in\R$, $\bigvee_xy_x=W$ and $\bigwedge_xy_x=0$; in \cite{AAC} a filtration is also subject to the integrability of $x\lambda(y_x)$ on $(0,\infty)$ and of $x(1-\lambda(y_x))$ on $(-\infty,0)$.
\item A \emph{morphism} $\varphi:\mathcal M'\to\mathcal M$ of length categories over $K$ is a family of maps $\varphi=\varphi_\iota:\mathcal D'(\iota)\to\mathcal D(\iota)$ with
\[
 \begin{gathered}
 \varphi(0)=0,\quad \varphi(W'^\iota)=W^\iota,\quad \varphi(A+B)=\varphi A+\varphi B,\quad \varphi(A\cap B)=\varphi A\cap\varphi B,\\
 \varphi(tA)=t\varphi(A),\quad \varphi(t^{-1}B')=t^{-1}\varphi(B')
 \end{gathered}
\]
for all matrices $t$ over $K$. It \emph{preserves normalized length} if $\lambda(\varphi A)=\lambda'(A)$ for all $A$. The map \emph{induced} on families $y=(y_x)$ in $\mathfrak L'$ is $(\Phi y)_x=\varphi(y_x)$.
\end{enumerate}
\end{definition}

The filtered spaces of \S\ref{sssec:engine} (the spaces underlying a realization and the spaces $\Omega_\beta$ of (R1)) are filtered spaces over $K=\overline\F_p$ in the sense of Definition~\ref{c0:def:filtered}, and their points are filtrations. The group $\mathcal G$ acts on each of them by automorphisms preserving normalized length, and on points by the induced maps.

In (R6), ``maps induced by morphisms of the underlying filtered space that preserve normalized dimensions'' means maps induced, in the sense of Definition~\ref{c0:def:filtered}(3), by morphisms preserving normalized length. This is the definition of these objects in \cite{AAC}.

\begin{lemma}\label{c0:lem:induced}
Let $\varphi:\mathcal M'\to\mathcal M$ be a morphism of filtered spaces over $K$ preserving normalized length, and $y$ a filtration of $\mathcal M'$. Then $\Phi y$ is a filtration of $\mathcal M$, and $\lambda((\Phi y)_x)=\lambda'(y_x)$ for all $x$.
\end{lemma}

\begin{proof}
As $\varphi$ preserves $\cap$, it is monotone; so $\Phi y$ is decreasing. Let $c\in\R$ and $a_n=y_{c-1/n}$. Since $y$ is decreasing, the lower bounds of $(a_n)$ and of $(y_x)_{x<c}$ coincide, so $y_c=\bigwedge_na_n$, and by Lemma~\ref{c0:lem:lambda}(6), $\lambda'(y_c)=\lim\lambda'(a_n)$. Put $b=\bigwedge_n\varphi(a_n)$ (Lemma~\ref{c0:lem:lambda}(6) in $\mathcal M$). Then $\varphi(y_c)\subseteq b$ and
\[
 \lambda(b)=\lim_n\lambda(\varphi a_n)=\lim_n\lambda'(a_n)=\lambda'(y_c)=\lambda(\varphi y_c).
\]
By Lemma~\ref{c0:lem:lambda}(1),
\[
 \operatorname{rel}(b,\varphi y_c)=\lambda(b)-\lambda(\varphi y_c)=0,
\]
so $b\subseteq\varphi(y_c)$ by (C2). Hence $\varphi(y_c)=\bigwedge_n\varphi(a_n)=\bigwedge_{x<c}\varphi(y_x)$, the last equality by monotonicity of $\Phi y$. With $a_n=y_n$ and $b=\bigwedge_n\varphi(y_n)$: $\varphi(\bigwedge_ny_n)\subseteq b$, $\lambda(b)=\lim_n\lambda'(y_n)=\lambda'(\bigwedge_ny_n)=\lambda(\varphi(\bigwedge_ny_n))$, so $\operatorname{rel}(b,\varphi(\bigwedge_ny_n))=0$ and $b=\varphi(\bigwedge_ny_n)$ by (C2); as $\Phi y$ is decreasing,
\[
 \bigwedge_x\varphi(y_x)=b=\varphi(\bigwedge_ny_n)=\varphi(0)=0.
\]

With the increasing sequence $a_n=y_{-n}$ and $b=\bigvee_n\varphi(y_{-n})$: $b\subseteq\varphi(\bigvee_ny_{-n})$ by monotonicity, and $\lambda(b)=\lim_n\lambda'(y_{-n})=\lambda'(\bigvee_ny_{-n})=\lambda(\varphi(\bigvee_ny_{-n}))$ (Lemma~\ref{c0:lem:lambda}(6)), so $\operatorname{rel}(\varphi(\bigvee_ny_{-n}),b)=0$ and $\varphi(\bigvee_ny_{-n})\subseteq b$ by (C2); hence $\bigvee_x\varphi(y_x)=b=\varphi(W')=W$.

The last assertion is the preservation of $\lambda$; it also gives the integrability conditions of \cite{AAC} for $\Phi y$.
\end{proof}

\begin{lemma}\label{c0:lem:V}
The properties (V1)--(V3) of \S\ref{ss:engcharp} hold for the filtered spaces of \S\ref{sssec:engine}, with $\mathfrak L$ their lattice and $\bigcap_{x<c}y_x$ in (V2) the greatest lower bound in $\mathfrak L$.
\end{lemma}

\begin{proof}
(V1) is Lemma~\ref{c0:lem:lambda}(2), (3) for $\iota=\{1\}$.

(V2) Monotonicity and $y_c=\bigwedge_{x<c}y_x$ hold by Definition~\ref{c0:def:filtered}(2), and continuity along decreasing sequences is Lemma~\ref{c0:lem:lambda}(6). For $\epsilon>0$, $\epsilon\mapsto\lambda(y_{c-\epsilon})$ is nondecreasing, and for $a_n=y_{c-1/n}$, as in the proof of Lemma~\ref{c0:lem:induced}, $\lambda(a_n)\to\lambda(\bigwedge_na_n)=\lambda(y_c)$. Hence $\lambda(y_{c-\epsilon})\to\lambda(y_c)$ as $\epsilon\to0^+$.

(V3) By the convention after Definition~\ref{c0:def:filtered}, the maps $\Phi$ of (R6) and the action of $g\in\mathcal G$ are induced by morphisms $\varphi$ preserving normalized length. By Definition~\ref{c0:def:filtered}(3), $(\Phi y)_x=\varphi(y_x)$, $\varphi(u+u')=\varphi u+\varphi u'$, $\varphi(u\cap u')=\varphi u\cap\varphi u'$ and $\lambda(\varphi u)=\lambda(u)$; by Lemma~\ref{c0:lem:induced}, $\Phi y$ is again a point.
\end{proof}

\subsection{The rational model and its degree}\label{c0:sss:model}
We describe the rational model from which the characteristic zero data of \S\ref{sssec:engproof} are built, state the properties of its degree (constructed in \S\ref{c0:sss:degcons}), and state the existence of a pre-model, from which the model is built, as Proposition~\ref{c0:inp:model}. Put $H(u)=-u\log u-(1-u)\log(1-u)$ for $0\le u\le1$, with $0\log0=0$.

\begin{definition}\label{c0:def:ratmodel}
A \emph{rational model} consists of the following data.
\begin{enumerate}
\item[(RM1)] A filtered space $\mathcal M_\Q=(W_\Q,\mathcal D_\Q,\operatorname{rel}_\Q)$ over $\Q$, with normalized length $\lambda_\Q$, and a set $\mathcal U_\Q\subseteq\mathcal D_\Q(\{1\})$ of \emph{generating steps} with $0,W_\Q\in\mathcal U_\Q$.

The \emph{standard} subobjects $\mathrm{St}_\Q(\iota)\subseteq\mathcal D_\Q(\iota)$ form the smallest family with $\mathcal U_\Q\subseteq\mathrm{St}_\Q(\{1\})$ and $0\in\mathrm{St}_\Q(\iota)$ that is closed under $\cap$, $+$, and images and preimages by matrices over $\Q$.
\item[(RM2)] For every prime $\ell$, a module $W_\ell$ over $\Z$ with families $\mathcal D_\ell(\iota)$ of submodules of $W_\ell^\iota$ and a function $\operatorname{rel}_\ell:\mathcal D_\ell(\iota)\times\mathcal D_\ell(\iota)\to[0,\infty]$ satisfying (C1)--(C6) of Definition~\ref{c0:def:lencat} over $R=\Z$ (but not (C7)), a base object $o_\ell\in\mathcal D_\ell(\{1\})$, and monotone maps $\operatorname{loc}_\ell:\mathcal D_\Q(\iota)\to\mathcal D_\ell(\iota)$ (the integral objects at $\ell$) such that, for $S\in\mathcal D_\Q(\iota)$, $S'\in\mathcal D_\Q(\kappa)$, $t\in\Z^{\kappa\times\iota}$ and $0\ne q\in\Z$,
\[
 \begin{gathered}
 \operatorname{loc}_\ell(S\oplus S')=\operatorname{loc}_\ell(S)\oplus\operatorname{loc}_\ell(S'),\qquad t\operatorname{loc}_\ell(S)\subseteq\operatorname{loc}_\ell(tS),\\
 \operatorname{loc}_\ell(S\cap t^{-1}S')=\operatorname{loc}_\ell(S)\cap t^{-1}\operatorname{loc}_\ell(S'),\\
 \operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(S),q\operatorname{loc}_\ell(S)\bigr)=v_\ell(q)\,\lambda_\Q(S).
 \end{gathered}
\]
For an integer matrix $t$ put $\mathrm D^\Q_\ell(t,S)=\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(tS),t\operatorname{loc}_\ell(S)\bigr)$.
\item[(RM3)] For every prime $P$, a filtered space $\overline{\mathcal M}_P=(\overline W_P,\overline{\mathcal D}_P,\overline{\operatorname{rel}}_P)$ over $\overline\F_P$ and monotone maps $\operatorname{red}_P:\mathcal D_\Q(\iota)\to\overline{\mathcal D}_P(\iota)$ with $\operatorname{red}_P(S\oplus S')=\operatorname{red}_PS\oplus\operatorname{red}_PS'$ and, for every integer matrix $t\in\Z^{\kappa\times\iota}$ and $S\in\mathcal D_\Q(\iota)$,
\begin{equation}\label{c0:eq:redaxiom}
 t\operatorname{red}_P(S)\subseteq\operatorname{red}_P(tS),\qquad \overline{\operatorname{rel}}_P\bigl(\operatorname{red}_P(tS),t\operatorname{red}_P(S)\bigr)\le \mathrm D^\Q_P(t,S).
\end{equation}
\end{enumerate}
It satisfies the \emph{column bound} if the following holds \cite[(186)]{abcQ}. Let $U_1,\dots,U_r\in\mathcal U_\Q$, $S_0=U_1\oplus\dots\oplus U_r$, $u_j=\lambda_\Q(U_j)$, let $v_1,\dots,v_s\in\Z^r$ be columns with $S_i=S_{i-1}+v_iW_\Q$ and $S_s=W_\Q^r$, $b_i=\lambda_\Q(S_i)-\lambda_\Q(S_{i-1})$, and $M=[1_r\,|\,v_1\cdots v_s]$.

Then there are weights $w_{jk}\ge0$, vanishing where $M_{jk}=0$, with $\sum_kw_{jk}=1$ for every $j$ and column sums $u_1,\dots,u_r,b_1,\dots,b_s$, such that
\[
 \sum_\ell\log\ell\sum_{i=1}^s\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(S_i),\operatorname{loc}_\ell(S_{i-1})+v_io_\ell\bigr)\le\sum_{j,k:\,w_{jk}>0}w_{jk}\log\frac{|M_{jk}|}{w_{jk}} .
\]
It satisfies the \emph{integral scalar law} if
\begin{enumerate}
\item[(RM4)] for every prime $\ell$, $\operatorname{loc}_\ell(0)=0$, $\operatorname{loc}_\ell(W_\Q)=o_\ell$, and there are families $\mathcal C_\ell(\iota)\subseteq\mathcal D_\ell(\iota)$ containing every $\operatorname{loc}_\ell(S)$, closed under images by integer matrices, with $\operatorname{rel}_\ell(qA,qB)=\operatorname{rel}_\ell(A,B)$ for $A,B\in\mathcal C_\ell(\iota)$ and $0\ne q\in\Z$.
\end{enumerate}
\end{definition}

In \cite{AAC} a rational model carries further structure (points with their filtrations, an action of $\mathcal G$, further structure of the integral objects with a building at every prime, preservation of $\lambda$ by $\operatorname{red}_P$, and the invariance of the reductions under the Frobenius of $\overline\F_P$). These enter Propositions~\ref{inp:engchar0} and~\ref{inp:qchar0} and (RQ) of Proposition~\ref{c0:prop:model}, the Frobenius identity \eqref{c0:eq:frob} (Proposition~\ref{md:prop:frob}, from Propositions~\ref{md:inp:bc} and~\ref{md:inp:compl}) and Lemma~\ref{inp:engtransfer}.

Of the rational model, \S\ref{c0:sss:degcons}, Lemma~\ref{c0:lem:nfmodel} and Lemmas~\ref{c0:lem:artin}--\ref{c0:lem:locdef} use only (RM1)--(RM4) and the column bound.

\begin{proposition}\label{c0:prop:degQ}
Let a rational model satisfy the column bound and the integral scalar law. Then $\delta_\Q(t,S)=\sum_\ell\log\ell\cdot\mathrm D^\Q_\ell(t,S)<\infty$ for all standard $S\in\mathrm{St}_\Q(\iota)$ and $t\in\Z^{\kappa\times\iota}$ (D0), and there is a function $\deg_\Q$ on $\bigcup_\iota\mathrm{St}_\Q(\iota)$ such that for all standard $S,S'$ and $U\in\mathcal U_\Q$:
\begin{enumerate}
\item[(D1)] $\deg_\Q S\le0$;
\item[(D2)] $\deg_\Q U\ge-H(\lambda_\Q(U))$;
\item[(D3)] $\deg_\Q(S\oplus S')=\deg_\Q S+\deg_\Q S'$, and $\deg_\Q$ is invariant under permutations of coordinates;
\item[(D4)] for $S\in\mathrm{St}_\Q(\iota)$ and $t\in\Z^{\kappa\times\iota}$ injective on $\Q^\iota$, with $\delta_\Q(t,S)$ as in (D0) (finite), $|t|=\max(1,\max_{k,i}|t_{ki}|)$ and $w(t)=\sum_k\log\bigl(1+\#\{i:t_{ki}\ne0\}\bigr)$,
\[
 \deg_\Q S+\delta_\Q(t,S)-\lambda_\Q(S)\log|t|-w(t)\le\deg_\Q(tS);
\]
\item[(D5)] for $S\in\mathrm{St}_\Q(\iota_1\sqcup\iota_2)$, with $\pi$ the projection to $W_\Q^{\iota_1}$ and $S^{\iota_2}=j_{\iota_2}^{-1}S$ for the inclusion $j_{\iota_2}$ of $W_\Q^{\iota_2}$,
\[
 \deg_\Q S+\delta_\Q(\pi,S)-|\iota_1\sqcup\iota_2|\log2\le\deg_\Q(S^{\iota_2})+\deg_\Q(\pi S).
\]
\end{enumerate}
In particular $\deg_\Q(0)=\deg_\Q(W_\Q^\iota)=0$ for every finite $\iota$.
\end{proposition}

Proposition~\ref{c0:prop:degQ} is proved in \S\ref{c0:sss:degcons}; (D4) and (D5) correspond to \cite[(191), (192)]{abcQ}.

\begin{proposition}[Invariance of the degree]\label{c0:prop:degQinv}
Let a rational model satisfy the column bound and the integral scalar law, and let a group $\mathcal G$ act on it as follows: by automorphisms $(h_\iota)_\iota$ of $\mathcal M_\Q$ (Definition~\ref{c0:def:filtered}(3)) with $\lambda_\Q\circ h_\iota=\lambda_\Q$, $(hh')_\iota=h_\iota h'_\iota$, $1_\iota=\mathrm{id}$ and $h_{\{1\}}(\mathcal U_\Q)\subseteq\mathcal U_\Q$; and, for every prime $\ell$, by bijections $h_{\ell,\iota}$ of families $\mathcal C_\ell(\iota)\subseteq\mathcal D_\ell(\iota)$ that contain all $\operatorname{loc}_\ell(S)$ and are closed under images by integer matrices, with
\[
 \operatorname{rel}_\ell(h_{\ell,\iota}A,h_{\ell,\iota}B)=\operatorname{rel}_\ell(A,B),\qquad h_{\ell,\kappa}(tA)=t\,h_{\ell,\iota}A,\qquad h_{\ell,\iota}\operatorname{loc}_\ell(S)=\operatorname{loc}_\ell(h_\iota S)
\]
for $A,B\in\mathcal C_\ell(\iota)$, $t\in\Z^{\kappa\times\iota}$, $S\in\mathcal D_\Q(\iota)$. Assume that $\mathcal G$ is the union of a family $\mathfrak H$ of finite subgroups such that any two members of $\mathfrak H$ lie in a third. Then $h_\iota\mathrm{St}_\Q(\iota)=\mathrm{St}_\Q(\iota)$, and there is a function $\deg_\Q$ with (D1)--(D5) of Proposition~\ref{c0:prop:degQ} and
\begin{enumerate}
\item[(D6)] $\deg_\Q(h_\iota S)=\deg_\Q S$ for $h\in\mathcal G$ and $S\in\mathrm{St}_\Q(\iota)$.
\end{enumerate}
For the group $\mathcal G$ of Definition~\ref{md:def:G}, the subgroups $\mathcal G_U=\{g\in\mathcal G:g\text{ acts through }U\}$, $U\subset\N^2$ finite, form such a family $\mathfrak H$.
\end{proposition}

\begin{proof}
\emph{Standard objects.} By Definition~\ref{c0:def:filtered}(3), $h_\iota$ commutes with $+$, $\cap$, and images and preimages by rational matrices, and $h_\iota0=0$. Fix $h$ and put $\mathcal F(\iota)=\{S\in\mathrm{St}_\Q(\iota):h_\iota S\in\mathrm{St}_\Q(\iota)\}$.

Then $\mathcal U_\Q\subseteq\mathcal F(\{1\})$, as $h_{\{1\}}\mathcal U_\Q\subseteq\mathcal U_\Q\subseteq\mathrm{St}_\Q(\{1\})$, and $0\in\mathcal F(\iota)$. For $S,S'\in\mathcal F(\iota)$, $S''\in\mathcal F(\kappa)$ and $t\in\Q^{\kappa\times\iota}$,
\[
 h_\iota(S+S')=h_\iota S+h_\iota S',\quad h_\iota(S\cap S')=h_\iota S\cap h_\iota S',\quad h_\kappa(tS)=t\,h_\iota S,\quad h_\iota(t^{-1}S'')=t^{-1}h_\kappa S''
\]
lie in $\mathrm{St}_\Q$; so $\mathcal F$ is closed under $+$, $\cap$, images and preimages. By the minimality in Definition~\ref{c0:def:ratmodel}(RM1), $\mathcal F=\mathrm{St}_\Q$, i.e.\ $h_\iota\mathrm{St}_\Q(\iota)\subseteq\mathrm{St}_\Q(\iota)$ for every $h\in\mathcal G$. Applied to $h^{-1}$, with $h_\iota(h^{-1})_\iota=1_\iota=\mathrm{id}$,
\[
 \mathrm{St}_\Q(\iota)=h_\iota(h^{-1})_\iota\mathrm{St}_\Q(\iota)\subseteq h_\iota\mathrm{St}_\Q(\iota).
\]

\emph{The system.} Let $I$ be the set of standard objects and $\Sigma\subseteq\R^I$ the set of $f$ with
\[
 f(S)\le0,\quad f(U)\ge-H(\lambda_\Q(U))\ (U\in\mathcal U_\Q),\quad f(S\oplus S')=f(S)+f(S'),\quad f(\sigma S)=f(S),
\]
and the inequalities (D4), (D5) with $f$ in place of $\deg_\Q$ ($\sigma$ a permutation matrix). By Proposition~\ref{c0:prop:degQ}, $\Sigma\ne\varnothing$. By Lemma~\ref{c0:dg:lem:bS}, for every $S\in I$ finitely many of these conditions give a lower bound $f(S)\ge b_S\in\R$ for all $f\in\Sigma$. Each condition involves at most three coordinates and is a closed half-space or hyperplane, so $\Sigma$ is a closed convex subset of the compact space $\prod_{S\in I}[b_S,0]$.

\emph{$\Sigma$ is stable.} For $h\in\mathcal G$ and $f\in\Sigma$ put $(h\cdot f)(S)=f(h_\iota S)$. The relations
\[
 \begin{gathered}
 h(S\oplus S')=hS\oplus hS',\quad h(\sigma S)=\sigma hS,\quad h(tS)=t\,hS,\quad h(\pi S)=\pi\,hS,\\
 (hS)^{\iota_2}=h(S^{\iota_2}),\quad \lambda_\Q(hS)=\lambda_\Q(S)
 \end{gathered}
\]
hold since $h$ commutes with images and preimages and preserves $\lambda_\Q$; $hU\in\mathcal U_\Q$ for $U\in\mathcal U_\Q$; and, as $t\operatorname{loc}_\ell(S)\in\mathcal C_\ell$,
\[
 \mathrm D^\Q_\ell(t,hS)=\operatorname{rel}_\ell\bigl(h_\ell\operatorname{loc}_\ell(tS),\,t\,h_\ell\operatorname{loc}_\ell(S)\bigr)=\operatorname{rel}_\ell\bigl(h_\ell\operatorname{loc}_\ell(tS),\,h_\ell(t\operatorname{loc}_\ell(S))\bigr)=\mathrm D^\Q_\ell(t,S),
\]
so $\delta_\Q(t,hS)=\delta_\Q(t,S)$ and $\delta_\Q(\pi,hS)=\delta_\Q(\pi,S)$. Each condition on $h\cdot f$ at $S$ is the same condition on $f$ at $hS$; hence $h\cdot f\in\Sigma$.

\emph{Averaging.} For $H\in\mathfrak H$ let $\Sigma^H=\{f\in\Sigma:f(h_\iota S)=f(S)\ (h\in H,\ S\in I)\}$, a closed subset. For $f\in\Sigma$, $f_H=|H|^{-1}\sum_{h\in H}h\cdot f\in\Sigma$ by convexity, and for $h_0\in H$
\[
 f_H(h_0S)=\frac1{|H|}\sum_{h\in H}f\bigl((hh_0)S\bigr)=f_H(S),
\]
since $h\mapsto hh_0$ is a bijection of $H$; so $\Sigma^H\ne\varnothing$. For $H_1,\dots,H_k\in\mathfrak H$ choose $H\in\mathfrak H$ containing all $H_i$; then $\varnothing\ne\Sigma^H\subseteq\bigcap_i\Sigma^{H_i}$. By compactness, $\bigcap_{H\in\mathfrak H}\Sigma^H\ne\varnothing$; any $\deg_\Q$ in it has (D1)--(D6), since $\mathcal G=\bigcup\mathfrak H$.

\emph{The family $\mathcal G_U$.} By Lemma~\ref{md:lem:G}(1), (2), $\mathcal G_U$ is a subgroup, $g\mapsto g_U$ embeds it into the symmetric group of the finite set $\Omega_U$, and $\mathcal G_U\cup\mathcal G_{U'}\subseteq\mathcal G_{U\cup U'}$; by Definition~\ref{md:def:G}, $\mathcal G=\bigcup_U\mathcal G_U$.
\end{proof}

Proposition~\ref{c0:prop:degQinv} adds the invariance under a group action to Proposition~\ref{c0:prop:degQ}. It is the final step of the construction of the degree in \cite[\S22.1]{abcQ}: the group of local permutations of $\Omega$ is locally finite, it preserves the system, and averaging over finite subgroups followed by compactness gives an invariant solution.

\subsection{Construction of the degree}\label{c0:sss:degcons}
We prove Proposition~\ref{c0:prop:degQ} and the lower bounds $b_S$ used in the proof of Proposition~\ref{c0:prop:degQinv}. The degree is a solution of the linear system \eqref{c0:dg:eq:system} below. We show that every standard object is obtained from generating steps by five operations (Lemma~\ref{c0:dg:lem:gen}), attach to weighted eliminations of coordinates a value bounded on direct sums of generating steps by the column bound (Lemma~\ref{c0:dg:lem:diag}), compose eliminations along projections and injective integer maps (Lemmas~\ref{c0:dg:lem:rule1}, \ref{c0:dg:lem:rule2}), derive a bound linear in the multiplicity (Lemma~\ref{c0:dg:lem:unif}) and from it an inequality for cycles (Lemma~\ref{c0:dg:lem:cycle}).

Finite subsystems are then solvable by the theorem of alternatives (Lemma~\ref{c0:dg:lem:alt}, Proposition~\ref{c0:dg:prop:finite}), and compactness gives a solution of the whole system. The construction follows \cite[\S22.1]{abcQ}.

Throughout, a rational model with the column bound and the integral scalar law (Definition~\ref{c0:def:ratmodel}) is fixed; we write $W=W_\Q$, $\lambda=\lambda_\Q$, $\mathcal U=\mathcal U_\Q$, $\mathrm{St}=\mathrm{St}_\Q$, $\operatorname{loc}=\operatorname{loc}_\ell$, $\operatorname{rel}=\operatorname{rel}_\ell$ when $\ell$ is fixed, and $o=o_\ell$.

Finite sets are taken from a fixed universe, so that $\mathcal I=\bigsqcup_\iota\mathrm{St}(\iota)$ is a set. Objects of $\mathcal D_\Q(\iota)$ are $\Q$-subspaces of $W^\iota$, so $tS=(ct)S$ and $t^{-1}S'=(ct)^{-1}S'$ for $0\ne c\in\Z$; hence images and preimages by rational matrices are images and preimages by integer matrices. For an integer matrix $t\in\Z^{\kappa\times\iota}$ and $S\in\mathrm{St}(\iota)$,
\[
 \delta(t,S)=\delta_\Q(t,S)=\sum_\ell\log\ell\cdot\mathrm D^\Q_\ell(t,S)\in[0,\infty],\qquad L(t)=w(t)=\sum_{k\in\kappa}\log\bigl(1+\#\{i:t_{ki}\ne0\}\bigr),
\]
and $|t|=\max(1,\max_{k,i}|t_{ki}|)$. For a partition $\iota=\iota_1\sqcup\iota_2$ let $\pi=\pi_{\iota_1}:W^\iota\to W^{\iota_1}$ be the projection and $j_{\iota_2}$ the inclusion of $W^{\iota_2}$; put
\[
 \mathrm P(S)=\pi S\in\mathrm{St}(\iota_1),\qquad \mathrm K(S)=S^{\iota_2}=j_{\iota_2}^{-1}S\in\mathrm{St}(\iota_2),
\]
and use the same notation $\mathrm K(A)=j_{\iota_2}^{-1}A$ for $A\in\mathcal D_\ell(\iota)$. For a bijection $\sigma:\iota\to\kappa$ we use its permutation matrix, and write $S\cong S'$ if $S'=\sigma S$ for some bijection $\sigma$. Disjoint unions of index sets are chosen with $\iota\sqcup\varnothing=\varnothing\sqcup\iota=\iota$. The unique object of $\mathcal D_\Q(\varnothing)$ is denoted $\mathbf 0$; then $S\oplus\mathbf 0=S$ and $\mathbf 0\oplus\mathbf 0=\mathbf 0$.

\begin{lemma}[Generation]\label{c0:dg:lem:gen}
Let $\mathcal A$ be the smallest family $(\mathcal A(\iota))_\iota$, $\mathcal A(\iota)\subseteq\mathcal D_\Q(\iota)$, with $\mathcal U\subseteq\mathcal A(\{1\})$, $\mathbf 0\in\mathcal A(\varnothing)$, closed under $\oplus$, under $S\mapsto\sigma S$ for bijections $\sigma$, under $S\mapsto gS$ for integer matrices $g$ injective on $\Q^\iota$, and under $\mathrm P$ and $\mathrm K$ for all partitions. Then $\mathcal A=\mathrm{St}$.
\end{lemma}

\begin{proof}
$\mathcal A\subseteq\mathrm{St}$: $\mathcal U\subseteq\mathrm{St}(\{1\})$ and $\mathbf 0=0\in\mathrm{St}(\varnothing)$ by (RM1); $S\oplus S'=jS+j'S'$ for the coordinate inclusions $j,j'$; $\sigma S$, $gS$, $\mathrm P(S)$ are images and $\mathrm K(S)$ is a preimage.

$\mathrm{St}\subseteq\mathcal A$: as $\mathcal U\subseteq\mathcal A(\{1\})$ and rational matrices act as integer matrices, by the minimality in (RM1) it suffices that $\mathcal A$ contains $0\in\mathcal D_\Q(\iota)$ and is closed under $\cap$, $+$ and images and preimages by integer matrices. Let
\[
 S\in\mathcal A(\iota),\qquad S''\in\mathcal A(\iota),\qquad S'\in\mathcal A(\kappa),\qquad t\in\Z^{\kappa\times\iota}.
\]

Since $0,W\in\mathcal U$, $0^\iota=0^{\oplus\iota}$ and $W^\iota=W^{\oplus\iota}$ lie in $\mathcal A(\iota)$. The graph matrix $\binom t{1_\iota}$ is injective, and
\[
 tS=\mathrm P\Bigl(\tbinom t{1_\iota}S\Bigr),\qquad t^{-1}S'=\mathrm K\bigl(h(S'\oplus W^\iota)\bigr),\quad h=\begin{pmatrix}1_\kappa&-t\\0&1_\iota\end{pmatrix},
\]
with the partitions $\kappa\sqcup\iota$, $\iota_1=\kappa$; indeed $x\in\mathrm K(h(S'\oplus W^\iota))$ iff $(y-tx,x)=(0,x)$ for some $y\in S'$. Finally
\[
 S+S''=(1_\iota\ 1_\iota)(S\oplus S''),\qquad S\cap S''=\binom{1_\iota}{1_\iota}^{-1}(S\oplus S'').
\]
\end{proof}

\begin{lemma}[Local calculus]\label{c0:dg:lem:loc}
Let $\ell$ be a prime, $S\in\mathrm{St}(\iota)$, $S'\in\mathrm{St}(\iota')$, $t\in\Z^{\kappa\times\iota}$, $t'\in\Z^{\kappa'\times\iota'}$, $s\in\Z^{\mu\times\kappa}$.
\begin{enumerate}
\item $\lambda(tS)=\lambda(S)-\lambda(S\cap t^{-1}0)$; for $\iota=\iota_1\sqcup\iota_2$, $\lambda(S)=\lambda(\mathrm P(S))+\lambda(\mathrm K(S))$.
\item $\operatorname{loc}(VS)=V\operatorname{loc}(S)$ for $V\in GL_\iota(\Z)$; $\operatorname{loc}(0)=0$ and $\operatorname{loc}(W^\iota)=o^\iota$; $\mathrm K(\operatorname{loc}S)=\operatorname{loc}(\mathrm K(S))$.
\item For $A'\subseteq A$ in $\mathcal D_\ell(\iota)$ and $C'\subseteq C$ in $\mathcal D_\ell(\iota')$: $\operatorname{rel}(A\oplus C,A'\oplus C')=\operatorname{rel}(A,A')+\operatorname{rel}(C,C')$, and $\operatorname{rel}(\sigma A,\sigma A')=\operatorname{rel}(A,A')$ for bijections $\sigma$.
\item $\mathrm D_\ell(t\oplus t',S\oplus S')=\mathrm D_\ell(t,S)+\mathrm D_\ell(t',S')$, where $\mathrm D_\ell=\mathrm D^\Q_\ell$.
\item If $s$ is injective on $tS$, then $\mathrm D_\ell(st,S)=\mathrm D_\ell(s,tS)+\mathrm D_\ell(t,S)$.
\item If $t$ is injective on $S$ and $0\ne q\in\Z$, then $\mathrm D_\ell(qt,S)=\mathrm D_\ell(t,S)+v_\ell(q)\lambda(S)$.
\item $\Gamma_tS=\binom t{1_\iota}S\in\mathrm{St}(\kappa\sqcup\iota)$ satisfies $\mathrm D_\ell(t,S)=\mathrm D_\ell(\pi_\kappa,\Gamma_tS)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (C5) with $B'=0$ and Lemma~\ref{c0:lem:lambda}(2),
\[
 \lambda(tS)=\operatorname{rel}_\Q(tS,0)=\operatorname{rel}_\Q(S,t^{-1}0)=\lambda(S)-\lambda(S\cap t^{-1}0).
\]
For $t=\pi$, $S\cap\pi^{-1}0=j_{\iota_2}\mathrm K(S)=0\oplus\mathrm K(S)$, of normalized length $\lambda(\mathrm K(S))$ by Lemma~\ref{c0:lem:lambda}(5).

(2) By (RM2) for $V$ and $V^{-1}$, $V\operatorname{loc}S\subseteq\operatorname{loc}(VS)$ and $V^{-1}\operatorname{loc}(VS)\subseteq\operatorname{loc}(S)$. The values at $0$ and $W^\iota$ follow from (RM4) and $\operatorname{loc}(S\oplus S')=\operatorname{loc}S\oplus\operatorname{loc}S'$.

By the preimage identity of (RM2) with $\pi$ and $0\in\mathcal D_\Q(\iota_1)$,
\[
 \operatorname{loc}S\cap\pi^{-1}0=\operatorname{loc}(S\cap\pi^{-1}0)=\operatorname{loc}(0\oplus\mathrm K(S))=0\oplus\operatorname{loc}(\mathrm K(S)).
\]

(3) Let $j,j'$ be the coordinate inclusions. By (C5) for $j$ and $B'=jA'+j'C$, as $jA+B'=A\oplus C$ and $j^{-1}B'=A'$, $\operatorname{rel}(A\oplus C,A'\oplus C)=\operatorname{rel}(A,A')$; by (C5) for $j'$ and $B''=jA'+j'C'$, as $j'C+B''=A'\oplus C$ and $j'^{-1}B''=C'$, $\operatorname{rel}(A'\oplus C,A'\oplus C')=\operatorname{rel}(C,C')$; and (C4) for $A'\oplus C'\subseteq A'\oplus C\subseteq A\oplus C$ gives the sum.

By (C5) for $\sigma$ and for $1$, $\operatorname{rel}(\sigma A,\sigma A')=\operatorname{rel}(\sigma A+\sigma A',\sigma A')=\operatorname{rel}(A,\sigma^{-1}\sigma A')=\operatorname{rel}(A,A')$.

(4) $\operatorname{loc}((t\oplus t')(S\oplus S'))=\operatorname{loc}(tS)\oplus\operatorname{loc}(t'S')$ and $(t\oplus t')\operatorname{loc}(S\oplus S')=t\operatorname{loc}S\oplus t'\operatorname{loc}S'$; apply (3).

(5) $\operatorname{loc}(stS)\supseteq s\operatorname{loc}(tS)\supseteq st\operatorname{loc}S$ by (RM2), so by (C4)
\[
 \mathrm D_\ell(st,S)=\mathrm D_\ell(s,tS)+\operatorname{rel}(s\operatorname{loc}(tS),s\,t\operatorname{loc}S).
\] By Lemma~\ref{md:lem:relid}(4) for $A=\operatorname{loc}(tS)\supseteq B=t\operatorname{loc}S$,
\[
 \operatorname{rel}(A,B)=\operatorname{rel}(sA,sB)+\operatorname{rel}(A\cap s^{-1}0,B),\qquad A\cap s^{-1}0=\operatorname{loc}(tS\cap s^{-1}0)=\operatorname{loc}(0)=0,
\]
by (RM2) and (RM4). Hence $\operatorname{rel}(sA,sB)=\mathrm D_\ell(t,S)$.

(6) As $qtS=tS$ and $\lambda(tS)=\lambda(S)$ by (1), $A=\operatorname{loc}(tS)\supseteq qA\supseteq q\,t\operatorname{loc}S$, and (C4), the scalar formula of (RM2) and (RM4) for $A,t\operatorname{loc}S\in\mathcal C_\ell(\kappa)$ give
\[
 \mathrm D_\ell(qt,S)=\operatorname{rel}(A,qA)+\operatorname{rel}(qA,q\,t\operatorname{loc}S)=v_\ell(q)\lambda(S)+\operatorname{rel}(A,t\operatorname{loc}S).
\]

(7) $\Gamma_tS=(W^\kappa\oplus S)\cap m^{-1}0$ with $m=(1_\kappa\ \,{-t})$. By (RM2), (2) and $t\operatorname{loc}S\subseteq t\operatorname{loc}(W^\iota)\subseteq\operatorname{loc}(tW^\iota)\subseteq o^\kappa$,
\[
 \operatorname{loc}(\Gamma_tS)=(o^\kappa\oplus\operatorname{loc}S)\cap m^{-1}0=\{(tx,x):x\in\operatorname{loc}S\},
\]
so $\pi_\kappa\operatorname{loc}(\Gamma_tS)=t\operatorname{loc}S$, while $\pi_\kappa\Gamma_tS=tS$.
\end{proof}

\begin{definition}\label{c0:dg:def:elim}
Let $S\in\mathrm{St}(\iota)$ and $r=|\iota|$. An \emph{elimination} $\varepsilon$ on $S$ consists of an enumeration $\iota=\{1,\dots,r\}$, weights $a\in\R^r$ and integers $v_{jk}$ $(1\le k<j\le r)$ with $v_{jk}\ne0\Rightarrow\log|v_{jk}|\le a_k-a_j$. Its stages are $B_k:W^{\{k,\dots,r\}}\to W^{\{k+1,\dots,r\}}$, $(B_kx)_j=x_j-v_{jk}x_k$, its objects $Q_0=S$, $Q_k=B_kQ_{k-1}\in\mathrm{St}(\{k+1,\dots,r\})$, and, with $c_j=\#\{k<j:v_{jk}\ne0\}$, its \emph{value} is
\[
 \operatorname{val}(\varepsilon)=\sum_{k=1}^r\Bigl(\delta(B_k,Q_{k-1})+a_k\bigl(\lambda(Q_{k-1})-\lambda(Q_k)\bigr)-\log(1+c_k)\Bigr)\in(-\infty,\infty].
\]
For $U=(U_1,\dots,U_m)\in\mathcal U^m$ and $a\in\R^m$ put $U_*=U_1\oplus\dots\oplus U_m\in\mathrm{St}(m)$, $u_j=\lambda(U_j)$ and
\[
 C(U,a)=\sum_{j=1}^m\bigl(a_ju_j+H(u_j)\bigr).
\]
\end{definition}

Since $Q_r\in\mathrm{St}(\varnothing)$, $\sum_k(\lambda(Q_{k-1})-\lambda(Q_k))=\lambda(S)$. Hence:
\begin{enumerate}
\item[(E1)] replacing $a$ by $a+c$ $(c\in\R)$, with the same $v_{jk}$, gives an elimination of value $\operatorname{val}(\varepsilon)+c\lambda(S)$;
\item[(E2)] the elimination with $v_{jk}=0$ and constant weight $\alpha$ has $c_k=0$ and value $\ge\alpha\lambda(S)$;
\item[(E3)] eliminations on $S$ and on $\sigma S$ correspond under the bijection $\sigma$, with equal values, by Lemma~\ref{c0:dg:lem:loc}(2), (3).
\end{enumerate}

\begin{lemma}[Diagonal bound]\label{c0:dg:lem:diag}
Let $U\in\mathcal U^m$. Every elimination $\varepsilon$ on $U_*$ with weights $a$ satisfies $\operatorname{val}(\varepsilon)\le C(U,a)$.
\end{lemma}

\begin{proof}
By (E3) we may take the enumeration $1,\dots,m$ of the summands. Let $v_k\in\Z^m$ be the vector with entries $0$ at $j<k$, $1$ at $j=k$ and $v_{jk}$ at $j>k$, $V=[v_1\cdots v_m]\in GL_m(\Z)$, $E_k=B_k\cdots B_1$ and $N_k=\sum_{k'\le k}v_{k'}W$. Write $x|_{>k}=(x_j)_{j>k}$. We show by induction on $k\in\{0,\dots,m\}$ ($E_0=1$) that
\[
 E_kv_{k'}=0\quad(k'\le k),\qquad E_kv_{k'}=v_{k'}|_{>k}\quad(k'>k).
\]
For $k=0$ this is $E_0v_{k'}=v_{k'}$. Let $k\ge1$; then $E_k=B_kE_{k-1}$. For $k'<k$, $E_kv_{k'}=B_k0=0$. For $k'=k$, $x=E_{k-1}v_k=v_k|_{>k-1}$ has $x_k=1$, $x_j=v_{jk}$ $(j>k)$, so $(B_kx)_j=v_{jk}-v_{jk}\cdot1=0$. For $k'>k$, $x=E_{k-1}v_{k'}=v_{k'}|_{>k-1}$ has $x_k=(v_{k'})_k=0$, so $(B_kx)_j=x_j$ $(j>k)$, i.e.\ $E_kv_{k'}=v_{k'}|_{>k}$.

Hence $E_kV=[0\mid V''_k]$ with $V''_k$ unipotent lower triangular, $\ker E_k=N_k$, and $\sigma_k=V\binom0{V''^{-1}_k}$ is an integer matrix with $E_k\sigma_k=1$. Put
\[
 S_k=S_0+N_k=S_{k-1}+v_kW,\quad S_0=U_*,\quad S_m=W^m,\quad b_k=\lambda(S_k)-\lambda(S_{k-1}).
\]
These are the data of the column bound for $M=[1_m\mid V]$.

\emph{Lengths.} By Lemma~\ref{c0:dg:lem:loc}(1), Lemma~\ref{c0:lem:lambda}(2) and $\lambda(N_k)=\lambda(V(W^k\oplus0))=k$,
\[
 \lambda(Q_k)=\lambda(S_0)-\lambda(S_0\cap N_k)=\lambda(S_k)-k,
\]
so $\lambda(Q_{k-1})-\lambda(Q_k)=1-b_k$.

\emph{Local terms.} For $X\in\mathrm{St}(m)$, $\sigma_kE_kX\subseteq X+N_k$, so by (RM2)
\[
 \operatorname{loc}(E_kX)=E_k\sigma_k\operatorname{loc}(E_kX)\subseteq E_k\operatorname{loc}(X+N_k)\subseteq\operatorname{loc}(E_kX);
\]
hence $\operatorname{loc}Q_k=E_k\operatorname{loc}S_k$ and $B_k\operatorname{loc}Q_{k-1}=E_k\operatorname{loc}S_{k-1}$. Let $A=\operatorname{loc}S_k$ and $A'=\operatorname{loc}S_{k-1}+v_ko\subseteq A$ (as $v_ko\subseteq\operatorname{loc}(v_kW)$).

By (RM2), (RM4) and Lemma~\ref{c0:dg:lem:loc}(2), $A\cap E_k^{-1}0=\operatorname{loc}(N_k)=V(o^k\oplus0)=\sum_{k'\le k}v_{k'}o\subseteq A'$ (as $v_{k'}o\subseteq\operatorname{loc}(v_{k'}W)\subseteq\operatorname{loc}S_{k-1}$ for $k'<k$), and $E_kA'=E_k\operatorname{loc}S_{k-1}$. Lemma~\ref{md:lem:relid}(4) gives
\[
 \mathrm D_\ell(B_k,Q_{k-1})=\operatorname{rel}(E_kA,E_kA')=\operatorname{rel}_\ell\bigl(\operatorname{loc}S_k,\operatorname{loc}S_{k-1}+v_ko\bigr).
\]

\emph{Column bound.} Let $w$ be the weights of the column bound; write $w_j^\circ$ for the weight at $(j,j)$ of $1_m$ and $w^*_{jk}$ for the weight at $(j,k)$ of $V$. The $j$-th column of $1_m$ has one nonzero entry, so $w_j^\circ=u_j$ and $\sum_kw^*_{jk}=1-u_j$; also $\sum_jw^*_{jk}=b_k$, and $w^*_{jk}>0$ only if $k=j$ or $k<j$, $v_{jk}\ne0$. Since $\log|v_{jk}|\le a_k-a_j$,
\[
 \sum_{j,k}w^*_{jk}\log|M_{jk}|\le\sum_{k\le j}w^*_{jk}(a_k-a_j)=\sum_ka_kb_k-\sum_ja_j(1-u_j).
\]
For fixed $j$ the weights are $u_j$ and at most $1+c_j$ numbers of sum $1-u_j$; by concavity of $-x\log x$, $-\sum_kw_{jk}\log w_{jk}\le H(u_j)+(1-u_j)\log(1+c_j)$. Hence
\[
 \sum_k\delta(B_k,Q_{k-1})\le\sum_ka_kb_k-\sum_ja_j(1-u_j)+\sum_jH(u_j)+\sum_j(1-u_j)\log(1+c_j),
\]
and
\[
 \operatorname{val}(\varepsilon)\le\sum_ja_ju_j+\sum_jH(u_j)-\sum_ju_j\log(1+c_j)\le C(U,a).\qedhere
\]
\end{proof}

\begin{lemma}[Projections]\label{c0:dg:lem:rule1}
Let $S\in\mathrm{St}(\iota_1\sqcup\iota_2)$, and let $\varepsilon_2$, $\varepsilon_1$ be eliminations on $\mathrm K(S)$, $\mathrm P(S)$. The elimination $\varepsilon$ on $S$ which enumerates $\iota_2$ as $\varepsilon_2$ followed by $\iota_1$ as $\varepsilon_1$, with the weights and integers of $\varepsilon_2$, $\varepsilon_1$ and $v_{jk}=0$ for $k\in\iota_2$, $j\in\iota_1$, satisfies
\[
 \operatorname{val}(\varepsilon)=\operatorname{val}(\varepsilon_2)+\operatorname{val}(\varepsilon_1)+\delta(\pi,S).
\]
\end{lemma}

\begin{proof}
During the stages of $\iota_2$, $B_k=1_{\iota_1}\oplus B'_k$ with $B'_k$ the stages of $\varepsilon_2$, and $c_j$ is that of $\varepsilon_2$ $(j\in\iota_2)$, resp.\ $\varepsilon_1$ $(j\in\iota_1)$. For $Q\in\mathrm{St}(\iota_1\sqcup\iota')$, $\pi(BQ)=\pi Q$ and $\mathrm K(BQ)=B'\mathrm K(Q)$; so $\pi Q_k=\mathrm P(S)$, $\mathrm K(Q_k)=Q'_k$ (the objects of $\varepsilon_2$), and after the last stage of $\iota_2$ the object is $\mathrm P(S)$, on which $\varepsilon$ continues as $\varepsilon_1$.

By Lemma~\ref{c0:dg:lem:loc}(1), $\lambda(Q_{k-1})-\lambda(Q_k)=\lambda(Q'_{k-1})-\lambda(Q'_k)$.

Fix $\ell$, a stage $B=1\oplus B'$ of $\iota_2$, $Q=Q_{k-1}$, $A=\operatorname{loc}(BQ)\supseteq A'=B\operatorname{loc}Q$. By Lemma~\ref{md:lem:relid}(4) and (C3),
\[
 \operatorname{rel}(A,A')=\operatorname{rel}(\pi A,\pi A')+\operatorname{rel}(A\cap\pi^{-1}0,A'\cap\pi^{-1}0).
\]
By Lemma~\ref{c0:dg:lem:loc}(2), $A\cap\pi^{-1}0=0\oplus\operatorname{loc}(B'\mathrm K(Q))$ and $A'\cap\pi^{-1}0=0\oplus B'\mathrm K(\operatorname{loc}Q)=0\oplus B'\operatorname{loc}(\mathrm K(Q))$; and $\pi A'=\pi\operatorname{loc}Q$. By Lemma~\ref{c0:dg:lem:loc}(3),
\[
 \mathrm D_\ell(B,Q_{k-1})=\mathrm D_\ell(B'_k,Q'_{k-1})+\operatorname{rel}\bigl(\pi\operatorname{loc}Q_k,\pi\operatorname{loc}Q_{k-1}\bigr).
\]
The objects $\pi\operatorname{loc}Q_k$ increase with $k$, from $\pi\operatorname{loc}S$ to $\operatorname{loc}\mathrm P(S)$; by (C4) the last terms add up to $\mathrm D_\ell(\pi,S)$. Summing over $\ell$ with weights $\log\ell$ and over the stages gives the identity.
\end{proof}

\begin{lemma}[Injective maps]\label{c0:dg:lem:rule2}
Let $S\in\mathrm{St}(\iota)$, $g\in\Z^{\kappa\times\iota}$ injective on $\Q^\iota$, $R\ge|g|$, $Y\in\mathrm{St}(\tau)$, and $\varepsilon$ an elimination on $gS\oplus Y$ with weight $\beta$ on $\kappa$ and weights $b$ on $\tau$. There is an elimination $\varepsilon'$ on $S\oplus0^\kappa\oplus Y$ with weights $\beta+\log R$ on $\iota$, $\beta$ on $\kappa$, $b$ on $\tau$ and
\[
 \operatorname{val}(\varepsilon')\ge\operatorname{val}(\varepsilon)+\delta(g,S)-L(g).
\]
\end{lemma}

\begin{proof}
Enumerate $\iota$ first, then $\kappa\sqcup\tau$ as in $\varepsilon$. The stage of $i\in\iota$ has $v_{ki}=-g_{ki}$ $(k\in\kappa)$ and $v_{ji}=0$ otherwise; $\log|g_{ki}|\le\log R=(\beta+\log R)-\beta$. The composite $G$ of these stages is $(x,y,z)\mapsto(y+gx,z)$, so the object after them is $gS\oplus Y$, and $\varepsilon'$ continues with the integers of $\varepsilon$.

Each stage of $\iota$ is injective on its object: an element of the kernel has the form $(x_i,0,y,0)$ with $y=-g_{\cdot i}x_i$ and $y=\sum_{i'<i}g_{\cdot i'}x_{i'}$ for some $x\in S$ with $x_{i'}=0$ $(i'>i)$, so $gx=0$ and $x=0$. Hence these stages contribute no change of $\lambda$ and, by Lemma~\ref{c0:dg:lem:loc}(5) applied stage by stage, local terms of sum
\[
 \delta(G,S\oplus0^\kappa\oplus Y)=\sum_\ell\log\ell\cdot\operatorname{rel}\bigl(\operatorname{loc}(gS)\oplus\operatorname{loc}Y,\ g\operatorname{loc}S\oplus\operatorname{loc}Y\bigr)=\delta(g,S)
\]
by Lemma~\ref{c0:dg:lem:loc}(2), (3). The stages of $\iota$ have $c_i=0$. The later stages have the objects, local terms and weights of $\varepsilon$; for $k\in\kappa$ the count $c_k$ increases by $m_k=\#\{i:g_{ki}\ne0\}$, and $\log(1+c_k+m_k)\le\log(1+c_k)+\log(1+m_k)$, $\sum_k\log(1+m_k)=L(g)$.
\end{proof}

\begin{definition}\label{c0:dg:def:att}
For $S\in\mathrm{St}(\iota)$ and $\alpha\in\R$, let $\mathfrak A_\alpha(S)$ be the set of $s\in\R$ for which there are $m\ge0$, $U\in\mathcal U^m$, $a\in\R^m$ and an elimination on $S\oplus U_*$ with weight $\alpha$ on $\iota$, weights $a$ on $U_*$, and value $\ge s+C(U,a)$. Put $\mathfrak A(S)=\mathfrak A_\alpha(S)-\alpha\lambda(S)$.
\end{definition}

By (E1) and $C(U,a+c)=C(U,a)+c\lambda(U_*)$, $\mathfrak A(S)$ does not depend on $\alpha$. It is closed downwards.

\begin{lemma}\label{c0:dg:lem:att}
Let $S\in\mathrm{St}(\iota)$, $S'\in\mathrm{St}(\iota')$.
\begin{enumerate}
\item[(a)] $0\in\mathfrak A(S)$ and $\mathfrak A(\sigma S)=\mathfrak A(S)$.
\item[(b)] $\mathfrak A(S)+\mathfrak A(S')\subseteq\mathfrak A(S\oplus S')$.
\item[(c)] If $U_0\in\mathcal U$, then $\mathfrak A(S\oplus U_0)-H(\lambda(U_0))\subseteq\mathfrak A(S)$.
\item[(d)] If $\iota=\iota_1\sqcup\iota_2$, $x\in\mathfrak A(\mathrm P(S))$, $y\in\mathfrak A(\mathrm K(S))$ and $c\in\R$, $c\le\delta(\pi,S)$, then $x+y+c\in\mathfrak A(S)$.
\item[(e)] If $g\in\Z^{\kappa\times\iota}$ is injective on $\Q^\iota$, $R\ge|g|$, $x\in\mathfrak A(gS)$ and $c\le\delta(g,S)$, then $x+c-L(g)-\lambda(S)\log R\in\mathfrak A(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is (E2) with $m=0$ and (E3). (c) An elimination on $(S\oplus U_0)\oplus U_*$ with weight $\alpha$ on $S\oplus U_0$ and $a$ on $U_*$ is one on $S\oplus(U_0,U)_*$, and $C((U_0,U),(\alpha,a))=C(U,a)+\alpha\lambda(U_0)+H(\lambda(U_0))$. (d) Let $\varepsilon_1$ on $\mathrm P(S)\oplus U_*$ and $\varepsilon_2$ on $\mathrm K(S)\oplus U'_*$ realize $x+\alpha\lambda(\mathrm P(S))$ and $y+\alpha\lambda(\mathrm K(S))$ at weight $\alpha$.

Apply Lemma~\ref{c0:dg:lem:rule1} to $X=S\oplus U'_*\oplus U_*$ with the partition (coordinates of $\iota_1$ and $U_*$) $\sqcup$ (coordinates of $\iota_2$ and $U'_*$): $\mathrm P(X)=\mathrm P(S)\oplus U_*$, $\mathrm K(X)=\mathrm K(S)\oplus U'_*$, and $\delta(\pi,X)=\delta(\pi,S)$ by Lemma~\ref{c0:dg:lem:loc}(3).

By Lemma~\ref{c0:dg:lem:loc}(1), $\lambda(\mathrm P(S))+\lambda(\mathrm K(S))=\lambda(S)$. (b) is (d) for $S\oplus S'$, $\iota_1=\iota$, $\iota_2=\iota'$ and $c=0$. (e) Let $\varepsilon$ on $gS\oplus U_*$ realize $x+\beta\lambda(S)$ at weight $\beta$ ($\lambda(gS)=\lambda(S)$).

Lemma~\ref{c0:dg:lem:rule2} with $Y=U_*$ gives an elimination on $S\oplus(0,\dots,0,U)_*$ at weight $\beta+\log R$ on $\iota$; the $|\kappa|$ generating steps $0$ have weight $\beta$ and $C=\sum(\beta\cdot0+H(0))=0$.
\end{proof}

\begin{lemma}[Uniform bound]\label{c0:dg:lem:unif}
For every $S\in\mathrm{St}(\iota)$ there is $B_S\ge0$ with $\mathfrak A(S^{\oplus N})\subseteq(-\infty,NB_S]$ for all $N\ge1$. Consequently $\delta(\pi,S)\le B_S$ for every partition of $\iota$, and $\delta(t,S)<\infty$ for every $t\in\Z^{\kappa\times\iota}$.
\end{lemma}

\begin{proof}
Say that $S$ has property (Rep) with data $(U,a,B)$, $U\in\mathcal U^m$, $a\in\R^m$, $B\in\R$, if for every $Y\in\mathrm{St}(\tau)$, every $b\in\R^\tau$ and every elimination $\varepsilon$ on $S\oplus Y$ with weight $0$ on $\iota$ and $b$ on $\tau$ there is an elimination $\varepsilon'$ on $U_*\oplus Y$ with weights $(a,b)$ and $\operatorname{val}(\varepsilon')\ge\operatorname{val}(\varepsilon)+C(U,a)-B$.

By Lemma~\ref{c0:dg:lem:gen} it suffices to show that the objects with (Rep) contain $\mathcal U$ and $\mathbf 0$ and are closed under the five operations.
\begin{itemize}
\item $U\in\mathcal U$: data $((U),(0),H(\lambda(U)))$, $\varepsilon'=\varepsilon$. $\mathbf 0$: data $(\varnothing,\varnothing,0)$. $\sigma S$: the data of $S$, by (E3).
\item $S\oplus S'$: apply (Rep) for $S$ with $Y'=S'\oplus Y$, then (Rep) for $S'$ with $Y''=U_*\oplus Y$ (and (E3)); data $(U\sqcup U',a\sqcup a',B+B')$.
\item $\mathrm P(S)$: given $\varepsilon$ on $\mathrm P(S)\oplus Y$, apply Lemma~\ref{c0:dg:lem:rule1} to $X=S\oplus Y$ with $\mathrm P(X)=\mathrm P(S)\oplus Y$, $\mathrm K(X)=\mathrm K(S)$, and the elimination of (E2) at weight $0$ on $\mathrm K(S)$; the result on $S\oplus Y$ has weight $0$ on $\iota$ and value $\ge\operatorname{val}(\varepsilon)$.

Then apply (Rep) for $S$; data those of $S$. $\mathrm K(S)$: the same with $\mathrm K(X)=\mathrm K(S)\oplus Y$, $\mathrm P(X)=\mathrm P(S)$.
\item $gS$, $R=|g|$: given $\varepsilon$ on $gS\oplus Y$ (weights $0$, $b$), Lemma~\ref{c0:dg:lem:rule2} gives $\varepsilon_1$ on $S\oplus0^\kappa\oplus Y$ with weights $(\log R,0,b)$ and value $\ge\operatorname{val}(\varepsilon)-L(g)$. By (E1) with $c=-\log R$, (Rep) for $S$ with $Y'=0^\kappa\oplus Y$, and (E1) with $c=\log R$, we obtain $\varepsilon'$ on $U_*\oplus0^\kappa\oplus Y$ with weights $(a+\log R,0,b)$ and
\[
 \operatorname{val}(\varepsilon')\ge\operatorname{val}(\varepsilon)-L(g)-\log R\,(\lambda(S)+\lambda(Y))+C(U,a)-B+\log R\,(\lambda(U_*)+\lambda(Y)).
\]
With $U''=(U,0,\dots,0)$, $a''=(a+\log R,0,\dots,0)$, $C(U'',a'')=C(U,a)+\lambda(U_*)\log R$, so $gS$ has (Rep) with data $(U'',a'',B+L(g)+\lambda(S)\log R)$.
\end{itemize}
Let $S$ have (Rep) with data $(U,a,B)$, $s\in\mathfrak A(S^{\oplus N})=\mathfrak A_0(S^{\oplus N})$, realized by $\varepsilon$ on $S^{\oplus N}\oplus U'_*$ with weights $(0,a')$. Applying (Rep) to the $N$ copies of $S$ one after the other gives an elimination on $U_*^{\oplus N}\oplus U'_*$ of value $\ge s+C(U',a')+N(C(U,a)-B)$. By Lemma~\ref{c0:dg:lem:diag} this is at most $NC(U,a)+C(U',a')$; so $s\le NB$. Put $B_S=\max(B,0)$.

By Lemma~\ref{c0:dg:lem:rule1} applied to the eliminations of (E2) at weight $0$ on $\mathrm K(S)$ and $\mathrm P(S)$, $S$ carries an elimination of value $\ge\delta(\pi,S)$; every real $s\le\delta(\pi,S)$ lies in $\mathfrak A(S)$, so $\delta(\pi,S)\le B_S$. By Lemma~\ref{c0:dg:lem:loc}(7), $\delta(t,S)=\delta(\pi_\kappa,\Gamma_tS)<\infty$.
\end{proof}

\begin{lemma}[Cycles]\label{c0:dg:lem:cycle}
Let $S\in\mathrm{St}(\iota)$, $g\in\Z^{\kappa\times\iota}$ injective on $\Q^\iota$, $R\ge|g|$, $\kappa=\kappa_1\sqcup\kappa_2$, $X=gS$, $I=\mathrm P(X)$, $K=\mathrm K(X)$ and
\[
 V=\delta(g,S)+\delta(\pi_{\kappa_1},X)-\lambda(S)\log R-L(g)\in\R.
\]
If $U\in\mathcal U^m$ and $T\in\mathrm{St}(\tau)$ satisfy $I\oplus K\oplus U_*\cong S\oplus T$, then $V\le H_*=\sum_{j=1}^mH(\lambda(U_j))$.
\end{lemma}

\begin{proof}
$V$ is finite by Lemma~\ref{c0:dg:lem:unif}. Let $N,L\ge1$ be integers and $\sigma\in\mathfrak A(S^{\oplus N})$. We show
\begin{equation}\label{c0:dg:eq:iter}
 (L-1)\sigma+NL(V-H_*)\in\mathfrak A(S^{\oplus NL}).
\end{equation}
By Lemma~\ref{c0:dg:lem:att}(a), (b),
\[
 \sigma\in\mathfrak A(S^{\oplus N}\oplus T^{\oplus N})=\mathfrak A((I\oplus K\oplus U_*)^{\oplus N}),
\]
and by (c), applied $Nm$ times, $w:=\sigma-NH_*\in\mathfrak A(A\oplus B)$ with $A=I^{\oplus N}$, $B=K^{\oplus N}$. Let $X_N=X^{\oplus N}$ with the partition induced by $\kappa_1\sqcup\kappa_2$; then $\mathrm P(X_N)\cong A$, $\mathrm K(X_N)\cong B$ and $D:=\delta(\pi,X_N)=N\delta(\pi_{\kappa_1},X)$ by Lemma~\ref{c0:dg:lem:loc}(4). For $0\le h<L$,
\[
 h(w+D)\in\mathfrak A(X_N^{\oplus h}\oplus A).
\]
For $h=0$ this is (a). Given it for $h$, apply (d) to $Y=X_N^{\oplus h}\oplus X_N\oplus A$ with the partition (coordinates of $X_N^{\oplus h}$ and the $\kappa_1$-coordinates of the new $X_N$) $\sqcup$ (its $\kappa_2$-coordinates and the coordinates of $A$): $\mathrm P(Y)\cong X_N^{\oplus h}\oplus A$, $\mathrm K(Y)\cong B\oplus A$, $\delta(\pi,Y)=D$ by Lemma~\ref{c0:dg:lem:loc}(2)--(4); so $h(w+D)+w+D\in\mathfrak A(Y)$.

Finally (d) for $X_N^{\oplus L}$ with $\mathrm P\cong X_N^{\oplus(L-1)}\oplus A$, $\mathrm K\cong B$ and $0\in\mathfrak A(B)$ gives $(L-1)(w+D)+D\in\mathfrak A(X_N^{\oplus L})$. Now $X_N^{\oplus L}=g_{NL}S^{\oplus NL}$ for the block diagonal $g_{NL}=g^{\oplus NL}$, which is injective with $|g_{NL}|\le R$, $L(g_{NL})=NL\,L(g)$ and $\delta(g_{NL},S^{\oplus NL})=NL\,\delta(g,S)$. By (e),
\[
 (L-1)(w+D)+D+NL\bigl(\delta(g,S)-L(g)-\lambda(S)\log R\bigr)=(L-1)\sigma+NL(V-H_*)+NH_*\in\mathfrak A(S^{\oplus NL}),
\]
and \eqref{c0:dg:eq:iter} follows as $H_*\ge0$ and $\mathfrak A$ is closed downwards.

Suppose $V-H_*=c>0$. Fix $k\ge1$, $L=2k$, and define $\sigma_0=0\in\mathfrak A(S)$, $\sigma_{j+1}=(L-1)\sigma_j+L^{j+1}c\in\mathfrak A(S^{\oplus L^{j+1}})$ by \eqref{c0:dg:eq:iter}. Then $\tau_j=\sigma_j/L^j$ satisfies $\tau_{j+1}=(1-L^{-1})\tau_j+c$, so by Lemma~\ref{c0:dg:lem:unif} and Bernoulli's inequality
\[
 B_S\ge\tau_k=c\sum_{j=0}^{k-1}\Bigl(1-\frac1{2k}\Bigr)^j\ge c\sum_{j=0}^{k-1}\Bigl(1-\frac j{2k}\Bigr)\ge\frac{ck}2 .
\]
For $k>2B_S/c$ this is false. Hence $V\le H_*$.
\end{proof}

A \emph{transition} is $\theta=(S,g,\kappa_1,\kappa_2)$ with $S\in\mathrm{St}(\iota)$ and $g\in\Z^{(\kappa_1\sqcup\kappa_2)\times\iota}$ injective on $\Q^\iota$; its target is $I_\theta\oplus K_\theta=\mathrm P(gS)\oplus\mathrm K(gS)$ and, for $R\ge|g|$, $V_\theta(R)=\delta(g,S)+\delta(\pi_{\kappa_1},gS)-\lambda(S)\log R-L(g)$.

Given transitions $\theta_1,\dots,\theta_n$ and integers $R_k\ge|g_k|$, put $R=\prod_kR_k$, $q_k=R/R_k$ and $\theta=(\bigoplus_kS_k,\bigoplus_kq_kg_k,\bigsqcup\kappa_{k,1},\bigsqcup\kappa_{k,2})$. Since $q_kg_kS_k=g_kS_k$, $L(q_kg_k)=L(g_k)$ and $|q_kg_k|\le R$, Lemma~\ref{c0:dg:lem:loc}(4), (6) give
\begin{equation}\label{c0:dg:eq:comb}
 I_\theta\oplus K_\theta\cong\bigoplus_k(I_{\theta_k}\oplus K_{\theta_k}),\qquad V_\theta(R)=\sum_kV_{\theta_k}(R_k).
\end{equation}

\begin{lemma}[Alternatives]\label{c0:dg:lem:alt}
Let $c_1,\dots,c_p\in\Q^n$ and $\gamma_1,\dots,\gamma_p\in\R$. If no $x\in\R^n$ satisfies $c_k\cdot x\ge\gamma_k$ $(1\le k\le p)$, there are integers $n_k\ge0$ with $\sum_kn_kc_k=0$ and $\sum_kn_k\gamma_k>0$.
\end{lemma}

\begin{proof}
Induction on $n$. For $n=0$ some $\gamma_k>0$. For $n\ge1$ write $c_k=(c'_k,e_k)$, $c'_k\in\Q^{n-1}$, and let $Z,P,N$ be the sets of $k$ with $e_k=0$, $>0$, $<0$. Consider the system in $x'\in\R^{n-1}$
\[
 c'_k\cdot x'\ge\gamma_k\ (k\in Z),\qquad (|e_q|c'_p+e_pc'_q)\cdot x'\ge|e_q|\gamma_p+e_p\gamma_q\ \ ((p,q)\in P\times N).
\]
If $x'$ solves it, then $\max_{p\in P}(\gamma_p-c'_p\cdot x')/e_p\le\min_{q\in N}(c'_q\cdot x'-\gamma_q)/|e_q|$ (with $\max\varnothing=-\infty$, $\min\varnothing=\infty$), and any $x_n$ between these bounds gives a solution $(x',x_n)$ of the original system. So the new system, which has rational coefficient vectors in $\Q^{n-1}$, has no solution; by the case $n-1$ there are integers $m_k\ge0$ $(k\in Z)$, $m_{pq}\ge0$ $((p,q)\in P\times N)$ with
\[
 \sum_{k\in Z}m_kc'_k+\sum_{(p,q)}m_{pq}\bigl(|e_q|c'_p+e_pc'_q\bigr)=0,\qquad \sum_{k\in Z}m_k\gamma_k+\sum_{(p,q)}m_{pq}\bigl(|e_q|\gamma_p+e_p\gamma_q\bigr)>0.
\]
Put $n'_k=m_k$ $(k\in Z)$, $n'_p=\sum_{q\in N}m_{pq}|e_q|$ $(p\in P)$, $n'_q=\sum_{p\in P}m_{pq}e_p$ $(q\in N)$; these are rational and $\ge0$. Then $\sum_kn'_kc'_k=0$,
\[
 \sum_kn'_ke_k=\sum_{(p,q)}m_{pq}(|e_q|e_p+e_pe_q)=0,
\]
so $\sum_kn'_kc_k=0$, and $\sum_kn'_k\gamma_k>0$. With $D\ge1$ a common denominator of the $n'_k$, $n_k=Dn'_k$ are the required integers.
\end{proof}

The system for the degree consists of the following conditions on $f:\mathcal I\to\R$, for $S\in\mathrm{St}(\iota)$, $S'\in\mathrm{St}(\iota')$, $U\in\mathcal U$, bijections $\sigma$, integer matrices $t$ injective on $\Q^\iota$ and partitions $\iota=\iota_1\sqcup\iota_2$:
\begin{equation}\label{c0:dg:eq:system}
 \begin{gathered}
 \text{(N)}\ f(S)\le0,\qquad \text{(G)}\ f(U)\ge-H(\lambda(U)),\\
 \text{(A)}\ f(S\oplus S')=f(S)+f(S'),\qquad \text{(P)}\ f(\sigma S)=f(S),\\
 \text{(I)}\ f(tS)-f(S)\ge\delta(t,S)-\lambda(S)\log|t|-L(t),\\
 \text{(C)}\ f(\mathrm K(S))+f(\mathrm P(S))-f(S)\ge\delta(\pi,S)-|\iota|\log2 .
 \end{gathered}
\end{equation}
By Lemma~\ref{c0:dg:lem:unif} the right sides are real. Each condition involves at most three values of $f$.

\begin{proposition}\label{c0:dg:prop:finite}
Every finite set of conditions of \eqref{c0:dg:eq:system} has a solution $f:\mathcal I\to\R$.
\end{proposition}

\begin{proof}
Write the equalities (A), (P) as two inequalities each; every condition becomes $\sum_Sc_Sf(S)\ge\gamma$ with $c\in\Z^{(\mathcal I)}$. Suppose a finite set $\Phi$ has no solution. By Lemma~\ref{c0:dg:lem:alt} (in the finitely many values involved) there are integers $n_\phi\ge0$ with $\sum_\phi n_\phi c_\phi=0$ and $\sum_\phi n_\phi\gamma_\phi>0$.

Each condition (I) for $(t,S)$ is the transition $(S,t,\kappa,\varnothing)$, with $I=tS$, $K=\mathbf 0$ and $V(|t|)=\gamma$, since $\mathrm D_\ell(1,X)=0$. Each condition (C) for $(S,\iota_1,\iota_2)$ is the transition $(S,1_\iota,\iota_1,\iota_2)$, with $I=\mathrm P(S)$, $K=\mathrm K(S)$ and $V(1)=\delta(\pi,S)-|\iota|\log2=\gamma$, since $L(1_\iota)=|\iota|\log2$.

Combine these transitions, each taken $n_\phi$ times, by \eqref{c0:dg:eq:comb} into $\theta_0$ with source $S_0$, target $I_0\oplus K_0$ and $V_0=V_{\theta_0}(R_0)$ equal to the sum of their $n_\phi\gamma_\phi$. Let $U$ be the list of the objects of the conditions (G) and $T_0$ the direct sum of the objects of the conditions (N), each taken $n_\phi$ times, and $H_*=\sum H(\lambda(U_j))$; then $\sum_\phi n_\phi\gamma_\phi=V_0-H_*>0$.

The classes of $\mathrm{St}$ modulo $\cong$ form a commutative monoid $\mathfrak M$ under $\oplus$ with neutral element the class of $\mathbf 0$; let $\mathcal K(\mathfrak M)$ be its group of differences, and $\phi:\Z^{(\mathcal I)}\to\mathcal K(\mathfrak M)$ the homomorphism $e_S\mapsto[S]$.

It kills the vectors $c$ of (A) and (P), and maps those of (N), (G), (I), (C) to $-[S]$, $[U]$, $[tS]-[S]$, $[\mathrm K(S)]+[\mathrm P(S)]-[S]$. Hence $[I_0\oplus K_0\oplus U_*]=[S_0\oplus T_0]$ in $\mathcal K(\mathfrak M)$, i.e.\ there is $C_0\in\mathrm{St}(\mu)$ with
\[
 I_0\oplus K_0\oplus U_*\oplus C_0\cong S_0\oplus T_0\oplus C_0 .
\]
For $k\ge1$ combine $k$ copies of $\theta_0$ (with $R_0$) and $(C_0,1_\mu,\mu,\varnothing)$ (with $R=1$, $V=-|\mu|\log2$) by \eqref{c0:dg:eq:comb}. The result has source $S_0^{\oplus k}\oplus C_0$, target $\cong(I_0\oplus K_0)^{\oplus k}\oplus C_0$ and $V=kV_0-|\mu|\log2$, and $k$ applications of the last display give $(I_0\oplus K_0)^{\oplus k}\oplus C_0\oplus U_*^{\oplus k}\cong S_0^{\oplus k}\oplus C_0\oplus T_0^{\oplus k}$.

Lemma~\ref{c0:dg:lem:cycle} gives $kV_0-|\mu|\log2\le kH_*$, i.e.\ $V_0-H_*\le|\mu|\log2/k$ for all $k$, a contradiction.
\end{proof}

\begin{lemma}[Lower bounds]\label{c0:dg:lem:bS}
For every $S\in\mathcal I$ there are a finite set $\Phi_S$ of conditions of \eqref{c0:dg:eq:system} and $b_S\le0$ such that $f(S)\ge b_S$ for every $f:\mathcal I\to\R$ satisfying $\Phi_S$.
\end{lemma}

\begin{proof}
By Lemma~\ref{c0:dg:lem:gen} it suffices to check generators and the five operations. $U\in\mathcal U$: (G), $b_U=-H(\lambda(U))$. $\mathbf 0$: (A) for $\mathbf 0\oplus\mathbf 0=\mathbf 0$ gives $f(\mathbf 0)=0$. $\sigma S$: (P). $S\oplus S'$: (A), $b=b_S+b_{S'}$. $gS$: (I) and $\delta\ge0$, $b_{gS}=b_S-\lambda(S)\log|g|-L(g)$. $\mathrm P(S)$: (C) and (N) for $\mathrm K(S)$, $b_{\mathrm P(S)}=b_S-|\iota|\log2$. $\mathrm K(S)$: (C), (N) for $\mathrm P(S)$ and $\delta(\pi,S)\ge0$ give $f(\mathrm K(S))\ge f(S)-f(\mathrm P(S))-|\iota|\log2\ge b_S-|\iota|\log2=b_{\mathrm K(S)}$. In each case $\Phi$ is the union of the sets used.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{c0:prop:degQ}]
By Tychonoff's theorem $\Omega=\prod_{S\in\mathcal I}[b_S,0]$ is compact. For a finite set $\Phi$ of conditions of \eqref{c0:dg:eq:system} let $\Omega_\Phi\subseteq\Omega$ be the set of $f$ satisfying $\Phi$; it is closed, as each condition is a closed condition on at most three coordinates. Let $\mathcal I_\Phi$ be the finite set of objects occurring in $\Phi$ and $\Phi^+=\Phi\cup\bigcup_{S\in\mathcal I_\Phi}\Phi_S$.

By Proposition~\ref{c0:dg:prop:finite}, $\Phi^+\cup\{(\mathrm N)_S:S\in\mathcal I_\Phi\}$ has a solution $f$; then $b_S\le f(S)\le0$ on $\mathcal I_\Phi$ by Lemma~\ref{c0:dg:lem:bS}, and $f$ changed to $0$ outside $\mathcal I_\Phi$ lies in $\Omega_\Phi$. As $\Omega_{\Phi_1\cup\Phi_2}\subseteq\Omega_{\Phi_1}\cap\Omega_{\Phi_2}$, the closed sets $\Omega_\Phi$ have the finite intersection property, and there is $\deg_\Q\in\bigcap_\Phi\Omega_\Phi$.

It satisfies \eqref{c0:dg:eq:system}: (N), (G), (A), (P), (I), (C) are (D1), (D2), (D3), (D4), (D5), with $\mathrm K(S)=S^{\iota_2}$; and (D0) is Lemma~\ref{c0:dg:lem:unif}.

Finally, $0,W\in\mathcal U$ and $H(0)=H(1)=0$, so (D1), (D2) give $\deg_\Q(0)=\deg_\Q(W)=0$; (D3) gives
\[
 \deg_\Q(W^\iota)=|\iota|\deg_\Q(W)=0,\qquad \deg_\Q(0^\iota)=|\iota|\deg_\Q(0)=0.
\]
\end{proof}


\subsection{Restriction of scalars}\label{c0:sss:res}
Using the notation of \S\ref{c0:sss:model}, we build the number field model from a rational model by restriction of scalars, and define its degree, its local defects and its reductions modulo the pairs $(P,\tau)$.

Fix a $\Z$-basis $\omega_1,\dots,\omega_d$ of $\OO_F$ and write $[d]=\{1,\dots,d\}$. For $a\in F$ let $\mathrm L_a\in\Q^{d\times d}$ be the matrix of multiplication by $a$:
\[
 a\,\omega_j=\sum_{i=1}^d(\mathrm L_a)_{ij}\,\omega_i,\qquad \mathrm L_{ab}=\mathrm L_a\mathrm L_b,\quad \mathrm L_{a+b}=\mathrm L_a+\mathrm L_b,\quad \mathrm L_1=1_d,\quad \mathrm L_a\in\Z^{d\times d}\ (a\in\OO_F).
\]
For $t\in F^{\kappa\times\iota}$ let $t^\flat\in\Q^{(\kappa\times[d])\times(\iota\times[d])}$ be the block matrix with blocks $(t^\flat)_{k,i}=\mathrm L_{t_{ki}}$. Then $(st)^\flat=s^\flat t^\flat$, $(s+t)^\flat=s^\flat+t^\flat$, and $t^\flat=t\otimes1_d$ for integer $t$. We let $F$ act on $W_F=W_\Q^{[d]}$ by $a\mapsto\mathrm L_a$, and identify $W_F^\iota=W_\Q^{\iota\times[d]}$; then $t\in F^{\kappa\times\iota}$ acts as $t^\flat$.

\begin{definition}\label{c0:def:nfmodel}
Let a rational model with the column bound and the integral scalar law and a function $\deg_\Q$ as in Proposition~\ref{c0:prop:degQ} be given. The \emph{number field model} consists of the following data.
\begin{enumerate}
\item $\mathcal D_F(\iota)=\{S\in\mathcal D_\Q(\iota\times[d]):(a1_\iota)^\flat S\subseteq S\ \text{for all}\ a\in\OO_F\}$, $\operatorname{rel}_F=d^{-1}\operatorname{rel}_\Q$ and $\lambda_F=d^{-1}\lambda_\Q$ on $\mathcal D_F(\iota)$.
\item The standard subobjects $\mathrm{St}_F(\iota)\subseteq\mathcal D_F(\iota)$ form the smallest family containing $U^{\oplus d}\in\mathcal D_F(\{1\})$ for $U\in\mathcal U_\Q$ and $0\in\mathrm{St}_F(\iota)$, closed under $\cap$, $+$, and images and preimages by matrices over $F$.
\item For a prime $\ell$ and $S,S'\in\mathcal D_F(\iota)$, the local defect is $D^F_\ell(S,S')=d^{-1}\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(S+S'),\operatorname{loc}_\ell(S)+\operatorname{loc}_\ell(S')\bigr)$.
\item For a prime $P$ and a ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$ with reduction $\bar\tau:\OO_F\to\overline\F_P$, let $\Pi^\iota_\tau\in\overline\F_P^{\iota\times(\iota\times[d])}$, $(\Pi^\iota_\tau)_{k,(i,j)}=[k=i]\,\bar\tau(\omega_j)$, and
\[
 \operatorname{red}_\tau(S)=\Pi^\iota_\tau\operatorname{red}_P(S)\in\overline{\mathcal D}_P(\iota).
\]
\item Fix $C\in GL_{2d}(\Z)$. For $S\in\mathrm{St}_F(\iota)$ put
\[
 \deg_F S=\frac{\deg_\Q\bigl((1_\iota\otimes C)(S\oplus S)\bigr)}{2d},
\]
where $S\oplus S\subseteq W_\Q^{\iota\times[d]}\oplus W_\Q^{\iota\times[d]}=W_\Q^{\iota\times[2d]}$.
\end{enumerate}
\end{definition}

In \cite{AAC}, $C$ is the matrix of a reduced basis of $\OO_F\times\OO_F$ with coordinates bounded by $\exp(8(1+\log d)^2)$ times the house; this choice gives the bound on $C$ in Proposition~\ref{c0:prop:model}(2), which enters only through Lemma~\ref{bt:lem:OFmat}(1) (the term $18x(1+\log d)^2$ in Proposition~\ref{bt:prop:fibre}). The matrix $(a1_\iota)^\flat=1_\iota\otimes\mathrm L_a$ is an integer matrix for $a\in\OO_F$; $U^{\oplus d}$ is stable under it, since $U$ is a $\Q$-subspace.

\begin{lemma}\label{c0:lem:nfmodel}
Let a rational model satisfying the column bound and the integral scalar law be given, with $\deg_\Q$ as in Proposition~\ref{c0:prop:degQ}.
\begin{enumerate}
\item Every $S\in\mathcal D_F(\iota)$ is an $F$-submodule of $W_F^\iota$, with $t^\flat S=S$ for $t=a1_\iota$, $a\in F^\times$, and $\mathcal M_F=(W_F,\mathcal D_F,\operatorname{rel}_F)$ is a filtered space over $F$.
\item $\mathrm{St}_F(\iota)\subseteq\mathrm{St}_\Q(\iota\times[d])$, and $(1_\iota\otimes C)(S\oplus S)\in\mathrm{St}_\Q(\iota\times[2d])$ for $S\in\mathrm{St}_F(\iota)$.
\item $\deg_F S\le0$ for $S\in\mathrm{St}_F(\iota)$, and $\deg_F(0)=\deg_F(W_F^\iota)=0$.
\item $\operatorname{red}_\tau$ is monotone, and $\operatorname{red}_\tau(S\oplus S')=\operatorname{red}_\tau S\oplus\operatorname{red}_\tau S'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let
\[
 S\in\mathcal D_F(\iota),\qquad 0\ne a\in\OO_F,\qquad t=(a1_\iota)^\flat.
\]
Then $t$ is invertible over $\Q$, $tS\subseteq S$ and $t^{-1}(tS)=S$; by Lemma~\ref{c0:lem:lambda}(4) for $t$ and $t^{-1}$, $\lambda_\Q(tS)=\lambda_\Q(S)$, so $tS=S$ by Lemma~\ref{c0:lem:lambda}(3). Every $a\in F^\times$ is $b/c$ with $b,c\in\OO_F\setminus\{0\}$, and $(a1_\iota)^\flat=(b1_\iota)^\flat((c1_\iota)^\flat)^{-1}$ maps $S$ onto $S$.

Hence $S$ is an $F$-submodule. For $t\in F^{\kappa\times\iota}$ and $a\in\OO_F$, $(a1_\kappa)^\flat t^\flat=(at)^\flat=t^\flat(a1_\iota)^\flat$; hence $t^\flat S\in\mathcal D_F(\kappa)$ for $S\in\mathcal D_F(\iota)$, and $(t^\flat)^{-1}B\in\mathcal D_F(\iota)$ for $B\in\mathcal D_F(\kappa)$.

For $S,S'\in\mathcal D_F(\iota)$ and $a\in\OO_F$, $S\cap S',S+S',0\in\mathcal D_\Q(\iota\times[d])$ by (C1) for $\mathcal M_\Q$, and linearity of $(a1_\iota)^\flat$ gives $(a1_\iota)^\flat(S\cap S')\subseteq(a1_\iota)^\flat S\cap(a1_\iota)^\flat S'\subseteq S\cap S'$, $(a1_\iota)^\flat(S+S')=(a1_\iota)^\flat S+(a1_\iota)^\flat S'\subseteq S+S'$, $(a1_\iota)^\flat0=0$; so $S\cap S',S+S',0\in\mathcal D_F(\iota)$, and $W_F^\iota=W_\Q^{\iota\times[d]}\in\mathcal D_F(\iota)$. (C2)--(C5) for $\operatorname{rel}_F$ are those of $\operatorname{rel}_\Q$ divided by $d$, since $t\in F^{\kappa\times\iota}$ acts as the rational matrix $t^\flat$.

For (C6), let $(A_n)$ be a monotone sequence in $\mathcal D_F(\iota)$ and $B$ its least upper or greatest lower bound in $\mathcal D_\Q(\iota\times[d])$ (Lemma~\ref{c0:lem:lambda}(6)); for $0\ne a\in\OO_F$ the bijection $X\mapsto(a1_\iota)^\flat X$ of $\mathcal D_\Q(\iota\times[d])$ preserves inclusion and fixes every $A_n$, hence fixes $B$, so $B\in\mathcal D_F(\iota)$, and Lemma~\ref{c0:lem:lambda}(1) gives (C6).

Finally $\lambda_F(W_F)=d^{-1}\lambda_\Q(W_\Q^{[d]})=1$ by Lemma~\ref{c0:lem:lambda}(5), which also gives (C7).

(2) By induction on the construction of $\mathrm{St}_F$: $U^{\oplus d}$ is a sum of images of $U\in\mathrm{St}_\Q(\{1\})$ under the coordinate inclusions; images and preimages by $t\in F^{\kappa\times\iota}$ are images and preimages by the rational matrix $t^\flat$; and $\mathrm{St}_\Q$ is closed under $\cap$, $+$. For the second assertion, $S\oplus S=jS+j'S$ with the two coordinate inclusions $j,j'$, and $1_\iota\otimes C$ is an integer matrix.

(3) By (2) and (D1), $\deg_F S\le0$. For $S=W_F^\iota$, $S\oplus S=W_\Q^{\iota\times[2d]}$, and the invertible matrix $1_\iota\otimes C$ maps it onto itself; for $S=0$ the image is $0$. Hence $\deg_F(W_F^\iota)=\deg_F(0)=0$ by Proposition~\ref{c0:prop:degQ}.

(4) $\operatorname{red}_P$ is monotone and images preserve inclusion. The matrix $\Pi^{\iota\sqcup\iota'}_\tau$ is block diagonal with blocks $\Pi^\iota_\tau$, $\Pi^{\iota'}_\tau$, and $\operatorname{red}_P(S\oplus S')=\operatorname{red}_PS\oplus\operatorname{red}_PS'$ by (RM3).
\end{proof}

\begin{proposition}[The characteristic zero model]\label{c0:inp:model}
In the situation of Lemma~\ref{lem:engnum}, there is a pre-model (Definition~\ref{md:def:premodel}).
\end{proposition}
\begin{proof}Proved in \S\ref{pm:sss:asm} (Theorem~\ref{pm:thm:premodel}).\end{proof}

A pre-model is a model of the integrated rank on chains of the space $\{0,1\}^{\N}$ of fair coins, with local functionals satisfying the star inequality; in \cite{AAC} and \cite[\S\S28.3--48.6]{abcQ} it is obtained from a minimal flat and the finite obstruction. By Theorem~\ref{md:thm:premodel}, a pre-model gives functional data (Definition~\ref{md:def:fdata}) with (Z1)--(Z7), with the translation limit, the realization over $\Q$ and the product law proved in \S\ref{md:sss:premodel}.

The rest of this subsection defines the model from the functional data and lists its properties. Theorem~\ref{md:thm:ratmodel} also uses Proposition~\ref{md:inp:realD} (the local realization at every prime), which is proved. Below, the model is that of Definition~\ref{c0:def:char0data}; it is built from a pre-model, which exists by Proposition~\ref{c0:inp:model}.

\begin{lemma}\label{c0:lem:ratRM}
Let functional data with (Z1)--(Z7) be given (Theorem~\ref{md:thm:premodel}), and let $\mathcal M$ be the model of Proposition~\ref{md:prop:frob} obtained from the model of Theorem~\ref{md:thm:ratmodel} built from these data. Then $\mathcal M$ is a rational model satisfying the column bound and the integral scalar law (RM4) (Definition~\ref{c0:def:ratmodel}).
\end{lemma}

\begin{proof}
Theorem~\ref{md:thm:ratmodel} gives the column bound for the model built from the functional data, and Proposition~\ref{md:prop:frob} carries it over to $\mathcal M$, which has the same $\mathcal M_\Q$ and local data. (RM4): $\operatorname{loc}_\ell(0)=0$ and $\operatorname{loc}_\ell(W_\Q)=o_\ell$ by Proposition~\ref{md:prop:int}(4) and Corollary~\ref{md:cor:RM2}; take $\mathcal C_\ell=\mathcal C$ of $T_\ell$, which contains every $\operatorname{loc}_\ell(S)$ (Corollary~\ref{md:cor:RM2}) and is closed under images by integer matrices (T1); by the scalar law of $T_\ell$ (Proposition~\ref{md:inp:realD}), $qA=\operatorname{sh}_{v_\ell(q)}A$ and $qB=\operatorname{sh}_{v_\ell(q)}B$ for $A,B\in\mathcal C_\ell(\iota)$ and $0\ne q\in\Z$, and $\operatorname{sh}_{v_\ell(q)}$ preserves $\operatorname{rel}_\ell$ by (T3).
\end{proof}

\begin{definition}[The characteristic zero data]\label{c0:def:char0data}
Fix a pre-model (it exists by Proposition~\ref{c0:inp:model}) and functional data with (Z1)--(Z7) obtained from it (Theorem~\ref{md:thm:premodel}). The \emph{rational model} is the model of Proposition~\ref{md:prop:frob} obtained from the model of Theorem~\ref{md:thm:ratmodel} built from the functional data, with the action of $\mathcal G$ of (GQ), (GZ), (RQ$_0$) there; for this model, $\overline{\mathcal M}_P=(\overline W_P,\overline{\mathcal D}_P,\overline{\operatorname{rel}}_P)$, $\overline\lambda_P$, $h_{P,\iota}$ and $\operatorname{red}_P$ denote $\mathcal N_P$, $\lambda_{\mathcal N_P}$, $h'_{P,\iota}$ and $\operatorname{red}'_P$ of Proposition~\ref{md:prop:frob}; $\deg_\Q$ is a function as in Proposition~\ref{c0:prop:degQinv} (it exists by Proposition~\ref{c0:prop:degQinv}: its hypotheses hold by the column bound and the integral scalar law (RM4) of Lemma~\ref{c0:lem:ratRM}, and by (GQ), (GZ) of Theorem~\ref{md:thm:ratmodel}, carried over by Proposition~\ref{md:prop:frob}, and Lemma~\ref{md:lem:G}) for this action and the family $(\mathcal G_U)_U$; $C$ is the matrix of Proposition~\ref{md:prop:basis}.

The data of Proposition~\ref{inp:engchar0} and the reductions $A\mapsto A_P$ of Proposition~\ref{rp:inp:model} are those of the number field model of Definition~\ref{c0:def:nfmodel} built from them:
\[
 \mathfrak L=\mathcal D_F(\{1\}),\quad\lambda=\lambda_F,\quad\mathfrak L^{\rm st}=\mathrm{St}_F(\{1\}),\quad\deg=\deg_F,\quad A_P=\operatorname{red}_\tau(A)\ \ ((P,\tau)\in\mathcal S);
\]
the system of local lattices (Definition~\ref{def:localstr}) has $\mathfrak L_\ell=\mathcal D_\ell([d])$, $S_\ell=\operatorname{loc}_\ell(S)$, $\operatorname{rel}_\ell$ replaced by $d^{-1}\operatorname{rel}_\ell$, and $a\,o_\ell=\mathrm L_a\operatorname{loc}_\ell(W_F)$ $(0\ne a\in\OO_F$; it depends only on $a\OO_F$ by Lemma~\ref{md:lem:OF}(3)$)$, so that $D_\ell=D^F_\ell$ (Definition~\ref{c0:def:nfmodel}(3)); $h\in\mathcal G$ acts on $\mathfrak L$ by $hS=h_{[d]}S$, on $\mathfrak L_P=\overline{\mathcal D}_P(\{1\})$ by $h_{P,\{1\}}$, and on filtrations $y$ in $\mathfrak L$ or in $\mathfrak L_P$ stepwise, $(hy)_{\ge a}=h(y_{\ge a})$.
\end{definition}

\begin{proposition}[The characteristic zero model]\label{c0:prop:model}\label{bt:inp:Gmod}\label{c0:inp:hom}
Take the data of Definition~\ref{c0:def:char0data}.
\begin{enumerate}
\item The rational model satisfies the column bound and the integral scalar law (RM4).
\item The data of Proposition~\ref{inp:engchar0} are those of Definition~\ref{c0:def:char0data}, and every entry of $C(\mathrm L_a\oplus\mathrm L_a)C^{-1}$ has absolute value at most $e^{8(1+\log d)^2}\,\overline{|a|}$ for $a\in\OO_F$.
\item[(GQ)] Every $h\in\mathcal G$ acts on the rational model by an automorphism $(h_\iota)_\iota$ of the filtered space $\mathcal M_\Q$ (Definition~\ref{c0:def:filtered}(3)), with $(hh')_\iota=h_\iota h'_\iota$, $1_\iota=\mathrm{id}$, $\lambda_\Q\circ h_\iota=\lambda_\Q$, $h_{\{1\}}(\mathcal U_\Q)\subseteq\mathcal U_\Q$ and $\deg_\Q(h_\iota S)=\deg_\Q S$ for $S\in\mathrm{St}_\Q(\iota)$; and $h_{[d]}$ maps $\mathfrak L=\mathcal D_F(\{1\})\subseteq\mathcal D_\Q([d])$ into itself.
\item[(GZ)] For every prime $\ell$, $o_\ell=\operatorname{loc}_\ell(W_\Q)$, and there are subfamilies $\mathcal C_\ell(\iota)\subseteq\mathcal D_\ell(\iota)$ and bijections $\operatorname{sh}_m$ $(m\in\Z)$ of $\mathcal C_\ell(\iota)$ as in (GZ) of Theorem~\ref{md:thm:ratmodel}: $\mathcal C_\ell(\iota)$ contains $0$, $o_\ell^\iota$ and all $\operatorname{loc}_\ell(S)$, is closed under $+$, $\cap$, images by integer matrices, the objects $A\cap t^{-1}B$ and $\oplus$, and contains $X\in\mathcal D_\ell(\iota)$ whenever $X$ is the limit of a monotone sequence $(A_n)$ in $\mathcal C_\ell(\iota)$ as in Lemma~\ref{md:lem:latbasic}(4) ($A_n\subseteq X$ and $\operatorname{rel}_\ell(X,A_n)\to0$ if $(A_n)$ increases, $X\subseteq A_n$ and $\operatorname{rel}_\ell(A_n,X)\to0$ if it decreases); $\operatorname{sh}_m$ preserves inclusion and $\operatorname{rel}_\ell$, $\operatorname{sh}_m\operatorname{sh}_{m'}=\operatorname{sh}_{m+m'}$ and $\operatorname{sh}_1A=\ell A$; and every $h\in\mathcal G$ acts on each $\mathcal C_\ell(\iota)$ by a bijection $h_{\ell,\iota}$ preserving $+$, $\cap$, $\operatorname{rel}_\ell$ and $o_\ell^\iota$, commuting with images by integer matrices, the objects $A\cap t^{-1}B$ and the $\operatorname{sh}_m$, with $(hh')_{\ell,\iota}=h_{\ell,\iota}h'_{\ell,\iota}$ and $h_{\ell,\iota}\operatorname{loc}_\ell(S)=\operatorname{loc}_\ell(h_\iota S)$ for $S\in\mathcal D_\Q(\iota)$.
\item[(RQ)] For every prime $P$, every $h\in\mathcal G$ acts on $\overline{\mathcal M}_P$ by an automorphism $(h_{P,\iota})_\iota$ preserving normalized length (Definition~\ref{c0:def:filtered}(3)), with $(hh')_{P,\iota}=h_{P,\iota}h'_{P,\iota}$; and for $S\in\mathcal D_\Q(\iota)$ and $h\in\mathcal G$,
\[
 \overline\lambda_P(\operatorname{red}_PS)=\lambda_\Q(S),\qquad \operatorname{red}_P(h_\iota S)=h_{P,\iota}\operatorname{red}_P(S).
\]
\end{enumerate}
Moreover $(\Omega,\mathcal G)$ is homogeneous: with the group $\mathcal G$ of Definition~\ref{md:def:G},
\begin{enumerate}
\item[(H0)] For $(P,\tau)\in\mathcal S$, each $h\in\mathcal G$ acts on the space of filtrations at $(P,\tau)$ as $\phi_*$ for a lattice automorphism $\phi$ with $\lambda\circ\phi=\lambda$.
\item[(H1)] For finite sets $\Omega',U,U'\subset\N^2$ there is $g\in\mathcal G$ with $\omega_i(g\omega)=\omega_i(\omega)$ for $i\in\Omega'$ and a bijection $\sigma:U\setminus\Omega'\to K$ onto a set $K$ disjoint from $U\cup U'\cup\Omega'$, preserving the first index, such that $g\cdot V=V\circ\sigma^*$ for every $V$ depending on $U$, where $(\sigma^*\omega)_i=\omega_{\sigma(i)}$ for $i\in U\setminus\Omega'$ and $(\sigma^*\omega)_i=\omega_i$ otherwise.
\item[(H2)] If $(V_1,\dots,V_k)$ and $(V'_1,\dots,V'_k)$ depend on finite sets and have the same joint law, then there is $\gamma\in\mathcal G$ with $\gamma\cdot V_i=V'_i$ $(1\le i\le k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is Lemma~\ref{c0:lem:ratRM} for the rational model. (GZ) and (RQ): Theorem~\ref{md:thm:ratmodel} gives (GQ) without the invariance of $\deg_\Q$, (GZ) and (RQ) (that is, (RQ$_0$)) for the model built from the functional data, and Proposition~\ref{md:prop:frob} carries them over to the model of Definition~\ref{c0:def:char0data}, which has the same $\mathcal M_\Q$, local data and action on them.

(2) The first assertion is Definition~\ref{c0:def:char0data}; the bound for $C$ is Proposition~\ref{md:prop:basis}.

(GQ) Everything except the invariance of $\deg_\Q$ is (GQ) of Theorem~\ref{md:thm:ratmodel}, including the inclusion $h_{[d]}\mathcal D_F(\{1\})\subseteq\mathcal D_F(\{1\})$. By (GQ) and (GZ) of Theorem~\ref{md:thm:ratmodel} and Lemma~\ref{md:lem:G}, the hypotheses of Proposition~\ref{c0:prop:degQinv} hold for the family $(\mathcal G_U)_U$, and $\deg_\Q$ was chosen with (D6).

(H0) Let $\phi=h_{P,\{1\}}$. By Definition~\ref{c0:def:filtered}(3), $\phi$ preserves $+$ and $\cap$ on $\mathfrak L_P$; by (RQ), $\overline\lambda_P\circ\phi=\overline\lambda_P$, and $\phi$ is bijective with inverse $(h^{-1})_{P,\{1\}}$, since $h_{P,\{1\}}(h^{-1})_{P,\{1\}}=1_{P,\{1\}}=\mathrm{id}$ ($1_{P,\{1\}}=1_{P,\{1\}}1_{P,\{1\}}$ and $1_{P,\{1\}}$ is bijective).

By Definition~\ref{c0:def:char0data}, $h$ acts on filtrations at $(P,\tau)$ by $(hy)_{\ge a}=\phi(y_{\ge a})$, i.e.\ as $\phi_*$.

(H1), (H2) are Lemma~\ref{md:lem:hom}.
\end{proof}

By Proposition~\ref{md:prop:frob}, the rational model of Definition~\ref{c0:def:char0data} satisfies, for $S\in\mathcal D_\Q(\iota)$ and every matrix $t$ over $\overline\F_P$ with $|\iota|$ columns, the \emph{Frobenius identity}
\begin{equation}\label{c0:eq:frob}
 \overline\lambda_P\bigl(t^{(P)}\operatorname{red}_PS\bigr)=\overline\lambda_P\bigl(t\operatorname{red}_PS\bigr),
\end{equation}
where $t^{(P)}$ is $t$ with every entry raised to the power $P$; below, (GQ), (GZ), (RQ) and $\operatorname{red}_P$ refer to this model, with the identifications of Definition~\ref{c0:def:char0data}. The items of Proposition~\ref{c0:prop:model} are listed together because the arguments of \S\ref{c0:sss:q} cite them together.

The lattice $\mathcal D_F(\{1\})$ takes the place of the lattice of subspaces of a finite-dimensional space in Proposition~\ref{inp:engchar0}; the arguments of \S\ref{sssec:engproof} use only that $\mathfrak L$ is a lattice with a monotone modular $\lambda$ (Lemma~\ref{c0:lem:lambda}) and the items of Proposition~\ref{inp:engchar0}, which are proved for this model in Proposition~\ref{c0:prop:localsys}, Lemmas~\ref{c0:lem:Deg}, \ref{c0:lem:cl24}, \ref{c0:lem:At}, (Q0) of Proposition~\ref{inp:qchar0} and (X3) of Proposition~\ref{bt:prop:building} ((Pos)) and \S\ref{c0:sss:atoms} ((Bd), (Cl1), (Cl3), (Rep)).

Proposition~\ref{c0:inp:model} is the existence of a pre-model, from which the functional data of the common arithmetic model are obtained in \S\ref{md:sss:premodel}.

\subsection{Local defects}\label{c0:sss:locdef}
We prove Lemma~\ref{inp:localdefect}. Part (b) rests on the splitting of a reduction according to the $d$ homomorphisms $\bar\tau$ (Lemma~\ref{c0:lem:eigen}).

\begin{lemma}\label{c0:lem:artin}
Let $K$ be a field and $\chi_1,\dots,\chi_m:\OO_F\to K$ pairwise distinct ring homomorphisms. Then the vectors $(\chi_1(a),\dots,\chi_m(a))$, $a\in\OO_F$, span $K^m$.
\end{lemma}

\begin{proof}
Otherwise there is $0\ne c\in K^m$ with $\sum_sc_s\chi_s(a)=0$ for all $a\in\OO_F$. Choose such $c$ with the fewest nonzero entries. If only $c_s\ne0$, then $c_s=c_s\chi_s(1)=0$. Otherwise let $c_s,c_{s'}\ne0$, $s\ne s'$, and $b\in\OO_F$ with $\chi_s(b)\ne\chi_{s'}(b)$. For all $a$,
\[
 0=\sum_uc_u\chi_u(ba)-\chi_{s'}(b)\sum_uc_u\chi_u(a)=\sum_uc_u\bigl(\chi_u(b)-\chi_{s'}(b)\bigr)\chi_u(a),
\]
a relation with coefficient $0$ at $s'$ and $c_s(\chi_s(b)-\chi_{s'}(b))\ne0$ at $s$; it has fewer nonzero entries than $c$, a contradiction.
\end{proof}

\begin{lemma}\label{c0:lem:lift}
Let $P$ be a prime, $\W=\W(\overline\F_P)$, and $\tau,\tau':\OO_F\to\W$ ring homomorphisms with $\bar\tau=\bar\tau'$. Then $\tau=\tau'$.
\end{lemma}

\begin{proof}
Let $\mathfrak p=\ker\bar\tau$. Then $\tau(\mathfrak p)\subseteq P\W$, so $P\in\mathfrak p^2$ would give $P=\tau(P)\in P^2\W$, which is false. Hence $P\notin\mathfrak p^2$, i.e.\ $\mathfrak p$ is unramified over $P$, and by Dedekind's theorem \cite[Ch.~III, \S5, Thm.~1]{SerreLF} the different $\mathfrak D_F$ of $F$ is not contained in $\mathfrak p$.

Choose $c\in\mathfrak D_F\setminus\mathfrak p$; since $\mathfrak D_F$ is the annihilator of the module of differentials $\Omega_{\OO_F/\Z}$ \cite[Ch.~III, \S7, Prop.~14]{SerreLF}, $c\,\Omega_{\OO_F/\Z}=0$. Suppose $\tau'\equiv\tau\pmod{P^n\W}$ for some $n\ge1$; this holds for $n=1$. Put $D(x)=P^{-n}(\tau'(x)-\tau(x))\bmod P$. Then $D:\OO_F\to\overline\F_P$ is additive, $D(1)=0$, and
\[
 \tau'(xy)-\tau(xy)=\tau'(x)\bigl(\tau'(y)-\tau(y)\bigr)+\bigl(\tau'(x)-\tau(x)\bigr)\tau(y)\ \Longrightarrow\ D(xy)=\bar\tau(x)D(y)+D(x)\bar\tau(y),
\]
so $D=\delta\circ d$ for the universal derivation $d:\OO_F\to\Omega_{\OO_F/\Z}$ and an $\OO_F$-linear $\delta:\Omega_{\OO_F/\Z}\to\overline\F_P$ ($\OO_F$ acting on $\overline\F_P$ through $\bar\tau$). As $c\,\Omega_{\OO_F/\Z}=0$, $\bar\tau(c)\delta=0$, and $\bar\tau(c)\ne0$; so $D=0$ and $\tau'\equiv\tau\pmod{P^{n+1}\W}$. By induction $\tau'(x)-\tau(x)\in\bigcap_nP^n\W=0$.
\end{proof}

\begin{lemma}[Splitting]\label{c0:lem:eigen}
Let $K$ be a field, $\mathcal M$ a length category over $K$, $s$ a finite set, $\chi_\tau:\OO_F\to K$ $(\tau\in s)$ pairwise distinct ring homomorphisms, $\mu,\kappa$ finite sets, $\Pi_\tau\in K^{\kappa\times\mu}$ and $\rho(a)\in K^{\mu\times\mu}$ $(a\in\OO_F)$ with
\[
 \Pi_\tau\,\rho(a)=\chi_\tau(a)\,\Pi_\tau\qquad(\tau\in s,\ a\in\OO_F).
\]
If $Z,Z'\in\mathcal D(\mu)$ and $\rho(a)Z\subseteq Z$, $\rho(a)Z'\subseteq Z'$ for all $a$, then
\[
 \sum_{\tau\in s}\operatorname{rel}(\Pi_\tau Z',\Pi_\tau Z)\le\operatorname{rel}(Z',Z).
\]
\end{lemma}

\begin{proof}
Let
\[
 \Pi\in K^{(\kappa\times s)\times\mu},\qquad (\Pi x)_{(k,\tau)}=(\Pi_\tau x)_k.
\]
We show
\begin{equation}\label{c0:eq:split}
 \Pi X=\bigoplus_{\tau\in s}\Pi_\tau X\qquad(X\in\mathcal D(\mu),\ \rho(a)X\subseteq X\ \text{for all}\ a).
\end{equation}
The inclusion $\subseteq$ is clear. Let $z_\sigma\in X$ $(\sigma\in s)$. By Lemma~\ref{c0:lem:artin}, for every $\sigma\in s$ there are $a_1,\dots,a_m\in\OO_F$ and $c_1,\dots,c_m\in K$ with $\sum_ic_i\chi_\tau(a_i)=[\tau=\sigma]$ for all $\tau\in s$. Put $w_\sigma=\sum_ic_i\rho(a_i)z_\sigma\in X$. Then
\[
 \Pi_\tau w_\sigma=\sum_ic_i\chi_\tau(a_i)\Pi_\tau z_\sigma=[\tau=\sigma]\,\Pi_\tau z_\sigma,\qquad \Pi_\tau\Bigl(\sum_\sigma w_\sigma\Bigr)=\Pi_\tau z_\tau ,
\]
so $(\Pi_\tau z_\tau)_\tau=\Pi\sum_\sigma w_\sigma\in\Pi X$. This proves \eqref{c0:eq:split}. By \eqref{c0:eq:split}, Lemma~\ref{c0:lem:lambda}(5) (applied $|s|-1$ times) and Lemma~\ref{c0:lem:lambda}(4),
\[
 \sum_{\tau\in s}\operatorname{rel}(\Pi_\tau Z',\Pi_\tau Z)=\operatorname{rel}\Bigl(\bigoplus_\tau\Pi_\tau Z',\bigoplus_\tau\Pi_\tau Z\Bigr)=\operatorname{rel}(\Pi Z',\Pi Z)\le\operatorname{rel}(Z',Z).\qedhere
\]
\end{proof}

\begin{lemma}\label{c0:lem:stable}
Let $X\in\mathcal D_F(\iota)$, $a\in\OO_F$, and let $\rho_\iota(a)=1_\iota\otimes\mathrm L_a$, acting on $\overline W_P^{\iota\times[d]}$ through $\Z\to\overline\F_P$. Then $\rho_\iota(a)\operatorname{red}_P(X)\subseteq\operatorname{red}_P(X)$, and for every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$
\[
 \Pi^\iota_\tau\,\rho_\iota(a)=\bar\tau(a)\,\Pi^\iota_\tau .
\]
\end{lemma}

\begin{proof}
By \eqref{c0:eq:redaxiom} for the integer matrix $(a1_\iota)^\flat=\rho_\iota(a)$, $X\in\mathcal D_F(\iota)$ and monotonicity,
\[
 \rho_\iota(a)\operatorname{red}_P(X)\subseteq\operatorname{red}_P(\rho_\iota(a)X)\subseteq\operatorname{red}_P(X).
\]
For the identity, at the entry $(k,(i,j))$, as $\bar\tau$ is a ring homomorphism and $\mathrm L_a$ is integral,
\[
 \begin{aligned}
 \bigl(\Pi^\iota_\tau\rho_\iota(a)\bigr)_{k,(i,j)}&=[k=i]\sum_{j'}\bar\tau(\omega_{j'})(\mathrm L_a)_{j'j}=[k=i]\,\bar\tau\Bigl(\sum_{j'}(\mathrm L_a)_{j'j}\omega_{j'}\Bigr)\\
 &=[k=i]\,\bar\tau(a\omega_j)=\bar\tau(a)\,(\Pi^\iota_\tau)_{k,(i,j)} .
 \end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}\label{c0:lem:locdef}
Assume (E0) of Proposition~\ref{inp:engchar0}, with $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD}, and for (a$'$) and (c) also (At) of Proposition~\ref{inp:engchar0}. Then:
\begin{enumerate}
\item[(a)] $\deg S\le0$ for every $S\in\mathfrak L^{\rm st}$;
\item[(a$'$)] $\mathfrak L_0\subseteq\mathfrak L^{\rm st}$; hence $\deg T\le0$ for every $T\in\mathfrak L_0$;
\item[(b)] for all $T,T'\in\mathfrak L$ and every prime $P$, with the sum over the $\tau$ with $(P,\tau)\in\mathcal S$,
\[
 \sum_\tau\overline{\operatorname{rel}}_P\bigl((T\vee T')_P,T_P\vee T'_P\bigr)\le d\,D_P(T,T'),\qquad T_P\vee T'_P\subseteq(T\vee T')_P;
\]
$\mathrm d(A,B)=\overline{\operatorname{rel}}_P(A,B)$ whenever $B\subseteq A$; if moreover $\lambda(A_P)=\lambda(A)$ for $A\in\{T,T',T\vee T',T\wedge T'\}$ and these $\tau$ (as asserted in \eqref{eq:reddim}), then
\[
 \mathrm d\bigl((T\vee T')_P,T_P\vee T'_P\bigr)=\mathrm d\bigl((T\wedge T')_P,T_P\wedge T'_P\bigr)=\overline{\operatorname{rel}}_P\bigl((T\vee T')_P,T_P\vee T'_P\bigr);
\]
\item[(c)] $4-\deg[\mathsf a]\le3D_0$ for every atom $\mathsf a$ of an expression of $\mathcal X(\mathcal T,\mathfrak s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~\ref{c0:prop:model}(2), $\mathfrak L^{\rm st}=\mathrm{St}_F(\{1\})$ and $\deg=\deg_F$; apply Lemma~\ref{c0:lem:nfmodel}(3).

(a$'$) By (At) of Proposition~\ref{inp:engchar0}, $[\mathsf a]=y_{\ge l}\in\mathfrak L^{\rm st}$ for every atom $\mathsf a$ of an expression of $\mathcal X(\mathcal T,\mathfrak s)$; as $\mathfrak L^{\rm st}$ is a sublattice, $\mathfrak L_0\subseteq\mathfrak L^{\rm st}$, and (a) gives $\deg\le0$ on $\mathfrak L_0$.

(b) Fix $P$ and write $s=\{\tau:(P,\tau)\in\mathcal S\}$. Let $S=T\oplus T'\in\mathcal D_F(\{1,2\})\subseteq\mathcal D_\Q(\{1,2\}\times[d])$ and $\varsigma=(1\ \,1)\in\Z^{\{1\}\times\{1,2\}}$, so $\varsigma^\flat=(1_d\ 1_d)$ and $\varsigma^\flat S=T+T'=T\vee T'$. Put
\[
 Z'=\operatorname{red}_P(\varsigma^\flat S)=\operatorname{red}_P(T\vee T'),\qquad Z=\varsigma^\flat\operatorname{red}_P(S).
\]
\emph{Step 1: the rational defect.} By \eqref{c0:eq:redaxiom} for $t=\varsigma^\flat$, $Z\subseteq Z'$ and $\overline{\operatorname{rel}}_P(Z',Z)\le \mathrm D^\Q_P(\varsigma^\flat,S)$. By (RM2), $\operatorname{loc}_P(S)=\operatorname{loc}_P(T)\oplus\operatorname{loc}_P(T')$, so $\varsigma^\flat\operatorname{loc}_P(S)=\operatorname{loc}_P(T)+\operatorname{loc}_P(T')$ and, by Definition~\ref{c0:def:nfmodel}(3) and Proposition~\ref{c0:prop:model}(2),
\[
 \overline{\operatorname{rel}}_P(Z',Z)\le\operatorname{rel}_P\bigl(\operatorname{loc}_P(T+T'),\operatorname{loc}_P(T)+\operatorname{loc}_P(T')\bigr)=d\,D_P(T,T').
\]
\emph{Step 2: the images under $\Pi_\tau$.} Both maps $\overline W_P^{\{1,2\}\times[d]}\to \overline W_P$ below send $(x_{i,j})$ to $\sum_{i,j}\bar\tau(\omega_j)x_{i,j}$, so $\Pi^{\{1\}}_\tau\varsigma^\flat=\varsigma\,\Pi^{\{1,2\}}_\tau$. By Lemma~\ref{c0:lem:nfmodel}(4) and Proposition~\ref{c0:prop:model}(2),
\[
 \Pi^{\{1\}}_\tau Z=\varsigma\operatorname{red}_\tau(T\oplus T')=\varsigma\bigl(\operatorname{red}_\tau T\oplus\operatorname{red}_\tau T'\bigr)=T_P\vee T'_P,\qquad \Pi^{\{1\}}_\tau Z'=\operatorname{red}_\tau(T\vee T')=(T\vee T')_P .
\]
\emph{Step 3: stability and splitting.} By Lemma~\ref{c0:lem:stable} for $X=T\vee T'$, $\rho_{\{1\}}(a)Z'\subseteq Z'$. Since $\rho_{\{1\}}(a)\varsigma^\flat=\varsigma\otimes\mathrm L_a=\varsigma^\flat\rho_{\{1,2\}}(a)$, Lemma~\ref{c0:lem:stable} for $X=S$ gives
\[
 \rho_{\{1\}}(a)Z=\varsigma^\flat\rho_{\{1,2\}}(a)\operatorname{red}_P(S)\subseteq Z.
\]

By Lemma~\ref{c0:lem:stable}, $\Pi^{\{1\}}_\tau\rho_{\{1\}}(a)=\bar\tau(a)\Pi^{\{1\}}_\tau$. By Lemma~\ref{c0:lem:lift}, $\tau\mapsto\bar\tau$ is injective, so the $\bar\tau$, $\tau\in s$, are pairwise distinct. Lemma~\ref{c0:lem:eigen} with $K=\overline\F_P$, $\mathcal M=\overline{\mathcal M}_P$, $\chi_\tau=\bar\tau$, $\Pi_\tau=\Pi^{\{1\}}_\tau$, $\rho=\rho_{\{1\}}$ and Steps 1, 2 give
\[
 \sum_{\tau\in s}\overline{\operatorname{rel}}_P\bigl((T\vee T')_P,T_P\vee T'_P\bigr)\le\overline{\operatorname{rel}}_P(Z',Z)\le d\,D_P(T,T').
\]
The inclusion $T_P\vee T'_P\subseteq(T\vee T')_P$ holds as $\operatorname{red}_\tau$ is monotone (Lemma~\ref{c0:lem:nfmodel}(4)).

\emph{Step 4: the distance $\mathrm d$.} If $B\subseteq A$, then $\mathrm d(A,B)=\overline\lambda_P(A)-\overline\lambda_P(B)=\overline{\operatorname{rel}}_P(A,B)$ by Lemma~\ref{c0:lem:lambda}(1). This gives the first equality for $\vee$. By monotonicity, $(T\wedge T')_P\subseteq T_P\wedge T'_P$. By Lemma~\ref{c0:lem:lambda}(2) in $\overline{\mathcal M}_P$ and $\mathcal M_F$, and $\overline\lambda_P(A_P)=\lambda_F(A)$,
\[
 \begin{aligned}
 \mathrm d\bigl((T\wedge T')_P,T_P\wedge T'_P\bigr)&=\overline\lambda_P(T_P)+\overline\lambda_P(T'_P)-\overline\lambda_P(T_P\vee T'_P)-\overline\lambda_P\bigl((T\wedge T')_P\bigr)\\
 &=\lambda_F(T)+\lambda_F(T')-\lambda_F(T\wedge T')-\overline\lambda_P(T_P\vee T'_P)\\
 &=\overline\lambda_P\bigl((T\vee T')_P\bigr)-\overline\lambda_P(T_P\vee T'_P).
 \end{aligned}
\]

(c) Let $l,y$ be as in (At) of Proposition~\ref{inp:engchar0}. By (a), $-\deg y_{\ge k}\ge0$ for all $k$, and $\deg y_{\ge k}=0$ for $k\notin(-\rho_*,\rho_*]$. Hence $-\deg[\mathsf a]=-\deg y_{\ge l}\le D(y)\le D_0$. By Lemma~\ref{c0:lem:rhoD}, $D_0\ge20\rho_*^2J\ge20$, as $\rho_*\ge\lambda\ge1$ and $J\ge1$. So $4-\deg[\mathsf a]\le4+D_0\le3D_0$.
\end{proof}

\begin{lemma}[Reductions]\label{c0:lem:reddim}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $P$ be a prime, $\tau:\OO_F\to\W(\overline\F_P)$ a ring homomorphism, $A\in\mathfrak L$ and $h\in\mathcal G$. Then
\[
 \overline\lambda_P\bigl(\operatorname{red}_\tau A\bigr)=\lambda_F(A),\qquad \operatorname{red}_\tau(hA)=h_{P,\{1\}}\operatorname{red}_\tau(A).
\]
\end{lemma}

\begin{proof}
\emph{Equivariance.} By (GQ), $hA=h_{[d]}A$. By (RQ) and as $h_P$ is an automorphism of $\overline{\mathcal M}_P$, which commutes with images by matrices over $\overline\F_P$ (Definition~\ref{c0:def:filtered}(3)),
\[
 \operatorname{red}_\tau(hA)=\Pi^{\{1\}}_\tau\operatorname{red}_P(h_{[d]}A)=\Pi^{\{1\}}_\tau h_{P,[d]}\operatorname{red}_P(A)=h_{P,\{1\}}\Pi^{\{1\}}_\tau\operatorname{red}_P(A)=h_{P,\{1\}}\operatorname{red}_\tau(A).
\]

\emph{Setting.} Put $K=\overline\F_P$, $X=\operatorname{red}_P(A)\in\overline{\mathcal D}_P([d])$, $\mathfrak p=\ker\bar\tau$ (a prime of $\OO_F$ above $P$), $P^f=|\OO_F/\mathfrak p|$, and for $c\in\OO_F$ let $M_c\in K^{d\times d}$ be the reduction of $\mathrm L_c$, so that $M_c=\rho_{\{1\}}(c)$ in Lemma~\ref{c0:lem:stable}.

Let $V\in K^{\{0,\dots,f-1\}\times[d]}$ have the covectors $v_i=(\bar\tau(\omega_j)^{P^i})_j$ $(0\le i<f)$, and put $\chi_i(c)=\bar\tau(c)^{P^i}$. Then $v_0=\Pi^{\{1\}}_\tau$, $v_i=v_{i-1}^{(P)}$, the $\chi_i$ are ring homomorphisms $\OO_F\to K$, pairwise distinct as $x\mapsto x^{P^i}$ $(0\le i<f)$ are the distinct automorphisms of $\OO_F/\mathfrak p$, and, by Lemma~\ref{c0:lem:stable} raised entrywise to the power $P^i$ ($M_c$ has entries in $\F_P$), for $c\in\OO_F$ and $u\in\OO_F$ with coordinate vector $[u]\in\Z^d$,
\begin{equation}\label{c0:eq:VM}
 v_iM_c=\chi_i(c)\,v_i,\qquad V[u]=\bigl(\chi_i(u)\bigr)_i,\qquad M_c[u]=[cu]\bmod P .
\end{equation}

\emph{Step 1: the scalar defect.} Let $0\ne c\in\OO_F$. By Lemma~\ref{c0:lem:nfmodel}(1), $\mathrm L_cA=A$ and $\mathrm L_c^{-1}A=A$. By Lemma~\ref{c0:lem:stable} and \eqref{c0:eq:redaxiom} for $t=\mathrm L_c$, $M_cX\subseteq X$ and $\overline{\operatorname{rel}}_P(X,M_cX)\le\operatorname{rel}_P(\operatorname{loc}_PA,\mathrm L_c\operatorname{loc}_PA)$.

By (RM2), $\operatorname{loc}_P(W_F)\cap\mathrm L_c^{-1}\operatorname{loc}_PA=\operatorname{loc}_P(\mathrm L_c^{-1}A)=\operatorname{loc}_PA$; applying $\mathrm L_c$ and $\mathrm L_c(U\cap\mathrm L_c^{-1}V)=\mathrm L_cU\cap V$, $\operatorname{loc}_PA\cap\mathrm L_c\operatorname{loc}_P(W_F)=\mathrm L_c\operatorname{loc}_PA$. By (C3) and \eqref{c0:eq:scmodel} of Proposition~\ref{c0:prop:localsys},
\[
 \operatorname{rel}_P(\operatorname{loc}_PA,\mathrm L_c\operatorname{loc}_PA)=\operatorname{rel}_P\bigl(\operatorname{loc}_PA,\mathrm L_c\operatorname{loc}_P(W_F)\bigr)=v_P(N_{F/\Q}c)\,\lambda_F(A).
\]
By (RQ), $\overline\lambda_P(X)=\lambda_\Q(A)=d\lambda_F(A)$. Hence, by Lemma~\ref{c0:lem:lambda}(1),
\begin{equation}\label{c0:eq:scdef}
 d\lambda_F(A)-v_P(N_{F/\Q}c)\,\lambda_F(A)\le\overline\lambda_P(M_cX)\le d\lambda_F(A).
\end{equation}

\emph{Step 2: the Frobenius conjugates.} By the Frobenius identity \eqref{c0:eq:frob}, $\overline\lambda_P(v_iX)=\overline\lambda_P(v_{i-1}X)$, so $\overline\lambda_P(v_iX)=\overline\lambda_P(\operatorname{red}_\tau A)=:L$ for $0\le i<f$. By \eqref{c0:eq:split} for $\Pi_i=v_i$, $\rho=M$, $s=[f]$ (Lemmas~\ref{c0:lem:artin}, \ref{c0:lem:eigen}, \eqref{c0:eq:VM}) and Lemma~\ref{c0:lem:lambda}(5),
\[
 \overline\lambda_P(VX)=\sum_{i<f}\overline\lambda_P(v_iX)=fL .
\]

\emph{Step 3: $L\le\lambda_F(A)$.} By the Chinese remainder theorem there is $a\in\OO_F$ with $v_{\mathfrak p}(a)=1$ and $v_{\mathfrak q}(a)=0$ for the other primes $\mathfrak q\mid P$; then $v_P(N_{F/\Q}a)=f$ and $\chi_i(a)=0$, so $VM_a=0$ by \eqref{c0:eq:VM} and $M_aX\subseteq X\cap V^{-1}0$. By Lemma~\ref{c0:lem:lambda}(4) for $t=V$, the monotonicity of $\overline\lambda_P$ (Lemma~\ref{c0:lem:lambda}(2)) and \eqref{c0:eq:scdef},
\[
 fL=\overline\lambda_P(VX)=\overline\lambda_P(X)-\overline\lambda_P(X\cap V^{-1}0)\le d\lambda_F(A)-\overline\lambda_P(M_aX)\le f\lambda_F(A).
\]

\emph{Step 4: $L\ge\lambda_F(A)$.} Let $e=v_{\mathfrak p}(P)$ and choose $b\in\OO_F$ with $v_{\mathfrak p}(b)=e-1$ and $v_{\mathfrak q}(b)=v_{\mathfrak q}(P)$ for the other $\mathfrak q\mid P$. Then
\[
 b\mathfrak p\subseteq P\OO_F,\qquad v_P(N_{F/\Q}b)=v_P(N_{F/\Q}P)-f=d-f.
\]
By \eqref{c0:eq:VM} and Lemma~\ref{c0:lem:artin}, $V$ has rank $f$, so $\dim_KV^{-1}0=d-f$; the vectors $[u]$, $u\in\mathfrak p$, span an $\F_P$-space of dimension $\dim_{\F_P}\mathfrak p/P\OO_F=d-f$ in $\F_P^d$ and lie in $V^{-1}0$, so they span $V^{-1}0$ over $K$.

As $M_b[u]=[bu]\bmod P=0$ for $u\in\mathfrak p$, $M_b$ vanishes on $V^{-1}0$, so $M_b=C'V$ for some $C'\in K^{[d]\times[f]}$. By Lemma~\ref{c0:lem:lambda}(4) and \eqref{c0:eq:scdef},
\[
 f\lambda_F(A)=d\lambda_F(A)-(d-f)\lambda_F(A)\le\overline\lambda_P(M_bX)=\overline\lambda_P(C'VX)\le\overline\lambda_P(VX)=fL .
\]
By Steps 3 and 4, $\overline\lambda_P(\operatorname{red}_\tau A)=L=\lambda_F(A)$.
\end{proof}

Lemma~\ref{inp:localdefect} is Lemma~\ref{c0:lem:locdef}: part (a) is (a$'$), part (b) is (b) together with \eqref{eq:reddim} (Lemma~\ref{c0:lem:reddim}), and part (c) is (c).

\section{Auxiliary systems and the auxiliary prime}\label{nf:heading100}
\sectionopening{In this section, we choose the auxiliary prime and construct the matrices on which the changes of base point act. The choice of $q$ in \S\ref{c0:sss:q} takes place in characteristic zero.}

\subsection{The prime \texorpdfstring{$q$}{q} in characteristic zero}\label{c0:sss:q}
We construct the data of Proposition~\ref{inp:qchar0} from an auxiliary system and an admissible pair $(q,m)$, and prove the bounds for $\epsilon_l$ and the items (Q1), (Q3), (Q5) and (Q6)(b). We also prove (Q4), (Q6)(a) and (Q2). The single-coordinate representatives, the pencils, the properties of the realization used, the homogeneity of $(\Omega,\mathcal G)$ and the remaining estimates at $q$ are collected in Lemma~\ref{c0:inp:single} (proved in \S\ref{ss:single}), Propositions~\ref{c0:inp:pencil} and~\ref{c0:inp:realcalc} and in the homogeneity (H0)--(H2) of Proposition~\ref{c0:prop:model}.

The shears at a prime are constructed from pencils in Proposition~\ref{c0:inp:interp}, and the auxiliary system in Proposition~\ref{c0:inp:frame} from short representatives (Lemma~\ref{c0:inp:short}). Throughout, $Q$, $\mu$ are as in \eqref{eq:engconst}, $t,\pi,\Lambda,\sigma,\lambda$ as in Lemma~\ref{ea:lem:params}, $r$, $\beta_I$ as in Proposition~\ref{inp:monbasis}, $\mathcal C$ as in (iv) before Proposition~\ref{inp:qchar0}, $\tau_l\in[0,1]$ and the basic coordinates $\beta=(l,h)$ as in \S\ref{sssec:engine}; $b\le Q$ is the number of basic coordinates and $h+1\le n\le Q$ (proof of Lemma~\ref{inp:coordsizes}).

Below, (Ex), (N), (G) are those of Proposition~\ref{c0:inp:realcalc}, (H0)--(H2) those of Proposition~\ref{c0:prop:model}, the action of $\mathcal G$ on $\mathfrak L$ and (X1)--(X4) for $X_q$ are those of Proposition~\ref{bt:inp:building}, the reductions are those of Proposition~\ref{rp:inp:model}, and $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization} with the properties of Proposition~\ref{rp:inp:realization}; these propositions are proved without the results of this subsection other than Lemmas~\ref{c0:lem:boxstep} and~\ref{c0:lem:rhoD}, which use none of (Ex), (N), (G).

Standing hypotheses: (H0)--(H2) hold for the data of Definition~\ref{c0:def:char0data} by Proposition~\ref{c0:prop:model} and are used without further mention; ``the hypotheses of'' a result below means the hypotheses listed in its statement. Put $\kappa=\sigma^2$, so $\frac{8}{25}\lambda^2\le\kappa\le\frac{41}{100}\lambda^2$ (as $\frac{57}{100}\lambda\le\sigma\le\frac{64}{100}\lambda$), and
\[
 L=\frac J{Q^{13}},\qquad k_l=\bigl\lceil\tau_lQ^{13}\bigr\rceil+1,\qquad\text{so}\qquad 1\le k_l\le Q^{13}+1,\quad \tau_lQ^{13}+1\le k_l\le\tau_lQ^{13}+2 .
\]

\emph{Gram form and realization.} For a finite set $\Sigma$ and weights $a,a'\in\R^{\Sigma\times\{0,\dots,n-1\}}$ put
\[
 \langle a,a'\rangle_G=\sum_{x,x'}a_x\,G_\kappa(x,x')\,a'_{x'},\qquad |a|_G=\langle a,a\rangle_G^{1/2},
\]
with $G_\kappa$ as in the notation for (R1)--(R7); $\langle\cdot,\cdot\rangle_G$ is positive semidefinite, since $\min(j,j')+1=\sum_{i\ge0}[i\le j][i\le j']$. For a family $\hat Z=(\hat Z_{x,I})_{x\in\Sigma,I\in\mathcal C}$ of independent random integers on $\Omega$ and a map $\epsilon:\Sigma\to\{0,1\}$, the \emph{coordinate matrix} $\hat w$ has covectors $\Sigma$ and columns $\Sigma\times\mathcal C$, $\hat w_{x,(x',I)}=[x=x']\,\beta_I$ if $\epsilon(x)=0$ and $\hat w_{x,(x',I)}=[x=x'][I=\varnothing]$ if $\epsilon(x)=1$; for $\Sigma$ the set of covectors and $\epsilon(\beta,\varepsilon)=\varepsilon$ this is $w^0$ of (iv).

Reductions of $\hat Z$ with closeness $p_0$ are defined as in (vii). For $c,i\in\N$, $e\ge0$ and a weight $a\ge0$ on $\Sigma\times\{0,\dots,n-1\}$, $y\in\mathfrak F$ is \emph{realized by $\hat Z$ at $a$ with error $e$, closeness $i\pi$ and class $c$} if $\operatorname{Rz}(\hat Z,\hat w,a;\,y,e,i,c)$ in the sense of Definition~\ref{rp:def:real}: $y$ is $(c\rho_*,cD_0)$-bounded and, on $\mathcal S$ outside $c\mu$, $\tau(\hat w)$ is nondegenerate and $\operatorname{dist}(y_P,\xi_P(E,\tau(\hat w),a))\le e$ for every reduction $E$ of $\hat Z$ with closeness $i\pi$.

Thus the realization of (viii) is realization by $Z^0$ with closeness $10\pi$ and class $Q^{10}$. We write $\boxplus$ for the sum of points of Definition~\ref{rp:def:boxplus}.

\begin{lemma}\label{c0:lem:boxstep}
For step-finite points $x,y$ of $\mathfrak F$, $x\boxplus y=x+y$, with $(x+y)_{\ge c}=\bigvee_ax_{\ge a}\wedge y_{\ge c-a}$, and $\operatorname{law}(x\boxplus y)$ is the image of the joint law of $(x,y)$ under $(u,v)\mapsto u+v$. For $y=k\mathbf 1_T$ this is the box sum of Definition~\ref{bt:def:box}.
\end{lemma}

\begin{proof}
Proposition~\ref{rp:prop:points}(1) and Lemma~\ref{rp:lem:sum}(3); the last assertion is the computation after Definition~\ref{bt:def:box}.
\end{proof}

\begin{lemma}[The constants $\rho_*$, $D_0$]\label{c0:lem:rhoD}
Let $J\ge Q_m\delta_F(E_n)$, $\lambda=\lceil t^{\lambda_n}\rceil$ as in Lemma~\ref{ea:lem:params}, $\mu=J^6$, $\rho_*=\lfloor J^{1/10}\rfloor$ and $D_0=J^2$. Then
\[
 \begin{gathered}
 \lambda\le\rho_*\le J,\quad 8Q^{60}\rho_*\le J,\quad \max(J,20\rho_*^2J)\le D_0,\quad Q^{80}\rho_*D_0\le Q^{130}\rho_*^2D_0\le\mu,\\
 Q^{30}\lambda\le\rho_*,\quad 4000\,Q^{112}\rho_*\log(4Q^{52}\rho_*)\le J .
 \end{gathered}
\]
\end{lemma}

\begin{proof}
By \eqref{ea:eq:Jlarge}, $J\ge(2Q)^{E_n}$ with $E_n\ge10^{4}$, so $J^{1/10}\ge(2Q)^{1000}$; hence
\[
 \rho_*\ge\frac12J^{1/10}\ge Q^{999},\qquad \rho_*\le J^{1/10}.
\]
By Lemma~\ref{ea:lem:srcnum}, $\lambda t^{29}\le J^{1/10}$ and $Q^{60}\le t$, so $\lambda\le Q^{30}\lambda\le\frac12\lambda t^{29}\le\frac12J^{1/10}\le\rho_*\le J$; $8Q^{60}\rho_*\le8Q^{60}J^{1/10}\le J$ as $J^{9/10}\ge(2Q)^{900}$; $20\rho_*^2J\le20J^{6/5}\le J^2=D_0$ and $J\le D_0$; $\rho_*\ge1$ gives
\[
 Q^{80}\rho_*D_0\le Q^{130}\rho_*^2D_0\le Q^{130}J^{11/5}\le J^6.
\]

Finally $4Q^{52}\rho_*\le4Q^{52}J^{1/10}\le J^{1/5}$, so $\log(4Q^{52}\rho_*)\le J^{1/5}$ and $4000\,Q^{112}\rho_*\log(4Q^{52}\rho_*)\le4000\,Q^{112}J^{3/10}\le J$, as $J^{7/10}\ge(2Q)^{700}$.
\end{proof}

The inequality $Q^{30}\lambda\le\rho_*$ makes class $1$ compatible with the norms of representatives: a $\rho_*$-bounded $y$ has $\|y\|\le\rho_*+1$, while for a weight $a$ of total mass $\le Q^{28}$, $|a|_G^2\le\kappa n(\sum a)^2\le Q^{57}\lambda^2$, and a representative with error $\eta_{60}$ has $\|\bar y\|\ge|a|_G-\eta_{60}$ by (G). The remaining numerical hypotheses of the characteristic zero construction of \cite{AAC} are Lemma~\ref{ea:lem:srcnum}.

\emph{Constants of the auxiliary system.} Put
\begin{equation}\label{c0:eq:zstar}
 x_0=0,\qquad z_*=\frac J{Q^{12}}+3t^2,\qquad j_0=\Bigl\lceil42\log_2Q\Bigr\rceil .
\end{equation}
By Lemma~\ref{ea:lem:params}, $t^2=J^{2/(530\lambda_n)}\le J^{1/2}\le J/Q^{60}$ by \eqref{ea:eq:Jlarge}. Hence
\[
 \frac J{Q^{12}}+3t^2+2x_0r\le z_*\le\frac{2J}{Q^{12}},\qquad Q^{42}\le2^{j_0}\le2Q^{42},\qquad j_0\le Q^2 .
\]

\begin{definition}\label{c0:def:frame}
Let $z_*,x_0$ be as in \eqref{c0:eq:zstar}. The \emph{auxiliary index set} $\Sigma^{\rm fr}$ consists of the \emph{chain indices} $(\beta,i)$, $0\le i\le Q^{13}+1$, with $\epsilon=0$, and the \emph{star indices} $(\beta,\ast)$, with $\epsilon=1$; the covectors are mapped into $\Sigma^{\rm fr}$ by $\iota^{\rm fr}(\beta,0)=(\beta,k_l)$, $\iota^{\rm fr}(\beta,1)=(\beta,\ast)$ $(\beta=(l,h))$. A \emph{auxiliary system} consists of
\begin{enumerate}
\item[(Fr1)] independent random integers $\hat Z_{x,I}$ $(x\in\Sigma^{\rm fr},I\in\mathcal C)$ on $\Omega$, $\hat Z_{x,I}$ uniform on $\{-\lfloor e^{\hat z_{x,I}}\rfloor,\allowbreak\dots,\allowbreak\lfloor e^{\hat z_{x,I}}\rfloor\}$, where
\[
 \hat z_{(\beta,i),I}=z_*+iL+2x_0(r-|I|),\qquad \hat z_{(\beta,\ast),I}=t^2+2x_0(r-|I|),
\]
the coordinates with $i\ge1$ depending on a finite set $\mathbf I$ and the others on a finite set $\mathbf I'$, $\mathbf I\cap\mathbf I'=\varnothing$;
\item[(Fr2)] points $y_0,y_{\rm p}$, $\Theta(\omega)$ $(\omega\in[0,\infty)^\iota)$, $U(j)$ $(j\in\N)$ of $\mathfrak F$ and elements $h_j\in\mathcal G$.
\end{enumerate}
The family $Z^0$ of the auxiliary system is $Z^0_{\alpha,I}=\hat Z_{\iota^{\rm fr}(\alpha),I}$, with $z_{(\beta,0)}=z_*+k_lL$ and $z_{(\beta,1)}=t^2$. The weights of the auxiliary system are, for $\beta=(l,h)$ and $0\le j<n$, with $p_h(i)_j=[j<h]+i\,[j=h]$,
\[
 \begin{gathered}
 a_0((\beta,i),j)=[1\le i\le k_l]\,p_h(i)_j,\qquad a_{\rm p}=a_0+[\,\cdot=(\beta,0)]\,p_h(0),\\
 \theta_\omega((\beta,\ast),j)=[\omega_l=\tau_l]\,p_h(k_l)_j,
 \end{gathered}
\]
all other entries being $0$. For a target weight $a$ (on the first index set $\times\{0,\dots,n-1\}$), $\iota^{\rm fr}_*a$ is its extension by zero, $(\iota^{\rm fr}_*a)(\iota^{\rm fr}\alpha,j)=a(\alpha,j)$.
\end{definition}

The weight $\theta_\omega$ is supported on star indices, $a_0$ on chain indices $i\ge1$, and $\iota^{\rm fr}$ is injective with $\epsilon\circ\iota^{\rm fr}(\beta,\varepsilon)=\varepsilon$. Since $b\le Q$ (proof of Lemma~\ref{inp:coordsizes}), the auxiliary family has $|\Sigma^{\rm fr}\times\mathcal C|\le b(Q^{13}+3)2^r\le Q^{60}2^r$ elements.

\emph{Coordinate maps.} A map $\phi:\Z^{\Sigma^{\rm fr}}\to\Z^{\Sigma^{\rm fr}}$ acts on families indexed by $\Sigma^{\rm fr}\times\mathcal C$ by $\phi(\hat Z)_{x,I}=\phi((\hat Z_{x',I})_{x'})_x$. For $g\in\mathcal G$, $n\in X_q$ and $p,\delta\ge0$ we say that \emph{$g$ realizes $\phi$ with probability $p$ and displacement $\delta$ at $n$} if
\[
 \Pr\bigl(\exists(x,I):(g\cdot\hat Z)_{x,I}\ne\phi(\hat Z)_{x,I}\bigr)\le p,\qquad \operatorname{dist}(gn,n)\le\delta .
\]
For $u\in\Z$, $\beta=(l,h)$ and $0\le i<k_l$ let $S^u_{\beta,i}$ add $u$ times the coordinate $(\beta,i)$ to the coordinate $(\beta,i+1)$, and let $D_u$ be given by $D_u(v)_{(\beta,j)}=\sum_{k=0}^ju^{j-k}v_{(\beta,k)}$ for $1\le j\le k_l$ and $D_u(v)_x=v_x$ for the other $x$.

\begin{definition}\label{c0:def:admissible}
For an auxiliary system, a prime $q$ and an integer $m\ge1$ form an \emph{admissible pair} if $q\le2J^{10}$,
\[
 L-\frac J{Q^{60}}\le m\log q\le L-t^2 ,
\]
and (St): for every $\beta$ and $0\le i<k_l$ some $g\in\mathcal G$ realizes $S^{q^m}_{\beta,i}$ with probability $\pi/Q^{20}$ and displacement $m\lambda/Q^{59}$ at $\nu(m\bar y_{\rm p})$. For an admissible pair put $\ell=m\log q$, $\epsilon_l=mk_l$, and
\[
 \Lambda_q=\nu\bigl(m\,\bar y_0\bigr),\qquad p(\omega)=\nu\bigl(m\,(\overline{y_0\boxplus\Theta(\omega)})\bigr),
\]
with $\nu$ the point of a filtration of Proposition~\ref{c0:inp:realcalc}(N).
\end{definition}

For simple $y,z\in\mathfrak F$ and a prime $q$ we use the \emph{defect of the sum at $q$},
\[
 B_q(y,z)=\int_\R\operatorname{rel}\Bigl(\bigl((y\boxplus z)_{\ge c}\bigr)_q,\ \bigvee_a\bigl(y_{\ge a}\wedge z_{\ge c-a}\bigr)_q\Bigr)\,dc\ \ge0 ,
\]
with $\operatorname{rel}$, $S\mapsto S_q$ and the join those of the building structure at $q$ (Definitions~\ref{bt:def:bmod} and~\ref{bt:def:chains}), so that the integrand is $\frac1d\operatorname{rel}_q\bigl(\operatorname{loc}_q((y\boxplus z)_{\ge c}),\sum_a\operatorname{loc}_q(y_{\ge a}\wedge z_{\ge c-a})\bigr)$ by Lemma~\ref{bt:lem:chainrel}(1); the join is finite since $y,z$ take finitely many values, and the integrand vanishes outside a bounded interval.

\begin{lemma}[Restriction of realizations]\label{c0:lem:restr}
Let $\hat Z=(\hat Z_{x,I})_{x\in\Sigma,I\in\mathcal C}$ be a family of independent random integers with coordinate matrix $\hat w$ for $\epsilon:\Sigma\to\{0,1\}$, $\iota:\Sigma'\to\Sigma$ injective, $\hat Z'=(\hat Z_{\iota(x),I})_{x,I}$ with coordinate matrix $\hat w'$ for $\epsilon\circ\iota$, $a\ge0$ a weight on $\Sigma\times\{0,\dots,n-1\}$ vanishing outside $\iota(\Sigma')\times\{0,\dots,n-1\}$, and $a'=a\circ(\iota\times\mathrm{id})$.

If $\operatorname{Rz}(\hat Z',\hat w',a';\,y,e,i,c)$, then $\operatorname{Rz}(\hat Z,\hat w,a;\,y,e,i,c)$.
\end{lemma}

\begin{proof}
The class condition is the same. Let $(P,\tau)$ be a pair at which $y$ is realized by $(\hat Z',\hat w',a')$ with error $e$ and closeness $i\pi$. The columns $(x,\varnothing)$ of $\tau(\hat w)$ form the identity matrix, as $\beta_\varnothing=1$ (Proposition~\ref{inp:monbasis}); so $\tau(\hat w)$ is nondegenerate.

Let $\mathrm{pr}:\Z^{\Sigma\times\mathcal C}\to\Z^{\Sigma'\times\mathcal C}$, $\mathrm{pr}(v)_{x,I}=v_{\iota(x),I}$; then $\tau(\hat w)\circ\iota=\tau(\hat w')\mathrm{pr}$, the left side being the restriction of $\tau(\hat w)$ to the first indices in $\iota(\Sigma')$.

Let $E$ be a reduction of $\hat Z$ with closeness $i\pi$. Then $\mathrm{pr}\,E$ is jointly uniform and $\Pr(\mathrm{pr}\,E\ne\hat Z')\le\Pr(E\ne\hat Z)\le i\pi$ modulo $P^n$, and by the restriction and pull identities of (R2) (Proposition~\ref{rp:prop:realization}),
\[
 \xi_P\bigl(E,\tau(\hat w),a\bigr)=\xi_P\bigl(E,\tau(\hat w)\circ\iota,a'\bigr)=\xi_P\bigl(E,\tau(\hat w')\mathrm{pr},a'\bigr)=\xi_P\bigl(\mathrm{pr}\,E,\tau(\hat w'),a'\bigr),
\]
at distance $\le e$ from $y_P$.
\end{proof}

\begin{lemma}[One doubling step]\label{c0:lem:dbl}
Assume the hypotheses of Lemma~\ref{rp:lem:calc}. Let $\hat Z=(\hat Z_{x,I})_{x\in\Sigma,I\in\mathcal C}$ be independent random integers, each depending on a finite set, $\hat Z_{x,I}$ uniform on $\{-B_{x,I},\dots,B_{x,I}\}$, with coordinate matrix $\hat w$ for $\epsilon$, and let $\operatorname{Rz}(\hat Z,\hat w,a;\,y,e,i,c)$ with $2c\le Q^{60}$.

There are $h\in\mathcal G$ and random integers $V=(V_{x,I})$ such that $\hat Z\sqcup V$, indexed by $(\Sigma\sqcup\Sigma)\times\mathcal C$, consists of independent random integers, each depending on a finite set, $V_{x,I}$ has the law of $\hat Z_{x,I}$, and, with $\hat w^{\sqcup}$ the coordinate matrix of $\hat Z\sqcup V$ for $\epsilon\sqcup\epsilon$ and $a\sqcup a$ the weight equal to $a$ on both copies of $\Sigma$,
\[
 \operatorname{Rz}\bigl(\hat Z\sqcup V,\hat w^{\sqcup},a\sqcup a;\ y\boxplus hy,\ 2e+1,\ i,\ 2c+1\bigr),\qquad |a\sqcup a|_G=\sqrt2\,|a|_G .
\]
\end{lemma}

\begin{proof}
Let $\mathbf I_0$ be a finite set on which all $\hat Z_{x,I}$ depend. By the construction after the definition of $\Omega$ (before Lemma~\ref{inp:coordsizes}), there are independent $V_{x,I}$, uniform on $\{-B_{x,I},\dots,B_{x,I}\}$ and depending on finite sets disjoint from $\mathbf I_0$ and from each other; so $\hat Z\sqcup V$ consists of independent random integers, and $(\hat Z_{x,I})$, $(V_{x,I})$ have the same joint law.

By (H2) there is $h\in\mathcal G$ with $h\cdot\hat Z_{x,I}=V_{x,I}$ for all $(x,I)$. Lemma~\ref{rp:lem:calc}(2), with $Z'=V$, $\phi=\mathrm{id}$, $w'=\hat w$, $g=h$ and $i'=0$, gives $\operatorname{Rz}(V,\hat w,a;\,hy,e,i,c)$. Lemma~\ref{c0:lem:restr} for the two inclusions $\Sigma\to\Sigma\sqcup\Sigma$ gives
\[
 \operatorname{Rz}\bigl(\hat Z\sqcup V,\hat w^{\sqcup},a\sqcup0;\,y,e,i,c\bigr),\qquad \operatorname{Rz}\bigl(\hat Z\sqcup V,\hat w^{\sqcup},0\sqcup a;\,hy,e,i,c\bigr).
\]
As $c+c\le Q^{60}$ and $a\sqcup0+0\sqcup a=a\sqcup a$, Lemma~\ref{rp:lem:calc}(4) gives the realization. Since $G_\kappa$ vanishes between distinct indices, $|a\sqcup a|_G^2=2|a|_G^2$.
\end{proof}

\begin{lemma}[Doubling sequences]\label{c0:lem:dblseq}
Assume the hypotheses of Lemma~\ref{c0:lem:dbl} and (G) of Proposition~\ref{c0:inp:realcalc}. Let $\hat Z$ be a family as in (Fr1) of Definition~\ref{c0:def:frame}, with coordinate matrix $\hat w$ for $\epsilon$, and let $\operatorname{Rz}(\hat Z,\hat w,a_0;\,y,\eta_{60},100,1)$. There are $h_j\in\mathcal G$ $(j\in\N)$ such that $U(0)=y$ and $U(j+1)=U(j)\boxplus h_jU(j)$ satisfy, for $0\le j\le j_0$,
\[
 U(j)\ \text{is of class}\ 2^{j+1}-1,\qquad \|\overline{U(j)}\|\le2^{j/2}|a_0|_G+2^{j+1}\eta_{60} .
\]
\end{lemma}

\begin{proof}
Put
\[
 \hat Z_0=\hat Z,\qquad \Sigma_0=\Sigma^{\rm fr},\qquad a^{(0)}=a_0,\qquad e_0=\eta_{60},\qquad c_0=1.
\]
Let $j<j_0$ and $\operatorname{Rz}(\hat Z_j,\allowbreak\hat w_j,\allowbreak a^{(j)};\allowbreak\,U(j),\allowbreak e_j,\allowbreak100,\allowbreak c_j)$ with $c_j=2^{j+1}-1$. Then $2c_j\le2^{j_0+1}\le4Q^{42}\le Q^{60}$, and Lemma~\ref{c0:lem:dbl} gives $h_j$ and $\hat Z_{j+1}=\hat Z_j\sqcup V_j$ on $\Sigma_{j+1}=\Sigma_j\sqcup\Sigma_j$, with $a^{(j+1)}=a^{(j)}\sqcup a^{(j)}$, $e_{j+1}=2e_j+1$, $c_{j+1}=2c_j+1$ and $\operatorname{Rz}(\hat Z_{j+1},\allowbreak\hat w_{j+1},\allowbreak a^{(j+1)};\allowbreak\,U(j+1),\allowbreak e_{j+1},\allowbreak100,\allowbreak c_{j+1})$. For $j\ge j_0$ put $h_j=1$. Hence, for $j\le j_0$,
\[
 e_j+1=2^j(\eta_{60}+1),\qquad c_j+1=2^{j+1},\qquad |a^{(j)}|_G=2^{j/2}|a_0|_G,\qquad |\Sigma_j\times\mathcal C|=2^j|\Sigma^{\rm fr}|\,2^r\le2Q^{57}2^r,
\]
and the sizes of $\hat Z_j$ are those of $\hat Z$, hence $\ge t^2$. (G) for $y=y'=U(j)$, with closeness $100\pi$ and $c_j+c_j\le8Q^{42}\le Q^{59}$, gives, as $\eta_{60}\ge1$,
\[
 \|\overline{U(j)}\|\le|a^{(j)}|_G+e_j\le2^{j/2}|a_0|_G+2^j(\eta_{60}+1)\le2^{j/2}|a_0|_G+2^{j+1}\eta_{60} .\qedhere
\]
\end{proof}

\emph{Shears.} For $\alpha\ne\gamma$ in $\Sigma$ and $u\in\Z$ let $S^u_{\alpha,\gamma}:\Z^{\Sigma\times\mathcal C}\to\Z^{\Sigma\times\mathcal C}$ be the additive bijection with $S^u_{\alpha,\gamma}(v)_{(\alpha,I)}=v_{(\alpha,I)}+u\,v_{(\gamma,I)}$ and $S^u_{\alpha,\gamma}(v)_{(x,I)}=v_{(x,I)}$ $(x\ne\alpha)$. For $u\in\OO_F$ (or $u\in\W$) and a matrix $w$ with covectors $\Sigma$ let $T_uw$ be the matrix of \S\ref{rp:sss:matrices} for $B=\{\ast\}$, $\operatorname{top}\ast=\alpha$, $\operatorname{bot}\ast=\gamma$, $c_\ast=u$; this pair is separated.

If $\hat w_{x,(x',I)}=[x=x'](r_{\epsilon(x)})_{\ast,I}$ is a coordinate matrix and $\epsilon(\alpha)=\epsilon(\gamma)$, then, with $L$ the matrix of $S^u_{\alpha,\gamma}$ (Definition~\ref{rp:def:transport}),
\begin{equation}\label{c0:eq:sheartransport}
 (\hat wL)_{x,(x',I)}=\hat w_{x,(x',I)}+u\,[x=\alpha][x'=\gamma](r_{\epsilon(\alpha)})_{\ast,I}=(T_u\hat w)_{x,(x',I)},
\end{equation}
i.e.\ $T_u\hat w$ is the transport of $\hat w$ by $S^u_{\alpha,\gamma}$, and $\tau(T_u\hat w)=T_{\tau(u)}\tau(\hat w)$.

Let $k\ge2$, $R\ge1$ and $H\ge1$ be integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, and $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ with integer steps and $R$-bounded. For $s\in\OO_F\setminus\{N_1,\dots,N_k\}$ let $C(s)$ be the pencil of Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$ (the \emph{pencil through the $z_v$ at the nodes $N_v$}), and put
\[
 X_C=\sum_{v}\deg z_v+2000(kR)^2\log(2HkR).
\]

\begin{lemma}[Degree of the pencil]\label{c0:lem:pencildeg}
For $s\in\Z\setminus\{N_1,\dots,N_k\}$, $C(s)\in\mathfrak F^{\rm st}$ is $kR$-bounded with integer steps, and
\[
 \deg C(s)\le\sum_v\deg z_v+29(kR)^2\log\bigl(2(H+|s|)kR\bigr).
\]
\end{lemma}

\begin{proof}
Let $N'_v=N_v-s$; these are distinct nonzero integers with $|N'_v|\le H+|s|$, and let $W'_e$, $C'$ be the data of Definition~\ref{c0:L7:def:pencil} for the nodes $N'_v$ and the same $z_v$. Let $\tau P(X)=P(X+s)$, an $F$-linear bijection of $W_F^{[e]}$. From $P=\sum_jc_j(P;N_v)(X-N_v)^j$,
\[
 \tau P=\sum_jc_j(P;N_v)(X-N'_v)^j,\qquad c_j(\tau P;N'_v)=c_j(P;N_v),\qquad \operatorname{ev}_0(\tau P)=\operatorname{ev}_sP ,
\]
so $\tau W_e=W'_e$ and $\operatorname{ev}_sW_e=\operatorname{ev}_0W'_e$ for all $e$, i.e.\ $C(s)=C'(0)$. Lemma~\ref{c0:L7:lem:pencil}(2) for $C'$ gives the first assertion. Lemma~\ref{c0:L7:lem:slope} for $C'$ and $\delta_F(\operatorname{ev}_0,W'_e)\ge0$ give the degree bound.
\end{proof}

\begin{proposition}[Pencils]\label{c0:inp:pencil}
Assume (E0) of Proposition~\ref{inp:engchar0}. In the situation above:
\begin{enumerate}
\item[(P2)] for every $s\in\OO_F\setminus\{N_v\}$ there are $f_s\ge0$ on pairs and $g_s\ge0$ on primes with $\sum_\tau f_s(P,\tau)\le d\,g_s(P)$ for each $P$ and $\sum_{P\in T}g_s(P)\log P\le X_C+4(kR)^2h_\infty(s)+18kR(1+\log d)^2$ for every finite set $T$ of primes, such that for every pair $(P,\tau)$ with $P>2H$ and $\tau(s)-N_v\in\W^\times$ $(1\le v\le k)$
\[
 \operatorname{dist}\Bigl(C(s)_P,\ \mathcal I\bigl(\bar N,((z_v)_P)_v;\overline{\tau(s)}\bigr)\Bigr)^2\le4kR\,f_s(P,\tau),
\]
where $\mathcal I$ is the projective interpolation of Definition~\ref{rp:def:interp} in the space of filtrations at $(P,\tau)$, $\bar N_v\in\F_P$ is the image of $N_v$ and $\overline{\tau(s)}=\tau(s)_0\in\overline\F_P$;
\item[(P3)] if $N_v<0$ $(1\le v\le k)$, there is $g\ge0$ on primes with $\sum_{P\in T}g(P)\log P\le X_C$ for every finite set $T$ of primes such that, for every prime $P$ and $m\in\N$, with $\nu_P$ the point of Definition~\ref{bt:def:nu} with $P$ in place of $q$,
\[
 \operatorname{dist}\Bigl(\nu_P\bigl(mk^{-1}\cdot\overline{C(0)}\bigr),\nu_P\bigl(mk^{-1}\cdot\overline{C(P^m)}\bigr)\Bigr)\le2m\sqrt{R(2R+1)\,g(P)/k} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(P2) is Proposition~\ref{bt:prop:fibre}, with $f_s$, $g_s$ as there; its bound $X_s$ is at most the one stated, as $\sum_v\deg z_v+37(kR)^2\log(2HkR)\le X_C$. (P3) is Proposition~\ref{c0:P3:prop}, which uses Proposition~\ref{c0:inp:model} only.
\end{proof}

In (P3), proved in \S\ref{c0:sss:P3}, the function $g$ is the defect of Lemma~\ref{c0:L7:lem:slope} at $P$, and the values at $0$ and at $P^m$ are compared in the chain model of the building at $P$ by the Taylor lemma at $P^m$ and at $0$ (a local form of Lemma~\ref{c0:L7:lem:loccomp}). In the rational case these are properties of the residue interpolation of \cite[\S16]{abcQ} (the residue hypothesis).

Besides Proposition~\ref{c0:inp:pencil}, the proof of Proposition~\ref{c0:inp:interp} uses of the residue model only (R2) and (R4) of \S\ref{sssec:engine}, and (I1), (I2) of Proposition~\ref{rp:prop:interp}.

\begin{lemma}[Distance of realized filtrations]\label{c0:lem:pdist}
Assume the hypotheses of Proposition~\ref{c0:inp:realcalc} (including the parameters and the set $\mathcal S$ of Lemma~\ref{ea:lem:params} and $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD}), and let $\hat Z$ satisfy (Ex) of Proposition~\ref{c0:inp:realcalc}.

Let $w$ be a matrix with covectors $\Sigma$, $b$ a weight, $\operatorname{Rz}(\hat Z,w,b;\,y,e,i,c)$ and $\operatorname{Rz}(\hat Z,w,b;\,y',e',i',c')$ with $i,i'\ge10$ and $c+c'\le Q^{59}$. Then $\operatorname{dist}(y,y')\le e+e'+\frac12$.
\end{lemma}

\begin{proof}
Put $R=\max(c,c')\rho_*\le Q^{59}\rho_*$. Then $y,y'$ are $R$-bounded with steps in $\mathfrak L^{\rm st}$, and $\deg y+\deg y'\le(c+c')D_0\le Q^{59}D_0$. As $20\rho_*^2\le D_0$, Lemma~\ref{bt:lem:distP} with $\varepsilon=\frac18$ gives $\operatorname{dist}(y,y')\le\operatorname{dist}(y_P,y'_P)+\frac12$ outside $16(2Q^{118}\rho_*D_0+16Q^{118}\rho_*^2)\le Q^{121}\rho_*D_0\le\mu$ (Lemma~\ref{c0:lem:rhoD}). The realizations hold outside $c\mu$ and $c'\mu$, and (Ex) outside $\mu$. The four exceptional sets have total measure at most
\[
 \mu+c\mu+c'\mu+\mu=(c+c'+2)\mu\le Q^{60}\mu<|\mathcal S|_d
\]
(Lemma~\ref{ea:lem:params}), so Lemma~\ref{lem:pairs}(1) gives a pair $(P,\tau)$ outside all of them. For a reduction $E$ of $\hat Z$ with closeness $10\pi$ at $(P,\tau)$ and $u=\xi_P(E,\tau(w),b)$,
\[
 \operatorname{dist}(y,y')\le\operatorname{dist}(y_P,u)+\operatorname{dist}(u,y'_P)+\tfrac12\le e+e'+\tfrac12 .\qedhere
\]
\end{proof}

For the remainder of this section put $k=Q^{122}$ (as before Lemma~\ref{ea:lem:srcnum}) and $N_v=-v$ $(1\le v\le k)$.

\begin{lemma}[Values of the pencil]\label{c0:lem:fibre}
Assume (E0) of Proposition~\ref{inp:engchar0}, the identities (R2) and the convexity (R4) of \S\ref{sssec:engine}. Let $\Sigma$, $\epsilon$, $z_x$, $\hat Z$, $\hat w$, $\alpha,\gamma$, $a$ and $y$ be the data of the statement of Proposition~\ref{c0:inp:interp} (this uses none of its hypotheses), let $g_v\in\mathcal G$ with $\Pr(g_v\cdot\hat Z\ne S^{N_v}_{\alpha,\gamma}(\hat Z))\le\pi$ $(1\le v\le k)$, and let $C$ be the pencil through the $g_v\cdot y$ at the nodes $N_v$, with $R=\rho_0$ and $H=k$. Then for every integer $s\ge0$ with $\log(s+k)\le2J$
\[
 \operatorname{Rz}\bigl(\hat Z,T_s\hat w,ka;\ C(s),\ 2k\eta_{60},\ 99,\ 2\bigr).
\]
\end{lemma}

\begin{proof}
Below, (P2) is that of Proposition~\ref{c0:inp:pencil}, (I1), (I2) are those of Proposition~\ref{rp:prop:interp}, the reductions are those of Proposition~\ref{rp:inp:model}, and $\xi_P$ has the properties of Proposition~\ref{rp:inp:realization}.

\emph{Nodes.} By Lemma~\ref{c0:lem:cls}(1), $z_v=g_v\cdot y$ is $(\rho_0,D_1)$-bounded and $\deg z_v=\deg y$. Let $(P,\tau)\in\mathcal S$ be a pair at which $y$ is realized by $(\hat Z,\hat w,a)$ with error $\eta_{60}$ and closeness $100\pi$; this holds outside $\mu$. By \eqref{c0:eq:sheartransport} and Lemma~\ref{rp:lem:calcP}(4) with $p'=\pi$, at $(P,\tau)$ every $z_v$ is realized by $(\hat Z,T_{N_v}\hat w,a)$ with error $\eta_{60}$ and closeness $99\pi$.

\emph{Class.} By Lemma~\ref{ea:lem:srcnum}, $k\rho_0\le\rho_*$, $kD_1\le D_0$ and $\rho_*^2\le J^{1/5}$; and $\log(2(k+s)k\rho_0)\le\log(s+k)+\log(2\rho_*)\le3J$, $\log(2k^2\rho_0)\le\log J^{11}$. Hence by Lemma~\ref{c0:lem:pencildeg} (as $s\ne N_v$), $C(s)$ is $\rho_*$-bounded with integer steps in $\mathfrak L^{\rm st}$, and
\[
 X_C\le kD_1+2000\rho_*^2\log J^{11}\le\tfrac{11}{10}D_0,\qquad \deg C(s)\le kD_1+87\rho_*^2J\le2D_0 ;
\]
here $87\rho_*^2J\le87J^{6/5}\le J^2=D_0$ by $\rho_*\le J^{1/10}$ (proof of Lemma~\ref{c0:lem:rhoD}). So $C(s)$ is of class $2$.

\emph{Exceptional sets.} Put $\varepsilon=\eta_{60}^2/(4k\rho_0)$. By (P2) and Lemma~\ref{lem:pairs}(2), $f_s\le\varepsilon$ holds outside $8k\rho_0\bigl(X_C+4(k\rho_0)^2h_\infty(s)+18k\rho_0(1+\log d)^2\bigr)/\eta_{60}^2\le8\rho_*(\frac{11}{10}D_0+8\rho_*^2J+18\rho_*J)\le32\rho_*^2D_0$, as $h_\infty(s)\le\log(s+k)\le2J$, $(1+\log d)^2\le\delta_F(E_n)\le J$, $\eta_{60}\ge1$ and $20\rho_*^2J\le D_0$.

For $1\le v\le k$, $\nu(s+v)\le\log(s+k)\le2J$, so by Lemma~\ref{lem:pairs}(3) $\tau(s)-N_v=\tau(s+v)\in\W^\times$ outside $4J$ each. As $P\ge J^{10}>2k=2H$, the hypotheses of (P2) and $\bar N_v\ne\bar N_{v'}$ $(v\ne v')$ hold outside $\mu+32\rho_*^2D_0+4kJ\le\mu+36\rho_*^2D_0\le2\mu$, as $k\le k\rho_0\le\rho_*$ (Lemma~\ref{ea:lem:srcnum}), $J\le D_0$ and $Q^{130}\rho_*^2D_0\le\mu$ (Lemma~\ref{c0:lem:rhoD}).

\emph{At a pair.} Let $(P,\tau)$ be such a pair, $M=\tau(\hat w)$, $M_u=T_uM$ $(u\in\W)$, $E$ a reduction of $\hat Z$ with closeness $99\pi$, and
\[
 u_v=\xi_P(E,M_{N_v},a),\qquad Y=\xi_P(E,M_{\tau(s)},a),\qquad h=\mathcal I\bigl(\bar N,(u_v)_v;\overline{\tau(s)}\bigr).
\]
The matrices $M_u$ are nondegenerate (Lemma~\ref{rp:lem:nondeg}(1)), and by (R2)
\[
 \|\xi_P(E,M',a)\|^2=\sum_{x,x'}a_xG_\kappa(x,x')a_{x'}=:r^2\qquad(M'\text{ nondegenerate}).
\]
Since $a_\alpha\bowtie a_\gamma$, (R4) with $B=\{\ast\}$, $y=\xi_P(E,M,a)$ and the points $u_v$ gives
\[
 kr^2-\bigl(c_\kappa(a_\alpha)-c_\kappa(a_\gamma)\bigr)\le\langle h,Y\rangle,\qquad c_\kappa(a_\alpha)-c_\kappa(a_\gamma)=\kappa\sum_{l<n}\bigl(a_\alpha^{\ge l}-a_\gamma^{\ge l}\bigr)\le n\kappa .
\]
By (I1), $\mathcal I(\bar N,0;\overline{\tau(s)})=0\boxplus0=0$ ($k\ge2$), so (I2) gives $\|h\|\le\sum_v\|u_v\|=kr$. With Lemma~\ref{rp:lem:inner}(1),
\[
 \operatorname{dist}(h,k\cdot Y)^2=\|h\|^2+k^2r^2-2k\langle h,Y\rangle\le2k^2r^2-2k(kr^2-n\kappa)=2kn\kappa .
\]
By (I2) and the nodes, $\operatorname{dist}(\mathcal I(\bar N,((z_v)_P)_v;\overline{\tau(s)}),h)\le\sum_v\operatorname{dist}((z_v)_P,u_v)\le k\eta_{60}$; by (P2) and $f_s(P,\tau)\le\varepsilon$, $\operatorname{dist}(C(s)_P,\mathcal I(\bar N,((z_v)_P)_v;\overline{\tau(s)}))\le\sqrt{4k\rho_0\varepsilon}=\eta_{60}$; and $k\cdot Y=\xi_P(E,\tau(T_s\hat w),ka)$ by (R2).

As $n\le Q$, $\kappa=\sigma^2\le(\frac{64}{100}\lambda)^2$ and $Q\ge100$,
\[
 \sqrt{2kn\kappa}\le\frac{64}{100}\sqrt2\,Q^{123/2}\lambda\le\frac1{10}k\eta_{60}.
\]
Hence
\[
 \operatorname{dist}\bigl(C(s)_P,\xi_P(E,\tau(T_s\hat w),ka)\bigr)\le k\eta_{60}+\eta_{60}+\tfrac1{10}k\eta_{60}\le2k\eta_{60} .\qedhere
\]
\end{proof}

\begin{proposition}[Shears at a prime]\label{c0:inp:interp}
Assume (E0) of Proposition~\ref{inp:engchar0}, the identities (R2) and the convexity (R4) of \S\ref{sssec:engine}, and (N) of Proposition~\ref{c0:inp:realcalc} for every prime $P$ in place of $q$. Let $\Sigma$ be a finite set with $|\Sigma|\le Q^{15}$, $\epsilon:\Sigma\to\{0,1\}$, $z_x\ge t^2$ $(x\in\Sigma)$, and $\hat Z=(\hat Z_{x,I})$ independent random integers, each depending on a finite set, $\hat Z_{x,I}$ uniform on $\{-\lfloor e^{z_x}\rfloor,\dots,\lfloor e^{z_x}\rfloor\}$ (so $x_0=0$ in \eqref{c0:eq:zstar}), with coordinate matrix $\hat w$ for $\epsilon$.

Let $\alpha\ne\gamma$ in $\Sigma$ with $\epsilon(\alpha)=\epsilon(\gamma)$ and $z_\gamma+2t^2\le z_\alpha$, and let $a\ge0$ be a weight on $\Sigma\times\{0,\dots,n-1\}$ with $a_\alpha\bowtie a_\gamma$, i.e.\ for $a_x^{\ge l}=\sum_{l\le j<n}a_{x,j}$,
\[
 a_\gamma^{\ge l}\le a_\alpha^{\ge l}\le a_\gamma^{\ge l}+1,\qquad a_\alpha^{\ge l+1}\le a_\gamma^{\ge l}\qquad(0\le l<n).
\]
Let $y$ be $(\rho_0,D_1)$-bounded with $\operatorname{Rz}(\hat Z,\hat w,a;\,y,\eta_{60},100,1)$. Then on $\mathcal S$ outside $\mu$: for every $m\in\N$ with $m\log P+z_\gamma+t^2\le z_\alpha$ and $m\log P\le J$ there is $g\in\mathcal G$ with
\[
 \Pr\bigl(g\cdot\hat Z\ne S^{P^m}_{\alpha,\gamma}(\hat Z)\bigr)\le\frac\pi{Q^{20}},\qquad \operatorname{dist}\bigl(g\,\nu_P(m\bar y),\nu_P(m\bar y)\bigr)\le m\eta_{59}.
\]
\end{proposition}

\begin{proof}
\emph{The shears.} For $u\in\Z$ with $|u|e^{z_\gamma}\le e^{z_\alpha-t^2}$, Lemma~\ref{c0:lem:shear} with $\operatorname{top}I=(\alpha,I)$, $\operatorname{bot}I=(\gamma,I)$, $c_I=u$ $(I\in\mathcal C)$ gives $g\in\mathcal G$ with
\[
 \Pr\bigl(g\cdot\hat Z\ne S^u_{\alpha,\gamma}(\hat Z)\bigr)\le2^re^{-t^2}\le\frac\pi{Q^{20}},
\]
as $Q^{60}2^re^{-t^2}\le\pi$ (as in the proof of Lemma~\ref{c0:lem:Q5}). This applies to $u=N_v$, as $k\le e^{t^2}$ (Lemma~\ref{ea:lem:srcnum}) gives $ke^{z_\gamma}\le e^{z_\gamma+t^2}\le e^{z_\alpha-t^2}$, and to $u=P^m$ for $m$ as in the assertion. Let $g_v$ be the element for $u=N_v$ and $C$ the pencil of Lemma~\ref{c0:lem:fibre}.

\emph{The value at $0$.} By Lemma~\ref{c0:lem:cls}(1), $k\cdot y$ is $(k\rho_0,kD_1)$-bounded, hence of class $1$; by Lemma~\ref{rp:lem:calcP}(2) at the pairs where $y$ is realized, $\operatorname{Rz}(\hat Z,\hat w,ka;\,k\cdot y,k\eta_{60},100,1)$. Lemma~\ref{c0:lem:fibre} with $s=0$ ($T_0\hat w=\hat w$) and Lemma~\ref{c0:lem:pdist} give $\operatorname{dist}(k\cdot y,C(0))\le3k\eta_{60}+\frac12$, and by the scaling rule for distances
\[
 \operatorname{dist}\bigl(y,k^{-1}\cdot C(0)\bigr)\le4\eta_{60}.
\]

\emph{The value at $P^m$.} Let $P$, $m$ be as in the assertion and $g$ the element for $u=P^m$. As $\mathcal G$ acts through lattice automorphisms preserving $\lambda$, $g\cdot(k\cdot y)=k\cdot(g\cdot y)$ (Lemma~\ref{rp:lem:inner}(6)), of class $1$ by Lemma~\ref{c0:lem:cls}.

By \eqref{c0:eq:sheartransport} and Lemma~\ref{rp:lem:calcP}(2),(4) at the pairs where $y$ is realized, $\operatorname{Rz}(\hat Z,T_{P^m}\hat w,ka;\,k\cdot(g\cdot y),k\eta_{60},99,1)$. As $\log(P^m+k)\le m\log P+\log(1+k)\le2J$, Lemma~\ref{c0:lem:fibre} with $s=P^m$ and Lemma~\ref{c0:lem:pdist} give
\[
 \operatorname{dist}\bigl(g\cdot y,k^{-1}\cdot C(P^m)\bigr)\le4\eta_{60}.
\]

\emph{The prime.} Let $g_C$ be the function $g$ of (P3) (Proposition~\ref{c0:P3:prop}); $X_C\le2D_0$ by the proof of Lemma~\ref{c0:lem:fibre}. By Lemmas~\ref{lem:embeddings}(1) and~\ref{lem:pairs}(2) with $f(P,\tau)=g_C(P)$, $g_C(P)\le k/(4(\rho_0+1))$ holds on $\mathcal S$ outside $8(\rho_0+1)X_C/k\le32\rho_0J^2/k\le J^3\le\mu$, as $X_C\le2D_0=2J^2$ and $k\rho_0\le\rho_*\le J$ (Lemma~\ref{ea:lem:srcnum}).

The elements $g_v$, hence $C$ and $g_C$, do not depend on $(P,\tau)$ or $m$; this is the only exceptional set of the assertion, since the other estimates of this proof are distances of filtrations, obtained at some pair by Lemma~\ref{c0:lem:pdist}. At such $P$, $\rho_0(2\rho_0+1)g_C(P)/k\le\rho_0/2$, and as $6\sqrt{\rho_0}\le\eta_{60}$,
\[
 \operatorname{dist}\Bigl(\nu_P\bigl(mk^{-1}\cdot\overline{C(0)}\bigr),\nu_P\bigl(mk^{-1}\cdot\overline{C(P^m)}\bigr)\Bigr)\le m\sqrt{2\rho_0}\le m\eta_{60}.
\]

\emph{Conclusion.} By (N), $\nu_P(hx)=h\,\nu_P(x)$ and $\operatorname{dist}(\nu_P(x),\nu_P(x'))\le\operatorname{dist}(x,x')$; moreover $h\cdot\bar x=\overline{h\cdot x}$ ($h$ preserves laws), $\overline{\vartheta\cdot x}=\vartheta\cdot\bar x$ and $\operatorname{dist}(\vartheta\cdot\bar x,\vartheta\cdot\bar x')=\vartheta\operatorname{dist}(\bar x,\bar x')\le\vartheta\operatorname{dist}(x,x')$ $(\vartheta\ge0)$. Hence, at such $P$,
\begin{align*}
 \operatorname{dist}\bigl(g\,\nu_P(m\bar y),\nu_P(m\bar y)\bigr)&\le\operatorname{dist}\bigl(\nu_P(m\,\overline{g\cdot y}),\nu_P(mk^{-1}\cdot\overline{C(P^m)})\bigr)+m\eta_{60}\\
 &\quad+\operatorname{dist}\bigl(\nu_P(mk^{-1}\cdot\overline{C(0)}),\nu_P(m\bar y)\bigr)\\
 &\le4m\eta_{60}+m\eta_{60}+4m\eta_{60}\le m\eta_{59}.\qedhere
\end{align*}
\end{proof}

\begin{lemma}[Choice of the prime]\label{c0:lem:prime}
Assume (Deg) of Proposition~\ref{inp:engchar0} and the hypotheses of Proposition~\ref{c0:inp:interp} and of Lemmas~\ref{c0:inp:short} and~\ref{c0:lem:dblseq}. Let $0\ne M\in\OO_F$ with $\nu(M)\le QJ$, and let $\omega_1,\dots,\omega_s$ be $s\le Q$ stage weights with $\omega_{r,l}\in\{\tau_l,0\}$. For an auxiliary system as in Proposition~\ref{c0:inp:frame}(2) there is an admissible pair $(q,m)$ such that the displayed inequality of Proposition~\ref{inp:engq} holds for $q$, and
\begin{enumerate}
\item[(Cln)] $B_q(Q^{24}y_0,\Theta(\omega_r))\le Q^{-60}$ $(1\le r\le s)$;
\item[(Mg)] $B_q(Q^{100}U(l),h_lU(l))\le Q^{-60}$ and $B_q(Q^{100}h_lU(l),U(l))\le Q^{-60}$ $(0\le l<j_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We collect conditions on the pairs $(P,\tau)\in\mathcal S$; here $P\in\mathcal P\subseteq\mathcal P_J$ (Lemma~\ref{ea:lem:params}), so $P\le2J^{10}$ and $\log P\le11\log J$, and $B_P$ is $B_q$ with $P$ in place of $q$.

\emph{(a) Shears.} Let $\beta=(l,h)$ and $0\le i<k_l$, and put $\alpha=(\beta,i+1)$, $\gamma=(\beta,i)$. Then $\epsilon(\alpha)=\epsilon(\gamma)=0$ and $z_\alpha-z_\gamma=L\ge2t^2$. The entries of $a_{\rm p}$ at $\alpha,\gamma$ are $p_h(i+1)$, $p_h(i)$, and $p_h(i)^{\ge l'}=h-l'+i$ $(l'\le h)$, $=0$ $(l'>h)$; so
\[
 p_h(i+1)^{\ge l'}=p_h(i)^{\ge l'}+1\ (l'\le h),\qquad p_h(i+1)^{\ge l'+1}\le p_h(i)^{\ge l'},
\]
and the interlacing holds. By Lemma~\ref{c0:inp:short}, $y_{\rm p}$ is $(\rho_0,D_1)$-bounded. Proposition~\ref{c0:inp:interp} for $\hat Z$, $a_{\rm p}$, $y_{\rm p}$, $\alpha,\gamma$ holds outside $\mu$ (its exceptional set consists of the primes with $g_C(P)>k/(4(\rho_0+1))$ for the pencil $C$ of $(\alpha,\gamma)$, which does not depend on $(P,\tau)$); there are at most $b(Q^{13}+1)\le Q^{15}$ such $(\alpha,\gamma)$.

\emph{(b) Defects.} Let $y,z\in\mathfrak F^{\rm st}$ be $R$-bounded with integer steps. By Lemma~\ref{bt:lem:dgb}(1) for every finite set $T$ of primes, and $\deg(y\boxplus z)\ge0$ by \eqref{c0:eq:degneg},
\[
 \sum_{P\in T}\log P\cdot B_P(y,z)\le\deg y+\deg z+8R(4R+1)=:X(y,z).
\]
By Lemma~\ref{lem:embeddings}(1) there are at most $d$ pairs over each $P$, so Lemma~\ref{lem:pairs}(2) with $f(P,\tau)=g(P)=B_P(y,z)$ gives $B_P(y,z)\le Q^{-60}$ on $\mathcal S$ outside $2Q^{60}X(y,z)$.

For (Mg), $l<j_0$: $U(l)$ is of class $2^{l+1}-1\le2Q^{42}$ by Lemma~\ref{c0:lem:dblseq}, so by Lemma~\ref{c0:lem:cls}(2) $Q^{100}U(l)$, $Q^{100}h_lU(l)$ are of class $2Q^{142}$ and $h_lU(l)$, $U(l)$ of class $2Q^{42}$. With $R=2Q^{142}\rho_*$ and $\rho_*^2\le J^{1/5}\le D_0$,
\[
 X\le2Q^{142}D_0+2Q^{42}D_0+40R^2\le Q^{290}D_0 .
\]
For (Cln): $Q^{24}y_0$ is of class $Q^{24}$ and $\Theta(\omega_r)$ of class $1$, so with $R=Q^{24}\rho_*$,
\[
 X\le Q^{24}D_0+D_0+40Q^{48}\rho_*^2\le Q^{50}D_0.
\]
These are $2j_0+s\le3Q^2$ conditions, holding outside at most $3Q^2\cdot2Q^{60}\cdot Q^{290}D_0\le Q^{353}J^2$.

\emph{(c) The prime.} By Lemma~\ref{lem:pairs}(6), the displayed inequality of Proposition~\ref{inp:engq} holds for $P$ on $\mathcal S$ outside $2QJ$.

By Lemma~\ref{lem:pairs}(1), (a)--(c) hold on $\mathcal S$ outside $Q^{15}\mu+Q^{353}J^2+2QJ\le Q^{16}\mu<|\mathcal S|_d$ (Lemma~\ref{ea:lem:params}; $\mu=J^6$). Take such a pair $(P,\tau)$ and put
\[
 q=P,\qquad m=\Bigl\lfloor\frac{L-t^2}{\log q}\Bigr\rfloor .
\]
Then $q\le2J^{10}$, $m\log q\le L-t^2$ and $m\log q>L-t^2-\log q\ge L-J/Q^{60}$, as $t^2+11\log J\le2J^{1/2}\le J/Q^{60}$ by $J\ge(2Q)^{E_n}$; and $m\ge1$, as $L-t^2\ge2\log q$. For $\beta$, $0\le i<k_l$ and $\alpha,\gamma$ as in (a), $m\log q+z_\gamma+t^2=m\log q+z_\alpha-L+t^2\le z_\alpha$ and $m\log q\le J$; so (a) gives $g\in\mathcal G$ realizing $S^{q^m}_{\beta,i}=S^{q^m}_{\alpha,\gamma}$ with probability $\pi/Q^{20}$ and displacement $m\eta_{59}=m\lambda/Q^{59}$ at $\nu(m\bar y_{\rm p})$. This is (St), and $(q,m)$ is admissible. (Cln) and (Mg) are (b) at $(P,\tau)$.
\end{proof}

\begin{proposition}[Auxiliary systems and admissible pairs]\label{c0:inp:frame}\label{c0:prop:frame}
Let the data satisfy (E0) of Proposition~\ref{inp:engchar0} (which contains (Deg); the remaining items of Proposition~\ref{inp:engchar0} are proved later, using this proposition through Proposition~\ref{c0:prop:qchar0}), and assume the hypotheses of Propositions~\ref{c0:inp:interp} and~\ref{c0:inp:realcalc} (so that (G) holds) and of Lemmas~\ref{c0:inp:short} and~\ref{rp:lem:calc}.

Let $0\ne M\in\OO_F$ with $\nu(M)\le QJ$, and let $\omega_1,\dots,\omega_s$ be the stage weights of the stages; $s\le Q$ by the count of the test list after \eqref{eq:testlist}. Then:
\begin{enumerate}
\item the constants $z_*,x_0$ of \eqref{c0:eq:zstar} satisfy $J/Q^{12}+3t^2+2x_0r\le z_*\le2J/Q^{12}$;
\item there is an auxiliary system such that $y_0$ is realized by $\hat Z$ at $a_0$ and by $\hat Z^{\mathbf I}=(\hat Z_{(\beta,i),I})_{i\ge1}$ at the restriction of $a_0$, $y_{\rm p}$ by $\hat Z$ at $a_{\rm p}$ and $\Theta(\omega)$ at $\theta_\omega$, each with error $\lambda/Q^{60}$, closeness $100\pi$ and class $1$, $y_{\rm p}$ is $(\rho_0,D_1)$-bounded, $\Theta(\omega)$ is moreover realized by $Z^0$ at $\theta_\omega\circ\iota^{\rm fr}$ with the same parameters, and $U(0)=y_0$, $U(j+1)=U(j)\boxplus h_jU(j)$, the $U(j)$ simple with steps in $\mathfrak L^{\rm st}$, and, for $j\le j_0$, $U(j)$ of class $2^{j+1}-1$ and $\|\overline{U(j)}\|\le2^{j/2}|a_0|_G+2^{j+1}\eta_{60}$;
\item the weights satisfy
\[
 \ell'|a_0|_G\le\tfrac12Q^8\lambda J\ \ (0\le\ell'\le L),\qquad |a_0-a_{\rm p}|_G\le\tfrac7{10}Q^2\lambda,\qquad |\theta_\omega|_G\le\tfrac7{10}Q^{14}\lambda ;
\]
\item for the auxiliary system of (2) there is an admissible pair $(q,m)$ such that the displayed inequality of Proposition~\ref{inp:engq} holds for $q$ and $\epsilon_l=mk_l$, and (Cln) and (Mg) of Lemma~\ref{c0:lem:prime} hold.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is the display after \eqref{c0:eq:zstar}, and (4) is Lemma~\ref{c0:lem:prime}.

(3) For a weight $p$ on one index, $G_\kappa$ gives $|p|_G^2=\kappa\sum_{l\ge0}(p^{\ge l})^2$, as $\min(j,j')+1=\sum_{l\ge0}[l\le j][l\le j']$; distinct indices are orthogonal. For $p=p_h(i)$, $p^{\ge l}=h-l+i$ $(l\le h)$ and $p^{\ge l}=0$ $(l>h)$, so
\[
 |p_h(i)|_G^2=\kappa\sum_{l=0}^h(h-l+i)^2\le\kappa(h+1)(h+i)^2,\qquad |p_h(0)|_G^2\le\kappa h^3 .
\]
With $\kappa\le\frac{41}{100}\lambda^2$, $b\le Q$, $h+1\le Q$, $1\le k_l\le Q^{13}+1$ and $(Q^{13}+Q+1)^2\le\frac{101}{100}Q^{26}$ $(Q\ge100)$:
\begin{align*}
 |a_0-a_{\rm p}|_G^2&=\sum_\beta|p_h(0)|_G^2\le\tfrac{41}{100}\lambda^2Q^4,\\
 |\theta_\omega|_G^2&\le\sum_\beta|p_h(k_l)|_G^2\le\tfrac{41}{100}\lambda^2Q^2(Q^{13}+Q+1)^2\le\tfrac{42}{100}\lambda^2Q^{28},\\
 |a_0|_G^2&=\sum_\beta\sum_{i=1}^{k_l}|p_h(i)|_G^2\le\tfrac{41}{100}\lambda^2Q^2(Q^{13}+1)(Q^{13}+Q+1)^2\le\tfrac{42}{100}\lambda^2Q^{41} .
\end{align*}
Hence
\[
 \begin{gathered}
 |a_0-a_{\rm p}|_G\le\frac7{10}Q^2\lambda,\qquad |\theta_\omega|_G\le\frac7{10}Q^{14}\lambda,\\
 \ell'|a_0|_G\le\frac J{Q^{13}}\cdot\frac7{10}Q^{41/2}\lambda\le\frac12Q^8\lambda J.
 \end{gathered}
\]

(2) \emph{The family.} By the construction after the definition of $\Omega$ (before Lemma~\ref{inp:coordsizes}), with $z_*,x_0$ from (1), there are independent random integers $\hat Z_{x,I}$ as in (Fr1), the coordinates with $i\ge1$ depending on a finite set $\mathbf I$ and the others on a finite set $\mathbf I'$ with $\mathbf I\cap\mathbf I'=\varnothing$.

Let $\hat w$ be its coordinate matrix for $\epsilon$; $|\Sigma^{\rm fr}|\le b(Q^{13}+3)\le Q^{15}$. The sizes are $z_x=z_*+iL$ $(x=(\beta,i),\ \epsilon=0,\ i\le Q^{13}+1)$ and $z_x=t^2$ $(x=(\beta,\ast),\ \epsilon=1)$, as in Lemma~\ref{c0:inp:short}.

\emph{The masses.} $\sum_jp_h(i)_j=h+i$, so
\[
 \sum a_0\le Q(Q^{13}+1)(Q^{13}+Q+1),\qquad \sum a_{\rm p}\le\sum a_0+Q^2,\qquad \sum\theta_\omega\le Q(Q^{13}+Q+1),
\]
all $\le Q^{28}$.

\emph{The points.} Lemma~\ref{c0:inp:short} for $\hat Z^{\mathbf I}$ (the indices $(\beta,i)$, $i\ge1$) at the restriction of $a_0$ gives $y_0$; for $\hat Z$ at $a_{\rm p}$ it gives $y_{\rm p}$; for the family $(\hat Z_{(\beta,\ast),I})$ at the restriction of $\theta_\omega$ it gives $\Theta(\omega)$, one for each of the finitely many sets $\{l:\omega_l=\tau_l\}$.

All have error $\eta_{60}=\lambda/Q^{60}$, closeness $100\pi$ and class $1$. Lemma~\ref{c0:lem:restr}, for the inclusions into $\Sigma^{\rm fr}$ and for $\iota^{\rm fr}$ restricted to the indices $(\beta,1)$ (with $\epsilon\circ\iota^{\rm fr}(\beta,1)=1$), gives the realizations of $y_0$ by $\hat Z$ at $a_0$ and of $\Theta(\omega)$ by $\hat Z$ at $\theta_\omega$ and by $Z^0$ at $\theta_\omega\circ\iota^{\rm fr}$; here $a_0$ vanishes on the indices $(\beta,0)$, $(\beta,\ast)$ and $\theta_\omega$ on the chain indices.

\emph{The doubling sequence.} Lemma~\ref{c0:lem:dblseq} for $y=y_0$ gives $h_j$ and $U(j)$ with the class and norm bounds; $y_{\rm p}$ is $(\rho_0,D_1)$-bounded by Lemma~\ref{c0:inp:short}. $U(0)=y_0$ is simple with steps in $\mathfrak L^{\rm st}$, being of class $1$.

If $U(j)$ is, then so is $h_jU(j)$, by (G) of Proposition~\ref{bt:inp:building}, and so is $U(j+1)$ by Lemma~\ref{c0:lem:boxstep}, as $\mathfrak L^{\rm st}$ is a sublattice. The remaining points $\Theta(\omega)$ of (Fr2) are those above.
\end{proof}

In the rational case, (2) and (3) are in \cite[\S16.1]{abcQ} (paragraph ``The independent variables''); the bounds for $|\theta_\omega|_G$ and $|a_0-a_{\rm p}|_G$ are the estimates for $\Theta_\omega-Q^{13}x$ and $w_+-w$ there.

\subsection{Realization and shears}\label{nf:heading102}
We describe how elementary shears act on the realization. We use the notation of \S\ref{nf:heading61}.

\begin{proposition}[Realization calculus in characteristic zero]\label{c0:inp:realcalc}
Assume (E0) of Proposition~\ref{inp:engchar0}, with the parameters and the set $\mathcal S$ of Lemma~\ref{ea:lem:params}, $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD} and reductions as in (vii) before Proposition~\ref{inp:qchar0}.

Let $\Sigma$, $\epsilon$ be as above and $\hat Z=(\hat Z_{x,I})_{x\in\Sigma,I\in\mathcal C}$ independent random integers on $\Omega$, each depending on a finite set, $\hat Z_{x,I}$ uniform on $\{-\lfloor e^{\hat z_{x,I}}\rfloor,\dots,\lfloor e^{\hat z_{x,I}}\rfloor\}$ with sizes $\hat z_{x,I}\ge t^2$, and $|\Sigma\times\mathcal C|\le Q^{60}2^r$.
\begin{enumerate}
\item[(Ex)] On $\mathcal S$ outside $\mu$ there is a reduction of $\hat Z$ with closeness $10\pi$ ((vii) before Proposition~\ref{inp:qchar0}, with $\hat Z$ in place of $Z^0$).
\item[(G)] If $y$ is realized by $\hat Z$ at $a$ with error $e$, closeness $i\pi$ and class $c$, $y'$ at $a'$ with error $e'$, closeness $i'\pi$ and class $c'$, $i,i'\ge10$ and $c+c'\le Q^{59}$, then
\[
 \begin{gathered}
 \bigl|\operatorname{dist}(y,y')-|a-a'|_G\bigr|\le e+e'+1,\qquad \bigl|\langle\bar y,\bar y'\rangle-\langle a,a'\rangle_G\bigr|\le e|a'|_G+e'(|a|_G+2e)+1,\\
 \bigl|\|\bar y\|-|a|_G\bigr|\le e .
 \end{gathered}
\]
\item[(N)] There is a map $\nu$ from the simple filtrations to $X_q$, the point of a filtration (Definition~\ref{bt:def:nu}), such that for simple $x,x',y\in\mathfrak F$, $s\ge0$ and $h\in\mathcal G$
\[
 \begin{gathered}
 \lambda_q(\nu(\bar x))=0,\quad \operatorname{dist}(\nu(s\bar x),o_q)=s\|\bar x\|,\quad \operatorname{dist}(\nu(\bar x),\nu(\bar x'))\le\operatorname{dist}(\bar x,\bar x'),\\
 \nu(h\bar x)=h\,\nu(\bar x),\quad b(y;\nu(\bar x))\ge\langle y,\bar x\rangle .
 \end{gathered}
\]
\item[(IP)] $|\langle a,b\rangle-\langle a,c\rangle|\le\|a\|\operatorname{dist}(b,c)$ for $a,b,c\in\mathfrak F$.
\item[(Geo)] For $n,n'\in X_q$ with $\lambda_q(n)=\lambda_q(n')=0$ and $0\le t\le1$ there is $n_t\in X_q$ with $\lambda_q(n_t)=0$,
\[
 \operatorname{dist}(z,n_t)^2\le(1-t)\operatorname{dist}(z,n)^2+t\operatorname{dist}(z,n')^2-t(1-t)\operatorname{dist}(n,n')^2\quad(z\in X_q),
\]
and $b(y;n_t)\ge(1-t)\,b(y;n)+t\,b(y;n')$ for simple $y\in\mathfrak F^{\rm st}$.
\item[(Bo)] $\lambda_q(o_q)=0$, $h\cdot o_q=o_q$ for $h\in\mathcal G$, and $b(y;o_q)=0$ for simple $y\in\mathfrak F^{\rm st}$.
\item[(BL)] $|b(y;n)-b(y';n)|\le\operatorname{dist}(y,y')\operatorname{dist}(n,o_q)$ for simple $y,y'\in\mathfrak F^{\rm st}$ and $n\in X_q$ with $\lambda_q(n)=0$.
\item[(BD)] For simple $y,z\in\mathfrak F^{\rm st}$ and $n\in X_q$ with $\lambda_q(n)=0$, $b(y;n)+b(z;n)-B_q(y,z)\le b(y\boxplus z;n)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(Ex) is Lemma~\ref{bt:lem:ex}. (N), (Bo) and (BD) are Proposition~\ref{bt:prop:nu}. Given (Ex), (G) is Lemma~\ref{bt:lem:gram}, with $\frac12$, $e'(|a|_G+e)+\frac18$ in place of $1$, $e'(|a|_G+2e)+1$. (IP), (Geo) and (BL) are Proposition~\ref{bt:prop:cat}.
\end{proof}

Proposition~\ref{c0:inp:realcalc} is part of the realization calculus of \cite{AAC} in characteristic zero. (G) is the characteristic zero form of the Gram identity of (R2); in (N), $t\mapsto\nu(t\bar x)$ is a geodesic ray from $o_q$ of speed $\|\bar x\|$, $b(\cdot;\cdot)$ is its Busemann function, and in the finite-dimensional model of \S\ref{bt:sss:model}, $\nu(\bar x)$ is the norm split by a $\Z_q$-basis of $o_q$ containing a basis of each step $(\bar x_{\ge a})_q$, with values the weights; the shear bound of Lemma~\ref{bt:lem:shear} combines the invariance of (R1) under the shear of the star into the chain coordinate $(\beta,k_l)$ with (G).

\begin{lemma}[Exponents]\label{c0:lem:eps}
For an admissible pair, $\tau_lJ\le\epsilon_l\log q\le2J$ $(l\in\iota)$ and $q^{\epsilon_l}\le e^{k_lL}$.
\end{lemma}

\begin{proof}
$\epsilon_l\log q=k_l\ell$ and $L-J/Q^{60}\le\ell\le L$. Using $Q^{13}L=J$, $k_l\le2Q^{13}$, $\tau_l\le1$ and $Q\ge100$,
\[
 k_l\ell\ge(\tau_lQ^{13}+1)L-k_l\frac J{Q^{60}}\ge\tau_lJ+L-\frac{2J}{Q^{47}}\ge\tau_lJ,\qquad k_l\ell\le(\tau_lQ^{13}+2)L\le J+2L\le2J .
\]
Finally $q^{\epsilon_l}=e^{k_l\ell}\le e^{k_lL}$.
\end{proof}

\begin{lemma}[Shears of uniform random integers]\label{c0:lem:shear}
Let $(Z_x)_{x\in A}$ be independent random integers on $\Omega$, depending on a finite set, $Z_x$ uniform on $\{-B_x,\dots,B_x\}$, $B_x=\lfloor e^{z_x}\rfloor$, $z_x\ge0$. Let $\operatorname{top},\operatorname{bot}:\mathcal B\to A$ with $\operatorname{top}$ injective and $\operatorname{top}(\mathcal B)\cap\operatorname{bot}(\mathcal B)=\varnothing$, let $u\ge0$, and let $c_\beta\in\Z$ with $|c_\beta|e^{z_{\operatorname{bot}\beta}}\le e^{z_{\operatorname{top}\beta}-u}$.

Put $Z'_{\operatorname{top}\beta}=Z_{\operatorname{top}\beta}+c_\beta Z_{\operatorname{bot}\beta}$ and $Z'_x=Z_x$ for $x\notin\operatorname{top}(\mathcal B)$. Then there is $g\in\mathcal G$ with $g=1$ if all $c_\beta=0$ and
\[
 \Pr\bigl(\exists x:(g\cdot Z)_x\ne Z'_x\bigr)\le|\mathcal B|\,e^{-u}.
\]
\end{lemma}

\begin{proof}
If all $c_\beta=0$, take $g=1$. Let $D$ be a finite set on which all $Z_x$ depend, $\Omega_D=\prod_{i\in D}\{0,\dots,i_1+1\}$ with the uniform measure, $V_x=\{-B_x,\dots,B_x\}$ and $V=\prod_xV_x$. For $v\in V$ let $\phi(v)_{\operatorname{top}\beta}$ be the representative in $V_{\operatorname{top}\beta}$ of $v_{\operatorname{top}\beta}+c_\beta v_{\operatorname{bot}\beta}$ modulo $2B_{\operatorname{top}\beta}+1$, and $\phi(v)_x=v_x$ for $x\notin\operatorname{top}(\mathcal B)$.

Since the bottom coordinates are unchanged and $\operatorname{top}$ is injective, $\phi$ is a bijection of $V$ with inverse given by $-c_\beta$. The law of $Z=(Z_x)_x$ on $V$ is uniform, so $|Z^{-1}(v)|=|\Omega_D|/|V|$ for every $v$, where $Z$ is regarded as a map $\Omega_D\to V$. Choose bijections $Z^{-1}(v)\to Z^{-1}(\phi(v))$ and let $k$ be the resulting bijection of $\Omega_D$, so $Z\circ k=\phi\circ Z$.

Let $g\in\mathcal G$ act on the factors in $D$ by $k^{-1}$ and trivially on the other factors; it preserves the measure. Then $g\cdot Z=Z\circ g^{-1}=\phi(Z)$, and $\phi(Z)_x\ne Z'_x$ only if $x=\operatorname{top}\beta$ and $Z_{\operatorname{top}\beta}+c_\beta Z_{\operatorname{bot}\beta}\notin V_{\operatorname{top}\beta}$.

As $Z_{\operatorname{top}\beta}$ is uniform and independent of $Z_{\operatorname{bot}\beta}$, $|c_\beta Z_{\operatorname{bot}\beta}|\le|c_\beta|e^{z_{\operatorname{bot}\beta}}$ and $2B+1\ge e^{z}$ for $B=\lfloor e^z\rfloor$,
\[
 \Pr\bigl(Z_{\operatorname{top}\beta}+c_\beta Z_{\operatorname{bot}\beta}\notin V_{\operatorname{top}\beta}\bigr)\le\frac{|c_\beta|e^{z_{\operatorname{bot}\beta}}}{2B_{\operatorname{top}\beta}+1}\le e^{-u}.
\]
Sum over $\beta$.
\end{proof}

\begin{lemma}[(Q5)]\label{c0:lem:Q5}
Let $(q,m)$ be admissible for an auxiliary system. For $c\in\Z^{\iota\times\mathcal C}$ with $|c_{l,I}|\le2q^{\epsilon_l}e^{J/Q^{12}}$ let $g(c)\in\mathcal G$ be the element of Lemma~\ref{c0:lem:shear} for $\hat Z$, $\operatorname{top}(l,h,I)=((l,h),k_l,I)$, $\operatorname{bot}(l,h,I)=((l,h),\ast,\varnothing)$, $c_{(l,h,I)}=c_{l,I}$ and $u=t^2$; for other $c$ put $g(c)=1$.

Let $\hat Z[c]_{((l,h),k_l),I}=\hat Z_{((l,h),k_l),I}+c_{l,I}\hat Z_{((l,h),\ast),\varnothing}$ and $\hat Z[c]_x=\hat Z_x$ for the other indices. Then $g(0)=1$ and, for $|c_{l,I}|\le2q^{\epsilon_l}e^{J/Q^{12}}$,
\[
 \Pr\bigl(\exists(x,I):(g(c)\cdot\hat Z)_{x,I}\ne\hat Z[c]_{x,I}\bigr)\le\pi,\qquad \Pr\bigl(\exists(\alpha,I):(g(c)\cdot Z^0)_{\alpha,I}\ne Z^0[c]_{\alpha,I}\bigr)\le\pi .
\]
In particular (Q5) holds.
\end{lemma}

\begin{proof}
The map top is injective, its image consists of chain indices and bot takes star values. By Lemma~\ref{c0:lem:eps}, $2\le e^{t^2}$ and the condition on $z_*$,
\[
 |c_{l,I}|\,e^{\hat z_{(\beta,\ast),\varnothing}}\le e^{t^2}e^{k_lL+J/Q^{12}}e^{t^2+2x_0r}\le e^{z_*+k_lL-t^2}\le e^{\hat z_{(\beta,k_l),I}-t^2}.
\]
Lemma~\ref{c0:lem:shear} applies with $|\mathcal B|\le b\,2^r\le Q^{60}2^r$, and $Q^{60}2^re^{-t^2}\le\pi$ by Lemma~\ref{inp:randcoords}(2) (with $n\Lambda\ge0$), for the parameters of Lemma~\ref{ea:lem:params}. Here $(g\cdot\hat Z)_x=\hat Z[c]_x$ for all $x$ gives $(g\cdot Z^0)_\alpha=Z^0[c]_\alpha$ for all $\alpha$, as $Z^0=\hat Z\circ\iota^{\rm fr}$ and $\hat Z[c]\circ\iota^{\rm fr}=Z^0[c]$ by (v).
\end{proof}

\begin{lemma}[(Q1)]\label{c0:lem:Q1}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc}. For an admissible pair, $\lambda_q(\Lambda_q)=0$ and $\log q\cdot\operatorname{dist}(\Lambda_q,o_q)\le Q^8\lambda J$.
\end{lemma}

\begin{proof}
$\Lambda_q=\nu(m\bar y_0)$ with $m\bar y_0=\overline{my_0}$, so
\[
 \lambda_q(\Lambda_q)=0,\qquad \log q\cdot\operatorname{dist}(\Lambda_q,o_q)=\ell\|\bar y_0\|.
\]
By (G) for $y=y'=y_0$, $\|\bar y_0\|\le|a_0|_G+\lambda/Q^{60}$. By Proposition~\ref{c0:inp:frame}(3) and $\ell\le L=J/Q^{13}$,
\[
 \ell\|\bar y_0\|\le\ell|a_0|_G+\frac{L\lambda}{Q^{60}}\le\frac12Q^8\lambda J+\frac{\lambda J}{Q^{73}}\le Q^8\lambda J .\qedhere
\]
\end{proof}

\begin{lemma}[Lifting a target weight]\label{c0:lem:rowlift}
Let $(q,m)$ be admissible, $N\ge1$, $s,t:\{\beta\}\to[0,1]$, and $a=\iota^{\rm fr}_*(N\varpi(s,t))$. Then
\[
 |a|_G\le NQ\lambda,\qquad \ell\,\langle a,a_0\rangle_G\ge N\Bigl(\langle\varpi(s,t),z\rangle_\sigma-\frac{2\lambda^2}{Q^{10}}J\Bigr).
\]
\end{lemma}

\begin{proof}
For $\beta=(l,h)$, $a$ equals $Ns_\beta[j=h]$ at $(\beta,k_l)$ and $Nt_\beta[j=h]$ at $(\beta,\ast)$, and vanishes elsewhere; $a_0=p_h(k_l)$ at $(\beta,k_l)$ and $a_0=0$ at $(\beta,\ast)$. Since $G_\kappa((x,j),(x,j'))=\kappa(\min(j,j')+1)$,
\[
 |a|_G^2=N^2\kappa\sum_\beta(h+1)(s_\beta^2+t_\beta^2)\le N^2\cdot\tfrac{41}{100}\lambda^2\cdot Q\cdot Q\cdot2<N^2Q^2\lambda^2,
\]
\[
 \langle a,a_0\rangle_G=N\kappa\sum_\beta s_\beta\Bigl(\sum_{j<h}(j+1)+(h+1)k_l\Bigr)\ge N\kappa\sum_\beta(h+1)s_\beta k_l .
\]
By (vi), $\langle\varpi(s,t),z\rangle_\sigma=\kappa\sum_\beta(h+1)\bigl(s_\beta(z_*+k_lL)+t_\beta t^2\bigr)$. With $\ell\ge L-J/Q^{60}$, $z_*\le2J/Q^{12}$, $t^2\le J/Q^{60}$ and $k_l\le2Q^{13}$,
\[
 \begin{aligned}
 \ell\langle a,a_0\rangle_G-N\langle\varpi(s,t),z\rangle_\sigma&\ge-N\kappa\sum_\beta(h+1)\Bigl(s_\beta z_*+t_\beta t^2+s_\beta k_l\frac J{Q^{60}}\Bigr)\\
 &\ge-N\cdot\tfrac{41}{100}\lambda^2\cdot Q^2\cdot\frac{3J}{Q^{12}}\ge-\frac{2N\lambda^2J}{Q^{10}} .
 \end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[(Q3)]\label{c0:lem:Q3}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc} and (R2), and let $(q,m)$ be admissible. Then (Q3) holds for $\Lambda_q$.
\end{lemma}

\begin{proof}
Let $N$, $s,t$, $y$ be as in (Q3) and $a=\iota^{\rm fr}_*(N\varpi(s,t))$.

\emph{Step 1: $y$ is realized by $\hat Z$ at $a$ with error $N\lambda/Q^{50}$, closeness $10\pi$ and class $Q^{10}$.} Let $E$ be a reduction of $\hat Z$ with closeness $10\pi$. Then $E\circ\iota^{\rm fr}$ is a reduction of $Z^0$ with closeness $10\pi$.

The covectors of $\hat w$ outside $\iota^{\rm fr}$(covectors) carry zero weight, and the remaining covectors of $\hat w$ are the covectors of $w^0$ composed with the coordinate projection $L_0:(E_{x,I})\mapsto(E_{\iota^{\rm fr}\alpha,I})$; by the restriction and the substitution identities of (R2),
\[
 \xi_P(E,\tau(\hat w),a)=\xi_P\bigl(E,\tau(w^0)L_0,N\varpi(s,t)\bigr)=\xi_P\bigl(E\circ\iota^{\rm fr},\tau(w^0),N\varpi(s,t)\bigr),
\]
and $\tau(\hat w)$ is nondegenerate, since its covectors have pairwise disjoint supports and each covector has the entry $\tau(\beta_\varnothing)=1$. Hence the realization of $y$ by $Z^0$ is a realization by $\hat Z$.

\emph{Step 2: Gram form.} By (G) for $y$ and $y_0$ (classes $Q^{10}+1\le Q^{59}$), with $e=N\lambda/Q^{50}$, $e_0=\lambda/Q^{60}$,
\[
 \langle\bar y,\bar y_0\rangle\ge\langle a,a_0\rangle_G-\bigl(e|a_0|_G+e_0(|a|_G+2e)+1\bigr).
\]

\emph{Step 3: Busemann bound.} By (N) for $x=my_0$ and (F1), $\log q\cdot b(y;\Lambda_q)\ge\log q\,\langle y,m\bar y_0\rangle=\ell\langle\bar y,\bar y_0\rangle$.

\emph{Step 4: numerics.} By Lemma~\ref{c0:lem:rowlift}, $\ell\langle a,a_0\rangle_G\ge N(\langle\varpi(s,t),z\rangle_\sigma-2\lambda^2J/Q^{10})$. The error term is bounded using $\ell\le L$, $L|a_0|_G\le\frac12Q^8\lambda J$, $|a|_G\le NQ\lambda$, $L\lambda/Q^{60}=\lambda J/Q^{73}$, $\ell\le J$ and $1\le N$, $Q^{60}\le\lambda$:
\[
 \ell\bigl(e|a_0|_G+e_0(|a|_G+2e)+1\bigr)\le\frac{N\lambda^2J}{2Q^{42}}+\frac{\lambda J}{Q^{73}}(NQ\lambda+2N\lambda)+J\le\frac{3N\lambda^2J}{Q^{42}}\le N\Bigl(\frac{\lambda^2}{Q^9}-\frac{2\lambda^2}{Q^{10}}\Bigr)J .
\]
Combining Steps 2--4, $\log q\cdot b(y;\Lambda_q)\ge N(\langle\varpi(s,t),z\rangle_\sigma-\lambda^2J/Q^9)$.
\end{proof}

\begin{lemma}[(Q6)(b)]\label{c0:lem:Q6b}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc} and of Lemma~\ref{bt:lem:shear}, let $(q,m)$ be admissible, $g(c)$ as in Lemma~\ref{c0:lem:Q5}, and $\omega$ a stage weight with $\omega_l\in\{\tau_l,0\}$. Then $\lambda_q(p(\omega))=0$, and for $c\in\Z^{\iota\times\mathcal C}$ with $|c_{l,I}|\le q^{\epsilon_l}e^{J/Q^{12}}$ and $c_l=0$ whenever $\omega_l\ne\tau_l$,
\[
 \log q\cdot\operatorname{dist}\bigl(g(c)p(\omega),p(\omega)\bigr)\le\frac{\lambda J}{Q^{10}} .
\]
\end{lemma}

\begin{proof}
Put $x=y_0\boxplus\Theta(\omega)$ and $g=g(c)$. As $\operatorname m(m x)=m\operatorname m(x)$, $p(\omega)=\nu(\overline{mx})$ and $\lambda_q(p(\omega))=0$. By (F4), $\operatorname m(gx)=\operatorname m(x)$, so $g\bar x=\overline{gx}$, and $\nu(g\overline{mx})=g\,p(\omega)$ by (N). By Lemma~\ref{c0:lem:Q5}, $g$ satisfies the hypothesis of Lemma~\ref{bt:lem:shear}; by (N) and Lemma~\ref{bt:lem:shear},
\[
 \operatorname{dist}(g\,p(\omega),p(\omega))\le\operatorname{dist}\bigl(m\,\overline{gx},m\,\bar x\bigr)\le m\operatorname{dist}(gx,x)\le\frac{7m\lambda}{Q^{60}},
\]
where $\operatorname{dist}(\bar u,\bar u')^2=\operatorname{dist}(u,u')^2-(\operatorname m(u)-\operatorname m(u'))^2$ and $\operatorname{dist}(su,su')=s\operatorname{dist}(u,u')$ follow from the translation and scaling rules for joint laws after Definition~\ref{bt:def:metric}. Multiplying by $\log q$ and using $\ell\le L$: $\log q\cdot\operatorname{dist}(gp(\omega),p(\omega))\le7L\lambda/Q^{60}=7\lambda J/Q^{73}\le\lambda J/Q^{10}$.
\end{proof}

\begin{lemma}[Composition]\label{c0:lem:compose}
Let $g,g'\in\mathcal G$ realize $\phi,\phi'$ with probabilities $p,p'$ and displacements $\delta,\delta'$ at $n\in X_q$. Then $gg'$ realizes $\phi'\circ\phi$ with probability $p+p'$ and displacement $\delta+\delta'$ at $n$, and $g$ realizes $\phi$ with probability $p$ and displacement $\delta+2\operatorname{dist}(n,n')$ at every $n'\in X_q$.
\end{lemma}

\begin{proof}
The action commutes with $\phi'$: $g\cdot\phi'(\hat Z)=\phi'(\hat Z)\circ g^{-1}=\phi'(g\cdot\hat Z)$. By Lemma~\ref{rp:lem:unif}(2),
\[
 \Pr\bigl(gg'\cdot\hat Z\ne\phi'(\phi(\hat Z))\bigr)\le\Pr\bigl(g\cdot(g'\cdot\hat Z)\ne g\cdot\phi'(\hat Z)\bigr)+\Pr\bigl(\phi'(g\cdot\hat Z)\ne\phi'(\phi(\hat Z))\bigr)\le p'+p .
\]
$\mathcal G$ acts on $X_q$ by isometries ((X4) of Proposition~\ref{bt:inp:building}), so
\[
 \begin{gathered}
 \operatorname{dist}(gg'n,n)\le\operatorname{dist}(gg'n,gn)+\operatorname{dist}(gn,n)\le\delta'+\delta,\\
 \operatorname{dist}(gn',n')\le\operatorname{dist}(gn',gn)+\operatorname{dist}(gn,n)+\operatorname{dist}(n,n').
 \end{gathered}
\]
\end{proof}

\begin{lemma}[The block $\mathbf I$]\label{c0:lem:block}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc} and (Cls) of Proposition~\ref{inp:engchar0}, and let $(q,m)$ be admissible. If $g\in\mathcal G$ and $\Pr(\exists i\ge1,\beta,I:(g\cdot\hat Z)_{(\beta,i),I}\ne\hat Z_{(\beta,i),I})\le\pi$, then $\operatorname{dist}(g\Lambda_q,\Lambda_q)\le3m\lambda/Q^{60}$.
\end{lemma}

\begin{proof}
Let $\hat w^{\mathbf I}$ be the coordinate matrix of $\hat Z^{\mathbf I}$ and $a$ the restriction of $a_0$. By Proposition~\ref{c0:inp:frame}(2), $\operatorname{Rz}(\hat Z^{\mathbf I},\hat w^{\mathbf I},a;\,y_0,\eta_{60},100,1)$. Lemma~\ref{rp:lem:calc}(2) with $\phi=\mathrm{id}$, $i=99$, $i'=1$ gives $\operatorname{Rz}(\hat Z^{\mathbf I},\hat w^{\mathbf I},a;\,g\cdot y_0,\eta_{60},99,1)$. By (G) with $a=a'$, and $\eta_{60}\ge1$,
\[
 \operatorname{dist}(gy_0,y_0)\le2\eta_{60}+1\le3\eta_{60} .
\]
By (F4), $\operatorname m(gy_0)=\operatorname m(y_0)$, so $g\,m\bar y_0=\overline{m\,gy_0}$; by (N) and the rules for joint laws after Definition~\ref{bt:def:metric},
\[
 \operatorname{dist}(g\Lambda_q,\Lambda_q)=\operatorname{dist}\bigl(\nu(\overline{m\,gy_0}),\nu(\overline{m\,y_0})\bigr)\le m\operatorname{dist}(gy_0,y_0)\le3m\eta_{60} .\qedhere
\]
\end{proof}

\begin{lemma}[Scaling]\label{c0:lem:scale}
Under the hypotheses of Lemma~\ref{c0:lem:block}, some $S\in\mathcal G$ realizes $D_{q^m}$ with probability $\pi/4$ and displacement $2mQ^2\lambda$ at $\Lambda_q$.
\end{lemma}

\begin{proof}
\emph{Factorization.} Fix $\beta$ and put $T_0=\mathrm{id}$, $T_{i+1}=S^u_{\beta,i}\circ T_i$ $(0\le i<k_l)$. We show by induction on $i\le k_l$ that
\[
 T_i(v)_{(\beta,j)}=\sum_{k=0}^ju^{j-k}v_{(\beta,k)}\quad(0\le j\le i),\qquad T_i(v)_x=v_x\quad\text{for all other coordinates }x.
\]
For $i=0$ both sides are $v$. If it holds for $i<k_l$, then $S^u_{\beta,i}$ changes only the coordinate $(\beta,i+1)$, and
\[
 T_{i+1}(v)_{(\beta,i+1)}=v_{(\beta,i+1)}+u\,T_i(v)_{(\beta,i)}=v_{(\beta,i+1)}+\sum_{k=0}^iu^{i+1-k}v_{(\beta,k)}=\sum_{k=0}^{i+1}u^{i+1-k}v_{(\beta,k)} .
\]
For $i=k_l$ this is the action of $D_u$ on the coordinates $(\beta,j)$, $0\le j\le k_l$, the others being fixed. The map $T_{k_l}$ for $\beta$ reads and changes only these coordinates, so the maps for distinct $\beta$ commute and
\[
 D_u=\prod_\beta\bigl(S^u_{\beta,k_l-1}\circ\dots\circ S^u_{\beta,0}\bigr).
\] The number of factors is $\sum_\beta k_l\le Q(Q^{13}+2)\le Q^{15}$.

\emph{Realization.} By (St) and Lemma~\ref{c0:lem:compose}, some $S$ realizes $D_{q^m}$ with probability $Q^{15}\pi/Q^{20}\le\pi/4$ and displacement $Q^{15}m\lambda/Q^{59}=m\eta_{44}$ at $p_{\rm p}=\nu(m\bar y_{\rm p})$, hence displacement $m\eta_{44}+2\operatorname{dist}(p_{\rm p},\Lambda_q)$ at $\Lambda_q$. By (N), (G) for $y_{\rm p},y_0$ (classes $1$, closeness $100\pi$) and Proposition~\ref{c0:inp:frame}(3),
\[
 \operatorname{dist}(p_{\rm p},\Lambda_q)\le m\operatorname{dist}(y_{\rm p},y_0)\le m\bigl(|a_{\rm p}-a_0|_G+2\eta_{60}+1\bigr)\le m\bigl(\tfrac7{10}Q^2\lambda+3\eta_{60}\bigr).
\]
Finally $m\eta_{44}+2m(\frac7{10}Q^2\lambda+3\eta_{60})\le2mQ^2\lambda$.
\end{proof}

\begin{lemma}[(Q4)]\label{c0:lem:Q4}
Under the hypotheses of Lemma~\ref{c0:lem:block}, (Q4) holds for $\Lambda_q$ and $\epsilon_l=mk_l$.
\end{lemma}

\begin{proof}
Let $c_{l,I}=q^{\epsilon_l}y_{l,I}$ with $y_{l,I}\in\Z$ and $|y_{l,I}|\le e^{J/Q^{12}}$.

\emph{The shear $W$.} Apply Lemma~\ref{c0:lem:shear} to the family of the coordinates $((\beta,0),I)$ and $((\beta,\ast),I)$, all depending on $\mathbf I'$, with $\operatorname{top}(\beta,I)=((\beta,0),I)$, $\operatorname{bot}(\beta,I)=((\beta,\ast),\varnothing)$, coefficients $y_{l,I}$ and $u=t^2$. The hypothesis holds by Proposition~\ref{c0:inp:frame}(1):
\[
 |y_{l,I}|\,e^{t^2+2x_0r}\le e^{J/Q^{12}+t^2+2x_0r}\le e^{z_*-t^2}\le e^{\hat z_{(\beta,0),I}-t^2}.
\]
Taking in its proof $D\subseteq\mathbf I'$, we get $W\in\mathcal G$ acting only on the factors in $\mathbf I'$, with $W\cdot\hat Z_{x,I}=\hat Z_{x,I}$ for $x=(\beta,i)$, $i\ge1$, and $\Pr(W\cdot\hat Z\ne W_y(\hat Z))\le Q2^re^{-t^2}\le Q^{-59}\pi\le\pi/4$ (Lemma~\ref{inp:randcoords}(2), $n\Lambda\ge0$), where $W_y$ is the integer matrix with $(W_yv)_{(\beta,0),I}=v_{(\beta,0),I}+y_{l,I}v_{(\beta,\ast),\varnothing}$ and $(W_yv)_{x,I}=v_{x,I}$ otherwise; we write $W_y(v)_{(\beta,0)}=v_{(\beta,0)}+y_lv_{(\beta,\ast)}$.

By Lemma~\ref{c0:lem:block}, $\operatorname{dist}(W\Lambda_q,\Lambda_q)\le3m\eta_{60}$.

\emph{The identity.} Let $u=q^m$, so $u^{k_l}y_l=c_l$. Since $W_y$ changes only the coordinates $(\beta,0)$, by $y_lv_{(\beta,\ast)}$, and $D_u$ fixes $(\beta,\ast)$,
\[
 D_u(W_yv)_{(\beta,k_l)}=D_u(v)_{(\beta,k_l)}+u^{k_l}y_lv_{(\beta,\ast)},\qquad D_u(W_yv)_{(\beta,\ast)}=v_{(\beta,\ast)} ;
\]
as $Z^0=\hat Z\circ\iota^{\rm fr}$ and $\iota^{\rm fr}(\beta,0)=(\beta,k_l)$, $\iota^{\rm fr}(\beta,1)=(\beta,\ast)$, this reads $D_u(W_y\hat Z)\circ\iota^{\rm fr}=(D_u(\hat Z)\circ\iota^{\rm fr})[c]$, with the twist of (v).

\emph{Conjugation.} Let $S$ be as in Lemma~\ref{c0:lem:scale} and $h=S^{-1}WS$. By Lemma~\ref{rp:lem:unif}(2), the commutation of the action with $D_u$, $W_y$, the twist and $\circ\,\iota^{\rm fr}$, and the identity, the following hold, each outside a set of probability at most $\pi/4$:
\[
 \begin{gathered}
 WS\cdot Z^0=W\cdot(D_u\hat Z)\circ\iota^{\rm fr}=D_u(W\cdot\hat Z)\circ\iota^{\rm fr},\quad D_u(W\cdot\hat Z)\circ\iota^{\rm fr}=(D_u\hat Z\circ\iota^{\rm fr})[c],\\
 (D_u\hat Z\circ\iota^{\rm fr})[c]=(S\cdot Z^0)[c]=S\cdot Z^0[c] .
 \end{gathered}
\]
Hence
\[
 \Pr(h\cdot Z^0\ne Z^0[c])=\Pr(WS\cdot Z^0\ne S\cdot Z^0[c])\le\frac34\pi\le\pi.
\]
As $\mathcal G$ acts by isometries,
\[
 \operatorname{dist}(h\Lambda_q,\Lambda_q)=\operatorname{dist}(WS\Lambda_q,S\Lambda_q)\le2\operatorname{dist}(S\Lambda_q,\Lambda_q)+\operatorname{dist}(W\Lambda_q,\Lambda_q)\le m\bigl(4Q^2\lambda+3\eta_{60}\bigr),
\]
and with $m\log q\le L=J/Q^{13}$,
\[
 \log q\cdot\operatorname{dist}(h\Lambda_q,\Lambda_q)\le(4\eta_{11}+3\eta_{73})J\le\eta_{10}J.
\]
\end{proof}

For simple $x,\Theta\in\mathfrak F$ put
\[
 \delta_q(\Theta,x)=b\bigl(\Theta;\nu(\bar x)\bigr)-\langle\bar x,\bar\Theta\rangle\ \ge0,
\]
the inequality being (N). For simple $x,y$, $x+y$ is simple, $\operatorname m(x+y)=\operatorname m(x)+\operatorname m(y)$ (Lemma~\ref{c0:lem:boxstep}) and $\overline{x\boxplus y}=\bar x\boxplus\bar y$, $\overline{ty}=t\bar y$ $(t\ge0)$. If $\lambda_q(n)=0$, then $b(y;n)=b(\bar y;n)$ by Lemma~\ref{bt:lem:bprops}(2); and $\langle y,\bar x\rangle=\langle\bar y,\bar x\rangle$, since $\nu_{y,\bar x}$ is the image of $\nu_{\bar y,\bar x}$ under $(u,v)\mapsto(u+\operatorname m(y),v)$ and $\int v\,d\operatorname{law}(\bar x)=0$.

\subsection{Changes of base point}\label{nf:heading103}
We compare the realizations obtained from two choices of base point. We use the notation of \S\ref{nf:heading102}.

\begin{lemma}[Change of base point]\label{c0:lem:cbp}
Assume the hypotheses of Proposition~\ref{c0:inp:realcalc}. For simple $x,\Theta\in\mathfrak F$ and simple $T\in\mathfrak F^{\rm st}$,
\[
 b\bigl(T;\nu(\overline{x\boxplus\Theta})\bigr)\ge b\bigl(T;\nu(\bar x)\bigr)+\langle\bar T,\bar\Theta\rangle-\|\bar T\|\sqrt{2\delta_q(\Theta,x)} .
\]
\end{lemma}

\begin{proof}
Replacing $x,\Theta,T$ by $\bar x,\bar\Theta,\bar T$ changes neither side, so let them have mean $0$. Put
\[
 r=\|\Theta\|,\qquad c=\delta_q(\Theta,x),\qquad p_0=\nu(x),\qquad p_1=\nu(x\boxplus\Theta).
\]
By (N), ($\Phi$2) and Lemma~\ref{rp:lem:inner}(2),(1),
\begin{equation}\label{c0:eq:p01}
 \operatorname{dist}(p_1,p_0)\le\operatorname{dist}(x\boxplus\Theta,x\boxplus0)\le r .
\end{equation}
If $r=0$, then $p_1=p_0$ and $|\langle T,\Theta\rangle|\le\|T\|\,r=0$ (Cauchy--Schwarz in $L^2(\nu_{T,\Theta})$, Lemma~\ref{rp:lem:metric}(5)), which gives the claim. Let $r>0$ and let $N\ge1$ be an integer with $c\le Nr^2$. Put $p_N=\nu(x\boxplus N\Theta)$, $K=b(T;p_0)-\langle T,x\rangle$, and let $n_t$ be the point of (Geo) for $(p_0,p_N)$ and $t=1/N$. By (N), ($\Phi$2) and Lemma~\ref{rp:lem:inner}(1),
\[
 a:=\operatorname{dist}(p_1,p_0)\le r,\qquad b':=\operatorname{dist}(p_1,p_N)\le\operatorname{dist}(\Theta,N\Theta)=(N-1)r .
\]
By (N) and Lemma~\ref{rp:lem:inner}(3),(1), for $z\in\{\Theta,T\}$,
\begin{equation}\label{c0:eq:bN}
 b(z;p_N)\ge\langle z,x\boxplus N\Theta\rangle\ge\langle z,x\rangle+N\langle z,\Theta\rangle .
\end{equation}
For $z=\Theta$, with the Lipschitz bound of Lemma~\ref{bt:lem:bprops}(4),
\[
 Nr^2-c=\langle x,\Theta\rangle+Nr^2-b(\Theta;p_0)\le b(\Theta;p_N)-b(\Theta;p_0)\le r\,D,\qquad D:=\operatorname{dist}(p_0,p_N),
\]
so $D\ge Nr-c/r\ge0$ and $D^2\ge N^2r^2-2Nc$. By (Geo) with $z=p_1$, $d:=\operatorname{dist}(p_1,n_t)$ satisfies
\[
 d^2\le\Bigl(1-\frac1N\Bigr)a^2+\frac1Nb'^2-\frac{N-1}{N^2}D^2\le\frac{N-1}N\bigl(r^2+(N-1)r^2-Nr^2\bigr)+\frac{2(N-1)}Nc\le2c .
\]
By (Geo) and \eqref{c0:eq:bN} for $z=T$,
\[
 b(T;n_t)\ge\Bigl(1-\frac1N\Bigr)b(T;p_0)+\frac1N\bigl(\langle T,x\rangle+N\langle T,\Theta\rangle\bigr)=b(T;p_0)+\langle T,\Theta\rangle-\frac KN ,
\]
and by Lemma~\ref{bt:lem:bprops}(4), $b(T;p_1)\ge b(T;n_t)-\|T\|d\ge b(T;p_0)+\langle T,\Theta\rangle-\|T\|\sqrt{2c}-K/N$. Let $N\to\infty$.
\end{proof}

\begin{lemma}[Defect at a scaled point]\label{c0:lem:cross}
Assume the hypotheses of Proposition~\ref{c0:inp:realcalc}. For simple $w,\Theta\in\mathfrak F^{\rm st}$, an integer $N\ge1$ and $m\ge0$,
\[
 \delta_q(m\Theta,mw)\le m\Bigl(B_q(Nw,\Theta)+\frac{m\|\bar\Theta\|^2}{2N}\Bigr).
\]
\end{lemma}

\begin{proof}
Put $n=\nu(m\bar w)$, $W=\|\bar w\|$, $T=\|\bar\Theta\|$, $I=\langle\bar w,\bar\Theta\rangle$ and $B=\|\overline{Nw\boxplus\Theta}\|$. Then $\lambda_q(n)=0$ and $\operatorname{dist}(n,o_q)=mW$ by (N). By (BD), (N), Lemma~\ref{rp:lem:inner}(1) and, for the last term, Lemma~\ref{bt:lem:bprops}(4) with (Bo),
\[
 \begin{gathered}
 b(\Theta;n)\le B_q(Nw,\Theta)+b(Nw\boxplus\Theta;n)-b(Nw;n),\\
 b(Nw;n)\ge\langle N\bar w,m\bar w\rangle=NmW^2,\qquad b(Nw\boxplus\Theta;n)\le B\,mW .
 \end{gathered}
\]
By Lemma~\ref{rp:lem:inner}(3),(1), $B^2=(NW)^2+T^2+2NI$, hence $NWB\le N^2W^2+NI+\frac12T^2$ (expand $(NW-B)^2\ge0$), i.e.\ $WB\le NW^2+I+T^2/(2N)$. By Lemma~\ref{bt:lem:bprops}(2), $b(m\Theta;n)=m\,b(\Theta;n)$, and $\langle m\bar w,m\bar\Theta\rangle=m^2I$; so
\[
 \delta_q(m\Theta,mw)=m\,b(\Theta;n)-m^2I\le m B_q(Nw,\Theta)+m^2\bigl(WB-NW^2-I\bigr)\le m\Bigl(B_q(Nw,\Theta)+\frac{mT^2}{2N}\Bigr).\qedhere
\]
\end{proof}

\begin{lemma}[Change of base point at $q$]\label{c0:lem:bp}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc}, and let $(q,m)$ be the pair of Proposition~\ref{c0:inp:frame}(4). For the stage weight $\omega=\omega_r$ of a stage $r$ and every simple $v\in\mathfrak F^{\rm st}$,
\[
 b\bigl(v;p(\omega)\bigr)\ge b(v;\Lambda_q)+m\bigl\langle\bar v,\overline{\Theta(\omega)}\bigr\rangle-m\|\bar v\|\Bigl(\frac2{Q^{30}}+\frac{\|\overline{\Theta(\omega)}\|}{Q^{12}}\Bigr).
\]
\end{lemma}

\begin{proof}
Put $\Theta=\Theta(\omega)$. As $m(y_0\boxplus\Theta)=my_0\boxplus m\Theta$ (Lemma~\ref{c0:lem:boxstep} and the scaling in Lemma~\ref{rp:lem:coupling}), $\overline{m(y_0\boxplus\Theta)}=m\bar y_0\boxplus m\bar\Theta$, and Lemma~\ref{c0:lem:cbp} for $(x,\Theta,T)=(my_0,m\Theta,v)$ gives $b(v;p(\omega))\ge b(v;\Lambda_q)+m\langle\bar v,\bar\Theta\rangle-\|\bar v\|\sqrt{2\delta_q(m\Theta,my_0)}$.

By Lemma~\ref{c0:lem:cross} with $N=Q^{24}$ and (Cln) of Proposition~\ref{c0:inp:frame}(4) for $\omega=\omega_r$,
\[
 2\delta_q(m\Theta,my_0)\le\frac{2m}{Q^{60}}+\frac{m^2\|\bar\Theta\|^2}{Q^{24}}\le\Bigl(\frac{2m}{Q^{30}}+\frac{m\|\bar\Theta\|}{Q^{12}}\Bigr)^2,
\]
using $m\ge1$.
\end{proof}

\begin{lemma}[(Q6)(a)]\label{c0:lem:Q6a}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc} and (Cls) of Proposition~\ref{inp:engchar0}, and let $(q,m)$ be the admissible pair of Proposition~\ref{c0:inp:frame}(4). Then (Q6)(a) holds with $p_r=p(\omega_r)$.
\end{lemma}

\begin{proof}
Let $\omega=\omega_r$, $\Theta=\Theta(\omega)$, and let $x$ be realized by $Z^0$ at $\varpi=\varpi(0,\omega)$ with error $\eta_{50}$, closeness $10\pi$ and class $Q^{10}$. Write $\theta=\theta_\omega\circ\iota^{\rm fr}$; as $\iota^{\rm fr}$ is injective and $G_\kappa$ is diagonal in the covectors, $|\theta|_G=|\theta_\omega|_G$.

\emph{Step 1: norms.} $\theta$ and $\varpi$ are supported on the covectors $(\beta,1)$, with $\varpi_{(\beta,1),j}=\omega_l[j=h]$. By (G) for $x,x$ and for $\Theta,\Theta$ (Proposition~\ref{c0:inp:frame}(2)) and Proposition~\ref{c0:inp:frame}(3),
\[
 \|\bar x\|\le|\varpi|_G+\eta_{50}=\Bigl(\kappa\sum_\beta(h+1)\omega_l^2\Bigr)^{1/2}+\eta_{50}\le Q\lambda,\qquad \|\bar\Theta\|\le|\theta_\omega|_G+\eta_{60}\le\tfrac8{10}Q^{14}\lambda .
\]

\emph{Step 2: $\Theta$ and $Q^{13}x$.} By Lemma~\ref{rp:lem:calc}(5), $Q^{13}\cdot x$ is realized by $Z^0$ at $Q^{13}\varpi$ with error $\eta_{37}$, closeness $10\pi$ and class $(Q^{13}+1)Q^{10}$, and $(Q^{13}+1)Q^{10}+1\le Q^{59}$. Put $d=\theta-Q^{13}\varpi$. If $\omega_l=\tau_l$, then $d_{(\beta,1),j}=[j<h]+(k_l-Q^{13}\tau_l)[j=h]\in[0,2]$; if $\omega_l=0\ne\tau_l$, then $d_{(\beta,1),\cdot}=0$. Hence $\sum_jd_{(\beta,1),j}\le h+2\le Q+1$ and
\[
 |d|_G^2=\kappa\sum_\beta\sum_{j,j'}d_{(\beta,1),j}d_{(\beta,1),j'}(\min(j,j')+1)\le\kappa\sum_\beta(h+1)(Q+1)^2\le\tfrac{41}{100}\lambda^2Q^2(Q+1)^2\le\tfrac12Q^4\lambda^2 .
\]
By (G),
\[
 \operatorname{dist}(\Theta,Q^{13}x)\le|d|_G+\eta_{60}+\eta_{37}+1\le\frac8{10}Q^2\lambda.
\]
By the rules for joint laws after Definition~\ref{bt:def:metric}, $\operatorname{dist}(\bar u,\bar u')\le\operatorname{dist}(u,u')$, so $\operatorname{dist}(\bar\Theta,Q^{13}\bar x)\le\frac8{10}Q^2\lambda$.

\emph{Step 3: the distance.} By Lemma~\ref{rp:lem:sum}(1),(3) for the simple filtrations $y_0,\Theta$, the steps of $y_0\boxplus\Theta=y_0+\Theta$ (Lemma~\ref{c0:lem:boxstep}) and of $y_0$ satisfy $\lambda((y_0+\Theta)_{\ge c}\wedge(y_0)_{\ge b})=\nu_{y_0,\Theta}(\{u+v\ge c,\ u\ge b\})$, so the joint law of $(y_0+\Theta,y_0)$ is the image of $\nu_{y_0,\Theta}$ under $(u,v)\mapsto(u+v,u)$ and $\operatorname{dist}(y_0+\Theta,y_0)=\|\Theta\|$; after centering, $\operatorname{dist}(\overline{y_0\boxplus\Theta},\bar y_0)=\|\bar\Theta\|$. By (N), with $\ell\le L$, $LQ^{13}=J$ and Steps 1, 2,
\[
 \log q\cdot\operatorname{dist}(p(\omega),\Lambda_q)\le\ell\|\bar\Theta\|\le L\bigl(Q^{13}\|\bar x\|+\operatorname{dist}(\bar\Theta,Q^{13}\bar x)\bigr)\le J\|\bar x\|+\tfrac8{10}\eta_{11}J\le J\bigl(\|\bar x\|+\eta_{10}\bigr).
\]

\emph{Step 4: the Busemann bound.} Let $v\in\mathfrak F^{\rm st}$ be simple. By Lemma~\ref{c0:lem:bp}, multiplied by $\log q$, and Step 1,
\[
 \log q\cdot b(v;p(\omega))\ge\log q\cdot b(v;\Lambda_q)+\ell\langle\bar v,\bar\Theta\rangle-\ell\|\bar v\|\Bigl(\frac2{Q^{30}}+\tfrac8{10}Q^2\lambda\Bigr).
\]
By (IP) and Step 2, $\langle\bar v,\bar\Theta\rangle\ge Q^{13}\langle\bar v,\bar x\rangle-\frac8{10}Q^2\lambda\|\bar v\|$. Since $L-J/Q^{60}\le\ell\le L$, $|\ell Q^{13}-J|\le J/Q^{47}$, and by \eqref{bt:eq:polar} and Step 1, $\ell Q^{13}\langle\bar v,\bar x\rangle\ge J\langle\bar v,\bar x\rangle-\frac J{Q^{47}}Q\lambda\|\bar v\|$. With $\ell\le L$, $2L/Q^{30}=2J/Q^{43}\le\eta_{11}J$ and $LQ^2\lambda=\eta_{11}J$,
\[
 \log q\cdot b(v;p(\omega))\ge\log q\cdot b(v;\Lambda_q)+J\langle\bar v,\bar x\rangle-\bigl(\eta_{11}+\tfrac{16}{10}\eta_{11}+\eta_{46}\bigr)J\|\bar v\|\ge\log q\cdot b(v;\Lambda_q)+J\langle\bar v,\bar x\rangle-\eta_{10}J\|\bar v\| .\qedhere
\]
\end{proof}

From here to Lemma~\ref{c0:lem:Q2}, $(q,m)$ is the admissible pair of Proposition~\ref{c0:inp:frame}(4), so that (Cln) and (Mg) of Lemma~\ref{c0:lem:prime} hold. For simple $y\in\mathfrak F$ with steps in $\mathfrak L^{\rm st}$ put
\[
 \Phi^\sharp(y)=\log q\cdot b(y;\Lambda_q)-\deg y=-\tilde\Phi_{\Lambda_q}(y),
\]
the left side of (Q2). Let $\Omega_{\mathbf I}\subset\N^2$ be the finite set of factors of $\Omega$ on which $\hat Z^{\mathbf I}$ depends, and
\[
 \mathcal G_{\mathbf I}=\{g\in\mathcal G:\ \omega_i(g\omega)=\omega_i(\omega)\ \text{for all}\ i\in\Omega_{\mathbf I}\};
\]
then $(g\cdot\hat Z)_{(\beta,i),I}=\hat Z_{(\beta,i),I}$ for $g\in\mathcal G_{\mathbf I}$ and $i\ge1$.

\begin{lemma}[Invariance under $\mathcal G_{\mathbf I}$]\label{c0:lem:inv}
Under the hypotheses of Lemma~\ref{c0:lem:block}, for $g\in\mathcal G_{\mathbf I}$ and simple $y\in\mathfrak F^{\rm st}$, $\Phi^\sharp(gy)\ge\Phi^\sharp(y)-3\eta_{73}J\|\bar y\|$.
\end{lemma}

\begin{proof}
By Lemma~\ref{bt:lem:bprops}(5), $\deg gy=\deg y$ and $b(gy;\Lambda_q)=b(y;g^{-1}\Lambda_q)$, and $\lambda_q(g^{-1}\Lambda_q)=\lambda_q(\Lambda_q)=0$ by (X4). As $g^{-1}\in\mathcal G_{\mathbf I}$, Lemma~\ref{c0:lem:block} gives $\operatorname{dist}(g^{-1}\Lambda_q,\Lambda_q)\le3m\eta_{60}$, and by Lemma~\ref{bt:lem:bprops}(4) and $\ell\le L$,
\[
 \Phi^\sharp(gy)-\Phi^\sharp(y)=\log q\bigl(b(y;g^{-1}\Lambda_q)-b(y;\Lambda_q)\bigr)\ge-3\ell\eta_{60}\|\bar y\|\ge-3\eta_{73}J\|\bar y\| .\qedhere
\]
\end{proof}

With $\Omega_{\mathbf I}$ and $\mathcal G_{\mathbf I}$ as above, (H1) of Proposition~\ref{c0:prop:model} is used below with $\Omega'=\Omega_{\mathbf I}$. A random variable $V$ on $\Omega$ is \emph{free from $\mathbf I$} if it depends on a finite set and is independent of $(\omega_i)_{i\in\Omega_{\mathbf I}}$. Two random variables $V,V'$ (with values in countable sets) are \emph{independent} if $\Pr(V=v,V'=v')=\Pr(V=v)\Pr(V'=v')$ for all $v,v'$; $g\cdot V$ has the law of $V$ for $g\in\mathcal G$.

\subsection{Doubling and transfer}\label{nf:heading104}
We introduce the relative approximation used to pass from doubling to transfer. We use the notation of \S\ref{c0:sss:res}.

\begin{definition}\label{c0:def:relapprox}
For $y\in\mathfrak F$ and $\delta,e,m\ge0$, $y$ has a \emph{relative approximation} $\mathrm R(y,\delta,e,m)$ if on $\mathcal S$ outside $m$ there are a random variable $V$ free from $\mathbf I$ and a point $x$ of the space of filtrations at $(P,\tau)$ with
\begin{enumerate}
\item[(a)] $h\cdot x=x$ for all $h\in\mathcal G$ with $h\cdot V=V$;
\item[(b)] $\operatorname{dist}(x,g\cdot x)\le\delta$ for all $g\in\mathcal G$ such that $g\cdot V$ and $V$ are independent;
\item[(c)] $\operatorname{dist}(y_P,x)\le e$.
\end{enumerate}
\end{definition}

The homogeneity properties (H0)--(H2) of $(\Omega,\mathcal G)$ are proved in Proposition~\ref{c0:prop:model} and Lemma~\ref{md:lem:hom}.

\begin{lemma}[Independent copies]\label{c0:lem:copies}
Assume (H0)--(H2) of Proposition~\ref{c0:prop:model}. Let $V$ depend on a finite set $U$.
\begin{enumerate}
\item For finite $U'$ there is $g\in\mathcal G$ such that $g\cdot V$ depends on a set disjoint from $U\cup U'$.
\item If $V$ is free from $\mathbf I$ and $g$ is as in (H1) for $(\Omega',U,U')=(\Omega_{\mathbf I},U,\varnothing)$, then $g\in\mathcal G_{\mathbf I}$, $g\cdot V$ and $V$ are independent, and $(g\cdot V,V)$ is free from $\mathbf I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose a bijection $\sigma$ of $U$ onto a set $K$ of factors with the same first indices, disjoint from $U\cup U'$ (possible since every size occurs infinitely often); by (H2) for the families $((\omega_i)_{i\in U})$ and $((\omega_{\sigma(i)})_{i\in U})$, which have the same law, there is $g\in\mathcal G$ with $g\cdot\omega_i=\omega_{\sigma(i)}$ $(i\in U)$, and then $g\cdot V$ depends on $K$.

(2) $g\in\mathcal G_{\mathbf I}$ by (H1). Write $\omega=(s,u,k,r)$ with $s=\omega|_{U\cap\Omega_{\mathbf I}}$, $u=\omega|_{U\setminus\Omega_{\mathbf I}}$, $k=\omega|_K$, $r$ the other coordinates, and $V=f(s,u)$, $g\cdot V=f(s,k)$, where $u$ and $k$ are uniform with the same law. For Borel sets $A,B$ and $C\subseteq\prod_{i\in\Omega_{\mathbf I}}\{0,\dots,i_1+1\}$, by Fubini's theorem and the independence of $s,u,k$ and of the coordinates of $\Omega_{\mathbf I}\setminus U$,
\[
 \Pr\bigl(V\in A,\ g\cdot V\in B,\ \omega|_{\Omega_{\mathbf I}}\in C\bigr)=\mathbb E\bigl[\mathbf 1_C(\omega|_{\Omega_{\mathbf I}})\,\phi_A(s)\phi_B(s)\bigr],\qquad \phi_A(s)=\Pr\bigl(f(s,u)\in A\bigr).
\]
As $V$ is independent of $\omega|_{\Omega_{\mathbf I}}$, $\phi_A(s)=\Pr(V\in A)$ for almost every $s$; so the left side is $\Pr(V\in A)\Pr(V\in B)\Pr(\omega|_{\Omega_{\mathbf I}}\in C)$.
\end{proof}

\begin{lemma}[Doubling of a fixed point]\label{c0:lem:fixdouble}
Assume (H0)--(H2) of Proposition~\ref{c0:prop:model}. Let $(P,\tau)\in\mathcal S$, let $V$ depend on a finite set, and let $x$ be a point of the space of filtrations at $(P,\tau)$ satisfying (a) and (b) of Definition~\ref{c0:def:relapprox} with $\delta\ge0$. Then:
\begin{enumerate}
\item $\operatorname{dist}(x,h\cdot x)\le2\delta$ for all $h\in\mathcal G$;
\item if $g\cdot V$ and $V$ are independent, $V'=(g\cdot V,V)$, $x'=x\boxplus g\cdot x$, and $g'\cdot V'$ and $V'$ are independent, then $h\cdot x'=x'$ whenever $h\cdot V'=V'$, and $\operatorname{dist}(x',g'\cdot x')\le\sqrt2\,\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
By (H0) and Lemma~\ref{rp:lem:inner}(6), $\mathcal G$ acts on the space of filtrations at $(P,\tau)$ by isometries commuting with $\boxplus$. By (a) applied to $b^{-1}a$, $a\cdot V=b\cdot V$ implies $a\cdot x=b\cdot x$; by (b) applied to $b^{-1}a$, if $a\cdot V$ and $b\cdot V$ are independent then $\operatorname{dist}(a\cdot x,b\cdot x)\le\delta$, since $b^{-1}$ preserves the joint law of a pair.

(1) By Lemma~\ref{c0:lem:copies}(1) there is $g$ with $g\cdot V$ independent of $V$ and of $h\cdot V$. Then
\[
 \operatorname{dist}(x,h\cdot x)\le\operatorname{dist}(x,g\cdot x)+\operatorname{dist}(g\cdot x,h\cdot x)\le2\delta.
\]

(2) If $h\cdot V'=V'$, then $h\cdot V=V$ and $(g^{-1}hg)\cdot V=V$, so
\[
 h\cdot x=x,\qquad h\cdot(g\cdot x)=g\cdot x,\qquad h\cdot x'=x'.
\]
The variables $V_1=g'g\cdot V$, $V_2=g'\cdot V$, $V_3=g\cdot V$, $V_4=V$ are independent with the law of $V$, since $(V_1,V_2)=g'\cdot V'$ and $(V_3,V_4)=V'$ are independent and each pair is independent.

Hence $(V_1,V_2,V_3,V_4)$ and $(V_1,V_4,V_3,V_2)$ have the same joint law, and by (H2) there is $\gamma\in\mathcal G$ with $\gamma\cdot V_1=V_1$, $\gamma\cdot V_2=V_4$, $\gamma\cdot V_3=V_3$, $\gamma\cdot V_4=V_2$. Thus
\[
 \gamma g'g\cdot x=g'g\cdot x,\qquad \gamma g'\cdot x=x,\qquad \gamma g\cdot x=g\cdot x,\qquad \gamma\cdot x=g'\cdot x .
\]
Put
\[
 \begin{gathered}
 z_1=x\boxplus g\cdot x=x',\qquad z_2=g'\cdot x\boxplus g\cdot x,\qquad z_3=x\boxplus g'g\cdot x,\\
 z_4=g'\cdot x\boxplus g'g\cdot x=g'\cdot x'.
 \end{gathered}
\]
Then $\gamma\cdot z_2=z_1$ and $\gamma\cdot z_3=z_4$, so $\operatorname{dist}(z_2,z_3)=\operatorname{dist}(z_1,z_4)$. By ($\Phi$2) and the first paragraph, $\operatorname{dist}(z_1,z_2)$, $\operatorname{dist}(z_3,z_4)\le\operatorname{dist}(x,g'\cdot x)\le\delta$ and $\operatorname{dist}(z_1,z_3)$,
\[
 \operatorname{dist}(z_2,z_4)\le\operatorname{dist}(g\cdot x,g'g\cdot x)\le\delta.
\]

The space of filtrations at $(P,\tau)$ is a complete metric space in which midpoints exist and satisfy the inequality \eqref{rp:eq:CN} (Lemma~\ref{rp:lem:densecomplete}(2), Proposition~\ref{rp:prop:points}(1)), hence a CAT(0) space (the characterization of CAT(0) spaces by the inequality of Bruhat and Tits, \cite[Exercise~II.1.9(1)]{BH}), and the quadrilateral inequality \cite[Thm.~1]{BN} gives
\[
 \begin{aligned}
 2\operatorname{dist}(z_1,z_4)^2&=\operatorname{dist}(z_1,z_4)^2+\operatorname{dist}(z_2,z_3)^2\\
 &\le\operatorname{dist}(z_1,z_3)^2+\operatorname{dist}(z_2,z_4)^2+2\operatorname{dist}(z_1,z_2)\operatorname{dist}(z_3,z_4)\le4\delta^2 .
 \end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Merge condition at $q$]\label{c0:inp:doubling}
Assume the hypotheses of Proposition~\ref{c0:inp:frame}. For the auxiliary system and the admissible pair of Proposition~\ref{c0:inp:frame}(2),(4), with $j_0$ as in \eqref{c0:eq:zstar}, the elements $h_0,\dots,h_{j_0-1}$ of the auxiliary system satisfy
\begin{enumerate}
\item[(Mg)] $B_q(Q^{100}U(l),h_lU(l))\le Q^{-60}$ and $B_q(Q^{100}h_lU(l),U(l))\le Q^{-60}$ for $l<j_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Proposition~\ref{c0:inp:frame}(4) and Lemma~\ref{c0:lem:prime}.
\end{proof}

Let $S$ be as in Lemma~\ref{c0:lem:scale}. Put $\tau_0=Q^{-60}$, $\mu_1=Q^{278}\rho_*^2D_0$, $m_0=Q^{10}\mu+1$, $R_{\rm b}=2^{j_0}Q^{10}\rho_*$, $D_{\rm b}=8R_{\rm b}(4R_{\rm b}+1)$, and let $\mathfrak B_j$ be the set of $\bigl(2^jQ^{10}\rho_*,\,2^j(Q^{10}\rho_*D_0+D_{\rm b})-D_{\rm b}\bigr)$-bounded filtrations. As $R_{\rm b}\le2Q^{52}\rho_*$ and $\rho_*^2\le J^{1/5}$, $D_{\rm b}\le40R_{\rm b}^2\le160Q^{104}J^{1/5}\le J/Q^{60}$ by \eqref{ea:eq:Jlarge}.

For $0\le j\le j_0$ put $\mathrm R_j(y,\delta,e)=\mathrm R\bigl(y,\delta,e,m_0+(j_0-j)\mu_1\bigr)$. By Lemma~\ref{c0:lem:Tr} below and Lemma~\ref{ea:lem:params}, $m_0+(j_0+1)\mu_1\le Q^{10}\mu+1+\mu<Q^{60}\mu<|\mathcal S|_d$.

\begin{lemma}[Moving the realizing family off $\mathbf I$]\label{c0:lem:Fr}
Let $(q,m)$ be admissible and $S$ as in Lemma~\ref{c0:lem:scale}. On $\mathcal S$ outside $1$ there is a reduction $E$ of $Z^0$ with closeness $2\pi$ such that the family $S\cdot E=(S\cdot E_{\alpha,I})_{\alpha,I}$ is free from $\mathbf I$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:pairs}(4), $P\ne q$ holds on $\mathcal S$ outside $1$; let $(P,\tau)\in\mathcal S$ with $P\ne q$, and put $u=q^m$, a unit modulo $P^n$. Let $W$ be the family $W_{(\beta,0),I}=\hat Z_{(\beta,0),I}$, $W_{(\beta,1),I}=\hat Z_{(\beta,\ast),I}$; with $b\le Q$ the number of indices $\beta$ (Lemma~\ref{inp:coordsizes}), it consists of $2b\cdot2^r\le Q^{60}2^r$ ($r$ of Proposition~\ref{inp:monbasis}) independent uniform random integers with $\hat z\ge t^2$ (\eqref{c0:eq:zstar}), all depending on $\mathbf I'$ by (Fr1).

Lemma~\ref{bt:lem:unifred} with $X=t^2$ (the bound $e^{n\Lambda-t^2}Q^{60}2^r\le\pi$ is Lemma~\ref{inp:randcoords}(2)) and $I''=\mathbf I\cup\mathbf I'$ gives an index $(M_0-2,b')\notin\mathbf I\cup\mathbf I'$ and a jointly uniform family $E'$ modulo $P^n$ depending on $\mathbf I'\cup\{(M_0-2,b')\}$, which is disjoint from $\mathbf I$, with $\Pr(E'\ne W\bmod P^n)\le\pi/4\le\pi$. Put
\[
 E^1_{(\beta,0),I}=F_{\beta,I}+u^{k_l}E'_{(\beta,0),I},\qquad E^1_{(\beta,1),I}=E'_{(\beta,1),I},\qquad F_{\beta,I}=\sum_{k=1}^{k_l}u^{k_l-k}\hat Z_{(\beta,k),I}\bmod P^n .
\]
\emph{$E^1$ is jointly uniform and free from $\mathbf I$.} The $F_{\beta,I}$ are functions of $G=(\omega_i)_{i\in\mathbf I}$, and $E'$ is independent of $G$. For every value $\gamma$ of $G$, $x\mapsto(F_{\beta,I}(\gamma)+u^{k_l}x_{(\beta,0),I},\,x_{(\beta,1),I})$ is a bijection of $(\Z/P^n\Z)^{A'}$, where $A'$ is the index set $\{((\beta,\varepsilon),I)\}$ of $W$ and $E'$; hence, conditionally on $G=\gamma$, $E^1$ is uniform.

So $E^1$ is jointly uniform and independent of $G$, hence of $(\omega_i)_{i\in\Omega_{\mathbf I}}$ ($\Omega_{\mathbf I}\subseteq\mathbf I$), and it depends on a finite set.

\emph{$E^1$ reduces $S\cdot Z^0$.} By the definition of $D_u$, $D_u(\hat Z)_{(\beta,k_l)}=F_{\beta}+u^{k_l}\hat Z_{(\beta,0)}$ and $D_u(\hat Z)_{(\beta,\ast)}=\hat Z_{(\beta,\ast)}$ (with $F_\beta$ before reduction). As $Z^0=\hat Z\circ\iota^{\rm fr}$ and the action commutes with $\circ\,\iota^{\rm fr}$, $S\cdot Z^0=(S\cdot\hat Z)\circ\iota^{\rm fr}$.

\[
 S\cdot\hat Z=D_u(\hat Z),\quad E'=W\bmod P^n \Longrightarrow E^1=S\cdot Z^0\bmod P^n.
\]
By Lemma~\ref{c0:lem:scale} and $\Pr(E'\ne W\bmod P^n)\le\pi/4$, $\Pr(E^1\ne S\cdot Z^0\bmod P^n)\le\frac\pi4+\frac\pi4$.

\emph{The reduction.} Put $E=S^{-1}\cdot E^1$. By Lemma~\ref{rp:lem:unif}(2), $E$ is jointly uniform and $\Pr(E\ne Z^0\bmod P^n)=\Pr(E^1\ne S\cdot Z^0\bmod P^n)\le2\pi$; and $S\cdot E=E^1$ is free from $\mathbf I$.
\end{proof}

\begin{lemma}[Transfer at the doubling scale]\label{c0:lem:Tr}
Let the data satisfy (E0) of Proposition~\ref{inp:engchar0} (the remaining items of Proposition~\ref{inp:engchar0} are proved later, using this lemma through Lemma~\ref{c0:lem:Q2}). For $y,y'\in\mathfrak B_{j_0}$, on $\mathcal S$ outside $\mu_1$,
\[
 \operatorname{dist}\bigl((y\boxplus y')_P,y_P\boxplus y'_P\bigr)\le\tau_0,\qquad \operatorname{dist}(y,y')\le\operatorname{dist}(y_P,y'_P)+\tau_0 ;
\]
and $(hy)_P=h\cdot y_P$ for $h\in\mathcal G$. Moreover $(j_0+1)\mu_1\le\mu$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{bt:lem:dgb}(2) (under (E0); the reductions are those of Proposition~\ref{rp:inp:model}) with $R=R_{\rm b}\le2Q^{52}\rho_*$ and $\tau=\tau_0$. Here $\deg y,\deg y'\le2^{j_0}(Q^{10}\rho_*D_0+D_{\rm b})\le4Q^{52}\rho_*D_0$ (as $D_{\rm b}\le J\le D_0$) and $8R(4R+1)\le40R^2\le160Q^{104}\rho_*^2\le8Q^{104}D_0$ (as $20\rho_*^2\le D_0$), so $X\le16Q^{104}\rho_*D_0$, $2R(\deg y+\deg y')+16R^2\le32Q^{104}\rho_*^2D_0+64Q^{104}\rho_*^2\le96Q^{104}\rho_*^2D_0$, and the exceptional measure is at most
\[
 Q^{120}\bigl(16\cdot2Q^{52}\rho_*\cdot16Q^{104}\rho_*D_0+4\cdot96Q^{104}\rho_*^2D_0\bigr)\le Q^{278}\rho_*^2D_0=\mu_1 .
\]
The identity $(hy)_P=h\cdot y_P$ holds at every $(P,\tau)\in\mathcal S$: it is (M3) after Proposition~\ref{rp:inp:model}, from (M0) there ($(hA)_P=h(A_P)$, Lemma~\ref{c0:lem:reddim}) and (M2), as $h$ acts stepwise. Finally $(j_0+1)\mu_1\le(Q^2+1)Q^{278}J^{1/5}J^2\le J^6=\mu$ by \eqref{ea:eq:Jlarge}.
\end{proof}

\begin{lemma}[Box sums at $q$]\label{c0:lem:Bx}
Assume (E0) of Proposition~\ref{inp:engchar0}, the hypotheses of Proposition~\ref{c0:inp:realcalc} and (BD) of Proposition~\ref{bt:prop:nu}. If $j<j_0$ and $y,z\in\mathfrak B_j$, then $y\boxplus z\in\mathfrak B_{j+1}$ and $\Phi^\sharp(y)+\Phi^\sharp(z)-J/Q^{60}\le\Phi^\sharp(y\boxplus z)$.
\end{lemma}

\begin{proof}
Put $R=2^jQ^{10}\rho_*$ and $X=Q^{10}\rho_*D_0$. By Lemma~\ref{c0:lem:boxstep}, $y\boxplus z=y+z$ is simple, and $\operatorname{law}(y+z)$ is carried by the integers in $[-2R,2R]$, as $y,z$ are $R$-bounded; so $(y+z)_{\ge a}=(y+z)_{\ge\lceil a\rceil}$, $(y+z)_{\ge-2R}=\mathcal V$, $(y+z)_{\ge2R+1}=0$, and its steps $\bigvee_ay_{\ge a}\wedge z_{\ge c-a}$ lie in the sublattice $\mathfrak L^{\rm st}$.

By Lemma~\ref{bt:lem:dgb}(1) (with $R\le R_{\rm b}$, so $8R(4R+1)\le D_{\rm b}$) and $B_q\ge0$,
\[
 \deg(y\boxplus z)\le2\bigl(2^j(X+D_{\rm b})-D_{\rm b}\bigr)+D_{\rm b}=2^{j+1}(X+D_{\rm b})-D_{\rm b},
\]
so $y\boxplus z\in\mathfrak B_{j+1}$. By (BD) at $n=\Lambda_q$, $\log q\,b(y\boxplus z;\Lambda_q)\ge\log q\,(b(y;\Lambda_q)+b(z;\Lambda_q))-\log q\,B_q(y,z)$; subtracting Lemma~\ref{bt:lem:dgb}(1),
\[
 \Phi^\sharp(y\boxplus z)\ge\Phi^\sharp(y)+\Phi^\sharp(z)-D_{\rm b}\ge\Phi^\sharp(y)+\Phi^\sharp(z)-J/Q^{60}.\qedhere
\]
\end{proof}

\begin{lemma}[Separation of points]\label{c0:lem:sep}
Assume the hypotheses of Proposition~\ref{c0:inp:realcalc}. Let $x,x'\in\mathfrak F$ be simple, $c\ge0$, $\delta_q(x',x)\le c$ and $\delta_q(x,x')\le c$. Then
\[
 \operatorname{dist}(\bar x,\bar x')^2-6c-4\|\bar x\|\sqrt c\le\operatorname{dist}\bigl(\nu(\bar x),\nu(\bar x')\bigr)^2 .
\]
\end{lemma}

\begin{proof}
Replacing $x,x'$ by $\bar x,\bar x'$ changes neither side, so let them have mean $0$. Put $r=\|x'\|$, $I=\langle x,x'\rangle$, $p_0=\nu(x)$, $p_1=\nu(x\boxplus x')$, $p_2=\nu(x\boxplus2x')$, $p'=\nu(x')$, and let $M$ be the point of (Geo) for $(p_0,p_2)$ and $t=\frac12$.

By Lemma~\ref{rp:lem:inner}(1)--(3), $\langle x',x\boxplus2x'\rangle\ge I+2r^2$ and $\|x\boxplus2x'\|^2=\|x\|^2+4r^2+4I$; by (N), ($\Phi$2), Lemma~\ref{rp:lem:inner}(1),(2) and $\operatorname{dist}(u,v)^2=\|u\|^2+\|v\|^2-2\langle u,v\rangle$ (Lemma~\ref{rp:lem:metric}(5)),
\[
 \begin{gathered}
 \operatorname{dist}(p_1,p_0)\le r,\qquad \operatorname{dist}(p_1,p_2)\le\operatorname{dist}(x',2x')=r,\\
 \operatorname{dist}(p',p_2)^2\le\operatorname{dist}(x',x\boxplus2x')^2\le\|x\|^2+r^2+2I .
 \end{gathered}
\]
By (N), Lemma~\ref{bt:lem:bprops}(4) and $\delta_q(x',x)\le c$, $I+2r^2\le b(x';p_2)\le b(x';p_0)+r\operatorname{dist}(p_0,p_2)\le c+I+r\operatorname{dist}(p_0,p_2)$; hence $2r^2-c\le r\operatorname{dist}(p_0,p_2)$ and
\begin{equation}\label{c0:eq:sep1}
 \tfrac14\operatorname{dist}(p_0,p_2)^2\ge r^2-c
\end{equation}
(if $2r^2\le c$, then $r^2-c\le-r^2\le0$; otherwise $r>0$, $\operatorname{dist}(p_0,p_2)\ge(2r^2-c)/r>0$ and $\frac14\operatorname{dist}(p_0,p_2)^2\ge(2r^2-c)^2/(4r^2)=r^2-c+c^2/(4r^2)$). By (Geo) with $z=p_1$,
\[
 \operatorname{dist}(p_1,M)^2\le\frac12(r^2+r^2)-(r^2-c)=c.
\]
By (N), Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{bt:lem:bprops}(4) and $\delta_q(x,x')\le c$,
\[
 \|x\|^2+I\le\langle x,x\boxplus x'\rangle\le b(x;p_1)\le b(x;p')+\|x\|\operatorname{dist}(p',p_1)\le c+I+\|x\|\bigl(\operatorname{dist}(p',M)+\sqrt c\bigr),
\]
so with $c'=c+\|x\|\sqrt c$, $\|x\|^2-c'\le\|x\|\operatorname{dist}(p',M)$, and $\operatorname{dist}(p',M)^2\ge\|x\|^2-2c'$ (trivial if $\|x\|^2\le2c'$; otherwise $\|x\|>0$, $\operatorname{dist}(p',M)\ge(\|x\|^2-c')/\|x\|>0$ and $\operatorname{dist}(p',M)^2\ge\|x\|^2-2c'+c'^2/\|x\|^2$). By (Geo) with $z=p'$ and \eqref{c0:eq:sep1},
\[
 \|x\|^2-2c-2\|x\|\sqrt c\le\operatorname{dist}(p',M)^2\le\tfrac12\bigl(\operatorname{dist}(p',p_0)^2+\|x\|^2+r^2+2I\bigr)-(r^2-c),
\]
i.e.\ $\operatorname{dist}(p',p_0)^2\ge\|x\|^2+r^2-2I-6c-4\|x\|\sqrt c=\operatorname{dist}(x,x')^2-6c-4\|x\|\sqrt c$.
\end{proof}

\begin{lemma}[Midpoints]\label{c0:lem:mid}
Under the hypotheses of Lemma~\ref{c0:lem:sep}, if $x,x'$ have mean $0$, then for simple $T\in\mathfrak F^{\rm st}$
\[
 b\bigl(T;\nu(\tfrac12(x\boxplus x'))\bigr)\ge\tfrac12\bigl(b(T;\nu(x))+b(T;\nu(x'))\bigr)-\|\bar T\|\sqrt{2c+\|x\|\sqrt c} .
\]
\end{lemma}

\begin{proof}
$u=\frac12(x\boxplus x')$ is the midpoint of $(x,x')$ (Definition~\ref{rp:def:boxplus}), simple with mean $0$, and
\[
 \operatorname{dist}(u,x)=\operatorname{dist}(u,x')=\frac12\operatorname{dist}(x,x').
\]
Let $M$ be the point of (Geo) for $(\nu(x),\nu(x'))$ and $t=\frac12$. By (N), (Geo) with $z=\nu(u)$ and Lemma~\ref{c0:lem:sep},
\[
 \operatorname{dist}(\nu(u),M)^2\le\tfrac14\operatorname{dist}(x,x')^2-\tfrac14\operatorname{dist}(\nu(x),\nu(x'))^2\le\tfrac14(6c+4\|x\|\sqrt c)\le2c+\|x\|\sqrt c .
\]
By (Geo), $b(T;M)\ge\frac12(b(T;\nu(x))+b(T;\nu(x')))$, and Lemma~\ref{bt:lem:bprops}(4) gives $b(T;\nu(u))\ge b(T;M)-\|\bar T\|\operatorname{dist}(\nu(u),M)$.
\end{proof}

\begin{lemma}[Invariance of laws]\label{c0:lem:hlaw}
Let $h\in\mathcal G$, and let $u$ be a point of $\mathfrak F$, or of $\mathfrak F_P$ for $(P,\tau)\in\mathcal S$, with $h$ acting stepwise. Then
\[
 \begin{gathered}
 \operatorname{law}(h\cdot u)=\operatorname{law}(u),\qquad \operatorname m(h\cdot u)=\operatorname m(u),\\
 \overline{h\cdot u}=h\cdot\bar u,\qquad \|h\cdot\bar u\|=\|\bar u\|.
 \end{gathered}
\]
\end{lemma}

\begin{proof}
On $\mathfrak L$, $h$ is a lattice automorphism $\phi$ with $\lambda\circ\phi=\lambda$ by (G) of Proposition~\ref{bt:inp:building}; at $(P,\tau)$ it acts as $\phi_*$ for such a $\phi$ by (H0) of Proposition~\ref{c0:prop:model}. By Lemma~\ref{rp:lem:monotone}, $\operatorname{law}(\phi_*u)=\operatorname{law}(u)$, so the means agree.

For $c\in\R$, $(\phi_*(u-c))_{\ge a}=\phi(u_{\ge a+c})=(\phi_*u-c)_{\ge a}$; with $c=\operatorname m(u)$ this is $\overline{h\cdot u}=h\cdot\bar u$. Finally
\[
 \|x\|^2=\operatorname{dist}(x,0)^2=\int v^2\,d\operatorname{law}(x),
\]
as $\nu_{x,0}=\operatorname{law}(x)\otimes\delta_0$, and $\operatorname{law}(h\cdot\bar u)=\operatorname{law}(\bar u)$.
\end{proof}

\begin{lemma}[One doubling of the base point]\label{c0:lem:Lestep}
Assume the hypotheses of Proposition~\ref{c0:inp:realcalc} and (H0)--(H2) of Proposition~\ref{c0:prop:model}. Let $U,T\in\mathfrak F^{\rm st}$ be simple, $h\in\mathcal G$, $\mu>0$, an integer $N\ge1$ and $0<\theta\le1$ with $N\theta^4=1$, and $B,\eta,\varepsilon\ge0$ with $\mu\|\bar U\|\le B$, $\mu\eta\le\frac12B^2\theta^4$, $B_q(NU,hU)\le\eta$, $B_q(N\,hU,U)\le\eta$ and $\operatorname{dist}(T,hT)\le\varepsilon$. Then
\[
 b\bigl(T;\nu(\mu\bar U)\bigr)-\varepsilon B-2\theta B\|\bar T\|\le b\bigl(T;\nu(\tfrac12\mu\,\overline{U\boxplus hU})\bigr).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{c0:lem:hlaw}, $\overline{hU}=h\bar U$ and $\|h\bar U\|=\|\bar U\|$; by (G) of Proposition~\ref{bt:inp:building}, $hU$ is simple with steps in $\mathfrak L^{\rm st}$. By Lemma~\ref{c0:lem:cross} for $(w,\Theta)=(U,hU)$ and $(hU,U)$,
\[
 \delta_q(\mu hU,\mu U),\ \delta_q(\mu U,\mu hU)\le\mu\eta+\frac{\mu^2\|\bar U\|^2}{2N}\le\tfrac12B^2\theta^4+\tfrac12B^2\theta^4=B^2\theta^4=:c .
\]
Lemma~\ref{c0:lem:mid} for $x=\mu\bar U$, $x'=\mu h\bar U$, with $\frac12(x\boxplus x')=\frac12\mu\,\overline{U\boxplus hU}$ (($\Phi$1) and $\overline{U\boxplus hU}=\bar U\boxplus h\bar U$) and $\sqrt{2c+\|x\|\sqrt c}\le\sqrt{2B^2\theta^4+B^2\theta^2}\le2\theta B$, gives
\[
 b\bigl(T;\nu(\tfrac12\mu\,\overline{U\boxplus hU})\bigr)\ge\tfrac12\bigl(b(T;\nu(x))+b(T;\nu(x'))\bigr)-2\theta B\|\bar T\| .
\]
By (N) and ($\Phi$1), $\nu(x')=h\,\nu(x)$, so $b(hT;\nu(x'))=b(T;\nu(x))$ (Lemma~\ref{bt:lem:bprops}(5)), and by (BL) and $\operatorname{dist}(\nu(x'),o_q)=\|x'\|\le B$, $b(T;\nu(x'))\ge b(hT;\nu(x'))-\varepsilon B=b(T;\nu(x))-\varepsilon B$.
\end{proof}

\begin{lemma}[Base estimate]\label{c0:lem:Le}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc}. If $y\in\mathfrak F^{\rm st}$ is simple and $R$-bounded for some $R$, $\varepsilon\ge0$ and $\operatorname{dist}(y,h_ly)\le\varepsilon$ for all $l<j_0$, then $\Phi^\sharp(y)\le\eta_{11}J\|\bar y\|+Q^{10}\lambda J\varepsilon$.
\end{lemma}

\begin{proof}
Put $B=mQ^{21}\lambda$, $\theta=Q^{-25}$, $N=Q^{100}$, $\mu_l=2^{-l}m$ and $n_l=\nu(\mu_l\overline{U(l)})$; $n_0=\Lambda_q$. By Proposition~\ref{c0:inp:frame}(3) with $\ell'=L=J/Q^{13}$, $|a_0|_G\le\frac12Q^{21}\lambda$, and by Proposition~\ref{c0:inp:frame}(2), $\mu_l\|\overline{U(l)}\|\le m(2^{-l/2}|a_0|_G+2\eta_{60})\le B$ $(l\le j_0)$.

As $\eta_i=\lambda/Q^i$ and $\lambda\ge Q^{60}$, $B^2\theta^4=(m\eta_{29})^2$ and $\mu_lQ^{-60}\le m\le\frac12B^2\theta^4$; with (Mg) of Lemma~\ref{c0:inp:doubling}, the hypotheses of Lemma~\ref{c0:lem:Lestep} hold for $\eta=Q^{-60}$. Lemma~\ref{c0:lem:Lestep} for $U=U(l)$, $h=h_l$, $\mu=\mu_l$, $T=y$, with $U(l+1)=U(l)\boxplus h_lU(l)$, gives $b(y;n_{l+1})\ge b(y;n_l)-\varepsilon B-2\theta B\|\bar y\|$, hence
\[
 b(y;\Lambda_q)\le b(y;n_{j_0})+j_0\bigl(\varepsilon B+2\theta B\|\bar y\|\bigr).
\]
By Lemma~\ref{bt:lem:bprops}(4) and (Bo), $b(y;n_{j_0})\le b(y;o_q)+\|\bar y\|\operatorname{dist}(n_{j_0},o_q)=\|\bar y\|\operatorname{dist}(n_{j_0},o_q)=\|\bar y\|\mu_{j_0}\|\overline{U(j_0)}\|\le m\lambda\|\bar y\|$, since $\sqrt2^{\,j_0}\ge Q^{21}$ and $2\eta_{60}\le\frac12\lambda$. With $j_0\le Q^2$, $j_0B\le mQ^{23}\lambda$ and $2j_0\theta B\le2m\eta_2$,
\[
 b(y;\Lambda_q)\le m\Bigl(\bigl(\lambda+2\eta_2\bigr)\|\bar y\|+Q^{23}\lambda\varepsilon\Bigr).
\]
Since the steps of $y$ lie in $\mathfrak L^{\rm st}$, $\deg y=-\int\deg(y_{\ge a})\,da\ge0$ by \eqref{c0:eq:degneg}. With $m\log q\le L=J/Q^{13}$ and $\Phi^\sharp(y)=\log q\,b(y;\Lambda_q)-\deg y$,
\[
 \Phi^\sharp(y)\le\log q\,b(y;\Lambda_q)\le(\eta_{13}+2\eta_{15})J\|\bar y\|+Q^{10}\lambda J\varepsilon\le\eta_{11}J\|\bar y\|+Q^{10}\lambda J\varepsilon .\qedhere
\]
\end{proof}

\begin{lemma}[Start of the doubling]\label{c0:lem:D2}
Assume the hypotheses of Proposition~\ref{c0:inp:frame} and of Lemmas~\ref{c0:lem:Tr} and~\ref{c0:lem:Fr}. If $y$ satisfies the hypotheses of (Q2) with error $e$, then $\mathrm R_{j_0}\bigl(Sy,2(\|\bar y\|+e),e\bigr)$.
\end{lemma}

\begin{proof}
Outside $Q^{10}\mu+1=m_0$ let $E$ be as in Lemma~\ref{c0:lem:Fr}, and $x_0$ the point given by the hypothesis of (Q2) for $E$; put $V=S\cdot E$ and $x=S\cdot x_0$. (a) If $h\cdot V=V$, then $S^{-1}hS$ fixes every $E_{\alpha,I}$, so $S^{-1}hS\cdot x_0=x_0$ and $h\cdot x=x$. (c) By Lemma~\ref{c0:lem:Tr}, $(Sy)_P=S\cdot y_P$, and by (M3),
\[
 \operatorname{dist}((Sy)_P,x)=\operatorname{dist}(S\cdot y_P,S\cdot x_0)=\operatorname{dist}(y_P,x_0)\le e.
\]
 (b) For points $u,u'$ with means $\operatorname m(u),\operatorname m(u')$, $\nu_{u,u'}$ is the image of $\nu_{\bar u,\bar u'}$ under a translation (Lemma~\ref{rp:lem:coupling}), so
\[
 \operatorname{dist}(u,u')^2=\operatorname{dist}(\bar u,\bar u')^2+(\operatorname m(u)-\operatorname m(u'))^2.
\]

By Lemma~\ref{c0:lem:hlaw}, $\operatorname m(g\cdot x)=\operatorname m(x)$, $\overline{g\cdot x}=g\cdot\bar x$ and $\|g\cdot\bar x\|=\|\bar x\|$ for $g\in\mathcal G$; hence
\[
 \operatorname{dist}(x,g\cdot x)=\operatorname{dist}(\bar x,g\cdot\bar x)\le2\|\bar x\|.
\]
Since $\operatorname{law}((Sy)_P)=\operatorname{law}(Sy)=\operatorname{law}(y)$ (Proposition~\ref{rp:inp:model} and (H0)),
\[
 \|\bar x\|\le\|\overline{(Sy)_P}\|+\operatorname{dist}(\bar x,\overline{(Sy)_P})\le\|\bar y\|+e.
\]
Finally $V$ is free from $\mathbf I$ by (Fr).
\end{proof}

\begin{lemma}[Doubling step]\label{c0:lem:D01}
Assume the hypotheses of Proposition~\ref{c0:inp:frame} and of Lemma~\ref{c0:lem:Tr}, and let $0\le j\le j_0$, $y\in\mathfrak B_{j_0-j}$ and $\mathrm R_j(y,\delta,e)$.
\begin{enumerate}
\item[(D0)] $\operatorname{dist}(y,hy)\le2\delta+2e+\tau_0$ for all $h\in\mathcal G$.
\item[(D1)] If $j\ge1$, there is $g\in\mathcal G_{\mathbf I}$ with $\mathrm R_{j-1}(y\boxplus gy,\sqrt2\delta,2e+\tau_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{c0:lem:cls}(1), $hy\in\mathfrak B_{j_0-j}\subseteq\mathfrak B_{j_0}$ for $h\in\mathcal G$. Let $\mathcal E$ be the exceptional set of $\mathrm R_j(y,\delta,e)$, of measure at most $m_0+(j_0-j)\mu_1$.

(D0) Let $h\in\mathcal G$. Since $m_0+(j_0-j+1)\mu_1<|\mathcal S|_d$, there is $(P,\tau)\in\mathcal S$ outside $\mathcal E$ and outside the exceptional set of Lemma~\ref{c0:lem:Tr} for $(y,hy)$. With $V,x$ as in Definition~\ref{c0:def:relapprox} and Lemma~\ref{c0:lem:fixdouble}(1),
\[
 \operatorname{dist}(y,hy)\le\operatorname{dist}(y_P,h\cdot y_P)+\tau_0\le\operatorname{dist}(y_P,x)+\operatorname{dist}(x,h\cdot x)+\operatorname{dist}(h\cdot x,h\cdot y_P)+\tau_0\le2e+2\delta+\tau_0 .
\]

(D1) For $(P,\tau)\notin\mathcal E$ choose $V_P,x_P$ as in Definition~\ref{c0:def:relapprox}; $\mathcal S$ is finite, so all $V_P$ depend on one finite set $U$. Let $g$ be as in (H1) for $(\Omega',U,U')=(\Omega_{\mathbf I},U,\varnothing)$. By Lemma~\ref{c0:lem:copies}(2), $g\in\mathcal G_{\mathbf I}$, and $V'_P=(g\cdot V_P,V_P)$ is free from $\mathbf I$ with $g\cdot V_P$, $V_P$ independent.

Put $x'_P=x_P\boxplus g\cdot x_P$. By Lemma~\ref{c0:lem:fixdouble}(2), $x'_P$ satisfies (a) and (b) for $V'_P$ with $\sqrt2\delta$. Outside $\mathcal E$ and the exceptional set of (Tr) for $(y,gy)$, by (Tr), ($\Phi$2) and the isometry $g$,
\[
 \operatorname{dist}\bigl((y\boxplus gy)_P,x'_P\bigr)\le\tau_0+\operatorname{dist}\bigl(y_P\boxplus g\cdot y_P,x_P\boxplus g\cdot x_P\bigr)\le\tau_0+2e .
\]
The exceptional measure is at most $m_0+(j_0-j)\mu_1+\mu_1=m_0+(j_0-(j-1))\mu_1$.
\end{proof}

\begin{lemma}[Iteration]\label{c0:lem:iter}
Assume the hypotheses of Proposition~\ref{c0:inp:frame} and of Lemma~\ref{c0:lem:block}. Put
\[
 a_0=\eta_{11}J,\qquad a_1=Q^{10}\lambda J,\qquad a'=3\eta_{73}J,\qquad \mu_0=J/Q^{60}.
\]
For $0\le j\le j_0$, $y\in\mathfrak B_{j_0-j}$ with steps in $\mathfrak L^{\rm st}$ and $\mathrm R_j(y,\delta,e)$,
\[
 \Phi^\sharp(y)\le(a_0+ja')\|\bar y\|+a_1\Bigl(\frac{2\delta}{\sqrt2^{\,j}}+2(e+\tau_0)\Bigr)+\mu_0 .
\]
\end{lemma}

\begin{proof}
Induction on $j$. For $j=0$, (D0) of Lemma~\ref{c0:lem:D01} gives $\operatorname{dist}(y,h_ly)\le2\delta+2e+\tau_0$, and Lemma~\ref{c0:lem:Le} the claim. Let $j\ge0$, $y\in\mathfrak B_{j_0-j-1}$ and $\mathrm R_{j+1}(y,\delta,e)$. By (D1) of Lemma~\ref{c0:lem:D01} there is $g\in\mathcal G_{\mathbf I}$ with $\mathrm R_j(z,\sqrt2\delta,2e+\tau_0)$, $z=y\boxplus gy$.

By Lemma~\ref{c0:lem:cls}(1), $gy\in\mathfrak B_{j_0-j-1}$, and $z\in\mathfrak B_{j_0-j}$ by Lemma~\ref{c0:lem:Bx}; $z$ is simple with steps in $\mathfrak L^{\rm st}$, since $\mathcal G$ preserves $\mathfrak L^{\rm st}$ (Proposition~\ref{bt:inp:act}) and $\mathfrak L^{\rm st}$ is a sublattice.

By Lemma~\ref{c0:lem:boxstep}, $\operatorname{law}(z)$ is the image of $\gamma_{y,gy}$ under $(u,v)\mapsto u+v$, so by the Minkowski inequality in $L^2(\gamma_{y,gy})$ and (F4),
\[
 \|\bar z\|\le\|\bar y\|+\|\overline{gy}\|=2\|\bar y\|.
\]
By Lemma~\ref{c0:lem:Bx}, Lemma~\ref{c0:lem:inv} and the induction hypothesis,
\[
 2\Phi^\sharp(y)-a'\|\bar y\|-\mu_0\le\Phi^\sharp(y)+\Phi^\sharp(gy)-\mu_0\le\Phi^\sharp(z)\le2(a_0+ja')\|\bar y\|+a_1\Bigl(\frac{2\sqrt2\delta}{\sqrt2^{\,j}}+4(e+\tau_0)\Bigr)+\mu_0 .
\]
Dividing by $2$, $\Phi^\sharp(y)\le(a_0+(j+\frac12)a')\|\bar y\|+a_1\bigl(\frac{2\delta}{\sqrt2^{\,j+1}}+2(e+\tau_0)\bigr)+\mu_0$.
\end{proof}

\begin{lemma}[(Q2)]\label{c0:lem:Q2}
Assume the hypotheses of Proposition~\ref{c0:inp:frame} and of Lemma~\ref{c0:lem:block}. Then (Q2) holds for $\Lambda_q$.
\end{lemma}

\begin{proof}
Let $y$, $e$ be as in (Q2); $y$ is simple, $y\in\mathfrak B_0$ as $D_{\rm b}\ge0$, and $Sy\in\mathfrak B_0$ by Lemma~\ref{c0:lem:cls}(1). By Lemma~\ref{c0:lem:D2}, $\mathrm R_{j_0}(Sy,2(\|\bar y\|+e),e)$; by Lemma~\ref{c0:lem:iter} for $Sy$, $j=j_0$, $\delta=2(\|\bar y\|+e)$, with $\|\overline{Sy}\|=\|\bar y\|$ (F4), $\sqrt2^{\,j_0}\ge Q^{21}$, $j_0a'\le3Q^2\eta_{73}J\le\eta_{11}J$ and $a_1\tau_0\le\eta_{50}J$,
\[
 \Phi^\sharp(Sy)\le2\eta_{11}J\|\bar y\|+4\eta_{11}J(\|\bar y\|+e)+2Q^{10}\lambda Je+2\eta_{50}J+\frac J{Q^{60}} .
\]
By Lemma~\ref{bt:lem:bprops}(5),(4), $\deg Sy=\deg y$, $b(Sy;\Lambda_q)=b(y;S^{-1}\Lambda_q)$ and $|b(y;S^{-1}\Lambda_q)-b(y;\Lambda_q)|\le\|\bar y\|\operatorname{dist}(\Lambda_q,S\Lambda_q)\le2mQ^2\lambda\|\bar y\|$ (Lemma~\ref{c0:lem:scale}); so $\Phi^\sharp(y)\le\Phi^\sharp(Sy)+2\eta_{11}J\|\bar y\|$, using $m\log q\le L=J/Q^{13}$ (Definition~\ref{c0:def:admissible}). Hence, with $J/Q^{60}\le\eta_{120}J$,
\[
 \Phi^\sharp(y)\le8\eta_{11}J\|\bar y\|+(4\eta_{11}+2Q^{10}\lambda)Je+3\eta_{50}J\le\eta_{10}J\|\bar y\|+Q^{11}\lambda Je+\eta_{40}J .\qedhere
\]
\end{proof}

\begin{proposition}\label{c0:prop:qchar0}
Assume the hypotheses of Propositions~\ref{c0:inp:frame} and~\ref{c0:inp:realcalc}, (Cls) and (Deg) of Proposition~\ref{inp:engchar0}, and the identities (R2). Then Proposition~\ref{inp:qchar0} holds, with $q$, $\epsilon_l=mk_l$, $\Lambda_q$, $Z^0$, $z_\alpha$, $g(c)$, $\rho_*$, $D_0$ and $p_r=p(\omega_r)$ as above, and the prime $q$ and exponents $\epsilon_l$ satisfy the conclusions of Proposition~\ref{inp:engq}.
\end{proposition}

\begin{proof}
By Proposition~\ref{c0:inp:frame}(1), (2), the family $Z^0$ is as in (iv): its entries are independent, $Z^0_{\alpha,I}$ is uniform with $z_{\alpha,I}=z_\alpha+2x_0(r-|I|)$, $z_{(\beta,0)}=z_*+k_lL\ge t^2$ and $z_{(\beta,1)}=t^2$; $g(0)=1$ by Lemma~\ref{c0:lem:Q5}; $\rho_*$, $D_0$ are as in (iii).

The prime satisfies $q\le2J^{10}$, the exponents satisfy $\tau_lJ\le\epsilon_l\log q\le2J$ (Lemma~\ref{c0:lem:eps}), and the displayed inequality of Proposition~\ref{inp:engq} holds by Proposition~\ref{c0:inp:frame}(4). (Q0) is the definition of $\varphi_v$ by $\Lambda_q$ and $g(c)$, as in \cite{AAC}, where $\Psi_v$ is defined as $\Phi_{g(c_v)\Lambda_q}/(\sigma J)$.

Further, $\lambda_q(\Lambda_q)=0$ and (Q1) is Lemma~\ref{c0:lem:Q1}; (Q3) is Lemma~\ref{c0:lem:Q3}; (Q4) is Lemma~\ref{c0:lem:Q4}; (Q5) is Lemma~\ref{c0:lem:Q5}; for every stage, $\lambda_q(p_r)=0$ and (Q6)(b) is Lemma~\ref{c0:lem:Q6b}; (Q6)(a) is Lemma~\ref{c0:lem:Q6a}; (Q2) is Lemma~\ref{c0:lem:Q2}.
\end{proof}

\section{Atoms and local lattices}\label{nf:heading105}
\sectionopening{In this section, we pass from the atoms of the length datum to local lattices and prove the bound (L7). We begin in \S\ref{c0:sss:atoms} with the atoms of the length datum, (L4) and (L6).}

\subsection{The atoms of the length datum, (L4) and (L6)}\label{c0:sss:atoms}
We construct short representatives from single-coordinate representatives, construct the realized filtrations from them, construct the integer levels of (Rep) of Proposition~\ref{inp:engchar0} from them, prove (Cl1), (Cl3) of (Cls), and prove (L4) and (L6) of (Bd) from (Q2), (Q5), the transfer of \S\ref{rp:sss:transfer} and the integer levels, given single-coordinate representatives (Lemma~\ref{c0:inp:single}); (L7) is proved in \S\ref{c0:sss:L7}.

We assume (E0) of Proposition~\ref{inp:engchar0}, and use Propositions~\ref{inp:qchar0}, \ref{bt:inp:building}, \ref{c0:inp:model}, \ref{inp:monbasis}, \ref{rp:inp:model} and~\ref{rp:inp:realization} (proved before (Rep) and (Bd) of Proposition~\ref{inp:engchar0}, and Proposition~\ref{inp:qchar0} after (Cl1)--(Cl4); Lemmas~\ref{c0:lem:cls}, \ref{c0:inp:single}, \ref{c0:lem:rnd} and~\ref{c0:inp:short} below precede Proposition~\ref{c0:prop:qchar0} in the order of proof and do not use it), in particular (Q0) of Proposition~\ref{inp:qchar0}, so that $\sigma J\,\Psi_v(T)=\Phi_{g(c_v)\Lambda_q}(T)$ with $\Phi$, $\tilde\Phi$ as in Definition~\ref{bt:def:degfilt}. Put $\eta_i=\lambda/Q^i$. By Lemma~\ref{c0:lem:nfmodel}(3) and Proposition~\ref{c0:prop:model}(2),
\begin{equation}\label{c0:eq:degneg}
 \deg T\le0\quad(T\in\mathfrak L^{\rm st}),\qquad \deg0=\deg\mathcal V=0 .
\end{equation}

\begin{lemma}[(Cl1), (Cl3)]\label{c0:lem:cls}
Let $g\in\mathcal G$, $N\in\N$ and $l\in\Z$.
\begin{enumerate}
\item If $y\in\mathfrak F$ is $(R,D)$-bounded ((viii) of \S\ref{sssec:engproof}), then $g\cdot y$ is $(R,D)$-bounded with $\deg(g\cdot y)=\deg y$, $N\cdot y$ is $(NR,ND)$-bounded, $y_{\ge l}\in\mathfrak L^{\rm st}$ and $-\deg y_{\ge l}\le D$.
\item If $y\in\mathfrak F$ is of class $c$ (Definition~\ref{rp:def:real}), then $g\cdot y$ is of class $c$, $N\cdot y$ is of class $Nc$, $y_{\ge l}\in\mathfrak L^{\rm st}$ and $-\deg y_{\ge l}\le cD_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (G) of Proposition~\ref{bt:inp:building}, $g\cdot y$ has steps $g(y_{\ge a})\in\mathfrak L^{\rm st}$, and $g\mathcal V=\mathcal V$, $g0=0$ give the boundedness conditions; $\deg(g\cdot y)=\deg y$ by Lemma~\ref{bt:lem:bprops}(5).

For $N\ge1$, $(N\cdot y)_{\ge a}=y_{\ge a/N}=y_{\ge\lceil a/N\rceil}$, and $\lceil\lceil a\rceil/N\rceil=\lceil a/N\rceil$, so $N\cdot y$ has integer steps; $(N\cdot y)_{\ge-NR}=y_{\ge-R}=\mathcal V$, $(N\cdot y)_{\ge NR+1}=y_{\ge\lceil R+1/N\rceil}=0$, and $\deg(N\cdot y)=N\deg y\le ND$ by Lemma~\ref{bt:lem:bprops}(2).

For $N=0$, $0\cdot y=0$ is $(0,0)$-bounded. Finally $y_{\ge l}\in\mathfrak L^{\rm st}$, $y_{\ge l}\in\{0,\mathcal V\}$ unless $1-R\le l\le R$, and by \eqref{c0:eq:degneg}
\[
 -\deg y_{\ge l}\le-\sum_{k=1-R}^R\deg y_{\ge k}=\deg y\le D .
\]
(2) is (1) with $(R,D)=(c\rho_*,cD_0)$.
\end{proof}

For $\varepsilon\in\{0,1\}$ let $r_\varepsilon\in\OO_F^{\{\ast\}\times\mathcal C}$ be the matrix with the single first index $\ast$, $(r_0)_{\ast,I}=\beta_I$, $(r_1)_{\ast,I}=[I=\varnothing]$; thus the entries with first index $x$ of a coordinate matrix $\hat w$ are $\hat w_{x,(x',I)}=[x=x']\,(r_{\epsilon(x)})_{\ast,I}$. Let $\rho_1=\lceil U^9\lambda\rceil$ and $\rho_0=Q^{45}\rho_1$ be as in Lemma~\ref{ea:lem:srcnum}, for an integer $U$ as there; from Lemma~\ref{c0:inp:single} on, $U$ and an integer $U_0$ satisfy \eqref{sg:eq:U}.

\begin{lemma}[Single-coordinate representatives]\label{c0:inp:single}
Assume the hypotheses of Proposition~\ref{sg:prop:single}. Let $z_*,x_0$ be as in \eqref{c0:eq:zstar}, $\varepsilon\in\{0,1\}$, and $z=t^2$ if $\varepsilon=1$, $z=z_*+iL$ with $i\in\N$, $i\le Q^{13}+1$, if $\varepsilon=0$. Let $V=(V_I)_{I\in\mathcal C}$ be independent random integers on $\Omega$, each depending on a finite set, $V_I$ uniform on $\{-\lfloor e^{z+2x_0(r-|I|)}\rfloor,\dots,\lfloor e^{z+2x_0(r-|I|)}\rfloor\}$.

For $0\le j<n$ there is a $\bigl(\rho_1,\,(j+1)\sigma^2z+\eta_{90}\lambda J\bigr)$-bounded $y\in\mathfrak F$ such that, on $\mathcal S$ outside $\mu/Q^{20}$, $y$ is realized at $(P,\tau)$ by $(V,r_\varepsilon,\delta_{(\ast,j)})$ with error $\eta_{90}$ and closeness $100\pi$ (Definition~\ref{rp:def:real}(1)).
\end{lemma}

\begin{proof}
Proposition~\ref{sg:prop:single} of \S\ref{ss:single}.
\end{proof}

In \S\ref{ss:single}, the case $\varepsilon=1$ is derived from base representatives of one coordinate of size $t^2$ (Lemma~\ref{sg:inp:base}, which gives the sizes $t^2$ and $3t^2$ and is proved from the single-interval lifts of Proposition~\ref{sg:inp:interval}) by finishing and a transport of columns, and the case $\varepsilon=0$ from lifted representatives along the sizes $z\ge t^2$ (Proposition~\ref{sg:inp:lift}), obtained by induction on the order from Lemmas~\ref{sg:inp:calc} and~\ref{sg:inp:anchor} and the exchange of orders (Lemma~\ref{sg:inp:swap}).

In the rational case it is the lifting property \cite[(75)]{abcQ} at the beginning of \cite[\S16.1]{abcQ}, proved in \cite[\S16.3]{abcQ}, for one coordinate.

\begin{lemma}[Rounding a multiple]\label{c0:lem:rnd}
Let $y$ be $(R_1,D_1')$-bounded with $D_1'\ge0$ and $\vartheta\ge0$. There is a $(\lceil\vartheta R_1\rceil+1,\vartheta D_1')$-bounded $y'$ with $\operatorname{dist}(y',\vartheta\cdot y)\le1$.
\end{lemma}

\begin{proof}
For $\vartheta=0$ let $y'=0$ be the origin, $y'_{\ge a}=\mathcal V$ $(a\le0)$, $y'_{\ge a}=0$ $(a>0)$; it is $(1,0)$-bounded by \eqref{c0:eq:degneg}, and $0\cdot y=y'$. Let $\vartheta>0$, $w=\vartheta\cdot y$, so $w_{\ge c}=y_{\ge c/\vartheta}$ by ($\Phi$1). For $s\in[0,1)$ put $g_s(a)=\lceil a\rceil-1+s$ and $y^s_{\ge a}=w_{\ge g_s(a)}$.

\emph{Filtration and bounds.} $g_s$ is nondecreasing with $g_s(a)=g_s(\lceil a\rceil)$, and $a-1\le g_s(a)<a+1$; so $y^s$ is a filtration with $y^s_{\ge a}=y^s_{\ge\lceil a\rceil}$ and steps among those of $y$. Put $R=\lceil\vartheta R_1\rceil+1$. For $k\le-R$,
\[
 g_s(k)/\vartheta\le(-\vartheta R_1-2+s)/\vartheta<-R_1,
\]
so $y^s_{\ge k}=\mathcal V$; for $k\ge R+1$, $g_s(k)/\vartheta\ge(\vartheta R_1+1)/\vartheta>R_1$, so $y^s_{\ge k}=y_{\ge\lceil g_s(k)/\vartheta\rceil}=0$.

\emph{Distance.} Let $\nu=\nu_{y^s,w}$ (Lemma~\ref{rp:lem:coupling}). For $a\in\R$, $g_s(a)\ge a-1$ gives $y^s_{\ge a}\le w_{\ge a-1}$, so $\nu(\{u\ge a,\ v<a-1\})=\operatorname{rel}(y^s_{\ge a},w_{\ge a-1})=0$ by Lemma~\ref{rp:lem:metric}(1); and $g_s(a-1)<a$ gives $w_{\ge a}\le y^s_{\ge a-1}$, so $\nu(\{v\ge a,\ u<a-1\})=0$. Taking unions over rational $a$, $|u-v|\le1$ $\nu$-almost everywhere, and by Lemma~\ref{rp:lem:metric}(2) and its proof
\[
 \operatorname{dist}(y^s,w)^2=\int(u-v)^2\,d\nu\le\nu(\R^2)=1 .
\]
\emph{Degree.} By Lemma~\ref{bt:lem:bprops}(2), $\deg w=\vartheta\deg y\le\vartheta D_1'$. As $\deg y^s=-\sum_{k\in\Z}\deg(w_{\ge k-1+s})$, the substitution $a=k-1+s$ gives
\[
 \int_0^1\deg y^s\,ds=-\int_\R\deg(w_{\ge a})\,da=\deg w\le\vartheta D_1' .
\]
The function $s\mapsto\deg y^s$ is a finite sum of step functions; so $\deg y^s\le\vartheta D_1'$ for some $s\in[0,1)$. Put $y'=y^s$.
\end{proof}

\begin{lemma}[Short representatives]\label{c0:inp:short}\label{c0:lem:short}
Assume (E0) of Proposition~\ref{inp:engchar0}, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$; let $z_*,x_0$ be as in \eqref{c0:eq:zstar}. Let $\Sigma\ne\varnothing$ be a finite set with $|\Sigma|\le Q^{15}$, $\epsilon:\Sigma\to\{0,1\}$, and $(z_x)_{x\in\Sigma}$ with $z_x=t^2$ if $\epsilon(x)=1$ and $z_x=z_*+i_xL$, $i_x\in\N$, $i_x\le Q^{13}+1$, if $\epsilon(x)=0$.

Let $\hat Z=(\hat Z_{x,I})_{x\in\Sigma,I\in\mathcal C}$ be independent random integers on $\Omega$, each depending on a finite set, $\hat Z_{x,I}$ uniform on $\{-\lfloor e^{z_{x,I}}\rfloor,\dots,\lfloor e^{z_{x,I}}\rfloor\}$ with $z_{x,I}=z_x+2x_0(r-|I|)$, and $\hat w$ its coordinate matrix for $\epsilon$. For every weight $a\ge0$ on $\Sigma\times\{0,\dots,n-1\}$ with $\sum_xa_x\le Q^{28}$ there is $y\in\mathfrak F$ with
\[
 \operatorname{Rz}\bigl(\hat Z,\hat w,a;\ y,\eta_{60},100,1\bigr),\qquad \deg y\le\langle a,z\rangle_\sigma+\eta_{60}\lambda J ,
\]
and $y$ is $(\rho_0,D_1)$-bounded.
\end{lemma}

\begin{proof}
Enumerate $\Sigma\times\{0,\dots,n-1\}=\{i_1,\dots,i_N\}$, $i_k=(x_k,j_k)$; $1\le N\le Q^{15}n\le Q^{16}$. Put $\vartheta_k=a_{i_k}\le Q^{28}$.

\emph{Step 1: single terms.} Lemma~\ref{c0:inp:single} for $V=(\hat Z_{x_k,I})_I$, $\varepsilon=\epsilon(x_k)$, $z=z_{x_k}$, $j=j_k$ gives $y^1_k$, $(\rho_1,D^1_k)$-bounded with $D^1_k=(j_k+1)\sigma^2z_{x_k}+\eta_{90}\lambda J$, realized by $(V,r_{\epsilon(x_k)},\delta_{(\ast,j_k)})$ with error $\eta_{90}$ and closeness $100\pi$ on $\mathcal S$ outside $\mu/Q^{20}$.

Lemma~\ref{c0:lem:rnd} gives $y_k$, $(R_k,\vartheta_kD^1_k)$-bounded, $R_k=\lceil\vartheta_k\rho_1\rceil+1$, with $\operatorname{dist}(y_k,\vartheta_k\cdot y^1_k)\le1$.

\emph{Step 2: transport.} Let $(P,\tau)$ be a pair at which $y^1_k$ is realized as in Step 1 for $k=1,\dots,N$. Every $x\in\Sigma$ occurs among the $x_k$, so every $\tau(r_{\epsilon(x)})$ is nondegenerate, and $\tau(\hat w)$ is nondegenerate, its entries with distinct first indices having disjoint supports. Let $\pi_x:\Z^{\Sigma\times\mathcal C}\to\Z^{\mathcal C}$ be the projection to the coordinates $(x,I)$; then $\tau(\hat w)_x=\tau(r_{\epsilon(x)})\pi_x$.

If $E$ is a reduction of $\hat Z$ with closeness $100\pi$, then $\pi_{x_k}E$ is jointly uniform and $\Pr(\pi_{x_k}E\ne V)\le100\pi$, and the restriction and pull identities of (R2) give
\[
 \xi_P\bigl(E,\tau(\hat w),\delta_{i_k}\bigr)=\xi_P\bigl(E,\tau(\hat w)_{x_k},\delta_{(\ast,j_k)}\bigr)=\xi_P\bigl(\pi_{x_k}E,\tau(r_{\epsilon(x_k)}),\delta_{(\ast,j_k)}\bigr).
\]
Hence $\operatorname{dist}((y^1_k)_P,\xi_P(E,\tau(\hat w),\delta_{i_k}))\le\eta_{90}$, and by Lemma~\ref{rp:lem:calcP}(2),(1), $y_k$ is realized at $(P,\tau)$ by $(\hat Z,\hat w,\vartheta_k\delta_{i_k})$ with error $\vartheta_k\eta_{90}+1$ and closeness $100\pi$. By Lemma~\ref{lem:pairs}(1), this holds for all $k$ on $\mathcal S$ outside $N\mu/Q^{20}\le\mu/Q^4$.

\emph{Step 3: sums.} Put $x_1=y_1$, $x_k=x_{k-1}\boxplus y_k$. By Lemma~\ref{c0:lem:boxstep} and the argument in the proof of Lemma~\ref{c0:lem:Bx}, $x_k$ is simple with integer steps in $\mathfrak L^{\rm st}$ and $(\sum_{i\le k}R_i)$-bounded, and
\[
 \sum_{i\le N}R_i\le\rho_1\sum_ia_i+2N\le Q^{28}\rho_1+2Q^{16}\le Q^{29}\rho_1\le\rho_0\le\rho_* .
\]
By Lemma~\ref{bt:lem:dgb}(1) with $R=\rho_0$, $B_q\ge0$ and $8\rho_0(4\rho_0+1)\le40\rho_0^2$, $\deg x_k\le\deg x_{k-1}+\deg y_k+40\rho_0^2$; hence, as $D^1_i\ge0$, for $1\le k\le N$ both $\deg x_k$ and $\deg x_{k-1}+\deg y_k$ $(k\ge2)$ are at most
\[
 \sum_{i\le N}\vartheta_iD^1_i+40N\rho_0^2\le\langle a,z\rangle_\sigma+Q^{28}\eta_{90}\lambda J+40Q^{16}\rho_*^2=:D_x .
\]
By Lemma~\ref{bt:lem:dgb}(2) with $R=\rho_0$ and $\tau=1$, for $2\le k\le N$, $\operatorname{dist}((x_{k-1}\boxplus y_k)_P,(x_{k-1})_P\boxplus(y_k)_P)\le1$ on $\mathcal S$ outside $16\rho_0(D_x+40\rho_0^2)+4(2\rho_0D_x+16\rho_0^2)\le24\rho_*D_x+704\rho_*^3$.

\emph{Step 4: the bounds.} By $z_x\le\max(t^2,2J/Q^{12}+(Q^{13}+1)L)\le2J$, $j+1\le n\le Q$, $\kappa=\sigma^2\le\frac{41}{100}\lambda^2$ (Lemma~\ref{ea:lem:params}, $0.64^2\le0.41$) and $\sum a\le Q^{28}$, $\langle a,z\rangle_\sigma\le Q^{30}\lambda^2J$.

By Lemma~\ref{ea:lem:params} and \eqref{ea:eq:tQ}, $\lambda\ge t\ge4Q^{76}$, so $Q^{28}\eta_{90}+2Q^{16}\le\eta_{62}+\frac{\eta_{60}}2\le\eta_{60}$; and $40Q^{16}\rho_*^2\le40Q^{16}J^{1/5}\le\frac12\eta_{60}\lambda J$ by \eqref{ea:eq:Jlarge}. Hence
\[
 \begin{gathered}
 D_x\le\langle a,z\rangle_\sigma+\eta_{60}\lambda J\le2Q^{30}\lambda^2J\le D_0,\\
 \mu/Q^4+Q^{16}\bigl(24\rho_*D_x+704\rho_*^3\bigr)\le\mu/Q^4+Q^{16}\cdot728J^{23/10}\le\mu ,
 \end{gathered}
\]
by Lemmas~\ref{c0:lem:rhoD} and~\ref{ea:lem:srcnum} ($\lambda^2\le4J^{1/265}$). Let $y=x_N$. By Step 3 it is $\rho_0$-bounded, and $D_x\le2Q^{30}\lambda^2J\le8Q^{30}J^{1+1/265}\le J^{5/4}=D_1\le D_0$ by \eqref{ea:eq:Jlarge}; so $y$ is $(\rho_0,D_1)$-bounded and, as $\rho_0\le\rho_*$, of class $1$.

On $\mathcal S$ outside $\mu$, Steps 2 and 3 hold, and Lemma~\ref{rp:lem:calcP}(3), applied $N-1$ times with $\theta=1$, shows that $y$ is realized by $(\hat Z,\hat w,\sum_k\vartheta_k\delta_{i_k})=(\hat Z,\hat w,a)$ with error $\sum_k(\vartheta_k\eta_{90}+1)+(N-1)\le Q^{28}\eta_{90}+2Q^{16}\le\eta_{60}$ and closeness $100\pi$.

This is $\operatorname{Rz}(\hat Z,\hat w,a;y,\eta_{60},100,1)$, and $\deg y\le D_x\le\langle a,z\rangle_\sigma+\eta_{60}\lambda J$.
\end{proof}

\begin{proposition}[Realized filtrations]\label{c0:prop:atoms}\label{c0:inp:atoms}
Assume the hypotheses of Lemma~\ref{c0:inp:short}. For $s,t:\{\beta\}\to[0,1]$ there is $x(s,t)\in\mathfrak F$ with
\[
 \operatorname{Rz}\bigl(Z^0,w^0,\varpi(s,t);\ x(s,t),\eta_{60},100,1\bigr),\qquad \|\overline{x(s,t)}\|\le Q\lambda,\qquad \tilde\Phi_{\Lambda_q}(x(s,t))\le\frac{2\lambda^2}{Q^9}J .
\]
For other $(s,t)$ put $x(s,t)=0$.
\end{proposition}

\begin{proof}
Let $b$ be the number of basic indices $\beta=(l,h)$; $b\le2m^2\le Q$ (Lemma~\ref{inp:coordsizes}), and $Z^0$ is a family as in Lemma~\ref{c0:inp:short} with $\Sigma$ the set of the $2b\le Q^{15}$ indices $(\beta,\varepsilon)$, $\epsilon(\beta,\varepsilon)=\varepsilon$, $z_{(\beta,0)}=z_*+k_lL$ ($k_l\le Q^{13}+1$), $z_{(\beta,1)}=t^2$ and $\hat w=w^0$.

As $\sum\varpi(s,t)\le2b\le Q^{28}$, Lemma~\ref{c0:inp:short} gives $x=x(s,t)$ with $\operatorname{Rz}(Z^0,w^0,\varpi(s,t);x,\eta_{60},100,1)$ and $\deg x\le\langle\varpi(s,t),z\rangle_\sigma+\eta_{60}\lambda J$.

\emph{Norm.} Since $G_\kappa((\alpha,j),(\alpha,j'))=\kappa(\min(j,j')+1)$ and $\kappa\le\frac{41}{100}\lambda^2$, $h+1\le n\le Q$, as in the proof of Lemma~\ref{c0:lem:rowlift},
\[
 |\varpi(s,t)|_G^2=\kappa\sum_\beta(h+1)(s_\beta^2+t_\beta^2)\le\tfrac{41}{100}\lambda^2\cdot Q\cdot2b\le\tfrac{82}{100}Q^2\lambda^2 .
\]
By (G) of Proposition~\ref{c0:inp:realcalc} for $y=y'=x$,
\[
 \|\bar x\|\le|\varpi(s,t)|_G+\eta_{60}\le\frac{91}{100}Q\lambda+\lambda Q^{-60}\le Q\lambda.
\]

\emph{Index.} $x$ is $(\rho_*,D_0)$-bounded, hence $(Q^{10}\rho_*,Q^{10}D_0)$-bounded, and it is realized by $Z^0$ at $\varpi(s,t)$ with error $\eta_{60}\le\lambda/Q^{50}$, closeness $10\pi$ and exceptional measure $\mu\le Q^{10}\mu$, since every reduction with closeness $10\pi$ has closeness $100\pi$. By (Q3) of Proposition~\ref{inp:qchar0} with $N=1$,
\[
 \tilde\Phi_{\Lambda_q}(x)=\deg x-\log q\cdot b(x;\Lambda_q)\le\eta_{60}\lambda J+\frac{\lambda^2}{Q^9}J\le\frac{2\lambda^2}{Q^9}J .\qedhere
\]
\end{proof}

\begin{definition}\label{c0:def:clip}
For $a\in\Z$, an integer $K\ge1$ and a filtration $y$ of a filtered space, the \emph{clipped filtration} $y^{a,K}$ has steps
\[
 y^{a,K}_{\ge\gamma}=y_{\ge\gamma}\ (\gamma\le a),\qquad y^{a,K}_{\ge\gamma}=y_{\ge\gamma+K}\ (\gamma>a).
\]
Put $\phi(u)=\max(\min(u,a),u-K)$; then $\phi$ is nondecreasing and $|\phi(u)-\phi(u')|\le|u-u'|$, and $\phi^{-1}([\gamma,\infty))=[\gamma,\infty)$ for $\gamma\le a$, $=[\gamma+K,\infty)$ for $\gamma>a$.
\end{definition}

\begin{lemma}[Clipping]\label{c0:lem:clip}
Let $y\in\mathfrak F$, $a\in\Z$, $K\ge1$ an integer and $r=y^{a,K}$.
\begin{enumerate}
\item $r\in\mathfrak F$, $\operatorname{law}(r)=\phi_*\operatorname{law}(y)$ and $\|\bar r\|\le\|\bar y\|$; the same holds for points of $\mathfrak F_P$. For $h\in\mathcal G$ and $u$ a point of $\mathfrak F$ or $\mathfrak F_P$, $h\cdot u^{a,K}=(h\cdot u)^{a,K}$.
\item For points $u,u'$ of $\mathfrak F$ or of $\mathfrak F_P$, $\operatorname{dist}(u^{a,K},u'^{a,K})\le\operatorname{dist}(u,u')$; and $r_P=(y_P)^{a,K}$.
\item If $y$ is $(R,D)$-bounded, then $r$ is $(R+K,D)$-bounded.
\item If $y$ is simple with steps in $\mathfrak L$ and $\lambda_q(n)=0$, then
\[
 \tilde\Phi_n(r)-\tilde\Phi_n(y)=\int_a^{a+K}\Phi_n(y_{\ge\gamma})\,d\gamma.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $r$ is decreasing, as $y_{\ge a}\supseteq y_{\ge\gamma+K}$ for $\gamma>a$. Left continuity at $\gamma\le a$ is that of $y$; for $\gamma>a$ the greatest lower bound of $(r_{\ge\gamma'})_{a<\gamma'<\gamma}$ is that of $(y_{\ge\gamma'+K})$, i.e.\ $y_{\ge\gamma+K}$. The least upper bound and greatest lower bound of all steps are those of $y$.

By the description of $\phi^{-1}([\gamma,\infty))$,
\[
 \lambda(r_{\ge\gamma})=\operatorname{law}(y)(\phi^{-1}[\gamma,\infty)),
\]
so $\operatorname{law}(r)=\phi_*\operatorname{law}(y)$, which has a finite second moment; hence $r\in\mathfrak F$. By (F1), $\|\bar y\|^2=\|y\|^2-\operatorname m(y)^2$ is the variance of $\operatorname{law}(y)$; for independent $U,U'$ with this law,
\[
 \operatorname{Var}\phi(U)=\frac12\mathbb E(\phi(U)-\phi(U'))^2\le\frac12\mathbb E(U-U')^2=\operatorname{Var}U.
\]

For a point $u$ of $\mathfrak F_P$ and $r=u^{a,K}$, monotonicity, left continuity and the two bounds follow as above from the steps of $u$; by ($\Phi$4) of Proposition~\ref{rp:prop:points}, $\lambda(r_{\ge\gamma})=\lambda(u_{\ge\psi(\gamma)})=\operatorname{law}(u)(\phi^{-1}[\gamma,\infty))$ with $\psi(\gamma)=\gamma$ $(\gamma\le a)$, $\psi(\gamma)=\gamma+K$ $(\gamma>a)$, so $\operatorname{law}(r)=\phi_*\operatorname{law}(u)$; by Lemma~\ref{rp:lem:metric}(5), as $\operatorname{law}(\bar z)$ is the translate of $\operatorname{law}(z)$ by $-\operatorname m(z)$, $\|\bar r\|^2$ and $\|\bar u\|^2$ are the variances of $\operatorname{law}(r)$ and $\operatorname{law}(u)$, and the variance inequality above gives $\|\bar r\|\le\|\bar u\|$.

The action of $h$ is stepwise, by \eqref{bt:eq:actF} on $\mathfrak F$ and by ($\Phi$5) on $\mathfrak F_P$.

(2) By the uniqueness of the joint law (Lemma~\ref{bt:lem:joint}, resp.\ Lemma~\ref{rp:lem:coupling}), the joint law of $(u^{a,K},u'^{a,K})$ is the image of that of $(u,u')$ under $\phi\times\phi$: both have the quadrant values $\lambda(u_{\ge\psi(\gamma)}\wedge u'_{\ge\psi(\gamma')})$, $\psi(\gamma)=\gamma$ for $\gamma\le a$ and $\gamma+K$ for $\gamma>a$.

Hence
\[
 \operatorname{dist}(u^{a,K},u'^{a,K})^2=\int(\phi(v)-\phi(v'))^2\le\int(v-v')^2=\operatorname{dist}(u,u')^2.
\]
The identity $r_P=(y_P)^{a,K}$ is (M2) of Proposition~\ref{rp:inp:model}, applied to each step.

(3) The steps of $r$ are steps of $y$; since $a,K\in\Z$, $r_{\ge\gamma}=r_{\ge\lceil\gamma\rceil}$. If $-R-K\le a$, then $r_{\ge-R-K}=y_{\ge-R-K}=\mathcal V$, otherwise $r_{\ge-R-K}=y_{\ge-R}=\mathcal V$; if $R+K+1\le a$, then $r_{\ge R+K+1}=y_{\ge R+K+1}$, otherwise $r_{\ge R+K+1}=y_{\ge R+2K+1}$, and both are $0$ as $y_{\ge R+1}=0$ and $y$ is decreasing. Substituting $\gamma\mapsto\gamma-K$ on $\gamma>a+K$ and using \eqref{c0:eq:degneg},
\[
 \deg r=-\int_{\gamma\le a}\deg y_{\ge\gamma}\,d\gamma-\int_{\gamma>a+K}\deg y_{\ge\gamma}\,d\gamma=\deg y+\int_a^{a+K}\deg y_{\ge\gamma}\,d\gamma\le\deg y\le D .
\]

(4) The same substitution in $\tilde\Phi_n(r)=-\int_\R\Phi_n(r_{\ge\gamma})\,d\gamma$ \eqref{bt:eq:ind}.
\end{proof}

\begin{lemma}[Integer levels]\label{c0:lem:level}
Let $s,t:\{\beta\}\to[0,1]$, $x=x(s,t)$ as in Proposition~\ref{c0:prop:atoms}, and $b'\in\R$. There is $l\in\Z$ with
\[
 b'<l\le b'+2\eta_4,\qquad \Phi_{\Lambda_q}(x_{\ge l})\ge-\eta_4J .
\]
\end{lemma}

\begin{proof}
Put $a=\lfloor b'\rfloor$, $K=\lceil\eta_4\rceil$ and $r=x^{a,K}$; as $\eta_4\ge Q^{56}\ge1$, $\eta_4\le K\le2\eta_4\le\lambda\le\rho_*$.

\emph{$r$ satisfies the hypotheses of (Q2) with $e=\eta_{60}$.} By $\operatorname{Rz}(Z^0,w^0,\varpi(s,t);x,\eta_{60},100,1)$, $x$ is $(\rho_*,D_0)$-bounded, so $r$ is $(2\rho_*,D_0)$-bounded by Lemma~\ref{c0:lem:clip}(3), hence $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded. Let $(P,\tau)\in\mathcal S$ be outside the exceptional set of measure $\mu\le Q^{10}\mu$ of $x$, and $E$ a reduction of $Z^0$ with closeness $10\pi\le100\pi$.

Put $u=\xi_P(E,\tau(w^0),\varpi(s,t))^{a,K}$. If $h\in\mathcal G$ and $h\cdot E_{\alpha,I}=E_{\alpha,I}$ for all $(\alpha,I)$, then by the equivariance of (R2) and Lemma~\ref{c0:lem:clip}(1),
\[
 h\cdot u=\xi_P(h\cdot E,\tau(w^0),\varpi(s,t))^{a,K}=u.
\]
By Lemma~\ref{c0:lem:clip}(2),
\[
 \operatorname{dist}(r_P,u)\le\operatorname{dist}(x_P,\xi_P(E,\tau(w^0),\varpi(s,t)))\le\eta_{60}.
\]

\emph{Averaging.} By (Q2), $\|\bar r\|\le\|\bar x\|\le Q\lambda$ and $Q^{60}\le\lambda$,
\[
 -\tilde\Phi_{\Lambda_q}(r)\le\frac{\lambda}{Q^{10}}J\cdot Q\lambda+Q^{11}\lambda J\eta_{60}+\frac{\lambda}{Q^{40}}J\le\frac{2\lambda^2}{Q^9}J .
\]
Since $x$ has integer steps, Lemma~\ref{c0:lem:clip}(4) with $\lambda_q(\Lambda_q)=0$ and Proposition~\ref{c0:prop:atoms} give
\[
 \sum_{l=a+1}^{a+K}\Phi_{\Lambda_q}(x_{\ge l})=\tilde\Phi_{\Lambda_q}(r)-\tilde\Phi_{\Lambda_q}(x)\ge-\frac{4\lambda^2}{Q^9}J\ge-\frac{\lambda^2}{Q^8}J .
\]
Hence some $l\in\{a+1,\dots,a+K\}$ has $\Phi_{\Lambda_q}(x_{\ge l})\ge-\lambda^2J/(Q^8K)\ge-\eta_4J$, and $b'<a+1\le l\le a+K\le b'+2\eta_4$.
\end{proof}

\begin{proposition}[(Rep)]\label{c0:prop:rep}
Let $x(s,t)$ be as in Proposition~\ref{c0:prop:atoms}. For $s,t\le1$ let $l(s,t,b)$ be the integer of Lemma~\ref{c0:lem:level} for $b'=b\sigma$, and $l(s,t,b)=\lceil b\sigma\rceil+1$ otherwise; define the value of a lifted atom $\mathsf a=\langle(v,\epsilon),s,t,b\rangle$ by
\[
 [\mathsf a]=g(c_v)\,x(s,t)_{\ge l(s,t,b)}
\]
and extend $[\cdot]$ to expressions by $\vee,\wedge$. Then (Rep1)--(Rep3) hold, $[\mathsf x]\in\mathfrak L^{\rm st}$ for every expression $\mathsf x$ in lifted atoms, and, for $s,t\le1$,
\[
 \Phi_{\Lambda_q}(x(s,t)_{\ge l(s,t,b)})\ge-\eta_4J.
\]
\end{proposition}

\begin{proof}
(Rep1): $b\sigma<l\le b\sigma+2\eta_4$ by Lemma~\ref{c0:lem:level}, and $\lceil b\sigma\rceil+1\le b\sigma+2\le b\sigma+2\eta_4$. (Rep2) is the definition and (Rep3) is Proposition~\ref{c0:prop:atoms}. The steps of $x(s,t)$ lie in $\mathfrak L^{\rm st}$ (Lemma~\ref{c0:lem:cls}, class $1$; for $x(s,t)=0$ they are $0,\mathcal V$), $g(c_v)$ preserves $\mathfrak L^{\rm st}$ by (G) of Proposition~\ref{bt:inp:building}, and $\mathfrak L^{\rm st}$ is a sublattice. The last assertion is Lemma~\ref{c0:lem:level}.
\end{proof}

\begin{lemma}[(L6) at the own point]\label{c0:lem:L6}
Let $\mathsf a=\langle(v,\epsilon),s,t,b\rangle$ be a lifted atom of bounded type (\S\ref{ec:sss:lift}), and let $u\in V\cup\{\ast\}$ with $c_u=c_v$, where $c_\ast=0$. Then $\Psi_u([\mathsf a])\ge-\varepsilon$. In particular (L6) holds for the atoms $\langle(z,1),s,t,b\rangle$ of bounded type at $z$, and for the atoms $\langle o',s,t,b\rangle$ of bounded type at $\ast$ (as $c_o=0$).
\end{lemma}

\begin{proof}
Put $h=g(c_v)$ and $T_0=x(s,t)_{\ge l(s,t,b)}\in\mathfrak L^{\rm st}$; $s,t\le1$ as $\mathsf a$ is of bounded type. By (F4) and Proposition~\ref{c0:prop:rep},
\[
 \sigma J\,\Psi_u([\mathsf a])=\Phi_{h\Lambda_q}(hT_0)=\Phi_{\Lambda_q}(T_0)\ge-\eta_4J .
\]
With $\sigma\ge\frac{57}{100}\lambda$ and $Q=100m^3$,
\[
 \Psi_u([\mathsf a])\ge-\frac{100}{57Q^4}\ge-\frac1{1200m^6}=-\varepsilon.
\]
\end{proof}

\begin{lemma}[The remaining bound]\label{c0:inp:bd}
Assume the hypotheses of Proposition~\ref{bt:prop:bary} and of Lemma~\ref{c0:lem:Ex} and $t^2\le J/Q^{60}$. With $[\cdot]$ as in Proposition~\ref{c0:prop:rep}, (L7) holds.
\end{lemma}

Lemma~\ref{c0:inp:bd} is proved in \S\ref{c0:sss:L7}. There are two cases. If $-\operatorname{val}(c_l)\in\{1,\dots,k_{\rm b}\}$ for the coordinate $c$ of the stage point at the marked coordinate $l$, the defect is at most $G_f\,\nu(u)\le G_f\log k_{\rm b}\le\eta_2J$, with $u$ as in \S\ref{c0:sss:L7} (Step~1 there). Otherwise the two steps are compared, through the rounding of \S\ref{rp:sss:transfer}, with two steps of a barycentre of $k_{\rm b}$ translates of the realized filtration, and the defect between these two steps is bounded by the level property of the barycentre (Proposition~\ref{c0:L7:prop:level}) and a difference of degrees; the barycentre is realized by Proposition~\ref{bt:prop:bary}.

\begin{lemma}[Defects of standard objects]\label{c0:lem:degst}
Assume (E0) of Proposition~\ref{inp:engchar0}, and let $T,T'\in\mathfrak L^{\rm st}$. Then for every finite set $\mathcal B$ of primes and every prime $P$, with the sums over the $\tau$ with $(P,\tau)\in\mathcal S$,
\[
 \begin{gathered}
 \sum_{P\in\mathcal B}D_P(T,T')\log P\le4-\deg T-\deg T',\\
 4-\deg(T\vee T'),\ 4-\deg(T\wedge T')\le(4-\deg T)+(4-\deg T'),\\
 \sum_\tau\mathrm d\bigl((T\vee T')_P,T_P\vee T'_P\bigr)=\sum_\tau\mathrm d\bigl((T\wedge T')_P,T_P\wedge T'_P\bigr)\le d\,D_P(T,T').
 \end{gathered}
\]
\end{lemma}

\begin{proof}
Put $\Sigma=\sum_\ell\log\ell\cdot D_\ell(T,T')$. By \eqref{eq:relrules}, $D_\ell\ge0$; by (Deg) with $c_0=\log24\le4$ (Lemma~\ref{c0:lem:Deg}) and \eqref{c0:eq:degneg},
\[
 0\le\sum_{P\in\mathcal B}D_P(T,T')\log P\le\Sigma\le\deg(T\vee T')+\deg(T\wedge T')-\deg T-\deg T'+4\le4-\deg T-\deg T' .
\]
As $\Sigma\ge0$ and $\deg(T\vee T'),\deg(T\wedge T')\le0$,
\[
 \deg T+\deg T'-4\le\deg(T\vee T')+\deg(T\wedge T')\le\min\bigl(\deg(T\vee T'),\deg(T\wedge T')\bigr).
\]
The last assertion is Lemma~\ref{c0:lem:locdef}(b) with (M1) of Proposition~\ref{rp:inp:model}.
\end{proof}

\begin{lemma}[Expressions]\label{c0:lem:Ex}
Let the data satisfy (E0) of Proposition~\ref{inp:engchar0} (its item (Bd) is proved later, using this lemma), and let $[\cdot]$ and (Rep) be as in Proposition~\ref{c0:prop:rep} and (Cl1), (Cl3) as in Lemma~\ref{c0:lem:cls}.

Let $\mathsf x$ be an expression in lifted atoms of bounded type with $|\mathsf x|\le Q$, $T=[\mathsf x]$, $v\in V\cup\{\ast\}$ and $h=g(c_v)$ ($c_\ast=0$). Then $T\in\mathfrak L^{\rm st}$, $4-\deg T\le3|\mathsf x|D_0\le Q^9D_0$, and $\mathbf 1_{h^{-1}T}$ satisfies the hypothesis of (Q2) with $e=Q^{-15}$.
\end{lemma}

\begin{proof}
Here $Z^0$ and $g(c)$ are those of Proposition~\ref{inp:qchar0} (with the $\beta_I$ of Proposition~\ref{inp:monbasis}), $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization}, the model is that of Definition~\ref{c0:def:char0data}, and Proposition~\ref{rp:prop:transfer} uses Proposition~\ref{rp:inp:realization} and (G) of Proposition~\ref{c0:inp:realcalc} through Lemma~\ref{rp:lem:calc}.

\emph{Step 1: atoms.} Let $\mathsf a=\langle(u,\epsilon),s,t,b\rangle$ be an atom of $\mathsf x$ and $l=l(s,t,b)$. As $\mathsf a$ is of bounded type, $s,t\le1$ and $\max_\beta\max(s_\beta,t_\beta)\ge\frac12$. By Lemma~\ref{lem:engnum}, $|c_{u,l',I}|\le q^{\epsilon_{l'}}e^{J/Q^{12}}$, so $\Pr(g(c_u)\cdot Z^0\ne Z^0[c_u])\le\pi$ by (Q5) of Proposition~\ref{inp:qchar0}.

By (Rep2) and Proposition~\ref{rp:prop:transfer}(1) with $g=g(c_u)$, $z=c_u$, $[\mathsf a]\in\mathfrak L^{\rm st}$, $4-\deg[\mathsf a]\le3D_0$, and on $\mathcal S$ outside $3\mu$, for every reduction $E$ of $Z^0$ with closeness $90\pi$,
\[
 \mathrm d\bigl([\mathsf a]_P,R_{\mathsf a}(E)\bigr)\le Q^{-32},\qquad R_{\mathsf a}(E)=\xi_P\bigl(E,\tau(w^0(c_u)),\varpi(s,t)\bigr)_{\ge l}.
\]
For an expression $\mathsf y$ let $R_{\mathsf y}(E)$ be obtained from the $R_{\mathsf a}(E)$ by $\vee,\wedge$. By the equivariance in (R2) and ($\Phi$5), $R_{\mathsf a}(k\cdot E)=k\,R_{\mathsf a}(E)$ for $k\in\mathcal G$; as $k$ acts on $\mathfrak L_P$ by lattice automorphisms, $R_{\mathsf y}(k\cdot E)=k\,R_{\mathsf y}(E)$.

\emph{Step 2: induction.} We show for every subexpression $\mathsf y$ of $\mathsf x$: $[\mathsf y]\in\mathfrak L^{\rm st}$, $4-\deg[\mathsf y]\le3|\mathsf y|D_0$, and on $\mathcal S$ outside $(4|\mathsf y|-1)\mu$, for every reduction $E$ of $Z^0$ with closeness $90\pi$,
\begin{equation}\label{c0:eq:exind}
 \mathrm d\bigl([\mathsf y]_P,R_{\mathsf y}(E)\bigr)\le\frac{|\mathsf y|}{Q^{32}}+\frac{|\mathsf y|-1}{Q^{60}} .
\end{equation}
For an atom this is Step 1. Let $\mathsf y=\mathsf y_1\vee\mathsf y_2$ or $\mathsf y_1\wedge\mathsf y_2$, $T_i=[\mathsf y_i]$. Then $[\mathsf y]\in\mathfrak L^{\rm st}$, and Lemma~\ref{c0:lem:degst} gives
\[
 \begin{gathered}
 4-\deg[\mathsf y]\le(4-\deg T_1)+(4-\deg T_2)\le3|\mathsf y|D_0,\\
 \sum_{P\in\mathcal B}D_P(T_1,T_2)\log P\le4-\deg T_1-\deg T_2\le3|\mathsf y|D_0 .
 \end{gathered}
\]
By Lemma~\ref{c0:lem:degst}, $\sum_\tau\mathrm d((T_1\vee T_2)_P,(T_1)_P\vee(T_2)_P)\le d\,D_P(T_1,T_2)$, and the same for $\wedge$. By Lemma~\ref{lem:pairs}(2) with $\varepsilon=Q^{-60}$, $\mathrm d([\mathsf y]_P,(T_1)_P\vee(T_2)_P)\le Q^{-60}$ (resp.\ with $\wedge$) holds on $\mathcal S$ outside $6|\mathsf y|D_0Q^{60}\le6Q^{61}D_0\le\mu$, by $Q^{80}\rho_*D_0\le Q^{130}\rho_*^2D_0\le\mu$ ((iii)).

Outside $(4|\mathsf y_1|-1)\mu+(4|\mathsf y_2|-1)\mu+\mu\le(4|\mathsf y|-1)\mu$, Lemma~\ref{lem:symdist} gives
\[
 \mathrm d\bigl([\mathsf y]_P,R_{\mathsf y}(E)\bigr)\le\frac1{Q^{60}}+\sum_{i=1,2}\Bigl(\frac{|\mathsf y_i|}{Q^{32}}+\frac{|\mathsf y_i|-1}{Q^{60}}\Bigr)=\frac{|\mathsf y|}{Q^{32}}+\frac{|\mathsf y|-1}{Q^{60}} .
\]

\emph{Step 3: indicators.} For $A,B$ in $\mathfrak L$ or $\mathfrak L_P$, the joint law of $(\mathbf 1_A,\mathbf 1_B)$ is carried by $\{0,1\}^2$, with $\gamma(\{(1,1)\})=\lambda(A\wedge B)$ and marginals $\lambda(A),\lambda(B)$ at $1$ (Lemmas~\ref{bt:lem:joint}, \ref{rp:lem:coupling}); hence
\begin{equation}\label{c0:eq:distind}
 \operatorname{dist}(\mathbf 1_A,\mathbf 1_B)^2=\gamma(\{u\ne v\})=\lambda(A)+\lambda(B)-2\lambda(A\wedge B)=\mathrm d(A,B).
\end{equation}
By (M2), $(\mathbf 1_T)_P=\mathbf 1_{T_P}$. So, on $\mathcal S$ outside $4Q\mu$, for every reduction $E$ of $Z^0$ with closeness $90\pi$, by \eqref{c0:eq:exind} for $\mathsf y=\mathsf x$ and $|\mathsf x|\le Q$,
\[
 \operatorname{dist}\bigl((\mathbf 1_T)_P,\mathbf 1_{R_{\mathsf x}(E)}\bigr)\le\Bigl(\frac{2Q}{Q^{32}}\Bigr)^{1/2}\le Q^{-15}.
\]

\emph{Step 4: moving by $h^{-1}$.} If $v=\ast$, $h=1$. Otherwise $\Pr(h\cdot Z^0\ne\phi_{c_v}(Z^0))\le\pi$ by (Q5) of Proposition~\ref{inp:qchar0}, with $\phi_{c_v}$ as in Lemma~\ref{rp:lem:frames}, whose inverse is $\phi_{-c_v}$. Let $E$ be a reduction of $Z^0$ with closeness $10\pi$, and put $E'=\phi_{-c_v}(h\cdot E)$. By Lemma~\ref{rp:lem:unif}(1),(2), $E'$ is jointly uniform, and
\[
 \Pr(E'\ne Z^0)\le\Pr\bigl(h\cdot E\ne\phi_{c_v}(Z^0)\bigr)\le\Pr(h\cdot E\ne h\cdot Z^0)+\Pr\bigl(h\cdot Z^0\ne\phi_{c_v}(Z^0)\bigr)\le11\pi,
\]
all modulo $P^n$. Put $x=h^{-1}\cdot\mathbf 1_{R_{\mathsf x}(E')}$. If $k\in\mathcal G$ fixes every $E_{\alpha,I}$, then $hkh^{-1}\cdot E'=\phi_{-c_v}(hk\cdot E)=E'$, since the action commutes with $\phi_{-c_v}$; by Step 1, $hkh^{-1}$ fixes $R_{\mathsf x}(E')$, so $k\cdot x=x$. By (M0), (M2), ($\Phi$5) and Step 3 for $E'$, outside $4Q\mu\le Q^{10}\mu$,
\[
 \operatorname{dist}\bigl((\mathbf 1_{h^{-1}T})_P,x\bigr)=\operatorname{dist}\bigl(h^{-1}\cdot\mathbf 1_{T_P},h^{-1}\cdot\mathbf 1_{R_{\mathsf x}(E')}\bigr)\le Q^{-15}.
\]
Finally $\mathbf 1_{h^{-1}T}$ has steps $\mathcal V,h^{-1}T,0$ in $\mathfrak L^{\rm st}$, at the integer thresholds $0,1$, and $\deg\mathbf 1_{h^{-1}T}=-\deg T\le3QD_0\le Q^{10}\rho_*D_0$ (Lemma~\ref{bt:lem:bprops}(3), (G) of Proposition~\ref{bt:inp:building}); so it is $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded.
\end{proof}

\begin{lemma}[(L4)]\label{c0:lem:L4}
Under the hypotheses of Lemma~\ref{c0:lem:Ex}, (L4) holds.
\end{lemma}

\begin{proof}
Let $\mathsf x$, $v$ be as in (L4); $|\mathsf x|\le w=35m^3\le Q$. By Lemma~\ref{c0:lem:Ex}, $T=[\mathsf x]\in\mathfrak L^{\rm st}$ and $-\deg T\le Q^9D_0$. Let $h=g(c_v)$ and $T'=h^{-1}T\in\mathfrak L^{\rm st}$. By Lemma~\ref{c0:lem:Ex}, $\mathbf 1_{T'}$ satisfies the hypothesis of (Q2) with $e=Q^{-15}$. By (F4), \eqref{bt:eq:ind}, (Q2) and $\|\bar{\mathbf 1}_{T'}\|\le1$ (F1),
\[
 \sigma J\,\Psi_v(T)=\Phi_{h\Lambda_q}(T)=\Phi_{\Lambda_q}(T')=-\tilde\Phi_{\Lambda_q}(\mathbf 1_{T'})\le\frac{\lambda}{Q^{10}}J+\frac{\lambda}{Q^4}J+\frac{\lambda}{Q^{40}}J\le\frac{\lambda}{Q^3}J .
\]
Hence $\Psi_v(T)\le\frac{100}{57Q^3}\le\varepsilon$.
\end{proof}

\begin{lemma}[Distance from reductions]\label{c0:lem:dglobal}\label{c0:L7:lem:dglobal}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $T,T'\in\mathfrak L^{\rm st}$ with $4-\deg T,\,4-\deg T'\le4D_0$, $\varepsilon\ge0$, and assume $\mathrm d(T_P,T'_P)\le\varepsilon$ on $\mathcal S$ outside $m$, where $m+\mu<|\mathcal S|_d$. Then $\mathrm d(T,T')\le\varepsilon+2Q^{-60}$.
\end{lemma}

\begin{proof}
The reductions are those of Proposition~\ref{rp:inp:model}. By Lemma~\ref{c0:lem:degst}, $\sum_{P\in\mathcal B}D_P(T,T')\log P\le4-\deg T-\deg T'\le8D_0$ for every finite set $\mathcal B$ of primes and $\sum_\tau\mathrm d((T\vee T')_P,T_P\vee T'_P)\le d\,D_P(T,T')$, so by Lemma~\ref{lem:pairs}(2), $\mathrm d((T\vee T')_P,T_P\vee T'_P)\le Q^{-60}$ on $\mathcal S$ outside $16D_0Q^{60}\le Q^{80}\rho_*D_0\le\mu$ (Lemma~\ref{c0:lem:rhoD}).

By Lemma~\ref{lem:pairs}(1) there is a pair outside both exceptional sets. As $A\mapsto A_P$ is monotone, $T_P\vee T'_P\le(T\vee T')_P$, and by modularity and (M1),
\[
 \mathrm d(T,T')=2\lambda(T\vee T')-\lambda(T)-\lambda(T')=\mathrm d(T_P,T'_P)+2\bigl(\lambda((T\vee T')_P)-\lambda(T_P\vee T'_P)\bigr)\le\varepsilon+2Q^{-60}.\qedhere
\]
\end{proof}

\begin{lemma}[(L6) at the other points]\label{c0:lem:L6p}
Assume the hypotheses of Lemma~\ref{c0:lem:Ex} and (BL) of Proposition~\ref{c0:inp:realcalc}. Then (L6) holds for the atoms $\langle o',s,t,b\rangle$ of bounded type at $z\in V$ with $s\le t$, and for the atoms $\langle(v,0),s,t,b\rangle$ of bounded type at $\ast$, $v\in V_{\rm sm}$.
\end{lemma}

\begin{proof}
Let $\mathsf a$ be such an atom with weights $s,t$, $T_0=x(s,t)_{\ge l(s,t,b)}$, and write $\Phi=\Phi_{\Lambda_q}$. By (F4), $\deg hT=\deg T$ for $h\in\mathcal G$, $T\in\mathfrak L^{\rm st}$. For $T,T'\in\mathfrak L^{\rm st}$ with $\deg T=\deg T'$ and $n\in X_q$ with $\lambda_q(n)=0$, by Lemma~\ref{bt:lem:bprops}(3), (BL) and \eqref{c0:eq:distind},
\begin{equation}\label{c0:eq:Phicont}
 |\Phi_n(T)-\Phi_n(T')|=\log q\,\bigl|b(\mathbf 1_T;n)-b(\mathbf 1_{T'};n)\bigr|\le\log q\,\mathrm d(T,T')^{1/2}\operatorname{dist}(n,o_q).
\end{equation}

\emph{Closeness of translates.} Let $c\in\Z^{\iota\times\mathcal C}$ and $g,g'\in\mathcal G$ with $\Pr(g\cdot Z^0\ne Z^0[c])\le\pi$ and $\Pr(g'\cdot Z^0\ne Z^0[c'])\le\pi$, where either $c'=c$, or $c'=0$ and $s\le t$. Since $\mathsf a$ is of bounded type, $s,t\le1$ and $\max_\beta\max(s_\beta,t_\beta)\ge\frac12$.

By Proposition~\ref{rp:prop:transfer}(1) (with $w^0$ in place of $w^0(c)$ in the second case), $gT_0,g'T_0\in\mathfrak L^{\rm st}$, $4-\deg gT_0,\,4-\deg g'T_0\le3D_0$, and on $\mathcal S$ outside $6\mu$ both $(gT_0)_P$ and $(g'T_0)_P$ are within $Q^{-32}$ of the same step of $\xi_P(E,\tau(w^0(c)),\varpi(s,t))$ (resp.\ $\xi_P(E,\tau(w^0),\varpi(s,t))$) for a reduction $E$ with closeness $\pi\le90\pi$, which exists by Lemma~\ref{inp:engreal}.

By Lemma~\ref{lem:symdist}(1), $\mathrm d((gT_0)_P,(g'T_0)_P)\le2Q^{-32}$ there, and Lemma~\ref{c0:lem:dglobal} with $6\mu+\mu<|\mathcal S|_d$ gives
\begin{equation}\label{c0:eq:transl}
 \mathrm d(gT_0,g'T_0)\le2Q^{-32}+2Q^{-60}\le Q^{-30} .
\end{equation}
With (Q1),
\[
 \log q\,\mathrm d(gT_0,g'T_0)^{1/2}\operatorname{dist}(\Lambda_q,o_q)\le Q^{-15}Q^8\lambda J=\eta_7J.
\]
Below $\Phi_{\Lambda_q}(T_0)\ge-\eta_4J$ (Proposition~\ref{c0:prop:rep}), and $h\cdot o_q=o_q$, $\lambda_q(h\Lambda_q)=0$ for $h\in\mathcal G$ ((X4), (Bo)).

\emph{Atoms $\langle o',s,t,b\rangle$ at $z$, $s\le t$.} Here $[\mathsf a]=g(c_o)T_0=T_0$. Let $h=g(c_z)$; by Lemma~\ref{lem:engnum} and (Q5), $\Pr(h\cdot Z^0\ne Z^0[c_z])\le\pi$, so \eqref{c0:eq:transl} holds for $(g,g')=(h,1)$, $c=c_z$, $c'=0$. By (Q0), (F4), \eqref{c0:eq:Phicont} at $n=h\Lambda_q$ and $\operatorname{dist}(h\Lambda_q,o_q)=\operatorname{dist}(\Lambda_q,o_q)$,
\[
 \sigma J\,\Psi_z(T_0)=\Phi_{h\Lambda_q}(T_0)\ge\Phi_{h\Lambda_q}(hT_0)-\eta_7J=\Phi(T_0)-\eta_7J\ge-(\eta_4+\eta_7)J .
\]

\emph{Atoms $\langle(v,0),s,t,b\rangle$ at $\ast$, $v\in V_{\rm sm}$.} Here $[\mathsf a]=kT_0$ with $k=g(c_v)$. Since $e_v=0$, Lemma~\ref{lem:engnum} gives $c_{v,l,I}=q^{\epsilon_l}c^0_{v,l,I}$ with $|c^0_{v,l,I}|\le e^{J/Q^{12}}$; by (Q4) there is $h\in\mathcal G$ with $\log q\operatorname{dist}(h\Lambda_q,\Lambda_q)\le\eta_{10}J$ and $\Pr(h\cdot Z^0\ne Z^0[c_v])\le\pi$, and by (Q5) $\Pr(k\cdot Z^0\ne Z^0[c_v])\le\pi$.

So \eqref{c0:eq:transl} holds for $(g,g')=(k,h)$, $c=c'=c_v$. By (Q0), \eqref{c0:eq:Phicont} at $n=\Lambda_q$, (F4) and (B1) of Proposition~\ref{prop:liouvillebt},
\[
 \sigma J\,\Psi_\ast(kT_0)=\Phi(kT_0)\ge\Phi(hT_0)-\eta_7J=\Phi_{h^{-1}\Lambda_q}(T_0)-\eta_7J\ge\Phi(T_0)-(\eta_7+\eta_{10})J\ge-(\eta_4+\eta_7+\eta_{10})J .
\]

In both cases $\Psi\ge-2\eta_4J/(\sigma J)\ge-\frac{200}{57Q^4}\ge-\varepsilon$, as $\sigma\ge\frac{57}{100}\lambda$ and $Q=100m^3$.
\end{proof}

\begin{proposition}\label{c0:prop:bd}
Assume (G), (BL) of Proposition~\ref{c0:inp:realcalc}, the hypotheses of Proposition~\ref{bt:prop:bary}, $t^2\le J/Q^{60}$ and the hypotheses of Lemma~\ref{c0:lem:Ex}, with $[\cdot]$ as in Proposition~\ref{c0:prop:rep}. Then (Bd) of Proposition~\ref{inp:engchar0} holds, as do (Rep), (Cl1) and (Cl3).
\end{proposition}

\begin{proof}
By (Bd), we must prove (L4), (L6), (L7). (L4) is Lemma~\ref{c0:lem:L4}. (L6): by \S\ref{ec:sss:lift}, an atom $\langle(v,\epsilon_0),s,t,b\rangle$ of bounded type is based at $z\in V$ iff $(v,\epsilon_0)=(z,1)$, or $(v,\epsilon_0)=o'$ and $s\le t$; it is based at $\ast$ iff $\epsilon_0=0$, and then $v\in V_{\rm sm}$.

The case $(z,1)$ at $z$ and the case $o'$ at $\ast$ are Lemma~\ref{c0:lem:L6} (with $u=z=v$, resp.\ $u=\ast$, $c_o=0=c_\ast$); the case $o'$, $s\le t$, at $z$ and the case $(v,0)$, $v\in V_{\rm sm}$, at $\ast$ are Lemma~\ref{c0:lem:L6p}, whose hypotheses (BL) and those of Lemma~\ref{c0:lem:Ex} are assumed. (L7) is Lemma~\ref{c0:inp:bd}; (Rep) is Proposition~\ref{c0:prop:rep}; (Cl1), (Cl3) are Lemma~\ref{c0:lem:cls}.
\end{proof}

\subsection{The bound (L7)}\label{c0:sss:L7}
We prove (L7) (Lemma~\ref{c0:inp:bd}). The two steps of (L7) are compared through a barycentre $C$ of $k_{\rm b}$ translates of the realized filtration $x(1_{\beta_0},0)$: the step of $C$ at the point $0$ is close to the first step, the step of $C$ at the point $-\operatorname{val}(c_l)$, lowered by $G_fk_{\rm b}$, is close to the second step, and the defect between the two steps of $C$ is bounded by a difference of degrees.

The barycentre $C$ is the value of a pencil of filtrations (Definition~\ref{c0:L7:def:pencil}); its level property is Proposition~\ref{c0:L7:prop:level}, proved from the degree axioms over $F$ (Lemma~\ref{c0:L7:lem:degF}), a Taylor lemma and a local comparison, and its realization is Proposition~\ref{bt:prop:bary}; the comparisons of steps use Lemma~\ref{rp:lem:round}, Proposition~\ref{rp:prop:transfer} and Lemma~\ref{c0:lem:dglobal}, and the difference of degrees is bounded by Lemmas~\ref{c0:L7:lem:xbd} and~\ref{c0:L7:lem:deg}.

Lemmas~\ref{c0:L7:lem:loc}--\ref{c0:L7:lem:slope} and Proposition~\ref{c0:L7:prop:level} use only the model of Definition~\ref{c0:def:char0data} and no item of Proposition~\ref{inp:engchar0}; from Proposition~\ref{bt:prop:bary} on we assume the hypotheses of Lemma~\ref{c0:lem:Ex}, with $[\cdot]$ as in Proposition~\ref{c0:prop:rep}; then (Cls) and (Rep) hold by Lemmas~\ref{c0:lem:cls}, \ref{c0:lem:cl24} and Proposition~\ref{c0:prop:rep}.

Let $k_{\rm b}=Q^{122}$, $\rho_0$ and $D_1$ be as in Lemma~\ref{ea:lem:srcnum} (where $k_{\rm b}$ is written $k$); the index distinguishes $k_{\rm b}$ from the integer $k$ of $\mathcal T$.

\emph{Unnormalized defects.} For $0\ne a\in\OO_F$ and $S,S'\in\mathfrak L$ put $\Delta^\sharp_a(S,S')=\sigma J\,\Delta_a(S,S')$, with $\Delta_a$ as in \eqref{eq:iotaDelta}. By Lemma~\ref{lem:formalaxioms}(2), \eqref{eq:nuh}, $\operatorname{rel}\le\mathrm d$ and $\operatorname{rel}\le\lambda(\mathcal V)=1$, for all $S,S',S''$ and $G\in\N$,
\begin{equation}\label{c0:L7:eq:Dsharp}
\begin{gathered}
 0\le\Delta^\sharp_{a^G}(S,S')\le G\,\nu(a)\operatorname{rel}(S,S')\le G\,\nu(a)\min\bigl(1,\mathrm d(S,S')\bigr),\\
 \Delta^\sharp_a(S,S'')\le\Delta^\sharp_a(S,S')+\Delta^\sharp_a(S',S'') .
\end{gathered}
\end{equation}

\emph{Translated matrices.} Let $\beta_0=(l,0)$ be a basic index with $n_l=1$ and $c\in\Z^{\iota\times\mathcal C}$. For $a\in\OO_F$ let $\gamma^c(a)\in\OO_F^{\{\beta\}}$ be given by $\gamma^c(a)_\beta=\operatorname{val}(c_{l'})$ $(\beta=(l',h)\ne\beta_0)$ and $\gamma^c(a)_{\beta_0}=\operatorname{val}(c_l)+a$, and put $w^c_a=T_{\gamma^c(a)}w^0$, with $(\operatorname{top},\operatorname{bot})$ as in Lemma~\ref{rp:lem:frames}(3). Since $\beta_\varnothing=1$ and $\beta_0$ is the only basic index $(l,h)$, Lemma~\ref{rp:lem:frames}(3) gives
\begin{equation}\label{c0:L7:eq:wa}
 w^c_0=w^0(c),\qquad w^c_v=w^0\bigl(c+v\,e_{l,\varnothing}\bigr)\ (v\in\Z),\qquad w^c_{-\operatorname{val}(c_l)}=w^0(c^\flat),
\end{equation}
where $e_{l,\varnothing}$ is the unit vector at $(l,\varnothing)$ and $c^\flat$ is $c$ with $c_l$ replaced by $0$.

\emph{Local objects.} For a prime $\ell$ we use the length category $(W_\ell,\mathcal D_\ell,\operatorname{rel}_\ell)$ over $\Z$ of (RM2), which satisfies (C1)--(C6) but possibly not (C7). For $0\ne a\in\OO_F$ put $a\,o_\ell=\mathrm L_a\operatorname{loc}_\ell(W_F)\in\mathcal D_\ell([d])$. For an integer matrix $t\in\Z^{\kappa\times\iota}$ and $S\in\mathcal D_F(\iota)$ put, with $t^\flat=t\otimes1_d$ and $\mathrm D^\Q_\ell$ as in (RM2),
\[
 \delta^F_\ell(t,S)=\frac1d\,\mathrm D^\Q_\ell(t^\flat,S)=\frac1d\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(t^\flat S),\,t^\flat\operatorname{loc}_\ell(S)\bigr),\qquad \delta_F(t,S)=\sum_\ell\log\ell\cdot\delta^F_\ell(t,S),
\]
and for $S\in\mathrm{St}_\Q(\iota)$ put $\delta_\Q(t,S)=\sum_\ell\log\ell\cdot\mathrm D^\Q_\ell(t,S)$, as in Proposition~\ref{c0:prop:degQ}. We write $tS$ for $t^\flat S$ when $S\in\mathcal D_F(\iota)$.

\begin{lemma}[Local objects]\label{c0:L7:lem:loc}
Let $\ell$ be a prime, $\mu,\mu'$ finite sets, $A,B\in\mathcal D_\ell(\mu)$, $A',B'\in\mathcal D_\ell(\mu')$, $t$ an integer matrix with $|\mu|$ columns, $c\in GL_\mu(\Z)$ and $S\in\mathcal D_\Q(\mu)$.
\begin{enumerate}
\item $\operatorname{rel}_\ell(A,Y)\le\operatorname{rel}_\ell(A,B)$ for $B\subseteq Y$; $\operatorname{rel}_\ell(tA,tB)\le\operatorname{rel}_\ell(A,B)$; and $\operatorname{rel}_\ell(A,C)=\operatorname{rel}_\ell(A,B)+\operatorname{rel}_\ell(B,C)$ for $C\subseteq B\subseteq A$.
\item $\operatorname{loc}_\ell(cS)=c\operatorname{loc}_\ell(S)$ and $\operatorname{rel}_\ell(cA,cB)=\operatorname{rel}_\ell(A,B)$.
\item $\operatorname{rel}_\ell(A\oplus A',B\oplus B')=\operatorname{rel}_\ell(A,B)+\operatorname{rel}_\ell(A',B')$.
\item $X\in\mathcal D_F(\{1\}),\quad b\in\OO_F \Longrightarrow \mathrm L_b\operatorname{loc}_\ell(X)\subseteq\operatorname{loc}_\ell(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first assertion is \eqref{c0:eq:relmono}, which uses only (C3), (C4). By (C5) with $B'=tB$ and by $B\subseteq t^{-1}tB$,
\[
 \operatorname{rel}_\ell(tA+tB,tB)=\operatorname{rel}_\ell(A,t^{-1}tB)\le\operatorname{rel}_\ell(A,B),
\]
and $\operatorname{rel}_\ell(tA+tB,tB)=\operatorname{rel}_\ell(tA,tB)$ by (C5) with the identity matrix. The last assertion is (C4).

(2) By (RM2), $c\operatorname{loc}_\ell(S)\subseteq\operatorname{loc}_\ell(cS)$ and $c^{-1}\operatorname{loc}_\ell(cS)\subseteq\operatorname{loc}_\ell(S)$; apply $c$ to the second inclusion. By (1) for $c$ and for $c^{-1}$, $\operatorname{rel}_\ell(cA,cB)=\operatorname{rel}_\ell(A,B)$.

(3) Let $j,j'$ be the coordinate inclusions. Then $(A\oplus A')\cap(B\oplus B')=(A\cap B)\oplus(A'\cap B')$ and
\[
 (A\cap B)\oplus(A'\cap B')\subseteq(A\cap B)\oplus A'\subseteq A\oplus A',\qquad A\oplus A'=jA+Y_1,\quad (A\cap B)\oplus A'=j'A'+Y_2,
\]
with $Y_1=(A\cap B)\oplus A'$, $Y_2=(A\cap B)\oplus(A'\cap B')$, $j^{-1}Y_1=A\cap B$, $j'^{-1}Y_2=A'\cap B'$. By (C3), (C4), (C5) and (C3) again,
\[
\begin{aligned}
 \operatorname{rel}_\ell(A\oplus A',B\oplus B')&=\operatorname{rel}_\ell(jA+Y_1,Y_1)+\operatorname{rel}_\ell(j'A'+Y_2,Y_2)\\
 &=\operatorname{rel}_\ell(A,A\cap B)+\operatorname{rel}_\ell(A',A'\cap B')=\operatorname{rel}_\ell(A,B)+\operatorname{rel}_\ell(A',B').
\end{aligned}
\]

(4) By (RM2) and monotonicity,
\[
 \mathrm L_b\operatorname{loc}_\ell(X)\subseteq\operatorname{loc}_\ell(\mathrm L_bX)\subseteq\operatorname{loc}_\ell(X),
\]
as $\mathrm L_bX\subseteq X$ (Definition~\ref{c0:def:nfmodel}(1)).
\end{proof}

\begin{lemma}[Degree axioms over $F$]\label{c0:L7:lem:degF}
Let a rational model satisfying the column bound and the integral scalar law be given, with $\deg_\Q$ as in Proposition~\ref{c0:prop:degQ} and $\deg_F$ as in Definition~\ref{c0:def:nfmodel}(5). Let
\[
 S\in\mathrm{St}_F(\iota),\qquad S'\in\mathrm{St}_F(\iota'),\qquad t\in\Z^{\kappa\times\iota}.
\]
\begin{enumerate}
\item[(DF1)] $\deg_FS\le0$ and $\deg_F(0)=\deg_F(W_F^\iota)=0$.
\item[(DF2)] $\deg_F(S\oplus S')=\deg_FS+\deg_FS'$, and $\deg_F(\sigma S)=\deg_FS$ for the matrix $\sigma$ of a bijection $\iota\to\iota'$.
\item[(DF3)] If $t$ is injective on $\Q^\iota$, then $\delta_F(t,S)<\infty$ and, with $|t|$ and $w(t)$ as in (D4),
\[
 \deg_FS+\delta_F(t,S)-\lambda_F(S)\log|t|-w(t)\le\deg_F(tS).
\]
\item[(DF4)] If $\iota=\iota_1\sqcup\iota_2$, $\pi$ is the projection to $W_F^{\iota_1}$ and $S^{\iota_2}=j_{\iota_2}^{-1}S$ for the inclusion $j_{\iota_2}$ of $W_F^{\iota_2}$, then
\[
 \deg_FS+\delta_F(\pi,S)-|\iota|\log2\le\deg_F(S^{\iota_2})+\deg_F(\pi S).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For $X\in\mathrm{St}_F(\iota)$ put $\Xi(X)=(1_\iota\otimes C)(X\oplus X)\in\mathrm{St}_\Q(\iota\times[2d])$ (Lemma~\ref{c0:lem:nfmodel}(2)), so that $\deg_FX=\deg_\Q\Xi(X)/(2d)$. Under $[2d]=[d]\sqcup[d]$, $t\otimes1_{2d}=t^\flat\oplus t^\flat$, and
\[
 (t\otimes1_{2d})(1_\iota\otimes C)=t\otimes C=(1_\kappa\otimes C)(t\otimes1_{2d}).
\]
Hence
\begin{equation}\label{c0:L7:eq:Xi}
 (t\otimes1_{2d})\,\Xi(X)=\Xi(tX),\qquad \lambda_\Q(\Xi(X))=2\lambda_\Q(X)=2d\,\lambda_F(X),
\end{equation}
the second by Lemma~\ref{c0:lem:lambda}(4) for $1_\iota\otimes C$ and its inverse and Lemma~\ref{c0:lem:lambda}(5). By Lemma~\ref{c0:L7:lem:loc}(2) and (RM2), $\operatorname{loc}_\ell\Xi(X)=(1_\iota\otimes C)(\operatorname{loc}_\ell X\oplus\operatorname{loc}_\ell X)$, so $(t\otimes1_{2d})\operatorname{loc}_\ell\Xi(X)=(1_\kappa\otimes C)(t^\flat\operatorname{loc}_\ell X\oplus t^\flat\operatorname{loc}_\ell X)$, and Lemma~\ref{c0:L7:lem:loc}(2),(3) give
\begin{equation}\label{c0:L7:eq:DXi}
 \mathrm D^\Q_\ell\bigl(t\otimes1_{2d},\Xi(X)\bigr)=2\,\mathrm D^\Q_\ell(t^\flat,X)=2d\,\delta^F_\ell(t,X),\qquad \delta_\Q\bigl(t\otimes1_{2d},\Xi(X)\bigr)=2d\,\delta_F(t,X).
\end{equation}

(DF1) is Lemma~\ref{c0:lem:nfmodel}(3). (DF2) After a permutation of coordinates, $\Xi(S\oplus S')=\Xi(S)\oplus\Xi(S')$ and $\Xi(\sigma S)=(\sigma\otimes1_{2d})\Xi(S)$; apply (D3).

(DF3) If $t$ is injective, so is $t\otimes1_{2d}$, with $|t\otimes1_{2d}|=|t|$ and $w(t\otimes1_{2d})=2d\,w(t)$, since each covector of $t$ gives $2d$ covectors with the same nonzero entries. By (D4) for $t\otimes1_{2d}$ and $\Xi(S)$, \eqref{c0:L7:eq:Xi} and \eqref{c0:L7:eq:DXi},
\[
 2d\bigl(\deg_FS+\delta_F(t,S)-\lambda_F(S)\log|t|-w(t)\bigr)\le\deg_\Q\Xi(tS)=2d\deg_F(tS).
\]

(DF4) Let $\sigma$ be the permutation matrix of $\iota\times[2d]=(\iota_1\times[2d])\sqcup(\iota_2\times[2d])$, $Y=\sigma\,\Xi(S)$, and let $\pi'$, $j'$ be the projection to and the inclusion of the two blocks. Then $\pi'\sigma=\pi\otimes1_{2d}$ and $\sigma^{-1}j'=j_{\iota_2}\otimes1_{2d}$, so $\pi'Y=\Xi(\pi S)$ by \eqref{c0:L7:eq:Xi}, and, as $1_\iota\otimes C$ is invertible and commutes with $j_{\iota_2}\otimes1_{2d}$ up to $1_{\iota_2}\otimes C$,
\[
\begin{aligned}
 j'^{-1}Y&=(1_{\iota_2}\otimes C)\bigl((j_{\iota_2}\otimes1_{2d})^{-1}(S\oplus S)\bigr)\\
 &=(1_{\iota_2}\otimes C)(S^{\iota_2}\oplus S^{\iota_2})=\Xi(S^{\iota_2}).
\end{aligned}
\]
By Lemma~\ref{c0:L7:lem:loc}(2), $\mathrm D^\Q_\ell(\pi',Y)=\mathrm D^\Q_\ell(\pi\otimes1_{2d},\Xi(S))$, so $\delta_\Q(\pi',Y)=2d\,\delta_F(\pi,S)$ by \eqref{c0:L7:eq:DXi}. (D5) for $Y$, (D3) and division by $2d$ give (DF4).
\end{proof}

\emph{Polynomials.} For $e\in\N$ put $[e]=\{0,\dots,e-1\}$ and identify $W_F^{[e]}$ with the polynomials $P=\sum_{i<e}p_iX^i$, $p_i\in W_F$; $W_F^{[e]}\subseteq W_F^{[e+1]}$ by $p_e=0$, and $W_F^{[0]}=0$. A polynomial $f\in F[X]$ acts by $P\mapsto fP$, and for $a\in F$
\[
\begin{gathered}
 P(a)=\operatorname{ev}_aP=\sum_ia^ip_i,\qquad c_j(P;a)=\sum_i\binom ij a^{i-j}p_i,\\
 P=\sum_jc_j(P;a)(X-a)^j,\qquad c_j(fP;a)=\sum_{m\le j}c_{j-m}(f;a)\,c_m(P;a).
\end{gathered}
\]
The maps $\operatorname{ev}_a$, $c_j(\cdot;a)$ and $P\mapsto fP$ are given by matrices over $F$, integral if $a\in\OO_F$ and $f\in\OO_F[X]$; $\operatorname{ev}_0=c_0(\cdot;0)$ is the projection to the coordinate $0$.

\begin{definition}[Pencils]\label{c0:L7:def:pencil}
Let $k,R\ge1$ be integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, and $y_1,\dots,y_k\in\mathfrak F^{\rm st}$ with integer steps and $R$-bounded: $(y_v)_{\ge x}=(y_v)_{\ge\lceil x\rceil}$, $(y_v)_{\ge-R}=W_F$, $(y_v)_{\ge R+1}=0$. For $e\in\N$ put
\[
 W_e=\bigl\{P\in W_F^{[e]}:\ c_j(P;N_v)\in(y_v)_{\ge R-j}\ \ (1\le v\le k,\ 0\le j<e)\bigr\},
\]
and for $a\in\OO_F\setminus\{N_1,\dots,N_k\}$ let $C(a)$ be the family
\[
 C(a)_{\ge x}=\operatorname{ev}_aW_{e(x)},\qquad e(x)=\max\bigl(0,\,kR-\lceil x\rceil+1\bigr)\qquad(x\in\R).
\]
\end{definition}

\begin{lemma}\label{c0:L7:lem:pencil}
In Definition~\ref{c0:L7:def:pencil}:
\begin{enumerate}
\item $W_e\in\mathrm{St}_F([e])$, $W_e\subseteq W_{e+1}$, and $fW_e\subseteq W_{e+\delta}$ for $f\in\OO_F[X]$ of degree at most $\delta$.
\item For $a\in\OO_F\setminus\{N_v\}$, $C(a)\in\mathfrak F^{\rm st}$ is $kR$-bounded with integer steps, $C(a)_{\ge kR-j}=\operatorname{ev}_aW_{j+1}$ $(j\ge0)$, and $\operatorname{ev}_aW_e=W_F$ for $e\ge2kR+1$.
\item For $Q_1\in W_F^{[e]}$, $XQ_1\in W_{e+1}$ if and only if $Q_1\in W_e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $T_v\in\Z^{[e]\times[e]}$ be the matrix of $P\mapsto(c_j(P;N_v))_{j<e}$. Then
\[
 W_e=\bigcap_vT_v^{-1}\Bigl(\bigoplus_{j<e}(y_v)_{\ge R-j}\Bigr)\in\mathrm{St}_F([e]).
\] For $P\in W_e$, $c_j(P;N_v)=0$ for $j\ge e$, so $P\in W_{e+1}$. For $f$ and $P\in W_e$, $fP\in W_F^{[e+\delta]}$ and $c_j(fP;N_v)=\sum_{m\le j}c_{j-m}(f;N_v)c_m(P;N_v)\in(y_v)_{\ge R-j}$, as $(y_v)_{\ge R-m}\subseteq(y_v)_{\ge R-j}$ for $m\le j$ and $(y_v)_{\ge R-j}$ is an $F$-subspace (Lemma~\ref{c0:lem:nfmodel}(1)).

(2) By (1), $e\mapsto\operatorname{ev}_aW_e$ is increasing, $x\mapsto e(x)$ is nonincreasing, and $C(a)_{\ge x}=C(a)_{\ge\lceil x\rceil}$; $C(a)_{\ge x}=\operatorname{ev}_aW_0=0$ for $x>kR$. Let
\[
 w\in W_F,\qquad P=\prod_v(X-N_v)^{2R}w\in W_F^{[2kR+1]}.
\]
Then $c_j(P;N_v)=0$ for $j<2R$, and $(y_v)_{\ge R-j}=W_F$ for $j\ge2R$; so $P\in W_{2kR+1}$ and $P(a)=\prod_v(a-N_v)^{2R}w$ with $\prod_v(a-N_v)^{2R}\ne0$.

As $\operatorname{ev}_aW_e$ is an $F$-subspace, $\operatorname{ev}_aW_e=W_F$ for $e\ge2kR+1$, i.e.\ $C(a)_{\ge x}=W_F$ for $x\le-kR$. The steps $\operatorname{ev}_aW_e$ are standard by (1), as $\operatorname{ev}_a$ is a matrix over $F$ and $\mathrm{St}_F$ is closed under images by matrices over $F$ (Definition~\ref{c0:def:nfmodel}(2)).

(3) If $Q_1\in W_e$, then $XQ_1\in W_{e+1}$ by (1). Conversely, $X=N_v+(X-N_v)$ gives $c_j(XQ_1;N_v)=N_vc_j(Q_1;N_v)+c_{j-1}(Q_1;N_v)$, so
\[
 c_j(Q_1;N_v)=N_v^{-1}\bigl(c_j(XQ_1;N_v)-c_{j-1}(Q_1;N_v)\bigr)\qquad(c_{-1}=0),
\]
and induction on $j<e$ gives $c_j(Q_1;N_v)\in(y_v)_{\ge R-j}$, as $(y_v)_{\ge R-j+1}\subseteq(y_v)_{\ge R-j}$.
\end{proof}

\begin{lemma}[Taylor coefficients]\label{c0:L7:lem:taylor}
In Definition~\ref{c0:L7:def:pencil}, let $a\in\OO_F\setminus\{N_v\}$, $e,i\in\N$ and $P\in W_e$. Then $c_i(P;a)\in\operatorname{ev}_aW_{e+i(k-1)}$.
\end{lemma}

\begin{proof}
Let $\Pi=\prod_v(X-N_v)\in\Z[X]$ and $\mathcal D_\Pi P=\Pi P'$. Write $\Pi=(X-N_v)\pi_v$. Then $\Pi P'=\pi_v\sum_jj\,c_j(P;N_v)(X-N_v)^j$, so
\[
 c_m(\Pi P';N_v)=\sum_{j\le m}c_{m-j}(\pi_v;N_v)\,j\,c_j(P;N_v)\in(y_v)_{\ge R-m},
\]
and $\mathcal D_\Pi W_e\subseteq W_{e+k-1}$. By induction on $i$, $\mathcal D_\Pi^iP=\sum_{m\le i}f_{i,m}P^{(m)}$ with $f_{i,m}\in\Z[X]$ and $f_{i,i}=\Pi^i$, since $\mathcal D_\Pi(fP^{(m)})=\Pi f'P^{(m)}+\Pi fP^{(m+1)}$. Assume $P^{(m)}(a)=m!\,c_m(P;a)\in\operatorname{ev}_aW_{e+m(k-1)}$ for $m<i$. Then
\[
 \Pi(a)^i\,P^{(i)}(a)=\operatorname{ev}_a\bigl(\mathcal D_\Pi^iP\bigr)-\sum_{m<i}f_{i,m}(a)P^{(m)}(a)\in\operatorname{ev}_aW_{e+i(k-1)},
\]
by (1) of Lemma~\ref{c0:L7:lem:pencil}. As $\Pi(a)^ii!\ne0$, $c_i(P;a)\in\operatorname{ev}_aW_{e+i(k-1)}$.
\end{proof}

\begin{lemma}[Local comparison]\label{c0:L7:lem:loccomp}
In Definition~\ref{c0:L7:def:pencil}, let $a\in\OO_F\setminus\{0,N_1,\dots,N_k\}$, $0\ne u\in\OO_F$ with $u\mid a$, $G\in\N$, $e\ge1$ and $\ell$ a prime. Then
\[
 \operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(\operatorname{ev}_0W_e),\ \operatorname{loc}_\ell(\operatorname{ev}_aW_{e+Gk})+u^Go_\ell\bigr)\le d\,\delta^F_\ell(\operatorname{ev}_0,W_e).
\]
\end{lemma}

\begin{proof}
Let $\tau_i\in\OO_F^{1\times[e]}$ be the matrix of $c_i(\cdot;a)$. Since $P(0)=\sum_{i<e}(-a)^ic_i(P;a)$, $\operatorname{ev}_0^\flat=\sum_{i<e}\mathrm L_{(-a)^i}\tau_i^\flat$ as integer matrices. Put
\[
 Y=\operatorname{loc}_\ell(\operatorname{ev}_aW_{e+Gk})+u^Go_\ell,\qquad x\in\operatorname{loc}_\ell(W_e).
\]
\begin{itemize}
\item $i<G$: by (RM2), monotonicity and Lemma~\ref{c0:L7:lem:taylor} with $i(k-1)\le Gk$,
\[
 \tau_i^\flat x\in\operatorname{loc}_\ell(\tau_i^\flat W_e)\subseteq\operatorname{loc}_\ell(\operatorname{ev}_aW_{e+Gk}),
\]
and $\mathrm L_{(-a)^i}\tau_i^\flat x\in\operatorname{loc}_\ell(\operatorname{ev}_aW_{e+Gk})$ by Lemma~\ref{c0:L7:lem:loc}(4).
\item $i\ge G$: $(-a)^i=u^Gb$ with $b\in\OO_F$; $\tau_i^\flat x\in\operatorname{loc}_\ell(W_F)$ and $\mathrm L_b\tau_i^\flat x\in\operatorname{loc}_\ell(W_F)$ by Lemma~\ref{c0:L7:lem:loc}(4), so $\mathrm L_{(-a)^i}\tau_i^\flat x\in u^Go_\ell$.
\end{itemize}
Hence $\operatorname{ev}_0^\flat\operatorname{loc}_\ell(W_e)\subseteq Y$, and Lemma~\ref{c0:L7:lem:loc}(1) gives
\[
\begin{aligned}
 \operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(\operatorname{ev}_0W_e),Y\bigr)&\le\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(\operatorname{ev}_0W_e),\operatorname{ev}_0^\flat\operatorname{loc}_\ell(W_e)\bigr)\\
 &=d\,\delta^F_\ell(\operatorname{ev}_0,W_e).
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Slope inequality]\label{c0:L7:lem:slope}
In Definition~\ref{c0:L7:def:pencil}, with $x=kR$ and $\Lambda_0=\log(2Hx)$,
\[
 \sum_{e=1}^{2kR}\delta_F(\operatorname{ev}_0,W_e)\le\sum_{v=1}^k\deg y_v-\deg C(0)+29\,x^2\Lambda_0 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: one step.} Let $1\le e\le2kR$. Apply (DF4) to $W_e\subseteq W_F^{[e]}$ with $\iota_1=\{0\}$, $\iota_2=[e]\setminus\{0\}$: here $\pi=\operatorname{ev}_0$, $\pi W_e=C(0)_{\ge kR+1-e}$ by Lemma~\ref{c0:L7:lem:pencil}(2), and $W_e^{\iota_2}=\{Q_1:XQ_1\in W_e\}$ is $W_{e-1}$ after the shift $i\mapsto i-1$ of coordinates (Lemma~\ref{c0:L7:lem:pencil}(3)). By (DF2),
\[
 \deg_FW_e+\delta_F(\operatorname{ev}_0,W_e)-e\log2\le\deg_FW_{e-1}+\deg_FC(0)_{\ge kR+1-e}.
\]
Summing over $e$, with $\deg_FW_0=0$ (DF1) and $\deg C(0)=-\sum_{m=1-kR}^{kR}\deg_FC(0)_{\ge m}$ ((viii) before Proposition~\ref{inp:qchar0}, Lemma~\ref{c0:L7:lem:pencil}(2)),
\begin{equation}\label{c0:L7:eq:sum}
 \sum_{e=1}^{2kR}\delta_F(\operatorname{ev}_0,W_e)\le-\deg_FW_{2kR}-\deg C(0)+x(2x+1)\log2 .
\end{equation}

\emph{Step 2: the lower bound for $\deg_FW_{2kR}$.} Let $e=2kR$, $\mu=\{(v,j):1\le v\le k,\ 0\le j<2R\}$, $|\mu|=2x$, $t\in\Z^{\mu\times[e]}$ the matrix of $P\mapsto(c_j(P;N_v))_{(v,j)}$ and
\[
 \Lambda=\bigoplus_{(v,j)\in\mu}(y_v)_{\ge R-j},\qquad S_0=W_F^{[e]}\oplus\Lambda,\qquad M=(t\ \ -1_\mu),\qquad g=\begin{pmatrix}1\\ M\end{pmatrix}.
\]
Since $(y_v)_{\ge R-j}=W_F$ for $j\ge2R$, $W_e=\{P:tP\in\Lambda\}$. By (DF2), (DF1) and (viii),
\[
 \deg_FS_0=\deg_F\Lambda=\sum_v\sum_{m=1-R}^R\deg_F(y_v)_{\ge m}=-\sum_v\deg y_v.
\]
The entries of $t$ are $\binom ij N_v^{i-j}$, $i<e$, so $|g|\le(2H)^{e-1}$; $g$ is injective; $\lambda_F(S_0)\le e+|\mu|=4x$; and $g$ has $4x$ covectors with one nonzero entry and $2x$ covectors with at most $e+1$ nonzero entries, so $w(g)\le4x\log2+2x\log(2x+2)$.
\begin{itemize}
\item (DF3) for $g$, $S_0$ and $\delta_F\ge0$: $\deg_F(gS_0)\ge-\sum_v\deg y_v-8x^2\log(2H)-4x\log2-2x\log(2x+2)$.
\item (DF4) for $gS_0\subseteq W_F^{([e]\sqcup\mu)\sqcup\mu}$ with $\iota_1$ the last copy of $\mu$: $\pi(gS_0)=MS_0$, and $(gS_0)^{\iota_2}=\Gamma:=\{z\in S_0:Mz=0\}=\{(P,tP):tP\in\Lambda\}$. By (DF1) for $MS_0$, $\deg_F(gS_0)-6x\log2\le\deg_F\Gamma$.
\item (DF4) for $\Gamma\subseteq W_F^{[e]\sqcup\mu}$ with $\iota_1=[e]$: $\pi\Gamma=W_e$ and $\Gamma^{\mu}=0$. By (DF1), $\deg_F\Gamma-4x\log2\le\deg_FW_e$.
\end{itemize}
Hence
\[
 -\deg_FW_{2kR}\le\sum_v\deg y_v+8x^2\log(2H)+14x\log2+2x\log(2x+2).
\]

\emph{Step 3: constants.} As $H,x\ge1$: $\log2\le\Lambda_0$, $\log(2H)\le\Lambda_0$ and $2x+2\le4x^2\le(2Hx)^2$. With \eqref{c0:L7:eq:sum},
\[
\begin{aligned}
 \sum_{e=1}^{2kR}\delta_F(\operatorname{ev}_0,W_e)&\le\sum_v\deg y_v-\deg C(0)+\bigl(8x^2+14x+4x+2x^2+x\bigr)\Lambda_0\\
 &\le\sum_v\deg y_v-\deg C(0)+29x^2\Lambda_0 .
\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}[Level property]\label{c0:L7:prop:level}
In Definition~\ref{c0:L7:def:pencil}, let $N_v=v$ $(1\le v\le k)$ and $H=k$. Let $a\in\OO_F\setminus\{0,1,\dots,k\}$, $0\ne u\in\OO_F$ with $u\mid a$, $G,L\in\N$ with $L\ge1$, and $i_0\in\Z$. Then there is $i\in\Z$ with $i_0<i\le i_0+L$ and
\[
 L\,\Delta^\sharp_{u^G}\bigl(C(0)_{\ge i},\ C(a)_{\ge i-Gk}\bigr)\le\sum_{v=1}^k\deg y_v-\deg C(0)+29\,(kR)^2\log(2k^2R) .
\]
\end{proposition}

\begin{proof}
By \eqref{eq:iotaDelta} and Proposition~\ref{c0:prop:model}(2), $\Delta^\sharp_{u^G}(S,S')=\sum_{\ell}\log\ell\cdot d^{-1}\operatorname{rel}_\ell(\operatorname{loc}_\ell S,\operatorname{loc}_\ell S'+u^Go_\ell)$, the sum over the primes $\ell\mid N_{F/\Q}u^G$, $\ell\ne q$. Let
\[
 f(i)=\Delta^\sharp_{u^G}(C(0)_{\ge i},C(a)_{\ge i-Gk})\ge0.
\]
\begin{itemize}
\item $i>kR$: $C(0)_{\ge i}=0$,
\[
 \operatorname{loc}_\ell(0)\subseteq\operatorname{loc}_\ell(C(a)_{\ge i-Gk}),
\]
so $f(i)=0$ by (C2).
\item $i\le-kR$: $C(0)_{\ge i}=C(a)_{\ge i-Gk}=W_F$, so $f(i)=0$.
\item $-kR<i\le kR$: with $e=kR+1-i\in[1,2kR]$, $C(0)_{\ge i}=\operatorname{ev}_0W_e$ and $C(a)_{\ge i-Gk}=\operatorname{ev}_aW_{e+Gk}$ (Lemma~\ref{c0:L7:lem:pencil}(2)); by Lemma~\ref{c0:L7:lem:loccomp}, $f(i)\le\delta_F(\operatorname{ev}_0,W_e)$.
\end{itemize}
By Lemma~\ref{c0:L7:lem:slope} with $H=k$, $\sum_{i_0<i\le i_0+L}f(i)\le\sum_{e=1}^{2kR}\delta_F(\operatorname{ev}_0,W_e)\le\sum_v\deg y_v-\deg C(0)+29(kR)^2\log(2k^2R)$. Take $i$ with $f(i)$ minimal among the $L$ values.
\end{proof}

Realization of barycentres, (B1), is Proposition~\ref{bt:prop:bary} (\S\ref{bt:sss:bary}), stated there for the pencils of Definition~\ref{c0:L7:def:pencil}.

\begin{remark}\label{c0:L7:rem:nodes}
The filtrations $y_v=g(c^{(v)})\cdot y$ of Proposition~\ref{bt:prop:bary} satisfy the hypotheses of Definition~\ref{c0:L7:def:pencil}: $g(c^{(v)})$ preserves $\mathfrak L^{\rm st}$ ((G) of Proposition~\ref{bt:inp:building}) and acts on steps. The pencil of Definition~\ref{c0:L7:def:pencil} is the interpolation datum of \cite{AAC} with the nodes $g_v=\bigl(\begin{smallmatrix}1&-N_v\\0&1\end{smallmatrix}\bigr)$: there $W_e$ is the intersection over $v$ of the images of $\bigoplus_{j<e}(y_v)_{\ge R-j}$ under $(c_j)_j\mapsto\sum_jc_j(X-N_v)^j$, which is the space of Definition~\ref{c0:L7:def:pencil}, and the value at the point $(a,1)$ has the step $\operatorname{ev}_aW_{e(x)}$ at $x$, with $e(x)=\max(0,kR-\lceil x\rceil+1)$; so $C(a)$ is the value of that datum at $a$.
\end{remark}

\begin{lemma}[Size of the realized filtrations]\label{c0:L7:lem:xbd}
For $s,t\le1$ the filtration $x(s,t)$ of Proposition~\ref{c0:prop:atoms} is $(\rho_0,D_1)$-bounded and
\begin{equation}\label{c0:L7:eq:degx}
 \deg x(s,t)\le\langle\varpi(s,t),z\rangle_\sigma+\eta_{60}\lambda J .
\end{equation}
Moreover $2000\,(k_{\rm b}\rho_0)^2\log(2k_{\rm b}^2\rho_0)\le J$.
\end{lemma}

\begin{proof}
The filtration $x(s,t)$ is the $y$ of Lemma~\ref{c0:inp:short} for the weight $\varpi(s,t)$; that lemma gives that it is $(\rho_0,D_1)$-bounded, and \eqref{c0:L7:eq:degx} is its degree bound. Finally $k_{\rm b}\le k_{\rm b}\rho_0\le\rho_*\le J^{1/10}$ by Lemmas~\ref{ea:lem:srcnum} and~\ref{c0:lem:rhoD}, so $2k_{\rm b}^2\rho_0\le2J^{1/5}$, $\log(2J^{1/5})\le J^{1/5}$ and, as $J\ge10^{200}$,
\[
 2000\,(k_{\rm b}\rho_0)^2\log(2k_{\rm b}^2\rho_0)\le2000\,J^{1/5}\cdot J^{1/5}\le J .\qedhere
\]
\end{proof}

\begin{lemma}[Degree lower bound]\label{c0:L7:lem:deg}
Assume (Q2), (Q3) of Proposition~\ref{inp:qchar0} and (G) of Proposition~\ref{c0:inp:realcalc}. Let $N\ge1$ be an integer, $s,t:\{\beta\}\to[0,1]$ with $|\varpi(s,t)|_G\le\lambda$, and $y\in\mathfrak F$ with $\operatorname{Rz}(Z^0,w^0,N\varpi(s,t);y,N\eta_{50},10,2)$. Then
\[
 N\bigl(\langle\varpi(s,t),z\rangle_\sigma-2\eta_9\lambda J\bigr)\le\deg y .
\]
\end{lemma}

\begin{proof}
The reductions are those of Proposition~\ref{rp:inp:model}, and $\xi_P$ satisfies (R2) of Proposition~\ref{rp:prop:realization}, with the properties of Proposition~\ref{rp:inp:realization}. Write $\varpi=\varpi(s,t)$. The filtration $y$ is of class $2$, hence $(Q^{10}\rho_*,Q^{10}\rho_*D_0)$-bounded, and it is realized by $Z^0$ at the weight $N\varpi$ with error $N\eta_{50}=N\lambda/Q^{50}$, closeness $10\pi$ and exceptional measure $2\mu\le Q^{10}\mu$. By (Q3) of Proposition~\ref{inp:qchar0},
\[
 N\bigl(\langle\varpi,z\rangle_\sigma-\eta_9\lambda J\bigr)\le\log q\cdot b(y;\Lambda_q).
\]
On $\mathcal S$ outside $2\mu$, for every reduction $E$ of $Z^0$ with closeness $10\pi$, the point $u_E=\xi_P(E,\tau(w^0),N\varpi)$ satisfies $\operatorname{dist}(y_P,u_E)\le N\eta_{50}$, and $h\cdot u_E=\xi_P(h\cdot E,\tau(w^0),N\varpi)=u_E$ for every $h\in\mathcal G$ with $h\cdot E_{\alpha,I}=E_{\alpha,I}$ for all $(\alpha,I)$, by the equivariance of (R2).

By (G) of Proposition~\ref{c0:inp:realcalc} with $y'=y$ (classes $2+2\le Q^{59}$), $\|\bar y\|\le N|\varpi|_G+N\eta_{50}\le2N\lambda$. Hence (Q2) with $e=N\eta_{50}$ gives
\[
 \log q\cdot b(y;\Lambda_q)\le\deg y+\frac\lambda{Q^{10}}J\cdot2N\lambda+Q^{11}\lambda J\cdot N\eta_{50}+\frac\lambda{Q^{40}}J=\deg y+N\bigl(2\eta_{10}+\eta_{39}\bigr)\lambda J+\eta_{40}J .
\]
As $N,\lambda\ge1$ and $Q\ge100$,
\[
 N\bigl(2\eta_{10}+\eta_{39}\bigr)\lambda J+\eta_{40}J\le N\bigl(2\eta_{10}+\eta_{39}+\eta_{40}\bigr)\lambda J=N\bigl(2Q^{-1}+Q^{-30}+Q^{-31}\bigr)\eta_9\lambda J\le N\eta_9\lambda J ,
\]
and the two displays give the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{c0:inp:bd}]
Assume the hypotheses of Proposition~\ref{bt:prop:bary}. Fix a stage $r$ and a marked entry $f$ of $r$, and put $l=\varpi_f\in\iota$. By (W1), $n_l=1$, so $\beta_0=(l,0)$ is the only basic index $(l,h)$. Put
\[
\begin{gathered}
 s=1_{\beta_0},\quad \varpi=\varpi(s,0),\quad x=x(s,0),\quad c=c_{z_r},\quad u=y_{z_r,l},\\
 b=A_{\mathfrak s}-\theta_rN_{\mathfrak s},\quad g=g_fN_{\mathfrak s},\quad G=G_f,
\end{gathered}
\]
so that $u_{r,f}=u^G$ and $G=\lfloor g\sigma\rfloor$; here $u\ne0$, as $\Delta_{r,f}=\Delta_{u^G}$ is defined by \eqref{eq:iotaDelta}. By \S\ref{ec:sss:lift} and $|\{\varpi_f\}|_{\mathcal T}=n_l=1$, $\langle\mathrm T(z_r,\{\varpi_f\},\theta_r)\rangle=\langle(z_r,1),s,0,b\rangle$ and $\langle\mathrm T(o,\{\varpi_f\},g_f+\theta_r)\rangle=\langle o',s,0,b-g\rangle$. With the integers $l_b=l(s,0,b)$ and $l_{b-g}=l(s,0,b-g)$, (Rep2), $c_o=0$ and $g(0)=1$, the two values are
\[
 X=g(c)\,x_{\ge l_b},\qquad Y=x_{\ge l_{b-g}} .
\]
We show $\Delta^\sharp_{u^G}(X,Y)\le\eta_2J$. Then, as $\sigma\ge\frac{57}{100}\lambda$ and $Q=100m^3$,
\[
 \Delta_{r,f}(X,Y)\le\frac{\eta_2}\sigma\le\frac{100}{57Q^2}=\frac1{5700\,m^6}\le\frac1{1200\,m^6}=\varepsilon .
\]

\emph{Step 0: sizes.} By (W3) and \eqref{eq:Tsm}, $0\le g\le k\le m\le Q$ for the integer $k$ of $\mathcal T$, so $0\le G\le g\sigma\le Q\lambda$ and $g\sigma-1<G$. By Lemma~\ref{lem:engnum},
\[
 |c_{l',I}|\le q^{\epsilon_{l'}}e^{J/Q^{12}},\qquad \operatorname{val}(c_l)=q^{\epsilon_l-e_{z_r,l}}\,u\ne0,\qquad\text{so}\quad u\mid\operatorname{val}(c_l).
\]
Since $|N_{F/\Q}u|\le|N_{F/\Q}\operatorname{val}(c_l)|$, \eqref{eq:nuh} gives
\[
 \nu(u)\le\nu(\operatorname{val}(c_l))\le h_\infty(\operatorname{val}(c_l)).
\]
By the admissibility of $(y,e)$ with $Q^{13}$ in place of $Q$ (proof of Lemma~\ref{lem:engnum}), $h_\infty(u)\le e_{z_r,l}\log q+J/Q^{13}$, and $\epsilon_l\log q\le2J$ by Proposition~\ref{inp:engq}. Hence
\begin{equation}\label{c0:L7:eq:hval}
 \nu(u)\le h_\infty(\operatorname{val}(c_l))\le(\epsilon_l-e_{z_r,l})\log q+h_\infty(u)\le\epsilon_l\log q+\frac J{Q^{13}}\le3J .
\end{equation}

\emph{Step 1: the case $-\operatorname{val}(c_l)=v\in\{1,\dots,k_{\rm b}\}$.} Then $\nu(u)\le\nu(v)=\log v\le\log k_{\rm b}\le t^2\le J/Q^{60}$ by Lemma~\ref{ea:lem:srcnum}, and by \eqref{c0:L7:eq:Dsharp} with $\min(1,\mathrm d(X,Y))\le1$
\[
 \Delta^\sharp_{u^G}(X,Y)\le G\,\nu(u)\le Q\lambda\cdot\frac J{Q^{60}}=\eta_{59}J\le\eta_2J .
\]
From now on $a:=-\operatorname{val}(c_l)\notin\{1,\dots,k_{\rm b}\}$; also $a\ne0$, $u\mid a$ and $h_\infty(a)=h_\infty(\operatorname{val}(c_l))\le3J$ by \eqref{c0:L7:eq:hval}.

\emph{Step 2: the barycentre.} By (Rep3) and Lemma~\ref{c0:L7:lem:xbd}, Proposition~\ref{bt:prop:bary} applies to $\beta_0$, $y=x$ and $c$. Let $C$ be as there. Since $h_\infty(0)=0$, (B1) of Proposition~\ref{bt:prop:bary} at $0$ and \eqref{c0:L7:eq:wa} give
\begin{equation}\label{c0:L7:eq:B0}
 \operatorname{Rz}\bigl(Z^0,w^0(c),k_{\rm b}\varpi;\ C(0),2k_{\rm b}\eta_{60},99,2\bigr).
\end{equation}
(B1) at $a$ and \eqref{c0:L7:eq:wa} give $\operatorname{Rz}(Z^0,w^0(c^\flat),k_{\rm b}\varpi;C(a),2k_{\rm b}\eta_{60},99,2)$. The weight $s$ vanishes off $\beta_0$ and $c^\flat_l=0$; so Lemma~\ref{rp:lem:zinv} with $z=c^\flat$, $z'=0$, $\vartheta=k_{\rm b}$ gives
\begin{equation}\label{c0:L7:eq:Ba}
 \operatorname{Rz}\bigl(Z^0,w^0,k_{\rm b}\varpi;\ C(a),2k_{\rm b}\eta_{60},99,2\bigr).
\end{equation}

\emph{Step 3: the degree of $C(0)$.} By (Q5), $\Pr(g(c)\cdot Z^0\ne\phi_c(Z^0))\le\pi$, as $\phi_c(Z^0)=Z^0[c]$. By Lemma~\ref{rp:lem:frames}(1),(2), $\phi_{-c}\circ\phi_c=\mathrm{id}$ and $w^0=w^0(c-c)$ is the transport of $w^0(c)$ by $\phi_{-c}$. Lemma~\ref{rp:lem:calc}(3),(1), applied to \eqref{c0:L7:eq:B0} with $2k_{\rm b}\eta_{60}\le k_{\rm b}\eta_{50}$, gives $\operatorname{Rz}(Z^0,w^0,k_{\rm b}\varpi;g(c)^{-1}\cdot C(0),k_{\rm b}\eta_{50},10,2)$.

By Lemma~\ref{bt:lem:bprops}(5), $\deg(g(c)^{-1}\cdot C(0))=\deg C(0)$. As $|\varpi|_G^2=\kappa\le\frac{41}{100}\lambda^2$ (proof of Proposition~\ref{c0:prop:atoms}), Lemma~\ref{c0:L7:lem:deg} with $N=k_{\rm b}$ gives
\begin{equation}\label{c0:L7:eq:degC}
 k_{\rm b}\bigl(\langle\varpi,z\rangle_\sigma-2\eta_9\lambda J\bigr)\le\deg C(0).
\end{equation}

\emph{Step 4: the level.} Put $K=\lceil\eta_4\rceil$; $\eta_4\le K\le2\eta_4$. Apply Proposition~\ref{c0:L7:prop:level} to the pencil $C$ of Step~2 ($k=k_{\rm b}$, $R=\rho_0$, $y_v=g(c^{(v)})\cdot x$) with $a$, $u$, $G$, $L=k_{\rm b}K$ and $i_0=k_{\rm b}l_b-k_{\rm b}K$. By Lemma~\ref{bt:lem:bprops}(5), $\sum_v\deg(g(c^{(v)})\cdot x)=k_{\rm b}\deg x$.

By \eqref{c0:L7:eq:degx}, \eqref{c0:L7:eq:degC}, $29(k_{\rm b}\rho_0)^2\log(2k_{\rm b}^2\rho_0)\le J$ (Lemma~\ref{c0:L7:lem:xbd}) and $J\le k_{\rm b}\eta_9\lambda J$, there is $i\in\Z$ with $k_{\rm b}l_b-k_{\rm b}K<i\le k_{\rm b}l_b$ and
\[
 k_{\rm b}K\,\Delta^\sharp_{u^G}\bigl(C(0)_{\ge i},C(a)_{\ge i-Gk_{\rm b}}\bigr)\le k_{\rm b}\bigl(\langle\varpi,z\rangle_\sigma+\eta_{60}\lambda J\bigr)-k_{\rm b}\bigl(\langle\varpi,z\rangle_\sigma-2\eta_9\lambda J\bigr)+J\le4k_{\rm b}\eta_9\lambda J .
\]
With $A=C(0)_{\ge i}$, $B=C(a)_{\ge i-Gk_{\rm b}}$ and $\eta_9\lambda/\eta_4=\eta_5$,
\begin{equation}\label{c0:L7:eq:mid}
 \Delta^\sharp_{u^G}(A,B)\le\frac{4\eta_9\lambda J}{\eta_4}=4\eta_5J .
\end{equation}

\emph{Step 5: thresholds.} By the choice of $i$, $-2\eta_4\le-K<\frac i{k_{\rm b}}-l_b\le0$. By (Rep1), $b\sigma<l_b\le b\sigma+2\eta_4$ and $(b-g)\sigma<l_{b-g}\le(b-g)\sigma+2\eta_4$, so $g\sigma-2\eta_4<l_b-l_{b-g}<g\sigma+2\eta_4$; with $g\sigma-1<G\le g\sigma$ and $1\le\eta_4$,
\[
\begin{gathered}
 \Bigl|\frac i{k_{\rm b}}-l_b\Bigr|\le2\eta_4,\qquad \frac{i-Gk_{\rm b}}{k_{\rm b}}-l_{b-g}=\Bigl(\frac i{k_{\rm b}}-l_b\Bigr)+\bigl(l_b-l_{b-g}-G\bigr)\in(-4\eta_4,2\eta_4+1),\\
 \Bigl|\frac{i-Gk_{\rm b}}{k_{\rm b}}-l_{b-g}\Bigr|\le5\eta_4 .
\end{gathered}
\]

\emph{Step 6: comparison of steps.} For a reduction $E$ of $Z^0$ let $U_E=\xi_P(E,\tau(w^0(c)),\varpi)$ and $U'_E=\xi_P(E,\tau(w^0),\varpi)$. In the following four statements, $E$ runs over the reductions of $Z^0$ modulo $P^n$ with closeness $90\pi$.
\begin{itemize}
\item Lemma~\ref{rp:lem:round} with $N=k_{\rm b}$, $z=c$, $y=C(0)$, $l=i$, $b=l_b$, $h=2\eta_4$, applied to \eqref{c0:L7:eq:B0} with $2k_{\rm b}\eta_{60}\le k_{\rm b}\eta_{52}$: $A\in\mathfrak L^{\rm st}$, $4-\deg A\le4D_0$, and outside $4\mu$,
\[
 \mathrm d(A_P,(U_E)_{\ge l_b})\le Q^{-32}+4Q^{-4}.
\]
\item Proposition~\ref{rp:prop:transfer}(1) with $g(c)$, $z=c$ ((Q5)) and $l=l_b$: $X\in\mathfrak L^{\rm st}$, $4-\deg X\le3D_0$, and outside $3\mu$, $\mathrm d(X_P,(U_E)_{\ge l_b})\le Q^{-32}$.
\item Lemma~\ref{rp:lem:round} with $N=k_{\rm b}$, $z=0$, $y=C(a)$, $l=i-Gk_{\rm b}$, $b=l_{b-g}$, $h=5\eta_4$, applied to \eqref{c0:L7:eq:Ba}: $B\in\mathfrak L^{\rm st}$, $4-\deg B\le4D_0$, and outside $4\mu$,
\[
 \mathrm d(B_P,(U'_E)_{\ge l_{b-g}})\le Q^{-32}+10Q^{-4}.
\]
\item Proposition~\ref{rp:prop:transfer}(1) with $g=g(0)=1$, $z=0$ and $l=l_{b-g}$: $Y\in\mathfrak L^{\rm st}$, $4-\deg Y\le3D_0$, and outside $3\mu$, $\mathrm d(Y_P,(U'_E)_{\ge l_{b-g}})\le Q^{-32}$.
\end{itemize}
By Lemma~\ref{inp:engreal}, such a reduction exists at every pair of $\mathcal S$. By Lemmas~\ref{lem:symdist}(1) and~\ref{lem:pairs}(1), on $\mathcal S$ outside $7\mu$, $\mathrm d(X_P,A_P)\le2Q^{-32}+4Q^{-4}$, and on $\mathcal S$ outside $7\mu$, $\mathrm d(B_P,Y_P)\le2Q^{-32}+10Q^{-4}$. As $8\mu<Q^{60}\mu<|\mathcal S|_d$, Lemma~\ref{c0:lem:dglobal} with $m=7\mu$ gives
\begin{equation}\label{c0:L7:eq:rels}
 \mathrm d(X,A)\le\frac5{Q^4},\qquad \mathrm d(B,Y)\le\frac{11}{Q^4}.
\end{equation}

\emph{Step 7: assembly.} By \eqref{c0:L7:eq:Dsharp} twice, \eqref{c0:L7:eq:rels}, \eqref{c0:L7:eq:mid}, $G\le Q\lambda$, \eqref{c0:L7:eq:hval} and $Q\ge100$,
\[
\begin{aligned}
 \Delta^\sharp_{u^G}(X,Y)&\le\Delta^\sharp_{u^G}(X,A)+\Delta^\sharp_{u^G}(A,B)+\Delta^\sharp_{u^G}(B,Y)\\
 &\le G\nu(u)\Bigl(\frac5{Q^4}+\frac{11}{Q^4}\Bigr)+4\eta_5J\le48\eta_3J+4\eta_5J\le\eta_2J .
\end{aligned}\qedhere
\]
\end{proof}


\subsection{The local lattices and the degree of the model}\label{c0:sss:locsys}
We prove the items (M), (H), (Sc) of Definition~\ref{def:localstr} and (Deg), (Fin), (Cl2), (Cl4), (At) of Proposition~\ref{inp:engchar0} for the data of Definition~\ref{c0:def:char0data}. Write $\overline{|a|}=\max_\sigma|\sigma(a)|$ over the embeddings $\sigma:F\to\mathbb C$, $\log^+x=\max(0,\log x)$, $O=\operatorname{loc}_\ell(W_F)=o_\ell^{[d]}$, and, for $0\ne a\in\OO_F$, $a'=N_{F/\Q}(a)/a\in\OO_F$, so that $\mathrm L_a\mathrm L_{a'}=\mathrm L_{a'}\mathrm L_a=N_{F/\Q}(a)\,1_d$.

\begin{lemma}[Additive functions on $\OO_F$]\label{c0:lem:charOF}
Let $c,C\ge0$ and $\chi:\OO_F\setminus\{0\}\to[0,\infty)$ with
\[
 \chi(ab)=\chi(a)+\chi(b),\qquad \chi(n)=c\log|n|\ \ (0\ne n\in\Z),\qquad \chi(a)\le c\log^+\overline{|a|}+C .
\]
Then $\chi(a)=\frac cd\log|N_{F/\Q}a|$ for every $0\ne a\in\OO_F$.
\end{lemma}

\begin{proof}
Put $\psi(a)=\chi(a)-\frac cd\log|N_{F/\Q}a|$; $\psi$ is additive and $\psi(n)=0$ for $n\in\Z$, as $N_{F/\Q}n=n^d$. For a unit $u$, $\chi(u)+\chi(u^{-1})=\chi(1)=0$ and $\chi\ge0$ give $\psi(u)=\chi(u)=0$. By Dirichlet's unit theorem (the logarithmic image of $\OO_F^\times$ is a lattice of full rank in the hyperplane of vectors with coordinate sum $0$), there is $C_2\ge1$ depending on $F$ such that every $0\ne b\in\OO_F$ has a unit $u$ with $\overline{|ub|}\le C_2|N_{F/\Q}b|^{1/d}$. For $b=a^n$, $n\ge1$, and $|N_{F/\Q}a|\ge1$,
\[
 n\psi(a)=\psi(ua^n)\le c\log^+\bigl(C_2|N_{F/\Q}a|^{n/d}\bigr)+C-\frac{cn}d\log|N_{F/\Q}a|\le c\log C_2+C .
\]
Hence $\psi(a)\le0$ for all $a$, and $\psi(a)=-\psi(a')\ge0$, as $\psi(a)+\psi(a')=\psi(N_{F/\Q}a)=0$.
\end{proof}

\begin{proposition}[The local lattices of the model]\label{c0:prop:localsys}
The data of Definition~\ref{c0:def:char0data} satisfy (M), (H) and (Sc) of Definition~\ref{def:localstr}. Explicitly, for $S\in\mathcal D_F(\{1\})$, $X=\operatorname{loc}_\ell(S)$ and $0\ne a\in\OO_F$,
\begin{equation}\label{c0:eq:scmodel}
 X\cap\mathrm L_aO=\mathrm L_aX,\qquad \operatorname{rel}_\ell(X,\mathrm L_aO)=\operatorname{rel}_\ell(X,\mathrm L_aX)=v_\ell(N_{F/\Q}a)\,\lambda_F(S).
\end{equation}
\end{proposition}

\begin{proof}
By Corollary~\ref{md:cor:RM2}, $(W_\ell,\mathcal D_\ell,\operatorname{rel}_\ell,o_\ell)$ is that of the lattice category $T=T_\ell$ (Definition~\ref{md:def:lat}), which satisfies the scalar law at $\ell$ (Proposition~\ref{md:inp:realD}), and $\mathcal C_\ell=\mathcal C$ of $T$.

\emph{(M).} $\mathcal D_F(\{1\})$ is a lattice and $\lambda_F$ is monotone and modular by Lemma~\ref{c0:lem:nfmodel}(1) and Lemma~\ref{c0:lem:lambda}. $\mathcal D_\ell([d])$ is a family of submodules of $W_\ell^{[d]}$ closed under $+$, $\cap$ by (C1), and the identities of (M) for $d^{-1}\operatorname{rel}_\ell$ are (C2), (C3), (C5) with the identity matrix and (C4) of (RM2).

\emph{(H).} $\operatorname{loc}_\ell$ is monotone and $\operatorname{loc}_\ell(S\cap S')=\operatorname{loc}_\ell(S)\cap\operatorname{loc}_\ell(S')$ (Proposition~\ref{md:prop:int}(1)); $\mathrm L_aO\in\mathcal D_\ell([d])$ by (C1).

\emph{Step 1: the first identity of \eqref{c0:eq:scmodel}.} By Lemma~\ref{c0:lem:nfmodel}(1), $\mathrm L_a^{-1}S=S$. By (RM2), $X=\operatorname{loc}_\ell(W_F\cap\mathrm L_a^{-1}S)=O\cap\mathrm L_a^{-1}X$; applying $\mathrm L_a$ and $\mathrm L_a(U\cap\mathrm L_a^{-1}V)=\mathrm L_aU\cap V$ gives $\mathrm L_aX=\mathrm L_aO\cap X$. By (C3), $\operatorname{rel}_\ell(X,\mathrm L_aO)=\operatorname{rel}_\ell(X,\mathrm L_aX)=:\phi(a)$.

\emph{Step 2: $\phi$ is additive.} By Lemma~\ref{c0:L7:lem:loc}(4), $\mathrm L_bX\subseteq X$. Let $K=X\cap\mathrm L_a^{-1}0\in\mathcal C_\ell([d])$ ((T1)). For $x\in K$, $N_{F/\Q}(a)x=\mathrm L_{a'}\mathrm L_ax=0$; by the scalar law, $\operatorname{sh}_kK=N_{F/\Q}(a)K=0=\operatorname{sh}_k0$ with $k=v_\ell(N_{F/\Q}a)$, so $K=0$ by (T3).

By (C4) for $\mathrm L_a\mathrm L_bX\subseteq\mathrm L_aX\subseteq X$ and Lemma~\ref{md:lem:relid}(4) for $\mathrm L_bX\subseteq X$ and $t=\mathrm L_a$,
\[
\begin{aligned}
 \phi(ab)&=\operatorname{rel}_\ell(X,\mathrm L_aX)+\operatorname{rel}_\ell(\mathrm L_aX,\mathrm L_a\mathrm L_bX)\\
 &=\phi(a)+\operatorname{rel}_\ell(X,\mathrm L_bX)-\operatorname{rel}_\ell(K,\mathrm L_bX)=\phi(a)+\phi(b).
\end{aligned}
\]
For $0\ne n\in\Z$, $\phi(n)=\operatorname{rel}_\ell(X,nX)=v_\ell(n)\lambda_\Q(S)$ by (RM2). Hence
\[
 \phi(a)+\phi(a')=\phi(N_{F/\Q}a)=v_\ell(N_{F/\Q}a)\lambda_\Q(S)<\infty;
\]
in particular $\phi(a)=0$ if $\ell\nmid N_{F/\Q}a$.

\emph{Step 3: $S$ standard over $\Q$.} Let $S\in\mathcal D_F(\{1\})\cap\mathrm{St}_\Q([d])$ and $\chi(a)=\sum_\ell\log\ell\cdot\phi_\ell(a)$, with $\phi_\ell=\phi$ at $\ell$ (a finite sum by Step 2). By Steps 1, 2, $\chi$ is additive with values in $[0,\infty)$ and $\chi(n)=\lambda_\Q(S)\log|n|$, and $\chi(a)=\delta_\Q(\mathrm L_a,S)$, as $\mathrm L_aS=S$.

The matrix $\mathrm L_a$ is invertible, $|\mathrm L_a|\le\max(1,C_1\overline{|a|})$ with $C_1$ depending on the basis $(\omega_j)$, and $w(\mathrm L_a)\le d\log(1+d)$; (D4) for $t=\mathrm L_a$ gives
\[
 \deg_\Q S+\chi(a)-\lambda_\Q(S)\log|\mathrm L_a|-d\log(1+d)\le\deg_\Q(\mathrm L_aS)=\deg_\Q S,
\]
so $\chi(a)\le\lambda_\Q(S)\log^+\overline{|a|}+\lambda_\Q(S)\log\max(1,C_1)+d\log(1+d)$. By Lemma~\ref{c0:lem:charOF}, $\chi(a)=\frac{\lambda_\Q(S)}d\log|N_{F/\Q}a|$. Let $h$ be the class number of $F$, and write $a\OO_F=\mathfrak a\mathfrak b$ with $\mathfrak a$ a product of primes above $\ell$ and $\mathfrak b$ prime to $\ell$.

Then $\mathfrak a^h=\alpha\OO_F$, $\mathfrak b^h=\beta\OO_F$ and $a^h=\alpha\beta'$ with $\beta'\in\beta\OO_F^\times$; $|N_{F/\Q}\alpha|$ is a power of $\ell$ and $\ell\nmid N_{F/\Q}\beta'$. By Step 2, $\phi_p(\alpha)=0$ for $p\ne\ell$ and $\phi_\ell(\beta')=0$, so
\[
 \begin{gathered}
 \log\ell\cdot\phi_\ell(\alpha)=\chi(\alpha)=\frac{\lambda_\Q(S)}d\,v_\ell(N_{F/\Q}\alpha)\log\ell,\\
 h\,\phi_\ell(a)=\phi_\ell(\alpha)=\frac{\lambda_\Q(S)}d\,v_\ell(N_{F/\Q}\alpha)=\frac{h\,\lambda_\Q(S)}d\,v_\ell(N_{F/\Q}a).
 \end{gathered}
\]
As $\lambda_\Q(S)=d\lambda_F(S)$, this is \eqref{c0:eq:scmodel}.

\emph{Step 4: all $S$.} Let $k=v_\ell(N_{F/\Q}a)$ and $f(Y)=\operatorname{rel}_\ell(Y,\mathrm L_aO)$. By the scalar law,
\[
 \operatorname{sh}_kO=N_{F/\Q}(a)O=\mathrm L_a\mathrm L_{a'}O\subseteq\mathrm L_aO,
\]
as $\mathrm L_{a'}O\subseteq O$ by (RM2). Let $Y\subseteq X$ be pure objects of $T$, with $\lambda_T$ as in Definition~\ref{md:def:lat}.

By purity and the modular law,
\[
 X\cap(Y+\operatorname{sh}_kO)=Y+\operatorname{sh}_kX,\qquad Y\cap\operatorname{sh}_kX=\operatorname{sh}_kY.
\]
By (T3), (C3), (C4),
\[
 \operatorname{rel}_\ell(X,\operatorname{sh}_kX)=k\operatorname{rel}_\ell(X,\operatorname{sh}_1X)=k\lambda_T(X),
\]
and likewise for $Y$. By (C4), (C5) and (C3),
\[
 k\lambda_T(X)=\operatorname{rel}_\ell(X,Y+\operatorname{sh}_kX)+\operatorname{rel}_\ell(Y,\operatorname{sh}_kX)=\operatorname{rel}_\ell(X,Y+\operatorname{sh}_kO)+k\lambda_T(Y).
\]
By the rules \eqref{eq:relrules}, \eqref{eq:relrulesl} for $\operatorname{rel}_\ell$ (which use only (M)),
\[
 f(Y)\le f(X)\le\operatorname{rel}_\ell(X,Y+\operatorname{sh}_kO)+f(Y)+\operatorname{rel}_\ell(\operatorname{sh}_kO,\mathrm L_aO)=k\bigl(\lambda_T(X)-\lambda_T(Y)\bigr)+f(Y).
\]
For $S,S'\in\mathcal D_F(\{1\})\subseteq\mathcal D_\Q([d])$ apply this to $Y=\operatorname{loc}_\ell(S\cap S')$ and $X=\operatorname{loc}_\ell(S)$, $\operatorname{loc}_\ell(S')$: these are pure, as $\operatorname{loc}_\ell$ takes values in $\operatorname{Pure}([d])$ (Proposition~\ref{md:prop:int}), and $Y=X\cap\operatorname{loc}_\ell(S')\subseteq X$ (resp.\ $Y\subseteq\operatorname{loc}_\ell(S')$) by Proposition~\ref{md:prop:int}(1); by Proposition~\ref{md:prop:int}(1), with $\operatorname d(S,S')=\lambda_\Q(S)+\lambda_\Q(S')-2\lambda_\Q(S\cap S')$,
\[
 \bigl|f(\operatorname{loc}_\ell S)-f(\operatorname{loc}_\ell S')\bigr|\le k\operatorname d(S,S'),\qquad \bigl|k\lambda_F(S)-k\lambda_F(S')\bigr|\le k\operatorname d(S,S').
\]
Let $S\in\mathcal D_F(\{1\})$. By (Z3) there are $S_n\in\mathrm{St}_\Q([d])$ with $\operatorname d(S_n,S)\to0$. Put $S'_n=\sum_j\mathrm L_{\omega_j}S_n\in\mathrm{St}_\Q([d])$. As $a\omega_j\in\sum_i\Z\omega_i$, $S'_n\in\mathcal D_F(\{1\})$; as $1\in\sum_j\Z\omega_j$ and $\mathrm L_{\omega_j}S\subseteq S$, $S=\sum_j\mathrm L_{\omega_j}S$.

By $\operatorname d(A,B)=\operatorname{rel}_\Q(A,B)+\operatorname{rel}_\Q(B,A)$, $\operatorname{rel}_\Q(tA,tB)\le\operatorname{rel}_\Q(A,B)$ (as in Lemma~\ref{c0:L7:lem:loc}(1)) and \eqref{eq:relrules} for $\operatorname{rel}_\Q$, $\operatorname d(S'_n,S)\le d\cdot\operatorname d(S_n,S)\to0$. By Step 3, \eqref{c0:eq:scmodel} holds for $S'_n$, and by the two Lipschitz bounds it holds for $S$.

\emph{(Sc).} With the relative length $d^{-1}\operatorname{rel}_\ell$, \eqref{c0:eq:scmodel} reads $d^{-1}\operatorname{rel}_\ell(S_\ell,a\,o_\ell)=\frac{v_\ell(N_{F/\Q}a)}d\lambda_F(S)$.
\end{proof}

\begin{lemma}[(Deg) and (Fin)]\label{c0:lem:Deg}
For $S,S'\in\mathrm{St}_F(\{1\})$,
\[
 \deg_FS+\deg_FS'+\sum_\ell\log\ell\cdot D^F_\ell(S,S')\le\deg_F(S+S')+\deg_F(S\cap S')+\log24 .
\]
In particular $\sum_\ell\log\ell\cdot D^F_\ell(S,S')<\infty$, and (Deg), (Fin) of Proposition~\ref{inp:engchar0} hold with $c_0=\log24<4$.
\end{lemma}

\begin{proof}
Let $X=S\oplus S'\in\mathrm{St}_F(\{1,2\})$ and $t=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$, so $tX=\{(s+s',s'):s\in S,\ s'\in S'\}$, $|t|=1$, $w(t)=\log3+\log2$. With $\pi$ the projection to the first coordinate and $j_2$ the inclusion of the second, $\pi(tX)=S+S'$ and $j_2^{-1}(tX)=\{s'\in S':-s'\in S\}=S\cap S'$.

By Lemma~\ref{c0:L7:lem:loc}(2) and (RM2), $\operatorname{loc}_\ell(t^\flat X)=t^\flat(\operatorname{loc}_\ell S\oplus\operatorname{loc}_\ell S')$, so $\pi^\flat\operatorname{loc}_\ell(t^\flat X)=\operatorname{loc}_\ell S+\operatorname{loc}_\ell S'$ and
\[
 \delta^F_\ell(\pi,tX)=\frac1d\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(S+S'),\operatorname{loc}_\ell S+\operatorname{loc}_\ell S'\bigr)=D^F_\ell(S,S').
\]
By (DF2), (DF3) with $\delta_F(t,X)\ge0$, and (DF4) of Lemma~\ref{c0:L7:lem:degF},
\[
 \deg_FS+\deg_FS'-\log6\le\deg_F(tX)\le\deg_F(S\cap S')+\deg_F(S+S')+2\log2-\sum_\ell\log\ell\cdot D^F_\ell(S,S').
\]
All degrees are real, which gives the finiteness. With Definition~\ref{c0:def:char0data}, $D_\ell=D^F_\ell$, $\deg=\deg_F$ and $\mathfrak L^{\rm st}=\mathrm{St}_F(\{1\})$.
\end{proof}

\begin{lemma}[(Cl2), (Cl4)]\label{c0:lem:cl24}
Assume the hypotheses of Lemma~\ref{bt:lem:dgb}, with $\rho_*$, $D_0$, $\mu$ as in Lemma~\ref{c0:lem:rhoD}. Then (Cl2) and (Cl4) of \S\ref{rp:sss:setting} hold.
\end{lemma}

\begin{proof}
By \eqref{ea:eq:Jlarge}, $J\ge(2Q)^{E_n}\ge(2Q)^{10^4}$; by Lemma~\ref{c0:lem:rhoD}, $20\rho_*^2J\le D_0$. Let $y,y'$ be of classes $c,c'$ and $R\ge\max(c,c')\rho_*$ an integer; then $y,y'\in\mathfrak F^{\rm st}$ are $R$-bounded and $\deg y\le cD_0$, $\deg y'\le c'D_0$.

(Cl2) Let $c+c'\le Q^{60}$ and $R=\max(1,(c+c')\rho_*)\le Q^{60}\rho_*$. By Lemma~\ref{c0:lem:boxstep}, $(y\boxplus y')_{\ge x}=\bigvee_{i\in\Z}y_{\ge i}\wedge y'_{\ge\lceil x\rceil-i}$; hence $y\boxplus y'\in\mathfrak F^{\rm st}$, $(y\boxplus y')_{\ge x}=(y\boxplus y')_{\ge\lceil x\rceil}$, $(y\boxplus y')_{\ge-(c+c')\rho_*}=\mathcal V$ (take $i=-c\rho_*$) and $(y\boxplus y')_{\ge(c+c')\rho_*+1}=0$ (each term has $i\ge c\rho_*+1$ or $\lceil x\rceil-i\ge c'\rho_*+1$). By the last assertion of Lemma~\ref{bt:lem:dgb}(1) (which involves no prime),
\[
 \deg(y\boxplus y')\le(c+c')D_0+8R(4R+1)\le(c+c')D_0+40Q^{120}\rho_*^2\le(c+c')D_0+\frac{2Q^{120}}JD_0\le(c+c'+1)D_0 .
\]
So $y\boxplus y'$ is $((c+c'+1)\rho_*,(c+c'+1)D_0)$-bounded, i.e.\ of class $c+c'+1$.

(Cl4) Let $c,c'\le Q^{200}$, $R=Q^{200}\rho_*$ and $\tau=1$. Then $8R(4R+1)\le40Q^{400}\rho_*^2\le D_0$, $\deg y+\deg y'\le2Q^{200}D_0$, $X\le3Q^{200}D_0$ in Lemma~\ref{bt:lem:dgb}(2), and, with $64R\le Q^{200}D_0$,
\[
 \begin{aligned}
 16RX+4\bigl(2R(\deg y+\deg y')+16R^2\bigr)&\le48RQ^{200}D_0+16RQ^{200}D_0+64R^2\\
 &\le65Q^{400}\rho_*D_0\le65Q^{400}J^{21/10}\le J^6=\mu .
 \end{aligned}
\]
By Lemma~\ref{bt:lem:dgb}(2), $\operatorname{dist}((y\boxplus y')_P,y_P\boxplus y'_P)\le1$ on $\mathcal S$ outside $\mu$.
\end{proof}

\begin{lemma}[(At)]\label{c0:lem:At}
Assume the hypotheses of \S\ref{c0:sss:atoms}, and let $[\cdot]$, $x(s,t)$, $l(s,t,b)$ be as in Proposition~\ref{c0:prop:rep}. Then (At) of Proposition~\ref{inp:engchar0} holds: for a lifted atom $\mathsf a=\langle(v,\epsilon),s,t,b\rangle$, $y=g(c_v)\cdot x(s,t)$ is of class $1$ and $[\mathsf a]=y_{\ge l(s,t,b)}$.
\end{lemma}

\begin{proof}
If $s,t\le1$, $x(s,t)$ is of class $1$ by (Rep3) (Proposition~\ref{c0:prop:rep}); otherwise $x(s,t)=0$, which is $(0,0)$-bounded, hence of class $1$. By Lemma~\ref{c0:lem:cls}(2), $y$ is of class $1$, i.e.\ $(\rho_*,D_0)$-bounded. By (Rep2) and \eqref{bt:eq:actF}, $[\mathsf a]=g(c_v)\bigl(x(s,t)_{\ge l}\bigr)=y_{\ge l}$ with $l=l(s,t,b)$. Class $1$ is the explicit condition in (At), with $D(y)=\deg y$.
\end{proof}

The proofs of Propositions~\ref{c0:prop:atoms}, \ref{c0:prop:rep} and Lemma~\ref{c0:lem:cls} use Lemma~\ref{c0:lem:locdef} only through Lemmas~\ref{inp:liouvillebt} and~\ref{bt:lem:distP}, i.e.\ through parts (a), (b), and not (At); and the proof of Lemma~\ref{bt:lem:dgb} does not use (Cls) or (Rep). So Lemmas~\ref{c0:lem:cl24} and~\ref{c0:lem:At} are not circular.

\subsection{Values of a pencil at \texorpdfstring{$0$}{0} and at \texorpdfstring{$P^m$}{Pm}}\label{c0:sss:P3}
We compare the points of the values at $0$ and at $P^m$ of the pencil through $z_1,\dots,z_k$ in the building at a prime $P$ (Proposition~\ref{c0:P3:prop}); this comparison is used in the proof of Proposition~\ref{c0:inp:interp}. The value at $0$ is expanded at $P^m$ by the Taylor lemma (Lemma~\ref{c0:L7:lem:taylor}), as in the local comparison of Lemma~\ref{c0:L7:lem:loccomp}; the value at $P^m$ is expanded at $0$, and its defect modulo $P^{jm}$ is bounded by $j$ times that of the value at $0$ (Lemma~\ref{c0:P3:lem:local}). The resulting defects are summed by the slope inequality (Lemma~\ref{c0:L7:lem:slope}).

We use the model of Definition~\ref{c0:def:char0data}, the data $k,R,H,N_v,z_v$, the pencil $C$ and $X_C$ defined before Lemma~\ref{c0:lem:pencildeg}, with $W_e$ as in Definition~\ref{c0:L7:def:pencil} for $y_v=z_v$, and we assume $N_v<0$ $(1\le v\le k)$; so $0$ and every positive integer lie in $\Z\setminus\{N_1,\dots,N_k\}$.

For a prime $\ell$ we use the building at $\ell$ of Remark~\ref{bt:rem:anyprime}, write $\operatorname{loc}=\operatorname{loc}_\ell$, $O=\operatorname{loc}(W_F)$, and use the rules for $\operatorname{rel}_\ell$ of the proof of Proposition~\ref{bt:prop:chains}: $\operatorname{rel}_\ell(A,B)$ is nonincreasing in $B$, satisfies the triangle inequality and \eqref{bt:eq:relsub}, and $\operatorname{rel}_\ell(\ell^aA,\ell^aB)=\operatorname{rel}_\ell(A,B)$ $(a\in\Z)$ by Lemma~\ref{bt:lem:chainrel}(1). By \eqref{bt:eq:relsub} and monotonicity, for $A_i,B_i\in\mathcal D_\ell([d])$ and $B\supseteq\sum_iB_i$,
\begin{equation}\label{c0:P3:eq:relsum}
 \operatorname{rel}_\ell\Bigl(\sum_iA_i,B\Bigr)\le\sum_i\operatorname{rel}_\ell(A_i,B)\le\sum_i\operatorname{rel}_\ell(A_i,B_i).
\end{equation}
By Lemma~\ref{bt:lem:chainrel}(2), $\ell N\subseteq N$ for $N=\operatorname{loc}(S)$, $S\in\mathfrak L$, hence for sums of such $N$; and $\operatorname{rel}_\ell(\operatorname{loc}(0),\ell^a\operatorname{loc}(0))=0$, so $\ell^a\operatorname{loc}(0)=\operatorname{loc}(0)\subseteq\ell^b\operatorname{loc}(S)$ for $a,b\in\Z$, by (C2), Lemma~\ref{bt:lem:chainrel}(1) and $\operatorname{loc}(0)\subseteq\operatorname{loc}(S)$.

\begin{lemma}[Equal laws]\label{c0:P3:lem:law}
Let $a\in\Z\setminus\{N_1,\dots,N_k\}$ and $e\ge1$. Then $\{P'\in W_e:\operatorname{ev}_aP'=0\}=(X-a)W_{e-1}$ and
\[
 \lambda_F(\operatorname{ev}_aW_e)=\lambda_F(W_e)-\lambda_F(W_{e-1}).
\]
Hence $\lambda_F(C(a)_{\ge c})$ $(c\in\R)$, the law of $C(a)$ and $\operatorname m(C(a))$ do not depend on $a\in\Z\setminus\{N_1,\dots,N_k\}$.
\end{lemma}

\begin{proof}
Let $P'=\sum_{i<e}p_iX^i\in W_F^{[e]}$ with $\operatorname{ev}_aP'=0$, and $Q_1=\sum_{j<e-1}q_jX^j$ with $q_j=\sum_{j<i<e}a^{i-j-1}p_i$. Then $q_{j-1}-aq_j=p_j$ $(1\le j<e)$, $q_{e-2}=p_{e-1}$ and $-aq_0=p_0-\operatorname{ev}_aP'=p_0$; so $P'=(X-a)Q_1$. Conversely $\operatorname{ev}_a((X-a)Q_1)=0$. From $X-a=(N_v-a)+(X-N_v)$,
\[
 c_j\bigl((X-a)Q_1;N_v\bigr)=(N_v-a)\,c_j(Q_1;N_v)+c_{j-1}(Q_1;N_v)\qquad(c_{-1}=0),
\]
and, as $N_v-a\in\Z\smallsetminus\{0\}$,
\[
 c_j(Q_1;N_v)=(N_v-a)^{-1}\bigl(c_j((X-a)Q_1;N_v)-c_{j-1}(Q_1;N_v)\bigr)\qquad(0\le j<e-1).
\]
Let $(X-a)Q_1\in W_e$. Induction on $j$: $c_j((X-a)Q_1;N_v)\in(z_v)_{\ge R-j}$, $c_{j-1}(Q_1;N_v)\in(z_v)_{\ge R-j+1}\subseteq(z_v)_{\ge R-j}$ (or $=0$ for $j=0$), and $(z_v)_{\ge R-j}$ is an $F$-subspace (Lemma~\ref{c0:lem:nfmodel}(1)); so $c_j(Q_1;N_v)\in(z_v)_{\ge R-j}$ for $1\le v\le k$, $0\le j<e-1$, i.e.\ $Q_1\in W_{e-1}$. The converse is Lemma~\ref{c0:L7:lem:pencil}(1) for $f=X-a$. This proves the first assertion.

Let $\tau$ be the matrix of $\operatorname{ev}_a$ on $W_F^{[e]}$ and $M_a$ that of $Q_1\mapsto(X-a)Q_1$ from $W_F^{[e-1]}$ to $W_F^{[e]}$; $M_a^{-1}0=0$. By (C5) and Lemma~\ref{c0:lem:lambda}(1) in the filtered space $\mathcal M_F$ (Lemma~\ref{c0:lem:nfmodel}(1)), $\lambda_F(\tau A)=\operatorname{rel}_F(A,\tau^{-1}0)=\lambda_F(A)-\lambda_F(A\cap\tau^{-1}0)$; so
\[
 \lambda_F(\operatorname{ev}_aW_e)=\lambda_F(W_e)-\lambda_F(M_aW_{e-1}),\qquad \lambda_F(M_aW_{e-1})=\lambda_F(W_{e-1})-\lambda_F(M_a^{-1}0)=\lambda_F(W_{e-1}).
\]
By Definition~\ref{c0:L7:def:pencil}, $C(a)_{\ge c}=\operatorname{ev}_aW_{e(c)}$ with $\operatorname{ev}_aW_0=0$; so $\lambda_F(C(a)_{\ge c})$ does not depend on $a$. The law of a filtration with integer steps is determined by the values $\lambda_F(y_{\ge c})$, $c\in\Z$, and so is its mean.
\end{proof}

\emph{Points of the values.} For a prime $\ell$, $t>0$, $a\in\Z\setminus\{N_v\}$, $c\in\Z$ and $\rho\in\R$ put
\[
 L^a_c=\operatorname{loc}\bigl(C(a)_{\ge c}\bigr),\quad \alpha_c(\rho)=\lceil\rho-tc\rceil,\quad S(\rho)=\bigl\{c\in\Z:1-kR\le c\le kR,\ \alpha_{c-1}(\rho)>\alpha_c(\rho)\bigr\}.
\]
Thus $L^a_c=O$ for $c\le-kR$ and $L^a_c=\operatorname{loc}(0)$ for $c>kR$ (Lemma~\ref{c0:L7:lem:pencil}(2)), $L^a_c\supseteq L^a_{c+1}$, and $\alpha_c(\rho)$ is nonincreasing in $c$; $\alpha_c(\rho)$ and $S(\rho)$ depend only on $(\rho,t)$, not on $a$.

\begin{lemma}[Chains of the values]\label{c0:P3:lem:chain}
Let $\ell$, $t$, $a$ be as above and $n=\nu_\ell(t\cdot C(a))$. For $\rho\in\R$,
\[
 n_\rho=\sum_{c=-kR}^{kR}\ell^{\alpha_c(\rho)}L^a_c=\ell^{\alpha_{-kR}(\rho)}O+\sum_{c\in S(\rho)}\ell^{\alpha_c(\rho)}L^a_c,
\]
$\ell^{\alpha_c(\rho)}L^a_c\subseteq n_\rho$ for every $c\le kR$, and $n_\rho\subseteq\ell^{\alpha_{kR}(\rho)}O$. For every $c\in\Z$, the set $\{\rho\in[0,1):c\in S(\rho)\}$ has measure at most $t$.
\end{lemma}

\begin{proof}
Let $c_1<\dots<c_K$ be the values of $C(a)$, integers in $[-kR,kR]$. Then $t\cdot C(a)$ has the values $tc_i$ and $(t\cdot C(a))_{\ge tc_i}=C(a)_{\ge c_i}$, so by Definition~\ref{bt:def:nu} $n_\rho=\sum_i\ell^{\alpha_{c_i}(\rho)}L^a_{c_i}$. For an integer $c\in[-kR,c_K]$ let $c_i$ be the least value $\ge c$; then $L^a_c=L^a_{c_i}$ and $\alpha_c(\rho)\ge\alpha_{c_i}(\rho)$, so $\ell^{\alpha_c(\rho)}L^a_c\subseteq\ell^{\alpha_{c_i}(\rho)}L^a_{c_i}$.

For $c_K<c\le kR$, $L^a_c=\operatorname{loc}(0)\subseteq\ell^{\alpha_{c_K}(\rho)}L^a_{c_K}$; for $c<-kR$, $\ell^{\alpha_c(\rho)}O\subseteq\ell^{\alpha_{-kR}(\rho)}O$. This gives the first expression and the inclusions. If $1-kR\le c\le kR$ and $\alpha_{c-1}(\rho)=\alpha_c(\rho)$, then $\ell^{\alpha_c(\rho)}L^a_c\subseteq\ell^{\alpha_{c-1}(\rho)}L^a_{c-1}$; descending to the least $c'\le c$ with $\alpha_{c'}(\rho)=\alpha_c(\rho)$, either $c'=-kR$ or $c'\in S(\rho)$, which gives the second expression.

Every term lies in $\ell^{\alpha_{kR}(\rho)}O$, as $\alpha_c(\rho)\ge\alpha_{kR}(\rho)$ for $c\le kR$.

For $x\in\R$, $\lceil x+t\rceil>\lceil x\rceil\iff\lceil x\rceil-x<t$. With $x=\rho-tc$, $c\in S(\rho)$ implies $\lceil\rho-tc\rceil-(\rho-tc)<t$; as $\rho\mapsto\lceil\rho-tc\rceil-(\rho-tc)$ has period $1$ and is uniformly distributed on $[0,1)$ for $\rho\in[0,1)$, the measure is $\min(t,1)\le t$.
\end{proof}

\begin{lemma}[Local lattices]\label{c0:P3:lem:local}
Let $\ell$ be a prime, $m\ge1$, $u=\ell^m$, $L_c=L^0_c$ and $M_c=L^u_c$ $(c\in\Z)$. For $1-kR\le c\le kR$ put $e=kR+1-c\in[1,2kR]$, $\delta_c=\delta^F_\ell(\operatorname{ev}_0,W_e)$ and
\[
 Z_c=\sum_{0\le i<e}\ell^{mi}L_{c-i(k-1)} .
\]
Then:
\begin{enumerate}
\item $Y_c=\operatorname{ev}_0^\flat\operatorname{loc}(W_e)$ satisfies $Y_c\subseteq L_c$, $\operatorname{rel}_\ell(L_c,Y_c)=d\,\delta_c$ and $Y_c\subseteq\sum_{0\le i<e}\ell^{mi}M_{c-i(k-1)}$;
\item $\operatorname{rel}_\ell\bigl(M_c,Z_c+\ell^{jm}M_c\bigr)\le j\,d\,\delta_c$ for every integer $j\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{c0:L7:lem:pencil}(2), $C(a)_{\ge c'}=\operatorname{ev}_aW_{\max(0,kR+1-c')}$ for $c'\in\Z$; so for $a\in\{0,u\}$ and $i\ge0$,
\[
 \operatorname{ev}_aW_{e+i(k-1)}=C(a)_{\ge c-i(k-1)},
\]
which is $W_F$ if $c-i(k-1)\le-kR$.

(1) $Y_c\subseteq L_c$ by (RM2), and $\operatorname{rel}_\ell(L_c,Y_c)=d\,\delta_c$ is the definition of $\delta^F_\ell$. Let $\tau_i$ be the integer matrix of $c_i(\cdot;u)$ on $W_F^{[e]}$. As $P'(0)=\sum_{i<e}(-u)^ic_i(P';u)$, $\operatorname{ev}_0^\flat=\sum_{i<e}(-u)^i\tau_i^\flat$. By (RM2), monotonicity of $\operatorname{loc}$ and Lemma~\ref{c0:L7:lem:taylor} at $u$,
\[
 \tau_i^\flat\operatorname{loc}(W_e)\subseteq\operatorname{loc}(\tau_i^\flat W_e)\subseteq\operatorname{loc}\bigl(\operatorname{ev}_uW_{e+i(k-1)}\bigr)=M_{c-i(k-1)},
\]
so $Y_c\subseteq\sum_{i<e}\ell^{mi}M_{c-i(k-1)}$.

(2) Let $\pi_i$ be the matrix of $c_i(\cdot;0)$, the coordinate $i$, and $Y'_c=\operatorname{ev}_u^\flat\operatorname{loc}(W_e)\subseteq M_c$. As $\operatorname{ev}_u^\flat=\sum_{i<e}u^i\pi_i^\flat$, $\operatorname{ev}_0^\flat=\pi_0^\flat$ and, by Lemma~\ref{c0:L7:lem:taylor} at $0$,
\[
 \pi_i^\flat\operatorname{loc}(W_e)\subseteq\operatorname{loc}\bigl(\operatorname{ev}_0W_{e+i(k-1)}\bigr)=L_{c-i(k-1)}\subseteq O,
\]
we get $Y'_c\subseteq Z_c$ and $\operatorname{ev}_u^\flat x-\operatorname{ev}_0^\flat x=\sum_{1\le i<e}\ell^{mi}\pi_i^\flat x\in\ell^mO$ for $x\in\operatorname{loc}(W_e)$; hence
\begin{equation}\label{c0:P3:eq:congr}
 Y'_c+\ell^mO=Y_c+\ell^mO .
\end{equation}
Let $(N,Y)$ be $(L_c,Y_c)$ or $(M_c,Y'_c)$, with $N=\operatorname{loc}(S)$, $S=C(a)_{\ge c}$. By Lemma~\ref{bt:lem:chainrel}(2), $N\cap\ell^mO=\ell^mN$, and as $Y\subseteq N$, the modular law for submodules (the objects of $\mathcal D_\ell([d])$ are submodules, (RM2)) gives
\[
 N\cap(Y+\ell^mO)=Y+(N\cap\ell^mO)=Y+\ell^mN.
\]
By (C3), (C5) with $t=1$, (C4) for $\ell^mO\subseteq Y+\ell^mO\subseteq N+\ell^mO$, and Lemma~\ref{bt:lem:chainrel}(2),
\[
 \begin{aligned}
 \operatorname{rel}_\ell(N,Y+\ell^mN)&=\operatorname{rel}_\ell(N,Y+\ell^mO)=\operatorname{rel}_\ell(N+\ell^mO,\ell^mO)-\operatorname{rel}_\ell(Y+\ell^mO,\ell^mO)\\
 &=md\,\lambda_F(S)-\operatorname{rel}_\ell(Y+\ell^mO,\ell^mO),
 \end{aligned}
\]
all terms being finite, as $\operatorname{rel}_\ell(N+\ell^mO,\ell^mO)=\operatorname{rel}_\ell(N,\ell^mN)$. By Lemma~\ref{c0:P3:lem:law}, $\lambda_F(C(u)_{\ge c})=\lambda_F(C(0)_{\ge c})$, and by \eqref{c0:P3:eq:congr} the last terms agree. Hence
\[
 \operatorname{rel}_\ell(M_c,Z_c+\ell^mM_c)\le\operatorname{rel}_\ell(M_c,Y'_c+\ell^mM_c)=\operatorname{rel}_\ell(L_c,Y_c+\ell^mL_c)\le\operatorname{rel}_\ell(L_c,Y_c)=d\,\delta_c .
\]
This is (2) for $j=1$. Let $j\ge1$. As $\ell^{jm}Z_c\subseteq Z_c$, (C5) with $t=1$ and monotonicity give
\[
 \begin{aligned}
 \operatorname{rel}_\ell\bigl(Z_c+\ell^{jm}M_c,Z_c+\ell^{(j+1)m}M_c\bigr)&=\operatorname{rel}_\ell\bigl(\ell^{jm}M_c,Z_c+\ell^{(j+1)m}M_c\bigr)\\
 &\le\operatorname{rel}_\ell\bigl(\ell^{jm}M_c,\ell^{jm}(Z_c+\ell^mM_c)\bigr)=\operatorname{rel}_\ell(M_c,Z_c+\ell^mM_c),
 \end{aligned}
\]
and the triangle inequality gives $\operatorname{rel}_\ell(M_c,Z_c+\ell^{(j+1)m}M_c)\le\operatorname{rel}_\ell(M_c,Z_c+\ell^{jm}M_c)+d\,\delta_c$; induction on $j$ gives (2).
\end{proof}

\begin{proposition}[Values at $0$ and at $P^m$]\label{c0:P3:prop}
Assume $N_v<0$ $(1\le v\le k)$. For a prime $P$ put
\[
 g(P)=\sum_{e=1}^{2kR}\delta^F_P(\operatorname{ev}_0,W_e)\ge0 .
\]
Then $\sum_{P\in T}g(P)\log P\le X_C$ for every finite set $T$ of primes, and for every prime $P$ and $m\in\N$, with $\nu_P$ the point of Definition~\ref{bt:def:nu} with $P$ in place of $q$ (Remark~\ref{bt:rem:anyprime}),
\[
 \operatorname{dist}\Bigl(\nu_P\bigl(mk^{-1}\cdot\overline{C(0)}\bigr),\nu_P\bigl(mk^{-1}\cdot\overline{C(P^m)}\bigr)\Bigr)\le2m\sqrt{\frac{R(2R+1)\,g(P)}k} .
\]
\end{proposition}

\begin{proof}
\emph{The sum.} By (DF1) and (viii) before Proposition~\ref{inp:qchar0}, $\deg C(0)=-\sum_c\deg_FC(0)_{\ge c}\ge0$. By $\delta^F_\ell\ge0$ and Lemma~\ref{c0:L7:lem:slope} with $x=kR$,
\[
 \sum_{P\in T}g(P)\log P\le\sum_{e=1}^{2kR}\delta_F(\operatorname{ev}_0,W_e)\le\sum_v\deg z_v+29(kR)^2\log(2HkR)\le X_C ;
\]
in particular $g(P)\le X_C/\log P<\infty$, so every $\delta^F_P(\operatorname{ev}_0,W_e)$ is finite.

\emph{Reduction.} For $m=0$ both points are $\nu_P(0)=o_P$. Let $m\ge1$, $\ell=P$, $u=\ell^m$, $t=m/k$, and use the notation of Lemmas~\ref{c0:P3:lem:chain} and~\ref{c0:P3:lem:local}. By Lemma~\ref{c0:P3:lem:law}, $\operatorname m(C(0))=\operatorname m(C(u))=:m_C$, so $t\cdot\overline{C(a)}=t\cdot C(a)-tm_C$ and $\nu_\ell(t\cdot\overline{C(a)})=s_{tm_C}\nu_\ell(t\cdot C(a))$ $(a\in\{0,u\})$.

Since $s_{tm_C}$ commutes with every $s_\varphi$ and preserves $\operatorname{rel}$ (S1), $E_{s_{tm_C}n,s_{tm_C}n'}=E_{n,n'}$, and the distance to be bounded is $\operatorname{dist}(A,B)$ with
\[
 A=\nu_\ell(t\cdot C(0)),\qquad B=\nu_\ell(t\cdot C(u)),\qquad \operatorname{dist}(A,B)^2=2\int_0^\infty\bigl(\operatorname{rel}(A,s_{-r}B)+\operatorname{rel}(B,s_{-r}A)\bigr)dr .
\]
Fix $r\ge0$ and $\rho\in\R$; then $(s_{-r}B)_\rho=B_{\rho-r}$, and for $c'\le kR$, by Lemma~\ref{c0:P3:lem:chain},
\begin{equation}\label{c0:P3:eq:contain}
 \ell^{\alpha_{c'}(\rho-r)}M_{c'}\subseteq B_{\rho-r},\qquad \ell^{\alpha_{c'}(\rho-r)}L_{c'}\subseteq A_{\rho-r},\qquad \ell^{\alpha_{-kR}(\rho-r)}O\subseteq A_{\rho-r}\cap B_{\rho-r} .
\end{equation}
Moreover
\[
 \alpha_{-kR}(\rho)=\lceil\rho+mR\rceil\ge\alpha_{-kR}(\rho-r),
\]
and for $c\le kR$, $i\ge0$, $c'=c-i(k-1)$, as $tk=m$,
\begin{equation}\label{c0:P3:eq:exp}
 \alpha_c(\rho)+mi=\lceil\rho-tc'+ti\rceil\ge\alpha_{c'}(\rho-r).
\end{equation}

\emph{From $A$ to $B$.} Let $A'_\rho=\ell^{\alpha_{-kR}(\rho)}O+\sum_{c\in S(\rho)}\ell^{\alpha_c(\rho)}Y_c\subseteq A_\rho$. By Lemma~\ref{c0:P3:lem:local}(1), \eqref{c0:P3:eq:exp} and \eqref{c0:P3:eq:contain}, $\ell^{\alpha_c(\rho)}Y_c\subseteq\sum_i\ell^{\alpha_c(\rho)+mi}M_{c-i(k-1)}\subseteq B_{\rho-r}$; so $A'_\rho\subseteq B_{\rho-r}$. By Lemma~\ref{c0:P3:lem:chain} and \eqref{c0:P3:eq:relsum},
\[
 \operatorname{rel}_\ell(A_\rho,B_{\rho-r})\le\operatorname{rel}_\ell(A_\rho,A'_\rho)\le\sum_{c\in S(\rho)}\operatorname{rel}_\ell\bigl(\ell^{\alpha_c(\rho)}L_c,\ell^{\alpha_c(\rho)}Y_c\bigr)=d\sum_{c\in S(\rho)}\delta_c .
\]

\emph{From $B$ to $A$.} Let $c\in S(\rho)$. By \eqref{c0:P3:eq:exp} and \eqref{c0:P3:eq:contain}, $\ell^{\alpha_c(\rho)}Z_c\subseteq A_{\rho-r}$; and $\alpha_c(\rho)+2Rm\ge\alpha_{kR}(\rho)+2Rm=\lceil\rho+mR\rceil\ge\alpha_{-kR}(\rho-r)$, so
\[
 \ell^{\alpha_c(\rho)+2Rm}M_c\subseteq\ell^{\alpha_{-kR}(\rho-r)}O\subseteq A_{\rho-r}.
\]
By Lemma~\ref{c0:P3:lem:local}(2) with $j=2R$,
\[
 \operatorname{rel}_\ell\bigl(\ell^{\alpha_c(\rho)}M_c,A_{\rho-r}\bigr)\le\operatorname{rel}_\ell\bigl(\ell^{\alpha_c(\rho)}M_c,\ell^{\alpha_c(\rho)}(Z_c+\ell^{2Rm}M_c)\bigr)\le2R\,d\,\delta_c .
\]
With $\ell^{\alpha_{-kR}(\rho)}O\subseteq A_{\rho-r}$, Lemma~\ref{c0:P3:lem:chain} for $a=u$ (with the same $S(\rho)$) and \eqref{c0:P3:eq:relsum} give $\operatorname{rel}_\ell(B_\rho,A_{\rho-r})\le2R\,d\sum_{c\in S(\rho)}\delta_c$.

\emph{Integration.} By Definition~\ref{bt:def:chains}, Lemma~\ref{c0:P3:lem:chain} and $\sum_c\delta_c=g(P)$,
\[
 \operatorname{rel}(A,s_{-r}B)+\operatorname{rel}(B,s_{-r}A)\le(2R+1)\int_0^1\sum_{c\in S(\rho)}\delta_c\,d\rho\le(2R+1)\,t\,g(P)\qquad(r\ge0).
\]
For $r\ge2mR$, Lemma~\ref{c0:P3:lem:chain} and \eqref{c0:P3:eq:contain} give $A_\rho\subseteq\ell^{\lceil\rho-mR\rceil}O\subseteq\ell^{\lceil\rho-r+mR\rceil}O\subseteq B_{\rho-r}$, and Lemma~\ref{c0:P3:lem:chain} for $a=u$ and \eqref{c0:P3:eq:contain} give $B_\rho\subseteq\ell^{\lceil\rho-mR\rceil}O\subseteq\ell^{\lceil\rho-r+mR\rceil}O\subseteq A_{\rho-r}$, so both terms vanish by (C2). Hence
\[
 \operatorname{dist}(A,B)^2\le2\cdot2mR\cdot(2R+1)\frac mk\,g(P)=\frac{4m^2R(2R+1)\,g(P)}k .\qedhere
\]
\end{proof}

\clearpage
\paperpart{Gaussian models and anchor data}\label{part:gauss}
\medskip\noindent The Gaussian model assigns points to random variables. For a single coordinate we approximate these points by sums over intervals. The anchor data specify the substitutions needed to pass between coordinates.

\section{The Gaussian model}\label{ss:gauss}
\sectionopening{We define Gaussian data and Gaussian models on filtered spaces over $K=\overline\F_p$, their digit data, word points, orbit and line families, and the functor attached to a line family, and we prove the basic identities of Gaussian data, the congruence (T1) of the functor of a line family, and the word congruence property from three properties of word points (Theorem~\ref{gm:thm:wcong}), which we derive from the projective-line identities (G6) and three properties of the projective interpolation (Theorem~\ref{gm:thm:wordprops}), using a degeneration property which every Gaussian model has (Theorem~\ref{gm:thm:degen}). The filtered spaces, points, $\boxplus$, $\langle\cdot,\cdot\rangle$, torus data and the finite and projective interpolations are those of \S\ref{ss:redp} (\S\S\ref{rp:sss:points}, \ref{rp:sss:interp}, \ref{rp:sss:core}); \S\ref{ss:redp} uses this section only in \S\S\ref{rp:sss:axioms}, \ref{cv:sss:R4} and~\ref{rp:sss:core}, while Lemmas~\ref{rp:lem:SL}, \ref{rp:lem:complete} (\S\ref{rp:sss:axioms}) and~\ref{rp:lem:end}, \ref{rp:lem:torus} (\S\ref{rp:sss:core}), which are used here, are proved there without this section; and \S\ref{ss:compare} uses Definitions~\ref{gm:def:model}, \ref{gm:def:wordprops}, \ref{gm:def:interpprops}, Theorems~\ref{gm:thm:wordprops}, \ref{gm:thm:degen}, \ref{gm:thm:J12}, \ref{gm:thm:J3}, Lemmas~\ref{gm:lem:datum}, \ref{gm:lem:split}, \ref{gm:lem:cells}, \ref{gm:lem:coord}, \ref{gm:lem:witt}, \ref{gm:lem:wittword}, \ref{gm:lem:fcalc}, Theorem~\ref{gm:thm:wcong} and \eqref{gm:eq:cellsplit}; conversely, \S\S\ref{gm:sss:fcalc}, \ref{gm:sss:proj}, \ref{gm:sss:degen}, \ref{gm:sss:sat}, \ref{gm:sss:torint} use Lemmas~\ref{cm:lem:boxorder}, \ref{cm:lem:fpoints} and~\ref{cm:lem:sumlaw}(2) of \S\ref{ss:compare}, whose proofs use only \S\ref{ss:redp}.}

\subsection{Submodules of free modules over \texorpdfstring{$\Z/p^{m+1}\Z$}{Z/pm+1Z}}\label{gm:sss:modules}
We describe the modules and the groups acting on them in the Gaussian model of \S\ref{gm:sss:model}.

Let $p$ be an odd prime, $m\ge0$, $R_m=\Z/p^{m+1}\Z$, and $V_m=R_m^{(\N)}$ the free module with basis $(e_l)_{l\in\N}$. For submodules $A,B\subseteq V_m$ with $[A:A\cap B]<\infty$ put
\[
 \ell(A,B)=\log_p[A:A\cap B],\qquad \ell(A)=\ell(A,0)=\log_p|A|\quad(A\ \text{finite}).
\]
A submodule $N$ is \emph{cofinite} if $e_l\in N$ for all large $l$, and \emph{admissible} if it is finitely generated or cofinite. Let $\Gamma_m$ be the group of $R_m$-linear automorphisms $g$ of $V_m$ with $g(e_l)=e_l$ for all large $l$, acting on submodules by $gN=g(N)$; write $g_l=g(e_l)$. For $a\in V_m$, $j\in\N$, $g\in\Gamma_m$, $l,d\in\N$ and $s\in R_m$ put
\[
 L_j(a)=R_m\,p^{m+1-j}a\ (j\le m+1),\qquad H_l(g)=\textstyle\sum_{k\ne l}R_mg_k,
\]
\[
 T_d(g)=\textstyle\sum_{k\ge d}R_mg_k,\qquad M_g(s)=R_m(g_0+sg_1)+R_m\,pg_1 .
\]
$N$ is \emph{$g$-standard} if $N=\sum_{l<d}L_{j_l}(g_l)$ or $N=\sum_{l<d}L_{j_l}(g_l)+T_d(g)$ for some $d$ and $j_l\le m+1$. For $l\in\N$ let $\mathcal N_l(g)$ be the set of submodules $N$ that are finitely generated with $N\subseteq H_l(g)$, or cofinite with $g_l\in N$. Every $N$ is admissible if it is $g$-standard or lies in some $\mathcal N_l(g)$, and $hN$ is admissible for admissible $N$ and $h\in\Gamma_m$. For $a\in V_m$ we write $\langle a\rangle=R_ma$.

For $u\in V_m$ and $a\in\N$ let $\gamma_{a,u}\in\Gamma_m$ be the shear $\gamma_{a,u}(v)=v+v_a\,(u-u_ae_a)$; its inverse is $\gamma_{a,-u}$. Let $\W^{(\N)}$ be the finitely supported sequences over $\W=\W(K)$, with basis $(e_l)$, and $\tilde{\ }:V_m\to\W^{(\N)}$ the map replacing each coordinate $x\in R_m$ by its representative in $\{0,\dots,p^{m+1}-1\}\subset\W$.

For $g\in\Gamma_m$ and $v\in\W^{(\N)}$ put $g\star v=\sum_lv_l\,\widetilde{g_l}$. A vector $v\in\W^{(\N)}$ is \emph{primitive} if some $v_l$ is a unit, and $v\equiv v'$ means $v_l-v'_l\in p^{m+1}\W$ for all $l$.

\subsection{Gaussian data and Gaussian models}\label{gm:sss:model}
Using the notation of \S\ref{c0:sss:length}, we define Gaussian data and Gaussian models and prove the identities used for them.

For a filtered space $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over $K$ and $S\in\mathfrak L$ let $\mathbb 1_S$ be the point with steps $W$ ($a\le0$), $S$ ($0<a\le1$), $0$ ($a>1$). Two points $x,x'$ are \emph{opposite} if $x\boxplus x'=0$. For opposite $x,x'$, a subspace $S\in\mathfrak L$ is \emph{split by $(x,x')$} if $\langle\mathbb 1_S,x\rangle+\langle\mathbb 1_S,x'\rangle=0$, and a point $z$ is \emph{split by $(x,x')$} if every step $z_{\ge a}$ ($a\in\R$) is.

\begin{definition}\label{gm:def:datum}
Let $\kappa>0$. A \emph{Gaussian datum} of level $m$ and variance $\kappa$ on $\mathcal M$ is a map $\zeta$ from the submodules of $V_m$ to $\mathcal P(\mathcal M)$ such that, for admissible $N,N'$, finitely generated $F,F'$ and cofinite $C,C'$,
\begin{enumerate}
\item[(G1)] $\zeta(0)=\zeta(V_m)=0$ and $\zeta(N)\boxplus\zeta(N')=\zeta(N+N')\boxplus\zeta(N\cap N')$;
\item[(G2)] $\langle\zeta F,\zeta F'\rangle=\kappa\,\ell(F\cap F')$, $\langle\zeta F,\zeta C\rangle=-\kappa\,\ell(F,C)$ and $\langle\zeta C,\zeta C'\rangle=\kappa\,\ell(V_m,C+C')$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{gm:lem:datum}
Let $\zeta$ be a Gaussian datum of level $m$ and variance $\kappa$, and $N,N'$ admissible.
\begin{enumerate}
\item If $N\cap N'=0$, then $\zeta(N+N')=\zeta(N)\boxplus\zeta(N')$; if $N+N'=V_m$ and $N\cap N'=0$, then $\zeta(N)$ and $\zeta(N')$ are opposite.
\item $\|\zeta F\|^2=\kappa\,\ell(F)$ for finitely generated $F$, and $\|\zeta C\|^2=\kappa\,\ell(V_m,C)$ for cofinite $C$. In particular $\|\zeta\langle a\rangle\|^2=(m+1)\kappa$ if $a$ is primitive, i.e.\ $a=g_0$ for some $g\in\Gamma_m$.
\item $\|\zeta(N)\boxplus\zeta(N')\|^2=\|\zeta N\|^2+\|\zeta N'\|^2+2\langle\zeta N,\zeta N'\rangle$, and for $F,F'$ finitely generated, $\langle\zeta F,\zeta F'\rangle\ge0$.
\item If $\phi:\mathcal M\to\mathcal M'$ is a morphism preserving normalized length, then $\phi_*\circ\zeta$ is a Gaussian datum of level $m$ and variance $\kappa$ on $\mathcal M'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (G1) and $\zeta(0)=0$, $\zeta(N)\boxplus\zeta(N')=\zeta(N+N')\boxplus0=\zeta(N+N')$ (Lemma~\ref{rp:lem:inner}(2)); if moreover $N+N'=V_m$, this is $\zeta(V_m)=0$. (2) Put $F'=F$, $C'=C$ in (G2); $\ell(F\cap F)=\ell(F)$ and $\ell(V_m,C+C)=\ell(V_m,C)$. For $a=g_0$, $\langle a\rangle\cong R_m$ has $p^{m+1}$ elements. (3) is Lemma~\ref{rp:lem:inner}(3), and $\ell\ge0$. (4) $\phi_*$ is an isometry commuting with $\boxplus$ and fixing $0$ (Lemma~\ref{rp:lem:inner}(6)).
\end{proof}

For a point $y$ and a set $\mathcal Y$ of points, $y$ lies in the \emph{cone} of $\mathcal Y$ if it is obtained from elements of $\mathcal Y$ and $0$ by finitely many operations $\boxplus$ and $t\cdot$ ($t\ge0$). A set $\mathcal K$ of points is \emph{flat} if it contains $0$, is closed under $\boxplus$ and $t\cdot$, and $\langle z,x\boxplus y\rangle=\langle z,x\rangle+\langle z,y\rangle$ for $x,y,z\in\mathcal K$.

\emph{Interpolation on $\mathbb P^1(\F_p)$.} We extend the interpolations of Definition~\ref{rp:def:interp} to node sets in $\mathbb P^1(K)$ and to evaluation at the nodes; the notation $P_n$, $S_n$, $\operatorname{ev}_s$, $S'^{(n)}$, $\varrho_r$, $y^{[D]}$, $\operatorname{Fr}$ is that of \S\ref{rp:sss:interp}. For $v=(v_1:v_2)\in\mathbb P^1(K)$ put $l_v=v_2X-v_1Y$, so $l_v=X-vY$ for $v\in K$ and $l_\infty=-Y$. For an $r$-integral point $z$ and $n\ge0$ let
\[
 C^r_v(z)_n=\sum_{j=0}^{n}l_v^j\,(z_{\ge r-j})^{(n-j)}\subseteq P_n .
\]
For $v\in K$ this is the set $\{f:\ c^v_j(f)\in z_{\ge r-j}\ (j\le n)\}$ of \S\ref{rp:sss:interp}: if $x\in z_{\ge r-j}$ and $h=\sum_ih_il_v^im_v^{n-j-i}\in S_{n-j}$, then $c^v_{j+i}(l_v^jxh)=h_ix\in z_{\ge r-j-i}$, as $z$ is decreasing. For a finite set $N\subseteq\mathbb P^1(K)$, $r\in\N$ and $r$-integral points $z=(z_v)_{v\in N}$ let $\mathfrak d=(N,z,r)$, $\rho=|N|r$, $A_n(\mathfrak d)=\bigcap_{v\in N}C^r_v(z_v)_n$ as in Definition~\ref{rp:def:interp}, $\pi_N=\prod_{v\in N}l_v^{2r}\in S_{2\rho}$, and $S_kA=\sum_{i=0}^kX^iY^{k-i}A\subseteq P_{d+k}$ for $A\subseteq P_d$. For $d\in\Z$ and $n\ge0$ put $d_0=\min(d,2\rho)$ and
\[
 B_n(\mathfrak d,d)=\bigl\{f\in P_n:\ \pi_Nf\in S_{n+2\rho-d_0}A_{d_0}(\mathfrak d)\bigr\}\quad(d\ge0),\qquad B_n(\mathfrak d,d)=0\quad(d<0).
\]
By (C1), $B_n(\mathfrak d,d)\in\mathcal D(\{0,\dots,n\})$. If $\ell\in S_1$ and $\ell(s)\ne0$, then $\ell B_n(\mathfrak d,d)\subseteq B_{n+1}(\mathfrak d,d)$ and $\operatorname{ev}_s(\ell f)=\ell(s)\operatorname{ev}_sf$; so $\operatorname{ev}_sB_n(\mathfrak d,d)$ increases with $n$, and for $s\in\mathbb P^1(K)$ the \emph{saturated finite interpolation}
\[
 I^\sharp(\mathfrak d;s)_{\ge a}=\bigvee_{n\ge0}\operatorname{ev}_sB_n\bigl(\mathfrak d,\rho-\lceil a\rceil\bigr)\qquad(a\in\R)
\]
is defined (Lemma~\ref{c0:lem:lambda}(6)). It is a $\rho$-integral point: $B_n(\mathfrak d,d)\subseteq B_n(\mathfrak d,d+1)$, as $S_1A_{d}(\mathfrak d)\subseteq A_{d+1}(\mathfrak d)$ (for every $v\in\mathbb P^1(K)$, $hC^r_v(z)_n\subseteq C^r_v(z)_{n+1}$ for $h\in S_1$ by the definition of $C^r_v$, as $h\,l_v^j(z_{\ge r-j})^{(n-j)}\subseteq l_v^j(z_{\ge r-j})^{(n+1-j)}$; for $v\in K$ this is Lemma~\ref{rp:lem:units}); the steps are constant on $(b-1,b]$, $b\in\Z$; they vanish for $a>\rho$; and for $a\le-\rho$, $B_n=P_n$, since $\pi_N x\in A_{2\rho}(\mathfrak d)$ for $x\in W$: $\pi_Nx\in l_v^{2r}P_{2\rho-2r}=l_v^{2r}(z_{v,\ge-r})^{(2\rho-2r)}\subseteq C^r_v(z_v)_{2\rho}$ for every $v\in N$, including $v=\infty$.

Let $I(\mathfrak d;s)_{\ge a}=\operatorname{ev}_sA_{\rho-\lceil a\rceil}(\mathfrak d)$ for $s\notin N$, as in Definition~\ref{rp:def:interp}. For $s\notin N$,
\begin{equation}\label{gm:eq:satoff}
 I^\sharp(\mathfrak d;s)=I(\mathfrak d;s):
\end{equation}
$A_{d_0}(\mathfrak d)\subseteq B_{d_0}(\mathfrak d,d)$ gives $\supseteq$; conversely, if $\pi_Nf=\sum_ih_ig_i$ with $h_i\in S_{n+2\rho-d_0}$, $g_i\in A_{d_0}(\mathfrak d)$, then $\pi_N(s)\operatorname{ev}_sf=\sum_ih_i(s)\operatorname{ev}_sg_i$ with $\pi_N(s)\ne0$; and $\operatorname{ev}_sA_{d_0}(\mathfrak d)=\operatorname{ev}_sA_d(\mathfrak d)$, both being $W$ if $d\ge2\rho$ (proof of Lemma~\ref{rp:lem:finint}(4)). (The limit below exists for all $N\subseteq\mathbb P^1(\F_p)$, $u$ and $s$, Proposition~\ref{gm:prop:satproj}.) For a node set $N\subseteq\mathbb P^1(\F_p)$, points $u=(u_v)_{v\in N}$ and $s\in\mathbb P^1(K)$ we write
\[
 \mathcal I(N,u;s)=\lim_{D\to\infty}p^{-D}\cdot I^\sharp\bigl(N,(p^D\cdot u_v^{[D]})_v,Dp^D;\operatorname{Fr}^{-D}(s)\bigr)
\]
whenever the limit exists. By \eqref{gm:eq:satoff}, for $N\subseteq\F_p$ and $s\notin N$ this is the projective interpolation of Definition~\ref{rp:def:interp}. For points $a,b,c$ put $\mathcal I(a,b,c;s)=\mathcal I(\{0,1,\infty\},u;s)$ with $u_0=a$, $u_1=b$, $u_\infty=c$.

\begin{definition}\label{gm:def:model}
Let $\kappa>0$. A \emph{Gaussian model} of level $m$ and variance $\kappa$ on a filtered space $\Omega$ over $K$ with $\lambda(W)=1$ consists of an action of $\Gamma_m$ on $\Omega$ by automorphisms preserving normalized length (written $g\cdot y$ on points) and a Gaussian datum $\zeta$ of level $m$ and variance $\kappa$ on $\Omega$ such that, for all $g\in\Gamma_m$:
\begin{enumerate}
\item[(G3)] the cone $\mathcal K_g$ of $\{\zeta N:\ N\ g\text{-standard}\}$ is flat, and every point of $\mathcal K_g$ is normal;
\item[(G4)] $g\cdot\zeta(N)=\zeta(gN)$ for admissible $N$;
\item[(G5)] for $l\in\N$ and $j\le m+1$ there are a filtered space $\Omega'$, a morphism $\psi:\Omega\to\Omega'$ preserving normalized length and a point $o$ of $\Omega'$ opposite to $\psi_*\zeta L_j(g_l)$ such that $\psi_*\zeta(N)$ is split by $(\psi_*\zeta L_j(g_l),o)$ for $N=L_{j'}(g_l)$, $j'\le j$, and for $N\in\mathcal N_l(g)$;
\item[(G6)] for every $s\in\mathbb P^1(K)$ the limits $\mathcal I(\zeta\langle g_0\rangle,\zeta M_g(1),\zeta\langle g_1\rangle;s)$ and $\mathcal I(\zeta M_g(0),\zeta\langle g_0+g_1\rangle,\zeta\langle g_1\rangle;s)$ exist and are equal, and for $s\in\{0,1,\dots,p-1\}$
\[
 \mathcal I\bigl(\zeta\langle g_0\rangle,\zeta M_g(1),\zeta\langle g_1\rangle;\bar s\bigr)=\zeta(R_mg_0+R_mg_1)\boxplus\zeta M_g(s),
\]
where $\bar s\in\F_p\subset K$ is the residue of $s$ and $M_g(s)$ is formed with $s\in R_m$.
\end{enumerate}
\end{definition}

The \emph{projective-line identities} (G6) are used only in \S\ref{gm:sss:proj}, where they give the one-step relation and the word properties (Definition~\ref{gm:def:wordprops}, Theorem~\ref{gm:thm:wordprops}); the other subsubsections use (G1)--(G5).

For a Gaussian model, the steps of $\zeta\langle e_l\rangle$ and of $\zeta H_l(1)$ come from one cell system (for every Gaussian model it exists by Proposition~\ref{op:prop:model}); by (G2), (G3) and Lemma~\ref{gm:lem:datum}, the points $\zeta\langle e_l\rangle$ ($l\in\N$) are normal of variance $(m+1)\kappa$, pairwise orthogonal, and $\zeta\langle e_l\rangle$, $\zeta H_l(1)$ are opposite by Lemma~\ref{gm:lem:datum}(1), as $\langle e_l\rangle\oplus H_l(1)=V_m$.

The \emph{coordinate cell system} of the model is a map $C$ from the Borel sets $\mathcal B$ of $\R^{\N}$ to $\mathfrak L$ such that, for some probability measure $\nu$ on $\mathcal B$,
\[
 C(\R^{\N})=W,\qquad C(E\cap E')=C(E)\wedge C(E'),\qquad C(E\cup E')=C(E)\vee C(E'),\qquad \lambda\circ C=\nu
\]
(a cell system over $(\R^{\N},\mathcal B,\nu)$, \S\ref{gm:sss:fcalc}), and $C(\{x:x_l\ge c\})=\zeta\langle e_l\rangle_{\ge c}$ and $C(\{x:-x_l\ge c\})=\zeta H_l(1)_{\ge c}$ for all $l\in\N$, $c\in\R$. By Lemma~\ref{gm:lem:coordlaw}, necessarily $\nu=\mu_m=\mathcal N(0,(m+1)\kappa)^{\otimes\N}$; so $C$ has the properties of Definition~\ref{rp:def:torus} for the product measure $\mu_m$.

For $a\in\N$ the \emph{coordinate torus datum} is $\mathsf N_a=(\zeta\langle e_a\rangle,\zeta H_a(1),E\mapsto C(\{x:x_a\in E\}))$. In the models used below, $C$ is given with the model and every $\mathsf N_a$ is complete (Definition~\ref{rp:def:torus}); we write $\tau^a_{D,t}=\tau^{\mathsf N_a}_{D,t}$.

\subsection{Digit data, word points, orbit and line families}\label{gm:sss:lines}
We define the points obtained from a Gaussian model of \S\ref{gm:sss:model} by words in Teichm\"uller digits, and the orbit and line families.

Let $X$ be a Gaussian model of level $m$ on $\Omega$ with complete coordinate torus data. Let $F:K\to K$ be the Frobenius and $t^{(D)}=F^{-D}(t)$. For $a\in\N$, $u\in V_m$, $D\in\N$ and $t\in K$ the \emph{digit operator} is the automorphism of $\Omega$
\[
 \delta_{a,u,D}(t)=\bigl(\tau^a_{D,t}\bigr)^{-1}\circ\gamma_{a,u}\circ\tau^a_{D,t}\quad(t\ne0),\qquad\delta_{a,u,D}(0)=1 .
\]
A \emph{word} is a finite sequence $\mathfrak w=((u_1,t_1),\dots,(u_k,t_k))$ in $V_m\times K$ with $(u_i)_0=0$; its \emph{value} is $\operatorname{val}(\mathfrak w)=\sum_i[t_i]\,\tilde u_i\in\W^{(\N)}$, and $\mathfrak w^{(D)}=((u_i,t_i^{(D)}))_i$. The \emph{word point} at depth $D$ is
\[
 \omega_D(\mathfrak w)=\delta_{0,u_1,D}(t_1)\circ\dots\circ\delta_{0,u_k,D}(t_k)\cdot\zeta\langle e_0\rangle .
\]
A sequence $(y_D)$ of points \emph{converges at rate $p^{-D}$} to $y$ if there is $c$ with $y_D$, $y$ $c/p^D$-close for all large $D$; the limit is unique (Lemma~\ref{rp:lem:inner}(4)). Let $\Gamma^\circ_m$ be the subgroup of $g\in\Gamma_m$ with $g_0=e_0$ and $gH_0(1)=H_0(1)$.

\begin{definition}\label{gm:def:orbit}
An \emph{orbit family} of $X$ is a map $\mathrm{pt}:\W^{(\N)}\to\mathcal P(\Omega)$ such that
\begin{enumerate}
\item[(O1)] for every word $\mathfrak w$ and every $w\equiv\operatorname{val}(\mathfrak w)$, $\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to $\mathrm{pt}(w)$;
\item[(O2)] $g\cdot\mathrm{pt}(w)=\mathrm{pt}(g\star w)$ for $g\in\Gamma^\circ_m$ and $w_0=0$;
\item[(O3)] for $a\ne0$, $t\in K^\times$ and $w_0=0$, $\tau^a_{D,t^{(D)}}\cdot\mathrm{pt}(w)$ converges at rate $p^{-D}$ to $\mathrm{pt}(w')$, where $w'_a=[t]w_a$ and $w'_l=w_l$ ($l\ne a$).
\end{enumerate}
A \emph{line family} of $X$ is an orbit family $\mathrm{pt}$ with a map $\Lambda:\W^{(\N)}\times\N\to\mathcal P(\Omega)$ such that, for primitive $v,v'$ with $v_0=v'_0=0$ and $j\le m+1$:
\begin{enumerate}
\item[(L1)] $\Lambda(v,j)=\Lambda(v',j)$ if $v\equiv v'$;
\item[(L2)] $\Lambda(\tilde a,j)=\zeta L_j(a)$ for $a\in V_m$ with $a_0=0$ and $a=g_0$ for some $g\in\Gamma_m$;
\item[(L3)] $g\cdot\Lambda(v,j)=\Lambda(g\star v,j)$ for $g\in\Gamma^\circ_m$;
\item[(L4)] (O3) holds with $\Lambda(\cdot,j)$ in place of $\mathrm{pt}$;
\item[(L5)] $g\cdot\Lambda(v,j)=\Lambda(v,j)$ if $v_i=0$ and $g_l=e_{\sigma(l)}$ for all $l$, $\sigma$ the transposition of $0$ and $i$;
\item[(L6)] for every filtered space $\Omega'$, morphism $\psi:\Omega\to\Omega'$ preserving normalized length and opposite points $n^+,n^-$ of $\Omega'$ such that $\psi_*\zeta(N)$ is split by $(n^+,n^-)$ for all $N\in\mathcal N_0(1)$, also $\psi_*\Lambda(v,j)$ is split by $(n^+,n^-)$;
\item[(L7)] $\bigl(\Lambda(v,j)\boxplus\zeta L_{m+1-j}(e_0)\bigr)\boxplus\zeta\langle e_0\rangle=\mathrm{pt}(p^{m+1-j}v)\boxplus\zeta\langle e_0\rangle$.
\end{enumerate}
\end{definition}

\begin{lemma}[Words]\label{gm:lem:words}
\begin{enumerate}
\item For every $w\in\W^{(\N)}$ with $w_0=0$ there is a word $\mathfrak w$ with $\operatorname{val}(\mathfrak w)\equiv w$.
\item If $\mathrm{pt}$ is an orbit family and $w\equiv w'$ with $w_0=w'_0=0$, then $\mathrm{pt}(w)=\mathrm{pt}(w')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $K$ is perfect, $w_l\equiv\sum_{c\le m}p^c[t_{l,c}]\bmod p^{m+1}$ with $t_{l,c}\in K$. Let $\mathfrak w$ consist of the pairs $(p^ce_l,t_{l,c})$ for $l\in\operatorname{supp}w$ and $c\le m$; then $(p^ce_l)_0=0$, $\widetilde{p^ce_l}=p^ce_l$ and
\[
 \operatorname{val}(\mathfrak w)=\sum_{l,c}[t_{l,c}]p^ce_l\equiv w.
\]
 (2) Let $\mathfrak w$ be as in (1) for $w$; then $\operatorname{val}(\mathfrak w)\equiv w'$, and by (O1) $\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to both $\mathrm{pt}(w)$ and $\mathrm{pt}(w')$.

If $y_D,y$ are $c/p^D$-close and $y_D,y'$ are $c'/p^D$-close, then $\operatorname{dist}(y,y')\le(c+c')/p^D$ for all large $D$ (Lemma~\ref{rp:lem:inner}(4)); so $\mathrm{pt}(w)=\mathrm{pt}(w')$.
\end{proof}

\subsection{Splitting, cancellation and the line family of an orbit family}\label{gm:sss:line}
We prove that every orbit family of a Gaussian model with complete coordinate torus data extends to a line family, unique on primitive $v$ with $v_0=0$ and $j\le m+1$ (Theorem~\ref{gm:thm:line}). We first derive a calculus of opposite points and of torus data (Lemmas~\ref{gm:lem:close}--\ref{gm:lem:commute}), then a cancellation law (Lemma~\ref{gm:lem:cancel}) and a generation principle for sets of vectors (Lemma~\ref{gm:lem:gen}). The construction in \S\ref{gm:sss:functor} uses the resulting comparison.

Of the model only (G1), (G2), (G4), (G5) and the coordinate torus data are used. Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$, with lattice $\mathfrak L$. For a point $x$ put $\bar x=\int u\,d\operatorname{law}(x)$, and let $\Upsilon_x$ be the functional of Lemma~\ref{rp:lem:superadd}; by Lemma~\ref{rp:lem:superadd}(2) applied to $w=\mathbb 1_S$,
\begin{equation}\label{gm:eq:ind}
 \langle x,\mathbb 1_S\rangle=\Upsilon_x(S)=\int_\R\bigl(\lambda(x_{\ge b}\wedge S)-[b\le0]\lambda(S)\bigr)\,db\quad(S\in\mathfrak L),\qquad \Upsilon_x(W)=\bar x .
\end{equation}

\begin{lemma}[Closeness]\label{gm:lem:close}
Let $x,y,z,x_k,y_k$ be points of $\mathcal M$ and $c\ge0$.
\begin{enumerate}
\item If $x_k,y_k$ are $c$-close, $x_k\to x$ and $y_k\to y$, then $x,y$ are $c$-close. If $x,y$ are $c'$-close for every $c'>c$, they are $c$-close; if they are $0$-close, $x=y$.
\item If $x,y$ are $c$-close, then $x\boxplus z$ and $y\boxplus z$ are $c$-close.
\item If $\psi:\mathcal M\to\mathcal M'$ is a morphism preserving normalized length and $\psi_*x,\psi_*y$ are $c$-close, then $x,y$ are $c$-close.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Second assertion: $x_{\ge a}\subseteq\bigwedge_{c'>c}y_{\ge a-c'}=y_{\ge a-c}$ by left continuity; the third is clear. For the first, pass to a subsequence with $\operatorname{dist}(x_k,x)+\operatorname{dist}(y_k,y)\le2^{-k}$.

By Lemma~\ref{rp:lem:metric}(4) and Tonelli's theorem,
\[
 \int_\R\sum_k(\mathrm d(x_{k,\ge a},x_{\ge a})+\mathrm d(y_{k,\ge a},y_{\ge a}))\,da<\infty,
\]
so the set $G$ of $a$ with $\mathrm d(x_{k,\ge a},x_{\ge a})\to0$ and $\mathrm d(y_{k,\ge a-c},y_{\ge a-c})\to0$ has full measure. For $a\in G$, by \eqref{eq:relrules} and $\operatorname{rel}\le\mathrm d$,
\[
 \operatorname{rel}(x_{\ge a},y_{\ge a-c})\le\mathrm d(x_{\ge a},x_{k,\ge a})+\operatorname{rel}(x_{k,\ge a},y_{k,\ge a-c})+\mathrm d(y_{k,\ge a-c},y_{\ge a-c})\xrightarrow[k\to\infty]{}0,
\]
as the middle term vanishes; so $x_{\ge a}\subseteq y_{\ge a-c}$ by (C2). For $a\in\R$ take $a_l\in G$, $a_l\uparrow a$ strictly: $x_{\ge a}\subseteq\bigwedge_ly_{\ge a_l-c}=y_{\ge a-c}$. The hypotheses are symmetric in $(x,x_k)\leftrightarrow(y,y_k)$; the same argument with these pairs interchanged gives $y_{\ge a}\subseteq x_{\ge a-c}$ for all $a\in\R$.

(2) For $k\ge1$, $\delta=1/k$ and a point $w$ let $R_kw$ be the step-finite point of the proof of Lemma~\ref{rp:lem:densecomplete}(1): $(R_kw)_{\ge a}=W$ ($a\le-k$), $w_{\ge h(a)}$ ($-k<a\le k$), $0$ ($a>k$), $h(a)=\delta\lceil a/\delta\rceil\in[a,a+\delta)$; $R_kw\to w$. Since $h(a-c-\delta)<a-c\le h(a)-c$,
\[
 (R_kx)_{\ge a}=x_{\ge h(a)}\subseteq y_{\ge h(a)-c}\subseteq y_{\ge h(a-c-\delta)}=(R_ky)_{\ge a-c-\delta}\qquad(-k<a\le k,\ a-c-\delta>-k),
\]
and in the remaining cases $(R_kx)_{\ge a}=0$ or $(R_ky)_{\ge a-c-\delta}=W$; so $R_kx,R_ky$ are $(c+\delta)$-close. For step-finite $u,u',w$ with $u,u'$ $c''$-close,
\[
 (u+w)_{\ge s}=\bigvee_au_{\ge a}\wedge w_{\ge s-a}\subseteq\bigvee_au'_{\ge a-c''}\wedge w_{\ge s-a}=(u'+w)_{\ge s-c''}.
\]
By Proposition~\ref{rp:prop:points}(1), $R_kx\boxplus R_kz$ and $R_ky\boxplus R_kz$ are $(c+\frac1l)$-close for $k\ge l$, and they converge to $x\boxplus z$, $y\boxplus z$ by ($\Phi$2). By (1), $x\boxplus z,y\boxplus z$ are $(c+\frac1l)$-close for every $l$, hence $c$-close.

(3) $\psi$ is an order embedding: $\psi A\subseteq\psi B$ gives
\[
 \lambda(A\cap B)=\lambda(\psi A\cap\psi B)=\lambda(\psi A)=\lambda(A),
\]
so $A\subseteq B$. Apply this to $x_{\ge a},y_{\ge a-c}$ and to $y_{\ge a},x_{\ge a-c}$.
\end{proof}

\begin{lemma}[Opposite points]\label{gm:lem:split}
Let $n,n'$ be opposite points of $\mathcal M$ and $q(S)=\langle\mathbb 1_S,n\rangle+\langle\mathbb 1_S,n'\rangle$ for $S\in\mathfrak L$.
\begin{enumerate}
\item $\|n'\|=\|n\|$ and $\langle n,n'\rangle=-\|n\|^2$.
\item $q(S)\le0$ for all $S$, $q(W)=0$, and for every point $z$
\[
 \langle z,n\rangle+\langle z,n'\rangle=\int_\R q(z_{\ge a})\,da\le0,
\]
with equality if and only if $z$ is split by $(n,n')$.
\item The points split by $(n,n')$ form a closed set containing $0,n,n'$ and closed under $t\cdot$ ($t\ge0$) and $\boxplus$; for split $x,y$, $\langle n,x\boxplus y\rangle=\langle n,x\rangle+\langle n,y\rangle$ and $\langle n',x\boxplus y\rangle=\langle n',x\rangle+\langle n',y\rangle$.
\item If $x$ is split by $(n,n')$, then $(x\boxplus n)\boxplus n'=x$.
\item If $x,y$ are split by $(n,n')$ and $x\boxplus n$, $y\boxplus n$ are $c$-close, then $x,y$ are $c$-close.
\item If $\psi:\mathcal M\to\mathcal M'$ is a morphism preserving normalized length, then $\psi_*n,\psi_*n'$ are opposite, and $\psi_*z$ is split by $(\psi_*n,\psi_*n')$ if and only if $z$ is split by $(n,n')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $n\boxplus n'=2\cdot m(n,n')$ by the definition of $\boxplus$ as twice the midpoint (\S\ref{rp:sss:points}), so $n\boxplus n'=0$ gives $m(n,n')=0$. By Lemma~\ref{rp:lem:inner}(3) and the definition of $\langle\cdot,\cdot\rangle$,
\[
 0=\|n\boxplus n'\|^2=\|n\|^2+\|n'\|^2+2\langle n,n'\rangle,\qquad \operatorname{dist}(n,n')^2=\|n\|^2+\|n'\|^2-2\langle n,n'\rangle=2\|n\|^2+2\|n'\|^2 .
\]
\eqref{rp:eq:CN} for the midpoint $0$ at $z=n$ gives
\[
 \|n\|^2\le\frac14\operatorname{dist}(n,n')^2=\frac12(\|n\|^2+\|n'\|^2),
\]
so $\|n\|\le\|n'\|$; by symmetry $\|n\|=\|n'\|$, and then $\langle n,n'\rangle=-\|n\|^2$.

(2) By Lemma~\ref{rp:lem:inner}(3), $q(S)\le\langle\mathbb 1_S,n\boxplus n'\rangle=\langle\mathbb 1_S,0\rangle=0$. For step-finite $x,y$, $\operatorname{law}(x+y)$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto u+v$ (Lemma~\ref{rp:lem:sum}(3)), so $\overline{x+y}=\bar x+\bar y$; since $|\bar x-\bar y|\le\int|u-v|\,d\nu_{x,y}\le\operatorname{dist}(x,y)$, density and ($\Phi$2) give $\overline{x\boxplus y}=\bar x+\bar y$ for all points.

Hence $q(W)=\bar n+\bar n'=\bar0=0$ by \eqref{gm:eq:ind}. Lemma~\ref{rp:lem:superadd}(2) for $n$ and $n'$ gives $\langle n,z\rangle+\langle n',z\rangle=\int_\R(q(z_{\ge a})-[a\le0]q(W))\,da=\int_\R q(z_{\ge a})\,da$. If $z$ is split, the integrand vanishes. Conversely, if the integral vanishes, $q(z_{\ge a})=0$ for $a$ in a set $G$ of full measure.

If $S_k\in\mathfrak L$ decrease with greatest lower bound $S$, then $\lambda(x_{\ge b}\wedge S_k)\to\lambda(x_{\ge b}\wedge S)$ and $\lambda(S_k)\to\lambda(S)$ (\S\ref{rp:sss:points}), and the integrands of $\Upsilon_x(S_k)$ are bounded by $\lambda(x_{\ge b})$ for $b>0$ and by $1-\lambda(x_{\ge b})$ for $b\le0$ (proof of Lemma~\ref{rp:lem:superadd}); by dominated convergence $q(S_k)\to q(S)$.

For $a\in\R$ take $a_k\in G$, $a_k\uparrow a$ strictly; then $z_{\ge a}=\bigwedge_kz_{\ge a_k}$ and $q(z_{\ge a})=\lim q(z_{\ge a_k})=0$.

(3) By (2) the set is the zero set of the continuous function $z\mapsto\langle z,n\rangle+\langle z,n'\rangle$; $\langle0,\cdot\rangle=0$; $\langle n,n\rangle+\langle n,n'\rangle=\|n\|^2-\|n\|^2=0$ by (1), likewise for $n'$; scaling by Lemma~\ref{rp:lem:inner}(1). For split $x,y$, by Lemma~\ref{rp:lem:inner}(3),
\[
 \langle n,x\boxplus y\rangle\ge\langle n,x\rangle+\langle n,y\rangle,\qquad\langle n',x\boxplus y\rangle\ge\langle n',x\rangle+\langle n',y\rangle ;
\]
the left sides add up to at most $0$ by (2), the right sides to $0$. So both are equalities and $x\boxplus y$ is split.

(4) Put $u=x\boxplus n$; it is split by (3). By Lemma~\ref{rp:lem:inner}(3), (3) and $\|n\boxplus n'\|=0$,
\[
 \|u\boxplus n'\|^2=\|x\|^2+\|n\|^2+2\langle n,x\rangle+\|n'\|^2+2\langle n',x\rangle+2\langle n',n\rangle
\]
\[
 =\|x\|^2+2\bigl(\langle x,n\rangle+\langle x,n'\rangle\bigr)+\|n\boxplus n'\|^2=\|x\|^2,
\]
\[
 \langle x,u\boxplus n'\rangle\ge\langle x,u\rangle+\langle x,n'\rangle\ge\|x\|^2+\langle x,n\rangle+\langle x,n'\rangle=\|x\|^2 .
\]
Hence $\operatorname{dist}(x,u\boxplus n')^2=\|x\|^2+\|u\boxplus n'\|^2-2\langle x,u\boxplus n'\rangle\le0$.

(5) By Lemma~\ref{gm:lem:close}(2), $(x\boxplus n)\boxplus n'$ and $(y\boxplus n)\boxplus n'$ are $c$-close; apply (4).

(6) $\psi_*$ is an isometry commuting with $\boxplus$ and fixing $0$ (Lemma~\ref{rp:lem:inner}(6)); apply (2).
\end{proof}

\begin{lemma}[Cells]\label{gm:lem:cells}
Let $\mathsf N=(n^+,n^-,C)$ be a torus datum on $\mathcal M$ (Definition~\ref{rp:def:torus}) and $S\in\mathfrak L$.
\begin{enumerate}
\item $S$ is split by $(n^+,n^-)$ if and only if $S=(S\cap C(E))+(S\cap C(\R\smallsetminus E))$ for every Borel set $E$. In this case $S\cap C(E)=(S\cap C(E\cap F))+(S\cap C(E\smallsetminus F))$ for all Borel $E,F$.
\item If $\mathsf N$ is complete and $S$ is split by $(n^+,n^-)$, then $\tau^{\mathsf N}_{D,t}S=S$ for $D\in\N$, $t\in K^\times$. If a point $y$ is split by $(n^+,n^-)$, then $\tau^{\mathsf N}_{D,t}\cdot y=y$.
\item If $C'$ is a map with the properties of Definition~\ref{rp:def:torus} for the same points $n^+,n^-$, then $C'=C$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use: $C(\varnothing)=0$, as $\lambda(C(\varnothing))=0$; $C(A)\cap C(A')=0$ for disjoint $A,A'$; and, for Borel $A'\subseteq A$, $\lambda(S\cap C(A))-\lambda(S\cap C(A'))\le\lambda(C(A))-\lambda(C(A'))=\operatorname{law}(n^+)(A\smallsetminus A')$ by modularity, as $(S\cap C(A))\cap C(A')=S\cap C(A')$. Put $E^c=\R\smallsetminus E$ and
\[
 \delta_S(E)=\lambda(S)-\lambda(S\cap C(E))-\lambda(S\cap C(E^c))=\lambda(S)-\lambda\bigl((S\cap C(E))+(S\cap C(E^c))\bigr)\ge0 ;
\]
by strict monotonicity, $\delta_S(E)=0$ if and only if $S=(S\cap C(E))+(S\cap C(E^c))$.

(1) Since $n^+_{\ge b}=C([b,\infty))$ and $n^-_{\ge b}=C((-\infty,-b])$, \eqref{gm:eq:ind} and the substitution $b\mapsto-b$ in $\Upsilon_{n^-}$ give
\[
 \langle\mathbb 1_S,n^+\rangle+\langle\mathbb 1_S,n^-\rangle=\int_\R\Bigl(\lambda\bigl(S\cap C([b,\infty))\bigr)+\lambda\bigl(S\cap C((-\infty,b])\bigr)-\lambda(S)\Bigr)\,db .
\]
The set $B$ of $b$ with $\operatorname{law}(n^+)(\{b\})>0$ is countable; for $b\notin B$, $C(\{b\})=0$ and $C((-\infty,b])=C((-\infty,b))$, so by modularity the integrand is $-\delta_S([b,\infty))$. Hence
\begin{equation}\label{gm:eq:cellsplit}
 \langle\mathbb 1_S,n^+\rangle+\langle\mathbb 1_S,n^-\rangle=-\int_\R\delta_S([b,\infty))\,db .
\end{equation}
So the condition on all $E$ implies that $S$ is split. Conversely, let $S$ be split; by \eqref{gm:eq:cellsplit}, $\delta_S([b,\infty))=0$ for $b$ in a set $G$ of full measure. Let $\mathcal A=\{E:\delta_S(E)=0\}$; it is closed under complements.

\emph{Intersections.} Let $E,F\in\mathcal A$. The cells of $A_1=E\cap F$, $A_2=E\cap F^c$, $A_3=E^c\cap F$, $A_4=E^c\cap F^c$ satisfy $C(A_i)\cap\sum_{i'\ne i}C(A_{i'})=C(A_i)\cap C(\bigcup_{i'\ne i}A_{i'})=0$ and $\sum_iC(A_i)=W$, so every $x\in W$ is $x=\sum_ix_i$ with unique $x_i\in C(A_i)$. Let $s\in S\cap C(E)$; then $s_3=s_4=0$.

As $F\in\mathcal A$, $s=s'+s''$ with $s'\in S\cap C(F)$, $s''\in S\cap C(F^c)$, so $s'_2=s'_4=0$, $s''_1=s''_3=0$, and comparing components, $s'_3=s_3-s''_3=0$, $s''_4=s_4-s'_4=0$. Hence $s'\in S\cap C(A_1)$, $s''\in S\cap C(A_2)$, and
\[
 S\cap C(E)=(S\cap C(E\cap F))+(S\cap C(E\cap F^c)),\qquad S\cap C(E^c)=(S\cap C(E^c\cap F))+(S\cap C(E^c\cap F^c)).
\]
As $E\in\mathcal A$, $S$ is the sum of the four parts, which lie in $S\cap C(E\cap F)$ and $S\cap C((E\cap F)^c)$; so $E\cap F\in\mathcal A$. The first identity is the last assertion of (1), once $\mathcal A$ contains all Borel sets.

\emph{Monotone unions.} If $E_k\uparrow E$, then by the inequality above $\lambda(S\cap C(E))-\lambda(S\cap C(E_k))\le\operatorname{law}(n^+)(E\smallsetminus E_k)\to0$ and $\lambda(S\cap C(E_k^c))-\lambda(S\cap C(E^c))\le\operatorname{law}(n^+)(E\smallsetminus E_k)\to0$; so $\delta_S(E)=\lim\delta_S(E_k)$.

Hence $\mathcal A$ is a $\sigma$-algebra. It contains $[b,\infty)$ for $b\in G$, and for $b\in\R$, $[b,\infty)=\bigcap_k[b_k,\infty)$ with $b_k\in G$, $b_k\uparrow b$; so $\mathcal A$ contains all Borel sets.

(2) Let
\[
 \tau=\tau^{\mathsf N}_{D,t},\qquad E_k=[-k/p^D,(k+1)/p^D),\qquad S_k=\sum_{|i|\le k}S\cap C_{D,i}.
\]
By (1), applied repeatedly to the partition of $\R$ into the graded cells of index $|i|\le k$ and $E_k^c$, $S=S_k+(S\cap C(E_k^c))$, so $\lambda(S_k)\ge\lambda(S)-\operatorname{law}(n^+)(E_k^c)$. Since $\tau$ acts on $C_{D,i}$ by the scalar $t^i$, $\tau(S\cap C_{D,i})=S\cap C_{D,i}$ and $S_k\subseteq\tau S\cap S$.

Hence $\lambda(\tau S\cap S)=\lambda(S)$, so $S\subseteq\tau S$; as $\lambda(\tau S)=\lambda(S)$ (Lemma~\ref{rp:lem:torus}(1)), $\tau S=S$. For a split point $y$ apply this to its steps.

(3) Both maps send $[b,\infty)$ to $n^+_{\ge b}$, and $(-\infty,b)=\bigcup_k(-\infty,b-\frac1k]$ to $\bigvee_kn^-_{\ge-b+1/k}$: an increasing union $E_k\uparrow E$ satisfies $C(E)=\bigvee_kC(E_k)$, as $C(E_k)\subseteq C(E)$ and $\lambda(C(E_k))\to\lambda(C(E))$ (Lemma~\ref{c0:lem:lambda}(6)); likewise $C(E)=\bigwedge_kC(E_k)$ for $E_k\downarrow E$.

Let $\mathcal C=\{E:\ C(E)\subseteq C'(E),\ C(E^c)\subseteq C'(E^c)\}$. It is closed under complements, finite intersections (as $C,C'$ preserve $\cap$ and $\cup$) and monotone unions, so it is a $\sigma$-algebra containing every $[b,\infty)$, hence all Borel sets. Then $C(E)\subseteq C'(E)$ and $\lambda(C(E))=\lambda(C'(E))$ give $C(E)=C'(E)$.
\end{proof}

\begin{lemma}[Commuting tori]\label{gm:lem:commute}
Let $\mathsf N=(n^+,n^-,C)$ be a complete torus datum on $\mathcal M$, $D\in\N$, $t\in K^\times$ and $\tau=\tau^{\mathsf N}_{D,t}$.
\begin{enumerate}
\item Let $n,n'$ be opposite points such that $n^+,n^-$ are split by $(n,n')$. Then $n,n'$ are split by $(n^+,n^-)$, $\tau\cdot n=n$, $\tau\cdot n'=n'$, and $\tau\cdot z$ is split by $(n,n')$ for every point $z$ split by $(n,n')$.
\item Let $g$ be an automorphism of $\mathcal M$ preserving normalized length with $g\cdot n^+=n^+$ and $g\cdot n^-=n^-$. Then $g\cdot(\tau\cdot y)=\tau\cdot(g\cdot y)$ for every point $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{gm:lem:split}(2) for the pair $(n,n')$, $\langle n^\pm,n\rangle+\langle n^\pm,n'\rangle=0$. Adding,
\[
 \bigl(\langle n,n^+\rangle+\langle n,n^-\rangle\bigr)+\bigl(\langle n',n^+\rangle+\langle n',n^-\rangle\bigr)=0,
\]
and both brackets are $\le0$ by Lemma~\ref{gm:lem:split}(2) for the pair $(n^+,n^-)$; so both vanish, and $n,n'$ are split by $(n^+,n^-)$. By Lemma~\ref{gm:lem:cells}(2), $\tau\cdot n=n$ and $\tau\cdot n'=n'$. As $\tau$ acts by an automorphism preserving normalized length, it is an isometry (($\Phi$5)), so $\langle\tau\cdot z,n\rangle+\langle\tau\cdot z,n'\rangle=\langle\tau\cdot z,\tau\cdot n\rangle+\langle\tau\cdot z,\tau\cdot n'\rangle=\langle z,n\rangle+\langle z,n'\rangle$; apply Lemma~\ref{gm:lem:split}(2).

(2) By Lemma~\ref{rp:lem:torus}(2) with $\phi=g$, $g_*\mathsf N=(n^+,n^-,g\circ C)$ is a complete torus datum with $\tau^{g_*\mathsf N}_{D,t}=g_\#\tau$, and $g\cdot(\tau\cdot y)=\tau^{g_*\mathsf N}_{D,t}\cdot(g\cdot y)$ by Lemma~\ref{rp:lem:end}(3) applied to the steps of $y$. By Lemma~\ref{gm:lem:cells}(3), $g\circ C=C$, so $g_*\mathsf N=\mathsf N$ and $\tau^{g_*\mathsf N}_{D,t}=\tau$.
\end{proof}

From now on let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with complete coordinate torus data $\mathsf N_a=(\zeta\langle e_a\rangle,\zeta H_a(1),C_a)$ (\S\ref{gm:sss:model}), and $\tau^a_{D,t}=\tau^{\mathsf N_a}_{D,t}$. All submodules $\langle a\rangle$, $L_j(a)$, $H_l(g)$ and the elements of $\mathcal N_l(g)$ are admissible.

\begin{definition}\label{gm:def:over}
Let $\mathcal N$ be a set of admissible submodules of $V_m$. A point $y$ of $\Omega$ is \emph{split over $\mathcal N$} if for every filtered space $\Omega'$ over $K$, every morphism $\psi:\Omega\to\Omega'$ preserving normalized length and all opposite points $n^+,n^-$ of $\Omega'$ such that $\psi_*\zeta(N)$ is split by $(n^+,n^-)$ for every $N\in\mathcal N$, the point $\psi_*y$ is split by $(n^+,n^-)$.
\end{definition}

Thus (L6) states that $\Lambda(v,j)$ is split over $\mathcal N_0(1)$.

\begin{lemma}\label{gm:lem:over}
Let $\mathcal N$ be a set of admissible submodules and $y,y_k$ points of $\Omega$.
\begin{enumerate}
\item $\zeta(N)$ is split over $\mathcal N$ for $N\in\mathcal N$.
\item If every $y_k$ is split over $\mathcal N$ and $y_k\to y$, then $y$ is split over $\mathcal N$.
\item If $g\in\Gamma_m$ and $gN\in\mathcal N$ for every $N\in\mathcal N$, and $y$ is split over $\mathcal N$, then so is $g\cdot y$.
\item If $\langle e_a\rangle,H_a(1)\in\mathcal N$ and $y$ is split over $\mathcal N$, then so is $\tau^a_{D,t}\cdot y$ ($D\in\N$, $t\in K^\times$).
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\psi,n^+,n^-$ be as in Definition~\ref{gm:def:over}. (1) is the hypothesis on $\psi$. (2) $\psi_*$ is an isometry, so $\psi_*y_k\to\psi_*y$; apply Lemma~\ref{gm:lem:split}(3). (3) $\psi\circ g$ is a morphism preserving normalized length, and $(\psi\circ g)_*\zeta(N)=\psi_*\zeta(gN)$ by (G4); so the hypothesis holds for $\psi\circ g$, and $\psi_*(g\cdot y)=(\psi\circ g)_*y$ is split. (4) By Lemma~\ref{rp:lem:torus}(2), $\tau'=\psi_\#\tau^a_{D,t}$, and by Lemma~\ref{rp:lem:end}(3) applied to the steps, $\psi_*(\tau^a_{D,t}\cdot y)=\tau'\cdot\psi_*y$ with $\tau'=\tau^{\psi_*\mathsf N_a}_{D,t}$, for the complete torus datum $\psi_*\mathsf N_a=(\psi_*\zeta\langle e_a\rangle,\psi_*\zeta H_a(1),\psi\circ C_a)$. Its two points are split by $(n^+,n^-)$; Lemma~\ref{gm:lem:commute}(1) applies.
\end{proof}

\begin{lemma}[Coordinate tori]\label{gm:lem:coord}
Let $a\in\N$, $D\in\N$, $t\in K^\times$.
\begin{enumerate}
\item If $F$ is finitely generated with $F=(F\cap\langle e_a\rangle)+(F\cap H_a(1))$, then $\zeta F$ is split by $(\zeta\langle e_a\rangle,\zeta H_a(1))$ and $\tau^a_{D,t}\cdot\zeta F=\zeta F$. In particular, for $a\ne0$ and $k\le m+1$, $\tau^a_{D,t}$ fixes $\zeta\langle e_0\rangle$ and $\zeta L_k(e_0)$.
\item If $g\in\Gamma_m$, $g e_a=e_a$ and $gH_a(1)=H_a(1)$, then $g\cdot(\tau^a_{D,t}\cdot y)=\tau^a_{D,t}\cdot(g\cdot y)$ for every point $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The points $\zeta\langle e_a\rangle,\zeta H_a(1)$ are opposite by Lemma~\ref{gm:lem:datum}(1). As $\langle e_a\rangle\cap H_a(1)=0$, $\ell(F)=\ell(F\cap\langle e_a\rangle)+\ell(F\cap H_a(1))$, and by (G2),
\[
 \langle\zeta F,\zeta\langle e_a\rangle\rangle+\langle\zeta F,\zeta H_a(1)\rangle=\kappa\bigl(\ell(F\cap\langle e_a\rangle)-\ell(F)+\ell(F\cap H_a(1))\bigr)=0 .
\]
Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{gm:lem:cells}(2) give the first assertion. For $a\ne0$, $F=\langle e_0\rangle$ and $F=L_k(e_0)$ lie in $H_a(1)$. (2) By (G4), $g\cdot\zeta\langle e_a\rangle=\zeta\langle e_a\rangle$ and $g\cdot\zeta H_a(1)=\zeta H_a(1)$; apply Lemma~\ref{gm:lem:commute}(2).
\end{proof}

\begin{lemma}[Cancellation]\label{gm:lem:cancel}
Let $x,y$ be points of $\Omega$ split over $\mathcal N_0(1)$, $k\le m+1$ and $c\ge0$. If $(x\boxplus\zeta L_k(e_0))\boxplus\zeta\langle e_0\rangle$ and $(y\boxplus\zeta L_k(e_0))\boxplus\zeta\langle e_0\rangle$ are $c$-close, then $x,y$ are $c$-close. In particular, equality of these two points implies $x=y$.
\end{lemma}

\begin{proof}
\emph{Step 1.} By (G5) for $g=1$, $l=0$, $j=m+1$ there are $\psi:\Omega\to\Omega'$ and $o$ such that $n^+=\psi_*\zeta\langle e_0\rangle$ ($L_{m+1}(e_0)=\langle e_0\rangle$) and $n^-=o$ are opposite, and $\psi_*\zeta N$ is split by $(n^+,n^-)$ for $N=L_k(e_0)$ and $N\in\mathcal N_0(1)$.

So $\psi_*x$, $\psi_*y$ are split, and by Lemma~\ref{gm:lem:split}(3) so are $u=\psi_*(x\boxplus\zeta L_k(e_0))=\psi_*x\boxplus\psi_*\zeta L_k(e_0)$ and the analogous $u'$ for $y$ (Lemma~\ref{rp:lem:inner}(6)).

The points $u\boxplus n^+$ and $u'\boxplus n^+$ are the images under $\psi_*$ of the given points, hence $c$-close; by Lemma~\ref{gm:lem:split}(5), $u,u'$ are $c$-close, and by Lemma~\ref{gm:lem:close}(3), $x\boxplus\zeta L_k(e_0)$ and $y\boxplus\zeta L_k(e_0)$ are $c$-close.

\emph{Step 2.} By (G5) for $g=1$, $l=0$, $j=k$ there are $\psi':\Omega\to\Omega''$ and $o'$ with $n'^+=\psi'_*\zeta L_k(e_0)$, $n'^-=o'$ opposite and $\psi'_*\zeta N$ split for $N\in\mathcal N_0(1)$. So $\psi'_*x,\psi'_*y$ are split by $(n'^+,n'^-)$, and $\psi'_*x\boxplus n'^+$, $\psi'_*y\boxplus n'^+$ are $c$-close by Step~1. Lemma~\ref{gm:lem:split}(5) and Lemma~\ref{gm:lem:close}(3) give the assertion; for $c=0$ use Lemma~\ref{gm:lem:close}(1).
\end{proof}

\emph{Line points.} Let $\mathrm{pt}$ be an orbit family of $X$. For $v\in\W^{(\N)}$ with $v_0=0$ and $j\le m+1$, a \emph{line point} of $(v,j)$ is a point $y$ of $\Omega$ split over $\mathcal N_0(1)$ with
\begin{equation}\label{gm:eq:linept}
 \bigl(y\boxplus\zeta L_{m+1-j}(e_0)\bigr)\boxplus\zeta\langle e_0\rangle=\mathrm{pt}\bigl(p^{m+1-j}v\bigr)\boxplus\zeta\langle e_0\rangle .
\end{equation}
Let $\mathcal L(v,j)$ be the set of line points. For $i\in\N$ let $s_i\in\Gamma_m$ be the permutation $s_ie_l=e_{\sigma_i(l)}$, $\sigma_i$ the transposition of $0$ and $i$ ($s_0=1$). Since $g\star w=\sum_lw_l\widetilde{g_l}$ is linear in $w$ and $\widetilde{g_l}$ has vanishing coordinate $0$ for $l\ne0$ if $g\in\Gamma^\circ_m$, $(g\star w)_0=0$ for $g\in\Gamma^\circ_m$ and $w_0=0$, and $g\star(p^kw)=p^k(g\star w)$.

\begin{lemma}[Line points]\label{gm:lem:linepts}
Let $\mathrm{pt}$ be an orbit family of $X$, $v\in\W^{(\N)}$ with $v_0=0$, $j\le m+1$ and $k=m+1-j$.
\begin{enumerate}
\item $\mathcal L(v,j)$ has at most one element.
\item $v'\equiv v,\quad v'_0=0 \Longrightarrow \mathcal L(v',j)=\mathcal L(v,j)$.
\item If $a\in V_m$, $a_0=0$ and some $a_l$ is a unit, then $\zeta L_j(a)\in\mathcal L(\tilde a,j)$.
\item $g\in\Gamma^\circ_m,\quad y\in\mathcal L(v,j) \Longrightarrow g\cdot y\in\mathcal L(g\star v,j)$.
\item Let $a\ne0$, $t\in K^\times$, $v'_a=[t]v_a$ and $v'_l=v_l$ ($l\ne a$). If $y\in\mathcal L(v,j)$, then $\tau^a_{D,t^{(D)}}\cdot y$ converges at rate $p^{-D}$ to a point $y'\in\mathcal L(v',j)$.
\item Let $i\in\N$ and $a\notin\{0,i\}$. Then $s_i$ commutes with $\tau^a_{D,t}$; in (5), $s_i\cdot y=y$ implies $s_i\cdot y'=y'$. If $g\in\Gamma_m$ fixes $e_0,e_i$ and $gH_0(1)=H_0(1)$, $gH_i(1)=H_i(1)$, then $s_ig=gs_i$. If $a\in V_m$, $a_0=a_i=0$, then $s_i\cdot\zeta L_j(a)=\zeta L_j(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $y,y'\in\mathcal L(v,j)$, the left sides of \eqref{gm:eq:linept} agree; Lemma~\ref{gm:lem:cancel}.

(2) $p^kv\equiv p^kv'$, so $\mathrm{pt}(p^kv)=\mathrm{pt}(p^kv')$ by Lemma~\ref{gm:lem:words}(2).

(3) Put $b=p^ka$, so $L_j(a)=\langle b\rangle$ and $L_k(e_0)=Rp^je_0$ ($R=R_m$). Every element of $\langle b\rangle$ has coordinate $0$ equal to $0$, and $cb=0$ for $c\in R$ if and only if $p^j\mid c$, as some $a_l$ is a unit. Hence
\[
 \langle b\rangle\cap L_k(e_0)=0,\qquad (\langle b\rangle+L_k(e_0))\cap\langle e_0\rangle=L_k(e_0),\qquad \langle e_0+b\rangle\cap\langle e_0\rangle=Rp^je_0=L_k(e_0),
\]
\[
 \langle b\rangle+L_k(e_0)+\langle e_0\rangle=\langle e_0+b\rangle+\langle e_0\rangle ;
\]
for the third, $c(e_0+b)\in\langle e_0\rangle\iff cb=0\iff p^j\mid c$, and then $c(e_0+b)=ce_0$. For the word $\mathfrak w=((b,1))$, $b_0=0$, $\operatorname{val}(\mathfrak w)=\tilde b\equiv p^k\tilde a$, and since $\tau^0_{D,1}=1$ (Lemma~\ref{rp:lem:torus}(1)) and $\gamma_{0,b}e_0=e_0+b$, (G4) gives $\omega_D(\mathfrak w^{(D)})=\gamma_{0,b}\cdot\zeta\langle e_0\rangle=\zeta\langle e_0+b\rangle$ for all $D$.

By (O1) and uniqueness of limits, $\mathrm{pt}(p^k\tilde a)=\zeta\langle e_0+b\rangle$. By (G1) and Lemma~\ref{gm:lem:datum}(1),
\[
 (\zeta\langle b\rangle\boxplus\zeta L_k(e_0))\boxplus\zeta\langle e_0\rangle=\zeta(\langle b\rangle+L_k(e_0))\boxplus\zeta\langle e_0\rangle=\zeta(\langle e_0+b\rangle+\langle e_0\rangle)\boxplus\zeta L_k(e_0)=\zeta\langle e_0+b\rangle\boxplus\zeta\langle e_0\rangle .
\]
Finally $L_j(a)$ is finitely generated and contained in $H_0(1)$, so $L_j(a)\in\mathcal N_0(1)$ and $\zeta L_j(a)$ is split over $\mathcal N_0(1)$ (Lemma~\ref{gm:lem:over}(1)).

(4) $g$ maps $\mathcal N_0(1)$ into itself: if $N$ is finitely generated in $H_0(1)$, so is $gN\subseteq gH_0(1)=H_0(1)$; if $N$ is cofinite with $e_0\in N$, then $gN$ is cofinite with $e_0=ge_0\in gN$. By Lemma~\ref{gm:lem:over}(3), $g\cdot y$ is split over $\mathcal N_0(1)$. Applying $g$ to \eqref{gm:eq:linept}, with Lemma~\ref{rp:lem:inner}(6), (G4), $gL_k(e_0)=L_k(e_0)$, $g\langle e_0\rangle=\langle e_0\rangle$ and (O2) for $w=p^kv$:
\[
 \bigl(g\cdot y\boxplus\zeta L_k(e_0)\bigr)\boxplus\zeta\langle e_0\rangle=\mathrm{pt}\bigl(g\star p^kv\bigr)\boxplus\zeta\langle e_0\rangle=\mathrm{pt}\bigl(p^k(g\star v)\bigr)\boxplus\zeta\langle e_0\rangle .
\]

(5) Let $\tau_D=\tau^a_{D,t^{(D)}}$ and $y_D=\tau_D\cdot y$. As $\langle e_a\rangle,H_a(1)\in\mathcal N_0(1)$, $y_D$ is split over $\mathcal N_0(1)$ (Lemma~\ref{gm:lem:over}(4)). By Lemma~\ref{rp:lem:inner}(6) and Lemma~\ref{gm:lem:coord}(1),
\[
 Y_D:=\bigl(y_D\boxplus\zeta L_k(e_0)\bigr)\boxplus\zeta\langle e_0\rangle=\tau_D\cdot\bigl(\mathrm{pt}(p^kv)\boxplus\zeta\langle e_0\rangle\bigr)=\tau_D\cdot\mathrm{pt}(p^kv)\boxplus\zeta\langle e_0\rangle .
\]
By (O3) for $w=p^kv$ (with $w'=p^kv'$), there are $c,D_0$ with $\tau_D\cdot\mathrm{pt}(p^kv)$ and $\mathrm{pt}(p^kv')$ $c/p^D$-close for $D\ge D_0$; by Lemma~\ref{gm:lem:close}(2), $Y_D$ and $Y':=\mathrm{pt}(p^kv')\boxplus\zeta\langle e_0\rangle$ are $c/p^D$-close. For $D'\ge D\ge D_0$, $Y_D,Y_{D'}$ are $2c/p^D$-close, and by Lemma~\ref{gm:lem:cancel} so are $y_D,y_{D'}$.

By Lemma~\ref{rp:lem:inner}(4), $(y_D)$ is a Cauchy sequence; by Lemma~\ref{rp:lem:densecomplete}(2) it has a limit $y'$, and by Lemma~\ref{gm:lem:close}(1) ($D'\to\infty$), $y_D,y'$ are $2c/p^D$-close for $D\ge D_0$. By Lemma~\ref{gm:lem:over}(2), $y'$ is split over $\mathcal N_0(1)$. By ($\Phi$2), $Y_D\to(y'\boxplus\zeta L_k(e_0))\boxplus\zeta\langle e_0\rangle$, and $Y_D\to Y'$ by Lemma~\ref{rp:lem:inner}(4); so $y'\in\mathcal L(v',j)$.

(6) $s_ie_a=e_a$ and $s_i$ permutes $\{e_l:l\ne a\}$, so $s_iH_a(1)=H_a(1)$, and Lemma~\ref{gm:lem:coord}(2) gives $s_i\tau^a_{D,t}=\tau^a_{D,t}s_i$ on points. In (5), $s_i\cdot y_D=\tau_D\cdot(s_i\cdot y)=y_D$, and $s_i$ preserves closeness; so $y_D$ converges at rate $p^{-D}$ to $s_i\cdot y'$ and to $y'$, and $s_i\cdot y'=y'$ (Lemma~\ref{rp:lem:inner}(4), Lemma~\ref{gm:lem:close}(1)).

For $g$ as stated and $l\notin\{0,i\}$, $ge_l\in H_0(1)\cap H_i(1)$, so $s_ige_l=ge_l=gs_ie_l$; and $s_ige_0=e_i=gs_ie_0$, $s_ige_i=e_0=gs_ie_i$. Finally $s_ia=a$ if $a_0=a_i=0$, so $s_i\cdot\zeta L_j(a)=\zeta L_j(s_ia)=\zeta L_j(a)$ by (G4).
\end{proof}

For a finite set $B\subset\N$ and $x\in\W^B$ let $\hat x\in\W^{(\N)}$ be its extension by $0$; $D_a(t)$ and $T_{ab}(x)$ are the matrices of \S\ref{rp:sss:axioms}, with $T_{ab}(x)=1+xE_{ab}$.

\begin{lemma}[Generation]\label{gm:lem:gen}
Let $I\subset\N$ be finite and $\mathcal C\subseteq\W^{(\N)}$ such that, for $v,v'\in\W^{(\N)}$ vanishing on $I$:
\begin{enumerate}
\item[(i)] $\tilde a\in\mathcal C$ for every $a\in V_m$ vanishing on $I$ with some coordinate a unit;
\item[(ii)] if $v\in\mathcal C$ and $v'\equiv v$, then $v'\in\mathcal C$;
\item[(iii)] if $v\in\mathcal C$, $g\in\Gamma_m$, $ge_f=e_f$ and $gH_f(1)=H_f(1)$ for $f\in I$, then $g\star v\in\mathcal C$;
\item[(iv)] if $v\in\mathcal C$, $a\notin I$ and $t\in K^\times$, then the vector $v'$ with $v'_a=[t]v_a$, $v'_l=v_l$ ($l\ne a$) lies in $\mathcal C$.
\end{enumerate}
Then every primitive $v\in\W^{(\N)}$ vanishing on $I$ lies in $\mathcal C$.
\end{lemma}

\begin{proof}
Let $v$ be primitive and vanish on $I$, $A=\operatorname{supp}v$, $e\notin I\cup A$ and $B=A\cup\{e\}$; so $B\cap I=\varnothing$. For $h\in\W^{B\times B}$ let $\mathsf Q(h)$ mean: $\widehat{hx}\in\mathcal C$ for every $x\in\W^B$ with $\hat x\in\mathcal C$. Then $\mathsf Q(1)$, and $\mathsf Q(h),\mathsf Q(h')\Rightarrow\mathsf Q(hh')$.

If $h\equiv h'\bmod p^{m+1}$, then $\widehat{hx}\equiv\widehat{h'x}$, so $\mathsf Q(h)\Rightarrow\mathsf Q(h')$ by (ii). For $a\in B$, $t\in K^\times$, $\widehat{D_a(t)x}$ arises from $\hat x$ as in (iv), so $\mathsf Q(D_a(t))$. For $a\ne b$ in $B$ and $c\in\Z$ let $\bar c\in R_m$ be its residue and $\gamma=\gamma_{b,\bar ce_a}$, so $\gamma(w)=w+\bar cw_be_a$.

It fixes $e_f$ and maps $H_f(1)$ into itself for $f\in I$ (as $a,b\notin I$), and so does $\gamma^{-1}=\gamma_{b,-\bar ce_a}$; and
\[
 \gamma\star\hat x=\hat x+\tilde c\,x_be_a\equiv\widehat{T_{ab}(c)x},
\]
where $\tilde c\equiv c$ is the representative of $\bar c$. By (iii) and (ii), $\mathsf Q(T_{ab}(c))$. By Lemma~\ref{rp:lem:SL} with $o=m+1$, $\mathsf Q(h)$ for every $h$ with $\det h=1$.

The matrix with a singleton first index set $(v_l)_{l\in A}$ is nondegenerate, as $v$ is primitive. Lemma~\ref{rp:lem:complete}, with $\ast=e$, gives $r\in A$ and $g\in\W^{B\times B}$ with $\det g=1$, $g_{r,e}=0$ and $g_{r,l}=v_l$ for $l\in A$.

For $h=g^{\mathsf T}$, $\det h=1$ and $h\,e_r=(g_{r,l})_{l\in B}$, so $\widehat{he_r}=v$. As $r\notin I$, $e_r\in V_m$ vanishes on $I$ and has the unit coordinate $1$ at $r$, so $\hat e_r=\widetilde{e_r}\in\mathcal C$ by (i), and $\mathsf Q(h)$ gives $v\in\mathcal C$.
\end{proof}

\begin{theorem}[Line family]\label{gm:thm:line}
Let $X$ be a Gaussian model of level $m$ with complete coordinate torus data and $\mathrm{pt}$ an orbit family of $X$. For every primitive $v\in\W^{(\N)}$ with $v_0=0$ and $j\le m+1$, $\mathcal L(v,j)$ has exactly one element $\Lambda(v,j)$; put $\Lambda(v,j)=0$ for the other $(v,j)$. Then $(\mathrm{pt},\Lambda)$ is a line family of $X$, and every line family $(\mathrm{pt},\Lambda')$ of $X$ satisfies $\Lambda'(v,j)=\Lambda(v,j)$ for primitive $v$ with $v_0=0$ and $j\le m+1$.
\end{theorem}

\begin{proof}
\emph{Existence.} For $i\in\N$ let $\mathcal C_i$ be the set of $v\in\W^{(\N)}$ such that, if $v_0=v_i=0$, then for every $j\le m+1$ some $y\in\mathcal L(v,j)$ satisfies $s_i\cdot y=y$. We check the conditions of Lemma~\ref{gm:lem:gen} for $\mathcal C_i$ and $I=\{0,i\}$, with $v$ vanishing on $I$. (i): $\zeta L_j(a)$, by Lemma~\ref{gm:lem:linepts}(3),(6). (ii): Lemma~\ref{gm:lem:linepts}(2). (iii): $g\in\Gamma^\circ_m$, and for $y\in\mathcal L(v,j)$ with $s_i\cdot y=y$, $g\cdot y\in\mathcal L(g\star v,j)$ by Lemma~\ref{gm:lem:linepts}(4) and $s_i\cdot(g\cdot y)=g\cdot(s_i\cdot y)=g\cdot y$ by Lemma~\ref{gm:lem:linepts}(6). (iv): $a\notin\{0,i\}$; the point $y'$ of Lemma~\ref{gm:lem:linepts}(5) satisfies $y'\in\mathcal L(v',j)$ and $s_i\cdot y'=y'$ by Lemma~\ref{gm:lem:linepts}(6).

Hence every primitive $v$ with $v_0=v_i=0$ lies in $\mathcal C_i$. For primitive $v$ with $v_0=0$ take $i=0$: $\mathcal L(v,j)\ne\varnothing$, and by Lemma~\ref{gm:lem:linepts}(1) it has one element.

\emph{Line family.} Let $v,v'$ be primitive with $v_0=v'_0=0$ and $j\le m+1$. (L1) is Lemma~\ref{gm:lem:linepts}(2). (L2): for $a=g_0$ some $a_l$ is a unit (else $g$ would not be invertible modulo $p$), $\tilde a$ is primitive, and Lemma~\ref{gm:lem:linepts}(3) applies. (L3): $g\star v$ is primitive (its reduction modulo $p$ is the image of that of $v$ under the reduction of $g$) with $(g\star v)_0=0$; Lemma~\ref{gm:lem:linepts}(4). (L4): $v'$ of Lemma~\ref{gm:lem:linepts}(5) is primitive with $v'_0=0$; Lemma~\ref{gm:lem:linepts}(5). (L5): for $v_i=0$, $v\in\mathcal C_i$ gives $y\in\mathcal L(v,j)$ with $s_i\cdot y=y$, and $y=\Lambda(v,j)$. (L6) and (L7) hold as $\Lambda(v,j)\in\mathcal L(v,j)$.

\emph{Uniqueness.} By (L6) and (L7),
\[
 \Lambda'(v,j)\in\mathcal L(v,j)=\{\Lambda(v,j)\}.
\]
\end{proof}

\subsection{The functor of a line family}\label{gm:sss:functor}
We define the functor attached to a line family on a core, prove the congruence (T1), and derive from the move property (M) the equivariance and pull identities, the properties of $\zeta$ required in (R1) except those involving partitions, entropy, the Pythagoras identity and Frobenius block data, the shears (T4) and the torus property (T2$^\circ$) (Proposition~\ref{gm:prop:functor}). We study how this functor behaves under changes of the data in \S\ref{gm:sss:move}.

Let $\Omega_0$ be the probability space defined before Lemma~\ref{inp:coordsizes} and $\mathcal G$ the group of (iii) before Proposition~\ref{inp:qchar0}. Let $n=m+1$ and $q=p^n$, with $m$ the level of Definition~\ref{gm:def:functor} below, and fix \emph{standard coordinates} $S_l:\Omega_0\to\Z/q\Z$ ($l\in\N$), namely $S_l=\omega_{(q-2,l)}$; the factor $(q-2,l)$ of $\Omega_0$ has size $q$, so $S_l$ is uniformly distributed, and the $S_l$ depend on pairwise distinct single factors; for a finite set $A$ fix an injection $\iota_A:A\to\N\smallsetminus\{0\}$.

A \emph{coordinate map} for a jointly uniform family $Z$ indexed by $A$ is a $g\in\mathcal G$ with $g\cdot S_{\iota_A(k)}=Z_k$ for $k\in A$. For $r\in\W^A$ put $\hat r=\sum_{k\in A}r_ke_{\iota_A(k)}\in\W^{(\N)}$; so $\hat r_0=0$.

\begin{definition}\label{gm:def:functor}
Let $n=m+1$, $\mathfrak W'$ a filtered space over $K$ with an action of $\mathcal G$, $X$ a Gaussian model of level $m$ on $\Omega$, $\varphi:\Omega\to\mathfrak W'$ a morphism preserving normalized length, $(\mathrm{pt},\Lambda)$ a line family of $X$, and $Z\mapsto g_Z$ a choice of coordinate maps. The \emph{functor of $(\varphi,\Lambda)$} is
\[
 \xi_\Lambda(Z,M,a)=g_Z\cdot\mathop{\boxplus}_{\alpha\in\Sigma}\ \mathop{\boxplus}_{j<n}\ a_{\alpha,j}\cdot\varphi_*\Lambda\bigl(\widehat{M_\alpha},j+1\bigr),
\]
for jointly uniform $Z$ indexed by $A$, nondegenerate $M\in\W^{\Sigma\times A}$ and weights $a$, the iterated sums $\boxplus$ taken in a fixed order of $\Sigma\times\{0,\dots,n-1\}$.
\end{definition}

\begin{lemma}\label{gm:lem:congr}
The functor $\xi_\Lambda$ satisfies (T1): $\xi_\Lambda(Z,M,a)=\xi_\Lambda(Z,M',a)$ if $M\equiv M'\bmod p^n$ entrywise and $M,M'$ are nondegenerate.
\end{lemma}

\begin{proof}
For a covector $\alpha$, $\bar M_\alpha\ne0$ since $\bar M$ has rank $|\Sigma|$; so some $M_{\alpha,k}$ is a unit and $\widehat{M_\alpha}$ is primitive, with $\widehat{M_\alpha}_0=0$; likewise for $M'$. As $\widehat{M_\alpha}\equiv\widehat{M'_\alpha}$ and $j+1\le n=m+1$, (L1) gives $\Lambda(\widehat{M_\alpha},j+1)=\Lambda(\widehat{M'_\alpha},j+1)$ for all $\alpha$, $j$. The two sides of the assertion are the same expression in these points and $g_Z$.
\end{proof}

\emph{The move property.} For $a\in V_m$ put $S_a=\sum_la_lS_l:\Omega_0\to\Z/q\Z$; thus $S_{e_l}=S_l$, and $h\cdot S_a=\sum_la_l\,h\cdot S_l$ for $h\in\mathcal G$, as $h\cdot Y=Y\circ h^{-1}$ is additive in $Y$. Let $\varphi$ and $\Lambda$ be as in Definition~\ref{gm:def:functor}. We say that $(\varphi,\Lambda)$ has the \emph{move property} if
\begin{enumerate}
\item[(M)] for $h,h'\in\mathcal G$, $g\in\Gamma^\circ_m$, primitive $v\in\W^{(\N)}$ with $v_0=0$ and $j\le m+1$ such that $h'\cdot S_{e_l}=h\cdot S_{g_l}$ for every $l$ with $v_l\ne0$,
\[
 h'\cdot\varphi_*\Lambda(v,j)=h\cdot\varphi_*\Lambda(g\star v,j).
\]
\end{enumerate}
For a jointly uniform $E$ indexed by $\Sigma$ and weights $a$ on $\Sigma\times\{0,\dots,n-1\}$ put $\zeta_\Lambda(E,a)=\xi_\Lambda(E,1,a)$, with $1\in\W^{\Sigma\times\Sigma}$ the identity matrix.

\begin{lemma}\label{gm:lem:coordmaps}
\begin{enumerate}
\item Every jointly uniform $Z$ indexed by a finite set $A$ has a coordinate map.
\item Let $A,A'$ be finite, $Z$ jointly uniform indexed by $A'$ and $L\in\Z^{A\times A'}$ such that $LZ$ (computed modulo $q$) is jointly uniform. Then there is $g\in\Gamma^\circ_m$ with $g\,e_{\iota_A(k)}=\sum_{\beta\in A'}L_{k\beta}e_{\iota_{A'}(\beta)}$ for $k\in A$, and $ML$ is nondegenerate for every nondegenerate $M\in\W^{\Sigma\times A}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The variables $S_{\iota_A(k)}$ ($k\in A$) are uniform and depend on pairwise distinct single factors, so they are independent and $(S_{\iota_A(k)})_{k\in A}$ is jointly uniform. Lemma~\ref{ec:lem:homog} applied to $E=(S_{\iota_A(k)})_k$ and $E'=Z$ gives $g\in\mathcal G$ with $Z_k=S_{\iota_A(k)}\circ g^{-1}=g\cdot S_{\iota_A(k)}$.

(2) Let $\bar L\in R_m^{A\times A'}$ be the reduction of $L$ modulo $q$. Since $LZ$ is uniform on $R_m^A$, for each $k'\in A$ there is $\omega$ with $\bar LZ(\omega)=e_{k'}$; so there is $Y\in R_m^{A'\times A}$ with $\bar LY=1$. Hence $\bar L$ modulo $p$ has rank $|A|$, and $x^{\mathsf T}\bar M\bar L=0\Rightarrow x^{\mathsf T}\bar M=0\Rightarrow x=0$ for the reductions modulo $p$; so $ML$ is nondegenerate.

Let $B\subset\N\smallsetminus\{0\}$ be finite with $\iota_A(A)\cup\iota_{A'}(A')\subseteq B$, and $F=\bigoplus_{l\in B}R_me_l$. Put $u_k=\sum_\beta\bar L_{k\beta}e_{\iota_{A'}(\beta)}$ and $\psi_{k'}(x)=\sum_\beta Y_{\beta k'}x_{\iota_{A'}(\beta)}$ for $x\in F$; then $\psi_{k'}(u_k)=[k=k']$.

\emph{Claim.} If $x_k\in F$ ($k\in A$) and linear forms $\psi_{k'}$ on $F$ satisfy $\psi_{k'}(x_k)=[k=k']$, then $(x_k)$ extends to a basis of $F$ by $|B|-|A|$ further vectors. Indeed $F=\bigoplus_kR_mx_k\oplus G$ with $G=\bigcap_{k'}\ker\psi_{k'}$ (write $x=\sum_k\psi_k(x)x_k+(x-\sum_k\psi_k(x)x_k)$).

As a direct summand of $F$, $G$ is finitely generated and projective over the local ring $R_m$, hence free, and comparing dimensions over $\F_p$ after reduction modulo $p$, of rank $|B|-|A|$.

Apply the claim to $(u_k)$ and to $(e_{\iota_A(k)})$ (with the coordinate forms), obtaining bases $(u_k)\cup(y_i)_{i\in I}$ and $(e_{\iota_A(k)})\cup(y'_i)_{i\in I}$ of $F$. Let $g$ be the $R_m$-linear map with $g\,e_{\iota_A(k)}=u_k$, $g\,y'_i=y_i$ and $g\,e_l=e_l$ for $l\notin B$. It is bijective, $g_0=e_0$, $g_l=e_l$ for large $l$, and $gH_0(1)=H_0(1)$, since $H_0(1)=F\oplus\bigoplus_{l\notin B\cup\{0\}}R_me_l$ and $gF=F$.
\end{proof}

For points $x_i,y_i$ ($i\le r$), $c_i\ge0$ and $t_i\ge0$: if $x_i,y_i$ are $c_i$-close, then $\boxplus_it_i\cdot x_i$ and $\boxplus_it_i\cdot y_i$ (the same order of summation) are $\sum_it_ic_i$-close. Indeed $t\cdot x,t\cdot y$ are $tc$-close by ($\Phi$1); $x\boxplus x'$ and $y\boxplus y'$ are $(c+c')$-close by Lemma~\ref{gm:lem:close}(2) applied twice (with Lemma~\ref{rp:lem:inner}(2)) and the triangle rule $x_{\ge a}\subseteq y_{\ge a-c}\subseteq z_{\ge a-c-c'}$.

\begin{lemma}[Flat cones]\label{gm:lem:flat}
Let $\mathcal K$ be a flat set of points, $x_1,\dots,x_r\in\mathcal K$, and $u,v$ points obtained from $x_1,\dots,x_r$ by finitely many operations $\boxplus$ and $t\cdot$ ($t\ge0$), with coefficient vectors $c(u),c(v)\in\R_{\ge0}^r$ defined by $c(x_i)=e_i$, $c(y\boxplus y')=c(y)+c(y')$, $c(t\cdot y)=t\,c(y)$. If $\sum_ic(u)_i\langle w,x_i\rangle=\sum_ic(v)_i\langle w,x_i\rangle$ for all $w\in\mathcal K$ (for instance, if $c(u)=c(v)$), then $u=v$.
\end{lemma}

\begin{proof}
By induction on the construction, $u\in\mathcal K$ and $\langle w,u\rangle=\sum_ic(u)_i\langle w,x_i\rangle$ for $w\in\mathcal K$, by flatness and Lemma~\ref{rp:lem:inner}(1); likewise for $v$. Hence $\langle w,u\rangle=\langle w,v\rangle$ for $w\in\mathcal K$, and
\[
 \operatorname{dist}(u,v)^2=\langle u,u\rangle+\langle v,v\rangle-2\langle u,v\rangle=\bigl(\langle u,u\rangle-\langle u,v\rangle\bigr)+\bigl(\langle v,v\rangle-\langle v,u\rangle\bigr)=0 .\qedhere
\]
\end{proof}

For a point $y$ of a filtered space and $t\ge0$, the \emph{truncation} $y^{(t)}$ at level $t$ is the filtration with steps $W$ ($a\le-t$), $y_{\ge a}$ ($-t<a\le t$) and $0$ ($a>t$); it is left continuous, its steps have join $W$ and meet $0$, so it is a point, with bounded law.

\begin{lemma}[Truncation]\label{gm:lem:trunc}
Let $y$ be a point, $t\ge0$ and $c_t(u)=\max(-t,\min(u,t))$. Then $\nu_{y,y^{(t)}}$ is the image of $\operatorname{law}(y)$ under $u\mapsto(u,c_t(u))$, and
\[
 \operatorname{dist}(y,y^{(t)})^2=\int_{|u|>t}(|u|-t)^2\,d\operatorname{law}(y).
\]
If $y$ is normal, then $\bigl(t\operatorname{dist}(y,y^{(t)})\bigr)^2\le3\|y\|^4$.
\end{lemma}

\begin{proof}
For $-t<b\le t$, $y_{\ge a}\wedge y^{(t)}_{\ge b}=y_{\ge\max(a,b)}$ and $\{c_t(u)\ge b\}=\{u\ge b\}$; for $b\le-t$, $y_{\ge a}\wedge y^{(t)}_{\ge b}=y_{\ge a}$ and $c_t(u)\ge b$ always; for $b>t$, both sides vanish. So the image measure has the quadrant values \eqref{rp:eq:coupling}, and Lemma~\ref{rp:lem:coupling} (uniqueness) gives the first assertion.

Hence, by the definition of $\operatorname{dist}$ and as $|u-c_t(u)|=(|u|-t)_+$, $\operatorname{dist}(y,y^{(t)})^2=\int(u-c_t(u))^2\,d\operatorname{law}(y)=\int_{|u|>t}(|u|-t)^2\,d\operatorname{law}(y)$. If $\operatorname{law}(y)=\mathcal N(0,s^2)$ with $s=\|y\|$, then $(|u|-t)^2\le u^2\le u^4/t^2$ on $\{|u|>t\}$ ($t>0$), so $t^2\operatorname{dist}(y,y^{(t)})^2\le\int u^4\,d\mathcal N(0,s^2)=3s^4$; for $t=0$ the bound is trivial.
\end{proof}

\begin{proposition}[The functor of a line family]\label{gm:prop:functor}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with complete coordinate torus data, $\varphi$, $(\mathrm{pt},\Lambda)$ and $Z\mapsto g_Z$ as in Definition~\ref{gm:def:functor}, and assume that $\mathcal G$ acts on $\mathfrak W'$ by automorphisms preserving normalized length and that $(\varphi,\Lambda)$ has the move property. Let $\xi=\xi_\Lambda$, $\zeta=\zeta_\Lambda$, and let $Z$ be jointly uniform indexed by $A$.
\begin{enumerate}
\item If $h\in\mathcal G$ is a coordinate map for $Z$, then $\xi(Z,M,a)=h\cdot\boxplus_{\alpha,j}a_{\alpha,j}\cdot\varphi_*\Lambda(\widehat{M_\alpha},j+1)$ for all $M$, $a$.
\item (\emph{Equivariance.}) $h\cdot\xi(Z,M,a)=\xi(h\cdot Z,M,a)$ for $h\in\mathcal G$.
\item (\emph{Pull.}) $\xi(LZ',M,a)=\xi(Z',ML,a)$ for jointly uniform $Z'$ indexed by $A'$ and $L\in\Z^{A\times A'}$ with $LZ'$ jointly uniform.
\item For jointly uniform $E$ indexed by $\Sigma$, $\zeta(E,a)$ is normal with mean zero and satisfies the tail bound $(t\operatorname{dist}(\zeta(E,a),\zeta(E,a)^{(t)}))^2\le3\|\zeta(E,a)\|^4$ ($t\ge0$), $\zeta(E,a+a')=\zeta(E,a)\boxplus\zeta(E,a')$, $\zeta(E,ta)=t\cdot\zeta(E,a)$, $\langle\zeta(E,a),\zeta(E,a')\rangle=\sum_{x,y}a_xG_\kappa(x,y)a'_y$, $h\cdot\zeta(E,a)=\zeta(h\cdot E,a)$, and $\zeta(E,a)=\zeta(E\circ\iota,a\circ\iota)$ for an injective $\iota:\Sigma'\to\Sigma$ if $a$ vanishes outside $\iota(\Sigma')\times\{0,\dots,n-1\}$.
\item (\emph{Shears.}) Let $\alpha\ne\gamma$ in $\Sigma$, $i\ge0$, $u,c\in\Z$ with $p\nmid u$ (every unit and every element of $\Z/q\Z$ lifts to such $u$, $c$), and $E'_\alpha=uE_\alpha+p^icE_\gamma$, $E'_\beta=E_\beta$ ($\beta\ne\alpha$). If $a_\alpha^{\ge l+i}\le a_\gamma^{\ge l}$ for all $l\ge0$, then $\zeta(E',a)=\zeta(E,a)$. In particular $\zeta$ satisfies (T4) and the invariance under $E'_\alpha=uE_\alpha+\chi E_\gamma$ of (R1).
\item (\emph{Torus data.}) For $l\in A$ and every coordinate map $h$ of $Z$, $\mathsf N=(h\circ\varphi)_*\mathsf N_{\iota_A(l)}$ is a complete torus datum on $\mathfrak W'$ whose torus family is a torus family for $(Z,l)$. Thus $(\zeta,\xi)$ satisfies (T2$^\circ$).
\end{enumerate}
\end{proposition}

\begin{proof}
Write
\[
 \iota=\iota_A,\qquad Y_{\alpha,j}=\varphi_*\Lambda(\widehat{M_\alpha},j+1),\qquad v_\alpha=\widehat{M_\alpha}.
\]
As in the proof of Lemma~\ref{gm:lem:congr}, every $v_\alpha$ is primitive with $(v_\alpha)_0=0$, and $j+1\le m+1$. Elements of $\mathcal G$ act on points of $\mathfrak W'$ through automorphisms preserving normalized length, so by Lemma~\ref{rp:lem:inner}(6) they commute with $\boxplus$ and $t\cdot$; so do $\varphi_*$ and the actions of $\Gamma_m$ and of the $\tau^a_{D,t}$ on points of $\Omega$ (Lemma~\ref{rp:lem:torus}(1)). We use this without comment.

(1) For $l$ with $(v_\alpha)_l\ne0$, $l=\iota(k)$ and $h\cdot S_{e_l}=Z_k=g_Z\cdot S_{e_l}$. (M) with $g=1$ ($1\star v=v$) gives $h\cdot Y_{\alpha,j}=g_Z\cdot Y_{\alpha,j}$; so
\[
 h\cdot\boxplus a_{\alpha,j}\cdot Y_{\alpha,j}=\boxplus a_{\alpha,j}\cdot g_Z\cdot Y_{\alpha,j}=\xi(Z,M,a).
\]

(2) $h\cdot Z$ is jointly uniform (Lemma~\ref{rp:lem:unif}(2)), and $hg_Z$ is a coordinate map for it: $(hg_Z)\cdot S_{\iota(k)}=h\cdot Z_k$. By (1),
\[
 \xi(h\cdot Z,M,a)=(hg_Z)\cdot\boxplus a_{\alpha,j}\cdot Y_{\alpha,j}=h\cdot\xi(Z,M,a).
\]

(3) Let $g\in\Gamma^\circ_m$ be as in Lemma~\ref{gm:lem:coordmaps}(2); $ML$ is nondegenerate. For $l=\iota_A(k)$, $g_l=\sum_\beta\bar L_{k\beta}e_{\iota_{A'}(\beta)}$ and
\[
 g_{LZ'}\cdot S_{e_l}=(LZ')_k=\sum_\beta L_{k\beta}Z'_\beta=\sum_\beta L_{k\beta}\,g_{Z'}\cdot S_{e_{\iota_{A'}(\beta)}}=g_{Z'}\cdot S_{g_l}.
\]
By (M), $g_{LZ'}\cdot\varphi_*\Lambda(v_\alpha,j)=g_{Z'}\cdot\varphi_*\Lambda(g\star v_\alpha,j)$. Here $g\star v_\alpha=\sum_kM_{\alpha k}\widetilde{g_{\iota(k)}}\equiv\sum_\beta(ML)_{\alpha\beta}e_{\iota_{A'}(\beta)}=\widehat{(ML)_\alpha}$, and both are primitive with vanishing coordinate $0$; by (L1), $\Lambda(g\star v_\alpha,j)=\Lambda(\widehat{(ML)_\alpha},j)$. Sum over $(\alpha,j)$ with weights $a_{\alpha,j}$.

(4) For $M=1$, $v_\beta=e_{\iota_\Sigma(\beta)}$, and $e_{\iota_\Sigma(\beta)}=g_0$ for the permutation $g$ exchanging $e_0$ and $e_{\iota_\Sigma(\beta)}$; by (L2), $Y_{\beta,j}=\varphi_*\zeta L_{j+1}(e_{\iota_\Sigma(\beta)})$. The modules $L_{j+1}(e_l)=\sum_{l'<d}L_{j_{l'}}(e_{l'})$ ($j_l=j+1$, $j_{l'}=0$ otherwise) are $1$-standard, so the points $\zeta L_{j+1}(e_{\iota_\Sigma(\beta)})$ lie in the flat cone $\mathcal K_1$ of (G3).

Thus $\zeta(E,a)=(g_E\circ\varphi)_*U(a)$, where $U(a)\in\mathcal K_1$ is the iterated sum of the points $a_{\beta,j}\cdot\zeta L_{j+1}(e_{\iota_\Sigma(\beta)})$. By (G3), $U(a)$ is normal, and $(g_E\circ\varphi)_*$ preserves laws (Lemma~\ref{rp:lem:monotone}) and is an isometry commuting with $\boxplus$ and $t\cdot$.

So $\zeta(E,a)$ is normal, hence has mean zero and satisfies the tail bound (Lemma~\ref{gm:lem:trunc}), and additivity and homogeneity follow from Lemma~\ref{gm:lem:flat} applied to $U(a+a')$, $U(a)\boxplus U(a')$ and to $U(ta)$, $t\cdot U(a)$.

By (G2), $\ell(L_k(e_l))=k$ and $L_k(e_l)\cap L_{k'}(e_{l'})=[l=l']L_{\min(k,k')}(e_l)$, so
\[
 \bigl\langle\zeta L_{j+1}(e_{\iota_\Sigma(\beta)}),\zeta L_{j'+1}(e_{\iota_\Sigma(\beta')})\bigr\rangle=\kappa\,[\beta=\beta']\,(\min(j,j')+1)=G_\kappa\bigl((\beta,j),(\beta',j')\bigr),
\]
and the Gram identity follows from flatness and Lemma~\ref{rp:lem:inner}(1). Equivariance is (2). For the restriction, let $\pi\in\Gamma^\circ_m$ be a permutation of the $e_l$, $l\ne0$, of finite support with $\pi\,e_{\iota_{\Sigma'}(s)}=e_{\iota_\Sigma(\iota(s))}$ ($s\in\Sigma'$). Then
\[
 g_{E\circ\iota}\cdot S_{e_{\iota_{\Sigma'}(s)}}=E_{\iota(s)}=g_E\cdot S_{\pi e_{\iota_{\Sigma'}(s)}},
\]
and (M) gives
\[
 g_{E\circ\iota}\cdot\varphi_*\zeta L_{j+1}(e_{\iota_{\Sigma'}(s)})=g_E\cdot\varphi_*\zeta L_{j+1}(e_{\iota_\Sigma(\iota(s))}).
\]

By Lemma~\ref{gm:lem:flat} in $\mathcal K_1$, the terms of $\zeta(E,a)$ with $\beta\notin\iota(\Sigma')$, which have weight $0$, may be omitted.

(5) Let $L\in\Z^{\Sigma\times\Sigma}$ be the identity matrix with $L_{\alpha\alpha}=u$, $L_{\alpha\gamma}=p^ic$; it is invertible modulo $q$, so $E'=LE$ depends on the factors of $E$ and is uniform on $(\Z/q\Z)^\Sigma$, i.e.\ jointly uniform, and $\zeta(E',a)=\xi(E,L,a)$ by (3).

Write $e_\beta$ for $e_{\iota_\Sigma(\beta)}$ and $f=\bar ue_\alpha+p^i\bar ce_\gamma\in V_m$; then $\widehat{L_\alpha}\equiv\tilde f$, and $f=g_0$ for the automorphism $g$ with $g_0=f$, $g\,e_\alpha=e_0$ and $g\,e_l=e_l$ otherwise.

By (L1), (L2) and the proof of (4), $\zeta(E',a)=(g_E\circ\varphi)_*U'$ and $\zeta(E,a)=(g_E\circ\varphi)_*U$, where $U'$ and $U$ are the iterated sums of the points $a_{\beta,j}\cdot\zeta L_{j+1}(e_\beta)$ ($\beta\ne\alpha$) and $a_{\alpha,j}\cdot\zeta L_{j+1}(f)$, resp.\ $a_{\alpha,j}\cdot\zeta L_{j+1}(e_\alpha)$. It suffices to show $U=U'$.

\emph{Matching.} Let $\mu=\sum_{j\ge i}a_{\alpha,j}\delta_{j-i}$ and $\nu=\sum_ja_{\gamma,j}\delta_j$, finite measures on $\{0,\dots,n-1\}$ with $\mu([l,\infty))\le\nu([l,\infty))$ for all $l$, by hypothesis. Let $\mu_0=\mu(\R)$, $Q_\mu(s)=\max\{l\in\Z:\mu([l,\infty))\ge s\}$ and $Q_\nu(s)=\max\{l\in\Z:\nu([l,\infty))\ge s\}$ for $0<s\le\mu_0$ (the maxima exist and lie in $\{0,\dots,n-1\}$, as $\nu(\R)\ge\mu_0$); then $Q_\mu(s)\le Q_\nu(s)$.

Both are step functions; on a partition of $(0,\mu_0]$ into intervals of lengths $s_k>0$ they are constant, equal to $x_k\le y_k$. Hence
\[
 a_{\alpha,j}=\sum_{k:\,x_k=j-i}s_k\ (j\ge i),\qquad a_{\gamma,j}=r_j+\sum_{k:\,y_k=j}s_k\quad(r_j\ge0).
\]

\emph{Modules.} For $k$ put $P_k=L_{x_k+i+1}(e_\alpha)+L_{y_k+1}(e_\gamma)$. Since $x_k\le y_k$, $p^{m-x_k-i}p^i\bar ce_\gamma\in L_{y_k+1}(e_\gamma)$ and $\bar u$ is a unit, so $P_k=L_{x_k+i+1}(f)+L_{y_k+1}(e_\gamma)$. For $j<i$, $p^{m-j}p^i=0$ in $R_m$, so $L_{j+1}(f)=L_{j+1}(e_\alpha)$. The sums are direct, so by Lemma~\ref{gm:lem:datum}(1)
\[
 \zeta P_k=\zeta L_{x_k+i+1}(e_\alpha)\boxplus\zeta L_{y_k+1}(e_\gamma)=\zeta L_{x_k+i+1}(f)\boxplus\zeta L_{y_k+1}(e_\gamma).
\]
Let $V$ be the iterated sum of $s_k\cdot\zeta P_k$ (all $k$), $a_{\alpha,j}\cdot\zeta L_{j+1}(e_\alpha)$ ($j<i$), $r_j\cdot\zeta L_{j+1}(e_\gamma)$ and $a_{\beta,j}\cdot\zeta L_{j+1}(e_\beta)$ ($\beta\ne\alpha,\gamma$). Substituting the first expression for $\zeta P_k$, $V$ and $U$ are sums in points of $\mathcal K_1$ with the same coefficient vector, so $U=V$ by Lemma~\ref{gm:lem:flat}.

The automorphism $g'$ with $g'e_\alpha=f$ and $g'e_l=e_l$ otherwise satisfies $g'_\alpha=f$, $g'_l=e_l$ ($l\ne\alpha$); so all $\zeta L_{j+1}(f)$, $\zeta L_{j+1}(e_\beta)$ ($\beta\ne\alpha$) and $\zeta P_k$ lie in $\mathcal K_{g'}$. Substituting the second expression for $\zeta P_k$ and $\zeta L_{j+1}(f)$ for $\zeta L_{j+1}(e_\alpha)$ ($j<i$), Lemma~\ref{gm:lem:flat} in $\mathcal K_{g'}$ gives $V=U'$.

For (T4) take $u=1$; for the invariance of (R1) take $i=0$, $c=\chi$, where $a_\alpha^{\ge l}\le a_\gamma^{\ge l}$.

(6) $h\circ\varphi:\Omega\to\mathfrak W'$ is a morphism preserving normalized length, so by Lemma~\ref{rp:lem:torus}(2) $\mathsf N$ is complete, with torus family $h_{D,t}$ satisfying $h_{D,t}\cdot(h\cdot\varphi_*y)=h\cdot\varphi_*(\tau^{\iota(l)}_{D,t^{(D)}}\cdot y)$ for points $y$ of $\Omega$ ($t^{(D)}=t^{1/p^D}$). Let $M$ be nondegenerate and $M'=M\,D_l(t)$; then $\widehat{M'_\alpha}$ arises from $v_\alpha$ by multiplying the coordinate $\iota(l)\ne0$ by $[t]$.

By (L4), for each of the finitely many $(\alpha,j)$, and taking the largest threshold, there are $c_{\alpha,j},D_0$ with $\tau^{\iota(l)}_{D,t^{(D)}}\cdot\Lambda(v_\alpha,j+1)$ and $\Lambda(\widehat{M'_\alpha},j+1)$ $c_{\alpha,j}/p^D$-close for $D\ge D_0$. By (1),
\[
 h_{D,t}\cdot\xi(Z,M,a)=h\cdot\boxplus_{\alpha,j}a_{\alpha,j}\cdot\varphi_*\bigl(\tau^{\iota(l)}_{D,t^{(D)}}\cdot\Lambda(v_\alpha,j+1)\bigr),
\]
\[
 \xi(Z,M',a)=h\cdot\boxplus_{\alpha,j}a_{\alpha,j}\cdot\varphi_*\Lambda(\widehat{M'_\alpha},j+1),
\]
which are $c/p^D$-close for $D\ge D_0$, $c=\sum a_{\alpha,j}c_{\alpha,j}$, by the closeness rule above and Lemma~\ref{rp:lem:inner}(6). Finally, by (4) and its proof, $\zeta(Z,b)=h\cdot\boxplus b_{\beta,j}\cdot\varphi_*\zeta L_{j+1}(e_{\iota(\beta)})$, and $F=L_{j+1}(e_{\iota(\beta)})$ satisfies $F\subseteq\langle e_{\iota(l)}\rangle$ ($\beta=l$) or $F\subseteq H_{\iota(l)}(1)$ ($\beta\ne l$); by Lemma~\ref{gm:lem:coord}(1), $\tau^{\iota(l)}_{D,t}$ fixes $\zeta F$, so $h_{D,t}\cdot\zeta(Z,b)=\zeta(Z,b)$.
\end{proof}

\subsection{The move property from the values of the datum}\label{gm:sss:move}
We prove the move property (M) for $(\varphi,\Lambda)$ from four properties (Z1)--(Z4) of the points $\varphi_*\zeta(N)$ in $\mathfrak W'$ (Proposition~\ref{gm:prop:move}). The proof transports word points exactly (Lemmas~\ref{gm:lem:exactword}--\ref{gm:lem:wordtransport}) and passes to the orbit and line families with a fresh coordinate (Lemma~\ref{gm:lem:fresh}). With (Z2) and renamings of factors we also obtain the extension property (T3$^\circ$) (Lemma~\ref{gm:lem:ext}). We return to this property in the degeneration argument of \S\ref{gm:sss:degen}.

Let $X$ be a Gaussian model of level $m$ on $\Omega$ with complete coordinate torus data. For $v\in V_m$ with $v_0=0$ let $\gamma_v=\gamma_{0,v}$, so $\gamma_v(x)=x+x_0v$, $\gamma_v$ fixes $H_0(1)$ pointwise, and $\gamma_v\gamma_u=\gamma_{u+v}$ for $u_0=0$:
\[
 \gamma_v(\gamma_ux)=x+x_0u+(x+x_0u)_0\,v=x+x_0(u+v).
\]
By Lemma~\ref{rp:lem:torus}(2), $\mathsf N^{(v)}=(\gamma_v)_*\mathsf N_0$ is a complete torus datum; by (G4) its points are $\zeta\langle e_0+v\rangle$ and $\zeta H_0(1)$. Write $\tau^{(v)}_{D,t}=\tau^{\mathsf N^{(v)}}_{D,t}$. By Lemma~\ref{rp:lem:torus}(2) and Lemma~\ref{rp:lem:end}(3), $\gamma_v(\tau^0_{D,t}S)=\tau^{(v)}_{D,t}\gamma_v(S)$ for $S\in\mathfrak L$; as maps of $\mathfrak L$,
\begin{equation}\label{gm:eq:gtau}
 \gamma_v\circ\tau^0_{D,t}=\tau^{(v)}_{D,t}\circ\gamma_v,\qquad \gamma_v\circ(\tau^0_{D,t})^{-1}=(\tau^{(v)}_{D,t})^{-1}\circ\gamma_v .
\end{equation}
Operators and their compositions act on points stepwise.

\begin{lemma}[Exact word points]\label{gm:lem:exactword}
Let $\mathfrak w=((u_1,t_1),\dots,(u_k,t_k))$ be a word, $D\in\N$, $J=\{r:t_r\ne0\}$, and $v_r=\sum_{r'\le r,\ r'\in J}u_{r'}$ ($0\le r\le k$). Then
\[
 \omega_D(\mathfrak w)=\Bigl(\prod_{r\in J}\bigl(\tau^{(v_{r-1})}_{D,t_r}\bigr)^{-1}\tau^{(v_r)}_{D,t_r}\Bigr)\cdot\zeta\langle e_0+v_k\rangle,
\]
the product taken with $r$ increasing from left to right.
\end{lemma}

\begin{proof}
Let $W(\mathfrak w)=\delta_{0,u_1,D}(t_1)\circ\dots\circ\delta_{0,u_k,D}(t_k)$. We show, for $v\in V_m$ with $v_0=0$,
\[
 \gamma_v\circ W(\mathfrak w)=\prod_{r\in J}\bigl(\tau^{(v+v_{r-1})}_{D,t_r}\bigr)^{-1}\tau^{(v+v_r)}_{D,t_r}\circ\gamma_{v+v_k},
\]
by induction on $k$; $k=0$ is trivial. Let $\mathfrak w=(u_1,t_1)\mathfrak w'$. If $t_1=0$, then $\delta_{0,u_1,D}(0)=1$, $1\notin J$, and the partial sums of $\mathfrak w'$ are those of $\mathfrak w$. If $t_1\ne0$, then by \eqref{gm:eq:gtau} for $v$ and for $v+u_1$
\[
 \gamma_v\circ(\tau^0_{D,t_1})^{-1}\circ\gamma_{u_1}\circ\tau^0_{D,t_1}=(\tau^{(v)}_{D,t_1})^{-1}\circ\gamma_{v+u_1}\circ\tau^0_{D,t_1}=(\tau^{(v)}_{D,t_1})^{-1}\tau^{(v+u_1)}_{D,t_1}\circ\gamma_{v+u_1},
\]
and the induction hypothesis for $\mathfrak w'$ and $v+u_1$ gives the claim. For $v=0$, apply the identity to $\zeta\langle e_0\rangle$ and use $\gamma_{v_k}\cdot\zeta\langle e_0\rangle=\zeta\langle e_0+v_k\rangle$ (G4).
\end{proof}

\begin{lemma}[Torus data with the same points]\label{gm:lem:torpts}
Let $\psi:\mathcal M\to\mathcal M'$ be a morphism of filtered spaces over $K$ preserving normalized length, $\mathsf N$ a complete torus datum on $\mathcal M$ and $\mathsf N'$ a torus datum on $\mathcal M'$ whose points are $\psi_*n^+$, $\psi_*n^-$.

Then $\mathsf N'=\psi_*\mathsf N$, $\mathsf N'$ is complete, $\tau^{\mathsf N'}_{D,t}=\psi_\#\tau^{\mathsf N}_{D,t}$, and $\psi_*(T\cdot y)=(\psi_\#T)\cdot\psi_*y$ for every point $y$ and every finite product $T$ of operators $\tau^{\mathsf N}_{D,t}$ and their inverses.
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:torus}(2), $\psi_*\mathsf N$ is a complete torus datum with the points of $\mathsf N'$ and $\tau^{\psi_*\mathsf N}_{D,t}=\psi_\#\tau^{\mathsf N}_{D,t}$. By Lemma~\ref{gm:lem:cells}(3) the cells of $\psi_*\mathsf N$ and $\mathsf N'$ agree. By Lemma~\ref{rp:lem:end}(3), $\psi_\#$ is multiplicative, and $\psi(T\cdot y_{\ge a})=(\psi_\#T)\cdot\psi(y_{\ge a})$ for the steps.
\end{proof}

For $i\in\N$ let $s_i$ be as before Lemma~\ref{gm:lem:linepts}. For $i\ne0$ and $v\in V_m$ with $v_0=v_i=0$ let $\mathsf M^i_v=(s_i\gamma_v)_*\mathsf N_0$; since $s_i\gamma_v(e_0)=e_i+v$ and $s_i\gamma_vH_0(1)=s_iH_0(1)=H_i(1)$, its points are $\zeta\langle e_i+v\rangle$ and $\zeta H_i(1)$ by (G4). For a word $\mathfrak u=((u_r,t_r))_r$ and $g\in\Gamma_m$ with $(gu_r)_0=0$ for all $r$ let $g\mathfrak u=((gu_r,t_r))_r$, again a word.

\begin{lemma}[Transport of word points]\label{gm:lem:wordtransport}
Let $\varphi:\Omega\to\mathfrak W'$ and $k:\mathfrak W'\to\mathfrak W'$ be morphisms of filtered spaces preserving normalized length, $i\ne0$, $g\in\Gamma_m$ and $\mathfrak u=((u_r,t_r))_r$ a word with $(u_r)_i=(gu_r)_0=(gu_r)_i=0$ for all $r$. Let $\mathcal V$ be the set of sums of subfamilies of $(u_r)_r$, and assume
\[
 k_*\varphi_*\zeta\langle e_i+v\rangle=\varphi_*\zeta\langle e_i+gv\rangle\quad(v\in\mathcal V),\qquad k_*\varphi_*\zeta H_i(1)=\varphi_*\zeta H_i(1).
\]
Then $k_*\varphi_*\bigl(s_i\cdot\omega_D(\mathfrak u)\bigr)=\varphi_*\bigl(s_i\cdot\omega_D(g\mathfrak u)\bigr)$ for every $D\in\N$.
\end{lemma}

\begin{proof}
Let $J$ and $v_r$ be as in Lemma~\ref{gm:lem:exactword} for $\mathfrak u$; then $J$ is the same for $g\mathfrak u$, with partial sums $gv_r$. All $v\in\mathcal V$ satisfy $v_0=v_i=0$ and $(gv)_0=(gv)_i=0$, so $s_iv=v$ and $s_igv=gv$. By (G4) and Lemma~\ref{gm:lem:torpts} for $\psi=s_i$ and the torus data $\mathsf N^{(v)}$, $\mathsf M^i_v=(s_i)_*\mathsf N^{(v)}$, Lemma~\ref{gm:lem:exactword} gives
\[
 s_i\cdot\omega_D(\mathfrak u)=\Bigl(\prod_{r\in J}\bigl(\tau^{\mathsf M^i_{v_{r-1}}}_{D,t_r}\bigr)^{-1}\tau^{\mathsf M^i_{v_r}}_{D,t_r}\Bigr)\cdot\zeta\langle e_i+v_k\rangle,
\]
and the same with $gv_r$ for $g\mathfrak u$. By Lemma~\ref{gm:lem:torpts} for $\psi=\varphi$, $\varphi_*(s_i\cdot\omega_D(\mathfrak u))$ is the same expression with the operators of the complete torus data $\varphi_*\mathsf M^i_{v_r}$ applied to $\varphi_*\zeta\langle e_i+v_k\rangle$.

The torus datum $k_*\varphi_*\mathsf M^i_v$ has the points $k_*\varphi_*\zeta\langle e_i+v\rangle=\varphi_*\zeta\langle e_i+gv\rangle$ and $k_*\varphi_*\zeta H_i(1)=\varphi_*\zeta H_i(1)$, which are the points of $\varphi_*\mathsf M^i_{gv}$; by Lemma~\ref{gm:lem:torpts} for $\psi=k$, $k_\#\tau^{\varphi_*\mathsf M^i_v}_{D,t}=\tau^{\varphi_*\mathsf M^i_{gv}}_{D,t}$. Hence
\[
 k_*\varphi_*\bigl(s_i\cdot\omega_D(\mathfrak u)\bigr)=\Bigl(\prod_{r\in J}\bigl(\tau^{\varphi_*\mathsf M^i_{gv_{r-1}}}_{D,t_r}\bigr)^{-1}\tau^{\varphi_*\mathsf M^i_{gv_r}}_{D,t_r}\Bigr)\cdot\varphi_*\zeta\langle e_i+gv_k\rangle=\varphi_*\bigl(s_i\cdot\omega_D(g\mathfrak u)\bigr).\qedhere
\]
\end{proof}

\emph{Factors.} The probability space $\Omega_0$ is the product of finite factors $\Omega_f$, $f\in\N^2$. An element $h\in\mathcal G$ \emph{acts through} a finite set $I\subset\N^2$ of factors if $h(\omega)=(e(\omega_I),\omega_{\N^2\smallsetminus I})$ for a permutation $e$ of $\Omega_I=\prod_{f\in I}\Omega_f$; by (iii) before Proposition~\ref{inp:qchar0}, every $h\in\mathcal G$ acts through some finite set.

A point $y$ of $\mathfrak W'$ is \emph{supported on} the factor $f$ if $h\cdot y=y$ for every $h\in\mathcal G$ acting through a finite set not containing $f$. Write $f_l=(q-2,l)$ for the factor of $S_l$.

\begin{lemma}[Fresh coordinates]\label{gm:lem:fresh}
Let $h\in\mathcal G$ and $L\subset\N$ finite. There is $i\in\N\smallsetminus(L\cup\{0\})$ with $h\cdot S_i=S_i$ and $h\cdot y=y$ for every point $y$ of $\mathfrak W'$ supported on $f_i$. Moreover, if $h\in\mathcal G$ fixes the points $n^+,n^-$ and $z$ is split by $(n^+,n^-)$, then $h\cdot z$ is split by $(n^+,n^-)$, and $h\cdot(x\boxplus y)=h\cdot x\boxplus h\cdot y$.
\end{lemma}

\begin{proof}
Let $h$ act through the finite set $I$, and choose $i\notin L\cup\{0\}$ with $f_i\notin I$ ($I$ is finite). Then $h^{-1}$ acts through $I$ and leaves the coordinate $\omega_{f_i}$ unchanged, so $h\cdot S_i=S_i\circ h^{-1}=S_i$, and $h\cdot y=y$ for $y$ supported on $f_i$ by definition. The other assertions are Lemma~\ref{gm:lem:split}(6) and Lemma~\ref{rp:lem:inner}(6) for the morphism $h$.
\end{proof}

\begin{proposition}[Move property]\label{gm:prop:move}
Let $X$ be a Gaussian model of level $m$ on $\Omega$ with complete coordinate torus data, $\mathrm{pt}$ an orbit family of $X$ and $\Lambda$ its line family (Theorem~\ref{gm:thm:line}), $\mathfrak W'$ a filtered space over $K$ on which $\mathcal G$ acts by automorphisms preserving normalized length, and $\varphi:\Omega\to\mathfrak W'$ a morphism preserving normalized length, such that:
\begin{enumerate}
\item[(Z1)] $h\cdot\varphi_*\zeta\langle a\rangle=\varphi_*\zeta\langle a'\rangle$ for $h\in\mathcal G$ and primitive $a,a'\in V_m$ (Lemma~\ref{gm:lem:datum}(2)) with $h\cdot S_a=S_{a'}$;
\item[(Z2)] for $l\in\N$ and $k\le m+1$, the points $\varphi_*\zeta H_l(1)$ and $\varphi_*\zeta L_k(e_l)$ are supported on $f_l$;
\item[(Z3)] for $l\in\N$ and $N\in\mathcal N_l(1)$, the point $\varphi_*\zeta(N)$ is split by every pair of opposite points of $\mathfrak W'$ supported on $f_l$;
\item[(Z4)] for $l\in\N$, $k\le m+1$ and points $x,y$ of $\mathfrak W'$ split by every pair of opposite points supported on $f_l$,
\[
 \bigl(x\boxplus\varphi_*\zeta L_k(e_l)\bigr)\boxplus\varphi_*\zeta\langle e_l\rangle=\bigl(y\boxplus\varphi_*\zeta L_k(e_l)\bigr)\boxplus\varphi_*\zeta\langle e_l\rangle\ \Longrightarrow\ x=y .
\]
\end{enumerate}
Then $(\varphi,\Lambda)$ has the move property (M).
\end{proposition}

\begin{proof}
Let $h,h',g,v,j$ be as in (M), $h_0=h^{-1}h'$ and $w=p^{m+1-j}v$. Then $h_0\cdot S_{e_l}=h^{-1}\cdot(h'\cdot S_{e_l})=S_{g_l}$ for $l\in\operatorname{supp}v$, and it suffices to show $h_0\cdot\varphi_*\Lambda(v,j)=\varphi_*\Lambda(g\star v,j)$; then apply $h$.

By Lemma~\ref{gm:lem:fresh} for $h_0$ and $L=\operatorname{supp}v\cup\bigcup_{l\in\operatorname{supp}v}\operatorname{supp}g_l$, fix $i\ne0$ with $i\notin L$, $h_0\cdot S_i=S_i$ and $h_0\cdot y=y$ for $y$ supported on $f_i$. Write $\varphi_*$ also for the action on points and $s=s_i$.

\emph{Step 1: the vectors.} $v_i=0$. Since $g\in\Gamma^\circ_m$, $g_l\in gH_0(1)=H_0(1)$ for $l\ne0$, and $(g_l)_i=0$ for $l\in\operatorname{supp}v$; so $v'=g\star v=\sum_lv_l\widetilde{g_l}$ has $v'_0=v'_i=0$. Modulo $p$, $v'$ reduces to $\bar g(\bar v)\ne0$, as $\bar v\ne0$ ($v$ primitive) and $g$ is invertible; so $v'$ is primitive. Moreover $g\star w=p^{m+1-j}v'$.

\emph{Step 2: swapped line equations.} Let $u\in\{v,v'\}$. By (L5), $s\cdot\Lambda(u,j)=\Lambda(u,j)$. Applying $s$ to (L7) and using (G4), $s\cdot\zeta L_{m+1-j}(e_0)=\zeta L_{m+1-j}(e_i)$, $s\cdot\zeta\langle e_0\rangle=\zeta\langle e_i\rangle$ and Lemma~\ref{rp:lem:inner}(6),
\begin{equation}\label{gm:eq:swapline}
 \bigl(\Lambda(u,j)\boxplus\zeta L_{m+1-j}(e_i)\bigr)\boxplus\zeta\langle e_i\rangle=s\cdot\mathrm{pt}\bigl(p^{m+1-j}u\bigr)\boxplus\zeta\langle e_i\rangle .
\end{equation}
By (L6), $\Lambda(u,j)$ is split over $\mathcal N_0(1)$; as $s\mathcal N_0(1)=\mathcal N_i(1)$, the proof of Lemma~\ref{gm:lem:over}(3) (with $\psi\circ s$ and $(\psi\circ s)_*\zeta(N)=\psi_*\zeta(sN)$) shows that $\Lambda(u,j)=s\cdot\Lambda(u,j)$ is split over $\mathcal N_i(1)$. Let $(n^+,n^-)$ be opposite points of $\mathfrak W'$ supported on $f_i$.

By (Z3) and Definition~\ref{gm:def:over} with $\psi=\varphi$, $\varphi_*\Lambda(u,j)$ is split by $(n^+,n^-)$. As $h_0$ fixes $n^\pm$, Lemma~\ref{gm:lem:fresh} shows that $x=h_0\cdot\varphi_*\Lambda(v,j)$ and $y=\varphi_*\Lambda(v',j)$ are split by $(n^+,n^-)$.

\emph{Step 3: orbit points.} Let $\mathfrak w$ be the word of Lemma~\ref{gm:lem:words}(1) for $w$: its letters are $(p^ce_l,t_{l,c})$, $l\in\operatorname{supp}w\subseteq\operatorname{supp}v$, $c\le m$, and $\operatorname{val}(\mathfrak w)\equiv w$. The letters $u=p^ce_l$ satisfy $u_0=u_i=0$ and $(gu)_0=(gu)_i=0$ (Step 1), and $g\mathfrak w$ has the letters $(p^cg_l,t_{l,c})$, so
\[
 \operatorname{val}(g\mathfrak w)=\sum_{l,c}[t_{l,c}]\widetilde{p^cg_l}\equiv\sum_{l,c}[t_{l,c}]p^c\widetilde{g_l}\equiv g\star w.
\]

Every sum $u$ of letters has $u_0=u_i=0$, and $e_i+u=(s\gamma_u)_0$, $e_i+gu=(s\gamma_{gu})_0$ are primitive; by $h_0\cdot S_i=S_i$, $h_0\cdot S_{e_l}=S_{g_l}$ and linearity, $h_0\cdot S_{e_i+u}=S_{e_i+gu}$, so (Z1) gives $h_0\cdot\varphi_*\zeta\langle e_i+u\rangle=\varphi_*\zeta\langle e_i+gu\rangle$, and (Z2) gives $h_0\cdot\varphi_*\zeta H_i(1)=\varphi_*\zeta H_i(1)$.

Lemma~\ref{gm:lem:wordtransport} for the morphism $h_0$ and $\mathfrak w^{(D)}$ (and $g\mathfrak w^{(D)}=(g\mathfrak w)^{(D)}$) gives
\[
 h_0\cdot\varphi_*\bigl(s\cdot\omega_D(\mathfrak w^{(D)})\bigr)=\varphi_*\bigl(s\cdot\omega_D((g\mathfrak w)^{(D)})\bigr)\qquad(D\in\N).
\]
By (O1), $\omega_D(\mathfrak w^{(D)})\to\mathrm{pt}(w)$ and $\omega_D((g\mathfrak w)^{(D)})\to\mathrm{pt}(g\star w)$ (Lemma~\ref{rp:lem:inner}(4)). As $s$, $\varphi_*$ and $h_0$ act by isometries (Lemma~\ref{rp:lem:inner}(6)),
\[
 h_0\cdot\varphi_*\bigl(s\cdot\mathrm{pt}(w)\bigr)=\varphi_*\bigl(s\cdot\mathrm{pt}(g\star w)\bigr)=\varphi_*\bigl(s\cdot\mathrm{pt}(p^{m+1-j}v')\bigr).
\]

\emph{Step 4: cancellation.} Put $\ell=\varphi_*\zeta L_{m+1-j}(e_i)$ and $o=\varphi_*\zeta\langle e_i\rangle$; by (Z2), $h_0\cdot\ell=\ell$ and $h_0\cdot o=o$. Apply $\varphi_*$ and then $h_0$ to \eqref{gm:eq:swapline} for $u=v$, and $\varphi_*$ to \eqref{gm:eq:swapline} for $u=v'$; by Lemma~\ref{gm:lem:fresh}, Lemma~\ref{rp:lem:inner}(6) and Step 3,
\[
 (x\boxplus\ell)\boxplus o=h_0\cdot\varphi_*\bigl(s\cdot\mathrm{pt}(w)\bigr)\boxplus o=\varphi_*\bigl(s\cdot\mathrm{pt}(p^{m+1-j}v')\bigr)\boxplus o=(y\boxplus\ell)\boxplus o .
\]
By Step 2 and (Z4) for $l=i$ and $k=m+1-j$, $x=y$.
\end{proof}

\emph{Renamings.} Let $\sigma$ be a permutation of $\N$ moving finitely many elements. The map $\pi_\sigma$ of $\Omega_0$ with $\pi_\sigma(\omega)_{f_{\sigma(l)}}=\omega_{f_l}$ ($l\in\N$) and $\pi_\sigma(\omega)_f=\omega_f$ for the other factors is a measure preserving bijection acting through the finite set $\{f_l:\sigma(l)\ne l\}$ (all $\Omega_{f_l}$ have $q$ elements), so $\pi_\sigma\in\mathcal G$ (Definition~\ref{md:def:G}, Lemma~\ref{md:lem:G}); $\pi_\sigma\cdot S_l=S_l\circ\pi_\sigma^{-1}=S_{\sigma(l)}$.

If $h$ acts through $J$, then $\pi_\sigma^{-1}h\pi_\sigma$ acts through the image of $J$ under the renaming $f_{\sigma(l)}\mapsto f_l$ of factors; hence, if a point $y$ of $\mathfrak W'$ is supported on $f_l$, then $\pi_\sigma\cdot y$ is supported on $f_{\sigma(l)}$.

\begin{lemma}[Extension]\label{gm:lem:ext}
Under the hypotheses of Proposition~\ref{gm:prop:move}, the functor $(\zeta_\Lambda,\xi_\Lambda)$ of $(\varphi,\Lambda)$ (Definition~\ref{gm:def:functor}) satisfies (T3$^\circ$) of \S\ref{rp:sss:core}.
\end{lemma}

\begin{proof}
Let $Z,Z'$ be jointly uniform, indexed by $A$, depending on the finite sets $I,I'$ of factors, and $B$ finite. Put $c=\iota_{A\sqcup B}$. Choose distinct $F(b)\in\N\smallsetminus(\{0\}\cup\iota_A(A)\cup c(A\sqcup B))$, $b\in B$, with $f_{F(b)}\notin I\cup I'$, and let $V_b=S_{F(b)}$. As $V$ depends on factors outside $I$ and is uniform on $(\Z/q\Z)^B$, $(Z,V)$ is jointly uniform; likewise $(Z',V)$.

Let $t(a)=\iota_A(a)$ $(a\in A)$ and $t(b)=F(b)$ $(b\in B)$; $t$ is injective. Let $\sigma$ be a permutation of $\N$ moving finitely many elements with $\sigma(c(k))=t(k)$ for $k\in A\sqcup B$, and $\pi=\pi_\sigma$. For $Y\in\{Z,Z'\}$, Lemma~\ref{ec:lem:homog} for $(S_{\iota_A(a)})_a$ and $Y$, which depend on $\{f_{\iota_A(a)}:a\in A\}$ and on $I_Y$, gives $g_Y\in\mathcal G$ acting through $J_Y=\{f_{\iota_A(a)}:a\in A\}\cup I_Y$ ($I_Z=I$, $I_{Z'}=I'$) with $g_Y\cdot S_{\iota_A(a)}=Y_a$. Since $f_{F(b)}\notin J_Y$, $g_Y\cdot V_b=V_b$. Put $h_Y=g_Y\pi$. Then
\[
 h_Y\cdot S_{c(a)}=g_Y\cdot S_{\iota_A(a)}=Y_a,\qquad h_Y\cdot S_{c(b)}=g_Y\cdot S_{F(b)}=V_b,
\]
so $h_Y$ is a coordinate map for $(Y,V)$. By Proposition~\ref{gm:prop:move}, $(\varphi,\Lambda)$ has the move property, and Proposition~\ref{gm:prop:functor}(6) shows that the torus family of the complete torus datum $\mathsf N_Y=(h_Y\circ\varphi)_*\mathsf N_{c(b)}$ is a torus family for $((Y,V),b)$.

The points of $\mathsf N_Y$ are $h_Y\cdot y$ for $y=\varphi_*\zeta\langle e_{c(b)}\rangle$ and $y=\varphi_*\zeta H_{c(b)}(1)$, which are supported on $f_{c(b)}$ by (Z2) ($\langle e_{c(b)}\rangle=L_{m+1}(e_{c(b)})$).

Then $\pi\cdot y$ is supported on $f_{\sigma(c(b))}=f_{F(b)}\notin J_Y$, so $h_Y\cdot y=g_Y\cdot(\pi\cdot y)=\pi\cdot y$. Hence $\mathsf N_Z$ and $\mathsf N_{Z'}$ have the same points, so the same cells (Lemma~\ref{gm:lem:cells}(3)) and the same torus family (Lemma~\ref{rp:lem:torus}(1)), which is a torus family for $((Z,V),b)$ and for $((Z',V),b)$.
\end{proof}

\section{Witt congruences and word points}\label{nf:heading117}
\sectionopening{In this section, we express the congruences on Witt coordinates in terms of words. This description allows us to apply the functional calculus to the associated points. We begin in \S\ref{gm:sss:witt} with families of words and the Witt congruence.}

\subsection{Families of words and the Witt congruence}\label{gm:sss:witt}
We define the word congruence property of a Gaussian model, a congruence of word points modulo a power of the augmentation ideal of a monoid ring, and derive from it the approximate additivity of the Witt products of digit operators (Lemma~\ref{gm:lem:wittword}); the algebraic input is Lemma~\ref{gm:lem:witt}. The congruence defined here will be used in \S\ref{gm:sss:words}.

Let $A$ be a commutative ring and $\Z[A]$ the monoid ring of the multiplicative monoid of $A$, with basis $(\mathsf e_t)_{t\in A}$ and $\mathsf e_s\mathsf e_t=\mathsf e_{st}$. Let $I_A\subset\Z[A]$ be the ideal generated by the elements $\mathsf e_s+\mathsf e_t-\mathsf e_{s+t}$ $(s,t\in A)$, and $\operatorname{ev}:\Z[A]\to A$ the ring homomorphism with $\operatorname{ev}(\mathsf e_t)=t$.

If $A$ is a perfect $\F_p$-algebra, $\W(A)$ denotes its ring of $p$-typical Witt vectors with components $\xi_r$, Teichm\"uller map $t\mapsto[t]$ and Frobenius $\mathrm F$, and $\theta:\Z[A]\to\W(A)$ the ring homomorphism with $\theta(\mathsf e_t)=[t]$. We use the following standard facts on $\W(A)$ for perfect $A$ (\cite[Ch.~II, \S\S4--6]{SerreLF}): $[st]=[s][t]$; $\xi\mapsto\xi_0$ is a ring homomorphism onto $A$ with kernel $p\W(A)$ and $[t]_0=t$; $\W(A)$ has no $p$-torsion; $\mathrm F$ is a ring automorphism with $\mathrm F(\xi)_r=\xi_r^p$; and $\xi=\sum_{r\ge0}p^r[\xi_r^{p^{-r}}]$, the series converging $p$-adically. For odd $p$, $[-1]=-1$, so $[-t]=-[t]$.

\begin{lemma}[Witt congruence]\label{gm:lem:witt}
Let $A$ be a perfect $\F_p$-algebra and $n\ge1$.
\begin{enumerate}
\item For $\chi\in\Z[A]$: $\chi\in I_A^n$ if and only if $\theta(\chi)\in p^n\W(A)$.
\item Let $p$ be odd, $h\in\Z$ with $2h\equiv1\pmod{p^n}$, and for $\xi\in\W(A)$
\[
 \Phi(\xi)=\sum_{r=0}^{n-1}hp^r\bigl(\mathsf e_{\xi_r^{p^{n-1-r}}}-\mathsf e_{-\xi_r^{p^{n-1-r}}}\bigr)\in\Z[A].
\]
Then $\Phi(\xi+\varepsilon)-\Phi(\xi)-\Phi(\varepsilon)\in I_A^n$ for all $\xi,\varepsilon\in\W(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \emph{Step 1: $\ker\operatorname{ev}=I_A$.} Clearly $I_A\subseteq\ker\operatorname{ev}$. Modulo $I_A$ the map $t\mapsto\mathsf e_t$ is additive, so $\mathsf e_0\equiv0$ and $k\,\mathsf e_t\equiv\mathsf e_{kt}$ for $k\in\Z$; hence $\chi=\sum_ik_i\mathsf e_{t_i}\equiv\mathsf e_{\operatorname{ev}\chi}$, and $\operatorname{ev}\chi=0$ gives $\chi\equiv\mathsf e_0\equiv0$. In particular $p=p\,\mathsf e_1\in I_A$, since $\operatorname{ev}(p\,\mathsf e_1)=p\cdot1=0$.

\emph{Step 2: $I_A\subseteq I_A^k+p\Z[A]$ for $k\ge1$.} Let $s,t\in A$ and $s=a^p$, $t=b^p$ ($A$ is perfect); put $x=\mathsf e_a$, $y=\mathsf e_b$, $z=\mathsf e_{a+b}$ and $d=x+y-z\in I_A$. Then $\mathsf e_s=x^p$, $\mathsf e_t=y^p$, $\mathsf e_{s+t}=z^p$, and modulo $p\Z[A]$
\[
 \mathsf e_s+\mathsf e_t-\mathsf e_{s+t}=x^p+y^p-z^p\equiv(x+y)^p-z^p=(z+d)^p-z^p\equiv d^p\in I_A^2 .
\]
So $I_A\subseteq I_A^2+p\Z[A]$, and inductively $I_A\subseteq I_A\bigl(I_A^k+p\Z[A]\bigr)+p\Z[A]\subseteq I_A^{k+1}+p\Z[A]$.

\emph{Step 3.} $\theta(\chi)_0=\operatorname{ev}(\chi)$, as both sides are additive in $\chi$ and agree on $\mathsf e_t$. So $\theta(I_A)\subseteq p\W(A)$ by Step~1, and $\theta(I_A^k)\subseteq p^k\W(A)$; this is the implication ``only if''.

Conversely, let $\theta(\chi)\in p^{k+1}\W(A)$, and assume the claim for $k$ (it is trivial for $k=0$). Then $\operatorname{ev}\chi=\theta(\chi)_0=0$, so $\chi\in I_A$, and by Step~2, $\chi=\alpha+p\psi$ with $\alpha\in I_A^{k+1}$, $\psi\in\Z[A]$. Now
\[
 p\,\theta(\psi)=\theta(\chi)-\theta(\alpha)\in p^{k+1}\W(A)\ \Longrightarrow\ \theta(\psi)\in p^k\W(A)\ \Longrightarrow\ \psi\in I_A^k\ \Longrightarrow\ p\psi\in I_A^{k+1},
\]
using that $\W(A)$ has no $p$-torsion, the induction hypothesis, and $p\in I_A$. So $\chi\in I_A^{k+1}$.

(2) By $[-t]=-[t]$, $\mathrm F(\xi)_r=\xi_r^p$ and the expansion of $\mathrm F^{n-1}(\xi)$,
\[
 \theta(\Phi(\xi))=2h\sum_{r=0}^{n-1}p^r\bigl[\xi_r^{p^{n-1-r}}\bigr]\equiv2h\,\mathrm F^{n-1}(\xi)\equiv\mathrm F^{n-1}(\xi)\pmod{p^n\W(A)} .
\]
As $\mathrm F^{n-1}$ is additive, $\theta\bigl(\Phi(\xi+\varepsilon)-\Phi(\xi)-\Phi(\varepsilon)\bigr)\in p^n\W(A)$, and (1) applies.
\end{proof}

\emph{Families of words.} Let $X$ be a Gaussian model of level $m$ on $\Omega$ with complete coordinate torus data and $\iota$ a set; $K^\iota$ is a perfect $\F_p$-algebra. An \emph{$\iota$-word} is a finite sequence $\mathfrak w=((k_1,t_1),\dots,(k_q,t_q))$ in $\Z\times K^\iota$; its \emph{content} is $\chi(\mathfrak w)=\sum_rk_r\mathsf e_{t_r}\in\Z[K^\iota]$, and its word points are $\omega_D(\mathfrak w)_i=\omega_D\bigl(((\bar k_1e_1,t_1(i)),\dots,(\bar k_qe_1,t_q(i)))\bigr)$ $(i\in\iota)$, $\bar k$ the class of $k$ in $R_m$ (\S\ref{gm:sss:lines}).

For the concatenation, $\chi(\mathfrak w\mathfrak w')=\chi(\mathfrak w)+\chi(\mathfrak w')$, and $\omega_D(\mathfrak w\mathfrak w')_i=\Delta_D(\mathfrak w)_i\cdot\omega_D(\mathfrak w')_i$ with $\Delta_D(\mathfrak w)_i=\delta_{0,\bar k_1e_1,D}(t_1(i))\circ\dots\circ\delta_{0,\bar k_qe_1,D}(t_q(i))$.

\begin{definition}\label{gm:def:wcong}
$X$ has the \emph{word congruence property} if for every set $\iota$ and all $\iota$-words $\mathfrak w,\mathfrak w'$ with $\chi(\mathfrak w)-\chi(\mathfrak w')\in I_{K^\iota}^{m+1}$ there are $c,D_0\in\N$ such that $\omega_D(\mathfrak w)_i$ and $\omega_D(\mathfrak w')_i$ are $cp^{-D}$-close for all $D\ge D_0$ and $i\in\iota$.
\end{definition}

By Theorem~\ref{gm:thm:wcong}, a Gaussian model with the word properties of Definition~\ref{gm:def:wordprops} has the word congruence property.

\begin{lemma}[Witt products of digit operators]\label{gm:lem:wittword}
Let $X$ be as above with the word congruence property, $h\in\Z$ with $2h\equiv1\pmod{p^{m+1}}$, and for $x\in\W$ and $D\in\N$
\[
 U_D(x)=\prod_{r=0}^{m}\delta_{0,hp^re_1,D}\bigl(x_r^{p^{m-r}}\bigr)\,\delta_{0,-hp^re_1,D}\bigl(-x_r^{p^{m-r}}\bigr),
\]
the product taken with $r$ increasing from left to right. There is $c\in\N$ such that for all large $D$ and all $x,x'\in\W$ the points $U_D(x')^{-1}U_D(x)^{-1}U_D(x+x')\cdot\zeta\langle e_0\rangle$ and $\zeta\langle e_0\rangle$ are $cp^{-D}$-close.
\end{lemma}

\begin{proof}
Let $\iota=\W\times\W$ and $A=K^\iota$; then $\W(A)=\W^\iota$ with componentwise operations. Let $\xi,\varepsilon\in\W(A)$ be the projections, $\xi(x,x')=x$, $\varepsilon(x,x')=x'$. For $\eta\in\W(A)$ let $\mathfrak w(\eta)$ be the $\iota$-word with the letters $(hp^r,\eta_r^{p^{m-r}})$, $(-hp^r,-\eta_r^{p^{m-r}})$, $r=0,\dots,m$, in this order.

Then $\chi(\mathfrak w(\eta))=\Phi(\eta)$ with $n=m+1$ in Lemma~\ref{gm:lem:witt}(2), and $\Delta_D(\mathfrak w(\eta))_{(x,x')}=U_D(\eta(x,x'))$. So
\[
 \chi\bigl(\mathfrak w(\xi+\varepsilon)\bigr)-\chi\bigl(\mathfrak w(\xi)\mathfrak w(\varepsilon)\bigr)=\Phi(\xi+\varepsilon)-\Phi(\xi)-\Phi(\varepsilon)\in I_A^{m+1},
\]
\[
 \omega_D\bigl(\mathfrak w(\xi+\varepsilon)\bigr)_{(x,x')}=U_D(x+x')\cdot\zeta\langle e_0\rangle,\qquad \omega_D\bigl(\mathfrak w(\xi)\mathfrak w(\varepsilon)\bigr)_{(x,x')}=U_D(x)U_D(x')\cdot\zeta\langle e_0\rangle .
\]
By Definition~\ref{gm:def:wcong} there are $c,D_0$ such that these points are $cp^{-D}$-close for $D\ge D_0$ and all $(x,x')$. The automorphism $(U_D(x)U_D(x'))^{-1}$ preserves $cp^{-D}$-closeness, as $(g\cdot y)_{\ge a}=g(y_{\ge a})$.
\end{proof}

\subsection{Functional calculus, graded tori and fixation}\label{gm:sss:fcalc}
We attach definable maps to finite-valued functions on a cell system (Lemma~\ref{gm:lem:fcalc}); in particular every torus datum over $K=\overline\F_p$ is complete. We prove that the measure of a coordinate cell system is the product measure $\mu_m$ (Lemma~\ref{gm:lem:coordlaw}). For a Gaussian model with its coordinate cell system we define the torus data $\mathsf N_k$ of integer weight vectors $k$ (Lemma~\ref{gm:lem:grtori}) and the fixation of points along $\mathsf N_k$ at rate $p^{-D}$ (Lemma~\ref{gm:lem:fix}). These are used for the word points of \S\ref{gm:sss:words}.

Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$, $(Q,\Sigma)$ a measurable space and $\mu$ a probability measure on $\Sigma$. A \emph{cell system} over $(Q,\Sigma,\mu)$ is a map $C:\Sigma\to\mathfrak L$ with
\[
 C(Q)=W,\qquad C(A\cap A')=C(A)\cap C(A'),\qquad C(A\cup A')=C(A)+C(A'),\qquad \lambda\circ C=\mu .
\]
The cells of a torus datum $(n^+,n^-,C)$ form a cell system over $(\R,\mathcal B(\R),\operatorname{law}(n^+))$, and the coordinate cell system of a Gaussian model is a cell system over $(\R^{\N},\mathcal B,\mu_m)$, $\mu_m=\mathcal N(0,(m+1)\kappa)^{\otimes\N}$ (Lemma~\ref{gm:lem:coordlaw} below). A map $f:Q\to K$ is \emph{simple} if it is $\Sigma$-measurable with finite image.

\begin{lemma}[Functional calculus]\label{gm:lem:fcalc}
Let $C$ be a cell system over $(Q,\Sigma,\mu)$.
\begin{enumerate}
\item For $A\in\Sigma$, $C(A)\cap C(Q\smallsetminus A)=0$ and $C(A)+C(Q\smallsetminus A)=W$, and the projection $P_A$ of $W$ onto $C(A)$ along $C(Q\smallsetminus A)$ is definable. For finitely many pairwise disjoint $A_1,\dots,A_r\in\Sigma$ with union $Q$, $W=\bigoplus_iC(A_i)$.
\item For simple $f$ the map $T_f=T^C_f=\sum_{c\in f(Q)}c\,P_{f^{-1}(c)}$ is definable and $T_fx=cx$ for $x\in C(f^{-1}(c))$. Moreover $T_1=1$, $T_{f+g}=T_f+T_g$, $T_{fg}=T_fT_g$, $T_{af}=aT_f$ ($a\in K$), $T_{\mathbb 1_A}=P_A$ and $T_f(C(A))\subseteq C(A)$; the $T_f$ commute with each other, and if $f$ has no zero, $T_f$ is a definable automorphism with inverse $T_{1/f}$.
\item Every torus datum $\mathsf N=(n^+,n^-,C)$ on $\mathcal M$ is complete (Definition~\ref{rp:def:torus}), with $\tau^{\mathsf N}_{D,t}=T^C_{f}$ for $f(a)=t^{\lfloor ap^D\rfloor}$.
\item Let $\phi:\mathcal M\to\mathcal M'$ be a morphism preserving normalized length. Then $\phi\circ C$ is a cell system over $(Q,\Sigma,\mu)$, $\phi_\#T^C_f=T^{\phi\circ C}_f$, and $\phi_*(T^C_f\cdot y)=T^{\phi\circ C}_f\cdot\phi_*y$ for every point $y$ and simple $f$ without zero.

If $g$ is an automorphism of $\mathcal M$ preserving normalized length and $g(C(A))=C(A)$ for all $A$ in a $\sigma$-algebra $\Sigma'\subseteq\Sigma$, then $g\cdot(T_f\cdot y)=T_f\cdot(g\cdot y)$ for every $\Sigma'$-measurable simple $f$ without zero, and $g(T_fS)=T_f\,g(S)$ for $S\in\mathfrak L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\lambda(C(\varnothing))=\mu(\varnothing)=0$, so $C(\varnothing)=0$ (Lemma~\ref{c0:lem:lambda}(3)); hence $C(A)\cap C(Q\smallsetminus A)=C(\varnothing)=0$ and $C(A)+C(Q\smallsetminus A)=C(Q)=W$. With $t=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$,
\[
 \Gamma_{P_A}=\{(a+b,a):\ a\in C(A),\ b\in C(Q\smallsetminus A)\}=t\bigl(C(A)\oplus C(Q\smallsetminus A)\bigr)\in\mathcal D(\{1,2\})
\]
by Lemma~\ref{c0:lem:lambda}(5) and (C1). For a partition, $C(A_i)\cap\sum_{i'\ne i}C(A_{i'})=C(A_i)\cap C(\bigcup_{i'\ne i}A_{i'})=0$ and $\sum_iC(A_i)=C(Q)=W$.

(2) Sums and scalar multiples of definable maps are definable: with the coordinate matrices $q_{12},q_{13}:W^3\to W^2$ and $r(x,y,z)=(x,y+z)$, $\Gamma_{f+g}=r(q_{12}^{-1}\Gamma_f\cap q_{13}^{-1}\Gamma_g)$, and $\Gamma_{af}=\operatorname{diag}(1,a)\Gamma_f$. So $T_f$ is definable.

For simple $f,g$ let $A_1,\dots,A_r$ be the nonempty sets $f^{-1}(c)\cap g^{-1}(c')$; by (1), $W=\bigoplus_iC(A_i)$, and $P_{f^{-1}(c)}$ is the identity on $C(A_i)$ for $A_i\subseteq f^{-1}(c)$ and $0$ on the others.

So $T_f,T_g,T_{f+g},T_{fg},T_{af}$ act on $C(A_i)$ by the values of $f,g,f+g,fg,af$ on $A_i$, which gives the identities, $T_1=1$ and $T_{\mathbb 1_A}=P_A$. For $x\in C(A)$ the components of $x$ in the decomposition $W=\bigoplus_cC(f^{-1}(c)\cap A)\oplus C(Q\smallsetminus A)$ vanish on $C(Q\smallsetminus A)$, so $T_fx\in C(A)$. If $f$ has no zero, $T_fT_{1/f}=T_{1/f}T_f=T_1=1$, and $T_{1/f}$ is definable.

(3) $t\in K^\times=\overline\F_p^\times$ has finite order, so $f(a)=t^{\lfloor ap^D\rfloor}$ is a simple function on $\R$, and $T^C_f$ acts by $t^i$ on $C_{D,i}=C(\{a:\lfloor ap^D\rfloor=i\})\subseteq C(f^{-1}(t^i))$.

(4) $\phi$ preserves $+$, $\cap$, $W$ and $\lambda$, so $\phi\circ C$ is a cell system. Let $d_c=\binom1c:W\to W^2$. As $T_fx=cx$ for $x\in C(f^{-1}(c))$ by (2), $\Gamma_{T_f}\cap\pi_1^{-1}C(f^{-1}(c))=\{(x,cx):x\in C(f^{-1}(c))\}=d_cC(f^{-1}(c))$ (as in the proof of Lemma~\ref{rp:lem:torus}(2), with $T_f$, $c$, $C(f^{-1}(c))$ in place of $\tau$, $t^i$, $C_{D,i}$), and applying $\phi$, $\phi_\#T_f$ acts by $c$ on $\phi C(f^{-1}(c))$; by (1) for $\phi\circ C$, $\phi_\#T_f=T^{\phi\circ C}_f$.

Lemma~\ref{rp:lem:end}(3) applied to the steps of $y$ gives $\phi_*(T_f\cdot y)=T^{\phi\circ C}_f\cdot\phi_*y$. For $g$ as stated, $T^{g\circ C}_f=T^C_f$, since both are built from the projections $P_{f^{-1}(c)}$, $f^{-1}(c)\in\Sigma'$, and $g\circ C=C$ on $\Sigma'$; so $g(T_fS)=(g_\#T_f)g(S)=T_fg(S)$; applied to the steps of $y$ (Lemma~\ref{rp:lem:end}(3)), this gives $g\cdot(T_f\cdot y)=T_f\cdot(g\cdot y)$ for $f$ without zero.
\end{proof}

By (3), the completeness assumed of torus data in Definition~\ref{rp:def:torus}, in \S\ref{gm:sss:model} and in Proposition~\ref{gm:prop:functor} holds automatically.

\emph{Points of functions.} For a cell system $C$ over $(Q,\Sigma,\mu)$ and a $\Sigma$-measurable $u:Q\to\R$ with $\int u^2\,d\mu<\infty$ let $\mathcal P(u)=\mathcal P_C(u)$ be the family with steps $\mathcal P(u)_{\ge a}=C(\{u\ge a\})$. The proof of Lemma~\ref{cm:lem:fpoints} uses only the properties of a cell system; so $\mathcal P(u)$ is a point with law $u_*\mu$, $\operatorname{dist}(\mathcal P(u),\mathcal P(u'))^2=\int(u-u')^2\,d\mu$, $\mathcal P(\vartheta u)=\vartheta\cdot\mathcal P(u)$ ($\vartheta\ge0$) and $\mathcal P(u+u')=\mathcal P(u)\boxplus\mathcal P(u')$. Moreover
\[
 \mathsf N^C_u=\bigl(\mathcal P(u),\mathcal P(-u),\ E\mapsto C(u^{-1}E)\bigr)
\]
is a torus datum: $\mathcal P(u)\boxplus\mathcal P(-u)=\mathcal P(0)=0$, $C(u^{-1}[a,\infty))=\mathcal P(u)_{\ge a}$, $C(u^{-1}(-\infty,-a])=\mathcal P(-u)_{\ge a}$ and $\lambda(C(u^{-1}E))=u_*\mu(E)$. Its cell system is $C\circ u^{-1}$, so $T^{C\circ u^{-1}}_\varphi=T^C_{\varphi\circ u}$ for simple $\varphi:\R\to K$, and $\tau^{\mathsf N^C_u}_{D,t}=T^C_{\varphi\circ u}$ with $\varphi(a)=t^{\lfloor ap^D\rfloor}$.

\begin{lemma}[Law of the coordinate cell system]\label{gm:lem:coordlaw}
Let $\zeta$ be a Gaussian datum of level $m$ and variance $\kappa$ on $\mathcal M$ such that every point of the cone $\mathcal K_1$ of $\{\zeta N:\ N\ 1\text{-standard}\}$ is normal; by (G3) with $g=1$, this holds for the Gaussian datum of every Gaussian model. Let $\nu$ be a probability measure on the Borel sets $\mathcal B$ of $\R^{\N}$ and $C$ a cell system over $(\R^{\N},\mathcal B,\nu)$ with
\[
 C(\{x:x_l\ge c\})=\zeta\langle e_l\rangle_{\ge c},\qquad C(\{x:-x_l\ge c\})=\zeta H_l(1)_{\ge c}\qquad(l\in\N,\ c\in\R).
\]
Then $\nu=\mu_m=\mathcal N(0,(m+1)\kappa)^{\otimes\N}$.
\end{lemma}

\begin{proof}
Put $\sigma^2=(m+1)\kappa$ and $\gamma=\mathcal N(0,\sigma^2)$. Since $L_0(a)=0$ and $L_{m+1}(a)=\langle a\rangle$,
\[
 \langle e_l\rangle=\textstyle\sum_{k<l}L_0(e_k)+L_{m+1}(e_l),\qquad H_l(1)=\textstyle\sum_{k<l}L_{m+1}(e_k)+L_0(e_l)+T_{l+1}(1)
\]
are $1$-standard, so $\zeta\langle e_l\rangle,\zeta H_l(1)\in\mathcal K_1$.

\emph{Marginals.} The measures $\nu\circ x_l^{-1}$ and $\operatorname{law}(\zeta\langle e_l\rangle)$ on $\R$ have total mass $1$ and agree on the $\cap$-stable generator $\{[c,\infty)\}_{c\in\R}$ of the Borel sets, since $\nu(\{x_l\ge c\})=\lambda(C(\{x_l\ge c\}))=\lambda(\zeta\langle e_l\rangle_{\ge c})$; so they are equal.

As $\zeta\langle e_l\rangle\in\mathcal K_1$ is normal and $\|\zeta\langle e_l\rangle\|^2=\kappa\,\ell(\langle e_l\rangle)=\sigma^2$ (Lemma~\ref{gm:lem:datum}(2)),
\[
 \nu\circ x_l^{-1}=\gamma,\qquad \int x_l^2\,d\nu=\sigma^2<\infty\qquad(l\in\N).
\]
So $u_s=\sum_{l\in S}s_lx_l\in L^2(\nu)$ for finite $S\subset\N$ and $s\in\R^S$, and the points $\mathcal P(u_s)=\mathcal P_C(u_s)$ are defined.

\emph{Covariances.} By the definition of $\mathcal P$ and the hypothesis on $C$, $\mathcal P(x_l)=\zeta\langle e_l\rangle$ and $\mathcal P(-x_l)=\zeta H_l(1)$, as the steps agree. By the rules for $\mathcal P$, Lemma~\ref{rp:lem:metric}(5) and (G2), for $l\ne k$,
\[
 \int x_lx_k\,d\nu=\tfrac12\Bigl(\int x_l^2\,d\nu+\int x_k^2\,d\nu-\int(x_l-x_k)^2\,d\nu\Bigr)=\langle\zeta\langle e_l\rangle,\zeta\langle e_k\rangle\rangle=\kappa\,\ell(\langle e_l\rangle\cap\langle e_k\rangle)=0 .
\]
Hence
\[
 \int u_s^2\,d\nu=\sigma^2|s|^2,\qquad |s|^2=\sum_{l\in S}s_l^2.
\]

\emph{One-dimensional laws.} Let $y_l=\zeta\langle e_l\rangle$ if $s_l\ge0$ and $y_l=\zeta H_l(1)$ if $s_l<0$. As $u_s=\sum_{l\in S}|s_l|\,(\pm x_l)$ with the sign of $s_l$, the rules $\mathcal P(\vartheta u)=\vartheta\cdot\mathcal P(u)$ ($\vartheta\ge0$) and $\mathcal P(u+u')=\mathcal P(u)\boxplus\mathcal P(u')$ give, by induction on $|S|$,
\[
 \mathcal P(u_s)=\mathop{\boxplus}_{l\in S}|s_l|\cdot y_l\ \in\mathcal K_1 .
\]
So $\mathcal P(u_s)$ is normal: its law $(u_s)_*\nu$ is the centred Gaussian measure of variance $\|\mathcal P(u_s)\|^2=\operatorname{dist}(\mathcal P(u_s),\mathcal P(0))^2=\int u_s^2\,d\nu=\sigma^2|s|^2$.

\emph{Finite-dimensional laws.} For finite $S\subset\N$ let $\pi_S:\R^{\N}\to\R^S$ be the restriction and $\nu_S=(\pi_S)_*\nu$. For $s\in\R^S$,
\[
 \int_{\R^S}e^{i\langle s,y\rangle}\,d\nu_S(y)=\int e^{iu_s}\,d\nu=e^{-\sigma^2|s|^2/2}=\int_{\R^S}e^{i\langle s,y\rangle}\,d\gamma^{\otimes S}(y),
\]
so $\nu_S=\gamma^{\otimes S}=(\pi_S)_*\mu_m$ by the uniqueness theorem for Fourier transforms of finite Borel measures on $\R^S$. Thus $\nu$ and $\mu_m$ agree on the cylinder sets $\pi_S^{-1}(E)$ ($S$ finite, $E\subseteq\R^S$ Borel).

These form a $\cap$-stable family ($\pi_S^{-1}E\cap\pi_{S'}^{-1}E'=\pi_{S\cup S'}^{-1}E''$) which generates $\mathcal B$: as $\R$ has a countable base, the Borel sets of the countable product $\R^{\N}$ form the product $\sigma$-algebra. By the uniqueness theorem for measures, $\nu=\mu_m$.
\end{proof}

By Lemma~\ref{gm:lem:coordlaw}, every cell system $C$ over $(\R^{\N},\mathcal B,\nu)$, $\nu$ a probability measure, whose half-space cells are the steps of the points $\zeta\langle e_l\rangle$, $\zeta H_l(1)$ of a Gaussian model is a coordinate cell system of the model (\S\ref{gm:sss:model}), and $\nu=\mu_m$.

\emph{Graded tori.} From now on let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with coordinate cell system $C$ (\S\ref{gm:sss:model}); we write $T_f=T^C_f$. For $k\in\Z^{(\N)}$ let $h_k(x)=\sum_lk_lx_l$ on $\R^{\N}$, and
\[
 \mathsf N_k=\mathsf N^C_{h_k},\qquad \tau^k_{D,t}=\tau^{\mathsf N_k}_{D,t}=T_{t^{\lfloor p^Dh_k\rfloor}},\qquad V^k_c=\textstyle\sum_{l:\,k_l=c}\langle e_l\rangle\quad(c\in\Z).
\]
For $k=e_a$, $\mathcal P(h_{e_a})=\zeta\langle e_a\rangle$ and $\mathcal P(-h_{e_a})=\zeta H_a(1)$ by the definition of the coordinate cell system, and the cells are $E\mapsto C(\{x:x_a\in E\})$; so $\mathsf N_{e_a}=\mathsf N_a$ and $\tau^{e_a}_{D,t}=\tau^a_{D,t}$. For finite $S\subset\N$ put $V_S=\sum_{l\in S}\langle e_l\rangle$ and $H_S=\sum_{l\notin S}\langle e_l\rangle$; $V^k_c=V_{\{l:k_l=c\}}$ for $c\ne0$, and $V^k_0$ is cofinite.

\begin{lemma}[Graded tori]\label{gm:lem:grtori}
Let $k,k'\in\Z^{(\N)}$.
\begin{enumerate}
\item For finite $S\subset\N$, $\mathcal P(h_{\mathbb 1_S})=\zeta(V_S)$ and $\mathcal P(-h_{\mathbb 1_S})=\zeta(H_S)$.
\item Let $g\in\Gamma_m$ with $g(V^k_c)=V^{k'}_c$ for all $c\in\Z$. Then $g\cdot\mathcal P(h_k)=\mathcal P(h_{k'})$, $g\cdot\mathcal P(-h_k)=\mathcal P(-h_{k'})$, $g(C(h_k^{-1}E))=C(h_{k'}^{-1}E)$ for Borel $E\subseteq\R$, and $g\cdot(T_{\varphi\circ h_k}\cdot y)=T_{\varphi\circ h_{k'}}\cdot(g\cdot y)$ for every simple $\varphi:\R\to K$ without zero and every point $y$; also $g(T_{\varphi\circ h_k}S)=T_{\varphi\circ h_{k'}}g(S)$ for $S\in\mathfrak L$ and all simple $\varphi$.
\item In particular, if $g(V^k_c)=V^k_c$ for all $c$, then $g$ commutes with every $T_{\varphi\circ h_k}$ as actions on $\mathfrak L$, and on points for $\varphi$ without zero, among them every $\tau^k_{D,t}$. All maps $T_f$ ($f$ simple on $\R^{\N}$), among them all $\tau^k_{D,t}$, commute with each other.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By induction on $|S|$; for $S=\varnothing$ both sides are $\mathcal P(0)=0=\zeta(0)=\zeta(V_m)$. Let $S=S'\sqcup\{l\}$. By the rules for $\mathcal P$, $\mathcal P(h_{\mathbb 1_S})=\mathcal P(h_{\mathbb 1_{S'}})\boxplus\mathcal P(x_l)=\zeta(V_{S'})\boxplus\zeta\langle e_l\rangle=\zeta(V_S)$ by Lemma~\ref{gm:lem:datum}(1), as $V_{S'}\cap\langle e_l\rangle=0$.

Likewise $\mathcal P(-h_{\mathbb 1_S})=\zeta(H_{S'})\boxplus\zeta H_l(1)=\zeta(H_{S'}+H_l(1))\boxplus\zeta(H_{S'}\cap H_l(1))=\zeta(V_m)\boxplus\zeta(H_S)=\zeta(H_S)$ by (G1), as $e_l\in H_{S'}$; all modules involved are admissible.

(2) Let $S_c=\{l:k_l=c\}$ and $S'_c=\{l:k'_l=c\}$ ($c\ne0$), finite sets, and $H^k_c=\sum_{c'\ne c}V^k_{c'}=H_{S_c}$. Since $g$ is bijective and permutes the decomposition $V_m=\bigoplus_cV^k_c$ into $V_m=\bigoplus_cV^{k'}_c$, $g(V_{S_c})=V_{S'_c}$ and $g(H_{S_c})=H_{S'_c}$. As $h_k=\sum_{c\ne0}c\,h_{\mathbb 1_{S_c}}$ (a finite sum) and $\mathcal P(c\,u)=|c|\cdot\mathcal P(\pm u)$ for $\pm c>0$, (1) gives
\[
 \mathcal P(h_k)=\mathop{\boxplus}_{c>0}c\cdot\zeta(V_{S_c})\ \boxplus\ \mathop{\boxplus}_{c<0}|c|\cdot\zeta(H_{S_c}),
\]
in a fixed order of summation (every bracketing gives the same point, as $\mathcal P(u+u')=\mathcal P(u)\boxplus\mathcal P(u')$), and the same, in the same order, for $k'$ with $S'_c$. By (G4) and Lemma~\ref{rp:lem:inner}(6), $g\cdot\mathcal P(h_k)=\mathcal P(h_{k'})$; with $-k,-k'$ in place of $k,k'$ ($V^{-k}_c=V^k_{-c}$), $g\cdot\mathcal P(-h_k)=\mathcal P(-h_{k'})$.

By Lemma~\ref{rp:lem:torus}(2), $g_*\mathsf N_k=(\mathcal P(h_{k'}),\mathcal P(-h_{k'}),g\circ C\circ h_k^{-1})$ is a torus datum with the points of $\mathsf N_{k'}$; by Lemma~\ref{gm:lem:cells}(3) its cells are those of $\mathsf N_{k'}$. The last assertions follow from Lemma~\ref{gm:lem:fcalc}(4) applied to the cell systems $C\circ h_k^{-1}$ and $C\circ h_{k'}^{-1}$ over $\R$.

(3) The first assertion is (2) with $k'=k$; the second is Lemma~\ref{gm:lem:fcalc}(2).
\end{proof}

\emph{Fixation.} For points $x,y$, a definable map $T$ and $c\ge0$, $T$ \emph{moves $x$ into $y$ within $c$} if $T(x_{\ge a})\subseteq y_{\ge a-c}$ for all $a\in\R$. A map $\varphi:\R\to K$ is \emph{$p^{-D}$-periodic} if $\varphi(a+p^{-D})=\varphi(a)$ for all $a$. A point $y$ is \emph{$(c,D)$-fixed along $k$} if $T_{\varphi\circ h_k}$ moves $y$ into $y$ within $cp^{-D}$ for every simple $p^{-D}$-periodic $\varphi:\R\to K$.

For a set $\iota$, a family $y=(y_{D,i})_{D\in\N,i\in\iota}$ of points is \emph{fixed along $k$} if there are $c,D_0$ with $y_{D,i}$ $(c,D)$-fixed along $k$ for all $D\ge D_0$ and $i\in\iota$; a point is fixed along $k$ if the constant family is. Two families $y,y'$ are \emph{uniformly close}, $y\approx y'$, if there are $c,D_0$ with $y_{D,i},y'_{D,i}$ $cp^{-D}$-close for all $D\ge D_0$ and $i\in\iota$.

The relation $\approx$ is an equivalence relation, as $c$-closeness and $c'$-closeness give $(c+c')$-closeness. If $y\approx y'$ and $U_{D,i}$ are automorphisms of $\Omega$ preserving normalized length, then $(U_{D,i}\cdot y_{D,i})\approx(U_{D,i}\cdot y'_{D,i})$, since $(U\cdot y)_{\ge a}=U(y_{\ge a})$. If $y\approx y'$ and $z\approx z'$, then $y\boxplus z\approx y'\boxplus z'$ (the closeness rule before Lemma~\ref{gm:lem:flat}). If $\iota=\iota_1\cup\iota_2$ and $y\approx y'$ on $\iota_1$ and on $\iota_2$, then $y\approx y'$ (take the larger constants).

\begin{lemma}[Fixation]\label{gm:lem:fix}
Let $k,k'\in\Z^{(\N)}$, $D\in\N$, $c,c'\ge0$ and $y$ a point of $\Omega$.
\begin{enumerate}
\item If $y$ is split by $(\mathcal P(h_k),\mathcal P(-h_k))$, then $T_{\varphi\circ h_k}(y_{\ge a})\subseteq y_{\ge a}$ for all simple $\varphi$ and $a\in\R$; so $y$ is $(0,D)$-fixed along $k$, and $\tau^k_{D,t}\cdot y=y$. This applies to $y=\zeta F$ for finitely generated $F$ with $F=(F\cap\langle e_a\rangle)+(F\cap H_a(1))$ and $k=e_a$.
\item If $y$ is $(c,D)$-fixed along $k$ and $U$ is an automorphism of $\Omega$ preserving normalized length with $U(T_{\varphi\circ h_k}S)=T_{\varphi\circ h_k}U(S)$ for all $S\in\mathfrak L$ and all simple $\varphi$, then $U\cdot y$ is $(c,D)$-fixed along $k$.

This applies to $U=T_f$ ($f$ simple without zero on $\R^{\N}$), to the action of $g\in\Gamma_m$ with $g(V^k_c)=V^k_c$ for all $c$, to the digit operators of Lemma~\ref{gm:lem:digit}(5) below, and to products of such maps.
\item If $y$ is $(c,D)$-fixed along $k$ and $(c',D)$-fixed along $k'$, then $T_{\psi(h_k,h_{k'})}$ moves $y$ into $y$ within $(c+c')p^{-D}$ for every simple $\psi:\R^2\to K$ which is $p^{-D}$-periodic in each variable.
\item Under the hypothesis of (3), $\tau^{k+k'}_{D,t}\cdot y$ and $\tau^k_{D,t}\tau^{k'}_{D,t}\cdot y$ are $(c+c')p^{-D}$-close for every $t\in K^\times$.
\item Under the hypothesis of (3), $y$ is $(c+c',D)$-fixed along $k+k'$; if $y$ is $(c,D)$-fixed along $k$, it is $(c,D)$-fixed along $-k$. Finally, if $y$ is $(c,D)$-fixed along $k$ and $y,y'$ are $c'p^{-D}$-close, then $y'$ is $(c+2c',D)$-fixed along $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $S=y_{\ge a}$ and $A_c=h_k^{-1}\varphi^{-1}(c)$. By Lemma~\ref{gm:lem:cells}(1) for $\mathsf N_k$, applied repeatedly to the finitely many sets $\varphi^{-1}(c)$, $S=\sum_c(S\cap C(A_c))$, and $T_{\varphi\circ h_k}$ acts on $S\cap C(A_c)$ by the scalar $c$; so $T_{\varphi\circ h_k}S\subseteq S$. $\tau^k_{D,t}\cdot y=y$ is Lemma~\ref{gm:lem:cells}(2).

For $y=\zeta F$ and $k=e_a$, Lemma~\ref{gm:lem:coord}(1) shows that $y$ is split by $(\zeta\langle e_a\rangle,\zeta H_a(1))=(\mathcal P(h_{e_a}),\mathcal P(-h_{e_a}))$.

(2) $T_{\varphi\circ h_k}(U(y_{\ge a}))=U(T_{\varphi\circ h_k}y_{\ge a})\subseteq U(y_{\ge a-cp^{-D}})$, and $(U\cdot y)_{\ge b}=U(y_{\ge b})$. The examples commute with $T_{\varphi\circ h_k}$ on $\mathfrak L$ by Lemma~\ref{gm:lem:fcalc}(2), Lemma~\ref{gm:lem:grtori}(2),(3) and Lemma~\ref{gm:lem:digit}(5).

(3) Put $\delta=(c+c')p^{-D}$. Let $\mathcal F$ be the set of simple $f:\R^{\N}\to K$ such that $T_f$ moves $y$ into $y$ within $\delta$. Since $T_{f+f'}S\subseteq T_fS+T_{f'}S$ and $T_{af}S\subseteq T_fS$, $\mathcal F$ is a $K$-linear subspace, and $1\in\mathcal F$.

For simple $p^{-D}$-periodic $\alpha,\beta$, $T_{(\alpha\circ h_k)(\beta\circ h_{k'})}=T_{\alpha\circ h_k}T_{\beta\circ h_{k'}}$ maps $y_{\ge a}$ into $T_{\alpha\circ h_k}(y_{\ge a-c'p^{-D}})\subseteq y_{\ge a-\delta}$; so $(\alpha\circ h_k)(\beta\circ h_{k'})\in\mathcal F$.

Let $\rho(a)=p^Da-\lfloor p^Da\rfloor\in[0,1)$, $\Pi=(\rho\circ h_k,\rho\circ h_{k'}):\R^{\N}\to[0,1)^2$, and $\mathcal H$ the set of Borel $G\subseteq[0,1)^2$ with $\mathbb 1_{\Pi^{-1}G}\in\mathcal F$. For Borel $A,B\subseteq[0,1)$, $\mathbb 1_{\Pi^{-1}(A\times B)}=(\mathbb 1_A\circ\rho\circ h_k)(\mathbb 1_B\circ\rho\circ h_{k'})$ with $p^{-D}$-periodic factors; so $\mathcal H$ contains the rectangles, hence, as $\mathcal F$ is a linear space, the algebra of finite disjoint unions of rectangles, and $\mathcal H$ is closed under complements ($\mathbb 1_{\Pi^{-1}G^c}=1-\mathbb 1_{\Pi^{-1}G}$).

Let $G_n\uparrow G$ with $G_n\in\mathcal H$, $E_n=\Pi^{-1}G_n$, $E=\Pi^{-1}G$, $S=y_{\ge a}$ and $B=y_{\ge a-\delta}$. For $s\in S$, $T_{\mathbb 1_E}s=T_{\mathbb 1_{E_n}}s+T_{\mathbb 1_{E\smallsetminus E_n}}s$, so
\[
 T_{\mathbb 1_E}S\subseteq B+C(E\smallsetminus E_n)\quad(n\in\N),\qquad \lambda\bigl(B+C(E\smallsetminus E_n)\bigr)\le\lambda(B)+\mu_m(E\smallsetminus E_n)\to\lambda(B).
\]
The decreasing sequence $B+C(E\smallsetminus E_n)$ has a greatest lower bound $B_\infty\supseteq B$ with $\lambda(B_\infty)=\lambda(B)$ (Lemma~\ref{c0:lem:lambda}(6)); so $B_\infty=B$ (Lemma~\ref{c0:lem:lambda}(3)), and $T_{\mathbb 1_E}S\in\mathfrak L$ (Lemma~\ref{rp:lem:end}(1)) lies below every $B+C(E\smallsetminus E_n)$, hence in $B$.

So $G\in\mathcal G$; with complements, $\mathcal G$ is also closed under decreasing limits. By the monotone class theorem $\mathcal G$ contains all Borel sets of $[0,1)^2$. Finally, $\psi(a,b)=\Psi(\rho(a),\rho(b))$ with $\Psi(\alpha,\beta)=\psi(p^{-D}\alpha,p^{-D}\beta)$ simple, and
\[
 \psi(h_k,h_{k'})=\sum_{c}c\,\mathbb 1_{\Pi^{-1}\Psi^{-1}(c)}\in\mathcal F.
\]

(4) Let $\psi(a,b)=t^{\lfloor p^D(a+b)\rfloor-\lfloor p^Da\rfloor-\lfloor p^Db\rfloor}$; the exponent lies in $\{0,1\}$, so $\psi$ and $1/\psi$ are simple and $p^{-D}$-periodic in each variable. As $h_{k+k'}=h_k+h_{k'}$, Lemma~\ref{gm:lem:fcalc}(2) gives
\[
 \tau^{k+k'}_{D,t}=\tau^k_{D,t}\tau^{k'}_{D,t}T_{\psi(h_k,h_{k'})}.
\]
By (3) for $\psi$ and $1/\psi$, with $T_{1/\psi}=T_\psi^{-1}$,
\[
 (T_\psi\cdot y)_{\ge a}=T_\psi(y_{\ge a})\subseteq y_{\ge a-\delta},\qquad y_{\ge a}=T_\psi\bigl(T_\psi^{-1}y_{\ge a}\bigr)\subseteq T_\psi(y_{\ge a-\delta})=(T_\psi\cdot y)_{\ge a-\delta},
\]
so $T_\psi\cdot y$ and $y$ are $\delta$-close, and so are their images under $\tau^k_{D,t}\tau^{k'}_{D,t}$.

(5) For simple $p^{-D}$-periodic $\varphi$, $\varphi\circ h_{k+k'}=\psi(h_k,h_{k'})$ with $\psi(a,b)=\varphi(a+b)$, which is simple and $p^{-D}$-periodic in each variable; apply (3). Next, $\varphi\circ h_{-k}=\check\varphi\circ h_k$ with $\check\varphi(a)=\varphi(-a)$, again simple and $p^{-D}$-periodic. Finally, $T=T_{\varphi\circ h_k}$ preserves inclusions (Lemma~\ref{rp:lem:end}(1)), so with $\epsilon=c'p^{-D}$
\[
 T(y'_{\ge a})\subseteq T(y_{\ge a-\epsilon})\subseteq y_{\ge a-\epsilon-cp^{-D}}\subseteq y'_{\ge a-2\epsilon-cp^{-D}} .\qedhere
\]
\end{proof}

For families, Lemma~\ref{gm:lem:fix} gives: if $y$ is fixed along $k$ and along $k'$, then it is fixed along $-k$ and along $k+k'$, and $(\tau^{k+k'}_{D,t_{D,i}}\cdot y_{D,i})\approx(\tau^k_{D,t_{D,i}}\tau^{k'}_{D,t_{D,i}}\cdot y_{D,i})$ for every choice of $t_{D,i}\in K^\times$; if $y$ is fixed along $k$ and $y\approx y'$, then $y'$ is fixed along $k$; and if $y$ is fixed along $k$ and the $U_{D,i}$ are as in Lemma~\ref{gm:lem:fix}(2), then $(U_{D,i}\cdot y_{D,i})$ is fixed along $k$.

\subsection{Word points and the word congruence}\label{gm:sss:words}
We reduce the word congruence property (Definition~\ref{gm:def:wcong}) to three properties of word points (Definition~\ref{gm:def:wordprops}): invariance under rearrangement of letters, fixation along $\mathsf N_0$, and a one-step relation for the datum (Theorem~\ref{gm:thm:wcong}). The proof passes from words to their contents (Lemma~\ref{gm:lem:nf}), moves tori and letters through word points (Lemmas~\ref{gm:lem:tortrans}, \ref{gm:lem:lettrans}), and runs an induction over the coordinates $e_2,\dots,e_{m+2},e_1$ with a cancellation law for several coordinates (Lemmas~\ref{gm:lem:assoc}, \ref{gm:lem:cancelL}).

Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with coordinate cell system $C$, and $\tau^a_{D,t}=\tau^{e_a}_{D,t}$ (\S\ref{gm:sss:fcalc}). Families of points and of operators are indexed by $D\in\N$ and $\theta$ in a set $\iota$, and $\approx$ is the uniform closeness of \S\ref{gm:sss:fcalc}.

\emph{Vector words and contents.} Let $V^\circ_m=\{u\in V_m:u_0=0\}$. For a set $\iota$ let $\mathcal V_\iota$ be the group of finitely supported maps $x:K^\iota\to V^\circ_m$. For $\chi=\sum_t\chi_t\mathsf e_t\in\Z[K^\iota]$ and $w\in V^\circ_m$ put $\chi\otimes w\in\mathcal V_\iota$, $(\chi\otimes w)(t)=\bar\chi_tw$; for $s\in K^\iota$ and $x\in\mathcal V_\iota$ put $(s\ast x)(t)=\sum_{t':\,st'=t}x(t')$, so that $s\ast(\chi\otimes w)=(\mathsf e_s\chi)\otimes w$ and $(s\ast x)(t)=x(s^{-1}t)$ if $s$ has no zero.

For $a,b\in\N$ let $\pi_{ab}:\mathcal V_\iota\to\mathcal V_\iota$, $\pi_{ab}(x)(t)=x(t)_a\,e_b$ ($b\ne0$). A \emph{vector $\iota$-word} is a finite sequence $\mathfrak w=((u_1,t_1),\dots,(u_q,t_q))$ in $V^\circ_m\times K^\iota$; its \emph{content} is $[\mathfrak w]\in\mathcal V_\iota$, $[\mathfrak w](t)=\sum_{r:\,t_r=t}u_r$, and
\[
 \Delta_D(\mathfrak w)_\theta=\delta_{0,u_1,D}(t_1(\theta))\circ\dots\circ\delta_{0,u_q,D}(t_q(\theta)),\qquad \omega_D(\mathfrak w)_\theta=\Delta_D(\mathfrak w)_\theta\cdot\zeta\langle e_0\rangle\qquad(\theta\in\iota).
\]
Then $[\mathfrak w\mathfrak w']=[\mathfrak w]+[\mathfrak w']$ and $\omega_D(\mathfrak w\mathfrak w')_\theta=\Delta_D(\mathfrak w)_\theta\cdot\omega_D(\mathfrak w')_\theta$. For $s\in K^\iota$ let $s\mathfrak w=((u_r,st_r))_r$; then $[s\mathfrak w]=s\ast[\mathfrak w]$. An $\iota$-word $((k_r,t_r))_r$ of \S\ref{gm:sss:witt} is identified with the vector $\iota$-word $((\bar k_re_1,t_r))_r$; its operators and points are those of \S\ref{gm:sss:witt}, and its content is $\chi(\mathfrak w)\otimes e_1$.

For $x\in\mathcal V_\iota$ fix an enumeration $t^1,\dots,t^q$ of $\operatorname{supp}x$ and let $\mathfrak n(x)=((x(t^1),t^1),\dots,(x(t^q),t^q))$, so $[\mathfrak n(x)]=x$; put $\omega_D(x)=\omega_D(\mathfrak n(x))$ and $\Delta_D(x)=\Delta_D(\mathfrak n(x))$. A vector $\iota$-word $\mathfrak w'$ is a \emph{rearrangement} of $\mathfrak w$ if it has the same letters in another order.

\begin{lemma}[Digit operators]\label{gm:lem:digit}
Let $a\in\N$, $u,u'\in V_m$, $D\in\N$ and $t\in K$.
\begin{enumerate}
\item $\delta_{a,u,D}(t)\,\delta_{a,u',D}(t)=\delta_{a,u+u',D}(t)$ if $u_a=u'_a=0$, and $\delta_{a,0,D}(t)=1$; in particular $\delta_{a,u,D}(t)^{-1}=\delta_{a,-u,D}(t)$.
\item $(\tau^a_{D,r})^{-1}\,\delta_{a,u,D}(t)\,\tau^a_{D,r}=\delta_{a,u,D}(rt)$ for $r\in K^\times$.
\item Let $F$ be finitely generated with $F=(F\cap\langle e_a\rangle)+(F\cap H_a(1))$ and $t\ne0$. Then $\delta_{a,u,D}(t)\cdot\zeta F=(\tau^a_{D,t})^{-1}\cdot\zeta(\gamma_{a,u}F)$. If $F\subseteq H_a(1)$, then $\delta_{a,u,D}(t')\cdot\zeta F=\zeta F$ for all $t'\in K$.
\item Let $a,b\ne0$, $a\ne b$, and $u\in V^\circ_m$. Then $\gamma_{a,e_b}\,\delta_{0,u,D}(t)=\delta_{0,u+u_ae_b,D}(t)\,\gamma_{a,e_b}$ as actions on points, and $\gamma_{a,e_b}\cdot\zeta\langle e_0\rangle=\zeta\langle e_0\rangle$.
\item Let $u\in V^\circ_m$ and $k\in\Z^{(\N)}$ with $k_l=k_0$ for every $l\ne0$ with $u_l\ne0$. Then $\delta_{0,u,D}(t)(T_{\varphi\circ h_k}S)=T_{\varphi\circ h_k}\,\delta_{0,u,D}(t)(S)$ for $S\in\mathfrak L$ and simple $\varphi:\R\to K$, and $\delta_{0,u,D}(t)$ commutes with $T_{\varphi\circ h_k}$ on points if $\varphi$ has no zero.
\end{enumerate}
\end{lemma}

\begin{proof}
For $t=0$ all operators $\delta_{\cdot}(0)$ are $1$, and the assertions are trivial; let $t\ne0$ and $\tau=\tau^a_{D,t}$. (1) For $u_a=u'_a=0$,
\[
 \gamma_{a,u}\gamma_{a,u'}(v)=v+v_au'+(v+v_au')_a\,u=v+v_a(u+u'),
\]
and $\gamma_{a,0}=1$; conjugate by $\tau$. (2) By Lemma~\ref{rp:lem:torus}(1), $\tau^a_{D,t}\tau^a_{D,r}=\tau^a_{D,rt}$. (3) By Lemma~\ref{gm:lem:coord}(1), $\tau\cdot\zeta F=\zeta F$; by (G4), $\gamma_{a,u}\cdot\zeta F=\zeta(\gamma_{a,u}F)$.

If $F\subseteq H_a(1)$, then $\gamma_{a,u}v=v$ for $v\in F$, and $(\tau)^{-1}\cdot\zeta F=\zeta F$. (4) Since $(e_b)_a=(e_b)_0=0$, for $v\in V_m$
\[
 \gamma_{a,e_b}\gamma_{0,u}(v)=v+v_0u+(v_a+v_0u_a)e_b=\gamma_{0,u+u_ae_b}\gamma_{a,e_b}(v),
\]
as $(v+v_ae_b)_0=v_0$. Also $\gamma_{a,e_b}e_0=e_0$ and $\gamma_{a,e_b}H_0(1)=H_0(1)$, so $\gamma_{a,e_b}$ commutes with $\tau^0_{D,t}$ on $\mathfrak L$ and on points (Lemma~\ref{gm:lem:coord}(2) and its proof), and $\gamma_{a,e_b}$ fixes $\langle e_0\rangle$ pointwise; apply (G4). (5) $\tau^0_{D,t}=T_{t^{\lfloor p^Dh_{e_0}\rfloor}}$ commutes with $T_{\varphi\circ h_k}$ (Lemma~\ref{gm:lem:grtori}(3)).

For $v\in V^k_c$: if $c\ne k_0$, then $v_0=0$ and $\gamma_{0,u}v=v$; if $c=k_0$, then $\gamma_{0,u}v=v+v_0u\in V^k_{k_0}$, as $u\in V^k_{k_0}$. So $\gamma_{0,\pm u}(V^k_c)\subseteq V^k_c$, hence $\gamma_{0,u}(V^k_c)=V^k_c$ for all $c$, and Lemma~\ref{gm:lem:grtori}(2),(3) applies.
\end{proof}

\begin{definition}\label{gm:def:wordprops}
For $i\le m$, distinct $a,b\in\N$ and $q\in R_m$ put $Q^{ab}_i(q)=\langle p^i(e_a+qe_b)\rangle+\langle p^{i+1}e_b\rangle$. $X$ has the \emph{word properties} if:
\begin{enumerate}
\item[(P)] for every set $\iota$ and every rearrangement $\mathfrak w'$ of a vector $\iota$-word $\mathfrak w$, $(\omega_D(\mathfrak w)_\theta)\approx(\omega_D(\mathfrak w')_\theta)$;
\item[(Fx)] for every set $\iota$ and every vector $\iota$-word $\mathfrak w$, the family $(\omega_D(\mathfrak w)_\theta)$ is fixed along $e_0$;
\item[(R)] for $i\le m$ and distinct $a,b\in\N\smallsetminus\{0\}$, on the index set $\iota_1=\{(\sigma,\varsigma)\in K^\times\times K^\times:\sigma+\varsigma=1\}$,
\[
 \bigl(\gamma_{a,e_b}(\tau^a_{D,\sigma})^{-1}\cdot\zeta Q^{ab}_i(-1)\bigr)_{D,(\sigma,\varsigma)}\approx\bigl((\tau^a_{D,\varsigma})^{-1}\cdot\zeta Q^{ab}_i(1)\bigr)_{D,(\sigma,\varsigma)} .
\]
\end{enumerate}
\end{definition}

\begin{lemma}[Contents]\label{gm:lem:nf}
Let $X$ satisfy (P), $\iota$ a set, $\mathfrak w,\mathfrak w'$ vector $\iota$-words and $x,y\in\mathcal V_\iota$.
\begin{enumerate}
\item $[\mathfrak w]=[\mathfrak w'] \Longrightarrow \omega(\mathfrak w)\approx\omega(\mathfrak w')$.
\item $(\Delta_D(\mathfrak w)_\theta\cdot\omega_D(x)_\theta)\approx\omega([\mathfrak w]+x)$; in particular $(\Delta_D(y)_\theta\cdot\omega_D(x)_\theta)\approx\omega(x+y)$.
\item $\omega_D(0)_\theta=\zeta\langle e_0\rangle$, and $\Delta_D(\mathfrak w)_\theta\cdot\zeta F=\zeta F$ for finitely generated $F\subseteq H_0(1)$.
\item Let $l\ne0$ with $u_l=0$ for all letters $(u,t)$ of $\mathfrak w$. Then every $\omega_D(\mathfrak w)_\theta$ is split over $\mathcal N_l(1)$ (Definition~\ref{gm:def:over}). In particular $\omega_D(x)_\theta$ is split over $\mathcal N_l(1)$ if $x(t)_l=0$ for all $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (P), $\omega(\mathfrak w)\approx\omega(\mathfrak w_1)$ for a rearrangement $\mathfrak w_1$ of $\mathfrak w$ in which letters with the same second entry are adjacent. By Lemma~\ref{gm:lem:digit}(1), $\delta_{0,u,D}(t(\theta))\delta_{0,u',D}(t(\theta))=\delta_{0,u+u',D}(t(\theta))$ and $\delta_{0,0,D}(t(\theta))=1$; so merging adjacent letters $(u,t),(u',t)$ into $(u+u',t)$ and deleting letters $(0,t)$ does not change $\Delta_D(\cdot)_\theta$.

This turns $\mathfrak w_1$ into a rearrangement of $\mathfrak n([\mathfrak w])$, and by (P) $\omega(\mathfrak w)\approx\omega(\mathfrak n([\mathfrak w]))$. The same holds for $\mathfrak w'$. (2) $\Delta_D(\mathfrak w)_\theta\cdot\omega_D(x)_\theta=\omega_D(\mathfrak w\,\mathfrak n(x))_\theta$ and $[\mathfrak w\,\mathfrak n(x)]=[\mathfrak w]+x$; apply (1). (3) $\mathfrak n(0)$ is empty; Lemma~\ref{gm:lem:digit}(3) with $a=0$. (4) $\langle e_0\rangle\in\mathcal N_l(1)$, as $\langle e_0\rangle\subseteq H_l(1)$, and $H_0(1)\in\mathcal N_l(1)$, as $e_l\in H_0(1)$.

For a letter $(u,t)$ the shears $\gamma_{0,\pm u}$ map $\mathcal N_l(1)$ into itself: $(\gamma_{0,u}v)_l=v_l+v_0u_l=v_l$, and $\gamma_{0,u}e_{l'}=e_{l'}$ for $l'\ne0$, so finitely generated $N\subseteq H_l(1)$ go to such modules, and cofinite $N\ni e_l$ to cofinite modules containing $e_l$. Since $(\tau^0_{D,t})^{-1}=\tau^0_{D,t^{-1}}$, Lemma~\ref{gm:lem:over}(1),(3),(4) give the assertion.
\end{proof}

\begin{lemma}[Torus transfer]\label{gm:lem:tortrans}
Let $X$ satisfy (P) and (Fx), $\iota$ a set, $a\ne0$, $\chi\in\Z[K^\iota]$, $y\in\mathcal V_\iota$ with $y(t)_a=0$ for all $t$, and $r\in(K^\times)^\iota$. Then
\[
 \bigl(\tau^a_{D,r(\theta)}\cdot\omega_D(\chi\otimes e_a+y)_\theta\bigr)\approx\omega\bigl((\mathsf e_r\chi)\otimes e_a+y\bigr).
\]
\end{lemma}

\begin{proof}
Put $k=e_0+e_a$, $A_{D,\theta}=\Delta_D(\chi\otimes e_a)_\theta$, $z'=\omega(y)$, $z_{D,\theta}=A_{D,\theta}\cdot z'_{D,\theta}$, and abbreviate $\tau^k_{D,r(\theta)}$ to $\tau^k$, likewise $\tau^0,\tau^a$. The letters $(\bar\chi_te_a,t)$ of $\mathfrak n(\chi\otimes e_a)$ satisfy the hypothesis of Lemma~\ref{gm:lem:digit}(5) for $k$, and the letters $(y(t),t)$ of $\mathfrak n(y)$ satisfy it for $e_a$ (as $y(t)_a=0$ and $(e_a)_l=0=(e_a)_0$ for $l\ne a$).

Hence $A_{D,\theta}$ commutes with all $T_{\varphi\circ h_k}$, and $\Delta_D(y)_\theta$ with all $T_{\varphi\circ h_{e_a}}$, among them $\tau^a$.

\emph{Fixation.} By Lemma~\ref{gm:lem:fix}(1) and Lemma~\ref{gm:lem:coord}(1) ($\langle e_0\rangle\subseteq H_a(1)$), $\zeta\langle e_0\rangle$ is $(0,D)$-fixed along $e_a$ and $\tau^a\cdot\zeta\langle e_0\rangle=\zeta\langle e_0\rangle$. By Lemma~\ref{gm:lem:fix}(2), $z'$ is fixed along $e_a$, and
\[
 \tau^a\cdot z'_{D,\theta}=\Delta_D(y)_\theta\cdot\tau^a\cdot\zeta\langle e_0\rangle=z'_{D,\theta}.
\]
By (Fx), $z'$ is fixed along $e_0$, hence along $k$ (Lemma~\ref{gm:lem:fix}(5)), and so is $z$ (Lemma~\ref{gm:lem:fix}(2) for $A_{D,\theta}$). By Lemma~\ref{gm:lem:nf}(2), $z\approx\omega(\chi\otimes e_a+y)$, which is fixed along $e_0$ by (Fx); so $z$ is fixed along $-e_0$, and along $k-e_0=e_a$ (Lemma~\ref{gm:lem:fix}(5) and the remark after it).

\emph{Transfer.} By the product formula (Lemma~\ref{gm:lem:fix}(4), for families) for $z$ and for $z'$, both fixed along $e_0$ and $e_a$, $\tau^k\cdot z\approx\tau^0\tau^a\cdot z$ and $\tau^k\cdot z'\approx\tau^0\tau^a\cdot z'=\tau^0\cdot z'$. By Lemma~\ref{gm:lem:digit}(2),
\[
 \begin{gathered}
 (\tau^0)^{-1}A_{D,\theta}\tau^0=\Delta_D(r\,\mathfrak n(\chi\otimes e_a))_\theta,\\
 [r\,\mathfrak n(\chi\otimes e_a)]=r\ast(\chi\otimes e_a)=(\mathsf e_r\chi)\otimes e_a.
 \end{gathered}
\]
Applying automorphisms to $\approx$-related families and Lemma~\ref{gm:lem:nf}(2),
\[
 \tau^a\cdot\omega_D(\chi\otimes e_a+y)_\theta\approx\tau^a\cdot z_{D,\theta}=(\tau^0)^{-1}\bigl(\tau^0\tau^a\cdot z_{D,\theta}\bigr)\approx(\tau^0)^{-1}\tau^k\cdot z_{D,\theta}=(\tau^0)^{-1}A_{D,\theta}\,\tau^k\cdot z'_{D,\theta}
\]
\[
 \approx(\tau^0)^{-1}A_{D,\theta}\tau^0\cdot z'_{D,\theta}=\Delta_D(r\,\mathfrak n(\chi\otimes e_a))_\theta\cdot\omega_D(y)_\theta\approx\omega_D\bigl((\mathsf e_r\chi)\otimes e_a+y\bigr)_\theta .\qedhere
\]
\end{proof}

\begin{lemma}[Letter transfer]\label{gm:lem:lettrans}
Let $X$ satisfy (P) and (Fx), $\iota$ a set, $a,b\ne0$ distinct, $\chi\in\Z[K^\iota]$, $y\in\mathcal V_\iota$ with $y(t)_a=0$ for all $t$, $s\in K^\iota$, and $d_{D,\theta}=\delta_{a,e_b,D}(s(\theta))$. Then
\[
 \bigl(d_{D,\theta}^{\pm1}\cdot\omega_D(\chi\otimes e_a+y)_\theta\bigr)\approx\omega\bigl(\chi\otimes e_a\pm(\mathsf e_s\chi)\otimes e_b+y\bigr).
\]
\end{lemma}

\begin{proof}
\emph{The sign $+$.} Let $r(\theta)=s(\theta)$ and $\epsilon(\theta)=1$ if $s(\theta)\ne0$, and $r(\theta)=1$, $\epsilon(\theta)=0$ if $s(\theta)=0$; so $s=\epsilon r$. Let $g_\theta=\gamma_{a,e_b}$ if $s(\theta)\ne0$ and $g_\theta=1$ otherwise; then $d_{D,\theta}=(\tau^a_{D,r(\theta)})^{-1}g_\theta\tau^a_{D,r(\theta)}$.

For a vector $\iota$-word $\mathfrak u$ let $\mathfrak u^\epsilon$ be obtained by inserting after each letter $(u,t)$ the letter $(u_ae_b,\epsilon t)$. By Lemma~\ref{gm:lem:digit}(4),(1), $g_\theta\,\delta_{0,u,D}(t(\theta))=\delta_{0,u,D}(t(\theta))\,\delta_{0,u_ae_b,D}(\epsilon(\theta)t(\theta))\,g_\theta$ (both sides equal $\delta_{0,u,D}(t(\theta))$ if $\epsilon(\theta)=0$), and $g_\theta\cdot\zeta\langle e_0\rangle=\zeta\langle e_0\rangle$; so
\[
 g_\theta\cdot\omega_D(\mathfrak u)_\theta=\omega_D(\mathfrak u^\epsilon)_\theta,\qquad [\mathfrak u^\epsilon]=[\mathfrak u]+\epsilon\ast\pi_{ab}([\mathfrak u]).
\]
Let $x'=(\mathsf e_r\chi)\otimes e_a+y$; then $\pi_{ab}(x')=(\mathsf e_r\chi)\otimes e_b$ and
\[
 \epsilon\ast\pi_{ab}(x')=(\mathsf e_\epsilon\mathsf e_r\chi)\otimes e_b=(\mathsf e_s\chi)\otimes e_b.
\]
Put $y'=y+(\mathsf e_s\chi)\otimes e_b$; $y'(t)_a=0$. By Lemma~\ref{gm:lem:tortrans} for $r$, Lemma~\ref{gm:lem:nf}(1), and Lemma~\ref{gm:lem:tortrans} for $y'$ and $r^{-1}$ (with $(\tau^a_{D,r})^{-1}=\tau^a_{D,r^{-1}}$),
\[
 d_{D,\theta}\cdot\omega_D(\chi\otimes e_a+y)_\theta\approx(\tau^a_{D,r(\theta)})^{-1}g_\theta\cdot\omega_D(x')_\theta=(\tau^a_{D,r(\theta)})^{-1}\cdot\omega_D(\mathfrak n(x')^\epsilon)_\theta
\]
\[
 \approx(\tau^a_{D,r(\theta)})^{-1}\cdot\omega_D\bigl((\mathsf e_r\chi)\otimes e_a+y'\bigr)_\theta\approx\omega_D(\chi\otimes e_a+y')_\theta .
\]
\emph{The sign $-$.} Apply the sign $+$ to $y''=y-(\mathsf e_s\chi)\otimes e_b$, which has $y''(t)_a=0$: $d_{D,\theta}\cdot\omega_D(\chi\otimes e_a+y'')_\theta\approx\omega_D(\chi\otimes e_a+y)_\theta$. Apply $d_{D,\theta}^{-1}$.
\end{proof}

\begin{lemma}[One step]\label{gm:lem:onestep}
Let $X$ satisfy (R), $i\le m$, $a,b\ne0$ distinct, $\iota$ a set and $s,t\in K^\iota$ with $s(\theta)+t(\theta)\ne0$ for all $\theta\in\iota$. Put $\delta_{D}(t')=\delta_{a,e_b,D}(t')$ and
\[
 g_{D,\theta}=\delta_D(t(\theta))^{-1}\,\delta_D(s(\theta)+t(\theta))\,\delta_D(s(\theta))^{-1}\qquad(\theta\in\iota).
\]
Then $(g_{D,\theta}\cdot\zeta Q^{ab}_i(0))\approx(\zeta Q^{ab}_i(0))$.
\end{lemma}

\begin{proof}
On $\iota'=\{\theta:s(\theta)t(\theta)=0\}$, $g_{D,\theta}=1$ by Lemma~\ref{gm:lem:digit}(1) and $\delta_D(0)=1$. Let $\theta\in\iota''=\iota\smallsetminus\iota'$, $r=s(\theta)+t(\theta)$, $\sigma=s(\theta)/r$, $\varsigma=t(\theta)/r$; then $(\sigma,\varsigma)\in\iota_1$.

Write $Q(q)=Q^{ab}_i(q)$ and $\tau_{t'}=\tau^a_{D,t'}$. $Q(0)=\langle p^ie_a\rangle+\langle p^{i+1}e_b\rangle$ satisfies the hypothesis of Lemma~\ref{gm:lem:digit}(3), and $\gamma_{a,qe_b}Q(0)=Q(q)$, as $\gamma_{a,qe_b}(p^ie_a)=p^i(e_a+qe_b)$ and $\gamma_{a,qe_b}(e_b)=e_b$. With Lemma~\ref{gm:lem:digit}(1) ($\delta_D(t')^{-1}=\delta_{a,-e_b,D}(t')$),
\[
 \delta_D(t')\cdot\zeta Q(0)=\tau_{t'}^{-1}\cdot\zeta Q(1),\qquad \delta_D(t')^{-1}\cdot\zeta Q(0)=\tau_{t'}^{-1}\cdot\zeta Q(-1)\qquad(t'\ne0).
\]
Using $\delta_D(r)=\tau_r^{-1}\gamma_{a,e_b}\tau_r$ and $\tau_r\tau_{s(\theta)}^{-1}=\tau_\sigma^{-1}$, $\tau_r^{-1}\tau_\varsigma^{-1}=\tau_{t(\theta)}^{-1}$ (Lemma~\ref{rp:lem:torus}(1)),
\[
 g_{D,\theta}\cdot\zeta Q(0)=\delta_D(t(\theta))^{-1}\tau_r^{-1}\cdot\bigl(\gamma_{a,e_b}\tau_\sigma^{-1}\cdot\zeta Q(-1)\bigr),\qquad \zeta Q(0)=\delta_D(t(\theta))^{-1}\tau_r^{-1}\cdot\bigl(\tau_\varsigma^{-1}\cdot\zeta Q(1)\bigr).
\]
By (R), reindexed along $\theta\mapsto(\sigma,\varsigma)$, the bracketed families are $\approx$-related on $\iota''$; apply the automorphisms $\delta_D(t(\theta))^{-1}\tau_r^{-1}$. The constants for $\iota'$ and $\iota''$ combine.
\end{proof}

\begin{lemma}[Associativity]\label{gm:lem:assoc}
Let $n,n'$ be opposite points of a filtered space and $u,P$ points split by $(n,n')$. Then $u\boxplus(P\boxplus n)=(u\boxplus P)\boxplus n$.
\end{lemma}

\begin{proof}
Put
\[
 Q=P\boxplus n,\qquad U=u\boxplus Q,\qquad V=(u\boxplus P)\boxplus n.
\]
By Lemma~\ref{gm:lem:split}(3), $Q$, $u\boxplus P$ and $V$ are split, $\langle n,\cdot\rangle$ is additive on split points, and by Lemma~\ref{gm:lem:split}(2) $\langle u,n\rangle+\langle u,n'\rangle=0$. By Lemma~\ref{gm:lem:split}(4), $Q\boxplus n'=P$, so Lemma~\ref{rp:lem:inner}(3) gives
\[
 \langle u,P\rangle=\langle u,Q\boxplus n'\rangle\ge\langle u,Q\rangle+\langle u,n'\rangle=\langle u,Q\rangle-\langle u,n\rangle .
\]
By Lemma~\ref{rp:lem:inner}(3) and additivity of $\langle n,\cdot\rangle$,
\[
 \begin{aligned}\|U\|^2-\|V\|^2&=\bigl(\|u\|^2+\|Q\|^2+2\langle u,Q\rangle\bigr)-\bigl(\|u\boxplus P\|^2+\|n\|^2+2\langle n,u\rangle+2\langle n,P\rangle\bigr)\\&=2\bigl(\langle u,Q\rangle-\langle u,P\rangle-\langle u,n\rangle\bigr)\le0,\end{aligned}
\]
as $\|Q\|^2=\|P\|^2+\|n\|^2+2\langle P,n\rangle$ and $\|u\boxplus P\|^2=\|u\|^2+\|P\|^2+2\langle u,P\rangle$. By superadditivity (Lemma~\ref{rp:lem:inner}(1),(3)),
\[
 \begin{gathered}\langle V,U\rangle\ge\langle V,u\rangle+\langle V,P\rangle+\langle V,n\rangle,\\ \langle V,u\rangle\ge\|u\|^2+\langle u,P\rangle+\langle u,n\rangle,\qquad \langle V,P\rangle\ge\langle P,u\rangle+\|P\|^2+\langle P,n\rangle,\end{gathered}
\]
and $\langle V,n\rangle=\langle n,u\rangle+\langle n,P\rangle+\|n\|^2$; the sum of the right sides is $\|V\|^2$. Hence $\operatorname{dist}(U,V)^2=\|U\|^2+\|V\|^2-2\langle U,V\rangle\le\allowbreak2\|V\|^2-2\|V\|^2=0$, so $U=V$.
\end{proof}

\begin{lemma}[Cancellation of coordinates]\label{gm:lem:cancelL}
Let $L\subset\N$ be finite, $j_l\le m+1$ for $l\in L$, $N_L=\sum_{l\in L}L_{j_l}(e_l)$, $c\ge0$, and $x,y$ points of $\Omega$ split over $\mathcal N_l(1)$ for every $l\in L$. If $x\boxplus\zeta N_L$ and $y\boxplus\zeta N_L$ are $c$-close, then $x,y$ are $c$-close.
\end{lemma}

\begin{proof}
Induction on $|L|$; for $L=\varnothing$, $\zeta N_L=\zeta(0)=0$ and $x\boxplus0=x$ (Lemma~\ref{rp:lem:inner}(2)). Let $l\in L$, $L'=L\smallsetminus\{l\}$. Since $N_{L'}$ and $L_{j_l}(e_l)$ are supported on disjoint sets of coordinates, $N_{L'}\cap L_{j_l}(e_l)=0$, and $\zeta N_L=\zeta N_{L'}\boxplus\zeta L_{j_l}(e_l)$ (Lemma~\ref{gm:lem:datum}(1)).

By (G5) for $g=1$, $l$ and $j=j_l$ there are $\psi:\Omega\to\Omega'$ and $o$ such that $n=\psi_*\zeta L_{j_l}(e_l)$ and $o$ are opposite and $\psi_*\zeta N$ is split by $(n,o)$ for $N\in\mathcal N_l(1)$. As $N_{L'}\in\mathcal N_l(1)$, $P=\psi_*\zeta N_{L'}$ is split, and so are $u=\psi_*x$ and $u'=\psi_*y$. By Lemma~\ref{rp:lem:inner}(6) and Lemma~\ref{gm:lem:assoc},
\[
 \psi_*(x\boxplus\zeta N_L)=u\boxplus(P\boxplus n)=(u\boxplus P)\boxplus n,
\]
and likewise for $y$. These points are $c$-close, and $u\boxplus P$, $u'\boxplus P$ are split (Lemma~\ref{gm:lem:split}(3)); by Lemma~\ref{gm:lem:split}(5) they are $c$-close, and by Lemma~\ref{gm:lem:close}(3) $x\boxplus\zeta N_{L'}$, $y\boxplus\zeta N_{L'}$ are $c$-close. Apply the induction hypothesis.
\end{proof}

\begin{lemma}[Generators]\label{gm:lem:Igen}
Let $\iota$ be a set, $A=K^\iota$, $n\ge1$, and $\varepsilon(s,t)=\mathsf e_s+\mathsf e_t-\mathsf e_{s+t}$ for $s,t\in A$. Then $I_A^n$ is the additive subgroup of $\Z[A]$ generated by the products $\varepsilon(s_1,t_1)\cdots\varepsilon(s_n,t_n)$ with $s_j(\theta)+t_j(\theta)\ne0$ for all $j$ and $\theta\in\iota$.
\end{lemma}

\begin{proof}
Call $(s,t)$ \emph{regular} if $s+t$ has no zero, and let $E$ be the additive subgroup generated by the $\varepsilon(s,t)$ with regular $(s,t)$. Since $\mathsf e_r\varepsilon(s,t)=\varepsilon(rs,rt)$, $I_A$ is the additive subgroup generated by all $\varepsilon(s,t)$. For $s,t,v\in A$, both sides of
\[
 \varepsilon(s,t)=\varepsilon(t,v)+\varepsilon(s,t+v)-\varepsilon(s+t,v)
\]
equal $\mathsf e_s+\mathsf e_t-\mathsf e_{s+t}$ after expansion. As $K$ is infinite, there is $v\in A$ with $v(\theta)\notin\{-t(\theta),-s(\theta)-t(\theta)\}$ for all $\theta$; then $(t,v)$, $(s,t+v)$, $(s+t,v)$ are regular, so $\varepsilon(s,t)\in E$ and $I_A=E$. Finally $I_A^n$ is additively generated by products $a_1\cdots a_n$ with $a_j\in I_A=E$; expand.
\end{proof}

\begin{theorem}[Word congruence]\label{gm:thm:wcong}
If $X$ has the word properties, then $X$ has the word congruence property.
\end{theorem}

\begin{proof}
Let $\iota$ be a set. For finitely generated $N\subseteq H_0(1)$ and $x\in\mathcal V_\iota$ write $\mathrm{Fx}_N(x)$ if $(\omega_D(x)_\theta\boxplus\zeta N)\approx(\zeta\langle e_0\rangle\boxplus\zeta N)$. Let $\ell_i=i+2$ for $i\le m$, $\ell_{m+1}=1$, and
\[
 N_*=\sum_{l=2}^{m+2}L_{m+3-l}(e_l)=\sum_{l=2}^{m+2}\langle p^{l-2}e_l\rangle\subseteq H_0(1).
\]

\emph{Step 1: calculus.} $\mathrm{Fx}_N(0)$ holds by Lemma~\ref{gm:lem:nf}(3). If $\mathrm{Fx}_N(x)$, then $(\omega_D(y+x)_\theta\boxplus\zeta N)\approx(\omega_D(y)_\theta\boxplus\zeta N)$ for every $y$: by Lemma~\ref{gm:lem:nf}(2),(3), the closeness rule before Lemma~\ref{gm:lem:flat} and Lemma~\ref{rp:lem:inner}(6) for $\Delta=\Delta_D(y)_\theta$,
\[
 \omega_D(y+x)_\theta\boxplus\zeta N\approx\Delta\cdot\bigl(\omega_D(x)_\theta\boxplus\zeta N\bigr)\approx\Delta\cdot\bigl(\zeta\langle e_0\rangle\boxplus\zeta N\bigr)=\omega_D(y)_\theta\boxplus\zeta N .
\]
Hence $\mathrm{Fx}_N(x)$ and $\mathrm{Fx}_N(y)$ give $\mathrm{Fx}_N(y+x)$, and $\mathrm{Fx}_N(x)$ gives $\mathrm{Fx}_N(-x)$ (take $y=-x$ and use $\mathrm{Fx}_N(0)$).

\emph{Step 2: start.} Let $1=\mathsf e_{\mathbf 1}\in\Z[K^\iota]$ be the unit ($\mathbf 1$ the constant function $1$). The word $\mathfrak n(1\otimes e_2)$ is the single letter $(e_2,1)$, and $\tau^0_{D,1}=1$, so $\omega_D(1\otimes e_2)_\theta=\gamma_{0,e_2}\cdot\zeta\langle e_0\rangle=\zeta\langle e_0+e_2\rangle$ by (G4). For $v$ with $v_0=1$, $\langle v\rangle\cap N_*=0$, so by Lemma~\ref{gm:lem:datum}(1) and $e_2\in N_*$,
\[
 \zeta\langle e_0+e_2\rangle\boxplus\zeta N_*=\zeta(\langle e_0+e_2\rangle+N_*)=\zeta(\langle e_0\rangle+N_*)=\zeta\langle e_0\rangle\boxplus\zeta N_* .
\]
So $\mathrm{Fx}_{N_*}(1\otimes e_{\ell_0})$.

\emph{Step 3: one step.} Let $a,b\ne0$ be distinct, $s,t\in K^\iota$ with $s+t$ without zero, $g_{D,\theta}$ as in Lemma~\ref{gm:lem:onestep}, $N\subseteq H_0(1)$ finitely generated with $(g_{D,\theta}\cdot\zeta N)\approx(\zeta N)$, and $\chi\in\Z[K^\iota]$ with $\mathrm{Fx}_N(\chi\otimes e_a)$. We show $\mathrm{Fx}_N((\chi\varepsilon(s,t))\otimes e_b)$.

By Lemma~\ref{gm:lem:lettrans} with the signs $-,+,-$ and $s$, $s+t$, $t$ in turn (each time the vector added has vanishing coordinate $a$),
\[
 \begin{aligned}\bigl(g_{D,\theta}\cdot\omega_D(\chi\otimes e_a)_\theta\bigr)&\approx\omega\bigl(\chi\otimes e_a+(-\mathsf e_s+\mathsf e_{s+t}-\mathsf e_t)\chi\otimes e_b\bigr)\\&=\omega\bigl(\chi\otimes e_a-(\chi\varepsilon(s,t))\otimes e_b\bigr).\end{aligned}
\]
By Lemma~\ref{gm:lem:digit}(3), $g_{D,\theta}\cdot\zeta\langle e_0\rangle=\zeta\langle e_0\rangle$ ($\langle e_0\rangle\subseteq H_a(1)$). With the closeness rule and Lemma~\ref{rp:lem:inner}(6), writing $x_1=\chi\otimes e_a-(\chi\varepsilon(s,t))\otimes e_b$,
\[
 \begin{aligned}\omega_D(x_1)_\theta\boxplus\zeta N&\approx g_{D,\theta}\cdot\omega_D(\chi\otimes e_a)_\theta\boxplus g_{D,\theta}\cdot\zeta N=g_{D,\theta}\cdot\bigl(\omega_D(\chi\otimes e_a)_\theta\boxplus\zeta N\bigr)\\&\approx g_{D,\theta}\cdot\bigl(\zeta\langle e_0\rangle\boxplus\zeta N\bigr)\approx\zeta\langle e_0\rangle\boxplus\zeta N .\end{aligned}
\]
So $\mathrm{Fx}_N(x_1)$, and by Step~1, $\mathrm{Fx}_N(\chi\otimes e_a-x_1)$, i.e.\ $\mathrm{Fx}_N((\chi\varepsilon(s,t))\otimes e_b)$.

\emph{Step 4: the relation for $N_*$.} Let $i\le m$, $a=\ell_i$, $b=\ell_{i+1}$; then $a,b\ne0$ are distinct, and $N_*=Q^{ab}_i(0)+N'$ with $N'=\sum_{l\ne a,b}\langle p^{l-2}e_l\rangle$ (sum over $2\le l\le m+2$), since $Q^{ab}_i(0)=\langle p^ie_{i+2}\rangle+\langle p^{i+1}e_{i+3}\rangle$ for $i<m$ and $Q^{ab}_m(0)=\langle p^me_{m+2}\rangle$ ($p^{m+1}=0$).

The two summands are supported on disjoint sets of coordinates, so $\zeta N_*=\zeta Q^{ab}_i(0)\boxplus\zeta N'$, and $g_{D,\theta}\cdot\zeta N'=\zeta N'$ by Lemma~\ref{gm:lem:digit}(3) ($N'\subseteq H_a(1)$). By Lemma~\ref{gm:lem:onestep} and the closeness rule, $(g_{D,\theta}\cdot\zeta N_*)\approx(\zeta N_*)$ for all $s,t$ as in Step~3.

\emph{Step 5: induction.} Let $s_j,t_j\in K^\iota$ ($0\le j\le m$) with $s_j+t_j$ without zero, and $\Pi_i=\prod_{j<i}\varepsilon(s_j,t_j)$. We show $\mathrm{Fx}_{N_*}(\Pi_i\otimes e_{\ell_i})$ for $0\le i\le m+1$ by induction on $i$. For $i=0$, $\Pi_0=1$ and $\ell_0=2$; this is Step~2. Let $i\le m$ and $\mathrm{Fx}_{N_*}(\Pi_i\otimes e_{\ell_i})$.

Put $a=\ell_i$, $b=\ell_{i+1}$, $s=s_i$, $t=t_i$; then $a,b\ne0$ are distinct, $s+t$ has no zero, and $(g_{D,\theta}\cdot\zeta N_*)\approx(\zeta N_*)$ by Step~4. Step~3 with $N=N_*$ and $\chi=\Pi_i$ gives
\[
 \mathrm{Fx}_{N_*}\bigl((\Pi_i\varepsilon(s_i,t_i))\otimes e_{\ell_{i+1}}\bigr)=\mathrm{Fx}_{N_*}(\Pi_{i+1}\otimes e_{\ell_{i+1}}).
\]
For $i=m+1$, as $\ell_{m+1}=1$: $\mathrm{Fx}_{N_*}(\Pi_{m+1}\otimes e_1)$.

\emph{Step 6: cancellation.} Let $\chi\in\Z[K^\iota]$ with $\mathrm{Fx}_{N_*}(\chi\otimes e_1)$: there are $c,D_0$ with $\omega_D(\chi\otimes e_1)_\theta\boxplus\zeta N_*$ and $\zeta\langle e_0\rangle\boxplus\zeta N_*$ $cp^{-D}$-close for $D\ge D_0$. By Lemma~\ref{gm:lem:nf}(4) and Lemma~\ref{gm:lem:over}(1), $\omega_D(\chi\otimes e_1)_\theta$ and $\zeta\langle e_0\rangle$ are split over $\mathcal N_l(1)$ for $2\le l\le m+2$.

Lemma~\ref{gm:lem:cancelL} with $L=\{2,\dots,m+2\}$ and $j_l=m+3-l$ gives $\mathrm{Fx}_0(\chi\otimes e_1)$, i.e.\ $\omega(\chi\otimes e_1)\approx(\zeta\langle e_0\rangle)$, as $\zeta(0)=0$.

\emph{Step 7: conclusion.} By Steps~5, 6 and~1, $\mathrm{Fx}_0(\varphi\otimes e_1)$ for every $\varphi$ in the additive subgroup generated by the products $\Pi_{m+1}$, which is $I_{K^\iota}^{m+1}$ by Lemma~\ref{gm:lem:Igen} ($K=\overline\F_p$ is infinite).

Let $\mathfrak w,\mathfrak w'$ be $\iota$-words with $\chi(\mathfrak w)-\chi(\mathfrak w')\in I_{K^\iota}^{m+1}$. By Step~1 for $N=0$ with $x=(\chi(\mathfrak w)-\chi(\mathfrak w'))\otimes e_1$ and $y=\chi(\mathfrak w')\otimes e_1$, and by Lemma~\ref{gm:lem:nf}(1),
\[
 \omega(\mathfrak w)\approx\omega(\chi(\mathfrak w)\otimes e_1)\approx\omega(\chi(\mathfrak w')\otimes e_1)\approx\omega(\mathfrak w').
\]
Enlarging the constant to an integer gives the assertion of Definition~\ref{gm:def:wcong}.
\end{proof}

\subsection{The projective-line identities and the one-step relation}\label{gm:sss:proj}
We derive the one-step relation (R) of Definition~\ref{gm:def:wordprops} and the fixation of the module points $\zeta Q^{ab}_i(q)$ along $e_a$ from the projective-line identities (G6) and three properties of the projective interpolation (Definition~\ref{gm:def:interpprops}). At level $0$ (Proposition~\ref{gm:prop:level0}), (G6) and an involution of $\{0,1,\infty\}$ turn the interpolation along $\mathsf N_a$ of $\zeta Q^{ab}_0(1)$ into a family exchanged by $\gamma_{a,e_b}$; the torus interpolation (J3) compares it with the torus elements.

The levels $i\ge1$ follow by a shear in two fresh coordinates $c,d$ and two cancellations (Proposition~\ref{gm:prop:fixall}, Theorem~\ref{gm:thm:R}). The fixation calculus is Lemma~\ref{gm:lem:fixcalc}. We use the notation of \S\S\ref{gm:sss:fcalc}, \ref{gm:sss:words}, $x\preceq_cy$ of \S\ref{cm:sss:frobproof} ($x_{\ge a}\subseteq y_{\ge a-c}$ for all $a$) and Lemma~\ref{cm:lem:boxorder}, which holds in every filtered space.

For a complete torus datum $\mathsf N=(n^+,n^-,C)$ on a filtered space over $K$, $C$ is a cell system over $(\R,\mathcal B(\R),\operatorname{law}(n^+))$; a point $y$ is \emph{$(c,D)$-fixed along $\mathsf N$} if $T^C_\varphi$ moves $y$ into $y$ within $cp^{-D}$ for every simple $p^{-D}$-periodic $\varphi:\R\to K$. For $\mathsf N=\mathsf N_k$ this is $(c,D)$-fixation along $k$ (\S\ref{gm:sss:fcalc}), as $T^{C\circ h_k^{-1}}_\varphi=T_{\varphi\circ h_k}$.

\begin{definition}\label{gm:def:interpprops}
A filtered space $\mathcal M$ over $K$ has the \emph{interpolation properties} if for all points $a,b,c,y$ of $\mathcal M$ and $s\in\mathbb P^1(K)$:
\begin{enumerate}
\item[(J1)] the limit $\mathcal I(a,b,c;s)$ exists;
\item[(J2)] if $(n,n',C)$ is a torus datum (Definition~\ref{rp:def:torus}) and $a,b,c$ are split by $(n,n')$, then $\mathcal I(a,b,c;s)$ is split by $(n,n')$ and $\mathcal I(a,b,c\boxplus n;s)=\mathcal I(a,b,c;s)\boxplus n$;
\item[(J3)] if $\mathsf N=(n^+,n^-,C)$ is a complete torus datum (its cells are determined by $n^\pm$, Lemma~\ref{gm:lem:cells}(3)) with $\operatorname{law}(n^+)(\{x\})=0$ for all $x\in\R$ and $\mathcal I(n^+,y,n^-;1)=y$, then for all $D\in\N$ and $t\in K^\times$, $y$ is $(1,D)$-fixed along $\mathsf N$, and $\mathcal I(n^+,y,n^-;t^{p^D})$ and $(\tau^{\mathsf N}_{D,t})^{-1}\cdot y$ are $3p^{-D}$-close.
\end{enumerate}
\end{definition}

Every filtered space over $K$ has the interpolation properties (Theorems~\ref{gm:thm:J12} and~\ref{gm:thm:J3} of \S\S\ref{gm:sss:sat}, \ref{gm:sss:torint}, whose proofs use \S\ref{ss:redp}, the interpolation on $\mathbb P^1$ of \S\ref{gm:sss:model}, Lemmas~\ref{gm:lem:close}, \ref{gm:lem:split}, \ref{gm:lem:cells}, \ref{gm:lem:fcalc}, \ref{c0:lem:lambda}, the points of functions of \S\ref{gm:sss:fcalc}, the monotone class argument of Lemma~\ref{gm:lem:fix}(3), the proof of Lemma~\ref{cm:lem:boxorder} (which uses only \S\ref{ss:redp}), and no Gaussian model); so the hypothesis on $\Omega$ in Propositions~\ref{gm:prop:level0}, \ref{gm:prop:fixall} and Theorems~\ref{gm:thm:R}, \ref{gm:thm:wordprops} below always holds.

\begin{lemma}[Interpolation calculus]\label{gm:lem:interpcalc}
Let $a,b,c$ be points of a filtered space $\mathcal M$ over $K$.
\begin{enumerate}
\item Let $g$ be an automorphism of $\mathcal M$ preserving normalized length and $s\in\mathbb P^1(K)$. If $\mathcal I(a,b,c;s)$ exists, so does $\mathcal I(g\cdot a,g\cdot b,g\cdot c;s)$, and it equals $g\cdot\mathcal I(a,b,c;s)$.
\item Let $s\in K$. If $\mathcal I(a,b,c;s)$ exists, so does $\mathcal I(b,a,c;1-s)$, and $\mathcal I(b,a,c;1-s)=\mathcal I(a,b,c;s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $g$ acts on every $\mathcal D(\iota)$ by lattice automorphisms commuting with the matrices over $K$ and preserving $\lambda$; so $g$ commutes with $S'\mapsto S'^{(n)}$, with multiplication by forms and with $\operatorname{ev}_s$, and maps $C^r_v(z)_n$, $A_n(\mathfrak d)$, $S_kA$, $B_n(\mathfrak d,d)$ to the same objects for $g\cdot z$; it preserves least upper bounds of increasing sequences.

Hence $g\cdot I^\sharp(\mathfrak d;s)=I^\sharp(N,g\cdot z,r;s)$. Moreover $g\cdot\varrho_r(y)=\varrho_r(g\cdot y)$ and $g\cdot(\vartheta\cdot y)=\vartheta\cdot(g\cdot y)$ by ($\Phi$1), ($\Phi$5), so $g\cdot u^{[D]}=(g\cdot u)^{[D]}$, and $g$ is an isometry.

(2) Let $\sigma$ be the substitution $\sigma(f)(X,Y)=f(Y-X,Y)$ on $S_n$, a matrix over $\F_p$ with inverse $\sigma$, acting coefficientwise on $P_n$; then $\sigma(S'^{(n)})=S'^{(n)}$ (Lemma~\ref{rp:lem:linalg}(2)), $\sigma(hf)=\sigma(h)\sigma(f)$, and
\[
 \sigma(l_v)=-l_{1-v}\ (v\in K),\qquad \sigma(l_\infty)=l_\infty,\qquad \operatorname{ev}_{(s:1)}\sigma(f)=\operatorname{ev}_{(1-s:1)}f .
\]
So $\sigma C^r_v(z)_n=C^r_{1-v}(z)_n$ ($1-\infty=\infty$), $\sigma(\pi_N)=\pm\pi_N$ for $N=\{0,1,\infty\}$, $\sigma(S_kA)=S_k\sigma(A)$, and $\sigma B_n(\mathfrak d,d)=B_n(\mathfrak d',d)$, where $\mathfrak d'$ has the points $z'_0=z_1$, $z'_1=z_0$, $z'_\infty=z_\infty$. Hence $I^\sharp(\mathfrak d';s)=I^\sharp(\mathfrak d;1-s)$. As $\operatorname{Fr}^{-D}(1-s)=1-\operatorname{Fr}^{-D}(s)$, the sequences defining $\mathcal I(b,a,c;1-s)$ and $\mathcal I(a,b,c;s)$ coincide.
\end{proof}

For $l\in\N$ and $u\in R_m^\times$ let $d_l(u)\in\Gamma_m$ be the diagonal element with $d_l(u)e_l=ue_l$ and $d_l(u)e_{l'}=e_{l'}$ ($l'\ne l$). For finite $S\subset\N$ recall $V_S$, $H_S$ (\S\ref{gm:sss:fcalc}); by Lemma~\ref{gm:lem:grtori}(1), $\mathsf N_{\mathbb 1_S}=(\zeta V_S,\zeta H_S,E\mapsto C(h_{\mathbb 1_S}^{-1}E))$. For $a\in\N$ let $\pi_a\in\operatorname{End}(V_m)$, $\pi_a(v)=v-v_ae_a$.

\begin{lemma}[Fixation calculus]\label{gm:lem:fixcalc}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with coordinate cell system $C$, $k,k'\in\Z^{(\N)}$, $D\in\N$, $c,c'\ge0$ and $\delta=cp^{-D}$.
\begin{enumerate}
\item A point $y$ is $(c,D)$-fixed along $k$ if and only if $T_{\varphi\circ h_k}\cdot y\preceq_\delta y$ for every simple $p^{-D}$-periodic $\varphi:\R\to K$ without zero.
\item If $y$ is $(c,D)$-fixed and $z$ is $(c',D)$-fixed along $k$, then $y\boxplus z$ is $(c+c',D)$-fixed along $k$.
\item Let $S\subset\N$ be finite and $N$ admissible with $N=(N\cap V_S)+(N\cap H_S)$. Then $\zeta N$ is split by $(\zeta V_S,\zeta H_S)$, hence $(0,D)$-fixed along $\mathbb 1_S$. Every point $\mathcal P(u)$ of the coordinate cell system, among them $\zeta\langle e_l\rangle$, $\zeta H_l(1)$, $\zeta V_S$, $\zeta H_S$, is split by $(\mathcal P(h_k),\mathcal P(-h_k))$, hence $(0,D)$-fixed along $k$.
\item If $g\in\Gamma_m$, $g(V^k_e)=V^{k'}_e$ for all $e\in\Z$, and $y$ is $(c,D)$-fixed along $k$, then $g\cdot y$ is $(c,D)$-fixed along $k'$.
\item Let $l\in\N$ with $k_l=0$, $j'\le j\le m+1$, $x_0$ a point split over $\mathcal N_l(1)$ and $x=x_0\boxplus\zeta L_{j'}(e_l)$. If $x\boxplus\zeta L_j(e_l)$ is $(c,D)$-fixed along $k$, so is $x$.
\item Let $B$ be finitely generated and $a\in\N$. If $\zeta B$ is $(c,D)$-fixed along $k$, then $\zeta(\pi_aB)$ and $\zeta(B\cap H_a(1))$ are $(c,D)$-fixed along $k-k_ae_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $\varphi$ without zero, $T=T_{\varphi\circ h_k}$ is a definable automorphism, and $T(y_{\ge a})\subseteq y_{\ge a-\delta}$ says $T\cdot y\preceq_\delta y$. Let $\varphi$ be simple and $p^{-D}$-periodic; as $K$ is infinite and $\varphi$ has finite image, there is $e\in K$ with $\varphi+e$ without zero. Then $T_{\varphi\circ h_k}S\subseteq T_{(\varphi+e)\circ h_k}S+eS$ for $S\in\mathfrak L$ (Lemma~\ref{gm:lem:fcalc}(2)), and $ey_{\ge a}\subseteq y_{\ge a}$.

(2) For $\varphi$ as in (1) and $T=T_{\varphi\circ h_k}$, Lemma~\ref{cm:lem:boxorder}(2),(1) give $T\cdot(y\boxplus z)=T\cdot y\boxplus T\cdot z\preceq_{(c+c')p^{-D}}y\boxplus z$.

(3) $\zeta V_S$ and $\zeta H_S$ are opposite (Lemma~\ref{gm:lem:datum}(1)). If $N=F$ is finitely generated, $F=F_1\oplus F_2$ with $F_1=F\cap V_S$, $F_2=F\cap H_S$, and by (G2)
\[
 \langle\zeta F,\zeta V_S\rangle+\langle\zeta F,\zeta H_S\rangle=\kappa\,\ell(F_1)-\kappa\bigl(\ell(F)-\ell(F_2)\bigr)=0 .
\]
If $N=C$ is cofinite, $C=C_1\oplus C_2$ with $C_1=C\cap V_S$, $C_2=C\cap H_S$, $C+H_S=C_1\oplus H_S$, and
\[
 \langle\zeta C,\zeta V_S\rangle+\langle\zeta C,\zeta H_S\rangle=-\kappa\bigl(\ell(V_S)-\ell(C_1)\bigr)+\kappa\,\ell(V_m,C_1\oplus H_S)=0 .
\]
By Lemma~\ref{gm:lem:split}(2), $\zeta N$ is split, and Lemma~\ref{gm:lem:fix}(1) applies to $\mathcal P(\pm h_{\mathbb 1_S})=(\zeta V_S,\zeta H_S)$. For $\mathcal P(u)$: every step $A'=C(\{u\ge a\})$ satisfies $A'=(A'\cap C(h_k^{-1}E))+(A'\cap C(h_k^{-1}(\R\smallsetminus E)))$, as $C$ is a cell system; apply Lemma~\ref{gm:lem:cells}(1) to $\mathsf N_k$ and Lemma~\ref{gm:lem:fix}(1).

The listed points are $\mathcal P(h_{e_l})$, $\mathcal P(-h_{e_l})$, $\mathcal P(\pm h_{\mathbb 1_S})$.

(4) By Lemma~\ref{gm:lem:grtori}(2), $T_{\varphi\circ h_{k'}}g(S)=g(T_{\varphi\circ h_k}S)$ for $S\in\mathfrak L$, so
\[
 T_{\varphi\circ h_{k'}}(g\,y_{\ge a})\subseteq g(y_{\ge a-\delta}),\qquad (g\cdot y)_{\ge a}=g(y_{\ge a}).
\]

(5) By (G5) for $g=1$, $l$ and $j$ there are $\psi:\Omega\to\Omega'$ and $o$ such that $n=\psi_*\zeta L_j(e_l)$ and $o$ are opposite and $\psi_*\zeta N$ is split by $(n,o)$ for $N\in\mathcal N_l(1)$ and $N=L_{j'}(e_l)$. Let $\varphi$ be as in (1), $T=T_{\varphi\circ h_k}$ and $T'=\psi_\#T=T^{\psi\circ C\circ h_k^{-1}}_\varphi$ (Lemma~\ref{gm:lem:fcalc}(4)).

By the formula for $\mathcal P(h_k)$ in the proof of Lemma~\ref{gm:lem:grtori}(2), $\mathcal P(\pm h_k)$ is obtained by $\boxplus$ and $t\cdot$ from points $\zeta V_{S'}$ and $\zeta H_{S'}$ with $l\notin S'$; these modules lie in $\mathcal N_l(1)$.

By Lemma~\ref{gm:lem:split}(3) and Lemma~\ref{rp:lem:inner}(6), the points of the torus datum $\psi_*\mathsf N_k$ are split by $(n,o)$; by Lemma~\ref{gm:lem:commute}(1), $n,o$ are split by $\psi_*\mathsf N_k$, and by the proof of Lemma~\ref{gm:lem:fix}(1), $T'\cdot n\preceq_0n$ and $T'\cdot o\preceq_0o$.

Also $u=\psi_*x=\psi_*x_0\boxplus\psi_*\zeta L_{j'}(e_l)$ is split by $(n,o)$ (Definition~\ref{gm:def:over}, Lemma~\ref{gm:lem:split}(3)), and $\psi_*(x\boxplus\zeta L_j(e_l))=u\boxplus n$. Since $\psi$ is monotone, $T'\cdot(u\boxplus n)=\psi_*(T\cdot(x\boxplus\zeta L_j(e_l)))\preceq_\delta u\boxplus n$. By Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{cm:lem:boxorder},
\[
 \psi_*(T\cdot x)=T'\cdot u=T'\cdot\bigl((u\boxplus n)\boxplus o\bigr)=T'\cdot(u\boxplus n)\boxplus T'\cdot o\preceq_\delta(u\boxplus n)\boxplus o=u=\psi_*x .
\]
As $\psi$ preserves intersections and $\lambda$, $\psi(S)\subseteq\psi(S')$ implies $S\subseteq S'$ ($\lambda(S\cap S')=\lambda(S)$ and Lemma~\ref{c0:lem:lambda}(3)); so $T\cdot x\preceq_\delta x$, and (1) applies.

(6) Let $A=\langle e_a\rangle$, $B_1=\pi_aB=(B+A)\cap H_a(1)$ and $B'=B\cap A$; $B'=L_{j'}(e_a)$ for some $j'\le m+1$, as the submodules of $A\cong R_m$ are the $p^iA$. Then $B_1+B'+A=B+A$ and $(B_1+B')\cap A=B'$ (modular law, $B'\subseteq A$, $B_1\cap A=0$), and $B_1\cap B'=0$. By (G1) and Lemma~\ref{gm:lem:datum}(1),
\[
 Y:=\zeta B\boxplus\zeta A=\zeta(B+A)\boxplus\zeta B'=\zeta(B_1+B')\boxplus\zeta A=(\zeta B_1\boxplus\zeta B')\boxplus\zeta A .
\]
By (3) and (2), $Y$ is $(c,D)$-fixed along $k$. The points $\zeta B_1,\zeta B',\zeta A$ are $(0,D)$-fixed along $e_a$ (Lemma~\ref{gm:lem:fix}(1)), hence along $-k_ae_a$ (Lemma~\ref{gm:lem:fix}(5), iterated $|k_a|$ times; trivial if $k_a=0$), and so is $Y$ by (2); by Lemma~\ref{gm:lem:fix}(5), $Y$ is $(c,D)$-fixed along $k'=k-k_ae_a$, and $k'_a=0$.

As $B_1\in\mathcal N_a(1)$, $\zeta B_1$ is split over $\mathcal N_a(1)$ (Lemma~\ref{gm:lem:over}(1)). By (5) with $l=a$, $x_0=\zeta B_1$, $j=m+1$ ($L_{m+1}(e_a)=A$), $\zeta B_1\boxplus\zeta B'$ is $(c,D)$-fixed along $k'$; by (5) with $j=j'$, $x_0=\zeta B_1$ and $L_0(e_a)=0$, so is $\zeta B_1$.

For $B_2=B\cap H$, $H=H_a(1)$, let $B_3=(B+H)\cap A=L_{j''}(e_a)$ ($j''\le m+1$, as for $B'$). By the modular law ($V_m=A\oplus H$, $B_2\subseteq H$), $B+H=H\oplus B_3=B_2+B_3+H$ and $(B_2+B_3)\cap H=B_2$; by (G1) and Lemma~\ref{gm:lem:datum}(1),
\[
 Y':=\zeta B\boxplus\zeta H=\zeta(B+H)\boxplus\zeta B_2=x\boxplus\zeta H,\qquad x:=\zeta(B_2+B_3)=\zeta B_2\boxplus\zeta B_3 .
\]
By (3), (2) and Lemma~\ref{gm:lem:fix}(1),(5), $Y'$ is $(c,D)$-fixed along $k$ and $(0,D)$-fixed along $-k_ae_a$ ($\zeta B_2$, $\zeta B_3$, $\zeta H$ are split by $\mathsf N_a$; Lemma~\ref{gm:lem:fix}(5) iterated $|k_a|$ times), hence $(c,D)$-fixed along $k'$. Let $\varphi$ be as in (1) and $T=T_{\varphi\circ h_{k'}}$.

The points $\zeta A,\zeta H$ are split by $\mathsf N_{k'}$ (3), so $T\cdot\zeta A\preceq_0\zeta A$ (proof of Lemma~\ref{gm:lem:fix}(1)); $x$ is split by $(\zeta H,\zeta A)$ by (3). By Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{cm:lem:boxorder},
\[
 T\cdot x=T\cdot\bigl((x\boxplus\zeta H)\boxplus\zeta A\bigr)=T\cdot Y'\boxplus T\cdot\zeta A\preceq_{cp^{-D}}Y'\boxplus\zeta A=x .
\]
By (1), $x=\zeta B_2\boxplus\zeta L_{j''}(e_a)$ is $(c,D)$-fixed along $k'$, and by (5) with $x_0=\zeta B_2$ ($B_2\in\mathcal N_a(1)$) and $j=j''$, so is $\zeta B_2$.
\end{proof}

\begin{proposition}[Level $0$]\label{gm:prop:level0}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ such that $\Omega$ has the interpolation properties, and let $a\ne b$ in $\N$. Then:
\begin{enumerate}
\item $\zeta Q^{ab}_0(q)$ is $(1,D)$-fixed along $e_a$ for all $D\in\N$ and $q\in R_m^\times$;
\item for $D\in\N$ and $\sigma,\varsigma\in K^\times$ with $\sigma+\varsigma=1$, the points $\gamma_{a,e_b}(\tau^a_{D,\sigma})^{-1}\cdot\zeta Q^{ab}_0(-1)$ and $(\tau^a_{D,\varsigma})^{-1}\cdot\zeta Q^{ab}_0(1)$ are $6p^{-D}$-close.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $Q(q)=Q^{ab}_0(q)=\langle e_a+qe_b\rangle+\langle pe_b\rangle$, $y=\zeta Q(1)$, $S=\{a,b\}$, $U=\zeta V_S$, and for $s\in\mathbb P^1(K)$
\[
 T(s)=\mathcal I\bigl(\zeta\langle e_a\rangle,y,\zeta H_a(1);s\bigr),\qquad \Pi(s)=\mathcal I\bigl(\zeta\langle e_a\rangle,y,\zeta\langle e_b\rangle;s\bigr),
\]
which exist by (J1). Fix $g\in\Gamma_m$ permuting the $e_l$ with $g_0=e_a$, $g_1=e_b$; then $R_mg_0+R_mg_1=V_S$, $M_g(q)=Q(q)$ and $g_0+g_1=e_a+e_b$.

\emph{Step 1: $\Pi=T\boxplus U$.} By (G1), as $H_a(1)+V_S=V_m$ and $H_a(1)\cap V_S=\langle e_b\rangle$,
\[
 \zeta H_a(1)\boxplus U=\zeta(V_m)\boxplus\zeta\langle e_b\rangle=\zeta\langle e_b\rangle .
\]
$U,\zeta H_S$ are the points of the torus datum $\mathsf N_{\mathbb 1_S}$, and $\zeta\langle e_a\rangle$, $y$, $\zeta H_a(1)$ are split by $(U,\zeta H_S)$ (Lemma~\ref{gm:lem:fixcalc}(3); $\langle e_a\rangle,Q(1)\subseteq V_S$, $H_a(1)=\langle e_b\rangle\oplus H_S$). By (J2), $T(s)$ is split by $(U,\zeta H_S)$ and $\Pi(s)=T(s)\boxplus U$ for all $s$.

\emph{Step 2: $T(1)=y$.} By the second identity of (G6) for $g$ and $s=1$, and Step~1,
\[
 T(1)\boxplus U=\Pi(1)=U\boxplus y=y\boxplus U .
\]
$T(1)$ and $y$ are split by $(U,\zeta H_S)$; by Lemma~\ref{gm:lem:split}(4),
\[
 T(1)=(T(1)\boxplus U)\boxplus\zeta H_S=(y\boxplus U)\boxplus\zeta H_S=y.
\]

\emph{Step 3: an involution.} Let $h=\gamma_{a,e_b}d_b(-1)$; so $he_a=e_a+e_b$, $he_b=-e_b$, $he_l=e_l$ otherwise, and
\[
 h\langle e_a\rangle=\langle e_a+e_b\rangle,\quad hQ(1)=\langle e_a\rangle+\langle pe_b\rangle=Q(0),\quad h\langle e_b\rangle=\langle e_b\rangle,\quad hV_S=V_S,\quad hH_S=H_S .
\]
For $s\in K$, by Lemma~\ref{gm:lem:interpcalc}(1), (G4), Lemma~\ref{gm:lem:interpcalc}(2) and the first identity of (G6) for $g$ at $1-s$,
\[
 h\cdot\Pi(s)=\mathcal I\bigl(\zeta\langle e_a+e_b\rangle,\zeta Q(0),\zeta\langle e_b\rangle;s\bigr)=\mathcal I\bigl(\zeta Q(0),\zeta\langle e_a+e_b\rangle,\zeta\langle e_b\rangle;1-s\bigr)=\Pi(1-s).
\]
As $h\cdot U=U$ and $h\cdot\zeta H_S=\zeta H_S$ (G4), and $h$ is an isometry, $h\cdot T(s)$ is split by $(U,\zeta H_S)$ (Lemma~\ref{gm:lem:split}(2),(6)), and by Lemma~\ref{rp:lem:inner}(6) and Step~1,
\[
 h\cdot T(s)\boxplus U=h\cdot\Pi(s)=\Pi(1-s)=T(1-s)\boxplus U.
\]
By Lemma~\ref{gm:lem:split}(4),
\begin{equation}\label{gm:eq:invol}
 h\cdot T(s)=T(1-s)\qquad(s\in K).
\end{equation}

\emph{Step 4: torus interpolation.} $\mathsf N_a=(\zeta\langle e_a\rangle,\zeta H_a(1),C_a)$ is complete (Lemma~\ref{gm:lem:fcalc}(3)), $\operatorname{law}(\zeta\langle e_a\rangle)=\mathcal N(0,(m+1)\kappa)$ has no atoms, and $T(1)=y$ by Step~2. By (J3), for $D\in\N$ and $t\in K^\times$: $y$ is $(1,D)$-fixed along $\mathsf N_a$, i.e.\ along $e_a$, and
\begin{equation}\label{gm:eq:torint}
 T(t^{p^D})\ \text{and}\ (\tau^a_{D,t})^{-1}\cdot y\ \text{are $3p^{-D}$-close.}
\end{equation}

(1) For $q\in R_m^\times$, $d_b(q)$ maps $\langle e_a\rangle$ and $H_a(1)$ onto themselves ($b\ne a$), and
\[
 d_b(q)Q(1)=\langle e_a+qe_b\rangle+\langle pqe_b\rangle=Q(q).
\]
By Lemma~\ref{gm:lem:fixcalc}(4) with $k=k'=e_a$ and (G4), $\zeta Q(q)=d_b(q)\cdot y$ is $(1,D)$-fixed along $e_a$.

(2) $d_b(-1)$ fixes $e_a$ and $H_a(1)$, so it commutes with $\tau^a_{D,\sigma}$ (Lemma~\ref{gm:lem:coord}(2)), and $d_b(-1)Q(1)=Q(-1)$; hence
\[
 \gamma_{a,e_b}(\tau^a_{D,\sigma})^{-1}\cdot\zeta Q(-1)=\gamma_{a,e_b}(\tau^a_{D,\sigma})^{-1}d_b(-1)\cdot y=h\cdot(\tau^a_{D,\sigma})^{-1}\cdot y .
\]
As $K$ has characteristic $p$, $\sigma^{p^D}+\varsigma^{p^D}=(\sigma+\varsigma)^{p^D}=1$. By \eqref{gm:eq:torint} for $t=\sigma$, the automorphism $h$, \eqref{gm:eq:invol} for $s=\sigma^{p^D}$, and \eqref{gm:eq:torint} for $t=\varsigma$,
\[
 h\cdot(\tau^a_{D,\sigma})^{-1}\cdot y\ \overset{3p^{-D}}{\sim}\ h\cdot T(\sigma^{p^D})=T(\varsigma^{p^D})\ \overset{3p^{-D}}{\sim}\ (\tau^a_{D,\varsigma})^{-1}\cdot y,
\]
where $\overset{c}{\sim}$ denotes $c$-closeness; $c$-closeness and $c'$-closeness give $(c+c')$-closeness.
\end{proof}

\begin{proposition}[Fixation of the module points]\label{gm:prop:fixall}
In the situation of Proposition~\ref{gm:prop:level0}, $\zeta Q^{ab}_i(q)$ is $(1,D)$-fixed along $e_a$ for all $i\le m$, $q\in R_m^\times$ and $D\in\N$.
\end{proposition}

\begin{proof}
Choose $c,d\in\N$ with $a,b,c,d$ pairwise distinct, put $k=e_a+e_c$, $r=p^i\in R_m$, and $G=\gamma_{c,re_a}\gamma_{d,re_b}\in\Gamma_m$, so $G(v)=v+rv_ce_a+rv_de_b$. By Proposition~\ref{gm:prop:level0}(1) for $(c,d)$, $\zeta Q^{cd}_0(q)$ is $(1,D)$-fixed along $e_c$; as $Q^{cd}_0(q)\subseteq H_a(1)$, it is $(0,D)$-fixed along $e_a$ (Lemma~\ref{gm:lem:fix}(1)); so it is $(1,D)$-fixed along $k$ (Lemma~\ref{gm:lem:fix}(5)).

Since $Ge_a=e_a$, $Ge_c=e_c+re_a$, $Ge_d=e_d+re_b$ and $Ge_l=e_l$ otherwise, $G(V^k_1)=V^k_1=\langle e_a,e_c\rangle$ and $G(V^k_0)=V^k_0$; by Lemma~\ref{gm:lem:fixcalc}(4) and (G4), $\zeta(GQ^{cd}_0(q))$ is $(1,D)$-fixed along $k$, where
\[
 GQ^{cd}_0(q)=\bigl\langle e_c+qe_d+r(e_a+qe_b)\bigr\rangle+\bigl\langle p(e_d+re_b)\bigr\rangle .
\]
By Lemma~\ref{gm:lem:fixcalc}(6) for the coordinate $c$ and then $d$ ($k-e_c=e_a$, $(e_a)_d=0$), $\zeta(\pi_d\pi_cGQ^{cd}_0(q))$ is $(1,D)$-fixed along $e_a$, and
\[
 \pi_d\pi_cGQ^{cd}_0(q)=\langle r(e_a+qe_b)\rangle+\langle pre_b\rangle=Q^{ab}_i(q).
\]
\end{proof}

\begin{theorem}[One-step relation]\label{gm:thm:R}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ such that $\Omega$ has the interpolation properties. Then $X$ has the property (R) of Definition~\ref{gm:def:wordprops}.
\end{theorem}

\begin{proof}
Let $i\le m$ and $a\ne b$; choose $c,d$ with $a,b,c,d$ pairwise distinct, and let $k=e_a+e_c$, $r=p^i$, $G=\gamma_{c,re_a}\gamma_{d,re_b}$ as in the proof of Proposition~\ref{gm:prop:fixall}. Put $A_1=\gamma_{a,e_b}$, $C_1=\gamma_{c,e_d}$, $V=V_{\{c,d\}}$,
\[
 L=L_i(e_c)+L_i(e_d)=\langle p^{m+1-i}e_c\rangle+\langle p^{m+1-i}e_d\rangle,
\]
and for a complete torus datum $\mathsf N$, a module $N$ and $t\in K^\times$, $Y^{\mathsf N}_t(N)=(\tau^{\mathsf N}_{D,t})^{-1}\cdot\zeta N$; write $Y^a=Y^{\mathsf N_a}$, $Y^k=Y^{\mathsf N_k}$.

All families below are indexed by $D\in\N$ and $(\sigma,\varsigma)\in\iota_1$ (or by $D$ and $t\in K^\times$), and $\approx$ is the uniform closeness of \S\ref{gm:sss:fcalc}. Each step uses only the properties of $Q^{ab}_i$, $Q^{cd}_0$ stated, so it applies with the roles of $(a,b)$ and $(c,d)$ exchanged ($k$ is symmetric in $a,c$).

\emph{Step 1: from $\mathsf N_a$ to $\mathsf N_k$.} For $q\in R_m^\times$, $(Y^k_t(Q^{ab}_i(q)))\approx(Y^a_t(Q^{ab}_i(q)))$. Indeed, $z=\zeta Q^{ab}_i(q)$ is $(1,D)$-fixed along $e_a$ (Proposition~\ref{gm:prop:fixall}) and $(0,D)$-fixed along $e_c$, with $\tau^c_{D,t}\cdot z=z$ (Lemma~\ref{gm:lem:fix}(1), $Q^{ab}_i(q)\subseteq H_c(1)$); by Lemma~\ref{gm:lem:fix}(4) for $t^{-1}$, $\tau^k_{D,t^{-1}}\cdot z$ and $\tau^a_{D,t^{-1}}\tau^c_{D,t^{-1}}\cdot z=\tau^a_{D,t^{-1}}\cdot z$ are $p^{-D}$-close, and $(\tau_{D,t})^{-1}=\tau_{D,t^{-1}}$ (Lemma~\ref{rp:lem:torus}(1)).

\emph{Step 2: a shear in the coordinates $c,d$.} $C_1$ fixes $e_a$, maps $H_a(1)$ onto itself and fixes $Q^{ab}_i(q)$ pointwise; by Lemma~\ref{gm:lem:coord}(2) and (G4), $A_1C_1\cdot Y^a_t(Q^{ab}_i(q))=A_1\cdot Y^a_t(Q^{ab}_i(q))$.

\emph{Step 3: the relation along $\mathsf N_k$ for $(c,d)$.} Steps~1, 2 with $(a,b)$ and $(c,d)$ exchanged read as follows. For $q\in R_m^\times$, $z'=\zeta Q^{cd}_0(q)$ is $(1,D)$-fixed along $e_c$ (Proposition~\ref{gm:prop:level0}(1) for $(c,d)$) and, as $Q^{cd}_0(q)\subseteq V_{\{c,d\}}\subseteq H_a(1)$, $(0,D)$-fixed along $e_a$ with $\tau^a_{D,t}\cdot z'=z'$ (Lemma~\ref{gm:lem:fix}(1)); Lemma~\ref{gm:lem:fix}(4) for $t^{-1}$ and $k=e_c+e_a$ gives
\[
 (Y^k_t(Q^{cd}_0(q)))\approx(Y^c_t(Q^{cd}_0(q))).
\]

Next, $A_1v=v+v_ae_b$, so $A_1e_c=e_c$, $A_1e_l\in H_c(1)$ and $A_1^{-1}e_l=\gamma_{a,-e_b}e_l\in H_c(1)$ for $l\ne c$, i.e.\ $A_1H_c(1)=H_c(1)$, and $A_1v=v$ for $v\in Q^{cd}_0(q)\subseteq V_{\{c,d\}}$; by Lemma~\ref{gm:lem:coord}(2) and (G4), $A_1\cdot Y^c_t(Q^{cd}_0(q))=Y^c_t(Q^{cd}_0(q))$. With $A_1C_1=C_1A_1$ (both map $v$ to $v+v_ae_b+v_ce_d$), Proposition~\ref{gm:prop:level0}(2) for $(c,d)$, and the fact that $A_1C_1\cdot$ preserves closeness (it is an isometry),
\[
 A_1C_1\cdot Y^k_\sigma(Q^{cd}_0(-1))\approx A_1C_1\cdot Y^c_\sigma(Q^{cd}_0(-1))=C_1\cdot Y^c_\sigma(Q^{cd}_0(-1))\approx Y^c_\varsigma(Q^{cd}_0(1))\approx Y^k_\varsigma(Q^{cd}_0(1)).
\]
$G$ commutes with $A_1C_1$: both sides of $GA_1C_1=A_1C_1G$ map $v$ to $v+v_ce_d+v_ae_b+rv_ce_a+r(v_c+v_d)e_b$. $G$ maps $V^k_e$ onto itself (proof of Proposition~\ref{gm:prop:fixall}), so it commutes with $\tau^k_{D,t}$ (Lemma~\ref{gm:lem:grtori}(3)). Applying $G$ and (G4), with $\mathcal X(q)=GQ^{cd}_0(q)$,
\begin{equation}\label{gm:eq:Rk}
 \bigl(A_1C_1\cdot Y^k_\sigma(\mathcal X(-1))\bigr)\approx\bigl(Y^k_\varsigma(\mathcal X(1))\bigr).
\end{equation}

\emph{Step 4: modules.} For $q\in R_m^\times$,
\[
 \mathcal X(q)+V=Q^{ab}_i(q)\oplus V,\qquad \mathcal X(q)\cap V=L,\qquad (Q^{ab}_i(q)+L)\cap V=L,\qquad Q^{ab}_i(q)\cap L=0 .
\]
The first: $\mathcal X(q)$ is generated by $e_c+qe_d+r(e_a+qe_b)$ and $pe_d+pre_b$. The second: $x(e_c+qe_d+r(e_a+qe_b))+y(pe_d+pre_b)\in V$ means $xr=0$ and $xqr+ypr=0$, i.e.\ $x\in p^{m+1-i}R_m$ and $yp\in p^{m+1-i}R_m$; the elements $x(e_c+qe_d)+ype_d$ with these $x,y$ form $L$. The last two hold as $Q^{ab}_i(q)\subseteq V_{\{a,b\}}$, $L\subseteq V$. By (G1) and Lemma~\ref{gm:lem:datum}(1),
\[
 \zeta \mathcal X(q)\boxplus\zeta V=\zeta(Q^{ab}_i(q)+V)\boxplus\zeta L=\bigl(\zeta Q^{ab}_i(q)\boxplus\zeta L\bigr)\boxplus\zeta V .
\]
$\zeta V$ and $\zeta L$ are $(0,D)$-fixed along $k$, so $\tau^k_{D,t}$ fixes them (Lemma~\ref{gm:lem:fixcalc}(3) with $S=\{a,c\}$, Lemma~\ref{gm:lem:cells}(2)); by Lemma~\ref{cm:lem:boxorder}(2),
\begin{equation}\label{gm:eq:Rmod}
 Y^k_t(\mathcal X(q))\boxplus\zeta V=\bigl(Y^k_t(Q^{ab}_i(q))\boxplus\zeta L\bigr)\boxplus\zeta V .
\end{equation}

\emph{Step 5: the relation with $\zeta L$ and $\zeta V$ added.} $A_1C_1$ maps $V$ and $L$ onto themselves ($C_1e_c=e_c+e_d$, $C_1e_d=e_d$, $A_1$ fixes $e_c,e_d$), so $A_1C_1$ fixes $\zeta V$, $\zeta L$ (G4). By \eqref{gm:eq:Rk}, the closeness rule, \eqref{gm:eq:Rmod}, Step~1 and Step~2,
\[
 \bigl(A_1\cdot Y^a_\sigma(Q^{ab}_i(-1))\boxplus\zeta L\bigr)\boxplus\zeta V\approx\bigl(Y^a_\varsigma(Q^{ab}_i(1))\boxplus\zeta L\bigr)\boxplus\zeta V .
\]

\emph{Step 6: cancellation.} Let $x_{D,(\sigma,\varsigma)}=A_1\cdot Y^a_\sigma(Q^{ab}_i(-1))$ and $y_{D,(\sigma,\varsigma)}=Y^a_\varsigma(Q^{ab}_i(1))$. As $A_1\cdot(\tau^{\mathsf N_a}_{D,\sigma})^{-1}\cdot w=(\tau^{A_{1*}\mathsf N_a}_{D,\sigma})^{-1}\cdot A_1\cdot w$ (proof of Lemma~\ref{gm:lem:commute}(2)), each of these points is $(\tau^{\mathsf N}_{D,t})^{-1}\cdot\zeta B$ for a complete torus datum $\mathsf N$ with points $\zeta A$, $\zeta H_a(1)$ and finitely generated $A,B\subseteq H_c(1)\cap H_d(1)$: for $y$, $\mathsf N=\mathsf N_a$, $A=\langle e_a\rangle$, $B=Q^{ab}_i(1)$; for $x$, $\mathsf N=A_{1*}\mathsf N_a$, $A=A_1\langle e_a\rangle=\langle e_a+e_b\rangle$, $A_1H_a(1)=H_a(1)$ and $B=A_1Q^{ab}_i(-1)=Q^{ab}_i(0)$.
\begin{enumerate}
\item[(i)] Such points are split by $(\zeta V,\zeta H_{\{c,d\}})$: $\zeta A$, $\zeta H_a(1)$, $\zeta B$ are split by Lemma~\ref{gm:lem:fixcalc}(3) ($H_a(1)=(H_a(1)\cap V)\oplus(H_a(1)\cap H_{\{c,d\}})$), and Lemma~\ref{gm:lem:commute}(1) applies. Also $\zeta L$ is split, and so are $x\boxplus\zeta L$, $y\boxplus\zeta L$ (Lemma~\ref{gm:lem:split}(3)).
\item[(ii)] Such points are split over $\mathcal N_l(1)$ for $l\in\{c,d\}$: $A,B\in\mathcal N_l(1)$, and $H_a(1)\in\mathcal N_l(1)$ as $e_l\in H_a(1)$; Lemma~\ref{gm:lem:over}(1) and the proof of Lemma~\ref{gm:lem:over}(4), which applies to every complete torus datum whose points are $\zeta N,\zeta N'$ with $N,N'\in\mathcal N$.
\end{enumerate}
By (i), Step~5 and Lemma~\ref{gm:lem:split}(5) (for the families, with the same constants), $(x\boxplus\zeta L)\approx(y\boxplus\zeta L)$. By (ii) and Lemma~\ref{gm:lem:cancelL} with the index set $\{c,d\}$ and $j_c=j_d=i$ (so that $N_{\{c,d\}}=L$), $x\approx y$, which is (R) at level $i$.
\end{proof}

\emph{Fixed modules.} For $T\subseteq\N$ let $V_T=\{v\in V_m:v_l=0\text{ for }l\notin T\}$ (for finite $T$ as before). A finitely generated module $B$ is \emph{fixed along $k\in\Z^{(\N)}$} if the point $\zeta B$ is (\S\ref{gm:sss:fcalc}), and \emph{graded for $k$} if $B=\sum_c(B\cap V^k_c)$.

\begin{lemma}[Fixed modules]\label{gm:lem:modfix}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$, $k,k'\in\Z^{(\N)}$, and $B,B'$ finitely generated.
\begin{enumerate}
\item If $B$ is graded for $k$, then $\zeta B$ is split by $\mathsf N_k$, and $(0,D)$-fixed along $k$ for every $D$.
\item If $B\subseteq V_{\{l:k_l=k'_l\}}$ and $B$ is fixed along $k$, then $B$ is fixed along $k'$.
\item If $e\in\N$ and $B$ is fixed along $p^ek$, then $B$ is fixed along $k$.
\item If $B\cap B'=0$ and $B,B'$ are fixed along $k$, then $B+B'$ is fixed along $k$.
\item Let $s\subset\N$ be finite, $B\subseteq V_s$, and $f\in\operatorname{End}(V_m)$ with $f(e_l)\in V_{\N\smallsetminus s}\cap V^k_{k_l}$ for $l\in s$. If $B$ is fixed along $k$, then $f(B)$ is fixed along $k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $S_c=\{l:k_l=c\}$ for $c\ne0$. As $H_{S_c}\supseteq V^k_{c'}$ for $c'\ne c$, $B=(B\cap V_{S_c})+(B\cap H_{S_c})$, and $\zeta B$ is split by $(\zeta V_{S_c},\zeta H_{S_c})$ (Lemma~\ref{gm:lem:fixcalc}(3)), i.e.\ $\langle\zeta B,\zeta V_{S_c}\rangle+\langle\zeta B,\zeta H_{S_c}\rangle=0$. By the formula in the proof of Lemma~\ref{gm:lem:grtori}(2), for $k$ and $-k$,
\[
 \mathcal P(h_k)=\mathop{\boxplus}_{c\ne0}|c|\cdot n_c,\qquad \mathcal P(-h_k)=\mathop{\boxplus}_{c\ne0}|c|\cdot n'_c,\qquad (n_c,n'_c)=\begin{cases}(\zeta V_{S_c},\zeta H_{S_c}),&c>0,\\(\zeta H_{S_c},\zeta V_{S_c}),&c<0.\end{cases}
\]
By Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{gm:lem:split}(2) for the opposite points $\mathcal P(\pm h_k)$,
\[
 0\ge\langle\zeta B,\mathcal P(h_k)\rangle+\langle\zeta B,\mathcal P(-h_k)\rangle\ge\sum_{c\ne0}|c|\bigl(\langle\zeta B,n_c\rangle+\langle\zeta B,n'_c\rangle\bigr)=0 ,
\]
so $\zeta B$ is split by $\mathsf N_k$; apply Lemma~\ref{gm:lem:fix}(1).

(2) $B\subseteq V^{k'-k}_0$ is graded for $k'-k$; by (1) and Lemma~\ref{gm:lem:fix}(5), $\zeta B$ is fixed along $k+(k'-k)$.

(3) Let $\zeta B$ be $(c,D')$-fixed along $p^ek$ for $D'\ge D_0$, and let $D\ge D_0+e$ and $\varphi$ simple and $p^{-D}$-periodic. Then $\psi(a)=\varphi(p^{-e}a)$ is simple and $p^{-(D-e)}$-periodic, and $\psi\circ h_{p^ek}=\varphi\circ h_k$; so $T_{\varphi\circ h_k}$ moves $\zeta B$ into $\zeta B$ within $cp^{e}p^{-D}$.

(4) $\zeta(B+B')=\zeta B\boxplus\zeta B'$ (Lemma~\ref{gm:lem:datum}(1)); apply Lemma~\ref{gm:lem:fixcalc}(2).

(5) Let $P_s$ be the projection of $V_m$ onto $V_s$ along $V_{\N\smallsetminus s}$ and $\phi=f\circ P_s$. Then $\phi(V_m)\subseteq V_{\N\smallsetminus s}$, $\phi=0$ on $V_{\N\smallsetminus s}$, so $\phi^2=0$, and $g=1+\phi\in\Gamma_m$ with $g^{-1}=1-\phi$. For $v\in V^k_c$, $\phi(v)=\sum_{l\in s}v_lf(e_l)\in V^k_c$, as $v_l\ne0$ implies $k_l=c$; so $g^{\pm1}(V^k_c)\subseteq V^k_c$ and $g(V^k_c)=V^k_c$.

By Lemma~\ref{gm:lem:fixcalc}(4) and (G4), $gB$ is fixed along $k$. For $v\in B$, $gv=v+f(v)$ with $v\in V_s$, $f(v)\in V_{\N\smallsetminus s}$; so $f(B)=\pi_{a_1}\cdots\pi_{a_r}(gB)$ for $s=\{a_1,\dots,a_r\}$. By Lemma~\ref{gm:lem:fixcalc}(6), $f(B)$ is fixed along $k-\sum_{a\in s}k_ae_a$, which agrees with $k$ on $\N\smallsetminus s\supseteq$ the support of $f(B)$; apply (2).
\end{proof}

\emph{Weights.} A \emph{weight} is a map $w:\N\to\Z$. A finitely generated module $B$ is \emph{$w$-fixed} if $B$ is fixed along every $k\in\Z^{(\N)}$ with $B\subseteq V_{\{l:k_l=w_l\}}$. For $k\in\Z^{(\N)}$, $B$ is $k$-fixed if and only if $B$ is fixed along $k$ (by Lemma~\ref{gm:lem:modfix}(2), and $B\subseteq V_{\N}$).

For $f\in\operatorname{End}(V_m)$ and weights $w,w'$ write $f:w\to w'$ if $f(e_l)\in V_{\{l':w'_{l'}=w_l\}}$ for all $l$. Let $\sigma_0,\sigma_1,\sigma,\rho_2\in\operatorname{End}(V_m)$, $\sigma_0e_l=e_{2l}$, $\sigma_1e_l=e_{2l+1}$, $\sigma e_l=e_{l+1}$, $\rho_2e_l=e_{\lfloor l/2\rfloor}$, and for a weight $w$ let $w_{(2)}(l)=w(\lfloor l/2\rfloor)$.

\begin{lemma}[Weights]\label{gm:lem:weights}
Let $X$ be as in Lemma~\ref{gm:lem:modfix}, $w,w'$ weights and $B,B'$ finitely generated.
\begin{enumerate}
\item If $k\in\Z^{(\N)}$, $B\subseteq V_{\{l:k_l=w_l\}}$ and $B$ is fixed along $k$, then $B$ is $w$-fixed. If $B\subseteq V_{\{l:w_l=c\}}$ for some $c\in\Z$, then $B$ is $w$-fixed.
\item If $B$ is $w$-fixed and $w'$-fixed, then $B$ is $(w+w')$-fixed. If $B$ is $w$-fixed and $T\subseteq\N$, then $B\cap V_T$ is $w$-fixed.
\item If $B$ is $w$-fixed and $f:w\to w'$, then $f(B)$ is $w'$-fixed.
\item If $B,B'$ are $w$-fixed, so is $B+B'$. For finite $s\subset\N$, $V_s$ is $w$-fixed.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a finite $s$ with $B,B'\subseteq V_s$; for every weight $w$ there is $k\in\Z^{(\N)}$ agreeing with $w$ on a given finite set.

(1) If $k'\in\Z^{(\N)}$ and $B\subseteq V_{\{l:k'_l=w_l\}}$, then $B\subseteq V_{\{l:k_l=k'_l\}}$; apply Lemma~\ref{gm:lem:modfix}(2). If $B\subseteq V_{\{w=c\}}$ and $B\subseteq V_{\{k=w\}}$, then $B\subseteq V^k_c$ is graded for $k$; apply Lemma~\ref{gm:lem:modfix}(1).

(2) Let $k,k'$ agree with $w,w'$ on $s$. Then $B$ is fixed along $k$ and $k'$, hence along $k+k'$ (Lemma~\ref{gm:lem:fix}(5)), which agrees with $w+w'$ on $s$; apply (1). For the second assertion let $k$ agree with $w$ on $s$; $B\cap V_T=B\cap\bigcap_{a\in s\smallsetminus T}H_a(1)$ is fixed along $k-\sum_{a\in s\smallsetminus T}k_ae_a$ (Lemma~\ref{gm:lem:fixcalc}(6), finitely generated as $R_m$ is noetherian), which agrees with $w$ on $s\cap T$; apply (1).

(3) \emph{First, let $t\subset\N$ be finite with $s\cap t=\varnothing$, and $f\in\operatorname{End}(V_m)$ with $f(e_l)\in V_t\cap V_{\{w'=w_l\}}$ for $l\in s$.} Let $k$ agree with $w$ on $s$ and with $w'$ on $t$. Then $B$ is fixed along $k$, and for $l\in s$,
\[
 f(e_l)\in V_t\cap V_{\{w'=w_l\}}\subseteq V_{\N\smallsetminus s}\cap V^k_{k_l}.
\]
By Lemma~\ref{gm:lem:modfix}(5), $f(B)$ is fixed along $k$, and $f(B)\subseteq V_t$, where $k=w'$; apply (1).
\emph{In general,} let $t=\bigcup_{l\in s}\operatorname{supp}f(e_l)$, $N>\max(s\cup t)$, $\sigma^+e_l=e_{l+N}$, $\sigma^-e_l=e_{l-N}$ ($l\ge N$), $\sigma^-e_l=0$ ($l<N$), and $w^+(l)=w(l-N)$ ($l\ge N$), $w^+(l)=w(l)$ ($l<N$).

The first case for $\sigma^+:w\to w^+$ (with $t=s+N$) shows that $\sigma^+B$ is $w^+$-fixed; the first case for $f\sigma^-$ on $\sigma^+B\subseteq V_{s+N}$ (with $t$, $(s+N)\cap t=\varnothing$, $f\sigma^-(e_{l+N})=f(e_l)\in V_{t\cap\{w'=w^+(l+N)\}}$) shows that $f\sigma^-\sigma^+B=f(B)$ is $w'$-fixed.

(4) $\sigma_0:w\to w_{(2)}$ and $\sigma_1:w\to w_{(2)}$, so $\sigma_0B$ and $\sigma_1B'$ are $w_{(2)}$-fixed by (3), and $\sigma_0B\cap\sigma_1B'=0$ (even and odd coordinates). If $k\in\Z^{(\N)}$ and $\sigma_0B+\sigma_1B'\subseteq V_{\{k=w_{(2)}\}}$, both are fixed along $k$, and so is their sum (Lemma~\ref{gm:lem:modfix}(4)); so $\sigma_0B+\sigma_1B'$ is $w_{(2)}$-fixed.

As $\rho_2:w_{(2)}\to w$ and $\rho_2\sigma_0=\rho_2\sigma_1=1$, $B+B'=\rho_2(\sigma_0B+\sigma_1B')$ is $w$-fixed by (3). Finally $V_s=\sum_{l\in s}\langle e_l\rangle$, $0=V_\varnothing$ and $\langle e_l\rangle$ are $w$-fixed by (1).
\end{proof}

For a finitely generated $G$ put $\widehat G=(\sigma_1-\sigma_0)G+p\,\sigma_0G$. Identify $V_m$ with $R_m[X]$ by $e_l\leftrightarrow X^l$, so that $\sigma$ is multiplication by $X$, and let $\mathfrak m=(X-1,p)\subseteq R_m[X]$. Let $w^\circ(l)=l$ and $w^\pm(l)=l-2\lfloor l/2\rfloor\in\{0,1\}$.

\begin{proposition}[Lines]\label{gm:prop:lines}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ such that $\Omega$ has the interpolation properties.
\begin{enumerate}
\item For finitely generated $G$, $\widehat G$ is $w^\pm$-fixed; if $G$ is $w$-fixed, $\widehat G$ is $w_{(2)}$-fixed.
\item If $G$ is $w^\circ$-fixed, so is $(\sigma-1)G+pG$.
\item For $n\in\N$ and $f\in\mathfrak m^n$ there is a $w^\circ$-fixed $G$ with $f\in G\subseteq\mathfrak m^n$.
\item If $a\in\N$ and $v\in V_m$ with $v_a=1$, then $\langle v\rangle$ is fixed along $e_a$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Proposition~\ref{gm:prop:level0}(1) for $(a,b)=(0,1)$, $Q^{01}_0(-1)=\langle e_0-e_1\rangle+\langle pe_1\rangle$ is fixed along $e_0$, hence $e_0$-fixed. For $y\in V_m$ let $F_y(v)=v_0\,\sigma_1y+v_1\,\sigma_0y$. Then $F_y:e_0\to w^\pm$ ($F_ye_0\in V_{\{w^\pm=1\}}$, $F_ye_1\in V_{\{w^\pm=0\}}$, $F_ye_l=0$ otherwise) and
\[
 F_y\bigl(Q^{01}_0(-1)\bigr)=\langle\sigma_1y-\sigma_0y\rangle+\langle p\sigma_0y\rangle=\widehat{\langle y\rangle},
\]
which is $w^\pm$-fixed by Lemma~\ref{gm:lem:weights}(3). As $\widehat{G+G'}=\widehat G+\widehat{G'}$ and $\widehat0=0$, Lemma~\ref{gm:lem:weights}(4) gives the first assertion. For the second, $\sigma_1-\sigma_0:w\to w_{(2)}$ and $p\sigma_0:w\to w_{(2)}$; apply Lemma~\ref{gm:lem:weights}(3),(4).

(2) By (1) and Lemma~\ref{gm:lem:weights}(2), $\widehat G$ is $(w^\circ_{(2)}+w^\pm)$-fixed, and $w^\circ_{(2)}(l)+w^\pm(l)=\lfloor l/2\rfloor+w^\pm(l)$. Let $\rho e_l=e_{\lfloor l/2\rfloor+w^\pm(l)}$; then $\rho:w^\circ_{(2)}+w^\pm\to w^\circ$, $\rho\sigma_0=1$, $\rho\sigma_1=\sigma$, and $\rho(\widehat G)=(\sigma-1)G+pG$. Apply Lemma~\ref{gm:lem:weights}(3).

(3) For $n=0$ take $G=V_{\operatorname{supp}f}$ (Lemma~\ref{gm:lem:weights}(4)). As $\mathfrak m^{n+1}=(X-1)\mathfrak m^n+p\,\mathfrak m^n$, $f\in\mathfrak m^{n+1}$ is $f=(X-1)y+pz$ with $y,z\in\mathfrak m^n$; for $G_y\ni y$, $G_z\ni z$ as in (3) for $n$, $G=G_y+G_z\subseteq\mathfrak m^n$ is $w^\circ$-fixed, and $G'=(\sigma-1)G+pG\ni f$ is $w^\circ$-fixed by (2), with $G'\subseteq\mathfrak m^{n+1}$.

(4) Let $\mathfrak q=p^m\ge1$. By induction on $j$, $X^{p^j}-1\in\mathfrak m^{j+1}$: for $j=0$, $X-1\in\mathfrak m$; and
\[
 X^{p^{j+1}}-1=(X^{p^j}-1)\sum_{i<p}X^{ip^j}=(X^{p^j}-1)\Bigl(p+\sum_{i<p}(X^{ip^j}-1)\Bigr)\in\mathfrak m^{j+1}\cdot\mathfrak m,
\]
as $p\in\mathfrak m$ and $X^{ip^j}-1\in(X-1)\subseteq\mathfrak m$. Let $G$ be as in (3) for $f=X^{\mathfrak q}-1$ and $n=m+1$. By Lemma~\ref{gm:lem:weights}(2), $G\cap V_{\{0,\mathfrak q\}}$ is $w^\circ$-fixed. It equals $\langle e_{\mathfrak q}-e_0\rangle$: it contains $e_{\mathfrak q}-e_0$, and for $be_{\mathfrak q}+ce_0\in G\subseteq\mathfrak m^{m+1}$, evaluation at $X=1$ gives $b+c\in p^{m+1}R_m=0$.

With $k=\mathfrak q\,e_{\mathfrak q}$ ($k_{\mathfrak q}=\mathfrak q=w^\circ_{\mathfrak q}$, $k_0=0=w^\circ_0$), $\langle e_{\mathfrak q}-e_0\rangle$ is fixed along $p^me_{\mathfrak q}$, hence along $e_{\mathfrak q}$ (Lemma~\ref{gm:lem:modfix}(3)), hence $e_{\mathfrak q}$-fixed. Let $f(u)=u_{\mathfrak q}\,e_a-u_0\,(v-e_a)$.

Then $f:e_{\mathfrak q}\to e_a$, with $e_{\mathfrak q},e_a$ as weights: $fe_{\mathfrak q}=e_a$, $fe_0=e_a-v\in H_a(1)$ as $v_a=1$, and $fe_l=0$ for $l\notin\{0,\mathfrak q\}$ ($\mathfrak q\ne0$). Moreover $f(e_{\mathfrak q}-e_0)=v$. By Lemma~\ref{gm:lem:weights}(3), $\langle v\rangle$ is $e_a$-fixed.
\end{proof}

\emph{Basis words.} A \emph{basis $\iota$-word} is a vector $\iota$-word $\mathfrak b=((e_{l_1},t_1),\dots,(e_{l_q},t_q))$ with $l_1,\dots,l_q\in\N\smallsetminus\{0\}$ pairwise distinct. For $\theta\in\iota$ let $R_\theta=\{r:t_r(\theta)\ne0\}$ and
\[
 s_D(\mathfrak b)_\theta=\prod_{r\in R_\theta}\tau^{l_r}_{D,t_r(\theta)},\qquad v(\mathfrak b)_\theta=\sum_{r\in R_\theta}e_{l_r},\qquad \varrho_D(\mathfrak b)_\theta=s_D(\mathfrak b)_\theta\cdot\zeta\langle e_0+v(\mathfrak b)_\theta\rangle .
\]
By Lemma~\ref{gm:lem:grtori}(3) the factors commute, so $s_D$, $v$ and $\varrho_D$ depend only on the set of letters of $\mathfrak b$; and $v(\mathfrak b)$ takes at most $2^q$ values.

\begin{lemma}[One letter]\label{gm:lem:oneletter}
Let $X$ be as in Proposition~\ref{gm:prop:lines}, $a\in\N\smallsetminus\{0\}$, $\iota$ a set, $t\in(K^\times)^\iota$, $v:\iota\to V_m$ with finitely many values and $v(\theta)_0=v(\theta)_a=0$, and $s_{D,\theta}$ automorphisms of $\Omega$ preserving normalized length which commute, on $\mathfrak L$, with $\gamma_{0,e_a}$ and with $T_{\varphi\circ h_{e_0}}$, $T_{\varphi\circ h_{e_a}}$ for all simple $\varphi$.

Then, with $y_{D,\theta}=s_{D,\theta}\cdot\zeta\langle e_0+v(\theta)\rangle$ and $y'_{D,\theta}=s_{D,\theta}\cdot\zeta\langle e_0+e_a+v(\theta)\rangle$,
\[
 \bigl(\delta_{0,e_a,D}(t_\theta)\cdot y_{D,\theta}\bigr)\approx\bigl(\tau^a_{D,t_\theta}\cdot y'_{D,\theta}\bigr).
\]
\end{lemma}

\begin{proof}
Write $T=\tau^0_{D,t_\theta}$, $S=\tau^a_{D,t_\theta}$, $U=\tau^{e_0+e_a}_{D,t_\theta}$, $E=\gamma_{0,e_a}$, so $\delta_{0,e_a,D}(t_\theta)=T^{-1}ET$. By Proposition~\ref{gm:prop:lines}(4) for the finitely many lines $\langle e_0+v(\theta)\rangle$, $\langle e_0+e_a+v(\theta)\rangle$ and Lemma~\ref{gm:lem:fix}(2) for $s_{D,\theta}$, the family $y$ is fixed along $e_0$, and $y'$ along $e_0$ and $e_a$.

As $\langle e_0+v(\theta)\rangle\subseteq H_a(1)$, $\zeta\langle e_0+v(\theta)\rangle$ is $(0,D)$-fixed along $e_a$ and fixed by $S$ (Lemma~\ref{gm:lem:fix}(1)); so $y$ is fixed along $e_a$ and $S\cdot y=y$. By the product formula for families (after Lemma~\ref{gm:lem:fix}),
\[
 (A)\ \ U\cdot y\approx TS\cdot y,\qquad (B)\ \ U\cdot y'\approx TS\cdot y' .
\]
$E$ maps every $V^{e_0+e_a}_c$ onto itself, so $EU=UE$ (Lemma~\ref{gm:lem:grtori}(3)); and $E\cdot y=s\cdot\zeta\langle E(e_0+v)\rangle=y'$ by (G4), as $E(e_0+v)=e_0+e_a+v$. Automorphisms preserving normalized length preserve $c$-closeness; so
\[
 T^{-1}ET\cdot y=T^{-1}ETS\cdot y\overset{(A)}{\approx}T^{-1}EU\cdot y=T^{-1}U\cdot y'\overset{(B)}{\approx}T^{-1}TS\cdot y'=S\cdot y' .\qedhere
\]
\end{proof}

\begin{proposition}[Basis words]\label{gm:prop:basis}
Let $X$ be as in Proposition~\ref{gm:prop:lines}, $\iota$ a set and $\mathfrak b$ a basis $\iota$-word. Then $\omega(\mathfrak b)\approx\varrho(\mathfrak b)$, and $\varrho(\mathfrak b)$ is fixed along $e_0$. Hence $\omega(\mathfrak b)$ is fixed along $e_0$, and $\omega(\mathfrak b)\approx\omega(\mathfrak b')$ for every rearrangement $\mathfrak b'$ of $\mathfrak b$.
\end{proposition}

\begin{proof}
Induction on the length $q$; for $q=0$ both sides are $\zeta\langle e_0\rangle$. Let $\mathfrak b=(e_a,t)\,\mathfrak b_1$, so $a\notin\{0\}\cup\{l:(e_l,\cdot)\text{ a letter of }\mathfrak b_1\}$. By induction, as automorphisms preserving normalized length preserve $c$-closeness,
\[
 \omega_D(\mathfrak b)_\theta=\delta_{0,e_a,D}(t(\theta))\cdot\omega_D(\mathfrak b_1)_\theta\approx\delta_{0,e_a,D}(t(\theta))\cdot\varrho_D(\mathfrak b_1)_\theta.
\]

On $\iota'=\{\theta:t(\theta)=0\}$, $\delta_{0,e_a,D}(0)=1$ and $\varrho(\mathfrak b_1)=\varrho(\mathfrak b)$. On $\iota''=\iota\smallsetminus\iota'$ apply Lemma~\ref{gm:lem:oneletter} with $s=s(\mathfrak b_1)$ and $v=v(\mathfrak b_1)$: $v_0=v_a=0$; the $\tau^l$ with $l\notin\{0,a\}$ commute with the $T_f$ (Lemma~\ref{gm:lem:grtori}(3)) and with $\gamma_{0,e_a}$, which maps every $V^{e_l}_c$ onto itself; and $\tau^a\,s(\mathfrak b_1)\cdot\zeta\langle e_0+e_a+v(\mathfrak b_1)\rangle=\varrho(\mathfrak b)$.

Two families uniformly close on $\iota'$ and on $\iota''$ are uniformly close on $\iota$.

$\varrho(\mathfrak b)$ is fixed along $e_0$ by Proposition~\ref{gm:prop:lines}(4) for the finitely many lines $\langle e_0+v(\mathfrak b)_\theta\rangle$ and Lemma~\ref{gm:lem:fix}(2) for $s(\mathfrak b)$. Fixation along $e_0$ passes to $\omega(\mathfrak b)\approx\varrho(\mathfrak b)$ (remark after Lemma~\ref{gm:lem:fix}), and
\[
 \omega(\mathfrak b)\approx\varrho(\mathfrak b)=\varrho(\mathfrak b')\approx\omega(\mathfrak b').
\]
\end{proof}

\emph{Degeneration.} For a vector $\iota$-word $\mathfrak w=((u_1,t_1),\dots,(u_q,t_q))$ and $d\ge1$ with $(u_r)_l=0$ for all $r$ and $l\ge d$, the basis $\iota$-word $\mathfrak w^{[d]}=((e_{d+1},t_1),\dots,(e_{d+q},t_q))$ is a \emph{resolution} of $\mathfrak w$; for a permutation $\pi$ of $\{1,\dots,q\}$ let $\pi\mathfrak w=((u_{\pi(r)},t_{\pi(r)}))_r$. $X$ has the \emph{degeneration property} if for every set $\iota$, every vector $\iota$-word $\mathfrak w$ with resolution $\mathfrak b=\mathfrak w^{[d]}$ and every permutation $\pi$:
\begin{enumerate}
\item[(Dg)] if $\omega(\mathfrak b)\approx\omega(\pi\mathfrak b)$, then $\omega(\mathfrak w)\approx\omega(\pi\mathfrak w)$; and if $\omega(\mathfrak b)$ is fixed along $e_0$, so is $\omega(\mathfrak w)$.
\end{enumerate}
The linear map $e_{d+r}\mapsto u_r$, $e_l\mapsto e_l$ ($l\le d$ or $l>d+q$) carries the letters of $\mathfrak b$ to those of $\mathfrak w$.

\begin{theorem}[Word properties]\label{gm:thm:wordprops}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ such that $\Omega$ has the interpolation properties. Then $X$ has the word properties (P), (Fx), (R), and the word congruence property.
\end{theorem}

\begin{proof}
(R) is Theorem~\ref{gm:thm:R}, and $X$ has the degeneration property by Theorem~\ref{gm:thm:degen} (\S\ref{gm:sss:degen}). Let $\mathfrak w$ be a vector $\iota$-word, $\mathfrak b$ a resolution and $\pi$ a permutation. By Proposition~\ref{gm:prop:basis}, $\omega(\mathfrak b)$ is fixed along $e_0$ and $\omega(\mathfrak b)\approx\omega(\pi\mathfrak b)$, as $\pi\mathfrak b$ is a rearrangement of the basis word $\mathfrak b$.

By (Dg), $\omega(\mathfrak w)$ is fixed along $e_0$, which is (Fx), and $\omega(\mathfrak w)\approx\omega(\pi\mathfrak w)$; every rearrangement of $\mathfrak w$ is some $\pi\mathfrak w$, which is (P). The last assertion is Theorem~\ref{gm:thm:wcong}.
\end{proof}

\section{Degeneration and interpolation}\label{nf:heading122}
\sectionopening{In this section, we degenerate the family along an idempotent and then interpolate in the resulting saturated modules. We begin in \S\ref{gm:sss:degen} with degeneration along an idempotent.}

\subsection{Degeneration along an idempotent}\label{gm:sss:degen}
We prove that every Gaussian model has the degeneration property (Dg) of \S\ref{gm:sss:proj} (Theorem~\ref{gm:thm:degen}). For a word $\mathfrak w$ with resolution $\mathfrak b$, the map $\varpi:e_{d+r}\mapsto u_r$ is an idempotent of $V_m$, and the word points of $\mathfrak w$ are limits of the dyadic graded parts of the word points of $\mathfrak b$ along the torus datum $(\zeta\ker\varpi,\zeta\varpi V_m)$ (Proposition~\ref{gm:prop:degen}).

The graded parts preserve normalized length and inclusions (Lemma~\ref{gm:lem:grparts}); graded maps act on them (Lemma~\ref{gm:lem:grmaps}); closeness and fixation pass to the limits (Lemma~\ref{gm:lem:limits}); and the torus operators of converging torus data converge (Lemma~\ref{gm:lem:torlim}). Of the model only (G1)--(G4) and the coordinate cell system are used; neither (G6) nor the interpolation properties enter.

\emph{Definable maps.} Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$, with lattice $\mathfrak L$, and $\mathrm d(A,B)=\lambda(A\vee B)-\lambda(A\wedge B)$ (\S\ref{sssec:engproof}). For a definable map $f$ put $\|f\|=\lambda(f\cdot W)$.

\begin{lemma}[Definable maps]\label{gm:lem:defmaps}
Let $f,g$ be definable, $a\in K$, $S,S'\in\mathfrak L$, and $(A_n)$ increasing in $\mathfrak L$ with least upper bound $A$.
\begin{enumerate}
\item $\lambda(f\cdot S)=\lambda(S)-\lambda(S\wedge\ker f)$. \[
 S'\subseteq S \Longrightarrow \lambda(f\cdot S)-\lambda(f\cdot S')\le\lambda(S)-\lambda(S').
\]
Moreover
\[
 \mathrm d(f\cdot S,f\cdot S')\le\mathrm d(S,S'),\qquad f\cdot A=\bigvee_nf\cdot A_n.
\]
\item $\|f+g\|\le\|f\|+\|g\|$, $\|af\|\le\|f\|$, $\|fg\|\le\min(\|f\|,\|g\|)$ and $\mathrm d(f\cdot S,g\cdot S)\le2\|f-g\|$.
\item Let $A_1,B_1,A_2,B_2\in\mathfrak L$ with $A_i\wedge B_i=0$ and $A_i\vee B_i=W$, and let $f$ be the identity on $A_1$ and $0$ on $B_1$, and $g$ the identity on $A_2$ and $0$ on $B_2$. Then $\|f-g\|\le\mathrm d(A_1,A_2)+\mathrm d(B_1,B_2)$.
\item If $C$ is a cell system over $(Q,\Sigma,\mu)$ and $E,F\in\Sigma$, then $\|P_E-P_F\|\le\mu(E\triangle F)$ (Lemma~\ref{gm:lem:fcalc}(1)).
\item If $A'_k\subseteq B'_k$ in $\mathfrak L$, $\mathrm d(A'_k,A')\to0$ and $\mathrm d(B'_k,B')\to0$, then $A'\subseteq B'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let
\[
 G=\Gamma_f\wedge\pi_1^{-1}S\in\mathcal D(\{1,2\}),\qquad j_1x=(x,0).
\]
For a matrix $t$ and $Z\in\mathcal D(\iota)$, $\lambda(tZ)=\lambda(Z)-\lambda(Z\wedge t^{-1}0)$ (Lemma~\ref{rp:lem:linalg}(1)). Since $\pi_1G=S$, $G\wedge\pi_1^{-1}0=0$, $\pi_2G=f\cdot S$ and $G\wedge\pi_2^{-1}0=j_1(S\wedge\ker f)$,
\[
 \lambda(S)=\lambda(G),\qquad \lambda(f\cdot S)=\lambda(G)-\lambda\bigl(j_1(S\wedge\ker f)\bigr)=\lambda(S)-\lambda(S\wedge\ker f),
\]
as $j_1$ has a left inverse (Lemma~\ref{rp:lem:linalg}(2)). For $S'\subseteq S$, $\lambda(S'\wedge\ker f)\le\lambda(S\wedge\ker f)$ gives the inequality. As $f\cdot(S\vee S')=f\cdot S\vee f\cdot S'$ and $f\cdot(S\wedge S')\subseteq f\cdot S\wedge f\cdot S'$ (Lemma~\ref{rp:lem:end}(1)),
\[
 \mathrm d(f\cdot S,f\cdot S')\le\lambda\bigl(f\cdot(S\vee S')\bigr)-\lambda\bigl(f\cdot(S\wedge S')\bigr)\le\lambda(S\vee S')-\lambda(S\wedge S')=\mathrm d(S,S').
\]
Finally $\bigvee_nf\cdot A_n\subseteq f\cdot A$ and $\lambda(f\cdot A)-\lambda(f\cdot A_n)\le\lambda(A)-\lambda(A_n)\to0$ (Lemma~\ref{c0:lem:lambda}(6)); so the two sides have the same length, and are equal (Lemma~\ref{c0:lem:lambda}(1), (C2)).

(2) $(f+g)\cdot W\subseteq f\cdot W+g\cdot W$, $(af)\cdot W\subseteq f\cdot W$, $(fg)\cdot W=f\cdot(g\cdot W)\subseteq f\cdot W$ and $\lambda(f\cdot(g\cdot W))\le\lambda(g\cdot W)$ by (1). As $f\cdot S\subseteq g\cdot S+(f-g)\cdot S$, \eqref{eq:relrules} gives
\[
 \operatorname{rel}(f\cdot S,g\cdot S)\le\lambda((f-g)\cdot S)\le\|f-g\|,
\]
and symmetrically.

(3) $f-g$ vanishes on $A_1\wedge A_2$ and on $B_1\wedge B_2$, and $(A_1\wedge A_2)\wedge(B_1\wedge B_2)=0$. By (1) for $S=W$, $\lambda(A_1)+\lambda(B_1)=1$ and modularity,
\[
 \begin{aligned}\|f-g\|&=1-\lambda(\ker(f-g))\le1-\lambda(A_1\wedge A_2)-\lambda(B_1\wedge B_2)\\&=\operatorname{rel}(A_1,A_2)+\operatorname{rel}(B_1,B_2)\le\mathrm d(A_1,A_2)+\mathrm d(B_1,B_2).\end{aligned}
\]

(4) By Lemma~\ref{gm:lem:fcalc}(2), $P_E-P_F=T_{\mathbb 1_E-\mathbb 1_F}=P_{E\smallsetminus F}-P_{F\smallsetminus E}$, whose image lies in $C(E\smallsetminus F)+C(F\smallsetminus E)=C(E\triangle F)$, of length $\mu(E\triangle F)$.

(5) By \eqref{eq:relrules}, $\operatorname{rel}(A',B')\le\operatorname{rel}(A',A'_k)+\operatorname{rel}(A'_k,B'_k)+\operatorname{rel}(B'_k,B')\le\mathrm d(A',A'_k)+\mathrm d(B'_k,B')\to0$; apply (C2).
\end{proof}

\emph{Dyadic graded parts.} Let $\mathsf D=(n^+,n^-,C)$ be a torus datum on $\mathcal M$ and $\mu=\operatorname{law}(n^+)$; $C$ is a cell system over $(\R,\mathcal B(\R),\mu)$, with projections $P_E$ (Lemma~\ref{gm:lem:fcalc}(1)). For $k\in\N$ and $i\in\Z$ put
\[
 E_{k,i}=[i2^{-k},(i+1)2^{-k}),\qquad C_{k,i}=C(E_{k,i}),\qquad P_{k,i}=P_{E_{k,i}},\qquad U_{k,i}=n^+_{\ge i2^{-k}}=C([i2^{-k},\infty)).
\]
Since $C$ preserves $\cap$ and $\cup$, $U_{k,i}=C_{k,i}\oplus U_{k,i+1}$, $P_{k,i}$ is the identity on $C_{k,i}$ and vanishes on $C(\R\smallsetminus E_{k,i})\supseteq U_{k,i+1}$, and $U_{k,i}\wedge\ker P_{k,i}=U_{k,i+1}$. For $S\in\mathfrak L$ let
\[
 \operatorname{gr}_kS=\bigvee_{n\ge0}\ \sum_{|i|\le n}P_{k,i}(S\wedge U_{k,i}),
\]
the least upper bound of an increasing sequence (Lemma~\ref{c0:lem:lambda}(6)). A definable map $f$ is \emph{$\mathsf D$-graded} if $f\cdot n^+_{\ge a}\subseteq n^+_{\ge a}$ for all $a\in\R$. By Lemma~\ref{gm:lem:cells}(1), a subspace $S$ split by $(n^+,n^-)$ satisfies $S=(S\wedge C(E))+(S\wedge C(\R\smallsetminus E))$, hence $P_E\cdot S\subseteq S$, for every Borel $E$.

\begin{lemma}[Graded parts]\label{gm:lem:grparts}
Let $k\in\N$ and $S,S'\in\mathfrak L$.
\begin{enumerate}
\item If $S\subseteq S'$, then $\operatorname{gr}_kS\subseteq\operatorname{gr}_kS'$; and $\lambda(\operatorname{gr}_kS)=\lambda(S)$.
\item If $S$ is split by $(n^+,n^-)$, then $\operatorname{gr}_kS=S$; in particular $\operatorname{gr}_kW=W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Monotonicity is clear. The summands $X_i=P_{k,i}(S\wedge U_{k,i})\subseteq C_{k,i}$ are independent: $(\sum_{i\in I}X_i)\wedge X_j\subseteq C(\bigcup_{i\in I}E_{k,i})\wedge C(E_{k,j})=0$ for $j\notin I$. By Lemma~\ref{gm:lem:defmaps}(1) and $(S\wedge U_{k,i})\wedge\ker P_{k,i}=S\wedge U_{k,i+1}$,
\[
 \lambda\Bigl(\sum_{|i|\le n}X_i\Bigr)=\sum_{|i|\le n}\bigl(\lambda(S\wedge U_{k,i})-\lambda(S\wedge U_{k,i+1})\bigr)=\lambda(S\wedge U_{k,-n})-\lambda(S\wedge U_{k,n+1}).
\]
As $\lambda(S)+\lambda(U_{k,-n})-1\le\lambda(S\wedge U_{k,-n})\le\lambda(S)$, $\lambda(S\wedge U_{k,n+1})\le\mu([(n+1)2^{-k},\infty))$ and $\mu([-n2^{-k},\infty))\to1$, the right side tends to $\lambda(S)$; apply Lemma~\ref{c0:lem:lambda}(6).

(2) By Lemma~\ref{gm:lem:cells}(1) for $E=[i2^{-k},\infty)$ and $F=E_{k,i}$, $S\wedge U_{k,i}=(S\wedge C_{k,i})+(S\wedge U_{k,i+1})$, so $P_{k,i}(S\wedge U_{k,i})=S\wedge C_{k,i}\subseteq S$. Hence $\operatorname{gr}_kS\subseteq S$, and equality holds by (1) and Lemma~\ref{c0:lem:lambda}(3). $W$ is split, as $q(W)=0$ in Lemma~\ref{gm:lem:split}(2).
\end{proof}

\begin{lemma}[Graded maps]\label{gm:lem:grmaps}
Let $k\in\N$ and $f,g$ be $\mathsf D$-graded definable maps.
\begin{enumerate}
\item There is a unique definable map $\operatorname{gr}_kf$ with $\operatorname{gr}_kf\,x=P_{k,i}fx$ for $x\in C_{k,i}$, $i\in\Z$. Two definable maps which agree on every $C_{k,i}$ are equal.
\item $\operatorname{gr}_k1=1$, $\operatorname{gr}_k(f+g)=\operatorname{gr}_kf+\operatorname{gr}_kg$, $\operatorname{gr}_k(af)=a\operatorname{gr}_kf$ ($a\in K$) and $\operatorname{gr}_k(fg)=\operatorname{gr}_kf\operatorname{gr}_kg$.
\item $(\operatorname{gr}_kf)\cdot\operatorname{gr}_kS\subseteq\operatorname{gr}_k(f\cdot S)$ for $S\in\mathfrak L$, and $\|\operatorname{gr}_kf\|\le\|f\|$.
\item If $f$ is a definable automorphism and $f^{-1}$ is $\mathsf D$-graded, then $\operatorname{gr}_k(f\cdot S)=(\operatorname{gr}_kf)\cdot\operatorname{gr}_kS$ for $S\in\mathfrak L$.
\item Let $A,B\in\mathfrak L$ with $A\wedge B=0$, $A\vee B=W$, $fx=x$ for $x\in A$ and $fx=0$ for $x\in B$. Then $\operatorname{gr}_kA\wedge\operatorname{gr}_kB=0$, $\operatorname{gr}_kA\vee\operatorname{gr}_kB=W$, and $\operatorname{gr}_kf$ is the identity on $\operatorname{gr}_kA$ and $0$ on $\operatorname{gr}_kB$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use: if $s\in U_{k,i}$ and $x=P_{k,i}s$, then $s-x\in U_{k,i+1}$, and $P_{k,i}hs=P_{k,i}hx$ for every $\mathsf D$-graded $h$, as $h(s-x)\in U_{k,i+1}\subseteq\ker P_{k,i}$.

(1) Let $F_n=\bigcup_{|i|\le n}E_{k,i}$, $A_n=C(F_n)$, $A'_n=C(\R\smallsetminus F_n)$, and
\[
 \Gamma_n=\sum_{|i|\le n}\bigl(\Gamma_{P_{k,i}f}\wedge\pi_1^{-1}C_{k,i}\bigr)\in\mathcal D(\{1,2\}),\qquad \Gamma=\bigvee_n\Gamma_n .
\]
$\Gamma_n=\{(\sum_ix_i,\sum_iP_{k,i}fx_i):x_i\in C_{k,i}\}\subseteq A_n\oplus A_n$, and $\Gamma_{n'}\subseteq\Gamma_n+A'_n\oplus A'_n$ for $n'\ge n$; hence $\Gamma\subseteq\Gamma_n+A'_n\oplus A'_n$. If $(0,y)=(a,b)+(a',b')\in\Gamma$ with $(a,b)\in\Gamma_n$ and $a',b'\in A'_n$, then $a=-a'\in A_n\wedge A'_n=0$, so all $x_i=0$ (Lemma~\ref{gm:lem:fcalc}(1)), $b=0$ and $y\in A'_n$.

So
\[
 \lambda(\Gamma\wedge\pi_1^{-1}0)\le\lambda(A'_n)=\mu(\R\smallsetminus F_n)\to0,
\]
and $\Gamma\wedge\pi_1^{-1}0=0$; also $\pi_1\Gamma\supseteq A_n$ with $\lambda(A_n)\to1$, so $\pi_1\Gamma=W$. Hence $\Gamma$ is the graph of a linear map, definable as $\Gamma\in\mathcal D(\{1,2\})$, with the stated values. If $h,h'$ are definable and agree on every $C_{k,i}$, then $\ker(h-h')\in\mathfrak L$ contains every $A_n$, so $\lambda(\ker(h-h'))=1$ and $h=h'$.

(2) By (1) it suffices to compare values on $x\in C_{k,i}$. The first three identities are clear. As $gx\in U_{k,i}$ and $\operatorname{gr}_kg\,x=P_{k,i}gx$, the remark above for $s=gx$ and $h=f$ gives
\[
 P_{k,i}fgx=P_{k,i}f\,P_{k,i}gx=\operatorname{gr}_kf\,\operatorname{gr}_kg\,x.
\]

(3) For $s\in S\wedge U_{k,i}$ and $x=P_{k,i}s$,
\[
 \operatorname{gr}_kf\,x=P_{k,i}fx=P_{k,i}fs\in P_{k,i}(f\cdot S\wedge U_{k,i}).
\]
Hence
\[
 (\operatorname{gr}_kf)\cdot\sum_{|i|\le n}P_{k,i}(S\wedge U_{k,i})\subseteq\operatorname{gr}_k(f\cdot S),
\]
and Lemma~\ref{gm:lem:defmaps}(1) gives the inclusion. For $S=W$, Lemma~\ref{gm:lem:grparts} gives
\[
 \|\operatorname{gr}_kf\|\le\lambda(\operatorname{gr}_k(f\cdot W))=\|f\|.
\]

(4) By (2),
\[
 \operatorname{gr}_kf\operatorname{gr}_kf^{-1}=\operatorname{gr}_kf^{-1}\operatorname{gr}_kf=1.
\]
By (3) for $f^{-1}$ and $f\cdot S$, $(\operatorname{gr}_kf^{-1})\cdot\operatorname{gr}_k(f\cdot S)\subseteq\operatorname{gr}_kS$; apply $\operatorname{gr}_kf$ and (3) for $f$.

(5) For $s\in A\wedge U_{k,i}$ and $x=P_{k,i}s$, $\operatorname{gr}_kf\,x=P_{k,i}fs=P_{k,i}s=x$; for $s\in B\wedge U_{k,i}$, $\operatorname{gr}_kf\,x=P_{k,i}fs=0$. So $\ker(\operatorname{gr}_kf-1)\in\mathfrak L$ contains every finite sum defining $\operatorname{gr}_kA$, hence $\operatorname{gr}_kA$; likewise $\ker\operatorname{gr}_kf\supseteq\operatorname{gr}_kB$.

Then $\operatorname{gr}_kA\wedge\operatorname{gr}_kB=0$, and $\lambda(\operatorname{gr}_kA)+\lambda(\operatorname{gr}_kB)=\lambda(A)+\lambda(B)=1$ (Lemma~\ref{gm:lem:grparts}(1)); so $\operatorname{gr}_kA\vee\operatorname{gr}_kB=W$ by modularity and Lemma~\ref{c0:lem:lambda}(3).
\end{proof}

\begin{definition}\label{gm:def:degenlim}
Let $x,x_0$ be points of $\mathcal M$ and $f,f_0$ definable maps. Then $x\rightsquigarrow x_0$ \emph{along $\mathsf D$} if $\mathrm d(\operatorname{gr}_k(x_{\ge a}),x_{0,\ge a})\to0$ ($k\to\infty$) for every $a\in\R$; $f\rightsquigarrow f_0$ \emph{along $\mathsf D$} if $f$ is $\mathsf D$-graded and $\|\operatorname{gr}_kf-f_0\|\to0$.

For definable automorphisms $u,u_0$, $u\rightsquigarrow u_0$ \emph{as automorphisms} if $u\rightsquigarrow u_0$ and $u^{-1}\rightsquigarrow u_0^{-1}$.
\end{definition}

\begin{lemma}[Limits]\label{gm:lem:limits}
Let $x,x_0,y,y_0$ be points, $f,f_0,g,g_0,f_n,f_{0,n}$ definable maps, $u,u_0$ definable automorphisms and $c\ge0$; all limits are along $\mathsf D$.
\begin{enumerate}
\item If $x$ is split by $(n^+,n^-)$, then $x\rightsquigarrow x$.
\item If $x_0$ is split by $(n^+,n^-)$, $\operatorname{law}(x)=\operatorname{law}(x_0)$ and $x\boxplus n^+=x_0\boxplus n^+$, then $x\rightsquigarrow x_0$.
\item If $x\rightsquigarrow x_0$, $y\rightsquigarrow y_0$ and $x,y$ are $c$-close, then $x_0,y_0$ are $c$-close.
\item If $f\rightsquigarrow f_0$, $x\rightsquigarrow x_0$, $y\rightsquigarrow y_0$ and $f$ moves $x$ into $y$ within $c$, then $f_0$ moves $x_0$ into $y_0$ within $c$.
\item If $u\rightsquigarrow u_0$ as automorphisms and $x\rightsquigarrow x_0$, then $u\cdot x\rightsquigarrow u_0\cdot x_0$.
\item $1\rightsquigarrow1$. If $f\rightsquigarrow f_0$ and $g\rightsquigarrow g_0$, then $f+g\rightsquigarrow f_0+g_0$, $af\rightsquigarrow af_0$ ($a\in K$) and $fg\rightsquigarrow f_0g_0$. Limits as automorphisms are preserved by products and inverses.
\item If $f$ is $\mathsf D$-graded, $f_n\rightsquigarrow f_{0,n}$ for all $n$, $\|f_n-f\|\to0$ and $\|f_{0,n}-f_0\|\to0$, then $f\rightsquigarrow f_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every step $x_{\ge a}$ is split, and $\operatorname{gr}_k(x_{\ge a})=x_{\ge a}$ by Lemma~\ref{gm:lem:grparts}(2).

(2) Let
\[
 a\in\R,\qquad \epsilon=2^{-k},\qquad Z=(x_0\boxplus n^+)_{\ge a+i\epsilon}.
\]
By Lemma~\ref{cm:lem:sumlaw}(2), $x_{\ge a}\wedge U_{k,i}\subseteq(x\boxplus n^+)_{\ge a+i\epsilon}=Z$. The point $x_0\boxplus n^+$ is split (Lemma~\ref{gm:lem:split}(3)), so $P_{k,i}\cdot Z\subseteq Z$; and
\[
 P_{k,i}\cdot W=C_{k,i}\subseteq C((-\infty,(i+1)\epsilon])=n^-_{\ge-(i+1)\epsilon}.
\]
By Lemma~\ref{cm:lem:sumlaw}(2) and Lemma~\ref{gm:lem:split}(4),
\[
 P_{k,i}(x_{\ge a}\wedge U_{k,i})\subseteq Z\wedge n^-_{\ge-(i+1)\epsilon}\subseteq\bigl((x_0\boxplus n^+)\boxplus n^-\bigr)_{\ge a-\epsilon}=x_{0,\ge a-\epsilon}.
\]
So $A=\operatorname{gr}_k(x_{\ge a})$ and $B=x_{0,\ge a}$ lie in $B'=x_{0,\ge a-\epsilon}$, and $\lambda(A)=\lambda(x_{\ge a})=\lambda(B)$ (Lemma~\ref{gm:lem:grparts}(1), equal laws). Hence
\[
 \mathrm d(A,B)=2\lambda(A\vee B)-\lambda(A)-\lambda(B)\le2\bigl(\lambda(x_{0,\ge a-2^{-k}})-\lambda(x_{0,\ge a})\bigr)\xrightarrow[k\to\infty]{}0
\]
by left continuity of $b\mapsto\lambda(x_{0,\ge b})$ (\S\ref{rp:sss:points}).

(3) By Lemma~\ref{gm:lem:grparts}(1), $\operatorname{gr}_k(x_{\ge a})\subseteq\operatorname{gr}_k(y_{\ge a-c})$; Lemma~\ref{gm:lem:defmaps}(5) gives $x_{0,\ge a}\subseteq y_{0,\ge a-c}$. Exchange $x$ and $y$.

(4) Let $A_k=\operatorname{gr}_k(x_{\ge a})$. By Lemma~\ref{gm:lem:grmaps}(3) and Lemma~\ref{gm:lem:grparts}(1),
\[
 (\operatorname{gr}_kf)\cdot A_k\subseteq\operatorname{gr}_k(f\cdot x_{\ge a})\subseteq\operatorname{gr}_k(y_{\ge a-c}),
\]
and by Lemma~\ref{gm:lem:defmaps}(1),(2) and Lemma~\ref{lem:symdist},
\begin{equation}\label{gm:eq:grconv}
 \mathrm d\bigl((\operatorname{gr}_kf)\cdot A_k,f_0\cdot x_{0,\ge a}\bigr)\le2\|\operatorname{gr}_kf-f_0\|+\mathrm d(A_k,x_{0,\ge a})\to0 .
\end{equation}
Lemma~\ref{gm:lem:defmaps}(5) gives $f_0\cdot x_{0,\ge a}\subseteq y_{0,\ge a-c}$.

(5) By Lemma~\ref{gm:lem:grmaps}(4),
\[
 \operatorname{gr}_k((u\cdot x)_{\ge a})=(\operatorname{gr}_ku)\cdot\operatorname{gr}_k(x_{\ge a}),
\]
and \eqref{gm:eq:grconv} for $f=u$, $f_0=u_0$ gives $\mathrm d(\operatorname{gr}_k((u\cdot x)_{\ge a}),(u_0\cdot x_0)_{\ge a})\to0$.

(6) Sums, scalar multiples and products of $\mathsf D$-graded maps are $\mathsf D$-graded. By Lemma~\ref{gm:lem:grmaps}(2) and Lemma~\ref{gm:lem:defmaps}(2),
\[
 \|\operatorname{gr}_k(fg)-f_0g_0\|=\|(\operatorname{gr}_kf-f_0)\operatorname{gr}_kg+f_0(\operatorname{gr}_kg-g_0)\|\le\|\operatorname{gr}_kf-f_0\|+\|\operatorname{gr}_kg-g_0\|,
\]
and, by the same two lemmas,
\[
\begin{aligned}
 &\|\operatorname{gr}_k(f+g)-(f_0+g_0)\|\le\|\operatorname{gr}_kf-f_0\|+\|\operatorname{gr}_kg-g_0\|,\\
 &\|\operatorname{gr}_k(af)-af_0\|=\|a(\operatorname{gr}_kf-f_0)\|\le\|\operatorname{gr}_kf-f_0\| ;
\end{aligned}
\]
$\operatorname{gr}_k1=1$. For automorphisms: if $u\rightsquigarrow u_0$ and $v\rightsquigarrow v_0$ as automorphisms, then $uv\rightsquigarrow u_0v_0$ and $(uv)^{-1}=v^{-1}u^{-1}\rightsquigarrow v_0^{-1}u_0^{-1}=(u_0v_0)^{-1}$ by the product rule, and $u^{-1}\rightsquigarrow u_0^{-1}$, $(u^{-1})^{-1}=u\rightsquigarrow u_0=(u_0^{-1})^{-1}$ by definition.

(7) By Lemma~\ref{gm:lem:grmaps}(2),(3) for the $\mathsf D$-graded map $f-f_n$,
\[
 \|\operatorname{gr}_kf-f_0\|\le\|f-f_n\|+\|\operatorname{gr}_kf_n-f_{0,n}\|+\|f_{0,n}-f_0\| ;
\]
choose $n$, then $k$.
\end{proof}

For a torus datum $\mathsf N=(y^+,y^-,C')$ and a simple $\varphi:\R\to K$ write $T^{\mathsf N}_\varphi=T^{C'}_\varphi$ and $P^{\mathsf N}_E=P_E$ for the cell system $C'$; by Lemma~\ref{gm:lem:fcalc}(3), $\tau^{\mathsf N}_{D,t}=T^{\mathsf N}_\varphi$ for $\varphi(a)=t^{\lfloor ap^D\rfloor}$.

\begin{lemma}[Torus operators]\label{gm:lem:torlim}
Let $\mathsf N=(y^+,y^-,C')$ and $\mathsf N_\circ=(y^+_\circ,y^-_\circ,C'_\circ)$ be torus data on $\mathcal M$ with $\operatorname{law}(y^+)=\operatorname{law}(y^+_\circ)=\nu$, where $\nu(\{a\})=0$ for all $a\in\R$. Assume that $n^+$ is split by $(y^+,y^-)$, $y^+\rightsquigarrow y^+_\circ$ and $y^-\rightsquigarrow y^-_\circ$ along $\mathsf D$.

Then, along $\mathsf D$, $P^{\mathsf N}_E\rightsquigarrow P^{\mathsf N_\circ}_E$ for every Borel $E\subseteq\R$, $T^{\mathsf N}_\varphi\rightsquigarrow T^{\mathsf N_\circ}_\varphi$ for every simple $\varphi:\R\to K$, and $\tau^{\mathsf N}_{D,t}\rightsquigarrow\tau^{\mathsf N_\circ}_{D,t}$ as automorphisms ($D\in\N$, $t\in K^\times$).
\end{lemma}

\begin{proof}
Every step of $n^+$ is split by $(y^+,y^-)$; so every $P^{\mathsf N}_E$, and every $T^{\mathsf N}_\varphi$, is $\mathsf D$-graded. Let $\mathcal A$ be the set of Borel $E$ with $P^{\mathsf N}_E\rightsquigarrow P^{\mathsf N_\circ}_E$.

\emph{Half-lines.} Let $a\in\R$. As $\nu(\{a\})=0$, $C'((-\infty,a))=C'((-\infty,a])=y^-_{\ge-a}$ (equal length and inclusion), and likewise for $\mathsf N_\circ$. So $P=P^{\mathsf N}_{[a,\infty)}$ is the identity on $y^+_{\ge a}$ and $0$ on $y^-_{\ge-a}$, $y^+_{\ge a}\oplus y^-_{\ge-a}=W$, and the same holds for $P_\circ=P^{\mathsf N_\circ}_{[a,\infty)}$. By Lemma~\ref{gm:lem:grmaps}(5) and Lemma~\ref{gm:lem:defmaps}(3),
\[
 \|\operatorname{gr}_kP-P_\circ\|\le\mathrm d\bigl(\operatorname{gr}_k(y^+_{\ge a}),y^+_{\circ,\ge a}\bigr)+\mathrm d\bigl(\operatorname{gr}_k(y^-_{\ge-a}),y^-_{\circ,\ge-a}\bigr)\to0 .
\]
So $[a,\infty)\in\mathcal A$.

\emph{Closure.} By Lemma~\ref{gm:lem:fcalc}(2), $P_\R=1$, $P_{\R\smallsetminus E}=1-P_E$ and $P_{E\cap F}=P_EP_F$ for both data; by Lemma~\ref{gm:lem:limits}(6), $\mathcal A$ contains $\R$ and is closed under complements and finite intersections.

If $E_n\in\mathcal A$ and $E_n\uparrow E$ or $E_n\downarrow E$, then $\nu(E_n\triangle E)\to0$, so $\|P^{\mathsf N}_{E_n}-P^{\mathsf N}_E\|\to0$ and $\|P^{\mathsf N_\circ}_{E_n}-P^{\mathsf N_\circ}_E\|\to0$ (Lemma~\ref{gm:lem:defmaps}(4); $\lambda\circ C'=\lambda\circ C'_\circ=\nu$), and $E\in\mathcal A$ by Lemma~\ref{gm:lem:limits}(7).

Hence $\mathcal A$ is a $\sigma$-algebra containing all half-lines $[a,\infty)$, i.e.\ all Borel sets.

\emph{Simple functions.} $T^{\mathsf N}_\varphi=\sum_cc\,P^{\mathsf N}_{\varphi^{-1}(c)}$, and Lemma~\ref{gm:lem:limits}(6) applies. Finally $(\tau^{\mathsf N}_{D,t})^{-1}=\tau^{\mathsf N}_{D,t^{-1}}$ (Lemma~\ref{rp:lem:torus}(1)), likewise for $\mathsf N_\circ$, and both are of the form $T_\varphi$ with simple $\varphi$ (Lemma~\ref{gm:lem:fcalc}(3): $t$ has finite order).
\end{proof}

\emph{The degeneration datum.} Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with coordinate cell system $C$, and let $\mathsf N^{(v)}=(\gamma_v)_*\mathsf N_0$ ($v\in V^\circ_m$) be the torus data of \S\ref{gm:sss:move}, with points $\zeta\langle e_0+v\rangle$, $\zeta H_0(1)$. Let $d\ge1$, $q\ge0$, $u_1,\dots,u_q\in V^\circ_m$ with $(u_r)_l=0$ for $l\ge d$, and $\mathsf S=\{d+1,\dots,d+q\}$. Let $\varpi,g\in\operatorname{End}(V_m)$ be given by
\[
 \varpi e_{d+r}=u_r,\qquad ge_{d+r}=e_{d+r}-u_r\quad(1\le r\le q),\qquad \varpi e_l=ge_l=e_l\quad(l\notin\mathsf S).
\]
As $u_r\in V_{\{1,\dots,d-1\}}$ is fixed by $\varpi$ and $g$, $\varpi^2=\varpi$, $g\in\Gamma_m$ with $g^{-1}e_{d+r}=e_{d+r}+u_r$, $(\varpi v)_0=v_0$, $\varpi V^\circ_m\subseteq V^\circ_m$, $gH_{\mathsf S}=H_{\mathsf S}$, and
\[
 \varpi V_m=H_{\mathsf S},\qquad \ker\varpi=gV_{\mathsf S}\subseteq H_0(1),\qquad V_m=gV_{\mathsf S}\oplus H_{\mathsf S} ;
\]
indeed $\varpi v=\sum_{l\notin\mathsf S}v_le_l+\sum_rv_{d+r}u_r$ vanishes if and only if $v=\sum_rv_{d+r}(e_{d+r}-u_r)$. The \emph{degeneration datum} of $(u_r)$ is the torus datum $\mathsf D_\varpi=g_*\mathsf N_{\mathbb 1_{\mathsf S}}$ (Lemma~\ref{rp:lem:torus}(2)); by Lemma~\ref{gm:lem:grtori}(1) and (G4) its points are $\zeta(gV_{\mathsf S})=\zeta\ker\varpi$ and $\zeta H_{\mathsf S}=\zeta\varpi V_m$. For a vector $\iota$-word $\mathfrak x=((x_r,t_r))_r$ put $\varpi\mathfrak x=((\varpi x_r,t_r))_r$.

\begin{lemma}\label{gm:lem:degsplit}
If $N$ is admissible and $N=(N\cap\ker\varpi)+(N\cap H_{\mathsf S})$, then $\zeta N$ is split by $(\zeta\ker\varpi,\zeta H_{\mathsf S})$.
\end{lemma}

\begin{proof}
As $g^{-1}H_{\mathsf S}=H_{\mathsf S}$, $g^{-1}N=(g^{-1}N\cap V_{\mathsf S})+(g^{-1}N\cap H_{\mathsf S})$, and $g^{-1}N$ is admissible. By Lemma~\ref{gm:lem:fixcalc}(3), $\zeta(g^{-1}N)$ is split by $(\zeta V_{\mathsf S},\zeta H_{\mathsf S})$. Apply $g$: by (G4) and Lemma~\ref{gm:lem:split}(6), $\zeta N$ is split by $(\zeta gV_{\mathsf S},\zeta gH_{\mathsf S})$.
\end{proof}

\begin{proposition}[Degeneration]\label{gm:prop:degen}
In this situation, along $\mathsf D_\varpi$:
\begin{enumerate}
\item for $v\in V^\circ_m$, $\zeta\langle e_0+v\rangle\rightsquigarrow\zeta\langle e_0+\varpi v\rangle$, $\zeta H_0(1)\rightsquigarrow\zeta H_0(1)$, and $\tau^{(v)}_{D,t}\rightsquigarrow\tau^{(\varpi v)}_{D,t}$ as automorphisms ($D\in\N$, $t\in K^\times$);
\item $T_{\varphi\circ h_{e_0}}\rightsquigarrow T_{\varphi\circ h_{e_0}}$ for every simple $\varphi:\R\to K$;
\item for every set $\iota$, vector $\iota$-word $\mathfrak x$, $D\in\N$ and $\theta\in\iota$, $\omega_D(\mathfrak x)_\theta\rightsquigarrow\omega_D(\varpi\mathfrak x)_\theta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As $\ker\varpi\subseteq H_0(1)$, $H_0(1)=\ker\varpi\oplus(H_0(1)\cap H_{\mathsf S})$ (modular law); by Lemma~\ref{gm:lem:degsplit} and Lemma~\ref{gm:lem:limits}(1), $\zeta H_0(1)\rightsquigarrow\zeta H_0(1)$. Let $w=e_0+v$ and $w_\circ=e_0+\varpi v=\varpi w\in H_{\mathsf S}$; by Lemma~\ref{gm:lem:degsplit}, $\zeta\langle w_\circ\rangle$ is split.

Both $\langle w\rangle=L_{m+1}(\gamma_v e_0)$ and $\langle w_\circ\rangle=L_{m+1}(\gamma_{\varpi v}e_0)$ are standard for $\gamma_v$, resp.\ $\gamma_{\varpi v}$; by (G3) and Lemma~\ref{gm:lem:datum}(2) both points are normal of variance $(m+1)\kappa$, so they have the law $\nu=\mathcal N(0,(m+1)\kappa)$.

As $\langle w\rangle\cap\ker\varpi=\langle w_\circ\rangle\cap\ker\varpi=0$ ($\ker\varpi\subseteq H_0(1)$, $w_0=(w_\circ)_0=1$) and $w-w_\circ\in\ker\varpi$, Lemma~\ref{gm:lem:datum}(1) gives
\[
 \zeta\langle w\rangle\boxplus\zeta\ker\varpi=\zeta(\langle w\rangle+\ker\varpi)=\zeta(\langle w_\circ\rangle+\ker\varpi)=\zeta\langle w_\circ\rangle\boxplus\zeta\ker\varpi .
\]
By Lemma~\ref{gm:lem:limits}(2), $\zeta\langle w\rangle\rightsquigarrow\zeta\langle w_\circ\rangle$. Next, $\zeta\ker\varpi$ is split by $(\zeta\langle e_0\rangle,\zeta H_0(1))$ (Lemma~\ref{gm:lem:fixcalc}(3) with $S=\{0\}$, as $\ker\varpi\subseteq H_0(1)$), and $\gamma_v$ fixes $\ker\varpi\subseteq H_0(1)$ pointwise; by (G4) and Lemma~\ref{gm:lem:split}(6), $\zeta\ker\varpi=\gamma_v\cdot\zeta\ker\varpi$ is split by the points of $\mathsf N^{(v)}$.

The data $\mathsf N^{(v)}$, $\mathsf N^{(\varpi v)}$ have up-points of law $\nu$ without atoms ($\kappa>0$); Lemma~\ref{gm:lem:torlim} applies.

(2) The cell system of $\mathsf N_0=\mathsf N^{(0)}$ is $C\circ h_{e_0}^{-1}$, so $T_{\varphi\circ h_{e_0}}=T^{\mathsf N_0}_\varphi$ (\S\ref{gm:sss:fcalc}); apply Lemma~\ref{gm:lem:torlim} to $\mathsf N=\mathsf N_\circ=\mathsf N^{(0)}$, $\varpi0=0$, whose hypotheses were checked in (1).

(3) Let $\mathfrak x=((x_r,t_r))_{r\le q'}$, $J=\{r:t_r(\theta)\ne0\}$ and $v_r=\sum_{r'\le r,\,r'\in J}x_{r'}$; the partial sums of $\varpi\mathfrak x$ are $\varpi v_r$. By Lemma~\ref{gm:lem:exactword},
\[
 \omega_D(\mathfrak x)_\theta=\Bigl(\prod_{r\in J}\bigl(\tau^{(v_{r-1})}_{D,t_r(\theta)}\bigr)^{-1}\tau^{(v_r)}_{D,t_r(\theta)}\Bigr)\cdot\zeta\langle e_0+v_{q'}\rangle,
\]
and $\omega_D(\varpi\mathfrak x)_\theta$ is the same expression with $\varpi v_r$ in place of $v_r$. By (1) and Lemma~\ref{gm:lem:limits}(6), the products converge as automorphisms, and Lemma~\ref{gm:lem:limits}(5) and part (1) for $v=v_{q'}$ give the assertion.
\end{proof}

\begin{theorem}[Degeneration property]\label{gm:thm:degen}
Every Gaussian model $X$ of level $m$ and variance $\kappa$ on a filtered space $\Omega$ over $K$, with its coordinate cell system, has the degeneration property (Dg).
\end{theorem}

\begin{proof}
Let $\mathfrak w=((u_r,t_r))_{r\le q}$ be a vector $\iota$-word, $\mathfrak b=\mathfrak w^{[d]}$ a resolution and $\pi$ a permutation of $\{1,\dots,q\}$. With $\varpi$ as above, $\varpi e_{d+r}=u_r$, so $\varpi\mathfrak b=\mathfrak w$ and $\varpi(\pi\mathfrak b)=\pi\mathfrak w$. By Proposition~\ref{gm:prop:degen}(3), for all $D\in\N$ and $\theta\in\iota$, along $\mathsf D_\varpi$,
\[
 \omega_D(\mathfrak b)_\theta\rightsquigarrow\omega_D(\mathfrak w)_\theta,\qquad \omega_D(\pi\mathfrak b)_\theta\rightsquigarrow\omega_D(\pi\mathfrak w)_\theta .
\]
If $\omega_D(\mathfrak b)_\theta$ and $\omega_D(\pi\mathfrak b)_\theta$ are $cp^{-D}$-close for $D\ge D_0$ and all $\theta$, so are $\omega_D(\mathfrak w)_\theta$ and $\omega_D(\pi\mathfrak w)_\theta$, by Lemma~\ref{gm:lem:limits}(3).

If $\omega_D(\mathfrak b)_\theta$ is $(c,D)$-fixed along $e_0$ for $D\ge D_0$ and all $\theta$, then for every simple $p^{-D}$-periodic $\varphi$, $T_{\varphi\circ h_{e_0}}$ moves $\omega_D(\mathfrak b)_\theta$ into itself within $cp^{-D}$; by Proposition~\ref{gm:prop:degen}(2) and Lemma~\ref{gm:lem:limits}(4) for $x=y=\omega_D(\mathfrak b)_\theta$, $T_{\varphi\circ h_{e_0}}$ moves $\omega_D(\mathfrak w)_\theta$ into itself within $cp^{-D}$.

So $\omega_D(\mathfrak w)_\theta$ is $(c,D)$-fixed along $e_0$, with the same $c$ and $D_0$.
\end{proof}

\subsection{Saturated interpolation on \texorpdfstring{$\mathbb P^1(K)$}{P1(K)}}\label{gm:sss:sat}
We prove that every filtered space over $K$ has the interpolation properties (J1), (J2) of Definition~\ref{gm:def:interpprops} (Theorem~\ref{gm:thm:J12}). We use the saturated finite interpolation $I^\sharp$ of \S\ref{gm:sss:model} at every $s\in\mathbb P^1(K)$, nodes included. The modules $B_n(\mathfrak d,d)$ are saturated: a form may be cancelled from their elements (Lemma~\ref{gm:lem:satur}).

Hence the length of every step of $I^\sharp(\mathfrak d;s)$ does not depend on $s$, and an inclusion of modules together with an identity off the nodes gives the identity at every $s$ (Lemma~\ref{gm:lem:satfib}). In this way the mean, the Lipschitz bound, the independence of $r$, the translation by integers and the Frobenius identity of \S\ref{rp:sss:interp} pass to all $s$ (Lemma~\ref{gm:lem:satcalc}), and the projective interpolation exists at all $s$ (Proposition~\ref{gm:prop:satproj}).

For (J2), the cells of a torus datum decompose all modules of the construction (Lemmas~\ref{gm:lem:graded}, \ref{gm:lem:leveladd}). Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$ ($p$ odd), with lattice $\mathfrak L$; we use the notation of \S\ref{rp:sss:interp} and of the paragraph before Definition~\ref{gm:def:model}.

\emph{Nodes in $\mathbb P^1(K)$.} For $v\in K$ put $m_v=Y$, and put $m_\infty=X$; so $(l_v,m_v)$ is a basis of $S_1$ with $m_v(v)\ne0$ for every $v\in\mathbb P^1(K)$, and $c^v_j(f)$ denotes the coordinates of $f\in P_n$ in the basis $l_v^jm_v^{n-j}$. The argument of \S\ref{gm:sss:model} with $m_\infty=X$ gives $C^r_\infty(z)_n=\{f:\ c^\infty_j(f)\in z_{\ge r-j}\ (j\le n)\}$.

The identity \eqref{rp:eq:taylor}, Lemmas~\ref{rp:lem:units}, \ref{rp:lem:finint}, \ref{rp:lem:nodes}(1)--(3) and~\ref{rp:lem:Lip} and their proofs hold for node sets $N\subseteq\mathbb P^1(K)$; Lemma~\ref{rp:lem:nodes}(4) holds for $N\subseteq\mathbb P^1(\F_p)$: for $v=\infty$ the substitution $X\mapsto-Y$, $Y\mapsto X$ replaces $X\mapsto X-vY$, it preserves $\Lambda=K[X^{\mathfrak q},Y^{\mathfrak q}]$, and $F^*_{\mathfrak q}l_\infty=-Y^{\mathfrak q}=l_\infty^{\mathfrak q}$ as $\mathfrak q$ is odd.

For $v\in N$ and $h\in S_k$ with $h(v)\ne0$ we use Lemma~\ref{rp:lem:units} in the form: $hf\in C^r_v(z)_{n+k}$ if and only if $f\in C^r_v(z)_n$.

Fix an interpolation datum $\mathfrak d=(N,z,r)$ with $N\subseteq\mathbb P^1(K)$, $\rho=|N|r$, $A_n=A_n(\mathfrak d)$, $B_n(d)=B_n(\mathfrak d,d)$. For $d\in\Z$ and $s\in\mathbb P^1(K)$ let
\[
 F_d(\mathfrak d;s)=\bigvee_{n\ge0}\operatorname{ev}_sB_n(\mathfrak d,d),\qquad\text{so}\qquad I^\sharp(\mathfrak d;s)_{\ge a}=F_{\rho-\lceil a\rceil}(\mathfrak d;s).
\]
From \S\ref{gm:sss:model}: $B_n(d)\subseteq B_n(d+1)$; $\ell B_n(d)\subseteq B_{n+1}(d)$ for $\ell\in S_1$; $B_n(d)=0$ for $d<0$; and
\begin{equation}\label{gm:eq:piN}
 \pi_NP_n\subseteq S_nA_{2\rho}\subseteq A_{n+2\rho},\qquad B_n(d)=P_n\quad(d\ge2\rho),
\end{equation}
as $\pi_Nx\in A_{2\rho}$ for $x\in W$ and $S_kA_e\subseteq A_{e+k}$ (Lemma~\ref{rp:lem:units}). For $d\ge0$ put $d_0=\min(d,2\rho)$ and $j_n(d)=n+2\rho-d_0\ge n$; so $B_n(d)=\{f\in P_n:\pi_Nf\in S_{j_n(d)}A_{d_0}\}$. For a set $A$ and $h\in S_k$, $hA\subseteq S_kA$, and $S_kA=\sum_ib_iA$ for every basis $(b_i)$ of $S_k$.

\begin{lemma}[Saturation]\label{gm:lem:satur}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, $0\ne\ell\in S_1$, $d\in\Z$ and $n\ge0$.
\begin{enumerate}
\item $S_{k+1}A_e\cap\ell A_{e+k}=\ell S_kA_e$ for $e,k\ge0$.
\item $B_{n+1}(d)\cap\ell P_n=\ell B_n(d)$. Hence, if $0\ne h\in S_k$, $f\in P_n$ and $hf\in B_{n+k}(d)$, then $f\in B_n(d)$.
\item For $s\in\mathbb P^1(K)$, $\lambda(\operatorname{ev}_sB_n(d))=\lambda(B_n(d))-\lambda(B_{n-1}(d))$ ($B_{-1}(d)=0$). Hence
\[
 \lambda\bigl(F_d(\mathfrak d;s)\bigr)=\sup_{n\ge0}\bigl(\lambda(B_n(d))-\lambda(B_{n-1}(d))\bigr)
\]
does not depend on $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\ell S_kA_e\subseteq S_{k+1}A_e$, and $S_kA_e\subseteq A_{e+k}$. Conversely, $K$ is infinite, so there is $q\in\mathbb P^1(K)\smallsetminus N$ with $\ell(q)\ne0$; put $m=l_q$. Then $(\ell,m)$ is a basis of $S_1$, $S_{k+1}=\ell S_k+Km^{k+1}$, and
\[
 S_{k+1}A_e=\ell S_kA_e+m^{k+1}A_e .
\]
Let $x=\ell y+m^{k+1}g=\ell f_1$ with $y\in S_kA_e$, $g\in A_e$, $f_1\in A_{e+k}$, and let $s_\ell$ be the zero of $\ell$; $m(s_\ell)\ne0$. Then
\[
 m(s_\ell)^{k+1}\operatorname{ev}_{s_\ell}g=\operatorname{ev}_{s_\ell}(\ell(f_1-y))=0,
\]
so $g=\ell g_2$ with $g_2\in P_{e-1}$ (Lemma~\ref{rp:lem:linalg}(3); $g=0$ if $e=0$). As $\ell$ has a left inverse (Lemma~\ref{rp:lem:linalg}(2)),
\[
 \ell m^{k+1}g_2=\ell(f_1-y)\ \Longrightarrow\ m^{k+1}g_2=f_1-y\in A_{e+k}\ \Longrightarrow\ g_2\in A_{e-1},
\]
the last step by Lemma~\ref{rp:lem:units} at each $v\in N$, as $m(v)\ne0$. Hence $m^{k+1}g=\ell m^k(mg_2)$ with $mg_2\in A_e$, and $x=\ell(y+m^kmg_2)\in\ell S_kA_e$.

(2) $\ell B_n(d)\subseteq B_{n+1}(d)\cap\ell P_n$. Conversely let $\ell f\in B_{n+1}(d)$, $f\in P_n$; we may assume $d\ge0$, as for $d<0$, $B_{n+1}(d)=0\Rightarrow\ell f=0\Rightarrow f=0\in B_n(d)$ ($\ell$ is injective, Lemma~\ref{rp:lem:linalg}(2)). Put $j=j_n(d)$. Then $\pi_N\ell f\in S_{j+1}A_{d_0}$, and $\pi_Nf\in A_{n+2\rho}=A_{d_0+j}$ by \eqref{gm:eq:piN}.

By (1), $\ell\pi_Nf\in\ell S_jA_{d_0}$, so $\pi_Nf\in S_jA_{d_0}$ ($\ell$ is injective), i.e.\ $f\in B_n(d)$. Over the algebraically closed field $K$, $h$ is a product of linear forms; cancel them one at a time.

(3) By (2) and Lemma~\ref{rp:lem:linalg}(3),
\[
 B_n(d)\cap\operatorname{ev}_s^{-1}(0)=B_n(d)\cap l_sP_{n-1}=l_sB_{n-1}(d),
\]
and $\lambda(l_sB_{n-1}(d))=\lambda(B_{n-1}(d))$ (Lemma~\ref{rp:lem:linalg}(2)). Lemma~\ref{rp:lem:linalg}(1) gives the identity. The sets $\operatorname{ev}_sB_n(d)$ increase with $n$, and $\lambda(\bigvee_n\operatorname{ev}_sB_n(d))=\lim_n\lambda(\operatorname{ev}_sB_n(d))$ (Lemma~\ref{c0:lem:lambda}(6)).
\end{proof}

\begin{lemma}[Fibres]\label{gm:lem:satfib}
Let $\mathfrak d=(N,z,r)$, $\mathfrak d'=(N',z',r')$ be interpolation data with $N,N'\subseteq\mathbb P^1(K)$, $\rho'=|N'|r'$, and $s\in\mathbb P^1(K)$.
\begin{enumerate}
\item For $s_0\notin N$ and $a\in\R$, $\lambda(I^\sharp(\mathfrak d;s)_{\ge a})=\lambda(I(\mathfrak d;s_0)_{\ge a})$. So $I^\sharp(\mathfrak d;s)$ is a $\rho$-integral point with $\operatorname{law}(I^\sharp(\mathfrak d;s))=\operatorname{law}(I(\mathfrak d;s_0))$ and mean $\sum_{v\in N}\bar z_v$.
\item Let $c\in\Z$ and $0\ne h\in S_k$. If $hB_n(\mathfrak d,d)\subseteq B_{n+k}(\mathfrak d',d+c)$ for all $n\ge0$ and $d\in\Z$, then
\[
 I^\sharp(\mathfrak d;s)_{\ge a}\subseteq I^\sharp(\mathfrak d';s)_{\ge a+\rho'-\rho-c}\qquad(a\in\R).
\]
\item Let $c\in\Z$ and $0\ne h\in S_k$ with $hB_n(\mathfrak d,d)\subseteq B_{n+k}(\mathfrak d',d+c)$ for $n\ge0$ and $0\le d<2\rho$, and let $s_0\notin N\cup N'$ with $\lambda(I(\mathfrak d;s_0)_{\ge a})=\lambda(I(\mathfrak d';s_0)_{\ge a+\rho'-\rho-c})$ for all $a$. Then $I^\sharp(\mathfrak d;s)_{\ge a}=I^\sharp(\mathfrak d';s)_{\ge a+\rho'-\rho-c}$ for all $s$ and $a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{gm:lem:satur}(3) and \eqref{gm:eq:satoff}, $\lambda(F_d(\mathfrak d;s))=\lambda(F_d(\mathfrak d;s_0))=\lambda(I(\mathfrak d;s_0)_{\ge\rho-d})$. The point $I^\sharp(\mathfrak d;s)$ is $\rho$-integral (\S\ref{gm:sss:model}); the law of a point is determined by the lengths of its steps, and Lemma~\ref{rp:lem:finint}(4) gives the mean.

(2) Put $d=\rho-\lceil a\rceil$, so $d+c=\rho'-\lceil a+\rho'-\rho-c\rceil$. If $f\in B_n(\mathfrak d,d)$, then $hf\in B_{n+k}(\mathfrak d',d+c)$, so $f\in B_n(\mathfrak d',d+c)$ by Lemma~\ref{gm:lem:satur}(2). Hence $\operatorname{ev}_sB_n(\mathfrak d,d)\subseteq F_{d+c}(\mathfrak d';s)$ for all $n$, and $F_d(\mathfrak d;s)\subseteq F_{d+c}(\mathfrak d';s)$.

(3) Let $d=\rho-\lceil a\rceil$ and $a'=a+\rho'-\rho-c$. By Lemma~\ref{gm:lem:satur}(3) and \eqref{gm:eq:satoff}, both $\lambda(I^\sharp(\mathfrak d;s)_{\ge a})$ and $\lambda(I^\sharp(\mathfrak d';s)_{\ge a'})$ do not depend on $s$, and they are equal at $s_0$. If $0\le d<2\rho$, the argument of (2) gives $I^\sharp(\mathfrak d;s)_{\ge a}\subseteq I^\sharp(\mathfrak d';s)_{\ge a'}$, and Lemma~\ref{c0:lem:lambda}(3) gives equality.

If $d\ge2\rho$, $I^\sharp(\mathfrak d;s)_{\ge a}=W$ by \eqref{gm:eq:piN}, so $\lambda(I^\sharp(\mathfrak d';s)_{\ge a'})=1$ and this step is $W$. If $d<0$, both steps have length $0$.
\end{proof}

For a point $x$ and $k\in\Z$ let $x[k]$ be the point with $x[k]_{\ge b}=x_{\ge b-k}$. For a tuple of points $z=(z_v)_{v\in N}$ and $k\in\Z^N$ write $z[k]=(z_v[k_v])_v$, and $\mathfrak q\cdot z=(\mathfrak q\cdot z_v)_v$.

\begin{lemma}[Calculus at all points]\label{gm:lem:satcalc}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, and $s\in\mathbb P^1(K)$.
\begin{enumerate}
\item If $z'=(z'_v)$ are $r$-integral with $z_{v,\ge a}\subseteq z'_{v,\ge a}$ for all $v,a$, then $I^\sharp(N,z,r;s)_{\ge a}\subseteq\allowbreak I^\sharp(N,z',r;s)_{\ge a}$.
\item $I^\sharp(N,z,r';s)=I^\sharp(N,z,r;s)$ for $r'\ge r$.
\item If $k\in\Z^N$ and every $z_v$ is $r_0$-integral with $r\ge r_0+\max_v|k_v|$, then $I^\sharp(N,z[k],r;s)=I^\sharp(N,z,r;s)[\textstyle\sum_vk_v]$.
\item For $r$-integral $z'=(z'_v)$, $\operatorname{dist}\bigl(I^\sharp(N,z,r;s),I^\sharp(N,z',r;s)\bigr)\le\sum_{v\in N}\operatorname{dist}(z_v,z'_v)$.
\item If $N\subseteq\mathbb P^1(\F_p)$ and $\mathfrak q=p^e$, then $I^\sharp(N,\mathfrak q\cdot z,\mathfrak qr;s)=\mathfrak q\cdot I^\sharp(N,z,r;\operatorname{Fr}^e(s))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $A_n(N,z,r)\subseteq A_n(N,z',r)$, so $B_n(N,z,r;d)\subseteq B_n(N,z',r;d)$; Lemma~\ref{gm:lem:satfib}(2) with $h=1$, $c=0$.

(2) An $r$-integral point is $(r+1)$-integral, so by induction on $r'-r$ it suffices to take $r'=r+1$; put $\mathfrak d'=(N,z,r+1)$, $\rho'=\rho+|N|$, $\pi'=\prod_{v\in N}l_v$. By the proof of Lemma~\ref{rp:lem:nodes}(1),
\[
 A_n(\mathfrak d')=\pi'A_{n-|N|}(\mathfrak d),\qquad \pi_{N}(\mathfrak d')=\pi'^2\pi_N(\mathfrak d).
\]
Let
\[
 0\le d<2\rho,\qquad f\in B_n(\mathfrak d,d),\qquad j=j_n(d)=n+2\rho-d.
\]
Then
\[
 \pi_N(\mathfrak d')f\in\pi'^2S_jA_d(\mathfrak d)\subseteq S_{j+|N|}\,\pi'A_d(\mathfrak d)=S_{j+|N|}A_{d+|N|}(\mathfrak d'),
\]
and $j+|N|=n+2\rho'-(d+|N|)$ with $d+|N|<2\rho'$; so $f\in B_n(\mathfrak d',d+|N|)$. By Lemma~\ref{rp:lem:nodes}(1), $I(\mathfrak d';s_0)=I(\mathfrak d;s_0)$ for $s_0\notin N$. Lemma~\ref{gm:lem:satfib}(3) with $h=1$, $c=|N|$ ($\rho'-\rho-c=0$) applies.

(3) By (2), $I^\sharp(N,x,r;s)$ does not change if $r$ is replaced by a larger integer, as long as $x$ is $r$-integral; so we may compute with $r\ge r_0+2\max_v|k_v|$, for which all $z_v[k']$, $|k'|\le2\max_v|k_v|$, are $r$-integral. First let $k=-m$ with $m\in\N^N$, and let $z$ be any tuple with $z$ and $z[-m]$ $r$-integral; put $M=\sum_vm_v$, $F=\prod_vl_v^{m_v}$ and $\mathfrak d'=(N,z[-m],r)$. We show
\[
 A_n(\mathfrak d')=F\,A_{n-M}(\mathfrak d)
\]
(the proof of Lemma~\ref{rp:lem:nodes}(1), with the multiplicities $m_v$ in place of $1$). For $f\in A_n(\mathfrak d')$ and $j<m_v$,
\[
 c^v_j(f)\in z[-m]_{v,\ge r-j}=z_{v,\ge r-j+m_v}=0,
\]
as $r-j+m_v\ge r+1$. Let $t:S_n\to\prod_{v}K^{m_v}$, $h\mapsto(c^v_j(h))_{v\in N,\,j<m_v}$, and $u:S_{n-M}\to S_n$, $h\mapsto Fh$. Over $K$, $c^v_j(h)=0$ for $j<m_v$ iff $l_v^{m_v}\mid h$; as the $l_v$ ($v\in N$) are pairwise non-proportional, $\ker t=FS_{n-M}$ ($=0$ if $n<M$), and $u$ is injective.

By Lemma~\ref{rp:lem:linalg}(3), $f=Fg$ with $g\in P_{n-M}$. Let $v\in N$ and $F_v=F/l_v^{m_v}$, so $F_v(v)\ne0$. By \eqref{rp:eq:taylor} for $h=l_v^{m_v}$, $c^v_j(f)=c^v_{j-m_v}(F_vg)$ for $j\ge m_v$, and $c^v_j(f)=0$ for $j<m_v$. Hence
\[
 f\in C^r_v(z[-m]_v)_n\iff c^v_{j'}(F_vg)\in z_{v,\ge r-j'}\ (j'\ge0)\iff F_vg\in C^r_v(z_v)_{n-m_v}\iff g\in C^r_v(z_v)_{n-M},
\]
the last step by Lemma~\ref{rp:lem:units}. The same equivalences, read for $f=Fg$ with $g\in P_{n-M}$ arbitrary, give $FA_{n-M}(\mathfrak d)\subseteq A_n(\mathfrak d')$, which proves the claim.
Hence $I(\mathfrak d';s_0)_{\ge a}=\operatorname{ev}_{s_0}FA_{\rho-\lceil a\rceil-M}(\mathfrak d)=I(\mathfrak d;s_0)_{\ge a+M}$ for $s_0\notin N$, as $F(s_0)\ne0$. For $0\le d<2\rho$ and $f\in B_n(\mathfrak d,d)$: if $d+M\ge2\rho$, then $Ff\in P_{n+M}=B_{n+M}(\mathfrak d',d+M)$; otherwise
\[
 \pi_NFf\in FS_{j_n(d)}A_d(\mathfrak d)\subseteq S_{j_n(d)}A_{d+M}(\mathfrak d'),\qquad j_n(d)=(n+M)+2\rho-(d+M),
\]
so $Ff\in B_{n+M}(\mathfrak d',d+M)$. Lemma~\ref{gm:lem:satfib}(3) with $h=F$, $c=M$ gives $I^\sharp(\mathfrak d;s)_{\ge a}=I^\sharp(\mathfrak d';s)_{\ge a-M}$, i.e.\ $I^\sharp(N,z[-m],r;s)=I^\sharp(N,z,r;s)[-M]$. For general $k=k^+-k^-$ with $k^\pm\in\N^N$, apply this to $z$ with $m=k^-$ and to $y=z[k]$ with $m=k^+$: $y[-k^+]=z[-k^-]$, so $I^\sharp(y)[-\sum k^+_v]=I^\sharp(z)[-\sum k^-_v]$.

(4) We follow the proof of Lemma~\ref{rp:lem:Lip}; it suffices to treat $z'_w=z_w$ for $w\ne v$. Write $I=I^\sharp(N,z,r;s)$, $I'=I^\sharp(N,z',r;s)$; these are $\rho$-integral with means $\sum_w\bar z_w$, $\sum_w\bar z'_w$ (Lemma~\ref{gm:lem:satfib}(1)). Fix $k\in\N$, let $m_{\ge b}=z_{v,\ge b}\wedge z'_{v,\ge b-k}$, an $r$-integral point, $\mathfrak m=(N,z^m,r)$ with $z^m_v=m$, $z^m_w=z_w$ ($w\ne v$), and $I^m=I^\sharp(\mathfrak m;s)$.

By (1), $I^m_{\ge a}\subseteq I_{\ge a}$. By the proof of Lemma~\ref{rp:lem:Lip}, $l_v^kA_e(\mathfrak m)\subseteq A_{e+k}(N,z',r)$. Let $d\ge0$ and $f\in B_n(\mathfrak m,d)$. If $d+k\ge2\rho$, $l_v^kf\in B_{n+k}(N,z',r;d+k)$ by \eqref{gm:eq:piN}; otherwise $\pi_Nl_v^kf\in l_v^kS_{j_n(d)}A_d(\mathfrak m)\subseteq S_{j_n(d)}A_{d+k}(N,z',r)$, and again $l_v^kf\in B_{n+k}(N,z',r;d+k)$.

By Lemma~\ref{gm:lem:satfib}(2) with $h=l_v^k$, $c=k$, $I^m_{\ge a}\subseteq I'_{\ge a-k}$. Now the estimate of the proof of Lemma~\ref{rp:lem:Lip} applies word for word, with the means of Lemma~\ref{gm:lem:satfib}(1):
\[
 e_{I,I'}(k)\le\sum_{b=-\rho+1}^{\rho}\bigl(\lambda(I_{\ge b})-\lambda(I^m_{\ge b})\bigr)=\bar I-\bar I^m=\bar z_v-\bar m=e_{z_v,z'_v}(k),
\]
and Lemma~\ref{rp:lem:metric}(2) gives the assertion.

(5) Put $\mathfrak d'=(N,\mathfrak q\cdot z,\mathfrak qr)$, $\rho'=\mathfrak q\rho$. For $v\in N$, $F^*_{\mathfrak q}l_v=l_v^{\mathfrak q}$, so $\pi_N(\mathfrak d')=F^*_{\mathfrak q}\pi_N(\mathfrak d)$; $F^*_{\mathfrak q}(hg)=F^*_{\mathfrak q}(h)F^*_{\mathfrak q}(g)$, $F^*_{\mathfrak q}S_j\subseteq S_{\mathfrak qj}$, and $F^*_{\mathfrak q}A_m(\mathfrak d)\subseteq A_{\mathfrak qm}(\mathfrak d')$ (proof of Lemma~\ref{rp:lem:nodes}(4)).

For $d\ge0$, $\min(\mathfrak qd,2\rho')=\mathfrak qd_0$ and $\mathfrak qj_m(d)=\mathfrak qm+2\rho'-\mathfrak qd_0$; hence
\[
 F^*_{\mathfrak q}B_m(\mathfrak d,d)\subseteq B_{\mathfrak qm}(\mathfrak d',\mathfrak qd).
\]
As $\operatorname{ev}_sF^*_{\mathfrak q}g=\operatorname{ev}_{\operatorname{Fr}^e(s)}g$, $F_d(\mathfrak d;\operatorname{Fr}^e(s))\subseteq F_{\mathfrak qd}(\mathfrak d';s)$. For $a\in\R$ with $d=\rho-\lceil a/\mathfrak q\rceil\ge0$, $\mathfrak qd\le\mathfrak q\rho-\lceil a\rceil$, so by ($\Phi$1)
\[
 \bigl(\mathfrak q\cdot I^\sharp(\mathfrak d;\operatorname{Fr}^e(s))\bigr)_{\ge a}=F_d(\mathfrak d;\operatorname{Fr}^e(s))\subseteq F_{\mathfrak q\rho-\lceil a\rceil}(\mathfrak d';s)=I^\sharp(\mathfrak d';s)_{\ge a};
\]
for $d<0$ the left side is $0$. Let $s_0\notin N$; then $\operatorname{Fr}^e(s_0)\notin N$, as $\operatorname{Fr}$ is a bijection of $\mathbb P^1(K)$ fixing $N$. By Lemma~\ref{gm:lem:satfib}(1) and Lemma~\ref{rp:lem:nodes}(4),
\[
 \lambda(I^\sharp(\mathfrak d';s)_{\ge a})=\lambda(I(\mathfrak d';s_0)_{\ge a})=\lambda(I(\mathfrak d;\operatorname{Fr}^e(s_0))_{\ge a/\mathfrak q})=\lambda(I^\sharp(\mathfrak d;\operatorname{Fr}^e(s))_{\ge a/\mathfrak q}),
\]
and Lemma~\ref{c0:lem:lambda}(3) gives equality.
\end{proof}

For a node set $N\subseteq\mathbb P^1(\F_p)$ and $s\in\mathbb P^1(K)$, a tuple $w=(w_v)_{v\in N}$ of points is \emph{admissible at $(D,r)$} if every $p^D\cdot w_v$ is $r$-integral; put
\[
 \mathcal J^s_{D,r}(w)=p^{-D}\cdot I^\sharp\bigl(N,p^D\cdot w,r;\operatorname{Fr}^{-D}(s)\bigr).
\]
If $w$ is admissible at $(D,r)$, it is admissible at $(D+e,p^er)$ ($p^e\cdot x$ is $p^er$-integral for $r$-integral $x$) and at $(D,r')$, $r'\ge r$.

\begin{proposition}[Projective interpolation at all points]\label{gm:prop:satproj}
Let $N\subseteq\mathbb P^1(\F_p)$, $u=(u_v)_{v\in N}$ points and $s\in\mathbb P^1(K)$.
\begin{enumerate}
\item $\mathcal J^s_{D,r}(w)=:\mathcal J^s(w)$ does not depend on the pair $(D,r)$ at which $w$ is admissible, and $\operatorname{dist}(\mathcal J^s(w),\mathcal J^s(w'))\le\sum_v\operatorname{dist}(w_v,w'_v)$ for admissible $w,w'$.
\item The limit $\mathcal I(N,u;s)$ exists. If $w^{(k)}$ are admissible and $w^{(k)}_v\to u_v$ for all $v$, then $\mathcal J^s(w^{(k)})\to\mathcal I(N,u;s)$.
\item $\operatorname{dist}(\mathcal I(N,u;s),\mathcal I(N,u';s))\le\sum_v\operatorname{dist}(u_v,u'_v)$, and $\overline{\mathcal I(N,u;s)}=\sum_v\bar u_v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{gm:lem:satcalc}(2), $\mathcal J^s_{D,r}=\mathcal J^s_{D,r'}$ for $r'\ge r$, and by Lemma~\ref{gm:lem:satcalc}(5) with $\mathfrak q=p^e$ and $\operatorname{Fr}^e\operatorname{Fr}^{-D-e}=\operatorname{Fr}^{-D}$,
\[
 \mathcal J^s_{D+e,p^er}(w)=p^{-D-e}\cdot\bigl(p^e\cdot I^\sharp(N,p^D\cdot w,r;\operatorname{Fr}^{-D}(s))\bigr)=\mathcal J^s_{D,r}(w).
\]
Two pairs at which $w$ is admissible have a common upper bound of this form. If $w,w'$ are admissible at the same $(D,r)$, Lemma~\ref{gm:lem:satcalc}(4) and ($\Phi$1) give the Lipschitz bound.

(2) $u^{[D]}=(u_v^{[D]})$ is admissible at $(D,Dp^D)$, and the sequence defining $\mathcal I(N,u;s)$ is $\mathcal J^s(u^{[D]})$. By (1) and \eqref{rp:eq:roundf} it is a Cauchy sequence, so it converges (Lemma~\ref{rp:lem:densecomplete}(2)). By (1), $\operatorname{dist}(\mathcal J^s(w^{(k)}),\mathcal J^s(u^{[D]}))\le\sum_v\bigl(\operatorname{dist}(w^{(k)}_v,u_v)+\operatorname{dist}(u_v,u^{[D]}_v)\bigr)$; let $k\to\infty$, then $D\to\infty$.

(3) The bound passes from (1) to the limit. By Lemma~\ref{gm:lem:satfib}(1) and ($\Phi$1), $\overline{\mathcal J^s(u^{[D]})}=\sum_v\overline{u^{[D]}_v}$, and $|\bar x-\bar y|\le\operatorname{dist}(x,y)$ (proof of Lemma~\ref{gm:lem:split}(2)).
\end{proof}

In particular $\mathcal I(a,b,c;s)$ exists for all points $a,b,c$ and all $s\in\mathbb P^1(K)$, and $u\mapsto\mathcal I(N,u;s)$ is $1$-Lipschitz in each argument.

\emph{Decompositions.} A \emph{decomposition} of $W$ is a finite family $(W_i)_{i\in\mathcal C}$ in $\mathfrak L$ with $\sum_iW_i=W$ and $W_i\cap\sum_{i'\ne i}W_{i'}=0$; let $e_i:W\to W$ be the projections, $K$-linear maps acting coordinatewise on $W^\iota$. For a finite set $\iota$ put $W_i^\iota=W_i\otimes K^\iota\in\mathcal D(\iota)$ (Lemma~\ref{c0:lem:lambda}(5)).

A subspace $T\subseteq W^\iota$ is \emph{graded} if $e_iT\subseteq T$ for all $i$, equivalently $T=\sum_i(T\cap W^\iota_i)$; then $T\cap W^\iota_i=e_iT$ and, for $\mathcal C'\subseteq\mathcal C$, $T\cap\sum_{i\in\mathcal C'}W_i^\iota=\sum_{i\in\mathcal C'}(T\cap W_i^\iota)$. A point is graded if all its steps are.

\begin{lemma}[Graded data]\label{gm:lem:graded}
Let $(W_i)_{i\in\mathcal C}$ be a decomposition of $W$.
\begin{enumerate}
\item If $T,T'\in\mathcal D(\iota)$, $T''\in\mathcal D(\iota')$ are graded and $t\in K^{\iota'\times\iota}$, then $T\cap T'$, $T+T'$, $tT$, $t^{-1}T''$ are graded, and $\lambda(T)=\sum_i\lambda(T\cap W_i^\iota)$.
\item If $T_n\in\mathcal D(\iota)$ are graded and increasing, then $T=\bigvee_nT_n$ is graded and $T\cap W_i^\iota=\bigvee_n(T_n\cap W_i^\iota)$.
\item Let $\mathfrak d=(N,z,r)$, $\mathfrak d'=(N,z',r)$ be interpolation data with $N\subseteq\mathbb P^1(K)$ and graded node points, and $i\in\mathcal C$ with $z_{v,\ge b}\cap W_i=z'_{v,\ge b}\cap W_i$ for all $v,b$. Then the steps of $I^\sharp(\mathfrak d;s)$ are graded, and $I^\sharp(\mathfrak d;s)_{\ge a}\cap W_i=I^\sharp(\mathfrak d';s)_{\ge a}\cap W_i$ for all $s,a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $e_i$ commutes with $t$: $e_i(tx)=t(e_ix)\in tT$ for $x\in T$, and $t(e_ix)=e_i(tx)\in T''$ for $x\in t^{-1}T''$; and $e_i(T\cap T')\subseteq e_iT\cap e_iT'\subseteq T\cap T'$, $e_i(T+T')=e_iT+e_iT'\subseteq T+T'$. The spaces $T\cap W_i^\iota$ are independent ($W_i^\iota\cap\sum_{i'\ne i}W_{i'}^\iota=0$ coordinatewise), so modularity gives $\lambda(T)=\sum_i\lambda(T\cap W_i^\iota)$.

(2) Put $T_i=\bigvee_n(T_n\cap W_i^\iota)\subseteq T\cap W^\iota_i$. By (1) and Lemma~\ref{c0:lem:lambda}(6),
\[
 \lambda(T)=\lim_n\lambda(T_n)=\lim_n\sum_i\lambda(T_n\cap W_i^\iota)=\sum_i\lambda(T_i)\le\sum_i\lambda(T\cap W_i^\iota)=\lambda\Bigl(\sum_i(T\cap W_i^\iota)\Bigr)\le\lambda(T).
\]
So equality holds throughout; Lemma~\ref{c0:lem:lambda}(3) gives $T_i=T\cap W_i^\iota$ and $T=\sum_i(T\cap W^\iota_i)$.

(3) $A_n(\mathfrak d)=\bigcap_{v,j}(c^v_j)^{-1}(z_{v,\ge r-j})$, $S_kA$, $B_n(\mathfrak d,d)=\pi_N^{-1}(S_{j_n(d)}A_{d_0}(\mathfrak d))$, $\operatorname{ev}_sB_n(\mathfrak d,d)$ and $F_d(\mathfrak d;s)$ are graded by (1), (2). Moreover $e_i$ commutes with $c^v_j$, multiplication by forms and $\operatorname{ev}_s$, so
\[
 A_n(\mathfrak d)\cap W_i^{(n)}=\{f\in W_i^{(n)}:\ c^v_j(f)\in z_{v,\ge r-j}\cap W_i\},\qquad S_kA\cap W_i^{(\cdot)}=e_i(S_kA)=S_k(A\cap W_i^{(\cdot)}),
\]
\[
 B_n(\mathfrak d,d)\cap W_i^{(n)}=\{f\in W_i^{(n)}:\ \pi_Nf\in S_{j_n(d)}(A_{d_0}(\mathfrak d)\cap W_i^{(d_0)})\},\qquad \operatorname{ev}_sB\cap W_i=\operatorname{ev}_s(B\cap W_i^{(n)})
\]
for graded $B\subseteq P_n$ (if $\operatorname{ev}_sf\in W_i$ with $f\in B$, then $\operatorname{ev}_sf=e_i\operatorname{ev}_sf=\operatorname{ev}_s(e_if)$). By (2), $F_d(\mathfrak d;s)\cap W_i=\bigvee_n\operatorname{ev}_s(B_n(\mathfrak d,d)\cap W_i^{(n)})$, which depends only on the spaces $z_{v,\ge b}\cap W_i$.
\end{proof}

\begin{lemma}[Additivity]\label{gm:lem:leveladd}
Let $(W_i)_{-R\le i\le R}$ be a decomposition of $W$ and $u$ the $R$-integral point with $u_{\ge m}=\sum_{i\ge m}W_i$ ($m\in\Z$). Let $N\subseteq\mathbb P^1(K)$, $z=(z_v)_{v\in N}$ graded $r_0$-integral points, $q\in\N^N$, $Q=\sum_vq_v$ and $r\ge r_0+2R\max_vq_v$. Then for all $s\in\mathbb P^1(K)$
\[
 I^\sharp\bigl(N,(z_v+q_v\cdot u)_v,r;s\bigr)=I^\sharp(N,z,r;s)+Q\cdot u .
\]
\end{lemma}

\begin{proof}
For a graded step-finite point $x$ and $k\in\N$, by the formula $(x+y)_{\ge b}=\bigvee_ax_{\ge a}\wedge y_{\ge b-a}$ for step-finite points (proof of Lemma~\ref{gm:lem:close}(2)) and $(k\cdot u)_{\ge t}=\sum_{ki\ge t}W_i$,
\begin{equation}\label{gm:eq:gradsum}
 (x+k\cdot u)_{\ge b}=\sum_i\bigl(x_{\ge b-ki}\cap W_i\bigr):
\end{equation}
$x_{\ge a}\cap\sum_{ki\ge b-a}W_i=\sum_{ki\ge b-a}(x_{\ge a}\cap W_i)\subseteq\sum_i(x_{\ge b-ki}\cap W_i)$, and $a=b-ki$ gives the $i$-th term. So $x+k\cdot u$ is graded and $(x+k\cdot u)_{\ge b}\cap W_i=x[ki]_{\ge b}\cap W_i$, with the shift $x[ki]$ defined before Lemma~\ref{gm:lem:satcalc}. The points $z_v+q_v\cdot u$ and $z_v[q_vi]$ ($|i|\le R$) are graded and $r$-integral.

By Lemma~\ref{gm:lem:graded}(3), Lemma~\ref{gm:lem:satcalc}(3) and \eqref{gm:eq:gradsum} for $x=I^\sharp(N,z,r;s)$ (graded by Lemma~\ref{gm:lem:graded}(3)), for $|i|\le R$
\[
 \begin{aligned}I^\sharp(N,z+q\cdot u,r;s)_{\ge a}\cap W_i&=I^\sharp(N,z[qi],r;s)_{\ge a}\cap W_i=I^\sharp(N,z,r;s)_{\ge a-Qi}\cap W_i\\&=\bigl(I^\sharp(N,z,r;s)+Q\cdot u\bigr)_{\ge a}\cap W_i .\end{aligned}
\]
Both sides are graded, so they are equal.
\end{proof}

\begin{theorem}[Interpolation properties (J1), (J2)]\label{gm:thm:J12}
Every filtered space $\mathcal M$ over $K$ has the properties (J1) and (J2) of Definition~\ref{gm:def:interpprops}. More generally, let $N\subseteq\mathbb P^1(\F_p)$, $s\in\mathbb P^1(K)$, $(n^+,n^-,C)$ a torus datum on $\mathcal M$, $z=(z_v)_{v\in N}$ points split by $(n^+,n^-)$ and $q\in\N^N$. Then $\mathcal I(N,z;s)$ is split by $(n^+,n^-)$, and
\[
 \mathcal I\bigl(N,(z_v\boxplus q_v\cdot n^+)_v;s\bigr)=\mathcal I(N,z;s)\boxplus\Bigl(\sum_vq_v\Bigr)\cdot n^+ .
\]
\end{theorem}

\begin{proof}
(J1) is Proposition~\ref{gm:prop:satproj}(2) for $N=\{0,1,\infty\}$. Let $D\in\N$, $R=Dp^D$, and
\[
 \begin{gathered}E_i=[ip^{-D},(i+1)p^{-D})\ (|i|<R),\qquad E_R=[Rp^{-D},\infty),\\ E_{-R}=(-\infty,(1-R)p^{-D}),\qquad W_i=C(E_i).\end{gathered}
\]
As $C$ is a lattice homomorphism with $C(\R)=W$ and $C(\emptyset)=0$ (proof of Lemma~\ref{gm:lem:cells}), $(W_i)_{|i|\le R}$ is a decomposition of $W$, and $u_D=\varrho_R(p^D\cdot n^+)$ is its point: $u_{D,\ge m}=n^+_{\ge mp^{-D}}=C([mp^{-D},\infty))=\sum_{i\ge m}W_i$ for $|m|<R$; for $m=R$, $u_{D,\ge R}=n^+_{\ge Rp^{-D}}=C(E_R)=W_R$; for $m\le-R$, $u_{D,\ge m}=W=\sum_{i\ge-R}W_i$; for $m>R$, $u_{D,\ge m}=0$.

So $n^{+[D]}=p^{-D}\cdot u_D$. Every step $S$ of every $z_v$ is split by $(n^+,n^-)$, so $S=\sum_i(S\cap W_i)$ (Lemma~\ref{gm:lem:cells}(1), second assertion, iterated), and $S=(S\cap C(E))+(S\cap C(\R\smallsetminus E))$ for every Borel $E$. The steps of $p^D\cdot z_v^{[D]}$ are steps of $z_v$, $W$ or $0$; so the tuple $p^D\cdot z^{[D]}$ is graded for $(W_i)$ and for the decompositions $(C(E),C(\R\smallsetminus E))$.

\emph{Splitting.} By Lemma~\ref{gm:lem:graded}(3), every step $T$ of $\mathcal J^s(z^{[D]})$, a step of $I^\sharp(N,p^D\cdot z^{[D]},Dp^D;\operatorname{Fr}^{-D}(s))$, satisfies $T=(T\cap C(E))+(T\cap C(\R\smallsetminus E))$ for all Borel $E$; by Lemma~\ref{gm:lem:cells}(1), $T$ is split by $(n^+,n^-)$, so $\mathcal J^s(z^{[D]})$ is split. The split points form a closed set (Lemma~\ref{gm:lem:split}(3)); let $D\to\infty$.

\emph{Translation.} Put $w_v=z_v^{[D]}+q_v\cdot n^{+[D]}$. For step-finite points, $\vartheta\cdot x+\vartheta\cdot y=\vartheta\cdot(x+y)$ (proof of Proposition~\ref{rp:prop:interp}), so $p^D\cdot w_v=p^D\cdot z_v^{[D]}+q_v\cdot u_D$, which is $(R+q_vR)$-integral; $w$ is admissible at $(D,r)$ for $r=R+2R\max_vq_v$. By Lemma~\ref{gm:lem:leveladd} (with $r_0=R$),
\[
 \mathcal J^s(w)=p^{-D}\cdot\bigl(I^\sharp(N,p^D\cdot z^{[D]},r;\operatorname{Fr}^{-D}(s))+Q\cdot u_D\bigr)=\mathcal J^s(z^{[D]})+Q\cdot n^{+[D]}=\mathcal J^s(z^{[D]})\boxplus Q\cdot n^{+[D]},
\]
with $Q=\sum_vq_v$ and Proposition~\ref{rp:prop:points}(1). As $D\to\infty$, $w_v=z_v^{[D]}\boxplus q_v\cdot n^{+[D]}\to z_v\boxplus q_v\cdot n^+$ by \eqref{rp:eq:roundf}, ($\Phi$1) and ($\Phi$2); by Proposition~\ref{gm:prop:satproj}(2) the left side tends to $\mathcal I(N,(z_v\boxplus q_v\cdot n^+);s)$, and the right side tends to $\mathcal I(N,z;s)\boxplus Q\cdot n^+$.

(J2) is the case $N=\{0,1,\infty\}$, $q_0=q_1=0$, $q_\infty=1$ ($0\cdot n^+=0$, $x\boxplus0=x$).
\end{proof}

\subsection{The torus interpolation property}\label{gm:sss:torint}
We prove that every filtered space over $K$ has the property (J3) of Definition~\ref{gm:def:interpprops} (Theorem~\ref{gm:thm:J3}); with Theorem~\ref{gm:thm:J12}, every filtered space over $K$ has the interpolation properties. For a complete torus datum we take, at the nodes $0$ and $\infty$, points graded by the cells of the torus datum (graded triples).

For a graded triple the modules $A_d$ are described explicitly (Lemma~\ref{gm:lem:grtriple}): the second moment of every fibre falls short of that of the node point at $1$, shifted by $-1$, by twice a sum of nonnegative defects, and the fibres are computed exactly when the node point at $1$ is stable under the binomial operators $\mathfrak B_n$.

By Lucas' theorem, the Taylor coefficient of index $p^qn$ at $1$ recovers the torus operator of a coarser level (Lemma~\ref{gm:lem:taylor1}). The hypothesis $\mathcal I(n^+,y,n^-;1)=y$ at all scales bounds the defects, and the coarse operators move $y$ by the expected amount (Proposition~\ref{gm:prop:torfix}). We use \S\ref{gm:sss:sat}, the points of functions of \S\ref{gm:sss:fcalc}, and $x\preceq_cy$ ($x_{\ge a}\subseteq y_{\ge a-c}$ for all $a$).

For a point $x$ and $\varkappa\in\R$ let $x[\varkappa]$ be the family with $x[\varkappa]_{\ge b}=x_{\ge b-\varkappa}$ (for $\varkappa\in\Z$ the shift defined before Lemma~\ref{gm:lem:satcalc}); by the proof of Lemma~\ref{cm:lem:boxorder}(1), $x[\varkappa]$ is a point, $\operatorname{dist}(x[\varkappa],x'[\varkappa])=\operatorname{dist}(x,x')$ and $\operatorname{dist}(x,x[\varkappa])=|\varkappa|$.

So $x\preceq_\varkappa y$ if and only if $x\preceq_0y[\varkappa]$; $\preceq_0$ is closed under limits (proof of Lemma~\ref{cm:lem:boxorder}); and $\vartheta\cdot x\preceq_{\vartheta c}\vartheta\cdot y$ if $x\preceq_cy$ ($\vartheta>0$). Two points $x,y$ are $c$-close if $x\preceq_cy$ and $y\preceq_cx$. For a point $x$ put $\|x\|=\operatorname{dist}(x,0)$; by Lemma~\ref{rp:lem:coupling} ($\nu_{x,0}=\operatorname{law}(x)\otimes\delta_0$), $\|x\|^2=\int u^2\,d\operatorname{law}(x)$, and for an integral point $x$ (all steps at integers)
\begin{equation}\label{gm:eq:mom}
 \bar x=\sum_{a=-M+1}^{M}\lambda(x_{\ge a})-M,\qquad \|x\|^2=\sum_{a\in\Z}a^2\bigl(\lambda(x_{\ge a})-\lambda(x_{\ge a+1})\bigr)=\sum_{a\in\Z}(2a-1)\bigl(\lambda(x_{\ge a})-\mathbb 1_{a\le0}\bigr)
\end{equation}
for $M$ with $x_{\ge-M+1}=W$, $x_{\ge M+1}=0$. For definable $f$ and $S'\subseteq S$ in $\mathfrak L$,
\begin{equation}\label{gm:eq:defker}
 \lambda(f\cdot S)=\lambda(S)-\lambda(S\cap\ker f),\qquad \lambda(f\cdot S)-\lambda(f\cdot S')\le\lambda(S)-\lambda(S'):
\end{equation}
apply Lemma~\ref{rp:lem:linalg}(1) to the two coordinate projections of $\Gamma_f\cap(S\times W)$, which map it onto $S$ injectively and onto $f\cdot S$ with kernel $(S\cap\ker f)\times0$.

\begin{lemma}[Calculus of the projective interpolation]\label{gm:lem:Imono}
Let $N\subseteq\mathbb P^1(\F_p)$, $s\in\mathbb P^1(K)$, and $x=(x_v)_{v\in N}$, $x'=(x'_v)_{v\in N}$ points.
\begin{enumerate}
\item If $w$ is admissible at $(D,r)$, then $\mathcal I(N,w;s)=\mathcal J^s(w)$; in particular $\mathcal I(N,z;s)=I^\sharp(N,z,r;s)$ for $r$-integral $z$, and $\operatorname{dist}(\mathcal J^s(w),\mathcal I(N,x;s))\le\sum_v\operatorname{dist}(w_v,x_v)$.
\item If $\varkappa\in\Z^N$ and $x_v\preceq_{\varkappa_v}x'_v$ for all $v$, then $\mathcal I(N,x;s)\preceq_{\sum_v\varkappa_v}\mathcal I(N,x';s)$.
\item $\mathcal I(N,p^e\cdot x;s)=p^e\cdot\mathcal I(N,x;\operatorname{Fr}^e(s))$ for $e\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Apply Proposition~\ref{gm:prop:satproj}(2) to the constant sequence $w$, and (3) of that proposition. For $D=0$, $\mathcal J^s_{0,r}(z)=I^\sharp(N,z,r;s)$.

(2) Let first $\varkappa=0$. As $\varrho_r(y)_{\ge a}=y_{\ge h(a)}$ with $h$ independent of $y$, $x_v^{[D]}\preceq_0x_v'^{[D]}$; Lemma~\ref{gm:lem:satcalc}(1) and ($\Phi$1) give $\mathcal J^s(x^{[D]})\preceq_0\mathcal J^s(x'^{[D]})$, and the limit $D\to\infty$ (closedness of $\preceq_0$) gives the claim.

Next, $w_D=(x_v'^{[D]}[\varkappa_v])_v$ is admissible at $(D,(D+|\varkappa|)p^D)$, $|\varkappa|=\max_v|\varkappa_v|$, as $p^D\cdot(y[\varkappa_v])=(p^D\cdot y)[p^D\varkappa_v]$; by Lemma~\ref{gm:lem:satcalc}(3) and $p^{-D}\cdot(z[m])=(p^{-D}\cdot z)[p^{-D}m]$, $\mathcal J^s(w_D)=\mathcal J^s(x'^{[D]})[\sum_v\varkappa_v]$.

As $D\to\infty$, $w_D\to(x'_v[\varkappa_v])$, and Proposition~\ref{gm:prop:satproj}(2) gives $\mathcal I(N,(x'_v[\varkappa_v]);s)=\mathcal I(N,x';s)[\sum_v\varkappa_v]$. Now $x_v\preceq_0x'_v[\varkappa_v]$, and the case $\varkappa=0$ applies.

(3) If $w$ is admissible at $(D,r)$, then $p^e\cdot w$ is admissible at $(D,p^er)$, and $\operatorname{Fr}^{-D-e}\operatorname{Fr}^e=\operatorname{Fr}^{-D}$ gives
\[
 \mathcal J^s_{D,p^er}(p^e\cdot w)=p^{-D}\cdot I^\sharp\bigl(N,p^{D+e}\cdot w,p^er;\operatorname{Fr}^{-D}(s)\bigr)=p^e\cdot\mathcal J^{\operatorname{Fr}^e(s)}_{D+e,p^er}(w).
\]
Apply this to $w=x^{[D]}$ and let $D\to\infty$ (Proposition~\ref{gm:prop:satproj}(2), ($\Phi$2)).
\end{proof}

\emph{Graded triples.} Let $\mathsf N=(n^+,n^-,C)$ be a complete torus datum on $\mathcal M$ and $\mu=\operatorname{law}(n^+)$; $C$ is a cell system over $(\R,\mathcal B(\R),\mu)$, and $n^+=\mathcal P(\mathrm{id})$, $n^-=\mathcal P(-\mathrm{id})$ (points of functions, \S\ref{gm:sss:fcalc}). Let $\varphi:\R\to\Z$ be Borel with finite image, $V_i=C(\varphi^{-1}(i))$ and $P_i$ the projection onto $V_i$; so $W=\bigoplus_iV_i$ (Lemma~\ref{gm:lem:fcalc}(1)) and $\mathcal P(\varphi)_{\ge m}=\sum_{i\ge m}V_i$.

Let $r\ge\max|\varphi|+1$ and $b$ an $r$-integral point. The \emph{graded triple} $\mathfrak g=\mathfrak g(\varphi,b,r)$ is the interpolation datum $(\{0,1,\infty\},(\mathcal P(\varphi),b,\mathcal P(-\varphi-1)),r)$; $\rho=3r$, and $A_d=A_d(\mathfrak g)$. For $n\in\N$ and $t\in K^\times$ put
\[
 \mathfrak B_n=\sum_i\binom{r-i}{n}P_i=T^C_{\binom{r-\varphi}{n}},\qquad \Theta_t=\sum_it^iP_i=T^C_{t^\varphi},
\]
definable maps by Lemma~\ref{gm:lem:fcalc}(2); $\Theta_t$ is an automorphism. Let $c^1_N$ be the Taylor coordinates at $1$ ($l_1=X-Y$, $m_1=Y$), so that $c^1_N(f)=\sum_i\binom iNf_i$ for $f=\sum_if_iX^iY^{n-i}$, and $\operatorname{ev}_1f=\sum_if_i$. For $N,d\in\N$ let
\[
 \mathcal L_N(d)=c^1_N\bigl(A_d\cap l_1^NP_{d-N}\bigr)\subseteq W,\qquad \delta(e)=\sum_{N=0}^{e}\lambda(b_{\ge r-N})-\lambda(A_{2r+1+e})\quad(e\in\N),
\]
and $\delta(e)=0$ for $e<0$. For $f=l_1^Nf''\in l_1^NP_{d-N}$, $c^1_{N+m}(f)=c^1_m(f'')$, so $\mathcal L_N(d)$ is the set of $\operatorname{ev}_1f''$ with $l_1^Nf''\in A_d$.

\begin{lemma}[Graded triples]\label{gm:lem:grtriple}
Let $\mathfrak g=\mathfrak g(\varphi,b,r)$ be a graded triple.
\begin{enumerate}
\item $f\in P_n$ lies in $C^r_0(\mathcal P(\varphi))_n\cap C^r_\infty(\mathcal P(-\varphi-1))_n$ if and only if $P_if\in X^{r-i}Y^{r+1+i}P_{n-2r-1}$ for all $i$. In particular $A_n=0$ for $n\le2r$.
\item Let $e\in\N$ and $d=2r+1+e$. Then $\mathcal L_N(d)\subseteq b_{\ge r-N}$, $\mathcal L_N(d)\subseteq\mathcal L_N(d+1)$, $\mathcal L_N(d)=0$ for $N>e$, and $\lambda(A_d)=\sum_{N=0}^e\lambda(\mathcal L_N(d))$. Hence
\[
 \delta(e)=\sum_{N=0}^e\Delta(N,e-N),\qquad \Delta(N,u)=\lambda(b_{\ge r-N})-\lambda\bigl(\mathcal L_N(2r+1+N+u)\bigr)\ge0,
\]
and $\Delta(N,u)$ is nonincreasing in $u$.
\item For $s\in\mathbb P^1(K)$, $\delta(e)=0$ for large $e$, and $\|b[-1]\|^2-\|I^\sharp(\mathfrak g;s)\|^2=2\sum_{e\in\N}\delta(e)$.
\item If $\mathfrak B_nb_{\ge l}\subseteq b_{\ge l-n}$ for all $n\in\N$, $l\in\Z$, then $I^\sharp(\mathfrak g;t)=\Theta_t^{-1}\cdot b[-1]$ for $t\in K^\times\smallsetminus\{1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) With $m_0=Y$, $l_\infty=-Y$, $m_\infty=X$: $c^0_j(f)$ is the coefficient of $X^jY^{n-j}$, and $c^\infty_j(f)$ is $\pm$ the coefficient of $X^{n-j}Y^j$. As $x\in\sum_{i\in I}V_i$ if and only if $P_{i'}x=0$ for $i'\notin I$, and $P_i$ commutes with the coordinates,
\[
 \begin{gathered}c^0_j(f)\in\mathcal P(\varphi)_{\ge r-j}\ \forall j\iff P_ic^0_j(f)=0\ (j<r-i),\\ c^\infty_j(f)\in\mathcal P(-\varphi-1)_{\ge r-j}\ \forall j\iff P_ic^\infty_j(f)=0\ (j<r+1+i).\end{gathered}
\]
So $P_if$ is divisible by $X^{r-i}$ and by $Y^{r+1+i}$, with $r-i\ge0$, $r+1+i\ge0$.

(2) $c^1_N(f)\in b_{\ge r-N}$ for $f\in A_d$. If $l_1^Nf''\in A_d$, then $l_1^N(Yf'')=Y\,l_1^Nf''\in A_{d+1}$ and $\operatorname{ev}_1(Yf'')=\operatorname{ev}_1f''$; so $\mathcal L_N(d)\subseteq\mathcal L_N(d+1)$. If $l_1^Nf''\in A_d$ with $N>e$, then $f''\in P_{d-N}$, $d-N\le2r$, and $f''$ lies in $C^r_0\cap C^r_\infty$ (Lemma~\ref{rp:lem:units}, $l_1(0),l_1(\infty)\ne0$); by (1), $f''=0$.

The matrix $c^1_N$ maps $l_1^NP_{d-N}$ onto $W$ with kernel $l_1^{N+1}P_{d-N-1}$ (Taylor coordinates); by Lemma~\ref{rp:lem:linalg}(1), $\lambda(A_d\cap l_1^NP_{d-N})=\lambda(\mathcal L_N(d))+\lambda(A_d\cap l_1^{N+1}P_{d-N-1})$, and the sum over $N\le d$ gives $\lambda(A_d)=\sum_N\lambda(\mathcal L_N(d))$ ($A_d\cap l_1^{d+1}P_{-1}=0$, $A_d\cap l_1^0P_d=A_d$). As $\mathcal L_N(d)=0$ for $N>e$ and $d=2r+1+N+(e-N)$,
\[
 \delta(e)=\sum_{N=0}^e\lambda(b_{\ge r-N})-\sum_{N=0}^e\lambda\bigl(\mathcal L_N(2r+1+N+(e-N))\bigr)=\sum_{N=0}^e\Delta(N,e-N).
\]
By monotonicity of $\lambda$, $\mathcal L_N(d')\subseteq b_{\ge r-N}$ gives $\Delta(N,u)\ge0$, and $\mathcal L_N(d')\subseteq\mathcal L_N(d'+1)$ for $d'=2r+1+N+u$ gives $\Delta(N,u+1)\le\Delta(N,u)$.

(3) Let $F=I^\sharp(\mathfrak g;s)$ and $s_0\notin\{0,1,\infty\}$. By Lemma~\ref{gm:lem:satfib}(1) and Lemma~\ref{rp:lem:units}, for $a\in\Z$ and $d=\rho-a\ge0$, $\lambda(F_{\ge a})=\lambda(\operatorname{ev}_{s_0}A_d)=\lambda(A_d)-\lambda(A_{d-1})$ ($A_{-1}=0$). With $e=d-2r-1=r-a-1$, $\lambda(b_{\ge r-e})=\lambda(b[-1]_{\ge a})$, and by (1),
\[
 \lambda(F_{\ge a})-\lambda(b[-1]_{\ge a})=\delta(e-1)-\delta(e)\qquad(a\in\Z,\ e=r-a-1);
\]
for $d<0$ both sides vanish, as $F_{\ge a}=0$ and $b_{\ge a+1}=0$ for $a>\rho$. By Lemma~\ref{gm:lem:satfib}(1),
\[
 \bar F=\overline{\mathcal P(\varphi)}+\bar b+\overline{\mathcal P(-\varphi-1)}=\int\varphi\,d\mu+\bar b-\int(\varphi+1)\,d\mu=\overline{b[-1]}.
\]
By \eqref{gm:eq:mom}, for large $M$, $0=\bar F-\overline{b[-1]}=\sum_{a=-M+1}^{M}(\delta(r-a-2)-\delta(r-a-1))=\delta(r-M-2)-\delta(r+M-2)=-\delta(r+M-2)$. So $\delta$ has finite support, and by \eqref{gm:eq:mom}
\[
 \begin{aligned}\|F\|^2-\|b[-1]\|^2&=\sum_{a\in\Z}(2a-1)\bigl(\delta(r-a-2)-\delta(r-a-1)\bigr)\\&=\sum_{e}\delta(e)\bigl((2r-2e-5)-(2r-2e-3)\bigr)=-2\sum_e\delta(e).\end{aligned}
\]

(4) Let
\[
 e\in\N,\qquad d=2r+1+e,\qquad 0\le N\le e,\qquad \gamma\in b_{\ge r-N}.
\]
Put
\[
 f=\sum_iX^{r-i}Y^{r+1+i+e-N}l_1^NP_i\gamma=\sum_{n\ge0}l_1^{N+n}Y^{d-N-n}\,\mathfrak B_n\gamma\in P_d,
\]
by $X^{r-i}=(l_1+Y)^{r-i}=\sum_n\binom{r-i}nl_1^nY^{r-i-n}$. By (1), $f$ satisfies the conditions at $0,\infty$; $c^1_j(f)=0$ for $j<N$ and $c^1_{N+n}(f)=\mathfrak B_n\gamma\in b_{\ge r-N-n}$. So $f\in A_d$, $\gamma=\mathfrak B_0\gamma\in\mathcal L_N(d)$, and by (2), $\mathcal L_N(d)=b_{\ge r-N}$ and $\delta(e)=0$.

Moreover
\[
 \operatorname{ev}_tf=\sum_it^{r-i}(t-1)^NP_i\gamma=t^r(t-1)^N\Theta_t^{-1}\gamma,
\]
so $\operatorname{ev}_tA_d\supseteq\Theta_t^{-1}b_{\ge r-N}$ for $N\le e$, i.e.\ $\operatorname{ev}_tA_d\supseteq\Theta_t^{-1}b_{\ge r-e}$.

Let $a\in\Z$, $d=\rho-a$. By \eqref{gm:eq:satoff}, $I^\sharp(\mathfrak g;t)_{\ge a}=\operatorname{ev}_tA_d$, and by the proof of (3) and $\delta=0$, $\lambda(\operatorname{ev}_tA_d)=\lambda(b_{\ge a+1})=\lambda(\Theta_t^{-1}b_{\ge a+1})$ (Lemma~\ref{rp:lem:end}(2)); Lemma~\ref{c0:lem:lambda}(3) gives $I^\sharp(\mathfrak g;t)_{\ge a}=\Theta_t^{-1}b[-1]_{\ge a}$.

For $0\le d\le2r$ both steps are $0$ ($A_d=0$ by (1), and $a+1>r$); for $d>2\rho$ or $d<0$ both steps are $W$ or $0$ ($b$ is $r$-integral), and integral points are determined by their integer steps.
\end{proof}

For $x\in\Z$ and $n\in\N$, $\binom xn=x(x-1)\cdots(x-n+1)/n!\in\Z$; we read it in $\F_p\subseteq K$.

\begin{lemma}[Lucas]\label{gm:lem:lucas}
Let $n,q,k\in\N$.
\begin{enumerate}
\item If $p^\ell>n$, then $\binom{x+p^\ell}n\equiv\binom xn\pmod p$ for $x\in\Z$.
\item $\binom{p^qA+B}{p^qn}\equiv\binom An\pmod p$ for $A\in\N$ and $0\le B<p^q$.
\item Every $p^k$-periodic $g:\Z\to K$ is a $K$-linear combination of the functions $m\mapsto\binom{-m-1}i$, $0\le i<p^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\binom{x+p^\ell}n=\sum_{i}\binom x{n-i}\binom{p^\ell}i$ (an identity of polynomials in $x$), and $p\mid\binom{p^\ell}i$ for $0<i<p^\ell$. (2) In $\F_p[Z]$, $(1+Z)^{p^qA+B}=(1+Z^{p^q})^A(1+Z)^B$, and as $B<p^q$ the coefficient of $Z^{p^qn}$ is $\binom An$. (3) By (1) the functions are $p^k$-periodic.

At $m=-1-x$, $0\le x<p^k$, $\binom xi$ is $0$ for $i>x$ and $1$ for $i=x$; so the $p^k\times p^k$ matrix of values is unitriangular, and the functions form a basis of the $p^k$-periodic functions.
\end{proof}

For a complete torus datum $\mathsf N=(n^+,n^-,C)$, $j,n\in\N$, let $g^j_n(x)=\binom{-\lfloor p^jx\rfloor-1}n$ and $\beta^j_n=T^C_{g^j_n}$, a definable map; for $\eta\ge0$ let $E^j_\eta=\bigcup_{H\in\Z}[Hp^{-j},Hp^{-j}+\eta)$.

\begin{lemma}[Taylor coefficients at $1$]\label{gm:lem:taylor1}
Let $\mathsf N$ be a complete torus datum, $j,q,n_0\in\N$, $\Lambda=p^{j+q}$, $\ell\ge q$ with $p^{\ell-q}>n_0$, and $\mathfrak g(\varphi,b,r)$ a graded triple with $\varphi(x)\equiv\lfloor\Lambda x\rfloor\pmod{p^\ell}$ for all $x$ and $r\equiv-1\pmod{p^\ell}$. Let $N\in\N$, $0\le u<p^q$ and $l=r-N$. Then
\[
 \operatorname{rel}\bigl(\beta^j_{n_0}b_{\ge l},\,b_{\ge l-p^qn_0}\bigr)\le\Delta(N,u)+\mu(E^j_{u/\Lambda}).
\]
\end{lemma}

\begin{proof}
Write
\[
 \beta=\beta^j_{n_0},\qquad m=p^qn_0,\qquad d=2r+1+N+u,\qquad \mathcal L=\mathcal L_N(d).
\]
For $i$ in the image of $\varphi$ write $i=p^qH_i+\varrho_i$ with $0\le\varrho_i<p^q$, and call $i$ \emph{good} if $\varrho_i\ge u$. Let $\gamma\in\mathcal L$, $\gamma=\operatorname{ev}_1f''$ with $l_1^Nf''\in A_d$, $f''\in P_{2r+1+u}$.

As in the proof of Lemma~\ref{gm:lem:grtriple}(2), $f''$ satisfies the conditions at $0,\infty$ ($l_1^Nf''\in A_d\subseteq C^r_0(\mathcal P(\varphi))_d\cap C^r_\infty(\mathcal P(-\varphi-1))_d$ and Lemma~\ref{rp:lem:units}, as $l_1(0),l_1(\infty)\ne0$), and by Lemma~\ref{gm:lem:grtriple}(1) the coefficients $f''_\iota$ of $X^\iota Y^{2r+1+u-\iota}$ satisfy $P_if''_\iota=0$ unless $r-i\le\iota\le r-i+u$. As $r+1\equiv0\pmod{p^\ell}$ and $\ell\ge q$,
\[
 r-i=p^qt_i+(p^q-1-\varrho_i),\qquad t_i=\tfrac{r+1}{p^q}-H_i-1\ge0 .
\]
For good $i$ and $r-i\le\iota\le r-i+u$, $\lfloor\iota/p^q\rfloor=t_i$, so by Lemma~\ref{gm:lem:lucas}(2),(1) ($p^{\ell-q}\mid\frac{r+1}{p^q}$)
\[
 \binom\iota m\equiv\binom{t_i}{n_0}\equiv\binom{-H_i-1}{n_0}.
\]
For $x\in\varphi^{-1}(i)$, $i\equiv\lfloor\Lambda x\rfloor\pmod{p^\ell}$ gives $H_i\equiv\lfloor\lfloor\Lambda x\rfloor/p^q\rfloor=\lfloor p^jx\rfloor\pmod{p^{\ell-q}}$, so $g^j_{n_0}(x)=\binom{-H_i-1}{n_0}$ by Lemma~\ref{gm:lem:lucas}(1); hence $\beta$ acts on $V_i$ by this scalar. Therefore
\[
 c^1_m(f'')-\beta\gamma=\sum_i\Bigl(\sum_\iota\binom\iota mP_if''_\iota-\beta P_i\operatorname{ev}_1f''\Bigr)\in\sum_{i\text{ not good}}V_i=:B,
\]
as the good terms vanish and $\beta V_i\subseteq V_i$ (Lemma~\ref{gm:lem:fcalc}(2)). Also
\[
 c^1_m(f'')=c^1_{N+m}(l_1^Nf'')\in b_{\ge l-m}.
\]
So $\beta\mathcal L\subseteq b_{\ge l-m}+B$. Now $B=C(\{x:\lfloor\Lambda x\rfloor\bmod p^q<u\})=C(E^j_{u/\Lambda})$, so $\lambda(B)=\mu(E^j_{u/\Lambda})$. With $S=\beta b_{\ge l}\supseteq S'=\beta\mathcal L$ ($\mathcal L\subseteq b_{\ge l}$) and $T=b_{\ge l-m}$, \eqref{gm:eq:defker} and modularity give
\begin{gather*}
 \lambda(S')\le\lambda(S'\cap T)+\lambda(S'+T)-\lambda(T)\le\lambda(S\cap T)+\lambda(B),\\ \operatorname{rel}(S,T)=\lambda(S)-\lambda(S\cap T)\le\lambda(S)-\lambda(S')+\lambda(B)\le\Delta(N,u)+\lambda(B).\qedhere
\end{gather*}
\end{proof}

\begin{proposition}[Torus operators]\label{gm:prop:torfix}
Let $\mathsf N=(n^+,n^-,C)$ be a complete torus datum on $\mathcal M$ such that $\mu=\operatorname{law}(n^+)$ has no atoms, and $y$ a point with $\mathcal I(n^+,y,n^-;1)=y$. Then for $j,n_0\in\N$ and $a\in\R$
\[
 \beta^j_{n_0}\,y_{\ge a}\subseteq y_{\ge a-n_0p^{-j}} .
\]
\end{proposition}

\begin{proof}
Let $\Lambda=p^{j+q}$ with $q\in\N$, and let $k\in\N$ with $1\le k\le p^q$. Put $c_y=9\|y\|+68$. We show
\begin{equation}\label{gm:eq:torfixest}
 \operatorname{rel}\bigl(\beta^j_{n_0}y_{\ge a},\,y_{\ge a-n_0p^{-j}-k/\Lambda}\bigr)\le c_y\Lambda/k^2+\mu(E^j_{k/\Lambda}).
\end{equation}
Choose $\ell\ge q$ with $p^{\ell-q}>n_0$, then $Q\in\N$ with $Q>|\Lambda a|+p^qn_0+k+1$ and $\operatorname{dist}(\Lambda\cdot y,\varrho_Q(\Lambda\cdot y))\le2$ (\eqref{rp:eq:roundf}), then $R\in\N$ so large that the points
\[
 z^+_R=\mathcal P(\varphi_R),\quad z^-_R=\mathcal P(-\varphi_R-1),\qquad \varphi_R(x)=\operatorname{fold}_R(\lfloor\Lambda x\rfloor),
\]
satisfy $\operatorname{dist}(z^+_R,\Lambda\cdot n^+)\le2$ and $\operatorname{dist}(z^-_R,\Lambda\cdot n^-)\le2$; here $\operatorname{fold}_R(m)=m$ for $-R\le m<R$, and otherwise $\operatorname{fold}_R(m)$ is the integer in $[R,R+p^\ell)$, resp.\ $[-R-p^\ell,-R)$, congruent to $m$ modulo $p^\ell$.

This is possible: $\Lambda\cdot n^\pm=\mathcal P(\pm\Lambda\,\mathrm{id})$, and $\operatorname{dist}(z^+_R,\Lambda\cdot n^+)^2=\int(\varphi_R(x)-\Lambda x)^2\,d\mu\le1+\int_{|\Lambda x|\ge R-1}(2|\Lambda x|+p^\ell+1)^2\,d\mu$, and $\operatorname{dist}(z^-_R,\Lambda\cdot n^-)^2=\int(\varphi_R(x)+1-\Lambda x)^2\,d\mu$ satisfies the same bound.

Indeed, if $-R\le\lfloor\Lambda x\rfloor<R$, then $\varphi_R(x)=\lfloor\Lambda x\rfloor$ and $\varphi_R(x)-\Lambda x\in(-1,0]$, $\varphi_R(x)+1-\Lambda x\in(0,1]$; otherwise $|\Lambda x|\ge R$ and $|\varphi_R(x)|\le R+p^\ell\le|\Lambda x|+p^\ell$ (if $\lfloor\Lambda x\rfloor\ge R$, then $R\le\varphi_R(x)<R+p^\ell$ and $\Lambda x\ge R$; if $\lfloor\Lambda x\rfloor<-R$, then $|\varphi_R(x)|\le R+p^\ell$ and $\Lambda x<-R$), so
\[
 |\varphi_R(x)-\Lambda x|,\ |\varphi_R(x)+1-\Lambda x|\le2|\Lambda x|+p^\ell+1 ;
\]
as $\mu$ is a probability measure with $\int x^2\,d\mu<\infty$, both right sides tend to $1$ as $R\to\infty$. Finally choose $r\equiv-1\pmod{p^\ell}$ with $r\ge R+p^\ell+Q+|\Lambda a|+1$, and put $b=\varrho_Q(\Lambda\cdot y)$ and $\mathfrak g=\mathfrak g(\varphi_R,b,r)$. Then $\varphi_R(x)\equiv\lfloor\Lambda x\rfloor\pmod{p^\ell}$.

\emph{The defects.} Let $F=I^\sharp(\mathfrak g;1)$. The tuple $w=\Lambda^{-1}\cdot(z^+_R,b,z^-_R)$ is admissible at $(j+q,r)$, $\Lambda^{-1}\cdot F=\mathcal J^1(w)$ ($\operatorname{Fr}$ fixes $1$), and $\mathcal I(n^+,y,n^-;1)=y$; by Lemma~\ref{gm:lem:Imono}(1) and ($\Phi$1),
\[
 \operatorname{dist}(F,\Lambda\cdot y)\le\operatorname{dist}(z^+_R,\Lambda\cdot n^+)+\operatorname{dist}(b,\Lambda\cdot y)+\operatorname{dist}(z^-_R,\Lambda\cdot n^-)\le6 .
\]
Hence $\operatorname{dist}(F,b[-1])\le6+2+1=9$ and $\|b[-1]\|\le\Lambda\|y\|+3$, and by Lemma~\ref{gm:lem:grtriple}(3)
\[
 2\sum_e\delta(e)=\|b[-1]\|^2-\|F\|^2\le\operatorname{dist}(F,b[-1])\bigl(2\|b[-1]\|+9\bigr)\le9(2\Lambda\|y\|+15)\le2c_y\Lambda .
\]
\emph{Pigeonhole.} Let $\mathcal N^\sharp=\{r-l:\ l\in\Z,\ \Lambda a-k<l\le\Lambda a\}$, a set of $k$ consecutive integers $N\ge0$. By Lemma~\ref{gm:lem:grtriple}(2),
\[
 c_y\Lambda\ge\sum_e\delta(e)\ge\sum_{N\in\mathcal N^\sharp}\sum_{u=0}^{k-1}\Delta(N,u)\ge k\sum_{N\in\mathcal N^\sharp}\Delta(N,k-1),
\]
so there is $N\in\mathcal N^\sharp$ with $\Delta(N,k-1)\le c_y\Lambda/k^2$. Let $l=r-N$.

\emph{Conclusion.} As $-Q<l-p^qn_0$ and $l\le Q$, $b_{\ge l}=(\Lambda\cdot y)_{\ge l}=y_{\ge l/\Lambda}\supseteq y_{\ge a}$ and
\[
 b_{\ge l-p^qn_0}=y_{\ge(l-p^qn_0)/\Lambda}\subseteq y_{\ge a-n_0p^{-j}-k/\Lambda},
\]
as $l/\Lambda\le a$ and $(l-p^qn_0)/\Lambda>a-k/\Lambda-n_0p^{-j}$. As $\operatorname{rel}(S,T)$ increases in $S$ and decreases in $T$, Lemma~\ref{gm:lem:taylor1} with $u=k-1<p^q$ gives \eqref{gm:eq:torfixest}.

Now let $\eta>0$, $c'\in\N$ with $p^{-j-c'}\le\eta$, and for $q\ge c'$ take $k=p^{q-c'}$, so
\[
 k/\Lambda=p^{-j-c'},\qquad c_y\Lambda/k^2=c_yp^{j+2c'-q}.
\]
By \eqref{gm:eq:torfixest}, $\operatorname{rel}(\beta^j_{n_0}y_{\ge a},y_{\ge a-n_0p^{-j}-\eta})\le c_yp^{j+2c'-q}+\mu(E^j_{p^{-j-c'}})$ for all $q\ge c'$, hence $\le\mu(E^j_{p^{-j-c'}})$.

As $c'\to\infty$, $E^j_{p^{-j-c'}}$ decreases to $p^{-j}\Z$, a $\mu$-null set; so $\operatorname{rel}(\beta^j_{n_0}y_{\ge a},y_{\ge a-n_0p^{-j}-\eta})=0$, i.e.\ $\beta^j_{n_0}y_{\ge a}\subseteq y_{\ge a-n_0p^{-j}-\eta}$ (Lemma~\ref{c0:lem:lambda}(3)). As $y_{\ge a-n_0p^{-j}}=\bigwedge_{\eta>0}y_{\ge a-n_0p^{-j}-\eta}$, the assertion follows.
\end{proof}

\begin{theorem}[Interpolation property (J3)]\label{gm:thm:J3}
Every filtered space $\mathcal M$ over $K$ has the property (J3) of Definition~\ref{gm:def:interpprops}. Hence every filtered space over $K$ has the interpolation properties.
\end{theorem}

\begin{proof}
Let $\mathsf N=(n^+,n^-,C)$, $\mu$ and $y$ be as in Proposition~\ref{gm:prop:torfix}, $D\in\N$ and $t\in K^\times$.

\emph{Fixation.} Let $\mathcal F$ be the set of simple $f:\R\to K$ with $T^C_f(y_{\ge a})\subseteq y_{\ge a-p^{-D}}$ for all $a$; it is a $K$-linear space, as $T_{f+f'}S\subseteq T_fS+T_{f'}S$ and $T_{cf}S\subseteq T_fS$. Let $k\in\N$ and $h:\Z\to K$ be $p^k$-periodic.

By Lemma~\ref{gm:lem:lucas}(3),
\[
 h(\lfloor p^{D+k}x\rfloor)=\sum_{i<p^k}c_ig^{D+k}_i(x),
\]
and by Proposition~\ref{gm:prop:torfix}, $\beta^{D+k}_iy_{\ge a}\subseteq y_{\ge a-ip^{-D-k}}\subseteq y_{\ge a-p^{-D}}$ for $i<p^k$; so $h\circ\lfloor p^{D+k}\cdot\rfloor\in\mathcal F$.

Let $\varrho(x)=p^Dx-\lfloor p^Dx\rfloor\in[0,1)$, and $\mathcal G$ the set of Borel $G\subseteq[0,1)$ with $\mathbb 1_G\circ\varrho\in\mathcal F$. For $G=[ip^{-k},(i+1)p^{-k})$, $\mathbb 1_G\circ\varrho=h\circ\lfloor p^{D+k}\cdot\rfloor$ with $h=\mathbb 1_{i+p^k\Z}$; so $\mathcal G$ contains these intervals, finite disjoint unions of them and complements, and the argument of the proof of Lemma~\ref{gm:lem:fix}(3) (with $\lambda(C(E\smallsetminus E_n))=\mu(E\smallsetminus E_n)$) shows that $\mathcal G$ is closed under monotone limits.

By the monotone class theorem, $\mathcal G$ contains all Borel sets. A simple $p^{-D}$-periodic $\phi$ is $\sum_cc\,\mathbb 1_{G_c}\circ\varrho$ with $G_c=\{\alpha:\phi(p^{-D}\alpha)=c\}$; so $\phi\in\mathcal F$, and $y$ is $(1,D)$-fixed along $\mathsf N$.

\emph{Closeness.} If $t=1$, $\tau^{\mathsf N}_{D,1}=1$ and the assertion is the hypothesis. Let $t\ne1$, $o$ the order of $t$, $\Lambda=p^D$, and
\[
 z^+=\mathcal P(\lfloor\Lambda\,\mathrm{id}\rfloor),\qquad z^-=\mathcal P(-\lfloor\Lambda\,\mathrm{id}\rfloor-1),\qquad z^1_{\ge\alpha}=(\Lambda\cdot y)_{\ge\lceil\alpha\rceil}.
\]
As in \eqref{rp:eq:roundf}, $z^1$ is a point and $\varrho_Q(\Lambda\cdot y)\to z^1$ as $Q\to\infty$ ($\nu_{z^1,\varrho_Q(\Lambda\cdot y)}$ is the image of $\operatorname{law}(\Lambda\cdot y)$ under $u\mapsto(\lfloor u\rfloor,\psi_Q(u))$). We claim
\begin{equation}\label{gm:eq:torexact}
 \mathcal I(z^+,z^1,z^-;t)=(\tau^{\mathsf N}_{D,t})^{-1}\cdot z^1[-1].
\end{equation}
Let $Q\in\N$, $\ell$ with $p^\ell>2Q$, $b_Q=\varrho_Q(\Lambda\cdot y)$, and for $R\in\N$ let $\varphi_R=\operatorname{fold}'_R(\lfloor\Lambda\,\mathrm{id}\rfloor)$, where $\operatorname{fold}'_R$ is defined as $\operatorname{fold}_R$ in the proof of Proposition~\ref{gm:prop:torfix} with $p^\ell o$ in place of $p^\ell$; let $r\equiv-1\pmod{p^\ell}$, $r\ge R+p^\ell o+Q+1$, and $\mathfrak g=\mathfrak g(\varphi_R,b_Q,r)$.

For $x\in\R$ and $i=\varphi_R(x)\equiv\lfloor\Lambda x\rfloor\pmod{p^\ell o}$: $t^i=t^{\lfloor\Lambda x\rfloor}$, so $\Theta_t=\tau^{\mathsf N}_{D,t}$ (Lemma~\ref{gm:lem:fcalc}(3)); and $\binom{r-i}n\equiv\binom{-\lfloor\Lambda x\rfloor-1}n$ for $n<p^\ell$ (Lemma~\ref{gm:lem:lucas}(1)), so $\mathfrak B_n=\beta^D_n$ for $n<p^\ell$.

By Proposition~\ref{gm:prop:torfix} with $j=D$, $\beta^D_n(\Lambda\cdot y)_{\ge l}\subseteq(\Lambda\cdot y)_{\ge l-n}$ for $l\in\Z$; hence $\mathfrak B_nb_{Q,\ge l}\subseteq b_{Q,\ge l-n}$ for all $n\in\N$, $l\in\Z$: if $l>Q$ the left side is $0$, if $l-n\le-Q$ the right side is $W$, and otherwise $-Q<l-n\le l\le Q$, so $n<2Q<p^\ell$, $\mathfrak B_n=\beta^D_n$, and both steps are steps of $\Lambda\cdot y$.

By Lemma~\ref{gm:lem:grtriple}(4) and Lemma~\ref{gm:lem:Imono}(1), $\mathcal I(\mathcal P(\varphi_R),b_Q,\mathcal P(-\varphi_R-1);t)=(\tau^{\mathsf N}_{D,t})^{-1}\cdot b_Q[-1]$. As $R\to\infty$, $\mathcal P(\varphi_R)\to z^+$ and $\mathcal P(-\varphi_R-1)\to z^-$ ($\operatorname{dist}^2=\int(\varphi_R-\lfloor\Lambda x\rfloor)^2\,d\mu\to0$); then let $Q\to\infty$. Proposition~\ref{gm:prop:satproj}(3) and Lemma~\ref{rp:lem:end}(2) give \eqref{gm:eq:torexact}.

Now $z^+_{\ge\alpha}=C(\{\Lambda x\ge\lceil\alpha\rceil\})$, $(\Lambda\cdot n^+)_{\ge\alpha}=C(\{\Lambda x\ge\alpha\})$, $z^-_{\ge\alpha}=C(\{\Lambda x<-\lceil\alpha\rceil\})$, $(\Lambda\cdot n^-)_{\ge\alpha}=C(\{\Lambda x\le-\alpha\})$, and $\lceil\alpha\rceil-1<\alpha\le\lceil\alpha\rceil$; so
\[
 z^+\preceq_0\Lambda\cdot n^+\preceq_1z^+,\qquad z^1\preceq_0\Lambda\cdot y\preceq_1z^1,\qquad z^-\preceq_0\Lambda\cdot n^-\preceq_1z^-,\qquad z^1[-1]\preceq_{-1}z^1\preceq_1z^1[-1].
\]
Let $X^\sharp=\mathcal I(\Lambda\cdot n^+,\Lambda\cdot y,\Lambda\cdot n^-;t)$, $Z=(\tau^{\mathsf N}_{D,t})^{-1}\cdot(\Lambda\cdot y)$ and $\tau=\tau^{\mathsf N}_{D,t}$. By Lemma~\ref{gm:lem:Imono}(2) and \eqref{gm:eq:torexact},
\[
 X^\sharp\preceq_3\tau^{-1}\cdot z^1[-1]\preceq_{-1}\tau^{-1}\cdot z^1\preceq_0Z,\qquad Z\preceq_1\tau^{-1}\cdot z^1\preceq_1\tau^{-1}\cdot z^1[-1]\preceq_0X^\sharp,
\]
so $X^\sharp$ and $Z$ are $2$-close. By Lemma~\ref{gm:lem:Imono}(3), $X^\sharp=\Lambda\cdot\mathcal I(n^+,y,n^-;t^{p^D})$, and $Z=\Lambda\cdot((\tau^{\mathsf N}_{D,t})^{-1}\cdot y)$; so $\mathcal I(n^+,y,n^-;t^{p^D})$ and $(\tau^{\mathsf N}_{D,t})^{-1}\cdot y$ are $2p^{-D}$-close, hence $3p^{-D}$-close. The last assertion follows with Theorem~\ref{gm:thm:J12}.
\end{proof}

\section{Single-coordinate representatives}\label{ss:single}
\sectionopening{We prove Lemma~\ref{c0:inp:single} of \S\ref{c0:sss:atoms}: single-coordinate representatives of the characteristic zero data, for the matrices $r_1$ ($\varepsilon=1$) and $r_0$ ($\varepsilon=0$). The proof has three main parts. In \S\ref{sg:sss:finish} we introduce lifted representatives and prove a finishing lemma (scaling, transport, rounding and truncation to the bound $\rho_1$), using the realization calculus of \S\ref{rp:sss:calculus} and the rounding Lemma~\ref{c0:lem:rnd}. In \S\ref{sg:sss:one} we treat $\varepsilon=1$: base representatives of one coordinate of sizes $t^2$ and $3t^2$ (Lemma~\ref{sg:inp:base}, proved in \S\ref{sg:sss:base} from the single-interval lifts of Proposition~\ref{sg:inp:interval}) are finished and moved to the matrix $r_1$ by a transport of columns. In \S\ref{sg:sss:zero} we treat $\varepsilon=0$: lifted representatives along the sizes $z\ge t^2$ are obtained by induction on the order from anchor data, sums, removal of columns and covectors, and exchange and decrement of orders (Lemmas~\ref{sg:inp:anchor}, \ref{sg:lem:sum}, \ref{sg:lem:remove} (through the Lipschitz bound of Lemma~\ref{sg:inp:calc}), \ref{sg:lem:rowrem}, \ref{sg:inp:swap} and~\ref{sg:inp:decr}); the anchor statement, Lemma~\ref{sg:inp:anchor}, is proved in \S\ref{an:ss:anchor} from the anchor data of Proposition~\ref{an:inp:data}, the shear of Lemma~\ref{an:inp:pencil} and the inequality for pencils of Proposition~\ref{an:inp:arch}. In \S\ref{sg:sss:base} we prove the base representatives, and in \S\S\ref{sg:sss:xing}--\ref{sg:sss:swapproof} the exchange of orders, with the level inequality of pencils at a prime (Lemma~\ref{sg:inp:level}). The assembly is Proposition~\ref{sg:prop:single} in \S\ref{sg:sss:proof}.}

Throughout, $Q,\mu=J^6$ are as in \eqref{eq:engconst}, $t,\pi=e^{-10t},\sigma,\lambda$ as in Lemma~\ref{ea:lem:params}, $\kappa=\sigma^2=\kappa'$ of \eqref{ea:eq:Lint}, so $\frac13\lambda^2\le\kappa\le\frac38\lambda^2$ by \eqref{ea:eq:kappa}; $r,\beta_I,\mathcal C$ as in Proposition~\ref{inp:monbasis}, $n\le Q$, and $\eta_i=\lambda/Q^i$.

The reductions and (M1)--(M3) are those of Proposition~\ref{rp:inp:model}, $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization} with the properties of Proposition~\ref{rp:inp:realization}, the model is that of Definition~\ref{c0:def:char0data}, and (G) for $\mathcal G$ is that of Proposition~\ref{bt:inp:building}; these propositions are proved without the results of this section. Put
\[
 v_F=\lceil\log_2d\rceil+2,\qquad L_F=\log(6d^2)+2\delta_F,\qquad H_F(U)=10^{12}n^6v_F^2\bigl(L_F+\log(U^{13}+1)\bigr),
\]
and, for an integer $U\ge1$, let $p_U$ be the integer with $4U^4\le2^{p_U}<8U^4$. We fix integers $U_0,U$ with
\begin{equation}\label{sg:eq:U}
 \begin{gathered}
 U_0\ge8,\quad 4H_F(U)\le U_0J,\quad v_F\le U,\\
 Q^{100}U_0\bigl((p_U+1)(r'+1)\bigr)^n\le U\ \ (0\le r'\le40nv_F),\quad U^{60}\le t ,
 \end{gathered}
\end{equation}
as in \cite{AAC}; such integers exist by Lemma~\ref{sg:lem:U} below. Taking $r'=0$, $Q^{100}U_0\le U$. Put
\begin{equation}\label{sg:eq:consts}
 J_1=U_0J,\qquad \rho_1=\lceil U^9\lambda\rceil,\qquad \epsilon_1=\frac{\lambda}{U^5},\qquad h_1=\frac{\lambda^2J_1}{U^3},\qquad h_2=\frac{\lambda^2J_1}{U},\qquad \mu_1=J^{11/2}.
\end{equation}
By Lemma~\ref{ea:lem:params}, $J=t^{530\lambda_n}$, $Q^{60}\le t\le\lambda$, and $Q\le U\le t^{1/60}$. We use the following consequences:
\begin{equation}\label{sg:eq:num}
 4U^5\le\lambda,\qquad U^4t^3\le J,\qquad J\le e^t,\qquad Q^{20}U\le J^{1/2},\qquad U_0Q^{95}\le U .
\end{equation}
Indeed $4U^5\le U^{60}\le t\le\lambda$; $U^4t^3\le t^4\le J$; by \eqref{ea:eq:tQ}, $s=\log t\ge12000\cdot530\,\lambda_n\log(2Q)\ge530\lambda_n$, so $\log J=530\lambda_ns\le s^2\le e^s=t$; $Q^{20}U\le U^2\le t\le J^{1/2}$; and $U_0Q^{95}\le U_0Q^{100}\le U$.

\begin{lemma}\label{sg:lem:U}
Assume $n\ge1$ and $J\ge Q_m\delta_F(E_n)$. Then $U_0=8\lceil1+\log d\rceil^2$ and $U=\lfloor t^{1/60}\rfloor$ satisfy \eqref{sg:eq:U}.
\end{lemma}

\begin{proof}
Put $B=1+\log d\ge1$, $s=\log t$ and $K=12000\cdot530\,n\lambda_n$, so that $E_n=530\lambda_nK$ \eqref{ea:eq:consts} and $\log J=530\lambda_ns$. By the definition of $\delta_F(\cdot)$ in \S\ref{sec:notation}, $\delta_F(E_n)=B^{E_n}+\delta_F$ with $\delta_F\ge0$, so $J\ge B^{E_n}$ and $B+\delta_F\le\delta_F(E_n)\le J/Q_m$. With \eqref{ea:eq:tQ} and $\lambda_n\ge2094$,
\[
 \log B\le\frac{\log J}{E_n}=\frac sK,\qquad \log Q\le\log(2Q)\le\frac sK,\qquad K\ge10^{10}n,\qquad s\ge K .
\]
\emph{$U_0$.} $8\le U_0\le8(2B)^2$, so $\log U_0\le\log32+2s/K\le s/1000$. Next, $v_F\le\frac{\log d}{\log2}+3\le3B$, $L_F\le2+2\log d+2\delta_F\le2B+2\delta_F$, $\log(U^{13}+1)\le\log2+\frac{13}{60}s\le s$ and $n\le Q$. Hence
\[
 4H_F(U)\le4\cdot10^{12}Q^6\cdot9B^2(2B+2\delta_F+s)\le B^2\bigl(8\cdot10^{13}Q^6\,\delta_F(E_n)+4\cdot10^{13}Q^6s\bigr)\le B^2J\le U_0J,
\]
as $8\cdot10^{13}Q^6\le2^{-1}(2Q)^{20}\le\frac12Q_m$, and $s\le t\le J^{1/2}$, $8\cdot10^{13}Q^6\le Q^{50}\le J^{1/2}$ \eqref{ea:eq:Jlarge}.

\emph{$U$.} $U^{60}\le t$. As $t\ge2^{120}$, $U\ge t^{1/60}-1\ge\frac12t^{1/60}$, i.e.\ $\log U\ge\frac s{60}-\log2$. So $v_F\le3B\le3e^{s/K}\le\frac12e^{s/60}\le U$. Next $2^{p_U}<8U^4\le8t^{1/15}$, so $p_U+1\le4+\frac s{15\log2}\le s$; for $0\le r'\le40nv_F$, $r'+1\le41nv_F\le123nB$; and $n\le s$. Write $s=nx$ with $x\ge K/n\ge10^{10}$; then $5+2\log x\le x/400$, $\log s\le\log Q+\log x$ and $n\log Q\le ns/K\le s/10^{10}$. Hence
\[
\begin{aligned}
 \log\Bigl(Q^{100}U_0\bigl((p_U+1)(r'+1)\bigr)^n\Bigr)&\le100\log Q+\log U_0+n\log(123s^2)+n\log B\\
 &\le\frac{100s}K+\frac s{1000}+n(5+2\log x)+2n\log Q+\frac{3ns}K\\
 &\le s\Bigl(\frac1{10^8}+\frac1{1000}+\frac1{400}+\frac5{10^{10}}\Bigr)\le\frac s{60}-\log2\le\log U .
\end{aligned}\qedhere
\]
\end{proof}

\emph{Realization outside a set.} For a family $Z$ indexed by a finite set $A$, a matrix $w\in\OO_F^{\Sigma\times A}$, a weight vector $a\ge0$ on $\Sigma\times\{0,\dots,n-1\}$, $y\in\mathfrak F$ and $e,p,m\ge0$, we write
\[
 \operatorname{Rl}(Z,w,a;\,y,e,p;\,m)
\]
if, on $\mathcal S$ outside $m$ (\S\ref{ssec:pairs}, Lemma~\ref{lem:pairs}), $y$ is realized at $(P,\tau)$ by $(Z,w,a)$ with error $e$ and closeness $p$ (Definition~\ref{rp:def:real}(1)). Thus $\operatorname{Rz}(Z,w,a;y,e,i,c)$ means that $y$ is of class $c$ and $\operatorname{Rl}(Z,w,a;y,e,i\pi;c\mu)$. A \emph{uniform family of sizes $z\in\R^A$} is a family $Z=(Z_\alpha)_{\alpha\in A}$ of independent random integers on $\Omega$, each depending on a finite set, $Z_\alpha$ uniform on $\{-\lfloor e^{z_\alpha}\rfloor,\dots,\lfloor e^{z_\alpha}\rfloor\}$.

For a weight vector $a$ put $|a|_1=\sum_{x}a_x$. For $\alpha\in\Sigma$ and $0\le j<n$, $\delta_{(\alpha,j)}$ is the weight vector with the single entry $1$ at $(\alpha,j)$; $\mathbf 1$ is the $1\times1$ matrix with entry $1$.

\begin{lemma}\label{sg:lem:gram}
For a weight vector $a\ge0$, $|a|_G^2\le n\kappa|a|_1^2$. If $(P,\tau)\in\mathcal S$, $M$ is nondegenerate and $E$ is jointly uniform, then $\xi_P(E,M,a)$ is normal of variance $|a|_G^2$.
\end{lemma}

\begin{proof}
$0\le G_\kappa(x,x')\le n\kappa$ for all $x,x'$, so
\[
 |a|_G^2=\sum_{x,x'}a_xG_\kappa(x,x')a_{x'}\le n\kappa|a|_1^2.
\]
By (R2) (Proposition~\ref{rp:prop:realization}), $u=\xi_P(E,M,a)$ is normal and $\|u\|^2=\langle u,u\rangle=|a|_G^2$.
\end{proof}

\subsection{Lifted representatives and the finishing lemma}\label{sg:sss:finish}
Using the notation of \S\ref{c0:sss:atoms}, we define truncation and lifted representatives, and we prove the finishing lemma, which turns a realized filtration of arbitrary bound into a $\rho_1$-bounded one.

\begin{definition}\label{sg:def:trunc}
Let $K\ge1$ be an integer and $y$ a point of a filtered space with largest subspace $\mathcal W$ (Definition~\ref{rp:def:points}). The \emph{truncation} $T_Ky$ has the steps
\[
 (T_Ky)_{\ge a}=\mathcal W\ (a\le-K),\qquad (T_Ky)_{\ge a}=y_{\ge a}\ (-K<a\le K),\qquad (T_Ky)_{\ge a}=0\ (a>K).
\]
Put $\psi_K(u)=\max(-K,\min(u,K))$. Then $\psi_K$ is nondecreasing, $|\psi_K(u)-\psi_K(u')|\le|u-u'|$, and $\psi_K^{-1}([a,\infty))$ is $\R$ for $a\le-K$, $[a,\infty)$ for $-K<a\le K$ and $\varnothing$ for $a>K$.
\end{definition}

\begin{lemma}[Truncation]\label{sg:lem:trunc}
Let $K\ge1$ be an integer.
\begin{enumerate}
\item For a point $u$ (of $\mathfrak F$ or of $\mathfrak F_P$), $T_Ku$ is a point, $\operatorname{law}(T_Ku)=(\psi_K)_*\operatorname{law}(u)$, and $\nu_{T_Ku,u}$ is the image of $\operatorname{law}(u)$ under $v\mapsto(\psi_K(v),v)$. For points $u,u'$ of the same space, $\nu_{T_Ku,T_Ku'}$ is the image of $\nu_{u,u'}$ under $\psi_K\times\psi_K$, and $\operatorname{dist}(T_Ku,T_Ku')\le\operatorname{dist}(u,u')$.
\item For $y\in\mathfrak F$ and $(P,\tau)\in\mathcal S$, $(T_Ky)_P=T_K(y_P)$.
\item If $y\in\mathfrak F$ is $(R,D)$-bounded for some $R\in\N$, then $T_Ky$ is $(K,D)$-bounded.
\item If $u$ is normal of variance $v_0$, then $\operatorname{dist}(T_Ku,u)\le v_0/K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $T_Ku$ is decreasing in $a$. For $c\le-K$ every $a<c$ has $(T_Ku)_{\ge a}=\mathcal W$; for $-K<c\le K$ the steps at $a\in(-K,c)$ are $u_{\ge a}$, with greatest lower bound $u_{\ge c}$; for $c>K$ the steps at $a\in(K,c)$ are $0$. So $T_Ku$ is left continuous, and its steps have least upper bound $\mathcal W$ and greatest lower bound $0$.

By the description of $\psi_K^{-1}([a,\infty))$, $\lambda((T_Ku)_{\ge a})=\operatorname{law}(u)(\psi_K^{-1}[a,\infty))$; so $\operatorname{law}(T_Ku)=(\psi_K)_*\operatorname{law}(u)$, which is supported in $[-K,K]$, and $T_Ku$ is a point. Since $(T_Ku)_{\ge a}\in\{\mathcal W,u_{\ge a},0\}$ and $u_{\ge a}\wedge u_{\ge b}=u_{\ge\max(a,b)}$,
\[
 \lambda\bigl((T_Ku)_{\ge a}\wedge u_{\ge b}\bigr)=\operatorname{law}(u)\bigl(\psi_K^{-1}[a,\infty)\cap[b,\infty)\bigr),
\]
and by the same case distinction in both arguments,
\[
 \lambda((T_Ku)_{\ge a}\wedge(T_Ku')_{\ge b})=\nu_{u,u'}(\psi_K^{-1}[a,\infty)\times\psi_K^{-1}[b,\infty)).
\]
By the uniqueness in Lemma~\ref{rp:lem:coupling}, the couplings are the stated images. Hence
\[
 \operatorname{dist}(T_Ku,T_Ku')^2=\int(\psi_K(v)-\psi_K(v'))^2\,d\nu_{u,u'}\le\int(v-v')^2\,d\nu_{u,u'}=\operatorname{dist}(u,u')^2 .
\]
(2) By (M1) of Proposition~\ref{rp:inp:model}, $\lambda(\mathcal V_P)=1$ and $\lambda(0_P)=0$; as $\lambda$ is strictly monotone on $\mathfrak L_P$, $\mathcal V_P$ is the largest subspace and $0_P=0$. By (M2), $((T_Ky)_P)_{\ge a}=((T_Ky)_{\ge a})_P$, which is $\mathcal V_P$, $(y_P)_{\ge a}$ or $0_P$ according to the three cases.

(3) The steps of $T_Ky$ lie in $\{\mathcal V,0\}\cup\{y_{\ge a}\}\subset\mathfrak L^{\rm st}$. If $K\ge R$, then $T_Ky=y$, as $y_{\ge a}=\mathcal V$ for $a\le-R$ and $y_{\ge a}=0$ for $a>R$; and $y$ is $(K,D)$-bounded. Let $K<R$. Since $K\in\Z$ and $y_{\ge a}=y_{\ge\lceil a\rceil}$, $(T_Ky)_{\ge a}=(T_Ky)_{\ge\lceil a\rceil}$; and $(T_Ky)_{\ge-K}=\mathcal V$, $(T_Ky)_{\ge K+1}=0$. By \eqref{c0:eq:degneg},
\[
 \deg T_Ky=-\sum_{k=1-K}^K\deg y_{\ge k}\le-\sum_{k=1-R}^R\deg y_{\ge k}=\deg y\le D .
\]
(4) By (1),
\[
 \operatorname{dist}(T_Ku,u)^2=\int(\psi_K(v)-v)^2\,d\operatorname{law}(u)(v).
\]
For $|v|>K$, $0\le|v|-K\le v^2/(2K)$, since $v^2-2K|v|+2K^2=(|v|-K)^2+K^2\ge0$; hence
\[
 (\psi_K(v)-v)^2=(|v|-K)^2\le v^4/(4K^2).
\]
For $|v|\le K$, $\psi_K(v)=v$. For the centred Gaussian of variance $v_0$, $\int v^4=3v_0^2$; hence
\[
 \operatorname{dist}(T_Ku,u)^2\le3v_0^2/(4K^2)\le v_0^2/K^2.
\]
\end{proof}

\begin{definition}\label{sg:def:lift}
Let $A$ be a finite set, $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $a\ge0$ a weight vector on $\Sigma\times\{0,\dots,n-1\}$, $D\in\R$ and $c\in\N$. We write $\operatorname{Lift}(z,w,a;\,D,c)$ if for every uniform family $Z$ of sizes $z$ there is a $(\rho_1,D+ch_1)$-bounded $y\in\mathfrak F$ with
\[
 \operatorname{Rl}\bigl(Z,w,a;\ y,\ c\,\epsilon_1,\ 100\pi;\ c\,\mu_1\bigr).
\]
\end{definition}

\begin{lemma}[Lifted representatives]\label{sg:lem:liftcalc}
Let $z,w,a,D,c$ be as in Definition~\ref{sg:def:lift}.
\begin{enumerate}
\item (\emph{mono}) If $\operatorname{Lift}(z,w,a;D,c)$, $D+ch_1\le D'+c'h_1$ and $c\le c'$, then $\operatorname{Lift}(z,w,a;D',c')$.
\item (\emph{zero}) If $\tau(w)$ is nondegenerate for all $(P,\tau)\in\mathcal S$, then $\operatorname{Lift}(z,w,0;0,0)$.
\item (\emph{columns}) Let $f:A\to A'$ be injective, $z'\in\R^{A'}$ with $z'\circ f=z$, and $w'\in\OO_F^{\Sigma\times A'}$ the transport of $w$ by $\phi(v)=v\circ f$ $(v\in\Z^{A'})$, i.e.\ $\sum_{\alpha'}w'_{\sigma,\alpha'}v_{\alpha'}=\sum_\alpha w_{\sigma,\alpha}v_{f(\alpha)}$. If $\operatorname{Lift}(z,w,a;D,c)$, then $\operatorname{Lift}(z',w',a;D,c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $Z$ be a uniform family of sizes $z$, and $y$ as in Definition~\ref{sg:def:lift}. It is $(\rho_1,D'+c'h_1)$-bounded. As $c\epsilon_1\le c'\epsilon_1$ and $c\mu_1\le c'\mu_1$, Lemma~\ref{rp:lem:calcP}(1) with $y'=y$ gives the relation $\operatorname{Rl}(Z,w,a;\,y,\,c'\epsilon_1,\,100\pi;\,c'\mu_1)$.

(2) Let $y=0$ be the origin. It is $(1,0)$-bounded by \eqref{c0:eq:degneg}, hence $(\rho_1,0)$-bounded. For $(P,\tau)\in\mathcal S$, $\tau(w)$ is nondegenerate, and for every jointly uniform $E$, $\xi_P(E,\tau(w),0)=0\cdot\xi_P(E,\tau(w),0)$ is the origin by (R2) for the functor of Proposition~\ref{rp:prop:realization}, as is $0_P$ (Lemma~\ref{sg:lem:trunc}(2) with the steps $\mathcal V,0$). So the distance is $0$, and $\operatorname{Rl}(Z,w,0;0,0,100\pi;0)$.

(3) Let $Z'$ be a uniform family of sizes $z'$. Its subfamily $Z=Z'\circ f=(Z'_{f(\alpha)})_\alpha$ is a uniform family of sizes $z'\circ f=z$. Let $y$ be as in Definition~\ref{sg:def:lift} for $Z$. The map $\phi:\Z^{A'}\to\Z^A$ is additive and surjective, as $f$ is injective, and $\phi(Z')=Z$, so $\Pr(1\cdot Z\ne\phi(Z'))=0$.

At every pair where $y$ is realized by $(Z,w,a)$ with error $c\epsilon_1$ and closeness $100\pi$, Lemma~\ref{rp:lem:calcP}(4) with $g=1$, $p'=0$ shows that $y=1\cdot y$ is realized by $(Z',w',a)$ with error $c\epsilon_1$ and closeness $100\pi$. So $\operatorname{Rl}(Z',w',a;y,c\epsilon_1,100\pi;c\mu_1)$.
\end{proof}

\begin{lemma}[Finishing]\label{sg:lem:finish}
Let $Z$ be indexed by $A$, $w\in\OO_F^{\Sigma\times A}$, $a\ge0$ a weight vector with $|a|_1\le U$, $\vartheta>0$, $D\ge0$, $e,p,m\ge0$, $R\in\N$, and let $y\in\mathfrak F$ be $(R,\vartheta D)$-bounded with
\[
 \operatorname{Rl}\bigl(Z,w,\vartheta a;\ y,\ \vartheta e,\ p;\ m\bigr).
\]
Let $Z'$ be indexed by $A'$, $\phi:\Z^{A'}\to\Z^A$ additive and surjective, $w'$ the transport of $w$ by $\phi$, $g\in\mathcal G$ and $0\le p'\le p$ with $\Pr(g\cdot Z\ne\phi(Z'))\le p'$. Then there is a $(\rho_1,D)$-bounded $y'\in\mathfrak F$ with
\[
 \operatorname{Rl}\bigl(Z',w',a;\ y',\ e+\tfrac12\epsilon_1,\ p-p';\ m\bigr).
\]
\end{lemma}

\begin{proof}
\emph{Construction.} Lemma~\ref{c0:lem:rnd} for $y$, $R_1=R$, $D_1'=\vartheta D$ and $\vartheta^{-1}$ gives a $(\lceil R/\vartheta\rceil+1,D)$-bounded $y_1$ with $\operatorname{dist}(y_1,\vartheta^{-1}\cdot y)\le1$. Put $y_2=T_{\rho_1}y_1$ and $y'=g\cdot y_2$. By Lemma~\ref{sg:lem:trunc}(3), $y_2$ is $(\rho_1,D)$-bounded.

$g=1 \Longrightarrow y'=y_2$. Otherwise, by (G) of Proposition~\ref{bt:inp:building} the steps $g(y_{2,\ge a})$ of $y'$ lie in $\mathfrak L^{\rm st}$, $g\mathcal V=\mathcal V$ and $g0=0$, and $\deg y'=\deg y_2$ by Lemma~\ref{bt:lem:bprops}(5); so $y'$ is $(\rho_1,D)$-bounded.

\emph{Realization.} Let $(P,\tau)\in\mathcal S$ be a pair at which $y$ is realized by $(Z,w,\vartheta a)$ with error $\vartheta e$ and closeness $p$; this holds on $\mathcal S$ outside $m$. By Lemma~\ref{rp:lem:calcP}(2) with $\vartheta^{-1}$, $\vartheta^{-1}\cdot y$ is realized by $(Z,w,a)$ with error $e$ and closeness $p$, and by Lemma~\ref{rp:lem:calcP}(1), $y_1$ with error $e+1$.

Let $E$ be a reduction of $Z$ with closeness $p$, $M=\tau(w)$ and $u=\xi_P(E,M,a)$. By Lemma~\ref{sg:lem:gram}, $u$ is normal of variance $v_0\le n\kappa|a|_1^2\le Q\lambda^2U^2$. By Lemma~\ref{sg:lem:trunc}(2),(1),(4),
\[
 \operatorname{dist}\bigl((y_2)_P,u\bigr)\le\operatorname{dist}\bigl(T_{\rho_1}(y_{1,P}),T_{\rho_1}u\bigr)+\operatorname{dist}(T_{\rho_1}u,u)\le e+1+\frac{Q\lambda^2U^2}{U^9\lambda}\le e+\frac{\epsilon_1}4+\frac{\epsilon_1}{U}\le e+\frac{\epsilon_1}2 ,
\]
by $\rho_1\ge U^9\lambda$, $Q\le U$ and $1\le\lambda/(4U^5)$ \eqref{sg:eq:num}. So $y_2$ is realized at $(P,\tau)$ by $(Z,w,a)$ with error $e+\frac12\epsilon_1$ and closeness $p$, and by Lemma~\ref{rp:lem:calcP}(4), $y'=g\cdot y_2$ is realized by $(Z',w',a)$ with error $e+\frac12\epsilon_1$ and closeness $p-p'$.
\end{proof}

\subsection{The case \texorpdfstring{$\varepsilon=1$}{epsilon=1}}\label{sg:sss:one}
We prove the case $\varepsilon=1$ of Lemma~\ref{c0:inp:single} from base representatives of one coordinate of size $t^2$ (Lemma~\ref{sg:inp:base} gives the sizes $t^2$ and $3t^2$; the size $3t^2$ is used in Lemma~\ref{sg:inp:decr}). The base representatives are proved in \S\ref{sg:sss:base} from the single-interval lifts of Proposition~\ref{sg:inp:interval}.

The assertions of \S\ref{ss:single} are made under $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, with $t,\lambda,\sigma$ as in Lemma~\ref{ea:lem:params} and $U_0,U$ as in \eqref{sg:eq:U}. Proposition~\ref{iv:inp:prime} is read jointly with Proposition~\ref{mp:inp:datum} and Proposition~\ref{pl:inp:int} through the data $F_P$, $D^{\rm c}_P$, $S_P$ of its clause (IP3) (Remark~\ref{iv:rem:prime}); (IP3) then holds for the functor of every realizing model, with constants uniform in $(P,\tau)$.

Lemma~\ref{sg:inp:calc} holds for every such choice. The objects are fixed in the order of \cite{AAC}: first the anchor data $(r_{\rm a},s,\ell)$ of Proposition~\ref{an:inp:data}, which depend only on $F$, $n$ and $U$; then the finite set $\mathfrak Z$ of sizes \eqref{an:eq:sizes} and the set $B_{\rm int}$ of Proposition~\ref{sg:inp:interval}; then $\mathcal P=\mathcal P_J\setminus B_{\rm int}$ and $\mathcal S$, at whose pairs (1), (2) of Proposition~\ref{sg:inp:interval} hold, and at whose pairs (A5) of Lemma~\ref{sg:inp:anchor} is proved.

\begin{lemma}[Base representatives]\label{sg:inp:base}
Assume (E0) of Proposition~\ref{inp:engchar0}, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$. Let $0\le j<n$, $z\in\{t^2,3t^2\}$, and let $V$ be a random integer on $\Omega$, depending on a finite set and uniform on $\{-\lfloor e^{z}\rfloor,\dots,\lfloor e^{z}\rfloor\}$. There are $R\in\N$ and an $(R,D_{\rm b})$-bounded $y\in\mathfrak F$ with
\[
 \operatorname{Rl}\bigl(V,\mathbf 1,\delta_{(\ast,j)};\ y,\ e_{\rm b},\ J^{-1/3};\ J^5\bigr),\qquad D_{\rm b}=\frac{\lambda^2J}{t^{13}},\qquad e_{\rm b}=\lambda\Bigl(\frac4{t^3}+\frac2{t^4}+\frac{\sqrt{2n}}{t^2}\Bigr).
\]
\end{lemma}

The proof is in \S\ref{sg:sss:base}. Below, ``Lemma~\ref{sg:inp:base}'' includes its hypotheses.

\begin{lemma}\label{sg:lem:base}
Assume the hypotheses of Lemma~\ref{sg:inp:base}. Let $j,z,V$ be as there. There are $R\in\N$ and an $(R,\frac12h_1)$-bounded $y\in\mathfrak F$ with $\operatorname{Rl}(V,\mathbf 1,\delta_{(\ast,j)};\,y,\frac12\epsilon_1,100\pi;\frac12\mu_1)$.
\end{lemma}

\begin{proof}
Let $y$ be as in Lemma~\ref{sg:inp:base}. We compare the constants, using \eqref{sg:eq:U}, \eqref{sg:eq:num}, $n\le Q\le U$, $U\ge Q^{100}U_0\ge10^6$ and $t\ge U^{60}$.

\emph{Degree.} As $4U^3\le t^{13}$ and $U_0\ge1$,
\[
 D_{\rm b}=\frac{\lambda^2J}{t^{13}}\le\frac{\lambda^2J}{4U^3}\le\frac{\lambda^2U_0J}{2U^3}=\frac12h_1 .
\]
\emph{Error.} $\sqrt{2n}\le U$ and $t\ge1$, so
\[
 e_{\rm b}\le\lambda(6+U)/t\le2\lambda U/U^{60}\le\lambda/(2U^5)=\frac12\epsilon_1.
\]

\emph{Closeness and exceptional set.} By \eqref{sg:eq:num}, $\pi=e^{-10t}\le J^{-10}$, so $100\pi\le J^{-1/3}$; and $J^5\le\frac12J^{11/2}=\frac12\mu_1$, as $J\ge4$.

Every reduction with closeness $100\pi$ has closeness $J^{-1/3}$; so Lemma~\ref{rp:lem:calcP}(1) with $y'=y$ gives $\operatorname{Rl}(V,\mathbf 1,\delta_{(\ast,j)};y,\frac12\epsilon_1,100\pi;\frac12\mu_1)$, and $y$ is $(R,\frac12h_1)$-bounded.
\end{proof}

\begin{lemma}[One coordinate]\label{sg:lem:onecoord}
Assume the hypotheses of Lemma~\ref{sg:inp:base}. For $0\le j<n$ and $z\in\{t^2,3t^2\}$, $\operatorname{Lift}\bigl((z)_{\ast},\mathbf 1,\delta_{(\ast,j)};\,0,1\bigr)$.
\end{lemma}

\begin{proof}
Let $V$ be a uniform family of sizes $(z)_\ast$, i.e.\ one random integer as in Lemma~\ref{sg:inp:base}, and let $R,y$ be as in Lemma~\ref{sg:lem:base}. As $\frac12h_1\le h_1$, $y$ is $(R,h_1)$-bounded. Lemma~\ref{sg:lem:finish} with $\vartheta=1$, $D=h_1$, $e=\frac12\epsilon_1$, $p=100\pi$, $m=\frac12\mu_1$, $|\delta_{(\ast,j)}|_1=1\le U$, $Z'=V$, $\phi=\mathrm{id}$, $w'=\mathbf 1$, $g=1$ and $p'=0$ (so (G) is not used) gives a $(\rho_1,h_1)$-bounded $y'$ with $\operatorname{Rl}(V,\mathbf 1,\delta_{(\ast,j)};y',\epsilon_1,100\pi;\frac12\mu_1)$. As $\frac12\mu_1\le\mu_1$, this is the assertion with $D=0$, $c=1$.
\end{proof}

\begin{proposition}[$\varepsilon=1$]\label{sg:prop:one}
Assume the hypotheses of Lemma~\ref{sg:lem:onecoord}. Let $0\le j<n$ and let $V=(V_I)_{I\in\mathcal C}$ be a uniform family of sizes $(t^2)_{I\in\mathcal C}$. There is a $(\rho_1,(j+1)\kappa t^2+\eta_{90}\lambda J)$-bounded $y\in\mathfrak F$ with
\[
 \operatorname{Rl}\bigl(V,r_1,\delta_{(\ast,j)};\ y,\ \eta_{90},\ 100\pi;\ \mu/Q^{20}\bigr).
\]
\end{proposition}

\begin{proof}
Let $f:\{\ast\}\to\mathcal C$, $f(\ast)=\varnothing$. Then $(t^2)_I\circ f=(t^2)_\ast$, and for $v\in\Z^{\mathcal C}$, $\sum_I(r_1)_{\ast,I}v_I=v_\varnothing=\mathbf 1\cdot v_{f(\ast)}$; so $r_1$ is the transport of $\mathbf 1$ by $v\mapsto v\circ f$. By Lemmas~\ref{sg:lem:onecoord} ($z=t^2$) and~\ref{sg:lem:liftcalc}(3), $\operatorname{Lift}((t^2)_{I\in\mathcal C},r_1,\delta_{(\ast,j)};0,1)$.

Hence there is a $(\rho_1,h_1)$-bounded $y$ with $\operatorname{Rl}(V,r_1,\delta_{(\ast,j)};y,\epsilon_1,100\pi;\mu_1)$. By \eqref{sg:eq:U} and \eqref{sg:eq:num},
\[
 h_1=\frac{\lambda^2U_0J}{U^3}\le\frac{\lambda^2J}{Q^{90}}=\eta_{90}\lambda J\le(j+1)\kappa t^2+\eta_{90}\lambda J,\qquad \epsilon_1=\frac\lambda{U^5}\le\eta_{90},\qquad \mu_1=\frac{J^6}{J^{1/2}}\le\frac{\mu}{Q^{20}} ,
\]
as $U_0Q^{90}\le U^3$, $Q^{90}\le U^5$ and $Q^{20}\le J^{1/2}$. Conclude by Lemma~\ref{rp:lem:calcP}(1).
\end{proof}

\subsection{The case \texorpdfstring{$\varepsilon=0$}{epsilon=0}}\label{sg:sss:zero}
We prove the case $\varepsilon=0$ of Lemma~\ref{c0:inp:single}. We introduce orders and lifted representatives at an order and prove their elementary rules (Lemma~\ref{sg:lem:ordcalc}). We prove the sum of two lifted representatives (Lemma~\ref{sg:lem:sum}) and the removal of columns (Lemma~\ref{sg:lem:remove}), the latter from a bound for the Lipschitz constant of the realization (Lemma~\ref{sg:inp:calc}), and the removal of a covector by averaging translates (Lemma~\ref{sg:lem:rowrem}).

The exchange of orders is Lemma~\ref{sg:inp:swap}, proved in \S\S\ref{sg:sss:xing}--\ref{sg:sss:swapproof}, and the anchor statement is Lemma~\ref{sg:inp:anchor}, proved in \S\ref{an:ss:anchor}; the decrement of an order follows from the exchange and the removal of a covector (Lemma~\ref{sg:inp:decr}). From them, lifted representatives of $r_0$ at all sizes $t^2\le z\le J_1/4$ are obtained by induction on the order (Proposition~\ref{sg:prop:orders}), and the case $\varepsilon=0$ follows (Propositions~\ref{sg:inp:lift} and~\ref{sg:prop:zero}). Put $N_1=2^{U+2}$.

\emph{Orders.} An \emph{order} on a finite set $\Sigma$ is a map $o:\Sigma\to\{0,\dots,n\}$; its weight $\delta_o$ on $\Sigma\times\{0,\dots,n-1\}$ is
\[
 (\delta_o)_{(x,i)}=[\,i+1=o(x)\,],\qquad\text{so}\qquad |\delta_o|_1=\#\{x:o(x)\ge1\}\le\sum_xo(x),
\]
and for $\Sigma=\{\ast\}$, $o(\ast)=j+1$, $\delta_o=\delta_{(\ast,j)}$. For $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, an order $o$ on $\Sigma$, $D\in\R$ and $c\in\N$ put
\[
 \operatorname{Lift}_o(z,w,o;\,D,c)\ :\Longleftrightarrow\ \operatorname{Lift}\bigl(z,w,\delta_o;\ \kappa D+ch_2,\ c\bigr).
\]
For $w\in\OO_F^{\Sigma\times A}$ and $w'\in\OO_F^{\Sigma'\times A'}$, $w\oplus w'\in\OO_F^{(\Sigma\sqcup\Sigma')\times(A\sqcup A')}$ has the entries $w$ on $\Sigma\times A$, $w'$ on $\Sigma'\times A'$ and $0$ elsewhere; $z\sqcup z'$ and $o\sqcup o'$ are defined on $A\sqcup A'$ and $\Sigma\sqcup\Sigma'$. The tuple $(z,o,D,c)$ is \emph{admissible} if
\[
 |A|+1\le N_1,\qquad z_\alpha\ge t^2\ (\alpha\in A),\qquad \sum_xo(x)+n\le U,\qquad 4|D|\le UJ_1,\qquad c+10\le U .
\]

\begin{lemma}[Orders]\label{sg:lem:ordcalc}
Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $o$ an order on $\Sigma$, $D\in\R$, $c\in\N$.
\begin{enumerate}
\item (\emph{mono}) If $\operatorname{Lift}_o(z,w,o;D,c)$, $D\le D'$ and $c\le c'$, then $\operatorname{Lift}_o(z,w,o;D',c')$.
\item (\emph{zero}) If $\tau(w)$ is nondegenerate for all $(P,\tau)\in\mathcal S$, then $\operatorname{Lift}_o(z,w,0;0,0)$.
\item (\emph{lowering}) If $\operatorname{Lift}_o(z,w,o;D,c)$, then $\operatorname{Lift}_o(z,w,o;D-U^{30}t^2,c+1)$.
\item (\emph{restriction}) Let $\iota:\Sigma'\to\Sigma$ be injective with $o=0$ outside $\iota(\Sigma')$, and $(w\circ\iota)_{x,\alpha}=w_{\iota(x),\alpha}$. If $\operatorname{Lift}_o(z,w,o;D,c)$, then $\operatorname{Lift}_o(z,w\circ\iota,o\circ\iota;D,c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $\kappa,h_1,h_2\ge0$, $\kappa D+ch_2+ch_1\le\kappa D'+c'h_2+c'h_1$; apply Lemma~\ref{sg:lem:liftcalc}(1).

(2) $\delta_0=0$; apply Lemma~\ref{sg:lem:liftcalc}(2).

(3) By \eqref{sg:eq:U} and \eqref{sg:eq:num}, $U^{31}t^2\le t^3\le J$, so $\kappa U^{30}t^2\le\lambda^2J/U\le h_2$, and
\[
 \kappa D+ch_2+ch_1\le\kappa(D-U^{30}t^2)+(c+1)h_2+(c+1)h_1 .
\]
Apply Lemma~\ref{sg:lem:liftcalc}(1).

(4) Let $Z$ be a uniform family of sizes $z$ and $y$ as in Definition~\ref{sg:def:lift} for $\operatorname{Lift}(z,w,\delta_o;\kappa D+ch_2,c)$. Let $(P,\tau)$ be a pair at which $y$ is realized by $(Z,w,\delta_o)$ with error $c\epsilon_1$ and closeness $100\pi$. The covectors of $\tau(w\circ\iota)=\tau(w)\circ\iota$ are covectors of the nondegenerate matrix $\tau(w)$, so $\tau(w\circ\iota)$ is nondegenerate.

The weight $\delta_o$ vanishes outside $\iota(\Sigma')\times\{0,\dots,n-1\}$ and $\delta_o\circ(\iota\times\mathrm{id})=\delta_{o\circ\iota}$. By the restriction identity of (R2), $\xi_P(E,\tau(w),\delta_o)=\xi_P(E,\tau(w)\circ\iota,\delta_{o\circ\iota})$ for every reduction $E$ of $Z$. So $y$ is realized at $(P,\tau)$ by $(Z,w\circ\iota,\delta_{o\circ\iota})$ with error $c\epsilon_1$ and closeness $100\pi$; this holds on $\mathcal S$ outside $c\mu_1$.
\end{proof}

\begin{lemma}[Sum]\label{sg:lem:sum}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $o$ an order on $\Sigma$, $D\in\R$, $c\in\N$ with $\operatorname{Lift}_o(z,w,o;D,c)$, and $z'\in\R^{A'}$, $w'\in\OO_F^{\Sigma'\times A'}$, $o'$ an order on $\Sigma'$, $D'\in\R$, $c'\in\N$ with $\operatorname{Lift}_o(z',w',o';D',c')$. If $|\delta_{o\sqcup o'}|_1\le U$, $c+c'\le U$ and
\[
 2\bigl(\kappa(D+D')+(c+c'+1)h_2\bigr)\le U\lambda^2J_1,
\]
then $\operatorname{Lift}_o(z\sqcup z',w\oplus w',o\sqcup o';D+D',c+c'+2)$.
\end{lemma}

\begin{proof}
Let $Z$ be a uniform family of sizes $z\sqcup z'$, and $Z_1=(Z_\alpha)_{\alpha\in A}$, $Z_2=(Z_\alpha)_{\alpha\in A'}$, uniform families of sizes $z$, $z'$. Put
\[
 B_1=\kappa D+c(h_1+h_2),\qquad B_2=\kappa D'+c'(h_1+h_2).
\]
By Definition~\ref{sg:def:lift} there are a $(\rho_1,B_1)$-bounded $y_1$ and a $(\rho_1,B_2)$-bounded $y_2$ with
\[
 \operatorname{Rl}(Z_1,w,\delta_o;\,y_1,c\epsilon_1,100\pi;\,c\mu_1),\qquad \operatorname{Rl}(Z_2,w',\delta_{o'};\,y_2,c'\epsilon_1,100\pi;\,c'\mu_1).
\]
\emph{The box sum.} Let $y=y_1\boxplus y_2$. By Lemma~\ref{c0:lem:boxstep}, $y=y_1+y_2$ and $\operatorname{law}(y)$ is carried by the integers in $[-2\rho_1,2\rho_1]$; so $y_{\ge a}=y_{\ge\lceil a\rceil}$, $y_{\ge-2\rho_1}=\mathcal V$, $y_{\ge2\rho_1+1}=0$, and the steps $\bigvee_ay_{1,\ge a}\wedge y_{2,\ge c-a}$ lie in $\mathfrak L^{\rm st}$. By Lemma~\ref{bt:lem:dgb}(1) with $R=\rho_1$ and $B_q\ge0$, and by $\deg y_i\ge0$ \eqref{c0:eq:degneg},
\[
 0\le\deg y\le X_{\rm s}:=\deg y_1+\deg y_2+8\rho_1(4\rho_1+1)\le B_1+B_2+h_2=:D_y ,
\]
since $\rho_1\le2U^9\lambda$ and $160U^{19}\le t\le J$ give $8\rho_1(4\rho_1+1)\le40\rho_1^2\le160U^{18}\lambda^2\le h_2$. So $y$ is $(2\rho_1,D_y)$-bounded.

\emph{Exceptional pairs.} Let $\theta=\epsilon_1/4$. By Lemma~\ref{bt:lem:dgb}(2) with $R=\rho_1$ and $\tau=\theta$, $\operatorname{dist}(y_P,y_{1,P}\boxplus y_{2,P})\le\theta$ on $\mathcal S$ outside $m_0=\frac{16\rho_1}{\theta^2}X_{\rm s}+\frac4{\theta^2}(2\rho_1(\deg y_1+\deg y_2)+16\rho_1^2)\le\frac{25\rho_1X_{\rm s}}{\theta^2}$, since $\deg y_i\ge0$, $8\rho_1(\deg y_1+\deg y_2)\le8\rho_1X_{\rm s}$ and $64\rho_1^2\le2\cdot8\rho_1(4\rho_1+1)\le2X_{\rm s}\le\rho_1X_{\rm s}$ ($\rho_1\ge2$).

As $(c+c')h_1\le Uh_1\le h_2$ and by the hypothesis, $X_{\rm s}\le D_y\le\kappa(D+D')+(c+c'+2)h_2\le U\lambda^2J_1$; with $\rho_1\le2U^9\lambda$, $\epsilon_1=\lambda/U^5$, $U_0\le U$, $U^{22}\le t\le J$ and $\lambda\le J$,
\[
 m_0\le400\,\frac{2U^9\lambda\cdot U^{10}}{\lambda^2}\,U\lambda^2U_0J\le U^{22}\lambda J\le J^3\le\mu_1 .
\]
\emph{Realization.} Let $(P,\tau)\in\mathcal S$ be a pair outside $c\mu_1+c'\mu_1+m_0$ (Lemma~\ref{lem:pairs}(1)) at which $y_1$, $y_2$ are realized as above and $\operatorname{dist}(y_P,y_{1,P}\boxplus y_{2,P})\le\theta$. The matrix $\tau(w\oplus w')$ is block diagonal with the nondegenerate blocks $\tau(w)$, $\tau(w')$, hence nondegenerate.

Let $\iota_1:\Sigma\to\Sigma\sqcup\Sigma'$ be the inclusion and $\pi_1:\Z^{A\sqcup A'}\to\Z^A$ the restriction, with integer matrix $L_1$; then $\tau(w\oplus w')\circ\iota_1=\tau(w)L_1$, and $\delta_o\sqcup0$ vanishes outside $\iota_1(\Sigma)$. For a reduction $E$ of $Z$ with closeness $100\pi$, $\pi_1E$ is jointly uniform and $\Pr(\pi_1E\ne Z_1)\le100\pi$; by the restriction and pull identities of (R2),
\[
 \xi_P\bigl(E,\tau(w\oplus w'),\delta_o\sqcup0\bigr)=\xi_P\bigl(E,\tau(w)L_1,\delta_o\bigr)=\xi_P\bigl(\pi_1E,\tau(w),\delta_o\bigr),
\]
at distance $\le c\epsilon_1$ from $y_{1,P}$. So $y_1$ is realized at $(P,\tau)$ by $(Z,w\oplus w',\delta_o\sqcup0)$ with error $c\epsilon_1$ and closeness $100\pi$. In the same way, with the inclusion $\iota_2:\Sigma'\to\Sigma\sqcup\Sigma'$ and the restriction $\pi_2:\Z^{A\sqcup A'}\to\Z^{A'}$, with integer matrix $L_2$, we have $\tau(w\oplus w')\circ\iota_2=\tau(w')L_2$, $0\sqcup\delta_{o'}$ vanishes outside $\iota_2(\Sigma')$, $\pi_2E$ is jointly uniform with $\Pr(\pi_2E\ne Z_2)\le100\pi$, and, by the restriction and pull identities of (R2),
\[
 \xi_P\bigl(E,\tau(w\oplus w'),0\sqcup\delta_{o'}\bigr)=\xi_P\bigl(E,\tau(w')L_2,\delta_{o'}\bigr)=\xi_P\bigl(\pi_2E,\tau(w'),\delta_{o'}\bigr)
\]
is at distance $\le c'\epsilon_1$ from $y_{2,P}$; so $y_2$ is realized at $(P,\tau)$ by $(Z,w\oplus w',0\sqcup\delta_{o'})$ with error $c'\epsilon_1$ and closeness $100\pi$. As $\delta_o\sqcup0+0\sqcup\delta_{o'}=\delta_{o\sqcup o'}$, Lemma~\ref{rp:lem:calcP}(3) shows that $y$ is realized by $(Z,w\oplus w',\delta_{o\sqcup o'})$ with error $(c+c')\epsilon_1+\frac14\epsilon_1$ and closeness $100\pi$.

\emph{Finishing.} Lemma~\ref{sg:lem:finish} with $\vartheta=1$, $R=2\rho_1$, $D=D_y\ge0$, $e=(c+c')\epsilon_1+\frac14\epsilon_1$, $p=100\pi$, $m=(c+c')\mu_1+m_0$, $|\delta_{o\sqcup o'}|_1\le U$, $Z'=Z$, $\phi=\mathrm{id}$, $g=1$, $p'=0$ gives a $(\rho_1,D_y)$-bounded $y'$ with
\[
 \operatorname{Rl}\bigl(Z,w\oplus w',\delta_{o\sqcup o'};\ y',\ (c+c')\epsilon_1+\tfrac34\epsilon_1,\ 100\pi;\ (c+c'+1)\mu_1\bigr).
\]
Since $D_y\le\kappa(D+D')+(c+c'+2)(h_1+h_2)$, this is the assertion.
\end{proof}

\begin{lemma}[Lipschitz constant]\label{sg:inp:calc}
For $(P,\tau)\in\mathcal S$, the functor $\xi_P$ satisfies (R3) with $l=\lambda$: for jointly uniform $E,E'$ modulo $P^n$ indexed by a finite set $A$, nondegenerate $M$ with columns $A$ and every weight $a\ge0$,
\[
 \operatorname{dist}\bigl(\xi_P(E,M,a),\xi_P(E',M,a)\bigr)\le4\lambda n\,|a|_1\sum_{\alpha\in A}\sqrt{H(E_\alpha-E'_\alpha)} .
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{rp:prop:realization}, $\xi_P$ satisfies (R3) with $l=\lambda$ (Proposition~\ref{rp:prop:data}(3) gives $l_1=\lambda$ in (R1), and Proposition~\ref{rp:prop:R3} gives $l=l_1$). This is also Corollary~\ref{ex:cor:calc}.
\end{proof}

\emph{Standing hypothesis.} We write (H$_{\rm sg}$) for the following: (E0) of Proposition~\ref{inp:engchar0} holds, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$; $t,\pi,\Lambda,\sigma,\lambda$ are as in Lemma~\ref{ea:lem:params} and $U_0,U$ as in \eqref{sg:eq:U}; and, at the pairs of $\mathcal S$, $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization} with the properties of Proposition~\ref{rp:inp:realization}.

Lemmas~\ref{sg:lem:red}, \ref{sg:lem:remove}, \ref{sg:lem:rowrem}, \ref{sg:inp:swap}, \ref{sg:inp:decr}, \ref{sg:inp:anchor}, \ref{sg:lem:shearvec} and Propositions~\ref{sg:prop:orders}, \ref{sg:inp:lift}, \ref{sg:prop:zero} assume (H$_{\rm sg}$) and only the data named in their statements.

\begin{lemma}[Reductions]\label{sg:lem:red}
Assume (H$_{\rm sg}$).
\begin{enumerate}
\item Let $(P,\tau)\in\mathcal S$, and let $V$ be a uniform family of sizes $z\in\R^A$ with $z_\alpha\ge t^2$ $(\alpha\in A)$ and $|A|\le2N_1$. There is a reduction of $V$ modulo $P^n$ with closeness $\pi$.
\item Let $(P,\tau)\in\mathcal S$, and let $E,E'$ be jointly uniform modulo $P^n$, indexed by $A'$ with $|A'|\le2N_1$, with $\Pr(E\ne E')\le101\pi$, $M$ nondegenerate with columns $A'$, and $a\ge0$ a weight with $|a|_1\le U^{15}$. Then $\operatorname{dist}(\xi_P(E,M,a),\xi_P(E',M,a))\le\frac18\epsilon_1$; in particular it is at most $\frac12\epsilon_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $N=P^n$. By Lemma~\ref{ea:lem:params}, $\log N\le n\Lambda$, and, as in the proof of Lemma~\ref{inp:randcoords}(2), $n\Lambda\le\frac{11}{10}t$ and $t\ge400$. By \eqref{sg:eq:U}, $U+3\le t$, so $|A|\le2N_1\le e^t$.

(1) Let $Y=(V_\alpha\bmod N)_\alpha$, with law $\mu_Y$ on $(\Z/N\Z)^A$, and $\nu$ the uniform measure. Each $V_\alpha$ is uniform on at least $e^{z_\alpha}\ge e^{t^2}$ consecutive integers, so by Lemma~\ref{lem:tv}(1),(2) and independence,
\[
 \|\mu_Y-\nu\|\le\frac{|A|\,e^{n\Lambda}}{4e^{t^2}}\le\frac14e^{t+\frac{11}{10}t-t^2}\le\frac14e^{-10t}=\frac\pi4 .
\]
Let $M_0$ be as in Lemma~\ref{lem:tv}(3). As in the proof of Lemma~\ref{inp:randcoords}(1), $\Omega$ carries $V_0$ uniform on $\{0,\dots,M_0-1\}$ and independent of $V$ (a coordinate outside a finite set on which all $V_\alpha$ depend). Lemma~\ref{lem:tv}(3) gives a jointly uniform $E=\phi(Y,V_0)$ with $\Pr(E\ne V\bmod N)\le\pi/4$.

(2) Let $p=\Pr(E\ne E')\le101\pi\le\frac12$. For each $\alpha$, $X_\alpha=E_\alpha-E'_\alpha$ takes at most $N$ values and $\Pr(X_\alpha\ne0)\le p$; so $H(X_\alpha)\le H(p)+p\log N$, with $H(p)=-p\log p-(1-p)\log(1-p)\le p(1+\log\frac1p)$ (\S\ref{c0:sss:model}). Hence
\[
 H(X_\alpha)\le101\,e^{-10t}\bigl(1+\log\tfrac1{101}+10t+\tfrac{11}{10}t\bigr)\le e^{-9t} .
\]
By Lemma~\ref{sg:inp:calc}, $\operatorname{dist}(\xi_P(E,M,a),\xi_P(E',M,a))\le4\lambda nU^{15}\cdot2N_1e^{-9t/2}\le4\lambda U^{16}e^{t-9t/2}\le\frac\lambda{8U^5}=\frac18\epsilon_1$, as $n\le U$, $2N_1\le e^t$ and $32U^{21}\le e^{t}$.
\end{proof}

\begin{lemma}[Removal of columns]\label{sg:lem:remove}
Assume (H$_{\rm sg}$). Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $o$ an order on $\Sigma$, $D\in\R$, $c\in\N$ with $\operatorname{Lift}_o(z,w,o;D,c)$. Let $f:A'\to A$ be injective and $w'\in\OO_F^{\Sigma\times A'}$ with $\sum_\alpha w_{x,\alpha}v_\alpha=\sum_{\alpha'}w'_{x,\alpha'}v_{f(\alpha')}$ for all $v\in\Z^A$, $x\in\Sigma$. If $|A|\le2N_1$, $z_\alpha\ge t^2$ for all $\alpha$ and $|\delta_o|_1\le U$, then $\operatorname{Lift}_o(z\circ f,w',o;D,c+1)$.
\end{lemma}

\begin{proof}
Let $Z'$ be a uniform family of sizes $z\circ f$, and $I_0$ a finite set on which all $Z'_{\alpha'}$ depend. By the construction after the definition of $\Omega$ (before Lemma~\ref{inp:coordsizes}), there are independent random integers $V_\alpha$ $(\alpha\in A\setminus f(A'))$, $V_\alpha$ uniform on $\{-\lfloor e^{z_\alpha}\rfloor,\dots,\lfloor e^{z_\alpha}\rfloor\}$, depending on finite sets disjoint from $I_0$ and from each other.

With $V_{f(\alpha')}=Z'_{\alpha'}$, $V=(V_\alpha)_{\alpha\in A}$ is a uniform family of sizes $z$ and $V\circ f=Z'$. Let $y$ be as in Definition~\ref{sg:def:lift} for $V$: $(\rho_1,\kappa D+c(h_1+h_2))$-bounded with $\operatorname{Rl}(V,w,\delta_o;y,c\epsilon_1,100\pi;c\mu_1)$.

Let $(P,\tau)$ be a pair at which $y$ is realized by $(V,w,\delta_o)$ with error $c\epsilon_1$ and closeness $100\pi$. Let $L_f$ be the integer matrix of $\pi_f:\Z^A\to\Z^{A'}$, $\pi_f(v)=v\circ f$; then $w=w'L_f$, so $\tau(w)=\tau(w')L_f$. The zeroth Witt component is a ring homomorphism, so a linear relation between the covectors of zeroth components of $\tau(w')$ gives one for $\tau(w)$; hence $\tau(w')$ is nondegenerate.

By Lemma~\ref{sg:lem:red}(1) there is a reduction $E_0$ of $V$ with closeness $\pi$; then $\pi_fE_0$ is jointly uniform and $\Pr(\pi_fE_0\ne Z')\le\pi$. Let $E'$ be a reduction of $Z'$ with closeness $100\pi$; then $\Pr(\pi_fE_0\ne E')\le101\pi$. By the pull identity of (R2) and Lemma~\ref{sg:lem:red}(2) (with $|A'|\le|A|\le2N_1$),
\[
 \begin{aligned}
 \operatorname{dist}\bigl(y_P,\xi_P(E',\tau(w'),\delta_o)\bigr)&\le\operatorname{dist}\bigl(y_P,\xi_P(E_0,\tau(w),\delta_o)\bigr)\\
 &\quad+\operatorname{dist}\bigl(\xi_P(\pi_fE_0,\tau(w'),\delta_o),\xi_P(E',\tau(w'),\delta_o)\bigr)\le c\epsilon_1+\tfrac12\epsilon_1 .
 \end{aligned}
\]
So $\operatorname{Rl}(Z',w',\delta_o;y,(c+1)\epsilon_1,100\pi;c\mu_1)$, and $y$ is $(\rho_1,\kappa D+(c+1)(h_1+h_2))$-bounded.
\end{proof}

\begin{lemma}[Unit covectors]\label{sg:lem:unit}
Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $o$ an order on $\Sigma$, $D\in\R$, $c\in\N$ with $\operatorname{Lift}_o(z,w,o;D,c)$, $x_1\in\Sigma$ and $0\ne\delta\in\OO_F$ with $h_\infty(\delta)\le J_1$. Let $w^\delta$ be $w$ with the covector $x_1$ multiplied by $\delta$. Then $\operatorname{Lift}_o(z,w^\delta,o;D,c+1)$.
\end{lemma}

\begin{proof}
Let $Z$ be a uniform family of sizes $z$ and $y$ as in Definition~\ref{sg:def:lift}. By Lemma~\ref{lem:pairs}(3) and \eqref{eq:nuh}, $\tau(\delta)\in\W^\times$ holds on $\mathcal S$ outside $2\nu(\delta)\le2J_1$. Let $(P,\tau)$ be a pair at which $\tau(\delta)\in\W^\times$ and $y$ is realized by $(Z,w,\delta_o)$ with error $c\epsilon_1$ and closeness $100\pi$.

Then $\tau(w^\delta)=\operatorname{diag}(u)\tau(w)$ with $u_{x_1}=\tau(\delta)$ and $u_x=1$ otherwise; its zeroth components are those of $\tau(w)$ with one covector multiplied by a nonzero residue, so $\tau(w^\delta)$ is nondegenerate, and by \eqref{eq:Runit} $\xi_P(E,\tau(w^\delta),\delta_o)=\xi_P(E,\tau(w),\delta_o)$ for every jointly uniform $E$.

Hence $\operatorname{Rl}(Z,w^\delta,\delta_o;y,c\epsilon_1,100\pi;c\mu_1+2J_1)$ with $c\mu_1+2J_1\le(c+1)\mu_1$, and $y$ is $(\rho_1,\kappa D+(c+1)(h_1+h_2))$-bounded.
\end{proof}

For $w\in\OO_F^{\Sigma\times A}$ and $w'\in\OO_F^{A}$ let $(w;w')\in\OO_F^{(\Sigma\sqcup\{\ast\})\times A}$ be the matrix with the covectors $w_x$ $(x\in\Sigma)$ and $w'$ (covector $\ast$).

\begin{lemma}[Removal of a covector]\label{sg:lem:rowrem}
Assume (H$_{\rm sg}$). Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $w'\in\OO_F^A$, $o$ an order on $\Sigma\sqcup\{\ast\}$, $D\in\R$, $c\in\N$ with $\operatorname{Lift}_o(z,(w;w'),o;D,c)$, and $k\in\Z^A$ with
\[
 \sum_lw_{x,l}k_l=0\ (x\in\Sigma),\qquad d=\sum_lw'_lk_l\ne0,\qquad h_\infty(d)\le J_1,\qquad |k_l|\,e^{3t^2}\le e^{z_l}\ (l\in A).
\]
If $|A|\le N_1$, $z_l\ge t^2$ $(l\in A)$, $|\delta_o|_1\le U$, $c\le U$ and $\kappa D+c(h_1+h_2)\le U\lambda^2J_1$, then $\operatorname{Lift}_o(z,w,o|_\Sigma;D,c+2)$.
\end{lemma}

\begin{proof}
Put $N_{\rm t}=U^{14}$, $\hat A=A\sqcup\{1,\dots,N_{\rm t}\}$, $\hat z=z\sqcup(t^2)_{i\le N_{\rm t}}$, and let $w\oplus0\in\OO_F^{\Sigma\times\hat A}$ have the entries $w$ on $\Sigma\times A$ and $0$ elsewhere. As $|\hat A|\le N_1+U^{14}\le2N_1$, Lemma~\ref{sg:lem:remove} (with $f:A\to\hat A$ the inclusion) reduces the assertion to $\operatorname{Lift}_o(\hat z,w\oplus0,o|_\Sigma;D,c+1)$.

Let $W=(Z,V)$ be a uniform family of sizes $\hat z$, $Z=(Z_l)_{l\in A}$, $V=(V_i)_{i\le N_{\rm t}}$. Put $D_{\rm r}=\kappa D+c(h_1+h_2)$. Let $y$ be $(\rho_1,D_{\rm r})$-bounded with $\operatorname{Rl}(Z,(w;w'),\delta_o;y,c\epsilon_1,100\pi;c\mu_1)$; then $0\le\deg y\le D_{\rm r}$ \eqref{c0:eq:degneg}.

\emph{Translates.} For $i\le N_{\rm t}$, Lemma~\ref{c0:lem:shear} for $W$ with $\operatorname{top}(l)=l$, $\operatorname{bot}(l)=i$, $c_l=k_l$ $(l\in A)$ and $u=2t^2$ (as $|k_l|e^{t^2}\le e^{z_l-2t^2}$) gives $g_i\in\mathcal G$ with
\[
 \Pr\bigl(g_i\cdot Z\ne\phi_i(W)\bigr)\le|A|e^{-2t^2}\le e^{t-2t^2}\le\pi,\qquad \phi_i:\Z^{\hat A}\to\Z^A,\quad \phi_i(v,v')=v+v'_ik .
\]
$\phi_i$ is additive and surjective. Let $\hat M\in\OO_F^{(\Sigma\sqcup\{1,\dots,N_{\rm t}\})\times\hat A}$ have the covectors $(w_x,0)$ $(x\in\Sigma)$ and, for $i\le N_{\rm t}$, the covector $i$ with the entries $w'$ on $A$, $d$ in column $i$ and $0$ in the columns $i'\ne i$. Since $\sum_lw_{x,l}k_l=0$, the transport of $(w;w')$ by $\phi_i$ is $\hat M\circ\iota_i$, $\iota_i(x)=x$ $(x\in\Sigma)$, $\iota_i(\ast)=i$.

Let $a_i$ be the weight on the covectors of $\hat M$ with $a_i=\delta_o$ on $\Sigma$, $(a_i)_{(i,j)}=(\delta_o)_{(\ast,j)}$ and $a_i=0$ on the covectors $i'\ne i$, and $b$ the weight with $b=N_{\rm t}\delta_o$ on $\Sigma$ and $b=0$ on the covectors $1,\dots,N_{\rm t}$.

\emph{Pairs.} By Lemma~\ref{lem:pairs}(1),(3) and \eqref{eq:nuh}, outside $c\mu_1+2J_1$, $y$ is realized at $(P,\tau)$ by $(Z,(w;w'),\delta_o)$ with error $c\epsilon_1$ and closeness $100\pi$, and $\tau(d)\in\W^\times$. At such a pair $\tau(\hat M)$ is nondegenerate: in a relation $\sum_xc_x\tau(\hat M)_x+\sum_ic_i\tau(\hat M)_i=0$ between zeroth components, the column $i$ gives $c_i\tau(d)=0$, so $c_i=0$, and then $c_x=0$, as the covectors of $\tau(w)$ are covectors of the nondegenerate $\tau((w;w'))$.

Lemma~\ref{rp:lem:calcP}(4), with $Z'=W$, $\phi=\phi_i$, $g=g_i$, $p=100\pi$ and $p'=\pi$, shows that $g_i\cdot y$ is realized at $(P,\tau)$ by $(W,\hat M\circ\iota_i,\delta_o)$ with error $c\epsilon_1$ and closeness $99\pi$.

The weight $a_i$ vanishes outside $\iota_i(\Sigma\sqcup\{\ast\})\times\{0,\dots,n-1\}$ and $a_i\circ(\iota_i\times\mathrm{id})=\delta_o$; so, $\tau(\hat M)$ being nondegenerate, the restriction identity of (R2) gives, for every jointly uniform $E$ indexed by $\hat A$,
\[
 \xi_P\bigl(E,\tau(\hat M),a_i\bigr)=\xi_P\bigl(E,\tau(\hat M)\circ\iota_i,\delta_o\bigr),
\]
and $g_i\cdot y$ is realized by $(W,\hat M,a_i)$ with error $c\epsilon_1$ and closeness $99\pi$.

\emph{Box sums.} By Lemma~\ref{c0:lem:cls}(1), $g_i\cdot y$ is $(\rho_1,D_{\rm r})$-bounded with integer steps in $\mathfrak L^{\rm st}$. Put $x_1=g_1\cdot y$ and $x_{k+1}=x_k\boxplus g_{k+1}\cdot y$ $(k<N_{\rm t})$. By induction on $k$, $x_k$ is $k\rho_1$-bounded with integer steps in $\mathfrak L^{\rm st}$: if this holds for $x_k$, then by Lemma~\ref{c0:lem:boxstep} $\operatorname{law}(x_{k+1})$ is the image of the joint law of $(x_k,g_{k+1}\cdot y)$ under $(u,v)\mapsto u+v$, carried by the integers in $[-(k+1)\rho_1,(k+1)\rho_1]$, so $(x_{k+1})_{\ge a}=(x_{k+1})_{\ge\lceil a\rceil}$, $(x_{k+1})_{\ge-(k+1)\rho_1}=\mathcal V$, $(x_{k+1})_{\ge(k+1)\rho_1+1}=0$, and the steps $\bigvee_{a\in\Z}(x_k)_{\ge a}\wedge(g_{k+1}\cdot y)_{\ge b-a}$ ($b\in\R$; finite joins) lie in the sublattice $\mathfrak L^{\rm st}$.

As $g_{k+1}\cdot y$ is also $k\rho_1$-bounded, Lemma~\ref{bt:lem:dgb}(1) with $R=k\rho_1$ gives
\[
 \deg x_{k+1}\le X_k:=\deg x_k+\deg y+8k\rho_1(4k\rho_1+1)\le\deg x_k+D_{\rm r}+40k^2\rho_1^2 .
\]
Hence, with $\rho_1\le2U^9\lambda$ and $160U^{49}\le J$,
\[
 X_k\le N_{\rm t}D_{\rm r}+40N_{\rm t}^3\rho_1^2\le N_{\rm t}\bigl(D_{\rm r}+160U^{46}\lambda^2\bigr)\le N_{\rm t}(D_{\rm r}+h_1)=:D_x\le2N_{\rm t}U\lambda^2J_1 .
\]
Let $\theta=\frac14\epsilon_1$. By Lemma~\ref{bt:lem:dgb}(2) with $R=k\rho_1\le N_{\rm t}\rho_1\le2U^{23}\lambda$, $\tau=\theta$ and $X=X_k$, $\operatorname{dist}((x_{k+1})_P,(x_k)_P\boxplus(g_{k+1}\cdot y)_P)\le\theta$ on $\mathcal S$ outside $m_k=\frac{16R}{\theta^2}X_k+\frac4{\theta^2}(2R(\deg x_k+\deg y)+16R^2)$; as $\deg x_k,\deg y\ge0$ \eqref{c0:eq:degneg} and $R\ge\rho_1\ge2$, $8R(\deg x_k+\deg y)\le8RX_k$ and $64R^2\le2\cdot8R(4R+1)\le2X_k\le RX_k$, so
\[
 \begin{gathered}
 m_k\le\frac{25RX_k}{\theta^2}\le25\cdot2U^{23}\lambda\cdot2U^{15}\lambda^2J_1\cdot\frac{16U^{10}}{\lambda^2}=1600\,U^{48}\lambda J_1,\\
 \sum_{k<N_{\rm t}}m_k\le1600\,U^{62}\lambda U_0J\le U^{65}\lambda J\le J^3 .
 \end{gathered}
\]
Outside $c\mu_1+2J_1+J^3\le(c+1)\mu_1$, Lemma~\ref{rp:lem:calcP}(3) applied $N_{\rm t}-1$ times shows that $x_{N_{\rm t}}$ is realized by $(W,\hat M,\sum_ia_i)$ with error $N_{\rm t}(c+\frac14)\epsilon_1$ and closeness $99\pi$.

\emph{Gram distance.} $G_\kappa$ vanishes between distinct covectors, and $\sum_ia_i-b$ vanishes on $\Sigma$ and equals $(\delta_o)_{(\ast,\cdot)}$ on each covector $i$. By (R2), $\|\xi_P(E,M,a)\|^2=|a|_G^2$ and $\langle\xi_P(E,M,a),\xi_P(E,M,a')\rangle=\langle a,a'\rangle_G$, so $\operatorname{dist}(\xi_P(E,M,a),\xi_P(E,M,a'))=|a-a'|_G$ for jointly uniform $E$ and nondegenerate $M$. With Lemma~\ref{sg:lem:gram},
\[
 \operatorname{dist}\Bigl(\xi_P\bigl(E,\tau(\hat M),\textstyle\sum_ia_i\bigr),\xi_P\bigl(E,\tau(\hat M),b\bigr)\Bigr)=\Bigl|\sum_ia_i-b\Bigr|_G\le\sqrt{N_{\rm t}n\kappa}\le U^8\lambda .
\]
The weight $b$ vanishes outside $\Sigma$, and the covectors $\Sigma$ of $\hat M$ form $w\oplus0$, so $\tau(w\oplus0)$ is nondegenerate; by the restriction identity of (R2), $x_{N_{\rm t}}$ is realized by $(W,w\oplus0,N_{\rm t}\delta_{o|_\Sigma})$ with error $e_x=N_{\rm t}(c+\frac14)\epsilon_1+U^8\lambda$ and closeness $99\pi$.

\emph{Closeness.} Let $E'$ be a reduction of $W$ with closeness $100\pi$. By Lemma~\ref{sg:lem:red}(1) there is a reduction $E_0$ of $W$ with closeness $\pi$, so $\Pr(E_0\ne E')\le101\pi$, and by Lemma~\ref{sg:lem:red}(2) ($|N_{\rm t}\delta_{o|_\Sigma}|_1\le U^{15}$), $\operatorname{dist}((x_{N_{\rm t}})_P,\xi_P(E',\tau(w\oplus0),N_{\rm t}\delta_{o|_\Sigma}))\le e_x+\frac12\epsilon_1$.

So $\operatorname{Rl}(W,w\oplus0,N_{\rm t}\delta_{o|_\Sigma};x_{N_{\rm t}},e_x+\frac12\epsilon_1,100\pi;(c+1)\mu_1)$.

\emph{Finishing.} $x_{N_{\rm t}}$ is $(N_{\rm t}\rho_1,D_x)$-bounded, as $\deg x_{N_{\rm t}}\le X_{N_{\rm t}-1}\le D_x$. Lemma~\ref{sg:lem:finish} with $\vartheta=N_{\rm t}$, $a=\delta_{o|_\Sigma}$, $D=D_x/N_{\rm t}=D_{\rm r}+h_1\ge0$, $e=(c+\frac14)\epsilon_1+U^8\lambda/N_{\rm t}+\epsilon_1/(2N_{\rm t})$, $p=100\pi$, $m=(c+1)\mu_1$, $Z'=W$, $\phi=\mathrm{id}$, $g=1$, $p'=0$ gives a $(\rho_1,D_{\rm r}+h_1)$-bounded $y'$ with $\operatorname{Rl}(W,w\oplus0,\delta_{o|_\Sigma};y',e+\frac12\epsilon_1,100\pi;(c+1)\mu_1)$.

As $U^8\lambda/N_{\rm t}=\epsilon_1/U$, $e+\frac12\epsilon_1\le(c+1)\epsilon_1$; and $D_{\rm r}+h_1\le\kappa D+(c+1)(h_1+h_2)$. This is $\operatorname{Lift}_o(\hat z,w\oplus0,o|_\Sigma;D,c+1)$.
\end{proof}

\begin{lemma}[Exchange of orders]\label{sg:inp:swap}
Assume (H$_{\rm sg}$). Let $w^1\in\OO_F^{\Sigma_1\times A_1}$, $w^2\in\OO_F^{\Sigma_2\times A_2}$, $x_1\in\Sigma_1$, $x_2\in\Sigma_2$, $z=z^1\sqcup z^2$ with $z^i\in\R^{A_i}$, $w=w^1\oplus w^2$, $o$ an order on $\Sigma_1\sqcup\Sigma_2$ with $o(x_1)=o(x_2)+1$, $D\in\R$, $c\ge5$ and $U^{15}t^2\le Y\le2J_1$. Assume that $|A_1|+|A_2|\le N_1$, that $(z,o,D,c-5)$ is admissible, and that for all $N\in\Z$ with $|N|\le e^Y$ and $b\in A_2$ there is $F\in\Z^{A_1}$ with
\[
 \sum_{l\in A_1}w^1_{x,l}F_l=[x=x_1]\,N\,w^2_{x_2,b}\quad(x\in\Sigma_1),\qquad |F_l|\,e^{z^2_b+2t^2}\le e^{z^1_l}\quad(l\in A_1).
\]
If $\operatorname{Lift}_o(z,w,o;D,c)$, then $\operatorname{Lift}_o(z,w,o';D-Y,c+1)$, where $o'(x_1)=o(x_2)$, $o'(x_2)=o(x_1)$ and $o'=o$ elsewhere.
\end{lemma}

Lemma~\ref{sg:inp:swap} is proved in \S\S\ref{sg:sss:xing}--\ref{sg:sss:swapproof}.

\begin{lemma}[Decrement of an order]\label{sg:inp:decr}
Assume (H$_{\rm sg}$). Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $o$ an order on $\Sigma$, $x_0\in\Sigma$ with $o(x_0)\ge1$, $0\ne\delta\in\OO_F$ with $h_\infty(\delta)\le J_1$, $D\in\R$, $c\in\N$ and $U^{15}t^2\le Y\le2J_1$. Assume that $(z,o,D,c)$ is admissible, $|A|+2\le N_1$, $\sum_xo(x)+2n\le U$, and that for all $N\in\Z$ with $|N|\le e^Y$ there is $F\in\Z^A$ with
\[
 \sum_{l\in A}w_{x,l}F_l=[x=x_0]\,N\delta\quad(x\in\Sigma),\qquad |F_l|\,e^{5t^2}\le e^{z_l}\quad(l\in A).
\]
If $\operatorname{Lift}_o(z,w,o;D,c)$, then $\operatorname{Lift}_o(z,w,o-e_{x_0};D-Y,c+9)$, where $(o-e_{x_0})(x_0)=o(x_0)-1$ and $o-e_{x_0}=o$ on $\Sigma\setminus\{x_0\}$.
\end{lemma}

\begin{proof}
Put $m=o(x_0)-1$, $\hat A=A\sqcup\{\ast\}$, $\hat z=z\sqcup(3t^2)_\ast$, and let $\delta$ also denote the $1\times1$ matrix on $\{\ast\}\times\{\ast\}$. We use $\kappa\le\frac38\lambda^2$, $4|D|\le UJ_1$, $h_1\le h_2=\lambda^2J_1/U$ and $c+10\le U$.

\emph{Step 1: the auxiliary covector.} If $m\ge1$, Lemma~\ref{sg:lem:onecoord} ($z=3t^2$, $j=m-1$) and Lemma~\ref{sg:lem:liftcalc}(1) give $\operatorname{Lift}_o((3t^2)_\ast,\mathbf 1,m;0,1)$; if $m=0$, this follows from Lemma~\ref{sg:lem:ordcalc}(2),(1), as $\tau(\mathbf 1)$ is nondegenerate. Lemma~\ref{sg:lem:unit} gives $\operatorname{Lift}_o((3t^2)_\ast,\delta,m;0,2)$.

\emph{Step 2: sum.} By Lemma~\ref{sg:lem:ordcalc}(1), $\operatorname{Lift}_o(z,w,o;D,c+1)$. Here $|\delta_{o\sqcup m}|_1\le\sum_xo(x)+1\le U$, $c+3\le U$ and
\[
 2\bigl(\kappa D+(c+4)h_2\bigr)\le\frac3{16}U\lambda^2J_1+2\lambda^2J_1\le U\lambda^2J_1 ,
\]
so Lemma~\ref{sg:lem:sum} gives $\operatorname{Lift}_o(\hat z,w\oplus\delta,o\sqcup m;D,c+5)$.

\emph{Step 3: exchange.} Apply Lemma~\ref{sg:inp:swap} with $\Sigma_1=\Sigma$, $A_1=A$, $w^1=w$, $x_1=x_0$, $\Sigma_2=A_2=\{\ast\}$, $w^2=\delta$, $x_2=\ast$ and $c+5$ in place of $c$: $(o\sqcup m)(x_0)=m+1=(o\sqcup m)(\ast)+1$; $|A|+1\le N_1$; $(\hat z,o\sqcup m,D,c)$ is admissible, as $|\hat A|+1\le N_1$, $\sum_xo(x)+m+n\le\sum_xo(x)+2n\le U$, $4|D|\le UJ_1$, $c+10\le U$; and the vectors $F$ of the hypothesis satisfy $\sum_lw_{x,l}F_l=[x=x_0]Nw^2_{\ast,\ast}$ and $|F_l|e^{3t^2+2t^2}\le e^{z_l}$.

This gives $\operatorname{Lift}_o(\hat z,w\oplus\delta,o';D-Y,c+6)$ with $o'(x_0)=m$, $o'(\ast)=m+1$ and $o'=o$ on $\Sigma\setminus\{x_0\}$.

\emph{Step 4: removal of the covector $\ast$.} The covectors of $w\oplus\delta$ are $(w_x,0)$ $(x\in\Sigma)$ and $(0,\delta)$. Let $k=e_\ast\in\Z^{\hat A}$. Then $\sum_l(w_x,0)_lk_l=0$, $\sum_l(0,\delta)_lk_l=\delta\ne0$ with $h_\infty(\delta)\le J_1$, and $|k_l|e^{3t^2}\le e^{\hat z_l}$. Moreover $|\hat A|\le N_1$, $|\delta_{o'}|_1\le U$, $c+6\le U$, and
\[
 \kappa(D-Y)+(c+6)(h_1+h_2)\le\frac38\lambda^2\Bigl(\frac{UJ_1}4+2J_1\Bigr)+2\lambda^2J_1\le U\lambda^2J_1 .
\]
Lemma~\ref{sg:lem:rowrem} gives $\operatorname{Lift}_o(\hat z,w\oplus0,o-e_{x_0};D-Y,c+8)$, where $w\oplus0\in\OO_F^{\Sigma\times\hat A}$ has the entries $w$ on $\Sigma\times A$ and $0$ in the column $\ast$.

\emph{Step 5: removal of the column $\ast$.} Lemma~\ref{sg:lem:remove} with the inclusion $f:A\to\hat A$ and $w'=w$ ($\sum_l(w\oplus0)_{x,l}v_l=\sum_lw_{x,l}v_{f(l)}$), $|\hat A|\le N_1$ and $|\delta_{o-e_{x_0}}|_1\le U$, gives $\operatorname{Lift}_o(z,w,o-e_{x_0};D-Y,c+9)$.
\end{proof}

\begin{lemma}[Anchor data]\label{sg:inp:anchor}
Assume (H$_{\rm sg}$). Let $v_F,L_F,H_F,p_U$ be as defined before \eqref{sg:eq:U} and
\[
 H_{\rm a}=H_F(U),\qquad T_{\rm a}=(100nv_F)^{n+3},\qquad E_{\rm a}=n^5L_F,\qquad c_{\rm a}=6n(p_U+1)^n .
\]
The anchor data of Proposition~\ref{an:inp:data} (Definition~\ref{an:def:data}), an integer $r_{\rm a}$ with $0\le r_{\rm a}\le40nv_F$, elements $s_1,\dots,s_{r_{\rm a}}\in\OO_F$ and a real $\ell\ge0$, have the following properties, where $\mathcal P_{\rm a}$ is the set of subsets of $\{1,\dots,r_{\rm a}\}$ and
\[
 \begin{gathered}
 s_I=\prod_{i\in I}s_i,\qquad u=(s_I)_{I\in\mathcal P_{\rm a}}\in\OO_F^{\{1\}\times\mathcal P_{\rm a}},\qquad z^{\rm a}_I=J_1-(\ell+4t^2)|I|,\\
 M_{\rm a}=n(c_{\rm a}+1)(r_{\rm a}+1)^n,\qquad X=E_{\rm a}+\delta'_F+2T_{\rm a}.
 \end{gathered}
\]
\begin{enumerate}
\item[(A1)] $\ell r_{\rm a}\le H_{\rm a}$.
\item[(A2)] Every $x\in\OO_F$ is $x=\sum_Ic_Is_I$ with $c\in\Z^{\mathcal P_{\rm a}}$ and $|c_I|\,e^{\ell|I|}\le e^{T_{\rm a}}\,\overline{|x|}+e^{H_{\rm a}}$ for all $I$.
\item[(A5)] For $0\le j\le n$, $\operatorname{Lift}_o\bigl(z^{\rm a},u,j;\ jJ_1+E_{\rm a}+T_{\rm a},\ 12M_{\rm a}\bigr)$.
\end{enumerate}
\end{lemma}

Lemma~\ref{sg:inp:anchor} is proved in \S\ref{an:sss:proof}; the proof uses, of the present subsection, only results stated before Lemma~\ref{sg:inp:anchor}, the numerical Lemma~\ref{sg:lem:anchornum}, the base representatives of \S\ref{sg:sss:base} and Lemmas~\ref{sg:lem:xchP}, \ref{sg:lem:busdeg}, \ref{sg:lem:shearfam}, \ref{sg:lem:gramR}, \ref{sg:lem:pencilR} and~\ref{sg:lem:twist} of \S\ref{sg:sss:xing}, none of which depends on Lemma~\ref{sg:inp:anchor}.

The data $r_{\rm a},s_i,\ell$ do not depend on the prime set $\mathcal P$, which is formed from them through $\mathfrak Z$ and $B_{\rm int}$ of Proposition~\ref{sg:inp:interval}. Below, ``Lemma~\ref{sg:inp:anchor}'' includes its hypotheses. Lemma~\ref{sg:inp:calc} is proved from the realization propositions; Proposition~\ref{an:inp:data} is a statement on $\OO_F$ alone and is proved in \S\ref{ad:ss:anchordata}; Proposition~\ref{an:inp:level} is a statement on the number field model alone, proved in \S\ref{lv:sss:level}, and Proposition~\ref{an:inp:arch} is proved in \S\ref{ic:sss:height}.

\begin{lemma}[Anchor numerics]\label{sg:lem:anchornum}
Assume $n\ge1$ and $J\ge Q_m\delta_F(E_n)$. Let $r_{\rm a}$ be an integer with $0\le r_{\rm a}\le40nv_F$, and let $H_{\rm a},T_{\rm a},E_{\rm a},c_{\rm a},M_{\rm a},X$ be as in Lemma~\ref{sg:inp:anchor}. Then:
\begin{enumerate}
\item[(A1$'$)] $4H_{\rm a}\le J_1$.
\item[(A3)] $4X\le J_1$, $2^{r_{\rm a}}+|\mathcal C|+2\le N_1$ and $100nM_{\rm a}\le U$.
\item[(A4)] $XQ^{95}\le3J$ and $30nM_{\rm a}U_0Q^{95}\le U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(A1$'$) is $4H_F(U)\le U_0J=J_1$ \eqref{sg:eq:U}.

\emph{$X$.} Put $B=1+\log d\ge1$. As in the proof of Lemma~\ref{sg:lem:U}, $v_F\le3B$, $L_F\le2B+2\delta_F$ and $B+\delta_F\le\delta_F(E_n)\le J/Q_m$; by \eqref{eq:ellprime}, $\delta'_F=9B^2+\delta_F$. As $300n\le300Q\le(2Q)^2$,
\[
 T_{\rm a}\le(300nB)^{n+3}\le(2Q)^{2n+6}B^{n+3}.
\]
Since $B^k\le B^{E_n}$ for $0\le k\le E_n$ and $E_n=12000n(530\lambda_n)^2\ge2n+101$,
\[
 X\le Q^5(2B+2\delta_F)+9B^2+\delta_F+2(2Q)^{2n+6}B^{n+3}\le3(2Q)^{2n+6}\bigl(B^{E_n}+\delta_F\bigr)\le3(2Q)^{2n+6-E_n}J .
\]
Hence $XQ^{95}\le3(2Q)^{2n+101-E_n}J\le3J$ and $4X\le12(2Q)^{-95}J\le J\le J_1$.

\emph{Counts.} By Proposition~\ref{inp:monbasis}, $|\mathcal C|=2^r\le4d$, so $r\le\log_2d+2\le v_F\le U$. By \eqref{sg:eq:U} with $r'=r_{\rm a}$, $r_{\rm a}+1\le U$. So $2^{r_{\rm a}}+|\mathcal C|+2\le2^{U+1}+2\le2^{U+2}=N_1$. Next
\[
 M_{\rm a}=n\bigl(6n(p_U+1)^n+1\bigr)(r_{\rm a}+1)^n\le7n^2\bigl((p_U+1)(r_{\rm a}+1)\bigr)^n .
\]
As $n\le Q$, $700n^3\le Q^{100}$ and $210n^3Q^{95}\le Q^{100}$; by \eqref{sg:eq:U} with $r'=r_{\rm a}$,
\[
 100nM_{\rm a}\le700n^3\bigl((p_U+1)(r_{\rm a}+1)\bigr)^n\le U,\qquad 30nM_{\rm a}U_0Q^{95}\le210n^3Q^{95}U_0\bigl((p_U+1)(r_{\rm a}+1)\bigr)^n\le U .\qedhere
\]
\end{proof}

For $x,y\in\OO_F$ and $N\in\Z$ we use
\begin{equation}\label{sg:eq:height}
 \overline{|x|}\le e^{h_\infty(x)},\qquad h_\infty(xy)\le h_\infty(x)+h_\infty(y),\qquad |N|\le e^Y,\ Y\ge0\ \Longrightarrow\ h_\infty(N)\le Y ,
\end{equation}
which follow from $h_\infty(x)=\log\max(1,\overline{|x|})$, $\overline{|xy|}\le\overline{|x|}\,\overline{|y|}$ and $\max(1,ab)\le\max(1,a)\max(1,b)$ $(a,b\ge0)$.

\begin{lemma}[Shear vectors]\label{sg:lem:shearvec}
Assume (H$_{\rm sg}$), with the notation of Lemma~\ref{sg:inp:anchor}. Let $t^2\le z$, $4z\le J_1$ and
\[
 Y_0=J_1-z-\delta'_F-T_{\rm a}-(4r_{\rm a}+3)t^2 .
\]
Then $U^{15}t^2\le Y_0\le2J_1$, and for all $N\in\Z$ with $|N|\le e^{Y_0}$ and $I'\in\mathcal C$ there is $F\in\Z^{\mathcal P_{\rm a}}$ with $\sum_Is_IF_I=N\beta_{I'}$ and $|F_I|\,e^{z+2t^2}\le e^{z^{\rm a}_I}$ for all $I\in\mathcal P_{\rm a}$.
\end{lemma}

\begin{proof}
The anchor data and $s_I$, $z^{\rm a}_I$ have the properties of Lemma~\ref{sg:inp:anchor}. By Lemma~\ref{sg:lem:anchornum}(A3), $100(r_{\rm a}+1)\le U$; by \eqref{sg:eq:U} and \eqref{sg:eq:num}, $100U^{15}t^2\le U^{31}t^2\le t^3\le J\le J_1$. As $\delta_F=\log|D_F|/d\ge0$, $\delta'_F\ge0$ \eqref{eq:ellprime}, so $\delta'_F+T_{\rm a}\le X\le J_1/4$ by Lemma~\ref{sg:lem:anchornum}(A3). Hence $Y_0\le J_1$ and
\[
 Y_0\ge J_1-\frac{J_1}4-\frac{J_1}4-Ut^2\ge\frac{J_1}2-\frac{J_1}{100}\ge U^{15}t^2 .
\]
Let $x=N\beta_{I'}$. By \eqref{sg:eq:height}, $Y_0\ge0$ and $h_\infty(\beta_{I'})\le\delta'_F$ (Proposition~\ref{inp:monbasis}), $\overline{|x|}\le e^{Y_0+\delta'_F}$. Let $c$ be as in (A2) for $x$. Since $T_{\rm a}+Y_0+\delta'_F+z+2t^2=J_1-(4r_{\rm a}+1)t^2$ and, by Lemma~\ref{sg:lem:anchornum}(A1$'$), $H_{\rm a}+z+(4r_{\rm a}+3)t^2\le\frac{J_1}4+\frac{J_1}4+Ut^2\le J_1$,
\[
 |c_I|\,e^{\ell|I|}e^{z+2t^2}\le e^{T_{\rm a}+Y_0+\delta'_F+z+2t^2}+e^{H_{\rm a}+z+2t^2}\le2e^{J_1-(4r_{\rm a}+1)t^2}\le e^{J_1-4r_{\rm a}t^2}\le e^{J_1-4t^2|I|},
\]
by $e^{t^2}\ge2$ and $|I|\le r_{\rm a}$. Multiplying by $e^{-\ell|I|}$ gives $|c_I|e^{z+2t^2}\le e^{z^{\rm a}_I}$. Take $F=c$.
\end{proof}

\begin{proposition}[Induction on the order]\label{sg:prop:orders}
Assume (H$_{\rm sg}$), with the notation of Lemma~\ref{sg:inp:anchor}. Let $t^2\le z$ and $4z\le J_1$. For $0\le j\le n$,
\[
 \operatorname{Lift}_o\bigl((z)_{I\in\mathcal C},\ r_0,\ j;\ j(z+X),\ 30jM_{\rm a}\bigr).
\]
\end{proposition}

\begin{proof}
\emph{Numerics.} By Lemma~\ref{sg:lem:anchornum}(A3), $M_{\rm a}\ge n$ and $100nM_{\rm a}\le U$; so $10n\le U$, $100(r_{\rm a}+1)\le U$ and $30nM_{\rm a}\le\frac3{10}U$. As in the proof of Lemma~\ref{sg:lem:shearvec}, $100U^{15}t^2\le J_1$ and $\delta'_F\ge0$; with $E_{\rm a}=n^5L_F\ge0$ ($L_F\ge\log6$), $T_{\rm a}\ge0$ and (A3),
\[
 0\le E_{\rm a}+T_{\rm a}\le E_{\rm a}+\delta'_F+2T_{\rm a}=X\le J_1/4.
\]

For $I\in\mathcal P_{\rm a}$, by (A1) and (A1$'$),
\[
 z^{\rm a}_I\ge J_1-H_{\rm a}-4r_{\rm a}t^2\ge J_1/2\ge t^2.
\]
Put $A=\mathcal P_{\rm a}\sqcup\mathcal C$, $\hat z=z^{\rm a}\sqcup(z)_{I\in\mathcal C}$ and $\hat w=u\oplus r_0$, with covectors $1$ (for $u$) and $2$ (for $r_0$); an order on $\{1,2\}$ is written $(o(1),o(2))$. By (A3), $|A|+2\le N_1$, and all entries of $\hat z$ are $\ge t^2$.

\emph{$j=0$.} The entry $\tau(\beta_\varnothing)=1$ of the matrix with a singleton first index set $\tau(r_0)$ has zeroth Witt component $1$, so $\tau(r_0)$ is nondegenerate for all $(P,\tau)$. Lemma~\ref{sg:lem:ordcalc}(2) gives the assertion.

\emph{From $j$ to $j+1$.} Let $0\le j<n$ and assume the assertion for $j$. Put
\[
 D_{\rm s}=(j+1)J_1+E_{\rm a}+T_{\rm a}+j(z+X),\qquad c_{\rm s}=12M_{\rm a}+30jM_{\rm a}+2 .
\]
As $z+X\le J_1/2$,
\[
 0\le D_{\rm s}\le nJ_1+\frac{J_1}4+\frac{nJ_1}2\le2nJ_1,
\]
so $4D_{\rm s}\le UJ_1$.

\emph{Step 1: sum.} Apply Lemma~\ref{sg:lem:sum} to (A5) at $j+1$ and to the assertion for $j$. Here $|\delta_{(j+1,j)}|_1\le2\le U$, $12M_{\rm a}+30jM_{\rm a}\le U$, and, by $\kappa\le\frac38\lambda^2$ and $c_{\rm s}-1\le30nM_{\rm a}\le\frac3{10}U$,
\[
 2\bigl(\kappa D_{\rm s}+(c_{\rm s}-1)h_2\bigr)\le\frac3{16}U\lambda^2J_1+\frac35\lambda^2J_1\le U\lambda^2J_1 .
\]
Hence $\operatorname{Lift}_o(\hat z,\hat w,(j+1,j);D_{\rm s},c_{\rm s})$.

\emph{Step 2: exchange.} Let $Y_0$ be as in Lemma~\ref{sg:lem:shearvec}. The tuple $(\hat z,(j+1,j),D_{\rm s},c_{\rm s}-5)$ is admissible: $|A|+1\le N_1$, $2j+1+n\le3n\le U$, $4D_{\rm s}\le UJ_1$, $c_{\rm s}+5\le30nM_{\rm a}+7\le U$ and $c_{\rm s}\ge5$.

With the vectors $F$ of Lemma~\ref{sg:lem:shearvec}, Lemma~\ref{sg:inp:swap} ($\Sigma_1=\{1\}$, $\Sigma_2=\{2\}$, $x_1=1$, $x_2=2$, $w^1=u$, $w^2=r_0$, $A_1=\mathcal P_{\rm a}$, $A_2=\mathcal C$, $Y=Y_0$) gives $\operatorname{Lift}_o(\hat z,\hat w,(j,j+1);D_{\rm s}-Y_0,c_{\rm s}+1)$. By the definitions of $D_{\rm s}$, $Y_0$ and $X$,
\[
 D_{\rm s}-Y_0=jJ_1+(j+1)(z+X)+(4r_{\rm a}+3)t^2 .
\]

\emph{Step 3: decrement.} For $0\le k\le j$ put $D_k=(j-k)J_1+(j+1)(z+X)+(4r_{\rm a}+3+5k)t^2$, so $D_0=D_{\rm s}-Y_0$ and $D_{k+1}=D_k-(J_1-5t^2)$. We show $\operatorname{Lift}_o(\hat z,\hat w,(j-k,j+1);D_k,c_{\rm s}+1+9k)$ by induction on $k$; $k=0$ is Step 2. Let $k<j$. Apply Lemma~\ref{sg:inp:decr} with $x_0=1$, $\delta=1$ ($h_\infty(1)=0$) and $Y=J_1-5t^2$, so $U^{15}t^2\le Y\le2J_1$.

For $|N|\le e^Y$ let $F=Ne_\varnothing\in\Z^A$, the vector with entry $N$ at $\varnothing\in\mathcal P_{\rm a}$ and $0$ elsewhere; then $\sum_l\hat w_{1,l}F_l=Ns_\varnothing=N$, $\sum_l\hat w_{2,l}F_l=0$, and $|F_\varnothing|e^{5t^2}\le e^{J_1}=e^{z^{\rm a}_\varnothing}$. The hypotheses hold: $0\le D_k\le D_0\le D_{\rm s}$ ($Y_0\ge0$), so $4|D_k|\le UJ_1$; $(j-k)+(j+1)+2n\le4n\le U$; $c_{\rm s}+1+9k+10\le30nM_{\rm a}+20n\le U$; $|A|+2\le N_1$; $o(1)=j-k\ge1$.

This gives the assertion for $k+1$. For $k=j$: $\operatorname{Lift}_o(\hat z,\hat w,(0,j+1);D_j,c_{\rm s}+1+9j)$ with $D_j=(j+1)(z+X)+(4r_{\rm a}+3+5j)t^2$.

\emph{Step 4: restriction and removal.} Lemma~\ref{sg:lem:ordcalc}(4) for $\iota:\{2\}\to\{1,2\}$ (identifying the covector $2$ with $\ast$) gives $\operatorname{Lift}_o(\hat z,w_2,j+1;D_j,c_{\rm s}+1+9j)$, where $w_2\in\OO_F^{\{2\}\times A}$ has the entries $0$ on $\mathcal P_{\rm a}$ and $\beta_I$ at $I\in\mathcal C$.

Let $f:\mathcal C\to A$ be the inclusion. Then $\sum_lw_{2,l}v_l=\sum_I\beta_Iv_{f(I)}$ for $v\in\Z^A$, $\hat z\circ f=(z)_{I\in\mathcal C}$, $|A|\le N_1$ and $|\delta_o|_1=1\le U$ for $o(2)=j+1$. Lemma~\ref{sg:lem:remove} gives $\operatorname{Lift}_o((z)_{I\in\mathcal C},r_0,j+1;D_j,c_{\rm s}+2+9j)$.

\emph{Step 5: lowering.} By Lemma~\ref{sg:lem:ordcalc}(3), $\operatorname{Lift}_o((z)_{I\in\mathcal C},r_0,j+1;D_j-U^{30}t^2,c_{\rm s}+3+9j)$. Since $4r_{\rm a}+3+5j\le U\le U^{30}$, $D_j-U^{30}t^2\le(j+1)(z+X)$, and since $5+9j\le18(j+1)\le18M_{\rm a}$,
\[
 c_{\rm s}+3+9j=12M_{\rm a}+30jM_{\rm a}+5+9j\le30(j+1)M_{\rm a} .
\]
Lemma~\ref{sg:lem:ordcalc}(1) gives the assertion for $j+1$.
\end{proof}

\begin{proposition}[Lifted representatives]\label{sg:inp:lift}
Assume (H$_{\rm sg}$). There are a real $X$ with $0\le X\le3J/Q^{95}$ and integers $c_j\ge0$ $(0\le j<n)$ with $c_jU_0Q^{95}\le U$ such that, for all $z\in\R$ with $t^2\le z$ and $4z\le J_1$ and all $0\le j<n$,
\[
 \operatorname{Lift}\bigl((z)_{I\in\mathcal C},\ r_0,\ \delta_{(\ast,j)};\ (j+1)\kappa(z+X)+c_jh_2,\ c_j\bigr).
\]
\end{proposition}

\begin{proof}
Let $X$, $M_{\rm a}$ be as in Lemma~\ref{sg:inp:anchor} and $c_j=30(j+1)M_{\rm a}$. Then $X\ge0$, and by Lemma~\ref{sg:lem:anchornum}(A4), $X\le3J/Q^{95}$ and $c_jU_0Q^{95}\le30nM_{\rm a}U_0Q^{95}\le U$. For $0\le j<n$, Proposition~\ref{sg:prop:orders} at $j+1$ is $\operatorname{Lift}((z)_{I\in\mathcal C},r_0,\delta_o;\kappa(j+1)(z+X)+c_jh_2,c_j)$ with $o(\ast)=j+1$, and $\delta_o=\delta_{(\ast,j)}$.
\end{proof}

\begin{proposition}[$\varepsilon=0$]\label{sg:prop:zero}
Assume (H$_{\rm sg}$). Let $z=z_*+iL$ with $i\in\N$, $i\le Q^{13}+1$, $0\le j<n$, and let $V=(V_I)_{I\in\mathcal C}$ be a uniform family of sizes $(z)_{I\in\mathcal C}$. There is a $(\rho_1,(j+1)\kappa z+\eta_{90}\lambda J)$-bounded $y\in\mathfrak F$ with
\[
 \operatorname{Rl}\bigl(V,r_0,\delta_{(\ast,j)};\ y,\ \eta_{90},\ 100\pi;\ \mu/Q^{20}\bigr).
\]
\end{proposition}

\begin{proof}
By \eqref{c0:eq:zstar},
\[
 t^2\le z_*\le z\le\frac{2J}{Q^{12}}+(Q^{13}+1)\frac J{Q^{13}}\le2J,
\]
so $4z\le8J\le J_1$. Proposition~\ref{sg:inp:lift} gives a $(\rho_1,D)$-bounded $y$ with $\operatorname{Rl}(V,r_0,\delta_{(\ast,j)};y,c_j\epsilon_1,100\pi;c_j\mu_1)$, where
\[
 \begin{aligned}
 D=(j+1)\kappa(z+X)+c_j(h_1+h_2)&\le(j+1)\kappa z+Q\lambda^2\frac{3J}{Q^{95}}+2c_j\frac{\lambda^2U_0J}U\\
 &\le(j+1)\kappa z+\frac{3\lambda^2J}{Q^{94}}+\frac{2\lambda^2J}{Q^{95}}\le(j+1)\kappa z+\eta_{90}\lambda J ,
 \end{aligned}
\]
using $j+1\le n\le Q$, $\kappa\le\lambda^2$, $h_1\le h_2$ and $c_jU_0Q^{95}\le U$. Moreover $c_j\le U$, so, by \eqref{sg:eq:num},
\[
 c_j\epsilon_1\le\frac\lambda{U^4}\le\eta_{90},\qquad c_j\mu_1\le UJ^{11/2}\le\frac{J^6}{Q^{20}}=\frac\mu{Q^{20}} .
\]
Conclude by Lemma~\ref{rp:lem:calcP}(1).
\end{proof}

\subsection{Base representatives}\label{sg:sss:base}
We prove Lemma~\ref{sg:inp:base} from the single-interval lifts of Proposition~\ref{sg:inp:interval}. The base representative of one coordinate at a fixed random integer $V_z$ is the box sum, over the intervals $l\in\Lambda$, of the roundings of $c_l\cdot y_{z,l,j}$; its degree is bounded by Lemma~\ref{bt:lem:dgb}(1), its exceptional pairs by Lemma~\ref{bt:lem:dgb}(2), and its realization error by the closeness of the single-interval lifts to the interval points, the entropy modulus and the comparison with $\xi_P$.

The passage from $V_z$ to an arbitrary random integer of the same law is (H2) of Proposition~\ref{c0:prop:model} with Lemma~\ref{rp:lem:calcP}(4).

Put $\eta_0=t^{-2}$ and $h=\log\frac{1+\eta_0/2}{1-\eta_0/4}$. As $1<\frac{1+\eta_0/2}{1-\eta_0/4}$ and $\log x\le x-1$,
\begin{equation}\label{sg:eq:h}
 0<h\le\frac{3\eta_0/4}{1-\eta_0/4}\le\eta_0=t^{-2}.
\end{equation}

\begin{proposition}[Single-interval lifts]\label{sg:inp:interval}
Assume $n\ge1$ and $J\ge Q_m\delta_F(E_n)$ (the hypotheses of Propositions~\ref{iv:prop:interval} and~\ref{an:inp:data}); at $(P,\tau)\in\mathcal S$, $(\zeta_P,\xi_P)$ is the functor of a realizing model formed with the data $F_P$, $D^{\rm c}_P$, $S_P$ of (IP3) of Proposition~\ref{iv:inp:prime}, for instance that of Proposition~\ref{rp:prop:realization} (Remark~\ref{iv:rem:prime}).

Let $\Lambda=\Lambda_{\rm int}$ be the set of \eqref{ea:eq:Lint}; so $|\Lambda|\le t^2$ and $l(1+\eta_0/2)\le\lambda$ $(l\in\Lambda)$ by \eqref{ea:eq:kappa}. There are a set $B_{\rm int}\subseteq\mathcal P_J$ of primes, depending only on $F,n,J$ and on the anchor data $(r_{\rm a},s,\ell)$ of Proposition~\ref{an:inp:data} (through $t,\lambda$, the data of the model and the finite set $\mathfrak Z\ni t^2,3t^2$ of sizes \eqref{an:eq:sizes}, not on $\mathcal P$), with $|B_{\rm int}|\le\frac1{50}|\mathcal P_J|+J^5$, the real $D_1=J$, so that $t^2\lambda D_1\le\lambda^2J/t^{17}$ (as $t^{19}\le\lambda$), and, for $z\in\mathfrak Z$, a random integer $V_z$ on $\Omega$, depending on a finite set and uniform on $\{-\lfloor e^{z}\rfloor,\dots,\lfloor e^{z}\rfloor\}$, with the following properties, where $\mathcal S$ is the set of pairs over $\mathcal P=\mathcal P_J\setminus B_{\rm int}$ (Lemma~\ref{ea:lem:params}). Put $c_l=l(1-\eta_0/4)$ and fix an enumeration $l_1,\dots,l_K$ of $\Lambda$.
\begin{enumerate}
\item (\emph{Interval points.}) For $(P,\tau)\in\mathcal S$, a jointly uniform $E$ with values in $\Z/P^n\Z$ indexed by $\{\ast\}$, $l\in\Lambda$ and $0\le j<n$ there is a point $C_P(E;l,j)\in\mathfrak F_P$. Put $\zeta^\circ_{P,1}(E;j)=c_{l_1}\cdot C_P(E;l_1,j)$, $\zeta^\circ_{P,k+1}(E;j)=\zeta^\circ_{P,k}(E;j)\boxplus c_{l_{k+1}}\cdot C_P(E;l_{k+1},j)$ and $\zeta^\circ_P(E;j)=\zeta^\circ_{P,K}(E;j)$. Then
\begin{enumerate}
\item $\operatorname{dist}\bigl(\xi_P(E,\mathbf 1,\delta_{(\ast,j)}),\ \zeta^\circ_P(E;j)\bigr)\le\sqrt{2n}\,\lambda/t^2$;
\item if $E,E'$ are reductions modulo $P^n$ of one random integer with closenesses $p,p'$ and $p+p'\le\frac12$, then, with $H$ as in \S\ref{c0:sss:model},
\[
 \operatorname{dist}\bigl(\zeta^\circ_P(E;j),\zeta^\circ_P(E';j)\bigr)\le4\lambda\sqrt{H(p+p')+11nt\,(p+p')} .
\]
\end{enumerate}
\item (\emph{Lifts.}) For $z\in\mathfrak Z$, $l\in\Lambda$ and $0\le j<n$ there is a simple $y_{z,l,j}\in\mathfrak F^{\rm st}$ with
\[
 \begin{gathered}
 (y_{z,l,j})_{\ge a}=\mathcal V\ \ (a\le-t-2),\qquad (y_{z,l,j})_{\ge a}=0\ \ (a\ge t+2),\\
 \deg y_{z,l,j}\le\Bigl(1+\frac3{\sqrt t}\Bigr)(j+1)\,c_l\,h\,z+D_1,
 \end{gathered}
\]
such that $\operatorname{dist}\bigl((y_{z,l,j})_P,C_P(E;l,j)\bigr)\le2t^{-5}$ for every $(P,\tau)\in\mathcal S$ and every reduction $E$ of $V_z$ modulo $P^n$ with closeness $J^{-4}$ depending on a finite set.
\end{enumerate}
\end{proposition}

\begin{proof}
This is Proposition~\ref{iv:prop:interval} of \S\ref{iv:ss:interval}, for the anchor data fixed after Proposition~\ref{an:inp:data}; there $C_P(E;l,j)=G_{P,l,j+1}(E)$. Its proof uses, of \S\ref{ss:single} and \S\ref{an:ss:anchor}, only \eqref{sg:eq:U}, \eqref{sg:eq:num} and Lemmas~\ref{an:lem:numa} and~\ref{an:lem:leaves}, which do not depend on Proposition~\ref{sg:inp:interval}.
\end{proof}

In \cite{AAC}, (1) is part of the Gaussian datum at $P$: the points $C_P(E;l,j)$ are the values at the unit weights of an additive and homogeneous realization of the weights indexed by $\Lambda\times\{0,\dots,n-1\}$, $\zeta^\circ_P(E;j)$ is its value at the weight $c_l$ at $(l,j)$ (by additivity it does not depend on the enumeration), (a) is the comparison with $\xi_P(\cdot,\mathbf 1,\cdot)$, and (b) is the entropy modulus of this realization. (2) is the single-interval lifting assertion of the rational model \cite[\S\,``From single intervals to short representatives'']{abcQ}, carried to $F$ by extension of scalars.

\begin{remark}\label{sg:rem:primes}
The set $B_{\rm int}$ of exceptional primes is constructed in Step~2 of the proof of Proposition~\ref{iv:prop:interval}, before $\mathcal P$: from $t,\lambda,J,n$, the model, the data of Proposition~\ref{iv:inp:prime} at the primes of $\mathcal P_J$, and the anchor data of Proposition~\ref{an:inp:data}, which enter through the finite set $\mathfrak Z$ of \eqref{an:eq:sizes} ($t^2,3t^2\in\mathfrak Z$, and $100n|\mathfrak Z|\le t^3$ by Lemma~\ref{iv:lem:sizes}); the set $\mathcal P$ plays no role in the construction.

Besides $t^2,3t^2$, $\mathfrak Z$ contains the sizes at which base representatives enter the proof of (A5) of Lemma~\ref{sg:inp:anchor} (Lemmas~\ref{an:lem:leafbase} and~\ref{an:lem:digits}). The engine of \cite{AAC} uses $\mathcal P=\mathcal P_J\setminus B_{\rm int}$, as in Lemma~\ref{ea:lem:params}; so (2) is stated only at the pairs over $\mathcal P$, and (A5) of Lemma~\ref{sg:inp:anchor}, a statement on realizations at the pairs of $\mathcal S$ (Definition~\ref{sg:def:lift}), holds only for this $\mathcal P$.

The assertions at a single pair $(P,\tau)$ in Proposition~\ref{rp:inp:realization} and Lemma~\ref{sg:inp:calc} concern the data of (IP3) of Proposition~\ref{iv:inp:prime} at $P$ (Remark~\ref{iv:rem:prime}); in \cite{AAC} they hold for all $P\in\mathcal P_J$, and those of Proposition~\ref{c0:inp:model} and Proposition~\ref{md:inp:realD} for all primes.

In the proof below, the exceptional pairs of the box sum are controlled by Lemma~\ref{bt:lem:dgb}(2); only (2) is used at the pairs over $\mathcal P$.
\end{remark}

\begin{lemma}[Rounding]\label{sg:lem:rndr}
Let $y\in\mathfrak F^{\rm st}$ be simple, $r\ge0$, $D'\ge0$ with $y_{\ge a}=\mathcal V$ $(a\le-r)$, $y_{\ge a}=0$ $(a\ge r)$, $\deg y\le D'$, and $\vartheta\ge0$. There is a $(\lceil\vartheta r\rceil+1,\vartheta D')$-bounded $y'$ with $\operatorname{dist}(y',\vartheta\cdot y)\le1$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{c0:lem:rnd} with $R_1=r$, except for the step $k\ge R+1$, $R=\lceil\vartheta r\rceil+1$: there $g_s(k)=k-1+s\ge\vartheta r+1$, so
\[
 g_s(k)/\vartheta>r,\qquad y^s_{\ge k}=y_{\ge g_s(k)/\vartheta}=0.
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{sg:inp:base}]
Fix $j$, $z$ and $V$, and let $\Lambda$, $c_l$, $D_1$, $V_z$, $y_{z,l,j}$, $C_P$, $\zeta^\circ_P$ be as in Proposition~\ref{sg:inp:interval}. Write $y_l=y_{z,l,j}$, $K=|\Lambda|\le t^2$, and put
\[
 R_0=\lceil\lambda(t+2)\rceil+1\le2\lambda t,\qquad \tau_0=\frac\lambda{t^7},\qquad D_{\rm b}=\frac{\lambda^2J}{t^{13}} .
\]
We use $0<c_l\le l(1+\eta_0/2)\le\lambda$, $n\le Q\le t$, $\lambda\ge t^{\lambda_n}\ge t^{20}$, $\lambda\le2J^{1/530}$, $J=t^{530\lambda_n}\ge t^{10^6}$ and $\log J\le t$ \eqref{sg:eq:num}.

\emph{Step 1: rounding.} By Proposition~\ref{sg:inp:interval}(2), $\deg y_l\le D_l':=(1+3/\sqrt t)(j+1)c_lhz+D_1$, and $D_l'\ge0$. Lemma~\ref{sg:lem:rndr} with $r=t+2$ and $\vartheta=c_l$ gives a $(\lceil c_l(t+2)\rceil+1,c_lD_l')$-bounded, hence (as $c_l\le\lambda$) $(R_0,c_lD_l')$-bounded, $y'_l$ with $\operatorname{dist}(y'_l,c_l\cdot y_l)\le1$. By $1+3/\sqrt t\le2$, $j+1\le n$, \eqref{sg:eq:h} and $z\le3t^2$,
\[
 \sum_{l\in\Lambda}c_lD'_l\le K\bigl(\lambda^2\cdot2n\,t^{-2}\cdot3t^2+\lambda D_1\bigr)\le12nt^2\lambda^2+\frac{2\lambda^2J}{t^{17}} .
\]
\emph{Step 2: box sums and degree.} Put $x_1=y'_{l_1}$ and $x_{k+1}=x_k\boxplus y'_{l_{k+1}}$ $(k<K)$. By induction on $k$, $x_k$ is $kR_0$-bounded with integer steps in $\mathfrak L^{\rm st}$: if this holds for $x_k$, then by Lemma~\ref{c0:lem:boxstep} $\operatorname{law}(x_{k+1})$ is the image of the joint law of $(x_k,y'_{l_{k+1}})$ under $(u,v)\mapsto u+v$, carried by the integers in $[-(k+1)R_0,(k+1)R_0]$, so $(x_{k+1})_{\ge a}=(x_{k+1})_{\ge\lceil a\rceil}$, $(x_{k+1})_{\ge-(k+1)R_0}=\mathcal V$, $(x_{k+1})_{\ge(k+1)R_0+1}=0$, and the steps $\bigvee_{a\in\Z}(x_k)_{\ge a}\wedge(y'_{l_{k+1}})_{\ge c-a}$ (finite joins) lie in the sublattice $\mathfrak L^{\rm st}$.

Hence $\deg x_k\ge0$ \eqref{c0:eq:degneg}. As $y'_{l_{k+1}}$ is also $kR_0$-bounded, Lemma~\ref{bt:lem:dgb}(1) with $R=kR_0$ and $B_q\ge0$ gives $\deg x_{k+1}\le\deg x_k+\deg y'_{l_{k+1}}+8kR_0(4kR_0+1)$; summing, with $8R(4R+1)\le40R^2$,
\[
 \deg x_k\le X_{\rm tot}:=\sum_{i\le K}c_{l_i}D'_{l_i}+\sum_{i<K}40\,i^2R_0^2\le12nt^2\lambda^2+\frac{2\lambda^2J}{t^{17}}+40K^3R_0^2\le1300\,t^8\lambda^2+\frac{2\lambda^2J}{t^{17}}\le D_{\rm b} ,
\]
as $40K^3R_0^2\le1280t^8\lambda^2$ and $J\ge2600\,t^{21}$. In particular, for $k<K$, $X_{(k)}:=\deg x_k+\deg y'_{l_{k+1}}+8kR_0(4kR_0+1)\le D_{\rm b}$, and $x_K$ is $(KR_0,D_{\rm b})$-bounded.

\emph{Step 3: exceptional pairs.} For $k<K$, Lemma~\ref{bt:lem:dgb}(2) with $R=kR_0\le KR_0\le4t^3\lambda$ and $\tau=\tau_0$ gives $\operatorname{dist}((x_{k+1})_P,(x_k)_P\boxplus(y'_{l_{k+1}})_P)\le\tau_0$ on $\mathcal S$ outside
\[
 m_k=\frac{16R}{\tau_0^2}X_{(k)}+\frac4{\tau_0^2}\Bigl(2R\bigl(\deg x_k+\deg y'_{l_{k+1}}\bigr)+16R^2\Bigr)\le\frac{25RX_{(k)}}{\tau_0^2}\le\frac{25\cdot4t^3\lambda\cdot\lambda^2J\,t^{14}}{t^{13}\lambda^2}=100\,t^4\lambda J ,
\]
since $64R^2\le2\cdot8R(4R+1)\le2X_{(k)}\le RX_{(k)}$. By Lemma~\ref{lem:pairs}(1), the $K-1$ estimates hold together on $\mathcal S$ outside $\sum_km_k\le200\,t^6\lambda J\le J^5$.

\emph{Step 4: realization at $V_z$.} Let $(P,\tau)\in\mathcal S$ be a pair at which the $K-1$ estimates of Step~3 hold, and let $E$ be a reduction of $V_z$ modulo $P^n$ with closeness $J^{-1/3}$. By Lemma~\ref{sg:lem:red}(1) there is a reduction $E_0$ of $V_z$ modulo $P^n$ with closeness $\pi$; by its construction, $E_0=\phi(Y,V_0)$ is a function of $V_z$ and of one further coordinate of $\Omega$, so it depends on a finite set, and $\pi=e^{-10t}\le J^{-10}$ by \eqref{sg:eq:num}.

By Proposition~\ref{sg:inp:interval}(2) for $E_0$, (M3) of Proposition~\ref{rp:inp:model} and ($\Phi$1) of \S\ref{rp:sss:points},
\[
 \operatorname{dist}\bigl((y'_l)_P,\ c_l\cdot C_P(E_0;l,j)\bigr)\le\operatorname{dist}(y'_l,c_l\cdot y_l)+c_l\operatorname{dist}\bigl((y_l)_P,C_P(E_0;l,j)\bigr)\le1+\frac{2\lambda}{t^5}\qquad(l\in\Lambda).
\]
Put $d_k=\operatorname{dist}((x_k)_P,\zeta^\circ_{P,k}(E_0;j))$ and $\epsilon_0=1+2\lambda t^{-5}$. We show $d_k\le(k-1)\tau_0+k\epsilon_0$ $(1\le k\le K)$ by induction on $k$. For $k=1$, $x_1=y'_{l_1}$ and $\zeta^\circ_{P,1}(E_0;j)=c_{l_1}\cdot C_P(E_0;l_1,j)$, so $d_1\le\epsilon_0$ by the last display. For $k<K$, by Step~3, ($\Phi$2) of \S\ref{rp:sss:points}, the last display and the induction hypothesis,
\[
 d_{k+1}\le\tau_0+\operatorname{dist}\bigl((x_k)_P\boxplus(y'_{l_{k+1}})_P,\ \zeta^\circ_{P,k}(E_0;j)\boxplus c_{l_{k+1}}\cdot C_P(E_0;l_{k+1},j)\bigr)\le\tau_0+d_k+\epsilon_0\le k\tau_0+(k+1)\epsilon_0 .
\]
As $K\le t^2$,
\[
 \operatorname{dist}\bigl((x_K)_P,\zeta^\circ_P(E_0;j)\bigr)\le2t^2\Bigl(\frac\lambda{t^7}+1+\frac{2\lambda}{t^5}\Bigr)=\frac{4\lambda}{t^3}+\frac{2\lambda}{t^5}+2t^2 .
\]
$E$ and $E_0$ are reductions of $V_z$ with closenesses $J^{-1/3}$ and $\pi$, and $u=J^{-1/3}+\pi\le2J^{-1/3}\le\frac12$. Since $H$ is increasing on $[0,\frac12]$, $H(u)\le u(1+\log\frac1u)$ and $\log J\le t$, with $u_0=2J^{-1/3}$,
\[
 H(u)+11ntu\le u_0(1+\log J)+11t^2u_0\le13t^2u_0,\qquad 4\lambda\sqrt{13t^2u_0}\le21\lambda t\,J^{-1/6}\le\frac\lambda{t^5},
\]
as $J^{1/6}\ge21t^6$. By Proposition~\ref{sg:inp:interval}(1)(b) and (a),
\[
 \operatorname{dist}\bigl((x_K)_P,\ \xi_P(E,\mathbf 1,\delta_{(\ast,j)})\bigr)\le\frac{4\lambda}{t^3}+\frac{3\lambda}{t^5}+2t^2+\frac{\sqrt{2n}\,\lambda}{t^2}\le e_{\rm b},
\]
since $\frac{3\lambda}{t^5}\le\frac\lambda{t^4}$ and $2t^2\le\frac\lambda{t^4}$. As $\tau(\mathbf 1)=\mathbf 1$ is nondegenerate, $\operatorname{Rl}(V_z,\mathbf 1,\delta_{(\ast,j)};x_K,e_{\rm b},J^{-1/3};J^5)$.

\emph{Step 5: transport to $V$.} $V_z$ and $V$ depend on finite sets and have the same law; by (H2) of Proposition~\ref{c0:prop:model} there is $\gamma\in\mathcal G$ with $\gamma\cdot V_z=V$. Put $y=\gamma\cdot x_K$. By (G) of Proposition~\ref{bt:inp:building}, the steps $\gamma((x_K)_{\ge a})$ lie in $\mathfrak L^{\rm st}$, $\gamma\mathcal V=\mathcal V$, $\gamma0=0$, and $\deg y=\deg x_K$ by Lemma~\ref{bt:lem:bprops}(5); so $y$ is $(KR_0,D_{\rm b})$-bounded.

At every pair at which $x_K$ is realized by $(V_z,\mathbf 1,\delta_{(\ast,j)})$ with error $e_{\rm b}$ and closeness $J^{-1/3}$, Lemma~\ref{rp:lem:calcP}(4) with $Z=V_z$, $Z'=V$, $\phi=\mathrm{id}$, $w'=\mathbf 1$, $g=\gamma$ and $p'=0$ shows that $y$ is realized by $(V,\mathbf 1,\delta_{(\ast,j)})$ with error $e_{\rm b}$ and closeness $J^{-1/3}$. Hence $\operatorname{Rl}(V,\mathbf 1,\delta_{(\ast,j)};y,e_{\rm b},J^{-1/3};J^5)$, with $R=KR_0$.
\end{proof}

\subsection{The exchange of orders}\label{sg:sss:xing}
We prove Lemma~\ref{sg:inp:swap}. Shears $g(N)$ of the uniform family along the vectors $F$ move a lifted representative $y$ at the order $o$ to the matrices $T_Nw$ (Lemma~\ref{sg:lem:shearfam}). At a pair, the exchange of two covectors (Lemma~\ref{sg:lem:xchP}) moves $g(t_vQ')\cdot y$ to the order $o''$, and the pencil through these filtrations is realized at $s=0$ with the weight $K\delta_{o''}$, $K=U^{13}$ (Lemma~\ref{sg:lem:pencilR}).

Its degree is compared with $K\deg y$ at a prime $q$ by the level inequality of Lemma~\ref{sg:inp:level}, a refinement of the slope inequality by truncated indices at $q$, and the Busemann functions at $q$ (Lemma~\ref{sg:lem:busdeg}). The prime is chosen by the bound for the merge defect (Lemma~\ref{c0:lem:cross}) and by the twist bound of Lemma~\ref{sg:lem:twist}, which rests on (P3) of Proposition~\ref{c0:inp:pencil}. Distances of realized filtrations are compared by Lemma~\ref{sg:lem:gramR}. The assembly is in \S\ref{sg:sss:swapproof}.

For covectors $\alpha\ne\gamma$ of a matrix $M$ over $\W$ and $\chi\in\W$ put $M[\alpha\mathrel{+}=\chi\gamma]=M+\chi\,e_\alpha M_\gamma$, the matrix with covector $\alpha$ replaced by $M_\alpha+\chi M_\gamma$; for $u\in\W$, $\operatorname{diag}_\gamma(u)M$ is $M$ with covector $\gamma$ multiplied by $u$; $s_{\alpha\gamma}$ is the transposition of $\alpha$ and $\gamma$.

\begin{lemma}[Exchange at a pair]\label{sg:lem:xchP}
Let $(P,\tau)\in\mathcal S$, $E$ jointly uniform, $M$ a matrix over $\W$ with covectors $\Sigma$, $\alpha\ne\gamma$ in $\Sigma$, $o$ an order on $\Sigma$ with $o(\gamma)\le o(\alpha)$, and $N,v,u\in\W$ with $Nv=u\in\W^\times$. Put
\[
 M'=M[\alpha\mathrel{+}=N\gamma],\qquad M''=\bigl(\operatorname{diag}_\gamma(u)M\bigr)[\gamma\mathrel{+}=v\alpha],\qquad o''=o\circ s_{\alpha\gamma}.
\]
Then $M'$ is nondegenerate if and only if $M''$ is, and then $\xi_P(E,M',\delta_o)=\xi_P(E,M'',\delta_{o''})$. In particular, for every $y\in\mathfrak F$, $e,p\ge0$, $y$ is realized at $(P,\tau)$ by $(Z,w',\delta_o)$ with error $e$ and closeness $p$ if and only if it is realized by $(Z,w'',\delta_{o''})$ with error $e$ and closeness $p$, where $w'$, $w''$ are the matrices over $\OO_F$ of the same form with $N,v,u\in\Z$ and $\tau(w')=\tau(w)[\alpha\mathrel{+}=N\gamma]$,
\[
 \tau(w'')=(\operatorname{diag}_\gamma(u)\tau(w))[\gamma\mathrel{+}=v\alpha].
\]
\end{lemma}

\begin{proof}
As $\W$ is local and $Nv=u$ is a unit, $N$ and $v$ are units. Let $\tilde M=M'[\gamma\mathrel{+}=-N^{-1}\alpha]$ and $d_\alpha=v$, $d_\gamma=-N$, $d_x=1$ otherwise. With $M'_\alpha=M_\alpha+NM_\gamma$, $M'_\gamma=M_\gamma$,
\[
 (M''\circ s_{\alpha\gamma})_\alpha=M''_\gamma=uM_\gamma+vM_\alpha=vM'_\alpha,\qquad (M''\circ s_{\alpha\gamma})_\gamma=M''_\alpha=M_\alpha=-N\bigl(M'_\gamma-N^{-1}M'_\alpha\bigr),
\]
and the other covectors of $M''\circ s_{\alpha\gamma}$, $M'$, $M$ coincide. Hence
\begin{equation}\label{sg:eq:xch}
 M''\circ s_{\alpha\gamma}=\operatorname{diag}(d)\,\tilde M .
\end{equation}
Permutation of covectors, multiplication of covectors by units and $M\mapsto M[\gamma\mathrel{+}=\chi\alpha]$ act on the zeroth components by invertible operations on the left, so $M'$, $\tilde M$, $M''\circ s_{\alpha\gamma}$ and $M''$ are nondegenerate together. Assume this. For $a=\delta_o$,
\[
 a_x^{\ge l}=\sum_{l\le j<n}[j+1=o(x)]=[o(x)\ge l+1],
\]
so $o(\gamma)\le o(\alpha)$ gives $a_\gamma^{\ge l}\le a_\alpha^{\ge l}$ $(0\le l<n)$.

By (R2) (Proposition~\ref{rp:prop:realization}): the restriction identity with the bijection $\iota=s_{\alpha\gamma}$ and $\delta_{o''}\circ(s_{\alpha\gamma}\times\mathrm{id})=\delta_o$; \eqref{sg:eq:xch} and \eqref{eq:Runit}; and the shear identity with $i=0$, $\chi=-N^{-1}$, covector $\gamma$ sheared by covector $\alpha$,
\[
 \xi_P(E,M'',\delta_{o''})=\xi_P(E,M''\circ s_{\alpha\gamma},\delta_o)=\xi_P(E,\tilde M,\delta_o)=\xi_P(E,M',\delta_o).
\]
The last assertion follows from Definition~\ref{rp:def:real}(1), as both conditions refer to the same reductions $E$ of $Z$.
\end{proof}

For the prime $q$ we use the building $X_q$, the points $\nu(y)$ (Definition~\ref{bt:def:nu}), the Busemann functions $b(y;\mathfrak n)$ and $\tilde\Phi_{\mathfrak n}(y)=\deg y-\log q\cdot b(y;\mathfrak n)$ (for points $\mathfrak n$ of $X_q$) of Definition~\ref{bt:def:degfilt}, and $\bar y=y-\operatorname m(y)$.

\begin{lemma}[Degrees at $q$]\label{sg:lem:busdeg}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $q$ be a prime, $m\in\N$, $I$ a finite set, $y,y'\in\mathfrak F$ and $h,u_i\in\mathfrak F^{\rm st}$ $(i\in I)$ simple, $g_i\in\mathcal G$, $c_i\ge0$, $C=\sum_ic_i$, and $G,a,\delta,b\in\R$ with $a,\delta\ge0$. Put $r=\|\bar y\|$ and $\mathfrak n=\nu(m\bar y)$. Assume
\[
\begin{gathered}
 \tilde\Phi_{\mathfrak n}(h)\le\sum_i\tilde\Phi_{\mathfrak n}(u_i)+G,\qquad \operatorname{dist}(u_i,c_ig_iy)\le a,\qquad \operatorname{dist}\bigl(\nu(m\bar y),\nu(m\,\overline{g_iy})\bigr)\le m\delta,\\
 \operatorname{dist}(h,C\,y')\le C\delta,\qquad b(y';\mathfrak n)\le mb .
\end{gathered}
\]
Then
\[
 \deg h\le\sum_i\deg u_i+G+m\log q\Bigl(C\bigl(b-r^2+2\delta r\bigr)+|I|\,a\,r\Bigr).
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{bt:prop:nu}(N), $\lambda_q(\mathfrak n)=0$ and $\operatorname{dist}(\mathfrak n,o_q)=mr$. By (G), $\lambda(g_iS)=\lambda(S)$, so $g_iy$ and $y$ have the same law, and $\|\overline{g_iy}\|=r$, $\mathfrak n_i:=\nu(m\,\overline{g_iy})$ has $\lambda_q(\mathfrak n_i)=0$. By Proposition~\ref{bt:prop:cat}(BL) and Lemma~\ref{bt:lem:bprops}(2),
\[
 b(h;\mathfrak n)\le b(Cy';\mathfrak n)+C\delta\,mr=C\,b(y';\mathfrak n)+C\delta mr\le Cm(b+\delta r).
\]
By Proposition~\ref{bt:prop:nu}(N) and (F1) of Proposition~\ref{bt:prop:F} ($\operatorname m(\overline{g_iy})=0$), $b(g_iy;\mathfrak n_i)\ge\langle g_iy,m\,\overline{g_iy}\rangle=m\|\overline{g_iy}\|^2=mr^2$; by Lemma~\ref{bt:lem:bprops}(4), $b(g_iy;\mathfrak n)\ge b(g_iy;\mathfrak n_i)-r\,m\delta$; by (BL) and Lemma~\ref{bt:lem:bprops}(2),
\[
 b(u_i;\mathfrak n)\ge c_i\,b(g_iy;\mathfrak n)-a\,mr\ge c_im(r^2-\delta r)-amr .
\]
Hence
\[
 b(h;\mathfrak n)-\sum_ib(u_i;\mathfrak n)\le m\Bigl(C\bigl(b-r^2+2\delta r\bigr)+|I|\,a\,r\Bigr).
\]
By Definition~\ref{bt:def:degfilt}, the first hypothesis reads $\deg h\le\sum_i\deg u_i+G+\log q\,\bigl(b(h;\mathfrak n)-\sum_ib(u_i;\mathfrak n)\bigr)$; insert the last inequality and $\log q\ge0$.
\end{proof}

\emph{The level inequality.} The objects above at $q$ are defined at every prime (Remark~\ref{bt:rem:anyprime}). The degree of a pencil at a point of $X_q$ is bounded by the following refinement of the slope inequality (Lemma~\ref{c0:L7:lem:slope}) by the terms at $q$.

\begin{lemma}[Level inequality at a prime]\label{sg:inp:level}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, and $C$ the pencil through the $z_v$ at the nodes $N_v$ (Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$). Let $q$ be a prime and $\mathfrak n\in X_q$ with $\lambda_q(\mathfrak n)=0$. Then, with $x=kR$,
\[
 \tilde\Phi_{\mathfrak n}\bigl(C(0)\bigr)\le\sum_{v=1}^k\tilde\Phi_{\mathfrak n}(z_v)+29\,x^2\log(2Hx) .
\]
\end{lemma}

\begin{proof}
Definition~\ref{bt:def:degfilt}, Lemma~\ref{bt:lem:bprops} and \eqref{bt:eq:ind} are used at the prime $q$; like the statements of Remark~\ref{bt:rem:anyprime}, they follow from (X1)--(X4) and from (G) of Proposition~\ref{bt:inp:building} at $q$.

We write $\operatorname{loc}=\operatorname{loc}_q$, $O=\operatorname{loc}(W_F)$, and for a finite set $\iota$ and $A\in\mathcal C_q([d])$ we put $A^\iota=\bigoplus_{i\in\iota}A\in\mathcal C_q(\iota\times[d])$ ((GZ) of Proposition~\ref{c0:prop:model}).

In $\mathcal D_q(\cdot)$, $\operatorname{rel}_q$ is nondecreasing in the first and nonincreasing in the second argument and satisfies the triangle inequality (proof of Proposition~\ref{bt:prop:chains}, which is valid for every index set); $\operatorname{rel}_q(qA,qB)=\operatorname{rel}_q(A,B)$ for $A,B\in\mathcal C_q(\cdot)$, as $\operatorname{sh}_1A=qA$ preserves $\operatorname{rel}_q$ (GZ); and $\operatorname{rel}_q(A^\iota,B^\iota)=|\iota|\operatorname{rel}_q(A,B)$ by Lemma~\ref{c0:L7:lem:loc}(3).

\emph{Step 0: truncated indices.} For a finite set $\iota$, $S\in\mathcal D_F(\iota)$ and $\varphi\ge0$ put
\[
 \begin{gathered}
 \beta_\varphi(S)=\varphi\,\lambda_F(S)-\frac1d\int_0^1\operatorname{rel}_q\bigl(q\operatorname{loc}(S),\mathfrak n_{r+\varphi}^\iota\bigr)\,dr,\\
 \Phi^\varphi(S)=\deg_FS+\log q\cdot\beta_\varphi(S)\qquad(S\in\mathrm{St}_F(\iota)).
 \end{gathered}
\]
The integrand is nondecreasing in $r$, as $\mathfrak n$ is decreasing. As $\operatorname{loc}(S)\subseteq\operatorname{loc}(W_F^\iota)=O^\iota$ ((RM2)) and $(o_q)_r=qO$ $(0<r\le1)$, it is at most $|\iota|\operatorname{rel}_q(qO,\mathfrak n_{r+\varphi})$, and by (S1)
\[
 \frac1d\int_0^1\operatorname{rel}_q(qO,\mathfrak n_{r+\varphi})\,dr=\operatorname{rel}(o_q,s_\varphi\mathfrak n)=\operatorname{rel}(s_{-\varphi}o_q,\mathfrak n)<\infty ,
\]
since $s_{-\varphi}o_q,\mathfrak n\in\mathfrak B^{\rm f}$ (Lemma~\ref{bt:lem:rules}). So $\beta_\varphi(S)\in\R$. For $\iota=\{1\}$ and $T\in\mathfrak L$, $(T_q)_r=q\operatorname{loc}(T)$ $(0<r\le1)$, so $\beta_\varphi(T)=\varphi\lambda(T)-\operatorname{rel}(T_q,s_\varphi\mathfrak n)=\varphi\lambda(T)-\operatorname{rel}(s_{-\varphi}T_q,\mathfrak n)$ by (S1), and by Definition~\ref{bt:def:bmod} and Proposition~\ref{bt:prop:building}
\begin{equation}\label{sg:eq:lvlim}
 \lim_{\varphi\to\infty}\Phi^\varphi(T)=\deg T+\log q\cdot b(T_q;\mathfrak n)=\Phi_{\mathfrak n}(T)\qquad(T\in\mathfrak L^{\rm st}).
\end{equation}
We prove, for $S\in\mathcal D_F(\iota)$, $S'\in\mathcal D_F(\iota')$, integer matrices $t\in\Z^{\kappa\times\iota}$ and $\varphi\ge0$:
\begin{enumerate}
\item[(a)] $\beta_\varphi(S\oplus S')=\beta_\varphi(S)+\beta_\varphi(S')$, and $\beta_\varphi(S)=0$ for $\iota=\varnothing$;
\item[(b)] if $st=1$ for an integer matrix $s$, then $\beta_\varphi(tS)\le\beta_\varphi(S)$;
\item[(c)] with $K=S\cap t^{-1}0$: $\beta_\varphi(S)\le\beta_\varphi(K)+\beta_\varphi(tS)+\delta^F_q(t,S)$.
\end{enumerate}
Fix $r\in(0,1)$, put $\rho=r+\varphi$, $N=\mathfrak n_\rho^\iota$, $N'=\mathfrak n_\rho^\kappa$ and $X=q\operatorname{loc}(S)$. As $\mathfrak n_\rho$ is a submodule of $W_q^{[d]}$, every integer matrix $u\in\Z^{\kappa'\times\kappa}$ satisfies $u^\flat\mathfrak n_\rho^\kappa\subseteq\mathfrak n_\rho^{\kappa'}$.

(a) $\operatorname{loc}(S\oplus S')=\operatorname{loc}(S)\oplus\operatorname{loc}(S')$ (RM2), $\mathfrak n_\rho^{\iota\sqcup\iota'}=\mathfrak n_\rho^\iota\oplus\mathfrak n_\rho^{\iota'}$, $\lambda_F$ and $\operatorname{rel}_q$ are additive on $\oplus$ (Lemmas~\ref{c0:lem:lambda}(5) and~\ref{c0:L7:lem:loc}(3)). For $\iota=\varnothing$ all terms vanish.

(b) $t^\flat$ is injective, so $\lambda_F(tS)=\lambda_F(S)-\lambda_F(S\cap t^{-1}0)=\lambda_F(S)$ (Lemma~\ref{c0:lem:lambda}(4)). If $t^\flat y\in N'$, then $y=s^\flat t^\flat y\in s^\flat N'\subseteq N$; so $(t^\flat)^{-1}N'\subseteq N$. By $t^\flat X\subseteq q\operatorname{loc}(tS)$ (RM2), (C5) and monotonicity,
\[
 \operatorname{rel}_q\bigl(q\operatorname{loc}(tS),N'\bigr)\ge\operatorname{rel}_q(t^\flat X,N')=\operatorname{rel}_q\bigl(t^\flat X+N',N'\bigr)=\operatorname{rel}_q\bigl(X,(t^\flat)^{-1}N'\bigr)\ge\operatorname{rel}_q(X,N).
\]
Integrate over $r$.

(c) Put $Y=q\operatorname{loc}(K)\subseteq X$ and $Z=X\cap N$. By (C4), (C5) with $t=1$, (C3) and $Y\cap Z=Y\cap N$,
\[
 \begin{gathered}
 \operatorname{rel}_q(X,N)=\operatorname{rel}_q(X,Z)=\operatorname{rel}_q(X,Z+Y)+\operatorname{rel}_q(Z+Y,Z),\\
 \operatorname{rel}_q(Z+Y,Z)=\operatorname{rel}_q(Y,Z)=\operatorname{rel}_q(Y,N).
 \end{gathered}
\]
By Lemma~\ref{c0:L7:lem:loc}(1), $t^\flat Z\subseteq N'$, monotonicity and the triangle inequality with (C5) for $t=1$,
\[
 \operatorname{rel}_q(X,Z+Y)\ge\operatorname{rel}_q\bigl(t^\flat X,t^\flat Z+t^\flat Y\bigr)\ge\operatorname{rel}_q\bigl(t^\flat X,N'+t^\flat Y\bigr)\ge\operatorname{rel}_q(t^\flat X,N')-\operatorname{rel}_q(t^\flat Y,N').
\]
As $t^\flat X=q\,t^\flat\operatorname{loc}(S)\subseteq q\operatorname{loc}(tS)$, the triangle inequality and the definition of $\delta^F_q$ give
\[
 \operatorname{rel}_q\bigl(q\operatorname{loc}(tS),N'\bigr)\le d\,\delta^F_q(t,S)+\operatorname{rel}_q(t^\flat X,N').
\]
Hence
\begin{equation}\label{sg:eq:lvexact}
 \operatorname{rel}_q(Y,N)+\operatorname{rel}_q\bigl(q\operatorname{loc}(tS),N'\bigr)\le\operatorname{rel}_q(X,N)+d\,\delta^F_q(t,S)+\operatorname{rel}_q(t^\flat Y,N').
\end{equation}
Now $t^\flat Y\subseteq q\operatorname{loc}(tK)=q\operatorname{loc}(0)$ with $0\in\mathcal D_F(\kappa)$, and $\operatorname{loc}(0)=L_0^\kappa$ with $L_0=\operatorname{loc}(0)\in\mathcal D_q([d])$ (RM2). By the scalar formula of (RM2), $\operatorname{rel}_q(L_0,qL_0)=0$, so $L_0\subseteq q^ML_0\subseteq q^MO$ for $M\ge1$ by (C2), and
\[
 \begin{aligned}
 \frac1d\int_0^1\operatorname{rel}_q(t^\flat Y,N')\,dr&\le|\kappa|\,\frac1d\int_0^1\operatorname{rel}_q\bigl(q^MO,\mathfrak n_{r+\varphi}\bigr)dr\\
 &=|\kappa|\operatorname{rel}(s_{M-1}o_q,s_\varphi\mathfrak n)=|\kappa|\operatorname{rel}(s_{M-1-\varphi}o_q,\mathfrak n),
 \end{aligned}
\]
which tends to $0$ as $M\to\infty$ by \eqref{bt:eq:tails}. So the last term of \eqref{sg:eq:lvexact} integrates to $0$. Finally $\lambda_F(S)=\lambda_F(K)+\lambda_F(tS)$ by Lemma~\ref{c0:lem:lambda}(1), (4) and (C5). Integrating \eqref{sg:eq:lvexact} over $r$ gives (c).

\emph{Step 1: one step.} Let $1\le e\le2x$, $\pi=\operatorname{ev}_0$ on $W_F^{[e]}$, $\iota_2=[e]\setminus\{0\}$, $j$ the inclusion of $W_F^{\iota_2}$ and $\sigma$ the relabelling $\iota_2\to[e-1]$, $i\mapsto i-1$. Then $W_e\cap\pi^{-1}0=j(W_e^{\iota_2})$ and $W_e^{\iota_2}=\sigma^{-1}W_{e-1}$ (Lemma~\ref{c0:L7:lem:pencil}(3)). By (c), and (b) for $j$ and $\sigma^{-1}$ (with left inverses the projection to $\iota_2$ and $\sigma$),
\[
 \beta_\varphi(W_e)\le\beta_\varphi(W_{e-1})+\beta_\varphi(\pi W_e)+\delta^F_q(\pi,W_e).
\]
Steps~1 and~2 of the proof of Lemma~\ref{c0:L7:lem:slope} use only (DF1)--(DF4) of Lemma~\ref{c0:L7:lem:degF} and Lemma~\ref{c0:L7:lem:pencil}, not the standing hypotheses of \S\ref{c0:sss:L7}. Add $\log q$ times this to the inequality of Step~1 of that proof, $\deg_FW_e+\delta_F(\pi,W_e)-e\log2\le\deg_FW_{e-1}+\deg_F(\pi W_e)$, and use $\log q\cdot\delta^F_q\le\delta_F$:
\[
 \Phi^\varphi(W_e)\le\Phi^\varphi(W_{e-1})+\Phi^\varphi\bigl(C(0)_{\ge x+1-e}\bigr)+e\log2 .
\]
Summing over $e$, with $\Phi^\varphi(W_0)=0$ by (DF1) and (a),
\begin{equation}\label{sg:eq:lvsum}
 \Phi^\varphi(W_{2x})\le\sum_{m=1-x}^{x}\Phi^\varphi\bigl(C(0)_{\ge m}\bigr)+x(2x+1)\log2 .
\end{equation}

\emph{Step 2: the lower bound for $\Phi^\varphi(W_{2x})$.} Let $e=2x$ and $\mu,t,\Lambda,S_0,M,g$ be as in Step~2 of the proof of Lemma~\ref{c0:L7:lem:slope}, and $\Gamma=S_0\cap M^{-1}0=g'W_e$ with $g'=\binom{1}{t}$, which has the left inverse $(1\ 0)$.

The square matrix $t$ is injective over $\Q$: if $c_j(P;N_v)=0$ for $j<2R$ and all $v$, then $\prod_v(X-N_v)^{2R}$ divides $P$, of degree $<e$, so $P=0$. Hence $MS_0\supseteq t^\flat W_F^{[e]}=W_F^\mu$. By (c), (b) for $g'$ and (a),
\[
 e\,\beta_\varphi(W_F)+\sum_{v=1}^k\sum_{j<2R}\beta_\varphi\bigl((z_v)_{\ge R-j}\bigr)=\beta_\varphi(S_0)\le\beta_\varphi(W_e)+2x\,\beta_\varphi(W_F)+\delta^F_q(M,S_0).
\]
As $M=\pi g$ for the projection $\pi$ to the last copy of $\mu$, and $g^\flat\operatorname{loc}(S_0)\subseteq\operatorname{loc}(gS_0)$, the triangle inequality and Lemma~\ref{c0:L7:lem:loc}(1) give
\[
 \begin{aligned}
 d\,\delta^F_q(M,S_0)&\le\operatorname{rel}_q\bigl(\operatorname{loc}(\pi gS_0),\pi^\flat\operatorname{loc}(gS_0)\bigr)+\operatorname{rel}_q\bigl(\pi^\flat\operatorname{loc}(gS_0),\pi^\flat g^\flat\operatorname{loc}(S_0)\bigr)\\
 &\le d\,\delta^F_q(\pi,gS_0)+d\,\delta^F_q(g,S_0).
 \end{aligned}
\]
The three items of Step~2 of the proof of Lemma~\ref{c0:L7:lem:slope}, with the terms $\delta_F(g,S_0)$ of (DF3) and $\delta_F(\pi,gS_0)$ of (DF4) kept (there they are dropped by $\delta_F\ge0$), give $\deg_FW_e\ge\deg_FS_0+\delta_F(g,S_0)+\delta_F(\pi,gS_0)-C_2$ with $C_2=8x^2\log(2H)+14x\log2+2x\log(2x+2)$, and $\deg_FS_0=\sum_{v,j}\deg_F(z_v)_{\ge R-j}$. With $\log q\cdot\delta^F_q\le\delta_F$ and $e=2x$,
\begin{equation}\label{sg:eq:lvlow}
 \sum_{v=1}^k\sum_{m=1-R}^R\Phi^\varphi\bigl((z_v)_{\ge m}\bigr)\le\Phi^\varphi(W_{2x})+C_2 .
\end{equation}

\emph{Step 3: the limit.} By \eqref{sg:eq:lvsum}, \eqref{sg:eq:lvlow} and Step~3 of the proof of Lemma~\ref{c0:L7:lem:slope}, $C_2+x(2x+1)\log2\le29x^2\log(2Hx)$, and
\[
 \sum_{v=1}^k\sum_{m=1-R}^R\Phi^\varphi\bigl((z_v)_{\ge m}\bigr)\le\sum_{m=1-x}^{x}\Phi^\varphi\bigl(C(0)_{\ge m}\bigr)+29x^2\log(2Hx)\qquad(\varphi\ge0).
\]
All steps lie in $\mathfrak L^{\rm st}$; let $\varphi\to\infty$ by \eqref{sg:eq:lvlim}. For an $R'$-bounded $y\in\mathfrak F^{\rm st}$ with integer steps, $\Phi_{\mathfrak n}(\mathcal V)=\log q\cdot\lambda_q(\mathfrak n)=0$ and $\Phi_{\mathfrak n}(0)=0$ ((X1), \eqref{bt:eq:degnorm}), so \eqref{bt:eq:ind} gives
\[
 \tilde\Phi_{\mathfrak n}(y)=-\sum_{m=1-R'}^{R'}\Phi_{\mathfrak n}(y_{\ge m}).
\]
Apply this to $z_v$ $(R'=R)$ and to $C(0)$ $(R'=x$, Lemma~\ref{c0:L7:lem:pencil}(2)$)$.
\end{proof}

\emph{Standing notation.} In the rest of this subsection we assume (H$_{\rm sg}$) (before Lemma~\ref{sg:lem:red}), put $K=U^{13}$ and $N_v=-v$ $(1\le v\le K)$, and for $w\in\OO_F^{\Sigma\times A}$, covectors $x_{\rm t}\ne x_{\rm b}$ and $s\in\OO_F$ we write $T_sw$ for $w$ with the covector $x_{\rm t}$ replaced by $w_{x_{\rm t}}+s\,w_{x_{\rm b}}$ (the matrix of \S\ref{rp:sss:matrices} for $B=\{\ast\}$, $\operatorname{top}\ast=x_{\rm t}$, $\operatorname{bot}\ast=x_{\rm b}$, a separated pair).

For $u\in\OO_F$, $\operatorname{diag}_x(u)w$ is $w$ with the covector $x$ multiplied by $u$. We use, besides \eqref{sg:eq:U}--\eqref{sg:eq:num},
\begin{equation}\label{sg:eq:swnum}
 \begin{gathered}
 \lambda^3t^3\le J^{1/100},\qquad \log(4U^{35}\lambda)\le t,\qquad (1+\log d)^2\le U_0\le U,\\
 2K<\lambda^3\le P,\qquad \log P\le11\log J\le11t\qquad(P\in\mathcal P).
 \end{gathered}
\end{equation}
Indeed, by Lemma~\ref{ea:lem:params}, $\lambda\le2t^{\lambda_n}$ and $J=t^{530\lambda_n}$, so $\lambda^3t^3\le8t^{3\lambda_n+3}\le t^{4\lambda_n}\le J^{1/100}$; $\lambda\le2J^{1/530}\le2e^{t/530}$ and $U\le t$ give $\log(4U^{35}\lambda)\le\log8+35\log t+t/530\le t$; $2K\le U^{14}\le t\le\lambda$, $P\ge\lambda^3$ and $\log P\le\Lambda=11\log J$ (Lemma~\ref{ea:lem:params}) with $J\le e^t$ \eqref{sg:eq:num}; and $U_0=8\lceil1+\log d\rceil^2\le U$ (Lemma~\ref{sg:lem:U}, \eqref{sg:eq:U}). With $\rho_1\le2U^9\lambda$, $J_1\le UJ$, $U^{60}\le t$ and $10^6\le Q^{100}\le U$, \eqref{sg:eq:swnum} gives
\begin{equation}\label{sg:eq:swJ}
 10^6U^{84}\lambda^3J_1\le J^2,\qquad K\rho_1\le2U^{22}\lambda,\qquad \kappa\le\tfrac38\lambda^2 .
\end{equation}
For $P\in\mathcal P$ and an integer $u\ne0$, $\tau(u)=u\cdot1\in\W^\times$ if and only if $P\nmid u$; in particular $\tau(u)\in\W^\times$ if all prime factors of $u$ are at most $K$.

\begin{lemma}[Shear families]\label{sg:lem:shearfam}
Let $Z$ be a uniform family of sizes $z\in\R^A$, $z\ge0$, $B_x=\lfloor e^{z_x}\rfloor$ and $V_x=\{-B_x,\dots,B_x\}$. Let $A=A_1\sqcup A_2$, $u\ge0$ and $c_{l,b}\in\Z$ $(l\in A_1,\ b\in A_2)$ with $|c_{l,b}|\,e^{z_b}\le e^{z_l-u}$. Let
\[
 \phi(v)_l=v_l+\sum_{b\in A_2}c_{l,b}v_b\ \ (l\in A_1),\qquad \phi(v)_b=v_b\ \ (b\in A_2)\qquad(v\in\Z^A).
\]
Then $\phi:\Z^A\to\Z^A$ is an additive bijection, and there is $g\in\mathcal G$ with
\[
 \Pr(g\cdot Z\ne\phi(Z))\le|A_1||A_2|\,e^{-u}.
\]
\end{lemma}

\begin{proof}
$\phi$ is additive, with inverse given by $-c$, as the coordinates $b\in A_2$ are unchanged. On $V=\prod_xV_x$ let $\phi'(v)_l$ be the representative in $V_l$ of $\phi(v)_l$ modulo $2B_l+1$ and $\phi'(v)_b=v_b$; for the same reason $\phi'$ is a bijection of $V$. The construction in the proof of Lemma~\ref{c0:lem:shear}, with $\phi'$ in place of the map $\phi$ there, gives $g\in\mathcal G$ with $g\cdot Z=\phi'(Z)$.

Now $\phi'(Z)_l\ne\phi(Z)_l$ only if $Z_l+X_l\notin V_l$, $X_l=\sum_bc_{l,b}Z_b$. $X_l$ is independent of $Z_l$,
\[
 |X_l|\le\sum_b|c_{l,b}|e^{z_b}\le|A_2|e^{z_l-u},
\]
and $Z_l$ is uniform on $2B_l+1\ge e^{z_l}$ consecutive integers; so $\Pr(Z_l+X_l\notin V_l)\le|A_2|e^{-u}$. Sum over $l\in A_1$.
\end{proof}

\begin{lemma}[Gram relations]\label{sg:lem:gramR}
Let $Z$ be a uniform family of sizes $z\in\R^A$ with $|A|\le2N_1$ and $z_\alpha\ge t^2$ $(\alpha\in A)$, $w\in\OO_F^{\Sigma\times A}$, $a,a'\ge0$ weight vectors, $R\in\N$, $D\ge0$, and $y,y'\in\mathfrak F$ $(R,D)$-bounded with
\[
 \begin{gathered}
 \operatorname{Rl}(Z,w,a;\,y,e,p;\,m),\qquad \operatorname{Rl}(Z,w,a';\,y',e',p';\,m'),\\
 p,p'\ge\pi,\qquad 64R(D+4R)+m+m'\le Q^{60}\mu .
 \end{gathered}
\]
Then
\[
 \begin{gathered}
 \bigl|\operatorname{dist}(y,y')-|a-a'|_G\bigr|\le e+e'+\tfrac12,\qquad \bigl|\|\bar y\|-|a|_G\bigr|\le e,\\
 \bigl|\langle\bar y,\bar y'\rangle-\langle a,a'\rangle_G\bigr|\le e|a'|_G+e'(|a|_G+e)+\tfrac18 .
 \end{gathered}
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{bt:lem:distP} with $\varepsilon=\frac18$, $\operatorname{dist}(y,y')^2\le\operatorname{dist}(y_P,y'_P)^2+\frac14$ holds on $\mathcal S$ outside $16(2R\cdot2D+16R^2)=64R(D+4R)$. As $|\mathcal S|_d>Q^{60}\mu$ (Lemma~\ref{ea:lem:params}), Lemma~\ref{lem:pairs}(1) gives a pair $(P,\tau)$ outside this set and the exceptional sets of the two realizations, and Lemma~\ref{sg:lem:red}(1) a reduction $E$ of $Z$ with closeness $\pi\le\min(p,p')$.

With $M=\tau(w)$ (nondegenerate), $u=\xi_P(E,M,a)$ and $u'=\xi_P(E,M,a')$, $\operatorname{dist}(y_P,u)\le e$ and $\operatorname{dist}(y'_P,u')\le e'$. The rest of the proof of Lemma~\ref{bt:lem:gram} applies verbatim.
\end{proof}

\begin{lemma}[Realization of the pencil]\label{sg:lem:pencilR}
Let $Z$ be indexed by $A$, $w\in\OO_F^{\Sigma\times A}$, $x_{\rm t}\ne x_{\rm b}$ in $\Sigma$, $o$ an order on $\Sigma$ with $o(x_{\rm t})=o(x_{\rm b})+1$ and $\sum_xo(x)\le U$, $e,p,m\ge0$, $0\le D_y\le U\lambda^2J_1$, and $y_1,\dots,y_K\in\mathfrak F$ $(\rho_1,D_y)$-bounded such that on $\mathcal S$ outside $m$, every $y_v$ is realized at $(P,\tau)$ by $(Z,T_{N_v}w,\delta_o)$ with error $e$ and closeness $p$.

Let $C$ be the pencil through the $y_v$ at the nodes $N_v$, with $R=\rho_1$ and $H=K$. Then for every integer $s\ge0$ with $\log(s+K)\le3J_1$:
\begin{enumerate}
\item $C(s)$ is $\bigl(K\rho_1,\sum_v\deg y_v+464U^{44}\lambda^2J_1\bigr)$-bounded, and $C(0)$ is $\bigl(K\rho_1,\sum_v\deg y_v+h_1\bigr)$-bounded;
\item $\operatorname{Rl}\bigl(Z,T_sw,K\delta_o;\ C(s),\ K(e+\tfrac18\epsilon_1),\ p;\ m+J^2\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $s\notin\{N_v\}$, Lemma~\ref{c0:lem:pencildeg} shows that $C(s)\in\mathfrak F^{\rm st}$ is $K\rho_1$-bounded with integer steps and
\[
 \deg C(s)-\sum_v\deg y_v\le29(K\rho_1)^2\bigl(\log(2K\rho_1)+\log(K+s)\bigr)\le116U^{44}\lambda^2(t+3J_1)\le464U^{44}\lambda^2J_1,
\]
by \eqref{sg:eq:swnum}, \eqref{sg:eq:swJ} and $t\le J_1$. For $s=0$ the left side is at most $116U^{44}\lambda^2\log(2K^2\rho_1)\le116U^{44}\lambda^2t\le\lambda^2J_1/U^3=h_1$, as $116U^{47}t\le J$.

(2) \emph{Exceptional sets.} Put $\varepsilon'=\epsilon_1^2/(1024K\rho_1)$. By (P2) of Proposition~\ref{c0:inp:pencil} and Lemma~\ref{lem:pairs}(2), $f_s\le\varepsilon'$ holds on $\mathcal S$ outside $2X_s/\varepsilon'$, where, with $h_\infty(s)\le\log(s+K)\le3J_1$, $\deg y_v\le D_y$ and \eqref{sg:eq:swnum},
\[
 \begin{aligned}
 X_s&\le KD_y+2000(K\rho_1)^2\log(2K^2\rho_1)+4(K\rho_1)^2\cdot3J_1+18K\rho_1U\\
 &\le U^{14}\lambda^2J_1+8000U^{44}\lambda^2t+48U^{44}\lambda^2J_1+36U^{23}\lambda\le60U^{44}\lambda^2J_1 .
 \end{aligned}
\]
So $2X_s/\varepsilon'=2048K\rho_1X_s/\epsilon_1^2\le2048\cdot2U^{22}\lambda\cdot60U^{44}\lambda^2J_1\cdot U^{10}\lambda^{-2}\le\frac12J^2$ by \eqref{sg:eq:swJ}. For $1\le v\le K$, $s+v$ is a nonzero integer with $\nu(s+v)\le\log(s+K)\le3J_1$, so by Lemma~\ref{lem:pairs}(3) $\tau(s)-N_v=\tau(s+v)\in\W^\times$ outside $6J_1$, in total outside $6KJ_1\le\frac12J^2$. By \eqref{sg:eq:swnum}, $P>2K=2H$ and the $N_v$ are distinct modulo $P$.

\emph{At a pair.} Let $(P,\tau)\in\mathcal S$ be outside $m+J^2$, so that all $y_v$ are realized as assumed, $f_s(P,\tau)\le\varepsilon'$ and $\tau(s)-N_v\in\W^\times$. Put $M=\tau(w)$, $M_u=T_uM$ $(u\in\W)$, $a=\delta_o$. The $M_{N_v}$ are nondegenerate, hence so are $M$ and $M_{\tau(s)}=\tau(T_sw)$ (Lemma~\ref{rp:lem:nondeg}(1)). Let $E$ be a reduction of $Z$ with closeness $p$, and
\[
 u_v=\xi_P(E,M_{N_v},a),\qquad Y_s=\xi_P(E,M_{\tau(s)},a),\qquad h=\mathcal I\bigl(\bar N,(u_v)_v;\overline{\tau(s)}\bigr).
\]
By (R2), $\|\xi_P(E,M',a)\|^2=|a|_G^2=:r^2$ for nondegenerate $M'$. For $a_{x}^{\ge l}=[o(x)\ge l+1]$ and $o(x_{\rm t})=o(x_{\rm b})+1$,
\[
 a_{x_{\rm b}}^{\ge l}\le a_{x_{\rm t}}^{\ge l}\le a_{x_{\rm b}}^{\ge l}+1,\qquad a_{x_{\rm t}}^{\ge l+1}=a_{x_{\rm b}}^{\ge l},\qquad c_\kappa(a_{x_{\rm t}})-c_\kappa(a_{x_{\rm b}})=\kappa\bigl(o(x_{\rm t})-o(x_{\rm b})\bigr)=\kappa ,
\]
so $a_{x_{\rm t}}\bowtie a_{x_{\rm b}}$, and (R4) with $B=\{\ast\}$, $\operatorname{top}\ast=x_{\rm t}$, $\operatorname{bot}\ast=x_{\rm b}$ and the points $u_v$ gives $Kr^2-\kappa\le\langle h,Y_s\rangle$. By (I1) of Proposition~\ref{rp:prop:interp}, $\mathcal I(\bar N,0;\overline{\tau(s)})=0\boxplus0=0$ ($K\ge2$), so (I2) gives $\|h\|=\operatorname{dist}(h,\mathcal I(\bar N,0;\overline{\tau(s)}))\le\sum_v\operatorname{dist}(u_v,0)=\sum_v\|u_v\|=Kr$, and by Lemma~\ref{rp:lem:inner}(1)
\[
 \operatorname{dist}(h,K\cdot Y_s)^2=\|h\|^2+K^2r^2-2K\langle h,Y_s\rangle\le2K\kappa\le U^{14}\lambda^2,\qquad \operatorname{dist}(h,K\cdot Y_s)\le U^7\lambda\le\tfrac1{16}K\epsilon_1 .
\]
Put $h_y=\mathcal I(\bar N,((y_v)_P)_v;\overline{\tau(s)})$. By (I2) and (P2),
\[
 \operatorname{dist}(h_y,h)\le\sum_v\operatorname{dist}\bigl((y_v)_P,u_v\bigr)\le Ke,\qquad \operatorname{dist}\bigl(C(s)_P,h_y\bigr)\le\sqrt{4K\rho_1\varepsilon'}=\tfrac1{16}\epsilon_1 ;
\]
and $K\cdot Y_s=\xi_P(E,\tau(T_sw),K\delta_o)$ by (R2). Hence
\[
 \operatorname{dist}\bigl(C(s)_P,\xi_P(E,\tau(T_sw),K\delta_o)\bigr)\le Ke+\tfrac1{16}K\epsilon_1+\tfrac1{16}\epsilon_1\le K\bigl(e+\tfrac18\epsilon_1\bigr).\qedhere
\]
\end{proof}

\begin{lemma}[Twist at a prime]\label{sg:lem:twist}
Let $Z$ be a uniform family of sizes $z\in\R^A$ with $|A|\le2N_1$ and $z_\alpha\ge t^2$, $w\in\OO_F^{\Sigma\times A}$, $\alpha\ne\gamma$ in $\Sigma$, $T_Nw$ as above with $(x_{\rm t},x_{\rm b})=(\alpha,\gamma)$, $o$ an order on $\Sigma$ with $o(\alpha)=o(\gamma)+1$ and $\sum_xo(x)\le U$, and $0\le Y\le2J_1$. Let $y$ be $(\rho_1,D_y)$-bounded, $0\le D_y\le U\lambda^2J_1$, with $\operatorname{Rl}(Z,w,\delta_o;\,y,e,p;\,m_y)$, $e\le U\epsilon_1$, $p\ge2\pi$, $m_y\le J^6$.

For $N\in\Z$ with $|N|\le e^Y$ let $g(N)\in\mathcal G$ and $\phi_N:\Z^A\to\Z^A$ additive and surjective, with $T_Nw$ the transport of $w$ by $\phi_N$ and $\Pr(g(N)\cdot Z\ne\phi_N(Z))\le\pi$. Let $t_0\ne0$ be an integer without prime factors $>K$ with $K|t_0|\le e^Y$.

Then there is $g_{t_0}\ge0$ on primes with $\sum_{P\in T}g_{t_0}(P)\log P\le2U^{14}\lambda^2J_1$ for every finite set $T$ of primes, such that for every prime $q$ with $g_{t_0}(q)\le U^{-15}/3072$ and every integer $m'\ge1$ with $|t_0|q^{m'}\le e^Y$, at $q$,
\[
 \operatorname{dist}\Bigl(\nu\bigl(m'\bar y\bigr),\nu\bigl(m'\,\overline{g(t_0q^{m'})\cdot y}\bigr)\Bigr)\le5m'U\epsilon_1 .
\]
\end{lemma}

\begin{proof}
\emph{Nodes.} Let $w_{t_0}=\operatorname{diag}_\gamma(t_0)w$. For $N\in\Z$, $T_Nw_{t_0}=\operatorname{diag}_\gamma(t_0)\,T_{t_0N}w$: both have the covectors $w_\alpha+Nt_0w_\gamma$ at $\alpha$, $t_0w_\gamma$ at $\gamma$ and $w_x$ elsewhere. Let $(P,\tau)$ be a pair at which $y$ is realized by $(Z,w,\delta_o)$ with error $e$ and closeness $p$, and $|t_0N|\le e^Y$.

By Lemma~\ref{rp:lem:calcP}(4) with $\phi_{t_0N}$, $g(t_0N)\cdot y$ is realized by $(Z,T_{t_0N}w,\delta_o)$ with error $e$ and closeness $p-\pi$. As $\tau(t_0)\in\W^\times$, the zeroth components of $\tau(T_Nw_{t_0})$ are those of $\tau(T_{t_0N}w)$ with one covector multiplied by a nonzero residue, and by \eqref{eq:Runit} $\xi_P(E,\tau(T_Nw_{t_0}),a)=\xi_P(E,\tau(T_{t_0N}w),a)$ for all $E$, $a$. So
\begin{equation}\label{sg:eq:twnode}
 g(t_0N)\cdot y\ \text{is realized at $(P,\tau)$ by }(Z,T_Nw_{t_0},\delta_o)\ \text{with error $e$ and closeness $p-\pi$}.
\end{equation}
For $N=N_v$, $|t_0N_v|\le K|t_0|\le e^Y$. The filtrations $y_v=g(t_0N_v)\cdot y$ are $(\rho_1,D_y)$-bounded with integer steps in $\mathfrak F^{\rm st}$ and $\deg y_v=\deg y$ (Lemma~\ref{c0:lem:cls}(1)). Let $C$ be the pencil through the $y_v$ at the nodes $N_v$ ($R=\rho_1$, $H=K$).

\emph{Values at $0$ and at $q^{m'}$.} Let $s\in\{0,q^{m'}\}$; then $\log(s+K)\le Y+1\le3J_1$. Lemma~\ref{sg:lem:pencilR} for $w_{t_0}$, $(x_{\rm t},x_{\rm b})=(\alpha,\gamma)$, the error $e$, the closeness $p-\pi$ and $m_y$ gives $\operatorname{Rl}(Z,T_sw_{t_0},K\delta_o;C(s),K(e+\frac18\epsilon_1),p-\pi;m_y+J^2)$, and $C(s)$ is $(K\rho_1,D_C)$-bounded, $D_C=KD_y+464U^{44}\lambda^2J_1\le465U^{44}\lambda^2J_1$.

As in \eqref{sg:eq:twnode}, $\operatorname{Rl}(Z,T_{t_0s}w,K\delta_o;C(s),K(e+\frac18\epsilon_1),p-\pi;m_y+J^2)$. Put $x_0=K\cdot y$ and $x_s=K\cdot(g(t_0s)\cdot y)$ for $s=q^{m'}$. By Lemma~\ref{rp:lem:calcP}(2) and \eqref{sg:eq:twnode} (with $T_0w=w$ for $s=0$), $\operatorname{Rl}(Z,T_{t_0s}w,K\delta_o;x_s,Ke,p-\pi;m_y)$, and $x_s$ is $(K\rho_1,KD_y)$-bounded (Lemma~\ref{c0:lem:cls}(1)).

By \eqref{sg:eq:swJ}, $64K\rho_1(D_C+4K\rho_1)+2m_y+J^2\le10^5U^{66}\lambda^3J_1+3J^6\le Q^{60}\mu$, so Lemma~\ref{sg:lem:gramR} with equal weights gives
\[
 \operatorname{dist}(C(s),x_s)\le K\bigl(2e+\tfrac18\epsilon_1\bigr)+\tfrac12 .
\]
By (N) of Proposition~\ref{bt:prop:nu} at $q$, $\nu$ is $1$-Lipschitz; with $\overline{\vartheta\cdot x}=\vartheta\cdot\bar x$, $\operatorname{dist}(\vartheta\cdot\bar x,\vartheta\cdot\bar x')\le\vartheta\operatorname{dist}(x,x')$ $(\vartheta\ge0)$ and $K^{-1}\cdot x_s=g(t_0s)\cdot y$ ($K^{-1}\cdot x_0=y$),
\[
 \operatorname{dist}\Bigl(\nu\bigl(m'K^{-1}\cdot\overline{C(s)}\bigr),\nu\bigl(m'K^{-1}\cdot\bar x_s\bigr)\Bigr)\le m'\Bigl(2e+\tfrac18\epsilon_1+\tfrac1{2K}\Bigr)\le m'\bigl(2e+\tfrac14\epsilon_1\bigr).
\]
\emph{The prime.} Let $g_{t_0}$ be the function $g$ of (P3) (Proposition~\ref{c0:P3:prop}) for $C$; it does not depend on $q$ or $m'$, and $\sum_{P\in T}g_{t_0}(P)\log P\le X_C\le KD_y+2000(K\rho_1)^2\log(2K^2\rho_1)\le U^{14}\lambda^2J_1+8000U^{44}\lambda^2t\le2U^{14}\lambda^2J_1$. If $g_{t_0}(q)\le U^{-15}/3072$, then, with $\rho_1(2\rho_1+1)\le3\rho_1^2\le12U^{18}\lambda^2$,
\[
 2m'\sqrt{\frac{\rho_1(2\rho_1+1)\,g_{t_0}(q)}K}\le2m'\lambda\sqrt{\frac{12U^{18}}{3072\,U^{28}}}=\frac{m'\lambda}{8U^5}=\frac18m'\epsilon_1 .
\]
By the triangle inequality and $e\le U\epsilon_1$, the distance of the assertion is at most $m'(4e+\frac12\epsilon_1+\frac18\epsilon_1)\le m'(4U+1)\epsilon_1\le5m'U\epsilon_1$.
\end{proof}

\subsection{Proof of Lemma~\ref{sg:inp:swap}}\label{sg:sss:swapproof}
We assemble the proof of Lemma~\ref{sg:inp:swap} from Lemmas~\ref{sg:lem:xchP}--\ref{sg:lem:twist}, Lemma~\ref{c0:lem:cross} and the finishing Lemma~\ref{sg:lem:finish}.

\begin{proof}[Proof of Lemma~\ref{sg:inp:swap}]
\emph{Step 0: notation.} Put $\Sigma=\Sigma_1\sqcup\Sigma_2$, $A=A_1\sqcup A_2$, $\alpha=x_1$, $\gamma=x_2$, $o''=o\circ s_{\alpha\gamma}$, $S=\sum_xo(x)$. Admissibility of $(z,o,D,c-5)$ gives
\[
 |A|+1\le N_1,\qquad z\ge t^2,\qquad 1\le o(\alpha)\le S\le U,\qquad 4|D|\le UJ_1,\qquad c+5\le U.
\]
As $G_\kappa((x,j),(x',j'))=[x=x'](\min(j,j')+1)\kappa$ and $o''$ differs from $o$ only by $o''(\alpha)=o(\gamma)=o(\alpha)-1$, $o''(\gamma)=o(\alpha)$,
\begin{equation}\label{sg:eq:swgram}
 \begin{gathered}
 |\delta_o|_G^2=|\delta_{o''}|_G^2=\kappa S=:r_G^2,\qquad \tfrac12\lambda\le r_G\le U^{1/2}\lambda,\\
 \langle\delta_o,\delta_{o''}\rangle_G=\kappa\sum_x\min\bigl(o(x),o''(x)\bigr)=\kappa(S-1).
 \end{gathered}
\end{equation}
Let $Z$ be a uniform family of sizes $z$ and $D_{\rm r}=\kappa D+c(h_1+h_2)$. Let $y$ be $(\rho_1,D_{\rm r})$-bounded with $\operatorname{Rl}(Z,w,\delta_o;y,c\epsilon_1,100\pi;c\mu_1)$. Then $0\le\deg y\le D_{\rm r}$ by \eqref{c0:eq:degneg}, and
\[
 D_{\rm r}\le\frac3{32}U\lambda^2J_1+2\lambda^2J_1\le U\lambda^2J_1.
\]
We write $T_Nw$ for $(x_{\rm t},x_{\rm b})=(\alpha,\gamma)$ and $T'_sw$ for $(x_{\rm t},x_{\rm b})=(\gamma,\alpha)$.

\emph{Step 1: shears.} For $N\in\Z$ with $|N|\le e^Y$ and $b\in A_2$ let $F^{N,b}\in\Z^{A_1}$ be as in the hypothesis, and $\phi_N(v)_l=v_l+\sum_bF^{N,b}_lv_b$ $(l\in A_1)$, $\phi_N(v)_b=v_b$ $(b\in A_2)$. For $x\in\Sigma_1$ and $v\in\Z^A$,
\[
 \sum_{l\in A_1}w^1_{x,l}\phi_N(v)_l=\sum_{l\in A_1}w^1_{x,l}v_l+\sum_{b\in A_2}v_b\sum_{l\in A_1}w^1_{x,l}F^{N,b}_l=\sum_{l\in A_1}w^1_{x,l}v_l+[x=\alpha]\,N\sum_{b\in A_2}w^2_{\gamma,b}v_b ,
\]
and the covectors $x\in\Sigma_2$ involve only the unchanged coordinates $A_2$; so the transport of $w$ by $\phi_N$ is $T_Nw$. Since $|F^{N,b}_l|e^{z_b}\le e^{z_l-2t^2}$, Lemma~\ref{sg:lem:shearfam} with $u=2t^2$ gives $g(N)\in\mathcal G$ with
\[
 \Pr(g(N)\cdot Z\ne\phi_N(Z))\le N_1^2e^{-2t^2}\le e^{2t-2t^2}\le\pi,
\]
as $N_1\le e^t$ and $t\ge400$.

\emph{Step 2: exchange at pairs.} Let $t_v=-K!/v\in\Z$ $(1\le v\le K)$, so $t_vN_v=K!$ and $|t_v|\le K!$. Let $Q'\ge1$ be an integer with $K!Q'\le e^Y$, $u=K!Q'$ and $w^{Q'}=\operatorname{diag}_\gamma(u)w$. Let $(P,\tau)$ be a pair at which $y$ is realized as above and $P\nmid Q'$. Then $P\nmid u$, as the prime factors of $K!$ are at most $K<P$ \eqref{sg:eq:swnum}, so $\tau(u)=u\cdot1\in\W^\times$.

By Lemma~\ref{rp:lem:calcP}(4) and Step 1, $g(t_vQ')\cdot y$ is realized by $(Z,T_{t_vQ'}w,\delta_o)$ with error $c\epsilon_1$ and closeness $99\pi$. Lemma~\ref{sg:lem:xchP} with $M=\tau(w)$, $N=t_vQ'$, $v=N_v$, $u=K!Q'=t_vQ'\cdot N_v$ and $o(\gamma)\le o(\alpha)$, for which $M'=\tau(T_{t_vQ'}w)$ and $M''=\tau(T'_{N_v}w^{Q'})$, shows:
\begin{equation}\label{sg:eq:swnode}
 g(t_vQ')\cdot y\ \text{is realized at $(P,\tau)$ by }(Z,T'_{N_v}w^{Q'},\delta_{o''})\ \text{with error $c\epsilon_1$, closeness $99\pi$}\ \ (v\le K).
\end{equation}
By Lemma~\ref{lem:pairs}(4), this holds on $\mathcal S$ outside $c\mu_1+1$ for $Q'$ a power of a prime, and outside $c\mu_1$ for $Q'=1$.

\emph{Step 3: the pencils.} For $Q'$ as in Step 2 let $C^{Q'}$ be the pencil through the $(\rho_1,D_{\rm r})$-bounded filtrations $g(t_vQ')\cdot y$ (Lemma~\ref{c0:lem:cls}(1)) at the nodes $N_v$. Lemma~\ref{sg:lem:pencilR} with $w^{Q'}$, $(x_{\rm t},x_{\rm b})=(\gamma,\alpha)$, the order $o''$ ($o''(\gamma)=o''(\alpha)+1$, $\sum_xo''(x)=S\le U$), $e=c\epsilon_1$, $p=99\pi$ and $s=0$ ($T'_0w^{Q'}=w^{Q'}$) shows that $C^{Q'}(0)$ is $(K\rho_1,K\deg y+h_1)$-bounded and realized by $(Z,w^{Q'},K\delta_{o''})$ with error $K(c+\frac18)\epsilon_1$ and closeness $99\pi$ on $\mathcal S$ outside $m_3=c\mu_1+1+J^2$.

At these pairs $P\nmid Q'$, and $\tau(w^{Q'})=\operatorname{diag}_\gamma(\tau(u))\tau(w)$ with $\tau(u)\in\W^\times$; by \eqref{eq:Runit},
\begin{equation}\label{sg:eq:swpencil}
 \operatorname{Rl}\bigl(Z,w,K\delta_{o''};\ C^{Q'}(0),\ K(c+\tfrac18)\epsilon_1,\ 99\pi;\ m_3\bigr).
\end{equation}
For $Q'=1$, Lemma~\ref{sg:lem:finish} with $\vartheta=K$, $a=\delta_{o''}$ ($|a|_1\le S\le U$), $R=K\rho_1$, $D=D_{\rm r}+h_1/K$, $e=(c+\frac18)\epsilon_1$, $p=99\pi$, $Z'=Z$, $\phi=\mathrm{id}$, $g=1$, $p'=0$ gives a $(\rho_1,D_{\rm r}+h_1/K)$-bounded, hence, as $h_1/K\le h_1$, $(\rho_1,D_{\rm r}+h_1)$-bounded $y'$ with
\[
 \operatorname{Rl}\bigl(Z,w,\delta_{o''};\ y',\ (c+\tfrac58)\epsilon_1,\ 99\pi;\ m_3\bigr).
\]
\emph{Step 4: Gram relations for $y,y'$.} $c\epsilon_1\le(c+\frac58)\epsilon_1\le U\epsilon_1=\lambda/U^4$. Lemma~\ref{sg:lem:gramR} ($R=\rho_1$, $D=2U\lambda^2J_1\ge D_{\rm r}+h_1$, $c\mu_1+m_3\le3UJ^{11/2}$) with \eqref{sg:eq:swgram} gives
\begin{equation}\label{sg:eq:swyy}
 \bigl|\|\bar y\|-r_G\bigr|\le U\epsilon_1,\qquad \|\bar y'\|\le r_G+U\epsilon_1,\qquad \langle\bar y,\bar y'\rangle\le\kappa(S-1)+2U\epsilon_1r_G+U^2\epsilon_1^2+\tfrac18 .
\end{equation}

\emph{Step 5: the prime $q$.} Let $g_{t_v}$ $(1\le v\le K)$ be the functions of Lemma~\ref{sg:lem:twist} for $Z,w,\alpha,\gamma,o,Y,y$, $e=c\epsilon_1$, $p=100\pi$, $m_y=c\mu_1$, the shears of Step 1 and $t_0=t_v$; here $t_v\mid K!$ has no prime factor $>K$ and $K|t_v|\le K\cdot K!\le e^{U^{14}}\le e^Y$. Consider the conditions on $(P,\tau)\in\mathcal S$:
\begin{enumerate}
\item[(q1)] $B_P(U^6\cdot y,y')\le1$;
\item[(q2)] $g_{t_v}(P)\le U^{-15}/3072$ for $1\le v\le K$.
\end{enumerate}
$U^6\cdot y$ is $(U^6\rho_1,U^6D_{\rm r})$-bounded with integer steps (Lemma~\ref{c0:lem:cls}(1)) and $y'$ is $U^6\rho_1$-bounded with integer steps. As in (b) of the proof of Lemma~\ref{c0:lem:prime}, with $R=U^6\rho_1\le2U^{15}\lambda$, $\sum_{P\in T}\log P\cdot B_P(U^6\cdot y,y')\le U^6D_{\rm r}+D_{\rm r}+h_1+8R(4R+1)\le3U^7\lambda^2J_1$ for every finite set $T$ of primes; by Lemma~\ref{lem:embeddings}(1) there are at most $d$ pairs over each prime, so Lemma~\ref{lem:pairs}(2) with $\varepsilon=1$ gives (q1) outside $6U^7\lambda^2J_1\le J^2$.

By Lemma~\ref{lem:pairs}(2) with $f(P,\tau)=g_{t_v}(P)$, (q2) holds outside $K\cdot2\cdot2U^{14}\lambda^2J_1\cdot3072\,U^{15}\le J^2$. As $2J^2<|\mathcal S|_d$, take a pair $(P,\tau)$ satisfying (q1), (q2), and put $q=P$. By \eqref{sg:eq:swnum}, $q>2K$ and $\log q\le11t$. As $\log K!\le K\log K\le U^{14}$,
\[
 \log(K!\,q)\le U^{14}+11t\le U^{15}t^2\le Y .
\]
Let $m\ge1$ be the largest integer with $K!\,q^m\le e^Y$. Then $K!\,q^{m+1}>e^Y$, and
\begin{equation}\label{sg:eq:swm}
 Y-12t\le Y-\log K!-\log q<m\log q\le Y\le2J_1 .
\end{equation}

\emph{Step 6: the Busemann bound and the twists at $q$.} Put $\mathfrak n=\nu(m\bar y)\in X_q$. The proof of Lemma~\ref{c0:lem:cross} uses only (N), (BD), (Bo) of Proposition~\ref{bt:prop:nu} and Lemmas~\ref{bt:lem:bprops} and~\ref{rp:lem:inner}, which hold at every prime (Remark~\ref{bt:rem:anyprime}); it gives the inequality of Lemma~\ref{c0:lem:cross} at $q$ with $w=y$, $\Theta=y'$, $N=U^6$, and by Lemma~\ref{bt:lem:bprops}(2), (q1) and $m\ge1$,
\[
 m\,b(y';\mathfrak n)-m^2\langle\bar y,\bar y'\rangle\le m\Bigl(1+\frac{m\|\bar y'\|^2}{2U^6}\Bigr),\qquad b(y';\mathfrak n)\le m\,b,\quad b:=\langle\bar y,\bar y'\rangle+1+\frac{\|\bar y'\|^2}{2U^6}.
\]
For $1\le v\le K$, $|t_v|q^m\le K!\,q^m\le e^Y$, so (q2) and Lemma~\ref{sg:lem:twist} give, with $\delta=5U\epsilon_1$,
\[
 \operatorname{dist}\bigl(\mathfrak n,\nu(m\,\overline{g(t_vq^m)\cdot y})\bigr)\le m\delta .
\]

\emph{Step 7: the pencil at $q^m$.} Put $Q'=q^m$, $h=C^{q^m}(0)$ and $u_v=g(t_vq^m)\cdot y$. By \eqref{sg:eq:swpencil}, $h$ is realized by $(Z,w,K\delta_{o''})$ with error $K(c+\frac18)\epsilon_1$; by Lemma~\ref{rp:lem:calcP}(2), $K\cdot y'$ with error $K(c+\frac58)\epsilon_1$, both with closeness $99\pi$ outside $m_3$.

Both are $(K\rho_1,2U^{14}\lambda^2J_1)$-bounded, as $K(D_{\rm r}+h_1)\le2U^{14}\lambda^2J_1$, and $64K\rho_1(2U^{14}\lambda^2J_1+8U^{22}\lambda)+2m_3\le Q^{60}\mu$ by \eqref{sg:eq:swJ}. Lemma~\ref{sg:lem:gramR} gives
\[
 \operatorname{dist}(h,K\cdot y')\le K\bigl(2c+\tfrac34\bigr)\epsilon_1+\tfrac12\le K\delta .
\]
By (N) of Proposition~\ref{bt:prop:nu} at $q$, $\lambda_q(\mathfrak n)=\operatorname m(m\bar y)=0$. Lemma~\ref{sg:inp:level} with $k=K$, $R=\rho_1$, $H=K$, the nodes $N_v$ and $z_v=u_v$ gives $\tilde\Phi_{\mathfrak n}(h)\le\sum_v\tilde\Phi_{\mathfrak n}(u_v)+E_{\rm lev}$, where, by \eqref{sg:eq:swnum}, \eqref{sg:eq:swJ} and $116U^{34}t\le t^2\le J_1$ \eqref{sg:eq:num},
\[
 E_{\rm lev}=29(K\rho_1)^2\log(2K^2\rho_1)\le116U^{44}\lambda^2t\le U^{10}\lambda^2J_1=Kh_1 .
\]
Lemma~\ref{sg:lem:busdeg} with $I=\{1,\dots,K\}$, $u_v$, $g_v=g(t_vq^m)$, $c_v=1$ ($C=K$), $a=0$, $G=Kh_1$, $\delta$, $b$ as in Step 6 and $r=\|\bar y\|$ gives
\[
 \deg h\le\sum_v\deg u_v+Kh_1+m\log q\cdot K\bigl(b-r^2+2\delta r\bigr).
\]
\emph{The bracket.} By \eqref{sg:eq:swyy}, $0\le r_G-U\epsilon_1\le r\le r_G+U\epsilon_1$, so $-r^2+10U\epsilon_1r\le-(r_G-U\epsilon_1)^2+10U\epsilon_1(r_G+U\epsilon_1)$, and
\[
 \begin{aligned}
 b-r^2+2\delta r&\le-\kappa+14U\epsilon_1r_G+10U^2\epsilon_1^2+\tfrac98+\frac{(r_G+U\epsilon_1)^2}{2U^6}\\
 &\le-\kappa+\lambda^2\bigl(14U^{-7/2}+11U^{-8}+2U^{-5}\bigr)\le-\kappa+\frac{\lambda^2}{10U},
 \end{aligned}
\]
by $U\epsilon_1=\lambda U^{-4}$, $r_G\le U^{1/2}\lambda$ and $\frac98\le\lambda^2U^{-8}$. With \eqref{sg:eq:swm}, $m\log q\ge0$, $\kappa\cdot12t\le5\lambda^2t\le\frac15h_2$ and $2J_1\lambda^2/(10U)=\frac15h_2$,
\[
 m\log q\,\bigl(b-r^2+2\delta r\bigr)\le-\kappa(Y-12t)+\frac{2J_1\lambda^2}{10U}\le-\kappa Y+\tfrac25h_2 .
\]
As $\deg u_v=\deg y\le D_{\rm r}$ (Lemma~\ref{bt:lem:bprops}(5)),
\[
 0\le\deg h\le K\bigl(D_{\rm r}+h_1-\kappa Y+\tfrac25h_2\bigr)\le K\,D_{\rm f},\qquad D_{\rm f}=\kappa(D-Y)+(c+1)(h_1+h_2).
\]
\emph{Step 8: finishing.} By \eqref{sg:eq:swpencil}, $h$ is $(K\rho_1,KD_{\rm f})$-bounded with $\operatorname{Rl}(Z,w,K\delta_{o''};h,K(c+\frac18)\epsilon_1,99\pi;m_3)$. Lemma~\ref{sg:lem:finish} with $\vartheta=K$, $a=\delta_{o''}$ ($|a|_1\le S\le U$), $D=D_{\rm f}\ge0$, $\phi=\mathrm{id}$, $g=1$, $p'=0$ gives a $(\rho_1,D_{\rm f})$-bounded $y''$ with $\operatorname{Rl}(Z,w,\delta_{o''};y'',(c+\frac58)\epsilon_1,99\pi;m_3)$.

Let $(P,\tau)$ be a pair at which this realization holds, and $E'$ a reduction of $Z$ with closeness $100\pi$. By Lemma~\ref{sg:lem:red}(1) there is a reduction $E_0$ with closeness $\pi$, so $\Pr(E_0\ne E')\le101\pi$, and by Lemma~\ref{sg:lem:red}(2) ($|\delta_{o''}|_1\le S\le U^{15}$),
\[
 \operatorname{dist}\bigl(y''_P,\xi_P(E',\tau(w),\delta_{o''})\bigr)\le\bigl(c+\tfrac58\bigr)\epsilon_1+\tfrac18\epsilon_1\le(c+1)\epsilon_1 .
\]
As $m_3=c\mu_1+1+J^2\le(c+1)\mu_1$, $\operatorname{Rl}(Z,w,\delta_{o''};y'',(c+1)\epsilon_1,100\pi;(c+1)\mu_1)$, and $y''$ is $(\rho_1,\kappa(D-Y)+(c+1)h_2+(c+1)h_1)$-bounded. As $Z$ was arbitrary, this is $\operatorname{Lift}_o(z,w,o'';D-Y,c+1)$.
\end{proof}

\begin{remark}\label{sg:rem:swap}
In \cite{AAC} the level inequality is a property of the number field model at all points $(s,q^m)$ with $s$ prime to $q$; Step~7 uses only the point $(0,1)$, with base point $\nu(m\bar y)$, which is Lemma~\ref{sg:inp:level}. The comparison $\operatorname{dist}(h,K\cdot y')\le K\delta$ of Step~7 is obtained there in the same way, from the realizations of $C^{q^m}(0)$ and of $y'$ at the same weight $K\delta_{o''}$.
\end{remark}

\subsection{Proof of Lemma~\ref{c0:inp:single}}\label{sg:sss:proof}
We assemble the preceding estimates for a single family. We use the notation of \S\ref{nf:heading61}.

\begin{proposition}\label{sg:prop:single}
Assume (E0) of Proposition~\ref{inp:engchar0}, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, with $U_0,U$ as in \eqref{sg:eq:U}. Then the assertion of Lemma~\ref{c0:inp:single} holds.
\end{proposition}

\begin{proof}
In Lemma~\ref{c0:inp:single}, $x_0=0$ by \eqref{c0:eq:zstar}, so $V_I$ is uniform on $\{-\lfloor e^z\rfloor,\dots,\lfloor e^z\rfloor\}$ for all $I$, i.e.\ $V$ is a uniform family of sizes $(z)_{I\in\mathcal C}$. For $\varepsilon=1$ apply Proposition~\ref{sg:prop:one}, for $\varepsilon=0$ Proposition~\ref{sg:prop:zero}.

In both cases $y$ is $(\rho_1,(j+1)\sigma^2z+\eta_{90}\lambda J)$-bounded and realized at $(P,\tau)$ by $(V,r_\varepsilon,\delta_{(\ast,j)})$ with error $\eta_{90}$ and closeness $100\pi$ on $\mathcal S$ outside $\mu/Q^{20}$.
\end{proof}

\section{Anchor data}\label{an:ss:anchor}
\sectionopening{We prove Lemma~\ref{sg:inp:anchor} of \S\ref{sg:sss:zero}: the bounds (A1), (A2) and the lifted representatives (A5) of the covector $u=(s_I)_{I\in\mathcal P_{\rm a}}$. The family $s$ and the real $\ell$ are taken from anchor data (Definition~\ref{an:def:data}), whose existence is a statement on the arithmetic of $\OO_F$ alone (Proposition~\ref{an:inp:data}, proved in \S\ref{ad:ss:anchordata}); (A1) and (A2) are part of the definition. The proof of (A5) has three steps. In \S\ref{an:sss:digits} we obtain lifted representatives of one coordinate at the sizes $z_i=J_1-(\ell+4t^2)i$ by halving the size $p_U$ times, from base representatives at the resulting sizes (\S\ref{sg:sss:base}) and from the scaling of a coordinate by an integer (Lemma~\ref{an:lem:scaling}, proved in \S\ref{an:sss:scaling} from an inequality for pencils at positive integers, Proposition~\ref{an:inp:arch}). In \S\ref{an:sss:tree} we pass, by induction on $S\subseteq\{1,\dots,r_{\rm a}\}$, to the matrix of derivatives $T^S$ of the products $s_I$, using the shear by an element of $\OO_F$ (Lemma~\ref{an:inp:pencil}, proved in \S\ref{an:sss:shear}). In \S\ref{an:sss:proof} we change the basis of the covectors by the matrix of a flag of the anchor data and remove the covectors $I\ne\varnothing$ one order at a time with the decrement of Lemma~\ref{sg:inp:decr}. The rules used for lifted representatives are collected in \S\ref{an:sss:rules}.}

Throughout, the notation is that of \S\ref{ss:single}: $U_0,U$ as in \eqref{sg:eq:U}, $J_1,\rho_1,\epsilon_1,h_1,h_2,\mu_1$ as in \eqref{sg:eq:consts}, $\kappa=\sigma^2\le\frac38\lambda^2$, $N_1=2^{U+2}$, $\operatorname{Lift}$ and $\operatorname{Lift}_o$ as in Definition~\ref{sg:def:lift} and \S\ref{sg:sss:zero}, and $H_{\rm a},T_{\rm a},E_{\rm a},c_{\rm a},M_{\rm a}$, $\mathcal P_{\rm a}$, $s_I$, $u$, $z^{\rm a}_I$ as in Lemma~\ref{sg:inp:anchor}.

As in \S\ref{ss:single}, the reductions are those of Proposition~\ref{rp:inp:model}, $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization} with the properties of Proposition~\ref{rp:inp:realization}, (G) for $\mathcal G$ is that of Proposition~\ref{bt:inp:building}, and (H2) is that of Proposition~\ref{c0:prop:model}; these propositions are proved without the results of this section.

The covector $u=(s_I)_I$ of Lemma~\ref{sg:inp:anchor} occurs only in \S\ref{an:sss:proof}; in \S\S\ref{an:sss:scaling}--\ref{an:sss:digits} the letter $u$ denotes a positive integer. We write $\mathbf 1$ for the $1\times1$ matrix with entry $1$, $\delta_j=\delta_{(\ast,j)}$ for one covector $\ast$, $(x)_+=\max(x,0)$, and
\[
 \kappa_1=\kappa+\frac{\lambda^2}U,\qquad 0\le\kappa_1\le\frac12\lambda^2 .
\]
For a finite set $S$, $\mathcal P(S)$ is the set of subsets of $S$. For a family $s=(s_1,\dots,s_r)$ in $\OO_F$, $I\subseteq S\subseteq\{1,\dots,r\}$ and $c\in\Z^{\mathcal P(S)}$ put
\begin{equation}\label{an:eq:deriv}
 T^S_{I,I'}=\begin{cases}s_{I'\setminus I}&I\subseteq I',\\0&\text{otherwise},\end{cases}\qquad \partial_Ic=\sum_{I'\in\mathcal P(S)}T^S_{I,I'}c_{I'}=\sum_{I'\supseteq I}c_{I'}\,s_{I'\setminus I}\qquad(I,I'\in\mathcal P(S)).
\end{equation}
So $\partial_\varnothing c=\sum_Ic_Is_I$, and $\partial_Ic$ is the value at $s$ of the derivative $\prod_{i\in I}\partial/\partial X_i$ of the multilinear polynomial $\sum_{I'}c_{I'}\prod_{i\in I'}X_i$. For $0\le j\le n$ the order $o_j$ on $\mathcal P(S)$ is $o_j(I)=(j-|I|)_+$.

\subsection{Anchor data and two framework statements}\label{an:sss:data}
We define anchor data, state their existence (Proposition~\ref{an:inp:data}, proved in \S\ref{ad:ss:anchordata}), and state the shear by an element of $\OO_F$ (Lemma~\ref{an:inp:pencil}, proved in \S\ref{an:sss:shear}).

\begin{definition}\label{an:def:data}
Let $n\ge1$, $U\ge1$, and, as in Lemma~\ref{sg:inp:anchor}, $H_{\rm a}=H_F(U)$, $T_{\rm a}=(100nv_F)^{n+3}$, $E_{\rm a}=n^5L_F$. \emph{Anchor data} consist of an integer $r$ with $0\le r\le40nv_F$ (we put $\mathcal P_{\rm a}=\mathcal P(\{1,\dots,r\})$ and $\mathcal J_m=\{I\in\mathcal P_{\rm a}:1\le|I|<m\}$), elements $s_1,\dots,s_r\in\OO_F$ and a real $\ell\ge0$ with:
\begin{enumerate}
\item[(D1)] $\overline{|s_i|}\le e^\ell$ and $s_i\ne v$ for all $v\in\Z$ with $|v|\le U^{13}$ $(1\le i\le r)$;
\item[(D2)] $\ell r\le H_{\rm a}$;
\item[(D3)] every $x\in\OO_F$ is $x=\partial_\varnothing c$ with $c\in\Z^{\mathcal P_{\rm a}}$ and $|c_I|\,e^{\ell|I|}\le e^{T_{\rm a}}\overline{|x|}+e^{H_{\rm a}}$ for all $I$;
\item[(D4)] (\emph{flags}) for every $0\le m\le n$ there are a matrix $g\in\OO_F^{\mathcal J_m\times\mathcal J_m}$, an injective map $\operatorname{rk}:\mathcal J_m\to\N$, elements $0\ne\delta_I\in\OO_F$ and reals $\omega_I$ $(I\in\mathcal J_m)$ with
\[
 \begin{gathered}
 \det g\in\OO_F^\times,\qquad g_{I,I'}\ne0\Rightarrow|I'|\le|I|,\qquad \overline{|\delta_I|}\le e^{H_{\rm a}},\qquad |\omega_I|\le H_{\rm a},\\
 \sum_{I\in\mathcal J_m}(m-|I|)\bigl(\omega_I-\ell|I|\bigr)\le E_{\rm a}+T_{\rm a},
 \end{gathered}
\]
such that for all $I\in\mathcal J_m$ and $N\in\Z$ there is $c\in\Z^{\mathcal P_{\rm a}}$ with
\[
 \begin{gathered}
 \partial_\varnothing c=0,\qquad (g\,\partial c)_I=N\delta_I,\qquad (g\,\partial c)_{I'}=0\ \ (I'\in\mathcal J_m,\ \operatorname{rk}I'>\operatorname{rk}I),\\
 |c_J|\,e^{\ell|J|}\le|N|e^{\omega_I}+e^{H_{\rm a}}\ \ (J\in\mathcal P_{\rm a}),
 \end{gathered}
\]
where $(g\,\partial c)_I=\sum_{I'\in\mathcal J_m}g_{I,I'}\partial_{I'}c$.
\end{enumerate}
\end{definition}

\begin{proposition}[Anchor data]\label{an:inp:data}
Let $n\ge1$ and $U\ge1$ be integers. There are anchor data $(r,s,\ell)$; they depend only on $F$, $n$ and $U$.
\end{proposition}

\begin{proof}
This is Proposition~\ref{ad:prop:data} of \S\ref{ad:ss:anchordata}. Its proof uses, of the present subsection, only Definition~\ref{an:def:data}.
\end{proof}

We fix anchor data $(r,s,\ell)$ as in Proposition~\ref{an:inp:data} once and for all, and write $r_{\rm a}=r$; these are the anchor data of Lemma~\ref{sg:inp:anchor} and of Proposition~\ref{sg:inp:interval}. In the proof of Proposition~\ref{ad:prop:data} the family $s$ consists of $4n$ copies of a shorter family, and the flags of (D4) come from a flag of that family in polynomial form (\S\ref{ad:sss:copies}).

The anchor data are fixed before the set $\mathcal P$ of primes: the sizes of Remark~\ref{sg:rem:primes} include the sets $\mathfrak T_{p_U}(z_i)$ below, which depend on $(r,\ell)$.

The shear of lifted representatives by an element of $\OO_F$ is proved by the method of the exchange of orders (Remark~\ref{sg:rem:swap}): a pencil through translates of a representative is realized at the new matrix, and its degree at a prime $q$ is bounded by the level inequality at the point $(s,q^m)$ (Proposition~\ref{an:inp:level}) and Lemma~\ref{sg:lem:busdeg}.

\begin{lemma}[Shear of lifted representatives by an element]\label{an:inp:pencil}\label{an:lem:shear}
Assume (H$_{\rm sg}$) (\S\ref{sg:sss:zero}). Let $w=w^1\oplus w^2$ with $w^i\in\OO_F^{\Sigma_i\times A_i}$, $z=z^1\sqcup z^2$, $|A_1|+|A_2|\le N_1$, $\operatorname{top}:B\to\Sigma_1$, $\operatorname{bot}:B\to\Sigma_2$ injective, $o$ an order on $\Sigma_1\sqcup\Sigma_2$ with $o(\operatorname{bot}\beta)=(o(\operatorname{top}\beta)-1)_+$ $(\beta\in B)$, $(z,o,D,c)$ admissible, $s\in\OO_F$ with $s\ne v$ for all $v\in\Z$, $|v|\le U^{13}$, and $h_\infty(s)+2t^2\le Y\le2J_1$.

Assume that for all $N\in\Z$ with $|N|\le e^Y$ and $b\in A_2$ there is $F\in\Z^{A_1}$ with
\[
 \sum_{l\in A_1}w^1_{x,l}F_l=\sum_{\beta:\operatorname{top}\beta=x}N\,w^2_{\operatorname{bot}\beta,b}\quad(x\in\Sigma_1),\qquad |F_l|\,e^{z^2_b+2t^2}\le e^{z^1_l}\quad(l\in A_1).
\]
If $\operatorname{Lift}_o(z,w,o;D,c)$, then $\operatorname{Lift}_o(z,T_sw,o;D,c+1)$, with $T_s$ for $(\operatorname{top},\operatorname{bot})$ as in \S\ref{sssec:engine}.
\end{lemma}

The proof is in \S\ref{an:sss:shear}. The covector $\operatorname{top}\beta$, of order one more than $\operatorname{bot}\beta$, receives $s$ times the covector $\operatorname{bot}\beta$; the shear identity of (R2) does not apply in this direction, and the degree is kept because $s$ is the point of a pencil through the integer shears $q^mN$, $|N|\le8U^6+2$, whose degrees are controlled at a prime $q$ with $2\overline{|s|}\le q^m$ and $(8U^6+2)q^m\le e^Y$.

The second assertion used below, the scaling of a coordinate by an integer $u$ larger than the available integer shears, at which the degree grows by $\kappa_1\log u$, is Lemma~\ref{an:lem:scaling}.

\subsection{Scaling by an integer}\label{an:sss:scaling}
We prove the scaling of a coordinate by an integer $u$ (Lemma~\ref{an:lem:scaling}) from an inequality for the degrees of pencils at positive integers (Proposition~\ref{an:inp:arch}). The pencil passes through $8U^5+2$ integer shears of a lifted representative, taken with the multiplicities $1,1,\frac12,\dots,\frac12$; its value at $u$ is realized at the matrix $M_u(w)$ by (R5), and the norm of this value is bounded below by (R4). We apply the scaling lemma in \S\ref{an:sss:shear}.

\begin{proposition}[Pencils at positive integers]\label{an:inp:arch}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct negative integers with $|N_v|\le H$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, and $C$ the pencil through the $z_v$ at the nodes $N_v$ (Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$). Then, for every integer $u\ge1$,
\[
 \begin{aligned}
 \deg C(u)\le\sum_{v=1}^k\deg z_v&+\log u\cdot\bigl\|\overline{C(u)}\bigr\|\Bigl(\sum_{v=1}^k\|\bar z_v\|-\bigl\|\overline{C(u)}\bigr\|\Bigr)\\
 &+2000(k+1)\bigl(k^3R^2\log(2H)+(kR)^2\log(2kR)\bigr).
 \end{aligned}
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{ic:sss:height}.
\end{proof}

In Lemma~\ref{c0:lem:pencildeg} the term $\log u$ has the coefficient $29(kR)^2$; in Proposition~\ref{an:inp:arch} it has the coefficient $\|\overline{C(u)}\|(\sum_v\|\bar z_v\|-\|\overline{C(u)}\|)$, which is small if $\overline{C(u)}$ is close to a sum of the $\bar z_v$ in a common direction.

\begin{lemma}[Half points]\label{an:lem:half}
Let $y,\xi$ be points of a filtered space over a field, $r=\|\xi\|>0$, $\rho=\|y\|$ and $e\ge0$ with $\operatorname{dist}(y,\xi)\le e$ and $2e\le r$. Then
\[
 \operatorname{dist}\bigl(\tfrac12\cdot y,\xi\bigr)\le r-\frac\rho2+\frac{e^2}r .
\]
\end{lemma}

\begin{proof}
Put $\delta=\operatorname{dist}(y,\xi)$. By Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{rp:lem:inner}(1), $2\langle y,\xi\rangle=\rho^2+r^2-\delta^2$ and
\[
 \operatorname{dist}\bigl(\tfrac12\cdot y,\xi\bigr)^2=\frac{\rho^2}4+r^2-\langle y,\xi\rangle=\Bigl(r-\frac\rho2\Bigr)^2-\frac{(r-\rho)^2}2+\frac{\delta^2}2\le\Bigl(r-\frac\rho2\Bigr)^2+\frac{e^2}2 .
\]
As $\rho\le r+e\le\frac32r$, $r-\frac\rho2\ge\frac r4$, so
\[
 (r-\frac\rho2+\frac{e^2}r)^2\ge(r-\frac\rho2)^2+2\cdot\frac r4\cdot\frac{e^2}r.
\]
\end{proof}

\begin{lemma}[Scaling by an integer]\label{an:lem:scaling}
Assume (H$_{\rm sg}$) (\S\ref{sg:sss:zero}). Let $A$ be finite, $w\in\OO_F^{\{\ast\}\times A}$, $z,z'\in\R^A$ with $z'_\alpha+2t^2\le z_\alpha$ and $z'_\alpha\ge t^2$, $0\le j<n$, $u\in\N$ with $1\le u$ and $\log u\le J_1$, $D\in\R$ and $c\in\N$ with $2|A|\le N_1$, $2D\le U\lambda^2J_1$ and $c\le U$.

Let $w\oplus w$ have the covectors $0=(w,0)$ and $1=(0,w)$, let $M_u(w)$ have the covectors $0=(w,uw)$ and $1=(0,w)$, and $a_j=\delta_{(0,j)}+[j\ge1]\,\delta_{(1,j-1)}$. If $\operatorname{Lift}(z\sqcup z',w\oplus w,a_j;D,c)$, then
\[
 \operatorname{Lift}\bigl(z\sqcup z',M_u(w),a_j;\ D+\kappa_1\log u,\ c+1\bigr).
\]
\end{lemma}

\begin{proof}
\emph{Step 0: constants.} Put
\[
 \begin{gathered}
 K_{\rm s}=8U^5,\qquad k_c=2+\tfrac12K_{\rm s},\qquad x=(K_{\rm s}+2)\rho_1,\\
 N_v=-v\ \ (1\le v\le K_{\rm s}+2),\qquad c_1=c_2=1,\qquad c_v=\tfrac12\ \ (3\le v\le K_{\rm s}+2),
 \end{gathered}
\]
so that $\sum_vc_v=k_c$, and $e=c\,\epsilon_1$, $r=|a_j|_G$, $D_y=D+ch_1$. The weight $a_j$ is the weight $\varpi^{(j)}$ of (R5), $|a_j|_1\le2$, and $r^2=(j+1)\kappa+j\kappa=(2j+1)\kappa$. We use $10^6\le U$, $U^{60}\le t\le\lambda$, $n\le Q\le U$, $\rho_1\le2U^9\lambda$, $\frac13\lambda^2\le\kappa\le\frac38\lambda^2$ and \eqref{sg:eq:num}--\eqref{sg:eq:swJ}.

They give $e\le U\epsilon_1=\lambda/U^4$, $K_{\rm s}+3\le9U^5$, $x\le18U^{14}\lambda$, $\frac12\lambda\le r\le U\lambda$, $2e\le r$, $D_y\le\frac12U\lambda^2J_1+\lambda^2J_1/U^2\le U\lambda^2J_1$, and
\begin{equation}\label{an:eq:scnum}
 \begin{gathered}
 K_{\rm s}+2\le e^{t^2},\qquad \log\bigl(2(K_{\rm s}+2)x\bigr)\le t,\qquad K_{\rm s}+1+\sqrt{2\kappa}\le\tfrac38k_c\,\epsilon_1,\\
 G:=\kappa+K_{\rm s}e^2+r\,(4e+2K_{\rm s}+1)\le\tfrac12\lambda^2,\qquad G+(c+\tfrac38)\epsilon_1\lambda\le\kappa_1,\\
 2000(K_{\rm s}+3)\bigl((K_{\rm s}+2)^3\rho_1^2\log(2K_{\rm s}+4)+x^2\log(2x)\bigr)\le k_c\,h_1 .
 \end{gathered}
\end{equation}
Indeed, $2(K_{\rm s}+2)x\le324U^{19}\lambda\le4U^{35}\lambda$ and \eqref{sg:eq:swnum}; $K_{\rm s}+1\le U^6\le\lambda/U^{54}$, $\sqrt{2\kappa}\le\frac{91}{100}\lambda$ and $\frac38k_c\epsilon_1\ge\frac32\lambda$; $K_{\rm s}e^2\le8\lambda^2/U^3$, $4re\le4\lambda^2/U^3$, $r(2K_{\rm s}+1)\le17U^6\lambda\le\lambda^2/U^3$ and $(c+\frac38)\epsilon_1\lambda\le2\lambda^2/U^4$, so $G-\kappa+(c+\frac38)\epsilon_1\lambda\le14\lambda^2/U^3\le\lambda^2/U=\kappa_1-\kappa$; and the left side of the last inequality is at most $2000\,(9U^5)^4\cdot4U^{18}\lambda^2\cdot t\le U^{40}\lambda^2t\le4U^2\lambda^2J_1\le k_c\,h_1$, as $U^{38}t\le t^2\le J$.

\emph{Step 1: shears.} Let $Z$ be a uniform family of sizes $z\sqcup z'$, indexed by $A\times\{0,1\}$ with the sizes $z_\alpha$ at $(\alpha,0)$ and $z'_\alpha$ at $(\alpha,1)$; all sizes are at least $t^2$, and $|A\times\{0,1\}|\le N_1$.

Let $y$ be $(\rho_1,D_y)$-bounded with $\operatorname{Rl}(Z,w\oplus w,a_j;y,e,100\pi;c\mu_1)$; then $0\le\deg y\le D_y$ by \eqref{c0:eq:degneg}. For $N\in\Z$ put $\phi_N(v)_{(\alpha,0)}=v_{(\alpha,0)}+Nv_{(\alpha,1)}$ and $\phi_N(v)_{(\alpha,1)}=v_{(\alpha,1)}$. Then
\[
 \sum_\alpha w_\alpha\phi_N(v)_{(\alpha,0)}=\sum_\alpha w_\alpha v_{(\alpha,0)}+\sum_\alpha Nw_\alpha v_{(\alpha,1)},
\]
so the transport of $w\oplus w$ by $\phi_N$ is $M_N(w)$. For $|N|\le K_{\rm s}+2$, $|N|e^{z'_\alpha}\le e^{z_\alpha-t^2}$ by \eqref{an:eq:scnum}, and Lemma~\ref{sg:lem:shearfam}, with $t^2$ in the place of its parameter $u$, gives $g(N)\in\mathcal G$ with
\[
 \Pr(g(N)\cdot Z\ne\phi_N(Z))\le N_1^2e^{-t^2}\le e^{2t-t^2}\le\pi.
\]

\emph{Step 2: the pencil.} As $D_y\ge0$, Lemma~\ref{c0:lem:rnd} with $\vartheta=\frac12$ gives a $(\lceil\rho_1/2\rceil+1,\frac12D_y)$-bounded $y^\flat$ with $\operatorname{dist}(y^\flat,\frac12\cdot y)\le1$; as $\rho_1\ge4$, $y^\flat$ is $(\rho_1,\frac12D_y)$-bounded. Put
\[
 y_v=g(N_v)\cdot y\quad(v=1,2),\qquad y_v=g(N_v)\cdot y^\flat\quad(3\le v\le K_{\rm s}+2).
\]
As in the proof of Lemma~\ref{sg:lem:finish}, by (G) of Proposition~\ref{bt:inp:building} and Lemma~\ref{bt:lem:bprops}(5), $y_v$ is $(\rho_1,c_vD_y)$-bounded. Let $C$ be the pencil through the $y_v$ at the nodes $N_v$, with $R=\rho_1$ and $H=K_{\rm s}+2$. As $u\ge1>N_v$, Lemma~\ref{c0:lem:pencildeg} shows that $C(u)\in\mathfrak F^{\rm st}$ is $x$-bounded with integer steps. By Lemma~\ref{bt:lem:joint} and ($\Phi$1), for $h\in\mathcal G$ and $y',y''\in\mathfrak F$,
\begin{equation}\label{an:eq:sciso}
 \operatorname{dist}(h\cdot y',h\cdot y'')=\operatorname{dist}(y',y''),\qquad \|h\cdot y'\|=\|y'\|,\qquad h\cdot\bigl(\tfrac12\cdot y'\bigr)=\tfrac12\cdot(h\cdot y').
\end{equation}

\emph{Step 3: pairs.} Put $\varepsilon'=1/(4x)$. By (P2) of Proposition~\ref{c0:inp:pencil} and Lemma~\ref{lem:pairs}(2), $f_u\le\varepsilon'$ holds on $\mathcal S$ outside $2X_u/\varepsilon'=8xX_u$, where, by $\sum_v\deg y_v\le k_c D_y$, $h_\infty(u)=\log u\le J_1$ and \eqref{an:eq:scnum},
\[
 \begin{aligned}
 X_u&\le k_c D_y+2000x^2t+4x^2J_1+18xU\\
 &\le5U^6\lambda^2J_1+1300U^{28}\lambda^2J_1+648000U^{28}\lambda^2t+324U^{15}\lambda\le U^{29}\lambda^2J_1 ,
 \end{aligned}
\]
so $8xX_u\le144U^{43}\lambda^3J_1\le\frac12J^2$ by \eqref{sg:eq:swJ}. For $1\le v\le K_{\rm s}+2$, $u+v$ is a positive integer with $\nu(u+v)\le\log u+\log(K_{\rm s}+3)\le2J_1$, so by Lemma~\ref{lem:pairs}(3), $\tau(u)-N_v=\tau(u+v)\in\W^\times$ for all $v$ on $\mathcal S$ outside $4(K_{\rm s}+2)J_1\le\frac12J^2$. By \eqref{sg:eq:swnum}, $P>2U^{13}\ge2(K_{\rm s}+2)=2H$ for $P\in\mathcal P$, so the $N_v$ are distinct modulo $P$.

By Lemma~\ref{lem:pairs}(1), the following holds on $\mathcal S$ outside $m_{\rm s}=c\mu_1+J^2$: $y$ is realized at $(P,\tau)$ by $(Z,w\oplus w,a_j)$ with error $e$ and closeness $100\pi$, $f_u(P,\tau)\le\varepsilon'$, and $\tau(u)-N_v\in\W^\times$ for all $v$. Let $(P,\tau)\in\mathcal S$ be such a pair, and $E$ a reduction of $Z$ with closeness $99\pi$.

Put $M=\tau(w\oplus w)$, and for $s\in\W$ let $T_sM$ be the matrix with the covectors $M_0+sM_1$, $M_1$ (\S\ref{sssec:engine} for $\operatorname{top}=0$, $\operatorname{bot}=1$), so that $\tau(M_N(w))=T_{\tau(N)}M$ for $N\in\Z$. As $M$ is nondegenerate, so are the $T_sM$ (Lemma~\ref{rp:lem:nondeg}(1)). Put
\[
 \begin{gathered}
 \xi_s=\xi_P(E,T_sM,a_j)\ \ (s\in\W),\qquad Y_v=\bigl(g(N_v)\cdot y\bigr)_P,\qquad q_v=(y_v)_P,\\
 \chi=C(u)_P,\qquad \eta=\mathcal I\bigl(\bar N,(q_v)_v;\overline{\tau(u)}\bigr).
 \end{gathered}
\]
By Lemma~\ref{sg:lem:gram}, $\xi_s$ is normal with $\|\xi_s\|=r$. With $\rho=\|y\|$ we have:
\begin{enumerate}
\item[(a)] $\operatorname{dist}(Y_v,\xi_{N_v})\le e$ and $\|Y_v\|=\rho$ for all $v$: by Lemma~\ref{rp:lem:calcP}(4) and Step~1, $g(N_v)\cdot y$ is realized at $(P,\tau)$ by $(Z,M_{N_v}(w),a_j)$ with error $e$ and closeness $99\pi$; and $\|Y_v\|=\|g(N_v)\cdot y\|=\rho$ by \eqref{an:eq:sciso}, as $\operatorname{law}(y'_P)=\operatorname{law}(y')$ for $y'\in\mathfrak F^{\rm st}$ (proof of Lemma~\ref{bt:lem:gram}) and Lemma~\ref{rp:lem:metric}(5);
\item[(b)] $q_v=Y_v$ for $v\le2$, and $\operatorname{dist}(q_v,\frac12\cdot Y_v)\le1$ for $v\ge3$: by \eqref{an:eq:sciso}, $\operatorname{dist}(y_v,\frac12\cdot(g(N_v)\cdot y))=\operatorname{dist}(y^\flat,\frac12\cdot y)\le1$, and by (M3) and ($\Phi$1), as in the proof of Lemma~\ref{rp:lem:calcP}(1),(2), the reduction does not increase distances and $(\frac12\cdot y')_P=\frac12\cdot y'_P$;
\item[(c)] $\operatorname{dist}(\chi,\eta)\le\sqrt{4x\varepsilon'}=1$, by (P2).
\end{enumerate}

\emph{Step 4: realization of $C(u)$.} By (R5) (Proposition~\ref{rp:prop:realization}) for $M$, $j$, the nodes $N_v$, the point $\tau(u)$ and the $c_v$, with the nodes $N_1,N_2$ in the places of the two nodes of multiplicity $1$,
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(\bar N,(c_v\cdot\xi_{N_v})_v;\overline{\tau(u)}\bigr),\ k_c\cdot\xi_{\tau(u)}\Bigr)\le\sqrt{2\kappa}.
\]
By (a), (b) and Lemma~\ref{rp:lem:inner}(5), $\operatorname{dist}(q_v,c_v\cdot\xi_{N_v})\le c_ve+[v\ge3]$. By (I2) of Proposition~\ref{rp:prop:interp}, (c) and \eqref{an:eq:scnum},
\[
 \operatorname{dist}\bigl(\chi,k_c\cdot\xi_{\tau(u)}\bigr)\le1+\sum_v\bigl(c_ve+[v\ge3]\bigr)+\sqrt{2\kappa}=k_c e+K_{\rm s}+1+\sqrt{2\kappa}\le k_c\bigl(c+\tfrac38\bigr)\epsilon_1 .
\]
By (R2), $k_c\cdot\xi_{\tau(u)}=\xi_P(E,\tau(M_u(w)),k_c\,a_j)$. As $E$ was arbitrary,
\begin{equation}\label{an:eq:screal}
 \operatorname{Rl}\bigl(Z,M_u(w),k_c\,a_j;\ C(u),\ k_c(c+\tfrac38)\epsilon_1,\ 99\pi;\ m_{\rm s}\bigr).
\end{equation}

\emph{Step 5: norms.} As $(c+1)\mu_1\le(U+1)J^{11/2}\le J^6<|\mathcal S|_d$ (Lemma~\ref{ea:lem:params}), Lemma~\ref{lem:pairs}(1) gives a pair $(P,\tau)$ as in Step~3, and Lemma~\ref{sg:lem:red}(1) a reduction $E$ of $Z$ with closeness $\pi$; we use the notation of Step~3 for them. By (a), $\rho\le r+e$; by (b) and Lemma~\ref{an:lem:half} $(2e\le r)$,
\[
 \begin{aligned}
 r-\operatorname{dist}(q_v,\xi_{N_v})&\ge r-e\ge\rho-2e&&(v\le2),\\
 r-\operatorname{dist}(q_v,\xi_{N_v})&\ge r-1-\Bigl(r-\frac\rho2+\frac{e^2}r\Bigr)=\frac\rho2-1-\frac{e^2}r&&(v\ge3).
 \end{aligned}
\]
The weights $a_{j,0}=\delta_j$ and $a_{j,1}=[j\ge1]\delta_{j-1}$ of the covectors $0$, $1$ satisfy $a_{j,0}^{\ge l}=[l\le j]$, $a_{j,1}^{\ge l}=[l\le j-1]$, so $a_{j,0}\bowtie a_{j,1}$ and
\[
 c_\kappa(a_{j,0})-c_\kappa(a_{j,1})=\kappa(j+1)-\kappa j=\kappa.
\]
By (R4) with $B=\{\ast\}$, $\operatorname{top}\ast=0$, $\operatorname{bot}\ast=1$, $s=\tau(u)$ and the points $q_v$,
\[
 r\Bigl(k_c\rho-4e-K_{\rm s}-\frac{K_{\rm s}e^2}r\Bigr)-\kappa\le\sum_vr\bigl(r-\operatorname{dist}(q_v,\xi_{N_v})\bigr)-\kappa\le\bigl\langle\eta,\xi_{\tau(u)}\bigr\rangle .
\]
By (IP) of Proposition~\ref{bt:prop:cat} and (c), $\langle\eta,\xi_{\tau(u)}\rangle\le\langle\chi,\xi_{\tau(u)}\rangle+r$. As $\operatorname m(\xi_{\tau(u)})=0$, Lemma~\ref{bt:lem:joint} (its proof, a translation of joint laws, applies verbatim in $\mathfrak F_P$) and \eqref{bt:eq:polar} give $\langle\chi,\xi_{\tau(u)}\rangle=\langle\bar{\chi},\xi_{\tau(u)}\rangle\le\|\bar{\chi}\|\,r$. Put
\[
 h_C=\bigl\|\overline{C(u)}\bigr\|=\|\bar{\chi}\|,\qquad S=\sum_v\|\bar y_v\| .
\]
By \eqref{an:eq:sciso},
\[
 \begin{gathered}
 \|\bar y_v\|\le\|y_v\|,\qquad \|y^\flat\|\le\|\frac12\cdot y\|+1,\\
 S\le2\rho+K_{\rm s}(\frac12\rho+1)=k_c\rho+K_{\rm s}.
 \end{gathered}
\]
Hence
\[
 r\,(S-h_C)\le\kappa+K_{\rm s}e^2+r\,(4e+2K_{\rm s}+1)=G .
\]
By Step~4,
\[
 h_C\le\|\chi\|\le k_c r+k_c(c+\frac38)\epsilon_1.
\]
If $S\le h_C$, then $h_C(S-h_C)\le0$. Otherwise $0<S-h_C\le G/r\le\lambda$ by \eqref{an:eq:scnum} and $r\ge\frac12\lambda$, and
\begin{equation}\label{an:eq:scbr}
 h_C\,(S-h_C)\le k_c\,r\,(S-h_C)+k_c\bigl(c+\tfrac38\bigr)\epsilon_1\lambda\le k_c\bigl(G+(c+\tfrac38)\epsilon_1\lambda\bigr)\le k_c\,\kappa_1 .
\end{equation}

\emph{Step 6: degree and finishing.} By Proposition~\ref{an:inp:arch} for $C$, with $K_{\rm s}+2$ nodes $N_v<0$, $R=\rho_1$ and $H=K_{\rm s}+2$ (its error term is the left side of the last inequality of \eqref{an:eq:scnum}), $\sum_v\deg y_v\le k_c D_y$, \eqref{an:eq:scbr}, $\log u\ge0$ and \eqref{an:eq:scnum},
\[
 \deg C(u)\le k_c D_y+k_c\,\kappa_1\log u+k_c\,h_1=k_c\,D',\qquad D'=D+\kappa_1\log u+(c+1)h_1\ge0 .
\]
So $C(u)$ is $(x,kD')$-bounded. By \eqref{an:eq:screal}, Lemma~\ref{sg:lem:finish} with $\vartheta=k_c$, $a=a_j$, $R=x$, $e=(c+\frac38)\epsilon_1$, $p=99\pi$, $m=m_{\rm s}$, $Z'=Z$, $\phi=\mathrm{id}$, $g=1$, $p'=0$ gives a $(\rho_1,D')$-bounded $y'$ with $\operatorname{Rl}(Z,M_u(w),a_j;y',(c+\frac78)\epsilon_1,99\pi;m_{\rm s})$.

Let $(P,\tau)$ be a pair at which this realization holds, and $E'$ a reduction of $Z$ with closeness $100\pi$. By Lemma~\ref{sg:lem:red}(1) there is a reduction $E_0$ with closeness $\pi$, so $\Pr(E_0\ne E')\le101\pi$, and by Lemma~\ref{sg:lem:red}(2),
\[
 \operatorname{dist}\bigl(y'_P,\xi_P(E',\tau(M_u(w)),a_j)\bigr)\le\bigl(c+\tfrac78\bigr)\epsilon_1+\tfrac18\epsilon_1=(c+1)\epsilon_1 .
\]
As $m_{\rm s}\le(c+1)\mu_1$, $\operatorname{Rl}(Z,M_u(w),a_j;y',(c+1)\epsilon_1,100\pi;(c+1)\mu_1)$, and $y'$ is $(\rho_1,D+\kappa_1\log u+(c+1)h_1)$-bounded. As $Z$ was arbitrary, this is the assertion.
\end{proof}

\subsection{Shear by an element of \texorpdfstring{$\OO_F$}{OF}}\label{an:sss:shear}
We prove Lemma~\ref{an:inp:pencil} of \S\ref{an:sss:data}. We state the level inequality at a point $(s,q^m)$ (Proposition~\ref{an:inp:level}), prove the fibre bound for pencils at rescaled nodes (Lemma~\ref{an:lem:fibreQ}), the identities and the barycentres for several pairs of covectors (Lemma~\ref{an:lem:bary}), and the extension of Lemmas~\ref{sg:lem:gramR}, \ref{sg:lem:pencilR} and~\ref{sg:lem:twist} to several pairs (Lemma~\ref{an:lem:several}).

The proof of Lemma~\ref{an:inp:pencil} follows the proof of Lemma~\ref{sg:inp:swap} (\S\ref{sg:sss:swapproof}), with the pencil of the proof of Lemma~\ref{an:lem:scaling}, whose nodes are multiplied by $q^m$, in place of the pencil at $0$.

\begin{proposition}[Level inequality at a point $(s,q^m)$]\label{an:inp:level}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, $q>H$ a prime, $m\ge1$ an integer and $s\in\OO_F$ with $s\OO_F+q\OO_F=\OO_F$ and $2\overline{|s|}\le q^m$.

Let $C^{(m)}$ be the pencil through the $z_v$ at the nodes $q^mN_v$ (Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$ and $q^mH$ in place of $H$), and let $\mathfrak n=\nu(\bar x)\in X_q$ for a simple $x\in\mathfrak F^{\rm st}$ with integer steps which is $R'$-bounded for some $R'\in\N$; so $\lambda_q(\mathfrak n)=0$ (Proposition~\ref{bt:prop:nu}(N)), as in Lemma~\ref{sg:inp:level}. Then, with $h=\|\overline{C^{(m)}(s)}\|$,
\[
 \begin{aligned}
 \tilde\Phi_{\mathfrak n}\bigl(C^{(m)}(s)\bigr)&\le\sum_{v=1}^k\tilde\Phi_{\mathfrak n}(z_v)+m\log q\cdot h\Bigl(\sum_{v=1}^k\|\bar z_v\|-h\Bigr)\\
 &\quad+2000(k+1)\bigl(k^3R^2\log(2H)+(kR)^2\log(2kR)\bigr)+100(kR)^2(1+\log d)^2 .
 \end{aligned}
\]
\end{proposition}

\begin{proof}
This is Proposition~\ref{lv:prop:level} (\S\ref{lv:sss:level}), which proves it with a smaller error term.
\end{proof}

Here $s\ne q^mN_v$, since $q^mN_v\in q\OO_F$ and $s\OO_F+q\OO_F=\OO_F$; so $C^{(m)}(s)$ is defined. It is a statement on the number field model of Definition~\ref{c0:def:char0data} alone, of the kind of Lemma~\ref{sg:inp:level} (the point $0$ with the nodes $N_v$, without the term $m\log q$) and of Proposition~\ref{an:inp:arch} (an archimedean term $\log u$ with the same coefficient).

In \cite{AAC} the pencil is evaluated at the point $s/q^m$ of $F$ with the nodes $N_v$; the $F$-linear bijection $P\mapsto\tilde P$, $\tilde P(X)=P(X/q^m)$, of $W_F^{[e]}$ satisfies $c_j(\tilde P;q^mN_v)=q^{-mj}c_j(P;N_v)$, so it maps the spaces $W_e$ of the nodes $N_v$ onto those of the nodes $q^mN_v$, and $\operatorname{ev}_{s/q^m}$ to $\operatorname{ev}_s$; so that value is $C^{(m)}(s)$.

\begin{lemma}[Fibres at rescaled nodes]\label{an:lem:fibreQ}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $k,R,H,N_v,z_v$ be as in Proposition~\ref{an:inp:level}, $Q\ge1$ an integer, $s\in\OO_F$ with $s\ne QN_v$ $(1\le v\le k)$, and $C^Q$ the pencil through the $z_v$ at the nodes $QN_v$, with $QH$ in place of $H$. Let $x=kR$ and $f_s,g_s,X_s$ be as in Proposition~\ref{bt:prop:fibre} for $C^Q$.

Then (1) and (2) of Proposition~\ref{bt:prop:fibre} hold, and for every pair $(P,\tau)$ with $P>2H$, $P\nmid Q$ and $\tau(s)-QN_v\in\W^\times$ $(1\le v\le k)$,
\[
 \operatorname{dist}\Bigl(C^Q(s)_P,\ \mathcal I\bigl(\overline{QN},((z_v)_P)_v;\bar\tau(s)\bigr)\Bigr)^2\le4x\,f_s(P,\tau).
\]
\end{lemma}

\begin{proof}
The $QN_v$ are distinct nonzero integers with $|QN_v|\le QH$; so (1) and (2) are Proposition~\ref{bt:prop:fibre}(1), (2) for $C^Q$. In the proof of Proposition~\ref{bt:prop:fibre}(3) the hypothesis $P>2H$ is used only to see that the images of the nodes in $\F_P$ are pairwise distinct. For the nodes $QN_v$ this holds, as $P\nmid Q$ and $0<|N_v-N_{v'}|\le2H<P$ give $P\nmid Q(N_v-N_{v'})$ $(v\ne v')$. The rest of that proof applies verbatim.
\end{proof}

\emph{Several pairs of covectors.} In Lemmas~\ref{an:lem:bary} and~\ref{an:lem:several}, $\operatorname{top},\operatorname{bot}:B\to\Sigma$ have $\operatorname{top}\sqcup\operatorname{bot}$ injective, $o$ is an order on $\Sigma$ with
\[
 o(\operatorname{bot}\beta)=\bigl(o(\operatorname{top}\beta)-1\bigr)_+\quad(\beta\in B),\qquad \mu=\#\{\beta\in B:o(\operatorname{top}\beta)\ge1\},\qquad r=|\delta_o|_G ,
\]
$\sigma$ is the involution of $\Sigma$ exchanging $\operatorname{top}\beta$ and $\operatorname{bot}\beta$ $(\beta\in B)$ and fixing the other covectors, $o''=o\circ\sigma$, and $T_t$ $(t\in\W)$ is the matrix of \S\ref{sssec:engine} for $(\operatorname{top},\operatorname{bot})$, with the covectors $M_{\operatorname{top}\beta}+tM_{\operatorname{bot}\beta}$ at $\operatorname{top}\beta$ and $M_x$ elsewhere. As in the proof of Lemma~\ref{sg:lem:pencilR}, $a=\delta_o$ has $a_x^{\ge l}=[o(x)\ge l+1]$, so for every $\beta$
\begin{equation}\label{an:eq:bowtie}
 a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta},\qquad a_{\operatorname{bot}\beta}^{\ge l}\le a_{\operatorname{top}\beta}^{\ge l},\qquad c_\kappa(a_{\operatorname{top}\beta})-c_\kappa(a_{\operatorname{bot}\beta})=\kappa\,[o(\operatorname{top}\beta)\ge1],
\end{equation}
and the sum over $\beta\in B$ of the last differences is $\mu\kappa$.

\begin{lemma}[Several pairs]\label{an:lem:bary}
Let $(P,\tau)\in\mathcal S$, $E$ jointly uniform, $M$ a nondegenerate matrix over $\W$ with covectors $\Sigma$, and $\xi_t=\xi_P(E,T_tM,\delta_o)$ $(t\in\W)$.
\begin{enumerate}
\item $\|\xi_t\|=r$, $r^2=\kappa\sum_xo(x)$ and $\langle\delta_o,\delta_{o''}\rangle_G=r^2-\mu\kappa$. If $t-t'\in\W^\times$, then $\langle\xi_t,\xi_{t'}\rangle=r^2-\mu\kappa$, and $\xi_t\boxplus\xi_{t'}=\xi_P(E,T_{t''}M,\delta_o+\delta_{o''})$ for every $t''\in\W$.
\item Let $k\ge2$, $N_1,\dots,N_k\in\Z$ distinct modulo $P$, $t\in\W$ with $t-N_v\in\W^\times$, and $c_v\in[0,1]$ with $c_1=c_2=1$. Then, with $\xi_{N_v}=\xi_{\tau(N_v)}$,
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(\bar N,(c_v\cdot\xi_{N_v})_v;\bar t\bigr),\ \Bigl(\sum_vc_v\Bigr)\cdot\xi_t\Bigr)\le\sqrt{2\mu\kappa} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Here $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization}, with the properties of Proposition~\ref{rp:inp:realization}.

(1) The matrices $T_tM$ are nondegenerate (Lemma~\ref{rp:lem:nondeg}(1)). By (R2), $\xi_t$ is normal and $\|\xi_t\|^2=|\delta_o|_G^2$. As $G_\kappa((x,j),(x',j'))=[x=x'](\min(j,j')+1)\kappa$, $|\delta_o|_G^2=\kappa\sum_xo(x)$ and $\langle\delta_o,\delta_{o''}\rangle_G=\kappa\sum_x\min(o(x),o''(x))$.

For $x\notin\operatorname{top}(B)\cup\operatorname{bot}(B)$, $o''(x)=o(x)$; for $\beta\in B$ with $j=o(\operatorname{top}\beta)$ the covectors $\operatorname{top}\beta$, $\operatorname{bot}\beta$ contribute $j+(j-1)_+$ to $\sum_xo(x)$ and $2(j-1)_+$ to $\sum_x\min(o(x),o''(x))$, and $j-(j-1)_+=[j\ge1]$. This gives the first assertions.

Let $t-t'\in\W^\times$, and let $W$ be the matrix with the covectors $M_{\operatorname{top}\beta}+tM_{\operatorname{bot}\beta}$ at $\operatorname{top}\beta$, $M_{\operatorname{top}\beta}+t'M_{\operatorname{bot}\beta}$ at $\operatorname{bot}\beta$ $(\beta\in B)$ and $M_x$ elsewhere.

It arises from $T_tM$ by multiplying the covectors $\operatorname{bot}\beta$ by $t'-t$ and adding the covector $\operatorname{top}\beta$ to the covector $\operatorname{bot}\beta$, for every $\beta$; so $W$ is nondegenerate.

The shear identity of (R2) with $i=0$ applies to a covector $\alpha$ sheared by a covector $\gamma$ at a weight $a$ with $a_\alpha^{\ge l}\le a_\gamma^{\ge l}$ for all $l$.
\begin{enumerate}
\item[(i)] At the weight $\delta_o$, by \eqref{eq:Runit} and the shear identity (covector $\operatorname{bot}\beta$ sheared by covector $\operatorname{top}\beta$, allowed by \eqref{an:eq:bowtie}), $\xi_t=\xi_P(E,W,\delta_o)$.
\item[(ii)] At the weight $\delta_{o''}$ the covectors $\operatorname{top}\beta$, $\operatorname{bot}\beta$ carry the weights $\delta_{o(\operatorname{bot}\beta)}$, $\delta_{o(\operatorname{top}\beta)}$. Subtracting the covector $\operatorname{bot}\beta$ of $W$ from the covector $\operatorname{top}\beta$ (allowed by \eqref{an:eq:bowtie}) gives the covector $(t-t')M_{\operatorname{bot}\beta}$, and dividing it by $t-t'$ \eqref{eq:Runit} gives a matrix $W'$ with $W'\circ\sigma=T_{t'}M$.

By the restriction identity of (R2) for the bijection $\sigma$ and $\delta_{o''}\circ(\sigma\times\mathrm{id})=\delta_o$,
\[
 \xi_P(E,W,\delta_{o''})=\xi_P(E,W',\delta_{o''})=\xi_{t'}.
\]
\item[(iii)] At the weight $\delta_o+\delta_{o''}$ the covectors $\operatorname{top}\beta$ and $\operatorname{bot}\beta$ carry the same weight, so the shear identity with $i=0$ and every $\chi\in\W$ applies in both directions.

Subtracting the covector $\operatorname{top}\beta$ from the covector $\operatorname{bot}\beta$, dividing the result by $t'-t$, and adding $t''-t$ times it to the covector $\operatorname{top}\beta$ gives $T_{t''}M$: $\xi_P(E,W,\delta_o+\delta_{o''})=\xi_P(E,T_{t''}M,\delta_o+\delta_{o''})$.
\end{enumerate}
By (i), (ii) and the Gram identity of (R2) at $W$, $\langle\xi_t,\xi_{t'}\rangle=\langle\delta_o,\delta_{o''}\rangle_G=r^2-\mu\kappa$; by (i), (ii), additivity and (iii),
\[
 \xi_t\boxplus\xi_{t'}=\xi_P(E,W,\delta_o+\delta_{o''})=\xi_P(E,T_{t''}M,\delta_o+\delta_{o''}).
\]

(2) We follow the proof of Proposition~\ref{rp:prop:R5}. Put $u_v=c_v\cdot\xi_{N_v}$, $h=\mathcal I(\bar N,u;\bar t)$, $z=\xi_t$, $c=\sum_{v\ge3}c_v$ and $V=\xi_{N_1}\boxplus\xi_{N_2}$. By Lemma~\ref{rp:lem:inner}(1), $\operatorname{dist}(u_v,\xi_{N_v})=(1-c_v)r$. By (R4) with $B$, $a=\delta_o$ (\eqref{an:eq:bowtie}), the nodes $N_v$, the point $t$ and the points $u_v$,
\[
 (c+2)r^2-\mu\kappa=\sum_vr\bigl(r-(1-c_v)r\bigr)-\mu\kappa\le\langle h,z\rangle .
\]
As $N_1-N_2\in\W^\times$, (1) gives $V=\xi_P(E,T_tM,\delta_o+\delta_{o''})$, and by (I1), (I2) of Proposition~\ref{rp:prop:interp}, as in the proof of Proposition~\ref{rp:prop:R5},
\[
 \operatorname{dist}(h,V)\le\sum_{v\ge3}\|u_v\|=cr.
\]
By the Gram identity of (R2) at $T_tM$ and (1),
\[
 \langle z,V\rangle=r^2+(r^2-\mu\kappa)=2r^2-\mu\kappa,\qquad \|V\|^2=r^2+r^2+2(r^2-\mu\kappa)=4r^2-2\mu\kappa .
\]
Lemma~\ref{rp:lem:rigid} with $\mu\kappa$ in place of $\kappa$ gives $\operatorname{dist}(h,(c+2)\cdot z)^2\le\|V\|^2+4r^2-4\langle z,V\rangle=2\mu\kappa$.
\end{proof}

\begin{lemma}[Several pairs: Gram relations, pencils, twists]\label{an:lem:several}
Assume (H$_{\rm sg}$) (\S\ref{sg:sss:zero}), and let $(\operatorname{top},\operatorname{bot})$, $o$ be as above with $\sum_xo(x)\le U$; for $w\in\OO_F^{\Sigma\times A}$ and $N\in\OO_F$ let $T_Nw$ be the matrix with the covectors $w_{\operatorname{top}\beta}+Nw_{\operatorname{bot}\beta}$ at $\operatorname{top}\beta$ and $w_x$ elsewhere.
\begin{enumerate}
\item Let $Z,w,R,D$ be as in Lemma~\ref{sg:lem:gramR}, $0\ne s\in\OO_F$, and $y,y'$ $(R,D)$-bounded with
\[
 \begin{gathered}
 \operatorname{Rl}(Z,w,\delta_o;\,y,e,p;\,m),\qquad \operatorname{Rl}(Z,T_sw,\delta_o;\,y',e',p';\,m'),\\
 p,p'\ge\pi,\qquad 64R(D+4R)+m+m'+2h_\infty(s)\le Q^{60}\mu .
 \end{gathered}
\]
Then $|\langle\bar y,\bar y'\rangle-(r^2-\mu\kappa)|\le er+e'(r+e)+\frac18$.
\item Lemma~\ref{sg:lem:pencilR} holds for $(\operatorname{top},\operatorname{bot})$ and $o$, in place of $(x_{\rm t},x_{\rm b})$ and an order with $o(x_{\rm t})=o(x_{\rm b})+1$.
\item Lemma~\ref{sg:lem:twist} holds for $(\operatorname{top},\operatorname{bot})$ and $o$, in place of $(\alpha,\gamma)$ and an order with $o(\alpha)=o(\gamma)+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As in the proof of Lemma~\ref{sg:lem:gramR}, choose a pair $(P,\tau)$ outside the exceptional sets there and, by Lemma~\ref{lem:pairs}(3) and \eqref{eq:nuh}, with $\tau(s)\in\W^\times$, and a reduction $E$ of $Z$ with closeness $\pi$. Put $M=\tau(w)$, $u=\xi_P(E,M,\delta_o)$ and $u'=\xi_P(E,\tau(T_sw),\delta_o)$; $\tau(T_sw)=T_{\tau(s)}M$.

By Lemma~\ref{an:lem:bary}(1) with $t=0$, $t'=\tau(s)$: $\|u\|=\|u'\|=r$ and $\langle u,u'\rangle=r^2-\mu\kappa$. The rest of the proof of Lemma~\ref{bt:lem:gram} uses of $u,u'$ only these three numbers and $\operatorname{m}(u)=\operatorname m(u')=0$, and applies verbatim.

(2) In the proof of Lemma~\ref{sg:lem:pencilR}, the order enters only through the application of (R4). By \eqref{an:eq:bowtie}, (R4) with $B$ gives $Kr^2-\mu\kappa\le\langle h,Y_s\rangle$, and as $\mu\le\sum_xo(x)\le U$,
\[
 \operatorname{dist}(h,K\cdot Y_s)^2\le2K\mu\kappa\le U^{14}\cdot\tfrac{82}{100}\lambda^2\le U^{15}\lambda^2,\qquad \operatorname{dist}(h,K\cdot Y_s)\le U^{15/2}\lambda\le\tfrac1{16}K\epsilon_1 ,
\]
as $16\le U^{1/2}$. The nondegeneracy of the $T_uM$ is Lemma~\ref{rp:lem:nondeg}(1), and the rest applies verbatim.

(3) In the proof of Lemma~\ref{sg:lem:twist} replace $w_{t_0}=\operatorname{diag}_\gamma(t_0)w$ by the matrix $w_{t_0}$ with the covectors $t_0w_{\operatorname{bot}\beta}$ at $\operatorname{bot}\beta$ $(\beta\in B)$ and $w_x$ elsewhere.

Then $T_Nw_{t_0}$ and the matrix $T_{t_0N}w$ with the covectors $\operatorname{bot}\beta$ multiplied by $t_0$ coincide: both have the covectors $w_{\operatorname{top}\beta}+Nt_0w_{\operatorname{bot}\beta}$, $t_0w_{\operatorname{bot}\beta}$ and $w_x$.

With \eqref{eq:Runit} for the units $\tau(t_0)$ and (2) in place of Lemma~\ref{sg:lem:pencilR}, the proof applies verbatim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{an:inp:pencil}]
\emph{Step 0: notation and constants.} Put $\Sigma=\Sigma_1\sqcup\Sigma_2$, $A=A_1\sqcup A_2$, $S_o=\sum_xo(x)$, and let $\mu$, $r$, $o''$ be as before Lemma~\ref{an:lem:bary}. Admissibility of $(z,o,D,c)$ gives
\[
 |A|+1\le N_1,\qquad z\ge t^2,\qquad S_o\le U,\qquad 4|D|\le UJ_1,\qquad c+10\le U.
\]
Let $Z$ be a uniform family of sizes $z$, $D_{\rm r}=\kappa D+c(h_1+h_2)$, and $y$ $(\rho_1,D_{\rm r})$-bounded with $\operatorname{Rl}(Z,w,\delta_o;y,e,100\pi;c\mu_1)$, $e=c\epsilon_1$. Then $0\le\deg y\le D_{\rm r}\le U\lambda^2J_1$ (Step~0 of the proof of Lemma~\ref{sg:inp:swap}) and $e\le U\epsilon_1=\lambda/U^4$.

If $\mu=0$, then $o=0$ on $\operatorname{top}(B)\cup\operatorname{bot}(B)$, so $\delta_o$ vanishes on the covectors $\operatorname{top}\beta$, and the shear identity of (R2) ($i=0$, $\chi=\tau(s)$, the covector $\operatorname{top}\beta$ sheared by $\operatorname{bot}\beta$, one $\beta$ at a time as in Lemma~\ref{rp:lem:nondeg}(2)) gives $\xi_P(E,\tau(T_sw),\delta_o)=\xi_P(E,\tau(w),\delta_o)$ for all pairs and all $E$; and $\tau(T_sw)$ is nondegenerate with $\tau(w)$.

So $y$ is realized by $(Z,T_sw,\delta_o)$ wherever it is realized by $(Z,w,\delta_o)$; as $Z$ was arbitrary, $\operatorname{Lift}_o(z,T_sw,o;D,c)$, and Lemma~\ref{sg:lem:ordcalc} (mono) gives the assertion. Assume $\mu\ge1$ from now on. Then $1\le S_o\le U$, and with $\frac13\lambda^2\le\kappa\le\frac38\lambda^2$,
\[
 \tfrac12\lambda\le r=\sqrt{\kappa S_o}\le\tfrac23U^{1/2}\lambda,\qquad 2e\le r .
\]
Put
\[
 \begin{gathered}
 L=8U^6,\qquad k_c=2+\tfrac12L,\qquad x=(L+2)\rho_1,\\
 N_v=-v\ \ (1\le v\le L+2),\qquad c_1=c_2=1,\qquad c_v=\tfrac12\ \ (v\ge3),
 \end{gathered}
\]
so $\sum_vc_v=k_c$. With \eqref{sg:eq:num}--\eqref{sg:eq:swJ}, $U^{60}\le t\le\lambda$, $J\le e^t$, $\lambda\le J$, $J_1\le UJ$ and $U\le t$:
\begin{equation}\label{an:eq:shnum}
 \begin{gathered}
 L+3\le9U^6,\qquad x\le18U^{15}\lambda,\qquad \log\bigl(18U^{19}\bigr)\le t^2,\qquad L+1+\sqrt{2U\kappa}\le\tfrac14k_c\epsilon_1,\\
 k_c D_{\rm r}+37x^2\bigl(2J_1+\log(2(L+2)x)\bigr)+8x^2J_1+18xU\le U^{32}\lambda^2J_1,\qquad 8xU^{32}\lambda^2J_1\le\tfrac12J^2,\\
 2000(L+3)\bigl((L+2)^3\rho_1^2\log(2L+4)+x^2\log(2x)\bigr)+100x^2U\le k_c\,h_1 .
 \end{gathered}
\end{equation}
Indeed, $\sqrt{2U\kappa}\le U^{1/2}\lambda$, $L+1\le U^7$ and $\frac14k_c\epsilon_1\ge U\lambda$; the left side of the second line is at most $5U^7\lambda^2J_1+37\cdot324U^{30}\lambda^2(3J_1)+2592U^{30}\lambda^2J_1+324U^{16}\lambda\le U^{32}\lambda^2J_1$, and $8xU^{32}\lambda^2J_1\le144U^{47}\lambda^3J_1$; the left side of the third line is at most $2000\,(9U^6)^4\cdot4U^{18}\lambda^2\cdot2t+33000U^{31}\lambda^2\le U^{44}\lambda^2t\le4U^3\lambda^2J_1\le k_c h_1$, as $U^{41}t\le t^2\le J$.

\emph{Step 1: shears.} For $N\in\Z$ with $|N|\le e^Y$ and $b\in A_2$ let $F^{N,b}$ be as in the hypothesis, and $\phi_N(v)_l=v_l+\sum_bF^{N,b}_lv_b$ $(l\in A_1)$, $\phi_N(v)_b=v_b$ $(b\in A_2)$. For $x'\in\Sigma_1$,
\[
 \sum_{l\in A_1}w^1_{x',l}\phi_N(v)_l=\sum_{l\in A_1}w^1_{x',l}v_l+\sum_{\beta:\operatorname{top}\beta=x'}N\sum_{b\in A_2}w^2_{\operatorname{bot}\beta,b}v_b ,
\]
and the covectors of $\Sigma_2$ involve only the coordinates $A_2$; so the transport of $w$ by $\phi_N$ is $T_Nw$. By Lemma~\ref{sg:lem:shearfam} with $u=2t^2$ there is $g(N)\in\mathcal G$ with
\[
 \Pr(g(N)\cdot Z\ne\phi_N(Z))\le N_1^2e^{-2t^2}\le\pi,
\]
and by Lemma~\ref{rp:lem:calcP}(4), $g(N)\cdot y$ is realized by $(Z,T_Nw,\delta_o)$ with error $e$ and closeness $99\pi$ wherever $y$ is realized as above.

\emph{Step 2: the pencils $C^Q$.} As in Step~2 of the proof of Lemma~\ref{an:lem:scaling}, Lemma~\ref{c0:lem:rnd} gives a $(\rho_1,\frac12D_{\rm r})$-bounded $y^\flat$ with $\operatorname{dist}(y^\flat,\frac12\cdot y)\le1$. Let $Q\ge1$ be an integer with $(L+2)Q\le e^Y$ and $s\ne QN_v$ for all $v$.

Put $z^Q_v=g(QN_v)\cdot y$ $(v\le2)$, $z^Q_v=g(QN_v)\cdot y^\flat$ $(v\ge3)$; they are $(\rho_1,c_vD_{\rm r})$-bounded with integer steps in $\mathfrak F^{\rm st}$ and $\deg z^Q_v\le c_vD_{\rm r}$.

Let $C^Q$ be the pencil through the $z^Q_v$ at the nodes $QN_v$ ($R=\rho_1$, $H=L+2$, with $Q(L+2)$ in place of $H$). By Lemma~\ref{an:lem:fibreQ}(2), $\log Q\le Y\le2J_1$, $h_\infty(s)\le Y$ and \eqref{an:eq:shnum}, $C^Q(s)$ is $(x,X^Q)$-bounded with integer steps in $\mathfrak F^{\rm st}$, $X^Q\le U^{32}\lambda^2J_1$, and the function $f^Q_s$ of Lemma~\ref{an:lem:fibreQ} satisfies (1), (2) of Proposition~\ref{bt:prop:fibre} with $X^Q$.

\emph{Claim.} If $Q=1$ or $Q$ is a power of a prime, then
\begin{equation}\label{an:eq:shreal}
 \operatorname{Rl}\bigl(Z,T_sw,k_c\,\delta_o;\ C^Q(s),\ k_c(c+\tfrac14)\epsilon_1,\ 99\pi;\ m_Q\bigr),\qquad m_Q=c\mu_1+1+J^2 .
\end{equation}
Put $\varepsilon'=1/(4x)$. By Lemma~\ref{lem:pairs}(2) and \eqref{an:eq:shnum}, $f^Q_s\le\varepsilon'$ on $\mathcal S$ outside $8xX^Q\le\frac12J^2$. By \eqref{eq:nuh}, $\nu(s-QN_v)\le h_\infty(s)+\log(1+Q(L+2))\le2Y+1\le5J_1$, so by Lemma~\ref{lem:pairs}(3) $\tau(s)-QN_v\in\W^\times$ for all $v$ outside $10(L+2)J_1\le\frac12J^2$.

By Lemma~\ref{lem:pairs}(4), $P\nmid Q$ outside $1$; and $P>2U^{13}\ge2(L+2)$ by \eqref{sg:eq:swnum}. Let $(P,\tau)$ be a pair outside $m_Q$ with these properties at which $y$ is realized, $E$ a reduction of $Z$ with closeness $99\pi$, $M=\tau(w)$ (nondegenerate), $\xi_t=\xi_P(E,T_tM,\delta_o)$, so that $\tau(T_Nw)=T_{\tau(N)}M$.

Put $Y_v=(g(QN_v)\cdot y)_P$, $q_v=(z^Q_v)_P$ and $\eta=\mathcal I(\overline{QN},(q_v)_v;\overline{\tau(s)})$. As in (a), (b) of Step~3 of the proof of Lemma~\ref{an:lem:scaling},
\begin{equation}\label{an:eq:shab}
 \operatorname{dist}(Y_v,\xi_{QN_v})\le e,\qquad \|Y_v\|=\|y\|,\qquad q_v=Y_v\ (v\le2),\qquad \operatorname{dist}(q_v,\tfrac12\cdot Y_v)\le1\ (v\ge3),
\end{equation}
so $\operatorname{dist}(q_v,c_v\cdot\xi_{QN_v})\le c_ve+[v\ge3]$. The $QN_v$ are distinct modulo $P$. By Lemma~\ref{an:lem:bary}(2), (I2) of Proposition~\ref{rp:prop:interp}, Lemma~\ref{an:lem:fibreQ} and \eqref{an:eq:shnum},
\[
 \operatorname{dist}\bigl(C^Q(s)_P,k_c\cdot\xi_{\tau(s)}\bigr)\le\sqrt{4x\varepsilon'}+\sum_v\bigl(c_ve+[v\ge3]\bigr)+\sqrt{2\mu\kappa}\le1+k_c e+L+\sqrt{2U\kappa}\le k_c\bigl(c+\tfrac14\bigr)\epsilon_1 ,
\]
and $k_c\cdot\xi_{\tau(s)}=\xi_P(E,\tau(T_sw),k_c\delta_o)$ by (R2). As $E$ was arbitrary, this is \eqref{an:eq:shreal}.

\emph{Step 3: the direction $y'$.} By \eqref{an:eq:shreal} for $Q=1$ ($s\ne N_v$ by hypothesis) and Lemma~\ref{sg:lem:finish} with $\vartheta=k_c$, $a=\delta_o$, $R=x$, $D=X^1/k_c\le U^{26}\lambda^2J_1$, $e=(c+\frac14)\epsilon_1$, $\phi=\mathrm{id}$, $g=1$, $p'=0$, there is a $(\rho_1,X^1/k_c)$-bounded $y'$, $X^1/k_c\le U^{26}\lambda^2J_1$, with $\operatorname{Rl}(Z,T_sw,\delta_o;y',(c+\frac34)\epsilon_1,99\pi;m_1)$.

By Lemma~\ref{sg:lem:gramR} and Lemma~\ref{an:lem:several}(1) ($R=\rho_1$, $D=U^{26}\lambda^2J_1$, $64\rho_1(D+4\rho_1)+c\mu_1+m_1+4J_1\le Q^{60}\mu$ by \eqref{sg:eq:swJ}), with $c+\frac34\le U$,
\begin{equation}\label{an:eq:shyy}
 \bigl|\|\bar y\|-r\bigr|\le U\epsilon_1,\qquad \|\bar y'\|\le r+U\epsilon_1,\qquad \langle\bar y,\bar y'\rangle\le r^2-\mu\kappa+2U\epsilon_1r+U^2\epsilon_1^2+\tfrac18 .
\end{equation}

\emph{Step 4: the prime $q$.} Let $g_{-v}$ $(1\le v\le L+2)$ be the functions of Lemma~\ref{an:lem:several}(3) for $Z,w,o,Y,y$, $e$, $p=100\pi$, $m_y=c\mu_1$, the shears of Step~1 and $t_0=-v$; here $-v$ has no prime factor $>U^{13}$ and $U^{13}v\le e^{t^2}\le e^Y$ by \eqref{an:eq:shnum}.

Lemma~\ref{lem:bertrand} with $y=e^{t^2/12}$ and $n=\lceil e^{5t^2/6}/2\rceil$ gives a set $\mathcal Q$ of at least $e^{3t^2/4}$ primes $q$ with $2U^{13}<q$ and $\log q\le t^2$. For a prime $q$ put
\[
 G(q)=B_q(U^6\cdot y,y')+3072\,U^{15}\sum_{v=1}^{L+2}g_{-v}(q)+v_q\bigl(N_{F/\Q}s\bigr).
\]
As in Step~5 of the proof of Lemma~\ref{sg:inp:swap}, with $R=U^6\rho_1$ and the degree bound $U^{26}\lambda^2J_1$ of $y'$, $\sum_{q\in T}\log q\cdot B_q(U^6\cdot y,y')\le U^7\lambda^2J_1+U^{26}\lambda^2J_1+8R(4R+1)\le2U^{26}\lambda^2J_1$ for every finite set $T$ of primes; $\sum_{q\in T}g_{-v}(q)\log q\le2U^{14}\lambda^2J_1$; and, as $s\ne0$,
\[
 \sum_qv_q(N_{F/\Q}s)\log q=\log|N_{F/\Q}s|\le d\,h_\infty(s)\le2^{U+1}J_1,
\]
since $d\le2^{v_F}\le2^U$ \eqref{sg:eq:U}. Hence
\[
 \sum_{q\in\mathcal Q}G(q)\log q\le2U^{26}\lambda^2J_1+6\cdot10^4U^{35}\lambda^2J_1+2^{U+1}J_1\le e^{6t}<\tfrac12e^{3t^2/4}\le\tfrac12|\mathcal Q| .
\]
As $\log q\ge\log2>\frac12$, some $q\in\mathcal Q$ has $G(q)<1$: $B_q(U^6\cdot y,y')<1$, $g_{-v}(q)\le U^{-15}/3072$ for all $v$, and $q\nmid N_{F/\Q}s$. A maximal ideal of $\OO_F$ containing $s$ and $q$ has norm a power of $q$ dividing $N_{F/\Q}s$; so $s\OO_F+q\OO_F=\OO_F$. As $s\ne0$, $\overline{|s|}\ge1$; let $m\ge1$ be the least integer with $2\overline{|s|}\le q^m$. Then $q^m\le2q\overline{|s|}$, and by $\log q\le t^2$, \eqref{an:eq:shnum} and the hypothesis on $Y$,
\begin{equation}\label{an:eq:shm}
 \log\bigl((L+2)q^m\bigr)\le\log\bigl(2(L+2)\bigr)+t^2+h_\infty(s)\le Y,\qquad 0<m\log q\le Y\le2J_1 .
\end{equation}
As $q\mid q^mN_v$, $s\ne q^mN_v$ for all $v$.

\emph{Step 5: the Busemann bound and the twists at $q$.} Put $\mathfrak n=\nu(m\bar y)\in X_q$ and $\delta=5U\epsilon_1$. As in Step~6 of the proof of Lemma~\ref{sg:inp:swap} (Lemma~\ref{c0:lem:cross} at $q$ with $w=y$, $\Theta=y'$, $N=U^6$),
\[
 b(y';\mathfrak n)\le m\,b,\qquad b=\langle\bar y,\bar y'\rangle+1+\frac{\|\bar y'\|^2}{2U^6} .
\]
For $1\le v\le L+2$, $vq^m\le e^Y$ by \eqref{an:eq:shm}, so Lemma~\ref{an:lem:several}(3) gives
\[
 \operatorname{dist}(\mathfrak n,\nu(m\,\overline{g(q^mN_v)\cdot y}))\le m\delta.
\]

\emph{Step 6: the pencil at $(s,q^m)$.} Put $C=C^{q^m}(s)$ and $z_v=z^{q^m}_v$. By Step~2, $C$ is $(x,U^{32}\lambda^2J_1)$-bounded, and \eqref{an:eq:shreal} holds with $m_q=m_{q^m}$. By Lemma~\ref{rp:lem:calcP}(2), $k_c\cdot y'$ is realized by $(Z,T_sw,k_c\delta_o)$ with error $k_c(c+\frac34)\epsilon_1$, closeness $99\pi$, outside $m_1$, and it is $(x,X^1)$-bounded, $X^1\le U^{32}\lambda^2J_1$.

By \eqref{sg:eq:swJ}, $64x(U^{32}\lambda^2J_1+4x)+m_1+m_q\le Q^{60}\mu$, and Lemma~\ref{sg:lem:gramR} gives
\[
 \operatorname{dist}(C,k_c\cdot y')\le k_c\bigl(2c+1\bigr)\epsilon_1+\tfrac12\le k_c\delta .
\]
\emph{Level inequality.} The filtration $m\cdot y$ is simple, $m\rho_1$-bounded with integer steps in $\mathfrak F^{\rm st}$. As $\overline{m\cdot y}=m\bar y$, Proposition~\ref{an:inp:level} with $L+2$ nodes $N_v$, $R=\rho_1$, $H=L+2<q$, the $z_v$, $q,m,s$ and $x=m\cdot y$, whose base point is $\nu(m\bar y)=\mathfrak n$, gives, with $h_C=\|\bar C\|$, $S=\sum_v\|\bar z_v\|$ and \eqref{an:eq:shnum},
\begin{equation}\label{an:eq:shlvl}
 \tilde\Phi_{\mathfrak n}(C)\le\sum_v\tilde\Phi_{\mathfrak n}(z_v)+m\log q\cdot h_C(S-h_C)+k_c\,h_1 .
\end{equation}
\emph{Norms at a pair.} As $(c+1)\mu_1\le J^6<|\mathcal S|_d$, Lemma~\ref{lem:pairs}(1) gives a pair $(P,\tau)$ as in the Claim of Step~2 for $Q=q^m$, and Lemma~\ref{sg:lem:red}(1) a reduction $E$ of $Z$ with closeness $\pi$; we use the notation of the Claim, with $\chi=C_P$, and put $\rho=\|y\|$. By \eqref{an:eq:shab}, $\rho\le r+e$, and by Lemma~\ref{an:lem:half} ($2e\le r$),
\[
 r-\operatorname{dist}(q_v,\xi_{q^mN_v})\ge\rho-2e\ \ (v\le2),\qquad r-\operatorname{dist}(q_v,\xi_{q^mN_v})\ge\frac\rho2-1-\frac{e^2}r\ \ (v\ge3).
\]
By (R4) with $B$, $a=\delta_o$ \eqref{an:eq:bowtie}, the nodes $q^mN_v$, the point $\tau(s)$ and the points $q_v$, then (IP) of Proposition~\ref{bt:prop:cat}, $\operatorname{dist}(\chi,\eta)\le1$ and $\langle\chi,\xi_{\tau(s)}\rangle=\langle\bar\chi,\xi_{\tau(s)}\rangle\le h_Cr$ (as in Step~5 of the proof of Lemma~\ref{an:lem:scaling}),
\[
 r\bigl(k_c\rho-4e-L\bigr)-Le^2-\mu\kappa\le\langle\eta,\xi_{\tau(s)}\rangle\le r\,h_C+r .
\]
As $\|\bar z_v\|\le\|z_v\|$, $\|y^\flat\|\le\frac12\rho+1$ and \eqref{an:eq:sciso}, $S\le k_c\rho+L$; hence $S-h_C\le\Delta:=4e+2L+1+(Le^2+\mu\kappa)/r$. By \eqref{an:eq:shreal}, $h_C\le\|\chi\|\le k_c(r+U\epsilon_1)$. If $S\le h_C$, then $h_C(S-h_C)\le0$; otherwise
\[
 \begin{gathered}
 h_C(S-h_C)\le k_c(r+U\epsilon_1)\Delta=k_c\mu\kappa+k_c\,\mathrm{err}_1,\\
 \mathrm{err}_1=(r+U\epsilon_1)(4e+2L+1)+\frac{U\epsilon_1}r\mu\kappa+\Bigl(1+\frac{U\epsilon_1}r\Bigr)Le^2 ,
 \end{gathered}
\]
and $\mathrm{err}_1\le5\lambda^2U^{-7/2}+\lambda^2U^{-3}+16\lambda^2U^{-2}\le17\lambda^2U^{-2}$, by $r\le\frac23U^{1/2}\lambda$, $r\ge\frac12\lambda$, $e\le\lambda U^{-4}$, $\mu\kappa\le\frac12U\lambda^2$ and $U^{11}\le\lambda$. So, in both cases, $h_C(S-h_C)\le k_c(\mu\kappa+\mathrm{err}_1)$.

\emph{Step 7: degree.} Lemma~\ref{sg:lem:busdeg} with $h=C$, $I=\{1,\dots,L+2\}$, $u_v=z_v$, $g_v=g(q^mN_v)$, the $c_v$ ($\sum_vc_v=k_c$), $a=1$ (by $\operatorname{dist}(z_v,\frac12\cdot g_v\cdot y)=\operatorname{dist}(y^\flat,\frac12\cdot y)\le1$ for $v\ge3$, \eqref{an:eq:sciso}), $\delta$ and $b$ of Step~5, $y'$, $G=k_c\,h_1+m\log q\cdot k_c(\mu\kappa+\mathrm{err}_1)$ by \eqref{an:eq:shlvl}, and $r_y=\|\bar y\|$ gives
\[
 \deg C\le\sum_v\deg z_v+G+m\log q\Bigl(k_c\bigl(b-r_y^2+2\delta r_y\bigr)+(L+2)r_y\Bigr).
\]
By \eqref{an:eq:shyy}, $r-U\epsilon_1\le r_y\le r+U\epsilon_1$, so, as in Step~7 of the proof of Lemma~\ref{sg:inp:swap},
\[
 b-r_y^2+2\delta r_y\le-\mu\kappa+14U\epsilon_1r+10U^2\epsilon_1^2+\tfrac98+\frac{(r+U\epsilon_1)^2}{2U^6}\le-\mu\kappa+10\lambda^2U^{-7/2},
\]
and $(L+2)r_y\le k_c\cdot2U^{1/2}\lambda\le k_c\lambda^2U^{-8}$. The terms $\pm k_c\mu\kappa$ cancel, and with \eqref{an:eq:shm}
\[
 m\log q\cdot k_c\bigl(17U^{-2}+10U^{-7/2}+U^{-8}\bigr)\lambda^2\le2J_1\cdot k_c\cdot18\lambda^2U^{-2}\le\tfrac12k_c\,h_2 .
\]
As $\sum_v\deg z_v\le k_c D_{\rm r}$,
\[
 0\le\deg C\le k_c\bigl(D_{\rm r}+h_1+\tfrac12h_2\bigr)\le k_c\,D_{\rm f},\qquad D_{\rm f}=\kappa D+(c+1)(h_1+h_2).
\]
\emph{Step 8: finishing.} By \eqref{an:eq:shreal}, $C$ is $(x,k_c D_{\rm f})$-bounded with $\operatorname{Rl}(Z,T_sw,k_c\delta_o;C,k_c(c+\frac14)\epsilon_1,99\pi;m_q)$. Lemma~\ref{sg:lem:finish} with $\vartheta=k_c$, $a=\delta_o$ ($|a|_1\le S_o\le U$), $D=D_{\rm f}\ge0$, $\phi=\mathrm{id}$, $g=1$, $p'=0$ gives a $(\rho_1,D_{\rm f})$-bounded $y''$ with $\operatorname{Rl}(Z,T_sw,\delta_o;y'',(c+\frac34)\epsilon_1,99\pi;m_q)$.

As in Step~8 of the proof of Lemma~\ref{sg:inp:swap}, Lemma~\ref{sg:lem:red} turns the closeness $99\pi$ into $100\pi$ with the additional error $\frac18\epsilon_1$, and $m_q=c\mu_1+1+J^2\le(c+1)\mu_1$; so $\operatorname{Rl}(Z,T_sw,\delta_o;y'',(c+1)\epsilon_1,100\pi;(c+1)\mu_1)$, and $y''$ is $(\rho_1,\kappa D+(c+1)h_2+(c+1)h_1)$-bounded. As $Z$ was arbitrary, this is $\operatorname{Lift}_o(z,T_sw,o;D,c+1)$.
\end{proof}

\subsection{Rules for lifted representatives}\label{an:sss:rules}
We prove four rules: change of the covectors by an adapted matrix, sums and removal of a covector in the form of Definition~\ref{sg:def:lift}, and the merging of two coordinates into one.

\begin{lemma}\label{an:lem:adapted}
Let $(P,\tau)\in\mathcal S$, $E$ jointly uniform, $M$ a nondegenerate matrix over $\W$ with covectors $\Sigma$, $o$ an order on $\Sigma$, and $G\in\W^{\Sigma\times\Sigma}$ with $\det G\in\W^\times$ and $G_{x,x'}\ne0\Rightarrow o(x)\le o(x')$. Then $GM$ is nondegenerate and $\xi_P(E,GM,\delta_o)=\xi_P(E,M,\delta_o)$.
\end{lemma}

\begin{proof}
For $a=\delta_o$, $a_x^{\ge l}=[o(x)\ge l+1]$; so $o(x)\le o(x')$ gives $a_x^{\ge l}\le a_{x'}^{\ge l}$ for all $l$, and by the shear identity of (R2) with $i=0$,
\begin{equation}\label{an:eq:el}
 \xi_P\bigl(E,M+\chi\,e_xM_{x'},\delta_o\bigr)=\xi_P(E,M,\delta_o)\qquad(x\ne x',\ o(x)\le o(x'),\ \chi\in\W).
\end{equation}
The zeroth components of $M+\chi e_xM_{x'}$ and $\operatorname{diag}(v)M$ $(v\in(\W^\times)^\Sigma)$ arise from those of $M$ by invertible operations on the left, so these matrices are nondegenerate. Let $\Sigma_k=o^{-1}(k)$ and $G_k=G|_{\Sigma_k\times\Sigma_k}$. Ordering $\Sigma$ by $o$, $G$ is block upper triangular, so $\det G=\prod_k\det G_k$ and every $\det G_k\in\W^\times$.

Let $D=\bigoplus_kG_k$ and $N=GD^{-1}-1$. In $(GD^{-1})_{x,x'}=\sum_yG_{x,y}(D^{-1})_{y,x'}$ the nonzero terms have $o(x)\le o(y)=o(x')$; so $(GD^{-1})_{x,x'}=0$ for $o(x)>o(x')$, and for $o(x)=o(x')=k$ it is the entry of $G_kG_k^{-1}=1$. Hence $N_{x,x'}=0$ unless $o(x)<o(x')$, and $G=(1+N)D$.

\emph{The factor $D$.} $\W$ is local. Each $G_k$ has a unit in each column modulo the maximal ideal; adding a covector with a unit entry in the first column to the first covector if necessary, Gaussian elimination writes $G_k$ as a product of a diagonal matrix of units and elementary matrices $1+\chi E_{x,x'}$ with $x\ne x'\in\Sigma_k$ (induction on $|\Sigma_k|$, the pivot being a unit of the first column); the order of the factors is immaterial, as each factor $F$ satisfies $\xi_P(E,FM',\delta_o)=\xi_P(E,M',\delta_o)$ for every nondegenerate $M'$.

By \eqref{eq:Runit} and \eqref{an:eq:el} (with $o(x)=o(x')$), $\xi_P(E,DM,\delta_o)=\xi_P(E,M,\delta_o)$, and $DM$ is nondegenerate.

\emph{The factor $1+N$.} Let $M'=DM$ and enumerate $\Sigma=\{x_1,\dots,x_k\}$ with $o(x_1)\le\dots\le o(x_k)$. Put $M^{(0)}=M'$ and let $M^{(i)}$ arise from $M^{(i-1)}$ by the shears $M_{x_i}\mapsto M_{x_i}+N_{x_i,x'}M_{x'}$ over the $x'$ with $o(x')>o(x_i)$.

These covectors $x'$ come after $x_i$ in the enumeration, so they are unchanged in $M^{(i-1)}$, and $M^{(k)}=(1+N)M'=GM$. By \eqref{an:eq:el},
\[
 \xi_P(E,GM,\delta_o)=\xi_P(E,M',\delta_o)=\xi_P(E,M,\delta_o),
\]
and $GM$ is nondegenerate.
\end{proof}

\begin{lemma}[Change of covectors]\label{an:lem:change}
Let $z\in\R^A$, $w\in\OO_F^{\Sigma\times A}$, $o$ an order on $\Sigma$, $D\in\R$, $c\in\N$ with $\operatorname{Lift}_o(z,w,o;D,c)$, and $g\in\OO_F^{\Sigma\times\Sigma}$ with $\det g\ne0$, $\nu(\det g)\le J_1$ and $g_{x,x'}\ne0\Rightarrow o(x)\le o(x')$. Then $\operatorname{Lift}_o(z,gw,o;D,c+1)$.
\end{lemma}

\begin{proof}
Let $Z$ be a uniform family of sizes $z$ and $y$ as in Definition~\ref{sg:def:lift}. By Lemma~\ref{lem:pairs}(3), $\tau(\det g)\in\W^\times$ on $\mathcal S$ outside $2J_1$. At a pair where moreover $y$ is realized by $(Z,w,\delta_o)$ with error $c\epsilon_1$ and closeness $100\pi$, Lemma~\ref{an:lem:adapted} with $G=\tau(g)$, $M=\tau(w)$ (so $\tau(gw)=GM$) shows that $\tau(gw)$ is nondegenerate and $\xi_P(E,\tau(gw),\delta_o)=\xi_P(E,\tau(w),\delta_o)$ for every jointly uniform $E$.

So $y$ is realized by $(Z,gw,\delta_o)$ with the same error and closeness on $\mathcal S$ outside $c\mu_1+2J_1\le(c+1)\mu_1$, and it is $(\rho_1,\kappa D+(c+1)(h_1+h_2))$-bounded.
\end{proof}

\begin{lemma}[Sums and removal of a covector]\label{an:lem:forms}
\begin{enumerate}
\item Assume the hypotheses of Lemma~\ref{sg:lem:sum}. Let $\operatorname{Lift}(z,w,a;D,c)$ and $\operatorname{Lift}(z',w',a';D',c')$ with $D,D'\ge0$, $|a|_1+|a'|_1\le U$, $c+c'\le U$ and $D+D'+(c+c'+1)h_1\le U\lambda^2J_1$. Then $\operatorname{Lift}(z\sqcup z',w\oplus w',a\sqcup a';D+D',c+c'+1)$.
\item Assume (H$_{\rm sg}$). Let $z,w,w',o,k$ be as in Lemma~\ref{sg:lem:rowrem}, with $|A|\le N_1$, $z_l\ge t^2$, $|\delta_o|_1\le U$, $c\le U$ and $D+ch_1\le U\lambda^2J_1$. If $\operatorname{Lift}(z,(w;w'),\delta_o;D,c)$, then $\operatorname{Lift}(z,w,\delta_{o|_\Sigma};D,c+2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The proof of Lemma~\ref{sg:lem:sum} with $B_1=D+ch_1$, $B_2=D'+c'h_1$, and with $8\rho_1(4\rho_1+1)\le160U^{18}\lambda^2\le h_1$ (as $160U^{21}\le J$) in place of $\le h_2$: $y=y_1\boxplus y_2$ is $(2\rho_1,D_y)$-bounded with $D_y=B_1+B_2+h_1=D+D'+(c+c'+1)h_1\le U\lambda^2J_1$, the exceptional pairs number $m_0\le\mu_1$, and the weights enter only through Lemma~\ref{rp:lem:calcP}(3) and $|a\sqcup a'|_1\le U$.

Lemma~\ref{sg:lem:finish} gives a $(\rho_1,D_y)$-bounded $y'$ with $\operatorname{Rl}(Z,w\oplus w',a\sqcup a';y',(c+c'+\frac34)\epsilon_1,100\pi;(c+c'+1)\mu_1)$.

(2) The proof of Lemma~\ref{sg:lem:rowrem} with $D_{\rm r}=D+ch_1$, the degree bound of $y$ in Definition~\ref{sg:def:lift}; the proof uses only $D_{\rm r}\le U\lambda^2J_1$. It gives a $(\rho_1,D_{\rm r}+h_1)$-bounded $y'$ with $\operatorname{Rl}(W,w\oplus0,\delta_{o|_\Sigma};y',(c+1)\epsilon_1,100\pi;(c+1)\mu_1)$, i.e.\ $\operatorname{Lift}(\hat z,w\oplus0,\delta_{o|_\Sigma};D,c+1)$, and the proof of Lemma~\ref{sg:lem:remove} (which keeps the bound of $y$ and adds $\epsilon_1$ to the error) gives $\operatorname{Lift}(z,w,\delta_{o|_\Sigma};D,c+2)$.
\end{proof}

\begin{lemma}[Merging two coordinates]\label{an:lem:merge}
Assume (H$_{\rm sg}$) (\S\ref{sg:sss:zero}). Let $z,z_1\in\R$, $u\in\N$ with $u\ge1$, $\log u+t^2\le z_1$, $z_1+t^2\le z$, $z_2=z-\log u\ge t^2$, $a\ge0$ a weight on $\{\ast\}\times\{0,\dots,n-1\}$ with $|a|_1\le U$, $D\in\R$ and $c\in\N$. If $\operatorname{Lift}((z_1,z_2),(1\ u),a;D,c)$, then $\operatorname{Lift}((z)_\ast,\mathbf 1,a;D,c+1)$.
\end{lemma}

\begin{proof}
Let $Z$ be a uniform family of size $(z)_\ast$. As in the proof of Lemma~\ref{sg:lem:remove}, there are independent $V_1,V_2$, uniform of sizes $z_1,z_2$ and depending on finite sets disjoint from one on which $Z$ depends. Put
\[
 B=\lfloor e^z\rfloor,\qquad B_i=\lfloor e^{z_i}\rfloor,\qquad L_1=2B_1+1,\qquad S=V_1+uV_2.
\]

\emph{Law of $S$.} We have $u\le e^{z_1-t^2}\le e^{-t^2}L_1$, $B_1\le e^{z-t^2}$, $u\le e^{z-2t^2}$ and $uB_2\ge e^z-u$. Put $m_0=uB_2-B_1$. For $|m|\le m_0$, every $v$ with $|m-uv|\le B_1$ has $|v|\le B_2$, so
\[
 \Pr(S=m)\ge(L_1/u-1)/(L_1(2B_2+1)).
\]
As $u(2B_2+1)\le2e^z+u\le(2B+1)(1+(u+1)/(2B+1))$ and $(u+1)/(2B+1)\le2e^{-2t^2}$,
\[
 \Pr(S=m)\ge\frac{(1-e^{-t^2})(1-2e^{-2t^2})}{2B+1}\ge\frac{1-2e^{-t^2}}{2B+1}\qquad(|m|\le\min(B,m_0)).
\]
The integers $m$ with $m_0<|m|\le B$ number at most $2(B-m_0)\le2(u+B_1)\le4e^{z-t^2}$. Hence the total variation distance between the laws of $S$ and $Z_\ast$ is $\sum_m(\Pr(Z_\ast=m)-\Pr(S=m))_+\le2e^{-t^2}+4e^{-t^2}\le\pi/4$.

\emph{Coupling.} Let $\Gamma=\{m\in\Z:|m|\le B_1+uB_2\}\supseteq\{-B,\dots,B\}$; the laws of $S$ and of $Z_\ast$ on $\Gamma$ take rational values, as $V_1,V_2$ are independent and uniform on finite sets. By Lemma~\ref{lem:tv}(3) for $Y=S$, $\mu=\operatorname{law}(S)$, $\nu=\operatorname{law}(Z_\ast)$ (with an auxiliary uniform variable $V_0$ on $\{0,\dots,M_0-1\}$ independent of $V_1,V_2,Z$, a coordinate of $\Omega$ outside finite sets on which $V_1,V_2,Z$ depend, as in the proof of Lemma~\ref{sg:lem:red}(1)) there is $X=\phi(S,V_0)$ with the law of $Z_\ast$, depending on a finite set, with $\Pr(X\ne S)\le\pi/4$.

By (H2) there is $\gamma\in\mathcal G$ with $\gamma\cdot Z_\ast=X$; so $\Pr(\gamma\cdot Z_\ast\ne S)\le\pi/4$.

\emph{Realization.} Let $y$ be $(\rho_1,D+ch_1)$-bounded with $\operatorname{Rl}((V_1,V_2),(1\ u),a;y,c\epsilon_1,100\pi;c\mu_1)$, and $y'=\gamma^{-1}\cdot y$. As in the proof of Lemma~\ref{sg:lem:finish}, by (G) and Lemma~\ref{bt:lem:bprops}(5), $y'$ is $(\rho_1,D+ch_1)$-bounded. Let $(P,\tau)$ be a pair at which $y$ is realized, and $E$ a reduction of $Z$ with closeness $100\pi$.

By the proof of Lemma~\ref{sg:lem:red}(1) there is a reduction $E_V$ of $(V_1,V_2)$ with closeness $\pi/4$. Let
\[
 \phi(v_1,v_2)=v_1+uv_2,\qquad E'=\gamma^{-1}\cdot\phi(E_V).
\]
By Lemma~\ref{rp:lem:unif}, $\phi(E_V)$ and $E'$ are jointly uniform, and
\[
 \Pr(E'\ne Z)=\Pr\bigl(\phi(E_V)\ne\gamma\cdot Z\bigr)\le\Pr\bigl(\phi(E_V)\ne S\bigr)+\Pr(S\ne\gamma\cdot Z)\le\frac\pi2,\qquad \Pr(E\ne E')\le101\pi ,
\]
inequalities of random variables taken modulo $P^n$. By the equivariance and pull identities of (R2), and (M3),
\[
 \operatorname{dist}\bigl(y'_P,\xi_P(E',\mathbf 1,a)\bigr)=\operatorname{dist}\bigl(\gamma^{-1}y_P,\gamma^{-1}\xi_P(E_V,(1\ u),a)\bigr)\le c\epsilon_1 .
\]
By Lemma~\ref{sg:lem:red}(2), $\operatorname{dist}(\xi_P(E',\mathbf 1,a),\xi_P(E,\mathbf 1,a))\le\frac18\epsilon_1$. So $\operatorname{Rl}((Z_\ast),\mathbf 1,a;y',(c+1)\epsilon_1,100\pi;c\mu_1)$, and $y'$ is $(\rho_1,D+(c+1)h_1)$-bounded.
\end{proof}

\subsection{One coordinate at the anchor sizes}\label{an:sss:digits}
We prove lifted representatives of one coordinate at the sizes $z_i=J_1-(\ell+4t^2)i$, $0\le i\le r$, for anchor data $(r,s,\ell)$. A uniform random integer of size $z$ is merged from two of sizes $\frac z2+3t^2$ and $z-\log\lfloor e^{z/2}\rfloor$ (Lemma~\ref{an:lem:split}); iterating $p_U$ times leads to sizes $\le J_1/U^4$, at which base representatives exist (Lemma~\ref{an:lem:leafbase}). The digit calculation will be used in \S\ref{an:sss:tree}.

For $z\in\R$ and $p\in\N$ let
\[
 \mathfrak T_0(z)=\{z\},\qquad \mathfrak T_{p+1}(z)=\mathfrak T_p\bigl(\tfrac z2+3t^2\bigr)\cup\mathfrak T_p\bigl(z-\log\lfloor e^{z/2}\rfloor\bigr),
\]
and, for anchor data $(r,s,\ell)$,
\begin{equation}\label{an:eq:sizes}
 z_i=J_1-(\ell+4t^2)\,i\quad(0\le i\le r),\qquad \mathfrak Z=\{t^2,3t^2\}\cup\bigcup_{0\le i\le r}\mathfrak T_{p_U}(z_i).
\end{equation}
A real $z'\ge t^2$ \emph{carries base representatives} if for every $0\le j<n$ and every uniform family $V$ of size $(z')_\ast$ there are $R\in\N$ and an $(R,\frac12h_1)$-bounded $y$ with $\operatorname{Rl}(V,\mathbf 1,\delta_j;y,\frac12\epsilon_1,100\pi;\frac12\mu_1)$. By Lemma~\ref{sg:lem:base}, $t^2$ and $3t^2$ carry base representatives.

\begin{lemma}\label{an:lem:numa}
Let $(r,s,\ell)$ be anchor data, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, and put $K_1=n(r+1)^n$. Then $H_{\rm a}\le\frac14J_1$, $\ell\le H_{\rm a}$ if $r\ge1$, $\frac12J_1\le z_i\le J_1$ $(i\le r)$, $2^{p_U}\cdot10t^2\le\frac12J_1$, $100U^{15}t^2\le J_1$, $r+1\le U$, $2^{r+1}+2\le N_1$, and
\[
 100\,n^2(c_{\rm a}+1)(r+1)^n\le U,\qquad 6n(p_U+1)^n\le c_{\rm a},\qquad 100\,(p_U+1)^n\le U,\qquad 24K_1\le U .
\]
For $0\le j\le n$ and $S\subseteq\{1,\dots,r\}$: $|\{I\in\mathcal P(S):|I|<j\}|\le(r+1)^n$ and $\sum_{I\in\mathcal P(S)}o_j(I)\le K_1$.
\end{lemma}

\begin{proof}
$4H_{\rm a}\le J_1$ is Lemma~\ref{sg:lem:anchornum}(A1$'$), and $\ell\le\ell r\le H_{\rm a}$ by (D2). By (D2), $(\ell+4t^2)i\le H_{\rm a}+4rt^2$, and $r+1\le U$ by \eqref{sg:eq:U} with $r'=r$; by \eqref{sg:eq:U} and \eqref{sg:eq:num}, $100U^{15}t^2\le U^{31}t^2\le t^3\le J\le J_1$; hence $z_i\ge J_1-\frac14J_1-4Ut^2\ge\frac12J_1$, and $z_i\le J_1$ as $\ell\ge0$.

As $2^{p_U}<8U^4$, $2^{p_U}\cdot10t^2\le80U^4t^2\le\frac12J_1$. As $r+1\le U$, $2^{r+1}+2\le2^U+2\le2^{U+2}=N_1$. By Lemma~\ref{sg:lem:anchornum}(A3), $100nM_{\rm a}\le U$, i.e.\ the first displayed inequality. The inequality $6n(p_U+1)^n\le c_{\rm a}$ is the definition of $c_{\rm a}$, and $100(p_U+1)^n\le U$ is \eqref{sg:eq:U} with $r'=0$, as $Q^{100}U_0\ge100$. $24K_1\le U$ follows from the first inequality, as $c_{\rm a}\ge1$.

Finally $|\{I:|I|<j\}|=\sum_{k<j}\binom{|S|}k\le\sum_{k<j}r^k\le(r+1)^{j}\le(r+1)^n$ for $r\ge1$ (and $\le1$ for $r=0$), and, as $o_j(I)\le j\le n$ and $o_j(I)=0$ for $|I|\ge j$, $\sum_Io_j(I)\le j(r+1)^n\le K_1$.
\end{proof}

\begin{lemma}\label{an:lem:leaves}
Let $p\in\N$ and $z\in\R$ with $2^p\cdot10t^2\le z$. Every $z'\in\mathfrak T_p(z)$ satisfies $2^{-p}z\le z'\le2^{-p}z+6t^2$. For $p\ge1$, the elements of $\mathfrak T_p(z)$ are the elements of $\mathfrak T_{p-1}(\frac z2+3t^2)$ and of $\mathfrak T_{p-1}(z-\log\lfloor e^{z/2}\rfloor)$, and both arguments lie in $[\frac z2,\frac z2+3t^2]$.
\end{lemma}

\begin{proof}
For $x\ge2$, $\lfloor e^{x/2}\rfloor\ge\frac12e^{x/2}$, so $x-\log\lfloor e^{x/2}\rfloor\in[\frac x2,\frac x2+\log2]$; and $\frac x2+3t^2\in[\frac x2,\frac x2+3t^2]$. The second assertion is the recursive definition of $\mathfrak T_p$ together with this, applied to $x=z\ge2^p\cdot10t^2\ge2$ $(p\ge1,\ t\ge1)$. We prove by induction on $p$, for all $z\ge2^p\cdot10t^2$,
\[
 z'\in\mathfrak T_p(z)\ \Longrightarrow\ 2^{-p}z\le z'\le2^{-p}z+3t^2\sum_{i<p}2^{-i}\le2^{-p}z+6t^2 .
\]
For $p=0$, $z'=z$. Let $z\ge2^{p+1}\cdot10t^2$ and $z'\in\mathfrak T_{p+1}(z)$; then $z'\in\mathfrak T_p(x)$ with
\[
 x\in\{\frac z2+3t^2,\,z-\log\lfloor e^{z/2}\rfloor\}\subseteq[\frac z2,\frac z2+3t^2],
\]
and $x\ge\frac z2\ge2^p\cdot10t^2$. By the induction hypothesis for $x$,
\[
 2^{-p-1}z\le2^{-p}x\le z'\le2^{-p}x+3t^2\sum_{i<p}2^{-i}\le2^{-p-1}z+3t^2\,2^{-p}+3t^2\sum_{i<p}2^{-i}=2^{-p-1}z+3t^2\sum_{i<p+1}2^{-i}.
\]
\end{proof}

\begin{lemma}[Base representatives at small sizes]\label{an:lem:leafbase}
Assume the hypotheses of Lemma~\ref{sg:inp:base}. Every $z\in\mathfrak Z$ with $t^2\le z\le J_1/U^4$ carries base representatives.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{sg:inp:base} in \S\ref{sg:sss:base} for the size $z\in\mathfrak Z$, with $V_z$ and $y_{z,l,j}$ of Proposition~\ref{sg:inp:interval} at $z$; that proof uses $z\in\{t^2,3t^2\}$ only through $z\ge t^2$ (Lemma~\ref{sg:lem:red}(1)) and through $z\le3t^2$ in the degree bounds of Steps~1--3. We indicate the changed estimates.

In Step~1, by $1+3/\sqrt t\le2$, $j+1\le n$, $c_l\le\lambda$, \eqref{sg:eq:h} and $K\le t^2$, $\sum_lc_lD'_l\le K(2n\lambda^2t^{-2}z+\lambda D_1)\le4n\lambda^2z+2\lambda^2J/t^{17}$. In Step~2,
\[
 \deg x_k\le D_z:=4n\lambda^2z+\frac{2\lambda^2J}{t^{17}}+1280\,t^8\lambda^2\le\frac{4n\lambda^2J_1}{U^4}+\frac{\lambda^2J}{U^4}\le\frac{\lambda^2J_1}{4U^3}=\frac14h_1 ,
\]
as $100n\le U$ and $U^4\le t$. In Step~3, with $R\le KR_0\le4t^3\lambda$, $\tau_0=\lambda/t^7$ and $X_{(k)}\le D_z\le\lambda^2J_1$, $m_k\le25RX_{(k)}/\tau_0^2\le100\,t^{17}\lambda J_1$, and $\sum_{k<K}m_k\le200\,t^{19}\lambda U_0J\le J^5$. Steps~4 and~5 do not depend on $z$. So, for a uniform $V$ of size $(z)_\ast$, there is a $(KR_0,\frac14h_1)$-bounded $y$ with $\operatorname{Rl}(V,\mathbf 1,\delta_j;y,e_{\rm b},J^{-1/3};J^5)$.

The end of the proof of Lemma~\ref{sg:lem:base} ($e_{\rm b}\le\frac12\epsilon_1$, $100\pi\le J^{-1/3}$, $J^5\le\frac12\mu_1$) gives the assertion.
\end{proof}

\begin{lemma}[Splitting a coordinate]\label{an:lem:split}
Assume the hypotheses of Lemmas~\ref{an:lem:forms}, \ref{an:lem:merge} and~\ref{an:lem:scaling}. Let $10t^2\le z\le2J_1$, $0\le j<n$, $u=\lfloor e^{z/2}\rfloor$, $z_1=\frac z2+3t^2$, $z_2=z-\log u$, and $c,c'\in\N$ with $c+c'+10\le U$.

Assume $\operatorname{Lift}((z_1),\mathbf 1,\delta_j;(j+1)\kappa_1z_1,c)$, and, if $j\ge1$, $\operatorname{Lift}((z_2),\mathbf 1,\delta_{j-1};j\kappa_1z_2,c')$; if $j=0$ let $c'=0$. Then $\operatorname{Lift}((z),\mathbf 1,\delta_j;(j+1)\kappa_1z,c+c'+6)$.
\end{lemma}

\begin{proof}
As $z/2\ge5t^2$, $u\ge1$ and $\frac z2-\log2\le\log u\le\frac z2$; so
\[
 \begin{gathered}
 z_2\in[\frac z2,\frac z2+\log2],\qquad z_2+2t^2\le z_1,\qquad z_2\ge t^2,\\
 \log u+t^2\le z_1,\qquad z_1+t^2\le z,\qquad \log u\le J_1.
 \end{gathered}
\]
Put $D_{\rm s}=(j+1)\kappa_1z_1+j\kappa_1z_2$; then
\[
 0\le D_{\rm s}\le2n\cdot\frac12\lambda^2\cdot2J_1=2n\lambda^2J_1.
\]

\emph{Step 1: sum.} If $j=0$, $\operatorname{Lift}((z_2),\mathbf 1,0;0,0)$ by Lemma~\ref{sg:lem:liftcalc}(2). Lemma~\ref{an:lem:forms}(1) ($|a_j|_1\le2$, $D_{\rm s}+(c+c'+1)h_1\le U\lambda^2J_1$) gives $\operatorname{Lift}((z_1,z_2),\mathbf 1\oplus\mathbf 1,a_j;D_{\rm s},c+c'+1)$, with $a_j$ as in Lemma~\ref{an:lem:scaling}.

\emph{Step 2: scaling.} Lemma~\ref{an:lem:scaling} with $A=\{\ast\}$, $w=\mathbf 1$ ($2D_{\rm s}\le U\lambda^2J_1$, $c+c'+1\le U$, $2\le N_1$) gives $\operatorname{Lift}((z_1,z_2),M_u(\mathbf 1),a_j;D_{\rm s}+\kappa_1\log u,c+c'+2)$; the covectors of $M_u(\mathbf 1)$ are $0=(1\ u)$ and $1=(0\ 1)$.

\emph{Step 3: removal of the covector $1$.} Let $o(0)=j+1$, $o(1)=j$, so $\delta_o=a_j$, and $k=(-u,1)$. Then
\[
 \begin{gathered}
 (1\ u)\cdot k=0,\qquad (0\ 1)\cdot k=1\ne0,\qquad h_\infty(1)=0,\\
 u\,e^{3t^2}\le e^{z_1},\qquad e^{3t^2}\le e^{z_2}.
 \end{gathered}
\]
Lemma~\ref{an:lem:forms}(2) ($D_{\rm s}+\kappa_1\log u+(c+c'+2)h_1\le U\lambda^2J_1$) gives $\operatorname{Lift}((z_1,z_2),(1\ u),\delta_{(0,j)};D_{\rm s}+\kappa_1\log u,c+c'+4)$.

\emph{Step 4: merging.} Lemma~\ref{an:lem:merge} gives $\operatorname{Lift}((z),\mathbf 1,\delta_j;D_{\rm s}+\kappa_1\log u,c+c'+5)$.

\emph{Step 5: degree.} If $j\ge1$,
\[
 D_{\rm s}+\kappa_1\log u-(j+1)\kappa_1z=\kappa_1\Bigl((j-1)\bigl(\tfrac z2-\log u\bigr)+3(j+1)t^2\Bigr)\le4n\kappa_1t^2\le h_1 ;
\]
if $j=0$,
\[
 D_{\rm s}+\kappa_1\log u=\kappa_1(\frac z2+3t^2+\log u)\le\kappa_1z+h_1.
\]
As $4n\lambda^2t^2\le\lambda^2J/U^3\le h_1$, Lemma~\ref{sg:lem:liftcalc}(1) gives the assertion.
\end{proof}

\begin{lemma}[Halving]\label{an:lem:halving}
Assume the hypotheses of Lemmas~\ref{an:lem:split} and~\ref{sg:lem:finish}, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$. Let $0\le p\le p_U$ and $2^p\cdot10t^2\le z\le2J_1$, and assume that every element of $\mathfrak T_p(z)$ carries base representatives. Then, for $0\le j<n$,
\[
 \operatorname{Lift}\bigl((z),\mathbf 1,\delta_j;(j+1)\kappa_1z,\ c_{p,j}\bigr),\qquad c_{p,j}=6(p+1)^{j+1}-5 .
\]
\end{lemma}

\begin{proof}
Induction on $p$. For $p=0$, $\mathfrak T_0(z)=\{z\}$, and the proof of Lemma~\ref{sg:lem:onecoord} (base representatives at $z$ and Lemma~\ref{sg:lem:finish}) gives $\operatorname{Lift}((z),\mathbf 1,\delta_j;0,1)$; as $(j+1)\kappa_1z\ge0$ and $c_{0,j}=1$, Lemma~\ref{sg:lem:liftcalc}(1) gives the assertion.

Let $p<p_U$ and $2^{p+1}\cdot10t^2\le z\le2J_1$. By Lemma~\ref{an:lem:leaves}, $z_1=\frac z2+3t^2$ and $z_2=z-\log\lfloor e^{z/2}\rfloor$ satisfy $2^p\cdot10t^2\le z_1,z_2\le2J_1$, and $\mathfrak T_p(z_1)\cup\mathfrak T_p(z_2)=\mathfrak T_{p+1}(z)$. By induction, $\operatorname{Lift}((z_1),\mathbf 1,\delta_j;(j+1)\kappa_1z_1,c_{p,j})$ and, for $j\ge1$, $\operatorname{Lift}((z_2),\mathbf 1,\delta_{j-1};j\kappa_1z_2,c_{p,j-1})$.

Put $c'=c_{p,j-1}$ for $j\ge1$ and $c'=0$ for $j=0$. As $c_{p,j}+c'+10\le12(p_U+1)^n\le U$ (Lemma~\ref{an:lem:numa}), Lemma~\ref{an:lem:split} gives $\operatorname{Lift}((z),\mathbf 1,\delta_j;(j+1)\kappa_1z,c_{p,j}+c'+6)$. For $j=0$, $c_{p,0}+6=6(p+2)-5=c_{p+1,0}$. For $j\ge1$, by $(p+2)^{j+1}\ge(p+1)^{j+1}+(j+1)(p+1)^j$,
\[
 c_{p,j}+c_{p,j-1}+6=6\bigl((p+1)^{j+1}+(p+1)^j\bigr)-4\le6(p+2)^{j+1}-6(p+1)^j-4\le c_{p+1,j} .
\]
Lemma~\ref{sg:lem:liftcalc}(1) gives the assertion for $p+1$.
\end{proof}

\begin{lemma}[One coordinate at the anchor sizes]\label{an:lem:digits}
Assume the hypotheses of Lemmas~\ref{an:lem:leafbase} and~\ref{an:lem:split}, $n\ge1$ and $J\ge Q_m\delta_F(E_n)$, and let $(r,s,\ell)$ be the anchor data fixed in \S\ref{an:sss:data}. For $0\le i\le r$ and $0\le j\le n$,
\[
 \operatorname{Lift}_o\bigl((z_i)_\ast,\mathbf 1,j;\ jz_i,\ c_{\rm a}\bigr).
\]
\end{lemma}

\begin{proof}
For $j=0$, Lemma~\ref{sg:lem:ordcalc}(2),(1). Let $1\le j\le n$ and $p=p_U$. By Lemma~\ref{an:lem:numa}, $2^p\cdot10t^2\le z_i\le J_1$; by Lemma~\ref{an:lem:leaves}, every $z'\in\mathfrak T_p(z_i)$ satisfies $t^2\le z'\le\frac{J_1}{4U^4}+6t^2\le\frac{J_1}{U^4}$, and $z'\in\mathfrak Z$, so $z'$ carries base representatives (Lemma~\ref{an:lem:leafbase}).

Lemma~\ref{an:lem:halving} gives $\operatorname{Lift}((z_i),\mathbf 1,\delta_{j-1};j\kappa_1z_i,c_{p,j-1})$ with $c_{p,j-1}\le6(p+1)^n\le c_{\rm a}$. As $j\kappa_1z_i=\kappa jz_i+jz_i\lambda^2/U\le\kappa jz_i+nh_2$ and $n\le c_{\rm a}$, $j\kappa_1z_i+c_{p,j-1}h_1\le\kappa jz_i+c_{\rm a}(h_1+h_2)$. By Lemma~\ref{sg:lem:liftcalc}(1) and $\delta_{j-1}=\delta_o$ for $o(\ast)=j$, this is the assertion.
\end{proof}

\subsection{The tree of subsets}\label{an:sss:tree}
We lift the matrices $T^S$ of \eqref{an:eq:deriv}, with the orders $o_j$, by induction on $S$.

\begin{lemma}[Trees]\label{an:lem:tree}
Assume the hypotheses of Lemma~\ref{an:lem:digits}, Lemma~\ref{an:inp:pencil}, and Lemma~\ref{sg:lem:sum}. Let $(r,s,\ell)$ be anchor data, $S\subseteq\{1,\dots,r\}$, $i\in\N$ and $0\le j\le n$ with $i+|S|\le r$. Put $z^{(i)}_I=J_1-(\ell+4t^2)(i+|I|)$ $(I\in\mathcal P(S))$. Then
\[
 \operatorname{Lift}_o\Bigl(z^{(i)},\ T^S,\ o_j;\ D^S_{i,j},\ c^S_j\Bigr),\qquad D^S_{i,j}=\sum_{I\in\mathcal P(S)}o_j(I)\,z^{(i)}_I,\qquad c^S_j=(c_{\rm a}+3)(|S|+1)^j-3 .
\]
\end{lemma}

\begin{proof}
We use Lemma~\ref{an:lem:numa}. All sizes satisfy $\frac12J_1\le z^{(i)}_I\le J_1$, as $i+|I|\le r$. Induction on $|S|$.

\emph{$S=\varnothing$.} $T^\varnothing=\mathbf 1$, $D^\varnothing_{i,j}=jz_i$ and $c^\varnothing_j=c_{\rm a}$; this is Lemma~\ref{an:lem:digits}.

\emph{From $S$ to $S'=S\sqcup\{a\}$.} Let $i+|S|+1\le r$. If $j=0$: $o_0=0$, and $\tau(T^{S'})$ is nondegenerate, since its zeroth components form a unitriangular matrix for an enumeration of $\mathcal P(S')$ by increasing size ($s_\varnothing=1$); Lemma~\ref{sg:lem:ordcalc}(2),(1) gives the assertion. Let $j=k+1\ge1$. By induction,
\[
 (\mathrm x):\ \operatorname{Lift}_o\bigl(z^{(i)},T^S,o_{k+1};D^S_{i,k+1},c^S_{k+1}\bigr),\qquad (\mathrm y):\ \operatorname{Lift}_o\bigl(z^{(i+1)},T^S,o_k;D^S_{i+1,k},c^S_k\bigr).
\]
\emph{Sum.} Here $D_{\rm x}=D^S_{i,k+1}$, $D_{\rm y}=D^S_{i+1,k}$ satisfy $0\le D_{\rm x}+D_{\rm y}\le2K_1J_1$, $\sum_Io_{k+1}(I)+\sum_Io_k(I)\le2K_1$, and $c_{\rm x}+c_{\rm y}\le2(c_{\rm a}+3)(r+1)^n\le6(c_{\rm a}+1)(r+1)^n$. Hence
\[
 \begin{gathered}
 |\delta_{o_{k+1}\sqcup o_k}|_1\le2K_1\le U,\qquad c_{\rm x}+c_{\rm y}\le U,\\
 2(\kappa(D_{\rm x}+D_{\rm y})+(c_{\rm x}+c_{\rm y}+1)h_2)\le(2K_1+2)\lambda^2J_1\le U\lambda^2J_1.
 \end{gathered}
\]
Lemma~\ref{sg:lem:sum} gives
\[
 \operatorname{Lift}_o\bigl(z^{(i)}\sqcup z^{(i+1)},\ T^S\oplus T^S,\ o_{k+1}\sqcup o_k;\ D_{\rm x}+D_{\rm y},\ c_{\rm x}+c_{\rm y}+2\bigr).
\]
\emph{Shear by $s_a$.} Apply Lemma~\ref{an:inp:pencil} with $w^1=w^2=T^S$, $B=\mathcal P(S)$, $\operatorname{top}(I)$ the covector $I$ of the first block, $\operatorname{bot}(I)$ the covector $I$ of the second block, $s=s_a$ and $Y=\ell+2t^2$.

The hypotheses hold: $o_k(I)=(o_{k+1}(I)-1)_+$; $|A_1|+|A_2|=2^{|S|+1}\le N_1$; the tuple is admissible, as $2^{|S|+1}+1\le N_1$, all sizes are $\ge t^2$, $2K_1+n\le U$, $4(D_{\rm x}+D_{\rm y})\le8K_1J_1\le UJ_1$ and $c_{\rm x}+c_{\rm y}+12\le U$; $s_a\ne v$ for $|v|\le U^{13}$ and $h_\infty(s_a)\le\ell$ by (D1), so $h_\infty(s_a)+2t^2\le Y\le H_{\rm a}+2t^2\le2J_1$; and for $|N|\le e^Y$ and $b\in\mathcal P(S)$, $F=Ne_b$ satisfies $\sum_lT^S_{I,l}F_l=NT^S_{I,b}$ and
\[
 |N|e^{z^{(i+1)}_b+2t^2}\le e^{\ell+4t^2+z^{(i+1)}_b}=e^{z^{(i)}_b}.
\]

This gives $\operatorname{Lift}_o(z^{(i)}\sqcup z^{(i+1)},T_{s_a}(T^S\oplus T^S),o_{k+1}\sqcup o_k;D_{\rm x}+D_{\rm y},c_{\rm x}+c_{\rm y}+3)$.

\emph{Relabeling.} Let $\beta:\mathcal P(S)\sqcup\mathcal P(S)\to\mathcal P(S')$ map $I$ in the first copy to $I$ and $I$ in the second copy to $I\sqcup\{a\}$; it is bijective. For $I,I'\in\mathcal P(S)$, by \eqref{an:eq:deriv},
\[
 T^{S'}_{I,I'}=T^S_{I,I'},\quad T^{S'}_{I,I'\sqcup a}=s_aT^S_{I,I'},\quad T^{S'}_{I\sqcup a,I'}=0,\quad T^{S'}_{I\sqcup a,I'\sqcup a}=T^S_{I,I'},
\]
which are the entries of $T_{s_a}(T^S\oplus T^S)$ at the target and source indices $\beta^{-1}(\cdot)$. Moreover $z^{(i)}_{I\sqcup a}=z^{(i+1)}_I$, $o_{k+1}(I\sqcup a)=o_k(I)$, so the sizes and the order are carried by $\beta$ to $z^{(i)}$ and $o_{k+1}$ on $\mathcal P(S')$, and $D_{\rm x}+D_{\rm y}=D^{S'}_{i,k+1}$.

Lemma~\ref{sg:lem:ordcalc}(4) for the bijection $\beta$ of covectors and Lemma~\ref{sg:lem:liftcalc}(3) for the bijection $\beta$ of columns give $\operatorname{Lift}_o(z^{(i)},T^{S'},o_{k+1};D^{S'}_{i,k+1},c_{\rm x}+c_{\rm y}+3)$. With $m=|S|$ and $(m+2)^{k+1}\ge(m+1)^{k+1}+(m+1)^k$,
\[
 c_{\rm x}+c_{\rm y}+3=(c_{\rm a}+3)\bigl((m+1)^{k+1}+(m+1)^k\bigr)-3\le c^{S'}_{k+1},
\]
and Lemma~\ref{sg:lem:ordcalc}(1) gives the assertion.
\end{proof}

\subsection{Proof of Lemma~\ref{sg:inp:anchor}}\label{an:sss:proof}
We prove Lemma~\ref{sg:inp:anchor}, under its hypotheses; they include those of Lemmas~\ref{an:lem:change}--\ref{an:lem:tree} and of Lemma~\ref{sg:inp:decr} ((G) of Proposition~\ref{bt:inp:building} holds by Proposition~\ref{bt:prop:building}, and (H2) of Proposition~\ref{c0:prop:model} is used as in the proof of Lemma~\ref{sg:inp:base}).

Let $(r,s,\ell)$ be the anchor data fixed in \S\ref{an:sss:data}, $r_{\rm a}=r$. Then $0\le r_{\rm a}\le40nv_F$, (A1) is (D2), and (A2) is (D3), since $\partial_\varnothing c=\sum_Ic_Is_I$. It remains to prove (A5). Fix $0\le j\le n$; the case $j=0$ is the case $j=0$ of the following argument. Let $\mathcal J=\mathcal J_j$, and let $g,\operatorname{rk},\delta_I,\omega_I$ be as in (D4) for $m=j$. Put
\[
 E_0=\sum_{I\in\mathcal J}(j-|I|)(\omega_I-\ell|I|)\le E_{\rm a}+T_{\rm a},\qquad S_0=\sum_{I\in\mathcal J}(j-|I|)\le K_1 ,\qquad c_1=(c_{\rm a}+3)(r+1)^j-2 .
\]
\emph{Step 1: the matrix $W$.} Lemma~\ref{an:lem:tree} with $S=\{1,\dots,r\}$ and $i=0$ (so $z^{(0)}=z^{\rm a}$) gives $\operatorname{Lift}_o(z^{\rm a},T,o_j;D_T,c_1-1)$, $T=T^S$, $D_T=\sum_Io_j(I)z^{\rm a}_I$. The order $o_j$ vanishes outside $\{\varnothing\}\sqcup\mathcal J$; Lemma~\ref{sg:lem:ordcalc}(4) for the inclusion of these covectors gives the same with $T|_{\{\varnothing\}\sqcup\mathcal J}$.

Let $\hat g=1\oplus g$ on $\{\varnothing\}\sqcup\mathcal J$. Then $\det\hat g=\det g\in\OO_F^\times$, so $|N_{F/\Q}\det\hat g|=1$ and $\nu(\det\hat g)=0$ \eqref{eq:hnu}, and $\hat g_{I,I'}\ne0$ implies $I=I'=\varnothing$ or $|I'|\le|I|$, i.e.\ $o_j(I)\le o_j(I')$. Lemma~\ref{an:lem:change} gives $\operatorname{Lift}_o(z^{\rm a},W,o_j;D_T,c_1)$ for $W=\hat g\,T|_{\{\varnothing\}\sqcup\mathcal J}$. By \eqref{an:eq:deriv}, for $c\in\Z^{\mathcal P_{\rm a}}$,
\begin{equation}\label{an:eq:Wrows}
 \sum_lW_{\varnothing,l}c_l=\partial_\varnothing c,\qquad \sum_lW_{I,l}c_l=(g\,\partial c)_I\quad(I\in\mathcal J),\qquad W_{\varnothing,\cdot}=u .
\end{equation}
\emph{Step 2: the invariant.} Enumerate $\mathcal J=\{I_1,\dots,I_K\}$ with $\operatorname{rk}I_1<\dots<\operatorname{rk}I_K$, and let $\Sigma_k=\{\varnothing,I_k,\dots,I_K\}$ $(1\le k\le K+1)$. For an order $o$ on $\Sigma_k$ with $o(\varnothing)=j$ put
\[
 D(o)=jJ_1+E_0+\sum_{I\in\Sigma_k\setminus\varnothing}o(I)\bigl(J_1-\omega_I\bigr),\qquad c(o)=c_1+10\Bigl(S_0-\sum_{I\in\Sigma_k\setminus\varnothing}o(I)\Bigr),
\]
and let $\mathrm P(k,o)$ be: $o(I)\le j$ $(I\in\Sigma_k)$, $\sum_{I\ne\varnothing}o(I)\le S_0$ and $\operatorname{Lift}_o(z^{\rm a},W|_{\Sigma_k},o;D(o),c(o))$. Under these conditions, by Lemma~\ref{an:lem:numa}, $|\omega_I|\le H_{\rm a}\le\frac14J_1$ and $|E_0|\le2K_1H_{\rm a}$,
\begin{equation}\label{an:eq:inv}
 \begin{gathered}
 4|D(o)|\le4\Bigl(nJ_1+\frac{K_1J_1}2+\frac{5K_1J_1}4\Bigr)\le12K_1J_1\le UJ_1,\\
 c(o)+10\le3(c_{\rm a}+1)(r+1)^n+10K_1+10\le U .
 \end{gathered}
\end{equation}
\emph{Step 3: start.} Let $o^0=o_j|_{\Sigma_1}$. Then $\sum_{I\ne\varnothing}o^0(I)=S_0$, $c(o^0)=c_1$, and, as $o_j(I)z^{\rm a}_I=(j-|I|)(J_1-\ell|I|-4t^2|I|)\le(j-|I|)\bigl((\omega_I-\ell|I|)+(J_1-\omega_I)\bigr)$ for $I\in\mathcal J$, $D_T\le D(o^0)$. By Step~1 and Lemma~\ref{sg:lem:ordcalc}(1), $\mathrm P(1,o^0)$.

\emph{Step 4: decrement.} Let $\mathrm P(k,o)$ with $k\le K$ and $o(I_k)\ge1$, and put $I=I_k$, $Y=J_1-\omega_I-(4r+6)t^2$. We apply Lemma~\ref{sg:inp:decr} to $\Sigma_k$, $W|_{\Sigma_k}$, $x_0=I$, $\delta=\delta_I$. Its hypotheses: $(z^{\rm a},o,D(o),c(o))$ is admissible and $|\mathcal P_{\rm a}|+2\le N_1$, $\sum_xo(x)+2n\le K_1+3n\le U$ by \eqref{an:eq:inv} and Lemma~\ref{an:lem:numa}; $\delta_I\ne0$ and $h_\infty(\delta_I)\le H_{\rm a}\le J_1$; $Y\ge J_1-\frac14J_1-5Ut^2\ge U^{15}t^2$ and $Y\le J_1+H_{\rm a}\le2J_1$.

For $|N|\le e^Y$ let $c$ be as in (D4) for $I$ and $N$. By \eqref{an:eq:Wrows}, $\sum_lW_{x,l}c_l=[x=I]N\delta_I$ for $x\in\Sigma_k$, since $\partial_\varnothing c=0$ and $\operatorname{rk}x>\operatorname{rk}I$ for $x\in\Sigma_k\setminus\{\varnothing,I\}$. As $H_{\rm a}\le J_1-(4r+6)t^2$ and $e^{t^2}\ge2$,
\[
 |c_J|\,e^{\ell|J|}\le e^{Y+\omega_I}+e^{H_{\rm a}}\le2e^{J_1-(4r+6)t^2}\le e^{J_1-(4r+5)t^2},\quad\text{so}\quad |c_J|\,e^{5t^2}\le e^{J_1-\ell|J|-4rt^2}\le e^{z^{\rm a}_J}.
\]
Lemma~\ref{sg:inp:decr} gives $\operatorname{Lift}_o(z^{\rm a},W|_{\Sigma_k},o-e_I;D(o)-Y,c(o)+9)$, and Lemma~\ref{sg:lem:ordcalc}(3) the same with $D(o)-Y-U^{30}t^2$ and $c(o)+10$. As $U^{30}\ge4r+6$, $D(o)-Y-U^{30}t^2\le D(o)-(J_1-\omega_I)=D(o-e_I)$, and $c(o)+10=c(o-e_I)$. By Lemma~\ref{sg:lem:ordcalc}(1), $\mathrm P(k,o-e_I)$.

\emph{Step 5: removal of a covector.} Let $\mathrm P(k,o)$ with $o(I_k)=0$. Lemma~\ref{sg:lem:ordcalc}(4) for the inclusion $\Sigma_{k+1}\subset\Sigma_k$ gives $\mathrm P(k+1,o|_{\Sigma_{k+1}})$, as $D$ and $c$ do not change.

\emph{Step 6: end.} By Steps~3--5 and induction, $\mathrm P(K+1,o)$ for the order $o(\varnothing)=j$ on $\Sigma_{K+1}=\{\varnothing\}$. As $W|_{\{\varnothing\}}=u$, with the covector $\varnothing$ in the place of the covector of $u$ (Lemma~\ref{sg:lem:ordcalc}(4)), this is $\operatorname{Lift}_o(z^{\rm a},u,j;jJ_1+E_0,c_1+10S_0)$. Here $jJ_1+E_0\le jJ_1+E_{\rm a}+T_{\rm a}$, and, as $c_{\rm a}\ge1$,
\[
 c_1+10S_0\le(c_{\rm a}+3)(r+1)^n+10n(r+1)^n\le\bigl(3n(c_{\rm a}+1)+5n(c_{\rm a}+1)\bigr)(r+1)^n\le12M_{\rm a} .
\]
Lemma~\ref{sg:lem:ordcalc}(1) gives (A5). \qed

\section{Existence of anchor data}\label{ad:ss:anchordata}
\sectionopening{We reduce Proposition~\ref{an:inp:data} of \S\ref{an:sss:data} (existence of anchor data, Definition~\ref{an:def:data}) to three assertions on conductors and flags (Propositions~\ref{ad:inp:conductor}--\ref{ad:inp:flag}), which are proved in \S\ref{af:ss:flags}; the result is Proposition~\ref{ad:prop:data}. The anchor family consists of $4n$ copies of a family $s=(s_1,\dots,s_r)$ with $r\le9v_F$. In \S\ref{ad:sss:defs} we fix the notions: lifting families, bases with bounded trace duals, families satisfying the basis condition, sizes of integer polynomials, and flags in the polynomial form and in the form of (D4). In \S\ref{ad:sss:calc} we prove the calculus of sizes, the representation of an element of $\OO_F$ with the coefficient bound of (D3), and the stability of lifting families under integer translations. In \S\ref{ad:sss:code} we construct $v_F+1$ elements whose products contain a basis with bounded trace dual. In \S\ref{ad:sss:kernel} we prove a criterion for lifting families by duality, in \S\ref{ad:sss:digits} we represent residues and multiples of a nonzero element, in \S\ref{ad:sss:denom} we construct a common denominator and a multiplier, and in \S\ref{ad:sss:lifting} we apply the criterion to a family of at most $7v_F$ elements (Proposition~\ref{ad:prop:lifting}). In \S\ref{ad:sss:present} we construct a family satisfying the basis condition through a given element. In \S\ref{ad:sss:copies} we pass from a flag in the polynomial form for $s$ to a flag in the form of (D4) for the family of copies. The proof of Proposition~\ref{ad:prop:data} is in \S\ref{ad:sss:proof}. The constants $v_F,L_F,H_F(U)$ are those of \S\ref{ss:single}, $\mu_F$ is as in \eqref{eq:muF}, and $H_{\rm a},T_{\rm a},E_{\rm a}$ are as in Lemma~\ref{sg:inp:anchor}.}

\subsection{Families, bases with bounded trace duals and flags}\label{ad:sss:defs}
We fix the notation of \S\ref{ad:ss:anchordata}, define the objects of the construction and state Proposition~\ref{ad:prop:data} and the assertions it depends on.

Let $d=[F:\Q]$. For $x\in F$ let $\overline{|x|}=\max_\phi|\phi(x)|$, the maximum over the embeddings $\phi:F\to\mathbb C$; this extends the house of \S\ref{ssec:primesnotation}, and
\begin{equation}\label{ad:eq:house}
 \overline{|x+y|}\le\overline{|x|}+\overline{|y|},\qquad \overline{|xy|}\le\overline{|x|}\,\overline{|y|},\qquad |\operatorname{Tr}_{F/\Q}x|\le d\,\overline{|x|},\qquad \overline{|x|}\ge1\ \ (0\ne x\in\OO_F).
\end{equation}
We write $\operatorname{Tr}=\operatorname{Tr}_{F/\Q}$, $\mathfrak D_F$ for the different, $[r]=\{1,\dots,r\}$ and $\mathcal P[r]$ for the set of subsets of $[r]$. We use
\begin{equation}\label{ad:eq:LF}
 e^{L_F}=3\mu_Fe^{\delta_F}=6d^2e^{2\delta_F}\ge6,\qquad d\le2^{v_F-2},\qquad 1+\log d\le v_F-1,\qquad v_F\ge2,\qquad L_F\ge1 .
\end{equation}
For a family $s=(s_1,\dots,s_r)\in\OO_F^r$, $J\subseteq[r]$ and $c\in\Z^{\mathcal P[r]}$ put
\[
 s_J=\prod_{i\in J}s_i,\qquad \langle c,s\rangle=\sum_{J\subseteq[r]}c_Js_J\in\OO_F ,
\]
so that $\langle c,s\rangle=\partial_\varnothing c$ in the notation \eqref{an:eq:deriv}. For $\ell\in\R$ put $|c|_\ell=\max_J|c_J|e^{\ell|J|}$.

\begin{definition}\label{ad:def:family}
Let $s\in\OO_F^r$ and $\Lambda\in\R$. The family $s$ is a \emph{lifting family of exponent $\Lambda$} if:
\begin{enumerate}
\item[(L1)] every $x\in\OO_F$ is $x=\langle c,s\rangle$ with $c\in\Z^{\mathcal P[r]}$ and $|c_J|\le e^\Lambda(1+\overline{|x|})$ for all $J$;
\item[(L2)] for every $x\in\R^{\mathcal P[r]}$ with $\sum_Jx_J\phi(s_J)=0$ for all embeddings $\phi:F\to\mathbb C$ there is $c\in\Z^{\mathcal P[r]}$ with $\langle c,s\rangle=0$ and $|x_J-c_J|\le e^\Lambda$ for all $J$.
\end{enumerate}
\end{definition}

A lifting family of exponent $\Lambda$ is a lifting family of every exponent $\Lambda'\ge\Lambda$.

\begin{definition}\label{ad:def:frame}
Let $G>0$. A \emph{basis with bounded trace dual of size $G$} is a family $b_1,\dots,b_d\in\OO_F$ with $\overline{|b_i|}\le2G$ for which there are $b'_1,\dots,b'_d\in F$ with
\[
 \operatorname{Tr}(b'_ib_j)=[i=j],\qquad \overline{|b'_i|}\le\frac4G\qquad(1\le i,j\le d).
\]
\end{definition}

The trace identities imply that $b$ and $b'$ are dual bases of $F$ over $\Q$ for the trace form, so
\begin{equation}\label{ad:eq:dual}
 x=\sum_{i=1}^d\operatorname{Tr}(b'_ix)\,b_i=\sum_{i=1}^d\operatorname{Tr}(xb_i)\,b'_i\qquad(x\in F).
\end{equation}

\begin{definition}\label{ad:def:framed}
Let $s\in\OO_F^r$ and $\ell,\Lambda\in\R$. The family $s$ is \emph{of type $(\ell,\Lambda)$} if:
\begin{enumerate}
\item[(F1)] $s$ is a lifting family of exponent $\Lambda$;
\item[(F2)] $\overline{|s_i|}\le e^\ell$ for $1\le i\le r$;
\item[(F3)] $\ell\ge0$, $\ell r\le\Lambda$ and $L_F+4(1+\log d)^2+r\le\Lambda$;
\item[(F4)] there are $G>0$ and $c^1,\dots,c^d\in\Z^{\mathcal P[r]}$ with $|c^i|_\ell\le2G$ such that $(\langle c^i,s\rangle)_{1\le i\le d}$ is a basis with bounded trace dual of size $G$.
\end{enumerate}
\end{definition}

\begin{definition}\label{ad:def:sizes}
Let $\Z[X]=\Z[X_1,\dots,X_r]$ and $\OO_F[X]=\OO_F[X_1,\dots,X_r]$; for $\mu\in\N^r$ put $|\mu|=\sum_i\mu_i$, and write $\eta=\sum_\mu\eta_\mu X^\mu$. Let $(X)$ be the ideal $(X_1,\dots,X_r)$, and $A_m=\{\mu\in\N^r:1\le|\mu|<m\}$.
\begin{enumerate}
\item A polynomial $P\in\Z[X]$ \emph{has size $(\ell,k;B)$} if $\deg_{X_i}P\le k$ for all $i$ and $|P_\mu|e^{\ell|\mu|}\le B$ for all $\mu$.
\item For $\eta\in\OO_F[X]$ and $m\in\N$ put $|\eta|_{\ell,m}=\max_{|\mu|<m}\overline{|\eta_\mu|}\,e^{\ell|\mu|}$ and $\|\eta\|_\ell=\sum_\mu\overline{|\eta_\mu|}\,e^{\ell|\mu|}$.
\item For $s\in\OO_F^r$ and $P\in\Z[X]$, $P(s+X)\in\OO_F[X]$ is the polynomial $P(s_1+X_1,\dots,s_r+X_r)$, and $I_s=\{P\in\Z[X]:P(s)=0\}$.
\item For $\Phi\in\OO_F[X]^r$ and $\eta\in\OO_F[X]$, $\eta\circ\Phi=\eta(\Phi_1,\dots,\Phi_r)$.
\end{enumerate}
\end{definition}

\begin{definition}\label{ad:def:pflag}
Let $s\in\OO_F^r$, $m,k\in\N$ and $\ell,H,E\in\R$. A \emph{polynomial flag of $s$ at $m$ with $(k,\ell,H,E)$} consists of $\Phi,G\in\OO_F[X]^r$, a map $\rho:\N^r\to\N$ injective on $A_m$, elements $0\ne\delta_\mu\in\OO_F$ and reals $\omega_\mu$ $(\mu\in A_m)$ with:
\begin{enumerate}
\item[(P1)] $\Phi_i(0)=G_i(0)=0$ for all $i$, and $\eta\circ G\circ\Phi\equiv\eta\equiv\eta\circ\Phi\circ G\pmod{(X)^m}$ for all $\eta\in\OO_F[X]$;
\item[(P2)] $\overline{|\delta_\mu|}\le e^H$ and $|\omega_\mu|\le H$ for $\mu\in A_m$;
\item[(P3)] for all $\mu\in A_m$ and $N\in\Z$ there is $P\in I_s$ of size $(\ell,k;|N|e^{\omega_\mu}+e^H)$ such that, with $\eta=P(s+X)\circ\Phi$,
\[
 \eta_\mu=N\delta_\mu,\qquad \eta_\nu=0\quad(\nu\in A_m,\ \rho(\nu)>\rho(\mu));
\]
\item[(P4)] $\sum_{\mu\in A_m}(m-|\mu|)(\omega_\mu-\ell|\mu|)\le E$.
\end{enumerate}
\end{definition}

\begin{definition}\label{ad:def:sflag}
Let $s\in\OO_F^r$, $m\in\N$, $\ell,H,E\in\R$ and $\mathcal J_m=\{I\subseteq[r]:1\le|I|<m\}$. A \emph{subset flag of $s$ at $m$ with $(\ell,H,E)$} consists of a matrix $g\in\OO_F^{\mathcal J_m\times\mathcal J_m}$, an injective map $\operatorname{rk}:\mathcal J_m\to\N$, elements $0\ne\delta_I\in\OO_F$ and reals $\omega_I$ $(I\in\mathcal J_m)$ with
\[
 \det g\in\OO_F^\times,\quad g_{I,I'}\ne0\Rightarrow|I'|\le|I|,\quad \overline{|\delta_I|}\le e^{H},\quad |\omega_I|\le H,\quad \sum_{I\in\mathcal J_m}(m-|I|)\bigl(\omega_I-\ell|I|\bigr)\le E,
\]
such that for all $I\in\mathcal J_m$ and $N\in\Z$ there is $c\in\Z^{\mathcal P[r]}$ with
\[
 \langle c,s\rangle=0,\qquad (g\,\partial c)_I=N\delta_I,\qquad (g\,\partial c)_{I'}=0\ \ (\operatorname{rk}I'>\operatorname{rk}I),\qquad |c|_\ell\le|N|e^{\omega_I}+e^{H},
\]
where $\partial_Ic=\sum_{J\supseteq I}c_Js_{J\setminus I}$ as in \eqref{an:eq:deriv} and
\[
 (g\,\partial c)_I=\sum_{I'\in\mathcal J_m}g_{I,I'}\partial_{I'}c.
\]
\end{definition}

So (D4) of Definition~\ref{an:def:data} asserts a subset flag of $s$ at every $m\le n$ with $(\ell,H_{\rm a},E_{\rm a}+T_{\rm a})$. A subset flag with $(\ell,H,E)$ is a subset flag with $(\ell,H',E')$ for $H'\ge H$, $E'\ge E$.

The following three assertions, on the conductor and the flags, are used in this section; they are proved in \S\ref{af:ss:flags}, whose arguments use only \eqref{ad:eq:house}, \eqref{ad:eq:LF}, \eqref{ad:eq:trace}, Definitions~\ref{ad:def:family}--\ref{ad:def:pflag} and Lemmas~\ref{ad:lem:calc} and~\ref{ad:lem:value} of the present subsection.

\begin{proposition}[Conductor polynomials]\label{ad:inp:conductor}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$ and $\delta\in\mathfrak D_F$ with $\overline{|\delta|}\le e^\Lambda$. For every $i\in[r]$ there is $P\in\Z[X]$ of size $(\ell,4;e^{40\Lambda})$ with $P(s+X)\equiv\delta X_i\pmod{(X)^2}$.
\end{proposition}

\begin{proof}
Proved in \S\ref{af:sss:conductor}.
\end{proof}

\begin{proposition}[The element $\theta$]\label{ad:inp:theta}
Let $0\ne\delta\in\OO_F$. There is $\theta\in\OO_F$ with $\overline{|\theta|}\le\mu_F\,\overline{|\delta|}^2$ and the following property. Let $s\in\OO_F^r$, $i_1\in[r]$ and $v\in\Z$ with $s_{i_1}=\theta+v$, such that every $x\in\OO_F$ is $\langle c,s\rangle$ for some $c\in\Z^{\mathcal P[r]}$ and such that for every $i\in[r]$ there is $P\in\Z[X]$ with $P(s+X)\equiv\delta X_i\pmod{(X)^2}$.

Then for every $i\in[r]$ there are $a\in\OO_F$ and $P\in\Z[X]$ with $P(s+X)\equiv X_i-aX_{i_1}\pmod{(X)^2}$.
\end{proposition}

\begin{proof}
Proved in \S\ref{af:sss:theta}.
\end{proof}

\begin{proposition}[Polynomial flags]\label{ad:inp:flag}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$, $i_1\ne i_2$ in $[r]$, $m\in\N$, and $0\ne\delta\in\OO_F$ with $\overline{|\delta|}\le e^{L_F}$. Assume that for every $i\in[r]$ there are $P,P'\in\Z[X]$ and $a\in\OO_F$ with
\[
 P(s+X)\equiv\delta X_i,\qquad P'(s+X)\equiv X_i-aX_{i_1}\pmod{(X)^2}.
\]
Then there is a polynomial flag of $s$ at $m$ with
\[
 \bigl(4m,\ \ell,\ 500(m+1)^5(\Lambda+v_F),\ m^5L_F+40m^4(r+v_F)(r+1)^m\bigr).
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{af:sss:flag}.
\end{proof}

\begin{proposition}[Anchor data]\label{ad:prop:data}
Let $n\ge1$ and $U\ge1$ be integers. There are anchor data $(r,s,\ell)$ in the sense of Definition~\ref{an:def:data}; they depend only on $F$, $n$ and $U$. More precisely, $r=4nr'$ with $r'\le9v_F$, and $s$ consists of $4n$ copies of a family in $\OO_F^{r'}$ of type $\bigl(\ell,\,2\cdot10^6v_F^2(L_F+\log(U^{13}+1))\bigr)$.
\end{proposition}

The proof is given in \S\ref{ad:sss:proof}.

\subsection{Sizes, values and translations}\label{ad:sss:calc}
Using the notation of \S\ref{ad:sss:defs}, we prove three elementary lemmas: the calculus of sizes for the substitution $X\mapsto s+X$ and for products, the representation of $x\in\OO_F$ by a family satisfying the basis condition with a coefficient bound linear in $\overline{|x|}$, and the stability of lifting families under translation of the members by integers and under enlargement.

\begin{lemma}[Calculus of sizes]\label{ad:lem:calc}
Let $s\in\OO_F^r$ and $\ell\in\R$ with $\overline{|s_i|}\le e^\ell$ for all $i$, $k,k',m\in\N$ and $B,B'\in\R$.
\begin{enumerate}
\item[(a)] If $P\in\Z[X]$ has size $(\ell,k;B)$, then $\|P(s+X)\|_\ell\le e^{2kr}B$; in particular $|P(s+X)|_{\ell,m}\le e^{2kr}B$.
\item[(b)] If $P,P'\in\Z[X]$ have sizes $(\ell,k;B)$ and $(\ell,k';B')$, then $PP'$ has size $(\ell,k+k';e^{kr}BB')$.
\item[(c)] If $c\in\Z^{\mathcal P[r]}$ and $|c|_\ell\le B$, then $P=\sum_Jc_J\prod_{i\in J}X_i$ has size $(\ell,1;B)$ and $P(s)=\langle c,s\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{ad:eq:house}, $\|\cdot\|_\ell$ is subadditive and submultiplicative on $\OO_F[X]$, with $\|a\|_\ell=\overline{|a|}$ for $a\in\OO_F$ and $\|X_i\|_\ell=e^\ell$. A polynomial with $\deg_{X_i}P\le k$ for all $i$ has at most $(k+1)^r\le e^{kr}$ monomials, each of degree $|\mu|\le kr$.

(a) $\|s_i+X_i\|_\ell\le2e^\ell$, so
\[
 \|P(s+X)\|_\ell\le\sum_\mu|P_\mu|\,(2e^\ell)^{|\mu|}\le(k+1)^r\,2^{kr}\max_\mu|P_\mu|e^{\ell|\mu|}\le e^{2kr}B .
\]
(b) $\deg_{X_i}(PP')\le k+k'$, and $(PP')_\mu=\sum_{\alpha+\beta=\mu}P_\alpha P'_\beta$ has at most $(k+1)^r$ nonzero terms, each with
\[
 |P_\alpha P'_\beta|e^{\ell|\mu|}=|P_\alpha|e^{\ell|\alpha|}|P'_\beta|e^{\ell|\beta|}\le BB'.
\]

(c) The monomial $\prod_{i\in J}X_i$ has degree $|J|$ and partial degrees at most $1$.
\end{proof}

\begin{lemma}[Values]\label{ad:lem:value}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$. Every $x\in\OO_F$ is $x=\langle c,s\rangle$ with $c\in\Z^{\mathcal P[r]}$ and
\[
 |c|_\ell\le8d^2\,\overline{|x|}+e^{2\Lambda}.
\]
\end{lemma}

\begin{proof}
Let $G,c^i$ be as in (F4), $b_i=\langle c^i,s\rangle$, $b'_i$ as in Definition~\ref{ad:def:frame}, $q_i=\operatorname{Tr}(b'_ix)\in\Q$ and $y_J=\sum_iq_ic^i_J\in\R$. By \eqref{ad:eq:dual}, for every embedding $\phi$,
\[
 \sum_Jy_J\phi(s_J)=\sum_iq_i\phi(b_i)=\phi(x).
\]
By (L1) there is $c^0\in\Z^{\mathcal P[r]}$ with $\langle c^0,s\rangle=x$. Then $\sum_J(y_J-c^0_J)\phi(s_J)=0$ for all $\phi$, and (L2) gives $c^*$ with $\langle c^*,s\rangle=0$ and $|y_J-c^0_J-c^*_J|\le e^\Lambda$. Put $c=c^0+c^*$; then $\langle c,s\rangle=x$. By \eqref{ad:eq:house}, $|q_i|\le d\,\overline{|b'_i|}\,\overline{|x|}\le4d\,\overline{|x|}/G$, hence
\[
 |y_J|e^{\ell|J|}\le\sum_i|q_i|\cdot2G\le8d^2\,\overline{|x|},\qquad |c_J|e^{\ell|J|}\le|y_J|e^{\ell|J|}+e^{\Lambda+\ell r}\le8d^2\,\overline{|x|}+e^{2\Lambda},
\]
by $\ell\ge0$ and $\ell r\le\Lambda$ (F3).
\end{proof}

\begin{lemma}[Translations]\label{ad:lem:extend}
Let $s\in\OO_F^r$ be a lifting family of exponent $\Lambda$, $e:[r]\to[r']$ injective, $v\in\Z^r$, $s'\in\OO_F^{r'}$ and $\ell\ge1$ with
\[
 s'_{e(i)}=s_i+v_i,\quad |v_i|\le e^\ell\ \ (i\in[r]),\qquad \overline{|s'_j|}\le e^\ell\ \ (j\in[r']),\qquad \ell r'\le\Lambda .
\]
Then $s'$ is a lifting family of exponent $10\Lambda+5$.
\end{lemma}

\begin{proof}
We have $r\le r'\le\ell r'\le\Lambda$ and $\ell r\le\Lambda$.

\emph{A representation.} Let $x\in\OO_F$ and $c$ as in (L1) for $s$. For $J\subseteq[r]$,
\[
 s_J=\prod_{i\in J}(s'_{e(i)}-v_i)=\sum_{K\subseteq J}s'_{e(K)}\prod_{i\in J\setminus K}(-v_i),
\]
so $x=\langle c',s'\rangle$ with
\[
 c'_L=\sum_J\sum_{K\subseteq J,\,e(K)=L}c_J\prod_{i\in J\setminus K}(-v_i).
\]
There are at most $2^r\cdot2^r$ pairs $(J,K)$, so
\begin{equation}\label{ad:eq:ext1}
 |c'_L|\le4^re^{\ell r}e^\Lambda(1+\overline{|x|})\le e^{2r+\ell r+\Lambda}(1+\overline{|x|})\le e^{4\Lambda}(1+\overline{|x|}).
\end{equation}
This is (L1) for $s'$ with exponent $4\Lambda\le10\Lambda+5$.

\emph{(L2).} Let $x\in\R^{\mathcal P[r']}$ with $\sum_Jx_J\phi(s'_J)=0$ for all $\phi$. Let $n_J$ be an integer nearest to $x_J$ and $y=\langle n,s'\rangle$. Then $\phi(y)=\sum_J(n_J-x_J)\phi(s'_J)$ and
\[
 \overline{|y|}\le2^{r'}e^{\ell r'}\le e^{r'+\ell r'}\le e^{2\Lambda}.
\]
By \eqref{ad:eq:ext1} there is $c'$ with $\langle c',s'\rangle=y$ and $|c'_J|\le e^{4\Lambda}(1+e^{2\Lambda})\le2e^{6\Lambda}$. Then $c=n-c'$ has $\langle c,s'\rangle=0$ and
\[
 |x_J-c_J|\le\frac12+2e^{6\Lambda}\le3e^{6\Lambda}\le e^{10\Lambda+5}.
\]
\end{proof}

\subsection{Elements carrying a basis with bounded trace dual}\label{ad:sss:code}
We construct $v_F+1$ elements of $\OO_F$ of a given size $g$, balanced in the sense of \S\ref{ssec:primesnotation}, such that $d$ integer combinations of their products form a basis with bounded trace dual.

For an infinite place $v$ let $\sigma_v:F\to F_v\subseteq\mathbb C$ be an embedding inducing $v$, so $|x|_v=|\sigma_v(x)|$ and
\begin{equation}\label{ad:eq:trace}
 \operatorname{Tr}(x)=\sum_{v\mid\infty}m_v\operatorname{Re}\sigma_v(x),\qquad \overline{|x|}=\max_v|x|_v\le\sum_{v\mid\infty}m_v|x|_v\qquad(x\in F).
\end{equation}

\begin{lemma}[Balanced elements carrying a basis with bounded trace dual]\label{ad:lem:code}
Let $w=v_F$ and $g\in\N$ with $g\ge8wd\mu_F$. There are $t=(t_1,\dots,t_{w+1})\in\OO_F^{w+1}$ and $c^1,\dots,c^d\in\Z^{\mathcal P[w+1]}$ with
\[
 \frac g2\le|\phi(t_j)|\le2g\quad(\text{all }\phi,\ 1\le j\le w+1),\qquad |c^i|_{\log(2g)}\le2G,\qquad G=(2g)^{w}g,
\]
such that $(\langle c^i,t\rangle)_{1\le i\le d}$ is a basis with bounded trace dual of size $G$.
\end{lemma}

\begin{proof}
\emph{The elements.} The number of infinite places is at most $d\le2^w$ \eqref{ad:eq:LF}; fix an injective map $v\mapsto\epsilon(v)\in\{\pm1\}^w$ on them, and put $\iota_v=1$ for $v$ real, $\iota_v=\sqrt{-1}$ for $v$ complex. Lemma~\ref{lem:covering} with $I=\OO_F$ and $N_v=1$ gives $t_1,\dots,t_{w+1}\in\OO_F$ with
\begin{equation}\label{ad:eq:tj}
 |\sigma_v(t_j)-\epsilon_j(v)g|\le\mu_F\quad(1\le j\le w),\qquad |\sigma_v(t_{w+1})-\iota_vg|\le\mu_F\qquad(v\mid\infty).
\end{equation}
As $g\ge16\mu_F$,
\[
 \frac g2\le g-\mu_F\le|\sigma_v(t_j)|\le g+\mu_F\le2g.
\]

\emph{The combinations.} Let $\mathcal K=\{(u,a):u\mid\infty,\ 0\le a<m_u\}$, so $|\mathcal K|=d$. For $k=(u,a)\in\mathcal K$ put $A_j=\epsilon_j(u)$, $B_j=g$ for $j\le w$, $(A_{w+1},B_{w+1})=(0,g)$ if $a=0$ and $(1,0)$ if $a=1$, and
\[
 b_k=\prod_{j=1}^{w+1}(A_jt_j+B_j)=\langle c^k,t\rangle,\qquad c^k_J=\prod_{j\in J}A_j\prod_{j\notin J}B_j,\qquad |c^k_J|(2g)^{|J|}\le g^{w+1-|J|}(2g)^{|J|}\le2G .
\]
Let $e_k(v)=0$ for $v\ne u$, $e_k(u)=1$ if $a=0$ and $e_k(u)=\sqrt{-1}$ if $a=1$ (then $u$ is complex). Put $\gamma_j=2g$ for $j\le w$, $\gamma_{w+1}=g$, and $\tau_j=A_j\epsilon_j(v)g+B_j$ $(j\le w)$, $\tau_{w+1}=A_{w+1}\iota_vg+B_{w+1}$. Then $\tau_j\in\{0,2g\}$ for $j\le w$, with $\tau_j=2g$ for all $j\le w$ exactly when $\epsilon(v)=\epsilon(u)$, i.e.\ $v=u$; and $\tau_{w+1}=g$ or $\iota_vg$.

Hence $|\tau_j|\le\gamma_j$, $\prod_j\tau_j=Ge_k(v)$, and by \eqref{ad:eq:tj}, $|\sigma_v(A_jt_j+B_j)-\tau_j|\le\mu_F$. With $\vartheta=\mu_F/g\le1/(8wd)$,
\[
 \bigl|\sigma_v(b_k)-Ge_k(v)\bigr|=G\,\Bigl|\prod_j\frac{\sigma_v(A_jt_j+B_j)}{\gamma_j}-\prod_j\frac{\tau_j}{\gamma_j}\Bigr|\le G\bigl((1+\vartheta)^{w+1}-1\bigr)\le2(w+1)\vartheta\,G\le\frac{3G}{8d},
\]
by $(1+\vartheta)^{w+1}\le e^{(w+1)\vartheta}\le1+2(w+1)\vartheta$ (as $(w+1)\vartheta\le1$) and $2(w+1)\le3w$. In particular $\overline{|b_k|}\le G+\frac38G\le2G$.

\emph{The dual basis.} Let $x\in F$. By \eqref{ad:eq:trace}, $\operatorname{Tr}(xb_k)=\sum_vm_v\operatorname{Re}(\sigma_v(x)\sigma_v(b_k))$. The terms with $Ge_k(v)$ in place of $\sigma_v(b_k)$ give $M_k=Gm_u\operatorname{Re}(\sigma_u(x)e_k(u))$; for $u$ real $|M_{(u,0)}|=G|x|_u$, and for $u$ complex $|M_{(u,0)}|+|M_{(u,1)}|=2G(|\operatorname{Re}\sigma_u(x)|+|\operatorname{Im}\sigma_u(x)|)\ge2G|x|_u$. Therefore
\begin{equation}\label{ad:eq:frameineq}
 \sum_{k\in\mathcal K}|\operatorname{Tr}(xb_k)|\ge G\sum_vm_v|x|_v-\sum_vm_v|x|_v\Bigl(\sum_k\bigl|\sigma_v(b_k)-Ge_k(v)\bigr|\Bigr)\ge\frac58\,G\sum_vm_v|x|_v .
\end{equation}
So $x\mapsto(\operatorname{Tr}(xb_k))_k$ is injective on $F$; hence $(b_k)$ is a basis of $F$ over $\Q$ and has a dual basis $(b'_k)$ for the trace form. By \eqref{ad:eq:trace} and \eqref{ad:eq:frameineq} for $x=b'_i$,
\[
 \overline{|b'_i|}\le\frac8{5G}\sum_k|\operatorname{Tr}(b'_ib_k)|\le\frac4G.
\]
After an enumeration of $\mathcal K$ by $\{1,\dots,d\}$, $(b_k)$ is a basis with bounded trace dual of size $G$.
\end{proof}

\subsection{A criterion for lifting families}\label{ad:sss:kernel}
Using the notation of \S\ref{ssec:covering}, we prove that the kernel of an integer matrix is dense in the real kernel at an explicit scale when the integer vectors near the image of the transposed matrix annihilate it, and we deduce a criterion for lifting families in terms of approximations of linear forms by traces.

\begin{lemma}[Kernels]\label{ad:lem:kernel}
Let $M\in\Z^{d'\times N}$ and $\varepsilon>0$. Assume that every $\xi\in\Z^N$ for which there is $y\in\R^{d'}$ with $|\xi_j-\sum_iy_iM_{ij}|\le\varepsilon$ for all $j$ satisfies $\sum_j\xi_jk_j=0$ for all $k\in\Z^N$ with $Mk=0$. Then for every $x\in\R^N$ with $Mx=0$ there is $k\in\Z^N$ with $Mk=0$ and $|x_j-k_j|\le N^2/\varepsilon$ for all $j$.
\end{lemma}

\begin{proof}
Let $V=\{x\in\R^N:Mx=0\}$ with the Euclidean norm of $\R^N$, $n=\dim V$ and $L=V\cap\Z^N$. We may assume $n\ge1$. As $M$ has rational entries, $V$ is spanned by rational vectors, each of which has a nonzero integer multiple in $L$; so $L$ is a lattice in $V$. The orthogonal complement of $V$ is $\{yM:y\in\R^{d'}\}$.

Let $0\ne z\in V$ with $\langle z,k\rangle\in\Z$ for all $k\in L$. The group $\Z^N/L$ is torsion free (if $mk\in L$ with $m\ne0$, then $Mk=0$), hence free, and $L$ is a direct summand of $\Z^N$; so the homomorphism $k\mapsto\langle z,k\rangle$, $L\to\Z$, extends to $\Z^N$, i.e.\ there is $\xi\in\Z^N$ with $\langle\xi,k\rangle=\langle z,k\rangle$ for $k\in L$.

Then $\xi-z$ is orthogonal to $L$, hence to $V$, and $\xi-z=yM$ for some $y$. If $|z_j|\le\varepsilon$ for all $j$, the hypothesis gives $\langle z,k\rangle=\langle\xi,k\rangle=0$ for all $k\in L$, so $z\in V\cap V^\perp=0$. Hence $\|z\|\ge\max_j|z_j|>\varepsilon$.

So every nonzero vector of the dual lattice of $L$ in $V$ has norm at least $\varepsilon$, and Lemma~\ref{lem:transference} (whose proof applies to a lattice in a Euclidean space of any dimension $n$) with $\rho=1/\varepsilon$ gives for $x\in V$ some $k\in L$ with
\[
 \max_j|x_j-k_j|\le\|x-k\|\le\frac12n^{3/2}/\varepsilon\le N^2/\varepsilon.
\]
\end{proof}

\begin{lemma}[Criterion]\label{ad:lem:criterion}
Let $s\in\OO_F^r$, $G>0$, $e:[a]\to[r]$ injective, $t=(s_{e(j)})_{j\in[a]}$, and $c^1,\dots,c^d\in\Z^{\mathcal P[a]}$ with $|c^i_J|\le2G$ such that $b_i=\langle c^i,t\rangle$ has a dual basis $(b'_i)$ for the trace form with $\overline{|b'_i|}\le4/G$. Let $\eta_0>0$, $C\ge0$, $R\ge\max_J\overline{|s_J|}$ and $\Lambda\in\R$ with
\[
 \eta_0(1+CR)<1,\qquad 4^r/\eta_0\le e^\Lambda,\qquad 8d^2\le e^\Lambda .
\]
Assume that for every $\Q$-linear map $Y:F\to\R$, every $\xi\in\Z^{\mathcal P[r]}$ and every $0\le\eta\le\eta_0$ with $|\xi_J-Y(s_J)|\le\eta$ for all $J$ there is $h\in\mathfrak D_F^{-1}$ with
\begin{equation}\label{ad:eq:Yh}
 |Y(x)-\operatorname{Tr}(hx)|\le\eta\,C\,\overline{|x|}\qquad(x\in F).
\end{equation}
Then $s$ is a lifting family of exponent $\Lambda$.
\end{lemma}

\begin{proof}
\emph{Surjectivity.} Let $V=\{\langle c,s\rangle:c\in\Z^{\mathcal P[r]}\}$, a subgroup of $\OO_F$, and suppose $x_0\in\OO_F\setminus V$. The finitely generated abelian group $\OO_F/V$ has a homomorphism to $\R/\Z$ that is nonzero at the class of $x_0$; as $\OO_F$ is free, it lifts to a homomorphism $\OO_F\to\R$, which extends to a $\Q$-linear $Y:F\to\R$ with $Y(V)\subseteq\Z$ and $Y(x_0)\notin\Z$.

The hypothesis with $\eta=0$ and $\xi_J=Y(s_J)$ gives $h\in\mathfrak D_F^{-1}$ with $Y(x)=\operatorname{Tr}(hx)$ for all $x$; so $Y(x_0)=\operatorname{Tr}(hx_0)\in\Z$, a contradiction. Hence $V=\OO_F$.

\emph{(L2).} Let $\omega_1,\dots,\omega_d$ be a $\Z$-basis of $\OO_F$ and $s_J=\sum_iM_{iJ}\omega_i$ with $M\in\Z^{d\times\mathcal P[r]}$. For $x\in\R^{\mathcal P[r]}$, $\sum_Jx_J\phi(s_J)=\sum_i(Mx)_i\phi(\omega_i)$, and the matrix $(\phi(\omega_i))_{\phi,i}$ is invertible; so the $x$ of (L2) are those with $Mx=0$, and for $k\in\Z^{\mathcal P[r]}$, $Mk=0$ if and only if $\langle k,s\rangle=0$.

We verify the hypothesis of Lemma~\ref{ad:lem:kernel} with $N=2^r$ and $\varepsilon=\eta_0$. Let $\xi\in\Z^{\mathcal P[r]}$ and $y\in\R^d$ with $|\xi_J-\sum_iy_iM_{iJ}|\le\eta_0$, and let $Y$ be the $\Q$-linear map with $Y(\omega_i)=y_i$; then $Y(s_J)=\sum_iy_iM_{iJ}$. Let $h$ be as in \eqref{ad:eq:Yh} for $\eta=\eta_0$, and $m_J=\operatorname{Tr}(hs_J)\in\Z$.

Then
\[
 |\xi_J-m_J|\le\eta_0+\eta_0C\,\overline{|s_J|}\le\eta_0(1+CR)<1,
\]
so $\xi_J=m_J$, and for $k$ with $Mk=0$, $\sum_J\xi_Jk_J=\operatorname{Tr}(h\langle k,s\rangle)=0$. Lemma~\ref{ad:lem:kernel} gives (L2) with the bound $4^r/\eta_0\le e^\Lambda$.

\emph{(L1).} Let $x\in\OO_F$, $q_i=\operatorname{Tr}(b'_ix)$, and $y_J=\sum_iq_ic^i_{J'}$ if $J=e(J')$, $y_J=0$ for the other $J\subseteq[r]$. As $s_{e(J')}=t_{J'}$ and \eqref{ad:eq:dual} holds for $(b_i,b'_i)$ (same computation as in the proof of Lemma~\ref{ad:lem:value}), for every embedding $\phi$,
\[
 \sum_Jy_J\phi(s_J)=\sum_{J'\subseteq[a]}\sum_iq_ic^i_{J'}\phi(t_{J'})=\sum_iq_i\phi(b_i)=\phi(x);
\]
by surjectivity there is $c^0$ with $\langle c^0,s\rangle=x$, so $\sum_J(y_J-c^0_J)\phi(s_J)=0$ for all $\phi$, and (L2) gives $c^*$ with $\langle c^*,s\rangle=0$ and $|y_J-c^0_J-c^*_J|\le e^\Lambda$. For $c=c^0+c^*$: $\langle c,s\rangle=x$ and, by $|q_i|\le4d\,\overline{|x|}/G$,
\[
 |c_J|\le|y_J|+e^\Lambda\le\sum_i|q_i|\cdot2G+e^\Lambda\le8d^2\,\overline{|x|}+e^\Lambda\le e^\Lambda(1+\overline{|x|}).\qedhere
\]
\end{proof}

\subsection{Residues and multiples}\label{ad:sss:digits}
We prove two representation lemmas for a nonzero $a\in\OO_F$: the residues modulo $a$ are values $\langle c,t\rangle$ of a family of $3v_F$ elements with bounded coefficients (Lemma~\ref{ad:lem:finite}), and the multiples of $a$ are, up to a bounded multiple of $a$, combinations of a basis with bounded trace dual with coefficients $\langle c,t\rangle$ for a family of $v_F+1$ elements (Lemma~\ref{ad:lem:infinite}). The finite representation in this argument is used in \S\ref{ad:sss:lifting}.

We use the standard facts on Dedekind domains \cite[Ch.~I]{SerreLF}: unique factorization of ideals, the Chinese remainder theorem, and that at most $d$ prime ideals of $\OO_F$ contain a given rational prime.

\begin{lemma}\label{ad:lem:monogenic}
\begin{enumerate}
\item Let $P$ be a nonzero prime ideal of $\OO_F$ and $n\ge1$. There is $\theta\in\OO_F$ with $\OO_F=\Z[\theta]+P^n$.
\item Let $I,J$ be ideals of $\OO_F$, $m\in\Z$ with $m\in I$ and $1-m\in J$, and $\theta\in\OO_F$ with $\OO_F=\Z[\theta]+I=\Z[\theta]+J$. Then $\OO_F=\Z[\theta]+I\cap J$.
\item $\OO_F=\Z[\theta]+I,\quad \theta'\equiv\theta\pmod I \Longrightarrow \OO_F=\Z[\theta']+I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $k=\OO_F/P$, of characteristic $p$, $k=\F_p(\bar\theta_0)$, and $f\in\Z[T]$ monic whose reduction $\bar f$ is the minimal polynomial of $\bar\theta_0$ over $\F_p$; $\bar f$ is separable, so $\bar f'(\bar\theta_0)\ne0$. Let $\theta_0\in\OO_F$ lift $\bar\theta_0$ and $\pi_0\in P\setminus P^2$.

Then $f(\theta_0)\in P$ and $f(\theta_0+\pi_0)\equiv f(\theta_0)+f'(\theta_0)\pi_0\pmod{P^2}$ with $f'(\theta_0)\pi_0\notin P^2$; so $\theta=\theta_0$ or $\theta=\theta_0+\pi_0$ has $\pi:=f(\theta)\in P\setminus P^2$.

As $k=\F_p[\bar\theta]$, $\OO_F=\Z[\theta]+P$. For $j\ge0$, $\pi^j\in P^j\setminus P^{j+1}$ and $P^j/P^{j+1}$ is a $k$-vector space of dimension one, so $P^j=\pi^j\OO_F+P^{j+1}$. If $\OO_F=\Z[\theta]+P^j$ with $j\ge1$, then
\[
 P^j=\pi^j(\Z[\theta]+P)+P^{j+1}\subseteq\Z[\theta]+P^{j+1},\qquad \OO_F=\Z[\theta]+P^{j+1}.
\]
(2) Let $x\in\OO_F$, $x=Q_1(\theta)+i=Q_2(\theta)+j$ with $Q_1,Q_2\in\Z[T]$, $i\in I$, $j\in J$. Then
\[
 x-(1-m)Q_1(\theta)-mQ_2(\theta)=(1-m)i+mj\in IJ\subseteq I\cap J.
\]

(3) $Q(\theta)-Q(\theta')\in I$ for $Q\in\Z[T]$.
\end{proof}

\begin{lemma}[Residues]\label{ad:lem:finite}
Let $w=v_F$, $0\ne a\in\OO_F$ and $A\in\R$ with $\overline{|a|}\le e^A$. There is $t\in\OO_F^{3w}$ with $\overline{|t_j|}\le\mu_Fe^A$ for all $j$ such that every $x\in\OO_F$ has $c\in\Z^{\mathcal P[3w]}$ with
\[
 x-\langle c,t\rangle\in a\OO_F,\qquad |c_J|\le2^{w}(e^A+2)\quad(J\subseteq[3w]).
\]
\end{lemma}

\begin{proof}
\emph{Idempotents and a generator.} Let $a\OO_F=\prod_{P\in\mathcal S}P^{n_P}$. For each rational prime $p$ at most $d\le2^w$ primes $P\in\mathcal S$ contain $p$; so there is a map $\lambda:\mathcal S\to\mathcal P[w]$ that is injective on the primes of each residue characteristic. By the Chinese remainder theorem there are $u_1,\dots,u_w\in\OO_F$ with $u_i\equiv[i\in\lambda(P)]\pmod{P^{n_P}}$ for all $P\in\mathcal S$; for $g\subseteq[w]$ put
\begin{equation}\label{ad:eq:eg}
 \epsilon_g=\prod_{i\in g}u_i\prod_{i\notin g}(1-u_i)=\sum_{L\supseteq g}(-1)^{|L\setminus g|}u_L,\qquad \epsilon_g\equiv[\lambda(P)=g]\pmod{P^{n_P}}\quad(P\in\mathcal S).
\end{equation}
Let $\theta_P$ be as in Lemma~\ref{ad:lem:monogenic}(1) for $P^{n_P}$ and $\theta\in\OO_F$ with $\theta\equiv\theta_P\pmod{P^{n_P}}$ for all $P\in\mathcal S$; by Lemma~\ref{ad:lem:monogenic}(3), $\OO_F=\Z[\theta]+P^{n_P}$.

The primes of $\mathcal S_g=\lambda^{-1}(g)$ have distinct residue characteristics $p_P$. For $\mathcal T\subseteq\mathcal S_g$ put $I_{\mathcal T}=\bigcap_{P\in\mathcal T}P^{n_P}$ ($I_\varnothing=\OO_F$); we show $\OO_F=\Z[\theta]+I_{\mathcal T}$ by induction on $|\mathcal T|$.

For $\mathcal T=\varnothing$ this is clear. Let $\mathcal T=\mathcal T'\sqcup\{P_0\}$ with $\OO_F=\Z[\theta]+I_{\mathcal T'}$. By Lemma~\ref{ad:lem:monogenic}(1), (3), $\OO_F=\Z[\theta]+P_0^{n_{P_0}}$. The integers $N'=\prod_{P\in\mathcal T'}p_P^{n_P}\in I_{\mathcal T'}$ and $N_0=p_{P_0}^{n_{P_0}}\in P_0^{n_{P_0}}$ are coprime, so $uN'+vN_0=1$ with $u,v\in\Z$, and $m=uN'$ satisfies
\[
 m\in I_{\mathcal T'},\qquad 1-m=vN_0\in P_0^{n_{P_0}} .
\]
Lemma~\ref{ad:lem:monogenic}(2) with $I=I_{\mathcal T'}$, $J=P_0^{n_{P_0}}$ gives $\OO_F=\Z[\theta]+I_{\mathcal T}$. For $\mathcal T=\mathcal S_g$: $\OO_F=\Z[\theta]+I_g$ with $I_g=\bigcap_{P\in\mathcal S_g}P^{n_P}$.

Let $x\in\OO_F$. Choose $Q_g\in\Z[T]$ with $x-Q_g(\theta)\in I_g$; as $\theta$ is a root of a monic polynomial of degree $d$ in $\Z[T]$, we may take $\deg Q_g<d$, $Q_g(\theta)=\sum_{k<d}P_{g,k}\theta^k$. By \eqref{ad:eq:eg}, modulo $P^{n_P}$, $\sum_g\epsilon_gQ_g(\theta)\equiv Q_{\lambda(P)}(\theta)\equiv x$ for every $P\in\mathcal S$; hence
\begin{equation}\label{ad:eq:xres}
 x-\sum_{g\subseteq[w]}\epsilon_g\sum_{k<d}P_{g,k}\theta^k\in a\OO_F .
\end{equation}

\emph{Digits.} Let $M=|N_{F/\Q}a|$ and $H=\lfloor e^A\rfloor+1$. Then
\[
 M\in a\OO_F,\qquad 1\le M\le\overline{|a|}^d\le e^{Ad}<H^d\le H^{2^w}.
\]
For $0\le k<2^w$ let $\beta(k)\subseteq[w]$ be the set with $k=\sum_{j\in\beta(k)}2^{j-1}$. Let $p_{g,k}\in[0,M)$ be the residue of $P_{g,k}$ modulo $M$ for $k<d$, $p_{g,k}=0$ for $d\le k<2^w$, and $p_{g,k}=\sum_{l<2^w}\delta_{g,k,l}H^l$ with digits $0\le\delta_{g,k,l}<H$. By \eqref{ad:eq:xres} and \eqref{ad:eq:eg}, modulo $a\OO_F$,
\[
 x\equiv\sum_g\epsilon_g\sum_{k,l<2^w}\delta_{g,k,l}\,\theta^kH^l=\sum_{L,B_1,B_2\subseteq[w]}C_{L,B_1,B_2}\ u_L\prod_{j\in B_1}\theta^{2^{j-1}}\prod_{j\in B_2}H^{2^{j-1}},
\]
\[
 C_{L,\beta(k),\beta(l)}=\sum_{g\subseteq L}(-1)^{|L\setminus g|}\delta_{g,k,l},\qquad |C_{L,B_1,B_2}|\le2^w(H-1)\le2^we^A .
\]
\emph{The family.} By Corollary~\ref{cor:division} every $y\in\OO_F$ is congruent modulo $a$ to some $z$ with $\overline{|z|}\le\mu_F\overline{|a|}\le\mu_Fe^A$. Let $t\in\OO_F^{3w}$ consist of such representatives of $u_j$, $\theta^{2^{j-1}}$ and $H^{2^{j-1}}$ $(1\le j\le w)$. The products of members of $t$ are congruent modulo $a$ to the corresponding products above, so $x\equiv\langle c,t\rangle$ with $c_J=C_{L,B_1,B_2}$ for $J=L\sqcup B_1\sqcup B_2$.
\end{proof}

\begin{lemma}[Multiples]\label{ad:lem:infinite}
Let $w=v_F$, $b$ a basis with bounded trace dual of size $G\ge1$, $0\ne a\in\OO_F$ and $A\in\R$ with $\overline{|a|}\le e^A$ and $L_F+\log(2G)\le A$. There is $t=(t_0,\dots,t_w)\in\OO_F^{w+1}$ with $\overline{|t_j|}\le e^{3A}$ for all $j$ such that every $x\in\OO_F$ has $c^1,\dots,c^d\in\Z^{\mathcal P(\{0,\dots,w\})}$ and $x_1\in\OO_F$ with
\[
 ax=\sum_{i=1}^d\langle c^i,t\rangle\,b_i+ax_1,\qquad \overline{|x_1|}\le e^{10wA},\qquad |c^i_J|\le e^{10wA}\bigl(1+\overline{|ax|}\bigr)\quad(1\le i\le d,\ J\subseteq\{0,\dots,w\}).
\]
\end{lemma}

\begin{proof}
Put $E=\mu_Fe^A$. By \eqref{ad:eq:LF} and the hypothesis,
\begin{equation}\label{ad:eq:eA}
 e^A\ge2Ge^{L_F}\ge6\mu_FG\ge12d^2G,\qquad 3E\le e^{2A},\qquad E\ge1 .
\end{equation}
\emph{The elements.} For $v\mid\infty$ put $\lambda_v=A-\log|a|_v$. Then $\lambda_v\ge0$, and by $\prod_v|a|_v^{m_v}=|N_{F/\Q}a|\ge1$, $\log|a|_v\ge-(d-1)A$, so $\lambda_v\le dA\le2^wA$. Corollary~\ref{cor:balancedideal} with $I=a\OO_F$, $N_v=e^A$, and with $I=\OO_F$, $N_v=e^{A-\lambda_v2^{j-1-w}}\ge e^{A-\lambda_v}=|a|_v$ $(1\le j\le w)$, gives $t_0\in a\OO_F$ and $t_1,\dots,t_w\in\OO_F$ with
\[
 E\le|t_0|_v\le3E,\qquad Ee^{-\lambda_v2^{j-1-w}}\le|t_j|_v\le3Ee^{-\lambda_v2^{j-1-w}}\qquad(v\mid\infty);
\]
the hypotheses hold since $N(a\OO_F)=\prod_v|a|_v^{m_v}\le e^{Ad}$ and $\prod_v|a|_v^{m_v}\ge1=N(\OO_F)$. So $\overline{|t_j|}\le3E\le e^{3A}$. Let $g=\lceil E\rceil$, so $E\le g\le2E$, and for $0\le k<2^w$, with $\beta(k)\subseteq[w]$, $k=\sum_{j\in\beta(k)}2^{j-1}$,
\[
 M_k=t_0\prod_{j\in\beta(k)}t_j\cdot g^{w-|\beta(k)|}\in a\OO_F,\qquad E^{w+1}e^{-\lambda_vk/2^w}\le|M_k|_v\le(3E)^{w+1}e^{-\lambda_vk/2^w}.
\]
With $R=3^{w+1}e^A$ and $X=2dG(3E)^{w+1}$, using $\lambda_v2^{-w}\le A$ and $e^{-\lambda_v}=|a|_ve^{-A}$,
\begin{equation}\label{ad:eq:Mk}
 |M_0|_v\ge1,\qquad |M_k|_v\le R\,|M_{k+1}|_v\ \ (k+1<2^w),\qquad 2dG\,|M_{2^w-1}|_v\le X\,|a|_v .
\end{equation}

\emph{The expansion.} Let $x\in\OO_F$ and $y_0=ax$. For $k=0,\dots,2^w-1$ put, with $b'$ as in Definition~\ref{ad:def:frame},
\[
 q^k_i=\operatorname{Tr}\bigl(b'_iy_k/M_k\bigr),\qquad n^k_i=\lfloor q^k_i\rfloor,\qquad y_{k+1}=y_k-M_k\sum_in^k_ib_i=M_k\sum_i(q^k_i-n^k_i)b_i,
\]
the last equality by \eqref{ad:eq:dual}. By induction on $k$, $y_k\in a\OO_F$: $y_0=ax\in a\OO_F$, and if $y_k\in a\OO_F$, then $y_{k+1}=y_k-M_k\sum_in^k_ib_i\in a\OO_F$, as $M_k\in a\OO_F$, $n^k_i\in\Z$ and $b_i\in\OO_F$. As $0\le q^k_i-n^k_i<1$ and $|b_i|_v\le2G$,
\[
 |y_{k+1}|_v\le|M_k|_v\sum_i(q^k_i-n^k_i)|b_i|_v\le2dG\,|M_k|_v\qquad(v\mid\infty).
\] By \eqref{ad:eq:Mk}, $\overline{|y_0/M_0|}\le\overline{|ax|}$ and $\overline{|y_k/M_k|}\le2dGR$ for $k\ge1$; so by \eqref{ad:eq:house} and $\overline{|b'_i|}\le4/G\le4$,
\[
 |n^k_i|\le4d\max\bigl(\overline{|ax|},2dGR\bigr)+1 .
\]
Put $x_1=y_{2^w}/a\in\OO_F$; by \eqref{ad:eq:Mk}, $\overline{|x_1|}\le X$. Summing,
\[
 ax=\sum_{k<2^w}M_k\sum_in^k_ib_i+ax_1=\sum_i\langle c^i,t\rangle b_i+ax_1,\qquad c^i_{\{0\}\cup\beta(k)}=n^k_i\,g^{w-|\beta(k)|},
\]
and $c^i_J=0$ for $J\not\ni0$.

\emph{Bounds.} By \eqref{ad:eq:eA}, $2dG\le e^A$ and $X\le e^{A+2A(w+1)}\le e^{10wA}$. With $c=2dGR\ge1$, $4d\max(\overline{|ax|},c)+1\le(4dc+1)(1+\overline{|ax|})$, $4dc+1\le9d^2G\,3^{w+1}e^A\le e^{(w+3)A}$ and $g^w\le(2E)^w\le e^{2wA}$; so
\[
 |c^i_J|\le e^{(3w+3)A}(1+\overline{|ax|})\le e^{10wA}(1+\overline{|ax|}).
\]
\end{proof}

\subsection{Denominators and a multiplier}\label{ad:sss:denom}
We prove the two assertions on denominators used in \S\ref{ad:sss:lifting}: a set of elements of $F$ whose short sums are close to elements with small denominator ideals has a small common denominator (Lemma~\ref{ad:lem:denominator}), and for a basis with bounded trace dual $b$ there is one multiplier $s_*$ that detects this property on the lattice dual to $b$ (Lemma~\ref{ad:lem:multiplier}).

For a basis with bounded trace dual $b$ put
\[
 \begin{gathered}
 b^\vee=\{g\in F:\operatorname{Tr}(gb_i)\in\Z\ (1\le i\le d)\}=\bigoplus_i\Z b'_i,\\
 \mathfrak D_F^{-1}=\{g\in F:\operatorname{Tr}(gx)\in\Z\ (x\in\OO_F)\}\subseteq b^\vee ,
 \end{gathered}
\]
and for $x\in F$ and a subgroup $\Gamma\subseteq F$ let $\operatorname{dist}(x,\Gamma)=\inf_{g\in\Gamma}\overline{|x-g|}$; $b^\vee$ and $\mathfrak D_F^{-1}$ are lattices in $F_\R$, so the infimum is attained. For $y\in F$ let
\[
 \operatorname{den}(y)=\{a\in\OO_F:ay\in\mathfrak D_F^{-1}\},
\]
a nonzero ideal of $\OO_F$. For $g,y\in F$ and reals $R,\varepsilon>0$, $D$, we write $\mathfrak d(g,y;R,\varepsilon,D)$ for the inequality
\begin{equation}\label{ad:eq:dprop}
 \log N(\operatorname{den}(y))+\sum_{v\mid\infty}m_v\log^+\frac{R\,|g-y|_v}{\varepsilon}\le dD ,
\end{equation}
and $\mathfrak d(g;R,\varepsilon,D)$ for the assertion that $\mathfrak d(g,y;R,\varepsilon,D)$ holds for some $y\in F$. For $\rho>0$ let $B_\rho=\{x\in F_\R:|x_v|\le\rho\ (v\mid\infty)\}$; its Lebesgue measure is $\operatorname{vol}(B_1)\rho^d$.

\begin{lemma}\label{ad:lem:den}
\begin{enumerate}
\item For $x,y\in F$ and $l\in\mathfrak D_F^{-1}$: $\operatorname{den}(y+l)=\operatorname{den}(y)$ and $\operatorname{den}(x)\operatorname{den}(x+y)\subseteq\operatorname{den}(y)$.
\item If $0\ne z\in F$ and $J\subseteq\operatorname{den}(z)$ is a nonzero ideal, then $|N_{F/\Q}z|\,N(J)\,|D_F|\ge1$. In particular $\overline{|z|}\ge e^{-\delta_F}$ for $0\ne z\in\mathfrak D_F^{-1}$.
\item Let $g\in F$ and $R,\varepsilon\ge0$ with $4R\varepsilon<e^{-\delta_F}$. There is $y\in F$ such that every $s\in\OO_F$ with $\overline{|s|}\le R$ and $\operatorname{dist}(sg,\mathfrak D_F^{-1})\le\varepsilon$ satisfies $s\in\operatorname{den}(y)$ and $\overline{|s(g-y)|}\le\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\mathfrak D_F^{-1}$ is an $\OO_F$-module. If $ax,a'(x+y)\in\mathfrak D_F^{-1}$, then
\[
 aa'y=a\cdot a'(x+y)-a'\cdot ax\in\mathfrak D_F^{-1}.
\]

(2) $zJ\subseteq\mathfrak D_F^{-1}$ is an inclusion of fractional ideals, so $|N_{F/\Q}z|N(J)=N(zJ)\ge N(\mathfrak D_F^{-1})=|D_F|^{-1}$; here $N(\mathfrak D_F)=|D_F|$ by \cite[Ch.~III, \S3]{SerreLF}. For $z\in\mathfrak D_F^{-1}$ take $J=\OO_F$ and use $\overline{|z|}^d\ge|N_{F/\Q}z|$.

(3) Let $\Sigma$ be the set of the $s$ in question and choose $\eta_s\in\mathfrak D_F^{-1}$ with $\overline{|sg-\eta_s|}\le\varepsilon$ for $s\in\Sigma$. For $s,s'\in\Sigma$,
\[
 s\eta_{s'}-s'\eta_s=s(\eta_{s'}-s'g)-s'(\eta_s-sg)\in\mathfrak D_F^{-1},\qquad \overline{|s\eta_{s'}-s'\eta_s|}\le2R\varepsilon<e^{-\delta_F},
\]
so $s\eta_{s'}=s'\eta_s$ by (2). If $\Sigma\subseteq\{0\}$ take $y=0$. Otherwise fix $0\ne s_0\in\Sigma$ and put $y=\eta_{s_0}/s_0$; then $sy=\eta_s\in\mathfrak D_F^{-1}$ and $s(g-y)=sg-\eta_s$ for $s\in\Sigma$.
\end{proof}

\begin{lemma}\label{ad:lem:additive}
Let $D\ge2L_F+5$, $0<\varepsilon\le1$, $R=e^{7D}$, and $g_1,g_2,y_1,y_2,y_3\in F$ with $\mathfrak d(g_1,y_1;R,\varepsilon,D)$, $\mathfrak d(g_2,y_2;R,\varepsilon,D)$ and $\mathfrak d(g_1+g_2,y_3;R,\varepsilon,D)$. Then $y_3=y_1+y_2$.
\end{lemma}

\begin{proof}
Put $z=y_3-y_1-y_2=\sum_{i\le2}(\gamma_i-y_i)-(\gamma_3-y_3)$ with $(\gamma_1,\gamma_2,\gamma_3)=(g_1,g_2,g_1+g_2)$, and $J=\prod_i\operatorname{den}(y_i)\subseteq\operatorname{den}(z)$. Suppose $z\ne0$. For $v\mid\infty$,
\[
 |z|_v\le\sum_{i=1}^3|\gamma_i-y_i|_v\le\frac{3\varepsilon}R\prod_{i=1}^3\max\Bigl(1,\frac{R|\gamma_i-y_i|_v}\varepsilon\Bigr).
\]
Taking $\sum_vm_v\log$ and adding $\log N(J)=\sum_i\log N(\operatorname{den}(y_i))$, the three inequalities \eqref{ad:eq:dprop} give
\[
 \log\bigl(|N_{F/\Q}z|\,N(J)\,|D_F|\bigr)\le d\log\frac{3\varepsilon}R+3dD+d\,\delta_F\le d\,(\log3+\delta_F-4D)<0 .
\]
This contradicts Lemma~\ref{ad:lem:den}(2).
\end{proof}

\begin{lemma}[A common denominator]\label{ad:lem:denominator}
Let $S\subseteq F$, $D\ge2L_F+5$ and $0<\varepsilon\le1$. Assume $\mathfrak d\bigl(\sum_{g\in T}g;e^{7D},\varepsilon,D\bigr)$ for every finite $T\subseteq S$ with $|T|\le5dD+1$. Then there is $0\ne a\in\OO_F$ with $\overline{|a|}\le e^{4D}$ and $\operatorname{dist}(ag,\mathfrak D_F^{-1})\le\varepsilon$ for all $g\in S$.
\end{lemma}

\begin{proof}
If $S=\varnothing$ take $a=1$. Let $S\ne\varnothing$, $R=e^{7D}$, and write $\mathfrak d(g,y)$ for $\mathfrak d(g,y;R,\varepsilon,D)$. For $g\in S$ choose $y_g$ with $\mathfrak d(g,y_g)$ and put $I_g=\operatorname{den}(y_g)$, $\zeta_g=g-y_g$; for a finite $T\subseteq S$ put $g_T=\sum_{g\in T}g$, $y_T=\sum_{g\in T}y_g$ and $J_T=\bigcap_{g\in T}I_g$. We call $T$ \emph{short} if $|T|\le5dD+1$.

\emph{Step 1: $\mathfrak d(g_T,y_T)$ for short $T$.} For $T=\varnothing$ this is $0\le dD$. If $T=T'\sqcup\{g\}$ and $\mathfrak d(g_{T'},y_{T'})$, the hypothesis gives $z$ with $\mathfrak d(g_T,z)$, and $z=y_{T'}+y_g=y_T$ by Lemma~\ref{ad:lem:additive}.

\emph{Step 2: an average.} Let $T$ be short, $n=|T|$, and for each $v\mid\infty$ let $V_v\ge0$ with $V_v=0$ or $V_v\le|\zeta_{g}|_v$ for some $g\in T$. We claim
\begin{equation}\label{ad:eq:avg}
 \log N(J_T)+\sum_{v\mid\infty}m_v\log^+\frac{R\,V_v}{2\varepsilon}\le2dD .
\end{equation}
For $T=\varnothing$ this is $0\le2dD$. Let $n\ge1$, fix $g\in T$ and pair each $u\subseteq T\setminus\{g\}$ with $u\cup\{g\}$. By Lemma~\ref{ad:lem:den}(1), $\operatorname{den}(y_u)\operatorname{den}(y_u+y_g)\subseteq I_g$; so $\prod_{u\subseteq T}\operatorname{den}(y_u)\subseteq I_g^{2^{n-1}}$ for every $g\in T$, hence $\prod_{u\subseteq T}\operatorname{den}(y_u)\subseteq\bigcap_{g\in T}I_g^{2^{n-1}}=J_T^{2^{n-1}}$ (compare the exponents of each prime ideal), and
\[
 2^{n-1}\log N(J_T)\le\sum_{u\subseteq T}\log N(\operatorname{den}(y_u)).
\]
With $\zeta_u=g_u-y_u=\sum_{g'\in u}\zeta_{g'}$ we have $|\zeta_g|_v\le|\zeta_u|_v+|\zeta_{u\cup\{g\}}|_v\le2\max(|\zeta_u|_v,|\zeta_{u\cup\{g\}}|_v)$, so
\[
 2^{n-1}\log^+\frac{R|\zeta_g|_v}{2\varepsilon}\le\sum_{u\subseteq T}\log^+\frac{R|\zeta_u|_v}{\varepsilon}\qquad(g\in T,\ v\mid\infty).
\]
Every subset $u$ of $T$ is short, so $\mathfrak d(g_u,y_u)$ by Step~1; summing \eqref{ad:eq:dprop} over the $2^n$ subsets gives $2^{n-1}$ times the left side of \eqref{ad:eq:avg} at most $2^ndD$.

\emph{Step 3: stabilization.} Let $k_0=\lceil3dD\rceil$; then $2^{k_0}>e^{2dD}$ and $k_0+d\le5dD+1$. By \eqref{ad:eq:avg} with $V=0$, $N(J_T)\le e^{2dD}$ for $|T|\le k_0$. Define $T_0=\varnothing\subset T_1\subset\cdots$ with $|T_j|=j$: if $J_{T_j}\not\subseteq I_g$ for some $g\in S$, put $T_{j+1}=T_j\cup\{g\}$; then $J_{T_{j+1}}$ is a proper subgroup of $J_{T_j}$, so $N(J_{T_{j+1}})\ge2N(J_{T_j})$ and $N(J_{T_j})\ge2^j$.

Hence the construction stops at some $j<k_0$, and $T_*=T_j$ satisfies $J_{T_*}\subseteq I_g$ for all $g\in S$.

\emph{Step 4: the element $a$.} By \eqref{ad:eq:dprop}, $|\zeta_g|_v\le\frac\varepsilon Re^{dD}$ for $g\in S$; let $Z_v=\sup_{g\in S}|\zeta_g|_v$ and choose $g_v\in S$ with $|\zeta_{g_v}|_v\ge\frac12Z_v$. The set $T=T_*\cup\{g_v:v\mid\infty\}$ is short, $J_T\subseteq J_{T_*}$, and \eqref{ad:eq:avg} with $V_v=\frac12Z_v$ gives
\[
 \log N(J_T)+\sum_vm_v\log^+\frac{R\,Z_v}{4\varepsilon}\le2dD .
\]
Put
\[
 \rho_v=e^{4D}\exp\bigl(-\log^+\frac{RZ_v}{4\varepsilon}\bigr),\qquad N_v=\rho_v/(3\mu_F).
\]
As $e^{4D}\le\frac14R$, $\rho_v\le e^{4D}$ and $\rho_vZ_v\le\varepsilon$; and, by $2D\ge L_F\ge\log(3\mu_F)$,
\[
 \sum_vm_v\log N_v\ge4dD-\bigl(2dD-\log N(J_T)\bigr)-d\log(3\mu_F)\ge\log N(J_T).
\]
Corollary~\ref{cor:balancedideal} gives $a\in J_T$ with $0<|a|_v\le3\mu_FN_v=\rho_v$ for all $v$. Then $\overline{|a|}\le e^{4D}$, and for $g\in S$: $ay_g\in\mathfrak D_F^{-1}$ because $a\in J_{T_*}\subseteq I_g$, and $|ag-ay_g|_v\le\rho_vZ_v\le\varepsilon$.
\end{proof}

\begin{lemma}[Counting]\label{ad:lem:count}
\begin{enumerate}
\item For $R\ge0$, $\bigl|\{x\in\OO_F:\overline{|x|}\le R\}\bigr|\ge\bigl(R/(4\mu_F)\bigr)^d$.
\item For a nonzero ideal $I\subseteq\OO_F$ and reals $\rho_v\ge0$ $(v\mid\infty)$,
\[
 \bigl|\{s\in I:|s|_v\le\rho_v\ (v\mid\infty)\}\bigr|\le\Bigl(1+4\Bigl(\frac{\prod_v\rho_v^{m_v}}{N(I)}\Bigr)^{1/d}\Bigr)^d .
\]
\item For a basis with bounded trace dual $b$ of size $G$, $[b^\vee:\mathfrak D_F^{-1}]\le(2dG)^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $R<4\mu_F$ the set contains $0$. Let $R\ge4\mu_F$. By Lemma~\ref{lem:covering} with $I=\OO_F$, $N_v=1$, every $x\in B_{R-\mu_F}$ lies in $u+B_{\mu_F}$ for some $u\in\OO_F$, and then $\overline{|u|}\le R$. Comparing volumes, the number of such $u$ is at least $((R-\mu_F)/\mu_F)^d\ge(R/(4\mu_F))^d$.

(2) Let $\Pi=\prod_v\rho_v^{m_v}$. If $\Pi=0$ the set is contained in $\{0\}$. Let
\[
 \Pi>0,\qquad q=(\Pi/N(I))^{1/d},\qquad k=\lfloor2\sqrt2\,q\rfloor+1\le1+4q.
\]
Divide $[-\rho_v,\rho_v]$ for real $v$ into $k$ intervals of length $2\rho_v/k$, and the square $[-\rho_v,\rho_v]^2\supseteq\{x\in\mathbb C:|x|\le\rho_v\}$ for complex $v$ into $k^2$ squares of side $2\rho_v/k$. This gives $k^d$ cells, and two elements $s\ne s'$ of the set in one cell would satisfy
\[
 N(I)\le|N_{F/\Q}(s-s')|=\prod_v|s-s'|_v^{m_v}\le\Bigl(\frac{2\sqrt2}k\Bigr)^d\Pi<N(I).
\]
(3) Let $\omega$ be a $\Z$-basis of $\OO_F$, $\omega^\vee$ the dual basis, a $\Z$-basis of $\mathfrak D_F^{-1}$, and $b_i=\sum_jM_{ij}\omega_j$ with $M\in\Z^{d\times d}$. Then $\omega^\vee_j=\sum_iM_{ij}b'_i$, so $[b^\vee:\mathfrak D_F^{-1}]=|\det M|$, and $\det(\operatorname{Tr}(b_ib_j))=(\det M)^2D_F$. By \eqref{ad:eq:house}, $|\operatorname{Tr}(b_ib_j)|\le d(2G)^2$, so
\[
 (\det M)^2\le|\det(\operatorname{Tr}(b_ib_j))|\le d!\,(4dG^2)^d\le(2dG)^{2d}.
\]
\end{proof}

\begin{lemma}[A multiplier]\label{ad:lem:multiplier}
Let $b$ be a basis with bounded trace dual of size $G\ge1$, $D\ge2\log(2dG)+2L_F+5$ and $0<\varepsilon\le e^{-9D}$. There is $s_*\in\OO_F$ with $\overline{|s_*|}\le e^{7D}$ such that for every $g\in b^\vee$ with $\operatorname{dist}(s_*g,b^\vee)\le\varepsilon$ the assertion $\mathfrak d(g;e^{7D},\varepsilon,D)$ holds.
\end{lemma}

\begin{proof}
Let $R=e^{7D}$ and write $\mathfrak d(g)$ for $\mathfrak d(g;R,\varepsilon,D)$. Let $\mathcal T\subseteq b^\vee$ be a set of representatives of $b^\vee/\mathfrak D_F^{-1}$; $|\mathcal T|\le(2dG)^d$ by Lemma~\ref{ad:lem:count}(3).

\emph{Reduction to $\mathcal T$.} Let $s\in\OO_F$, $g\in b^\vee$ and $\tau\in\mathcal T$ with $l=g-\tau\in\mathfrak D_F^{-1}$. Then $sl\in\mathfrak D_F^{-1}\subseteq b^\vee$, so $\operatorname{dist}(sg,b^\vee)=\operatorname{dist}(s\tau,b^\vee)$; and by Lemma~\ref{ad:lem:den}(1), $\mathfrak d(\tau,y;R,\varepsilon,D)$ is the same as $\mathfrak d(g,y+l;R,\varepsilon,D)$.

So it suffices to find $s_*$ with $\overline{|s_*|}\le R/2$ and $\operatorname{dist}(s_*\tau,b^\vee)>\varepsilon$ for all $\tau$ in the set $\mathcal T'$ of the $\tau\in\mathcal T$ for which $\mathfrak d(\tau)$ fails.

\emph{The count for one $\tau\in\mathcal T'$.} Let $\Sigma_\tau=\{s\in\OO_F:\overline{|s|}\le R/2,\ \operatorname{dist}(s\tau,b^\vee)\le\varepsilon\}$ and $\Sigma'=\{s\in\OO_F:\overline{|s|}\le R,\ \operatorname{dist}(s\tau,\mathfrak D_F^{-1})\le2\varepsilon\}$. For $s\in\Sigma_\tau$ choose $l_s\in b^\vee$ with $\overline{|s\tau-l_s|}\le\varepsilon$.

If $s,s_0\in\Sigma_\tau$ and $l_s-l_{s_0}\in\mathfrak D_F^{-1}$, then $s-s_0\in\Sigma'$; so $|\Sigma_\tau|\le|\mathcal T|\,|\Sigma'|$. As $8R\varepsilon\le8e^{-2D}<e^{-\delta_F}$, Lemma~\ref{ad:lem:den}(3) with $(R,2\varepsilon)$ gives $y$ with $s\in\operatorname{den}(y)$ and $|s|_v|\tau-y|_v\le2\varepsilon$ for $s\in\Sigma'$. Together with $|s|_v\le R$,
\[
 |s|_v\le\rho_v:=2R\exp\Bigl(-\log^+\frac{R|\tau-y|_v}\varepsilon\Bigr),\qquad \frac{\prod_v\rho_v^{m_v}}{N(\operatorname{den}(y))}<(2R)^de^{-dD},
\]
the last because $\mathfrak d(\tau,y;R,\varepsilon,D)$ fails. By Lemma~\ref{ad:lem:count}(2), $|\Sigma'|\le(1+8Re^{-D})^d$, and
\[
 |\Sigma_\tau|\le(2dG)^d\bigl(1+8e^{6D}\bigr)^d .
\]
\emph{Conclusion.} By the hypothesis on $D$ and $72\mu_F\le24e^{L_F}<e^{2L_F+5}$,
\[
 (2dG)^2\bigl(1+8e^{6D}\bigr)\le e^{D-2L_F-5}\cdot9e^{6D}<\frac{e^{7D}}{8\mu_F},
\]
so $\sum_{\tau\in\mathcal T'}|\Sigma_\tau|\le\bigl((2dG)^2(1+8e^{6D})\bigr)^d<\bigl(R/(8\mu_F)\bigr)^d\le|\{s\in\OO_F:\overline{|s|}\le R/2\}|$ by Lemma~\ref{ad:lem:count}(1). Hence some $s_*$ with $\overline{|s_*|}\le R/2$ lies in no $\Sigma_\tau$, $\tau\in\mathcal T'$.
\end{proof}

\subsection{The lifting family}\label{ad:sss:lifting}
We construct a lifting family with at most $7v_F$ members from the elements of Lemmas~\ref{ad:lem:code}, \ref{ad:lem:finite}, \ref{ad:lem:infinite}, \ref{ad:lem:denominator} and~\ref{ad:lem:multiplier}, by the criterion of Lemma~\ref{ad:lem:criterion}.

\begin{lemma}\label{ad:lem:integral}
Let $g\in F$ be such that for every $x\in\OO_F$ there is $m\in\Z$ with $|\operatorname{Tr}(gx)-m|\le\frac14$. Then $g\in\mathfrak D_F^{-1}$.
\end{lemma}

\begin{proof}
The image $\Gamma$ of $x\mapsto\operatorname{Tr}(gx)+\Z$, $\OO_F\to\R/\Z$, is a subgroup contained in the image of $[-\frac14,\frac14]$. If $\alpha\in(0,\frac14]$ had its class in $\Gamma$, the least $k\ge1$ with $k\alpha>\frac14$ would satisfy $\frac14<k\alpha\le\frac12$, and the class of $k\alpha$ would not be in the image of $[-\frac14,\frac14]$. So $\Gamma=0$ and $\operatorname{Tr}(g\OO_F)\subseteq\Z$.
\end{proof}

\begin{proposition}[Lifting family]\label{ad:prop:lifting}
There are $r_0\le7v_F$ and $s^0\in\OO_F^{r_0}$ with $\overline{|s^0_i|}\le e^{200v_FL_F}$ for all $i$ such that $s^0$ is a lifting family of exponent $10^5v_F^2L_F$.
\end{proposition}

\begin{proof}
Write $w=v_F$, $\Omega=w^2L_F$, and
\begin{gather*}
 g=\lceil8wd\mu_F\rceil,\qquad G=(2g)^wg,\qquad D=16wL_F,\qquad A=4D,\\
 \Lambda=10^5\Omega,\qquad \eta_0=e^{-\Lambda/2},\qquad \varepsilon=e^{-\Lambda/4},\qquad \varepsilon'=\frac{\varepsilon}{5dD+1}.
\end{gather*}
By \eqref{ad:eq:LF}, $w\ge2$, $L_F\ge\log6$, $\Omega\ge7$, $wL_F\le\frac12\Omega$, $w\le\frac12\Omega$, $d\le e^{L_F/2}\le e^{\Omega/8}$ and $w\le\log_2d+3\le3d$; so $2g\le16wd\mu_F+2\le96d^4e^{\delta_F}+2\le216d^6e^{6\delta_F}=e^{3L_F}$ and
\begin{equation}\label{ad:eq:Gbd}
 \begin{gathered}
 1\le G\le(2g)^{w+1}\le e^{3(w+1)L_F}\le e^{3\Omega},\qquad e^A=e^{64wL_F}\le e^{32\Omega},\\
 e^{7D}\le e^{56\Omega},\qquad e^{10wA}=e^{640\Omega}.
 \end{gathered}
\end{equation}

\emph{The members.} (i) Let $t\in\OO_F^{w+1}$, $c^i$ and the basis with bounded trace dual $b_i=\langle c^i,t\rangle$ of size $G$ be as in Lemma~\ref{ad:lem:code}; then $|c^i_J|\le2G$ and $\overline{|t_j|}\le2g$. (ii) We have
\[
 \begin{gathered}
 2\log(2dG)+2L_F+5\le2\log2+L_F+6(w+1)L_F+2L_F+5\le16wL_F=D,\\
 \varepsilon=e^{-25000\Omega}\le e^{-9D}.
 \end{gathered}
\]
Let $s_*$ be as in Lemma~\ref{ad:lem:multiplier} for $(b,G,D,\varepsilon)$, so $\overline{|s_*|}\le e^{7D}$. (iii) Let
\[
 S=\{h\in b^\vee:\operatorname{dist}(s_*h,b^\vee)\le\varepsilon'\}.
\]
If $T\subseteq S$ is finite with $|T|\le5dD+1$ and $h_T=\sum_{h\in T}h$, then $h_T\in b^\vee$ and $\operatorname{dist}(s_*h_T,b^\vee)\le|T|\varepsilon'\le\varepsilon$, so $\mathfrak d(h_T;e^{7D},\varepsilon,D)$ holds by (ii). Lemma~\ref{ad:lem:denominator} (with $D\ge2L_F+5$ and $\varepsilon\le1$) gives $0\ne a\in\OO_F$ with
\begin{equation}\label{ad:eq:aS}
 \overline{|a|}\le e^{4D}=e^A,\qquad \operatorname{dist}(ah,\mathfrak D_F^{-1})\le\varepsilon\quad(h\in S).
\end{equation}
(iv) Let $t^{\rm f}\in\OO_F^{3w}$ be as in Lemma~\ref{ad:lem:finite} for $(a,A)$, with $B_{\rm f}=2^w(e^A+2)$. (v) As $L_F+\log(2G)\le L_F+\log2+3(w+1)L_F\le A$, Lemma~\ref{ad:lem:infinite} for $(b,G,a,A)$ gives $t^{\rm i}\in\OO_F^{w+1}$, with $B_{\rm i}=e^{10wA}$. Let
\[
 s^0=(t,\ s_*,\ t^{\rm f},\ t^{\rm i})\in\OO_F^{r_0},\qquad r_0=5w+3\le7w .
\]
Its members have house at most $\max(2g,e^{7D},\mu_Fe^A,e^{3A})=e^{192wL_F}\le h:=e^{200wL_F}$, and $\overline{|s^0_J|}\le R:=h^{r_0}\le e^{1300\Omega}$ for all $J$, by $r_0\le\frac{13}2w$.

\emph{The constants.} Put $C=8d^22^{w+1}$ and $\eta'=\eta_0(1+CR)$. By $2^{w+1}\le e^{\Omega}$, $8d^2\le e^{\Omega}$ and \eqref{ad:eq:Gbd},
\begin{gather}
 C\le e^{2\Omega},\qquad 1+CR\le e^{1303\Omega},\qquad \eta'\le e^{-48697\Omega}<1,\notag\\
 \frac{4^{r_0}}{\eta_0}\le e^{7w\log4+\Lambda/2}\le e^\Lambda,\qquad 8d^2\le e^\Lambda,\label{ad:eq:num1}\\
 \begin{aligned}
 \eta_0\cdot8d\bigl(2^{w+1}+C\,e^{7D}\bigr)&\le\eta_0\cdot16d\,C\,e^{7D}\le e^{-50000\Omega}e^{60\Omega}\\
 &\le\frac{e^{-25000\Omega}}{5dD+1}=\varepsilon',
 \end{aligned}\label{ad:eq:num2}
\end{gather}
the last because $5dD+1\le81\,dwL_F\le e^{5+\Omega}$.

\emph{The hypothesis of Lemma~\ref{ad:lem:criterion}.} Let $Y:F\to\R$ be $\Q$-linear, $\xi\in\Z^{\mathcal P[r_0]}$ and $0\le\eta\le\eta_0$ with $|\xi_J-Y(s^0_J)|\le\eta$ for all $J$. We identify subsets of the index sets of $t$, $t^{\rm f}$, $t^{\rm i}$ with subsets of $[r_0]$, and write $*$ for the index of $s_*$.

\emph{Step A.} Put $m_i=\sum_{J\subseteq[w+1]}c^i_J\xi_J\in\Z$ and $h=\sum_im_ib'_i$. Then $\operatorname{Tr}(hb_j)=m_j$, so
\[
 h\in b^\vee,\qquad |m_i-Y(b_i)|=|\sum_Jc^i_J(\xi_J-Y(t_J))|\le2^{w+1}\cdot2G\,\eta.
\]
By \eqref{ad:eq:dual} and \eqref{ad:eq:house}, for $x\in F$,
\begin{equation}\label{ad:eq:stepA}
 |Y(x)-\operatorname{Tr}(hx)|=\Bigl|\sum_i\operatorname{Tr}(b'_ix)\bigl(Y(b_i)-m_i\bigr)\Bigr|\le d\cdot\frac{4d}{G}\,\overline{|x|}\cdot2^{w+2}G\,\eta=\eta\,C\,\overline{|x|} .
\end{equation}
In particular, for all $J\subseteq[r_0]$,
\begin{equation}\label{ad:eq:xiJ}
 |\operatorname{Tr}(hs^0_J)-\xi_J|\le\eta\,CR+\eta\le\eta' .
\end{equation}

\emph{Step B.} Put $m'_i=\sum_{J\subseteq[w+1]}c^i_J\xi_{J\cup\{*\}}\in\Z$ and $h'=\sum_im'_ib'_i\in b^\vee$. As $Y(s_*b_i)=\sum_Jc^i_JY(s^0_{J\cup\{*\}})$, \eqref{ad:eq:stepA} gives
\[
 |\operatorname{Tr}(hs_*b_i)-m'_i|\le\eta\,C\,\overline{|s_*|}\cdot2G+2^{w+1}\cdot2G\,\eta,
\]
and by \eqref{ad:eq:dual}, $s_*h-h'=\sum_i(\operatorname{Tr}(s_*hb_i)-m'_i)b'_i$, so by \eqref{ad:eq:num2}
\[
 \overline{|s_*h-h'|}\le d\cdot\frac4G\cdot2G\,\eta\bigl(C\,\overline{|s_*|}+2^{w+1}\bigr)\le\eta_0\cdot8d\bigl(2^{w+1}+Ce^{7D}\bigr)\le\varepsilon' .
\]
Hence $h\in S$, and by \eqref{ad:eq:aS} there are $\delta'\in\mathfrak D_F^{-1}$ and $\beta\in F$ with $ah=\delta'+\beta$, $\overline{|\beta|}\le\varepsilon$.

\emph{Step C.} Let $x\in\OO_F$, $q_i=\operatorname{Tr}(b'_ix)$ and
\[
 x'=x-\sum_i\lfloor q_i\rfloor b_i=\sum_i(q_i-\lfloor q_i\rfloor)b_i\in\OO_F.
\]
Then
\[
 \overline{|x'|}\le2dG,\qquad \operatorname{Tr}(hx)=\sum_i\lfloor q_i\rfloor m_i+\operatorname{Tr}(hx') .
\]
By (iv) there are $c^{\rm f}$ and $z\in\OO_F$ with $x'=\langle c^{\rm f},t^{\rm f}\rangle+az$ and $|c^{\rm f}_J|\le B_{\rm f}$; then $\overline{|az|}\le2dG+2^{3w}B_{\rm f}R$. By (v) there are $c^{{\rm i},i}$ and $z_1\in\OO_F$ with
\[
 az=\sum_i\langle c^{{\rm i},i},t^{\rm i}\rangle\,b_i+az_1,\qquad \overline{|z_1|}\le B_{\rm i},\qquad |c^{{\rm i},i}_J|\le B_{\rm i}\bigl(1+2dG+2^{3w}B_{\rm f}R\bigr).
\]
Now $t^{\rm f}_J=s^0_J$ and $t^{\rm i}_Jt_{J'}=s^0_{J\cup J'}$, so
\[
 \operatorname{Tr}(hx')=\sum_Jc^{\rm f}_J\operatorname{Tr}(hs^0_J)+\sum_i\sum_{J,J'}c^{{\rm i},i}_Jc^i_{J'}\operatorname{Tr}(hs^0_{J\cup J'})+\operatorname{Tr}(\delta'z_1)+\operatorname{Tr}(\beta z_1).
\]
Replacing each $\operatorname{Tr}(hs^0_J)$ by $\xi_J$ \eqref{ad:eq:xiJ} and using $\operatorname{Tr}(\delta'z_1)\in\Z$, $|\operatorname{Tr}(\beta z_1)|\le d\varepsilon B_{\rm i}$, we get $m\in\Z$ with
\[
 |\operatorname{Tr}(hx)-m|\le2^{3w}B_{\rm f}\,\eta'+d\,2^{w+1}B_{\rm i}\bigl(1+2dG+2^{3w}B_{\rm f}R\bigr)2^{w+1}\cdot2G\,\eta'+d\,\varepsilon\,B_{\rm i} .
\]
By \eqref{ad:eq:Gbd}, $B_{\rm f}\le e^{34\Omega}$, $2^{3w}\le e^{2\Omega}$, $1+2dG+2^{3w}B_{\rm f}R\le e^{1337\Omega}$, $2G\le e^{6\Omega}$ and $d\le e^\Omega$; with \eqref{ad:eq:num1} the three terms are at most
\[
 e^{(36-48697)\Omega},\qquad e^{(1+1+640+1337+1+6-48697)\Omega},\qquad e^{(1-25000+640)\Omega},
\]
and their sum is at most $3e^{-4}<\frac14$.

\emph{Conclusion.} By Step C and Lemma~\ref{ad:lem:integral}, $h\in\mathfrak D_F^{-1}$; with \eqref{ad:eq:stepA} this is the hypothesis of Lemma~\ref{ad:lem:criterion} for $s^0$, $t$, $G$, $\eta_0$, $C$ and $R$. The numerical conditions are \eqref{ad:eq:num1}. So $s^0$ is a lifting family of exponent $\Lambda=10^5v_F^2L_F$.
\end{proof}

\subsection{A family satisfying the basis condition through a given element}\label{ad:sss:present}
We construct, from the lifting family of Proposition~\ref{ad:prop:lifting} and the elements of Lemma~\ref{ad:lem:code}, a family satisfying the basis condition that contains an integer translate of a given element $\theta$ and has no member equal to an integer of absolute value at most $K$.

For $K\in\N$ and $x\in\OO_F$ put $u_K(x)=K+1+\lceil\overline{|x|}\rceil\in\Z$. Then
\begin{equation}\label{ad:eq:uK}
 x+u_K(x)\ne u\quad(u\in\Z,\ |u|\le K),\qquad |u_K(x)|\le\overline{|x|}+K+2,\qquad \overline{|x+u_K(x)|}\le2\,\overline{|x|}+K+2 .
\end{equation}
Indeed, if $x+u_K(x)=u$ with $|u|\le K$, then $x=u-u_K(x)\in\Z$ and $\overline{|x|}=u_K(x)-u\ge1+\lceil\overline{|x|}\rceil$, which is false.

\begin{lemma}[Presentation]\label{ad:lem:present}
Let $K\in\N$, $\theta\in\OO_F$ with $\overline{|\theta|}\le e^{3L_F}$, and
\[
 \Lambda_K=2\cdot10^6\,v_F^2\,\bigl(L_F+\log(K+1)\bigr).
\]
There are $r\le9v_F$, $s\in\OO_F^r$, $i_1\ne i_2$ in $[r]$, $v\in\Z$ and $\ell\ge1$ such that $s_{i_1}=\theta+v$, $s_i\ne u$ for all $i$ and all $u\in\Z$ with $|u|\le K$, and $s$ is of type $(\ell,\Lambda_K)$.
\end{lemma}

\begin{proof}
Write
\[
 \begin{gathered}
 v_F=w,\qquad L=L_F+\log(K+1)\ge1,\qquad A=300wL,\qquad h=e^{200wL_F},\\
 g=\lceil e^A\rceil.
 \end{gathered}
\]
Let $r_0,s^0$ be as in Proposition~\ref{ad:prop:lifting}.

\emph{The integer $g$.} As $w\ge2$ and $L_F\ge1$, $A\ge1+200wL_F+\log(K+1)$, so
\begin{equation}\label{ad:eq:g}
 g\ge e\,h\,(K+1),\qquad 2\,\overline{|x|}+K+2\le2h+2(K+1)\le4h(K+1)\le2g\quad(\overline{|x|}\le h),\qquad g\ge2(K+1).
\end{equation}
By \eqref{ad:eq:LF}, $\mu_F\le e^{L_F}$, $d\le e^{L_F}$ and $8w\le e^{w+2}$, so $8wd\mu_F\le e^{w+2+2L_F}\le e^{10wL_F}\le g$. Let $t=(t_1,\dots,t_{w+1})$, $c^i$ and $G=(2g)^wg$ be as in Lemma~\ref{ad:lem:code} for $g$, and
\[
 \ell=\log(2g),\qquad 1\le\ell\le A+2,
\]
the upper bound by $2g<2(e^A+1)\le e^{A+2}$.

\emph{The family.} Put $r=r_0+w+2\le8w+2\le9w$ and let $s\in\OO_F^r$ consist of
\[
 s^0_i+u_K(s^0_i)\ \ (1\le i\le r_0),\qquad t_1,\dots,t_{w+1},\qquad \theta+u_K(\theta);
\]
let $i_1$ be the index of the last member, $v=u_K(\theta)$, and $i_2$ the index of $t_1$. By \eqref{ad:eq:uK}, \eqref{ad:eq:g}, $\overline{|s^0_i|}\le h$ and $\overline{|\theta|}\le e^{3L_F}\le h$, all members have house at most $2g=e^\ell$ (F2), and the first $r_0$ and the last are different from every $u\in\Z$ with $|u|\le K$. For $t_j$: $|\phi(t_j)|\ge g/2>K$, so $t_j\ne u$ for $|u|\le K$.

\emph{Lifting.} Let $\Lambda_1=10^5w^2L$. Then $s^0$ is a lifting family of exponent $10^5w^2L_F\le\Lambda_1$,
\[
 \ell r\le(300wL+2)\cdot9w\le\Lambda_1,\qquad |u_K(s^0_i)|\le h+K+2\le2g=e^\ell ,
\]
and Lemma~\ref{ad:lem:extend} (with $e$ the inclusion of the first $r_0$ indices) shows that $s$ is a lifting family of exponent $10\Lambda_1+5\le\Lambda_K$ (F1).

\emph{(F3) and (F4).} $\ell\ge0$, $\ell r\le\Lambda_1\le\Lambda_K$, and by \eqref{ad:eq:LF},
\[
 L_F+4(1+\log d)^2+r\le L+4w^2+9w\le\Lambda_K.
\]
Extend $c^i$ by zero to the subsets of $[r]$ not contained in the index set of $t$. Then $\langle c^i,s\rangle=\langle c^i,t\rangle$, $|c^i|_\ell\le2G$, and (F4) holds with $G=(2g)^wg$.
\end{proof}

\subsection{Copies of a family}\label{ad:sss:copies}
For the proof in \S\ref{ad:sss:proof}, we show that a polynomial flag of $s$ gives a subset flag of the family formed by $k$ copies of $s$.

Let $s\in\OO_F^r$ and $k\ge1$. The family of $k$ copies of $s$ is $S=(S_{(i,j)})_{(i,j)\in[r]\times[k]}$ with $S_{(i,j)}=s_i$; we identify $[r]\times[k]$ with $[rk]$. For $J\subseteq[r]\times[k]$ let $\mu(J)\in\N^r$, $\mu(J)_i=|\{j:(i,j)\in J\}|$, be its \emph{type}; then $|\mu(J)|=|J|$, $\mu(J)_i\le k$ and $S_J=s^{\mu(J)}$.

For $\mu\in\N^r$ with $\mu_i\le k$ for all $i$ put $\operatorname{can}(\mu)=\{(i,j):1\le j\le\mu_i\}$; a subset $J$ is \emph{canonical} if $J=\operatorname{can}(\mu(J))$. So $\mu$ and $\operatorname{can}$ are inverse bijections between the canonical subsets and $\{\mu:\mu_i\le k\}$. For $c\in\Z^{\mathcal P([r]\times[k])}$ put $P_c=\sum_Jc_JX^{\mu(J)}\in\Z[X]$. Then
\begin{equation}\label{ad:eq:Pc}
 \langle c,S\rangle=P_c(s),\qquad P_c(s+X)=\sum_{I\subseteq[r]\times[k]}\partial_Ic\cdot X^{\mu(I)},\qquad \partial_Ic=\sum_{J\supseteq I}c_JS_{J\setminus I},
\end{equation}
because $(s+X)^{\mu(J)}=\prod_{(i,j)\in J}(s_i+X_i)=\sum_{I\subseteq J}S_{J\setminus I}X^{\mu(I)}$.

For $\Phi\in\OO_F[X]^r$ with $\Phi_i(0)=0$ and $\mu,\nu\in\N^r$ let $a^\Phi_{\mu,\nu}$ be the coefficient of $X^\mu$ in $\Phi^\nu=\prod_i\Phi_i^{\nu_i}$. As $\Phi^\nu\in(X)^{|\nu|}$,
\begin{equation}\label{ad:eq:aPhi}
 a^\Phi_{\mu,\nu}=0\quad(|\mu|<|\nu|),\qquad (\eta\circ\Phi)_\mu=\sum_{\nu\in A_m}a^\Phi_{\mu,\nu}\eta_\nu\quad(\eta\in\OO_F[X],\ \eta(0)=0,\ \mu\in A_m).
\end{equation}

\begin{lemma}[Copies]\label{ad:lem:copies}
Let $s\in\OO_F^r$, $m,k,k'\in\N$ with $m\le k$, $k'\le k$ and $k\ge1$, and $\ell,H,E\in\R$ with $\ell\ge0$ and $\ell m\le H$. If there is a polynomial flag of $s$ at $m$ with $(k',\ell,H,E)$, then there is a subset flag of the family $S$ of $k$ copies of $s$ at $m$ with $(\ell,H,E)$.
\end{lemma}

\begin{proof}
Let $(\Phi,G,\rho,\delta,\omega)$ be the polynomial flag and $\mathcal J_m=\{I\subseteq[r]\times[k]:1\le|I|<m\}$. As $m\le k$, every $\mu\in A_m$ has $\mu_i\le k$; so $I\mapsto\mu(I)$ is a bijection from the set $\mathcal J_m^{\rm c}$ of canonical $I\in\mathcal J_m$ onto $A_m$. Let $e:\mathcal J_m\to\{0,\dots,|\mathcal J_m|-1\}$ be a bijection. Define
\[
 g_{I,I'}=\begin{cases}a^\Phi_{\mu(I),\mu(I')}&I\in\mathcal J_m^{\rm c},\\ [I=I']&I\notin\mathcal J_m^{\rm c},\end{cases}\qquad
 \operatorname{rk}I=\begin{cases}m|\mathcal J_m|+\rho(\mu(I))&I\in\mathcal J_m^{\rm c},\\ e(I)+|\mathcal J_m|\,|I|&I\notin\mathcal J_m^{\rm c},\end{cases}
\]
and $(\delta_I,\omega_I)=(\delta_{\mu(I)},\omega_{\mu(I)})$ for $I\in\mathcal J_m^{\rm c}$, $(\delta_I,\omega_I)=(1,\ell|I|)$ otherwise.

\emph{The matrix $g$.} By \eqref{ad:eq:aPhi}, $g_{I,I'}\ne0$ implies $|I'|\le|I|$. Ordering $\mathcal J_m$ with the noncanonical subsets first, $g$ is block lower triangular with diagonal blocks $1$ and $g^{\rm c}=(a^\Phi_{\mu,\nu})_{\mu,\nu\in A_m}$; so $\det g=\det g^{\rm c}$. For $\nu\in A_m$, (P1) and \eqref{ad:eq:aPhi} for $\eta=X^\nu$ and then for $\Phi^\nu$ with $G$ in place of $\Phi$ give
\[
 [\mu=\nu]=\bigl(X^\nu\circ\Phi\circ G\bigr)_\mu=\bigl(\Phi^\nu\circ G\bigr)_\mu=\sum_{\lambda\in A_m}a^G_{\mu,\lambda}a^\Phi_{\lambda,\nu}\qquad(\mu\in A_m),
\]
so $(a^G_{\mu,\lambda})$ is inverse to $g^{\rm c}$ and $\det g\in\OO_F^\times$.

\emph{Ranks and bounds.} For noncanonical $I$, $\operatorname{rk}I<|\mathcal J_m|+|\mathcal J_m|(m-1)=m|\mathcal J_m|$; so noncanonical subsets have smaller rank than canonical ones, $\operatorname{rk}$ is injective ($\rho$ is injective on $A_m$), and for noncanonical $I,I'$,
\begin{equation}\label{ad:eq:rkcard}
 \operatorname{rk}I<\operatorname{rk}I'\ \Longrightarrow\ |I|\le|I'| .
\end{equation}
By (P2), $\overline{|\delta_I|}\le e^H$ and $|\omega_I|\le H$ for canonical $I$; for noncanonical $I$, $\overline{|1|}=1\le e^H$ and $0\le\ell|I|\le\ell m\le H$. The sum $\sum_I(m-|I|)(\omega_I-\ell|I|)$ has zero terms at the noncanonical $I$ and equals $\sum_{\mu\in A_m}(m-|\mu|)(\omega_\mu-\ell|\mu|)\le E$ by (P4).

\emph{The products $g\,\partial c$.} Let $c\in\Z^{\mathcal P([r]\times[k])}$ with $\langle c,S\rangle=0$ and $\eta=P_c(s+X)$; then $\eta(0)=P_c(s)=0$. By \eqref{ad:eq:Pc}, $\eta_\nu=\sum_{I':\mu(I')=\nu}\partial_{I'}c$, and by \eqref{ad:eq:aPhi}
\begin{equation}\label{ad:eq:gdc}
 (g\,\partial c)_I=\sum_{\nu\in A_m}a^\Phi_{\mu(I),\nu}\,\eta_\nu=\bigl(P_c(s+X)\circ\Phi\bigr)_{\mu(I)}\quad(I\in\mathcal J_m^{\rm c}),\qquad (g\,\partial c)_I=\partial_Ic\quad(I\notin\mathcal J_m^{\rm c}).
\end{equation}

\emph{Canonical $I$.} Let $N\in\Z$ and $P$ as in (P3) for $\mu=\mu(I)$. As $\deg_{X_i}P\le k'\le k$, we may put $c_J=P_{\mu(J)}$ for canonical $J$ and $c_J=0$ otherwise; then $P_c=P$, $\langle c,S\rangle=P(s)=0$, and
\[
 |c|_\ell=\max_\alpha|P_\alpha|e^{\ell|\alpha|}\le|N|e^{\omega_I}+e^H.
\]
By \eqref{ad:eq:gdc}, $(g\,\partial c)_I=N\delta_I$. If $\operatorname{rk}I'>\operatorname{rk}I$, then $I'$ is canonical with $\rho(\mu(I'))>\rho(\mu(I))$, and $(g\,\partial c)_{I'}=0$ by (P3).

\emph{Noncanonical $I$.} Let $N\in\Z$, $I_0=\operatorname{can}(\mu(I))\ne I$ and $c=N(e_I-e_{I_0})$. Then $|I_0|=|I|$, $P_c=N(X^{\mu(I)}-X^{\mu(I_0)})=0$, $\langle c,S\rangle=0$ and $|c|_\ell=|N|e^{\ell|I|}=|N|e^{\omega_I}$. For $I'\in\mathcal J_m$,
\[
 \partial_{I'}c=N\bigl([I'\subseteq I]\,S_{I\setminus I'}-[I'\subseteq I_0]\,S_{I_0\setminus I'}\bigr).
\]
As $I\not\subseteq I_0$, $(g\,\partial c)_I=\partial_Ic=N=N\delta_I$. Let $\operatorname{rk}I'>\operatorname{rk}I$. If $I'$ is canonical,
\[
 (g\,\partial c)_{I'}=(P_c(s+X)\circ\Phi)_{\mu(I')}=0.
\]
If $I'$ is noncanonical, then $|I'|\ge|I|=|I_0|$ by \eqref{ad:eq:rkcard}; $I'\subseteq I$ would give $I'=I$, and $I'\subseteq I_0$ would give $I'=I_0$, which is canonical; so $(g\,\partial c)_{I'}=\partial_{I'}c=0$.
\end{proof}

\subsection{Proof of Proposition~\ref{ad:prop:data}}\label{ad:sss:proof}
We prove Proposition~\ref{ad:prop:data} from Lemmas~\ref{ad:lem:value}, \ref{ad:lem:present} and~\ref{ad:lem:copies} and Propositions~\ref{ad:inp:conductor}--\ref{ad:inp:flag}.

\begin{proof}[Proof of Proposition~\ref{ad:prop:data}]
Put $w=v_F$, $K=U^{13}$, $L=L_F+\log(K+1)\ge1$ and $\Lambda=\Lambda_K=2\cdot10^6w^2L$, so that $H_{\rm a}=10^{12}n^6w^2L$.

\emph{The elements $\delta$ and $\theta$.} Corollary~\ref{cor:balancedideal} with $I=\mathfrak D_F$ and $N_v=e^{\delta_F}$ ($N(\mathfrak D_F)=|D_F|=\prod_vN_v^{m_v}$) gives $0\ne\delta\in\mathfrak D_F$ with $\overline{|\delta|}\le3\mu_Fe^{\delta_F}=e^{L_F}$. Let $\theta$ be as in Proposition~\ref{ad:inp:theta} for $\delta$; by \eqref{ad:eq:LF}, $\overline{|\theta|}\le\mu_Fe^{2L_F}\le e^{3L_F}$.

\emph{The family.} Lemma~\ref{ad:lem:present} gives $r'\le9w$, $s'\in\OO_F^{r'}$, $i_1\ne i_2$, $v$ and $\ell$ with $s'_{i_1}=\theta+v$, $s'_i\ne u$ for $u\in\Z$, $|u|\le K$, and $s'$ of type $(\ell,\Lambda)$. Let $s$ be the family of $k=4n$ copies of $s'$ and $r=4nr'\le36nw\le40nv_F$.

\emph{Flags.} As $\overline{|\delta|}\le e^{L_F}\le e^\Lambda$, Proposition~\ref{ad:inp:conductor} gives for every $i$ a polynomial $P$ with $P(s'+X)\equiv\delta X_i\pmod{(X)^2}$. By (L1), every $x\in\OO_F$ is $\langle c,s'\rangle$; so Proposition~\ref{ad:inp:theta} gives for every $i$ some $a\in\OO_F$ and $P'$ with $P'(s'+X)\equiv X_i-aX_{i_1}\pmod{(X)^2}$. Let $0\le m\le n$. Proposition~\ref{ad:inp:flag} gives a polynomial flag of $s'$ at $m$ with $(4m,\ell,H_m,E_m)$,
\[
 H_m=500(m+1)^5(\Lambda+w),\qquad E_m=m^5L_F+40m^4(r'+w)(r'+1)^m .
\]
We have $m\le4n$, $4m\le4n$, $\ell\ge0$, and $\ell m\le\Lambda m\le H_m$ by $\ell\le\ell r'\le\Lambda$. Lemma~\ref{ad:lem:copies} gives a subset flag of $s$ at $m$ with $(\ell,H_m,E_m)$. Now $(m+1)^5\le32n^5$ and $w\le w^2L$, so
\[
 H_m\le500\cdot32\,n^5\,(2\cdot10^6+1)\,w^2L\le10^{12}n^6w^2L=H_{\rm a},
\]
and, by $r'+w\le10w$, $r'+1\le10w$ and $400n^4w\le n(100nw)^3\le(10n)^n(100nw)^3$,
\[
 40m^4(r'+w)(r'+1)^m\le400n^4w\,(10w)^n\le(10w)^n(10n)^n(100nw)^3=(100nw)^{n+3}=T_{\rm a},
\]
so that $E_m\le n^5L_F+T_{\rm a}=E_{\rm a}+T_{\rm a}$.
Hence there is a subset flag of $s$ at $m$ with $(\ell,H_{\rm a},E_{\rm a}+T_{\rm a})$; this is (D4).

\emph{(D1) and (D2).} By (F2), $\overline{|s_i|}\le e^\ell$; the members of $s$ are members of $s'$, so $s_i\ne u$ for $u\in\Z$, $|u|\le U^{13}$. By (F3), $\ell\ge0$ and
\[
 \ell r=4n\,\ell r'\le4n\Lambda=8\cdot10^6\,nw^2L\le H_{\rm a}.
\]

\emph{(D3).} Let $x\in\OO_F$. Lemma~\ref{ad:lem:value} gives $c'\in\Z^{\mathcal P[r']}$ with $\langle c',s'\rangle=x$ and $|c'|_\ell\le8d^2\,\overline{|x|}+e^{2\Lambda}$. Let $c_{J\times\{1\}}=c'_J$ for $J\subseteq[r']$ and $c_I=0$ for the other subsets $I$ of $[r']\times[4n]$. Then $\partial_\varnothing c=\langle c,s\rangle=x$ and $|c|_\ell=|c'|_\ell$. By \eqref{ad:eq:LF},
\[
 8d^2\le2^{2w-1}\le e^{2w}\le e^{T_{\rm a}},\qquad 2\Lambda\le H_{\rm a}.
\]
So $|c_I|e^{\ell|I|}\le e^{T_{\rm a}}\overline{|x|}+e^{H_{\rm a}}$.

The data $(r,s,\ell)$ are constructed from $F$, $n$ and $K=U^{13}$ alone.
\end{proof}

\section{Conductor polynomials, the element \texorpdfstring{$\theta$}{theta} and polynomial flags}\label{af:ss:flags}
\sectionopening{We prove the three assertions on conductors and flags used in \S\ref{ad:ss:anchordata}: Propositions~\ref{ad:inp:conductor}, \ref{ad:inp:theta} and~\ref{ad:inp:flag}. We use the notation of \S\ref{ad:sss:defs}: lifting families (Definition~\ref{ad:def:family}), bases with bounded trace duals (Definition~\ref{ad:def:frame}), families satisfying the basis condition (Definition~\ref{ad:def:framed}), sizes, jets and the ideal $I_s$ (Definition~\ref{ad:def:sizes}) and polynomial flags (Definition~\ref{ad:def:pflag}), together with Lemmas~\ref{ad:lem:calc} and~\ref{ad:lem:value}. In \S\ref{af:sss:conductor} we construct conductor polynomials from a reduced integral basis; in \S\ref{af:sss:theta} we choose $\theta$; in \S\ref{af:sss:power} we show that a polynomial whose Taylor expansion at $s$ vanishes to order $a$ lies in $I_s^a$, and that every jet becomes a jet of a polynomial after multiplication by a power of $\delta$; in \S\ref{af:sss:bounded} we replace a jet of a relation by the jet of a relation of controlled size; in \S\ref{af:sss:flag} we assemble the polynomial flag.}

Throughout, $(X)$ denotes the ideal generated by $X_1,\dots,X_r$ in $\OO_F[X]$ or in $F[X]=F[X_1,\dots,X_r]$, and for $\eta,\eta'\in F[X]$ we write $\eta\equiv\eta'\pmod{(X)^m}$ if $\eta_\mu=\eta'_\mu$ for $|\mu|<m$. For $P\in\Z[X]$ and $s\in\OO_F^r$ we have $P(s+X)\in\OO_F[X]$, $P(s+X)_0=P(s)$, and $P\mapsto P(s+X)$ is a ring homomorphism. We put $c_d=e^{4(1+\log d)^2}$. The rules
\begin{equation}\label{af:eq:sizerules}
 \begin{aligned}
 &P,P'\ \text{of sizes }(\ell,k;B),(\ell,k;B')\ \Longrightarrow\ P+P'\ \text{of size }(\ell,k;B+B'),\\ &nP\ \text{of size }(\ell,k;|n|B)\ (n\in\Z),\\
 &P\ \text{of size }(\ell,k;B),\ k\le k',\ B\le B'\ \Longrightarrow\ P\ \text{of size }(\ell,k';B'),\qquad X_i\ \text{has size }(\ell,1;e^\ell)
 \end{aligned}
\end{equation}
follow from Definition~\ref{ad:def:sizes}.

\subsection{Conductor polynomials}\label{af:sss:conductor}
We prove Proposition~\ref{ad:inp:conductor}. The polynomial is $\sum_j(X_i\Omega_j-\sum_kt_{jk}\Omega_k)L_j$, where $\Omega_j$ and $L_j$ represent a reduced integral basis $\omega_j$ and the elements $\delta\omega'_j$ of the dual basis multiplied by $\delta$.

\begin{lemma}[Reduced basis and dual basis]\label{af:lem:dual}
There are a $\Z$-basis $\omega_1,\dots,\omega_d$ of $\OO_F$ and $\omega'_1,\dots,\omega'_d\in F$ with $\operatorname{Tr}(\omega'_k\omega_j)=[j=k]$ such that:
\begin{enumerate}
\item[(i)] $\overline{|\omega_j|}\le c_de^{\delta_F}$, and $x=\sum_jx_j\omega_j$ with $x_j\in\Z$ implies $|x_j|\le c_d\,\overline{|x|}$ $(x\in\OO_F)$;
\item[(ii)] $\overline{|\omega'_j|}\le c_d$;
\item[(iii)] $\sum_j\omega_j\omega'_j=1$;
\item[(iv)] $\delta\omega'_j\in\OO_F$ for every $\delta\in\mathfrak D_F$;
\item[(v)] for $x\in\OO_F$ and $t_{jk}=\operatorname{Tr}(\omega'_kx\omega_j)$: $t_{jk}\in\Z$, $|t_{jk}|\le c_d\,\overline{|x\omega_j|}$ and
\[
 x\omega_j=\sum_kt_{jk}\omega_k,\qquad x\omega'_k=\sum_jt_{jk}\omega'_j\qquad(1\le j,k\le d).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\omega_j$ be the basis of Lemma~\ref{ea:lem:basis}, with $c(d)=d^{\lceil\log_2d\rceil}$, and $L=\log d$. As $\lceil\log_2d\rceil\le1+\frac32L$,
\[
 \log\bigl(d\,c(d)\bigr)\le2L+\tfrac32L^2\le4(1+L)^2,\qquad \log\bigl(d^{3/2}c(d)\bigr)+L^2+2L\le\tfrac92L+\tfrac52L^2\le4(1+L)^2 .
\]
So the bounds of Lemma~\ref{ea:lem:basis} give (i). Let $\omega'_k$ be the dual basis of $F$ for the nondegenerate form $\operatorname{Tr}(xy)$. Then
\begin{equation}\label{af:eq:dualexp}
 y=\sum_k\operatorname{Tr}(\omega'_ky)\,\omega_k=\sum_k\operatorname{Tr}(\omega_ky)\,\omega'_k\qquad(y\in F),
\end{equation}
and $x_k=\operatorname{Tr}(\omega'_kx)$ in (i).

(ii) Fix $k$. For $y\in F$ there is $N\in\N_{\ge1}$ with $Ny\in\OO_F$, so (i) gives $|\operatorname{Tr}(\omega'_ky)|\le c_d\,\overline{|y|}$ for all $y\in F$. Let $\Sigma$ be the set of embeddings $\phi:F\to\mathbb C$, $V_F=\{z\in\mathbb C^\Sigma:z_{\bar\phi}=\overline{z_\phi}\}$, and embed $F$ diagonally; $F$ is dense in $V_F$. Both sides of
\[
 \Bigl|\sum_{\phi\in\Sigma}\phi(\omega'_k)z_\phi\Bigr|\le c_d\max_\phi|z_\phi|
\]
are continuous on $V_F$, so it holds on $V_F$. For $z_\phi=\overline{\phi(\omega'_k)}/|\phi(\omega'_k)|$ (note $\omega'_k\ne0$, and $z\in V_F$) it gives $\sum_\phi|\phi(\omega'_k)|\le c_d$, hence (ii).

(iii) For $x\in F$, \eqref{af:eq:dualexp} gives $x\omega_j=\sum_k\operatorname{Tr}(\omega'_kx\omega_j)\omega_k$; taking the trace of the $\Q$-linear map $y\mapsto xy$ in the basis $(\omega_j)$,
\[
 \operatorname{Tr}(x)=\sum_j\operatorname{Tr}(\omega'_jx\omega_j)=\operatorname{Tr}\Bigl(x\sum_j\omega_j\omega'_j\Bigr).
\]
As the trace form is nondegenerate, $\sum_j\omega_j\omega'_j=1$.

(iv) $\operatorname{Tr}(\omega'_j\OO_F)\subseteq\Z$, so
\[
 \omega'_j\in\mathfrak D_F^{-1},\qquad \delta\omega'_j\in\mathfrak D_F\mathfrak D_F^{-1}=\OO_F.
\]

(v) $t_{jk}$ is the $k$-th coordinate of $x\omega_j\in\OO_F$, so $t_{jk}\in\Z$, the bound follows from (i), and the first identity is \eqref{af:eq:dualexp}. By \eqref{af:eq:dualexp},
\[
 x\omega'_k=\sum_j\operatorname{Tr}(\omega_jx\omega'_k)\omega'_j=\sum_jt_{jk}\omega'_j.
\]
\end{proof}

\begin{lemma}\label{af:lem:condid}
Let $s\in\OO_F^r$, $i\in[r]$, $n\ge1$, $\delta\in\OO_F$, $t\in\Z^{n\times n}$ and $\Omega_j,L_j\in\Z[X]$ $(1\le j\le n)$ with
\[
 s_i\Omega_j(s)=\sum_kt_{jk}\Omega_k(s),\qquad s_iL_k(s)=\sum_jt_{jk}L_j(s),\qquad \sum_j\Omega_j(s)L_j(s)=\delta .
\]
Then $P=\sum_j\bigl(X_i\Omega_j-\sum_kt_{jk}\Omega_k\bigr)L_j$ satisfies $P(s+X)\equiv\delta X_i\pmod{(X)^2}$.
\end{lemma}

\begin{proof}
For $\eta\in\OO_F[X]$ let $\lambda(\eta)=\sum_q\eta_{e_q}X_q$ be its linear part. Put
\[
 Q_j=X_i\Omega_j-\sum_kt_{jk}\Omega_k,\qquad w_j=\Omega_j(s),\qquad z_j=L_j(s).
\]
Then $Q_j(s)=s_iw_j-\sum_kt_{jk}w_k=0$, so $Q_j(s+X)\in(X)$ and
\[
 P(s+X)=\sum_jQ_j(s+X)L_j(s+X)\equiv\sum_jz_j\lambda\bigl(Q_j(s+X)\bigr)\pmod{(X)^2}.
\]
As $Q_j(s+X)=(s_i+X_i)\Omega_j(s+X)-\sum_kt_{jk}\Omega_k(s+X)$,
\[
 \lambda(Q_j(s+X))=w_jX_i+s_i\lambda(\Omega_j(s+X))-\sum_kt_{jk}\lambda(\Omega_k(s+X)).
\]
By $\sum_jt_{jk}z_j=s_iz_k$ and $\sum_jz_jw_j=\delta$,
\[
 \sum_jz_j\lambda\bigl(Q_j(s+X)\bigr)=\delta X_i+\sum_js_iz_j\lambda\bigl(\Omega_j(s+X)\bigr)-\sum_ks_iz_k\lambda\bigl(\Omega_k(s+X)\bigr)=\delta X_i .
\]
The constant terms vanish. Hence $P(s+X)\equiv\delta X_i\pmod{(X)^2}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ad:inp:conductor}]
Let $i\in[r]$; so $r\ge1$. Put $E=e^\Lambda$. By (F3) and \eqref{ad:eq:LF},
\[
 E\ge e^{L_F}c_de^r=6d^2e^{2\delta_F}c_de^r,\qquad \ell\le\ell r\le\Lambda.
\]
As $e^r\ge e$,
\begin{equation}\label{af:eq:Ebounds}
 E\ge8d^2,\qquad E\ge8,\qquad E\ge d,\qquad E\ge c_de^{\delta_F}\ge c_d,\qquad E\ge e^r,\qquad E\ge e^\ell .
\end{equation}
By Lemmas~\ref{ad:lem:value} and~\ref{ad:lem:calc}(c), every $x\in\OO_F$ is $x=Q(s)$ with $Q\in\Z[X]$ of size $(\ell,1;8d^2\,\overline{|x|}+E^2)$.

Let $\omega_j,\omega'_j$ be as in Lemma~\ref{af:lem:dual}, $z_j=\delta\omega'_j\in\OO_F$ and $t_{jk}=\operatorname{Tr}(\omega'_ks_i\omega_j)$. By Lemma~\ref{af:lem:dual} and \eqref{af:eq:Ebounds},
\[
 \overline{|\omega_j|}\le E,\qquad \overline{|z_j|}\le Ec_d\le E^2,\qquad |t_{jk}|\le c_d\,\overline{|s_i|}\,\overline{|\omega_j|}\le E^3 .
\]
Choose $\Omega_j,L_j\in\Z[X]$ with $\Omega_j(s)=\omega_j$, $L_j(s)=z_j$ and sizes $(\ell,1;8d^2E+E^2)$, $(\ell,1;8d^2E^2+E^2)$; by $8d^2\le E$ and $E\ge8$ these are sizes $(\ell,1;E^3)$ and $(\ell,1;E^4)$. Lemma~\ref{af:lem:dual}(iii),(v) give $s_i\omega_j=\sum_kt_{jk}\omega_k$, $s_iz_k=\sum_jt_{jk}z_j$ and $\sum_j\omega_jz_j=\delta$. By Lemma~\ref{af:lem:condid}, $P=\sum_jQ_jL_j$ with $Q_j=X_i\Omega_j-\sum_kt_{jk}\Omega_k$ satisfies $P(s+X)\equiv\delta X_i\pmod{(X)^2}$.

Sizes, by Lemma~\ref{ad:lem:calc}(b), \eqref{af:eq:sizerules} and \eqref{af:eq:Ebounds}: $X_i$ has size $(\ell,1;E)$, so
\[
 \begin{aligned}
 &X_i\Omega_j:\ (\ell,2;e^rE\cdot E^3)\subseteq(\ell,2;E^5),\qquad \textstyle\sum_kt_{jk}\Omega_k:\ (\ell,2;dE^3E^3)\subseteq(\ell,2;E^7),\\
 &Q_j:\ (\ell,2;E^5+E^7)\subseteq(\ell,2;E^8),
 \end{aligned}
\]
where $(\ell,k;B)\subseteq(\ell,k';B')$ means that size $(\ell,k;B)$ implies size $(\ell,k';B')$. Then $Q_jL_j$ has size $(\ell,3;e^{2r}E^8E^4)\subseteq(\ell,3;E^{14})$, and $P$ has size $(\ell,3;dE^{14})\subseteq(\ell,4;E^{15})\subseteq(\ell,4;e^{40\Lambda})$.
\end{proof}

\subsection{The element \texorpdfstring{$\theta$}{theta}}\label{af:sss:theta}
We prove Proposition~\ref{ad:inp:theta}. For $s\in\OO_F^r$ and $P\in\Z[X]$ let $\nabla P(s)=(\partial_1P(s),\dots,\partial_rP(s))\in\OO_F^r$, where $\partial_q=\partial/\partial X_q$, and let $e_1,\dots,e_r$ be the standard basis of $\OO_F^r$. By Taylor's formula and the Leibniz rule,
\begin{equation}\label{af:eq:grad}
 \begin{gathered}
 P(s+X)\equiv P(s)+\textstyle\sum_q\partial_qP(s)X_q\pmod{(X)^2},\\
 \nabla(PQ)(s)=P(s)\nabla Q(s)+Q(s)\nabla P(s),\qquad \nabla(P^n)(s)=nP(s)^{n-1}\nabla P(s).
 \end{gathered}
\end{equation}

\begin{lemma}\label{af:lem:thetachoice}
Let $0\ne\delta\in\OO_F$. There is $\theta\in\OO_F$ with $\overline{|\theta|}\le\mu_F\,\overline{|\delta|}^2$ and $\theta\in\mathfrak p\setminus\mathfrak p^2$ for every prime ideal $\mathfrak p\ni\delta$.
\end{lemma}

\begin{proof}
Let $\mathfrak p_1,\dots,\mathfrak p_k$ be the prime ideals containing $\delta$, and $x_q\in\mathfrak p_q\setminus\mathfrak p_q^2$. The ideals $\mathfrak p_q^2$ are pairwise coprime, so by the Chinese remainder theorem there is $y\in\OO_F$ with $y-x_q\in\mathfrak p_q^2$ for all $q$. Corollary~\ref{cor:division} with $a=y$, $u=\delta^2$ gives $c\in\OO_F$ with $|y-c\delta^2|_v\le\mu_F|\delta|_v^2\le\mu_F\,\overline{|\delta|}^2$ for all $v\mid\infty$.

Put $\theta=y-c\delta^2$. Then $\overline{|\theta|}=\max_v|\theta|_v\le\mu_F\,\overline{|\delta|}^2$, and $\theta-x_q\in\mathfrak p_q^2$ because $\delta^2\in\mathfrak p_q^2$; so $\theta\in\mathfrak p_q\setminus\mathfrak p_q^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ad:inp:theta}]
Let $\theta$ be as in Lemma~\ref{af:lem:thetachoice}, and $s,i_1,v$ as in the statement. By Lemma~\ref{ad:lem:calc}(c), every $x\in\OO_F$ is $x=Q(s)$ for some $Q\in\Z[X]$. Let
\[
 D=\{\nabla P(s):P\in I_s\}\subseteq\OO_F^r,\qquad K=\OO_Fe_{i_1}+D .
\]
$D$ is an $\OO_F$-submodule: it is additive, and for $a=A(s)$ and $P\in I_s$, \eqref{af:eq:grad} gives $a\nabla P(s)=\nabla(AP)(s)$ with $AP\in I_s$. \[
 Q(s)=Q'(s) \Longrightarrow Q-Q'\in I_s,\quad \nabla Q(s)-\nabla Q'(s)\in D.
\]
Let $P_i$ be the polynomials of the hypothesis. By \eqref{af:eq:grad}, $P_i(s)=0$ and $\nabla P_i(s)=\delta e_i$; so $\delta\OO_F^r\subseteq D\subseteq K$.

\emph{Local step.} Let $\mathfrak p$ be a prime ideal with $\delta\in\mathfrak p$, and $K'=K+\mathfrak p\OO_F^r$. Call $y\in\OO_F$ good if $\nabla Q(s)\in K'$ for one, equivalently for every, $Q\in\Z[X]$ with $Q(s)=y$. The good elements form an additive group, since $\nabla$ is additive.

(1) If $y=ab$ with $a,b\in\mathfrak p$, $a=A(s)$, $b=B(s)$, then $\nabla(AB)(s)=a\nabla B(s)+b\nabla A(s)\in\mathfrak p\OO_F^r$; so every element of $\mathfrak p^2$ is good.

(2) The ideal $\theta\OO_F+\mathfrak p^2$ lies between $\mathfrak p^2$ and $\mathfrak p$ and is different from $\mathfrak p^2$; by unique factorization of ideals it equals $\mathfrak p$. Let $y=z\theta+b\in\mathfrak p$ with $b\in\mathfrak p^2$, $z=Z(s)$, $b=B(s)$, and $Q'=Z\cdot(X_{i_1}-v)+B$. Then $Q'(s)=z\theta+b=y$ and
\[
 \nabla Q'(s)=z\,e_{i_1}+\theta\,\nabla Z(s)+\nabla B(s)\in K' ,
\]
by (1) and $\theta\in\mathfrak p$. So every element of $\mathfrak p$ is good.

(3) Let
\[
 Q\in\Z[X],\qquad y=Q(s),\qquad n=|\OO_F/\mathfrak p|.
\]
Then $n\in\mathfrak p$ and $y-y^n\in\mathfrak p$. By (2) and \eqref{af:eq:grad},
\[
 \nabla Q(s)=\nabla(Q-Q^n)(s)+n\,y^{n-1}\nabla Q(s)\in K' .
\]
For $Q=X_i$ this gives $e_i\in K'$. Hence $K+\mathfrak p\OO_F^r=\OO_F^r$.

\emph{Global step.} If $\mathfrak a,\mathfrak b$ are ideals with $K+\mathfrak a\OO_F^r=K+\mathfrak b\OO_F^r=\OO_F^r$, then
\[
 \OO_F^r=K+\mathfrak a(K+\mathfrak b\OO_F^r)\subseteq K+\mathfrak a\mathfrak b\OO_F^r.
\]
Writing $\delta\OO_F$ as a product of prime ideals containing $\delta$, we get $K+\delta\OO_F^r=\OO_F^r$, and $\delta\OO_F^r\subseteq K$ gives $K=\OO_F^r$.

\emph{Conclusion.} Let $i\in[r]$. Then $e_i=ae_{i_1}+\nabla P(s)$ with $a\in\OO_F$ and $P\in I_s$, and by \eqref{af:eq:grad},
\[
 P(s+X)\equiv\sum_q\partial_qP(s)X_q=X_i-aX_{i_1}\pmod{(X)^2}.
\]
\end{proof}

\subsection{Jets of relations}\label{af:sss:power}
We prove two algebraic facts on a family $s\in\OO_F^r$ for which every element of $\OO_F$ is a value $Q(s)$, $Q\in\Z[X]$, and which has conductor polynomials for some $\delta$: a power of $\delta$ times any jet is the jet of some $P(s+X)$ (Lemma~\ref{af:lem:deltapower}), and $P(s+X)\equiv0\pmod{(X)^a}$ implies $P\in I_s^a$ (Lemma~\ref{af:lem:power}). The power estimate enters the bounded representation in \S\ref{af:sss:bounded}.

The second rests on the fact that $I_s$ is locally generated by $r$ elements (Lemma~\ref{af:lem:local}). We use the following standard facts: $\Z[X]$ is noetherian (Hilbert's basis theorem); if $A$ is a Jacobson ring (for instance $A=\Z$, or a finitely generated $\Z$-algebra) and $\mathfrak n$ is a maximal ideal of $A[Y]$, then $\mathfrak n\cap A$ is a maximal ideal of $A$ \cite[Theorem~4.19]{Eisenbud}; and if $M$ is a finitely generated module over a ring $R$ and $\mathfrak m$ is an ideal with $M=\mathfrak mM$, then there is $u\in1+\mathfrak m$ with $uM=0$ \cite[Corollary~2.5]{AM}.

We say that $s\in\OO_F^r$ \emph{presents} $\OO_F$ if every $x\in\OO_F$ is $x=Q(s)$ for some $Q\in\Z[X]$; this holds if every $x$ is $\langle c,s\rangle$ (Lemma~\ref{ad:lem:calc}(c)). Then $P\mapsto P(s)$ is a surjection $\Z[X]\to\OO_F$ with kernel $I_s$, and $I_s$ is a prime ideal.

\begin{lemma}\label{af:lem:deltapower}
Let $s\in\OO_F^r$ present $\OO_F$, $\delta\in\OO_F$, and $P_i\in\Z[X]$ with $P_i(s+X)\equiv\delta X_i\pmod{(X)^2}$ $(i\in[r])$. For every $m\in\N$ and $\eta\in\OO_F[X]$ there is $P\in\Z[X]$ with $P(s+X)\equiv\delta^{m^3}\eta\pmod{(X)^m}$.
\end{lemma}

\begin{proof}
Let $S=\{P(s+X):P\in\Z[X]\}$, a subring of $\OO_F[X]$, and write $\eta\in S+(X)^j$ if $\eta-\sigma\in(X)^j$ for some $\sigma\in S$. Then $S+(X)^j$ is an additive group with $S\cdot(S+(X)^j)\subseteq S+(X)^j$. Choose $D\in\Z[X]$ with $D(s)=\delta$ and put $\mathsf d=D(s+X)\in S$. Then $\mathsf d-\delta\in(X)$ and
\[
 \mathsf dX_i-P_i(s+X)=(\mathsf d-\delta)X_i+\bigl(\delta X_i-P_i(s+X)\bigr)\in(X)^2 .
\]

\emph{Step 1: $j\in\N$, $\eta\in(X)^j$ $\Longrightarrow$ $\mathsf d^j\eta\in S+(X)^{j+1}$.} The element $\eta$ is a finite sum of terms $aX^\mu$ with $a\in\OO_F$, $|\mu|\ge j$; for $|\mu|>j$, $\mathsf d^jaX^\mu\in(X)^{j+1}$, and $S+(X)^{j+1}$ is an additive group, so it suffices to take $\eta=aX^\mu$ with $|\mu|=j$. Choose $A$ with $A(s)=a$, and put $y_i=\mathsf dX_i$, $q_i=P_i(s+X)$.

Then $y_i,q_i\in(X)$ and $y_i-q_i\in(X)^2$, so $y^\mu-q^\mu\in(X)^{j+1}$; also $A(s+X)-a\in(X)$. Hence
\[
 \mathsf d^ja X^\mu-A(s+X)q^\mu=(a-A(s+X))\,y^\mu+A(s+X)\,(y^\mu-q^\mu)\in(X)^{j+1},
\]
and $A(s+X)q^\mu=(A\prod_iP_i^{\mu_i})(s+X)\in S$.

\emph{Step 2: $k\in\N$, $\eta\in\OO_F[X]$ $\Longrightarrow$ $\mathsf d^{k^2}\eta\in S+(X)^k$.} Induction on $k$; $k=0$ is trivial. If $\mathsf d^{k^2}\eta=\sigma+\varepsilon$ with $\sigma\in S$, $\varepsilon\in(X)^k$, then by Step~1 $\mathsf d^k\varepsilon=\sigma'+\varepsilon'$ with $\sigma'\in S$, $\varepsilon'\in(X)^{k+1}$, and
\[
 \mathsf d^{(k+1)^2}\eta=\mathsf d^{2k+1}\sigma+\mathsf d^{k+1}\sigma'+\mathsf d^{k+1}\varepsilon'\in S+(X)^{k+1}.
\]

\emph{Step 3.} Let $m\ge1$ (for $m=0$ there is nothing to prove). By the binomial formula,
\[
 \delta^{m^3}\eta=\sum_{k=0}^{m^3}\binom{m^3}{k}\mathsf d^k(\delta-\mathsf d)^{m^3-k}\eta .
\]
If $m^3-k\ge m$, the term lies in $(X)^m$. Otherwise $k>m^3-m\ge m^2-1$, so $k\ge m^2$, and by Step~2 the term is $\mathsf d^{k-m^2}\cdot\mathsf d^{m^2}\eta'\in S\cdot(S+(X)^m)\subseteq S+(X)^m$ with $\eta'=\binom{m^3}k(\delta-\mathsf d)^{m^3-k}\eta$. Hence $\delta^{m^3}\eta\in S+(X)^m$.
\end{proof}

\begin{lemma}\label{af:lem:maximal}
Every maximal ideal of $\Z[X_1,\dots,X_r]$ is generated by $r+1$ elements.
\end{lemma}

\begin{proof}
Induction on $r$. For $r=0$, $\Z$ is a principal ideal domain. Let $r\ge1$, $A=\Z[X_1,\dots,X_{r-1}]$, so $\Z[X]=A[X_r]$, and let $\mathfrak n$ be a maximal ideal of $A[X_r]$. Since $A$ is a Jacobson ring, $\mathfrak m=\mathfrak n\cap A$ is maximal, and by induction $\mathfrak m=(g_0,\dots,g_{r-1})$.

Let $k=A/\mathfrak m$ and $\pi:A[X_r]\to k[X_r]$ the reduction; $\ker\pi=\mathfrak mA[X_r]\subseteq\mathfrak n$, so $\pi(\mathfrak n)$ is a proper ideal of the principal ideal domain $k[X_r]$: $\pi(\mathfrak n)=(\pi(f))$ with $f\in\mathfrak n$.

For $x\in\mathfrak n$, $\pi(x)=\pi(c)\pi(f)$ for some $c$, so
\[
 x-cf\in\mathfrak mA[X_r]=(g_0,\dots,g_{r-1}).
\]
Hence $\mathfrak n=(f,g_0,\dots,g_{r-1})$.
\end{proof}

\begin{lemma}[Local generation]\label{af:lem:local}
Let $s\in\OO_F^r$ present $\OO_F$, and let $M$ be a maximal ideal of $\Z[X]$ with $I_s\subseteq M$. There are $f_1,\dots,f_r\in I_s$ and $t\in\Z[X]\setminus M$ with $tI_s\subseteq(f_1,\dots,f_r)$.
\end{lemma}

\begin{proof}
Write $I=I_s$ and $\varphi(P)=P(s)$. As $\varphi$ is surjective with kernel $I\subseteq M$, $\mathfrak p=\varphi(M)$ is a maximal ideal of $\OO_F$ and $M=\varphi^{-1}(\mathfrak p)$; $\mathfrak p\ne0$ since $\OO_F$ is not a field, so $I\ne M$. By Lemma~\ref{af:lem:maximal}, $M=(g_0,\dots,g_r)$.

\emph{A uniformizer.} Choose $\pi_0\in\mathfrak p\setminus\mathfrak p^2$. Then $\pi_0\OO_F=\mathfrak p\mathfrak q$ with $\mathfrak q\not\subseteq\mathfrak p$; for $a_0\in\mathfrak q\setminus\mathfrak p$ we get $a_0\mathfrak p\subseteq\pi_0\OO_F$. Choose $\pi,t\in\Z[X]$ with $\varphi(\pi)=\pi_0$, $\varphi(t)=a_0$.

Then $\pi\in M$, $t\notin M$, and for every $x\in M$ there is $c\in\Z[X]$ with $tx-c\pi\in I$. Also $\pi\notin I$: otherwise $tx\in I$ for all $x\in M$, and as $t\notin I$ and $I$ is prime, $M\subseteq I$.

\emph{The elements $f$.} Choose $c_i$ with $h_i=tg_i-c_i\pi\in I$ $(0\le i\le r)$, and $b_i$ with $\pi=\sum_ib_ig_i$. Then $(t-\sum_ib_ic_i)\pi=\sum_ib_ih_i\in I$, so $t-\sum_ib_ic_i\in I\subseteq M$; as $t\notin M$, some $c_j\notin M$. Then $g_j\notin I$: otherwise $c_j\pi=tg_j-h_j\in I$, while $c_j\notin I$ and $\pi\notin I$. Put
\[
 e_i=c_jh_i-c_ih_j\in I\quad(0\le i\le r),\qquad J=(e_i:i\ne j),
\]
so $e_j=0$ and $J$ is generated by $r$ elements of $I$. Let $P\in I$, $P=\sum_ia_ig_i$. From $tg_i=h_i+c_i\pi$ we get $c_jtg_i=e_i+c_itg_j$, so
\[
 c_jt\,P=\sum_ia_ie_i+w\,g_j,\qquad w=\sum_ia_ic_it .
\]
Here $wg_j=c_jtP-\sum_ia_ie_i\in I$ and $g_j\notin I$, so $w\in I$.

\emph{Nakayama.} Let $N=(I+J)/J\subseteq\Z[X]/J$, a finitely generated module. As $c_jt\notin M$ and $M$ is maximal, $yc_jt=1-z$ with $z\in M$. For $P\in I$, with $w$ as above, $P=yc_jtP+zP\equiv g_j\cdot yw+zP\pmod J$, where $yw\in I$ and $g_j,z\in M$. So $N=MN$, and there is $t'\in1+M$ with $t'N=0$, i.e.\ $t'I\subseteq J$. Then $t'\notin M$, and $f=(e_i)_{i\ne j}$, $t'$ have the required properties.
\end{proof}

\begin{lemma}[Order of vanishing]\label{af:lem:power}
Let $s\in\OO_F^r$ present $\OO_F$, $0\ne\delta\in\OO_F$, and $P_i\in\Z[X]$ with $P_i(s+X)\equiv\delta X_i\pmod{(X)^2}$ $(i\in[r])$. If $a\in\N$ and $P\in\Z[X]$ satisfy $P(s+X)\equiv0\pmod{(X)^a}$, then $P\in I_s^a$.
\end{lemma}

\begin{proof}
Write $I=I_s$ and $T(P)=P(s+X)\in F[X]$. For $g\in I$, $T(g)_0=g(s)=0$; let $\lambda(g)=\sum_q\partial_qg(s)X_q$, so $T(g)-\lambda(g)\in(X)^2$ by \eqref{af:eq:grad}.

Induction on $a$; $a=0$ is trivial. Let $T(P)\in(X)^{n+1}$. By induction $P\in I^n$. Suppose $P\notin I^{n+1}$. Then $C=\{u:uP\in I^{n+1}\}$ is a proper ideal; let $M\supseteq C$ be a maximal ideal. If $I\not\subseteq M$, take $u\in I\setminus M$: $uP\in I\cdot I^n=I^{n+1}$, so $u\in C\subseteq M$, a contradiction. So $I\subseteq M$; let $f_1,\dots,f_r$, $t$ be as in Lemma~\ref{af:lem:local}. We show $t^nP\in I^{n+1}$; then $t^n\in C\subseteq M$ and $t\in M$, a contradiction.

\emph{The linear forms $\lambda(f_j)$ are a basis of $\sum_qFX_q$.} By \eqref{af:eq:grad}, $P_i\in I$. Write $tP_i=\sum_jG_{ij}f_j$ with $G_{ij}\in\Z[X]$. Comparing linear parts of $T(tP_i)=T(t)T(P_i)$ and of $\sum_jT(G_{ij})T(f_j)$, and using $T(P_i)_0=T(f_j)_0=0$,
\[
 t(s)\,\delta X_i=\sum_jG_{ij}(s)\,\lambda(f_j)\qquad(i\in[r]).
\]
As $t\notin I$, $t(s)\delta\ne0$; so the $r$ forms $\lambda(f_j)$ span the $r$-dimensional space of linear forms. Let $\sigma$ be the $F$-algebra automorphism of $F[X]$ with $\sigma(\lambda(f_j))=X_j$; it maps linear forms to linear forms, so $\sigma((X)^k)=(X)^k$.

\emph{Expansion.} As $P\in I^n$ and $tI\subseteq(f_1,\dots,f_r)$, $t^nP\in(f_1,\dots,f_r)^n$: there are $W_\nu\in\Z[X]$ ($\nu\in\N^r$, $|\nu|=n$) with $t^nP=\sum_\nu W_\nu f^\nu$. Now $T(W_\nu)-W_\nu(s)\in(X)$ and $T(f_j)-\lambda(f_j)\in(X)^2$ with $T(f_j),\lambda(f_j)\in(X)$; hence
\[
 T(t^nP)-\sum_\nu W_\nu(s)\lambda(f)^\nu=\sum_\nu\Bigl(T(W_\nu)T(f)^\nu-W_\nu(s)\lambda(f)^\nu\Bigr)\in(X)^{n+1}.
\]
Since $T(t^nP)=T(t)^nT(P)\in(X)^{n+1}$, we get $\sum_\nu W_\nu(s)\lambda(f)^\nu\in(X)^{n+1}$, and applying $\sigma$, $\sum_{|\nu|=n}W_\nu(s)X^\nu\in(X)^{n+1}$. This polynomial is homogeneous of degree $n$, so $W_\nu(s)=0$, i.e.\ $W_\nu\in I$, for all $\nu$. Hence $t^nP=\sum_\nu W_\nu f^\nu\in I\cdot I^n=I^{n+1}$.
\end{proof}

\subsection{Bounded representatives of jets}\label{af:sss:bounded}
We show that a jet of some $P(s+X)$ that is bounded in the norm $|\cdot|_{\ell,m}$ is the jet of a polynomial of controlled size (Lemma~\ref{af:lem:bounded}). The proof combines an approximation of an arbitrary jet with bounded error (Lemma~\ref{af:lem:approx}) and an exact correction order by order (Lemma~\ref{af:lem:symbol}), which uses generators of $I_s$ (Lemma~\ref{af:lem:generators}). We apply the bound in \S\ref{af:sss:flag}.

For $\eta\in F[X]$ we use $\|\eta\|_\ell=\sum_\mu\overline{|\eta_\mu|}e^{\ell|\mu|}$ as in Definition~\ref{ad:def:sizes}; by \eqref{ad:eq:house} it is subadditive and submultiplicative on $F[X]$, $\|aX^\mu\|_\ell=\overline{|a|}e^{\ell|\mu|}$, and $|\eta|_{\ell,m}\le\|\eta\|_\ell$. For $c\in\Z^{\mathcal P[r]}$ let $M_c=\sum_Jc_JX_J$, $X_J=\prod_{i\in J}X_i$; by Lemma~\ref{ad:lem:calc}(c), $M_c$ has size $(\ell,1;|c|_\ell)$ and $M_c(s)=\langle c,s\rangle$.

For $s$ of type $(\ell,\Lambda)$ and $E=e^\Lambda$, (F3) and \eqref{ad:eq:LF} give $\Lambda\ge L_F\ge1$, $r\le\Lambda$, $\ell r\le\Lambda$ and
\begin{equation}\label{af:eq:E2}
 E\ge6d^2e^{2\delta_F}c_de^r,\qquad dc_d\le\tfrac E6,\quad 8d^2c_de^{\delta_F}\le2E,\quad \mu_F\le e^{L_F}\le E,\quad 8d^2\le c_d\le E,\quad e^r\le E ,
\end{equation}
where $8d^2\le c_d$ follows from $\log8+2\log d\le4(1+\log d)^2$.

\begin{lemma}[Generators]\label{af:lem:generators}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$. The ideal $I_s$ is generated by $4^r$ polynomials $\kappa_{J,J'}$ $((J,J')\in\mathcal P[r]^2)$ of size $(\ell,2;e^{8\Lambda})$.
\end{lemma}

\begin{proof}
Let $E=e^\Lambda$ and $\omega_j$ as in Lemma~\ref{af:lem:dual}. By Lemma~\ref{ad:lem:value} there are $c^{(j)}$ with $\langle c^{(j)},s\rangle=\omega_j$ and $|c^{(j)}|_\ell\le8d^2c_de^{\delta_F}+E^2\le2E+E^2$. For $x=\sum_jx_j\omega_j\in\OO_F$ ($x_j\in\Z$) put $\sigma(x)=\sum_jx_jc^{(j)}$; $\sigma$ is additive and $\langle\sigma(x),s\rangle=x$. Put
\[
 \kappa_{J,J'}=X_JX_{J'}-M_{\sigma(s_Js_{J'})}\in I_s .
\]
\emph{Generation.} Let $\mathfrak K=(\kappa_{J,J'})$. Every $P\in\Z[X]$ satisfies $P\equiv M_c\pmod{\mathfrak K}$ for some $c$: this holds for constants, is stable under sums, and if $P\equiv M_c$ then
\[
 PX_i\equiv\sum_Jc_JX_JX_{\{i\}}\equiv\sum_Jc_JM_{\sigma(s_Js_i)}=M_{\sigma(\sum_Jc_Js_Js_i)}\pmod{\mathfrak K}.
\]
If moreover $P\in I_s$, then $M_c\in I_s$, i.e.\ $\langle c,s\rangle=0$, and $\sum_Jc_J\kappa_{\varnothing,J}=M_c-M_{\sigma(\langle c,s\rangle)}=M_c$; so $P\in\mathfrak K$. Hence $I_s=\mathfrak K$.

\emph{Size.} $\deg_{X_i}\kappa_{J,J'}\le2$. The monomial $X_JX_{J'}$ has coefficient $1$ and degree $|J|+|J'|\le2r$, and $e^{2\ell r}\le E^2$. For $x=s_Js_{J'}$, $\overline{|x|}\le e^{\ell(|J|+|J'|)}\le E^2$, so by Lemma~\ref{af:lem:dual}(i) and \eqref{af:eq:E2},
\[
 |\sigma(x)|_\ell\le\sum_j|x_j|\,|c^{(j)}|_\ell\le d\,c_dE^2(2E+E^2)\le\tfrac16E^3(2E+E^2),\qquad E^2+\tfrac13E^4+\tfrac16E^5\le E^8 .
\]
\end{proof}

\begin{lemma}[One order]\label{af:lem:symbol}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$, $a\in\N$, $B\ge1$, and $P\in\Z[X]$ with $P(s+X)\equiv0\pmod{(X)^a}$ and $|P(s+X)|_{\ell,a+1}\le B$. There is $P'\in\Z[X]$ of size $(\ell,4a+1;e^{70(a+1)^2\Lambda}B)$ with $P'(s+X)\equiv P(s+X)\pmod{(X)^{a+1}}$.
\end{lemma}

\begin{proof}
Let $E=e^\Lambda$. \emph{The element $\delta$.} Corollary~\ref{cor:balancedideal} with $I=\mathfrak D_F$ and $N_v=e^{\delta_F}$ ($N(\mathfrak D_F)=|D_F|=\prod_vN_v^{m_v}$) gives $\delta\in\mathfrak D_F$ with $1\le\mu_Fe^{\delta_F}\le|\delta|_v\le e^{L_F}$ for all $v\mid\infty$; so $\overline{|\delta|}\le E$ and $\overline{|\delta^{-1}|}\le1$.

By Proposition~\ref{ad:inp:conductor} there are $P_i$ of size $(\ell,4;E^{40})$ with $P_i(s+X)\equiv\delta X_i\pmod{(X)^2}$. By (L1), $s$ presents $\OO_F$.

\emph{Expansion.} By Lemmas~\ref{af:lem:power} and~\ref{af:lem:generators}, $P\in I_s^a=(\kappa_j)^a$, where $\kappa_1,\dots,\kappa_{4^r}$ are the $\kappa_{J,J'}$. So $P=\sum_fQ_f\kappa_f$ with $Q_f\in\Z[X]$, where $f$ runs over the maps $[a]\to[4^r]$ and $\kappa_f=\prod_{k=1}^a\kappa_{f(k)}$. As $\kappa_j(s)=0$, $\kappa_f(s+X)\in(X)^a$; with $q_f=Q_f(s)$ we get $P(s+X)\equiv\sum_fq_f\kappa_f(s+X)\pmod{(X)^{a+1}}$.

Corollary~\ref{cor:division} gives $q_f=w_f+c_f\delta^a$ with $c_f,w_f\in\OO_F$ and $\overline{|w_f|}\le\mu_F\overline{|\delta|}^a\le E^{a+1}$. Let $\eta=\sum_fc_f\kappa_f(s+X)\in(X)^a$. Then
\begin{equation}\label{af:eq:symb1}
 P(s+X)\equiv\sum_fw_f\kappa_f(s+X)+\delta^a\eta,\qquad \eta_\mu=\delta^{-a}\Bigl(P(s+X)_\mu-\sum_fw_f\,\kappa_f(s+X)_\mu\Bigr)\quad(|\mu|=a),
\end{equation}
the congruence modulo $(X)^{a+1}$. Since $P_i(s+X)\in(X)$ and $P_i(s+X)-\delta X_i\in(X)^2$, $\prod_iP_i(s+X)^{\mu_i}\equiv\delta^aX^\mu\pmod{(X)^{a+1}}$ for $|\mu|=a$, so $\delta^a\eta\equiv\sum_{|\mu|=a}\eta_\mu\prod_iP_i(s+X)^{\mu_i}$.

Choose $W_f,L_\mu\in\Z[X]$ with $W_f(s)=w_f$, $L_\mu(s)=\eta_\mu$ and sizes $(\ell,1;8d^2\overline{|w_f|}+E^2)$, $(\ell,1;8d^2\overline{|\eta_\mu|}+E^2)$ (Lemmas~\ref{ad:lem:value}, \ref{ad:lem:calc}(c)). As $W_f(s+X)-w_f$ and $L_\mu(s+X)-\eta_\mu$ lie in $(X)$,
\[
 P'=\sum_fW_f\kappa_f+\sum_{|\mu|=a}L_\mu\prod_iP_i^{\mu_i},\qquad P'(s+X)\equiv P(s+X)\pmod{(X)^{a+1}}.
\]
\emph{Sizes.} By Lemma~\ref{ad:lem:calc}(b) applied $a-1$ times, $\kappa_f$ has size $(\ell,2a;E^{8a}e^{ra^2})$ and $\prod_iP_i^{\mu_i}$ ($|\mu|=a$) has size $(\ell,4a;E^{40a}e^{2ra^2})$. By Lemma~\ref{ad:lem:calc}(a), $\overline{|\kappa_f(s+X)_\mu|}\le e^{4ar}E^{8a}e^{ra^2}$. By \eqref{af:eq:symb1}, $\overline{|\delta^{-1}|}\le1$, $\overline{|P(s+X)_\mu|}\le B$ and $\#\{f\}=4^{ra}$,
\[
 \overline{|\eta_\mu|}\le B+4^{ra}E^{a+1}e^{4ar}E^{8a}e^{ra^2}\le B+E^{a^2+15a+1}\le2BE^{a^2+15a+1},
\]
using $e^r\le E$, $4^r\le E^2$ and $B\ge1$. With $8d^2\le E$ and $\#\{\mu:|\mu|=a\}\le(a+1)^r\le E^a$, Lemma~\ref{ad:lem:calc}(b) and \eqref{af:eq:sizerules} show that $P'$ has size $(\ell,4a+1;T_1+T_2)$ with
\[
 \begin{aligned}
 T_1&=4^{ra}e^r(E^{a+2}+E^2)E^{8a}e^{ra^2}\le2E^{a^2+11a+3},\\
 T_2&=E^ae^r\bigl(2BE^{a^2+15a+2}+E^2\bigr)E^{40a}e^{2ra^2}\le3BE^{3a^2+56a+3}.
 \end{aligned}
\]
Hence
\[
 T_1+T_2\le5BE^{3a^2+56a+3}\le BE^{3a^2+56a+5}\le e^{70(a+1)^2\Lambda}B.
\]
\end{proof}

\begin{lemma}[Approximation]\label{af:lem:approx}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$, $m\in\N$, $B\ge0$ and $\eta\in\OO_F[X]$ with $|\eta|_{\ell,m}\le B$. There is $P\in\Z[X]$ of size $(\ell,3m;e^{30m^3(r+v_F)}B+e^{3m\Lambda})$ with $|\eta-P(s+X)|_{\ell,m}\le e^{10m\Lambda}$.
\end{lemma}

\begin{proof}
For $m=0$ take $P=0$. Let $m\ge1$, and let $G$, $c^i$, $b_i=\langle c^i,s\rangle$, $b'_i$ be as in (F4) and Definition~\ref{ad:def:frame}; put $\Pi_i=M_{c^i}$, of size $(\ell,1;2G)$, with $\Pi_i(s)=b_i$. Let $\Sigma$ be the set of embeddings $F\to\mathbb C$, extended to $F[X]\to\mathbb C[X]$ coefficientwise, and for $\Psi\in F[X]$ let $\operatorname{Tr}\Psi=\sum_\nu\operatorname{Tr}(\Psi_\nu)X^\nu=\sum_{\tau\in\Sigma}\tau\Psi\in\Q[X]$. Put
\[
 \begin{gathered}e(x)=\sum_{k=m}^{2m-1}\binom{2m-1}{k}x^k(1-x)^{2m-1-k},\quad L=\sum_ib'_i\Pi_i,\\ H=\sum_{|\mu|<m}\eta_\mu\prod_i(X_i-s_i)^{\mu_i},\quad \Psi=e(L)H .\end{gathered}
\]
\emph{The jet of $\operatorname{Tr}\Psi$.} Fix $\sigma\in\Sigma$ and, for $\tau\in\Sigma$, the ring homomorphism $T_\tau:\eta'\mapsto(\tau\eta')(\sigma(s)+X)$ from $F[X]$ to $\mathbb C[X]$. By the duality $\sum_\tau\tau(b'_i)\tau(b_j)=[i=j]$ the matrices $(\tau(b'_i))_{\tau,i}$ and $(\tau(b_j))_{\tau,j}$ are inverse to each other up to transposition, so
\[
 T_\tau(L)_0=\sum_i\tau(b'_i)\sigma(b_i)=[\tau=\sigma].
\]

If $x\in(X)$, every term of $e(x)$ lies in $(X)^m$; if $x-1\in(X)$, then
\[
 1-e(x)=\sum_{k<m}\binom{2m-1}kx^k(1-x)^{2m-1-k}\in(X)^m.
\]
Hence $T_\tau(e(L))\equiv[\tau=\sigma]\pmod{(X)^m}$, and since $T_\sigma(H)=\sum_{|\mu|<m}\sigma(\eta_\mu)X^\mu$,
\[
 \sigma\bigl((\operatorname{Tr}\Psi)(s+X)\bigr)=\sum_\tau T_\tau(e(L))\,T_\tau(H)\equiv\sigma(\eta)\pmod{(X)^m}.
\]
As $\sigma$ is injective, $(\operatorname{Tr}\Psi)(s+X)\equiv\eta\pmod{(X)^m}$.

\emph{Norms.} $\|\Pi_i\|_\ell\le2^r\cdot2G$ and $\overline{|b'_i|}\le4/G$, so $\|L\|_\ell\le8d\,2^r$ and $\|e(L)\|_\ell\le\sum_k\binom{2m-1}k\|L\|_\ell^k(1+\|L\|_\ell)^{2m-1-k}\le(1+16d\,2^r)^{2m-1}$. As $\|X_i-s_i\|_\ell\le2e^\ell$ and $\#\{\mu:|\mu|<m\}\le m^r$, $\|H\|_\ell\le m^r2^mB$. So
\[
 \|\Psi\|_\ell\le(1+16d\,2^r)^{2m-1}m^r2^mB .
\]
\emph{Rounding.} Let $P=\sum_\nu\operatorname{round}(\operatorname{Tr}\Psi_\nu)X^\nu\in\Z[X]$ and $R=\operatorname{Tr}\Psi-P$, so $|R_\nu|\le\frac12$. Since $L$ is multilinear, $\deg_{X_i}\Psi\le(2m-1)+(m-1)\le3m$; so $\deg_{X_i}P\le3m$, $R$ has at most $(3m+1)^r$ terms, all of degree $\le3mr$. By \eqref{ad:eq:house}, $|P_\nu|e^{\ell|\nu|}\le d\,\|\Psi\|_\ell+\frac12e^{3m\ell r}$.

Now $d\le2^{v_F}\le e^{v_F}$, $1+16d2^r\le e^{5+r+v_F}$, $m^r\le e^{mr}$, $2^m\le e^m$, and $v_F+2m(5+r+v_F)+mr+m\le30m^3(r+v_F)$ (as $v_F\ge2$); with $\ell r\le\Lambda$ this gives the size of $P$. Finally $\eta-P(s+X)\equiv R(s+X)\pmod{(X)^m}$ and, by $\|s_i+X_i\|_\ell\le2e^\ell$, $3m+1\le e^{3m}$ and $r\le\Lambda$,
\[
 |\eta-P(s+X)|_{\ell,m}\le\|R(s+X)\|_\ell\le(3m+1)^r\tfrac12(2e^\ell)^{3mr}\le e^{3mr}e^{3mr}e^{3m\ell r}\le e^{9m\Lambda}.
\]
\end{proof}

\begin{lemma}[Bounded representative]\label{af:lem:bounded}
Let $s\in\OO_F^r$ be of type $(\ell,\Lambda)$, $m\in\N$, $B\ge0$, and $P\in\Z[X]$ with $|P(s+X)|_{\ell,m}\le B$. There is $P'\in\Z[X]$ of size $(\ell,4m;e^{30m^3(r+v_F)}B+e^{200m^3\Lambda})$ with $P'(s+X)\equiv P(s+X)\pmod{(X)^m}$.
\end{lemma}

\begin{proof}
For $m=0$ take $P'=0$. Let $m\ge1$, $D=e^{80m^2\Lambda}$. Lemma~\ref{af:lem:approx} gives $P_0$ of size $(\ell,3m;e^{30m^3(r+v_F)}B+e^{3m\Lambda})$ with
\[
 |(P-P_0)(s+X)|_{\ell,m}\le C_0=e^{10m\Lambda}.
\]

\emph{Claim: for $0\le a\le m$, $C\ge1$ and $Q\in\Z[X]$ with $Q(s+X)\equiv0\pmod{(X)^a}$ and $|Q(s+X)|_{\ell,m}\le C$, there is $R$ of size $(\ell,4m;(m-a)D^{m-a}C)$ with $R(s+X)\equiv Q(s+X)\pmod{(X)^m}$.} Downward induction on $a$; for $a=m$ take $R=0$. Let $a<m$. Lemma~\ref{af:lem:symbol} gives $P'$ of size $(\ell,4a+1;e^{70(a+1)^2\Lambda}C)$ with $P'(s+X)\equiv Q(s+X)\pmod{(X)^{a+1}}$.

By Lemma~\ref{ad:lem:calc}(a), $|P'(s+X)|_{\ell,m}\le e^{2(4a+1)r}e^{70(a+1)^2\Lambda}C$, so $Q_1=Q-P'$ satisfies $Q_1(s+X)\equiv0\pmod{(X)^{a+1}}$ and, by $r\le\Lambda$, $a+1\le m$ and $\Lambda\ge1$,
\[
 |Q_1(s+X)|_{\ell,m}\le\bigl(1+e^{(8m+70m^2)\Lambda}\bigr)C\le e^{(1+8m+70m^2)\Lambda}C\le DC .
\]
By induction there is $R_1$ of size $(\ell,4m;(m-a-1)D^{m-a-1}DC)$ with $R_1(s+X)\equiv Q_1(s+X)$; then $R=R_1+P'$ works, since $e^{70(a+1)^2\Lambda}C\le D^{m-a}C$.

The claim with $a=0$, $Q=P-P_0$, $C=C_0$ gives $R$; put $P'=P_0+R$. Its size is $(\ell,4m;e^{30m^3(r+v_F)}B+e^{3m\Lambda}+mD^me^{10m\Lambda})$, and as $m\le e^{m\Lambda}$, $2\le e^{m\Lambda}$,
\[
 e^{3m\Lambda}+m\,e^{80m^3\Lambda}e^{10m\Lambda}\le e^{(80m^3+12m)\Lambda}\le e^{200m^3\Lambda}.
\]
\end{proof}

\subsection{Polynomial flags}\label{af:sss:flag}
We prove Proposition~\ref{ad:inp:flag}. The ingredients are Lemmas~\ref{af:lem:deltapower} and~\ref{af:lem:bounded} and the following results proved in \S\S\ref{ag:sss:normal}--\ref{ag:sss:shift} below: the normal form (Lemma~\ref{ag:lem:normal}), the inverse substitution (Lemma~\ref{ag:lem:inverse}), the shifted relations (Lemma~\ref{ag:lem:shift}) and the ordering of $A_m$ (Lemma~\ref{ag:lem:order}); their proofs use only the definitions of \S\ref{ad:sss:defs}, the embeddings $\sigma_v$ of \eqref{ad:eq:trace}, the properties of $\|\cdot\|_\ell$ recalled in \S\ref{af:sss:bounded} (from Definition~\ref{ad:def:sizes} and \eqref{ad:eq:house}), Lemmas~\ref{ag:lem:parameter}, \ref{ag:lem:small} and~\ref{ag:lem:monomial} of \S\S\ref{ag:sss:small}--\ref{ag:sss:shift} (whose proofs use only the same inputs), and results preceding \S\ref{ad:ss:anchordata}; none of them uses Proposition~\ref{ad:inp:flag}, so there is no circularity. We use their notation: for $0\ne\gamma\in\OO_F$ the condition
\[
 (C_\gamma)\qquad \forall\,\eta\in\OO_F[X]\ \ \exists\,P\in\Z[X]:\ P(s+X)\equiv\gamma\eta\pmod{(X)^m},
\]
normal data $(a,h)$ with the polynomials $G_i=L_i+h_i(L_1,\dots,L_r)$, $L_j=X_j-a_jX_{i_1}$, the relation $\nu\prec\mu$ on $\N^r$, and $\lambda_\mu=\gamma$ if $|\mu|=\mu_{i_1}$, $\lambda_\mu=1$ otherwise.

\begin{proof}[Proof of Proposition~\ref{ad:inp:flag}]
Put
\[
 H=500(m+1)^5(\Lambda+v_F),\qquad E=m^5L_F+40m^4(r+v_F)(r+1)^m\ge0.
\]

\emph{Case $m\le1$.} Then $A_m=\varnothing$. Take $\Phi=G=(X_1,\dots,X_r)$, $\rho=0$; (P1) holds since $\eta\circ X=\eta$, and (P2)--(P4) are empty conditions ($0\le E$).

\emph{Case $m\ge2$.} By (F3), $r\ge2$ (as $i_1\ne i_2$), $\ell\ge0$, $\ell\le\ell r\le\Lambda$ and $L_F+r\le\Lambda$; by \eqref{ad:eq:LF}, \eqref{eq:muF}, $L_F\ge1$, $v_F\ge2$ and $2\le\mu_F\le e^{L_F}$. Put
\[
 \gamma=\delta^{m^3},\qquad \beta=\log\mu_F+m^3L_F,\qquad A=\ell+3\beta+3m(r+3).
\]
Then $\gamma\ne0$, $\overline{|\gamma|}\le e^{m^3L_F}$, $\mu_F\overline{|\gamma|}\le e^\beta$, $0\le\beta\le A$, and, using $\log\mu_F\le L_F\le\Lambda-r$, $\ell\le\Lambda$ and $9m\le\frac92m^3v_F$,
\begin{equation}\label{af:eq:Abound}
 0\le\beta\le2m^3L_F,\qquad A\le\Lambda+6m^3(L_F+r)+9m\le7m^3(\Lambda+v_F).
\end{equation}
By (F1) and (L1), $s$ presents $\OO_F$, so Lemma~\ref{af:lem:deltapower} (with the polynomials $P$ of the hypothesis) gives $(C_\gamma)$. Lemma~\ref{ag:lem:normal} (with the polynomials $P'$ of the hypothesis) gives normal data $(a,h)$ of $(s,m,i_1,i_2,\beta,A)$, and Lemma~\ref{ag:lem:inverse} gives $\Phi\in\OO_F[X]^r$ inverse to $G$ modulo $(X)^m$; this is (P1). Let $\rho$ be the map of Lemma~\ref{ag:lem:order}. For $\mu\in A_m$ put $\delta_\mu=\lambda_\mu$ and
\[
 \omega_\mu=30m^3(r+v_F)+[\,|\mu|=\mu_{i_1}]\,m^3L_F+3m+\ell|\mu|-(\mu_{i_1}-\mu_{i_2})A .
\]

\emph{(P2).} $\delta_\mu\ne0$ and $\overline{|\delta_\mu|}\le e^{m^3L_F}\le e^H$. Since $|\mu|<m$, $|\mu_{i_1}-\mu_{i_2}|\le m$, $r\le\Lambda$, $L_F\le\Lambda$, $3m\le m^4v_F$ and \eqref{af:eq:Abound},
\[
 |\omega_\mu|\le30m^3(\Lambda+v_F)+m^3\Lambda+m^4v_F+m\Lambda+7m^4(\Lambda+v_F)\le40m^4(\Lambda+v_F)\le H .
\]

\emph{(P3).} Let $\mu\in A_m$ and $N\in\Z$. The hypotheses of Lemma~\ref{ag:lem:shift} hold ($\ell\ge0$, $\beta\ge0$, $\ell+3\beta+3m(r+3)=A$, $(C_\gamma)$, $\mu_F\overline{|\gamma|}\le e^\beta$), so there is $P\in I_s$ with $\eta=P(s+X)\circ\Phi$ satisfying
\[
 \eta_\mu=N\lambda_\mu,\qquad \eta_\nu=0\ \ (\nu\in A_m,\ \nu\ne\mu,\ \nu\not\prec\mu),\qquad |P(s+X)|_{\ell,m}\le B,
\]
\[
 B=|N|\,\overline{|\lambda_\mu|}\,8^me^{\ell|\mu|-(\mu_{i_1}-\mu_{i_2})A}+e^{6m^2A}.
\]
By Lemma~\ref{af:lem:bounded} there is $P''\in\Z[X]$ of size $(\ell,4m;e^{30m^3(r+v_F)}B+e^{200m^3\Lambda})$ with $P''(s+X)\equiv P(s+X)\pmod{(X)^m}$. As $m\ge1$, $P''(s)=P''(s+X)_0=P(s)=0$, so $P''\in I_s$; as $\Phi_i(0)=0$, $P''(s+X)\circ\Phi\equiv\eta\pmod{(X)^m}$. If $\nu\in A_m$ and $\rho(\nu)>\rho(\mu)$, then $\nu\ne\mu$ and, by Lemma~\ref{ag:lem:order}, $\nu\not\prec\mu$; so
\[
 (P''(s+X)\circ\Phi)_\nu=0,\qquad (P''(s+X)\circ\Phi)_\mu=N\delta_\mu.
\]
By $8^m\le e^{3m}$ and $\overline{|\lambda_\mu|}\le e^{[|\mu|=\mu_{i_1}]m^3L_F}$,
\[
 e^{30m^3(r+v_F)}B\le|N|e^{\omega_\mu}+e^{30m^3(r+v_F)+6m^2A}.
\]
By \eqref{af:eq:Abound}, $30m^3(r+v_F)+6m^2A\le72m^5(\Lambda+v_F)$ and $200m^3\Lambda\le200m^5(\Lambda+v_F)$, and $e^x+e^y\le e^{\max(x,y)+1}$, so
\[
 e^{30m^3(r+v_F)+6m^2A}+e^{200m^3\Lambda}\le e^{200m^5(\Lambda+v_F)+1}\le e^H .
\]
Hence $P''$ has size $(\ell,4m;|N|e^{\omega_\mu}+e^H)$ by \eqref{af:eq:sizerules}.

\emph{(P4).} By Lemma~\ref{ag:lem:order}, $\sum_{\mu\in A_m}(m-|\mu|)(\mu_{i_1}-\mu_{i_2})=0$, $|A_m|\le(r+1)^m$ and at most $m$ elements $\mu\in A_m$ satisfy $|\mu|=\mu_{i_1}$. With $0<m-|\mu|\le m$ and $3m\le m^3(r+v_F)$,
\[
 \begin{aligned}
 \sum_{\mu\in A_m}(m-|\mu|)(\omega_\mu-\ell|\mu|)&\le m(r+1)^m\bigl(30m^3(r+v_F)+3m\bigr)+m\cdot m\cdot m^3L_F-A\cdot0\\
 &\le31m^4(r+v_F)(r+1)^m+m^5L_F\le E .
 \end{aligned}
\]
\end{proof}


\subsection{Normal data, inverse substitutions and the order of monomials}\label{ag:sss:normal}
We fix the notation for the remaining part of \S\ref{af:ss:flags} and prove three lemmas used in the proof of Proposition~\ref{ad:inp:flag}: the existence of normal data (Lemma~\ref{ag:lem:normal}), the inversion of a substitution modulo $(X)^m$ (Lemma~\ref{ag:lem:inverse}), and the properties of an order on the exponents (Lemma~\ref{ag:lem:order}).

In \S\ref{ag:sss:small} we construct generators of small norm, and in \S\ref{ag:sss:shift} we prove Lemma~\ref{ag:lem:shift}, which gives the polynomials of (P3) in Definition~\ref{ad:def:pflag}.

We use the conventions of \S\ref{af:ss:flags} and Definition~\ref{ad:def:sizes}. Let $r,m\in\N$ and $i_1\ne i_2$ in $[r]$. For a commutative ring $R$, $R[X]=R[X_1,\dots,X_r]$, $(X)=(X_1,\dots,X_r)$, $\eta\equiv\eta'\pmod{(X)^m}$ means $\eta-\eta'\in(X)^m$, and $e_1,\dots,e_r$ is the standard basis of $\N^r$. For $\Psi\in R[X]^r$ with $\Psi_i(0)=0$ for all $i$ and $\eta\equiv\eta'\pmod{(X)^m}$ we have
\begin{equation}\label{ag:eq:comp}
 \eta\circ\Psi\equiv\eta'\circ\Psi\pmod{(X)^m},\qquad \eta\circ\Psi\equiv\eta\circ\Psi'\pmod{(X)^m}\quad\text{if }\Psi_i\equiv\Psi'_i\pmod{(X)^m}\ (i\in[r]).
\end{equation}
For $a\in R^r$ with $a_{i_1}=0$ and $h\in R[X]^r$ put
\begin{equation}\label{ag:eq:G}
 L_j=X_j-a_jX_{i_1},\qquad G_i=L_i+h_i(L_1,\dots,L_r)\qquad(i,j\in[r]),
\end{equation}
so $L_{i_1}=X_{i_1}$. For $\Phi,G\in R[X]^r$, the family $\Phi$ is \emph{inverse to $G$ modulo $(X)^m$} if $\Phi_i(0)=G_i(0)=0$ for all $i$ and
\[
 \eta\circ G\circ\Phi\equiv\eta\equiv\eta\circ\Phi\circ G\pmod{(X)^m}\qquad(\eta\in R[X]);
\]
this is (P1) of Definition~\ref{ad:def:pflag}. By \eqref{ag:eq:comp} it suffices that $G_i\circ\Phi\equiv X_i\equiv\Phi_i\circ G\pmod{(X)^m}$ for all $i$; in particular the property is preserved by a ring homomorphism $R\to R'$. For $\kappa\in\N^r$ put
\begin{equation}\label{ag:eq:weights}
 f(\kappa)=|\kappa|-\kappa_{i_1},\qquad w(\kappa)=(f(\kappa),\kappa_{i_2})\in\N^2,\qquad w'(\kappa)=(f(\kappa),\kappa_{i_2},-\kappa_{i_1})\in\Z^3,
\end{equation}
and order $\N^2$ and $\Z^3$ lexicographically. Then $w(\kappa+\kappa')=w(\kappa)+w(\kappa')$, the order on $\N^2$ is compatible with addition, and $w(\nu)>w(\mu)$ implies $w'(\nu)>w'(\mu)$. We write $\nu\prec\mu$ for $w'(\nu)>w'(\mu)$; so $\nu\prec\mu$ if and only if $w(\nu)>w(\mu)$, or $w(\nu)=w(\mu)$ and $\nu_{i_1}<\mu_{i_1}$.

Let $s\in\OO_F^r$. For $0\ne\gamma\in\OO_F$ we write $(C_\gamma)$ for the condition
\begin{equation}\label{ag:eq:Cgamma}
 \text{for every }\eta\in\OO_F[X]\text{ there is }P\in\Z[X]\text{ with }P(s+X)\equiv\gamma\,\eta\pmod{(X)^m}.
\end{equation}

\begin{definition}\label{ag:def:normal}
Let $\beta,A\in\R$. \emph{Normal data of $(s,m,i_1,i_2,\beta,A)$} are $a\in\OO_F^r$ and $h\in\OO_F[X]^r$ with:
\begin{enumerate}
\item[(N1)] $a_{i_1}=0$ and $h_{i_1}=0$;
\item[(N2)] $\overline{|a_i|}\le e^\beta$ for $i\ne i_2$, and $e^A\le|a_{i_2}|_v\le3e^A$ for all $v\mid\infty$;
\item[(N3)] $h_i\in(X)^2$, $\deg h_i<m$ and $\overline{|(h_i)_\kappa|}\le e^\beta$ for all $i$ and $\kappa$;
\item[(N4)] for every $i\ne i_1$ there is $P\in\Z[X]$ with $P(s+X)\equiv G_i\pmod{(X)^m}$, where $G$ is defined by \eqref{ag:eq:G}.
\end{enumerate}
\end{definition}

For normal data, $G_{i_1}=X_{i_1}$ and $G_i(0)=0$; if $m\le2$, then $h=0$.

\begin{lemma}[Normal data]\label{ag:lem:normal}
Let $m\ge2$, $0\ne\gamma\in\OO_F$ with $(C_\gamma)$, and $\beta\le A$ reals with $\mu_F\overline{|\gamma|}\le e^\beta$. Assume that for every $i\in[r]$ there are $a\in\OO_F$ and $P\in\Z[X]$ with $P(s+X)\equiv X_i-aX_{i_1}\pmod{(X)^2}$. Then there are normal data of $(s,m,i_1,i_2,\beta,A)$.
\end{lemma}

\begin{proof}
For $i\ne i_1$ let $a^0_i\in\OO_F$ and $P^0_i\in\Z[X]$ with $P^0_i(s+X)\equiv X_i-a^0_iX_{i_1}\pmod{(X)^2}$.

\emph{The elements $a_i$.} For $i\ne i_1,i_2$, Corollary~\ref{cor:division} gives $c_i\in\OO_F$ such that $a_i=a^0_i-c_i\gamma$ has $|a_i|_v\le\mu_F|\gamma|_v$ for all $v$; so $\overline{|a_i|}\le e^\beta$. For $i=i_2$, Lemma~\ref{lem:covering} with $I=\gamma\OO_F$, $N_v=|\gamma|_v$ and the point $(\sigma_v(a^0_{i_2})-2e^A)_v\in F_\R$ ($\sigma_v$ as in \eqref{ad:eq:trace}) gives $u=c_{i_2}\gamma\in I$ with $|\sigma_v(a^0_{i_2})-2e^A-\sigma_v(u)|\le\mu_F|\gamma|_v$, so that $a_{i_2}=a^0_{i_2}-c_{i_2}\gamma$ satisfies
\[
 |\sigma_v(a_{i_2})-2e^A|\le\mu_F|\gamma|_v\le e^\beta\le e^A,\qquad e^A\le|a_{i_2}|_v\le3e^A\qquad(v\mid\infty).
\]
Put $a_{i_1}=0$; this is (N2). By $(C_\gamma)$ there is $Q_i$ with $Q_i(s+X)\equiv\gamma c_iX_{i_1}\pmod{(X)^m}$; as $m\ge2$, $P_i=P^0_i+Q_i$ satisfies
\[
 P_i(s+X)\equiv X_i-a_iX_{i_1}=L_i\pmod{(X)^2}\qquad(i\ne i_1).
\]

\emph{The polynomials $h_i$.} The substitution $X_j\mapsto L_j$ is an automorphism of $\OO_F[X]$ that preserves degrees; its inverse is $X_j\mapsto X_j+a_jX_{i_1}$. So for $i\ne i_1$ there is $k_i\in\OO_F[X]$, $k_i\in(X)^2$, with $P_i(s+X)-L_i\equiv k_i(L)\pmod{(X)^m}$ and $\deg k_i<m$.

By Corollary~\ref{cor:division}, for every $\kappa$ with $2\le|\kappa|<m$ there is $z_{i,\kappa}\in\OO_F$ with
\[
 \overline{|(k_i)_\kappa-\gamma z_{i,\kappa}|}\le\mu_F\overline{|\gamma|}\le e^\beta.
\]
Put
\[
 h_i=k_i-\gamma\sum_{2\le|\kappa|<m}z_{i,\kappa}X^\kappa\quad(i\ne i_1),\qquad h_{i_1}=0 .
\]
Then (N1) and (N3) hold. By $(C_\gamma)$ there is $Q'_i$ with $Q'_i(s+X)\equiv\gamma\sum_\kappa z_{i,\kappa}L^\kappa\pmod{(X)^m}$, and
\[
 (P_i-Q'_i)(s+X)\equiv L_i+k_i(L)-\gamma\sum_\kappa z_{i,\kappa}L^\kappa=L_i+h_i(L)=G_i\pmod{(X)^m}.
\]
This is (N4).
\end{proof}

\begin{lemma}[Inverse]\label{ag:lem:inverse}
Let $R$ be a commutative ring, $a\in R^r$ with $a_{i_1}=0$, and $h\in R[X]^r$ with $h_i\in(X)^2$ for all $i$. There is $\Phi\in R[X]^r$ inverse to $G$ modulo $(X)^m$, with $G$ as in \eqref{ag:eq:G}.
\end{lemma}

\begin{proof}
Let $B=R[X]/(X)^m$ and $\mathfrak m_k\subseteq B$ the image of $(X)^k$, so $\mathfrak m_0=B$ and $\mathfrak m_m=0$. As $G_i\in(X)$, $\eta\mapsto\eta\circ G$ induces an endomorphism $g$ of the $R$-algebra $B$. Let $\lambda$ be the automorphism $\eta\mapsto\eta(L_1,\dots,L_r)$ of $R[X]$; it preserves degrees, and its inverse is $X_j\mapsto X_j+a_jX_{i_1}$. For a monomial $X^\kappa$ of degree $k$, $G_i-L_i\in(X)^2$ gives
\[
 X^\kappa\circ G-\lambda(X^\kappa)=\prod_iG_i^{\kappa_i}-\prod_iL_i^{\kappa_i}\in(X)^{k+1}.
\]
Hence $g(\mathfrak m_k)\subseteq\mathfrak m_k$, and $g$ induces on $\mathfrak m_k/\mathfrak m_{k+1}$ the map induced by $\lambda$, which is bijective, as $\lambda$ and $\lambda^{-1}$ map homogeneous polynomials of degree $k$ to homogeneous polynomials of degree $k$. By descending induction on $k$, $g$ is bijective on $\mathfrak m_k$ for $0\le k\le m$: for $k=m$, $\mathfrak m_m=0$.

Let $k<m$ and $g|_{\mathfrak m_{k+1}}$ be bijective. If $x\in\mathfrak m_k$ and $g(x)=0$, then $x\in\mathfrak m_{k+1}$ by the bijectivity on $\mathfrak m_k/\mathfrak m_{k+1}$, so $x=0$. If $y\in\mathfrak m_k$, there is $x\in\mathfrak m_k$ with $y-g(x)\in\mathfrak m_{k+1}=g(\mathfrak m_{k+1})$, so $y\in g(\mathfrak m_k)$.

Let $\Phi_i\in(X)$ represent $g^{-1}(X_i)\in\mathfrak m_1$, and let $\varphi$ be the endomorphism of $B$ induced by $\eta\mapsto\eta\circ\Phi$. Then $g(\varphi(X_i))=X_i$ for all $i$, so
\[
 g\circ\varphi=\mathrm{id},\qquad \varphi=g^{-1},\qquad \varphi\circ g=\mathrm{id}.
\]
As $g(\varphi(\eta))$ is the class of $\eta\circ\Phi\circ G$ and $\varphi(g(\eta))$ is the class of $\eta\circ G\circ\Phi$, $\Phi$ is inverse to $G$ modulo $(X)^m$.
\end{proof}

\begin{lemma}[Order]\label{ag:lem:order}
\begin{enumerate}
\item There is a map $\rho:\N^r\to\N$, injective on $A_m$, with $\rho(\nu)<\rho(\mu)$ for all $\mu,\nu\in A_m$ with $\nu\prec\mu$.
\item $\sum_{\mu\in A_m}(m-|\mu|)(\mu_{i_1}-\mu_{i_2})=0$.
\item $|A_m|\le(r+1)^m$ and $|\{\mu\in A_m:|\mu|=\mu_{i_1}\}|\le m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $n=|A_m|$ and $e:A_m\to\{0,\dots,n-1\}$ a bijection. For $\mu\in A_m$ the integers $f(\mu),\mu_{i_2},\mu_{i_1}$ lie in $[0,m)$; put
\[
 \rho(\mu)=\Bigl(\bigl((m-1-f(\mu))\,m+(m-1-\mu_{i_2})\bigr)m+\mu_{i_1}\Bigr)n+e(\mu)\quad(\mu\in A_m),\qquad \rho(\mu)=0\quad(\mu\notin A_m).
\]
The first summand is $n$ times the value of a strictly decreasing function of $w'(\mu)$ on $A_m$, and $0\le e(\mu)<n$.

(2) The transposition of the coordinates $i_1$ and $i_2$ is a bijection of $A_m$ that preserves $|\mu|$ and changes the sign of $\mu_{i_1}-\mu_{i_2}$.

(3) Every $\mu\in\N^r$ with $|\mu|\le m-1$ is the vector of multiplicities of the values $1,\dots,r$ in some sequence in $\{0,1,\dots,r\}^{m-1}$; so $|A_m|\le(r+1)^{m-1}$ for $m\ge1$, and $A_0=\varnothing$. The $\mu\in A_m$ with $|\mu|=\mu_{i_1}$ are $ke_{i_1}$, $1\le k<m$.
\end{proof}

\subsection{Small parameters and small generators}\label{ag:sss:small}
We fix normal data $(a,h)$ of $(s,m,i_1,i_2,\beta,A)$ and construct, in $F[X]$, polynomials $x_i$ of small norm that are congruent to the forms $L_i$ modulo the ideal generated by the $G_j$, $j\ne i_1$ (Lemma~\ref{ag:lem:parameter}), and then polynomials $\Gamma_i$ of small norm that agree with $G_i$ to first order along this ideal (Lemma~\ref{ag:lem:small}). The choice of parameters will be used to control the monomials in \S\ref{ag:sss:shift}.

We use the norm $\|\eta\|_\ell=\sum_\kappa\overline{|\eta_\kappa|}\,e^{\ell|\kappa|}$ on $F[X]$; it is subadditive and submultiplicative, and $|\eta|_{\ell,m}\le\|\eta\|_\ell$ (\S\ref{af:sss:bounded}). The number of $\kappa\in\N^r$ with $|\kappa|<m$ is at most $m^r$. Hence, for $p\in F[X]$ with $\deg p<m$ and $\overline{|p_\kappa|}\le c$ for all $\kappa$, and $y\in F[X]^r$ with $\|y_i\|_\ell\le K$ for all $i$,
\begin{equation}\label{ag:eq:subst}
 \begin{aligned}
 &\|p(y)\|_\ell\le m^r\,c\,K^{m}&&(K\ge1),\\
 &\|p(y)\|_\ell\le m^r\,c\,K^{2},\qquad \|(\partial_jp)(y)\|_\ell\le m^{r+1}c\,K&&(K\le1,\ p\in(X)^2),
 \end{aligned}
\end{equation}
where $\partial_j=\partial/\partial X_j$. We write $\mathfrak G$ for the ideal of $F[X]$ generated by the $G_j$ with $j\ne i_1$, and
\[
 \varrho=2e^{\ell-A},\qquad \varkappa=m^{r+1}e^\beta\varrho .
\]
Here $r\ge2$, as $i_1\ne i_2$ in $[r]$. If $\ell\ge0$, $\beta\ge0$, $m\ge1$ and $\ell+3\beta+3m(r+3)\le A$, then $A\ge12$ and
\begin{equation}\label{ag:eq:num}
 \varrho\le1,\qquad \varrho\le e^\ell,\qquad e^\beta\varrho\le e^\ell,\qquad r\varkappa\le\frac1{20},\qquad e^{\beta-A}\le\frac14,\qquad e^A\ge4 ;
\end{equation}
for the fourth inequality, $r\,m^{r+1}\le e^{r+m(r+1)}$ and $r+m(r+1)+\beta+\ell-A\le-9$, so $r\varkappa\le2e^{-9}$.

\begin{lemma}[Parameters]\label{ag:lem:parameter}
Let $(a,h)$ be normal data of $(s,m,i_1,i_2,\beta,A)$ and $\ell\ge0$, $\beta\ge0$ with $\ell+3\beta+3m(r+3)\le A$. There is $x\in F[X]^r$ with
\begin{enumerate}
\item[(a)] $\|x_i\|_\ell\le2e^{\ell-A}$ and $x_i(0)=0$ for all $i$;
\item[(b)] $L_i-x_i\in\mathfrak G+(X)^m$ for all $i$;
\item[(c)] $a_{i_2}x_{i_1}+x_{i_2}=X_{i_2}$;
\item[(d)] $x_i+h_i(x)\in(X)^m$ for all $i\ne i_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By (N2), $a_{i_2}\ne0$ and $\overline{|a_{i_2}^{-1}|}\le e^{-A}$. For $z\in F[X]^r$ with $z_i(0)=0$ for all $i$ define $T(z)\in F[X]^r$ by
\[
 T(z)_i=-h_i(z)\quad(i\ne i_1),\qquad T(z)_{i_1}=a_{i_2}^{-1}\bigl(X_{i_2}+h_{i_2}(z)\bigr).
\]
Then
\[
 T(z)_i(0)=0,\qquad a_{i_2}T(z)_{i_1}+T(z)_{i_2}=X_{i_2}.
\]
Let $x=T^{m+1}(0)$; so (c) holds and $x_i(0)=0$.

\emph{(d).} If $z_j\equiv z'_j\pmod{(X)^k}$ for all $j$, then $h_i(z)-h_i(z')\in\sum_j(z_j-z'_j)\cdot(X)\subseteq(X)^{k+1}$, because $h_i\in(X)^2$ and $z_j,z'_j\in(X)$; so $T(z)_i\equiv T(z')_i\pmod{(X)^{k+1}}$. By induction on $n$, $T^{n+1}(0)_i\equiv T^n(0)_i\pmod{(X)^{n+1}}$ for all $i$: for $n=0$, $T(0)_i(0)=0$, i.e.\ $T(0)_i\in(X)$; and the case $k=n+1$ of the previous assertion, applied to $(z,z')=(T^{n+1}(0),T^n(0))$ (all coordinates vanish at $0$), turns the congruence for $n$ into the congruence for $n+1$. For $n=m+1$ and $i\ne i_1$ this gives
\[
 x_i+h_i(x)=x_i-T(x)_i\in(X)^{m+2}.
\]

\emph{(a).} We show $\|T(z)_i\|_\ell\le\varrho$ for all $i$ whenever $\|z_i\|_\ell\le\varrho$ for all $i$. If $h=0$, then $T(z)_i=0$ for $i\ne i_1$ and $\|T(z)_{i_1}\|_\ell\le e^{\ell-A}$. If $h\ne0$, then $m\ge3$, and by \eqref{ag:eq:subst}, \eqref{ag:eq:num} and (N3),
\[
 \|h_i(z)\|_\ell\le m^re^\beta\varrho^2\le\frac\varrho{20},\qquad \|T(z)_{i_1}\|_\ell\le e^{-A}\Bigl(e^\ell+\frac\varrho{20}\Bigr)\le\frac{21}{20}e^{\ell-A}\le\varrho .
\]

\emph{(b).} Put $\delta_j=L_j-x_j$, let $E$ be the ideal of $F[X]$ generated by $\delta_1,\dots,\delta_r$, and $\mathfrak K=\mathfrak G+(X)^m$. For $i\ne i_1$, by \eqref{ag:eq:G} and (d),
\[
 \delta_i=G_i-\bigl(h_i(L)-h_i(x)\bigr)-\bigl(x_i+h_i(x)\bigr)\in\mathfrak K+(X)E,
\]
because $h_i(L)-h_i(x)\in\sum_j\delta_j\cdot(X)$. By (c),
\[
 a_{i_2}\delta_{i_1}=a_{i_2}X_{i_1}-X_{i_2}+x_{i_2}=-\delta_{i_2}.
\]
So $E\subseteq\mathfrak K+(X)E$, hence $E\subseteq\mathfrak K+(X)^mE=\mathfrak K$.
\end{proof}

\begin{lemma}[Small generators]\label{ag:lem:small}
Let $(a,h)$ be normal data of $(s,m,i_1,i_2,\beta,A)$ and $\ell\ge0$, $\beta\ge0$ with $\ell+3\beta+3m(r+3)\le A$. There is $\Gamma\in F[X]^r$ with
\begin{enumerate}
\item[(R1)] $\Gamma_{i_1}-G_{i_1}\in\mathfrak G+(X)^m$;
\item[(R2)] $\Gamma_{i_2}-G_{i_2}\in\mathfrak G^2+(X)^m$;
\item[(R3)] $\Gamma_i-G_i\in\mathfrak G^2+(G_{i_2})+(X)^m$ for all $i\ne i_1$;
\end{enumerate}
and
\[
 \|\Gamma_{i_1}\|_\ell\le8e^{\ell-A},\qquad \|\Gamma_{i_2}\|_\ell\le8e^{\ell+A},\qquad \|\Gamma_i\|_\ell\le8e^\ell\quad(i\ne i_2).
\]
\end{lemma}

\begin{proof}
If $m=0$, then $(X)^0=F[X]$ and $\Gamma=0$ has the properties. Let $m\ge1$, so \eqref{ag:eq:num} holds, and let $x$ be as in Lemma~\ref{ag:lem:parameter}. Put $\mathfrak K=\mathfrak G+(X)^m$ and
\begin{gather*}
 \delta_j=L_j-x_j,\qquad e_{ij}=(\partial_jh_i)(x),\qquad k_j=X_j-x_j-a_jx_{i_1},\qquad \varpi=X_{i_1}-x_{i_1},\\
 T_i=\delta_i+\sum_je_{ij}\delta_j,\qquad K_i=k_i+\sum_je_{ij}k_j,\qquad S_i=a_i+\sum_je_{ij}a_j .
\end{gather*}
Then $\delta_j=k_j-a_j\varpi$, $T_i=K_i-S_i\varpi$, $k_{i_2}=0$ by (c), $\delta_j\in\mathfrak K$ by (b), and $e_{ij}\in(X)$ because $\partial_jh_i\in(X)$ and $x_i\in(X)$.

\emph{First order.} For $p\in F[X]$ and $y,\delta\in F[X]^r$, $p(y+\delta)-p(y)-\sum_j(\partial_jp)(y)\delta_j$ lies in the square of the ideal generated by $\delta_1,\dots,\delta_r$. With $L=x+\delta$, \eqref{ag:eq:G} and (d) give, for $i\ne i_1$,
\begin{equation}\label{ag:eq:GT}
 G_i-T_i=\bigl(x_i+h_i(x)\bigr)+\Bigl(h_i(x+\delta)-h_i(x)-\sum_je_{ij}\delta_j\Bigr)\in(X)^m+\mathfrak K^2\subseteq\mathfrak G^2+(X)^m .
\end{equation}

\emph{The elimination of $\varpi$.} Put
\[
 \epsilon=a_{i_2}^{-1}\sum_je_{i_2j}a_j\in(X),\qquad u=a_{i_2}^{-1}\sum_{n<m}(-\epsilon)^n,\qquad q_i=S_iu .
\]
Then
\[
 S_{i_2}=a_{i_2}(1+\epsilon),\qquad 1-uS_{i_2}=(-\epsilon)^m\in(X)^m.
\]
Define
\[
 \Gamma_{i_1}=x_{i_1},\qquad \Gamma_{i_2}=T_{i_2},\qquad \Gamma_i=K_i-q_iK_{i_2}\quad(i\ne i_1,i_2).
\]
(R1): $G_{i_1}=X_{i_1}$ and $\Gamma_{i_1}-G_{i_1}=-\delta_{i_1}\in\mathfrak K$. (R2) is \eqref{ag:eq:GT} for $i=i_2$, and gives (R3) for $i=i_2$. For $i\ne i_1,i_2$,
\[
 \Gamma_i-G_i=(T_i-G_i)-q_i(T_{i_2}-G_{i_2})-q_iG_{i_2}+S_i(1-uS_{i_2})\varpi\in\mathfrak G^2+(G_{i_2})+(X)^m
\]
by \eqref{ag:eq:GT}; this is (R3).

\emph{Norms.} By (a) and \eqref{ag:eq:num}, $\|\Gamma_{i_1}\|_\ell\le\varrho\le\min(8e^{\ell-A},8e^\ell)$. By \eqref{ag:eq:subst}, (N3), (a) and \eqref{ag:eq:num},
\[
 \|e_{ij}\|_\ell\le\varkappa,\qquad \sum_j\|e_{ij}\|_\ell\le\frac1{20}.
\]
By (N2) and \eqref{ag:eq:num}, $\overline{|a_j|}\le3e^A$ for all $j$, and
\[
 \|k_j\|_\ell\le e^\ell+\varrho+e^\beta\varrho\le3e^\ell\quad(j\ne i_2),\qquad \|\delta_j\|_\ell\le e^\ell+3e^{A+\ell}+\varrho\le\frac72e^{\ell+A}\quad(\text{all }j).
\]
So $\|\Gamma_{i_2}\|_\ell\le\frac72e^{\ell+A}\cdot\frac{21}{20}\le8e^{\ell+A}$. Further $\overline{|a_ja_{i_2}^{-1}|}\le\max(1,e^{\beta-A})=1$, so $\|\epsilon\|_\ell\le\frac1{20}$ and $\|u\|_\ell\le\frac{20}{19}e^{-A}$; for $i\ne i_2$, $\|S_i\|_\ell\le e^\beta+\frac3{20}e^A$ and
\[
 \|q_i\|_\ell\le\frac{20}{19}\Bigl(e^{\beta-A}+\frac3{20}\Bigr)\le\frac12,\qquad \|\Gamma_i\|_\ell\le3e^\ell\Bigl(1+\frac1{20}\Bigr)+\frac12\cdot3e^\ell\cdot\frac1{20}\le8e^\ell\quad(i\ne i_1,i_2).\qedhere
\]
\end{proof}

\subsection{Monomials and shifts}\label{ag:sss:shift}
We show that the monomials in generators $\Gamma_i$ with (R1)--(R3) are triangular for the order $w$ after the substitution $\Phi$ (Lemma~\ref{ag:lem:monomial}), and we deduce Lemma~\ref{ag:lem:shift}: every exponent $\mu\in A_m$ carries polynomials $P\in I_s$ whose expansion $P(s+X)\circ\Phi$ has a prescribed integer multiple of a fixed element at $\mu$, vanishes at the exponents $\nu\ne\mu$ with $\nu\not\prec\mu$, and has norm proportional to the multiple up to a bounded term. We retain the notation of \S\ref{ag:sss:normal}.

\begin{lemma}[Monomials]\label{ag:lem:monomial}
Let $R$ be a commutative ring and $\Phi,G,\Gamma\in R[X]^r$ such that $\Phi$ is inverse to $G$ modulo $(X)^m$ and (R1)--(R3) hold, where $\mathfrak G$ is the ideal of $R[X]$ generated by the $G_j$ with $j\ne i_1$. Then for $\mu,\nu\in\N^r$ with $|\nu|<m$ and not $w(\nu)>w(\mu)$,
\[
 \Bigl(\prod_i\Gamma_i^{\mu_i}\circ\Phi\Bigr)_\nu=[\nu=\mu].
\]
\end{lemma}

\begin{proof}
For $\omega\in\N^2$ let $\mathcal W_\omega$ be the set of $\eta\in R[X]$ such that $w(\kappa)\ge\omega$ for all $\kappa$ with $|\kappa|<m$ and $\eta_\kappa\ne0$. It is an ideal containing $(X)^m$, and $\mathcal W_\omega\mathcal W_{\omega'}\subseteq\mathcal W_{\omega+\omega'}$, because $w$ is additive, the order is compatible with addition, and a monomial of degree less than $m$ in a product comes from monomials of degree less than $m$ in the factors. We have $X_j\in\mathcal W_{(1,0)}$ for $j\ne i_1$ and $X_{i_2}\in\mathcal W_{(1,1)}$.

As $\Phi$ is inverse to $G$, $G_j\circ\Phi=X_j\circ G\circ\Phi\equiv X_j\pmod{(X)^m}$; so by \eqref{ag:eq:comp},
\[
 \mathfrak G\circ\Phi\subseteq\mathcal W_{(1,0)},\qquad \mathfrak G^2\circ\Phi\subseteq\mathcal W_{(2,0)},\qquad (G_{i_2})\circ\Phi\subseteq\mathcal W_{(1,1)},\qquad (X)^m\circ\Phi\subseteq(X)^m .
\]
Put
\[
 \xi_i=\Gamma_i\circ\Phi-X_i=(\Gamma_i-G_i)\circ\Phi+(G_i\circ\Phi-X_i).
\]
By (R1)--(R3),
\[
 \xi_{i_1}\in\mathcal W_{(1,0)},\qquad \xi_{i_2}\in\mathcal W_{(2,0)},\qquad \xi_i\in\mathcal W_{(2,0)}+\mathcal W_{(1,1)}=\mathcal W_{(1,1)}\quad(i\ne i_1,i_2).
\]
As $w(e_{i_1})=(0,0)$, $w(e_{i_2})=(1,1)$ and $w(e_i)=(1,0)$ for $i\ne i_1,i_2$, in each case $\xi_i\in\mathcal W_\omega$ for some $\omega>w(e_i)$. Now
\[
 \prod_i\Gamma_i^{\mu_i}\circ\Phi=\prod_i(X_i+\xi_i)^{\mu_i}=X^\mu+\Xi,
\]
where $\Xi$ is a sum of products of $|\mu|$ factors, of which $\mu_i$ are $X_i$ or $\xi_i$ for each $i$, and at least one is some $\xi_i$. Hence $\Xi\in\mathcal W_\omega$ for some $\omega>w(\mu)$, i.e.\ $\Xi_\nu=0$ for $|\nu|<m$ unless $w(\nu)>w(\mu)$.
\end{proof}

\begin{lemma}[Shifts]\label{ag:lem:shift}
Let $(a,h)$ be normal data of $(s,m,i_1,i_2,\beta,A)$, $\ell\ge0$, $\beta\ge0$ with $\ell+3\beta+3m(r+3)\le A$, $\Phi\in\OO_F[X]^r$ inverse to $G$ modulo $(X)^m$, and $0\ne\gamma\in\OO_F$ with $(C_\gamma)$ and $\mu_F\overline{|\gamma|}\le e^\beta$. For $\mu\in A_m$ put $\lambda_\mu=\gamma$ if $|\mu|=\mu_{i_1}$ and $\lambda_\mu=1$ otherwise. Then for every $\mu\in A_m$ and $M\in\Z$ there is $P\in I_s$ with
\begin{gather*}
 \bigl(P(s+X)\circ\Phi\bigr)_\mu=M\lambda_\mu,\qquad \bigl(P(s+X)\circ\Phi\bigr)_\nu=0\quad(\nu\in A_m,\ \nu\ne\mu,\ \nu\not\prec\mu),\\
 |P(s+X)|_{\ell,m}\le|M|\,\overline{|\lambda_\mu|}\;8^m\,e^{\ell|\mu|-(\mu_{i_1}-\mu_{i_2})A}+e^{6m^2A}.
\end{gather*}
\end{lemma}

\begin{proof}
As $A_m\ne\varnothing$, $m\ge2$ and $r\ge1$. Let $S_\mu=\{\nu\in A_m:\nu\prec\mu\}$ and $\mu'=\mu-\mu_{i_1}e_{i_1}$.

\emph{An exact polynomial.} For $i\ne i_1$ let $P_i\in\Z[X]$ with $P_i(s+X)\equiv G_i\pmod{(X)^m}$ (N4). If $\mu'\ne0$, put $Q=X_{i_1}^{\mu_{i_1}}\prod_{i\ne i_1}P_i^{\mu_i}$; if $\mu'=0$, let $Q$ be as in $(C_\gamma)$ for $\eta=X_{i_1}^{|\mu|}$. So
\[
 Q(s+X)\equiv\vartheta_\mu:=\begin{cases}(s_{i_1}+X_{i_1})^{\mu_{i_1}}\prod_{i\ne i_1}G_i^{\mu_i}&\mu'\ne0,\\ \gamma X_{i_1}^{|\mu|}&\mu'=0,\end{cases}\pmod{(X)^m},\qquad Q(s)=\vartheta_\mu(0)=0 .
\]
As $G_{i_1}=X_{i_1}$, we have $\Phi_{i_1}=X_{i_1}\circ G\circ\Phi\equiv X_{i_1}$ and $G_i\circ\Phi\equiv X_i\pmod{(X)^m}$; so by \eqref{ag:eq:comp}
\[
 \vartheta_\mu\circ\Phi\equiv(s_{i_1}+X_{i_1})^{\mu_{i_1}}X^{\mu'}=\sum_{k\le\mu_{i_1}}\binom{\mu_{i_1}}ks_{i_1}^{\mu_{i_1}-k}X^{\mu'+ke_{i_1}}\quad(\mu'\ne0),\qquad \vartheta_\mu\circ\Phi\equiv\gamma X^\mu\quad(\mu'=0).
\]
For $k<\mu_{i_1}$,
\[
 w'(\mu'+ke_{i_1})=(f(\mu),\mu_{i_2},-k)>w'(\mu).
\]
Hence
\begin{equation}\label{ag:eq:exact}
 (\vartheta_\mu\circ\Phi)_\mu=\lambda_\mu,\qquad (\vartheta_\mu\circ\Phi)_\nu=0\quad(|\nu|<m,\ \nu\ne\mu,\ \nu\notin S_\mu).
\end{equation}

\emph{A small polynomial over $F$.} Let $\Gamma$ be as in Lemma~\ref{ag:lem:small} and $\eta_0=M\lambda_\mu\prod_i\Gamma_i^{\mu_i}\in F[X]$. Then
\[
 \|\eta_0\|_\ell\le|M|\,\overline{|\lambda_\mu|}\,(8e^{\ell-A})^{\mu_{i_1}}(8e^{\ell+A})^{\mu_{i_2}}\prod_{i\ne i_1,i_2}(8e^\ell)^{\mu_i}\le|M|\,\overline{|\lambda_\mu|}\;8^m\,e^{\ell|\mu|-(\mu_{i_1}-\mu_{i_2})A}.
\]
The family $\Phi$ is inverse to $G$ modulo $(X)^m$ also in $F[X]$, and $G_{i_1}=X_{i_1}$. By Lemma~\ref{ag:lem:monomial} for $R=F$, and because $w(\nu)>w(\mu)$ implies $w'(\nu)>w'(\mu)$,
\[
 (\eta_0\circ\Phi)_\mu=M\lambda_\mu,\qquad (\eta_0\circ\Phi)_\nu=0\quad(|\nu|<m,\ \nu\ne\mu,\ \nu\notin S_\mu).
\]
With \eqref{ag:eq:exact}, $D=M\vartheta_\mu-\eta_0$ satisfies $D\circ\Phi\equiv\sum_{\nu\in S_\mu}d_\nu X^\nu\pmod{(X)^m}$ with $d_\nu\in F$.

\emph{Rounding.} By Lemma~\ref{lem:covering} with $I=\gamma\OO_F$ and $N_v=|\gamma|_v$, for every $\nu\in S_\mu$ there is $z_\nu\in\OO_F$ with $\overline{|d_\nu-\gamma z_\nu|}\le\mu_F\overline{|\gamma|}\le e^\beta$. Let $Z=\sum_{\nu\in S_\mu}z_\nu X^\nu\in\OO_F[X]$, let $P'$ be as in $(C_\gamma)$ for $\eta=Z\circ G$, and $P=MQ-P'$. Then $P(s)=MQ(s)-\gamma Z(0)=0$, so $P\in I_s$, and by \eqref{ag:eq:comp}
\[
 P(s+X)\circ\Phi\equiv M\,\vartheta_\mu\circ\Phi-\gamma\,Z\circ G\circ\Phi\equiv M\,\vartheta_\mu\circ\Phi-\gamma Z\pmod{(X)^m}.
\]
As $\mu\notin S_\mu$, \eqref{ag:eq:exact} gives the two assertions on the coefficients.

\emph{The norm.} As $D\equiv D\circ\Phi\circ G\equiv\bigl(\sum_{\nu\in S_\mu}d_\nu X^\nu\bigr)\circ G\pmod{(X)^m}$,
\[
 P(s+X)\equiv\eta_0+D-\gamma\,Z\circ G\equiv\eta_0+E\circ G\pmod{(X)^m},\qquad E=\sum_{\nu\in S_\mu}(d_\nu-\gamma z_\nu)X^\nu .
\]
By (N2), $\beta\le A$ and \eqref{ag:eq:num}, $\|L_j\|_\ell\le e^\ell(1+3e^A)\le K_0:=4e^{\ell+A}$, and by \eqref{ag:eq:subst} and (N3),
\[
 \|G_i\|_\ell\le K_0+m^re^\beta K_0^m\le K:=(1+m^re^\beta)K_0^m,\qquad \|E\circ G\|_\ell\le m^re^\beta K^m .
\]
From $\ell\le A$, $\beta\le\frac13A$, $r\log m\le rm\le\frac13A$ and $\log4\le A$ we get $\log(1+m^re^\beta)\le A$ and
\[
 \log\bigl(m^re^\beta K^m\bigr)\le\tfrac23A+mA+3m^2A\le6m^2A .
\]
Therefore $|P(s+X)|_{\ell,m}\le\|\eta_0\|_\ell+\|E\circ G\|_\ell\le|M|\,\overline{|\lambda_\mu|}\,8^me^{\ell|\mu|-(\mu_{i_1}-\mu_{i_2})A}+e^{6m^2A}$.
\end{proof}


\clearpage
\paperpart{Interpolation and lifts on intervals}\label{part:interval}
\medskip\noindent For each $P\in\mathcal P_J$ we use the data of Proposition~\ref{iv:inp:prime}, constructed in Proposition~\ref{pd:prop:prime}. The exceptional sets are first formed for individual intervals. Their union must be removed before the choice of the prime in Part~\ref{part:prime}.

\section{Single-interval lifts}\label{iv:ss:interval}
\sectionopening{We prove the assertion of Proposition~\ref{sg:inp:interval} of \S\ref{sg:sss:base} (Proposition~\ref{iv:prop:interval}) from the following statements: the per-prime data of Proposition~\ref{iv:inp:prime} (Gaussian combs and interval structures at the primes of $\mathcal P_J$, constructed together with the realization functors of Proposition~\ref{rp:prop:realization}), the lifts at short sizes (Proposition~\ref{iv:inp:start}) and the step from two shorter sizes to a long one (Proposition~\ref{iv:inp:step}, proved in \S\ref{st:sss:step} with Lemma~\ref{ib:inp:fields}). The lifts are first constructed for filtrations of the rational model of \S\ref{c0:sss:model} and then carried to $F$ by the coordinatewise embedding of Lemma~\ref{iv:lem:ext}. In \S\ref{iv:sss:defs} we fix the constants and state the three propositions; in \S\ref{iv:sss:frame} we prove part (1) of the conclusion (Lemma~\ref{iv:lem:points}), the induction on the size (Lemma~\ref{iv:lem:induction}), the extension of scalars (Lemma~\ref{iv:lem:ext}) and the construction of the exceptional primes, and we assemble Proposition~\ref{iv:prop:interval}; in \S\ref{fr:sss:step} we define the steps of ladders used in (L7) of Definition~\ref{iv:def:ladder}.}

\subsection{Constants, rational lifts and three propositions}\label{iv:sss:defs}
We fix the constants of the induction on the size, define rational filtrations, their reductions and the lifting statement $\mathcal L_{l,j}(z,e,D)$, state Proposition~\ref{iv:inp:prime} and Propositions~\ref{iv:inp:start} and~\ref{iv:inp:step}. The initial estimate below is used in \S\ref{iv:sss:frame}.

\emph{Standing hypotheses.} Throughout \S\ref{iv:ss:interval}, $n\ge1$, $J\ge Q_m\delta_F(E_n)$, the rational model, $\deg_\Q$ and the number field model are those of Definition~\ref{c0:def:char0data}, and $t,\lambda,\Lambda=\Lambda_{\rm int},\eta_0=t^{-2},h,\kappa'=\sigma^2,L_t=t^{\lambda_n},N_h$ are as in Lemma~\ref{ea:lem:params}. Put $b=\lambda_n=84n+94+\max(n,2000)$, so that $J=t^{530b}$, and, for $l\in\Lambda$,
\begin{equation}\label{iv:eq:cl}
 c_l=l\bigl(1-\tfrac{\eta_0}4\bigr),\qquad b_l=l\bigl(1+\tfrac{\eta_0}2\bigr)=c_l\,e^{h},\qquad |\Lambda|\,h=N_hh\le\log2 .
\end{equation}
The last inequality holds as $N_h=\lfloor h^{-1}\log2\rfloor$. Let $\mathcal P_J$ be the set of Lemma~\ref{lem:bertrand}. Put
\begin{equation}\label{iv:eq:consts}
\begin{gathered}
 u=\frac{t^{-5}}{\sqrt t},\qquad B=2\log J+4,\qquad N_B=\lfloor B-1\rfloor,\qquad \Delta=\log\bigl\lceil J^{10n+60}\bigr\rceil,\\
 \sigma_l=\Bigl(1+\frac3{\sqrt t}\Bigr)c_l\,h,\qquad W_l=l^{256}\qquad(l\in\Lambda).
\end{gathered}
\end{equation}

\begin{lemma}[Constants]\label{iv:lem:consts}
Under the standing hypotheses, for $l\in\Lambda$, $0\le j\le n$ and $0\le z\le2J$:
\begin{enumerate}
\item $10^6(n+1)^3\le t$, $n\log2\le\log J\le t$, $5B^n\le\sqrt t$, $B\ge4$;
\item $20\le\Delta\le(10n+61)t$ and $10\Delta\le t^2$;
\item $\frac12t^b\le l\le t^b$, $t^2\le l$, $l^{530}\le J$, $0<\sigma_l\le2l\,t^{-2}$ and $\sigma_l\,n(\Delta+1)+l^{219}\le W_l$;
\item $2t^{-6}\le u$ and $5B^ju\le t^{-5}$;
\item $2B^nW_l\le J$ and $\sigma_l\,jz+2B^nW_l\le\frac12J^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{ea:eq:tlower}, $t\ge10^6(\lambda'_n+1)^3\ge10^6(n+1)^3$ and $5B^n\le\sqrt t$; $\log J\le t$ is \eqref{sg:eq:num}; $\log J=530\,b\log t\ge n\log2$ as $b\ge n$ and $t\ge2$; $B\ge4$ as $J\ge1$.

(2) $J^{10n+60}\le\lceil J^{10n+60}\rceil\le2J^{10n+60}$, so $20\le(10n+60)\log J\le\Delta\le(10n+60)\log J+\log2\le(10n+61)t$ by (1) and $J\ge10^{200}$ \eqref{ea:eq:Jlarge}. By (1), $10(10n+61)\le710(n+1)\le t$, so $10\Delta\le t^2$.

(3) By \eqref{ea:eq:Lint},
\[
 l=\frac{L_te^{kh}}{2(1-\eta_0/4)}\ge\frac12L_t=\frac12t^b,
\]
and $l\le l(1+\eta_0/2)\le\frac12L_te^{N_hh}\le L_t=t^b$ by the proof of Lemma~\ref{ea:lem:params}. As $b\ge2094$ and $t\ge2$, $t^2\le\frac12t^b\le l$; $l^{530}\le t^{530b}=J$. By \eqref{sg:eq:h}, $0<h\le t^{-2}$, and $0<c_l\le l$, $1+3/\sqrt t\le2$; so $0<\sigma_l\le2lt^{-2}$. By (1), (2), $n(\Delta+1)\le n(10n+62)t\le72(n+1)^2t\le t^2$; hence
\[
 \sigma_ln(\Delta+1)\le2l\le l^{219},\qquad \sigma_ln(\Delta+1)+l^{219}\le2l^{219}\le l^{256}.
\]

(4) $2t^{-6}\le t^{-11/2}=u$ as $t\ge4$; $5B^ju\le5B^nu\le\sqrt t\,u=t^{-5}$ by (1).

(5) By (3), (1) and $l\le t^b=J^{1/530}$: $\sigma_ljz\le2lt^{-2}\cdot n\cdot2J\le lJ\le J^{531/530}$ and
\[
 2B^nW_l\le\sqrt t\,l^{256}\le J^{1/2}J^{256/530}\le J,
\]
as $\sqrt t\le J^{1/2}$. As $J\ge10^{200}$, $J^{531/530}+J\le\frac12J^2$.
\end{proof}

\emph{Rational filtrations.} Let $\mathcal M_\Q=(W_\Q,\mathcal D_\Q,\operatorname{rel}_\Q)$, $\lambda_\Q$, $\mathrm{St}_\Q$, $\operatorname{red}_P$ be those of the rational model (Definition~\ref{c0:def:ratmodel}), and $\overline{\mathcal M}_P$, $\overline\lambda_P$ as in (RQ) of Proposition~\ref{c0:prop:model}. A \emph{rational filtration} is a step-finite point $y$ of $\mathcal M_\Q$ (Definition~\ref{rp:def:points}) with all steps in $\mathrm{St}_\Q(\{1\})$.

Since $y$ has finitely many steps, $y_{\ge a}=W_\Q$ for $a$ small and $y_{\ge a}=0$ for $a$ large, and, as $\deg_\Q W_\Q=\deg_\Q0=0$ (Proposition~\ref{c0:prop:degQ}), its \emph{degree}
\[
 \deg_\Q y=-\int_\R\deg_\Q(y_{\ge a})\,da
\]
is a finite integral. For $R\ge0$, $y$ has \emph{range at most $R$} if $y_{\ge-R}=W_\Q$ and $y_{\ge a}=0$ for $a>R$. For a prime $P$, the map $\operatorname{red}_P:\mathcal D_\Q(\{1\})\to\overline{\mathcal D}_P(\{1\})$ is monotone with $\overline\lambda_P\circ\operatorname{red}_P=\lambda_\Q$ ((RM3) and (RQ)); by Lemma~\ref{rp:lem:monotone},
\[
 y_P=(\operatorname{red}_P)_*y,\qquad (y_P)_{\ge a}=\operatorname{red}_P(y_{\ge a}),
\]
is a point of $\overline{\mathcal M}_P$ with $\operatorname{law}(y_P)=\operatorname{law}(y)$. For $P\in\mathcal P_J$, $\overline{\mathcal M}_P=\mathfrak W_P$ is the filtered space of \S\ref{rp:sss:axioms}, so $y_P\in\mathfrak F_P=\mathcal P(\mathfrak W_P)$.

\emph{Random integers of size $z$.} For $z\ge0$ let $U_z$ be the uniform probability measure on $\{-\lfloor e^z\rfloor,\dots,\lfloor e^z\rfloor\}$. A random integer $V$ on $\Omega$ is \emph{of size $z$} if it depends on a finite set and $|\Pr(V\in A)-U_z(A)|\le J^{-5}$ for all $A\subseteq\Z$. For a prime $P$, a \emph{$J^{-4}$-reduction} of $V$ is a reduction of the family $(V)$ indexed by $\{\ast\}$ modulo $P^n$ with closeness $J^{-4}$ (\S\ref{rp:sss:setting}): a random variable $E$ with values in $\Z/P^n\Z$, depending on a finite set, uniform, with $\Pr(E\ne V\bmod P^n)\le J^{-4}$.

Let $\mathfrak E_P$ be the set of uniform random variables with values in $\Z/P^n\Z$ that depend on a finite set (the jointly uniform families indexed by $\{\ast\}$).

\emph{Per-prime data.} Let $P\in\mathcal P_J$ and $p=P$. By Lemma~\ref{lem:bertrand}, $p\ge J^{10}\ge7$, and by \eqref{ea:eq:kappa}, Lemma~\ref{iv:lem:consts}(3) and $\lambda\le2J^{1/530}$, every $l\in\Lambda$ satisfies $2<c_l<b_l\le\lambda<p/2$; the intervals $(c_l,b_l)$, $l\in\Lambda$, are disjoint, with $b_l=c_{l'}$ if $l'$ is the successor of $l$ in $\Lambda$ (proof of Lemma~\ref{ea:lem:params}).

Weights are functions $a\ge0$ on $\sigma\times\Lambda\times\{0,\dots,n-1\}$ for a finite set $\sigma$; $\delta_{(\alpha,l,j)}$ is the weight with the single entry $1$ at $(\alpha,l,j)$. For a finite family $E=(E_\alpha)_{\alpha\in\sigma}$ write $H$ for entropy as in \S\ref{sssec:engine}.

\begin{definition}[Combs and interval structures]\label{iv:def:comb}
Let $P\in\mathcal P_J$.
\begin{enumerate}
\item A \emph{comb} at $P$ attaches to every jointly uniform family $E=(E_\alpha)_{\alpha\in\sigma}$ modulo $P^n$ and every weight $a$ on $\sigma\times\Lambda\times\{0,\dots,n-1\}$ a point $\operatorname{comb}_P(E,a)\in\mathfrak F_P$ such that, for all such $E$, weights $a,a'$ and $\vartheta\ge0$:
 \begin{enumerate}
 \item[(C1)] $\operatorname{comb}_P(E,a+a')=\operatorname{comb}_P(E,a)\boxplus\operatorname{comb}_P(E,a')$ and $\operatorname{comb}_P(E,\vartheta a)=\vartheta\cdot\operatorname{comb}_P(E,a)$;
 \item[(C2)] $\langle\operatorname{comb}_P(E,a),\operatorname{comb}_P(E,a')\rangle=\sum_{\alpha\in\sigma}\sum_{l\in\Lambda}\sum_{j,j'<n}a_{\alpha,l,j}\,a'_{\alpha,l,j'}\,(\min(j,j')+1)\,h$, and $\operatorname{comb}_P(E,a)$ has mean $0$;
 \item[(C3)] (\emph{entropy modulus}) if $\sigma=\{\ast\}$, $E,E'\in\mathfrak E_P$, $\varrho\ge0$ and $\sum_{j<n}a_{\ast,l,j}\le\varrho$ for every $l\in\Lambda$, then
 \[
 \operatorname{dist}\bigl(\operatorname{comb}_P(E,a),\operatorname{comb}_P(E',a)\bigr)\le4\varrho\sqrt{H(E-E')} .
 \]
 \end{enumerate}
\item Let $(\mathfrak W'_P,\varphi_P)$ consist of a filtered space $\mathfrak W'_P$ over $\overline\F_P$ on which $\mathcal G$ acts by automorphisms preserving normalized length and a morphism $\varphi_P:\mathfrak W'_P\to\mathfrak W_P$ preserving normalized length with $\varphi_{P*}(g\cdot y)=g\cdot\varphi_{P*}y$ for $g\in\mathcal G$ and points $y$ of $\mathfrak W'_P$.

An \emph{interval structure} at $(P,l)$ on $(\mathfrak W'_P,\varphi_P)$, $l\in\Lambda$, consists of maps $G_j$ $(j\in\N)$ from $\mathfrak E_P$ to $\mathcal P(\mathfrak W'_P)$ such that, for $E\in\mathfrak E_P$ and $0\le j\le n$,
 \begin{enumerate}
 \item[(T1)] $G_0(E)=0$, $G_j(-E)=G_j(E)$, $g\cdot G_j(E)=G_j(E\circ g^{-1})$ for $g\in\mathcal G$, and $\|G_j(E)\|^2=jh$;
 \end{enumerate}
 and, with the \emph{mixed points} $M_{j,\alpha}(E)=(1-\alpha)\cdot G_j(E)\boxplus\alpha\cdot G_{j+1}(E)$ $(0\le\alpha\le1)$, for $0\le j<n$:
 \begin{enumerate}
 \item[(T2)] $\|M_{j,\alpha}(E)\|^2\le(j+1)h$ and $\operatorname{dist}(M_{j,\alpha}(E),G_{j+1}(E))^2=(1-\alpha)^2h$ for $0\le\alpha\le1$;
 \item[(T3)] (\emph{interpolation at $k$ nodes}) let $k\ge3$, $c_1,\dots,c_k,s\in\Z$ with $\bar c_1,\dots,\bar c_k,\bar s\in\F_p$ pairwise distinct, $\frac2ke^h\le\alpha\le1$, and $E_1,E_2$ with $(E_1,E_2)$ jointly uniform; put $x_v=c_l\cdot\bigl(M_{j,\alpha}(E_1+c_vE_2)\boxplus G_j(E_2)\bigr)$ and $I=\mathcal I(\{\bar c_v\},x;\bar s)$ (the limit interpolation of Proposition~\ref{rp:prop:interp}, with $x_v$ at the node $\bar c_v$). Then, for $1\le v\le k$,
 \[
\begin{gathered} (k\|x_v\|)^2-\|I\|^2\le2k\,c_l(b_l-c_l),\\  \operatorname{dist}\Bigl(\frac1{kc_l}\cdot I,\ M_{j,\alpha-1/k}(E_1+sE_2)\boxplus M_{j,1/k}(E_2)\Bigr)\le\frac{\eta_0\sqrt{2h}}k .\end{gathered}
 \]
 \end{enumerate}
\end{enumerate}
\end{definition}

For an interval structure $T=(G_j)_j$ at $(P,l)$ we put
\begin{equation}\label{iv:eq:G}
 G_{P,l,j}(E)=\varphi_{P*}\bigl(G_j(E)\bigr)\in\mathfrak F_P\qquad(E\in\mathfrak E_P,\ 0\le j\le n).
\end{equation}
As $\varphi_P$ preserves normalized length, $\varphi_P(\mathfrak W'_P)=\mathfrak W_P$ and $\varphi_P(0)=0$ (Lemma~\ref{c0:lem:lambda}(3)); hence $G_{P,l,0}(E)=\varphi_{P*}0=0$, the origin of $\mathfrak F_P$, and $\varphi_{P*}$ preserves distances (Lemma~\ref{rp:lem:coupling}).

\emph{Assignments and ladders.} Let $p\ge7$ be a prime and $P=p$ (in the applications $P\in\mathcal P_J$), and let $(\mathfrak W',F)$ be a filtered space with partition points over $\overline\F_p$ (Definition~\ref{mp:def:pspace}; the probability space $\Omega_0$ there is $\Omega$, with the same group $\mathcal G$). For a variable $Z$ (a map from $\Omega$ to a finite set depending on a finite set) let $\mathfrak p(Z)=F([\pi_Z])$ be its partition point (written $\eta(Z)$ in Definition~\ref{mp:def:pspace}).

For $i\in\N$ let $\mathfrak E^{(i)}_P$ be the set of uniform random variables $\Omega\to\Z/p^i\Z$ depending on a finite set; so $\mathfrak E^{(n)}_P=\mathfrak E_P$, and $E^{[i]}\in\mathfrak E^{(i)}_P$ for $E\in\mathfrak E_P$, $i\le n$ (notation of \S\ref{mp:sss:defs}). An \emph{assignment of length $i$} is a map $x:\mathfrak E^{(i)}_P\to\mathcal P(\mathfrak W')$; $\vartheta\cdot x$ $(\vartheta\ge0)$ is $E\mapsto\vartheta\cdot x(E)$, and $\mathfrak p$ is read as the assignment $E\mapsto\mathfrak p(E)$ of every length.

An assignment $x$ is \emph{equivariant} if $g\cdot x(E)=x(g\cdot E)$, and \emph{centred} if $\langle x(E),y\rangle\le0$ for every invariant point $y$, for all $g\in\mathcal G$ and $E\in\mathfrak E^{(i)}_P$. For assignments $x,y$ of length $i$ write $x\preceq y$ if
\begin{equation}\label{iv:eq:Le}
 x(E+E')\boxplus y(E')=x(E)\boxplus y(E')\qquad\text{for all $E,E'$ with $(E,E')$ jointly uniform modulo $p^i$.}
\end{equation}
For an assignment $x$ of length $i$ let $x^\uparrow$ and $\mathcal Ex$ be the assignments of length $i+1$
\begin{equation}\label{iv:eq:ext}
 x^\uparrow(E)=x\bigl(E^{[i]}\bigr),\qquad (\mathcal Ex)(E)=\mathfrak p\bigl(\delta_0(E)\bigr)\boxplus x\bigl(\lfloor\tilde E/p\rfloor\bmod p^i\bigr)\qquad(E\in\mathfrak E^{(i+1)}_P),
\end{equation}
with the representative $\tilde E\in\{0,\dots,p^{i+1}-1\}$ of $E$; $\delta_0(E)$ and $\lfloor\tilde E/p\rfloor\bmod p^i$ are uniform, as $E$ is a bijective image of the pair. For $0<\eta<\frac14$ and $l\ge0$ put
\begin{equation}\label{iv:eq:width}
 I_{\eta,l}=\bigl(l(1-\tfrac\eta4),\,l(1+\tfrac\eta2)\bigr),\qquad \gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}},\qquad h(\eta)=\log\frac{1+\eta/2}{1-\eta/4};
\end{equation}
so $I_{\eta_0,l}=(c_l,b_l)$ and $h(\eta_0)=h$ by \eqref{iv:eq:cl}.

\begin{definition}[Ladders]\label{iv:def:ladder}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points over $\overline\F_p$, $D$ a digit filtration on it (Definition~\ref{mp:def:digit}), $0<\eta<\frac14$ and $l\ge0$. A \emph{ladder} on $D$ with width $\eta$ and parameter $l$ consists of assignments $L_i$ of length $i$ and $q_i$ of length $i+1$ $(i\in\N)$ such that $L_0=0$ and, for every $i\in\N$, $E\in\mathfrak E^{(i)}_P$ and $\beta\in(\Z/p^i\Z)^\times$:
\begin{enumerate}
\item[(L1)] $L_i$ is equivariant and centred;
\item[(L2)] $L_i(\beta E)=L_i(E)$;
\item[(L3)] $L_i\preceq L_i$;
\item[(L4)] $L_i(E)\simeq_{\Xi^i(E)}\Delta^i_{\gamma_{\eta,l}}(E)$, with the digit sums and $\simeq_\Xi$ of \S\ref{mp:sss:defs};
\item[(L5)] $\langle\mathfrak p(E),L_i(E)\rangle=i\,h(\eta)$;
\item[(L6)] $L_i^\uparrow\preceq\mathcal EL_i$;
\item[(L7)] $(L_i,L_{i+1},q_i)$ is a step at $(D,\eta,l)$ (Definition~\ref{fr:def:step}).
\end{enumerate}
\end{definition}

In (L4) the iterated sums $\Xi^i(E)$ and $\Delta^i_{\gamma}(E)$ are those of \S\ref{mp:sss:defs}; by Remark~\ref{ex:rem:order} they do not depend on the order of summation whenever the conclusion of Proposition~\ref{ex:inp:dcone}(a) holds, which is the case wherever (L4) is used below. By Definition~\ref{fr:def:step}, (L7) provides a step datum at $(D,\eta,l,L_i)$, formed from a limit structure of $\mathfrak W'$ along the points $V^{L_i}_d$ and a bundle, for which $L_{i+1}$ is a lift with coefficient $1$ and weight $\gamma_{\eta,l}$ and $q_i$ a lift with coefficient $l(1+\frac\eta2)$, together with the approximation (St3) of $l\cdot L_{i+1}$ by projections of $\rho\cdot q_i$ $(\rho\ge1)$; (L7) is used, among others, in the proof of Corollary~\ref{lc:cor:line} and in Proposition~\ref{pl:inp:int} (Remark~\ref{pl:rem:test}).

\begin{proposition}[Per-prime data]\label{iv:inp:prime}

For every $P\in\mathcal P_J$ there are a comb $\operatorname{comb}_P$ at $P$ and, for every $l\in\Lambda$, a pair $(\mathfrak W'_{P,l},\varphi_{P,l})$ and an interval structure $T_{P,l}$ at $(P,l)$ on $(\mathfrak W'_{P,l},\varphi_{P,l})$, with:
\begin{enumerate}
\item[(IP1)] (\emph{Ladders.}) For every $l\in\Lambda$ there are a map $F'_{P,l}:\mathcal P\to\mathcal P(\mathfrak W'_{P,l})$ such that $(\mathfrak W'_{P,l},F'_{P,l})$, with the action of $\mathcal G$ of Definition~\ref{iv:def:comb}(2), is a dense filtered space with partition points and $\varphi_{P,l*}F'_{P,l}(x)=F_P(x)$ for every $x\in\mathcal P$, $F_P$ the reduced partition points of Definition~\ref{pp:def:FP}, a digit filtration $D_{P,l}$ on $(\mathfrak W'_{P,l},F'_{P,l})$, and a ladder $(L^{P,l}_i,q^{P,l}_i)_{i\in\N}$ on $D_{P,l}$ with width $\eta_0$ and parameter $l$ (Definition~\ref{iv:def:ladder}), such that the maps $G_i$ of $T_{P,l}$ satisfy
\[
 G_i(E)=L^{P,l}_i\bigl(E^{[i]}\bigr)\qquad(E\in\mathfrak E_P,\ 0\le i\le n).
\]
\item[(IP2)] (\emph{Interval points.}) For $l\in\Lambda$, $0\le j<n$ and $E\in\mathfrak E_P$,
\[
 \operatorname{comb}_P\bigl(E,\delta_{(\ast,l,j)}\bigr)=G_{P,l,j+1}(E) .
\]
\item[(IP3)] (\emph{Comparison.}) For the reduced partition points $F_P$ of Definition~\ref{pp:def:FP} (the map of (IP1)), $(\mathfrak W_P,F_P)$, with the action of $\mathcal G$ of (RQ) in Proposition~\ref{c0:prop:model}, is a filtered space with partition points; there are a digit filtration $D^{\rm c}_P$ on the core $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ of Proposition~\ref{ob:prop:core}, with the inclusion morphism $\phi_P:\mathfrak W^{\rm c}_P\to\mathfrak W_P$, and a Gaussian datum $S_P$ on $D^{\rm c}_P$ (Definition~\ref{mp:def:datum}) such that for every jointly uniform $E$ indexed by a finite set $\sigma$ and every weight vector $a\ge0$ on $\sigma\times\{0,\dots,n-1\}$, with $\zeta^\circ_P(E,a)=\operatorname{comb}_P(E,\tilde a)$, $\tilde a_{\alpha,l,j}=a_{\alpha,j}c_l$,
\[
 \operatorname{dist}\bigl(\phi_{P*}\zeta_{S_P}(E,a),\zeta^\circ_P(E,a)\bigr)^2\le n\,|a|_1^2\,(\eta_0\lambda)^2\,|\Lambda|\,h ,
\]
where $\zeta_{S_P}$ is formed as in \S\ref{ex:sss:cone} with $S=S_P$, $\gamma=\gamma_{\rm int}$ (Proposition~\ref{ob:prop:weight}; $P\ge\lambda^3$) and $n$.
\item[(IP4)] (\emph{Independence and two-node identity.}) For $l\in\Lambda$, $0\le i,i'\le n$, $0\le j<n$, $\sigma\in\Z$ and $(E_1,E_2)$ jointly uniform modulo $P^n$, the maps $G_i$ of $T_{P,l}$ satisfy $\langle G_i(E_1+\sigma E_2),G_{i'}(E_2)\rangle=0$, and the points $q_\sigma=c_l\cdot\bigl(G_{j+1}(E_1+\sigma E_2)\boxplus G_j(E_2)\bigr)$ satisfy, with $\nu^2=(2j+1)c_l^2h$,
\[
 \langle q_\sigma,q_0\boxplus q_{-1}\rangle=2\nu^2-c_l^2h,\qquad \operatorname{dist}(q_0\boxplus q_{-1},2\cdot q_\sigma)^2=2c_l^2h .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
This is Proposition~\ref{pd:prop:prime}.
\end{proof}

For fixed $l\in\Lambda$ we write $\mathfrak W'_P,\varphi_P,F'_P,D_P$ for $\mathfrak W'_{P,l},\varphi_{P,l},F'_{P,l},D_{P,l}$; in \eqref{iv:eq:G} the morphism is $\varphi_{P,l}$, and every statement below involves one $l$ at a time; statements on $\mathfrak W'_P$, $F'_P$ or $D_P$ that do not name $l$ hold for every $l\in\Lambda$.

With the construction of \S\ref{pd:sss:prime} (Remark~\ref{pd:rem:prime}), as in \cite{AAC}, these data are, for every $l$, the core $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ with $\varphi_{P,l}=\phi_P$ and the digit filtration $D^{\rm c}_P$ of (IP3), and $S_P$ is a Gaussian datum on $D^{\rm c}_P$ whose points $Z^j_{\gamma_{\eta_0,l}}$ are the ladder points $L^{P,l}_j$; the comb is formed from these ladders.

Of these identifications only (IP3) is used below; the identities just described are not. The data $D^{\rm c}_P$, $S_P$ of (IP3) enter \S\S\ref{iv:sss:frame}--\ref{zc:sss:zero} only through (IP3) in Lemma~\ref{iv:lem:points}; the reduced partition points $F_P$ enter through (IP3) and through the identity $\varphi_{P,l*}F'_{P,l}=F_P$ of (IP1), in Proposition~\ref{zl:inp:red}.

\begin{remark}\label{iv:rem:prime}
\emph{Order of choices.} The data of Proposition~\ref{iv:inp:prime} are fixed at every $P\in\mathcal P_J$. The set $B_{\rm int}$ is formed from $\operatorname{comb}_P$ and the $T_{P,l}$ only (Step~2 of the proof of Proposition~\ref{iv:prop:interval}); then $\mathcal P=\mathcal P_J\smallsetminus B_{\rm int}$ and $\mathcal S$ are formed.

With the data of Proposition~\ref{iv:inp:prime}, the partition points $F_P$, the digit filtration $D_P$ on the core and the Gaussian datum $S_P$ of \S\ref{rp:sss:axioms} at the pairs $(P,\tau)\in\mathcal S$ (Proposition~\ref{mp:inp:datum} and Proposition~\ref{pl:inp:int}) are those of (IP3) at $P$.

In \cite{AAC}, (IP3) and (D-int) of Proposition~\ref{pl:inp:int} hold for every Gaussian datum whose points $Z^j_{\gamma_{\eta,l}}$ are the ladder points; so Propositions~\ref{mp:inp:datum} and~\ref{pl:inp:int} are read jointly with (IP3) in this sense, which is weaker than the source.

\emph{The realization functor.} Let $(P,\tau)\in\mathcal S$ and let $(\Omega_P,X_P,\varphi_P)$ be any realizing model at $(P,\tau)$ (Definition~\ref{rp:def:data}), formed with these data, with functors $(\zeta'_P,\xi'_P)$ and $(\zeta_P,\xi_P)=\phi_{P*}(\zeta'_P,\xi'_P)$. By Lemma~\ref{ex:lem:ident} (with $\gamma=\gamma_{\rm int}$, $\mathrm{lam}=\lambda$, $m=n-1$), $\zeta'_P=\zeta_{S_P}$, and by Definition~\ref{gm:def:functor}, $\xi'_P(E,\mathbf 1,a)=\zeta'_P(E,a)$; hence
\[
 \xi_P(E,\mathbf 1,a)=\zeta_P(E,a)=\phi_{P*}\zeta_{S_P}(E,a),
\]
and (IP3) is the comparison inequality for $\zeta_P$. This applies to the realizing model fixed after Proposition~\ref{rp:inp:realization}, with no further choice. Thus (IP3) refers only to definitions, and \S\ref{rp:sss:axioms} refers to (IP3) only for the choice of $F_P$, $D_P$, $S_P$. In \cite{AAC}, (IP3) holds for all $P\in\mathcal P_J$ and every bound $\mathrm{lam}\ge\max_lb_l$ in place of $\lambda$.

\emph{The other data in \cite{AAC}.} In \cite{AAC} the data of Proposition~\ref{iv:inp:prime} are part of the Gaussian datum at $P$: the comb has, besides (C1)--(C3), a restriction, an equivariance, a congruence modulo $P^{j+1}$, a shear and a unit invariance in $E$, a mass identity, a Pythagoras identity, moment bounds and an identity for its projective interpolation over $\mathbb P^1(\F_p)$ at $k\ge3$ nodes; $(\mathfrak W'_{P,l},\varphi_{P,l})$ is a dense subspace sending generating points to generating points; an interval structure has, besides (T1)--(T3), moment bounds and an invariance of $G_j$ and of the mixed points under adding an independent coordinate, a congruence modulo $P^j$, points $q_j,f_j$ with norm bounds, an approximation of $l\cdot G_{j+1}$ by projections of $\rho\cdot q_j$, and an interpolation identity at three nodes.

Clause (IP1) states the fields of the ladder and of the pair $(\mathfrak W'_{P,l},\varphi_{P,l})$ of \cite{AAC} that are used below: the partition points $F'_{P,l}$ of $\mathfrak W'_{P,l}$, its density, the digit filtration and the identification of $G_i$ with the ladder points lifted from level $i$ to level $n$; the partition points of $\mathfrak W'_P$ in \S\ref{sa:sss:start} are those of $F'_P$.

Clause (IP4) records two further properties in the form used in \S\ref{ia:sss:interp}; in \cite{AAC} both follow from (IP1), the equivariance and centring of the $G_i$ and the orthogonality of points attached to independent coordinates. The two-node identity of (IP4) is not a case of the interpolation identity of the comb, which concerns at least three nodes.

Of these, \S\ref{iv:sss:frame} uses only (C1)--(C3), $G_0=0$ in (T1), (IP2) and (IP3); (T2), (T3) are stated for the proof of Proposition~\ref{iv:inp:step}; (IP1) enters through Lemma~\ref{ib:inp:fields} and \S\ref{sa:sss:start}; the other properties enter only the proofs of Propositions~\ref{iv:inp:start} and~\ref{iv:inp:step} (\S\S\ref{sa:sss:start} and~\ref{st:sss:step}). 
\end{remark}

Proposition~\ref{iv:inp:prime} is proved in Proposition~\ref{pd:prop:prime} (\S\ref{pd:sss:prime}).

\emph{The lifting statement.} Fix, for every $P\in\mathcal P_J$, data as in Proposition~\ref{iv:inp:prime}, and let $G_{P,l,j}$ be as in \eqref{iv:eq:G}.

\begin{definition}\label{iv:def:L}
For $l\in\Lambda$, $0\le j\le n$ and reals $z\ge0$, $e,D$, let $\mathcal L_{l,j}(z,e,D)$ be the statement: for every random integer $V$ of size $z$ there are a rational filtration $y$ with mean $0$, range at most $t+1$ and $\deg_\Q y\le D$, and a set $B\subseteq\mathcal P_J$ with $|B|\le e\,|\mathcal P_J|$, such that
\[
 \operatorname{dist}\bigl(y_P,\ G_{P,l,j}(E)\bigr)\le e\qquad\text{for every }P\in\mathcal P_J\smallsetminus B\text{ and every $J^{-4}$-reduction $E$ of $V$ modulo $P^n$.}
\]
\end{definition}

If $e\le e'$ and $D\le D'$, then $\mathcal L_{l,j}(z,e,D)$ implies $\mathcal L_{l,j}(z,e',D')$.

\begin{proposition}[Short sizes]\label{iv:inp:start}
For $l\in\Lambda$, $0\le j\le n$ and $\Delta\le z\le30\Delta$, $\mathcal L_{l,j}(z,2t^{-6},W_l)$ holds.
\end{proposition}
\begin{proof}
Proved in \S\ref{sa:sss:start}.
\end{proof}

\begin{proposition}[Step]\label{iv:inp:step}
Let $l\in\Lambda$, $0\le j<n$, $30\Delta\le z\le2J$, $Q_z=\lfloor e^{z/2}\rfloor$, and $e_1,e_2\le t^{-5}$, $D',D''\le\frac12J^2$. If $\mathcal L_{l,j+1}(\frac z2+\Delta,e_1,D')$ and $\mathcal L_{l,j}(z-\log Q_z,e_2,D'')$, then
\[
 \mathcal L_{l,j+1}\bigl(z,\ e_1+e_2+4u,\ D'+D''+\sigma_l\log Q_z+l^{219}\bigr).
\]
\end{proposition}
\begin{proof}
Proved in \S\ref{st:sss:step}.
\end{proof}

Propositions~\ref{iv:inp:start} and~\ref{iv:inp:step} concern the data of Proposition~\ref{iv:inp:prime} fixed above. The joint reading of Proposition~\ref{iv:inp:prime} with Proposition~\ref{mp:inp:datum} and Proposition~\ref{pl:inp:int}, through the data of (IP3), is described in Remark~\ref{iv:rem:prime}. (In \cite{AAC}, ladders exist on every digit filtration (Remark~\ref{sa:rem:ladder}), and the statements of Propositions~\ref{sa:inp:zero} and~\ref{sa:inp:succ} hold for every such data and every two-width system, so the joint assertion is weaker than the source.) In \cite{AAC}, the proofs of (Start) and (Step) use, besides the per-prime data, the sharp level identity of pencils in the rational model and numerical conditions on $(t,\lambda,J)$, which \cite{AAC} proves for every model and which hold for our parameters (Propositions~\ref{iv:inp:start} and~\ref{iv:inp:step} are proved in \S\S\ref{sa:sss:start} and~\ref{st:sss:step}).

In \cite{AAC} and \cite[\S``The two inductions for a single interval'']{abcQ}, (Step) is proved by splitting $V$ as $X+Q_zY$ with independent $X,Y$ of sizes $\frac z2+\Delta$ and $z-\log Q_z$, interpolating the two lifts along a pencil at the integer $Q_z$ and recovering $G_{P,l,j+1}$ from the interpolation identities of $T_{P,l}$; (Start) is proved by an induction over a two-width scheme of ladders, at sizes where $V$ is small compared with $P$.


\subsection{The initial configuration: points, induction, extension of scalars}\label{iv:sss:frame}
We derive part (1) of Proposition~\ref{sg:inp:interval} from (C1)--(C3), (IP2) and (IP3) (Lemma~\ref{iv:lem:points}), the lifts at all sizes $10\Delta\le z\le2J$ from Propositions~\ref{iv:inp:start} and~\ref{iv:inp:step} by two inductions (Lemma~\ref{iv:lem:induction}, following \cite[\S``The two inductions for a single interval'']{abcQ}), and the passage from rational filtrations to $\mathfrak F$ (Lemma~\ref{iv:lem:ext}); then we construct $B_{\rm int}$ and prove Proposition~\ref{iv:prop:interval}. We assume the standing hypotheses of \S\ref{iv:sss:defs}, fix the data of Proposition~\ref{iv:inp:prime}, and put
\[
 C_P(E;l,j)=G_{P,l,j+1}(E)\qquad(P\in\mathcal P_J,\ E\in\mathfrak E_P,\ l\in\Lambda,\ 0\le j<n).
\]

\begin{lemma}[Interval points]\label{iv:lem:points}
Let $P\in\mathcal P_J$, let $(\zeta_P,\xi_P)$ be maps with $\xi_P(E,\mathbf 1,a)=\zeta_P(E,a)=\phi_{P*}\zeta_{S_P}(E,a)$ for jointly uniform $E$ and weights $a$, with $\phi_P$, $S_P$ as in (IP3) (for $(P,\tau)\in\mathcal S$, the functor of every realizing model at $(P,\tau)$, Remark~\ref{iv:rem:prime}), $E\in\mathfrak E_P$, $0\le j<n$, $l_1,\dots,l_K$ an enumeration of $\Lambda$, and $\zeta^\circ_{P,k}(E;j)$, $\zeta^\circ_P(E;j)=\zeta^\circ_{P,K}(E;j)$ as in Proposition~\ref{sg:inp:interval}(1) (with $C_P$ as above). Then:
\begin{enumerate}
\item $\zeta^\circ_P(E;j)=\operatorname{comb}_P\bigl(E,\sum_{l\in\Lambda}c_l\delta_{(\ast,l,j)}\bigr)=\zeta^\circ_P(E,\delta_{(\ast,j)})$; in particular it does not depend on the enumeration;
\item $\operatorname{dist}\bigl(\xi_P(E,\mathbf 1,\delta_{(\ast,j)}),\zeta^\circ_P(E;j)\bigr)\le\sqrt{2n}\,\lambda/t^2$;
\item if $E,E'$ are reductions modulo $P^n$ of one random integer $V$ with closenesses $\varepsilon,\varepsilon'$ and $\varepsilon+\varepsilon'\le\frac12$, then, with $H$ as in \S\ref{c0:sss:model},
\[
 \operatorname{dist}\bigl(\zeta^\circ_P(E;j),\zeta^\circ_P(E';j)\bigr)\le4\lambda\sqrt{H(\varepsilon+\varepsilon')+11nt\,(\varepsilon+\varepsilon')} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $a_k=\sum_{i\le k}c_{l_i}\delta_{(\ast,l_i,j)}$. By (IP2) and (C1), $\zeta^\circ_{P,1}(E;j)=c_{l_1}\cdot\operatorname{comb}_P(E,\delta_{(\ast,l_1,j)})=\operatorname{comb}_P(E,a_1)$, and if $\zeta^\circ_{P,k}(E;j)=\operatorname{comb}_P(E,a_k)$, then
\[
 \zeta^\circ_{P,k+1}(E;j)=\operatorname{comb}_P(E,a_k)\boxplus\operatorname{comb}_P\bigl(E,c_{l_{k+1}}\delta_{(\ast,l_{k+1},j)}\bigr)=\operatorname{comb}_P(E,a_{k+1}) .
\]
For $k=K$, $a_K=\sum_lc_l\delta_{(\ast,l,j)}=\tilde a$ for $a=\delta_{(\ast,j)}$ in the notation of (IP3).

(2) By hypothesis, $\xi_P(E,\mathbf 1,a)=\phi_{P*}\zeta_{S_P}(E,a)$. By (IP3) with $a=\delta_{(\ast,j)}$, $|a|_1=1$, $\eta_0=t^{-2}$ and $|\Lambda|h\le\log2\le2$ \eqref{iv:eq:cl}, and by (1),
\[
 \operatorname{dist}\bigl(\xi_P(E,\mathbf 1,\delta_{(\ast,j)}),\zeta^\circ_P(E;j)\bigr)^2\le n\,t^{-4}\lambda^2\cdot2 .
\]

(3) $E,E'\in\mathfrak E_P$, as reductions are jointly uniform. Let $X=E-E'$ and $q=\Pr(X\ne0)$. As $X\ne0$ implies $E\ne V\bmod P^n$ or $E'\ne V\bmod P^n$, $q\le\varepsilon+\varepsilon'=:q_0\le\frac12$. Since $\mathbf 1_{X\ne0}$ is a function of $X$, the chain rule for entropy gives
\[
 H(X)=H(q)+q\,H(X\mid X\ne0)+(1-q)\,H(X\mid X=0)\le H(q)+q\log P^n ,
\]
as $X$ takes at most $P^n$ values and $H(X\mid X=0)=0$ (if $q\in\{0,1\}$, the corresponding conditional terms are omitted). As $H$ is increasing on $[0,\frac12]$, $H(q)\le H(q_0)$, and $\log P^n\le11n\log J\le11nt$ (Lemmas~\ref{lem:bertrand} and~\ref{iv:lem:consts}(1)); so $H(X)\le H(q_0)+11ntq_0$.

The weight $\tilde a=\sum_lc_l\delta_{(\ast,l,j)}$ has $\sum_{j'<n}\tilde a_{\ast,l,j'}=c_l\le\lambda$ for every $l$ \eqref{ea:eq:kappa}. By (1) and (C3) with $\varrho=\lambda$, $\operatorname{dist}(\zeta^\circ_P(E;j),\zeta^\circ_P(E';j))\le4\lambda\sqrt{H(X)}$.
\end{proof}

\begin{lemma}[Two inductions]\label{iv:lem:induction}
For $l\in\Lambda$, $0\le j\le n$ and $10\Delta\le z\le2J$,
\[
 \mathcal L_{l,j}\bigl(z,\ (5B^j-4)u,\ \sigma_l\,jz+(2B^j-1)W_l\bigr).
\]
\end{lemma}

\begin{proof}
Fix $l$; write $e^{\rm o}_j=(5B^j-4)u$ and $D^{\rm o}_j(z)=\sigma_ljz+(2B^j-1)W_l$. We induct on $j$.

\emph{$j=0$.} The origin $0$ of $\mathcal M_\Q$ has the steps $W_\Q,0\in\mathrm{St}_\Q(\{1\})$ ($W_\Q\in\mathcal U_\Q$), so it is a rational filtration with mean $0$, range at most $t+1$ and $\deg_\Q0=0\le D^{\rm o}_0(z)=W_l$.

Since $\overline\lambda_P(\operatorname{red}_PW_\Q)=1$ and $\overline\lambda_P(\operatorname{red}_P0)=0$, Lemma~\ref{c0:lem:lambda}(3) gives $\operatorname{red}_PW_\Q=\overline W_P$, $\operatorname{red}_P0=0$, so $0_P$ is the origin of $\mathfrak F_P$, which is $G_{P,l,0}(E)$ by \eqref{iv:eq:G}.

With $y=0$ and $B=\varnothing$ we get $\mathcal L_{l,0}(z,e^{\rm o}_0,D^{\rm o}_0(z))$ for every $z$.

\emph{From $j$ to $j+1$ $(j<n)$.} Assume $\mathcal L_{l,j}(z,e^{\rm o}_j,D^{\rm o}_j(z))$ for $10\Delta\le z\le2J$. For $0\le r\le N_B$ put
\[
 e(r)=(1+5rB^j)u,\qquad D(r,z)=\sigma_l(j+1)z+(1+2rB^j)W_l .
\]
We show by induction on $r$: $\mathcal L_{l,j+1}(z,e(r),D(r,z))$ for $10\Delta\le z\le\min(2J,30\Delta(\frac53)^r)$.

If $z\le30\Delta$, Proposition~\ref{iv:inp:start} gives $\mathcal L_{l,j+1}(z,2t^{-6},W_l)$, and $2t^{-6}\le u\le e(r)$ (Lemma~\ref{iv:lem:consts}(4)), $W_l\le D(r,z)$ as $\sigma_l\ge0$. This settles $r=0$. Let $r\ge1$ and $30\Delta<z\le\min(2J,30\Delta(\frac53)^r)$. Put
\[
 Q_z=\lfloor e^{z/2}\rfloor,\qquad z_1=\frac z2+\Delta,\qquad z_2=z-\log Q_z,\qquad \delta=\frac z2-\log Q_z.
\]
As $z\ge30\Delta\ge600$, $e^{z/2}-1\ge e^{z/2-1}$, so $0\le\delta\le1$, $z_2=\frac z2+\delta$, and
\[
 10\Delta\le z_1\le\tfrac35z,\qquad 10\Delta\le z_2\le\tfrac35z,
\]
since $z\ge10\Delta$ and $z\ge10$. Hence $z_1,z_2\le\min(2J,30\Delta(\frac53)^{r-1})$, and the induction on $r$ gives $\mathcal L_{l,j+1}(z_1,e(r-1),D(r-1,z_1))$, the induction on $j$ gives $\mathcal L_{l,j}(z_2,e^{\rm o}_j,D^{\rm o}_j(z_2))$.

The hypotheses of Proposition~\ref{iv:inp:step} hold: $e(r-1)\le(1+5(B-1)B^j)u\le5B^{j+1}u\le t^{-5}$ and $e^{\rm o}_j\le5B^ju\le t^{-5}$ (Lemma~\ref{iv:lem:consts}(4)); $1+2(r-1)B^j\le2B^{j+1}\le2B^n$ and $2B^j-1\le2B^n$, so $D(r-1,z_1),D^{\rm o}_j(z_2)\le\sigma_lnz+2B^nW_l\le\frac12J^2$ (Lemma~\ref{iv:lem:consts}(5)). Proposition~\ref{iv:inp:step} gives $\mathcal L_{l,j+1}(z,e',D')$ with
\[
 e'=e(r-1)+e^{\rm o}_j+4u=\bigl(1+5(r-1)B^j+5B^j\bigr)u=e(r),
\]
and $D'=D(r-1,z_1)+D^{\rm o}_j(z_2)+\sigma_l\log Q_z+l^{219}$. By
\[
 (j+1)z_1+jz_2+\log Q_z=(j+1)z+(j+1)\Delta+(j-1)\delta\le(j+1)z+n(\Delta+1)
\]
and Lemma~\ref{iv:lem:consts}(3),
\[
 D'\le\sigma_l(j+1)z+\sigma_ln(\Delta+1)+l^{219}+\bigl(1+2(r-1)B^j+2B^j-1\bigr)W_l\le\sigma_l(j+1)z+(1+2rB^j)W_l=D(r,z) .
\]
This proves the induction on $r$.

\emph{End of the step.} As $N_B=\lfloor2\log J+3\rfloor\ge2\log J$ and $\log\frac53>\frac12$, $30\Delta(\frac53)^{N_B}\ge30\Delta e^{\log J}\ge2J$. So $\mathcal L_{l,j+1}(z,e(N_B),D(N_B,z))$ for $10\Delta\le z\le2J$. As $N_B\le B-1$, $(B-N_B)B^j\ge1$, i.e.
\[
 1+5N_BB^j\le5B^{j+1}-4,\qquad 1+2N_BB^j\le2B^{j+1}-1 ,
\]
so $e(N_B)\le e^{\rm o}_{j+1}$ and $D(N_B,z)\le D^{\rm o}_{j+1}(z)$, and $\mathcal L_{l,j+1}(z,e^{\rm o}_{j+1},D^{\rm o}_{j+1}(z))$ follows by monotonicity.
\end{proof}

\begin{corollary}[Rational single-interval lifts]\label{iv:cor:lift}
For $l\in\Lambda$, $0\le j<n$ and $t^2\le z\le2J$,
\[
 \mathcal L_{l,j+1}\bigl(z,\ t^{-5},\ \sigma_l(j+1)z+J\bigr).
\]
\end{corollary}

\begin{proof}
$10\Delta\le t^2\le z$ by Lemma~\ref{iv:lem:consts}(2). Lemma~\ref{iv:lem:induction} at $j+1\le n$ gives $\mathcal L_{l,j+1}(z,(5B^{j+1}-4)u,\sigma_l(j+1)z+(2B^{j+1}-1)W_l)$, and $(5B^{j+1}-4)u\le t^{-5}$, $(2B^{j+1}-1)W_l\le2B^nW_l\le J$ by Lemma~\ref{iv:lem:consts}(4),(5).
\end{proof}

\emph{Extension of scalars.} For a finite set $\iota$ and $S\in\mathcal D_\Q(\iota)$ put
\[
 S^{(d)}=\bigl\{x\in W_\Q^{\iota\times[d]}:\ (x_{i,k})_{i\in\iota}\in S\ \text{for all}\ k\in[d]\bigr\}\subseteq W_\Q^{\iota\times[d]}=W_F^\iota ,
\]
with the identification of \S\ref{c0:sss:res}. For $\iota=\{1\}$, $S^{(d)}=S^{\oplus d}$; in particular $U^{(d)}=U^{\oplus d}$ for $U\in\mathcal U_\Q$ and $W_\Q^{(d)}=W_F=\mathcal V$.

\begin{lemma}[Extension of scalars]\label{iv:lem:ext}
\begin{enumerate}
\item For $S\in\mathrm{St}_\Q(\iota)$, $S^{(d)}\in\mathrm{St}_F(\iota)$. For $S,S'\in\mathcal D_\Q(\{1\})$,
\[
 \begin{gathered}
 (S\cap S')^{(d)}=S^{(d)}\cap S'^{(d)},\qquad (S+S')^{(d)}=S^{(d)}+S'^{(d)},\\
 \lambda_F(S^{(d)})=\lambda_\Q(S).
 \end{gathered}
\]
\item For $S\in\mathrm{St}_\Q(\{1\})$, $\deg_F(S^{(d)})=\deg_\Q S$.
\item For $S\in\mathrm{St}_\Q(\{1\})$, a prime $P$ and a ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$, $\operatorname{red}_\tau(S^{(d)})=\operatorname{red}_P(S)$.
\item Let $y$ be a rational filtration with mean $0$, range at most $R$ and $\deg_\Q y\le D$, and let $y^F$ have the steps $(y^F)_{\ge a}=(y_{\ge a})^{(d)}$. Then $y^F\in\mathfrak F^{\rm st}$ is simple, has mean $0$, $y^F_{\ge a}=\mathcal V$ $(a\le-R)$, $y^F_{\ge a}=0$ $(a>R)$, $\deg y^F=\deg_\Q y\le D$, and for every pair $(P,\tau)$ the reduction of $y^F$ at $(P,\tau)$ (Proposition~\ref{rp:inp:model}) is $y_P=(\operatorname{red}_P)_*y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $t\in\Q^{\kappa\times\iota}$, $t^\flat=t\otimes1_d$ (as $\mathrm L_a=a1_d$ for $a\in\Q$) acts on the columns $k\in[d]$ separately; hence, for $S\in\mathcal D_\Q(\iota)$, $S'\in\mathcal D_\Q(\kappa)$,
\[
 (tS)^{(d)}=t^\flat S^{(d)},\quad (t^{-1}S')^{(d)}=(t^\flat)^{-1}S'^{(d)},\quad (S\cap S'')^{(d)}=S^{(d)}\cap S''^{(d)},\quad (S+S'')^{(d)}=S^{(d)}+S''^{(d)}
\]
for $S''\in\mathcal D_\Q(\iota)$: for the sum, if every column of $x$ is $s_k+s''_k$ with $s_k\in S$, $s''_k\in S''$, then $x=(s_k)_k+(s''_k)_k$. Let $\mathcal S(\iota)=\{S\in\mathrm{St}_\Q(\iota):S^{(d)}\in\mathrm{St}_F(\iota)\}$.

It contains $\mathcal U_\Q$ for $\iota=\{1\}$ and $0$ (Definition~\ref{c0:def:nfmodel}(2)), and, by the four identities and the closure of $\mathrm{St}_\Q$ and $\mathrm{St}_F$ under $\cap$, $+$ and images and preimages by matrices over $\Q\subseteq F$ (which act on $W_F^\iota$ as $t^\flat$), it is closed under these operations.

By the minimality in (RM1), $\mathcal S(\iota)=\mathrm{St}_\Q(\iota)$. For $\iota=\{1\}$, $S^{(d)}=S\oplus\dots\oplus S$, so $\lambda_\Q(S^{(d)})=d\lambda_\Q(S)$ by Lemma~\ref{c0:lem:lambda}(5), and $\lambda_F(S^{(d)})=d^{-1}\lambda_\Q(S^{(d)})=\lambda_\Q(S)$ (Definition~\ref{c0:def:nfmodel}(1); $S^{(d)}$ is stable under the integer matrices $\mathrm L_a$, $a\in\OO_F$, since $S$ is a $\Q$-subspace).

(2) $S^{(d)}\oplus S^{(d)}=S^{\oplus2d}\subseteq W_\Q^{[2d]}$. For $C\in GL_{2d}(\Z)$, $(Cx)_k=\sum_{k'}C_{kk'}x_{k'}$, so $CS^{\oplus2d}\subseteq S^{\oplus2d}$ and $C^{-1}S^{\oplus2d}\subseteq S^{\oplus2d}$; hence $CS^{\oplus2d}=S^{\oplus2d}$. By Definition~\ref{c0:def:nfmodel}(5) and (D3),
\[
 \deg_F(S^{(d)})=\frac{\deg_\Q(S^{\oplus2d})}{2d}=\frac{2d\deg_\Q S}{2d}=\deg_\Q S .
\]

(3) By (RM3), $\operatorname{red}_P(S^{\oplus d})=(\operatorname{red}_PS)^{\oplus d}$, so by Definition~\ref{c0:def:nfmodel}(4)
\[
 \operatorname{red}_\tau(S^{(d)})=\Pi^{\{1\}}_\tau(\operatorname{red}_PS)^{\oplus d}=\Bigl\{\sum_{k\in[d]}\bar\tau(\omega_k)x_k:\ x_k\in\operatorname{red}_PS\Bigr\}=\operatorname{red}_PS ,
\]
since $\operatorname{red}_PS$ is an $\overline\F_P$-subspace and not all $\bar\tau(\omega_k)$ vanish ($1=\sum_km_k\omega_k$ with $m_k\in\Z$ and $\bar\tau(1)=1$).

(4) By (1), $S\mapsto S^{(d)}$ is a lattice homomorphism $\mathcal D_\Q(\{1\})\to\mathcal D_F(\{1\})=\mathfrak L$ with $\lambda_F(S^{(d)})=\lambda_\Q(S)$; by Lemma~\ref{rp:lem:monotone}, $y^F$ is a point of $\mathcal M_F$ with $\operatorname{law}(y^F)=\operatorname{law}(y)$, so it has mean $0$. Its steps lie in $\mathrm{St}_F(\{1\})=\mathfrak L^{\rm st}$ by (1), it takes finitely many values, $(W_\Q)^{(d)}=\mathcal V$ and $0^{(d)}=0$.

By (2),
\[
 \deg y^F=-\int\deg_F((y_{\ge a})^{(d)})\,da=\deg_\Q y.
\]
By (M2) and (3), the reduction of $y^F$ at $(P,\tau)$ has the steps $\operatorname{red}_\tau((y_{\ge a})^{(d)})=\operatorname{red}_P(y_{\ge a})=(y_P)_{\ge a}$.
\end{proof}

\begin{lemma}[Sizes]\label{iv:lem:sizes}
Let $(r_{\rm a},s,\ell)$ be the anchor data fixed after Proposition~\ref{an:inp:data}, $U_0,U$ as in \eqref{sg:eq:U}, and $\mathfrak Z$ as in \eqref{an:eq:sizes}. Then $t^2\le z\le J$ for $z\in\mathfrak Z$, and $100\,n\,|\mathfrak Z|\le t^3$.
\end{lemma}

\begin{proof}
$t^2,3t^2\le J$ as $J\ge t^{10^6}$. Let $z'\in\mathfrak T_{p_U}(z_i)$, $0\le i\le r_{\rm a}$. By Lemma~\ref{an:lem:numa}, $2^{p_U}\cdot10t^2\le\frac12J_1\le z_i\le J_1$, so Lemma~\ref{an:lem:leaves} gives $10t^2\le2^{-p_U}z_i\le z'\le2^{-p_U}z_i+6t^2$. As $2^{p_U}\ge4U^4$, $J_1=U_0J$, $U_0\le U$ (by $U_0Q^{95}\le U$, \eqref{sg:eq:num}) and $12t^2\le U^4t^3\le J$,
\[
 z'\le\frac{U_0J}{4U^4}+6t^2\le\frac J4+\frac J2\le J .
\]
By induction on $p$, $|\mathfrak T_p(z)|\le2^p$ for all $z$: $|\mathfrak T_0(z)|=1$ and, by the definition of $\mathfrak T_{p+1}$ before \eqref{an:eq:sizes}, $|\mathfrak T_{p+1}(z)|\le|\mathfrak T_p(\frac z2+3t^2)|+|\mathfrak T_p(z-\log\lfloor e^{z/2}\rfloor)|\le2\cdot2^p$.

So $|\mathfrak Z|\le2+(r_{\rm a}+1)2^{p_U}\le2+8U^5\le9U^5$ ($r_{\rm a}+1\le U$ by Lemma~\ref{an:lem:numa}, $2^{p_U}<8U^4$). With $n\le Q\le U$, $U\ge Q^{100}\ge900$ and $U^{60}\le t$: $100n|\mathfrak Z|\le900U^6\le U^7\le t^3$.
\end{proof}

\begin{proposition}[Single-interval lifts]\label{iv:prop:interval}
Assume the standing hypotheses of \S\ref{iv:sss:defs}, and the anchor data of Proposition~\ref{an:inp:data}. Then the assertion of Proposition~\ref{sg:inp:interval} holds, with $C_P(E;l,j)=G_{P,l,j+1}(E)$, $D_1=J$ and, at $(P,\tau)\in\mathcal S$, $(\zeta_P,\xi_P)$ the functor of any realizing model at $(P,\tau)$ formed with the data $F_P$, $D^{\rm c}_P$, $S_P$ of (IP3) (Remark~\ref{iv:rem:prime}): $|\Lambda|\le t^2$ and $l(1+\eta_0/2)\le\lambda$ $(l\in\Lambda)$; there are a set $B_{\rm int}\subseteq\mathcal P_J$, depending only on $F,n,J$ and the anchor data (through $t,\lambda$, the model, the data of Proposition~\ref{iv:inp:prime} and $\mathfrak Z$), not on $\mathcal P$, with $|B_{\rm int}|\le\frac1{50}|\mathcal P_J|+J^5$, a real $D_1\ge0$ with $t^2\lambda D_1\le\lambda^2J/t^{17}$, and, for $z\in\mathfrak Z$, a random integer $V_z$ on $\Omega$, depending on a finite set and uniform on $\{-\lfloor e^z\rfloor,\dots,\lfloor e^z\rfloor\}$, such that, with $\mathcal S$ the set of pairs over $\mathcal P=\mathcal P_J\smallsetminus B_{\rm int}$:
\begin{enumerate}
\item for $(P,\tau)\in\mathcal S$, $E\in\mathfrak E_P$, $l\in\Lambda$ and $0\le j<n$, $C_P(E;l,j)\in\mathfrak F_P$, and (a), (b) of Proposition~\ref{sg:inp:interval}(1) hold;
\item for $z\in\mathfrak Z$, $l\in\Lambda$ and $0\le j<n$ there is a simple $y_{z,l,j}\in\mathfrak F^{\rm st}$ with $(y_{z,l,j})_{\ge a}=\mathcal V$ $(a\le-t-2)$, $(y_{z,l,j})_{\ge a}=0$ $(a\ge t+2)$ and $\deg y_{z,l,j}\le(1+\frac3{\sqrt t})(j+1)c_lhz+D_1$, such that $\operatorname{dist}((y_{z,l,j})_P,C_P(E;l,j))\le2t^{-5}$ for every $(P,\tau)\in\mathcal S$ and every reduction $E$ of $V_z$ modulo $P^n$ with closeness $J^{-4}$ depending on a finite set.
\end{enumerate}
\end{proposition}

\begin{proof}
$|\Lambda|\le t^2$ and $l(1+\eta_0/2)\le\lambda$ are \eqref{ea:eq:kappa}.

\emph{Step 1: the random integers.} For $z\in\mathfrak Z$ let $M_z=2\lfloor e^z\rfloor+1\ge3$ and $V_z=\omega_{M_z-2,0}-\lfloor e^z\rfloor$, with the coordinate $\omega_{M_z-2,0}$ of $\Omega$ (\S\ref{sssec:engproof}, before Lemma~\ref{inp:coordsizes}), uniform on $\{0,\dots,M_z-1\}$. Then $V_z$ depends on $\{(M_z-2,0)\}$, is uniform on $\{-\lfloor e^z\rfloor,\dots,\lfloor e^z\rfloor\}$, and is of size $z$.

\emph{Step 2: rational lifts and exceptional primes.} Let $z\in\mathfrak Z$, $l\in\Lambda$, $0\le j<n$. By Lemma~\ref{iv:lem:sizes}, $t^2\le z\le2J$. Corollary~\ref{iv:cor:lift} applied to $V=V_z$ gives a rational filtration $y^\Q_{z,l,j}$ with mean $0$, range at most $t+1$, $\deg_\Q y^\Q_{z,l,j}\le\sigma_l(j+1)z+J$, and a set $B_{z,l,j}\subseteq\mathcal P_J$ with $|B_{z,l,j}|\le t^{-5}|\mathcal P_J|$, such that
\begin{equation}\label{iv:eq:liftQ}
 \operatorname{dist}\bigl((y^\Q_{z,l,j})_P,\ C_P(E;l,j)\bigr)\le t^{-5}\qquad(P\in\mathcal P_J\smallsetminus B_{z,l,j},\ E\text{ a $J^{-4}$-reduction of $V_z$ modulo $P^n$}).
\end{equation}
Fix such choices and put $B_{\rm int}=\bigcup_{z\in\mathfrak Z}\bigcup_{l\in\Lambda}\bigcup_{j<n}B_{z,l,j}$. By $|\Lambda|\le t^2$ and Lemma~\ref{iv:lem:sizes},
\[
 |B_{\rm int}|\le|\mathfrak Z|\,t^2\,n\,t^{-5}|\mathcal P_J|=n|\mathfrak Z|\,t^{-3}|\mathcal P_J|\le\tfrac1{100}|\mathcal P_J| .
\]
The set $B_{\rm int}$ is formed from the data of Proposition~\ref{iv:inp:prime} at the primes of $\mathcal P_J$, the random integers $V_z$ and the choices of Step~2, which depend on $F,n,J$, the model and $\mathfrak Z$ only.

\emph{Step 3: $D_1$.} Put $D_1=J$. As $t^{19}\le\frac12t^b\le l\le\lambda$ ($b\ge2094$, $t\ge2$, $l\in\Lambda$), $t^2\lambda D_1=t^2\lambda J\le\lambda^2J/t^{17}$.

\emph{Step 4: part (1).} For $(P,\tau)\in\mathcal S$, $P\in\mathcal P\subseteq\mathcal P_J$, so $C_P(E;l,j)=G_{P,l,j+1}(E)\in\mathfrak F_P$ is defined, and (a), (b) are Lemma~\ref{iv:lem:points}(2), (3), whose hypothesis on $(\zeta_P,\xi_P)$ holds by Remark~\ref{iv:rem:prime} (by Lemma~\ref{iv:lem:points}(1), $\zeta^\circ_P(E;j)$ does not depend on the enumeration).

\emph{Step 5: part (2).} Let $y_{z,l,j}=(y^\Q_{z,l,j})^F$ (Lemma~\ref{iv:lem:ext}(4) with $R=t+1$). It is simple, lies in $\mathfrak F^{\rm st}$, $(y_{z,l,j})_{\ge a}=\mathcal V$ for $a\le-t-2$, $(y_{z,l,j})_{\ge a}=0$ for $a\ge t+2>t+1$, and
\[
 \deg y_{z,l,j}=\deg_\Q y^\Q_{z,l,j}\le\Bigl(1+\frac3{\sqrt t}\Bigr)(j+1)c_lhz+D_1 .
\]
Let $(P,\tau)\in\mathcal S$ and $E$ a reduction of $V_z$ modulo $P^n$ with closeness $J^{-4}$ depending on a finite set, i.e.\ a $J^{-4}$-reduction of $V_z$. Then $P\in\mathcal P_J\smallsetminus B_{\rm int}\subseteq\mathcal P_J\smallsetminus B_{z,l,j}$, and by Lemma~\ref{iv:lem:ext}(4) and \eqref{iv:eq:liftQ}, $\operatorname{dist}((y_{z,l,j})_P,C_P(E;l,j))=\operatorname{dist}((y^\Q_{z,l,j})_P,C_P(E;l,j))\le t^{-5}\le2t^{-5}$.
\end{proof}

\begin{remark}\label{iv:rem:wiring}
In \cite{AAC} the lifts are obtained for rational filtrations at the rational primes of $\mathcal P_J$ and carried to $F$ once, after the box sum of \S\ref{sg:sss:base}; above, each $y_{z,l,j}$ is carried separately by Lemma~\ref{iv:lem:ext}, which is what the proof of Lemma~\ref{sg:inp:base} uses. Remark~\ref{sg:rem:primes} describes the same construction of $B_{\rm int}$; the bound $\frac1{100}|\mathcal P_J|$ above does not need the term $J^5$.
\end{remark}


\subsection{Steps of ladders}\label{fr:sss:step}
We define the relation (L7) of Definition~\ref{iv:def:ladder}: limit structures of a filtered space along a sequence of points (Definition~\ref{fr:def:limit}), step data and their lifts (Definitions~\ref{fr:def:datum}, \ref{fr:def:lift}) and steps (Definition~\ref{fr:def:step}). We use the bundles of Definition~\ref{mp:def:wf}, the digit filtrations, digit sums and the relation $\simeq_\Xi$ of \S\ref{mp:sss:defs}, the modules $V_m$ and groups $\Gamma_m$ of \S\ref{gm:sss:modules}, the couplings $\nu_{x,y}$ of Lemma~\ref{rp:lem:coupling}, the projective interpolation $\mathcal I$ of Proposition~\ref{gm:prop:satproj}, and the assignments, the relation $\preceq$, the operations $x\mapsto x^\uparrow$, $x\mapsto\mathcal Ex$ and the weights $\gamma_{\eta,l}$, $h(\eta)$ of \S\ref{iv:sss:defs}.

Throughout, $p\ge7$ is a prime and $P=p$ (in the applications $P\in\mathcal P_J$), $K=\overline\F_p$, $(\mathfrak W',F)$ with $\mathfrak W'=(W',\mathcal D',\operatorname{rel}')$ is a dense filtered space with partition points over $K$, $D$ a digit filtration on it with points $\Gamma_\gamma(e)$, $0<\eta<\frac14$, $l\ge0$ and $j\in\N$. Put $q_j=p^{j+1}$, so $R_j=\Z/q_j\Z$ and $V_j=R_j^{(\N)}$; let $\iota_2(k)=2k$, and for $a\in V_j$
\[
 S_a=S^{(q_j)}_{\iota_2,a}=\sum_ka_k\,S^{(q_j)}_{2k},\qquad \bar a=(a_k\bmod p)_k\in V=\F_p^{(\N)} ;
\]
$S_a$ is uniform if $a=g(e_0)$ for some $g\in\Gamma_j$. An element $g\in\Gamma_j$ is a \emph{$d$-block} if $g(e_k)=e_k$ for $k\ge d$ and $g(e_k)\in\sum_{i<d}R_je_i$ for $k<d$. For a finite set $\sigma=\{k_1<\dots<k_r\}\subset\N$ and points $x_k$ $(k\in\sigma)$, $\boxplus_{k\in\sigma}x_k=x_{k_1}\boxplus(x_{k_2}\boxplus(\cdots\boxplus(x_{k_r}\boxplus0)))$, as in \S\ref{mp:sss:defs}; $\boxplus_{k<d}$ is $\boxplus_{k\in\{0,\dots,d-1\}}$.

For a real sequence $(a_d)$ and an ultrafilter $\mathcal U$ on $\N$, $\lim_{\mathcal U}a_d$ is the limit of $(a_d)$ along $\mathcal U$ if it exists in $\R$; for the other sequences a value $\lim_{\mathcal U}a_d\in\R$ is fixed once and for all.

\emph{The action of $\Gamma_j$.} Let $s(\omega)=(S^{(q_j)}_{2k}(\omega))_{k\in\N}\in R_j^{\N}$. For $g\in\Gamma_j$ let $\rho_j(g)$ be the bijection of $\Omega$ which changes only the coordinates $\omega_{f^{(q_j)}_{2k}}$ $(k\in\N)$ and satisfies $s(\rho_j(g)\omega)_k=\langle g^{-1}(e_k),s(\omega)\rangle$, where $\langle a,s\rangle=\sum_ia_is_i$.

If $g$ is a $d$-block, so is $g^{-1}$, and $\rho_j(g)$ acts through $I^{(q_j)}_{\iota_2}(d)$; so $\rho_j(g)\in\mathcal G$. With $\rho_j(g)^{-1}$ given by $s(\rho_j(g)^{-1}\omega)_k=\langle g(e_k),s(\omega)\rangle$,
\begin{equation}\label{fr:eq:rho}
 \rho_j(gg')=\rho_j(g)\rho_j(g'),\qquad \rho_j(g)\cdot S_a=S_a\circ\rho_j(g)^{-1}=S_{ga}\qquad(g,g'\in\Gamma_j,\ a\in V_j):
\end{equation}
$S_a(\rho_j(g)^{-1}\omega)=\sum_ka_k\langle g(e_k),s(\omega)\rangle=\langle ga,s(\omega)\rangle$, and $s(\rho_j(g)\rho_j(g')\omega)_k=\langle g^{-1}(e_k),s(\rho_j(g')\omega)\rangle=\sum_ig^{-1}(e_k)_i\langle g'^{-1}(e_i),s(\omega)\rangle=\langle(gg')^{-1}(e_k),s(\omega)\rangle$. Thus $\Gamma_j$ acts on $\mathfrak W'$ by $g\cdot S=\rho_j(g)\cdot S$ and $g\cdot y=\rho_j(g)\cdot y$.

\begin{definition}[Comparison maps]\label{fr:def:comp}
Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$, $\mathcal N=(W_{\mathcal N},\mathcal D_{\mathcal N},\operatorname{rel}_{\mathcal N})$ be filtered spaces over $K$. A \emph{comparison map} $\pi:\mathcal M\to\mathcal N$ is a family of monotone maps $\pi=\pi_\iota:\mathcal D(\iota)\to\mathcal D_{\mathcal N}(\iota)$ ($\iota$ finite) with, for finite $\iota,\kappa$, $A\in\mathcal D(\iota)$, $B\in\mathcal D(\kappa)$ and $t\in K^{\kappa\times\iota}$,
\[
 \begin{gathered}\lambda(\pi A)=\lambda(A),\qquad \pi(W^\iota)=W_{\mathcal N}^\iota,\qquad \pi(A\times B)=\pi(A)\times\pi(B),\\ t\,\pi(A)\subseteq\pi(tA),\qquad \pi(t^{-1}B)\subseteq t^{-1}\pi(B),\end{gathered}
\]
where $A\times B=\{x\in W^{\iota\sqcup\kappa}:\ x|_\iota\in A,\ x|_\kappa\in B\}$. On points, $(\pi_*y)_{\ge a}=\pi(y_{\ge a})$ (Lemma~\ref{rp:lem:monotone}).
\end{definition}

A morphism preserving normalized length (Definition~\ref{c0:def:filtered}(3)) is a comparison map. For points $\Xi,x,y$ of $\mathfrak W'$ put $d_\Xi(x,y)=\inf_{t\ge0}\operatorname{dist}(x\boxplus t\cdot\Xi,\ y\boxplus t\cdot\Xi)$; so $x\simeq_\Xi y$ if and only if $d_\Xi(x,y)=0$. For a sequence $\mathbf V=(V_d)_{d\in\N}$ of points of $\mathfrak W'$, a sequence $x=(x_d)$ of points is \emph{tight along $\mathbf V$} if for every $\varepsilon>0$ there is $A\in\R$ with
\[
 \int\bigl(\max(|u-v|-A,0)\bigr)^2\,d\nu_{x_d,V_d}(u,v)\le\varepsilon\qquad\text{for all large }d .
\]

\begin{definition}[Limit structures]\label{fr:def:limit}
Let $\mathbf V=(V_d)_d$ be a sequence of points of $\mathfrak W'$. A \emph{limit structure} of $\mathfrak W'$ along $\mathbf V$ is a tuple $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$ of a filtered space $\mathcal N$ over $K$ with an action of $\Gamma_j$ by automorphisms preserving normalized length, an ultrafilter $\mathcal U$ on $\N$ containing every cofinite set, a comparison map $\pi:\mathfrak W'\to\mathcal N$ and a map $\operatorname{low}$ from the sequences of points of $\mathfrak W'$ to $\mathcal P(\mathcal N)$, such that, for sequences $x,y$ tight along $\mathbf V$, $u\in\mathcal P(\mathfrak W')$, $g\in\Gamma_j$, finite $\iota$ and $S\in\mathcal D'(\iota)$:
\begin{enumerate}
\item[(N1)] $\operatorname{dist}(\operatorname{low}x,\operatorname{low}y)=\lim_{\mathcal U}d_{V_d}(x_d,y_d)$;
\item[(N2)] $\pi_*u=\operatorname{low}\bigl((u\boxplus V_d)_d\bigr)$;
\item[(N3)] $g\cdot\operatorname{low}x=\operatorname{low}\bigl((g\cdot x_d)_d\bigr)$ and $g\cdot\pi(S)=\pi(g\cdot S)$;
\item[(N4)] for every finite $C\subseteq\mathbb P^1(\F_p)$, points $z=(z_v)_{v\in C}$ of $\mathfrak W'$ and $s\in\mathbb P^1(\F_p)$: if $\langle V_d,\mathcal I(C,z;s)\rangle\le\sum_{v\in C}\langle V_d,z_v\rangle$ for all large $d$, then $\pi_*\mathcal I(C,z;s)=\mathcal I\bigl(C,(\pi_*z_v)_v;s\bigr)$.
\end{enumerate}
\end{definition}

\emph{The points of a step datum.} Let $G$ be an assignment of length $j$, so that $G^\uparrow$ and $\mathcal EG$ \eqref{iv:eq:ext} have length $j+1$. Put
\[
 V^G_d=\mathop{\boxplus}_{k<d}G^\uparrow(S_{e_k})\qquad(d\in\N).
\]
For a $d$-block $g\in\Gamma_j$ and $\sigma\subseteq\{0,\dots,d-1\}$ let $Y_G(g,\sigma,d)=\boxplus_{k<d}y_k$ with $y_k=(\mathcal EG)(S_{g(e_k)})$ for $k\in\sigma$ and $y_k=G^\uparrow(S_{g(e_k)})$ for $k\notin\sigma$. For a subspace $N\subseteq V$ and $d\in\N$, if there are a $d$-block $g$ and $\sigma\subseteq\{0,\dots,d-1\}$ with $N=\operatorname{span}_{\F_p}\{\overline{g(e_k)}:k\in\sigma\}$, fix such a pair $(g,\sigma)$ and put $Y_G(N,d)=Y_G(g,\sigma,d)$; otherwise $Y_G(N,d)=0$. For $L\in\mathfrak E^{(j+1)}_P$ put $L^\flat=\lfloor\tilde L/p\rfloor\bmod p^j$ ($\tilde L\in\{0,\dots,q_j-1\}$ the representative) and
\[
 \Delta^\flat_{\eta,l}(L)=\Delta^j_{1-\gamma_{\eta,l}}(L^\flat)=\mathop{\boxplus}_{i<j}\Gamma_{1-\gamma_{\eta,l}}\bigl(\delta_i(L^\flat)\bigr).
\]
For a finite form $\varphi$ on $V$ fix $d_\varphi\in\N$ with $\varphi(e_k)=0$ for $k\ge d_\varphi$, put $V_{<d}=\sum_{k<d}\F_pe_k$, and
\[
 H_G(\varphi)=Y_G\bigl(\ker\varphi\cap V_{<d_\varphi},d_\varphi\bigr)\boxplus\Bigl(\Bigl(\mathop{\boxplus}_{k<d_\varphi}\Delta^\flat_{\eta,l}(S_{e_k})\Bigr)\boxplus\theta_{I^{(q_j)}_{\iota_2}(d_\varphi)}\Bigr),
\]
with the factor point $\theta_I$ of Definition~\ref{mp:def:pspace}. The arguments $S_{g(e_k)}$, $S_{e_k}$ are uniform, so these points are defined; $H_G(\varphi)$ depends on $D,\eta,l$.

\begin{definition}[Step data]\label{fr:def:datum}
A \emph{step datum} at $(D,\eta,l,G)$ is a pair $\mathsf O=(\mathfrak N,B)$ of a limit structure $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$ of $\mathfrak W'$ along $(V^G_d)_d$ (Definition~\ref{fr:def:limit}) and a bundle $B$ over $\mathcal N$ (Definition~\ref{mp:def:wf}) such that
\begin{enumerate}
\item[(O1)] $B^1_F(d)=\operatorname{low}\bigl((Y_G(\F_pd,d'))_{d'\in\N}\bigr)$ for $0\ne d\in V$;
\item[(O2)] $B^1_H(\varphi)=\pi_*H_G(\varphi)$ for every finite form $\varphi$ on $V$.
\end{enumerate}
\end{definition}

\begin{definition}[Lifts]\label{fr:def:lift}
Let $\mathsf O=(\mathfrak N,B)$ be a step datum at $(D,\eta,l,G)$, $\varrho\ge0$ and $\gamma$ a function $\R\to\R_{\ge0}$. An assignment $x$ of length $j+1$ is a \emph{lift for $\mathsf O$ with coefficient $\varrho$ and weight $\gamma$} if
\begin{enumerate}
\item[(F1)] $\gamma$ is a weight function, and $x$ is equivariant and centred;
\item[(F2)] $x\preceq\varrho\cdot\mathfrak p$;
\item[(F3)] $\langle x(L),G^\uparrow(L)\rangle=\varrho\,j\,h(\eta)$ for $L\in\mathfrak E^{(j+1)}_P$;
\item[(F4)] $\pi_*\bigl(x(S_{e_0})\bigr)=\varrho\cdot\pi_*\bigl(G^\uparrow(S_{e_0})\bigr)\boxplus B^\gamma_F(e_0)$, with $e_0\in V$ on the right;
\item[(F5)] $x(L)\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_{(\gamma_i)}(L)$ for $L\in\mathfrak E^{(j+1)}_P$, where $\gamma_i=\varrho\,\gamma_{\eta,l}\,[i<j]+\gamma(1-\gamma_{\eta,l})\,[i=0]+\gamma\,\gamma_{\eta,l}\,[i=j]$ $(i\le j)$.
\end{enumerate}
\end{definition}

For an assignment $y$ of length $i\ge1$ and $\vartheta\ge0$ let $\mathcal K_\vartheta y$ be the assignment of Definition~\ref{sc:def:ops}(5), $(\mathcal K_\vartheta y)(E)=P_E\bigl(y(E^\sharp)\boxplus\vartheta\cdot\mathfrak p(E+E^\sharp)\bigr)$, with the fixed variables $E^\sharp$ and the projection $P_E$ onto $\operatorname{Fix}(\mathcal G_E)$ (\S\ref{ib:sss:split}).

\begin{definition}[Steps]\label{fr:def:step}
Let $L$ be an assignment of length $j$ and $L',q$ assignments of length $j+1$. The triple $(L,L',q)$ is a \emph{step} at $(D,\eta,l)$ if there is a step datum $\mathsf O$ at $(D,\eta,l,L)$ such that
\begin{enumerate}
\item[(St1)] $L'$ is a lift for $\mathsf O$ with coefficient $1$ and weight $\gamma_{\eta,l}$;
\item[(St2)] $q$ is a lift for $\mathsf O$ with coefficient $l(1+\frac\eta2)$ and weight $\tau_{\eta,l}(\mu)=\max\bigl(0,\min\bigl(l(1+\frac\eta2)-\mu,\ 2\mu-2l(1-\frac\eta4)\bigr)\bigr)$;
\item[(St3)] $\operatorname{dist}\bigl((\mathcal K_l(\rho\cdot q))(E),\ l\cdot L'(E)\bigr)^2\le l^2/\rho$ for every real $\rho\ge1$ and $E\in\mathfrak E^{(j+1)}_P$.
\end{enumerate}
\end{definition}

\begin{remark}\label{fr:rem:step}
The weight $\tau_{\eta,l}$ is continuous, vanishes outside $I_{\eta,l}$ and is bounded by its value $\frac12\eta l$ at $\mu=l$, so it is a weight function. In (F5) at $j=0$ the single weight is $\gamma_0=\gamma$. The choices fixed above (the pairs $(g,\sigma)$, the integers $d_\varphi$, the values $\lim_{\mathcal U}$ of sequences without limit, the variables $E^\sharp$) are made in \cite{AAC} by a choice function, and only their defining properties enter there; so any fixed choice may be used.

In \cite{AAC} the homomorphism $\Gamma_j\to\mathcal G$ is any homomorphism with the two properties \eqref{fr:eq:rho} and ``$\rho_j(g)$ acts through $I^{(q_j)}_{\iota_2}(d)$ for every $d$-block $g$'', which $\rho_j$ has. The limit structure is formed in \cite{AAC} as an ultralimit of the spaces $\mathfrak W'$ graded along the points $V^G_d$; its existence along the points $V^G_d$ is Proposition~\ref{ls:inp:limit} (with Lemma~\ref{ls:lem:inv}), and steps exist by Proposition~\ref{ls:prop:step}.
\end{remark}


\subsection{Interpolation with two full weights and half weights}\label{ia:sss:interp}
We fix a prime $P\in\mathcal P_J$, $l\in\Lambda$ and $0\le j<n$, and study the projective interpolation (Definition~\ref{rp:def:interp}) at the $k_\ast+2$ nodes $0,-1,\dots,-k_\ast-1$, $k_\ast=\lceil t^7\rceil$, of the points $q_\sigma=c_l\cdot(G_{j+1}(E_1+\sigma E_2)\boxplus G_j(E_2))$ of the interval structure $T_{P,l}$ of Proposition~\ref{iv:inp:prime}, with the weights $1,1,\frac12,\dots,\frac12$.

We prove: the norm of a projective interpolation does not depend on the point of evaluation (Lemma~\ref{ia:lem:law}); elementary inequalities for points (Lemma~\ref{ia:lem:metric}); an inequality for the pairing of two projective interpolations at disjoint node sets (Proposition~\ref{ia:inp:twosets}), deduced from a calculus of jets of the finite interpolations (Lemmas~\ref{ia:lem:B}--\ref{ia:lem:taylor}, Proposition~\ref{ia:prop:finite}); the interpolation property of the family $(q_\sigma)$ at $\lceil l\rceil$ nodes (Lemma~\ref{ia:lem:family}); a lower bound for the pairing with a test point (Lemma~\ref{ia:lem:test}); the stability of the norm deficit (Lemma~\ref{ia:lem:stable}); the interpolation of the weighted values (Lemma~\ref{ia:lem:ideal}); and the numerical inequality used in the step from two shorter sizes to a long one (Lemma~\ref{ia:lem:num}).

Two further properties of the interval structures of Proposition~\ref{iv:inp:prime} are read off from (IP4) (Lemma~\ref{ia:inp:fields}); two others are proved in Lemma~\ref{ia:lem:fields}.

\emph{Standing notation.} We keep the standing hypotheses of \S\ref{iv:sss:defs} and the data of Proposition~\ref{iv:inp:prime}. Fix $P\in\mathcal P_J$, $p=P$, $K=\overline\F_p$, $l\in\Lambda$, the interval structure $T=T_{P,l}=(G_i)_i$ on $(\mathfrak W'_P,\varphi_P)$, $0\le j<n$, and $E_1,E_2$ with $(E_1,E_2)$ jointly uniform modulo $P^n$. Put
\begin{equation}\label{ia:eq:notation}
\begin{gathered}
 k_\ast=\lceil t^7\rceil,\qquad \mathcal N=\{0,-1,\dots,-k_\ast-1\},\qquad \omega_0=\omega_{-1}=1,\quad \omega_v=\tfrac12\ (v\in\mathcal N\smallsetminus\{0,-1\}),\\
 W_\ast=\tfrac{k_\ast}2,\qquad T_\ast=2+W_\ast=\sum_{v\in\mathcal N}\omega_v,\qquad m=\lceil l\rceil,\qquad \nu=c_l\sqrt{(2j+1)h},\qquad A=c_l(b_l-c_l),\\
 q_\sigma=c_l\cdot\bigl(G_{j+1}(E_1+\sigma E_2)\boxplus G_j(E_2)\bigr)\in\mathcal P(\mathfrak W'_P)\qquad(\sigma\in\Z).
\end{gathered}
\end{equation}
For a node set $N\subseteq\F_p$, points $u_v$ $(v\in N)$ and $s\in\F_p\smallsetminus N$ we write $\mathcal I(N,u;s)$ for the projective interpolation, with $u_v$ at the node $v$; for integers we use their residues, $\bar{\mathcal N}=\{\bar v:v\in\mathcal N\}$, and $\mathcal I(\mathcal N,u;\sigma)=\mathcal I(\bar{\mathcal N},(u_v)_{v\in\mathcal N};\bar\sigma)$.

By ($\Phi$1) and Lemma~\ref{rp:lem:inner}(2), $M_{j,1}(E)=0\cdot G_j(E)\boxplus G_{j+1}(E)=G_{j+1}(E)$, so $q_\sigma$ is the point $x_v$ of (T3) for $c_v=\sigma$ and $\alpha=1$.

\begin{lemma}[Constants]\label{ia:lem:consts}
$t\ge10^6$, $n\le t$, $l\ge t^{20}$, $p>m+k_\ast+3$ and
\[
\begin{gathered}
 \tfrac12t^{-2}\le h\le t^{-2},\qquad \tfrac12t^{20}\le c_l\le l,\qquad \frac{c_l}{\sqrt2\,t}\le\nu\le c_l,\\
 0\le A-c_l^2h\le c_l^2t^{-4},\qquad A\le2c_l^2t^{-2},\qquad t^7\le k_\ast\le2t^7 .
\end{gathered}
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{iv:lem:consts}(1),(3), $t\ge10^6(n+1)^3$, $l\ge\frac12t^b\ge t^{20}$ ($b\ge2094$) and $l^{530}\le J$; by Lemma~\ref{lem:bertrand}, $p\ge J^{10}\ge l^{5300}>m+k_\ast+3$. With $\eta_0=t^{-2}$, $h=\log(1+\frac{\eta_0}2)-\log(1-\frac{\eta_0}4)$; from $x-\frac{x^2}2\le\log(1+x)\le x$ and $y\le-\log(1-y)\le2y$ $(0\le y\le\frac12)$, $\frac{\eta_0}2\le\frac34\eta_0-\frac{\eta_0^2}8\le h\le\eta_0$. $c_l=l(1-\frac{\eta_0}4)\in[\frac l2,l]$.

As $j+1\le n\le t$, $h\le(2j+1)h\le(2t+1)t^{-2}\le1$, which gives the bounds for $\nu$. $A=c_l^2(e^h-1)$ by \eqref{iv:eq:cl}, and $0\le e^h-1-h\le h^2\le t^{-4}$, $e^h-1\le2h$ for $0\le h\le1$. Finally $t^7\le k_\ast\le t^7+1$.
\end{proof}

\begin{lemma}[Norms of interpolations]\label{ia:lem:law}
Let $\mathfrak W$ be a filtered space over $K$, $N\subseteq\F_p$ a node set and $u_v$ $(v\in N)$ points of $\mathcal P(\mathfrak W)$. Then $\|\mathcal I(N,u;s)\|$ does not depend on $s\in\mathbb P^1(K)\smallsetminus N$. If $|N|\ge2$, then $\|\mathcal I(N,u;s)\|\le\sum_{v\in N}\|u_v\|$.
\end{lemma}

\begin{proof}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum, $k\ge0$ and $s\notin N$. By Lemma~\ref{rp:lem:finint}(1), $A_k(\mathfrak d)\cap\operatorname{ev}_s^{-1}(0)=l_sA_{k-1}(\mathfrak d)$, and $\lambda(l_sA_{k-1}(\mathfrak d))=\lambda(A_{k-1}(\mathfrak d))$ by Lemma~\ref{rp:lem:linalg}(2), as multiplication by $l_s$ has a left inverse over $K$. Lemma~\ref{rp:lem:linalg}(1) gives
\[
 \lambda\bigl(I(\mathfrak d;s)_{\ge a}\bigr)=\lambda\bigl(\operatorname{ev}_sA_{\rho-\lceil a\rceil}(\mathfrak d)\bigr)=\lambda\bigl(A_{\rho-\lceil a\rceil}(\mathfrak d)\bigr)-\lambda\bigl(A_{\rho-\lceil a\rceil-1}(\mathfrak d)\bigr)
\]
(also for $\rho-\lceil a\rceil\le0$, as $A_{-1}=0$), independent of $s$. By ($\Phi$4) of Proposition~\ref{rp:prop:points}, $\operatorname{law}(I(\mathfrak d;s))$ and hence $\|I(\mathfrak d;s)\|^2=\int u^2\,d\operatorname{law}$ (Lemma~\ref{rp:lem:metric}(5)) do not depend on $s$.

As $\operatorname{Fr}$ fixes $N\subseteq\F_p$, $\operatorname{Fr}^{-D}$ permutes $\mathbb P^1(K)\smallsetminus N$; so every term of the sequence in Definition~\ref{rp:def:interp} has norm independent of $s$, and so has its limit, $\|\cdot\|=\operatorname{dist}(\cdot,0)$ being continuous.

If $|N|\ge2$, (I1) of Proposition~\ref{rp:prop:interp} with all inputs $0$ gives $\mathcal I(N,0;s)=0\boxplus0=0$, and (I2) gives $\|\mathcal I(N,u;s)\|=\operatorname{dist}(\mathcal I(N,u;s),\mathcal I(N,0;s))\le\sum_v\|u_v\|$.
\end{proof}

\begin{lemma}[Inequalities for points]\label{ia:lem:metric}
Let $x,y,g,q,V$ be points of a filtered space, $e\ge0$, $c>0$ and $w\ge0$.
\begin{enumerate}
\item $\langle x,y\rangle\le\|x\|\|y\|$ and $\langle g,x\rangle-\langle g,y\rangle\le\operatorname{dist}(x,y)\,(\|g\|+\|x\|+\|y\|)$.
\item If $\operatorname{dist}(y,x)\le e$ and $\frac c2+e\le\|x\|$, then $\frac12\|y\|-\frac{e^2}c\le\|x\|-\operatorname{dist}(\frac12\cdot y,x)$.
\item $\operatorname{dist}(g,w\cdot q\boxplus V)^2\le\operatorname{dist}(g,V)^2-2w\langle g,q\rangle+w^2\|q\|^2+2w\langle q,V\rangle$.
\item For the node set $\mathcal N$ of \eqref{ia:eq:notation}, $\sigma\in\Z$ with $\bar\sigma\notin\bar{\mathcal N}$, $r\ge0$ and $\|z_v\|\le r$ for $v\in\mathcal N\smallsetminus\{0,-1\}$, then $\operatorname{dist}(\mathcal I(\mathcal N,z;\sigma),z_0\boxplus z_{-1})\le k_\ast r$.
\item $|\langle g,x\rangle-\langle g,y\rangle|\le\|g\|\operatorname{dist}(x,y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $X=\|x\|$, $Y=\|y\|$, $D=\operatorname{dist}(x,y)$; recall $\langle x,y\rangle=\frac12(X^2+Y^2-D^2)$ (Lemma~\ref{rp:lem:metric}(5)) and $|X-Y|\le D\le X+Y$.

(1) $2\langle x,y\rangle=X^2+Y^2-D^2\le X^2+Y^2-(X-Y)^2=2XY$. Further
\[
\begin{aligned}
 2\bigl(\langle g,x\rangle-\langle g,y\rangle\bigr)&=(X-Y)(X+Y)+\bigl(\operatorname{dist}(g,y)-\operatorname{dist}(g,x)\bigr)\bigl(\operatorname{dist}(g,y)+\operatorname{dist}(g,x)\bigr)\\
 &\le D(X+Y)+D(2\|g\|+X+Y).
\end{aligned}
\]

(2) By Lemma~\ref{rp:lem:inner}(1), $\langle x,\frac12\cdot y\rangle=\frac12\langle x,y\rangle$ and $\|\frac12\cdot y\|=\frac Y2$, so, with $Z=X-\frac Y2$,
\[
 \operatorname{dist}(\tfrac12\cdot y,x)^2=X^2+\tfrac14Y^2-\langle x,y\rangle=\tfrac12X^2-\tfrac14Y^2+\tfrac12D^2=Z^2-\tfrac12(X-Y)^2+\tfrac12D^2\le Z^2+\tfrac12e^2 .
\]
As $Y\le X+D$, $2Z\ge X-D\ge\frac c2$; so
\[
 (Z+\frac{e^2}c)^2\ge Z^2+\frac{2Ze^2}c\ge Z^2+\frac{e^2}2,\qquad \operatorname{dist}(\frac12\cdot y,x)\le Z+\frac{e^2}c.
\]

(3) By Lemma~\ref{rp:lem:inner}(1),(3), $\|w\cdot q\boxplus V\|^2=w^2\|q\|^2+\|V\|^2+2w\langle q,V\rangle$ and $\langle g,w\cdot q\boxplus V\rangle\ge w\langle g,q\rangle+\langle g,V\rangle$. Insert both in $\operatorname{dist}(g,w\cdot q\boxplus V)^2=\|g\|^2+\|w\cdot q\boxplus V\|^2-2\langle g,w\cdot q\boxplus V\rangle$ and use $\|g\|^2+\|V\|^2-2\langle g,V\rangle=\operatorname{dist}(g,V)^2$.

(4) By (I1) of Proposition~\ref{rp:prop:interp}, $\mathcal I(\mathcal N,z';\sigma)=z_0\boxplus z_{-1}$ for $z'_0=z_0$, $z'_{-1}=z_{-1}$, $z'_v=0$ otherwise; by (I2), the distance is at most $\sum_{v\ne0,-1}\|z_v\|\le k_\ast r$.

(5) For $\vartheta>0$, (1) for $\vartheta\cdot g$ and Lemma~\ref{rp:lem:inner}(1) give $\vartheta(\langle g,x\rangle-\langle g,y\rangle)\le\operatorname{dist}(x,y)(\vartheta\|g\|+\|x\|+\|y\|)$; divide by $\vartheta$, let $\vartheta\to\infty$ and exchange $x,y$.
\end{proof}

\emph{Jets at a node set.} Up to Proposition~\ref{ia:inp:twosets}, $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $K=\overline\F_p$ with lattice $\mathfrak L$, and we use the forms $P_n$, the Taylor coefficients $c^v_j$, the $r$-integral points and the finite interpolations of \S\ref{rp:sss:interp}; $n$ denotes a degree.

For $v\in K$ we write $\operatorname{ev}_v=\operatorname{ev}_{(v,1)}$ and $\mathsf m=Y\in S_1$, so that $l_v,\mathsf m$ is a basis of $S_1$, $\mathsf m=m_v$, $\operatorname{ev}_vf=c^v_0(f)$, and by \eqref{rp:eq:taylor}, with $c^v_j=0$ for $j<0$,
\begin{equation}\label{ia:eq:shift}
 c^v_j(\mathsf mf)=c^v_j(f),\qquad c^v_j(l_v^if)=c^v_{j-i}(f).
\end{equation}
A product with a nonzero form is injective over $K$ and has a left inverse, so it preserves $\lambda$ (Lemma~\ref{rp:lem:linalg}(2)). Fix a node set $N'\subseteq K$ with $|N'|\ge2$, $r\in\N$ and $r$-integral points $q'=(q'_w)_{w\in N'}$, and put
\begin{equation}\label{ia:eq:jetdata}
\begin{gathered}
 \mathfrak d'=(N',q',r),\quad \rho=|N'|r,\quad A_n=A_n(\mathfrak d'),\quad Y_x=I(\mathfrak d';x)\ \ (x\in K\smallsetminus N'),\\ \pi=\prod_{w\in N'}l_w,\qquad \kappa=|N'|-2
\end{gathered}
\end{equation}
For $b\in\Z$, $-\rho<b\le\rho$, put $\tau_b=\rho-b\in[0,2\rho-1]$ and $d_b=\lambda(A_{\tau_b})-\lambda(A_{\tau_b-1})$. By Lemma~\ref{rp:lem:finint}(2) with $S'=W$, $\lambda(Y_{x,\ge b})=\lambda(\operatorname{ev}_xA_{\tau_b})=d_b$ for all $x\in K\smallsetminus N'$; so all $Y_x$ have the same law and $G:=\|Y_x\|$ does not depend on $x$. For points $z,y$ of a filtered space with $y$ $R'$-integral, Lemma~\ref{rp:lem:superadd}(2) gives (the integrand is constant on each $(b-1,b]$ and vanishes for $a\le-R'$ and $a>R'$)
\begin{equation}\label{ia:eq:pair}
 \langle z,y\rangle=\sum_{b=-R'+1}^{R'}\Upsilon_z(y_{\ge b})-R'\,\Upsilon_z(W),\qquad \Upsilon_z(W)=\bar z .
\end{equation}

\begin{definition}\label{ia:def:B}
For $-\rho<b\le\rho$ let $S_b(n)=\sum_e e\,A_{\tau_b}\subseteq P_n$ for $n\ge\tau_b$, the sum over the monomials $e$ of degree $n-\tau_b$, and $S_b(n)=0$ for $n<\tau_b$. Put
\[
 B_b(n)=\{f\in P_n:\ \pi^{2r}f\in S_b(n+2\rho)\}\quad(n\ge0),\qquad B_b(n)=0\quad(n<0).
\]
\end{definition}

By (C1) and Lemma~\ref{c0:lem:lambda}(5), $S_b(n),B_b(n)\in\mathcal D(\{0,\dots,n\})$; $S_b(n)=\sum_{g\in S_{n-\tau_b}}gA_{\tau_b}$, and $S_b(n)\subseteq A_n$ by Lemma~\ref{rp:lem:units}.

\begin{lemma}\label{ia:lem:B}
Let $-\rho<b\le\rho$, $\tau=\tau_b$ and $n\ge0$.
\begin{enumerate}
\item $gB_b(n)\subseteq B_b(n+k)$ for $g\in S_k$; $B_b(n)\subseteq B_{b-1}(n)$ if $b-1>-\rho$; $A_n\subseteq B_b(n)$ if $n\le\tau$; $S_b(n)\subseteq A_n\cap B_b(n)$.
\item $B_b(n)\cap\operatorname{ev}_v^{-1}(0)=l_vB_b(n-1)\qquad(v\in K)$.
\item $\operatorname{ev}_xB_b(n)\subseteq Y_{x,\ge b}$ for $x\in K\smallsetminus N'$, with equality if $n\ge\tau$.
\item $\lambda(B_b(n))-\lambda(B_b(n-k))=kd_b$ if $k\ge0$ and $n-k\ge\tau-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Cancellation: for $v\in K$ and $n'\ge\tau+1$, $S_b(n')\cap l_vA_{n'-1}=l_vS_b(n'-1)$.} Put $k=n'-\tau\ge1$. As $l_v^i\mathsf m^{k-i}$ $(0\le i\le k)$ is a basis of $S_k$, $S_b(n')=\mathsf m^kA_\tau+l_vS_b(n'-1)$. If $\mathsf m^kf=l_vg$ with $f\in A_\tau$, $g\in A_{n'-1}$, then $\operatorname{ev}_vf=\operatorname{ev}_v(\mathsf m^kf)=0$, so $f=l_vf'$ with $f'\in P_{\tau-1}$ (Lemma~\ref{rp:lem:linalg}(3)), $g=\mathsf m^kf'$, and $f'\in A_{\tau-1}$ by Lemma~\ref{rp:lem:units}, as $\mathsf m(w,1)=1$ for $w\in N'$.

With Lemma~\ref{rp:lem:units} for the converse and $\mathsf m^kf'=\mathsf m^{k-1}(\mathsf mf')$,
\[
 \mathsf m^kA_\tau\cap l_vA_{n'-1}=\mathsf m^kl_vA_{\tau-1}\subseteq l_vS_b(n'-1).
\]
By modularity, $\lambda(S_b(n'))=\lambda(A_\tau)+\lambda(S_b(n'-1))-\lambda(\mathsf m^kA_\tau\cap l_vS_b(n'-1))\le\lambda(S_b(n'-1))+d_b$, as the last intersection contains $\mathsf m^kl_vA_{\tau-1}$, and, as $l_vS_b(n'-1)\subseteq l_vA_{n'-1}$,
\[
 \lambda(S_b(n')+l_vA_{n'-1})-\lambda(l_vA_{n'-1})=\lambda(\mathsf m^kA_\tau)-\lambda(\mathsf m^kA_\tau\cap l_vA_{n'-1})=d_b .
\]
Hence
\[
 \lambda(S_b(n')\cap l_vA_{n'-1})=\lambda(S_b(n'))-d_b\le\lambda(l_vS_b(n'-1)).
\]
Since $l_vS_b(n'-1)\subseteq S_b(n')\cap l_vA_{n'-1}$, strict monotonicity gives equality.

(1) $\pi^{2r}gf=g\pi^{2r}f$ and $gS_b(n')\subseteq S_b(n'+k)$. For $n'\ge\tau+1$, $S_b(n')=S_{n'-\tau-1}S_1A_\tau\subseteq S_{n'-\tau-1}A_{\tau+1}=S_{b-1}(n')$; take $n'=n+2\rho$. If $n\le\tau$, every monomial of degree $2\rho$ is a product of monomials of degrees $n+2\rho-\tau$ and $\tau-n$, so
\[
 \pi^{2r}A_n\subseteq S_{n+2\rho-\tau}S_{\tau-n}A_n\subseteq S_b(n+2\rho).
\]
Finally $\pi^{2r}S_b(n)\subseteq S_b(n+2\rho)$.

(2) $\supseteq$ holds by (1). Let $f\in B_b(n)$, $\operatorname{ev}_vf=0$; for $n=0$, $f=0$. For $n\ge1$, $f=l_vg$ with $g\in P_{n-1}$. For $w\in N'$, $\pi^{2r}=l_w^{2r}(\pi/l_w)^{2r}$, so $c^w_j(\pi^{2r}g)=0$ for $j<2r$ by \eqref{ia:eq:shift}, while $q'_{w,\ge r-j}=W$ for $j\ge2r$; so $\pi^{2r}g\in A_{n+2\rho-1}$. By the cancellation ($n+2\rho\ge\tau+1$),
\[
 \pi^{2r}f=l_v\pi^{2r}g\in S_b(n+2\rho)\cap l_vA_{n+2\rho-1}=l_vS_b(n+2\rho-1),
\]
hence $g\in B_b(n-1)$.

(3) For $f\in B_b(n)$,
\[
 \pi(x,1)^{2r}\operatorname{ev}_xf=\operatorname{ev}_x(\pi^{2r}f)\in\operatorname{ev}_xS_b(n+2\rho)\subseteq\operatorname{ev}_xA_\tau=Y_{x,\ge b},
\]
and $\pi(x,1)\ne0$. If $n\ge\tau$, then $\mathsf m^{n-\tau}A_\tau\subseteq B_b(n)$ by (1), and $\operatorname{ev}_x(\mathsf m^{n-\tau}f)=\operatorname{ev}_xf$.

(4) Fix $x\in K\smallsetminus N'$. By (2) and Lemma~\ref{rp:lem:linalg}(1),(2) (the kernel $l_xB_b(n-1)$ has length $\lambda(B_b(n-1))$, as $l_x$ has a left inverse), $\lambda(B_b(n))=\lambda(\operatorname{ev}_xB_b(n))+\lambda(B_b(n-1))$ for $n\ge0$, and $\lambda(\operatorname{ev}_xB_b(n))=d_b$ for $n\ge\tau$ by (3).
\end{proof}

For $v\in K$ and $\ell\ge0$ let $\operatorname{jet}^\ell_v:P_n\to W^\ell=W^{\{0,\dots,\ell-1\}}$, $f\mapsto(c^v_j(f))_{j<\ell}$; for $0\le i\le\ell$ let $\operatorname{pr}_i:W^\ell\to W^i$ be the first $i$ coordinates and $\operatorname{sh}_i:W^{\ell-i}\to W^\ell$, $(\mathsf c_j)_j\mapsto(0,\dots,0,\mathsf c_0,\dots,\mathsf c_{\ell-i-1})$.

These are matrices, and by \eqref{ia:eq:shift}, $\operatorname{jet}^\ell_v(\mathsf mf)=\operatorname{jet}^\ell_v(f)$, and $\operatorname{jet}^\ell_v(l_v^if)=\operatorname{sh}_i\operatorname{jet}^{\ell-i}_v(f)$. By Lemma~\ref{ia:lem:B}(1),(2), \eqref{ia:eq:shift} and induction on $i$: if $f\in B_b(n)$ and $\operatorname{pr}_i\operatorname{jet}^\ell_v(f)=0$, then $f=l_v^ig$ with $g\in B_b(n-i)$.

Indeed, for $i=0$ take $g=f$; if $i<\ell$, $\operatorname{pr}_{i+1}\operatorname{jet}^\ell_v(f)=0$ and $f=l_v^ig$ with $g\in B_b(n-i)$, then
\[
 0=c^v_i(f)=c^v_i(l_v^ig)=c^v_0(g)=\operatorname{ev}_vg\ \Longrightarrow\ g\in B_b(n-i)\cap\operatorname{ev}_v^{-1}(0)=l_vB_b(n-i-1)
\]
by Lemma~\ref{ia:lem:B}(2) for $n-i\ge0$ (and $g=0$ for $n-i<0$), so $f=l_v^{i+1}g'$ with $g'\in B_b(n-i-1)$.

\begin{lemma}[Jets]\label{ia:lem:jets}
Let $-\rho<b\le\rho$, $\tau=\tau_b$, $v\in K$ and $\ell\ge0$.
\begin{enumerate}
\item $\operatorname{jet}^\ell_vB_b(n)$ increases with $n$ and is constant for $n\ge\tau-1+\ell$; call it $V^\ell_v(b)$. Then $\lambda(V^\ell_v(b))=\ell d_b$, and $V^\ell_v(b)\subseteq V^\ell_v(b-1)$ if $b-1>-\rho$.
\item $\operatorname{pr}_iV^\ell_v(b)=V^i_v(b)$ and $V^\ell_v(b)\cap\operatorname{pr}_i^{-1}(0)=\operatorname{sh}_iV^{\ell-i}_v(b)$ for $0\le i\le\ell$.
\item $V^1_x(b)=Y_{x,\ge b}$ for $x\in K\smallsetminus N'$.
\item If $v_1,\dots,v_k\in K$ are distinct, $\ell_1,\dots,\ell_k\ge0$, $L=\sum_i\ell_i$ and $n\ge\tau-1+L$, then $(\operatorname{jet}^{\ell_i}_{v_i})_i$ maps $B_b(n)$ onto $\bigoplus_iV^{\ell_i}_{v_i}(b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(4) Let $f\in B_b(n)$ with $\operatorname{jet}^{\ell_i}_{v_i}f=0$ for all $i$. We show by induction on $m\le k$: $f=\prod_{i\le m}l_{v_i}^{\ell_i}\,g_m$ with $g_m\in B_b(n-\sum_{i\le m}\ell_i)$ and $c^{v_i}_j(g_m)=0$ for $i>m$, $j<\ell_i$. For $m=0$ take $g_0=f$. Given $g_m$, the assertion preceding the lemma (with $v=v_{m+1}$, $i=\ell=\ell_{m+1}$) gives $g_m=l_{v_{m+1}}^{\ell_{m+1}}g_{m+1}$ with $g_{m+1}\in B_b(n-\sum_{i\le m+1}\ell_i)$.

For $i>m+1$, $l_{v_{m+1}}^{\ell_{m+1}}=\sum_{k'}h_{k'}l_{v_i}^{k'}\mathsf m^{\ell_{m+1}-k'}$ with $h_0=(v_i-v_{m+1})^{\ell_{m+1}}\ne0$, and \eqref{rp:eq:taylor} gives, for $j<\ell_i$,
\[
 0=c^{v_i}_j(g_m)=h_0\,c^{v_i}_j(g_{m+1})+\sum_{1\le k'\le j}h_{k'}\,c^{v_i}_{j-k'}(g_{m+1});
\]
by induction on $j$ the sum vanishes, so $c^{v_i}_j(g_{m+1})=0$. For $m=k$, $f\in\prod_il_{v_i}^{\ell_i}B_b(n-L)$; conversely this space lies in the kernel and in $B_b(n)$. So the image has length $\lambda(B_b(n))-\lambda(B_b(n-L))=Ld_b$ (Lemma~\ref{rp:lem:linalg}(1),(2), Lemma~\ref{ia:lem:B}(4)).

For $k=1$ this gives $\lambda(\operatorname{jet}^\ell_vB_b(n))=\ell d_b$ for $n\ge\tau-1+\ell$; as $\mathsf mB_b(n)\subseteq B_b(n+1)$, $\operatorname{jet}^\ell_vB_b(n)$ increases with $n$, and strict monotonicity gives (1), the last assertion by Lemma~\ref{ia:lem:B}(1).

For general $k$ the image lies in $\bigoplus_iV^{\ell_i}_{v_i}(b)$, of length $Ld_b$ (Lemma~\ref{c0:lem:lambda}(5)); strict monotonicity gives (4).

(2) $\operatorname{pr}_i\operatorname{jet}^\ell_v=\operatorname{jet}^i_v$. If $f\in B_b(n)$, $n\ge\tau-1+\ell$, and $\operatorname{pr}_i\operatorname{jet}^\ell_vf=0$, then $f=l_v^ig$, $g\in B_b(n-i)$, and $\operatorname{jet}^\ell_vf=\operatorname{sh}_i\operatorname{jet}^{\ell-i}_vg$; conversely $\operatorname{sh}_i\operatorname{jet}^{\ell-i}_vg=\operatorname{jet}^\ell_v(l_v^ig)$. (3) is Lemma~\ref{ia:lem:B}(3), as $\operatorname{jet}^1_x=\operatorname{ev}_x$.
\end{proof}

\begin{definition}\label{ia:def:J}
Let $v\in K$, $-\rho<b\le\rho$, $R\in\N$ and $z$ an $R$-integral point. Put $Z^R(z)=\bigoplus_{j=0}^{2R-1}z_{\ge R-j}\subseteq W^{2R}$ and
\[
 J_v(b,z)=\lambda\bigl(V^{2R}_v(b)\cap Z^R(z)\bigr)-Rd_b,\qquad \mathcal J_v(z)=\sum_{b=-\rho+1}^{\rho}J_v(b,z)-\rho\bar z .
\]
Let $\beta_v$ be the family with steps $W$ $(a\le-\rho)$, $V^1_v(\lceil a\rceil)$ $(-\rho<a\le\rho)$ and $0$ $(a>\rho)$.
\end{definition}

By Lemma~\ref{ia:lem:jets}(1), $\beta_v$ is a $\rho$-integral point with $\lambda(\beta_{v,\ge b})=d_b=\lambda(Y_{x,\ge b})$; so $\operatorname{law}(\beta_v)=\operatorname{law}(Y_x)$, $\|\beta_v\|=G$, and $\beta_x=Y_x$ for $x\in K\smallsetminus N'$ by Lemma~\ref{ia:lem:jets}(3).

\begin{lemma}\label{ia:lem:J}
Let $v\in K$, $-\rho<b\le\rho$ and $z$ an $R$-integral point.
\begin{enumerate}
\item $J_v(b,z)$ is unchanged if $R$ is replaced by $R+1$; so $J_v(b,z)$ and $\mathcal J_v(z)$ do not depend on $R$.
\item $J_v(b,0)=0$ and $|J_v(b,z)|\le R$.
\item $J_v(b,z)\le\Upsilon_z(\beta_{v,\ge b})$; hence $\mathcal J_v(z)\le\langle z,\beta_v\rangle\le G\|z\|$.
\item If for every $0\le i<2R$ and $y\in\beta_{v,\ge b}\cap z_{\ge R-i}$ there is $\mathsf c\in V^{2R}_v(b)\cap Z^R(z)$ with $\operatorname{pr}_i\mathsf c=0$ and $\mathsf c_i=y$, then $J_v(b,z)=\Upsilon_z(\beta_{v,\ge b})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $V^\ell=V^\ell_v(b)$. (1) The coordinates of $Z^{R+1}(z)$ are $z_{\ge R+1}=0$ at $j=0$, $z_{\ge R-(j-1)}$ at $1\le j\le2R$ and $z_{\ge-R}=W$ at $j=2R+1$. By Lemma~\ref{ia:lem:jets}(2), $V^{2R+2}\cap Z^{R+1}(z)=\operatorname{sh}_1\bigl(V^{2R+1}\cap\operatorname{pr}_{2R}^{-1}Z^R(z)\bigr)$, and $\operatorname{pr}_{2R}$ maps $V^{2R+1}$ onto $V^{2R}$ with kernel $\operatorname{sh}_{2R}V^1$ of length $d_b$.

By Lemma~\ref{rp:lem:linalg}(1),(2), $\lambda(V^{2R+2}\cap Z^{R+1}(z))=\lambda(V^{2R}\cap Z^R(z))+d_b$.

(2) $Z^R(0)=\operatorname{pr}_R^{-1}(0)$, so $V^{2R}\cap Z^R(0)=\operatorname{sh}_RV^R$ has length $Rd_b$. Also $0\le\lambda(V^{2R}\cap Z^R(z))\le2Rd_b$ and $d_b\le1$.

(3) Put $F_i=V^{2R}\cap Z^R(z)\cap\operatorname{pr}_i^{-1}(0)$ $(0\le i\le2R)$. The $i$-th coordinate maps $F_i$ to $W$ with kernel $F_{i+1}$, and by Lemma~\ref{ia:lem:jets}(2) its image lies in $\operatorname{pr}_1V^{2R-i}\cap z_{\ge R-i}=\beta_{v,\ge b}\cap z_{\ge R-i}$. By Lemma~\ref{rp:lem:linalg}(1),
\[
 \lambda\bigl(V^{2R}\cap Z^R(z)\bigr)=\sum_{i=0}^{2R-1}\lambda(\text{image of }F_i)\le\sum_{c=-R+1}^{R}\lambda(z_{\ge c}\cap\beta_{v,\ge b}),
\]
which is the first assertion by \eqref{rp:eq:Phiint}. Summing over $b$ and using \eqref{ia:eq:pair} with $y=\beta_v$ gives $\mathcal J_v(z)\le\langle z,\beta_v\rangle$, and Lemma~\ref{ia:lem:metric}(1) gives $\langle z,\beta_v\rangle\le\|z\|G$. (4) Under the hypothesis the images of the $F_i$ are $\beta_{v,\ge b}\cap z_{\ge R-i}$, so the inequality in (3) is an equality.
\end{proof}

\begin{lemma}\label{ia:lem:count}
Let $M\subseteq K$ be a node set, $z=(z_v)_{v\in M}$ $r$-integral points and $s\in K\smallsetminus(M\cup N')$. Then
\[
 \sum_{v\in M}\mathcal J_v(z_v)-\sum_{w\in N'}\mathcal J_w(q'_w)\le\bigl\langle I(M,z,r;s),Y_s\bigr\rangle-\|Y_s\|^2 .
\]
\end{lemma}

\begin{proof}
Put $\rho_M=|M|r$, $A^M_n=A_n(M,z,r)$, $I_M=I(M,z,r;s)$, fix $-\rho<b\le\rho$, $U=Y_{s,\ge b}$ and $n\ge2\rho+2\rho_M+2r$.

\emph{Counting.} As $z_{v,\ge r-j}=W$ for $j\ge2r$, $C^r_v(z_v)_n=(\operatorname{jet}^{2r}_v)^{-1}Z^r(z_v)$; so $A^M_n\cap B_b(n)=B_b(n)\cap\operatorname{Jet}^{-1}(Z)$ with $\operatorname{Jet}=(\operatorname{jet}^{2r}_v)_{v\in M}$ and $Z=\bigoplus_vZ^r(z_v)$. By Lemma~\ref{ia:lem:jets}(4), $\operatorname{Jet}B_b(n)=\bigoplus_vV^{2r}_v(b)$; by Lemma~\ref{rp:lem:linalg}(1), modularity and Lemma~\ref{c0:lem:lambda}(5),
\begin{equation}\label{ia:eq:count1}
 \lambda(A^M_n\cap B_b(n))=\lambda(B_b(n))-\lambda(\operatorname{Jet}B_b(n))+\lambda(\operatorname{Jet}B_b(n)\cap Z)=\lambda(B_b(n))-\rho_Md_b+\sum_{v\in M}J_v(b,z_v).
\end{equation}

\emph{Evaluation at $s$.} As $s\notin M$, $A^M_j\cap\operatorname{ev}_s^{-1}(0)=l_sA^M_{j-1}$ (Lemma~\ref{rp:lem:finint}(1)), and $B_b(j)\cap\operatorname{ev}_s^{-1}(0)=l_sB_b(j-1)$ (Lemma~\ref{ia:lem:B}(2)); as $l_s$ is injective, $(A^M_j\cap B_b(j))\cap\operatorname{ev}_s^{-1}(0)=l_s(A^M_{j-1}\cap B_b(j-1))$.

By Lemma~\ref{rp:lem:linalg}(1),(2), $\operatorname{ev}_s(A^M_j\cap B_b(j))\subseteq I_{M,\ge\rho_M-j}\cap U$ (Lemma~\ref{ia:lem:B}(3)), $I_{M,\ge c}=W$ for $c\le-\rho_M$ and \eqref{rp:eq:Phiint} for the $\rho_M$-integral point $I_M$,
\begin{equation}\label{ia:eq:count2}
 \lambda(A^M_n\cap B_b(n))=\sum_{j=0}^n\lambda\bigl(\operatorname{ev}_s(A^M_j\cap B_b(j))\bigr)\le\sum_{j=0}^n\lambda(I_{M,\ge\rho_M-j}\cap U)=(n+1-\rho_M)d_b+\Upsilon_{I_M}(U).
\end{equation}
For $(M,z)=(N',q')$, $I_M=Y_s$ and \eqref{ia:eq:count2} is an equality: for $j\le\tau_b$, $A_j\subseteq B_b(j)$ (Lemma~\ref{ia:lem:B}(1)) and $\operatorname{ev}_sA_j=Y_{s,\ge\rho-j}\subseteq U$; for $j>\tau_b$, $\operatorname{ev}_s(A_j\cap B_b(j))\supseteq\operatorname{ev}_s(\mathsf m^{j-\tau_b}A_{\tau_b})=U=Y_{s,\ge\rho-j}\cap U$ (Lemma~\ref{ia:lem:B}(1)).

By \eqref{ia:eq:count1} and \eqref{ia:eq:count2} for $(M,z)$ and for $(N',q')$,
\[
 \sum_{v\in M}J_v(b,z_v)\le(n+1)d_b-\lambda(B_b(n))+\Upsilon_{I_M}(U),\qquad \sum_{w\in N'}J_w(b,q'_w)=(n+1)d_b-\lambda(B_b(n))+\Upsilon_{Y_s}(U).
\]
Subtract, sum over $b$, subtract $\rho(\sum_v\bar z_v-\sum_w\bar q'_w)=\rho(\bar I_M-\bar Y_s)$ (Lemma~\ref{rp:lem:finint}(4)) and use \eqref{ia:eq:pair} with $y=Y_s$.
\end{proof}

\begin{lemma}\label{ia:lem:jlip}
For $v\in K$ and $R$-integral points $z,z'$, $|\mathcal J_v(z)-\mathcal J_v(z')|\le G\operatorname{dist}(z,z')$.
\end{lemma}

\begin{proof}
\emph{Direct sums.} For $\ell\ge1$ let $\mathcal M^{(\ell)}=(W^\ell,\mathcal D^{(\ell)},\ell^{-1}\operatorname{rel})$ with $\mathcal D^{(\ell)}(\iota)=\mathcal D(\iota\times\{0,\dots,\ell-1\})$, $(W^\ell)^\iota=W^{\iota\times\{0,\dots,\ell-1\}}$. A matrix $t$ over $K$ acts on $(W^\ell)^\iota$ as the matrix $t\otimes1$; so (C1)--(C7) hold, and $\lambda^{(\ell)}(W^\ell)=1$ by Lemma~\ref{c0:lem:lambda}(5): $\mathcal M^{(\ell)}$ is a filtered space over $K$.

For $R'$-integral points $x_0,\dots,x_{\ell-1}$ and $y_0,\dots,y_{\ell-1}$ of $\mathcal M$, the family $\bigoplus_jx_j$ with steps $\bigoplus_jx_{j,\ge a}$ is an $R'$-integral point of $\mathcal M^{(\ell)}$; by Lemma~\ref{c0:lem:lambda}(5) and uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{\oplus x_j,\oplus y_j}=\ell^{-1}\sum_j\nu_{x_j,y_j}$, so
\[
 \operatorname{dist}(\bigoplus_jx_j,\bigoplus_jy_j)^2=\ell^{-1}\sum_j\operatorname{dist}(x_j,y_j)^2.
\]

For $k\in\Z$ the shift $x[k]$, $x[k]_{\ge a}=x_{\ge a-k}$, is an $(R'+|k|)$-integral point, $\nu_{x[k],y[k]}$ is the image of $\nu_{x,y}$ under $(\theta,\theta')\mapsto(\theta+k,\theta'+k)$, and $\operatorname{dist}(x[k],y[k])=\operatorname{dist}(x,y)$.

\emph{Averaged pairings.} Let $\ell\ge4R$, $R'=\ell+2R$, $\zeta(z)=\bigoplus_{j=0}^{\ell-1}z[j-R]$; the $j$-th coordinate of $\zeta(z)_{\ge c}$ is $z_{\ge R+c-j}$, so $\zeta(z)_{\ge c}=W^\ell$ for $c\le-2R$, $\zeta(z)_{\ge c}=0$ for $c\ge\ell$, and $\operatorname{dist}(\zeta(z),\zeta(z'))=\operatorname{dist}(z,z')$.

Let $\mathbb V$ be the point of $\mathcal M^{(\ell)}$ with steps $W^\ell$ $(a\le-\rho)$, $V^\ell_v(\lceil a\rceil)$ $(-\rho<a\le\rho)$, $0$ $(a>\rho)$; by Lemma~\ref{ia:lem:jets}(1) it is $\rho$-integral with $\lambda^{(\ell)}(\mathbb V_{\ge b})=d_b$, so $\|\mathbb V\|=G$. Put $D_\ell(z)=\langle\zeta(z),\mathbb V\rangle-\langle\zeta(0),\mathbb V\rangle$. By Lemma~\ref{ia:lem:metric}(5),
\[
 |D_\ell(z)-D_\ell(z')|=|\langle\mathbb V,\zeta(z)\rangle-\langle\mathbb V,\zeta(z')\rangle|\le G\operatorname{dist}(z,z').
\]
It remains to show $D_\ell(z)\to\mathcal J_v(z)$ as $\ell\to\infty$. By \eqref{ia:eq:pair} with $y=\mathbb V$ and \eqref{rp:eq:Phiint} for the $R'$-integral points $\zeta(z),\zeta(0)$,
\[
\begin{gathered}
 D_\ell(z)=\sum_{b=-\rho+1}^{\rho}\sum_{c=-R'+1}^{R'}\Delta_{b,c}-\rho\sum_{c=-R'+1}^{R'}\bigl(\lambda^{(\ell)}(\zeta(z)_{\ge c})-\lambda^{(\ell)}(\zeta(0)_{\ge c})\bigr),\\
 \Delta_{b,c}=\lambda^{(\ell)}\bigl(\mathbb V_{\ge b}\cap\zeta(z)_{\ge c}\bigr)-\lambda^{(\ell)}\bigl(\mathbb V_{\ge b}\cap\zeta(0)_{\ge c}\bigr).
\end{gathered}
\]
The last sum is $\ell^{-1}\sum_j\sum_c(\lambda(z_{\ge R+c-j})-\lambda(0_{\ge R+c-j}))=\bar z$ by \eqref{rp:eq:Phiint} with $S'=W$. $\Delta_{b,c}=0$ for $c\le-2R$ and $c\ge\ell$. For $0\le c\le\ell-2R$, the coordinates $j<c$ of $\zeta(z)_{\ge c}$ are $0$, those with $j\ge c+2R$ are $W$, and those with $c\le j<c+2R$ form $Z^R(z)$, i.e.\ $\zeta(z)_{\ge c}=\operatorname{sh}_c\bigl(\operatorname{pr}_{2R}^{-1}Z^R(z)\bigr)$ with $\operatorname{pr}_{2R}$ on $W^{\ell-c}$.

By Lemma~\ref{ia:lem:jets}(2),
\[
 \mathbb V_{\ge b}\cap\operatorname{pr}_c^{-1}(0)=V^\ell_v(b)\cap\operatorname{pr}_c^{-1}(0)=\operatorname{sh}_cV^{\ell-c}_v(b),
\]
and $\operatorname{pr}_{2R}$ maps $V^{\ell-c}_v(b)$ onto $V^{2R}_v(b)$ with kernel $\operatorname{sh}_{2R}V^{\ell-c-2R}_v(b)$, of length $(\ell-c-2R)d_b$ (Lemma~\ref{ia:lem:jets}(1)); with Lemma~\ref{rp:lem:linalg}(1),(2) for $\operatorname{pr}_{2R}$ restricted to $V^{\ell-c}_v(b)\cap\operatorname{pr}_{2R}^{-1}Z^R(z)$, as in the proof of Lemma~\ref{ia:lem:J}(1) (there $c=1$, $\ell=2R+2$),
\[
\begin{gathered}
 \mathbb V_{\ge b}\cap\zeta(z)_{\ge c}=\operatorname{sh}_c\bigl(V^{\ell-c}_v(b)\cap\operatorname{pr}_{2R}^{-1}Z^R(z)\bigr),\\
 \ell\lambda^{(\ell)}\bigl(\mathbb V_{\ge b}\cap\zeta(z)_{\ge c}\bigr)=\lambda\bigl(V^{2R}_v(b)\cap Z^R(z)\bigr)+(\ell-c-2R)d_b,
\end{gathered}
\]
and the same for $0$; by Lemma~\ref{ia:lem:J}(2), $\Delta_{b,c}=\ell^{-1}J_v(b,z)$. For the other $4R-2$ values of $c$, the two steps differ in at most $2R$ coordinates, in each of which one of them is $0$ or $W$; by Lemma~\ref{lem:symdist}, $|\Delta_{b,c}|\le\ell^{-1}\cdot2R$. With $|J_v(b,z)|\le R$,
\[
 |D_\ell(z)-\mathcal J_v(z)|\le\frac{2\rho\,\bigl((2R-1)R+(4R-2)2R\bigr)}\ell\longrightarrow0 .\qedhere
\]
\end{proof}

\begin{lemma}[Taylor coefficients outside the nodes]\label{ia:lem:taylor}
Let $v\in K\smallsetminus N'$.
\begin{enumerate}
\item $c^v_i(f)\in Y_{v,\ge\rho-n-i\kappa}$ for $f\in A_n$ and $i\ge0$.
\item Let $\xi>0$, $\xi\ge\kappa$, $R\in\N$ with $\xi(R-1)\ge\rho$, and $Z_{\ge a}=Y_{v,\ge\xi\lceil a\rceil}$ $(a\in\R)$. Then $Z$ is an $R$-integral point, and
\[
 \mathcal J_v(Z)=\langle Z,Y_v\rangle\ge\frac{G^2}\xi-G,\qquad \operatorname{dist}(Z,\xi^{-1}\cdot Y_v)\le1 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $w_0\in N'$ and define $K$-linear maps $D_i:S_n\to S_{n-i}$ by $g(X+w_0T,Y+T)=\sum_{i=0}^nT^iD_ig$ in $K[X,Y,T]$, acting on $P_n$ coefficientwise. For $w\in K$, $l_w(X+w_0T,Y+T)=l_w+(w_0-w)T$ and $\mathsf m\mapsto\mathsf m+T$; expanding $(l_w+(w_0-w)T)^j(\mathsf m+T)^{n-j}$, and putting $X=v$, $Y=1$ (so $l_v\mapsto(w_0-v)T$),
\begin{equation}\label{ia:eq:Di}
 c^w_k(D_if)=\sum_{\alpha=0}^i\tbinom{k+\alpha}\alpha\tbinom{n-k-\alpha}{i-\alpha}(w_0-w)^\alpha c^w_{k+\alpha}(f),\quad \operatorname{ev}_v(D_if)=\sum_{j=0}^i\tbinom{n-j}{i-j}(w_0-v)^jc^v_j(f).
\end{equation}
Let
\[
 f\in A_n,\qquad \pi_0=\pi/l_{w_0}\in S_{\kappa+1},\qquad g=\pi_0^iD_if\in P_{n+i\kappa}.
\]
At $w_0$ only $\alpha=0$ contributes, so
\[
 c^{w_0}_k(D_if)\in Kc^{w_0}_k(f)\subseteq q'_{w_0,\ge r-k},
\]
and $g\in C^r_{w_0}(q'_{w_0})$ by Lemma~\ref{rp:lem:units}. For $w\in N'\smallsetminus\{w_0\}$, \eqref{ia:eq:Di} gives $c^w_k(D_if)\in q'_{w,\ge r-k-i}$ for all $k$; with $\pi_0^i=l_w^iu$, $u=\sum_{i'}u_{i'}l_w^{i'}\mathsf m^{i\kappa-i'}$, \eqref{rp:eq:taylor} and \eqref{ia:eq:shift} give $c^w_k(g)=\sum_{i'}u_{i'}c^w_{k-i-i'}(D_if)\in q'_{w,\ge r-k}$.

So $g\in A_{n+i\kappa}$ and $\pi_0(v,1)^i\operatorname{ev}_v(D_if)=\operatorname{ev}_vg\in\operatorname{ev}_vA_{n+i\kappa}=Y_{v,\ge\rho-n-i\kappa}$, with $\pi_0(v,1)\ne0$. As $w_0\ne v$, $\kappa\ge0$ and $Y_v$ is decreasing, \eqref{ia:eq:Di} and induction on $i$ give (1): for $i>n$, $c^v_i(f)=0$; for $i\le n$, the term $j=i$ of \eqref{ia:eq:Di} has coefficient $(w_0-v)^i\ne0$, so
\[
 c^v_i(f)=(w_0-v)^{-i}\Bigl(\operatorname{ev}_v(D_if)-\sum_{j<i}\tbinom{n-j}{i-j}(w_0-v)^jc^v_j(f)\Bigr)\in Y_{v,\ge\rho-n-i\kappa},
\]
as $\operatorname{ev}_v(D_if)\in Y_{v,\ge\rho-n-i\kappa}$ and, by the induction hypothesis, $c^v_j(f)\in Y_{v,\ge\rho-n-j\kappa}\subseteq Y_{v,\ge\rho-n-i\kappa}$ $(j<i)$; for $i=0$ the sum is empty.

(2) $Z_{\ge a}=Z_{\ge\lceil a\rceil}$, $Z$ is decreasing, $Z_{\ge-R}=W$ as $\xi R\ge\rho$, and $Z_{\ge R+1}=0$ as $\xi(R+1)>\rho$; so $Z$ is an $R$-integral point. For real $a,c$, $\lfloor\theta/\xi\rfloor\ge c\iff\theta\ge\xi\lceil c\rceil$, so $\lambda(Y_{v,\ge a}\cap Z_{\ge c})=\operatorname{law}(Y_v)(\{\theta\ge a,\ \lfloor\theta/\xi\rfloor\ge c\})$; by uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{Y_v,Z}$ is the image of $\operatorname{law}(Y_v)$ under $\theta\mapsto(\theta,\lfloor\theta/\xi\rfloor)$, and $\nu_{\xi^{-1}\cdot Y_v,Z}$ its image under $\theta\mapsto(\theta/\xi,\lfloor\theta/\xi\rfloor)$.

By Lemma~\ref{rp:lem:metric}(4),(5), $\theta\lfloor\theta/\xi\rfloor\ge\theta^2/\xi-|\theta|$ and $\|Y_v\|=G$,
\[
 \langle Z,Y_v\rangle=\int\theta\lfloor\theta/\xi\rfloor\,d\operatorname{law}(Y_v)\ge\frac{G^2}\xi-G,\qquad \operatorname{dist}(Z,\xi^{-1}\cdot Y_v)^2=\int\bigl(\theta/\xi-\lfloor\theta/\xi\rfloor\bigr)^2d\operatorname{law}(Y_v)\le1 .
\]
For the identity we verify the hypothesis of Lemma~\ref{ia:lem:J}(4), with $\beta_v=Y_v$. Let
\[
 \begin{gathered}
 -\rho<b\le\rho,\qquad 0\le i<2R,\qquad c=R-i,\qquad y\in Y_{v,\ge b}\cap Z_{\ge c}=Y_{v,\ge a'},\\
 a'=\max(b,\lceil\xi c\rceil).
 \end{gathered}
\]
If $a'>\rho$, then $y=0$ and $\mathsf c=0$ works. Otherwise $y=\operatorname{ev}_vg$ with $g\in A_{\rho-a'}\subseteq B_{a'}(\rho-a')\subseteq B_b(\rho-a')$ (Lemma~\ref{ia:lem:B}(1)).

For $k$ large, $f=l_v^i\mathsf m^kg\in B_b(\rho-a'+i+k)$ and $\mathsf c=\operatorname{jet}^{2R}_vf\in V^{2R}_v(b)$ has $\mathsf c_j=0$ $(j<i)$ and $\mathsf c_{i+j}=c^v_j(g)$ $(j\ge0)$ by \eqref{ia:eq:shift}; so $\mathsf c_i=y$, and by (1) and $a'-j\kappa\ge\xi c-j\xi$,
\[
 \mathsf c_{i+j}\in Y_{v,\ge a'-j\kappa}\subseteq Y_{v,\ge\xi(c-j)}=Z_{\ge R-(i+j)},
\]
i.e.\ $\mathsf c\in Z^R(Z)$. Lemma~\ref{ia:lem:J}(4) and \eqref{ia:eq:pair} give $\mathcal J_v(Z)=\sum_b\Upsilon_Z(Y_{v,\ge b})-\rho\bar Z=\langle Z,Y_v\rangle$.
\end{proof}

\begin{proposition}[Two node sets, finite form]\label{ia:prop:finite}
Let $N\subseteq K\smallsetminus N'$ be a node set, $\xi>0$ with $\xi\ge\kappa$, $s\in K\smallsetminus(N\cup N')$ and $a=(a_v)_{v\in N}$ $r$-integral points. With $G=\|Y_s\|$,
\[
 \sum_{v\in N}\Bigl(\frac{G^2}\xi-G\operatorname{dist}\bigl(a_v,\xi^{-1}\cdot Y_v\bigr)-2G\Bigr)-G\Bigl(\sum_{w\in N'}\|q'_w\|-G\Bigr)\le\bigl\langle I(N,a,r;s),Y_s\bigr\rangle .
\]
\end{proposition}

\begin{proof}
Choose $R\ge r$ with $\xi(R-1)\ge\rho$ and, for $v\in N$, $Z_v$ as in Lemma~\ref{ia:lem:taylor}(2); $a_v$ and $Z_v$ are $R$-integral. By Lemmas~\ref{ia:lem:jlip} and~\ref{ia:lem:taylor}(2),
\[
 \mathcal J_v(a_v)\ge\mathcal J_v(Z_v)-G\operatorname{dist}(a_v,Z_v)\ge\frac{G^2}\xi-G-G\bigl(\operatorname{dist}(a_v,\xi^{-1}\cdot Y_v)+1\bigr).
\]
By Lemma~\ref{ia:lem:J}(3), $\mathcal J_w(q'_w)\le G\|q'_w\|$. Insert both in Lemma~\ref{ia:lem:count} with $(M,z)=(N,a)$.
\end{proof}

\begin{proposition}[Two node sets]\label{ia:inp:twosets}
Let $\mathfrak W$ be a filtered space over $K$ (for instance $\mathfrak W'_P$ or $\mathfrak W_P$), $N,N'\subseteq\F_p$ disjoint node sets with $|N'|\ge3$, $\xi\ge|N'|-2$, $s\in\F_p\smallsetminus(N\cup N')$, and points $a_v$ $(v\in N)$, $q'_w$ $(w\in N')$ of $\mathcal P(\mathfrak W)$. Put $Y_x=\mathcal I(N',q';x)$ $(x\notin N')$ and $G=\|Y_s\|$. Then
\[
 \sum_{v\in N}\Bigl(\frac{G^2}\xi-G\,\operatorname{dist}\bigl(a_v,\xi^{-1}\cdot Y_v\bigr)\Bigr)-G\Bigl(\sum_{w\in N'}\|q'_w\|-G\Bigr)\le\bigl\langle\mathcal I(N,a;s),Y_s\bigr\rangle .
\]
\end{proposition}

\begin{proof}
For $D\ge1$ put $r_D=Dp^D$, $a^D_v=p^D\cdot a_v^{[D]}$, $q^D_w=p^D\cdot q'^{[D]}_w$ ($r_D$-integral), $Y^D_x=I(N',q^D,r_D;x)$ for $x\in\F_p\smallsetminus N'$ and $I^D=I(N,a^D,r_D;s)$. As $\operatorname{Fr}$ fixes $\F_p$, Definition~\ref{rp:def:interp} and Proposition~\ref{rp:prop:interp} give $p^{-D}\cdot I^D\to\mathcal I(N,a;s)$ and $p^{-D}\cdot Y^D_x\to Y_x$ $(x\in N\cup\{s\})$, and $a_v^{[D]}\to a_v$, $q'^{[D]}_w\to q'_w$ by \eqref{rp:eq:roundf}.

Proposition~\ref{ia:prop:finite} applies to $\mathfrak d'=(N',q^D,r_D)$, $N$, $a^D$, $s$ and $\xi\ge1$. Multiply it by $p^{-2D}$; by ($\Phi$1) and Lemma~\ref{rp:lem:inner}(1) ($\langle\vartheta\cdot x,\vartheta\cdot y\rangle=\vartheta^2\langle x,y\rangle$, $\vartheta\cdot(\xi^{-1}\cdot y)=\xi^{-1}\cdot(\vartheta\cdot y)$), with $G_D=\|p^{-D}\cdot Y^D_s\|$,
\[
 \sum_{v\in N}\Bigl(\frac{G_D^2}\xi-G_D\operatorname{dist}\bigl(a^{[D]}_v,\xi^{-1}\cdot(p^{-D}\cdot Y^D_v)\bigr)-\frac{2G_D}{p^D}\Bigr)-G_D\Bigl(\sum_{w\in N'}\|q'^{[D]}_w\|-G_D\Bigr)\le\bigl\langle p^{-D}\cdot I^D,p^{-D}\cdot Y^D_s\bigr\rangle .
\]
As $D\to\infty$, $G_D\to G$, and every term converges to the corresponding term of the assertion, since $\operatorname{dist}$, $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$ are continuous and $y\mapsto\xi^{-1}\cdot y$ is $\xi^{-1}$-Lipschitz by ($\Phi$1).
\end{proof}

\begin{lemma}[Further properties of interval structures]\label{ia:inp:fields}
The interval structures $T_{P,l}$ of Proposition~\ref{iv:inp:prime} satisfy, for $(E_1,E_2)$ jointly uniform modulo $P^n$, $\sigma\in\Z$, $0\le i,i'\le n$ and $0\le j<n$, with $q_\sigma$ as in \eqref{ia:eq:notation}:
\begin{enumerate}
\item[(T4)] $\langle G_i(E_1+\sigma E_2),G_{i'}(E_2)\rangle=0$;
\item[(T5)] $\langle q_\sigma,q_0\boxplus q_{-1}\rangle=2\nu^2-c_l^2h$ and $\operatorname{dist}(q_0\boxplus q_{-1},2\cdot q_\sigma)^2=2c_l^2h$.
\end{enumerate}
\end{lemma}

\begin{proof}This is (IP4) of Proposition~\ref{iv:inp:prime}, with $\nu^2=(2j+1)c_l^2h$ as in \eqref{ia:eq:notation}.\end{proof}

In \cite{AAC}, (T4) is the independence of the ladder points, and (T5) follows from the order relations $G_j\le G_{j+1}$ of the ladder of (IP1) and the invariance of $G_{j+1}\boxplus G_j$ under all invertible changes of the pair $(E_1,E_2)$ \cite[\S``Interpolation with two full weights and half weights'']{abcQ}.

\begin{lemma}[Means and the image in $\mathfrak F_P$]\label{ia:lem:fields}
\begin{enumerate}
\item $G_i(E)$ has mean $0$ for $E\in\mathfrak E_P$ and $0\le i\le n$.
\item[(T6)] $\varphi_{P*}\mathcal I(N,u;s)=\mathcal I(N,(\varphi_{P*}u_v)_v;s)$ for node sets $N\subseteq\F_p$, points $u_v$ of $\mathcal P(\mathfrak W'_P)$ and $s\in\mathbb P^1(K)\smallsetminus N$.
\end{enumerate}
\end{lemma}

\begin{proof}
$\varphi_P$ is monotone on the lattices and preserves $\lambda$, so $\varphi_{P*}$ preserves laws and commutes with $\vartheta\cdot$ (Lemma~\ref{rp:lem:monotone}), and it is an isometry (Lemma~\ref{rp:lem:inner}(6)).

(1) $G_0(E)=0$ by (T1). For $1\le i\le n$, by (IP2) and (C2), $\varphi_{P*}G_i(E)=G_{P,l,i}(E)=\operatorname{comb}_P(E,\delta_{(\ast,l,i-1)})$ has mean $0$, and $\operatorname{law}(G_i(E))=\operatorname{law}(\varphi_{P*}G_i(E))$.

(T6) Let $\mathfrak d=(N,z,r)$ be an interpolation datum in $\mathfrak W'_P$ and $\varphi_*\mathfrak d=(N,(\varphi_{P*}z_v)_v,r)$; the $\varphi_{P*}z_v$ are $r$-integral, as $\varphi_P(W)=W$ and $\varphi_P(0)=0$. Since $c^v_j:P_n\to W$ and $\operatorname{ev}_s$ are matrices and $\varphi_P$ commutes with finite intersections, preimages and images under matrices (Definition~\ref{c0:def:filtered}(3)),
\[
 \varphi_P\bigl(A_n(\mathfrak d)\bigr)=\varphi_P\Bigl(\bigcap_{v\in N}\bigcap_{j\le n}(c^v_j)^{-1}z_{v,\ge r-j}\Bigr)=A_n(\varphi_*\mathfrak d),\qquad \varphi_{P*}I(\mathfrak d;s)=I(\varphi_*\mathfrak d;s).
\]
The steps of $\varrho_r(y)$ are $W$, $y_{\ge\lceil a\rceil}$ or $0$, so $\varphi_{P*}(u^{[D]})=(\varphi_{P*}u)^{[D]}$. Apply $\varphi_{P*}$ to the sequence of Definition~\ref{rp:def:interp}: its terms go to the terms of the sequence for $(\varphi_{P*}u_v)_v$, and $\varphi_{P*}$ is continuous.
\end{proof}

\emph{Regular families.} Let $\mathfrak W$ be $\mathfrak W'_P$ or $\mathfrak W_P$ and $\nu'>0$. A family $(x_\sigma)_{\sigma\in\Z}$ of points of $\mathcal P(\mathfrak W)$ is \emph{$\nu'$-regular} if, for all $\sigma\in\Z$, $\|x_\sigma\|=\nu'$ and for all integers $c_1,\dots,c_m$ with $\bar c_1,\dots,\bar c_m,\bar\sigma$ pairwise distinct, $g=\mathcal I(\{\bar c_i\},(x_{c_i})_i;\bar\sigma)$ satisfies
\begin{equation}\label{ia:eq:regular}
 (m\nu')^2-2mA\le\|g\|^2,\qquad \operatorname{dist}(g,m\cdot x_\sigma)\le\frac{3l}t .
\end{equation}

\begin{lemma}[The family $q_\sigma$]\label{ia:lem:family}
$(q_\sigma)_\sigma$ is $\nu$-regular in $\mathcal P(\mathfrak W'_P)$, and $(\varphi_{P*}q_\sigma)_\sigma$ is $\nu$-regular in $\mathfrak F_P$.
\end{lemma}

\begin{proof}
\emph{Norm.} Put $X=E_1+\sigma E_2$; $X\in\mathfrak E_P$, as $(E_1,E_2)$ is jointly uniform modulo $P^n$. By Lemma~\ref{rp:lem:inner}(1),(3), (T4) of Lemma~\ref{ia:inp:fields} and (T1),
\[
 \|q_\sigma\|^2=c_l^2\bigl(\|G_{j+1}(X)\|^2+\|G_j(E_2)\|^2+2\langle G_{j+1}(X),G_j(E_2)\rangle\bigr)=c_l^2\bigl((j+1)h+jh\bigr)=\nu^2 .
\]

\emph{Interpolation.} Let $c_1,\dots,c_m$ be as in the definition. By Lemma~\ref{ia:lem:consts}, $m\ge l\ge3$ and $e^h\le e^{t^{-2}}\le\frac32\le\frac m2$, so (T3) applies with $k=m$, the nodes $c_i$, $s=\sigma$ and $\alpha=1$: as $x_i=q_{c_i}$ and $\|q_{c_i}\|=\nu$,
\[
 (m\nu)^2-\|g\|^2\le2mA,\qquad \operatorname{dist}\Bigl(\frac1{mc_l}\cdot g,\ M_{j,1-1/m}(X)\boxplus M_{j,1/m}(E_2)\Bigr)\le\frac{\eta_0\sqrt{2h}}m .
\]
By (T2) with $\alpha=0$, $\operatorname{dist}(G_j,G_{j+1})=\sqrt h$ at every argument, and with $\alpha=1-\frac1m$,
\[
 \operatorname{dist}\bigl(M_{j,1-1/m}(X),G_{j+1}(X)\bigr)=\frac{\sqrt h}m .
\]
By Lemma~\ref{rp:lem:inner}(2),(5),
\[
 \begin{gathered}
 G_j(E_2)=(1-\frac1m)\cdot G_j(E_2)\boxplus\frac1m\cdot G_j(E_2),\\
 \operatorname{dist}(M_{j,1/m}(E_2),G_j(E_2))\le\frac1m\sqrt h.
 \end{gathered}
\]
By ($\Phi$1), ($\Phi$2), $\frac1{c_l}\cdot q_\sigma=G_{j+1}(X)\boxplus G_j(E_2)$ and $\sqrt h\le t^{-1}$,
\[
 \operatorname{dist}(g,m\cdot q_\sigma)=mc_l\operatorname{dist}\Bigl(\frac1{mc_l}\cdot g,\frac1{c_l}\cdot q_\sigma\Bigr)\le c_l\bigl(\eta_0\sqrt2+2\bigr)\sqrt h\le\frac{3l}t .
\]
\emph{The image in $\mathfrak F_P$.} $\varphi_{P*}$ is an isometry with $\varphi_{P*}0=0$ preserving laws (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:monotone}), and commutes with $\vartheta\cdot$ and with $\mathcal I$ (Lemma~\ref{ia:lem:fields}, (T6)). So norms and \eqref{ia:eq:regular} carry over.
\end{proof}

\begin{lemma}[A test point]\label{ia:lem:test}
Let $\mathfrak W$ be $\mathfrak W'_P$ or $\mathfrak W_P$, $\nu'\ge2$, $(x_\sigma)_\sigma$ a $\nu'$-regular family in $\mathcal P(\mathfrak W)$ and $\sigma\in\Z$ with $\bar\sigma\notin\bar{\mathcal N}$. There are points $\gamma_y$ $(y\in\mathcal N\cup\{\sigma\})$ and $\mu\ge0$ with $\|\gamma_y\|=\mu$, $\operatorname{dist}(\gamma_y,x_y)\le\frac3t$, $|\mu-\nu'|\le\frac3t$, such that for all points $a_v$ $(v\in\mathcal N)$
\begin{equation}\label{ia:eq:test}
 \mu\Bigl(\sum_{v\in\mathcal N}\bigl(\mu-\operatorname{dist}(a_v,\gamma_v)\bigr)-\frac A{\nu'-1}\Bigr)\le\bigl\langle\mathcal I(\mathcal N,a;\sigma),\gamma_\sigma\bigr\rangle .
\end{equation}
\end{lemma}

\begin{proof}
As $p>m+k_\ast+3$, there are integers $c_1,\dots,c_m$ whose residues are distinct and not in $\bar{\mathcal N}\cup\{\bar\sigma\}$. Put $N'=\{\bar c_i\}$, $Y_y=\mathcal I(N',(x_{c_i})_i;\bar y)$, $\gamma_y=\frac1m\cdot Y_y$ $(y\in\mathcal N\cup\{\sigma\})$, $G=\|Y_\sigma\|$ and $\mu=G/m$. By Lemma~\ref{ia:lem:law}, $\|\gamma_y\|=\mu$. By \eqref{ia:eq:regular} and ($\Phi$1), $\operatorname{dist}(\gamma_y,x_y)\le\frac{3l}{tm}\le\frac3t$, so $|\mu-\nu'|\le\frac3t\le1$.

By Lemma~\ref{ia:lem:law}, $G\le m\nu'$, and by \eqref{ia:eq:regular}, $(m\nu'-G)(m\nu'+G)\le2mA$; with $m\nu'+G\ge m(2\nu'-1)\ge2m(\nu'-1)>0$,
\[
 0\le m\nu'-G\le\frac A{\nu'-1}.
\]
Proposition~\ref{ia:inp:twosets} with $N=\bar{\mathcal N}$, $N'$, $\xi=m\ge|N'|-2$, $s=\bar\sigma$, $q'_{\bar c_i}=x_{c_i}$ and $\sum_i\|x_{c_i}\|=m\nu'$ gives, after division by $m$ and with $G^2/m=G\mu$,
\[
 \frac Gm\Bigl(\sum_{v\in\mathcal N}\bigl(\mu-\operatorname{dist}(a_v,\gamma_v)\bigr)-(m\nu'-G)\Bigr)\le\frac1m\bigl\langle\mathcal I(\mathcal N,a;\sigma),Y_\sigma\bigr\rangle=\bigl\langle\mathcal I(\mathcal N,a;\sigma),\gamma_\sigma\bigr\rangle
\]
(Lemma~\ref{rp:lem:inner}(1)). With $G/m=\mu\ge0$ and $m\nu'-G\le A/(\nu'-1)$ this is \eqref{ia:eq:test}.
\end{proof}

For $\nu',e,r'\ge0$ put
\begin{equation}\label{ia:eq:Xi}
 \Xi(\nu',e,r')=\frac A{\nu'-1}+4e+\frac{k_\ast e^2}{\nu'}+r'(k_\ast+2).
\end{equation}

\begin{lemma}[Stability of the norm deficit]\label{ia:lem:stable}
Let $\mathfrak W$ be $\mathfrak W'_P$ or $\mathfrak W_P$, $\nu'\ge10$, $(x_\sigma)_\sigma$ a $\nu'$-regular family in $\mathcal P(\mathfrak W)$, $\sigma\in\Z$ with $\bar\sigma\notin\bar{\mathcal N}$, $1\le e\le\nu'/5$, $r,r_0\ge0$, and points $y_v,a_v$ $(v\in\mathcal N)$ with
\[
 \|y_v\|=r,\qquad \operatorname{dist}(y_v,x_v)\le e-1,\qquad \operatorname{dist}(a_v,\omega_v\cdot y_v)\le r_0 .
\]
Then
\[
 \sum_{v\in\mathcal N}\|a_v\|-\bigl\|\mathcal I(\mathcal N,a;\sigma)\bigr\|\le\Xi(\nu',e,2r_0).
\]
\end{lemma}

\begin{proof}
Let $\gamma_y,\mu$ be as in Lemma~\ref{ia:lem:test}; $\mu\ge\nu'-\frac3t>0$. By \eqref{ia:eq:test} and Lemma~\ref{ia:lem:metric}(1), $\mu(S-\frac A{\nu'-1})\le\mu\|\mathcal I(\mathcal N,a;\sigma)\|$, $S=\sum_v(\mu-\operatorname{dist}(a_v,\gamma_v))$, so
\[
 \sum_v\|a_v\|-\|\mathcal I(\mathcal N,a;\sigma)\|\le\frac A{\nu'-1}+\sum_v\bigl(\|a_v\|-\mu+\operatorname{dist}(a_v,\gamma_v)\bigr).
\]
For every $v$, $\operatorname{dist}(y_v,\gamma_v)\le e-1+\frac3t\le e$ and $r\le\|x_v\|+e-1=\nu'+e-1\le\mu+e$.

\emph{$\omega_v=1$.} $\|a_v\|\le r+r_0$ and $\operatorname{dist}(a_v,\gamma_v)\le r_0+e$, so the summand is at most $r+2r_0+e-\mu\le2e+2r_0$.

\emph{$\omega_v=\frac12$.} As $\frac{\nu'}2+e\le\frac{7\nu'}{10}\le\nu'-1\le\mu=\|\gamma_v\|$, Lemma~\ref{ia:lem:metric}(2) with $x=\gamma_v$, $y=y_v$, $c=\nu'$ gives $\operatorname{dist}(\frac12\cdot y_v,\gamma_v)\le\mu-\frac r2+\frac{e^2}{\nu'}$. With $\|a_v\|\le\frac r2+r_0$ and $\operatorname{dist}(a_v,\gamma_v)\le r_0+\operatorname{dist}(\frac12\cdot y_v,\gamma_v)$, the summand is at most $2r_0+\frac{e^2}{\nu'}$.

Summing over the two full and $k_\ast$ half weights gives
\[
 \frac A{\nu'-1}+2(2e+2r_0)+k_\ast(\frac{e^2}{\nu'}+2r_0)=\Xi(\nu',e,2r_0).
\]
\end{proof}

\begin{lemma}[Interpolation of the weighted values]\label{ia:lem:ideal}
For $\sigma\in\Z$ with $\bar\sigma\notin\bar{\mathcal N}$,
\[
 \operatorname{dist}\Bigl(\frac1{T_\ast}\cdot\mathcal I\bigl(\mathcal N,(\omega_v\cdot q_v)_v;\sigma\bigr),\ q_\sigma\Bigr)\le3c_l\,(u+t^{-8}),
\]
and the same holds for $\varphi_{P*}q$ in place of $q$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ia:lem:fields} (T6), Lemma~\ref{rp:lem:inner}(6) and ($\Phi$1), the second assertion follows from the first. Put $a_v=\omega_v\cdot q_v$, $\mathsf h=\mathcal I(\mathcal N,a;\sigma)$ and $V=q_0\boxplus q_{-1}=a_0\boxplus a_{-1}$. By Lemma~\ref{ia:lem:consts}, $\nu\ge c_l/(\sqrt2t)\ge10$. Let $\gamma_y,\mu$ be as in Lemma~\ref{ia:lem:test} for $(q_\sigma)$ (Lemma~\ref{ia:lem:family}).

\emph{Step 1: $\langle\mathsf h,q_\sigma\rangle\ge T_\ast\nu^2-A-c_l^2t^{-4}$.} For $\omega_v=1$, $\mu-\operatorname{dist}(a_v,\gamma_v)\ge\nu-\frac6t$. For $\omega_v=\frac12$, Lemma~\ref{ia:lem:metric}(2) with $x=\gamma_v$, $y=q_v$, $e=\frac3t$, $c=\nu$ (applicable, as $\frac\nu2+\frac3t\le\nu-\frac3t\le\mu$) gives
\[
 \mu-\operatorname{dist}(a_v,\gamma_v)\ge\frac\nu2-\frac9{t^2\nu}\ge\frac\nu2-\frac6t.
\]

So
\[
 S=\sum_v(\mu-\operatorname{dist}(a_v,\gamma_v))\ge T_\ast\nu-\frac{6(k_\ast+2)}t,
\]
and \eqref{ia:eq:test} with $\nu-\frac3t\le\mu\le\nu+\frac3t$ gives
\[
 \langle\mathsf h,\gamma_\sigma\rangle\ge T_\ast\nu^2-\frac{3T_\ast\nu}t-\frac{6(\nu+1)(k_\ast+2)}t-\frac{(\nu+1)A}{\nu-1}
 =T_\ast\nu^2-A-\frac{3T_\ast\nu}t-\frac{6(\nu+1)(k_\ast+2)}t-\frac{2A}{\nu-1}.
\]
By ($\Phi$2) and Lemma~\ref{ia:lem:metric}(4) with $r=\frac\nu2$, $\|V\|\le2\nu$ and $\operatorname{dist}(\mathsf h,V)\le W_\ast\nu$, so $\|\mathsf h\|\le T_\ast\nu$. By Lemma~\ref{ia:lem:metric}(1), $\langle\mathsf h,q_\sigma\rangle\ge\langle\mathsf h,\gamma_\sigma\rangle-\frac3t(T_\ast\nu+2\nu+1)$.

By Lemma~\ref{ia:lem:consts}: $T_\ast\le2t^7$, $k_\ast+2\le3t^7$, $\nu+1\le2c_l$, $T_\ast\nu+2\nu+1\le3t^7c_l$ and $\nu-1\ge c_l/(3t)$, $A\le2c_l^2t^{-2}$; so the four error terms are at most $(6+36+1+9)t^6c_l\le c_l^2t^{-4}$, as $c_l\ge\frac12t^{20}$.

\emph{Step 2.} By Lemma~\ref{ia:lem:metric}(3) with $w=W_\ast$, Step~1, (T5) of Lemma~\ref{ia:inp:fields} and $T_\ast=2+W_\ast$,
\[
\begin{aligned}
 \operatorname{dist}(\mathsf h,W_\ast\cdot q_\sigma\boxplus V)^2&\le W_\ast^2\nu^2-2W_\ast\bigl(T_\ast\nu^2-A-c_l^2t^{-4}\bigr)+W_\ast^2\nu^2+2W_\ast(2\nu^2-c_l^2h)\\
 &=2W_\ast\bigl(A-c_l^2h+c_l^2t^{-4}\bigr)\le4W_\ast c_l^2t^{-4}.
\end{aligned}
\]
By Lemma~\ref{rp:lem:inner}(2), $T_\ast\cdot q_\sigma=W_\ast\cdot q_\sigma\boxplus2\cdot q_\sigma$; by ($\Phi$2), (T5) and $h\le t^{-2}$,
\[
 \operatorname{dist}(\mathsf h,T_\ast\cdot q_\sigma)\le\operatorname{dist}(\mathsf h,W_\ast\cdot q_\sigma\boxplus V)+\operatorname{dist}(V,2\cdot q_\sigma)\le2\sqrt{W_\ast}\,c_lt^{-2}+\sqrt2\,c_lt^{-1}.
\]
By ($\Phi$1) and $T_\ast\ge W_\ast\ge\frac12t^7$,
\[
 \operatorname{dist}\Bigl(\frac1{T_\ast}\cdot\mathsf h,q_\sigma\Bigr)=\frac{\operatorname{dist}(\mathsf h,T_\ast\cdot q_\sigma)}{T_\ast}\le\frac{2c_lt^{-2}}{\sqrt{W_\ast}}+\frac{\sqrt2c_lt^{-1}}{T_\ast}\le2\sqrt2\,c_lt^{-11/2}+2\sqrt2\,c_lt^{-8}\le3c_l(u+t^{-8}),
\]
as $u=t^{-11/2}$.
\end{proof}

\begin{lemma}[Numerical inequality]\label{ia:lem:num}
Let $0\le\varepsilon\le2t^{-5}$ and $e=c_l\varepsilon+6$. Then $\nu\ge10$, $e\le\nu/5$ and
\[
 (\nu+e+14)\,\Xi(\nu,e,9)\le\Bigl(1+\frac3{\sqrt t}\Bigr)c_l^2h .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{ia:lem:consts}, $\nu\ge c_l/(\sqrt2t)\ge t^{19}/3\ge10$, and $e\le2c_lt^{-5}+6\le3c_lt^{-5}\le\nu/5$, as $c_lt^{-5}\ge\frac12t^{15}$. Hence $\nu+e+14\le2\nu\le2c_l$ and $\frac{\nu+e+14}{\nu-1}\le1+\frac{e+15}{\nu-1}\le1+20t^{-4}$. Divide by $c_l^2h$, using $h\ge\frac12t^{-2}$, $A\le c_l^2(h+t^{-4})$, i.e.\ $\frac A{c_l^2h}\le1+2t^{-2}$, and $k_\ast\le2t^7$:
\[
\begin{aligned}
 \frac{(\nu+e+14)A}{(\nu-1)c_l^2h}&\le(1+20t^{-4})(1+2t^{-2})\le1+3t^{-2},\\
 \frac{2\nu\cdot4e}{c_l^2h}&\le\frac{24c_l^2t^{-5}}{c_l^2h}\le48t^{-3},\qquad
 \frac{2\nu\cdot k_\ast e^2/\nu}{c_l^2h}\le\frac{4t^7\cdot9c_l^2t^{-10}}{c_l^2h}\le\frac{72}t,\\
 \frac{2\nu\cdot9(k_\ast+2)}{c_l^2h}&\le\frac{54t^7c_l}{c_l^2h}\le\frac{108t^9}{c_l}\le216t^{-11}.
\end{aligned}
\]
The sum of the excesses over $1$ is at most $3t^{-2}+48t^{-3}+72t^{-1}+216t^{-11}\le\frac3{\sqrt t}$ for $t\ge10^6$.
\end{proof}

\begin{remark}\label{ia:rem:use}
In the step from two shorter sizes to a long one (Proposition~\ref{iv:inp:step}), Lemmas~\ref{ia:lem:stable} and~\ref{ia:lem:ideal} are used at $\sigma=Q$, hence only at primes $P$ with $\bar Q\notin\bar{\mathcal N}$: for instance at the primes outside the exceptional set of Corollary~\ref{ic:cor:heightAAC} with $k=k_\ast+2\le l$ (Lemma~\ref{ia:lem:consts}), where $0,-1,\dots,-k_\ast-1,Q$ are distinct modulo $P$.

There Lemma~\ref{ia:lem:stable} is applied in $\mathfrak F_P$ to the family $(\varphi_{P*}q_\sigma)$ with $r_0=2$, the filtrations $y_v$ of the two shorter lifts and their rounded multiples $a_v$, which gives the bound $\Xi(\nu,e,4)$; the rounding of the interpolation adds $5(k_\ast+2)$, and $\Xi(\nu,e,4)+5(k_\ast+2)=\Xi(\nu,e,9)$ by \eqref{ia:eq:Xi} is the quantity of Lemma~\ref{ia:lem:num} (Step~5(d) in \S\ref{st:sss:step}); Lemma~\ref{ia:lem:ideal} identifies $\frac1{T_\ast}\cdot\mathcal I(\mathcal N,(\omega_v\cdot\varphi_{P*}q_v)_v;Q)$ with $\varphi_{P*}q_Q$ up to $3c_l(u+t^{-8})$; and Lemma~\ref{ia:lem:num} with $\varepsilon$ the error of the shorter lifts bounds the resulting degree by $(1+\frac3{\sqrt t})c_l^2h$ per unit of $\log Q$.
\end{remark}

\section{Splitting intervals and bounding heights}\label{nf:heading167}
\sectionopening{In this section, we split a long interval into shorter ones and estimate the heights of the resulting pencils. We begin in \S\ref{ib:sss:split} with splitting a long interval, rational addition and recovery.}

\subsection{Splitting a long interval, rational addition and recovery}\label{ib:sss:split}
We prove three groups of statements used in the proof of Proposition~\ref{iv:inp:step}, following \cite[\S\S``Splitting a long interval and recovering one variable'', ``Rational addition, projection and clipping'']{abcQ}. Throughout, the standing hypotheses of \S\ref{iv:sss:defs} and the data of Proposition~\ref{iv:inp:prime} are fixed (Lemma~\ref{ib:lem:cat} and the first assertion of Lemma~\ref{ib:lem:indep} concern an arbitrary dense filtered space with partition points and do not use these data), and $l\in\Lambda$, $0\le j<n$, $30\Delta\le z\le2J$, $Q=Q_z=\lfloor e^{z/2}\rfloor$.
\begin{enumerate}
\item[(i)] \emph{Splitting} (Lemma~\ref{ib:lem:split}): independent uniform random integers $X,Y$ of sizes $z_1=\frac z2+\Delta$, $z_2=z-\log Q$ give a random integer $L=X+QY$ of size $z$; shears $g_v\in\mathcal G$ with $g_v\cdot(X,Y)=(X+vY,Y)$ up to probability $J^{-5}$; and, at every $P\in\mathcal P_J$, a jointly uniform pair $(E_1,E_2)$ close to $(X,Y)\bmod P^n$ with $E_2$ independent of $L$.
\item[(ii)] \emph{Rational addition and the values at the nodes} (Lemmas~\ref{ib:lem:boxQ}, \ref{ib:lem:add}, \ref{ib:lem:nodes}): from lifts $y_1$ of $G_{P,l,j+1}$ for $X$ and $y_2$ of $G_{P,l,j}$ for $Y$, rational filtrations $y_v$ and rounded multiples $z_v$ $(v\in\mathcal N)$ with $(y_v)_P$ close to $\varphi_{P*}q_v$, $q_\sigma=c_l\cdot(G_{j+1}(E_1+\sigma E_2)\boxplus G_j(E_2))$, as needed in Lemma~\ref{ia:lem:stable} and Corollary~\ref{ic:cor:heightAAC}.
\item[(iii)] \emph{Recovery} (Proposition~\ref{ib:prop:recover}): a rational filtration $w$ whose reductions are close to $\varphi_{P*}(G_{j+1}(E_1+QE_2)\boxplus G_j(E_2))$ gives $\mathcal L_{l,j+1}(z,\varepsilon,D)$; the proof uses projections onto fixed points (Lemma~\ref{ib:lem:cat}), a finite averaging (Lemma~\ref{ib:lem:avg}), the projection estimate (Lemma~\ref{ib:lem:proj}), truncation (Lemma~\ref{ib:lem:clip}) and the change of the random integer (Lemma~\ref{ib:lem:repr}).
\end{enumerate}
Two properties of the per-prime data enter (iii): Gaussian moment bounds for the interval points, and partition points on $\mathfrak W'_P$ with centred interval points (Lemma~\ref{ib:inp:fields}, from (IP1) of Proposition~\ref{iv:inp:prime} and, for the moments, Proposition~\ref{ex:inp:dcone}); from the latter, the independence identity for projections (Lemma~\ref{ib:lem:indep}) follows by the rule (PC3) of \S\ref{ex:sss:dom}, proved in Proposition~\ref{id:prop:pc3}, whose proof does not use the results of this section.

Everything else is proved from (C3), (T1), (IP2) of \S\ref{iv:sss:defs}, (H2) of Proposition~\ref{c0:prop:model}, Lemmas~\ref{lem:tv}, \ref{c0:lem:Deg}, \ref{iv:lem:ext}, \ref{sg:lem:trunc}, the calculus of points of \S\ref{rp:sss:points} and the theory of CAT(0) spaces \cite{BH}.

\emph{Notation.} For a random variable $Z$ on $\Omega$ and $g\in\mathcal G$, $g\cdot Z=Z\circ g^{-1}$ (Definition~\ref{md:def:G}); $g$ preserves the measure, so $\Pr(g\cdot Z\in A)=\Pr(Z\in A)$ and $\Pr(g\cdot Z\ne g\cdot Z')=\Pr(Z\ne Z')$. Put $\mathcal G_Z=\{g\in\mathcal G:g\cdot Z=Z\}$. For $P\in\mathcal P_J$ put $m=m_P=P^n$. Let
\[
\begin{gathered}
 D_\ast=\bigl\lceil J^{10n+60}\bigr\rceil=e^\Delta,\qquad H=e^{z/2},\qquad M=2\lfloor e^z\rfloor+1,\\
 A=\lfloor e^{z_1}\rfloor=\lfloor HD_\ast\rfloor,\qquad B'=\lfloor e^{z_2}\rfloor=\lfloor e^z/Q\rfloor .
\end{gathered}
\]
By $z\ge30\Delta$, $H\ge D_\ast^{15}$; hence $\frac H2\le Q\le H$, $HD_\ast-1\le A\le HD_\ast$, $H-1\le B'\le2H$, $M\ge H^2$. By Lemma~\ref{lem:bertrand}, $P\le2J^{10}$, and $n\log2\le\log J$ (Lemma~\ref{iv:lem:consts}(1)), so
\begin{equation}\label{ib:eq:m}
 m\le2^nJ^{10n}\le J^{10n+1}\le J^{-59}D_\ast,\qquad \log m\le11n\log J\le11nt .
\end{equation}
The interval structure $T_{P,l}=(G_i)_i$ of Proposition~\ref{iv:inp:prime} is written $G_i=G_i^{(P,l)}$; $G_{P,l,i}=\varphi_{P*}\circ G_i$ \eqref{iv:eq:G}. The nodes $\mathcal N$, weights $\omega_v$, $k_\ast$, $T_\ast$ are those of \eqref{ia:eq:notation}; $|v|\le k_\ast+1\le l$ for $v\in\mathcal N$ (Lemma~\ref{ia:lem:consts}).

\begin{lemma}[Splitting]\label{ib:lem:split}
Let $X$, $Y$ be random integers depending on disjoint finite sets, $X$ uniform on $\{-A,\dots,A\}$ and $Y$ uniform on $\{-B',\dots,B'\}$, and put $L=X+QY$.
\begin{enumerate}
\item $X$, $Y$, $L$ are random integers of sizes $z_1$, $z_2$, $z$.
\item For every integer $v$ with $|v|\le J$ there is $g_v\in\mathcal G$ with $g_v\cdot Y=Y$ and $\Pr(g_v\cdot X\ne X+vY)\le J^{-5}$.
\item For every $P\in\mathcal P_J$ there are $E_0,E_2\in\mathfrak E_P$ and a random variable $Z_3$ depending on a finite set such that $L$ and $E_0$ are functions of $Z_3$, $E_2$ is independent of $Z_3$, and
\[
 \Pr(E_0\ne L\bmod m)\le2J^{-5},\qquad \Pr(E_2\ne Y\bmod m)\le J^{-5}.
\]
Then $E_1=E_0-QE_2$ satisfies: $(E_1,E_2)$ is jointly uniform, $E_1+QE_2=E_0$ and $\Pr((E_1,E_2)\ne(X,Y)\bmod m)\le3J^{-5}$.
\item In (3), for $v$ as in (2), $E_1+vE_2$ is a $J^{-4}$-reduction of $g_v\cdot X$ and $E_2$ is a $J^{-4}$-reduction of $g_v\cdot Y=Y$; and $\Pr(E\ne E_0)\le2J^{-4}$ for every $J^{-4}$-reduction $E$ of $L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $X$ and $Y$ are exactly uniform and depend on finite sets. For $w\in\Z$ let $F_w=\{y:|y|\le B',\ |w-Qy|\le A\}$, a set of $N_w$ consecutive integers; then
\[
 \Pr(L=w)=N_w/((2A+1)(2B'+1)).
\]
Since $B'=\lfloor e^z/Q\rfloor$,
\[
 QB'\le\lfloor e^z\rfloor\le QB'+Q-1,\qquad QB'\ge H^2-Q\ge HD_\ast\ge A.
\]
Let $I=\{w:|w|\le QB'-A\}$, $u_z(w)=M^{-1}[|w|\le\lfloor e^z\rfloor]$.

For $w\in I$, every integer $y$ with $|w-Qy|\le A$ has $|y|\le B'$, so $|N_w-(2A+1)/Q|\le1$; and
\[
 |M-Q(2B'+1)|=|2(\lfloor e^z\rfloor-QB')+1-Q|\le Q.
\]
Hence, for $w\in I$,
\[
 \begin{gathered}
 \Bigl|\Pr(L=w)-\frac1M\Bigr|\le\frac1{(2A+1)(2B'+1)}+\frac1{(2B'+1)M},\\
 \sum_{w\in I}\Bigl|\Pr(L=w)-\frac1M\Bigr|\le\frac Q{2A+1}+\frac QM=:\Sigma,
 \end{gathered}
\]
as $|I|\le Q(2B'+1)$. Moreover
\[
 u_z(\Z\smallsetminus I)=(2(\lfloor e^z\rfloor-QB')+2A)/M\le2(Q+A)/M,\qquad \Pr(L\notin I)\le u_z(\Z\smallsetminus I)+\Sigma.
\]
For $A'\subseteq\Z$,
\[
 |\Pr(L\in A')-U_z(A')|\le2\Sigma+2u_z(\Z\smallsetminus I)\le\frac{2Q}{2A+1}+\frac{6Q+4A}M\le\frac2{D_\ast}+\frac{10D_\ast}H\le\frac3{D_\ast}\le J^{-5},
\]
using $2A+1\ge HD_\ast$, $M\ge H^2$, $Q\le H$, $A\le HD_\ast$ and $H\ge D_\ast^{15}$.

(2) Let $\rho:\Z\to\{-A,\dots,A\}$ be the reduction modulo $2A+1$ and $T(x,y)=(\rho(x+vy),y)$, a bijection of $\{-A,\dots,A\}\times\{-B',\dots,B'\}$. Then $T(X,Y)$ depends on the finite set on which $(X,Y)$ depends and has the law of $(X,Y)$. By (H2) of Proposition~\ref{c0:prop:model} there is $g_v\in\mathcal G$ with $(g_v\cdot X,g_v\cdot Y)=T(X,Y)$. For fixed $y$, at most $|vy|\le JB'$ values $x\in[-A,A]$ have $|x+vy|>A$; so
\[
 \Pr(g_v\cdot X\ne X+vY)\le\Pr(|X+vY|>A)\le\frac{JB'}{2A+1}\le\frac{2J}{D_\ast}\le J^{-5}.
\]
(3) \emph{$E_2$.} For $w$ with $N_w>0$ let $F^\flat_w$ be the set of the $m\lfloor N_w/m\rfloor$ smallest elements of $F_w$ and $r_w=N_w-m\lfloor N_w/m\rfloor<m$. Let $U$ be a coordinate of $\Omega$ uniform on $\{0,\dots,m-1\}$, depending on a set disjoint from those of $X,Y$ (\S\ref{sssec:engproof}, before Lemma~\ref{inp:coordsizes}), and put $E_2=Y\bmod m$ if $Y\in F^\flat_L$, $E_2=U\bmod m$ otherwise.

Given $L=w$, $Y$ is uniform on $F_w$ and independent of $U$; $F^\flat_w$ contains every residue $\lfloor N_w/m\rfloor$ times. Hence
\[
 \Pr(E_2=c\mid L=w)=\frac{\lfloor N_w/m\rfloor+r_w/m}{N_w}=\frac1m\qquad(c\in\Z/m\Z),
\]
so $E_2\in\mathfrak E_P$ is independent of $L$. As $N_w>0$ implies $|w|\le A+QB'$,
\[
\begin{aligned}
 \Pr(E_2\ne Y\bmod m)&\le\Pr(Y\notin F^\flat_L)=\sum_w\frac{r_w}{(2A+1)(2B'+1)}\le\frac{m(2A+2QB'+1)}{(2A+1)(2B'+1)}\\
 &\le\frac m{2B'+1}+\frac{mQ}{2A+1}\le\frac{2m}{D_\ast}\le J^{-5}
\end{aligned}
\]
by \eqref{ib:eq:m}. \emph{$E_0$.} Let $\mu$ be the law of $L\bmod m$ and $\nu$ the uniform law on $\Z/m\Z$. By (1) and Lemma~\ref{lem:tv}(1), $\|\mu-\nu\|\le J^{-5}+m/(4M)\le2J^{-5}$; $\mu,\nu$ are rational. Lemma~\ref{lem:tv}(3), with a coordinate $U'$ uniform on $\{0,\dots,M_0-1\}$ depending on a set disjoint from those of $X,Y,U$, gives $E_0=\phi(L\bmod m,U')$ uniform with $\Pr(E_0\ne L\bmod m)\le2J^{-5}$.

Put $Z_3=(L,U')$. Since $E_2$ is a function of $(X,Y,U)$, $U'$ is independent of $(X,Y,U)$ and $E_2$ is independent of $L$, $E_2$ is independent of $Z_3$; in particular of $E_0$. So $(E_0,E_2)$ is uniform on $(\Z/m\Z)^2$, and so is its image $(E_1,E_2)$ under the bijection $(a,b)\mapsto(a-Qb,b)$. On $\{E_0=L\bmod m,\ E_2=Y\bmod m\}$, $E_1=X\bmod m$.

(4) $E_1+vE_2$ is uniform, as the image of the uniform pair $(E_1,E_2)$ under a surjective homomorphism, and depends on a finite set. By (2), (3),
\[
 \Pr(E_1+vE_2\ne g_v\cdot X\bmod m)\le3J^{-5}+J^{-5}\le J^{-4},\qquad \Pr(E_2\ne Y\bmod m)\le J^{-5}.
\]
For a $J^{-4}$-reduction $E$ of $L$, $\Pr(E\ne E_0)\le J^{-4}+2J^{-5}\le2J^{-4}$.
\end{proof}

\begin{lemma}[Modulus in $E$]\label{ib:lem:mod}
Let $P\in\mathcal P_J$, $0\le i\le n$ and $E,E'\in\mathfrak E_P$ with $\Pr(E\ne E')\le2J^{-4}$. Then
\[
 \operatorname{dist}(G_i(E),G_i(E'))=\operatorname{dist}(G_{P,l,i}(E),G_{P,l,i}(E'))\le J^{-1}.
\]
If $V$ is a random integer of size $z'\ge\Delta$, then $V$ has a $J^{-4}$-reduction modulo $P^n$ with closeness $2J^{-5}$.
\end{lemma}

\begin{proof}
$\varphi_{P*}$ is an isometry (Lemma~\ref{rp:lem:inner}(6)) and $G_0=0$. For $i\ge1$, by (IP2) and (C3) with $\varrho=1$, the distance is at most $4\sqrt{H(E-E')}$. With $q=\Pr(E\ne E')$, $H(E-E')\le H(q)+q\log m$ (proof of Lemma~\ref{sg:lem:red}(2)), $H(q)\le q(1+\log\frac1q)$, which increases on $[0,e^{-1}]$, and \eqref{ib:eq:m}:
\[
 H(E-E')\le2J^{-4}\bigl(1+4\log J+11n\log J\bigr)\le\tfrac1{16}J^{-2},
\]
as $n\le t$, $\log J\le t\le J^{1/530}$. For the second assertion we repeat the construction of $E_0$ in the proof of Lemma~\ref{ib:lem:split}(3) with $V$ in place of $L$. Let $\mu$ be the law of $V\bmod m$ and $\nu$ the uniform law on $\Z/m\Z$.

Applying the definition of size to the preimages in $\Z$ of subsets of $\Z/m\Z$, and Lemma~\ref{lem:tv}(1) with $N=m$ and $2\lfloor e^{z'}\rfloor+1$ in place of $L$, where $2\lfloor e^{z'}\rfloor+1\ge e^{z'}\ge D_\ast\ge J^{59}m$ (by $z'\ge\Delta$ and \eqref{ib:eq:m}),
\[
 \|\mu-\nu\|\le J^{-5}+\frac m{4(2\lfloor e^{z'}\rfloor+1)}\le J^{-5}+\tfrac14J^{-59}\le2J^{-5}.
\]
As in that proof, $\mu,\nu$ are rational; Lemma~\ref{lem:tv}(3), with a coordinate $U'$ uniform on $\{0,\dots,M_0-1\}$ depending on a set disjoint from the finite set on which $V$ depends, gives $E=\phi(V\bmod m,U')$, uniform on $\Z/m\Z$, depending on a finite set, with $\Pr(E\ne V\bmod m)\le2J^{-5}$.
\end{proof}

\emph{Rational sums.} For rational filtrations $x,y$ (\S\ref{iv:sss:defs}), $x+y$ is the sum of step-finite points of \S\ref{rp:sss:points}, with steps $(x+y)_{\ge c}=\bigvee_ax_{\ge a}\cap y_{\ge c-a}$; it is a rational filtration, $x+y=x\boxplus y$ and $\operatorname{law}(x+y)$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto u+v$ (Lemma~\ref{rp:lem:sum}(3), Proposition~\ref{rp:prop:points}(1)); so means add.

For $c\in\R$, $x-c$ has the steps $(x-c)_{\ge a}=x_{\ge a+c}$; $\nu_{x-c,y}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(u-c,v)$, $\deg_\Q(x-c)=\deg_\Q x$, $(x-c)_P=x_P-c$, and for $c=\bar x$ (the mean) and every point $y$ with mean $0$,
\begin{equation}\label{ib:eq:centre}
 \operatorname{dist}(x-\bar x,y)^2=\operatorname{dist}(x,y)^2-\bar x^2,\qquad |\bar x|\le\operatorname{dist}(x,y),
\end{equation}
by expanding $\int(u-v)^2\,d\nu_{x,y}$ and Lemma~\ref{rp:lem:metric}(4). Similarly $\deg_\Q(\vartheta\cdot x)=\vartheta\deg_\Q x$, $(\vartheta\cdot x)_P=\vartheta\cdot x_P$, and $\vartheta\cdot(x\boxplus y)=\vartheta\cdot x\boxplus\vartheta\cdot y$ for all points (for step-finite points from the step formula, in general by density and ($\Phi$1), ($\Phi$2)).

Reduction is $1$-Lipschitz, $\operatorname{dist}(x_P,y_P)\le\operatorname{dist}(x,y)$ (Lemma~\ref{rp:lem:monotone}). Since $\deg_\Q S\le0$ for standard $S$ (D1), $\deg_\Q x\ge0$. A rational filtration of range at most $R$ with mean $0$ has $\|x\|\le R$. For $h\in\mathcal G$, $h\cdot x$, with steps $h_{\{1\}}(x_{\ge a})$, is a rational filtration with the law, range and degree of $x$, and $(h\cdot x)_P=h\cdot x_P$, by (GQ) and (RQ) of Proposition~\ref{c0:prop:model}.

\begin{lemma}[Rational sums]\label{ib:lem:boxQ}
Let $R\ge1$ be an integer and $x,y$ rational filtrations of ranges at most $R_1\le R$, $R_2\le R$ with integer steps ($x_{\ge a}=x_{\ge\lceil a\rceil}$), and $X=\deg_\Q x+\deg_\Q y+8R(4R+1)$.
\begin{enumerate}
\item $x+y$ has integer steps, range at most $R_1+R_2$, and $\deg_\Q(x+y)\le X$.
\item For $\theta>0$ there is $B\subseteq\mathcal P_J$ with $|B|\le RX/(\theta^2\log J)$ such that $\operatorname{dist}((x+y)_P,x_P\boxplus y_P)\le\theta$ for $P\in\mathcal P_J\smallsetminus B$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A rational form of (Deg).} For $S,T\in\mathcal D_\Q(\{1\})$ and a prime $\ell$ put $\mathrm D^\Q_\ell(S,T)=\operatorname{rel}_\ell(\operatorname{loc}_\ell(S+T),\operatorname{loc}_\ell S+\operatorname{loc}_\ell T)$.

In a length category, $\operatorname{rel}(A_1\oplus A_2,B_1\oplus B_2)=\operatorname{rel}(A_1,B_1)+\operatorname{rel}(A_2,B_2)$: by (C3) we may replace $B_i$ by $A_i\cap B_i$; then (C4) splits the left side at $C=(A_1\cap B_1)\oplus A_2$, and (C5) for the coordinate inclusions identifies the two terms.

For $\iota=\{1\}$, $S^{(d)}=S^{\oplus d}$, $\operatorname{loc}_\ell(S^{\oplus d})=(\operatorname{loc}_\ell S)^{\oplus d}$ by (RM2), and $S^{(d)}+T^{(d)}=(S+T)^{(d)}$; with Definition~\ref{c0:def:nfmodel}(3),
\[
 D^F_\ell(S^{(d)},T^{(d)})=d^{-1}\operatorname{rel}_\ell\bigl((\operatorname{loc}_\ell(S+T))^{\oplus d},(\operatorname{loc}_\ell S+\operatorname{loc}_\ell T)^{\oplus d}\bigr)=\mathrm D^\Q_\ell(S,T).
\]
For $S,T\in\mathrm{St}_\Q(\{1\})$, property (Deg) (Lemma~\ref{c0:lem:Deg}, $c_0=\log24\le4$) for $S^{(d)},\allowbreak T^{(d)}\in\mathfrak L^{\rm st}$ and Lemma~\ref{iv:lem:ext}(1), (2) give
\begin{equation}\label{ib:eq:degQ}
 \deg_\Q S+\deg_\Q T+\sum_\ell\log\ell\cdot\mathrm D^\Q_\ell(S,T)\le\deg_\Q(S+T)+\deg_\Q(S\cap T)+4 .
\end{equation}
\emph{A rational defect at $P$.} By (RM3) for the matrix $(1\ 1)$ and $S\oplus T$, and (RM2), $\operatorname{red}_PS+\operatorname{red}_PT\subseteq\operatorname{red}_P(S+T)$ and
\begin{equation}\label{ib:eq:defP}
 \overline{\operatorname{rel}}_P\bigl(\operatorname{red}_P(S+T),\operatorname{red}_PS+\operatorname{red}_PT\bigr)\le\mathrm D^\Q_P(S,T).
\end{equation}
\emph{The chain.} Write $x_i=x_{\ge i}$, $y_i=y_{\ge i}$, $A_{i,k}=x_i\cap y_k$, $z=x+y$ and $B_{k,i}=\sum_{i'=-R}^iA_{i',k-i'}$. As in Lemma~\ref{bt:lem:defsum}(1), $z_{\ge k}=B_{k,R}$ and $z_{\ge c}=z_{\ge\lceil c\rceil}$; as in the proof of Lemma~\ref{inp:liouvillebt} (\S\ref{bt:sss:boxred}), the steps $U_k$ of $U=x_P\boxplus y_P$ are $\sum_i\operatorname{red}_P(x_i)\cap\operatorname{red}_P(y_{k-i})$.

Step~1 of that proof uses of the map $A\mapsto A_P$ only that it is monotone, preserves the normalized length and maps the whole space and $0$ to the whole space and $0$; $\operatorname{red}_P$ has these properties by (RM3) and (RQ). It gives $\operatorname{dist}(z_P,U)^2\le8R\sum_{k,i}\delta_{k,i}$ with $\delta_{k,i}=\mathrm d(\operatorname{red}_P(B_{k,i+1}),\operatorname{red}_PB_{k,i}+\operatorname{red}_PA_{i+1,k-i-1})$, where $B_{k,i+1}=B_{k,i}+A_{i+1,k-i-1}$.

For comparable elements $Y\subseteq X$, $\mathrm d(X,Y)=\lambda(X)-\lambda(Y)=\overline{\operatorname{rel}}_P(X,Y)$ (Lemma~\ref{c0:lem:lambda}(1)); with \eqref{ib:eq:defP},
\[
 \operatorname{dist}(z_P,U)^2\le8R\,g(P),\qquad g(P)=\sum_{k=-2R}^{2R}\sum_{i=-R}^{R-1}\mathrm D^\Q_P\bigl(B_{k,i},A_{i+1,k-i-1}\bigr).
\]
Step~2 of that proof, with \eqref{ib:eq:degQ} in place of (Deg), gives for every finite set $\mathcal P'$ of primes
\[
 \sum_{P\in\mathcal P'}\log P\cdot g(P)\le\deg_\Q x+\deg_\Q y-\deg_\Q z+8R(4R+1),
\]
and, as the left side is nonnegative, $\deg_\Q z\le X$. In $z_{\ge c}=\bigvee_ax_{\ge a}\cap y_{\ge c-a}$, every term vanishes for $c>R_1+R_2$, and the term $a=-R_1$ is $W_\Q$ for $c\le-R_1-R_2$; this is (1). For (2) let $B=\{P\in\mathcal P_J:g(P)>\theta^2/(8R)\}$; since $\log P\ge10\log J$ on $\mathcal P_J$, $|B|\,\theta^2(8R)^{-1}10\log J\le X$.
\end{proof}

\begin{lemma}[Rounding]\label{ib:lem:rnd}
Let $y$ be a rational filtration of range at most $r$ and $\vartheta\ge0$. There is a rational filtration $y'$ with integer steps, range at most $\lceil\vartheta r\rceil+1$, $\deg_\Q y'\le\vartheta\deg_\Q y$, $\operatorname{dist}(y',\vartheta\cdot y)\le1$ and $|\bar y'-\vartheta\bar y|\le1$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{c0:lem:rnd}, as modified in Lemma~\ref{sg:lem:rndr}, with $\deg_\Q$ for $\deg$: it uses only the coupling, $\deg_\Q(\vartheta\cdot y)=\vartheta\deg_\Q y$ and $\deg_\Q y=-\int\deg_\Q(y_{\ge a})\,da$; the steps of $y'$ are steps of $\vartheta\cdot y$, hence standard. The mean bound is Lemma~\ref{rp:lem:metric}(4).
\end{proof}

\begin{lemma}[Rational addition]\label{ib:lem:add}
Let $1\le c\le100$ be an integer, and $y,y'$ rational filtrations with mean $0$, ranges $R,R'\le l^c$ and degrees $\deg_\Q y,\deg_\Q y'\le J^3$. There are a rational filtration $w$ with mean $0$, range at most $R+R'+1$ and $\deg_\Q w\le\deg_\Q y+\deg_\Q y'+l^{3c+2}$, with $\operatorname{dist}(w,y\boxplus y')\le l^{-c}$, and a set $B\subseteq\mathcal P_J$ with $|B|\le l^{-c}|\mathcal P_J|$ such that $\operatorname{dist}(w_P,y_P\boxplus y'_P)\le l^{-c}$ for $P\in\mathcal P_J\smallsetminus B$.
\end{lemma}

\begin{proof}
Let $M=\lceil5l^c\rceil\le6l^c$. Lemma~\ref{ib:lem:rnd} with $\vartheta=M$ gives $x,x'$ with integer steps, ranges at most $Ml^c+2\le R_0:=\lceil Ml^c\rceil+2\le7l^{2c}$, degrees at most $M\deg_\Q y$, $M\deg_\Q y'$, and $\operatorname{dist}(x,M\cdot y),\operatorname{dist}(x',M\cdot y')\le1$. Put
\[
 s=\frac1M\cdot(x+x'),\qquad \mu=\bar s,\qquad w=s-\mu.
\]

By ($\Phi$1), ($\Phi$2) and $x+x'=x\boxplus x'$, $\operatorname{dist}(s,y\boxplus y')\le\frac2M$; $y\boxplus y'$ has mean $0$, so $|\mu|\le\frac2M$ and $\operatorname{dist}(w,y\boxplus y')\le\frac2M\le l^{-c}$ by \eqref{ib:eq:centre}. As $x,x'$ have ranges at most $MR+2$, $MR'+2$, the range of $w$ is at most $R+R'+\frac4M+|\mu|\le R+R'+1$. By Lemma~\ref{ib:lem:boxQ}(1),
\[
 \deg_\Q w=\frac{\deg_\Q(x+x')}M\le\deg_\Q y+\deg_\Q y'+\frac{40R_0^2}M\le\deg_\Q y+\deg_\Q y'+2000\,l^{3c}.
\]
By Lemma~\ref{ib:lem:boxQ}(2) with $\theta=1$ and $X\le2MJ^3+40R_0^2\le3MJ^3$, the set $B$ of primes with $\operatorname{dist}((x+x')_P,x_P\boxplus x'_P)>1$ has $|B|\le R_0\cdot3MJ^3\le200\,l^{3c}J^3\le J^4\le l^{-c}|\mathcal P_J|$, by $l^{530}\le J$ and $|\mathcal P_J|\ge J^9$. For $P\notin B$, reduction being $1$-Lipschitz and commuting with scaling and translation,
\[
 \operatorname{dist}(w_P,y_P\boxplus y'_P)\le|\mu|+\tfrac1M+\tfrac1M\bigl(\operatorname{dist}(x_P,M\cdot y_P)+\operatorname{dist}(x'_P,M\cdot y'_P)\bigr)\le\tfrac5M\le l^{-c}.\qedhere
\]
\end{proof}

\begin{lemma}[Values at the nodes]\label{ib:lem:nodes}
Let $X,Y,L,g_v,(E_1,E_2)$ be as in Lemma~\ref{ib:lem:split}, with the pair $(E_1,E_2)=(E_1^P,E_2^P)$ of (3) fixed for every $P\in\mathcal P_J$. Let $e_1,e_2\ge0$, $D_1,D_2\le\frac12J^2$, and let $y_1,y_2$ be rational filtrations with mean $0$, range at most $t+1$, $\deg_\Q y_\nu\le D_\nu$, and sets $B_1,B_2\subseteq\mathcal P_J$, $|B_\nu|\le e_\nu|\mathcal P_J|$, with
\[
 \operatorname{dist}\bigl((y_1)_P,G_{P,l,j+1}(E)\bigr)\le e_1,\qquad \operatorname{dist}\bigl((y_2)_P,G_{P,l,j}(E')\bigr)\le e_2
\]
for $P\notin B_1$, resp.\ $P\notin B_2$, and all $J^{-4}$-reductions $E$ of $X$, resp.\ $E'$ of $Y$ (as given by $\mathcal L_{l,j+1}(z_1,e_1,D_1)$ for $V=X$ and $\mathcal L_{l,j}(z_2,e_2,D_2)$ for $V=Y$). Then there are rational filtrations $y_v,z_v$ $(v\in\mathcal N)$, an integer $R\le l^2$, $r\ge0$ and $B\subseteq\mathcal P_J$ with $|B|\le(e_1+e_2+l^{-1})|\mathcal P_J|$ such that, for $v\in\mathcal N$:
\begin{enumerate}
\item $y_v$ has mean $0$ and $\|y_v\|=r$; $z_v$ has integer steps, range at most $R$, $|\bar z_v|\le2$, $\operatorname{dist}(z_v,\omega_v\cdot y_v)\le2$ and $\operatorname{dist}(z_v-\bar z_v,\omega_v\cdot y_v)\le2$;
\item $\sum_{v\in\mathcal N}\deg_\Q z_v\le T_\ast c_l(D_1+D_2+l^5)$;
\item for $P\in\mathcal P_J\smallsetminus B$, with $q_\sigma$ formed as in \eqref{ia:eq:notation} from $(E^P_1,E^P_2)$,
\[
 \operatorname{dist}\bigl((y_v)_P,\varphi_{P*}q_v\bigr)\le c_l(e_1+e_2)+5 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Lemma~\ref{ib:lem:add} with $c=1$ ($t+1\le l$, $D_\nu\le J^3$) gives $w$ with mean $0$, range at most $2t+3$, $\deg_\Q w\le D_1+D_2+l^5$, and $B_w$, $|B_w|\le l^{-1}|\mathcal P_J|$, with $\operatorname{dist}(w_P,(y_1)_P\boxplus(y_2)_P)\le l^{-1}$ off $B_w$.

For $v\in\mathcal N$, Lemma~\ref{ib:lem:rnd} with $\vartheta=\omega_vc_l\le l$ gives $u_v$ with integer steps, range at most $l(2t+3)+2\le l^2-1<\lfloor l^2\rfloor=:R$ (as $l\ge t^{20}$), $\deg_\Q u_v\le\omega_vc_l\deg_\Q w$, $\operatorname{dist}(u_v,\omega_vc_l\cdot w)\le1$, $|\bar u_v|\le1$.

Put
\[
 y_v=g_v\cdot(c_l\cdot w),\qquad z_v=g_v\cdot u_v,\qquad r=c_l\|w\|.
\]
Since $g_v$ acts by an isometry fixing $0$ and commuting with scaling, (1) holds with \eqref{ib:eq:centre}, and (2) follows from $\deg_\Q z_v=\deg_\Q u_v$ and $\sum_v\omega_v=T_\ast$. Let $B=B_1\cup B_2\cup B_w$ and $P\notin B$. By (T1), the equivariance of $\varphi_P$ and of $\boxplus$ (Lemma~\ref{bt:lem:approx}(1)),
\[
 \operatorname{dist}\bigl((y_v)_P,\varphi_{P*}q_v\bigr)=c_l\operatorname{dist}\Bigl(w_P,\ G_{P,l,j+1}\bigl(g_v^{-1}\cdot(E_1+vE_2)\bigr)\boxplus G_{P,l,j}\bigl(g_v^{-1}\cdot E_2\bigr)\Bigr).
\]
By Lemma~\ref{ib:lem:split}(4), $g_v^{-1}\cdot(E_1+vE_2)$ is a $J^{-4}$-reduction of $X$ and $g_v^{-1}\cdot E_2$ one of $Y$. By ($\Phi$2) and the hypotheses the right side is at most $c_l(l^{-1}+e_1+e_2)\le c_l(e_1+e_2)+1$.
\end{proof}

\emph{Projections onto fixed points.} Let $\mathfrak W$ be a filtered space over a field on which $\mathcal G$ acts by automorphisms preserving normalized length (for instance $\mathcal M_\Q$ by (GQ), $\mathfrak W_P=\overline{\mathcal M}_P$ by (RQ) of Proposition~\ref{c0:prop:model}, and $\mathfrak W'_P$ by Definition~\ref{iv:def:comb}(2)); by ($\Phi$5), $\mathcal G$ acts on $\mathcal P(\mathfrak W)$ by isometries fixing $0$, and $g\cdot m(x,y)=m(g\cdot x,g\cdot y)$ for midpoints (proof of Lemma~\ref{bt:lem:approx}(1)).

By Lemma~\ref{rp:lem:densecomplete} and Proposition~\ref{rp:prop:points}(1), $\mathcal P(\mathfrak W)$ is a complete CAT(0) space (the characterization of CAT(0) spaces by the inequality of Bruhat and Tits, \cite[Exercise~II.1.9(1)]{BH}). For a subgroup $\mathcal H\subseteq\mathcal G$ let $\operatorname{Fix}(\mathcal H)=\{y:g\cdot y=y\ (g\in\mathcal H)\}$. For points $a,b,x$ and $0\le s\le1$, Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{rp:lem:metric}(5) give, by expanding both sides,
\begin{equation}\label{ib:eq:seg}
 \operatorname{dist}\bigl(x,(1-s)\cdot a\boxplus s\cdot b\bigr)^2\le(1-s)\operatorname{dist}(x,a)^2+s\operatorname{dist}(x,b)^2-s(1-s)\operatorname{dist}(a,b)^2 .
\end{equation}

\begin{lemma}[Projections]\label{ib:lem:cat}
Let $\mathcal H\subseteq\mathcal G$ be a subgroup.
\begin{enumerate}
\item $\operatorname{Fix}(\mathcal H)$ is nonempty, closed and convex. The nearest-point projection $P_{\mathcal H}$ onto it is defined, $1$-Lipschitz, $\operatorname{dist}(x,c)^2\ge\operatorname{dist}(x,P_{\mathcal H}x)^2+\operatorname{dist}(P_{\mathcal H}x,c)^2$ for $c\in\operatorname{Fix}(\mathcal H)$, and $P_{\mathcal H}(g\cdot x)=P_{\mathcal H}x$ for $g\in\mathcal H$.
\item If $\operatorname{dist}(g\cdot x,x)\le r$ for all $g\in\mathcal H$, then $\operatorname{dist}(P_{\mathcal H}x,x)\le r$.
\item If $\mathcal H_1\subseteq\mathcal H_2\subseteq\dots$ are subgroups with union $\mathcal H$, then $P_{\mathcal H_i}x\to P_{\mathcal H}x$ for every $x$.
\item If $\mathcal H$ is finite and $F(y)=|\mathcal H|^{-1}\sum_{g\in\mathcal H}\operatorname{dist}(y,g\cdot x)^2$, then $F(y)\ge F(P_{\mathcal H}x)+\operatorname{dist}(y,P_{\mathcal H}x)^2$ for every $y$, and $F(P_{\mathcal H}x)\le\|x\|^2$.
\item Let $\varphi:\mathfrak W'\to\mathfrak W$ be a morphism preserving normalized length with $\varphi_*(g\cdot y)=g\cdot\varphi_*y$, $\mathfrak W'$ as $\mathfrak W$. Then $\varphi_*(P'_{\mathcal H}x)=P_{\mathcal H}(\varphi_*x)$, $P'_{\mathcal H}$ the projection in $\mathcal P(\mathfrak W')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $0\in\operatorname{Fix}(\mathcal H)$; it is closed as the $g$ are isometries, and midpoint-closed by uniqueness of midpoints. By \eqref{ib:eq:seg} with $x\in\{a,b\}$, $m_s=(1-s)\cdot a\boxplus s\cdot b$ satisfies $\operatorname{dist}(a,m_s)\le s\operatorname{dist}(a,b)$, $\operatorname{dist}(m_s,b)\le(1-s)\operatorname{dist}(a,b)$, so $s\mapsto m_s$ is the geodesic from $a$ to $b$; a closed midpoint-closed set contains $m_s$ for dyadic $s$, hence for all $s$.

By \cite[Prop.~II.2.4]{BH}, $P_{\mathcal H}$ exists and is $1$-Lipschitz. For $c\in\operatorname{Fix}(\mathcal H)$, $p=P_{\mathcal H}x$ and $0<s\le1$, $(1-s)\cdot p\boxplus s\cdot c\in\operatorname{Fix}(\mathcal H)$, so by \eqref{ib:eq:seg}, $\operatorname{dist}(x,p)^2\le(1-s)\operatorname{dist}(x,p)^2+s\operatorname{dist}(x,c)^2-s(1-s)\operatorname{dist}(p,c)^2$; divide by $s$ and let $s\to0$.

For $g\in\mathcal H$, $g$ maps $\operatorname{Fix}(\mathcal H)$ onto itself, so $P_{\mathcal H}(g\cdot x)=g\cdot P_{\mathcal H}x=P_{\mathcal H}x$.

(2) The orbit $Y=\mathcal H\cdot x$ is bounded and $\mathcal H$-invariant; its circumcentre $c$ exists, is unique \cite[Prop.~II.2.7]{BH}, hence lies in $\operatorname{Fix}(\mathcal H)$, and
\[
 \operatorname{dist}(c,x)\le\sup_{y\in Y}\operatorname{dist}(c,y)\le\sup_{y\in Y}\operatorname{dist}(x,y)\le r.
\]
So
\[
 \operatorname{dist}(x,P_{\mathcal H}x)\le\operatorname{dist}(x,c)\le r.
\]

(3) $C_i=\operatorname{Fix}(\mathcal H_i)$ decreases with intersection $\operatorname{Fix}(\mathcal H)$. Put $p_i=P_{\mathcal H_i}x$, $p=P_{\mathcal H}x\in C_i$. Then $\operatorname{dist}(x,p_i)$ is nondecreasing and at most $\operatorname{dist}(x,p)$, and for $i\le k$, (1) with $c=p_k\in C_i$ gives
\[
 \operatorname{dist}(p_i,p_k)^2\le\operatorname{dist}(x,p_k)^2-\operatorname{dist}(x,p_i)^2.
\]
So $(p_i)$ is Cauchy, its limit $q$ lies in every $C_i$, and $\operatorname{dist}(x,q)\le\operatorname{dist}(x,p)$; hence $q=p$.

(4) By ($\Phi$2) and ($\Phi$1), \eqref{ib:eq:seg} at $s=\frac12$ holds for $\frac12\cdot a\boxplus\frac12\cdot b=m(a,b)$; averaging over $g$, $F(m(a,b))\le\frac12F(a)+\frac12F(b)-\frac14\operatorname{dist}(a,b)^2$. Hence a minimizing sequence of $F$ is Cauchy, $F$ has a unique minimizer $b_0$, and $b_0\in\operatorname{Fix}(\mathcal H)$ since $F(g\cdot y)=F(y)$.

On $\operatorname{Fix}(\mathcal H)$, $F(y)=\operatorname{dist}(y,x)^2$; so $b_0=P_{\mathcal H}x$. By \eqref{ib:eq:seg} averaged over $g$, $F(b_0)\le F((1-s)\cdot b_0\boxplus s\cdot y)\le(1-s)F(b_0)+sF(y)-s(1-s)\operatorname{dist}(b_0,y)^2$; divide by $s$ and let $s\to0$. Finally $F(b_0)\le F(0)=\|x\|^2$.

(5) $\varphi_*$ is an isometric embedding commuting with scaling and $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)) and with $g$; its image $I$ is complete, midpoint-closed, hence closed and convex, and $\mathcal G$-invariant. Let $\pi$ be the projection onto $I$; it commutes with every $g$.

For $c\in\operatorname{Fix}(\mathcal H)$, $\pi c\in I\cap\operatorname{Fix}(\mathcal H)=\varphi_*\operatorname{Fix}'(\mathcal H)$ and $\operatorname{dist}(\varphi_*x,\pi c)\le\operatorname{dist}(\varphi_*x,c)$; and $\operatorname{dist}(\varphi_*x,\varphi_*P'_{\mathcal H}x)\le\operatorname{dist}(\varphi_*x,\pi c)$ by the definition of $P'_{\mathcal H}$. Uniqueness of the nearest point gives the claim.
\end{proof}

For a random variable $Z$ depending on a finite set we write $P_Z=P_{\mathcal G_Z}$ and $\mathcal C_Z=\operatorname{Fix}(\mathcal G_Z)$. For a finite set $U\subset\N^2$ let $\mathcal G_U$ be the set of $g\in\mathcal G$ acting through $U$; by Lemma~\ref{md:lem:G}(1), $g\mapsto g_U$ embeds $\mathcal G_U$ into the permutations of the finite set $\Omega_U$, and $\mathcal G_U\subseteq\mathcal G_{U'}$ for $U\subseteq U'$.

Choosing finite sets $U_1\subseteq U_2\subseteq\dots$ with union $\N^2$, the finite subgroups $\mathcal G_Z\cap\mathcal G_{U_i}$ increase with union $\mathcal G_Z$; by Lemma~\ref{ib:lem:cat}(3), for finitely many points $x_1,\dots,x_k$ and $\epsilon>0$ there is a finite subgroup $\mathcal S\subseteq\mathcal G_Z$ with $\operatorname{dist}(P_{\mathcal S}x_i,P_Zx_i)\le\epsilon$ for all $i$.

\begin{lemma}[Two properties of the per-prime data]\label{ib:inp:fields}
Let $P\in\mathcal P_J$, $l\in\Lambda$, $(G_i)_i$ the maps of $T_{P,l}$, and $F'_P$, $D_P$ as in (IP1) of Proposition~\ref{iv:inp:prime}.
\begin{enumerate}
\item[(T7)] (\emph{Moments.}) For $0\le i\le n$, $E\in\mathfrak E_P$ and $k\in\N$, $\operatorname{law}(G_i(E))$ is the centred Gaussian law of variance $\|G_i(E)\|^2$; in particular $\int u^{2k}\,d\operatorname{law}(G_i(E))\le(2k-1)!!\,\|G_i(E)\|^{2k}$.
\item[(T8)] (\emph{Partition points and centring.}) $(\mathfrak W'_P,F'_P)$, with the given action of $\mathcal G$, is a dense filtered space with partition points (Definition~\ref{mp:def:pspace}, including its density condition; the probability space $\Omega_0$ there is $\Omega$, with the same group $\mathcal G$), and $G_i(E)$ is centred for $0\le i\le n$ and $E\in\mathfrak E_P$: $\langle G_i(E),y\rangle\le0$ for every point $y$ of $\mathfrak W'_P$ with $h\cdot y=y$ for all $h\in\mathcal G$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(L_i)_i=(L^{P,l}_i)_i$ be the ladder of (IP1), so $G_i(E)=L_i(E^{[i]})$ with $E^{[i]}\in\mathfrak E^{(i)}_P$. For $i=0$, $G_0(E)=0$ by (T1); its law is the point mass at $0$, the centred Gaussian law of variance $0$, and $0$ is centred. Let
\[
 1\le i\le n,\qquad E\in\mathfrak E_P,\qquad E'=E^{[i]},\qquad x=G_i(E)=L_i(E').
\]

(T8) The first assertion is part of (IP1); $x$ is centred by (L1).

(T7) Put $\gamma=\gamma_{\eta_0,l}$, $\Xi=\Xi^i(E')$ and $\Delta=\Delta^i_\gamma(E')$, formed in $(\mathfrak W'_P,F'_P)$ with $D_P$. By Proposition~\ref{ex:prop:bd}(b), applied with $i$ in place of $n$ ($p\ge7$ by Lemma~\ref{lem:bertrand}), $\Xi$ has an opposite point. By (L4), $x\simeq_\Xi\Delta$, so $\operatorname{law}(x)=\operatorname{law}(\Delta)$ by Lemma~\ref{ex:inp:quot}(3), and $\|x\|=\|\Delta\|$ by Lemma~\ref{rp:lem:metric}(5).

The point $\Delta$ is measurable with respect to $E'$: if $g\cdot E'=E'$, then
\[
 g\cdot\delta_k(E')=\delta_k(g\cdot E')=\delta_k(E'),
\]
so $g$ fixes every term $\Gamma_\gamma(\delta_k(E'))$ by (D1), and $g$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)). Proposition~\ref{ex:prop:jnorm} (whose proof uses Proposition~\ref{ex:inp:dcone}), applied with $i\ge1$ in place of $n$, the dense filtered space with partition points $(\mathfrak W'_P,F'_P)$ and the digit filtration $D_P$ of (IP1), $\Sigma=\{\ast\}$, $E_\ast=E'$, $\delta_{\ast,k}=\gamma$ $(k<i)$ and $x_\ast=\Delta$ (as $\Delta\simeq_\Xi\Delta$), shows that $\Delta$ is normal.

Hence $\operatorname{law}(x)$ is the centred Gaussian law of variance $\|\Delta\|^2=\|x\|^2$, and
\[
 \int u^{2k}\,d\operatorname{law}(x)=(2k-1)!!\,\|x\|^{2k}\qquad(k\in\N).\qedhere
\]
\end{proof}

In \cite{AAC}, (T7) is a property of the mixed points $M_{j,\alpha}$ of (T2) (at $\alpha=1$, $M_{j,1}=G_{j+1}$), derived as above from the comparison (L4) with a digit sum and the Gaussian moments of digit sums; the centring in (T8) is the field (L1) of the ladder, as (S2) of Definition~\ref{mp:def:datum} is for the points of a Gaussian datum.

\begin{lemma}[Independence]\label{ib:lem:indep}
Let $(\mathfrak W^\circ,F^\circ)$ be a dense filtered space with partition points (Definition~\ref{mp:def:pspace}, including its density condition; the probability space is $\Omega$, with the group $\mathcal G$), $Z_3$ a random variable with finitely many values depending on a finite set, $Z$ a function of $Z_3$, $Z_2$ a variable independent of $Z_3$, $x\in\mathcal P(\mathfrak W^\circ)$ a centred point measurable with respect to $Z_2$, and $u\in\operatorname{Fix}(\mathcal G_{Z_3})\subseteq\mathcal P(\mathfrak W^\circ)$.

Then $P_Z(x\boxplus u)=P_Z(u)$. In particular, for $P\in\mathcal P_J$ and $(\mathfrak W^\circ,F^\circ)=(\mathfrak W'_P,F'_P)$, $P_Z\bigl(G_i(E')\boxplus u\bigr)=P_Z(u)$ for $E'\in\mathfrak E_P$ independent of $Z_3$ and $0\le i\le n$.
\end{lemma}

\begin{proof}
Put $v=x\boxplus u$ and $\mathcal C=\mathcal C_Z=\operatorname{Fix}(\mathcal G_Z)$. As $Z$ is a function of $Z_3$, $\mathcal G_{Z_3}\subseteq\mathcal G_Z$ and $\mathcal C\subseteq\operatorname{Fix}(\mathcal G_{Z_3})$. In the terms of Definition~\ref{ex:def:meas}: $u$ and every $c\in\mathcal C$ are measurable with respect to $Z_3$, and $x$ and $0$ are centred.

By Lemma~\ref{ex:inp:indep}, (PC3) of Definition~\ref{ex:def:pcalc} holds for $(\mathfrak W^\circ,F^\circ)$; its second identity for the independent variables $Z_2$, $Z_3$ and the points $(x,0,u,c)$, with $x\boxplus0=x$ centred, gives
\[
 \langle v,c\rangle=\langle x\boxplus u,0\boxplus c\rangle=\langle x,0\rangle+\langle u,c\rangle=\langle u,c\rangle\qquad(c\in\mathcal C).
\]
$\mathcal C$ is a closed cone (Lemma~\ref{ib:lem:cat}(1); $h\cdot$ commutes with $\boxplus$ and $\vartheta\cdot$), and $P_Z$ is the projection of Lemma~\ref{id:lem:proj} onto it. Let $p=P_Zv$, $p'=P_Zu$. By Lemma~\ref{id:lem:proj}(2),
\[
 \|p'\|^2=\langle u,p'\rangle=\langle v,p'\rangle\le\langle p,p'\rangle,\qquad \|p\|^2=\langle v,p\rangle=\langle u,p\rangle\le\langle p',p\rangle,
\]
so $\operatorname{dist}(p,p')^2=\|p\|^2+\|p'\|^2-2\langle p,p'\rangle\le0$. This proof uses only (PC3), Lemma~\ref{ib:lem:cat} and Lemma~\ref{id:lem:proj}. For the last assertion, $(\mathfrak W'_P,F'_P)$ is a dense filtered space with partition points by (T8), and $x=G_i(E')$ is measurable with respect to $E'$, since $h\cdot E'=E'$ implies $h\cdot x=G_i(h\cdot E')=x$ by (T1), and centred by (T8).
\end{proof}

For $P\in\mathcal P_J$, Lemma~\ref{ib:lem:indep} applies to $(\mathfrak W'_P,F'_P)$ by (T8); below it is used for these spaces unless another dense filtered space with partition points is named.

\begin{lemma}[Projection estimate]\label{ib:lem:proj}
In Lemma~\ref{ib:lem:split}(3), for $P\in\mathcal P_J$ and every $J^{-4}$-reduction $E$ of $L$, in $\mathcal P(\mathfrak W'_P)$,
\[
 \operatorname{dist}\Bigl(P_L\bigl(G_{j+1}(E_1+QE_2)\boxplus G_j(E_2)\bigr),\ G_{j+1}(E)\Bigr)\le2J^{-1}.
\]
\end{lemma}

\begin{proof}
$E_1+QE_2=E_0$. For $g\in\mathcal G_{Z_3}$, $g\cdot E_0=E_0$ ($E_0$ is a function of $Z_3$), so $u=G_{j+1}(E_0)\in\operatorname{Fix}(\mathcal G_{Z_3})$ by (T1). By Lemma~\ref{ib:lem:indep} with $Z=L$, $E'=E_2$, $i=j$ ($Z_3=(L,U')$ has finitely many values) and Lemma~\ref{rp:lem:inner}(2), $P_L(G_{j+1}(E_0)\boxplus G_j(E_2))=P_Lu$.

For $g\in\mathcal G_L$, $g\cdot(L\bmod m)=L\bmod m$, so $\Pr(g\cdot E_0\ne E_0)\le2\Pr(E_0\ne L\bmod m)\le4J^{-5}$, and $\operatorname{dist}(g\cdot u,u)=\operatorname{dist}(G_{j+1}(g\cdot E_0),G_{j+1}(E_0))\le J^{-1}$ by (T1) and Lemma~\ref{ib:lem:mod}. Lemma~\ref{ib:lem:cat}(2) gives $\operatorname{dist}(P_Lu,u)\le J^{-1}$, and $\operatorname{dist}(u,G_{j+1}(E))\le J^{-1}$ by Lemmas~\ref{ib:lem:split}(4) and~\ref{ib:lem:mod}.
\end{proof}

\begin{lemma}[Finite averaging]\label{ib:lem:avg}
Let $1\le c\le26$ be an integer, $\mathcal S\subseteq\mathcal G$ a finite subgroup, and $w$ a rational filtration with mean $0$, range $R\le l^c$ and $\deg_\Q w\le2J^2$. There are a rational filtration $w'$ with mean $0$, range at most $R+1$, $\deg_\Q w'\le\deg_\Q w+l^{13c+6}$, $\operatorname{dist}(w',P_{\mathcal S}w)\le l^{-c}$, and $B\subseteq\mathcal P_J$ with $|B|\le l^{-c}|\mathcal P_J|$ such that $\operatorname{dist}(w'_P,P_{\mathcal S}(w_P))\le l^{-c}$ in $\mathfrak F_P$ for $P\in\mathcal P_J\smallsetminus B$.
\end{lemma}

\begin{proof}
\emph{Random means.} Let $N=\lceil l^{5c+2}\rceil$. For $\mathbf g=(g_1,\dots,g_N)\in\mathcal S^N$ and a point $x$ (of $\mathcal P(\mathcal M_\Q)$ or of $\mathfrak F_P$) put $s_1=g_1\cdot x$, $s_i=s_{i-1}\boxplus g_i\cdot x$ and $m_i=\frac1i\cdot s_i$; by homogeneity, $m_i=\frac{i-1}i\cdot m_{i-1}\boxplus\frac1i\cdot g_i\cdot x$.

Let $b=P_{\mathcal S}x$ and $F$ as in Lemma~\ref{ib:lem:cat}(4). For $g_1,\dots,g_N$ independent and uniform in $\mathcal S$, \eqref{ib:eq:seg} with $s=\frac1i$, $a=m_{i-1}$, and Lemma~\ref{ib:lem:cat}(4) for $y=m_{i-1}$ give
\[
 \mathbb E\bigl[\operatorname{dist}(b,m_i)^2\mid g_1,\dots,g_{i-1}\bigr]\le\Bigl(1-\frac1i\Bigr)\operatorname{dist}(b,m_{i-1})^2+\frac{F(b)}i-\frac1i\Bigl(1-\frac1i\Bigr)\bigl(F(b)+\operatorname{dist}(b,m_{i-1})^2\bigr),
\]
i.e.\ $i^2\,\mathbb E\operatorname{dist}(b,m_i)^2\le(i-1)^2\,\mathbb E\operatorname{dist}(b,m_{i-1})^2+F(b)$; so
\[
 \mathbb E\operatorname{dist}(b,m_N)^2\le F(b)/N\le\|x\|^2/N.
\]
Apply this to $x=w$ and to $x=w_P$ $(P\in\mathcal P_J)$, with the same $\mathbf g$; as $\|w_P\|=\|w\|\le R$, some $\mathbf g$ satisfies
\[
 \operatorname{dist}(P_{\mathcal S}w,m_N(w))^2+\frac1{|\mathcal P_J|}\sum_{P\in\mathcal P_J}\operatorname{dist}\bigl(P_{\mathcal S}w_P,m_N(w_P)\bigr)^2\le\frac{2R^2}N\le2l^{-3c-2}.
\]
Hence $\operatorname{dist}(P_{\mathcal S}w,m_N(w))\le\frac12l^{-c}$, and $\operatorname{dist}(P_{\mathcal S}w_P,m_N(w_P))\le\frac12l^{-c}$ outside a set $B_1$ of at most $8l^{-c-2}|\mathcal P_J|$ primes.

\emph{Rational implementation.} Fix such $\mathbf g$ and let $M=\lceil6l^c\rceil\le7l^c$. Lemma~\ref{ib:lem:rnd} with $\vartheta=M$ gives $x_i$ with integer steps, range at most $MR+2\le R_0:=\lceil MR\rceil+2\le14l^{2c}$, $\deg_\Q x_i\le M\deg_\Q w$ and $\operatorname{dist}(x_i,M\cdot g_i\cdot w)\le1$. Put
\[
 \begin{gathered}
 \sigma_1=x_1,\qquad \sigma_k=\sigma_{k-1}+x_k,\qquad \tilde w=\frac1{NM}\cdot\sigma_N,\qquad \mu=\bar{\tilde w},\\
 w'=\tilde w-\mu.
 \end{gathered}
\]

For $2\le k\le N$, Lemma~\ref{ib:lem:boxQ}(1) with $R=kR_0$ (ranges at most $(k-1)R_0$ and $R_0$), by induction on $k$, shows that $\sigma_k$ has integer steps, range at most $kR_0$, and
\[
 \deg_\Q\sigma_k\le\deg_\Q\sigma_{k-1}+\deg_\Q x_k+8kR_0(4kR_0+1)\le\deg_\Q\sigma_{k-1}+M\deg_\Q w+40k^2R_0^2 ,
\]
as $8R(4R+1)\le40R^2$ for $R\ge1$ (as in Step~2 of the proof of Lemma~\ref{sg:inp:base}). Summing, with $\deg_\Q\sigma_1=\deg_\Q x_1\le M\deg_\Q w$, and using $40\sum_{k=2}^Nk^2\le\frac{40}6N(N+1)(2N+1)\le14N^3$ for $N\ge31$ (here $N\ge l^7\ge2^7$), for $1\le k\le N$,
\[
 \deg_\Q\sigma_k\le X_{\rm tot}:=NM\deg_\Q w+\sum_{2\le k\le N}40k^2R_0^2\le NM\deg_\Q w+14N^3R_0^2 .
\]
Hence
\[
 \deg_\Q w'\le\deg_\Q w+14N^2R_0^2/M\le\deg_\Q w+l^{13c+6}.
\]
By Lemma~\ref{rp:lem:inner}(5) and $\operatorname{dist}(x_i,M\cdot g_i\cdot w)\le1$, $\operatorname{dist}(\tilde w,m_N(w))\le\frac1M$; $m_N(w)$ has mean $0$, so $|\mu|\le\frac1M$, the range of $w'$ is at most $\frac{R_0}M+\frac1M\le R+1$, and, by \eqref{ib:eq:centre} for $y=m_N(w)$ and the triangle inequality, $\operatorname{dist}(w',P_{\mathcal S}w)\le\operatorname{dist}(w',m_N(w))+\operatorname{dist}(m_N(w),P_{\mathcal S}w)\le\frac1M+\frac12l^{-c}\le l^{-c}$.

For $1<k\le N$, Lemma~\ref{ib:lem:boxQ}(2) with $R=kR_0$, $\theta=1$ gives a set of at most $NR_0X_{\rm tot}/\log J\le J^3$ primes outside which $\operatorname{dist}((\sigma_k)_P,(\sigma_{k-1})_P\boxplus(x_k)_P)\le1$; here $NR_0\le30l^{7c+2}$, $X_{\rm tot}\le30l^{6c+2}J^2+30000\,l^{19c+6}$ and $l^{19c+6}\le J$. Let $B_2$ be the union over $k$; $|B_2|\le NJ^3\le J^4$.

For $P\notin B_2$, by ($\Phi$2) and induction, $\operatorname{dist}((\sigma_N)_P,\boxplus_i(x_i)_P)\le N-1$, and $\operatorname{dist}((x_i)_P,M\cdot g_i\cdot w_P)\le1$; hence
\[
 \operatorname{dist}(w'_P,m_N(w_P))\le\frac{N-1}{NM}+\frac1M+|\mu|\le\frac3M.
\]
With $B=B_1\cup B_2$, $|B|\le8l^{-c-2}|\mathcal P_J|+J^4\le l^{-c}|\mathcal P_J|$, and for $P\notin B$,
\[
 \operatorname{dist}(w'_P,P_{\mathcal S}w_P)\le\frac3M+\frac12l^{-c}\le l^{-c}.
\]
\end{proof}

\begin{lemma}[Truncation]\label{ib:lem:clip}
Let $V$ be a random integer of size $z'\ge\Delta$, $0\le i\le n$, $\varsigma<1$, $0\le e\le\frac12$, $y$ a rational filtration with mean $0$, and $B\subseteq\mathcal P_J$, $|B|\le\varsigma|\mathcal P_J|$, with $\operatorname{dist}(y_P,G_{P,l,i}(E))\le e$ for $P\notin B$ and all $J^{-4}$-reductions $E$ of $V$.

Then there is a rational filtration $y'$ with mean $0$, range at most $t+1$, $\deg_\Q y'\le\deg_\Q y$ and $\operatorname{dist}(y'_P,G_{P,l,i}(E))\le e+l^{-2}$ for the same $P$ and $E$.
\end{lemma}

\begin{proof}
Let $K=\lfloor t\rfloor$ and $T_K$ the truncation of Definition~\ref{sg:def:trunc} in $\mathcal M_\Q$ and in $\mathfrak W_P$. $T_Ky$ is a rational filtration (its steps are $W_\Q$, $0$ or steps of $y$), $(T_Ky)_P=T_K(y_P)$ as $\operatorname{red}_P$ maps $W_\Q,0$ to $\overline W_P,0$, and $\deg_\Q T_Ky\le\deg_\Q y$, since truncation replaces the integrand $-\deg_\Q(y_{\ge a})\ge0$ (D1) by $-\deg_\Q W_\Q=-\deg_\Q0=0$ for $a\notin(-K,K]$.

Let $x=G_{P,l,i}(E)$; $\|x\|^2=ih\le nt^{-2}\le1$ by (T1), $h\le t^{-2}$ (Lemma~\ref{ia:lem:consts}) and $n\le t$, $\bar x=0$ by Lemma~\ref{ia:lem:fields}(1), and $\operatorname{law}(x)=\operatorname{law}(G_i(E))$ satisfies (T7) of Lemma~\ref{ib:inp:fields}. By Lemma~\ref{sg:lem:trunc}(1), with $k=\lfloor t^2/8\rfloor$, $(2k+1)!!\le(2k+1)^{k+1}$ and $\frac{2k+1}{K^2}\le\frac13$,
\[
\begin{aligned}
 \operatorname{dist}(T_Kx,x)^2&=\int(|u|-K)_+^2\,d\operatorname{law}(x)\le K^{-2k}\int u^{2k+2}\,d\operatorname{law}(x)\\
 &\le(2k+1)\Bigl(\frac{2k+1}{K^2}\Bigr)^k\le t^23^{1-t^2/8}\le e^{-t}\le\tfrac14l^{-4},
\end{aligned}
\]
as $4\log l\le\frac4{530}\log J\le t-\log4$ (Lemma~\ref{iv:lem:consts}(1),(3)). As $T_K$ is $1$-Lipschitz, $\operatorname{dist}(T_K(y_P),x)\le e+\frac12l^{-2}$. Let $\mu$ be the mean of $T_Ky$ and $y'=T_Ky-\mu$. As $\varsigma<1$ there is $P\in\mathcal P_J\smallsetminus B$, and by Lemma~\ref{ib:lem:mod} a $J^{-4}$-reduction $E$ of $V$ there; $\operatorname{law}((T_Ky)_P)=\operatorname{law}(T_Ky)$, so $|\mu|\le e+\frac12l^{-2}\le1$ by \eqref{ib:eq:centre}.

Thus $y'$ has mean $0$, range at most $K+1\le t+1$, $\deg_\Q y'=\deg_\Q T_Ky$, and $\operatorname{dist}(y'_P,x)\le\operatorname{dist}(T_K(y_P),x)\le e+l^{-2}$ by \eqref{ib:eq:centre}.
\end{proof}

\begin{lemma}[Change of the random integer]\label{ib:lem:repr}
Let $0\le i\le n$, $z'\ge\Delta$, $L$ a random integer of size $z'$, $y$ a rational filtration with mean $0$, range at most $t+1$ and $\deg_\Q y\le D$, and $B\subseteq\mathcal P_J$, $|B|\le\varsigma|\mathcal P_J|$, with $\operatorname{dist}(y_P,G_{P,l,i}(E))\le e$ for $P\notin B$ and all $J^{-4}$-reductions $E$ of $L$. If $\varsigma\le\varepsilon$ and $e+l^{-1}\le\varepsilon$, then $\mathcal L_{l,i}(z',\varepsilon,D)$.
\end{lemma}

\begin{proof}
Let $V$ be a random integer of size $z'$. The laws of $L$ and $V$ are rational, with finite support, and $\|\operatorname{law}(L)-\operatorname{law}(V)\|\le2J^{-5}$. Lemma~\ref{lem:tv}(3), with a coordinate independent of $L$, gives $V'=\phi(L,U'')$ with the law of $V$, depending on a finite set, and $\Pr(V'\ne L)\le2J^{-5}$.

By (H2) of Proposition~\ref{c0:prop:model} there is $\gamma\in\mathcal G$ with $\gamma\cdot V'=V$. Put $y'=\gamma\cdot y$: a rational filtration with mean $0$, range at most $t+1$, $\deg_\Q y'\le D$. Let $P\notin B$ and $E$ a $J^{-4}$-reduction of $V$.

Then $\gamma^{-1}\cdot E$ is a $J^{-4}$-reduction of $V'$; by Lemma~\ref{ib:lem:mod}, $L$ has a $J^{-4}$-reduction $E_0$ with closeness $2J^{-5}$, and $\Pr(E_0\ne\gamma^{-1}\cdot E)\le2J^{-5}+2J^{-5}+J^{-4}\le2J^{-4}$. By (T1), the equivariance of $\varphi_P$ and Lemma~\ref{ib:lem:mod},
\[
 \operatorname{dist}\bigl(y'_P,G_{P,l,i}(E)\bigr)=\operatorname{dist}\bigl(y_P,G_{P,l,i}(\gamma^{-1}\cdot E)\bigr)\le e+J^{-1}\le\varepsilon .
\]
As $|B|\le\varepsilon|\mathcal P_J|$, $y'$ and $B$ are as required in Definition~\ref{iv:def:L}.
\end{proof}

\begin{proposition}[Recovery]\label{ib:prop:recover}
Let $X,Y,L$ and $(E^P_1,E^P_2)_{P\in\mathcal P_J}$ be as in Lemma~\ref{ib:lem:split}. Let $w$ be a rational filtration with mean $0$, range at most $l^4$ and $\deg_\Q w\le D\le2J^2$, and $B\subseteq\mathcal P_J$ with $|B|\le\varsigma|\mathcal P_J|$ such that
\[
 \operatorname{dist}\Bigl(w_P,\ \varphi_{P*}\bigl(G_{j+1}(E^P_1+QE^P_2)\boxplus G_j(E^P_2)\bigr)\Bigr)\le e\qquad(P\in\mathcal P_J\smallsetminus B).
\]
If $\varsigma+l^{-1}\le\varepsilon$, $e+4l^{-1}\le\varepsilon$ and $\varepsilon\le\frac12$, then $\mathcal L_{l,j+1}(z,\varepsilon,D+l^{60})$.
\end{proposition}

\begin{proof}
Put
\[
 u_P=G_{j+1}(E^P_1+QE^P_2)\boxplus G_j(E^P_2)\in\mathcal P(\mathfrak W'_P).
\]
By Lemma~\ref{ib:lem:cat}(3), applied in each $\mathcal P(\mathfrak W'_P)$ to the increasing finite subgroups $\mathcal G_L\cap\mathcal G_{U_i}$ of the remark after Lemma~\ref{ib:lem:cat}, and as $\mathcal P_J$ is finite, $\mathcal S=\mathcal G_L\cap\mathcal G_{U_i}$ with $i$ at least the maximum over $P\in\mathcal P_J$ of the indices obtained for $u_P$ is a finite subgroup $\mathcal S\subseteq\mathcal G_L$ with $\operatorname{dist}(P'_{\mathcal S}u_P,P'_Lu_P)\le l^{-4}$ for all $P\in\mathcal P_J$ ($P'$: projections in $\mathcal P(\mathfrak W'_P)$).

Lemma~\ref{ib:lem:avg} with $c=4$ gives $w'$ with mean $0$, range at most $l^4+1$, $\deg_\Q w'\le D+l^{58}$, and $B'$, $|B'|\le l^{-4}|\mathcal P_J|$. Let $P\notin B\cup B'$ and $E$ a $J^{-4}$-reduction of $L$. By Lemma~\ref{ib:lem:cat}(1),(5) and Lemma~\ref{ib:lem:proj},
\[
\begin{aligned}
 \operatorname{dist}(w'_P,G_{P,l,j+1}(E))&\le\operatorname{dist}(w'_P,P_{\mathcal S}w_P)+\operatorname{dist}(P_{\mathcal S}w_P,P_{\mathcal S}\varphi_{P*}u_P)\\
 &\quad+\operatorname{dist}(P'_{\mathcal S}u_P,P'_Lu_P)+\operatorname{dist}(P'_Lu_P,G_{j+1}(E))\\
 &\le l^{-4}+e+l^{-4}+2J^{-1}\le e+3l^{-4},
\end{aligned}
\]
where the last two distances are computed in $\mathcal P(\mathfrak W'_P)$, $\varphi_{P*}$ being an isometry with $\varphi_{P*}P'_{\mathcal S}=P_{\mathcal S}\varphi_{P*}$.
By Lemma~\ref{ib:lem:split}(1), $L$ has size $z\ge\Delta$. As $\varsigma+l^{-4}<1$ and $e+3l^{-4}\le\frac12$, Lemma~\ref{ib:lem:clip} gives $y$ with mean $0$, range at most $t+1$, $\deg_\Q y\le D+l^{58}$ and $\operatorname{dist}(y_P,G_{P,l,j+1}(E))\le e+3l^{-4}+l^{-2}$ for $P\notin B\cup B'$.

Lemma~\ref{ib:lem:repr} with $\varsigma+l^{-4}\le\varepsilon$ and $e+3l^{-4}+l^{-2}+l^{-1}\le e+4l^{-1}\le\varepsilon$ gives $\mathcal L_{l,j+1}(z,\varepsilon,D+l^{58})$, hence the claim (monotonicity after Definition~\ref{iv:def:L}).
\end{proof}

\begin{remark}\label{ib:rem:use}
In the proof of Proposition~\ref{iv:inp:step}, Lemma~\ref{ib:lem:split} is applied with $X,Y$ chosen on disjoint coordinates as there; $\mathcal L_{l,j+1}(z_1,e_1,D')$ and $\mathcal L_{l,j}(z_2,e_2,D'')$ at $V=X$, $V=Y$ give the hypotheses of Lemma~\ref{ib:lem:nodes}.

Its conclusions (1)--(3), with $\operatorname{dist}((z_v-\bar z_v)_P,\omega_v\cdot(y_v)_P)\le2$ (reduction is $1$-Lipschitz and commutes with translation), are the hypotheses of Lemma~\ref{ia:lem:stable} with $r_0=2$, $e=c_l(e_1+e_2)+6$, of Lemma~\ref{ia:lem:num} with $\varepsilon=e_1+e_2\le2t^{-5}$, and of Corollary~\ref{ic:cor:heightAAC} with $k=k_\ast+2\le l$, $R\le l^2$ and $\sum_v\deg_\Q z_v\le J^4$ (by $D',D''\le\frac12J^2$).

The filtration $w$ of Proposition~\ref{ib:prop:recover} is obtained in the proof of Proposition~\ref{iv:inp:step} from the value of the rational pencil at $Q$, with range at most $l^4$, degree at most $D=D'+D''+\sigma_l\log Q+l^{21}\le2J^2$ and error $e=e_1+e_2+\frac72u$ outside at most $(e_1+e_2+3l^{-1})|\mathcal P_J|$ primes; as $4l^{-1}\le\frac12u$ (Lemma~\ref{st:lem:consts}(2)), Proposition~\ref{ib:prop:recover} with $\varepsilon=e_1+e_2+4u$ gives $\mathcal L_{l,j+1}(z,\varepsilon,D+l^{60})$, and $D+l^{60}\le D'+D''+\sigma_l\log Q_z+l^{219}$.
\end{remark}

\subsection{The height of a pencil at a positive integer}\label{ic:sss:height}
We prove the sharp bound for the degree of the value of a pencil at a positive integer $u$ (Lemma~\ref{ic:lem:height}): in the slope inequality of Lemma~\ref{c0:L7:lem:slope}, translated to the point $u$ as in Lemma~\ref{c0:lem:pencildeg}, the term $\log u$ has the coefficient $29(kR)^2$; here it has the coefficient $\|\bar h\|(\sum_v\|\bar z_v\|-\|\bar h\|)$, $h=C(u)$.

Lemma~\ref{ic:lem:height} gives Proposition~\ref{an:inp:arch}; Corollary~\ref{ic:cor:heightQ} is the same bound for the rational pencils of the filtrations of \S\ref{iv:sss:defs}, and Lemma~\ref{ic:lem:heightred} the comparison of the reduction of the value at $Q$ with the projective interpolation at the primes of $\mathcal P_J$, from the fibre theorem (Proposition~\ref{bt:prop:fibre}); Corollary~\ref{ic:cor:heightAAC} is its form for the nodes $0,-1,\dots,1-k$ with at most $2l^{-1}|\mathcal P_J|$ exceptional primes, by the translation of nodes (Lemma~\ref{ic:lem:translate}).

The proof follows the slope inequality step by step, with three changes: the evaluation $\operatorname{ev}_u$ replaces the coordinate projection $\operatorname{ev}_0$, and the contribution of its entries $u^j$ is bounded through the normalized length of the image only (Lemma~\ref{ic:lem:excess}); the kernel $(X-u)W_{e-1}$ of $\operatorname{ev}_u$ on $W_e$ has degree at most $\deg_FW_{e-1}-\lambda_F(W_{e-1})\log u$ (Lemma~\ref{ic:lem:mult}); and the local defects of $\operatorname{ev}_u$ at the primes $\ell\mid u-N_v$ are bounded below through the points $\nu_\ell(v_\ell(u-N_v)\bar z_v)$ of the building at $\ell$ (Lemma~\ref{ic:lem:local}). The spaces $W_e$ are those of the nodes $N_v$, so the archimedean error involves $\log(2H)$, $|N_v|\le H$, and not $\log u$.

Throughout, (E0) of Proposition~\ref{inp:engchar0} is assumed, with the number field model of Definition~\ref{c0:def:nfmodel}, $\deg_F$, $\lambda_F$, $\delta^F_\ell$, $\delta_F$ and $t^\flat$ as in \S\ref{c0:sss:L7}; for $S\in\mathcal D_F(\iota)$ we write $\operatorname{loc}_\ell(S)$ for its integral object at $\ell$ in $\mathcal D_\ell(\iota\times[d])$ and $tS=t^\flat S$.

For an integer matrix $t$ we put $|t|=\max(1,\max_{k,i}|t_{ki}|)$ and $w(t)=\sum_k\log(1+\#\{i:t_{ki}\ne0\})$, as in (D4). The local length categories satisfy (C1)--(C6); $\operatorname{rel}_\ell$ is nondecreasing in the first and nonincreasing in the second argument and satisfies the triangle inequality (proof of Proposition~\ref{bt:prop:chains}).

Put $L_0=\operatorname{loc}_\ell(0)$ for $0\in\mathcal D_F(\{1\})$; by (RM2), $\operatorname{loc}_\ell(0)=L_0^\iota$ for $0\in\mathcal D_F(\iota)$, and for $S\in\mathcal D_F(\iota)$ and $0\ne q\in\Z$
\begin{equation}\label{ic:eq:L0}
 \operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell S,q\operatorname{loc}_\ell S\bigr)=d\,v_\ell(q)\,\lambda_F(S),\qquad L_0^\iota\subseteq qL_0^\iota\subseteq q\operatorname{loc}_\ell(S),
\end{equation}
the first by the scalar formula of (RM2) with $\lambda_\Q=d\lambda_F$, the second by the first for $S=0$, (C2) and monotonicity of $\operatorname{loc}_\ell$.

\emph{Polynomials.} We use the notation of \S\ref{c0:sss:L7} for polynomials with coefficients in $W_F$. For $j\ge1$ and an integer $u\ge1$ let $m_j\in\Z^{[j+1]\times[j]}$, $s_j\in\Z^{[j]\times[j+1]}$ and $t_j\in\Z^{[j]\times[j+1]}$ be the matrices of
\[
\begin{gathered}
 m_j(Q)=(X-u)Q,\qquad s_j(P)_i=\sum_{i<i'\le j}u^{i'-i-1}p_{i'},\\
 t_j(P)_i=-\sum_{0\le i'\le i}u^{j-1-i+i'}p_{i'}\qquad(0\le i<j).
\end{gathered}
\]
For $P=m_j(Q)$, $p_{i'}=q_{i'-1}-uq_{i'}$ ($q_{-1}=q_j=0$), and the two sums telescope:
\begin{equation}\label{ic:eq:inverse}
 s_jm_j=1_{[j]},\qquad t_jm_j=u^j\,1_{[j]},\qquad |t_j|\le u^{j-1}.
\end{equation}
Indeed $\sum_{i<i'\le j}u^{i'-i-1}(q_{i'-1}-uq_{i'})=q_i-u^{j-i}q_j=q_i$ and $-\sum_{i'\le i}u^{j-1-i+i'}(q_{i'-1}-uq_{i'})=u^jq_i-u^{j-1-i}q_{-1}=u^jq_i$. The matrix $\operatorname{ev}_u\in\Z^{\{1\}\times[e]}$ has the entries $u^i$ $(i<e)$, so $|\operatorname{ev}_u|\le u^{e-1}$.

\begin{lemma}[Excess of an integer matrix]\label{ic:lem:excess}
Let $S\in\mathrm{St}_F(\iota)$, $t\in\Z^{\kappa\times\iota}$ and $q\ge1$ an integer with $|t|\le q$, and put $K=S\cap t^{-1}0$. Then
\[
 \deg_FS+\delta_F(t,S)\le\deg_FK+\deg_F(tS)+\lambda_F(tS)\log q+|\kappa|\log(1+|\iota|)+(2|\iota|+|\kappa|)\log2 .
\]
\end{lemma}

\begin{proof}
Let $g=\binom{t}{q1_\iota}\in\Z^{(\kappa\sqcup\iota)\times\iota}$. Then $g$ is injective, $|g|\le q$ and $w(g)\le|\kappa|\log(1+|\iota|)+|\iota|\log2$. Let $\pi$ be the projection to $W_F^\kappa$ and $j$ the inclusion of $W_F^\iota$, so that $\pi g=t$, $\pi(gS)=tS$ and $j^{-1}(gS)=\{qs:s\in S,\ ts=0\}=qK=K$. By (DF3) for $g$ and (DF4) for $gS$ with $\iota_1=\kappa$,
\[
 \deg_FS+\delta_F(g,S)-\lambda_F(S)\log q-w(g)\le\deg_F(gS)\le\deg_FK+\deg_F(tS)-\delta_F(\pi,gS)+(|\kappa|+|\iota|)\log2 .
\]
As $\lambda_F(S)=\lambda_F(K)+\lambda_F(tS)$ (Lemma~\ref{c0:lem:lambda}(4), as $K=S\cap t^{-1}0$), this gives
\[
\begin{aligned}
 &\deg_FS+\bigl(\delta_F(\pi,gS)+\delta_F(g,S)-\lambda_F(K)\log q\bigr)\\
 &\qquad\le\deg_FK+\deg_F(tS)+\lambda_F(tS)\log q+w(g)+(|\kappa|+|\iota|)\log2,
\end{aligned}
\]
and $w(g)+(|\kappa|+|\iota|)\log2\le|\kappa|\log(1+|\iota|)+(2|\iota|+|\kappa|)\log2$. Hence it suffices to show
\begin{equation}\label{ic:eq:excesslocal}
 \delta_F(t,S)+\lambda_F(K)\log q\le\delta_F(\pi,gS)+\delta_F(g,S).
\end{equation}
Fix $\ell$; write $\operatorname{loc}=\operatorname{loc}_\ell$, $\operatorname{rel}=\operatorname{rel}_\ell$, all matrices acting through $\flat$, and put $L=\operatorname{loc}(S)$, $A=\operatorname{loc}(gS)$, $B=gL\subseteq A$ and $B''=B+\ker\pi=\pi^{-1}\pi B$. By (C3), (C4) and (C5),
\[
 \operatorname{rel}(A,B)=\operatorname{rel}(A,B'')+\operatorname{rel}(A\cap B'',B),\qquad \operatorname{rel}(A,B'')=\operatorname{rel}(\pi A+\pi B,\pi B)=\operatorname{rel}(\pi A,\pi B).
\]
Now $jK=0\oplus K\subseteq gS$, so $j\operatorname{loc}(K)\subseteq\operatorname{loc}(gS)\cap\ker\pi\subseteq A\cap B''$ by (RM2). Moreover $j^{-1}B=\{qx:x\in L,\ tx=0\}\subseteq q\operatorname{loc}(K)$, as $L\cap t^{-1}0\subseteq L\cap t^{-1}L_0^\kappa=\operatorname{loc}(S\cap t^{-1}0)$ by (RM2). By monotonicity, (C5) and \eqref{ic:eq:L0},
\[
 \operatorname{rel}(A\cap B'',B)\ge\operatorname{rel}\bigl(j\operatorname{loc}(K)+B,B\bigr)=\operatorname{rel}\bigl(\operatorname{loc}(K),j^{-1}B\bigr)\ge\operatorname{rel}\bigl(\operatorname{loc}(K),q\operatorname{loc}(K)\bigr)=d\,v_\ell(q)\lambda_F(K).
\]
As $\pi A\subseteq\operatorname{loc}(tS)$ and $\pi B=tL$, the triangle inequality gives
\[
 \operatorname{rel}\bigl(\operatorname{loc}(tS),tL\bigr)\le\operatorname{rel}\bigl(\operatorname{loc}(tS),\pi A\bigr)+\operatorname{rel}(\pi A,\pi B)\le d\,\delta^F_\ell(\pi,gS)+d\,\delta^F_\ell(g,S)-d\,v_\ell(q)\lambda_F(K),
\]
where $\operatorname{rel}(A,B)=d\,\delta^F_\ell(g,S)<\infty$ by (DF3). Divide by $d$, multiply by $\log\ell$ and sum over $\ell$, with $\sum_\ell v_\ell(q)\log\ell=\log q$.
\end{proof}

\begin{lemma}[Multiplication by $X-u$]\label{ic:lem:mult}
Let $j\ge1$, $u\ge1$ an integer and $S\in\mathrm{St}_F([j])$. Then $m_jS\in\mathrm{St}_F([j+1])$, $\lambda_F(m_jS)=\lambda_F(S)$ and
\[
 \deg_F(m_jS)\le\deg_FS-\lambda_F(S)\log u+j\log(j+2)+(3j+2)\log2 .
\]
\end{lemma}

\begin{proof}
$m_j$ is injective by \eqref{ic:eq:inverse}, so $\lambda_F(m_jS)=\lambda_F(S)$. Apply Lemma~\ref{ic:lem:excess} to $m_jS$, $t_j$ and $q=u^{j-1}$: by \eqref{ic:eq:inverse}, $t_jm_jS=u^jS=S$ and
\[
 m_jS\cap t_j^{-1}0=m_j(S\cap(u^j1)^{-1}0)=0,
\]
so with (DF1)
\[
 \deg_F(m_jS)+\delta_F(t_j,m_jS)\le\deg_FS+(j-1)\lambda_F(S)\log u+j\log(j+2)+(3j+2)\log2 .
\]
It remains to show $\delta_F(t_j,m_jS)\ge j\lambda_F(S)\log u$. Fix $\ell$ and put $r=1-m_js_j$, so that $rm_j=0$. For $y\in\operatorname{loc}_\ell(m_jS)$, (RM2) gives $s_jy\in\operatorname{loc}_\ell(s_jm_jS)=\operatorname{loc}_\ell(S)$ and $ry\in\operatorname{loc}_\ell(rm_jS)=L_0^{[j+1]\times[d]}$; hence, with $y=m_js_jy+ry$, \eqref{ic:eq:inverse}, (RM2) and \eqref{ic:eq:L0},
\[
 t_jy=u^js_jy+t_jry\in u^j\operatorname{loc}_\ell(S)+L_0^{[j]\times[d]}=u^j\operatorname{loc}_\ell(S).
\]
So $t_j\operatorname{loc}_\ell(m_jS)\subseteq u^j\operatorname{loc}_\ell(S)$, and as $\operatorname{loc}_\ell(t_jm_jS)=\operatorname{loc}_\ell(S)$,
\[
 d\,\delta^F_\ell(t_j,m_jS)=\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell S,t_j\operatorname{loc}_\ell(m_jS)\bigr)\ge\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell S,u^j\operatorname{loc}_\ell S\bigr)=d\,j\,v_\ell(u)\lambda_F(S).
\]
Multiply by $\log\ell/d$ and sum over $\ell$.
\end{proof}

\emph{Pencils with a node at $0$.} Let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct integers with $|N_v|\le H$ (the value $N_v=0$ is allowed), $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, and let $W_e$ $(e\in\N)$ and $C(a)$ $(a\in\OO_F\setminus\{N_v\})$ be defined by the formulas of Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$.

The proofs of Lemma~\ref{c0:L7:lem:pencil}(1), (2) and of Step~2 of the proof of Lemma~\ref{c0:L7:lem:slope} do not use $N_v\ne0$; so $W_e\in\mathrm{St}_F([e])$, $C(a)\in\mathfrak F^{\rm st}$ is $x$-bounded with integer steps, $x=kR$, $C(a)_{\ge x-j}=\operatorname{ev}_aW_{j+1}$ $(j\ge0)$, and
\begin{equation}\label{ic:eq:W2x}
 -\deg_FW_{2x}\le\sum_{v=1}^k\deg z_v+8x^2\log(2H)+14x\log2+2x\log(2x+2).
\end{equation}
For a simple $y\in\mathfrak F$ we use $\operatorname m(y)=\int v\,d\operatorname{law}(y)$, $\|y\|^2=\int v^2\,d\operatorname{law}(y)$ and $\|\bar y\|^2=\|y\|^2-\operatorname m(y)^2$ ((F1) of Proposition~\ref{bt:prop:F}). If $y$ is $R'$-bounded with integer steps and $\eta(m)=\lambda(y_{\ge m})$, then $\operatorname{law}(y)$ has the mass $\eta(m)-\eta(m+1)$ at $m\in[-R',R']$, and summation by parts gives
\begin{equation}\label{ic:eq:moments}
 \operatorname m(y)=\sum_{m=1-R'}^{R'}\eta(m)-R',\qquad \|y\|^2=R'^2+\sum_{m=1-R'}^{R'}(2m-1)\eta(m),\qquad |\operatorname m(y)|\le R',\quad \|\bar y\|\le R'.
\end{equation}

\begin{lemma}[The spaces $W_e$ at $u$]\label{ic:lem:spaces}
In this situation let $u\ge1$ be an integer with $u\notin\{N_1,\dots,N_k\}$, $h=C(u)$ and $\eta_j=\lambda_F(h_{\ge x-j})$ $(j\ge0)$. For $e\ge1$:
\begin{enumerate}
\item $\operatorname{ev}_uW_e=h_{\ge x+1-e}$ and $W_e\cap\operatorname{ev}_u^{-1}0=m_{e-1}W_{e-1}$ (with $m_0W_0=0$);
\item $\lambda_F(W_e)=\sum_{i<e}\eta_i$,
\[
 \sum_{j<2x}\bigl(\lambda_F(W_j)-j\eta_j\bigr)=\|h\|^2-x^2,
\]
and $\operatorname m(h)=\sum_v\operatorname m(z_v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first assertion is Lemma~\ref{c0:L7:lem:pencil}(2) with $a=u$. If $Q\in W_{e-1}$, then $(X-u)Q\in W_e$ by Lemma~\ref{c0:L7:lem:pencil}(1), and it vanishes at $u$. Conversely let $P\in W_e$ with $P(u)=0$. Then $P=(X-u)Q$ with $Q\in W_F^{[e-1]}$, and $X-u=(N_v-u)+(X-N_v)$ gives $c_i(P;N_v)=(N_v-u)c_i(Q;N_v)+c_{i-1}(Q;N_v)$ ($c_{-1}=0$), so
\[
 c_i(Q;N_v)=(N_v-u)^{-1}\bigl(c_i(P;N_v)-c_{i-1}(Q;N_v)\bigr)\qquad(0\le i<e-1),
\]
and induction on $i$ gives $c_i(Q;N_v)\in(z_v)_{\ge R-i}$, as $(z_v)_{\ge R-i+1}\subseteq(z_v)_{\ge R-i}$ and $N_v\ne u$. So $Q\in W_{e-1}$.

(2) By (1), Lemma~\ref{c0:lem:lambda}(4) for $\operatorname{ev}_u$ and Lemma~\ref{ic:lem:mult},
\[
 \lambda_F(W_e)=\lambda_F(m_{e-1}W_{e-1})+\eta_{e-1}=\lambda_F(W_{e-1})+\eta_{e-1},
\]
and $\lambda_F(W_0)=0$. Hence, by \eqref{ic:eq:moments} for $h$ with $R'=x$ and $m=x-i$,
\[
 \sum_{j<2x}\Bigl(\sum_{i<j}\eta_i-j\eta_j\Bigr)=\sum_{i<2x}(2x-1-2i)\eta_i=\|h\|^2-x^2 .
\]
In Step~2 of the proof of Lemma~\ref{c0:L7:lem:slope}, $W_{2x}=t^{-1}\Lambda$ with $t$ square and injective, so $\lambda_F(W_{2x})=\lambda_F(\Lambda)=\sum_v\sum_{i<2R}\lambda_F((z_v)_{\ge R-i})=\sum_v(R+\operatorname m(z_v))$ by Lemma~\ref{c0:lem:lambda}(5) and \eqref{ic:eq:moments}. Also $\lambda_F(W_{2x})=\sum_{i<2x}\eta_i=x+\operatorname m(h)$. As $x=kR$, $\operatorname m(h)=\sum_v\operatorname m(z_v)$.
\end{proof}

\begin{lemma}[Local defects of the evaluation]\label{ic:lem:local}
In the situation of Lemma~\ref{ic:lem:spaces}, let $1\le v\le k$, $\ell$ a prime and $a=v_\ell(u-N_v)$. Then $\lambda_\ell(\nu_\ell(a\bar z_v))=0$, $\operatorname{dist}(\nu_\ell(a\bar z_v),o_\ell)=a\|\bar z_v\|$ and
\[
 \sum_{j<2x}\delta^F_\ell\bigl(\operatorname{ev}_u,W_{j+1}\bigr)\ge a\bigl(R-\operatorname m(z_v)\bigr)\bigl(x+\operatorname m(h)\bigr)-a\,\|\bar z_v\|\,\|\bar h\| .
\]
Here $X_\ell$, $o_\ell$, $\lambda_\ell$, $\nu_\ell$ and $b$ are the objects of \S\ref{ss:building} at the prime $\ell$ (Remark~\ref{bt:rem:anyprime}).
\end{lemma}

\begin{proof}
The first two assertions are (N) of Proposition~\ref{bt:prop:nu} at $\ell$, as $\operatorname m(a\bar z_v)=0$. Put $u_v=u-N_v=\ell^aw$ with $\ell\nmid w$, $B_i=\operatorname{loc}_\ell((z_v)_{\ge R-i})$ $(i\in\Z)$, and fix $0\le j<2x$, $e=j+1$, $T=h_{\ge x-j}=\operatorname{ev}_uW_e$. For an object $B=\operatorname{loc}_\ell(S')$, $wB\subseteq\operatorname{loc}_\ell(wS')=B$ by (RM2) and $B\subseteq wB$ by \eqref{ic:eq:L0} and (C2); so $u_v^iB_i=\ell^{ai}B_i$.

If $a=0$, the right side of the inequality is $0$, and each $\delta^F_\ell(\operatorname{ev}_u,W_{j+1})\ge0$, since by definition $\delta^F_\ell=d^{-1}\operatorname{rel}_\ell\ge0$; let $a\ge1$.

\emph{Step 1: an inclusion.} Let $\tau\in\Z^{[e]\times[e]}$ be the matrix of $P\mapsto(c_i(P;N_v))_{i<e}$ and $\epsilon_i$ the projection to the coordinate $i$. Then $\operatorname{ev}_u=\sum_{i<e}u_v^i\epsilon_i\tau$, since $P(u)=\sum_ic_i(P;N_v)u_v^i$, and $\tau W_e\subseteq\bigoplus_{i<e}(z_v)_{\ge R-i}$. By (RM2),
\[
 \operatorname{ev}_u\operatorname{loc}_\ell(W_e)\subseteq\sum_{i<e}u_v^i\epsilon_i\operatorname{loc}_\ell(\tau W_e)\subseteq N:=\sum_{0\le i\le j}\ell^{ai}B_i .
\]
Let
\[
 n=\nu_\ell(a\bar z_v),\qquad n'=s_{a(R-\operatorname m(z_v))}n.
\]
As $a\bar z_v=a z_v-a\operatorname m(z_v)$ and $\nu(y+c)=s_{-c}\nu(y)$, $n'=s_{aR}\nu_\ell(az_v)$, and by Definition~\ref{bt:def:nu} (with the sum over all $c\in\R$; the terms $c=-ai$, $0\le i\le j$)
\[
 n'_0=\nu_\ell(az_v-aR)_0=\sum_{c\in\R}\ell^{\lceil-c\rceil}\operatorname{loc}_\ell\bigl((z_v)_{\ge R+c/a}\bigr)\supseteq\sum_{0\le i\le j}\ell^{ai}B_i=N .
\]

\emph{Step 2: the defect of one step.} By Step~1, $\operatorname{rel}_\ell$ nonincreasing in the second argument, $(T_\ell)_r=\ell\operatorname{loc}_\ell(T)$ and $n'_r\supseteq n'_1=\ell n'_0$ for $0<r\le1$, and Lemma~\ref{bt:lem:chainrel}(1) at $\ell$,
\[
 d\,\delta^F_\ell(\operatorname{ev}_u,W_e)=\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell T,\operatorname{ev}_u\operatorname{loc}_\ell W_e\bigr)\ge\operatorname{rel}_\ell(\operatorname{loc}_\ell T,n'_0)=\operatorname{rel}_\ell(\ell\operatorname{loc}_\ell T,\ell n'_0)\ge\operatorname{rel}_\ell\bigl((T_\ell)_r,n'_r\bigr).
\]
Integrating over $r\in(0,1]$ and using (S1), $\delta^F_\ell(\operatorname{ev}_u,W_e)\ge\operatorname{rel}(T_\ell,n')=\operatorname{rel}(s_{-\varphi_0}T_\ell,n)$ with $\varphi_0=a(R-\operatorname m(z_v))\ge0$ \eqref{ic:eq:moments}.

The function $f(\varphi)=\varphi\lambda(T)-\operatorname{rel}(s_{-\varphi}T_\ell,n)$ is nondecreasing, as for $\varphi'\ge\varphi$ the triangle inequality, (S1) and (S2) give $\operatorname{rel}(s_{-\varphi'}T_\ell,n)\le(\varphi'-\varphi)\lambda(T)+\operatorname{rel}(s_{-\varphi}T_\ell,n)$; so $b(T_\ell;n)=\lim_{\varphi\to\infty}f(\varphi)\ge f(\varphi_0)$, i.e.
\[
 \delta^F_\ell\bigl(\operatorname{ev}_u,W_{j+1}\bigr)\ge a\bigl(R-\operatorname m(z_v)\bigr)\eta_j-b\bigl((h_{\ge x-j})_\ell;n\bigr).
\]

\emph{Step 3: the sum.} By Lemma~\ref{bt:lem:bprops}(1) ($\lambda_\ell(n)=0$), (X1) and the integer steps of $h$,
\[
 \sum_{j<2x}b\bigl((h_{\ge x-j})_\ell;n\bigr)=\sum_{m=1-x}^xb\bigl((h_{\ge m})_\ell;n\bigr)=b(h;n).
\]
By (Bo) of Proposition~\ref{bt:prop:nu}, $b(h;o_\ell)=0$ and $\lambda_\ell(o_\ell)=0$, so Lemma~\ref{bt:lem:bprops}(4) gives $b(h;n)\le\|\bar h\|\operatorname{dist}(n,o_\ell)=a\|\bar z_v\|\|\bar h\|$. With $\sum_{j<2x}\eta_j=x+\operatorname m(h)$ \eqref{ic:eq:moments}, summing Step~2 over $j$ gives the claim. (Lemma~\ref{bt:lem:bprops} uses only (X1), (X2), which hold at $\ell$ by Proposition~\ref{bt:prop:building} and Remark~\ref{bt:rem:anyprime}.)
\end{proof}

\begin{lemma}[Height of a pencil at a positive integer]\label{ic:lem:height}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct integers with $-H\le N_v\le0$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, $C$ the pencil through the $z_v$ at the nodes $N_v$ (Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$, the node $0$ allowed), $u\ge1$ an integer and $h=C(u)$. Then $h\in\mathfrak F^{\rm st}$ is $kR$-bounded with integer steps, and, with $x=kR$,
\[
 \deg h\le\sum_{v=1}^k\deg z_v+\log u\cdot\|\bar h\|\Bigl(\sum_{v=1}^k\|\bar z_v\|-\|\bar h\|\Bigr)+(k+8)\,x^2\log(2H)+39\,x^2\log(2x).
\]
\end{lemma}

\begin{proof}
As $u\ge1>0\ge N_v$, $u\notin\{N_v\}$, and the first assertion is Lemma~\ref{c0:L7:lem:pencil}(2). Put $u_v=u-N_v$, so $u\le u_v\le u+H\le2Hu$, and $\eta_j$, $m_j$ as above.

\emph{Step 1: one step.} Let $0\le j<2x$ and $e=j+1$. Lemma~\ref{ic:lem:excess} for $W_e$, $t=\operatorname{ev}_u$, $q=u^j$, with Lemma~\ref{ic:lem:spaces}(1), gives
\[
 \deg_FW_{j+1}+\delta_F(\operatorname{ev}_u,W_{j+1})\le\deg_F(m_jW_j)+\deg_Fh_{\ge x-j}+j\eta_j\log u+c_A(j+1),
\]
$c_A(e)=\log(e+1)+(2e+1)\log2$. By Lemma~\ref{ic:lem:mult} for $j\ge1$ (and $m_0W_0=0$, $W_0=0$ for $j=0$), $\deg_F(m_jW_j)\le\deg_FW_j-\lambda_F(W_j)\log u+c_C(j)$, with $c_C(j)=j\log(j+2)+(3j+2)\log2$ $(j\ge1)$, $c_C(0)=0$. Hence
\[
 \deg_Fh_{\ge x-j}\ge\deg_FW_{j+1}-\deg_FW_j+\log u\bigl(\lambda_F(W_j)-j\eta_j\bigr)+\delta_F(\operatorname{ev}_u,W_{j+1})-c_A(j+1)-c_C(j).
\]

\emph{Step 2: the sum.} Sum over $j<2x$. With $\deg h=-\sum_{m=1-x}^x\deg_Fh_{\ge m}$, $\deg_FW_0=0$ and Lemma~\ref{ic:lem:spaces}(2),
\begin{equation}\label{ic:eq:sum}
 \deg h\le-\deg_FW_{2x}-\log u\bigl(\|h\|^2-x^2\bigr)-\sum_{j<2x}\delta_F(\operatorname{ev}_u,W_{j+1})+C_1,\qquad C_1=\sum_{j<2x}\bigl(c_A(j+1)+c_C(j)\bigr).
\end{equation}

\emph{Step 3: assignment of primes.} For a prime $\ell$ dividing $\prod_vu_v$ let $v(\ell)$ be the least $v$ with $v_\ell(u_v)=\max_{v'}v_\ell(u_{v'})$, and $\mathfrak P_v=\{\ell:v(\ell)=v\}$; these sets are disjoint. Put $\mathrm{ln}_v=\sum_{\ell\in\mathfrak P_v}v_\ell(u_v)\log\ell$. Then $\mathrm{ln}_v\le\log u_v\le\log u+\log(2H)$.

If $\ell\mid u_v$ and $w=v(\ell)\ne v$, then $\ell^{v_\ell(u_v)}$ divides $u_v$ and $u_w$, hence $u_v-u_w=N_w-N_v\ne0$; so with $D_v=\prod_{w\ne v}(N_w-N_v)$, $|D_v|\le(2H)^{k-1}$,
\[
 \log u_v-\mathrm{ln}_v=\sum_{\ell\mid u_v,\ v(\ell)\ne v}v_\ell(u_v)\log\ell\le\log|D_v|\le(k-1)\log(2H),\qquad \mathrm{ln}_v\ge\log u-(k-1)\log(2H).
\]
As $\delta^F_\ell\ge0$ and the $\mathfrak P_v$ are disjoint, Lemma~\ref{ic:lem:local} gives
\[
\begin{aligned}
 \sum_{j<2x}\delta_F(\operatorname{ev}_u,W_{j+1})&\ge\sum_v\sum_{\ell\in\mathfrak P_v}\log\ell\sum_{j<2x}\delta^F_\ell(\operatorname{ev}_u,W_{j+1})\\
 &\ge\sum_v\mathrm{ln}_v\Bigl(\bigl(R-\operatorname m(z_v)\bigr)\bigl(x+\operatorname m(h)\bigr)-\|\bar z_v\|\|\bar h\|\Bigr).
\end{aligned}
\]

\emph{Step 4: assembly.} By \eqref{ic:eq:moments}, $0\le R-\operatorname m(z_v)$, $0\le x+\operatorname m(h)$, $\|\bar z_v\|\le R$, $\|\bar h\|\le x$, and $\sum_v(R-\operatorname m(z_v))=x-\operatorname m(h)$ by Lemma~\ref{ic:lem:spaces}(2). With the bounds for $\mathrm{ln}_v$,
\[
 \begin{aligned}
 -\sum_v\mathrm{ln}_v\bigl(R-\operatorname m(z_v)\bigr)\bigl(x+\operatorname m(h)\bigr)&\le-\bigl(x^2-\operatorname m(h)^2\bigr)\log u+x^2(k-1)\log(2H),\\
 \sum_v\mathrm{ln}_v\|\bar z_v\|\|\bar h\|&\le\log u\cdot\|\bar h\|\sum_v\|\bar z_v\|+x^2\log(2H).
 \end{aligned}
\]
Insert these, Step~3 and \eqref{ic:eq:W2x} into \eqref{ic:eq:sum}, and use $\|h\|^2-\operatorname m(h)^2=\|\bar h\|^2$:
\[
 \deg h\le\sum_v\deg z_v+\log u\cdot\|\bar h\|\Bigl(\sum_v\|\bar z_v\|-\|\bar h\|\Bigr)+(k+8)x^2\log(2H)+14x\log2+2x\log(2x+2)+C_1 .
\]
\emph{Constants.} As $x\ge1$: $c_A(j+1)+c_C(j)\le(j+1)\log(2x+1)+5(j+1)\log2$ for $j<2x$, so $C_1\le x(2x+1)(\log(2x+1)+5\log2)\le3x^2\cdot7\log(2x)$, using $\log(2x+1)\le\log(2x)+\log\frac32\le2\log(2x)$ and $\log2\le\log(2x)$; and $14x\log2+2x\log(2x+2)\le14x^2\log(2x)+4x^2\log(2x)$, as $2x+2\le(2x)^2$. So the last four terms are at most $(k+8)x^2\log(2H)+39x^2\log(2x)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{an:inp:arch}]
Lemma~\ref{ic:lem:height}, with $(k+8)(kR)^2\le9k^3R^2\le2000(k+1)k^3R^2$ and $39\le2000(k+1)$.
\end{proof}

\emph{Rational filtrations.} For the rational filtrations of \S\ref{iv:sss:defs}, let $k,R,H\ge1$, distinct integers $N_1,\dots,N_k$ with $|N_v|\le H$, and rational filtrations $z_1,\dots,z_k$ of range at most $R$ with integer steps ($(z_v)_{\ge a}=(z_v)_{\ge\lceil a\rceil}$) be given. Define $W^\Q_e\subseteq W_\Q^{[e]}$ and, for $a\in\Z\setminus\{N_v\}$, $C^\Q(a)$ by the formulas of Definition~\ref{c0:L7:def:pencil} in $\mathcal M_\Q$ (the \emph{rational pencil} through the $z_v$ at the nodes $N_v$).

\begin{corollary}[Rational pencils]\label{ic:cor:heightQ}
Assume (E0) of Proposition~\ref{inp:engchar0}. In this situation let $-H\le N_v\le0$, $u\ge1$ an integer and $h=C^\Q(u)$. Then $h$ is a rational filtration of range at most $kR$ with integer steps; for the pencil $C$ through the $z_v^F$ (notation of Lemma~\ref{iv:lem:ext}(4)), $C(u)=h^F$, $\operatorname{law}(y^F)=\operatorname{law}(y)$ for $y=h,z_v$, and $\operatorname m(h)=\sum_v\operatorname m(z_v)$; for every prime $P$ and every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$ the reductions at $(P,\tau)$ (Proposition~\ref{rp:inp:model}) are $(z_v^F)_P=(z_v)_P$ and $(C(u))_P=h_P$; and
\[
 \deg_\Q h\le\sum_{v=1}^k\deg_\Q z_v+\log u\cdot\|\bar h\|\Bigl(\sum_{v=1}^k\|\bar z_v\|-\|\bar h\|\Bigr)+(k+8)(kR)^2\log(2H)+39(kR)^2\log(2kR).
\]
\end{corollary}

\begin{proof}
By the four identities in the proof of Lemma~\ref{iv:lem:ext}(1), applied to the integer matrices of $P\mapsto(c_j(P;N_v))_{j<e}$ and to $\operatorname{ev}_u$, and with $(\bigoplus_jS_j)^{(d)}=\bigoplus_jS_j^{(d)}$, the spaces of Definition~\ref{c0:L7:def:pencil} for the $z_v^F$ are $W_e=(W^\Q_e)^{(d)}$, and $C(u)_{\ge a}=\operatorname{ev}_u^\flat W_{e(a)}=(C^\Q(u)_{\ge a})^{(d)}$, i.e.\ $C(u)=h^F$.

By Lemma~\ref{iv:lem:ext}(1), $\mathrm{St}_\Q$-steps go to $\mathrm{St}_F$-steps and $W_\Q\mapsto\mathcal V$, $0\mapsto0$, so $h$ has steps in $\mathrm{St}_\Q(\{1\})$, range at most $kR$ and integer steps (Lemma~\ref{c0:L7:lem:pencil}(2) and injectivity of $S\mapsto S^{(d)}$).

By Lemma~\ref{iv:lem:ext}(1), (2) and Lemma~\ref{rp:lem:monotone}, $\operatorname{law}(y^F)=\operatorname{law}(y)$ and $\deg y^F=\deg_\Q y$ for $y=h,z_v$, so $\|\bar y^F\|=\|\bar y\|$; and $y^F$ reduces to $y_P$ at $(P,\tau)$ by Lemma~\ref{iv:lem:ext}(3) and (M2), as in the proof of Lemma~\ref{iv:lem:ext}(4).

As $u\ge1>0\ge N_v$, Lemma~\ref{ic:lem:spaces}(2) for the $z_v^F$ and $\operatorname m(y^F)=\operatorname m(y)$ give $\operatorname m(h)=\sum_v\operatorname m(z_v)$. Apply Lemma~\ref{ic:lem:height} to the $z_v^F$.
\end{proof}

\begin{lemma}[Reduction of the value at $Q$]\label{ic:lem:heightred}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $J\ge361^2$, $\mathcal P_J$ as in Lemma~\ref{lem:bertrand}, $k\ge2$ and $R,H\ge1$ integers with $2H<J^{10}$, $N_1,\dots,N_k$ distinct integers with $-H\le N_v\le-1$, $z_1,\dots,z_k$ rational filtrations of range at most $R$ with integer steps, $Q\ge1$ an integer, $h=C^\Q(Q)$, $x=kR$, $\varepsilon>0$ and
\[
 X_Q=\sum_{v=1}^k\deg_\Q z_v+37x^2\log(2Hx)+4x^2\log Q+18x(1+\log d)^2 .
\]
There is a set $B\subseteq\mathcal P_J$ with
\[
 |B|\le\frac{4x\,X_Q\,\varepsilon^{-2}+\sum_v\log(Q-N_v)+2\delta_F}{10\log J}
\]
(here $\delta_F=\log|D_F|/d$ is the scalar of Section~\ref{sec:primes}, not the defect $\delta_F(t,S)$ of \S\ref{c0:sss:L7})
such that for every $P\in\mathcal P_J\smallsetminus B$ the set $s_P$ of Lemma~\ref{lem:embeddings}(2) is not empty, the images $\bar N_v\in\F_P$ are distinct, $\bar Q\ne\bar N_v$, and for all points $u_1,\dots,u_k$ of $\mathfrak F_P$
\[
 \operatorname{dist}\Bigl(h_P,\ \mathcal I\bigl(\bar N,(u_v)_v;\bar Q\bigr)\Bigr)\le\sum_{v=1}^k\operatorname{dist}\bigl((z_v)_P,u_v\bigr)+\varepsilon ,
\]
with $\mathcal I$ the projective interpolation of Definition~\ref{rp:def:interp} in $\mathfrak F_P$, $u_v$ at the node $\bar N_v$.
\end{lemma}

\begin{proof}
Let $C$ be the pencil through the $z_v^F$ at the nodes $N_v$ (nonzero, $|N_v|\le H$, $k\ge2$, as in Proposition~\ref{c0:inp:pencil}), $W_e$ its spaces, and $f_Q$, $g_Q$, $X_s$ $(s=Q)$ as in Proposition~\ref{bt:prop:fibre} ($f_Q(P,\tau)$ for every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$, Remark~\ref{ic:rem:pairs}); $h_\infty(Q)=\log Q$ and $\sum_v\deg z_v^F=\sum_v\deg_\Q z_v$ (Corollary~\ref{ic:cor:heightQ}), so $X_s=X_Q$.

By the proof of Corollary~\ref{ic:cor:heightQ},
\[
 W_e=(W^\Q_e)^{(d)},\qquad \operatorname{ev}_Q^\flat W_e=(\operatorname{ev}_QW^\Q_e)^{(d)}.
\]

\emph{Step 1: $f_Q(P,\tau)\le g_Q(P)$.} Let $\iota$ be finite, $S\in\mathcal D_\Q(\iota)$ and $t\in\Z^{\kappa\times\iota}$. There are permutation matrices $c_\iota$, $c_\kappa$ with $S^{(d)}=c_\iota S^{\oplus d}$ ($S^{\oplus d}\subseteq W_\Q^{[d]\times\iota}$) and $t^\flat c_\iota=c_\kappa\,t^{\oplus d}$, $t^{\oplus d}=1_d\otimes t$. By (RM2) and Lemma~\ref{c0:L7:lem:loc}(2), (3),
\[
 \operatorname{loc}_\ell(t^\flat S^{(d)})=c_\kappa\operatorname{loc}_\ell(tS)^{\oplus d},\qquad t^\flat\operatorname{loc}_\ell(S^{(d)})=c_\kappa\bigl(t\operatorname{loc}_\ell(S)\bigr)^{\oplus d}\ \Longrightarrow\ \delta^F_\ell(t,S^{(d)})=\mathrm D^\Q_\ell(t,S).
\]
By (RM3) for $c_\iota^{\pm1}$, $\operatorname{red}_P(S^{(d)})=c_\iota\operatorname{red}_P(S)^{\oplus d}$, so, as in the proof of Lemma~\ref{iv:lem:ext}(3), $\operatorname{red}_\tau(S^{(d)})=\{\sum_{k\in[d]}\bar\tau(\omega_k)x_k:x_k\in\operatorname{red}_PS\}=\operatorname{red}_P(S)$. With $S=W^\Q_e$, $t=\operatorname{ev}_Q$ and $\bar\tau(Q)=\bar Q$, \eqref{c0:eq:redaxiom} gives
\[
 f_Q(P,\tau)=\sum_{e=1}^{2x}\overline{\operatorname{rel}}_P\bigl(\operatorname{red}_P(\operatorname{ev}_QW^\Q_e),\operatorname{ev}_{\bar Q}\operatorname{red}_P(W^\Q_e)\bigr)\le\sum_{e=1}^{2x}\mathrm D^\Q_P(\operatorname{ev}_Q,W^\Q_e)=g_Q(P).
\]

\emph{Step 2: the exceptional set.} Let
\[
\begin{gathered}
 B_1=\{P\in\mathcal P_J:\ g_Q(P)>\varepsilon^2/(4x)\},\qquad B_2=\{P\in\mathcal P_J:\ P\mid Q-N_v\ \text{for some}\ v\},\\
 B_3=\{P\in\mathcal P_J:\ s_P=\varnothing\},\qquad B=B_1\cup B_2\cup B_3 .
\end{gathered}
\]
By Proposition~\ref{bt:prop:fibre}(2) and $\log P\ge10\log J$ $(P\in\mathcal P_J)$,
\[
 |B_1|\varepsilon^2(4x)^{-1}10\log J\le\sum_{P\in B_1}g_Q(P)\log P\le X_Q .
\] An integer $m\ge1$ has at most $\log m/(10\log J)$ prime factors $P\ge J^{10}$, and $Q-N_v\ge2$; so $|B_2|\le\sum_v\log(Q-N_v)/(10\log J)$.

By Lemma~\ref{lem:embeddings}(2), $d\le2v_P(D_F)$ for $P\in B_3$, so $\frac d2|B_3|\,10\log J\le\sum_Pv_P(D_F)\log P\le\log|D_F|=d\,\delta_F$, i.e.\ $|B_3|\le2\delta_F/(10\log J)$.

\emph{Step 3.} Let $P\in\mathcal P_J\smallsetminus B$ and $\tau\in s_P$, a ring homomorphism $\OO_F\to\W(\overline\F_P)$; the assertion does not involve $\tau$. As $P\ge J^{10}>2H$, the $\bar N_v$ are distinct; as $P\nmid Q-N_v$, $\tau(Q)-N_v=Q-N_v\in\W^\times$ and $\bar Q\ne\bar N_v$.

By Corollary~\ref{ic:cor:heightQ}, the reductions of $C(Q)$ and $z_v^F$ at $(P,\tau)$ are $h_P$ and $(z_v)_P$. Proposition~\ref{bt:prop:fibre}(3) at $(P,\tau)$ (Remark~\ref{ic:rem:pairs}) and Step~1 give
\[
 \operatorname{dist}\Bigl(h_P,\mathcal I\bigl(\bar N,((z_v)_P)_v;\bar Q\bigr)\Bigr)^2\le4x\,f_Q(P,\tau)\le4x\,g_Q(P)\le\varepsilon^2 .
\]
The triangle inequality and (I2) of Proposition~\ref{rp:prop:interp} give the claim.
\end{proof}
\begin{remark}\label{ic:rem:pairs}
In the proof of Lemma~\ref{ic:lem:heightred}, $\tau\in s_P$ enters only as a ring homomorphism $\OO_F\to\W(\overline\F_P)$, and the set $\mathcal S$ of pairs over $\mathcal P_J\smallsetminus B_{\rm int}$ is not used: Proposition~\ref{bt:prop:fibre}(3), the inclusion of Lemma~\ref{bt:lem:OFmat}(3), Lemma~\ref{c0:lem:reddim}, Proposition~\ref{rp:inp:model} with (M2), Lemma~\ref{c0:lem:nfmodel}(4), Lemma~\ref{iv:lem:ext}(3) and Corollary~\ref{ic:cor:heightQ} are stated for every prime $P$ and every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$.

The conclusions of Lemma~\ref{ic:lem:heightred} and Corollary~\ref{ic:cor:heightAAC} involve only $h_P$, $(z_v)_P$ and hold for every $P\in\mathcal P_J\smallsetminus B$.
\end{remark}

\begin{lemma}[Translation of nodes]\label{ic:lem:translate}
\begin{enumerate}
\item Let $c\in\Z$, $N_1,\dots,N_k$ distinct integers, $z_1,\dots,z_k$ rational filtrations of range at most $R$ with integer steps, $C^\Q$ the rational pencil through the $z_v$ at the nodes $N_v$ and $C'^\Q$ the one at the nodes $N_v+c$. Then $C'^\Q(a+c)=C^\Q(a)$ for $a\in\Z\smallsetminus\{N_v\}$.
\item Let $P$ be a prime, $c\in\F_P$, $N\subseteq\F_P$ a node set, $u=(u_v)_{v\in N}$ points of $\mathfrak F_P$ and $s=(s_1:s_2)\in\mathbb P^1(K)\smallsetminus N$, $K=\overline\F_P$. Put $N+c=\{v+c:v\in N\}$, $u'_{v+c}=u_v$ and $s+c=(s_1+cs_2:s_2)$. Then $\mathcal I(N+c,u';s+c)=\mathcal I(N,u;s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $T_cf(X)=f(X-c)$, a bijection of $W_\Q^{[e]}$ given by an integer matrix with integer inverse. As in the proof of Lemma~\ref{c0:lem:pencildeg}, $c_j(T_cf;N_v+c)=c_j(f;N_v)$ and $\operatorname{ev}_{a+c}T_c=\operatorname{ev}_a$, so
\[
 \begin{gathered}
 W'_e=T_cW^\Q_e,\\
 C'^\Q(a+c)_{\ge b}=\operatorname{ev}_{a+c}T_cW^\Q_{e(b)}=\operatorname{ev}_aW^\Q_{e(b)}=C^\Q(a)_{\ge b}.
 \end{gathered}
\]

(2) Let $T f(X,Y)=f(X-cY,Y)$ on the forms of degree $n$ (notation of \S\ref{rp:sss:interp}); $T$ is given by an invertible matrix over $\F_P$, multiplicative, with $Tl_v=l_{v+c}$, $TY=Y$. From $f=\sum_jc^v_j(f)l_v^jY^{n-j}$,
\[
 c^{v+c}_j(Tf)=c^v_j(f),\qquad (Tf)(s_1+cs_2,s_2)=f(s_1,s_2),
\]
so $C^r_{v+c}(z)_n=T\,C^r_v(z)_n$, $A_n(N+c,z',r)=T\,A_n(N,z,r)$ for $z'_{v+c}=z_v$, and $I(N+c,z',r;s+c)=I(N,z,r;s)$ (a change of the representative of $s$ multiplies $\operatorname{ev}_s$ on forms of degree $n$ by a nonzero scalar and does not change $\operatorname{ev}_sA$).

As $\operatorname{Fr}$ is additive on representatives and fixes $c\in\F_P$, $\operatorname{Fr}^{-D}(s+c)=\operatorname{Fr}^{-D}(s)+c$; the points $p^D\cdot u_v^{[D]}$ do not depend on the node. Definition~\ref{rp:def:interp} gives the claim.
\end{proof}

\begin{corollary}[Nodes $0,-1,\dots,1-k$]\label{ic:cor:heightAAC}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $J\ge361^2$, $l\ge1$ with $l^{530}\le J$, $(1+\log d)^2\le J$, $\delta_F\le J$, integers $2\le k\le l$, $1\le R\le l^2$, $Q\ge2$ with $\log Q\le2J$, and rational filtrations $z_1,\dots,z_k$ of range at most $R$ with integer steps and $\sum_v\deg_\Q z_v\le J^4$. Let $h=C^\Q(Q)$ for the rational pencil through the $z_v$ at the nodes $N_v=1-v$ $(1\le v\le k)$.

There is a set $B\subseteq\mathcal P_J$ with $|B|\le2l^{-1}|\mathcal P_J|$ such that for every $P\in\mathcal P_J\smallsetminus B$, $s_P\ne\varnothing$, the classes of $0,-1,\dots,1-k,Q$ in $\F_P$ are distinct and, for all points $u_1,\dots,u_k$ of $\mathfrak F_P$,
\[
 \operatorname{dist}\Bigl(h_P,\ \mathcal I\bigl(\{\overline{1-v}\}_v,(u_v)_v;\bar Q\bigr)\Bigr)\le\sum_{v=1}^k\operatorname{dist}\bigl((z_v)_P,u_v\bigr)+1 .
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{ic:lem:translate}(1) with $c=-1$, $h=C'^\Q(Q-1)$ for the nodes $N'_v=-v\in[-k,-1]$. Apply Lemma~\ref{ic:lem:heightred} with $H=k$, the nodes $N'_v$, $Q-1\ge1$ in place of $Q$ and $\varepsilon=1$; $2H=2k\le2l<J^{10}$. With $x=kR\le l^3\le J^{3/530}$, $\log(Q-1)\le2J$, $\log(2Hx)\le\log(2l^4)\le1+4\log J$ and $J\ge361^2$,
\[
\begin{aligned}
 X_{Q-1}&\le J^4+37J^{6/530}(1+4\log J)+8J^{1+6/530}+18J^{1+3/530}\le J^4+J+2J^2\le2J^4,\\
 \sum_v\log(Q-1+v)&\le k\log(Q+k)\le l\,(\log Q+\log(1+l))\le l(2J+l)\le3J^{1+1/530},
\end{aligned}
\]
so the set $B$ of Lemma~\ref{ic:lem:heightred} satisfies
\[
 |B|\le\frac{8J^{4+3/530}+3J^{1+1/530}+2J}{10\log J}\le J^{5}\le2J^{9-1/530}\le2l^{-1}J^9\le2l^{-1}|\mathcal P_J|
\]
by Lemma~\ref{lem:bertrand}. For $P\in\mathcal P_J\smallsetminus B$, the classes of $-1,\dots,-k,Q-1$ are distinct, and Lemma~\ref{ic:lem:translate}(2) with $c=1$ turns $\mathcal I(\{\overline{-v}\}_v,(u_v)_v;\overline{Q-1})$ into $\mathcal I(\{\overline{1-v}\}_v,(u_v)_v;\bar Q)$, $u_v$ at the node $\overline{1-v}$.
\end{proof}

\begin{remark}\label{ic:rem:nodes}
For the nodes $N_v=1-v$ $(1\le v\le k)$, i.e.\ $0,-1,\dots,1-k$, Lemma~\ref{ic:lem:height} applies with every integer $H\ge\max(1,k-1)$, in particular $H=k$; the value $C(Q)$ at an integer $Q\ge1$ is the value at $(Q,1)$ of the pencil of \cite{AAC} with the nodes $g_v=\bigl(\begin{smallmatrix}1&v-1\\0&1\end{smallmatrix}\bigr)$ (as in Remark~\ref{c0:L7:rem:nodes}), and $u_v=Q+v-1\ge Q$.

In \cite{AAC} the bound is obtained from two inequalities for the level terms $\sum_{\ell\mid u_v}\log\ell\cdot b\bigl(h;\nu_\ell(v_\ell(u_v)\bar z_v)\bigr)$: the lower bound $\log Q\,\|\bar h\|^2-\sum_v\deg z_v-E\le\sum_v(\text{level}_v)-\deg h$, which is Steps~1--3 above with all primes dividing $u_v$, and the upper bound $\text{level}_v\le\log Q\,\|\bar z_v\|\|\bar h\|+E$, which is Step~3 of the proof of Lemma~\ref{ic:lem:local}; here the two are combined prime by prime.
\end{remark}

\subsection{The level inequality at a point of the ring of integers}\label{lv:sss:level}
We prove the level inequality at a point $(s,q^m)$ (Proposition~\ref{lv:prop:level}), which contains the assertion of Proposition~\ref{an:inp:level} used in \S\ref{an:sss:shear}. The base point is $\nu(\bar y)$ at a centred point $\bar y$, as in Lemma~\ref{sg:inp:level}, or $\nu(y)$, which is reduced to $\nu(\bar y)$ by a shift (Lemma~\ref{lv:lem:shift}).

The proof combines the truncated indices at $q$ of the proof of Lemma~\ref{sg:inp:level} with the evaluation step of the proof of Lemma~\ref{ic:lem:height}. The value $C^{(m)}(s)$ is the value at the point $(s,q^m)$ of the pencil at the nodes $N_v$ (Lemma~\ref{lv:lem:spaces}). The kernel of this evaluation is the image of the multiplication by $q^mX-s$, which lowers the degree by $m\log q$ times the length through the local defect at $q$ of a left inverse, and does not change the indices at $q$; the evaluation itself is treated by an excess inequality over $\OO_F$ (Lemma~\ref{lv:lem:excess}), which keeps the defects dropped in Lemma~\ref{bt:lem:OFmat}(1) (Lemma~\ref{lv:lem:step}).

The local defects of the evaluation at the primes $\ell\ne q$ dividing $N_{F/\Q}(s-q^mN_v)$ are bounded below by the scalar law of Proposition~\ref{c0:prop:localsys}, without points of the building at $\ell$ (Lemmas~\ref{lv:lem:localell}--\ref{lv:lem:defects}).

Throughout, (E0) of Proposition~\ref{inp:engchar0} is assumed, with the notation of \S\ref{c0:sss:L7} and \S\ref{bt:sss:bary}: for $t\in\OO_F^{\kappa\times\iota}$, $t^\flat$ is an integer matrix, $tS=t^\flat S$, $\delta^F_\ell(t,S)$ and $\delta_F(t,S)$ are the local and global defects, and $h_t=\max_{k,i}h_\infty(t_{ki})$ with $h_\infty(x)=\log\max(1,\overline{|x|})$.

For a prime $\ell$ we write $O_\ell=\operatorname{loc}_\ell(W_F)$, and $\mathrm L_b$ also for $(b1_\iota)^\flat=1_\iota\otimes\mathrm L_b$ $(b\in\OO_F)$. For $0\ne a\in\OO_F$, $a'=N_{F/\Q}(a)/a\in\OO_F$, so that $\mathrm L_a\mathrm L_{a'}=N_{F/\Q}(a)\,1_d$. For a prime ideal $\mathfrak p$ of $\OO_F$ above $\ell$, $v_{\mathfrak p}$ is its valuation and $N\mathfrak p=\ell^{f_{\mathfrak p}}$; then $|N_{F/\Q}a|=\prod_{\mathfrak p}N\mathfrak p^{v_{\mathfrak p}(a)}$ and $v_\ell(N_{F/\Q}a)=\sum_{\mathfrak p\mid\ell}f_{\mathfrak p}v_{\mathfrak p}(a)$.

Two elements $a,b\in\OO_F\setminus\{0\}$ are \emph{coprime at $\ell$} if no prime ideal $\mathfrak p\mid\ell$ contains both. Then the ideals $a\OO_F+b\OO_F$ and $\mathfrak m_\ell=\prod_{\mathfrak p\mid\ell}\mathfrak p$ are coprime, so $1=c+c'$ with $c\in a\OO_F+b\OO_F$, $c'\in\mathfrak m_\ell$; $c$ lies in no $\mathfrak p\mid\ell$, i.e.
\begin{equation}\label{lv:eq:coprime}
 a,b\ \text{coprime at}\ \ell\ \Longrightarrow\ \exists\,\alpha,\beta\in\OO_F:\ \ell\nmid N_{F/\Q}(\alpha a+\beta b).
\end{equation}
If $a$ is coprime at $\ell$ to $b$ and to $b'$, it is coprime at $\ell$ to $bb'$; so products and powers of pairwise coprime elements are pairwise coprime.

\emph{Local objects.}

\begin{lemma}[Local units]\label{lv:lem:units}
Let $\ell$ be a prime, $\iota$ finite, $S\in\mathcal D_F(\iota)$ and $X=\operatorname{loc}_\ell(S)$.
\begin{enumerate}
\item $\mathrm L_bX\subseteq X$ for $b\in\OO_F$.
\item If $0\ne n\in\Z$ and $\ell\nmid n$, then $nX=X$; if moreover $z\in X$, $k\in\N$ and $nz\in\ell^kX$, then $z\in\ell^kX$.
\item If $\iota=\{1\}$, $c\in\OO_F$ and $\ell\nmid N_{F/\Q}(c)$, then $\mathrm L_cX=X$.
\item Let $A,B\in\mathcal C_\ell(\mu)$ ((GZ) of Proposition~\ref{c0:prop:model}) with $nA=A$, $nB=B$ for every integer $n$ with $\ell\nmid n$. Then $\operatorname{rel}_\ell(NA,NB)=\operatorname{rel}_\ell(A,B)$ for $0\ne N\in\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (RM2) for the integer matrix $\mathrm L_b$ and $\mathrm L_bS\subseteq S$ (Definition~\ref{c0:def:nfmodel}(1)), $\mathrm L_bX\subseteq\operatorname{loc}_\ell(\mathrm L_bS)\subseteq X$.

(2) By the scalar formula of (RM2),
\[
 \operatorname{rel}_\ell(X,nX)=v_\ell(n)\lambda_\Q(S)=0,
\]
so $X\subseteq nX$ by (C2), and $nX\subseteq X$ by (1). Choose $\alpha,\beta\in\Z$ with $\alpha n+\beta\ell^k=1$; then $z=\alpha(nz)+\ell^k(\beta z)\in\ell^kX$.

(3) By \eqref{c0:eq:scmodel},
\[
 \operatorname{rel}_\ell(X,\mathrm L_cX)=v_\ell(N_{F/\Q}c)\lambda_F(S)=0,
\]
so $X\subseteq\mathrm L_cX$, and $\mathrm L_cX\subseteq X$ by (1).

(4) Write $N=\ell^kn$ with $\ell\nmid n$. Then $NA=\ell^k(nA)=\ell^kA=\operatorname{sh}_kA$ and $NB=\operatorname{sh}_kB$, and $\operatorname{sh}_k$ preserves $\operatorname{rel}_\ell$ by (GZ).
\end{proof}

\begin{lemma}[Matrices over $\OO_F$ with defects]\label{lv:lem:OFdelta}
Let $t\in\OO_F^{\kappa\times\iota}$ be injective on $F^\iota$ and $S\in\mathrm{St}_F(\iota)$. Then $\delta_F(t,S)<\infty$ and
\[
 \deg_F(tS)\ge\deg_FS+\delta_F(t,S)-\lambda_F(S)\bigl(8(1+\log d)^2+h_t\bigr)-|\kappa|\log\bigl(1+2d|\iota|\bigr).
\]
\end{lemma}

\begin{proof}
Let $\Xi$ and $t^C$ be as in the proofs of Lemmas~\ref{c0:L7:lem:degF} and~\ref{bt:lem:OFmat}(1): $\Xi(tS)=t^C\Xi(S)$, $t^C$ is injective, $\log|t^C|\le8(1+\log d)^2+h_t$, $w(t^C)\le2d|\kappa|\log(1+2d|\iota|)$, and $t^C(1_\iota\otimes C)=(1_\kappa\otimes C)(t^\flat\oplus t^\flat)$.

As in the proof of Lemma~\ref{c0:L7:lem:degF}, $\operatorname{loc}_\ell\Xi(Y)=(1\otimes C)(\operatorname{loc}_\ell Y\oplus\operatorname{loc}_\ell Y)$ for $Y=S,tS$. By Lemma~\ref{c0:L7:lem:loc}(2), (3),
\begin{align*}
 \mathrm D^\Q_\ell\bigl(t^C,\Xi S\bigr)&=\operatorname{rel}_\ell\Bigl((1\otimes C)\bigl(\operatorname{loc}_\ell(tS)^{\oplus2}\bigr),(1\otimes C)\bigl((t^\flat\operatorname{loc}_\ell S)^{\oplus2}\bigr)\Bigr)\\
 &=2\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(tS),t^\flat\operatorname{loc}_\ell S\bigr)=2d\,\delta^F_\ell(t,S),
\end{align*}
so $\delta_\Q(t^C,\Xi S)=2d\,\delta_F(t,S)$. (D4) for $t^C$ and $\Xi S$, with $\lambda_\Q(\Xi S)=2d\lambda_F(S)$ \eqref{c0:L7:eq:Xi}, gives the inequality multiplied by $2d$, and $\delta_\Q(t^C,\Xi S)<\infty$.
\end{proof}

\begin{lemma}[Excess over $\OO_F$]\label{lv:lem:excess}
Let $S\in\mathrm{St}_F(\iota)$, $t\in\OO_F^{\kappa\times\iota}$, $a\ge1$ an integer with $h_t\le\log a$, and $K=S\cap t^{-1}0$. Then
\[
 \deg_FS+\delta_F(t,S)\le\deg_FK+\deg_F(tS)+\lambda_F(tS)\log a+8\lambda_F(S)(1+\log d)^2+(|\kappa|+|\iota|)\log\bigl(2+4d|\iota|\bigr).
\]
\end{lemma}

\begin{proof}
Let $g=\binom{t}{a1_\iota}\in\OO_F^{(\kappa\sqcup\iota)\times\iota}$; $g$ is injective and $h_g\le\log a$. Let $\pi$ be the projection to $W_F^\kappa$ and $j$ the inclusion of $W_F^\iota$; $\pi g=t$, $\pi(gS)=tS$ and $j^{-1}(gS)=aK=K$. Lemma~\ref{lv:lem:OFdelta} for $g$ and (DF4) for $gS$ give
\begin{align*}
 \deg_F(gS)&\ge\deg_FS+\delta_F(g,S)-\lambda_F(S)\bigl(8(1+\log d)^2+\log a\bigr)-|\kappa\sqcup\iota|\log(1+2d|\iota|),\\
 \deg_F(gS)&\le\deg_FK+\deg_F(tS)-\delta_F(\pi,gS)+|\kappa\sqcup\iota|\log2 .
\end{align*}
As $\lambda_F(S)=\lambda_F(K)+\lambda_F(tS)$ (Lemma~\ref{c0:lem:lambda}(4), as $K=S\cap t^{-1}0$), it suffices that $\delta_F(t,S)+\lambda_F(K)\log a\le\delta_F(\pi,gS)+\delta_F(g,S)$. The proof of \eqref{ic:eq:excesslocal} applies to the integer matrices $g^\flat$, $t^\flat$, $\pi^\flat$, $j^\flat$, with Lemma~\ref{lv:lem:OFdelta} in place of (DF3): it uses (C3)--(C5), (RM2) for these matrices, $j^{-1}(g^\flat\operatorname{loc}_\ell S)\subseteq a\operatorname{loc}_\ell(K)$ and $\operatorname{rel}_\ell(\operatorname{loc}_\ell K,a\operatorname{loc}_\ell K)=d\,v_\ell(a)\lambda_F(K)$ \eqref{ic:eq:L0}.
\end{proof}

\emph{Truncated indices at $q$.} Let $q$ be a prime and $\mathfrak n\in X_q$ with $\lambda_q(\mathfrak n)=0$; write $O=O_q$. For a finite set $\iota$, $S\in\mathcal D_F(\iota)$ and $\varphi\ge0$ let $\beta_\varphi(S)$, and $\Phi^\varphi(S)=\deg_FS+\log q\cdot\beta_\varphi(S)$ for $S\in\mathrm{St}_F(\iota)$, be as in Step~0 of the proof of Lemma~\ref{sg:inp:level}:
\[
 \beta_\varphi(S)=\varphi\,\lambda_F(S)-\frac1d\int_0^1\operatorname{rel}_q\bigl(q\operatorname{loc}_q(S),\mathfrak n_{r+\varphi}^\iota\bigr)\,dr .
\]
We say that $\mathfrak n$ is \emph{integral beyond $\varphi_0\ge0$} if for every $\rho>\varphi_0$
\begin{enumerate}
\item[(O1)] $\mathrm L_b\mathfrak n_\rho\subseteq\mathfrak n_\rho$ for $b\in\OO_F$, and
\item[(O2)] $q^KO\subseteq\mathfrak n_\rho$ for some $K\in\N$.
\end{enumerate}
By (O1), $u^\flat\mathfrak n_\rho^\iota\subseteq\mathfrak n_\rho^\kappa$ for every $u\in\OO_F^{\kappa\times\iota}$, as $(u^\flat x)_k=\sum_i\mathrm L_{u_{ki}}x_i$.

\begin{lemma}[Indices and matrices over $\OO_F$]\label{lv:lem:index}
Let $\mathfrak n\in X_q$ with $\lambda_q(\mathfrak n)=0$ be integral beyond $\varphi_0$, $\varphi\ge\varphi_0$ and $S\in\mathcal D_F(\iota)$.
\begin{enumerate}
\item $t\in\OO_F^{\kappa\times\iota},\quad K=S\cap t^{-1}0 \Longrightarrow \beta_\varphi(S)\le\beta_\varphi(K)+\beta_\varphi(tS)+\delta^F_q(t,S)$.
\item If $\mu\in\OO_F^{\kappa\times\iota}$, $\sigma\in\OO_F^{\iota\times\kappa}$ and $0\ne c\in\OO_F$ satisfy $\sigma\mu=c1_\iota$ and $q\nmid N_{F/\Q}(c)$, then $\beta_\varphi(\mu S)\le\beta_\varphi(S)$.
\item $\beta_\varphi(0)=0$ for $0\in\mathcal D_F(\iota)$.
\item If $y\in\mathfrak F$ is simple, then $\nu(\bar y)\in X_q$, $\lambda_q(\nu(\bar y))=0$, and $\nu(\bar y)$ is integral beyond $\max(0,\beta_K)$, $\beta_K$ the largest value of $\bar y$ (here $\beta_k$ and $K$ index the values of $\bar y$; they are unrelated to $\beta_\varphi$ and to the exponent $K$ of (O2)).
\end{enumerate}
\end{lemma}

\begin{proof}
Fix
\[
 \begin{gathered}
 r\in(0,1),\qquad \rho=r+\varphi>\varphi_0,\qquad N=\mathfrak n_\rho^\iota,\qquad N'=\mathfrak n_\rho^\kappa,\\
 X=q\operatorname{loc}_q(S).
 \end{gathered}
\]

(1) The proof of (c) in the proof of Lemma~\ref{sg:inp:level} uses of $t$ only that $t^\flat$ is an integer matrix with $t^\flat\mathfrak n_\rho^\iota\subseteq\mathfrak n_\rho^\kappa$, (RM2) for $t^\flat$, and $\lambda_F(S)=\lambda_F(K)+\lambda_F(tS)$; these hold here.

(2) Let $y\in X$ with $\mu y\in N'$. Then $\mathrm L_cy=\sigma\mu y\in\sigma N'\subseteq N$ and $N_{F/\Q}(c)\,y=\mathrm L_{c'}\mathrm L_cy\in N$ by (O1). As $X\subseteq qO^\iota$, $q^Ky\in N$ by (O2); with $\alpha N_{F/\Q}(c)+\beta q^K=1$ $(\alpha,\beta\in\Z)$, $y\in N$. So $X\cap\mu^{-1}N'\subseteq N$. By (RM2), $\mu X\subseteq q\operatorname{loc}_q(\mu S)$, and by monotonicity, (C5) with $t=\mu^\flat$ and (C3),
\[
 \operatorname{rel}_q\bigl(q\operatorname{loc}_q(\mu S),N'\bigr)\ge\operatorname{rel}_q(\mu X+N',N')=\operatorname{rel}_q(X,X\cap\mu^{-1}N')\ge\operatorname{rel}_q(X,N).
\]
As $\sigma^\flat\mu^\flat=\mathrm L_c$ is invertible over $\Q$, $\mu^\flat$ is injective and $\lambda_F(\mu S)=\lambda_F(S)$. Integrate over $r$.

(3) $\operatorname{loc}_q(0)=L_0^\iota$ with $L_0\subseteq q^MO$ for all $M$ \eqref{ic:eq:L0}; so $q\operatorname{loc}_q(0)\subseteq N$ by (O2), the integrand vanishes by (C2), and $\lambda_F(0)=0$.

(4) By (N) of Proposition~\ref{bt:prop:nu},
\[
 \nu(\bar y)\in X_q,\qquad \lambda_q(\nu(\bar y))=\operatorname m(\bar y)=0.
\]
Let $\beta_1<\dots<\beta_K$ be the values of $\bar y$ and $\rho>\max(0,\beta_K)$. By Definition~\ref{bt:def:nu}, $\nu(\bar y)_\rho=\sum_kq^{n_k}\operatorname{loc}_q(\bar y_{\ge\beta_k})$ with $n_k=\lceil\rho-\beta_k\rceil\ge1$, the images under multiplication by $q^{n_k}$.

Each term is stable under $\mathrm L_b$ by Lemma~\ref{lv:lem:units}(1), as $\mathrm L_b$ commutes with $q^{n_k}$; this is (O1). As $\bar y_{\ge\beta_1}=W_F$, the term $k=1$ is $q^{n_1}O$; this is (O2).
\end{proof}

\begin{lemma}[Shift of the base point]\label{lv:lem:shift}
Let $q$ be a prime, $\mathfrak n\in X_q$, $\varphi\in\R$ with $s_\varphi\mathfrak n\in X_q$, and $w\in\mathfrak F$ simple. Then $\tilde\Phi_{s_\varphi\mathfrak n}(w)=\tilde\Phi_{\mathfrak n}(w)+\varphi\log q\cdot\operatorname m(w)$.
\end{lemma}

\begin{proof}
For $T\in\mathfrak L$ and $\psi\ge0$, (S1) gives $\operatorname{rel}(s_{-\psi}T_q,s_\varphi\mathfrak n)=\operatorname{rel}(s_{-\psi-\varphi}T_q,\mathfrak n)$; by Definition~\ref{bt:def:bmod} with $\psi'=\psi+\varphi$,
\[
 b(T_q;s_\varphi\mathfrak n)=\lim_{\psi'\to\infty}\bigl((\psi'-\varphi)\lambda(T)-\operatorname{rel}(s_{-\psi'}T_q,\mathfrak n)\bigr)=b(T_q;\mathfrak n)-\varphi\lambda(T).
\]
By Lemma~\ref{bt:lem:rules}, $\lambda_q(s_\varphi\mathfrak n)=\lambda_q(\mathfrak n)-\varphi$. By Definition~\ref{bt:def:degfilt} and $\lambda(w_{\ge\beta})=\operatorname{law}(w)([\beta,\infty))$,
\[
 b(w;s_\varphi\mathfrak n)-b(w;\mathfrak n)=-\varphi\int_\R\bigl(\lambda(w_{\ge\beta})-[\beta\le0]\bigr)\,d\beta=-\varphi\int u\,d\operatorname{law}(w)(u)=-\varphi\operatorname m(w),
\]
and $\tilde\Phi_{\mathfrak n}(w)=\deg w-\log q\cdot b(w;\mathfrak n)$.
\end{proof}

\emph{The setting.} Until Proposition~\ref{lv:prop:level}, let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, $x=kR$, $q$ a prime, $m\ge1$ an integer, $Q=q^m$, and $s\in\OO_F$ with $s\OO_F+q\OO_F=\OO_F$ and $2\overline{|s|}\le Q$.

Let $W_e$ $(e\in\N)$ be the spaces of Definition~\ref{c0:L7:def:pencil} for the nodes $N_v$ and $y_v=z_v$, $W^{(m)}_e$ and $C^{(m)}$ those for the nodes $QN_v$ (with $QH$ in place of $H$), $h=C^{(m)}(s)$, $\eta_j=\lambda_F(h_{\ge x-j})$ and $u_v=s-QN_v$. Let $t_e\in\OO_F^{\{1\}\times[e]}$, $\mu_j\in\OO_F^{[j+1]\times[j]}$ and $\tau_j,\sigma_j\in\OO_F^{[j]\times[j+1]}$ be the matrices of
\begin{gather*}
 t_e(P)=\sum_{i<e}s^iQ^{e-1-i}p_i,\qquad \mu_j(P)=(QX-s)P,\\
 \tau_j(P)_i=\sum_{i<i'\le j}s^{i'-i-1}Q^{j-i'+i}p_{i'},\qquad \sigma_j(P)_i=-\sum_{0\le i'\le i}s^{j-1-i+i'}Q^{i-i'}p_{i'}
\end{gather*}
$(0\le i<j)$. For $1\le v\le k$ let $T_v\in\Z^{[e]\times[e]}$ be the matrix of $P\mapsto(c_i(P;N_v))_{i<e}$ and $\epsilon_i$ the projection to the coordinate $i$.

\begin{lemma}[Spaces at the point $(s,Q)$]\label{lv:lem:spaces}
In this setting:
\begin{enumerate}
\item $u_v\ne0$, $u_v\OO_F+q\OO_F=\OO_F$, and $Q/2\le|\sigma(u_v)|\le2HQ$ for every embedding $\sigma:F\to\mathbb C$; $h\in\mathfrak F^{\rm st}$ is $x$-bounded with integer steps, $h_{\ge x-j}=t_{j+1}W_{j+1}$ $(j\ge0)$, and $t_e=\sum_{i<e}u_v^iQ^{e-1-i}\epsilon_iT_v$ for every $v$.
\item $W_{j+1}\cap t_{j+1}^{-1}0=\mu_jW_j$ $(j\ge0$; $\mu_0W_0=0)$.
\item $\tau_j\mu_j=Q^j1_{[j]}$, $\sigma_j\mu_j=s^j1_{[j]}$, $h_{t_e}\le(e-1)\log Q$ and $h_{\tau_j}\le(j-1)\log Q$ $(j\ge1)$.
\item $\lambda_F(W_e)=\sum_{i<e}\eta_i$, $\sum_{j<2x}\bigl(\lambda_F(W_j)-j\eta_j\bigr)=\|h\|^2-x^2$ and $\operatorname m(h)=\sum_v\operatorname m(z_v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $u_v\equiv s$ modulo $q\OO_F$, so $u_v\OO_F+q\OO_F=\OO_F$, and $u_v\ne0$ as $q\OO_F\ne\OO_F$. For every $\sigma$, $|\sigma(s)|\le Q/2$ and $Q\le Q|N_v|\le QH$, so
\[
 Q/2\le|\sigma(s)-QN_v|\le QH+Q/2\le2HQ.
\]
Let $D_Q=\operatorname{diag}(Q^{e-1-i})_{i<e}$. From $P=\sum_jc_j(P;N_v)(X-N_v)^j$,
\[
 D_QP=Q^{e-1}P(X/Q)=\sum_jc_j(P;N_v)\,Q^{e-1-j}(X-QN_v)^j,\qquad c_j(D_QP;QN_v)=Q^{e-1-j}c_j(P;N_v);
\]
as the steps of $z_v$ are $F$-subspaces, $D_QW_e=W^{(m)}_e$. As $\operatorname{ev}_sD_Q=t_e$, Lemma~\ref{c0:L7:lem:pencil}(2) for $C^{(m)}$ (note $s\ne QN_v$, as $u_v\ne0$) gives the assertions on $h$. Finally $t_eP=Q^{e-1}P(s/Q)=\sum_{i<e}c_i(P;N_v)\,Q^{e-1}(s/Q-N_v)^i=\sum_{i<e}c_i(P;N_v)\,u_v^iQ^{e-1-i}$.

(2) As $QX-s=Q(X-N_v)-u_v$, $c_i(\mu_jP';N_v)=Qc_{i-1}(P';N_v)-u_vc_i(P';N_v)$ $(c_{-1}=0)$. Let $P'\in W_F^{[j]}$. If $P'\in W_j$, then $\mu_jP'\in W_{j+1}$ by Lemma~\ref{c0:L7:lem:pencil}(1) with $f=QX-s$, $\delta=1$. Conversely let $\mu_jP'\in W_{j+1}$ and fix $v$. Since $u_v\ne0$,
\[
 c_i(P';N_v)=u_v^{-1}\bigl(Qc_{i-1}(P';N_v)-c_i(\mu_jP';N_v)\bigr)\qquad(0\le i<j),
\]
and by induction on $i$: $c_{i-1}(P';N_v)\in(y_v)_{\ge R-i+1}\subseteq(y_v)_{\ge R-i}$ (induction hypothesis; $c_{-1}=0$ for $i=0$), $c_i(\mu_jP';N_v)\in(y_v)_{\ge R-i}$ as $i<j+1$, and $(y_v)_{\ge R-i}$ is an $F$-subspace (Lemma~\ref{c0:lem:nfmodel}(1)) and $u_v^{-1}\in F$; so $c_i(P';N_v)\in(y_v)_{\ge R-i}$, i.e.\ $P'\in W_j$.

Thus $\mu_jP'\in W_{j+1}\iff P'\in W_j$. Moreover $t_{j+1}P=Q^jP(s/Q)$ for $P\in W_F^{[j+1]}$, and
\[
 (\mu_jP')(s/Q)=(Q\cdot s/Q-s)P'(s/Q)=0,
\]
so $t_{j+1}\mu_j=0$. If $P\in W_F^{[j+1]}$ and $t_{j+1}P=0$, then $P(s/Q)=0$ and $P=\sum_ip_i(X^i-(s/Q)^i)=(X-s/Q)P''$ with $P''\in W_F^{[j]}$, i.e.\ $P=\mu_j(Q^{-1}P'')$.

(3) For $P=\mu_jP'$, $p_i=Qp'_{i-1}-sp'_i$ $(0\le i\le j$, $p'_{-1}=p'_j=0)$. With $A_{i'}=s^{i'-i}Q^{j-i'+i}p'_{i'}$ and $B_{i'}=s^{j-i+i'}Q^{i-i'}p'_{i'}$ the sums telescope:
\[
 \tau_j(P)_i=\sum_{i<i'\le j}\bigl(A_{i'-1}-A_{i'}\bigr)=A_i-A_j=Q^jp'_i,\qquad \sigma_j(P)_i=\sum_{0\le i'\le i}\bigl(B_{i'}-B_{i'-1}\bigr)=B_i=s^jp'_i .
\]
The entries of $t_e$ and $\tau_j$ are $s^aQ^b$ with $a+b=e-1$, resp.\ $a+b=j-1$, and $\overline{|s^aQ^b|}\le\overline{|s|}^aQ^b\le Q^{a+b}$.

(4) By Lemma~\ref{bt:lem:division}(2) for $C^{(m)}$ and $s$, and by (1), $\lambda_F(W^{(m)}_e)=\sum_{j=1}^e\lambda_F(\operatorname{ev}_sW^{(m)}_j)=\sum_{i<e}\eta_i$; $\lambda_F(W_e)=\lambda_F(W^{(m)}_e)$ by Lemma~\ref{c0:lem:lambda}(4) for $D_Q$ and $D_Q^{-1}$ (a matrix over $F$; $\mathcal M_F$ is a filtered space over $F$ by Lemma~\ref{c0:lem:nfmodel}(1)). Hence, by \eqref{ic:eq:moments} for $h$ with $R'=x$,
\[
 \sum_{j<2x}\Bigl(\sum_{i<j}\eta_i-j\eta_j\Bigr)=\sum_{i<2x}(2x-1-2i)\eta_i=\|h\|^2-x^2 .
\]
By Lemma~\ref{bt:lem:division}(3) and \eqref{ic:eq:moments},
\[
 \lambda_F(W_{2x})=\sum_v(R+\operatorname m(z_v)),\qquad \lambda_F(W_{2x})=\sum_{i<2x}\eta_i=x+\operatorname m(h).
\]
\end{proof}

\begin{lemma}[One step]\label{lv:lem:step}
In this setting, let $\mathfrak n\in X_q$ with $\lambda_q(\mathfrak n)=0$ be integral beyond $\varphi_0$, $\varphi\ge\varphi_0$ and $0\le j<2x$. Then
\[
 \Phi^\varphi(h_{\ge x-j})\ge\Phi^\varphi(W_{j+1})-\Phi^\varphi(W_j)+\log Q\bigl(\lambda_F(W_j)-j\eta_j\bigr)+\sum_{\ell\ne q}\log\ell\cdot\delta^F_\ell(t_{j+1},W_{j+1})-c_j,
\]
with $c_j=8(2j+1)(1+\log d)^2+(3j+3)\log\bigl(2+4d(j+1)\bigr)$.
\end{lemma}

\begin{proof}
\emph{Evaluation.} Let $t=t_{j+1}$. By Lemma~\ref{lv:lem:spaces}(1)--(3), Lemma~\ref{lv:lem:excess} applies to $S=W_{j+1}\in\mathrm{St}_F([j+1])$, $t$ and $a=Q^j$, with $K=\mu_jW_j$ and $tS=h_{\ge x-j}$; with $\lambda_F(W_{j+1})\le j+1$,
\begin{multline*}
 \deg_FW_{j+1}+\delta_F(t,W_{j+1})\le\deg_F(\mu_jW_j)+\deg_Fh_{\ge x-j}+j\eta_j\log Q\\
 +8(j+1)(1+\log d)^2+(j+2)\log\bigl(2+4d(j+1)\bigr).
\end{multline*}
Add $\log q$ times Lemma~\ref{lv:lem:index}(1),
\[
 \beta_\varphi(W_{j+1})\le\beta_\varphi(\mu_jW_j)+\beta_\varphi(h_{\ge x-j})+\delta^F_q(t,W_{j+1}),
\]
and use $\delta_F=\sum_\ell\log\ell\cdot\delta^F_\ell$:
\begin{multline}\label{lv:eq:stepE}
 \Phi^\varphi(W_{j+1})+\sum_{\ell\ne q}\log\ell\cdot\delta^F_\ell(t,W_{j+1})\le\Phi^\varphi(\mu_jW_j)+\Phi^\varphi(h_{\ge x-j})+j\eta_j\log Q\\
 +8(j+1)(1+\log d)^2+(j+2)\log\bigl(2+4d(j+1)\bigr).
\end{multline}

\emph{Division.} We show
\begin{equation}\label{lv:eq:stepD}
 \Phi^\varphi(\mu_jW_j)\le\Phi^\varphi(W_j)-\lambda_F(W_j)\log Q+8j(1+\log d)^2+(2j+1)\log\bigl(2+4d(j+1)\bigr).
\end{equation}
For $j=0$, $\mu_0W_0=0$ and $W_0=0$, so both $\Phi^\varphi$ terms vanish by (DF1) and Lemma~\ref{lv:lem:index}(3), and the remaining right side is positive. Let $j\ge1$ and $S'=\mu_jW_j\in\mathrm{St}_F([j+1])$. By Lemma~\ref{lv:lem:spaces}(3), $S'\cap\tau_j^{-1}0=0$, $\tau_jS'=Q^jW_j=W_j$ and $\lambda_F(S')=\lambda_F(W_j)\le j$; Lemma~\ref{lv:lem:excess} with $a=Q^{j-1}$ and (DF1) give
\[
 \deg_FS'+\delta_F(\tau_j,S')\le\deg_FW_j+(j-1)\lambda_F(W_j)\log Q+8j(1+\log d)^2+(2j+1)\log\bigl(2+4d(j+1)\bigr).
\]
\emph{The defect at $q$.} Let $y\in\operatorname{loc}_q(S')$. By (RM2),
\[
 \sigma_jy\in\operatorname{loc}_q(\sigma_jS')=\operatorname{loc}_q(s^jW_j)=\operatorname{loc}_q(W_j),
\]
and with $\varrho=s^j1_{[j+1]}-\mu_j\sigma_j$, $\varrho\mu_j=0$, $\varrho y\in\operatorname{loc}_q(0)=L_0^{[j+1]}$. As $\tau_j$ commutes with $\mathrm L_{s^j}$ and $\tau_j L_0^{[j+1]}\subseteq L_0^{[j]}\subseteq Q^j\operatorname{loc}_q(W_j)$ \eqref{ic:eq:L0},
\[
 \mathrm L_{s^j}\tau_jy=\tau_j(\mu_j\sigma_jy+\varrho y)=Q^j\sigma_jy+\tau_j\varrho y\in Q^j\operatorname{loc}_q(W_j).
\]
Now $z=\tau_jy\in\operatorname{loc}_q(\tau_jS')=\operatorname{loc}_q(W_j)$, $N_{F/\Q}(s)^jz=\mathrm L_{(s^j)'}\mathrm L_{s^j}z\in Q^j\operatorname{loc}_q(W_j)$ by Lemma~\ref{lv:lem:units}(1), and $q\nmid N_{F/\Q}(s)$, as no prime ideal above $q$ contains $s$. By Lemma~\ref{lv:lem:units}(2), $z\in Q^j\operatorname{loc}_q(W_j)$. Hence $\tau_j\operatorname{loc}_q(S')\subseteq Q^j\operatorname{loc}_q(W_j)$, and by the scalar formula of (RM2)
\[
 d\,\delta^F_q(\tau_j,S')=\operatorname{rel}_q\bigl(\operatorname{loc}_qW_j,\tau_j\operatorname{loc}_qS'\bigr)\ge\operatorname{rel}_q\bigl(\operatorname{loc}_qW_j,Q^j\operatorname{loc}_qW_j\bigr)=jm\,d\,\lambda_F(W_j).
\]
Hence
\[
 \begin{gathered}
 \delta_F(\tau_j,S')\ge j\lambda_F(W_j)\log Q,\\
 \deg_FS'\le\deg_FW_j-\lambda_F(W_j)\log Q+8j(1+\log d)^2+(2j+1)\log(2+4d(j+1)).
 \end{gathered}
\]
By Lemma~\ref{lv:lem:index}(2) for $\mu_j$, $\sigma_j$ and $c=s^j$, $\beta_\varphi(S')\le\beta_\varphi(W_j)$. This is \eqref{lv:eq:stepD}.

Insert \eqref{lv:eq:stepD} into \eqref{lv:eq:stepE}; the constants add up to $c_j$.
\end{proof}

\emph{Local defects at the primes $\ell\ne q$.}

\begin{lemma}[A lower bound at $\ell$]\label{lv:lem:localell}
Let $\ell$ be a prime, $U\in\mathfrak L$, $r\ge1$, $Z_0\le Z_1\le\dots\le Z_{r-1}$ in $\mathfrak L$, $0\ne a\in\OO_F$, $O=O_\ell$ and
\[
 M=\sum_{i<r}\mathrm L_{a^i}\operatorname{loc}_\ell(Z_i)+\mathrm L_{a^r}O .
\]
Then
\[
 \operatorname{rel}_\ell(\operatorname{loc}_\ell U,M)\ge v_\ell(N_{F/\Q}a)\sum_{i<r}\bigl(\lambda_F(U)-\lambda_F(Z_i)\bigr)_+.
\]
\end{lemma}

\begin{proof}
Write
\[
 V=\operatorname{loc}_\ell U,\qquad B_i=\operatorname{loc}_\ell Z_i\subseteq O,\qquad \operatorname{rel}=\operatorname{rel}_\ell,\qquad \nu=v_\ell(N_{F/\Q}a).
\]
By \eqref{c0:eq:scmodel}, for $X=\operatorname{loc}_\ell(T)$, $T\in\mathfrak L$, and $0\ne b\in\OO_F$,
\begin{equation}\label{lv:eq:sc}
 X\cap\mathrm L_bO=\mathrm L_bX,\qquad \operatorname{rel}(X,\mathrm L_bO)=\operatorname{rel}(X,\mathrm L_bX)=v_\ell(N_{F/\Q}b)\,\lambda_F(T).
\end{equation}
\emph{Step 1: $\operatorname{rel}(V,B_i+\mathrm L_aO)\ge\nu(\lambda_F(U)-\lambda_F(Z_i))$.} Put $Y=B_i+\mathrm L_aO$ and $I=V\cap Y$. Then
\[
 \mathrm L_aV\subseteq I,\qquad I\cap\mathrm L_aO=V\cap\mathrm L_aO=\mathrm L_aV.
\]
By (C4), (C3), (C5) with $t=1$, monotonicity and \eqref{lv:eq:sc},
\[
 \nu\lambda_F(U)=\operatorname{rel}(V,\mathrm L_aV)=\operatorname{rel}(V,I)+\operatorname{rel}(I,\mathrm L_aO),
\]
\[
 \operatorname{rel}(I,\mathrm L_aO)=\operatorname{rel}(I+\mathrm L_aO,\mathrm L_aO)\le\operatorname{rel}(Y,\mathrm L_aO)=\operatorname{rel}(B_i,\mathrm L_aO)=\nu\lambda_F(Z_i),
\]
and $\operatorname{rel}(V,Y)=\operatorname{rel}(V,I)$.

\emph{Step 2: a chain.} Put $M_i=V\cap(M+\mathrm L_{a^i}O)$ $(0\le i\le r)$. As $M\subseteq O$ and $\mathrm L_{a^r}O\subseteq M$, $M_0=V$ and $M_r=V\cap M$; $M_{i+1}\subseteq M_i$, and $M_i\supseteq V\cap\mathrm L_{a^i}O=\mathrm L_{a^i}V$.

For $i<r$, the terms $i'>i$ of $M$ lie in $\mathrm L_{a^{i+1}}O$, and the terms $i'\le i$ in $\mathrm L_{a^{i'}}B_{i'}\subseteq B_{i'}\subseteq B_i$ (Lemma~\ref{lv:lem:units}(1) and (RM2) for $Z_{i'}=Z_{i'}\cap Z_i$); so $M+\mathrm L_{a^{i+1}}O\subseteq B_i+\mathrm L_{a^{i+1}}O$, and by monotonicity
\[
 \operatorname{rel}(M_i,M_{i+1})\ge\operatorname{rel}\bigl(\mathrm L_{a^i}V,\,B_i+\mathrm L_{a^{i+1}}O\bigr).
\]
\emph{Step 3: division by $a^i$.} Let $Y=B_i+\mathrm L_aO$. If $w=\mathrm L_{a^i}v=b+\mathrm L_{a^{i+1}}o$ with $v\in V$, $b\in B_i$, $o\in O$, then $b=\mathrm L_{a^i}(v-\mathrm L_ao)\in B_i\cap\mathrm L_{a^i}O=\mathrm L_{a^i}B_i$ by \eqref{lv:eq:sc}, say $b=\mathrm L_{a^i}b'$, and $w=\mathrm L_{a^i}(b'+\mathrm L_ao)\in\mathrm L_{a^i}Y$.

So $\mathrm L_{a^i}V\cap(B_i+\mathrm L_{a^{i+1}}O)\subseteq\mathrm L_{a^i}Y$, and by (C3), monotonicity, Lemma~\ref{c0:L7:lem:loc}(1) for $\mathrm L_{(a')^i}$ and $\mathrm L_{(a')^i}\mathrm L_{a^i}=N_{F/\Q}(a)^i$,
\[
 \operatorname{rel}\bigl(\mathrm L_{a^i}V,B_i+\mathrm L_{a^{i+1}}O\bigr)\ge\operatorname{rel}\bigl(\mathrm L_{a^i}V,\mathrm L_{a^i}Y\bigr)\ge\operatorname{rel}\bigl(N_{F/\Q}(a)^iV,N_{F/\Q}(a)^iY\bigr)=\operatorname{rel}(V,Y);
\]
the last equality is Lemma~\ref{lv:lem:units}(4): $V,Y\in\mathcal C_\ell([d])$ by (GZ), and $nV=V$, $nY=nB_i+\mathrm L_a(nO)=Y$ for $\ell\nmid n$ by Lemma~\ref{lv:lem:units}(2).

\emph{Step 4.} By (C3), (C4) and Steps 1--3,
\[
 \operatorname{rel}(V,M)=\operatorname{rel}(M_0,M_r)=\sum_{i<r}\operatorname{rel}(M_i,M_{i+1})\ge\sum_{i<r}\operatorname{rel}(V,B_i+\mathrm L_aO)\ge\nu\sum_{i<r}\bigl(\lambda_F(U)-\lambda_F(Z_i)\bigr)_+ .\qedhere
\]
\end{proof}

\begin{lemma}[Coprime elements]\label{lv:lem:coprime}
Let $\ell$ be a prime, $U\in\mathfrak L$, $V=\operatorname{loc}_\ell U$, $a_1,\dots,a_n\in\OO_F\setminus\{0\}$ pairwise coprime at $\ell$, and $Y_1,\dots,Y_n\in\mathcal D_\ell([d])$ with $\mathrm L_{a_v}O_\ell\subseteq Y_v$. Then $\operatorname{rel}_\ell(V,Y_1\cap\dots\cap Y_n)=\sum_v\operatorname{rel}_\ell(V,Y_v)$.
\end{lemma}

\begin{proof}
Induction on $n$; for $n=1$ both sides are $\operatorname{rel}_\ell(V,Y_1)$. Let $n\ge2$ and assume the assertion for $n-1$ elements; put $Y=Y_1\cap\dots\cap Y_{n-1}$, $b=a_1\cdots a_{n-1}$, $Y'=Y_n$ and $a=a_n$. Then $\mathrm L_bO_\ell\subseteq\mathrm L_{a_v}O_\ell\subseteq Y_v$ $(v<n)$, so $\mathrm L_bO_\ell\subseteq Y$, and $a,b$ are coprime at $\ell$.

By \eqref{lv:eq:coprime} choose $c=\alpha b+\beta a$ with $\ell\nmid N_{F/\Q}(c)$. For $w\in V\subseteq O_\ell$, $\mathrm L_cw=\mathrm L_b\mathrm L_\alpha w+\mathrm L_a\mathrm L_\beta w$, with $\mathrm L_b\mathrm L_\alpha w\in V\cap\mathrm L_bO_\ell\subseteq V\cap Y$ and $\mathrm L_a\mathrm L_\beta w\in V\cap Y'$ (Lemma~\ref{lv:lem:units}(1)). By Lemma~\ref{lv:lem:units}(3), $V=\mathrm L_cV\subseteq(V\cap Y)+(V\cap Y')$. By (C3), (C4) and (C5) with $t=1$,
\begin{align*}
 \operatorname{rel}_\ell(V,Y\cap Y')&=\operatorname{rel}_\ell(V,V\cap Y)+\operatorname{rel}_\ell(V\cap Y,V\cap Y')\\
 &=\operatorname{rel}_\ell(V,Y)+\operatorname{rel}_\ell\bigl((V\cap Y)+(V\cap Y'),V\cap Y'\bigr)=\operatorname{rel}_\ell(V,Y)+\operatorname{rel}_\ell(V,Y').
\end{align*}
Apply the induction hypothesis to $Y$.
\end{proof}

\begin{lemma}[Assignment of primes]\label{lv:lem:assign}
In the setting, for every prime $\ell\ne q$ there are $a_{\ell,v}\in\OO_F\setminus\{0\}$ $(1\le v\le k)$ such that:
\begin{enumerate}
\item for each $v$ there are $b,c\in\OO_F$ with $cu_v=a_{\ell,v}b$ and $\ell\nmid N_{F/\Q}(c)$;
\item $a_{\ell,v}$ and $a_{\ell,w}$ are coprime at $\ell$ for $v\ne w$;
\item $a_{\ell,v}=1$ unless $\ell$ divides $\prod_vN_{F/\Q}(u_v)$, and with $L_v=\frac1d\log|N_{F/\Q}u_v|$,
\[
 x_v:=\frac1d\sum_{\ell\ne q}v_\ell\bigl(N_{F/\Q}a_{\ell,v}\bigr)\log\ell\quad\text{satisfies}\quad L_v-(k-1)\log(2H)\le x_v\le L_v .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For a prime ideal $\mathfrak p\nmid q$ dividing $\prod_vu_v$ let $w(\mathfrak p)$ be the least $v$ with $v_{\mathfrak p}(u_v)=\max_{v'}v_{\mathfrak p}(u_{v'})$. For $\ell\ne q$, $v$ and $\mathfrak p\mid\ell$ put $n_{\mathfrak p}=v_{\mathfrak p}(u_v)$ if $\mathfrak p\mid\prod_{v'}u_{v'}$ and $w(\mathfrak p)=v$, and $n_{\mathfrak p}=0$ otherwise.

By the Chinese remainder theorem choose $a_{\ell,v}\equiv\pi_{\mathfrak p}^{n_{\mathfrak p}}$ modulo $\mathfrak p^{n_{\mathfrak p}+1}$ for all $\mathfrak p\mid\ell$, with $\pi_{\mathfrak p}\in\mathfrak p\setminus\mathfrak p^2$, and $a_{\ell,v}=1$ if all $n_{\mathfrak p}=0$. Then $a_{\ell,v}\ne0$ and $v_{\mathfrak p}(a_{\ell,v})=n_{\mathfrak p}\le v_{\mathfrak p}(u_v)$ for $\mathfrak p\mid\ell$.

(1) The ideal $\mathfrak d=\{c\in\OO_F:cu_v\in a_{\ell,v}\OO_F\}$ has $v_{\mathfrak p}(\mathfrak d)=\max(0,v_{\mathfrak p}(a_{\ell,v})-v_{\mathfrak p}(u_v))=0$ for $\mathfrak p\mid\ell$; so $\mathfrak d+\mathfrak m_\ell=\OO_F$, and $c\in\mathfrak d$ with $1-c\in\mathfrak m_\ell$ lies in no $\mathfrak p\mid\ell$.

(2) For $\mathfrak p\mid\ell$, $n_{\mathfrak p}>0$ for at most one $v$, namely $w(\mathfrak p)$.

(3) The first assertion holds by construction. By $v_\ell(N_{F/\Q}a)=\sum_{\mathfrak p\mid\ell}f_{\mathfrak p}v_{\mathfrak p}(a)$ and $v_{\mathfrak p}(u_v)=0$ for $\mathfrak p\mid q$ (Lemma~\ref{lv:lem:spaces}(1)),
\[
 x_v=\frac1d\sum_{\mathfrak p\nmid q,\ w(\mathfrak p)=v}v_{\mathfrak p}(u_v)\log N\mathfrak p,\qquad L_v-x_v=\frac1d\sum_{\mathfrak p\nmid q,\ w(\mathfrak p)\ne v}v_{\mathfrak p}(u_v)\log N\mathfrak p\ge0 .
\]
If $\mathfrak p\nmid q$, $v_{\mathfrak p}(u_v)>0$ and $w=w(\mathfrak p)\ne v$, then $v_{\mathfrak p}(u_w)\ge v_{\mathfrak p}(u_v)$, so
\[
 v_{\mathfrak p}(u_v)\le v_{\mathfrak p}(u_v-u_w)=v_{\mathfrak p}(Q(N_w-N_v))=v_{\mathfrak p}(N_w-N_v).
\]
Hence
\begin{align*}
 L_v-x_v&\le\frac1d\sum_{w\ne v}\sum_{\mathfrak p}v_{\mathfrak p}(N_w-N_v)\log N\mathfrak p=\frac1d\sum_{w\ne v}\log\bigl|N_{F/\Q}(N_w-N_v)\bigr|\\
 &=\sum_{w\ne v}\log|N_w-N_v|\le(k-1)\log(2H).\qedhere
\end{align*}
\end{proof}

\begin{lemma}[Products of steps]\label{lv:lem:comb}
Let $R',R\ge1$ be integers, $y,z\in\mathfrak F$ with integer steps, $y$ $R'$-bounded and $z$ $R$-bounded, $\eta_j=\lambda(y_{\ge R'-j})$ $(j<2R')$ and $\zeta_i=\lambda(z_{\ge R-i})$ $(i<2R)$. Then
\[
 \sum_{j<2R'}\sum_{i<2R}(\eta_j-\zeta_i)_+\ge\bigl(R'+\operatorname m(y)\bigr)\bigl(R-\operatorname m(z)\bigr)-\|\bar y\|\,\|\bar z\| .
\]
\end{lemma}

\begin{proof}
On $(0,1)$ with Lebesgue measure put $A(\theta)=\sum_j[\theta<\eta_j]$ and $B(\theta)=\sum_i[\theta<\zeta_i]$. As $\eta_j$ is nondecreasing in $j$, for integers $c$ with $1-R'\le c\le R'$ we have $A(\theta)\ge R'+c$ if and only if $\theta<\eta_{R'-c}=\lambda(y_{\ge c})$; so $A-R'$ has integer values in $[-R',R']$ and the law $\operatorname{law}(y)$ (the masses before \eqref{ic:eq:moments}).

Hence $\int A=R'+\operatorname m(y)$ and $\int(A-\int A)^2=\|y\|^2-\operatorname m(y)^2=\|\bar y\|^2$ (F1); likewise $\int B=R+\operatorname m(z)$, $\int(B-\int B)^2=\|\bar z\|^2$. As $(\eta-\zeta)_+=\eta-\min(\eta,\zeta)$ and $\int[\theta<\eta_j][\theta<\zeta_i]\,d\theta=\min(\eta_j,\zeta_i)$, the Cauchy--Schwarz inequality gives
\begin{align*}
 \sum_{j,i}(\eta_j-\zeta_i)_+&=\int A\,(2R-B)=\bigl(R'+\operatorname m(y)\bigr)\bigl(R-\operatorname m(z)\bigr)-\int\Bigl(A-\int A\Bigr)\Bigl(B-\int B\Bigr)\\
 &\ge\bigl(R'+\operatorname m(y)\bigr)\bigl(R-\operatorname m(z)\bigr)-\|\bar y\|\|\bar z\|.\qedhere
\end{align*}
\end{proof}

\begin{lemma}[Local defects of the evaluation]\label{lv:lem:defects}
In the setting, put $\Lambda=\log(2H)$ and $M_v=(x+\operatorname m(h))(R-\operatorname m(z_v))-\|\bar h\|\|\bar z_v\|$. With $x_v$ as in Lemma~\ref{lv:lem:assign}, $|x_v-\log Q|\le k\Lambda$ and
\[
 \sum_{\ell\ne q}\log\ell\sum_{j<2x}\delta^F_\ell\bigl(t_{j+1},W_{j+1}\bigr)\ge\sum_{v=1}^kx_vM_v .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lv:lem:spaces}(1), $\log(Q/2)\le L_v\le\log(2HQ)$; with Lemma~\ref{lv:lem:assign}(3) and $\log2\le\Lambda$, $-k\Lambda\le x_v-\log Q\le\Lambda$.

Fix $\ell\ne q$ and $0\le j<2x$; put $e=j+1$, $U=h_{\ge x-j}$, $V=\operatorname{loc}_\ell U$, $O=O_\ell$ and $X=t_e\operatorname{loc}_\ell(W_e)$, so that $d\,\delta^F_\ell(t_e,W_e)=\operatorname{rel}_\ell(V,X)$ (Lemma~\ref{lv:lem:spaces}(1)). For $1\le v\le k$ let $a=a_{\ell,v}$, $Z_{v,i}=(z_v)_{\ge R-i}$, $\zeta_{v,i}=\lambda_F(Z_{v,i})$ $(i<2R)$ and
\[
 Y_v=\sum_{i<2R}\mathrm L_{a^i}\operatorname{loc}_\ell(Z_{v,i})+\mathrm L_{a^{2R}}O.
\]

\emph{$X\subseteq Y_v$.} By Lemma~\ref{lv:lem:spaces}(1), $t_e=\sum_{i<e}\mathrm L_{u_v^iQ^{e-1-i}}\epsilon_iT_v$. For $w\in\operatorname{loc}_\ell(W_e)$, (RM2) and $\epsilon_iT_vW_e\subseteq(z_v)_{\ge R-i}$ give $\epsilon_iT_vw\in\operatorname{loc}_\ell(Z_{v,i})$ for $i<2R$, and $\epsilon_iT_vw\in O$ for all $i$. Let $b,c$ be as in Lemma~\ref{lv:lem:assign}(1).

As $\ell\nmid N_{F/\Q}(c)$ and $\ell\nmid N_{F/\Q}(Q)=Q^d$, Lemma~\ref{lv:lem:units}(1), (3) give, for $i<2R$ and for $i\ge2R$,
\begin{gather*}
 \mathrm L_{u_v^iQ^{e-1-i}}\operatorname{loc}_\ell(Z_{v,i})\subseteq\mathrm L_{u_v^i}\mathrm L_{c^i}\operatorname{loc}_\ell(Z_{v,i})=\mathrm L_{a^i}\mathrm L_{b^i}\operatorname{loc}_\ell(Z_{v,i})\subseteq\mathrm L_{a^i}\operatorname{loc}_\ell(Z_{v,i}),\\
 \mathrm L_{u_v^iQ^{e-1-i}}O\subseteq\mathrm L_{u_v^{2R}}\mathrm L_{c^{2R}}O\subseteq\mathrm L_{a^{2R}}O .
\end{gather*}
\emph{The bound.} The elements $a_{\ell,v}^{2R}$ are pairwise coprime at $\ell$ (Lemma~\ref{lv:lem:assign}(2)) and $\mathrm L_{a_{\ell,v}^{2R}}O\subseteq Y_v$. By monotonicity, Lemma~\ref{lv:lem:coprime} and Lemma~\ref{lv:lem:localell} with $r=2R$,
\[
 d\,\delta^F_\ell(t_e,W_e)\ge\operatorname{rel}_\ell\Bigl(V,\bigcap_vY_v\Bigr)=\sum_v\operatorname{rel}_\ell(V,Y_v)\ge\sum_vv_\ell\bigl(N_{F/\Q}a_{\ell,v}\bigr)\sum_{i<2R}(\eta_j-\zeta_{v,i})_+ .
\]
Multiply by $\log\ell/d$, sum over $\ell\ne q$ and $j<2x$, and use $x_v\ge0$ and Lemma~\ref{lv:lem:comb} for $y=h$ $(R'=x)$ and $z=z_v$.
\end{proof}

\begin{proposition}[Level inequality at a point $(s,q^m)$]\label{lv:prop:level}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $k,R,H\ge1$ be integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, $q$ a prime, $m\ge1$ an integer and $s\in\OO_F$ with $s\OO_F+q\OO_F=\OO_F$ and $2\overline{|s|}\le q^m$.

Let $C^{(m)}$ be the pencil through the $z_v$ at the nodes $q^mN_v$ (Definition~\ref{c0:L7:def:pencil} with $y_v=z_v$ and $q^mH$ in place of $H$), $h=C^{(m)}(s)$, and $\mathfrak n=\nu(y)\in X_q$ for a simple $y\in\mathfrak F$; in particular, $\mathfrak n=\nu(\bar y)$, the base point at the centred point $\bar y=y-\operatorname m(y)$, is admitted. Then, with $x=kR$,
\[
 \tilde\Phi_{\mathfrak n}(h)\le\sum_{v=1}^k\tilde\Phi_{\mathfrak n}(z_v)+m\log q\cdot\|\bar h\|\Bigl(\sum_{v=1}^k\|\bar z_v\|-\|\bar h\|\Bigr)+12k^3R^2\log(2H)+54x^2\log(2x)+41x^2(1+\log d)^2 .
\]
In particular, the assertion of Proposition~\ref{an:inp:level} holds.
\end{proposition}

\begin{proof}
We use the setting above, with $Q=q^m$; then $C^{(m)}(s)$ is defined by Lemma~\ref{lv:lem:spaces}(1).

\emph{Step 0: level zero.} By Definition~\ref{bt:def:nu},
\[
 \nu(\bar y)=\nu(y-\operatorname m(y))=s_{\operatorname m(y)}\mathfrak n,
\]
and $\nu(\bar y)\in X_q$. By Lemma~\ref{lv:lem:shift}, $\tilde\Phi_{\nu(\bar y)}(w)=\tilde\Phi_{\mathfrak n}(w)+\operatorname m(y)\log q\cdot\operatorname m(w)$ for simple $w\in\mathfrak F$; as $\operatorname m(h)=\sum_v\operatorname m(z_v)$ (Lemma~\ref{lv:lem:spaces}(4)), the assertion for $\mathfrak n$ is equivalent to that for $\mathfrak n^*=\nu(\bar y)$.

By Lemma~\ref{lv:lem:index}(4), $\lambda_q(\mathfrak n^*)=0$ and $\mathfrak n^*$ is integral beyond some $\varphi_0$. Below, $\beta_\varphi$ and $\Phi^\varphi$ are taken at $\mathfrak n^*$.

\emph{Step 1: the sum of the steps.} Let $\varphi\ge\varphi_0$. Sum Lemma~\ref{lv:lem:step} over $j<2x$. With $\Phi^\varphi(W_0)=0$ ((DF1), Lemma~\ref{lv:lem:index}(3)), Lemma~\ref{lv:lem:spaces}(4) and Lemma~\ref{lv:lem:defects},
\[
 \sum_{j<2x}\Phi^\varphi(h_{\ge x-j})\ge\Phi^\varphi(W_{2x})+\log Q\bigl(\|h\|^2-x^2\bigr)+\sum_vx_vM_v-C_1,\qquad C_1=\sum_{j<2x}c_j .
\]
\emph{Step 2: the lower bound for $\Phi^\varphi(W_{2x})$.} Step~2 of the proof of Lemma~\ref{sg:inp:level} uses of the base point only Step~0(a)--(c) there, i.e.\ $\mathfrak n^*\in X_q$, which holds here by Step~0 ($\lambda_q(\mathfrak n^*)=0$ enters there only in Step~3); so \eqref{sg:eq:lvlow} holds:
\[
 \sum_{v=1}^k\sum_{b=1-R}^R\Phi^\varphi\bigl((z_v)_{\ge b}\bigr)\le\Phi^\varphi(W_{2x})+C_2,\qquad C_2=8x^2\log(2H)+14x\log2+2x\log(2x+2).
\]
\emph{Step 3: the limit.} All steps of $h$ and $z_v$ lie in $\mathfrak L^{\rm st}$. Let $\varphi\to\infty$ by \eqref{sg:eq:lvlim}; as at the end of the proof of Lemma~\ref{sg:inp:level}, $\tilde\Phi_{\mathfrak n^*}(w)=-\sum_{b=1-R'}^{R'}\Phi_{\mathfrak n^*}(w_{\ge b})$ for $w=h$ $(R'=x)$ and $w=z_v$ $(R'=R)$. Hence
\[
 \tilde\Phi_{\mathfrak n^*}(h)\le\sum_v\tilde\Phi_{\mathfrak n^*}(z_v)-\log Q\bigl(\|h\|^2-x^2\bigr)-\sum_vx_vM_v+C_1+C_2 .
\]
\emph{Step 4: assembly.} Put $S=\sum_v\|\bar z_v\|$. As $\sum_v(R-\operatorname m(z_v))=x-\operatorname m(h)$, $\sum_vM_v=x^2-\operatorname m(h)^2-\|\bar h\|S$. By \eqref{ic:eq:moments}, $0\le x+\operatorname m(h)\le2x$, $0\le R-\operatorname m(z_v)\le2R$, $\|\bar h\|\le x$ and $\|\bar z_v\|\le R$; so $|M_v|\le4xR$. With $|x_v-\log Q|\le k\log(2H)$ (Lemma~\ref{lv:lem:defects}) and $\|h\|^2-\operatorname m(h)^2=\|\bar h\|^2$ (F1),
\begin{align*}
 -\log Q\bigl(\|h\|^2-x^2\bigr)-\sum_vx_vM_v&\le-\log Q\bigl(\|\bar h\|^2-\|\bar h\|S\bigr)+4k^3R^2\log(2H)\\
 &=m\log q\cdot\|\bar h\|(S-\|\bar h\|)+4k^3R^2\log(2H).
\end{align*}
\emph{Constants.} For $j<2x$,
\[
 \log(2+4d(j+1))\le\log(10dx)=\log d+\log5+\log(2x)\le\log d+4\log(2x),
\]
and $\sum_{j<2x}(2j+1)=4x^2$, $\sum_{j<2x}(3j+3)\le9x^2$; with $\log d\le(1+\log d)^2$, $C_1\le41x^2(1+\log d)^2+36x^2\log(2x)$. As $\log2\le\log(2x)$ and $2x+2\le(2x)^2$, $C_2\le8x^2\log(2H)+18x^2\log(2x)$. With $8x^2\le8k^3R^2$ this gives the assertion for $\mathfrak n^*$, hence for $\mathfrak n$.

\emph{Proposition~\ref{an:inp:level}.} Its hypotheses are those above, with base point $\nu(\bar y)$ (the centred case, $\bar y$ simple), together with $H<q$ and $y\in\mathfrak F^{\rm st}$ with integer steps and $R'$-bounded, and its error term is $2000(k+1)(k^3R^2\log(2H)+x^2\log(2x))+100x^2(1+\log d)^2$, which exceeds $12k^3R^2\log(2H)+54x^2\log(2x)+41x^2(1+\log d)^2$.
\end{proof}


\section{Induction and short intervals}\label{nf:heading171}
\sectionopening{In this section, we give the inductive step and then construct the lifts needed on short intervals. We begin in \S\ref{st:sss:step} with the step of the induction.}

\subsection{The step of the induction}\label{st:sss:step}
We prove the assertion of Proposition~\ref{iv:inp:step} of \S\ref{iv:sss:defs}. The proof combines the splitting $L=X+Q_zY$ and the values at the nodes of \S\ref{ib:sss:split} (Lemmas~\ref{ib:lem:split}, \ref{ib:lem:nodes}), the interpolation estimates of \S\ref{ia:sss:interp} (Lemmas~\ref{ia:lem:family}, \ref{ia:lem:stable}, \ref{ia:lem:ideal}, \ref{ia:lem:num}), the height and the reduction of the value of a rational pencil at $Q_z$ of \S\ref{ic:sss:height} (Corollaries~\ref{ic:cor:heightQ}, \ref{ic:cor:heightAAC}) and the recovery of $G_{P,l,j+1}$ (Proposition~\ref{ib:prop:recover}), following \cite[\S\S``The two inductions for a single interval'', ``Height of evaluation at a positive integer'']{abcQ}.

Besides the standing hypotheses and the data of Proposition~\ref{iv:inp:prime}, it uses Proposition~\ref{ex:inp:dcone} (through Lemma~\ref{ib:inp:fields} and Proposition~\ref{ib:prop:recover}).

\emph{Notation.} We keep the standing hypotheses of \S\ref{iv:sss:defs} and the data of Proposition~\ref{iv:inp:prime}, and the notation \eqref{ia:eq:notation}: $k_\ast=\lceil t^7\rceil$, $\mathcal N=\{0,-1,\dots,-k_\ast-1\}$, the weights $\omega_v$, $T_\ast=\sum_{v\in\mathcal N}\omega_v=2+\frac{k_\ast}2$, $\nu=c_l\sqrt{(2j+1)h}$, $\Xi$ as in \eqref{ia:eq:Xi}, and $q_\sigma$ formed from a pair $(E_1,E_2)$; put $k=k_\ast+2=|\mathcal N|$. For a rational filtration or a step-finite point $x$ of $\mathfrak F_P$ let $\operatorname m(x)$ be its mean and
\[
 \mathring x=x-\operatorname m(x),\qquad \|\mathring x\|^2=\|x\|^2-\operatorname m(x)^2,
\]
the identity by \eqref{ib:eq:centre} with $y=0$. Thus $\|\mathring x\|$ is $\|\bar x\|$ in the notation of \S\ref{ic:sss:height}, and $\operatorname m(x)$ is $\bar x$ in the notation of \S\ref{ib:sss:split}. For $c\in\R$ and a step-finite point $x$, $\nu_{x-c,x}$ is the image of $\nu_{x,x}$ under $(u,v)\mapsto(u-c,v)$, and $\nu_{x,x}$ is carried by the diagonal ($\int(u-v)^2\,d\nu_{x,x}=\operatorname{dist}(x,x)^2=0$) (as in the paragraph before Lemma~\ref{ib:lem:boxQ}); hence
\begin{equation}\label{st:eq:transl}
 \operatorname{dist}(x-c,x)=|c| .
\end{equation}
For a rational filtration $x$, a prime $P$ and $\vartheta\ge0$: $\operatorname{law}(x_P)=\operatorname{law}(x)$, so $\|x_P\|=\|x\|$ and $\operatorname m(x_P)=\operatorname m(x)$; $(x-c)_P=x_P-c$, $(\vartheta\cdot x)_P=\vartheta\cdot x_P$, $\deg_\Q(x-c)=\deg_\Q x$, $\deg_\Q(\vartheta\cdot x)=\vartheta\deg_\Q x$, and $\operatorname{dist}(x_P,y_P)\le\operatorname{dist}(x,y)$ (\S\ref{iv:sss:defs} and the paragraph before Lemma~\ref{ib:lem:boxQ}).

\emph{Model hypotheses.} The results of \S\ref{ic:sss:height} assume (E0) of Proposition~\ref{inp:engchar0}; (E0) holds (the paragraph after Proposition~\ref{inp:engchar0}).

\begin{lemma}[Constants]\label{st:lem:consts}
Let $l\in\Lambda$, $30\Delta\le z\le2J$, $Q=\lfloor e^{z/2}\rfloor$, $D',D''\le\frac12J^2$ and $1\le R'\le l^2$. Then:
\begin{enumerate}
\item $k\le l$, $2\le T_\ast\le l$ and $T_\ast c_l\ge1$;
\item $\frac{14}{c_l}+3t^{-8}\le\frac u2$ and $\frac4l+J^{-8}\le\frac u2$;
\item with $x=kR'$: $(k+8)x^2\log(2k)+39x^2\log(2x)\le l^{10}$ and $x+2k\le l^4$;
\item $T_\ast c_l(D'+D''+l^5)\le J^4$, $D:=D'+D''+\sigma_l\log Q+l^{21}\le2J^2$ and $l^{21}+l^{60}\le l^{219}$;
\item $Q\ge2$, $0\le\log Q\le J$, and $2t^{-5}+4u\le\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{ia:lem:consts}: $t\ge10^6$, $l\ge t^{20}$, $\frac12t^{20}\le c_l\le l$, $k_\ast\le2t^7$.

(1) $k\le2t^7+2\le t^{20}\le l$; $2\le T_\ast=2+\frac{k_\ast}2\le k\le l$; $T_\ast c_l\ge t^{20}\ge1$.

(2) $\frac{14}{c_l}+3t^{-8}\le28t^{-20}+3t^{-8}\le4t^{-8}\le\frac12t^{-11/2}=\frac u2$, as $8t^{-5/2}\le1$. As $J=t^{530b}\ge t$, $\frac4l+J^{-8}\le4t^{-20}+t^{-8}\le\frac u2$.

(3) $x\le l^3$, $k+8\le2l$, and $\log(2k)\le\log(2x)\le\log(2l^3)\le l$, as $l\ge10^{120}$; so the left side is at most $2l^8+39l^7\le l^{10}$. Also $x+2k\le l^3+2l\le l^4$.

(4) By (1) and Lemma~\ref{ia:lem:consts}, $T_\ast\le l$ and $c_l\le l$; and $l^{530}\le J$ (Lemma~\ref{iv:lem:consts}(3)),
\[
 T_\ast c_l(D'+D''+l^5)\le l^2(J^2+l^5)\le J^{2+2/530}+J^{7/530}\le J^4.
\]
By Lemma~\ref{iv:lem:consts}(3), $\sigma_l\le2lt^{-2}\le l$, and $\log Q\le\frac z2\le J$; so
\[
 \sigma_l\log Q+l^{21}\le J^{1+1/530}+J^{21/530}\le J^2,\qquad D\le J^2+J^2.
\]
As $l\ge2$, $l^{21}+l^{60}\le2l^{60}\le l^{219}$.

(5) By Lemma~\ref{iv:lem:consts}(2), $z\ge30\Delta\ge600$, so $Q\ge\lfloor e^{300}\rfloor\ge2$; $\log Q\le\frac z2\le J$. As $u\le t^{-5}$, $2t^{-5}+4u\le6t^{-5}\le\frac12$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{iv:inp:step}]
Put $Q=Q_z$, $z_1=\frac z2+\Delta$, $z_2=z-\log Q$, and let $A=\lfloor e^{z_1}\rfloor$, $B'=\lfloor e^{z_2}\rfloor$ be as in \S\ref{ib:sss:split}; $A,B'\ge1$.

\emph{Step 1: splitting.} Let $X=\omega_{2A-1,0}-A$ and $Y=\omega_{2B'-1,1}-B'$, with the coordinates of $\Omega$ (\S\ref{sssec:engproof}, before Lemma~\ref{inp:coordsizes}). Then $X$ is uniform on $\{-A,\dots,A\}$ and depends on $\{(2A-1,0)\}$, $Y$ is uniform on $\{-B',\dots,B'\}$ and depends on $\{(2B'-1,1)\}$, and these sets are disjoint.

Put $L=X+QY$. By Lemma~\ref{ib:lem:split}(1), $X,Y,L$ are random integers of sizes $z_1,z_2,z$; let $g_v$ $(|v|\le J)$ be as in Lemma~\ref{ib:lem:split}(2), and fix for every $P\in\mathcal P_J$ a pair $(E^P_1,E^P_2)$ as in Lemma~\ref{ib:lem:split}(3). In what follows, at a prime $P$, $q_\sigma$ is formed from $(E^P_1,E^P_2)$ and the interval structure $T_{P,l}$, as in \S\ref{ia:sss:interp}.

\emph{Step 2: the values at the nodes.} $\mathcal L_{l,j+1}(z_1,e_1,D')$ for $V=X$ and $\mathcal L_{l,j}(z_2,e_2,D'')$ for $V=Y$ give rational filtrations $y_1,y_2$ with mean $0$, range at most $t+1$, $\deg_\Q y_1\le D'$, $\deg_\Q y_2\le D''$, and sets $B_1,B_2\subseteq\mathcal P_J$ with $0\le|B_i|\le e_i|\mathcal P_J|$ $(i=1,2)$, as in the hypotheses of Lemma~\ref{ib:lem:nodes}. In particular $e_1,e_2\ge0$; put
\[
 \varepsilon=e_1+e_2\in[0,2t^{-5}],\qquad e=c_l\varepsilon+6 .
\]
By Lemma~\ref{ia:lem:num}, $\nu\ge10$ and $1\le e\le\nu/5$. Lemma~\ref{ib:lem:nodes} with $D_1=D'$, $D_2=D''$ gives rational filtrations $y_v,z_v$ $(v\in\mathcal N)$, an integer $R\le l^2$, $r\ge0$ and $B_3\subseteq\mathcal P_J$, $|B_3|\le(\varepsilon+l^{-1})|\mathcal P_J|$, with, for $v\in\mathcal N$:
\begin{enumerate}
\item[(N1)] $\operatorname m(y_v)=0$, $\|y_v\|=r$; $z_v$ has integer steps and range at most $R':=\max(R,1)\le l^2$; $|\operatorname m(z_v)|\le2$, $\operatorname{dist}(z_v,\omega_v\cdot y_v)\le2$ and $\operatorname{dist}(\mathring z_v,\omega_v\cdot y_v)\le2$;
\item[(N2)] $\sum_{v\in\mathcal N}\deg_\Q z_v\le T_\ast c_l(D'+D''+l^5)$;
\item[(N3)] $\operatorname{dist}((y_v)_P,\varphi_{P*}q_v)\le c_l\varepsilon+5=e-1$ for $P\in\mathcal P_J\smallsetminus B_3$.
\end{enumerate}
For every prime $P$, by (N1) and the rules for reductions in the notation paragraph,
\begin{equation}\label{st:eq:zP}
 \operatorname{dist}\bigl((z_v)_P,\omega_v\cdot(y_v)_P\bigr)\le2,\qquad \operatorname{dist}\bigl((\mathring z_v)_P,\omega_v\cdot(y_v)_P\bigr)\le2,\qquad \operatorname{dist}\bigl((z_v)_P,(\mathring z_v)_P\bigr)=|\operatorname m(z_v)|\le2,
\end{equation}
the last by \eqref{st:eq:transl}.

\emph{Step 3: the pencil at $Q$.} Let $\mathsf h=C^\Q(Q)$ be the value at $Q$ of the rational pencil through the $z_v$ at the nodes $v\in\mathcal N$ (\S\ref{ic:sss:height}; in the indexing of Corollary~\ref{ic:cor:heightAAC}, $z_{1-v'}$ at the node $N_{v'}=1-v'$, $1\le v'\le k$). The nodes are distinct, $-k\le v\le0$, and $Q\ge1$.

Corollary~\ref{ic:cor:heightQ} with $H=k$, $R'$ in place of $R$ and the integer $Q$ in place of $u$ gives: $\mathsf h$ is a rational filtration of range at most $kR'$ with integer steps, and, by Lemma~\ref{st:lem:consts}(3),
\begin{equation}\label{st:eq:deg1}
 \deg_\Q \mathsf h\le\sum_{v\in\mathcal N}\deg_\Q z_v+\log Q\cdot\|\mathring{\mathsf h}\|\Bigl(\sum_{v\in\mathcal N}\|\mathring z_v\|-\|\mathring{\mathsf h}\|\Bigr)+l^{10}.
\end{equation}
By Corollary~\ref{ic:cor:heightQ} and (N1),
\begin{equation}\label{st:eq:mean}
 \operatorname m(\mathsf h)=\sum_{v\in\mathcal N}\operatorname m(z_v),\qquad|\operatorname m(\mathsf h)|\le2k .
\end{equation}

\emph{Step 4: the good primes.} The hypotheses of Corollary~\ref{ic:cor:heightAAC} hold for $k$, $R'$, $Q$ and the $z_v$: $J\ge361^2$ \eqref{ea:eq:Jlarge}; $l^{530}\le J$ (Lemma~\ref{iv:lem:consts}(3)); $(1+\log d)^2\le(1+\log d)^{E_n}\le\delta_F(E_n)\le J$ and $\delta_F\le\delta_F(E_n)\le J$ (definition of $\delta_F(\cdot)$ in \S\ref{sec:notation}, and $J\ge Q_m\delta_F(E_n)$); $2\le k\le l$ and $1\le R'\le l^2$; $Q\ge2$ and $\log Q\le2J$ (Lemma~\ref{st:lem:consts}(1), (5)); $\sum_v\deg_\Q z_v\le J^4$ by (N2) and Lemma~\ref{st:lem:consts}(4). It gives $B_4\subseteq\mathcal P_J$ with $|B_4|\le2l^{-1}|\mathcal P_J|$. Put
\[
 \mathcal B=B_3\cup B_4,\qquad |\mathcal B|\le\varsigma|\mathcal P_J|,\qquad \varsigma=\varepsilon+3l^{-1}.
\]
For $P\in\mathcal P_J\smallsetminus\mathcal B$:
\begin{enumerate}
\item[(G1)] the classes of $0,-1,\dots,-k_\ast-1,Q$ in $\F_P$ are distinct, i.e.\ $\bar Q\notin\bar{\mathcal N}$;
\item[(G2)] $\operatorname{dist}\bigl(\mathsf h_P,\mathcal I(\mathcal N,a;Q)\bigr)\le\sum_{v\in\mathcal N}\operatorname{dist}\bigl((z_v)_P,a_v\bigr)+1$ for all points $a_v$ $(v\in\mathcal N)$ of $\mathfrak F_P$;
\item[(G3)] (N3) holds.
\end{enumerate}
As $\varsigma<1$ (Lemma~\ref{st:lem:consts}(2), (5)), $\mathcal P_J\smallsetminus\mathcal B\ne\varnothing$.

\emph{Step 5: the norm deficit.} Fix $P_0\in\mathcal P_J\smallsetminus\mathcal B$, and put $N=\|\mathring{\mathsf h}\|$ and $S=\sum_{v\in\mathcal N}\|\mathring z_v\|$.

(a) By the triangle inequality, Lemma~\ref{ia:lem:family} ($\|\varphi_{P_0*}q_0\|=\nu$) and (G3),
\[
 r=\|(y_0)_{P_0}\|\le\nu+\operatorname{dist}((y_0)_{P_0},\varphi_{P_0*}q_0)\le\nu+e-1.
\]

(b) By (N1), $\|\mathring z_v\|\le\operatorname{dist}(\mathring z_v,\omega_v\cdot y_v)+\omega_vr\le2+\omega_vr$; with (a) and $2k\le15T_\ast$,
\[
 S\le2k+T_\ast r\le2k+T_\ast(\nu+e-1)\le T_\ast(\nu+e+14).
\]
(c) Lemma~\ref{ia:lem:stable} applies in $\mathfrak F_{P_0}$ to the $\nu$-regular family $(\varphi_{P_0*}q_\sigma)_\sigma$ (Lemma~\ref{ia:lem:family}), $\sigma=Q$ (G1), $e$, $r$, $r_0=2$, the points $(y_v)_{P_0}$ ($\|(y_v)_{P_0}\|=r$, and (G3)) and $a_v=(\mathring z_v)_{P_0}$ (\eqref{st:eq:zP}). As $\|a_v\|=\|\mathring z_v\|$,
\[
 S-\bigl\|\mathcal I(\mathcal N,a;Q)\bigr\|\le\Xi(\nu,e,4).
\]
(d) By \eqref{st:eq:transl}, \eqref{st:eq:mean}, (G2) and \eqref{st:eq:zP},
\[
 \operatorname{dist}\bigl(\mathring{\mathsf h}_{P_0},\mathcal I(\mathcal N,a;Q)\bigr)\le|\operatorname m(\mathsf h)|+\sum_{v\in\mathcal N}\operatorname{dist}\bigl((z_v)_{P_0},(\mathring z_v)_{P_0}\bigr)+1\le4k+1\le5k .
\]
As $N=\|\mathring{\mathsf h}_{P_0}\|\ge\|\mathcal I(\mathcal N,a;Q)\|-5k$ and $\Xi(\nu,e,4)+5k=\Xi(\nu,e,9)$ \eqref{ia:eq:Xi},
\begin{equation}\label{st:eq:SN}
 S-N\le\Xi(\nu,e,9).
\end{equation}
(e) \emph{Claim: $N(S-N)\le T_\ast c_l\sigma_l$.} If $S\le N$, the left side is at most $0$. Otherwise $0\le N<S\le T_\ast(\nu+e+14)$ by (b), and $0<S-N\le\Xi(\nu,e,9)$ by \eqref{st:eq:SN}; Lemma~\ref{ia:lem:num} and \eqref{iv:eq:consts} give
\[
 N(S-N)\le T_\ast(\nu+e+14)\,\Xi(\nu,e,9)\le T_\ast\Bigl(1+\frac3{\sqrt t}\Bigr)c_l^2h=T_\ast c_l\sigma_l .
\]

\emph{Step 6: the degree of $\mathsf h$.} By \eqref{st:eq:deg1}, $\log Q\ge0$, Step~5(e), (N2), $T_\ast c_l\ge1$ and $l^5+l^{10}\le l^{21}$,
\[
 \deg_\Q \mathsf h\le T_\ast c_l(D'+D''+l^5)+T_\ast c_l\sigma_l\log Q+l^{10}\le T_\ast c_l\bigl(D'+D''+\sigma_l\log Q+l^{21}\bigr).
\]

\emph{Step 7: the filtration $w$.} Put $\vartheta=(T_\ast c_l)^{-1}\in(0,1]$ and
\[
 w=\vartheta\cdot\mathring{\mathsf h} .
\]
The steps of $w$ are steps of $\mathsf h$, so $w$ is a rational filtration; $\operatorname m(w)=\vartheta\operatorname m(\mathring{\mathsf h})=0$; by \eqref{st:eq:mean} and Lemma~\ref{st:lem:consts}(3), $w$ has range at most $\vartheta(kR'+2k)\le l^4$; by Step~6,
\[
 \deg_\Q w=\vartheta\deg_\Q \mathsf h\le D=D'+D''+\sigma_l\log Q+l^{21}.
\]
Let $P\in\mathcal P_J\smallsetminus\mathcal B$ and
\[
 b_P=G_{j+1}(E^P_1+QE^P_2)\boxplus G_j(E^P_2)\in\mathcal P(\mathfrak W'_P),
\]
so that $q_Q=c_l\cdot b_P$. As $\varphi_{P*}$ commutes with $\vartheta\cdot$ (Lemma~\ref{rp:lem:monotone}) and by ($\Phi$1), $\varphi_{P*}b_P=\vartheta\cdot(T_\ast\cdot\varphi_{P*}q_Q)$ and $w_P=\vartheta\cdot\mathring{\mathsf h}_P$, so
\[
 \operatorname{dist}(w_P,\varphi_{P*}b_P)=\vartheta\operatorname{dist}(\mathring{\mathsf h}_P,T_\ast\cdot\varphi_{P*}q_Q)\le\vartheta\bigl(|\operatorname m(\mathsf h)|+\operatorname{dist}(\mathsf h_P,\mathcal I_P)+\operatorname{dist}(\mathcal I_P,T_\ast\cdot\varphi_{P*}q_Q)\bigr),
\]
with $\mathcal I_P=\mathcal I(\mathcal N,(\omega_v\cdot\varphi_{P*}q_v)_v;Q)$ and \eqref{st:eq:transl}. By (G2) with $a_v=\omega_v\cdot\varphi_{P*}q_v$, \eqref{st:eq:zP}, ($\Phi$1) and (G3),
\[
 \operatorname{dist}(\mathsf h_P,\mathcal I_P)\le\sum_{v\in\mathcal N}\Bigl(\operatorname{dist}\bigl((z_v)_P,\omega_v\cdot(y_v)_P\bigr)+\omega_v\operatorname{dist}\bigl((y_v)_P,\varphi_{P*}q_v\bigr)\Bigr)+1\le2k+T_\ast(c_l\varepsilon+5)+1 .
\]
By Lemma~\ref{ia:lem:ideal} for $\varphi_{P*}q$ at $\sigma=Q$ (G1) and ($\Phi$1), $\operatorname{dist}(\mathcal I_P,T_\ast\cdot\varphi_{P*}q_Q)\le3T_\ast c_l(u+t^{-8})$. With \eqref{st:eq:mean}, $4k+1\le9T_\ast$ and Lemma~\ref{st:lem:consts}(2),
\[
 \operatorname{dist}(w_P,\varphi_{P*}b_P)\le\frac{T_\ast\bigl(c_l\varepsilon+14+3c_l(u+t^{-8})\bigr)}{T_\ast c_l}=\varepsilon+\frac{14}{c_l}+3u+3t^{-8}\le\varepsilon+\frac72u .
\]

\emph{Step 8: recovery.} Proposition~\ref{ib:prop:recover} applies to $X,Y,L$, the pairs $(E^P_1,E^P_2)$, $w$ (mean $0$, range at most $l^4$, $\deg_\Q w\le D\le2J^2$ by Lemma~\ref{st:lem:consts}(4)), the set $\mathcal B$ with $\varsigma$, the error $\varepsilon+\frac72u$ and $\varepsilon'=\varepsilon+4u$: by Lemma~\ref{st:lem:consts}(2), (5),
\[
 \varsigma+l^{-1}=\varepsilon+\tfrac4l\le\varepsilon'\!,\qquad \varepsilon+\tfrac72u+\tfrac4l\le\varepsilon',\qquad \varepsilon'\le2t^{-5}+4u\le\tfrac12 .
\]
It gives $\mathcal L_{l,j+1}(z,\varepsilon',D+l^{60})$. As $D+l^{60}\le D'+D''+\sigma_l\log Q+l^{219}$ (Lemma~\ref{st:lem:consts}(4)), the monotonicity after Definition~\ref{iv:def:L} gives the claim.
\end{proof}

\begin{remark}\label{st:rem:use}
Proposition~\ref{iv:inp:step} holds for every choice of data as in Proposition~\ref{iv:inp:prime} ; it uses these data only through \S\S\ref{ia:sss:interp} and~\ref{ib:sss:split}. The exceptional set of $w$ consists of the primes of the two shorter lifts, the rounding and addition of Lemma~\ref{ib:lem:nodes}, and the reduction of the value at $Q$ (Corollary~\ref{ic:cor:heightAAC}); the error $\varepsilon+\frac72u$ consists of the errors of the two shorter lifts, $14/c_l$ from the weights and the rounding, and $3(u+t^{-8})$ from Lemma~\ref{ia:lem:ideal}.
\end{remark}


\subsection{Lifts at short sizes}\label{sa:sss:start}
We prove the assertion of Proposition~\ref{iv:inp:start} of \S\ref{iv:sss:defs} from three statements on the per-prime data: the existence of ladders at a second width (Proposition~\ref{sa:inp:ladder}, proved through Proposition~\ref{ls:prop:ladder} of \S\ref{ls:ss:ladder}), the initial column of a two-index scheme (Proposition~\ref{sa:inp:zero}) and its successor step (Proposition~\ref{sa:inp:succ}), following \cite[\S``The short interval and the comparison of widths'']{abcQ}.

We define the two-index statements $\mathcal B_{k,j}$ (Definition~\ref{sa:def:B}), verify the numerical relations between the constants (Lemma~\ref{sa:lem:num}) and the admissibility of the two widths at the primes of $\mathcal P_J$ (Lemma~\ref{sa:lem:adm}), derive $\mathcal B_{j,j}$ by induction on $k$ (Lemma~\ref{sa:lem:least}), prove the comparison of the two widths at one prime (Lemma~\ref{sa:lem:compare}) from projections onto cones of points (Lemmas~\ref{sa:lem:cones}, \ref{sa:lem:forget}), the norms of ladder points (Lemma~\ref{sa:lem:ladder}) and two estimates obtained by adding an independent variable (Lemmas~\ref{sa:lem:up}, \ref{sa:lem:lo}), and pass from $\mathcal B_{j,j}$ to lifts of $G_{P,l,j}$ (Lemma~\ref{sa:lem:diag}).

Besides the standing hypotheses of \S\ref{iv:sss:defs} and the data of Proposition~\ref{iv:inp:prime}, we use Proposition~\ref{ex:inp:dcone} (in Lemmas~\ref{sa:lem:ladder}, \ref{sa:lem:compare}, in Proposition~\ref{sa:inp:zero} and, through (T7) of Lemma~\ref{ib:inp:fields}, in the truncation Lemma~\ref{ib:lem:clip}); the partition points of $\mathfrak W'_P$, the digit filtration and the ladders of width $\eta_0$ are those of (IP1).

\emph{Constants.} We keep the standing hypotheses and the notation of \S\ref{iv:sss:defs}; in particular $t\ge10^6(\lambda'_n+1)^3\ge10^6(n+1)^3$ \eqref{ea:eq:tlower}, $\log J\le t$, $\frac12t^b\le l\le t^b$ and $l^{530}\le J$ for $l\in\Lambda$ (Lemma~\ref{iv:lem:consts}), and $D_\ast=\lceil J^{10n+60}\rceil=e^\Delta$. For $0\le\xi\le1$ put $h(\xi)=\log\frac{1+\xi/2}{1-\xi/4}$, so that $h=h(\eta_0)$, and
\begin{equation}\label{sa:eq:consts}
\begin{gathered}
 N_\eta=8nt^{12},\qquad \eta_1=\eta_0+\frac2{N_\eta},\qquad \Theta=t^{14},\qquad \rho=t^{-28(n+1)-1},\qquad K_i=D_\ast^i+2\quad(i\in\N),\\
 e_k=\Theta^k\rho\,l,\qquad \delta_k=\Theta^k\sqrt{t\rho}\;l\qquad(k\in\N,\ l\in\Lambda).
\end{gathered}
\end{equation}
Since $b-1=84n+93+\lambda'_n$ and $t\ge2$,
\begin{equation}\label{sa:eq:lbig}
 l\ge\tfrac12t^b\ge t^{b-1}\ge t^{84n+93}\qquad(l\in\Lambda).
\end{equation}

\begin{lemma}[Numerical relations]\label{sa:lem:num}
Under the standing hypotheses, for $l\in\Lambda$:
\begin{enumerate}
\item $1\le N_\eta$ and $202N_\eta\le\Theta$;
\item $t^6\le\rho^3l$ and $\Theta^{n+1}\sqrt{t\rho}=1$;
\item $0<\eta_0\le\eta_1\le2t^{-2}$, $0\le n\bigl(h(\eta_1)-h(\eta_0)\bigr)\le\frac14t^{-12}$, $0\le h(\eta_0)\le h(\eta_1)$ and $n\,h(\eta_1)\le1$;
\item $2K_iJ^{45}\le K_{i+1}$ for $i\in\N$;
\item $400\,n\log K_{3n+51}\le t^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $N_\eta\ge8$. As $t^2\ge10^{12}(n+1)^6\ge1616n$, $202N_\eta=1616nt^{12}\le t^{14}=\Theta$.

(2) By \eqref{sa:eq:lbig},
\[
 \rho^3l\ge t^{-84(n+1)-3}t^{84n+93}=t^6.
\]
As $t\rho=t^{-28(n+1)}$, $\sqrt{t\rho}=t^{-14(n+1)}=\Theta^{-(n+1)}$.

(3) $h(0)=0$ and $h'(\xi)=\frac1{2+\xi}+\frac1{4-\xi}\in[0,1]$ for $0\le\xi\le1$. As $0<\eta_0=t^{-2}\le\eta_1=t^{-2}+\frac14n^{-1}t^{-12}\le2t^{-2}\le1$,
\[
 0\le h(\eta_1)-h(\eta_0)\le\eta_1-\eta_0=\frac2{N_\eta}=\frac{t^{-12}}{4n},\qquad 0\le h(\eta_0)\le h(\eta_1)\le\eta_1\le2t^{-2},
\]
and $nh(\eta_1)\le2nt^{-2}\le1$.

(4) $D_\ast\ge J^{70}\ge6J^{45}$ and $D_\ast^i\ge1$, so
\[
 K_{i+1}\ge D_\ast\cdot D_\ast^i\ge2J^{45}D_\ast^i+4J^{45}=2K_iJ^{45}.
\]

(5) $K_{3n+51}\le3D_\ast^{3n+51}$, and $\log D_\ast=\Delta\le(10n+61)t$ (Lemma~\ref{iv:lem:consts}(2)); with $\log3\le2\le2t$,
\[
\begin{aligned}
 400\,n\log K_{3n+51}&\le400\,n\bigl((3n+51)(10n+61)+2\bigr)t=\bigl(12000n^3+277200n^2+1245200n\bigr)t\\
 &\le10^6(n+1)^3t\le t^2 .
\end{aligned}
\]
\end{proof}

\begin{lemma}[Admissibility at the primes]\label{sa:lem:adm}
Let
\[
 P\in\mathcal P_J,\qquad p=P,\qquad l\in\Lambda,\qquad \theta=l(2-\frac{\eta_1}2),\qquad R=l(1+\frac{\eta_1}2).
\]
Then:
\begin{enumerate}
\item $p\ge7$, $\theta+R=3l$, $\theta\le2l$, $l\le R\le2l$, $n\log p\le t^2$, $4\le t$, $t^2\le J$, and
\[
 16\,l\sqrt{H(2J^{-3})+2J^{-2}}\le1,\qquad H(x)=-x\log x-(1-x)\log(1-x);
\]
\item for $\eta\in\{\eta_0,\eta_1\}$: $0<\eta<\frac14$, $2\le l$ and $2l\le p$;
\item $p^n\le K_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:bertrand}, $J^{10}\le p\le2J^{10}$; $J\ge10^{200}$ \eqref{ea:eq:Jlarge}.

(1) $p\ge J^{10}\ge7$; $\theta+R=3l$; $\theta\le2l$ and $l\le R\le2l$ as $0\le\eta_1\le2$ (Lemma~\ref{sa:lem:num}(3)). $n\log p\le n(\log2+10\log J)\le n(1+10t)\le t^2$, as $t\ge10^6(n+1)^3$. $t\ge10^6$, and $t^2\le t^{530b}=J$. For $0<x\le\frac12$, $H(x)\le x(1+\log\frac1x)$; with $x=2J^{-3}$, $H(x)\le2J^{-3}(1+3\log J)\le J^{-2}$, so $16l\sqrt{H(x)+2J^{-2}}\le16\sqrt3\,lJ^{-1}\le28J^{1/530-1}\le1$.

(2) $0<\eta_0\le\eta_1\le2t^{-2}<\frac14$; $l\ge t^2\ge2$ and $2l\le2J^{1/530}\le J^{10}\le p$ (Lemma~\ref{iv:lem:consts}(3)).

(3) $p^n\le2^nJ^{10n}\le J^{10n+1}\le D_\ast\le K_1$, as $n\log2\le\log J$ (Lemma~\ref{iv:lem:consts}(1)).
\end{proof}

\emph{Assignments.} Let $P\in\mathcal P_J$ and $p=P$. We use the map $F'_P$ of (IP1), the partition points $\mathfrak p(Z)=F'_P([\pi_Z])$ of the dense filtered space with partition points $(\mathfrak W'_P,F'_P)$ and the digit filtration $D_P$ of (IP1), and the sets $\mathfrak E^{(i)}_P$, assignments, the relation $x\preceq y$ \eqref{iv:eq:Le}, $x^\uparrow$, the extension $\mathcal Ex$ \eqref{iv:eq:ext}, $I_{\eta,l}$, $\gamma_{\eta,l}$, $h(\eta)$ \eqref{iv:eq:width} and ladders (Definition~\ref{iv:def:ladder}) of \S\ref{iv:sss:defs}, formed in $(\mathfrak W'_P,F'_P)$.

For $E\in\mathfrak E_P$ and $i\le n$, $E\bmod P^i=E^{[i]}\in\mathfrak E^{(i)}_P$. For assignments $x,y$ of length $i$ and $\delta\ge0$ write $x\preceq_\delta y$ if
\[
 \operatorname{dist}\bigl(x(E+E')\boxplus y(E'),\ x(E)\boxplus y(E')\bigr)\le\delta\qquad\text{for all $E,E'\in\mathfrak E^{(i)}_P$ with $(E,E')$ jointly uniform;}
\]
so $x\preceq y$ if and only if $x\preceq_0y$. Let $P_\ast=P_{\mathcal G}$ be the nearest-point projection of $\mathcal P(\mathfrak W'_P)$ onto the closed cone $\mathcal C_\ast$ of invariant points (Lemma~\ref{ib:lem:cat}(1) with $\mathcal H=\mathcal G$, and Lemma~\ref{rp:lem:inner}(6) for closure under the cone operations). Put $\mathcal E^0x=x$ and $\mathcal E^{m+1}x=\mathcal E(\mathcal E^mx)$ for assignments $x$.

\begin{definition}[Two-width systems]\label{sa:def:two}
Let $l\in\Lambda$. A \emph{two-width system} $\mathbf T$ for $l$ consists, for every $P\in\mathcal P_J$, of a ladder $L^1_P=(G^1_{P,i},q^1_{P,i})_{i\in\N}$ on $D_P$ with width $\eta_1$ and parameter $l$ (Definition~\ref{iv:def:ladder}). We write $L^0_P=(G^0_{P,i},q^0_{P,i})_i$ for the ladder $(L^{P,l}_i,q^{P,l}_i)_i$ of (IP1), with width $\eta_0$; so the maps $G_i$ of $T_{P,l}$ satisfy
\[
 G_i(E)=G^0_{P,i}(E\bmod P^i)\qquad(E\in\mathfrak E_P,\ 0\le i\le n),
\]
$G^\iota_{P,i}$ is an equivariant centred assignment of length $i$ and $G^\iota_{P,0}=0$ $(\iota=0,1)$. For $0\le k\le j\le n$ put $H_{P,k,j}=\mathcal E^{j-k}G^1_{P,k}$, an assignment of length $j$; $H_{P,j,j}=G^1_{P,j}$.
\end{definition}

\begin{definition}[The two-index statements]\label{sa:def:B}
Let $l\in\Lambda$, $\mathbf T$ a two-width system for $l$, and $0\le k\le j\le n$. Let $\mathcal B_{k,j}(\mathbf T)$ be the statement: there are equivariant assignments $y_P$ of length $j$ $(P\in\mathcal P_J)$ such that
\begin{enumerate}
\item[(B1)] there is $B\subseteq\mathcal P_J$ with $|B|\le9\Theta^k\rho\,|\mathcal P_J|$ such that for $P\in\mathcal P_J\smallsetminus B$:
\[
 l\cdot G^0_{P,j}\preceq_{\delta_k}y_P,\qquad y_P\preceq_{\delta_k}l\cdot H_{P,k,j},\qquad \|P_\ast(y_P(E))\|\le2e_k\quad(E\in\mathfrak E^{(j)}_P);
\]
\item[(B2)] for every random integer $V$ depending on a finite set, with $|V|\le K_{2n+50-k}$ and with a reduction modulo $P^n$ of closeness $2J^{-5}$ at every $P\in\mathcal P_J$, there are a rational filtration $u$ with mean $0$, range at most $6\Theta^klt^2$ and $\deg_\Q u\le3\Theta^kl^{255}$, and $B'\subseteq\mathcal P_J$ with $|B'|\le9\Theta^k\rho\,|\mathcal P_J|$, such that
\[
 \operatorname{dist}\bigl(u_P,\ \varphi_{P*}\bigl(y_P(E\bmod P^j)\bigr)\bigr)\le e_k
\]
for $P\in\mathcal P_J\smallsetminus B'$ and every $J^{-4}$-reduction $E$ of $V$ modulo $P^n$.
\end{enumerate}
\end{definition}

The assignments $y_P$ are fixed before $V$ in (B2); the sets $B$, $B'$ may differ.

\begin{proposition}[Ladders at the second width]\label{sa:inp:ladder}
For $l\in\Lambda$ and $P\in\mathcal P_J$ there is a ladder on $D_P$ with width $\eta_1$ and parameter $l$; that is, there is a two-width system for every $l\in\Lambda$.
\end{proposition}

\begin{proof}
By Lemma~\ref{sa:lem:adm}, $p\ge7$ and $(\eta_1,l)$ satisfies \eqref{lc:eq:adm}; Proposition~\ref{ls:prop:ladder} of \S\ref{ls:ss:ladder} applies to $(\mathfrak W'_P,F'_P)$, $D_P$, $\eta_1$ and $l$.
\end{proof}

\begin{remark}\label{sa:rem:ladder}
Ladders on given digit data exist at every width $\eta$ and parameter $l$ with $0<\eta<\frac14$, $2\le l$, $2l\le p$ and $p\ge7$ (Proposition~\ref{ls:prop:ladder}); they are built by iterating the one-step construction of a step (Definition~\ref{fr:def:step}, (L7); Proposition~\ref{ls:prop:step}) from $L_0=0$; by Lemma~\ref{sa:lem:adm}(2) this applies to $\eta_1$.

The comparison of the two widths at one prime (Lemma~\ref{sa:lem:compare}) follows \cite[\S``The short interval and the comparison of widths'']{abcQ}: an upper estimate for $\|y(E)\|$ (Lemma~\ref{sa:lem:up}) and a lower estimate for $\langle l\cdot G^0_{P,j}(E),y(E)\rangle$ (Lemma~\ref{sa:lem:lo}), both obtained by adding an independent uniform variable, together with the norms of the ladder points (Lemma~\ref{sa:lem:ladder}).
\end{remark}

\emph{Projections onto cones.} Closed cones of points are as in \S\ref{id:sss:proj}, and $P_{\mathcal K}$ is the projection of Lemma~\ref{id:lem:proj} onto a closed cone $\mathcal K$. For a subgroup $\mathcal H\subseteq\mathcal G$, $\operatorname{Fix}(\mathcal H)$ is a closed cone (Lemma~\ref{ib:lem:cat}(1) and Lemma~\ref{rp:lem:inner}(6)), and $P_{\mathcal H}=P_{\operatorname{Fix}(\mathcal H)}$, both being the nearest-point projection; in particular $P_Z=P_{\mathcal C_Z}$ for a variable $Z$ and $P_\ast=P_{\mathcal C_\ast}$ (notation before Lemma~\ref{ib:inp:fields}).

\begin{lemma}[Pairings and projections]\label{sa:lem:cones}
Let $\mathcal M$ be a filtered space over a field, with the points and the calculus of \S\ref{rp:sss:points}.
\begin{enumerate}
\item For points $a,b,c$: $\langle a,b\rangle-\langle a,c\rangle\le\|a\|\operatorname{dist}(b,c)$.
\item For points $a,b,c,d$: $\operatorname{dist}(a,c)^2+\operatorname{dist}(b,d)^2\le\operatorname{dist}(a,b)^2+\operatorname{dist}(b,c)^2+\operatorname{dist}(c,d)^2+\operatorname{dist}(d,a)^2$.
\item Let $\mathcal K$ be a closed cone and $u,y$ points. Then $\operatorname{dist}(u,P_{\mathcal K}u)^2=\|u\|^2-\|P_{\mathcal K}u\|^2$, $\operatorname{dist}(y,c)^2\ge\operatorname{dist}(y,P_{\mathcal K}y)^2+\operatorname{dist}(P_{\mathcal K}y,c)^2$ for $c\in\mathcal K$, and $\operatorname{dist}(u,P_{\mathcal K}y)^2\le\operatorname{dist}(u,P_{\mathcal K}u)^2+\operatorname{dist}(u,y)^2$.
\item If $\mathcal K_0,\mathcal K_1,\mathcal K_2$ are closed cones with $P_{\mathcal K_1}(\mathcal K_2)\subseteq\mathcal K_0$, then $\|P_{\mathcal K_1}u\|^2+\|P_{\mathcal K_2}u\|^2\le\|u\|^2+\|P_{\mathcal K_0}u\|^2$ for every point $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is Lemma~\ref{ia:lem:metric}(5) with $(g,x,y)=(a,b,c)$.

(2) Let $m=\frac12\cdot a\boxplus\frac12\cdot c$. Lemma~\ref{id:lem:geod} with $t=\frac12$ and $z\in\{b,d\}$ gives
\[
 \operatorname{dist}(z,m)^2\le\frac12\operatorname{dist}(z,a)^2+\frac12\operatorname{dist}(z,c)^2-\frac14\operatorname{dist}(a,c)^2.
\]
Hence
\[
\begin{aligned}
 \operatorname{dist}(b,d)^2&\le\bigl(\operatorname{dist}(b,m)+\operatorname{dist}(m,d)\bigr)^2\le2\operatorname{dist}(b,m)^2+2\operatorname{dist}(d,m)^2\\
 &\le\operatorname{dist}(a,b)^2+\operatorname{dist}(b,c)^2+\operatorname{dist}(c,d)^2+\operatorname{dist}(d,a)^2-\operatorname{dist}(a,c)^2 .
\end{aligned}
\]

(3) Put $P=P_{\mathcal K}$. By Lemma~\ref{id:lem:proj}(2), $\langle u,Pu\rangle=\|Pu\|^2$, so $\operatorname{dist}(u,Pu)^2=\|u\|^2+\|Pu\|^2-2\langle u,Pu\rangle=\|u\|^2-\|Pu\|^2$. For $p'=Py$ and $c\in\mathcal K$, expanding the three distances by Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(y,c)^2-\operatorname{dist}(y,p')^2-\operatorname{dist}(p',c)^2=2\bigl(\langle p',c\rangle-\langle y,c\rangle\bigr)+2\bigl(\langle y,p'\rangle-\|p'\|^2\bigr)\ge0
\]
by Lemma~\ref{id:lem:proj}(2). By (2) for $(a,b,c,d)=(u,Pu,p',y)$ and the last inequality for $c=Pu$,
\[
\begin{aligned}
 \operatorname{dist}(u,p')^2&\le\operatorname{dist}(u,Pu)^2+\operatorname{dist}(Pu,p')^2+\operatorname{dist}(p',y)^2+\operatorname{dist}(y,u)^2-\operatorname{dist}(Pu,y)^2\\
 &\le\operatorname{dist}(u,Pu)^2+\operatorname{dist}(u,y)^2 .
\end{aligned}
\]

(4) Write $P_k=P_{\mathcal K_k}$ and $v=P_2u\in\mathcal K_2$; then $P_1v\in\mathcal K_0$. By the minimality of $P_0u$ and (3),
\[
 \operatorname{dist}(u,P_0u)^2\le\operatorname{dist}(u,P_1v)^2\le\operatorname{dist}(u,P_1u)^2+\operatorname{dist}(u,P_2u)^2 ,
\]
and the first identity of (3) for $\mathcal K_0,\mathcal K_1,\mathcal K_2$ gives $\|u\|^2-\|P_0u\|^2\le2\|u\|^2-\|P_1u\|^2-\|P_2u\|^2$.
\end{proof}

\begin{lemma}[Forgetting an independent variable]\label{sa:lem:forget}
Let $P\in\mathcal P_J$, $Z,Z'$ independent variables and $v\in\mathcal C_{Z'}\subseteq\mathcal P(\mathfrak W'_P)$. Then $P_Z(v)=P_\ast(v)$.
\end{lemma}

\begin{proof}
Let $Z$ depend on the finite set $I$ and $Z'$ on $I'$. As in the proof of Proposition~\ref{ex:inp:pcalc}(1) ((PC2)), (H1) of Lemma~\ref{md:lem:hom} with $U=I'$, $U'=I$, $\Omega'=\varnothing$ gives $g\in\mathcal G$ such that $Z''=g\cdot Z'$ depends on a finite set $K$ with $K\cap I=\varnothing$ and has the law of $Z'$; as $Z,Z''$ depend on disjoint sets and $Z,Z'$ are independent, $(Z,Z'')$ and $(Z,Z')$ have the same joint law, and (H2) gives $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$ and $\gamma\cdot Z'=Z''$.

Put $v'=\gamma\cdot v$. For $h\in\mathcal G_{Z''}$, $\gamma^{-1}h\gamma\in\mathcal G_{Z'}$, so $h\cdot v'=\gamma\cdot(\gamma^{-1}h\gamma\cdot v)=v'$; thus $v'$ is measurable with respect to $Z''$, hence supported on $K$, and every point of $\mathcal C_Z$ is supported on $I$ (step \emph{Supports} of the proof of Proposition~\ref{id:prop:pc3}).

Let $\mathcal K$ be the closure of $\mathcal D_0=\bigcup_J\mathcal C_J$ over the finite sets $J$ with $J\cap K=\varnothing$ (in this proof $J$, $J_k$ denote finite index sets, not the constant $J$); it is a closed cone (proof of Proposition~\ref{id:prop:sign}). Let $r=P_{\mathcal K}(v')$, $d=\operatorname{dist}(v',\mathcal K)$, and $y_k\in\mathcal C_{J_k}$, $J_k\cap K=\varnothing$, with $\operatorname{dist}(v',y_k)\to d$.

Let $h\in\mathcal G$ act through a finite set $A$. By Lemma~\ref{id:lem:ren}(2) there are renamings $\tau_k$ with $\tau_k^2=1$ and $\tau_k(J_k)\cap(J_k\cup K\cup A)=\varnothing$, fixing the factors outside $J_k\cup\tau_k(J_k)$; $\pi_k=\pi_{\tau_k}$ acts through a set disjoint from $K$, so $\pi_k\cdot v'=v'$, and $\pi_k\cdot y_k\in\mathcal C_{\tau_k(J_k)}\subseteq\mathcal D_0$ with $h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k$ (Lemma~\ref{id:lem:ren}(1)).

As $\operatorname{dist}(v',\pi_k\cdot y_k)=\operatorname{dist}(v',y_k)\to d$, Lemma~\ref{id:lem:proj}(1) gives $\pi_k\cdot y_k\to r$, so $h\cdot r=r$. Hence $r\in\mathcal C_\ast\subseteq\mathcal C_Z\subseteq\mathcal C_I\subseteq\mathcal K$, and Lemma~\ref{id:lem:proj}(3) gives $P_Z(v')=r=P_\ast(v')$.

As $\gamma\in\mathcal G_Z$, the isometry $\gamma$ maps $\mathcal C_Z$ and $\mathcal C_\ast$ onto themselves ($\gamma^{-1}\mathcal G_Z\gamma=\mathcal G_Z$), so
\[
 P_Z(\gamma\cdot v)=\gamma\cdot P_Z(v),\qquad P_\ast(\gamma\cdot v)=\gamma\cdot P_\ast(v)=P_\ast(v).
\]
Hence
\[
 \gamma\cdot P_Z(v)=P_\ast(v),\qquad P_Z(v)=\gamma^{-1}\cdot P_\ast(v)=P_\ast(v).
\]
\end{proof}

\begin{lemma}[Ladder points]\label{sa:lem:ladder}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $\eta\in\{\eta_0,\eta_1\}$ and $(L_i,q_i)_i$ a ladder on $D_P$ with width $\eta$ and parameter $l$. For $i\in\N$, $E\in\mathfrak E^{(i)}_P$ and $\varrho\ge0$:
\begin{enumerate}
\item $\|L_i(E)\|^2=i\,h(\eta)$, and $\|L_i(E)\|\le1$ if $i\le n$;
\item $\varrho\cdot L_i\preceq\varrho\cdot\mathfrak p$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $i=0$, $L_0=0$ gives (1), and both sides of \eqref{iv:eq:Le} for (2) equal $0\boxplus\varrho\cdot\mathfrak p(E')$. Let $i\ge1$. By Lemma~\ref{sa:lem:adm}(2), $0<\eta<\frac14$, $2\le l$ and $2l\le p$; so the endpoints of $I_{\eta,l}$ satisfy $l(1-\frac\eta4)\ge\frac{15}8>1$ and $l(1+\frac\eta2)\le\frac{9}{16}p<p$. Put $\gamma=\gamma_{\eta,l}$ and $\gamma^c=1-\gamma$, weight functions with $\gamma^2=\gamma$ and $\gamma\gamma^c=0$; with $m_p=\mu^{-1}d\mu$ on $[1,p)$,
\begin{equation}\label{sa:eq:kappa}
 \kappa(\gamma,\gamma)=\int_{l(1-\eta/4)}^{l(1+\eta/2)}\frac{d\mu}\mu=h(\eta),\qquad \kappa(\gamma,\gamma^c)=0 .
\end{equation}
Let $E\in\mathfrak E^{(i)}_P$, $\Delta=\Delta^i_\gamma(E)$ and $C=\Delta^i_{\gamma^c}(E)$, formed in $(\mathfrak W'_P,F'_P)$ with $D_P$. $(\mathfrak W'_P,F'_P)$ is dense and satisfies (PC1)--(PC3) (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}). By Lemma~\ref{ex:lem:digit}(2),(3) (with Proposition~\ref{ex:inp:dcone}(a)) and \eqref{sa:eq:kappa}, $\Delta,C\in\mathcal B_E$, and
\[
 \begin{gathered}\Delta\boxplus C=\Delta^i_1(E)=\mathfrak p(E),\qquad \langle\Delta,C\rangle=0,\\ \|\Delta\|^2=i\,h(\eta),\qquad \langle C,\mathfrak p(E)\rangle=\langle C,\Delta\rangle+\|C\|^2=\|C\|^2 ;\end{gathered}
\]
by Lemma~\ref{rp:lem:inner}(3), $\|\mathfrak p(E)\|^2=\|\Delta\|^2+\|C\|^2+2\langle\Delta,C\rangle=i\,h(\eta)+\|C\|^2$. Let $\Xi=\Xi^i(E)$ and $\Xi'$ as in Proposition~\ref{ex:prop:bd}(b); $\Delta$ and $C$ are split by $(\Xi,\Xi')$. Put $x=L_i(E)$.

By (L4), $x\simeq_\Xi\Delta$; Lemma~\ref{ex:lem:quot} (with $y=\Delta$, $u=C$) gives $\operatorname{law}(x)=\operatorname{law}(\Delta)$, so $\|x\|=\|\Delta\|$ (Lemma~\ref{rp:lem:metric}(5)), and $\langle x,C\rangle\le\langle\Delta,C\rangle=0$.

This proves (1), as $i\,h(\eta)\le n\,h(\eta_1)\le1$ for $i\le n$ by Lemma~\ref{sa:lem:num}(3). By Lemma~\ref{rp:lem:inner}(3) and (L5),
\[
 \|x\boxplus C\|^2=\|x\|^2+\|C\|^2+2\langle x,C\rangle,\qquad \langle\mathfrak p(E),x\boxplus C\rangle\ge\langle\mathfrak p(E),x\rangle+\langle\mathfrak p(E),C\rangle=i\,h(\eta)+\|C\|^2 ,
\]
\[
 \operatorname{dist}(\mathfrak p(E),x\boxplus C)^2\le\bigl(i\,h(\eta)+\|C\|^2\bigr)+\bigl(i\,h(\eta)+\|C\|^2+2\langle x,C\rangle\bigr)-2\bigl(i\,h(\eta)+\|C\|^2\bigr)=2\langle x,C\rangle\le0 .
\]
Hence, writing $C_i(E)=\Delta^i_{\gamma^c}(E)$,
\begin{equation}\label{sa:eq:complement}
 L_i(E)\boxplus C_i(E)=\mathfrak p(E)\qquad(E\in\mathfrak E^{(i)}_P).
\end{equation}

(2) Let $(E,E')$ be jointly uniform modulo $p^i$. By Lemma~\ref{ex:lem:prob}(2), $E,E'$ are independent and $E+E'$ is uniform and independent of $E'$. By (L1), $L_i(E+E')$, $L_i(E)$ are centred and measurable with respect to $E+E'$, $E$; $L_i(E')$ is measurable with respect to $E'$, and so is $C_i(E')$: as in the proof of Lemma~\ref{ib:inp:fields} with $\gamma^c$ in place of $\gamma$, if $g\cdot E'=E'$, then $g\cdot\delta_k(E')=\delta_k(E')$, so $g$ fixes every term $\Gamma_{\gamma^c}(\delta_k(E'))$ by (D1) (valid for every weight function), and $g$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)).

By Lemma~\ref{ex:lem:basic}(4) for $c=L_i(E+E')$ and for $c=L_i(E)$, by (L3) and \eqref{sa:eq:complement},
\[
\begin{aligned}
 L_i(E+E')\boxplus\mathfrak p(E')&=\bigl(L_i(E+E')\boxplus L_i(E')\bigr)\boxplus C_i(E')\\
 &=\bigl(L_i(E)\boxplus L_i(E')\bigr)\boxplus C_i(E')=L_i(E)\boxplus\mathfrak p(E').
\end{aligned}
\]
Multiplying by $\varrho$ and using Lemma~\ref{ex:lem:basic}(1) gives
\[
 \varrho\cdot L_i(E+E')\boxplus\varrho\cdot\mathfrak p(E')=\varrho\cdot L_i(E)\boxplus\varrho\cdot\mathfrak p(E').
\]
\end{proof}

For an equivariant assignment $x$ of length $i$ and $V,V'\in\mathfrak E^{(i)}_P$: $V,V'$ have the same law, so (H2) of Lemma~\ref{md:lem:hom} gives $g\in\mathcal G$ with $g\cdot V=V'$, and $x(V')=g\cdot x(V)$; hence
\begin{equation}\label{sa:eq:homog}
 \|x(V')\|=\|x(V)\|,\qquad x(V)\in\mathcal C_V\qquad(V,V'\in\mathfrak E^{(i)}_P),
\end{equation}
the second as $g\cdot V=V$ implies $g\cdot x(V)=x(V)$.

\begin{lemma}[Upper estimate]\label{sa:lem:up}
Let $P\in\mathcal P_J$, $i\in\N$, $\delta\ge0$, and $y,q$ assignments of length $i$, $y$ equivariant, $q$ equivariant and centred, with $y\preceq_\delta q$. Then, for $E\in\mathfrak E^{(i)}_P$,
\[
 \|y(E)\|\le\|q(E)\|+\|P_\ast(y(E))\|+\delta .
\]
\end{lemma}

\begin{proof}
If $i=0$, $E$ is constant, $g\cdot E=E$ for all $g$, so $y(E)$ is invariant and $\|y(E)\|=\|P_\ast(y(E))\|$. Let $i\ge1$. By Lemma~\ref{ex:lem:prob}(1),(2) there is $E'\in\mathfrak E^{(i)}_P$ independent of $E$; $(E,E')$ is jointly uniform, and $S=E+E'$ is uniform and independent of $E$ and of $E'$.

By \eqref{sa:eq:homog}, $y(E)\in\mathcal C_E$, $y(S)\in\mathcal C_S$, $q(E')$ is measurable with respect to $E'$, $\|q(E')\|=\|q(E)\|$ and $\|y(S)\|=\|y(E)\|$. Put $w=q(E')\boxplus y(E)$. By Lemma~\ref{ib:lem:indep} (with $(Z_3,Z_2,x,u)=(E,E',q(E'),y(E))$, and $Z=E$, resp.\ $Z$ constant),
\[
 P_E(w)=P_E(y(E))=y(E),\qquad P_\ast(w)=P_\ast(y(E)).
\]
By (PC3) for $(\mathfrak W'_P,F'_P)$ (Lemma~\ref{ib:inp:fields}(T8), Lemma~\ref{ex:inp:indep}), first identity, for the independent $E',E$ and the points $(q(E'),0,y(E),0)$,
\[
 \|w\|^2=\|q(E')\|^2+\|y(E)\|^2=\|q(E)\|^2+\|y(E)\|^2.
\]
By Lemma~\ref{sa:lem:forget} for $(Z,Z')=(E,S)$, $P_E(\mathcal C_S)\subseteq\mathcal C_\ast$; Lemma~\ref{sa:lem:cones}(4) for $(\mathcal K_0,\mathcal K_1,\mathcal K_2)=(\mathcal C_\ast,\mathcal C_E,\mathcal C_S)$ gives
\[
 \begin{gathered}\|y(E)\|^2+\|P_S(w)\|^2\le\|q(E)\|^2+\|y(E)\|^2+\|P_\ast(y(E))\|^2,\\ \text{so}\qquad \|P_S(w)\|\le\|q(E)\|+\|P_\ast(y(E))\| .\end{gathered}
\]
By Lemma~\ref{ib:lem:indep} with $(Z_3,Z,Z_2,x,u)=(S,S,E',q(E'),y(S))$, $P_S(q(E')\boxplus y(S))=y(S)$. By $y\preceq_\delta q$ at $(E,E')$ and Lemma~\ref{rp:lem:inner}(2), $\operatorname{dist}(q(E')\boxplus y(S),w)\le\delta$. As $P_S$ is $1$-Lipschitz (Lemma~\ref{ib:lem:cat}(1)),
\[
 \|y(E)\|=\|y(S)\|\le\|P_S(w)\|+\operatorname{dist}\bigl(P_S(q(E')\boxplus y(S)),P_S(w)\bigr)\le\|q(E)\|+\|P_\ast(y(E))\|+\delta .\qedhere
\]
\end{proof}

\begin{lemma}[Lower estimate]\label{sa:lem:lo}
Let $P\in\mathcal P_J$, $i\ge1$, $\varrho,\delta\ge0$, $q$ an equivariant centred assignment of length $i$ with $q\preceq\varrho\cdot\mathfrak p$, $E\in\mathfrak E^{(i)}_P$ and $y\in\mathcal C_E$ such that $\operatorname{dist}(q(F+E)\boxplus y,\ q(F)\boxplus y)\le\delta$ for every $F\in\mathfrak E^{(i)}_P$ independent of $E$. Then
\[
 \|q(E)\|^2-\delta\|q(E)\|\le\langle q(E),y\rangle .
\]
\end{lemma}

\begin{proof}
\emph{Splitting.} Let $n,n'$ be opposite points of $\mathfrak W'_P$, $z,v$ points split by $(n,n')$ and $\varrho\ge0$. We show $\langle z,v\boxplus\varrho\cdot n\rangle=\langle z,v\rangle+\varrho\langle z,n\rangle$. For $\varrho=0$ this is $v\boxplus0=v$. Let $\varrho>0$, $n_\varrho=\varrho\cdot n$, $n'_\varrho=\varrho\cdot n'$; $n_\varrho\boxplus n'_\varrho=\varrho\cdot0=0$ (Lemma~\ref{ex:lem:basic}(1)).

For a point $a$ split by $(n,n')$, $\langle a,n_\varrho\rangle+\langle a,n'_\varrho\rangle=\varrho(\langle a,n\rangle+\langle a,n'\rangle)=0$ (Lemma~\ref{gm:lem:split}(2)), so $a$ is split by $(n_\varrho,n'_\varrho)$; this applies to $z$, $v$, and $v\boxplus n_\varrho$ is split by Lemma~\ref{gm:lem:split}(3). By Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{rp:lem:inner}(3),
\[
 \langle z,v\rangle=\langle z,(v\boxplus n_\varrho)\boxplus n'_\varrho\rangle\ge\langle z,v\boxplus n_\varrho\rangle+\langle z,n'_\varrho\rangle=\langle z,v\boxplus n_\varrho\rangle-\langle z,n_\varrho\rangle\ge\langle z,v\rangle .
\]

\emph{The fresh coordinate.} Let $E$ depend on the finite set $I$. As $p^i\ge2$, choose a factor $f=(p^i-2,l')\notin I$ and a bijection $\beta:\Omega_f\to\Z/p^i\Z$, and put $F=\beta(\omega_f)$. Then $F\in\mathfrak E^{(i)}_P$ is independent of $E$ (proof of Lemma~\ref{ex:lem:prob}(1)), $(E,F)$ is jointly uniform, $E+F$ is uniform and independent of $E$ (Lemma~\ref{ex:lem:prob}(2)), and $\pi_F=\pi_{\{f\}}$, so $\mathfrak p(F)=\eta_{\{f\}}$, which is opposite to $\theta_{\{f\}}$ (Lemma~\ref{ex:lem:fpair}(1)).

Put $s=q(E+F)$ and $w=q(F)\boxplus y$. By \eqref{sa:eq:homog}, $\|s\|=\|q(E)\|$; $s$, $q(F)$, $q(E)$ are centred and measurable with respect to $E+F$, $F$, $E$.

\emph{Estimates.} (PC3) holds for $(\mathfrak W'_P,F'_P)$. Its second identity for the independent $E+F$, $E$ and the points $(s,0,0,y)$ gives $\langle s,y\rangle=\langle s\boxplus0,0\boxplus y\rangle=0$. By Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{sa:lem:cones}(1) and the hypothesis for $F$,
\[
 \|q(E)\|^2=\|s\|^2+\langle s,y\rangle\le\langle s,s\boxplus y\rangle\le\langle s,w\rangle+\|s\|\operatorname{dist}(s\boxplus y,w)\le\langle s,w\rangle+\delta\|q(E)\| .
\]
By $q\preceq\varrho\cdot\mathfrak p$ at $(E,F)$, $s\boxplus\varrho\cdot\mathfrak p(F)=q(E)\boxplus\varrho\cdot\eta_{\{f\}}$, and by Lemma~\ref{rp:lem:inner}(3),
\[
 \langle w,s\rangle+\varrho\langle w,\eta_{\{f\}}\rangle\le\langle w,q(E)\boxplus\varrho\cdot\eta_{\{f\}}\rangle .
\]
The point $q(F)$ is supported on $\{f\}$, and $y,q(E)$ on $I$ (step \emph{Supports} of the proof of Proposition~\ref{id:prop:pc3}); by Lemma~\ref{ex:inp:box}, Lemma~\ref{ex:lem:fpair}(3) and Lemma~\ref{gm:lem:split}(3), $w$ and $q(E)$ are split by $(\eta_{\{f\}},\theta_{\{f\}})$. By the splitting step, $\langle w,q(E)\boxplus\varrho\cdot\eta_{\{f\}}\rangle=\langle w,q(E)\rangle+\varrho\langle w,\eta_{\{f\}}\rangle$, so $\langle w,s\rangle\le\langle w,q(E)\rangle$.

The second identity of (PC3) for the independent $F$, $E$ and the points $(q(F),0,y,q(E))$ gives $\langle w,q(E)\rangle=\langle q(F)\boxplus y,0\boxplus q(E)\rangle=\langle y,q(E)\rangle$. Hence $\|q(E)\|^2\le\langle y,q(E)\rangle+\delta\|q(E)\|$.
\end{proof}

\begin{lemma}[Comparison of the widths]\label{sa:lem:compare}
Let $l\in\Lambda$, $\mathbf T$ a two-width system for $l$, $P\in\mathcal P_J$, $0\le j\le n$, $d,\nu\ge0$, and $y$ an equivariant assignment of length $j$ with $l\cdot G^0_{P,j}\preceq_dy$, $y\preceq_dl\cdot G^1_{P,j}$ and $\|P_\ast(y(E))\|\le\nu$ for $E\in\mathfrak E^{(j)}_P$. Then, for $E\in\mathfrak E^{(j)}_P$,
\[
 \operatorname{dist}\bigl(y(E),\ l\cdot G^0_{P,j}(E)\bigr)^2\le l^2j\bigl(h(\eta_1)-h(\eta_0)\bigr)+(d+\nu)(4l+d+\nu).
\]
\end{lemma}

\begin{proof}
If $j=0$, $G^0_{P,0}=0$ and $y(E)$ is invariant ($E$ is constant), so
\[
 \operatorname{dist}(y(E),0)^2=\|P_\ast(y(E))\|^2\le\nu^2.
\]
Let $j\ge1$ and $E\in\mathfrak E^{(j)}_P$. Put $a=\|G^1_{P,j}(E)\|$, $b=\|G^0_{P,j}(E)\|$; by Lemma~\ref{sa:lem:ladder}(1), $a^2=jh(\eta_1)$, $b^2=jh(\eta_0)$ and $a,b\le1$. The assignments $q^\iota=l\cdot G^\iota_{P,j}$ are equivariant and centred ((L1), Lemma~\ref{rp:lem:inner}(1),(6)), with $\|q^1(E)\|=la$, $\|q^0(E)\|=lb$ and $q^0\preceq l\cdot\mathfrak p$ (Lemma~\ref{sa:lem:ladder}(2)).

Lemma~\ref{sa:lem:up} for $(y,q^1,d)$ gives $\|y(E)\|\le la+\nu+d$. By \eqref{sa:eq:homog}, $y(E)\in\mathcal C_E$; for $F\in\mathfrak E^{(j)}_P$ independent of $E$, $(F,E)$ is jointly uniform, and $l\cdot G^0_{P,j}\preceq_dy$ gives
\[
 \operatorname{dist}(q^0(F+E)\boxplus y(E),q^0(F)\boxplus y(E))\le d.
\]
Lemma~\ref{sa:lem:lo} for $(q^0,l,d,y(E))$ gives $l^2b^2-d\,lb\le\langle q^0(E),y(E)\rangle$. Hence
\[
\begin{aligned}
 \operatorname{dist}(y(E),q^0(E))^2&=\|y(E)\|^2+l^2b^2-2\langle q^0(E),y(E)\rangle\le(la+\nu+d)^2-l^2b^2+2d\,lb\\
 &=l^2(a^2-b^2)+2la(d+\nu)+(d+\nu)^2+2d\,lb\\
 &\le l^2j\bigl(h(\eta_1)-h(\eta_0)\bigr)+(d+\nu)(4l+d+\nu),
\end{aligned}
\]
using $a,b\le1$ and $d\le d+\nu$.
\end{proof}

\begin{proposition}[Initial column]\label{sa:inp:zero}
For every $l\in\Lambda$, every two-width system $\mathbf T$ for $l$ and $0\le j\le n$, $\mathcal B_{0,j}(\mathbf T)$ holds.
\end{proposition}
\begin{proof}
Proved in \S\ref{zc:sss:zero}.
\end{proof}

\begin{proposition}[Successor step]\label{sa:inp:succ}
Let $l\in\Lambda$, $\mathbf T$ a two-width system for $l$, and $0\le k\le j<n$. If $\mathcal B_{k,j+1}(\mathbf T)$ and $\mathcal B_{k,j}(\mathbf T)$, then $\mathcal B_{k+1,j+1}(\mathbf T)$.
\end{proposition}
\begin{proof}
Proved in \S\ref{sc:sss:succ}.
\end{proof}

\begin{lemma}[The triangle]\label{sa:lem:least}
For $l\in\Lambda$, every two-width system $\mathbf T$ for $l$ and $0\le k\le j\le n$, $\mathcal B_{k,j}(\mathbf T)$ holds. In particular $\mathcal B_{j,j}(\mathbf T)$ for $0\le j\le n$.
\end{lemma}

\begin{proof}
Induction on $k$. For $k=0$ this is Proposition~\ref{sa:inp:zero}. Let $k\ge0$, assume $\mathcal B_{k,j}(\mathbf T)$ for $k\le j\le n$, and let $k+1\le j'\le n$. Put $j=j'-1$; then $k\le j<n$, and $\mathcal B_{k,j+1}(\mathbf T)$, $\mathcal B_{k,j}(\mathbf T)$ hold by the induction hypothesis. Proposition~\ref{sa:inp:succ} gives $\mathcal B_{k+1,j'}(\mathbf T)$.
\end{proof}

\begin{lemma}[The diagonal]\label{sa:lem:diag}
Let $l\in\Lambda$, $\mathbf T$ a two-width system for $l$, $0\le j\le n$, and assume $\mathcal B_{j,j}(\mathbf T)$. Let $V$ be a random integer of size $z'\ge\Delta$ with $|V|\le K_{2n+50-j}$. Then there are a rational filtration $y$ with mean $0$, range at most $t+1$ and $\deg_\Q y\le l^{256}$, and $B\subseteq\mathcal P_J$ with $|B|\le t^{-6}|\mathcal P_J|$, such that $\operatorname{dist}(y_P,G_{P,l,j}(E))\le t^{-6}$ for $P\in\mathcal P_J\smallsetminus B$ and every $J^{-4}$-reduction $E$ of $V$ modulo $P^n$.
\end{lemma}

\begin{proof}
\emph{Constants.} Put $X=\Theta^j\sqrt{t\rho}$. By Lemma~\ref{sa:lem:num}(2), $j\le n$ and $\Theta\ge1$, $X\le\Theta^n\sqrt{t\rho}=\Theta^{-1}=t^{-14}$; as $\rho\le t$, $\rho\le\sqrt{t\rho}$, so
\begin{equation}\label{sa:eq:X}
 \Theta^j\rho\le X\le t^{-14},\qquad \delta_j=Xl,\qquad 2e_j\le2Xl .
\end{equation}

\emph{Step 1: comparison at one prime.} Let $y_P$ $(P\in\mathcal P_J)$ and $B_1=B$ be as in (B1) of $\mathcal B_{j,j}(\mathbf T)$, $|B_1|\le9\Theta^j\rho|\mathcal P_J|$. Let $P\in\mathcal P_J\smallsetminus B_1$. As $H_{P,j,j}=G^1_{P,j}$, (B1) gives the hypotheses of Lemma~\ref{sa:lem:compare} for $y=y_P$ with $d=\delta_j$, $\nu=2e_j$.

By \eqref{sa:eq:X}, $d+\nu\le3Xl$, and by Lemma~\ref{sa:lem:num}(3) and $j\le n$, $l^2j(h(\eta_1)-h(\eta_0))\le\frac14l^2t^{-12}$. Hence, for $E'\in\mathfrak E^{(j)}_P$, with $X\le1$, $X\le t^{-14}$ and $t^2\ge10^{12}$,
\[
\begin{aligned}
 \operatorname{dist}\bigl(y_P(E'),l\cdot G^0_{P,j}(E')\bigr)^2&\le\tfrac14l^2t^{-12}+3Xl(4l+3Xl)\le l^2\bigl(\tfrac14t^{-12}+21X\bigr)\\
 &\le l^2t^{-12}\bigl(\tfrac14+21t^{-2}\bigr)\le\bigl(\tfrac35t^{-6}l\bigr)^2 .
\end{aligned}
\]

\emph{Step 2: the lift.} By Lemma~\ref{ib:lem:mod}, $V$ has a reduction modulo $P^n$ of closeness $2J^{-5}$ at every $P\in\mathcal P_J$, and $V$ depends on a finite set. (B2) of $\mathcal B_{j,j}(\mathbf T)$ gives a rational filtration $u$ with mean $0$ and $\deg_\Q u\le3\Theta^jl^{255}$, and $B_2\subseteq\mathcal P_J$, $|B_2|\le9\Theta^j\rho|\mathcal P_J|$, with $\operatorname{dist}(u_P,\varphi_{P*}(y_P(E\bmod P^j)))\le e_j$ for $P\notin B_2$ and every $J^{-4}$-reduction $E$ of $V$.

\emph{Step 3: division by $l$.} Let $P\in\mathcal P_J\smallsetminus(B_1\cup B_2)$, $E$ a $J^{-4}$-reduction of $V$ modulo $P^n$, and $E'=E\bmod P^j\in\mathfrak E^{(j)}_P$. By Definition~\ref{sa:def:two}, \eqref{iv:eq:G}, and as $\varphi_{P*}$ is an isometry (paragraph after \eqref{iv:eq:G}) commuting with $\vartheta\cdot$ (Lemma~\ref{rp:lem:monotone}, as in Step~7 of the proof of Proposition~\ref{iv:inp:step}),
\[
 \varphi_{P*}\bigl(l\cdot G^0_{P,j}(E')\bigr)=l\cdot\varphi_{P*}\bigl(G_j(E)\bigr)=l\cdot G_{P,l,j}(E),\qquad \operatorname{dist}\bigl(u_P,l\cdot G_{P,l,j}(E)\bigr)\le e_j+\tfrac35t^{-6}l
\]
by Steps~1 and~2. Put $y'=l^{-1}\cdot u$. By the rules for rational filtrations in the paragraph before Lemma~\ref{ib:lem:boxQ}, $y'$ is a rational filtration with mean $0$, $\deg_\Q y'=l^{-1}\deg_\Q u\le3\Theta^jl^{254}$ and $y'_P=l^{-1}\cdot u_P$; by ($\Phi$1) of Proposition~\ref{rp:prop:points}, $l^{-1}\cdot(l\cdot G_{P,l,j}(E))=G_{P,l,j}(E)$ and
\[
 \operatorname{dist}\bigl(y'_P,G_{P,l,j}(E)\bigr)=l^{-1}\operatorname{dist}\bigl(u_P,l\cdot G_{P,l,j}(E)\bigr)\le\Theta^j\rho+\tfrac35t^{-6}=:e' .
\]
Thus $y'$ and $B_1\cup B_2$, $|B_1\cup B_2|\le\varsigma|\mathcal P_J|$ with $\varsigma=18\Theta^j\rho$, satisfy the hypotheses of Lemma~\ref{ib:lem:clip} with $i=j$: by \eqref{sa:eq:X}, $\varsigma\le18t^{-14}<1$ and $0\le e'\le t^{-14}+\frac35t^{-6}\le\frac12$.

\emph{Step 4: truncation.} Lemma~\ref{ib:lem:clip} gives a rational filtration $y$ with mean $0$, range at most $t+1$, $\deg_\Q y\le\deg_\Q y'$ and $\operatorname{dist}(y_P,G_{P,l,j}(E))\le e'+l^{-2}$ for $P\notin B_1\cup B_2$ and all $J^{-4}$-reductions $E$ of $V$. By \eqref{sa:eq:lbig}, $\Theta^j\le t^{14n}\le l$, $3\le l$ and $l^{-2}\le t^{-14}$; so
\[
 \begin{gathered}
 \deg_\Q y\le3\Theta^jl^{254}\le l^{256},\qquad e'+l^{-2}\le\frac35t^{-6}+2t^{-14}\le t^{-6},\\
 \varsigma\le18t^{-14}\le t^{-6}.
 \end{gathered}
\]
Put $B=B_1\cup B_2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{iv:inp:start}]
Let $\mathbf T$ be a two-width system for $l$ (Proposition~\ref{sa:inp:ladder}). By Lemma~\ref{sa:lem:least}, $\mathcal B_{j,j}(\mathbf T)$ holds. Put $A=\lfloor e^z\rfloor$; $A\ge1$ as $z\ge\Delta\ge20$ (Lemma~\ref{iv:lem:consts}(2)).

With the coordinates of $\Omega$ (\S\ref{sssec:engproof}, before Lemma~\ref{inp:coordsizes}) let $L=\omega_{2A-1,0}-A$: $L$ depends on $\{(2A-1,0)\}$ and is uniform on $\{-A,\dots,A\}$, so its law is $U_z$ and $L$ is a random integer of size $z$. As $2n+50-j\ge30$ and $D_\ast\ge1$,
\[
 |L|\le A\le e^z\le e^{30\Delta}=D_\ast^{30}\le K_{2n+50-j}.
\]
Lemma~\ref{sa:lem:diag} applied to $V=L$, $z'=z\ge\Delta$ gives a rational filtration $y$ with mean $0$, range at most $t+1$ and $\deg_\Q y\le l^{256}=W_l$, and $B\subseteq\mathcal P_J$, $|B|\le t^{-6}|\mathcal P_J|$, with $\operatorname{dist}(y_P,G_{P,l,j}(E))\le t^{-6}$ for $P\notin B$ and every $J^{-4}$-reduction $E$ of $L$.

Lemma~\ref{ib:lem:repr} with $i=j$, $z'=z$, $D=W_l$, $\varsigma=e=t^{-6}$ and $\varepsilon=2t^{-6}$ applies, as $t^{-6}\le2t^{-6}$ and $t^{-6}+l^{-1}\le2t^{-6}$ by \eqref{sa:eq:lbig}; it gives $\mathcal L_{l,j}(z,2t^{-6},W_l)$.
\end{proof}

\begin{remark}\label{sa:rem:use}
Proposition~\ref{iv:inp:start} uses the data of Proposition~\ref{iv:inp:prime} through Definition~\ref{sa:def:two} (the relation $G_i(E)=G^0_{P,i}(E\bmod P^i)$ and \eqref{iv:eq:G}), through Lemma~\ref{sa:lem:compare} ((IP1), (L1), (L3)--(L5)), through Proposition~\ref{sa:inp:zero} ((IP1), (L1), (T8), and (L3)--(L5) through Lemma~\ref{sa:lem:ladder}(2)), through Lemma~\ref{ib:lem:clip} ((T7) and (C3)) and through Lemma~\ref{ib:lem:repr} ((T1) and (C3)) and through Proposition~\ref{sa:inp:succ} ((IP1), (L7), (T8)).

Lemma~\ref{sa:lem:num}(1) enters only through Proposition~\ref{sa:inp:succ}; Lemmas~\ref{sa:lem:num}(4),(5) and~\ref{sa:lem:adm}(1),(3) enter through Propositions~\ref{sa:inp:zero} (Lemma~\ref{zc:lem:num}) and~\ref{sa:inp:succ}. The exceptional set in Lemma~\ref{sa:lem:diag} consists of the primes excluded in (B1) and (B2); the error $t^{-6}$ consists of $\frac35t^{-6}$ from the comparison of the two widths, $\Theta^j\rho$ from (B2) and $l^{-2}$ from the truncation.
\end{remark}

\section{The initial column}\label{zc:sss:zero}
\sectionopening{We prove Proposition~\ref{sa:inp:zero} of \S\ref{sa:sss:start}, following \cite[\S``Projection after adding a uniform variable'' and the following sections]{abcQ}. We define digit boxes and their cyclic actions (Definition~\ref{zc:def:boxes}), the shift estimate and core data (Definitions~\ref{zc:def:shift}, \ref{zc:def:core}), source data and the projected assignments attached to them (Definition~\ref{zc:def:source}); we prove that the extended assignments $H_{P,0,j}$ are partition points (Lemma~\ref{zc:lem:pE}) and that projected assignments exist (Lemma~\ref{zc:lem:Y}), and we derive $\mathcal B_{0,j}$ from the existence of core data (Proposition~\ref{zc:prop:core}, proved by an iteration from Lemma~\ref{zc:lem:init}, the rational lift of partition points (Lemma~\ref{zc:inp:plift}, from Proposition~\ref{zl:inp:red}) and one step of the iteration, Proposition~\ref{zc:inp:step}, proved from a selection of interpolation nodes over the rational model, Proposition~\ref{z3:prop:sel} (from the averaging over the nodes, Proposition~\ref{zs:inp:sel}, the degree of the value at $0$, by the reflection of the nodes and the degree at the point $1$, Lemmas~\ref{z3:lem:refl} and~\ref{z3:lem:one}, and the uniform reduction of the values, Lemma~\ref{z3:lem:unif}), and two interpolation identities at each prime, Lemma~\ref{zs:inp:const} and Proposition~\ref{zs:inp:line}), the translation and one-entry estimates for digit boxes (Lemma~\ref{zc:lem:boxes}), the two comparisons of a projected assignment (Lemmas~\ref{zc:lem:upper}, \ref{zc:lem:lower}, proved from a relative forgetting of independent variables, Lemma~\ref{zc:lem:fcond}) and its rational lift (Proposition~\ref{zc:inp:lift}, using the vanishing of the invariant part of a centred rational filtration, Lemma~\ref{zl:inp:fix}). We keep the standing hypotheses, the constants \eqref{sa:eq:consts}, the assignments, the relations $\preceq$, $\preceq_\delta$ and the projections $P_Z$, $P_\ast$ of \S\ref{sa:sss:start}.}

\emph{Constants.} Let $l\in\Lambda$. Put
\begin{equation}\label{zc:eq:consts}
 q_i=K_{3n+51-i}\quad(0\le i\le n),\qquad v_\ast=\frac{\rho\,l}t,\qquad \varpi=\frac l{c_l}=\Bigl(1-\frac{\eta_0}4\Bigr)^{-1},\qquad m_\ast=2K_{2n+50}.
\end{equation}

\begin{lemma}[Numerical relations]\label{zc:lem:num}
For $l\in\Lambda$, $P\in\mathcal P_J$, $p=P$ and $0\le i\le n$:
\begin{enumerate}
\item $q_i\ge2$, $q_{i+1}J^{45}\le q_i$ $(i<n)$, $q_i\le q_0$ and $\log q_0\le t^2\le J$;
\item $2p^n\le m_\ast$, $m_\ast J^5\le q_n\le q_i$ and $n\le J$;
\item $1\le\varpi\le2$, $1\le t^5\le v_\ast$, $(24n+7)v_\ast\le\rho\,l\le\sqrt{t\rho}\,l$ and $l^{-1}\le\rho$;
\item $2\varpi lt^2\le l^2$, $\varpi l^5\le J$, $2\varpi lt^2+lt^2+2\le6lt^2$ and $\varpi l^5+l^{138}\le3l^{255}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $K_k=D_\ast^k+2\ge2$. By Lemma~\ref{sa:lem:num}(4), $K_{k+1}\ge2K_kJ^{45}\ge K_k$; with $k=3n+50-i$ this gives $q_{i+1}J^{45}\le q_i$, and $q_i\le q_0$. By Lemma~\ref{sa:lem:num}(5) and Lemma~\ref{sa:lem:adm}(1), $\log q_0=\log K_{3n+51}\le t^2\le J$.

(2) By Lemma~\ref{sa:lem:adm}(3) and (1),
\[
 2p^n\le2K_1\le2K_{2n+50}=m_\ast,\qquad m_\ast J^5\le2K_{2n+50}J^{45}\le K_{2n+51}=q_n\le q_i.
\]
$n\le t\le J$.

(3) $0<\eta_0\le t^{-2}<1$, so $1\le\varpi\le\frac43$. As $\rho\le1$, Lemma~\ref{sa:lem:num}(2) gives $t^6\le\rho^3l\le\rho l$; so $v_\ast=\rho l/t\ge t^5\ge1$ and $l^{-1}\le\rho t^{-6}\le\rho$. As $t\ge10^6(n+1)^3\ge24n+7$, $(24n+7)v_\ast\le tv_\ast=\rho l$; as $\rho\le t$, $\rho\le\sqrt{t\rho}$.

(4) By \eqref{sa:eq:lbig}, $l\ge t^{84n+93}\ge4t^2$, so $2\varpi lt^2\le4lt^2\le l^2$; $\varpi l^5\le2l^5\le l^6\le J$ as $l^{530}\le J$. As $lt^2\ge2$, $2\varpi lt^2+lt^2+2\le5lt^2+lt^2=6lt^2$; and $\varpi l^5+l^{138}\le3l^{255}$ as $l\ge1$.
\end{proof}

\emph{Coordinates and digit boxes.} We use the factors and coordinates of $\Omega$ (\S\ref{sssec:engproof}, before Lemma~\ref{inp:coordsizes}): the factor $f=(q-2,b)$ $(q\ge2)$ has the $q$ values $0,\dots,q-1$, and $\omega_f$, read in $\Z/q\Z$, is a uniform variable modulo $q$ depending on $\{f\}$. For a finite set $I$ of factors, $\Omega_I$ is the variable $\omega\mapsto\omega|_I$. For a variable $X$ modulo $q$, $[X]\in\{0,\dots,q-1\}$ is its representative, read in $\Z$ or in $\Z/q'\Z$ as indicated.

\begin{definition}[Digit boxes]\label{zc:def:boxes}
Let $q_0,\dots,q_n\ge2$ be integers with $q_{i+1}<q_i$. A \emph{system of digit boxes} $\mathbf c$ for $(q_i)_{i\le n}$ consists of integers $b_0,\dots,b_n\in\N$, with the factors $f_i=(q_i-2,b_i)$ and the uniform variables $X_i=\omega_{f_i}$ modulo $q_i$, and, for $0\le i<n$, a map $v\mapsto g_i(v)$ from $\N$ to $\mathcal G$ such that, for $v,v'\in\N$: $g_i(v+v')=g_i(v)g_i(v')$; $g_i(v)$ changes only the coordinates at $f_i,f_{i+1}$, and their new values depend only on $(\omega_{f_i},\omega_{f_{i+1}})$; and
\[
 g_i(v)\cdot X_i=X_i+v\,[X_{i+1}],\qquad g_i(v)\cdot X_{i+1}=X_{i+1}.
\]
\end{definition}

As the $q_i$ are distinct, the factors $f_0,\dots,f_n$ are distinct, and $X_0,\dots,X_n$ are independent.

\emph{The shift estimate.} Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, and let $L^0_P=(G^0_{P,i},q^0_{P,i})_i$ be the ladder of (IP1) (Definition~\ref{sa:def:two}). For a uniform variable $E=(E_h)_{h<n}$ with values in $(\Z/p^n\Z)^n$, depending on a finite set, put
\begin{equation}\label{zc:eq:F}
\begin{gathered}
 x_h(E)=c_l\cdot G^0_{P,n-h}\bigl(E_h^{[n-h]}\bigr)\quad(h<n),\\
 F_P(E)=x_0(E)\boxplus\bigl(x_1(E)\boxplus\bigl(\cdots\boxplus\bigl(x_{n-2}(E)\boxplus x_{n-1}(E)\bigr)\cdots\bigr)\bigr).
\end{gathered}
\end{equation}
For a system of digit boxes $\mathbf c$ for $(q_i)_{i\le n}$ let $E+[X]$ be the variable with entries $E_h+[X_h]$ $(h<n)$, $[X_h]$ read modulo $p^n$.

\begin{definition}[Shift estimate]\label{zc:def:shift}
Let $\mathbf c$ be a system of digit boxes for the sizes $q_i$ of \eqref{zc:eq:consts}, $I$ a finite set of factors and $\delta\ge0$. A point $b\in\mathcal P(\mathfrak W'_P)$ satisfies the \emph{shift estimate} $\mathcal S_P(\mathbf c,I,\delta)$ if
\[
 \operatorname{dist}\bigl(F_P(E+[X])\boxplus b,\ F_P(E)\boxplus b\bigr)\le\delta
\]
for every uniform $E$ with values in $(\Z/p^n\Z)^n$, depending on a finite set and independent of $\Omega_I$.
\end{definition}

\begin{definition}[Core data]\label{zc:def:core}
Let $l\in\Lambda$, $\mathbf c$ a system of digit boxes for $(q_i)_{i\le n}$, $I$ a finite set of factors, $R,B,\varsigma,e,\delta\ge0$, $u$ a rational filtration and $b_P\in\mathcal P(\mathfrak W'_P)$ for $P\in\mathcal P_J$.

The quadruple $(\mathbf c,I,u,(b_P)_P)$ is a \emph{core datum} with constants $(R,B,\varsigma,e,\delta)$ if: $u$ has mean $0$, range at most $R$ and $\deg_\Q u\le B$; $f_i\in I$ for $i<n$; $b_P\in\mathcal C_{\Omega_I}$ for every $P\in\mathcal P_J$; and there is $B_0\subseteq\mathcal P_J$ with $|B_0|\le\varsigma|\mathcal P_J|$ such that, for $P\in\mathcal P_J\smallsetminus B_0$,
\[
 \operatorname{dist}\bigl(u_P,\varphi_{P*}(b_P)\bigr)\le e\qquad\text{and $b_P$ satisfies $\mathcal S_P(\mathbf c,I,\delta)$.}
\]
\end{definition}

Core data are produced by an iteration on the digit boxes, from a lift of partition points, the shift estimate for the partition point of the digits (Lemma~\ref{zc:lem:init}), and one step of the iteration.

\emph{Rational partition points.} Let $F$ be the map of the functional data (Definition~\ref{md:def:fdata}) from which the rational model is built (Theorem~\ref{md:thm:ratmodel}, Definition~\ref{c0:def:char0data}), so that $F(x)_b\in\mathcal U_\Q\subseteq\mathrm{St}_\Q(\{1\})$ for $x\in\mathcal P$, $b\in\R$. For a variable $Z$ depending on a finite set put $\mathfrak p_\Q(Z)_{\ge b}=F([\pi_Z])_b$ $(b\in\R)$, a decreasing family of generating steps.

\begin{proposition}[Reduction of rational partition points]\label{zl:inp:red}
Let $P\in\mathcal P_J$ and $l\in\Lambda$, and put $\mathfrak W'_P=\mathfrak W'_{P,l}$, $F'_P=F'_{P,l}$, $\varphi_P=\varphi_{P,l}$ of (IP1).
\begin{enumerate}
\item For a variable $Z$ depending on a finite set, $\operatorname{red}_P\bigl(\mathfrak p_\Q(Z)_{\ge b}\bigr)=\varphi_P\bigl(\mathfrak p(Z)_{\ge b}\bigr)$ for every $b\in\R$, $\mathfrak p(Z)=F'_P([\pi_Z])$ the partition point in $(\mathfrak W'_P,F'_P)$.
\item\label{zl:inp:red:I} For a finite set $I$ of factors, $\operatorname{red}_P\bigl(F(x_I)_b\bigr)=\varphi_P\bigl((\theta_I)_{\ge b}\bigr)$ for every $b\in\R$, $x_I\in\mathcal P$ the family of \S\ref{mp:sss:defs} (before Definition~\ref{mp:def:pspace}) and $\theta_I=F'_P(x_I)$ the factor point of $I$ in $(\mathfrak W'_P,F'_P)$.
\end{enumerate}
\end{proposition}

Proposition~\ref{zl:inp:red} is proved in \S\ref{pp:sss:pp} from the identity $\varphi_{P,l*}F'_{P,l}(x)=F_P(x)$ of (IP1) and the definition $F_P(x)_{\ge b}=\operatorname{red}_P(F(x)_b)$ of the reduced partition points (Definition~\ref{pp:def:FP}).

\begin{lemma}[Rational lifts of Gaussian points]\label{zc:lem:glift}
Let $l\in\Lambda$, $(F_b)_{b\in\R}$ a decreasing family in $\mathcal U_\Q$, and for every $P\in\mathcal P_J$ let $y^P$ be a point of $\mathfrak W'_P$ with
\[
 \operatorname{red}_P(F_b)=\varphi_P\bigl(y^P_{\ge b}\bigr)\quad(b\in\R),\qquad \operatorname{law}(y^P)\ \text{centred Gaussian of variance}\ \sigma_P^2\le t^2 .
\]
There is a rational filtration $w$ with mean $0$, range at most $t^2$ and $\deg_\Q w\le l$ such that $\operatorname{dist}(w_P,\varphi_{P*}(y^P))\le l^{-1}$ for every $P\in\mathcal P_J$.
\end{lemma}

\begin{proof}
\emph{Constants.} Put
\[
 K=\frac{t^2}2,\quad M=\lceil2l\rceil,\quad k_-=\lfloor-KM\rfloor,\quad k_+=\lfloor KM\rfloor,
\]
\[
 \psi_K(v)=\max(-K,\min(v,K)),\qquad f(v)=M^{-1}\lfloor M\psi_K(v)\rfloor.
\]
Then $f$ is nondecreasing with values in
\[
 M^{-1}\Z\cap[k_-/M,k_+/M]\subseteq[-K-M^{-1},K],\qquad |f(v)-\psi_K(v)|\le M^{-1}.
\]
For integers $k_-<k\le k_+$, as $-K<k/M\le K$,
\begin{equation}\label{zl:eq:fpre}
 \{v:f(v)\ge k/M\}=\{v:\psi_K(v)\ge k/M\}=[k/M,\infty).
\end{equation}
By Lemma~\ref{iv:lem:consts}(1),(3), $t\ge10^6$, $t^2\le l$ and $l\le J^{1/530}\le e^{t/530}$.

\emph{The filtration.} Let $\tilde w$ have the steps $\tilde w_{\ge a}=W_\Q$ $(a\le k_-/M)$, $\tilde w_{\ge a}=F_{\lceil Ma\rceil/M}$ $(k_-/M<a\le k_+/M)$ and $\tilde w_{\ge a}=0$ $(a>k_+/M)$. It is decreasing, constant on the intervals $((k-1)/M,k/M]$, and has finitely many steps, all in $\mathrm{St}_\Q(\{1\})$; so it is a rational filtration.

Let $P\in\mathcal P_J$, $y=\varphi_{P*}(y^P)$ and $\sigma=\sigma_P$. As $\varphi_P$ preserves normalized length, $\operatorname{law}(y)=\operatorname{law}(y^P)$ (Lemma~\ref{rp:lem:monotone}), the centred Gaussian law of variance $\sigma^2\le t^2$; in particular $y$ has mean $0$.

By $y_{\ge b}=\varphi_P(y^P_{\ge b})=\operatorname{red}_P(F_b)$ and $\operatorname{red}_PW_\Q=\overline W_P$, $\operatorname{red}_P0=0$ (proof of Lemma~\ref{iv:lem:induction}, case $j=0$), $\tilde w_P$ has the steps $\overline W_P$, $y_{\ge\lceil Ma\rceil/M}$, $0$ in the three ranges of $a$.

\emph{Coupling.} By \eqref{zl:eq:fpre}, $f\ge k_-/M$ and $f\le k_+/M$, in each of the three ranges of $a$ and for every $b$,
\[
 \lambda\bigl((\tilde w_P)_{\ge a}\wedge y_{\ge b}\bigr)=\operatorname{law}(y)\bigl(\{v:f(v)\ge a\}\cap[b,\infty)\bigr),
\]
as $y_{\ge c}\wedge y_{\ge b}=y_{\ge\max(c,b)}$. By the uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{\tilde w_P,y}$ is the image of $\operatorname{law}(y)$ under $v\mapsto(f(v),v)$, and by the definition of $\operatorname{dist}$ (before Lemma~\ref{rp:lem:metric}), with $G$ a standard Gaussian variable and Minkowski's inequality,
\[
 \operatorname{dist}(\tilde w_P,y)=\Bigl(\int(f(v)-v)^2\,d\operatorname{law}(y)\Bigr)^{1/2}\le\bigl(\mathbb E(\psi_K(\sigma G)-\sigma G)^2\bigr)^{1/2}+M^{-1}.
\]
As $|\psi_K(v)-v|\le|v|\mathbb 1_{|v|>K}$, $\mathbb 1_{|g|>s}\le e^{(g^2-s^2)/4}$, $\mathbb E\,G^2e^{G^2/4}=2\sqrt2$ and $\frac{K^2}{\sigma^2}\ge\frac{t^2}4$ (if $\sigma>0$; for $\sigma=0$ the expectation vanishes),
\[
 \mathbb E(\psi_K(\sigma G)-\sigma G)^2\le\sigma^2\,\mathbb E\bigl[G^2\mathbb 1_{|G|>K/\sigma}\bigr]\le2\sqrt2\,\sigma^2e^{-K^2/(4\sigma^2)}\le2\sqrt2\,t^2e^{-t^2/16}\le\frac1{16l^2},
\]
since $16\cdot2\sqrt2\,t^2l^2e^{-t^2/16}\le46\,t^2e^{t/265-t^2/16}\le1$. Hence
\[
 \operatorname{dist}(\tilde w_P,y)\le\frac1{4l}+\frac1{2l}<l^{-1}.
\]

\emph{Centring.} Let $\mu$ be the mean of $\tilde w$ and $w=\tilde w-\mu$. As $\operatorname{law}(\tilde w)=\operatorname{law}(\tilde w_P)$ and $y$ has mean $0$, \eqref{ib:eq:centre} (in $\mathfrak F_P$) gives $|\mu|\le\operatorname{dist}(\tilde w_P,y)<l^{-1}$ and $\operatorname{dist}(w_P,y)=\operatorname{dist}(\tilde w_P-\mu,y)\le\operatorname{dist}(\tilde w_P,y)<l^{-1}$, with $w_P=\tilde w_P-\mu$. $w$ is a rational filtration with mean $0$ and steps $w_{\ge a}=\tilde w_{\ge a+\mu}$: $w_{\ge a}=W_\Q$ for $a\le-K-M^{-1}-|\mu|$ and $w_{\ge a}=0$ for $a>K+|\mu|$; as $K+M^{-1}+l^{-1}\le t^2$, $w$ has range at most $t^2$.

\emph{Degree.} The steps $w_{\ge a}$ differ from $W_\Q$ and $0$ only for $a$ in an interval of length $\frac{k_+-k_-}M\le2K+M^{-1}\le t^2+1$, and there $w_{\ge a}=F_c\in\mathcal U_\Q$ for some $c$. By (D1), (D2) of Proposition~\ref{c0:prop:degQ}, $\deg_\Q W_\Q=\deg_\Q0=0$ and $-\deg_\Q(w_{\ge a})\le H(\lambda_\Q(w_{\ge a}))\le\log2$; so $\deg_\Q w\le(t^2+1)\log2\le t^2\le l$.
\end{proof}

\begin{lemma}[Rational lifts of partition points]\label{zc:inp:plift}
Let $l\in\Lambda$ and $Z$ a variable depending on a finite set with $H(Z)\le t^2$. There is a rational filtration $w$ with mean $0$, range at most $t^2$ and $\deg_\Q w\le l$ such that $\operatorname{dist}(w_P,\varphi_{P*}(\mathfrak p(Z)))\le l^{-1}$ for every $P\in\mathcal P_J$, $\mathfrak p(Z)$ the partition point in $(\mathfrak W'_P,F'_P)$.
\end{lemma}

\begin{proof}
Let $P\in\mathcal P_J$ and $\mathfrak p(Z)$ the partition point in $(\mathfrak W'_P,F'_P)$.

\emph{The law of $\mathfrak p(Z)$.} By (P3) of Definition~\ref{mp:def:pspace} for $x=x'=[\pi_Z]$ there are $p_0,q_0,r_0$ with $\lambda(\mathfrak p(Z)_{\ge a}\cap\mathfrak p(Z)_{\ge b})=\Pr(a\le p_0Z_1,\ b\le q_0Z_1+r_0Z_2)$; for $b\le a$ the left side is $\lambda(\mathfrak p(Z)_{\ge a})$, and $b\to-\infty$ gives $\lambda(\mathfrak p(Z)_{\ge a})=\Pr(p_0Z_1\ge a)$.

So $\operatorname{law}(\mathfrak p(Z))$ is the centred Gaussian law of variance $p_0^2=\|\mathfrak p(Z)\|^2=H(Z)\le t^2$ (Lemma~\ref{rp:lem:metric}(5), Lemma~\ref{ex:lem:entropy}(1)).

\emph{The lift.} $F_b=\mathfrak p_\Q(Z)_{\ge b}=F([\pi_Z])_b$ is a decreasing family in $\mathcal U_\Q$, and $\operatorname{red}_P(F_b)=\varphi_P(\mathfrak p(Z)_{\ge b})$ by Proposition~\ref{zl:inp:red}(1). Lemma~\ref{zc:lem:glift} with $y^P=\mathfrak p(Z)$ and $\sigma_P^2=H(Z)$ gives $w$.
\end{proof}

\emph{Independent sums.} Let $P\in\mathcal P_J$. By (T8) of Lemma~\ref{ib:inp:fields}, Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, $(\mathfrak W'_P,F'_P)$ has a calculus of partition points (Definition~\ref{ex:def:pcalc}). Let $V,V'$ be independent variables, $c,x$ centred points measurable with respect to $V$ and $u,u',y$ points measurable with respect to $V'$. Then
\begin{equation}\label{zc:eq:assoc}
 c\boxplus(u\boxplus u')=(c\boxplus u)\boxplus u',\qquad \operatorname{dist}(c\boxplus u,c\boxplus u')=\operatorname{dist}(u,u')
\end{equation}
(Lemma~\ref{ex:lem:basic}(4)), and if $y$ is centred, then $x\boxplus y$ is centred: for an invariant point $z$, which is measurable with respect to $V'$, the second identity of (PC3) for $(x,0,y,z)$ gives $\langle x\boxplus y,z\rangle=\langle x\boxplus y,0\boxplus z\rangle=\langle x,0\rangle+\langle y,z\rangle\le0$ (Lemma~\ref{rp:lem:inner}(2)).

For $i\in\N$ and $A\in\mathfrak E^{(i)}_P$, $G^0_{P,i}(A)$ is centred and measurable with respect to $A$ ((L1)), and $\mathfrak p(U)$ is centred and measurable with respect to $U$ ((PC1), Lemma~\ref{ex:lem:basic}(2)).

\begin{lemma}[Shear by a function of an independent variable]\label{zc:lem:slot}
Let $P\in\mathcal P_J$, $i\in\N$, $\varrho\ge0$, $r$ an equivariant centred assignment of length $i$ with $r\preceq\varrho\cdot\mathfrak p$, $A\in\mathfrak E^{(i)}_P$, $U$ a variable depending on a finite set and independent of $A$, and $f$ a map from the values of $U$ to $\Z/p^i\Z$. Then
\[
 r(A+f(U))\boxplus\varrho\cdot\mathfrak p(U)=r(A)\boxplus\varrho\cdot\mathfrak p(U).
\]
In particular this holds for $r=G^0_{P,i}$ and $\varrho=1$ ($l\in\Lambda$; $G^0_{P,i}$ is equivariant and centred by (L1), and $G^0_{P,i}\preceq\mathfrak p$ by Lemma~\ref{sa:lem:ladder}(2)).
\end{lemma}

\begin{proof}
Write $\mathfrak q(V)=\varrho\cdot\mathfrak p(V)$; it is centred and measurable with respect to $V$ (Lemma~\ref{ex:lem:basic}(2),(3)), and $r(V)$ is centred and measurable with respect to $V$ for $V\in\mathfrak E^{(i)}_P$, by equivariance. By Lemma~\ref{ex:lem:prob}(1) there is $B\in\mathfrak E^{(i)}_P$ independent of $(A,U)$.

Put $S=A+f(U)$ and $B'=B-f(U)$. By Lemma~\ref{ex:lem:prob}(2), applied conditionally on the independent variables, $S$ is uniform and independent of $(U,B)$, $B'$ is uniform and independent of $U$, $A$ is independent of $(U,B')$, $S-B=A-B'$ is uniform and independent of $(U,B)$ and of $(U,B')$, and the pairs $(S-B,B)$, $(A-B',B')$ are jointly uniform. As $(U,B)$ and $(U,B')$ define the same partition, (PC2) and Lemma~\ref{ex:lem:basic}(1) give
\[
 \mathfrak q(B)\boxplus\mathfrak q(U)=\varrho\cdot\mathfrak p((B,U))=\varrho\cdot\mathfrak p((B',U))=\mathfrak q(B')\boxplus\mathfrak q(U).
\]
By $r\preceq\mathfrak q$, $r(S)\boxplus\mathfrak q(B)=r(S-B)\boxplus\mathfrak q(B)$ and $r(A)\boxplus\mathfrak q(B')=r(A-B')\boxplus\mathfrak q(B')$. Using \eqref{zc:eq:assoc} (with $c$ one of $r(S)$, $r(A-B')$, $r(A)$, measurable with respect to $S$, $A-B'$, $A$, and $V'=(U,B)$ or $(U,B')$, and, in the first and last equalities, with $c=\mathfrak q(B)$ and $V'=(S,U)$, resp.\ $(A,U)$, both functions of $(A,U)$) and Lemma~\ref{rp:lem:inner}(2) at each regrouping,
\[
\begin{aligned}
 \mathfrak q(B)\boxplus\bigl(r(S)\boxplus\mathfrak q(U)\bigr)&=r(S)\boxplus\bigl(\mathfrak q(B)\boxplus\mathfrak q(U)\bigr)=\bigl(r(S)\boxplus\mathfrak q(B)\bigr)\boxplus\mathfrak q(U)\\
 &=\bigl(r(A-B')\boxplus\mathfrak q(B)\bigr)\boxplus\mathfrak q(U)=r(A-B')\boxplus\bigl(\mathfrak q(B')\boxplus\mathfrak q(U)\bigr)\\
 &=\bigl(r(A-B')\boxplus\mathfrak q(B')\bigr)\boxplus\mathfrak q(U)=\bigl(r(A)\boxplus\mathfrak q(B')\bigr)\boxplus\mathfrak q(U)\\
 &=r(A)\boxplus\bigl(\mathfrak q(B)\boxplus\mathfrak q(U)\bigr)=\mathfrak q(B)\boxplus\bigl(r(A)\boxplus\mathfrak q(U)\bigr).
\end{aligned}
\]
The points $r(S)\boxplus\mathfrak q(U)$ and $r(A)\boxplus\mathfrak q(U)$ are measurable with respect to $(A,U)$, which is independent of $B$; the second identity of \eqref{zc:eq:assoc} with $c=\mathfrak q(B)$ gives the assertion. For the last sentence, $G^0_{P,i}$ is equivariant and centred by (L1), and $G^0_{P,i}\preceq\mathfrak p$ by Lemma~\ref{sa:lem:ladder}(2) with $\varrho=1$.
\end{proof}

\begin{lemma}[Shift estimate of the digits]\label{zc:lem:init}
Let $P\in\mathcal P_J$, $l\in\Lambda$, $\mathbf c$ a system of digit boxes for $(q_i)_{i\le n}$ and $I$ a finite set of factors with $f_i\in I$ $(i<n)$. Then $c_l\cdot\mathfrak p\bigl((X_i)_{i<n}\bigr)$ satisfies $\mathcal S_P(\mathbf c,I,0)$.
\end{lemma}

\begin{proof}
Let $E=(E_h)_{h<n}$ be uniform, depending on a finite set and independent of $\Omega_I$, and $E'=E+[X]$. The variables $E_0,\dots,E_{n-1},X_0,\dots,X_{n-1}$ are jointly independent ($E$ is uniform on $(\Z/p^n\Z)^n$, $(X_h)_{h<n}$ is a function of $\Omega_I$ and uniform on $\prod_h\Z/q_h\Z$), and by Lemma~\ref{ex:lem:prob}(2), $E'_h$ is uniform and independent of $X_h$. For $0\le k\le n$ put $W_k=((E_h,X_h))_{k\le h<n}$,
\[
 F_k(E)=x_k(E)\boxplus\bigl(x_{k+1}(E)\boxplus\bigl(\cdots\boxplus x_{n-1}(E)\bigr)\bigr),\qquad b_k=c_l\cdot\mathfrak p\bigl((X_h)_{k\le h<n}\bigr),
\]
with $F_n=0$, so $F_0=F_P$; $b_n=0$ ($\|b_n\|^2=c_l^2H(\text{const})=0$). We show $F_k(E')\boxplus b_k=F_k(E)\boxplus b_k$ by downward induction on $k$; for $k=n$ both sides are $0$. Let $k<n$ and $\tilde E\in\{E,E'\}$. By (PC2) and Lemma~\ref{ex:lem:basic}(1), $b_k=c_l\cdot\mathfrak p(X_k)\boxplus b_{k+1}$.

The points $x_k(\tilde E)$, $c_l\cdot\mathfrak p(X_k)$ are centred and measurable with respect to $\tilde E_k$, $X_k$, hence with respect to $(E_k,X_k)$, and $x_k(\tilde E)\boxplus c_l\cdot\mathfrak p(X_k)$ is centred by the remark before Lemma~\ref{zc:lem:slot}, as $\tilde E_k$ and $X_k$ are independent; $F_{k+1}(\tilde E)$, $b_{k+1}$ are measurable with respect to $W_{k+1}$, which is independent of $(E_k,X_k)$. The third identity of (PC3) gives
\[
 F_k(\tilde E)\boxplus b_k=\bigl(x_k(\tilde E)\boxplus c_l\cdot\mathfrak p(X_k)\bigr)\boxplus\bigl(F_{k+1}(\tilde E)\boxplus b_{k+1}\bigr).
\]
With $A=E_k^{[n-k]}$, $U=X_k$ and $f(U)=[X_k]\bmod p^{n-k}$, $(E'_k)^{[n-k]}=A+f(U)$, so Lemma~\ref{zc:lem:slot} (for $G^0_{P,n-k}$, $\varrho=1$) and Lemma~\ref{ex:lem:basic}(1) give $x_k(E')\boxplus c_l\cdot\mathfrak p(X_k)=c_l\cdot\bigl(G^0_{P,n-k}(A+f(U))\boxplus\mathfrak p(U)\bigr)=x_k(E)\boxplus c_l\cdot\mathfrak p(X_k)$; with the induction hypothesis the two right sides for $\tilde E=E'$ and $\tilde E=E$ agree. For $k=0$ this is the assertion.
\end{proof}

\begin{proposition}[One step]\label{zc:inp:step}
Let $l\in\Lambda$ and $(\mathbf c,I,u,(b_P)_P)$ a core datum with constants $(R,B,\varsigma,e,\delta)$ such that $R\le2lt^2$, $B\le J$, $\|u\|\le\frac32lt$ and $f_n\notin I$. For every $0\le i<n$ there are $\Psi\in\R$, a rational filtration $u'$, points $b'_P\in\mathcal P(\mathfrak W'_P)$ $(P\in\mathcal P_J)$ and $B_6\subseteq\mathcal P_J$ with $|B_6|\le(\varsigma+2l^{-3})|\mathcal P_J|$ such that $(\mathbf c,I\cup\{f_n\},u',(b'_P)_P)$ is a core datum with constants $(R+4,B+l^4,\varsigma+2l^{-3},e+5,\delta+2)$,
\[
 \|u'\|^2\le\|u\|^2-\Psi+23lt^2,\qquad \operatorname{dist}\bigl(g_i(p)\cdot b_P,\ b_P\bigr)\le3\sqrt{\Psi_+}+2e+5\qquad(P\in\mathcal P_J\smallsetminus B_6,\ p=P),
\]
where $\Psi_+=\max(\Psi,0)$.
\end{proposition}

Proposition~\ref{zc:inp:step} is proved in \S\ref{nf:selectionnodes}, following \cite[\S\S``Selecting interpolation points by averaging''--``Simultaneous control of the cyclic permutations'']{abcQ}: interpolation nodes are selected by averaging over the rational model (Proposition~\ref{z3:prop:sel}, from Proposition~\ref{zs:inp:sel}), and the shift estimate and the bounds for the cyclic actions are preserved under interpolation at each prime (Lemmas~\ref{zs:lem:period} and~\ref{zs:lem:pres}).

\begin{proposition}[Core data]\label{zc:prop:core}
Let $l\in\Lambda$. There are a system of digit boxes $\mathbf c$ for $(q_i)_{i\le n}$, a finite set $I$ of factors with $f_n\notin I$, a rational filtration $u$ and points $b_P\in\mathcal P(\mathfrak W'_P)$ $(P\in\mathcal P_J)$ such that $(\mathbf c,I,u,(b_P)_P)$ is a core datum with constants $(2lt^2,l^5,\rho,v_\ast,v_\ast)$, and a set $B_1\subseteq\mathcal P_J$ with $|B_1|\le\rho|\mathcal P_J|$ such that
\[
 \operatorname{dist}\bigl(g_i(p)\cdot b_P,\ b_P\bigr)\le6v_\ast\qquad(P\in\mathcal P_J\smallsetminus B_1,\ p=P,\ 0\le i<n).
\]
\end{proposition}

\begin{proof}
\emph{Numerics.} Let $k\ge0$ be an integer with $50\rho^2k\le t^4$. By Lemma~\ref{sa:lem:num}(2), $l\ge t^6\rho^{-3}$; with $0<\rho\le1$, $1\le n\le t$ and $t\ge10^6$:
\begin{equation}\label{zc:eq:numk}
\begin{gathered}
 4k\le lt^2,\qquad l^2+kl^4\le l^5\le J,\qquad 46\,lt^2\le v_\ast^2,\qquad 10k+7\le v_\ast,\\
 n(2k+2)l^{-3}\le\rho,\qquad 2kl^{-3}\le\rho,\qquad l^{-1}\le\tfrac t{20}.
\end{gathered}
\end{equation}
Indeed $k\le t^4/(50\rho^2)$ and $l\ge t^6/\rho^3\ge t^2\cdot t^4/\rho^2$. So $lt^2\ge t^8/\rho^3\ge4k$; $k+1\le l$, whence $l^2+kl^4\le l^4(k+1)\le l^5$, and $l^5\le J$ as $l^{530}\le J$; $v_\ast^2=\rho^2l^2/t^2\ge lt^2\cdot\rho^2l/t^4\ge lt^2\cdot t^2/\rho\ge46\,lt^2$; $v_\ast=\rho l/t\ge t^5/\rho^2\ge t^4/(5\rho^2)+7\ge10k+7$; $n(2k+2)\le t\cdot t^4/\rho^2$ and $l^3\ge t^{18}/\rho^9$, so $n(2k+2)l^{-3}\le\rho^7t^{-13}\le\rho$, and likewise $2kl^{-3}\le\rho$; $l^{-1}\le1\le t/20$.

\emph{Stages.} A core datum with constants $(R,B,\varsigma,e,\delta)$ is one with constants $(R',B',\varsigma',e',\delta')$ whenever $R\le R'$, $B\le B'$, $\varsigma\le\varsigma'$, $e\le e'$, $\delta\le\delta'$. For $k\in\N$ let $\mathcal A(k)$ be the statement: there is a core datum $(\mathbf c,I,u,(b_P)_P)$ with constants
\[
 \bigl(lt^2+4k,\ l^2+kl^4,\ 2kl^{-3},\ 1+5k,\ 2k\bigr),\qquad f_n\notin I,\qquad \|u\|^2+\tfrac k2v_\ast^2\le\bigl(\tfrac{lt}{10}\bigr)^2 .
\]
Let $\mathcal A_\ast$ be the conclusion of the proposition. We show (a) $\mathcal A(0)$; (b) $\mathcal A(k)$ implies $50\rho^2k\le t^4$; (c) $\mathcal A(k)$ implies $\mathcal A_\ast$ or $\mathcal A(k+1)$. Then $\mathcal A_\ast$ holds: otherwise (a), (c) give $\mathcal A(k)$ for all $k$, contradicting (b) for $k>t^4/(50\rho^2)$.

(b) $\frac k2v_\ast^2\le(\frac{lt}{10})^2$ means $\frac{k\rho^2l^2}{2t^2}\le\frac{l^2t^2}{100}$, that is, $50\rho^2k\le t^4$.

(a) Choose a system of digit boxes $\mathbf c$ for $(q_i)_{i\le n}$: for any $b_0,\dots,b_n$, let $g_i(v)$ replace $\omega_{f_i}$ by the representative of $\omega_{f_i}-v\,\omega_{f_{i+1}}$ modulo $q_i$ and fix the other coordinates; $g_i(v)$ is a measure preserving bijection acting through $\{f_i,f_{i+1}\}$, $g_i(v+v')=g_i(v)g_i(v')$, and $g_i(v)\cdot X_i=X_i\circ g_i(v)^{-1}=X_i+v[X_{i+1}]$, $g_i(v)\cdot X_{i+1}=X_{i+1}$.

Let $I=\{f_0,\dots,f_{n-1}\}$; $f_n\notin I$. The variable $Z=(X_i)_{i<n}$ is a function of $\Omega_I$, uniform on $\prod_{i<n}\Z/q_i\Z$, so $H(Z)=\sum_{i<n}\log q_i\le n\log q_0\le\frac{t^2}{400}$ by Lemma~\ref{sa:lem:num}(5).

Let $w$ be as in Lemma~\ref{zc:inp:plift}, $u=c_l\cdot w$ and $b_P=c_l\cdot\mathfrak p(Z)$. By the rules before Lemma~\ref{ib:lem:boxQ}, $u$ is a rational filtration with mean $0$, range at most $c_lt^2\le lt^2$ and $\deg_\Q u=c_l\deg_\Q w\le l^2$. $\mathfrak p(Z)$ is measurable with respect to $Z$ (Lemma~\ref{ex:lem:basic}(2)), so $b_P\in\mathcal C_Z\subseteq\mathcal C_{\Omega_I}$.

For $P\in\mathcal P_J$,
\[
 \operatorname{dist}(u_P,\varphi_{P*}(b_P))=c_l\operatorname{dist}(w_P,\varphi_{P*}(\mathfrak p(Z)))\le c_l/l\le1,
\]
and $b_P$ satisfies $\mathcal S_P(\mathbf c,I,0)$ by Lemma~\ref{zc:lem:init}. So $(\mathbf c,I,u,(b_P)_P)$ is a core datum with constants $(lt^2,l^2,0,1,0)$ (with $B_0=\varnothing$).

Fix $P\in\mathcal P_J$. As $\operatorname{law}(w_P)=\operatorname{law}(w)$ and $\varphi_{P*}$ is an isometry with $\varphi_{P*}0=0$, Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{ex:lem:entropy}(1) give
\[
 \|w\|=\|w_P\|\le\|\varphi_{P*}(\mathfrak p(Z))\|+l^{-1}=\sqrt{H(Z)}+l^{-1}\le\tfrac t{20}+\tfrac t{20},
\]
by \eqref{zc:eq:numk} with $k=0$; so $\|u\|\le c_l\frac t{10}\le\frac{lt}{10}$, and $\mathcal A(0)$ holds.

(c) Let $(\mathbf c,I,u,(b_P)_P)$ be as in $\mathcal A(k)$. By (b), \eqref{zc:eq:numk} holds: $lt^2+4k\le2lt^2$, $l^2+kl^4\le J$ and $\|u\|\le\frac{lt}{10}\le\frac32lt$. For each $i<n$ let $\Psi_i$, $u'_i$, $(b'_{i,P})_P$ and $B_{6,i}$ be as in Proposition~\ref{zc:inp:step}.

If $\Psi_i>v_\ast^2$ for some $i$, let $\mathbf c'$ be the system of digit boxes with the integers $b_0,\dots,b_{n-1}$ of $\mathbf c$ and $b'_n$ chosen so that $f'_n=(q_n-2,b'_n)\notin I\cup\{f_n\}$, with the maps $g'_i$ of (a). A core datum depends on $\mathbf c$ only through $f_0,\dots,f_{n-1}$ (Definitions~\ref{zc:def:shift}, \ref{zc:def:core}), so $(\mathbf c',I\cup\{f_n\},u'_i,(b'_{i,P})_P)$ is a core datum with constants
\[
 \bigl(lt^2+4(k+1),\ l^2+(k+1)l^4,\ 2(k+1)l^{-3},\ 1+5(k+1),\ 2(k+1)\bigr),
\]
$f'_n\notin I\cup\{f_n\}$, and, by \eqref{zc:eq:numk},
\[
 \|u'_i\|^2+\tfrac{k+1}2v_\ast^2<\|u\|^2-v_\ast^2+23lt^2+\tfrac{k+1}2v_\ast^2=\|u\|^2+\tfrac k2v_\ast^2+\bigl(23lt^2-\tfrac12v_\ast^2\bigr)\le\bigl(\tfrac{lt}{10}\bigr)^2 .
\]
This is $\mathcal A(k+1)$.

Otherwise $\Psi_i\le v_\ast^2$ and $\sqrt{(\Psi_i)_+}\le v_\ast$ for all $i<n$. By \eqref{zc:eq:numk}, $lt^2+4k\le2lt^2$, $l^2+kl^4\le l^5$, $2kl^{-3}\le\rho$ and $2k<1+5k\le v_\ast$, so $(\mathbf c,I,u,(b_P)_P)$ is a core datum with constants $(2lt^2,l^5,\rho,v_\ast,v_\ast)$, and $f_n\notin I$. Let $B_1=\bigcup_{i<n}B_{6,i}$; by \eqref{zc:eq:numk},
\[
 |B_1|\le n(2kl^{-3}+2l^{-3})|\mathcal P_J|\le\rho|\mathcal P_J|.
\]
For $P\in\mathcal P_J\smallsetminus B_1$ and $i<n$,
\[
 \operatorname{dist}\bigl(g_i(p)\cdot b_P,b_P\bigr)\le3v_\ast+2(1+5k)+5=3v_\ast+10k+7\le4v_\ast\le6v_\ast .
\]
This is $\mathcal A_\ast$.
\end{proof}

\emph{Forgetting independent variables.} For a variable $V$ and $g\in\mathcal G$, $\mathcal G_{g\cdot V}=g\mathcal G_Vg^{-1}$, so the isometry $g$ maps $\mathcal C_V$ onto $\mathcal C_{g\cdot V}$ and
\begin{equation}\label{zc:eq:Peqv}
 g\cdot P_V(y)=P_{g\cdot V}(g\cdot y)\qquad\text{for every point $y$;}
\end{equation}
if $V'$ is a function of $V$, then $\mathcal G_V\subseteq\mathcal G_{V'}$ and $\mathcal C_{V'}\subseteq\mathcal C_V$, with equality if $V,V'$ are functions of each other. Each $\mathcal C_V$ is a closed cone (Lemma~\ref{ib:lem:cat}(1)), and a point is measurable with respect to $V$ (Definition~\ref{ex:def:meas}) if and only if it lies in $\mathcal C_V$.

\begin{lemma}[Relative forgetting]\label{zc:lem:fcond}
Let $(\mathfrak W^\circ,F^\circ)$ be a dense filtered space with partition points (as in Lemma~\ref{ib:lem:indep}), $A,F,R$ jointly independent variables depending on finite sets, and $u\in\mathcal C_{(A,F)}\subseteq\mathcal P(\mathfrak W^\circ)$. Then $P_{(F,R)}(u)=P_F(u)$.
\end{lemma}

\begin{proof}
\emph{Step 1: $R$ on fresh factors.} Let $(A,F)$ depend on the finite set $I$ and $R$ on $I_R$. By (H1) of Lemma~\ref{md:lem:hom} with $(U,U',\Omega')=(I_R,I,\varnothing)$ there is $g\in\mathcal G$ such that $R''=g\cdot R$ depends on a finite set $K$ with $K\cap I=\varnothing$; $R''$ has the law of $R$ (as in the proof of Proposition~\ref{ex:inp:pcalc}(1)).

As $(A,F)$ and $R''$ depend on disjoint sets, $(A,F,R'')$ and $(A,F,R)$ have the same joint law, and (H2) gives $\gamma\in\mathcal G$ with $\gamma\cdot A=A$, $\gamma\cdot F=F$, $\gamma\cdot R=R''$. Then $\gamma\cdot u=u$, and by \eqref{zc:eq:Peqv} $\gamma\cdot P_{(F,R)}(u)=P_{(F,R'')}(u)$ and $\gamma\cdot P_F(u)=P_F(u)$. Hence it suffices to treat $R''$; we assume $R$ depends on $K$, $K\cap I=\varnothing$.

\emph{Step 2.} If $h\in\mathcal G$ acts through a finite set disjoint from $I$, then $h\cdot(A,F)=(A,F)$ (step \emph{Supports} of the proof of Proposition~\ref{id:prop:pc3}), so $h\cdot u=u$ and $h\cdot F=F$. Let $\mathcal D_0=\bigcup_J\mathcal C_{(F,\Omega_J)}$ over the finite sets $J$ with $J\cap I=\varnothing$; as $\mathcal C_{(F,\Omega_J)}\cup\mathcal C_{(F,\Omega_{J'})}\subseteq\mathcal C_{(F,\Omega_{J\cup J'})}$, its closure $\mathcal K$ is a closed cone (as in the proof of Proposition~\ref{id:prop:sign}).

Let $r=P_{\mathcal K}(u)$, $d=\operatorname{dist}(u,\mathcal K)$ and $y_k\in\mathcal C_{(F,\Omega_{J_k})}$, $J_k\cap I=\varnothing$, with $\operatorname{dist}(u,y_k)\to d$. Let $h\in\mathcal G_F$ act through the finite set $A_h$.

By Lemma~\ref{id:lem:ren}(2) there are renamings $\tau_k$ with $\tau_k(J_k)\cap(J_k\cup I\cup A_h)=\varnothing$, fixing the factors outside $J_k\cup\tau_k(J_k)$; $\pi_k=\pi_{\tau_k}$ acts through a set disjoint from $I$, so $\pi_k\cdot u=u$ and $\pi_k\cdot F=F$.

As $(\pi_k\cdot\Omega_{J_k})(\omega)=(\omega_{\tau_k(f)})_{f\in J_k}$ is a bijective image of $\Omega_{\tau_k(J_k)}$, \eqref{zc:eq:Peqv} gives $\pi_k\cdot y_k\in\mathcal C_{(F,\Omega_{\tau_k(J_k)})}\subseteq\mathcal D_0$; and $h\cdot\Omega_{\tau_k(J_k)}=\Omega_{\tau_k(J_k)}$, $h\cdot F=F$, so $h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k$.

As $\operatorname{dist}(u,\pi_k\cdot y_k)=\operatorname{dist}(u,y_k)\to d$, Lemma~\ref{id:lem:proj}(1) gives $\pi_k\cdot y_k\to r$, so $h\cdot r=r$. Hence $r\in\mathcal C_F$. As $(F,R)$ is a function of $(F,\Omega_K)$, $\mathcal C_F\subseteq\mathcal C_{(F,R)}\subseteq\mathcal C_{(F,\Omega_K)}\subseteq\mathcal K$, and Lemma~\ref{id:lem:proj}(3) gives $P_{(F,R)}(u)=r=P_F(u)$.
\end{proof}

\begin{corollary}[Adding an independent point]\label{zc:cor:fadd}
Let $(\mathfrak W^\circ,F^\circ)$ be a dense filtered space with partition points (as in Lemma~\ref{ib:lem:indep}), $A,F,R$ jointly independent variables depending on finite sets, $x$ a centred point measurable with respect to $A$, and $y\in\mathcal C_{(F,R)}$, points of $\mathcal P(\mathfrak W^\circ)$. Then $P_{(A,F)}(x\boxplus y)=x\boxplus P_F(y)$.
\end{corollary}

\begin{proof}
Put $p_0=x\boxplus P_F(y)$; as $x\in\mathcal C_A$, $P_F(y)\in\mathcal C_F$ and $\mathcal C_{(A,F)}$ is a closed cone, $p_0\in\mathcal C_{(A,F)}$. By Lemma~\ref{ib:lem:indep} with $Z_3=Z=(F,R)$, $Z_2=A$, $P_{(F,R)}(x\boxplus y)=P_{(F,R)}(y)=y$. Let $w\in\mathcal C_{(A,F)}$. By Lemma~\ref{zc:lem:fcond}, $P_{(F,R)}(w)=P_F(w)\in\mathcal C_F$.

As $P_{(F,R)}$ is $1$-Lipschitz (Lemma~\ref{ib:lem:cat}(1)), by \eqref{zc:eq:assoc} with $c=x$, $V=A$, $V'=(F,R)$ (which holds in $\mathcal P(\mathfrak W^\circ)$: $(\mathfrak W^\circ,F^\circ)$ satisfies (PC3) by Lemma~\ref{ex:inp:indep}, and Lemma~\ref{ex:lem:basic}(4) applies to $V,V'$ independent, $c=x$ centred and measurable with respect to $V$, and $u,u'$ measurable with respect to $V'$),
\[
 \operatorname{dist}(x\boxplus y,w)\ge\operatorname{dist}\bigl(y,P_F(w)\bigr)\ge\operatorname{dist}\bigl(y,P_F(y)\bigr)=\operatorname{dist}(x\boxplus y,p_0).
\]
By the uniqueness in Lemma~\ref{id:lem:proj}(1), $P_{(A,F)}(x\boxplus y)=p_0$.
\end{proof}
Lemma~\ref{zc:lem:fcond} and Corollary~\ref{zc:cor:fadd} use density only through (PC3) (Lemma~\ref{ex:inp:indep}), in Lemma~\ref{ib:lem:indep} and \eqref{zc:eq:assoc}. For $P\in\mathcal P_J$ they apply to $(\mathfrak W'_P,F'_P)$ by (T8) of Lemma~\ref{ib:inp:fields}; below they are used for these spaces unless another dense filtered space with partition points is named.

\emph{Entropy estimates.} Let $H_2(x)=-x\log x-(1-x)\log(1-x)$ for $0\le x\le1$; $H_2$ increases on $[0,\frac12]$ and $H_2(x)\le x(1+\log\frac1x)$. Let $U,U'$ be variables depending on finite sets, with values in a set of $N$ elements, and $\Pr(U\ne U')\le\tau\le\frac12$. With $W$ the indicator of $\{U\ne U'\}$, $H((U,U'))-H(U')=H(U\mid U')\le H(W)+H(U\mid U',W)\le H_2(\tau)+\tau\log N$, and symmetrically; so (PC4) gives
\begin{equation}\label{zc:eq:fano}
 \operatorname{dist}\bigl(\mathfrak p(U),\mathfrak p(U')\bigr)\le2\sqrt{H_2(\tau)+\tau\log N}.
\end{equation}

\begin{lemma}[Modulus of an assignment]\label{zc:lem:mod}
Let $P\in\mathcal P_J$, $p=P$, $i\in\N$, $\varrho\ge0$, $r$ an equivariant assignment of length $i$ with $r\preceq\varrho\cdot\mathfrak p$, and $V,V'\in\mathfrak E^{(i)}_P$ with $\Pr(V\ne V')\le\tau\le\frac12$. Then
\[
 \operatorname{dist}\bigl(r(V),r(V')\bigr)\le4\varrho\sqrt{H_2(\tau)+\tau\,i\log p}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{ex:lem:prob}(1),(2) there is $B\in\mathfrak E^{(i)}_P$ independent of $(V,V')$; $C=V+B$ is uniform and independent of $(V,V')$, so $B'=C-V'$ is uniform, and the pairs $(C,-B)$, $(C,-B')$ are jointly uniform. As $C+(-B)=V$, $C+(-B')=V'$ and $\mathfrak p(-B)=\mathfrak p(B)$, $\mathfrak p(-B')=\mathfrak p(B')$, the relation $r\preceq\varrho\cdot\mathfrak p$ gives
\[
 r(V)\boxplus\varrho\cdot\mathfrak p(B)=r(C)\boxplus\varrho\cdot\mathfrak p(B),\qquad r(V')\boxplus\varrho\cdot\mathfrak p(B')=r(C)\boxplus\varrho\cdot\mathfrak p(B').
\]
$r(V),r(V')$ are measurable with respect to $(V,V')$, and $\varrho\cdot\mathfrak p(B)$ is centred and measurable with respect to $B$. By \eqref{zc:eq:assoc}, Lemma~\ref{rp:lem:inner}(2),(5) and ($\Phi$1),
\[
\begin{aligned}
 \operatorname{dist}\bigl(r(V),r(V')\bigr)&=\operatorname{dist}\bigl(r(V)\boxplus\varrho\cdot\mathfrak p(B),r(V')\boxplus\varrho\cdot\mathfrak p(B)\bigr)\\
 &\le\operatorname{dist}\bigl(r(C)\boxplus\varrho\cdot\mathfrak p(B),r(C)\boxplus\varrho\cdot\mathfrak p(B')\bigr)\\
 &\qquad+\operatorname{dist}\bigl(r(V')\boxplus\varrho\cdot\mathfrak p(B'),r(V')\boxplus\varrho\cdot\mathfrak p(B)\bigr)\\
 &\le2\varrho\operatorname{dist}\bigl(\mathfrak p(B),\mathfrak p(B')\bigr).
\end{aligned}
\]
As $B'-B=V-V'$, $\Pr(B\ne B')\le\tau$, and \eqref{zc:eq:fano} with $N=p^i$ gives the assertion.
\end{proof}

\emph{Source data.} Let $P\in\mathcal P_J$, $p=P$, $0\le j\le n$, $Q\ge1$ an integer and $m>0$.

\begin{definition}[Source data and projected assignments]\label{zc:def:source}
\begin{enumerate}
\item A \emph{source datum} at $(P,j,Q,m)$ is a triple $(Z,X,b)$ of a variable $Z$ depending on a finite set, a uniform variable $X=x\circ Z$ modulo $Q$ ($x$ a map) and a point $b\in\mathcal C_Z\subseteq\mathcal P(\mathfrak W'_P)$, such that
\[
 2p^j\le m,\qquad mJ^5\le Q,\qquad \log Q\le J .
\]
\item Let $l\ge0$. A \emph{projected assignment} for $(Z,X,b)$ and $l$ is an equivariant assignment $Y$ of length $j$ with
\[
 Y(E)=P_E\bigl(b\boxplus l\cdot\mathfrak p(X+[E])\bigr)\qquad\text{for every $E\in\mathfrak E^{(j)}_P$ independent of $Z$,}
\]
with $[E]\in\{0,\dots,p^j-1\}$ read modulo $Q$.
\item $(Z,X,b)$ satisfies the \emph{translation estimate} with error $\delta\ge0$ if for every variable $T$ independent of $Z$ and every map $S$ from the values of $T$ to $\Z$ with $|S(T)|\le m$ and $p^j\mid S(T)$, there is $g\in\mathcal G$ with
\[
 g\cdot T=T,\qquad \Pr\bigl(g\cdot X\ne X+S(T)\bigr)\le J^{-3},\qquad \operatorname{dist}(g\cdot b,b)\le\delta .
\]
\item Let $r$ be an assignment of length $j$ and $d\ge0$. $(Z,X,b)$ satisfies the \emph{shear estimate} for $r$ with error $d$ if
\[
 \operatorname{dist}\bigl(r(E+[X])\boxplus b,\ r(E)\boxplus b\bigr)\le d\qquad\text{for every $E\in\mathfrak E^{(j)}_P$ independent of $Z$,}
\]
with $[X]$ read modulo $p^j$.
\end{enumerate}
\end{definition}

Since $E$ and $[E]$ are functions of each other, $\mathcal G_{[E]}=\mathcal G_E$ and $P_{[E]}=P_E$.

\begin{lemma}[Extended partition points]\label{zc:lem:pE}
Let $P\in\mathcal P_J$, $l\in\Lambda$, $\mathbf T$ a two-width system for $l$ and $0\le j\le n$. Then $H_{P,0,j}(E)=\mathfrak p(E)$ for $E\in\mathfrak E^{(j)}_P$.
\end{lemma}

\begin{proof}
As $G^1_{P,0}=0$, $H_{P,0,j}=\mathcal E^j0$; we show $(\mathcal E^k0)(E)=\mathfrak p(E)$ for $k\in\N$ and $E\in\mathfrak E^{(k)}_P$ by induction on $k$. By (T8) of Lemma~\ref{ib:inp:fields}, $(\mathfrak W'_P,F'_P)$ is a filtered space with partition points, so (PC2) holds (Proposition~\ref{ex:inp:pcalc}(1)) and Lemma~\ref{ex:lem:entropy}(1) applies.

For $k=0$, $E$ is constant, $\|\mathfrak p(E)\|^2=H(E)=0$, so $\mathfrak p(E)=0=(\mathcal E^00)(E)$. Let
\[
 E\in\mathfrak E^{(k+1)}_P,\qquad A=\delta_0(E),\qquad E'=\lfloor\tilde E/p\rfloor\bmod p^k.
\]
The pair $(A,E')$ is a bijective image of $E$, hence uniform, so $A$ and $E'$ are independent (Lemma~\ref{ex:lem:prob}(2)), and $\pi_{(A,E')}=\pi_E$. By \eqref{iv:eq:ext}, the induction hypothesis and (PC2),
\[
 (\mathcal E^{k+1}0)(E)=\mathfrak p(A)\boxplus(\mathcal E^k0)(E')=\mathfrak p(A)\boxplus\mathfrak p(E')=\mathfrak p((A,E'))=\mathfrak p(E).\qedhere
\]
\end{proof}

\begin{lemma}[Projected assignments]\label{zc:lem:Y}
Let $P\in\mathcal P_J$, $p=P$, $Q\ge1$, $Z$ a variable depending on a finite set, $X=x\circ Z$ a uniform variable modulo $Q$, $b\in\mathcal C_Z$, $0\le j\le n$ and $l\ge0$. There is a projected assignment for $(Z,X,b)$ and $l$.
\end{lemma}

\begin{proof}
For $E\in\mathfrak E^{(j)}_P$ independent of $Z$ put $w(E)=P_E(b\boxplus l\cdot\mathfrak p(X+[E]))\in\mathcal C_E$. By Lemma~\ref{ex:lem:prob}(1) there is $E_0\in\mathfrak E^{(j)}_P$ independent of $Z$ (it may be taken to depend on a finite set by the proof of that lemma), and we put $y_0=w(E_0)$. For $E\in\mathfrak E^{(j)}_P$, $E$ and $E_0$ have the same law, so (H2) of Lemma~\ref{md:lem:hom} gives $g\in\mathcal G$ with $g\cdot E_0=E$; put $Y(E)=g\cdot y_0$.

If also $g'\cdot E_0=E$, then $g^{-1}g'\in\mathcal G_{E_0}$ fixes $y_0\in\mathcal C_{E_0}$, so $Y(E)$ does not depend on $g$; and $Y(h\cdot E)=(hg)\cdot y_0=h\cdot Y(E)$ for $h\in\mathcal G$, so $Y$ is equivariant. Let $E\in\mathfrak E^{(j)}_P$ be independent of $Z$. The pairs $(E_0,Z)$ and $(E,Z)$ consist of independent variables with the same marginal laws, so they have the same joint law, and (H2) gives $g\in\mathcal G$ with $g\cdot E_0=E$, $g\cdot Z=Z$.

Then $g\cdot b=b$ ($b\in\mathcal C_Z$), $g\cdot X=x\circ(g\cdot Z)=X$ and $g\cdot(X+[E_0])=X+[E]$; as $g$ commutes with $\boxplus$ and $l\cdot$ (Lemma~\ref{rp:lem:inner}(6)) and $g\cdot\mathfrak p(V)=\mathfrak p(g\cdot V)$ (Lemma~\ref{ex:lem:basic}(2)), \eqref{zc:eq:Peqv} gives
\[
 Y(E)=g\cdot P_{E_0}\bigl(b\boxplus l\cdot\mathfrak p(X+[E_0])\bigr)=P_E\bigl(b\boxplus l\cdot\mathfrak p(X+[E])\bigr).\qedhere
\]
\end{proof}

For a source datum $(Z,X,b)$ at $(P,j,Q,m)$, every pair $(E,E')$ jointly uniform modulo $p^j$ is conjugate to a pair independent of $Z$: by Lemma~\ref{ex:lem:prob}(1) there are $E_0\in\mathfrak E^{(j)}_P$ independent of $Z$ and $D_0\in\mathfrak E^{(j)}_P$ independent of $(E_0,Z)$; $(E_0,D_0)$ and $(E,E')$ are uniform on $(\Z/p^j\Z)^2$, and (H2) of Lemma~\ref{md:lem:hom} gives $g\in\mathcal G$ with $g\cdot E_0=E$, $g\cdot D_0=E'$, $g\cdot(E_0+D_0)=E+E'$.

As $g$ is an isometry commuting with $\boxplus$ and $\vartheta\cdot$, and $g\cdot\mathfrak p(V)=\mathfrak p(g\cdot V)$, for equivariant assignments $x,y$ of length $j$
\begin{equation}\label{zc:eq:conj}
 \operatorname{dist}\bigl(x(E+E')\boxplus y(E'),x(E)\boxplus y(E')\bigr)=\operatorname{dist}\bigl(x(E_0+D_0)\boxplus y(D_0),x(E_0)\boxplus y(D_0)\bigr),
\end{equation}
and $Z,E_0,D_0$ are jointly independent. In the next two lemmas, $l\in\Lambda$, so $n\log p\le t^2\le J$ and $l\le J^{1/530}$ (Lemma~\ref{sa:lem:adm}(1), Lemma~\ref{iv:lem:consts}(3)).

\begin{lemma}[Upper comparison]\label{zc:lem:upper}
Let $P\in\mathcal P_J$, $l\in\Lambda$, $0\le j\le n$, $(Z,X,b)$ a source datum at $(P,j,Q,m)$, $Y$ a projected assignment for $(Z,X,b)$ and $l$, and $d\ge0$. If $(Z,X,b)$ satisfies the translation estimate with error $d$, then $Y\preceq_{d+1}l\cdot\mathfrak p$.
\end{lemma}

\begin{proof}
By \eqref{zc:eq:conj} it suffices to show $\operatorname{dist}(Y(E+D)\boxplus l\cdot\mathfrak p(D),Y(E)\boxplus l\cdot\mathfrak p(D))\le d+1$ for $E,D\in\mathfrak E^{(j)}_P$ with $Z,E,D$ jointly independent. Put $E''=E+D$; by Lemma~\ref{ex:lem:prob}(2), $E''$ is uniform and independent of $(D,Z)$, so $Z,E'',D$ are jointly independent.

\emph{Projection.} Let $F\in\{E,E''\}$, $V_F=(D,X+[F])$ and
\[
 w_F=b\boxplus l\cdot\mathfrak p(X+[F])\in\mathcal C_{(F,Z)}.
\]
As $F$ is independent of $Z$, $Y(F)=P_F(w_F)$. Corollary~\ref{zc:cor:fadd} with $(A,F,R)=(D,F,Z)$ and $x=l\cdot\mathfrak p(D)$ gives
\[
 P_{(D,F)}(l\cdot\mathfrak p(D)\boxplus w_F)=l\cdot\mathfrak p(D)\boxplus Y(F).
\]
By \eqref{zc:eq:assoc} ($c=l\cdot\mathfrak p(D)$, $V'=(F,Z)$), (PC2) for the independent $D$, $X+[F]$, and Lemma~\ref{ex:lem:basic}(1),
\[
 l\cdot\mathfrak p(D)\boxplus w_F=\bigl(l\cdot\mathfrak p(D)\boxplus l\cdot\mathfrak p(X+[F])\bigr)\boxplus b=l\cdot\mathfrak p(V_F)\boxplus b .
\]
$(D,E)$ and $(D,E'')$ are functions of each other; let $P'=P_{(D,E)}=P_{(D,E'')}$. Thus
\[
 \operatorname{dist}\bigl(Y(E'')\boxplus l\cdot\mathfrak p(D),Y(E)\boxplus l\cdot\mathfrak p(D)\bigr)=\operatorname{dist}\bigl(P'(l\cdot\mathfrak p(V_{E''})\boxplus b),P'(l\cdot\mathfrak p(V_E)\boxplus b)\bigr).
\]

\emph{Translation.} Let $T=(D,E)$, independent of $Z$, and $S(T)=[D]+[E]-[E'']$; as $[D]+[E]\equiv[E'']\pmod{p^j}$ and $0\le[D]+[E]<2p^j$, $S(T)\in\{0,p^j\}$, so $|S(T)|\le p^j\le m$ and $p^j\mid S(T)$. The translation estimate gives $g\in\mathcal G$ with $g\cdot T=T$, $\Pr(g\cdot X\ne X+S(T))\le J^{-3}$ and $\operatorname{dist}(g\cdot b,b)\le d$.

As $g\in\mathcal G_{(D,E)}$, $P'(g\cdot v)=P'(v)$ (Lemma~\ref{ib:lem:cat}(1)), and $g\cdot D=D$, $g\cdot E''=E''$, so $g\cdot\bigl(l\cdot\mathfrak p(V_{E''})\boxplus b\bigr)=l\cdot\mathfrak p(V^g)\boxplus g\cdot b$ with $V^g=(D,g\cdot X+[E''])$. Let $V'=(D,X+[E]+[D])$, a bijective image of $V_E$, so $\mathfrak p(V')=\mathfrak p(V_E)$.

On $\{g\cdot X=X+S(T)\}$, $g\cdot X+[E'']=X+[D]+[E]$; so $\Pr(V^g\ne V')\le J^{-3}$. $V^g,V'$ take values in $\Z/p^j\Z\times\Z/Q\Z$, and $\log(p^jQ)\le n\log p+\log Q\le2J$. As $P'$ is $1$-Lipschitz, by Lemma~\ref{rp:lem:inner}(5), ($\Phi$1) and \eqref{zc:eq:fano},
\[
\begin{aligned}
 &\operatorname{dist}\bigl(P'(l\cdot\mathfrak p(V_{E''})\boxplus b),P'(l\cdot\mathfrak p(V_E)\boxplus b)\bigr)\le l\operatorname{dist}\bigl(\mathfrak p(V^g),\mathfrak p(V')\bigr)+\operatorname{dist}(g\cdot b,b)\\
 &\le2l\sqrt{J^{-3}(1+3\log J)+2J^{-2}}+d\le2\sqrt3\,lJ^{-1}+d\le d+1 .
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Lower comparison]\label{zc:lem:lower}
Let $P\in\mathcal P_J$, $l\in\Lambda$, $0\le j\le n$, $(Z,X,b)$ a source datum at $(P,j,Q,m)$, $Y$ a projected assignment for $(Z,X,b)$ and $l$, $d\ge0$, and $r$ an equivariant centred assignment of length $j$ with $r\preceq l\cdot\mathfrak p$. If $(Z,X,b)$ satisfies the shear estimate for $r$ with error $d$, then $r\preceq_{d+1}Y$.
\end{lemma}

\begin{proof}
By \eqref{zc:eq:conj} it suffices to show $\operatorname{dist}(r(A+E)\boxplus Y(E),r(A)\boxplus Y(E))\le d+1$ for $A,E\in\mathfrak E^{(j)}_P$ with $Z,A,E$ jointly independent. Put $U=X+[E]$ (modulo $Q$), $w=b\boxplus l\cdot\mathfrak p(U)\in\mathcal C_{(E,Z)}$, $D=A-[X]$ and $D'=D+[U]$ (modulo $p^j$). By Lemma~\ref{ex:lem:prob}(2), $A$, $A+E$, $D$ and $D'$ are uniform and independent of $(E,Z)$; $U$, $b$ and $l\cdot\mathfrak p(U)$ are measurable with respect to $(E,Z)$.

\emph{Step 1: wraparound.} If $[X]+[E]<Q$, then $[U]=[X]+[E]$ and $D'=A+E$. As $X$ is uniform modulo $Q$ and independent of $E$,
\[
 \Pr([X]+[E]\ge Q)\le p^j/Q\le\frac m{2Q}\le J^{-5}.
\]
Lemma~\ref{zc:lem:mod} with $\varrho=l$, $\tau=J^{-5}$ and $j\log p\le t^2\le J$ gives
\[
 \operatorname{dist}\bigl(r(A+E),r(D')\bigr)\le4l\sqrt{J^{-5}(1+5\log J)+J^{-4}}\le8lJ^{-2}\le1 .
\]

\emph{Step 2: regrouping.} By \eqref{zc:eq:assoc} with $V'=(E,Z)$ and $c=r(D')$, $r(D)$, $r(A)$ (centred, measurable with respect to $D'$, $D$, $A$), Lemma~\ref{rp:lem:inner}(2), and Lemma~\ref{zc:lem:slot} ($\varrho=l$, $A:=D$, $U$, $f(U)=[U]\bmod p^j$; $D$ is independent of $U$),
\[
\begin{aligned}
 r(D')\boxplus w&=\bigl(r(D+[U])\boxplus l\cdot\mathfrak p(U)\bigr)\boxplus b=\bigl(r(D)\boxplus l\cdot\mathfrak p(U)\bigr)\boxplus b=\bigl(r(D)\boxplus b\bigr)\boxplus l\cdot\mathfrak p(U),\\
 r(A)\boxplus w&=\bigl(r(A)\boxplus b\bigr)\boxplus l\cdot\mathfrak p(U).
\end{aligned}
\]

\emph{Step 3: the shear estimate.} $D\in\mathfrak E^{(j)}_P$ is independent of $Z$ and $D+[X]=A$, so $\operatorname{dist}(r(A)\boxplus b,r(D)\boxplus b)\le d$. By Lemma~\ref{rp:lem:inner}(5) and Steps~1, 2,
\[
 \operatorname{dist}\bigl(r(A+E)\boxplus w,\ r(A)\boxplus w\bigr)\le\operatorname{dist}\bigl(r(A+E),r(D')\bigr)+\operatorname{dist}\bigl(r(D)\boxplus b,r(A)\boxplus b\bigr)\le1+d .
\]

\emph{Step 4: projection.} $A+E$, $E$, $Z$ are jointly independent, and so are $A$, $E$, $Z$; $r(A+E)$, $r(A)$ are centred and measurable with respect to $A+E$, $A$. As $E$ is independent of $Z$, $Y(E)=P_E(w)$. Corollary~\ref{zc:cor:fadd} gives
\[
 \begin{gathered}
 P_{(A+E,E)}(r(A+E)\boxplus w)=r(A+E)\boxplus Y(E),\\
 P_{(A,E)}(r(A)\boxplus w)=r(A)\boxplus Y(E).
 \end{gathered}
\]
As $(A+E,E)$ and $(A,E)$ are functions of each other, the two projections coincide, and as it is $1$-Lipschitz, $\operatorname{dist}(r(A+E)\boxplus Y(E),r(A)\boxplus Y(E))\le d+1$ by Step~3.
\end{proof}

\begin{lemma}[Digit boxes]\label{zc:lem:boxes}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $\mathbf c$ a system of digit boxes for $(q_i)_{i\le n}$, $I$ a finite set of factors with $f_i\in I$ $(i<n)$ and $f_n\notin I$, $I'=I\cup\{f_n\}$, $\delta,e\ge0$, $m>0$ with $mJ^5\le q_n$, and $b\in\mathcal C_{\Omega_I}$ satisfying $\mathcal S_P(\mathbf c,I,\delta)$ and $\operatorname{dist}(g_k(p)\cdot b,b)\le e$ for $k<n$.

Let $0\le i<n$ and $j=n-i$. Then $(\Omega_{I'},X_i,\varpi\cdot b)$ satisfies the translation estimate with error $4ne$ (at $(P,j,q_i,m)$) and the shear estimate for $l\cdot G^0_{P,j}$ with error $2\delta$.
\end{lemma}

\begin{proof}
Put $Z=\Omega_{I'}$ and $b'=\varpi\cdot b\in\mathcal C_{\Omega_I}\subseteq\mathcal C_Z$; $X_i$ is a function of $Z$, and $\varpi\le2$ (Lemma~\ref{zc:lem:num}(3)).

\emph{Translation estimate.} Let $T$ be a variable independent of $Z$ and $S$ a map with $|S(T)|\le m$ and $p^j\mid S(T)$. First let $T$ depend on a finite set $K$ with $K\cap I'=\varnothing$. Put $s=S(T)/p^j\in\Z$. Let $\tau\in\mathcal G$ replace $\omega_{f_n}$ by the representative of $\omega_{f_n}-s(T(\omega))$ modulo $q_n$; as $f_n\notin K$, $\tau$ is a measure preserving bijection acting through $\{f_n\}\cup K$, $\tau\cdot X_n=X_n+s$, and $\tau$ fixes $T$ and every variable depending on a set disjoint from $\{f_n\}\cup K$, in particular $X_r$ $(r<n)$ and $\Omega_I$; so $\tau\cdot b'=b'$.

Let
\[
 h=g_{n-1}(p)g_{n-2}(p)\cdots g_i(p),\qquad g=h^{-1}\tau h.
\]
The $g_r(p)$ act through $\{f_r,f_{r+1}\}\subseteq I'$, so they fix $T$, and $g\cdot T=T$. Let $U_n=X_n$ and $U_r=X_r+p[U_{r+1}]$ (modulo $q_r$) for $i\le r<n$. As $g_r(p)\cdot X_r=X_r+p[X_{r+1}]$, $g_r(p)$ fixes $X_{r'}$ for $r'\ne r$, and $g'\cdot(\psi\circ V)=\psi\circ(g'\cdot V)$, applying $g_i(p),g_{i+1}(p),\dots,g_{n-1}(p)$ in turn gives $h\cdot X_i=U_i$.

Further $\tau\cdot U_r=\tilde U_r$ with $\tilde U_n=X_n+s$ and $\tilde U_r=X_r+p[\tilde U_{r+1}]$. For $i<r\le n$ let $B_r$ be the event $[U_r]+p^{n-r}s\notin[0,q_r)$. As $X_r$ is uniform and independent of $(T,X_{r+1},\dots,X_n)$, $U_r$ is uniform modulo $q_r$ conditionally on these variables (Lemma~\ref{ex:lem:prob}(2)), and $p^{n-r}|s|\le p^j|s|\le m$; so $\Pr(B_r)\le m/q_r$.

Off $\bigcup_rB_r$, downward induction gives $[\tilde U_r]=[U_r]+p^{n-r}s$ for $i<r\le n$, hence $\tilde U_i=U_i+p^js=U_i+S(T)$ modulo $q_i$. As $h^{-1}$ is measure preserving and fixes $T$, $g\cdot X_i=h^{-1}\cdot\tilde U_i$ and $X_i+S(T)=h^{-1}\cdot(U_i+S(T))$, so, as $q_r\ge q_n\ge mJ^5$ and $n\le J$ (Lemma~\ref{zc:lem:num}(1),(2)),
\[
 \Pr\bigl(g\cdot X_i\ne X_i+S(T)\bigr)\le\Pr\Bigl(\bigcup_{r>i}B_r\Bigr)\le\frac{nm}{q_n}\le nJ^{-5}\le J^{-3} .
\]
As the $g_r(p)$ are isometries commuting with $\varpi\cdot$,
\[
 \operatorname{dist}(g_r(p)\cdot b',b')=\varpi\operatorname{dist}(g_r(p)\cdot b,b)\le\varpi e,
\]
and telescoping gives $\operatorname{dist}(h\cdot b',b')\le(n-i)\varpi e$. Hence
\[
 \operatorname{dist}(g\cdot b',b')=\operatorname{dist}(\tau h\cdot b',h\cdot b')\le\operatorname{dist}(\tau h\cdot b',\tau\cdot b')+\operatorname{dist}(\tau\cdot b',b')+\operatorname{dist}(b',h\cdot b')\le2n\varpi e\le4ne .
\]
For general $T$, by (H1) of Lemma~\ref{md:lem:hom} there is $g_0\in\mathcal G$ such that $T'=g_0\cdot T$ depends on a finite set disjoint from $I'$ and has the law of $T$; then $(Z,T)$ and $(Z,T')$ have the same joint law, and (H2) gives $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$, $\gamma\cdot T=T'$. Let $g'$ be as above for $T'$ (with the same map $S$) and $g=\gamma^{-1}g'\gamma$.

Then $g\cdot T=T$; as $\gamma^{-1}\cdot X_i=X_i$ and $\gamma^{-1}\cdot S(T')=S(T)$, the event $\{g\cdot X_i\ne X_i+S(T)\}$ is the image under the measure preserving $\gamma$ of $\{g'\cdot X_i\ne X_i+S(T')\}$; and $\operatorname{dist}(g\cdot b',b')=\operatorname{dist}(g'\cdot b',b')$ as $\gamma\cdot b'=b'$.

\emph{Shear estimate.} Let $A\in\mathfrak E^{(j)}_P$ be independent of $Z$. By Lemma~\ref{ex:lem:prob}(1), applied repeatedly, there are $H\in\mathfrak E^{(n-j)}_P$ and $E_h\in\mathfrak E^{(n)}_P$ $(h<n,\ h\ne i)$ such that $A,Z,H,(E_h)_{h\ne i}$ are jointly independent. Let $E_i$ be the class of $[A]+p^j[H]$ modulo $p^n$, a bijective image of $(A,H)$; then $E=(E_h)_{h<n}$ is uniform on $(\Z/p^n\Z)^n$, depends on a finite set, is independent of $\Omega_I$, and $E_i^{[j]}=A$.

Let $\tilde E\in\{E,E+[X]\}$ and $A'=\tilde E_i^{[j]}$, so $A'=A$, resp.\ $A'=A+[X_i]$, a function of $(A,Z)$. By Lemma~\ref{ex:lem:prob}(2), $V=(\tilde E_h)_{h\ne i}$ is uniform and independent of $(A,Z)$. The points $x_h=x_h(\tilde E)$ are centred and measurable with respect to $\tilde E_h$, and $x_i=c_l\cdot G^0_{P,j}(A')$.

By downward induction on $k\le i$, using \eqref{zc:eq:assoc} twice and Lemma~\ref{rp:lem:inner}(2) at each step and the remark on centred sums before Lemma~\ref{zc:lem:slot},
\[
 x_k\boxplus\bigl(x_{k+1}\boxplus\bigl(\cdots\boxplus x_{n-1}\bigr)\bigr)=x_i\boxplus R_k,\qquad R_k=x_k\boxplus R_{k+1}\ (k<i),\quad R_i=x_{i+1}\boxplus\bigl(\cdots\boxplus x_{n-1}\bigr),
\]
with $R_k$ centred and measurable with respect to $(\tilde E_h)_{h\ge k,h\ne i}$ ($R_i=0$ if $i=n-1$, and $x_{n-1}=x_{n-1}\boxplus0$ by Lemma~\ref{rp:lem:inner}(2)); $\tilde E_k$ is uniform and independent of $(A',(\tilde E_h)_{h>k,h\ne i})$, and $A'$ of $(\tilde E_h)_{h\ne i}$ (Lemma~\ref{ex:lem:prob}(2)). Indeed
\[
 x_k\boxplus(x_i\boxplus R_{k+1})=(x_k\boxplus x_i)\boxplus R_{k+1}=(x_i\boxplus x_k)\boxplus R_{k+1}=x_i\boxplus(x_k\boxplus R_{k+1}).
\]

So $F_P(\tilde E)=x_i\boxplus R_0$, and by \eqref{zc:eq:assoc} with $c=R_0$, measurable with respect to $V$, and $V'=(A,Z)$, and Lemma~\ref{rp:lem:inner}(2),
\[
 F_P(\tilde E)\boxplus b=(R_0\boxplus x_i)\boxplus b=R_0\boxplus(x_i\boxplus b).
\]
As $x_i\boxplus b\in\mathcal C_{(A,Z)}$, Lemma~\ref{ib:lem:indep} with $Z_3=Z=(A,Z)$, $Z_2=V$ gives
\[
 P_{(A,Z)}\bigl(F_P(\tilde E)\boxplus b\bigr)=c_l\cdot G^0_{P,j}(A')\boxplus b .
\]
By $\mathcal S_P(\mathbf c,I,\delta)$ and as $P_{(A,Z)}$ is $1$-Lipschitz, $\operatorname{dist}(c_l\cdot G^0_{P,j}(A+[X_i])\boxplus b,\ c_l\cdot G^0_{P,j}(A)\boxplus b)\le\delta$. Multiplying by $\varpi$ (Lemma~\ref{ex:lem:basic}(1), ($\Phi$1); $\varpi c_l=l$) gives
\[
 \operatorname{dist}(l\cdot G^0_{P,j}(A+[X_i])\boxplus b',\ l\cdot G^0_{P,j}(A)\boxplus b')\le\varpi\delta\le2\delta.
\]
\end{proof}

\emph{The rational lift.} We prove Proposition~\ref{zc:inp:lift} from a change of variables fixing a given variable (Lemma~\ref{zl:lem:move}), a forgetting lemma for a variable that is not independent of the retained one (Lemma~\ref{zl:lem:fgen}), the comparison of a projection onto a random integer with the projected assignment (Lemma~\ref{zl:lem:int}), Lemma~\ref{zc:inp:plift}, the rational addition and finite averaging (Lemmas~\ref{ib:lem:add}, \ref{ib:lem:avg}), and the vanishing of the invariant part of a centred rational filtration (Lemma~\ref{zl:inp:fix}, proved from the product law (Z7)(a) of Definition~\ref{md:def:fdata}).

Variables depending on disjoint finite sets of factors are independent, and variables depending on finite sets have laws with rational values.

\subsection{Projection and rational lifts}\label{nf:heading175}
We first move one variable while preserving independence, then pass to rational lifts. We use the notation of \S\ref{zc:sss:zero}.

\begin{lemma}[Moving a variable off an independent one]\label{zl:lem:move}
Let $T,Z,E$ be variables depending on finite sets, with $T$ independent of $Z$. There is $g\in\mathcal G$ with $g\cdot T=T$ such that $(g\cdot E,T)$ is independent of $Z$.
\end{lemma}

\begin{proof}
Let $(T,E)$ depend on $I_1$ and $Z$ on $I_Z$. By (H1) of Lemma~\ref{md:lem:hom} with $(U,U',\Omega')=(I_1,I_Z,\varnothing)$ there is $g_0\in\mathcal G$ such that $(T',E')=g_0\cdot(T,E)$ depends on a finite set disjoint from $I_Z$; it has the joint law of $(T,E)$, as $g_0$ is measure preserving, and it is independent of $Z$.

The pairs $(T',Z)$ and $(T,Z)$ consist of independent variables with the same marginal laws, so they have the same joint law, and (H2) gives $\gamma\in\mathcal G$ with $\gamma\cdot T'=T$, $\gamma\cdot Z=Z$. Put $E''=\gamma\cdot E'$. Then $(T,E'',Z)=\gamma\cdot(T',E',Z)$ has the joint law of $(T',E',Z)$; so $(T,E'')$ is independent of $Z$ and has the joint law of $(T,E)$. By (H2) there is $g\in\mathcal G$ with $g\cdot T=T$ and $g\cdot E=E''$.
\end{proof}

\begin{lemma}[Forgetting a dependent variable]\label{zl:lem:fgen}
Let $P\in\mathcal P_J$, $A,B$ independent variables depending on finite sets, $D=\kappa\circ B$ for a map $\kappa$, and $u\in\mathcal C_{(A,D)}\subseteq\mathcal P(\mathfrak W'_P)$. Then $P_B(u)=P_D(u)$.
\end{lemma}

\begin{proof}
Let $M_0\ge2$ be a common denominator of the rational numbers $\Pr(B=\beta\mid D=d)$ ($\Pr(D=d)>0$). For each value $d$ of $D$ choose $\beta_d:\{0,\dots,M_0-1\}\to\kappa^{-1}(d)$ taking every value $\beta$ exactly $M_0\Pr(B=\beta\mid D=d)$ times.

Let $U_0=\omega_f$ for a factor $f=(M_0-2,b')$ outside the finite sets of $A$ and $B$, and $B''=\beta_D(U_0)$. Then $A,D,U_0$ are jointly independent ($A$ is independent of $D$, a function of $B$), $\kappa\circ B''=D$, $B''$ is a function of $(D,U_0)$, and for $\kappa(\beta)=d$,
\[
 \begin{aligned}
 \Pr(A=a,D=d,B''=\beta)&=\Pr(A=a)\Pr(D=d)\Pr(B=\beta\mid D=d)\\
 &=\Pr(A=a)\Pr(B=\beta)=\Pr(A=a,D=d,B=\beta).
 \end{aligned}
\]
By (H2) of Lemma~\ref{md:lem:hom} there is $\gamma\in\mathcal G$ with $\gamma\cdot A=A$, $\gamma\cdot D=D$, $\gamma\cdot B=B''$. Then $\gamma\cdot u=u$ and \eqref{zc:eq:Peqv} gives $\gamma\cdot P_B(u)=P_{B''}(u)$. By Lemma~\ref{zc:lem:fcond} for $(A,D,U_0)$, $P_{(D,U_0)}(u)=P_D(u)$; as $D$ is a function of $B''$ and $B''$ of $(D,U_0)$, $\mathcal C_D\subseteq\mathcal C_{B''}\subseteq\mathcal C_{(D,U_0)}$, and Lemma~\ref{id:lem:proj}(3) gives $P_{B''}(u)=P_D(u)$.

As $\gamma^{-1}\cdot D=D$, $\gamma^{-1}$ fixes $P_D(u)\in\mathcal C_D$, and $P_B(u)=\gamma^{-1}\cdot P_D(u)=P_D(u)$.
\end{proof}

For a source datum $(Z,X,b)$ at $(P,j,Q,m)$, $l\ge0$ and a random integer $V$ depending on a finite set and independent of $Z$ put
\[
 Y_V=P_V\bigl(b\boxplus l\cdot\mathfrak p(X+V)\bigr),
\]
with $X+V$ read modulo $Q$.

\begin{lemma}[Projection onto a random integer]\label{zl:lem:int}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $0\le j\le n$, $(Z,X,b)$ a source datum at $(P,j,Q,m)$ satisfying the translation estimate with error $d$, $Y$ a projected assignment for $(Z,X,b)$ and $l$, and $V$ a random integer depending on a finite set, independent of $Z$, with $2|V|\le m$. Then $\operatorname{dist}(Y_V,Y(E))\le d+1$ for every $E\in\mathfrak E^{(j)}_P$ with $\Pr(E\ne V\bmod p^j)\le J^{-4}$.
\end{lemma}

\begin{proof}
\emph{Reduction.} Lemma~\ref{zl:lem:move} with $T=V$ gives $g\in\mathcal G$ with $g\cdot V=V$ and $(g\cdot E,V)$ independent of $Z$. As $g\in\mathcal G_V$ and $Y_V\in\mathcal C_V$, $g\cdot Y_V=Y_V$; $Y(g\cdot E)=g\cdot Y(E)$; and $g\cdot E\in\mathfrak E^{(j)}_P$ with $\Pr(g\cdot E\ne V\bmod p^j)=\Pr(E\ne V\bmod p^j)$, $g$ being measure preserving. So $\operatorname{dist}(Y_V,Y(E))=\operatorname{dist}(Y_V,Y(g\cdot E))$, and we may assume that $D=(E,V)$ is independent of $Z$.

\emph{Translation.} Let $S=V-[E]$ on $\{E=V\bmod p^j\}$ and $S=0$ elsewhere; $S$ is a function of $D$, $p^j\mid S$ and $|S|\le|V|+p^j\le\frac m2+\frac m2=m$. The translation estimate with $T=D$ gives $g'\in\mathcal G$ with $g'\cdot D=D$, $\Pr(g'\cdot X\ne X+S)\le J^{-3}$ and $\operatorname{dist}(g'\cdot b,b)\le d$.

On $\{E=V\bmod p^j\}\cap\{g'\cdot X=X+S\}$, $g'\cdot X+[E]=X+V$ modulo $Q$; so $U=X+V$ and $U'=g'\cdot X+[E]$ (modulo $Q$) satisfy $\Pr(U\ne U')\le J^{-4}+J^{-3}\le2J^{-3}\le\frac12$.

\emph{Projection.} Put $u_E=b\boxplus l\cdot\mathfrak p(X+[E])\in\mathcal C_{(Z,E)}$ and $u_V=b\boxplus l\cdot\mathfrak p(U)\in\mathcal C_{(Z,V)}$ (as $b\in\mathcal C_Z$ and $\mathfrak p(W)\in\mathcal C_W$ for a variable $W$; the cones are closed under $\boxplus$ and $\vartheta\cdot$). As $E$ is independent of $Z$, $Y(E)=P_E(u_E)$.

Lemma~\ref{zl:lem:fgen} with $(A,B)=(Z,D)$ and the functions $E$, $V$ of $D$ gives $P_D(u_E)=Y(E)$ and $P_D(u_V)=Y_V$. As $g'\in\mathcal G_D$, \eqref{zc:eq:Peqv} gives
\[
 P_D(g'\cdot u_E)=g'\cdot P_D(u_E)=Y(E).
\]
As $g'$ commutes with $\boxplus$ and $l\cdot$ (Lemma~\ref{rp:lem:inner}(6)), $g'\cdot\mathfrak p(W)=\mathfrak p(g'\cdot W)$ (Lemma~\ref{ex:lem:basic}(2)) and $g'\cdot E=E$, $g'\cdot u_E=g'\cdot b\boxplus l\cdot\mathfrak p(U')$.

By Lemma~\ref{ib:lem:cat}(1), ($\Phi$1), ($\Phi$2) of Proposition~\ref{rp:prop:points}, \eqref{zc:eq:fano} with $N=Q$, $\log Q\le J$, and Lemma~\ref{sa:lem:adm}(1),
\[
 \begin{aligned}
 \operatorname{dist}(Y_V,Y(E))&\le\operatorname{dist}(u_V,g'\cdot u_E)\le\operatorname{dist}(b,g'\cdot b)+l\operatorname{dist}\bigl(\mathfrak p(U),\mathfrak p(U')\bigr)\\
 &\le d+2l\sqrt{H_2(2J^{-3})+2J^{-2}}\le d+\tfrac18 .
 \end{aligned}\qedhere
\]
\end{proof}

\emph{Standard objects with a finite support.} Let $F$ be the map of the functional data from which the rational model is built (Definition~\ref{c0:def:char0data}), so $\mathcal U_\Q=\{F(x)_b:x\in\mathcal P,\ b\in\R\}$ (Theorem~\ref{md:thm:ratmodel}). For a finite set $I\subset\N^2$ let $\mathcal A_I$ be the smallest family of sets $\mathcal A_I(\iota)\subseteq\mathcal D_\Q(\iota)$ ($\iota$ finite) containing $0\in\mathcal A_I(\iota)$ and the steps $F(x)_b\in\mathcal A_I(\{1\})$ of the points $x\in\mathcal P$ depending on $I$, and closed under $\cap$, $+$, and images and preimages by matrices over $\Q$; these are the standard objects \emph{generated by the $F(x)_b$ with $x$ depending on $I$} of (Z7)(a) of Definition~\ref{md:def:fdata}, and $W_\Q=F(0)_0\in\mathcal A_I(\{1\})$ ((Z1); $0$ depends on $I$).

By Lemma~\ref{md:lem:points}(1), $\mathcal A_I(\iota)\subseteq\mathcal A_{I'}(\iota)$ for $I\subseteq I'$; so $\bigcup_I\mathcal A_I$ contains $\mathcal U_\Q$ and $0$ and is closed under the operations of (RM1) (finitely many members lie in one $\mathcal A_I$), and
\begin{equation}\label{zs:eq:StA}
 \mathrm{St}_\Q(\iota)=\bigcup_{I\text{ finite}}\mathcal A_I(\iota).
\end{equation}
For $\iota=\iota'=\{1\}$, $S\otimes S'=S\cap S'$ in (Z7)(a); hence, for disjoint finite $I,I'$,
\begin{equation}\label{zs:eq:prodlaw}
 \lambda_\Q(S\cap S')=\lambda_\Q(S)\,\lambda_\Q(S')\qquad(S\in\mathcal A_I(\{1\}),\ S'\in\mathcal A_{I'}(\{1\})).
\end{equation}

\begin{lemma}[Invariant part of a centred rational filtration]\label{zl:inp:fix}
Let $w$ be a rational filtration with mean $0$. Then $P_{\mathcal G}(w)=0$, $P_{\mathcal G}$ the projection of $\mathcal P(\mathcal M_\Q)$ onto the points fixed by the action (GQ) of Proposition~\ref{c0:prop:model} (Lemma~\ref{ib:lem:cat}(1)).
\end{lemma}

\begin{proof}
\emph{Independent step-finite points.} Let $x,y$ be step-finite points of $\mathcal M_\Q$ with all steps in $\mathcal A_I(\{1\})$, resp.\ $\mathcal A_{I'}(\{1\})$, $I\cap I'=\varnothing$. By \eqref{zs:eq:prodlaw} and \eqref{rp:eq:coupling},
\[
 \nu_{x,y}([a,\infty)\times[b,\infty))=\lambda_\Q(x_{\ge a})\lambda_\Q(y_{\ge b}),
\]
so $\nu_{x,y}=\operatorname{law}(x)\otimes\operatorname{law}(y)$ by the uniqueness in Lemma~\ref{rp:lem:coupling}, and by Lemma~\ref{rp:lem:metric}(5)
\begin{equation}\label{zs:eq:indep}
 \langle x,y\rangle=\int u\,d\operatorname{law}(x)\cdot\int v\,d\operatorname{law}(y).
\end{equation}
By Lemma~\ref{rp:lem:sum}(3), $x+y$ is step-finite and its steps $F(\{f\ge c\})$ are finite sums of the $x_{\ge a}\cap y_{\ge b}$; so they lie in $\mathcal A_{I\cup I'}(\{1\})$.

\emph{Moving the support.} Let $I,L\subset\N^2$ be finite. Let $B=1+\max(\{0\}\cup\{i_2:i\in I\cup L\})$, $\sigma(i_1,i_2)=(i_1,i_2+B)$ on $I$, $K=\sigma(I)$ (disjoint from $I\cup L$), $s$ the involution of $\N^2$ equal to $\sigma$ on $I$, $\sigma^{-1}$ on $K$ and the identity elsewhere, and $(h\omega)_i=\omega_{s(i)}$.

As $s$ preserves the first index, $h=h^{-1}\in\mathcal G$ acts through $I\cup K$. The class $\{\omega|_I=a\}$ of $\pi_I$ is mapped by $h$ onto $\{\omega':\omega'_{\sigma(i)}=a_i\ (i\in I)\}$, a class of $\pi_K$; the class $\{\omega|_{\N^2\setminus I}=c\}$ of $\pi^I$ onto $\{\omega':\omega'_{s(i)}=c_i\ (i\notin I)\}$, a class of $\pi^K$, as $s$ maps $\N^2\setminus I$ onto $\N^2\setminus K$.

So $h\pi_I=\pi_K$, $h\pi^I=\pi^K$, and by Lemma~\ref{md:lem:points}(4), $hx$ depends on $K$ whenever $x$ depends on $I$. By Lemma~\ref{md:lem:actQ} ((GQ) of Theorem~\ref{md:thm:ratmodel}), $h_{\{1\}}F(x)_b=F(hx)_b$, and $h_\iota$ commutes with $\cap$, $+$, rational images and preimages and fixes $0$ (Definition~\ref{c0:def:filtered}(3)); the family of $S$ with $h_\iota S\in\mathcal A_K(\iota)$ therefore contains the generators of $\mathcal A_I$ and is closed under its operations, and $h_\iota\mathcal A_I(\iota)\subseteq\mathcal A_K(\iota)$.

\emph{Copies of $w$.} By \eqref{zs:eq:StA} and Lemma~\ref{md:lem:points}(1) there is a finite $I$ with all steps of $w$ in $\mathcal A_I(\{1\})$. Let $N\ge1$. Applying the preceding paragraph with $L=I\cup I_1\cup\dots\cup I_{k-1}$ for $k=1,\dots,N$, we get $h_k\in\mathcal G$ and pairwise disjoint finite sets $I_1,\dots,I_N$ such that $x_k=h_k\cdot w$ has all steps $h_{k,\{1\}}(w_{\ge a})$ in $\mathcal A_{I_k}(\{1\})$.

By ($\Phi$5), $h_k$ acts on $\mathcal P(\mathcal M_\Q)$ by an isometry fixing $0$, so $\|x_k\|=\|w\|$, $\operatorname{law}(x_k)=\operatorname{law}(w)$ has mean $0$, and $\langle h_k\cdot y,h_k\cdot y'\rangle=\langle y,y'\rangle$ for all points $y,y'$. Put $s_1=x_1$ and $s_k=s_{k-1}+x_k$.

By the first paragraph and induction, $s_k$ is step-finite with steps in $\mathcal A_{I_1\cup\dots\cup I_k}(\{1\})$, and by Lemma~\ref{rp:lem:sum}(3) and \eqref{zs:eq:indep} (the mean of $\operatorname{law}(x_k)$ is $0$),
\[
 \|s_k\|^2=\|s_{k-1}\|^2+\|x_k\|^2+2\langle s_{k-1},x_k\rangle=\|s_{k-1}\|^2+\|w\|^2,\qquad\text{so}\qquad\|s_N\|^2=N\|w\|^2 .
\]

\emph{Conclusion.} Let $b=P_{\mathcal G}w$. By Lemma~\ref{ib:lem:cat}(1) with $c=0\in\operatorname{Fix}(\mathcal G)$ and Lemma~\ref{rp:lem:metric}(5), $\|w\|^2\ge\operatorname{dist}(w,b)^2+\|b\|^2=\|w\|^2+2\|b\|^2-2\langle w,b\rangle$, that is, $\langle w,b\rangle\ge\|b\|^2$. As $h_k\cdot b=b$, $\langle x_k,b\rangle=\langle w,b\rangle$. Lemma~\ref{rp:lem:superadd}(3) $(N-1)$ times, and the Cauchy--Schwarz inequality for $\int uv\,d\nu_{b,s_N}$, give
\[
 N\|b\|^2\le\sum_{k=1}^N\langle b,x_k\rangle\le\langle b,s_N\rangle\le\|b\|\,\|s_N\|=\sqrt N\,\|b\|\,\|w\|,
\]
so $\|b\|\le\|w\|/\sqrt N$ for every $N\ge1$, and $b=0$.
\end{proof}

\begin{proposition}[Rational lift of a projected assignment]\label{zc:inp:lift}
Let $l\in\Lambda$, $1\le k\le2n+50$, $0\le j\le n$, $Q\le q_0$, $Z$ a variable depending on a finite set and $X=x\circ Z$ uniform modulo $Q$. Let $v$ be a rational filtration with mean $0$, range at most $R\le l^2$ and $\deg_\Q v\le B\le J$, and $\varsigma,e,\delta\ge0$. For $P\in\mathcal P_J$ let $(Z,X,b_P)$ be a source datum at $(P,j,Q,2K_k)$ and $Y_P$ a projected assignment for $(Z,X,b_P)$ and $l$.

Assume that there is $B_2\subseteq\mathcal P_J$ with $|B_2|\le\varsigma|\mathcal P_J|$ such that for $P\in\mathcal P_J\smallsetminus B_2$, $\operatorname{dist}(v_P,\varphi_{P*}(b_P))\le e$ and $(Z,X,b_P)$ satisfies the translation estimate with error $\delta$. Then:
\begin{enumerate}
\item there is $B_3\subseteq\mathcal P_J$ with $|B_3|\le(\varsigma+3l^{-1})|\mathcal P_J|$ such that $\|P_\ast(Y_P(E))\|\le e+\delta+5$ for $P\in\mathcal P_J\smallsetminus B_3$ and $E\in\mathfrak E^{(j)}_P$;
\item for every random integer $V$ depending on a finite set, with $|V|\le K_k$ and with a reduction modulo $P^n$ of closeness $2J^{-5}$ at every $P\in\mathcal P_J$, there are a rational filtration $u$ with mean $0$, range at most $R+lt^2+2$ and $\deg_\Q u\le B+l^{138}$, and $B_4\subseteq\mathcal P_J$ with $|B_4|\le(\varsigma+2l^{-1})|\mathcal P_J|$, such that $\operatorname{dist}(u_P,\varphi_{P*}(Y_P(E^{[j]})))\le e+\delta+4$ for $P\in\mathcal P_J\smallsetminus B_4$ and every $J^{-4}$-reduction $E$ of $V$ modulo $P^n$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{iv:lem:consts}(1),(3), $4\le t^2\le l$ and $l^{530}\le J$; so
\[
 lt^2\le l^2,\qquad R+lt^2+2\le2l^2+2\le l^3,\qquad l^2+l^8+l^{45}\le l^{138}\le J.
\]

(2) \emph{Step 1: a copy of $V$ independent of $Z$.} By (H1) of Lemma~\ref{md:lem:hom} there is $g_0\in\mathcal G$ such that $V'=g_0\cdot V=V\circ g_0^{-1}$ depends on a finite set disjoint from that of $Z$; so $V'$ is independent of $Z$ and $|V'|\le K_k$. By Lemma~\ref{ex:lem:prob}(2), $U=X+V'$ (modulo $Q$) is uniform modulo $Q$, and $H(U)=\log Q\le\log q_0\le t^2$ (Lemma~\ref{zc:lem:num}(1)).

\emph{Step 2: addition.} Lemma~\ref{zc:inp:plift} gives a rational filtration $w_1$ with mean $0$, range at most $t^2$, $\deg_\Q w_1\le l$ and $\operatorname{dist}((w_1)_P,\varphi_{P*}(\mathfrak p(U)))\le l^{-1}$ for $P\in\mathcal P_J$. The rational filtration $l\cdot w_1$ has mean $0$, range at most $lt^2\le l^2$ and degree at most $l^2\le J^3$, and $(l\cdot w_1)_P=l\cdot(w_1)_P$.

Lemma~\ref{ib:lem:add} with $c=2$, $y=v$, $y'=l\cdot w_1$ gives a rational filtration $v_1$ with mean $0$, range at most $R+lt^2+1$, $\deg_\Q v_1\le B+l^2+l^8$, and $B_a\subseteq\mathcal P_J$, $|B_a|\le l^{-2}|\mathcal P_J|$, with $\operatorname{dist}((v_1)_P,v_P\boxplus l\cdot(w_1)_P)\le l^{-2}$ for $P\notin B_a$.

\emph{Step 3: averaging.} For $P\in\mathcal P_J$ put $z_P=b_P\boxplus l\cdot\mathfrak p(U)\in\mathcal P(\mathfrak W'_P)$, so $Y_{V'}=P_{V'}(z_P)$ for the source datum $(Z,X,b_P)$. By the paragraph after Lemma~\ref{ib:lem:cat}, applied in each of the finitely many spaces $\mathfrak W'_P$ with one sequence of finite sets $U_i$, there is a finite subgroup $\mathcal S\subseteq\mathcal G_{V'}$ with $\operatorname{dist}(P'_{\mathcal S}z_P,P_{V'}z_P)\le l^{-3}$ for all $P\in\mathcal P_J$ ($P'_{\mathcal S}$ the projection in $\mathcal P(\mathfrak W'_P)$).

Lemma~\ref{ib:lem:avg} with $c=3$ (range $R+lt^2+1\le l^3$, $\deg_\Q v_1\le2J\le2J^2$) gives a rational filtration $u'$ with mean $0$, range at most $R+lt^2+2$, $\deg_\Q u'\le B+l^2+l^8+l^{45}\le B+l^{138}$, and $B_b\subseteq\mathcal P_J$, $|B_b|\le l^{-3}|\mathcal P_J|$, with $\operatorname{dist}(u'_P,P_{\mathcal S}((v_1)_P))\le l^{-3}$ for $P\notin B_b$.

\emph{Step 4: the good primes.} Let $B_4=B_2\cup B_a\cup B_b$; $|B_4|\le(\varsigma+l^{-2}+l^{-3})|\mathcal P_J|\le(\varsigma+2l^{-1})|\mathcal P_J|$. Let $P\in\mathcal P_J\smallsetminus B_4$. As $\varphi_{P*}$ commutes with $\boxplus$ and $l\cdot$ (Lemma~\ref{rp:lem:inner}(6)), ($\Phi$1) and ($\Phi$2) give
\[
 \operatorname{dist}\bigl((v_1)_P,\varphi_{P*}z_P\bigr)\le l^{-2}+\operatorname{dist}\bigl(v_P,\varphi_{P*}b_P\bigr)+l\operatorname{dist}\bigl((w_1)_P,\varphi_{P*}\mathfrak p(U)\bigr)\le l^{-2}+e+1 .
\]
$P_{\mathcal S}$ is $1$-Lipschitz and $P_{\mathcal S}\varphi_{P*}=\varphi_{P*}P'_{\mathcal S}$ (Lemma~\ref{ib:lem:cat}(1),(5)); with the choice of $\mathcal S$ and as $\varphi_{P*}$ is an isometry,
\[
 \operatorname{dist}\bigl(u'_P,\varphi_{P*}Y_{V'}\bigr)\le l^{-3}+(l^{-2}+e+1)+l^{-3}\le e+2 .
\]
\emph{Step 5: undoing $g_0$.} Put $u=g_0^{-1}\cdot u'$: a rational filtration with the law, range and degree of $u'$ and $u_P=g_0^{-1}\cdot u'_P$ (paragraph before Lemma~\ref{ib:lem:boxQ}). Let $E$ be a $J^{-4}$-reduction of $V$ modulo $P^n$ and $E'=g_0\cdot E^{[j]}\in\mathfrak E^{(j)}_P$.

If $E=V\bmod p^n$, then $E^{[j]}=V\bmod p^j$; as $g_0$ is measure preserving,
\[
 \Pr(E'\ne V'\bmod p^j)=\Pr(E^{[j]}\ne V\bmod p^j)\le J^{-4}.
\]
 $(Z,X,b_P)$ is a source datum at $(P,j,Q,2K_k)$ satisfying the translation estimate with error $\delta$, $V'$ is independent of $Z$ and $2|V'|\le2K_k$; Lemma~\ref{zl:lem:int} gives $\operatorname{dist}(Y_{V'},Y_P(E'))\le\delta+1$. As $Y_P$ and $\varphi_{P*}$ are equivariant and $g_0$ acts by isometries,
\[
 \operatorname{dist}\bigl(u_P,\varphi_{P*}Y_P(E^{[j]})\bigr)=\operatorname{dist}\bigl(u'_P,\varphi_{P*}Y_P(E')\bigr)\le e+2+\delta+1\le e+\delta+4 .
\]
(1) \emph{Step 1: a test integer.} Let $V=\omega_f$, read in $\{0,\dots,K_k-1\}\subset\Z$, for a factor $f=(K_k-2,b')$; $V$ depends on $\{f\}$ and $|V|\le K_k$. Let $P\in\mathcal P_J$, $p=P$. By Lemma~\ref{sa:lem:adm}(3) and its proof, $p^n\le J^{10n+1}$, and $K_k\ge K_1\ge D_\ast\ge J^{10n+60}$; by Lemma~\ref{lem:tv}(1), the law of $V\bmod p^n$ is within $\frac{p^n}{4K_k}\le J^{-5}$ of the uniform law, and Lemma~\ref{lem:tv}(3), with $U_0=\omega_{f'}$ for a factor $f'=(M_0-2,b'')\ne f$, $M_0$ as in Lemma~\ref{lem:tv}(3), gives $E_P=\phi(V\bmod p^n,U_0)$ uniform modulo $p^n$, depending on a finite set, with $\Pr(E_P\ne V\bmod p^n)\le J^{-5}$.

So $E_P$ is a reduction of $V$ modulo $P^n$ with closeness $2J^{-5}$ and a $J^{-4}$-reduction of $V$. Let $u$, $B_4$ be as in (2) for this $V$.

\emph{Step 2: the invariant part.} By the paragraph after Lemma~\ref{ib:lem:cat} (with $\mathcal G$ in place of $\mathcal G_Z$), applied in $\mathcal P(\mathcal M_\Q)$ and in the spaces $\mathfrak F_P$ $(P\in\mathcal P_J)$, there is a finite subgroup $\mathcal S'\subseteq\mathcal G$ with $\operatorname{dist}(P_{\mathcal S'}u,P_{\mathcal G}u)\le l^{-4}$ and $\operatorname{dist}(P_{\mathcal S'}u_P,P_{\mathcal G}u_P)\le l^{-4}$ for $P\in\mathcal P_J$.

Lemma~\ref{ib:lem:avg} with $c=4$ (range at most $R+lt^2+2\le l^4$, $\deg_\Q u\le J+l^{138}\le2J^2$) gives a rational filtration $w'$ and $B_c\subseteq\mathcal P_J$, $|B_c|\le l^{-4}|\mathcal P_J|$, with $\operatorname{dist}(w',P_{\mathcal S'}u)\le l^{-4}$ and $\operatorname{dist}(w'_P,P_{\mathcal S'}u_P)\le l^{-4}$ for $P\notin B_c$.

By Lemma~\ref{zl:inp:fix}, $P_{\mathcal G}u=0$, so $\|w'\|\le2l^{-4}$, and $\|w'_P\|=\|w'\|$ ($\operatorname{law}(w'_P)=\operatorname{law}(w')$); for $P\notin B_c$,
\[
 \|P_{\mathcal G}u_P\|\le l^{-4}+l^{-4}+2l^{-4}=4l^{-4}.
\]

\emph{Step 3.} Let $B_3=B_4\cup B_c$; $|B_3|\le(\varsigma+2l^{-1}+l^{-4})|\mathcal P_J|\le(\varsigma+3l^{-1})|\mathcal P_J|$. Let $P\in\mathcal P_J\smallsetminus B_3$ and $E_0=E_P^{[j]}$. By Lemma~\ref{ib:lem:cat}(1),(5), $\varphi_{P*}0=0$ and (2),
\[
 \|P_\ast(Y_P(E_0))\|=\|P_{\mathcal G}\varphi_{P*}Y_P(E_0)\|\le\operatorname{dist}\bigl(\varphi_{P*}Y_P(E_0),u_P\bigr)+\|P_{\mathcal G}u_P\|\le e+\delta+4+4l^{-4}\le e+\delta+5 .
\]
For $E\in\mathfrak E^{(j)}_P$, (H2) of Lemma~\ref{md:lem:hom} gives $h\in\mathcal G$ with $h\cdot E_0=E$; then $Y_P(E)=h\cdot Y_P(E_0)$ and $P_\ast(h\cdot y)=P_\ast(y)$ (Lemma~\ref{ib:lem:cat}(1)), so $\|P_\ast(Y_P(E))\|\le e+\delta+5$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sa:inp:zero}]
For $k=0$, \eqref{sa:eq:consts} gives
\[
 e_0=\rho l,\qquad \delta_0=\sqrt{t\rho}\,l,\qquad H_{P,0,j}=\mathcal E^jG^1_{P,0}.
\]

\emph{The case $j=0$.} Let $y_P=0$, the zero assignment of length $0$; it is equivariant. As $G^0_{P,0}=0$, $H_{P,0,0}=G^1_{P,0}=0$, $l\cdot0=0$ and $0\boxplus0=0$, both relations of (B1) hold with distance $0$, and $\|P_\ast(0)\|=0$; so (B1) holds with $B=\varnothing$. For (B2) let $u=0$: it is a rational filtration with mean $0$, range $0$ and $\deg_\Q u=0$, $u_P=0$, and $\varphi_{P*}(0)=0$ (\S\ref{iv:sss:defs}); (B2) holds with $B'=\varnothing$.

\emph{The case $j\ge1$.} Let $(\mathbf c,I,u,(b_P)_P)$, $B_0$ (with $|B_0|\le\rho|\mathcal P_J|$) and $B_1$ be as in Proposition~\ref{zc:prop:core}, put $i=n-j\in\{0,\dots,n-1\}$, $I'=I\cup\{f_n\}$, $Z=\Omega_{I'}$, $X=X_i$, $Q=q_i$, and $b'_P=\varpi\cdot b_P$. $X$ is a function of $Z$, as $f_i\in I$.

\emph{Step 1: source data.} Let $P\in\mathcal P_J$, $p=P$. $Z$ depends on the finite set $I'$, and $X$ is uniform modulo $q_i$. As $\Omega_I$ is a function of $Z$, $\mathcal G_Z\subseteq\mathcal G_{\Omega_I}$, so $b_P\in\mathcal C_{\Omega_I}\subseteq\mathcal C_Z$ and $b'_P\in\mathcal C_Z$ ($g$ commutes with $\varpi\cdot$).

By Lemma~\ref{zc:lem:num}(1),(2),
\[
 2p^j\le2p^n\le m_\ast,\qquad m_\ast J^5\le q_n\le q_i,\qquad \log q_i\le\log q_0\le J.
\]
So $(Z,X,b'_P)$ is a source datum at $(P,j,q_i,m_\ast)$. By Lemma~\ref{zc:lem:Y} there is a projected assignment $Y_P$ for $(Z,X,b'_P)$ and $l$.

\emph{Step 2: the good primes.} Let $B_5=B_0\cup B_1$, $|B_5|\le2\rho|\mathcal P_J|$, and $P\in\mathcal P_J\smallsetminus B_5$. Then $b_P$ satisfies $\mathcal S_P(\mathbf c,I,v_\ast)$ and $\operatorname{dist}(g_k(p)\cdot b_P,b_P)\le6v_\ast$ $(k<n)$, and $mJ^5\le q_n$ for $m=m_\ast$; Lemma~\ref{zc:lem:boxes} with $(\delta,e)=(v_\ast,6v_\ast)$ shows that $(Z,X,b'_P)$ satisfies the translation estimate with error $24nv_\ast$ and the shear estimate for $l\cdot G^0_{P,j}$ with error $2v_\ast$.

By the rules for rational filtrations before Lemma~\ref{ib:lem:boxQ} and Lemma~\ref{rp:lem:inner}(6), $(\varpi\cdot u)_P=\varpi\cdot u_P$, $\varphi_{P*}(\varpi\cdot b_P)=\varpi\cdot\varphi_{P*}(b_P)$ and, by ($\Phi$1) of Proposition~\ref{rp:prop:points},
\[
 \operatorname{dist}\bigl((\varpi\cdot u)_P,\varphi_{P*}(b'_P)\bigr)=\varpi\operatorname{dist}\bigl(u_P,\varphi_{P*}(b_P)\bigr)\le\varpi v_\ast .
\]

\emph{Step 3: the rational lift.} The rational filtration $\varpi\cdot u$ has mean $0$, range at most $2\varpi lt^2\le l^2$ and $\deg_\Q(\varpi\cdot u)=\varpi\deg_\Q u\le\varpi l^5\le J$ (Lemma~\ref{zc:lem:num}(4)). Proposition~\ref{zc:inp:lift} (with Proposition~\ref{zl:inp:red}) with $k=2n+50$ (so $2K_k=m_\ast$), $Q=q_i\le q_0$, $v=\varpi\cdot u$, $R=2\varpi lt^2$, $B=\varpi l^5$, $B_2=B_5$, $\varsigma=2\rho$, $e=\varpi v_\ast$ and $\delta=24nv_\ast$ (Steps~1 and~2) gives $B_3$, $|B_3|\le(2\rho+3l^{-1})|\mathcal P_J|$, with
\[
 \|P_\ast(Y_P(E))\|\le(\varpi+24n)v_\ast+5\qquad(P\in\mathcal P_J\smallsetminus B_3,\ E\in\mathfrak E^{(j)}_P),
\]
and, for every $V$ as in (B2) of $\mathcal B_{0,j}(\mathbf T)$ (as $K_{2n+50-0}=K_k$), a rational filtration $u_V$ with mean $0$, range at most $2\varpi lt^2+lt^2+2$ and $\deg_\Q u_V\le\varpi l^5+l^{138}$, and $B_4$, $|B_4|\le(2\rho+2l^{-1})|\mathcal P_J|$, with $\operatorname{dist}((u_V)_P,\varphi_{P*}(Y_P(E^{[j]})))\le(\varpi+24n)v_\ast+4$ for $P\notin B_4$ and every $J^{-4}$-reduction $E$ of $V$ modulo $P^n$.

\emph{Step 4: (B1).} Let $y_P=Y_P$ and $B=B_5\cup B_3$; by Lemma~\ref{zc:lem:num}(3), $|B|\le(4\rho+3l^{-1})|\mathcal P_J|\le7\rho|\mathcal P_J|\le9\Theta^0\rho|\mathcal P_J|$. Let $P\in\mathcal P_J\smallsetminus B$. The assignment $r=l\cdot G^0_{P,j}$ is equivariant and centred ((L1), Lemma~\ref{rp:lem:inner}(1),(6)), and $r\preceq l\cdot\mathfrak p$ by Lemma~\ref{sa:lem:ladder}(2) with $\varrho=l$.

By Step~2 and Lemma~\ref{zc:lem:lower} with $d=2v_\ast$, $l\cdot G^0_{P,j}\preceq_{2v_\ast+1}Y_P$. By Step~2, Lemma~\ref{zc:lem:upper} with $d=24nv_\ast$ and Lemma~\ref{zc:lem:pE}, $Y_P\preceq_{24nv_\ast+1}l\cdot\mathfrak p=l\cdot H_{P,0,j}$. By Lemma~\ref{zc:lem:num}(3) ($v_\ast\ge1$, $\varpi\le2$),
\[
 2v_\ast+1\le3v_\ast\le\delta_0,\qquad 24nv_\ast+1\le(24n+1)v_\ast\le\delta_0,\qquad (\varpi+24n)v_\ast+5\le(24n+7)v_\ast\le\rho l\le2e_0 ,
\]
and $\preceq_\delta$ implies $\preceq_{\delta'}$ for $\delta\le\delta'$. Together with Step~3 this is (B1).

\emph{Step 5: (B2).} Let $V$ be as in (B2), and $u_V$, $B_4$ as in Step~3. By Lemma~\ref{zc:lem:num}(3),(4), $u_V$ has range at most $6lt^2=6\Theta^0lt^2$, $\deg_\Q u_V\le3l^{255}$, $|B_4|\le4\rho|\mathcal P_J|\le9\rho|\mathcal P_J|$, and $(\varpi+24n)v_\ast+4\le\rho l=e_0$. As $Y_P(E^{[j]})=Y_P(E\bmod P^j)$, this is (B2) with $u=u_V$ and $B'=B_4$.
\end{proof}

\emph{One step of the iteration.} We prove Proposition~\ref{zc:inp:step}. We use the projective interpolation $\mathcal I$ of Definition~\ref{rp:def:interp} in the filtered spaces $\mathfrak W'_P$ and in the spaces underlying $\mathfrak F_P$, both over $\overline\F_P$. For $P\in\mathcal P_J$, $p=P$, integers $c_1,\dots,c_k$ pairwise distinct modulo $p$, points $z_1,\dots,z_k$ and $s\in\Z$ with $\bar s\notin\{\bar c_1,\dots,\bar c_k\}$ we write
\[
 \mathcal I^{c}_s\bigl((z_a)_a\bigr)=\mathcal I\bigl(\{\bar c_1,\dots,\bar c_k\},z;\bar s\bigr),\qquad z_a\ \text{at the node }\bar c_a .
\]
We write $G_m(A)=G^0_{P,m}(A^{[m]})$ for $A\in\mathfrak E_P$ and $m\le n$ (the maps $G_m$ of $T_{P,l}$, Definition~\ref{sa:def:two}), $c_l=l(1-\frac{\eta_0}4)$ and $b_l=l(1+\frac{\eta_0}2)$ (\eqref{iv:eq:width}). For a uniform variable $E=(E_h)_{h\le n}$ with values in $(\Z/p^n\Z)^{n+1}$, $i<n$ and $\sigma\in\Z$, let $E(i,\sigma)$ be the variable with the $n$ entries $E_h$ $(h<n,\ h\ne i)$ and $E_i+\sigma E_{i+1}$ at $i$; it is uniform on $(\Z/p^n\Z)^n$, as $E_i+\sigma E_{i+1}$ is uniform conditionally on the other entries. For a system of digit boxes, $E+[X]$ has the entries $E_h+[X_h]$ $(h\le n)$.

\begin{lemma}[Interpolation and morphisms]\label{zs:lem:Imor}
Let $\mathfrak W,\mathfrak W'$ be filtered spaces over $\overline\F_p$, $\varphi:\mathfrak W'\to\mathfrak W$ a morphism preserving normalized length, $N\subseteq\F_p$ a node set, $u=(u_v)_{v\in N}$ points of $\mathfrak W'$ and $s\in\mathbb P^1(\overline\F_p)\smallsetminus N$. Then $\varphi_*\mathcal I(N,u;s)=\mathcal I(N,\varphi_*u;s)$.

In particular, for $P\in\mathcal P_J$, $g\in\mathcal G$ and points $u_v$ of $\mathfrak W'_P$, $g\cdot\mathcal I(N,u;s)=\mathcal I(N,g\cdot u;s)$ and $\varphi_{P*}\mathcal I(N,u;s)=\mathcal I(N,\varphi_{P*}u;s)$; and if $u_v\in\mathcal C_Z$ for all $v$, then $\mathcal I(N,u;s)\in\mathcal C_Z$.
\end{lemma}

\begin{proof}
By Definition~\ref{c0:def:filtered}(3), $\varphi$ commutes with $\cap$, $+$, images and preimages by matrices over $\overline\F_p$, and $\varphi(W'^\iota)=W^\iota$, $\varphi(0)=0$. For an $r$-integral $z$, $\varphi_*z$ is $r$-integral, and $C^r_v(z)_n=\bigcap_{j\le n}(c^v_j)^{-1}(z_{\ge r-j})$ with the matrices $c^v_j:P_n\to W'$; hence $\varphi(C^r_v(z)_n)=C^r_v(\varphi_*z)_n$, $\varphi(A_n(N,z,r))=A_n(N,\varphi_*z,r)$, and, $\operatorname{ev}_s$ being a matrix, $\varphi_*I(N,z,r;s)=I(N,\varphi_*z,r;s)$.

Stepwise, $\varphi_*(\varrho_r(y))=\varrho_r(\varphi_*y)$, and $\varphi_*(\vartheta\cdot y)=\vartheta\cdot\varphi_*y$ (Lemma~\ref{rp:lem:monotone}); so $\varphi_*$ maps the $D$-th term of the sequence of Definition~\ref{rp:def:interp} for $(N,u;s)$ to that for $(N,\varphi_*u;s)$. By the last assertion of Lemma~\ref{rp:lem:coupling}, $\varphi_*$ is an isometry, and the limits correspond.

The group $\mathcal G$ acts on $\mathfrak W'_P$ by automorphisms preserving normalized length, and $\varphi_P$ is a morphism preserving normalized length (Definition~\ref{iv:def:comb}(2)). If $u_v\in\mathcal C_Z$ and $g\in\mathcal G_Z$, then $g\cdot\mathcal I(N,u;s)=\mathcal I(N,u;s)$.
\end{proof}

\begin{lemma}[Regrouping]\label{zs:lem:regroup}
Let $P\in\mathcal P_J$, $l\in\Lambda$, $A=(A_h)_{h<n}$ a uniform variable with values in $(\Z/p^n\Z)^n$ depending on a finite set, $x_h=x_h(A)$ as in \eqref{zc:eq:F}, and $i<n$. Put $R_i(A)=x_0\boxplus(\cdots\boxplus(x_{i-1}\boxplus T_i)\cdots)$ with $T_i=x_{i+1}\boxplus(\cdots\boxplus x_{n-1})$ $(T_{n-1}=0)$, and, for $i+1<n$, $R'_i(A)=x_0\boxplus(\cdots\boxplus(x_{i-1}\boxplus T_{i+1})\cdots)$.

Then $R_i(A)$, resp.\ $R'_i(A)$, is a centred point determined by $(A_h)_{h\ne i}$, resp.\ $(A_h)_{h\ne i,i+1}$, and measurable with respect to it, and
\[
 F_P(A)=x_i\boxplus R_i(A),\qquad F_P(A)=(x_i\boxplus x_{i+1})\boxplus R'_i(A)\quad(i+1<n).
\]
\end{lemma}

\begin{proof}
The entries $A_h$ are jointly independent and uniform, and $x_h$ is centred and measurable with respect to $A_h$ (remark before Lemma~\ref{zc:lem:slot}). The first identity is the identity $F_P(\tilde E)=x_i\boxplus R_0$ of the proof of Lemma~\ref{zc:lem:boxes} (shear estimate), which uses only these facts; there $R_0=R_i(A)$.

For the second, \eqref{zc:eq:assoc} with $c=x_i$, $V=A_i$, $V'=(A_h)_{h>i}$ gives $x_i\boxplus(x_{i+1}\boxplus T_{i+1})=(x_i\boxplus x_{i+1})\boxplus T_{i+1}$; the point $y=x_i\boxplus x_{i+1}$ is centred and measurable with respect to $(A_i,A_{i+1})$ (remark before Lemma~\ref{zc:lem:slot}), and the downward induction of that proof, with $y$ in place of $x_i$ and $(A_i,A_{i+1})$ in place of $A_i$, gives $F_P(A)=y\boxplus R'_i(A)$.
\end{proof}

The following two statements are interpolation identities for the ladder $L^0_P$ of (IP1) at each prime. The first is proved from (L1), (L4), (L5) of Definition~\ref{iv:def:ladder} through the complement identity \eqref{sa:eq:complement} and the splitting of an interpolation at an opposite pair (Lemma~\ref{pl:lem:transl}); the second is a consequence of the step relation (L7) (Definition~\ref{fr:def:step}).

\begin{lemma}[Interpolation of an independent ladder point]\label{zs:inp:const}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $0\le j\le n$, $k\ge1$, $c_1,\dots,c_k\in\Z$ pairwise distinct modulo $p$, $s\in\Z$ with $\bar s\notin\{\bar c_a\}$, $Z$ a variable depending on a finite set, $E\in\mathfrak E_P$ independent of $Z$, $y_1,\dots,y_k\in\mathcal C_Z\subseteq\mathcal P(\mathfrak W'_P)$ and $\alpha\ge0$. Then
\[
 \mathcal I^{c}_s\bigl((\alpha\cdot G_j(E)\boxplus y_a)_a\bigr)=(k\alpha)\cdot G_j(E)\boxplus\mathcal I^{c}_s\bigl((y_a)_a\bigr).
\]
\end{lemma}

\begin{proof}
Write $\mathcal I(u)=\mathcal I^c_s((u_a)_a)$; for $N\subseteq\F_p$ and $s\notin N$ this is the interpolation of Proposition~\ref{gm:prop:satproj} (remark before it). If $j=0$ or $\alpha=0$, then $\alpha\cdot G_j(E)=0$ ($G_0=0$ by (T1)), and both sides equal $\mathcal I(y)$ by Lemma~\ref{rp:lem:inner}(2).

Let $j\ge1$ and $\alpha>0$, and write $L_i=G^0_{P,i}$, $C_i(V)=\Delta^i_{1-\gamma_{\eta_0,l}}(V)$ $(V\in\mathfrak E^{(i)}_P)$ for the ladder $L^0_P$ of Definition~\ref{sa:def:two}.

\emph{Transport.} Let $Z$ depend on the finite set $I_Z$ and put $E'=E^{[j]}\in\mathfrak E^{(j)}_P$; so $G_j(E)=L_j(E')$, and $E'$, a function of $E$, is independent of $Z$. As $p^j\ge2$, choose a factor $f=(p^j-2,b')\notin I_Z$ (with $p^j$ values; $b'$ exists as $I_Z$ is finite) and a bijection $\beta:\Omega_f\to\Z/p^j\Z$, and put $E''=\beta(\omega_f)\in\mathfrak E^{(j)}_P$.

Then $E''$ depends on $\{f\}$, is independent of $Z$ (proof of Lemma~\ref{ex:lem:prob}(1)), and $\pi_{E''}=\pi_{\{f\}}$, so $\mathfrak p(E'')=\eta_{\{f\}}$. The pairs $(Z,E')$ and $(Z,E'')$ have the same joint law, $\Pr(Z=z)p^{-j}$ at $(z,e)$; by (H2) of Lemma~\ref{md:lem:hom} there is $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$ and $\gamma\cdot E'=E''$.

So $\gamma\in\mathcal G_Z$, $\gamma\cdot y_a=y_a$, $\gamma\cdot\mathcal I(y)=\mathcal I(y)$ (Lemma~\ref{zs:lem:Imor}), and $\gamma\cdot L_j(E')=L_j(E'')$ by (L1). As $\gamma$ commutes with $\boxplus$ and $\vartheta\cdot$ (Lemma~\ref{rp:lem:inner}(6)), Lemma~\ref{zs:lem:Imor} gives
\[
 \gamma\cdot\mathcal I\bigl((\alpha\cdot L_j(E')\boxplus y_a)_a\bigr)=\mathcal I\bigl((\alpha\cdot x\boxplus y_a)_a\bigr),\qquad \gamma\cdot\bigl((k\alpha)\cdot L_j(E')\boxplus\mathcal I(y)\bigr)=(k\alpha)\cdot x\boxplus\mathcal I(y),
\]
with $x=L_j(E'')$. Hence it suffices to prove
\begin{equation}\label{z2:eq:const}
 \mathcal I\bigl((\alpha\cdot x\boxplus y_a)_a\bigr)=(k\alpha)\cdot x\boxplus\mathcal I(y).
\end{equation}

\emph{An opposite pair.} Put $C=C_j(E'')$, $\eta=\eta_{\{f\}}$, $\theta=\theta_{\{f\}}$ and $x'=C\boxplus\theta$. By \eqref{sa:eq:complement} (proof of Lemma~\ref{sa:lem:ladder}(1), with Proposition~\ref{ex:inp:dcone} from Propositions~\ref{jt:inp:jet} and~\ref{dc:inp:rep}), $x\boxplus C=\mathfrak p(E'')=\eta$.

The points $x$ (by (L1) and \eqref{sa:eq:homog}) and $C$ (Lemma~\ref{ex:lem:digit}(3)) are centred and measurable with respect to $E''$, hence supported on $\{f\}$, and so is $\theta$ (Lemma~\ref{ex:lem:fpair}(1)).

The space $(\mathfrak W'_P,F'_P)$ is dense (IP1); by Lemma~\ref{ex:inp:box}, $x$ and $C$ are split by $(\eta,\theta)$, and $\eta\boxplus\theta=0$ (Lemma~\ref{ex:lem:fpair}(1)). Lemma~\ref{gm:lem:assoc} for the opposite pair $(\theta,\eta)$ and $(u,P)=(x,C)$ gives
\[
 x\boxplus x'=x\boxplus(C\boxplus\theta)=(x\boxplus C)\boxplus\theta=\eta\boxplus\theta=0 ;
\]
so $x,x'$ are opposite.

\emph{Splitting.} Let $y\in\mathcal C_Z$; $y$ is supported on $I_Z$ (step \emph{Supports} of the proof of Proposition~\ref{id:prop:pc3}), and $I_Z\cap\{f\}=\varnothing$. By Corollary~\ref{id:cor:orth} for the centred points $x,C,\theta$ supported on $\{f\}$, $\langle y,x\rangle=\langle y,C\rangle=\langle y,\theta\rangle=0$, and by Lemma~\ref{rp:lem:inner}(3)
\[
 \langle y,x\rangle+\langle y,x'\rangle\ge0+\langle y,C\rangle+\langle y,\theta\rangle=0 .
\]
By Lemma~\ref{gm:lem:split}(2), $y$ is split by $(x,x')$. Put $n=\alpha\cdot x$, $n'=\alpha\cdot x'$. Then $n\boxplus n'=\alpha\cdot(x\boxplus x')=0$ (Lemma~\ref{ex:lem:basic}(1)), and $\langle y,n\rangle+\langle y,n'\rangle=\alpha(\langle y,x\rangle+\langle y,x'\rangle)=0$ (Lemma~\ref{rp:lem:inner}(1)); so every $y_a$ is split by the opposite pair $(n,n')$.

\emph{Translation.} Lemma~\ref{pl:lem:transl} for $N=\{\bar c_a\}$, the pair $(n,n')$, $z_{\bar c_a}=y_a$ and $q_{\bar c_a}=1$, with $1\cdot n=n$ and Lemma~\ref{rp:lem:inner}(2), gives
\[
 \mathcal I\bigl((\alpha\cdot x\boxplus y_a)_a\bigr)=\mathcal I\bigl((y_a\boxplus1\cdot n)_a\bigr)=\mathcal I(y)\boxplus k\cdot(\alpha\cdot x)=(k\alpha)\cdot x\boxplus\mathcal I(y),
\]
as $k\cdot(\alpha\cdot x)=(k\alpha)\cdot x$ (proof of Lemma~\ref{ex:lem:basic}(1)). This is \eqref{z2:eq:const}.
\end{proof}

\begin{proposition}[Interpolation along a line]\label{zs:inp:line}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $0\le j<n$, $k\ge3$, $c_1,\dots,c_k\in\Z$ pairwise distinct modulo $p$, $s\in\Z$ with $\bar s\notin\{\bar c_a\}$, $Z$ a variable depending on a finite set, $(E_1,E_2)$ jointly uniform modulo $p^n$, depending on a finite set and independent of $Z$, $y_1,\dots,y_k\in\mathcal C_Z\subseteq\mathcal P(\mathfrak W'_P)$, and $x(\sigma)=c_l\cdot G_{j+1}(E_1+\sigma E_2)\boxplus c_l\cdot G_j(E_2)$ $(\sigma\in\Z)$. Then
\[
 \mathcal I^{c}_s\bigl((x(c_a)\boxplus y_a)_a\bigr)=\mathcal I^{c}_s\bigl((x(c_a))_a\bigr)\boxplus\mathcal I^{c}_s\bigl((y_a)_a\bigr).
\]
\end{proposition}

\begin{proof}Corollary~\ref{lc:cor:line}.\end{proof}

As in \cite{AAC}, Proposition~\ref{zs:inp:line} is the additivity of the interpolation of the lines of a lift for the step datum of (L7) with respect to points of independent variables, applied to the lift $c_l\cdot L^0_{P,j+1}$ (St1). We use the following estimate, which follows from (T2), (T3) of the interval structure $T_{P,l}$.

\begin{lemma}[Interpolation along a line: distance]\label{z2:lem:line}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $0\le j<n$, $k\ge3$, $c_1,\dots,c_k,s\in\Z$ with $\bar c_1,\dots,\bar c_k,\bar s$ pairwise distinct, $(E_1,E_2)$ jointly uniform modulo $p^n$, and $x(\sigma)=c_l\cdot G_{j+1}(E_1+\sigma E_2)\boxplus c_l\cdot G_j(E_2)$ $(\sigma\in\Z)$. Then
\[
 \operatorname{dist}\Bigl(\tfrac1k\cdot\mathcal I^{c}_s\bigl((x(c_a))_a\bigr),\,x(s)\Bigr)\le\frac{c_l\sqrt h\,(2+\eta_0\sqrt2)}k\le\frac{2l}{kt} .
\]
\end{lemma}

\begin{proof}
Put $z(\sigma)=G_{j+1}(E_1+\sigma E_2)\boxplus G_j(E_2)$; by Lemma~\ref{ex:lem:basic}(1), $x(\sigma)=c_l\cdot z(\sigma)$. For a point $y$, $0\cdot y=0$ (Lemma~\ref{rp:lem:inner}(1)) and $0\boxplus y=y$ (Lemma~\ref{rp:lem:inner}(2)); so the mixed points of Definition~\ref{iv:def:comb}(2) satisfy $M_{j,1}(E)=G_{j+1}(E)$ and $M_{j,0}(E)=G_j(E)$.

By \eqref{iv:eq:cl},
\[
 e^h=b_l/c_l=(1+\frac{\eta_0}2)/(1-\frac{\eta_0}4)\le\frac32,
\]
so $\frac2ke^h\le1$, and (T3) with $\alpha=1$ applies: its points are $x_v=c_l\cdot z(c_v)=x(c_v)$, its interpolation is $I=\mathcal I^c_s((x(c_a))_a)$, and with $A=E_1+sE_2$, $B=E_2$,
\[
 \operatorname{dist}\Bigl(\tfrac1{kc_l}\cdot I,\ M_{j,1-1/k}(A)\boxplus M_{j,1/k}(B)\Bigr)\le\frac{\eta_0\sqrt{2h}}k .
\]
By (T2),
\[
 \begin{gathered}
 \operatorname{dist}(M_{j,1-1/k}(A),G_{j+1}(A))=\frac{\sqrt h}k,\\
 \operatorname{dist}(G_j(B),G_{j+1}(B))=\operatorname{dist}(M_{j,0}(B),G_{j+1}(B))=\sqrt h.
 \end{gathered}
\]
By Lemma~\ref{rp:lem:inner}(2),(5), $G_j(B)=(1-\frac1k)\cdot G_j(B)\boxplus\frac1k\cdot G_j(B)$ and
\[
 \operatorname{dist}\bigl(M_{j,1/k}(B),G_j(B)\bigr)\le\tfrac1k\operatorname{dist}\bigl(G_{j+1}(B),G_j(B)\bigr)=\frac{\sqrt h}k .
\]
By Lemma~\ref{rp:lem:inner}(5) with $t_1=t_2=1$, $\operatorname{dist}(M_{j,1-1/k}(A)\boxplus M_{j,1/k}(B),z(s))\le\frac{2\sqrt h}k$. Hence $\operatorname{dist}(\frac1{kc_l}\cdot I,z(s))\le\frac{\sqrt h(2+\eta_0\sqrt2)}k$, and multiplying by $c_l$ (($\Phi$1) of Proposition~\ref{rp:prop:points}) gives the first bound, as $c_l\cdot(\frac1{kc_l}\cdot I)=\frac1k\cdot I$.

For the second, $\eta_0=t^{-2}$ and $t\ge10^6$ (Lemma~\ref{iv:lem:consts}); $\log(1+u)\le u$ gives $h\le\frac{3\eta_0/4}{1-\eta_0/4}\le\frac45\eta_0$, so
\[
 \sqrt h(2+\eta_0\sqrt2)\le\frac{9}{10t}(2+10^{-11})\le\frac2t,\qquad c_l\le l.
\]
\end{proof}

\begin{lemma}[Interpolation of the shifted digits]\label{zs:lem:test}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $i<n$, $k\ge\max(3,l)$, $c_1,\dots,c_k\in\Z$ pairwise distinct and nonzero modulo $p$, $Z$ a variable depending on a finite set, $E$ a uniform variable with values in $(\Z/p^n\Z)^{n+1}$, depending on a finite set and independent of $Z$, and $y_1,\dots,y_k\in\mathcal C_Z$. Then
\[
 \operatorname{dist}\Bigl(\tfrac1k\cdot\mathcal I^{c}_0\bigl((F_P(E(i,c_a))\boxplus y_a)_a\bigr),\ F_P(E(i,0))\boxplus\tfrac1k\cdot\mathcal I^{c}_0\bigl((y_a)_a\bigr)\Bigr)\le\frac2t .
\]
\end{lemma}

\begin{proof}
Let $O=\{h<n:h\ne i,i+1\}=\{h_1<\dots<h_r\}$, $x_h=x_h(E(i,\sigma))=c_l\cdot G_{n-h}(E_h)$ for $h\in O$ (independent of $\sigma$), $R=x_{h_1}\boxplus(\cdots\boxplus x_{h_r})$ ($R=0$ if $O=\varnothing$), $j=n-i-1$ and $x(\sigma)$ as in Proposition~\ref{zs:inp:line} with $(E_1,E_2)=(E_i,E_{i+1})$.

As $E$ is uniform and independent of $Z$, the variables $(E_h)_{h\in O}$, $(E_i,E_{i+1})$ and $Z$ are jointly independent; $R$ is centred and measurable with respect to $(E_h)_{h\in O}$, and $x(\sigma)$ is measurable with respect to $(E_i,E_{i+1})$.

By Lemma~\ref{zs:lem:regroup} (second identity if $i+1<n$; if $i=n-1$, $x(\sigma)=x_{n-1}(E(i,\sigma))\boxplus0$, as $G_0=0$, and the first identity) and Lemma~\ref{rp:lem:inner}(2),
\[
 F_P(E(i,\sigma))=R\boxplus x(\sigma)\qquad(\sigma\in\Z).
\]
Put $w_a=x(c_a)\boxplus y_a\in\mathcal C_{(E_i,E_{i+1},Z)}$. By \eqref{zc:eq:assoc} with $c=R$, $F_P(E(i,c_a))\boxplus y_a=R\boxplus w_a$. For $1\le m\le r$ let $R_m=x_{h_m}\boxplus(\cdots\boxplus x_{h_r})$ and $Z_m=((E_h)_{h\in O,h>h_m},E_i,E_{i+1},Z)$; then $E_{h_m}$ is independent of $Z_m$, $R_{m+1}\boxplus w_a\in\mathcal C_{Z_m}$ ($R_{r+1}\boxplus w_a:=w_a$), and $R_m\boxplus w_a=x_{h_m}\boxplus(R_{m+1}\boxplus w_a)$ by \eqref{zc:eq:assoc}.

Lemma~\ref{zs:inp:const} with $(j,E,Z,\alpha)=(n-h_m,E_{h_m},Z_m,c_l)$, for $m=1,\dots,r$, gives
\[
 \mathcal I^{c}_0\bigl((R\boxplus w_a)_a\bigr)=k\cdot x_{h_1}\boxplus\bigl(\cdots\boxplus\bigl(k\cdot x_{h_r}\boxplus\mathcal I^{c}_0((w_a)_a)\bigr)\cdots\bigr)=k\cdot R\boxplus\mathcal I^{c}_0\bigl((w_a)_a\bigr),
\]
the last identity by \eqref{zc:eq:assoc} ($\mathcal I^c_0((w_a)_a)\in\mathcal C_{(E_i,E_{i+1},Z)}$ by Lemma~\ref{zs:lem:Imor}) and $\vartheta\cdot(y\boxplus y')=\vartheta\cdot y\boxplus\vartheta\cdot y'$. By Proposition~\ref{zs:inp:line} ($k\ge3$, $\bar0\notin\{\bar c_a\}$), $\mathcal I^c_0((w_a)_a)=\mathcal I^c_0((x(c_a))_a)\boxplus\mathcal I^c_0((y_a)_a)$.

Multiplying by $\frac1k$ and using \eqref{zc:eq:assoc} for $F_P(E(i,0))\boxplus y'=R\boxplus(x(0)\boxplus y')$, $y'=\frac1k\cdot\mathcal I^c_0((y_a)_a)\in\mathcal C_Z$, ($\Phi$2) and ($\Phi$1) give for the distance of the assertion the bound
\[
 \operatorname{dist}\Bigl(\tfrac1k\cdot\mathcal I^{c}_0\bigl((x(c_a))_a\bigr),x(0)\Bigr)\le\frac{2l}{kt}\le\frac2t,
\]
by Lemma~\ref{z2:lem:line} with $s=0$ ($k\ge3$, $\bar0\notin\{\bar c_a\}$) and $k\ge l$.
\end{proof}

\begin{lemma}[Moving a cyclic action]\label{zs:lem:move}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $\mathbf c$ a system of digit boxes for the sizes $q_i$ of \eqref{zc:eq:consts}, $I$ a finite set of factors with $f_i\in I$ $(i\le n)$, $\delta\ge0$, $u\in\mathcal C_{\Omega_I}$ satisfying $\mathcal S_P(\mathbf c,I,\delta)$, $i<n$, $v\in\N$ with $v\le J^{40}$, and $E$ a uniform variable with values in $(\Z/p^n\Z)^{n+1}$, depending on a finite set and independent of $\Omega_I$. Then, with $g=g_i(v)$,
\[
 \operatorname{dist}\bigl(F_P((E+[X])(i,v))\boxplus g\cdot u,\ F_P(E(i,v))\boxplus g\cdot u\bigr)\le\delta+\tfrac12 .
\]
\end{lemma}

\begin{proof}
\emph{Transport.} The element $g$ acts through $\{f_i,f_{i+1}\}\subseteq I$, so $\Omega_I\circ g^{-1}$ and $\Omega_I\circ g$ are bijective functions of $\Omega_I$; as $g$ is measure preserving, $E''=g^{-1}\cdot E(i,v)=E(i,v)\circ g$ is uniform and independent of $\Omega_I$. By $\mathcal S_P(\mathbf c,I,\delta)$,
\[
 \operatorname{dist}\bigl(F_P(E''+[X])\boxplus u,\ F_P(E'')\boxplus u\bigr)\le\delta .
\]
As $G^0_{P,m}$ is equivariant (Definition~\ref{sa:def:two}), $G^0_{P,m}(g\cdot A)=g\cdot G^0_{P,m}(A)$, and $g$ commutes with $\boxplus$ and $\vartheta\cdot$ (Lemma~\ref{rp:lem:inner}(6)); so $g\cdot F_P(A)=F_P(g\cdot A)$. By Definition~\ref{zc:def:boxes}, $g\cdot X_i=X_i+v[X_{i+1}]$ and $g\cdot X_h=X_h$ $(h\ne i)$. Applying the isometry $g$, with $A'=E(i,v)+[g\cdot X]$ (the $n$ entries $E(i,v)_h+[g\cdot X_h]$),
\[
 \operatorname{dist}\bigl(F_P(A')\boxplus g\cdot u,\ F_P(E(i,v))\boxplus g\cdot u\bigr)\le\delta .
\]
\emph{One entry.} Let $A=(E+[X])(i,v)$. Then $A_h=A'_h$ for $h\ne i$, and $A_i=E_i+vE_{i+1}+[X_i]+v[X_{i+1}]$, $A'_i=E_i+vE_{i+1}+[X_i+v[X_{i+1}]]$ agree off the event $B=\{[X_i]+v[X_{i+1}]\ge q_i\}$. As $X_i$ is uniform modulo $q_i$ and independent of $X_{i+1}$, and $v[X_{i+1}]<vq_{i+1}$, $\Pr(B)\le vq_{i+1}/q_i\le J^{40-45}=J^{-5}$ (Lemma~\ref{zc:lem:num}(1)). $A$ and $A'$ are uniform on $(\Z/p^n\Z)^n$ (Lemma~\ref{ex:lem:prob}(2), applied conditionally on $\Omega_I$; $g$ is measure preserving).

By Lemma~\ref{zs:lem:regroup}, $F_P(A)=x_i(A)\boxplus R_i(A)$, $F_P(A')=x_i(A')\boxplus R_i(A)$, so by ($\Phi$2) and ($\Phi$1)
\[
 \operatorname{dist}\bigl(F_P(A)\boxplus y,F_P(A')\boxplus y\bigr)\le\operatorname{dist}\bigl(x_i(A),x_i(A')\bigr)=\operatorname{dist}\bigl(c_l\cdot G^0_{P,m}(A_i^{[m]}),\,c_l\cdot G^0_{P,m}(A_i'^{[m]})\bigr),
\]
$m=n-i$,
for every point $y$. The assignment $c_l\cdot G^0_{P,m}$ is equivariant with $c_l\cdot G^0_{P,m}\preceq c_l\cdot\mathfrak p$ (Lemma~\ref{sa:lem:ladder}(2)). Lemma~\ref{zc:lem:mod} with $\varrho=c_l\le l$, $\tau=J^{-5}$, $H_2(\tau)\le\tau(1+5\log J)$ and $m\log p\le n\log p\le t^2\le J$ (Lemma~\ref{sa:lem:adm}(1)) gives, as in Step~1 of the proof of Lemma~\ref{zc:lem:lower},
\[
 \operatorname{dist}\bigl(x_i(A),x_i(A')\bigr)\le4l\sqrt{J^{-5}(1+5\log J)+J^{-4}}\le8lJ^{-2}\le\tfrac12 .
\]
With $y=g\cdot u$ and the triangle inequality the assertion follows.
\end{proof}

\begin{lemma}[Preservation of the shift estimate]\label{zs:lem:pres}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $\mathbf c$ a system of digit boxes for the sizes $q_i$ of \eqref{zc:eq:consts}, $I$ a finite set of factors with $f_i\in I$ $(i\le n)$, $\delta\ge0$, $u\in\mathcal C_{\Omega_I}$ satisfying $\mathcal S_P(\mathbf c,I,\delta)$, $i<n$, $k\ge\max(3,l)$ and $v_1,\dots,v_k\in\N$ with $v_a\le J^{40}$, pairwise distinct and nonzero modulo $p$. Then
\[
 b'=\tfrac1k\cdot\mathcal I^{v}_0\bigl((g_i(v_a)\cdot u)_a\bigr)\in\mathcal C_{\Omega_I}\quad\text{satisfies}\quad\mathcal S_P(\mathbf c,I,\delta+2).
\]
\end{lemma}

\begin{proof}
As $g_i(v_a)$ acts through $\{f_i,f_{i+1}\}\subseteq I$, $g_i(v_a)\cdot\Omega_I$ and $\Omega_I$ are functions of each other, so $g_i(v_a)\cdot u\in\mathcal C_{g_i(v_a)\cdot\Omega_I}=\mathcal C_{\Omega_I}$ by \eqref{zc:eq:Peqv}; by Lemma~\ref{zs:lem:Imor} and as $\mathcal C_{\Omega_I}$ is a cone, $b'\in\mathcal C_{\Omega_I}$.

Let $E'=(E'_h)_{h<n}$ be uniform, depending on a finite set and independent of $\Omega_I$. By Lemma~\ref{ex:lem:prob}(1) there is $E_n\in\mathfrak E_P$ independent of $(E',\Omega_I)$; then $E=(E'_0,\dots,E'_{n-1},E_n)$ is uniform on $(\Z/p^n\Z)^{n+1}$ and independent of $\Omega_I$, and so is $E+[X]$ (Lemma~\ref{ex:lem:prob}(2), applied conditionally on $\Omega_I$, of which the $X_h$ are functions).

Moreover
\[
 E(i,0)=E',\qquad (E+[X])(i,0)=E'+[X].
\]
Put $y_a=g_i(v_a)\cdot u\in\mathcal C_{\Omega_I}$. Lemma~\ref{zs:lem:test} for $\tilde E\in\{E,E+[X]\}$ and $Z=\Omega_I$ gives
\[
 \operatorname{dist}\Bigl(\tfrac1k\cdot\mathcal I^{v}_0\bigl((F_P(\tilde E(i,v_a))\boxplus y_a)_a\bigr),\ F_P(\tilde E(i,0))\boxplus b'\Bigr)\le\frac2t .
\]
By Lemma~\ref{zs:lem:move} for each $a$, (I2) of Proposition~\ref{rp:prop:interp} and ($\Phi$1),
\[
 \operatorname{dist}\Bigl(\tfrac1k\cdot\mathcal I^{v}_0\bigl((F_P((E+[X])(i,v_a))\boxplus y_a)_a\bigr),\ \tfrac1k\cdot\mathcal I^{v}_0\bigl((F_P(E(i,v_a))\boxplus y_a)_a\bigr)\Bigr)\le\frac1k\sum_{a=1}^k\bigl(\delta+\tfrac12\bigr)=\delta+\tfrac12 .
\]
By the triangle inequality and $t\ge10^6$,
\[
 \operatorname{dist}(F_P(E'+[X])\boxplus b',F_P(E')\boxplus b')\le\delta+\frac12+\frac4t\le\delta+2.
\]
\end{proof}

\begin{lemma}[Cyclic estimate]\label{zs:lem:period}
Let $P\in\mathcal P_J$, $p=P$, $k,N\in\N$ with $8k\le p$ and $4p\le N$, $g:\N\to\mathcal G$ with $g(v+v')=g(v)g(v')$, $z$ a rational filtration, $C\subseteq\F_p$ with $|C|\le k$, $V\subseteq\{1,\dots,N\}$ with $\bar v\in C$ $(v\in V)$, rational filtrations $\xi_s$ $(1\le s\le N,\ s\notin V)$, points $\omega(\bar s)\in\mathfrak F_P$ $(\bar s\in\F_p\smallsetminus C)$ and $\delta\ge0$ with $\operatorname{dist}((\xi_s)_P,\omega(\bar s))\le\delta$ for $1\le s\le N$, $\bar s\notin C$. Then
\[
 \operatorname{dist}\bigl(g(p)\cdot z_P,z_P\bigr)\le3\sqrt\Psi+2\delta,\qquad \Psi=\frac1N\sum_{1\le s\le N,\ s\notin V}\operatorname{dist}\bigl(g(s)\cdot z,\xi_s\bigr)^2 .
\]
\end{lemma}

\begin{proof}
Put $a_s=\operatorname{dist}(g(s)\cdot z,\xi_s)$ for $s\notin V$. Each residue class modulo $p$ meets $\{1,\dots,N-p\}$ in at most $\frac{N-p}p+1\le\frac Np$ integers, so at most $\frac{kN}p\le\frac N8$ integers $1\le s\le N-p$ have $\bar s\in C$, and the set $S$ of $1\le s\le N-p$ with $\bar s\notin C$ has $|S|\ge N-p-\frac N8\ge\frac N2$.

For $s\in S$, $\overline{s+p}=\bar s\notin C$, so $s,s+p\notin V$; hence $\sum_{s\in S}(a_s^2+a_{s+p}^2)\le2N\Psi$, and some $s\in S$ has $a_s^2+a_{s+p}^2\le4\Psi$, hence $a_s+a_{s+p}\le\sqrt{8\Psi}\le3\sqrt\Psi$. As $\overline{s+p}=\bar s$, $\operatorname{dist}((\xi_s)_P,(\xi_{s+p})_P)\le2\delta$. Reduction is $1$-Lipschitz and $(h\cdot y)_P=h\cdot y_P$ (paragraph before Lemma~\ref{ib:lem:boxQ}); $g(s+p)=g(s)g(p)$ and $g(s)$ acts by an isometry. Hence
\[
 \operatorname{dist}\bigl(g(p)\cdot z_P,z_P\bigr)=\operatorname{dist}\bigl(g(s+p)\cdot z_P,g(s)\cdot z_P\bigr)\le a_{s+p}+2\delta+a_s\le3\sqrt\Psi+2\delta .\qedhere
\]
\end{proof}

\emph{Selection of the nodes.} The nodes are selected over the rational model, by the averaging argument of \cite[\S``Selecting interpolation points by averaging'']{abcQ} for the rational pencils of \S\ref{ic:sss:height} at integer nodes (Proposition~\ref{zs:inp:sel}); the mean, range and degree of the value at $0$ (from a reflection of the nodes, Lemma~\ref{z3:lem:refl}, and the degree at the point $1$, Lemma~\ref{z3:lem:one}) and the reduction of all values at the primes of $\mathcal P_J$ outside one exceptional set (Lemma~\ref{z3:lem:unif}) are proved here, and the three are assembled in Proposition~\ref{z3:prop:sel}.

The results of \S\ref{ic:sss:height} and Proposition~\ref{bt:prop:fibre} assume (E0) of Proposition~\ref{inp:engchar0}; (E0) holds (the paragraph after Proposition~\ref{inp:engchar0}), as in \S\ref{st:sss:step}. For $k,R,H\ge1$, distinct integers $N_1,\dots,N_k$ with $|N_v|\le H$ and rational filtrations $z_1,\dots,z_k$ of range at most $R$ with integer steps, $C^\Q(a)$ $(a\in\Z\smallsetminus\{N_v\})$ is the rational pencil through the $z_v$ at the nodes $N_v$ (\S\ref{ic:sss:height}).

\begin{remark}[Values outside the nodes]\label{z4:rem:aac}
Let $k,R\ge1$, $N_1,\dots,N_k$ distinct integers, $z_1,\dots,z_k$ rational filtrations of range at most $R$ with integer steps, $x=kR$ and $e(b)=\max(0,x-\lceil b\rceil+1)$. In \cite{AAC} the pencil through the $z_v$ at the nodes $N_v$ is given by the matrices $g_v=\bigl(\begin{smallmatrix}1&-N_v\\0&1\end{smallmatrix}\bigr)$, the inputs $z_v$ and the ranges $R$; its spaces of index $e$ are built from the space of forms $\sum_{j<e}c_j(X-N_vY)^jY^{e-1-j}$ with $c_j\in(z_v)_{\ge R-j}$ for every $v$, which is $W^\Q_e$ after $Y=1$, by saturation in all degrees, and the step at level $b$ of its value at a point $p$ is the sum over all degrees of the images under evaluation at $p$.

At a point $p=(a,1)$ with $a\in\Z\smallsetminus\{N_1,\dots,N_k\}$ the saturations do not change the value \cite{AAC}: the step at level $b$ is $\operatorname{ev}_aW^\Q_{e(b)}$, as the evaluation of $\sum_ip_iX^iY^{e-1-i}$ at $(a,1)$ is $\sum_ia^ip_i$. Hence the value at $(a,1)$ of the pencil of \cite{AAC} is $C^\Q(a)$, for every set of distinct integer nodes and every integer $a$ outside the nodes (for the nodes $0,-1,\dots,1-k$ this is Remark~\ref{ic:rem:nodes}).

Proposition~\ref{zs:inp:sel} and Lemma~\ref{z3:lem:unif} involve only such values; Lemma~\ref{z3:lem:unif} is proved from Definition~\ref{c0:L7:def:pencil} alone.
\end{remark}

\emph{Pencils over $\Q$ and their values at the nodes.} Proposition~\ref{zs:inp:sel} below is proved by the averaging argument of \cite[\S``Selecting interpolation points by averaging'']{abcQ}, from three properties of the values of a pencil at all points, the nodes included: the law does not depend on the point (Lemma~\ref{z5:lem:sat}), the energy inequality (Proposition~\ref{z5:prop:energy}) and the Lipschitz bound in one input (Lemma~\ref{z5:lem:Lip}).

The values at the nodes are defined by saturation (Definition~\ref{z5:def:sat}). The rational model $\mathcal M_\Q=(W_\Q,\mathcal D_\Q,\operatorname{rel}_\Q)$ is a filtered space over $\Q$ (Definition~\ref{c0:def:ratmodel}), and a rational filtration of range at most $r$ with integer steps is an $r$-integral point of $\mathcal M_\Q$ in the sense of \S\ref{rp:sss:interp}.

\subsection{Finite interpolation and selection of nodes}\label{nf:selectionnodes}
We interpolate over $\Q$ and choose the nodes for the projection argument. We use the notation of \S\ref{ic:sss:height}.

\begin{lemma}[Finite interpolations over $\Q$]\label{z5:lem:transfer}
\begin{enumerate}
\item The forms $P_n=W\otimes_KS_n$, the Taylor coordinates $c^v_j$, the spaces $C^r_v(z)_n$, the interpolation data $\mathfrak d=(N,z,r)$, the spaces $A_n(\mathfrak d)$ and the finite interpolations $I(\mathfrak d;s)$ of \S\ref{rp:sss:interp} are defined for a filtered space $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over any field $K$, node sets $N\subseteq K$ and $s\in\mathbb P^1(K)\smallsetminus N$, and Lemmas~\ref{rp:lem:linalg}, \ref{rp:lem:units}, \ref{rp:lem:finint}, \ref{rp:lem:nodes}(1)--(3) and~\ref{rp:lem:Lip} hold in this generality.
\item Let $k,R\ge1$, $N_1,\dots,N_k$ distinct integers, $z_1,\dots,z_k$ rational filtrations of range at most $R$ with integer steps, $N=\{N_v\}$ and $\mathfrak d=(N,(z_v)_v,R)$ over $K=\Q$. Then the rational pencil $C^\Q$ through the $z_v$ at the nodes $N_v$ (paragraph before Corollary~\ref{ic:cor:heightQ}) satisfies $C^\Q(a)=I(\mathfrak d;(a,1))$ for $a\in\Z\smallsetminus N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The proofs in \S\ref{rp:sss:interp} of these lemmas use only that $K$ is a field (complements of subspaces of $K^\iota$, and divisibility of forms by pairwise non-proportional linear forms) and the calculus of points of \S\ref{rp:sss:points}, which holds over every field; the Frobenius enters only Lemma~\ref{rp:lem:nodes}(4) and the projective interpolation, which are not used.

(2) Dehomogenization $f\mapsto f(X,1)$ maps $P_n$ bijectively onto $W_\Q^{[n+1]}$, and $f=\sum_jc^v_j(f)(X-N_vY)^jY^{n-j}$ gives $c^v_j(f)=c_j(f(X,1);N_v)$ and $f(a,1)=\operatorname{ev}_a(f(X,1))$. So $A_n(\mathfrak d)$ is mapped onto $W^\Q_{n+1}$ (paragraph before Corollary~\ref{ic:cor:heightQ}: the formulas of Definition~\ref{c0:L7:def:pencil} for arbitrary distinct integer nodes, $0\le j<n+1$), $\rho=kR=x$, and for $b\in\R$, $I(\mathfrak d;(a,1))_{\ge b}=\operatorname{ev}_aW^\Q_{x-\lceil b\rceil+1}=C^\Q(a)_{\ge b}$ if $x-\lceil b\rceil\ge0$, while both sides are $0$ otherwise ($A_n=0$ for $n<0$, $W^\Q_0=0$).
\end{proof}

From now on $K=\Q$ and $\mathcal M=\mathcal M_\Q$, with the notation of \S\ref{rp:sss:interp}; a rational number $a$ also denotes the point $(a,1)\in\mathbb P^1(\Q)$, so $l_a=X-aY$. Let $\mathfrak d=(N,z,r)$ be an interpolation datum, $\rho=|N|r$ and $A_n=A_n(\mathfrak d)$. For $e,n\in\Z$ put
\[
 (SA_n)_e=\sum_{h\in S_{e-n}}hA_n\in\mathcal D(\{0,\dots,e\}),\qquad \delta_n=\lambda(A_n)-\lambda(A_{n-1}) .
\]
The sum is that over a basis of $S_{e-n}$, and $(SA_n)_e=0$ for $e<n$. By Lemma~\ref{rp:lem:finint}(1),(2) with $S'=W$, for $t\in\mathbb P^1(\Q)\smallsetminus N$ and $e\ge n$,
\begin{equation}\label{z5:eq:SA}
 \begin{gathered}
 S_d\,(SA_n)_e\subseteq(SA_n)_{e+d},\qquad (SA_n)_e\subseteq A_e\cap(SA_{n+1})_e,\\
 \operatorname{ev}_t(SA_n)_e=\operatorname{ev}_tA_n,\qquad \lambda(\operatorname{ev}_tA_n)=\delta_n ;
 \end{gathered}
\end{equation}
the second (whose part $(SA_n)_e\subseteq(SA_{n+1})_e$ is used only for $e\ge n+1$) as $S_1A_n\subseteq A_{n+1}$, the third as $\operatorname{ev}_t(hf)=h(t)\operatorname{ev}_tf$ and $h(t)\ne0$ for $h=\ell^{e-n}$, $\ell$ a linear form with $\ell(t)\ne0$. For $n\le e'<e$, $(SA_n)_{e'+1}$ contains $l_t(SA_n)_{e'}$, which lies in $\operatorname{ev}_t^{-1}(0)$ and has normalized length $\lambda((SA_n)_{e'})$ (Lemma~\ref{rp:lem:linalg}(2)); by Lemma~\ref{rp:lem:linalg}(1) and \eqref{z5:eq:SA}, $\lambda((SA_n)_{e'+1})\ge\delta_n+\lambda((SA_n)_{e'})$, and as $(SA_n)_n=A_n$,
\begin{equation}\label{z5:eq:growth}
 \lambda\bigl((SA_n)_e\bigr)\ge\lambda(A_n)+(e-n)\,\delta_n\qquad(e\ge n).
\end{equation}
We also use: if $f\in P_e$ and $c^v_i(f)=0$ for $i<j$, then $f=l_v^jg$ with $g=\sum_{i\ge j}c^v_i(f)l_v^{i-j}m_v^{e-i}\in P_{e-j}$ and $g(v,1)=c^v_j(f)$; and if $f\in P_e$ and $f(s)=0$, then $f=l_sg$ with $g\in P_{e-1}$ (Lemma~\ref{rp:lem:linalg}(3)).

\begin{definition}[Saturated values]\label{z5:def:sat}
For $s\in\mathbb P^1(\Q)$, $n\in\Z$ and $m\in\N$ put
\[
 G^s_{n,m}=\bigl\{g\in P_m:\ l_s^mg\in(SA_n)_{2m}\bigr\},\qquad V^s_{n,m}=\operatorname{ev}_sG^s_{n,m}\in\mathcal D(\{1\}) .
\]
Let $V_n(s)=\bigvee_mV^s_{n,m}$ (the join of an increasing sequence, Lemma~\ref{c0:lem:lambda}(6); see Lemma~\ref{z5:lem:sat}), and let $\widehat I(\mathfrak d;s)$ be the family $\widehat I(\mathfrak d;s)_{\ge a}=V_{\rho-\lceil a\rceil}(s)$ $(a\in\R)$.
\end{definition}

\begin{lemma}[Saturated values]\label{z5:lem:sat}
Let
\[
 \mathfrak d=(N,z,r),\qquad s\in\mathbb P^1(\Q),\qquad n\in\Z.
\]
\begin{enumerate}
\item $V^s_{n,m}\subseteq V^s_{n,m+1}$; and if $g\in P_m$, $j\in\N$ and $l_s^jg\in(SA_n)_{m+j}$, then $g(s)\in V_n(s)$.
\item $\lambda(V_n(s))=\delta_n$.
\item If $s\notin N$, then $V_n(s)=\operatorname{ev}_sA_n$ and $\widehat I(\mathfrak d;s)=I(\mathfrak d;s)$.
\item $\widehat I(\mathfrak d;s)$ is a $\rho$-integral point, and $\operatorname{law}(\widehat I(\mathfrak d;s))=\operatorname{law}(I(\mathfrak d;t))$ for $t\in\mathbb P^1(\Q)\smallsetminus N$. In particular $\|\widehat I(\mathfrak d;s)\|=\|I(\mathfrak d;t)\|$ and the mean of $\widehat I(\mathfrak d;s)$ is $\sum_{v\in N}\bar z_v$.
\item If $z'=(z'_v)_{v\in N}$ are $r$-integral and $z_{v,\ge a}\subseteq z'_{v,\ge a}$ for all $v,a$, then $\widehat I(\mathfrak d;s)_{\ge a}\subseteq\widehat I(N,z',r;s)_{\ge a}$ for all $a$.
\item Let $w\in\Q\smallsetminus N$, $N'=N\cup\{w\}$, $z^0_v=z_v$ $(v\in N)$ and $z^0_w=0$. Then $\widehat I(N',z^0,r;s)=\widehat I(\mathfrak d;s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\ell$ be a linear form with $\ell(s)\ne0$. If $l_s^jg\in(SA_n)_{m+j}$ and $M\ge\max(m,j)$, then $g'=\ell^{M-m}g\in P_M$ and $l_s^Mg'=l_s^{M-j}\ell^{M-m}l_s^jg\in(SA_n)_{2M}$ by \eqref{z5:eq:SA}; so
\[
 g'\in G^s_{n,M},\qquad g(s)=\ell(s)^{m-M}g'(s)\in V^s_{n,M}.
\]
With $j=m$ and $M=m+1$ this is the first assertion, and it gives the second.

(2) Fix $M\ge\max(n,0)$ and distinct $t_1,t_2,\dots\in\mathbb P^1(\Q)\smallsetminus(N\cup\{s\})$. Let $H_i=\{g\in P_{M-i}:l_s^Ml_{t_1}\cdots l_{t_i}g\in(SA_n)_{2M}\}$, so $H_0=G^s_{n,M}$ and $H_{M+1}=0$. For $g\in H_i$,
\[
 l_s(t_{i+1})^M\prod_{i'\le i}l_{t_{i'}}(t_{i+1})\cdot g(t_{i+1})\in\operatorname{ev}_{t_{i+1}}A_n
\]
with a nonzero factor, and $H_i\cap\operatorname{ev}_{t_{i+1}}^{-1}(0)=l_{t_{i+1}}H_{i+1}$. By Lemma~\ref{rp:lem:linalg}(1),(2) and \eqref{z5:eq:SA}, $\lambda(H_i)\le\delta_n+\lambda(H_{i+1})$, so $\lambda(G^s_{n,M})\le(M+1)\delta_n$.

Next, $G^s_{n,m}\cap\operatorname{ev}_s^{-1}(0)\supseteq l_sG^s_{n,m-1}$, as $l_s^m(l_sg)=l_s^2\,l_s^{m-1}g\in(SA_n)_{2m}$ for $g\in G^s_{n,m-1}$; so $\lambda(V^s_{n,m})\le\lambda(G^s_{n,m})-\lambda(G^s_{n,m-1})$ $(m\ge1)$ and
\[
 \sum_{m\le M}\lambda(V^s_{n,m})\le\lambda(G^s_{n,M})\le(M+1)\delta_n.
\]

By (1), for $m_0\le M$, $(M-m_0+1)\lambda(V^s_{n,m_0})\le(M+1)\delta_n$; $M\to\infty$ gives $\lambda(V^s_{n,m_0})\le\delta_n$, hence $\lambda(V_n(s))\le\delta_n$.

Conversely let $K_i=\{g\in P_{M-i}:l_s^{M+i}g\in(SA_n)_{2M}\}$ $(0\le i\le M+1)$. Then $K_0=G^s_{n,M}$, $K_{M+1}=0$, $K_i\cap\operatorname{ev}_s^{-1}(0)=l_sK_{i+1}$, and $\operatorname{ev}_sK_i\subseteq V_n(s)$ by (1) (with $m=M-i$, $j=M+i$). Hence
\[
 \lambda(G^s_{n,M})=\sum_{i\le M}\lambda(\operatorname{ev}_sK_i)\le(M+1)\lambda(V_n(s)).
\]
Since $(SA_n)_M\subseteq G^s_{n,M}$ by \eqref{z5:eq:SA}, \eqref{z5:eq:growth} gives $\lambda(A_n)+(M-n)\delta_n\le(M+1)\lambda(V_n(s))$ for all $M\ge\max(n,0)$, hence $\lambda(V_n(s))\ge\delta_n$.

(3) $\operatorname{ev}_sA_n\subseteq V_n(s)$ by (1) with $(m,j)=(n,0)$, and both have normalized length $\delta_n$ by \eqref{z5:eq:SA} and (2); by Lemma~\ref{c0:lem:lambda}(3) they are equal.

(4) If $g\in P_m$ and $l_s^jg\in(SA_n)_{m+j}$, then for a linear form $\ell$ with $\ell(s)\ne0$, $l_s^j\ell g\in(SA_n)_{m+j+1}\subseteq(SA_{n+1})_{m+j+1}$ by \eqref{z5:eq:SA}; so $V_n(s)\subseteq V_{n+1}(s)$ by (1). Also $V_n(s)=0$ for $n<0$ ($A_n=0$) and $V_n(s)=W$ for $n\ge2\rho$, as $\delta_n=1$ there (proof of Lemma~\ref{rp:lem:finint}(4)) and $\lambda$ is strictly monotone.

Hence $\widehat I(\mathfrak d;s)$ is decreasing, constant on each interval $(b-1,b]$, $b\in\Z$, equal to $0$ for $a>\rho$ and to $W$ for $a\le-\rho$: a $\rho$-integral point. By (2), $\lambda(\widehat I(\mathfrak d;s)_{\ge a})=\delta_{\rho-\lceil a\rceil}=\lambda(I(\mathfrak d;t)_{\ge a})$, so the laws agree; the mean is $\sum_v\bar z_v$ by Lemma~\ref{rp:lem:finint}(4).

(5) $A_n(\mathfrak d)\subseteq A_n(N,z',r)$, so $(SA_n)_e$, $G^s_{n,m}$, $V^s_{n,m}$ and the joins increase.

(6) As in the proof of Lemma~\ref{rp:lem:nodes}(2), $A_n(N',z^0,r)=l_w^rA_{n-r}(\mathfrak d)$, so $(SA_n(N',z^0,r))_e=l_w^r(SA_{n-r}(\mathfrak d))_{e-r}$, and $\rho$ increases by $r$; it suffices to show $V_n(s)'=V_{n-r}(s)$, where $'$ refers to $(N',z^0,r)$.

If $s\ne w$: for $g\in G^s_{n-r,m}$,
\[
 l_s^m(l_w^rg)\in l_w^r(SA_{n-r})_{2m}=(SA_n)'_{2m+r},
\]
so $l_w(s)^rg(s)\in V_n(s)'$ by (1) with $(m+r,m)$; conversely, if $l_s^mg=l_w^rq$ with $g\in P_m$, $q\in(SA_{n-r})_{2m-r}$, then $l_w^r$ divides $g$ ($l_w,l_s$ are not proportional), $g=l_w^rg'$, $l_s^mg'=q$, and $g(s)=l_w(s)^rg'(s)\in V_{n-r}(s)$ by (1) with $(m-r,m)$.

If $s=w$: $l_w^mg\in(SA_n)'_{2m}=l_w^r(SA_{n-r})_{2m-r}$ if and only if $l_w^{m-r}g\in(SA_{n-r})_{2m-r}$ $(m\ge r)$, and (1) gives $V_n(w)'=V_{n-r}(w)$ in both directions ($m\ge r$ may be assumed by (1)).
\end{proof}

\begin{lemma}[Lipschitz bound for saturated values]\label{z5:lem:Lip}
Let $\mathfrak d=(N,z,r)$, $v\in N$, $z'=(z'_w)_{w\in N}$ $r$-integral with $z'_w=z_w$ for $w\ne v$, and $s\in\mathbb P^1(\Q)$. Then
\[
 \operatorname{dist}\bigl(\widehat I(\mathfrak d;s),\widehat I(N,z',r;s)\bigr)\le\operatorname{dist}(z_v,z'_v).
\]
\end{lemma}

\begin{proof}
Write $\widehat I=\widehat I(\mathfrak d;s)$ and $\widehat I'=\widehat I(N,z',r;s)$, $\rho$-integral by Lemma~\ref{z5:lem:sat}(4). As in the proof of Lemma~\ref{rp:lem:Lip}, it suffices to show $e_{\widehat I,\widehat I'}(k)\le e_{z_v,z'_v}(k)$ for $k\in\N$ (and the same with $z,z'$ exchanged). Fix $k$, let $m$ and $\mathfrak m=(N,z^m,r)$ be the comparison point and datum of that proof, and $\widehat I^m=\widehat I(\mathfrak m;s)$.

By Lemma~\ref{z5:lem:sat}(5), $\widehat I^m_{\ge a}\subseteq\widehat I_{\ge a}$. By that proof, $l_v^kA_n(\mathfrak m)\subseteq A_{n+k}(N,z',r)$, hence
\[
 l_v^k(SA_n(\mathfrak m))_e\subseteq(SA_{n+k}(N,z',r))_{e+k}.
\]
Let $g\in P_{m'}$ with $l_s^jg\in(SA_n(\mathfrak m))_{m'+j}$. If $s\ne v$, then $l_s^j(l_v^kg)\in(SA_{n+k}(N,z',r))_{m'+k+j}$ and $(l_v^kg)(s)=l_v(s)^kg(s)$ with $l_v(s)\ne0$; if $s=v$, then $l_s^{j+k}g\in(SA_{n+k}(N,z',r))_{m'+j+k}$.

By Lemma~\ref{z5:lem:sat}(1), in both cases $g(s)\in V_{n+k}(s)'$, so $V_n(s)^{\mathfrak m}\subseteq V_{n+k}(s)'$, i.e.\ $\widehat I^m_{\ge a}\subseteq\widehat I'_{\ge a-k}$. With the means $\sum_w\bar z_w$ of $\widehat I$ and $\bar m+\sum_{w\ne v}\bar z_w$ of $\widehat I^m$ (Lemma~\ref{z5:lem:sat}(4)), the estimate in the proof of Lemma~\ref{rp:lem:Lip} applies verbatim:
\[
 e_{\widehat I,\widehat I'}(k)\le\sum_{b=-\rho+1}^{\rho}\bigl(\lambda(\widehat I_{\ge b})-\lambda(\widehat I^m_{\ge b})\bigr)=\bar z_v-\bar m=e_{z_v,z'_v}(k).\qedhere
\]
\end{proof}

\begin{lemma}[Pairing and distance]\label{z5:lem:pair}
For points $x,y,y'$ of a filtered space over a field, $\langle x,y\rangle-\langle x,y'\rangle\le\|x\|\operatorname{dist}(y,y')$.
\end{lemma}

\begin{proof}
For $0<\tau<1$ and every point $u$, by Lemmas~\ref{rp:lem:metric}(5) and~\ref{rp:lem:inner}(1),
\[
 \operatorname{dist}(u,\tau\cdot y)^2=\|u\|^2+\tau^2\|y\|^2-2\tau\langle u,y\rangle=(1-\tau)\operatorname{dist}(u,0)^2+\tau\operatorname{dist}(u,y)^2-\tau(1-\tau)\operatorname{dist}(0,y)^2 .
\]
Lemma~\ref{bt:lem:quad}(2) for the points $(x,0,y,y')$ with $m_\tau=\tau\cdot y$ gives $\operatorname{dist}(x,y')^2+\|y\|^2-\operatorname{dist}(x,y)^2-\|y'\|^2\le2\|x\|\operatorname{dist}(y,y')$, and the left side is $2\langle x,y\rangle-2\langle x,y'\rangle$ by Lemma~\ref{rp:lem:metric}(5).
\end{proof}

\begin{proposition}[Energy inequality]\label{z5:prop:energy}
Let $\mathfrak d=(N,z,r)$ with $N\ne\varnothing$ and $t\in\mathbb P^1(\Q)\smallsetminus N$. Then
\[
 \|I(\mathfrak d;t)\|^2\le\sum_{v\in N}\bigl\langle z_v,\widehat I(\mathfrak d;v)\bigr\rangle .
\]
\end{proposition}

\begin{proof}
Write $I=I(\mathfrak d;t)$, $\widehat I_v=\widehat I(\mathfrak d;v)$ and $A_n=A_n(\mathfrak d)$.

\emph{Step 1: one index.} Let $0\le n\le2\rho-1$, $e=n+2\rho$ and $B=(SA_n)_e$; so $\lambda(B)\ge\lambda(A_n)+2\rho\,\delta_n$ by \eqref{z5:eq:growth}. Let $\operatorname{Jet}:P_e\to\bigoplus_{v\in N}W^{\{0,\dots,2r-1\}}$, $f\mapsto(c^v_j(f))_{v,j<2r}$; by the proof of Lemma~\ref{rp:lem:finint}(3) ($e+1\ge2\rho$), $\operatorname{Jet}^{-1}(0)=\pi_N^{2r}P_{e-2\rho}$. By Lemma~\ref{rp:lem:linalg}(1),
\[
 \lambda(B)=\lambda\bigl(B\cap\pi_N^{2r}P_n\bigr)+\lambda(\operatorname{Jet}B),\qquad \lambda(\operatorname{Jet}B)\le\sum_{v\in N}\lambda(\operatorname{Jet}_vB),
\]
with $\operatorname{Jet}_v$ the component at $v$, as $\operatorname{Jet}B\subseteq\bigoplus_v\operatorname{Jet}_vB$ (Lemma~\ref{c0:lem:lambda}(5)). First, $B\cap\pi_N^{2r}P_n=\pi_N^{2r}H_0$ with $H_i=\{g\in P_{n-i}:\pi_N^{2r}l_{t_1}\cdots l_{t_i}g\in B\}$ for distinct $t_1,t_2,\dots\in\mathbb P^1(\Q)\smallsetminus N$ ($\deg\pi_N^{2r}=2\rho$, so $\pi_N^{2r}l_{t_1}\cdots l_{t_i}g\in P_e$).

As in the proof of Lemma~\ref{z5:lem:sat}(2), with $\pi_N^{2r}$ and $B$ in place of $l_s^M$ and $(SA_n)_{2M}$: for $g\in H_i$,
\[
 \pi_N(t_{i+1})^{2r}\prod_{i'\le i}l_{t_{i'}}(t_{i+1})\cdot g(t_{i+1})\in\operatorname{ev}_{t_{i+1}}B=\operatorname{ev}_{t_{i+1}}A_n
\]
by \eqref{z5:eq:SA} ($t_{i+1}\notin N$, $e\ge n$), with a nonzero factor; and $g(t_{i+1})=0$ if and only if $g=l_{t_{i+1}}g'$ with $g'\in H_{i+1}$, i.e.\ $H_i\cap\operatorname{ev}_{t_{i+1}}^{-1}(0)=l_{t_{i+1}}H_{i+1}$. By Lemma~\ref{rp:lem:linalg}(1),(2), $\lambda(H_i)\le\delta_n+\lambda(H_{i+1})$, and $H_{n+1}\subseteq P_{-1}=0$, so
\[
 \lambda(B\cap\pi_N^{2r}P_n)=\lambda(H_0)\le(n+1)\delta_n.
\]

Next, fix $v$ and let $F^j\subseteq\operatorname{Jet}_vB$ be the subspace of jets with vanishing coordinates $c_i$, $i<j$ $(0\le j\le2r$, $F^{2r}=0)$. By Lemma~\ref{rp:lem:linalg}(1) for the coordinate $c_j$ on $F^j$, $\lambda(\operatorname{Jet}_vB)=\sum_{j<2r}\lambda(c_jF^j)$.

An element of $F^j$ is $\operatorname{Jet}_vf$ with $f\in B$ and $c^v_i(f)=0$ $(i<j)$; so $f=l_v^jg$, $g\in P_{e-j}$, $c^v_j(f)=g(v,1)$, and $l_v^jg\in(SA_n)_{(e-j)+j}$, whence $c^v_j(f)\in V_n(v)$ by Lemma~\ref{z5:lem:sat}(1); also $c^v_j(f)\in z_{v,\ge r-j}$, as $B\subseteq A_e$. So $c_jF^j\subseteq z_{v,\ge r-j}\wedge V_n(v)$. With \eqref{rp:eq:Phiint} and $\lambda(V_n(v))=\delta_n$ (Lemma~\ref{z5:lem:sat}(2)),
\[
 \lambda(A_n)+2\rho\,\delta_n\le(n+1)\delta_n+\sum_{v\in N}\sum_{b=-r+1}^r\lambda\bigl(z_{v,\ge b}\wedge V_n(v)\bigr)=(n+1)\delta_n+\sum_{v\in N}\bigl(\Upsilon_{z_v}(V_n(v))+r\delta_n\bigr),
\]
that is,
\begin{equation}\label{z5:eq:onestep}
 \lambda(A_n)-(n+1-\rho)\,\delta_n\le\sum_{v\in N}\Upsilon_{z_v}\bigl(V_n(v)\bigr)\qquad(0\le n\le2\rho-1).
\end{equation}

\emph{Step 2: the left side.} $I$ is $\rho$-integral with $I_{\ge b}=\operatorname{ev}_tA_{\rho-b}$ $(b\in\Z)$, and $\lambda(I_{\ge b})=\delta_{\rho-b}$. For $b\in\Z\cap(-\rho,\rho]$ and $n=\rho-b$, by \eqref{rp:eq:Phiint}, $I_{\ge b'}\wedge I_{\ge b}=I_{\ge\max(b,b')}$ and Lemma~\ref{rp:lem:finint}(2),
\[
 \Upsilon_I(I_{\ge b})=\sum_{b'=-\rho+1}^{\rho}\delta_{\rho-\max(b,b')}-\rho\delta_n=(b+\rho)\delta_n+\sum_{j=0}^{n-1}\delta_j-\rho\delta_n=\lambda(A_n)-(n+1-\rho)\delta_n .
\]
So \eqref{z5:eq:onestep} reads $\Upsilon_I(I_{\ge b})\le\sum_v\Upsilon_{z_v}(\widehat I_{v,\ge b})$. For $b>\rho$ both arguments are $0$, and for $b\le-\rho$ both are $W$, where $\Upsilon_I(W)=\bar I=\sum_v\bar z_v=\sum_v\Upsilon_{z_v}(W)$ (Lemma~\ref{rp:lem:finint}(4)); all steps are constant on the intervals $(b-1,b]$. Hence $\Upsilon_I(I_{\ge a})\le\sum_v\Upsilon_{z_v}(\widehat I_{v,\ge a})$ for all $a\in\R$.

\emph{Step 3: integration.} By Lemma~\ref{rp:lem:superadd}(2) (for $\langle I,I\rangle=\|I\|^2$ and for $\langle z_v,\widehat I_v\rangle$) and $\Upsilon_I(W)=\sum_v\Upsilon_{z_v}(W)$,
\[
 \|I\|^2=\int_\R\bigl(\Upsilon_I(I_{\ge a})-[a\le0]\Upsilon_I(W)\bigr)\,da\le\sum_{v\in N}\int_\R\bigl(\Upsilon_{z_v}(\widehat I_{v,\ge a})-[a\le0]\Upsilon_{z_v}(W)\bigr)\,da=\sum_{v\in N}\langle z_v,\widehat I_v\rangle .\qedhere
\]
\end{proof}

\begin{proposition}[Averaging over all points]\label{z5:prop:avg}
Let $K,m',R\ge1$ be integers, $M=Km'$, $w$ a rational filtration with integer steps and range at most $R$, $g:\N\to\mathcal G$ with $g(v+v')=g(v)g(v')$, $z_s=g(s)\cdot w$ and $r_w=\|w\|$. For $\sigma\in\{1,\dots,m'\}^K$ let $v_a(\sigma)=(a-1)m'+\sigma_a$ $(1\le a\le K)$, $\mathfrak d_\sigma=(\{v_a(\sigma)\}_a,(z_{v_a(\sigma)})_a,R)$ and $C_\sigma(s)=\widehat I(\mathfrak d_\sigma;s)$ $(s\in\Z)$. There is $\sigma$ with
\[
 \frac1M\sum_{s=1}^M\operatorname{dist}\Bigl(z_s,\tfrac1K\cdot C_\sigma(s)\Bigr)^2\le r_w^2-\Bigl\|\tfrac1K\cdot C_\sigma(0)\Bigr\|^2+\frac{4r_w^2}K .
\]
\end{proposition}

\begin{proof}
The $z_s$ are rational filtrations with integer steps, range at most $R$ and the law of $w$ (paragraph before Lemma~\ref{ib:lem:boxQ}); so $\|z_s\|=r_w$, and $\mathfrak d_\sigma$ is an interpolation datum with $K$ distinct nodes in $[1,M]$, one in each block $((a-1)m',am']$. By Lemma~\ref{z5:lem:sat}(4), $G_\sigma:=\|C_\sigma(s)\|^2$ does not depend on $s\in\Z$. Put
\[
 f_a(\sigma)=\bigl\langle z_{v_a(\sigma)},C_\sigma(v_a(\sigma))\bigr\rangle,\qquad q(\sigma,a,i)=\bigl\langle z_p,C_\sigma(p)\bigr\rangle\quad(p=(a-1)m'+i,\ 1\le i\le m'),
\]
and let $\sigma^{a,i}$ be $\sigma$ with $\sigma_a$ replaced by $i$. By Proposition~\ref{z5:prop:energy} (with $t=0\notin\{v_a(\sigma)\}$),
\begin{equation}\label{z5:eq:energy}
 G_\sigma\le\sum_{a=1}^Kf_a(\sigma).
\end{equation}
\emph{Moving one node.} We show $f_a(\sigma^{a,i})-q(\sigma,a,i)\le2r_w^2$. If $i=\sigma_a$, the left side is $0$. Otherwise let $p=(a-1)m'+i$, $v=v_a(\sigma)$, $O=\{v_{a'}(\sigma):a'\ne a\}$ and $N''=O\cup\{v,p\}$, and let $\mathfrak d_1,\mathfrak d_2,\mathfrak d_3$ be the data on $N''$ with range $R$, inputs $z_u$ at $u\in O$, and inputs $(0,z_p)$, $(z_v,0)$, $(0,0)$ at $(v,p)$.

By Lemma~\ref{z5:lem:sat}(6), $C_{\sigma^{a,i}}(p)=\widehat I(\mathfrak d_1;p)$ and $C_\sigma(p)=\widehat I(\mathfrak d_2;p)$; by Lemma~\ref{z5:lem:Lip} twice, through $\mathfrak d_3$,
\[
 \operatorname{dist}\bigl(C_{\sigma^{a,i}}(p),C_\sigma(p)\bigr)\le\operatorname{dist}(z_p,0)+\operatorname{dist}(0,z_v)=2r_w .
\]
As $v_a(\sigma^{a,i})=p$ and $\|z_p\|=r_w$, Lemma~\ref{z5:lem:pair} gives $f_a(\sigma^{a,i})-q(\sigma,a,i)\le2r_w^2$.

\emph{Averaging.} Let $\mathbb E_\sigma$, $\mathbb E_i$ be the means over $\sigma\in\{1,\dots,m'\}^K$ and $i\in\{1,\dots,m'\}$. For fixed $a$, each $\tau$ equals $\sigma^{a,i}$ for exactly $m'$ pairs $(\sigma,i)$ ($i=\tau_a$, $\sigma_a$ arbitrary); so $\mathbb E_\sigma\mathbb E_if_a(\sigma^{a,i})=\mathbb E_\sigma f_a(\sigma)$.

Each $1\le p\le M$ is $(a-1)m'+i$ for exactly one $(a,i)$; so $\sum_a\mathbb E_iq(\sigma,a,i)=\frac1{m'}\sum_{p=1}^M\langle z_p,C_\sigma(p)\rangle$. By \eqref{z5:eq:energy} and the move bound,
\[
 \mathbb E_\sigma G_\sigma\le\mathbb E_\sigma\sum_a\mathbb E_if_a(\sigma^{a,i})\le\mathbb E_\sigma\sum_a\mathbb E_i\bigl(q(\sigma,a,i)+2r_w^2\bigr)=\mathbb E_\sigma\frac1{m'}\sum_{p=1}^M\langle z_p,C_\sigma(p)\rangle+2Kr_w^2 .
\]
Fix $\sigma$ with $\frac1{m'}\sum_p\langle z_p,C_\sigma(p)\rangle\ge G_\sigma-2Kr_w^2$. By Lemmas~\ref{rp:lem:metric}(5) and~\ref{rp:lem:inner}(1), $\operatorname{dist}(z_p,\frac1K\cdot C_\sigma(p))^2=r_w^2+K^{-2}G_\sigma-\frac2K\langle z_p,C_\sigma(p)\rangle$; with $m'/M=1/K$,
\[
 \frac1M\sum_{p=1}^M\operatorname{dist}\Bigl(z_p,\tfrac1K\cdot C_\sigma(p)\Bigr)^2\le r_w^2+\frac{G_\sigma}{K^2}-\frac2{K^2}\bigl(G_\sigma-2Kr_w^2\bigr)=r_w^2-\Bigl\|\tfrac1K\cdot C_\sigma(0)\Bigr\|^2+\frac{4r_w^2}K .\qedhere
\]
\end{proof}

\begin{proposition}[Averaging over the nodes]\label{zs:inp:sel}
Let $K,m',R\ge1$ be integers, $N=Km'$, $w$ a rational filtration with integer steps and range at most $R$, and $g:\N\to\mathcal G$ with $g(v+v')=g(v)g(v')$. There are integers $1\le v_1<\dots<v_K\le N$ such that, for the rational pencil $C^\Q$ through the $g(v_a)\cdot w$ at the nodes $v_a$ $(1\le a\le K)$ and $y_s=\frac1K\cdot C^\Q(s)$ $(s\in\Z\smallsetminus\{v_1,\dots,v_K\})$,
\[
 \frac1N\sum_{1\le s\le N,\ s\notin\{v_1,\dots,v_K\}}\operatorname{dist}\bigl(g(s)\cdot w,y_s\bigr)^2\le\|w\|^2-\|y_0\|^2+\frac{4\|w\|^2}K .
\]
\end{proposition}

\begin{proof}
Take $\sigma$ as in Proposition~\ref{z5:prop:avg} and $v_a=v_a(\sigma)$, so $v_1<\dots<v_K$. For $s\in\Z\smallsetminus\{v_a\}$, $C_\sigma(s)=I(\mathfrak d_\sigma;s)=C^\Q(s)$ by Lemmas~\ref{z5:lem:sat}(3) and~\ref{z5:lem:transfer}(2); in particular $\frac1K\cdot C_\sigma(0)=y_0$. Omitting the $K$ nonnegative summands at $s\in\{v_a\}$ from the sum of Proposition~\ref{z5:prop:avg} gives the assertion.
\end{proof}

The proof uses, of the rational model, only that $\mathcal M_\Q$ is a filtered space over $\Q$ and that $\mathcal G$ preserves the law of rational filtrations.

\begin{lemma}[Reflection of nodes]\label{z3:lem:refl}
Let $k,R,H\ge1$, $N_1,\dots,N_k$ distinct integers with $|N_v|\le H$, $z_1,\dots,z_k\in\mathfrak F^{\rm st}$ $R$-bounded with integer steps, $c\in\Z$, $C$ the pencil through the $z_v$ at the nodes $N_v$ and $C'$ the pencil through the $z_v$ at the nodes $c-N_v$ (paragraph ``Pencils with a node at $0$'' of \S\ref{ic:sss:height}, with $H+|c|$ in place of $H$; the spaces $W_e$ and the values $C(a)$ do not depend on $H$). Then $C'(c-a)=C(a)$ for $a\in\OO_F\smallsetminus\{N_1,\dots,N_k\}$.
\end{lemma}

\begin{proof}
Let $T$ be the matrix of $P(X)\mapsto P(c-X)$ on $W_F^{[e]}$; it has integer entries and $T^2=1$. From $P=\sum_jc_j(P;N_v)(X-N_v)^j$,
\[
 TP=\sum_jc_j(P;N_v)\bigl((c-N_v)-X\bigr)^j=\sum_j(-1)^jc_j(P;N_v)\bigl(X-(c-N_v)\bigr)^j,
\]
i.e.\ $c_j(TP;c-N_v)=(-1)^jc_j(P;N_v)$.
As the steps of $z_v$ are $F$-subspaces (Lemma~\ref{c0:lem:nfmodel}(1)), $TP\in W'_e\iff P\in W_e$ for the spaces $W'_e$ of $C'$, i.e.\ $W'_e=TW_e$. As $\operatorname{ev}_{c-a}T=\operatorname{ev}_a$,
\[
 C'(c-a)_{\ge x}=\operatorname{ev}_{c-a}TW_{e(x)}=\operatorname{ev}_aW_{e(x)}=C(a)_{\ge x}.
\]
\end{proof}

\begin{lemma}[Degree of the value at $1$]\label{z3:lem:one}
Assume (E0) of Proposition~\ref{inp:engchar0}. In the situation of Lemma~\ref{ic:lem:height} with $u=1$, $h=C(1)$ and $x=kR$,
\[
 \deg h\le\sum_{v=1}^k\deg z_v+9x^2\log(2H)+39x^2\log(2x).
\]
\end{lemma}

\begin{proof}
Steps~1--3 of the proof of Lemma~\ref{ic:lem:height} hold for $u=1$. As $\log u=0$, \eqref{ic:eq:sum} reads $\deg h\le-\deg_FW_{2x}-\sum_{j<2x}\delta_F(\operatorname{ev}_1,W_{j+1})+C_1$. Here $u_v=1-N_v\in[1,1+H]$, so $0\le\mathrm{ln}_v\le\log u_v\le\log(2H)$; with $(R-\operatorname m(z_v))(x+\operatorname m(h))\ge0$, $\|\bar z_v\|\le R$ and $\|\bar h\|\le x$ \eqref{ic:eq:moments}, Step~3 gives
\[
 -\sum_{j<2x}\delta_F(\operatorname{ev}_1,W_{j+1})\le\sum_{v=1}^k\mathrm{ln}_v\|\bar z_v\|\|\bar h\|\le kR\,x\log(2H)=x^2\log(2H).
\]
With \eqref{ic:eq:W2x}, $\deg h\le\sum_v\deg z_v+9x^2\log(2H)+14x\log2+2x\log(2x+2)+C_1$, and the last three terms are at most $39x^2\log(2x)$ (paragraph ``Constants'' of the proof of Lemma~\ref{ic:lem:height}).
\end{proof}

\begin{lemma}[Uniform reduction of the values]\label{z3:lem:unif}
Assume (E0) of Proposition~\ref{inp:engchar0}. Let $J\ge361^2$, $\mathcal P_J$ as in Lemma~\ref{lem:bertrand}, $k\ge2$ and $R,H\ge1$ integers, $N_1,\dots,N_k$ distinct nonzero integers with $|N_v|\le H$, $z_1,\dots,z_k$ rational filtrations of range at most $R$ with integer steps, $C^\Q$ the rational pencil through the $z_v$ at the nodes $N_v$, $x=kR$, $\varepsilon>0$ and
\[
 X_0=\sum_{v=1}^k\deg_\Q z_v+37x^2\log(2Hx)+18x(1+\log d)^2 .
\]
There is a set $B\subseteq\mathcal P_J$ with
\[
 |B|\le\frac{8x^2X_0\,\varepsilon^{-2}+2\delta_F}{10\log J}
\]
such that for every $P\in\mathcal P_J\smallsetminus B$ for which the images $\bar N_v\in\F_P$ are pairwise distinct and nonzero, and every $s\in\Z$ with $\bar s\notin\{\bar N_1,\dots,\bar N_k\}$,
\[
 \operatorname{dist}\Bigl(C^\Q(s)_P,\ \mathcal I\bigl(\bar N,((z_v)_P)_v;\bar s\bigr)\Bigr)\le\varepsilon ,
\]
with $\mathcal I$ the projective interpolation of Definition~\ref{rp:def:interp} in $\mathfrak F_P$, $(z_v)_P$ at the node $\bar N_v$.
\end{lemma}

\begin{proof}
Let $C$ be the pencil through the $z_v^F$ at the nodes $N_v$ (Definition~\ref{c0:L7:def:pencil}; notation of Lemma~\ref{iv:lem:ext}(4)), $W_e$ its spaces, and $f_0$, $g_0$ as in Proposition~\ref{bt:prop:fibre} for $s=0\notin\{N_v\}$; as $h_\infty(0)=0$, $X_s=X_0$ there.

The first part of the proof of Corollary~\ref{ic:cor:heightQ} does not use the signs of the nodes and of the point; so $\sum_v\deg z_v^F=\sum_v\deg_\Q z_v$, and for $a\in\Z\smallsetminus\{N_v\}$, every prime $P$ and every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$, $C(a)=C^\Q(a)^F$ and the reductions at $(P,\tau)$ are $(z_v^F)_P=(z_v)_P$ and $C(a)_P=C^\Q(a)_P$.

Step~1 of the proof of Lemma~\ref{ic:lem:heightred}, for the integer point $0$ in place of $Q$, gives $f_0(P,\tau)\le g_0(P)$.

\emph{Step 1: the exceptional set.} Let $B_1=\{P\in\mathcal P_J:g_0(P)>\varepsilon^2/(8x^2)\}$, $B_3=\{P\in\mathcal P_J:s_P=\varnothing\}$ and $B=B_1\cup B_3$. By Proposition~\ref{bt:prop:fibre}(2) and $\log P\ge10\log J$ $(P\in\mathcal P_J)$, $|B_1|\,\varepsilon^2(8x^2)^{-1}10\log J\le X_0$; $|B_3|\le2\delta_F/(10\log J)$ as in Step~2 of the proof of Lemma~\ref{ic:lem:heightred}.

\emph{Step 2: notation at $P$.} Let $P\in\mathcal P_J\smallsetminus B$ with $\bar N_v$ pairwise distinct and nonzero, and $\tau\in s_P$. Put $u_v=(z_v)_P$, $\mathfrak d=(\bar N,u,R)$, $\bar A_n=A_n(\mathfrak d)$ ($\bar A_{-1}=0$), and $I(\bar s)=I(\mathfrak d;\bar s)$ for $\bar s\in\F_P\smallsetminus\bar N$; we identify $W_F^{[e]}$ with $P_{e-1}$ over $\overline\F_P$ as in the proof of Proposition~\ref{bt:prop:fibre}(3).

For $s\in\Z$ with $\bar s\notin\bar N$, $\tau(s)-N_v=s-N_v\in\W^\times$. The proof of Proposition~\ref{bt:prop:fibre}(3) uses $P>2H$ and $\tau(s)-N_v\in\W^\times$ only to see that $\bar N$ is a node set of $k$ elements and $\bar s\notin\bar N$; so, as there, $u_v$ is $R$-integral, $C(s)_P$ and $I(\bar s)$ are $x$-integral, $\mathcal I(\bar N,u;\bar s)=I(\bar s)$, and, by Steps~1--3 there,
\begin{equation}\label{z3:eq:fib}
\begin{gathered}
 Y_e:=\operatorname{red}_\tau(W_e)\subseteq\bar A_{e-1},\qquad \operatorname{red}_\tau(\operatorname{ev}_sW_e)\supseteq\operatorname{ev}_{\bar s}Y_e,\qquad \overline{C(s)_P}=\overline{I(\bar s)},\\
 \sum_{b=1-x}^x\operatorname{rel}\bigl((C(0)_P)_{\ge b},I(\bar0)_{\ge b}\bigr)\le f_0(P,\tau)
\end{gathered}
\end{equation}
for $1\le e\le2x$ and $s\in\Z$ with $\bar s\notin\bar N$; here $\bar0\notin\bar N$. Put $c_0=0$ and $c_e=\overline\lambda_P(\bar A_{e-1})-\lambda_F(W_e)$ $(e\ge1)$. By the proof of Corollary~\ref{ic:cor:heightQ}, $W_e=(W^\Q_e)^{(d)}$; by Step~1 of the proof of Lemma~\ref{ic:lem:heightred}, $Y_e=\operatorname{red}_P(W^\Q_e)$, and $(W^\Q_e)^{(d)}=c_{[e]}(W^\Q_e)^{\oplus d}$ for a permutation matrix $c_{[e]}$.

By (RQ) of Proposition~\ref{c0:prop:model}, Lemma~\ref{c0:lem:lambda}(4),(5) and Definition~\ref{c0:def:nfmodel}(1),\[\overline\lambda_P(Y_e)=\lambda_\Q(W^\Q_e)=d^{-1}\lambda_\Q\bigl((W^\Q_e)^{(d)}\bigr)=\lambda_F(W_e),\] so $c_e=\operatorname{rel}(\bar A_{e-1},Y_e)\ge0$.

\emph{Step 3: one step at every point.} Let $s\in\Z$ with $\bar s\notin\bar N$, $1\le e\le2x$ and $b=x+1-e$. Then $(C(s)_P)_{\ge b}=\operatorname{red}_\tau(\operatorname{ev}_sW_e)$ (Lemma~\ref{c0:L7:lem:pencil}(2) and (M2)) and $I(\bar s)_{\ge b}=\operatorname{ev}_{\bar s}\bar A_{e-1}\supseteq\operatorname{ev}_{\bar s}Y_e$ (Definition~\ref{rp:def:interp} with $\rho=x$). By Lemma~\ref{rp:lem:finint}(1) and the left inverse of $l_{\bar s}$ (Lemma~\ref{rp:lem:linalg}(2)),
\[
 Y_e\cap\operatorname{ev}_{\bar s}^{-1}(0)\subseteq\bar A_{e-1}\cap\operatorname{ev}_{\bar s}^{-1}(0)=l_{\bar s}\bar A_{e-2},\qquad \overline\lambda_P\bigl(Y_e\cap\operatorname{ev}_{\bar s}^{-1}(0)\bigr)\le\overline\lambda_P(\bar A_{e-2}).
\]
By Lemma~\ref{rp:lem:linalg}(1), by Lemma~\ref{c0:lem:reddim} and by Lemma~\ref{bt:lem:division}(2),
\[
 \overline\lambda_P(\operatorname{ev}_{\bar s}Y_e)\ge\lambda_F(W_e)-\overline\lambda_P(\bar A_{e-2}),\qquad \overline\lambda_P\bigl(\operatorname{red}_\tau(\operatorname{ev}_sW_e)\bigr)=\lambda_F(\operatorname{ev}_sW_e)=\lambda_F(W_e)-\lambda_F(W_{e-1}).
\] As $\operatorname{rel}$ decreases in the second argument and by \eqref{z3:eq:fib} and Lemma~\ref{c0:lem:lambda}(1),
\begin{equation}\label{z3:eq:step}
 \operatorname{rel}\bigl((C(s)_P)_{\ge b},I(\bar s)_{\ge b}\bigr)\le\overline\lambda_P\bigl(\operatorname{red}_\tau(\operatorname{ev}_sW_e)\bigr)-\overline\lambda_P(\operatorname{ev}_{\bar s}Y_e)\le\overline\lambda_P(\bar A_{e-2})-\lambda_F(W_{e-1})=c_{e-1}.
\end{equation}

\emph{Step 4: $c_e\le f_0(P,\tau)$.} Let $1\le e<2x$, and write $C_0=C(0)_P$, $I_0=I(\bar0)$. By Lemma~\ref{rp:lem:finint}(2) with $S'=W$, Lemma~\ref{bt:lem:division}(2), Lemma~\ref{c0:lem:reddim} and Step~3,
\[
 \overline\lambda_P(\bar A_{e-1})=\sum_{j=1}^e\overline\lambda_P\bigl((I_0)_{\ge x+1-j}\bigr),\qquad \lambda_F(W_e)=\sum_{j=1}^e\overline\lambda_P\bigl((C_0)_{\ge x+1-j}\bigr).
\]
By Lemma~\ref{c0:lem:lambda}(2), $\overline\lambda_P(A)-\overline\lambda_P(B)\le\operatorname{rel}(A,B)$; as $\operatorname{rel}\ge0$, the proof of Lemma~\ref{bt:lem:intpts}(1) ($e_{y,y'}(0)=\sum_{b=1-x}^x\operatorname{rel}(y_{\ge b},y'_{\ge b})$ for $x$-integral $y,y'$, and $e_{y,y'}(0)=e_{y',y}(0)$ if $\bar y=\bar y'$) and \eqref{z3:eq:fib} give
\[
 c_e\le\sum_{b=1-x}^x\operatorname{rel}\bigl((I_0)_{\ge b},(C_0)_{\ge b}\bigr)=e_{I_0,C_0}(0)=e_{C_0,I_0}(0)=\sum_{b=1-x}^x\operatorname{rel}\bigl((C_0)_{\ge b},(I_0)_{\ge b}\bigr)\le f_0(P,\tau).
\]

\emph{Step 5.} Let $s\in\Z$ with $\bar s\notin\bar N$. By Lemma~\ref{bt:lem:intpts}(1) for $(C(s)_P,I(\bar s))$ (equal means by \eqref{z3:eq:fib}), \eqref{z3:eq:step} and Step~4,
\[
 \operatorname{dist}\bigl(C^\Q(s)_P,I(\bar s)\bigr)^2\le4x\sum_{e=1}^{2x}c_{e-1}\le8x^2f_0(P,\tau)\le8x^2g_0(P)\le\varepsilon^2,
\]
as $P\notin B_1$. As $C(s)_P=C^\Q(s)_P$ and $I(\bar s)=\mathcal I(\bar N,((z_v)_P)_v;\bar s)$, this is the claim.
\end{proof}

\begin{proposition}[Selection of interpolation nodes]\label{z3:prop:sel}
Let
\[
 l\in\Lambda,\qquad K=\lceil l\rceil,\qquad m'=\lceil8J^{10}/K\rceil,\qquad N=Km'.
\]
Let $w$ be a rational filtration with integer steps, range at most $R_0\in\N$, $1\le R_0\le3lt^2$, mean $\mu$ with $|\mu|\le2$ and $\deg_\Q w\le B_0\le J$, and $g:\N\to\mathcal G$ with $g(v+v')=g(v)g(v')$. There are integers $1\le v_1<\dots<v_K\le N$, rational filtrations $y_s$ $(0\le s\le N,\ s\notin V)$, $V=\{v_1,\dots,v_K\}$, and $B'\subseteq\mathcal P_J$ with $|B'|\le l^{-5}|\mathcal P_J|$ such that:
\begin{enumerate}
\item $\displaystyle\frac1N\sum_{1\le s\le N,\ s\notin V}\operatorname{dist}\bigl(g(s)\cdot w,y_s\bigr)^2\le\|w\|^2-\|y_0\|^2+\frac{4\|w\|^2}K$;
\item $y_0$ has mean $\mu$, and $y_0-\mu$ has range at most $R_0+2$ and $\deg_\Q(y_0-\mu)\le B_0+l^4$;
\item for $P\in\mathcal P_J\smallsetminus B'$ such that $v_1,\dots,v_K$ are pairwise distinct modulo $P$, and $0\le s\le N$ with $\bar s\notin\{\bar v_1,\dots,\bar v_K\}$, in $\mathfrak F_P$,
\[
 \operatorname{dist}\Bigl((y_s)_P,\ \tfrac1K\cdot\mathcal I^{v}_s\bigl(((g(v_a)\cdot w)_P)_a\bigr)\Bigr)\le l^{-5}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{iv:lem:consts}, $t\ge10^6$, $\log J\le t$, $t^2\le l\le J^{1/530}$ and $l\ge\frac12t^b$, with $b=84n+94+\max(n,2000)\ge2000$ by the standing hypotheses of \S\ref{iv:sss:defs}; so $l\le K\le2l$, $K\ge3$ and $8J^{10}\le N\le8J^{10}+K\le9J^{10}$.

Proposition~\ref{zs:inp:sel} for $(K,m',R_0,w,g)$ gives $v_1<\dots<v_K$; let $z_a=g(v_a)\cdot w$, $C^\Q$ the rational pencil through the $z_a$ at the nodes $v_a$ ($H=N$), $x=KR_0$, and $y_s=\frac1K\cdot C^\Q(s)$ for $s\in\Z\smallsetminus V$.

The $z_a$ are rational filtrations with integer steps, range at most $R_0$, $\deg_\Q z_a=\deg_\Q w$ and mean $\mu$ (paragraph before Lemma~\ref{ib:lem:boxQ}). (1) is Proposition~\ref{zs:inp:sel}.

\emph{(2).} Let $h=C^\Q(0)$, $C$ the pencil through the $z_a^F$ at the nodes $v_a$ and $C'$ the one at the nodes $1-v_a\in[1-N,0]$. By the first part of the proof of Corollary~\ref{ic:cor:heightQ} (which does not use signs), $h$ has range at most $x$ and integer steps, $C(0)=h^F$, $\deg h^F=\deg_\Q h$, $\operatorname{law}(h^F)=\operatorname{law}(h)$ and $\operatorname m(z_a^F)=\operatorname m(z_a)$.

By Lemma~\ref{z3:lem:refl} with $c=1$, $C(0)=C'(1)$. By Lemma~\ref{ic:lem:spaces}(2) for $C'$ at $u=1$ (not a node of $C'$, as $1-v_a\le0$),
\[
 \operatorname m(h)=\operatorname m(h^F)=\operatorname m(C'(1))=\sum_a\operatorname m(z_a^F)=K\mu.
\]
Lemma~\ref{z3:lem:one} for $C'$ ($k=K$, $R=R_0$, $H=N$) gives
\[
 \deg_\Q h=\deg C'(1)\le\sum_{a=1}^K\deg_\Q z_a+9x^2\log(2N)+39x^2\log(2x)\le KB_0+9x^2\log(2N)+39x^2\log(2x).
\]
Now $y_0=\frac1K\cdot h$ has the steps $(y_0)_{\ge a}=h_{\ge Ka}$, so range at most $R_0$, mean $\frac1K\operatorname m(h)=\mu$ and $\deg_\Q y_0=\frac1K\deg_\Q h$ (paragraph before Lemma~\ref{ib:lem:boxQ}); hence $y_0-\mu$ has range at most $R_0+|\mu|\le R_0+2$ and $\deg_\Q(y_0-\mu)=\deg_\Q y_0$. As $KR_0^2\le18l^3t^4$, $\log(2N)\le\log18+10\log J\le11t$ and $\log(2x)\le\log(12l^4)\le3+\frac4{530}\log J\le t$,
\[
 \deg_\Q(y_0-\mu)\le B_0+KR_0^2\bigl(9\log(2N)+39\log(2x)\bigr)\le B_0+18l^3t^4\cdot138\,t=B_0+2484\,l^3t^5\le B_0+l^4,
\]
as $l\ge\frac12t^{2000}\ge2484\,t^5$.

\emph{(3).} Lemma~\ref{z3:lem:unif} with $k=K$, $R=R_0$, $H=N$, the nodes $v_a$, the $z_a$ and $\varepsilon=Kl^{-5}$ gives a set $B$; let $B''$ be the set of $P\in\mathcal P_J$ dividing some $v_a$, and $B'=B\cup B''$. Let $P\in\mathcal P_J\smallsetminus B'$ with the $v_a$ pairwise distinct modulo $P$, and $0\le s\le N$ with $\bar s\notin\{\bar v_a\}$; then $s\notin V$ and the $\bar v_a$ are nonzero.

As $(\vartheta\cdot y)_P=\vartheta\cdot y_P$, $(z_a)_P=(g(v_a)\cdot w)_P$ and by ($\Phi$1) of Proposition~\ref{rp:prop:points},
\[
 \operatorname{dist}\Bigl((y_s)_P,\tfrac1K\cdot\mathcal I^v_s\bigl(((g(v_a)\cdot w)_P)_a\bigr)\Bigr)=\frac1K\operatorname{dist}\Bigl(C^\Q(s)_P,\mathcal I\bigl(\bar v,((z_a)_P)_a;\bar s\bigr)\Bigr)\le\frac\varepsilon K=l^{-5}.
\]
\emph{The bound for $|B'|$.} By $\delta_F\le J$ and $(1+\log d)^2\le J$ (Step~4 of the proof of Proposition~\ref{iv:inp:step}), $x\le6l^2t^2\le6l^3$, $l\le J^{1/530}$ and $J\ge10^{200}$ \eqref{ea:eq:Jlarge}: $\log(2Nx)\le\log(108J^{10+3/530})\le11\log J$, $37x^2\log(2Nx)\le14652\,l^6\log J\le J$, and
\[
 X_0\le KB_0+J+18xJ\le2lJ+J+108\,l^3J\le112\,l^3J,\qquad 8x^2\varepsilon^{-2}=8R_0^2l^{10}\le72\,l^{12}t^4\le72\,l^{14}.
\]
A positive integer at most $N<J^{20}$ has at most one prime factor in $\mathcal P_J$ (proof of Proposition~\ref{zc:inp:step}, Step~3), so $|B''|\le K\le2l$. With $\log J\ge460$ and Lemma~\ref{lem:bertrand} ($|\mathcal P_J|\ge J^9$),
\[
 |B'|\le\frac{8064\,l^{17}J+2J}{10\log J}+2l\le2l^{17}J+2J\le4l^{17}J\le l^{-5}J^9\le l^{-5}|\mathcal P_J|,
\]
as $4l^{22}\le4J^{22/530}\le J^8$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{zc:inp:step}]
Fix $i<n$ and put $g=g_i$, $I'=I\cup\{f_n\}$, $K=\lceil l\rceil$, $m'$ and $N$ as in Proposition~\ref{z3:prop:sel}. By Lemma~\ref{iv:lem:consts}, $t\ge10^6$, $t^2\le l\le J^{1/530}$ and $\log J\le t$; so $l\le K\le2l$, $K\ge3$ and $8J^{10}\le N\le8J^{10}+K\le9J^{10}\le J^{40}$. Let $B_{\rm c}$ be the exceptional set of the core datum.

\emph{Step 1: rounding.} Lemma~\ref{ib:lem:rnd} with $\vartheta=1$ gives a rational filtration $w$ with integer steps, range at most $R_0=\lceil R\rceil+1\le R+2\le3lt^2$, $\deg_\Q w\le B\le J$, $\operatorname{dist}(w,u)\le1$ and mean $\mu$, $|\mu|\le1$. So $\|w\|\le\|u\|+1$, and for $P\in\mathcal P_J\smallsetminus B_{\rm c}$, as reduction is $1$-Lipschitz,
\begin{equation}\label{zs:eq:wP}
 \operatorname{dist}\bigl(w_P,\varphi_{P*}(b_P)\bigr)\le\operatorname{dist}(w_P,u_P)+\operatorname{dist}\bigl(u_P,\varphi_{P*}(b_P)\bigr)\le1+e .
\end{equation}
\emph{Step 2: selection.} Proposition~\ref{z3:prop:sel} for $(w,R_0,\mu,B_0=B,g)$ gives $v_1,\dots,v_K$, $V=\{v_1,\dots,v_K\}$, $y_s$ $(0\le s\le N,\ s\notin V)$ and $B'$. Let $\Psi=\frac1N\sum_{1\le s\le N,\ s\notin V}\operatorname{dist}(g(s)\cdot w,y_s)^2\ge0$, so $\Psi_+=\Psi$, and $u'=y_0-\mu$: a rational filtration with mean $0$, range at most $R_0+2\le R+4$ and $\deg_\Q u'\le B+l^4$.

\emph{Step 3: the exceptional set.} Let $B_{\rm d}$ be the set of $P\in\mathcal P_J$ dividing $v_a-v_b$ $(a\ne b)$ or $v_a$. A nonzero integer of absolute value at most $N<J^{20}$ has at most one prime factor in $\mathcal P_J$, as the product of two is at least $J^{20}$; so $|B_{\rm d}|\le K^2\le4l^2\le l^{-3}J^9\le l^{-3}|\mathcal P_J|$ (by Lemma~\ref{lem:bertrand}, $|\mathcal P_J|\ge J^9$, as in \S\ref{ea:sss:params}).

Put $B_6=B_{\rm c}\cup B'\cup B_{\rm d}$; then
\[
 |B_6|\le(\varsigma+l^{-5}+l^{-3})|\mathcal P_J|\le(\varsigma+2l^{-3})|\mathcal P_J|.
\]

\emph{Step 4: the points.} For $P\in\mathcal P_J\smallsetminus B_6$ put $b'_P=\frac1K\cdot\mathcal I^v_0((g(v_a)\cdot b_P)_a)$, and $b'_P=0$ for $P\in B_6$. Let $P\notin B_6$, $p=P$. As $b_P\in\mathcal C_{\Omega_I}\subseteq\mathcal C_{\Omega_{I'}}$ satisfies $\mathcal S_P(\mathbf c,I,\delta)$, it satisfies $\mathcal S_P(\mathbf c,I',\delta)$ (a variable independent of $\Omega_{I'}$ is independent of $\Omega_I$).

The $v_a\le J^{40}$ are pairwise distinct and nonzero modulo $p$, and $K\ge\max(3,l)$; Lemma~\ref{zs:lem:pres} with $I'$ gives $b'_P\in\mathcal C_{\Omega_{I'}}$ and $\mathcal S_P(\mathbf c,I',\delta+2)$. $b'_P=0\in\mathcal C_{\Omega_{I'}}\qquad(P\in B_6)$.

\emph{Step 5: distance to the rational filtration.} Let $P\notin B_6$, and $\omega(\bar s)=\frac1K\cdot\mathcal I^v_s(((g(v_a)\cdot w)_P)_a)\in\mathfrak F_P$ for $\bar s\notin\{\bar v_a\}$. By the uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{x-\mu,x}$ is the image of $\nu_{x,x}$ under $(a,b)\mapsto(a-\mu,b)$, so $\operatorname{dist}(x-\mu,x)=|\mu|$; with $u'_P=(y_0)_P-\mu$ and Proposition~\ref{z3:prop:sel}(3) at $s=0$, $\operatorname{dist}(u'_P,\omega(\bar0))\le1+l^{-5}$.

By Lemma~\ref{zs:lem:Imor} and Lemma~\ref{rp:lem:monotone}, $\varphi_{P*}b'_P=\frac1K\cdot\mathcal I^v_0((\varphi_{P*}(g(v_a)\cdot b_P))_a)$; by (I2) of Proposition~\ref{rp:prop:interp}, ($\Phi$1), $(g\cdot w)_P=g\cdot w_P$, the equivariance of $\varphi_{P*}$ and \eqref{zs:eq:wP},
\[
 \operatorname{dist}\bigl(\omega(\bar0),\varphi_{P*}b'_P\bigr)\le\frac1K\sum_{a=1}^K\operatorname{dist}\bigl(g(v_a)\cdot w_P,g(v_a)\cdot\varphi_{P*}b_P\bigr)=\operatorname{dist}\bigl(w_P,\varphi_{P*}b_P\bigr)\le1+e .
\]
Hence
\[
 \operatorname{dist}(u'_P,\varphi_{P*}(b'_P))\le e+2+l^{-5}\le e+5.
\]
Together with Steps~2--4, $(\mathbf c,I',u',(b'_P)_P)$ is a core datum with constants $(R+4,B+l^4,\varsigma+2l^{-3},e+5,\delta+2)$, with exceptional set $B_6$ ($f_i\in I\subseteq I'$ for $i<n$).

\emph{Step 6: the norm.} By \eqref{ib:eq:centre} with $y=0$,
\[
 \|u'\|^2=\|y_0\|^2-\mu^2\le\|y_0\|^2.
\]
By Proposition~\ref{z3:prop:sel}(1), $\|w\|\le\|u\|+1\le\frac32lt+1\le2lt$ and $K\ge l$,
\[
 \begin{aligned}
 \|u'\|^2&\le\|w\|^2-\Psi+\frac{4\|w\|^2}K\le\|u\|^2+2\|u\|+1-\Psi+16lt^2\\
 &\le\|u\|^2-\Psi+(3lt+1+16lt^2)\le\|u\|^2-\Psi+23lt^2 .
 \end{aligned}
\]
\emph{Step 7: the cyclic action.} Let $P\notin B_6$, $p=P$. As $J^{10}\le p\le2J^{10}$, $8K\le16l\le p$ and $4p\le8J^{10}\le N$. By Proposition~\ref{z3:prop:sel}(3), Lemma~\ref{zs:lem:period} with $z=w$, $V$, $\xi_s=y_s$ $(s\notin V)$, $C=\{\bar v_a\}$, the points $\omega(\bar s)$ and $\delta=l^{-5}$ gives $\operatorname{dist}(g(p)\cdot w_P,w_P)\le3\sqrt\Psi+2l^{-5}$. As $\varphi_{P*}$ is an equivariant isometry and $g(p)$ acts by an isometry, by \eqref{zs:eq:wP},
\[
\begin{aligned}
 \operatorname{dist}\bigl(g_i(p)\cdot b_P,b_P\bigr)&\le\operatorname{dist}\bigl(g(p)\cdot\varphi_{P*}b_P,g(p)\cdot w_P\bigr)+\operatorname{dist}\bigl(g(p)\cdot w_P,w_P\bigr)+\operatorname{dist}\bigl(w_P,\varphi_{P*}b_P\bigr)\\
 &\le2(1+e)+3\sqrt\Psi+2l^{-5}\le3\sqrt{\Psi_+}+2e+5 .
\end{aligned}\qedhere
\]
\end{proof}

\section{Comparison and lifts of step data}\label{nf:heading177}
\sectionopening{In this section, we first compare additive pairs. We then use this comparison to lift step data. We begin in \S\ref{l4:sss:comp} with the comparison map on additive pairs.}

\subsection{The comparison map on additive pairs}\label{l4:sss:comp}
We prove that the comparison map of a limit structure (Definitions~\ref{fr:def:comp}, \ref{fr:def:limit}) is isometric, additive and preserves pairings on the closure of every set of points whose pairings with $V_d$ are eventually additive (Proposition~\ref{l4:prop:iso}), and we give a criterion for this additivity by cones with an upper bound (Lemma~\ref{l4:lem:cone}); these are the analytic part of the comparison of lifts in \S\ref{lc:sss:lift}.

The proof rests on the plane spanned by two points (Lemma~\ref{l4:lem:plane}), the comparison identity along it (Lemma~\ref{l4:lem:cn}), the equality case of the superadditivity of pairings (Lemma~\ref{l4:lem:flat}) and a tail estimate for couplings (Lemma~\ref{l4:lem:tight}). We use the points, couplings, metric, pairing and sum $\boxplus$ of \S\ref{rp:sss:points}, in particular Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, \ref{rp:lem:monotone}, \ref{rp:lem:sum}, \ref{rp:lem:midpoint}, \ref{rp:lem:densecomplete}, \ref{rp:lem:inner} and Proposition~\ref{rp:prop:points}.

Throughout, $\mathcal M$ is a filtered space over a field and points are points of $\mathcal M$. For points $w,a,b$ and $t\in[0,1]$ put
\begin{equation}\label{l4:eq:defs}
 \begin{gathered}[a,b]_t=(1-t)\cdot a\boxplus t\cdot b,\qquad \delta_w(a,b)=\langle w,a\boxplus b\rangle-\langle w,a\rangle-\langle w,b\rangle,\\ D_w(a,b;t)=\langle w,[a,b]_t\rangle-(1-t)\langle w,a\rangle-t\langle w,b\rangle .\end{gathered}
\end{equation}
By Lemma~\ref{rp:lem:inner}(1)--(3), $\delta_w(a,b)=\delta_w(b,a)\ge0$, $D_w(a,b;t)\ge\langle w,(1-t)\cdot a\rangle+\langle w,t\cdot b\rangle-(1-t)\langle w,a\rangle-t\langle w,b\rangle=0$, and $\delta_{c\cdot w}(a,b)=c\,\delta_w(a,b)$ $(c\ge0)$. By Definition~\ref{rp:def:points}(3), $(1\cdot y)_{\ge a}=y_{\ge a}$ and, for $c,c'>0$, $(c\cdot(c'\cdot y))_{\ge a}=(c'\cdot y)_{\ge a/c}=y_{\ge a/(cc')}=((cc')\cdot y)_{\ge a}$, while for $cc'=0$ both sides of $c\cdot(c'\cdot y)=(cc')\cdot y$ are $0$ ($0\cdot z=0$ and $c\cdot0=0$, as $(c\cdot0)_{\ge a}=0_{\ge a/c}=0_{\ge a}$); so $1\cdot y=y$ and $c\cdot(c'\cdot y)=(cc')\cdot y$ $(c,c'\ge0)$.

\begin{lemma}[The plane of two points]\label{l4:lem:plane}
Let $a,b$ be points and $\alpha,\beta,\alpha',\beta',t\ge0$.
\begin{enumerate}
\item $(\alpha\cdot a\boxplus\beta\cdot b)\boxplus(\alpha'\cdot a\boxplus\beta'\cdot b)=(\alpha+\alpha')\cdot a\boxplus(\beta+\beta')\cdot b$ and $t\cdot(\alpha\cdot a\boxplus\beta\cdot b)=(t\alpha)\cdot a\boxplus(t\beta)\cdot b$.
\item $\langle\alpha\cdot a\boxplus\beta\cdot b,\ \alpha'\cdot a\boxplus\beta'\cdot b\rangle=\alpha\alpha'\|a\|^2+\beta\beta'\|b\|^2+(\alpha\beta'+\alpha'\beta)\langle a,b\rangle$; hence
\[
 \operatorname{dist}(\alpha\cdot a\boxplus\beta\cdot b,\ \alpha'\cdot a\boxplus\beta'\cdot b)^2=(\alpha-\alpha')^2\|a\|^2+(\beta-\beta')^2\|b\|^2+2(\alpha-\alpha')(\beta-\beta')\langle a,b\rangle .
\]
\item If $a,b$ are step-finite, $\nu_{\alpha\cdot a\boxplus\beta\cdot b,\ \alpha'\cdot a\boxplus\beta'\cdot b}$ is the image of $\nu_{a,b}$ under $(u,v)\mapsto(\alpha u+\beta v,\alpha'u+\beta'v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step-finite points.} Let $a,b$ be step-finite, with the grid $\Gamma$, the map $F$ and $f_1,f_2,\mu_p$ of Lemma~\ref{rp:lem:sum} for $(x,y)=(a,b)$. For a nondecreasing $\varphi:\Gamma\to\R$ let $y^\varphi$ be the family with steps $y^\varphi_{\ge c}=F(\{\varphi\ge c\})$.

By \eqref{rp:eq:levels}, $(\alpha\cdot a)_{\ge s}=a_{\ge s/\alpha}=F(\{\alpha f_1\ge s\})$ for $\alpha>0$, and this also holds for $\alpha=0$, as $F(\Gamma)=W$ and $F(\varnothing)=0$; so $\alpha\cdot a=y^{\alpha f_1}$, $\beta\cdot b=y^{\beta f_2}$.

For nondecreasing $\varphi,\psi$, the sets $\{\varphi\ge s\}$, $\{\psi\ge c-s\}$ are upper sets, $F(D)\vee F(D')=F(D\cup D')$ by the definition of $F$, and Lemma~\ref{rp:lem:sum}(1) gives
\[
 \bigvee_{s\in\R}y^\varphi_{\ge s}\wedge y^\psi_{\ge c-s}=\bigvee_{s\in\R}F\bigl(\{\varphi\ge s\}\cap\{\psi\ge c-s\}\bigr)=F(\{\varphi+\psi\ge c\}),
\]
the join having finitely many distinct terms and $p\in\{\varphi+\psi\ge c\}$ lying in the term $s=\varphi(p)$. For $(\varphi,\psi)=(\alpha f_1,\beta f_2)$ the display is $(\alpha\cdot a+\beta\cdot b)_{\ge c}$, so $y^{\alpha f_1+\beta f_2}=\alpha\cdot a+\beta\cdot b$ is a step-finite point by Lemma~\ref{rp:lem:sum}(3) ($\alpha\cdot a$, $\beta\cdot b$ are step-finite points); for $\varphi,\psi$ of this form the display is $y^\varphi+y^\psi=y^{\varphi+\psi}$. By Proposition~\ref{rp:prop:points}(1),
\begin{equation}\label{l4:eq:yphi}
 \alpha\cdot a\boxplus\beta\cdot b=y^{\alpha f_1+\beta f_2},\qquad y^{\varphi}\boxplus y^{\psi}=y^{\varphi+\psi},\qquad t\cdot y^\varphi=y^{t\varphi},
\end{equation}
the last from the steps. This is (1). For $\varphi=\alpha f_1+\beta f_2$, $\psi=\alpha'f_1+\beta'f_2$ and $c,c'\in\R$, Lemma~\ref{rp:lem:sum}(1),(2) give
\[
 \lambda\bigl(y^\varphi_{\ge c}\wedge y^\psi_{\ge c'}\bigr)=\sum_{\varphi(p)\ge c,\ \psi(p)\ge c'}\mu_p=\nu_{a,b}\bigl(\{\alpha u+\beta v\ge c,\ \alpha'u+\beta'v\ge c'\}\bigr),
\]
and the uniqueness in Lemma~\ref{rp:lem:coupling} gives (3). By Lemma~\ref{rp:lem:metric}(5), (3) gives (2): $\int(\alpha u+\beta v)(\alpha'u+\beta'v)\,d\nu_{a,b}=\alpha\alpha'\|a\|^2+\beta\beta'\|b\|^2+(\alpha\beta'+\alpha'\beta)\langle a,b\rangle$.

\emph{General points.} Choose step-finite $a_k\to a$, $b_k\to b$ (Lemma~\ref{rp:lem:densecomplete}(1)). By ($\Phi$1) and Lemma~\ref{rp:lem:inner}(5), $\operatorname{dist}(\alpha\cdot a_k\boxplus\beta\cdot b_k,\alpha\cdot a\boxplus\beta\cdot b)\le\alpha\operatorname{dist}(a_k,a)+\beta\operatorname{dist}(b_k,b)$, and by ($\Phi$1), ($\Phi$2) all terms of (1) are continuous in $(a,b)$; $\|\cdot\|$ and $\langle\cdot,\cdot\rangle=\frac12(\|\cdot\|^2+\|\cdot\|^2-\operatorname{dist}^2)$ are continuous. So (1), (2) pass to the limit.

The formula for $\operatorname{dist}^2$ is $\|y\|^2+\|y'\|^2-2\langle y,y'\rangle$ with (2).
\end{proof}

\begin{lemma}[Comparison along a segment]\label{l4:lem:cn}
For points $w,a,b$ and $s,t\in[0,1]$,
\[
 \operatorname{dist}(w,[a,b]_t)^2=(1-t)\operatorname{dist}(w,a)^2+t\operatorname{dist}(w,b)^2-t(1-t)\operatorname{dist}(a,b)^2-2D_w(a,b;t),
\]
$\operatorname{dist}([a,b]_s,[a,b]_t)=|s-t|\operatorname{dist}(a,b)$, $[a,b]_0=a$, $[a,b]_1=b$, $[a,b]_{1/2}=\frac12\cdot(a\boxplus b)$ and $D_w(a,b;\frac12)=\frac12\delta_w(a,b)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{l4:lem:plane}(2), $\|[a,b]_t\|^2=(1-t)^2\|a\|^2+t^2\|b\|^2+2t(1-t)\langle a,b\rangle$, and
\[
 \operatorname{dist}(w,[a,b]_t)^2=\|w\|^2+\|[a,b]_t\|^2-2(1-t)\langle w,a\rangle-2t\langle w,b\rangle-2D_w(a,b;t);
\]
expanding $\operatorname{dist}(w,a)^2$, $\operatorname{dist}(w,b)^2$, $\operatorname{dist}(a,b)^2$ by Lemma~\ref{rp:lem:metric}(5) gives the identity. The distance is Lemma~\ref{l4:lem:plane}(2) with $(\alpha,\beta,\alpha',\beta')=(1-s,s,1-t,t)$. $[a,b]_0=a\boxplus0=a$ and $[a,b]_1=0\boxplus b=b$ by Lemma~\ref{rp:lem:inner}(2); $[a,b]_{1/2}=\frac12\cdot(1\cdot a\boxplus1\cdot b)$ by Lemma~\ref{l4:lem:plane}(1), and $\langle w,\frac12\cdot y\rangle=\frac12\langle w,y\rangle$.
\end{proof}

\begin{lemma}[Equality in superadditivity]\label{l4:lem:flat}
Let $w,a,b,x,y,z$ be points.
\begin{enumerate}
\item If $\delta_w(a,b)=0$, then $\langle w,\alpha\cdot a\boxplus\beta\cdot b\rangle=\alpha\langle w,a\rangle+\beta\langle w,b\rangle$ for all $\alpha,\beta\ge0$.
\item $\delta_z(x,y)=0 \Longrightarrow \delta_y(z,x)=0$.
\item If $\delta_z(x,y)=0$, then for $t\ge0$
\[
 \langle x\boxplus t\cdot z,\ y\boxplus t\cdot z\rangle=\langle x,y\rangle+t\langle x,z\rangle+t\langle y,z\rangle+t^2\|z\|^2,\qquad \operatorname{dist}(x\boxplus t\cdot z,\ y\boxplus t\cdot z)=\operatorname{dist}(x,y).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $f(t)=D_w(a,b;t)$ $(t\in[0,1])$. By the remarks after \eqref{l4:eq:defs} and Lemma~\ref{l4:lem:cn}, $f\ge0$, $f(0)=f(1)=0$ and $f(\frac12)=\frac12\delta_w(a,b)=0$; $f$ is continuous, as $t\mapsto[a,b]_t$ is continuous (Lemma~\ref{l4:lem:cn}) and so is $\langle w,\cdot\rangle$. For $s,t\in[0,1]$ and $m=\frac{s+t}2$, Lemma~\ref{l4:lem:plane}(1) gives
\[
 [a,b]_s\boxplus[a,b]_t=(2-s-t)\cdot a\boxplus(s+t)\cdot b=2\cdot[a,b]_m,
\]
so by Lemma~\ref{rp:lem:inner}(1),(3)
\[
 \langle w,[a,b]_m\rangle=\tfrac12\langle w,[a,b]_s\boxplus[a,b]_t\rangle\ge\tfrac12\langle w,[a,b]_s\rangle+\tfrac12\langle w,[a,b]_t\rangle,\qquad\text{i.e.}\qquad f(m)\ge\tfrac12\bigl(f(s)+f(t)\bigr).
\]
We show $f(k2^{-n})=0$ for $n\ge1$, $0\le k\le2^n$, by induction on $n$; $n=1$ holds. If it holds for $n$ and $k$ is odd, $0<k<2^{n+1}$, put $k'=k+2$, $k''=k+1$ if $k+2\le2^{n+1}$, and $k'=k-2$, $k''=k-1$ otherwise (then $k=2^{n+1}-1\ge3$). Then $k''2^{-n-1}$ is the midpoint of $k2^{-n-1}$ and $k'2^{-n-1}\in[0,1]$, $k''$ is even, and $0=f(k''2^{-n-1})\ge\frac12(f(k2^{-n-1})+f(k'2^{-n-1}))\ge0$; so $f(k2^{-n-1})=0$.

By continuity $f=0$ on $[0,1]$. For $\alpha+\beta=0$ both sides of the assertion vanish ($0\cdot a\boxplus0\cdot b=0$). Otherwise put $\sigma=\alpha+\beta$; by Lemma~\ref{l4:lem:plane}(1), $\alpha\cdot a\boxplus\beta\cdot b=\sigma\cdot[a,b]_{\beta/\sigma}$, and $f(\beta/\sigma)=0$ gives $\langle w,\alpha\cdot a\boxplus\beta\cdot b\rangle=\sigma\bigl((1-\tfrac\beta\sigma)\langle w,a\rangle+\tfrac\beta\sigma\langle w,b\rangle\bigr)$.

(2) Write $|uv|=\operatorname{dist}(u,v)$. Put
\[
 u=[z,x]_{1/2},\qquad q=[u,y]_{1/3},\qquad p=[x,y]_{1/2},\qquad U=|uy|^2.
\]
By Lemma~\ref{l4:lem:cn}, $|zu|=|xu|=\frac12|zx|$, $|qy|=\frac23|uy|$, $D\ge0$, and $D_z(x,y;\frac12)=0$,
\begin{align*}
 |zq|^2&\le\tfrac23|zu|^2+\tfrac13|zy|^2-\tfrac29U=\tfrac16|zx|^2+\tfrac13|zy|^2-\tfrac29U,\\
 |xq|^2&\le\tfrac16|zx|^2+\tfrac13|xy|^2-\tfrac29U,\\
 |qp|^2&\le\tfrac12|qx|^2+\tfrac12|qy|^2-\tfrac14|xy|^2\le\tfrac1{12}|zx|^2-\tfrac1{12}|xy|^2+\tfrac19U,\\
 |zp|^2&=\tfrac12|zx|^2+\tfrac12|zy|^2-\tfrac14|xy|^2 .
\end{align*}
Hence $\frac32|zq|^2+3|qp|^2\le|zp|^2$, and with the triangle inequality,
\[
 |zp|^2\le(|zq|+|qp|)^2=\tfrac32|zq|^2+3|qp|^2-\tfrac12\bigl(|zq|-2|qp|\bigr)^2\le|zp|^2-\tfrac12\bigl(|zq|-2|qp|\bigr)^2 .
\]
So $|zq|=2|qp|$, $|zp|\le3|qp|$ and $|zp|^2\le9|qp|^2\le\frac34|zx|^2-\frac34|xy|^2+U$. By Lemma~\ref{l4:lem:cn} at $w=y$, $U=\frac12|yz|^2+\frac12|yx|^2-\frac14|zx|^2-\delta_y(z,x)$. Substituting, $|zp|^2\le|zp|^2-\delta_y(z,x)$; so $\delta_y(z,x)=0$.

(3) For $t=0$ the assertion is trivial ($y\boxplus0=y$). For $t>0$, $\delta_{t\cdot z}(x,y)=t\,\delta_z(x,y)=0$, so we may replace $z$ by $t\cdot z$ and assume $t=1$. Put $A=x\boxplus z$. By (2), $\delta_y(z,x)=0$, i.e.
\begin{equation}\label{l4:eq:flat1}
 \langle y,A\rangle=\langle y,x\rangle+\langle y,z\rangle .
\end{equation}
By Lemma~\ref{l4:lem:plane}(1),(2) for $(a,b)=(x,z)$: $A\boxplus z=x\boxplus2\cdot z$ and $\langle A,z\rangle=\langle x,z\rangle+\|z\|^2$. By (1) for $w=y$, $\langle y,A\boxplus z\rangle=\langle y,x\rangle+2\langle y,z\rangle=\langle y,A\rangle+\langle y,z\rangle$ by \eqref{l4:eq:flat1}; so $\delta_y(A,z)=0$. By (2) twice, $\delta_z(y,A)=0$ and $\delta_A(z,y)=0$, i.e.
\[
 \langle A,y\boxplus z\rangle=\langle A,y\rangle+\langle A,z\rangle=\langle x,y\rangle+\langle y,z\rangle+\langle x,z\rangle+\|z\|^2 ,
\]
by \eqref{l4:eq:flat1}; this is the first identity for $t=1$. By Lemma~\ref{rp:lem:inner}(3), $\|x\boxplus z\|^2=\|x\|^2+\|z\|^2+2\langle x,z\rangle$ and $\|y\boxplus z\|^2=\|y\|^2+\|z\|^2+2\langle y,z\rangle$; so, by Lemma~\ref{rp:lem:metric}(5),
\[
 \begin{aligned}
 \operatorname{dist}(x\boxplus z,y\boxplus z)^2&=\|x\boxplus z\|^2+\|y\boxplus z\|^2-2\langle A,y\boxplus z\rangle\\
 &=\|x\|^2+\|y\|^2+2\|z\|^2+2\langle x,z\rangle+2\langle y,z\rangle-2\bigl(\langle x,y\rangle+\langle y,z\rangle+\langle x,z\rangle+\|z\|^2\bigr)\\
 &=\|x\|^2+\|y\|^2-2\langle x,y\rangle=\operatorname{dist}(x,y)^2 .
 \end{aligned}
\]
For general $t>0$ the first identity follows from the case $t=1$ for $t\cdot z$, as $\langle x,t\cdot z\rangle=t\langle x,z\rangle$ and $\|t\cdot z\|^2=t^2\|z\|^2$ (Lemma~\ref{rp:lem:inner}(1)).
\end{proof}

For points $x,y$ and $A\ge0$ put
\[
 T_A(x,y)=\int\bigl(\max(|u-v|-A,0)\bigr)^2\,d\nu_{x,y}(u,v);
\]
so $T_0(x,y)=\operatorname{dist}(x,y)^2$, $T_A(x,y)=T_A(y,x)$ (swap symmetry, Lemma~\ref{rp:lem:coupling}), and $T_A(x,0)=\int(\max(|u|-A,0))^2\,d\operatorname{law}(x)$ ($\nu_{x,0}=\operatorname{law}(x)\otimes\delta_0$).

\begin{lemma}[Tails of couplings]\label{l4:lem:tight}
Let $x,y,y',u,V$ be points and $A\ge0$.
\begin{enumerate}
\item $T_A(x,y)^{1/2}\le T_A(x,y')^{1/2}+\operatorname{dist}(y,y')$.
\item $T_A(u\boxplus V,V)=T_A(u,0)$; in particular $T_A(u\boxplus V,V)\to0$ as $A\to\infty$, uniformly in $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $r\ge0$, $\max(|u-v|-r,0)=(u-v-r)_++(v-u-r)_+$, so by Lemma~\ref{rp:lem:metric}(1) and the swap symmetry $\int\max(|u-v|-r,0)\,d\nu_{x,y}=E_{x,y}(r):=e_{x,y}(r)+e_{y,x}(r)$. As $(\max(w-A,0))^2=2\int_A^\infty(w-r)_+\,dr$ for $w\ge0$, Tonelli's theorem gives $T_A(x,y)=2\int_A^\infty E_{x,y}(r)\,dr$. By the proof of Lemma~\ref{rp:lem:metric}(3), $E_{x,y}(r+s)\le E_{x,y'}(r)+E_{y',y}(s)$ for $r,s\ge0$.

For $0<\theta<1$ and $\rho\ge A$ take $r=A+\theta(\rho-A)$, $s=(1-\theta)(\rho-A)$; integrating over $\rho\in[A,\infty)$ and using Lemma~\ref{rp:lem:metric}(2),
\[
 T_A(x,y)\le\theta^{-1}T_A(x,y')+(1-\theta)^{-1}\operatorname{dist}(y',y)^2 .
\]
If $T_A(x,y')\operatorname{dist}(y,y')\ne0$, take $\theta=T_A(x,y')^{1/2}/(T_A(x,y')^{1/2}+\operatorname{dist}(y,y'))$; otherwise let $\theta\to0$ or $\theta\to1$.

(2) If $u,V$ are step-finite, Lemma~\ref{l4:lem:plane}(3) with $(a,b)=(u,V)$, $(\alpha,\beta,\alpha',\beta')=(1,1,0,1)$ shows that $\nu_{u\boxplus V,V}$ is the image of $\nu_{u,V}$ under $(s,t)\mapsto(s+t,t)$ (note $1\cdot u\boxplus1\cdot V=u\boxplus V$ and $0\cdot u\boxplus1\cdot V=V$); so $T_A(u\boxplus V,V)=\int(\max(|s|-A,0))^2\,d\nu_{u,V}=T_A(u,0)$, the first marginal of $\nu_{u,V}$ being $\operatorname{law}(u)$.

For general $u,V$ take step-finite $u_k\to u$, $V_k\to V$ (Lemma~\ref{rp:lem:densecomplete}(1)); then $u_k\boxplus V_k\to u\boxplus V$ by ($\Phi$2), and by (1) and the symmetry of $T_A$, $T_A^{1/2}$ is $1$-Lipschitz in each argument. Hence
\[
 T_A(u\boxplus V,V)=\lim_kT_A(u_k\boxplus V_k,V_k)=\lim_kT_A(u_k,0)=T_A(u,0).
\]
The last assertion is dominated convergence, $\operatorname{law}(u)$ having a finite second moment.
\end{proof}

In the rest of this subsection, $P$, $p$, $K$, $\mathfrak W'$ and $j$ are as in \S\ref{fr:sss:step}, $\mathbf V=(V_d)_d$ is a sequence of points of $\mathfrak W'$, and $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$ is a limit structure of $\mathfrak W'$ along $\mathbf V$ (Definition~\ref{fr:def:limit}). By Lemma~\ref{rp:lem:monotone} and Lemma~\ref{rp:lem:metric}(5), for points $x,y$ of $\mathfrak W'$ and $c\ge0$,
\begin{equation}\label{l4:eq:pilip}
 \operatorname{dist}(\pi_*x,\pi_*y)\le\operatorname{dist}(x,y),\qquad \|\pi_*x\|=\|x\|,\qquad \pi_*(c\cdot x)=c\cdot\pi_*x .
\end{equation}

\begin{proposition}[Isometry on additive pairs]\label{l4:prop:iso}
Let $u,u'$ be points of $\mathfrak W'$.
\begin{enumerate}
\item If $\delta_{V_d}(u,u')=0$ for all large $d$, then $\operatorname{dist}(\pi_*u,\pi_*u')=\operatorname{dist}(u,u')$.
\item If $\operatorname{dist}(\pi_*u,\pi_*u')=\operatorname{dist}(u,u')$, then $\pi_*(u\boxplus u')=\pi_*u\boxplus\pi_*u'$ and $\langle\pi_*u,\pi_*u'\rangle=\langle u,u'\rangle$.
\item Let $\mathcal S$ be a set of points of $\mathfrak W'$ such that for all $u,u'\in\mathcal S$, $\delta_{V_d}(u,u')=0$ for all large $d$, and let $\overline{\mathcal S}$ be its closure. For $u,u'\in\overline{\mathcal S}$, $\operatorname{dist}(\pi_*u,\pi_*u')=\operatorname{dist}(u,u')$, $\pi_*(u\boxplus u')=\pi_*u\boxplus\pi_*u'$ and $\langle\pi_*u,\pi_*u'\rangle=\langle u,u'\rangle$; in particular $\pi_*u=\pi_*u'$ implies $u=u'$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $x_d=u\boxplus V_d$, $x'_d=u'\boxplus V_d$. By Lemma~\ref{l4:lem:tight}(2), for $\varepsilon>0$ there is $A$ with $T_A(x_d,V_d)=T_A(u,0)\le\varepsilon$ for all $d$; so $(x_d)$ and likewise $(x'_d)$ are tight along $\mathbf V$. By (N2) and (N1),
\[
 \operatorname{dist}(\pi_*u,\pi_*u')=\operatorname{dist}\bigl(\operatorname{low}(x_d)_d,\operatorname{low}(x'_d)_d\bigr)=\lim_{\mathcal U}d_{V_d}(x_d,x'_d).
\]
For $t\ge0$, Lemma~\ref{l4:lem:plane}(1) with $(a,b)=(u,V_d)$ gives
\[
 x_d\boxplus t\cdot V_d=(1\cdot u\boxplus1\cdot V_d)\boxplus(0\cdot u\boxplus t\cdot V_d)=u\boxplus(1+t)\cdot V_d,
\]
and the same for $u'$. If $\delta_{V_d}(u,u')=0$, Lemma~\ref{l4:lem:flat}(3) with $z=V_d$ gives $\operatorname{dist}(x_d\boxplus t\cdot V_d,x'_d\boxplus t\cdot V_d)=\operatorname{dist}(u,u')$ for all $t\ge0$, so $d_{V_d}(x_d,x'_d)=\operatorname{dist}(u,u')$.

This holds for $d$ in a cofinite set, which lies in $\mathcal U$; so the limit along $\mathcal U$ exists and equals $\operatorname{dist}(u,u')$.

(2) Let $m$ be the midpoint of $(u,u')$ (Definition~\ref{rp:def:boxplus}), $\Delta=\operatorname{dist}(u,u')$, and $m'$ the midpoint of $(\pi_*u,\pi_*u')$. By \eqref{rp:eq:CN} at $z=u$ and $z=u'$, $\operatorname{dist}(u,m),\operatorname{dist}(u',m)\le\frac12\Delta$; by \eqref{l4:eq:pilip}, $\operatorname{dist}(\pi_*u,\pi_*m),\operatorname{dist}(\pi_*u',\pi_*m)\le\frac12\Delta$. By \eqref{rp:eq:CN} for $m'$ at $z=\pi_*m$ and $\operatorname{dist}(\pi_*u,\pi_*u')=\Delta$,
\[
 \operatorname{dist}(\pi_*m,m')^2\le\tfrac12\bigl(\tfrac12\Delta\bigr)^2+\tfrac12\bigl(\tfrac12\Delta\bigr)^2-\tfrac14\Delta^2=0 .
\]
So $\pi_*m=m'$ and, by \eqref{l4:eq:pilip},
\[
 \pi_*(u\boxplus u')=\pi_*(2\cdot m)=2\cdot m'=\pi_*u\boxplus\pi_*u'.
\]
The pairing follows from $\|\pi_*u\|=\|u\|$, $\|\pi_*u'\|=\|u'\|$ and Lemma~\ref{rp:lem:metric}(5).

(3) By \eqref{l4:eq:pilip}, $(u,u')\mapsto\operatorname{dist}(\pi_*u,\pi_*u')-\operatorname{dist}(u,u')$ is continuous; by (1) it vanishes on $\mathcal S\times\mathcal S$, hence on $\overline{\mathcal S}\times\overline{\mathcal S}$. Then (2) applies, and $\pi_*u=\pi_*u'$ gives $\operatorname{dist}(u,u')=0$.
\end{proof}

\begin{lemma}[Cones with an upper bound]\label{l4:lem:cone}
\begin{enumerate}
\item Let $V$ be a point, $(B,+)$ a commutative monoid, $\kappa:B\to\R$ additive, and $\mathcal K(\beta)$ $(\beta\in B)$ sets of points with $\mathcal K(\beta)\boxplus\mathcal K(\beta')\subseteq\mathcal K(\beta+\beta')$ and $\langle V,u\rangle\le\kappa(\beta)$ for $u\in\mathcal K(\beta)$. Put $\mathcal K^=(\beta)=\{u\in\mathcal K(\beta):\langle V,u\rangle=\kappa(\beta)\}$.

Then
\[
 \mathcal K^=(\beta)\boxplus\mathcal K^=(\beta')\subseteq\mathcal K^=(\beta+\beta'),
\]
and $\delta_V(u,u')=0$ for $u\in\mathcal K^=(\beta)$, $u'\in\mathcal K^=(\beta')$.
\item Let $B$ be a commutative monoid, $B_0\subseteq B_1\subseteq\cdots$ submonoids with $B=\bigcup_dB_d$, and for each $d$ let $(B_d,\kappa_d,\mathcal K_d)$ satisfy the hypotheses of (1) with $V=V_d$. Let $\mathcal S=\bigcup_{\beta\in B}\{u:\ u\in\mathcal K^=_d(\beta)\text{ for all large }d\}$. Then $\mathcal S$ satisfies the hypothesis of Proposition~\ref{l4:prop:iso}(3), and $\mathcal S\boxplus\mathcal S\subseteq\mathcal S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $u\boxplus u'\in\mathcal K(\beta+\beta')$, and by Lemma~\ref{rp:lem:inner}(3)
\[
 \kappa(\beta)+\kappa(\beta')=\langle V,u\rangle+\langle V,u'\rangle\le\langle V,u\boxplus u'\rangle\le\kappa(\beta+\beta')=\kappa(\beta)+\kappa(\beta').
\]
(2) Let $u,u'\in\mathcal S$ with $\beta,\beta'$. For all large $d$, $\beta,\beta'\in B_d$, $u\in\mathcal K^=_d(\beta)$ and $u'\in\mathcal K^=_d(\beta')$; by (1), $\delta_{V_d}(u,u')=0$ and $u\boxplus u'\in\mathcal K^=_d(\beta+\beta')$.
\end{proof}


\subsection{Lifts for step data}\label{lc:sss:lift}
We collect the properties of the lifts for a step datum (Definitions~\ref{fr:def:datum}, \ref{fr:def:lift} of \S\ref{fr:sss:step}) that enter the comparison triples of \S\ref{sc:sss:succ} and the interpolation along a line of \S\ref{zc:sss:zero}, we prove the scaling of lifts and the lift of $G$ (Lemma~\ref{l2:lem:basic}, from the definitions and the digit cones of Proposition~\ref{ex:inp:dcone}) and a bundle identity (Lemma~\ref{l3:lem:bundle}, from the axioms of weight families), and we state the splitting and centring of the lines of lifts at the standard pair $(S_{e_0},S_{e_1})$ (Proposition~\ref{lt1:prop:std}, proved in \S\ref{lt1:sss:std} from the centring of the points $H_G(\varphi)$, Proposition~\ref{lc:inp:calc} (a consequence of Lemma~\ref{lu:lem:W}), and the interpolation formula of Proposition~\ref{wl:inp:field}(2)) and reduce the general case to it by a change of variables (Proposition~\ref{lt0:prop:lines}); from the shear identity of lifts (Lemma~\ref{l6:lem:core} of \S\ref{l6:sss:member}, which rests on Proposition~\ref{l9:prop:calc} of \S\ref{l9:sss:calc}) we derive the order and shift relations of lifts (Lemma~\ref{l3:lem:order}) and the independence of the lines of a lift from the representatives of the nodes (Lemma~\ref{lc:lem:mod}), and from Proposition~\ref{lt0:prop:lines} the additivity of the interpolation of these lines with respect to points of independent variables at integer nodes (Lemma~\ref{lc:lem:line}, Corollary~\ref{lc:cor:line}), and the order relations between projected lifts and ladder points used in \S\ref{sc:sss:succ} (Lemma~\ref{lc:lem:K}).

We use the assignments, the relation $\preceq$, the operations $x\mapsto x^\uparrow$, $x\mapsto\mathcal Ex$, the intervals $I_{\eta,l}$ and the weights $\gamma_{\eta,l}$ of \S\ref{iv:sss:defs}, the ladders of Definition~\ref{iv:def:ladder}, the weights $\tau_{\eta,l}$ and the operator $\mathcal K_\vartheta$ of \S\ref{fr:sss:step}, the interpolation $\mathcal I$ of Proposition~\ref{rp:prop:interp} and the projection after a factor point $L_\theta$ of Definition~\ref{sc:def:ops}(1) (which uses only the factor points of the space).

\emph{Setting.} Throughout, $p\ge7$ is a prime and $P=p$ (in the applications $P\in\mathcal P_J$); the sets $\mathfrak E^{(i)}_P$, assignments and the notation of \S\ref{iv:sss:defs} and \S\ref{fr:sss:step} are formed for this prime, $(\mathfrak W',F)$ a dense filtered space with partition points over $\overline\F_p$, $D$ a digit filtration on it, and $\eta,l\in\R$ with
\begin{equation}\label{lc:eq:adm}
 p\ge7,\qquad 0<\eta<\tfrac14,\qquad 2\le l,\qquad 2l\le p .
\end{equation}
For $j\in\N$ let $G$ be an assignment of length $j$ satisfying (L1)--(L6) of Definition~\ref{iv:def:ladder} for $i=j$ (with $L_j=G$), and $\mathsf O$ a step datum at $(D,\eta,l,G)$. For $\varrho\ge0$ and a function $\gamma:\R\to\R_{\ge0}$ let $\operatorname{Lift}(\varrho,\gamma)$ be the set of lifts for $\mathsf O$ with coefficient $\varrho$ and weight $\gamma$. For an assignment $x$ of length $j+1$, $\varrho\ge0$, $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$ and $v\in\Z$ put
\begin{equation}\label{lc:eq:line}
 \mathcal X_{x,\varrho}(E_1,E_2;v)=x(E_1+vE_2)\boxplus\varrho\cdot G^\uparrow(E_2);
\end{equation}
$(E_1+vE_2,E_2)$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), so the arguments lie in $\mathfrak E^{(j+1)}_P$. For a set $N=\{\bar c_1,\dots,\bar c_k\}\subseteq\F_p$ with $0\le c_a<p$ and points $z_a$ we write $\mathcal I(N,(z_a)_a;\bar s)$ with $z_a$ at the node $\bar c_a$; in particular $\mathcal I(N,\mathcal X_{x,\varrho}(E_1,E_2;\cdot);\bar s)$ has $\mathcal X_{x,\varrho}(E_1,E_2;c_a)$ at the node $\bar c_a$.

\begin{remark}[Scope of the cited results]\label{lc:rem:generic}
Lemmas~\ref{s4:lem:carry}, \ref{s4:lem:mono}, \ref{s4:lem:Kp}, \ref{sc:lem:comp}, \ref{zc:lem:slot}, \ref{sa:lem:ladder}, Proposition~\ref{s6:inp:box}, the operations of Definition~\ref{sc:def:ops} and the identities \eqref{zc:eq:assoc}, \eqref{sa:eq:homog}, \eqref{sc:eq:Kchoice} are stated for $P\in\mathcal P_J$ and the spaces $(\mathfrak W'_P,F'_P)$, $D_P$.

Their proofs use only that $p=P\ge7$ is a prime, \eqref{lc:eq:adm} where $(\eta,l)$ enters, density, (PC1)--(PC3) (for the identities \eqref{zc:eq:assoc} through Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}), (H2) of Lemma~\ref{md:lem:hom}, the projections $P_E$ onto $\operatorname{Fix}(\mathcal G_E)$, Lemma~\ref{ib:lem:indep}, Lemma~\ref{zc:lem:fcond} and Corollary~\ref{zc:cor:fadd} (stated for every dense filtered space with partition points), the factor points of a dense filtered space with partition points, Lemma~\ref{ex:lem:entropy}(1) and Proposition~\ref{ex:inp:dcone}, and, for Lemma~\ref{sa:lem:ladder}, (L1), (L3)--(L5) of the ladder, (D1), Lemmas~\ref{ex:lem:digit}, \ref{ex:lem:quot}, \ref{ex:lem:prob}, \ref{ex:lem:basic}, \ref{rp:lem:inner}, \ref{rp:lem:metric} and Proposition~\ref{ex:prop:bd}(b) (stated for every such space and digit filtration); so they hold with the same proofs for every prime $p\ge7$, every dense filtered space with partition points $(\mathfrak W',F)$ over $\overline\F_p$ and every digit filtration $D$ on it, with $\mathfrak E^{(i)}_P$ the set of uniform variables $\Omega\to\Z/p^i\Z$ depending on a finite set; the only exception is the bound $\|L_i(E)\|\le1$ $(i\le n)$ of Lemma~\ref{sa:lem:ladder}(1), which uses $n\,h(\eta)\le1$ for $\eta\in\{\eta_0,\eta_1\}$ (Lemma~\ref{sa:lem:num}(3)), whereas $\|L_i(E)\|^2=i\,h(\eta)$ holds in general.

They are used in this form in \S\S\ref{lc:sss:lift}--\ref{l9:sss:calc} and in \S\S\ref{pj:ss:proj}, \ref{gt:ss:gauss}, \ref{ls:ss:ladder}.
\end{remark}

For $v\in\Z$ put $X^\circ_v=\mathcal X_{x,\varrho}(S_{e_0},S_{e_1};v)$ when $x$ and $\varrho$ are fixed; $(S_{e_0},S_{e_1})=(S^{(q_j)}_0,S^{(q_j)}_2)$ depends on the two factors $f^{(q_j)}_0$, $f^{(q_j)}_2$ of size $q_j=p^{j+1}$, so it is jointly uniform modulo $p^{j+1}$, and we call it the \emph{standard pair}.

\begin{proposition}[Centring of the hyperplane points]\label{lc:inp:calc}
In the setting above, $H_G(\varphi)$ is centred for every finite form $\varphi$ on $V$.
\end{proposition}

\begin{proof}
The setting of \S\ref{lu:sss:points} is contained in the present one ($G$ satisfies (L1)--(L6), $\mathfrak N$ is a limit structure along $(V^G_d)_d$). Let $d_0=\max(d_\varphi,1)$, so $\varphi(e_k)=0$ for $k\ge d_0$, and put $I=I^{(q_j)}_{\iota_2}(d_0)$, $K=\ker\varphi\cap V_{<d_0}$, $Y=Y_G(K,d_0)$, $A=A_{d_0}=Y_G(V_{<d_0},d_0)$ and $C=C_{d_0}$ (notation of \S\ref{lu:sss:points}). By Lemma~\ref{lu:lem:W}(5), (1) and (3) (the last with $d=d_0$),
\begin{equation}\label{lc:eq:HYC}
 H_G(\varphi)=Y\boxplus C,\qquad A\boxplus C=0,\qquad Y\text{ is split by }(A,C),
\end{equation}
and $Y$, $A$ are centred and supported on $I$. By the definition of $C_{d_0}$ in \S\ref{lu:sss:points}, $C=D\boxplus\theta_I$ with $D=\mathop{\boxplus}_{k<d_0}\Delta^\flat(T_k)$; $D$ and $\theta_I$ supported on $I$ (Lemma~\ref{ex:lem:fpair}(1)); as every $h\in\mathcal G$ acts by an automorphism commuting with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)), $C$ is supported on $I$.

Let $w$ be an invariant point; it is supported on $\varnothing$. Corollary~\ref{id:cor:orth} for the centred point $A$ gives $\langle w,A\rangle=0$, and Lemma~\ref{gm:lem:split}(2) for the opposite pair $(A,C)$ gives
\[
 \langle w,C\rangle=\langle w,A\rangle+\langle w,C\rangle\le0 .
\]
So $C$ is centred, and Corollary~\ref{id:cor:orth} for $C$ gives $\langle w,C\rangle=0$. Hence $\langle w,A\rangle+\langle w,C\rangle=0$, and $w$ is split by $(A,C)$ (Lemma~\ref{gm:lem:split}(2)). The pair $(C,A)$ is opposite (Lemma~\ref{rp:lem:inner}(2)), and a point is split by $(C,A)$ if and only if it is split by $(A,C)$. Lemma~\ref{l5:lem:split} for $(n,n')=(C,A)$, $x=Y$, $z=w$ and \eqref{lc:eq:HYC} give
\[
 \langle w,H_G(\varphi)\rangle=\langle w,Y\boxplus C\rangle=\langle w,Y\rangle+\langle w,C\rangle=\langle w,Y\rangle\le0 ,
\]
as $Y$ is centred. So $H_G(\varphi)$ is centred.
\end{proof}

\begin{proposition}[Splitting and centring of lines of lifts at the standard pair]\label{lt1:prop:std}
In the setting above, let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$, $N=\{\bar c_1,\dots,\bar c_k\}\subseteq\F_p$ with $0\le c_a<p$ $(k\ge1)$, and $0\le s<p$ with $\bar s\notin N$.
\begin{enumerate}
\item\label{lc:inp:calc:split} (\emph{Splitting.}) Let $Z$ be a variable depending on a finite set $J$ of factors with $f^{(q_j)}_l\notin J$ for all $l\in\N$, and $y_a\in\mathcal C_Z$ $(1\le a\le k)$. Then
\[
 \mathcal I\bigl(N,(X^\circ_{c_a}\boxplus y_a)_a;\bar s\bigr)=\mathcal I\bigl(N,(X^\circ_{c_a})_a;\bar s\bigr)\boxplus\mathcal I\bigl(N,(y_a)_a;\bar s\bigr).
\]
\item\label{lc:inp:calc:cent} (\emph{Centring.}) If $k\ge3$, then $\mathcal I(N,(X^\circ_{c_a})_a;\bar s)$ is centred.
\end{enumerate}
\end{proposition}

Proposition~\ref{lt1:prop:std} is proved in \S\ref{lt1:sss:std} (Proposition~\ref{lt1:prop:split}); the proof gives (\ref{lc:inp:calc:cent}) for every $k\ge1$.

In (\ref{lc:inp:calc:split}), $(S_{e_0},S_{e_1})$ is independent of $Z$, as $J\cap\{f^{(q_j)}_0,f^{(q_j)}_2\}=\varnothing$; so Proposition~\ref{lt1:prop:std} is the case $(E_1,E_2)=(S_{e_0},S_{e_1})$, $Z$ as in (\ref{lc:inp:calc:split}), of the following proposition.

\begin{proposition}[Splitting and centring of lines of lifts]\label{lt0:prop:lines}
In the setting above, let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$ and $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$.
\begin{enumerate}
\item\label{lt0:prop:lines:split} (\emph{Splitting.}) Let $Z$ be a variable depending on a finite set such that $(E_1,E_2)$ is independent of $Z$, $N=\{\bar c_1,\dots,\bar c_k\}\subseteq\F_p$ with $0\le c_a<p$ $(k\ge1)$, $0\le s<p$ with $\bar s\notin N$, and $y_a\in\mathcal C_Z$ $(1\le a\le k)$. Then, with $X_a=\mathcal X_{x,\varrho}(E_1,E_2;c_a)$,
\[
 \mathcal I\bigl(N,(X_a\boxplus y_a)_a;\bar s\bigr)=\mathcal I\bigl(N,(X_a)_a;\bar s\bigr)\boxplus\mathcal I\bigl(N,(y_a)_a;\bar s\bigr).
\]
\item\label{lt0:prop:lines:cent} (\emph{Centring.}) For $N$, $s$ as in (\ref{lt0:prop:lines:split}) with $k\ge3$, the point $\mathcal I(N,\mathcal X_{x,\varrho}(E_1,E_2;\cdot);\bar s)$ is centred.
\end{enumerate}
\end{proposition}

\begin{proof}
Every $\sigma\in\mathcal G$ acts on $\mathfrak W'$ by an automorphism preserving normalized length; on points it is an isometry commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), and by Lemma~\ref{mp:lem:interp}(3) (the interpolations exist by Proposition~\ref{rp:prop:interp})
\begin{equation}\label{lt0:eq:Imove}
 \sigma\cdot\mathcal I(N,u;\bar s)=\mathcal I\bigl(N,(\sigma\cdot u_a)_a;\bar s\bigr)\qquad(u=(u_a)_a\text{ points}).
\end{equation}
\emph{Step 1: a renaming of $Z$.} Let $Z$ depend on the finite set $I$, so $Z=\zeta\circ\omega_I$ with $\omega_I=\omega|_I\in\Omega_I$ and a map $\zeta$ on the finite set $\Omega_I$. The coordinates of $\omega$ are independent and uniform, so $\omega_I$ is uniform on $\Omega_I$. Put $M=|\Omega_I|$, $q'=M(q_j+1)$ and $f'=f^{(q')}_0=(q'-2,0)$; as $q'>q_j$, $f'\ne f^{(q_j)}_l=(q_j-2,l)$ for all $l\in\N$.

Let $\beta:\Z/q'\Z\to\Omega_I$ be a map whose fibres have $q_j+1$ elements. Then $\beta\circ S^{(q')}_0$ is uniform on $\Omega_I$ and depends on $\{f'\}$. By (H2) of Lemma~\ref{md:lem:hom} there is $\tau\in\mathcal G$ with $\tau\cdot\omega_I=\beta\circ S^{(q')}_0$, and
\[
 Z':=\tau\cdot Z=\zeta\circ\omega_I\circ\tau^{-1}=\zeta\circ\beta\circ S^{(q')}_0
\]
depends on $\{f'\}$ and has the law of $Z$ ($\tau$ preserves the measure).

\emph{Step 2: moving $(E_1,E_2,Z)$ to $(S_{e_0},S_{e_1},Z')$.} $(E_1,E_2)$ and $(S_{e_0},S_{e_1})$ are uniform on $R_j^2$; the first is independent of $Z$, the second of $Z'$ (they depend on the disjoint sets $\{f^{(q_j)}_0,f^{(q_j)}_2\}$ and $\{f'\}$). Hence $(E_1,E_2,Z)$ and $(S_{e_0},S_{e_1},Z')$ have the same joint law, and (H2) of Lemma~\ref{md:lem:hom} gives $\sigma\in\mathcal G$ with
\[
 \sigma\cdot E_1=S_{e_0},\qquad \sigma\cdot E_2=S_{e_1},\qquad \sigma\cdot Z=Z'.
\]
For $v\in\Z$, $E_1+vE_2$ and $E_2$ are uniform (Lemma~\ref{ex:lem:prob}(2)) and $\sigma\cdot(E_1+vE_2)=S_{e_0}+vS_{e_1}$. By the equivariance of $x$ and $G^\uparrow$ ((F1), Lemma~\ref{l2:lem:basic}(2)),
\begin{equation}\label{lt0:eq:Xmove}
 \sigma\cdot\mathcal X_{x,\varrho}(E_1,E_2;v)=x(S_{e_0}+vS_{e_1})\boxplus\varrho\cdot G^\uparrow(S_{e_1})=X^\circ_v .
\end{equation}
If $y\in\mathcal C_Z$ and $h\in\mathcal G_{Z'}$, then $\sigma^{-1}h\sigma\cdot Z=\sigma^{-1}h\cdot Z'=Z$, so $\sigma^{-1}h\sigma\in\mathcal G_Z$ and $h\cdot(\sigma\cdot y)=\sigma\cdot(\sigma^{-1}h\sigma\cdot y)=\sigma\cdot y$; thus $\sigma\cdot y\in\mathcal C_{Z'}$.

(\ref{lt0:prop:lines:split}) By \eqref{lt0:eq:Imove}, \eqref{lt0:eq:Xmove} and Proposition~\ref{lt1:prop:std}(\ref{lc:inp:calc:split}) for $Z'$, $J=\{f'\}$ and the points $\sigma\cdot y_a\in\mathcal C_{Z'}$,
\[
 \begin{aligned}
 \sigma\cdot\mathcal I\bigl(N,(X_a\boxplus y_a)_a;\bar s\bigr)&=\mathcal I\bigl(N,(X^\circ_{c_a}\boxplus\sigma\cdot y_a)_a;\bar s\bigr)=\mathcal I\bigl(N,(X^\circ_{c_a})_a;\bar s\bigr)\boxplus\mathcal I\bigl(N,(\sigma\cdot y_a)_a;\bar s\bigr)\\
 &=\sigma\cdot\Bigl(\mathcal I\bigl(N,(X_a)_a;\bar s\bigr)\boxplus\mathcal I\bigl(N,(y_a)_a;\bar s\bigr)\Bigr).
 \end{aligned}
\]
As $\sigma$ is injective on points, (\ref{lt0:prop:lines:split}) follows.

(\ref{lt0:prop:lines:cent}) Step 2 with $Z$ constant gives $\sigma$ with $\sigma\cdot E_1=S_{e_0}$, $\sigma\cdot E_2=S_{e_1}$. Put $U=\mathcal I(N,\mathcal X_{x,\varrho}(E_1,E_2;\cdot);\bar s)$. By \eqref{lt0:eq:Imove}, \eqref{lt0:eq:Xmove} and Proposition~\ref{lt1:prop:std}(\ref{lc:inp:calc:cent}), $\sigma\cdot U$ is centred.

For an invariant point $w$, $\sigma\cdot w=w$ and $\langle U,w\rangle=\langle\sigma\cdot U,\sigma\cdot w\rangle=\langle\sigma\cdot U,w\rangle\le0$. So $U$ is centred.
\end{proof}

The projection and the subtraction at the node $6$ are Proposition~\ref{pj:prop:proj} (proved with Proposition~\ref{pj:inp:digit}) and Proposition~\ref{sx:inp:sub} of \S\ref{pj:ss:proj}.

As in \cite{AAC}, the proof of Proposition~\ref{lc:inp:calc} writes $H_G(\varphi)$ as $Y\boxplus C$ with $Y$ a point $Y_G(N,d)$ split by an opposite pair $(A,C)$ of centred points supported on a finite set, and the centring of $Y\boxplus C$ follows from the splitting. The reduction of the splitting and centring of the lines of lifts to Proposition~\ref{lc:inp:calc} follows \cite{AAC} and \cite[\S\S``Lifts and lines in the graded model'', ``Interpolation along a line'']{abcQ}: the interpolations of members are members, so $\pi_*$ commutes with them by (N4), and the computation is carried out in $\mathcal N$ with the interpolation formula of Proposition~\ref{wl:inp:field}(2); this formula rests on the line identity (Theorem~\ref{li:thm:line}), hence on Proposition~\ref{lo:inp:pres} and Proposition~\ref{ll:inp:int}.

The other properties of the calculus of lifts in \cite{AAC} are proved here: the comparison map $\pi_*$ is isometric, additive and preserves pairings on the closure of every set of points whose pairings with $V^G_d$ are eventually additive (Proposition~\ref{l4:prop:iso}, Lemma~\ref{l4:lem:cone}); the explicit digit points and digit cones are constructed in \S\ref{l5:sss:cone}; the uniqueness of lifts, the values of $\pi_*$ on lifts and the shear identity are Lemmas~\ref{l6:lem:uniq}, \ref{l6:lem:value}, \ref{l6:lem:core}, through the equivariance of the bundle and the orthogonality identity of \S\ref{l7:sss:gen} (Propositions~\ref{l7:prop:equiv}, \ref{l7:prop:orth}); the Gram matrix of the points $Y_G(N,d)$ is computed in \S\ref{l8:sss:gram}; and $\mathcal EG\in\operatorname{Lift}(1,1)$, the tightness of the points of weight $1$ and the supports of the points $H_G(\varphi)$ are Proposition~\ref{l9:prop:calc} of \S\ref{l9:sss:calc}.

The cases $m=1$ and $m=p$ of Lemma~\ref{l6:lem:core} give the order and the shift relations of lifts (Lemma~\ref{l3:lem:order}), with the bundle identity of Lemma~\ref{l3:lem:bundle}. Only Proposition~\ref{lt0:prop:lines} and Proposition~\ref{sx:inp:sub} with $N=\{\bar0,\bar2,\bar3\}$, $\bar s=\bar6$ or with arbitrary $N$ in Proposition~\ref{lt0:prop:lines}(\ref{lt0:prop:lines:split}) are used below.

The assertions $G^\uparrow\in\operatorname{Lift}(1,0)$ and $c\cdot x\in\operatorname{Lift}(c\varrho,c\gamma)$ $(c\ge0)$, which belong to the same calculus in \cite{AAC}, follow directly from the definitions; we prove them now.

\begin{lemma}[Scaling and the lift of $G$]\label{l2:lem:basic}
In the setting above, let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$ and $x\in\operatorname{Lift}(\varrho,\gamma)$.
\begin{enumerate}
\item For $c\ge0$, $c\cdot x\in\operatorname{Lift}(c\varrho,c\gamma)$.
\item $G^\uparrow\in\operatorname{Lift}(1,0)$; moreover $G\preceq\mathfrak p$ and $\|G(A)\|^2=j\,h(\eta)$ for $A\in\mathfrak E^{(j)}_P$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Preliminaries.} $(\mathfrak W',F)$ satisfies (PC1)--(PC3) (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}), and $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone} ($p\ge7$ by \eqref{lc:eq:adm}).

For $c>0$ and points $y,y'$ of a filtered space over $K$, ($\Phi$1) and Lemma~\ref{ex:lem:basic}(1) (whose proof uses only the metric and $\boxplus$) give $(c\cdot y)_{\ge a}=y_{\ge a/c}$, $c\cdot(y\boxplus y')=c\cdot y\boxplus c\cdot y'$ and $\operatorname{dist}(c\cdot y,c\cdot y')=c\operatorname{dist}(y,y')$.

Hence, for the comparison map $\pi$ (Definition~\ref{fr:def:comp}), $(\pi_*(c\cdot y))_{\ge a}=\pi(y_{\ge a/c})=(c\cdot\pi_*y)_{\ge a}$, so
\begin{equation}\label{l2:eq:pis}
 \pi_*(c\cdot y)=c\cdot\pi_*y .
\end{equation}
By (W2) of Definition~\ref{mp:def:wf} and Lemma~\ref{rp:lem:inner}(6), for a weight function $\gamma'$ and $c\ge0$, $B^{c\gamma'}_F(e_0)=\phi_*(c\cdot X^{\gamma'}_F(e_0))=c\cdot B^{\gamma'}_F(e_0)$; for $c=0$, $0\cdot y=0$ (Lemma~\ref{rp:lem:inner}(1)) and $\phi_*0=0$ give $B^0_F(e_0)=0$.

(1) \emph{The case $c=0$.} For every point $y$, $\|0\cdot y\|=0$ (Lemma~\ref{rp:lem:inner}(1)), so $0\cdot y=0$; thus $0\cdot x$ is the assignment $E\mapsto0$, and $(c\varrho,c\gamma)=(0,0)$. (F1): $0$ is a weight function; $g\cdot0=0$ ($g$ acts by an automorphism preserving normalized length, Lemma~\ref{rp:lem:inner}(6)) and $\langle0,y\rangle=0$. (F2): $0\cdot\mathfrak p=0$, and both sides of \eqref{iv:eq:Le} are $0\boxplus0$. (F3): $\langle0,G^\uparrow(L)\rangle=0=0\cdot j\,h(\eta)$. (F4): by Lemma~\ref{rp:lem:monotone}, $\pi_*0=\pi_*(0\cdot0)=0\cdot\pi_*0=0$, and by the preliminaries $0\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^0_F(e_0)=0\boxplus0=0$. (F5): all weights $\gamma_i$ vanish, $\Delta^{j+1}_{(0)}(L)=0$ ($\Gamma_0=0$ by Lemma~\ref{ex:lem:digit}(1), and $0\boxplus0=0$), and $0\simeq_{\Xi}0$ for every $\Xi$.

\emph{The case $c>0$.} (F1): $c\gamma$ is measurable and bounded on $[1,p)$; $g\cdot(c\cdot x(E))=c\cdot(g\cdot x(E))=c\cdot x(g\cdot E)$, and $c\cdot x(E)$ is centred (Lemma~\ref{ex:lem:basic}(3)). (F2): from $x\preceq\varrho\cdot\mathfrak p$, Lemma~\ref{ex:lem:basic}(1) gives $c\cdot x\preceq c\cdot(\varrho\cdot\mathfrak p)=(c\varrho)\cdot\mathfrak p$. (F3): $\langle c\cdot x(L),G^\uparrow(L)\rangle=c\varrho\,j\,h(\eta)$ (Lemma~\ref{rp:lem:inner}(1)). (F4): by \eqref{l2:eq:pis} and the preliminaries,
\[
 \pi_*\bigl(c\cdot x(S_{e_0})\bigr)=c\cdot\bigl(\varrho\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^\gamma_F(e_0)\bigr)=(c\varrho)\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^{c\gamma}_F(e_0).
\]
(F5): the weights of (F5) for $(c\varrho,c\gamma)$ are $c\gamma_i$. By Lemma~\ref{ex:lem:digit}(1), $\Gamma_{c\gamma_i}=c\cdot\Gamma_{\gamma_i}$, and with $c\cdot0=0$ and the preliminaries, $\Delta^{j+1}_{(c\gamma_i)}(L)=c\cdot\Delta^{j+1}_{(\gamma_i)}(L)$. For points $y,y',\Xi$ with $y\simeq_\Xi y'$ and $t\ge0$,
\[
 \operatorname{dist}\bigl(c\cdot y\boxplus t\cdot\Xi,\ c\cdot y'\boxplus t\cdot\Xi\bigr)=c\operatorname{dist}\bigl(y\boxplus\tfrac tc\cdot\Xi,\ y'\boxplus\tfrac tc\cdot\Xi\bigr),
\]
so $c\cdot y\simeq_\Xi c\cdot y'$. Applied to $y=x(L)$, $y'=\Delta^{j+1}_{(\gamma_i)}(L)$ and $\Xi=\Xi^{j+1}(L)$, this gives (F5).

(2) \emph{The case $j=0$.} $\mathfrak E^{(0)}_P$ consists of constant variables, so by (L1) $G(A)$ is invariant and centred, $\|G(A)\|^2=\langle G(A),G(A)\rangle\le0$, and $G(A)=0$; hence $G^\uparrow=0$, $G\preceq\mathfrak p$ (both sides of \eqref{iv:eq:Le} are $0\boxplus\mathfrak p(E')$), and (F1)--(F5) hold for $G^\uparrow$ with $(\varrho,\gamma)=(1,0)$: (F4) reads $\pi_*0=\pi_*0\boxplus0$, and in (F5) both sides are $0$ ($\Delta^1_{(0)}(L)=\Gamma_0(\delta_0(L))\boxplus0=0$, Lemma~\ref{ex:lem:digit}(1)). Let $j\ge1$.

\emph{$G\preceq\mathfrak p$ and the norm.} The proof of Lemma~\ref{sa:lem:ladder} at $i=j$ uses of the ladder only (L1), (L3), (L4), (L5) at $i$, of $(\eta,l)$ only $0<\eta<\frac14$, $2\le l$, $2l\le p$ (here \eqref{lc:eq:adm}), and of $(\mathfrak W'_P,F'_P)$, $D_P$ only density, (PC1)--(PC3), Proposition~\ref{ex:inp:dcone}, Lemmas~\ref{ex:lem:digit} and~\ref{ex:lem:quot} and Proposition~\ref{ex:prop:bd}(b), which hold for every dense filtered space with partition points; applied to $G$ it gives $\|G(A)\|^2=j\,h(\eta)$ $(A\in\mathfrak E^{(j)}_P)$ and $G\preceq\mathfrak p$.

(F1) for $G^\uparrow$: $0$ is a weight function; $g\cdot G^\uparrow(E)=G(g\cdot E^{[j]})=G((g\cdot E)^{[j]})$, and $G^\uparrow(E)$ is centred, by (L1).

(F2) for $G^\uparrow$: let $(E,E')$ be jointly uniform modulo $p^{j+1}$, $A=E^{[j]}$, $A'=E'^{[j]}$ and $e'=\delta_j(E')$. As $(E,E')$ is a bijective image of $(A,\delta_j(E),A',e')$, these four variables are jointly uniform; so $(A,A')$ is jointly uniform modulo $p^j$, $e'$ is independent of $(A,A')$, $(E+E')^{[j]}=A+A'$, and, by (PC2), $\mathfrak p(E')=\mathfrak p((A',e'))=\mathfrak p(A')\boxplus c$ with $c=\mathfrak p(e')$, centred and measurable with respect to $e'$ ((PC1), Lemma~\ref{ex:lem:basic}(2)).

For $B\in\{A+A',A\}$, $G(B)$ and $\mathfrak p(A')$ are measurable with respect to $(A,A')$; by Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{ex:lem:basic}(4),
\[
 G(B)\boxplus\mathfrak p(E')=\bigl(c\boxplus\mathfrak p(A')\bigr)\boxplus G(B)=c\boxplus\bigl(G(B)\boxplus\mathfrak p(A')\bigr).
\]
As $G(A+A')\boxplus\mathfrak p(A')=G(A)\boxplus\mathfrak p(A')$ ($G\preceq\mathfrak p$), $G^\uparrow(E+E')\boxplus\mathfrak p(E')=G^\uparrow(E)\boxplus\mathfrak p(E')$.

(F3): $\langle G^\uparrow(L),G^\uparrow(L)\rangle=\|G(L^{[j]})\|^2=j\,h(\eta)$.

(F4): by the preliminaries, $B^0_F(e_0)=0$, and $1\cdot y\boxplus0=y$ (Lemma~\ref{rp:lem:inner}(1),(2)).

(F5): let $L\in\mathfrak E^{(j+1)}_P$ and $A=L^{[j]}$; then $\delta_i(L)=\delta_i(A)$ for $i<j$. The weights of (F5) are $\gamma_i=\gamma_{\eta,l}[i<j]$. For weight functions $\beta_i$ $(i<j)$, the iterated sums with $\Gamma_0(\delta_j(L))=0$ (Lemma~\ref{ex:lem:digit}(1)) and $0\boxplus0=0$ give
\begin{equation}\label{l2:eq:trunc}
 \Delta^{j+1}_{(\beta_i[i<j])_{i\le j}}(L)=\Delta^j_{(\beta_i)_{i<j}}(A).
\end{equation}
By Remark~\ref{mp:rem:order}, $\Xi^{j+1}(L)=\Delta^{j+1}_{(j-i)_{i\le j}}(L)$ and $\Xi^j(A)=\Delta^j_{(j-1-i)_{i<j}}(A)$; by Lemma~\ref{ex:lem:digit}(2), $\mathfrak p(A)=\Delta^j_1(A)$. With \eqref{l2:eq:trunc} and Lemma~\ref{ex:lem:digit}(3) ($(j-i)=(j-1-i)+1$ for $i<j$),
\[
 \Xi^{j+1}(L)=\Delta^{j+1}_{((j-1-i)[i<j])_i}(L)\boxplus\Delta^{j+1}_{(1[i<j])_i}(L)=\Xi^j(A)\boxplus\mathfrak p(A),\qquad \Delta^{j+1}_{(\gamma_i)}(L)=\Delta^j_{\gamma_{\eta,l}}(A).
\]
The points $G(A)$ ((L1)), $\Delta^j_{\gamma_{\eta,l}}(A)$ and $\Xi^j(A)$ (Lemma~\ref{ex:lem:digit}(3)) are measurable with respect to $A$. By Lemma~\ref{ex:lem:boxY} there is $N$ with $\mathfrak p(A)\boxplus N=0$ such that these points are split by $(\mathfrak p(A),N)$. By (L4), $G(A)\simeq_{\Xi^j(A)}\Delta^j_{\gamma_{\eta,l}}(A)$, and Lemma~\ref{ex:lem:transfer} gives
\[
 G^\uparrow(L)=G(A)\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_{(\gamma_i)}(L).
\]
\end{proof}

\begin{lemma}[A bundle identity]\label{l3:lem:bundle}
Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ be a bundle over a filtered space $\mathfrak W$ over $K$ (Definition~\ref{mp:def:wf}), and $\gamma,\gamma'$ weight functions with $\gamma(\mu)\le\gamma'(\mu)$ for $\mu\in[1,p)$. Then
\[
 B^\gamma_F(e_0+e_1)\boxplus B^{\gamma'}_F(e_1)=B^\gamma_F(e_0)\boxplus B^{\gamma'}_F(e_1).
\]
\end{lemma}

\begin{proof}
$\phi_*$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)), so it suffices to prove the identity for the points $X^\gamma_F(d)$ of $\mathcal M_0$. Each $g\in G_p$ acts on $\mathcal M_0$ by an automorphism preserving normalized length; so $y\mapsto g\cdot y$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)) and preserves opposite pairs and splitting (Lemma~\ref{gm:lem:split}(6)).

\emph{Step 1.} Let $\delta=\max(\gamma'-\gamma,0)$, a weight function. Then $\gamma+\delta=\gamma'$ on $[1,p)$, so $m$-almost everywhere. By (W1), $X^{\gamma+\delta}_F(e_0)=X^\gamma_F(e_0)\boxplus X^\delta_F(e_0)$, and by (W3) and Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}\bigl(X^{\gamma+\delta}_F(e_0),X^{\gamma'}_F(e_0)\bigr)^2=\int\bigl((\gamma+\delta)^2+\gamma'^2-2(\gamma+\delta)\gamma'\bigr)\,dm=\int(\gamma+\delta-\gamma')^2\,dm=0 .
\]
Hence $X^{\gamma'}_F(e_0)=X^\gamma_F(e_0)\boxplus X^\delta_F(e_0)$. Applying the transposition $e_0\leftrightarrow e_1$ of $G_p$ and (X1),
\begin{equation}\label{l3:eq:split1}
 X^{\gamma'}_F(e_1)=X^\gamma_F(e_1)\boxplus X^\delta_F(e_1).
\end{equation}

\emph{Step 2.} For $c\in\{0,1\}$ let $g_c\in G_p$ be given by $g_c(e_0)=e_1$, $g_c(e_1)=e_0+ce_1$, $g_c(e_k)=e_k$ $(k\ge2)$. Then $g_c^{-1}(e_0)=e_1-ce_0$, $g_c^{-1}(e_1)=e_0$, so $e^*_0\circ g_c^{-1}=e^*_1-ce^*_0$. By (X3) for $X^\delta$, $(X^\delta_F(e_0),X^\delta_H(e^*_0))$ is an opposite pair, and by (W1), $X^\gamma_F(e_0)$, $X^\gamma_F(e_1)$ are split by it.

Applying $g_c$ and (X1): $n=X^\delta_F(e_1)$ and $n'_c=X^\delta_H(e^*_1-ce^*_0)$ are opposite, and $X^\gamma_F(e_1)$, $X^\gamma_F(e_0+ce_1)$ are split by $(n,n'_c)$. Lemma~\ref{gm:lem:assoc} with $u=X^\gamma_F(e_0+ce_1)$, $P=X^\gamma_F(e_1)$, and \eqref{l3:eq:split1} give
\begin{equation}\label{l3:eq:assoc}
 X^\gamma_F(e_0+ce_1)\boxplus X^{\gamma'}_F(e_1)=\bigl(X^\gamma_F(e_0+ce_1)\boxplus X^\gamma_F(e_1)\bigr)\boxplus X^\delta_F(e_1)\qquad(c\in\{0,1\}).
\end{equation}

\emph{Step 3.} $X^\gamma$ is a line-hyperplane system, so (X5) gives $X^\gamma_F(e_0+e_1)\boxplus X^\gamma_F(e_1)=X^\gamma_F(e_0)\boxplus X^\gamma_F(e_1)$. With \eqref{l3:eq:assoc} for $c=1$ and then for $c=0$,
\[
 X^\gamma_F(e_0+e_1)\boxplus X^{\gamma'}_F(e_1)=\bigl(X^\gamma_F(e_0)\boxplus X^\gamma_F(e_1)\bigr)\boxplus X^\delta_F(e_1)=X^\gamma_F(e_0)\boxplus X^{\gamma'}_F(e_1).\qedhere
\]
\end{proof}

\begin{lemma}[Order and shift]\label{l3:lem:order}
In the setting above, let $\varrho,\varrho'\ge0$, $\gamma,\gamma':\R\to\R_{\ge0}$ and $x\in\operatorname{Lift}(\varrho,\gamma)$.
\begin{enumerate}
\item\label{l3:lem:order:mono} If $x'\in\operatorname{Lift}(\varrho',\gamma')$, $\varrho\le\varrho'$ and $\gamma(\mu)\le\gamma'(\mu)$ for $\mu\in[1,p)$, then $x\preceq x'$.
\item\label{l3:lem:order:shift} If $\varrho\le\varrho'$, then $x(L+pL')\boxplus\varrho'\cdot G^\uparrow(L')=x(L)\boxplus\varrho'\cdot G^\uparrow(L')$ for $(L,L')$ jointly uniform modulo $p^{j+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B$ be the bundle of $\mathsf O$. (1) By (F1), $\gamma,\gamma'$ are weight functions, and Lemma~\ref{l3:lem:bundle} gives the bundle identity of Lemma~\ref{l6:lem:core} for $m=1$. Hence $x(E+E')\boxplus x'(E')=x(E)\boxplus x'(E')$ for all $(E,E')$ jointly uniform modulo $p^{j+1}$, which is \eqref{iv:eq:Le}.

(2) By Lemma~\ref{l2:lem:basic}(2) and~(1) with $c=\varrho'$, $x'=\varrho'\cdot G^\uparrow\in\operatorname{Lift}(\varrho',0)$. For $m=p$, $\bar m=0$ and $e_0+\bar me_1=e_0$, so the bundle identity of Lemma~\ref{l6:lem:core} holds trivially; that lemma gives the assertion.
\end{proof}

\begin{lemma}[Representatives of the nodes]\label{lc:lem:mod}
In the setting above, let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$ and $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$. Then $\mathcal X_{x,\varrho}(E_1,E_2;v)=\mathcal X_{x,\varrho}(E_1,E_2;v')$ for $v,v'\in\Z$ with $v\equiv v'\pmod p$.
\end{lemma}

\begin{proof}
For $c\in\Z$, $(E_1+cE_2,E_2)$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), and Lemma~\ref{l3:lem:order}(\ref{l3:lem:order:shift}) with $\varrho'=\varrho$, $(L,L')=(E_1+cE_2,E_2)$ gives
\[
 \mathcal X_{x,\varrho}(E_1,E_2;c+p)=x\bigl((E_1+cE_2)+pE_2\bigr)\boxplus\varrho\cdot G^\uparrow(E_2)=\mathcal X_{x,\varrho}(E_1,E_2;c).
\]
By induction, $\mathcal X_{x,\varrho}(E_1,E_2;c+pm)=\mathcal X_{x,\varrho}(E_1,E_2;c)$ for $m\in\N$. If $v'=v+pm$ with $m\ge0$, apply this to $c=v$; if $m<0$, apply it to $c=v'$ and $-m$.
\end{proof}

\begin{lemma}[Lines of a lift at integer nodes]\label{lc:lem:line}
In the setting above, let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$, $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$, $Z$ a variable depending on a finite set such that $(E_1,E_2)$ is independent of $Z$, $k\ge1$, $c_1,\dots,c_k\in\Z$ pairwise distinct modulo $p$, $s\in\Z$ with $\bar s\notin N=\{\bar c_1,\dots,\bar c_k\}$, and $y_1,\dots,y_k\in\mathcal C_Z$. Then, with $X_a=\mathcal X_{x,\varrho}(E_1,E_2;c_a)$ and the nodes $\bar c_a$,
\[
 \mathcal I\bigl(N,(X_a\boxplus y_a)_a;\bar s\bigr)=\mathcal I\bigl(N,(X_a)_a;\bar s\bigr)\boxplus\mathcal I\bigl(N,(y_a)_a;\bar s\bigr).
\]
\end{lemma}

\begin{proof}
Let $0\le r_a<p$ with $r_a\equiv c_a$ and $0\le s'<p$ with $s'\equiv s\pmod p$; so $\bar r_a=\bar c_a$, $\bar s'=\bar s\notin N$. By Lemma~\ref{lc:lem:mod}, $X_a=\mathcal X_{x,\varrho}(E_1,E_2;r_a)$. Both sides are formed from the same points at the same nodes, and Proposition~\ref{lt0:prop:lines}(\ref{lt0:prop:lines:split}) for $(r_a)_a$ and $s'$ gives the assertion.
\end{proof}

\begin{corollary}[Interpolation along a line]\label{lc:cor:line}
Let $P\in\mathcal P_J$, $p=P$, $l\in\Lambda$, $0\le j<n$, $k\ge1$, $c_1,\dots,c_k\in\Z$ pairwise distinct modulo $p$, $s\in\Z$ with $\bar s\notin\{\bar c_a\}$, $Z$ a variable depending on a finite set, $(E_1,E_2)$ jointly uniform modulo $p^n$, depending on a finite set and independent of $Z$, $y_1,\dots,y_k\in\mathcal C_Z\subseteq\mathcal P(\mathfrak W'_P)$, and $x(\sigma)=c_l\cdot G_{j+1}(E_1+\sigma E_2)\boxplus c_l\cdot G_j(E_2)$ $(\sigma\in\Z)$, with the maps $G_i$ of $T_{P,l}$. Then
\[
 \mathcal I^{c}_s\bigl((x(c_a)\boxplus y_a)_a\bigr)=\mathcal I^{c}_s\bigl((x(c_a))_a\bigr)\boxplus\mathcal I^{c}_s\bigl((y_a)_a\bigr).
\]
\end{corollary}

\begin{proof}
Let $(L_i,q_i)_i$ be the ladder $L^0_P$ of (IP1) on $D_P$, with width $\eta_0$ and parameter $l$; by Lemma~\ref{sa:lem:adm}(1),(2), $(\eta_0,l)$ satisfies \eqref{lc:eq:adm}. By (L7), $(L_j,L_{j+1},q_j)$ is a step at $(D_P,\eta_0,l)$; let $\mathsf O$ be its step datum, at $(D_P,\eta_0,l,L_j)$, and apply the setting above with $G=L_j$ ((L1)--(L6) at $i=j$).

By (St1), $L_{j+1}\in\operatorname{Lift}(1,\gamma_{\eta_0,l})$, and by Lemma~\ref{l2:lem:basic}(1), $x'=c_l\cdot L_{j+1}\in\operatorname{Lift}(c_l,c_l\gamma_{\eta_0,l})$ ($c_l=l(1-\frac{\eta_0}4)>0$). Put $A_a=E_a^{[j+1]}$ $(a=1,2)$. The pair $(A_1,A_2)$ is a function of $(E_1,E_2)$, uniform on $(\Z/p^{j+1}\Z)^2$ (the reduction map is a surjective homomorphism), so it is jointly uniform modulo $p^{j+1}$ and independent of $Z$.

For $\sigma\in\Z$, $(E_1+\sigma E_2)^{[j+1]}=A_1+\sigma A_2$ and $E_2^{[j]}=A_2^{[j]}$; by (IP1), $G_{j+1}(E_1+\sigma E_2)=L_{j+1}(A_1+\sigma A_2)$ and
\[
 G_j(E_2)=L_j(A_2^{[j]})=L_j^\uparrow(A_2),
\]
so $x(\sigma)=\mathcal X_{x',c_l}(A_1,A_2;\sigma)$. By the definition of $\mathcal I^c_s$ (\S\ref{zc:sss:zero}), the assertion is Lemma~\ref{lc:lem:line} for $x'$, $\varrho=c_l$, $(A_1,A_2)$ and $Z$.
\end{proof}

\begin{lemma}[Projected lifts and ladder points]\label{lc:lem:K}
Let $P\in\mathcal P_J$, $p=P$, $(\mathfrak W',F)$ and $D$ as in the setting above, $\eta,l$ satisfying \eqref{lc:eq:adm}, $(L_i,q_i)_i$ a ladder on $D$ with width $\eta$ and parameter $l$, $j\in\N$ and $\rho\ge1$. Then:
\begin{enumerate}
\item $L_j$ and $L_{j+1}$ are equivariant and centred, $L_j\preceq\mathfrak p$, $L_{j+1}\preceq\mathfrak p$, and $q_j$ is equivariant and centred with $q_j\preceq l(1+\frac\eta2)\cdot\mathfrak p$;
\item $\mathcal K_l(\rho\cdot q_j)$ is equivariant and centred, and $\mathcal K_l(\rho\cdot q_j)\preceq l\cdot L_{j+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathsf O$ be the step datum of the step $(L_j,L_{j+1},q_j)$ of (L7), and apply the setting above with $G=L_j$. By (St1), (St2),
\[
 L_{j+1}\in\operatorname{Lift}(1,\gamma_{\eta,l}),\qquad q_j\in\operatorname{Lift}(l(1+\frac\eta2),\tau_{\eta,l}).
\]

(1) (L1) gives the first assertion. (F1), (F2) for $L_{j+1}$ and $q_j$ give the others for them, with $1\cdot\mathfrak p=\mathfrak p$. If $j\ge1$, (F2) for $L_j$ as a lift for the step datum of $(L_{j-1},L_j,q_{j-1})$ gives $L_j\preceq\mathfrak p$; if $j=0$, $L_0=0$ and both sides of \eqref{iv:eq:Le} are $0\boxplus\mathfrak p(E')$.

(2) By Proposition~\ref{pj:prop:proj},
\[
 K=\mathcal K_l(\rho\cdot q_j)\in\operatorname{Lift}(l,\min(l,\rho\tau_{\eta,l})),
\]
so $K$ is equivariant and centred by (F1). By Lemma~\ref{l2:lem:basic}(1), $l\cdot L_{j+1}\in\operatorname{Lift}(l,l\gamma_{\eta,l})$. For $\mu\in I_{\eta,l}$, $\min(l,\rho\tau_{\eta,l}(\mu))\le l=l\gamma_{\eta,l}(\mu)$; for $\mu\notin I_{\eta,l}$, $\tau_{\eta,l}(\mu)=0$ (Remark~\ref{fr:rem:step}), so
\[
 \min(l,\rho\tau_{\eta,l}(\mu))=0\le l\gamma_{\eta,l}(\mu).
\]
Lemma~\ref{l3:lem:order}(\ref{l3:lem:order:mono}) with $\varrho=\varrho'=l$ gives $K\preceq l\cdot L_{j+1}$.
\end{proof}

\subsection{Explicit digit points and digit cones}\label{l5:sss:cone}
We construct the explicit digit points and the digit cones of a step datum and prove the properties of them that enter the comparison of lifts through Proposition~\ref{l4:prop:iso} and Lemma~\ref{l4:lem:cone}: the calculus of points with a linear pairing on a set of split points (Lemma~\ref{l5:lem:lin}), the invariance of the sums of the values of $G^\uparrow$ under invertible changes of jointly uniform variables and their pairings with partition points (Lemma~\ref{l5:lem:G}), the linearity and supports of the explicit digit points (Lemma~\ref{l5:lem:explicit}), the stability of the digit cones under $\boxplus$ and scaling (Lemma~\ref{l5:lem:closed}), and the upper bound of the pairing with $V^G_d$ on a digit cone with its value at the explicit digit points (Proposition~\ref{l5:prop:upper}).

We work in the setting of \S\ref{lc:sss:lift} and use the notation of \S\ref{fr:sss:step}, the opposite and split points of Lemma~\ref{gm:lem:split} with the associativity of Lemma~\ref{gm:lem:assoc}, the flat sets of \S\ref{gm:sss:model} (Lemma~\ref{gm:lem:flat}), the measurable points and (PC1)--(PC3) of Definition~\ref{ex:def:pcalc} with Lemmas~\ref{ex:lem:basic} and~\ref{ex:lem:joint}, the supports of \S\ref{id:sss:supp} with Corollary~\ref{id:cor:orth}, and the factor pairs $(\eta_I,\theta_I)$ of Lemmas~\ref{ex:lem:fpair} and~\ref{ex:inp:box}. By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, $(\mathfrak W',F)$ satisfies (PC1)--(PC3); it is dense.

\begin{lemma}[Split opposite pairs]\label{l5:lem:split}
Let $n,n'$ be opposite points and $x,z$ points split by $(n,n')$. Then $\langle z,x\boxplus n\rangle=\langle z,x\rangle+\langle z,n\rangle$.
\end{lemma}

\begin{proof}
By Lemma~\ref{gm:lem:split}(4), $x=(x\boxplus n)\boxplus n'$; by Lemma~\ref{rp:lem:inner}(3) and $\langle z,n'\rangle=-\langle z,n\rangle$ (Lemma~\ref{gm:lem:split}(2)),
\[
 \langle z,x\rangle\ge\langle z,x\boxplus n\rangle+\langle z,n'\rangle=\langle z,x\boxplus n\rangle-\langle z,n\rangle\ge\langle z,x\rangle .\qedhere
\]
\end{proof}

Let $\mathcal Q$ be a set of points containing $0$ and closed under $\boxplus$ and $t\cdot$ $(t\ge0)$. A point $y$ is \emph{$\mathcal Q$-linear with functional $\phi$} ($\phi:\mathcal Q\to\R$) if $y\in\mathcal Q$, $\langle z,y\rangle=\phi(z)$ for $z\in\mathcal Q$, and there is $y'\in\mathcal Q$ with $\langle z,y'\rangle=-\phi(z)$ for $z\in\mathcal Q$. For $\alpha\in\R$ put $\alpha^\pm=\max(\pm\alpha,0)$.

\begin{lemma}[Linear points]\label{l5:lem:lin}
Let $\mathcal Q$ be as above.
\begin{enumerate}
\item If $y,\tilde y\in\mathcal Q$ and $\langle z,y\rangle=\langle z,\tilde y\rangle$ for $z\in\mathcal Q$, then $y=\tilde y$.
\item Let $y$ be $\mathcal Q$-linear with functional $\phi$ and $y'$ as above. Then $y\boxplus y'=0$, every $z\in\mathcal Q$ is split by $(y,y')$, and for $u,u',z\in\mathcal Q$
\[
 \langle z,u\boxplus y\rangle=\langle z,u\rangle+\phi(z),\qquad (u\boxplus u')\boxplus y=u\boxplus(u'\boxplus y).
\]
\item If $y,\tilde y$ are $\mathcal Q$-linear with functionals $\phi,\psi$ and $t\ge0$, then $y\boxplus\tilde y$ and $t\cdot y$ are $\mathcal Q$-linear with functionals $\phi+\psi$ and $t\phi$, and $(u\boxplus y)\boxplus(u'\boxplus\tilde y)=(u\boxplus u')\boxplus(y\boxplus\tilde y)$ for $u,u'\in\mathcal Q$.
\item If $n,n'\in\mathcal Q$ are opposite and every $z\in\mathcal Q$ is split by $(n,n')$, then $\alpha^+\cdot n\boxplus\alpha^-\cdot n'$ is $\mathcal Q$-linear with functional $\alpha\langle\cdot,n\rangle$ $(\alpha\in\R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) With $z=y$ and $z=\tilde y$, $\|y\|^2=\langle y,\tilde y\rangle=\|\tilde y\|^2$, so $\operatorname{dist}(y,\tilde y)^2=\|y\|^2+\|\tilde y\|^2-2\langle y,\tilde y\rangle=0$ (Lemma~\ref{rp:lem:metric}(5)).

(2) With $z=y$ and $z=y'$: $\langle y,y'\rangle=-\phi(y)=-\|y\|^2$ and $\|y'\|^2=-\phi(y')=-\langle y',y\rangle=\|y\|^2$. By Lemma~\ref{rp:lem:inner}(3), $\|y\boxplus y'\|^2=\|y\|^2+\|y'\|^2+2\langle y,y'\rangle=0$, so $y\boxplus y'=0$. For $z\in\mathcal Q$, $\langle z,y\rangle+\langle z,y'\rangle=0$, so $z$ is split by $(y,y')$ (Lemma~\ref{gm:lem:split}(2)). Lemma~\ref{l5:lem:split} and Lemma~\ref{gm:lem:assoc} for the opposite pair $(y,y')$ give the two identities.

(3) $y\boxplus\tilde y,\ t\cdot y\in\mathcal Q$. By (2) for $\tilde y$ with $u=y$, $\langle z,y\boxplus\tilde y\rangle=\phi(z)+\psi(z)$. The point $y'$ is $\mathcal Q$-linear with functional $-\phi$ (with $y$ in the role of $y'$), likewise $\tilde y'$ with $-\psi$, and $\langle z,y'\boxplus\tilde y'\rangle=-\phi(z)-\psi(z)$. For $t\cdot y$ use $t\cdot y'$ and Lemma~\ref{rp:lem:inner}(1). By (2) and Lemma~\ref{rp:lem:inner}(2),
\[
 (u\boxplus y)\boxplus(u'\boxplus\tilde y)=((u\boxplus y)\boxplus u')\boxplus\tilde y=((u'\boxplus u)\boxplus y)\boxplus\tilde y=(u\boxplus u')\boxplus(y\boxplus\tilde y).
\]
(4) $n$ is $\mathcal Q$-linear with functional $\langle\cdot,n\rangle$ (take $y'=n'$; $\langle z,n'\rangle=-\langle z,n\rangle$ by Lemma~\ref{gm:lem:split}(2)), and $n'$ with $-\langle\cdot,n\rangle$ (take $y'=n$). Apply (3); $\alpha^+-\alpha^-=\alpha$.
\end{proof}

\emph{Odd coordinates and realizers.} Let $\iota_2(k)=2k$, $\iota_1(k)=2k+1$ and, for $\iota\in\{\iota_2,\iota_1\}$, $a\in V_j$ and $d\in\N$, $S_{\iota,a}=S^{(q_j)}_{\iota,a}$ and $I_\iota(d)=I^{(q_j)}_\iota(d)$ (\S\ref{mp:sss:defs}); so $S_a=S_{\iota_2,a}$, and $f_l=f^{(q_j)}_l$ is the factor of $S_l=S^{(q_j)}_l$. For $g\in\Gamma_j$ let $\rho^\iota(g)$ be the bijection of $\Omega$ which changes only the coordinates $\omega_{f_{\iota(k)}}$ $(k\in\N)$ and satisfies $S_{\iota(k)}(\rho^\iota(g)\omega)=\sum_ia_{ki}S_{\iota(i)}(\omega)$ with $g^{-1}(e_k)=\sum_ia_{ki}e_i$, as $\rho_j$ in \S\ref{fr:sss:step} with $\iota$ in place of $\iota_2$ (so $\rho^{\iota_2}=\rho_j$).

As there, $\rho^\iota(g)\in\mathcal G$ acts through the finite set of the $f_{\iota(k)}$ with $g(e_k)\ne e_k$ or $g^{-1}(e_k)\ne e_k$, through $I_\iota(d)$ if $g$ is a $d$-block, and
\begin{equation}\label{l5:eq:rho}
 \rho^\iota(g)\cdot S_{\iota,a}=S_{\iota,ga}\qquad(a\in V_j).
\end{equation}
For $l\in\N$ the variable $S_{\iota(l)}$ is a bijective function of $\omega_{f_{\iota(l)}}$, so $\mathfrak p(S_{\iota(l)})=\eta_{\{f_{\iota(l)}\}}$.

\begin{definition}[Explicit digit points, shears and digit cones]\label{l5:def:cone}
Let $\iota\in\{\iota_2,\iota_1\}$, $g\in\Gamma_j$, $d\in\N$, and let $\beta:\N\to\R$ have finite support.
\begin{enumerate}
\item For $l\in\N$ put $n_{\iota,g,l}=\rho^\iota(g)\cdot\eta_{\{f_{\iota(l)}\}}=\mathfrak p(S_{\iota,g(e_l)})$ (by \eqref{l5:eq:rho} and Lemma~\ref{ex:lem:basic}(2)) and $n'_{\iota,g,l}=\rho^\iota(g)\cdot\theta_{\{f_{\iota(l)}\}}$. Let $\mathcal Q_{\iota,g}$ be the set of points split by $(n_{\iota,g,l},n'_{\iota,g,l})$ for every $l\in\N$. The \emph{explicit digit point} is
\[
 v_\iota(g,\beta)=\mathop{\boxplus}_{l\in\operatorname{supp}\beta}\bigl(\beta(l)^+\cdot n_{\iota,g,l}\boxplus\beta(l)^-\cdot n'_{\iota,g,l}\bigr),
\]
the iterated sum in any order (Lemma~\ref{l5:lem:explicit}(2)).
\item A \emph{shear} for $d$ is an element $\sigma\in\mathcal G$ acting through $I_{\iota_2}(d)\cup I_{\iota_1}(d)$ with $\sigma\cdot S_{2l}=S_{2l}+S_{2l+1}$ and $\sigma\cdot S_{2l+1}=S_{2l+1}$ for $l<d$. Shears exist: the map $\tau:\omega\mapsto\omega'$ with $\omega'_{f_{2l}}$ the representative of $S_{2l}(\omega)+S_{2l+1}(\omega)$ $(l<d)$ and $\omega'_f=\omega_f$ otherwise is a permutation of $\Omega$ acting through these factors, so $\sigma=\tau^{-1}\in\mathcal G$ (as for $\rho_j$ in \S\ref{fr:sss:step}), and $\sigma\cdot S_{2l}=S_{2l}\circ\tau=S_{2l}+S_{2l+1}$, $\sigma\cdot S_{2l+1}=S_{2l+1}\circ\tau=S_{2l+1}$.
\item The \emph{digit cone} $\mathcal K_d(g,\beta)$ is the set of points $u$ such that
\begin{enumerate}
\item[(K1)] $u$ is supported on a finite set $I$ of factors with $f_{2l+1}\notin I$ for all $l\in\N$;
\item[(K2)] $u$ is split by $(\eta_{I_{\iota_2}(d)},\theta_{I_{\iota_2}(d)})$;
\item[(K3)] $\sigma\cdot\bigl(u\boxplus v_{\iota_1}(g,\beta)\bigr)=u\boxplus v_{\iota_1}(g,\beta)$ for every shear $\sigma$ for $d$.
\end{enumerate}
\end{enumerate}
For $\iota$, $g$ and a finite set $s\subset\N$ put $V_\iota(g,s)=\boxplus_{l\in s}G^\uparrow(S_{\iota,g(e_l)})$; so $V^G_d=V_{\iota_2}(1,\{0,\dots,d-1\})$.
\end{definition}

In (K3) the point $v_{\iota_1}(g,\beta)$ uses the odd coordinates, while $u$ and $V^G_d$ use the even ones. Put $m_G=j\,h(\eta)$.

\begin{lemma}[Values of $G^\uparrow$]\label{l5:lem:G}
Let $x=G^\uparrow$.
\begin{enumerate}
\item $x$ is equivariant and centred, $x\preceq x$, $x\preceq\mathfrak p$, $x(uE)=x(E)$ for $u\in R_j^\times$, and $\langle\mathfrak p(E),x(E)\rangle=m_G$, for $E\in\mathfrak E^{(j+1)}_P$. If $(E,E')$ is jointly uniform modulo $q_j$ and $n\in\N$, then $x(E+nE')\boxplus x(E')=x(E)\boxplus x(E')$.
\item Let $Z=(Z_\alpha)_{\alpha<r}$ be jointly uniform modulo $q_j$. The points $x(Z_\alpha)$ lie in a flat set of centred points measurable with respect to $Z$; the iterated sum $X(Z)=\boxplus_{\alpha<r}x(Z_\alpha)$ does not depend on the order of summation; it is centred; and $\langle X(Z),w\rangle=\langle x(Z_\alpha),w\rangle$ for $\alpha<r$ and $w$ measurable with respect to $Z_\alpha$.
\item In (2), $X(MZ)=X(Z)$ for $M\in GL_r(R_j)$, where $(MZ)_\alpha=\sum_\beta M_{\alpha\beta}Z_\beta$.
\item If $g$ is a $d$-block, then $V_\iota(g,\{0,\dots,d-1\})=V_\iota(1,\{0,\dots,d-1\})$ for $\iota\in\{\iota_2,\iota_1\}$.
\item $\bigl(\mathop{\boxplus}_{l<d}x(S_{2l}+S_{2l+1})\bigr)\boxplus\eta_{I_{\iota_2}(d)}=V_{\iota_1}(1,\{0,\dots,d-1\})\boxplus\eta_{I_{\iota_2}(d)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $j=0$, $G=0$ (proof of Lemma~\ref{l2:lem:basic}(2)), $x=0$ and $m_G=0$. Then $g\cdot0=0$ and $\langle0,y\rangle=0$ (Lemma~\ref{rp:lem:inner}(1),(6)), so $x$ is equivariant and centred; for $y\in\{x,\mathfrak p\}$ both sides of \eqref{iv:eq:Le} are $0\boxplus y(E')$, so $x\preceq x$ and $x\preceq\mathfrak p$; $x(uE)=0=x(E)$, $\langle\mathfrak p(E),0\rangle=0=m_G$, and
\[
 x(E+nE')\boxplus x(E')=0\boxplus0=x(E)\boxplus x(E').
\]

By $0\boxplus0=0$ (Lemma~\ref{rp:lem:inner}(2)), every iterated sum of the points $x(\cdot)=0=G^\uparrow(\cdot)$ is $0$; hence $X(Z)=X(MZ)=0$, $\langle X(Z),w\rangle=0=\langle x(Z_\alpha),w\rangle$,
\[
 V_\iota(g,\{0,\dots,d-1\})=0=V_\iota(1,\{0,\dots,d-1\}),
\]
and both sides of (5) are $0\boxplus\eta_{I_{\iota_2}(d)}$. The flat set in (2) is obtained as in the proof of (2) below, which uses only that each $x(Z_\alpha)$ is centred and measurable with respect to $Z_\alpha$. Let $j\ge1$.

(1) By Lemma~\ref{l2:lem:basic}(2), $x\in\operatorname{Lift}(1,0)$, so $x$ is equivariant and centred and $x\preceq1\cdot\mathfrak p=\mathfrak p$. For $(E,E')$ jointly uniform modulo $q_j$, $(E^{[j]},E'^{[j]})$ is jointly uniform modulo $p^j$ and $(E+E')^{[j]}=E^{[j]}+E'^{[j]}$, so (L3) gives $x\preceq x$; $(uE)^{[j]}=\bar uE^{[j]}$ with $\bar u=u\bmod p^j$ a unit, so (L2) gives $x(uE)=x(E)$.

Let $A=E^{[j]}$, $c=\mathfrak p(\delta_j(E))$; as in the proof of Lemma~\ref{l2:lem:basic}(2), $A,\delta_j(E)$ are independent and $\mathfrak p(E)=\mathfrak p(A)\boxplus c=c\boxplus\mathfrak p(A)$ (PC2). The second identity of (PC3) for $(Z,Z')=(\delta_j(E),A)$ and the points $(0,c,G(A),\mathfrak p(A))$ ($0$, $c$, $0\boxplus c=c$ centred by (PC1)) and (L5) give $\langle x(E),\mathfrak p(E)\rangle=\langle0\boxplus G(A),c\boxplus\mathfrak p(A)\rangle=\langle0,c\rangle+\langle G(A),\mathfrak p(A)\rangle=m_G$.

For the last assertion we use induction on $n$; for $n=0$ both sides agree. As $(E+nE',E')$ is jointly uniform modulo $q_j$ (a bijective image of $(E,E')$), $x\preceq x$ for it and the induction hypothesis give
\[
 x(E+(n+1)E')\boxplus x(E')=x\bigl((E+nE')+E'\bigr)\boxplus x(E')=x(E+nE')\boxplus x(E')=x(E)\boxplus x(E').
\]

(2) For $\alpha<r$, $Z_\alpha$ is independent of $(Z_{\alpha+1},\dots,Z_{r-1})$. The point $x(Z_\alpha)$ is measurable with respect to $Z_\alpha$ ($h\cdot Z_\alpha=Z_\alpha$ gives $h\cdot x(Z_\alpha)=x(Z_\alpha)$) and centred, and $\mathcal K_\alpha=\{t\cdot x(Z_\alpha):t\ge0\}$ is a flat set of centred points measurable with respect to $Z_\alpha$ (Lemma~\ref{rp:lem:inner}(1),(2), Lemma~\ref{ex:lem:basic}(2),(3)).

Lemma~\ref{ex:lem:joint} gives a flat set $\mathcal L$ of centred points containing all $x(Z_\alpha)$; by Lemma~\ref{gm:lem:flat}, any two iterated sums of the $x(Z_\alpha)$, each taken once, coincide, and they lie in $\mathcal L$.

For $w$ measurable with respect to $Z_\alpha$ write $X(Z)=R\boxplus x(Z_\alpha)$ with $R$ the sum of the other terms, centred and measurable with respect to $Z^\alpha=(Z_\beta)_{\beta\ne\alpha}$, which is independent of $Z_\alpha$; the second identity of (PC3) for $(Z^\alpha,Z_\alpha)$ and the points $(R,0,x(Z_\alpha),w)$ gives $\langle X(Z),0\boxplus w\rangle=\langle R,0\rangle+\langle x(Z_\alpha),w\rangle$, and $0\boxplus w=w$.

(3) $R_j=\Z/p^{j+1}\Z$ is a local ring with maximal ideal $pR_j$, and every element of $R_j$ is the image of some $n\in\N$. Let $E_{ab}(n)=1+n\,e_{ab}$ $(a\ne b,\ n\in\N)$ and $\operatorname{diag}(u)$ $(u\in(R_j^\times)^r)$. Every $M\in GL_r(R_j)$ is a product of such matrices (the empty product for $r=0$). The inverses $E_{ab}(n)^{-1}=E_{ab}(n')$ $(n'\equiv-n)$ and $\operatorname{diag}(u)^{-1}=\operatorname{diag}(u^{-1})$ are of the same form.

We use induction on $r$; for $r=1$, $M=\operatorname{diag}(M_{00})$. Let $r\ge2$. The column $0$ of $M$ has an entry $M_{a0}\in R_j^\times$ (otherwise $\det M\in pR_j$, by expansion along the column $0$); if $M_{00}\in pR_j$, then $E_{0a}(1)M$ has the unit $M_{00}+M_{a0}$ at $(0,0)$; a diagonal matrix makes it $1$, and matrices $E_{a0}(n_a)$ with $n_a\equiv-M_{a0}$ clear the column $0$. This gives a product $P$ of such matrices with
\[
 PM=\begin{pmatrix}1&v\\0&M'\end{pmatrix},\qquad M'\in R_j^{(r-1)\times(r-1)},\qquad \det M'=\det(PM)\in R_j^\times .
\]
By the induction hypothesis $M'\in GL_{r-1}(R_j)$ is a product of matrices $E_{ab}(n)$, $\operatorname{diag}(u')$ of size $r-1$ (indices $1,\dots,r-1$), so $\operatorname{diag}(1,M')$ is the product of the corresponding $E_{ab}(n)$ $(1\le a,b<r)$ and $\operatorname{diag}(1,u')$. As $E_{0b}(n)E_{0b'}(n')=1+ne_{0b}+n'e_{0b'}$ for $b,b'\ge1$,
\[
 M=P^{-1}\operatorname{diag}(1,M')\begin{pmatrix}1&v\\0&1\end{pmatrix}=P^{-1}\operatorname{diag}(1,M')\prod_{b=1}^{r-1}E_{0b}(n_b),\qquad n_b\equiv v_b ,
\]
and $P^{-1}$ is a product of such matrices. It therefore suffices to show: if $W=MZ$ with $M$ invertible and $X(W)=X(Z)$, then $X(\operatorname{diag}(u)W)=X(Z)$ and $X(E_{ab}(n)W)=X(Z)$. $W$ and these variables are jointly uniform (bijective images of $Z$). By (1), $x(u_\alpha W_\alpha)=x(W_\alpha)$, which gives the first identity.

For the second let $W'=E_{ab}(n)W$, so $W'_a=W_a+nW_b$ and $W'_\alpha=W_\alpha$ $(\alpha\ne a)$. By (2) for $W$ and for $W'$, with $R=\boxplus_{\alpha\ne a,b}x(W_\alpha)$ and (1) for the jointly uniform pair $(W_a,W_b)$,
\[
 X(W')=\bigl(x(W_a+nW_b)\boxplus x(W_b)\bigr)\boxplus R=\bigl(x(W_a)\boxplus x(W_b)\bigr)\boxplus R=X(W)=X(Z).
\]
(4) For a $d$-block $g$, $S_{\iota,g(e_l)}=\sum_{k<d}g(e_l)_kS_{\iota(k)}$ $(l<d)$, and the matrix $M=(g(e_l)_k)_{l,k<d}$ is invertible ($g$ maps $\sum_{k<d}R_je_k$ injectively, hence bijectively, into itself). Apply (3) to $Z=(S_{\iota(k)})_{k<d}$, which is jointly uniform.

(5) Let $a_l=x(S_{2l}+S_{2l+1})$, $c_l=x(S_{2l+1})$ and $b_l=\mathfrak p(S_{2l})$, measurable with respect to $T_l=(S_{2l},S_{2l+1})$; the $T_l$ depend on disjoint sets of factors, hence are jointly independent. By $x\preceq\mathfrak p$ for the jointly uniform pair $(S_{2l+1},S_{2l})$, $a_l\boxplus b_l=c_l\boxplus b_l$.

The points $a_l,b_l,c_l$ are centred, and so is $c_l\boxplus b_l$: for invariant $w$, (PC3) for $(S_{2l+1},S_{2l})$ and $(c_l,0,b_l,w)$ gives $\langle c_l\boxplus b_l,w\rangle=\langle b_l,w\rangle\le0$. By (PC2) and $\eta_I=\mathfrak p(\omega_I)$ ($\omega_{I_{\iota_2}(d)}$ is a bijective function of $(S_{2l})_{l<d}$), $\eta_{I_{\iota_2}(d)}=\boxplus_{l<d}b_l$.

For $0\le l\le d$ and $z\in\{a,c\}$ put $A^z_l=\boxplus_{l\le l'<d}z_{l'}$, $B_l=\boxplus_{l\le l'<d}b_{l'}$ and $D^z_l=\boxplus_{l\le l'<d}(z_{l'}\boxplus b_{l'})$, so $A^z_l=z_l\boxplus A^z_{l+1}$, $B_l=b_l\boxplus B_{l+1}$, $D^z_l=(z_l\boxplus b_l)\boxplus D^z_{l+1}$ for $l<d$ and $A^z_d=B_d=D^z_d=0$. We show $A^z_l\boxplus B_l=D^z_l$ by downward induction on $l$; for $l=d$, $0\boxplus0=0$ (Lemma~\ref{rp:lem:inner}(2)).

Let $l<d$. $T_l$ is independent of $T_{>l}=(T_{l'})_{l'>l}$; $z_l$, $b_l$ are measurable with respect to $T_l$, and $z_l$, $b_l$, $z_l\boxplus b_l$ are centred ($a_l\boxplus b_l=c_l\boxplus b_l$); $A^z_{l+1}$, $B_{l+1}$ are measurable with respect to $T_{>l}$ (Lemma~\ref{ex:lem:basic}(2)). The third identity of (PC3) for $(T_l,T_{>l})$ and $(x,x',y,y')=(z_l,b_l,A^z_{l+1},B_{l+1})$, and the induction hypothesis, give
\[
 A^z_l\boxplus B_l=(z_l\boxplus A^z_{l+1})\boxplus(b_l\boxplus B_{l+1})=(z_l\boxplus b_l)\boxplus(A^z_{l+1}\boxplus B_{l+1})=(z_l\boxplus b_l)\boxplus D^z_{l+1}=D^z_l .
\]
For $l=0$, with $D^a_0=D^c_0$ (as $a_{l'}\boxplus b_{l'}=c_{l'}\boxplus b_{l'}$),
\[
 \Bigl(\mathop{\boxplus}_{l<d}a_l\Bigr)\boxplus\Bigl(\mathop{\boxplus}_{l<d}b_l\Bigr)=\mathop{\boxplus}_{l<d}(a_l\boxplus b_l)=\mathop{\boxplus}_{l<d}(c_l\boxplus b_l)=\Bigl(\mathop{\boxplus}_{l<d}c_l\Bigr)\boxplus\Bigl(\mathop{\boxplus}_{l<d}b_l\Bigr),
\]
the sums in increasing order of $l$; by (2) the first factors are the sums of the assertion.
\end{proof}

\begin{lemma}[Explicit digit points]\label{l5:lem:explicit}
Let $\iota\in\{\iota_2,\iota_1\}$, $g\in\Gamma_j$, and $\beta,\beta':\N\to\R$ with finite supports.
\begin{enumerate}
\item $\mathcal Q_{\iota,g}$ is closed and contains $0$; it is closed under $\boxplus$ and $t\cdot$ $(t\ge0)$; $n_{\iota,g,l}\boxplus n'_{\iota,g,l}=0$. If $y$ is supported on a finite set $J$ of factors and either $f_{\iota(l)}\notin J$ for all $l\in\N$ or $J=\{f_{\iota(k)}\}$ for some $k$, then $\rho^\iota(g)\cdot y\in\mathcal Q_{\iota,g}$.

In particular $n_{\iota,g,l},n'_{\iota,g,l}\in\mathcal Q_{\iota,g}$, $G^\uparrow(S_{\iota,g(e_k)})\in\mathcal Q_{\iota,g}$ $(k,l\in\N)$, and $u\in\mathcal Q_{\iota,g}$ for every $u$ supported on a finite set $I$ with $f_{\iota(l)}\notin I$ $(l\in\N)$.
\item $v_\iota(g,\beta)$ does not depend on the order of summation, and it is $\mathcal Q_{\iota,g}$-linear with functional $z\mapsto\sum_l\beta(l)\langle z,n_{\iota,g,l}\rangle$; $v_\iota(g,\beta+\beta')=v_\iota(g,\beta)\boxplus v_\iota(g,\beta')$, $v_\iota(g,c\beta)=c\cdot v_\iota(g,\beta)$ $(c\ge0)$.
\item If $g$ is a $d$-block and $\operatorname{supp}\beta\subseteq\{0,\dots,d-1\}$, then $v_\iota(g,\beta)$ is supported on $I_\iota(d)$, and so is $V_\iota(g,\{0,\dots,d-1\})$.
\item For a finite set $s\supseteq\operatorname{supp}\beta$, $\langle V_\iota(g,s),v_\iota(g,\beta)\rangle=m_G\sum_l\beta(l)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put
\[
 h=\rho^\iota(g),\qquad \eta_l=\eta_{\{f_{\iota(l)}\}},\qquad \theta_l=\theta_{\{f_{\iota(l)}\}}.
\]
$h$ acts by an automorphism preserving normalized length, so it commutes with $\boxplus$, $t\cdot$ and preserves pairings, and $h\cdot z$ is split by $(h\cdot n,h\cdot n')$ if and only if $z$ is split by $(n,n')$ (Lemma~\ref{gm:lem:split}(6), Lemma~\ref{rp:lem:inner}(6)).

(1) The first assertions follow from Lemma~\ref{gm:lem:split}(3) for each pair, and $n_{\iota,g,l}\boxplus n'_{\iota,g,l}=h\cdot(\eta_l\boxplus\theta_l)=0$ (Lemma~\ref{ex:lem:fpair}(1)). Let $y$ be supported on $J$ and $l\in\N$. If $f_{\iota(l)}\notin J$, $y$ is split by $(\eta_l,\theta_l)$ by Lemma~\ref{ex:lem:fpair}(3); if $J=\{f_{\iota(l)}\}$, by Lemma~\ref{ex:inp:box}.

So $y$ is split by every $(\eta_l,\theta_l)$, and $h\cdot y\in\mathcal Q_{\iota,g}$. This applies to $\eta_l,\theta_l$ ($J=\{f_{\iota(l)}\}$, Lemma~\ref{ex:lem:fpair}(1)); to $G^\uparrow(S_{\iota(k)})$, which is measurable with respect to $S_{\iota(k)}$, hence supported on $\{f_{\iota(k)}\}$, with $h\cdot G^\uparrow(S_{\iota(k)})=G^\uparrow(S_{\iota,g(e_k)})$ (equivariance and \eqref{l5:eq:rho}); and to $u$ with $J=I$: $h^{-1}$ acts through a finite set of factors $f_{\iota(k)}$, disjoint from $I$, so $h^{-1}\cdot u=u$ and $u=h\cdot u$.

(2) By (1) and Lemma~\ref{l5:lem:lin}(4) applied to the pairs $(n_{\iota,g,l},n'_{\iota,g,l})$, each summand is $\mathcal Q_{\iota,g}$-linear with functional $\beta(l)\langle\cdot,n_{\iota,g,l}\rangle$; by Lemma~\ref{l5:lem:lin}(3) every iterated sum is $\mathcal Q_{\iota,g}$-linear with the stated functional, and by Lemma~\ref{l5:lem:lin}(1) all of them coincide.

The same argument applies to $v_\iota(g,\beta)\boxplus v_\iota(g,\beta')$ and $v_\iota(g,\beta+\beta')$, and to $c\cdot v_\iota(g,\beta)$ and $v_\iota(g,c\beta)$, which have the same functionals.

(3) $h$ acts through $I_\iota(d)$, and $\eta_l,\theta_l$ are supported on $\{f_{\iota(l)}\}\subseteq I_\iota(d)$ for $l<d$; so $n_{\iota,g,l},n'_{\iota,g,l}$ are supported on $I_\iota(d)$ (before Lemma~\ref{ex:inp:box}). The points supported on $I_\iota(d)$ are closed under $\boxplus$ and $t\cdot$ ($\mathcal G$ commutes with them). For $l<d$, $S_{\iota,g(e_l)}$ depends on $I_\iota(d)$, so $G^\uparrow(S_{\iota,g(e_l)})$ is supported on $I_\iota(d)$.

(4) $V=V_\iota(g,s)\in\mathcal Q_{\iota,g}$ by (1). By (2), $\langle V,v_\iota(g,\beta)\rangle=\sum_l\beta(l)\langle V,\mathfrak p(S_{\iota,g(e_l)})\rangle$. The family $(S_{\iota,g(e_l)})_{l\in s}$ is jointly uniform ($h$ maps $(S_{\iota(l)})_{l\in s}$ to it), and $\mathfrak p(S_{\iota,g(e_l)})$ is measurable with respect to $S_{\iota,g(e_l)}$; Lemma~\ref{l5:lem:G}(2),(1) give $\langle V,\mathfrak p(S_{\iota,g(e_l)})\rangle=\langle G^\uparrow(S_{\iota,g(e_l)}),\mathfrak p(S_{\iota,g(e_l)})\rangle=m_G$ for $l\in s$.
\end{proof}

\begin{lemma}[Stability of digit cones]\label{l5:lem:closed}
Let $g\in\Gamma_j$, $d\in\N$, and $\beta,\beta'$ with finite supports. Then $u\boxplus u'\in\mathcal K_d(g,\beta+\beta')$ for $u\in\mathcal K_d(g,\beta)$, $u'\in\mathcal K_d(g,\beta')$, and $c\cdot u\in\mathcal K_d(g,c\beta)$ for $c\ge0$.
\end{lemma}

\begin{proof}
(K1): if $u,u'$ are supported on $I,I'$, then $u\boxplus u'$ and $c\cdot u$ are supported on $I\cup I'$, resp.\ $I$, as elements of $\mathcal G$ commute with $\boxplus$ and $t\cdot$. (K2): Lemma~\ref{gm:lem:split}(3) for $(\eta_{I_{\iota_2}(d)},\theta_{I_{\iota_2}(d)})$, which is opposite by Lemma~\ref{ex:lem:fpair}(1). (K3): put $v=v_{\iota_1}(g,\beta)$, $v'=v_{\iota_1}(g,\beta')$.

By (K1) and Lemma~\ref{l5:lem:explicit}(1), $u,u'\in\mathcal Q_{\iota_1,g}$; by Lemma~\ref{l5:lem:explicit}(2) and Lemma~\ref{l5:lem:lin}(3),
\[
 (u\boxplus u')\boxplus v_{\iota_1}(g,\beta+\beta')=(u\boxplus u')\boxplus(v\boxplus v')=(u\boxplus v)\boxplus(u'\boxplus v'),
\]
and $c\cdot u\boxplus v_{\iota_1}(g,c\beta)=c\cdot(u\boxplus v)$ (Lemma~\ref{ex:lem:basic}(1)). A shear $\sigma$ commutes with $\boxplus$ and $t\cdot$; so (K3) for $u,u'$ gives (K3) for $u\boxplus u'$ and $c\cdot u$.
\end{proof}

\begin{proposition}[Upper bound on digit cones]\label{l5:prop:upper}
Let $g\in\Gamma_j$ be a $d$-block and $\beta:\N\to\R$ with $\operatorname{supp}\beta\subseteq\{0,\dots,d-1\}$. Then
\[
 \langle V^G_d,u\rangle\le m_G\sum_l\beta(l)\quad(u\in\mathcal K_d(g,\beta)),\qquad \langle V^G_d,v_{\iota_2}(g,\beta)\rangle=m_G\sum_l\beta(l).
\]
\end{proposition}

\begin{proof}
Put $[d]=\{0,\dots,d-1\}$, $x=G^\uparrow$, $V_2=V^G_d$, $V_1=V_{\iota_1}(1,[d])$, $I_2=I_{\iota_2}(d)$, $I_1=I_{\iota_1}(d)$, $v=v_{\iota_1}(g,\beta)$ and $w=u\boxplus v$. By Lemma~\ref{l5:lem:G}(4),
\[
 V_2=V_{\iota_2}(g,[d]),\qquad V_1=V_{\iota_1}(g,[d]).
\]
By Lemma~\ref{l5:lem:G}(2) and Lemma~\ref{l5:lem:explicit}(3), $V_2$ and $V_1$ are centred and supported on $I_2$, resp.\ $I_1$, and $v$ is supported on $I_1$.

The second assertion is Lemma~\ref{l5:lem:explicit}(4) for $\iota_2$ and $s=[d]$, with $V_2=V_{\iota_2}(g,[d])$.

\emph{Step 1: $\langle V_2,u\rangle=\langle\sigma\cdot V_2,w\rangle$ for a shear $\sigma$.} By Lemma~\ref{l5:lem:explicit}(1), $u\in\mathcal Q_{\iota_1,g}$ ((K1)) and $V_2\in\mathcal Q_{\iota_1,g}$ ($V_2$ is supported on $I_2$, which contains no $f_{2l+1}$). By Lemma~\ref{l5:lem:explicit}(2) and Lemma~\ref{l5:lem:lin}(2), $\langle V_2,w\rangle=\langle V_2,u\rangle+\langle V_2,v\rangle$, and $\langle V_2,v\rangle=0$ by Corollary~\ref{id:cor:orth} ($I_1\cap I_2=\varnothing$).

Let $\sigma$ be a shear for $d$ (Definition~\ref{l5:def:cone}(2)); by (K3) and as $\sigma$ preserves pairings, $\langle V_2,u\rangle=\langle V_2,w\rangle=\langle\sigma\cdot V_2,\sigma\cdot w\rangle=\langle\sigma\cdot V_2,w\rangle$.

\emph{Step 2: $\langle\sigma\cdot V_2,w\rangle\le\langle V_1,w\rangle$.} By equivariance, $\sigma\cdot V_2=\boxplus_{l<d}x(S_{2l}+S_{2l+1})$, so by Lemma~\ref{l5:lem:G}(5), $\sigma\cdot V_2\boxplus\eta_{I_2}=V_1\boxplus\eta_{I_2}$. The point $w$ is split by $(\eta_{I_2},\theta_{I_2})$: $u$ by (K2), $v$ by Lemma~\ref{ex:lem:fpair}(3), and Lemma~\ref{gm:lem:split}(3); so is $V_1$ (Lemma~\ref{ex:lem:fpair}(3)). By Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{l5:lem:split},
\[
 \langle w,\sigma\cdot V_2\rangle+\langle w,\eta_{I_2}\rangle\le\langle w,\sigma\cdot V_2\boxplus\eta_{I_2}\rangle=\langle w,V_1\boxplus\eta_{I_2}\rangle=\langle w,V_1\rangle+\langle w,\eta_{I_2}\rangle .
\]
\emph{Step 3: $\langle V_1,w\rangle=m_G\sum_l\beta(l)$.} $V_1=V_{\iota_1}(g,[d])\in\mathcal Q_{\iota_1,g}$ and $u\in\mathcal Q_{\iota_1,g}$ (Lemma~\ref{l5:lem:explicit}(1)); by Lemma~\ref{l5:lem:lin}(2), $\langle V_1,w\rangle=\langle V_1,u\rangle+\langle V_1,v\rangle$. $\langle V_1,u\rangle=0$ by Corollary~\ref{id:cor:orth} ($V_1$ centred and supported on $I_1$, $u$ supported on $I$, $I\cap I_1=\varnothing$ by (K1)), and $\langle V_1,v\rangle=m_G\sum_l\beta(l)$ by Lemma~\ref{l5:lem:explicit}(4) for $\iota_1$, $s=[d]$.

Steps 1--3 give $\langle V^G_d,u\rangle\le m_G\sum_l\beta(l)$.
\end{proof}

Proposition~\ref{l5:prop:upper} and Lemma~\ref{l5:lem:closed} are the hypotheses of Lemma~\ref{l4:lem:cone}(1) for $V=V^G_d$, $B_d=\{\beta:\operatorname{supp}\beta\subseteq\{0,\dots,d-1\}\}$, $\mathcal K(\beta)=\mathcal K_d(g,\beta)$ and $\kappa_d(\beta)=m_G\sum_l\beta(l)$, for a fixed $d_0$-block $g$ (which is a $d$-block for $d\ge d_0$) and $d\ge d_0$, and with $B_d=\{0\}$, $\mathcal K(0)=\{0\}$, $\kappa_d=0$ for $d<d_0$; by Lemma~\ref{l4:lem:cone}(2), the set $\mathcal S_g$ of points $u$ with $u\in\mathcal K_d(g,\beta)$ and $\langle V^G_d,u\rangle=m_G\sum_l\beta(l)$ for all large $d$ (some $\beta$) satisfies the hypothesis of Proposition~\ref{l4:prop:iso}(3), so $\pi_*$ is isometric, additive and preserves pairings on its closure $\overline{\mathcal S_g}$.


\subsection{Lifts in the closure of explicit digit points}\label{l6:sss:member}
We prove that the points of lifts at the variables $S_{g(e_i)}$ lie in the closures $\overline{\mathcal S_g}$ of \S\ref{l5:sss:cone} (Lemma~\ref{l6:lem:member}), that these closures agree for the shears of the first two coordinates (Lemma~\ref{l6:lem:shear}), and we deduce the uniqueness of lifts (Lemma~\ref{l6:lem:uniq}), the values of $\pi_*$ on lifts (Lemma~\ref{l6:lem:value}) and the shear identity (Lemma~\ref{l6:lem:core}); the last two use Propositions~\ref{l7:prop:equiv} and~\ref{l7:prop:orth} of \S\ref{l7:sss:gen}, which rest on part (\ref{lc:inp:calc:equiv}) of Proposition~\ref{l9:prop:calc}.

We work in the setting of \S\ref{lc:sss:lift}, with the notation of \S\ref{l5:sss:cone}, Proposition~\ref{l4:prop:iso}, Lemma~\ref{l4:lem:cone} and Proposition~\ref{l5:prop:upper}; $\mathsf O=(\mathfrak N,B)$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$, $m_G=j\,h(\eta)$, and $[d]=\{0,\dots,d-1\}$.

\emph{Members.} Every $g\in\Gamma_j$ is a $d$-block for all large $d$: $g(e_k)=e_k$ for $k\ge d_0$, and the finitely many $g(e_k)$, $k<d_0$, have finite supports. For $g\in\Gamma_j$ and $\beta:\N\to\R$ with finite support, a point $u$ of $\mathfrak W'$ is a \emph{$(g,\beta)$-member} if for all large $d$
\[
 u\in\mathcal K_d(g,\beta)\qquad\text{and}\qquad\langle V^G_d,u\rangle=m_G\sum_l\beta(l) .
\]
So $\mathcal S_g$ of \S\ref{l5:sss:cone} is the set of $(g,\beta)$-members, $\beta$ arbitrary, and by Proposition~\ref{l4:prop:iso}(3) and the end of \S\ref{l5:sss:cone}, for $u,u'\in\overline{\mathcal S_g}$,
\begin{equation}\label{l6:eq:iso}
 \pi_*(u\boxplus u')=\pi_*u\boxplus\pi_*u',\qquad \langle\pi_*u,\pi_*u'\rangle=\langle u,u'\rangle,\qquad \pi_*u=\pi_*u'\ \Rightarrow\ u=u' .
\end{equation}
For $c\in V_j$ with $c=h(e_0)$ for some $h\in\Gamma_j$ put $G'(c)=\pi_*\bigl(G^\uparrow(S_c)\bigr)$. The group $\Gamma_j$ acts on $\mathcal N$ by automorphisms preserving normalized length; on points, $(h\cdot y)_{\ge a}=h(y_{\ge a})$, and $y\mapsto h\cdot y$ commutes with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)). By (N3), for points $u$ of $\mathfrak W'$ and $h\in\Gamma_j$, $(\pi_*(h\cdot u))_{\ge a}=\pi(h\cdot u_{\ge a})=h\cdot\pi(u_{\ge a})$, i.e.
\begin{equation}\label{l6:eq:N3}
 \pi_*(h\cdot u)=h\cdot\pi_*u .
\end{equation}

\begin{lemma}[Members]\label{l6:lem:member}
Let $g\in\Gamma_j$ and $\beta,\beta':\N\to\R$ with finite supports.
\begin{enumerate}
\item Let $\varrho\ge0$ and $x$ an equivariant assignment of length $j+1$ with $x\preceq\varrho\cdot\mathfrak p$ and $\langle x(L),G^\uparrow(L)\rangle=\varrho\,m_G$ for $L\in\mathfrak E^{(j+1)}_P$. For $i\in\N$, $x(S_{g(e_i)})$ is a $(g,\varrho\mathbb 1_{\{i\}})$-member. In particular this holds for $x\in\operatorname{Lift}(\varrho,\gamma)$, and $c\cdot G^\uparrow(S_{g(e_i)})$ is a $(g,c\mathbb 1_{\{i\}})$-member $(c\ge0)$.
\item If $u$ is a $(g,\beta)$-member and $u'$ a $(g,\beta')$-member, then $u\boxplus u'$ is a $(g,\beta+\beta')$-member.
\item If $g'\in\Gamma_j$ and $v_{\iota_1}(g,\beta)=v_{\iota_1}(g',\beta)$, then the $(g,\beta)$-members are the $(g',\beta)$-members.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $a=g(e_i)$, $u=x(S_a)$, and let $d>i$ be such that $g$ is a $d$-block. Then $a\in\sum_{k<d}R_je_k$, $S_a$ is uniform and depends on $I_{\iota_2}(d)$. As $x$ is equivariant, $u$ is measurable with respect to $S_a$, hence supported on $I_{\iota_2}(d)$ (before Lemma~\ref{ex:inp:box}). (K1): $I_{\iota_2}(d)$ contains no $f_{2l+1}$. (K2): Lemma~\ref{ex:inp:box}. (K3): by Definition~\ref{l5:def:cone}(1),
\[
 v=v_{\iota_1}(g,\varrho\mathbb 1_{\{i\}})=\varrho\cdot n_{\iota_1,g,i}=\varrho\cdot\mathfrak p(S_{\iota_1,a}).
\]
Let $\sigma$ be a shear for $d$. As $h\cdot E=E\circ h^{-1}$ is additive in $E$ and $a_k=0$ for $k\ge d$,
\[
 \sigma\cdot S_a=\sum_{k<d}a_k\,(S_{2k}+S_{2k+1})=S_a+S_{\iota_1,a},\qquad \sigma\cdot S_{\iota_1,a}=S_{\iota_1,a}.
\]
$S_a$ and $S_{\iota_1,a}=\rho^{\iota_1}(g)\cdot S_{\iota_1(i)}$ \eqref{l5:eq:rho} are uniform and depend on the disjoint sets $I_{\iota_2}(d)$, $I_{\iota_1}(d)$, so $(S_a,S_{\iota_1,a})$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)). By the equivariance of $x$ and $\mathfrak p$ (Lemma~\ref{ex:lem:basic}(2)), Lemma~\ref{rp:lem:inner}(6) for $\sigma$, and $x\preceq\varrho\cdot\mathfrak p$,
\[
 \sigma\cdot(u\boxplus v)=x(S_a+S_{\iota_1,a})\boxplus\varrho\cdot\mathfrak p(S_{\iota_1,a})=x(S_a)\boxplus\varrho\cdot\mathfrak p(S_{\iota_1,a})=u\boxplus v .
\]
So $u\in\mathcal K_d(g,\varrho\mathbb 1_{\{i\}})$. By Lemma~\ref{l5:lem:G}(4), $V^G_d=V_{\iota_2}(g,[d])=\boxplus_{l<d}G^\uparrow(S_{g(e_l)})$; the family $(S_{g(e_l)})_{l<d}$ is jointly uniform (proof of Lemma~\ref{l5:lem:explicit}(4)) and $u$ is measurable with respect to $S_{g(e_i)}$, so Lemma~\ref{l5:lem:G}(2) and the hypothesis give
\[
 \langle V^G_d,u\rangle=\langle G^\uparrow(S_a),x(S_a)\rangle=\varrho\,m_G=m_G\sum_l\varrho\mathbb 1_{\{i\}}(l).
\]
This holds for all large $d$. A lift $x\in\operatorname{Lift}(\varrho,\gamma)$ satisfies the hypotheses by (F1)--(F3), and $c\cdot G^\uparrow\in\operatorname{Lift}(c,0)$ by Lemma~\ref{l2:lem:basic}.

(2) For all large $d$, $g$ is a $d$-block, $\operatorname{supp}\beta\cup\operatorname{supp}\beta'\subseteq[d]$, $u\in\mathcal K_d(g,\beta)$, $u'\in\mathcal K_d(g,\beta')$ with the two equalities of pairings. By Lemma~\ref{l5:lem:closed} and Proposition~\ref{l5:prop:upper}, Lemma~\ref{l4:lem:cone}(1) applies to $V=V^G_d$, $\mathcal K(\beta)=\mathcal K_d(g,\beta)$ ($\operatorname{supp}\beta\subseteq[d]$) and $\kappa(\beta)=m_G\sum_l\beta(l)$, and gives $u\boxplus u'\in\mathcal K_d(g,\beta+\beta')$ with $\langle V^G_d,u\boxplus u'\rangle=m_G\sum_l(\beta+\beta')(l)$.

(3) By Definition~\ref{l5:def:cone}(3), (K1) and (K2) do not involve $g$, and (K3) involves $g$ only through $v_{\iota_1}(g,\beta)$; so $\mathcal K_d(g,\beta)=\mathcal K_d(g',\beta)$ for all $d$. The second condition of membership does not involve $g$.
\end{proof}

\begin{lemma}[Shears of the first two coordinates]\label{l6:lem:shear}
Let $m\in\N$ and $g_m\in\Gamma_j$ with $g_m(e_0)=e_0+me_1$, $g_m(e_k)=e_k$ $(k\ge1)$; let $0\le\varrho\le\varrho'$ and $\beta=\varrho\mathbb 1_{\{0\}}+\varrho'\mathbb 1_{\{1\}}$.
\begin{enumerate}
\item $v_\iota(g_m,\beta)=v_\iota(1,\beta)$ for $\iota\in\{\iota_2,\iota_1\}$; hence the $(g_m,\beta)$-members are the $(1,\beta)$-members.
\item $\varrho\cdot G^\uparrow(S_{g_m(e_0)})\boxplus\varrho'\cdot G^\uparrow(S_{g_m(e_1)})=\varrho\cdot G^\uparrow(S_{e_0})\boxplus\varrho'\cdot G^\uparrow(S_{e_1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
$g_m$ is invertible, with inverse $g_{m'}$ for $m'\equiv-m\pmod{q_j}$, so $g_m\in\Gamma_j$. Let $\iota\in\{\iota_2,\iota_1\}$, $T_0=S_{\iota(0)}$, $T_1=S_{\iota(1)}$; then $S_{\iota,g_m(e_0)}=T_0+mT_1$ and $S_{\iota,g_m(e_1)}=T_1$.

(1) $T_0,T_1$ depend on distinct single factors, so $(T_0,T_1)$ is jointly uniform; $(T_0+mT_1,T_1)$ is a bijective function of $(T_0,T_1)$, so it is jointly uniform, the two pairs define the same partition of $\Omega$, and $\mathfrak p((T_0+mT_1,T_1))=\mathfrak p((T_0,T_1))$.

By Definition~\ref{l5:def:cone}(1), (PC2) (Lemma~\ref{ex:lem:prob}(2) for the independence) and Lemma~\ref{l5:lem:explicit}(2) with $\beta=\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}})+(\varrho'-\varrho)\mathbb 1_{\{1\}}$,
\[
 \begin{aligned}
 v_\iota(g_m,\beta)&=\varrho\cdot\bigl(\mathfrak p(T_0+mT_1)\boxplus\mathfrak p(T_1)\bigr)\boxplus(\varrho'-\varrho)\cdot\mathfrak p(T_1)=\varrho\cdot\mathfrak p((T_0+mT_1,T_1))\boxplus(\varrho'-\varrho)\cdot\mathfrak p(T_1)\\
 &=\varrho\cdot\mathfrak p((T_0,T_1))\boxplus(\varrho'-\varrho)\cdot\mathfrak p(T_1)=\varrho\cdot\bigl(\mathfrak p(T_0)\boxplus\mathfrak p(T_1)\bigr)\boxplus(\varrho'-\varrho)\cdot\mathfrak p(T_1)=v_\iota(1,\beta).
 \end{aligned}
\]
Lemma~\ref{l6:lem:member}(3) gives the second assertion.

(2) Let
\[
 x=G^\uparrow,\qquad E=S_{e_0},\qquad E'=S_{e_1},\qquad \delta=\varrho'-\varrho\ge0.
\]
The pairs $(E+mE',E')$ and $(E,E')$ are jointly uniform modulo $q_j$ ((1) for $\iota_2$). By Lemma~\ref{l5:lem:G}(2), $x(E+mE')$, $x(E')$ lie in a flat set, and $x(E)$, $x(E')$ lie in a flat set; by Lemma~\ref{gm:lem:flat} (coefficient vectors $(\varrho,\varrho')$) and Lemma~\ref{ex:lem:basic}(1),
\begin{gather*}
 \varrho\cdot x(E+mE')\boxplus\varrho'\cdot x(E')=\varrho\cdot\bigl(x(E+mE')\boxplus x(E')\bigr)\boxplus\delta\cdot x(E'),\\
 \varrho\cdot x(E)\boxplus\varrho'\cdot x(E')=\varrho\cdot\bigl(x(E)\boxplus x(E')\bigr)\boxplus\delta\cdot x(E').
\end{gather*}
By Lemma~\ref{l5:lem:G}(1), $x(E+mE')\boxplus x(E')=x(E)\boxplus x(E')$; so the left sides agree.
\end{proof}

\begin{lemma}[Uniqueness]\label{l6:lem:uniq}
Let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$ and $x,x'\in\operatorname{Lift}(\varrho,\gamma)$. Then $x(L)=x'(L)$ for $L\in\mathfrak E^{(j+1)}_P$.
\end{lemma}

\begin{proof}
By (F4) for $x$ and $x'$,
\[
 \pi_*x(S_{e_0})=\varrho\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^\gamma_F(e_0)=\pi_*x'(S_{e_0}).
\]
By Lemma~\ref{l6:lem:member}(1) with $g=1$, $i=0$, both points lie in $\mathcal S_1$; by \eqref{l6:eq:iso}, $x(S_{e_0})=x'(S_{e_0})$. Let $L\in\mathfrak E^{(j+1)}_P$. $L$ and $S_{e_0}$ are uniform on $R_j$ and depend on finite sets; by (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot S_{e_0}=L$, and by (F1),
\[
 x(L)=\sigma\cdot x(S_{e_0})=\sigma\cdot x'(S_{e_0})=x'(L).
\]
\end{proof}

\begin{lemma}[Values of lifts]\label{l6:lem:value}
Let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$ and $h\in\Gamma_j$. Then
\[
 \pi_*\bigl(x(S_{h(e_0)})\bigr)=\varrho\cdot G'(h(e_0))\boxplus B^\gamma_F\bigl(\overline{h(e_0)}\bigr).
\]
\end{lemma}

\begin{proof}
By \eqref{fr:eq:rho}, $S_{h(e_0)}=h\cdot S_{e_0}$, and $x$, $G^\uparrow$ are equivariant ((F1), Lemma~\ref{l2:lem:basic}(2)). By \eqref{l6:eq:N3}, (F4), the commutation of $h$ with $\boxplus$, $\varrho\cdot$, and Proposition~\ref{l7:prop:equiv} for $a=e_0$ ($\gamma$ is a weight function by (F1)),
\[
 \pi_*x(S_{h(e_0)})=h\cdot\pi_*x(S_{e_0})=\varrho\cdot\bigl(h\cdot\pi_*G^\uparrow(S_{e_0})\bigr)\boxplus h\cdot B^\gamma_F(e_0)=\varrho\cdot\pi_*G^\uparrow(S_{h(e_0)})\boxplus B^\gamma_F\bigl(\overline{h(e_0)}\bigr).\qedhere
\]
\end{proof}

\begin{lemma}[Shear identity]\label{l6:lem:core}
Let $\varrho\le\varrho'$, $\gamma,\gamma':\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$, $x'\in\operatorname{Lift}(\varrho',\gamma')$ and $m\in\N$ with residue $\bar m\in\F_p$, and assume
\[
 B^\gamma_F(e_0+\bar me_1)\boxplus B^{\gamma'}_F(e_1)=B^\gamma_F(e_0)\boxplus B^{\gamma'}_F(e_1).
\]
Then $x(L+mL')\boxplus x'(L')=x(L)\boxplus x'(L')$ for $(L,L')$ jointly uniform modulo $p^{j+1}$.
\end{lemma}

\begin{proof}
Let $g=g_m$ be as in Lemma~\ref{l6:lem:shear}, $\tau\in\Gamma_j$ the exchange of $e_0,e_1$ (fixing $e_k$, $k\ge2$), $a_0=e_0+me_1=g(e_0)$, $e_1=g(e_1)=\tau(e_0)$, $\beta=\varrho\mathbb 1_{\{0\}}+\varrho'\mathbb 1_{\{1\}}$, and
\begin{gather*}
 z_g=x(S_{a_0})\boxplus x'(S_{e_1}),\qquad z_1=x(S_{e_0})\boxplus x'(S_{e_1}),\\
 w_h=\varrho\cdot G^\uparrow(S_{h(e_0)})\boxplus\varrho'\cdot G^\uparrow(S_{h(e_1)})\quad(h\in\{g,1\}).
\end{gather*}
\emph{Step 1: membership.} By Lemma~\ref{l6:lem:member}(1),(2), for $h\in\{g,1\}$, $x(S_{h(e_0)})$, $\varrho\cdot G^\uparrow(S_{h(e_0)})$ are $(h,\varrho\mathbb 1_{\{0\}})$-members, $x'(S_{h(e_1)})$, $\varrho'\cdot G^\uparrow(S_{h(e_1)})$ are $(h,\varrho'\mathbb 1_{\{1\}})$-members, and $z_g$, $w_g$ (resp.\ $z_1$, $w_1$) are $(g,\beta)$- (resp.\ $(1,\beta)$-)members. By Lemma~\ref{l6:lem:shear}(1), $z_g\in\mathcal S_1$.

\emph{Step 2: values.} By \eqref{l6:eq:iso} on $\overline{\mathcal S_h}$, \eqref{l4:eq:pilip} and Lemma~\ref{l6:lem:value} for $(x,g)$, $(x',\tau)$, $(x,1)$,
\[
 \pi_*z_g=\bigl(\varrho\cdot G'(a_0)\boxplus B^\gamma_F(e_0+\bar me_1)\bigr)\boxplus\bigl(\varrho'\cdot G'(e_1)\boxplus B^{\gamma'}_F(e_1)\bigr),\qquad \pi_*w_g=\varrho\cdot G'(a_0)\boxplus\varrho'\cdot G'(e_1),
\]
and likewise $\pi_*z_1$, $\pi_*w_1$ with $e_0$ in place of $a_0$ and of $e_0+\bar me_1$. Proposition~\ref{l7:prop:orth}(2) for $h=g$, resp.\ $h=1$, and $(a,b)=(\varrho,\varrho')$ gives
\[
 \pi_*z_g=\pi_*w_g\boxplus\bigl(B^\gamma_F(e_0+\bar me_1)\boxplus B^{\gamma'}_F(e_1)\bigr),\qquad \pi_*z_1=\pi_*w_1\boxplus\bigl(B^\gamma_F(e_0)\boxplus B^{\gamma'}_F(e_1)\bigr).
\]
By Lemma~\ref{l6:lem:shear}(2), $w_g=w_1$; with the hypothesis, $\pi_*z_g=\pi_*z_1$. As $z_g,z_1\in\mathcal S_1$, \eqref{l6:eq:iso} gives $z_g=z_1$.

\emph{Step 3: general $(L,L')$.} $(L,L')$ and $(S_{e_0},S_{e_1})$ are uniform on $R_j^2$ and depend on finite sets; by (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot S_{e_0}=L$, $\sigma\cdot S_{e_1}=L'$, so
\[
 \sigma\cdot S_{a_0}=\sigma\cdot(S_{e_0}+mS_{e_1})=L+mL'.
\]
By (F1) and Lemma~\ref{rp:lem:inner}(6) for $\sigma$,
\[
 x(L+mL')\boxplus x'(L')=\sigma\cdot z_g=\sigma\cdot z_1=x(L)\boxplus x'(L').\qedhere
\]
\end{proof}


\subsection{Restricted generation and the bundle of a step datum}\label{l7:sss:gen}
We prove a form of the paired generation of weight families (Proposition~\ref{gr:prop:pairgen}) with a twist $c\in G_p$ in which the points of weight $1$ are needed only at the vectors outside $V_{<i}$ and at the finite forms vanishing on $e_0,\dots,e_{i-1}$ (Proposition~\ref{l7:prop:restr}, through the twisted bundles of Lemma~\ref{l7:lem:twist}), and its form for half-spaces (Corollary~\ref{l7:cor:half}).

In the setting of \S\ref{lc:sss:lift} we prove rules for the map $\operatorname{low}$ of the limit structure (Lemma~\ref{l7:lem:low}) and the opposite pairs $(G'(h(e_k)),n'_{h,k})$ (Lemma~\ref{l7:lem:opp}), and we derive from part (\ref{lc:inp:calc:equiv}) of Proposition~\ref{l9:prop:calc} and Proposition~\ref{l8:prop:w1} the equivariance of the bundle of a step datum at all weights (Proposition~\ref{l7:prop:equiv}) and the splitting of its points by these pairs with the orthogonality identity used in Lemma~\ref{l6:lem:core} (Proposition~\ref{l7:prop:orth}).

We use Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}, the notation $\Phi_p$, $V_{<n}$, $g\psi=\psi\circ g^{-1}$ of \S\ref{wf:sss:basic} with Lemmas~\ref{wf:lem:trans}, \ref{wf:lem:basic}, the pair interpolation closed sets and Steps~1,~2 of the proof of Proposition~\ref{gr:prop:pairgen}, Lemmas~\ref{gn:lem:I3}, \ref{gn:lem:avg}, \ref{mp:lem:interp}, the opposite and split points of Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}, the supports of \S\ref{id:sss:supp} with Corollary~\ref{id:cor:orth} and Lemma~\ref{id:lem:rect}, and the notation of \S\S\ref{l4:sss:comp}, \ref{l5:sss:cone}, \ref{l6:sss:member}.

A form $\psi\in\Phi_p$ \emph{vanishes below $i$} if $\psi(e_l)=0$ for $l<i$; $d_s$, $\varphi_s$ $(s\in\mathbb P^1(\F_p))$ are as in \S\ref{mp:sss:defs}.

\begin{lemma}[Twisted bundles]\label{l7:lem:twist}
Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ be a bundle over a filtered space $\mathfrak W$ over $K$ and $c\in G_p$. Let $\mathcal M_0^c$ be $\mathcal M_0$ with $g\in G_p$ acting as $cgc^{-1}$, and for a weight function $\gamma$, $0\ne d\in V$ and $\psi\in\Phi_p$ put $X^{\gamma,c}_F(d)=X^\gamma_F(cd)$, $X^{\gamma,c}_H(\psi)=X^\gamma_H(c\psi)$, and $X^c_F(d)=X_F(cd)$, $X^c_H(\psi)=X_H(c\psi)$.

Then $B_c=(\mathcal M_0^c,X^c,(X^{\gamma,c},m),\phi)$ is a bundle over $\mathfrak W$ with $(B_c)^\gamma_F(d)=B^\gamma_F(cd)$ and $(B_c)^\gamma_H(\psi)=B^\gamma_H(c\psi)$.
\end{lemma}

\begin{proof}
$g\mapsto cgc^{-1}$ is an automorphism of $G_p$, so $\mathcal M_0^c$ is a $G_p$-space. (X1): by (X1) for $X^\gamma$, $(cgc^{-1})\cdot X^\gamma_F(cd)=X^\gamma_F(cgd)$ and $(cgc^{-1})\cdot X^\gamma_H(c\psi)=X^\gamma_H(cg\psi)$. (X2): $c$ is linear. By (X1) for $X^\gamma$ at $c$, the points of $X^{\gamma,c}$ at $e_0,e_1,e_0+e_1,e^*_0,e^*_1,e^*_0+e^*_1$ are the images under $c\cdot$ of those of $X^\gamma$, and the midpoints are $X^{\gamma,c\circ}(s)=c\cdot X^{\gamma\circ}(s)$.

As $c\cdot$ is an isometry of $\mathcal P(\mathcal M_0)$ commuting with $\boxplus$, $t\cdot$ and $\mathcal I(\mathbb P^1(\F_p),\cdot\,;\infty)$ and preserving pairings, laws, opposite and split points (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{mp:lem:interp}(1),(3), Lemma~\ref{gm:lem:split}(6)), (X3)--(X5) for $X^{\gamma,c}$ and (W1)--(W3), (W5) for $(X^{\gamma,c},m)$ follow from the same properties of $X^\gamma$ and $(X^\gamma,m)$; (W4) holds as $X^1_F(d)=X_F(d)$, $X^1_H(\psi)=X_H(\psi)$ (Lemma~\ref{wf:lem:basic}(1)).

Finally
\[
 (B_c)^\gamma_F(d)=\phi_*X^\gamma_F(cd)=B^\gamma_F(cd),
\]
and likewise at $\psi$.
\end{proof}

\begin{proposition}[Restricted paired generation]\label{l7:prop:restr}
Let $B$, $B'$ be bundles over filtered spaces $\mathfrak W$, $\mathfrak W'$ over $K$, $c\in G_p$, $i\in\N$, and $\mathcal K\subseteq\mathcal P(\mathfrak W)\times\mathcal P(\mathfrak W')$ pair interpolation closed with
\[
 \bigl(B^1_F(d),B'^1_F(cd)\bigr)\in\mathcal K\quad(d\in V\smallsetminus V_{<i}),\qquad \bigl(B^1_H(\psi),B'^1_H(c\psi)\bigr)\in\mathcal K\quad(\psi\in\Phi_p\text{ vanishing below }i).
\]
Then for every weight function $\gamma$, $(B^\gamma_F(d),B'^\gamma_F(cd))\in\mathcal K$ for $0\ne d\in V$, and $(B^\gamma_H(\psi),B'^\gamma_H(c\psi))\in\mathcal K$ for $\psi\in\Phi_p$ vanishing below $i$.
\end{proposition}

For $i=0$ and $c=1$ this is Proposition~\ref{gr:prop:pairgen}.

\begin{proof}
By Lemma~\ref{l7:lem:twist}, $B'_c$ is a bundle over $\mathfrak W'$ with $(B'_c)^\gamma_F(d)=B'^\gamma_F(cd)$ and $(B'_c)^\gamma_H(\psi)=B'^\gamma_H(c\psi)$ for every $\gamma$ (in particular $\gamma=1$); so the hypotheses and the assertion for $(B,B',c)$ are those for $(B,B'_c,1)$, and replacing $B'$ by $B'_c$ we may assume $c=1$.

Let $B=(\mathcal M,X,(X^\gamma,m),\phi)$, $B'=(\mathcal M',X',(X'^\gamma,m'),\phi')$, and $\mathcal K_0$, $\mathcal K_g$ $(g\in G_p)$ as in Step~1 of the proof of Proposition~\ref{gr:prop:pairgen}: they are pair interpolation closed, and $(x,x')\in\mathcal K_g$ if and only if $(g\cdot x,g\cdot x')\in\mathcal K_0$. For $0\ne d\in V$, $\psi\in\Phi_p$ and $\gamma$ put
\[
 F^\gamma(d)=\bigl(X^\gamma_F(d),X'^\gamma_F(d)\bigr),\qquad H^\gamma(\psi)=\bigl(X^\gamma_H(\psi),X'^\gamma_H(\psi)\bigr),\qquad F=F^1,\ H=H^1 ;
\]
by Lemma~\ref{wf:lem:basic}(1), $F(d)=(X_F(d),X'_F(d))$ and $H(\psi)=(X_H(\psi),X'_H(\psi))$. As $B^\gamma_F(d)=\phi_*X^\gamma_F(d)$ and $B^\gamma_H(\psi)=\phi_*X^\gamma_H(\psi)$, the hypothesis reads $F(d)\in\mathcal K_0$ $(d\notin V_{<i})$, $H(\psi)\in\mathcal K_0$ ($\psi$ vanishing below $i$), and the assertion reads $F^\gamma(d)\in\mathcal K_0$, $H^\gamma(\psi)\in\mathcal K_0$. Operations on pairs are taken componentwise. For $m\ge2$ let $\tau_m$ be as in Lemma~\ref{gn:lem:avg}.

\emph{Step 1.} Let $g\in G_p$ and $n\ge1$ with $F(g\tau_md_v)\in\mathcal K_0$ and $H(g\tau_m\varphi_v)\in\mathcal K_0$ for all $m>n$ and $v\in\mathbb P^1(\F_p)$. Then $F^\gamma(ge_0),H^\gamma(ge^*_0)\in\mathcal K_0$ for every $\gamma$. Indeed, let $m>n$. By (X1), $F(d_v),H(\varphi_v)\in\mathcal K_{g\tau_m}$, so $(X^\circ(v),X'^\circ(v))=\frac12\cdot F(d_v)\boxplus\frac12\cdot H(\varphi_v)\in\mathcal K_{g\tau_m}$ for all $v$.

Step~2 of the proof of Proposition~\ref{gr:prop:pairgen} for $\mathcal K_1=\mathcal K_{g\tau_m}$ gives $(X^{\gamma\circ}(v),X'^{\gamma\circ}(v))\in\mathcal K_{g\tau_m}$, i.e.\ $(\tau_m\cdot X^{\gamma\circ}(v),\tau_m\cdot X'^{\gamma\circ}(v))\in\mathcal K_g$, for all $v$. Let $y_k$, $y'_k$ be the points of Lemma~\ref{gn:lem:avg} for $Y=X^\gamma$ and $\tilde y_k$, $\tilde y'_k$ those for $Y=X'^\gamma$, with $m_l=n+l$ $(1\le l\le k)$.

As $\mathcal K_g$ is closed under $t\cdot$ and $\boxplus$, $(y_k,\tilde y_k),(y'_k,\tilde y'_k)\in\mathcal K_g$; by Lemma~\ref{gn:lem:avg} and as $\mathcal K_g$ is closed, $(\frac12\cdot X^\gamma_F(e_0),\frac12\cdot X'^\gamma_F(e_0))$ and $(\frac12\cdot X^\gamma_H(e^*_0),\frac12\cdot X'^\gamma_H(e^*_0))$ lie in $\mathcal K_g$, hence so do $F^\gamma(e_0)$ and $H^\gamma(e^*_0)$ ($2\cdot(\frac12\cdot y)=y$). By (X1), $F^\gamma(ge_0),H^\gamma(ge^*_0)\in\mathcal K_0$.

\emph{Step 2.} Let $0\ne d\in V$ and $\psi\in\Phi_p$ with $\psi(d)=1$, and assume that $F(e_m)$, $F(d+se_m)$, $H(s\psi-e^*_m)$, $H(\psi)$ lie in $\mathcal K_0$ for all large $m$ and all $s\in\F_p$. Then $F^\gamma(d),H^\gamma(\psi)\in\mathcal K_0$ for every $\gamma$.

Indeed, choose $N\ge1$ with $d\in V_{<N}$ and $\psi(e_l)=0$ for $l\ge N$, a basis $f_1,\dots,f_{N-1}$ of $\ker\psi\cap V_{<N}$ (which has dimension $N-1$, as $\psi(d)=1$), $f_0=d$, and $g\in G_p$ with $ge_l=f_l$ $(l<N)$, $ge_l=e_l$ $(l\ge N)$.

Then $ge_0=d$ and $\psi\circ g=e^*_0$, i.e.\ $ge^*_0=\psi$; $g$ and $g^{-1}$ map $V_{<N}$ onto itself and fix $e_l$ $(l\ge N)$, so $ge_m=e_m$ and $ge^*_m=e^*_m$ for $m\ge N$. For $m\ge\max(N,2)$ and $s\in\F_p$, as $\tau_m=\tau_m^{-1}$, $e^*_0\circ\tau_m=e^*_0$ and $e^*_1\circ\tau_m=e^*_m$,
\[
 g\tau_md_s=d+se_m,\qquad g\tau_md_\infty=e_m,\qquad g\tau_m\varphi_s=s\psi-e^*_m,\qquad g\tau_m\varphi_\infty=\psi .
\]
Step~1, with $n$ larger than $N$ and than the bound for ``large $m$'', gives the assertion.

\emph{Step 3.} (a) Let $d\notin V_{<i}$; then $d_l\ne0$ for some $l\ge i$, and $\psi=d_l^{-1}e^*_l$ vanishes below $i$, with $\psi(d)=1$. For $m>l$ and $s\in\F_p$, $e_m$ and $d+se_m$ do not lie in $V_{<i}$ (their coordinates at $m$, resp.\ $l$, are nonzero), and $s\psi-e^*_m\in\Phi_p$ (its value at $e_m$ is $-1$) vanishes below $i$.

By the hypothesis, Step~2 applies: $F^\gamma(d)\in\mathcal K_0$. (b) Let $\psi\in\Phi_p$ vanish below $i$. As $\psi\ne0$, $\psi(e_l)\ne0$ for some $l$, and $l\ge i$; $d=\psi(e_l)^{-1}e_l\notin V_{<i}$ and $\psi(d)=1$, and as in (a) Step~2 gives $H^\gamma(\psi)\in\mathcal K_0$. (c) Let $0\ne d\in V_{<i}$ and $Y=X^\gamma$ or $Y=X'^\gamma$.

Choose $N>i$ with $d\in V_{<N}$; extending $(d,e_i)$, resp.\ $(e_i,d)$ followed by a completion of $d$ to a basis of $\ker e^*_i\cap V_{<N}=\sum_{l<N,\,l\ne i}\F_pe_l$, to a basis of $V_{<N}$ gives $g',g''\in G_p$ with $g'e_0=d$, $g'e_1=e_i$, and $g''e_0=e_i$, $g''e_1=d$, $e^*_i\circ g''=e^*_0$. By (X5) and (X1) at $g'$, $Y_F(d+e_i)\boxplus Y_F(e_i)=Y_F(d)\boxplus Y_F(e_i)$.

By (X3) and (W1) for $\gamma'=\gamma$, $Y_F(e_1)$ is split by the opposite pair $(Y_F(e_0),Y_H(e^*_0))$; by (X1) at $g''$ and Lemma~\ref{gm:lem:split}(6), $Y_F(d)$ is split by the opposite pair $(Y_F(e_i),Y_H(e^*_i))$. Lemma~\ref{gm:lem:split}(4) gives
\begin{equation}\label{l7:eq:below}
 Y_F(d)=\bigl(Y_F(d)\boxplus Y_F(e_i)\bigr)\boxplus Y_H(e^*_i)=\bigl(Y_F(d+e_i)\boxplus Y_F(e_i)\bigr)\boxplus Y_H(e^*_i).
\end{equation}
By (a) and (b), $F^\gamma(d+e_i),F^\gamma(e_i),H^\gamma(e^*_i)\in\mathcal K_0$ ($d+e_i,e_i\notin V_{<i}$, $e^*_i$ vanishes below $i$); as $\mathcal K_0$ is closed under $\boxplus$, \eqref{l7:eq:below} gives $F^\gamma(d)\in\mathcal K_0$.
\end{proof}

\begin{corollary}[Restricted generation for half-spaces]\label{l7:cor:half}
Let $B$ be a bundle over a filtered space $\mathfrak W$ over $K$, $y$ a point of $\mathfrak W$ and $i\in\N$ with $\langle y,B^1_F(d)\rangle\ge0$ for $d\in V\smallsetminus V_{<i}$ and $\langle y,B^1_H(\psi)\rangle\ge0$ for $\psi\in\Phi_p$ vanishing below $i$. Then $\langle y,B^\gamma_F(d)\rangle\ge0$ for every weight function $\gamma$ and $0\ne d\in V$.
\end{corollary}

\begin{proof}
Let $\mathcal K=\{(x,x')\in\mathcal P(\mathfrak W)^2:\ \langle y,x\rangle\ge0\}$. It is closed ($\langle y,\cdot\rangle$ is continuous by Lemma~\ref{rp:lem:metric}(5)); for $(x,x'),(z,z')\in\mathcal K$ and $t,t'\ge0$, $\langle y,t\cdot x\boxplus t'\cdot z\rangle\ge t\langle y,x\rangle+t'\langle y,z\rangle\ge0$ (Lemma~\ref{rp:lem:inner}(1),(3)); and if $(u_v,u'_v)\in\mathcal K$ for all $v\in\mathbb P^1(\F_p)$, then $\langle y,\mathcal I(\mathbb P^1(\F_p),u;s)\rangle\ge\sum_v\langle u_v,y\rangle\ge0$ by Lemma~\ref{gn:lem:I3}.

So $\mathcal K$ is pair interpolation closed, and Proposition~\ref{l7:prop:restr} for $B'=B$, $c=1$ gives the assertion.
\end{proof}

\emph{Step data.} For the rest of this subsection we are in the setting of \S\ref{lc:sss:lift}, $\mathsf O=(\mathfrak N,B)$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$, $V_d=V^G_d$, $m_G=j\,h(\eta)$, $[d]=\{0,\dots,d-1\}$ and $I_2(n)=I^{(q_j)}_{\iota_2}(n)$. For $h\in\Gamma_j$ and $k,d\in\N$ put $G_{h,k}=G^\uparrow(S_{h(e_k)})$, $W^{h,k}_d=\boxplus_{l\in[d]\smallsetminus\{k\}}G_{h,l}$; so $G'(h(e_k))=\pi_*G_{h,k}$ and $n'_{h,k}=\operatorname{low}((W^{h,k}_d)_d)$.

For a real sequence $(a_d)$ which is bounded for large $d$ the limit $\lim_{\mathcal U}a_d$ exists, as $\mathcal U$ is an ultrafilter containing the cofinite sets; such limits are additive, continuous and monotone, and they equal $r$ if $a_d=r$ for large $d$.

\begin{lemma}[Rules for $\operatorname{low}$]\label{l7:lem:low}
\begin{enumerate}
\item For points $x,u,V$ of $\mathfrak W'$, $d_V(x,V)=\operatorname{dist}(x,V)$ and $d_V(x,u\boxplus V)^2\le\operatorname{dist}(x,V)^2+\|u\|^2-2\langle x,u\rangle+2\langle V,u\rangle$.
\item Let $x,y$ be tight along $(V_d)_d$. Then $(V_d)_d$ is tight, $\operatorname{low}((V_d)_d)=0$, the sequences $(d_{V_d}(x_d,y_d))_d$ and $(\operatorname{dist}(x_d,V_d))_d$ are bounded for large $d$, and
\[
 \operatorname{dist}(\operatorname{low}x,\operatorname{low}y)=\lim_{\mathcal U}d_{V_d}(x_d,y_d),\qquad \|\operatorname{low}x\|=\lim_{\mathcal U}\operatorname{dist}(x_d,V_d).
\]
\item Let $x$ be tight along $(V_d)_d$, $u$ a point of $\mathfrak W'$ and $r\in\R$ with $r\le\langle x_d,u\rangle-\langle V_d,u\rangle$ for large $d$. Then $r\le\langle\operatorname{low}x,\pi_*u\rangle$.
\item $\langle u,u'\rangle\le\langle\pi_*u,\pi_*u'\rangle$ for points $u,u'$ of $\mathfrak W'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $t\ge0$, $x\boxplus t\cdot V=1\cdot x\boxplus t\cdot V$ and $V\boxplus t\cdot V=0\cdot x\boxplus(1+t)\cdot V$ (Lemma~\ref{rp:lem:inner}(1),(2)), so Lemma~\ref{l4:lem:plane}(2) and Lemma~\ref{rp:lem:metric}(5) give $\operatorname{dist}(x\boxplus t\cdot V,V\boxplus t\cdot V)^2=\|x\|^2+\|V\|^2-2\langle x,V\rangle=\operatorname{dist}(x,V)^2$; take the infimum over $t$. For the second assertion take $t=0$: by Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{rp:lem:inner}(3),
\[
 d_V(x,u\boxplus V)^2\le\|x\|^2+\|u\boxplus V\|^2-2\langle x,u\boxplus V\rangle\le\|x\|^2+\|u\|^2+\|V\|^2+2\langle u,V\rangle-2\langle x,u\rangle-2\langle x,V\rangle .
\]
(2) By Lemma~\ref{l4:lem:tight}(2) for $(u,V)=(0,V_d)$ and $0\boxplus V_d=V_d$, $T_A(V_d,V_d)=T_A(0,0)=0$, so $(V_d)_d$ is tight. By (N2) and $\pi_*0=0$ (proof of Lemma~\ref{l2:lem:basic}(1), (F4)), $\operatorname{low}((V_d)_d)=\pi_*0=0$.

For $A$ with $T_A(x_d,V_d)\le1$ for large $d$, $|u-v|^2\le2A^2+2\max(|u-v|-A,0)^2$ gives $\operatorname{dist}(x_d,V_d)^2=T_0(x_d,V_d)\le2A^2+2$ for large $d$; with the same bound for $y$ and $d_{V_d}(x_d,y_d)\le\operatorname{dist}(x_d,y_d)\le\operatorname{dist}(x_d,V_d)+\operatorname{dist}(V_d,y_d)$, both sequences are bounded for large $d$.

The formula for $\operatorname{dist}$ is (N1). With $y=(V_d)_d$ and (1), $\|\operatorname{low}x\|=\operatorname{dist}(\operatorname{low}x,0)=\lim_{\mathcal U}d_{V_d}(x_d,V_d)=\lim_{\mathcal U}\operatorname{dist}(x_d,V_d)$.

(3) The sequence $(u\boxplus V_d)_d$ is tight by Lemma~\ref{l4:lem:tight}(2), $\pi_*u=\operatorname{low}((u\boxplus V_d)_d)$ by (N2), and $\|\pi_*u\|=\|u\|$ by \eqref{l4:eq:pilip}. By Lemma~\ref{rp:lem:metric}(5), (2) and (1),
\[
 \begin{aligned}\langle\operatorname{low}x,\pi_*u\rangle&=\tfrac12\bigl(\|\operatorname{low}x\|^2+\|u\|^2-\operatorname{dist}(\operatorname{low}x,\pi_*u)^2\bigr)\\&=\lim_{\mathcal U}\tfrac12\bigl(\operatorname{dist}(x_d,V_d)^2+\|u\|^2-d_{V_d}(x_d,u\boxplus V_d)^2\bigr)\ge r,\end{aligned}
\]
the terms of the last sequence being $\ge\langle x_d,u\rangle-\langle V_d,u\rangle\ge r$ for large $d$.

(4) By \eqref{l4:eq:pilip} and Lemma~\ref{rp:lem:metric}(5), $\langle\pi_*u,\pi_*u'\rangle=\frac12(\|u\|^2+\|u'\|^2-\operatorname{dist}(\pi_*u,\pi_*u')^2)\ge\frac12(\|u\|^2+\|u'\|^2-\operatorname{dist}(u,u')^2)=\langle u,u'\rangle$.
\end{proof}

\begin{lemma}[Opposite pairs of a step datum]\label{l7:lem:opp}
Let
\[
 h\in\Gamma_j,\qquad k\in\N,\qquad G'=G'(h(e_k)),\qquad n'=n'_{h,k}.
\]
\begin{enumerate}
\item If $h$ is a $d$-block and $k<d$, then $V_d=W^{h,k}_d\boxplus G_{h,k}$. The sequence $(W^{h,k}_d)_d$ is tight along $(V_d)_d$.
\item $(G',n')$ is an opposite pair, and $\|G'\|^2=\|n'\|^2=m_G$.
\item For $l\ne k$, $G'(h(e_l))$ is split by $(G',n')$.
\item Let $n>k$ be such that $h$ is an $n$-block, and $u$ a point supported on a finite set $I$ of factors with $I\cap I_2(n)=\varnothing$. Then $\pi_*u$ is split by $(G',n')$, and $\langle G',\pi_*u\rangle=\langle n',\pi_*u\rangle=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $G_l=G_{h,l}$ and $W_d=W^{h,k}_d$. By Lemma~\ref{l2:lem:basic}(2),
\[
 \|G_l\|^2=\|G(S_{h(e_l)}^{[j]})\|^2=m_G,
\]
and $G_l$ is centred and measurable with respect to $S_{h(e_l)}$ (equivariance).

(1) By Lemma~\ref{l5:lem:G}(4), $V_d=\boxplus_{l<d}G_l$. The family $(S_{h(e_l)})_{l<d}$ is jointly uniform (proof of Lemma~\ref{l5:lem:explicit}(4)); by Lemma~\ref{l5:lem:G}(2) the $G_l$ lie in a flat set, and Lemma~\ref{gm:lem:flat} (equal coefficient vectors) gives $\boxplus_{l<d}G_l=W_d\boxplus G_k$.

As $h$ is a $d$-block for all large $d$ (\S\ref{l6:sss:member}), for large $d$ the symmetry of $T_A$, Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{l4:lem:tight}(2) for $(u,V)=(G_k,W_d)$ give $T_A(W_d,V_d)=T_A(G_k\boxplus W_d,W_d)=T_A(G_k,0)$, which tends to $0$ as $A\to\infty$, independently of $d$.

(2) By \eqref{l4:eq:pilip}, $\|G'\|^2=\|G_k\|^2=m_G$. Let $d$ be large, so that (1) applies. By Lemma~\ref{l4:lem:plane}(1) in the plane of $(G_k,W_d)$, with Lemma~\ref{rp:lem:inner}(1),(2), for $t\ge0$
\[
 \begin{gathered}W_d=0\cdot G_k\boxplus1\cdot W_d,\qquad V_d=1\cdot G_k\boxplus1\cdot W_d,\\ (G_k\boxplus V_d)\boxplus t\cdot V_d=(2+t)\cdot G_k\boxplus(1+t)\cdot W_d,\qquad W_d\boxplus t\cdot V_d=t\cdot G_k\boxplus(1+t)\cdot W_d,\end{gathered}
\]
and Lemma~\ref{l4:lem:plane}(2) gives
\[
 \operatorname{dist}(W_d,V_d)^2=\|G_k\|^2=m_G,\qquad \operatorname{dist}\bigl((G_k\boxplus V_d)\boxplus t\cdot V_d,\ W_d\boxplus t\cdot V_d\bigr)^2=4\|G_k\|^2=4m_G ;
\]
so $d_{V_d}(G_k\boxplus V_d,W_d)=2\sqrt{m_G}$. The sequences $(G_k\boxplus V_d)_d$ (Lemma~\ref{l4:lem:tight}(2)) and $(W_d)_d$ are tight, and $G'=\operatorname{low}((G_k\boxplus V_d)_d)$ by (N2); Lemma~\ref{l7:lem:low}(2) gives
\[
 \|n'\|^2=m_G,\qquad \operatorname{dist}(G',n')^2=4m_G.
\]
By Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{rp:lem:metric}(5),
\[
 \|G'\boxplus n'\|^2=\|G'\|^2+\|n'\|^2+2\langle G',n'\rangle=2\|G'\|^2+2\|n'\|^2-\operatorname{dist}(G',n')^2=0,
\]
so $G'\boxplus n'=0$.

(3) Let $l\ne k$ and $G'_l=G'(h(e_l))$. By (2) and Lemma~\ref{gm:lem:split}(2), $\langle G'_l,G'\rangle+\langle G'_l,n'\rangle\le0$. The variables $S_{h(e_l)}$, $S_{h(e_k)}$ are independent (jointly uniform), and (PC3) for the points $(G_l,0,0,G_k)$ gives $\langle G_l,G_k\rangle=\langle G_l\boxplus0,0\boxplus G_k\rangle=0$; by Lemma~\ref{l7:lem:low}(4), $\langle G'_l,G'\rangle\ge0$.

For large $d$, $W_d$ and $V_d$ (by (1)) are the sums of Lemma~\ref{l5:lem:G}(2) for the jointly uniform families $(S_{h(e_{l'})})_{l'\in[d]\smallsetminus\{k\}}$ and $(S_{h(e_{l'})})_{l'<d}$, both containing $S_{h(e_l)}$, and $G_l$ is measurable with respect to $S_{h(e_l)}$; so $\langle W_d,G_l\rangle=\|G_l\|^2=\langle V_d,G_l\rangle$.

Lemma~\ref{l7:lem:low}(3) with $r=0$ gives $\langle n',G'_l\rangle\ge0$. Hence $\langle G'_l,G'\rangle+\langle G'_l,n'\rangle=0$, and Lemma~\ref{gm:lem:split}(2) gives the splitting.

(4) Let $d\ge n$ and $\rho=\rho_j(h)$. As $h$ is an $n$-block, $\rho$ and $\rho^{-1}$ act through $I_2(n)$ (\S\ref{fr:sss:step}), so $\rho^{-1}\cdot u=u$. By \eqref{fr:eq:rho} and equivariance, $a_l=\rho^{-1}\cdot G_l=G^\uparrow(S_{e_l})$ $(l<d)$; it is centred and measurable with respect to $S_{e_l}$, which depends on the factor $f_{2l}$ only, hence supported on $\{f_{2l}\}$ (proof of Lemma~\ref{l5:lem:explicit}(1)).

So $b=\rho^{-1}\cdot W_d=\boxplus_{l\in[d]\smallsetminus\{k\}}a_l$ is supported on $I_2(d)\smallsetminus\{f_{2k}\}$, and $b\boxplus u$ on $(I_2(d)\smallsetminus\{f_{2k}\})\cup I$ (proof of Lemma~\ref{l5:lem:closed}); $f_{2k}\notin I$ as $k<n$.

By Corollary~\ref{id:cor:orth}, $\langle a_k,w\rangle=0$ for $w\in\{b,u,b\boxplus u\}$, and Lemma~\ref{id:lem:rect} for $(x,x',y,y')=(a_k,0,b,u)$ gives $\langle a_k\boxplus b,u\rangle=\langle a_k\boxplus b,0\boxplus u\rangle=\langle b,u\rangle$.

By (1), $\rho^{-1}\cdot V_d=b\boxplus a_k=a_k\boxplus b$; as $\rho^{-1}$ preserves pairings,
\[
 \langle V_d,u\rangle=\langle a_k\boxplus b,u\rangle=\langle b,u\rangle=\langle W_d,u\rangle,\qquad \langle G_k,u\rangle=\langle a_k,u\rangle=0 .
\]
By Lemma~\ref{l7:lem:low}(4), $\langle G',\pi_*u\rangle\ge\langle G_k,u\rangle=0$, and by Lemma~\ref{l7:lem:low}(3) with $r=0$, $\langle n',\pi_*u\rangle\ge0$. Lemma~\ref{gm:lem:split}(2) for the opposite pair $(G',n')$ gives the assertions.
\end{proof}

\begin{proposition}[Equivariance of the bundle]\label{l7:prop:equiv}
Let $h\in\Gamma_j$, $\gamma$ a weight function and $a\in V_j$ with $\bar a\ne0$. The reduction $\bar h$ of $h$ modulo $p$, $\bar h\,\bar a=\overline{h(a)}$, is well defined and lies in $G_p$, and $h\cdot B^\gamma_F(\bar a)=B^\gamma_F(\overline{h(a)})$, for the action of $\Gamma_j$ on $\mathcal N$.
\end{proposition}

\begin{proof}
The reduction $\bar h$ is well defined ($h(pV_j)\subseteq pV_j$), linear, with inverse $\overline{h^{-1}}$, and $\bar he_l=e_l$ for large $l$; so $\bar h\in G_p$. Let $i\in\N$ be such that $h$ is an $i$-block. Then $\bar he_l=e_l$ $(l\ge i)$ and $\bar hV_{<i}=V_{<i}$, and the same holds for $\bar h^{-1}$; so for $\psi\in\Phi_p$ vanishing below $i$ and $v=v'+v''$ with $v'\in V_{<i}$, $v''\in V_{\ge i}$, $(\bar h\psi)(v)=\psi(\bar h^{-1}v'+v'')=\psi(v'')=\psi(v)$, i.e.\ $\bar h\psi=\psi$.

Let $\mathcal K=\{(x,x')\in\mathcal P(\mathcal N)^2:\ h\cdot x=x'\}$. As $h\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$ and $\mathcal I(\mathbb P^1(\F_p),\cdot\,;s)$ (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{mp:lem:interp}(3)), $\mathcal K$ is pair interpolation closed. By Proposition~\ref{l8:prop:w1}(1) (which uses the first assertion of Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv})), $(B^1_F(d),B^1_F(\bar hd))\in\mathcal K$ for $0\ne d\in V$.

Let $\psi\in\Phi_p$ vanish below $i$. By (O2), $B^1_H(\psi)=\pi_*H_G(\psi)$; by the second assertion of Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}), $H_G(\psi)$ is supported on a finite set disjoint from $I_2(i)$, through which $\rho_j(h)$ acts, so $h\cdot H_G(\psi)=H_G(\psi)$; by \eqref{l6:eq:N3},
\[
 h\cdot B^1_H(\psi)=\pi_*(h\cdot H_G(\psi))=B^1_H(\psi)=B^1_H(\bar h\psi).
\]

Proposition~\ref{l7:prop:restr} for $B'=B$, $c=\bar h$ and $i$ gives $h\cdot B^\gamma_F(d)=B^\gamma_F(\bar hd)$ for $0\ne d\in V$; take $d=\bar a$.
\end{proof}

\begin{proposition}[Splitting and orthogonality]\label{l7:prop:orth}
Let $h\in\Gamma_j$.
\begin{enumerate}
\item For $k\in\N$, a weight function $\gamma$ and $0\ne d\in V$, $B^\gamma_F(d)$ is split by $(G'(h(e_k)),n'_{h,k})$.
\item Let $\gamma,\gamma'$ be weight functions, $0\ne d,d'\in V$, $a,b\ge0$, $y=B^\gamma_F(d)$ and $y'=B^{\gamma'}_F(d')$. Then
\[
 \bigl(a\cdot G'(h(e_0))\boxplus y\bigr)\boxplus\bigl(b\cdot G'(h(e_1))\boxplus y'\bigr)=\bigl(a\cdot G'(h(e_0))\boxplus b\cdot G'(h(e_1))\bigr)\boxplus(y\boxplus y').
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $G'=G'(h(e_k))$, $n'=n'_{h,k}$, and $n>k$ such that $h$ is an $n$-block. Let $z\in\{G',n'\}$. By Proposition~\ref{l8:prop:w1}(2), $\langle z,B^1_F(d)\rangle\ge0$ for $0\ne d\in V$. Let $\psi\in\Phi_p$ vanish below $n$. By (O2) and the second assertion of Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}), $B^1_H(\psi)=\pi_*u$ with $u=H_G(\psi)$ supported on a finite set disjoint from $I_2(n)$, so $\langle z,B^1_H(\psi)\rangle=0$ by Lemma~\ref{l7:lem:opp}(4).

Corollary~\ref{l7:cor:half} for $y=z$ and $i=n$ gives $\langle z,B^\gamma_F(d)\rangle\ge0$. With Lemma~\ref{gm:lem:split}(2) for the opposite pair $(G',n')$ (Lemma~\ref{l7:lem:opp}(2)), $\langle B^\gamma_F(d),G'\rangle+\langle B^\gamma_F(d),n'\rangle=0$, and $B^\gamma_F(d)$ is split by $(G',n')$.

(2) For $k\in\{0,1\}$ let $G'_k=G'(h(e_k))$, $n'_k=n'_{h,k}$ and $\mathcal Q_k$ the set of points split by $(G'_k,n'_k)$. For $t\ge0$, $(t\cdot G'_k,t\cdot n'_k)$ is opposite ($t\cdot G'_k\boxplus t\cdot n'_k=t\cdot(G'_k\boxplus n'_k)=0$ by Lemma~\ref{ex:lem:basic}(1) for $t>0$, and $0\boxplus0=0$), and every $z\in\mathcal Q_k$ is split by it ($\langle z,t\cdot G'_k\rangle+\langle z,t\cdot n'_k\rangle=0$, Lemma~\ref{rp:lem:inner}(1), Lemma~\ref{gm:lem:split}(2)).

By (1), $y,y'\in\mathcal Q_0\cap\mathcal Q_1$; by Lemma~\ref{l7:lem:opp}(3), $G'_0\in\mathcal Q_1$. Put $A=a\cdot G'_0$, $C=b\cdot G'_1$ and $Y=y\boxplus y'$; by Lemma~\ref{gm:lem:split}(3), $A$, $A\boxplus y$ and $Y$ lie in $\mathcal Q_1$. By Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:assoc}, applied to the pair $(C,b\cdot n'_1)$ with $(u,P)=(A\boxplus y,y')$, to the pair $(A,a\cdot n'_0)$ with $(u,P)=(y',y)$, and to the pair $(C,b\cdot n'_1)$ with $(u,P)=(Y,A)$,
\[
 (A\boxplus y)\boxplus(C\boxplus y')=\bigl((A\boxplus y)\boxplus y'\bigr)\boxplus C=\bigl(y'\boxplus(y\boxplus A)\bigr)\boxplus C=(Y\boxplus A)\boxplus C=Y\boxplus(A\boxplus C)=(A\boxplus C)\boxplus Y.\qedhere
\]
\end{proof}

\section{Gram matrices and mixed lifts}\label{nf:heading183}
\sectionopening{In this section, we compute the Gram matrix of the points and use it to study the supports of mixed lifts. We begin in \S\ref{l8:sss:gram} with the Gram matrix of the points of a step datum.}

\subsection{The Gram matrix of the points of a step datum}\label{l8:sss:gram}
We compute the pairings of the values of $\mathcal EG$ and $G^\uparrow$ at one variable (Lemma~\ref{l8:lem:ext}, from a positivity and a domination estimate, Lemma~\ref{l8:lem:aux}), prove that the sums of these values over a jointly uniform family are invariant under the invertible changes of variables preserving the set of extended indices modulo $p$ (Lemma~\ref{l8:lem:mix}), and deduce that the points $Y_G(N,d)$ of \S\ref{fr:sss:step} do not depend on the choice of $(g,\sigma)$, are equivariant, and have the Gram matrix $\langle Y_G(N,d),Y_G(N',d)\rangle=d\,m_G+\dim(N\cap N')\log p$ (Lemma~\ref{l8:lem:Y}).

With the tightness of part~(\ref{lc:inp:calc:equiv}) of Proposition~\ref{l9:prop:calc} (proved in \S\ref{l9:sss:calc} from Lemmas~\ref{l8:lem:mix}, \ref{l8:lem:Y}) this gives the equivariance of the points of weight $1$ of the bundle and their pairings with the opposite pairs $(G'(h(e_k)),n'_{h,k})$ (Proposition~\ref{l8:prop:w1}), used in Propositions~\ref{l7:prop:equiv} and~\ref{l7:prop:orth}.

We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{fr:sss:step}, \ref{l5:sss:cone}, \ref{l7:sss:gen}; $m_G=j\,h(\eta)$, $R_j=\Z/q_j\Z$, $[d]=\{0,\dots,d-1\}$. We use (PC1)--(PC3) (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}), Lemmas~\ref{ex:lem:basic}, \ref{ex:lem:prob}, \ref{ex:lem:dom}, \ref{ex:lem:joint}, \ref{ex:lem:digit}, \ref{ex:lem:fpair}, \ref{ex:inp:box}, \ref{ex:lem:boxY}, Corollary~\ref{id:cor:orth}, Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}, \ref{gm:lem:flat}, \ref{l5:lem:split}, \ref{l5:lem:G}, \ref{s4:lem:mono} and~(H2) of Lemma~\ref{md:lem:hom}.

Put $x_0=G^\uparrow$ and $x_1=\mathcal EG$, assignments of length $j+1$, and for $L\in\mathfrak E^{(j+1)}_P$ let $\Delta^\flat(L)=\Delta^\flat_{\eta,l}(L)=\Delta^j_{1-\gamma_{\eta,l}}(L^\flat)$, which is centred and measurable with respect to $L^\flat$ (Lemma~\ref{ex:lem:digit}(3)). A point measurable with respect to a variable depending on a finite set $I$ is supported on $I$, and an invariant point is supported on $\varnothing$; so, by Corollary~\ref{id:cor:orth}, $\langle y,z\rangle=0$ for $y$ invariant and $z$ centred and measurable with respect to such a variable.

\begin{lemma}[Positivity and domination]\label{l8:lem:aux}
Let $x,y$ be equivariant centred assignments of length $j+1$ with $x\preceq x$, $L\in\mathfrak E^{(j+1)}_P$, and $u$ a point measurable with respect to $L$.
\begin{enumerate}
\item $\langle x(L),u\rangle\ge0$.
\item If $x\preceq\mathfrak p$ and $x\preceq y$, then $\|x(L)\|^2\le\langle x(L),y(L)\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $L$ depend on the finite set $I$, choose $m$ with $f=f^{(q_j)}_m\notin I$ and a bijection $\beta$ from the values of $\omega_f$ onto $R_j$, and put $D=\beta(\omega_f)$. Then $D\in\mathfrak E^{(j+1)}_P$ is independent of $L$ and $\mathfrak p(D)=\eta_{\{f\}}$; $(L,D)$, $(D,L)$ are jointly uniform, and $L+D$ is uniform and independent of $L$ (Lemma~\ref{ex:lem:prob}(2)).

The points $x(L+D)$, $x(D)$ are centred and measurable with respect to $L+D$, resp.\ $D$. For $w$ measurable with respect to $L$, the second identity of (PC3) for the independent pairs $(L+D,L)$, $(D,L)$ and the points $(x(L+D),0,0,w)$, $(x(D),0,0,w)$, $(x(D),0,x(L),w)$ gives
\begin{equation}\label{l8:eq:orth}
 \langle x(L+D),w\rangle=\langle x(D),w\rangle=0,\qquad \langle x(L)\boxplus x(D),w\rangle=\langle x(L),w\rangle .
\end{equation}
(1) By $x\preceq x$ at $(L,D)$, $x(L+D)\boxplus x(D)=x(L)\boxplus x(D)$; by \eqref{l8:eq:orth} for $w=u$ and Lemma~\ref{rp:lem:inner}(3),
\[
 \langle x(L),u\rangle=\langle x(L+D)\boxplus x(D),u\rangle\ge\langle x(L+D),u\rangle+\langle x(D),u\rangle=0 .
\]
(2) Put $s=x(D+L)$ and $w=x(D)\boxplus y(L)$. By (H2) there is $\gamma\in\mathcal G$ with $\gamma\cdot L=L+D$, so $s=\gamma\cdot x(L)$ and $\|s\|=\|x(L)\|$. By $x\preceq y$ at $(D,L)$, $s\boxplus y(L)=w$; by $x\preceq\mathfrak p$ at $(L,D)$, $s\boxplus\mathfrak p(D)=x(L)\boxplus\mathfrak p(D)$. By \eqref{l8:eq:orth} for $w=y(L)$ and Lemma~\ref{rp:lem:inner}(3),
\[
 \|x(L)\|^2=\langle s,s\rangle+\langle s,y(L)\rangle\le\langle s,w\rangle .
\]
The pair $(\eta_{\{f\}},\theta_{\{f\}})$ is opposite (Lemma~\ref{ex:lem:fpair}(1)); $x(D)$ is supported on $\{f\}$, hence split by it (Lemma~\ref{ex:inp:box}); $y(L)$ and $x(L)$ are supported on $I$, hence split (Lemma~\ref{ex:lem:fpair}(3)); so $w$ is split (Lemma~\ref{gm:lem:split}(3)). Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{l5:lem:split} and the second identity of (PC3) for $(D,L)$ and $(x(D),0,y(L),x(L))$ give
\[
 \langle w,s\rangle+\langle w,\eta_{\{f\}}\rangle\le\langle w,x(L)\boxplus\eta_{\{f\}}\rangle=\langle w,x(L)\rangle+\langle w,\eta_{\{f\}}\rangle,\qquad \langle w,x(L)\rangle=\langle y(L),x(L)\rangle .
\]
Hence $\|x(L)\|^2\le\langle s,w\rangle\le\langle y(L),x(L)\rangle$.
\end{proof}

\begin{lemma}[$\mathcal EG$ and $G^\uparrow$ at one variable]\label{l8:lem:ext}
Let $c,c'\in\{0,1\}$, $L\in\mathfrak E^{(j+1)}_P$ and $(L,L')$ jointly uniform modulo $q_j$.
\begin{enumerate}
\item $x_c$ is equivariant and centred; $x_c(L)$ is measurable with respect to $L$; $x_c(\beta L)=x_c(L)$ for $\beta\in R_j^\times$.
\item If $c\le c'$, then $x_c\preceq x_{c'}$. Moreover $x_1(L+pL')\boxplus x_0(L')=x_1(L)\boxplus x_0(L')$.
\item $\langle x_c(L),x_{c'}(L)\rangle=m_G+cc'\log p$, and $x_c(L)\boxplus x_{c'}(L)$ is centred.
\end{enumerate}
\end{lemma}

\begin{proof}
For a uniform $e:\Omega\to\F_p$, $\mathfrak p(e)=\Delta^1_1(e)=\Gamma_1(e)$ (Lemma~\ref{ex:lem:digit}(2)), so by Lemma~\ref{ex:lem:digit}(1) and Proposition~\ref{ex:inp:dcone}(a)
\begin{equation}\label{l8:eq:logp}
 \|\mathfrak p(e)\|^2=\int_{[1,p)}\frac{d\mu}\mu=\log p .
\end{equation}
Write $U=\delta_0(L)$, $A=L^\flat$; $L$ is a bijective function of $(U,A)$, so $U,A$ are uniform and independent, $\mathfrak p(L)=\mathfrak p(U)\boxplus\mathfrak p(A)$ (PC2), and $x_1(L)=\mathfrak p(U)\boxplus G(A)$. If $j=0$, then $G=0$, $x_0=0$, $m_G=0$ and $x_1(L)=\mathfrak p(L)$ (proof of Lemma~\ref{l2:lem:basic}(2)); (1) follows from Lemma~\ref{ex:lem:basic}(2),(3), (PC1), (2) from $\mathfrak p\preceq\mathfrak p$ ((PC2) as in Lemma~\ref{s4:lem:mono}) and $0\boxplus y=y$, (3) from \eqref{l8:eq:logp} and $2\cdot\mathfrak p(L)$ centred. Let $j\ge1$.

(1) For $x_0$ this is Lemma~\ref{l5:lem:G}(1). By Lemma~\ref{l2:lem:basic}(2), (L1) and Lemma~\ref{s4:lem:mono} for $c=1$ and $x=G$ (with $\mathcal E_1G=\mathcal EG$), $x_1$ is equivariant and centred. Measurability follows from equivariance. Let $\beta\in R_j^\times$, $\tilde\beta,\tilde U$ representatives in $\{0,\dots,q_j-1\}$, $\{0,\dots,p-1\}$, and $\kappa(U)=\lfloor\tilde\beta\tilde U/p\rfloor\bmod p^j$.

As $\tilde L\equiv\tilde U+p\tilde A$, $\delta_0(\beta L)=\bar\beta U$ and $(\beta L)^\flat=\beta'A+\kappa(U)$ with the unit $\beta'=\beta\bmod p^j$. The variables $\bar\beta U$, $U$ define the same partition, so $\mathfrak p(\delta_0(\beta L))=\mathfrak p(U)$. By Lemma~\ref{ex:lem:dom}(2) for $x=G\preceq\mathfrak p$, $E=\beta'A$ (uniform, independent of $U$) and $Z=U$, and by (L2),
\[
 x_1(\beta L)=G(\beta'A+\kappa(U))\boxplus\mathfrak p(U)=G(\beta'A)\boxplus\mathfrak p(U)=G(A)\boxplus\mathfrak p(U)=x_1(L).
\]
(2) $x_0\preceq x_0$ by Lemma~\ref{l5:lem:G}(1), $x_0\preceq x_1$ is (L6), and $x_1\preceq x_1$ is Lemma~\ref{s4:lem:mono} for $c=1$, $x=x'=G$ ((L3)). For the second assertion put $A'=L'^{[j]}$. As $(L,L')$ is a bijective image of $(U,A,A',\delta_j(L'))$, these are jointly uniform; so $U$ is independent of $(A,A')$, and $(A,A')$ is jointly uniform modulo $p^j$.

Since $\delta_0(L+pL')=U$ and $(L+pL')^\flat=A+A'$, Lemma~\ref{ex:lem:basic}(4) (with $c=\mathfrak p(U)$) and (L3) give
\[
 x_1(L+pL')\boxplus x_0(L')=\mathfrak p(U)\boxplus\bigl(G(A+A')\boxplus G(A')\bigr)=\mathfrak p(U)\boxplus\bigl(G(A)\boxplus G(A')\bigr)=x_1(L)\boxplus x_0(L').
\]
(3) If $c=c'$, then $x_c(L)\boxplus x_c(L)=2\cdot x_c(L)$ is centred (Lemma~\ref{rp:lem:inner}(2), Lemma~\ref{ex:lem:basic}(3)). $\|x_0(L)\|^2=m_G$ by Lemma~\ref{l2:lem:basic}(2). The second identity of (PC3) for $(U,A)$ and $(\mathfrak p(U),\mathfrak p(U),G(A),G(A))$ and \eqref{l8:eq:logp} give $\|x_1(L)\|^2=\log p+m_G$.

Let $(c,c')=(0,1)$ (the case $(1,0)$ is symmetric). By the proof of Lemma~\ref{sa:lem:ladder} applied to $G$ (as in the proof of Lemma~\ref{l2:lem:basic}(2)), \eqref{sa:eq:complement} holds for $G$: $G(A)\boxplus\Delta^j_{1-\gamma_{\eta,l}}(A)=\mathfrak p(A)$. With Lemma~\ref{ex:lem:basic}(4) ($\mathfrak p(U)$ centred and measurable with respect to $U$),
\begin{equation}\label{l8:eq:compl}
 x_1(L)\boxplus\Delta^\flat(L)=\mathfrak p(U)\boxplus\bigl(G(A)\boxplus\Delta^j_{1-\gamma_{\eta,l}}(A)\bigr)=\mathfrak p(U)\boxplus\mathfrak p(A)=\mathfrak p(L).
\end{equation}
Lemma~\ref{l8:lem:aux}(1) for $x=x_0$, $u=\Delta^\flat(L)$, and Lemma~\ref{l8:lem:aux}(2) for $x=x_0\preceq\mathfrak p$ (Lemma~\ref{l5:lem:G}(1)), $y=x_1$, give $\langle x_0(L),\Delta^\flat(L)\rangle\ge0$ and $\langle x_0(L),x_1(L)\rangle\ge m_G$. By \eqref{l8:eq:compl}, Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{l5:lem:G}(1),
\[
 m_G=\langle x_0(L),\mathfrak p(L)\rangle\ge\langle x_0(L),x_1(L)\rangle+\langle x_0(L),\Delta^\flat(L)\rangle\ge m_G ;
\]
so $\langle x_0(L),x_1(L)\rangle=m_G$ and $\langle x_0(L),\Delta^\flat(L)\rangle=0$.

\emph{Centring.} Let $N$ be as in Lemma~\ref{ex:lem:boxY} for $Y=L$: $\mathfrak p(L)\boxplus N=0$, $N$ is centred and supported on a finite set, and every point measurable with respect to $L$ is split by $(N,\mathfrak p(L))$. Put $n=x_1(L)$, $n'=\Delta^\flat(L)\boxplus N$.

By Lemma~\ref{gm:lem:assoc} for $(N,\mathfrak p(L))$, $u=n$, $P=\Delta^\flat(L)$, and \eqref{l8:eq:compl}, $n\boxplus n'=\mathfrak p(L)\boxplus N=0$; so $(n,n')$ is opposite. For $z$ measurable with respect to $L$, Lemma~\ref{l5:lem:split} for $(N,\mathfrak p(L))$ and Lemma~\ref{gm:lem:split}(2) give
\begin{equation}
 \langle z,n'\rangle=\langle z,\Delta^\flat(L)\rangle+\langle z,N\rangle=\langle z,\Delta^\flat(L)\rangle-\langle z,\mathfrak p(L)\rangle .
\end{equation}
For $z=x_0(L)$, $\langle z,n\rangle+\langle z,n'\rangle=m_G+0-m_G=0$. For an invariant $z$ (which is measurable with respect to $L$), $\langle z,n\rangle=\langle z,\Delta^\flat(L)\rangle=\langle z,\mathfrak p(L)\rangle=0$ (Corollary~\ref{id:cor:orth}, (PC1)), so $\langle z,n\rangle+\langle z,n'\rangle=0$.

By Lemma~\ref{gm:lem:split}(2), $x_0(L)$ and every invariant $z$ are split by $(n,n')$, and Lemma~\ref{l5:lem:split} gives $\langle z,x_0(L)\boxplus x_1(L)\rangle=\langle z,x_0(L)\rangle+\langle z,x_1(L)\rangle=0$ for invariant $z$. So $x_0(L)\boxplus x_1(L)$ is centred.
\end{proof}

For a family $Z=(Z_\alpha)_{\alpha<r}$ jointly uniform modulo $q_j$ and $c\in\{0,1\}^r$ put $X_c(Z)=\boxplus_{\alpha<r}x_{c_\alpha}(Z_\alpha)$, and let $\mathsf P_c$ be the set of $M\in GL_r(R_j)$ with $M_{\alpha\beta}\in pR_j$ whenever $c_\alpha=1$ and $c_\beta=0$; $(MZ)_\alpha=\sum_\beta M_{\alpha\beta}Z_\beta$.

\begin{lemma}[Mixed sums]\label{l8:lem:mix}
Let $Z$ be jointly uniform modulo $q_j$ and $c,c'\in\{0,1\}^r$.
\begin{enumerate}
\item $X_c(Z)$ does not depend on the order of summation, it is centred and measurable with respect to $Z$, and
\[
 \langle X_c(Z),X_{c'}(Z)\rangle=r\,m_G+\#\{\alpha:c_\alpha=c'_\alpha=1\}\log p,\qquad \langle X_c(Z),w\rangle=\langle x_{c_\alpha}(Z_\alpha),w\rangle
\]
for $\alpha<r$ and $w$ measurable with respect to $Z_\alpha$.
\item $X_c(MZ)=X_c(Z)$ for $M\in\mathsf P_c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As in the proof of Lemma~\ref{l5:lem:G}(2), with $\mathcal K_\alpha=\{t\cdot x_{c_\alpha}(Z_\alpha):t\ge0\}$ (Lemma~\ref{l8:lem:ext}(1)), Lemma~\ref{ex:lem:joint} and Lemma~\ref{gm:lem:flat} give the first assertions and the last identity. For the Gram identity, induction on $r$; for $r=0$, $X_c(Z)=X_{c'}(Z)=0$ and both sides vanish.

Let $r\ge1$; write $X_c(Z)=x_{c_0}(Z_0)\boxplus R$, $X_{c'}(Z)=x_{c'_0}(Z_0)\boxplus R'$ with $R=X_{c|_{\ge1}}(Z_{\ge1})$, $R'=X_{c'|_{\ge1}}(Z_{\ge1})$, $Z_{\ge1}=(Z_\alpha)_{1\le\alpha<r}$, measurable with respect to $Z_{\ge1}$, which is independent of $Z_0$.

By Lemma~\ref{l8:lem:ext}(3), $x_{c_0}(Z_0)$, $x_{c'_0}(Z_0)$ and their sum are centred, and the second identity of (PC3) and Lemma~\ref{l8:lem:ext}(3) give $\langle X_c(Z),X_{c'}(Z)\rangle=m_G+c_0c'_0\log p+\langle R,R'\rangle$. $Z_{\ge1}$ is jointly uniform modulo $q_j$ (a coordinate image of $Z$), so the induction hypothesis gives $\langle R,R'\rangle=(r-1)m_G+\#\{\alpha\ge1:c_\alpha=c'_\alpha=1\}\log p$, and the identity for $Z$ follows.

(2) $M\in GL_r(R_j)$ lies in $\mathsf P_c$ if and only if the reduction $\bar M$ maps $U_c=\{v\in\F_p^r:v_\beta=0\text{ for }c_\beta=0\}$ into itself by $v\mapsto v\bar M$; as $\bar M$ is invertible, $U_c\bar M=U_c$, and $\mathsf P_c$ is a group. Let $\mathcal A$ be the set of $M\in\mathsf P_c$ with $X_c(MW)=X_c(W)$ for every jointly uniform $W$; $MW$ is jointly uniform (a bijective image of $W$), so $T\in\mathcal A$ and $M\in\mathcal A$ imply $TM\in\mathcal A$.

Let $\mathcal T$ consist of $\operatorname{diag}(u)$ $(u\in(R_j^\times)^r)$, $E_{\alpha\beta}(m)=1+m\,e_{\alpha\beta}$ with $\alpha\ne\beta$, $m\in R_j$ and $(c_\alpha,c_\beta)\ne(1,0)$, and $E_{\alpha\beta}(m)$ with $m\in pR_j$. $\mathcal T\subseteq\mathsf P_c$ and $\mathcal T$ is closed under inverses. We show $\mathcal T\subseteq\mathcal A$.

For $\operatorname{diag}(u)$ this is Lemma~\ref{l8:lem:ext}(1). Let $T=E_{\alpha\beta}(m)$, $m$ the image of $n\in\N$, and $W'=TW$, so $W'_\alpha=W_\alpha+nW_\beta$. By (1), $X_c(W')=(x_{c_\alpha}(W'_\alpha)\boxplus x_{c_\beta}(W_\beta))\boxplus R$ and $X_c(W)=(x_{c_\alpha}(W_\alpha)\boxplus x_{c_\beta}(W_\beta))\boxplus R$ with the same $R$.

The pairs $(W_\alpha+kW_\beta,W_\beta)$ are jointly uniform; if $c_\alpha\le c_\beta$, then $x_{c_\alpha}\preceq x_{c_\beta}$ (Lemma~\ref{l8:lem:ext}(2)), and if $(c_\alpha,c_\beta)=(1,0)$ and $m\in pR_j$, we take $n=pn'$ and use the second assertion of Lemma~\ref{l8:lem:ext}(2). Put $s=1$, $n_0=n$ in the first case and $s=p$, $n_0=n'$ in the second.

By induction on $k\le n_0$, $x_{c_\alpha}(W_\alpha+skW_\beta)\boxplus x_{c_\beta}(W_\beta)=x_{c_\alpha}(W_\alpha)\boxplus x_{c_\beta}(W_\beta)$: for $k=0$ both sides agree, and for $k<n_0$ the relation of Lemma~\ref{l8:lem:ext}(2) just quoted, for the jointly uniform pair $(L,L')=(W_\alpha+skW_\beta,W_\beta)$ gives
\[
 x_{c_\alpha}\bigl(W_\alpha+s(k+1)W_\beta\bigr)\boxplus x_{c_\beta}(W_\beta)=x_{c_\alpha}(L+sL')\boxplus x_{c_\beta}(L')=x_{c_\alpha}(W_\alpha+skW_\beta)\boxplus x_{c_\beta}(W_\beta).
\]
For $k=n_0$, $W_\alpha+sn_0W_\beta=W'_\alpha$, so
\[
 x_{c_\alpha}(W'_\alpha)\boxplus x_{c_\beta}(W_\beta)=x_{c_\alpha}(W_\alpha)\boxplus x_{c_\beta}(W_\beta).
\]

It remains to write every $M\in\mathsf P_c$ as a product of elements of $\mathcal T$, i.e.\ to reduce $M$ to $1$ by left multiplications by $\mathcal T$; we use induction on $r$, for all $c\in\{0,1\}^r$. For $r=0$ there is nothing to show; for $r=1$, $\operatorname{diag}(M_{00}^{-1})M=1$. Let $r\ge2$.

As $U_c\bar M=U_c$, $\bar M$ induces automorphisms of $U_c$ and of $\F_p^r/U_c$, so the blocks $(\bar M_{\alpha\beta})_{c_\alpha=c_\beta=1}$ and $(\bar M_{\alpha\beta})_{c_\alpha=c_\beta=0}$ are invertible.

Hence there is $a$ with $c_a=c_0$ and $M_{a0}\in R_j^\times$. If $M_{00}\notin R_j^\times$, replace $M$ by $E_{0a}(1)M$ ($c_0=c_a$), which has the unit $M_{00}+M_{a0}$ at $(0,0)$; then $\operatorname{diag}(M_{00}^{-1},1,\dots,1)M$ has $1$ at $(0,0)$. For $\alpha\ne0$, $E_{\alpha0}(-M_{\alpha0})\in\mathcal T$: if $(c_\alpha,c_0)=(1,0)$, then $M_{\alpha0}\in pR_j$ (the products remain in $\mathsf P_c$).

After these steps the first column is $e_0$, and the block $M'=(M_{\alpha\beta})_{\alpha,\beta\ge1}$ is invertible and lies in $\mathsf P_{c|_{\ge1}}$. By induction, left multiplications by elements of $\mathcal T$ supported on the indices $\ge1$ (which keep the first column $e_0$) reduce $M'$ to $1$. Finally $E_{0\beta}(-M_{0\beta})\in\mathcal T$ $(\beta\ge1)$, as $M_{0\beta}\in pR_j$ if $(c_0,c_\beta)=(1,0)$, clears the first covector.
\end{proof}

A pair $(g,\sigma)$ \emph{represents} $(N,d)$ if $g\in\Gamma_j$ is a $d$-block, $\sigma\subseteq[d]$ and $N=\operatorname{span}_{\F_p}\{\overline{g(e_k)}:k\in\sigma\}$. For a $d$-block $g$, the vectors $\overline{g(e_k)}$ $(k<d)$ form a basis of $V_{<d}$, and $(S_{g(e_k)})_{k<d}=\rho_j(g)\cdot(S_{e_k})_{k<d}$ is jointly uniform \eqref{fr:eq:rho}; so $Y_G(g,\sigma,d)=X_c((S_{g(e_k)})_{k<d})$ with $c_k=[k\in\sigma]$, and Lemma~\ref{l8:lem:mix}(1) applies to it.

\begin{lemma}[The points $Y_G(N,d)$]\label{l8:lem:Y}
Let $d\in\N$ and $N,N'\subseteq V_{<d}$ be subspaces.
\begin{enumerate}
\item $Y_G(N,d)=Y_G(g,\sigma,d)$ for every pair $(g,\sigma)$ representing $(N,d)$, and such pairs exist; $Y_G(0,d)=V^G_d$.
\item $h\cdot Y_G(N,d)=Y_G(\bar hN,d)$ for every $d$-block $h\in\Gamma_j$, with its reduction $\bar h$ as in Proposition~\ref{l7:prop:equiv}.
\item $\langle Y_G(N,d),Y_G(N',d)\rangle=d\,m_G+\dim(N\cap N')\log p$.
\item $\langle Y_G(N,d),G^\uparrow(S_a)\rangle=m_G$ for $a\in V_j$ with $\bar a\ne0$ and $a_k=0$ $(k\ge d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Lifting bases.} Let $b_0,\dots,b_{d-1}$ be a basis of $V_{<d}$ and $\tilde b_k\in\sum_{l<d}R_je_l$ with $\bar{\tilde b}_k=b_k$. The matrix of $(\tilde b_k)_{k<d}$ reduces to an invertible matrix over $\F_p$, so its determinant is a unit of the local ring $R_j$; hence $g(e_k)=\tilde b_k$ $(k<d)$, $g(e_k)=e_k$ $(k\ge d)$ defines a $d$-block $g$ with $\overline{g(e_k)}=b_k$.

(1) Existence: lift a basis of $V_{<d}$ extending a basis $(b_k)_{k\in\sigma}$ of $N$. Let $(g,\sigma)$, $(g',\sigma')$ represent $(N,d)$. Then $|\sigma|=\dim N=|\sigma'|$; let $\pi$ be a permutation of $[d]$ with $\pi(\sigma)=\sigma'$. Write $g'(e_k)=\sum_{l<d}M_{kl}g(e_l)$ $(k<d)$, $M\in GL_d(R_j)$ ($g^{-1}g'$ is a $d$-block), and $Z_l=S_{g(e_l)}$; $S_{g'(e_k)}=\sum_lM_{kl}Z_l$, as $a\mapsto S_a$ is linear. By Lemma~\ref{l8:lem:mix}(1), reindexing by $\pi$,
\[
 Y_G(g',\sigma',d)=\mathop{\boxplus}_{\alpha<d}x_{[\pi\alpha\in\sigma']}\bigl(S_{g'(e_{\pi\alpha})}\bigr)=X_c(M'Z),\qquad c_\alpha=[\alpha\in\sigma],\quad M'_{\alpha l}=M_{\pi\alpha,l}.
\]
For $\alpha\in\sigma$, $\overline{g'(e_{\pi\alpha})}=\sum_l\bar M_{\pi\alpha,l}\overline{g(e_l)}\in N=\operatorname{span}\{\overline{g(e_l)}:l\in\sigma\}$, so $\bar M_{\pi\alpha,l}=0$ for $l\notin\sigma$; thus $M'\in\mathsf P_c$, and Lemma~\ref{l8:lem:mix}(2) gives
\[
 Y_G(g',\sigma',d)=X_c(Z)=Y_G(g,\sigma,d).
\]
As the fixed pair of the definition represents $(N,d)$, $Y_G(N,d)=Y_G(g,\sigma,d)$. The pair $(1,\varnothing)$ represents $(0,d)$, and $Y_G(1,\varnothing,d)=V^G_d$.

(2) Let $(g,\sigma)$ represent $(N,d)$. Then $hg$ is a $d$-block and $\overline{hg(e_k)}=\bar h\,\overline{g(e_k)}$, so $(hg,\sigma)$ represents $(\bar hN,d)$. $h$ acts by $\rho_j(h)\in\mathcal G$, which commutes with $\boxplus$; by equivariance and \eqref{fr:eq:rho}, $h\cdot x_c(S_{g(e_k)})=x_c(S_{hg(e_k)})$. By (1),
\[
 h\cdot Y_G(N,d)=Y_G(hg,\sigma,d)=Y_G(\bar hN,d).
\]

(3) Choose a basis $(b_k)_{k<d}$ of $V_{<d}$ and $\sigma,\sigma'\subseteq[d]$ such that $(b_k)_{k\in\sigma\cap\sigma'}$, $(b_k)_{k\in\sigma}$, $(b_k)_{k\in\sigma'}$ are bases of $N\cap N'$, $N$, $N'$ (extend a basis of $N\cap N'$ to bases of $N$ and of $N'$; their union is a basis of $N+N'$; extend it to $V_{<d}$), and lift it to $g$.

By (1), $Y_G(N,d)=X_c(Z)$, $Y_G(N',d)=X_{c'}(Z)$ with $Z_k=S_{g(e_k)}$, $c_k=[k\in\sigma]$, $c'_k=[k\in\sigma']$; Lemma~\ref{l8:lem:mix}(1) gives $d\,m_G+|\sigma\cap\sigma'|\log p$.

(4) As in (3), with $N'=\F_p\bar a$, choose the basis with $b_i=\bar a$ for the index $i$ of the line, and lift it with $g(e_i)=a$. By (1) and Lemma~\ref{l8:lem:mix}(1) for $w=G^\uparrow(S_a)=x_0(Z_i)$ and Lemma~\ref{l8:lem:ext}(3), $\langle Y_G(N,d),G^\uparrow(S_a)\rangle=\langle x_{c_i}(Z_i),x_0(Z_i)\rangle=m_G$.
\end{proof}

\begin{proposition}[Points of weight $1$]\label{l8:prop:w1}
Let $B$ be the bundle of $\mathsf O$, $0\ne d\in V$, $h\in\Gamma_j$ with reduction $\bar h\in G_p$ (Proposition~\ref{l7:prop:equiv}), and $k\in\N$.
\begin{enumerate}
\item $h\cdot B^1_F(d)=B^1_F(\bar hd)$, for the action of $\Gamma_j$ on $\mathcal N$.
\item $\|B^1_F(d)\|^2=\log p$, $\langle G'(h(e_k)),B^1_F(d)\rangle\ge0$ and $\langle n'_{h,k},B^1_F(d)\rangle\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use only the tightness assertion in Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}). Its proof uses the block decomposition and Lemma~\ref{l9:lem:tail}. The present proposition enters only the subsequent verification of the weight axioms.
Put $Y_n=Y_G(\F_pd,n)$; by Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}), $(Y_n)_n$ is tight along $(V_n)_n$, $V_n=V^G_n$, and $B^1_F(d)=\operatorname{low}((Y_n)_n)$ by (O1). Let $n_0$ be such that $h$ is an $n_0$-block, $k<n_0$ and $d,\bar hd\in V_{<n_0}$; then these hold for $n\ge n_0$.

(1) For $n\ge n_0$, Lemma~\ref{l8:lem:Y}(2) gives $h\cdot Y_n=Y_G(\F_p\bar hd,n)=:Y'_n$. $(Y'_n)_n$ is tight (Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}) for $\bar hd$), and so is $(h\cdot Y_n)_n$, which agrees with it for $n\ge n_0$.

By (N3), (O1) and (N1), $h\cdot B^1_F(d)=\operatorname{low}((h\cdot Y_n)_n)$, $B^1_F(\bar hd)=\operatorname{low}((Y'_n)_n)$, and
\[
 \operatorname{dist}(\operatorname{low}((h\cdot Y_n)_n),\operatorname{low}((Y'_n)_n))=\lim_{\mathcal U}d_{V_n}(h\cdot Y_n,Y'_n)=0,
\]
as $\mathcal U$ contains $\{n\ge n_0\}$.

(2) Let $n\ge n_0$. By Lemma~\ref{l8:lem:Y}(1),(3),
\[
 \|Y_n\|^2=n\,m_G+\log p,\qquad \|V_n\|^2=\langle V_n,Y_n\rangle=n\,m_G,\qquad \operatorname{dist}(Y_n,V_n)^2=\log p ,
\]
and Lemma~\ref{l7:lem:low}(2) gives $\|B^1_F(d)\|^2=\log p$. With $a=h(e_k)$ and $u=G^\uparrow(S_a)$, Lemma~\ref{l8:lem:Y}(4) for $N=\F_pd$ and $N=0$ gives $\langle Y_n,u\rangle-\langle V_n,u\rangle=0$; Lemma~\ref{l7:lem:low}(3) with $r=0$ gives $\langle B^1_F(d),\pi_*u\rangle\ge0$, and $\pi_*u=G'(h(e_k))$.

With $W_n=W^{h,k}_n=\boxplus_{l\in[n]\smallsetminus\{k\}}G^\uparrow(S_{h(e_l)})$, Lemma~\ref{l8:lem:mix}(1) for the jointly uniform family $(S_{h(e_l)})_{l\in[n]\smallsetminus\{k\}}$ and $c=0$, Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{l8:lem:Y}(4) give
\[
 \|W_n\|^2=(n-1)m_G,\qquad \langle W_n,Y_n\rangle\ge\sum_{l\in[n]\smallsetminus\{k\}}\langle G^\uparrow(S_{h(e_l)}),Y_n\rangle=(n-1)m_G,
\]
\[
 d_{V_n}(W_n,Y_n)^2\le\operatorname{dist}(W_n,Y_n)^2\le(n-1)m_G+n\,m_G+\log p-2(n-1)m_G=m_G+\log p .
\]
$(W_n)_n$ is tight (Lemma~\ref{l7:lem:opp}(1)), $n'_{h,k}=\operatorname{low}((W_n)_n)$ and $\|n'_{h,k}\|^2=m_G$ (Lemma~\ref{l7:lem:opp}(2)); (N1) gives $\operatorname{dist}(n'_{h,k},B^1_F(d))^2\le m_G+\log p$, and by Lemma~\ref{rp:lem:metric}(5)
\[
 2\langle n'_{h,k},B^1_F(d)\rangle=\|n'_{h,k}\|^2+\|B^1_F(d)\|^2-\operatorname{dist}(n'_{h,k},B^1_F(d))^2\ge m_G+\log p-(m_G+\log p)=0 .\qedhere
\]
\end{proof}


\subsection{Tightness, supports and the lift \texorpdfstring{$\mathcal EG$}{EG}}\label{l9:sss:calc}
We prove the parts of the calculus of lifts that concern the points of weight $1$ of a step datum and the lift $\mathcal EG$ (Proposition~\ref{l9:prop:calc}): the tightness of the sequences $(Y_G(\F_pd,d'))_{d'}$ along $(V^G_{d'})_{d'}$, from a uniform tail estimate for couplings of two points translated by a common point (Lemma~\ref{l9:lem:tail}); the supports of the points $H_G(\varphi)$, from the cancellation of the terms at the indices $k$ with $\varphi(e_k)=0$ by the complement identity \eqref{l8:eq:compl} and the factor pairs (Lemma~\ref{l9:lem:H}); and $\mathcal EG\in\operatorname{Lift}(1,1)$.

We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l4:sss:comp}, \ref{l7:sss:gen}, \ref{l8:sss:gram}: $\mathsf O=(\mathfrak N,B)$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$, $V_d=V^G_d$, $m_G=j\,h(\eta)$, $x_0=G^\uparrow$, $x_1=\mathcal EG$, $[d]=\{0,\dots,d-1\}$, $f_k=f^{(q_j)}_{2k}$ (the factor on which $S_{e_k}$ depends), $I_r=\{f_k:k\in r\}$ for $r\subseteq\N$ finite, so $I_2(n)=I_{[n]}$, and $T_A$ is as before Lemma~\ref{l4:lem:tight}.

We use Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, \ref{rp:lem:inner}, \ref{rp:lem:densecomplete}, \ref{gm:lem:close}, \ref{gm:lem:split}, \ref{gm:lem:assoc}, \ref{gm:lem:flat}, \ref{ex:lem:basic}, \ref{ex:lem:joint}, \ref{ex:lem:digit}, \ref{ex:inp:box}, \ref{ex:lem:fpair}, Corollary~\ref{id:cor:orth}, (PC1)--(PC3), Remark~\ref{mp:rem:order}, and Lemma~\ref{s4:lem:mono}.

For a point $w$ and $k\ge1$ let $R_kw$ be the step-finite point of the proof of Lemma~\ref{rp:lem:densecomplete}(1) (with $\delta=1/k$): $(R_kw)_{\ge a}=W$ for $a\le-k$, $w_{\ge\delta\lceil a/\delta\rceil}$ for $-k<a\le k$, and $0$ for $a>k$; there $\operatorname{dist}(w,R_kw)\to0$ $(k\to\infty)$.

\begin{lemma}[Uniform tails]\label{l9:lem:tail}
Let $x,y$ be points of a filtered space and $k\ge1$. For every point $w$ and $A\ge2k$,
\[
 T_A(x\boxplus w,\ y\boxplus w)^{1/2}\le\operatorname{dist}(x,R_kx)+\operatorname{dist}(y,R_ky).
\]
In particular, for every $\varepsilon>0$ there is $A$ with $T_A(x\boxplus w,y\boxplus w)\le\varepsilon$ for all points $w$.
\end{lemma}

\begin{proof}
\emph{Closeness.} For $a>k$, $(R_kx)_{\ge a}=0\subseteq(R_ky)_{\ge a-2k}$; for $a\le k$, $a-2k\le-k$ and $(R_ky)_{\ge a-2k}=W$. With the symmetric inclusions, $R_kx$, $R_ky$ are $2k$-close, and so are $u=R_kx\boxplus w$, $v=R_ky\boxplus w$ (Lemma~\ref{gm:lem:close}(2)).

\emph{Vanishing tails.} Let $c=2k$. As $u_{\ge s}\subseteq v_{\ge s-c}$, $\operatorname{rel}(u_{\ge s},v_{\ge s-c})=0$, and Lemma~\ref{rp:lem:metric}(1) gives $\nu_{u,v}(\{u'\ge s,\ v'<s-c\})=0$ for $s\in\R$ (coordinates $(u',v')$). Since $\{u'-v'>c\}=\bigcup_{s\in\mathbb Q}\{u'\ge s>v'+c\}$, $\nu_{u,v}(\{u'-v'>c\})=0$; by symmetry $\nu_{u,v}(\{v'-u'>c\})=0$. Hence $\max(|u'-v'|-A,0)=0$ $\nu_{u,v}$-almost everywhere for $A\ge c$, and $T_A(u,v)=0$.

\emph{Comparison.} By Lemma~\ref{l4:lem:tight}(1), the symmetry of $T_A$ and ($\Phi$2) ($\operatorname{dist}(z\boxplus w,z'\boxplus w)\le\operatorname{dist}(z,z')$),
\[
 T_A(x\boxplus w,y\boxplus w)^{1/2}\le T_A(u,v)^{1/2}+\operatorname{dist}(x\boxplus w,u)+\operatorname{dist}(y\boxplus w,v)\le0+\operatorname{dist}(x,R_kx)+\operatorname{dist}(y,R_ky).
\]
The last assertion follows from $\operatorname{dist}(x,R_kx)+\operatorname{dist}(y,R_ky)\to0$.
\end{proof}

\begin{lemma}[Supports of $H_G(\varphi)$]\label{l9:lem:H}
Let $\varphi$ be a finite form on $V$, $d=d_\varphi$ and $t=\{k<d:\varphi(e_k)\ne0\}$. Then $H_G(\varphi)$ is supported on $I_t$.
\end{lemma}

\begin{proof}
\emph{A representing pair.} If $t=\varnothing$, then $\varphi=0$, $\ker\varphi\cap V_{<d}=V_{<d}$, and $(g,\sigma)=(1,[d])$ represents $(V_{<d},d)$. Let $t\ne\varnothing$, fix $i\in t$ and $m_a\in R_j$ with $\bar m_a=\varphi(e_a)/\varphi(e_i)$ $(a\in t\smallsetminus\{i\})$. Let $g(e_a)=e_a-m_ae_i$ for $a\in t\smallsetminus\{i\}$ and $g(e_k)=e_k$ otherwise.

Then $g'(e_a)=e_a+m_ae_i$ $(a\in t\smallsetminus\{i\})$, $g'(e_k)=e_k$ otherwise, satisfies $gg'=g'g=1$ (as $g(e_i)=g'(e_i)=e_i$), so $g\in\Gamma_j$ is a $d$-block. Put $\sigma=[d]\smallsetminus\{i\}$. For $k\in\sigma$, $\varphi(\overline{g(e_k)})=\varphi(e_k)-\bar m_k\varphi(e_i)=0$ if $k\in t$ and $\varphi(e_k)=0$ if $k\notin t$; the $d-1$ vectors $\overline{g(e_k)}$ $(k\in\sigma)$ are linearly independent, and $\dim(\ker\varphi\cap V_{<d})=d-1$ as $\varphi(e_i)\ne0$.

So $(g,\sigma)$ represents $(\ker\varphi\cap V_{<d},d)$. In both cases put $Z_k=S_{g(e_k)}$ and $c_k=[k\in\sigma]$ $(k<d)$; then $Z_k=S_{e_k}$, $c_k=1$ for $k\notin t$, and $Z_k$ is a function of $(S_{e_l})_{l\in t}$ for $k\in t$.

\emph{Partial sums.} For $r\subseteq[d]$ with $t\subseteq r$ put
\[
 X_r=\mathop{\boxplus}_{k\in r}x_{c_k}(Z_k),\qquad D_r=\mathop{\boxplus}_{k\in r}\Delta^\flat(S_{e_k}),\qquad P(r)=(X_r\boxplus D_r)\boxplus\theta_{I_r},
\]
the iterated sums in increasing order of $k$. The family $(Z_k)_{k<d}$ is jointly uniform (paragraph before Lemma~\ref{l8:lem:Y}), and so is $(S_{e_k})_{k<d}$; the points $\Delta^\flat(S_{e_k})$ are centred and measurable with respect to $S_{e_k}$, and the rays $\{s\cdot\Delta^\flat(S_{e_k}):s\ge0\}$ are flat sets of centred points (Lemma~\ref{rp:lem:inner}(1),(2), Lemma~\ref{ex:lem:basic}(2),(3)).

By Lemmas~\ref{ex:lem:joint} and~\ref{gm:lem:flat}, as in the proof of Lemma~\ref{l8:lem:mix}(1) (with the rays $\{s\cdot x_{c_k}(Z_k)\}$, resp.\ $\{s\cdot\Delta^\flat(S_{e_k})\}$), any two iterated sums of the terms of $X_r$ (resp.\ $D_r$), each taken once, coincide; $X_r$ and $D_r$ are measurable with respect to $(S_{e_l})_{l\in r}$ (Lemma~\ref{ex:lem:basic}(2)), hence supported on $I_r$, and so are $X_r\boxplus D_r$ and $\theta_{I_r}$ (Lemma~\ref{ex:lem:fpair}(1)); so $P(r)$ is supported on $I_r$.

\emph{Start.} By the order independence, $D_{[d]}=\boxplus_{k<d}\Delta^\flat(S_{e_k})$ (the sum in the definition of $H_G(\varphi)$), and by Lemma~\ref{l8:lem:Y}(1) and the paragraph before it,
\[
 Y_G(\ker\varphi\cap V_{<d},d)=Y_G(g,\sigma,d)=X_{[d]}.
\]
 $X_{[d]}$ and $D_{[d]}$ are supported on $I_{[d]}=I_2(d)$, hence split by $(\eta_{I_{[d]}},\theta_{I_{[d]}})$ (Lemma~\ref{ex:inp:box}), and Lemma~\ref{gm:lem:assoc} for the opposite pair $(\theta_{I_{[d]}},\eta_{I_{[d]}})$ gives
\[
 H_G(\varphi)=X_{[d]}\boxplus\bigl(D_{[d]}\boxplus\theta_{I_{[d]}}\bigr)=P([d]).
\]

\emph{Removal.} Let $t\subseteq r\subseteq[d]$, $a\in r\smallsetminus t$, $r'=r\smallsetminus\{a\}$, $L=S_{e_a}$, $f=f_a$; we show $P(r)=P(r')$. As $a\notin t$, $Z_a=L$ and $c_a=1$. Since $t\subseteq r'$, the points $y=X_{r'}$, $y'=D_{r'}$ are measurable with respect to $Z'=(S_{e_l})_{l\in r'}$, which depends on $I_{r'}\not\ni f$ and is independent of $L$.

By the order independence, $X_r=x_1(L)\boxplus y$ and $D_r=\Delta^\flat(L)\boxplus y'$. The points $x_1(L)$, $\Delta^\flat(L)$ are centred and measurable with respect to $L$ (Lemma~\ref{l8:lem:ext}(1)), and by \eqref{l8:eq:compl} (for $j=0$, $\Delta^\flat(L)=0$ and $x_1(L)=\mathfrak p(L)$)
\[
 x_1(L)\boxplus\Delta^\flat(L)=\mathfrak p(L)=\eta_{\{f\}},
\]
as $L$ is a bijective image of $\omega_f$; it is centred (Lemma~\ref{ex:lem:fpair}(1)). The third identity of (PC3) for $(L,Z')$ and $(x_1(L),\Delta^\flat(L),y,y')$ gives, with $Q=y\boxplus y'$,
\[
 X_r\boxplus D_r=\eta_{\{f\}}\boxplus Q .
\]
Put $\theta'=\theta_{I_{r'}}$, so $\theta_{I_r}=\theta'\boxplus\theta_{\{f\}}$ (Lemma~\ref{ex:lem:fpair}(2)) and $P(r')=Q\boxplus\theta'$. The points $Q$, $\theta'$, $P(r')$ are supported on $I_{r'}$, hence split by $(\eta_{\{f\}},\theta_{\{f\}})$ (Lemma~\ref{ex:lem:fpair}(3)); $\eta_{\{f\}}$ is split by this pair (Lemma~\ref{gm:lem:split}(3)), so $A'=\eta_{\{f\}}\boxplus Q$ is split by it.

Also $\eta_{\{f\}}$ is split by $(\eta_{I_{r'}},\theta')$ (Lemma~\ref{ex:lem:fpair}(3)) and $Q$ by Lemma~\ref{ex:inp:box}. Lemma~\ref{gm:lem:assoc} for the opposite pairs $(\theta_{\{f\}},\eta_{\{f\}})$ with $(u,P)=(A',\theta')$, and $(\theta',\eta_{I_{r'}})$ with $(u,P)=(\eta_{\{f\}},Q)$, Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4) for $x=P(r')$ give
\[
 P(r)=A'\boxplus\bigl(\theta'\boxplus\theta_{\{f\}}\bigr)=\bigl(A'\boxplus\theta'\bigr)\boxplus\theta_{\{f\}}=\bigl(\eta_{\{f\}}\boxplus P(r')\bigr)\boxplus\theta_{\{f\}}=\bigl(P(r')\boxplus\eta_{\{f\}}\bigr)\boxplus\theta_{\{f\}}=P(r').
\]

\emph{Conclusion.} Removing the elements of $[d]\smallsetminus t$ one by one, $H_G(\varphi)=P([d])=P(t)$, which is supported on $I_t$.
\end{proof}

\begin{proposition}[Calculus of lifts at weight $1$]\label{l9:prop:calc}
In the setting of \S\ref{lc:sss:lift}:
\begin{enumerate}
\item\label{lc:inp:calc:basic} $\mathcal EG\in\operatorname{Lift}(1,1)$.
\item\label{lc:inp:calc:equiv} (\emph{Tightness and supports at weight $1$.}) For $0\ne d\in V$ the sequence $(Y_G(\F_pd,d'))_{d'\in\N}$ is tight along $(V^G_{d'})_{d'\in\N}$. If $n\in\N$ and $\varphi$ is a finite form on $V$ with $\varphi(e_l)=0$ for $l<n$, then $H_G(\varphi)$ is supported on a finite set of factors disjoint from $I^{(q_j)}_{\iota_2}(n)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(2) \emph{Tightness.} Choose $n_0$ with $d\in V_{<n_0}$, a basis of $V_{<n_0}$ with first vector $d$, and lift it to an $n_0$-block $g$ (step \emph{Lifting bases} of the proof of Lemma~\ref{l8:lem:Y}); so $a=g(e_0)$ satisfies $\bar a=d$. For $n\ge n_0$, $g$ is an $n$-block, $(g,\{0\})$ represents $(\F_pd,n)$ and $(g,\varnothing)$ represents $(0,n)$. With $Z_k=S_{g(e_k)}$ and $W_n=\boxplus_{1\le k<n}x_0(Z_k)$, Lemma~\ref{l8:lem:Y}(1) and Lemma~\ref{l8:lem:mix}(1) give
\[
 Y_G(\F_pd,n)=x_1(S_a)\boxplus W_n,\qquad V_n=Y_G(0,n)=x_0(S_a)\boxplus W_n\qquad(n\ge n_0).
\]
Apply Lemma~\ref{l9:lem:tail} with $x=x_1(S_a)$, $y=x_0(S_a)$ and $w=W_n$. For each $\varepsilon>0$ this gives $A$ such that
\[
 T_A(Y_G(\F_pd,n),V_n)\le\varepsilon\qquad(n\ge n_0).
\]

\emph{Supports.} With $t$ as in Lemma~\ref{l9:lem:H}, $\varphi(e_l)=0$ for $l<n$ gives $t\cap[n]=\varnothing$, so $I_t$ is finite and disjoint from $I_{[n]}=I^{(q_j)}_{\iota_2}(n)$ (the factors $f_k$ are pairwise distinct). Lemma~\ref{l9:lem:H} gives the assertion.

(1) We verify (F1)--(F5) for $x=x_1$, $\varrho=1$ and the constant weight function $\gamma=1$.

(F1), (F3): Lemma~\ref{l8:lem:ext}(1) and Lemma~\ref{l8:lem:ext}(3) with $(c,c')=(1,0)$: $\langle x_1(L),G^\uparrow(L)\rangle=m_G=1\cdot j\,h(\eta)$.

(F2): $G$ is equivariant and centred ((L1)) with $G\preceq\mathfrak p$ (Lemma~\ref{l2:lem:basic}(2)); Lemma~\ref{s4:lem:mono} with $c=1$ gives $\mathcal EG=\mathcal E_1G\preceq\mathfrak p=1\cdot\mathfrak p$.

(F4): Put $u_c=x_c(S_{e_0})$, $Z_k=S_{e_k}$, $Y_n=Y_G(\F_pe_0,n)$, $\ell=\log p$. As $(1,\{0\})$ represents $(\F_pe_0,n)$ for $n\ge1$, $Y_n=Y_G(1,\{0\},n)$ (Lemma~\ref{l8:lem:Y}(1)). The plane $\mathcal K_0=\{\alpha\cdot u_0\boxplus\beta\cdot u_1:\alpha,\beta\ge0\}$ contains $0$, is closed under $\boxplus$ and $t\cdot$, and its pairings are bilinear in $(\alpha,\beta)$ (Lemma~\ref{l4:lem:plane}(1),(2)); so it is flat.

Its points are measurable with respect to $Z_0$ (Lemma~\ref{ex:lem:basic}(2)) and centred: for an invariant $w$, the centred points $u_0$, $u_1$, $u_0\boxplus u_1$ (Lemma~\ref{l8:lem:ext}(1),(3)), measurable with respect to $Z_0$, have pairing $0$ with $w$ (Corollary~\ref{id:cor:orth}), so $\delta_w(u_0,u_1)=0$ and Lemma~\ref{l4:lem:flat}(1) gives $\langle w,\alpha\cdot u_0\boxplus\beta\cdot u_1\rangle=0$.

With the rays $\mathcal K_k=\{s\cdot x_0(Z_k):s\ge0\}$ $(1\le k<n)$, Lemma~\ref{ex:lem:joint} gives a flat set $\mathcal L_n$ containing $u_0,u_1,x_0(Z_k)$, in which, by the proof of Lemma~\ref{gm:lem:flat} applied twice, a point obtained from the generators $g_0=u_0$, $g_1=u_1$, $g_{k+1}=x_0(Z_k)$ by $\boxplus$ and $t\cdot$ with coefficient vector $c(\cdot)$ satisfies $\langle u,v\rangle=c(u)^{\mathsf T}\Gamma c(v)$, $\Gamma_{ii'}=\langle g_i,g_{i'}\rangle$; hence
\[
 \operatorname{dist}(u,v)^2=(c(u)-c(v))^{\mathsf T}\Gamma(c(u)-c(v)).
\]
By Lemma~\ref{l8:lem:ext}(3) and Lemma~\ref{ex:lem:joint},
\[
 \Gamma_{00}=\Gamma_{01}=m_G,\quad \Gamma_{11}=m_G+\ell,\quad \Gamma_{k+1,k+1}=m_G,\quad \Gamma_{ii'}=0\ \text{otherwise}.
\]
The points $V_n$, $u_0\boxplus V_n$, $Y_n$ have the coefficient vectors $(1,0,1,\dots,1)$, $(2,0,1,\dots,1)$, $(0,1,1,\dots,1)$. Hence, for $t\ge0$,
\[
 \begin{gathered}\operatorname{dist}\bigl((u_0\boxplus V_n)\boxplus t\cdot V_n,\ Y_n\boxplus t\cdot V_n\bigr)^2=4\Gamma_{00}-4\Gamma_{01}+\Gamma_{11}=m_G+\ell,\\ \langle Y_n,u_1\rangle-\langle V_n,u_1\rangle=\Gamma_{11}-\Gamma_{01}=\ell,\end{gathered}
\]
so $d_{V_n}(u_0\boxplus V_n,Y_n)^2=m_G+\ell$. The sequences $(u_0\boxplus V_n)_n$ (Lemma~\ref{l4:lem:tight}(2)) and $(Y_n)_n$ (part (2)) are tight; $\pi_*u_0=\operatorname{low}((u_0\boxplus V_n)_n)$ by (N2) and $B^1_F(e_0)=\operatorname{low}((Y_n)_n)$ by (O1). Lemma~\ref{l7:lem:low}(2),(3),(4), \eqref{l4:eq:pilip}, Proposition~\ref{l8:prop:w1}(2) and Lemma~\ref{l8:lem:ext}(3) give, with $b=B^1_F(e_0)$,
\[
 \begin{gathered}\|\pi_*u_0\|^2=m_G,\quad \|\pi_*u_1\|^2=m_G+\ell,\quad \|b\|^2=\ell,\quad \operatorname{dist}(\pi_*u_0,b)^2=m_G+\ell,\\ \langle\pi_*u_1,\pi_*u_0\rangle\ge m_G,\quad \langle\pi_*u_1,b\rangle\ge\ell ;\end{gathered}
\]
so $\langle\pi_*u_0,b\rangle=\frac12(m_G+\ell-(m_G+\ell))=0$ and $\|\pi_*u_0\boxplus b\|^2=m_G+\ell$ (Lemma~\ref{rp:lem:inner}(3)). By Lemma~\ref{rp:lem:inner}(3), $\langle\pi_*u_1,\pi_*u_0\boxplus b\rangle\ge m_G+\ell$, and
\[
 \operatorname{dist}(\pi_*u_1,\pi_*u_0\boxplus b)^2\le(m_G+\ell)+(m_G+\ell)-2(m_G+\ell)=0 .
\]
So $\pi_*(x_1(S_{e_0}))=1\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^1_F(e_0)$.

(F5): The weights of (F5) are $\gamma_i=\gamma_{\eta,l}[i<j]+(1-\gamma_{\eta,l})[i=0]+\gamma_{\eta,l}[i=j]$, i.e.\ $\gamma_0=1$ and $\gamma_i=\gamma_{\eta,l}$ $(1\le i\le j)$. Let $L\in\mathfrak E^{(j+1)}_P$, $U=\delta_0(L)$, $A=L^\flat$; $U$, $A$ are uniform and independent, and $\delta_i(L)=\delta_{i-1}(A)$ $(1\le i\le j)$.

If $j=0$, then $x_1(L)=\mathfrak p(L)=\Gamma_1(L)=\Delta^1_{(1)}(L)$ (Lemma~\ref{ex:lem:digit}(2)) and (F5) holds trivially. Let $j\ge1$. By Remark~\ref{mp:rem:order} (the digit sums of $L$ form a flat set and $\Gamma_{\beta_i}(\delta_i(L))=\Gamma_{\beta_i}(\delta_{i-1}(A))$), for weight functions $\beta_i$ $(i\le j)$
\[
 \Delta^{j+1}_{(\beta_i)_{i\le j}}(L)=\Gamma_{\beta_0}(U)\boxplus\Delta^j_{(\beta_{i+1})_{i<j}}(A).
\]
With $\Gamma_1(U)=\mathfrak p(U)=:c$, $\Gamma_\beta(U)=j\cdot c$ for the constant weight $\beta=j$ (Lemma~\ref{ex:lem:digit}(1),(2)), $\Xi^{j+1}(L)=\Delta^{j+1}_{(j-i)_i}(L)$ and $\Xi^j(A)=\Delta^j_{(j-1-i)_i}(A)$:
\[
 x_1(L)=c\boxplus y,\quad \Delta^{j+1}_{(\gamma_i)}(L)=c\boxplus y',\quad \Xi^{j+1}(L)=j\cdot c\boxplus\Xi,\qquad y=G(A),\ y'=\Delta^j_{\gamma_{\eta,l}}(A),\ \Xi=\Xi^j(A).
\]
The points $y,y',\Xi$ are measurable with respect to $A$ ((L1), Lemma~\ref{ex:lem:digit}(3)), and $s\cdot c$ $(s\ge0)$ is centred and measurable with respect to $U$ ((PC1), Lemma~\ref{ex:lem:basic}(2),(3)). For $t\ge0$ and $z\in\{y,y'\}$, Lemma~\ref{ex:lem:basic}(1), the third identity of (PC3) for $(U,A)$ and $(c,tj\cdot c,z,t\cdot\Xi)$, and Lemma~\ref{rp:lem:inner}(2) give $(c\boxplus z)\boxplus t\cdot\Xi^{j+1}(L)=(1+tj)\cdot c\boxplus(z\boxplus t\cdot\Xi)$; by Lemma~\ref{ex:lem:basic}(4),
\[
 \operatorname{dist}\bigl(x_1(L)\boxplus t\cdot\Xi^{j+1}(L),\ \Delta^{j+1}_{(\gamma_i)}(L)\boxplus t\cdot\Xi^{j+1}(L)\bigr)=\operatorname{dist}(y\boxplus t\cdot\Xi,\ y'\boxplus t\cdot\Xi).
\]
Taking the infimum over $t$, $d_{\Xi^{j+1}(L)}(x_1(L),\Delta^{j+1}_{(\gamma_i)}(L))=d_{\Xi}(G(A),\Delta^j_{\gamma_{\eta,l}}(A))=0$ by (L4).
\end{proof}


\subsection{Splitting and centring at the standard pair}\label{lt1:sss:std}
We prove Proposition~\ref{lt1:prop:std} of \S\ref{lc:sss:lift} (Proposition~\ref{lt1:prop:split}). We show that interpolations of members are members, so that $\pi_*$ commutes with them by (N4) (Lemma~\ref{lt1:lem:memint}); that points supported off the factors $f^{(q_j)}_l$ are members of weight $0$ (Lemma~\ref{lt1:lem:off}) whose images under $\pi_*$ are $B$-split, by Proposition~\ref{lc:inp:calc} (Lemma~\ref{lt1:lem:bsplit}); and we compute the images of the points $X^\circ_v$ (Lemma~\ref{lt1:lem:val}) and translations along $V'=G'(e_0)\boxplus G'(e_1)$ (Lemma~\ref{lt1:lem:tr}).

The identities in $\mathcal N$ then follow from Proposition~\ref{wl:inp:field}(2), applied to the bundle $B$ over $\mathcal N$, and \eqref{l6:eq:iso} transfers them back. We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l5:sss:cone}--\ref{l9:sss:calc}: $\mathsf O=(\mathfrak N,B)$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$, $V_d=V^G_d$, $m_G=j\,h(\eta)$, $f_l=f^{(q_j)}_l$, $I_2(n)=I_{\iota_2}(n)$, $[d]=\{0,\dots,d-1\}$, $d_v=e_0+ve_1\in V$ $(v\in\F_p)$, and for $i\in\{0,1\}$ let $\mathcal Q'_i$ be the set of points of $\mathcal N$ split by the opposite pair $(G'(e_i),n'_{1,i})$ (Lemma~\ref{l7:lem:opp}(2)).

Interpolations of points of $\mathfrak W'$ exist by Proposition~\ref{rp:prop:interp}, those of points of $\mathcal N$ by Proposition~\ref{gm:prop:satproj}(2). We use (I3) of Proposition~\ref{rp:prop:interp}, \eqref{lt0:eq:Imove}, Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}, \ref{l5:lem:split}, \ref{l5:lem:lin}, \ref{pl:lem:transl}, \ref{wl:lem:transl}, \ref{wl:lem:zero}, \ref{wm:lem:bsplit}, \ref{wm:lem:field}, Corollary~\ref{id:cor:orth} and Lemma~\ref{ex:lem:fpair}.

\begin{lemma}[Interpolation of members]\label{lt1:lem:memint}
Let $g\in\Gamma_j$, $\beta:\N\to\R$ with finite support, $N\subseteq\F_p$ with $|N|=k\ge1$, $s\in\mathbb P^1(\F_p)\smallsetminus N$, and $u_v$ $(v\in N)$ $(g,\beta)$-members. Then $U=\mathcal I(N,(u_v)_v;s)$ is a $(g,k\beta)$-member, and $\pi_*U=\mathcal I(N,(\pi_*u_v)_v;s)$.
\end{lemma}

\begin{proof}
Let $d$ be large: $g$ is a $d$-block, $\operatorname{supp}\beta\subseteq[d]$, $u_v\in\mathcal K_d(g,\beta)$ and $\langle V_d,u_v\rangle=m_G\sum_l\beta(l)$ for all $v$.

(K1) Let $u_v$ be supported on $I_v$, $f_{2l+1}\notin I_v$. If $h\in\mathcal G$ acts through a finite set disjoint from $I=\bigcup_vI_v$, then $h\cdot u_v=u_v$, and by \eqref{lt0:eq:Imove}, $h\cdot U=\mathcal I(N,(h\cdot u_v)_v;s)=U$. So $U$ is supported on $I$, and $f_{2l+1}\notin I$.

(K2) $(\eta_{I_2(d)},\theta_{I_2(d)})$ is opposite (Lemma~\ref{ex:lem:fpair}(1)); by Lemma~\ref{pl:lem:transl}, $U$ is split by it.

(K3) Put $\mathcal Q=\mathcal Q_{\iota_1,g}$ and $v_\beta=v_{\iota_1}(g,\beta)$. By (K1) and Lemma~\ref{l5:lem:explicit}(1), $u_v\in\mathcal Q$, and $U\in\mathcal Q$ by Lemma~\ref{pl:lem:transl}. Let $\operatorname{supp}\beta=\{l_1,\dots,l_r\}$, $(m_i,m'_i)=(n_{\iota_1,g,l_i},n'_{\iota_1,g,l_i})$ if $\beta(l_i)\ge0$ and $(m_i,m'_i)=(n'_{\iota_1,g,l_i},n_{\iota_1,g,l_i})$ otherwise, and $c_i=|\beta(l_i)|$.

Each $(m_i,m'_i)$ is opposite, $m_i,m'_i\in\mathcal Q$ (Lemma~\ref{l5:lem:explicit}(1)), every point of $\mathcal Q$ is split by it, and $c_i\cdot m_i$ is $\mathcal Q$-linear (Lemma~\ref{l5:lem:lin}(4)); by Lemma~\ref{l5:lem:explicit}(2) and Lemma~\ref{l5:lem:lin}(2),(3), for $z\in\mathcal Q$ and $t\ge0$,
\[
 z\boxplus v_{t\beta}=\bigl(\cdots\bigl(z\boxplus(tc_1)\cdot m_1\bigr)\boxplus\cdots\bigr)\boxplus(tc_r)\cdot m_r ,
\]
and the partial sums lie in $\mathcal Q$. Lemma~\ref{wl:lem:transl}, applied $r$ times to the pairs $(m_i,m'_i)$, gives
\[
 \mathcal I\bigl(N,(u_v\boxplus v_\beta)_v;s\bigr)=\bigl(\cdots(U\boxplus(kc_1)\cdot m_1)\boxplus\cdots\bigr)\boxplus(kc_r)\cdot m_r=U\boxplus v_{k\beta}.
\]
For a shear $\sigma$ for $d$, \eqref{lt0:eq:Imove} and (K3) for the $u_v$ give $\sigma\cdot(U\boxplus v_{k\beta})=\mathcal I(N,(\sigma\cdot(u_v\boxplus v_\beta))_v;s)=U\boxplus v_{k\beta}$. So $U\in\mathcal K_d(g,k\beta)$.

\emph{Pairing.} By (I3) and Proposition~\ref{l5:prop:upper} for $k\beta$,
\[
 k\,m_G\sum_l\beta(l)=\sum_v\langle V_d,u_v\rangle\le\langle V_d,U\rangle\le m_G\sum_lk\beta(l).
\]
So $U$ is a $(g,k\beta)$-member, and the hypothesis of (N4) holds for $(N,(u_v)_v,s)$; (N4) gives $\pi_*U=\mathcal I(N,(\pi_*u_v)_v;s)$.
\end{proof}

\begin{lemma}[Points off the factors $f_l$]\label{lt1:lem:off}
Let $y$ be a point supported on a finite set $J$ of factors with $f_l\notin J$ for all $l\in\N$. Then $y$ is a $(g,0)$-member for every $g\in\Gamma_j$, and $\pi_*y\in\mathcal Q'_0\cap\mathcal Q'_1$ with $\langle G'(e_0),\pi_*y\rangle=\langle G'(e_1),\pi_*y\rangle=0$. This applies to $y\in\mathcal C_Z$ for $Z$ depending on $J$, and to invariant points ($J=\varnothing$).
\end{lemma}

\begin{proof}
Let $g$ be a $d$-block. (K1) holds for $J$. (K2): Lemma~\ref{ex:lem:fpair}(3), as $J\cap I_2(d)=\varnothing$. (K3): $v_{\iota_1}(g,0)=0\cdot v_{\iota_1}(g,0)=0$ (Lemma~\ref{l5:lem:explicit}(2)), and a shear for $d$ acts through $I_2(d)\cup I_{\iota_1}(d)$, which is disjoint from $J$, so it fixes $y=y\boxplus0$. $V_d=V_{\iota_2}(1,[d])$ is centred (Lemma~\ref{l5:lem:G}(2)) and supported on $I_2(d)$ (Lemma~\ref{l5:lem:explicit}(3)); by Corollary~\ref{id:cor:orth}, $\langle V_d,y\rangle=0$.

The assertions on $\pi_*y$ are Lemma~\ref{l7:lem:opp}(4) for $h=1$, the indices $0,1$ and $n=2$. If $y\in\mathcal C_Z$ and $h\in\mathcal G$ acts through a finite set disjoint from $J$, then $h\cdot Z=Z$, so $h\in\mathcal G_Z$ and $h\cdot y=y$: $y$ is supported on $J$. An invariant point is supported on $\varnothing$.
\end{proof}

\begin{lemma}[$B$-splitting]\label{lt1:lem:bsplit}
Let $y$ be as in Lemma~\ref{lt1:lem:off}. Then $\pi_*y$ is $B$-split, and $\langle\pi_*y,\Phi_B(a,b)\rangle=0$ for every field datum $(a,b)$.
\end{lemma}

\begin{proof}
\emph{$Y_G(N,d)$ is centred and supported on $I_2(d)$.} If $(N,d)$ has no representing pair, $Y_G(N,d)=0$. Otherwise $Y_G(N,d)=\boxplus_{k<d}y_k$ with $y_k\in\{x_0(S_{g(e_k)}),x_1(S_{g(e_k)})\}$, $x_0=G^\uparrow\in\operatorname{Lift}(1,0)$, $x_1=\mathcal EG\in\operatorname{Lift}(1,1)$ (Lemma~\ref{l2:lem:basic}, Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic})); the $y_k$ are centred by (F1) and measurable with respect to $S_{g(e_k)}$ by equivariance, and $(S_{g(e_k)})_{k<d}$ is jointly uniform and depends on $I_2(d)$.

As in the proof of Lemma~\ref{l5:lem:G}(2) (Lemmas~\ref{ex:lem:joint}, \ref{gm:lem:flat} with the rays $\{t\cdot y_k:t\ge0\}$), $Y_G(N,d)$ lies in a flat set of centred points, so it is centred, and it is measurable with respect to $(S_{g(e_k)})_{k<d}$, hence supported on $I_2(d)$.

\emph{Pairings.} Let $0\ne d\in V$. By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}), $x=(Y_G(\F_pd,n))_n$ is tight along $(V_n)_n$; for large $n$, Corollary~\ref{id:cor:orth} gives $\langle Y_G(\F_pd,n),y\rangle=0=\langle V_n,y\rangle$ ($V_n=Y_G(0,n)$, Lemma~\ref{l8:lem:Y}(1)). By (O1) and Lemma~\ref{l7:lem:low}(3) with $r=0$, $\langle\pi_*y,B^1_F(d)\rangle\ge0$.

Let $\varphi$ be a finite form. By Lemma~\ref{l9:lem:H}, $H_G(\varphi)$ is supported on a set $I_t\subseteq I_2(d_\varphi)$, disjoint from $J$; it is centred by Proposition~\ref{lc:inp:calc}. By (O2), Lemma~\ref{l7:lem:low}(4) and Corollary~\ref{id:cor:orth},
\[
 \langle\pi_*y,B^1_H(\varphi)\rangle=\langle\pi_*y,\pi_*H_G(\varphi)\rangle\ge\langle y,H_G(\varphi)\rangle=0 .
\]
\emph{Splitting.} For $\varphi(d)\ne0$ the pair $(B^1_F(d),B^1_H(\varphi))$ is opposite (Lemma~\ref{wm:lem:bsplit}(1)), and by Lemma~\ref{gm:lem:split}(2), $0\le\langle\pi_*y,B^1_F(d)\rangle+\langle\pi_*y,B^1_H(\varphi)\rangle\le0$; equality holds, so $\pi_*y$ is split by the pair. Hence $\pi_*y$ is $B$-split.

\emph{Field points.} Let $\Phi=\Phi_B(a,b)$, $\Phi'=\Phi'_B(a,b)$. By Lemma~\ref{wm:lem:field}(2),(4), $\Phi\boxplus\Phi'=0$ and $\pi_*y$ is split by $(\Phi,\Phi')$, so $\langle\pi_*y,\Phi\rangle+\langle\pi_*y,\Phi'\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). $\Phi$ and $\Phi'$ are iterated sums of points $B^\gamma_F(d)$, $B^\gamma_H(\varphi)$ ($V^a_B=B^a_F(e_0)\boxplus B^a_F(e_1)$, $V'^a_B=B^a_H(e^*_0)\boxplus B^a_H(e^*_1)$), whose pairings with $\pi_*y$ vanish (Lemma~\ref{wm:lem:bsplit}(2)); by Lemma~\ref{rp:lem:inner}(3) (iterated), $\langle\pi_*y,\Phi\rangle\ge0$ and $\langle\pi_*y,\Phi'\rangle\ge0$. So both vanish.
\end{proof}

\begin{lemma}[Translations along $V'$]\label{lt1:lem:tr}
Put $V'=G'(e_0)\boxplus G'(e_1)$. Let $c\ge0$, $N\subseteq\F_p$ with $|N|=k$, $s\in\mathbb P^1(\F_p)$, and $z_v,u,u'\in\mathcal Q'_0\cap\mathcal Q'_1$. Then $G'(e_0),G'(e_1)\in\mathcal Q'_0\cap\mathcal Q'_1$, and
\begin{gather*}
 \mathcal I\bigl(N,(z_v\boxplus c\cdot V')_v;s\bigr)=\mathcal I(N,z;s)\boxplus(kc)\cdot V',\qquad (u\boxplus c\cdot V')\boxplus u'=(u\boxplus u')\boxplus c\cdot V',\\
 \langle u\boxplus c\cdot V',u'\rangle=\langle u,u'\rangle+c\sum_{i=0,1}\langle G'(e_i),u'\rangle .
\end{gather*}
\end{lemma}

\begin{proof}
$G'(e_i)\in\mathcal Q'_i$ $(i=0,1)$ by Lemma~\ref{gm:lem:split}(3), and $G'(e_{1-i})\in\mathcal Q'_i$ by Lemma~\ref{l7:lem:opp}(3). $\mathcal Q'_i$ contains $0$ and is closed under $\boxplus$, $t\cdot$ (Lemma~\ref{gm:lem:split}(3)), and $t\cdot G'(e_i)$ is $\mathcal Q'_i$-linear with functional $t\langle\cdot,G'(e_i)\rangle$ (Lemma~\ref{l5:lem:lin}(4)).

By \eqref{wl:eq:scal}, $c\cdot V'=c\cdot G'(e_0)\boxplus c\cdot G'(e_1)$, and Lemma~\ref{l5:lem:lin}(2) in $\mathcal Q'_1$ gives, for $z\in\mathcal Q'_0\cap\mathcal Q'_1$,
\[
 z\boxplus c\cdot V'=\bigl(z\boxplus c\cdot G'(e_0)\bigr)\boxplus c\cdot G'(e_1),
\]
with $z\boxplus c\cdot G'(e_0)\in\mathcal Q'_0\cap\mathcal Q'_1$. By Lemma~\ref{wl:lem:transl} for the pair of $\mathcal Q'_1$, then for the pair of $\mathcal Q'_0$,
\[
 \begin{aligned}\mathcal I\bigl(N,(z_v\boxplus c\cdot V')_v;s\bigr)&=\mathcal I\bigl(N,(z_v\boxplus c\cdot G'(e_0))_v;s\bigr)\boxplus(kc)\cdot G'(e_1)\\&=\bigl(\mathcal I(N,z;s)\boxplus(kc)\cdot G'(e_0)\bigr)\boxplus(kc)\cdot G'(e_1),\end{aligned}
\]
and $\mathcal I(N,z;s)\in\mathcal Q'_0\cap\mathcal Q'_1$ (Lemma~\ref{wl:lem:transl}); the first identity follows by the display above for $z=\mathcal I(N,z;s)$ and $kc$. For the second, Lemma~\ref{l5:lem:lin}(3) with $(u,y,u',\tilde y)=(w,t\cdot G'(e_i),u',0)$ in its notation (the $\mathcal Q'_i$-linear point $0$) and commutativity give $(w\boxplus t\cdot G'(e_i))\boxplus u'=(w\boxplus u')\boxplus t\cdot G'(e_i)$ for $w,u'\in\mathcal Q'_i$; apply it in $\mathcal Q'_1$ with $w=u\boxplus c\cdot G'(e_0)$, then in $\mathcal Q'_0$ with $w=u$, and regroup with the display.

The third follows from the display and Lemma~\ref{l5:lem:lin}(2) in $\mathcal Q'_1$, then in $\mathcal Q'_0$.
\end{proof}

\begin{lemma}[Values on the line at the standard pair]\label{lt1:lem:val}
Let $\varrho\ge0$, $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$, $v\in\N$, and $\beta=\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}})$. Then $X^\circ_v$ is a $(1,\beta)$-member and $\pi_*X^\circ_v=B^\gamma_F(d_{\bar v})\boxplus\varrho\cdot V'$; and $B^\gamma_F(d)\in\mathcal Q'_0\cap\mathcal Q'_1$ for $0\ne d\in V$.
\end{lemma}

\begin{proof}
Let $g=g_v$ be as in Lemma~\ref{l6:lem:shear}, so
\[
 g(e_0)=e_0+ve_1,\qquad g(e_1)=e_1,\qquad X^\circ_v=x(S_{g(e_0)})\boxplus\varrho\cdot G^\uparrow(S_{g(e_1)}).
\]
By Lemma~\ref{l6:lem:member}(1),(2), the two summands are $(g,\varrho\mathbb 1_{\{0\}})$- and $(g,\varrho\mathbb 1_{\{1\}})$-members and $X^\circ_v$ is a $(g,\beta)$-member, hence a $(1,\beta)$-member (Lemma~\ref{l6:lem:shear}(1)). By \eqref{l6:eq:iso} on $\overline{\mathcal S_g}$, \eqref{l4:eq:pilip} and Lemma~\ref{l6:lem:value} for $h=g$,
\[
 \pi_*X^\circ_v=\bigl(\varrho\cdot G'(g(e_0))\boxplus B\bigr)\boxplus\varrho\cdot G'(e_1),\qquad B=B^\gamma_F(d_{\bar v}).
\]
Let $(n,n')=(G'(e_1),n'_{g,1})$, opposite by Lemma~\ref{l7:lem:opp}(2), and $\mathcal Q$ the set of points split by it. $B\in\mathcal Q$ (Proposition~\ref{l7:prop:orth}(1) for $h=g$), $\varrho\cdot G'(g(e_0))\in\mathcal Q$ (Lemma~\ref{l7:lem:opp}(3), Lemma~\ref{gm:lem:split}(3)), and $\varrho\cdot n$ is $\mathcal Q$-linear (Lemma~\ref{l5:lem:lin}(4)).

Lemma~\ref{l5:lem:lin}(3) with $(u,y,u',\tilde y)=(\varrho\cdot G'(g(e_0)),\varrho\cdot n,B,0)$ (the $\mathcal Q$-linear point $0$) and commutativity give $\pi_*X^\circ_v=(\varrho\cdot G'(g(e_0))\boxplus\varrho\cdot G'(e_1))\boxplus B$. By \eqref{l6:eq:iso} on $\overline{\mathcal S_g}$ and on $\overline{\mathcal S_1}$ and Lemma~\ref{l6:lem:shear}(2) with $\varrho'=\varrho$,
\[
 \varrho\cdot G'(g(e_0))\boxplus\varrho\cdot G'(e_1)=\pi_*\bigl(\varrho\cdot G^\uparrow(S_{g(e_0)})\boxplus\varrho\cdot G^\uparrow(S_{e_1})\bigr)=\pi_*\bigl(\varrho\cdot G^\uparrow(S_{e_0})\boxplus\varrho\cdot G^\uparrow(S_{e_1})\bigr)=\varrho\cdot V',
\]
by \eqref{wl:eq:scal}. Commutativity gives the formula. The last assertion is Proposition~\ref{l7:prop:orth}(1) for $h=1$.
\end{proof}

\begin{proposition}[Proof of Proposition~\ref{lt1:prop:std}]\label{lt1:prop:split}
Then Proposition~\ref{lt1:prop:std} holds, and its part (\ref{lc:inp:calc:cent}) holds for every $k\ge1$.
\end{proposition}

\begin{proof}
Let
\[
 \beta=\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}),\qquad B_a=B^\gamma_F(d_{\bar c_a}),\qquad X_a=X^\circ_{c_a}.
\]
$\gamma$ is a weight function by (F1). By Proposition~\ref{wl:inp:field}(2) for the bundle $B$ over the filtered space $\mathcal N$ over $K=\overline\F_p$ (Definition~\ref{fr:def:limit}; $p\ge7$ is odd, as required in \S\ref{wl:ss:line}), for $B$-split points $y'_a$ of $\mathcal N$,
\begin{equation}\label{lt1:eq:field}
 \mathcal I\bigl(N,(B_a\boxplus y'_a)_a;\bar s\bigr)=\Phi\boxplus\mathcal I(N,(y'_a)_a;\bar s),\qquad \Phi=\Phi_B\bigl(\gamma^0_N,(\gamma^t_{N,\bar s})_t\bigr),
\end{equation}
and, with $y'_a=0$ ($B$-split by Lemma~\ref{wm:lem:bsplit}(3)) and Lemma~\ref{wl:lem:zero}, $\mathcal I(N,(B_a)_a;\bar s)=\Phi$. $(\gamma^0_N,(\gamma^t_{N,\bar s})_t)$ is a field datum (\S\ref{wl:sss:general}). By Lemmas~\ref{lt1:lem:val}, \ref{lt1:lem:memint} and~\ref{lt1:lem:tr},
\begin{equation}\label{lt1:eq:X}
 U:=\mathcal I(N,(X_a)_a;\bar s)\ \text{is a }(1,k\beta)\text{-member},\qquad \pi_*U=\mathcal I\bigl(N,(B_a\boxplus\varrho\cdot V')_a;\bar s\bigr)=\Phi\boxplus(k\varrho)\cdot V',
\end{equation}
and $\Phi\in\mathcal Q'_0\cap\mathcal Q'_1$ (Lemmas~\ref{lt1:lem:val}, \ref{wl:lem:transl}).

(\ref{lc:inp:calc:split}) By Lemma~\ref{lt1:lem:off}, the $y_a$ are $(1,0)$-members, $y'_a=\pi_*y_a\in\mathcal Q'_0\cap\mathcal Q'_1$, and $y'_a$ is $B$-split (Lemma~\ref{lt1:lem:bsplit}). By Lemma~\ref{l6:lem:member}(2), $u_a=X_a\boxplus y_a$ is a $(1,\beta)$-member, and by \eqref{l6:eq:iso}, Lemma~\ref{lt1:lem:val} and Lemma~\ref{lt1:lem:tr} (second identity),
\[
 \pi_*u_a=(B_a\boxplus\varrho\cdot V')\boxplus y'_a=(B_a\boxplus y'_a)\boxplus\varrho\cdot V',
\]
with $B_a\boxplus y'_a\in\mathcal Q'_0\cap\mathcal Q'_1$. Put $L=\mathcal I(N,(u_a)_a;\bar s)$, $Y=\mathcal I(N,(y_a)_a;\bar s)$ and $R=U\boxplus Y$. By Lemma~\ref{lt1:lem:memint}, $L$, $U$, $Y$ are $(1,k\beta)$-, $(1,k\beta)$-, $(1,0)$-members, so $L,R\in\mathcal S_1$ (Lemma~\ref{l6:lem:member}(2)), and $\pi_*Y=\mathcal I(N,(y'_a)_a;\bar s)=:Y'\in\mathcal Q'_0\cap\mathcal Q'_1$. By Lemma~\ref{lt1:lem:memint}, Lemma~\ref{lt1:lem:tr} and \eqref{lt1:eq:field},
\[
 \pi_*L=\mathcal I\bigl(N,((B_a\boxplus y'_a)\boxplus\varrho\cdot V')_a;\bar s\bigr)=\mathcal I\bigl(N,(B_a\boxplus y'_a)_a;\bar s\bigr)\boxplus(k\varrho)\cdot V'=(\Phi\boxplus Y')\boxplus(k\varrho)\cdot V',
\]
and by \eqref{l6:eq:iso}, \eqref{lt1:eq:X} and Lemma~\ref{lt1:lem:tr} (second identity),
\[
 \pi_*R=\pi_*U\boxplus\pi_*Y=\bigl(\Phi\boxplus(k\varrho)\cdot V'\bigr)\boxplus Y'=(\Phi\boxplus Y')\boxplus(k\varrho)\cdot V'.
\]
So $\pi_*L=\pi_*R$, and \eqref{l6:eq:iso} on $\overline{\mathcal S_1}$ gives $L=R$.

(\ref{lc:inp:calc:cent}) Let $w$ be an invariant point and $z=\pi_*w$. By Lemma~\ref{lt1:lem:off}, $w$ is a $(1,0)$-member, $z\in\mathcal Q'_0\cap\mathcal Q'_1$ and $\langle G'(e_0),z\rangle=\langle G'(e_1),z\rangle=0$; by Lemma~\ref{lt1:lem:bsplit}, $\langle\Phi,z\rangle=0$. As $U,w\in\mathcal S_1$, \eqref{l6:eq:iso}, \eqref{lt1:eq:X} and Lemma~\ref{lt1:lem:tr} (third identity) give
\[
 \langle U,w\rangle=\langle\pi_*U,z\rangle=\langle\Phi,z\rangle+k\varrho\bigl(\langle G'(e_0),z\rangle+\langle G'(e_1),z\rangle\bigr)=0 .
\]
So $U$ is centred, for every $k\ge1$.
\end{proof}


\subsection{Sums of lifts and mixed lifts}\label{lt2:sss:mixed}
We prove that the sum of two lifts is a lift, with added coefficients and weights (Lemma~\ref{lt2:lem:box}), and deduce that the mixed points of \eqref{pf:eq:V} are lifts (Proposition~\ref{lt2:prop:mixed}, which is Proposition~\ref{pf:prop:mixed1}). We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l6:sss:member}, \ref{l7:sss:gen} and \ref{lt1:sss:std}: $\mathsf O=(\mathfrak N,B)$, $B=(\mathcal M_0,X,(X^\beta,m),\phi)$, $m_G=j\,h(\eta)$, $E_0=S_{e_0}$, $G'=G'(e_0)=\pi_*G^\uparrow(E_0)$, $n'=n'_{1,0}$, and $\mathcal Q'_0$ the set of points of $\mathcal N$ split by $(G',n')$.

We use Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}, \ref{l5:lem:split}, \ref{l6:lem:member}, \ref{l7:lem:opp}, Proposition~\ref{l7:prop:orth}(1), Lemmas~\ref{pj:lem:orth}, \ref{lt1:lem:off}, \ref{lt1:lem:bsplit}, \ref{wm:lem:bsplit}, \ref{wf:lem:basic}, \ref{ex:lem:digit}, \ref{ex:lem:quot}, Proposition~\ref{ex:prop:bd}(b), (PC3) (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}), (H2) of Lemma~\ref{md:lem:hom} and Proposition~\ref{pj:inp:datum} ($m_B=m_p$).

For $t\ge0$ the pair $(t\cdot G',t\cdot n')$ is opposite and every point of $\mathcal Q'_0$ is split by it (proof of Proposition~\ref{l7:prop:orth}(2)). By (W2) of Definition~\ref{mp:def:wf}, Lemma~\ref{wf:lem:basic}(2),(3) and Lemma~\ref{rp:lem:inner}(6) ($\phi_*$ is an isometry fixing $0$ and commuting with $\boxplus$, $t\cdot$), for weight functions $\beta,\beta'$,
\begin{equation}\label{lt2:eq:B}
 B^{\beta+\beta'}_F(e_0)=B^\beta_F(e_0)\boxplus B^{\beta'}_F(e_0),\qquad \bigl\langle B^\beta_F(e_0),B^{\beta'}_F(e_0)\bigr\rangle=\int\beta\beta'\,dm_B ,
\end{equation}
and by Lemma~\ref{pj:lem:orth}, Lemma~\ref{l7:lem:opp}(2) and Proposition~\ref{l7:prop:orth}(1),
\begin{equation}\label{lt2:eq:G}
 \langle G',B^\beta_F(e_0)\rangle=0,\qquad \|G'\|^2=m_G,\qquad G',\ B^\beta_F(e_0)\in\mathcal Q'_0 .
\end{equation}

\begin{lemma}[Sums of lifts]\label{lt2:lem:box}
Let $\varrho,\varrho'\ge0$, $\gamma,\gamma':\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\gamma)$ and $x'\in\operatorname{Lift}(\varrho',\gamma')$. Then $x\boxplus x'$, $E\mapsto x(E)\boxplus x'(E)$, lies in $\operatorname{Lift}(\varrho+\varrho',\gamma+\gamma')$, and for $L\in\mathfrak E^{(j+1)}_P$
\begin{equation}\label{lt2:eq:gram}
 \langle x(L),x'(L)\rangle=\varrho\varrho'm_G+\int\gamma\gamma'\,dm_p .
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 \begin{gathered}
 s=x\boxplus x',\qquad u=x(E_0),\qquad u'=x'(E_0),\qquad y=B^\gamma_F(e_0),\\
 y'=B^{\gamma'}_F(e_0).
 \end{gathered}
\]
By (F1), $\gamma,\gamma'$ are weight functions, so $\gamma+\gamma'$ is one. For $L\in\mathfrak E^{(j+1)}_P$ fix $\sigma_L\in\mathcal G$ with $\sigma_L\cdot E_0=L$ ((H2) of Lemma~\ref{md:lem:hom}); $g\in\mathcal G$ acts by an automorphism commuting with $\boxplus$ and preserving pairings (Lemma~\ref{rp:lem:inner}(6)), so $s$ is equivariant, and by (F1) for $x,x'$,
\begin{equation}\label{lt2:eq:move}
 s(L)=\sigma_L\cdot(u\boxplus u'),\qquad \langle x(L),x'(L)\rangle=\langle u,u'\rangle,\qquad \langle s(L),w\rangle=\langle u\boxplus u',\sigma_L^{-1}\cdot w\rangle .
\end{equation}

\emph{Members.} By Lemma~\ref{l6:lem:member}(1),(2), $u$, $u'$, $u\boxplus u'$ and $G^\uparrow(E_0)$ are $(1,\beta)$-members for $\beta=\varrho\mathbb 1_{\{0\}}$, $\varrho'\mathbb 1_{\{0\}}$, $(\varrho+\varrho')\mathbb 1_{\{0\}}$, $\mathbb 1_{\{0\}}$; so they lie in $\mathcal S_1$, and \eqref{l6:eq:iso} applies to them.

(F4) By \eqref{l6:eq:iso} and (F4) for $x,x'$, $\pi_*(u\boxplus u')=(A\boxplus y)\boxplus(C\boxplus y')$ with $A=\varrho\cdot G'$, $C=\varrho'\cdot G'$. By \eqref{lt2:eq:G} and Lemma~\ref{gm:lem:split}(3), $A$, $y$, $y'$, $A\boxplus y$ and $Y=y\boxplus y'$ lie in $\mathcal Q'_0$, hence are split by $(A,\varrho\cdot n')$ and by $(C,\varrho'\cdot n')$.

Lemma~\ref{gm:lem:assoc} for the pair $(C,\varrho'\cdot n')$ with $(u,P)=(A\boxplus y,y')$, for $(A,\varrho\cdot n')$ with $(u,P)=(y',y)$, and for $(C,\varrho'\cdot n')$ with $(u,P)=(Y,A)$, and Lemma~\ref{rp:lem:inner}(2) give
\[
 (A\boxplus y)\boxplus(C\boxplus y')=\bigl((A\boxplus y)\boxplus y'\bigr)\boxplus C=(Y\boxplus A)\boxplus C=Y\boxplus(A\boxplus C)=(\varrho+\varrho')\cdot G'\boxplus B^{\gamma+\gamma'}_F(e_0),
\]
by $A\boxplus C=(\varrho+\varrho')\cdot G'$ (Lemma~\ref{rp:lem:inner}(2)) and \eqref{lt2:eq:B}. This is (F4) for $s$.

(F3) Put $t=\varrho+\varrho'$ and $b=B^{\gamma+\gamma'}_F(e_0)\in\mathcal Q'_0$. By \eqref{l6:eq:iso}, (F4) for $s$, Lemma~\ref{gm:lem:split}(3) (additivity of $\langle G',\cdot\rangle$ on $\mathcal Q'_0$) and \eqref{lt2:eq:G},
\[
 \langle s(E_0),G^\uparrow(E_0)\rangle=\langle t\cdot G'\boxplus b,G'\rangle=t\,m_G+\langle b,G'\rangle=t\,m_G ,
\]
and \eqref{lt2:eq:move} with $G^\uparrow(L)=\sigma_L\cdot G^\uparrow(E_0)$ gives (F3) for every $L$.

(F1) Let $w$ be an invariant point and $z=\pi_*w$. By Lemma~\ref{lt1:lem:off}, $w$ is a $(1,0)$-member, $z\in\mathcal Q'_0$ and $\langle G',z\rangle=0$; by Lemma~\ref{lt1:lem:bsplit} and Lemma~\ref{wm:lem:bsplit}(2), $\langle z,b\rangle=0$. As $z,b$ are split by $(t\cdot G',t\cdot n')$, Lemma~\ref{l5:lem:split} and \eqref{l6:eq:iso} give
\[
 \langle u\boxplus u',w\rangle=\langle\pi_*(u\boxplus u'),z\rangle=\langle z,b\boxplus t\cdot G'\rangle=\langle z,b\rangle+t\langle z,G'\rangle=0 .
\]
As $\sigma_L^{-1}\cdot w$ is invariant, \eqref{lt2:eq:move} gives $\langle s(L),w\rangle=0$: $s$ is centred, and it is equivariant.

(F2) Let $(E,E')$ be jointly uniform modulo $p^{j+1}$ and $P=\mathfrak p(E')$. By Lemma~\ref{ex:lem:prob}(2), $(E+E',E')$ is jointly uniform, so $E+E'$ and $E'$ are independent, as are $E$ and $E'$. For $F\in\{E,E+E'\}$ the points $x(F)$, $x'(F)$ are centred and measurable with respect to $F$ (equivariance), $s(F)$ is centred by (F1), and $\varrho\cdot P$, $\varrho'\cdot P$ are measurable with respect to $E'$ (Lemma~\ref{ex:lem:basic}(2)). The third identity of (PC3), Lemma~\ref{rp:lem:inner}(2) and (F2) for $x,x'$ give
\[
 s(E+E')\boxplus t\cdot P=\bigl(x(E+E')\boxplus\varrho\cdot P\bigr)\boxplus\bigl(x'(E+E')\boxplus\varrho'\cdot P\bigr)=\bigl(x(E)\boxplus\varrho\cdot P\bigr)\boxplus\bigl(x'(E)\boxplus\varrho'\cdot P\bigr)=s(E)\boxplus t\cdot P .
\]

\emph{Pairing.} By \eqref{l6:eq:iso}, (F4) for $x,x'$, Lemma~\ref{rp:lem:inner}(1),(3), \eqref{lt2:eq:G}, \eqref{lt2:eq:B} and $m_B=m_p$ (Proposition~\ref{pj:inp:datum}),
\[
 \langle u,u'\rangle=\langle A\boxplus y,C\boxplus y'\rangle\ge\langle A,C\rangle+\langle A,y'\rangle+\langle y,C\rangle+\langle y,y'\rangle=\varrho\varrho'm_G+\int\gamma\gamma'\,dm_p .
\]
Let $L\in\mathfrak E^{(j+1)}_P$, $\Xi=\Xi^{j+1}(L)$, and let $\gamma_i$, $\gamma'_i$ $(i\le j)$ be the weights of (F5) for $(\varrho,\gamma)$, $(\varrho',\gamma')$. As $\gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}}$, $\gamma_{\eta,l}(1-\gamma_{\eta,l})=0$, and $\kappa(\gamma_{\eta,l},\gamma_{\eta,l})=m_p(I_{\eta,l})=h(\eta)$ ($I_{\eta,l}\subseteq[1,p)$ by \eqref{lc:eq:adm}),
\[
 \sum_{i\le j}\gamma_i\gamma'_i=j\,\varrho\varrho'\gamma_{\eta,l}+\gamma\gamma',\qquad \sum_{i\le j}\kappa(\gamma_i,\gamma'_i)=\varrho\varrho'm_G+\int\gamma\gamma'\,dm_p
\]
(for $j=0$, $\gamma_0\gamma'_0=\gamma\gamma'$ and $m_G=0$). Let $\Delta=\Delta^{j+1}_{(\gamma_i)}(L)$, $\Delta'=\Delta^{j+1}_{(\gamma'_i)}(L)$; $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone}(a) ($p\ge7$), so by Lemma~\ref{ex:lem:digit}(3), $\langle\Delta,\Delta'\rangle=\sum_{i\le j}\kappa(\gamma_i,\gamma'_i)$.

Take $\Xi'$ as in Proposition~\ref{ex:prop:bd}(b) for $E=L$; $\Delta,\Delta'\in\mathcal B_L$ are split by $(\Xi,\Xi')$, and $x(L)\simeq_\Xi\Delta$, $x'(L)\simeq_\Xi\Delta'$ by (F5). Lemma~\ref{ex:lem:quot}, \eqref{lt2:eq:move} and the lower bound give
\[
 \varrho\varrho'm_G+\int\gamma\gamma'\,dm_p=\langle\Delta,\Delta'\rangle\ge\langle x(L),x'(L)\rangle=\langle u,u'\rangle\ge\varrho\varrho'm_G+\int\gamma\gamma'\,dm_p ,
\]
which is \eqref{lt2:eq:gram}.

(F5) By the last display and Lemma~\ref{ex:lem:quot}, $s(L)\simeq_\Xi\Delta\boxplus\Delta'$. The weights of (F5) are additive in $(\varrho,\gamma)$, so those for $(\varrho+\varrho',\gamma+\gamma')$ are $\gamma_i+\gamma'_i$, and $\Delta\boxplus\Delta'=\Delta^{j+1}_{(\gamma_i+\gamma'_i)}(L)$ by Lemma~\ref{ex:lem:digit}(3).
\end{proof}

\begin{proposition}[Mixed lifts]\label{lt2:prop:mixed}
In the setting of \eqref{pf:eq:V}, with the lift $\widehat G\in\operatorname{Lift}(1,\gamma_{\eta,l})$ there, so $V_\alpha=(1-\alpha)\cdot G^\uparrow\boxplus\alpha\cdot\widehat G$. Then $V_\alpha\in\operatorname{Lift}(1,\alpha\gamma_{\eta,l})$ for $0\le\alpha\le1$ (Proposition~\ref{pf:prop:mixed1}).
\end{proposition}

\begin{proof}
By Lemma~\ref{l2:lem:basic},
\[
 (1-\alpha)\cdot G^\uparrow\in\operatorname{Lift}(1-\alpha,0),\qquad \alpha\cdot\widehat G\in\operatorname{Lift}(\alpha,\alpha\gamma_{\eta,l}).
\]
Lemma~\ref{lt2:lem:box} gives
\[
 V_\alpha=(1-\alpha)\cdot G^\uparrow\boxplus\alpha\cdot\widehat G\in\operatorname{Lift}(1,\alpha\gamma_{\eta,l}).
\]
\end{proof}

The norm identity and the distance bound of Proposition~\ref{pf:inp:mixed} are proved in \S\ref{lt3:sss:mixed} (Proposition~\ref{lt3:prop:mixed2}).


\subsection{Interpolation of the lines of mixed lifts}\label{lt3:sss:mixed}
We prove the norm identity and the distance bound of Proposition~\ref{pf:inp:mixed} of \S\ref{pd:sss:prime} (Proposition~\ref{lt3:prop:mixed2}), using Proposition~\ref{pj:inp:datum} and \eqref{lt1:eq:X} (which rests on Proposition~\ref{lo:inp:pres} through Theorem~\ref{li:thm:line}). We compute the total weight and the barycentre map of constant weights $\omega\le1$ with $|N|\omega\ge2$ (Lemma~\ref{lt3:lem:delta}), the field points of the weights $\theta\gamma_{\eta,l}$ (Lemma~\ref{lt3:lem:field}), the pairings of $G'(e_0)$, $G'(e_1)$ with the points of the bundle (Lemma~\ref{lt3:lem:orth}) and the values of $\pi_*$ on sums of two lifts along the standard pair (Lemma~\ref{lt3:lem:val}); the identities then follow from \eqref{lt1:eq:X}.

We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l6:sss:member}, \ref{l7:sss:gen}, \ref{lt1:sss:std}, \ref{lt2:sss:mixed}, of \S\ref{li:sss:weight} (Definition~\ref{li:def:weight}) and of \S\ref{wl:sss:general} (the functions $c_N$, $b_{N,s,t}$, the field points $\Phi_B(\gamma;N,s)$): $\mathsf O=(\mathfrak N,B)$, $B=(\mathcal M_0,X,(X^\beta,m),\phi)$, $m_G=j\,h(\eta)$, $V'=G'(e_0)\boxplus G'(e_1)$, $d_v=e_0+ve_1$ $(v\in\F_p)$, $d_\infty=e_1$, $\mathcal Q'_0,\mathcal Q'_1$ as in \S\ref{lt1:sss:std}, and $\mathsf P=\mathbb P^1(\F_p)$. Put
\[
 c=l\bigl(1-\tfrac\eta4\bigr),\qquad b=l\bigl(1+\tfrac\eta2\bigr),\qquad I=I_{\eta,l}=(c,b),\qquad \gamma=\gamma_{\eta,l}=\mathbb 1_I,\qquad h=h(\eta)=\log\frac bc .
\]
By \eqref{lc:eq:adm}, $c\ge\frac{15}8>1$ and $b\le\frac9{16}p<p$; so $I\subseteq[1,p)$, and with $m_p=\mu^{-1}d\mu$ on $[1,p)$,
\begin{equation}\label{lt3:eq:int}
 \int\gamma\,dm_p=h,\qquad \int\mu\gamma\,dm_p=b-c,\qquad \int\mu^2\gamma\,dm_p=\tfrac12(b^2-c^2).
\end{equation}

\begin{lemma}[Constant weights]\label{lt3:lem:delta}
Let $N\subseteq\mathsf P$ with $|N|=k\ge1$, and $\omega\in[0,1]$ with $k\omega\ge2$ (the constant function $\omega$ on $N$). Then $\delta_N(\omega)=k\omega-2$ and $\beta_{N,\omega}$ is the identity. Hence $c_N(\omega)=1$ and $b_{N,s,t}(\omega)=(k\omega-2)[s=t]$ $(s,t\in\mathsf P)$.
\end{lemma}

\begin{proof}
Let $e\in\N$, $q=p^e$ and $a=a^{(e)}(\omega)$, constant on $N$; by \eqref{lj:eq:round}, $q\omega-2<a\le q\omega\le q$. Consider $(f_0,g_0)=(1,X^q)$; it is coprime ($1\cdot1+0\cdot X^q=1$) and $D(f_0,g_0)=q$. For $v\in\F_p$, $v^q=v$ and $F\mapsto F^q$ is a ring endomorphism, so $h_v(f_0,g_0)=X^q-v^q=(X-v)^q\ne0$ and $m_v(f_0,g_0)=q$; $h_\infty(f_0,g_0)=1\ne0$ and $m_\infty(f_0,g_0)=q-\deg1=q$. As $a\le q$, $t^a_v(f_0,g_0)=\min(a,2q-a)=a$ $(v\in N)$, and
\[
 \sigma_a(f_0,g_0)=ka-2q .
\]
Let $(f,g)$ be optimal for $a$ (Lemma~\ref{li:lem:opt}). By Lemma~\ref{lj:lem:pair} for $(f,g)$, $(f_0,g_0)$, either $\sigma^*_a=\sigma_a(f,g)=ka-2q$ or $\sigma^*_a\le-\sigma_a(f_0,g_0)=2q-ka$; with $\sigma^*_a\ge\sigma_a(f_0,g_0)$,
\begin{equation}\label{lt3:eq:sig}
 ka-2q\le\sigma^*_a\le|ka-2q| .
\end{equation}
Dividing by $q$ and using $|a/q-\omega|<2/q$,
\[
 k\omega-2-2k/q<\sigma^*_a/q\le|k\omega-2|+2k/q=k\omega-2+2k/q.
\]
Let $e\to\infty$: $\delta_N(\omega)=k\omega-2$ (Proposition~\ref{li:inp:weight}(1), Definition~\ref{li:def:weight}).

If $k\omega=2$, then $\delta_N(\omega)=0$ and $\beta_{N,\omega}$ is the identity by Definition~\ref{li:def:weight}. Let $k\omega>2$, and $e_1\ge1$ with $2k<p^e(k\omega-2)$ for $e\ge e_1$. For $e\ge e_1$,
\[
 ka-2q>q(k\omega-2)-2k>0>2q-ka,
\]
so \eqref{lt3:eq:sig} gives $\sigma^*_a=ka-2q=\sigma_a(1,X^q)$: $(1,X^{p^e})$ is optimal for $a^{(e)}(\omega)$.

Take $(f_e,g_e)=(1,X^{p^e})$ for $e\ge e_1$ and $(f_e,g_e)$ optimal for $a^{(e)}(\omega)$ for $e<e_1$. By Proposition~\ref{li:inp:weight}(2) and Definition~\ref{li:def:weight}, $\beta_{N,\omega}=\beta_{1,X^q}$ for some $q=p^e\ge p$. Here $\beta_{1,X^q}(v)=[1:v^q]=v$ $(v\in\F_p)$, and, as $D(1,X^q)=q\ge1$, the coefficients of $X^q$ are $0$ and $1$, so $\beta_{1,X^q}(\infty)=[0:1]=\infty$.

Finally
\[
 \begin{gathered}
 c_N(\omega)=\frac12(k\omega-\delta_N(\omega))=1,\\
 b_{N,s,t}(\omega)=\delta_N(\omega)[\beta_{N,\omega}(s)=t]=(k\omega-2)[s=t].
 \end{gathered}
\]
\end{proof}

\begin{lemma}[Field points of the weights $\theta\gamma$]\label{lt3:lem:field}
Let $N\subseteq\mathsf P$ with $|N|=k\ge1$, $s\in\F_p$, and $\theta\ge0$ with $\theta\le c$ and $k\theta\ge2b$. Put
\[
 \lambda_1(\mu)=\mu\gamma(\mu),\qquad \lambda_2(\mu)=(k\theta-2\mu)\gamma(\mu),\qquad \lambda_3=\lambda_1+\lambda_2=(k\theta-\mu)\gamma .
\]
Then $\lambda_1,\lambda_2,\lambda_3$ are weight functions, and
\[
 \Phi_B(\theta\gamma;N,s)=V^{\lambda_1}_B\boxplus B^{\lambda_2}_F(d_s)=B^{\lambda_3}_F(d_s)\boxplus B^{\lambda_1}_F(e_1),\qquad \|\Phi_B(\theta\gamma;N,s)\|^2=\int(\lambda_3^2+\lambda_1^2)\,dm_B .
\]
\end{lemma}

\begin{proof}
\emph{The field datum.} Let $\mu>0$. If $\mu\in I$, then $\omega=\theta/\mu$ satisfies $\omega\le\theta/c\le1$ and $k\omega>k\theta/b\ge2$; Lemma~\ref{lt3:lem:delta} gives
\[
 (\theta\gamma)^0_N(\mu)=\mu\,c_N(\omega)=\mu,\qquad (\theta\gamma)^t_{N,s}(\mu)=\mu\,b_{N,s,t}(\omega)=(k\theta-2\mu)[t=s]\qquad(t\in\mathsf P).
\]
If $\mu\notin I$, then $(\theta\gamma)(\mu)=0$, and $c_N(0)=b_{N,s,t}(0)=0$ (Lemma~\ref{wm:lem:lip}(3)). For $\mu\le0$ all these functions vanish, as does $\gamma$ ($I\subseteq(0,\infty)$). So $(\theta\gamma)^0_N=\lambda_1$, $(\theta\gamma)^s_{N,s}=\lambda_2$ and $(\theta\gamma)^t_{N,s}=0$ $(t\ne s)$; these are weight functions by Proposition~\ref{wl:inp:field}(1), and so is $\lambda_3$ (measurable, $\ge0$ as $k\theta\ge2b>2\mu$ on $I$, bounded on $[1,p)$).

As $B^0_F(d)=\phi_*X^0_F(d)=0$ (Lemma~\ref{wf:lem:basic}(1), Lemma~\ref{rp:lem:inner}(6)) and $y\boxplus0=y$ (Lemma~\ref{rp:lem:inner}(2)), the iterated sum defining $\Phi:=\Phi_B(\theta\gamma;N,s)$ reduces to $\Phi=V^{\lambda_1}_B\boxplus B^{\lambda_2}_F(d_s)$.

\emph{Rearrangement.} By Lemma~\ref{wl:lem:pairs} for the line-hyperplane system $X^{\lambda_1}$ and the pair $(s,\infty)$, and as $\phi_*$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)), $V^{\lambda_1}_B=P_1\boxplus P_2$ with $P_1=B^{\lambda_1}_F(d_s)$, $P_2=B^{\lambda_1}_F(d_\infty)$.

Let $n=B^{\lambda_2}_F(d_s)$, $n'=B^{\lambda_2}_H(\varphi_\infty)$; as $s\ne\infty$, $(n,n')$ is opposite (Lemma~\ref{wm:lem:gram}(2)). With $\kappa=\int\lambda_1\lambda_2\,dm_B$, Lemma~\ref{wm:lem:gram}(1) gives
\[
 \langle P_1,n\rangle+\langle P_1,n'\rangle=\kappa-[s\ne\infty]\kappa=0,\qquad \langle P_2,n\rangle+\langle P_2,n'\rangle=[\infty=s]\kappa-[\infty\ne\infty]\kappa=0,
\]
so $P_1,P_2$ are split by $(n,n')$ (Lemma~\ref{gm:lem:split}(2)). Lemma~\ref{gm:lem:assoc} with $(u,P)=(P_2,P_1)$, commutativity, and Lemma~\ref{wf:lem:basic}(2) with $\phi_*$ give
\[
 \Phi=(P_2\boxplus P_1)\boxplus n=P_2\boxplus(P_1\boxplus n)=B^{\lambda_1}_F(e_1)\boxplus B^{\lambda_1+\lambda_2}_F(d_s)=B^{\lambda_3}_F(d_s)\boxplus B^{\lambda_1}_F(e_1).
\]
\emph{Norm.} By Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{wm:lem:gram}(1) ($\langle B^{\lambda_3}_F(d_s),B^{\lambda_1}_F(d_\infty)\rangle=[s=\infty]\int\lambda_3\lambda_1\,dm_B=0$, $\|B^\lambda_F(d_t)\|^2=\int\lambda^2\,dm_B$), $\|\Phi\|^2=\int\lambda_3^2\,dm_B+\int\lambda_1^2\,dm_B$.
\end{proof}

\begin{lemma}[The points $G'(e_0)$, $G'(e_1)$]\label{lt3:lem:orth}
\begin{enumerate}
\item $\langle G'(e_i),B^\psi_F(d)\rangle=0$ for $i\in\{0,1\}$, every weight function $\psi$ and $0\ne d\in V$.
\item $\langle G'(e_0),G'(e_1)\rangle=0$ and $\|V'\|^2=2m_G$.
\item Let $y$ be an iterated $\boxplus$-sum of finitely many points $B^{\psi_r}_F(d_r)$ ($\psi_r$ weight functions, $0\ne d_r\in V$) and $t\ge0$. Then $y\in\mathcal Q'_0\cap\mathcal Q'_1$, $\langle V',y\rangle=0$ and $\|y\boxplus t\cdot V'\|^2=\|y\|^2+2t^2m_G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $i=0$ this is Lemma~\ref{pj:lem:orth}. Let $\tau\in\Gamma_j$ exchange $e_0,e_1$ and fix $e_k$ $(k\ge2)$; $\bar\tau^2=1$. By \eqref{fr:eq:rho}, $S_{e_1}=\tau\cdot S_{e_0}$; by the equivariance of $G^\uparrow$ (Lemma~\ref{l2:lem:basic}(2)) and \eqref{l6:eq:N3},
\[
 G'(e_1)=\pi_*(\tau\cdot G^\uparrow(S_{e_0}))=\tau\cdot G'(e_0).
\]

Let $a\in V_j$ with $\bar a=\bar\tau d$; by Proposition~\ref{l7:prop:equiv}, $\tau\cdot B^\psi_F(\bar\tau d)=B^\psi_F(d)$. As $\tau$ acts on the points of $\mathcal N$ by an isometry fixing $0$, it preserves pairings (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:metric}(5)), and
\[
 \langle G'(e_1),B^\psi_F(d)\rangle=\langle\tau\cdot G'(e_0),\tau\cdot B^\psi_F(\bar\tau d)\rangle=\langle G'(e_0),B^\psi_F(\bar\tau d)\rangle=0 .
\]
(2) By Lemma~\ref{l6:lem:member}(1) with $g=1$, $G^\uparrow(S_{e_0})$ and $G^\uparrow(S_{e_1})$ are $(1,\mathbb 1_{\{0\}})$- and $(1,\mathbb 1_{\{1\}})$-members; $S_{e_0},S_{e_1}$ are independent (jointly uniform), and $G^\uparrow(S_{e_i})$ is centred ((F1) of Definition~\ref{fr:def:lift}, as $G^\uparrow\in\operatorname{Lift}(1,0)$ by Lemma~\ref{l2:lem:basic}(2)) and measurable with respect to $S_{e_i}$ (equivariance).

By \eqref{l6:eq:iso} and, as in the proof of Lemma~\ref{l7:lem:opp}(3), the second identity of (PC3) for the points $(G^\uparrow(S_{e_0}),0,0,G^\uparrow(S_{e_1}))$,
\[
 \langle G'(e_0),G'(e_1)\rangle=\langle G^\uparrow(S_{e_0})\boxplus0,\,0\boxplus G^\uparrow(S_{e_1})\rangle=\langle G^\uparrow(S_{e_0}),0\rangle+\langle0,G^\uparrow(S_{e_1})\rangle=0 .
\]
(using $x\boxplus0=x$, Lemma~\ref{rp:lem:inner}(2)). By Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{l7:lem:opp}(2) ($h=1$, $k=0,1$), $\|V'\|^2=m_G+m_G+0$.

(3) The points $B^{\psi_r}_F(d_r)$ lie in $\mathcal Q'_0\cap\mathcal Q'_1$ (Lemma~\ref{lt1:lem:val}), which is closed under $\boxplus$ (Lemma~\ref{gm:lem:split}(3)); so $y\in\mathcal Q'_0\cap\mathcal Q'_1$, and, $\langle G'(e_i),\cdot\rangle$ being additive on $\mathcal Q'_i$ (Lemma~\ref{gm:lem:split}(3)), (1) gives $\langle G'(e_i),y\rangle=0$ $(i=0,1)$.

Lemma~\ref{lt1:lem:tr} (third identity, $u=0$, $c=1$, $u'=y$; $0\boxplus1\cdot V'=V'$ by Lemma~\ref{rp:lem:inner}(2) and ($\Phi$1)) gives $\langle V',y\rangle=\langle0,y\rangle+\langle G'(e_0),y\rangle+\langle G'(e_1),y\rangle=0$. By Lemma~\ref{rp:lem:inner}(1),(3) and (2), $\|y\boxplus t\cdot V'\|^2=\|y\|^2+t^2\|V'\|^2+2t\langle y,V'\rangle=\|y\|^2+2t^2m_G$.
\end{proof}

\begin{lemma}[Sums of two lifts along the standard pair]\label{lt3:lem:val}
Let $\varrho\ge0$, $\psi_0,\psi_1:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\psi_0)$, $x'\in\operatorname{Lift}(\varrho,\psi_1)$ and $v\in\N$. Then $z=x(S_{e_0}+vS_{e_1})\boxplus x'(S_{e_1})$ is a $(1,\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}))$-member and
\[
 \pi_*z=\bigl(B^{\psi_0}_F(d_{\bar v})\boxplus B^{\psi_1}_F(e_1)\bigr)\boxplus\varrho\cdot V' .
\]
\end{lemma}

\begin{proof}
This is Steps~1 and~2 of the proof of Lemma~\ref{l6:lem:core} with $m=v$, $\varrho'=\varrho$, $(\gamma,\gamma')=(\psi_0,\psi_1)$ ($z=z_g$ there, $g=g_v$, $S_{g(e_0)}=S_{e_0}+vS_{e_1}$; $\psi_0,\psi_1$ are weight functions by (F1)): $z$ is a $(g,\beta)$-member, hence a $(1,\beta)$-member for $\beta=\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}})$ (Lemma~\ref{l6:lem:shear}(1)), and by \eqref{l6:eq:iso}, Lemma~\ref{l6:lem:value} for $(x,g)$, $(x',\tau)$ and Proposition~\ref{l7:prop:orth}(2) for $h=g$, $a=b=\varrho$,
\[
 \pi_*z=\bigl(\varrho\cdot G'(g(e_0))\boxplus\varrho\cdot G'(e_1)\bigr)\boxplus\bigl(B^{\psi_0}_F(d_{\bar v})\boxplus B^{\psi_1}_F(e_1)\bigr).
\]
By the last display of the proof of Lemma~\ref{lt1:lem:val}, $\varrho\cdot G'(g(e_0))\boxplus\varrho\cdot G'(e_1)=\varrho\cdot V'$; commutativity gives the formula.
\end{proof}

\begin{proposition}[Interpolation of mixed lifts]\label{lt3:prop:mixed2}
Then the assertion of Proposition~\ref{pf:inp:mixed} holds: in the setting of \S\ref{lc:sss:lift}, let $V_\alpha$, $c$, $b$ be as in \eqref{pf:eq:V} (formed with a lift $\widehat G\in\operatorname{Lift}(1,\gamma_{\eta,l})$), $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$, $k\ge1$, $N=\{\bar c_1,\dots,\bar c_k\}\subseteq\F_p$ with $0\le c_a<p$ pairwise distinct, $0\le s<p$ with $\bar s\notin N$, $0\le\alpha\le1$ with $2e^{h(\eta)}\le k\alpha$, $x_v=c\cdot(V_\alpha(E_1+vE_2)\boxplus G^\uparrow(E_2))$ $(v\in\Z)$ and $I=\mathcal I(N,(x_{c_a})_a;\bar s)$. Then $0\le\alpha-\frac1k\le1$ and
\[
 \|I\|^2=k^2\|x_s\|^2-2k\alpha\,c(b-c)+b^2-c^2,\qquad \operatorname{dist}\Bigl(\frac1{kc}\cdot I,\ V_{\alpha-1/k}(E_1+sE_2)\boxplus V_{1/k}(E_2)\Bigr)\le\frac{\eta\sqrt{2h(\eta)}}k .
\]
\end{proposition}

\begin{proof}
Put $\theta=c\alpha$. As $e^h=b/c$, $k\theta\ge2ce^h=2b$ and $\theta\le c$; $k\alpha\ge2e^h>2$ and $\alpha\le1$ give $\frac1k<\alpha$, so $0\le\alpha-\frac1k\le1$. By Proposition~\ref{lt2:prop:mixed} and Lemma~\ref{l2:lem:basic}(1),
\begin{equation}\label{lt3:eq:lifts}
 x:=c\cdot V_\alpha\in\operatorname{Lift}(c,\theta\gamma),\quad y:=kc\cdot V_{\alpha-1/k}\in\operatorname{Lift}(kc,(k\theta-c)\gamma),\quad y':=kc\cdot V_{1/k}\in\operatorname{Lift}(kc,c\gamma).
\end{equation}

\emph{Step 1: the standard pair.} By (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot E_1=S_{e_0}$, $\sigma\cdot E_2=S_{e_1}$ (Step~2 of the proof of Proposition~\ref{lt0:prop:lines} with $Z$ constant). By \eqref{wl:eq:scal}, $x_v=x(E_1+vE_2)\boxplus c\cdot G^\uparrow(E_2)=\mathcal X_{x,c}(E_1,E_2;v)$; by \eqref{lt0:eq:Xmove} and \eqref{lt0:eq:Imove}, with $X^\circ_v$ formed with $(x,c)$,
\[
 \sigma\cdot x_v=X^\circ_v,\qquad \sigma\cdot I=U:=\mathcal I\bigl(N,(X^\circ_{c_a})_a;\bar s\bigr).
\]
Put $Y=V_{\alpha-1/k}(E_1+sE_2)\boxplus V_{1/k}(E_2)$. By (F1) for $V_{\alpha-1/k},V_{1/k}$, Lemma~\ref{rp:lem:inner}(6) and \eqref{wl:eq:scal}, $\sigma\cdot Y=Y^\circ:=V_{\alpha-1/k}(S_{e_0}+sS_{e_1})\boxplus V_{1/k}(S_{e_1})$ and $kc\cdot Y^\circ=y(S_{e_0}+sS_{e_1})\boxplus y'(S_{e_1})$. As $\sigma$ is an isometry fixing $0$ and commuting with $t\cdot$,
\begin{equation}\label{lt3:eq:move}
 \|I\|=\|U\|,\qquad \|x_s\|=\|X^\circ_s\|,\qquad \operatorname{dist}\Bigl(\frac1{kc}\cdot I,Y\Bigr)=\operatorname{dist}\Bigl(\frac1{kc}\cdot U,Y^\circ\Bigr).
\end{equation}

\emph{Step 2: values in $\mathcal N$.} By \eqref{lt1:eq:X} (proof of Proposition~\ref{lt1:prop:split}, for $x$, $\varrho=c$) and Lemma~\ref{lt3:lem:field} for $\theta$,
\[
 \pi_*U=\Phi\boxplus(kc)\cdot V',\qquad \Phi=\Phi_B(\theta\gamma;N,\bar s)=B^{\lambda_3}_F(d_{\bar s})\boxplus B^{\lambda_1}_F(e_1),\qquad \|\Phi\|^2=\int(\lambda_3^2+\lambda_1^2)\,dm_B,
\]
and $U$ is a $(1,kc(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}))$-member. By Lemma~\ref{lt1:lem:val} ($v=s$), $X^\circ_s$ is a $(1,c(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}))$-member with $\pi_*X^\circ_s=B^{\theta\gamma}_F(d_{\bar s})\boxplus c\cdot V'$. By Lemma~\ref{lt3:lem:val} for $(y,y')$ and $v=s$, $kc\cdot Y^\circ$ is a $(1,kc(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}))$-member and
\[
 \pi_*(kc\cdot Y^\circ)=\Psi\boxplus(kc)\cdot V',\qquad \Psi=B^{(k\theta-c)\gamma}_F(d_{\bar s})\boxplus B^{c\gamma}_F(e_1).
\]

\emph{Step 3: the norm identity.} By \eqref{l6:eq:iso} (pairings, hence norms, are preserved on $\overline{\mathcal S_1}$), Lemma~\ref{lt3:lem:orth}(3), Lemma~\ref{wm:lem:gram}(1), Proposition~\ref{pj:inp:datum} ($m_B=m_p$) and \eqref{lt3:eq:int},
\[
 \|U\|^2=\|\Phi\|^2+2k^2c^2m_G,\qquad \|X^\circ_s\|^2=\int\theta^2\gamma^2\,dm_p+2c^2m_G=\theta^2h+2c^2m_G,
\]
\[
 \|\Phi\|^2=\int\bigl((k\theta-\mu)^2+\mu^2\bigr)\gamma\,dm_p=\int\Bigl(\frac{k^2\theta^2}\mu-2k\theta+2\mu\Bigr)\gamma\,d\mu=k^2\theta^2h-2k\theta(b-c)+b^2-c^2 .
\]
With \eqref{lt3:eq:move} and $\theta=c\alpha$,
\[
 \|I\|^2=k^2(\theta^2h+2c^2m_G)-2k\theta(b-c)+b^2-c^2=k^2\|x_s\|^2-2k\alpha\,c(b-c)+b^2-c^2 .
\]

\emph{Step 4: the distance bound.} By \eqref{wl:eq:scal} and ($\Phi$1), $\frac1{kc}\cdot(kc\cdot Y^\circ)=Y^\circ$; Lemma~\ref{rp:lem:inner}(5) ($m=1$) and \eqref{l6:eq:iso} (with Lemma~\ref{rp:lem:metric}(5)) for the members $U$, $kc\cdot Y^\circ$ give
\[
 \operatorname{dist}\Bigl(\frac1{kc}\cdot U,Y^\circ\Bigr)\le\frac1{kc}\operatorname{dist}(U,kc\cdot Y^\circ)=\frac1{kc}\operatorname{dist}\bigl(\pi_*U,\pi_*(kc\cdot Y^\circ)\bigr).
\]
By Lemma~\ref{rp:lem:inner}(5) (twice, with $1\cdot u=u$), Lemma~\ref{wf:lem:basic}(3) through $\phi_*$ (Lemma~\ref{mp:lem:interp}(1)), $\lambda_3-(k\theta-c)\gamma=(c-\mu)\gamma$, $\lambda_1-c\gamma=(\mu-c)\gamma$ and $m_B=m_p$,
\[
 \begin{aligned}
 \operatorname{dist}\bigl(\pi_*U,\pi_*(kc\cdot Y^\circ)\bigr)&\le\operatorname{dist}(\Phi,\Psi)\le\operatorname{dist}\bigl(B^{\lambda_3}_F(d_{\bar s}),B^{(k\theta-c)\gamma}_F(d_{\bar s})\bigr)+\operatorname{dist}\bigl(B^{\lambda_1}_F(e_1),B^{c\gamma}_F(e_1)\bigr)\\
 &=2\Bigl(\int_c^b\frac{(\mu-c)^2}\mu\,d\mu\Bigr)^{1/2}\le2\Bigl(\frac{(b-c)^3}{3c}\Bigr)^{1/2}.
 \end{aligned}
\]
Let $r=b/c=e^h$. Then $r-1=\frac{3\eta}{4-\eta}\le\frac45\eta$ (as $\eta<\frac14$), $r\le\frac65$ and $h=\log r\ge1-\frac1r\ge\frac56(r-1)$; hence
\[
 \begin{gathered}2(r-1)^3\le\tfrac{32}{25}\eta^2(r-1)\le\tfrac52\eta^2(r-1)\le3\eta^2h,\\ \text{so}\qquad \frac2{kc}\Bigl(\frac{(b-c)^3}{3c}\Bigr)^{1/2}=\frac2k\Bigl(\frac{(r-1)^3}3\Bigr)^{1/2}\le\frac{\eta\sqrt{2h}}k .\end{gathered}
\]
With \eqref{lt3:eq:move}, $\operatorname{dist}(\frac1{kc}\cdot I,Y)\le\eta\sqrt{2h(\eta)}/k$.
\end{proof}


\section{The successor step}\label{sc:sss:succ}
We prove the assertion of Proposition~\ref{sa:inp:succ} of \S\ref{sa:sss:start}, following \cite[\S\S``Subtracting entropy and specializing at six'', ``The successor step in the two-index induction'']{abcQ}. We define the projection after adding a factor point, the interpolation at the node $6$, triples attached to two assignments, comparison triples, the averaged operator $\mathcal K_l$ and the upper shear estimate (Definitions~\ref{sc:def:ops}, \ref{sc:def:ct}, \ref{sc:def:ushear}), and shear boxes (Definition~\ref{sc:def:box}); we prove a composition rule for the relations $\preceq_\delta$ (Lemma~\ref{sc:lem:comp}), a norm bound (Lemma~\ref{sc:lem:norm}), the reductions of the representative of a uniform variable (Lemma~\ref{sc:lem:rint}) and the numerical relations of the step (Lemma~\ref{sc:lem:num}).

The proof of Proposition~\ref{sa:inp:succ} combines these with the projected assignments and the lower comparison of \S\ref{zc:sss:zero} (Lemmas~\ref{zc:lem:Y}, \ref{zc:lem:lower}), the rational lift of Proposition~\ref{zc:inp:lift}, the consequences of a source estimate and the upper comparison with $\mathcal K_l$ (Propositions~\ref{sc:prop:source}, \ref{sc:prop:upK}), the independence of the support in the projection after a factor point and the equivariance of $L_\theta$ (Lemmas~\ref{s2:lem:forget}, \ref{s2:lem:indep}, \ref{s2:lem:eqv}), the existence of triples (Lemma~\ref{sc:inp:triple}), the forward and backward comparison (Lemma~\ref{sc:inp:fb}), the projection into a ball (Lemma~\ref{s2:lem:ball}), the rational lifts of factor points and the rational interpolation after a factor point (Lemma~\ref{s3:lem:flift}, Proposition~\ref{s2:inp:rat}), the rational triple lift (Proposition~\ref{sc:inp:tlift}), the splitting of the projection after a factor point, proved by averaging over finite groups acting off a set of factors (Lemmas~\ref{s5:lem:restr}--\ref{s5:lem:avg}, \ref{s4:inp:split}), the extension of comparison triples by a digit and the comparison triples of the second ladder (Lemmas~\ref{s4:lem:carry}--\ref{s4:lem:ext}, Proposition~\ref{s4:prop:high}), the reduction of rational factor points (Proposition~\ref{zl:inp:red}(\ref{zl:inp:red:I})), and the comparison triples of the first ladder and of the second ladder at the diagonal (Propositions~\ref{sc:inp:low}, \ref{sc:inp:high}), proved from the calculus of lifts (Proposition~\ref{l9:prop:calc}, Proposition~\ref{sx:inp:sub} and Lemma~\ref{lc:lem:K}) and a splitting estimate after a factor point (Proposition~\ref{s6:inp:box}, Lemma~\ref{s6:lem:ct}, proved from Lemmas~\ref{s7:lem:trans}--\ref{s7:lem:est}).

We keep the standing hypotheses, the constants \eqref{sa:eq:consts}, the notation of \S\ref{sa:sss:start} and of \S\ref{zc:sss:zero}; $l\in\Lambda$ is fixed, and
\begin{equation}\label{sc:eq:thR}
 \theta_l=l\Bigl(2-\frac{\eta_1}2\Bigr),\qquad R_l=l\Bigl(1+\frac{\eta_1}2\Bigr),\qquad (\nu_0,\nu_1,\nu_2)=(0,2,3),
\end{equation}
so $\theta_l\le2l$ and $l\le R_l\le2l$ (Lemma~\ref{sa:lem:adm}(1)).

\emph{Operators at one prime.} Let $P\in\mathcal P_J$, $p=P$; by Lemma~\ref{sa:lem:adm}(1), $p\ge7$, so $\bar0,\bar2,\bar3,\bar6\in\F_p$ are distinct. Points are points of $\mathfrak W'_P$, and $\theta_I=F'_P(x_I)$ is the factor point of a finite set $I$ of factors (Definition~\ref{mp:def:pspace}). A point $u$ \emph{has a finite support} if $u\in\mathcal C_{\Omega_I}$ for some finite set $I$ of factors; for every such $u$ we fix one such set $I_u$.

\begin{definition}[Projection after a factor point, triples]\label{sc:def:ops}
Let $\theta\ge0$ and $0\le j<n$.
\begin{enumerate}
\item For a point $u$ put $L_\theta(u)=P_{\Omega_{I_u}}\bigl(u\boxplus\theta\cdot\theta_{I_u}\bigr)$ if $u$ has a finite support, and $L_\theta(u)=u$ otherwise.
\item For points $c=(c_0,c_1,c_2)$ put $\mathcal J_\theta(c)=L_\theta\bigl(\mathcal I(\{\bar0,\bar2,\bar3\},c;\bar6)\bigr)$ (Definition~\ref{rp:def:interp}), with $c_v$ at the node $\bar\nu_v$.
\item For assignments $y$ of length $j+1$, $y'$ of length $j$, and $(E,E_2)$ jointly uniform modulo $p^{j+1}$, put
\[
 W_{y,y'}(E,E_2)=\mathcal J_\theta\Bigl(\bigl(y(E+(\nu_v-6)E_2)\boxplus y'^\uparrow(E_2)\bigr)_{v=0,1,2}\Bigr).
\]
\item An assignment $y_4$ of length $j+1$ is a \emph{$\theta$-triple} of $(y,y')$ if $y_4$ is equivariant and $y_4(E)=P_E\bigl(W_{y,y'}(E,E_2)\bigr)$ for all $(E,E_2)$ jointly uniform modulo $p^{j+1}$.
\item For $\vartheta\ge0$ and an assignment $y$ of length $i\ge1$, fix for every $E\in\mathfrak E^{(i)}_P$ a variable $E^\sharp\in\mathfrak E^{(i)}_P$ with $(E,E^\sharp)$ jointly uniform (Lemma~\ref{ex:lem:prob}(1),(2)), and put $(\mathcal K_\vartheta y)(E)=P_E\bigl(y(E^\sharp)\boxplus\vartheta\cdot\mathfrak p(E+E^\sharp)\bigr)$.
\end{enumerate}
\end{definition}

\emph{Supports of the projection.} By (T8) of Lemma~\ref{ib:inp:fields}, $(\mathfrak W'_P,F'_P)$ is a dense filtered space with partition points, so (PC1)--(PC4) hold (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}). For a finite set $I$ of factors, $\Omega_I=\omega_I$ is the variable $\omega\mapsto\omega|_I$, $\mathfrak p(\Omega_I)=\eta_I$ and $\theta_I$ are the points of the factor pair of $I$ (Lemma~\ref{ex:lem:fpair}), and points supported on $I$ are as in \S\ref{id:sss:supp}.

A point of $\mathcal C_Z$, $Z$ a variable depending on $I$, is supported on $I$ (before Lemma~\ref{ex:inp:box}); for $I\subseteq K$, $\Omega_I$ is a function of $\Omega_K$, so $\mathcal C_{\Omega_I}\subseteq\mathcal C_{\Omega_K}$. If $g\in\mathcal G$ acts through a finite set $B$ and $B\subseteq K$, then $(g\cdot\Omega_K)(\omega)=(g^{-1}\omega)|_K$ is a bijective function of $\omega|_K$, so
\begin{equation}\label{s2:eq:gK}
 \mathcal C_{g\cdot\Omega_K}=\mathcal C_{\Omega_K},\qquad g\cdot\theta_K=\theta_K ;
\end{equation}
for the second identity, $g$ maps each class $\{\omega:\omega|_{\N^2\smallsetminus K}=c\}$ of $\pi^K$ onto itself, so $g\pi^K=\pi^K$, $gx_K=x_K$ and $g\cdot\theta_K=F'_P(gx_K)=\theta_K$ by (P1).

\begin{lemma}[Forgetting disjoint coordinates]\label{s2:lem:forget}
Let $I,J$ be disjoint finite sets of factors, $K=I\cup J$, and $v$ a point supported on $I$. Then $P_{\Omega_K}(v)=P_{\Omega_I}(v)$.
\end{lemma}

\begin{proof}
This is Step~2 of the proof of Lemma~\ref{zc:lem:fcond} with $F=\Omega_I$; we repeat it. Let $\mathcal D_0=\bigcup_{J'}\mathcal C_{(\Omega_I,\Omega_{J'})}$ over the finite sets $J'$ with $J'\cap I=\varnothing$; as $\mathcal C_{(\Omega_I,\Omega_{J'})}\cup\mathcal C_{(\Omega_I,\Omega_{J''})}\subseteq\mathcal C_{(\Omega_I,\Omega_{J'\cup J''})}$, its closure $\mathcal K$ is a closed cone (as in the proof of Proposition~\ref{id:prop:sign}).

Let $r=P_{\mathcal K}(v)$, $d=\operatorname{dist}(v,\mathcal K)$, and $y_k\in\mathcal C_{(\Omega_I,\Omega_{J_k})}$, $J_k\cap I=\varnothing$, with $\operatorname{dist}(v,y_k)\to d$. Let $h\in\mathcal G_{\Omega_I}$ act through the finite set $A_h$.

By Lemma~\ref{id:lem:ren}(2) there are renamings $\tau_k$ with $\tau_k(J_k)\cap(J_k\cup I\cup A_h)=\varnothing$, fixing the factors outside $J_k\cup\tau_k(J_k)$; $\pi_k=\pi_{\tau_k}$ acts through a set disjoint from $I$, so $\pi_k\cdot v=v$ and $\pi_k\cdot\Omega_I=\Omega_I$.

As $\pi_k\cdot\Omega_{J_k}$ is a bijective image of $\Omega_{\tau_k(J_k)}$, \eqref{zc:eq:Peqv} gives $\pi_k\cdot y_k\in\mathcal C_{(\Omega_I,\Omega_{\tau_k(J_k)})}\subseteq\mathcal D_0$; as $h$ acts through $A_h$, $h\cdot\Omega_{\tau_k(J_k)}=\Omega_{\tau_k(J_k)}$, and $h\cdot\Omega_I=\Omega_I$, so $h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k$.

Since $\operatorname{dist}(v,\pi_k\cdot y_k)=\operatorname{dist}(\pi_k\cdot v,\pi_k\cdot y_k)\to d$, Lemma~\ref{id:lem:proj}(1) gives $\pi_k\cdot y_k\to r$, hence $h\cdot r=r$. So $r\in\mathcal C_{\Omega_I}\subseteq\mathcal C_{\Omega_K}\subseteq\mathcal K$ ($\Omega_K$ and $(\Omega_I,\Omega_J)$ are functions of each other), and Lemma~\ref{id:lem:proj}(3) for $\mathcal C_{\Omega_K}$ and for $\mathcal C_{\Omega_I}$ gives $P_{\Omega_K}(v)=r=P_{\Omega_I}(v)$.
\end{proof}

\begin{lemma}[Independence of the support]\label{s2:lem:indep}
Let $\theta\ge0$, $I\subseteq K$ finite sets of factors and $u$ a point supported on $I$. Then
\[
 P_{\Omega_I}\bigl(u\boxplus\theta\cdot\theta_I\bigr)=P_{\Omega_K}\bigl(u\boxplus\theta\cdot\theta_K\bigr).
\]
Consequently, if $u$ has a finite support, then $L_\theta(u)=P_{\Omega_K}(u\boxplus\theta\cdot\theta_K)$ for every finite set $K$ on which $u$ is supported.
\end{lemma}

\begin{proof}
Put
\[
 J=K\smallsetminus I,\qquad u_I=u\boxplus\theta\cdot\theta_I,\qquad u_K=u\boxplus\theta\cdot\theta_K,\qquad p_1=P_{\Omega_I}(u_I).
\]
The points $u$, $\theta_I$ are supported on $I$ and $\theta_J$ on $J$ (Lemma~\ref{ex:lem:fpair}(1)); elements of $\mathcal G$ commute with $\boxplus$ and $\vartheta\cdot$, so $u_I$ is supported on $I$.

By Lemma~\ref{ex:lem:fpair}(2), $\theta_K=\theta_I\boxplus\theta_J$. By Lemma~\ref{mp:lem:assocI}(1), for $L\in\{I,K\}$ the pair $(\theta\cdot\theta_L,\theta\cdot\eta_L)$ is opposite and splits every point supported on $L$; with Lemma~\ref{fb:lem:assoc}(1) and Lemma~\ref{rp:lem:inner}(1),
\begin{equation}\label{s2:eq:split}
 \langle z,u_L\rangle=\langle z,u\rangle+\theta\langle z,\theta_L\rangle\qquad(z\text{ supported on }L,\ L\in\{I,K\}).
\end{equation}

(a) \emph{Let $y\in\mathcal C_{\Omega_K}$. Then $\langle y,u_K\rangle\le\langle y,u_I\rangle$.} $\theta_I$ is supported on $I$, $I\cap J=\varnothing$, so it is split by $(\theta_J,\eta_J)$ (Lemma~\ref{ex:lem:fpair}(3)), and Lemma~\ref{gm:lem:split}(4) gives $\theta_K\boxplus\eta_J=(\theta_I\boxplus\theta_J)\boxplus\eta_J=\theta_I$; by Lemma~\ref{rp:lem:inner}(3), $\langle y,\theta_I\rangle\ge\langle y,\theta_K\rangle+\langle y,\eta_J\rangle$.

Let $N=|\Omega_J|$ and $\beta:\Omega_J\to\Z/N\Z$ a bijection; $E_J=\beta\circ\Omega_J$ is uniform ($\Omega_0$ carries the product of the uniform measures on the factors) and $\mathfrak p(E_J)=\eta_J$. The family $x(E)=\mathfrak p(E)$ on $\Z/N\Z$ is equivariant (Lemma~\ref{ex:lem:basic}(2)), centred (PC1), and $x\preccurlyeq x$: for $(E,E')$ jointly uniform, $E,E'$ and $E+E',E'$ are independent (Lemma~\ref{ex:lem:prob}(2)), $(E+E',E')$ and $(E,E')$ have the same partition, and (PC2) gives
\[
 \mathfrak p(E+E')\boxplus\mathfrak p(E')=\mathfrak p((E+E',E'))=\mathfrak p((E,E'))=\mathfrak p(E)\boxplus\mathfrak p(E').
\]

As $y$ is measurable with respect to $\Omega_K$, Lemma~\ref{fb:lem:pos} gives $\langle y,\eta_J\rangle\ge0$. $y$ is supported on $K$; by \eqref{s2:eq:split} for $L=K$ and Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \langle y,u_K\rangle=\langle y,u\rangle+\theta\langle y,\theta_K\rangle\le\langle y,u\rangle+\theta\langle y,\theta_I\rangle-\theta\langle y,\eta_J\rangle\le\langle y,u\rangle+\langle y,\theta\cdot\theta_I\rangle\le\langle y,u_I\rangle .
\]

(b) \emph{Let $z$ be supported on $I$. Then $\langle z,u_K\rangle=\langle z,u_I\rangle$.} $z$ and $\theta_J$ are split by $(\theta_I,\eta_I)$ (Lemma~\ref{ex:inp:box}, Lemma~\ref{ex:lem:fpair}(3)), so Lemma~\ref{fb:lem:assoc}(1) and Lemma~\ref{rp:lem:inner}(2) give $\langle z,\theta_K\rangle=\langle z,\theta_J\boxplus\theta_I\rangle=\langle z,\theta_J\rangle+\langle z,\theta_I\rangle$; $\theta_J$ is centred and supported on $J$, so $\langle z,\theta_J\rangle=0$ (Corollary~\ref{id:cor:orth}).

With \eqref{s2:eq:split} for $L=K$ and $L=I$, $\langle z,u_K\rangle=\langle z,u\rangle+\theta\langle z,\theta_I\rangle=\langle z,u_I\rangle$.

(c) \emph{Conclusion.} By Lemma~\ref{s2:lem:forget} for $v=u_I$, $P_{\Omega_K}(u_I)=p_1$. Let $y\in\mathcal C_{\Omega_K}$. By (a) and Lemma~\ref{id:lem:proj}(2) for $\mathcal C_{\Omega_K}$ and $u_I$,
\[
 \langle u_K,y\rangle\le\langle u_I,y\rangle\le\langle p_1,y\rangle .
\]
$p_1\in\mathcal C_{\Omega_I}$ is supported on $I$, so by (b) and Lemma~\ref{id:lem:proj}(2), $\langle u_K,p_1\rangle=\langle u_I,p_1\rangle=\|p_1\|^2$. Hence, by Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(u_K,p_1)^2=\|u_K\|^2-\|p_1\|^2$ and
\[
 \operatorname{dist}(u_K,y)^2=\|u_K\|^2+\|y\|^2-2\langle u_K,y\rangle\ge\|u_K\|^2+\|y\|^2-2\langle p_1,y\rangle=\operatorname{dist}(u_K,p_1)^2+\operatorname{dist}(p_1,y)^2 .
\]
As $p_1\in\mathcal C_{\Omega_I}\subseteq\mathcal C_{\Omega_K}$, $p_1$ is the nearest point of $\mathcal C_{\Omega_K}$ to $u_K$, i.e.\ $p_1=P_{\Omega_K}(u_K)$ (Lemma~\ref{id:lem:proj}(1)).

For the last assertion, $u$ is supported on $I_u$ and on $K$; apply the first one to $I_u\subseteq I_u\cup K$ and to $K\subseteq I_u\cup K$.
\end{proof}

\begin{lemma}[Equivariance of the projection after a factor point]\label{s2:lem:eqv}
Let $\theta\ge0$, $0\le j<n$ and $g\in\mathcal G$.
\begin{enumerate}
\item For every point $u$, $g\cdot L_\theta(u)=L_\theta(g\cdot u)$; if $u\in\mathcal C_Z$ for a variable $Z$ depending on a finite set, then $L_\theta(u)\in\mathcal C_Z$.
\item For points $c=(c_0,c_1,c_2)$, $g\cdot\mathcal J_\theta(c)=\mathcal J_\theta(g\cdot c)$; if $c_v\in\mathcal C_Z$ $(v=0,1,2)$ for $Z$ as in (1), then $\mathcal J_\theta(c)\in\mathcal C_Z$.
\item For equivariant assignments $y,y'$ of lengths $j+1$, $j$ and $(E,E_2)$ jointly uniform modulo $p^{j+1}$, $g\cdot W_{y,y'}(E,E_2)=W_{y,y'}(g\cdot E,g\cdot E_2)$.
\item If $V$ is a variable depending on a finite set and $c_v,c'_v\in\mathcal C_V$ $(v=0,1,2)$, then
\[
 \operatorname{dist}(\mathcal J_\theta(c),\mathcal J_\theta(c'))\le\textstyle\sum_v\operatorname{dist}(c_v,c'_v).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $u\in\mathcal C_{\Omega_I}$, $I=I_u$, and let $g$ act through the finite set $B$; put $K=I\cup B$. Then $u\in\mathcal C_{\Omega_K}$, and $g\cdot u\in\mathcal C_{g\cdot\Omega_K}=\mathcal C_{\Omega_K}$ by \eqref{zc:eq:Peqv} and \eqref{s2:eq:gK}; so $u$ and $g\cdot u$ have finite supports and are supported on $K$. By Lemma~\ref{s2:lem:indep}, \eqref{zc:eq:Peqv}, the commutation of $g$ with $\boxplus$ and $\vartheta\cdot$, and \eqref{s2:eq:gK},
\[
 g\cdot L_\theta(u)=g\cdot P_{\Omega_K}\bigl(u\boxplus\theta\cdot\theta_K\bigr)=P_{g\cdot\Omega_K}\bigl(g\cdot u\boxplus\theta\cdot g\cdot\theta_K\bigr)=P_{\Omega_K}\bigl(g\cdot u\boxplus\theta\cdot\theta_K\bigr)=L_\theta(g\cdot u).
\]
If $u$ has no finite support, neither has $g\cdot u$ (otherwise $u=g^{-1}\cdot(g\cdot u)$ would have one, by the preceding argument), and $g\cdot L_\theta(u)=g\cdot u=L_\theta(g\cdot u)$. If $u\in\mathcal C_Z$ and $Z$ depends on $I'$, then $u\in\mathcal C_{\Omega_{I'}}$ has a finite support, and for $h\in\mathcal G_Z$, $h\cdot L_\theta(u)=L_\theta(h\cdot u)=L_\theta(u)$.

(2) By Lemma~\ref{zs:lem:Imor}, $g\cdot\mathcal I(\{\bar0,\bar2,\bar3\},c;\bar6)=\mathcal I(\{\bar0,\bar2,\bar3\},g\cdot c;\bar6)$, and the interpolation lies in $\mathcal C_Z$ if all $c_v$ do; apply (1).

(3) $g\cdot(E+kE_2)=g\cdot E+k\,g\cdot E_2$ $(k\in\Z)$ and $g\cdot E_2^{[j]}=(g\cdot E_2)^{[j]}$, as $g\cdot V=V\circ g^{-1}$; with the equivariance of $y,y'$, the commutation of $g$ with $\boxplus$ and (2),
\[
 g\cdot W_{y,y'}(E,E_2)=\mathcal J_\theta\Bigl(\bigl(y(g\cdot E+(\nu_v-6)g\cdot E_2)\boxplus y'^\uparrow(g\cdot E_2)\bigr)_v\Bigr)=W_{y,y'}(g\cdot E,g\cdot E_2).
\]
(4) Let $V$ depend on the finite set $K$; then $\mathcal C_V\subseteq\mathcal C_{\Omega_K}$, and the interpolations $a=\mathcal I(\{\bar0,\bar2,\bar3\},c;\bar6)$, $a'$ (for $c'$) lie in $\mathcal C_V$ (Lemma~\ref{zs:lem:Imor}), so they are supported on $K$. By Lemma~\ref{s2:lem:indep}, Lemma~\ref{ib:lem:cat}(1), Lemma~\ref{rp:lem:inner}(5) and (I2) of Proposition~\ref{rp:prop:interp},
\[
 \operatorname{dist}\bigl(\mathcal J_\theta(c),\mathcal J_\theta(c')\bigr)\le\operatorname{dist}\bigl(a\boxplus\theta\cdot\theta_K,a'\boxplus\theta\cdot\theta_K\bigr)\le\operatorname{dist}(a,a')\le\sum_v\operatorname{dist}(c_v,c'_v).\qedhere
\]
\end{proof}

\begin{definition}[Comparison triples]\label{sc:def:ct}
Let $0\le j<n$ and $l',\theta,R,t'\ge0$. Assignments $x,q$ of length $j+1$ and $x'$ of length $j$ form a \emph{comparison triple} $(x,x',q)$ with parameters $(l',\theta,R,t')$ if
\begin{enumerate}
\item[(CT1)] $x,x',q$ are equivariant and centred;
\item[(CT2)] $x\preceq\mathfrak p$, $x'\preceq\mathfrak p$ and $q\preceq R\cdot\mathfrak p$;
\item[(CT3)] for all $(A_1,A_2)$ jointly uniform modulo $p^{j+1}$, every variable $Z$ depending on a finite set such that $(A_1,A_2)$ is independent of $Z$, and all $c=(c_0,c_1,c_2)$ with $c_v\in\mathcal C_Z$,
\[
 \operatorname{dist}\Bigl(\mathcal J_\theta\bigl((X_v\boxplus c_v)_v\bigr),\ U\boxplus\mathcal J_\theta(c)\Bigr)^2\le20\,l't'\,\bigl\|P_\ast\bigl(\mathcal J_\theta(c)\bigr)\bigr\|,
\]
where $X_v=l'\cdot x(A_1+\nu_vA_2)\boxplus l'\cdot x'^\uparrow(A_2)$ and $U=q(A_1+6A_2)\boxplus R\cdot x'^\uparrow(A_2)$.
\end{enumerate}
\end{definition}

\begin{definition}[Upper shear estimate]\label{sc:def:ushear}
Let $0\le j\le n$, $Z$ a variable depending on a finite set, $X=x\circ Z$ a uniform variable modulo $Q$, $a$ a point, $q$ an assignment of length $j$ and $m,d\ge0$. The triple $(Z,X,a)$ satisfies the \emph{upper shear estimate} for $q$ with error $d$ (and bound $m$) if for every variable $T$ independent of $Z$ and every map $S$ from the values of $T$ to $\Z$ with $|S(T)|\le m$ and $S(T)\bmod p^j\in\mathfrak E^{(j)}_P$ there is $g\in\mathcal G$ with
\[
\begin{gathered}
 g\cdot T=T,\qquad \Pr\bigl(g\cdot X\ne X+S(T)\bigr)\le J^{-3},\\
 \operatorname{dist}\bigl(g\cdot a\boxplus q(S(T)\bmod p^j),\ a\boxplus q(S(T)\bmod p^j)\bigr)\le d .
\end{gathered}
\]
\end{definition}

The translation and shear estimates of a triple $(Z,X,b)$ are those of Definition~\ref{zc:def:source}(3),(4).

\begin{lemma}[Composition]\label{sc:lem:comp}
Let $P\in\mathcal P_J$, $i\in\N$, $a,b\ge0$, and $x,y,z$ assignments of length $i$, $x,z$ equivariant, $y$ equivariant and centred. If $x\preceq_ay$ and $y\preceq_bz$, then $x\preceq_{2a+2b}z$. In particular $x\preceq y$, $y\preceq_bz$ give $x\preceq_{2b}z$, and $x\preceq_by$, $y\preceq z$ give $x\preceq_{2b}z$.
\end{lemma}

\begin{proof}
Let $(E,E')$ be jointly uniform modulo $p^i$ and $w=z(E')$; $w\in\mathcal C_{E'}$ by \eqref{sa:eq:homog}. By Lemma~\ref{ex:lem:prob}(2), $E$ is independent of $E'$; by Lemma~\ref{ex:lem:prob}(4) there is $D$ with $(E,D,E')$ admissible, and $D$ depends on a finite set (proof of Lemma~\ref{ex:lem:prob}(1)), so $D\in\mathfrak E^{(i)}_P$. By Lemma~\ref{ex:lem:prob}(3), with $A=E+E'$, $D'=D+E'$, the triples
\[
 (A,D,E'),\quad(A+D,D,E'),\quad(E,D',E'),\quad(A+D,D',E')
\]
are admissible ($A+D=E+D'$), the pairs $(A,D)$, $(E,D')$ are jointly uniform, and in each admissible triple $(A'',D'',E')$ the variable $D''$ is independent of $(A'',E')$.

\emph{Regrouping.} Let $(A'',D'',E')$ be one of these triples. The point $y(D'')$ is centred and measurable with respect to $D''$; $x(A'')$ and $w$ are measurable with respect to $(A'',E')$ (\eqref{sa:eq:homog}). Lemma~\ref{ex:lem:basic}(4) and Lemma~\ref{rp:lem:inner}(2) give
\begin{equation}\label{sc:eq:regroup}
 y(D'')\boxplus\bigl(x(A'')\boxplus w\bigr)=\bigl(x(A'')\boxplus y(D'')\bigr)\boxplus w=\bigl(y(D'')\boxplus w\bigr)\boxplus x(A'') .
\end{equation}
Put $u_1=y(D)\boxplus(x(A)\boxplus w)$, $u_2=y(D)\boxplus(x(A+D)\boxplus w)$, $u_3=y(D')\boxplus(x(A+D)\boxplus w)$, $u_4=y(D')\boxplus(x(E)\boxplus w)$ and $u_5=y(D)\boxplus(x(E)\boxplus w)$; $(E,D,E')$ is admissible as well.

\emph{Estimates.} By Lemma~\ref{rp:lem:inner}(5) ($\operatorname{dist}(s\boxplus r,s'\boxplus r)\le\operatorname{dist}(s,s')$), \eqref{sc:eq:regroup} and the hypotheses at the jointly uniform pairs $(A,D)$, $(E,D')$, $(D,E')$:
\[
\begin{aligned}
 \operatorname{dist}(u_1,u_2)&\le\operatorname{dist}\bigl(x(A+D)\boxplus y(D),x(A)\boxplus y(D)\bigr)\le a,\\
 \operatorname{dist}(u_2,u_3)&\le\operatorname{dist}\bigl(y(D+E')\boxplus z(E'),y(D)\boxplus z(E')\bigr)\le b,\\
 \operatorname{dist}(u_3,u_4)&\le\operatorname{dist}\bigl(x(E+D')\boxplus y(D'),x(E)\boxplus y(D')\bigr)\le a,\\
 \operatorname{dist}(u_4,u_5)&\le\operatorname{dist}\bigl(y(D+E')\boxplus z(E'),y(D)\boxplus z(E')\bigr)\le b .
\end{aligned}
\]
\emph{Removal of $y(D)$.} $D$ is independent of $(E,E')$, $y(D)$ is centred and measurable with respect to $D$, and $x(A)\boxplus w$, $x(E)\boxplus w$ are measurable with respect to $(E,E')$ ($\mathcal C_{(E,E')}$ is a closed cone containing $\mathcal C_A$, $\mathcal C_E$, $\mathcal C_{E'}$). By Lemma~\ref{ex:lem:basic}(4),
\[
 \operatorname{dist}\bigl(x(E+E')\boxplus z(E'),x(E)\boxplus z(E')\bigr)=\operatorname{dist}(u_1,u_5)\le2a+2b .
\]
The last sentence is the case of the errors $(0,b)$, resp.\ $(b,0)$.
\end{proof}

\begin{lemma}[Norm bound]\label{sc:lem:norm}
Let $P\in\mathcal P_J$, $p=P$, $i\in\N$, $R>0$ and $q$ an equivariant centred assignment of length $i$ with $q\preceq R\cdot\mathfrak p$. Then $\|q(E)\|\le R\sqrt{i\log p}$ for $E\in\mathfrak E^{(i)}_P$.
\end{lemma}

\begin{proof}
$R\cdot\mathfrak p$ is equivariant (Lemma~\ref{ex:lem:basic}(2)) and centred ((PC1), Lemma~\ref{ex:lem:basic}(3)). Lemma~\ref{sa:lem:up} with $(y,q,\delta)=(q,R\cdot\mathfrak p,0)$ gives $\|q(E)\|\le R\|\mathfrak p(E)\|+\|P_\ast(q(E))\|$. Put $c=P_\ast(q(E))$, an invariant point; by Lemma~\ref{id:lem:proj}(2) and centring, $\|c\|^2=\langle q(E),c\rangle\le0$, so $c=0$. By Lemma~\ref{ex:lem:entropy}(1), $\|\mathfrak p(E)\|^2=H(E)=i\log p$.
\end{proof}

\begin{definition}[Shear boxes]\label{sc:def:box}
Let $Q>Q'\ge2$ be integers. A \emph{shear box} for $(Q,Q')$ consists of factors $f=(Q-2,b)$, $f'=(Q'-2,b')$, the uniform variables $X=\omega_f$ modulo $Q$ and $Y=\omega_{f'}$ modulo $Q'$, and the elements $g_v\in\mathcal G$ $(v\in\N)$ replacing $\omega_f$ by the representative of $\omega_f-v\,\omega_{f'}$ modulo $Q$ and fixing the other coordinates. Put $Z=g_6\cdot X$.
\end{definition}

As in step (a) of the proof of Proposition~\ref{zc:prop:core}, $g_v$ is a measure preserving bijection acting through $\{f,f'\}$, $g_{v+v'}=g_vg_{v'}$, $g_v\cdot X=X+v[Y]$ and $g_v\cdot Y=Y$; $X,Y$ are independent, and $Z=X+6[Y]$ is uniform modulo $Q$ and depends on $\{f,f'\}$. Shear boxes exist for all such $(Q,Q')$.

\begin{lemma}[Representatives]\label{sc:lem:rint}
Let $Q\ge K_1$ and $X$ a uniform variable modulo $Q$ depending on a finite set. Then the random integer $[X]$ depends on a finite set, $|[X]|\le Q$, and at every $P\in\mathcal P_J$ it has a reduction modulo $P^n$ of closeness $2J^{-5}$.
\end{lemma}

\begin{proof}
Let $P\in\mathcal P_J$ and $m=P^n$. By Lemma~\ref{lem:bertrand}, $P\le2J^{10}$; as $n\log2\le\log J$ (Lemma~\ref{iv:lem:consts}(1)), $mJ^5\le2^nJ^{10n+5}\le J^{10n+6}\le D_\ast<K_1\le Q$; with $\mu$ the law of $[X]\bmod m$ and $\nu$ the uniform law on $\Z/m\Z$, Lemma~\ref{lem:tv}(1) for $L=Q$ consecutive integers gives $\|\mu-\nu\|\le m/(4Q)\le J^{-5}$.

Let $U'$ be a coordinate of $\Omega$, uniform on $\{0,\dots,M_0-1\}$ and depending on a factor outside the finite set on which $X$ depends (\S\ref{sssec:engproof}, before Lemma~\ref{inp:coordsizes}); Lemma~\ref{lem:tv}(3) gives $E=\phi([X]\bmod m,U')$ uniform, depending on a finite set, with $\Pr(E\ne[X]\bmod m)\le J^{-5}\le2J^{-5}$.
\end{proof}

\begin{lemma}[Numerical relations of the step]\label{sc:lem:num}
Let $0\le k<n$, and put $\Pi=\Theta^k$, $\sigma=\sqrt{t\rho}$, $e=e_k=\Pi\rho l$, $d=\delta_k=\Pi\sigma l$, $R=6\Pi lt^2$, $D=3\Pi l^{255}$, $\varsigma=9\Pi\rho$, $D'=6d+2\sqrt{380\,lte}$, $\nu=31N_\eta e+5$. Then:
\begin{enumerate}
\item $30\le e\le d$, $40N_\eta\Pi t^2\le l$, $3R\le l^2$ and $3D\le J$;
\item $N_\eta(6R+4lt^2)\le l^2$ and $N_\eta(6D+2l^{255})\le J$;
\item $N_\eta(6R+4lt^2)+lt^2+2\le6\Theta^{k+1}lt^2$ and $N_\eta(6D+2l^{255})+l^{138}\le3\Theta^{k+1}l^{255}$;
\item $2\varsigma+(2\varsigma+l^{-1})+(2\varsigma+4l^{-1})\le9\Theta^{k+1}\rho$ and $2\varsigma+3l^{-1}\le9\Theta^{k+1}\rho$;
\item $2N_\eta D'+24N_\eta e+2\le\delta_{k+1}$ and $2\bigl(N_\eta(D'+24e)+1+2\sqrt{6N_\eta lt\nu}\bigr)\le\delta_{k+1}$;
\item $\nu\le2e_{k+1}$ and $\nu-1\le e_{k+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{sa:lem:num}(1),(2): $N_\eta\ge1$, $202N_\eta\le\Theta$, $t^6\le\rho^3l$, $\Pi\ge1$ and $\sigma=\Theta^{-(n+1)}\le1$; also $0<\rho\le1$, $\rho\le\sigma$ (as $\rho\le t$), and $\rho^{-1}\le\rho^2l/t^6\le l$. Since $\Pi\le t^{14(n-1)}$ and $N_\eta\le t^{13}$, $40N_\eta\Pi t^2\le t^{14n+4}\le l$ by \eqref{sa:eq:lbig}.

(1) $e\ge\rho l\ge t^6\rho^{-2}\ge t^6\ge30$, and $e\le d$ as $\rho\le\sigma$. $3R=18\Pi lt^2\le l^2$. As $\Pi\le l$, $l\ge t^2\ge9$ and $l^{530}\le J$ (Lemma~\ref{iv:lem:consts}(1),(3)): $3D=9\Pi l^{255}\le l^{257}\le J$.

(2) $N_\eta(6R+4lt^2)\le40N_\eta\Pi lt^2\le l^2$ and $N_\eta(6D+2l^{255})\le20N_\eta\Pi l^{255}\le l^{256}\le J$, using $\Pi\ge1$ and (1).

(3) $6\Theta^{k+1}lt^2=6\Theta\Pi lt^2\ge1212N_\eta\Pi lt^2\ge40N_\eta\Pi lt^2+lt^2+2$, and $3\Theta^{k+1}l^{255}\ge606N_\eta\Pi l^{255}\ge20N_\eta\Pi l^{255}+l^{138}$.

(4) The left sides are $6\varsigma+5l^{-1}=54\Pi\rho+5l^{-1}$ and $18\Pi\rho+3l^{-1}$; as $l^{-1}\le\rho\le\Pi\rho$, both are at most $59\Pi\rho\le9\Theta\Pi\rho=9\Theta^{k+1}\rho$.

(5) As $\sigma^2=t\rho$,
\[
 lte=\Pi\sigma^2l^2\le d^2,\qquad d^2=\Pi\,lt\,e\ge30\,lt.
\]
So $2\sqrt{380\,lte}\le2\sqrt{380}\,d\le40d$, $D'\le46d$, and with $e\le d$, $2\le d$:
\[
 2N_\eta D'+24N_\eta e+2\le(92+24+1)N_\eta d\le202N_\eta d\le\Theta d=\delta_{k+1}.
\]
Further $6N_\eta lt\nu=186N_\eta^2lte+30N_\eta lt\le186N_\eta^2d^2+N_\eta d^2\le187N_\eta^2d^2$, so $2\sqrt{6N_\eta lt\nu}\le28N_\eta d$ and
\[
 2\bigl(N_\eta(D'+24e)+1+2\sqrt{6N_\eta lt\nu}\bigr)\le2\bigl(70N_\eta d+1+28N_\eta d\bigr)\le197N_\eta d\le\Theta d=\delta_{k+1}.
\]
(6) $\nu\le32N_\eta e\le\Theta e=e_{k+1}$, as $5\le e$.
\end{proof}

\emph{Auxiliary statements.} The next statements (Lemmas~\ref{sc:inp:triple}, \ref{sc:inp:fb}, \ref{s2:lem:ball}, \ref{s3:lem:flift}, Propositions~\ref{sc:inp:low}, \ref{sc:inp:high}, \ref{sc:prop:source}, \ref{sc:prop:upK}, \ref{s2:inp:rat}, \ref{sc:inp:tlift}) are used in the proof of Proposition~\ref{sa:inp:succ}. They are read with Proposition~\ref{iv:inp:prime} and the two-width systems of Definition~\ref{sa:def:two}, as after Proposition~\ref{iv:inp:step}; $P\in\mathcal P_J$, $p=P$, and points and assignments are those of $\mathfrak W'_P$.

\begin{lemma}[Triples]\label{sc:inp:triple}
Let $\theta\ge0$, $0\le j<n$, and $y,y'$ equivariant assignments of lengths $j+1$, $j$. There is a $\theta$-triple of $(y,y')$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ex:lem:prob}(1) (for a constant variable) there is a uniform $A=(A_1,A_2)$ with values in $(\Z/p^{j+1}\Z)^2$, depending on a finite set; so $(A_1,A_2)$ is jointly uniform and $A_1\in\mathfrak E^{(j+1)}_P$. Put $w=P_{A_1}(W_{y,y'}(A_1,A_2))\in\mathcal C_{A_1}$. For $E\in\mathfrak E^{(j+1)}_P$, $E$ and $A_1$ have the same law, so (H2) of Lemma~\ref{md:lem:hom} gives $g\in\mathcal G$ with $g\cdot A_1=E$; put $y_4(E)=g\cdot w$.

If also $g'\cdot A_1=E$, then $g^{-1}g'\in\mathcal G_{A_1}$ fixes $w$, so $y_4(E)$ does not depend on $g$, and $y_4(h\cdot E)=(hg)\cdot w=h\cdot y_4(E)$ for $h\in\mathcal G$: $y_4$ is equivariant. Let $(E,E_2)$ be jointly uniform modulo $p^{j+1}$. The pairs $(A_1,A_2)$ and $(E,E_2)$ are uniform on $(\Z/p^{j+1}\Z)^2$, and (H2) gives $g\in\mathcal G$ with $g\cdot A_1=E$, $g\cdot A_2=E_2$. By \eqref{zc:eq:Peqv} and Lemma~\ref{s2:lem:eqv}(3),
\[
 y_4(E)=g\cdot P_{A_1}\bigl(W_{y,y'}(A_1,A_2)\bigr)=P_E\bigl(g\cdot W_{y,y'}(A_1,A_2)\bigr)=P_E\bigl(W_{y,y'}(E,E_2)\bigr).\qedhere
\]
\end{proof}

\begin{lemma}[Forward and backward comparison]\label{sc:inp:fb}
Let $0\le j<n$, $l',\theta,R,t'\ge0$, $(x,x',q)$ a comparison triple with parameters $(l',\theta,R,t')$, $y,y'$ equivariant assignments of lengths $j+1$, $j$, $y_4$ a $\theta$-triple of $(y,y')$, and $d,\pi\in\R$ with $\|P_\ast(W_{y,y'}(E,E_2))\|\le\pi$ for all $(E,E_2)$ jointly uniform modulo $p^{j+1}$. Put $D=6d+2\sqrt{20\,l't'\pi}$. Then
\[
 l'\cdot x\preceq_dy,\ l'\cdot x'\preceq_dy'\ \Longrightarrow\ q\preceq_Dy_4,\qquad y\preceq_dl'\cdot x,\ y'\preceq_dl'\cdot x'\ \Longrightarrow\ y_4\preceq_Dq .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: the variables.} By Lemma~\ref{ex:lem:prob}(1) there is a uniform $(A_1,A_2,E_1,E_2)$ with values in $(\Z/p^{j+1}\Z)^4$, depending on a finite set. For $s\in\Z$ put $A(s)=A_1+sA_2$, $E(s)=E_1+sE_2$, and $\mathbf A=(A_1,A_2)$, $\mathbf E=(E_1,E_2)$, $V_6=(A(6),E(6))$. Bijective images of uniform variables are uniform, so $(A(s),A_2,E(s'),E_2)$ is jointly uniform for $s,s'\in\Z$, and $\mathbf A$ is independent of $\mathbf E$ (Lemma~\ref{ex:lem:prob}(2)). Put
\[
\begin{gathered}
 c_v=y(E(\nu_v))\boxplus y'^\uparrow(E_2),\qquad X_v=l'\cdot x(A(\nu_v))\boxplus l'\cdot x'^\uparrow(A_2),\\
 S_v=\bigl(l'\cdot x'^\uparrow(A_2)\boxplus y'^\uparrow(E_2)\bigr)\boxplus\bigl(l'\cdot x(A(\nu_v))\boxplus y(E(\nu_v))\bigr)
\end{gathered}
\]
for $v=0,1,2$, and $U=q(A(6))\boxplus R\cdot x'^\uparrow(A_2)$. As $E(6)+(\nu_v-6)E_2=E(\nu_v)$, $\mathcal J_\theta(c)=W_{y,y'}(E(6),E_2)$. The points $c_v$ and $\mathcal J_\theta(c)$ lie in $\mathcal C_{\mathbf E}=\mathcal C_{(E(6),E_2)}$ (Lemma~\ref{s2:lem:eqv}(2)), and $X_v$, $S_v$, $U$ in $\mathcal C_{(\mathbf A,\mathbf E)}$.

By (CT1) and Lemma~\ref{ex:lem:basic}(3), $l'\cdot x(A(\nu_v))$, $l'\cdot x'^\uparrow(A_2)$, $q(A(6))$ and $R\cdot x'^\uparrow(A_2)$ are centred, and so is $X_v$, by the remark after \eqref{zc:eq:assoc} for the independent $A(\nu_v)$, $A_2$.

\emph{Step 2: regrouping.} (PC3) for the independent $\mathbf A$, $\mathbf E$ and the points $(l'\cdot x(A(\nu_v)),l'\cdot x'^\uparrow(A_2),y(E(\nu_v)),y'^\uparrow(E_2))$, and Lemma~\ref{rp:lem:inner}(2), give $X_v\boxplus c_v=S_v$.

\emph{Step 3: projection onto $V_6$.} By \eqref{zc:eq:assoc} ($V=A(6)$, $V'=(A_2,\mathbf E)$), Corollary~\ref{zc:cor:fadd} for the jointly independent $A(6)$, $E(6)$, $(A_2,E_2)$ and $R\cdot x'^\uparrow(A_2)\boxplus\mathcal J_\theta(c)\in\mathcal C_{(E(6),(A_2,E_2))}$, Lemma~\ref{ib:lem:indep} ($Z_3=(E(6),E_2)$, $Z=E(6)$, $Z_2=A_2$) and Definition~\ref{sc:def:ops}(4),
\begin{equation}\label{s2:eq:projV6}
 P_{V_6}\bigl(U\boxplus\mathcal J_\theta(c)\bigr)=q(A(6))\boxplus P_{E(6)}\bigl(R\cdot x'^\uparrow(A_2)\boxplus\mathcal J_\theta(c)\bigr)=q(A(6))\boxplus y_4(E(6)) .
\end{equation}

\emph{Step 4: a shear.} Let $\sigma\in\mathcal G$ fix $\mathbf E$, resp.\ $\mathbf A$, and satisfy $\sigma\cdot\mathbf A=\mathbf A+\mathbf E$, resp.\ $\sigma\cdot\mathbf E=\mathbf E+\mathbf A$; it exists by (H2) of Lemma~\ref{md:lem:hom}, as $(\mathbf A+\mathbf E,\mathbf E)$, resp.\ $(\mathbf A,\mathbf E+\mathbf A)$, is a bijective image of $(\mathbf A,\mathbf E)$, hence uniform.

Assume $\operatorname{dist}(\sigma\cdot S_v,S_v)\le2d$ for $v=0,1,2$. Put
\[
 w=\mathcal J_\theta((X_v\boxplus c_v)_v),\qquad u=U\boxplus\mathcal J_\theta(c).
\]
By (CT3) for $(A_1,A_2)$, $Z=\mathbf E$ and $c$, and by hypothesis, as $(E(6),E_2)$ is jointly uniform,
\[
 \operatorname{dist}(w,u)^2\le20\,l't'\,\|P_\ast(\mathcal J_\theta(c))\|\le20\,l't'\pi .
\]
As $\sigma\cdot(\mathbf A,\mathbf E)$ is a bijective function of $(\mathbf A,\mathbf E)$, the points $\sigma\cdot S_v$, $S_v$ lie in $\mathcal C_{(\mathbf A,\mathbf E)}$. With Step~2 and Lemma~\ref{s2:lem:eqv}(2),(4),
\[
 \operatorname{dist}(\sigma\cdot w,w)=\operatorname{dist}\bigl(\mathcal J_\theta((\sigma\cdot S_v)_v),\mathcal J_\theta((S_v)_v)\bigr)\le\sum_{v}\operatorname{dist}(\sigma\cdot S_v,S_v)\le6d .
\]
As $\sigma$ is an isometry,
\[
 \operatorname{dist}(\sigma\cdot u,u)\le\operatorname{dist}(\sigma\cdot u,\sigma\cdot w)+\operatorname{dist}(\sigma\cdot w,w)+\operatorname{dist}(w,u)\le D.
\]
Now $\sigma\cdot V_6$ is $(A(6)+E(6),E(6))$, resp.\ $(A(6),E(6)+A(6))$, a bijective function of $V_6$; so $\mathcal C_{\sigma\cdot V_6}=\mathcal C_{V_6}$, and by \eqref{zc:eq:Peqv} and Lemma~\ref{ib:lem:cat}(1),
\[
 \operatorname{dist}(\sigma\cdot P_{V_6}(u),P_{V_6}(u))=\operatorname{dist}(P_{V_6}(\sigma\cdot u),P_{V_6}(u))\le D.
\]
By \eqref{s2:eq:projV6} and the equivariance of $q$ and $y_4$,
\begin{equation}\label{s2:eq:fbfinal}
\begin{aligned}
 &\operatorname{dist}\bigl(q(A(6)+E(6))\boxplus y_4(E(6)),\,q(A(6))\boxplus y_4(E(6))\bigr)\le D,\quad\text{resp.}\\
 &\operatorname{dist}\bigl(q(A(6))\boxplus y_4(E(6)+A(6)),\,q(A(6))\boxplus y_4(E(6))\bigr)\le D .
\end{aligned}
\end{equation}

\emph{Step 5: the two implications.} Let $(F,F')$ be jointly uniform modulo $p^{j+1}$. By (H2) there is $g\in\mathcal G$ with $g\cdot(A(6),E(6))=(F,F')$, resp.\ $g\cdot(E(6),A(6))=(F,F')$; applying the isometry $g$ to \eqref{s2:eq:fbfinal} and using the equivariance of $q,y_4$ and Lemma~\ref{rp:lem:inner}(2) gives $\operatorname{dist}(q(F+F')\boxplus y_4(F'),q(F)\boxplus y_4(F'))\le D$, resp.\ $\operatorname{dist}(y_4(F+F')\boxplus q(F'),y_4(F)\boxplus q(F'))\le D$.

So it suffices to verify $\operatorname{dist}(\sigma\cdot S_v,S_v)\le2d$ in the two cases. The pairs $(A_2^{[j]},E_2^{[j]})$ and $(A(\nu_v),E(\nu_v))$ are jointly uniform, $(A_2+E_2)^{[j]}=A_2^{[j]}+E_2^{[j]}$, and $\sigma$ commutes with $\boxplus$ and $l'\cdot$.

In the first case, by the equivariance of $x,x',y,y'$,
\[
 \sigma\cdot S_v=\bigl(l'\cdot x'(A_2^{[j]}+E_2^{[j]})\boxplus y'(E_2^{[j]})\bigr)\boxplus\bigl(l'\cdot x(A(\nu_v)+E(\nu_v))\boxplus y(E(\nu_v))\bigr),
\]
and $l'\cdot x'\preceq_dy'$, $l'\cdot x\preceq_dy$ and Lemma~\ref{rp:lem:inner}(5) give $\operatorname{dist}(\sigma\cdot S_v,S_v)\le d+d$. In the second case
\[
 \sigma\cdot S_v=\bigl(l'\cdot x'(A_2^{[j]})\boxplus y'(E_2^{[j]}+A_2^{[j]})\bigr)\boxplus\bigl(l'\cdot x(A(\nu_v))\boxplus y(E(\nu_v)+A(\nu_v))\bigr),
\]
and $y'\preceq_dl'\cdot x'$, $y\preceq_dl'\cdot x$ (at the jointly uniform pairs $(E_2^{[j]},A_2^{[j]})$, $(E(\nu_v),A(\nu_v))$) and Lemma~\ref{rp:lem:inner}(2),(5) give
\[
 \operatorname{dist}(\sigma\cdot S_v,S_v)\le2d .
\]
\end{proof}

\emph{Splitting with an estimate.} The following statement extends Lemma~\ref{s4:inp:split} below from points that are already projections to arbitrary points of a uniform variable.

\subsection{Splitting and comparison triples}\label{nf:heading190}
We estimate the error introduced by splitting after a factor point. We use the notation of \S\ref{iv:sss:defs}.

\begin{proposition}[Splitting estimate after a factor point]\label{s6:inp:box}
Let $\theta\ge0$, $T$ a uniform variable with values in a finite set, depending on a finite set, $Z$ a variable depending on a finite set such that $T$ is independent of $Z$, $u\in\mathcal C_T$ and $w\in\mathcal C_Z$, with $u$ and $L_\theta(u)$ centred. Then
\[
 \operatorname{dist}\bigl(L_\theta(u\boxplus w),\ L_\theta(u)\boxplus L_\theta(w)\bigr)^2\le2\bigl(\|u\|+\theta\sqrt{H(T)}\bigr)\,\bigl\|P_\ast\bigl(L_\theta(w)\bigr)\bigr\|.
\]
\end{proposition}

Proposition~\ref{s6:inp:box} is proved after Lemma~\ref{s4:inp:split} below, from a general splitting estimate for disjoint sets of factors (Lemma~\ref{s7:lem:est}), following \cite[Lemma ``Splitting after projection'']{abcQ}: $T$ is first moved by an element of $\mathcal G$ fixing $Z$ to a variable of one factor (Lemma~\ref{md:lem:hom}), and the factor $\|u\|+\theta\sqrt{H(T)}$ bounds the distance from the moved point $u\boxplus\theta\cdot\theta_I$ to its projection.

\begin{lemma}[The splitting condition from a subtraction identity]\label{s6:lem:ct}
Let $0\le j<n$, $\eta\in\{\eta_0,\eta_1\}$, $G$ an assignment of length $j$ satisfying (L1)--(L6) of Definition~\ref{iv:def:ladder} on $D_P$ with width $\eta$ and parameter $l$, $\mathsf O$ a step datum at $(D_P,\eta,l,G)$, and use the notation $\operatorname{Lift}$, $\mathcal X_{x,\varrho}$ of \S\ref{lc:sss:lift} for $\mathsf O$.

Let $\gamma:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(l,\gamma)$, $R\ge0$, $0\le\theta\le2l$, and $q$ an equivariant centred assignment of length $j+1$ such that, with $N_0=\{\bar0,\bar2,\bar3\}$,
\begin{equation}\label{s6:eq:sub}
 L_\theta\Bigl(\mathcal I\bigl(N_0,\mathcal X_{x,l}(A_1,A_2;\cdot);\bar6\bigr)\Bigr)=\mathcal X_{q,R}(A_1,A_2;6)\qquad\text{for all $(A_1,A_2)$ jointly uniform modulo $p^{j+1}$.}
\end{equation}
Then for $(A_1,A_2)$ jointly uniform modulo $p^{j+1}$, every variable $Z$ depending on a finite set such that $(A_1,A_2)$ is independent of $Z$, and all $c=(c_0,c_1,c_2)$ with $c_v\in\mathcal C_Z$,
\[
 \operatorname{dist}\Bigl(\mathcal J_\theta\bigl((\mathcal X_{x,l}(A_1,A_2;\nu_v)\boxplus c_v)_v\bigr),\ \mathcal X_{q,R}(A_1,A_2;6)\boxplus\mathcal J_\theta(c)\Bigr)^2\le20\,lt\,\bigl\|P_\ast\bigl(\mathcal J_\theta(c)\bigr)\bigr\|.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{sa:lem:adm}(1),(2), $(\eta,l)$ satisfies \eqref{lc:eq:adm}, $(j+1)\log p\le n\log p\le t^2$ and $t\ge4$. Put $T=(A_1,A_2)$, $X_v=\mathcal X_{x,l}(A_1,A_2;\nu_v)$ $(v=0,1,2)$, $U=\mathcal I(N_0,(X_v)_v;\bar6)$, $Y=\mathcal I(N_0,c;\bar6)$ and $V=\mathcal X_{q,R}(A_1,A_2;6)$. As $p\ge7$, $\bar0,\bar2,\bar3,\bar6$ are distinct and $0,2,3,6\in\{0,\dots,p-1\}$.

\emph{(a) Splitting.} Proposition~\ref{lt0:prop:lines}(\ref{lt0:prop:lines:split}) for $N_0$, $s=6$ and $(y_a)=c$ gives $\mathcal I(N_0,(X_v\boxplus c_v)_v;\bar6)=U\boxplus Y$. By Definition~\ref{sc:def:ops}(2) and \eqref{s6:eq:sub},
\[
 \mathcal J_\theta\bigl((X_v\boxplus c_v)_v\bigr)=L_\theta(U\boxplus Y),\qquad \mathcal J_\theta(c)=L_\theta(Y),\qquad L_\theta(U)=V .
\]

\emph{(b) Supports and centring.} By (F1) and Lemma~\ref{l2:lem:basic}(2) ($G^\uparrow\in\operatorname{Lift}(1,0)$), $x$ and $G^\uparrow$ are equivariant; for an equivariant assignment $y$ and $g\in\mathcal G_E$, $g\cdot y(E)=y(g\cdot E)=y(E)$, so $y(E)\in\mathcal C_E$.

As $A_1+\nu_vA_2$ and $A_2$ are functions of $T$, and $\mathcal C_T$ is a closed cone stable under $\boxplus$ and $\vartheta\cdot$ (elements of $\mathcal G$ commute with them), $X_v\in\mathcal C_T$, hence $U\in\mathcal C_T$ by Lemma~\ref{zs:lem:Imor}; likewise $Y\in\mathcal C_Z$.

By Proposition~\ref{lt0:prop:lines}(\ref{lt0:prop:lines:cent}) ($|N_0|=3$, $\bar6\notin N_0$), $U$ is centred. The point $q(A_1+6A_2)$ is centred and measurable with respect to $A_1+6A_2$; $R\cdot G^\uparrow(A_2)$ is measurable with respect to $A_2$ and centred, as $\langle R\cdot G^\uparrow(A_2),y\rangle=R\langle G^\uparrow(A_2),y\rangle\le0$ for invariant $y$ (Lemma~\ref{rp:lem:inner}(1), (F1) for $G^\uparrow$); $(A_1+6A_2,A_2)$ is jointly uniform, hence independent (Lemma~\ref{ex:lem:prob}(2)). So $V=L_\theta(U)$ is centred (after \eqref{zc:eq:assoc}).

\emph{(c) Norms.} By (F1), (F2), $x$ is equivariant and centred with $x\preceq l\cdot\mathfrak p$; by Lemma~\ref{l2:lem:basic}, $l\cdot G^\uparrow\in\operatorname{Lift}(l,0)$ has the same properties. Lemma~\ref{sc:lem:norm} ($R=l>0$, $i=j+1$) gives $\|x(E)\|\le l\sqrt{(j+1)\log p}\le lt$ and $\|l\cdot G^\uparrow(E)\|\le lt$ for $E\in\mathfrak E^{(j+1)}_P$.

By Lemma~\ref{rp:lem:inner}(2),(5),
\[
 \|a\boxplus b\|=\operatorname{dist}(a\boxplus b,0\boxplus0)\le\|a\|+\|b\|,
\]
so $\|X_v\|\le2lt$. By (I1) of Proposition~\ref{rp:prop:interp}, $\mathcal I(N_0,(0,0,0);\bar6)=0\boxplus0=0$, and by (I2), $\|U\|\le\sum_v\|X_v\|\le6lt$. $T$ is uniform on $(\Z/p^{j+1}\Z)^2$, so
\[
 H(T)=2(j+1)\log p\le2t^2,\qquad \sqrt{H(T)}\le\frac32t.
\]

\emph{(d) Conclusion.} Proposition~\ref{s6:inp:box} for $(\theta,T,Z,u,w)=(\theta,T,Z,U,Y)$, with (b), (c) and $\theta\le2l$, gives
\[
 \operatorname{dist}\bigl(L_\theta(U\boxplus Y),V\boxplus L_\theta(Y)\bigr)^2\le2\bigl(6lt+2l\cdot\tfrac32t\bigr)\bigl\|P_\ast\bigl(L_\theta(Y)\bigr)\bigr\|=18\,lt\,\bigl\|P_\ast\bigl(\mathcal J_\theta(c)\bigr)\bigr\|,
\]
and $18lt\le20lt$. By (a), this is the assertion.
\end{proof}

\begin{proposition}[Comparison triple of the first ladder]\label{sc:inp:low}
Let $\mathbf T$ be a two-width system for $l$ and $0\le j<n$. There is an assignment $q_-$ of length $j+1$ such that $(G^0_{P,j+1},G^0_{P,j},q_-)$ is a comparison triple with parameters $(l,\theta_l,R_l,t)$ and $l\cdot G^0_{P,j+1}\preceq N_\eta\cdot q_-$.
\end{proposition}

\begin{proof}
Let $(L_i,q_i)_i=L^0_P$, with width $\eta_0$, and $\mathsf O$ the step datum of the step $(L_j,L_{j+1},q_j)$ of (L7), at $(D_P,\eta_0,l,L_j)$; we use \S\ref{lc:sss:lift} with $G=L_j=G^0_{P,j}$. By Lemma~\ref{sa:lem:adm}(1),(2), $(\eta_0,l)$ and $(\eta_1,l)$ satisfy \eqref{lc:eq:adm}. Put $S=I_{\eta_0,l}$, so $l\gamma_{\eta_0,l}=l\mathbb 1_S$.

By (St1) and Lemma~\ref{l2:lem:basic}(1),
\[
 x=l\cdot G^0_{P,j+1}\in\operatorname{Lift}(l,l\mathbb 1_S).
\]
Proposition~\ref{sx:inp:sub} for $(\eta',l')=(\eta_1,l)$, with $l(1+\frac{\eta_1}2)=R_l$ and $l(2-\frac{\eta_1}2)=\theta_l$ \eqref{sc:eq:thR}, gives $q_-\in\operatorname{Lift}(R_l,\mathbb 1_S\tau_{\eta_1,l})$ satisfying \eqref{s6:eq:sub} for $(x,R,\theta)=(x,R_l,\theta_l)$.

(CT1), (CT2): Lemma~\ref{lc:lem:K}(1) for $L^0_P$, and (F1), (F2) for $q_-$.

(CT3): For $(A_1,A_2)$ jointly uniform modulo $p^{j+1}$, the points of (CT3) for $(x,x')=(G^0_{P,j+1},G^0_{P,j})$ are $X_v=l\cdot G^0_{P,j+1}(A_1+\nu_vA_2)\boxplus l\cdot(G^0_{P,j})^\uparrow(A_2)=\mathcal X_{x,l}(A_1,A_2;\nu_v)$ and $U=\mathcal X_{q_-,R_l}(A_1,A_2;6)$. As $\theta_l\le2l$ (Lemma~\ref{sa:lem:adm}(1)), Lemma~\ref{s6:lem:ct} gives (CT3) with $(l',t')=(l,t)$.

\emph{Order.} By Lemma~\ref{l2:lem:basic}(1), $N_\eta\cdot q_-\in\operatorname{Lift}(N_\eta R_l,N_\eta\mathbb 1_S\tau_{\eta_1,l})$, and $l\le N_\eta R_l$ ($N_\eta\ge1$, $R_l\ge l$). Let $\mu\in S$ and $a_i=l(1-\frac{\eta_i}4)$, $b_i=l(1+\frac{\eta_i}2)$ $(i=0,1)$, so $S=(a_0,b_0)$. As $\eta_1-\eta_0=\frac2{N_\eta}$ \eqref{sa:eq:consts},
\[
 b_1-\mu>b_1-b_0=\tfrac l2(\eta_1-\eta_0)=\tfrac l{N_\eta},\qquad 2\mu-2a_1>2(a_0-a_1)=\tfrac l2(\eta_1-\eta_0)=\tfrac l{N_\eta},
\]
so $N_\eta\tau_{\eta_1,l}(\mu)\ge l=l\mathbb 1_S(\mu)$; for $\mu\notin S$ both weights vanish. Lemma~\ref{l3:lem:order}(\ref{l3:lem:order:mono}) gives $l\cdot G^0_{P,j+1}\preceq N_\eta\cdot q_-$.
\end{proof}

\begin{proposition}[Comparison triple of the second ladder at the diagonal]\label{sc:inp:high}
Let $\mathbf T$ be a two-width system for $l$ and $0\le j<n$. There is an assignment $q$ of length $j+1$ such that $(\mathcal EG^1_{P,j},G^1_{P,j},q)$ is a comparison triple with parameters $(l,\theta_l,R_l,t)$, $\mathcal K_l(N_\eta\cdot q)$ is equivariant and centred, and $\mathcal K_l(N_\eta\cdot q)\preceq l\cdot G^1_{P,j+1}$.
\end{proposition}

\begin{proof}
Let $(L_i,q_i)_i=L^1_P$, with width $\eta_1$, $\mathsf O$ the step datum of the step $(L_j,L_{j+1},q_j)$ of (L7), and $G=L_j=G^1_{P,j}$ in \S\ref{lc:sss:lift}; $(\eta_1,l)$ satisfies \eqref{lc:eq:adm} (Lemma~\ref{sa:lem:adm}(1),(2)). Put $q=q_j$; by (St2), $q\in\operatorname{Lift}(R_l,\tau_{\eta_1,l})$, as $l(1+\frac{\eta_1}2)=R_l$.

By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic}), $\mathcal EG\in\operatorname{Lift}(1,1)$, and by Lemma~\ref{l2:lem:basic}(1), $x=l\cdot\mathcal EG\in\operatorname{Lift}(l,l\mathbb 1_\R)$. Proposition~\ref{sx:inp:sub} for $(\eta',l')=(\eta_1,l)$ and $S=\R$ gives $q'\in\operatorname{Lift}(R_l,\tau_{\eta_1,l})$ satisfying \eqref{s6:eq:sub} for $(x,q',R_l,\theta_l)$; by Lemma~\ref{l6:lem:uniq}, $q'(L)=q(L)$ for $L\in\mathfrak E^{(j+1)}_P$, so \eqref{s6:eq:sub} holds for $(x,q,R_l,\theta_l)$.

(CT1), (CT2): (F1), (F2) for $\mathcal EG\in\operatorname{Lift}(1,1)$ and for $q$, and Lemma~\ref{lc:lem:K}(1) for $G^1_{P,j}$.

(CT3): The points of (CT3) for $(x,x')=(\mathcal EG^1_{P,j},G^1_{P,j})$ are $X_v=l\cdot\mathcal EG(A_1+\nu_vA_2)\boxplus l\cdot G^\uparrow(A_2)=\mathcal X_{x,l}(A_1,A_2;\nu_v)$ and $U=\mathcal X_{q,R_l}(A_1,A_2;6)$; Lemma~\ref{s6:lem:ct} with $\theta_l\le2l$ gives (CT3).

Finally, $N_\eta\ge1$ (Lemma~\ref{sa:lem:num}(1)), and Lemma~\ref{lc:lem:K}(2) for $L^1_P$ and $\rho=N_\eta$ shows that $\mathcal K_l(N_\eta\cdot q)$ is equivariant and centred and $\mathcal K_l(N_\eta\cdot q)\preceq l\cdot G^1_{P,j+1}$.
\end{proof}


As $H_{P,j,j+1}=\mathcal EG^1_{P,j}$, $H_{P,j,j}=G^1_{P,j}$ and $H_{P,j+1,j+1}=G^1_{P,j+1}$, Proposition~\ref{sc:inp:high} is the case $k=j$ of Proposition~\ref{s4:prop:high} below. The other cases are derived from it by adding a digit to each assignment, following \cite[\S``Removing the extra digits in the upper comparison'']{abcQ}; the derivation uses the splitting of the projection after a factor point (Lemma~\ref{s4:inp:split}).

\emph{Splitting after a factor point.} For finite sets $I$ of factors, $\mathcal C_I$ denotes the closed cone of points supported on $I$ (\S\ref{id:sss:supp}); $\mathcal C_{\Omega_I}\subseteq\mathcal C_I$, and $\mathcal C_I+\mathcal C_{I'}\subseteq\mathcal C_{I\cup I'}$ under $\boxplus$, as elements of $\mathcal G$ commute with $\boxplus$.

If $g,h\in\mathcal G$ act through disjoint finite sets $B,C$, then $gh=hg$: writing $\omega=(\omega|_B,\omega|_C,r)$, Lemma~\ref{md:lem:G}(1) gives $g(a,b,r)=(g_B(a),b,r)$ and $h(a,b,r)=(a,h_C(b),r)$. Hence
\begin{equation}\label{s5:eq:comm}
 y\in\mathcal C_J,\ g\text{ acts through }B\ \Longrightarrow\ g\cdot y\in\mathcal C_{J\cup B},
\end{equation}
as $h\cdot(g\cdot y)=g\cdot(h\cdot y)=g\cdot y$ for $h$ acting through a finite set disjoint from $J\cup B$. If $g$ acts through a finite set disjoint from $J$, then $(g\cdot\Omega_J)(\omega)=(g^{-1}\omega)|_J=\omega|_J$, i.e.\ $g\cdot\Omega_J=\Omega_J$. For finite sets $J,M$ of factors with $M\cap J=\varnothing$ let
\[
 \mathcal H^J_M=\{g\in\mathcal G_{\Omega_J}:\ g\text{ acts through a finite set disjoint from }M\}.
\]
By Lemma~\ref{md:lem:G}(1),(2), $\mathcal H^J_M$ is a subgroup; $\mathcal H^J_\varnothing=\mathcal G_{\Omega_J}$ and $\mathcal H^J_{M'}\subseteq\mathcal H^J_M$ for $M\subseteq M'$. For a subgroup $\mathcal H\subseteq\mathcal G$, $\operatorname{Fix}(\mathcal H)$ is a closed cone (Lemma~\ref{ib:lem:cat}(1); the elements of $\mathcal G$ fix $0$ and commute with $\boxplus$ and $\vartheta\cdot$), and $P_{\mathcal H}$ is the projection of Lemma~\ref{id:lem:proj} onto it.

\begin{lemma}[Restricted stabilizers]\label{s5:lem:restr}
Let $I,J$ be disjoint finite sets of factors and $y\in\mathcal C_J$. Then $P_{\mathcal H^J_I}(y)=P_{\Omega_J}(y)$.
\end{lemma}

\begin{proof}
Let $\mathcal D_0=\bigcup_M\operatorname{Fix}(\mathcal H^J_M)$ over the finite sets $M$ with $M\cap J=\varnothing$. As $\operatorname{Fix}(\mathcal H^J_M)\cup\operatorname{Fix}(\mathcal H^J_{M'})\subseteq\operatorname{Fix}(\mathcal H^J_{M\cup M'})$, the closure $\mathcal K$ of $\mathcal D_0$ is a closed cone (as in the proof of Proposition~\ref{id:prop:sign}).

Let $r=P_{\mathcal K}(y)$, $d=\operatorname{dist}(y,\mathcal K)$ and $y_k\in\operatorname{Fix}(\mathcal H^J_{M_k})$, $M_k\cap J=\varnothing$, with $\operatorname{dist}(y,y_k)\to d$. Let $h\in\mathcal G_{\Omega_J}$ act through the finite set $A_h$. By Lemma~\ref{id:lem:ren}(2) there are renamings $\tau_k$ with $\tau_k^2=1$, $\tau_k(M_k)\cap(M_k\cup J\cup A_h)=\varnothing$, fixing the factors outside $M_k\cup\tau_k(M_k)$.

Then $\pi_k=\pi_{\tau_k}$ acts through $M_k\cup\tau_k(M_k)$, which is disjoint from $J$; so $\pi_k\cdot y=y$ and $\pi_k\cdot\Omega_J=\Omega_J$. Let $g\in\mathcal H^J_{\tau_k(M_k)}$ act through $B$, $B\cap\tau_k(M_k)=\varnothing$.

By Lemma~\ref{id:lem:ren}(1), $\pi_k^{-1}g\pi_k$ acts through $\tau_k(B)$, and $\tau_k(B)\cap M_k=\tau_k(B\cap\tau_k(M_k))=\varnothing$; moreover $(\pi_k^{-1}g\pi_k)\cdot\Omega_J=\Omega_J$. So $\pi_k^{-1}g\pi_k\in\mathcal H^J_{M_k}$ fixes $y_k$, and $g\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k$. Hence
\[
 \pi_k\cdot y_k\in\operatorname{Fix}\bigl(\mathcal H^J_{\tau_k(M_k)}\bigr)\subseteq\mathcal D_0,\qquad h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k ,
\]
the second as $h\in\mathcal H^J_{\tau_k(M_k)}$ ($A_h\cap\tau_k(M_k)=\varnothing$). As $\operatorname{dist}(y,\pi_k\cdot y_k)=\operatorname{dist}(\pi_k\cdot y,\pi_k\cdot y_k)=\operatorname{dist}(y,y_k)\to d$, Lemma~\ref{id:lem:proj}(1) gives $\pi_k\cdot y_k\to r$, so $h\cdot r=r$.

Thus
\[
 r\in\mathcal C_{\Omega_J}=\operatorname{Fix}(\mathcal H^J_\varnothing)\subseteq\operatorname{Fix}(\mathcal H^J_I)\subseteq\mathcal K,
\]
and Lemma~\ref{id:lem:proj}(3), for $\mathcal C_{\Omega_J}\subseteq\mathcal K$ and for $\operatorname{Fix}(\mathcal H^J_I)\subseteq\mathcal K$, gives $P_{\Omega_J}(y)=r=P_{\mathcal H^J_I}(y)$.
\end{proof}

\begin{lemma}[Fixed points of finite groups in convex sets]\label{s5:lem:hull}
Let $\mathcal A$ be a closed set of points with $(1-s)\cdot a\boxplus s\cdot b\in\mathcal A$ for $a,b\in\mathcal A$ and $0\le s\le1$, $\mathcal H\subseteq\mathcal G$ a finite subgroup and $y$ a point with $g\cdot y\in\mathcal A$ for all $g\in\mathcal H$. Then $P_{\mathcal H}(y)\in\mathcal A$.
\end{lemma}

\begin{proof}
Let
\[
 b=P_{\mathcal H}(y),\qquad d=\inf_{a\in\mathcal A}\operatorname{dist}(b,a).
\]
For $a,a'\in\mathcal A$, $\frac12\cdot a\boxplus\frac12\cdot a'\in\mathcal A$, and \eqref{ib:eq:seg} with $s=\frac12$ gives $\operatorname{dist}(a,a')^2\le2(\operatorname{dist}(b,a)^2-d^2)+2(\operatorname{dist}(b,a')^2-d^2)$; as in the proof of Lemma~\ref{id:lem:proj}(1), there is $a_0\in\mathcal A$ with $\operatorname{dist}(b,a_0)=d$.

For $a\in\mathcal A$ and $0<s\le1$, $(1-s)\cdot a_0\boxplus s\cdot a\in\mathcal A$, and \eqref{ib:eq:seg} gives $d^2\le(1-s)d^2+s\operatorname{dist}(b,a)^2-s(1-s)\operatorname{dist}(a_0,a)^2$; dividing by $s$ and letting $s\to0$,
\[
 \operatorname{dist}(a_0,a)^2\le\operatorname{dist}(b,a)^2-d^2\qquad(a\in\mathcal A).
\]
With $F$ as in Lemma~\ref{ib:lem:cat}(4) and $a=g\cdot y$ $(g\in\mathcal H)$, averaging gives $F(a_0)\le F(b)-d^2$, while Lemma~\ref{ib:lem:cat}(4) gives $F(a_0)\ge F(b)+d^2$. So $d=0$ and $b=a_0\in\mathcal A$.
\end{proof}

\begin{lemma}[Averaging off a set of factors]\label{s5:lem:avg}
Let $I,J$ be disjoint finite sets of factors, $x$ a centred point supported on $I$, $y\in\mathcal C_J$, and $u'$ a point with $g\cdot u'=u'$ for all $g\in\mathcal H^J_I$. Then
\[
 \langle x\boxplus y,u'\rangle\le\bigl\langle x\boxplus P_{\Omega_J}(y),u'\bigr\rangle .
\]
\end{lemma}

\begin{proof}
\emph{Translation by $x$.} Put $\varphi(w)=\langle x\boxplus w,u'\rangle$. Let $L$ be a finite set with $L\cap I=\varnothing$, $w_1,w_2\in\mathcal C_L$ and $0\le s\le1$. The points $(1-s)\cdot x$, $s\cdot x$ and $(1-s)\cdot x\boxplus s\cdot x=x$ (Lemma~\ref{rp:lem:inner}(2)) are centred (Lemma~\ref{ex:lem:basic}(3)) and supported on $I$, and $(1-s)\cdot w_1$, $s\cdot w_2$, $(1-s)\cdot w_1\boxplus s\cdot w_2$ lie in the closed cone $\mathcal C_L$; by (T8) of Lemma~\ref{ib:inp:fields} and Corollary~\ref{id:cor:orth}, all pairings between the two triples vanish. The third identity of Lemma~\ref{id:lem:rect} and Lemma~\ref{ex:lem:basic}(1) give
\[
 (1-s)\cdot(x\boxplus w_1)\boxplus s\cdot(x\boxplus w_2)=x\boxplus\bigl((1-s)\cdot w_1\boxplus s\cdot w_2\bigr),
\]
and by Lemma~\ref{rp:lem:inner}(1),(3),
\begin{equation}\label{s5:eq:conc}
 \varphi\bigl((1-s)\cdot w_1\boxplus s\cdot w_2\bigr)\ge(1-s)\varphi(w_1)+s\varphi(w_2).
\end{equation}
$\varphi$ is continuous: $w\mapsto x\boxplus w$ is $1$-Lipschitz (Lemma~\ref{rp:lem:inner}(5)), and $\langle a,u'\rangle=\frac12(\|a\|^2+\|u'\|^2-\operatorname{dist}(a,u')^2)$ (Lemma~\ref{rp:lem:metric}(5)).

\emph{Finite groups.} Choose finite sets $B_1\subseteq B_2\subseteq\dots$ with union $\N^2\smallsetminus I$, and put $\mathcal H_i=\mathcal G_{\Omega_J}\cap\mathcal G_{B_i}$ and $L_i=J\cup B_i$. Then $\mathcal H_i\subseteq\mathcal H^J_I$ is a finite subgroup (the paragraph after Lemma~\ref{ib:lem:cat}), $\mathcal H_i\subseteq\mathcal H_{i+1}$, and $\bigcup_i\mathcal H_i=\mathcal H^J_I$, since an element acting through a finite set $B$ with $B\cap I=\varnothing$ acts through every $B_i\supseteq B$ (Lemma~\ref{md:lem:G}(1)).

Let $\mathcal A_i=\{w\in\mathcal C_{L_i}:\varphi(w)\ge\varphi(y)\}$; it is closed, and by \eqref{s5:eq:conc} it contains $(1-s)\cdot a\boxplus s\cdot b$ for $a,b\in\mathcal A_i$, $0\le s\le1$. Let $g\in\mathcal H_i$. Then $g\cdot y\in\mathcal C_{L_i}$ by \eqref{s5:eq:comm}, $g\cdot x=x$ ($x$ is supported on $I$ and $B_i\cap I=\varnothing$) and $g\cdot u'=u'$; as $g$ is an isometry fixing $0$ and commuting with $\boxplus$, $\varphi(g\cdot y)=\langle g\cdot(x\boxplus y),g\cdot u'\rangle=\varphi(y)$.

So $g\cdot y\in\mathcal A_i$, and Lemma~\ref{s5:lem:hull} gives $\varphi(P_{\mathcal H_i}(y))\ge\varphi(y)$.

\emph{Limit.} By Lemma~\ref{ib:lem:cat}(3) and Lemma~\ref{s5:lem:restr}, $P_{\mathcal H_i}(y)\to P_{\mathcal H^J_I}(y)=P_{\Omega_J}(y)$; by continuity, $\varphi(P_{\Omega_J}(y))\ge\varphi(y)$.
\end{proof}

\begin{lemma}[Splitting after projection]\label{s4:inp:split}
Let $\theta\ge0$, $I,J$ disjoint finite sets of factors, $u\in\mathcal C_I$ and $v\in\mathcal C_J$ such that $u$ and $u_0=u\boxplus\theta\cdot\theta_I$ are centred and $u_0\in\mathcal C_{\Omega_I}$. Then
\[
 P_{\Omega_{I\cup J}}\bigl((u\boxplus v)\boxplus\theta\cdot\theta_{I\cup J}\bigr)=u_0\boxplus P_{\Omega_J}\bigl(v\boxplus\theta\cdot\theta_J\bigr).
\]
\end{lemma}

\begin{proof}
Put
\[
 K=I\cup J,\qquad y=v\boxplus\theta\cdot\theta_J,\qquad y_0=P_{\Omega_J}(y),\qquad c=u_0\boxplus y_0.
\]

\emph{Regrouping.} The points $u$, $\theta\cdot\theta_I$, $u_0$ are centred and supported on $I$, and $v$, $\theta\cdot\theta_J$, $y$ are supported on $J$ (Lemma~\ref{ex:lem:fpair}(1), Lemma~\ref{ex:lem:basic}(3)); by Corollary~\ref{id:cor:orth}, all pairings between the two triples vanish. The third identity of Lemma~\ref{id:lem:rect}, Lemma~\ref{ex:lem:basic}(1) and Lemma~\ref{ex:lem:fpair}(2) give
\[
 (u\boxplus v)\boxplus\theta\cdot\theta_K=(u\boxplus v)\boxplus\bigl(\theta\cdot\theta_I\boxplus\theta\cdot\theta_J\bigr)=u_0\boxplus y .
\]
\emph{Upper bound.} Let $p=P_{\Omega_K}(u_0\boxplus y)$. If $g\in\mathcal H^J_I$, then $g\cdot\Omega_I=\Omega_I$ ($g$ acts through a set disjoint from $I$) and $g\cdot\Omega_J=\Omega_J$; as $\Omega_K$ and $(\Omega_I,\Omega_J)$ are functions of each other, $g\in\mathcal G_{\Omega_K}$. So every $w\in\mathcal C_{\Omega_K}$ is fixed by $\mathcal H^J_I$, and Lemma~\ref{s5:lem:avg} (for $x=u_0$) and Lemma~\ref{id:lem:proj}(2) give
\[
 \|p\|^2=\langle u_0\boxplus y,p\rangle\le\langle c,p\rangle .
\]
\emph{Lower bound.} $y_0\in\mathcal C_{\Omega_J}$ is supported on $J$, so $\langle u_0,y\rangle=\langle u_0,y_0\rangle=0$ (Corollary~\ref{id:cor:orth}), and $\langle y,y_0\rangle=\|y_0\|^2$ (Lemma~\ref{id:lem:proj}(2)). As $u_0\in\mathcal C_{\Omega_I}\subseteq\mathcal C_{\Omega_K}$ and $y_0\in\mathcal C_{\Omega_J}\subseteq\mathcal C_{\Omega_K}$, $c\in\mathcal C_{\Omega_K}$. By Lemma~\ref{id:lem:proj}(2) and Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \langle p,c\rangle\ge\langle u_0\boxplus y,c\rangle\ge\langle u_0,c\rangle+\langle y,c\rangle\ge\|u_0\|^2+\langle u_0,y_0\rangle+\langle y,u_0\rangle+\langle y,y_0\rangle=\|u_0\|^2+\|y_0\|^2=\|c\|^2 .
\]
\emph{Conclusion.} By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(p,c)^2=\|p\|^2+\|c\|^2-2\langle p,c\rangle\le\langle c,p\rangle+\langle p,c\rangle-2\langle p,c\rangle=0$. By the regrouping, $p$ is the left side of the assertion.
\end{proof}

\emph{Splitting with an estimate.} We now prove Proposition~\ref{s6:inp:box}, following \cite[Lemma ``Splitting after projection'']{abcQ}. We need a translation identity (Lemma~\ref{s7:lem:trans}), the forgetting of factors outside the support for the cones $\mathcal C_L$ (Lemma~\ref{s7:lem:Cforget}), the analogue of Lemma~\ref{s5:lem:avg} for the projection $P_\ast$ (Lemma~\ref{s7:lem:avg0}), two projections onto $\mathcal C_I$ (Lemmas~\ref{s7:lem:add}, \ref{s7:lem:rel}), and the general estimate for disjoint sets of factors (Lemma~\ref{s7:lem:est}); Lemma~\ref{s4:inp:split} is the case of Lemma~\ref{s7:lem:est} in which the right side vanishes.

For a finite set $I$ of factors let $\mathcal H_I$ be the set of $g\in\mathcal G$ acting through a finite set disjoint from $I$; by Lemma~\ref{md:lem:G}(1),(2) it is a subgroup, and $\operatorname{Fix}(\mathcal H_I)=\mathcal C_I$ by the definition of supports (\S\ref{id:sss:supp}); so $P_{\mathcal C_I}=P_{\mathcal H_I}$ is $1$-Lipschitz (Lemma~\ref{ib:lem:cat}(1)), $\mathcal C_\varnothing=\mathcal C_\ast$ and $P_{\mathcal C_\varnothing}=P_\ast$.

For points $a,b$, Lemma~\ref{rp:lem:metric}(5) gives $\langle a,0\rangle=\frac12(\|a\|^2+0-\|a\|^2)=0$, so Lemma~\ref{sa:lem:cones}(1) with $c=0$ gives
\begin{equation}\label{s7:eq:CS}
 \langle a,b\rangle\le\|a\|\,\|b\| .
\end{equation}

\begin{lemma}[Translation]\label{s7:lem:trans}
For points $x,y$ of a filtered space over a field,
\[
 \langle x,x\boxplus y\rangle=\|x\|^2+\langle x,y\rangle,\qquad \operatorname{dist}(x,x\boxplus y)=\|y\| .
\]
\end{lemma}

\begin{proof}
Let $m=m(x,y)$, so $x\boxplus y=2\cdot m$ (Definition~\ref{rp:def:boxplus}) and $\delta=\operatorname{dist}(x,y)$. By \eqref{rp:eq:CN} for $z=x$ and $z=y$, $\operatorname{dist}(x,m)^2\le\frac14\delta^2$ and $\operatorname{dist}(y,m)^2\le\frac14\delta^2$; as $\delta\le\operatorname{dist}(x,m)+\operatorname{dist}(m,y)$, $\operatorname{dist}(x,m)=\frac12\delta$. By Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{rp:lem:metric}(5),
\[
 \begin{aligned}
 \langle x,x\boxplus y\rangle&=2\langle x,m\rangle=\|x\|^2+\|m\|^2-\tfrac14\delta^2\\
 &=\|x\|^2+\tfrac14\bigl(\|x\|^2+\|y\|^2+2\langle x,y\rangle\bigr)-\tfrac14\bigl(\|x\|^2+\|y\|^2-2\langle x,y\rangle\bigr)=\|x\|^2+\langle x,y\rangle ,
 \end{aligned}
\]
using $\|m\|^2=\frac14\|x\boxplus y\|^2$. Hence
\[
 \operatorname{dist}(x,x\boxplus y)^2=\|x\|^2+\|x\boxplus y\|^2-2\langle x,x\boxplus y\rangle=\|x\|^2+\bigl(\|x\|^2+\|y\|^2+2\langle x,y\rangle\bigr)-2\|x\|^2-2\langle x,y\rangle=\|y\|^2 .\qedhere
\]
\end{proof}

\begin{lemma}[Forgetting factors outside the support]\label{s7:lem:Cforget}
Let $L,M$ be disjoint finite sets of factors, $v\in\mathcal C_{L\cup M}$, and $L'\supseteq L$ a finite set with $L'\cap M=\varnothing$. Then $P_{\mathcal C_{L'}}(v)=P_{\mathcal C_L}(v)$. In particular ($L=\varnothing$), $P_{\mathcal C_{L'}}(v)=P_\ast(v)$ for $v\in\mathcal C_M$ and $L'\cap M=\varnothing$.
\end{lemma}

\begin{proof}
Let $\mathcal D_0=\bigcup_N\mathcal C_{L\cup N}$ over the finite sets $N$ with $N\cap M=\varnothing$. As $\mathcal C_{L\cup N}\cup\mathcal C_{L\cup N'}\subseteq\mathcal C_{L\cup N\cup N'}$ (Lemma~\ref{id:lem:ren}(3)), its closure $\mathcal K$ is a closed cone (as in the proof of Proposition~\ref{id:prop:sign}).

Let $r=P_{\mathcal K}(v)$, $d=\operatorname{dist}(v,\mathcal K)$, and $y_k\in\mathcal C_{L\cup N_k}$, $N_k\cap M=\varnothing$, with $\operatorname{dist}(v,y_k)\to d$; put $N'_k=N_k\smallsetminus L$.

Let $h\in\mathcal G$ act through a finite set $A$ with $A\cap L=\varnothing$. By Lemma~\ref{id:lem:ren}(2) there are renamings $\tau_k$ with $\tau_k^2=1$, $\tau_k(N'_k)\cap(N'_k\cup L\cup M\cup A)=\varnothing$, fixing the factors outside $N'_k\cup\tau_k(N'_k)$. Then $\pi_k=\pi_{\tau_k}$ acts through $N'_k\cup\tau_k(N'_k)$, which is disjoint from $L\cup M$; so $\pi_k\cdot v=v$, $\tau_k$ fixes $L$ pointwise, and by Lemma~\ref{id:lem:ren}(1)
\[
 \pi_k\cdot y_k\in\mathcal C_{\tau_k(L\cup N_k)}=\mathcal C_{L\cup\tau_k(N'_k)}\subseteq\mathcal D_0,\qquad h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k ,
\]
the second as $A\cap(L\cup\tau_k(N'_k))=\varnothing$. As $\operatorname{dist}(v,\pi_k\cdot y_k)=\operatorname{dist}(\pi_k\cdot v,\pi_k\cdot y_k)\to d$, Lemma~\ref{id:lem:proj}(1) gives $\pi_k\cdot y_k\to r$, so $h\cdot r=r$.

Hence $r\in\mathcal C_L\subseteq\mathcal C_{L'}\subseteq\mathcal K$ ($L'=L\cup(L'\smallsetminus L)$ with $(L'\smallsetminus L)\cap M=\varnothing$), and Lemma~\ref{id:lem:proj}(3) for $\mathcal C_L\subseteq\mathcal K$ and for $\mathcal C_{L'}\subseteq\mathcal K$ gives $P_{\mathcal C_L}(v)=r=P_{\mathcal C_{L'}}(v)$.
\end{proof}

\begin{lemma}[Averaging off a set of factors, invariant part]\label{s7:lem:avg0}
Let $I,J$ be disjoint finite sets of factors, $x$ a centred point supported on $I$, $y\in\mathcal C_J$ and $u'\in\mathcal C_I$. Then
\[
 \langle x\boxplus y,u'\rangle\le\bigl\langle x\boxplus P_\ast(y),u'\bigr\rangle .
\]
\end{lemma}

\begin{proof}
Put $\varphi(w)=\langle x\boxplus w,u'\rangle$. The step \emph{Translation by $x$} of the proof of Lemma~\ref{s5:lem:avg} uses only that $x$ is centred and supported on $I$; so \eqref{s5:eq:conc} holds for $w_1,w_2\in\mathcal C_L$, $L\cap I=\varnothing$, $0\le s\le1$, and $\varphi$ is continuous. Choose finite sets $B_1\subseteq B_2\subseteq\dots$ with union $\N^2\smallsetminus I$, and put $\mathcal H_i=\mathcal G_{B_i}$ and $L_i=J\cup B_i$.

Then $\mathcal H_i\subseteq\mathcal H_I$ is a finite subgroup (the paragraph after Lemma~\ref{ib:lem:cat}), $\mathcal H_i\subseteq\mathcal H_{i+1}$, and $\bigcup_i\mathcal H_i=\mathcal H_I$ (Lemma~\ref{md:lem:G}(1)). Let $\mathcal A_i=\{w\in\mathcal C_{L_i}:\varphi(w)\ge\varphi(y)\}$; it is closed and, by \eqref{s5:eq:conc}, contains $(1-s)\cdot a\boxplus s\cdot b$ for $a,b\in\mathcal A_i$, $0\le s\le1$.

For $g\in\mathcal H_i$, $g\cdot y\in\mathcal C_{L_i}$ by \eqref{s5:eq:comm}, and $g\cdot x=x$, $g\cdot u'=u'$ ($x,u'$ are supported on $I$ and $B_i\cap I=\varnothing$); so $\varphi(g\cdot y)=\langle g\cdot(x\boxplus y),g\cdot u'\rangle=\varphi(y)$ and $g\cdot y\in\mathcal A_i$. Lemma~\ref{s5:lem:hull} gives $\varphi(P_{\mathcal H_i}(y))\ge\varphi(y)$.

By Lemma~\ref{ib:lem:cat}(3), $P_{\mathcal H_i}(y)\to P_{\mathcal H_I}(y)=P_{\mathcal C_I}(y)$, and $P_{\mathcal C_I}(y)=P_\ast(y)$ by Lemma~\ref{s7:lem:Cforget} ($L=\varnothing$, $M=J$, $L'=I$). By continuity, $\varphi(P_\ast(y))\ge\varphi(y)$.
\end{proof}

\begin{lemma}[Projection of a sum onto $\mathcal C_I$]\label{s7:lem:add}
Let $I,J$ be disjoint finite sets of factors, $x$ a centred point supported on $I$ and $z\in\mathcal C_J$. Then $P_{\mathcal C_I}(x\boxplus z)=x\boxplus P_\ast(z)$.
\end{lemma}

\begin{proof}
Put $c=x\boxplus P_\ast(z)$ and $q=P_{\mathcal C_I}(x\boxplus z)$. As $P_\ast(z)$ is invariant, hence supported on $I$, and $\mathcal C_I$ is a closed cone stable under $\boxplus$, $c\in\mathcal C_I$. By Corollary~\ref{id:cor:orth} ($x$ centred on $I$; $z$ on $J$, $P_\ast(z)$ on $\varnothing$), $\langle x,z\rangle=\langle x,P_\ast(z)\rangle=0$; with Lemma~\ref{id:lem:proj}(2), $\langle z,P_\ast(z)\rangle=\|P_\ast(z)\|^2$, and Lemma~\ref{rp:lem:inner}(3),
\[
 \|c\|^2=\|x\|^2+\|P_\ast(z)\|^2,\qquad \langle x\boxplus z,c\rangle\ge\langle x,c\rangle+\langle z,c\rangle\ge\|x\|^2+\langle x,P_\ast(z)\rangle+\langle z,x\rangle+\langle z,P_\ast(z)\rangle=\|c\|^2 .
\]
By Lemma~\ref{id:lem:proj}(2) and Lemma~\ref{s7:lem:avg0} for $u'=q\in\mathcal C_I$, $\|q\|^2=\langle x\boxplus z,q\rangle\le\langle c,q\rangle$, and $\langle q,c\rangle\ge\langle x\boxplus z,c\rangle\ge\|c\|^2$. By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(q,c)^2=\|q\|^2+\|c\|^2-2\langle q,c\rangle\le0$.
\end{proof}

\begin{lemma}[Projection of a measurable point onto $\mathcal C_I$]\label{s7:lem:rel}
Let $I,J$ be disjoint finite sets of factors, $K=I\cup J$ and $w\in\mathcal C_{\Omega_K}$. Then $P_{\mathcal C_I}(w)=P_{\Omega_I}(w)$.
\end{lemma}

\begin{proof}
Let $r=P_{\mathcal C_I}(w)$ and $h\in\mathcal G_{\Omega_I}$, acting through the finite set $A$. By Lemma~\ref{id:lem:ren}(2) there is a renaming $\tau$ with $\tau^2=1$, $\tau(J)\cap(J\cup I\cup A)=\varnothing$, fixing the factors outside $J\cup\tau(J)$; $\pi=\pi_\tau$ acts through $J\cup\tau(J)$, which is disjoint from $I$, and $\tau$ fixes $I$ pointwise.

\emph{Moving $w$.} By Lemma~\ref{id:lem:ren}(1), $\pi\cdot\mathcal C_I=\mathcal C_I$; so $\pi\cdot r=r$ ($r$ is supported on $I$), $\pi\cdot P_{\mathcal C_I}(w)=P_{\mathcal C_I}(\pi\cdot w)$, and $r=P_{\mathcal C_I}(w')$ with $w'=\pi\cdot w$.

By \eqref{zc:eq:Peqv}, $w'\in\mathcal C_{\pi\cdot\Omega_K}$, and $(\pi\cdot\Omega_K)(\omega)=(\pi^{-1}\omega)|_K=((\omega_f)_{f\in I},(\omega_{\tau(f)})_{f\in J})$ is a bijective function of $\Omega_{I\cup\tau(J)}$; so $w'\in\mathcal C_{\Omega_{I\cup\tau(J)}}$, and $w'$ is supported on $I\cup\tau(J)$.

As $h\cdot\Omega_I=\Omega_I$ and $h\cdot\Omega_{\tau(J)}=\Omega_{\tau(J)}$ ($A\cap\tau(J)=\varnothing$), $h\in\mathcal G_{\Omega_{I\cup\tau(J)}}$ and $h\cdot w'=w'$.

\emph{Invariance.} Lemma~\ref{s7:lem:Cforget} for $(L,M,L')=(I,\tau(J),I\cup A)$ gives $r=P_{\mathcal C_{I\cup A}}(w')$. If $g\in\mathcal G$ acts through a finite set disjoint from $I\cup A$, then $gh=hg$ (before Lemma~\ref{s5:lem:restr}); so $h$ and $h^{-1}$ map $\mathcal C_{I\cup A}$ into itself, and
\[
 h\cdot r=P_{\mathcal C_{I\cup A}}(h\cdot w')=P_{\mathcal C_{I\cup A}}(w')=r .
\]
Thus $r\in\mathcal C_{\Omega_I}\subseteq\mathcal C_I$, and Lemma~\ref{id:lem:proj}(3) gives $P_{\Omega_I}(w)=r$.
\end{proof}

\subsection{Disjoint factors and projection estimates}\label{nf:heading191}
We first separate the disjoint sets of factors and then estimate their projections. We use the notation of \S\ref{sc:sss:succ}.

\begin{lemma}[Splitting estimate for disjoint sets of factors]\label{s7:lem:est}
Let $\theta\ge0$, $I,J$ disjoint finite sets of factors, $K=I\cup J$, $u\in\mathcal C_I$ and $v\in\mathcal C_J$, and put
\[
 x=u\boxplus\theta\cdot\theta_I,\qquad y=v\boxplus\theta\cdot\theta_J,\qquad u_0=P_{\Omega_I}(x),\qquad v_0=P_{\Omega_J}(y).
\]
If $u$ and $u_0$ are centred, then
\[
 \operatorname{dist}\Bigl(P_{\Omega_K}\bigl((u\boxplus v)\boxplus\theta\cdot\theta_K\bigr),\ u_0\boxplus v_0\Bigr)^2\le2\operatorname{dist}(x,u_0)\,\|P_\ast(v_0)\| .
\]
\end{lemma}

\begin{proof}
Put
\[
 \begin{gathered}
 p=P_{\Omega_K}(x\boxplus y),\qquad p'=P_{\Omega_K}(x\boxplus v_0),\qquad c=u_0\boxplus v_0,\\
 \alpha=\operatorname{dist}(x,u_0),\qquad \pi=\|P_\ast(v_0)\|.
 \end{gathered}
\]

\emph{Regrouping.} For an invariant point $z$, \eqref{s2:eq:split} for $L=I$ (proof of Lemma~\ref{s2:lem:indep}; $z$ is supported on $I$) gives $\langle z,x\rangle=\langle z,u\rangle+\theta\langle z,\theta_I\rangle\le0$, as $u$ and $\theta_I$ are centred (Lemma~\ref{ex:lem:fpair}(1)); so $x$ is centred. The points $x$, $u_0$, $y$, $v_0$ are supported on $I$, $I$, $J$, $J$ respectively.

The step \emph{Regrouping} of the proof of Lemma~\ref{s4:inp:split} (which uses only that $u$, $\theta\cdot\theta_I$ and $u\boxplus\theta\cdot\theta_I$ are centred and supported on $I$) gives $(u\boxplus v)\boxplus\theta\cdot\theta_K=x\boxplus y$, so $p$ is the left side point.

\emph{(i) Upper bound.} As in the step \emph{Upper bound} of the proof of Lemma~\ref{s4:inp:split}, every point of $\mathcal C_{\Omega_K}$ is fixed by $\mathcal H^J_I$. Lemma~\ref{s5:lem:avg} (for $x$, $y$ and $u'=p$), Lemma~\ref{id:lem:proj}(2) (twice, $p\in\mathcal C_{\Omega_K}$) and \eqref{s7:eq:CS} give
\[
 \|p\|^2=\langle x\boxplus y,p\rangle\le\langle x\boxplus v_0,p\rangle\le\langle p',p\rangle\le\|p'\|\,\|p\|,\qquad\text{so}\qquad\|p\|\le\|p'\| .
\]

\emph{(ii) The projection of $x\boxplus v_0$.} Let $w\in\mathcal C_{\Omega_K}$. By Lemma~\ref{s7:lem:add} (for $x$ and $z=v_0\in\mathcal C_J$), Lemma~\ref{s7:lem:rel}, the $1$-Lipschitz property of $P_{\mathcal C_I}$, the minimality of $u_0$ in $\mathcal C_{\Omega_I}$ and Lemma~\ref{s7:lem:trans},
\[
 \operatorname{dist}(x\boxplus v_0,w)\ge\operatorname{dist}\bigl(x\boxplus P_\ast(v_0),P_{\Omega_I}(w)\bigr)\ge\operatorname{dist}\bigl(x,P_{\Omega_I}(w)\bigr)-\operatorname{dist}\bigl(x,x\boxplus P_\ast(v_0)\bigr)\ge\alpha-\pi .
\]
For $w=p'$: if $\alpha\ge\pi$, then $\operatorname{dist}(x\boxplus v_0,p')^2\ge(\alpha-\pi)^2\ge\alpha^2-2\alpha\pi$; if $\alpha<\pi$, then $\alpha^2-2\alpha\pi<0$. By Corollary~\ref{id:cor:orth}, $\langle x,v_0\rangle=0$, so $\|x\boxplus v_0\|^2=\|x\|^2+\|v_0\|^2$ (Lemma~\ref{rp:lem:inner}(3)); with Lemma~\ref{sa:lem:cones}(3) for $\mathcal C_{\Omega_K}$ and for $\mathcal C_{\Omega_I}$ ($\|x\|^2-\alpha^2=\|u_0\|^2$),
\[
 \|p'\|^2=\|x\boxplus v_0\|^2-\operatorname{dist}(x\boxplus v_0,p')^2\le\|x\|^2+\|v_0\|^2-\alpha^2+2\alpha\pi=\|u_0\|^2+\|v_0\|^2+2\alpha\pi .
\]

\emph{(iii) Lower bound.} As $u_0\in\mathcal C_{\Omega_I}\subseteq\mathcal C_{\Omega_K}$ and $v_0\in\mathcal C_{\Omega_J}\subseteq\mathcal C_{\Omega_K}$, $c\in\mathcal C_{\Omega_K}$. By Corollary~\ref{id:cor:orth} ($u_0$ and $x$ centred on $I$; $y$, $v_0$ on $J$), $\langle u_0,v_0\rangle=\langle u_0,y\rangle=\langle x,v_0\rangle=0$, so $\|c\|^2=\|u_0\|^2+\|v_0\|^2$; with Lemma~\ref{id:lem:proj}(2) ($\langle x,u_0\rangle=\|u_0\|^2$, $\langle y,v_0\rangle=\|v_0\|^2$, and $c\in\mathcal C_{\Omega_K}$) and Lemma~\ref{rp:lem:inner}(3) (three times),
\[
 \langle p,c\rangle\ge\langle x\boxplus y,c\rangle\ge\langle c,x\rangle+\langle c,y\rangle\ge\langle u_0,x\rangle+\langle v_0,x\rangle+\langle u_0,y\rangle+\langle v_0,y\rangle=\|u_0\|^2+\|v_0\|^2=\|c\|^2 .
\]

\emph{Conclusion.} By Lemma~\ref{rp:lem:metric}(5), (i), (ii) and (iii),
\[
 \operatorname{dist}(p,c)^2=\|p\|^2+\|c\|^2-2\langle p,c\rangle\le\bigl(\|c\|^2+2\alpha\pi\bigr)+\|c\|^2-2\|c\|^2=2\alpha\pi .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{s6:inp:box}]
Let $T$ take values in the finite set $\Gamma$ (uniformly), and let $Z$ depend on the finite set $J$.

\emph{The case $|\Gamma|=1$.} Then $T$ is constant, $\mathcal G_T=\mathcal G$, $u$ is invariant and centred, so $\|u\|^2=\langle u,u\rangle\le0$ and $u=0$. As $\Omega_\varnothing$ is constant, $\|\eta_\varnothing\|^2=\|\mathfrak p(\Omega_\varnothing)\|^2=H(\Omega_\varnothing)=0$ (Lemma~\ref{ex:lem:entropy}(1)), so $\eta_\varnothing=0$, and Lemma~\ref{ex:lem:fpair}(1) with Lemma~\ref{rp:lem:inner}(2) gives $\theta_\varnothing=\eta_\varnothing\boxplus\theta_\varnothing=0$; $0$ is supported on $\varnothing$, and Lemma~\ref{s2:lem:indep} with $K=\varnothing$ ($\mathcal G_{\Omega_\varnothing}=\mathcal G$) gives $L_\theta(0)=P_\ast(0)=0$.

Hence $L_\theta(u\boxplus w)=L_\theta(w)=L_\theta(u)\boxplus L_\theta(w)$ (Lemma~\ref{rp:lem:inner}(2)), and both sides of the assertion vanish.

\emph{Transport.} Let $|\Gamma|\ge2$. Choose a factor $f=(|\Gamma|-2,b)\notin J$ and a bijection $\beta:\Omega_f\to\Gamma$, and put $I=\{f\}$ and $T'=\beta(\omega_f)$; then $T'$ is uniform, depends on $I$, is independent of $Z$, and $T'$, $\Omega_I$ are functions of each other. The pairs $(Z,T)$ and $(Z,T')$ have the same joint law, and (H2) of Lemma~\ref{md:lem:hom} gives $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$, $\gamma\cdot T=T'$.

Then $\gamma\cdot w=w$, $u'=\gamma\cdot u\in\mathcal C_{T'}=\mathcal C_{\Omega_I}$ (\eqref{zc:eq:Peqv}), $\|u'\|=\|u\|$, $H(T')=H(T)$, $u'$ is centred (Lemma~\ref{id:lem:ren}(3)), and by Lemma~\ref{s2:lem:eqv}(1) $L_\theta(u')=\gamma\cdot L_\theta(u)$ is centred, $\gamma\cdot L_\theta(w)=L_\theta(w)$ and $\gamma\cdot L_\theta(u\boxplus w)=L_\theta(u'\boxplus w)$.

As $\gamma$ is an isometry commuting with $\boxplus$, the left side of the assertion is unchanged when $u$ is replaced by $u'$, and so is the right side. So we may assume $T=T'$, $u\in\mathcal C_{\Omega_I}$.

\emph{Application of Lemma~\ref{s7:lem:est}.} $u$ is supported on $I$, $w\in\mathcal C_Z\subseteq\mathcal C_{\Omega_J}$ is supported on $J$, $u\boxplus w$ on $K=I\cup J$, and $I\cap J=\varnothing$. By Lemma~\ref{s2:lem:indep},
\[
 L_\theta(u)=P_{\Omega_I}(u\boxplus\theta\cdot\theta_I),\qquad L_\theta(w)=P_{\Omega_J}(w\boxplus\theta\cdot\theta_J),\qquad L_\theta(u\boxplus w)=P_{\Omega_K}\bigl((u\boxplus w)\boxplus\theta\cdot\theta_K\bigr).
\]
Lemma~\ref{s7:lem:est} for $(u,v)=(u,w)$ gives
\[
 \operatorname{dist}\bigl(L_\theta(u\boxplus w),L_\theta(u)\boxplus L_\theta(w)\bigr)^2\le2\operatorname{dist}\bigl(x,L_\theta(u)\bigr)\,\bigl\|P_\ast\bigl(L_\theta(w)\bigr)\bigr\|,\qquad x=u\boxplus\theta\cdot\theta_I .
\]
As $u\in\mathcal C_{\Omega_I}$ and $L_\theta(u)$ is the nearest point of $\mathcal C_{\Omega_I}$ to $x$, Lemma~\ref{s7:lem:trans} and Lemma~\ref{rp:lem:inner}(1) give $\operatorname{dist}(x,L_\theta(u))\le\operatorname{dist}(u,u\boxplus\theta\cdot\theta_I)=\theta\|\theta_I\|$.

By Lemma~\ref{ex:lem:fpair}(1) and Lemma~\ref{s7:lem:trans},
\[
 \|\theta_I\|=\operatorname{dist}(\eta_I,\eta_I\boxplus\theta_I)=\operatorname{dist}(\eta_I,0)=\|\eta_I\|,
\]
and $\|\eta_I\|^2=\|\mathfrak p(\Omega_I)\|^2=H(\Omega_I)=H(T)$ (Lemma~\ref{ex:lem:entropy}(1); $T$ and $\Omega_I$ are functions of each other). Hence
\[
 \operatorname{dist}(x,L_\theta(u))\le\theta\sqrt{H(T)}\le\|u\|+\theta\sqrt{H(T)}.
\]
\end{proof}


\begin{lemma}[A partition point after a factor point]\label{s4:lem:Lshift}
Let $0\le\theta\le\varrho$, $Z$ a variable depending on a finite set, $T$ a uniform variable with values in a finite abelian group $\Gamma$ with $|\Gamma|\ge2$, depending on a finite set and independent of $Z$, and $w\in\mathcal C_Z$. Then
\[
 L_\theta\bigl(\varrho\cdot\mathfrak p(T)\boxplus w\bigr)=(\varrho-\theta)\cdot\mathfrak p(T)\boxplus L_\theta(w).
\]
\end{lemma}

\begin{proof}
\emph{Transport.} Let $Z$ depend on the finite set $I$. Choose a factor $f=(|\Gamma|-2,b)\notin I$, a bijection $\beta:\Omega_f\to\Gamma$, and put $T'=\beta(\omega_f)$; then $T'$ is uniform, depends on $\{f\}$, is independent of $Z$, and $\pi_{T'}=\pi_{\{f\}}$, so $\mathfrak p(T')=\eta_{\{f\}}$. The pairs $(Z,T)$ and $(Z,T')$ have the same joint law, and (H2) of Lemma~\ref{md:lem:hom} gives $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$, $\gamma\cdot T=T'$.

Then $\gamma\cdot w=w$, $\gamma\cdot\mathfrak p(T)=\mathfrak p(T')$ (Lemma~\ref{ex:lem:basic}(2)), $\gamma$ commutes with $\boxplus$ and $\vartheta\cdot$, and $\gamma\cdot L_\theta(u)=L_\theta(\gamma\cdot u)$ (Lemma~\ref{s2:lem:eqv}(1)). Applying $\gamma$ to both sides, it suffices to treat $T=T'$. Put
\[
 \eta=\eta_{\{f\}},\qquad \vartheta_f=\theta_{\{f\}},\qquad K=I\cup\{f\}.
\]

\emph{The factor pair.} By Lemma~\ref{ex:lem:fpair}(1), $\eta\boxplus\vartheta_f=0$ and $\eta,\vartheta_f$ are centred and supported on $\{f\}$; by Lemma~\ref{ex:inp:box} ((T8) of Lemma~\ref{ib:inp:fields}: the space is dense), $\eta$ is split by $(\eta,\vartheta_f)$.

If $\theta>0$, $(n,n')=(\theta\cdot\vartheta_f,\theta\cdot\eta)$ is opposite ($n\boxplus n'=\theta\cdot(\vartheta_f\boxplus\eta)=0$, Lemma~\ref{ex:lem:basic}(1)), and by the criterion of Lemma~\ref{gm:lem:split}(2), which is homogeneous in $(n,n')$, every point split by $(\eta,\vartheta_f)$ is split by $(n,n')$; Lemma~\ref{gm:lem:assoc} for $(n,n')$ and $(u,P)=((\varrho-\theta)\cdot\eta,\theta\cdot\eta)$ and Lemma~\ref{rp:lem:inner}(2) give
\begin{equation}\label{s4:eq:level}
 \varrho\cdot\eta\boxplus\theta\cdot\vartheta_f=\bigl((\varrho-\theta)\cdot\eta\boxplus\theta\cdot\eta\bigr)\boxplus n=(\varrho-\theta)\cdot\eta\boxplus(n'\boxplus n)=(\varrho-\theta)\cdot\eta ;
\end{equation}
for $\theta=0$, \eqref{s4:eq:level} is $\varrho\cdot\eta\boxplus0=\varrho\cdot\eta$.

\emph{Splitting.} Put $u=\varrho\cdot\eta$, centred and supported on $\{f\}$ (Lemma~\ref{ex:lem:basic}(3)). As $\eta=\mathfrak p(\Omega_{\{f\}})$ is measurable with respect to $\Omega_{\{f\}}$ (Lemma~\ref{ex:lem:basic}(2)), \eqref{s4:eq:level} gives $u\boxplus\theta\cdot\vartheta_f=(\varrho-\theta)\cdot\eta\in\mathcal C_{\Omega_{\{f\}}}$, and $(\varrho-\theta)\cdot\eta$ is centred (Lemma~\ref{ex:lem:basic}(3)). The point $w\in\mathcal C_Z$ is supported on $I$. Lemma~\ref{s4:inp:split} for $(\{f\},I,u,w)$ gives
\[
 P_{\Omega_K}\bigl((u\boxplus w)\boxplus\theta\cdot\theta_K\bigr)=(\varrho-\theta)\cdot\eta\boxplus P_{\Omega_I}\bigl(w\boxplus\theta\cdot\theta_I\bigr).
\]
The points $u\in\mathcal C_{\Omega_{\{f\}}}$ and $w\in\mathcal C_Z\subseteq\mathcal C_{\Omega_I}$ lie in the closed cone $\mathcal C_{\Omega_K}$, so $u\boxplus w$ has a finite support and is supported on $K$, and $w$ is supported on $I$. By Lemma~\ref{s2:lem:indep}, the left side is $L_\theta(u\boxplus w)$ and $P_{\Omega_I}(w\boxplus\theta\cdot\theta_I)=L_\theta(w)$.
\end{proof}

\begin{lemma}[Interpolation of an independent partition point]\label{s4:lem:ptint}
Let $k\ge1$, $c_1,\dots,c_k\in\Z$ pairwise distinct modulo $p$, $N=\{\bar c_1,\dots,\bar c_k\}$, $s\in\Z$ with $\bar s\notin N$, $Z$ a variable depending on a finite set, $T$ a uniform variable with values in a finite abelian group $\Gamma$ with $|\Gamma|\ge2$, depending on a finite set and independent of $Z$, $y_1,\dots,y_k\in\mathcal C_Z$ and $\alpha\ge0$. Then, with $y_a$ and $\alpha\cdot\mathfrak p(T)\boxplus y_a$ at the node $\bar c_a$,
\[
 \mathcal I\bigl(N,(\alpha\cdot\mathfrak p(T)\boxplus y_a)_a;\bar s\bigr)=(k\alpha)\cdot\mathfrak p(T)\boxplus\mathcal I\bigl(N,(y_a)_a;\bar s\bigr).
\]
\end{lemma}

\begin{proof}
Let $T'$, $f$, $\gamma$, $\eta=\eta_{\{f\}}$ and $\vartheta_f=\theta_{\{f\}}$ be as in the step \emph{Transport} of the proof of Lemma~\ref{s4:lem:Lshift}. As $\gamma\in\mathcal G_Z$, $\gamma\cdot y_a=y_a$, and by Lemma~\ref{zs:lem:Imor} and the commutation of $\gamma$ with $\boxplus$ and $\vartheta\cdot$, applying $\gamma$ to both sides reduces the assertion to $T=T'$, $\mathfrak p(T)=\eta$.

For $\alpha=0$ both sides are $\mathcal I(N,(y_a)_a;\bar s)$ (Lemma~\ref{rp:lem:inner}(2)); let $\alpha>0$. The points $y_a$ are supported on the finite set $I$ on which $Z$ depends, and $f\notin I$; by Lemma~\ref{ex:lem:fpair}(1),(3) and density, $(\eta,\vartheta_f)$ is opposite and splits every $y_a$.

Put $(n,n')=(\alpha\cdot\eta,\alpha\cdot\vartheta_f)$; it is opposite ($n\boxplus n'=\alpha\cdot(\eta\boxplus\vartheta_f)=0$) and splits every $y_a$ (Lemma~\ref{gm:lem:split}(2), homogeneity). Lemma~\ref{pl:lem:transl} for $N$, the pair $(n,n')$, $z_{\bar c_a}=y_a$ and $q_{\bar c_a}=1$, with Lemma~\ref{rp:lem:inner}(2), gives
\[
 \mathcal I\bigl(N,(\alpha\cdot\eta\boxplus y_a)_a;\bar s\bigr)=\mathcal I\bigl(N,(y_a\boxplus1\cdot n)_a;\bar s\bigr)=\mathcal I\bigl(N,(y_a)_a;\bar s\bigr)\boxplus k\cdot n=(k\alpha)\cdot\eta\boxplus\mathcal I\bigl(N,(y_a)_a;\bar s\bigr),
\]
as $k\cdot(\alpha\cdot\eta)=(k\alpha)\cdot\eta$ (proof of Lemma~\ref{ex:lem:basic}(1)).
\end{proof}

\emph{Adding a digit.} For $i\in\N$ and $E\in\mathfrak E^{(i+1)}_P$ write $\delta_0(E)=E\bmod p$ and $E^\flat=\lfloor\tilde E/p\rfloor\bmod p^i$, with the representative $\tilde E\in\{0,\dots,p^{i+1}-1\}$; $E$ is a bijective image of $(\delta_0(E),E^\flat)$, so $\delta_0(E)$, $E^\flat$ are uniform, independent, and $\mathcal C_E=\mathcal C_{(\delta_0(E),E^\flat)}$, $P_E=P_{(\delta_0(E),E^\flat)}$.

If $(A_1,A_2)$ is jointly uniform modulo $p^{i+1}$, then $\delta_0(A_1),\delta_0(A_2),A_1^\flat,A_2^\flat$ are jointly independent and uniform, and for $s\in\Z$, writing $\tilde A_a=d_a+ph_a$ $(0\le d_a<p)$,
\begin{equation}\label{s4:eq:carry}
 \delta_0(A_1+sA_2)=\delta_0(A_1)+s\,\delta_0(A_2),\qquad (A_1+sA_2)^\flat=A_1^\flat+sA_2^\flat+\kappa_s\bigl(\delta_0(A_1),\delta_0(A_2)\bigr),
\end{equation}
with $\kappa_s(\bar d_1,\bar d_2)=\lfloor(d_1+sd_2)/p\rfloor\bmod p^i$, as $\tilde A_1+s\tilde A_2=(d_1+sd_2)+p(h_1+sh_2)$ differs from the representative of $A_1+sA_2$ by a multiple of $p^{i+1}$. For $c\ge0$ and an assignment $x$ of length $i$ let $\mathcal E_cx$ be the assignment of length $i+1$
\[
 (\mathcal E_cx)(E)=c\cdot\mathfrak p\bigl(\delta_0(E)\bigr)\boxplus x(E^\flat);
\]
so $\mathcal E_1x=\mathcal Ex$ \eqref{iv:eq:ext}, $\mathcal E_c(c\cdot x)=c\cdot\mathcal Ex$ (Lemma~\ref{ex:lem:basic}(1)), and $(\mathcal Ex')^\uparrow=\mathcal E(x'^\uparrow)$ for an assignment $x'$ of length $i-1$, $i\ge1$, as $\delta_0(E^{[i]})=\delta_0(E)$ and $(E^{[i]})^\flat=(E^\flat)^{[i-1]}$ for $E\in\mathfrak E^{(i+1)}_P$. If $x\preceq y$, then $c\cdot x\preceq c\cdot y$ (Lemma~\ref{ex:lem:basic}(1)); if $x'$ is equivariant and centred, so is $x'^\uparrow$.

\begin{lemma}[Carries]\label{s4:lem:carry}
Let $i\in\N$, $c\ge0$, $x,x'$ equivariant centred assignments of length $i$ with $x\preceq c\cdot\mathfrak p$, $(A_1,A_2)$ jointly uniform modulo $p^{i+1}$, $s\in\Z$, and $D=(\delta_0(A_1),\delta_0(A_2))$. Then
\[
 (\mathcal E_cx)(A_1+sA_2)\boxplus(\mathcal E_cx')(A_2)=c\cdot\mathfrak p(D)\boxplus\bigl(x(A_1^\flat+sA_2^\flat)\boxplus x'(A_2^\flat)\bigr).
\]
\end{lemma}

\begin{proof}
Put $L=A_1+sA_2$, $L'=A_2$; $(L,L')$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), so $D'=(\delta_0(L),\delta_0(L'))$ is independent of $(L^\flat,L'^\flat)$, and $\delta_0(L)$, $\delta_0(L')$ are independent. The points $a=x(L^\flat)$, $b=x'(L'^\flat)$ are measurable with respect to $(L^\flat,L'^\flat)$, and $c\cdot\mathfrak p(\delta_0(L))$, $c\cdot\mathfrak p(\delta_0(L'))$ and $c\cdot\mathfrak p(D')=c\cdot\mathfrak p(\delta_0(L))\boxplus c\cdot\mathfrak p(\delta_0(L'))$ ((PC2), Lemma~\ref{ex:lem:basic}(1)) are centred and measurable with respect to $D'$. The third identity of (PC3) and \eqref{zc:eq:assoc} give
\[
 (\mathcal E_cx)(L)\boxplus(\mathcal E_cx')(L')=c\cdot\mathfrak p(D')\boxplus(a\boxplus b)=\bigl(c\cdot\mathfrak p(D')\boxplus a\bigr)\boxplus b .
\]
By \eqref{s4:eq:carry}, $D'$ and $D$ are functions of each other, so $\mathfrak p(D')=\mathfrak p(D)$, and $L^\flat=H+\kappa_s(D)$ with $H=A_1^\flat+sA_2^\flat$. $H$ is uniform and independent of $D$ (Lemma~\ref{ex:lem:prob}(2)), and Lemma~\ref{zc:lem:slot} for $(r,\varrho,A,U,f)=(x,c,H,D,\kappa_s)$ gives
\[
 c\cdot\mathfrak p(D)\boxplus x(H+\kappa_s(D))=c\cdot\mathfrak p(D)\boxplus x(H).
\]

Finally $D$ is independent of $(A_1^\flat,A_2^\flat)$, with respect to which $x(H)$ and $b=x'(A_2^\flat)$ are measurable, and \eqref{zc:eq:assoc} gives
\[
 (c\cdot\mathfrak p(D)\boxplus x(H))\boxplus b=c\cdot\mathfrak p(D)\boxplus(x(H)\boxplus b).
\]
\end{proof}

\begin{lemma}[Monotonicity of the extension]\label{s4:lem:mono}
Let $i\in\N$, $c\ge0$ and $x$ an equivariant centred assignment of length $i$ with $x\preceq c\cdot\mathfrak p$. Then $\mathcal E_cx$ is equivariant and centred, $\mathcal E_cx\preceq c\cdot\mathfrak p$, and $\mathcal E_cx\preceq\mathcal E_cx'$ for every equivariant centred $x'$ with $x\preceq x'$.
\end{lemma}

\begin{proof}
For $g\in\mathcal G$, $g\cdot\delta_0(E)=\delta_0(g\cdot E)$ and $g\cdot E^\flat=(g\cdot E)^\flat$ ($g\cdot V=V\circ g^{-1}$); with Lemma~\ref{ex:lem:basic}(2) and the equivariance of $x$, $g\cdot(\mathcal E_cx)(E)=(\mathcal E_cx)(g\cdot E)$. The points $c\cdot\mathfrak p(\delta_0(E))$ and $x(E^\flat)$ are centred and measurable with respect to the independent $\delta_0(E)$, $E^\flat$, so their sum is centred (after \eqref{zc:eq:assoc}).

Let $x'$ be equivariant and centred with $x\preceq x'$, and $(A_1,A_2)$ jointly uniform modulo $p^{i+1}$; $(A_1^\flat,A_2^\flat)$ is jointly uniform modulo $p^i$. Lemma~\ref{s4:lem:carry} for $s=1$ and $s=0$ gives
\[
\begin{aligned}
 (\mathcal E_cx)(A_1+A_2)\boxplus(\mathcal E_cx')(A_2)&=c\cdot\mathfrak p(D)\boxplus\bigl(x(A_1^\flat+A_2^\flat)\boxplus x'(A_2^\flat)\bigr)\\
 &=c\cdot\mathfrak p(D)\boxplus\bigl(x(A_1^\flat)\boxplus x'(A_2^\flat)\bigr)=(\mathcal E_cx)(A_1)\boxplus(\mathcal E_cx')(A_2).
\end{aligned}
\]
So $\mathcal E_cx\preceq\mathcal E_cx'$. For $x'=c\cdot\mathfrak p$ (equivariant and centred, Lemma~\ref{ex:lem:basic}(2),(3), (PC1)), $(\mathcal E_cx')(E)=c\cdot\mathfrak p(\delta_0(E))\boxplus c\cdot\mathfrak p(E^\flat)=c\cdot\mathfrak p((\delta_0(E),E^\flat))=c\cdot\mathfrak p(E)$ by (PC2); so $\mathcal E_cx\preceq c\cdot\mathfrak p$.
\end{proof}

\begin{lemma}[Domination of $\mathcal K_\vartheta$]\label{s4:lem:Kp}
Let $i\ge1$, $\vartheta\ge0$ and $y$ an equivariant assignment of length $i$. Then $\mathcal K_\vartheta y\preceq\vartheta\cdot\mathfrak p$.
\end{lemma}

\begin{proof}
Let $(E,D)$ be jointly uniform modulo $p^i$. By Lemma~\ref{ex:lem:prob}(1) there is a variable $E'\in\mathfrak E^{(i)}_P$ independent of $(E,D)$. Then $(E,E')$ and $(E+D,E')$ are jointly uniform, and by \eqref{sc:eq:Kchoice} (Step~1 of the proof of Proposition~\ref{sc:prop:upK}, which uses only the equivariance of $y$ and $\mathfrak p$), $(\mathcal K_\vartheta y)(F)=P_F(u_F)$ with $u_F=y(E')\boxplus\vartheta\cdot\mathfrak p(F+E')$ for $F\in\{E,E+D\}$.

The variables $D$, $F$, $E'$ are jointly independent, $\vartheta\cdot\mathfrak p(D)$ is centred and measurable with respect to $D$, and $u_F\in\mathcal C_{(F,E')}$; Corollary~\ref{zc:cor:fadd} for $(A,F,R)=(D,F,E')$ gives
\[
 P_{(F,D)}(\vartheta\cdot\mathfrak p(D)\boxplus u_F)=\vartheta\cdot\mathfrak p(D)\boxplus(\mathcal K_\vartheta y)(F).
\]
By \eqref{zc:eq:assoc} ($D$ is independent of $(F,E')$), commutativity and (PC2) ($D$ is independent of $F+E'$),
\[
 \vartheta\cdot\mathfrak p(D)\boxplus u_F=y(E')\boxplus\bigl(\vartheta\cdot\mathfrak p(D)\boxplus\vartheta\cdot\mathfrak p(F+E')\bigr)=y(E')\boxplus\vartheta\cdot\mathfrak p\bigl((D,F+E')\bigr).
\]
The pairs $(E+D,D)$, $(E,D)$ and $(D,E+D+E')$, $(D,E+E')$ are functions of each other; so
\[
 \begin{gathered}
 P_{(E+D,D)}=P_{(E,D)},\\
 \mathfrak p((D,E+D+E'))=\mathfrak p((D,E+E')),\\
 (\mathcal K_\vartheta y)(E+D)\boxplus\vartheta\cdot\mathfrak p(D)=(\mathcal K_\vartheta y)(E)\boxplus\vartheta\cdot\mathfrak p(D).
 \end{gathered}
\]
\end{proof}

\begin{lemma}[$\mathcal K_l$ and the extension]\label{s4:lem:Kext}
Let $i\ge1$, $l,R,\varrho\ge0$ with $l\le\varrho R$, and $q$ an equivariant centred assignment of length $i$. Then $\mathcal K_l(\varrho\cdot\mathcal E_Rq)=\mathcal E_l\bigl(\mathcal K_l(\varrho\cdot q)\bigr)$ on $\mathfrak E^{(i+1)}_P$.
\end{lemma}

\begin{proof}
Let $E\in\mathfrak E^{(i+1)}_P$ and $E'$ with $(E,E')$ jointly uniform modulo $p^{i+1}$; put $N=\delta_0(E)$, $N'=\delta_0(E')$, $L=E^\flat$, $L'=E'^\flat$ and $S=L+L'$. Then $N,N',L,L'$ are jointly independent and uniform, and so are $N,N',L',S$ (Lemma~\ref{ex:lem:prob}(2)).

By \eqref{s4:eq:carry}, $\delta_0(E+E')=N+N'$ and $(E+E')^\flat=S+\kappa_1(N,N')$; hence $(N',E+E')$ and $(N',N,S)$ are functions of each other, and $E+E'$ is independent of $E'$. $\varrho\cdot\mathcal E_Rq$ and $\varrho\cdot q$ are equivariant; by \eqref{sc:eq:Kchoice},
\[
 \mathcal K_l(\varrho\cdot\mathcal E_Rq)(E)=P_E(X),\quad X=(\varrho\cdot\mathcal E_Rq)(E')\boxplus F',\qquad \mathcal K_l(\varrho\cdot q)(L)=P_L\bigl(Q\boxplus l\cdot\mathfrak p(S)\bigr),
\]
with $F'=l\cdot\mathfrak p(E+E')$, $Q=\varrho\cdot q(L')$, as $(L,L')$ is jointly uniform modulo $p^i$. Put
\[
 a=\mathfrak p(N'),\qquad \sigma=\varrho R-l\ge0,\qquad V=\sigma\cdot a\boxplus Q.
\]
The points $\sigma\cdot a$, $l\cdot a$, $\varrho R\cdot a$ are centred and measurable with respect to $N'$, $Q$ is centred and measurable with respect to $L'$, $V$ is centred (after \eqref{zc:eq:assoc}), and $(\varrho\cdot\mathcal E_Rq)(E')=\varrho R\cdot a\boxplus Q$ (Lemma~\ref{ex:lem:basic}(1)).

(i) The third identity of (PC3) for $Z=N'$, $Z'=L'$ and $(x,x',y,y')=(l\cdot a,\sigma\cdot a,0,Q)$ gives $l\cdot a\boxplus V=\varrho R\cdot a\boxplus Q$ (Lemma~\ref{rp:lem:inner}(2)).

(ii) The third identity of (PC3) for $Z=E'$, $Z'=E+E'$ and $(x,x',y,y')=(V,l\cdot a,0,F')$ ($V$, $l\cdot a$ and $V\boxplus l\cdot a$ are centred and measurable with respect to $E'$) gives $X=(V\boxplus l\cdot a)\boxplus F'=V\boxplus(l\cdot a\boxplus F')$.

(iii) By (PC2) for the independent $N'$, $E+E'$, for $N$, $(N',S)$ and for $N'$, $S$, and Lemma~\ref{ex:lem:basic}(1),
\[
 l\cdot a\boxplus F'=l\cdot\mathfrak p\bigl((N',E+E')\bigr)=l\cdot\mathfrak p\bigl((N,N',S)\bigr)=l\cdot\mathfrak p(N)\boxplus\bigl(l\cdot a\boxplus l\cdot\mathfrak p(S)\bigr).
\]
(iv) $N$ is independent of $(N',L',S)$, with respect to which $V$ and $W=l\cdot a\boxplus l\cdot\mathfrak p(S)$ are measurable; by \eqref{zc:eq:assoc} and commutativity, $V\boxplus(l\cdot\mathfrak p(N)\boxplus W)=l\cdot\mathfrak p(N)\boxplus(W\boxplus V)$, and by the third identity of (PC3) for $Z=N'$, $Z'=(L',S)$ and $(x,x',y,y')=(\sigma\cdot a,l\cdot a,Q,l\cdot\mathfrak p(S))$, $V\boxplus W=\varrho R\cdot a\boxplus(Q\boxplus l\cdot\mathfrak p(S))$. Hence
\[
 X=l\cdot\mathfrak p(N)\boxplus\Bigl(\varrho R\cdot a\boxplus\bigl(Q\boxplus l\cdot\mathfrak p(S)\bigr)\Bigr).
\]
(v) The variables $N$, $L$, $(N',L')$ are jointly independent; $l\cdot\mathfrak p(N)$ is centred and measurable with respect to $N$, and $\varrho R\cdot a\boxplus(Q\boxplus l\cdot\mathfrak p(S))\in\mathcal C_{(L,(N',L'))}$. By $P_E=P_{(N,L)}$ and Corollary~\ref{zc:cor:fadd} for $(A,F,R)=(N,L,(N',L'))$,
\[
 P_E(X)=l\cdot\mathfrak p(N)\boxplus P_L\Bigl(\varrho R\cdot a\boxplus\bigl(Q\boxplus l\cdot\mathfrak p(S)\bigr)\Bigr)=l\cdot\mathfrak p(N)\boxplus P_L\bigl(Q\boxplus l\cdot\mathfrak p(S)\bigr),
\]
the second step by Lemma~\ref{ib:lem:indep} for $(Z_3,Z,Z_2,x,u)=((L,L'),L,N',\varrho R\cdot a,Q\boxplus l\cdot\mathfrak p(S))$. The right side is $l\cdot\mathfrak p(\delta_0(E))\boxplus\mathcal K_l(\varrho\cdot q)(E^\flat)=\mathcal E_l(\mathcal K_l(\varrho\cdot q))(E)$.
\end{proof}

\begin{lemma}[Extension of comparison triples]\label{s4:lem:ext}
Let $0\le j<n-1$, $l,\theta,R,t'\ge0$ with $\theta+R=3l$, and $(x,x',q)$ a comparison triple with parameters $(l,\theta,R,t')$, of lengths $j+1$, $j$, $j+1$. Then $(\mathcal Ex,\mathcal Ex',\mathcal E_Rq)$ is a comparison triple with parameters $(l,\theta,R,t')$, of lengths $j+2$, $j+1$, $j+2$.
\end{lemma}

\begin{proof}
(CT1), (CT2): Lemma~\ref{s4:lem:mono} for $(x,1)$, $(x',1)$ and $(q,R)$, by (CT1), (CT2) of $(x,x',q)$.

(CT3). Let $(A_1,A_2)$ be jointly uniform modulo $p^{j+2}$, $Z$ a variable depending on a finite set such that $(A_1,A_2)$ is independent of $Z$, and $c_v\in\mathcal C_Z$ $(v=0,1,2)$. Put $D=(\delta_0(A_1),\delta_0(A_2))$, uniform in $(\Z/p\Z)^2$, $A'_a=A_a^\flat$, and $V=((A'_1,A'_2),Z)$; $(A'_1,A'_2)$ is jointly uniform modulo $p^{j+1}$ and independent of $Z$, and $D$ is independent of $V$.

With the notation of (CT3) for the old triple at $(A'_1,A'_2)$, $X^\circ_v=l\cdot x(A'_1+\nu_vA'_2)\boxplus l\cdot x'^\uparrow(A'_2)$ and $U^\circ=q(A'_1+6A'_2)\boxplus R\cdot x'^\uparrow(A'_2)$.

\emph{The nodes.} By $(\mathcal Ex')^\uparrow=\mathcal E(x'^\uparrow)$ and $\mathcal E_l(l\cdot y)=l\cdot\mathcal Ey$, the point $X_v$ of (CT3) for the new triple is $(\mathcal E_l(l\cdot x))(A_1+\nu_vA_2)\boxplus(\mathcal E_l(l\cdot x'^\uparrow))(A_2)$. Lemma~\ref{s4:lem:carry} for $(c,x,x')=(l,l\cdot x,l\cdot x'^\uparrow)$ ($l\cdot x\preceq l\cdot\mathfrak p$ by (CT2)) gives $X_v=l\cdot\mathfrak p(D)\boxplus X^\circ_v$.

The points $y_v=X^\circ_v\boxplus c_v$ lie in $\mathcal C_V$ (equivariance), and by \eqref{zc:eq:assoc}, $X_v\boxplus c_v=l\cdot\mathfrak p(D)\boxplus y_v$. Lemma~\ref{s4:lem:ptint} ($k=3$, nodes $0,2,3$, $s=6$; $p\ge7$) and Lemma~\ref{s4:lem:Lshift} ($\theta\le3l$; $\mathcal I(\{\bar0,\bar2,\bar3\},y;\bar6)\in\mathcal C_V$ by Lemma~\ref{zs:lem:Imor}), both for the variable $V$ and $T=D$, give
\[
 \mathcal J_\theta\bigl((X_v\boxplus c_v)_v\bigr)=L_\theta\Bigl(3l\cdot\mathfrak p(D)\boxplus\mathcal I(\{\bar0,\bar2,\bar3\},y;\bar6)\Bigr)=R\cdot\mathfrak p(D)\boxplus\mathcal J_\theta(y).
\]
\emph{The target.} In the same way, Lemma~\ref{s4:lem:carry} for $(c,x,x',s)=(R,q,R\cdot x'^\uparrow,6)$ ($q\preceq R\cdot\mathfrak p$) gives $U=(\mathcal E_Rq)(A_1+6A_2)\boxplus(\mathcal E_R(R\cdot x'^\uparrow))(A_2)=R\cdot\mathfrak p(D)\boxplus U^\circ$, and, as $\mathcal J_\theta(c)\in\mathcal C_Z$ (Lemma~\ref{s2:lem:eqv}(2)), \eqref{zc:eq:assoc} gives $U\boxplus\mathcal J_\theta(c)=R\cdot\mathfrak p(D)\boxplus(U^\circ\boxplus\mathcal J_\theta(c))$.

\emph{Conclusion.} By the second identity of \eqref{zc:eq:assoc} and (CT3) of the old triple at $(A'_1,A'_2)$, $Z$, $c$,
\[
 \operatorname{dist}\Bigl(\mathcal J_\theta\bigl((X_v\boxplus c_v)_v\bigr),U\boxplus\mathcal J_\theta(c)\Bigr)^2=\operatorname{dist}\bigl(\mathcal J_\theta(y),U^\circ\boxplus\mathcal J_\theta(c)\bigr)^2\le20\,lt'\,\bigl\|P_\ast\bigl(\mathcal J_\theta(c)\bigr)\bigr\|.\qedhere
\]
\end{proof}

\begin{proposition}[Comparison triples of the second ladder]\label{s4:prop:high}
Let $\mathbf T$ be a two-width system for $l$ and $0\le k\le j<n$. There is an assignment $q_+$ of length $j+1$ such that $(H_{P,k,j+1},H_{P,k,j},q_+)$ is a comparison triple with parameters $(l,\theta_l,R_l,t)$, $\mathcal K_l(N_\eta\cdot q_+)$ is equivariant and centred, and $\mathcal K_l(N_\eta\cdot q_+)\preceq l\cdot H_{P,k+1,j+1}$.
\end{proposition}

\begin{proof}
Induction on $j-k$. For $k=j$ this is Proposition~\ref{sc:inp:high}. Let $k<j$, and let $q$ be the assignment for $(k,j-1)$; put $q_+=\mathcal E_{R_l}q$ and $K=\mathcal K_l(N_\eta\cdot q)$, equivariant and centred, with $K\preceq l\cdot H_{P,k+1,j}$. As $\theta_l+R_l=3l$ \eqref{sc:eq:thR}, $H_{P,k,i+1}=\mathcal EH_{P,k,i}$ and $j<n$, Lemma~\ref{s4:lem:ext} shows that $(H_{P,k,j+1},H_{P,k,j},q_+)$ is a comparison triple with parameters $(l,\theta_l,R_l,t)$.

As $N_\eta\ge1$ (Lemma~\ref{sa:lem:num}) and $R_l\ge l$, Lemma~\ref{s4:lem:Kext} with $\varrho=N_\eta$ ($q$ is equivariant and centred by (CT1)) gives $\mathcal K_l(N_\eta\cdot q_+)=\mathcal E_lK$. By Lemma~\ref{s4:lem:Kp}, $K\preceq l\cdot\mathfrak p$.

The assignment $H_{P,k+1,j}=\mathcal E^{j-k-1}G^1_{P,k+1}$ is equivariant and centred with $H_{P,k+1,j}\preceq\mathfrak p$, by (L1), Lemma~\ref{sa:lem:ladder}(2) and Lemma~\ref{s4:lem:mono} with $c=1$, applied $j-k-1$ times; so $l\cdot H_{P,k+1,j}$ is equivariant and centred.

Lemma~\ref{s4:lem:mono} for $(c,x,x')=(l,K,l\cdot H_{P,k+1,j})$ shows that $\mathcal E_lK$ is equivariant and centred and
\[
 \mathcal K_l(N_\eta\cdot q_+)=\mathcal E_lK\preceq\mathcal E_l\bigl(l\cdot H_{P,k+1,j}\bigr)=l\cdot\mathcal EH_{P,k+1,j}=l\cdot H_{P,k+1,j+1}.\qedhere
\]
\end{proof}


\begin{proposition}[Consequences of a source estimate]\label{sc:prop:source}
Let $0\le j\le n$, $Q\ge1$, $m\ge p^n$, $X$ a uniform variable modulo $Q$ depending on a finite set, $a\in\mathcal C_X$ such that $(X,X,a)$ is a source datum at $(P,j,Q,m)$, $y$ an equivariant assignment of length $j$ and $e\ge0$ with $\operatorname{dist}(a,y(E^{[j]}))\le e$ for every $E\in\mathfrak E_P$ with $\Pr(E\ne[X]\bmod p^n)\le\frac12J^{-4}$. Then, for $\varrho\ge0$:
\begin{enumerate}
\item $(X,X,\varrho\cdot a)$ satisfies the translation estimate with error $2\varrho e$;
\item if $c\in\R$ and $r$ is an equivariant assignment of length $j$ with $r\preceq l\cdot\mathfrak p$ and $r\preceq_c\varrho\cdot y$, then $(X,X,\varrho\cdot a)$ satisfies the shear estimate for $r$ with error $c+2\varrho e+1$;
\item if $b\in\R$ and $q$ is an assignment of length $j$ with $y\preceq_bq$, then $(X,X,\varrho\cdot a)$ satisfies the upper shear estimate for $\varrho\cdot q$ with error $\varrho(b+2e)$ and bound $m$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $m_0=p^n$; then $m_0J^5\le mJ^5\le Q$ (Definition~\ref{zc:def:source}(1)), and $J\ge16$.

\emph{Step 0: reductions of $[X]$.} Let $T$ be a variable independent of $X$ (possibly constant). Let $U'$ be a coordinate of $\Omega$, uniform on $\{0,\dots,M_0-1\}$, on a factor outside the finite sets on which $X$ and $T$ depend, with $M_0$ as in Lemma~\ref{lem:tv}(3) for the law $\mu$ of $[X]\bmod m_0$ and the uniform law $\nu$ on $\Z/m_0\Z$.

By Lemma~\ref{lem:tv}(1), $\|\mu-\nu\|\le m_0/(4Q)\le J^{-5}$, and Lemma~\ref{lem:tv}(3) gives $E_0=\phi([X]\bmod m_0,U')\in\mathfrak E_P$ with $\Pr(E_0\ne[X]\bmod m_0)\le J^{-5}\le\frac12J^{-4}$. As $U'$ is independent of $(X,T)$ and $X$ of $T$, $(X,U')$ and hence $E_0$ are independent of $T$. By hypothesis, $\operatorname{dist}(a,y(E_0^{[j]}))\le e$.

\emph{Step 1: the shear $g$.} Let $T$ and $S$ be as in Definition~\ref{zc:def:source}(3) or Definition~\ref{sc:def:ushear} (with $|S(T)|\le m$), and $E_0$ as in Step~0. By Lemma~\ref{ex:lem:prob}(2), $X+S(T)$ (modulo $Q$) is uniform and independent of $T$, so $(X+S(T),T)$ and $(X,T)$ have the same joint law; by (H2) of Lemma~\ref{md:lem:hom} there is $g\in\mathcal G$ with $g\cdot X=X+S(T)$ and $g\cdot T=T$.

In particular $\Pr(g\cdot X\ne X+S(T))=0\le J^{-3}$. Put $E_1=g\cdot E_0-S(T)\bmod m_0$. As $g\cdot(E_0,T)=(g\cdot E_0,T)$ and $g$ preserves the measure, $g\cdot E_0$ is uniform, independent of $T$, and depends on a finite set ($g$ acts through a finite set, Definition~\ref{md:def:G}); so $E_1\in\mathfrak E_P$ and $E_1$ is independent of $T$ (Lemma~\ref{ex:lem:prob}(2)).

Off the events $\{g\cdot E_0\ne[g\cdot X]\bmod m_0\}=g\cdot\{E_0\ne[X]\bmod m_0\}$ and $\{[X]+S(T)\notin[0,Q)\}$, we have $[g\cdot X]=[X]+S(T)$ and $E_1=[X]\bmod m_0$. As $X$ is uniform and independent of $T$, the second event has probability at most $m/Q\le J^{-5}$; so $\Pr(E_1\ne[X]\bmod m_0)\le2J^{-5}\le\frac12J^{-4}$ and $\operatorname{dist}(a,y(A))\le e$ for $A=E_1^{[j]}$.

Put $S'=S(T)\bmod p^j$; then $A+S'=(g\cdot E_0)^{[j]}=g\cdot E_0^{[j]}$, and by equivariance of $y$ and as $g$ is an isometry,
\begin{equation}\label{sc:eq:gshift}
 \operatorname{dist}\bigl(g\cdot a,\ y(A+S')\bigr)=\operatorname{dist}\bigl(g\cdot a,\ g\cdot y(E_0^{[j]})\bigr)=\operatorname{dist}\bigl(a,y(E_0^{[j]})\bigr)\le e .
\end{equation}

(1) If $p^j\mid S(T)$, then $S'=0$ and, by \eqref{sc:eq:gshift}, $\operatorname{dist}(g\cdot a,a)\le\operatorname{dist}(g\cdot a,y(A))+\operatorname{dist}(y(A),a)\le2e$. As $g$ commutes with $\varrho\cdot$, ($\Phi$1) gives $\operatorname{dist}(g\cdot(\varrho\cdot a),\varrho\cdot a)\le2\varrho e$.

(3) Let $S'\in\mathfrak E^{(j)}_P$. $A$ is a function of $E_1$, which is independent of $T$, so $(A,S')$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), and $y\preceq_bq$ gives
\[
 \operatorname{dist}(y(A+S')\boxplus q(S'),y(A)\boxplus q(S'))\le b.
\]
By Lemma~\ref{rp:lem:inner}(5) and \eqref{sc:eq:gshift},
\[
 \operatorname{dist}\bigl(g\cdot a\boxplus q(S'),a\boxplus q(S')\bigr)\le e+b+e .
\]
Multiplying by $\varrho$ (Lemma~\ref{ex:lem:basic}(1), ($\Phi$1)) gives the upper shear estimate for $\varrho\cdot q$ with error $\varrho(b+2e)$.

(2) Let $E\in\mathfrak E^{(j)}_P$ be independent of $X$; apply Step~0 with $T=E$, and put $D=E_0^{[j]}$, uniform and independent of $E$, so $(E,D)$ is jointly uniform. $E+[X]$ (modulo $p^j$) and $E+D$ lie in $\mathfrak E^{(j)}_P$ (Lemma~\ref{ex:lem:prob}(2)) and differ with probability at most $\Pr(E_0\ne[X]\bmod m_0)\le J^{-5}$.

Lemma~\ref{zc:lem:mod} with $\varrho=l$, $\tau=J^{-5}$ and $j\log p\le t^2\le J$ (Lemma~\ref{sa:lem:adm}(1)) gives, as in Step~1 of the proof of Lemma~\ref{zc:lem:lower},
\[
 \operatorname{dist}\bigl(r(E+[X]),r(E+D)\bigr)\le4l\sqrt{J^{-5}(1+5\log J)+J^{-4}}\le8lJ^{-2}\le1 .
\]
By $r\preceq_c\varrho\cdot y$ at $(E,D)$, $\operatorname{dist}(r(E+D)\boxplus\varrho\cdot y(D),r(E)\boxplus\varrho\cdot y(D))\le c$, and $\operatorname{dist}(\varrho\cdot a,\varrho\cdot y(D))\le\varrho e$ by Step~0. By Lemma~\ref{rp:lem:inner}(2),(5),
\[
\begin{aligned}
 \operatorname{dist}\bigl(r(E+[X])\boxplus\varrho\cdot a,\ r(E)\boxplus\varrho\cdot a\bigr)&\le\operatorname{dist}\bigl(r(E+[X]),r(E+D)\bigr)+\varrho e+c+\varrho e\\
 &\le c+2\varrho e+1 .
\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}[Upper comparison with $\mathcal K_l$]\label{sc:prop:upK}
Let $1\le j\le n$, $(Z,X,a)$ a source datum at $(P,j,Q,m)$, $Y$ a projected assignment for $(Z,X,a)$ and $l$, $\varrho\ge1$, $d,\nu\in\R$, and $q$ an equivariant centred assignment of length $j$ such that $\|q(E)\|\le2\varrho lt$ and $\|P_\ast(Y(E))\|\le\nu$ for $E\in\mathfrak E^{(j)}_P$, $\mathcal K_lq$ is equivariant and centred, and $(Z,X,a)$ satisfies the upper shear estimate for $q$ with error $d$ and bound $m$. Then $Y\preceq_{d+1+2\sqrt{6\varrho lt\nu}}\mathcal K_lq$.
\end{proposition}

\begin{proof}
Write $K=\mathcal K_lq$ and $\pi_\ast(w)=\|P_\ast(w)\|$.

\emph{Step 1: choice of the second variable.} Let $A\in\mathfrak E^{(j)}_P$ and $B'\in\mathfrak E^{(j)}_P$ with $(A,B')$ jointly uniform. By (H2) of Lemma~\ref{md:lem:hom} there is $h\in\mathcal G$ with $h\cdot A=A$, $h\cdot A^\sharp=B'$.

As $q$ and $\mathfrak p$ are equivariant (Lemma~\ref{ex:lem:basic}(2)) and $h$ commutes with $\boxplus$ and $l\cdot$, $h\cdot(q(A^\sharp)\boxplus l\cdot\mathfrak p(A+A^\sharp))=q(B')\boxplus l\cdot\mathfrak p(A+B')$; as $h\in\mathcal G_A$, Lemma~\ref{ib:lem:cat}(1) gives
\begin{equation}\label{sc:eq:Kchoice}
 K(A)=P_A\bigl(q(B')\boxplus l\cdot\mathfrak p(A+B')\bigr).
\end{equation}

\emph{Step 2: the variables.} By \eqref{zc:eq:conj} (for the equivariant $Y$ and $K$) it suffices to show $\operatorname{dist}(Y(E+A)\boxplus K(A),Y(E)\boxplus K(A))\le d+1+2\sqrt{6\varrho lt\nu}$ for $E,A\in\mathfrak E^{(j)}_P$ with $Z,E,A$ jointly independent.

By Lemma~\ref{ex:lem:prob}(1) choose $B\in\mathfrak E^{(j)}_P$ independent of $(A,E,Z)$. For $F\in\{E,E+A\}$ the variables $A,B,F,Z$ are jointly independent, and so are $B$, $A+B$, $F$, $Z$ (Lemma~\ref{ex:lem:prob}(2)). Put
\[
 x=q(B)\boxplus l\cdot\mathfrak p(A+B),\qquad y_F=a\boxplus l\cdot\mathfrak p(X+[F]),\qquad V_F=(A+B,X+[F]),\qquad w_F=x\boxplus y_F .
\]
Then $x\in\mathcal C_{(A,B)}$ is centred (remark before Lemma~\ref{zc:lem:slot}), $y_F\in\mathcal C_{(F,Z)}$, $Y(F)=P_F(y_F)$, and $K(A)=P_A(x)$ by \eqref{sc:eq:Kchoice}. By (PC3) and Lemma~\ref{ex:lem:entropy}(1), with $j\log p\le n\log p\le t^2$ (Lemma~\ref{sa:lem:adm}(1)) and $\varrho\ge1$,
\[
 \|x\|^2=\|q(B)\|^2+l^2\|\mathfrak p(A+B)\|^2\le4\varrho^2l^2t^2+l^2t^2\le(3\varrho lt)^2 .
\]

\emph{Step 3: the projection error.} Let $F\in\{E,E+A\}$, $P'=P_{(A,F)}$, $x_0=K(A)$, $y_0=Y(F)$, $\alpha=\operatorname{dist}(x,x_0)$ and $\pi=\pi_\ast(y_0)\le\nu$. By Lemma~\ref{sa:lem:cones}(3),
\[
 \alpha^2=\|x\|^2-\|x_0\|^2\le(3\varrho lt)^2.
\]
We show
\begin{equation}\label{sc:eq:proj57}
 \operatorname{dist}\bigl(P'(w_F),x_0\boxplus y_0\bigr)^2\le2\alpha\pi\le6\varrho lt\nu .
\end{equation}
(i) Corollary~\ref{zc:cor:fadd} for the jointly independent $((A,B),F,Z)$ gives $P_{((A,B),F)}(w_F)=x\boxplus y_0$. For closed cones $\mathcal C\subseteq\mathcal D$ and a point $w$, Lemma~\ref{id:lem:proj}(2) (twice) and Lemma~\ref{sa:lem:cones}(1) give $\|P_{\mathcal C}w\|^2=\langle w,P_{\mathcal C}w\rangle\le\langle P_{\mathcal D}w,P_{\mathcal C}w\rangle\le\langle P_{\mathcal C}P_{\mathcal D}w,P_{\mathcal C}w\rangle\le\|P_{\mathcal C}P_{\mathcal D}w\|\,\|P_{\mathcal C}w\|$.

With $\mathcal C_{(A,F)}\subseteq\mathcal C_{((A,B),F)}$, $\|P'(w_F)\|\le\|P'(x\boxplus y_0)\|$.

(ii) Let $w\in\mathcal C_{(A,F)}$. By Lemma~\ref{zc:lem:fcond} for the jointly independent $(F,A,B)$, $P_{(A,B)}(w)=P_A(w)$; by Corollary~\ref{zc:cor:fadd} for $((A,B),\mathrm{const},F)$, $P_{(A,B)}(x\boxplus y_0)=x\boxplus P_\ast(y_0)$. As $P_{(A,B)}$ is $1$-Lipschitz, by Lemma~\ref{rp:lem:inner}(2),(5) and as $x_0$ is the nearest point of $\mathcal C_A$ to $x$,
\[
 \operatorname{dist}(x\boxplus y_0,w)\ge\operatorname{dist}\bigl(x\boxplus P_\ast(y_0),P_A(w)\bigr)\ge\operatorname{dist}(x,P_Aw)-\pi\ge\alpha-\pi .
\]
Hence $\operatorname{dist}(x\boxplus y_0,P'(x\boxplus y_0))^2\ge\alpha^2-2\alpha\pi$, and by Lemma~\ref{sa:lem:cones}(3), (PC3) for the centred $x$ and the independent $(A,B)$, $F$:
\[
 \|P'(w_F)\|^2\le\|P'(x\boxplus y_0)\|^2\le\|x\boxplus y_0\|^2-\alpha^2+2\alpha\pi=\|x_0\|^2+\|y_0\|^2+2\alpha\pi .
\]
(iii) $x_0\boxplus y_0\in\mathcal C_{(A,F)}$. By Lemma~\ref{id:lem:proj}(2), Lemma~\ref{rp:lem:inner}(3) (twice), the second identity of (PC3) for the cross terms ($x$ and $x_0$ are centred; $\langle x,y_0\rangle=\langle x_0,y_F\rangle=0$, as $(A,B)$ is independent of $(F,Z)$), and $\langle x,x_0\rangle=\|x_0\|^2$, $\langle y_F,y_0\rangle=\|y_0\|^2$:
\[
 \langle P'(w_F),x_0\boxplus y_0\rangle\ge\langle w_F,x_0\boxplus y_0\rangle\ge\langle x,x_0\rangle+\langle y_F,x_0\rangle+\langle x,y_0\rangle+\langle y_F,y_0\rangle=\|x_0\|^2+\|y_0\|^2=\|x_0\boxplus y_0\|^2 .
\]
Expanding $\operatorname{dist}^2$ by Lemma~\ref{rp:lem:metric}(5) and using (ii), (iii) gives \eqref{sc:eq:proj57}.

\emph{Step 4: regrouping.} By (PC3) (third identity, with the centred $l\cdot\mathfrak p(A+B)$, $0$ on $A+B$ and the variable $(B,Z,F)$), Lemma~\ref{ex:lem:basic}(4) (twice), Lemma~\ref{rp:lem:inner}(2), (PC2) for the independent $A+B$, $X+[F]$ and Lemma~\ref{ex:lem:basic}(1),
\[
 w_F=l\cdot\mathfrak p(A+B)\boxplus\bigl((q(B)\boxplus a)\boxplus l\cdot\mathfrak p(X+[F])\bigr)=l\cdot\mathfrak p(V_F)\boxplus\bigl(q(B)\boxplus a\bigr).
\]

\emph{Step 5: the translation.} Put $T=(A,B,E)$, independent of $Z$, and $S(T)=[A+B]+[E]-[E+A]$; then $|S(T)|<2p^j\le m$ and $S(T)\bmod p^j=B\in\mathfrak E^{(j)}_P$. The upper shear estimate gives $g\in\mathcal G$ with $g\cdot T=T$, $\Pr(g\cdot X\ne X+S(T))\le J^{-3}$ and $\operatorname{dist}(g\cdot a\boxplus q(B),a\boxplus q(B))\le d$.

As $g$ fixes $A,B,E$, Step~4 and the equivariance of $q$ give $g\cdot w_{E+A}=l\cdot\mathfrak p(V^g)\boxplus(q(B)\boxplus g\cdot a)$ with $V^g=(A+B,g\cdot X+[E+A])$. Let $V'=(A+B,X+[E]+[A+B])$, a bijective image of $V_E$, so $\mathfrak p(V')=\mathfrak p(V_E)$; on $\{g\cdot X=X+S(T)\}$, $g\cdot X+[E+A]=X+[E]+[A+B]$ (modulo $Q$), so $V^g=V'$ there and $\Pr(V^g\ne V')\le J^{-3}$.

As in the proof of Lemma~\ref{zc:lem:upper}, $V^g,V'$ take values in $\Z/p^j\Z\times\Z/Q\Z$ with $\log(p^jQ)\le n\log p+\log Q\le2J$, and \eqref{zc:eq:fano} with $\tau=J^{-3}$, $H_2(\tau)\le\tau(1+3\log J)$ gives
\[
 l\operatorname{dist}\bigl(\mathfrak p(V^g),\mathfrak p(V')\bigr)\le2l\sqrt{J^{-3}(1+3\log J)+2J^{-2}}\le2\sqrt3\,lJ^{-1}\le1 .
\] By Lemma~\ref{rp:lem:inner}(2),(5),
\[
 \operatorname{dist}(g\cdot w_{E+A},w_E)\le l\operatorname{dist}\bigl(\mathfrak p(V^g),\mathfrak p(V_E)\bigr)+\operatorname{dist}\bigl(q(B)\boxplus g\cdot a,q(B)\boxplus a\bigr)\le1+d .
\]
$(A,E)$ and $(A,E+A)$ are functions of each other; let $P'=P_{(A,E)}=P_{(A,E+A)}$. As $g\in\mathcal G_{(A,E)}$, $P'(w_{E+A})=P'(g\cdot w_{E+A})$ (Lemma~\ref{ib:lem:cat}(1)), so $\operatorname{dist}(P'(w_{E+A}),P'(w_E))\le d+1$. With \eqref{sc:eq:proj57} for $F=E+A$ and $F=E$ and Lemma~\ref{rp:lem:inner}(2),
\[
 \operatorname{dist}\bigl(Y(E+A)\boxplus K(A),Y(E)\boxplus K(A)\bigr)\le d+1+2\sqrt{6\varrho lt\nu} .\qedhere
\]
\end{proof}

\begin{lemma}[Projection into a ball]\label{s2:lem:ball}
Let $Z$ be a variable depending on a finite set, $y$ a point of $\mathfrak W'_P$, $r$ a point of $\mathfrak W_P$ and $e\ge0$ with $\operatorname{dist}(r,\varphi_{P*}(g\cdot y))\le e$ for every $g\in\mathcal G_Z$. Then $\operatorname{dist}(r,\varphi_{P*}(P_Z(y)))\le e$.
\end{lemma}

\begin{proof}
Put $y_0=\varphi_{P*}y$; $\varphi_{P*}(g\cdot y)=g\cdot y_0$. Let $\mathcal S\subseteq\mathcal G_Z$ be a finite subgroup, $b=P_{\mathcal S}(y_0)$ (projection in $\mathcal P(\mathfrak W_P)$) and
\[
 F(x)=|\mathcal S|^{-1}\sum_{g\in\mathcal S}\operatorname{dist}(x,g\cdot y_0)^2.
\]
For $0<s\le1$ let $x_s=(1-s)\cdot b\boxplus s\cdot r$. By Lemma~\ref{ib:lem:cat}(4), $F(x_s)\ge F(b)$; by Lemma~\ref{id:lem:geod} averaged over $g\in\mathcal S$ and the hypothesis,
\[
 F(b)\le F(x_s)\le(1-s)F(b)+se^2-s(1-s)\operatorname{dist}(b,r)^2 .
\]
Dividing by $s$ and letting $s\to0$ gives $F(b)+\operatorname{dist}(b,r)^2\le e^2$, so $\operatorname{dist}(b,r)\le e$. By the paragraph after Lemma~\ref{ib:lem:cat} (with one increasing sequence of finite subgroups $\mathcal S_i$ of $\mathcal G_Z$ with union $\mathcal G_Z$) and Lemma~\ref{ib:lem:cat}(3), $P_{\mathcal S_i}(y_0)\to P_Z(y_0)$; by Lemma~\ref{ib:lem:cat}(5), $P_Z(y_0)=\varphi_{P*}(P_Z(y))$. Hence $\operatorname{dist}(r,\varphi_{P*}(P_Z(y)))\le e$.
\end{proof}

\emph{Rational factor points.} Let $F$ be the map of the functional data from which the rational model is built (before Proposition~\ref{zl:inp:red}); $F(x)_b\in\mathcal U_\Q$ for $x\in\mathcal P$, $b\in\R$, and $b\mapsto F(x)_b$ is decreasing. For a finite set $I$ of factors let $x_I\in\mathcal P$ be the family of \S\ref{mp:sss:defs} (before Definition~\ref{mp:def:pspace}), so that $\theta_I=F'_P(x_I)$ is the factor point of $I$ in $(\mathfrak W'_P,F'_P)$.

By Proposition~\ref{zl:inp:red}(\ref{zl:inp:red:I}), $\operatorname{red}_P(F(x_I)_b)=\varphi_P((\theta_I)_{\ge b})$ for $P\in\mathcal P_J$, $l\in\Lambda$ and $b\in\R$.

\begin{lemma}[Rational lifts of factor points]\label{s3:lem:flift}
Let $l\in\Lambda$ and $I$ a finite set of factors with $\log|\Omega_I|\le t^2$. There is a rational filtration $w$ with mean $0$, range at most $t^2$ and $\deg_\Q w\le l$ such that $\operatorname{dist}(w_P,\varphi_{P*}(\theta_I))\le l^{-1}$ for every $P\in\mathcal P_J$.
\end{lemma}

\begin{proof}
\emph{The law of $\theta_I$.} Let $P\in\mathcal P_J$ and $L=\log|\Omega_I|$. By the proof of Lemma~\ref{fb:lem:fpair}, $x_I$ depends on $I$, and by the proof of Lemma~\ref{fb:lem:fpair}(4) (with $x=x_I$), $x_I$ is comparable on $I$ with itself and $q_{x_I,I}=-1$ on $(0,L]$; so $\langle x_I,x_I\rangle_I=L$. (P4) of Definition~\ref{mp:def:pspace} in $(\mathfrak W'_P,F'_P)$ ((IP1)) with $p_0=q_0=\sqrt L$, $r_0=0$ gives $\lambda((\theta_I)_{\ge a}\cap(\theta_I)_{\ge b})=\Pr(a\le\sqrt L\,G,\ b\le\sqrt L\,G)$, $G$ standard Gaussian; for $b\le a$ the left side is $\lambda((\theta_I)_{\ge a})$, so
\[
 \lambda\bigl((\theta_I)_{\ge a}\bigr)=\Pr\bigl(\sqrt L\,G\ge a\bigr)\qquad(a\in\R):
\]
$\operatorname{law}(\theta_I)$ is the centred Gaussian law of variance $L\le t^2$.

\emph{The lift.} $b\mapsto F(x_I)_b$ is a decreasing family in $\mathcal U_\Q$ (paragraph \emph{Rational factor points}), and $\operatorname{red}_P(F(x_I)_b)=\varphi_P((\theta_I)_{\ge b})$ by Proposition~\ref{zl:inp:red}(\ref{zl:inp:red:I}). Lemma~\ref{zc:lem:glift} with $F_b=F(x_I)_b$, $y^P=\theta_I$ and $\sigma_P^2=L\le t^2$ gives $w$.
\end{proof}

\begin{proposition}[Rational interpolation after a factor point]\label{s2:inp:rat}
Let $0\le\theta\le2l$, $Q>Q'\ge2$ integers with $\log Q+\log Q'\le t^2$, $(X,Y,(g_v)_v)$ a shear box for $(Q,Q')$ with $Z=g_6\cdot X$, $z$ a rational filtration with mean $0$, range at most $R_z\le l^2$ and $\deg_\Q z\le D_z\le J$, and $a_P\in\mathcal C_{(X,Y)}\subseteq\mathcal P(\mathfrak W'_P)$ for $P\in\mathcal P_J$.

Put
\[
 U_P=\mathcal J_\theta\bigl((g_{\nu_v}\cdot a_P)_{v=0,1,2}\bigr),\qquad \delta_P=\operatorname{dist}(z_P,\varphi_{P*}(a_P)).
\]
There are a rational filtration $w$ with mean $0$, range at most $3R_z+3lt^2$ and $\deg_\Q w\le3D_z+l^{255}$, and $B\subseteq\mathcal P_J$ with $|B|\le l^{-2}|\mathcal P_J|$, such that for $P\in\mathcal P_J\smallsetminus B$
\[
 \operatorname{dist}\bigl(g_6\cdot w_P,\ \varphi_{P*}(P_Z(U_P))\bigr)\le3\delta_P+20,\qquad \|P_\ast(U_P)\|\le3\delta_P+20 .
\]
\end{proposition}

\begin{proof}
\emph{Constants.} By Lemma~\ref{iv:lem:consts}(1),(3), $t\ge10^6$, $t^2\le l$ and $l^{530}\le J$; by Lemma~\ref{lem:bertrand}, $|\mathcal P_J|\ge J^9$ and $P\ge J^{10}>7$ for $P\in\mathcal P_J$; $J\ge361^2$ \eqref{ea:eq:Jlarge}, and $(1+\log d)^2\le J$, $\delta_F\le J$ as in Step~4 of the proof of Proposition~\ref{iv:inp:step}.

Let $f,f'$ be the factors of the shear box and $I=\{f,f'\}$. As $X=\omega_f$, $Y=\omega_{f'}$, $\Omega_I$ and $(X,Y)$ are bijective functions of each other, $\mathcal C_{\Omega_I}=\mathcal C_{(X,Y)}$, and $\log|\Omega_I|=\log Q+\log Q'\le t^2$. For $\nu\in\{0,2,3\}$, $g_\nu\cdot(X,Y)=(X+\nu[Y],Y)$ is a bijective function of $(X,Y)$, so $g_\nu\cdot a_P\in\mathcal C_{g_\nu\cdot(X,Y)}=\mathcal C_{(X,Y)}$ by \eqref{zc:eq:Peqv}. Put
\[
 \iota_P=\mathcal I\bigl(\{\bar0,\bar2,\bar3\},(g_{\nu_v}\cdot a_P)_v;\bar6\bigr),\qquad \xi_P=\iota_P\boxplus\theta\cdot\theta_I\qquad(P\in\mathcal P_J).
\]
By Lemma~\ref{zs:lem:Imor}, $\iota_P\in\mathcal C_{(X,Y)}=\mathcal C_{\Omega_I}$, so $\iota_P$ is supported on $I$, and Lemma~\ref{s2:lem:indep} gives
\begin{equation}\label{s3:eq:UP}
 U_P=L_\theta(\iota_P)=P_{\Omega_I}(\xi_P).
\end{equation}

\emph{Step 1: rounding.} Lemma~\ref{ib:lem:rnd} with $\vartheta=1$ gives a rational filtration $z'$ with integer steps, range at most $R_1=\lceil R_z\rceil+1\le l^2+2$, $\deg_\Q z'\le D_z$, $\operatorname{dist}(z',z)\le1$ and $|\operatorname m(z')|\le1$.

For $v=0,1,2$ put $z_v=g_{\nu_v}\cdot z'$, a rational filtration with integer steps, the law, range and degree of $z'$, and $(z_v)_P=g_{\nu_v}\cdot z'_P$ (paragraph before Lemma~\ref{ib:lem:boxQ}). As $g_{\nu_v}$ acts by isometries, $\varphi_{P*}$ is equivariant (Definition~\ref{iv:def:comb}(2)) and reduction is $1$-Lipschitz,
\begin{equation}\label{s3:eq:nodes}
 \operatorname{dist}\bigl((z_v)_P,\varphi_{P*}(g_{\nu_v}\cdot a_P)\bigr)=\operatorname{dist}\bigl(z'_P,\varphi_{P*}(a_P)\bigr)\le\operatorname{dist}(z'_P,z_P)+\delta_P\le1+\delta_P .
\end{equation}

\emph{Step 2: the pencil.} Let $N_v=\nu_v-4\in\{-4,-2,-1\}$, $x=3R_1\le4l^2$, and $h=C^\Q(2)$ the value at $2$ of the rational pencil through $z_0,z_1,z_2$ at the nodes $N_0,N_1,N_2$ (\S\ref{ic:sss:height}). Corollary~\ref{ic:cor:heightQ} with $k=3$, $R=R_1$, $H=4$, $u=2$ gives: $h$ is a rational filtration of range at most $x$ with integer steps, $\operatorname m(h)=\sum_v\operatorname m(z_v)=3\operatorname m(z')$, so $|\operatorname m(h)|\le3$, and, as $\|\bar z_v\|\le R_1$ \eqref{ic:eq:moments} and $\|\bar h\|(S-\|\bar h\|)\le\frac14S^2$ for $S=\sum_v\|\bar z_v\|\le x$,
\[
 \deg_\Q h\le3D_z+x^2\bigl(\tfrac14\log2+11\log8+39\log(2x)\bigr)\le3D_z+16l^4(24+117\log l)\le3D_z+l^6 .
\]
Lemma~\ref{ic:lem:heightred} with $k=3$, $R=R_1$, $H=4$ ($2H<J^{10}$), the nodes $N_v$, $Q=2$ and $\varepsilon=1$: here
\[
 X_2\le3J+37x^2\log(8x)+4x^2\log2+18xJ\le3J+l^6+l^5+72l^2J\le80l^2J,
\]
and the set $B_1$ given there satisfies $|B_1|\le(16l^2\cdot80l^2J+\log72+2J)/(10\log J)\le J^2\le l^{-3}|\mathcal P_J|$. For $P\in\mathcal P_J\smallsetminus B_1$ the classes of $-4,-2,-1,2$ in $\F_P$ are distinct and $\operatorname{dist}(h_P,\mathcal I(\{\bar N_v\},(u_v)_v;\bar2))\le\sum_v\operatorname{dist}((z_v)_P,u_v)+1$ for all points $u_v$ of $\mathfrak F_P$ ($u_v$ at $\bar N_v$).

Lemma~\ref{ic:lem:translate}(2) with $c=\bar4$ gives $\mathcal I(\{\bar N_v\},(u_v)_v;\bar2)=\mathcal I(\{\bar\nu_v\},(u_v)_v;\bar6)$, $u_v$ now at $\bar\nu_v$. Take $u_v=\varphi_{P*}(g_{\nu_v}\cdot a_P)$; by Lemma~\ref{zs:lem:Imor}, $\mathcal I(\{\bar\nu_v\},(u_v)_v;\bar6)=\varphi_{P*}(\iota_P)$, and by \eqref{s3:eq:nodes}
\[
 \operatorname{dist}\bigl(h_P,\varphi_{P*}(\iota_P)\bigr)\le3(1+\delta_P)+1=3\delta_P+4\qquad(P\in\mathcal P_J\smallsetminus B_1).
\]
Let $\mathring h=h-\operatorname m(h)$: a rational filtration with mean $0$, range at most $x+3\le3R_z+9$, $\deg_\Q\mathring h=\deg_\Q h$ and $\mathring h_P=h_P-\operatorname m(h)$. By \eqref{st:eq:transl},
\begin{equation}\label{s3:eq:hP}
 \operatorname{dist}\bigl(\mathring h_P,\varphi_{P*}(\iota_P)\bigr)\le3\delta_P+4+|\operatorname m(h)|\le3\delta_P+7\qquad(P\in\mathcal P_J\smallsetminus B_1).
\end{equation}

\emph{Step 3: the factor point.} Lemma~\ref{s3:lem:flift} gives a rational filtration $n_I$ with mean $0$, range at most $t^2$, $\deg_\Q n_I\le l$ and $\operatorname{dist}((n_I)_P,\varphi_{P*}(\theta_I))\le l^{-1}$ $(P\in\mathcal P_J)$.

Then $\theta\cdot n_I$ has mean $0$, range at most $2lt^2$, $\deg_\Q(\theta\cdot n_I)\le2l^2$, and, by ($\Phi$1) and Lemma~\ref{rp:lem:inner}(6), $\operatorname{dist}((\theta\cdot n_I)_P,\varphi_{P*}(\theta\cdot\theta_I))=\theta\operatorname{dist}((n_I)_P,\varphi_{P*}(\theta_I))\le2$.

\emph{Step 4: addition.} Lemma~\ref{ib:lem:add} with $c=3$ (ranges $3R_z+9\le l^3$, $2lt^2\le l^3$; degrees $3J+l^6\le J^3$, $2l^2\le J^3$) gives a rational filtration $v$ with mean $0$, range at most $R_2=3R_z+10+2lt^2$, $\deg_\Q v\le3D_z+l^6+2l^2+l^{11}$, and $B_2\subseteq\mathcal P_J$, $|B_2|\le l^{-3}|\mathcal P_J|$, with $\operatorname{dist}(v_P,\mathring h_P\boxplus(\theta\cdot n_I)_P)\le l^{-3}$ for $P\notin B_2$.

As $\varphi_{P*}$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)), ($\Phi$2), \eqref{s3:eq:hP} and Step~3 give
\[
 \operatorname{dist}\bigl(v_P,\varphi_{P*}(\xi_P)\bigr)\le l^{-3}+3\delta_P+7+2=3\delta_P+9+l^{-3}\qquad(P\in\mathcal P_J\smallsetminus(B_1\cup B_2)).
\]

\emph{Step 5: projection onto $\Omega_I$.} By the paragraph after Lemma~\ref{ib:lem:cat}, applied in the finitely many spaces $\mathcal P(\mathfrak W'_P)$, there is a finite subgroup $\mathcal S_1\subseteq\mathcal G_{\Omega_I}$ with $\operatorname{dist}(P'_{\mathcal S_1}\xi_P,P_{\Omega_I}\xi_P)\le l^{-3}$ for all $P\in\mathcal P_J$ ($P'_{\mathcal S_1}$ the projection in $\mathcal P(\mathfrak W'_P)$).

Lemma~\ref{ib:lem:avg} with $c=3$ ($R_2\le l^3$, $\deg_\Q v\le3J+l^{12}\le2J^2$) gives a rational filtration $w_1$ with mean $0$, range at most $R_2+1$, $\deg_\Q w_1\le\deg_\Q v+l^{45}$, and $B_3$, $|B_3|\le l^{-3}|\mathcal P_J|$, with $\operatorname{dist}((w_1)_P,P_{\mathcal S_1}v_P)\le l^{-3}$ for $P\notin B_3$.

As $P_{\mathcal S_1}$ is $1$-Lipschitz and $P_{\mathcal S_1}\varphi_{P*}=\varphi_{P*}P'_{\mathcal S_1}$ (Lemma~\ref{ib:lem:cat}(1),(5)), by \eqref{s3:eq:UP}, for $P\in\mathcal P_J\smallsetminus(B_1\cup B_2\cup B_3)$,
\begin{equation}\label{s3:eq:w1}
 \operatorname{dist}\bigl((w_1)_P,\varphi_{P*}(U_P)\bigr)\le l^{-3}+\operatorname{dist}\bigl(v_P,\varphi_{P*}(\xi_P)\bigr)+l^{-3}\le3\delta_P+9+3l^{-3}.
\end{equation}

\emph{Step 6: projection onto $Z$.} By the paragraph after Lemma~\ref{ib:lem:cat}, applied in the spaces $\mathcal P(\mathfrak W'_P)$ $(P\in\mathcal P_J)$, there is a finite subgroup $\mathcal S_2\subseteq\mathcal G_Z$ with $\operatorname{dist}(P'_{\mathcal S_2}U_P,P_ZU_P)\le l^{-3}$ for all $P\in\mathcal P_J$.

Lemma~\ref{ib:lem:avg} with $c=3$ for $w_1$ and $\mathcal S_2$ ($R_2+1\le l^3$, $\deg_\Q w_1\le2J^2$) gives a rational filtration $w_2$ with mean $0$, range at most $R_2+2$, $\deg_\Q w_2\le\deg_\Q w_1+l^{45}\le\deg_\Q v+2l^{45}$, and $B_4$, $|B_4|\le l^{-3}|\mathcal P_J|$, with $\operatorname{dist}((w_2)_P,P_{\mathcal S_2}(w_1)_P)\le l^{-3}$ for $P\notin B_4$.

As $P_{\mathcal S_2}$ is $1$-Lipschitz, $P_{\mathcal S_2}\varphi_{P*}=\varphi_{P*}P'_{\mathcal S_2}$ (Lemma~\ref{ib:lem:cat}(1),(5)) and $\varphi_{P*}$ is an isometry, \eqref{s3:eq:w1} gives for $P\in\mathcal P_J\smallsetminus(B_1\cup\dots\cup B_4)$
\[
\begin{aligned}
 \operatorname{dist}\bigl((w_2)_P,\varphi_{P*}(P_Z(U_P))\bigr)&\le\operatorname{dist}\bigl((w_2)_P,P_{\mathcal S_2}(w_1)_P\bigr)+\operatorname{dist}\bigl(P_{\mathcal S_2}(w_1)_P,P_{\mathcal S_2}\varphi_{P*}(U_P)\bigr)\\
 &\qquad+\operatorname{dist}\bigl(\varphi_{P*}(P'_{\mathcal S_2}U_P),\varphi_{P*}(P_ZU_P)\bigr)\\
 &\le l^{-3}+\bigl(3\delta_P+9+3l^{-3}\bigr)+l^{-3}=3\delta_P+9+5l^{-3}.
\end{aligned}
\]
Put $w=g_6^{-1}\cdot w_2$: a rational filtration with the law, range and degree of $w_2$, and $g_6\cdot w_P=(w_2)_P$. Its range is at most $3R_z+12+2lt^2\le3R_z+3lt^2$ ($12\le lt^2$), and $\deg_\Q w\le3D_z+l^6+2l^2+l^{11}+2l^{45}\le3D_z+l^{255}$.

\emph{Step 7: the invariant part.} By the paragraph after Lemma~\ref{ib:lem:cat} (with $\mathcal G$ in place of $\mathcal G_Z$), applied in $\mathcal P(\mathcal M_\Q)$ and in the spaces $\mathfrak F_P$ $(P\in\mathcal P_J)$, there is a finite subgroup $\mathcal S_3\subseteq\mathcal G$ with $\operatorname{dist}(P_{\mathcal S_3}w_1,P_{\mathcal G}w_1)\le l^{-4}$ and $\operatorname{dist}(P_{\mathcal S_3}(w_1)_P,P_{\mathcal G}(w_1)_P)\le l^{-4}$ for $P\in\mathcal P_J$.

Lemma~\ref{ib:lem:avg} with $c=4$ gives a rational filtration $w'$ and $B_5$, $|B_5|\le l^{-4}|\mathcal P_J|$, with $\operatorname{dist}(w',P_{\mathcal S_3}w_1)\le l^{-4}$ and $\operatorname{dist}(w'_P,P_{\mathcal S_3}(w_1)_P)\le l^{-4}$ for $P\notin B_5$. By Lemma~\ref{zl:inp:fix}, $P_{\mathcal G}w_1=0$; so $\|w'\|\le2l^{-4}$, $\|w'_P\|=\|w'\|$, and $\|P_{\mathcal G}(w_1)_P\|\le4l^{-4}$ for $P\notin B_5$.

Let $B=B_1\cup\dots\cup B_5$; $|B|\le(4l^{-3}+l^{-4})|\mathcal P_J|\le l^{-2}|\mathcal P_J|$. For $P\in\mathcal P_J\smallsetminus B$, as $\varphi_{P*}$ is an isometry with $\varphi_{P*}0=0$, $P_{\mathcal G}\varphi_{P*}=\varphi_{P*}P_\ast$ (Lemma~\ref{ib:lem:cat}(5)) and $P_{\mathcal G}$ is $1$-Lipschitz, \eqref{s3:eq:w1} gives
\[
 \|P_\ast(U_P)\|=\|P_{\mathcal G}\varphi_{P*}(U_P)\|\le\operatorname{dist}\bigl(\varphi_{P*}(U_P),(w_1)_P\bigr)+\|P_{\mathcal G}(w_1)_P\|\le3\delta_P+9+7l^{-3}\le3\delta_P+20,
\]
and Step~6 gives $\operatorname{dist}(g_6\cdot w_P,\varphi_{P*}(P_Z(U_P)))\le3\delta_P+20$.
\end{proof}

\begin{proposition}[Rational triple lift]\label{sc:inp:tlift}
Let $2\le k'\le2n+50$, $0\le j<n$, a shear box $(X,Y,(g_v)_v)$ for $(K_{k'},K_1)$ with $Z=g_6\cdot X$, $0\le\theta\le2l$, and $R,D,\varsigma,e\in\R$ with $3R\le l^2$, $3D\le J$, $30\le e$. Let $v,v'$ be rational filtrations with mean $0$, ranges at most $R$ and $\deg_\Q v,\deg_\Q v'\le D$. For $P\in\mathcal P_J$ let $y_P,y'_P$ be equivariant assignments of lengths $j+1$, $j$ and $y_{4,P}$ a $\theta$-triple of $(y_P,y'_P)$.

Assume that there are $B_1,B_2\subseteq\mathcal P_J$ with $|B_1|,|B_2|\le\varsigma|\mathcal P_J|$ such that $\operatorname{dist}(v_P,\varphi_{P*}(y_P(E^{[j+1]})))\le e$ for $P\notin B_1$ and every $J^{-4}$-reduction $E$ of $[X]$ modulo $P^n$, and $\operatorname{dist}(v'_P,\varphi_{P*}(y'_P(E^{[j]})))\le e$ for $P\notin B_2$ and every $J^{-4}$-reduction $E$ of $[Y]$ modulo $P^n$.

Then there are a rational filtration $u$ with mean $0$, range at most $6R+4lt^2$ and $\deg_\Q u\le6D+2l^{255}$, points $b_P\in\mathcal C_Z$ $(P\in\mathcal P_J)$ and $B_3\subseteq\mathcal P_J$ with $|B_3|\le(2\varsigma+l^{-1})|\mathcal P_J|$, such that for $P\in\mathcal P_J\smallsetminus B_3$:
\begin{enumerate}
\item $\operatorname{dist}(u_P,\varphi_{P*}(b_P))\le7e$;
\item $\|P_\ast(W_{y_P,y'_P}(E,E_2))\|\le19e$ for all $(E,E_2)$ jointly uniform modulo $p^{j+1}$ ($W$ formed with $\theta$);
\item $\operatorname{dist}(b_P,y_{4,P}(E^{[j+1]}))\le12e$ for every $E\in\mathfrak E_P$ with $\Pr(E\ne[Z]\bmod p^n)\le\frac12J^{-4}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $Q=K_{k'}$, $Q'=K_1$, and let $f,f'$ be the factors of the shear box. By Lemma~\ref{sa:lem:num}(4),(5), $QJ^{-45}\ge2K_{k'-1}\ge2Q'$ and $\log Q+\log Q'\le2\log K_{3n+51}\le t^2$. $Z=X+6[Y]$ and $Y$ are uniform and independent, and $(Z,Y)$, $(X,Y)$ are functions of each other, so $\mathcal C_{(Z,Y)}=\mathcal C_{(X,Y)}$.

\emph{Step 1: points at $X$ and $Y$.} Let $P\in\mathcal P_J$, $p=P$. By Lemma~\ref{sc:lem:rint} there is a $J^{-4}$-reduction $E_0$ of $[X]$ modulo $P^n$; put $a_P=P_X(y_P(E_0^{[j+1]}))\in\mathcal C_X$. For $g\in\mathcal G_X$, $g\cdot E_0$ is uniform, depends on a finite set and $\Pr(g\cdot E_0\ne[X]\bmod p^n)=\Pr(E_0\ne[X]\bmod p^n)$ ($g$ fixes $X$ and preserves the measure); so $g\cdot E_0$ is a $J^{-4}$-reduction of $[X]$, and $g\cdot y_P(E_0^{[j+1]})=y_P((g\cdot E_0)^{[j+1]})$.

For $P\notin B_1$, Lemma~\ref{s2:lem:ball} gives $\operatorname{dist}(v_P,\varphi_{P*}(a_P))\le e$; as $\varphi_{P*}$ is an isometry,
\begin{equation}\label{s2:eq:aP}
 \operatorname{dist}\bigl(a_P,y_P(E^{[j+1]})\bigr)\le2e\qquad\text{for every $J^{-4}$-reduction $E$ of $[X]$ modulo $P^n$.}
\end{equation}
Likewise at $Y$: by Lemma~\ref{sc:lem:rint} ($Q'=K_1$) there is a $J^{-4}$-reduction $E'_0$ of $[Y]$ modulo $P^n$; put $a'_P=P_Y(y'_P(E_0'^{[j]}))\in\mathcal C_Y$. For $g\in\mathcal G_Y$, $g\cdot E'_0$ is a $J^{-4}$-reduction of $[Y]$ (as for $E_0$) and $g\cdot y'_P(E_0'^{[j]})=y'_P((g\cdot E'_0)^{[j]})$ ($y'_P$ is equivariant).

For $P\notin B_2$ the hypothesis on $v'$ gives $\operatorname{dist}(v'_P,\varphi_{P*}(g\cdot y'_P(E_0'^{[j]})))\le e$ for all $g\in\mathcal G_Y$, so Lemma~\ref{s2:lem:ball} gives $\operatorname{dist}(v'_P,\varphi_{P*}(a'_P))\le e$, and for every $J^{-4}$-reduction $E$ of $[Y]$ modulo $P^n$
\[
\begin{aligned}
 &\operatorname{dist}\bigl(a'_P,y'_P(E^{[j]})\bigr)=\operatorname{dist}\bigl(\varphi_{P*}(a'_P),\varphi_{P*}(y'_P(E^{[j]}))\bigr)\\
 &\le\operatorname{dist}\bigl(\varphi_{P*}(a'_P),v'_P\bigr)+\operatorname{dist}\bigl(v'_P,\varphi_{P*}(y'_P(E^{[j]}))\bigr)\le2e .
\end{aligned}
\] The point $a_P\boxplus a'_P$ lies in $\mathcal C_{(X,Y)}$.

\emph{Step 2: the rational filtration.} Lemma~\ref{ib:lem:add} with $c=2$ ($R\le l^2$, $D\le J\le J^3$) gives a rational filtration $z$ with mean $0$, range at most $2R+1\le l^2$, $\deg_\Q z\le2D+l^8\le J$, and $B_a$, $|B_a|\le l^{-2}|\mathcal P_J|$, with $\operatorname{dist}(z_P,v_P\boxplus v'_P)\le l^{-2}$ for $P\notin B_a$.

By Lemma~\ref{rp:lem:inner}(5),(6), $\delta_P=\operatorname{dist}(z_P,\varphi_{P*}(a_P\boxplus a'_P))\le2e+1$ for $P\notin B_1\cup B_2\cup B_a$. Proposition~\ref{s2:inp:rat} for $z$, $R_z=2R+1$, $D_z=2D+l^8$ and the points $a_P\boxplus a'_P$ gives $w$ and $B$; put $u=g_6\cdot w$, $U_P=\mathcal J_\theta((g_{\nu_v}\cdot(a_P\boxplus a'_P))_v)$ and $b_P=P_Z(U_P)\in\mathcal C_Z$.

Then $u$ is a rational filtration with mean $0$, range at most $3(2R+1)+3lt^2\le6R+4lt^2$ ($3\le lt^2$), $\deg_\Q u\le3(2D+l^8)+l^{255}\le6D+2l^{255}$, and $u_P=g_6\cdot w_P$. Let $B_3=B_1\cup B_2\cup B_a\cup B$; $|B_3|\le(2\varsigma+2l^{-2})|\mathcal P_J|\le(2\varsigma+l^{-1})|\mathcal P_J|$. For $P\notin B_3$, as $e\ge30$,
\begin{equation}\label{s2:eq:UP}
 \operatorname{dist}\bigl(u_P,\varphi_{P*}(b_P)\bigr)\le3(2e+1)+20\le7e,\qquad \|P_\ast(U_P)\|\le6e+23 .
\end{equation}
This is (1). Fix $P\in\mathcal P_J\smallsetminus B_3$, $p=P$.

\emph{Step 3: lifts of $Z$ and $Y$.} Let $E\in\mathfrak E_P$ with $\Pr(E\ne[Z]\bmod p^n)\le\frac12J^{-4}$. Lemma~\ref{zl:lem:move} with $(T,Z,E)=(Z,Y,E)$ gives $g\in\mathcal G_Z$ with $(E_1,Z)$ independent of $Y$, $E_1=g\cdot E$; then $\Pr(E_1\ne[Z]\bmod p^n)\le\frac12J^{-4}$.

By Lemma~\ref{sc:lem:rint} there is a reduction $H$ of $[Y]$ modulo $P^n$ of closeness $2J^{-5}$, and Lemma~\ref{zl:lem:move} with $(T,Z,E)=(Y,(E_1,Z),H)$ gives $g_2\in\mathcal G_Y$ with $(E_2,Y)$ independent of $(E_1,Z)$, $E_2=g_2\cdot H$; $\Pr(E_2\ne[Y]\bmod p^n)\le2J^{-5}$.

So $E_2$ is independent of $E_1$, $(E_1,E_2)$ is jointly uniform modulo $p^n$ (Lemma~\ref{ex:lem:prob}(2)), $Y$ is independent of $(E_1,Z)$ and $E_2$ of $(E_1,Z)$. Put $E'_1=E_1^{[j+1]}$, $E'_2=E_2^{[j+1]}$, a jointly uniform pair modulo $p^{j+1}$.

\emph{Step 4: the nodes.} Let $\nu\in\{0,2,3\}$ and $F_\nu=E_1+(\nu-6)E_2$. As $g_\nu\cdot X=Z+(\nu-6)[Y]$ modulo $Q$ and $0\le[Y]<Q'$, on the complement of $\{E_1\ne[Z]\bmod p^n\}\cup\{E_2\ne[Y]\bmod p^n\}\cup\{[Z]<6Q'\}$ we have
\[
 [g_\nu\cdot X]=[Z]+(\nu-6)[Y],\qquad F_\nu=[g_\nu\cdot X]\bmod p^n.
\]
As $Z$ is uniform modulo $Q$ and $6Q'/Q\le3J^{-45}$,
\[
 \Pr(F_\nu\ne[g_\nu\cdot X]\bmod p^n)\le\frac12J^{-4}+2J^{-5}+3J^{-45}\le J^{-4}.
\]
 $F_\nu$ is uniform and depends on a finite set; so $g_\nu^{-1}\cdot F_\nu$ is a $J^{-4}$-reduction of $[X]$ ($g_\nu^{-1}\cdot(g_\nu\cdot X)=X$), and $E_2$ one of $[Y]$.

By \eqref{s2:eq:aP}, the equivariance of $y_P$, $g_\nu\cdot a'_P=a'_P$ ($g_\nu$ fixes $Y$) and $F_\nu^{[j+1]}=E'_1+(\nu-6)E'_2$, $E_2^{[j]}=E_2'^{[j]}$,
\[
\begin{aligned}
 &\operatorname{dist}\bigl(g_\nu\cdot(a_P\boxplus a'_P),\ y_P(E'_1+(\nu-6)E'_2)\boxplus y_P'^\uparrow(E'_2)\bigr)\\
 &\qquad\le\operatorname{dist}\bigl(a_P,y_P((g_\nu^{-1}\cdot F_\nu)^{[j+1]})\bigr)+\operatorname{dist}\bigl(a'_P,y'_P(E_2^{[j]})\bigr)\le4e .
\end{aligned}
\]
The points on the left lie in $\mathcal C_{(X,Y)}$ ($(g_\nu\cdot X,Y)$ is a function of $(X,Y)$), those on the right in $\mathcal C_{(E'_1,E'_2)}$. Lemma~\ref{s2:lem:eqv}(4) for $V=(X,Y,E_1,E_2)$ gives
\begin{equation}\label{s2:eq:UW}
 \operatorname{dist}\bigl(U_P,W_{y_P,y'_P}(E'_1,E'_2)\bigr)\le12e .
\end{equation}

\emph{Step 5: (2).} By \eqref{s2:eq:UP}, \eqref{s2:eq:UW}, as $P_\ast$ is $1$-Lipschitz, $\|P_\ast(W_{y_P,y'_P}(E'_1,E'_2))\|\le18e+23\le19e$. For $(E,E_2)$ jointly uniform modulo $p^{j+1}$, (H2) of Lemma~\ref{md:lem:hom} gives $h\in\mathcal G$ with $h\cdot(E'_1,E'_2)=(E,E_2)$; by Lemma~\ref{s2:lem:eqv}(3) and Lemma~\ref{ib:lem:cat}(1), $P_\ast(W_{y_P,y'_P}(E,E_2))=P_\ast(h\cdot W_{y_P,y'_P}(E'_1,E'_2))=P_\ast(W_{y_P,y'_P}(E'_1,E'_2))$. This is (2).

\emph{Step 6: (3).} $U_P\in\mathcal C_{(X,Y)}=\mathcal C_{(Y,Z)}$ (Lemma~\ref{s2:lem:eqv}(2)) and $Y$ is independent of $(E'_1,Z)$; Lemma~\ref{zl:lem:fgen} with $A=Y$, $B=(E'_1,Z)$, $D=Z$ gives
\[
 P_{(E'_1,Z)}(U_P)=P_Z(U_P)=b_P .
\] $W_{y_P,y'_P}(E'_1,E'_2)\in\mathcal C_{(E'_2,E'_1)}$ and $E'_2$ is independent of $(E'_1,Z)$; Lemma~\ref{zl:lem:fgen} with $(A,B,D)=(E'_2,(E'_1,Z),E'_1)$ and Definition~\ref{sc:def:ops}(4) give $P_{(E'_1,Z)}(W_{y_P,y'_P}(E'_1,E'_2))=P_{E'_1}(W_{y_P,y'_P}(E'_1,E'_2))=y_{4,P}(E'_1)$. As $P_{(E'_1,Z)}$ is $1$-Lipschitz, \eqref{s2:eq:UW} gives $\operatorname{dist}(b_P,y_{4,P}(E'_1))\le12e$.

Finally $E'_1=g\cdot E^{[j+1]}$ with $g\in\mathcal G_Z$, so $g\cdot b_P=b_P$ and $y_{4,P}(E'_1)=g\cdot y_{4,P}(E^{[j+1]})$; as $g$ is an isometry, $\operatorname{dist}(b_P,y_{4,P}(E^{[j+1]}))\le12e$.
\end{proof}

Lemmas~\ref{s2:lem:indep}--\ref{sc:inp:fb} follow \cite[\S``Subtracting entropy and specializing at six'']{abcQ}. Propositions~\ref{sc:inp:low} and~\ref{sc:inp:high} are the interval calculations of the splitting condition (CT3) at the three nodes, which use the step relation (L7) through the calculus of lifts of \S\ref{lc:sss:lift}; Lemmas~\ref{s4:lem:Lshift}--\ref{s4:lem:ext} and Proposition~\ref{s4:prop:high} follow \cite[\S``Removing the extra digits in the upper comparison'']{abcQ}.

Proposition~\ref{sc:inp:tlift} follows \cite[\S``The successor step in the two-index induction'']{abcQ} (testing the projection at every lift of $Z$), and Proposition~\ref{s2:inp:rat} its paragraph \emph{The rational calculation}, with the rational pencil of \S\ref{ic:sss:height} in place of the interpolation over $\Q$ used there; Propositions~\ref{sc:prop:source} and~\ref{sc:prop:upK} follow \cite[\S\S``Projection after adding a uniform variable'', ``The upper comparison for the projected assignment'']{abcQ}.

\begin{proof}[Proof of Proposition~\ref{sa:inp:succ}]
Let $\Pi,\sigma,e,d,R,D,\varsigma,D',\nu$ be as in Lemma~\ref{sc:lem:num}; so
\[
 e_k=e,\qquad \delta_k=d,\qquad \nu=7N_\eta e+24N_\eta e+5.
\]
Put
\[
 \theta=\theta_l,\qquad k'=2n+50-k,\qquad Q=K_{k'},\qquad m=2K_{k'-1}.
\]
As $k<n$, $k'\ge n+51$ and $k'-1\ge1$.

\emph{Step 1: the data.} Let $y_P$ $(P\in\mathcal P_J)$ be the assignments of length $j+1$ of $\mathcal B_{k,j+1}(\mathbf T)$, with the set $B^{(1)}$ of (B1), and $y'_P$ those of length $j$ of $\mathcal B_{k,j}(\mathbf T)$, with the set $B^{(2)}$; $|B^{(1)}|,|B^{(2)}|\le\varsigma|\mathcal P_J|$. By Lemma~\ref{sc:inp:triple}, let $y_{4,P}$ be a $\theta$-triple of $(y_P,y'_P)$.

Let $(X,Y,(g_v)_v)$ be a shear box for $(Q,K_1)$ (Definition~\ref{sc:def:box}; $Q>K_1$ by Lemma~\ref{sa:lem:num}(4)), and $Z=g_6\cdot X$.

\emph{Step 2: the lifts at $X$ and $Y$.} By Lemma~\ref{sc:lem:rint}, $[X]$ and $[Y]$ are random integers depending on finite sets with $|[X]|\le Q=K_{2n+50-k}$, $|[Y]|\le K_1\le K_{2n+50-k}$, and with reductions modulo $P^n$ of closeness $2J^{-5}$ at every $P\in\mathcal P_J$. (B2) of $\mathcal B_{k,j+1}(\mathbf T)$ for $V=[X]$ and of $\mathcal B_{k,j}(\mathbf T)$ for $V=[Y]$ gives rational filtrations $v,v'$ with mean $0$, ranges at most $R$ and degrees at most $D$, and sets $B_1,B_2$ as in Proposition~\ref{sc:inp:tlift}, with error $e$.

By Lemma~\ref{sc:lem:num}(1), $3R\le l^2$, $3D\le J$, $30\le e$, and $\theta\le2l$, $2\le k'\le2n+50$. Proposition~\ref{sc:inp:tlift} gives $u$, $(b_P)_P$ and $B_3$, $|B_3|\le(2\varsigma+l^{-1})|\mathcal P_J|$, with (1)--(3) there.

\emph{Step 3: source data.} Let $P\in\mathcal P_J$, $p=P$, and $b'_P=N_\eta\cdot b_P\in\mathcal C_Z$ ($g$ commutes with $N_\eta\cdot$). $Z$ is uniform modulo $Q$ and depends on a finite set. By Lemma~\ref{sa:lem:adm}(3) and Lemma~\ref{sa:lem:num}(4),(5) and Lemma~\ref{sa:lem:adm}(1),
\[
 2p^{j+1}\le2p^n\le2K_1\le m,\qquad mJ^5\le2K_{k'-1}J^{45}\le K_{k'}=Q,\qquad \log Q\le\log K_{3n+51}\le t^2\le J .
\]
So $(Z,Z,b_P)$ and $(Z,Z,b'_P)$ are source data at $(P,j+1,Q,m)$, and $p^n\le m$. By Lemma~\ref{zc:lem:Y}, let $Y_P$ be a projected assignment for $(Z,Z,b'_P)$ and $l$.

\emph{Step 4: the good primes for the lift.} Let $P\in\mathcal P_J\smallsetminus B_3$. By Proposition~\ref{sc:inp:tlift}(3), Proposition~\ref{sc:prop:source} applies to $(X,a,y,e)=(Z,b_P,y_{4,P},12e)$ at $(P,j+1,Q,m)$; we use it with $\varrho=N_\eta$. By (1) there, $(Z,Z,b'_P)$ satisfies the translation estimate with error $24N_\eta e$.

As in Step~2 of the proof of Proposition~\ref{sa:inp:zero}, with $N_\eta$ in place of $\varpi$: $(N_\eta\cdot u)_P=N_\eta\cdot u_P$ (rules before Lemma~\ref{ib:lem:boxQ}), $\varphi_{P*}(N_\eta\cdot b_P)=N_\eta\cdot\varphi_{P*}(b_P)$ (Lemma~\ref{rp:lem:monotone}), so by ($\Phi$1) and Proposition~\ref{sc:inp:tlift}(1), $\operatorname{dist}((N_\eta\cdot u)_P,\varphi_{P*}(b'_P))=N_\eta\operatorname{dist}(u_P,\varphi_{P*}(b_P))\le7N_\eta e$.

\emph{Step 5: the rational lift.} $N_\eta\cdot u$ is a rational filtration with mean $0$, range at most $N_\eta(6R+4lt^2)\le l^2$ and $\deg_\Q(N_\eta\cdot u)\le N_\eta(6D+2l^{255})\le J$ (Lemma~\ref{sc:lem:num}(2)). Proposition~\ref{zc:inp:lift} with $k=k'-1\in[1,2n+50]$ (so $2K_k=m$), $j+1$ for $j$, $Q=K_{k'}\le K_{3n+51}=q_0$ ($K_i=D_\ast^i+2$, $D_\ast\ge1$, $k'\le3n+51$), $(Z,X)=(Z,Z)$, $v=N_\eta\cdot u$, $b_P=b'_P$, $Y_P$, $B_2=B_3$, $\varsigma'=2\varsigma+l^{-1}$, error $7N_\eta e$ and $\delta=24N_\eta e$ (Steps~3, 4) gives:
\begin{enumerate}
\item[(a)] $B_4\subseteq\mathcal P_J$, $|B_4|\le(2\varsigma+4l^{-1})|\mathcal P_J|$, with $\|P_\ast(Y_P(E))\|\le\nu$ for $P\notin B_4$, $E\in\mathfrak E^{(j+1)}_P$;
\item[(b)] for every random integer $V$ depending on a finite set, with $|V|\le K_{k'-1}=K_{2n+50-(k+1)}$ and a reduction modulo $P^n$ of closeness $2J^{-5}$ at every $P$, a rational filtration $u_V$ with mean $0$, range at most $N_\eta(6R+4lt^2)+lt^2+2$ and $\deg_\Q u_V\le N_\eta(6D+2l^{255})+l^{138}$, and $B_5$ with $|B_5|\le(2\varsigma+3l^{-1})|\mathcal P_J|$ and $\operatorname{dist}((u_V)_P,\varphi_{P*}(Y_P(E^{[j+1]})))\le\nu-1$ for $P\notin B_5$ and every $J^{-4}$-reduction $E$ of $V$ modulo $P^n$.
\end{enumerate}

\emph{Step 6: (B2) of $\mathcal B_{k+1,j+1}(\mathbf T)$.} We take the assignments $Y_P$. In (b), by Lemma~\ref{sc:lem:num}(3),(4),(6): range at most $6\Theta^{k+1}lt^2$, $\deg_\Q u_V\le3\Theta^{k+1}l^{255}$, $|B_5|\le9\Theta^{k+1}\rho|\mathcal P_J|$ and $\nu-1\le e_{k+1}$. As $E^{[j+1]}=E\bmod P^{j+1}$, this is (B2) with $u=u_V$, $B'=B_5$.

\emph{Step 7: the exceptional set of (B1).} Put $B=B^{(1)}\cup B^{(2)}\cup B_3\cup B_4$; by Lemma~\ref{sc:lem:num}(4), $|B|\le(2\varsigma+(2\varsigma+l^{-1})+(2\varsigma+4l^{-1}))|\mathcal P_J|\le9\Theta^{k+1}\rho|\mathcal P_J|$. Let $P\in\mathcal P_J\smallsetminus B$, $p=P$. By (a) and Lemma~\ref{sc:lem:num}(6), $\|P_\ast(Y_P(E))\|\le\nu\le2e_{k+1}$. By (B1) of the two hypotheses,
\begin{equation}\label{sc:eq:B1old}
 l\cdot G^0_{P,j+1}\preceq_dy_P\preceq_dl\cdot H_{P,k,j+1},\qquad l\cdot G^0_{P,j}\preceq_dy'_P\preceq_dl\cdot H_{P,k,j},
\end{equation}
and by Proposition~\ref{sc:inp:tlift}(2), Lemma~\ref{sc:inp:fb} applies with $\pi=19e$ and $D=6d+2\sqrt{20lt\cdot19e}=D'$.

\emph{Step 8: the lower relation.} Let $q_-$ be as in Proposition~\ref{sc:inp:low}. By \eqref{sc:eq:B1old} and Lemma~\ref{sc:inp:fb} for the comparison triple $(G^0_{P,j+1},G^0_{P,j},q_-)$, $q_-\preceq_{D'}y_{4,P}$; multiplying by $N_\eta$ (($\Phi$1), Lemma~\ref{ex:lem:basic}(1)), $N_\eta\cdot q_-\preceq_{N_\eta D'}N_\eta\cdot y_{4,P}$.

The assignment $r=l\cdot G^0_{P,j+1}$ is equivariant and centred, $N_\eta\cdot q_-$ is equivariant and centred (CT1), $N_\eta\cdot y_{4,P}$ is equivariant, and $r\preceq N_\eta\cdot q_-$; Lemma~\ref{sc:lem:comp} gives $r\preceq_{2N_\eta D'}N_\eta\cdot y_{4,P}$.

As $r\preceq l\cdot\mathfrak p$ (Lemma~\ref{sa:lem:ladder}(2) with $\varrho=l$), Proposition~\ref{sc:prop:source}(2) with $c=2N_\eta D'$ shows that $(Z,Z,b'_P)$ satisfies the shear estimate for $r$ with error $2N_\eta D'+24N_\eta e+1$.

Lemma~\ref{zc:lem:lower} for the source datum $(Z,Z,b'_P)$ at $(P,j+1,Q,m)$ and $Y_P$ gives, with Lemma~\ref{sc:lem:num}(5),
\[
 l\cdot G^0_{P,j+1}\preceq_{2N_\eta D'+24N_\eta e+2}Y_P,\qquad\text{so}\qquad l\cdot G^0_{P,j+1}\preceq_{\delta_{k+1}}Y_P .
\]

\emph{Step 9: the upper relation.} Let $q_+$ be as in Proposition~\ref{s4:prop:high}. By \eqref{sc:eq:B1old} and Lemma~\ref{sc:inp:fb} for the comparison triple $(H_{P,k,j+1},H_{P,k,j},q_+)$, $y_{4,P}\preceq_{D'}q_+$. Proposition~\ref{sc:prop:source}(3) with $(b,\varrho)=(D',N_\eta)$ shows that $(Z,Z,b'_P)$ satisfies the upper shear estimate for $N_\eta\cdot q_+$ with error $N_\eta(D'+24e)$ and bound $m$.

The assignment $N_\eta\cdot q_+$ is equivariant and centred, and $q_+\preceq R_l\cdot\mathfrak p$ (CT2); by Lemma~\ref{sc:lem:norm}, $(j+1)\log p\le n\log p\le t^2$ (Lemma~\ref{sa:lem:adm}(1)) and $R_l\le2l$,
\[
 \|N_\eta\cdot q_+(E)\|\le N_\eta R_l\sqrt{(j+1)\log p}\le2N_\eta lt\qquad(E\in\mathfrak E^{(j+1)}_P).
\]
With $\mathcal K_l(N_\eta\cdot q_+)$ equivariant and centred (Proposition~\ref{s4:prop:high}) and Step~7, Proposition~\ref{sc:prop:upK} with $\varrho=N_\eta\ge1$ and $q=N_\eta\cdot q_+$ gives $Y_P\preceq_{d_+}\mathcal K_l(N_\eta\cdot q_+)$, $d_+=N_\eta(D'+24e)+1+2\sqrt{6N_\eta lt\nu}$.

The assignment $l\cdot H_{P,k+1,j+1}$ is equivariant: for $k=j$ it is $l\cdot G^1_{P,j+1}$ ((L1)); for $k<j$, $H_{P,k+1,j+1}$ is the first member of the comparison triple of Proposition~\ref{s4:prop:high} for $(k+1,j)$ (CT1).

As $\mathcal K_l(N_\eta\cdot q_+)\preceq l\cdot H_{P,k+1,j+1}$, Lemma~\ref{sc:lem:comp} ($Y_P$ is equivariant) and Lemma~\ref{sc:lem:num}(5) give
\[
 Y_P\preceq_{2d_+}l\cdot H_{P,k+1,j+1},\qquad\text{so}\qquad Y_P\preceq_{\delta_{k+1}}l\cdot H_{P,k+1,j+1} .
\]
Steps~7--9 give (B1) of $\mathcal B_{k+1,j+1}(\mathbf T)$ with the assignments $Y_P$ and the set $B$; with Step~6 this is $\mathcal B_{k+1,j+1}(\mathbf T)$.
\end{proof}

\clearpage
\paperpart{Construction of the characteristic-zero model}\label{part:model}
\medskip\noindent We pass from a pre-model over $\Q$ to the local lattices and reductions of Definition~\ref{c0:def:char0data}. The normalization by $[F:\Q]$ is needed when relative lengths are summed over the primes.

\section{Assembly of the characteristic-zero model}\label{ss:model}
\sectionopening{We prove the parts of Proposition~\ref{c0:prop:model} of \S\ref{c0:sss:res} other than the invariance of the degree and (H0), which are proved there (the invariance by Proposition~\ref{c0:prop:degQinv} of \S\ref{c0:sss:model}): we assemble the rational model from functional data, and we reduce the Frobenius identity \eqref{c0:eq:frob} to a general statement on base change of length categories. In \S\ref{md:sss:basis} we construct the matrix $C$ of Definition~\ref{c0:def:nfmodel}(5) with the bound required in Proposition~\ref{c0:prop:model}(2), by the geometry of numbers in $(F\otimes\R)^2$; the reduced bases and the triangular reduction are those of \S\ref{ssec:covering} and \S\ref{ea:sss:coords}. In \S\ref{md:sss:hom} we define the group $\mathcal G$ of (iii) before Proposition~\ref{inp:qchar0} and prove the homogeneity properties (H1), (H2). In \S\ref{md:sss:nf} we describe the number field layer: clause (2) of Proposition~\ref{c0:prop:model} refers to Definition~\ref{c0:def:char0data}, a specification of the data of Proposition~\ref{inp:engchar0}, and the boundedness of the atoms is the item (At) of Proposition~\ref{inp:engchar0}. In \S\ref{md:sss:frob} we show that reductions which are base changes from $\F_P$ satisfy the Frobenius identity \eqref{c0:eq:frob}, and that every rational model can be modified to have such reductions (Proposition~\ref{md:prop:frob}), given the existence of base changes (Proposition~\ref{md:inp:bc}, proved in \S\ref{md:sss:bcproof} with the completion of length categories, Proposition~\ref{md:inp:compl} in \S\ref{md:sss:compl}). In \S\ref{md:sss:lat} we define lattice categories and prove the calculus of their pure objects (Proposition~\ref{md:inp:latcalc}); in \S\ref{md:sss:fdata} we define functional data and prove their realization at every prime by a lattice category (Proposition~\ref{md:inp:realD}); from these we construct the integral objects (\S\ref{md:sss:int}), derive the column bound from the star inequality (\S\ref{md:sss:col}), construct the reductions through the special fibre (\S\ref{md:sss:red}) and assemble the rational model (Theorem~\ref{md:thm:ratmodel}, \S\ref{md:sss:asm}).}

\subsection{A basis of \texorpdfstring{$\OO_F\times\OO_F$}{OF x OF} with small multiplication matrices}\label{md:sss:basis}
We prove the following proposition. It gives the matrix $C$ of Definition~\ref{c0:def:nfmodel}(5) used in Proposition~\ref{c0:prop:model}(2), and through it the bound for $\log|t^C|$ in \S\ref{ss:building}.

\begin{proposition}\label{md:prop:basis}
Let $F$ be a number field of degree $d$. There is a $\Z$-basis $e_1,\dots,e_{2d}$ of $\OO_F\times\OO_F$ such that, for every $a\in\OO_F$,
\begin{equation}\label{md:eq:basis}
 a\,e_j=\sum_{i=1}^{2d}c_{ij}(a)\,e_i,\qquad |c_{ij}(a)|\le e^{8(1+\log d)^2}\,\overline{|a|}\qquad(1\le i,j\le2d).
\end{equation}
Equivalently, let $\varepsilon_1,\dots,\varepsilon_{2d}$ be the basis $(\omega_1,0),\dots,(\omega_d,0),(0,\omega_1),\dots,(0,\omega_d)$ and let $C\in GL_{2d}(\Z)$ be defined by $\varepsilon_k=\sum_iC_{ik}e_i$. Then $C(\mathrm L_a\oplus\mathrm L_a)C^{-1}=(c_{ij}(a))_{i,j}$, so every entry of $C(\mathrm L_a\oplus\mathrm L_a)C^{-1}$ has absolute value at most $e^{8(1+\log d)^2}\,\overline{|a|}$.
\end{proposition}

The equivalence is the change of basis: with $E=C^{-1}$, $e_j=\sum_kE_{kj}\varepsilon_k$, and $a\varepsilon_k=\sum_l(\mathrm L_a\oplus\mathrm L_a)_{lk}\varepsilon_l$ by the definition of $\mathrm L_a$ in \S\ref{c0:sss:res}, so
\[
 a\,e_j=\sum_l\bigl((\mathrm L_a\oplus\mathrm L_a)E\bigr)_{lj}\varepsilon_l=\sum_i\bigl(C(\mathrm L_a\oplus\mathrm L_a)C^{-1}\bigr)_{ij}e_i .
\]

\emph{Notation.} Let $F_\R=\prod_{v\mid\infty}F_v=\R^{r_1}\times\mathbb C^{r_2}$, with componentwise product, the Euclidean norm $\|y\|^2=\sum_v|y_v|^2$ of \S\ref{ssec:covering} (each complex place counted once), the inner product $\langle y,z\rangle=\sum_v\operatorname{Re}(y_v\bar z_v)$, and Lebesgue measure $\operatorname{vol}$ on $\R^{r_1}\times\mathbb C^{r_2}=\R^d$.

Let $\sigma:F\to F_\R$ be the diagonal embedding; for $y\in F_\R$ and $a\in F$ we write $y+a$, $ya$ for $y+\sigma(a)$, $y\sigma(a)$, and $|a|_v=|\sigma(a)_v|$. Multiplication by $z\in F_\R$ with all $z_v\ne0$ multiplies $\operatorname{vol}$ by $\prod_v|z_v|^{m_v}$; for $z=\sigma(a)$ this is $|N_{F/\Q}a|$. For a nonzero fractional ideal $I$, $\sigma(I)$ is a lattice of covolume $N(I)V_F$, where
\begin{equation}\label{md:eq:covol}
 V_F=\operatorname{covol}\sigma(\OO_F)=2^{-r_2}|D_F|^{1/2},\qquad V_F^2\,4^{r_2}=|D_F| .
\end{equation}
Fix a bounded fundamental parallelepiped $\mathcal P$ of $\sigma(\OO_F)$, so $\operatorname{vol}(\mathcal P)=V_F$. Put $B_r=\{y\in F_\R:|y_v|<r\ \forall v\}$, so that
\begin{equation}\label{md:eq:ball}
 \operatorname{vol}(B_r)=c_Fr^d,\qquad c_F=2^{r_1}\pi^{r_2}.
\end{equation}
The trace form is $T(y,z)=\sum_vm_v\operatorname{Re}(y_vz_v)$; then $T(\sigma a,\sigma b)=\operatorname{Tr}_{F/\Q}(ab)$, $T(y,xz)=T(xy,z)$, and $\langle y,z\rangle=T(y^\dagger,z)$ with $y^\dagger_v=\bar y_v/m_v$, so $\|y^\dagger\|\le\|y\|$. Let $\mathfrak D_F^{-1}=\{\alpha\in F:\operatorname{Tr}_{F/\Q}(\alpha\OO_F)\subseteq\Z\}$ be the inverse different; $N(\mathfrak D_F^{-1})=|D_F|^{-1}$. For a nonzero fractional ideal $I$ put
\[
 \kappa_I=\bigl(|D_F|^{1/2}N(I)\bigr)^{1/d},\qquad\text{so}\quad \kappa_{\OO_F}=|D_F|^{1/(2d)},\quad \kappa_{\mathfrak D_F^{-1}}=|D_F|^{-1/(2d)} .
\]

\begin{definition}\label{md:def:wide}
Let $x\in F_\R$, $\varepsilon>0$ and $I$ a nonzero fractional ideal. Then $x$ is \emph{$\varepsilon$-wide for $I$} if
\[
 \max_{v\mid\infty}\max\bigl(\varepsilon|a|_v,\ \varepsilon^{-1}|b+xa|_v\bigr)\ge\frac{\kappa_I}6\qquad\text{for all }(a,b)\in I^2\setminus\{(0,0)\}.
\]
The \emph{bad set} $\mathcal B_\varepsilon(I)$ is the set of $x\in F_\R$ for which some $a\in I\setminus\{0\}$, $b\in I$ satisfy $\varepsilon|a|_v<\kappa_I/6$ and $|b+xa|_v<\varepsilon\kappa_I/6$ for all $v\mid\infty$.
\end{definition}

The set $\mathcal B_\varepsilon(I)$ is a countable union of open sets, hence measurable.

\begin{lemma}\label{md:lem:shift}
Let $I$ be a nonzero fractional ideal, $0\ne a\in I$ and $s\subseteq F_\R$ measurable. Then
\[
 N(I)\cdot\operatorname{vol}\bigl(\{x\in\mathcal P:\ (\sigma(I)+xa)\cap s\ne\varnothing\}\bigr)\le\operatorname{vol}(s).
\]
\end{lemma}

\begin{proof}
Put $L=\sigma(a^{-1}I)$ and $T=\sigma(a)^{-1}s$. Since $a\in I$, $\OO_F\subseteq a^{-1}I$, so $\sigma(\OO_F)\subseteq L$, and $\sigma(I)\sigma(a)^{-1}=L$. Hence
\[
 \{x:(\sigma(I)+xa)\cap s\ne\varnothing\}=T+L .
\]
The indicator $f$ of $T+L$ is $L$-periodic, hence $\sigma(\OO_F)$-periodic. Let $\mathcal P_L$ be a fundamental domain of $L$. Integrating over the tori $F_\R/\sigma(\OO_F)\to F_\R/L$, a covering of degree $[L:\sigma(\OO_F)]=V_F/\operatorname{covol}(L)$,
\[
 \begin{aligned}
 \int_{\mathcal P}f&=\frac{V_F}{\operatorname{covol}(L)}\int_{\mathcal P_L}f\le\frac{V_F}{\operatorname{covol}(L)}\sum_{l\in L}\operatorname{vol}\bigl(\mathcal P_L\cap(T+l)\bigr)\\
 &=\frac{V_F}{\operatorname{covol}(L)}\sum_{l\in L}\operatorname{vol}\bigl((\mathcal P_L-l)\cap T\bigr)=\frac{V_F\operatorname{vol}(T)}{\operatorname{covol}(L)} .
 \end{aligned}
\]
Here $\operatorname{covol}(L)=N(a^{-1}I)V_F=|N_{F/\Q}a|^{-1}N(I)V_F$ and $\operatorname{vol}(T)=|N_{F/\Q}a|^{-1}\operatorname{vol}(s)$. Hence $\int_{\mathcal P}f\le\operatorname{vol}(s)/N(I)$.
\end{proof}

\begin{lemma}\label{md:lem:count}
Let $I$ be a nonzero fractional ideal and $A_R=\{a\in I\setminus\{0\}:|a|_v<R\ \forall v\}$. There is $R_I>0$ with
\[
 |A_R|\,N(I)\,V_F\le2c_FR^d\qquad(R\ge R_I).
\]
\end{lemma}

\begin{proof}
Let $\mathcal P_I$ be a bounded fundamental parallelepiped of $\sigma(I)$, contained in $B_{r_I}$. The translates $\sigma(a)+\mathcal P_I$, $a\in A_R$, are disjoint and contained in $B_{R+r_I}$. By \eqref{md:eq:ball}, $|A_R|N(I)V_F\le c_F(R+r_I)^d\le2c_FR^d$ as soon as $(1+r_I/R)^d\le2$.
\end{proof}

\begin{lemma}\label{md:lem:bad}
Let $I$ be a nonzero fractional ideal. There is $\varepsilon_I>0$ such that $2\operatorname{vol}(\mathcal B_\varepsilon(I)\cap\mathcal P)<V_F$ for $0<\varepsilon\le\varepsilon_I$.
\end{lemma}

\begin{proof}
Put $\rho_I=\kappa_I/6$, $\varepsilon_I=\rho_I/R_I$ with $R_I$ of Lemma~\ref{md:lem:count}, and for $\varepsilon\le\varepsilon_I$ put $R=\rho_I/\varepsilon\ge R_I$. If $x\in\mathcal B_\varepsilon(I)$ with parameters $(a,b)$, then $a\in A_R$ and $\sigma(b)+xa\in B_{\varepsilon\rho_I}$. Hence, with $m=\operatorname{vol}(\mathcal B_\varepsilon(I)\cap\mathcal P)$, Lemmas~\ref{md:lem:shift}, \ref{md:lem:count} and \eqref{md:eq:ball} give
\[
 N(I)\,m\le\sum_{a\in A_R}N(I)\operatorname{vol}\bigl(\{x\in\mathcal P:(\sigma(I)+xa)\cap B_{\varepsilon\rho_I}\ne\varnothing\}\bigr)\le|A_R|\,c_F(\varepsilon\rho_I)^d\le\frac{2c_F^2\rho_I^{2d}}{N(I)V_F} .
\]
By the definition of $\kappa_I$, $36^d\rho_I^{2d}=\kappa_I^{2d}=|D_F|N(I)^2$. With \eqref{md:eq:covol},
\[
 m\le\frac{2c_F^2|D_F|}{36^dV_F}=\frac{2c_F^2\,4^{r_2}\,V_F}{36^d} .
\]
Finally $c_F^2\,4^{r_2}=4^{r_1}(4\pi^2)^{r_2}\le4^{r_1}40^{r_2}$ and, as $r_1+r_2\ge1$,
\[
 36^d=36^{r_1}1296^{r_2}\ge(4^{r_1}40^{r_2})(9^{r_1}32^{r_2})\ge9\cdot4^{r_1}40^{r_2}>4c_F^2\,4^{r_2} .
\]
Hence $2m<V_F$.
\end{proof}

\begin{lemma}\label{md:lem:wide}
There are $x\in F_\R$ and $\varepsilon>0$ such that $x$ is $\varepsilon$-wide for $\OO_F$ and for $\mathfrak D_F^{-1}$.
\end{lemma}

\begin{proof}
Let $\varepsilon=\min(\varepsilon_{\OO_F},\varepsilon_{\mathfrak D_F^{-1}},6|D_F|^{-1/(2d)})$. By Lemma~\ref{md:lem:bad},
\[
 \operatorname{vol}\bigl((\mathcal B_\varepsilon(\OO_F)\cup\mathcal B_\varepsilon(\mathfrak D_F^{-1}))\cap\mathcal P\bigr)<V_F=\operatorname{vol}(\mathcal P),
\]
so there is $x\in\mathcal P$ outside both bad sets. Let
\[
 J\in\{\OO_F,\mathfrak D_F^{-1}\},\qquad (a,b)\in J^2\setminus\{(0,0)\}.
\]
If $a\ne0$, the inequality of Definition~\ref{md:def:wide} holds since $x\notin\mathcal B_\varepsilon(J)$. If $a=0$, then $b\ne0$, $b\OO_F\subseteq J$ and
\begin{gather*}
 \max_v|b|_v^d\ge\prod_v|b|_v^{m_v}=|N_{F/\Q}b|=N(b\OO_F)\ge N(J),\\ \max_v\frac{|b|_v}\varepsilon\ge\frac{N(J)^{1/d}}\varepsilon\ge\frac{|D_F|^{\frac1{2d}}N(J)^{\frac1d}}6=\frac{\kappa_J}6 .
\end{gather*}
\end{proof}

Let $x,\varepsilon$ be as in Lemma~\ref{md:lem:wide}. Let $E=F_\R\times F_\R$ with $\|(y_1,y_2)\|^2=\|y_1\|^2+\|y_2\|^2$, a Euclidean space of dimension $n=2d$, and define the $\R$-linear bijection
\[
 \Psi:F_\R\times F_\R\to E,\qquad \Psi(u,w)=\bigl(\varepsilon u,\ \varepsilon^{-1}(w+xu)\bigr),\qquad \Psi(a,b)=\Psi(\sigma a,\sigma b)\ \ (a,b\in F).
\]
Then $\Lambda=\Psi(\OO_F\times\OO_F)$ is a lattice of rank $n$ in $E$. Put
\[
 \rho=6|D_F|^{-1/(2d)},\qquad \rho'=6|D_F|^{1/(2d)},\qquad \rho\rho'=36 .
\]

\begin{lemma}\label{md:lem:twisted}
\begin{enumerate}
\item $\|z\|\ge1/\rho$ for $0\ne z\in\Lambda$.
\item $\|y\|\ge1/\rho'$ for $0\ne y\in\Lambda^*=\{y\in E:\langle y,\Lambda\rangle\subseteq\Z\}$.
\item $\|\Psi(ca,cb)\|\le\overline{|c|}\,\|\Psi(a,b)\|$ for $c\in\OO_F$ and $a,b\in F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $(y_1,y_2)\in E$ and every $v$, $|y_{1,v}|,|y_{2,v}|\le\|(y_1,y_2)\|$. Hence, for $z=\Psi(a,b)\ne0$,
\[
 \|z\|\ge\max_v\max\bigl(\varepsilon|a|_v,\varepsilon^{-1}|b+xa|_v\bigr)\ge\frac{\kappa_{\OO_F}}6=\frac1\rho .
\]

(2) Let $\omega_1,\dots,\omega_d$ be a $\Z$-basis of $\OO_F$ and $\omega_1^\vee,\dots,\omega_d^\vee$ the dual basis for $\operatorname{Tr}_{F/\Q}$, a $\Z$-basis of $\mathfrak D_F^{-1}$. If $u\in F_\R$ and $T(u,\sigma b)\in\Z$ for all $b\in\OO_F$, then $\alpha=\sum_jT(u,\sigma\omega_j)\omega_j^\vee\in\mathfrak D_F^{-1}$ and $T(u-\sigma\alpha,\sigma\omega_j)=0$ for all $j$; as the $\sigma(\omega_j)$ span $F_\R$ over $\R$ and $T$ is nondegenerate, $u=\sigma(\alpha)$.

Let $0\ne y=(y_1,y_2)\in\Lambda^*$. For $a,b\in\OO_F$,
\[
 \langle y,\Psi(a,b)\rangle=T\bigl(y_1^\dagger,\varepsilon\sigma a\bigr)+T\bigl(y_2^\dagger,\varepsilon^{-1}(\sigma b+x\sigma a)\bigr)=T\bigl(\varepsilon y_1^\dagger+\varepsilon^{-1}xy_2^\dagger,\sigma a\bigr)+T\bigl(\varepsilon^{-1}y_2^\dagger,\sigma b\bigr)\in\Z .
\]
Taking $a=0$, resp.\ $b=0$, the preceding paragraph gives $\alpha,\beta\in\mathfrak D_F^{-1}$ with
\[
 y_2^\dagger=\varepsilon\sigma(\alpha),\qquad y_1^\dagger=\varepsilon^{-1}\bigl(\sigma(\beta)-x\sigma(\alpha)\bigr),\qquad\text{so}\qquad \Psi(-\alpha,\beta)=(-y_2^\dagger,\ y_1^\dagger) .
\]
As $y\ne0$, $(\alpha,\beta)\ne(0,0)$. By $\|u^\dagger\|\le\|u\|$ and the bound of (1) for the pair $(a,b)=(-\alpha,\beta)\in(\mathfrak D_F^{-1})^2\setminus\{(0,0)\}$, that is, $\|\Psi(-\alpha,\beta)\|\ge\max_v\max(\varepsilon|\alpha|_v,\varepsilon^{-1}|\beta-x\alpha|_v)\ge\kappa_{\mathfrak D_F^{-1}}/6$ since $x$ is $\varepsilon$-wide for $J=\mathfrak D_F^{-1}$ (Lemma~\ref{md:lem:wide}), and $\kappa_{\mathfrak D_F^{-1}}=|D_F|^{1/(2d)}N(\mathfrak D_F^{-1})^{1/d}=|D_F|^{-1/(2d)}$,
\[
 \|y\|\ge\bigl\|(y_2^\dagger,y_1^\dagger)\bigr\|=\|\Psi(-\alpha,\beta)\|\ge\frac{\kappa_{\mathfrak D_F^{-1}}}6=\frac{|D_F|^{-1/(2d)}}6=\frac1{\rho'} .
\]

(3) $\Psi(ca,cb)=\sigma(c)\Psi(a,b)$ componentwise, and $|c|_v\le\overline{|c|}$ for every $v$.
\end{proof}

\begin{lemma}\label{md:lem:reduced}
Let $\Lambda$ be a lattice of rank $n$ in a Euclidean space of dimension $n$, and let $b_1,\dots,b_n$ be a basis of $\Lambda$ constructed as in the proof of Lemma~\ref{lem:transference}: with $\pi_i$ the orthogonal projection onto $\langle b_1,\dots,b_{i-1}\rangle^\perp$, $b_i^*=\pi_ib_i$ is a shortest nonzero vector of $\pi_i\Lambda$. Let $\rho,\rho'>0$.
\begin{enumerate}
\item If $\|y\|\ge1/\rho'$ for every $0\ne y\in\Lambda^*$, then $\|b_i^*\|\le n\rho'$ for $1\le i\le n$.
\item For $1\le j\le i\le n$, $\log\|b_j^*\|-\log\|b_i^*\|\le(\log n)^2+2\log n$.
\item If $\|z\|\ge1/\rho$ for every $0\ne z\in\Lambda$, then $\|b_i^*\|\ge\rho^{-1}e^{-(\log n)^2-2\log n}$ for $1\le i\le n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is the second step of the proof of Lemma~\ref{lem:transference}, with $d$ replaced by $n$; it uses only that $b_i^*$ is a shortest nonzero vector of $\pi_i\Lambda$ and Minkowski's theorem for $\pi_i\Lambda$ and its dual. (2) is the proof of Lemma~\ref{ea:lem:GSlower}, which uses only the same two facts, with $m=i-j+1\le n$ and $g$ increasing on $[1,\infty)$. (3) follows from (2) with $j=1$, as $\|b_1^*\|=\|b_1\|\ge1/\rho$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{md:prop:basis}]
\emph{The case $d=1$.} Then $\OO_F=\Z$; take $e_1=(1,0)$, $e_2=(0,1)$. Then
\[
 c_{ij}(a)=a\,[i=j],\qquad |a|=\overline{|a|}\le e^8\overline{|a|}.
\]

\emph{The case $d\ge2$.} Let $x,\varepsilon,\Psi,\Lambda,\rho,\rho'$ be as above, $n=2d$, $L=\log n$ and $c(n)=n^{\lceil\log_2n\rceil}$. Let $b_1,\dots,b_n$ be a basis of $\Lambda$ as in Lemma~\ref{md:lem:reduced}, write $b_i=\sum_kM_{ik}b_k^*$ with $M$ lower unitriangular, take $U$ from Lemma~\ref{ea:lem:triangular} for $M$, and put
\[
 M'=UM,\qquad b'_i=\sum_jU_{ij}b_j=\sum_kM'_{ik}b_k^*,\qquad e_i=\Psi^{-1}(b'_i)\in\OO_F\times\OO_F .
\]
Since $U$ is unimodular and $\Psi$ is injective, $e_1,\dots,e_n$ is a $\Z$-basis of $\OO_F\times\OO_F$. By Lemmas~\ref{md:lem:twisted} and~\ref{md:lem:reduced}, for all $k$,
\begin{equation}\label{md:eq:GS}
 \rho^{-1}e^{-L^2-2L}\le\|b_k^*\|\le n\rho' .
\end{equation}

\emph{Basis vectors.} The entries of $M'$ are at most $c(n)$, so by orthogonality of the $b_k^*$ and \eqref{md:eq:GS},
\[
 \|b'_j\|^2=\sum_kM_{jk}'^2\|b_k^*\|^2\le n\,c(n)^2(n\rho')^2,\qquad \|b'_j\|\le n^{3/2}c(n)\rho' .
\]

\emph{Coordinates.} Let $a\in\OO_F$,
\[
 z=\Psi(ae_j)=\sum_ic_{ij}(a)b'_i=\sum_k\xi_kb_k^*.
\]
Then $\xi=M'^{\top}c_{\cdot j}(a)$, so $c_{\cdot j}(a)=(M'^{-1})^{\top}\xi$, and the entries of $M'^{-1}$ are at most $c(n)$. By Lemma~\ref{md:lem:twisted}(3), \eqref{md:eq:GS} and $\rho\rho'=36$,
\[
 |\xi_k|=\frac{|\langle z,b_k^*\rangle|}{\|b_k^*\|^2}\le\frac{\|z\|}{\|b_k^*\|}\le\rho e^{L^2+2L}\,\overline{|a|}\,\|b'_j\|,\qquad |c_{ij}(a)|\le n\,c(n)\max_k|\xi_k| ,
\]
hence $|c_{ij}(a)|\le36\,n^{5/2}c(n)^2e^{L^2+2L}\,\overline{|a|}$.

\emph{Numerics.} Put $l=\log d\ge\log2$, so $L=\log2+l$. As $\lceil\log_2n\rceil\le1+L/\log2\le1+\frac32L$,
\[
 \log\bigl(36\,n^{5/2}c(n)^2e^{L^2+2L}\bigr)\le\log36+\tfrac52L+2L+3L^2+L^2+2L=\log36+\tfrac{13}2L+4L^2\le10.1+12.1\,l+4l^2,
\]
using $\log36\le3.59$, $\frac{13}2\log2\le4.51$, $4(\log2)^2\le1.93$ and $8\log2\le5.55$. Finally
\[
 8(1+l)^2-(10.1+12.1\,l+4l^2)=4l^2+3.9\,l-2.1\ge4(0.69)^2+3.9\cdot0.69-2.1>0 .
\]
Hence $|c_{ij}(a)|\le e^{8(1+\log d)^2}\overline{|a|}$.
\end{proof}

\subsection{The group \texorpdfstring{$\mathcal G$}{G} and the homogeneity of \texorpdfstring{$(\Omega,\mathcal G)$}{(Omega,G)}}\label{md:sss:hom}
We define the group $\mathcal G$ of (iii) before Proposition~\ref{inp:qchar0} and prove the homogeneity properties (H1) and (H2) of Proposition~\ref{c0:prop:model}, which are used in \S\ref{c0:sss:q}. Let $\Omega=\prod_{(a,b)\in\N^2}\{0,\dots,a+1\}$ be the probability space of \S\ref{sssec:engproof}. For a finite set $U\subset\N^2$ put $\Omega(U)=\prod_{i\in U}\{0,\dots,i_1+1\}$ $(i=(i_1,i_2))$ and write $\omega|_U\in\Omega(U)$ for the restriction of $\omega\in\Omega$.

\begin{definition}\label{md:def:G}
A bijection $g:\Omega\to\Omega$ \emph{acts through} a finite set $U\subset\N^2$ if $\omega_i(g\omega)=\omega_i(\omega)$ for $i\notin U$ and $(g\omega)|_U$ depends only on $\omega|_U$. The group $\mathcal G$ is the set of bijections of $\Omega$ that act through some finite set; it acts on random variables by $g\cdot Y=Y\circ g^{-1}$.
\end{definition}

\begin{lemma}\label{md:lem:G}
\begin{enumerate}
\item If $g$ acts through $U$, there is a bijection $g_U$ of $\Omega(U)$ with $(g\omega)|_U=g_U(\omega|_U)$; $g$ acts through every finite $U'\supseteq U$, $g^{-1}$ acts through $U$, and $g$ preserves the probability measure of $\Omega$.
\item $\mathcal G$ is a group of measure preserving bijections of $\Omega$, each determined by finitely many factors, as in (iii) before Proposition~\ref{inp:qchar0}.
\item If $Y$ depends on a finite set $U'$ and $g$ acts through $U$, then $g\cdot Y$ depends on $U\cup U'$ and has the law of $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\omega=(\omega|_U,r)$ with $r$ the remaining coordinates; then $g(\eta,r)=(g_U(\eta),r)$ for a map $g_U$ of $\Omega(U)$. As $g$ is bijective, so is $g_U$, and $g^{-1}(\eta,r)=(g_U^{-1}(\eta),r)$. For $U'\supseteq U$, $(g\omega)|_{U'}=(g_U(\omega|_U),\omega|_{U'\setminus U})$. The measure of $\Omega$ is the product of the uniform measure on the finite set $\Omega(U)$, which $g_U$ preserves, and the measure on the remaining factors, which $g$ fixes.

(2) If $g,g'$ act through $U,U'$, then by (1) both act through $U\cup U'$, and so do $gg'$ and $g^{-1}$; the identity acts through $\varnothing$.

(3) $(g\cdot Y)(\omega)=Y(g^{-1}\omega)$ is a function of $(g^{-1}\omega)|_{U'}$, hence of $\omega|_{U\cup U'}$ by (1); its law is that of $Y$, since $g^{-1}$ preserves the measure.
\end{proof}

\begin{lemma}\label{md:lem:hom}
Let $\Omega'\subset\N^2$ be finite.
\begin{enumerate}
\item[(H1)] For finite sets $U,U'\subset\N^2$ there are $g\in\mathcal G$ and a bijection $\sigma:U\setminus\Omega'\to K$ onto a set $K$ disjoint from $U\cup U'\cup\Omega'$, preserving the first index, such that $\omega_i(g\omega)=\omega_i(\omega)$ for $i\in\Omega'$ and $g\cdot V=V\circ\sigma^*$ for every $V$ depending on $U$, where $(\sigma^*\omega)_i=\omega_{\sigma(i)}$ for $i\in U\setminus\Omega'$ and $(\sigma^*\omega)_i=\omega_i$ otherwise.
\item[(H2)] If $(V_1,\dots,V_k)$ and $(V'_1,\dots,V'_k)$ depend on finite sets and have the same joint law, then there is $\gamma\in\mathcal G$ with $\gamma\cdot V_i=V'_i$ $(1\le i\le k)$.
\end{enumerate}
In particular, (H1) and (H2) of Proposition~\ref{c0:prop:model} hold, with $\Omega'=\Omega_{\mathbf I}\subset\N^2$ in (H1), the finite set of factors of \S\ref{c0:sss:q}.
\end{lemma}

\begin{proof}
(H1) Let $J=U\setminus\Omega'$, $B=1+\max\{i_2:i\in U\cup U'\cup\Omega'\}$ ($B=1$ if the set is empty), $\sigma(i_1,i_2)=(i_1,i_2+B)$ on $J$ and $K=\sigma(J)$. The second index of every element of $K$ is at least $B$, so $K\cap(U\cup U'\cup\Omega')=\varnothing$; in particular $J\cap K=\varnothing$.

Let $s$ be the involution of $\N^2$ equal to $\sigma$ on $J$, to $\sigma^{-1}$ on $K$ and to the identity elsewhere. It preserves the first index, so the factors $i$ and $s(i)$ of $\Omega$ coincide, and
\[
 (g\omega)_i=\omega_{s(i)}\qquad(i\in\N^2)
\]
defines a bijection $g=g^{-1}$ of $\Omega$ acting through $J\cup K$; thus $g\in\mathcal G$. For $i\in\Omega'$, $i\notin J\cup K$, so $\omega_i(g\omega)=\omega_i(\omega)$. If $V=f(\omega|_U)$, then $s(i)=\sigma(i)$ for $i\in J$ and $s(i)=i$ for $i\in U\cap\Omega'$, so
\[
 (g\cdot V)(\omega)=V(g\omega)=f\bigl((\omega_{s(i)})_{i\in U}\bigr)=V(\sigma^*\omega).
\]

(H2) Let $U$ be a finite set on which all $V_i,V'_i$ depend, and write $V=(V_i)_i=f(\omega|_U)$, $V'=(V'_i)_i=f'(\omega|_U)$. As $\omega|_U$ is uniform on $\Omega(U)$, equality of the joint laws gives
\[
 |f^{-1}(c)|=|\Omega(U)|\Pr(V=c)=|\Omega(U)|\Pr(V'=c)=|f'^{-1}(c)|\qquad\text{for every value }c .
\]
Choose bijections $f'^{-1}(c)\to f^{-1}(c)$; together they form a bijection $\pi$ of $\Omega(U)$ with $f\circ\pi=f'$. Let $\gamma$ act through $U$ with $\gamma_U=\pi^{-1}$. Then
\[
 (\gamma\cdot V)(\omega)=V(\gamma^{-1}\omega)=f(\pi(\omega|_U))=f'(\omega|_U)=V'(\omega).
\]
\end{proof}

\subsection{The number field layer}\label{md:sss:nf}
We describe the content of clause (2) of Proposition~\ref{c0:prop:model} and of (At) of Proposition~\ref{inp:engchar0}. Fix $C\in GL_{2d}(\Z)$ as in Proposition~\ref{md:prop:basis}. Given the rational model, clause (2) specifies the data of Proposition~\ref{inp:engchar0} as objects of Definition~\ref{c0:def:nfmodel}:
\[
 \begin{gathered}
 \mathfrak L=\mathcal D_F(\{1\}),\quad\lambda=\lambda_F,\quad\mathfrak L^{\rm st}=\mathrm{St}_F(\{1\}),\quad\deg=\deg_F,\\
 S_\ell=\operatorname{loc}_\ell(S),\quad a\,o_\ell=\mathrm L_a\operatorname{loc}_\ell(W_F),\quad A_P=\operatorname{red}_\tau(A),
 \end{gathered}
\]
with the relative length $d^{-1}\operatorname{rel}_\ell$ at $\ell$. With these, the defect $D_\ell$ of Definition~\ref{def:localstr} is
\[
 D_\ell(S,S')=d^{-1}\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(S+S'),\operatorname{loc}_\ell(S)+\operatorname{loc}_\ell(S')\bigr)=D^F_\ell(S,S'),
\]
the local defect of Definition~\ref{c0:def:nfmodel}(3). The only assertion of clause (2) beyond these definitions is the bound for $C(\mathrm L_a\oplus\mathrm L_a)C^{-1}$, which is Proposition~\ref{md:prop:basis}. The properties of these data used in \S\ref{sssec:engproof} are those of Proposition~\ref{inp:engchar0}, proved for them in \S\ref{c0:sss:locsys} and \S\ref{c0:sss:atoms}, and Lemmas~\ref{c0:lem:nfmodel}, \ref{c0:lem:locdef}, \ref{c0:lem:reddim}.

The item (At) of Proposition~\ref{inp:engchar0} (the atoms are steps of $(\rho_*,D_0)$-bounded filtrations) concerns the length datum and not the model.

The local objects behave as follows under matrices over $\OO_F$.

\begin{lemma}\label{md:lem:OF}
Let $\ell$ be a prime, $t\in\OO_F^{\kappa\times\iota}$, so that $t^\flat$ is an integer matrix (\S\ref{c0:sss:res}).
\begin{enumerate}
\item For $S\in\mathcal D_F(\iota)$, $t^\flat\operatorname{loc}_\ell(S)\subseteq\operatorname{loc}_\ell(t^\flat S)$.
\item For $X,Y\in\mathcal D_\ell(\iota\times[d])$, $\operatorname{rel}_\ell(t^\flat X,t^\flat Y)\le\operatorname{rel}_\ell(X,Y)$.
\item For $u\in\OO_F^\times$, $u\,o_\ell=1\,o_\ell=\operatorname{loc}_\ell(W_F)$; hence $(ua)\,o_\ell=a\,o_\ell$ for $0\ne a\in\OO_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is the inclusion $t\operatorname{loc}_\ell(S)\subseteq\operatorname{loc}_\ell(tS)$ of (RM2) for the integer matrix $t^\flat$.

(2) By (C1), $t^\flat X,t^\flat Y\in\mathcal D_\ell(\kappa\times[d])$. The proof of \eqref{c0:eq:relmono} uses only (C3), (C4), so $\operatorname{rel}_\ell$ is decreasing in the second argument. By (C5) for the identity matrix and for $t^\flat$, and $Y\subseteq(t^\flat)^{-1}t^\flat Y$,
\[
 \operatorname{rel}_\ell(t^\flat X,t^\flat Y)=\operatorname{rel}_\ell(t^\flat X+t^\flat Y,t^\flat Y)=\operatorname{rel}_\ell\bigl(X,(t^\flat)^{-1}t^\flat Y\bigr)\le\operatorname{rel}_\ell(X,Y).
\]

(3) $\mathrm L_u,\mathrm L_{u^{-1}}=\mathrm L_u^{-1}$ are integer matrices and $\mathrm L_uW_F=W_F$. By (1), $\mathrm L_u\operatorname{loc}_\ell(W_F)\subseteq\operatorname{loc}_\ell(W_F)$ and $\mathrm L_u^{-1}\operatorname{loc}_\ell(W_F)\subseteq\operatorname{loc}_\ell(W_F)$; applying $\mathrm L_u$ to the second inclusion gives equality. Then
\[
 (ua)\,o_\ell=\mathrm L_a\mathrm L_u\operatorname{loc}_\ell(W_F)=\mathrm L_a\operatorname{loc}_\ell(W_F)=a\,o_\ell.
\]
\end{proof}

\subsection{Base change from \texorpdfstring{$\F_P$}{FP} and the Frobenius identity}\label{md:sss:frob}
We prove the Frobenius identity \eqref{c0:eq:frob} for reductions that are base changes from $\F_P$, and we show that the reductions of a rational model can be replaced by such base changes without changing the other data. The existence of base changes from a finite field is stated as Proposition~\ref{md:inp:bc} and proved in \S\ref{md:sss:bcproof}.

For a field $k$, a finite extension $k'$ of $k$ with a $k$-basis $\beta=(\beta_1,\dots,\beta_n)$ and $c\in k'$, let $\mathrm L_\beta(c)\in k^{n\times n}$ be the matrix of multiplication by $c$: $c\beta_j=\sum_{j'}\mathrm L_\beta(c)_{j'j}\beta_{j'}$. For $t\in k'^{\kappa\times\iota}$ let $t^\beta\in k^{(\kappa\times[n])\times(\iota\times[n])}$ be the block matrix with blocks $(t^\beta)_{k_0,i}=\mathrm L_\beta(t_{k_0i})$.

For a length category over $k$ and $A\in\mathcal D(\iota)$ let $A^{\oplus n}\in\mathcal D(\iota\times[n])$ be the set of $(x_{i,j})$ with $(x_{i,j})_{i\in\iota}\in A$ for every $j\in[n]$ (Lemma~\ref{c0:lem:lambda}(5)).

\begin{proposition}[Base change from a finite field]\label{md:inp:bc}
Let $k$ be a finite field, $\bar k$ an algebraic closure of $k$, $\mathcal M=(W,\mathcal D,\operatorname{rel})$ a filtered space over $k$, and $G$ a group acting on $\mathcal M$ by automorphisms $(g_\iota)_\iota$ preserving normalized length, with $(gg')_\iota=g_\iota g'_\iota$ and $1_\iota=\mathrm{id}$.

There are a filtered space $\mathcal N=(W_{\mathcal N},\mathcal D_{\mathcal N},\operatorname{rel}_{\mathcal N})$ over $\bar k$, an action of $G$ on $\mathcal N$ by automorphisms $(g_{\mathcal N,\iota})_\iota$ preserving normalized length, with $(gg')_{\mathcal N,\iota}=g_{\mathcal N,\iota}g'_{\mathcal N,\iota}$, and maps $\operatorname{bc}_\iota:\mathcal D(\iota)\to\mathcal D_{\mathcal N}(\iota)$ such that, for all finite $\iota,\kappa$, $A,B\in\mathcal D(\iota)$, $B'\in\mathcal D(\kappa)$, $t\in k^{\kappa\times\iota}$ and $g\in G$:
\begin{enumerate}
\item[(BC1)] $\operatorname{bc}(0)=0$, $\operatorname{bc}(W^\iota)=W_{\mathcal N}^\iota$, $\operatorname{bc}(A+B)=\operatorname{bc}A+\operatorname{bc}B$ and $\operatorname{bc}(A\cap B)=\operatorname{bc}A\cap\operatorname{bc}B$;
\item[(BC2)] $\lambda_{\mathcal N}(\operatorname{bc}A)=\lambda(A)$;
\item[(BC3)] $\operatorname{bc}(tA)=t\operatorname{bc}(A)$ and $\operatorname{bc}(t^{-1}B')=t^{-1}\operatorname{bc}(B')$;
\item[(BC4)] for every finite extension $k\subseteq k'\subset\bar k$, every $k$-basis $\beta=(\beta_1,\dots,\beta_n)$ of $k'$ and every $s\in k'^{\kappa\times\iota}$,
\[
 n\,\lambda_{\mathcal N}\bigl(s\operatorname{bc}(A)\bigr)=\lambda\bigl(s^\beta A^{\oplus n}\bigr);
\]
\item[(BC5)] $\operatorname{bc}(g_\iota A)=g_{\mathcal N,\iota}\operatorname{bc}(A)$.
\end{enumerate}
\end{proposition}

In \S\ref{md:sss:bcproof}, $\mathcal N$ is obtained by completing the length category of the subobjects defined over finite extensions of $k$, whose lengths are given by (BC4), and the action in (BC5) is the unique extension, by density, of the action on that length category. Property (BC4) determines the lengths in $\mathcal N$ of all images $s\operatorname{bc}(A)$; it implies the Frobenius identity.

\begin{lemma}\label{md:lem:frobinv}
In the situation of Proposition~\ref{md:inp:bc}, let $q=|k|$. For $A\in\mathcal D(\iota)$ and $t\in\bar k^{\kappa\times\iota}$, with $t^{(q)}$ the matrix of the $q$-th powers of the entries of $t$,
\[
 \lambda_{\mathcal N}\bigl(t^{(q)}\operatorname{bc}(A)\bigr)=\lambda_{\mathcal N}\bigl(t\operatorname{bc}(A)\bigr).
\]
\end{lemma}

\begin{proof}
Let $k'\subset\bar k$ be the finite extension of $k$ generated by the entries of $t$, $n=[k':k]$ and $\beta$ a $k$-basis of $k'$. The Frobenius $\phi(c)=c^q$ is a $k$-linear field automorphism of $k'$; let $P_\phi\in GL_n(k)$ be its matrix, $\phi(\beta_j)=\sum_{j'}(P_\phi)_{j'j}\beta_{j'}$. Since $\phi(cy)=\phi(c)\phi(y)$, multiplication by $\phi(c)$ is $\phi\circ(\text{multiplication by }c)\circ\phi^{-1}$, so
\[
 \mathrm L_\beta(\phi(c))=P_\phi\,\mathrm L_\beta(c)\,P_\phi^{-1}\quad(c\in k'),\qquad (t^{(q)})^\beta=(1_\kappa\otimes P_\phi)\,t^\beta\,(1_\iota\otimes P_\phi^{-1}) .
\]
For $Q\in GL_n(k)$, $(1_\iota\otimes Q)A^{\oplus n}=A^{\oplus n}$, since $A$ is a $k$-submodule: $(1_\iota\otimes Q)(x_{i,j})=(\sum_jQ_{j'j}x_{i,j})_{i,j'}$. By Lemma~\ref{c0:lem:lambda}(4) for $1_\kappa\otimes P_\phi$ and its inverse, $\lambda((1_\kappa\otimes P_\phi)X)=\lambda(X)$. Hence, by (BC4) twice,
\[
 n\,\lambda_{\mathcal N}\bigl(t^{(q)}\operatorname{bc}(A)\bigr)=\lambda\bigl((1_\kappa\otimes P_\phi)\,t^\beta A^{\oplus n}\bigr)=\lambda\bigl(t^\beta A^{\oplus n}\bigr)=n\,\lambda_{\mathcal N}\bigl(t\operatorname{bc}(A)\bigr).\qedhere
\]
\end{proof}

\begin{lemma}\label{md:lem:restr}
Let $\overline{\mathcal M}=(\overline W,\overline{\mathcal D},\overline{\operatorname{rel}})$ be a filtered space over $\overline\F_P$. Then $\overline{\mathcal M}$, with $\overline W$ regarded as an $\F_P$-module and the same $\overline{\mathcal D}$ and $\overline{\operatorname{rel}}$, is a filtered space $\overline{\mathcal M}|_{\F_P}$ over $\F_P$ with the same normalized length, and every automorphism of $\overline{\mathcal M}$ preserving normalized length is an automorphism of $\overline{\mathcal M}|_{\F_P}$ preserving normalized length.
\end{lemma}

\begin{proof}
The members of $\overline{\mathcal D}(\iota)$ are $\overline\F_P$-submodules, hence $\F_P$-submodules. (C1) and (C5) for matrices over $\F_P\subset\overline\F_P$ are special cases of (C1) and (C5) for $\overline{\mathcal M}$; (C2)--(C4), (C6), (C7) and $\lambda(\overline W)=1$ do not involve the field. An automorphism commutes with images and preimages by all matrices over $\overline\F_P$, in particular by those over $\F_P$ (Definition~\ref{c0:def:filtered}(3)).
\end{proof}

For a rational model, let (RQ$_0$) be (RQ) of Proposition~\ref{c0:prop:model}, written out for this model: for every prime $P$, every $h\in\mathcal G$ acts on $\overline{\mathcal M}_P$ by an automorphism $(h_{P,\iota})_\iota$ preserving normalized length, with $(hh')_{P,\iota}=h_{P,\iota}h'_{P,\iota}$, and for $S\in\mathcal D_\Q(\iota)$
\begin{equation}\label{md:eq:RQ0}
 \overline\lambda_P(\operatorname{red}_PS)=\lambda_\Q(S),\qquad \operatorname{red}_P(h_\iota S)=h_{P,\iota}\operatorname{red}_P(S).
\end{equation}

\begin{proposition}\label{md:prop:frob}
Let a rational model satisfy the column bound, (GQ) and (GZ) of Theorem~\ref{md:thm:ratmodel}, and (RQ$_0$). For every prime $P$ there are a filtered space $\mathcal N_P$ over $\overline\F_P$ with an action $h\mapsto(h'_{P,\iota})_\iota$ of $\mathcal G$ by automorphisms preserving normalized length and monotone maps $\operatorname{red}'_P:\mathcal D_\Q(\iota)\to\mathcal D_{\mathcal N_P}(\iota)$ such that the data (RM1), (RM2) together with $(\mathcal N_P,\operatorname{red}'_P)$ form a rational model satisfying the column bound, (GQ) and (GZ) as in the hypothesis, (RQ$_0$) and, for $S\in\mathcal D_\Q(\iota)$ and every matrix $t$ over $\overline\F_P$ with $|\iota|$ columns,
\begin{equation}\label{md:eq:frob}
 \lambda_{\mathcal N_P}\bigl(t^{(P)}\operatorname{red}'_PS\bigr)=\lambda_{\mathcal N_P}\bigl(t\operatorname{red}'_PS\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Fix $P$. By Lemma~\ref{md:lem:restr}, $\mathcal M=\overline{\mathcal M}_P|_{\F_P}$ is a filtered space over $\F_P$ on which $\mathcal G$ acts by the $h_P$, preserving normalized length; moreover $1_{P,\iota}=\mathrm{id}$, since $1_{P,\iota}=1_{P,\iota}1_{P,\iota}$ and $1_{P,\iota}$ is bijective. So Proposition~\ref{md:inp:bc} applies.

Let $\mathcal N_P$, $h'_P=h_{P,\mathcal N}$ and $\operatorname{bc}$ be given by Proposition~\ref{md:inp:bc} for $k=\F_P$, and put $\operatorname{red}'_P=\operatorname{bc}\circ\operatorname{red}_P$. The data (RM1), (RM2), the column bound, (GQ) and (GZ) do not involve the reductions. We check (RM3), (RQ$_0$) and \eqref{md:eq:frob}.

\emph{Monotonicity and sums.} By (BC1), $\operatorname{bc}$ preserves $\cap$, hence inclusion, so $\operatorname{red}'_P$ is monotone. With the coordinate inclusions $j,j'$ (matrices over $\F_P$), $X\oplus X'=jX+j'X'$, so by (BC1), (BC3) and (RM3),
\[
 \operatorname{red}'_P(S\oplus S')=\operatorname{bc}\bigl(j\operatorname{red}_PS+j'\operatorname{red}_PS'\bigr)=j\operatorname{red}'_PS+j'\operatorname{red}'_PS'=\operatorname{red}'_PS\oplus\operatorname{red}'_PS' .
\]

\emph{The defect inequality.} Let $t\in\Z^{\kappa\times\iota}$, with image $\bar t$ over $\F_P$, and $X=\operatorname{red}_P(tS)$, $Y=\bar t\operatorname{red}_PS$, so $Y\subseteq X$ by \eqref{c0:eq:redaxiom}. By (BC3) and monotonicity,
\[
 \bar t\operatorname{red}'_PS=\operatorname{bc}(Y)\subseteq\operatorname{bc}(X)=\operatorname{red}'_P(tS).
\]
By Lemma~\ref{c0:lem:lambda}(2), (BC1), (BC2) and \eqref{c0:eq:redaxiom},
\[
 \begin{aligned}
 \operatorname{rel}_{\mathcal N_P}\bigl(\operatorname{bc}X,\operatorname{bc}Y\bigr)&=\lambda_{\mathcal N_P}\bigl(\operatorname{bc}(X+Y)\bigr)-\lambda_{\mathcal N_P}(\operatorname{bc}Y)\\
 &=\overline\lambda_P(X+Y)-\overline\lambda_P(Y)=\overline{\operatorname{rel}}_P(X,Y)\le\mathrm D^\Q_P(t,S).
 \end{aligned}
\]

\emph{(RQ$_0$).} By (BC2) and \eqref{md:eq:RQ0},
\[
 \lambda_{\mathcal N_P}(\operatorname{red}'_PS)=\overline\lambda_P(\operatorname{red}_PS)=\lambda_\Q(S).
\]
By \eqref{md:eq:RQ0} and (BC5),
\[
 \operatorname{red}'_P(h_\iota S)=\operatorname{bc}(h_{P,\iota}\operatorname{red}_PS)=h'_{P,\iota}\operatorname{red}'_PS.
\]

\emph{Frobenius.} \eqref{md:eq:frob} is Lemma~\ref{md:lem:frobinv} for $k=\F_P$, $q=P$ and $A=\operatorname{red}_PS$.
\end{proof}

\subsection{Lattice categories and valued lattices}\label{md:sss:lat}
We define the lattice categories in which the integral objects of the rational model live, prove the calculus of pure objects used below (Proposition~\ref{md:inp:latcalc}), and prove an extension principle for isometries of valued lattices (Lemma~\ref{md:lem:ext}). These are used in \S\ref{md:sss:int} for the integral objects, in \S\ref{md:sss:col} for the column bound and in \S\ref{md:sss:red} for the reductions.

Throughout, $\iota,\kappa,\rho$ are finite sets and, for a submodule $o\subseteq W$, $o^\iota\subseteq W^\iota$ is the set of $x$ with $x_i\in o$ for all $i$.

\begin{definition}\label{md:def:lat}
A \emph{lattice category} $T=(W,\mathcal D,\operatorname{rel},o,\mathcal C,\mathcal L,\operatorname{sh})$ consists of a $\Z$-module $W$ with families $\mathcal D(\iota)$ and a function $\operatorname{rel}$ satisfying (C1)--(C6) of Definition~\ref{c0:def:lencat} over $R=\Z$, an object $o\in\mathcal D(\{1\})$, subfamilies $\mathcal L(\iota)\subseteq\mathcal C(\iota)\subseteq\mathcal D(\iota)$ and maps $\operatorname{sh}_{\varphi}:\mathcal C(\iota)\to\mathcal C(\iota)$ $(\varphi\in\R)$ such that, for $S,S'\in\mathcal C(\iota)$, $S''\in\mathcal C(\kappa)$, $A,B\in\mathcal L(\iota)$, $t\in\Z^{\kappa\times\iota}$, $\varphi,\psi\in\R$:
\begin{enumerate}
\item[(T1)] $0,o^\iota\in\mathcal C(\iota)$; $S+S'$, $S\cap S'$, $S\cap t^{-1}S''\in\mathcal C(\iota)$, $tS\in\mathcal C(\kappa)$, $S\oplus S''\in\mathcal C(\iota\sqcup\kappa)$; $o^\iota$, $A+B$, $A\cap B\in\mathcal L(\iota)$;
\item[(T2)] $\operatorname{rel}(A,o^\iota)<\infty$ and $\operatorname{rel}(o^\iota,A)<\infty$;
\item[(T3)] $\operatorname{sh}_0=\mathrm{id}$, $\operatorname{sh}_\varphi\operatorname{sh}_\psi=\operatorname{sh}_{\varphi+\psi}$; $\operatorname{sh}_{\varphi}$ preserves inclusion, $\mathcal L(\iota)$, sums, intersections, images by integer matrices and $\oplus$; $\operatorname{rel}(\operatorname{sh}_{\varphi}S,\operatorname{sh}_{\varphi}S')=\operatorname{rel}(S,S')$; $\operatorname{sh}_{\varphi}(o^\iota)=(\operatorname{sh}_{\varphi}o)^\iota$; and for $\varphi\ge0$, $\operatorname{sh}_{\varphi}S\subseteq S$ and $\operatorname{rel}(o^\iota,\operatorname{sh}_{\varphi}o^\iota)=\varphi|\iota|$;
\item[(T4)] $S+\operatorname{sh}_{\varphi}o^\iota\in\mathcal L(\iota)$;
\item[(T5)] $\operatorname{rel}(S,S')=\sup_{\varphi\ge0}\operatorname{rel}(S,S'+\operatorname{sh}_{\varphi}o^\iota)$;
\item[(T6)] if $A_n\in\mathcal L(\iota)$, $X\in\mathcal D(\iota)$ and $\operatorname{rel}(A_n,X)+\operatorname{rel}(X,A_n)\to0$, then $X\in\mathcal L(\iota)$;
\item[(T7)] if $S_n\in\mathcal L(\iota)$ and $S_n=S_{n+1}+\operatorname{sh}_no^\iota$ for all $n\in\N$, there is $S\in\mathcal C(\iota)$ with $S+\operatorname{sh}_no^\iota=S_n$ for all $n\in\N$;
\item[(T8)] for $B'\in\mathcal L(\kappa)$ and $t'\in\Z^{\kappa\times\iota}$, $s'\in\Z^{\iota\times\kappa}$ with $t's'=1_\kappa$:
\[
 A\cap t^{-1}B'\in\mathcal L(\iota),\quad tA+B'\in\mathcal L(\kappa),\quad A\oplus B'\in\mathcal L(\iota\sqcup\kappa),\quad t'A,\ s'^{-1}A\in\mathcal L(\kappa),
\]
\[
 \operatorname{sh}_\varphi(A\cap t^{-1}B')=\operatorname{sh}_\varphi A\cap t^{-1}\operatorname{sh}_\varphi B',\qquad \operatorname{sh}_\varphi(s'^{-1}A)=s'^{-1}\operatorname{sh}_\varphi A
\]
(the first identity also follows from (T3), Lemma~\ref{md:lem:shiftcalc}(1)),
\[
 \operatorname{rel}(A,\operatorname{sh}_{-\varphi}o^\iota)+\operatorname{rel}(\operatorname{sh}_\varphi o^\iota,A)\longrightarrow0\qquad(\varphi\to+\infty).
\]
\end{enumerate}
For $A\in\mathcal L(\iota)$ the \emph{index} is $\operatorname{ind}(A)=\operatorname{rel}(A,o^\iota)-\operatorname{rel}(o^\iota,A)\in\R$. For $S\in\mathcal C(\iota)$ put $\lambda_T(S)=\operatorname{rel}(S,\operatorname{sh}_1o^\iota)$.

An object $X$ is \emph{pure} if $X\in\mathcal C(\iota)$, $X\subseteq o^\iota$ and $X\cap\operatorname{sh}_{\varphi}o^\iota=\operatorname{sh}_{\varphi}X$ for all $\varphi\ge0$; $\operatorname{Pure}(\iota)$ is the set of pure objects. $T$ satisfies the \emph{scalar law at a prime $\ell$} if $qS=\operatorname{sh}_{v_\ell(q)}S$ for all $S\in\mathcal C(\iota)$ and $0\ne q\in\Z$.

An \emph{action} of a group $\Gamma$ on $T$ is a family of maps $h=h_\iota:\mathcal C(\iota)\to\mathcal C(\iota)$ $(h\in\Gamma)$ with $1_\iota=\mathrm{id}$, $(hh')_\iota=h_\iota h'_\iota$, preserving $\operatorname{rel}$, $o^\iota$, sums, images by integer matrices, the objects $S\cap t^{-1}S''$ and $\oplus$, and commuting with every $\operatorname{sh}_{\varphi}$.
\end{definition}

In the model case, $W$ is a vector space over $\Q_\ell$, $o$ is a lattice, $\mathcal C$ consists of the closed $\Z_\ell$-submodules contained in lattices, $\mathcal L$ of the lattices, $\operatorname{sh}_{\varphi}$ is multiplication by $\ell^\varphi$ (for real $\varphi$ in the abstract setting), $\operatorname{rel}(A,B)$ is the length of $A/(A\cap B)$, $\operatorname{ind}(A)$ is the logarithmic index $[A:o^\iota]$, and a pure object is a saturated submodule of $o^\iota$, with $\lambda_T$ its rank.

Since $\Gamma$ acts by bijections of $\mathcal C(\iota)$ preserving $\operatorname{rel}$, each $h$ preserves inclusion (by (C2)), hence intersections, and $h(S\cap t^{-1}S'')=hS\cap t^{-1}hS''$; by $h\operatorname{sh}_{\varphi}=\operatorname{sh}_{\varphi}h$ and $ho^\iota=o^\iota$, $h$ maps pure objects to pure objects, and $\lambda_T(hS)=\lambda_T(S)$.

\begin{lemma}\label{md:lem:latbasic}
Let $T$ be a lattice category and $S,S'\in\mathcal C(\iota)$.
\begin{enumerate}
\item $\operatorname{rel}$ is decreasing in the second argument; $\operatorname{rel}(X,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z)$ and $\operatorname{rel}(X',Y)\le\operatorname{rel}(X,Y)$ for $X,Y,Z\in\mathcal D(\iota)$ and $X'\subseteq X$.
\item If $S\subseteq S'+\operatorname{sh}_{\varphi}o^\iota$ for all $\varphi\in\N$, then $S\subseteq S'$.
\item If $X$ is pure and $\varphi\ge0$, then $\operatorname{rel}(X,\operatorname{sh}_{\varphi}X)=\operatorname{rel}(X,\operatorname{sh}_{\varphi}o^\iota)$; if moreover $T$ satisfies the scalar law at $\ell$, then $\operatorname{rel}(X,\ell^kX)=\operatorname{rel}(X,\operatorname{sh}_ko^\iota)$ for $k\ge0$.
\item Let $(A_n)$ be a monotone sequence in $\mathcal C(\iota)$ and $X\in\mathcal D(\iota)$ with $A_n\subseteq X$ and $\operatorname{rel}(X,A_n)\to0$ (if $(A_n)$ increases), resp.\ $X\subseteq A_n$ and $\operatorname{rel}(A_n,X)\to0$ (if $(A_n)$ decreases). Then $X\in\mathcal C(\iota)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Monotonicity is \eqref{c0:eq:relmono}, which uses only (C3), (C4). For $X'\subseteq X$, by (C5) with the identity matrix and (C4) for $Y\subseteq X'+Y\subseteq X+Y$,
\[
 \operatorname{rel}(X',Y)=\operatorname{rel}(X'+Y,Y)\le\operatorname{rel}(X+Y,Y)=\operatorname{rel}(X,Y).
\]
For the triangle inequality, by monotonicity, (C4) for $X\cap Y\cap Z\subseteq X\cap Y\subseteq X$ and (C3),
\[
 \operatorname{rel}(X,Z)\le\operatorname{rel}(X,X\cap Y\cap Z)=\operatorname{rel}(X,Y)+\operatorname{rel}(X\cap Y,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z),
\]
the last step by the preceding assertion for $X\cap Y\subseteq Y$.

(2) For $\varphi\ge0$ and $n\ge\varphi$ in $\N$, $\operatorname{sh}_no^\iota\subseteq\operatorname{sh}_\varphi o^\iota$ by (T3), so $S\subseteq S'+\operatorname{sh}_\varphi o^\iota$. By (T5) and (C2),
\[
 \operatorname{rel}(S,S')=\sup_\varphi\operatorname{rel}(S,S'+\operatorname{sh}_{\varphi}o^\iota)=0,
\]
so $S\subseteq S'$.

(3) By purity and (C3),
\[
 \operatorname{rel}(X,\operatorname{sh}_{\varphi}X)=\operatorname{rel}(X,X\cap\operatorname{sh}_{\varphi}o^\iota)=\operatorname{rel}(X,\operatorname{sh}_{\varphi}o^\iota).
\]
Under the scalar law, $\ell^kX=\operatorname{sh}_kX$.

(4) Put $Z_n=\operatorname{sh}_no^\iota$ and $X_n=X+Z_n$ $(n\in\N)$. By (C5) with the identity matrix and (1), $\operatorname{rel}(A_m+Z_n,X_n)+\operatorname{rel}(X_n,A_m+Z_n)\le\operatorname{rel}(A_m,X)+\operatorname{rel}(X,A_m)\to0$ $(m\to\infty)$, and $A_m+Z_n\in\mathcal L(\iota)$ by (T4); so $X_n\in\mathcal L(\iota)$ by (T6).

By (T3), $Z_{n+1}\subseteq Z_n$, so $X_n=X_{n+1}+Z_n$, and (T7) gives $S\in\mathcal C(\iota)$ with $S+Z_n=X_n$ for all $n$. By (1) and (C5) with the identity matrix,
\[
 \begin{gathered}\operatorname{rel}(S,A_m+Z_n)\le\operatorname{rel}(X+Z_n,A_m+Z_n)\le\operatorname{rel}(X,A_m),\\ \operatorname{rel}(A_m,S+Z_n)=\operatorname{rel}(A_m,X+Z_n)\le\operatorname{rel}(A_m,X),\end{gathered}
\]
for $n\in\N$; as $\varphi\mapsto\operatorname{rel}(S,S'+\operatorname{sh}_\varphi o^\iota)$ is nondecreasing by (T3) and \eqref{c0:eq:relmono}, by (T5), $\operatorname{rel}(S,A_m)\le\operatorname{rel}(X,A_m)$ and $\operatorname{rel}(A_m,S)\le\operatorname{rel}(A_m,X)$. By the triangle inequality,
\[
 \begin{aligned}\operatorname{rel}(X,S)+\operatorname{rel}(S,X)&\le\operatorname{rel}(X,A_m)+\operatorname{rel}(A_m,S)+\operatorname{rel}(S,A_m)+\operatorname{rel}(A_m,X)\\&\le2\bigl(\operatorname{rel}(X,A_m)+\operatorname{rel}(A_m,X)\bigr)\longrightarrow0,\end{aligned}
\]
as one of $\operatorname{rel}(X,A_m)$, $\operatorname{rel}(A_m,X)$ vanishes by (C2) and the other tends to $0$. Hence $X=S$ by (C2).
\end{proof}

We now prove the calculus of pure objects used in \S\S\ref{md:sss:int}--\ref{md:sss:red} (Proposition~\ref{md:inp:latcalc}). For $S\in\mathcal C(\iota)$ with $S\subseteq o^\iota$, a \emph{saturation} of $S$ is a pure object $\operatorname{sat}S\supseteq S$ contained in every pure object containing $S$; it is unique if it exists.

\begin{proposition}[Calculus of lattice categories]\label{md:inp:latcalc}
Let $T$ be a lattice category, $S,S'\in\mathcal C(\iota)$ with $S,S'\subseteq o^\iota$, $X,Y$ pure and $t\in\Z^{\kappa\times\iota}$.
\begin{enumerate}
\item[(P1)] $S$ has a saturation; $\operatorname{rel}(X,\operatorname{sh}_{\varphi}o^\iota)=\varphi\lambda_T(X)$ for $\varphi\ge0$; $\lambda_T(o^\iota)=|\iota|$ and $\lambda_T(0)=0$.
\item[(P2)] $(\operatorname{Pure}(\iota),\cap,(X,Y)\mapsto\operatorname{sat}(X+Y))$ is a lattice, and $\lambda_T$ is a valuation on it in the sense of Definition~\ref{md:def:valued} below.
\item[(P3)] $\lambda_T(\operatorname{sat}S)=\lambda_T(\operatorname{sat}tS)+\lambda_T(\operatorname{sat}(S\cap t^{-1}0))$.
\item[(P4)] $\operatorname{sat}(S\cap S')=\operatorname{sat}S\cap\operatorname{sat}S'$ and $\operatorname{sat}(t\operatorname{sat}S)=\operatorname{sat}(tS)$.
\item[(P5)] For $A\subseteq B$ in $\mathcal L(\iota)$, $\operatorname{rel}(B,A)=\operatorname{ind}(B)-\operatorname{ind}(A)$.
\item[(P6)] Let $(X_b)_{b\in\R}$ be a decreasing family of pure objects such that $b\mapsto\lambda_T(X_b)-|\iota|\mathbf 1_{b<0}$ is integrable. Then $\{\operatorname{sh}_{-b}X_b:b\in\R\}$ has a least upper bound $B$ in $\mathcal C(\iota)$, $B\in\mathcal L(\iota)$, and
\[
 \operatorname{ind}(B)=\int_\R(\lambda_T(X_b)-|\iota|\mathbf 1_{b<0})\,db.
\]
\item[(P7)] Let $(S_u)_{u\in\R}$ be a decreasing family in $\mathcal C(\iota)$. It has a greatest lower bound $S_\infty$ in $\mathcal C(\iota)$, and $\operatorname{rel}(S_u,S_\infty+\operatorname{sh}_{\varphi}o^\iota)\to0$ as $u\to\infty$, for every $\varphi\ge0$.
\end{enumerate}
\end{proposition}

Every lattice category of \cite{AAC} satisfies (C1)--(C6) and (T1)--(T8). The proof below, like those of Lemma~\ref{md:lem:latbasic} and Lemma~\ref{md:lem:fibre} below, uses only (T1)--(T7). In the model case, $\lambda_T(\operatorname{sat}S)$ is the rank of $S$, (P3) is rank--nullity for $\Z_\ell$-modules, and (P6) is the lattice $\sum_b\ell^{-b}X_b$ attached to a filtration by saturated submodules. The proof rests on the function
\[
 f_S(\varphi)=\operatorname{rel}(S,o^\iota_\varphi),\qquad o^\iota_\varphi=\operatorname{sh}_\varphi o^\iota\quad(\varphi\in\R),
\]
and on the \emph{rank} $\mu(S)=\operatorname{rel}(S,\operatorname{sh}_1S)$ of $S\in\mathcal C(\iota)$ with $S\subseteq o^\iota$: we show $f_S(\varphi)/\varphi\to\mu(S)$ (Lemma~\ref{md:lem:mu}) and $\operatorname{sat}S=\bigvee_{\tau\ge0}(o^\iota\cap\operatorname{sh}_{-\tau}S)$ with $\lambda_T(\operatorname{sat}S)=\mu(S)$ (Lemma~\ref{md:lem:sat}).

\begin{lemma}\label{md:lem:relid}
Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ satisfy (C1)--(C5) over a ring $R$, $A,B,C,X,a,b\in\mathcal D(\iota)$ and $t\in R^{\kappa\times\iota}$.
\begin{enumerate}
\item $\operatorname{rel}(A,B)=\operatorname{rel}(A+B,B)$ and
\[
 \operatorname{rel}(A+C,B+C)=\operatorname{rel}(A,B+C)\le\operatorname{rel}(A,B).
\]
\item $B\subseteq X \Longrightarrow \operatorname{rel}(X,C)=\operatorname{rel}(X,B+C)+\operatorname{rel}(B,C)$.
\item $a\subseteq A \Longrightarrow \operatorname{rel}(A,a)=\operatorname{rel}(A+B,a+B)+\operatorname{rel}(A\cap B,a\cap B)$. If moreover $b\subseteq B$, then
\[
 \operatorname{rel}(A,a)+\operatorname{rel}(B,b)=\operatorname{rel}(A+B,a+b)+\operatorname{rel}(A\cap B,a\cap b).
\]
\item $B\subseteq A \Longrightarrow \operatorname{rel}(A,B)=\operatorname{rel}(tA,tB)+\operatorname{rel}(A\cap t^{-1}0,B)$.
\item If $P_k,Q_k\in\mathcal D(\iota)$ $(k\in\N)$, $\operatorname{rel}(P_k,Q_k)\to0$, $X\subseteq P_k$ and $Q_k\subseteq C$ for all $k$, then $X\subseteq C$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{md:lem:latbasic}(1) uses only (C3)--(C5); we use it freely.

(1) The first identity is (C5) with $t=1_\iota$ and $B'=B$. Applying it twice,
$\operatorname{rel}(A+C,B+C)=\operatorname{rel}(A+(B+C),B+C)=\operatorname{rel}(A,B+C)\le\operatorname{rel}(A,B)$ by \eqref{c0:eq:relmono}.

(2) As $C\subseteq B+C\subseteq X+C$, by (1) and (C4),
\[
 \operatorname{rel}(X,C)=\operatorname{rel}(X+C,C)=\operatorname{rel}(X+C,B+C)+\operatorname{rel}(B+C,C)=\operatorname{rel}(X,B+C)+\operatorname{rel}(B,C).
\]

(3) As $a\subseteq A$: $a\subseteq a+A\cap B\subseteq A$, $A\cap(a+B)=a+A\cap B$ and $(A\cap B)\cap a=a\cap B$. By (C4), (C3) and (1),
\[
 \begin{aligned}
 \operatorname{rel}(A,a)&=\operatorname{rel}(A,a+A\cap B)+\operatorname{rel}(a+A\cap B,a)=\operatorname{rel}\bigl(A,A\cap(a+B)\bigr)+\operatorname{rel}(A\cap B,a)\\
 &=\operatorname{rel}(A,a+B)+\operatorname{rel}(A\cap B,a\cap B)=\operatorname{rel}(A+B,a+B)+\operatorname{rel}(A\cap B,a\cap B).
 \end{aligned}
\]
For $b\subseteq B$, the same identity with $(B,b,a)$ in place of $(A,a,B)$ reads $\operatorname{rel}(B,b)=\operatorname{rel}(a+B,a+b)+\operatorname{rel}(a\cap B,a\cap b)$. Adding, and using (C4) for $a+b\subseteq a+B\subseteq A+B$ and $a\cap b\subseteq a\cap B\subseteq A\cap B$, gives the second identity.

(4) Since $B\subseteq A$, $A\cap t^{-1}tB=B+A\cap t^{-1}0$. By (C4) for $B\subseteq B+A\cap t^{-1}0\subseteq A$ and (1), then (C3), (C5) with $B'=tB$ and (1),
\[
 \begin{aligned}
 \operatorname{rel}(A,B)&=\operatorname{rel}(A,B+A\cap t^{-1}0)+\operatorname{rel}(A\cap t^{-1}0,B),\\
 \operatorname{rel}(A,B+A\cap t^{-1}0)&=\operatorname{rel}(A,A\cap t^{-1}tB)=\operatorname{rel}(A,t^{-1}tB)=\operatorname{rel}(tA+tB,tB)=\operatorname{rel}(tA,tB).
 \end{aligned}
\]

(5) $\operatorname{rel}(X,C)\le\operatorname{rel}(P_k,C)\le\operatorname{rel}(P_k,Q_k)\to0$, so $X\subseteq C$ by (C2).
\end{proof}

From now on, $T$ is a lattice category and $o^\iota_\varphi=\operatorname{sh}_\varphi o^\iota$.

\begin{lemma}\label{md:lem:shiftcalc}
Let $S,S'\in\mathcal C(\iota)$, $S''\in\mathcal C(\kappa)$, $t\in\Z^{\kappa\times\iota}$ and $\varphi,\psi\in\R$.
\begin{enumerate}
\item $\operatorname{sh}_\varphi$ is a bijection of $\mathcal C(\iota)$ with inverse $\operatorname{sh}_{-\varphi}$; $S\subseteq S'\iff\operatorname{sh}_\varphi S\subseteq\operatorname{sh}_\varphi S'$; $\operatorname{sh}_\varphi0=0$ and $\operatorname{sh}_\varphi(S\cap t^{-1}S'')=\operatorname{sh}_\varphi S\cap t^{-1}\operatorname{sh}_\varphi S''$.
\item $o^\iota_\varphi\in\mathcal L(\iota)$ and $\operatorname{sh}_\psi o^\iota_\varphi=o^\iota_{\varphi+\psi}$. For $\varphi\ge\psi$,
\[
 o^\iota_\varphi\subseteq o^\iota_\psi,\qquad \operatorname{rel}(o^\iota_\psi,o^\iota_\varphi)=(\varphi-\psi)|\iota|.
\]
Moreover $\operatorname{ind}(o^\iota_\varphi)=-\varphi|\iota|$.
\item $S+o^\iota_\varphi\in\mathcal L(\iota)$; $\operatorname{rel}(A,B)<\infty$ for $A,B\in\mathcal L(\iota)$; if $S\subseteq o^\iota$ and $\varphi\ge0$, then $f_S(\varphi)\le\varphi|\iota|$.
\item The function $\varphi\mapsto\operatorname{rel}(S+o^\iota_\varphi,S'+o^\iota_\varphi)=\operatorname{rel}(S,S'+o^\iota_\varphi)$ is nondecreasing on $\R$ and tends to $\operatorname{rel}(S,S')$ as $\varphi\to+\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (T3),
\[
 \operatorname{sh}_\varphi\operatorname{sh}_{-\varphi}=\operatorname{sh}_{-\varphi}\operatorname{sh}_\varphi=\operatorname{sh}_0=\mathrm{id},
\]
and both maps preserve inclusion. As $0\subseteq\operatorname{sh}_{-\varphi}0$, $\operatorname{sh}_\varphi0\subseteq\operatorname{sh}_\varphi\operatorname{sh}_{-\varphi}0=0$.

Let $Y=\operatorname{sh}_\varphi S\cap t^{-1}\operatorname{sh}_\varphi S''\in\mathcal C(\iota)$ (T1). By (T3),
\[
 t\operatorname{sh}_\varphi(S\cap t^{-1}S'')=\operatorname{sh}_\varphi t(S\cap t^{-1}S'')\subseteq\operatorname{sh}_\varphi S'',
\]
so $\operatorname{sh}_\varphi(S\cap t^{-1}S'')\subseteq Y$. Conversely, $Y\subseteq\operatorname{sh}_\varphi S$ gives $\operatorname{sh}_{-\varphi}Y\subseteq\operatorname{sh}_{-\varphi}\operatorname{sh}_\varphi S=S$, and $t\operatorname{sh}_{-\varphi}Y=\operatorname{sh}_{-\varphi}tY\subseteq\operatorname{sh}_{-\varphi}\operatorname{sh}_\varphi S''=S''$, so
\[
 \operatorname{sh}_{-\varphi}Y\subseteq S\cap t^{-1}S'',\qquad Y\subseteq\operatorname{sh}_\varphi(S\cap t^{-1}S'').
\]

(2) $o^\iota\in\mathcal L(\iota)$ by (T1), and $\operatorname{sh}_\varphi$ preserves $\mathcal L(\iota)$ and $\operatorname{sh}_\psi\operatorname{sh}_\varphi=\operatorname{sh}_{\varphi+\psi}$ by (T3). For $\varphi\ge\psi$, by (T3),
\[
 o^\iota_\varphi=\operatorname{sh}_{\varphi-\psi}o^\iota_\psi\subseteq o^\iota_\psi,\qquad \operatorname{rel}(o^\iota_\psi,o^\iota_\varphi)=\operatorname{rel}(\operatorname{sh}_\psi o^\iota,\operatorname{sh}_\psi o^\iota_{\varphi-\psi})=\operatorname{rel}(o^\iota,o^\iota_{\varphi-\psi})=(\varphi-\psi)|\iota|.
\]
Hence, by (C2), $\operatorname{ind}(o^\iota_\varphi)=\operatorname{rel}(o^\iota_\varphi,o^\iota_0)-\operatorname{rel}(o^\iota_0,o^\iota_\varphi)=-\varphi|\iota|$ in both cases $\varphi\ge0$, $\varphi<0$.

(3) The first assertion is (T4). By Lemma~\ref{md:lem:latbasic}(1) and (T2),
\[
 \begin{gathered}
 \operatorname{rel}(A,B)\le\operatorname{rel}(A,o^\iota)+\operatorname{rel}(o^\iota,B)<\infty,\\
 f_S(\varphi)\le\operatorname{rel}(o^\iota,o^\iota_\varphi)=\varphi|\iota|.
 \end{gathered}
\]

(4) The identity is Lemma~\ref{md:lem:relid}(1). As $o^\iota_\varphi$ decreases in $\varphi$, the function is nondecreasing by \eqref{c0:eq:relmono}; by (T5) its supremum is $\operatorname{rel}(S,S')$.
\end{proof}

\begin{lemma}\label{md:lem:Llim}
\begin{enumerate}
\item For $A\subseteq B$ in $\mathcal L(\iota)$, $\operatorname{rel}(B,A)=\operatorname{ind}(B)-\operatorname{ind}(A)$.
\item Let $(A_n)_{n\in\N}$ be an increasing (resp.\ decreasing) sequence in $\mathcal L(\iota)$ with $\operatorname{ind}(A_n)$ bounded above (resp.\ below). Then $(A_n)$ has a least upper bound (resp.\ greatest lower bound) $B$ in $\mathcal D(\iota)$, $B\in\mathcal L(\iota)$, $\operatorname{rel}(B,A_n)\to0$ (resp.\ $\operatorname{rel}(A_n,B)\to0$) and $\operatorname{ind}(B)=\lim_n\operatorname{ind}(A_n)$.
\item Let $\mathcal S\subseteq\mathcal C(\iota)$ contain $o^\iota_\varphi$ for some $\varphi\in\R$ and have an upper bound in $\mathcal L(\iota)$. Then $\mathcal S$ has a least upper bound $N$ in $\mathcal D(\iota)$, and $N\in\mathcal L(\iota)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $A',B',E\in\mathcal L(\iota)$ with $E\subseteq A'\cap B'$. By (C3), (C4), $\operatorname{rel}(A',E)=\operatorname{rel}(A',B')+\operatorname{rel}(A'\cap B',E)$ and $\operatorname{rel}(B',E)=\operatorname{rel}(B',A')+\operatorname{rel}(A'\cap B',E)$; all terms are finite by Lemma~\ref{md:lem:shiftcalc}(3) and (T1). Hence
\[
 \operatorname{rel}(A',B')-\operatorname{rel}(B',A')=\operatorname{rel}(A',E)-\operatorname{rel}(B',E).
\]
With $E=A\cap o^\iota\in\mathcal L(\iota)$ and $(A',B')=(B,A),(B,o^\iota),(A,o^\iota)$, using $\operatorname{rel}(A,B)=0$:
\[
 \operatorname{rel}(B,A)=\operatorname{rel}(B,E)-\operatorname{rel}(A,E)=\bigl(\operatorname{ind}(B)+\operatorname{rel}(o^\iota,E)\bigr)-\bigl(\operatorname{ind}(A)+\operatorname{rel}(o^\iota,E)\bigr).
\]

(2) Let $(A_n)$ increase with $\operatorname{ind}(A_n)\le c$. By (1), $\operatorname{rel}(A_n,A_0)\le c-\operatorname{ind}(A_0)$, so (C6) gives $B\in\mathcal D(\iota)$ with $A_n\subseteq B$ (by (C2)) and $\operatorname{rel}(B,A_n)\to0$. Then $B\in\mathcal L(\iota)$ by (T6), and $\operatorname{ind}(B)-\operatorname{ind}(A_n)=\operatorname{rel}(B,A_n)\to0$ by (1).

If $U\in\mathcal D(\iota)$ contains every $A_n$, Lemma~\ref{md:lem:relid}(5) with $P_k=B$, $Q_k=A_k$ gives $B\subseteq U$. The decreasing case is the same, with the decreasing case of (C6) and $P_k=A_k$, $Q_k=B$.

(3) Let $Y\in\mathcal L(\iota)$ be an upper bound of $\mathcal S$ and $\mathcal J$ the set of $J\in\mathcal L(\iota)$ contained in every upper bound of $\mathcal S$ in $\mathcal D(\iota)$. Then $g+o^\iota_\varphi\in\mathcal J$ for $g\in\mathcal S$ (Lemma~\ref{md:lem:shiftcalc}(3)), $J+J'\in\mathcal J$ for $J,J'\in\mathcal J$, and $\operatorname{ind}(J)\le\operatorname{ind}(Y)$ for $J\in\mathcal J$ by (1).

Let $\sigma=\sup_{J\in\mathcal J}\operatorname{ind}(J)$, $J_n\in\mathcal J$ with $\operatorname{ind}(J_n)>\sigma-1/n$ and $J'_n=J_1+\dots+J_n\in\mathcal J$. By (2), $(J'_n)$ has a least upper bound $N\in\mathcal L(\iota)$ in $\mathcal D(\iota)$ with $\operatorname{ind}(N)=\sigma$, and every upper bound of $\mathcal S$ contains all $J'_n$, hence $N$. For $g\in\mathcal S$ and $J=g+o^\iota_\varphi$, $J+J'_n\in\mathcal J$, and by Lemma~\ref{md:lem:relid}(1) and (1),
\[
 \operatorname{rel}(J,N)\le\operatorname{rel}(J,J'_n)=\operatorname{rel}(J+J'_n,J'_n)=\operatorname{ind}(J+J'_n)-\operatorname{ind}(J'_n)\le\sigma-\operatorname{ind}(J_n)\longrightarrow0 .
\]
So $g\subseteq J\subseteq N$ by (C2), and $N$ is the least upper bound of $\mathcal S$.
\end{proof}

\begin{lemma}\label{md:lem:monC}
Let $I=\R$ or $I=[0,\infty)$, and let $(S_u)_{u\in I}$ be a family in $\mathcal C(\iota)$.
\begin{enumerate}
\item If $(S_u)$ is decreasing, it has a greatest lower bound $S_\infty$ in $\mathcal C(\iota)$, and $\operatorname{rel}(S_u,S_\infty+o^\iota_\varphi)\to0$ as $u\to\infty$, for every $\varphi\ge0$.
\item If $(S_u)$ is increasing and has an upper bound $U\in\mathcal C(\iota)$, it has a least upper bound $S^\infty$ in $\mathcal C(\iota)$, and $\operatorname{rel}(S^\infty,S_u+o^\iota_\varphi)\to0$ as $u\to\infty$, for every $\varphi\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $n\in\N$. The sequence $(S_k+o^\iota_n)_{k\in\N}$ decreases in $\mathcal L(\iota)$ (Lemma~\ref{md:lem:shiftcalc}(3)) and contains $o^\iota_n$, so $\operatorname{ind}(S_k+o^\iota_n)\ge\operatorname{ind}(o^\iota_n)$ by Lemma~\ref{md:lem:Llim}(1). By Lemma~\ref{md:lem:Llim}(2) it has a greatest lower bound $B_n\in\mathcal L(\iota)$ in $\mathcal D(\iota)$ with $\operatorname{rel}(S_k+o^\iota_n,B_n)\to0$ $(k\to\infty)$.

We claim $B_n=B_{n+1}+o^\iota_n$. As $o^\iota_{n+1}\subseteq o^\iota_n$, $B_{n+1}+o^\iota_n\subseteq S_k+o^\iota_{n+1}+o^\iota_n=S_k+o^\iota_n$ for all $k$, so $B_{n+1}+o^\iota_n\subseteq B_n$. Conversely, by Lemma~\ref{md:lem:relid}(1),
\[
 \operatorname{rel}(S_k+o^\iota_n,B_{n+1}+o^\iota_n)=\operatorname{rel}\bigl((S_k+o^\iota_{n+1})+o^\iota_n,B_{n+1}+o^\iota_n\bigr)\le\operatorname{rel}(S_k+o^\iota_{n+1},B_{n+1})\longrightarrow0,
\]
and Lemma~\ref{md:lem:relid}(5) with $X=B_n\subseteq P_k=S_k+o^\iota_n$ and $Q_k=B_{n+1}+o^\iota_n$ gives $B_n\subseteq B_{n+1}+o^\iota_n$. By (T7) there is $S_\infty\in\mathcal C(\iota)$ with $S_\infty+o^\iota_n=B_n$ for all $n$. Then $S_\infty+o^\iota_n\subseteq S_k+o^\iota_n$ for all $n$, so $S_\infty\subseteq S_k$ by Lemma~\ref{md:lem:latbasic}(2), and $S_\infty\subseteq S_u$ for $u\in I$, as $S_k\subseteq S_u$ for $k\ge u$.

If $B\in\mathcal C(\iota)$ and $B\subseteq S_u$ for all $u$, then $B+o^\iota_n\subseteq S_k+o^\iota_n$ for all $k$, so $B+o^\iota_n\subseteq B_n=S_\infty+o^\iota_n$ for all $n$ and $B\subseteq S_\infty$ by Lemma~\ref{md:lem:latbasic}(2). Finally, for $\varphi\ge0$, $n=\lceil\varphi\rceil$ and $u\ge k\in\N$, since $o^\iota_n\subseteq o^\iota_\varphi$ and $S_u\subseteq S_k$,
\[
 \operatorname{rel}(S_u,S_\infty+o^\iota_\varphi)\le\operatorname{rel}(S_k,S_\infty+o^\iota_n)\le\operatorname{rel}(S_k+o^\iota_n,B_n)\longrightarrow0\qquad(k\to\infty).
\]

(2) Fix $n\in\N$. The sequence $(S_k+o^\iota_n)_{k\in\N}$ increases in $\mathcal L(\iota)$ and lies in $U+o^\iota_n\in\mathcal L(\iota)$, so $\operatorname{ind}(S_k+o^\iota_n)\le\operatorname{ind}(U+o^\iota_n)$, and Lemma~\ref{md:lem:Llim}(2) gives its least upper bound $B_n\in\mathcal L(\iota)$ in $\mathcal D(\iota)$ with $\operatorname{rel}(B_n,S_k+o^\iota_n)\to0$.

As $S_k+o^\iota_n\subseteq B_{n+1}+o^\iota_n$ for all $k$, $B_n\subseteq B_{n+1}+o^\iota_n$. Conversely, $\operatorname{rel}(B_{n+1}+o^\iota_n,S_k+o^\iota_n)\le\operatorname{rel}(B_{n+1},S_k+o^\iota_{n+1})\to0$ by Lemma~\ref{md:lem:relid}(1), and Lemma~\ref{md:lem:relid}(5) with $P_k=B_{n+1}+o^\iota_n$, $Q_k=S_k+o^\iota_n\subseteq B_n$ gives $B_{n+1}+o^\iota_n\subseteq B_n$.

By (T7) there is $S^\infty\in\mathcal C(\iota)$ with $S^\infty+o^\iota_n=B_n$ for all $n$. Then $S_k+o^\iota_n\subseteq S^\infty+o^\iota_n$ for all $n$, so $S_k\subseteq S^\infty$ by Lemma~\ref{md:lem:latbasic}(2), and $S_u\subseteq S_k\subseteq S^\infty$ for $k\ge u$. If $B\in\mathcal C(\iota)$ contains every $S_u$, then $B_n\subseteq B+o^\iota_n$, i.e.\ $S^\infty+o^\iota_n\subseteq B+o^\iota_n$ for all $n$, and $S^\infty\subseteq B$.

For $\varphi\ge0$,
\[
 n=\lceil\varphi\rceil,\qquad u\ge k\in\N,\qquad \operatorname{rel}(S^\infty,S_u+o^\iota_\varphi)\le\operatorname{rel}(B_n,S_k+o^\iota_n)\to0.
\]
\end{proof}

\begin{lemma}\label{md:lem:mu}
Let $S,S'\in\mathcal C(\iota)$ with $S,S'\subseteq o^\iota$, and $t\in\Z^{\kappa\times\iota}$; then $tS\in\mathcal C(\kappa)$, $tS\subseteq o^\kappa$, and $S\cap t^{-1}0\in\mathcal C(\iota)$ by (T1).
\begin{enumerate}
\item For $\varphi,\vartheta\ge0$,
\[
 f_S(\varphi+\vartheta)-f_S(\varphi)=\operatorname{rel}(S\cap o^\iota_\varphi,o^\iota_{\varphi+\vartheta})=\operatorname{rel}(S,\operatorname{sh}_\vartheta S+o^\iota_{\varphi+\vartheta})\le\vartheta|\iota|;
\]
it is nondecreasing in $\varphi$ and tends to $\operatorname{rel}(S,\operatorname{sh}_\vartheta S)=\vartheta\mu(S)$ as $\varphi\to\infty$. In particular $\mu(S)\le|\iota|$.
\item $f_S(\varphi)\le\varphi\mu(S)$ for $\varphi\ge0$, and $f_S(\varphi)/\varphi\to\mu(S)$ as $\varphi\to\infty$.
\item $S\subseteq S'$ implies $\mu(S)\le\mu(S')$; $\mu(S+S')+\mu(S\cap S')=\mu(S)+\mu(S')$; $\mu(S)=\mu(tS)+\mu(S\cap t^{-1}0)$.
\item If $f_S(\varphi)=\varphi r$ for all $\varphi\ge0$, then $S$ is pure and $\mu(S)=r$. If $S$ is pure, then $f_S(\varphi)=\operatorname{rel}(S,\operatorname{sh}_\varphi S)=\varphi\mu(S)$ for $\varphi\ge0$, and $\lambda_T(S)=\mu(S)$.
\item If $X\subseteq Y$ are pure and $\lambda_T(Y)\le\lambda_T(X)$, then $X=Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (C3), (C4) for $S\cap o^\iota_{\varphi+\vartheta}\subseteq S\cap o^\iota_\varphi\subseteq S$ and (C3),
\[
 \begin{aligned}f_S(\varphi+\vartheta)&=\operatorname{rel}(S,S\cap o^\iota_\varphi)+\operatorname{rel}(S\cap o^\iota_\varphi,S\cap o^\iota_{\varphi+\vartheta})\\&=f_S(\varphi)+\operatorname{rel}(S\cap o^\iota_\varphi,o^\iota_{\varphi+\vartheta}),\end{aligned}
\]
and $\operatorname{rel}(S\cap o^\iota_\varphi,o^\iota_{\varphi+\vartheta})\le\operatorname{rel}(o^\iota_\varphi,o^\iota_{\varphi+\vartheta})=\vartheta|\iota|$ (Lemma~\ref{md:lem:shiftcalc}(2)); all terms are finite by Lemma~\ref{md:lem:shiftcalc}(3). By Lemma~\ref{md:lem:relid}(2) with $B=\operatorname{sh}_\vartheta S\subseteq S$ (T3), and by (T3) and Lemma~\ref{md:lem:shiftcalc}(2),
\[
 f_S(\varphi+\vartheta)=\operatorname{rel}(S,\operatorname{sh}_\vartheta S+o^\iota_{\varphi+\vartheta})+\operatorname{rel}(\operatorname{sh}_\vartheta S,\operatorname{sh}_\vartheta o^\iota_\varphi)=\operatorname{rel}(S,\operatorname{sh}_\vartheta S+o^\iota_{\varphi+\vartheta})+f_S(\varphi).
\]
By Lemma~\ref{md:lem:shiftcalc}(4), $\operatorname{rel}(S,\operatorname{sh}_\vartheta S+o^\iota_{\varphi+\vartheta})$ is nondecreasing in $\varphi$ with limit $\ell(\vartheta)=\operatorname{rel}(S,\operatorname{sh}_\vartheta S)\le\vartheta|\iota|$. For $\vartheta,\vartheta'\ge0$, $\operatorname{sh}_{\vartheta+\vartheta'}S\subseteq\operatorname{sh}_\vartheta S\subseteq S$, and by (C4), (T3),
\[
 \ell(\vartheta+\vartheta')=\ell(\vartheta)+\operatorname{rel}(\operatorname{sh}_\vartheta S,\operatorname{sh}_\vartheta\operatorname{sh}_{\vartheta'}S)=\ell(\vartheta)+\ell(\vartheta').
\]
An additive function $\ell:[0,\infty)\to[0,\infty)$ is nondecreasing and satisfies $\ell(m/n)=(m/n)\ell(1)$; hence $\ell(\vartheta)=\vartheta\ell(1)=\vartheta\mu(S)$.

(2) $f_S(0)=\operatorname{rel}(S,o^\iota)=0$ by (C2), so $f_S(\vartheta)\le\vartheta\mu(S)$ by (1) with $\varphi=0$. By (1) with $\vartheta=1$, $d_k=f_S(k+1)-f_S(k)$ increases to $\mu(S)$, so $f_S(n)/n=(d_0+\dots+d_{n-1})/n\to\mu(S)$. As $f_S$ is nondecreasing (\eqref{c0:eq:relmono}), $f_S(\lfloor\varphi\rfloor)\le f_S(\varphi)\le f_S(\lceil\varphi\rceil)$, and $f_S(\varphi)/\varphi\to\mu(S)$.

(3) If $S\subseteq S'$, then $f_S\le f_{S'}$ by Lemma~\ref{md:lem:latbasic}(1), and $\mu(S)\le\mu(S')$ by (2). By (T3), $\operatorname{sh}_1(S+S')=\operatorname{sh}_1S+\operatorname{sh}_1S'$ and $\operatorname{sh}_1(S\cap S')=\operatorname{sh}_1S\cap\operatorname{sh}_1S'$; so Lemma~\ref{md:lem:relid}(3) with $a=\operatorname{sh}_1S$, $b=\operatorname{sh}_1S'$ gives $\mu(S)+\mu(S')=\mu(S+S')+\mu(S\cap S')$, with finite terms by (1).

Let $K=S\cap t^{-1}0$. By (T3) and Lemma~\ref{md:lem:shiftcalc}(1),
\[
 \operatorname{sh}_1(tS)=t\operatorname{sh}_1S,\qquad \operatorname{sh}_1K=\operatorname{sh}_1S\cap t^{-1}0=K\cap\operatorname{sh}_1S.
\]
By Lemma~\ref{md:lem:relid}(4) with $B=\operatorname{sh}_1S$ and (C3),
\[
 \mu(S)=\operatorname{rel}(tS,t\operatorname{sh}_1S)+\operatorname{rel}(K,\operatorname{sh}_1S)=\mu(tS)+\operatorname{rel}(K,K\cap\operatorname{sh}_1S)=\mu(tS)+\mu(K).
\]

(4) By (2), $r=\mu(S)$. For $\varphi\ge0$, $\operatorname{sh}_\varphi S\subseteq S\cap o^\iota_\varphi$ by (T3). By (1), (C4) and (C3),
\[
 \varphi\mu(S)=\operatorname{rel}(S,\operatorname{sh}_\varphi S)=\operatorname{rel}(S,S\cap o^\iota_\varphi)+\operatorname{rel}(S\cap o^\iota_\varphi,\operatorname{sh}_\varphi S)=f_S(\varphi)+\operatorname{rel}(S\cap o^\iota_\varphi,\operatorname{sh}_\varphi S).
\]
If $f_S(\varphi)=\varphi\mu(S)$, then $\operatorname{rel}(S\cap o^\iota_\varphi,\operatorname{sh}_\varphi S)=0$, so $S\cap o^\iota_\varphi=\operatorname{sh}_\varphi S$ by (C2); hence $S$ is pure. If $S$ is pure, then
\[
 f_S(\varphi)=\operatorname{rel}(S,S\cap o^\iota_\varphi)=\operatorname{rel}(S,\operatorname{sh}_\varphi S)=\varphi\mu(S),
\]
and $\lambda_T(S)=f_S(1)=\mu(S)$.

(5) By Lemma~\ref{md:lem:relid}(2) with $B=X$, $C=o^\iota_n$, and (4), $n\lambda_T(Y)=f_Y(n)=\operatorname{rel}(Y,X+o^\iota_n)+n\lambda_T(X)$ for $n\in\N$. Hence $\operatorname{rel}(Y,X+o^\iota_n)=0$, $Y\subseteq X+o^\iota_n$ for all $n$ by (C2), and $Y\subseteq X$ by Lemma~\ref{md:lem:latbasic}(2).
\end{proof}

\begin{lemma}\label{md:lem:sat}
Let $S\in\mathcal C(\iota)$ with $S\subseteq o^\iota$. The increasing family $A_\tau=o^\iota\cap\operatorname{sh}_{-\tau}S$ $(\tau\ge0)$ in $\mathcal C(\iota)$ has a least upper bound $\operatorname{sat}S$ in $\mathcal C(\iota)$. It is a saturation of $S$, and $\lambda_T(\operatorname{sat}S)=\mu(S)$. If $X$ is pure, then $\operatorname{sat}X=X$.
\end{lemma}

\begin{proof}
For $0\le\tau\le\tau'$, $\operatorname{sh}_{-\tau}S=\operatorname{sh}_{\tau'-\tau}\operatorname{sh}_{-\tau'}S\subseteq\operatorname{sh}_{-\tau'}S$ by (T3), so $(A_\tau)$ increases; $A_\tau\in\mathcal C(\iota)$ by (T1), (T3), and $A_\tau\subseteq o^\iota$.

Lemma~\ref{md:lem:monC}(2) with $U=o^\iota$ gives the least upper bound $P=\operatorname{sat}S$ in $\mathcal C(\iota)$, with $P\subseteq o^\iota$, $S=A_0\subseteq P$ and $\operatorname{rel}(P,A_\tau+o^\iota_\varphi)\to0$ $(\tau\to\infty)$ for $\varphi\ge0$.

By (T3), $\operatorname{sh}_\tau A_\tau=o^\iota_\tau\cap S$, so by (T3) and Lemma~\ref{md:lem:mu}(1),
\[
 f_{A_\tau}(\varphi)=\operatorname{rel}(\operatorname{sh}_\tau A_\tau,\operatorname{sh}_\tau o^\iota_\varphi)=\operatorname{rel}(S\cap o^\iota_\tau,o^\iota_{\tau+\varphi})=f_S(\tau+\varphi)-f_S(\tau)\longrightarrow\varphi\mu(S)\qquad(\tau\to\infty).
\]
By Lemma~\ref{md:lem:relid}(2) with $B=A_\tau\subseteq P$, $f_P(\varphi)=\operatorname{rel}(P,A_\tau+o^\iota_\varphi)+f_{A_\tau}(\varphi)\to\varphi\mu(S)$; so $f_P(\varphi)=\varphi\mu(S)$ for $\varphi\ge0$, and $P$ is pure with $\lambda_T(P)=\mu(S)$ by Lemma~\ref{md:lem:mu}(4).

If $X$ is pure and $S\subseteq X$, then
\[
 \operatorname{sh}_\tau A_\tau=o^\iota_\tau\cap S\subseteq o^\iota_\tau\cap X=\operatorname{sh}_\tau X,
\]
so $A_\tau\subseteq X$ by Lemma~\ref{md:lem:shiftcalc}(1), and $P\subseteq X$. For pure $X$ this gives $X\subseteq\operatorname{sat}X\subseteq X$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{md:inp:latcalc}]
(P1) The saturation exists by Lemma~\ref{md:lem:sat}, and $\operatorname{rel}(X,o^\iota_\varphi)=f_X(\varphi)=\varphi\lambda_T(X)$ by Lemma~\ref{md:lem:mu}(4). By Lemma~\ref{md:lem:shiftcalc}(1), (2), $o^\iota\cap o^\iota_\varphi=o^\iota_\varphi=\operatorname{sh}_\varphi o^\iota$ and $0\cap o^\iota_\varphi=0=\operatorname{sh}_\varphi0$ for $\varphi\ge0$; so $o^\iota$ and $0$ are pure, $\lambda_T(o^\iota)=\operatorname{rel}(o^\iota,o^\iota_1)=|\iota|$ by (T3) and $\lambda_T(0)=0$ by (C2).

(P3) By Lemmas~\ref{md:lem:sat} and~\ref{md:lem:mu}(3), $\lambda_T(\operatorname{sat}S)=\mu(S)=\mu(tS)+\mu(S\cap t^{-1}0)=\lambda_T(\operatorname{sat}tS)+\lambda_T(\operatorname{sat}(S\cap t^{-1}0))$.

(P4) Let $P=\operatorname{sat}S$, $P'=\operatorname{sat}S'$. By (T1) and (T3), $P\cap P'\in\mathcal C(\iota)$, $P\cap P'\subseteq o^\iota$ and $(P\cap P')\cap o^\iota_\varphi=\operatorname{sh}_\varphi P\cap\operatorname{sh}_\varphi P'=\operatorname{sh}_\varphi(P\cap P')$; so $P\cap P'$ is pure and contains $S\cap S'$, whence $\operatorname{sat}(S\cap S')\subseteq P\cap P'$.

As $\mu(P)=\lambda_T(P)=\mu(S)$, $\mu(P')=\mu(S')$ and $S+S'\subseteq P+P'\subseteq o^\iota$, Lemmas~\ref{md:lem:mu}(3), (4) and~\ref{md:lem:sat} give
\[
 \lambda_T(P\cap P')=\mu(P)+\mu(P')-\mu(P+P')\le\mu(S)+\mu(S')-\mu(S+S')=\mu(S\cap S')=\lambda_T\bigl(\operatorname{sat}(S\cap S')\bigr),
\]
and $\operatorname{sat}(S\cap S')=P\cap P'$ by Lemma~\ref{md:lem:mu}(5). Next, $tS\subseteq tP\subseteq\operatorname{sat}(tP)$, so $\operatorname{sat}(tS)\subseteq\operatorname{sat}(tP)$, and since $S\cap t^{-1}0\subseteq P\cap t^{-1}0$,
\[
 \lambda_T\bigl(\operatorname{sat}(tP)\bigr)=\mu(tP)=\mu(P)-\mu(P\cap t^{-1}0)\le\mu(S)-\mu(S\cap t^{-1}0)=\mu(tS)=\lambda_T\bigl(\operatorname{sat}(tS)\bigr);
\]
so $\operatorname{sat}(tP)=\operatorname{sat}(tS)$ by Lemma~\ref{md:lem:mu}(5).

(P2) For pure $X,Y$, $X\cap Y$ is pure (as in (P4)) and is the greatest pure object contained in $X$ and $Y$; $\operatorname{sat}(X+Y)$ (with $X+Y\in\mathcal C(\iota)$, $X+Y\subseteq o^\iota$) is the least pure object containing $X$ and $Y$. So $\operatorname{Pure}(\iota)$ is a lattice for inclusion with these operations. By Lemmas~\ref{md:lem:sat} and~\ref{md:lem:mu}(3), (4),
\[
 \lambda_T\bigl(\operatorname{sat}(X+Y)\bigr)+\lambda_T(X\cap Y)=\mu(X+Y)+\mu(X\cap Y)=\mu(X)+\mu(Y)=\lambda_T(X)+\lambda_T(Y),
\]
and $\lambda_T$ is strictly increasing by Lemma~\ref{md:lem:mu}(3), (5). Let $(X_n)$ be an increasing sequence of pure objects; $\lambda_T(X_n)$ increases to some $c\le|\iota|$. Lemma~\ref{md:lem:monC}(2), applied to $S_u=X_{\lfloor u\rfloor}$ with $U=o^\iota$, gives the least upper bound $P$ of $(X_n)$ in $\mathcal C(\iota)$, with $P\subseteq o^\iota$ and $\operatorname{rel}(P,X_n+o^\iota_\varphi)\to0$. By Lemma~\ref{md:lem:relid}(2) with $B=X_n\subseteq P$ and Lemma~\ref{md:lem:mu}(4),
\[
 f_P(\varphi)=\operatorname{rel}(P,X_n+o^\iota_\varphi)+\varphi\lambda_T(X_n)\longrightarrow\varphi c\qquad(\varphi\ge0),
\]
so $P$ is pure with $\lambda_T(P)=c$ (Lemma~\ref{md:lem:mu}(4)), and $P$ is the least upper bound of $(X_n)$ in $\operatorname{Pure}(\iota)$. If $(X_n)$ decreases, Lemma~\ref{md:lem:monC}(1) (with $S_u=X_{\max(\lfloor u\rfloor,0)}$) gives the greatest lower bound $P\subseteq X_0\subseteq o^\iota$ in $\mathcal C(\iota)$ with $\operatorname{rel}(X_n,P+o^\iota_\varphi)\to0$, and Lemma~\ref{md:lem:relid}(2) with $B=P\subseteq X_n$ gives $\varphi\lambda_T(X_n)=\operatorname{rel}(X_n,P+o^\iota_\varphi)+f_P(\varphi)$, so $f_P(\varphi)=\varphi\lim_n\lambda_T(X_n)$ and $P$ is the greatest lower bound in $\operatorname{Pure}(\iota)$ with $\lambda_T(P)=\lim_n\lambda_T(X_n)$.

(P5) is Lemma~\ref{md:lem:Llim}(1), and (P7) is Lemma~\ref{md:lem:monC}(1).

(P6) Put $r(b)=\lambda_T(X_b)$, nonincreasing in $b$ by Lemma~\ref{md:lem:mu}(3), (4), with $0\le r\le|\iota|$, and $h(b)=r(b)-|\iota|\mathbf 1_{b<0}$. For $a\le c$ let
\[
 \mathcal S(a,c)=\{o^\iota_{-a}\}\cup\{\operatorname{sh}_{-b}X_b:b\le c\}\subseteq\mathcal C(\iota).
\]
For $d\ge\max(a,c)$, $o^\iota_{-d}\in\mathcal L(\iota)$ is an upper bound of $\mathcal S(a,c)$, since $o^\iota_{-a}\subseteq o^\iota_{-d}$ and $\operatorname{sh}_{-b}X_b\subseteq\operatorname{sh}_{-b}o^\iota=o^\iota_{-b}\subseteq o^\iota_{-d}$ for $b\le c$ (Lemma~\ref{md:lem:shiftcalc}(1), (2)).

By Lemma~\ref{md:lem:Llim}(3), $\mathcal S(a,c)$ has a least upper bound $N_c=N_c^a\in\mathcal L(\iota)$ in $\mathcal D(\iota)$; $N_c$ increases with $c$, $N_c\subseteq o^\iota_{-c}$ (take $d=c$), and $N_a=o^\iota_{-a}$.

\emph{Step 1: $\operatorname{ind}(N^a_c)=a|\iota|+\int_a^cr(b)\,db$.} Let $a\le x\le y$. By Lemma~\ref{md:lem:latbasic}(1), $N_x\subseteq o^\iota_{-x}$, (T3) and Lemma~\ref{md:lem:mu}(4),
\[
 \operatorname{rel}(N_y,N_x)\ge\operatorname{rel}(\operatorname{sh}_{-y}X_y,N_x)\ge\operatorname{rel}(\operatorname{sh}_{-y}X_y,o^\iota_{-x})=\operatorname{rel}(X_y,o^\iota_{y-x})=(y-x)\,r(y).
\]
The object $N_x+\operatorname{sh}_{-y}X_x$ is an upper bound of $\mathcal S(a,y)$: the members of $\mathcal S(a,x)$ lie in $N_x$, and for $x<b\le y$, $\operatorname{sh}_{-b}X_b\subseteq\operatorname{sh}_{-b}X_x=\operatorname{sh}_{y-b}\operatorname{sh}_{-y}X_x\subseteq\operatorname{sh}_{-y}X_x$ by (T3).

Hence $N_y\subseteq N_x+\operatorname{sh}_{-y}X_x$, and by Lemma~\ref{md:lem:latbasic}(1), Lemma~\ref{md:lem:relid}(1), $\operatorname{sh}_{-x}X_x\subseteq N_x$, (T3) and Lemma~\ref{md:lem:mu}(4),
\[
 \begin{aligned}\operatorname{rel}(N_y,N_x)&\le\operatorname{rel}(N_x+\operatorname{sh}_{-y}X_x,N_x)=\operatorname{rel}(\operatorname{sh}_{-y}X_x,N_x)\\&\le\operatorname{rel}(\operatorname{sh}_{-y}X_x,\operatorname{sh}_{-x}X_x)=\operatorname{rel}(X_x,\operatorname{sh}_{y-x}X_x)=(y-x)\,r(x).\end{aligned}
\]
By Lemma~\ref{md:lem:Llim}(1), $V(c)=\operatorname{ind}(N_c)$ satisfies $(y-x)r(y)\le V(y)-V(x)\le(y-x)r(x)$, and $\int_x^yr$ satisfies the same bounds. Summing over the subdivision $x_i=a+i(c-a)/m$ $(0\le i\le m)$,
\[
 \Bigl|V(c)-V(a)-\int_a^cr(b)\,db\Bigr|\le\frac{c-a}m\sum_{i<m}\bigl(r(x_i)-r(x_{i+1})\bigr)=\frac{c-a}m\bigl(r(a)-r(c)\bigr)\longrightarrow0\qquad(m\to\infty),
\]
and $V(a)=\operatorname{ind}(o^\iota_{-a})=a|\iota|$ by Lemma~\ref{md:lem:shiftcalc}(2).

\emph{Step 2: $a\le0$, $c\to\infty$.} For $j\in\N$, Step 1 and $\int_a^j|\iota|\mathbf 1_{b<0}\,db=-a|\iota|$ give $\operatorname{ind}(N^a_j)=\int_a^jh(b)\,db\to\int_{(a,\infty)}h=:I(a)$, as $h$ is integrable. By Lemma~\ref{md:lem:Llim}(2), $(N^a_j)_j$ has a least upper bound $M_a\in\mathcal L(\iota)$ in $\mathcal D(\iota)$ with $\operatorname{ind}(M_a)=I(a)$.

Every element of $\mathcal S(a)=\{o^\iota_{-a}\}\cup\{\operatorname{sh}_{-b}X_b:b\in\R\}$ lies in some $\mathcal S(a,j)$, and an upper bound of $\mathcal S(a)$ in $\mathcal D(\iota)$ contains every $N^a_j$; so $M_a$ is the least upper bound of $\mathcal S(a)$ in $\mathcal D(\iota)$.

\emph{Step 3: $a=-k\to-\infty$.} For $k\le k'$ in $\N$, $o^\iota_{k'}\subseteq o^\iota_k\subseteq M_{-k}$, so $M_{-k}$ is an upper bound of $\mathcal S(-k')$ and $M_{-k'}\subseteq M_{-k}$. As $\operatorname{ind}(M_{-k})=I(-k)\to\int_\R h$, Lemma~\ref{md:lem:Llim}(2) gives the greatest lower bound $B\in\mathcal L(\iota)$ of $(M_{-k})$ in $\mathcal D(\iota)$ with $\operatorname{ind}(B)=\int_\R h$.

Each $\operatorname{sh}_{-b}X_b$ lies in every $M_{-k}$, hence in $B$. If $B'\in\mathcal C(\iota)$ contains every $\operatorname{sh}_{-b}X_b$, then $B'+o^\iota_k$ is an upper bound of $\mathcal S(-k)$, so $B\subseteq M_{-k}\subseteq B'+o^\iota_k$ for all $k$, and $B\subseteq B'$ by Lemma~\ref{md:lem:latbasic}(2). Hence $B$ is the least upper bound of $\{\operatorname{sh}_{-b}X_b\}$ in $\mathcal C(\iota)$.
\end{proof}

\begin{definition}\label{md:def:valued}
A \emph{valuation} on a lattice $(\mathfrak V,\wedge,\vee)$ is a function $\operatorname{val}:\mathfrak V\to\R$ with $\operatorname{val}(a\vee b)+\operatorname{val}(a\wedge b)=\operatorname{val}(a)+\operatorname{val}(b)$, $\operatorname{val}(a)<\operatorname{val}(b)$ for $a<b$, such that every monotone sequence with bounded values has a least upper bound (if increasing) or greatest lower bound (if decreasing) $c$ with $\operatorname{val}(c)=\lim\operatorname{val}(a_n)$.

Put $\operatorname{d}(a,b)=\operatorname{val}(a\vee b)-\operatorname{val}(a\wedge b)$.
\end{definition}

By Lemma~\ref{c0:lem:lambda}(1), (2), (3), (6), $\lambda$ is a valuation on $\mathcal D(\iota)$ for every filtered space, with $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$.

\begin{lemma}\label{md:lem:valued}
Let $\operatorname{val}$ be a valuation on $\mathfrak V$ and $a,b,c\in\mathfrak V$.
\begin{enumerate}
\item $\operatorname d(a,b)=\operatorname{val}a+\operatorname{val}b-2\operatorname{val}(a\wedge b)$, $|\operatorname{val}a-\operatorname{val}b|\le\operatorname d(a,b)$, and $\operatorname d$ is a metric.
\item $\operatorname d(a\wedge c,b\wedge c)\le\operatorname d(a,b)$.
\item Every $\operatorname d$-Cauchy sequence converges.
\item A monotone map $f:\mathfrak V\to\mathfrak V'$ to a lattice with a valuation $\operatorname{val}'$ such that $\operatorname{val}'\circ f=\operatorname{val}$ satisfies $\operatorname d'(fa,fb)\le\operatorname d(a,b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The formula is modularity. Then $\operatorname{val}a-\operatorname{val}b\le\operatorname{val}(a\vee b)-\operatorname{val}(a\wedge b)$, and $\operatorname d(a,b)=0$ forces $a\wedge b=a\vee b$ by strict monotonicity, i.e.\ $a=b$. For the triangle inequality, $\operatorname d(a,c)=2\operatorname{val}(a\vee c)-\operatorname{val}a-\operatorname{val}c$, $a\vee c\le x\vee y$ with $x=a\vee b$, $y=b\vee c$, $x\wedge y\ge b$, and
\[
 \operatorname{val}(a\vee c)\le\operatorname{val}(x\vee y)=\operatorname{val}x+\operatorname{val}y-\operatorname{val}(x\wedge y)\le\operatorname{val}(a\vee b)+\operatorname{val}(b\vee c)-\operatorname{val}b ;
\]
doubling and subtracting $\operatorname{val}a+\operatorname{val}c$ gives $\operatorname d(a,c)\le\operatorname d(a,b)+\operatorname d(b,c)$.

(2) By (1) and $\operatorname{val}(a\wedge c)=\operatorname{val}a+\operatorname{val}c-\operatorname{val}(a\vee c)$,
\[
 \operatorname d(a\wedge c,b\wedge c)-\operatorname d(a,b)=2\operatorname{val}c+2\operatorname{val}(a\wedge b)-\operatorname{val}(a\vee c)-\operatorname{val}(b\vee c)-2\operatorname{val}(a\wedge b\wedge c).
\]
Modularity gives $\operatorname{val}(a\wedge b)+\operatorname{val}c=\operatorname{val}((a\wedge b)\vee c)+\operatorname{val}(a\wedge b\wedge c)$, and $(a\wedge b)\vee c\le(a\vee c)\wedge(b\vee c)$, so
\[
 2\operatorname{val}((a\wedge b)\vee c)\le\operatorname{val}(a\vee c)+\operatorname{val}(b\vee c).
\]
Hence the difference is $\le0$.

(3) Passing to a subsequence, $\operatorname d(a_n,a_{n+1})\le2^{-n}$. For $m\ge n$ let $c_{n,m}=a_n\wedge\dots\wedge a_m$. As $c_{n,m}\le a_m$, $c_{n,m}\vee a_{m+1}\le a_m\vee a_{m+1}$, and
\[
 \operatorname{val}c_{n,m+1}=\operatorname{val}c_{n,m}+\operatorname{val}a_{m+1}-\operatorname{val}(c_{n,m}\vee a_{m+1})\ge\operatorname{val}c_{n,m}-\operatorname d(a_m,a_{m+1}).
\]
So $\operatorname{val}c_{n,m}\ge\operatorname{val}a_n-2^{1-n}$, and $b_n=\bigwedge_mc_{n,m}$ exists with $b_n\le a_n$, $\operatorname d(b_n,a_n)=\operatorname{val}a_n-\operatorname{val}b_n\le2^{1-n}$. The sequence $(b_n)$ is increasing with $\operatorname{val}b_n\le\operatorname{val}a_n$ bounded (by (1), $(\operatorname{val}a_n)$ is Cauchy), so $c=\bigvee_nb_n$ exists with $\operatorname d(b_n,c)=\operatorname{val}c-\operatorname{val}b_n\to0$.

Hence $\operatorname d(a_n,c)\to0$; a Cauchy sequence with a convergent subsequence converges.

(4) $fa\vee fb\le f(a\vee b)$ and $fa\wedge fb\ge f(a\wedge b)$, so
\[
 \operatorname d'(fa,fb)\le\operatorname{val}(a\vee b)-\operatorname{val}(a\wedge b).
\]
\end{proof}

\begin{lemma}\label{md:lem:ext}
Let $\mathfrak V,\mathfrak V'$ be lattices with valuations, and let $\mathcal R\subseteq\mathfrak V\times\mathfrak V'$ be a relation such that
\begin{enumerate}
\item[(i)] $\operatorname{val}'a'=\operatorname{val}a$ whenever $(a,a')\in\mathcal R$;
\item[(ii)] $(a,a'),(b,b')\in\mathcal R$ implies $(a\wedge b,a'\wedge b')\in\mathcal R$;
\item[(iii)] $\{a:\exists a',(a,a')\in\mathcal R\}$ is $\operatorname d$-dense in $\mathfrak V$.
\end{enumerate}
Then there is a unique map $f:\mathfrak V\to\mathfrak V'$ with $\operatorname d'(fa,fb)\le\operatorname d(a,b)$ and $fa=a'$ for $(a,a')\in\mathcal R$; moreover $\operatorname{val}'\circ f=\operatorname{val}$ and $f(a\wedge b)=fa\wedge fb$.
\end{lemma}

\begin{proof}
For $(a,a'),(b,b')\in\mathcal R$, by (i), (ii) and Lemma~\ref{md:lem:valued}(1),
\[
 \operatorname d'(a',b')=\operatorname{val}a'+\operatorname{val}b'-2\operatorname{val}(a'\wedge b')=\operatorname{val}a+\operatorname{val}b-2\operatorname{val}(a\wedge b)=\operatorname d(a,b).
\]
In particular $a'$ is determined by $a$. Given $a\in\mathfrak V$, choose $(b_n,b'_n)\in\mathcal R$ with $b_n\to a$ by (iii). Then $(b'_n)$ is Cauchy, and converges to some $fa$ by Lemma~\ref{md:lem:valued}(3); by the isometry, $fa$ does not depend on the choice, $fa=a'$ for $(a,a')\in\mathcal R$, and $\operatorname d'(fa,fb)=\lim\operatorname d'(b'_n,c'_n)=\lim\operatorname d(b_n,c_n)=\operatorname d(a,b)$; uniqueness follows from density.

By Lemma~\ref{md:lem:valued}(1),
\[
 \operatorname{val}'(fa)=\lim\operatorname{val}'b'_n=\lim\operatorname{val}b_n=\operatorname{val}a.
\]
Finally $(a,b)\mapsto f(a\wedge b)$ and $(a,b)\mapsto fa\wedge fb$ are continuous by Lemma~\ref{md:lem:valued}(2) (applied in both variables) and agree on pairs from the dense set of (iii) by (ii); hence they agree everywhere.
\end{proof}

\subsection{Completion of length categories}\label{md:sss:compl}
We prove that a length category without completeness embeds densely into a length category (Proposition~\ref{md:inp:compl}): we pass to an ultrapower and keep the limits of sequences from the given category (Lemma~\ref{md:lem:ultra}), and then pass to a quotient in which $\operatorname{rel}=0$ becomes inclusion (Lemma~\ref{md:lem:strict}). This is used for the base change in \S\ref{md:sss:bcproof}. Throughout, $K$ is a field.

\begin{proposition}[Completion of length categories]\label{md:inp:compl}
Let $\mathcal N_0=(W_0,\mathcal D_0,\operatorname{rel}_0)$ satisfy (C1)--(C5) and (C7) of Definition~\ref{c0:def:lencat} over $K$. There are a length category $\mathcal N=(W_{\mathcal N},\mathcal D_{\mathcal N},\operatorname{rel}_{\mathcal N})$ over $K$ and maps $\phi_\iota:\mathcal D_0(\iota)\to\mathcal D_{\mathcal N}(\iota)$ such that, for all finite $\iota,\kappa$, $A,B\in\mathcal D_0(\iota)$, $B'\in\mathcal D_0(\kappa)$ and $t\in K^{\kappa\times\iota}$,
\[
 \begin{aligned}
 &\phi(0)=0,\quad\phi(W_0^\iota)=W_{\mathcal N}^\iota,\quad\phi(A+B)=\phi A+\phi B,\quad\phi(A\cap B)=\phi A\cap\phi B,\\
 &\phi(tA)=t\phi A,\quad\phi(t^{-1}B')=t^{-1}\phi B',
 \end{aligned}
\]
$\operatorname{rel}_{\mathcal N}(\phi A,\phi B)=\operatorname{rel}_0(A,B)$, and for every $X\in\mathcal D_{\mathcal N}(\iota)$ and $\varepsilon>0$ there is $A\in\mathcal D_0(\iota)$ with
\[
 \operatorname{d}(\phi A,X)=\operatorname{rel}_{\mathcal N}(\phi A,X)+\operatorname{rel}_{\mathcal N}(X,\phi A)<\varepsilon.
\]
\end{proposition}

A \emph{prelength category} over $K$ is a triple $(W,\mathcal D,\operatorname{rel})$ as in Definition~\ref{c0:def:lencat} satisfying (C1), (C3), (C4), (C5), (C7) and
\begin{enumerate}
\item[(C2$'$)] $A\subseteq B\Rightarrow\operatorname{rel}(A,B)=0$.
\end{enumerate}
We put $\lambda(A)=\operatorname{rel}(A,0)$ and $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$. Every family satisfying (C1)--(C5) and (C7) is a prelength category.

\begin{lemma}\label{md:lem:pre}
Let $(W,\mathcal D,\operatorname{rel})$ be a prelength category over $K$, $A,A',B,C\in\mathcal D(\iota)$, $Y,Y'\in\mathcal D(\kappa)$ and $t\in K^{\kappa\times\iota}$.
\begin{enumerate}
\item Lemma~\ref{c0:lem:lambda}(1), (2), (4), (5) hold; $\lambda$ is monotone and modular on $(\mathcal D(\iota),+,\cap)$, and the rules \eqref{eq:relrules} hold for $\operatorname{rel}$.
\item $\operatorname{rel}(A\cap C,B\cap C)\le\operatorname{rel}(A,B)$, $\operatorname{rel}(A+C,B+C)\le\operatorname{rel}(A,B)$, $\operatorname{rel}(tA,tB)\le\operatorname{rel}(A,B)$ and $\operatorname{rel}(t^{-1}Y,t^{-1}Y')\le\operatorname{rel}(Y,Y')$. Hence $\operatorname d$ is a pseudometric, and $+$, $\cap$, images and preimages are $1$-Lipschitz for $\operatorname d$ in each argument.
\item $\operatorname d(A,A')=0 \Longrightarrow \operatorname{rel}(A,B)=\operatorname{rel}(A',B),\quad \operatorname{rel}(B,A)=\operatorname{rel}(B,A')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The proofs of \eqref{c0:eq:relmono} and of Lemma~\ref{c0:lem:lambda}(1), (2), (4), (5) use only (C1), (C2$'$), (C3)--(C5) and (C7). By (C4), $B\subseteq A\Rightarrow\lambda(A)=\operatorname{rel}(A,B)+\lambda(B)\ge\lambda(B)$; modularity is Lemma~\ref{c0:lem:lambda}(2), and \eqref{eq:relrules} follows from monotonicity and modularity.

(2) By (1), $\operatorname{rel}(X,Z)=\lambda(X+Z)-\lambda(Z)=\lambda(X)-\lambda(X\cap Z)$ is nondecreasing in $X$. Hence
\[
 \operatorname{rel}(A\cap C,B\cap C)=\lambda(A\cap C)-\lambda(A\cap B\cap C)=\operatorname{rel}(A\cap C,B)\le\operatorname{rel}(A,B),
\]
and by \eqref{eq:relrules}, $\operatorname{rel}(A+C,B+C)\le\operatorname{rel}(A,B+C)+\operatorname{rel}(C,B+C)=\operatorname{rel}(A,B+C)\le\operatorname{rel}(A,B)$. Images: Lemma~\ref{c0:lem:lambda}(4). By (C3), (C5) and $tt^{-1}Y\subseteq Y$,
\[
 \operatorname{rel}(t^{-1}Y,t^{-1}Y')=\operatorname{rel}\bigl(t^{-1}Y,t^{-1}(Y\cap Y')\bigr)=\operatorname{rel}(tt^{-1}Y+Y\cap Y',Y\cap Y')\le\operatorname{rel}(Y,Y').
\]
The triangle inequality for $\operatorname d$ is \eqref{eq:relrules}; for two arguments, $\operatorname d(X\ast Y,X'\ast Y')\le\operatorname d(X\ast Y,X'\ast Y)+\operatorname d(X'\ast Y,X'\ast Y')$.

(3) As $\operatorname{rel}(A,A')=\operatorname{rel}(A',A)=0$, \eqref{eq:relrules} gives
\[
 \begin{aligned}
 &\operatorname{rel}(A,B)\le\operatorname{rel}(A,A')+\operatorname{rel}(A',B)=\operatorname{rel}(A',B),&&\operatorname{rel}(A',B)\le\operatorname{rel}(A',A)+\operatorname{rel}(A,B)=\operatorname{rel}(A,B),\\
 &\operatorname{rel}(B,A)\le\operatorname{rel}(B,A')+\operatorname{rel}(A',A)=\operatorname{rel}(B,A'),&&\operatorname{rel}(B,A')\le\operatorname{rel}(B,A)+\operatorname{rel}(A,A')=\operatorname{rel}(B,A).
 \end{aligned}
\]
\end{proof}

\begin{lemma}\label{md:lem:strict}
In this lemma and its proof, $K$ is an arbitrary commutative ring. Let $W$ be a $K$-module with sets $\mathcal D(\iota)$ of submodules of $W^\iota$ satisfying (C1), and let $\preccurlyeq$ be relations on the sets $\mathcal D(\iota)$ such that for $A,B,C\in\mathcal D(\iota)$, $t\in K^{\kappa\times\iota}$, $t'\in K^{\iota\times\kappa}$:
\[
 \begin{aligned}
 &A\subseteq B\Rightarrow A\preccurlyeq B,\qquad A\preccurlyeq B\preccurlyeq C\Rightarrow A\preccurlyeq C,\\
 &A\preccurlyeq B\Rightarrow A\cap C\preccurlyeq B\cap C,\ A+C\preccurlyeq B+C,\ tA\preccurlyeq tB,\ t'^{-1}A\preccurlyeq t'^{-1}B.
 \end{aligned}
\]
There are a $K$-module $W'$, sets $\mathcal D'(\iota)$ of submodules of $W'^\iota$ satisfying (C1), and surjective maps $\phi_\iota:\mathcal D(\iota)\to\mathcal D'(\iota)$ commuting with $0$, $W^\iota$, $+$, $\cap$, images and preimages by matrices over $K$, such that $\phi A\subseteq\phi B\iff A\preccurlyeq B$.
\end{lemma}

\begin{proof}
\emph{Symbols.} Let $\Xi_0=\varnothing$ and let $\Xi_{e+1}$ be the set of tuples $(n,m,T,x,j)$ with $n,m\in\N$, $T\in\mathcal D([n]\sqcup[m])$, $x\in\Xi_e^{[n]}$ and $j\in[m]$; by induction $\Xi_e\subseteq\Xi_{e+1}$. Put $\Xi=\bigcup_e\Xi_e$ and $\operatorname{dp}(p)=\min\{e:p\in\Xi_e\}$.

A \emph{generator} is $g=(n_g,m_g,T_g,x_g)$ with $T_g\in\mathcal D([n_g]\sqcup[m_g])$ and $x_g\in\Xi^{[n_g]}$; its symbols are $g_j=(n_g,m_g,T_g,x_g,j)$, and $y_g=(g_j)_{j\in[m_g]}$ is injective.

Put $\operatorname{dp}(g)=\max_i\operatorname{dp}(x_{g,i})$ ($0$ if $n_g=0$); then $\operatorname{dp}(g_j)=\operatorname{dp}(g)+1$. Distinct generators have disjoint sets of symbols, and
\begin{equation}\label{md:eq:dp}
 \operatorname{dp}(h)\le\operatorname{dp}(g)\ \Rightarrow\ \text{no }x_{h,i}\text{ is a symbol of }g,
\end{equation}
as $\operatorname{dp}(x_{h,i})\le\operatorname{dp}(h)\le\operatorname{dp}(g)<\operatorname{dp}(g_j)$.

\emph{Conditions.} Let $\Omega=W^\Xi$ and $F=K^{(\Xi)}$ (finitely supported functions $\Xi\to K$). For a finite set $\alpha$, $S\in\mathcal D(\alpha)$, $v\in F^\alpha$ and $x\in\Xi^\alpha$ put
\[
 \langle v\in S\rangle=\Bigl\{\omega\in\Omega:\Bigl(\sum_{p\in\Xi}v_a(p)\,\omega(p)\Bigr)_{a\in\alpha}\in S\Bigr\},\qquad\langle x\in S\rangle=\langle\delta_x\in S\rangle=\{\omega:\omega\circ x\in S\},
\]
with $\delta_x=(\mathbf 1_{x_a})_{a\in\alpha}$; these are submodules of $\Omega$. For $V\in K^{\beta\times\alpha}$, $\langle Vv\in S'\rangle=\langle v\in V^{-1}S'\rangle$; for $f:\alpha\to\beta$ and $z\in\Xi^\beta$, $\langle z\circ f\in S\rangle=\langle z\in r_f^{-1}S\rangle$, where $r_f\in K^{\alpha\times\beta}$ is the matrix of $u\mapsto u\circ f$; and
\[
 \langle x\in S\rangle\cap\langle x'\in S'\rangle=\langle(x,x')\in S\oplus S'\rangle.
\]

If $z$ is injective, then $\langle z\in S\rangle\subseteq\langle z\in S'\rangle\Rightarrow S\subseteq S'$ (extend $u\in S$ by $0$ outside the image of $z$). Finitely many tuples $x^{(l)}$ are $x^{(l)}=z\circ f_l$ with one injective $z$, and every $v\in F^\alpha$ is $v=V\delta_z$ with $z$ injective.

A submodule $P\subseteq\Omega$ is \emph{supported on} $\Sigma\subseteq\Xi$ if $P=\langle x\in S\rangle$ with $x$ taking values in $\Sigma$; finite intersections of such $P$ are such, and $\Omega=\langle\varnothing\in W^\varnothing\rangle$.

For submodules $P,Q\subseteq\Omega$ write $P\rightsquigarrow Q$ if there are $\alpha$, $x\in\Xi^\alpha$ and $S\preccurlyeq T$ in $\mathcal D(\alpha)$ with $P\subseteq\langle x\in S\rangle$ and $\langle x\in T\rangle\subseteq Q$.

\emph{Step 1: rules for $\rightsquigarrow$.}
\begin{enumerate}
\item[(a)] $P'\subseteq P\rightsquigarrow Q\subseteq Q'\Rightarrow P'\rightsquigarrow Q'$; $P\rightsquigarrow\Omega$; $P\rightsquigarrow P$ if $P$ is supported on some $\Sigma$; $S\preccurlyeq T\Rightarrow\langle v\in S\rangle\rightsquigarrow\langle v\in T\rangle$.
\item[(b)] $P\rightsquigarrow Q\rightsquigarrow Q'\Rightarrow P\rightsquigarrow Q'$, and $P\rightsquigarrow Q$, $P\rightsquigarrow Q'\Rightarrow P\rightsquigarrow Q\cap Q'$.
\item[(c)] If $z\in\Xi^\alpha$ is injective and $\langle z\in S\rangle\rightsquigarrow\langle z\in T\rangle$, then $S\preccurlyeq T$.
\item[(d)] Let $\Sigma\subseteq\Xi$, $C$, $A$ supported on $\Sigma$, $x\in\Sigma^\iota$, $y\in\Xi^\mu$ injective with $y_j\notin\Sigma$ for all $j$, $T\in\mathcal D(\iota\sqcup\mu)$ and $\pi T\in\mathcal D(\iota)$ its projection to the coordinates in $\iota$. Then $C\cap\langle(x,y)\in T\rangle\rightsquigarrow A\Rightarrow C\cap\langle x\in\pi T\rangle\rightsquigarrow A$.
\end{enumerate}
(a) The first assertion is the definition; for $P\rightsquigarrow\Omega$ take $\alpha=\varnothing$; for $P=\langle x\in S\rangle$ take $S\preccurlyeq S$; for the last, $v=V\delta_z$ and $V^{-1}S\preccurlyeq V^{-1}T$.

(b) Let $P\subseteq\langle x\in S\rangle$, $S\preccurlyeq T$, $\langle x\in T\rangle\subseteq Q$ and $Q\subseteq\langle x'\in S'\rangle$, $S'\preccurlyeq T'$, $\langle x'\in T'\rangle\subseteq Q'$; write $x=z\circ f$, $x'=z\circ f'$ with $z$ injective. Then $\langle z\in r_f^{-1}T\rangle\subseteq\langle z\in r_{f'}^{-1}S'\rangle$, so $r_f^{-1}T\subseteq r_{f'}^{-1}S'$ and
\[
 r_f^{-1}S\preccurlyeq r_f^{-1}T\subseteq r_{f'}^{-1}S'\preccurlyeq r_{f'}^{-1}T',\qquad P\subseteq\langle z\in r_f^{-1}S\rangle,\quad\langle z\in r_{f'}^{-1}T'\rangle\subseteq Q'.
\]
For the second assertion, with $P\subseteq\langle x'\in S'\rangle$ instead, $P\subseteq\langle z\in r_f^{-1}S\cap r_{f'}^{-1}S'\rangle$ and $r_f^{-1}S\cap r_{f'}^{-1}S'\preccurlyeq r_f^{-1}T\cap r_{f'}^{-1}S'\preccurlyeq r_f^{-1}T\cap r_{f'}^{-1}T'$, whose condition lies in $Q\cap Q'$.

(c) Let $\langle z\in S\rangle\subseteq\langle x'\in S'\rangle$, $S'\preccurlyeq T'$, $\langle x'\in T'\rangle\subseteq\langle z\in T\rangle$, and $z=w\circ f$, $x'=w\circ f'$ with $w$ injective; $f$ is injective. As in (b),
\[
 r_f^{-1}S\subseteq r_{f'}^{-1}S'\preccurlyeq r_{f'}^{-1}T'\subseteq r_f^{-1}T.
\]
Since $r_f$ is surjective, $r_fr_f^{-1}S=S$ and $r_fr_f^{-1}T=T$, so $S\preccurlyeq T$.

(d) Let $C=\langle a\in C'\rangle$, $A=\langle b\in A'\rangle$ with $a,b$ in $\Sigma$, and $(a,b,x)=(z\circ f_a,z\circ f_b,z\circ f)$ with $z\in\Sigma^\beta$ injective; then $(z,y)\in\Xi^{\beta\sqcup\mu}$ is injective. Let $e:\beta\to\beta\sqcup\mu$ be the inclusion, $h=f\sqcup\mathrm{id}_\mu$, $C_1=r_{f_a}^{-1}C'$ and $A_1=r_{f_b}^{-1}A'$. Then
\[
 C\cap\langle(x,y)\in T\rangle=\bigl\langle(z,y)\in r_e^{-1}C_1\cap r_h^{-1}T\bigr\rangle,\qquad A=\bigl\langle(z,y)\in r_e^{-1}A_1\bigr\rangle,
\]
so $r_e^{-1}C_1\cap r_h^{-1}T\preccurlyeq r_e^{-1}A_1$ by (c). Applying $r_e$, and using $r_e(r_e^{-1}C_1\cap Y)=C_1\cap r_eY$ and $r_er_h^{-1}T=\{c:(c\circ f,s)\in T\text{ for some }s\}=r_f^{-1}\pi T$,
\[
 C_1\cap r_f^{-1}\pi T\preccurlyeq r_er_e^{-1}A_1=A_1 .
\]
By (a),
\[
 C\cap\langle x\in\pi T\rangle=\langle z\in C_1\cap r_f^{-1}\pi T\rangle\rightsquigarrow\langle z\in A_1\rangle=A.
\]

\emph{Step 2: forcing.} For a generator $g$ let $\operatorname{ax}(g)=\langle(x_g,y_g)\in T_g\rangle$ and $\operatorname{pre}(g)=\langle x_g\in\pi T_g\rangle$. For a finite set $\Gamma$ of generators let $\Omega_\Gamma=\bigcap_{g\in\Gamma}\operatorname{ax}(g)$ ($\Omega_\varnothing=\Omega$) and $\Gamma_{<g}=\{h\in\Gamma:\operatorname{dp}(h)<\operatorname{dp}(g)\}$.

Call $\Gamma$ \emph{coherent} if $\Omega_{\Gamma_{<g}}\rightsquigarrow\operatorname{pre}(g)$ for all $g\in\Gamma$, and $P\subseteq\Omega$ \emph{forced} if $\Omega_\Gamma\rightsquigarrow P$ for a coherent $\Gamma$.
\begin{enumerate}
\item[(e)] The union of two coherent sets is coherent. If $\Gamma$ is coherent, $\Gamma'\subseteq\Gamma$ and $\operatorname{dp}(h)\le\operatorname{dp}(g)$ for $h\in\Gamma'$, $g\in\Gamma\setminus\Gamma'$, then $\Gamma'$ is coherent. $\Omega$ is forced; if $P$, $Q$ are forced, so is $P\cap Q$; if $P$ is forced and $P\subseteq Q$ or $P\rightsquigarrow Q$, then $Q$ is forced.
\item[(f)] Let $\Gamma$ be coherent and $\Gamma'\subseteq\Gamma$ with $\operatorname{dp}(h)\le\operatorname{dp}(g)$ for $h\in\Gamma'$, $g\in\Gamma\setminus\Gamma'$, and let $A$ be supported on $\Xi\setminus\{g_j\}_j$ for every $g\in\Gamma\setminus\Gamma'$. Then $\Omega_\Gamma\rightsquigarrow A\Rightarrow\Omega_{\Gamma'}\rightsquigarrow A$.
\item[(g)] If $\operatorname{pre}(g)$ is forced, then $\operatorname{ax}(g)$ is forced.
\end{enumerate}
(e) $\Gamma_{<g}$ grows with $\Gamma$ and $\Omega_\Gamma$ decreases, so the first assertion follows from (a): for $g\in\Gamma$, $\Omega_{(\Gamma\cup\Gamma')_{<g}}\subseteq\Omega_{\Gamma_{<g}}\rightsquigarrow\operatorname{pre}(g)$, and likewise for $g\in\Gamma'$. Under the second hypothesis, for $h\in\Gamma'$ and $g\in\Gamma\setminus\Gamma'$, $\operatorname{dp}(g)\ge\operatorname{dp}(h)$, so $g\notin\Gamma_{<h}$; hence
\[
 \Gamma'_{<h}=\Gamma_{<h},\qquad \Omega_{\Gamma'_{<h}}=\Omega_{\Gamma_{<h}}\rightsquigarrow\operatorname{pre}(h).
\]

The set $\varnothing$ is coherent, and $\Omega_\varnothing=\Omega\rightsquigarrow\Omega$ by (a); so $\Omega$ is forced. If $\Omega_\Gamma\rightsquigarrow P$ and $\Omega_{\Gamma'}\rightsquigarrow Q$ with $\Gamma,\Gamma'$ coherent, then $\Gamma\cup\Gamma'$ is coherent, $\Omega_{\Gamma\cup\Gamma'}\subseteq\Omega_\Gamma\cap\Omega_{\Gamma'}$, so $\Omega_{\Gamma\cup\Gamma'}\rightsquigarrow P$ and $\Omega_{\Gamma\cup\Gamma'}\rightsquigarrow Q$ by (a), and $\Omega_{\Gamma\cup\Gamma'}\rightsquigarrow P\cap Q$ by (b).

If $\Omega_\Gamma\rightsquigarrow P$, then $P\subseteq Q$ gives $\Omega_\Gamma\rightsquigarrow Q$ by (a), and $P\rightsquigarrow Q$ gives $\Omega_\Gamma\rightsquigarrow Q$ by (b).

(f) Induction on $|\Gamma\setminus\Gamma'|$. If $\Gamma\ne\Gamma'$, choose $g\in\Gamma\setminus\Gamma'$ with $\operatorname{dp}(g)$ maximal; then $\operatorname{dp}(h)\le\operatorname{dp}(g)$ for all $h\in\Gamma$. Let $\Sigma=\Xi\setminus\{g_j\}_j$. By \eqref{md:eq:dp}, $x_g$ and all $x_h$, $h\in\Gamma$, take values in $\Sigma$, and so do the $y_h$, $h\ne g$; hence $C=\Omega_{\Gamma\setminus\{g\}}$ is supported on $\Sigma$.

As $\Omega_\Gamma=C\cap\langle(x_g,y_g)\in T_g\rangle$, (d) gives $C\cap\operatorname{pre}(g)\rightsquigarrow A$. As $\Gamma_{<g}\subseteq\Gamma\setminus\{g\}$, $C\subseteq\Omega_{\Gamma_{<g}}\rightsquigarrow\operatorname{pre}(g)$, and $C\rightsquigarrow C$; by (b), $C\rightsquigarrow C\cap\operatorname{pre}(g)\rightsquigarrow A$. By (e), $\Gamma\setminus\{g\}$ is coherent, and it satisfies the hypotheses with $\Gamma'$.

(g) Let $\Gamma$ be coherent with $\Omega_\Gamma\rightsquigarrow\operatorname{pre}(g)$. For $h\in\Gamma\setminus\Gamma_{<g}$, $\operatorname{dp}(h)\ge\operatorname{dp}(g)$, so $\operatorname{pre}(g)$ is supported on $\Xi\setminus\{h_j\}_j$ by \eqref{md:eq:dp}, and $\operatorname{dp}(h')<\operatorname{dp}(h)$ for $h'\in\Gamma_{<g}$.

By (e), (f), $\Omega_{\Gamma_{<g}}\rightsquigarrow\operatorname{pre}(g)$. Hence $\Gamma\cup\{g\}$ is coherent: $(\Gamma\cup\{g\})_{<g}=\Gamma_{<g}$, and $(\Gamma\cup\{g\})_{<h}\supseteq\Gamma_{<h}$ for $h\in\Gamma$. As $\Omega_{\Gamma\cup\{g\}}\subseteq\operatorname{ax}(g)$, $\operatorname{ax}(g)$ is forced.

\emph{Step 3: the quotient.} For $S\in\mathcal D(\iota)$ let $\psi(S)=\{v\in F^\iota:\langle v\in S\rangle\text{ is forced}\}$.
\begin{enumerate}
\item[(h)] $\psi(S)$ is a submodule, $\psi(A\cap B)=\psi A\cap\psi B$, $\psi(t'^{-1}B)=t'^{-1}\psi(B)$, $A\preccurlyeq B\Rightarrow\psi A\subseteq\psi B$, and $\psi(tA)\subseteq t\psi(A)+\psi(0_\kappa)$ for $t\in K^{\kappa\times\iota}$, $0_\kappa=0\in\mathcal D(\kappa)$.
\item[(i)] $\psi A\subseteq\psi B\Rightarrow A\preccurlyeq B$.
\end{enumerate}
(h) By (e) and $\langle0\in S\rangle=\Omega$, $\langle v+v'\in S\rangle\supseteq\langle v\in S\rangle\cap\langle v'\in S\rangle$, $\langle cv\in S\rangle\supseteq\langle v\in S\rangle$, $\langle v\in A\cap B\rangle=\langle v\in A\rangle\cap\langle v\in B\rangle$, $\langle t'v\in B\rangle=\langle v\in t'^{-1}B\rangle$, and (a) for $\preccurlyeq$.

Let $v\in\psi(tA)$, $v=V\delta_x$ with $x\in\Xi^{[n]}$, $V\in K^{\kappa\times[n]}$, identify $\iota=[m]$ (by (C1) and the hypotheses, $\mathcal D$ and $\preccurlyeq$ are transported along bijections of index sets by permutation matrices), and let
\[
 T=\{(a,b)\in W^{[n]}\oplus W^{[m]}:b\in A,\ Va=tb\}=r_2^{-1}A\cap(V\ \,{-t})^{-1}0\in\mathcal D([n]\sqcup[m]),
\]
with $r_2$ the projection to $W^{[m]}$, and $g=(n,m,T,x)$. Then $\pi T=V^{-1}(tA)$, so $\operatorname{pre}(g)=\langle v\in tA\rangle$ is forced, and $\operatorname{ax}(g)$ is forced by (g). With $u=\delta_{y_g}$, $\operatorname{ax}(g)\subseteq\langle u\in A\rangle$ and $\operatorname{ax}(g)\subseteq\langle v-tu\in0_\kappa\rangle$. By (e),
\[
 u\in\psi(A),\qquad v-tu\in\psi(0_\kappa),\qquad v=tu+(v-tu).
\]

(i) Identify $\iota=[m]$ and let $g=(0,m,A,\varnothing)$, $u=\delta_{y_g}$. Then $\operatorname{dp}(g)=0$, $\operatorname{pre}(g)=\Omega$ and $\{g\}$ is coherent, so $\langle u\in A\rangle=\operatorname{ax}(g)$ is forced, $u\in\psi A\subseteq\psi B$, and $\Omega_\Gamma\rightsquigarrow\langle y_g\in B\rangle$ for a coherent $\Gamma$.

By (e), $\Gamma\cup\{g\}$ is coherent, and $\langle y_g\in B\rangle$ is supported on the symbols of $g$. By (f) with $\Gamma'=\{g\}$, $\langle y_g\in A\rangle\rightsquigarrow\langle y_g\in B\rangle$, and $A\preccurlyeq B$ by (c).

\emph{Construction.} Let $Z=\{c\in F:(c)\in\psi(0_{[1]})\}$. As $0_\iota=\bigcap_ir_i^{-1}0_{[1]}$ ($r_i$ the $i$-th coordinate), (h) gives $\psi(0_\iota)=Z^\iota\subseteq\psi(S)$ for $S\in\mathcal D(\iota)$. Let $W'=F/Z$, $q:F^\iota\to W'^\iota$ the quotient map, $\phi(S)=q\psi(S)$ and $\mathcal D'(\iota)=\phi(\mathcal D(\iota))$.

Then $q^{-1}\phi(S)=\psi(S)+Z^\iota=\psi(S)$, so $\phi A\subseteq\phi B\iff\psi A\subseteq\psi B\iff A\preccurlyeq B$ by (h), (i). As $q$ is surjective and commutes with matrices, (h) gives $\phi(A\cap B)=\phi A\cap\phi B$ and $\phi(t'^{-1}B)=t'^{-1}\phi B$; $\phi(0_\iota)=qZ^\iota=0$; $W^\iota=t_0^{-1}0$ for the zero matrix $t_0$, so $\phi(W^\iota)=W'^\iota$.

By (h), $\psi(tA)\subseteq t\psi(A)+Z^\kappa$, and $A\subseteq t^{-1}tA$ gives $t\psi(A)\subseteq\psi(tA)$; so $\phi(tA)=t\phi(A)$. Finally $A+B=s(r_1^{-1}A\cap r_2^{-1}B)$ with the coordinate maps $r_1,r_2:W^{\iota\sqcup\iota}\to W^\iota$ and $s=(1\ 1)$, so $\phi(A+B)=\phi A+\phi B$. These identities give (C1) for $\mathcal D'$.
\end{proof}

\begin{lemma}\label{md:lem:ultra}
Let $\mathcal N_0$ be as in Proposition~\ref{md:inp:compl}. There are a prelength category $\mathcal P=(W_{\mathcal P},\mathcal D_{\mathcal P},\operatorname{rel}_{\mathcal P})$ over $K$ in which every $\operatorname d$-Cauchy sequence converges, and maps $\delta:\mathcal D_0(\iota)\to\mathcal D_{\mathcal P}(\iota)$ commuting with $0$, $W^\iota$, $+$, $\cap$, images and preimages, with $\operatorname{rel}_{\mathcal P}(\delta A,\delta B)=\operatorname{rel}_0(A,B)$ and $\delta(\mathcal D_0(\iota))$ dense in $\mathcal D_{\mathcal P}(\iota)$ for $\operatorname d$.
\end{lemma}

\begin{proof}
By Lemma~\ref{md:lem:pre}(1), $0\le\operatorname{rel}_0\le|\iota|\lambda_0(W_0)$ on $\mathcal D_0(\iota)$. Fix a nonprincipal ultrafilter $\mathcal U$ on $\N$; for a bounded real sequence $(a_n)$, $\lim_{\mathcal U}a_n$ is the real $a$ with $\{n:|a_n-a|<\varepsilon\}\in\mathcal U$ for all $\varepsilon>0$. It is linear and monotone, and $\lim_{\mathcal U}a_n\le\sup_{n\ge k}a_n$ for every $k$, as cofinite sets lie in $\mathcal U$.

Let $W_{\mathcal U}=W_0^{\N}$, so $W_{\mathcal U}^\iota=(W_0^\iota)^{\N}$; for a sequence $\mathbf A=(A_n)$ in $\mathcal D_0(\iota)$ let $\prod\mathbf A=\{(a_n):a_n\in A_n\ \forall n\}$, from which $A_n$ is recovered as the $n$-th coordinate projection. Let
\[
 \mathcal D_{\mathcal U}(\iota)=\{\prod\mathbf A\},\qquad \operatorname{rel}_{\mathcal U}(\prod\mathbf A,\prod\mathbf B)=\lim_{\mathcal U}\operatorname{rel}_0(A_n,B_n).
\]
Since
\[
 \begin{aligned}
 &\textstyle\prod\mathbf A\cap\prod\mathbf B=\prod(A_n\cap B_n),&&\textstyle\prod\mathbf A+\prod\mathbf B=\prod(A_n+B_n),\\
 &\textstyle t\prod\mathbf A=\prod(tA_n),&&\textstyle t^{-1}\prod\mathbf B=\prod(t^{-1}B_n),
 \end{aligned}
\]
and $\prod\mathbf A\subseteq\prod\mathbf B$ iff $A_n\subseteq B_n$ for all $n$, $(W_{\mathcal U},\mathcal D_{\mathcal U},\operatorname{rel}_{\mathcal U})$ is a prelength category by linearity of $\lim_{\mathcal U}$. Let $\delta(A)=\prod(A)_{n\in\N}$; it commutes with the operations and $\operatorname{rel}_{\mathcal U}(\delta A,\delta B)=\operatorname{rel}_0(A,B)$.

Let $\mathcal D_{\mathcal P}(\iota)\subseteq\mathcal D_{\mathcal U}(\iota)$ be the set of $\operatorname d$-limits of sequences $(\delta A_k)$, $W_{\mathcal P}=W_{\mathcal U}$ and $\operatorname{rel}_{\mathcal P}=\operatorname{rel}_{\mathcal U}$.

If $\delta A_k\to X$ and $\delta B_k\to Y$, then $\delta(A_k\ast B_k)\to X\ast Y$ for $\ast\in\{+,\cap\}$, and likewise for images and preimages, by Lemma~\ref{md:lem:pre}(2); so $\mathcal D_{\mathcal P}$ satisfies (C1), and the other axioms are inherited.

Density holds by definition. Let $(X_k)$ be Cauchy in $\mathcal D_{\mathcal P}(\iota)$ and $\operatorname d(\delta A_k,X_k)<2^{-k}$. Then $(A_k)$ is Cauchy for $\operatorname d_0$, and $Y=\prod(A_n)_n$ satisfies
\[
 \operatorname d(\delta A_k,Y)=\lim_{\mathcal U,n}\operatorname d_0(A_k,A_n)\le\sup_{n\ge k}\operatorname d_0(A_k,A_n)\to0\quad(k\to\infty).
\]
So $Y\in\mathcal D_{\mathcal P}(\iota)$ and $X_k\to Y$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{md:inp:compl}]
Let $\mathcal P$, $\delta$ be as in Lemma~\ref{md:lem:ultra}, and for $A,B\in\mathcal D_{\mathcal P}(\iota)$ let $A\preccurlyeq B$ iff $\operatorname{rel}_{\mathcal P}(A,B)=0$. By (C2$'$), \eqref{eq:relrules} and Lemma~\ref{md:lem:pre}(2), $\preccurlyeq$ satisfies the hypotheses of Lemma~\ref{md:lem:strict}; let $W_{\mathcal N}=W'$, $\mathcal D_{\mathcal N}=\mathcal D'$ and $\phi'$ be as there.

Then $\phi'A=\phi'A'$ iff $\operatorname d(A,A')=0$, and by Lemma~\ref{md:lem:pre}(3), $\operatorname{rel}_{\mathcal N}(\phi'A,\phi'B)=\operatorname{rel}_{\mathcal P}(A,B)$ is well defined. As $\phi'$ is surjective and commutes with the operations, (C1), (C3), (C5), (C7) for $\mathcal N$ follow from those for $\mathcal P$; (C4) as well, since for $C''\subseteq B''\subseteq A''$ with $A''=\phi'A$, $B''=\phi'B$, $C''=\phi'C$, also $B''=\phi'(A\cap B)$, $C''=\phi'(A\cap B\cap C)$. (C2): $\operatorname{rel}_{\mathcal N}(\phi'A,\phi'B)=0\iff A\preccurlyeq B\iff\phi'A\subseteq\phi'B$.

Next, $\operatorname d_{\mathcal N}(\phi'A,\phi'B)=\operatorname d(A,B)$, so every Cauchy sequence $(\phi'A_k)$ converges to $\phi'Y$, where $A_k\to Y$ in $\mathcal P$. (C6): let $(B_k)$ be increasing in $\mathcal D_{\mathcal N}(\iota)$.

By Lemma~\ref{md:lem:pre}(1), $\operatorname{rel}_{\mathcal N}(B_l,B_k)=\lambda_{\mathcal N}(B_l)-\lambda_{\mathcal N}(B_k)$ for $k\le l$, and $\lambda_{\mathcal N}(B_k)\le|\iota|\lambda_{\mathcal N}(W_{\mathcal N})$ increases, so $(B_k)$ is Cauchy with a limit $B$.

For $k\le l$, $\operatorname{rel}_{\mathcal N}(B_k,B)\le\operatorname{rel}_{\mathcal N}(B_k,B_l)+\operatorname{rel}_{\mathcal N}(B_l,B)=\operatorname{rel}_{\mathcal N}(B_l,B)\to0$ $(l\to\infty)$, so
\[
 \operatorname{rel}_{\mathcal N}(B_k,B)=0,\qquad \operatorname{rel}_{\mathcal N}(B,B_k)\le\operatorname d_{\mathcal N}(B,B_k)\to0.
\]

If $(B_k)$ is decreasing, then $\operatorname{rel}_{\mathcal N}(B_k,B_l)=\lambda_{\mathcal N}(B_k)-\lambda_{\mathcal N}(B_l)$ for $k\le l$ and $\lambda_{\mathcal N}(B_k)\ge0$ decreases, so $(B_k)$ is Cauchy with a limit $B$; for $k\le l$, $\operatorname{rel}_{\mathcal N}(B,B_k)\le\operatorname{rel}_{\mathcal N}(B,B_l)+\operatorname{rel}_{\mathcal N}(B_l,B_k)=\operatorname{rel}_{\mathcal N}(B,B_l)\to0$ $(l\to\infty)$, so
\[
 \operatorname{rel}_{\mathcal N}(B,B_k)=0,\qquad \operatorname{rel}_{\mathcal N}(B_k,B)\le\operatorname d_{\mathcal N}(B_k,B)\to0.
\]

So $\mathcal N$ is a length category. Let $\phi=\phi'\circ\delta$. It commutes with the operations and $\operatorname{rel}_{\mathcal N}(\phi A,\phi B)=\operatorname{rel}_0(A,B)$. For $X=\phi'X'$ choose $\delta A_k\to X'$; then $\operatorname d_{\mathcal N}(\phi A_k,X)=\operatorname d(\delta A_k,X')\to0$.
\end{proof}

\subsection{Base change from a finite field}\label{md:sss:bcproof}
We prove Proposition~\ref{md:inp:bc} of \S\ref{md:sss:frob}: we construct a length category over $\bar k$ from the subobjects defined over finite extensions of $k$ (Lemmas~\ref{md:lem:descent}, \ref{md:lem:bc0}), complete it (Proposition~\ref{md:inp:compl}), and extend the action of $G$ by density with Lemma~\ref{md:lem:ext} (Lemma~\ref{md:lem:bcext}).

\emph{Descent.} Let $k$, $\bar k$, $\mathcal M=(W,\mathcal D,\operatorname{rel})$ and $G$ be as in Proposition~\ref{md:inp:bc}. Put $W_0=\bar k\otimes_kW\supseteq k'\otimes_kW$ for finite extensions $k\subseteq k'\subset\bar k$; all extensions below are of this kind. A $\bar k$-submodule $S\subseteq W_0^\iota$ is \emph{defined over $k'$} if $S=\bar k\,S_{k'}$ with $S_{k'}=S\cap(k'\otimes W)^\iota$. For a $k$-basis $\beta=(\beta_1,\dots,\beta_n)$ of $k'$ let
\[
 j_\beta:W^{\iota\times[n]}\to(k'\otimes W)^\iota,\qquad j_\beta(x)_i=\sum_{j\in[n]}\beta_j\otimes x_{i,j},
\]
a $k$-linear bijection, and for $S$ defined over $k'$ put $X_\beta(S)=j_\beta^{-1}(S_{k'})\subseteq W^{\iota\times[n]}$. With $t^\beta$ as in \S\ref{md:sss:frob}, $c\beta_j=\sum_{j'}\mathrm L_\beta(c)_{j'j}\beta_{j'}$ $(c\in k')$ gives
\begin{equation}\label{md:eq:jbeta}
 t\,j_\beta(x)=j_\beta(t^\beta x)\qquad(t\in k'^{\kappa\times\iota},\ x\in W^{\iota\times[n]}),
\end{equation}
so $X\mapsto j_\beta(X)$ is a bijection from the $k$-submodules $X\subseteq W^{\iota\times[n]}$ with $(c1_\iota)^\beta X\subseteq X$ for all $c\in k'$ onto the $k'$-submodules of $(k'\otimes W)^\iota$.

\begin{lemma}\label{md:lem:descent}
Let $k\subseteq k'\subseteq k''$ be finite, $\beta$ a $k$-basis of $k'$, $\gamma=(\gamma_1,\dots,\gamma_m)$ a $k'$-basis of $k''$, and $\beta\gamma=(\beta_j\gamma_l)_{(j,l)\in[n]\times[m]}$.
\begin{enumerate}
\item If $S'\subseteq(k'\otimes W)^\iota$ is a $k'$-submodule, then $\bar kS'$ is defined over $k'$ and $(\bar kS')_{k'}=S'$.
\item Let $S,S'\subseteq W_0^\iota$ and $T\subseteq W_0^\kappa$ be defined over $k'$ and $t\in k'^{\kappa\times\iota}$. Then $S\cap S'$, $S+S'$, $tS$, $t^{-1}T$ are defined over $k'$, with
\[
 \begin{aligned}
 &X_\beta(S\cap S')=X_\beta(S)\cap X_\beta(S'),&&X_\beta(S+S')=X_\beta(S)+X_\beta(S'),\\
 &X_\beta(tS)=t^\beta X_\beta(S),&&X_\beta(t^{-1}T)=(t^\beta)^{-1}X_\beta(T),
 \end{aligned}
\]
$X_\beta(0)=0$, $X_\beta(W_0^\iota)=W^{\iota\times[n]}$, and $S\subseteq S'\iff X_\beta(S)\subseteq X_\beta(S')$.
\item $S$ defined over $k'$ is defined over $k''$, and $X_{\beta\gamma}(S)=X_\beta(S)^{\oplus[m]}$ under $W^{\iota\times([n]\times[m])}=W^{(\iota\times[n])\times[m]}$. If $\beta'=(\sum_jP_{jj'}\beta_j)_{j'}$ with $P\in GL_n(k)$, then $X_\beta(S)=(1_\iota\otimes P)X_{\beta'}(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a $k'$-basis $(e_a)_{a\in\mathcal A}$ of $\bar k$ with $e_{a_0}=1$. As $W_0=\bar k\otimes_{k'}(k'\otimes_kW)$, every $y\in W_0^\iota$ is $y=\sum_ae_ay_a$ with unique $y_a\in(k'\otimes W)^\iota$, almost all $0$.

(1) $\bar kS'=\{\sum_ae_ay_a:y_a\in S'\}$, and its elements in $(k'\otimes W)^\iota$ are those with $y_a=0$ for $a\ne a_0$, i.e.\ $S'$.

(2) By (1), $S=\{\sum e_ay_a:y_a\in S_{k'}\}$, and similarly for $S'$, $T$. As $t$ has entries in $k'$, $t\sum_ae_ay_a=\sum_ae_aty_a$; hence $y\in S\cap S'$ (resp.\ $y\in t^{-1}T$) iff $y_a\in S_{k'}\cap S'_{k'}$ (resp.\ $ty_a\in T_{k'}$) for all $a$, and $S+S'$, $tS$ consist of the $\sum e_ay_a$ with $y_a\in S_{k'}+S'_{k'}$, resp.\ $y_a\in tS_{k'}$.

So the four modules are $\bar k$ times $S_{k'}\cap S'_{k'}$, $S_{k'}+S'_{k'}$, $tS_{k'}$, $t^{-1}T_{k'}\cap(k'\otimes W)^\iota$, which are their parts over $k'$ by (1), and $S\subseteq S'$ iff $S_{k'}\subseteq S'_{k'}$. Applying $j_\beta^{-1}$ and \eqref{md:eq:jbeta} gives the formulas.

(3) By (1) for $k''$, $S=\bar k(k''S_{k'})$ is defined over $k''$ with $S_{k''}=k''S_{k'}=\sum_l\gamma_lS_{k'}$. For $x\in W^{\iota\times([n]\times[m])}$, $j_{\beta\gamma}(x)=\sum_l\gamma_l\,j_\beta\bigl((x_{i,(j,l)})_{i,j}\bigr)$, and $k''\otimes W=\bigoplus_l\gamma_l(k'\otimes W)$; so $j_{\beta\gamma}(x)\in\sum_l\gamma_lS_{k'}$ iff $(x_{i,(j,l)})_{i,j}\in X_\beta(S)$ for every $l$. Finally $j_{\beta'}(x)=j_\beta((1_\iota\otimes P)x)$.
\end{proof}

By Lemma~\ref{md:lem:descent}(3) and Lemma~\ref{c0:lem:lambda}(4), (5) (with (C1) for coordinate permutations and projections), whether $X_\beta(S)\in\mathcal D(\iota\times[n])$, and if so the number $\lambda(X_\beta(S))/[k':k]$, do not depend on the finite $k'$ over which $S$ is defined nor on $\beta$: two such fields lie in a common finite $k''$, $X\in\mathcal D$ iff $X^{\oplus[m]}\in\mathcal D$ (a projection of $X^{\oplus[m]}$ is $X$), and $\lambda(X^{\oplus[m]})=m\lambda(X)$.

Let $\mathcal D_0(\iota)$ be the set of $S$ defined over some $k'$ with $X_\beta(S)\in\mathcal D(\iota\times[n])$, and for $S,T\in\mathcal D_0(\iota)$
\[
 \lambda_0(S)=\frac{\lambda(X_\beta(S))}{[k':k]},\qquad\operatorname{rel}_0(S,T)=\lambda_0(S)-\lambda_0(S\cap T),\qquad\operatorname{bc}_0(A)=\bar k(1\otimes A)\quad(A\in\mathcal D(\iota)).
\]

\begin{lemma}\label{md:lem:bc0}
\begin{enumerate}
\item $\mathcal N_0=(W_0,\mathcal D_0,\operatorname{rel}_0)$ satisfies (C1)--(C5) and (C7) over $\bar k$, and, for $S,T$ defined over $k'$,
\[
 \operatorname{rel}_0(S,T)=\operatorname{rel}\bigl(X_\beta(S),X_\beta(T)\bigr)/[k':k].
\]
\item $\operatorname{bc}_0(A)\in\mathcal D_0(\iota)$, and (BC1)--(BC4) of Proposition~\ref{md:inp:bc} hold for $\operatorname{bc}_0$, $\mathcal N_0$ in place of $\operatorname{bc}$, $\mathcal N$.
\item $G$ acts on $\mathcal N_0$: there are maps $g_0=g_{0,\iota}:\mathcal D_0(\iota)\to\mathcal D_0(\iota)$ $(g\in G)$ commuting with $0$, $W_0^\iota$, $+$, $\cap$, images and preimages by matrices over $\bar k$, with $\operatorname{rel}_0(g_0S,g_0T)=\operatorname{rel}_0(S,T)$, $(gg')_0=g_0g'_0$, $1_0=\mathrm{id}$ and $g_0\operatorname{bc}_0(A)=\operatorname{bc}_0(g_\iota A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Given finitely many members of $\mathcal D_0$ and matrices over $\bar k$, choose a finite $k'$ containing the entries over which all members are defined, and a basis $\beta$. By Lemma~\ref{md:lem:descent}(2), $X_\beta$ commutes with $0$, $\cap$, $+$, images and preimages (with $t\mapsto t^\beta$) and reflects inclusion; so (C1) for $\mathcal N_0$ follows from (C1) for $\mathcal M$.

By Lemma~\ref{c0:lem:lambda}(1),
\[
 \operatorname{rel}_0(S,T)=(\lambda(X_\beta S)-\lambda(X_\beta S\cap X_\beta T))/n=\operatorname{rel}(X_\beta S,X_\beta T)/n,
\]
and (C2)--(C5) for $\mathcal N_0$ are (C2)--(C5) for $\mathcal M$ at $X_\beta$, divided by $n$. As $X_{(1)}(W_0^\iota)=W^\iota$ for $k'=k$, $\lambda_0(W_0)=\lambda(W)=1$, which is (C7).

(2) For $k'=k$, $\beta=(1)$, Lemma~\ref{md:lem:descent}(1) gives $X_{(1)}(\operatorname{bc}_0A)=A$; so $\operatorname{bc}_0A\in\mathcal D_0(\iota)$, $\lambda_0(\operatorname{bc}_0A)=\lambda(A)$, and (BC1)--(BC3) follow from Lemma~\ref{md:lem:descent}(2) at $k'=k$ (for $t$ over $k$, $t^{(1)}=t$).

For (BC4), Lemma~\ref{md:lem:descent}(3) with $(k,(1),k',\beta)$ in place of $(k',\beta,k'',\gamma)$ gives $X_\beta(\operatorname{bc}_0A)=A^{\oplus n}$, and Lemma~\ref{md:lem:descent}(2) gives $X_\beta(s\operatorname{bc}_0A)=s^\beta A^{\oplus n}$; hence $n\lambda_0(s\operatorname{bc}_0A)=\lambda(s^\beta A^{\oplus n})$.

(3) For $S$ defined over $k'$ with basis $\beta$ let $g_0S=\bar k\,j_\beta(g_{\iota\times[n]}X_\beta(S))$. Since $g$ commutes with images by matrices over $k$, $g_{\iota\times[n]}X_\beta(S)$ is stable under $(c1_\iota)^\beta$, so $j_\beta(gX_\beta(S))$ is a $k'$-module, $g_0S$ is defined over $k'$ and $X_\beta(g_0S)=gX_\beta(S)\in\mathcal D(\iota\times[n])$ (Lemma~\ref{md:lem:descent}(1)).

By Lemma~\ref{md:lem:descent}(3), $g_0S$ does not depend on $(k',\beta)$: $g$ commutes with $1_\iota\otimes P$, with coordinate permutations and with $X\mapsto X^{\oplus[m]}=\bigcap_l\operatorname{pr}_l^{-1}X$ ($\operatorname{pr}_l$ the projection to the block $l$).

At a common level, Lemma~\ref{md:lem:descent}(2) and the corresponding properties of $g$ give the commutation rules, and $\operatorname{rel}_0(g_0S,g_0T)=\operatorname{rel}(gX_\beta S,gX_\beta T)/n=\operatorname{rel}_0(S,T)$ since $g$ preserves $\cap$ and $\lambda$.

The group law follows from that of $G$ on $\mathcal M$, and $g_0\operatorname{bc}_0(A)=\operatorname{bc}_0(gA)$ from $X_{(1)}(\operatorname{bc}_0A)=A$.
\end{proof}

\begin{lemma}\label{md:lem:bcext}
Let $\mathcal N_0$ satisfy (C1)--(C5), (C7) over a field $K$, let $\mathcal N$, $\phi$ be as in Proposition~\ref{md:inp:compl}, and let $\psi_\iota:\mathcal D_0(\iota)\to\mathcal D_0(\iota)$ commute with $0$, $W_0^\iota$, $+$, $\cap$, images and preimages by matrices over $K$, with $\operatorname{rel}_0(\psi A,\psi B)=\operatorname{rel}_0(A,B)$.

There are unique maps $\chi_\iota:\mathcal D_{\mathcal N}(\iota)\to\mathcal D_{\mathcal N}(\iota)$ with $\chi\phi=\phi\psi$ and $\operatorname d(\chi X,\chi Y)\le\operatorname d(X,Y)$; they commute with $0$, $W_{\mathcal N}^\iota$, $+$, $\cap$, images and preimages by matrices over $K$, and $\lambda_{\mathcal N}\circ\chi=\lambda_{\mathcal N}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{c0:lem:lambda}(1), (2), (3), (6), $\lambda_{\mathcal N}$ is a valuation on $\mathcal D_{\mathcal N}(\iota)$, with metric $\operatorname d$ of Definition~\ref{md:def:valued}. The relation $\mathcal R=\{(\phi A,\phi\psi A):A\in\mathcal D_0(\iota)\}$ satisfies (i)--(iii) of Lemma~\ref{md:lem:ext}: $\lambda_{\mathcal N}(\phi\psi A)=\operatorname{rel}_0(\psi A,\psi0)=\operatorname{rel}_0(A,0)=\lambda_{\mathcal N}(\phi A)$, $\phi$ and $\psi$ commute with $\cap$, and $\phi(\mathcal D_0(\iota))$ is dense.

Lemma~\ref{md:lem:ext} gives the unique $\chi_\iota$, with $\lambda_{\mathcal N}\circ\chi=\lambda_{\mathcal N}$ and $\chi(X\cap Y)=\chi X\cap\chi Y$. The maps $(X,Y)\mapsto X+Y$, $X\mapsto tX$ and $Z\mapsto t^{-1}Z$ ($t\in K^{\kappa\times\iota}$) are $1$-Lipschitz for $\operatorname d$ in each argument: for $+$ by Lemma~\ref{md:lem:valued}(2) for the order-reversed lattice, for images by Lemma~\ref{c0:lem:lambda}(4), and for preimages since, by (C3), (C5) and $tt^{-1}Z\subseteq Z$,
\[
 \operatorname{rel}_{\mathcal N}(t^{-1}Z,t^{-1}Z')=\operatorname{rel}_{\mathcal N}\bigl(t^{-1}Z,t^{-1}(Z\cap Z')\bigr)=\operatorname{rel}_{\mathcal N}(tt^{-1}Z+Z\cap Z',Z\cap Z')\le\operatorname{rel}_{\mathcal N}(Z,Z').
\] Hence $(X,Y)\mapsto\chi(X+Y)$ and $\chi X+\chi Y$, $X\mapsto\chi(tX)$ and $t\chi X$, $Z\mapsto\chi(t^{-1}Z)$ and $t^{-1}\chi Z$ are continuous; they agree on $\phi(\mathcal D_0)$, since $\phi$ and $\psi$ commute with these operations, and therefore everywhere (one variable at a time). Likewise $\chi0=\chi\phi0=\phi\psi0=0$ and $\chi W_{\mathcal N}^\iota=W_{\mathcal N}^\iota$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{md:inp:bc}]
Let $\mathcal N_0$, $\operatorname{bc}_0$ and $g\mapsto g_0$ be as in Lemma~\ref{md:lem:bc0}, and $\mathcal N$, $\phi$ as in Proposition~\ref{md:inp:compl} for $\mathcal N_0$ over $K=\bar k$. Then $\mathcal N$ is a filtered space over $\bar k$: $\lambda_{\mathcal N}(W_{\mathcal N})=\lambda_0(W_0)=1$. Put $\operatorname{bc}=\phi\circ\operatorname{bc}_0$.

As $\phi$ commutes with $0$, $W^\iota$, $+$, $\cap$, images and preimages and preserves $\operatorname{rel}$, hence $\lambda$, (BC1)--(BC4) for $\operatorname{bc}$ follow from Lemma~\ref{md:lem:bc0}(2). For $g\in G$ let $g_{\mathcal N}=(g_{\mathcal N,\iota})_\iota$ be the maps $\chi$ of Lemma~\ref{md:lem:bcext} for $\psi=g_0$.

By uniqueness in Lemma~\ref{md:lem:bcext}, $(gg')_{\mathcal N}=g_{\mathcal N}g'_{\mathcal N}$ (both extend $(gg')_0=g_0g'_0$ and are $1$-Lipschitz) and $1_{\mathcal N}=\mathrm{id}$; so each $g_{\mathcal N,\iota}$ is bijective with inverse $(g^{-1})_{\mathcal N,\iota}$, and $g_{\mathcal N}$ is an automorphism of $\mathcal N$ preserving normalized length.

Finally
\[
 \operatorname{bc}(g_\iota A)=\phi(\operatorname{bc}_0(gA))=\phi(g_0\operatorname{bc}_0A)=g_{\mathcal N}\phi(\operatorname{bc}_0A)=g_{\mathcal N}\operatorname{bc}(A),
\]
which is (BC5).
\end{proof}

\section{Realization of rank functionals}\label{nf:heading200}
\sectionopening{In this section, we pass from the local data of a rank functional to its realization by subspaces. We begin in \S\ref{md:sss:fdata} with functional data and their local realizations.}

\subsection{Functional data and their local realizations}\label{md:sss:fdata}
We introduce the configurations and functionals from which the rational model is built, define the functional data, whose existence follows from Proposition~\ref{c0:inp:model} by Theorem~\ref{md:thm:premodel}, and state the realization of the local functionals by lattice categories (Proposition~\ref{md:inp:realD}), which is proved in \S\S\ref{md:sss:realf}--\ref{md:sss:act}. The rational model is constructed from these in \S\S\ref{md:sss:int}--\ref{md:sss:asm}.

Let $\mathcal P$ be the set of points of the probability space $\Omega$ of \S\ref{md:sss:hom} that depend on finitely many factors (real-indexed families of partitions of $\Omega$; see the paragraph on points below). It contains the trivial point $0$; the group $\R_{>0}$ acts on $\mathcal P$ by rescaling the index, $x\mapsto\xi x$, and $\mathcal G$ acts by $x\mapsto hx$.

A \emph{configuration} is a triple $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$, $x\in\mathcal P^\kappa$ and $\beta\in\R^\kappa$; it is \emph{admissible} if for every $j\in\rho$ there is $i\in\kappa$ with $v_{\cdot i}=e_j$ (the $j$-th unit column). For $\beta'\in\R^\kappa$ we write $\mathfrak s[\beta']=(v,x,\beta')$.

For a matrix $M\in\Z^{\rho\times\kappa}$ and $c\in\R^\kappa$ let $\mathcal W(M;c)$ be the set of $w\in\R_{\ge0}^{\rho\times\kappa}$ with $w_{jk}=0$ if $M_{jk}=0$, $\sum_kw_{jk}=1$ for every $j$ and $\sum_jw_{jk}=c_k$ for every $k$, and put
\[
 E_M(w)=\sum_{j,k:\,w_{jk}>0}w_{jk}\log\frac{|M_{jk}|}{w_{jk}} .
\]
For a function $J$ on configurations, $c\in\R^\kappa$ is a \emph{subgradient} of $J$ at $\mathfrak s$ if $J(\mathfrak s[\beta'])\ge J(\mathfrak s)+\sum_ic_i(\beta'_i-\beta_i)$ for all $\beta'\in\R^\kappa$. For $A\subseteq W$ and a column $u\in\Z^\rho$, $uA\subseteq W^\rho$ is the image of $A$ under $u:W\to W^\rho$.

Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $\Q$ and $F$ a map attaching to every $x\in\mathcal P$ a filtration $F(x)=(F(x)_b)_{b\in\R}$ of $\mathcal M$ (Definition~\ref{c0:def:filtered}(2)). For a configuration $\mathfrak s$ put
\[
 S^F_{\mathfrak s}(b)=\sum_{i\in\kappa}v_{\cdot i}F(x_i)_{b-\beta_i}\in\mathcal D(\rho),\qquad J_F(\mathfrak s)=\int_\R\bigl(\lambda(S^F_{\mathfrak s}(b))-|\rho|\mathbf 1_{b<0}\bigr)\,db .
\]

\emph{Points.} Partitions of $\Omega$ are ordered by refinement ($Y\le Y'$ if every class of $Y$ lies in a class of $Y'$), with meet $\wedge$, join $\vee$, the partition $\bot$ into single points and the trivial partition $\top$. For a finite set $I\subset\N^2$ let $\pi_I$, resp.\ $\pi^I$, be the partition of $\Omega$ by the value of $\omega|_I$, resp.\ of $\omega|_{\N^2\setminus I}$.

A family $x=(x(t))_{t\in\R}$ of partitions \emph{depends on $I$} if it is increasing with finitely many values, every $t$ has $\epsilon_t>0$ with $x(t')=x(t)$ for $t'\in(t-\epsilon_t,t]$, $x(t_0)=\bot$ and $x(t_1)=\top$ for some $t_0,t_1$, and
\[
 \pi_I\le x(t)\ \ (t>0),\qquad x(t)=\bigl(x(t)\vee\pi_I\bigr)\wedge\pi^I\ \ (t\le0);
\]
$\mathcal P$ is the set of families depending on some finite $I$. For $x,x'\in\mathcal P$, $\xi>0$, $h\in\mathcal G$ and $\varrho\ge0$ put $0(t)=\bot$ $(t\le0)$, $0(t)=\top$ $(t>0)$, $(\xi x)(t)=x(t/\xi)$, $(hx)(t)=h(x(t))$ (the image partition),
\[
 (x+x')(t)=\begin{cases}x(t)\vee x'(t),&t\le0,\\ x(t)\wedge x'(t),&t>0,\end{cases}\qquad x^{\varrho,I}(t)=\begin{cases}\bigl(x(t-\varrho)\vee\pi_I\bigr)\wedge\pi^I,&t\le0,\\ x(t-\varrho)\vee\pi_I,&t>0,\end{cases}
\]
and let $1_I\in\mathcal P$ be $\bot$ on $(-\infty,0]$, $\pi_I$ on $(0,1]$ and $\top$ on $(1,\infty)$. Then $0\in\mathcal P$, and $\xi x$, $hx\in\mathcal P$, and $x+x'\in\mathcal P$ if $x,x'$ depend on disjoint sets (Lemma~\ref{md:lem:points} below). For a partition $Y$ let $H_I(Y)=\mathbb E_a\bigl[-\log\mu_I\{b\in\Omega_I:a\sim_Yb\}\bigr]$, with $a$ uniform on $\Omega_I$, $\mu_I$ the uniform measure and $\Omega_I\subseteq\Omega$ through the coordinates $0$ outside $I$. For $x,x'$ depending on $I$ put
\[
 q_{x,I}(\eta)=\sup\{t:\eta\le H_I(x(t)\vee\pi_I)\},\qquad \operatorname{dist}_I(x,x')=\Bigl(\int_0^{\log|\Omega_I|}\bigl(q_{x,I}(\eta)-q_{x',I}(\eta)\bigr)^2\,d\eta\Bigr)^{1/2},
\]
and call $x,x'$ \emph{comparable on $I$} if for all $t,t'$ one of $x(t)\vee\pi_I$, $x'(t')\vee\pi_I$ refines the other. Let $\Xi(d,\vartheta)=\mathbb E\max(dZ-\vartheta,0)$ for a standard Gaussian $Z$.

\begin{lemma}[Points]\label{md:lem:points}
Let $x$ depend on $I$ and $x'$ on $I'$.
\begin{enumerate}
\item If $I\subseteq I''$, $I''$ finite, then $x$ depends on $I''$. Hence finitely many points depend on a common finite set, and $0$ depends on every finite set.
\item $\xi x$ depends on $I$ $(\xi>0)$, and $hx$ depends on $I\cup U$ if $h\in\mathcal G$ acts through $U$.
\item If $I\cap I'=\varnothing$, then $x+x'$ depends on $I\cup I'$. The operation $+$ is commutative and associative.
\item Let $g\in\mathcal G$ and let $I''$ be a finite set with $g\pi_I=\pi_{I''}$ and $g\pi^I=\pi^{I''}$. Then there is a bijection $\phi:\Omega_I\to\Omega_{I''}$ with $(g\omega)|_{I''}=\phi(\omega|_I)$, and $gx$ depends on $I''$: in the notation \eqref{md:eq:ptform} below, $gx(t)=[q_t\circ\phi^{-1}]$ $(t>0)$ and $gx(t)=[q_t\circ\phi^{-1}]\wedge\pi^{I''}$ $(t\le0)$. In particular $gx$ is determined by $x$ and $\phi$.
\item For a function $q$ on $\Omega_I$ let $[q]$ be the partition of $\Omega$ by $q(\omega|_I)$. Then $([q]\wedge\pi^I)\vee\pi_I=[q]$, and the partitions $Y\ge\pi_I$ are the $[q]$. If $I\cap I'=\varnothing$ and $q'$ is a function on $\Omega_{I'}$, then
\[
 \bigl([q]\wedge\pi^I\bigr)\vee\bigl([q']\wedge\pi^{I'}\bigr)=[(q,q')]\wedge\pi^{I\cup I'},\qquad \Bigl(\bigl([q]\wedge\pi^I\bigr)\vee\bigl([q']\wedge\pi^{I'}\bigr)\Bigr)\vee\pi_{I\cup I'}=[q]\wedge[q'] .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For a function $q$ on $\Omega_I$ let $[q]$ be the partition of $\Omega$ by $q(\omega|_I)$; the partitions $Y\ge\pi_I$ are the $[q]$. The classes of $Y\vee Y'$ are the classes of the equivalence relation generated by those of $Y$ and $Y'$.

Hence $([q]\wedge\pi^I)\vee\pi_I=[q]$: both relations are contained in that of $[q]$, and if $q(\omega|_I)=q(\omega'|_I)$, then $\omega$ and $\omega''=(\omega|_I,\omega'|_{\N^2\setminus I})$ are in one class of $\pi_I$, and $\omega''$, $\omega'$ in one class of $[q]\wedge\pi^I$. So the conditions on $x$ at $I$ are
\begin{equation}\label{md:eq:ptform}
 x(t)=[q_t]\ \ (t>0),\qquad x(t)=[q_t]\wedge\pi^I\ \ (t\le0)\qquad\text{for some functions }q_t\text{ on }\Omega_I .
\end{equation}

(1) For $t>0$, $\pi_{I''}\le\pi_I\le x(t)$. For $t\le0$, $[q_t]\wedge\pi^I$ is the partition by $\bigl(q_t(\omega|_I),\omega|_{\N^2\setminus I}\bigr)$, which is $[q''_t]\wedge\pi^{I''}$ with $q''_t(a)=(q_t(a|_I),a|_{I''\setminus I})$ on $\Omega_{I''}$. The remaining conditions do not involve $I$. The point $0$ satisfies \eqref{md:eq:ptform} for every $I$, with $q_t$ constant for $t>0$ and injective for $t\le0$ ($\pi_I\wedge\pi^I=\bot$).

(2) The conditions on $x(t)$ for $t>0$ and for $t\le0$ pass to $x(t/\xi)$. By (1) and Lemma~\ref{md:lem:G}(1), $x$ depends on $I''=I\cup U$ and $h$ acts through $I''$; the image under the bijection $h$ is an automorphism of the lattice of partitions fixing $\bot$, $\top$, $\pi_{I''}$ and $\pi^{I''}$, so all conditions pass to $hx$.

(3) Let $x(t)$, $x'(t)$ be as in \eqref{md:eq:ptform} with $q_t$, $q'_t$. For $t>0$, $x(t)\wedge x'(t)\ge\pi_I\wedge\pi_{I'}=\pi_{I\cup I'}$. For $t\le0$, as $I\cap I'=\varnothing$, the relation generated by those of $[q_t]\wedge\pi^I$ and $[q'_t]\wedge\pi^{I'}$ is
\[
 \omega\sim\omega'\iff q_t(\omega|_I)=q_t(\omega'|_I),\ q'_t(\omega|_{I'})=q'_t(\omega'|_{I'}),\ \omega|_{\N^2\setminus(I\cup I')}=\omega'|_{\N^2\setminus(I\cup I')}
\]
(change first the coordinates in $I$, then those in $I'$), so $x(t)\vee x'(t)=[(q_t,q'_t)]\wedge\pi^{I\cup I'}$. The family $x+x'$ is increasing on $(-\infty,0]$ and on $(0,\infty)$, and for $t\le0<t'$,
\[
 \begin{gathered}x(t)\le x(t'),\qquad x(t)\le\pi^I\le\pi_{I'}\le x'(t'),\qquad\text{and symmetrically},\\ \text{so}\quad x(t)\vee x'(t)\le x(t')\wedge x'(t').\end{gathered}
\]
It has finitely many values, is constant on $(t-\epsilon,t]$ for $\epsilon=\min(\epsilon_t,\epsilon'_t)$ (and $\epsilon<t$ if $t>0$), equals $\bot$ at $\min(t_0,t'_0,0)$ and $\top$ at $\max(t_1,t'_1,1)$. Commutativity and associativity are those of $\vee$ and $\wedge$.

(4) The bijection $g$ maps the classes of $\pi_I$ onto those of $\pi_{I''}$, which gives $\phi$. The image under $g$ is an automorphism of the lattice of partitions fixing $\bot$ and $\top$, with $g[q]=[q\circ\phi^{-1}]$ for functions $q$ on $\Omega_I$; apply it to \eqref{md:eq:ptform}.

(5) The first two assertions are shown before \eqref{md:eq:ptform}, and the third in the proof of (3). The fourth follows from the third and the first for $I\cup I'$ and the function $(q,q')$, since $[(q,q')]=[q]\wedge[q']$ (the classes of $[q]\wedge[q']$ are the intersections of classes).
\end{proof}

\emph{Operations on configurations.} For $\mathfrak s=(v,x,\beta)$, $v\in\Z^{\rho\times\kappa}$, $\mathfrak s'=(v',x',\beta')$, $v'\in\Z^{\rho'\times\kappa'}$, $u\in\Z^{\rho\times\kappa'}$, $i\in\kappa$, $q\in\Z$, $c\in\R$, $\xi>0$, $h\in\mathcal G$ and $y\in\mathcal P$ let
\[
 \begin{gathered}
 \mathfrak s\oplus_u\mathfrak s'=\Bigl(\begin{pmatrix}v&u\\0&v'\end{pmatrix},x\sqcup x',\beta\sqcup\beta'\Bigr),\qquad \mathfrak s\oplus\mathfrak s'=\mathfrak s\oplus_0\mathfrak s',\\
 \xi\mathfrak s=(v,\xi x,\xi\beta),\qquad h\mathfrak s=(v,(hx_k)_k,\beta),\qquad \mathfrak s+y=(v,(x_k+y)_k,\beta),\\
 \mathfrak s^{i}_{q,c}=(v^{i,q},x,\beta^{i,c}),\quad v^{i,q}_{\cdot i}=qv_{\cdot i},\ \ \beta^{i,c}_i=\beta_i+c,\ \ v^{i,q}_{\cdot k}=v_{\cdot k},\ \ \beta^{i,c}_k=\beta_k\ \ (k\ne i),\\
 \operatorname{diag}(x,\beta)=(1_\rho,x,\beta)\ \ (x\in\mathcal P^\rho,\ \beta\in\R^\rho),\qquad \mathfrak p(x,x';\vartheta)=\bigl((1\ \ 1),(x,x'),(0,\vartheta)\bigr)\ \ (\vartheta\in\R).
 \end{gathered}
\]
A configuration depends on $I$ if all its points do. A \emph{rank functional} is a real function $f$ on admissible configurations such that, whenever the configurations involved are admissible,
\begin{enumerate}
\item[(F1)] $f(\mathfrak s\oplus\mathfrak s')=f(\mathfrak s)+f(\mathfrak s')$ and $f(\mathfrak s\oplus\mathfrak s')\le f(\mathfrak s\oplus_u\mathfrak s')$;
\item[(F2)] $f(\operatorname{diag}(x,\beta))=\sum_j\beta_j$ and $f(\mathfrak s[\beta+c\mathbf 1])=f(\mathfrak s)+|\rho|c$;
\item[(F3)] $f(\mathfrak s')\le f(\mathfrak s)$ if $v'=pvq$ with $p\in\Z^{\rho'\times\rho}$ invertible over $\Z$, $q\in\Z^{\kappa\times\kappa'}$, and $q_{kk'}\ne0\Rightarrow x'_{k'}=x_k,\ \beta'_{k'}\le\beta_k$;
\item[(F4)] $f(h\mathfrak s)=f(\mathfrak s)$, and $f(\mathfrak s+y)=f(\mathfrak s)$ if $\mathfrak s$ depends on $I$ and $y$ on $I'$ with $I\cap I'=\varnothing$.
\end{enumerate}

\begin{definition}\label{md:def:fdata}
\emph{Functional data} consist of a filtered space $\mathcal M_\Q=(W_\Q,\mathcal D_\Q,\operatorname{rel}_\Q)$ over $\Q$, a map $F$ as above and real functions $J$ and $\Delta_\ell$ ($\ell$ prime) on admissible configurations, such that for all admissible $\mathfrak s$, $x\in\mathcal P$, $b\in\R$, $\xi>0$, $h\in\mathcal G$ and primes $\ell$:
\begin{enumerate}
\item[(Z1)] $F(0)_b=W_\Q$ for $b\le0$, $F(0)_b=0$ for $b>0$, and $F(\xi x)_b=F(x)_{b/\xi}$;
\item[(Z2)] $b\mapsto\lambda_\Q(S^F_{\mathfrak s}(b))-|\rho|\mathbf 1_{b<0}$ is integrable and $J(\mathfrak s)=J_F(\mathfrak s)$;
\item[(Z3)] for every $\iota$, the standard objects $\mathrm{St}_\Q(\iota)$ generated by $\mathcal U_\Q=\{F(x)_b:x\in\mathcal P,\ b\in\R\}$ (Definition~\ref{c0:def:ratmodel}(RM1)) are dense in $\mathcal D_\Q(\iota)$ for $\operatorname d(A,B)=\operatorname{rel}_\Q(A,B)+\operatorname{rel}_\Q(B,A)$;
\item[(Z4)] $\Delta_\ell(\mathfrak s)\le J(\mathfrak s)$, and for every finite set $\mathcal P'$ of primes and $\varepsilon>0$ there are a subgradient $c$ of $J$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with
\[
 \sum_{\ell\in\mathcal P'}\log\ell\,\bigl(J(\mathfrak s)-\Delta_\ell(\mathfrak s)\bigr)\le E_v(w)+\varepsilon ;
\]
\item[(Z5)] $\lambda_\Q\bigl(\sum_iv'_{\cdot i}F(x'_i)_{b_i}\bigr)=\lambda_\Q\bigl(\sum_iv'_{\cdot i}F(hx'_i)_{b_i}\bigr)$ for all integer matrices $v'\in\Z^{\rho\times\kappa}$, $x'\in\mathcal P^\kappa$ and $b\in\R^\kappa$;
\item[(Z6)] $J$ and every $\Delta_\ell$ are rank functionals, and, whenever the configurations involved are admissible, $i\in\kappa$, $0\ne q\in\Z$, $x,x'$ are comparable on $I$ and $\vartheta\in\R$,
\[
 \begin{gathered}
 J(\mathfrak s^i_{q,0})=J(\mathfrak s),\qquad J(\xi\mathfrak s)=\xi J(\mathfrak s),\qquad \beta'\mapsto J(\mathfrak s[\beta'])\ \text{is convex},\qquad \Delta_\ell(\mathfrak s^i_{\ell,1})=\Delta_\ell(\mathfrak s),\\
 J\bigl(\mathfrak p(x,x';\vartheta)\bigr)=\vartheta+\Xi\bigl(\operatorname{dist}_I(x,x'),\vartheta\bigr);
 \end{gathered}
\]
\item[(Z7)] (a) for disjoint finite $I,I'$ and $S\in\mathrm{St}_\Q(\iota)$, $S'\in\mathrm{St}_\Q(\iota')$ generated by the $F(x)_b$ with $x$ depending on $I$, resp.\ on $I'$,
\[
 \lambda_\Q(S\otimes S')=\lambda_\Q(S)\,\lambda_\Q(S'),\qquad\text{where}
\]
\[
 S\otimes S'=\bigl\{y\in W_\Q^{\iota\times\iota'}:(y_{ik})_{i\in\iota}\in S\ (k\in\iota'),\ (y_{ik})_{k\in\iota'}\in S'\ (i\in\iota)\bigr\};
\]
(b) for $x,x'$ depending on disjoint sets, $F(x+x')=F(x)\boxplus F(x')$; for $x,x'$ depending on $I$ and $\varrho\ge0$, $F(x^{\varrho,I})=\varrho F(1_I)\boxplus F(x)$ and $\operatorname{dist}(F(x^{\varrho,I}),F(x'^{\varrho,I}))=\operatorname{dist}(F(x),F(x'))$, where $\operatorname{dist}$, $\boxplus$ and $y\mapsto\varrho\cdot y$ are the metric, the sum and the scalar multiplication of the points of $\mathcal M_\Q$ (\S\ref{rp:sss:points}; the $F(x)$ are points by (c));
(c) for $x,x'\in\mathcal P$ there are $p,q,r\in\R$ with $\lambda_\Q(F(x)_a\cap F(x')_b)=\Pr(a\le pZ_1,\ b\le qZ_1+rZ_2)$ for all $a,b\in\R$, where $Z_1,Z_2$ are independent standard Gaussians;
(d) for $f\in\{J\}\cup\{\Delta_\ell\}$: let $I_1,\dots,I_m$ be pairwise disjoint finite sets, $q_j\ge1$ and $g_{jk}\in\mathcal G$ $(k\le q_j)$ with $g_{jk}\pi_{I_j}=\pi_{I'_{jk}}$ and $g_{jk}\pi^{I_j}=\pi^{I'_{jk}}$ for pairwise disjoint finite sets $I'_{jk}$ (so $g_{jk}x$ depends on $I'_{jk}$ for $x$ depending on $I_j$, by Lemma~\ref{md:lem:points}(4), and the sums below are defined); then, for $v\in\Z^{\rho\times\kappa}$ having every unit column $e_j$ $(j\in\rho)$ among its columns, $\beta\in\R^\kappa$ and points $x_{ij}$ depending on $I_j$ $(i\in\kappa,\ j\le m)$,
\[
 f\Bigl(v,\Bigl(\sum_{j=1}^mq_j^{-1/2}\sum_{k=1}^{q_j}g_{jk}x_{ij}\Bigr)_{i\in\kappa},\beta\Bigr)=f\Bigl(v,\Bigl(\sum_{j=1}^mx_{ij}\Bigr)_{i\in\kappa},\beta\Bigr),
\]
with $q_j^{-1/2}y$ the rescaled point and the sums formed with $+$.
\end{enumerate}
\end{definition}

The inequality in (Z4) is the \emph{star inequality} of \cite{AAC}; it is the form, at the level of functionals, of the column bound, which is derived from it in \S\ref{md:sss:col}. In \cite{AAC}, $J$ is the integrated rank and $\Delta_\ell$ the local functional at $\ell$ of the model, and (Z1)--(Z7) are the axioms of the functional data of \cite{AAC}: (F1)--(F4) and (Z6) are the axioms of the integrated rank and of the local functionals (additivity, monotonicity, invariance, the Gaussian pair law, invariance of $\Delta_\ell$ under multiplication of a column by $\ell$ with a shift by $1$), and (Z7) is the structure of the data produced by the construction recalled below. (Z6) and (Z7)(a)--(c) are used to prove Proposition~\ref{md:inp:realD} ((Z7)(a), (b) through Lemma~\ref{md:inp:pyth}); (Z6) and (Z7) are not used otherwise in this section.

In \cite{AAC}, functional data are obtained from a model of the integrated rank on points of a space of independent coin flips by three limit procedures: the coin flips are regrouped into uniform variables on $\{0,\dots,i+1\}$ (with a Lipschitz bound for $F$ in terms of conditional entropies, from Fano's inequality); the points are shifted by an independent variable of size $\varrho$ and $\varrho\to\infty$ (the integrated rank is then realized by a filtered space); and every point is replaced by a normalized sum of many independent copies, along a nonprincipal ultrafilter (by a central limit theorem the pair laws become Gaussian).

These limit procedures are carried out in \S\ref{md:sss:premodel} (Theorem~\ref{md:thm:premodel}); the realization over $\Q$ is Proposition~\ref{md:prop:realJ}, and the product law (Z7)(a) for the translated realization (Proposition~\ref{md:prop:prodlaw}) rests on the approximating models of Proposition~\ref{md:inp:realQ}.

For a lattice category $T$, objects $U(x)\in\mathcal C(\{1\})$ $(x\in\mathcal P)$ and $\beta\in\R$, the family $\tau\mapsto o\cap\operatorname{sh}_{e^\tau\beta}U(e^\tau x)$ has a greatest lower bound in $\mathcal C(\{1\})$ whenever it is decreasing (Proposition~\ref{md:inp:latcalc}(P7)); in Proposition~\ref{md:inp:realD} it is decreasing (Proposition~\ref{md:prop:St}(2)), and it is denoted
\[
 \operatorname{St}(x,\beta)=\bigwedge_{\tau\in\R}\bigl(o\cap\operatorname{sh}_{e^\tau\beta}U(e^\tau x)\bigr)\qquad\text{(the realized step)}.
\]

\begin{proposition}[Local realizations]\label{md:inp:realD}
Let functional data with (Z1)--(Z7) be given. For every prime $\ell$ there are a lattice category $T_\ell$ satisfying the scalar law at $\ell$, an action of $\mathcal G$ on $T_\ell$, and objects $U(x)\in\mathcal C_\ell(\{1\})$ $(x\in\mathcal P)$, such that the realized steps $\operatorname{St}(x,\beta)$ exist and, for all admissible $\mathfrak s=(v,x,\beta)$, $x\in\mathcal P$, $\beta\in\R$, $h\in\mathcal G$, integer matrices $v'\in\Z^{\rho\times\kappa}$, $x'\in\mathcal P^\kappa$ and $b\in\R^\kappa$:
\begin{enumerate}
\item[(U1)] $\Lambda_{\mathfrak s}=\sum_iv_{\cdot i}\operatorname{sh}_{-\beta_i}U(x_i)\in\mathcal L_\ell(\rho)$ and $\operatorname{ind}(\Lambda_{\mathfrak s})=\Delta_\ell(\mathfrak s)$;
\item[(U2)] $U(0)=o$;
\item[(U3)] $\operatorname{St}(x,\beta)$ is pure; $U(x)$ is the least upper bound in $\mathcal C_\ell(\{1\})$ of $\{\operatorname{sh}_{-\beta'}\operatorname{St}(x,\beta'):\beta'\in\R\}$; and $\operatorname{rel}\bigl(o\cap\operatorname{sh}_{e^\tau\beta}U(e^\tau x),\operatorname{St}(x,\beta)+\operatorname{sh}_{\varphi}o\bigr)\to0$ as $\tau\to\infty$, for every $\varphi\ge0$;
\item[(U4)] $\lambda_{T_\ell}\bigl(\operatorname{sat}\sum_iv'_{\cdot i}\operatorname{St}(x'_i,b_i)\bigr)=\lambda_\Q\bigl(\sum_iv'_{\cdot i}F(x'_i)_{b_i}\bigr)$;
\item[(U5)] $hU(x)=U(hx)$ and $h\operatorname{St}(x,\beta)=\operatorname{St}(hx,\beta)$.
\end{enumerate}
\end{proposition}

As in \cite{AAC}, $T_\ell$ is a realization of the functional $\Delta_\ell$ (Definition~\ref{md:def:realf}): the values $\Delta_\ell(\mathfrak s)$, truncated at levels $\varphi$, form a real-valued rank system on the indices $(x,\beta)$; finite parts of it are realized by finitely generated modules with a Sylvester-type rank function (Lemma~\ref{md:lem:malc}), an ultraproduct over the finite parts gives a length category over $\Z$ realizing the whole system, and a completion along the truncations gives the lattice category.

The scalar law at $\ell$ comes from the invariance of $\Delta_\ell$ under multiplication of a column by $\ell$ with a shift by $1$, the action from the invariance of $\Delta_\ell$ under $\mathcal G$, (U3) from the Gaussian pair law, and the rank identity (U4) from the star inequality for the single prime $\ell$, from $\Delta_\ell\le J$ and from the homogeneity $J(\xi \mathfrak s)=\xi J(\mathfrak s)$, by comparing the integrals of the two sides of (U4) over the thresholds.

These steps are carried out in \S\S\ref{md:sss:realf}--\ref{md:sss:act}; the additivity of squared distances over independent sums used there is Lemma~\ref{md:inp:pyth}.

\begin{lemma}\label{md:lem:St0}
In the situation of Proposition~\ref{md:inp:realD}, $\operatorname{St}(0,\beta)=o$ for $\beta\le0$ and $\operatorname{St}(0,\beta)=0$ for $\beta>0$.
\end{lemma}

\begin{proof}
By (U3), $X=\operatorname{St}(0,\beta)$ is pure, so $\operatorname{sat}X=X$; by (U4) with $v'=(1)$ and (Z1), $\lambda_T(X)=\lambda_\Q(F(0)_\beta)$, which is $1=\lambda_T(o)$ for $\beta\le0$ and $0=\lambda_T(0)$ for $\beta>0$ (Proposition~\ref{md:inp:latcalc}(P1)). As $0\subseteq X\subseteq o$ are pure and $\lambda_T$ is strictly monotone on pure objects (P2), $X=o$, resp.\ $X=0$.
\end{proof}

\subsection{Realizations of rank functionals}\label{md:sss:realf}
We define realizations of rank functionals by lattice categories and state the realization theorem (Theorem~\ref{md:thm:realf}), which is proved in \S\ref{md:sss:realfproof}. Its consequences for the local functionals $\Delta_\ell$ (Proposition~\ref{md:inp:realD}) are proved in \S\S\ref{md:sss:pair}--\ref{md:sss:act}. For a lattice category $T$, objects $U(x)\in\mathcal C(\{1\})$ $(x\in\mathcal P)$ and a configuration $\mathfrak s=(v,x,\beta)$, $v\in\Z^{\rho\times\kappa}$, put
\[
 \Lambda_{\mathfrak s}=\sum_{i\in\kappa}v_{\cdot i}\operatorname{sh}_{-\beta_i}U(x_i)\in\mathcal C(\rho).
\]

\begin{definition}\label{md:def:realf}
Let $f$ be a rank functional. A \emph{realization} of $f$ is a lattice category $T$ with objects $U(x)\in\mathcal C(\{1\})$ $(x\in\mathcal P)$ such that:
\begin{enumerate}
\item[(Re1)] $U(0)=o$;
\item[(Re2)] for every admissible configuration $\mathfrak s$ with $v\in\Z^{\rho\times\kappa}$, $\Lambda_{\mathfrak s}\in\mathcal L(\rho)$ and $\operatorname{ind}(\Lambda_{\mathfrak s})=f(\mathfrak s)$;
\item[(Re3)] let $\mathcal E(\iota)\subseteq\mathcal C(\iota)$ be the smallest families with $\operatorname{sh}_tU(x)\in\mathcal E(\{1\})$ $(x\in\mathcal P,\ t\in\R)$ and $E\oplus E'\in\mathcal E(\iota\sqcup\kappa)$, $t'E\in\mathcal E(\kappa')$, $E\cap t^{-1}E''\in\mathcal E(\iota)$ for $E\in\mathcal E(\iota)$, $E'\in\mathcal E(\kappa)$, $E''\in\mathcal E(\kappa'')$, $t\in\Z^{\kappa''\times\iota}$ and $t'\in\Z^{\kappa'\times\iota}$ with a right inverse over $\Z$.

Then $U(x)\in\mathcal L(\{1\})$ for $x\in\mathcal P$, and for every $A\in\mathcal L(\iota)$ and $\varepsilon>0$ there is $E\in\mathcal E(\iota)$ with $\operatorname{rel}(A,E)+\operatorname{rel}(E,A)<\varepsilon$.
\end{enumerate}
\end{definition}

By (T3), (T8) and $\operatorname{sh}_tU(x)\in\mathcal L(\{1\})$, $\mathcal E(\iota)\subseteq\mathcal L(\iota)$. In the model case, $U(x)$ is the lattice of the norm attached to $x$ and $\Lambda_{\mathfrak s}$ the lattice spanned by the columns of $v$ applied to the shifted lattices.

\begin{theorem}\label{md:thm:realf}
Let $f$ be a rank functional such that, for every $x\in\mathcal P$,
\[
 f\bigl(\mathfrak p(x,0;\vartheta)\bigr)-\vartheta\longrightarrow0\quad\text{and}\quad f\bigl(\mathfrak p(0,x;\vartheta)\bigr)-\vartheta\longrightarrow0\qquad(\vartheta\to+\infty).
\]
Then $f$ has a realization.
\end{theorem}


\subsection{Proof of the realization theorem}\label{md:sss:realfproof}
We prove Theorem~\ref{md:thm:realf}. Throughout, $f$ is a rank functional such that, for every $x\in\mathcal P$,
\begin{equation}\label{md:eq:decay}
 f\bigl(\mathfrak p(x,0;\vartheta)\bigr)-\vartheta\longrightarrow0\quad\text{and}\quad f\bigl(\mathfrak p(0,x;\vartheta)\bigr)-\vartheta\longrightarrow0\qquad(\vartheta\to+\infty).
\end{equation}
We attach to $f$ a real-valued rank system (Lemma~\ref{md:lem:rkf}), realize finite parts of it by modules of generic solutions (Lemma~\ref{md:lem:malc}, Proposition~\ref{md:prop:finreal}), pass to an ultraproduct (Proposition~\ref{md:prop:Nreal}), construct the lattices and shifts (Proposition~\ref{md:prop:Lam}), complete along truncations (Proposition~\ref{md:prop:Tstar}), and read off the realization of $f$ at the end of this subsection.

For $\varphi\in\R$ and a finite set $\rho$, $(-\varphi)^\rho\in\R^\rho$ is the constant family; $1_\rho$ is the identity matrix, $[v\,|\,w]$ is the juxtaposed matrix, $\left[\begin{smallmatrix}v\\ w\end{smallmatrix}\right]=[v^{\top}\,|\,w^{\top}]^{\top}$, and $\operatorname{diag}(v,v')=\left[\begin{smallmatrix}v&0\\0&v'\end{smallmatrix}\right]$.

\paragraph{Rank systems.}
\begin{definition}\label{md:def:ranksys}
A \emph{rank system} consists of a preordered set $T$, an element $\mathfrak o\in T$, an action $(\vartheta,l)\mapsto l+\vartheta$ of $(\R,+)$ on $T$ by order preserving maps with $l\le l+\vartheta$ for $\vartheta\ge0$, and real numbers $r_\varphi(v,l)$ for $\varphi\in\R$, $v\in\Z^{\rho\times\kappa}$, $l\in T^\kappa$ ($\rho,\kappa$ finite), such that for all $\varphi\le\varphi'$, $\vartheta\in\R$, $v\in\Z^{\rho\times\kappa}$, $v'\in\Z^{\rho'\times\kappa'}$, $w\in\Z^{\rho\times\kappa'}$, $p\in\Z^{\rho'\times\rho}$, $q\in\Z^{\kappa\times\kappa'}$, $l\in T^\kappa$, $l'\in T^{\kappa'}$:
\begin{enumerate}
\item[(R1)] $r_\varphi(v,l)=0$ if $\kappa=\varnothing$;
\item[(R2)] $r_{\varphi'}\bigl([v\,|\,1_\rho],l\sqcup(\mathfrak o-\varphi)^\rho\bigr)=r_\varphi(v,l)+|\rho|(\varphi'-\varphi)$;
\item[(R3)] $r_{\varphi-\vartheta}(v,l+\vartheta)=r_\varphi(v,l)$;
\item[(R4)] $r_\varphi(\operatorname{diag}(v,v'),l\sqcup l')=r_\varphi(v,l)+r_\varphi(v',l')$;
\item[(R5)] $r_\varphi(vq,l')\le r_\varphi(v,l)$ if $q_{kk'}\ne0\Rightarrow l'_{k'}\le l_k$;
\item[(R6)] $r_\varphi(pv,l)\le r_\varphi(v,l)$;
\item[(R7)] $r_\varphi(v,l)+r_\varphi(v',l')\le r_\varphi\bigl(\left[\begin{smallmatrix}v&w\\0&v'\end{smallmatrix}\right],l\sqcup l'\bigr)$;
\item[(R8)] $r_\varphi\bigl((1),(l_0)\bigr)\to0$ as $\varphi\to-\infty$, for every $l_0\in T$.
\end{enumerate}
\end{definition}

Here $\mathfrak o-\varphi=\mathfrak o+(-\varphi)$ and $l+\vartheta=(l_k+\vartheta)_k$. In the intended realization, $r_\varphi(v,l)=\operatorname{rel}\bigl(\sum_kv_{\cdot k}U(l_k)+\operatorname{sh}_\varphi o^\rho,\operatorname{sh}_\varphi o^\rho\bigr)$ and $U(l+\vartheta)=\operatorname{sh}_{-\vartheta}U(l)$.

For configurations we use the following consequence of (F3). Let $\mathfrak s=(v,x,\beta)$, $\mathfrak s'=(v',x',\beta')$ be admissible with $v\in\Z^{\rho\times\kappa}$, $v'\in\Z^{\rho'\times\kappa'}$, and let $e:\rho'\to\rho$ be bijective and $c:\kappa'\to\kappa$ a map with
\begin{equation}\label{md:eq:reindex}
 v'_{jk'}=v_{e(j)c(k')},\quad x'_{k'}=x_{c(k')},\quad\beta'_{k'}\le\beta_{c(k')}\qquad\Longrightarrow\qquad f(\mathfrak s')\le f(\mathfrak s);
\end{equation}
indeed $v'=pvq$ with the permutation matrix $p$ of $e$ and $q_{kk'}=[k=c(k')]$. For $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$ and $\varphi\in\R$, the \emph{truncation} is the admissible configuration
\[
 \mathfrak s^{(\varphi)}=\bigl([v\,|\,1_\rho],\,x\sqcup0^\rho,\,\beta\sqcup(-\varphi)^\rho\bigr),
\]
whose realization is $\Lambda_{\mathfrak s}+\operatorname{sh}_\varphi o^\rho$.

\begin{lemma}\label{md:lem:rkf}
Let $T_f=\mathcal P\times\R$, preordered by $(x,\beta)\le(x',\beta')\iff x=x',\ \beta\le\beta'$, with $\mathfrak o=(0,0)$ and $(x,\beta)+\vartheta=(x,\beta+\vartheta)$. For $v\in\Z^{\rho\times\kappa}$ and $l=(x_k,\beta_k)_k\in T_f^\kappa$ write $(v,l)=(v,x,\beta)$ and put
\[
 r_\varphi(v,l)=f\bigl((v,l)^{(\varphi)}\bigr)+|\rho|\varphi .
\]
This is a rank system.
\end{lemma}

\begin{proof}
The conditions on $T_f$ are clear. Put $\mathfrak d_\rho=\operatorname{diag}(0^\rho,(-\varphi)^\rho)$; by (F2), $f(\mathfrak d_\rho)=-|\rho|\varphi$.

(R1) For $\kappa=\varnothing$, $(v,l)^{(\varphi)}=\mathfrak d_\rho$.

(R2) $(v,l)^{(\varphi)}$ and $\mathfrak t=\bigl([v\,|\,1_\rho],l\sqcup(\mathfrak o-\varphi)^\rho\bigr)^{(\varphi')}=\bigl([v\,|\,1_\rho\,|\,1_\rho],x\sqcup0^\rho\sqcup0^\rho,\beta\sqcup(-\varphi)^\rho\sqcup(-\varphi')^\rho\bigr)$ satisfy \eqref{md:eq:reindex} in both directions: with $c$ the identity on $\kappa$ and the identity, resp.\ the folding, on the copies of $\rho$, as $-\varphi'\le-\varphi$. Hence $f(\mathfrak t)=f((v,l)^{(\varphi)})$, and
\[
 r_{\varphi'}\bigl([v\,|\,1_\rho],l\sqcup(\mathfrak o-\varphi)^\rho\bigr)=f\bigl((v,l)^{(\varphi)}\bigr)+|\rho|\varphi'=r_\varphi(v,l)+|\rho|(\varphi'-\varphi).
\]

(R3) $(v,l+\vartheta)^{(\varphi-\vartheta)}=(v,l)^{(\varphi)}[\gamma+\vartheta\mathbf 1]$, $\gamma=\beta\sqcup(-\varphi)^\rho$; by (F2), $f$ increases by $|\rho|\vartheta$.

(R4), (R7) After a permutation of the columns, which does not change $f$ by \eqref{md:eq:reindex},
\[
 \Bigl(\left[\begin{smallmatrix}v&w\\0&v'\end{smallmatrix}\right],l\sqcup l'\Bigr)^{(\varphi)}=(v,l)^{(\varphi)}\oplus_u(v',l')^{(\varphi)},\qquad u=[w\,|\,0]\in\Z^{\rho\times(\kappa'\sqcup\rho')},
\]
and (F1) gives (R4) for $w=0$ and (R7).

(R5) $[vq\,|\,1_\rho]=[v\,|\,1_\rho]\operatorname{diag}(q,1_\rho)$, and (F3) applies with $p=1_\rho$.

(R6) Let $v\in\Z^{\rho\times\kappa}$, $p\in\Z^{\rho'\times\rho}$, and consider the admissible configurations, with columns $\rho\sqcup\kappa\sqcup\rho'$, resp.\ $\kappa\sqcup\rho\sqcup\rho'$,
\[
 \mathfrak g=\mathfrak d_\rho\oplus_{[v|0]}(pv,l)^{(\varphi)}=\Bigl(\left[\begin{smallmatrix}1_\rho&v&0\\0&pv&1_{\rho'}\end{smallmatrix}\right],0^\rho\sqcup x\sqcup0^{\rho'},(-\varphi)^\rho\sqcup\beta\sqcup(-\varphi)^{\rho'}\Bigr),\qquad \mathfrak h=(v,l)^{(\varphi)}\oplus\mathfrak d_{\rho'} .
\]
With $P=\left[\begin{smallmatrix}1_\rho&0\\p&1_{\rho'}\end{smallmatrix}\right]$ and $Q=\left[\begin{smallmatrix}0&1_\kappa&0\\1_\rho&0&0\\-p&0&1_{\rho'}\end{smallmatrix}\right]\in\Z^{(\kappa\sqcup\rho\sqcup\rho')\times(\rho\sqcup\kappa\sqcup\rho')}$,
\[
 P\left[\begin{smallmatrix}v&1_\rho&0\\0&0&1_{\rho'}\end{smallmatrix}\right]Q=P\left[\begin{smallmatrix}1_\rho&v&0\\-p&0&1_{\rho'}\end{smallmatrix}\right]=\left[\begin{smallmatrix}1_\rho&v&0\\0&pv&1_{\rho'}\end{smallmatrix}\right],
\]
and every nonzero entry of $Q$ joins two columns with equal points and shifts. By (F1), (F3) and (F2),
\[
 -|\rho|\varphi+f\bigl((pv,l)^{(\varphi)}\bigr)=f\bigl(\mathfrak d_\rho\oplus(pv,l)^{(\varphi)}\bigr)\le f(\mathfrak g)\le f(\mathfrak h)=f\bigl((v,l)^{(\varphi)}\bigr)-|\rho'|\varphi,
\]
that is, $r_\varphi(pv,l)\le r_\varphi(v,l)$.

(R8) For $l_0=(x,\beta)$, $\bigl((1),(l_0)\bigr)^{(\varphi)}=\bigl((1\ 1),(x,0),(\beta,-\varphi)\bigr)=\mathfrak p(x,0;\vartheta)[\gamma+\beta\mathbf 1]$ with $\vartheta=-\varphi-\beta$, $\gamma=(0,\vartheta)$. By (F2), $r_\varphi((1),(l_0))=f(\mathfrak p(x,0;\vartheta))+\beta+\varphi=f(\mathfrak p(x,0;\vartheta))-\vartheta$, which tends to $0$ as $\varphi\to-\infty$ by \eqref{md:eq:decay}.
\end{proof}

\begin{lemma}\label{md:lem:trunc}
Let $\mathfrak s=(v,x,\beta)$ be admissible, $v\in\Z^{\rho\times\kappa}$, and for $j\in\rho$ let $c(j)\in\kappa$ with $v_{\cdot c(j)}=e_j$. For $\varphi\in\R$,
\[
 0\le f(\mathfrak s^{(\varphi)})-f(\mathfrak s)\le\sum_{j\in\rho}\Bigl(f\bigl(\mathfrak p(0,x_{c(j)};\vartheta_j)\bigr)-\vartheta_j\Bigr),\qquad\vartheta_j=\beta_{c(j)}+\varphi .
\]
In particular $f(\mathfrak s^{(\varphi)})\to f(\mathfrak s)$ as $\varphi\to+\infty$.
\end{lemma}

\begin{proof}
The lower bound is \eqref{md:eq:reindex} with $c:\kappa\to\kappa\sqcup\rho$ the inclusion. For the upper bound we first show: if $\mathfrak a=(v,x,\beta)$ is admissible, $i\in\kappa$, $x'\in\mathcal P$, $\beta'\in\R$ and $\mathfrak a'$ is $\mathfrak a$ with $(x_i,\beta_i)$ replaced by $(x',\beta')$, admissible, then
\begin{equation}\label{md:eq:replace}
 f(\mathfrak a')+\beta_i\le f(\mathfrak a)+f\bigl((1\ 1),(x_i,x'),(\beta_i,\beta')\bigr).
\end{equation}
Let
\[
 \mathfrak b=\bigl([v\,|\,v_{\cdot i}],x\sqcup(x'),\beta\sqcup(\beta')\bigr),\qquad \mathfrak c=\operatorname{diag}((x_i),(\beta_i)).
\]
By \eqref{md:eq:reindex}, $f(\mathfrak a')\le f(\mathfrak b)$. By (F1), $f(\mathfrak c)+f(\mathfrak b)\le f(\mathfrak c\oplus_u\mathfrak b)$ with $u=(0\,|\,1)$. With $\mathfrak q=\bigl((1\ 1),(x_i,x'),(\beta_i,\beta')\bigr)$, columns $\{0,1\}\sqcup\kappa$ for $\mathfrak q\oplus\mathfrak a$ and $\{\ast\}\sqcup\kappa\sqcup\{\ast'\}$ for $\mathfrak c\oplus_u\mathfrak b$,
\[
 \left[\begin{smallmatrix}1&0\\v_{\cdot i}&1_\rho\end{smallmatrix}\right]\left[\begin{smallmatrix}1&1&0\\0&0&v\end{smallmatrix}\right]q=\left[\begin{smallmatrix}1&0&1\\0&v&v_{\cdot i}\end{smallmatrix}\right],\qquad q=e_0e_\ast^{\top}-e_ie_\ast^{\top}+\textstyle\sum_{k\in\kappa}e_ke_k^{\top}+e_1e_{\ast'}^{\top},
\]
and each nonzero entry of $q$ joins columns with equal points and shifts. By (F3), (F1) and (F2),
\[
 \beta_i+f(\mathfrak b)\le f(\mathfrak c\oplus_u\mathfrak b)\le f(\mathfrak q\oplus\mathfrak a)=f(\mathfrak q)+f(\mathfrak a),
\]
which gives \eqref{md:eq:replace}.

Let
\[
 \mathfrak a_0=\bigl([v\,|\,1_\rho],x\sqcup(x_{c(j)})_j,\beta\sqcup(\beta_{c(j)})_j\bigr).
\]
By \eqref{md:eq:reindex} in both directions ($\mathrm{id}_\kappa\sqcup c$ and the inclusion), $f(\mathfrak a_0)=f(\mathfrak s)$. Replacing the columns $j\in\rho$ of the second block one by one by $(0,-\varphi)$ we reach $\mathfrak s^{(\varphi)}$, all configurations being admissible through the columns $c(j)$. By \eqref{md:eq:replace}, \eqref{md:eq:reindex} (exchange of the two columns) and (F2),
\[
 f\bigl((1\ 1),(x_{c(j)},0),(\beta_{c(j)},-\varphi)\bigr)-\beta_{c(j)}=f\bigl(\mathfrak p(0,x_{c(j)};\vartheta_j)\bigr)-\varphi-\beta_{c(j)},
\]
and summation gives the upper bound. The limit follows from \eqref{md:eq:decay}.
\end{proof}

\paragraph{Precategories and ultraproducts.}
A \emph{precategory} over $\Z$ is a triple $(W,\mathcal D,\operatorname{rel})$ as in Definition~\ref{c0:def:lencat} over $R=\Z$ satisfying (C1), (C3), (C4), (C5) and (C2$'$) of \S\ref{md:sss:compl} (the axioms of a prelength category over $\Z$ other than (C7)); $\operatorname{rel}$ takes values in $[0,\infty]$, and $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$.

\begin{lemma}\label{md:lem:rules}
Let $(W,\mathcal D,\operatorname{rel})$ be a precategory, $X,X',Y,Y',Z\in\mathcal D(\iota)$ and $t\in\Z^{\kappa\times\iota}$.
\begin{enumerate}
\item $\operatorname{rel}(X,Y)=\operatorname{rel}(X+Y,Y)$; $\operatorname{rel}(X,Y)$ is increasing in $X$ and decreasing in $Y$; $\operatorname{rel}(X+Z,Y)=\operatorname{rel}(X,Y)$ if $Z\subseteq Y$.
\item $\operatorname{rel}(X,Y\cap Z)=\operatorname{rel}(X,Y)+\operatorname{rel}(X\cap Y,Z)$; $\operatorname{rel}(X,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z)$; $\operatorname{rel}(X+X',Y)\le\operatorname{rel}(X,Y)+\operatorname{rel}(X',Y)$; $\operatorname{rel}(X,Y\cap Y')\le\operatorname{rel}(X,Y)+\operatorname{rel}(X,Y')$.
\item $\operatorname{rel}(X+Z,Y+Z)$, $\operatorname{rel}(X\cap Z,Y\cap Z)$, $\operatorname{rel}(tX,tY)\le\operatorname{rel}(X,Y)$ and $\operatorname{rel}(t^{-1}Y_1,t^{-1}Y_2)\le\operatorname{rel}(Y_1,Y_2)$ for $Y_1,Y_2\in\mathcal D(\kappa)$.
\end{enumerate}
Hence $\operatorname d$ is a pseudometric, and $+$, $\cap$, images and preimages are $1$-Lipschitz in each argument.
\end{lemma}

\begin{proof}
(1) The first identity is (C5) with $t=1$; monotonicity in $Y$ is \eqref{c0:eq:relmono}, which uses (C3), (C4). For $X'\subseteq X$, (C4) for $Y\subseteq X'+Y\subseteq X+Y$ gives $\operatorname{rel}(X+Y,Y)\ge\operatorname{rel}(X'+Y,Y)$. $Z\subseteq Y \Longrightarrow X+Z+Y=X+Y$.

(2) By (C3), (C4),
\[
 \operatorname{rel}(X,Y\cap Z)=\operatorname{rel}(X,X\cap Y\cap Z)=\operatorname{rel}(X,X\cap Y)+\operatorname{rel}(X\cap Y,X\cap Y\cap Z),
\]
and (C3) gives the first identity. Then $\operatorname{rel}(X,Z)\le\operatorname{rel}(X,Y\cap Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z)$ by (1). By (1) and (C4), $\operatorname{rel}(X+X',Y)=\operatorname{rel}(X+X'+Y,X+Y)+\operatorname{rel}(X+Y,Y)=\operatorname{rel}(X',X+Y)+\operatorname{rel}(X,Y)$. The last inequality follows from the first identity and (1).

(3) By (1),
\[
 \operatorname{rel}(X+Z,Y+Z)=\operatorname{rel}(X,Y+Z)\le\operatorname{rel}(X,Y).
\]
By (C3),
\[
 \operatorname{rel}(X\cap Z,Y\cap Z)=\operatorname{rel}(X\cap Z,Y)\le\operatorname{rel}(X,Y).
\]
By (1) and (C5),
\[
 \operatorname{rel}(tX,tY)=\operatorname{rel}(tX+tY,tY)=\operatorname{rel}(X,t^{-1}tY)\le\operatorname{rel}(X,Y).
\]
By (C3), (C5) and $tt^{-1}Y_1\subseteq Y_1$,
\[
 \begin{aligned}\operatorname{rel}(t^{-1}Y_1,t^{-1}Y_2)&=\operatorname{rel}\bigl(t^{-1}Y_1,t^{-1}(Y_1\cap Y_2)\bigr)=\operatorname{rel}\bigl(tt^{-1}Y_1+Y_1\cap Y_2,Y_1\cap Y_2\bigr)\\&\le\operatorname{rel}(Y_1,Y_1\cap Y_2)=\operatorname{rel}(Y_1,Y_2).\end{aligned}
\]
The last assertion follows from (2), (3) as in Lemma~\ref{md:lem:pre}(2).
\end{proof}

\begin{lemma}\label{md:lem:cauchy}
Let $(W,\mathcal D,\operatorname{rel})$ satisfy (C1)--(C6) over $\Z$.
\begin{enumerate}
\item The object $B$ of (C6) for a decreasing (increasing) sequence $(A_n)$ is its greatest lower (least upper) bound in $\mathcal D(\iota)$.
\item If $A_k\in\mathcal D(\iota)$ and $\varepsilon_k=\sum_{i\ge k}\operatorname d(A_i,A_{i+1})<\infty$, there is $A\in\mathcal D(\iota)$ with $\operatorname d(A_k,A)\le2\varepsilon_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Decreasing $(A_n)$: $\operatorname{rel}(B,A_n)=0$, so $B\subseteq A_n$ for all $n$ by (C2). If $X\subseteq A_n$ for all $n$, then
\[
 \operatorname{rel}(X,B)\le\operatorname{rel}(X,A_n)+\operatorname{rel}(A_n,B)=\operatorname{rel}(A_n,B)\to0,
\]
so $X\subseteq B$ by (C2). Increasing $(A_n)$: $\operatorname{rel}(A_n,B)=0$, so $A_n\subseteq B$ for all $n$. If $A_n\subseteq X$ for all $n$, then
\[
 \operatorname{rel}(B,X)\le\operatorname{rel}(B,A_n)+\operatorname{rel}(A_n,X)=\operatorname{rel}(B,A_n)\to0,
\]
so $B\subseteq X$ by (C2).

(2) Let $C_{k,m}=A_k\cap\dots\cap A_m$. By Lemma~\ref{md:lem:rules}(2), (1), and the triangle inequality,
\[
 \operatorname{rel}(A_k,C_{k,m+1})=\operatorname{rel}(A_k,C_{k,m})+\operatorname{rel}(C_{k,m},A_{m+1})\le\operatorname{rel}(A_k,C_{k,m})+\operatorname{rel}(A_m,A_{m+1}),
\]
so $\operatorname{rel}(A_k,C_{k,m})\le\varepsilon_k$. By (C6) and (1), $C_k=\bigwedge_mC_{k,m}$ exists, $\operatorname{rel}(A_k,C_k)\le\varepsilon_k$, and $C_k\subseteq C_{k+1}$. As $\operatorname{rel}(C_k,C_0)\le\operatorname{rel}(A_k,A_0)+\operatorname{rel}(A_0,C_0)\le2\varepsilon_0$, (C6) and (1) give $A=\bigvee_kC_k$ with $\operatorname{rel}(A,C_j)\to0$.

Then $\operatorname{rel}(A_k,A)\le\operatorname{rel}(A_k,C_k)\le\varepsilon_k$ and, for $j\ge k$,
\[
 \operatorname{rel}(A,A_k)\le\operatorname{rel}(A,C_j)+\operatorname{rel}(A_j,A_k)\le\operatorname{rel}(A,C_j)+\varepsilon_k.
\]
\end{proof}

\begin{lemma}\label{md:lem:ultraZ}
Let $(W_i,\mathcal D_i,\operatorname{rel}_i)_{i\in I}$ be precategories over $\Z$, $\mathcal U$ an ultrafilter on $I$ and $s_0\supseteq s_1\supseteq\cdots$ sets in $\mathcal U$ with $\bigcap_ns_n=\varnothing$. There are $(W_{\mathcal N},\mathcal D_{\mathcal N},\operatorname{rel}_{\mathcal N})$ satisfying (C1)--(C6) over $\Z$ and surjective maps $\psi:\prod_i\mathcal D_i(\iota)\to\mathcal D_{\mathcal N}(\iota)$ commuting with $0$, $+$, $\cap$, images and preimages, with
\[
 \operatorname{rel}_{\mathcal N}(\psi A,\psi B)=\lim_{\mathcal U}\operatorname{rel}_i(A_i,B_i)\in[0,\infty].
\]
\end{lemma}

\begin{proof}
\emph{Product.} For $A=(A_i)\in\prod_i\mathcal D_i(\iota)$ let $\prod A=\{(a_i):a_i\in A_i\}\subseteq(\prod_iW_i)^\iota$, let $\mathcal D_P(\iota)$ be the set of these and $\operatorname{rel}_P(\prod A,\prod B)=\lim_{\mathcal U}\operatorname{rel}_i(A_i,B_i)$, the limit in the compact space $[0,\infty]$; $A_i$ is the $i$-th projection of $\prod A$.

Since $0$, $+$, $\cap$, images and preimages are computed coordinatewise and $\lim_{\mathcal U}$ is additive and monotone on $[0,\infty]$, $(\prod_iW_i,\mathcal D_P,\operatorname{rel}_P)$ is a precategory.

\emph{Completeness.} Let $X_k=\prod A_k$ with $\operatorname d_P(X_j,X_k)\le2^{-j}$ for $j\le k$. Let $G_n$ be the set of $i\in s_n$ with $\operatorname d_i(A_{j,i},A_{k,i})<2^{1-j}$ for all $j\le k\le n$; then $G_n\in\mathcal U$, $G_{n+1}\subseteq G_n$ and $\bigcap_nG_n=\varnothing$. For $i\in G_0$ let $m(i)=\max\{n:i\in G_n\}$, else $m(i)=0$, and $Y=\prod(A_{m(i),i})_i$.

For $i\in G_j$, $m(i)\ge j$ and $i\in G_{m(i)}$, so $\operatorname d_i(A_{j,i},A_{m(i),i})<2^{1-j}$; as $G_j\in\mathcal U$, $\operatorname d_P(X_j,Y)\le2^{1-j}$, so $X_j\to Y$. If $(X_k)$ is a sequence in $\mathcal D_P(\iota)$ with $\sum_k\operatorname d_P(X_k,X_{k+1})<\infty$, it is Cauchy, so it has a subsequence $(X_{k_j})_j$ with $\operatorname d_P(X_{k_j},X_{k_{j'}})\le2^{-j}$ for $j\le j'$; by the above this subsequence converges, and a Cauchy sequence with a convergent subsequence converges. Hence every such sequence converges.

\emph{Separation.} Let $A\preccurlyeq B$ iff $\operatorname{rel}_P(A,B)=0$. By (C2$'$) and Lemma~\ref{md:lem:rules}(2), (3), $\preccurlyeq$ satisfies the hypotheses of Lemma~\ref{md:lem:strict} with $K=\Z$. Let $W_{\mathcal N}=W'$, $\mathcal D_{\mathcal N}=\mathcal D'$ and $\phi$ be as there, $\psi(A)=\phi(\prod A)$, and $\operatorname{rel}_{\mathcal N}(\phi X,\phi Y)=\operatorname{rel}_P(X,Y)$, which is well defined by the triangle inequality. (C1) holds, (C2) is $\phi X\subseteq\phi Y\iff X\preccurlyeq Y$, and (C3)--(C5) follow from those of $\mathcal D_P$ since $\phi$ is surjective and commutes with the operations (for (C4), $\phi C\subseteq\phi B\subseteq\phi A$ gives $\phi B=\phi(A\cap B)$, $\phi C=\phi(A\cap B\cap C)$).

Sequences with $\sum_k\operatorname d(\phi X_k,\phi X_{k+1})<\infty$ converge, by the completeness of $\mathcal D_P$. (C6): let $(A_n)$ increase in $\mathcal D_{\mathcal N}(\iota)$ with $c=\sup_n\operatorname{rel}_{\mathcal N}(A_n,A_0)<\infty$. By (C4), $\operatorname{rel}_{\mathcal N}(A_m,A_n)=\operatorname{rel}_{\mathcal N}(A_m,A_0)-\operatorname{rel}_{\mathcal N}(A_n,A_0)$ for $n\le m$, so $(A_n)$ is Cauchy, and it converges to some $B$.

For $n\le m$, $\operatorname{rel}_{\mathcal N}(A_n,B)\le\operatorname{rel}_{\mathcal N}(A_m,B)\to0$, so $\operatorname{rel}_{\mathcal N}(A_n,B)=0$, and $\operatorname{rel}_{\mathcal N}(B,A_n)\to0$. Let $(A_n)$ decrease in $\mathcal D_{\mathcal N}(\iota)$ with $c'=\sup_n\operatorname{rel}_{\mathcal N}(A_0,A_n)<\infty$. For $n\le m$, $A_m\subseteq A_n\subseteq A_0$, so (C4) and (C2) give
\[
 \operatorname{rel}_{\mathcal N}(A_n,A_m)=\operatorname{rel}_{\mathcal N}(A_0,A_m)-\operatorname{rel}_{\mathcal N}(A_0,A_n),\qquad\operatorname{rel}_{\mathcal N}(A_m,A_n)=0 ;
\]
as $\operatorname{rel}_{\mathcal N}(A_0,A_n)$ is nondecreasing and bounded by $c'$, $(A_n)$ is Cauchy and converges to some $B$. For $n\le m$, Lemma~\ref{md:lem:rules}(2) gives $\operatorname{rel}_{\mathcal N}(B,A_n)\le\operatorname{rel}_{\mathcal N}(B,A_m)+\operatorname{rel}_{\mathcal N}(A_m,A_n)=\operatorname{rel}_{\mathcal N}(B,A_m)\to0$ $(m\to\infty)$, so
\[
 \operatorname{rel}_{\mathcal N}(B,A_n)=0,\qquad \operatorname{rel}_{\mathcal N}(A_n,B)\le\operatorname d(A_n,B)\to0.
\]
\end{proof}

\paragraph{Finite realizations.}
\begin{lemma}[Modules of generic solutions]\label{md:lem:malc}
Let $\mathcal L$ be a finite preordered set and $N(a,t)\in\R$ be given for $a\in\mathcal L^\nu$, $t\in\Z^{\rho\times\nu}$ ($\nu,\rho$ finite), such that for $a\in\mathcal L^\nu$, $a'\in\mathcal L^{\nu'}$, $t\in\Z^{\rho\times\nu}$, $t'\in\Z^{\rho'\times\nu'}$, $u\in\Z^{\rho\times\nu'}$, $p\in\Z^{\rho'\times\rho}$, $q\in\Z^{\nu\times\nu'}$:
\begin{enumerate}
\item[(N1)] $N(a,t)=0$ if $\nu=\varnothing$;
\item[(N2)] $N(a\sqcup a',\operatorname{diag}(t,t'))=N(a,t)+N(a',t')$;
\item[(N3)] $N(a,t)+N(a',t')\le N\bigl(a\sqcup a',\left[\begin{smallmatrix}t&u\\0&t'\end{smallmatrix}\right]\bigr)$;
\item[(N4)] $N(a',tq)\le N(a,t)$ if $q_{jj'}\ne0\Rightarrow a'_{j'}\le a_j$;
\item[(N5)] $N(a,pt)\le N(a,t)$.
\end{enumerate}
There are a precategory $(W,\mathcal D,\operatorname{rel})$ over $\Z$ and a monotone map $U:\mathcal L\to\mathcal D(\{1\})$ with
\[
 \operatorname{rel}\Bigl(\sum_jt_{\cdot j}U(a_j),0\Bigr)=N(a,t)\qquad\text{for all }a,\ t.
\]
\end{lemma}

\begin{proof}
By (N4) with $q\in\Z^{\nu\times\varnothing}$, resp.\ with $t\in\Z^{\rho\times\varnothing}$ and $q=0\in\Z^{\varnothing\times\nu}$, and (N1), $N\ge0$ and $N(a,0_{\rho\times\nu})=0$. By (N4), (N5) applied in both directions, $N(a\circ\pi',\pi t\pi')=N(a,t)$ for permutation matrices $\pi,\pi'$ (with $\pi'$ also acting on the indices) and $N(a,pt)=N(a,t)$ for $p$ invertible over $\Z$; by (N5) with the inclusion and the projection, $N\bigl(a,\left[\begin{smallmatrix}t\\0\end{smallmatrix}\right]\bigr)=N(a,t)$.

\emph{The module.} A \emph{component} is $c=(n,a^c,K_c)$ with $n\in\N$, $a^c\in\mathcal L^{[n]}$ and a subgroup $K_c\subseteq\Z^{[n]}$. Let $E_c=\Z^{[n]}/K_c$ with generators $\bar e_1,\dots,\bar e_n$, $E_c(m)=\sum_{j:a^c_j\le m}\Z\bar e_j$ for $m\in\mathcal L$, and
\[
 W=\prod_cE_c,\qquad U(m)=\prod_cE_c(m)\subseteq W .
\]
$U$ is monotone and $W=\sum_{m\in\mathcal L}U(m)$. For $a\in\mathcal L^\nu$, $k\in\Z^{\mu\times\nu}$ and $p\in\Z^{\iota\times\nu}$ let
\[
 \operatorname{Sol}(a,k)=\Bigl\{y\in\prod_{j\in\nu}U(a_j)\subseteq W^\nu:ky=0\Bigr\},\qquad\langle a,k,p\rangle=p\operatorname{Sol}(a,k)\subseteq W^\iota,
\]
\[
 \ell(a,k,p)=N\bigl(a,\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]\bigr)-N(a,k).
\]

\emph{Generic solutions.} Let $\langle a,k,p\rangle\subseteq\langle a',k',p'\rangle$, $a\in\mathcal L^\nu$, $a'\in\mathcal L^{\nu'}$. Identify $\nu=[n]$, let $c_0=(n,a,k^{\top}\Z^\mu)$ and $y^0\in W^\nu$ with $c_0$-components $\bar e_j$ and other components $0$; then $y^0\in\operatorname{Sol}(a,k)$, so $py^0=p'z$ with $z\in\operatorname{Sol}(a',k')$.

In the component $c_0$, $z_{j'}=\sum_j\theta_{j'j}\bar e_j$ with $\theta\in\Z^{\nu'\times\nu}$, $\theta_{j'j}\ne0\Rightarrow a_j\le a'_{j'}$, and $k'z=0$, $py^0=p'z$ say that the columns of $(k'\theta)^{\top}$ and of $(p'\theta-p)^{\top}$ lie in $k^{\top}\Z^\mu$:
\begin{equation}\label{md:eq:generic}
 k'\theta=lk,\qquad p'\theta=p+l'k\qquad(l\in\Z^{\mu'\times\mu},\ l'\in\Z^{\iota\times\mu}).
\end{equation}

\emph{Monotonicity.} Under \eqref{md:eq:generic}, $\ell(a,k,p)\le\ell(a',k',p')$. Indeed, let $M=\left[\begin{smallmatrix}k&0\\p&p'\\0&k'\end{smallmatrix}\right]$ with columns $\nu\sqcup\nu'$ positioned by $a\sqcup a'$. By (N3), $N(a,\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right])+N(a',k')\le N(a\sqcup a',M)$. The matrices $Q^{\pm1}=\left[\begin{smallmatrix}1&0\\\mp\theta&1\end{smallmatrix}\right]$ satisfy the condition of (N4), so $N(a\sqcup a',MQ)=N(a\sqcup a',M)$, and with the invertible $P=\left[\begin{smallmatrix}1&0&0\\l'&1&0\\l&0&1\end{smallmatrix}\right]$,
\[
 PMQ=P\left[\begin{smallmatrix}k&0\\-l'k&p'\\-lk&k'\end{smallmatrix}\right]=\left[\begin{smallmatrix}k&0\\0&p'\\0&k'\end{smallmatrix}\right],\qquad N(a\sqcup a',PMQ)=N(a,k)+N\bigl(a',\left[\begin{smallmatrix}k'\\p'\end{smallmatrix}\right]\bigr)
\]
by (N2) and the invariance under permutation matrices. Hence $N(a,\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right])-N(a,k)\le N(a',\left[\begin{smallmatrix}k'\\p'\end{smallmatrix}\right])-N(a',k')$. Consequently $\ell(A)=\ell(a,k,p)$ is well defined for $A=\langle a,k,p\rangle$, and $A\subseteq A'\Rightarrow\ell(A)\le\ell(A')$.

\emph{The family.} Let $\mathcal D(\iota)=\{\langle a,k,p\rangle\}$. For $A=\langle a,k,p\rangle\subseteq W^\iota$, $B=\langle a',k',p'\rangle\subseteq W^\kappa$, $A'=\langle a'',k'',p''\rangle\subseteq W^\iota$ and $t\in\Z^{\kappa\times\iota}$,
\[
 \begin{gathered}
 A+A'=\bigl\langle a\sqcup a'',\operatorname{diag}(k,k''),[p\ p'']\bigr\rangle,\qquad tA=\langle a,k,tp\rangle,\\ A\oplus B=\langle a\sqcup a',\operatorname{diag}(k,k'),\operatorname{diag}(p,p')\rangle,\\
 A\cap t^{-1}B=\Bigl\langle a\sqcup a',\left[\begin{smallmatrix}k&0\\0&k'\\tp&-p'\end{smallmatrix}\right],[p\ 0]\Bigr\rangle,
 \end{gathered}
\]
$0=\langle\varnothing,\varnothing,\varnothing\rangle$ and $W^\iota=\langle a_\ast,\varnothing,\pi\rangle$ with $a_\ast(i,m)=m$ on $\iota\times\mathcal L$ and $\pi_{i,(i',m)}=[i=i']$. So (C1) holds. By (N2), $\ell(A\oplus B)=\ell(A)+\ell(B)$, and $\ell(0)=0$.

\emph{Rank--nullity.} For $A=\langle a,k,p\rangle$, $tA=\langle a,k,tp\rangle$ and $A\cap t^{-1}0=\langle a,\left[\begin{smallmatrix}k\\tp\end{smallmatrix}\right],p\rangle$, so $\ell(tA)+\ell(A\cap t^{-1}0)=N(a,\left[\begin{smallmatrix}k\\tp\\p\end{smallmatrix}\right])-N(a,k)=\ell(A)$, since $\left[\begin{smallmatrix}k\\tp\\p\end{smallmatrix}\right]=\left[\begin{smallmatrix}1&0&0\\0&1&t\\0&0&1\end{smallmatrix}\right]\left[\begin{smallmatrix}k\\0\\p\end{smallmatrix}\right]$.

\emph{The relative length.} Put $\operatorname{rel}(A,B)=\ell(A)-\ell(A\cap B)\ge0$. (C2$'$) and (C3) are clear, and (C4) is additivity of differences. For (C5), let $A\in\mathcal D(\iota)$, $B\in\mathcal D(\kappa)$, $X=A\oplus B$ and $s=[t\ 1]$. Then $sX=tA+B$, the projection to $W^\iota$ maps $X\cap s^{-1}0$ onto $A\cap t^{-1}B$ with kernel $0$, and by rank--nullity twice,
\[
 \ell(A)+\ell(B)=\ell(X)=\ell(tA+B)+\ell(A\cap t^{-1}B),
\]
that is,
\[
 \operatorname{rel}(tA+B,B)=\ell(tA+B)-\ell(B)=\ell(A)-\ell(A\cap t^{-1}B)=\operatorname{rel}(A,t^{-1}B).
\]
Finally $\sum_jt_{\cdot j}U(a_j)=\langle a,\varnothing,t\rangle$ and
\[
 \operatorname{rel}(\langle a,\varnothing,t\rangle,0)=N(a,t)-N(a,0_{\varnothing\times\nu})=N(a,t).
\]
\end{proof}

\begin{proposition}\label{md:prop:finreal}
Let $(T,\mathfrak o,+,r)$ be a rank system, $\mathcal L\subseteq T$ finite and $n\in\R$. There are a precategory $(W,\mathcal D,\operatorname{rel})$ over $\Z$ and monotone $U:T\to\mathcal D(\{1\})$ with
\[
 \operatorname{rel}\Bigl(\sum_{k\in\kappa}v_{\cdot k}U(l_k),U(\mathfrak o-\varphi)^\rho\Bigr)=r_\varphi(v,l)
\]
for all $\varphi\le n$ with $\mathfrak o-\varphi\in\mathcal L$, $v\in\Z^{\rho\times\kappa}$ and $l\in\mathcal L^\kappa$.
\end{proposition}

\begin{proof}
$N(a,t)=r_n(t,a)$ satisfies (N1)--(N5) by (R1), (R4), (R7), (R5), (R6). Let $W$, $U$ on $\mathcal L$ be as in Lemma~\ref{md:lem:malc}, and $U(l)=\sum_{m\in\mathcal L,\,m\le l}U(m)$ for $l\in T$; this is monotone and agrees with $U$ on $\mathcal L$. Let
\[
 X=\sum_kv_{\cdot k}U(l_k),\qquad b=\mathfrak o-\varphi,\qquad Y=U(b)^\rho=\sum_je_jU(b).
\]
By Lemma~\ref{md:lem:rules}(1) and (C4) (all values finite), by (R2) twice and (R1),
\[
 \operatorname{rel}(X,Y)=\operatorname{rel}(X+Y,0)-\operatorname{rel}(Y,0)=r_n\bigl([v\,|\,1_\rho],l\sqcup b^\rho\bigr)-r_n\bigl([0_{\rho\times\varnothing}\,|\,1_\rho],b^\rho\bigr)=r_\varphi(v,l).\qedhere
\]
\end{proof}

\begin{proposition}\label{md:prop:Nreal}
Let $(T,\mathfrak o,+,r)$ be a rank system. There are $\mathcal N=(W,\mathcal D,\operatorname{rel})$ satisfying (C1)--(C6) over $\Z$ and monotone $U:T\to\mathcal D(\{1\})$ with, for all $\varphi\in\R$, $v\in\Z^{\rho\times\kappa}$, $l\in T^\kappa$,
\begin{equation}\label{md:eq:V}
 \operatorname{rel}\Bigl(\sum_{k\in\kappa}v_{\cdot k}U(l_k),B_\varphi^\rho\Bigr)=r_\varphi(v,l),\qquad B_\varphi=U(\mathfrak o-\varphi).
\end{equation}
\end{proposition}

\begin{proof}
Let $I$ be the set of pairs $(\mathcal L,n)$ with $\mathcal L\subseteq T$ finite and $n\in\N$. The sets $\{(\mathcal L,n):\mathcal L\supseteq\mathcal L_0,\ n\ge n_0\}$ have the finite intersection property; let $\mathcal U$ be an ultrafilter containing them, and $s_n=\{(\mathcal L,m):m\ge n\}$. For $i=(\mathcal L,n)\in I$ let $\mathcal M_i$, $U_i$ be as in Proposition~\ref{md:prop:finreal}, and let $\mathcal N$, $\psi$ be as in Lemma~\ref{md:lem:ultraZ}.

Put $U(l)=\psi\bigl((U_i(l))_i\bigr)$; it is monotone since $\psi$ commutes with $+$. Since $\psi$ commutes with images, sums, preimages and intersections, and $X^\rho=\bigcap_j\operatorname{pr}_j^{-1}X$,
\[
 \operatorname{rel}\Bigl(\sum_kv_{\cdot k}U(l_k),B_\varphi^\rho\Bigr)=\lim_{\mathcal U}\operatorname{rel}_i\Bigl(\sum_kv_{\cdot k}U_i(l_k),U_i(\mathfrak o-\varphi)^\rho\Bigr)=r_\varphi(v,l),
\]
as the $i$-th term equals $r_\varphi(v,l)$ for $i$ in the set $\{(\mathcal L,n):\mathcal L\supseteq\{l_k\}\cup\{\mathfrak o-\varphi\},\ n\ge\varphi\}\in\mathcal U$.
\end{proof}

\paragraph{Lattices and shifts.}
Fix a rank system $(T,\mathfrak o,+,r)$ and $\mathcal N=(W,\mathcal D,\operatorname{rel})$, $U$, $B_\varphi$ as in Proposition~\ref{md:prop:Nreal}. As $\mathfrak o-\varphi'\le\mathfrak o-\varphi$ for $\varphi\le\varphi'$, $B_{\varphi'}\subseteq B_\varphi$. For $a=(l,\psi)\in T\times\R$ put
\[
 g(a)=U(l)+B_\psi\in\mathcal D(\{1\}),\qquad s_\varphi(l,\psi)=(l-\varphi,\psi+\varphi);
\]
thus $B_\psi=g(\mathfrak o-\psi,\psi)$. \emph{Expressions} are formed by the rules: $[a]$ is an expression in $\{1\}$ for $a\in T\times\R$; if $E,E'$ are expressions in $\iota,\kappa$, then so are $E\oplus E'$ in $\iota\sqcup\kappa$, $t'E$ in $\kappa'$ for $t'\in\Z^{\kappa'\times\iota}$ with a right inverse over $\Z$, and $E\cap t^{-1}E'$ in $\iota$ for $t\in\Z^{\kappa\times\iota}$.

For $\gamma:T\times\R\to\mathcal D(\{1\})$ the value $E(\gamma)\in\mathcal D(\iota)$ is defined by $[a](\gamma)=\gamma(a)$ and the operations. Let $\mathcal E_{\mathcal N}(\iota)=\{E(g)\}$.

\begin{lemma}\label{md:lem:nf}
Let $E$ be an expression in $\iota$ with leaves $a_j=(l_j,\psi_j)$, $j\in\nu$. There are $k\in\Z^{\mu\times\nu}$, $p\in\Z^{\iota\times\nu}$ with $\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]$ right invertible over $\Z$ and $E(\gamma)=p\bigl(Y_\gamma\cap k^{-1}0\bigr)$, $Y_\gamma=\bigoplus_j\gamma(a_j)$, for all $\gamma$. If $\psi\ge\max_j\psi_j$, then $B_\psi^\iota\subseteq E(g)$ and
\begin{equation}\label{md:eq:cE}
 \operatorname{rel}\bigl(E(g),B_\psi^\iota\bigr)=c_E(\psi):=R_\psi\bigl(\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]\bigr)-R_\psi(k),\qquad R_\psi(w)=r_\psi\bigl([w\,|\,w],(l_j)_j\sqcup(\mathfrak o-\psi_j)_j\bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Normal form}, by induction: $[a]$ has $\mu=\varnothing$, $p=(1)$. For $E\oplus E'$ take $\operatorname{diag}(k,k')$, $\operatorname{diag}(p,p')$. For $t'E$ take $k$, $t'p$; $\left[\begin{smallmatrix}k\\t'p\end{smallmatrix}\right]=\operatorname{diag}(1,t')\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]$ is right invertible. For $E\cap t^{-1}E'$,
\[
 E(\gamma)\cap t^{-1}E'(\gamma)=[p\ 0]\Bigl((Y_\gamma\oplus Y'_\gamma)\cap K^{-1}0\Bigr),\qquad K=\left[\begin{smallmatrix}k&0\\0&k'\\tp&-p'\end{smallmatrix}\right],
\]
and $\left[\begin{smallmatrix}K\\ [p\ 0]\end{smallmatrix}\right]$ is $P\operatorname{diag}\bigl(\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right],\left[\begin{smallmatrix}k'\\-p'\end{smallmatrix}\right]\bigr)$ with $P$ invertible over $\Z$ (a permutation matrix times a unipotent matrix with off-diagonal block $t$), hence right invertible.

\emph{Balls.} $B_\psi\subseteq B_{\psi_j}\subseteq g(a_j)$, and $\oplus$, images by right invertible matrices $t'$ ($t'B^\iota=B^{\kappa'}$) and $E\cap t^{-1}E'$ ($B^\iota\subseteq t^{-1}B^\kappa$) preserve the containment of $B_\psi^{(\cdot)}$.

\emph{Formula.} Write $B=B_\psi$, $Y=Y_g$, $\bar k=\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]$, $Z=\bar kY$ and $\operatorname{pr}:W^{\mu\sqcup\iota}\to W^\mu$. As $\bar k$ and $k$ are right invertible (a right inverse of $\bar k$, restricted to the columns $\mu$, is a right inverse of $k$), $\bar kB^\nu=B^{\mu\sqcup\iota}$ and $kB^\nu=B^\mu$; with $B^\nu\subseteq Y$,
\[
 Y\cap k^{-1}B^\mu=Y\cap k^{-1}0+B^\nu,\qquad Z\cap\operatorname{pr}^{-1}B^\mu=\bar k(Y\cap k^{-1}0)+B^{\mu\sqcup\iota}=B^\mu\oplus\bigl(E(g)+B^\iota\bigr).
\]
By (C4), (C3), (C5) and Lemma~\ref{md:lem:rules}(1),
\[
 \operatorname{rel}(Z,B^{\mu\sqcup\iota})=\operatorname{rel}(\operatorname{pr}Z+B^\mu,B^\mu)+\operatorname{rel}\bigl(B^\mu\oplus(E(g)+B^\iota),B^{\mu\sqcup\iota}\bigr)=\operatorname{rel}(kY,B^\mu)+\operatorname{rel}(E(g),B^\iota),
\]
the last step by (C5) for the inclusion $W^\iota\to W^{\mu\sqcup\iota}$. Finally $wY=\sum_jw_{\cdot j}U(l_j)+\sum_jw_{\cdot j}U(\mathfrak o-\psi_j)$, so $\operatorname{rel}(wY,B^{(\cdot)})=R_\psi(w)$ by \eqref{md:eq:V}; all terms are finite.
\end{proof}

\begin{lemma}\label{md:lem:isom}
For expressions $E,E'$ in $\iota$ and $\varphi\in\R$,
\[
 \operatorname{rel}\bigl(E(g\circ s_\varphi),E'(g\circ s_\varphi)\bigr)=\operatorname{rel}\bigl(E(g),E'(g)\bigr)<\infty .
\]
\end{lemma}

\begin{proof}
Let $\psi$ exceed the second coordinates of all leaves of $E$, $E'$. By Lemma~\ref{md:lem:nf}, (C3) and (C4) for $B_\psi^\iota\subseteq E(g)\cap E'(g)\subseteq E(g)$,
\[
 \operatorname{rel}\bigl(E(g),E'(g)\bigr)=c_E(\psi)-c_{E\cap E'}(\psi),\qquad E\cap E'=E\cap1^{-1}E' .
\]
The leaves of $E$ evaluated at $g\circ s_\varphi$ are $(l_j-\varphi,\psi_j+\varphi)$, with the same normal form, and $\mathfrak o-(\psi_j+\varphi)=(\mathfrak o-\psi_j)-\varphi$. By (R3) with $\vartheta=-\varphi$, the corresponding numbers at level $\psi+\varphi$ equal $c_E(\psi)$ and $c_{E\cap E'}(\psi)$.
\end{proof}

Let $\mathcal L_\Lambda(\iota)$ be the set of $X\in\mathcal D(\iota)$ such that for every $\varepsilon>0$ there is $E(g)\in\mathcal E_{\mathcal N}(\iota)$ with $\operatorname d(X,E(g))<\varepsilon$.

\begin{proposition}\label{md:prop:Lam}
Let $A,A'\in\mathcal L_\Lambda(\iota)$, $C\in\mathcal L_\Lambda(\kappa)$, $t\in\Z^{\kappa\times\iota}$, and $t'\in\Z^{\kappa\times\iota}$, $s'\in\Z^{\iota\times\kappa}$ with $t's'=1_\kappa$.
\begin{enumerate}
\item $B_\psi^\iota$, $g(l,\psi)$, $A+A'$, $A\cap A'$, $tA+C$, $A\cap t^{-1}C$, $A\oplus C$, $t'A$, $s'^{-1}A$ lie in $\mathcal L_\Lambda$; $\mathcal L_\Lambda(\iota)$ is $\operatorname d$-closed in $\mathcal D(\iota)$; $\operatorname{rel}(A,A')<\infty$.
\item There are bijections $\sigma_\varphi$ of $\mathcal L_\Lambda(\iota)$ $(\varphi\in\R)$ with $\sigma_0=\mathrm{id}$, $\sigma_\varphi\sigma_\psi=\sigma_{\varphi+\psi}$, $\operatorname{rel}(\sigma_\varphi A,\sigma_\varphi A')=\operatorname{rel}(A,A')$, commuting with the operations in (1), and $\sigma_\varphi E(g)=E(g\circ s_\varphi)$; in particular $\sigma_\varphi g(l,\psi)=g(l-\varphi,\psi+\varphi)$ and $\sigma_\varphi B_\psi^\iota=B_{\psi+\varphi}^\iota$.
\item $\sigma_\varphi A\subseteq A$ for $\varphi\ge0$.
\item $\operatorname{rel}(A,B_{-\varphi}^\iota)+\operatorname{rel}(B_\varphi^\iota,A)\to0$ as $\varphi\to+\infty$.
\item For $v\in\Z^{\rho\times\kappa}$, $l\in T^\kappa$, $\varphi\in\R$: $X_\varphi=\sum_kv_{\cdot k}U(l_k)+B_\varphi^\rho\in\mathcal L_\Lambda(\rho)$ and $\operatorname{rel}(X_\varphi,B_0^\rho)-\operatorname{rel}(B_0^\rho,X_\varphi)=r_\varphi(v,l)-|\rho|\varphi$.
\item $\operatorname{rel}(B_0^\iota,B_\varphi^\iota)=|\iota|\varphi$ for $\varphi\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For values of expressions: $E+E'=(1\ 1)(E\oplus E')$, $tE+F=[t\ 1](E\oplus F)$, $E\cap E'=E\cap1^{-1}E'$, $s'^{-1}E=t'E\cap s'^{-1}E$ (as $y=t's'y$), $B_\psi^\iota=\bigoplus_iB_\psi$. By Lemma~\ref{md:lem:rules} these operations are $1$-Lipschitz, so they preserve $\mathcal L_\Lambda$, which is $\operatorname d$-closed by the triangle inequality.

For $E(g)$ and $\psi\ge0$ as in Lemma~\ref{md:lem:nf}, $\operatorname{rel}(E(g),B_0^\iota)\le c_E(\psi)$ and $\operatorname{rel}(B_0^\iota,E(g))\le\operatorname{rel}(B_0^\iota,B_\psi^\iota)<\infty$ by \eqref{md:eq:V}; the finiteness of $\operatorname{rel}$ on $\mathcal L_\Lambda$ follows by the triangle inequality.

(2) By Lemma~\ref{md:lem:isom} and (C2), $E(g)\mapsto E(g\circ s_\varphi)$ is a well defined isometry of $\mathcal E_{\mathcal N}(\iota)$, with inverse $E(g)\mapsto E(g\circ s_{-\varphi})$; it commutes with the operations of expressions, hence with those in (1), and $s_\varphi s_\psi=s_{\varphi+\psi}$.

For $A\in\mathcal L_\Lambda$ choose $E_k(g)\to A$ with $\sum_k\operatorname d(E_k(g),E_{k+1}(g))<\infty$; the images are again such a sequence, and by Lemma~\ref{md:lem:cauchy}(2) they converge to some $\sigma_\varphi A\in\mathcal L_\Lambda$, unique by (C2); $\sigma_\varphi A$ does not depend on the sequence, since two such sequences $(E_k)$, $(E'_k)$ have $\operatorname d(E_k,E'_k)\to0$, hence, by the isometry, images with the same limit. All assertions pass to limits by Lemma~\ref{md:lem:rules}.

(3) For $\varphi\ge0$, $l-\varphi\le l$ and $B_{\psi+\varphi}\subseteq B_\psi$, so $g(s_\varphi a)\subseteq g(a)$, and $E(g\circ s_\varphi)\subseteq E(g)$ since the operations are monotone. For $A\in\mathcal L_\Lambda$, $\operatorname{rel}(\sigma_\varphi A,A)\le2\operatorname d(A,E(g))+\operatorname{rel}(E(g\circ s_\varphi),E(g))$, which is arbitrarily small.

(4) Let $\tau(X,\varphi)=\operatorname{rel}(X,B_{-\varphi}^\iota)+\operatorname{rel}(B_\varphi^\iota,X)$. For $\varphi\ge|\psi|$, by Lemma~\ref{md:lem:rules}(2) and \eqref{md:eq:V},
\[
 \tau(g(l,\psi),\varphi)\le\operatorname{rel}(U(l),B_{-\varphi})+\operatorname{rel}(B_\psi,B_{-\varphi})+\operatorname{rel}(B_\varphi,B_\psi)=r_{-\varphi}\bigl((1),(l)\bigr)\to0
\]
by (R8). By Lemma~\ref{md:lem:rules}, $\tau(E\oplus E',\varphi)\le\tau(E,\varphi)+\tau(E',\varphi)$, $\tau(t'E,\varphi)\le\tau(E,\varphi)$ as $t'B^\iota=B^\kappa$, and $\tau(E\cap t^{-1}E',\varphi)\le\tau(E,\varphi)+\tau(E',\varphi)$ as $B_\varphi^\iota\subseteq t^{-1}B_\varphi^\kappa$. Finally $\tau(A,\varphi)\le\tau(E(g),\varphi)+2\operatorname d(A,E(g))$.

(5) $X_\varphi=[v\,|\,1_\rho]\bigl(\bigoplus_kg(l_k,\varphi)\oplus B_\varphi^\rho\bigr)\in\mathcal E_{\mathcal N}(\rho)$. Let $\psi=\max(\varphi,0)$; then $B_\psi^\rho\subseteq X_\varphi\cap B_0^\rho$. By (C3), (C4),
\[
 \operatorname{rel}(X_\varphi,B_0^\rho)-\operatorname{rel}(B_0^\rho,X_\varphi)=\operatorname{rel}(X_\varphi,B_\psi^\rho)-\operatorname{rel}(B_0^\rho,B_\psi^\rho),
\]
and by \eqref{md:eq:V}, (R2) and (R1), $\operatorname{rel}(X_\varphi,B_\psi^\rho)=r_\psi([v\,|\,1_\rho],l\sqcup(\mathfrak o-\varphi)^\rho)=r_\varphi(v,l)+|\rho|(\psi-\varphi)$ and
\[
 \operatorname{rel}(B_0^\rho,B_\psi^\rho)=r_\psi([0_{\rho\times\varnothing}\,|\,1_\rho],\mathfrak o^\rho)=|\rho|\psi.
\]
This also gives (6).
\end{proof}

\paragraph{Completion along truncations.}
Keep the notation of Proposition~\ref{md:prop:Lam} and put $P_q=B_q$ $(q\in\N)$. A sequence $A=(A_q)_{q\in\N}$ in $\mathcal D(\iota)$ is \emph{antitone} if $A_{q+1}\subseteq A_q$, and \emph{ball-containing} if moreover $P_q^\iota\subseteq A_q$; $A+P$ denotes $(A_q+P_q^\iota)_q$, and an object of $\mathcal D(\iota)$ is identified with the constant sequence. For antitone $A,A'$ in $\mathcal D(\iota)$ put
\[
 \rho(A,A')=\sup_q\inf_{q'}\operatorname{rel}\bigl(A_{q'},A'_q+P_q^\iota\bigr)\in[0,\infty];
\]
the infimum is a limit as $q'\to\infty$, and the expression is nondecreasing in $q$.

\begin{lemma}\label{md:lem:lim}
There are $(W^\ast,\mathcal D^\ast,\operatorname{rel}^\ast)$ satisfying (C1)--(C6) over $\Z$ and maps $A\mapsto\lim A$ from antitone sequences in $\mathcal D(\iota)$ to $\mathcal D^\ast(\iota)$ such that $\operatorname{rel}^\ast(\lim A,\lim A')=\rho(A,A')$, $\lim0=0$, $\lim(A+A')=\lim A+\lim A'$, $\lim(tA)=t\lim A$, $\lim(A+P)=\lim A$, and $\lim(A\cap t^{-1}C)=\lim A\cap t^{-1}\lim C$ for ball-containing $A$, $C$.
\end{lemma}

\begin{proof}
Let $\widehat W=\prod_{q\in\N}W/P_q$, $\pi:(W^\iota)^{\N}\to\widehat W^\iota$ the coordinatewise quotient map and $[\![A]\!]=\pi\bigl(\prod_qA_q\bigr)$. Then $\pi(y)\in[\![A]\!]$ iff $y_q\in A_q+P_q^\iota$ for all $q$; hence $[\![A]\!]\subseteq[\![A']\!]$ iff $A_q\subseteq A'_q+P_q^\iota$ for all $q$, $[\![A]\!]=[\![A+P]\!]$, $[\![\cdot]\!]$ commutes with $0$, $+$ and images, and with $\cap$ and preimages on ball-containing sequences.

So $\widehat{\mathcal D}(\iota)=\{[\![A]\!]:A\text{ antitone}\}$ satisfies (C1), and every $S\in\widehat{\mathcal D}(\iota)$ is $[\![A^S]\!]$ for a unique ball-containing $A^S$. Put
\[
 \widehat{\operatorname{rel}}(S,S')=\rho(A^S,A^{S'})=\sup_q\inf_{q'\ge q}\operatorname{rel}(A^S_{q'},A^{S'}_q).
\]

This is a precategory. Let $A,A',A''$ be ball-containing. (C2$'$): $A_q\subseteq A'_q$ gives $\operatorname{rel}(A_q,A'_q)=0$. (C3): for $q'\ge q$, $\operatorname{rel}(A_{q'},A_q\cap A'_q)=\operatorname{rel}(A_{q'},A'_q)$ by (C3). (C5): for $q'\ge q$, by Lemma~\ref{md:lem:rules}(1) and (C5),
\[
 \operatorname{rel}(tA_{q'}+C_{q'},C_q)=\operatorname{rel}(tA_{q'}+C_q,C_q)=\operatorname{rel}(A_{q'},t^{-1}C_q).
\]

Triangle inequality: $\inf_{q''}\operatorname{rel}(A_{q''},A''_q)\le\inf_{q''}\operatorname{rel}(A_{q''},A'_{q'})+\operatorname{rel}(A'_{q'},A''_q)$ for every $q'$; with $h(A,A';q)=\inf_{q'}\operatorname{rel}(A_{q'},A'_q)$, the first term is $h(A,A';q')\le\rho(A,A')$, and taking $\inf_{q'\ge q}$ (a limit as $q'\to\infty$) gives $h(A,A'';q)\le\rho(A,A')+h(A',A'';q)$, hence $\rho(A,A'')\le\rho(A,A')+\rho(A',A'')$. (C4): let $A''_q\subseteq A'_q\subseteq A_q$; given $q,n$ and $m=\max(q,n)$, by (C4), (C3) and Lemma~\ref{md:lem:rules}(1),
\[
 \begin{aligned}\operatorname{rel}(A_n,A''_q)&\ge\operatorname{rel}(A_m+A''_q,A''_q)=\operatorname{rel}(A_m+A''_q,A'_q)+\operatorname{rel}\bigl((A_m+A''_q)\cap A'_q,A''_q\bigr)\\&\ge\operatorname{rel}(A_m,A'_q)+\operatorname{rel}(A'_m,A''_q),\end{aligned}
\]
as $A'_m\subseteq(A_m+A''_q)\cap A'_q$. Taking $\inf_n$ and $\sup_q$ of nondecreasing functions of $q$ gives $\rho(A,A'')\ge\rho(A,A')+\rho(A',A'')$; with the triangle inequality, $\rho(A,A'')=\rho(A,A')+\rho(A',A'')$, which is (C4).

Apply Lemma~\ref{md:lem:ultraZ} to the constant family $(\widehat W,\widehat{\mathcal D},\widehat{\operatorname{rel}})_{n\in\N}$, a nonprincipal ultrafilter and $s_n=\{m\ge n\}$, and put $\lim A=\psi\bigl(([\![A]\!])_n\bigr)$. Then $\operatorname{rel}^\ast(\lim A,\lim A')=\rho(A+P,A'+P)$, and for $q'\ge q$, $\operatorname{rel}(A_{q'}+P_{q'}^\iota,A'_q+P_q^\iota)=\operatorname{rel}(A_{q'},A'_q+P_q^\iota)$ by Lemma~\ref{md:lem:rules}(1).
\end{proof}

A \emph{tower} in $\iota$ is a sequence $a=(a_q)_{q\in\N}$ in $\mathcal L_\Lambda(\iota)$ with $a_q=a_{q+1}+P_q^\iota$; it is ball-containing.

\begin{lemma}\label{md:lem:tow}
Let $a,a'$ be towers in $\iota$, $A,A'\in\mathcal L_\Lambda(\iota)$, $C\in\mathcal L_\Lambda(\kappa)$, $t\in\Z^{\kappa\times\iota}$ and $\varphi\in\R$.
\begin{enumerate}
\item $\operatorname{rel}^\ast(\lim a,\lim a')=\sup_q\operatorname{rel}(a_q,a'_q)$, and $q\mapsto\operatorname{rel}(a_q,a'_q)$ is nondecreasing; $\lim a\subseteq\lim a'$ iff $a_q\subseteq a'_q$ for all $q$.
\item If $X$ is antitone with $X_q+P_q^\iota\in\mathcal L_\Lambda(\iota)$ for all $q$, then $c_q=\bigwedge_{q'\ge q}(X_{q'}+P_q^\iota)$ exists, $c$ is a tower and $\lim c=\lim X$.
\item $\operatorname{rel}^\ast(\lim A,\lim A')=\operatorname{rel}(A,A')$, and $(A+P_q^\iota)_q$ is a tower with limit $\lim A$.
\item For antitone $X,X'$ in $\mathcal L_\Lambda(\iota)$, $\rho(\sigma_\varphi X,\sigma_\varphi X')=\rho(X,X')$; for antitone $X$ in $\mathcal D(\iota)$, $\lim(X_q+B_{q+\varphi}^\iota)_q=\lim X$.
\item $\lim A\cap t^{-1}\lim C=\lim(A\cap t^{-1}C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $a'_q\supseteq P_q^\iota$ and $a_{q'}+P_q^\iota=a_q$ for $q'\ge q$, Lemma~\ref{md:lem:rules}(1) gives $\operatorname{rel}(a_{q'},a'_q+P_q^\iota)=\operatorname{rel}(a_q,a'_q)$, and $\operatorname{rel}(a_q,a'_q)=\operatorname{rel}(a_{q+1}+P_q^\iota,a'_{q+1}+P_q^\iota)\le\operatorname{rel}(a_{q+1},a'_{q+1})$ by Lemma~\ref{md:lem:rules}(3). The last assertion follows by (C2).

(2) Let $Y_{q'}=X_{q'}+P_q^\iota$ $(q'\ge q)$; it decreases, $P_q^\iota\subseteq Y_{q'}$, and $\operatorname{rel}(Y_q,Y_{q'})\le\operatorname{rel}(Y_q,P_q^\iota)<\infty$ by Proposition~\ref{md:prop:Lam}(1). By (C6) and Lemma~\ref{md:lem:cauchy}(1), $c_q$ exists and $\operatorname{rel}(Y_{q'},c_q)\to0$, so $c_q\in\mathcal L_\Lambda(\iota)$.

Since $c_{q+1}+P_q^\iota\subseteq X_{q'}+P_q^\iota$ for $q'\ge q$, $c_{q+1}+P_q^\iota\subseteq c_q$; conversely $\operatorname{rel}(c_q,c_{q+1}+P_q^\iota)\le\operatorname{rel}(X_{q'}+P_{q+1}^\iota+P_q^\iota,c_{q+1}+P_q^\iota)\le\operatorname{rel}(X_{q'}+P_{q+1}^\iota,c_{q+1})\to0$. Finally
\[
 \begin{gathered}
 \rho(X,c)\le\sup_q\inf_{q'}\operatorname{rel}(Y_{q'},c_q)=0,\\
 \rho(c,X)\le\sup_q\operatorname{rel}(c_q,X_q+P_q^\iota)=0.
 \end{gathered}
\]

(3) By (1), $\operatorname{rel}^\ast(\lim A,\lim A')=\sup_q\operatorname{rel}(A+P_q^\iota,A'+P_q^\iota)$. By Lemma~\ref{md:lem:rules}, $\operatorname{rel}(A+P_q^\iota,A'+P_q^\iota)\le\operatorname{rel}(A,A')\le\operatorname{rel}(A+P_q^\iota,A'+P_q^\iota)+\operatorname{rel}(P_q^\iota,A')$, and $\operatorname{rel}(P_q^\iota,A')\to0$ by Proposition~\ref{md:prop:Lam}(4).

(4) By Proposition~\ref{md:prop:Lam}(2),
\[
 \operatorname{rel}(\sigma_\varphi X_{q'},\sigma_\varphi X'_q+B_q^\iota)=\operatorname{rel}(X_{q'},X'_q+B_{q-\varphi}^\iota).
\]
The function $h(q,\psi)=\inf_{q'}\operatorname{rel}(X_{q'},X'_q+B_\psi^\iota)$ is nondecreasing in $q$ and $\psi$, so
\[
 \sup_qh(q,q)=\sup_{q,\psi}h(q,\psi)=\sup_qh(q,q-\varphi).
\]
For the second assertion, $X_q\subseteq X_q+B_{q+\varphi}^\iota$, and for $q'\ge\max(q,q-\varphi)$, $X_{q'}+B_{q'+\varphi}^\iota\subseteq X_q+P_q^\iota$.

(5) By Lemma~\ref{md:lem:lim}, $\lim A\cap t^{-1}\lim C=\lim\bigl((A+P_q^\iota)\cap t^{-1}(C+P_q^\kappa)\bigr)_q$, which contains $\lim(A\cap t^{-1}C)$. By Lemma~\ref{md:lem:rules},
\[
 \operatorname{rel}\bigl((A+P_{q'}^\iota)\cap t^{-1}(C+P_{q'}^\kappa),A\cap t^{-1}C\bigr)\le\operatorname{rel}(P_{q'}^\iota,A)+\operatorname{rel}(P_{q'}^\kappa,C)\to0\qquad(q'\to\infty)
\]
by Proposition~\ref{md:prop:Lam}(4), so $\rho$ vanishes in the other direction too.
\end{proof}

\begin{proposition}\label{md:prop:Tstar}
Let $o^\ast=\lim B_0$, $\mathcal C^\ast(\iota)=\{\lim a:a\text{ a tower in }\iota\}$, $\mathcal L^\ast(\iota)=\{\lim A:A\in\mathcal L_\Lambda(\iota)\}$ and $\operatorname{sh}_\varphi(\lim a)=\lim(\sigma_\varphi a_q)_q$. Then $T^\ast=(W^\ast,\mathcal D^\ast,\operatorname{rel}^\ast,o^\ast,\mathcal C^\ast,\mathcal L^\ast,\operatorname{sh})$ is a lattice category.

Moreover $\lim X\in\mathcal C^\ast(\iota)$ and $\operatorname{sh}_\varphi\lim X=\lim\sigma_\varphi X$ for every antitone $X$ in $\mathcal L_\Lambda(\iota)$, and $(\lim B_\psi)^\iota=\lim B_\psi^\iota$.
\end{proposition}

\begin{proof}
By Lemma~\ref{md:lem:tow}(1), $a\mapsto\lim a$ is injective on towers, so $\operatorname{sh}_\varphi$ is well defined. For antitone $X$ in $\mathcal L_\Lambda$, Lemma~\ref{md:lem:tow}(2) gives a tower $c$ with $\lim c=\lim X$, so $\lim X\in\mathcal C^\ast$; then $\rho(c,X)=\rho(X,c)=0$, hence $\rho(\sigma_\varphi c,\sigma_\varphi X)=\rho(\sigma_\varphi X,\sigma_\varphi c)=0$ by Lemma~\ref{md:lem:tow}(4), and $\operatorname{sh}_\varphi\lim X=\lim\sigma_\varphi X$.

By Lemma~\ref{md:lem:lim},
\[
 (\lim B_\psi)^\iota=\bigcap_j\operatorname{pr}_j^{-1}\lim(B_\psi+P)=\lim(B_\psi^\iota+P^\iota)=\lim B_\psi^\iota.
\]
For a tower $a$ and $\psi\le n\in\N$, $a_q+B_\psi^\iota=a_n+B_\psi^\iota$ for $q\ge n$, and $\rho$ vanishes in both directions between sequences that agree from some index on; hence
\begin{equation}\label{md:eq:Strunc}
 \lim a+\operatorname{sh}_\psi o^{\ast\iota}=\lim(a_n+B_\psi^\iota)\in\mathcal L^\ast(\iota),\qquad\operatorname{sh}_\psi o^{\ast\iota}=\lim\sigma_\psi B_0^\iota=\lim B_\psi^\iota .
\end{equation}

(C1)--(C6) hold by Lemma~\ref{md:lem:lim}. Let $S=\lim a$, $S'=\lim a'$ in $\mathcal C^\ast(\iota)$, $S''=\lim b\in\mathcal C^\ast(\kappa)$, $A,A'\in\mathcal L_\Lambda(\iota)$, $t\in\Z^{\kappa\times\iota}$.

(T1) $0=\lim0=\lim P^\iota$ and $o^{\ast\iota}=\lim B_0^\iota$. By Lemma~\ref{md:lem:lim}, $S+S'=\lim(a+a')$, $tS=\lim(ta+P^\kappa)$, $S\cap t^{-1}S''=\lim(a\cap t^{-1}b)$, and these sequences are antitone in $\mathcal L_\Lambda$, so they lie in $\mathcal C^\ast$; $S\oplus S''$ is a sum of images. $\lim A+\lim A'=\lim(A+A')$, $\lim A\cap\lim A'=\lim(A\cap A')$ by Lemma~\ref{md:lem:tow}(5), and $\mathcal L^\ast\subseteq\mathcal C^\ast$ by Lemma~\ref{md:lem:tow}(3).

(T2) As $o^{\ast\iota}=\lim B_0^\iota$ with $B_0^\iota\in\mathcal L_\Lambda(\iota)$, Lemma~\ref{md:lem:tow}(3) for the pairs $(A,B_0^\iota)$ and $(B_0^\iota,A)$ gives
\[
 \begin{gathered}
 \operatorname{rel}^\ast(\lim A,o^{\ast\iota})=\operatorname{rel}(A,B_0^\iota)<\infty,\\
 \operatorname{rel}^\ast(o^{\ast\iota},\lim A)=\operatorname{rel}(B_0^\iota,A)<\infty.
 \end{gathered}
\]

(T3) $\sigma_0=\mathrm{id}$ and
\[
 \operatorname{sh}_\varphi\operatorname{sh}_\psi S=\lim\sigma_\varphi\sigma_\psi a=\operatorname{sh}_{\varphi+\psi}S.
\]
By Lemma~\ref{md:lem:tow}(4), $\operatorname{rel}^\ast(\operatorname{sh}_\varphi S,\operatorname{sh}_\varphi S')=\operatorname{rel}^\ast(S,S')$, so $\operatorname{sh}_\varphi$ preserves inclusion; it preserves $\mathcal L^\ast$ and sums. Images: by Lemma~\ref{md:lem:tow}(4),
\[
 \operatorname{sh}_\varphi(tS)=\lim\bigl(t\sigma_\varphi a_q+B_{q+\varphi}^\kappa\bigr)_q=\lim t\sigma_\varphi a=t\operatorname{sh}_\varphi S .
\]
Intersections: $\operatorname{sh}_\varphi(S\cap S')=\lim(\sigma_\varphi a\cap\sigma_\varphi a')$ and $\operatorname{sh}_\varphi S\cap\operatorname{sh}_\varphi S'=\lim\bigl((\sigma_\varphi a_q+P_q^\iota)\cap(\sigma_\varphi a'_q+P_q^\iota)\bigr)_q$; the first sequence is termwise smaller, and for $q'\ge q+|\varphi|$,
\[
 P_{q'}^\iota\subseteq B_{q+\varphi}^\iota=\sigma_\varphi P_q^\iota\subseteq\sigma_\varphi a_q\cap\sigma_\varphi a'_q,
\]
so the $q'$-th term of the second lies in the $q$-th term of the first; hence $\rho$ vanishes both ways. $\oplus$ is a sum of images. $\operatorname{sh}_\varphi(o^{\ast\iota})=\lim B_\varphi^\iota=(\operatorname{sh}_\varphi o^\ast)^\iota$.

For $\varphi\ge0$, $\sigma_\varphi a_q\subseteq a_q$ by Proposition~\ref{md:prop:Lam}(3), so $\operatorname{sh}_\varphi S\subseteq S$, and $\operatorname{rel}^\ast(o^{\ast\iota},\operatorname{sh}_\varphi o^{\ast\iota})=\operatorname{rel}(B_0^\iota,B_\varphi^\iota)=\varphi|\iota|$ by Lemma~\ref{md:lem:tow}(3) and Proposition~\ref{md:prop:Lam}(6).

(T4) is \eqref{md:eq:Strunc} with $n\ge\max(\varphi,0)$.

(T5) For $n\in\N$, $S'+\operatorname{sh}_no^{\ast\iota}=\lim a'_n$ has the tower $(a'_n+P_q^\iota)_q$, which is $a'_q$ for $q\le n$ and $a'_n$ for $q\ge n$. By Lemma~\ref{md:lem:tow}(1) and $\operatorname{rel}(a_q,a'_n)=\operatorname{rel}(a_q+P_n^\iota,a'_n)=\operatorname{rel}(a_n,a'_n)$ for $q\ge n$, $\operatorname{rel}^\ast(S,S'+\operatorname{sh}_no^{\ast\iota})=\operatorname{rel}(a_n,a'_n)$, whose supremum is $\operatorname{rel}^\ast(S,S')$.

As $\varphi\mapsto\operatorname{rel}^\ast(S,S'+\operatorname{sh}_\varphi o^{\ast\iota})$ is nondecreasing, the supremum over $\varphi\ge0$ is the same.

(T6) Let $A_k\in\mathcal L_\Lambda(\iota)$ and $\operatorname d^\ast(\lim A_k,X)\to0$. By Lemma~\ref{md:lem:tow}(3), $(A_k)$ is Cauchy, so by Lemma~\ref{md:lem:cauchy}(2) and Proposition~\ref{md:prop:Lam}(1) a subsequence converges to some $A\in\mathcal L_\Lambda(\iota)$; then $\operatorname d^\ast(\lim A,X)=0$ and $X=\lim A$.

(T7) Let $S_n=\lim A_n$ with
\[
 S_n=S_{n+1}+\operatorname{sh}_no^{\ast\iota}=\lim(A_{n+1}+P_n^\iota).
\]
By Lemma~\ref{md:lem:tow}(3) and (C2), $A_n=A_{n+1}+P_n^\iota$, so $(A_n)_n$ is a tower, and $S=\lim(A_n)_n\in\mathcal C^\ast(\iota)$ satisfies $S+\operatorname{sh}_no^{\ast\iota}=\lim A_n=S_n$ by \eqref{md:eq:Strunc}.

(T8) Let $C\in\mathcal L_\Lambda(\kappa)$, and $t'\in\Z^{\kappa\times\iota}$, $s'\in\Z^{\iota\times\kappa}$ with $t's'=1_\kappa$. By Lemma~\ref{md:lem:lim} and Lemma~\ref{md:lem:tow}(5), $\lim A\cap t^{-1}\lim C=\lim(A\cap t^{-1}C)$, $t\lim A+\lim C=\lim(tA+C)$, $\lim A\oplus\lim C=\lim(A\oplus C)$, $t'\lim A=\lim t'A$, and, as $\operatorname{rel}(s'^{-1}(A+P_{q'}^\iota),s'^{-1}A)\le\operatorname{rel}(P_{q'}^\iota,A)\to0$, $s'^{-1}\lim A=\lim s'^{-1}(A+P^\iota)=\lim s'^{-1}A$; all lie in $\mathcal L^\ast$ by Proposition~\ref{md:prop:Lam}(1).

The two shift identities follow from Proposition~\ref{md:prop:Lam}(2) and $\operatorname{sh}_\varphi\lim=\lim\sigma_\varphi$. Finally, by Lemma~\ref{md:lem:tow}(3) and \eqref{md:eq:Strunc},
\[
 \operatorname{rel}^\ast(\lim A,\operatorname{sh}_{-\varphi}o^{\ast\iota})+\operatorname{rel}^\ast(\operatorname{sh}_\varphi o^{\ast\iota},\lim A)=\operatorname{rel}(A,B_{-\varphi}^\iota)+\operatorname{rel}(B_\varphi^\iota,A)\to0
\]
by Proposition~\ref{md:prop:Lam}(4).
\end{proof}

\begin{lemma}\label{md:lem:Ustar}
For $l\in T$ let $U^\ast(l)=\lim U(l)\in\mathcal C^\ast(\{1\})$. Then $U^\ast(\mathfrak o)=o^\ast$, $U^\ast(l+\vartheta)=\operatorname{sh}_{-\vartheta}U^\ast(l)$, and for $v\in\Z^{\rho\times\kappa}$, $l\in T^\kappa$, $\varphi\in\R$,
\begin{equation}\label{md:eq:Ustarval}
 \sum_kv_{\cdot k}U^\ast(l_k)+\operatorname{sh}_\varphi o^{\ast\rho}\in\mathcal L^\ast(\rho),\qquad\operatorname{ind}\Bigl(\sum_kv_{\cdot k}U^\ast(l_k)+\operatorname{sh}_\varphi o^{\ast\rho}\Bigr)=r_\varphi(v,l)-|\rho|\varphi .
\end{equation}
For every $A\in\mathcal L^\ast(\iota)$ and $\varepsilon>0$ there is an expression $E$ with $\operatorname d^\ast(A,E(\gamma^\ast))<\varepsilon$, where $\gamma^\ast(l,\psi)=U^\ast(l)+\operatorname{sh}_\psi o^\ast$.
\end{lemma}

\begin{proof}
$U(l)+P=(g(l,q))_q$ lies in $\mathcal L_\Lambda$, so $U^\ast(l)=\lim(U(l)+P)\in\mathcal C^\ast$ by Proposition~\ref{md:prop:Tstar}, and $U(\mathfrak o)=B_0$. By Proposition~\ref{md:prop:Tstar}, Proposition~\ref{md:prop:Lam}(2) and Lemma~\ref{md:lem:tow}(4),
\[
 \operatorname{sh}_{-\vartheta}U^\ast(l)=\lim\bigl(\sigma_{-\vartheta}g(l,q)\bigr)_q=\lim\bigl(U(l+\vartheta)+B_{q-\vartheta}\bigr)_q=U^\ast(l+\vartheta).
\]
By Lemma~\ref{md:lem:lim} and \eqref{md:eq:Strunc}, the object in \eqref{md:eq:Ustarval} is $\lim X_\varphi$ with $X_\varphi$ as in Proposition~\ref{md:prop:Lam}(5), and by Lemma~\ref{md:lem:tow}(3),
\[
 \operatorname{ind}(\lim X_\varphi)=\operatorname{rel}(X_\varphi,B_0^\rho)-\operatorname{rel}(B_0^\rho,X_\varphi)=r_\varphi(v,l)-|\rho|\varphi .
\]
For $A=\lim A'$ choose $E(g)$ with $\operatorname d(A',E(g))<\varepsilon$. By Lemma~\ref{md:lem:lim} and Lemma~\ref{md:lem:tow}(5), $\lim$ commutes on $\mathcal L_\Lambda$ with $\oplus$, images and $E\cap t^{-1}E'$, and $\lim g(l,\psi)=\gamma^\ast(l,\psi)$; so $\lim E(g)=E(\gamma^\ast)$, and $\operatorname d^\ast(A,E(\gamma^\ast))<\varepsilon$ by Lemma~\ref{md:lem:tow}(3).
\end{proof}

\paragraph{Proof of Theorem~\ref{md:thm:realf}.}
Let $(T_f,\mathfrak o,+,r)$ be the rank system of Lemma~\ref{md:lem:rkf}, $T^\ast$ and $U^\ast$ as in Proposition~\ref{md:prop:Tstar} and Lemma~\ref{md:lem:Ustar}, and $U(x)=U^\ast((x,0))\in\mathcal C^\ast(\{1\})$ for $x\in\mathcal P$. Then $U(0)=U^\ast(\mathfrak o)=o^\ast$, which is (Re1), and $U^\ast((x,\beta))=\operatorname{sh}_{-\beta}U(x)$.

(Re2) Let $\mathfrak s=(v,x,\beta)$ be admissible, $l_k=(x_k,\beta_k)$, and $S_n=\Lambda_{\mathfrak s}+\operatorname{sh}_no^{\ast\rho}$ $(n\in\N)$. Then $\Lambda_{\mathfrak s}=\sum_kv_{\cdot k}U^\ast(l_k)\in\mathcal C^\ast(\rho)$, and by \eqref{md:eq:Ustarval}, Lemma~\ref{md:lem:rkf} and Lemma~\ref{md:lem:trunc},
\[
 S_n\in\mathcal L^\ast(\rho),\qquad\operatorname{ind}(S_n)=r_n(v,l)-|\rho|n=f(\mathfrak s^{(n)})\ge f(\mathfrak s),\qquad f(\mathfrak s^{(n)})\to f(\mathfrak s).
\]
$(S_n)$ decreases by (T3). By Lemma~\ref{md:lem:Llim}(2), it has a greatest lower bound $B\in\mathcal L^\ast(\rho)$ with $\operatorname{ind}(B)=\lim_n\operatorname{ind}(S_n)=f(\mathfrak s)$. Since $\Lambda_{\mathfrak s}\subseteq S_n$, $\Lambda_{\mathfrak s}\subseteq B$; since $B\subseteq\Lambda_{\mathfrak s}+\operatorname{sh}_no^{\ast\rho}$ for all $n$, $B\subseteq\Lambda_{\mathfrak s}$ by Lemma~\ref{md:lem:latbasic}(2). Hence $\Lambda_{\mathfrak s}=B\in\mathcal L^\ast(\rho)$ and $\operatorname{ind}(\Lambda_{\mathfrak s})=f(\mathfrak s)$.

(Re3) By (Re2) for $\mathfrak s=\operatorname{diag}((x),(0))$, $U(x)\in\mathcal L^\ast(\{1\})$. For $(l,\psi)=((x,\beta),\psi)$,
\[
 \gamma^\ast(l,\psi)=\operatorname{sh}_{-\beta}U(x)+\operatorname{sh}_\psi U(0)=(1\ 1)\bigl(\operatorname{sh}_{-\beta}U(x)\oplus\operatorname{sh}_\psi U(0)\bigr)\in\mathcal E(\{1\}),
\]
as $(1\ 1)$ has a right inverse over $\Z$. Since $\mathcal E$ is closed under the operations of expressions, $E(\gamma^\ast)\in\mathcal E(\iota)$ for every expression $E$ in $\iota$, and Lemma~\ref{md:lem:Ustar} gives the approximation in (Re3). \qed

\subsection{Gaussian pairs and the pair law of the local functionals}\label{md:sss:pair}
We compute the integrated rank $J$ on pairs from the Gaussian law (Z7)(c) (Lemma~\ref{md:lem:Gpair}), transfer the comparison inequality of nonpositive curvature of \S\ref{bt:sss:cat} to lattice categories (Lemma~\ref{md:lem:bld}), and prove that $\Delta_\ell$ and $J$ agree on pairs for every realization of $\Delta_\ell$ (Proposition~\ref{md:prop:pair}).

Throughout, functional data as in Definition~\ref{md:def:fdata} are fixed, $\lambda=\lambda_\Q$, $Z,Z_1,Z_2$ are independent standard Gaussians, and $\Xi(d,\vartheta)=\mathbb E\max(dZ-\vartheta,0)$. We use Lemma~\ref{md:lem:points}: finitely many points depend on a common finite set; if $x,x'$ depend on disjoint sets $I,I'$, then $x+x'$ depends on $I\cup I'$; and $+$ is commutative and associative.

\begin{lemma}\label{md:lem:Gpair}
Let $x,x'\in\mathcal P$.
\begin{enumerate}
\item There is a unique probability measure $\nu_{x,x'}$ on $\R^2$ with $\nu_{x,x'}([a,\infty)\times[b,\infty))=\lambda(F(x)_a\cap F(x')_b)$ $(a,b\in\R)$. It is the law of a centered Gaussian vector $(G,G')$, and $\lambda(F(x)_a)=\Pr(G\ge a)$.
\end{enumerate}
Put
\[
 \operatorname d(x,x')=(\mathbb E(G-G')^2)^{1/2},\qquad \|x\|=\operatorname d(x,0).
\]
\begin{enumerate}
\setcounter{enumi}{1}
\item $\lambda(F(x)_a)=\Pr(\|x\|Z\ge a)$; $\operatorname d(x',x)=\operatorname d(x,x')$; $\operatorname d(\xi x,\xi x')=\xi\operatorname d(x,x')$ and $\operatorname d(\eta x,\xi x)=|\xi-\eta|\,\|x\|$ for $\xi,\eta>0$.
\item $J(\mathfrak p(x,x';\vartheta))=\vartheta+\Xi(\operatorname d(x,x'),\vartheta)$ for $\vartheta\in\R$, and $\operatorname d(hx,hx')=\operatorname d(x,x')$ for $h\in\mathcal G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (Z7)(c), $(G,G')=(pZ_1,qZ_1+rZ_2)$ satisfies $\Pr(G\ge a,G'\ge b)=\lambda(F(x)_a\cap F(x')_b)$; quadrants generate the Borel sets, which gives uniqueness. Applied to $(x',x')$ with $a=b$, (Z7)(c) gives $\lambda(F(x')_b)=\Pr(G''\ge b,\,G'''\ge b)$ for Gaussians $G'',G'''$, so $\lambda(F(x')_b)\to1$ $(b\to-\infty)$. By Lemma~\ref{c0:lem:lambda}(2) and $\lambda\le\lambda(W_\Q)=1$,
\[
 0\le\lambda(F(x)_a)-\lambda(F(x)_a\cap F(x')_b)=\lambda(F(x)_a+F(x')_b)-\lambda(F(x')_b)\le1-\lambda(F(x')_b)\longrightarrow0,
\]
and $\Pr(G\ge a,G'\ge b)\to\Pr(G\ge a)$.

(2) By (Z1), $\lambda(F(x)_a\cap F(0)_b)=\lambda(F(x)_a)\mathbf 1_{b\le0}$, so $\nu_{x,0}$ is the law of $(G,0)$, $\|x\|^2=\mathbb EG^2$ and $G$ has the law of $\|x\|Z$. Symmetry is clear. By (Z1), $\lambda(F(\xi x)_a\cap F(\xi x')_b)=\lambda(F(x)_{a/\xi}\cap F(x')_{b/\xi})$, so $\nu_{\xi x,\xi x'}$ is the law of $(\xi G,\xi G')$.

As $F(x)$ is decreasing,
\[
 \lambda(F(\eta x)_a\cap F(\xi x)_b)=\lambda(F(x)_{\max(a/\eta,b/\xi)})=\Pr(\eta G\ge a,\xi G\ge b),
\]
so $\nu_{\eta x,\xi x}$ is the law of $(\eta G,\xi G)$ and $\operatorname d(\eta x,\xi x)^2=(\xi-\eta)^2\mathbb EG^2$.

(3) Let $M=\max(G,G'+\vartheta)$. By (Z2), the definition of $S^F$ and Lemma~\ref{c0:lem:lambda}(2),
\[
 \lambda\bigl(F(x)_b+F(x')_{b-\vartheta}\bigr)=\Pr(G\ge b)+\Pr(G'\ge b-\vartheta)-\Pr(G\ge b,\,G'\ge b-\vartheta)=\Pr(M\ge b),
\]
\[
 J(\mathfrak p(x,x';\vartheta))=\int_\R\bigl(\Pr(M\ge b)-\mathbf 1_{b<0}\bigr)db=\mathbb EM=\vartheta+\mathbb E\max(G-G'-\vartheta,0)=\vartheta+\Xi(\operatorname d(x,x'),\vartheta),
\]
as $\mathbb EG'=0$ and $G-G'$ has the law of $\operatorname d(x,x')Z$. By (F4), $J(\mathfrak p(hx,hx';0))=J(h\,\mathfrak p(x,x';0))=J(\mathfrak p(x,x';0))$, and $\Xi(d,0)=d/\sqrt{2\pi}$.
\end{proof}

The filtrations $F(x)$ are points of the filtered space $\mathcal M_\Q$ in the sense of Definition~\ref{rp:def:points} (their laws are Gaussian by Lemma~\ref{md:lem:Gpair}(1)), $\nu_{x,x'}$ is the coupling $\nu_{F(x),F(x')}$ of Lemma~\ref{rp:lem:coupling}, and $\operatorname d(x,x')=\operatorname{dist}(F(x),F(x'))$ is the metric of \S\ref{rp:sss:points}; that subsubsection uses only Definition~\ref{c0:def:filtered}, Lemmas~\ref{c0:lem:lambda} and~\ref{lem:symdist}, \eqref{eq:relrules} and the extension of a measure from rectangles to Borel sets.

The additivity of $\operatorname d^2$ over independent sums (Lemma~\ref{md:inp:pyth}) follows from the product law (Z7)(a) and the sum law (Z7)(b) by the next lemma.

\begin{lemma}[Step-finite approximation and limits of steps]\label{md:lem:approx}
Let $\mathcal M$ be a filtered space with lattice $\mathfrak L$, and write $x_{\ge a}$ for the step of a point $x$ at $a$.
\begin{enumerate}
\item For a point $x$ and $k\ge1$ put $\delta=1/k$, $\psi_k(u)=\min(k,\max(-k,\delta\lfloor u/\delta\rfloor))$, $h_k(a)=-\infty$ $(a\le-k)$, $h_k(a)=\delta\lceil a/\delta\rceil$ $(-k<a\le k)$, $h_k(a)=+\infty$ $(a>k)$, and $x^{(k)}_{\ge a}=x_{\ge h_k(a)}$ (with $x_{\ge-\infty}=W$, $x_{\ge\infty}=0$).

Then $x^{(k)}$ is a step-finite point, $\{\psi_k(u)\ge a\}=\{u\ge h_k(a)\}$, $\nu_{x,x^{(k)}}$ is the image of $\operatorname{law}(x)$ under $u\mapsto(u,\psi_k(u))$, and $\operatorname{dist}(x,x^{(k)})\to0$ $(k\to\infty)$.

The steps of $x^{(k)}$ are steps of $x$ or $W$ or $0$; $x^{(k)}_{\ge a}=W$ for $a\le-k$ and $x^{(k)}_{\ge a}=0$ for $a>k$.
\item If $y_k\to y$ in $\mathcal P(\mathcal M)$ and $\operatorname{law}(y)(\{b\})=0$, then $\mathrm d(y_{k,\ge b},y_{\ge b})\to0$.
\item If $A_k\to A$, $B_k\to B$ in $\mathfrak L$ for $\mathrm d$ and $B_k\le A_k$ for all $k$, then $B\le A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $x^{(k)}$ is a decreasing left continuous family with the finitely many values $W$, $0$, $x_{\ge j\delta}$ $(-k<j\delta\le k)$, so a step-finite filtration. As $\psi_k(u)\ge a\iff u\ge h_k(a)$ for each of the three ranges of $a$,
\[
 \lambda\bigl(x_{\ge b}\cap x^{(k)}_{\ge a}\bigr)=\lambda\bigl(x_{\ge\max(b,h_k(a))}\bigr)=\operatorname{law}(x)\bigl(\{u\ge b,\ \psi_k(u)\ge a\}\bigr),
\]
so by the uniqueness in Lemma~\ref{rp:lem:coupling}, $x^{(k)}$ is a point and $\nu_{x,x^{(k)}}$ is the image of $\operatorname{law}(x)$ under $u\mapsto(u,\psi_k(u))$. By Lemma~\ref{rp:lem:metric}(1), (2), as $|u-\psi_k(u)|\le\delta$ for $|u|\le k$ and $|u-\psi_k(u)|\le2|u|$ otherwise,
\[
 \operatorname{dist}(x,x^{(k)})^2=\int(u-\psi_k(u))^2\,d\operatorname{law}(x)\le\delta^2+4\int_{|u|\ge k}u^2\,d\operatorname{law}(x)\longrightarrow0 .
\]
The remaining assertions are the definition of $x^{(k)}$.

(2) Let $r>0$. By \eqref{eq:relrules} and ($\Phi$3) for $(y_k,y)$ at $b$ and for $(y,y_k)$ at $b+r$,
\[
 \begin{aligned}
 \operatorname{rel}(y_{k,\ge b},y_{\ge b})&\le\operatorname{dist}(y_k,y)^2/r^2+\lambda(y_{\ge b-r})-\lambda(y_{\ge b}),\\
 \operatorname{rel}(y_{\ge b},y_{k,\ge b})&\le\lambda(y_{\ge b})-\lambda(y_{\ge b+r})+\operatorname{dist}(y_k,y)^2/r^2 .
 \end{aligned}
\]
As $\mathrm d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$, $\limsup_k\mathrm d(y_{k,\ge b},y_{\ge b})\le\operatorname{law}(y)([b-r,b+r))\to\operatorname{law}(y)(\{b\})=0$ $(r\to0)$.

(3) By Lemma~\ref{lem:symdist}, $\mathrm d(B,A\wedge B)\le\mathrm d(B,B_k)+\mathrm d(A_k\wedge B_k,A\wedge B)\le2\,\mathrm d(B,B_k)+\mathrm d(A_k,A)\to0$; so $\lambda(B)=\lambda(A\wedge B)$, and $B=A\wedge B\le A$ by strict monotonicity of $\lambda$.
\end{proof}

\begin{lemma}[Independent sums in a filtered space]\label{md:lem:indsum}
Let $\mathcal M$ be a filtered space with lattice $\mathfrak L$, and let $\mathcal A,\mathcal B\subseteq\mathfrak L$ contain $0$ and $W$, be closed under $+$ and $\cap$, and satisfy $\lambda(U\cap V)=\lambda(U)\lambda(V)$ for $U\in\mathcal A$, $V\in\mathcal B$. Let $y,y'$ be points with all steps in $\mathcal A$ and $z,z'$ points with all steps in $\mathcal B$.

Then $\nu_{y\boxplus z,\,y'\boxplus z'}$ is the image of $\nu_{y,y'}\otimes\nu_{z,z'}$ under $((u,u'),(w,w'))\mapsto(u+w,u'+w')$, and, with $m_x=\int u\,d\operatorname{law}(x)$,
\[
 \operatorname{dist}(y\boxplus z,y'\boxplus z')^2=\operatorname{dist}(y,y')^2+\operatorname{dist}(z,z')^2+2(m_y-m_{y'})(m_z-m_{z'}).
\]
\end{lemma}

\begin{proof}
Let $P=\nu_{y,y'}\otimes\nu_{z,z'}$, a probability measure on $\R^2\times\R^2$ with coordinates $(u,u',w,w')$, and $\pi$ the image of $P$ under $(u+w,u'+w')$. We use $\operatorname{rel}(X,Y)=\lambda(X)-\lambda(X\cap Y)=\lambda(X+Y)-\lambda(Y)$ and the strict monotonicity of $\lambda$ (Lemma~\ref{c0:lem:lambda}).

\emph{Step 0: two rules.} For $U,U'\in\mathcal A$ and $V\in\mathcal B$,
\begin{equation}\label{md:eq:inddist}
 (U+U')\cap V=U\cap V+U'\cap V ,
\end{equation}
since the right side is contained in the left and, by modularity and the hypothesis,
\[
 \lambda(U\cap V+U'\cap V)=\bigl(\lambda(U)+\lambda(U')-\lambda(U\cap U')\bigr)\lambda(V)=\lambda(U+U')\lambda(V)=\lambda((U+U')\cap V).
\]
For $X,Y,V\in\mathfrak L$, modularity and $X\cap V+X\cap Y\subseteq X\cap(V+Y)$ give $\lambda(X\cap V)+\lambda(X\cap Y)\le\lambda(X\cap V\cap Y)+\lambda(X\cap(V+Y))$, that is,
\begin{equation}\label{md:eq:relsplit}
 \operatorname{rel}(X\cap V,Y)+\operatorname{rel}(X,Y+V)\le\operatorname{rel}(X,Y).
\end{equation}

\emph{Step 1: a lower bound for step-finite points.} Let $y,y',z,z'$ be step-finite. We use the notation before Lemma~\ref{rp:lem:sum} for the pair $(y,y')$: the steps $W=Y_0\supsetneq\dots\supsetneq Y_n$ of $y$ at $\beta_0<\dots<\beta_n$, the steps $Y'_j$ of $y'$ at $\beta'_j$, the grid $\Gamma$, $F(D)=\sum_{(i,j)\in D}Y_i\cap Y'_j$ and the masses $\mu_p$; and likewise for $(z,z')$: steps $Z_k$ at $\gamma_k$, $Z'_l$ at $\gamma'_l$, the grid $\Gamma'$, $G(D')$ and $\mu'_{p'}$. For upper sets $D,\tilde D\subseteq\Gamma$, by Lemma~\ref{rp:lem:sum}(1), (2),
\[
 \begin{gathered}
 F(D)\in\mathcal A,\qquad F(D\cup\tilde D)=F(D)+F(\tilde D),\qquad F(D\cap\tilde D)=F(D)\cap F(\tilde D),\\
 \lambda(F(D))=\mu(D)=\nu_{y,y'}\bigl(\{(\beta_i,\beta'_j):(i,j)\in D\}\bigr),
 \end{gathered}
\]
and the same holds for $G$, $\mathcal B$, $\mu'$. We claim: if $s$ is a finite set, $A_0,A_j\subseteq\Gamma$ and $B_j,B_+,B_-\subseteq\Gamma'$ $(j\in s)$ are upper sets, and $T\in\mathfrak L$ satisfies $F(A_0)\cap G(B_+)\subseteq T$ and $F(A_j)\cap G(B_j)\subseteq T$ $(j\in s)$, then
\begin{equation}\label{md:eq:indclaim}
 (\mu\otimes\mu')\Bigl(\Bigl(A_0\times\Gamma'\cup\bigcup_{j\in s}A_j\times B_j\Bigr)\cap\bigl(\Gamma\times(B_+\smallsetminus B_-)\bigr)\Bigr)\le\operatorname{rel}\bigl(T\cap G(B_+),G(B_-)\bigr).
\end{equation}
For $s=\varnothing$ the left side is
\begin{multline*}
 \mu(A_0)\bigl(\mu'(B_+)-\mu'(B_+\cap B_-)\bigr)=\lambda\bigl(F(A_0)\cap G(B_+)\bigr)-\lambda\bigl(F(A_0)\cap G(B_+)\cap G(B_-)\bigr)\\
 =\operatorname{rel}\bigl(F(A_0)\cap G(B_+),G(B_-)\bigr),
\end{multline*}
which is at most the right side, as $F(A_0)\cap G(B_+)\subseteq T\cap G(B_+)$. Let $j\in s$ and $s'=s\smallsetminus\{j\}$. A pair $(p,p')$ in the set on the left of \eqref{md:eq:indclaim} lies, if $p'\in B_j$, in the corresponding set for $(s';A_0\cup A_j,B_+\cap B_j,B_-)$, and, if $p'\notin B_j$, in the set for $(s';A_0,B_+,B_-\cup B_j)$. The hypotheses hold in both cases: by \eqref{md:eq:inddist},
\[
 F(A_0\cup A_j)\cap G(B_+\cap B_j)=F(A_0)\cap G(B_+)\cap G(B_j)+F(A_j)\cap G(B_j)\cap G(B_+)\subseteq T .
\]
By induction and \eqref{md:eq:relsplit} with $X=T\cap G(B_+)$, $V=G(B_j)$, $Y=G(B_-)$, the left side of \eqref{md:eq:indclaim} is at most
\[
 \operatorname{rel}\bigl(T\cap G(B_+)\cap G(B_j),G(B_-)\bigr)+\operatorname{rel}\bigl(T\cap G(B_+),G(B_-)+G(B_j)\bigr)\le\operatorname{rel}\bigl(T\cap G(B_+),G(B_-)\bigr).
\]
This proves the claim. With $A_0=\varnothing$, $B_+=\Gamma'$, $B_-=\varnothing$ (so $F(A_0)=0$, $G(B_+)=W$, $G(B_-)=0$):
\begin{equation}\label{md:eq:indlow}
 F(A_j)\cap G(B_j)\subseteq T\ \ (j\in s)\quad\Longrightarrow\quad(\mu\otimes\mu')\Bigl(\bigcup_{j\in s}A_j\times B_j\Bigr)\le\lambda(T).
\end{equation}

\emph{Step 2: the coupling for step-finite points.} Let $\sigma=y+z=y\boxplus z$ and $\sigma'=y'+z'=y'\boxplus z'$ (Proposition~\ref{rp:prop:points}(1)), and $c,c'\in\R$. By the definition of the sum, $Y_i\cap Z_k\subseteq\sigma_{\ge c}$ if $\beta_i+\gamma_k\ge c$, and $Y'_j\cap Z'_l\subseteq\sigma'_{\ge c'}$ if $\beta'_j+\gamma'_l\ge c'$.

With ${\uparrow}p$ the upper set generated by $p$, $F({\uparrow}(i,j))=Y_i\cap Y'_j$ and $G({\uparrow}(k,l))=Z_k\cap Z'_l$; as $Y_0=Y'_0=Z_0=Z'_0=W$, \eqref{md:eq:indlow} for $T=\sigma_{\ge c}\cap\sigma'_{\ge c'}$ and for $T=\sigma_{\ge c}+\sigma'_{\ge c'}$ gives
\[
 \pi\bigl([c,\infty)\times[c',\infty)\bigr)\le\lambda(\sigma_{\ge c}\cap\sigma'_{\ge c'}),\qquad \pi\bigl(\{(a,a'):a\ge c\ \text{or}\ a'\ge c'\}\bigr)\le\lambda(\sigma_{\ge c}+\sigma'_{\ge c'}).
\]
The sum of the right sides is $\lambda(\sigma_{\ge c})+\lambda(\sigma'_{\ge c'})$, and the sum of the left sides is $\pi(\{a\ge c\})+\pi(\{a'\ge c'\})$. By the hypothesis and the uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{y,z}=\operatorname{law}(y)\otimes\operatorname{law}(z)$, so by Lemma~\ref{rp:lem:sum}(3), $\operatorname{law}(\sigma)$ is the image of $\operatorname{law}(y)\otimes\operatorname{law}(z)$ under addition, which is the first marginal of $\pi$; likewise $\operatorname{law}(\sigma')$ is the second marginal.

So the two sums are equal, both inequalities are equalities, and $\nu_{\sigma,\sigma'}=\pi$ by the uniqueness in Lemma~\ref{rp:lem:coupling}.

\emph{Step 3: general points.} For $k\ge1$ let $\psi_k$, $h_k$ and the step-finite point $x^{(k)}$, $x^{(k)}_{\ge a}=x_{\ge h_k(a)}$, be as in Lemma~\ref{md:lem:approx}(1), for $x\in\{y,y',z,z'\}$; then $\{\psi_k(u)\ge a\}=\{u\ge h_k(a)\}$, $\operatorname{dist}(x^{(k)},x)\to0$, $\psi_k(u)\to u$ for every $u\in\R$, and the steps of $x^{(k)}$ are steps of $x$ or $W$ or $0$.

As $\lambda(y^{(k)}_{\ge a}\cap y'^{(k)}_{\ge b})=\nu_{y,y'}(\{\psi_k(u)\ge a,\ \psi_k(u')\ge b\})$, $\nu_{y^{(k)},y'^{(k)}}$ is the image of $\nu_{y,y'}$ under $\psi_k\times\psi_k$, and likewise for $z,z'$. Let $\sigma=y\boxplus z$, $\sigma'=y'\boxplus z'$, $\sigma_k=y^{(k)}\boxplus z^{(k)}$, $\sigma'_k=y'^{(k)}\boxplus z'^{(k)}$; by ($\Phi$2), $\sigma_k\to\sigma$ and $\sigma'_k\to\sigma'$. By Step~2,
\begin{equation}\label{md:eq:indk}
 \lambda(\sigma_{k,\ge c}\cap\sigma'_{k,\ge c'})=P\bigl(\psi_k(u)+\psi_k(w)\ge c,\ \psi_k(u')+\psi_k(w')\ge c'\bigr).
\end{equation}
Let $N$ be the countable set of atoms of $\operatorname{law}(\sigma)$, $\operatorname{law}(\sigma')$ and of the laws of $u+w$ and $u'+w'$ under $P$, and $c,c'\notin N$. For $r>0$, by \eqref{eq:relrules} and ($\Phi$3),
\[
 \begin{aligned}
 \operatorname{rel}(\sigma_{k,\ge c},\sigma_{\ge c})&\le\operatorname{dist}(\sigma_k,\sigma)^2/r^2+\lambda(\sigma_{\ge c-r})-\lambda(\sigma_{\ge c}),\\
 \operatorname{rel}(\sigma_{\ge c},\sigma_{k,\ge c})&\le\lambda(\sigma_{\ge c})-\lambda(\sigma_{\ge c+r})+\operatorname{dist}(\sigma_k,\sigma)^2/r^2;
 \end{aligned}
\]
letting $k\to\infty$ and then $r\to0$, $\mathrm d(\sigma_{k,\ge c},\sigma_{\ge c})\to0$, and likewise $\mathrm d(\sigma'_{k,\ge c'},\sigma'_{\ge c'})\to0$; so the left side of \eqref{md:eq:indk} tends to $\lambda(\sigma_{\ge c}\cap\sigma'_{\ge c'})$ (Lemma~\ref{lem:symdist}). The right side tends to $P(u+w\ge c,\ u'+w'\ge c')=\pi([c,\infty)\times[c',\infty))$ by bounded convergence, as $P(u+w=c)=P(u'+w'=c')=0$.

Hence $\nu_{\sigma,\sigma'}$ and $\pi$ agree on the quadrants $[c,\infty)\times[c',\infty)$ with $c,c'\notin N$; for arbitrary $(c,c')$ choose $c_n\uparrow c$, $c'_n\uparrow c'$ outside $N$ and use the continuity of measures along decreasing sequences. So $\nu_{\sigma,\sigma'}=\pi$.

\emph{Step 4: the distance.} All coordinates are square integrable under $P$, and $(u,u')$, $(w,w')$ are independent; so
\begin{multline*}
 \operatorname{dist}(\sigma,\sigma')^2=\int\bigl((u-u')+(w-w')\bigr)^2dP\\
 =\int(u-u')^2d\nu_{y,y'}+\int(w-w')^2d\nu_{z,z'}+2\int(u-u')\,d\nu_{y,y'}\int(w-w')\,d\nu_{z,z'} ,
\end{multline*}
and the marginals of $\nu_{y,y'}$, $\nu_{z,z'}$ are the laws of $y,y',z,z'$.
\end{proof}

\begin{lemma}[Independent sums]\label{md:inp:pyth}
Let $\mathcal M_\Q$ be a filtered space over $\Q$ and $F$ a map from $\mathcal P$ to its points satisfying (Z1), (Z7)(a) and $F(u+u')=F(u)\boxplus F(u')$ for $u,u'$ depending on disjoint sets; write $\nu_{u,u'}=\nu_{F(u),F(u')}$ and $\operatorname d(u,u')=\operatorname{dist}(F(u),F(u'))$.

If $x,x'\in\mathcal P$ depend on $I$ and $y,y'\in\mathcal P$ depend on $I'$ with $I\cap I'=\varnothing$, then $\nu_{x+y,x'+y'}$ is the image of $\nu_{x,x'}\otimes\nu_{y,y'}$ under $((u,u'),(w,w'))\mapsto(u+w,u'+w')$. If moreover $\operatorname{law}F(x)$ and $\operatorname{law}F(x')$ have the same mean, in particular for functional data, then
\[
 \operatorname d(x+y,x'+y')^2=\operatorname d(x,x')^2+\operatorname d(y,y')^2 .
\]
\end{lemma}

\begin{proof}
Let $\mathcal A$, resp.\ $\mathcal B$, be the set of the $S\in\mathrm{St}_\Q(\{1\})$ generated, in the sense of (Z7)(a), by the steps $F(u)_b$ with $u$ depending on $I$, resp.\ on $I'$: the members with index set $\{1\}$ of the smallest family containing these steps, $0$ and $W_\Q$ and closed under the operations of (RM1).

They are closed under $+$ and $\cap$ and contain $0$ and $W_\Q=F(0)_0$ (by Lemma~\ref{md:lem:points}(1) the point $0$ depends on every finite set, and (Z1)). For $\iota=\iota'=\{1\}$, $S\otimes S'=S\cap S'$, so (Z7)(a) gives $\lambda(S\cap S')=\lambda(S)\lambda(S')$ for $S\in\mathcal A$, $S'\in\mathcal B$. Moreover
\[
 F(x+y)=F(x)\boxplus F(y),\qquad F(x'+y')=F(x')\boxplus F(y').
\]
Apply Lemma~\ref{md:lem:indsum}; for functional data the laws of the points $F(\cdot)$ are centered (Lemma~\ref{md:lem:Gpair}(1)).
\end{proof}

\begin{lemma}\label{md:lem:bld}
Let $T$ be a lattice category. Then $\mathfrak B=\mathcal L(\{1\})$, with $\vee=+$, $\wedge=\cap$, $\operatorname{rel}$, $o_q=o$ and $s_\varphi=\operatorname{sh}_\varphi$, satisfies (S0) and (S1) of Definition~\ref{bt:def:bmod} (only these two conditions are asserted, not a full building structure), $\mathfrak B^{\rm f}=\mathfrak B$ and $\lambda_q=\operatorname{ind}$.

Let $X_T=\{n\in\mathcal L(\{1\}):\operatorname{dist}(n,o)<\infty\}$ with $E_{n,n'}$ and $\operatorname{dist}$ as in Definition~\ref{bt:def:bmod}. Then $\operatorname{dist}$ is a metric on $X_T$, and for $n,n'\in X_T$ and $0\le\tau\le1$ there is $n_\tau\in X_T$ satisfying \eqref{bt:eq:CAT} for all $z\in X_T$ and
\begin{equation}\label{md:eq:geoT}
 \operatorname{sh}_{-\tau t}n\cap\operatorname{sh}_{(1-\tau)t}n'\subseteq n_\tau\qquad(t\in\R).
\end{equation}
\end{lemma}

\begin{proof}
$\mathfrak B$ is a lattice by (T1), and $\operatorname{sh}_\varphi$ are lattice automorphisms of it by (T3) and Lemma~\ref{md:lem:shiftcalc}(1). (S0) is (C2), (C3), Lemma~\ref{md:lem:relid}(1) and (C4); (S1) is (T3) and Lemma~\ref{md:lem:shiftcalc}(2); $\mathfrak B^{\rm f}=\mathfrak B$ by (T2).

The proofs of Lemma~\ref{bt:lem:rules}, of Step~1 of Proposition~\ref{bt:prop:building} (with \eqref{bt:eq:tails}), of Lemma~\ref{bt:lem:pair} and of Proposition~\ref{bt:prop:geo} use only (S0), (S1) and Lemma~\ref{bt:lem:complete}, and \eqref{md:eq:geoT} is Step~1 of the latter proof.

For $\mathfrak B$, Lemma~\ref{bt:lem:complete} holds by Lemma~\ref{md:lem:Llim}: if $X^0\subseteq X^1\subseteq\cdots\subseteq Z$ in $\mathfrak B$, then $\operatorname{ind}(X^k)\le\operatorname{ind}(Z)$, and Lemma~\ref{md:lem:Llim}(2) gives the least upper bound $X\in\mathfrak B$ with $\operatorname{rel}(X,X^k)\to0$.
\end{proof}

\begin{lemma}\label{md:lem:cube}
Let $(X,\operatorname d)$ be a metric space in which every two points $x',y$ have a point $m$ with $\operatorname d(z,m)^2\le\frac12\operatorname d(z,x')^2+\frac12\operatorname d(z,y)^2-\frac14\operatorname d(x',y)^2$ for all $z\in X$. For $q\ge1$ and points $y_s$ $(s\in\{0,1\}^q)$, with $\bar s=1-s$ and $s^i$ obtained from $s$ by changing the $i$-th entry,
\[
 \sum_s\operatorname d(y_s,y_{\bar s})^2\le\sum_s\sum_{i=1}^q\operatorname d(y_s,y_{s^i})^2 .
\]
\end{lemma}

\begin{proof}
For $a,b,c,e\in X$, Lemma~\ref{bt:lem:quad}(1) with $(x,y',x',y)=(a,b,c,e)$ gives
\begin{equation}\label{md:eq:fourpt}
 \operatorname d(a,b)^2+\operatorname d(c,e)^2\le\operatorname d(a,c)^2+\operatorname d(c,b)^2+\operatorname d(b,e)^2+\operatorname d(e,a)^2 .
\end{equation}
Let $D_q$, $E_q$ be the two sides. $D_1=E_1$. For $q\ge2$ write $s=\sigma\varepsilon$ with $\sigma\in\{0,1\}^{q-1}$, $\varepsilon\in\{0,1\}$, and apply \eqref{md:eq:fourpt} to $(a,b,c,e)=(y_{\sigma0},y_{\bar\sigma1},y_{\bar\sigma0},y_{\sigma1})$. Summing over $\sigma$, the left sides give $D_q$, and the right sides give $D^{(0)}_{q-1}+D^{(1)}_{q-1}+\sum_s\operatorname d(y_s,y_{s^q})^2$, where $D^{(\varepsilon)}_{q-1}$ is $D_{q-1}$ for the points $y_{\sigma\varepsilon}$.

Induction gives
\[
 D^{(\varepsilon)}_{q-1}\le E^{(\varepsilon)}_{q-1},\qquad E^{(0)}_{q-1}+E^{(1)}_{q-1}+\sum_s\operatorname d(y_s,y_{s^q})^2=E_q.
\]
\end{proof}

\begin{lemma}\label{md:lem:copies}
Let $I\subset\N^2$ be finite and $q\ge1$. There are $g_1,\dots,g_q\in\mathcal G$ and pairwise disjoint finite sets $I_1,\dots,I_q$ such that $g_kx$ depends on $I_k$ for every $x$ depending on $I$.
\end{lemma}

\begin{proof}
Let $B=1+\max\{i_2:i\in I\}$ ($B=1$ if $I=\varnothing$), $\sigma_k(i_1,i_2)=(i_1,i_2+kB)$ and $I_k=\sigma_k(I)$; the sets $I,I_1,\dots,I_q$ are pairwise disjoint. Let $s_k$ be the involution of $\N^2$ equal to $\sigma_k$ on $I$, to $\sigma_k^{-1}$ on $I_k$ and to the identity elsewhere, and $(g_k\omega)_i=\omega_{s_k(i)}$.

As $s_k$ preserves the first index, the factors $i$ and $s_k(i)$ of $\Omega$ coincide, so $g_k=g_k^{-1}$ is a bijection of $\Omega$ acting through $I\cup I_k$, and $g_k\in\mathcal G$. The image of partitions under the bijection $g_k$ is an automorphism of the lattice of partitions fixing $\bot$, $\top$. Since $s_k$ is a bijection with $s_k(I_k)=I$ and $s_k(\N^2\setminus I_k)=\N^2\setminus I$,
\[
 (g_k\omega)|_{I_k}=\bigl(\omega_{\sigma_k^{-1}(i)}\bigr)_{i\in I_k},\qquad (g_k\omega)|_{\N^2\setminus I_k}=\bigl(\omega_{s_k(i)}\bigr)_{i\in\N^2\setminus I_k},
\]
so $\omega\mapsto g_k\omega$ maps $\{\omega:\omega|_I=c\}$ onto $\{\omega:\omega|_{I_k}=c\circ\sigma_k^{-1}\}$ and $\{\omega:\omega|_{\N^2\setminus I}=c'\}$ onto $\{\omega:\omega|_{\N^2\setminus I_k}=c'\circ s_k\}$; hence it maps $\pi_I$, $\pi^I$ to $\pi_{I_k}$, $\pi^{I_k}$. So the conditions defining dependence on $I$ pass to $g_kx$ and $I_k$.
\end{proof}

For a rank functional $f$ and $x,x'\in\mathcal P$ put
\[
 E_f(x,x';\vartheta)=f(\mathfrak p(x,x';\vartheta))+f(\mathfrak p(x',x;\vartheta))-2\vartheta\qquad(\vartheta\in\R).
\]
By (F3) for the exchange of the two columns and (F2),
\begin{equation}\label{md:eq:pairsym}
 f(\mathfrak p(x,x';\vartheta))=\vartheta+f(\mathfrak p(x',x;-\vartheta)).
\end{equation}
For $f=J$, Lemma~\ref{md:lem:Gpair}(3) gives $E_J(x,x';\vartheta)=2\Xi(\operatorname d(x,x'),\vartheta)$ and, as $\int_0^\infty\Xi(d,\vartheta)\,d\vartheta=\mathbb E(dZ)_+^2/2=d^2/4$,
\begin{equation}\label{md:eq:EJ}
 2\int_0^\infty E_J(x,x';\vartheta)\,d\vartheta=\operatorname d(x,x')^2,\qquad \Xi(kd,k\vartheta)=k\,\Xi(d,\vartheta)\ (k>0).
\end{equation}
For an admissible $\mathfrak s$ with $v\in\Z^{\rho\times\kappa}$ let $C_v=\sup_wE_v(w)$ over $w\in\R_{\ge0}^{\rho\times\kappa}$ with $\sum_kw_{jk}=1$ $(j\in\rho)$ and $w_{jk}=0$ if $v_{jk}=0$; then $C_v\le|\rho|\log\max(1,\max_{j,k}|v_{jk}|)+|\rho|\log|\kappa|$, and $C_{(1\ 1)}=\log2$. By (Z4) with $\mathcal P'=\{\ell\}$ and $\varepsilon\to0$,
\begin{equation}\label{md:eq:star1}
 0\le J(\mathfrak s)-\Delta_\ell(\mathfrak s)\le\frac{C_v}{\log\ell};\qquad\text{in particular}\quad E_J-2\le E_{\Delta_\ell}\le E_J ,
\end{equation}
the last since $E_f$ involves two pairs and $C_{(1\ 1)}/\log\ell=\log2/\log\ell\le1$.

\begin{proposition}[Pair law]\label{md:prop:pair}
Let $\ell$ be a prime and $(T,U)$ a realization of $\Delta_\ell$. For $x,x'\in\mathcal P$ and $\vartheta\in\R$,
\[
 \Delta_\ell(\mathfrak p(x,x';\vartheta))=J(\mathfrak p(x,x';\vartheta))=\vartheta+\Xi(\operatorname d(x,x'),\vartheta),\qquad \operatorname{rel}\bigl(U(x),\operatorname{sh}_{-\vartheta}U(x')\bigr)=\Xi(\operatorname d(x,x'),\vartheta),
\]
$U(x)\in X_T$ and $\operatorname{dist}(U(x),U(x'))=\operatorname d(x,x')$.
\end{proposition}

\begin{proof}
Write $\Delta=\Delta_\ell$.

\emph{Step 1: indices.} For $X,Y\in\mathcal L(\iota)$, by Lemma~\ref{md:lem:Llim}(1) for $X\cap Y\subseteq X,Y$ and (C3),
\begin{equation}\label{md:eq:relind}
 \operatorname{rel}(X,Y)-\operatorname{rel}(Y,X)=\operatorname{ind}(X)-\operatorname{ind}(Y),\qquad \operatorname{ind}(\operatorname{sh}_cX)=\operatorname{ind}(X)-c|\iota|,
\end{equation}
the second by (T3) and the first with $Y=\operatorname{sh}_{-c}o^\iota$, $\operatorname{ind}(\operatorname{sh}_{-c}o^\iota)=c|\iota|$ (Lemma~\ref{md:lem:shiftcalc}(2)). By (Re2) and (F2), $\operatorname{ind}(\operatorname{sh}_{-\vartheta}U(x'))=\Delta(\operatorname{diag}((x'),(\vartheta)))=\vartheta$ and $\operatorname{ind}(U(x)+\operatorname{sh}_{-\vartheta}U(x'))=\Delta(\mathfrak p(x,x';\vartheta))$; so by Lemma~\ref{md:lem:relid}(1) and Lemma~\ref{md:lem:Llim}(1),
\begin{equation}\label{md:eq:relpair}
 \operatorname{rel}\bigl(U(x),\operatorname{sh}_{-\vartheta}U(x')\bigr)=\Delta(\mathfrak p(x,x';\vartheta))-\vartheta,\qquad E_{U(x),U(x')}(\vartheta)=E_\Delta(x,x';\vartheta)\quad(\vartheta\ge0).
\end{equation}
By \eqref{md:eq:star1} and \eqref{md:eq:EJ}, $\operatorname{dist}(U(x),U(x'))^2=2\int_0^\infty E_\Delta\le\operatorname d(x,x')^2<\infty$; with $x'=0$ and (Re1), $U(x)\in X_T$. The function $E_\Delta(x,x';\cdot)$ is nonincreasing, as $\operatorname{sh}_{-\vartheta}U(x')$ increases with $\vartheta$ (T3).

\emph{Step 2: $\int_0^\infty E_J(x,x')\le\int_0^\infty E_\Delta(x,x')$.} Let $x^0=x$, $x^1=x'$ depend on $I$, $k\ge1$, $q=k^2$, and $g_i$, $I_i$ $(i\le q)$ as in Lemma~\ref{md:lem:copies}. For $s\in\{0,1\}^q$ let $y_s=\sum_{i=1}^qg_ix^{s_i}\in\mathcal P$.

For $i\le q$, $y_s=z+g_ix^{s_i}$ and $y_{s^i}=z+g_ix^{1-s_i}$ with $z=\sum_{k\ne i}g_kx^{s_k}$ depending on $\bigcup_{k\ne i}I_k$, so by (F4) for $\mathfrak p(g_ix^{s_i},g_ix^{1-s_i};\vartheta)+z$ and for $g_i$, $E_\Delta(y_s,y_{s^i};\cdot)=E_\Delta(x,x';\cdot)$.

Let $d=\operatorname d(x,x')$ and, for $1\le r\le q$, $y^{(r)}_s=\sum_{i\le r}g_ix^{s_i}$, which depends on $\bigcup_{i\le r}I_i$ (Lemma~\ref{md:lem:points}(3)); so $y^{(q)}_s=y_s$ and $y^{(q)}_{\bar s}=y_{\bar s}$. We show $\operatorname d(y^{(r)}_s,y^{(r)}_{\bar s})^2=rd^2$ by induction on $r$. For $r=1$, $\operatorname d(g_1x^{s_1},g_1x^{1-s_1})=\operatorname d(x^{s_1},x^{1-s_1})=d$ by Lemma~\ref{md:lem:Gpair}(3),(2).

For $r<q$, $y^{(r)}_s,y^{(r)}_{\bar s}$ depend on $\bigcup_{i\le r}I_i$ and $g_{r+1}x^{s_{r+1}},g_{r+1}x^{1-s_{r+1}}$ on $I_{r+1}$, which is disjoint from it; the laws are centered, so Lemma~\ref{md:inp:pyth} and the case $r=1$ for $g_{r+1}$ give
\[
 \operatorname d\bigl(y^{(r+1)}_s,y^{(r+1)}_{\bar s}\bigr)^2=\operatorname d\bigl(y^{(r)}_s,y^{(r)}_{\bar s}\bigr)^2+\operatorname d\bigl(g_{r+1}x^{s_{r+1}},g_{r+1}x^{1-s_{r+1}}\bigr)^2=rd^2+d^2 .
\]
For $r=q=k^2$, $\operatorname d(y_s,y_{\bar s})=kd$. By \eqref{md:eq:star1}, $E_\Delta(y_s,y_{\bar s};\cdot)=E_{U(y_s),U(y_{\bar s})}\ge0$ on $[0,\infty)$ (\eqref{md:eq:relpair} and $\operatorname{rel}\ge0$) and \eqref{md:eq:EJ}, for $\xi>0$,
\[
 \int_0^\infty E_\Delta(y_s,y_{\bar s};\vartheta)\,d\vartheta\ge\int_0^{k\xi}\bigl(2\Xi(kd,\vartheta)-2\bigr)d\vartheta=k^2\int_0^\xi E_J(x,x';\vartheta)\,d\vartheta-2k\xi .
\]
By Lemmas~\ref{md:lem:bld} (with $\tau=\frac12$) and~\ref{md:lem:cube} for the points $U(y_s)\in X_T$ and by \eqref{md:eq:relpair},
\[
\begin{aligned}
 2^q\cdot2\Bigl(k^2\int_0^\xi E_J(x,x')-2k\xi\Bigr)&\le\sum_s\operatorname{dist}(U(y_s),U(y_{\bar s}))^2\\
 &\le\sum_s\sum_{i=1}^q\operatorname{dist}(U(y_s),U(y_{s^i}))^2=2^q\,q\cdot2\int_0^\infty E_\Delta(x,x').
\end{aligned}
\]
Dividing by $2^{q+1}k^2$, $\int_0^\xi E_J(x,x')-2\xi/k\le\int_0^\infty E_\Delta(x,x')$; let $k\to\infty$, then $\xi\to\infty$.

\emph{Step 3: conclusion.} By \eqref{md:eq:star1} and Step~2, $E_J-E_\Delta\ge0$ on $[0,\infty)$ with integral $\le0$, so $E_\Delta=E_J$ almost everywhere on $[0,\infty)$. For $\vartheta\ge0$ choose $\vartheta_n\downarrow\vartheta$ with $E_\Delta(\vartheta_n)=E_J(\vartheta_n)$; as $E_\Delta$ is nonincreasing and $E_J$ continuous, $E_\Delta(\vartheta)\ge E_J(\vartheta_n)\to E_J(\vartheta)$; hence $E_\Delta(x,x';\vartheta)=E_J(x,x';\vartheta)$.

Both summands of $E_\Delta$ are at most those of $E_J$ (Z4), so $\Delta(\mathfrak p(x,x';\vartheta))=J(\mathfrak p(x,x';\vartheta))$ for $\vartheta\ge0$, and for $\vartheta<0$ by \eqref{md:eq:pairsym} for $f=\Delta$ and $f=J$. The value of $J$ is Lemma~\ref{md:lem:Gpair}(3), the value of $\operatorname{rel}$ is \eqref{md:eq:relpair}, and $\operatorname{dist}(U(x),U(x'))^2=2\int_0^\infty E_J(x,x')=\operatorname d(x,x')^2$ by \eqref{md:eq:EJ}.
\end{proof}

\section{Rank identities and integral objects}\label{nf:heading205}
\sectionopening{In this section, we identify the ranks of the realized steps and use the resulting identities to study integral objects. We begin in \S\ref{md:sss:steps} with realized steps.}

\subsection{Realized steps}\label{md:sss:steps}
We construct the realized steps of a realization from geodesics in $X_T$ and compute their ranks (Proposition~\ref{md:prop:St}). These steps enter the rank identity in \S\ref{md:sss:rkid}. The setting is the following: $f$ is a rank functional, $(T,U)$ is a realization of $f$, and $\|\cdot\|:\mathcal P\to[0,\infty)$ is a function such that, for $x\in\mathcal P$, $\xi,\eta>0$ and $\vartheta\in\R$,
\begin{equation}\label{md:eq:ray}
 \begin{gathered}
 \|\xi x\|=\xi\|x\|,\qquad f\bigl(\mathfrak p(\eta x,\xi x;\vartheta)\bigr)=\vartheta+\Xi\bigl(|\xi-\eta|\,\|x\|,\vartheta\bigr),\\
 f\bigl(\mathfrak p(x,0;\vartheta)\bigr)=f\bigl(\mathfrak p(0,x;\vartheta)\bigr)=\vartheta+\Xi(\|x\|,\vartheta).
 \end{gathered}
\end{equation}
For $f=\Delta_\ell$ ($\ell$ a prime) and $\|x\|=\operatorname d(x,0)$ this holds by Proposition~\ref{md:prop:pair} and Lemma~\ref{md:lem:Gpair}(2); the setting is used for $f=J$ in \S\ref{md:sss:realJ}. The identities \eqref{md:eq:relind} and \eqref{md:eq:relpair} hold with $f$ in place of $\Delta$ (their proof uses only (Re2) and (F2)); with \eqref{md:eq:ray}, $U(0)=o$ and $\int_0^\infty\Xi(d,\vartheta)\,d\vartheta=d^2/4$ they give $E_{U(\eta x),U(\xi x)}=2\Xi(|\xi-\eta|\|x\|,\cdot)$ and $E_{o,U(\xi x)}=2\Xi(\xi\|x\|,\cdot)$ on $[0,\infty)$, hence
\begin{equation}\label{md:eq:raydist}
 U(x)\in X_T,\qquad \operatorname{dist}\bigl(o,U(\xi x)\bigr)=\xi\|x\|,\qquad \operatorname{dist}\bigl(U(\eta x),U(\xi x)\bigr)=|\xi-\eta|\,\|x\| .
\end{equation}
For $x\in\mathcal P$, $\beta\in\R$ and $\tau\in\R$ put
\[
 S_\tau(x,\beta)=o\cap\operatorname{sh}_{e^\tau\beta}U(e^\tau x)\in\mathcal C(\{1\}).
\]

\begin{proposition}\label{md:prop:St}
Let $x\in\mathcal P$, $s=\|x\|$, $\beta,c\in\R$ and $\varphi\ge0$.
\begin{enumerate}
\item $\operatorname{rel}\bigl(o\cap\operatorname{sh}_cU(x),\operatorname{sh}_\varphi o\bigr)=\Xi(s,c-\varphi)-\Xi(s,c)$.
\item For $0<\eta\le\xi$, $o\cap\operatorname{sh}_{\xi\beta}U(\xi x)\subseteq\operatorname{sh}_{\eta\beta}U(\eta x)$. Hence $\tau\mapsto S_\tau(x,\beta)$ is decreasing, its greatest lower bound $\operatorname{St}(x,\beta)$ in $\mathcal C(\{1\})$ exists, and $\operatorname{rel}(S_\tau(x,\beta),\operatorname{St}(x,\beta)+\operatorname{sh}_\varphi o)\to0$ $(\tau\to\infty)$.
\item $\operatorname{St}(x,\beta)$ is pure and $\lambda_T(\operatorname{St}(x,\beta))=\Pr(sZ\ge\beta)$ (which is $\lambda_\Q(F(x)_\beta)$ if $f=\Delta_\ell$, by Lemma~\ref{md:lem:Gpair}(2)); $\operatorname{St}(\xi x,\xi\beta)=\operatorname{St}(x,\beta)$ $(\xi>0)$; $\operatorname{St}(x,\beta')\subseteq\operatorname{St}(x,\beta)$ for $\beta\le\beta'$; $\operatorname{St}(x,\beta)\subseteq o\cap\operatorname{sh}_\beta U(x)$.
\item $U(x)$ is the least upper bound in $\mathcal C(\{1\})$ of $\{\operatorname{sh}_{-\beta}\operatorname{St}(x,\beta):\beta\in\R\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $A=\operatorname{sh}_cU(x)\in\mathcal L(\{1\})$. By Lemma~\ref{md:lem:relid}(3) for $\operatorname{sh}_\varphi o\subseteq o$ and $B=A$, by (C3) and Lemma~\ref{md:lem:shiftcalc}(2),
\[
 \operatorname{rel}(o\cap A,\operatorname{sh}_\varphi o)=\operatorname{rel}(o\cap A,\operatorname{sh}_\varphi o\cap A)=\varphi-\operatorname{rel}(o+A,\operatorname{sh}_\varphi o+A).
\]
By Lemma~\ref{md:lem:Llim}(1), \eqref{md:eq:relind}, (Re1), (Re2) and \eqref{md:eq:ray}, for $u\in\R$, $\operatorname{ind}(\operatorname{sh}_uo+A)=\operatorname{ind}(\operatorname{sh}_{u-c}o+U(x))-c=f(\mathfrak p(x,0;c-u))-c=\Xi(s,c-u)-u$; so
\[
 \operatorname{rel}(o+A,\operatorname{sh}_\varphi o+A)=\Xi(s,c)-\Xi(s,c-\varphi)+\varphi.
\]

(2) For $\eta=\xi$ this is clear. Let $\eta<\xi$, $n=o$, $n'=U(\xi x)$, $\tau=\eta/\xi$ and $n_\tau$ as in Lemma~\ref{md:lem:bld}. By \eqref{md:eq:raydist}, with $D=\xi s$, $\operatorname{dist}(o,U(\eta x))=\tau D$, $\operatorname{dist}(U(\eta x),U(\xi x))=(1-\tau)D$ and $\operatorname{dist}(o,U(\xi x))=D$; so \eqref{bt:eq:CAT} with $z=U(\eta x)$ gives
\[
 \operatorname{dist}(U(\eta x),n_\tau)^2\le(1-\tau)\tau^2D^2+\tau(1-\tau)^2D^2-\tau(1-\tau)D^2=0,
\]
and $n_\tau=U(\eta x)$. By \eqref{md:eq:geoT} with $t=\xi\beta$ and $\operatorname{sh}_{\eta\beta}$ (T3), $o\cap\operatorname{sh}_{\xi\beta}U(\xi x)\subseteq\operatorname{sh}_{\eta\beta}U(\eta x)$. Intersecting with $o$, $S_{\tau'}(x,\beta)\subseteq S_\tau(x,\beta)$ for $\tau\le\tau'$, and Proposition~\ref{md:inp:latcalc}(P7) gives the rest.

(3) Put
\[
 S_\tau=S_\tau(x,\beta),\qquad \operatorname{St}=\operatorname{St}(x,\beta),\qquad \xi=e^\tau.
\]
By (2), Lemma~\ref{md:lem:latbasic}(1) and Lemma~\ref{md:lem:relid}(1), $\operatorname{rel}(\operatorname{St},\operatorname{sh}_\varphi o)\le\operatorname{rel}(S_\tau,\operatorname{sh}_\varphi o)\le\operatorname{rel}(S_\tau,\operatorname{St}+\operatorname{sh}_\varphi o)+\operatorname{rel}(\operatorname{St},\operatorname{sh}_\varphi o)$, so by (1), $\|\xi x\|=\xi s$ and $\Xi(\xi s,\xi u)=\xi\Xi(s,u)$,
\[
 \operatorname{rel}(\operatorname{St},\operatorname{sh}_\varphi o)=\lim_{\xi\to\infty}\xi\bigl(\Xi(s,\beta-\varphi/\xi)-\Xi(s,\beta)\bigr)=\varphi\Pr(sZ\ge\beta),
\]
since $h^{-1}((y+h)_+-y_+)$ is bounded by $1$ and tends to $\mathbf 1_{y\ge0}$ as $h\downarrow0$. By Lemma~\ref{md:lem:mu}(4), $\operatorname{St}$ is pure and $\lambda_T(\operatorname{St})=\Pr(sZ\ge\beta)$. The family $S_\tau(\xi x,\xi\beta)$ is $S_{\tau+\log\xi}(x,\beta)$, which has the same greatest lower bound. For $\beta\le\beta'$, $S_\tau(x,\beta')\subseteq S_\tau(x,\beta)$ by (T3). Finally $\operatorname{St}\subseteq S_0$.

(4) $X_b=\operatorname{St}(x,b)$ is a decreasing family of pure objects with $\lambda_T(X_b)-\mathbf 1_{b<0}=\Pr(sZ\ge b)-\mathbf 1_{b<0}$, integrable with integral $\mathbb E(sZ)=0$. By (P6) it has a least upper bound $B\in\mathcal L(\{1\})$ in $\mathcal C(\{1\})$ with $\operatorname{ind}(B)=0$.

By (3), $\operatorname{sh}_{-b}X_b\subseteq U(x)$ for all $b$, so $B\subseteq U(x)$, and $\operatorname{ind}(U(x))=f(\operatorname{diag}((x),(0)))=0$ by (Re2), (F2). By (P5), $\operatorname{rel}(U(x),B)=0$, so $U(x)=B$.
\end{proof}

\subsection{The rank identity}\label{md:sss:rkid}
We prove the rank identity (U4) for a realization of $\Delta_\ell$ (Proposition~\ref{md:prop:rkid}): we bound $\Delta_\ell(\xi\mathfrak s)$ by integrals over the realized steps (Lemma~\ref{md:lem:sand}), identify the integral with $J(\mathfrak s)$ by the star inequality for the single prime $\ell$ and the homogeneity of $J$ (Proposition~\ref{md:prop:intid}), and pass from integrals to values. We apply the identity in \S\ref{md:sss:act}.

Lemma~\ref{md:lem:sand} holds in the setting of \S\ref{md:sss:steps}, with $\Delta=f$; from Proposition~\ref{md:prop:intid} on, $\ell$ is a prime, $(T,U)$ is a realization of $\Delta=\Delta_\ell$ and $\|x\|=\operatorname d(x,0)$. Write $f_S(\varphi)=\operatorname{rel}(S,\operatorname{sh}_\varphi o^\rho)$ and, for a configuration $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$ and $b\in\R$,
\[
 S_b(\mathfrak s)=\sum_{i\in\kappa}v_{\cdot i}\operatorname{St}(x_i,b-\beta_i)\in\mathcal C(\rho),\qquad S_b(\mathfrak s)\subseteq o^\rho .
\]
By Proposition~\ref{md:prop:St}(3), $S_b(\mathfrak s)$ decreases in $b$ and $S_b(\xi\mathfrak s)=S_{b/\xi}(\mathfrak s)$ $(\xi>0)$.

For $X\subseteq A$, $Y\subseteq B$ in $\mathcal D(\iota)$, $\mathcal D(\kappa)$, Lemma~\ref{md:lem:relid}(3) for $A\oplus0$, $0\oplus B$ and (C5) for the coordinate inclusions give $\operatorname{rel}(A\oplus B,X\oplus Y)=\operatorname{rel}(A,X)+\operatorname{rel}(B,Y)$. Hence, for pure $X_j$ $(j\in\rho)$, $X=\bigoplus_jX_j$ satisfies $X\cap\operatorname{sh}_\varphi o^\rho=\bigoplus_j\operatorname{sh}_\varphi X_j=\operatorname{sh}_\varphi X$, so $X$ is pure and $f_X(\varphi)=\sum_jf_{X_j}(\varphi)$.

By Lemma~\ref{md:lem:mu}(1), (2), for $S\in\mathcal C(\rho)$ with $S\subseteq o^\rho$, $f_S$ is nondecreasing with nondecreasing increments and $f_S(0)=0$, so $f_S$ is convex with $f_S(0)=0$, so
\begin{equation}\label{md:eq:fmono}
 \varphi\mapsto f_S(\varphi)/\varphi\ \text{is nondecreasing on }(0,\infty)\text{ with limit }\mu(S)=\lambda_T(\operatorname{sat}S)\le|\rho| .
\end{equation}

\begin{lemma}\label{md:lem:sand}
In the setting of \S\ref{md:sss:steps}, with $\Delta=f$, let $\mathfrak s$ be admissible, $v\in\Z^{\rho\times\kappa}$, and put
\[
 g_\varphi(b)=\frac{f_{S_b(\mathfrak s)}(\varphi)}\varphi-|\rho|\mathbf 1_{b<0},\qquad g(b)=\lambda_T(\operatorname{sat}S_b(\mathfrak s))-|\rho|\mathbf 1_{b<0}\qquad(\varphi>0,\ b\in\R).
\]
Then $g_\varphi$ and $g$ are integrable, $g_\varphi\uparrow g$ as $\varphi\to\infty$, and
\[
 \int_\R g_\varphi(b)\,db-|\rho|\varphi\le\Delta(\mathfrak s)\le\int_\R g(b)\,db .
\]
\end{lemma}

\begin{proof}
Write $S_b=S_b(\mathfrak s)$ and let $c(j)\in\kappa$ with $v_{\cdot c(j)}=e_j$ $(j\in\rho)$. \emph{Integrability.} $S_b\supseteq\bigoplus_j\operatorname{St}(x_{c(j)},b-\beta_{c(j)})$, so by the facts above, Lemma~\ref{md:lem:mu}(3), \eqref{md:eq:fmono} and Proposition~\ref{md:prop:St}(3), with $s_i=\|x_i\|$,
\[
 \sum_{j\in\rho}\Pr(s_{c(j)}Z\ge b-\beta_{c(j)})\le\frac{f_{S_b}(\varphi)}\varphi\le\lambda_T(\operatorname{sat}S_b)\le\min\Bigl(|\rho|,\sum_{i\in\kappa}\Pr(s_iZ\ge b-\beta_i)\Bigr).
\]
Subtracting $|\rho|\mathbf 1_{b<0}$, both bounds are integrable; monotonicity and the limit are \eqref{md:eq:fmono}.

\emph{Upper bound.} By (P6) for the decreasing pure objects $\operatorname{sat}S_b$ (Proposition~\ref{md:inp:latcalc}(P1), (P4): $S\subseteq S'$ gives $\operatorname{sat}S=\operatorname{sat}S\cap\operatorname{sat}S'$), $\{\operatorname{sh}_{-b}\operatorname{sat}S_b\}$ has a least upper bound $N\in\mathcal L(\rho)$ in $\mathcal C(\rho)$ with $\operatorname{ind}(N)=\int g$. Let $i\in\kappa$ and $w=v_{\cdot i}$. For $b\in\R$, by (T3),
\[
 w\operatorname{sh}_{-b}\operatorname{St}(x_i,b)=\operatorname{sh}_{-b}w\operatorname{St}(x_i,b)\subseteq\operatorname{sh}_{-b}S_{b+\beta_i}\subseteq\operatorname{sh}_{\beta_i}\operatorname{sh}_{-(b+\beta_i)}\operatorname{sat}S_{b+\beta_i}\subseteq\operatorname{sh}_{\beta_i}N .
\]
So $U(x_i)\cap w^{-1}\operatorname{sh}_{\beta_i}N\in\mathcal C(\{1\})$ (T1) contains every $\operatorname{sh}_{-b}\operatorname{St}(x_i,b)$, hence $U(x_i)$ by Proposition~\ref{md:prop:St}(4); that is, $v_{\cdot i}\operatorname{sh}_{-\beta_i}U(x_i)\subseteq N$. Thus $\Lambda_{\mathfrak s}\subseteq N$, and $\Delta(\mathfrak s)=\operatorname{ind}(\Lambda_{\mathfrak s})\le\operatorname{ind}(N)$ by (Re2) and (P5).

\emph{Lower bound.} By Proposition~\ref{md:prop:St}(3), $\operatorname{sh}_{-b}S_b\subseteq\Lambda=\Lambda_{\mathfrak s}$. Let $a<0$, $K\in\N$, $b_k=a+k\varphi$ and $P_k=\Lambda\cap\operatorname{sh}_{-b_k}o^\rho\in\mathcal L(\rho)$; $P_{k-1}\subseteq P_k\subseteq\Lambda$. As $\operatorname{sh}_{-b_k}S_{b_k}\subseteq P_k$ and $P_{k-1}\subseteq\operatorname{sh}_{-b_{k-1}}o^\rho$, Lemma~\ref{md:lem:latbasic}(1) and (T3) give
\[
 \operatorname{rel}(P_k,P_{k-1})\ge\operatorname{rel}(\operatorname{sh}_{-b_k}S_{b_k},\operatorname{sh}_{-b_{k-1}}o^\rho)=f_{S_{b_k}}(\varphi)\ge\frac1\varphi\int_{b_k}^{b_{k+1}}f_{S_b}(\varphi)\,db,
\]
as $f_{S_b}(\varphi)$ is nonincreasing in $b$. By (P5), (C3) and Lemma~\ref{md:lem:shiftcalc}(2), $\operatorname{ind}(P_0)=a|\rho|-\varepsilon(a)$ with $\varepsilon(a)=\operatorname{rel}(\operatorname{sh}_{-a}o^\rho,\Lambda)\to0$ $(a\to-\infty)$ by (T8). Summing over $k\le K$ with (P5), for $a+\varphi\le0\le a+(K+1)\varphi$,
\[
 \Delta(\mathfrak s)\ge\operatorname{ind}(P_K)\ge a|\rho|-\varepsilon(a)+\int_{a+\varphi}^{a+(K+1)\varphi}\frac{f_{S_b}(\varphi)}\varphi\,db=\int_{a+\varphi}^{a+(K+1)\varphi}g_\varphi(b)\,db-|\rho|\varphi-\varepsilon(a).
\]
Let $K\to\infty$ and $a\to-\infty$.
\end{proof}

\begin{proposition}\label{md:prop:intid}
For every admissible configuration $\mathfrak s$, with $v\in\Z^{\rho\times\kappa}$,
\[
 \int_\R\bigl(\lambda_T(\operatorname{sat}S_b(\mathfrak s))-|\rho|\mathbf 1_{b<0}\bigr)db=J(\mathfrak s)=\int_\R\bigl(\lambda_\Q(S^F_{\mathfrak s}(b))-|\rho|\mathbf 1_{b<0}\bigr)db .
\]
\end{proposition}

\begin{proof}
The second identity is (Z2). Let $g_\varphi$, $g$ be as in Lemma~\ref{md:lem:sand} for $\mathfrak s$, and $\xi>0$. As $\xi\mathfrak s$ is admissible and $S_b(\xi\mathfrak s)=S_{b/\xi}(\mathfrak s)$, Lemma~\ref{md:lem:sand} for $\xi\mathfrak s$ and the substitution $b=\xi b'$ give
\[
 \xi\int g_\varphi-|\rho|\varphi\le\Delta(\xi\mathfrak s)\le\xi\int g .
\]
By \eqref{md:eq:star1} and (Z6),
\[
 \xi J(\mathfrak s)-C_v/\log\ell=J(\xi\mathfrak s)-C_v/\log\ell\le\Delta(\xi\mathfrak s)\le J(\xi\mathfrak s)=\xi J(\mathfrak s).
\]
Hence $\int g\ge J(\mathfrak s)-C_v/(\xi\log\ell)$ and $\int g_\varphi\le J(\mathfrak s)+|\rho|\varphi/\xi$ for all $\xi>0$, so $\int g\ge J(\mathfrak s)\ge\int g_\varphi$. By Lemma~\ref{md:lem:sand} and monotone convergence, $\int g_\varphi\to\int g$ $(\varphi\to\infty)$; hence $\int g=J(\mathfrak s)$.
\end{proof}

\begin{proposition}[Rank identity]\label{md:prop:rkid}
For $v'\in\Z^{\rho\times\kappa}$, $x'\in\mathcal P^\kappa$ and $b\in\R^\kappa$,
\[
 \lambda_T\Bigl(\operatorname{sat}\sum_{i\in\kappa}v'_{\cdot i}\operatorname{St}(x'_i,b_i)\Bigr)=\lambda_\Q\Bigl(\sum_{i\in\kappa}v'_{\cdot i}F(x'_i)_{b_i}\Bigr).
\]
\end{proposition}

\begin{proof}
For $c\in\R$ put $Y_T(c)=\sum_iv'_{\cdot i}\operatorname{St}(x'_i,c+b_i)$, $Y_\Q(c)=\sum_iv'_{\cdot i}F(x'_i)_{c+b_i}$, $G_T(c)=\lambda_T(\operatorname{sat}Y_T(c))$ and $G_\Q(c)=\lambda_\Q(Y_\Q(c))$; both are nonincreasing.

\emph{Equal integrals.} For $\delta\in\R$ let $\mathfrak s_\delta=([v'\,|\,1_\rho],x'\sqcup0^\rho,(-b)\sqcup\delta^\rho)$, admissible. By Proposition~\ref{md:prop:St}(3) with $\|0\|=0$, $\operatorname{St}(0,\beta)\subseteq o$ is pure with $\lambda_T(\operatorname{St}(0,\beta))=\mathbf 1_{\beta\le0}$; as in the proof of Lemma~\ref{md:lem:St0}, $\operatorname{St}(0,c-\delta)$ is $o$ for $c\le\delta$ and $0$ for $c>\delta$, and so is $F(0)_{c-\delta}$, with $W_\Q$ in place of $o$, by (Z1).

So $S_c(\mathfrak s_\delta)$ and $S^F_{\mathfrak s_\delta}(c)$ are $Y_T(c)$, $Y_\Q(c)$ for $c>\delta$, and $o^\rho$, $W_\Q^\rho$ for $c\le\delta$ (as $Y_T(c)\subseteq o^\rho$). By Proposition~\ref{md:prop:intid} for $\mathfrak s_\delta$, $\int_\delta^\infty(G_T-|\rho|\mathbf 1_{c<0})=\int_\delta^\infty(G_\Q-|\rho|\mathbf 1_{c<0})$, both finite. Hence $\int_{c_1}^{c_2}G_T=\int_{c_1}^{c_2}G_\Q$ for $c_1<c_2$.

\emph{Jumps.} Let $\varepsilon>0$ and
\[
 u(\varepsilon)=\sum_i\bigl(\Pr(\|x'_i\|Z\ge b_i-\varepsilon)-\Pr(\|x'_i\|Z\ge b_i)\bigr),
\]
which tends to $0$ as $\varepsilon\downarrow0$. Put $A_i=F(x'_i)_{b_i}\subseteq A'_i=F(x'_i)_{b_i-\varepsilon}$. By Lemma~\ref{c0:lem:lambda}(2), (4), \eqref{eq:relrules} and Lemma~\ref{md:lem:Gpair}(2),
\[
 G_\Q(-\varepsilon)-G_\Q(0)=\operatorname{rel}_\Q(Y_\Q(-\varepsilon),Y_\Q(0))\le\sum_i\operatorname{rel}_\Q(v'_{\cdot i}A'_i,v'_{\cdot i}A_i)\le\sum_i\operatorname{rel}_\Q(A'_i,A_i)=u(\varepsilon).
\]
In $T$, with $X_i=\operatorname{St}(x'_i,b_i)\subseteq X'_i=\operatorname{St}(x'_i,b_i-\varepsilon)$ and $\mu$ as in Lemma~\ref{md:lem:mu}: for $Y\subseteq o^\rho$ in $\mathcal C(\rho)$ and $X\subseteq X'\subseteq o$ in $\mathcal C(\{1\})$ with $wX\subseteq Y$, Lemma~\ref{md:lem:mu}(3) gives
\[
 \mu(Y+wX')-\mu(Y)=\mu(wX')-\mu(Y\cap wX')\le\mu(wX')-\mu(wX)\le\mu(X')-\mu(X).
\]

Adding the columns one at a time, by Lemma~\ref{md:lem:sat} and Proposition~\ref{md:prop:St}(3),
\[
 G_T(-\varepsilon)-G_T(0)\le\sum_i(\lambda_T(X'_i)-\lambda_T(X_i))=u(\varepsilon).
\]

\emph{Conclusion.} For nonincreasing $G,G'$ with equal integrals on intervals and $G'(-\varepsilon)\le G'(0)+u(\varepsilon)$,
\[
 \varepsilon G(0)\le\int_{-\varepsilon}^0G=\int_{-\varepsilon}^0G'\le\varepsilon G'(-\varepsilon)\le\varepsilon\bigl(G'(0)+u(\varepsilon)\bigr),
\]
so $G(0)\le G'(0)$. Applied to $(G_T,G_\Q)$ and $(G_\Q,G_T)$, $G_T(0)=G_\Q(0)$.
\end{proof}

\subsection{Scalar law and action of \texorpdfstring{$\mathcal G$}{G}}\label{md:sss:act}
We prove the scalar law at $\ell$ (Proposition~\ref{md:prop:scal}) and construct the action of $\mathcal G$ (Proposition~\ref{md:prop:act}) for a realization of $\Delta_\ell$, and we prove Proposition~\ref{md:inp:realD}. The scalar law uses only (Z6) and the realization; the action uses (F4) and the extension principle of Lemma~\ref{md:lem:ext}.

In Lemma~\ref{md:lem:indE} and Proposition~\ref{md:prop:act}, $f$ is a rank functional and $(T,U)$ a realization of $f$ (only (Re1)--(Re3) and (F4) are used); in Proposition~\ref{md:prop:scal} and in the proof of Proposition~\ref{md:inp:realD}, $f=\Delta_\ell$ for a prime $\ell$.

\begin{lemma}\label{md:lem:indZ}
Let $T$ be a lattice category, $\pi:W^{\mu\sqcup\iota}\to W^\mu$ the projection and $j:W^\iota\to W^{\mu\sqcup\iota}$ the inclusion.
\begin{enumerate}
\item For $B\subseteq A$ in $\mathcal D(\mu\sqcup\iota)$, $\operatorname{rel}(A,B)=\operatorname{rel}(\pi A,\pi B)+\operatorname{rel}(j^{-1}A,j^{-1}B)$.
\item For $Z\in\mathcal L(\mu\sqcup\iota)$,
\[
 \pi Z\in\mathcal L(\mu),\qquad j^{-1}Z\in\mathcal L(\iota),\qquad \operatorname{ind}(Z)=\operatorname{ind}(\pi Z)+\operatorname{ind}(j^{-1}Z).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{md:lem:relid}(4),
\[
 \operatorname{rel}(A,B)=\operatorname{rel}(\pi A,\pi B)+\operatorname{rel}(A\cap\pi^{-1}0,B).
\]
As $\pi^{-1}0=jW^\iota$ and $B\subseteq A$, $A\cap\pi^{-1}0=jj^{-1}A$ and $jj^{-1}A\cap B=jj^{-1}B$; by (C3), (C5) and injectivity of $j$,
\[
 \operatorname{rel}(jj^{-1}A,B)=\operatorname{rel}(jj^{-1}A,jj^{-1}B)=\operatorname{rel}(j^{-1}A,j^{-1}B).
\]

(2) $\pi$ has the right inverse $j_\mu$, and $j$ the left inverse $\pi_\iota$; so $\pi Z$, $j^{-1}Z$ and the objects for $B=Z\cap o^{\mu\sqcup\iota}$ lie in $\mathcal L$ by (T1), (T8). By (1) and (P5) for $B\subseteq Z$ and for $B\subseteq o^{\mu\sqcup\iota}$ (with $\pi o^{\mu\sqcup\iota}=o^\mu$, $j^{-1}o^{\mu\sqcup\iota}=o^\iota$ and $\operatorname{ind}(o^{(\cdot)})=0$),
\[
 \operatorname{ind}Z-\operatorname{ind}B=\operatorname{ind}\pi Z-\operatorname{ind}\pi B+\operatorname{ind}j^{-1}Z-\operatorname{ind}j^{-1}B,\qquad -\operatorname{ind}B=-\operatorname{ind}\pi B-\operatorname{ind}j^{-1}B .
\]
\end{proof}

Expressions with leaves in $\mathcal P\times\R$ are formed by the rules of the paragraph before Lemma~\ref{md:lem:nf}; for an expression $E$ and $\gamma:\mathcal P\times\R\to\mathcal C(\{1\})$ the value $E\langle\gamma\rangle$ is defined by the operations of $T$. Put $\gamma_U(x,t)=\operatorname{sh}_tU(x)$; then $\mathcal E(\iota)$ of (Re3) is the set of values $E\langle\gamma_U\rangle$ of expressions in $\iota$.

For $h\in\mathcal G$ let $E^h$ be $E$ with every leaf $(x,t)$ replaced by $(hx,t)$. The proof of the normal form in Lemma~\ref{md:lem:nf} uses only the operations, and gives $k\in\Z^{\mu\times\nu}$, $p\in\Z^{\iota\times\nu}$, depending only on the shape of $E$, with $\bar k=\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]$ right invertible and $E\langle\gamma\rangle=p(Y_\gamma\cap k^{-1}0)$, $Y_\gamma=\bigoplus_j\gamma(a_j)$, where $a_j=(x_j,t_j)$ are the leaves.

\begin{lemma}\label{md:lem:indE}
Let $E$ be an expression in $\iota$ with leaves $(x_j,t_j)_{j\in\nu}$ and $k,p$ as above. For a right invertible $w\in\Z^{\mu\times\nu}$ let $\mathfrak s(w)=(w,(x_j)_j,(-t_j)_j)$. Then
\[
 \operatorname{ind}(E\langle\gamma_U\rangle)=\lim_{\varphi\to+\infty}\bigl(f(\mathfrak s(\bar k)^{(\varphi)})-f(\mathfrak s(k)^{(\varphi)})\bigr)\qquad(\varphi\in\R),
\]
with the truncations $\mathfrak s^{(\varphi)}$ of \S\ref{md:sss:realfproof}. In particular $\operatorname{ind}(E^h\langle\gamma_U\rangle)=\operatorname{ind}(E\langle\gamma_U\rangle)$ for $h\in\mathcal G$.
\end{lemma}

\begin{proof}
$Y=Y_{\gamma_U}\in\mathcal L(\nu)$ by (T8), and for right invertible $w$, $wY=\Lambda_{\mathfrak s(w)}\in\mathcal L(\mu)$. By (T8), $\operatorname{rel}(wY+\operatorname{sh}_\varphi o^\mu,wY)\le\operatorname{rel}(\operatorname{sh}_\varphi o^\mu,wY)\to0$ $(\varphi\to+\infty)$, and $wY+\operatorname{sh}_\varphi o^\mu=\Lambda_{\mathfrak s(w)^{(\varphi)}}$ with (Re1); so by (P5) and (Re2), $\operatorname{ind}(wY)=\lim_\varphi f(\mathfrak s(w)^{(\varphi)})$.

Let $Z=\bar kY\in\mathcal L(\mu\sqcup\iota)$; then $\pi Z=kY$ and $j^{-1}Z=p(Y\cap k^{-1}0)=E\langle\gamma_U\rangle$, and Lemma~\ref{md:lem:indZ}(2) gives the formula. For $E^h$ the matrices $k,p$ are the same and the configurations are $h\,\mathfrak s(w)^{(\varphi)}$, as $h0=0$; so (F4) gives the last assertion.
\end{proof}

\begin{proposition}[Scalar law]\label{md:prop:scal}
$T$ satisfies the scalar law at $\ell$: $qS=\operatorname{sh}_{v_\ell(q)}S$ for $S\in\mathcal C(\iota)$ and $0\ne q\in\Z$.
\end{proposition}

\begin{proof}
\emph{Step 1: generators.} Let $x,y\in\mathcal P$, $\beta,\beta'\in\R$ and $\mathfrak s=((1\ 1),(y,x),(\beta,\beta'))$. By (Z6), $\Delta_\ell(\mathfrak s^2_{\ell,1})=\Delta_\ell(\mathfrak s)$, i.e.\ by (Re2)
\[
 \operatorname{ind}\bigl(\operatorname{sh}_{-\beta}U(y)+\ell\operatorname{sh}_{-\beta'-1}U(x)\bigr)=\operatorname{ind}\bigl(\operatorname{sh}_{-\beta}U(y)+\operatorname{sh}_{-\beta'}U(x)\bigr).
\]
Let $V=U(x)$ and $V'=\ell\operatorname{sh}_{-1}V$. With $y=x$, $\beta=\beta'=0$: $\operatorname{ind}(V+V')=\operatorname{ind}(V)$, so $V'\subseteq V$ by (P5) and (C2). With $y=0$, $\beta=-\varphi$, $\beta'=0$ and (Re1): $\operatorname{ind}(\operatorname{sh}_\varphi o+V')=\operatorname{ind}(\operatorname{sh}_\varphi o+V)$, and $\operatorname{sh}_\varphi o+V'\subseteq\operatorname{sh}_\varphi o+V$; so $V\subseteq V'+\operatorname{sh}_\varphi o$ for all $\varphi$, and $V\subseteq V'$ by Lemma~\ref{md:lem:latbasic}(2). By (T3), $\ell\operatorname{sh}_tU(x)=\operatorname{sh}_{t+1}U(x)$ for $t\in\R$.

\emph{Step 2: injectivity.} For $S\in\mathcal C(\iota)$ put $K_S=S\cap\ell^{-1}0\in\mathcal C(\iota)$. By Step~1 for $U(0)=o$, Lemma~\ref{md:lem:relid}(4) for $\operatorname{sh}_1o\subseteq o$ and Lemma~\ref{md:lem:shiftcalc}(2), $1=\operatorname{rel}(o,\operatorname{sh}_1o)=\operatorname{rel}(\ell o,\ell\operatorname{sh}_1o)+\operatorname{rel}(K_o,\operatorname{sh}_1o)=\operatorname{rel}(\operatorname{sh}_1o,\operatorname{sh}_2o)+\operatorname{rel}(K_o,\operatorname{sh}_1o)=1+\operatorname{rel}(K_o,\operatorname{sh}_1o)$, so $K_o\subseteq\operatorname{sh}_1o$.

As $\operatorname{sh}_{-1}K_o\subseteq o$ is killed by $\ell$ (T3), $\operatorname{sh}_{-1}K_o\subseteq K_o$, and by induction on $n\ge1$, $K_o\subseteq\operatorname{sh}_no$: the case $n=1$ is shown, and $K_o\subseteq\operatorname{sh}_no$ implies $\operatorname{sh}_{-1}K_o\subseteq\operatorname{sh}_no$, hence, applying the lattice automorphism $\operatorname{sh}_1$ (T3), $K_o\subseteq\operatorname{sh}_{n+1}o$; so $K_o=0$ by Lemma~\ref{md:lem:latbasic}(2), and $K_{o^\iota}=0$.

For $A\in\mathcal L(\iota)$, $K_A\cap\operatorname{sh}_{-\varphi}o^\iota\subseteq\operatorname{sh}_{-\varphi}K_{o^\iota}=0$ (Lemma~\ref{md:lem:shiftcalc}(1)), so $\operatorname{rel}(K_A,0)=\operatorname{rel}(K_A,\operatorname{sh}_{-\varphi}o^\iota)\le\operatorname{rel}(A,\operatorname{sh}_{-\varphi}o^\iota)\to0$ by (T8), and $K_A=0$. For $S\in\mathcal C(\iota)$, $K_S\subseteq K_{S+o^\iota}=0$ (T4).

\emph{Step 3: $\ell S=\operatorname{sh}_1S$.} Let $\mathcal S(\iota)$ be the set of $S\in\mathcal C(\iota)$ with $\ell S=\operatorname{sh}_1S$. It contains $\operatorname{sh}_tU(x)$ (Step~1), and it is closed under $\oplus$, images by integer matrices (T3) and $S\cap t^{-1}S''$: by Lemma~\ref{md:lem:shiftcalc}(1), $\ell(S\cap t^{-1}S'')\subseteq\ell S\cap t^{-1}\ell S''=\operatorname{sh}_1(S\cap t^{-1}S'')$; conversely, if $y=\ell u$, $u\in S$, and $ty=\ell u''$, $u''\in S''$, then $tu-u''\in(tS+S'')\cap\ell^{-1}0=0$ by Step~2, so $u\in S\cap t^{-1}S''$.

Hence $\mathcal E(\iota)\subseteq\mathcal S(\iota)$. For $A\in\mathcal L(\iota)$ and $E\in\mathcal E(\iota)$, by Lemma~\ref{md:lem:rules}(3) and (T3), $\operatorname d(\ell A,\operatorname{sh}_1A)\le\operatorname d(\ell A,\ell E)+\operatorname d(\operatorname{sh}_1E,\operatorname{sh}_1A)\le2\operatorname d(A,E)$, so $A\in\mathcal S(\iota)$ by (Re3) and (C2).

For $S\in\mathcal C(\iota)$ and $n\in\N$, $S+\operatorname{sh}_no^\iota\in\mathcal L(\iota)$ (T4), so $\ell S+\operatorname{sh}_{n+1}o^\iota=\operatorname{sh}_1S+\operatorname{sh}_{n+1}o^\iota$; by Lemma~\ref{md:lem:latbasic}(2), $\ell S=\operatorname{sh}_1S$.

\emph{Step 4: general $q$.} By Step~3, $\ell^kS=\operatorname{sh}_kS$. Let $q=\pm\ell^kq'$ with $\ell\nmid q'$, $q'>0$, and $S\in\mathcal C(\iota)$. For $m\in\N$ there are $a,b\in\Z$ with $1=aq'+b\ell^m$, so $q'S\subseteq S\subseteq q'S+\ell^mS=q'S+\operatorname{sh}_mS$, and for $\varphi\ge0$, by Lemma~\ref{md:lem:latbasic}(1), Lemma~\ref{md:lem:relid}(1) and (T3),
\[
\begin{aligned}
 \operatorname{rel}(S,q'S+\operatorname{sh}_\varphi o^\iota)&\le\operatorname{rel}(\operatorname{sh}_mS,\operatorname{sh}_\varphi o^\iota)=\operatorname{rel}(S,\operatorname{sh}_{\varphi-m}o^\iota)\\
 &\le\operatorname{rel}(S+o^\iota,\operatorname{sh}_{\varphi-m}o^\iota)\longrightarrow0\qquad(m\to\infty)
\end{aligned}
\]
by (T4), (T8). So $S\subseteq q'S+\operatorname{sh}_\varphi o^\iota$ by (C2), $S\subseteq q'S$ by Lemma~\ref{md:lem:latbasic}(2), $q'S=S$, and $qS=\ell^kq'S=\ell^kS=\operatorname{sh}_kS$.
\end{proof}

\begin{proposition}[Action of $\mathcal G$]\label{md:prop:act}
There is an action of $\mathcal G$ on $T$ (Definition~\ref{md:def:lat}) with $hU(x)=U(hx)$ for $h\in\mathcal G$ and $x\in\mathcal P$.
\end{proposition}

\begin{proof}
\emph{Step 1: on $\mathcal L(\iota)$.} By (T1), Lemma~\ref{md:lem:Llim}, (P5), \eqref{md:eq:relind} and Lemma~\ref{md:lem:relid}(1), $\operatorname{ind}$ is a valuation on the lattice $(\mathcal L(\iota),\cap,+)$ (Definition~\ref{md:def:valued}) with $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$: $\operatorname{ind}(A+B)-\operatorname{ind}(B)=\operatorname{rel}(A,B)=\operatorname{ind}(A)-\operatorname{ind}(A\cap B)$.

Fix $h\in\mathcal G$ and let $\mathcal R_\iota=\{(E\langle\gamma_U\rangle,E^h\langle\gamma_U\rangle)\}$ over the expressions $E$ in $\iota$. By Lemma~\ref{md:lem:indE}, $E\cap E'=E\cap1^{-1}E'$ and (Re3), $\mathcal R_\iota$ satisfies (i)--(iii) of Lemma~\ref{md:lem:ext}, which gives $f_h=f_{h,\iota}:\mathcal L(\iota)\to\mathcal L(\iota)$ preserving $\operatorname{ind}$ and $\cap$, with $f_h(E\langle\gamma_U\rangle)=E^h\langle\gamma_U\rangle$; so $f_h$ preserves inclusion and
\[
 \operatorname{rel}(f_hA,f_hB)=\operatorname{ind}A-\operatorname{ind}(A\cap B)=\operatorname{rel}(A,B).
\]

On values of expressions, $f_h$ commutes with $\oplus$, with $(A,B')\mapsto tA+B'=[t\ 1](A\oplus B')$, with $A\cap t^{-1}B'$ and with $\operatorname{sh}_\varphi$ (which replaces the leaves $(x,t)$ by $(x,t+\varphi)$, by (T3), (T8)), and fixes $o^\iota=\bigoplus o$ (leaves $(0,0)$, $h0=0$).

These maps are $1$-Lipschitz in each argument (Lemma~\ref{md:lem:rules}, (T3)), so by density $f_h$ commutes with them on $\mathcal L$. As $(E^{h'})^h=E^{hh'}$, $f_{hh'}=f_hf_{h'}$ and $f_1=\mathrm{id}$ on expressions, hence on $\mathcal L$.

\emph{Step 2: on $\mathcal C(\iota)$.} For $S\in\mathcal C(\iota)$ and $\psi\in\R$ let $S_\psi=S+\operatorname{sh}_\psi o^\iota\in\mathcal L(\iota)$ (T4). Then $S_n=S_{n+1}+\operatorname{sh}_no^\iota$, so $f_h(S_n)=f_h(S_{n+1})+\operatorname{sh}_no^\iota$, and (T7) gives $hS\in\mathcal C(\iota)$ with $hS+\operatorname{sh}_no^\iota=f_h(S_n)$ $(n\in\N)$; it is unique by Lemma~\ref{md:lem:latbasic}(2), equals $f_hS$ for $S\in\mathcal L(\iota)$, and $hS+\operatorname{sh}_\psi o^\iota=f_h(S_n+\operatorname{sh}_\psi o^\iota)=f_h(S_\psi)$ for $\psi\le n$. Hence:
\begin{itemize}
\item $(hh')S=h(h'S)$, $1S=S$; so $h$ is a bijection of $\mathcal C(\iota)$.
\item By (T5) and Lemma~\ref{md:lem:relid}(1), $\operatorname{rel}(hS,hS')=\sup_n\operatorname{rel}(f_hS_n,f_hS'_n)=\sup_n\operatorname{rel}(S_n,S'_n)=\operatorname{rel}(S,S')$; so $h$ is an automorphism of the ordered set $\mathcal C(\iota)$ (C2), and it preserves greatest lower bounds.
\item $h(S+S')=hS+hS'$, $h(o^\iota)=o^\iota$, and for $t\in\Z^{\kappa\times\iota}$, $(tS)_n=tS_n+\operatorname{sh}_no^\kappa$, so $h(tS)=t\,hS$; $\oplus$ is a sum of images.
\item $\operatorname{sh}_\varphi S+\operatorname{sh}_\psi o^\iota=\operatorname{sh}_\varphi S_{\psi-\varphi}$, so $h\operatorname{sh}_\varphi S$ and $\operatorname{sh}_\varphi hS$ have the same truncations, and $h\operatorname{sh}_\varphi=\operatorname{sh}_\varphi h$.
\item For $S''\in\mathcal C(\kappa)$, $X_m=S_m\cap t^{-1}S''_m\in\mathcal L(\iota)$ decreases, and $S\cap t^{-1}S''$ is its greatest lower bound in $\mathcal C(\iota)$: it is a lower bound, and a lower bound $G$ satisfies $G\subseteq S_m$, $tG\subseteq S''_m$ for all $m$, so $G\subseteq S\cap t^{-1}S''$ by Lemma~\ref{md:lem:latbasic}(2). Since $hX_m=(hS)_m\cap t^{-1}(hS'')_m$ by Step~1, $h(S\cap t^{-1}S'')=hS\cap t^{-1}hS''$.
\end{itemize}
Finally $hU(x)=f_h(\gamma_U(x,0))=U(hx)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{md:inp:realD}]
Fix $\ell$. $\Delta_\ell$ is a rank functional by (Z6). By (F3) (dropping a column), (F2) and \eqref{md:eq:pairsym}, $\Delta_\ell(\mathfrak p(x,0;\vartheta))\ge\vartheta$ and $\Delta_\ell(\mathfrak p(0,x;\vartheta))=\vartheta+\Delta_\ell(\mathfrak p(x,0;-\vartheta))\ge\vartheta$; by (Z4) and Lemma~\ref{md:lem:Gpair}(3), both are at most $\vartheta+\Xi(\|x\|,\vartheta)$, and $\Xi(\|x\|,\vartheta)\to0$ $(\vartheta\to+\infty)$.

Theorem~\ref{md:thm:realf} gives a realization $(T_\ell,U)$ of $\Delta_\ell$. Then (U1) is (Re2), (U2) is (Re1), the realized steps exist and (U3) holds by Proposition~\ref{md:prop:St}(2)--(4), (U4) is Proposition~\ref{md:prop:rkid}, the scalar law is Proposition~\ref{md:prop:scal}, and the action is Proposition~\ref{md:prop:act}.

For (U5), $h$ preserves $o$, $\cap$ and $\operatorname{sh}$, and $h(e^\tau x)=e^\tau hx$, so $hS_\tau(x,\beta)=S_\tau(hx,\beta)$; as $h$ preserves greatest lower bounds, $h\operatorname{St}(x,\beta)=\operatorname{St}(hx,\beta)$.
\end{proof}

\subsection{The integral objects}\label{md:sss:int}
We construct the integral objects $\operatorname{loc}_\ell(S)$ of (RM2) from the local realization at $\ell$ (Proposition~\ref{md:prop:int}). Fix functional data with (Z1)--(Z7) (Theorem~\ref{md:thm:premodel}), a prime $\ell$ and $T=T_\ell$, $U$, $\operatorname{St}$ as in Proposition~\ref{md:inp:realD}; we write $\lambda=\lambda_\Q$, $\operatorname{Pure}(\iota)$ for the pure objects of $T$ with the valuation $\lambda_T$ (Proposition~\ref{md:inp:latcalc}(P2)) and $\operatorname d$ for the metrics of $\lambda$ on $\mathcal D_\Q(\iota)$ and of $\lambda_T$ on $\operatorname{Pure}(\iota)$.

In $\mathcal M_\Q$ we use rank--nullity: for $S\in\mathcal D_\Q(\iota)$ and $t\in\Q^{\kappa\times\iota}$, by (C5) with $B'=0$ and Lemma~\ref{c0:lem:lambda}(2),
\begin{equation}\label{md:eq:rn}
 \lambda(tS)=\operatorname{rel}_\Q(S,t^{-1}0)=\lambda(S)-\lambda(S\cap t^{-1}0).
\end{equation}

A \emph{description} with target $\iota$ is a quadruple $\delta=(v,a,k,p)$ with $v\in\Z^{\mu\times\kappa}$, $a=(a_i)_{i\in\kappa}$, $a_i=(x_i,\beta_i)\in\mathcal P\times\R$, $k\in\Z^{\nu\times\mu}$ and $p\in\Z^{\iota\times\mu}$. Put
\[
 \begin{gathered}
 Y_\Q(\delta)=\sum_iv_{\cdot i}F(x_i)_{\beta_i},\qquad \operatorname{ev}_\Q(\delta)=p\bigl(Y_\Q(\delta)\cap k^{-1}0\bigr)\in\mathcal D_\Q(\iota),\\
 Y_T(\delta)=\sum_iv_{\cdot i}\operatorname{St}(x_i,\beta_i),\qquad \operatorname{ev}_T(\delta)=\operatorname{sat}\,p\bigl(Y_T(\delta)\cap k^{-1}0\bigr)\in\operatorname{Pure}(\iota).
 \end{gathered}
\]
Here $Y_T(\delta)\subseteq o^\mu$ (as $\operatorname{St}(x,\beta)\subseteq o$ and $v$ is an integer matrix) and $p(Y_T\cap k^{-1}0)\in\mathcal C(\iota)$ by (T1), so the saturation exists by (P1). For $t\in\Z^{\iota'\times\iota}$ let $t\delta=(v,a,k,tp)$; for $\delta'=(v',a',k',p')$ with target $\iota$ let $\delta\sqcap\delta'$ have the block diagonal matrix $v\oplus v'$, indices $a\sqcup a'$, the matrix $\left(\begin{smallmatrix}k&0\\0&k'\\p&-p'\end{smallmatrix}\right)$ and the projection $(p\ \ 0)$.

\begin{lemma}\label{md:lem:desc}
Let $\delta,\delta'$ be descriptions with target $\iota$ and $t\in\Z^{\iota'\times\iota}$.
\begin{enumerate}
\item $\lambda_T(\operatorname{ev}_T\delta)=\lambda(\operatorname{ev}_\Q\delta)$.
\item $\operatorname{ev}_\Q(\delta\sqcap\delta')=\operatorname{ev}_\Q\delta\cap\operatorname{ev}_\Q\delta'$ and $\operatorname{ev}_T(\delta\sqcap\delta')=\operatorname{ev}_T\delta\cap\operatorname{ev}_T\delta'$.
\item $\operatorname{ev}_\Q(t\delta)=t\operatorname{ev}_\Q\delta$ and $\operatorname{ev}_T(t\delta)=\operatorname{sat}(t\operatorname{ev}_T\delta)$.
\item The set $\{\operatorname{ev}_\Q\delta\}$ of objects with a description with target $\iota$ contains $\mathrm{St}_\Q(\iota)$; in particular it is dense in $\mathcal D_\Q(\iota)$.
\item For $h\in\mathcal G$ and $h\delta=(v,(hx_i,\beta_i)_i,k,p)$: $\lambda(\operatorname{ev}_\Q h\delta)=\lambda(\operatorname{ev}_\Q\delta)$, $h(\delta\sqcap\delta')=h\delta\sqcap h\delta'$, $h(t\delta)=t(h\delta)$, and $h\operatorname{ev}_T\delta=\operatorname{ev}_T(h\delta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $Y=Y_T(\delta)$, $Z=Y\cap k^{-1}0$ and $(k;p)$ for the block matrix $\left(\begin{smallmatrix}k\\p\end{smallmatrix}\right)$, so that $Z\cap p^{-1}0=Y\cap(k;p)^{-1}0$. By (P3) for $(Y,k)$, $(Z,p)$ and $(Y,(k;p))$,
\[
 \begin{gathered}\lambda_T(\operatorname{sat}Y)=\lambda_T(\operatorname{sat}kY)+\lambda_T(\operatorname{sat}Z),\qquad \lambda_T(\operatorname{sat}Z)=\lambda_T(\operatorname{sat}pZ)+\lambda_T(\operatorname{sat}(Z\cap p^{-1}0)),\\ \lambda_T(\operatorname{sat}Y)=\lambda_T(\operatorname{sat}(k;p)Y)+\lambda_T(\operatorname{sat}(Z\cap p^{-1}0))\end{gathered},
\]
hence $\lambda_T(\operatorname{ev}_T\delta)=\lambda_T(\operatorname{sat}(k;p)Y)-\lambda_T(\operatorname{sat}kY)$. Since $kY=\sum_i(kv)_{\cdot i}\operatorname{St}(x_i,\beta_i)$ and likewise for $(k;p)$, (U4) gives $\lambda_T(\operatorname{ev}_T\delta)=\lambda((k;p)Y_\Q)-\lambda(kY_\Q)$ with $Y_\Q=Y_\Q(\delta)$, and the same three identities in $\mathcal M_\Q$, from \eqref{md:eq:rn}, give $\lambda(\operatorname{ev}_\Q\delta)=\lambda((k;p)Y_\Q)-\lambda(kY_\Q)$.

(2) The sum for $v\oplus v'$ is $Y\oplus Y'$. An element $(y,y')\in Y\oplus Y'$ lies in the kernel of the matrix of $\delta\sqcap\delta'$ iff $ky=0$, $k'y'=0$ and $py=p'y'$; its image is $py$. Hence the value is $p(Y\cap k^{-1}0)\cap p'(Y'\cap k'^{-1}0)$, in every module and for both $Y_\Q$ and $Y_T$. In $T$, (P4) gives $\operatorname{sat}(A\cap A')=\operatorname{sat}A\cap\operatorname{sat}A'$.

(3) The first identity is the definition; the second is (P4): $\operatorname{sat}(t\,pZ)=\operatorname{sat}(t\operatorname{sat}pZ)$.

(4) Let $\mathcal E(\iota)$ be the set of values $\operatorname{ev}_\Q\delta$ with target $\iota$. By (Z1), $W_\Q=F(0)_0$ and $0=F(0)_1$ are in $\mathcal U_\Q$, and $U=F(x)_\beta\in\mathcal E(\{1\})$ via $(1,(x,\beta),\varnothing,1)$; $0\in\mathcal E(\iota)$ via $p=0$. $\mathcal E$ is closed under $\cap$ by (2), and under $+$ by $(v\oplus v',a\sqcup a',k\oplus k',(p\ \ p'))$.

For $t\in\Q^{\iota'\times\iota}$ write $t=c^{-1}t'$ with $t'$ integer and $0\ne c\in\Z$; since the objects are $\Q$-subspaces, $tA=t'A$ and $t^{-1}B=t'^{-1}B$. Thus $\mathcal E$ is closed under images by (3), and under preimages: for $B=\operatorname{ev}_\Q(v,a,k,p)$ with target $\iota'$, $t'^{-1}B$ is the value of the description with the matrix $v\oplus1_\iota$, indices $a$ followed by $|\iota|$ copies of $(0,0)$ (so that the second summand is $W_\Q^\iota$), the matrix $\left(\begin{smallmatrix}k&0\\p&-t'\end{smallmatrix}\right)$ and the projection $(0\ \ 1_\iota)$. Hence $\mathrm{St}_\Q(\iota)\subseteq\mathcal E(\iota)$, which is dense by (Z3).

(5) In the proof of (1), $\lambda(\operatorname{ev}_\Q\delta)=\lambda((k;p)Y_\Q)-\lambda(kY_\Q)$, where $(k;p)Y_\Q(\delta)$ and $kY_\Q(\delta)$ are sums $\sum_i v'_{\cdot i}F(x_i)_{\beta_i}$ with integer $v'$; so the first identity is (Z5). The next two hold by definition.

On $T$, $h$ commutes with sums, integer images and objects $A\cap k^{-1}0$ (Definition~\ref{md:def:lat}), maps pure objects to pure objects and preserves inclusion, hence commutes with $\operatorname{sat}$; and $h\operatorname{St}(x,\beta)=\operatorname{St}(hx,\beta)$ by (U5).
\end{proof}

\begin{lemma}\label{md:lem:actQ}
There is a unique action of $\mathcal G$ on $\mathcal M_\Q$ by automorphisms $(h_\iota)_\iota$ preserving normalized length (Definition~\ref{c0:def:filtered}(3)), with $(hh')_\iota=h_\iota h'_\iota$, $1_\iota=\mathrm{id}$, such that $h_{\{1\}}F(x)_b=F(hx)_b$ for $x\in\mathcal P$, $b\in\R$. It satisfies $h_\iota\operatorname{ev}_\Q\delta=\operatorname{ev}_\Q(h\delta)$ for every description $\delta$ with target $\iota$.
\end{lemma}

\begin{proof}
Fix $h$ and $\iota$, and let $\mathcal R_\iota=\{(\operatorname{ev}_\Q\delta,\operatorname{ev}_\Q h\delta)\}$. By Lemma~\ref{md:lem:desc}(2), (4), (5), $\mathcal R_\iota$ satisfies (i)--(iii) of Lemma~\ref{md:lem:ext} for $\lambda$ on $\mathcal D_\Q(\iota)$ (by Lemma~\ref{c0:lem:lambda}, $\lambda$ is a valuation with $\operatorname d(A,B)=\operatorname{rel}_\Q(A,B)+\operatorname{rel}_\Q(B,A)$).

Lemma~\ref{md:lem:ext} gives a map $h_\iota$ with $h_\iota\operatorname{ev}_\Q\delta=\operatorname{ev}_\Q h\delta$, $\lambda\circ h_\iota=\lambda$ and $h_\iota(A\cap B)=h_\iota A\cap h_\iota B$; hence $\operatorname d(h_\iota A,h_\iota B)=\lambda(A)+\lambda(B)-2\lambda(A\cap B)=\operatorname d(A,B)$ by Lemma~\ref{md:lem:valued}(1), and $h_\iota$ is monotone.

The maps $(A,B)\mapsto A+B$, $A\mapsto tA$ and $A\mapsto t^{-1}B$ ($t$ over $\Q$) are $1$-Lipschitz in each argument: for $+$ by Lemma~\ref{md:lem:valued}(2) for the order-reversed lattice, for images by Lemma~\ref{c0:lem:lambda}(4), and for preimages since, by (C3), (C5) and $tt^{-1}A\subseteq A$, $\operatorname{rel}_\Q(t^{-1}A,t^{-1}B)=\operatorname{rel}_\Q(t^{-1}A,t^{-1}(A\cap B))=\operatorname{rel}_\Q(tt^{-1}A+A\cap B,A\cap B)\le\operatorname{rel}_\Q(A,B)$.

On described objects, $h_\iota$ commutes with $+$, images and preimages, as the descriptions of $A+B$, $tA$ and $t^{-1}B$ in the proof of Lemma~\ref{md:lem:desc}(4) are compatible with $\delta\mapsto h\delta$; by density (Lemma~\ref{md:lem:desc}(4)) and continuity, $h_\iota$ commutes with them everywhere.

By (Z5) with $v'=(1)$, $\lambda(F(h0)_0)=\lambda(F(0)_0)=1$, so $F(h0)_0=W_\Q$ by Lemma~\ref{c0:lem:lambda}(3); hence the indices $(0,0)$ in these descriptions may be kept under $\delta\mapsto h\delta$.

Likewise $(hh')_\iota=h_\iota h'_\iota$ and $1_\iota=\mathrm{id}$, as both sides agree on described objects. So $h_\iota$ is bijective with inverse $(h^{-1})_\iota$; $h_\iota(0)=0$ and $h_\iota(W_\Q^\iota)=W_\Q^\iota$, as $\lambda$ is preserved and strictly monotone (Lemma~\ref{c0:lem:lambda}(3)); and $h_{\{1\}}F(x)_b=F(hx)_b$ for the description $((1),(x,b),\varnothing,(1))$.

Uniqueness: an automorphism preserving normalized length is an isometry for $\operatorname d$ and commutes with the operations generating $\mathrm{St}_\Q(\iota)$ from $\mathcal U_\Q$, so it is determined by its values on $\mathcal U_\Q$, by (Z3).
\end{proof}

\begin{proposition}\label{md:prop:int}
There is a unique map $\operatorname{loc}_\ell:\mathcal D_\Q(\iota)\to\operatorname{Pure}(\iota)$ with $\operatorname d(\operatorname{loc}_\ell S,\operatorname{loc}_\ell S')\le\operatorname d(S,S')$ and $\operatorname{loc}_\ell(\operatorname{ev}_\Q\delta)=\operatorname{ev}_T\delta$ for every description $\delta$. For $S,S_1\in\mathcal D_\Q(\iota)$, $S'\in\mathcal D_\Q(\kappa)$, $t\in\Z^{\kappa\times\iota}$, $0\ne q\in\Z$, $x\in\mathcal P$, $\beta\in\R$ and $h\in\mathcal G$:
\begin{enumerate}
\item $\lambda_T(\operatorname{loc}_\ell S)=\lambda(S)$; $\operatorname{loc}_\ell(S\cap S_1)=\operatorname{loc}_\ell S\cap\operatorname{loc}_\ell S_1$; $\operatorname{loc}_\ell$ is monotone; $\operatorname{loc}_\ell(F(x)_\beta)=\operatorname{St}(x,\beta)$;
\item $\operatorname{loc}_\ell(tS)=\operatorname{sat}(t\operatorname{loc}_\ell S)\supseteq t\operatorname{loc}_\ell S$;
\item $\operatorname{loc}_\ell(S\cap t^{-1}S')=\operatorname{loc}_\ell S\cap t^{-1}\operatorname{loc}_\ell S'$;
\item $\operatorname{loc}_\ell(W_\Q^\iota)=o^\iota$, $\operatorname{loc}_\ell(0)=0$ and $\operatorname{loc}_\ell(S\oplus S')=\operatorname{loc}_\ell S\oplus\operatorname{loc}_\ell S'$;
\item $\operatorname{rel}_T(\operatorname{loc}_\ell S,q\operatorname{loc}_\ell S)=v_\ell(q)\lambda(S)$;
\item $\operatorname{loc}_\ell(h_\iota S)=h\operatorname{loc}_\ell(S)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathcal R_\iota=\{(\operatorname{ev}_\Q\delta,\operatorname{ev}_T\delta)\}$. By Lemma~\ref{md:lem:desc}(1), (2), (4), $\mathcal R_\iota$ satisfies (i)--(iii) of Lemma~\ref{md:lem:ext} for the valuations $\lambda$ on $\mathcal D_\Q(\iota)$ and $\lambda_T$ on $\operatorname{Pure}(\iota)$.

Lemma~\ref{md:lem:ext} gives $\operatorname{loc}_\ell$, unique, with $\lambda_T\circ\operatorname{loc}_\ell=\lambda$ and $\operatorname{loc}_\ell(S\cap S_1)=\operatorname{loc}_\ell S\cap\operatorname{loc}_\ell S_1$; the latter gives monotonicity.

For $\delta=((1),(x,\beta),\varnothing,(1))$, $\operatorname{ev}_\Q\delta=F(x)_\beta$ and $\operatorname{ev}_T\delta=\operatorname{sat}\operatorname{St}(x,\beta)=\operatorname{St}(x,\beta)$ by (U3). This proves (1).

(2) The maps $S\mapsto\operatorname{loc}_\ell(tS)$ and $S\mapsto\operatorname{sat}(t\operatorname{loc}_\ell S)$ are $1$-Lipschitz: $\operatorname d(tS,tS_1)\le\operatorname d(S,S_1)$ by Lemma~\ref{c0:lem:lambda}(4), and $X\mapsto\operatorname{sat}(tX)$ is monotone on $\operatorname{Pure}(\iota)$ with, for $X\subseteq X'$, by (P3) and $\operatorname{sat}(X\cap t^{-1}0)\subseteq\operatorname{sat}(X'\cap t^{-1}0)$,
\[
 \begin{aligned}\lambda_T(\operatorname{sat}tX')-\lambda_T(\operatorname{sat}tX)&=\lambda_T(X')-\lambda_T(X)-\bigl(\lambda_T(\operatorname{sat}(X'\cap t^{-1}0))-\lambda_T(\operatorname{sat}(X\cap t^{-1}0))\bigr)\\&\le\lambda_T(X')-\lambda_T(X);\end{aligned}
\]
applied to $X\wedge X'\subseteq X\vee X'$ this gives $\operatorname d(\operatorname{sat}tX,\operatorname{sat}tX')\le\operatorname d(X,X')$, as in Lemma~\ref{md:lem:valued}(4). By Lemma~\ref{md:lem:desc}(3) the two maps agree on the dense set of described objects, hence everywhere.

(3) Put
\[
 X=\operatorname{loc}_\ell(S\cap t^{-1}S'),\qquad Y=\operatorname{loc}_\ell S\cap t^{-1}\operatorname{loc}_\ell S'\in\mathcal C(\iota),\qquad Y\subseteq o^\iota.
\]
By (1), (2), $X\subseteq\operatorname{loc}_\ell S$ and
\[
 tX\subseteq\operatorname{loc}_\ell(t(S\cap t^{-1}S'))\subseteq\operatorname{loc}_\ell S',
\]
so $X\subseteq Y\subseteq\operatorname{sat}Y$.

Since $t(A\cap t^{-1}B)=tA\cap B$ for modules, $tY=t\operatorname{loc}_\ell S\cap\operatorname{loc}_\ell S'$ and $Y\cap t^{-1}0=\operatorname{loc}_\ell S\cap t^{-1}0$. By (P3) for $(Y,t)$ and $(\operatorname{loc}_\ell S,t)$, (P4), (1) and (2),
\[
 \begin{aligned}
 \lambda_T(\operatorname{sat}Y)&=\lambda_T\bigl(\operatorname{sat}(t\operatorname{loc}_\ell S)\cap\operatorname{loc}_\ell S'\bigr)+\lambda_T(\operatorname{loc}_\ell S)-\lambda_T(\operatorname{sat}(t\operatorname{loc}_\ell S))\\
 &=\lambda(tS\cap S')+\lambda(S)-\lambda(tS)=\lambda(S\cap t^{-1}S'),
 \end{aligned}
\]
the last step by \eqref{md:eq:rn} for $S\cap t^{-1}S'$ and for $S$, as $t(S\cap t^{-1}S')=tS\cap S'$. Hence $\lambda_T(X)=\lambda_T(\operatorname{sat}Y)$ by (1), and $X=\operatorname{sat}Y\supseteq Y$ by strict monotonicity (P2). So $X=Y$.

(4) $o^\iota$ is pure and $\operatorname{loc}_\ell(W_\Q^\iota)\subseteq o^\iota$, with $\lambda_T(o^\iota)=|\iota|=\lambda(W_\Q^\iota)$ by (P1) and Lemma~\ref{c0:lem:lambda}(5); so they are equal by (P2). Likewise $0\subseteq\operatorname{loc}_\ell(0)$ with $\lambda_T$ equal to $0$ (the object $0$ is pure, proof of Lemma~\ref{md:lem:St0}).

With the projections $\pi_1,\pi_2$ of $\iota\sqcup\kappa$, $S\oplus S'=W_\Q^{\iota\sqcup\kappa}\cap\pi_1^{-1}S\cap\pi_2^{-1}S'$, and (3) twice gives $\operatorname{loc}_\ell(S\oplus S')=o^{\iota\sqcup\kappa}\cap\pi_1^{-1}\operatorname{loc}_\ell S\cap\pi_2^{-1}\operatorname{loc}_\ell S'=\operatorname{loc}_\ell S\oplus\operatorname{loc}_\ell S'$, as $\operatorname{loc}_\ell S\subseteq o^\iota$, $\operatorname{loc}_\ell S'\subseteq o^\kappa$.

(5) By the scalar law, $q\operatorname{loc}_\ell S=\operatorname{sh}_{v_\ell(q)}\operatorname{loc}_\ell S$; by Lemma~\ref{md:lem:latbasic}(3), (P1) and (1),
\[
 \operatorname{rel}_T(\operatorname{loc}_\ell S,\operatorname{sh}_{v_\ell(q)}\operatorname{loc}_\ell S)=v_\ell(q)\lambda_T(\operatorname{loc}_\ell S)=v_\ell(q)\lambda(S).
\]

(6) Both $S\mapsto\operatorname{loc}_\ell(h_\iota S)$ and $S\mapsto h\operatorname{loc}_\ell S$ are $1$-Lipschitz, since $h_\iota$ preserves $\operatorname{rel}_\Q$, and $h$ preserves $\lambda_T$, $+$, $\cap$ and commutes with $\operatorname{sat}$ on pure objects (the remark after Definition~\ref{md:def:lat} and the proof of Lemma~\ref{md:lem:desc}(5)), hence preserves the metric of $\lambda_T$ on $\operatorname{Pure}(\iota)$.

By Lemmas~\ref{md:lem:desc}(5) and~\ref{md:lem:actQ} they agree on described objects, hence everywhere by Lemma~\ref{md:lem:desc}(4).
\end{proof}

\begin{corollary}\label{md:cor:RM2}
For every prime $\ell$, $(W_\ell,\mathcal D_\ell,\operatorname{rel}_\ell,o_\ell,\operatorname{loc}_\ell)=(W,\mathcal D,\operatorname{rel},o,\operatorname{loc}_\ell)$ of $T_\ell$ and Proposition~\ref{md:prop:int} satisfy (RM2) of Definition~\ref{c0:def:ratmodel}.

Moreover $o_\ell=\operatorname{loc}_\ell(W_\Q)$, the objects $\operatorname{loc}_\ell(S)$ and $o_\ell^\iota$ lie in $\mathcal C_\ell(\iota)$, multiplication by $\ell$ is the bijection $\operatorname{sh}_1$ of $\mathcal C_\ell(\iota)$, and the action of $\mathcal G$ on $T_\ell$ satisfies $h\operatorname{loc}_\ell(S)=\operatorname{loc}_\ell(h_\iota S)$.
\end{corollary}

\begin{proof}
$(W,\mathcal D,\operatorname{rel})$ satisfies (C1)--(C6) over $\Z$ by Definition~\ref{md:def:lat}. The conditions of (RM2) are: monotonicity of $\operatorname{loc}_\ell$, Proposition~\ref{md:prop:int}(1); $\operatorname{loc}_\ell(S\oplus S')=\operatorname{loc}_\ell S\oplus\operatorname{loc}_\ell S'$, (4); $t\operatorname{loc}_\ell S\subseteq\operatorname{sat}(t\operatorname{loc}_\ell S)=\operatorname{loc}_\ell(tS)$, (2); $\operatorname{loc}_\ell(S\cap t^{-1}S')=\operatorname{loc}_\ell S\cap t^{-1}\operatorname{loc}_\ell S'$, (3); and $\operatorname{rel}_\ell(\operatorname{loc}_\ell S,q\operatorname{loc}_\ell S)=v_\ell(q)\lambda_\Q(S)$, (5).

Further, (4) for $\iota=\{1\}$ gives $o_\ell=o=\operatorname{loc}_\ell(W_\Q)$; $\operatorname{loc}_\ell(S)\in\operatorname{Pure}(\iota)\subseteq\mathcal C_\ell(\iota)$ by the definition of pure objects, and $o_\ell^\iota\in\mathcal C_\ell(\iota)$ by (T1).

By the scalar law at $\ell$, $\ell A=\operatorname{sh}_{v_\ell(\ell)}A=\operatorname{sh}_1A$ for $A\in\mathcal C_\ell(\iota)$, and by (T3), $\operatorname{sh}_1\operatorname{sh}_{-1}=\operatorname{sh}_{-1}\operatorname{sh}_1=\operatorname{sh}_0=\mathrm{id}$ on $\mathcal C_\ell(\iota)$, so $\operatorname{sh}_1$ is a bijection of $\mathcal C_\ell(\iota)$. Finally $h\operatorname{loc}_\ell(S)=\operatorname{loc}_\ell(h_\iota S)$ is (6).
\end{proof}

\subsection{The column bound}\label{md:sss:col}
We derive the column bound of Definition~\ref{c0:def:ratmodel} from the star inequality (Z4) (Proposition~\ref{md:prop:col}). We keep the notation of \S\ref{md:sss:int}, with $\operatorname{loc}_\ell$ from Proposition~\ref{md:prop:int}, and we use the modular law $(A+Y)\cap C=(A\cap C)+Y$ for submodules with $Y\subseteq C$.

Let $U_j=F(x_j)_{\eta_j}\in\mathcal U_\Q$ $(1\le j\le r)$, $S_0=U_1\oplus\dots\oplus U_r$, $v_1,\dots,v_s\in\Z^r$ with $S_i=S_{i-1}+v_iW_\Q$ and $S_s=W_\Q^r$, $u_j=\lambda(U_j)$, $b_i=\lambda(S_i)-\lambda(S_{i-1})$, $M=[1_r\,|\,v_1\cdots v_s]$ and $\sigma=(u_1,\dots,u_r,b_1,\dots,b_s)$. For a prime $\ell$ put $L_i=\operatorname{loc}_\ell(S_i)$, $V_i=v_io$ and, for $\vartheta\ge0$,
\[
 \Sigma_\ell=\sum_{i=1}^s\operatorname{rel}_\ell(L_i,L_{i-1}+V_i),\qquad \Sigma_\ell(\vartheta)=\sum_{i=1}^s\operatorname{rel}_\ell(L_i,L_{i-1}+V_i+\operatorname{sh}_\vartheta o^r).
\]
The $L_i$ are pure and increasing, and $V_i=v_i\operatorname{loc}_\ell(W_\Q)\subseteq\operatorname{loc}_\ell(v_iW_\Q)\subseteq L_i$ by Proposition~\ref{md:prop:int}(1), (2), (4). By (T5), (C5) with the identity matrix and Lemma~\ref{md:lem:latbasic}(1), $\Sigma_\ell(\vartheta)$ is increasing in $\vartheta$ and
\begin{equation}\label{md:eq:Sigmalim}
 \Sigma_\ell=\lim_{\vartheta\to\infty}\Sigma_\ell(\vartheta).
\end{equation}

\begin{lemma}[Telescoping]\label{md:lem:tele}
Let $\vartheta\ge0$,
\[
 N=L_0+\sum_{i=1}^s\operatorname{sh}_{\vartheta i}V_i+\operatorname{sh}_{\vartheta(s+1)}o^r,
\]
and $B\in\mathcal D_\ell(r)$ with $\operatorname{sh}_{\vartheta i}L_i\subseteq B$ for $0\le i\le s$. Then $\Sigma_\ell(\vartheta)\le\operatorname{rel}_\ell(B,N)$.
\end{lemma}

\begin{proof}
Put $A_k=N+\sum_{m=0}^k\operatorname{sh}_{\vartheta m}L_m$ $(0\le k\le s)$, an increasing sequence with $A_0=N$, and $R_i=L_{i-1}+\operatorname{sh}_{\vartheta i}V_i+\operatorname{sh}_{\vartheta(i+1)}o^r$. By (T3), $\operatorname{rel}_\ell(L_i,L_{i-1}+V_i+\operatorname{sh}_\vartheta o^r)=\operatorname{rel}_\ell(X,X'+Y)$ with $X=\operatorname{sh}_{\vartheta i}L_i$, $X'=\operatorname{sh}_{\vartheta i}L_{i-1}$,
\[
 Y=\operatorname{sh}_{\vartheta i}V_i+\operatorname{sh}_{\vartheta(i+1)}o^r\subseteq\operatorname{sh}_{\vartheta i}o^r.
\]

By purity, $L_{i-1}\cap\operatorname{sh}_{\vartheta i}o^r=X'$, so the modular law gives $R_i\cap\operatorname{sh}_{\vartheta i}o^r=X'+Y$; as $X\subseteq\operatorname{sh}_{\vartheta i}o^r$, $X\cap R_i=X\cap(X'+Y)$, and by (C3) $\operatorname{rel}_\ell(X,X'+Y)=\operatorname{rel}_\ell(X,R_i)$.

We show $A_{i-1}\subseteq R_i$. Since $\operatorname{sh}_aZ\subseteq\operatorname{sh}_{a'}Z$ for $a\ge a'$ (T3): $L_0\subseteq L_{i-1}$; $\operatorname{sh}_{\vartheta m}L_m\subseteq L_m\subseteq L_{i-1}$ and $\operatorname{sh}_{\vartheta m}V_m\subseteq V_m\subseteq L_{i-1}$ for $m\le i-1$; $\operatorname{sh}_{\vartheta i}V_i\subseteq R_i$ is a summand of $R_i$; $\operatorname{sh}_{\vartheta m}V_m\subseteq\operatorname{sh}_{\vartheta m}o^r\subseteq\operatorname{sh}_{\vartheta(i+1)}o^r$ for $m\ge i+1$, and $\operatorname{sh}_{\vartheta(s+1)}o^r\subseteq\operatorname{sh}_{\vartheta(i+1)}o^r$. Also $X\subseteq A_i$. By Lemma~\ref{md:lem:latbasic}(1),
\[
 \operatorname{rel}_\ell(X,R_i)\le\operatorname{rel}_\ell(X,A_{i-1})\le\operatorname{rel}_\ell(A_i,A_{i-1}).
\]
Summing, by (C4), $\Sigma_\ell(\vartheta)\le\operatorname{rel}_\ell(A_s,A_0)$. Finally $A_s\subseteq N+B$, so by Lemma~\ref{md:lem:latbasic}(1) and (C5),
\[
 \operatorname{rel}_\ell(A_s,N)\le\operatorname{rel}_\ell(N+B,N)=\operatorname{rel}_\ell(B,N).
\]
\end{proof}

\begin{lemma}[The lattice of a configuration]\label{md:lem:Bs}
Let $\mathfrak s=(v,x,\beta)$ be admissible with $v\in\Z^{\rho\times\kappa}$. The objects $X_a=\operatorname{loc}_\ell(S^F_{\mathfrak s}(a))$ $(a\in\R)$ form a decreasing family of pure objects, the least upper bound $B_{\mathfrak s}$ of $\{\operatorname{sh}_{-a}X_a:a\in\R\}$ in $\mathcal C_\ell(\rho)$ exists, $B_{\mathfrak s}\in\mathcal L_\ell(\rho)$, $\Lambda_{\mathfrak s}\subseteq B_{\mathfrak s}$ and
\[
 \operatorname{rel}_\ell(B_{\mathfrak s},\Lambda_{\mathfrak s})=J(\mathfrak s)-\Delta_\ell(\mathfrak s).
\]
\end{lemma}

\begin{proof}
$X_a$ is pure and decreasing by Proposition~\ref{md:prop:int}(1), with $\lambda_T(X_a)=\lambda(S^F_{\mathfrak s}(a))$; by (Z2) the function $a\mapsto\lambda_T(X_a)-|\rho|\mathbf 1_{a<0}$ is integrable with integral $J(\mathfrak s)$. By (P6), $B_{\mathfrak s}$ exists, $B_{\mathfrak s}\in\mathcal L_\ell(\rho)$ and $\operatorname{ind}(B_{\mathfrak s})=J(\mathfrak s)$.

Fix $i\in\kappa$ and $a\in\R$. By Proposition~\ref{md:prop:int}(1), (2), $\operatorname{St}(x_i,a)=\operatorname{loc}_\ell(F(x_i)_a)$ and
\[
 v_{\cdot i}\operatorname{St}(x_i,a)\subseteq\operatorname{loc}_\ell(v_{\cdot i}F(x_i)_a)\subseteq\operatorname{loc}_\ell\bigl(S^F_{\mathfrak s}(a+\beta_i)\bigr)=X_{a+\beta_i},
\]
so, by (T3), $v_{\cdot i}\operatorname{sh}_{-a}\operatorname{St}(x_i,a)=\operatorname{sh}_{\beta_i}\operatorname{sh}_{-(a+\beta_i)}(v_{\cdot i}\operatorname{St}(x_i,a))\subseteq\operatorname{sh}_{\beta_i}B_{\mathfrak s}$. Hence $U(x_i)\cap v_{\cdot i}^{-1}\operatorname{sh}_{\beta_i}B_{\mathfrak s}$, which lies in $\mathcal C_\ell(\{1\})$ by (T1), is an upper bound of $\{\operatorname{sh}_{-a}\operatorname{St}(x_i,a)\}$, and by (U3) it contains $U(x_i)$.

Thus
\[
 v_{\cdot i}U(x_i)\subseteq\operatorname{sh}_{\beta_i}B_{\mathfrak s},\qquad v_{\cdot i}\operatorname{sh}_{-\beta_i}U(x_i)\subseteq B_{\mathfrak s}.
\]
Summing over $i$, $\Lambda_{\mathfrak s}\subseteq B_{\mathfrak s}$. By (P5) and (U1),
\[
 \operatorname{rel}_\ell(B_{\mathfrak s},\Lambda_{\mathfrak s})=\operatorname{ind}(B_{\mathfrak s})-\operatorname{ind}(\Lambda_{\mathfrak s})=J(\mathfrak s)-\Delta_\ell(\mathfrak s).
\]
\end{proof}

For $\vartheta>0$ and $\tau\in\R$ let $\mathfrak s_\tau$ be the admissible configuration with the matrix $M$, the points $e^\tau x_j$ with shifts $-e^\tau\eta_j$ in the columns $j\le r$, and the point $0$ with shift $-\vartheta i$ in the column of $v_i$. By (Z1),
\begin{equation}\label{md:eq:su}
 S^F_{\mathfrak s_\tau}(a)=\bigoplus_{j=1}^rF(x_j)_{\eta_j+ae^{-\tau}}+\sum_{i:\,a\le-\vartheta i}v_iW_\Q .
\end{equation}

\begin{lemma}\label{md:lem:su}
Let $\vartheta>0$, $\tau\in\R$ and $N$ as in Lemma~\ref{md:lem:tele}.
\begin{enumerate}
\item $S_k\subseteq S^F_{\mathfrak s_\tau}(a)$ for $0\le k\le s$ and $a\le-\vartheta k$, $a\le0$.
\item $\Sigma_\ell(\vartheta)\le J(\mathfrak s_\tau)-\Delta_\ell(\mathfrak s_\tau)+\operatorname{err}_\ell(\tau)$, where
\[
 \operatorname{err}_\ell(\tau)=\sum_{j=1}^r\operatorname{rel}_\ell\bigl(o\cap\operatorname{sh}_{e^\tau\eta_j}U(e^\tau x_j),\ \operatorname{St}(x_j,\eta_j)+\operatorname{sh}_{\vartheta(s+1)}o\bigr)\to0\qquad(\tau\to\infty).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $a\le0$, $F(x_j)_{\eta_j+ae^{-\tau}}\supseteq F(x_j)_{\eta_j}=U_j$, and $a\le-\vartheta k$ gives $a\le-\vartheta i$ for $i\le k$; by \eqref{md:eq:su}, $S_k=S_0+\sum_{i\le k}v_iW_\Q\subseteq S^F_{\mathfrak s_\tau}(a)$.

(2) Let $B=B_{\mathfrak s_\tau}\cap o^r$. For $0\le k\le s$, by (1) with $a=-\vartheta k$ and monotonicity, $\operatorname{sh}_{\vartheta k}L_k\subseteq\operatorname{sh}_{-a}X_a\subseteq B_{\mathfrak s_\tau}$, and $\operatorname{sh}_{\vartheta k}L_k\subseteq o^r$. By Lemma~\ref{md:lem:tele} and the triangle inequality (Lemma~\ref{md:lem:latbasic}(1)), with $\Lambda=\Lambda_{\mathfrak s_\tau}$,
\[
 \Sigma_\ell(\vartheta)\le\operatorname{rel}_\ell(B,N)\le\operatorname{rel}_\ell(B,\Lambda\cap o^r)+\operatorname{rel}_\ell(\Lambda\cap o^r,N).
\]
By (C3) twice and Lemma~\ref{md:lem:latbasic}(1), $\operatorname{rel}_\ell(B,\Lambda\cap o^r)=\operatorname{rel}_\ell(B,\Lambda)\le\operatorname{rel}_\ell(B_{\mathfrak s_\tau},\Lambda)=J(\mathfrak s_\tau)-\Delta_\ell(\mathfrak s_\tau)$ by Lemma~\ref{md:lem:Bs}.

By (U2), $\Lambda=\bigoplus_je_j\operatorname{sh}_{e^\tau\eta_j}U(e^\tau x_j)+Y$ with $Y=\sum_i\operatorname{sh}_{\vartheta i}V_i\subseteq o^r$. By the modular law, $\Lambda\cap o^r=\bigoplus_jZ_j+Y$ with $Z_j=o\cap\operatorname{sh}_{e^\tau\eta_j}U(e^\tau x_j)$. By Proposition~\ref{md:prop:int}(1), (4), $L_0=\bigoplus_j\operatorname{St}(x_j,\eta_j)$, so $Y\subseteq N$ and $N\supseteq\bigoplus_j(\operatorname{St}(x_j,\eta_j)+\operatorname{sh}_{\vartheta(s+1)}o)$ by (T3).

By (C5) with the identity matrix, Lemma~\ref{md:lem:latbasic}(1) and the additivity of $\operatorname{rel}_\ell$ over $\oplus$ (proof of Lemma~\ref{c0:L7:lem:loc}(3), which uses only (C3)--(C5)),
\[
 \operatorname{rel}_\ell(\Lambda\cap o^r,N)=\operatorname{rel}_\ell\Bigl(\bigoplus_jZ_j,N\Bigr)\le\operatorname{rel}_\ell\Bigl(\bigoplus_jZ_j,\bigoplus_j\bigl(\operatorname{St}(x_j,\eta_j)+\operatorname{sh}_{\vartheta(s+1)}o\bigr)\Bigr)=\operatorname{err}_\ell(\tau).
\]
By (U3), $\operatorname{err}_\ell(\tau)\to0$.
\end{proof}

\begin{lemma}[Subgradients]\label{md:lem:subgrad}
Let $\vartheta>0$, $\tau\in\R$ and $\gamma$ a subgradient of $J$ at $\mathfrak s_\tau$. Then $\gamma_{r+i}\le b_i$ $(1\le i\le s)$ and $\gamma_j\le\lambda\bigl(F(x_j)_{\eta'_j}\bigr)$ with $\eta'_j=\eta_j-(\vartheta s+1)e^{-\tau}$ $(1\le j\le r)$.
\end{lemma}

\begin{proof}
Let $k$ be a column of $M$, $\delta>0$, $\beta$ the shifts of $\mathfrak s_\tau$, $\beta'=\beta+\delta e_k$, and $y$ the point in column $k$. Write
\[
 S(a)=S^F_{\mathfrak s_\tau}(a),\qquad S'(a)=S^F_{\mathfrak s_\tau[\beta']}(a)=S(a)+M_{\cdot k}F(y)_{a-\beta_k-\delta}.
\]
By Lemma~\ref{c0:lem:lambda}(2), (4) and Lemma~\ref{md:lem:latbasic}(1),
\[
 0\le\lambda(S'(a))-\lambda(S(a))=\operatorname{rel}_\Q\bigl(M_{\cdot k}F(y)_{a-\beta_k-\delta},S(a)\bigr)\le\lambda(F(y)_{a-\beta_k-\delta})-\lambda(F(y)_{a-\beta_k}),
\]
the bound since $M_{\cdot k}F(y)_{a-\beta_k}\subseteq S(a)$ and $F(y)_{a-\beta_k}\subseteq F(y)_{a-\beta_k-\delta}$. By (Z2) and the subgradient inequality,
\[
 \delta\gamma_k\le J(\mathfrak s_\tau[\beta'])-J(\mathfrak s_\tau)=\int_\R(\lambda(S'(a))-\lambda(S(a)))\,da.
\]

\emph{Column $r+i$.} Here $y=0$, $\beta_k=-\vartheta i$, $M_{\cdot k}=v_i$; take $0<\delta\le\vartheta$. By (Z1) the integrand vanishes unless $-\vartheta i<a\le-\vartheta i+\delta$; for such $a$, $a\le-\vartheta(i-1)$ and $a\le0$, so $S_{i-1}\subseteq S(a)$ by Lemma~\ref{md:lem:su}(1), and the integrand is at most $\operatorname{rel}_\Q(v_iW_\Q,S_{i-1})=\lambda(S_i)-\lambda(S_{i-1})=b_i$. Hence $\delta\gamma_{r+i}\le\delta b_i$.

\emph{Column $j\le r$.} Here $y=e^\tau x_j$, $\beta_k=-e^\tau\eta_j$, $M_{\cdot k}=e_j$; take $\delta=1$. For $a\le-\vartheta s$, $S(a)\supseteq S_s=W_\Q^r$ by Lemma~\ref{md:lem:su}(1), and the integrand vanishes. Put $g(a)=\lambda(F(y)_{a-\beta_k})$, a decreasing function with values in $[0,1]$. For $a_0=-\vartheta s$ and $A>a_0$,
\[
 \int_{a_0}^A\bigl(g(a-1)-g(a)\bigr)\,da=\int_{a_0-1}^{a_0}g-\int_{A-1}^Ag\le g(a_0-1).
\]
Hence $\gamma_j\le g(a_0-1)=\lambda(F(e^\tau x_j)_{-\vartheta s-1+e^\tau\eta_j})=\lambda(F(x_j)_{\eta'_j})$ by (Z1).
\end{proof}

\begin{proposition}\label{md:prop:col}
The rational data $\mathcal M_\Q$, $\mathcal U_\Q$ and $(W_\ell,\mathcal D_\ell,\operatorname{rel}_\ell,o_\ell,\operatorname{loc}_\ell)$ of Corollary~\ref{md:cor:RM2} satisfy the column bound: there is $w\in\mathcal W(M;\sigma)$ with
\[
 \sum_\ell\log\ell\,\Sigma_\ell=\sum_\ell\log\ell\sum_{i=1}^s\operatorname{rel}_\ell\bigl(\operatorname{loc}_\ell(S_i),\operatorname{loc}_\ell(S_{i-1})+v_io_\ell\bigr)\le E_M(w).
\]
\end{proposition}

\begin{proof}
Let $\vartheta>0$, $\mathcal P'$ a finite set of primes and $0<\varepsilon\le1$. Since $F(x_j)_{\eta_j}=\bigwedge_{c<\eta_j}F(x_j)_c$ is also the greatest lower bound of the sequence $F(x_j)_{\eta_j-1/n}$ (Definition~\ref{c0:def:filtered}(2)), Lemma~\ref{c0:lem:lambda}(6) gives $\lambda(F(x_j)_{\eta_j-\epsilon})\to u_j$ as $\epsilon\to0^+$; with Lemma~\ref{md:lem:su}(2), there is $\tau$ with $\lambda(F(x_j)_{\eta_j-(\vartheta s+1)e^{-\tau}})\le u_j+\varepsilon$ for all $j$ and $\sum_{\ell\in\mathcal P'}\log\ell\operatorname{err}_\ell(\tau)\le\varepsilon$.

By (Z4) for $\mathfrak s_\tau$ there are a subgradient $\gamma$ of $J$ at $\mathfrak s_\tau$ and $w\in\mathcal W(M;\gamma)$ with
\[
 \sum_{\ell\in\mathcal P'}\log\ell(J-\Delta_\ell)(\mathfrak s_\tau)\le E_M(w)+\varepsilon.
\]
By Lemmas~\ref{md:lem:su}(2) and~\ref{md:lem:subgrad},
\begin{equation}
 \sum_{\ell\in\mathcal P'}\log\ell\,\Sigma_\ell(\vartheta)\le E_M(w)+2\varepsilon,\qquad w\in\mathcal W^{\le}(M;\sigma+\varepsilon),
\end{equation}
where $\mathcal W^{\le}(M;c)$ is defined as $\mathcal W(M;c)$ with column sums $\le c_k$. The set $\mathcal W^{\le}(M;\sigma+1)$ is compact and $E_M$ is continuous on it ($y\mapsto-y\log y$ is continuous on $[0,\infty)$).

Taking $\varepsilon=1/m$ and a limit point of the corresponding $w$, we get $w\in\mathcal W^{\le}(M;\sigma)$ with $\sum_{\ell\in\mathcal P'}\log\ell\,\Sigma_\ell(\vartheta)\le E_M(w)$. Since $\sum_kw_{jk}=1$ for every $j$, the column sums of $w$ add up to $r$, while by Lemma~\ref{c0:lem:lambda}(5)
\[
 \sum_ju_j+\sum_ib_i=\lambda(S_0)+\lambda(S_s)-\lambda(S_0)=\lambda(W_\Q^r)=r ;
\]
so all column sums equal $\sigma_k$, and $w\in\mathcal W(M;\sigma)$. In particular $\mathcal W(M;\sigma)$ is a nonempty compact set; let $w^*$ maximize $E_M$ on it. Then $\sum_{\ell\in\mathcal P'}\log\ell\,\Sigma_\ell(\vartheta)\le E_M(w^*)$ for all $\vartheta>0$ and all finite $\mathcal P'$. By \eqref{md:eq:Sigmalim}, letting $\vartheta\to\infty$ and taking the supremum over $\mathcal P'$ gives the assertion with $w=w^*$.
\end{proof}

\subsection{The special fibre and the reductions}\label{md:sss:red}
We construct, for a lattice category satisfying the scalar law at a prime $P$, a filtered space over $\F_P$ (the special fibre) with a residue map, and from it the reductions of (RM3) over $\F_P$ (Proposition~\ref{md:prop:red}); base change to $\overline\F_P$ (Proposition~\ref{md:inp:bc}) then gives (RM3) and (RQ) (\S\ref{md:sss:asm}).

\begin{lemma}[Special fibre]\label{md:lem:fibre}
Let $T$ be a lattice category satisfying the scalar law at a prime $P$. Put $W_P=o/\operatorname{sh}_1o$, and for finite $\iota$ let $\mathcal D_P(\iota)$ be the set of $S/\operatorname{sh}_1o^\iota\subseteq o^\iota/\operatorname{sh}_1o^\iota=W_P^\iota$ with $S\in\mathcal C(\iota)$, $\operatorname{sh}_1o^\iota\subseteq S\subseteq o^\iota$, and $\operatorname{rel}_P(S/\operatorname{sh}_1o^\iota,S'/\operatorname{sh}_1o^\iota)=\operatorname{rel}(S,S')$.
\begin{enumerate}
\item $\mathcal M_P=(W_P,\mathcal D_P,\operatorname{rel}_P)$ is a filtered space over $\F_P$.
\item For $S\in\mathcal C(\iota)$ with $S\subseteq o^\iota$ put $\varrho(S)=(S+\operatorname{sh}_1o^\iota)/\operatorname{sh}_1o^\iota\in\mathcal D_P(\iota)$. Then $\varrho$ is monotone, $\varrho(S\oplus S')=\varrho S\oplus\varrho S'$, $\varrho(tS)=\bar t\varrho(S)$ for $t\in\Z^{\kappa\times\iota}$ with image $\bar t$ over $\F_P$, and for $S'\in\mathcal C(\iota)$ with $S'\subseteq o^\iota$
\[
 \lambda_P(\varrho S)=\lambda_T(S),\qquad \operatorname{rel}_P(\varrho S,\varrho S')=\operatorname{rel}(S,S'+\operatorname{sh}_1o^\iota).
\]
\item An action of a group $\Gamma$ on $T$ induces an action on $\mathcal M_P$ by automorphisms $h_P$ preserving normalized length, with $(hh')_P=h_Ph'_P$, $1_P=\mathrm{id}$ and $h_P\varrho(S)=\varrho(hS)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the scalar law, $P\cdot o=\operatorname{sh}_1o$, so $W_P$ is an $\F_P$-vector space, and $o^\iota/\operatorname{sh}_1o^\iota=W_P^\iota$ since $\operatorname{sh}_1o^\iota=(\operatorname{sh}_1o)^\iota$ (T3). Write $\bar S=S/\operatorname{sh}_1o^\iota$; then $S\mapsto\bar S$ is an inclusion preserving bijection from $\{S\in\mathcal C(\iota):\operatorname{sh}_1o^\iota\subseteq S\subseteq o^\iota\}$ onto $\mathcal D_P(\iota)$, compatible with $+$ and $\cap$.

(1) (C1): $\bar S+\bar S'$, $\bar S\cap\bar S'$ correspond to $S+S'$, $S\cap S'$ (T1); $0$ and $W_P^\iota$ to $\operatorname{sh}_1o^\iota$ and $o^\iota$. Let $\bar t\in\F_P^{\kappa\times\iota}$ with an integer lift $t$. Since $to^\iota\subseteq o^\kappa$ and $t\operatorname{sh}_1o^\iota=\operatorname{sh}_1(to^\iota)\subseteq\operatorname{sh}_1o^\kappa$ (T3), $\bar t\bar S$ corresponds to $tS+\operatorname{sh}_1o^\kappa\in\mathcal C(\kappa)$, and for $\bar B$ with $B\supseteq\operatorname{sh}_1o^\kappa$, $\bar t^{-1}\bar B$ corresponds to $o^\iota\cap t^{-1}B\in\mathcal C(\iota)$ (T1), which contains $\operatorname{sh}_1o^\iota$. (C2)--(C4) are those of $T$. (C5): by (C5) and (C3) in $T$, with $B\supseteq\operatorname{sh}_1o^\kappa$ and $S\subseteq o^\iota$,
\[
 \operatorname{rel}(tS+\operatorname{sh}_1o^\kappa+B,B)=\operatorname{rel}(tS+B,B)=\operatorname{rel}(S,t^{-1}B)=\operatorname{rel}(S,S\cap t^{-1}B)=\operatorname{rel}(S,o^\iota\cap t^{-1}B).
\]
(C6): let $(\bar A_n)$ be increasing (resp.\ decreasing). (C6) in $T$ gives $X\in\mathcal D(\iota)$ with $A_n\subseteq X$ and $\operatorname{rel}(X,A_n)\to0$ (resp.\ $X\subseteq A_n$ and $\operatorname{rel}(A_n,X)\to0$). Replace $X$ by $X\cap o^\iota$ (resp.\ $X+\operatorname{sh}_1o^\iota$); by Lemma~\ref{md:lem:latbasic}(1) and (C5) the same holds.

Each $A_n=A_n+\operatorname{sh}_1o^\iota$ lies in $\mathcal L(\iota)$ by (T4), so $X\in\mathcal L(\iota)\subseteq\mathcal C(\iota)$ by (T6), and $\bar X\in\mathcal D_P(\iota)$ has the property required in (C6). (C7) and $\lambda_P(W_P)=1$: $\operatorname{rel}(o,\operatorname{sh}_1o)=1$ by (T3).

(2) Monotonicity, $\oplus$ (with $\operatorname{sh}_1o^{\iota\sqcup\kappa}=\operatorname{sh}_1o^\iota\oplus\operatorname{sh}_1o^\kappa$) and $\varrho(tS)=\bar t\varrho(S)$ follow from the description of $+$ and images in (1).

By (C5) with the identity matrix, $\operatorname{rel}(S+Z,Z)=\operatorname{rel}(S,Z)$ for every $Z$; with $Z=S'+\operatorname{sh}_1o^\iota$ this gives the formula for $\operatorname{rel}_P$, and with $S'=0$ it gives
\[
 \lambda_P(\varrho S)=\operatorname{rel}(S,\operatorname{sh}_1o^\iota)=\lambda_T(S).
\]

(3) Put $h_P\bar S=\overline{hS}$. Since $h$ preserves $\mathcal C(\iota)$, inclusion, $o^\iota$ and commutes with $\operatorname{sh}_1$, $hS$ lies between $\operatorname{sh}_1o^\iota$ and $o^\iota$; $h_P$ is bijective with inverse $(h^{-1})_P$, and preserves $+$, $\cap$, $\operatorname{rel}_P$ and $\lambda_P$.

With the descriptions in (1), $h(tS+\operatorname{sh}_1o^\kappa)=t\,hS+\operatorname{sh}_1o^\kappa$ and $h(o^\iota\cap t^{-1}B)=o^\iota\cap t^{-1}hB$, so $h_P$ commutes with images and preimages by all matrices over $\F_P$, each of which has an integer lift.

Finally $h(S+\operatorname{sh}_1o^\iota)=hS+\operatorname{sh}_1o^\iota$ gives $h_P\varrho(S)=\varrho(hS)$, and the group law is that of $T$.
\end{proof}

\begin{proposition}\label{md:prop:red}
Let functional data, $T_P$ and $\operatorname{loc}_P$ be as in Proposition~\ref{md:prop:int} for the prime $P$, let $\mathcal M_P$, $\varrho$ and the action $h\mapsto h_P$ be as in Lemma~\ref{md:lem:fibre} for $T_P$, and put $\operatorname{red}_P=\varrho\circ\operatorname{loc}_P:\mathcal D_\Q(\iota)\to\mathcal D_P(\iota)$. For $S\in\mathcal D_\Q(\iota)$, $S'\in\mathcal D_\Q(\kappa)$, $t\in\Z^{\kappa\times\iota}$ and $h\in\mathcal G$:
\begin{enumerate}
\item $\operatorname{red}_P$ is monotone and $\operatorname{red}_P(S\oplus S')=\operatorname{red}_PS\oplus\operatorname{red}_PS'$;
\item $\bar t\operatorname{red}_P(S)\subseteq\operatorname{red}_P(tS)$ and $\operatorname{rel}_P(\operatorname{red}_P(tS),\bar t\operatorname{red}_P(S))\le\operatorname{rel}_{T_P}(\operatorname{loc}_P(tS),t\operatorname{loc}_P(S))=\mathrm D^\Q_P(t,S)$;
\item $\lambda_P(\operatorname{red}_PS)=\lambda_\Q(S)$ and $\operatorname{red}_P(h_\iota S)=h_P\operatorname{red}_P(S)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $\operatorname{loc}_P$ and $\varrho$ preserve order and direct sums by Proposition~\ref{md:prop:int}(1), (4) and Lemma~\ref{md:lem:fibre}(2).

(2) By Proposition~\ref{md:prop:int}(2), $t\operatorname{loc}_PS\subseteq\operatorname{loc}_P(tS)$; apply $\varrho$ and Lemma~\ref{md:lem:fibre}(2). By Lemma~\ref{md:lem:fibre}(2) and Lemma~\ref{md:lem:latbasic}(1),
\[
 \operatorname{rel}_P\bigl(\varrho\operatorname{loc}_P(tS),\varrho(t\operatorname{loc}_PS)\bigr)=\operatorname{rel}_{T_P}\bigl(\operatorname{loc}_P(tS),t\operatorname{loc}_PS+\operatorname{sh}_1o^\kappa\bigr)\le\operatorname{rel}_{T_P}\bigl(\operatorname{loc}_P(tS),t\operatorname{loc}_PS\bigr).
\]

(3) $\lambda_P(\varrho\operatorname{loc}_PS)=\lambda_{T_P}(\operatorname{loc}_PS)=\lambda_\Q(S)$ by Lemma~\ref{md:lem:fibre}(2) and Proposition~\ref{md:prop:int}(1); and $\varrho(\operatorname{loc}_P(h_\iota S))=\varrho(h\operatorname{loc}_PS)=h_P\varrho(\operatorname{loc}_PS)$ by Proposition~\ref{md:prop:int}(6) and Lemma~\ref{md:lem:fibre}(3).
\end{proof}

\subsection{Assembly of the rational model}\label{md:sss:asm}
We assemble the rational model from functional data (Theorem~\ref{md:thm:ratmodel}); by Theorem~\ref{md:thm:premodel} and Proposition~\ref{c0:inp:model} they exist. The Frobenius normalization of \S\ref{md:sss:frob} is then applied to this model in Definition~\ref{c0:def:char0data}.

\begin{theorem}\label{md:thm:ratmodel}
Let functional data be given (Definition~\ref{md:def:fdata}). Let
\begin{enumerate}
\item[(RM1)] $\mathcal M_\Q$ be the filtered space of the data and $\mathcal U_\Q=\{F(x)_b:x\in\mathcal P,\ b\in\R\}$;
\item[(RM2)] $(W_\ell,\mathcal D_\ell,\operatorname{rel}_\ell,o_\ell,\operatorname{loc}_\ell)$ be as in Corollary~\ref{md:cor:RM2};
\item[(RM3)] for every prime $P$, $\overline{\mathcal M}_P=\mathcal N_P$ and $\operatorname{red}'_P=\operatorname{bc}\circ\operatorname{red}_P$, where $\operatorname{red}_P$ and the action $h\mapsto h_P$ on $\mathcal M_P$ are those of Proposition~\ref{md:prop:red}, and $\mathcal N_P$, its action $h\mapsto h'_P$ and $\operatorname{bc}$ are given by Proposition~\ref{md:inp:bc} for $k=\F_P$, $\mathcal M=\mathcal M_P$ and $G=\mathcal G$.
\end{enumerate}
These data form a rational model (Definition~\ref{c0:def:ratmodel}) satisfying the column bound and the following, for all primes $\ell$, $P$, $h,h'\in\mathcal G$, finite $\iota$ and $S\in\mathcal D_\Q(\iota)$:
\begin{enumerate}
\item[(GQ)] $\mathcal G$ acts on $\mathcal M_\Q$ (Lemma~\ref{md:lem:actQ}) by automorphisms $(h_\iota)_\iota$ preserving normalized length, with $(hh')_\iota=h_\iota h'_\iota$, $1_\iota=\mathrm{id}$, $h_{\{1\}}(\mathcal U_\Q)\subseteq\mathcal U_\Q$ and $h_{[d]}\mathcal D_F(\{1\})\subseteq\mathcal D_F(\{1\})$ ($\mathcal D_F$ as in Definition~\ref{c0:def:nfmodel});
\item[(GZ)] $o_\ell=\operatorname{loc}_\ell(W_\Q)$; there are subfamilies $\mathcal C_\ell(\iota)\subseteq\mathcal D_\ell(\iota)$ and bijections $\operatorname{sh}_m$ $(m\in\Z)$ of $\mathcal C_\ell(\iota)$ such that $\mathcal C_\ell(\iota)$ contains $0$, $o_\ell^\iota$ and all $\operatorname{loc}_\ell(S)$, is closed under $+$, $\cap$, images by integer matrices, the objects $A\cap t^{-1}B$ and $\oplus$, and contains $X\in\mathcal D_\ell(\iota)$ whenever $X$ is the limit of a monotone sequence $(A_n)$ in $\mathcal C_\ell(\iota)$ as in Lemma~\ref{md:lem:latbasic}(4); $\operatorname{sh}_m$ preserves inclusion and $\operatorname{rel}_\ell$, $\operatorname{sh}_m\operatorname{sh}_{m'}=\operatorname{sh}_{m+m'}$ and $\operatorname{sh}_1A=\ell A$; and $h$ acts on $\mathcal C_\ell(\iota)$ by bijections $h_{\ell,\iota}$ preserving $+$, $\cap$, $\operatorname{rel}_\ell$, $o_\ell^\iota$, images by integer matrices, the objects $A\cap t^{-1}B$ and $\oplus$, commuting with the $\operatorname{sh}_m$, with $(hh')_{\ell,\iota}=h_{\ell,\iota}h'_{\ell,\iota}$ and $h_{\ell,\iota}\operatorname{loc}_\ell(S)=\operatorname{loc}_\ell(h_\iota S)$;
\item[(RQ)] the maps $h\mapsto(h'_{P,\iota})_\iota$ form an action of $\mathcal G$ on $\overline{\mathcal M}_P$ by automorphisms preserving normalized length, and $\overline\lambda_P(\operatorname{red}'_PS)=\lambda_\Q(S)$, $\operatorname{red}'_P(h_\iota S)=h'_{P,\iota}\operatorname{red}'_P(S)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(RM1): $0=F(0)_1$ and $W_\Q=F(0)_0$ lie in $\mathcal U_\Q$ by (Z1). (RM2) is Corollary~\ref{md:cor:RM2}, and the column bound is Proposition~\ref{md:prop:col}.

(RM3). By Lemma~\ref{md:lem:fibre}(1), (3), $\mathcal M_P$ is a filtered space over $\F_P$ with an action of $\mathcal G$ as required in Proposition~\ref{md:inp:bc}. As $\operatorname{bc}$ preserves $\cap$ (BC1), it preserves inclusion, so $\operatorname{red}'_P$ is monotone.

With the coordinate inclusions $j,j'$, $X\oplus X'=jX+j'X'$, so by (BC1), (BC3) and Proposition~\ref{md:prop:red}(1), $\operatorname{red}'_P(S\oplus S')=\operatorname{red}'_PS\oplus\operatorname{red}'_PS'$.

For $t\in\Z^{\kappa\times\iota}$ let $X=\operatorname{red}_P(tS)$ and $Y=\bar t\operatorname{red}_PS\subseteq X$ (Proposition~\ref{md:prop:red}(2)). By (BC3),
\[
 \bar t\operatorname{red}'_PS=\operatorname{bc}Y\subseteq\operatorname{bc}X=\operatorname{red}'_P(tS),
\]
and by Lemma~\ref{c0:lem:lambda}(2), (BC1), (BC2) and Proposition~\ref{md:prop:red}(2),
\[
 \operatorname{rel}_{\mathcal N_P}(\operatorname{bc}X,\operatorname{bc}Y)=\lambda_{\mathcal N_P}(\operatorname{bc}(X+Y))-\lambda_{\mathcal N_P}(\operatorname{bc}Y)=\lambda_P(X+Y)-\lambda_P(Y)=\operatorname{rel}_P(X,Y)\le\mathrm D^\Q_P(t,S).
\]
This is \eqref{c0:eq:redaxiom}.

(GQ) is Lemma~\ref{md:lem:actQ}, with $h_{\{1\}}F(x)_b=F(hx)_b\in\mathcal U_\Q$. Moreover $h_{[d]}$ maps $\mathcal D_F(\{1\})$ into itself: for $a\in\OO_F$,
\[
 (a1_{\{1\}})^\flat h_{[d]}S=h_{[d]}((a1_{\{1\}})^\flat S)\subseteq h_{[d]}S,
\]
as $h_{[d]}$ commutes with rational images and is monotone.

(GZ): $o_\ell=\operatorname{loc}_\ell(W_\Q)$ is Proposition~\ref{md:prop:int}(4). Take $\mathcal C_\ell=\mathcal C$ of $T_\ell$ and $\operatorname{sh}_m$ of Definition~\ref{md:def:lat}. The closure properties are (T1), Corollary~\ref{md:cor:RM2} and Lemma~\ref{md:lem:latbasic}(4); $\operatorname{sh}_m$ is bijective with inverse $\operatorname{sh}_{-m}$ and preserves inclusion and $\operatorname{rel}_\ell$ by (T3), and $\ell A=\operatorname{sh}_1A$ is the scalar law.

The action of $\mathcal G$ on $T_\ell$ of Proposition~\ref{md:inp:realD} has the stated properties by Definition~\ref{md:def:lat} and the remarks after it, and $h\operatorname{loc}_\ell(S)=\operatorname{loc}_\ell(h_\iota S)$ is Proposition~\ref{md:prop:int}(6).

(RQ): by Proposition~\ref{md:inp:bc}, $\mathcal G$ acts on $\mathcal N_P$ as stated. By (BC2) and Proposition~\ref{md:prop:red}(3), $\lambda_{\mathcal N_P}(\operatorname{red}'_PS)=\lambda_P(\operatorname{red}_PS)=\lambda_\Q(S)$, and by Proposition~\ref{md:prop:red}(3) and (BC5),
\[
 \operatorname{red}'_P(h_\iota S)=\operatorname{bc}(h_P\operatorname{red}_PS)=h'_P\operatorname{red}'_PS.
\]
\end{proof}

In the rational model of Theorem~\ref{md:thm:ratmodel} the reductions are base changes of reductions defined over $\F_P$, so it already satisfies the Frobenius identity (Lemma~\ref{md:lem:frobinv} for $A=\operatorname{red}_PS$); Definition~\ref{c0:def:char0data} uses the model of Proposition~\ref{md:prop:frob} obtained from it.

The invariance $\deg_\Q(h_\iota S)=\deg_\Q S$ in (GQ) of Proposition~\ref{c0:prop:model} concerns the degree of Proposition~\ref{c0:prop:degQ}; it is Proposition~\ref{c0:prop:degQinv}, and it is not part of Theorem~\ref{md:thm:ratmodel}. In (GZ), multiplication by $\ell$ is inverted only on the subfamilies $\mathcal C_\ell(\iota)$, by $\operatorname{sh}_{-1}$; this is the form in which (GZ) enters \S\ref{bt:sss:Xq}.

\subsection{Realization of the integrated rank over \texorpdfstring{$\Q$}{Q}}\label{md:sss:realJ}
We realize a function $J$ with the properties of the integrated rank by a filtered space over $\Q$ (Proposition~\ref{md:prop:realJ}), and prove that the normalized lengths of expressions in the steps of such a realization are determined by $J$, continuously (Proposition~\ref{md:prop:Jcont}). The realization is obtained from Theorem~\ref{md:thm:realf}, the realized steps of \S\ref{md:sss:steps}, the bounds of Lemma~\ref{md:lem:sand} and the action of Proposition~\ref{md:prop:act}, applied to $f=J$; the two propositions are used in \S\ref{md:sss:premodel}.

Throughout, $J$ is a real function on admissible configurations of points of $\mathcal P$ such that, whenever the configurations involved are admissible,
\begin{enumerate}
\item[(J1)] $J$ is a rank functional;
\item[(J2)] $J(\mathfrak s^i_{q,0})=J(\mathfrak s)$ for $0\ne q\in\Z$, and $J(\xi\mathfrak s)=\xi J(\mathfrak s)$ for $\xi>0$;
\item[(J3)] $J(\mathfrak p(x,x';\vartheta))=\vartheta+\Xi(\operatorname{dist}_I(x,x'),\vartheta)$ for $x,x'$ comparable on $I$ and $\vartheta\in\R$.
\end{enumerate}
These are among the conditions (Z6). For $x\in\mathcal P$ depending on $I$ put $\|x\|=\operatorname{dist}_I(x,0)$; by (J3) at $\vartheta=0$ and $\Xi(d,0)=d/\sqrt{2\pi}$ it does not depend on $I$.

\begin{lemma}\label{md:lem:normI}
Let $x\in\mathcal P$ depend on $I$ and $\xi,\eta>0$. Then $0$, $\eta x$, $\xi x$ depend on $I$ and are pairwise comparable on $I$, $\operatorname{dist}_I(\eta x,\xi x)=|\xi-\eta|\,\|x\|$ and $\|\xi x\|=\xi\|x\|$; and $\|x\|=0$ only for $x=0$. Hence \eqref{md:eq:ray} holds for $f=J$.
\end{lemma}

\begin{proof}
The partitions $x(t)\vee\pi_I$ $(t\in\R)$ form a chain between $\pi_I$ and $\top$, as $x$ is increasing; $0(t)\vee\pi_I\in\{\pi_I,\top\}$, and the values of $\xi x$ are those of $x$. This gives the comparability; the conditions for dependence on $I$ pass from $x$ to $\xi x$ and hold for $0$, as $\pi_I\wedge\pi^I=\bot$. Put $H(t)=H_I(x(t)\vee\pi_I)\in[0,\log|\Omega_I|]$, nonincreasing in $t$.

Then $q_{\xi x,I}=\xi q_{x,I}$, and $q_{0,I}=0$ on $(0,\log|\Omega_I|]$ since $H_I(\pi_I)=\log|\Omega_I|$ and $H_I(\top)=0$; so
\[
 \operatorname{dist}_I(\eta x,\xi x)=|\xi-\eta|\,\|q_{x,I}\|_{L^2},\qquad \|x\|=\|q_{x,I}\|_{L^2}.
\]
Let $\|x\|=0$, so $q_{x,I}(\eta')=0$ for almost every $\eta'\in(0,\log|\Omega_I|)$. For $t>0$ this gives $H(t)<\eta'$ for such $\eta'$, so $H(t)=0$, $x(t)\vee\pi_I=\top$, and $x(t)=\top$ as $\pi_I\le x(t)$.

For $t<0$ it gives $H(t)\ge\eta'$ for such $\eta'$, so $H(t)=\log|\Omega_I|$ and $x(t)\vee\pi_I=\pi_I$ (the entropy of a partition of $\Omega_I$ under the uniform measure is $\log|\Omega_I|$ only for the partition into points), hence $x(t)=(x(t)\vee\pi_I)\wedge\pi^I=\bot$; and $x(0)=\bot$ as $x$ is constant on some $(-\epsilon,0]$. So $x=0$. The last assertion is (J3) for the pairs $(\eta x,\xi x)$, $(x,0)$, $(0,x)$.
\end{proof}

\emph{Expressions in steps.} Expressions and their index sets are formed by the rules: $[x,b]$ is an expression in $\{1\}$ for $x\in\mathcal P$, $b\in\R$; $0_\iota$ is an expression in $\iota$; if $E,E_1$ are expressions in $\iota$ and $E'$ is an expression in $\kappa$, then $E+E_1$, $E\cap E_1$ and $t^{-1}E'$ are expressions in $\iota$ and $tE$ is an expression in $\kappa$, for $t\in\Q^{\kappa\times\iota}$.

For a filtered space $\mathcal M$ over $\Q$ and a map $F$ from $\mathcal P$ to the points of $\mathcal M$, the value $E(F)\in\mathcal D(\iota)$ is defined by $[x,b](F)=F(x)_b$, $0_\iota(F)=0$ and the operations of $\mathcal M$. If $F(0)=0$ (the origin), the standard objects generated by the steps $F(x)_b$ are the values of expressions: since $0=F(0)_1$ and $W=F(0)_0$ are steps, both are the smallest family containing the steps and $0_\iota$ and closed under the operations of (RM1).

\begin{proposition}\label{md:prop:realJ}
Let $J$ satisfy (J1)--(J3). There are a filtered space $\mathcal M''$ over $\Q$ and a map $F''$ from $\mathcal P$ to the points of $\mathcal M''$ satisfying (Z1), (Z2), (Z3) and (Z5), such that $\operatorname{law}F''(x)$ is the centered Gaussian law of variance $\|x\|^2$ for every $x\in\mathcal P$.
\end{proposition}

\begin{proof}
\emph{Step 1: a realization of $J$.} By Lemma~\ref{md:lem:normI}, \eqref{md:eq:ray} holds for $f=J$; as $\Xi(d,\vartheta)\to0$ $(\vartheta\to+\infty)$, \eqref{md:eq:decay} holds, and Theorem~\ref{md:thm:realf} gives a realization $(T,U)$ of $J$.

So Proposition~\ref{md:prop:St}, Lemma~\ref{md:lem:sand} (with $\Delta=J$), Lemma~\ref{md:lem:indE} and Proposition~\ref{md:prop:act} apply to $(J,(T,U),\|\cdot\|)$; we use the notation $S_\tau(x,\beta)$, $\operatorname{St}(x,\beta)$, $S_b(\mathfrak s)$, $f_S$ of \S\S\ref{md:sss:steps}, \ref{md:sss:rkid}.

\emph{Step 2: scalars.} Let $0\ne q\in\Z$. We show $qS=S$ and $S\cap q^{-1}0=0$ for all $S\in\mathcal C(\iota)$. Let $x,y\in\mathcal P$, $\beta\in\R$ and $\mathfrak s=((1\ 1),(y,x),(\beta,0))$. By (J2) and (Re2),
\[
 \operatorname{ind}(\operatorname{sh}_{-\beta}U(y)+qU(x))=\operatorname{ind}(\operatorname{sh}_{-\beta}U(y)+U(x)).
\]

Let $V=U(x)$. With $y=x$, $\beta=0$: $\operatorname{ind}(V+qV)=\operatorname{ind}(V)$, so $qV\subseteq V$ by (P5) and (C2). With $y=0$, $\beta=-\varphi$ and (Re1): $\operatorname{ind}(\operatorname{sh}_\varphi o+qV)=\operatorname{ind}(\operatorname{sh}_\varphi o+V)$, so $V\subseteq qV+\operatorname{sh}_\varphi o$ for all $\varphi$, and $V\subseteq qV$ by Lemma~\ref{md:lem:latbasic}(2).

By (T3), $q\operatorname{sh}_tU(x)=\operatorname{sh}_tU(x)$ for $t\in\R$; in particular $q\operatorname{sh}_\varphi o=\operatorname{sh}_\varphi o$. For $S\in\mathcal C(\iota)$ put $K_S=S\cap q^{-1}0$. By Lemma~\ref{md:lem:relid}(4) for $\operatorname{sh}_\varphi o\subseteq o$ $(\varphi\ge0)$ and Lemma~\ref{md:lem:shiftcalc}(2),
\[
 \varphi=\operatorname{rel}(o,\operatorname{sh}_\varphi o)=\operatorname{rel}(qo,q\operatorname{sh}_\varphi o)+\operatorname{rel}(K_o,\operatorname{sh}_\varphi o)=\varphi+\operatorname{rel}(K_o,\operatorname{sh}_\varphi o),
\]
so $K_o\subseteq\operatorname{sh}_\varphi o$ for all $\varphi\ge0$, and $K_o=0$ by Lemma~\ref{md:lem:latbasic}(2). Now Steps~2 (from $K_{o^\iota}=0$ on) and~3 of the proof of Proposition~\ref{md:prop:scal} apply with $\ell$ replaced by $q$ and $\operatorname{sh}_1$ by the identity: $K_A=0$ for $A\in\mathcal L(\iota)$ and then $K_S=0$ for $S\in\mathcal C(\iota)$; the set of $S\in\mathcal C(\iota)$ with $qS=S$ contains the $\operatorname{sh}_tU(x)$, is closed under $\oplus$, images by integer matrices and $(S,S'')\mapsto S\cap t^{-1}S''$ (if $y=qu$ with $u\in S$ and $ty=qu''$ with $u''\in S''$, then $tu-u''\in(tS+S'')\cap q^{-1}0=0$), hence contains $\mathcal E(\iota)$, then $\mathcal L(\iota)$ by (Re3) and $\operatorname d(qA,A)\le\operatorname d(qA,qE)+\operatorname d(E,A)\le2\operatorname d(A,E)$, and then $\mathcal C(\iota)$ by $qS+\operatorname{sh}_no^\iota=q(S+\operatorname{sh}_no^\iota)=S+\operatorname{sh}_no^\iota$ and Lemma~\ref{md:lem:latbasic}(2).

Consequently multiplication by $q$ is bijective on $o$, so $o$ is a $\Q$-vector space, and every $S\in\mathcal C(\iota)$ with $S\subseteq o^\iota$ is a $\Q$-subspace of $o^\iota$.

\emph{Step 3: dilations.} Let $c>0$. For an expression $E$ with leaves in $\mathcal P\times\R$ (\S\ref{md:sss:act}) let $E^{[c]}$ be $E$ with every leaf $(x,t)$ replaced by $(cx,ct)$. In the notation of Lemma~\ref{md:lem:indE}, the matrices $k,p$ of $E^{[c]}$ are those of $E$, and its configurations are $c\,\mathfrak s(w)$, with $(c\,\mathfrak s(w))^{(c\varphi)}=c\,(\mathfrak s(w)^{(\varphi)})$ as $c\cdot0=0$. By Lemma~\ref{md:lem:indE} and (J2),
\[
 \operatorname{ind}\bigl(E^{[c]}\langle\gamma_U\rangle\bigr)=\lim_{\varphi\to+\infty}\bigl(J(c\,\mathfrak s(\bar k)^{(\varphi)})-J(c\,\mathfrak s(k)^{(\varphi)})\bigr)=c\operatorname{ind}\bigl(E\langle\gamma_U\rangle\bigr).
\]
As in Step~1 of the proof of Proposition~\ref{md:prop:act}, $\operatorname{ind}$ and $c^{-1}\operatorname{ind}$ are valuations on the lattice $\mathcal L(\iota)$, and Lemma~\ref{md:lem:ext} applies to the relation $\{(E\langle\gamma_U\rangle,E^{[c]}\langle\gamma_U\rangle)\}$ between $(\mathcal L(\iota),\operatorname{ind})$ and $(\mathcal L(\iota),c^{-1}\operatorname{ind})$: (i) is the last display, (ii) holds as $(E\cap1^{-1}E')^{[c]}=E^{[c]}\cap1^{-1}E'^{[c]}$, and (iii) is (Re3). It gives $f_c:\mathcal L(\iota)\to\mathcal L(\iota)$ with
\[
 \begin{gathered}
 f_c(E\langle\gamma_U\rangle)=E^{[c]}\langle\gamma_U\rangle,\qquad \operatorname{ind}(f_cA)=c\operatorname{ind}(A),\\
 f_c(A\cap B)=f_cA\cap f_cB,\qquad \operatorname{rel}(f_cA,f_cB)=c\operatorname{rel}(A,B),
 \end{gathered}
\]
the last by $\operatorname{rel}(A,B)=\operatorname{ind}(A)-\operatorname{ind}(A\cap B)$ (P5). On values of expressions, $f_c$ commutes with $\oplus$, with $(A,B')\mapsto tA+B'$ and with $(A,B')\mapsto A\cap t^{-1}B'$, satisfies $f_c\operatorname{sh}_\varphi=\operatorname{sh}_{c\varphi}f_c$ ($\operatorname{sh}_\varphi$ replaces the leaves $(x,t)$ by $(x,t+\varphi)$), and fixes $o^\iota$; these maps are Lipschitz, so by density the same holds on $\mathcal L$. Also $f_{cc'}=f_cf_{c'}$ and $f_1=\mathrm{id}$.

For $S\in\mathcal C(\iota)$ and $\psi\in\R$ let $S_\psi=S+\operatorname{sh}_\psi o^\iota\in\mathcal L(\iota)$. Then
\[
 f_c(S_{n/c})=f_c(S_{(n+1)/c}+\operatorname{sh}_{n/c}o^\iota)=f_c(S_{(n+1)/c})+\operatorname{sh}_no^\iota,
\]
and (T7) gives $D_cS\in\mathcal C(\iota)$ with $D_cS+\operatorname{sh}_no^\iota=f_c(S_{n/c})$ $(n\in\N)$, unique by Lemma~\ref{md:lem:latbasic}(2); then $D_cS+\operatorname{sh}_\psi o^\iota=f_c(S_{\psi/c})$ for all $\psi\in\R$, and $D_cS=f_cS$ for $S\in\mathcal L(\iota)$.

As in Step~2 of the proof of Proposition~\ref{md:prop:act}, with $h$ replaced by $D_c$ and the truncations $S_n$ by $S_{n/c}$:
\begin{equation}\label{md:eq:dil}
 \begin{gathered}
 D_cD_{c'}=D_{cc'},\quad D_1=\mathrm{id},\quad \operatorname{rel}(D_cS,D_cS')=c\operatorname{rel}(S,S'),\quad D_c(S+S')=D_cS+D_cS',\\
 D_c(tS)=tD_cS,\quad D_c(o^\iota)=o^\iota,\quad D_c\operatorname{sh}_\varphi=\operatorname{sh}_{c\varphi}D_c,\\
 D_c(S\cap t^{-1}S'')=D_cS\cap t^{-1}D_cS'',\quad D_cU(x)=U(cx),
 \end{gathered}
\end{equation}
and $D_c$ is an automorphism of the ordered set $\mathcal C(\iota)$ (by (C2)), so it preserves greatest lower bounds and least upper bounds. (For $\operatorname{rel}$: by (T5) and Lemma~\ref{md:lem:relid}(1), $\operatorname{rel}(D_cS,D_cS')=\sup_n\operatorname{rel}(f_cS_{n/c},f_cS'_{n/c})=c\sup_n\operatorname{rel}(S_{n/c},S'_{n/c})$.

For $\operatorname{sh}$: $\operatorname{sh}_\varphi S+\operatorname{sh}_\psi o^\iota=\operatorname{sh}_\varphi S_{\psi-\varphi}$. For $S\cap t^{-1}S''$: it is the greatest lower bound in $\mathcal C(\iota)$ of the decreasing sequence $S_{m/c}\cap t^{-1}S''_{m/c}$, and $f_c(S_{m/c}\cap t^{-1}S''_{m/c})=(D_cS)_m\cap t^{-1}(D_cS'')_m$.)

\emph{Step 4: invariant objects.} Let $\mathfrak S(\iota)$ be the set of $S\in\mathcal C(\iota)$ with $S\subseteq o^\iota$ and $D_cS=S$ for all $c>0$. By \eqref{md:eq:dil},
\[
 D_cS_\tau(x,\beta)=o\cap\operatorname{sh}_{ce^\tau\beta}U(ce^\tau x)=S_{\tau+\log c}(x,\beta),
\]
so $D_c\operatorname{St}(x,\beta)=\operatorname{St}(x,\beta)$: the realized steps lie in $\mathfrak S(\{1\})$.

By \eqref{md:eq:dil}, $\mathfrak S$ contains $0$ and $o^\iota$ and is closed under $+$, $\cap$, images by integer matrices, $(S,S'')\mapsto o^\iota\cap t^{-1}S''$ and $\oplus$, and under greatest lower bounds of decreasing sequences and least upper bounds of increasing sequences in $\mathcal C(\iota)$ (which exist by Lemma~\ref{md:lem:monC}). For $S\in\mathfrak S(\iota)$, $\varphi\ge0$ and $c>0$,
\[
 f_S(c\varphi)=\operatorname{rel}(S,\operatorname{sh}_{c\varphi}o^\iota)=\operatorname{rel}(D_cS,D_c\operatorname{sh}_\varphi o^\iota)=c\,f_S(\varphi),
\]
so $f_S(\varphi)=\varphi f_S(1)$, and by Lemma~\ref{md:lem:mu}(4), (3), (5):
\begin{equation}\label{md:eq:Spure}
 \begin{gathered}
 \text{every }S\in\mathfrak S(\iota)\text{ is pure},\qquad \lambda_T(S)=\mu(S),\qquad \lambda_T(S)=\lambda_T(tS)+\lambda_T(S\cap t^{-1}0),\\
 \lambda_T\text{ is modular and strictly monotone on }\mathfrak S(\iota).
 \end{gathered}
\end{equation}

\emph{Step 5: a filtered space.} Put $W_1=o$ and $\operatorname{rel}_1(A,B)=\lambda_T(A)-\lambda_T(A\cap B)$ for $A,B\in\mathfrak S(\iota)$. We claim that $\mathcal M_1=(W_1,\mathfrak S,\operatorname{rel}_1)$ is a filtered space over $\Q$ with $\lambda_1=\lambda_T$.

By Step~2 the elements of $\mathfrak S(\iota)$ are $\Q$-subspaces of $W_1^\iota$, and for $t=t'/q$ with $t'\in\Z^{\kappa\times\iota}$, $0\ne q\in\Z$: $tA=t'A$ and $t^{-1}B'=o^\iota\cap t'^{-1}B'$; so (C1) holds by Step~4. (C2) is the strict monotonicity in \eqref{md:eq:Spure}; (C3), (C4) follow from the definition of $\operatorname{rel}_1$, as $A\cap(A\cap B)=A\cap B$ and, for $C\subseteq B\subseteq A$, $\lambda_T(A)-\lambda_T(C)=(\lambda_T(A)-\lambda_T(B))+(\lambda_T(B)-\lambda_T(C))$; (C7) is $\lambda_T(o)=1$ (P1). (C5): by \eqref{md:eq:Spure},
\[
 \begin{gathered}\lambda_T(tA+B')-\lambda_T(B')=\lambda_T(tA)-\lambda_T(tA\cap B'),\\ \lambda_T(A)-\lambda_T(A\cap t^{-1}B')=\lambda_T(tA)-\lambda_T\bigl(t(A\cap t^{-1}B')\bigr),\end{gathered}
\]
the second because $A$ and $A\cap t^{-1}B'$ have the same intersection with $t^{-1}0$; and $t(A\cap t^{-1}B')=tA\cap B'$. (C6): let $(A_n)$ be monotone in $\mathfrak S(\iota)$ and $B\in\mathfrak S(\iota)$ its least upper bound, resp.\ greatest lower bound, in $\mathcal C(\iota)$ (Step~4). By Lemma~\ref{md:lem:relid}(2) and Lemma~\ref{md:lem:monC},
\[
 \lambda_T(B)-\lambda_T(A_n)=\operatorname{rel}(B,A_n+\operatorname{sh}_1o^\iota)\to0,\qquad\text{resp.}\qquad \lambda_T(A_n)-\lambda_T(B)=\operatorname{rel}(A_n,B+\operatorname{sh}_1o^\iota)\to0 .
\]
So $\mathcal M_1$ is a length category over $\Q$ with $\lambda_1(W_1)=1$, and the least upper bounds and greatest lower bounds of monotone sequences in $\mathfrak S(\iota)$ are those in $\mathcal C(\iota)$.

\emph{Step 6: the points.} Put $F''(x)_b=\operatorname{St}(x,b)\in\mathfrak S(\{1\})$. By Proposition~\ref{md:prop:St}(3), $b\mapsto F''(x)_b$ is decreasing and $\lambda_1(F''(x)_b)=\Pr(\|x\|Z\ge b)$, which is left continuous in $b$ with limits $1$ and $0$ at $\mp\infty$; by the strict monotonicity of $\lambda_1$ and Lemma~\ref{c0:lem:lambda}(6), $F''(x)$ is a filtration, and it is a point with the centered Gaussian law of variance $\|x\|^2$.

\emph{(Z1):} $\lambda_1(F''(0)_b)=\mathbf 1_{b\le0}$, so $F''(0)_b$ is $W_1$ for $b\le0$ and $0$ for $b>0$; and $F''(\xi x)_b=\operatorname{St}(\xi x,\xi(b/\xi))=F''(x)_{b/\xi}$ by Proposition~\ref{md:prop:St}(3). \emph{(Z2):} for admissible $\mathfrak s$, $S^{F''}_{\mathfrak s}(b)=S_b(\mathfrak s)\in\mathfrak S(\rho)$ is pure, so in Lemma~\ref{md:lem:sand} $\operatorname{sat}S_b(\mathfrak s)=S_b(\mathfrak s)$ and $g_\varphi=g=\lambda_1(S^{F''}_{\mathfrak s}(\cdot))-|\rho|\mathbf 1_{(-\infty,0)}$ for every $\varphi>0$ (Lemma~\ref{md:lem:sat}, \eqref{md:eq:Spure}); the lemma gives the integrability and $\int g-|\rho|\varphi\le J(\mathfrak s)\le\int g$ for all $\varphi>0$, hence $J(\mathfrak s)=J_{F''}(\mathfrak s)$.

\emph{(Z5):} let $h\in\mathcal G$ act on $T$ as in Proposition~\ref{md:prop:act}. Then $hS_\tau(x,\beta)=S_\tau(hx,\beta)$, so $h\operatorname{St}(x,\beta)=\operatorname{St}(hx,\beta)$; for $S=\sum_iv'_{\cdot i}\operatorname{St}(x'_i,b_i)$, $hS=\sum_iv'_{\cdot i}\operatorname{St}(hx'_i,b_i)\in\mathfrak S(\rho)$, so both are pure and
\[
 \lambda_T(hS)=f_{hS}(1)=\operatorname{rel}(hS,h\operatorname{sh}_1o^\rho)=f_S(1)=\lambda_T(S).
\]

\emph{Step 7: (Z3).} Let $\mathrm{St}''(\iota)\subseteq\mathfrak S(\iota)$ be the values $E(F'')$ of the expressions in $\iota$, and $\mathcal D''(\iota)$ the closure of $\mathrm{St}''(\iota)$ in $\mathfrak S(\iota)$ for $\operatorname d_1(A,B)=\operatorname{rel}_1(A,B)+\operatorname{rel}_1(B,A)$.

Sums, intersections, images and preimages are $1$-Lipschitz for $\operatorname d_1$ in each argument (Lemma~\ref{md:lem:rules}; rational matrices act as integer matrices by Step~5), so $\mathcal D''$ satisfies (C1), and (C2)--(C5), (C7) are inherited. (C6): the limit $B$ of a monotone sequence in $\mathcal D''(\iota)$ taken in $\mathfrak S(\iota)$ is a $\operatorname d_1$-limit, so $B\in\mathcal D''(\iota)$.

Thus $\mathcal M''=(W_1,\mathcal D'',\operatorname{rel}_1)$ is a filtered space over $\Q$ ($W_1=F''(0)_0\in\mathcal D''(\{1\})$); the $F''(x)$ are points of it, since the bounds used in Step~6 are $\operatorname d_1$-limits; (Z1), (Z2), (Z5) hold in $\mathcal M''$ as in $\mathcal M_1$; and (Z3) holds by construction.
\end{proof}

\begin{proposition}\label{md:prop:Jcont}
Let $J$ satisfy (J3) for the pairs $(x,0)$, let $\mathcal M$ be a filtered space over $\Q$ and $F$ a map from $\mathcal P$ to the points of $\mathcal M$ with $F(0)=0$ and $J_F(\mathfrak s)=J(\mathfrak s)$ for all admissible $\mathfrak s$.

Let $\mathcal U$ be an ultrafilter on a set $A$, and for $a\in A$ let $\mathcal M_a$ be a filtered space over $\Q$ and $F_a$ a map from $\mathcal P$ to the points of $\mathcal M_a$ with $F_a(0)=0$, such that $J_{F_a}(\mathfrak s)\to J(\mathfrak s)$ along $\mathcal U$ for all admissible $\mathfrak s$. Then, for every expression $E$ in steps,
\[
 \lambda_a\bigl(E(F_a)\bigr)\longrightarrow\lambda\bigl(E(F)\bigr)\qquad\text{along }\mathcal U .
\]
In particular $\lambda(E(F))$ is determined by $J$. The same holds, with the same proof, when $\mathcal P$ is replaced throughout by a subset $\mathcal Q\subseteq\mathcal P$ containing $0$: the maps $F$, $F_a$ are defined on $\mathcal Q$, the configurations $\mathfrak s$ have their points in $\mathcal Q$, and the leaves $[x,b]$ of $E$ have $x\in\mathcal Q$.
\end{proposition}

\begin{proof}
We write $(\mathcal M_*,F_*)$ for any of $(\mathcal M,F)$, $(\mathcal M_a,F_a)$ and $\lambda_*$ for its normalized length.

\emph{Step 1: normal form.} For every expression $E$ in $\iota$ there are leaves $(x_j,b_j)_{j\in\nu}$ and matrices $k\in\Q^{\mu\times\nu}$, $p\in\Q^{\iota\times\nu}$ such that, for all $(\mathcal M_*,F_*)$,
\[
 E(F_*)=p\bigl(Y_*\cap k^{-1}0\bigr),\qquad Y_*=\bigoplus_{j\in\nu}F_*(x_j)_{b_j}.
\]
This follows by induction: $[x,b]$ has $\nu=\{1\}$, $\mu=\varnothing$, $p=(1)$; $0_\iota$ has $\nu=\mu=\varnothing$; $tE$ has $(k,tp)$; $E+E_1=[1\ 1](E\oplus E_1)$ has $\operatorname{diag}(k,k_1)$ and $[p\ p_1]$; as $F_*(0)_0=W_*$, $t^{-1}E'=W_*^\iota\cap t^{-1}E'$ and $E\cap E_1=E\cap1^{-1}E_1$ are of the form $E\cap t^{-1}E'$, with $E=\bigoplus_{i\in\iota}[0,0]$ in the first case, and
\[
 E(F_*)\cap t^{-1}E'(F_*)=[p\ 0]\Bigl((Y_*\oplus Y'_*)\cap K^{-1}0\Bigr),\qquad K=\left[\begin{smallmatrix}k&0\\0&k'\\tp&-p'\end{smallmatrix}\right].
\]
Let $\bar k=\left[\begin{smallmatrix}k\\p\end{smallmatrix}\right]$ and $\operatorname{pr}:W_*^{\mu\sqcup\iota}\to W_*^\mu$. Then $\bar kY_*\cap\operatorname{pr}^{-1}0=0\oplus E(F_*)$ and $\operatorname{pr}\bar kY_*=kY_*$, so by Lemma~\ref{md:lem:relid}(4) (with $B=0$) and Lemma~\ref{c0:lem:lambda}(5),
\[
 \lambda_*(E(F_*))=\lambda_*(\bar kY_*)-\lambda_*(kY_*),\qquad wY_*=\sum_{j\in\nu}w_{\cdot j}F_*(x_j)_{b_j}\quad(w\in\Q^{\mu\times\nu}).
\]
As $wY_*=(qw)Y_*$ for $0\ne q\in\Z$, it suffices to prove: for $w\in\Z^{\mu\times\nu}$, $x\in\mathcal P^\nu$ and $b\in\R^\nu$,
\begin{equation}\label{md:eq:Jcontsum}
 \lambda_a\Bigl(\sum_jw_{\cdot j}F_a(x_j)_{b_j}\Bigr)\longrightarrow\lambda\Bigl(\sum_jw_{\cdot j}F(x_j)_{b_j}\Bigr)\qquad\text{along }\mathcal U .
\end{equation}

\emph{Step 2: integrals.} For $c\in\R$ put $G_*(c)=\lambda_*\bigl(\sum_jw_{\cdot j}F_*(x_j)_{c+b_j}\bigr)$, nonincreasing in $c$ with values in $[0,|\mu|]$. For $\delta\in\R$ the configuration $\mathfrak s_\delta=([w\,|\,1_\mu],x\sqcup0^\mu,(-b)\sqcup\delta^\mu)$ is admissible, and as $F_*(0)=0$, $S^{F_*}_{\mathfrak s_\delta}(c)$ is $W_*^\mu$ for $c\le\delta$ and $\sum_jw_{\cdot j}F_*(x_j)_{c+b_j}$ for $c>\delta$. Hence, for $\delta<\delta'$,
\[
 J_{F_*}(\mathfrak s_\delta)-J_{F_*}(\mathfrak s_{\delta'})=\int_\delta^{\delta'}\bigl(G_*(c)-|\mu|\bigr)\,dc ,\qquad\text{so}\qquad \int_\delta^{\delta'}G_a\longrightarrow\int_\delta^{\delta'}G\quad\text{along }\mathcal U .
\]

\emph{Step 3: laws.} For $\mu=\nu=\{1\}$, $w=(1)$, Step~2 says $\int_\delta^{\delta'}\lambda_a(F_a(y)_c)\,dc\to\int_\delta^{\delta'}\lambda(F(y)_c)\,dc$ for $y\in\mathcal P$. By monotonicity in $c$, for $\varepsilon>0$,
\[
 \frac1\varepsilon\int_b^{b+\varepsilon}\lambda_a(F_a(y)_c)\,dc\le\lambda_a(F_a(y)_b)\le\frac1\varepsilon\int_{b-\varepsilon}^b\lambda_a(F_a(y)_c)\,dc ,
\]
so every limit point of $\lambda_a(F_a(y)_b)$ along $\mathcal U$ lies in $[\lambda(F(y)_{b+\varepsilon}),\lambda(F(y)_{b-\varepsilon})]$ for all $\varepsilon>0$. By the hypothesis on $J$, $F(0)=0$ and $J_F=J$, the function $\vartheta\mapsto\mathbb E\max(G,\vartheta)=J_F(\mathfrak p(y,0;\vartheta))$, $G\sim\operatorname{law}F(y)$, is $\vartheta+\Xi(\|y\|,\vartheta)$ with $\|y\|=\operatorname{dist}_I(y,0)$, so $\operatorname{law}F(y)$ is the centered Gaussian law of variance $\|y\|^2$; it has no atoms unless $\|y\|=0$, that is, $y=0$ (Lemma~\ref{md:lem:normI}, whose proof of this point does not use $J$). Hence
\begin{equation}\label{md:eq:Jcontlaw}
 \lambda_a(F_a(y)_b)\longrightarrow\lambda(F(y)_b)\qquad(y\in\mathcal P,\ b\in\R)
\end{equation}
for $y\ne0$ by the continuity of $c\mapsto\lambda(F(y)_c)$, and for $y=0$ because $F_a(0)_b=W_a$ or $0$ according as $b\le0$ or $b>0$, as for $F$.

\emph{Step 4: values.} For $\varepsilon>0$ put $u_*(\varepsilon)=\sum_j\bigl(\lambda_*(F_*(x_j)_{b_j-\varepsilon})-\lambda_*(F_*(x_j)_{b_j})\bigr)$. By \eqref{eq:relrules} and Lemma~\ref{c0:lem:lambda}(2), (4),
\[
 G_*(-\varepsilon)-G_*(0)\le\sum_j\operatorname{rel}_*\bigl(w_{\cdot j}F_*(x_j)_{b_j-\varepsilon},w_{\cdot j}F_*(x_j)_{b_j}\bigr)\le u_*(\varepsilon),
\]
and $u_a(\varepsilon)\to u(\varepsilon)$ along $\mathcal U$ by \eqref{md:eq:Jcontlaw}; $u(\varepsilon)\to0$ as $\varepsilon\downarrow0$, the steps being left continuous. By monotonicity and Step~2,
\[
 \begin{aligned}
 G_a(0)&\le\frac1\varepsilon\int_{-\varepsilon}^0G_a\longrightarrow\frac1\varepsilon\int_{-\varepsilon}^0G\le G(-\varepsilon)\le G(0)+u(\varepsilon),\\
 G_a(0)&\ge G_a(-\varepsilon)-u_a(\varepsilon)\ge\frac1\varepsilon\int_{-\varepsilon}^0G_a-u_a(\varepsilon)\longrightarrow\frac1\varepsilon\int_{-\varepsilon}^0G-u(\varepsilon)\ge G(0)-u(\varepsilon).
 \end{aligned}
\]
So every limit point of $G_a(0)$ along $\mathcal U$ lies in $[G(0)-u(\varepsilon),G(0)+u(\varepsilon)]$ for all $\varepsilon>0$; this is \eqref{md:eq:Jcontsum}. The last assertion is the case $F_a=F'$ for a second pair $(\mathcal M',F')$ with the properties of $(\mathcal M,F)$. The proof uses the maps only at the points $x_j$ of the leaves of $E$ and at $0$, and the hypotheses only for configurations of these points; this gives the version for $\mathcal Q$.
\end{proof}


\section{Functional data from a pre-model}\label{md:sss:premodel}
We construct functional data with (Z1)--(Z7) (Definition~\ref{md:def:fdata}) from a pre-model (Definition~\ref{md:def:premodel}), a model of the integrated rank on chains of a space of fair coins; the existence of a pre-model is Proposition~\ref{c0:inp:model}. There are three limit procedures: the coins are regrouped into uniform variables on $\{0,\dots,i_1+1\}$ (Proposition~\ref{md:prop:reindex}); every point of $\mathcal P$ is translated by a large common variable to a chain, and the limit of the integrated rank (Proposition~\ref{md:prop:transl}) is realized again (Proposition~\ref{md:prop:realJ}), with the sum laws of Proposition~\ref{md:prop:trsum} and the product law of Proposition~\ref{md:prop:prodlaw}, which rests on the approximating models of Proposition~\ref{md:inp:realQ}, built from graded spaces along chains of steps (Lemmas~\ref{md:lem:graded}--\ref{md:lem:limsup}, Proposition~\ref{md:prop:double}); every point is replaced by a normalized sum of many independent copies (Proposition~\ref{md:prop:smear}).

Theorem~\ref{md:thm:premodel} assembles them. In \cite{abcQ} the pre-model is constructed in \S\S28.3--48.6 and the three procedures are \S\S48.7--51.2. We use the points of a filtered space of \S\ref{rp:sss:points}: the coupling $\nu_{y,y'}$, $\operatorname{dist}$, $\|y\|=\operatorname{dist}(y,0)$, $\langle y,y'\rangle$, $\vartheta\cdot y$ and $y\boxplus y'=2\cdot m(y,y')$ (Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, Definition~\ref{rp:def:boxplus}, Proposition~\ref{rp:prop:points}); $y_b$ is the step of $y$ at $b$, and $\operatorname d(A,B)=\lambda(A)+\lambda(B)-2\lambda(A\cap B)$ on $\mathcal D(\iota)$. Since $m(y,y')$ is the unique midpoint and $\operatorname{dist}(\vartheta\cdot u,\vartheta\cdot u')=\vartheta\operatorname{dist}(u,u')$,
\begin{equation}\label{md:eq:boxchar}
 w=y\boxplus y'\iff\operatorname{dist}(w,2\cdot y)=\operatorname{dist}(y,y')=\operatorname{dist}(w,2\cdot y').
\end{equation}

\emph{Coins and chains.} Let $\Omega_*$ be $\Omega$ or $\Omega_1=\{0,1\}^{\N}$, with index set $\N^2$, resp.\ $\N$, and factor sizes $i_1+2$, resp.\ $2$. Partitions, $\pi_I$, $\pi^I$, families depending on $I$, $H_I$, $q_{x,I}$, $\operatorname{dist}_I$, comparability, $x+x'$, $\xi x$, $hx$, $0$ and $1_I$ are defined on $\Omega_*$ as on $\Omega$ in \S\ref{md:sss:fdata}, and $\mathcal G_*$ is the group of bijections of $\Omega_*$ acting through finite sets (Definition~\ref{md:def:G}).

A \emph{chain} is a family $x$ depending on a finite $I$ with $x(t)=\bot$ for $t\le0$; $\mathcal C_*$ is the set of chains of $\Omega_*$, and $\mathcal C=\mathcal C_*\subseteq\mathcal P$ for $\Omega_*=\Omega$. For a chain, $t\mapsto H_I(x(t))$ is nonincreasing and left continuous on $(0,\infty)$ and $H_I(x(t)\vee\pi_I)=\log|\Omega_I|$ for $t\le0$, so $q_{x,I}(\eta)=|\{t>0:\eta\le H_I(x(t))\}|$ and, by Tonelli's theorem,
\begin{equation}\label{md:eq:gram}
 \langle x,x'\rangle_I:=\int_0^{\log|\Omega_I|}q_{x,I}q_{x',I}\,d\eta=\int_0^\infty\!\!\int_0^\infty\min\bigl(H_I(x(t)),H_I(x'(s))\bigr)\,ds\,dt ,
\end{equation}
which does not depend on $I$; $\operatorname{dist}_I(x,x')^2=\langle x,x\rangle_I-2\langle x,x'\rangle_I+\langle x',x'\rangle_I$. Configurations of chains, admissibility, $J_F$ and rank functionals on chains are defined as in \S\ref{md:sss:fdata}, with $\mathcal C_*$ and $\mathcal G_*$ in place of $\mathcal P$ and $\mathcal G$.

The proofs of Lemmas~\ref{md:lem:G}, \ref{md:lem:points} and~\ref{md:lem:normI} use only these definitions (with the index set $\N$ in place of $\N^2$ for $\Omega_1$); so these lemmas hold on $\Omega_*$, for $\mathcal G_*$ and for chains of $\Omega_*$.

\begin{definition}\label{md:def:premodel}
A \emph{pre-model on $\Omega_*$} consists of a filtered space $\mathcal M$ over $\Q$, a map $F$ from $\mathcal C_*$ to the points of $\mathcal M$ and functions $\Delta_\ell$ ($\ell$ prime) on admissible configurations of chains such that, for $x,x'\in\mathcal C_*$, admissible configurations $\mathfrak s$ of chains and primes $\ell$:
\begin{enumerate}
\item[(PM1)] $\lambda\bigl(\sum_iv'_{\cdot i}F(hx'_i)_{b_i}\bigr)=\lambda\bigl(\sum_iv'_{\cdot i}F(x'_i)_{b_i}\bigr)$ for $v'\in\Z^{\rho\times\kappa}$, $x'\in\mathcal C_*^\kappa$, $b\in\R^\kappa$ and $h\in\mathcal G_*$;
\item[(PM2)] if $x,x'$ are comparable on $I$ and $p,q,r\in\R$ satisfy $p^2=\langle x,x\rangle_I$, $pq=\langle x,x'\rangle_I$, $q^2+r^2=\langle x',x'\rangle_I$, then $\lambda(F(x)_a\cap F(x')_b)=\Pr(a\le pZ_1,\ b\le qZ_1+rZ_2)$ for all $a,b\in\R$;
\item[(PM3)] $F(x+x')=F(x)\boxplus F(x')$ if $x,x'$ depend on disjoint sets;
\item[(PM4)] (Z7)(a) holds for $S,S'$ in the families generated by the steps $F(x)_b$ of chains depending on $I$, resp.\ $I'$;
\item[(PM5)] $J_F$ is a rank functional on chains, and $\beta'\mapsto J_F(\mathfrak s[\beta'])$ is convex;
\item[(PM6)] $\Delta_\ell$ is a rank functional on chains, $\Delta_\ell(\mathfrak s^i_{\ell,1})=\Delta_\ell(\mathfrak s)$ if $\mathfrak s^i_{\ell,1}$ is admissible, and (Z4) holds with $J=J_F$.
\end{enumerate}
A \emph{pre-model} is a pre-model on $\Omega_1$.
\end{definition}

The integral $J_F(\mathfrak s)$ converges: by Lemma~\ref{md:lem:pmbase}(1) below, the laws of the $F(x_i)$ are Gaussian, and for unit columns $v_{\cdot c(j)}=e_j$, $\bigoplus_{j\in\rho}F(x_{c(j)})_{b-\beta_{c(j)}}\subseteq S^F_{\mathfrak s}(b)$, so by Lemma~\ref{c0:lem:lambda}(4), (5)
\[
 \sum_{j\in\rho}\lambda\bigl(F(x_{c(j)})_{b-\beta_{c(j)}}\bigr)\le\lambda\bigl(S^F_{\mathfrak s}(b)\bigr)\le\sum_{i\in\kappa}\lambda\bigl(F(x_i)_{b-\beta_i}\bigr).
\]
The two clauses of (PM5) are not among the data of the pre-model of \cite{AAC}: for a pre-model (on $\Omega_1$) they follow from (PM1)--(PM4) by Proposition~\ref{pm:prop:pm5} (on $\Omega$ they are obtained by the limit in Proposition~\ref{md:prop:reindex}); they are used for $F$ on $\Omega$ in Propositions~\ref{md:prop:reindex} and~\ref{md:prop:transl}.

\begin{lemma}[Pairs and Lipschitz bounds]\label{md:lem:Jgen}
Let $\mathcal M$ be a filtered space over $\Q$, $\mathcal X$ one of the sets $\mathcal C_*$, $\mathcal P$, and $F$ a map from $\mathcal X$ to the points of $\mathcal M$; configurations of points of $\mathcal X$, admissibility, rank functionals and $J_F$ are as in \S\ref{md:sss:fdata} (for $\mathcal X=\mathcal C_*$, as in the paragraph on coins and chains above).
\begin{enumerate}
\item For points $y,y'$ of $\mathcal M$, $\vartheta\in\R$ and $(U,V)\sim\nu_{y,y'}$,
\[
 \int_\R\bigl(\lambda(y_b+y'_{b-\vartheta})-\mathbf 1_{b<0}\bigr)\,db=\vartheta+m_{y'}+\mathbb E\max(U-V-\vartheta,0),
\]
and $\mathbb E\max(U-V-\vartheta,0)\le\operatorname{dist}(y,y')$ for $\vartheta\ge0$.
In particular $J_F(\mathfrak p(y,y';\vartheta))=\vartheta+m_{F(y')}+\mathbb E\max(U-V-\vartheta,0)$ for $y,y'\in\mathcal X$ and $(U,V)\sim\nu_{F(y),F(y')}$.
\item For families $(u_i)_{i\in\kappa}$, $(u'_i)_{i\in\kappa}$ of points of $\mathcal M$, $v\in\Z^{\rho\times\kappa}$, $\beta\in\R^\kappa$ and $S_u(b)=\sum_iv_{\cdot i}(u_i)_{b-\beta_i}$,
\begin{equation}\label{md:eq:Jlip}
 \int_\R\bigl|\lambda(S_u(b))-\lambda(S_{u'}(b))\bigr|\,db\le\sum_i\operatorname{dist}(u_i,u'_i).
\end{equation}
\item Suppose $m_{F(y)}=0$ for all $y\in\mathcal X$. Let $f$ be a rank functional on configurations of points of $\mathcal X$ with $f\le J_F$, and $\mathfrak s=(v,y,\beta)$, $\mathfrak s'=(v,y',\beta)$ admissible. Then
\[
 |f(\mathfrak s)-f(\mathfrak s')|\le2\sum_i\operatorname{dist}(F(y_i),F(y'_i)),\qquad |J_F(\mathfrak s)-J_F(\mathfrak s')|\le\sum_i\operatorname{dist}(F(y_i),F(y'_i)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By modularity and \eqref{rp:eq:coupling},
\[
 \lambda(y_b+y'_{b-\vartheta})=\Pr(\max(U,V+\vartheta)\ge b),
\]
so the integral is $\mathbb E\max(U,V+\vartheta)=\vartheta+\mathbb EV+\mathbb E\max(U-V-\vartheta,0)$, with $\mathbb EV=m_{y'}$. For $\vartheta\ge0$, $\mathbb E\max(U-V-\vartheta,0)\le\mathbb E|U-V|\le\operatorname{dist}(y,y')$ (Lemma~\ref{rp:lem:metric}(4)). The configuration $\mathfrak p(y,y';\vartheta)$ is admissible and $S^F(b)=F(y)_b+F(y')_{b-\vartheta}$.

(2) $\operatorname d$ of sums is at most the sum of the $\operatorname d$ of the summands, and $\operatorname d(tA,tB)\le\operatorname d(A,B)$ (Lemma~\ref{c0:lem:lambda}(4)), so $|\lambda(S_u(b))-\lambda(S_{u'}(b))|\le\sum_i\operatorname d((u_i)_{b-\beta_i},(u'_i)_{b-\beta_i})$; integrate and use Lemma~\ref{rp:lem:metric}(4).

(3) The second inequality is (2) for $u_i=F(y_i)$, $u'_i=F(y'_i)$. First inequality: duplicating a column does not change $f$ ((F3) in both directions); after duplicating column $i$ we change the two copies one after the other, so it suffices to show $f(\mathfrak s)\le f(\mathfrak s')+\operatorname{dist}(F(y_i),F(y'_i))$ when $y,y'$ differ only at $i$ and the columns $k\ne i$ contain all unit columns.

Let $D=\operatorname{diag}((y'_i),(\beta_i))$, $P=((1\ 1),(y_i,y'_i),(\beta_i,\beta_i))$, and let $D\oplus_{u}\mathfrak s$ have $u=e_i$. The matrix of $D\oplus_u\mathfrak s$ has the columns $(1;0)$, $(1;v_{\cdot i})$ and $(0;v_{\cdot k})$ $(k\ne i)$; that of $P\oplus\mathfrak s'$ has $(1;0)$, $(1;0)$, $(0;v_{\cdot k})$ $(k\in\kappa)$. With the unimodular $p(z;w)=(z;w+zv_{\cdot i})$,
\[
 (1;v_{\cdot i})=p(1;0)\ [\text{point }y_i],\qquad (1;0)=p(1;0)-p(0;v_{\cdot i})\ [\text{point }y'_i],\qquad (0;v_{\cdot k})=p(0;v_{\cdot k}),
\]
so (F3) applies. With (F1), (F2),
\[
 \beta_i+f(\mathfrak s)=f(D\oplus\mathfrak s)\le f(D\oplus_u\mathfrak s)\le f(P\oplus\mathfrak s')=f(\mathfrak s')+\beta_i+f(\mathfrak p(y_i,y'_i;0)),
\]
and $f(\mathfrak p(y_i,y'_i;0))\le J_F(\mathfrak p(y_i,y'_i;0))\le\operatorname{dist}(F(y_i),F(y'_i))$ by (1) with $m_{F(y'_i)}=0$. Exchange $\mathfrak s,\mathfrak s'$.
\end{proof}

\begin{lemma}\label{md:lem:pmbase}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega_*$, $x,x'\in\mathcal C_*$ comparable on $I$, and $\xi>0$. Then:
\begin{enumerate}
\item $\lambda(F(x)_b)=\Pr(b\le\|x\|_IZ)$ with $\|x\|_I=\langle x,x\rangle_I^{1/2}$; in particular $\int u\,d\operatorname{law}F(x)=0$ and $\|F(x)\|=\|x\|_I$;
\item $F(0)=0$ and $F(\xi x)=\xi\cdot F(x)$;
\item $\nu_{F(x),F(x')}$ is the law of $(pZ_1,qZ_1+rZ_2)$ for $(p,q,r)$ as in (PM2); hence $\operatorname{dist}(F(x),F(x'))=\operatorname{dist}_I(x,x')$;
\item for $y,y'\in\mathcal C_*$ and $\vartheta\in\R$, with $(U,V)\sim\nu_{F(y),F(y')}$,
\[
 J_F(\mathfrak p(y,y';\vartheta))=\vartheta+\mathbb E\max(U-V-\vartheta,0)\le\vartheta+\operatorname{dist}(F(y),F(y'))\quad(\vartheta\ge0),
\]
and $J_F(\mathfrak p(x,x';\vartheta))=\vartheta+\Xi(\operatorname{dist}_I(x,x'),\vartheta)$;
\item $J_F(\mathfrak s^i_{q,0})=J_F(\mathfrak s)$ for $0\ne q\in\Z$, and $J_F(\xi\mathfrak s)=\xi J_F(\mathfrak s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $x$ is comparable with itself; (PM2) with $p=q=\|x\|_I$, $r=0$ and $a=b$, and ($\Phi$4).

(2) $q_{0,I}=0$, so $\lambda(F(0)_b)=\mathbf 1_{b\le0}$ by (1), and $F(0)_b\in\{W,0\}$ by strict monotonicity of $\lambda$. The values of $\xi x$ are values of $x$, so $x,\xi x$ are comparable, and $q_{\xi x,I}=\xi q_{x,I}$. By (PM2) with $(p,q,r)=(\|x\|_I,\xi\|x\|_I,0)$ and (1),
\[
 \lambda\bigl(F(x)_{b/\xi}\cap F(\xi x)_b\bigr)=\Pr\bigl(b\le\xi\|x\|_IZ\bigr)=\lambda(F(x)_{b/\xi})=\lambda(F(\xi x)_b),
\]
so $F(\xi x)_b=F(x)_{b/\xi}=(\xi\cdot F(x))_b$.

(3) The coupling is determined by its values on quadrants (Lemma~\ref{rp:lem:coupling}); by Lemma~\ref{rp:lem:metric},
\[
 \operatorname{dist}^2=\mathbb E(pZ_1-qZ_1-rZ_2)^2=p^2-2pq+q^2+r^2=\operatorname{dist}_I(x,x')^2.
\]

(4) Lemma~\ref{md:lem:Jgen}(1) with $\mathcal X=\mathcal C_*$ and $m_{F(y')}=0$ by (1). For comparable $x,x'$, $U-V\sim N(0,\operatorname{dist}_I(x,x')^2)$ by (3).

(5) $qv_{\cdot i}A=v_{\cdot i}A$ for a $\Q$-subspace $A$; and $S^F_{\xi\mathfrak s}(b)=S^F_{\mathfrak s}(b/\xi)$ by (2); substitute $b=\xi b'$.
\end{proof}

\begin{lemma}\label{md:lem:peel}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega_*$.
\begin{enumerate}
\item If $y,u,w\in\mathcal C_*$ are pairwise comparable on $I$ and $q_{y,I}=q_{u,I}+q_{w,I}$, then $F(y)=F(u)\boxplus F(w)$.
\item For $y,y'\in\mathcal C_*$ depending on $I$, with $H_I(Y\mid Y')=H_I(Y\wedge Y')-H_I(Y')$,
\[
 \operatorname{dist}(F(y),F(y'))\le\int_0^\infty\Bigl(\sqrt{H_I(y(t)\mid y'(t))}+\sqrt{H_I(y'(t)\mid y(t))}\Bigr)\,dt .
\]
\item Let $f$ be a rank functional on chains with $f\le J_F$, $\mathfrak s=(v,y,\beta)$ and $\mathfrak s'=(v,y',\beta)$ admissible. Then
\[
 |f(\mathfrak s)-f(\mathfrak s')|\le2\sum_i\operatorname{dist}(F(y_i),F(y'_i)),\qquad |J_F(\mathfrak s)-J_F(\mathfrak s')|\le\sum_i\operatorname{dist}(F(y_i),F(y'_i)).
\]
The second inequality holds for arbitrary families of points in place of $(F(y_i))$, $(F(y'_i))$ (\eqref{md:eq:Jlip}).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $2u$ is comparable with $y$ and $F(2u)=2\cdot F(u)$ (Lemma~\ref{md:lem:pmbase}(2)). By Lemma~\ref{md:lem:pmbase}(3),
\[
 \operatorname{dist}(F(y),2\cdot F(u))=\|q_{y,I}-2q_{u,I}\|_{L^2}=\|q_{w,I}-q_{u,I}\|_{L^2}=\operatorname{dist}(F(u),F(w)),
\]
and symmetrically for $w$; apply \eqref{md:eq:boxchar}.

(2) For a partition $Y\ge\pi_I$ let $[Y]$ be the chain with value $Y$ on $(0,1]$ and $\top$ on $(1,\infty)$; then $q_{[Y],I}=\mathbf 1_{[0,H_I(Y)]}$. For $Z\le Y$, $[Z],[Y]$ are comparable and $\operatorname{dist}(F[Z],F[Y])^2=H_I(Z)-H_I(Y)$; with $Z=Y\wedge Y'$ and the triangle inequality,
\[
 \operatorname{dist}(F[Y],F[Y'])\le\sqrt{H_I(Y\mid Y')}+\sqrt{H_I(Y'\mid Y)}.
\]

Let $a>0$ be the first jump of $y$ or $y'$ on $(0,\infty)$, with values $Y$, $Y'$ on $(0,a]$, and $\tau_ay(t)=y(t+a)$ $(t>0)$, $\tau_ay(t)=\bot$ $(t\le0)$. The chains $y$, $a[Y]$, $\tau_ay$ are comparable (their values are values of $y$) with $q_{y,I}=q_{a[Y],I}+q_{\tau_ay,I}$, so $F(y)=a\cdot F[Y]\boxplus F(\tau_ay)$ by (1) and Lemma~\ref{md:lem:pmbase}(2); the same holds for $y'$. By ($\Phi$1), ($\Phi$2),
\[
 \operatorname{dist}(F(y),F(y'))\le a\operatorname{dist}(F[Y],F[Y'])+\operatorname{dist}(F(\tau_ay),F(\tau_ay')).
\]
Let $\phi_{y,y'}(t)=\sqrt{H_I(y(t)\mid y'(t))}+\sqrt{H_I(y'(t)\mid y(t))}$ and let $n(y,y')$ be the number of points of $(0,\infty)$ at which $y$ or $y'$ jumps. We prove (2) by induction on $n(y,y')$. If $n(y,y')=0$, then $y,y'$ are constant on $(0,\infty)$ and equal to $\top$ for large $t$, so $y=y'=0$ and both sides vanish.

If $n(y,y')\ge1$, then $\tau_ay,\tau_ay'\in\mathcal C_*$ depend on $I$ (their values are values of $y,y'$), their jumps on $(0,\infty)$ are the points $b-a$ for the jumps $b>a$ of $y,y'$, so $n(\tau_ay,\tau_ay')=n(y,y')-1$, and $\phi_{\tau_ay,\tau_ay'}(t)=\phi_{y,y'}(t+a)$, $\phi_{y,y'}=\sqrt{H_I(Y\mid Y')}+\sqrt{H_I(Y'\mid Y)}$ on $(0,a]$. By the display, the bound for $F[Y],F[Y']$ and the induction hypothesis,
\[
 \operatorname{dist}(F(y),F(y'))\le a\Bigl(\sqrt{H_I(Y\mid Y')}+\sqrt{H_I(Y'\mid Y)}\Bigr)+\int_0^\infty\phi_{y,y'}(t+a)\,dt=\int_0^\infty\phi_{y,y'}(t)\,dt .
\]

(3) Lemma~\ref{md:lem:Jgen}(3) with $\mathcal X=\mathcal C_*$, as $m_{F(y)}=0$ for all chains $y$ by Lemma~\ref{md:lem:pmbase}(1).
\end{proof}

\begin{lemma}\label{md:lem:starlim}
Let $\mathfrak s=(v,x,\beta)$ be admissible, $\mathcal U$ an ultrafilter on a set $A$, $J_a,J$ $(a\in A)$ real functions on $\{\mathfrak s[\beta']:\beta'\in\R^\kappa\}$ and $D_a,D\in\R$ with $J_a(\mathfrak s[\beta'])\to J(\mathfrak s[\beta'])$ for all $\beta'$ and $D_a\to D$ along $\mathcal U$.

Suppose that for every $\varepsilon>0$, for $\mathcal U$-almost all $a$ there are a subgradient $c$ of $J_a$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with $D_a\le E_v(w)+\varepsilon$. Then there are a subgradient $c$ of $J$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with $D\le E_v(w)$.
\end{lemma}

\begin{proof}
The set $\mathcal W(v)=\bigcup_c\mathcal W(v;c)$ of $w\ge0$ with $w_{jk}=0$ for $v_{jk}=0$ and $\sum_kw_{jk}=1$ $(j\in\rho)$ is compact, $c$ is the vector of column sums of $w$, and $E_v$ is continuous on $\mathcal W(v)$ ($|v_{jk}|\ge1$ on the support).

Let $B_n\in\mathcal U$ be the set of $a$ for which the hypothesis holds with $\varepsilon=1/n$, and $\mathcal V$ an ultrafilter on $A\times\N$ containing the sets $\{(a,n):n\ge n_0,\ a\in B\cap B_n\}$ $(B\in\mathcal U,\ n_0\in\N)$, which have the finite intersection property.

Choose $(c_{a,n},w_{a,n})$ for $\varepsilon=1/n$ when $a\in B_n$; $w_{a,n}\to w$ and $c_{a,n}\to c$ along $\mathcal V$, $w\in\mathcal W(v;c)$. Passing to the limit along $\mathcal V$ in $J_a(\mathfrak s[\beta'])\ge J_a(\mathfrak s)+\sum_kc_{a,n,k}(\beta'_k-\beta_k)$ and in $D_a\le E_v(w_{a,n})+1/n$ gives the claim.
\end{proof}

\begin{proposition}\label{md:prop:reindex}
Let $(\mathcal M,F,\Delta)$ be a pre-model. Then there is a pre-model $(\mathcal M,F',\Delta')$ on $\Omega$, with the same $\mathcal M$.
\end{proposition}

\begin{proof}
\emph{Coin approximation.} Fix an injection $e:\N^2\times\N\to\N$; for $i\in\N^2$ and $k\in\N$ put $d_i=i_1+2$,
\[
 N_k(\omega,i)=\sum_{r<k}\omega_{e(i,r)}2^{k-1-r},\qquad A_k(\omega)_i=\Bigl\lfloor\frac{d_iN_k(\omega,i)}{2^k}\Bigr\rfloor\in\{0,\dots,d_i-1\}\qquad(\omega\in\Omega_1),
\]
and, for $x\in\mathcal C$ depending on $I$, $A_k^*x(t)=\bot$ $(t\le0)$, $A_k^*x(t)=A_k^{-1}x(t)$ $(t>0)$, a chain of $\Omega_1$ depending on $C_k(I)=e(I\times[0,k))$. The $N_k(\cdot,i)$, $i\in I$, are independent and uniform on $[0,2^k)$. For $k\le k'$, $N_{k'}/2^{k'}\in[N_k/2^k,(N_k+1)/2^k)$, so $A_{k'}(\omega)_i\ne A_k(\omega)_i$ forces $\phi(N_k)\ne\phi(N_k+1)$ for $\phi(n)=\lfloor d_in/2^k\rfloor$, which happens for at most $\phi(2^k)=d_i$ values of $N_k$. Hence
\begin{equation}\label{md:eq:stab}
 \Pr\bigl(A_k|_I\ne A_{k'}|_I\bigr)\le2^{-k}\sum_{i\in I}d_i ,
\end{equation}
and $\Pr(A_k(\omega)_i=c)\in[2^{-k}\lfloor2^k/d_i\rfloor,2^{-k}\lceil2^k/d_i\rceil]$, so the law $p_k$ of $A_k|_I$ tends to the uniform law on $\Omega_I$.

\emph{Continuity.} Let $x\in\mathcal C$ depend on $I$ with $x(t)=\top$ for $t>T$, and let $A,A':\Omega_1\to\Omega$ be such that $A|_I,A'|_I$ depend on the coins in a finite $J$, and $p=\Pr(A|_I\ne A'|_I)$. For a partition $Y\ge\pi_I$, revealing first the indicator of $\{A|_I\ne A'|_I\}$,
\[
 H_J(A^{-1}Y\mid A'^{-1}Y)\le h(p)+p\log|\Omega_I|,\qquad h(p)=-p\log p-(1-p)\log(1-p).
\]
By Lemma~\ref{md:lem:peel}(2),
\begin{equation}\label{md:eq:pullcont}
 \operatorname{dist}\bigl(F(A^*x),F(A'^*x)\bigr)\le2T\sqrt{h(p)+p\log|\Omega_I|}.
\end{equation}
By \eqref{md:eq:stab} and \eqref{md:eq:pullcont}, $(F(A_k^*x))_k$ is a Cauchy sequence of points of $\mathcal M$; let $F'(x)$ be its limit (Lemma~\ref{rp:lem:densecomplete}).

\emph{Steps and expressions.} If $y_k\to y$ in the points of $\mathcal M$ and $\operatorname{law}(y)$ has no atom, then $\operatorname d(y_{k,b},y_b)\to0$ for every $b$ (Lemma~\ref{md:lem:approx}(2)). Each of $A\mapsto A+C$, $A\cap C$, $tA$, $t^{-1}A$ is $1$-Lipschitz for $\operatorname d$ (for $A\subseteq B$ by modularity and rank--nullity, (C5), and in general through $A\cap B$).

Hence for an expression $E$ (built from finitely many steps and $0$ by $\cap$, $+$, images and preimages by rational matrices), $\lambda(E)$ is continuous in the steps. For $x\neq0$, $\operatorname{law}F'(x)$ is the limit of the centered Gaussian laws of the $F(A_k^*x)$ (Lemma~\ref{md:lem:pmbase}(1)), with variances $\langle A_k^*x,A_k^*x\rangle\to\langle x,x\rangle_I>0$: by \eqref{md:eq:gram}, $H_{C_k(I)}(A_k^{-1}Y)$ is the entropy of $Y$ under $p_k$, which tends to $H_I(Y)$, with dominated convergence on $[0,T]^2$. For $x=0$, $A_k^*x=0$. So expressions in the steps of $F(A_k^*x')$ converge to those of $F'$ in $\lambda$.

\emph{(PM1)--(PM4) for $F'$.} Let $h\in\mathcal G$ act through $I$ with bijection $h_I$ of $\Omega_I$. Matching, for each $a\in\Omega_I$, as many coin strings over $a$ as possible bijectively with strings over $h_I^{-1}a$, and completing arbitrarily, gives $h_k\in\mathcal G_1$ acting through $C_k(I)$ with
\[
 \Pr\bigl(h^{-1}A_k\ne A_kh_k^{-1}\ \text{on }I\bigr)=\tfrac12\sum_{a\in\Omega_I}|p_k(a)-p_k(h_I^{-1}a)|\longrightarrow0 .
\]
By \eqref{md:eq:pullcont}, $\operatorname{dist}(F(A_k^*(hx)),F(h_kA_k^*x))\to0$ for every $x$ depending on $I$; (PM1) for $F$ and $h_k$ and the continuity of expressions give (PM1) for $F'$. For $x,x'$ comparable on $I$, $A_k^*x,A_k^*x'$ are comparable, $\langle A_k^*x,A_k^*x'\rangle\to\langle x,x'\rangle_I$ as above, and the Gaussian laws of (PM2) converge weakly (by the Cauchy--Schwarz inequality in \eqref{md:eq:gram} numbers $p,q,r$ as in (PM2) exist, and the law of $(pZ_1,qZ_1+rZ_2)$ depends only on $p^2$, $pq$, $q^2+r^2$); for $x,x'\ne0$ the limit has continuous marginals, so quadrant probabilities converge, and (PM2) follows.

If $x=0\ne x'$, then $F'(x)=0$, both sides are $\mathbf 1_{a\le0}$ times their values for the pair $(x',x')$ at $(b,b)$, and that pair is covered. If $x'=0\ne x$, then $q^2+r^2=\langle0,0\rangle_I=0$ gives $q=r=0$, $F'(x')=0$, and both sides are $\mathbf 1_{b\le0}$ times their values for the pair $(x,x)$ at $(a,a)$: $\lambda(F'(x)_a\cap F'(0)_b)=\mathbf 1_{b\le0}\lambda(F'(x)_a)$ and
\[
 \Pr(a\le pZ_1,\ b\le0)=\mathbf 1_{b\le0}\Pr(a\le|p|Z_1).
\]

If $x=x'=0$ both sides are $\mathbf 1_{a\le0}\mathbf 1_{b\le0}$. $A_k^*(x+x')=A_k^*x+A_k^*x'$ with $C_k(I)\cap C_k(I')=\varnothing$, and $\boxplus$ is continuous ($\Phi$2): (PM3). $S\otimes S'$ is an expression in the steps, and $C_k(I)\cap C_k(I')=\varnothing$: (PM4).

\emph{$J_{F'}$ and $\Delta'$.} For admissible $\mathfrak s=(v,x,\beta)$ put $\mathfrak s_k=(v,A_k^*x,\beta)$. By Lemma~\ref{md:lem:peel}(3), $J_F(\mathfrak s_k)\to J_{F'}(\mathfrak s)$ and $(\Delta_\ell(\mathfrak s_k))_k$ is Cauchy; put $\Delta'_\ell(\mathfrak s)=\lim_k\Delta_\ell(\mathfrak s_k)$.

The operations in (F1)--(F4) and $\mathfrak s\mapsto\mathfrak s^i_{\ell,1}$ commute with $\mathfrak s\mapsto\mathfrak s_k$ ($A_k^*$ preserves sums of chains on disjoint sets, and $h$ is replaced by $h_k$ as above with Lemma~\ref{md:lem:peel}(3)), so (PM5), (PM6) and $\Delta'_\ell\le J_{F'}$ pass to the limit; the star inequality passes by Lemma~\ref{md:lem:starlim}, along any nonprincipal ultrafilter on $\N$, with $J_k(\mathfrak s[\beta'])=J_F(\mathfrak s_k[\beta'])$ (note $\mathfrak s[\beta']_k=\mathfrak s_k[\beta']$) and
\[
 D_k=\sum_{\ell\in\mathcal P'}\log\ell\,(J_F-\Delta_\ell)(\mathfrak s_k),
\]
which tends to $\sum_{\ell\in\mathcal P'}\log\ell\,(J_{F'}-\Delta'_\ell)(\mathfrak s)$ as $\mathcal P'$ is finite.
\end{proof}

\emph{Translations.} For $x\in\mathcal P$ depending on $I$ and $\varrho\ge0$, $x^{\varrho,I}$ is the family of \S\ref{md:sss:fdata}; for a configuration $\mathfrak s=(v,x,\beta)$ depending on $I$ put $\mathfrak s^{\varrho,I}=(v,(x_k^{\varrho,I})_k,\beta)$. In the following lemma the steps of a point $u$ of a filtered space are written $u_b$, and $m_u=\int a\,d\operatorname{law}(u)(a)$.

\begin{lemma}[Sums with a common point]\label{md:lem:trbound}
Let $\mathcal M$ be a filtered space over a field, $v\in\Z^{\rho\times\kappa}$ a matrix having every unit column $e_j$ $(j\in\rho)$ among its columns, and $\beta\in\R^\kappa$. For a family $u=(u_i)_{i\in\kappa}$ of points put
\[
 S_u(b)=\sum_{i\in\kappa}v_{\cdot i}(u_i)_{b-\beta_i}\in\mathcal D(\rho),\qquad J_{v,\beta}(u)=\int_\R\bigl(\lambda(S_u(b))-|\rho|\mathbf 1_{b<0}\bigr)\,db .
\]
The integral converges, and for every point $z$,
\[
 J_{v,\beta}\bigl((z\boxplus u_i)_{i\in\kappa}\bigr)\le J_{v,\beta}(u)+|\rho|\,m_z .
\]
\end{lemma}

\begin{proof}
With unit columns $v_{\cdot c(j)}=e_j$, Lemma~\ref{c0:lem:lambda}(4), (5) gives
\[
 \sum_j\lambda((u_{c(j)})_{b-\beta_{c(j)}})\le\lambda(S_u(b))\le\sum_i\lambda((u_i)_{b-\beta_i}).
\]
For a point $y$ we have $\lambda(y_b)=\operatorname{law}(y)([b,\infty))$ with $\int|a|\,d\operatorname{law}(y)<\infty$ by ($\Phi$4). Hence the integral converges.

\emph{Step 1: $z$ and the $u_i$ step-finite.} Let $z$ have the distinct steps $W=Z_0\supsetneq Z_1\supsetneq\dots\supsetneq Z_n\supsetneq Z_{n+1}=0$, with $z_a=Z_k$ for $a_{k-1}<a\le a_k$ $(a_{-1}=-\infty)$ and $z_a=0$ for $a>a_n$, as in \S\ref{rp:sss:points}. By Proposition~\ref{rp:prop:points}(1) and the definition of the sum of step-finite points, for a step-finite point $y$,
\[
 (z\boxplus y)_c=\bigvee_{a\in\R}z_a\cap y_{c-a}=\sum_{k=0}^nZ_k\cap y_{c-a_k}\qquad(c\in\R),
\]
since $y_{c-a}\subseteq y_{c-a_k}$ for $a_{k-1}<a\le a_k$. As $v_{\cdot i}(Z_k\cap Y)\subseteq Z_k^\rho\cap v_{\cdot i}Y$ for $Y\in\mathfrak L$,
\[
 S_{z\boxplus u}(b)\subseteq X(b):=\sum_{k=0}^nZ_k^\rho\cap A_k,\qquad A_k=S_u(b-a_k),\qquad A_0\subseteq A_1\subseteq\dots\subseteq A_n .
\]
Put $X_k=\sum_{j\ge k}Z_j^\rho\cap A_j$, so $X_0=X(b)$ and $X_{n+1}=0$. By Lemma~\ref{c0:lem:lambda}(2), and since $X_{k+1}\supseteq Z_{k+1}^\rho\cap A_{k+1}\supseteq Z_{k+1}^\rho\cap A_k$,
\[
 \lambda(X_k)-\lambda(X_{k+1})=\lambda(Z_k^\rho\cap A_k)-\lambda(Z_k^\rho\cap A_k\cap X_{k+1})\le\lambda(Z_k^\rho\cap A_k)-\lambda(Z_{k+1}^\rho\cap A_k).
\]
With $g_k(c)=\lambda(Z_k^\rho\cap S_u(c))$, so that $g_0=\lambda(S_u(\cdot))$ and $g_{n+1}=0$, summation over $k$ and summation by parts give
\[
 \lambda\bigl(S_{z\boxplus u}(b)\bigr)\le\sum_{k=0}^n\bigl(g_k(b-a_k)-g_{k+1}(b-a_k)\bigr)=g_0(b-a_0)+\sum_{k=1}^n\bigl(g_k(b-a_k)-g_k(b-a_{k-1})\bigr).
\]
Each $g_k$ is nonincreasing, equal to $\lambda(Z_k^\rho)=|\rho|\lambda(Z_k)$ near $-\infty$ and to $0$ near $+\infty$, because $S_u(c)=W^\rho$ for $c$ small (unit columns) and $S_u(c)=0$ for $c$ large. Hence $\int_\R(g_k(b-a_k)-g_k(b-a_{k-1}))\,db=(a_k-a_{k-1})|\rho|\lambda(Z_k)$, $\int_\R(g_0(b-a_0)-|\rho|\mathbf 1_{b<0})\,db=J_{v,\beta}(u)+|\rho|a_0$, and
\[
 J_{v,\beta}\bigl((z\boxplus u_i)_i\bigr)\le J_{v,\beta}(u)+|\rho|\Bigl(a_0+\sum_{k=1}^n(a_k-a_{k-1})\lambda(Z_k)\Bigr)=J_{v,\beta}(u)+|\rho|\,m_z ,
\]
since $m_z=\int_0^\infty\lambda(z_a)\,da-\int_{-\infty}^0(1-\lambda(z_a))\,da$.

\emph{Step 2: the general case.} By Lemma~\ref{rp:lem:densecomplete}(1) there are step-finite $z^n\to z$ and $u_i^n\to u_i$; then $z^n\boxplus u_i^n\to z\boxplus u_i$ by ($\Phi$2), $J$ is continuous by \eqref{md:eq:Jlip}, and $|m_z-m_{z'}|\le\int|a-a'|\,d\nu_{z,z'}\le\operatorname{dist}(z,z')$ (Lemma~\ref{rp:lem:metric}(4)).
\end{proof}

\begin{proposition}[Translation of a pre-model]\label{md:prop:transl}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega$, $\mathfrak s=(v,x,\beta)$ an admissible configuration of points of $\mathcal P$ depending on $I$, and $\varrho_0>0$ with $x_k(t)=\bot$ for all $k$ and $t\le-\varrho_0$.
\begin{enumerate}
\item For $\varrho\ge\varrho_0$, $\mathfrak s^{\varrho,I}$ is an admissible configuration of chains depending on $I$, with $q_{x_k^{\varrho,I},I}=q_{x_k,I}+\varrho$ on $(0,\log|\Omega_I|]$; $J_F(\mathfrak s^{\varrho,I})$ and $\Delta_\ell(\mathfrak s^{\varrho,I})$ do not depend on $I$; $\varrho\mapsto J_F(\mathfrak s^{\varrho,I})$ is nonincreasing; and, for unit columns $v_{\cdot c(j)}=e_j$,
\[
 \sum_{j\in\rho}\beta_{c(j)}\le\Delta_\ell(\mathfrak s^{\varrho,I})\le J_F(\mathfrak s^{\varrho,I}).
\]
\item Let $\mathcal V$ be a nonprincipal ultrafilter on $\N$. The functions
\[
 J(\mathfrak s)=\lim_{\varrho\to\infty}J_F(\mathfrak s^{\varrho,I}),\qquad \Delta^\infty_\ell(\mathfrak s)=\lim_{n\to\mathcal V}\Delta_\ell(\mathfrak s^{n,I})
\]
on admissible configurations of points of $\mathcal P$ satisfy (Z4) and (Z6).
\item Let $\varrho\ge\varrho_0$ and let $y\in\mathcal P$ depend on $I$ with $y(t)=\bot$ for $t\le-\varrho_0$. Then:
\begin{enumerate}
\item[(a)] $y^{\varrho,I''}=y^{\varrho,I}+\varrho1_{I''\setminus I}$ for every finite $I''\supseteq I$;
\item[(b)] if $y'\in\mathcal P$ depends on $I'$, $I\cap I'=\varnothing$ and $y'(t)=\bot$ for $t\le-\varrho_0$, then $(y+y')^{\varrho,I\cup I'}=y^{\varrho,I}+y'^{\varrho,I'}$;
\item[(c)] $F(y^{\varrho+\sigma,I})=\sigma\cdot F(1_I)\boxplus F(y^{\varrho,I})$ for $\sigma>0$, and $m_{F(1_I)}=0$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $y$ depend on $I$ with $y(t)=\bot$ for $t\le-\varrho_0$, and $\varrho\ge\varrho_0$. For $t\le0$, $y^{\varrho,I}(t)=(\bot\vee\pi_I)\wedge\pi^I=\bot$; for $t>0$, $y^{\varrho,I}(t)=y(t-\varrho)\vee\pi_I\ge\pi_I$. The family $y^{\varrho,I}$ is increasing with finitely many values, left continuous in the sense of \S\ref{md:sss:fdata}, and equal to $\top$ for large $t$.

So $y^{\varrho,I}$ is a chain depending on $I$, $y^{\varrho,I}(t)\vee\pi_I=y(t-\varrho)\vee\pi_I$ for all $t$, and $q_{y^{\varrho,I},I}=q_{y,I}+\varrho$. Admissibility is a condition on $v$.

\emph{Independence of $I$.} Let $I\subseteq I''$, $I''$ finite, and write $y$ as in \eqref{md:eq:ptform}. For $t>\varrho$, $y(t-\varrho)\ge\pi_I\ge\pi_{I''}$, so $y^{\varrho,I''}(t)=y^{\varrho,I}(t)$. For $0<t\le\varrho$, $y(t-\varrho)=[q]\wedge\pi^I$ with $q=q_{t-\varrho}$, and the equivalence relation generated by those of $[q]\wedge\pi^I$ and $\pi_{I''}$ is $q(\omega|_I)=q(\omega'|_I)$, $\omega|_{I''\setminus I}=\omega'|_{I''\setminus I}$ (change first the coordinates in $I$, then those outside $I''$); so
\[
 y^{\varrho,I''}(t)=[q]\wedge\pi_{I''\setminus I}=y^{\varrho,I}(t)\wedge\pi_{I''\setminus I}.
\]
Hence
\[
 y^{\varrho,I''}=y^{\varrho,I}+\varrho1_{I''\setminus I},\qquad \mathfrak s^{\varrho,I''}=\mathfrak s^{\varrho,I}+\varrho1_{I''\setminus I},
\]
with the chain $\varrho1_{I''\setminus I}$ depending on $I''\setminus I$. By (F4) for $J_F$ and $\Delta_\ell$ on chains ((PM5), (PM6)), $f(\mathfrak s^{\varrho,I''})=f(\mathfrak s^{\varrho,I})$ for $f\in\{J_F,\Delta_\ell\}$; two sets $I$, $I'$ are compared with $I\cup I'$ (Lemma~\ref{md:lem:points}(1)).

\emph{Monotonicity.} Let $\sigma>0$. The chains $y^{\varrho+\sigma,I}$, $y^{\varrho,I}$, $\sigma1_I$ are pairwise comparable on $I$ (their joins with $\pi_I$ are among the $y(t)\vee\pi_I$, which form a chain from $\pi_I$ to $\top$), and $q_{\sigma1_I,I}=\sigma$ on $(0,\log|\Omega_I|]$, so $q_{y^{\varrho+\sigma,I},I}=q_{y^{\varrho,I},I}+q_{\sigma1_I,I}$.

By Lemma~\ref{md:lem:peel}(1), $F(y^{\varrho+\sigma,I})=F(\sigma1_I)\boxplus F(y^{\varrho,I})$, and $m_{F(\sigma1_I)}=0$ by Lemma~\ref{md:lem:pmbase}(1). Lemma~\ref{md:lem:trbound} with $z=F(\sigma1_I)$ and $u_i=F(x_i^{\varrho,I})$ gives $J_F(\mathfrak s^{\varrho+\sigma,I})\le J_F(\mathfrak s^{\varrho,I})$.

\emph{Bounds.} $\Delta_\ell\le J_F$ on chains is part of (PM6). Let $\mathfrak d=\operatorname{diag}((x^{\varrho,I}_{c(j)})_j,(\beta_{c(j)})_j)$; its matrix is $1_\rho=vq$ with $q\in\Z^{\kappa\times\rho}$, $q_{c(j)j}=1$ and $q_{kj}=0$ otherwise, so by (F3) and (F2),
\[
 \sum_j\beta_{c(j)}=\Delta_\ell(\mathfrak d)\le\Delta_\ell(\mathfrak s^{\varrho,I}).
\]

(2) By (1) the limits exist and do not depend on $I$ and $\varrho_0$. Finitely many configurations depend on a common $I$ and have a common $\varrho_0$ (Lemma~\ref{md:lem:points}(1)), and
\[
 (\mathfrak s\oplus_u\mathfrak s')^{\varrho,I}=\mathfrak s^{\varrho,I}\oplus_u\mathfrak s'^{\varrho,I},\quad \operatorname{diag}(x,\beta)^{\varrho,I}=\operatorname{diag}(x^{\varrho,I},\beta),\quad (\mathfrak s[\beta'])^{\varrho,I}=\mathfrak s^{\varrho,I}[\beta'],\quad (\mathfrak s^i_{q,c})^{\varrho,I}=(\mathfrak s^{\varrho,I})^i_{q,c},
\]
and the relation between $\mathfrak s$ and $\mathfrak s'$ in (F3) passes to $\mathfrak s^{\varrho,I}$ and $\mathfrak s'^{\varrho,I}$. Hence (F1)--(F3) for $J$ and $\Delta^\infty_\ell$, the convexity of $\beta'\mapsto J(\mathfrak s[\beta'])$, $J(\mathfrak s^i_{q,0})=J(\mathfrak s)$ and $\Delta^\infty_\ell(\mathfrak s^i_{\ell,1})=\Delta^\infty_\ell(\mathfrak s)$ follow from (PM5), (PM6) and Lemma~\ref{md:lem:pmbase}(5), and $\Delta^\infty_\ell\le J$ from (1).

(F4). Let $h\in\mathcal G$ act through $U$. By Lemma~\ref{md:lem:points}(1), $\mathfrak s$ depends on $I\cup U$, and by (1) $f(\mathfrak s)$ is the same limit for $I$ and for $I\cup U$; replacing $I$ by $I\cup U$ we may assume $U\subseteq I$, and then $h\mathfrak s$ depends on $I$ by Lemma~\ref{md:lem:points}(2).

Then the image under $h$ is an automorphism of the lattice of partitions fixing $\pi_I$ and $\pi^I$, so $(hx_k)^{\varrho,I}=h(x_k^{\varrho,I})$, and $f(h\mathfrak s)=f(\mathfrak s)$ follows from (F4) on chains.

For the second assertion of (F4) (no $h$ is involved), let $\mathfrak s$ depend on $I$ and let $y$ depend on $I'$ with $I\cap I'=\varnothing$ and $y(t)=\bot$ for $t\le-\varrho_0$, and let $\varrho\ge\varrho_0$. For $t\le0$ both $(x_k+y)^{\varrho,I\cup I'}(t)$ and $(x_k^{\varrho,I}+y^{\varrho,I'})(t)$ are $\bot$. For $t>\varrho$,
\[
 (x_k+y)(t-\varrho)=x_k(t-\varrho)\wedge y(t-\varrho)\ge\pi_{I\cup I'}.
\]

For $0<t\le\varrho$, with $x_k(t-\varrho)=[q]\wedge\pi^I$ and $y(t-\varrho)=[q']\wedge\pi^{I'}$, Lemma~\ref{md:lem:points}(5) gives $(x_k+y)(t-\varrho)\vee\pi_{I\cup I'}=[q]\wedge[q']$. In both cases
\[
 (x_k+y)^{\varrho,I\cup I'}(t)=\bigl(x_k(t-\varrho)\vee\pi_I\bigr)\wedge\bigl(y(t-\varrho)\vee\pi_{I'}\bigr),\qquad\text{so}\quad(\mathfrak s+y)^{\varrho,I\cup I'}=\mathfrak s^{\varrho,I}+y^{\varrho,I'},
\]
and $f(\mathfrak s+y)=f(\mathfrak s)$ follows from (F4) on chains.

Scaling. For $\xi>0$ and $t>0$,
\[
 (\xi y)^{\xi\varrho,I}(t)=y(t/\xi-\varrho)\vee\pi_I=(\xi\,y^{\varrho,I})(t),
\]
so $(\xi\mathfrak s)^{\xi\varrho,I}=\xi\,\mathfrak s^{\varrho,I}$, and $J(\xi\mathfrak s)=\xi J(\mathfrak s)$ by Lemma~\ref{md:lem:pmbase}(5).

Pair law. If $x,x'$ are comparable on $I$, then so are the chains $x^{\varrho,I},x'^{\varrho,I}$, and $\operatorname{dist}_I(x^{\varrho,I},x'^{\varrho,I})=\operatorname{dist}_I(x,x')$ by (1). By Lemma~\ref{md:lem:pmbase}(4), $J_F(\mathfrak p(x,x';\vartheta)^{\varrho,I})=\vartheta+\Xi(\operatorname{dist}_I(x,x'),\vartheta)$ for all large $\varrho$.

Star inequality. Apply Lemma~\ref{md:lem:starlim} with $A=\N$, $\mathcal V$, $J_n(\mathfrak s[\beta'])=J_F(\mathfrak s^{n,I}[\beta'])$ and $D_n=\sum_{\ell\in\mathcal P'}\log\ell\,(J_F-\Delta_\ell)(\mathfrak s^{n,I})$; its hypothesis is (Z4) for the pre-model ((PM6)).

(3) (a) is the identity shown under \emph{Independence of $I$} in (1); (b) is shown under (F4) in (2), with $x_k=y$ and $y'$ in place of $y$, using only $\varrho\ge\varrho_0$; (c) is shown under \emph{Monotonicity} in (1), with $F(\sigma1_I)=\sigma\cdot F(1_I)$ (Lemma~\ref{md:lem:pmbase}(2)) and $m_{F(1_I)}=0$ (Lemma~\ref{md:lem:pmbase}(1)).
\end{proof}

\subsection{Sums and translations}\label{nf:heading215}
We compute the effect of addition and translation on the realized steps. We use the notation of \S\ref{md:sss:premodel}.

\begin{proposition}[Sums and translations in the realization]\label{md:prop:trsum}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega$, let $J$ be the function of Proposition~\ref{md:prop:transl}(2), and let $\mathcal M'$ be a filtered space over $\Q$ and $F'$ a map from $\mathcal P$ to the points of $\mathcal M'$ satisfying (Z1) and (Z2) for $J$.
\begin{enumerate}
\item The laws of the points $F'(x)$ have mean $0$. For $x,x'$ depending on $I$,
\[
 \operatorname{dist}\bigl(F'(x),F'(x')\bigr)^2=\lim_{\varrho\to\infty}\operatorname{dist}\bigl(F(x^{\varrho,I}),F(x'^{\varrho,I})\bigr)^2 ,
\]
a nonincreasing limit; if $x,x'$ are comparable on $I$, then
\[
 \operatorname{dist}(F'(x),F'(x'))=\operatorname{dist}_I(x,x')=\|q_{x,I}-q_{x',I}\|_{L^2}.
\]
\item (Z7)(b) holds for $(\mathcal M',F')$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For points $y,y'$ of a filtered space put $e_{y,y'}(\vartheta)=\int(a-a'-\vartheta)_+\,d\nu_{y,y'}(a,a')$. By Lemma~\ref{md:lem:Jgen}(1),
\[
 \int_\R(\lambda(y_b+y'_{b-\vartheta})-\mathbf 1_{b<0})\,db=\vartheta+m_{y'}+e_{y,y'}(\vartheta),
\]
and $\operatorname{dist}(y,y')^2=2\int_0^\infty(e_{y,y'}+e_{y',y})\,d\vartheta$ by Lemma~\ref{rp:lem:metric}(1), (2).

By (Z2) and (F2) for $\operatorname{diag}(x,0)$,
\[
 m_{F'(x)}=\int_\R(\lambda(F'(x)_b)-\mathbf 1_{b<0})\,db=J(\operatorname{diag}(x,0))=0.
\]
Hence, by (Z2) and Proposition~\ref{md:prop:transl}, for $\vartheta\ge0$,
\[
 e_{F'(x),F'(x')}(\vartheta)=J\bigl(\mathfrak p(x,x';\vartheta)\bigr)-\vartheta=\lim_{\varrho\to\infty}\Bigl(J_F\bigl(\mathfrak p(x,x';\vartheta)^{\varrho,I}\bigr)-\vartheta\Bigr)=\lim_{\varrho\to\infty}e_{F(x^{\varrho,I}),F(x'^{\varrho,I})}(\vartheta),
\]
a nonincreasing limit of nonnegative functions with finite integrals; the same holds for $(x',x)$, and the first assertion follows by monotone convergence. If $x,x'$ are comparable on $I$, then $x^{\varrho,I},x'^{\varrho,I}$ are comparable chains, and $\operatorname{dist}(F(x^{\varrho,I}),F(x'^{\varrho,I}))=\|q_{x^{\varrho,I},I}-q_{x'^{\varrho,I},I}\|_{L^2}=\|q_{x,I}-q_{x',I}\|_{L^2}$ by Lemma~\ref{md:lem:pmbase}(3) and Proposition~\ref{md:prop:transl}(1).

(2) \emph{Sums.} By (PM3), (PM4) and Lemma~\ref{md:lem:indsum}, applied as in the proof of Lemma~\ref{md:inp:pyth} with chains in place of points, and since the laws of the $F(y)$ are centered (Lemma~\ref{md:lem:pmbase}(1), (2)): for chains $y,y'$ depending on $I$ and $w,w'$ depending on $I'$ with $I\cap I'=\varnothing$,
\begin{equation}\label{md:eq:pmpyth}
 \operatorname{dist}\bigl(F(y+w),F(y'+w')\bigr)^2=\operatorname{dist}\bigl(F(y),F(y')\bigr)^2+\operatorname{dist}\bigl(F(w),F(w')\bigr)^2 .
\end{equation}
Let $x$ depend on $I$, $x'$ on $I'$, $I\cap I'=\varnothing$, $I''=I\cup I'$, and let $\varrho\ge2\varrho_0$, where $x(t)=x'(t)=\bot$ for $t\le-\varrho_0$ (so $(2x)(t)=\bot$ for $t\le-2\varrho_0$). By Proposition~\ref{md:prop:transl}(3)(a), (b), with $0^{\varrho,I}=\varrho1_I$,
\[
 (x+x')^{\varrho,I''}=x^{\varrho,I}+x'^{\varrho,I'},\quad (2x)^{\varrho,I''}=(2x)^{\varrho,I}+0^{\varrho,I'},\quad x^{\varrho,I''}=x^{\varrho,I}+0^{\varrho,I'},\quad x'^{\varrho,I''}=0^{\varrho,I}+x'^{\varrho,I'} .
\]
The chains $x^{\varrho,I}$, $(2x)^{\varrho,I}$, $0^{\varrho,I}$ are pairwise comparable on $I$ (their joins with $\pi_I$ are among the $x(t)\vee\pi_I$, $\pi_I$ and $\top$), with $q$-functions $q_{x,I}+\varrho$, $2q_{x,I}+\varrho$, $\varrho$; likewise on $I'$. By \eqref{md:eq:pmpyth} and Lemma~\ref{md:lem:pmbase}(3),
\[
 \operatorname{dist}\bigl(F((x+x')^{\varrho,I''}),F((2x)^{\varrho,I''})\bigr)^2=\|q_{x,I}\|_{L^2}^2+\|q_{x',I'}\|_{L^2}^2=\operatorname{dist}\bigl(F(x^{\varrho,I''}),F(x'^{\varrho,I''})\bigr)^2 ,
\]
and the same with $2x'$ in place of $2x$. By (1), $\operatorname{dist}(F'(x+x'),F'(2x))=\operatorname{dist}(F'(x),F'(x'))=\operatorname{dist}(F'(x+x'),F'(2x'))$; as $F'(2x)=2\cdot F'(x)$ by (Z1) and ($\Phi$1), \eqref{md:eq:boxchar} gives $F'(x+x')=F'(x)\boxplus F'(x')$.

\emph{Translations.} Let $x,x'$ depend on $I$ and $\sigma>0$ (for $\sigma=0$, $x^{0,I}=x$, and $0\cdot y\boxplus y=y$ by \eqref{md:eq:boxchar}, as $\operatorname{dist}(y,0)=\operatorname{dist}(y,2\cdot y)=\|y\|$). The family $x^{\sigma,I}$ belongs to $\mathcal P$ and depends on $I$: its values are $x(t-\sigma)\vee\pi_I$ for $t>0$ and $(x(t-\sigma)\vee\pi_I)\wedge\pi^I$ for $t\le0$, as in \eqref{md:eq:ptform}.

By Lemma~\ref{md:lem:points}(5), $x^{\sigma,I}(t)\vee\pi_I=x(t-\sigma)\vee\pi_I$ for all $t$, so
\[
 (x^{\sigma,I})^{\varrho,I}=x^{\sigma+\varrho,I},\qquad q_{x^{\sigma,I},I}=q_{x,I}+\sigma ,
\]
and $x^{\sigma,I}$, $x$, $2x$, $\sigma1_I=0^{\sigma,I}$, $2\sigma1_I$ are pairwise comparable on $I$, with $q$-functions $q_{x,I}+\sigma$, $q_{x,I}$, $2q_{x,I}$, $\sigma$, $2\sigma$. By (1),
\[
 \operatorname{dist}\bigl(F'(x^{\sigma,I}),F'(x'^{\sigma,I})\bigr)^2=\lim_{\varrho\to\infty}\operatorname{dist}\bigl(F(x^{\sigma+\varrho,I}),F(x'^{\sigma+\varrho,I})\bigr)^2=\operatorname{dist}\bigl(F'(x),F'(x')\bigr)^2,
\]
\[
 \operatorname{dist}\bigl(F'(x^{\sigma,I}),F'(2\sigma1_I)\bigr)=\|q_{x,I}-\sigma\|_{L^2}=\operatorname{dist}\bigl(F'(\sigma1_I),F'(x)\bigr)=\operatorname{dist}\bigl(F'(x^{\sigma,I}),F'(2x)\bigr).
\]
With $F'(2\sigma1_I)=2\cdot F'(\sigma1_I)$, $F'(\sigma1_I)=\sigma\cdot F'(1_I)$ and $F'(2x)=2\cdot F'(x)$, \eqref{md:eq:boxchar} gives $F'(x^{\sigma,I})=\sigma\cdot F'(1_I)\boxplus F'(x)$.
\end{proof}

\emph{Graded spaces.} In the following lemmas, $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over a field $K$ with lattice $\mathfrak L$ and normalized length $\lambda$, and $J_{v,\beta}$ is the functional of Lemma~\ref{md:lem:trbound} for fixed $v\in\Z^{\rho\times\kappa}$ having every unit column among its columns and $\beta\in\R^\kappa$, in whichever filtered space the points lie.

A \emph{closed family} $\mathcal A$ in $\mathcal M$ consists of sets $\mathcal A(\iota)\subseteq\mathcal D(\iota)$ ($\iota$ finite) containing $0$ and $W^\iota$, with $A+B,A\cap B\in\mathcal A(\iota)$, $tA\in\mathcal A(\kappa)$, $t^{-1}B'\in\mathcal A(\iota)$ for $A,B\in\mathcal A(\iota)$, $B'\in\mathcal A(\kappa)$, $t\in K^{\kappa\times\iota}$.

For $S\in\mathcal D(\iota)$, $T\in\mathcal D(\kappa)$, $S\otimes T\subseteq W^{\iota\times\kappa}$ is defined as in (Z7)(a); with the coordinate projections $\operatorname{pr}_k:y\mapsto(y_{ik})_{i\in\iota}$ and $\operatorname{pr}'_i:y\mapsto(y_{ik})_{k\in\kappa}$, $S\otimes T=\bigcap_k\operatorname{pr}_k^{-1}S\cap\bigcap_i\operatorname{pr}_i'^{-1}T\in\mathcal D(\iota\times\kappa)$.

Closed families $\mathcal A,\mathcal B$ are \emph{independent} if $\lambda(S\otimes T)=\lambda(S)\lambda(T)$ for all $S\in\mathcal A(\iota)$, $T\in\mathcal B(\kappa)$. A point $y$ \emph{lies in} $\mathcal A$ if $y_b\in\mathcal A(\{1\})$ for all $b$; then so does $\vartheta\cdot y$ ($\vartheta\ge0$). For a point $y$ and $c\in\R$, $T_cy$ is the point with $(T_cy)_b=y_{b+c}$; by the uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{T_cy,T_cy'}$ is the image of $\nu_{y,y'}$ under $(u,u')\mapsto(u-c,u'-c)$.

A \emph{chain} is a sequence $C=(C_j)_{0\le j\le p}$ in $\mathfrak L$ with $0=C_0\subseteq C_1\subseteq\dots\subseteq C_p=W$; put $w_j=\lambda(C_j)-\lambda(C_{j-1})$ and $W_C=\bigoplus_{j=1}^pC_j/C_{j-1}$, so that $W_C^\iota=\bigoplus_jC_j^\iota/C_{j-1}^\iota$. Let $\mathcal D_C(\iota)$ be the set of families $A=(A_j)_{1\le j\le p}$ with $A_j\in\mathcal D(\iota)$, $C_{j-1}^\iota\subseteq A_j\subseteq C_j^\iota$, identified with the submodules $\bigoplus_jA_j/C_{j-1}^\iota$ of $W_C^\iota$ (the identification is injective), and put, for $A,B\in\mathcal D_C(\iota)$ and $S\in\mathcal D(\iota)$,
\[
 \operatorname{rel}_C(A,B)=\sum_{j=1}^p\operatorname{rel}(A_j,B_j),\qquad \lambda_C(A)=\sum_{j=1}^p\bigl(\lambda(A_j)-\lambda(C_{j-1}^\iota)\bigr),\qquad (GS)_j=(S\cap C_j^\iota)+C_{j-1}^\iota .
\]
For a family $x=(x_b)_b$ in $\mathcal D_C(\{1\})$ we write $x_{b,j}$ for the components of $x_b$; for a point $y$ of $\mathcal M$, $Gy$ is the family with steps $G(y_b)$, and for $l\in\R^p$, $\operatorname{sh}_lx$ is the family with $(\operatorname{sh}_lx)_{b,j}=x_{b+l_j,j}$.

\begin{lemma}[Graded spaces]\label{md:lem:graded}
Let $C$ be a chain in $\mathfrak L$.
\begin{enumerate}
\item $\mathcal M_C=(W_C,\mathcal D_C,\operatorname{rel}_C)$ is a filtered space over $K$ with normalized length $\lambda_C$; for $A,B\in\mathcal D_C(\iota)$, $B'\in\mathcal D_C(\kappa)$ and $t\in K^{\kappa\times\iota}$,
\[
 \begin{gathered}
 (A+B)_j=A_j+B_j,\qquad (A\cap B)_j=A_j\cap B_j,\qquad (A\otimes B')_j=A_j\otimes B'_j,\\
 (tA)_j=tA_j+C_{j-1}^\kappa,\qquad (t^{-1}B')_j=C_j^\iota\cap t^{-1}B'_j,
 \end{gathered}
\]
and greatest lower bounds and least upper bounds of monotone sequences are formed componentwise.
\item $G$ is monotone, $\lambda_C(GS)=\lambda(S)$, $G0=0$, $GW^\iota=W_C^\iota$, and $GS+GS'\subseteq G(S+S')$, $tGS\subseteq G(tS)$, $G(t^{-1}B)\subseteq t^{-1}GB$. For a point $y$ of $\mathcal M$, $Gy$ is a point of $\mathcal M_C$ with $\operatorname{law}(Gy)=\operatorname{law}(y)$, $G(\vartheta\cdot y)=\vartheta\cdot Gy$, $G0=0$, and $\operatorname{dist}(Gy,Gy')\le\operatorname{dist}(y,y')$.
\item If $S\in\mathfrak L$ and every $C_j$ satisfies $C_j\subseteq S$ or $S\subseteq C_j$, then $G(S\cap T)=GS\cap GT$ for all $T\in\mathfrak L$.
\item If $w_j>0$, the sets $\mathcal D_j(\iota)$ of the $A/C_{j-1}^\iota$ with $A\in\mathcal D(\iota)$, $C_{j-1}^\iota\subseteq A\subseteq C_j^\iota$, and $w_j^{-1}\operatorname{rel}$ form a filtered space $\mathcal N_j$ with underlying module $C_j/C_{j-1}$.

For a point $x$ of $\mathcal M_C$, $\pi_jx=(x_{b,j})_b$ is a point of $\mathcal N_j$, $\operatorname{sh}_lx$ is a point of $\mathcal M_C$ with $\pi_j\operatorname{sh}_lx=T_{l_j}\pi_jx$, and for points $x,x'$ of $\mathcal M_C$
\[
\begin{gathered} \nu_{x,x'}=\sum_{j:\,w_j>0}w_j\,\nu_{\pi_jx,\pi_jx'},\\  \operatorname{law}(x)=\sum_jw_j\operatorname{law}(\pi_jx),\qquad \operatorname{dist}(x,x')^2=\sum_jw_j\operatorname{dist}(\pi_jx,\pi_jx')^2 .\end{gathered}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A matrix $t\in K^{\kappa\times\iota}$ maps $C_j^\iota$ into $C_j^\kappa$ and acts on $C_j^\iota/C_{j-1}^\iota$ by $\bar y\mapsto\overline{ty}$; the image of $A_j/C_{j-1}^\iota$ is $(tA_j+C_{j-1}^\kappa)/C_{j-1}^\kappa$ and the preimage of $B'_j/C_{j-1}^\kappa$ is $(C_j^\iota\cap t^{-1}B'_j)/C_{j-1}^\iota$; sums and intersections of submodules containing $C_{j-1}^\iota$ correspond to those of their quotients.

The right sides lie in $\mathcal D$ between the required bounds by (C1) and $C_j^\iota=\bigcap_i\operatorname{pr}_i^{-1}C_j$ ($\operatorname{pr}_i$ the $i$-th coordinate). As $\otimes$ is formed by preimages and intersections,
\[
 (A\otimes B')_j=C_j^{\iota\times\kappa}\cap A_j\otimes B'_j=A_j\otimes B'_j.
\]
This gives (C1); (C2)--(C4) hold componentwise, and $\operatorname{rel}_C(W_C,0)=\sum_jw_j=1$ gives (C7). (C5): $(tA+B')_j=tA_j+B'_j$ since $C_{j-1}^\kappa\subseteq B'_j$, and by (C5) in $\mathcal M$ and Lemma~\ref{c0:lem:lambda}(2),
\[
 \operatorname{rel}(tA_j+B'_j,B'_j)=\operatorname{rel}(A_j,t^{-1}B'_j)=\lambda(A_j)-\lambda(A_j\cap t^{-1}B'_j)=\operatorname{rel}(A_j,C_j^\iota\cap t^{-1}B'_j).
\]
(C6) and the last assertion: for a monotone sequence $(A^n)$ in $\mathcal D_C(\iota)$ the componentwise bounds $B_j$ of Lemma~\ref{c0:lem:lambda}(6) lie between $C_{j-1}^\iota$ and $C_j^\iota$, so $B=(B_j)\in\mathcal D_C(\iota)$ is the greatest lower (least upper) bound, and $\operatorname{rel}_C(B,A^n)+\operatorname{rel}_C(A^n,B)=\sum_j|\lambda(B_j)-\lambda(A^n_j)|\to0$.

(2) By modularity, $\lambda((S\cap C_j^\iota)+C_{j-1}^\iota)-\lambda(C_{j-1}^\iota)=\lambda(S\cap C_j^\iota)-\lambda(S\cap C_{j-1}^\iota)$; the sum over $j$ telescopes to $\lambda(S)$. The inclusions hold componentwise, by $t(S\cap C_j^\iota)\subseteq tS\cap C_j^\kappa$, $tC_{j-1}^\iota\subseteq C_{j-1}^\kappa$ and $t((t^{-1}B\cap C_j^\iota)+C_{j-1}^\iota)\subseteq(B\cap C_j^\kappa)+C_{j-1}^\kappa$. The assertions on points are Lemma~\ref{rp:lem:monotone}.

(3) Fix $j$, $D=C_{j-1}$, $E=C_j$. \[
 S\subseteq D \Longrightarrow (GS)_j=D=(G(S\cap T))_j,\quad D\subseteq(GT)_j.
\]
\[
 E\subseteq S \Longrightarrow (GS)_j=E,\quad (G(S\cap T))_j=(T\cap E)+D=(GT)_j.
\]
If $D\subseteq S\subseteq E$, then $(GS)_j=S$ and, by the modular law,
\[
 S\cap((T\cap E)+D)=(S\cap T)+D=(G(S\cap T))_j.
\]
One of the three cases occurs, since $S$ is comparable with $D$ and with $E$.

(4) The proof of (1), applied to one component, shows that $\mathcal N_j$ is a filtered space, with normalized length $\lambda_j=w_j^{-1}(\lambda-\lambda(C_{j-1}^\iota))$. By (1), a family $x$ in $\mathcal D_C(\{1\})$ is a filtration if and only if every $\pi_jx$ with $w_j>0$ is a filtration (the components with $w_j=0$ are $0$); as $\pi_j\operatorname{sh}_lx=T_{l_j}\pi_jx$, $\operatorname{sh}_lx$ is a filtration if $x$ is.

The filtration $\pi_jx$ is a point since $w_j\lambda_j(x_{b,j})\le\lambda_C(x_b)$ and $w_j(1-\lambda_j(x_{b,j}))\le1-\lambda_C(x_b)$. The quadrant values satisfy
\[
 \lambda_C(x_a\cap x'_b)=\sum_j\bigl(\lambda(x_{a,j}\cap x'_{b,j})-\lambda(C_{j-1})\bigr)=\sum_{j:\,w_j>0}w_j\lambda_j(x_{a,j}\cap x'_{b,j}),
\]
as $C_j=C_{j-1}$ if $w_j=0$ (Lemma~\ref{c0:lem:lambda}(3)); the uniqueness in Lemma~\ref{rp:lem:coupling} gives the formula for $\nu_{x,x'}$, hence those for the law (first marginal) and for $\operatorname{dist}$. For $\operatorname{sh}_lx$, $\lambda_C((\operatorname{sh}_lx)_a)=\sum_jw_j\lambda_j((T_{l_j}\pi_jx)_a)$, so its law is $\sum_jw_j\operatorname{law}(T_{l_j}\pi_jx)$, which has a finite second moment; so $\operatorname{sh}_lx$ is a point.
\end{proof}

\begin{lemma}[Shifts]\label{md:lem:layershift}
Let $C$ be a chain in $\mathfrak L$, $l\in\R^p$, $x,x'$ points of $\mathcal M_C$, $u=(u_i)_{i\in\kappa}$ a family of points of $\mathcal M_C$ and $y=(y_i)_{i\in\kappa}$ a family of points of $\mathcal M$; $m_x=\int a\,d\operatorname{law}(x)(a)$.
\begin{enumerate}
\item $\operatorname{dist}(\operatorname{sh}_lx,\operatorname{sh}_lx')=\operatorname{dist}(x,x')$, $m_{\operatorname{sh}_lx}=m_x-\sum_jw_jl_j$ and $|m_x|\le\|x\|$.
\item $\operatorname{sh}_l(x\boxplus x')=\operatorname{sh}_lx\boxplus x'$.
\item $J_{v,\beta}((\operatorname{sh}_lu_i)_i)=J_{v,\beta}(u)-|\rho|\sum_jw_jl_j$ and $J_{v,\beta}((Gy_i)_i)\le J_{v,\beta}(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{md:lem:graded}(4) and the description of $\nu_{T_cy,T_cy'}$,
\[
 \operatorname{dist}(\operatorname{sh}_lx,\operatorname{sh}_lx')^2=\sum_jw_j\operatorname{dist}(T_{l_j}\pi_jx,T_{l_j}\pi_jx')^2=\sum_jw_j\operatorname{dist}(\pi_jx,\pi_jx')^2,
\]
and $\operatorname{law}(\operatorname{sh}_lx)=\sum_jw_j\operatorname{law}(T_{l_j}\pi_jx)$ has mean $\sum_jw_j(m_{\pi_jx}-l_j)=m_x-\sum_jw_jl_j$. By the Cauchy--Schwarz inequality and Lemma~\ref{rp:lem:metric}(5), $|m_x|\le\|x\|$.

(2) Let $x,x'$ be step-finite; then so is $\operatorname{sh}_lx$. By the definition of the sum (a join with finitely many distinct terms) and Lemma~\ref{md:lem:graded}(1), $((x+x')_c)_j=\sum_ax_{a,j}\cap x'_{c-a,j}$, so
\[
 \bigl((\operatorname{sh}_l(x+x'))_c\bigr)_j=\sum_ax_{a,j}\cap x'_{c+l_j-a,j}=\sum_ax_{a+l_j,j}\cap x'_{c-a,j}=\bigl((\operatorname{sh}_lx+x')_c\bigr)_j ,
\]
and Proposition~\ref{rp:prop:points}(1) gives (2). In general, take step-finite $x^n\to x$, $x'^n\to x'$ (Lemma~\ref{rp:lem:densecomplete}(1)) and use ($\Phi$2) and (1).

(3) By Lemma~\ref{md:lem:graded}(1),
\[
 S_{\operatorname{sh}_lu}(b)_j=\sum_iv_{\cdot i}u_{i,b+l_j-\beta_i,j}+C_{j-1}^\rho=S_u(b+l_j)_j.
\]
Put $f_j(c)=\lambda(S_u(c)_j)-\lambda(C_{j-1}^\rho)\in[0,|\rho|w_j]$ (Lemma~\ref{c0:lem:lambda}(5)), so $\lambda_C(S_{\operatorname{sh}_lu}(b))=\sum_jf_j(b+l_j)$. The functions $f_j-|\rho|w_j\mathbf 1_{(-\infty,0)}$ are $\ge0$ on $[0,\infty)$ and $\le0$ on $(-\infty,0)$, and their sum $\lambda_C(S_u(\cdot))-|\rho|\mathbf 1_{(-\infty,0)}$ is integrable (Lemma~\ref{md:lem:trbound}); so each is integrable, and with $c=b+l_j$,
\[
 \begin{aligned}
 J_{v,\beta}((\operatorname{sh}_lu_i)_i)&=\sum_j\int_\R\bigl(f_j(c)-|\rho|w_j\mathbf 1_{c<l_j}\bigr)\,dc\\
 &=\sum_j\Bigl(\int_\R\bigl(f_j(c)-|\rho|w_j\mathbf 1_{c<0}\bigr)\,dc-|\rho|w_jl_j\Bigr)=J_{v,\beta}(u)-|\rho|\sum_jw_jl_j .
 \end{aligned}
\]
By Lemma~\ref{md:lem:graded}(2),
\[
 S_{Gy}(b)=\sum_iv_{\cdot i}G(y_{i,b-\beta_i})\subseteq G(S_y(b)),
\]
so $\lambda_C(S_{Gy}(b))\le\lambda(S_y(b))$; integrate.
\end{proof}

\begin{lemma}[Sums under monotone maps]\label{md:lem:monsum}
Let $\mathcal M'$ be a filtered space with lattice $\mathfrak L'$ and normalized length $\lambda'$, $\phi:\mathfrak L\to\mathfrak L'$ monotone with $\lambda'\circ\phi=\lambda$, and $x,y$ points of $\mathcal M$ with $\phi(x_a\cap y_b)=\phi(x_a)\cap\phi(y_b)$ for all $a,b\in\R$. Then $\phi_*(x\boxplus y)=\phi_*x\boxplus\phi_*y$.
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:monotone}, $\phi(W)=W'$, $\phi(0)=0$, $\phi_*$ preserves laws and $\operatorname{dist}(\phi_*u,\phi_*u')\le\operatorname{dist}(u,u')$. Let $x,y$ be step-finite. Then $\phi_*x,\phi_*y$ are step-finite, and, the joins being finite,
\[
 (\phi_*x+\phi_*y)_c=\bigvee_a\phi(x_a)\cap\phi(y_{c-a})=\bigvee_a\phi(x_a\cap y_{c-a})\subseteq\phi\bigl((x+y)_c\bigr).
\]
The quadrant values give $\nu_{\phi_*x,\phi_*y}=\nu_{x,y}$, so by Lemma~\ref{rp:lem:sum}(3), $\operatorname{law}(\phi_*x+\phi_*y)=\operatorname{law}(x+y)=\operatorname{law}(\phi_*(x+y))$; the two sides of the inclusion have the same normalized length, hence are equal, and Proposition~\ref{rp:prop:points}(1) gives the claim.

In general let $x^{(k)},y^{(k)}$ be the step-finite approximations of Lemma~\ref{md:lem:approx}(1); their steps are steps of $x$, resp.\ $y$, or $W$ or $0$, and $\phi(W\cap T)=\phi(W)\cap\phi(T)$, $\phi(0\cap T)=0=\phi(0)\cap\phi(T)$, so the step-finite case applies to them; pass to the limit with ($\Phi$2) and the contraction.
\end{proof}

\begin{lemma}[Independent families]\label{md:lem:indfam}
Let $\mathcal A,\mathcal B$ be independent closed families in $\mathcal M$.
\begin{enumerate}
\item $\mathcal B,\mathcal A$ are independent. For $T,T'\in\mathcal B(\iota)$, $U\in\mathcal A(\{1\})$ and $t\in K^{\kappa\times\iota}$,
\[
 \lambda(T\cap U^\iota)=\lambda(T)\lambda(U),\qquad (T+T')\cap U^\iota=T\cap U^\iota+T'\cap U^\iota,\qquad tT\cap U^\kappa=t(T\cap U^\iota),
\]
and the same holds with $\mathcal A$ and $\mathcal B$ exchanged.
\item If the points $x,x'$ lie in $\mathcal A$ and $y$ lies in $\mathcal B$, then $\nu_{x,y}=\operatorname{law}(x)\otimes\operatorname{law}(y)$ and $(x\boxplus x')\boxplus y=x\boxplus(x'\boxplus y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The permutation matrix $\sigma$ with $(\sigma y)_{ki}=y_{ik}$ maps $S\otimes T$ onto $T\otimes S$, and $\lambda(\sigma A)=\lambda(A)$ by Lemma~\ref{c0:lem:lambda}(4) for $\sigma$ and $\sigma^{-1}$. With $W^{\{1\}\times\iota}=W^\iota$, $U\otimes T=T\cap U^\iota$, which gives the first identity.

In the second, the right side is contained in the left, and by modularity and the first identity both have normalized length $(\lambda(T)+\lambda(T')-\lambda(T\cap T'))\lambda(U)=\lambda(T+T')\lambda(U)$.

In the third, $t(T\cap U^\iota)\subseteq tT\cap U^\kappa$ as $tU^\iota\subseteq U^\kappa$; by rank--nullity, $\lambda(tA)=\lambda(A)-\lambda(A\cap t^{-1}0)$ ((C5) with $B'=0$), applied to $T\cap U^\iota$ and to $T$, with $T\cap t^{-1}0\in\mathcal B(\iota)$,
\[
 \lambda\bigl(t(T\cap U^\iota)\bigr)=\bigl(\lambda(T)-\lambda(T\cap t^{-1}0)\bigr)\lambda(U)=\lambda(tT)\lambda(U)=\lambda(tT\cap U^\kappa).
\]
Equality follows by strict monotonicity. By the first assertion, $\mathcal A$ and $\mathcal B$ may be exchanged.

(2) For $\iota=\kappa=\{1\}$, $S\otimes T=S\cap T$; so $\lambda(x_a\cap y_b)=\lambda(x_a)\lambda(y_b)$, which gives $\nu_{x,y}$. Let $x,x',y$ be step-finite and $s=x+x'$; its steps are sums of intersections of steps of $x,x'$ (Lemma~\ref{rp:lem:sum}(3)), so $s$ lies in $\mathcal A$. By (1) for $\iota=\{1\}$ with $\mathcal A,\mathcal B$ exchanged, and as $(x'+y)_{c-e}\supseteq x'_{a-e}\cap y_{c-a}$,
\[
 (s+y)_c=\sum_as_a\cap y_{c-a}=\sum_{a,e}x_e\cap x'_{a-e}\cap y_{c-a}\subseteq\sum_ex_e\cap(x'+y)_{c-e}=\bigl(x+(x'+y)\bigr)_c .
\]
By the first assertion and Lemma~\ref{rp:lem:sum}(3), $\operatorname{law}(s+y)$ is the law of $U+U'+V$ with $(U,U')\sim\nu_{x,x'}$ and $V\sim\operatorname{law}(y)$ independent. By Lemma~\ref{md:lem:indsum} for the families $\mathcal A(\{1\})$, $\mathcal B(\{1\})$ and the pairs $(x,x')$, $(0,y)$ (the origin lies in $\mathcal B$, $x\boxplus0=x$ by Lemma~\ref{rp:lem:inner}(2), and $\nu_{0,y}=\delta_0\otimes\operatorname{law}(y)$), $\nu_{x,x'+y}$ is the law of $(U,U'+V)$; so $\operatorname{law}(x+(x'+y))=\operatorname{law}(s+y)$.

As above the inclusion is an equality. In general use the step-finite approximations of Lemma~\ref{md:lem:approx}(1), which lie in the same families (their steps are steps of the given points or $W$ or $0$), and ($\Phi$2).
\end{proof}

\begin{lemma}[Graded families]\label{md:lem:grfam}
Let $\mathcal A,\mathcal B$ be independent closed families in $\mathcal M$ and $C$ a chain with $C_j\in\mathcal A(\{1\})$ for all $j$. Let $\mathcal A_C(\iota)$ be the set of $A\in\mathcal D_C(\iota)$ with $A_j\in\mathcal A(\iota)$ for all $j$, and $\mathcal B^G(\iota)=\{GT:T\in\mathcal B(\iota)\}$.
\begin{enumerate}
\item $\mathcal A_C$ and $\mathcal B^G$ are independent closed families in $\mathcal M_C$, and $GS\in\mathcal A_C(\iota)$ for $S\in\mathcal A(\iota)$.
\item For $T,T'\in\mathcal B(\iota)$, $T''\in\mathcal B(\kappa)$ and $t\in K^{\kappa\times\iota}$: $G(T+T')=GT+GT'$, $G(T\cap T')=GT\cap GT'$, $G(tT)=tGT$, $G(t^{-1}T'')=t^{-1}GT''$.
\item $G(S\cap T)=GS\cap GT$ if $S\in\mathcal A(\{1\})$, $T\in\mathcal B(\{1\})$, and if $S,T\in\mathcal B(\{1\})$.
\item If the points $x$ and $y,y'$ of $\mathcal M$ lie in $\mathcal A$, resp.\ $\mathcal B$, and $l\in\R^p$, then $\operatorname{sh}_lGx$ lies in $\mathcal A_C$, $Gy$ lies in $\mathcal B^G$, $G(x\boxplus y)=Gx\boxplus Gy$ and $G(y\boxplus y')=Gy\boxplus Gy'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $j$ and put $D=C_{j-1}$, $E=C_j$; then, with $\operatorname{pr}_i$ the $i$-th coordinate, $D^\iota=\bigcap_{i\in\iota}\operatorname{pr}_i^{-1}D\in\mathcal A(\iota)$ and $E^\iota=\bigcap_{i\in\iota}\operatorname{pr}_i^{-1}E\in\mathcal A(\iota)$, as $D,E\in\mathcal A(\{1\})$ and $\mathcal A$ is closed under preimages and intersections (for $\iota=\varnothing$ both are $W^\varnothing$).

(2) By Lemma~\ref{md:lem:indfam}(1),
\[
 \begin{gathered}
 (G(T+T'))_j=(T\cap E^\iota)+(T'\cap E^\iota)+D^\iota=(GT+GT')_j,\\
 (G(tT))_j=t(T\cap E^\iota)+D^\kappa=(tGT)_j.
 \end{gathered}
\]
By Lemma~\ref{md:lem:graded}(2), $G(T\cap T')\subseteq GT\cap GT'$, and by modularity and the sum rule
\[
 \lambda_C(GT\cap GT')=\lambda(T)+\lambda(T')-\lambda(T+T')=\lambda(T\cap T')=\lambda_C(G(T\cap T')).
\]
In a length category, rank--nullity for $t^{-1}B$, with $tt^{-1}B=tW^\iota\cap B$ and $t^{-1}0\subseteq t^{-1}B$, gives
\[
 \lambda(t^{-1}B)=\lambda(tW^\iota\cap B)+\lambda(W^\iota)-\lambda(tW^\iota).
\]
In $\mathcal M_C$, $tW_C^\iota=G(tW^\iota)$ and $G(tW^\iota)\cap GT''=G(tW^\iota\cap T'')$ (as $tW^\iota\in\mathcal B(\kappa)$), so
\[
 \lambda_C(t^{-1}GT'')=\lambda(tW^\iota\cap T'')+\lambda(W^\iota)-\lambda(tW^\iota)=\lambda(t^{-1}T'')=\lambda_C\bigl(G(t^{-1}T'')\bigr),
\]
and $G(t^{-1}T'')\subseteq t^{-1}GT''$ (Lemma~\ref{md:lem:graded}(2)). Equality follows by strict monotonicity in each case.

(1) By Lemma~\ref{md:lem:graded}(1), $\mathcal A_C$ is closed, with $0=(D^\iota)_j$ and $W_C^\iota=(E^\iota)_j$; $\mathcal B^G$ is closed by (2) and $G0=0$, $GW^\iota=W_C^\iota$; and $(GS)_j=(S\cap E^\iota)+D^\iota\in\mathcal A(\iota)$. Let $A\in\mathcal A_C(\iota)$ and $T\in\mathcal B(\kappa)$. We claim
\[
 A_j\otimes(GT)_j=A_j\otimes T+D^{\iota\times\kappa},\qquad (A_j\otimes T)\cap D^{\iota\times\kappa}=D^\iota\otimes T .
\]
The vectors $(y_{ik})_{k\in\kappa}$ of $y\in A_j\otimes T$ lie in $T\cap E^\kappa\subseteq(GT)_j$, since the columns lie in $A_j\subseteq E^\iota$; and $D^{\iota\times\kappa}\subseteq A_j\otimes(GT)_j$. Conversely, if $y\in A_j\otimes(GT)_j$, write $y_{i\cdot}=(y_{ik})_{k\in\kappa}=a_i+d_i$ with $a_i\in T\cap E^\kappa$, $d_i\in D^\kappa$; then $d=(d_{ik})\in D^{\iota\times\kappa}$, and $y-d$ has the vectors $a_i\in T$ and the columns $y_{\cdot k}-d_{\cdot k}\in A_j$, as $D^\iota\subseteq A_j$.

The second identity holds since $A_j\cap D^\iota=D^\iota$. By Lemma~\ref{md:lem:graded}(1), modularity and the independence of $\mathcal A,\mathcal B$ ($A_j,D^\iota\in\mathcal A(\iota)$),
\[
 \lambda\bigl((A\otimes GT)_j\bigr)-\lambda(D^{\iota\times\kappa})=\lambda(A_j\otimes T)-\lambda(D^\iota\otimes T)=\bigl(\lambda(A_j)-\lambda(D^\iota)\bigr)\lambda(T);
\]
summing over $j$,
\[
 \lambda_C(A\otimes GT)=\lambda_C(A)\lambda(T)=\lambda_C(A)\lambda_C(GT).
\]

(3) For $S,T\in\mathcal B(\{1\})$ this is (2). Let $S\in\mathcal A(\{1\})$, $T\in\mathcal B(\{1\})$. As $(GT)_j\subseteq T+D$ and $D\subseteq(GS)_j$, the modular law and Lemma~\ref{md:lem:indfam}(1) (with $S\cap E,D\in\mathcal A(\{1\})$) give
\[
 (GS)_j\cap(GT)_j\subseteq\bigl((GS)_j\cap T\bigr)+D=(S\cap E\cap T)+(D\cap T)+D=(G(S\cap T))_j ;
\]
the reverse inclusion holds by monotonicity.

(4) The components $(x_{b+l_j}\cap E)+D$ lie in $\mathcal A(\{1\})$, and $G(y_b)\in\mathcal B^G(\{1\})$. The identities follow from Lemma~\ref{md:lem:monsum} for $\phi=G$ (Lemma~\ref{md:lem:graded}(2)) and (3).
\end{proof}

\begin{lemma}[Recentering]\label{md:lem:recenter}
Let $V$ be a point of $\mathcal M$ and $\eta>0$. There are a chain $C$ whose members are $0$, $W$ or steps of $V$, and $l\in\R^p$, with $\|\operatorname{sh}_lGV\|\le\eta$. $m_V=0 \Longrightarrow |\sum_jw_jl_j|\le\eta$.
\end{lemma}

\begin{proof}
By Lemma~\ref{md:lem:approx}(1) there is a step-finite point $\hat V$ with $\operatorname{dist}(V,\hat V)\le\eta$ whose steps are steps of $V$ or $W$ or $0$. Let $W=\hat V_{(0)}\supsetneq\dots\supsetneq\hat V_{(m)}\supsetneq\hat V_{(m+1)}=0$ be its distinct steps, at $\beta_0<\dots<\beta_m$ as in \S\ref{rp:sss:points}, and put $p=m+1$, $C_j=\hat V_{(p-j)}$, $l_j=\beta_{p-j}$.

If $a\le\beta_{p-j}$, then $\hat V_a\supseteq C_j$ and $(G\hat V_a)_j=C_j$; if $a>\beta_{p-j}$, then $\hat V_a\subseteq C_{j-1}$ and $(G\hat V_a)_j=C_{j-1}$. Hence $(\operatorname{sh}_lG\hat V)_{a,j}$ is $C_j$ for $a\le0$ and $C_{j-1}$ for $a>0$, that is, $\operatorname{sh}_lG\hat V=0$, and by Lemmas~\ref{md:lem:layershift}(1) and~\ref{md:lem:graded}(2),
\[
 \|\operatorname{sh}_lGV\|=\operatorname{dist}(\operatorname{sh}_lGV,\operatorname{sh}_lG\hat V)\le\operatorname{dist}(V,\hat V)\le\eta.
\]

If $m_V=0$, then
\[
 m_{\operatorname{sh}_lGV}=m_{GV}-\sum_jw_jl_j=-\sum_jw_jl_j,
\]
and $|m_{\operatorname{sh}_lGV}|\le\|\operatorname{sh}_lGV\|$ (Lemma~\ref{md:lem:layershift}(1)).
\end{proof}

\begin{lemma}[Grading along a large common point]\label{md:lem:limsup}
Let $z$ be a point of $\mathcal M$ with $m_z=0$ and atomless law, $C$ a chain whose members are $0$, $W$ or steps of $z$, and $u=(u_i)_{i\in\kappa}$ a family of points of $\mathcal M$. Then $J_{v,\beta}((Gu_i)_i)\le J_{v,\beta}(u)$, and for every $\varepsilon>0$ there is $\tau_0$ with
\[
 J_{v,\beta}\bigl((\tau\cdot z\boxplus u_i)_i\bigr)\le J_{v,\beta}\bigl((Gu_i)_i\bigr)+\varepsilon\qquad(\tau\ge\tau_0).
\]
In particular, if $L\le J_{v,\beta}((\tau\cdot z\boxplus u_i)_i)$ for all $\tau\ge0$, then $L\le J_{v,\beta}((Gu_i)_i)$.
\end{lemma}

\begin{proof}
The first inequality is Lemma~\ref{md:lem:layershift}(3).

\emph{Step 1.} Let $\xi\ge0$ and $y$ a step-finite point with $y_a=W$ for $a\le-\xi$ and $y_a=0$ for $a>\xi$. We show $z_{c+\xi}\subseteq(z\boxplus y)_c\subseteq z_{c-\xi}$ $(c\in\R)$. For a step-finite point $z'$, $(z'+y)_c=\bigvee_az'_a\cap y_{c-a}$ contains $z'_{c+\xi}\cap y_{-\xi}=z'_{c+\xi}$, and its terms with $c-a\le\xi$ are contained in $z'_{c-\xi}$, the others being $0$.

Let $z^{(k)}\to z$ be step-finite; then $z^{(k)}\boxplus y\to z\boxplus y$ by ($\Phi$2). If points $w_k\to w$ and $\operatorname{law}(w)$ has no atom at $b$, then $\operatorname d(w_{k,b},w_b)\to0$ (Lemma~\ref{md:lem:approx}(2)); and limits preserve inclusion (Lemma~\ref{md:lem:approx}(3)). As $\operatorname{law}(z)$ has no atoms, the claim follows for $c$ outside the countable set $N$ of atoms of $\operatorname{law}(z\boxplus y)$.

For $c\in N$ take $c_n\uparrow c$ outside $N$: $(z\boxplus y)_c=\bigwedge_n(z\boxplus y)_{c_n}$ contains $z_{c+\xi}\subseteq z_{c_n+\xi}$ and is contained in $\bigwedge_nz_{c_n-\xi}=z_{c-\xi}$.

\emph{Step 2.} Let $Y_i\in\mathfrak L$ $(i\in\kappa)$ and $V\subseteq Y_i\subseteq U$, and put $A=\sum_iv_{\cdot i}Y_i$, $A^G=\sum_iv_{\cdot i}GY_i$. We show
\[
 0\le\lambda(A)-\lambda_C(A^G)\le|\rho|\bigl(\lambda(U)-\lambda(V)\bigr),
\]
with equality $\lambda(A)=\lambda_C(A^G)$ if every $C_j$ satisfies $C_j\subseteq V$ or $U\subseteq C_j$. Fix $j$, $D=C_{j-1}$, $E=C_j$. By Lemma~\ref{md:lem:graded}(1),
\[
 (A^G)_j=\sum_iv_{\cdot i}(Y_i\cap E)+D^\rho\subseteq(GA)_j,
\]
and $\lambda(A)=\lambda_C(GA)$, so $\lambda(A)-\lambda_C(A^G)=\sum_j\delta_j$ with
\[
 0\le\delta_j=\lambda\bigl((A\cap E^\rho)+D^\rho\bigr)-\lambda\Bigl(\sum_iv_{\cdot i}(Y_i\cap E)+D^\rho\Bigr)\le|\rho|\Bigl(\lambda\bigl((U\cap E)+D\bigr)-\lambda\bigl((V\cap E)+D\bigr)\Bigr),
\]
the upper bound because $A\subseteq U^\rho$, $\sum_iv_{\cdot i}(Y_i\cap E)\supseteq(V\cap E)^\rho$ (unit columns) and $\lambda(X^\rho)=|\rho|\lambda(X)$. Summing,
\[
 \sum_j\delta_j\le|\rho|(\lambda_C(GU)-\lambda_C(GV))=|\rho|(\lambda(U)-\lambda(V)).
\]
If $E\subseteq V$, then $Y_i\cap E=E$ and $\sum_iv_{\cdot i}E\supseteq E^\rho$, so $\delta_j=0$; if $U\subseteq D$, then $A\subseteq D^\rho$ and $\delta_j=0$; if $D\subseteq V$ and $U\subseteq E$, then $Y_i\cap E=Y_i$, $A\subseteq E^\rho$ and $\delta_j=0$. Under the condition one of these cases occurs for each $j$.

\emph{Step 3.} Let $u_i=y_i$ be step-finite with $(y_i)_a=W$ for $a\le-\xi$ and $(y_i)_a=0$ for $a>\xi$, and put $\xi'=\xi+\max_i|\beta_i|$. Let $\tau>0$. By Step~1 for $\tau\cdot z$, whose steps are $(\tau\cdot z)_c=z_{c/\tau}$, $Y_i(b)=(\tau\cdot z\boxplus y_i)_{b-\beta_i}$ satisfies $V_b=z_{(b+\xi')/\tau}\subseteq Y_i(b)\subseteq U_b=z_{(b-\xi')/\tau}$.

For each $j$ with $C_j\notin\{0,W\}$ choose $g_j$ with $C_j=z_{g_j}$. The steps of $z$ are totally ordered; if $C_j\not\subseteq V_b$ and $U_b\not\subseteq C_j$, then $(b-\xi')/\tau<g_j<(b+\xi')/\tau$, and
\[
 \lambda(U_b)-\lambda(V_b)=\operatorname{law}(z)\bigl([(b-\xi')/\tau,(b+\xi')/\tau)\bigr)\le\mu_j(\tau):=\operatorname{law}(z)\bigl([g_j-2\xi'/\tau,g_j+2\xi'/\tau]\bigr).
\]
So the integrand of $J_{v,\beta}((\tau\cdot z\boxplus y_i)_i)-J_{v,\beta}((G(\tau\cdot z\boxplus y_i))_i)$ at $b$, whose terms are $Y_i(b)$ and $G(Y_i(b))$, vanishes by Step~2 unless $|b-\tau g_j|<\xi'$ for some $j$, where it is at most $|\rho|\mu_j(\tau)$; hence
\[
 J_{v,\beta}\bigl((\tau\cdot z\boxplus y_i)_i\bigr)-J_{v,\beta}\bigl((G(\tau\cdot z\boxplus y_i))_i\bigr)\le\sum_j2\xi'|\rho|\,\mu_j(\tau)=:\varepsilon(\tau),
\]
and $\varepsilon(\tau)\to0$ $(\tau\to\infty)$ as $\operatorname{law}(z)$ has no atoms. The steps of $\tau\cdot z$ are comparable with all $C_j$, so by Lemma~\ref{md:lem:graded}(3) and Lemma~\ref{md:lem:monsum}, $G(\tau\cdot z\boxplus y_i)=\tau\cdot Gz\boxplus Gy_i$, with $m_{\tau\cdot Gz}=\tau m_z=0$; Lemma~\ref{md:lem:trbound} in $\mathcal M_C$ gives
\[
 J_{v,\beta}((G(\tau\cdot z\boxplus y_i))_i)\le J_{v,\beta}((Gy_i)_i).
\]
Hence $J_{v,\beta}((\tau\cdot z\boxplus y_i)_i)\le J_{v,\beta}((Gy_i)_i)+\varepsilon(\tau)$.

\emph{Step 4.} In general let $u_i^{(k)}$ be the step-finite approximations of Lemma~\ref{md:lem:approx}(1): $(u_i^{(k)})_a=W$ for $a\le-k$, $=0$ for $a>k$, and $\delta_k=\sum_i\operatorname{dist}(u_i,u_i^{(k)})\to0$. By \eqref{md:eq:Jlip}, ($\Phi$2) and Lemma~\ref{md:lem:graded}(2), $J_{v,\beta}((\tau\cdot z\boxplus u_i)_i)$ and $J_{v,\beta}((Gu_i)_i)$ change by at most $\delta_k$ when $u$ is replaced by $u^{(k)}$.

Choose $k$ with $2\delta_k<\varepsilon/2$, then $\tau_0$ by Step~3 with $\xi=k$ and $\varepsilon(\tau)<\varepsilon/2$ for $\tau\ge\tau_0$.
\end{proof}

\subsection{Gradings of the realization}\label{nf:heading216}
We describe the gradings that arise from doubling the realization. We use the notation of \S\ref{nf:heading215}.

\begin{proposition}[Two gradings]\label{md:prop:double}
Let $\mathcal A,\mathcal B$ be independent closed families in $\mathcal M$, $Z,Z'$ points of $\mathcal M$ lying in $\mathcal A$, resp.\ $\mathcal B$, with mean $0$ and atomless laws, $\varrho\ge0$ and $\eta>0$. There are a filtered space $\mathcal N$ over $K$, independent closed families $\mathcal V,\mathcal V'$ in $\mathcal N$, and maps $\Gamma,\Gamma'$ from the points of $\mathcal M$ to the points of $\mathcal N$ such that, for all $v$, $\beta$ as above and all points $y_i$ lying in $\mathcal A$ and $y'_i$ lying in $\mathcal B$ $(i\in\kappa)$:
\begin{enumerate}
\item $\Gamma y$ lies in $\mathcal V$ if $y$ lies in $\mathcal A$, $\Gamma'y$ lies in $\mathcal V'$ if $y$ lies in $\mathcal B$, and $\|\Gamma(\varrho\cdot Z)\|\le\eta$, $\|\Gamma'(\varrho\cdot Z')\|\le\eta$;
\item $J_{v,\beta}((\Gamma y_i\boxplus\Gamma'y'_i)_i)\le J_{v,\beta}((y_i\boxplus y'_i)_i)+2|\rho|\eta$;
\item if $\sigma\cdot Z'\boxplus y'_i$ lies in $\mathcal B$ for all $\sigma\ge0$ and $i$, and $L\le J_{v,\beta}(((\tau\cdot Z\boxplus y_i)\boxplus(\sigma\cdot Z'\boxplus y'_i))_i)$ for all $\tau,\sigma\ge0$, then $L-2|\rho|\eta\le J_{v,\beta}((\Gamma y_i\boxplus\Gamma'y'_i)_i)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Construction.} Lemma~\ref{md:lem:recenter} for $V=\varrho\cdot Z$ gives $(C,l)$ with members $0$, $W$ or steps of $Z$, so in $\mathcal A(\{1\})$, and $|\sum_jw_jl_j|\le\eta$. In $\mathcal M_1=\mathcal M_C$ put $\mathcal A_1=\mathcal B^G$ and $\mathcal B_1=\mathcal A_C$, independent closed families by Lemmas~\ref{md:lem:grfam}(1) and~\ref{md:lem:indfam}(1); $Z'_1=GZ'$ lies in $\mathcal A_1$ and has the law of $Z'$.

Lemma~\ref{md:lem:recenter} in $\mathcal M_1$ for $V=\varrho\cdot Z'_1$ gives $(C',l')$ with members in $\mathcal A_1(\{1\})$, weights $w'_j$ and $|\sum_jw'_jl'_j|\le\eta$; let $G'$ be the graded map of $C'$. Put $\mathcal N=(\mathcal M_1)_{C'}$, $\mathcal V=(\mathcal B_1)^{G'}$, $\mathcal V'=(\mathcal A_1)_{C'}$ (independent closed families by Lemmas~\ref{md:lem:grfam}(1) and~\ref{md:lem:indfam}(1) in $\mathcal M_1$), and
\[
 \Gamma y=G'(\operatorname{sh}_lGy),\qquad \Gamma'y=\operatorname{sh}_{l'}G'(Gy).
\]
(1) The first two assertions are Lemma~\ref{md:lem:grfam}(4) in $\mathcal M$ and in $\mathcal M_1$. By Lemma~\ref{md:lem:graded}(2), $\|\Gamma(\varrho\cdot Z)\|=\operatorname{dist}(G'\operatorname{sh}_lG(\varrho\cdot Z),G'0)\le\|\operatorname{sh}_lG(\varrho\cdot Z)\|\le\eta$ and $\Gamma'(\varrho\cdot Z')=\operatorname{sh}_{l'}G'(\varrho\cdot Z'_1)$ has norm $\le\eta$.

\emph{Identities.} For $x$ lying in $\mathcal A$ and $y$ lying in $\mathcal B$, Lemmas~\ref{md:lem:grfam}(4) and~\ref{md:lem:layershift}(2) give $\operatorname{sh}_lG(x\boxplus y)=\operatorname{sh}_lGx\boxplus Gy$; for $a$ lying in $\mathcal B_1$ and $b$ lying in $\mathcal A_1$, the same lemmas in $\mathcal M_1$ and Lemma~\ref{rp:lem:inner}(2) give $\operatorname{sh}_{l'}G'(a\boxplus b)=G'a\boxplus\operatorname{sh}_{l'}G'b$. With $a=\operatorname{sh}_lGx$, $b=Gy$:
\begin{equation}\label{md:eq:dsplit}
 \Gamma x\boxplus\Gamma'y=\operatorname{sh}_{l'}G'(\operatorname{sh}_lGx\boxplus Gy)=\operatorname{sh}_{l'}G'\bigl(\operatorname{sh}_lG(x\boxplus y)\bigr).
\end{equation}
(2) By \eqref{md:eq:dsplit} and Lemma~\ref{md:lem:layershift}(3) twice, with $q_i=\operatorname{sh}_lG(y_i\boxplus y'_i)$,
\[
 \begin{aligned}
 J_{v,\beta}((\Gamma y_i\boxplus\Gamma'y'_i)_i)&=J_{v,\beta}((G'q_i)_i)-|\rho|\sum_jw'_jl'_j\le J_{v,\beta}(q)+|\rho|\eta\\
 &=J_{v,\beta}((G(y_i\boxplus y'_i))_i)-|\rho|\sum_jw_jl_j+|\rho|\eta\le J_{v,\beta}((y_i\boxplus y'_i)_i)+2|\rho|\eta .
 \end{aligned}
\]
(3) Fix $\sigma\ge0$ and put $u_i=y_i\boxplus(\sigma\cdot Z'\boxplus y'_i)$. By Lemma~\ref{md:lem:indfam}(2) ($\tau\cdot Z$ and $y_i$ lie in $\mathcal A$), $\tau\cdot Z\boxplus u_i=(\tau\cdot Z\boxplus y_i)\boxplus(\sigma\cdot Z'\boxplus y'_i)$, so $L\le J_{v,\beta}((\tau\cdot Z\boxplus u_i)_i)$ for all $\tau\ge0$, and Lemma~\ref{md:lem:limsup} and Lemma~\ref{md:lem:layershift}(3) give
\[
 L\le J_{v,\beta}((Gu_i)_i)=J_{v,\beta}((\operatorname{sh}_lGu_i)_i)+|\rho|\sum_jw_jl_j\le J_{v,\beta}((\operatorname{sh}_lGu_i)_i)+|\rho|\eta .
\]
By the identities above, Lemma~\ref{md:lem:grfam}(4) ($G(\sigma\cdot Z'\boxplus y'_i)=\sigma\cdot Z'_1\boxplus Gy'_i$), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{md:lem:indfam}(2) in $\mathcal M_1$ ($\sigma\cdot Z'_1$ and $Gy'_i$ lie in $\mathcal A_1$, $\operatorname{sh}_lGy_i$ lies in $\mathcal B_1$),
\[
 \operatorname{sh}_lGu_i=\operatorname{sh}_lGy_i\boxplus(\sigma\cdot Z'_1\boxplus Gy'_i)=\sigma\cdot Z'_1\boxplus u'_i,\qquad u'_i=Gy'_i\boxplus\operatorname{sh}_lGy_i .
\]
So $L-|\rho|\eta\le J_{v,\beta}((\sigma\cdot Z'_1\boxplus u'_i)_i)$ for all $\sigma\ge0$, and Lemma~\ref{md:lem:limsup} in $\mathcal M_1$ for $z=Z'_1$ and $C'$, Lemma~\ref{md:lem:layershift}(3), Lemma~\ref{rp:lem:inner}(2) and \eqref{md:eq:dsplit} give
\[
 L-|\rho|\eta\le J_{v,\beta}((G'u'_i)_i)=J_{v,\beta}((\operatorname{sh}_{l'}G'u'_i)_i)+|\rho|\sum_jw'_jl'_j\le J_{v,\beta}((\Gamma y_i\boxplus\Gamma'y'_i)_i)+|\rho|\eta .\qedhere
\]
\end{proof}

\begin{lemma}\label{md:lem:disj}
If $x\in\mathcal P$ depends on $I$ and on $I'$ with $I\cap I'=\varnothing$, then $x=0$.
\end{lemma}

\begin{proof}
For $t>0$, $x(t)\ge\pi_I\vee\pi_{I'}=\top$ by \eqref{md:eq:ptform}: for $\omega,\omega'\in\Omega$, $\omega$ and $\omega''=(\omega|_I,\omega'|_{\N^2\setminus I})$ lie in one class of $\pi_I$, and $\omega''$, $\omega'$ in one class of $\pi_{I'}$. For $t\le0$, $x(t)\le\pi^I$ and $x(t)\le\pi^{I'}$ by \eqref{md:eq:ptform}, and $\pi^I\wedge\pi^{I'}=\bot$ as $(\N^2\setminus I)\cup(\N^2\setminus I')=\N^2$. So $x$ is $\bot$ on $(-\infty,0]$ and $\top$ on $(0,\infty)$, that is, $x=0$.
\end{proof}

\begin{proposition}[Approximating models with independent blocks]\label{md:inp:realQ}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega$, let $J$ be the function of Proposition~\ref{md:prop:transl}(2), let $I,I'\subset\N^2$ be disjoint nonempty finite sets, and let $\mathcal Q$ be the set of points of $\mathcal P$ depending on $I$ or on $I'$.

There is a sequence $(\mathcal M_n,F_n,\mathcal W_n,\mathcal W'_n)_{n\in\N}$, where $\mathcal M_n=(W_n,\mathcal D_n,\operatorname{rel}_n)$ is a filtered space over $\Q$ with normalized length $\lambda_n$, $F_n$ is a map from $\mathcal Q$ to the points of $\mathcal M_n$ with $F_n(0)=0$, and $\mathcal W_n(\iota),\mathcal W'_n(\iota)\subseteq\mathcal D_n(\iota)$ ($\iota$ finite), containing $0$ and $W_n^\iota$ and closed under $+$, $\cap$, images and preimages by matrices over $\Q$, such that:
\begin{enumerate}
\item[(i)] $J_{F_n}(\mathfrak s)\to J(\mathfrak s)$ as $n\to\infty$, for every admissible configuration $\mathfrak s$ of points of $\mathcal Q$;
\item[(ii)] $\lambda_n(S\otimes S')=\lambda_n(S)\,\lambda_n(S')$ for $S\in\mathcal W_n(\iota)$, $S'\in\mathcal W'_n(\iota')$, with $S\otimes S'$ as in (Z7)(a);
\item[(iii)] for every $x\in\mathcal P$ depending on $I$, resp.\ on $I'$, there is $n_0$ such that $F_n(x)_b\in\mathcal W_n(\{1\})$, resp.\ $F_n(x)_b\in\mathcal W'_n(\{1\})$, for all $b\in\R$ and $n\ge n_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathcal A$, resp.\ $\mathcal B$, be the closed family in $\mathcal M$ generated by the steps $F(x)_b$ of the chains $x$ depending on $I$, resp.\ $I'$ (the smallest closed families containing these steps, that is, the standard objects of (RM1) generated by these steps, $0$ and $W$); they are independent by (PM4).

The family $1_I$ is a chain depending on $I$ with $q_{1_I,I}=1$ on $(0,\log|\Omega_I|]$, so by Lemma~\ref{md:lem:pmbase}(1) the point $Z=F(1_I)$ lies in $\mathcal A$ and has the centered Gaussian law of variance $\log|\Omega_I|\ge\log2$; likewise $Z'=F(1_{I'})$ lies in $\mathcal B$.

For $n\in\N$ let $\eta_n=1/(n+1)$ and let $\mathcal N_n,\mathcal V_n,\mathcal V'_n,\Gamma_n,\Gamma'_n$ be given by Proposition~\ref{md:prop:double} for $\varrho=n$, $\eta=\eta_n$ ($K=\Q$). Put $\mathcal M_n=\mathcal N_n$, $\mathcal W_n=\mathcal V_n$, $\mathcal W'_n=\mathcal V'_n$; (ii) holds.

Put $F_n(0)=0$; for $0\ne x\in\mathcal Q$ depending on $I$ put $F_n(x)=\Gamma_nF(x^{n,I})$ if $x^{n,I}$ is a chain and $F_n(x)=0$ otherwise, and for $0\ne x\in\mathcal Q$ depending on $I'$ likewise with $\Gamma'_n$ and $x^{n,I'}$. By Lemma~\ref{md:lem:disj} this defines $F_n$ on $\mathcal Q$.

(iii) If $x$ depends on $I$ and $x(t)=\bot$ for $t\le-\varrho_0$, then for $n\ge\varrho_0$, $x^{n,I}$ is a chain depending on $I$ (Proposition~\ref{md:prop:transl}(1)), so $F(x^{n,I})$ lies in $\mathcal A$ and $F_n(x)$ in $\mathcal W_n$ (Proposition~\ref{md:prop:double}(1)); for $x=0$ the steps $W_n$, $0$ lie in both families. Likewise for $I'$.

(i) Let $\mathfrak s=(v,w,\beta)$ be admissible with $w_k\in\mathcal Q$, and let $K^1$ be the set of $k$ with $w_k\ne0$ depending on $I$. Put $y_k=w_k$, $y'_k=0$ for $k\in K^1$ and $y_k=0$, $y'_k=w_k$ otherwise; so $y_k$ depends on $I$, $y'_k$ on $I'$, and $w_k=y_k+y'_k$. Let $\varrho_0>0$ with $y_k(t)=y'_k(t)=\bot$ for $t\le-\varrho_0$ and all $k$, and for $u,u'\ge\varrho_0$ put
\[
 X_k(u)=F(y_k^{u,I}),\qquad Y_k(u')=F(y'^{u',I'}_k),\qquad B(u,u')=J_{v,\beta}\bigl((X_k(u)\boxplus Y_k(u'))_k\bigr),
\]
where $X_k(u)$, $Y_k(u')$ lie in $\mathcal A$, resp.\ $\mathcal B$, and $J_{v,\beta}$ is formed in $\mathcal M$. With $I''=I\cup I'$ and $\varrho\ge\varrho_0$, $w_k^{\varrho,I''}=y_k^{\varrho,I}+y'^{\varrho,I'}_k$ (Proposition~\ref{md:prop:transl}(3)(b)), so by (PM3), $J_F(\mathfrak s^{\varrho,I''})=B(\varrho,\varrho)$, and by Proposition~\ref{md:prop:transl}(2), $B(\varrho,\varrho)\to L:=J(\mathfrak s)$.

By Proposition~\ref{md:prop:transl}(3)(c), $X_k(u+\tau)=\tau\cdot Z\boxplus X_k(u)$ and $Y_k(u'+\sigma)=\sigma\cdot Z'\boxplus Y_k(u')$ for $\tau,\sigma\ge0$ (for $\tau=0$ by Lemma~\ref{rp:lem:inner}(2)). By Lemma~\ref{md:lem:indfam}(2), Lemma~\ref{md:lem:trbound} and $m_Z=0$,
\[
 B(u+\tau,u')=J_{v,\beta}\bigl((\tau\cdot Z\boxplus(X_k(u)\boxplus Y_k(u')))_k\bigr)\le B(u,u'),
\]
and in the second variable, by Lemma~\ref{rp:lem:inner}(2), Lemma~\ref{md:lem:indfam}(1), (2) with $\mathcal A,\mathcal B$ exchanged (the points $\sigma\cdot Z'$, $Y_k(u')$ lie in $\mathcal B$ and $X_k(u)$ in $\mathcal A$), Lemma~\ref{md:lem:trbound} and $m_{Z'}=0$,
\[
 B(u,u'+\sigma)=J_{v,\beta}\bigl(((\sigma\cdot Z'\boxplus Y_k(u'))\boxplus X_k(u))_k\bigr)=J_{v,\beta}\bigl((\sigma\cdot Z'\boxplus(X_k(u)\boxplus Y_k(u')))_k\bigr)\le B(u,u').
\] Hence $B(u,u')\ge B(R,R)$ for $R\ge\max(u,u')$, and $B(u,u')\ge L$.

Let
\[
 n\ge\varrho_0,\qquad B_n^*=J_{v,\beta}((\Gamma_nX_k(n)\boxplus\Gamma'_nY_k(n))_k).
\]
By Proposition~\ref{md:prop:double}(2), $B_n^*\le B(n,n)+2|\rho|\eta_n$. Proposition~\ref{md:prop:double}(3) applies to $y_i=X_k(n)$, $y'_i=Y_k(n)$: $\sigma\cdot Z'\boxplus Y_k(n)=Y_k(n+\sigma)$ lies in $\mathcal B$, and $J_{v,\beta}(((\tau\cdot Z\boxplus X_k(n))\boxplus(\sigma\cdot Z'\boxplus Y_k(n)))_k)=B(n+\tau,n+\sigma)\ge L$; so $B_n^*\ge L-2|\rho|\eta_n$.

For $k\in K^1$, $F_n(w_k)=\Gamma_nX_k(n)=\Gamma_nX_k(n)\boxplus0$ and $Y_k(n)=F(0^{n,I'})=F(n1_{I'})=n\cdot Z'$ (Lemma~\ref{md:lem:pmbase}(2)), so by ($\Phi$2) and Proposition~\ref{md:prop:double}(1),
\[
 \operatorname{dist}(F_n(w_k),\Gamma_nX_k(n)\boxplus\Gamma'_nY_k(n))\le\|\Gamma'_n(n\cdot Z')\|\le\eta_n.
\]
If $w_k\ne0$ depends on $I'$, then $F_n(w_k)=\Gamma'_nY_k(n)=0\boxplus\Gamma'_nY_k(n)$ and $X_k(n)=F(0^{n,I})=F(n1_I)=n\cdot Z$, so
\[
 \operatorname{dist}(F_n(w_k),\Gamma_nX_k(n)\boxplus\Gamma'_nY_k(n))\le\|\Gamma_n(n\cdot Z)\|\le\eta_n.
\]

If $w_k=0$, then $X_k(n)=n\cdot Z$, $Y_k(n)=n\cdot Z'$ and $F_n(0)=0=0\boxplus0$, so this distance is at most $\|\Gamma_n(n\cdot Z)\|+\|\Gamma'_n(n\cdot Z')\|\le2\eta_n$. By \eqref{md:eq:Jlip}, $|J_{F_n}(\mathfrak s)-B_n^*|\le2|\kappa|\eta_n$, so
\[
 -2(|\rho|+|\kappa|)\eta_n\le J_{F_n}(\mathfrak s)-L\le B(n,n)-L+2(|\rho|+|\kappa|)\eta_n\longrightarrow0 .\qedhere
\]
\end{proof}

\begin{proposition}[Product law of the translated realization]\label{md:prop:prodlaw}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega$, let $J$ be the function of Proposition~\ref{md:prop:transl}(2), and let $\mathcal M'$ be a filtered space over $\Q$ and $F'$ a map from $\mathcal P$ to the points of $\mathcal M'$ satisfying (Z1) and (Z2) for $J$. Then (Z7)(a) holds for $(\mathcal M',F')$.
\end{proposition}

\begin{proof}
Let $I_1,I'_1$ be disjoint finite sets and $S\in\mathrm{St}_\Q(\iota)$, $S'\in\mathrm{St}_\Q(\iota')$ generated by the $F'(x)_b$ with $x$ depending on $I_1$, resp.\ on $I'_1$. Choose distinct $i,i'\notin I_1\cup I'_1$ and put $I=I_1\cup\{i\}$, $I'=I'_1\cup\{i'\}$; these sets are disjoint and nonempty, and points depending on $I_1$, resp.\ $I'_1$, depend on $I$, resp.\ $I'$ (Lemma~\ref{md:lem:points}(1)).

Let $\mathcal Q$, $\mathcal M_n$, $F_n$, $\mathcal W_n$, $\mathcal W'_n$ be as in Proposition~\ref{md:inp:realQ}. By (Z1), $F'(0)=0$, so $W'=F'(0)_0$ and there are expressions $E$ in $\iota$ and $E'$ in $\iota'$, with leaves $[x,b]$ for $x$ depending on $I$, resp.\ on $I'$, such that $S=E(F')$ and $S'=E'(F')$. With the coordinate projections $\operatorname{pr}_k:y\mapsto(y_{ik})_{i\in\iota}$ and $\operatorname{pr}'_i:y\mapsto(y_{ik})_{k\in\iota'}$,
\[
 E\otimes E':=\bigcap_{k\in\iota'}\operatorname{pr}_k^{-1}E\ \cap\ \bigcap_{i\in\iota}\operatorname{pr}_i'^{-1}E'
\]
is an expression in $\iota\times\iota'$ with leaves in $\mathcal Q$, and $(E\otimes E')(F_*)=E(F_*)\otimes E'(F_*)$ for $F_*=F'$ and $F_*=F_n$. By (iii), applied to the finitely many leaves, and the closure properties, $E(F_n)\in\mathcal W_n(\iota)$ and $E'(F_n)\in\mathcal W'_n(\iota')$ for all large $n$, so by (ii)
\[
 \lambda_n\bigl((E\otimes E')(F_n)\bigr)=\lambda_n\bigl(E(F_n)\bigr)\,\lambda_n\bigl(E'(F_n)\bigr)\qquad(n\text{ large}).
\]
By Proposition~\ref{md:prop:transl}, $J$ satisfies (J3). By Proposition~\ref{md:prop:Jcont} in the version for $\mathcal Q$, applied to $F'|_{\mathcal Q}$ (with $J_{F'}=J$ by (Z2)), to $(\mathcal M_n,F_n)$, to a nonprincipal ultrafilter on $\N$ and with (i), the three terms converge to $\lambda((E\otimes E')(F'))=\lambda(S\otimes S')$, $\lambda(S)$ and $\lambda(S')$.
\end{proof}

For a configuration $\mathfrak s=(v,x,\beta)$ of points of $\mathcal P$ and a finite family $W=(w_c)_{c\in s}$ of positive weights with $\sum_cw_c^2=1$, put
\[
 \operatorname{sm}_W(x)=\sum_{c\in s}w_c\,x^{(c)},\qquad \operatorname{sm}_W\mathfrak s=(v,(\operatorname{sm}_Wx_k)_k,\beta),
\]
where $x^{(c)}$ is the copy of $x$ along $\iota_c(i_1,i_2)=(i_1,\langle c,i_2\rangle)$ ($\langle\cdot,\cdot\rangle$ a pairing bijection $\N^2\to\N$), defined as follows. The map $\iota_c$ is injective and preserves factor sizes, and distinct $c$ give disjoint images. For $x$ depending on $I$ let $\sigma$ be a permutation of $\N^2$ preserving the first index, equal to $\iota_c$ on $I$ and to the identity outside a finite set, and $(g\omega)_{\sigma(i)}=\omega_i$; then $g\in\mathcal G$, $g\pi_I=\pi_{\iota_c(I)}$, $g\pi^I=\pi^{\iota_c(I)}$, and $x^{(c)}=gx$.

By Lemma~\ref{md:lem:points}(4), $x^{(c)}$ depends on $\iota_c(I)$ and is the transport of $x$ by the bijection $\Omega_I\to\Omega_{\iota_c(I)}$ induced by $\iota_c$, so it does not depend on $\sigma$; it does not depend on $I$ by the proof of Lemma~\ref{md:lem:points}(1). For an ultrafilter $\mathcal U$ on $\N$ and weights $W_n$, a function $f$ on admissible configurations and admissible $\mathfrak s$, write $f^{\mathcal U}(\mathfrak s)=\lim_{\mathcal U}f(\operatorname{sm}_{W_n}\mathfrak s)$ when the limit exists.

\begin{proposition}\label{md:prop:smear}
Let $(\mathcal M,F,\Delta)$ be a pre-model on $\Omega$, let $J$ and $\Delta_\ell=\Delta_\ell^\infty$ be the functions of Proposition~\ref{md:prop:transl}(2), and let $(\mathcal M',F')$ be as in Proposition~\ref{md:prop:realJ} for $J$; so (Z4), (Z6), (Z1), (Z2), (Z3), (Z5), (Z7)(a) and (Z7)(b) hold for $(J,\Delta_\ell,\mathcal M',F')$, the last two by Propositions~\ref{md:prop:prodlaw} and~\ref{md:prop:trsum}.

For $n\ge2$ let $D_n$ be the set of divisors of $(n!)^n$, $s_n=\{(d,r):d\in D_n,\ 0\le r<d\}\subset\N$ (through a pairing bijection), $w_{n,(d,r)}=(|D_n|\,d)^{-1/2}$ and $W_n=(w_{n,c})_{c\in s_n}$, and let $\mathcal U$ be a nonprincipal ultrafilter on $\N$.

Then $J^{\mathcal U}$, $\Delta_\ell^{\mathcal U}$ exist, $J^{\mathcal U}$ satisfies (J1)--(J3) of \S\ref{md:sss:realJ}, and with $(\mathcal M'',F'')$ of Proposition~\ref{md:prop:realJ} for $J^{\mathcal U}$ they are functional data with (Z1)--(Z7).
\end{proposition}

\begin{proof}
\emph{Weights.} $\sum_cw_{n,c}^2=\sum_{d\in D_n}d/(|D_n|d)=1$ and $\max_cw_{n,c}\le|D_n|^{-1/2}\to0$. For $q\ge1$ put $T_q=\{(d,r):dq\in D_n\}$ and $e_q(k,(d,r))=(dq,rq+k)$ $(k<q)$: $e_q$ is injective on $[0,q)\times T_q$ with values in $s_n$, $w_{n,e_q(k,c)}=w_{n,c}/\sqrt q$, and
\[
 \mu_n(q):=\sum_{c\notin T_q}w_{n,c}^2=\frac{|\{d\in D_n:dq\notin D_n\}|}{|D_n|}.
\]
For a prime $p\le n$, $d\in D_n$ with $dp\notin D_n$ has $v_p(d)=v_p((n!)^n)\ge n$, so $(d,j)\mapsto d/p^j$ $(0\le j\le n)$ is injective into $D_n$ and $\mu_n(p)\le1/(n+1)$; $dqq'\notin D_n$ implies $dq\notin D_n$ or $(dq)q'\notin D_n$, so $\mu_n(qq')\le\mu_n(q)+\mu_n(q')$. Hence $\mu_n(q)\to0$ for every $q$.

\emph{Laws of smeared points.} The map $F'$ satisfies the hypotheses of Lemma~\ref{md:inp:pyth}, and the copies $x^{(c)}$, $x'^{(c)}$ $(c\in s)$ depend on the pairwise disjoint sets $\iota_c(I)$. By induction on $|s|$ with Lemma~\ref{md:inp:pyth}, by (Z1), by (Z5) (applied to $\lambda(A\cap B)=\lambda(A)+\lambda(B)-\lambda(A+B)$) and $x^{(c)}=gx$,
\begin{equation}\label{md:eq:smlaw}
 \nu_{F'(\operatorname{sm}_Wx),F'(\operatorname{sm}_Wx')}=\operatorname{law}\sum_{c\in s}w_c(U_c,V_c),\qquad(U_c,V_c)\ \text{independent with law }\nu_{F'(x),F'(x')} .
\end{equation}
In detail, we prove \eqref{md:eq:smlaw} for every nonempty finite family $W=(w_c)_{c\in s}$ of positive weights (the normalization $\sum_cw_c^2=1$ is not used), by induction on $|s|$. Write $\nu_{y,y'}=\nu_{F'(y),F'(y')}$. For $s=\{c\}$: by (Z1), $F'(w_cy)_a=F'(y)_{a/w_c}$, and by (Z5) for $h=g$ (with $x^{(c)}=gx$) and $\lambda(A\cap B)=\lambda(A)+\lambda(B)-\lambda(A+B)$,
\[
 \nu_{w_cx^{(c)},w_cx'^{(c)}}\bigl([a,\infty)\times[b,\infty)\bigr)=\lambda\bigl(F'(gx)_{a/w_c}\cap F'(gx')_{b/w_c}\bigr)=\lambda\bigl(F'(x)_{a/w_c}\cap F'(x')_{b/w_c}\bigr),
\]
so $\nu_{w_cx^{(c)},w_cx'^{(c)}}$ is the law of $w_c(U_c,V_c)$ (a measure on $\R^2$ is determined by its quadrants). For $|s|\ge2$, $s=s'\sqcup\{c\}$ and $W'=(w_{c'})_{c'\in s'}$: $\operatorname{sm}_Wx=\operatorname{sm}_{W'}x+w_cx^{(c)}$, where $\operatorname{sm}_{W'}x,\operatorname{sm}_{W'}x'$ depend on $\bigcup_{c'\in s'}\iota_{c'}(I)$ (Lemma~\ref{md:lem:points}(3)) and $w_cx^{(c)},w_cx'^{(c)}$ on the disjoint set $\iota_c(I)$.

By Lemma~\ref{md:inp:pyth}, $\nu_{\operatorname{sm}_Wx,\operatorname{sm}_Wx'}$ is the image of $\nu_{\operatorname{sm}_{W'}x,\operatorname{sm}_{W'}x'}\otimes\nu_{w_cx^{(c)},w_cx'^{(c)}}$ under addition; by the induction hypothesis for $W'$ and the case $|s|=1$, this is the law of $\sum_{c'\in s'}w_{c'}(U_{c'},V_{c'})+w_c(U_c,V_c)$ with independent summands.
The means vanish ((F2), (Z2)), so $\|F'(\operatorname{sm}_Wx)\|=\|F'(x)\|$, $\|F'(y+y')\|^2=\|F'(y)\|^2+\|F'(y')\|^2$ and $\operatorname{dist}(F'(y+y'),F'(y))=\|F'(y')\|$ for $y,y'$ depending on disjoint sets. As $J=J_{F'}$ on configurations of points of $\mathcal P$ ((Z2)) and $\Delta_\ell\le J$ ((Z6)), Lemma~\ref{md:lem:Jgen} applies to $F'$ with $\mathcal X=\mathcal P$ and $f\in\{J,\Delta_\ell\}$.

\emph{Existence.} For $f\in\{J,\Delta_\ell\}$, by (F3) with the unit columns $v_{\cdot c(j)}=e_j$ and Lemma~\ref{md:lem:Jgen}(3) for $F'$ and $y'=0$,
\[
 \sum_j\beta_{c(j)}\le f(\operatorname{sm}_{W_n}\mathfrak s)\le J(v,0,\beta)+\sum_i\|F'(x_i)\|,
\]
so the limits along $\mathcal U$ exist.

\emph{(Z4), (Z6).} $\operatorname{sm}_W$ commutes with $\oplus_u$, $\operatorname{diag}$, $\mathfrak s\mapsto\mathfrak s[\beta']$, $\mathfrak s^i_{q,c}$, $\xi\mathfrak s$ and with $+y$ for $y$ on a set disjoint from that of $\mathfrak s$, and $\operatorname{sm}_W(hx)=h'\operatorname{sm}_W(x)$ for $h\in\mathcal G$ acting through $U$, with $h'\in\mathcal G$ acting through $\bigcup_c\iota_c(U)$ as $\iota_ch\iota_c^{-1}$ on each copy.

So the rank functional axioms, the identities of (Z6) except the pair law, and $\Delta_\ell\le J$ pass to $f^{\mathcal U}$; the star inequality passes by Lemma~\ref{md:lem:starlim}. For the pair law let $(U,V)\sim\nu_{F'(x),F'(x')}$ and $\sigma=\operatorname{dist}(F'(x),F'(x'))$. By Lemma~\ref{md:lem:Jgen}(1) for $F'$ and \eqref{md:eq:smlaw},
\[
 J(\mathfrak p(\operatorname{sm}_{W_n}x,\operatorname{sm}_{W_n}x';\vartheta))=\vartheta+\mathbb E\max(\Theta_n-\vartheta,0),\qquad \Theta_n=\sum_cw_{n,c}(U_c-V_c).
\]
The $U_c-V_c$ are i.i.d.\ copies of $\eta=U-V$, with $\mathbb E\eta=0$ (the means vanish, (F2), (Z2)) and $\mathbb E\eta^2=\sigma^2<\infty$ (Lemma~\ref{rp:lem:metric}(1),(2), Tonelli's theorem and the identity $2\int_0^\infty\bigl((D-\vartheta)_++(-D-\vartheta)_+\bigr)\,d\vartheta=D^2$ displayed below); so $\mathbb E\Theta_n^2=\sum_cw_{n,c}^2\sigma^2=\sigma^2$ and, for $\varepsilon>0$,
\[
 \sum_cw_{n,c}^2\,\mathbb E\bigl[\eta^2;\,|w_{n,c}\eta|>\varepsilon\bigr]\le\mathbb E\bigl[\eta^2;\,|\eta|>\varepsilon/\max_cw_{n,c}\bigr]\to0
\]
by dominated convergence, as $\max_cw_{n,c}\to0$. This is the Lindeberg condition, so $\Theta_n\Rightarrow N(0,\sigma^2)$ \cite[Theorem~27.2 (3rd ed.)]{Billingsley} (trivially if $\sigma=0$); $\sup_n\mathbb E\Theta_n^2=\sigma^2<\infty$, so $(\Theta_n)$ is uniformly integrable, whence
\begin{equation}\label{md:eq:pairU}
 J^{\mathcal U}(\mathfrak p(x,x';\vartheta))=\vartheta+\Xi(\operatorname{dist}(F'(x),F'(x')),\vartheta)\qquad(x,x'\in\mathcal P).
\end{equation}
For $x,x'$ comparable on $I$, put $\delta=\operatorname{dist}_I(x,x')$. The pair law in (Z6) for $J$ and Lemma~\ref{md:lem:Jgen}(1) for $F'$ give $J(\mathfrak p(x,x';\vartheta))=\vartheta+\Xi(\delta,\vartheta)=\vartheta+\mathbb E(U-V-\vartheta)_+$ for all $\vartheta$; the same for $(x',x)$, whose coupling is the law of $(V,U)$, gives $\mathbb E(V-U-\vartheta)_+=\Xi(\delta,\vartheta)$. For $D\in\R$,
\[
 2\int_0^\infty\bigl((D-\vartheta)_++(-D-\vartheta)_+\bigr)\,d\vartheta=2\int_0^{|D|}(|D|-\vartheta)\,d\vartheta=D^2 .
\]
By Lemma~\ref{rp:lem:metric}(1), (2), Tonelli's theorem, this identity for $D=U-V$ and for $D=\delta Z$, and $\Xi(\delta,\vartheta)=\mathbb E(\delta Z-\vartheta)_+=\mathbb E(-\delta Z-\vartheta)_+$ ($Z$ symmetric),
\[
\begin{aligned}
 &\sigma^2=2\int_0^\infty\bigl(\mathbb E(U-V-\vartheta)_++\mathbb E(V-U-\vartheta)_+\bigr)\,d\vartheta\\
 &=2\int_0^\infty\mathbb E\bigl((\delta Z-\vartheta)_++(-\delta Z-\vartheta)_+\bigr)\,d\vartheta=\delta^2\,\mathbb EZ^2=\delta^2 .
\end{aligned}
\]
So $\operatorname{dist}(F'(x),F'(x'))=\operatorname{dist}_I(x,x')$, and \eqref{md:eq:pairU} is the pair law for $J^{\mathcal U}$.

\emph{(Z7)(d).} Let $I_j,q_j,g_{jk},x_{ij}$ be as in (Z7)(d), $\delta>0$, and $n$ so large that $\mu_n(q_j)\le\delta^2$ for all $j$; write $w=w_n$, $T_j=T_{q_j}$, $e_j=e_{q_j}$. Then
\[
 \operatorname{sm}_{W_n}\Bigl(\sum_jq_j^{-1/2}\sum_kg_{jk}x_{ij}\Bigr)=a_i+b_i,\qquad \operatorname{sm}_{W_n}\Bigl(\sum_jx_{ij}\Bigr)=a'_i+b'_i,
\]
where $a_i=\sum_{j,k,c\in T_j}\frac{w_c}{\sqrt{q_j}}(g_{jk}x_{ij})^{(c)}$,
\[
 a'_i=\sum_{j,k,c\in T_j}w_{e_j(k,c)}x_{ij}^{(e_j(k,c))},
\]
and $b_i$, $b'_i$ collect the remaining terms. Moreover $w_{e_j(k,c)}=w_c/\sqrt{q_j}$, and there is $h\in\mathcal G$ with $ha_i=a'_i$ for all $i$. Indeed, for $c\in T_j$ and $k<q_j$ put $B_{jkc}=\iota_c(I'_{jk})$ and $B'_{jkc}=\iota_{e_j(k,c)}(I_j)$.

By Lemma~\ref{md:lem:points}(4), $(g_{jk}x_{ij})^{(c)}$ is the transport of $x_{ij}$ by a bijection $\phi_{jkc}:\Omega_{I_j}\to\Omega_{B_{jkc}}$ and $x_{ij}^{(e_j(k,c))}$ is its transport by a bijection $\phi'_{jkc}:\Omega_{I_j}\to\Omega_{B'_{jkc}}$, both independent of $i$.

The sets $B_{jkc}$ are pairwise disjoint (distinct $c$ give disjoint images, and the $I'_{jk}$ are pairwise disjoint), and so are the sets $B'_{jkc}$ ($e_j$ is injective, and the $I_j$ are pairwise disjoint).

Let $S$, $T$ be the unions of the $B_{jkc}$, resp.\ of the $B'_{jkc}$, and $V=S\cup T$; then $|\Omega_S|=|\Omega_T|$, since $|\Omega_{B_{jkc}}|=|\Omega_{I'_{jk}}|=|\Omega_{I_j}|=|\Omega_{B'_{jkc}}|$ ($g_{jk}\pi_{I_j}=\pi_{I'_{jk}}$ gives equal numbers of classes, and $\iota_c$ preserves factor sizes), so there is a bijection $\chi:\Omega_{V\setminus S}\to\Omega_{V\setminus T}$. Define $h$ by
\[
 (h\omega)|_{B'_{jkc}}=\phi'_{jkc}\phi_{jkc}^{-1}(\omega|_{B_{jkc}}),\qquad (h\omega)|_{V\setminus T}=\chi(\omega|_{V\setminus S}),\qquad (h\omega)_i=\omega_i\ \ (i\notin V).
\]
Then $h\in\mathcal G$ acts through $V$, $h\pi_{B_{jkc}}=\pi_{B'_{jkc}}$ and $h\pi^{B_{jkc}}=\pi^{B'_{jkc}}$, so by Lemma~\ref{md:lem:points}(4), $h(g_{jk}x_{ij})^{(c)}=x_{ij}^{(e_j(k,c))}$ for all $i,j,k,c$; the image under $h$ commutes with $+$ and with rescaling. By the laws above,
\[
 \begin{gathered}
 \|F'(b_i)\|^2=\sum_j\mu_n(q_j)\|F'(x_{ij})\|^2\le\delta^2\sum_j\|F'(x_{ij})\|^2,\\
 \|F'(b'_i)\|^2=\sum_j\|F'(x_{ij})\|^2-\|F'(a_i)\|^2=\|F'(b_i)\|^2 .
 \end{gathered}
\]
By Lemma~\ref{md:lem:Jgen}(3) for $F'$ and (F4), for $f\in\{J,\Delta_\ell\}$,
\[
 \bigl|f(v,(a_i+b_i)_i,\beta)-f(v,(a'_i+b'_i)_i,\beta)\bigr|\le2\sum_i\bigl(\|F'(b_i)\|+\|F'(b'_i)\|\bigr)\le4\delta\sum_i\Bigl(\sum_j\|F'(x_{ij})\|^2\Bigr)^{1/2}.
\]
This holds for $\mathcal U$-almost all $n$ and every $\delta>0$, so (Z7)(d) holds for $J^{\mathcal U}$ and $\Delta_\ell^{\mathcal U}$.

\emph{The realization.} By the previous step, $J^{\mathcal U}$ satisfies (J1)--(J3), so Proposition~\ref{md:prop:realJ} gives $(\mathcal M'',F'')$ with (Z1)--(Z3), (Z5). Proposition~\ref{md:prop:Jcont} applies to $(\mathcal M'',F'')$ and to $F_n=F'\circ\operatorname{sm}_{W_n}$ in $\mathcal M'$: $F_n(0)=F'(0)=0$ since $\operatorname{sm}_W0=0$, and $S^{F_n}_{\mathfrak s}(b)=S^{F'}_{\operatorname{sm}_{W_n}\mathfrak s}(b)$, so $J_{F_n}(\mathfrak s)=J(\operatorname{sm}_{W_n}\mathfrak s)\to J^{\mathcal U}(\mathfrak s)$ by (Z2) for $F'$.

Hence $\lambda(E(F_n))\to\lambda(E(F''))$ along $\mathcal U$ for every expression $E$ in steps (the continuity of expressions). By Lemma~\ref{md:lem:Jgen}(1) for $F''$ with $\mathcal X=\mathcal P$, and $m_{F''(y')}=0$ by (F2), (Z2) (as in the proof of Proposition~\ref{md:prop:trsum}(1)), $J_{F''}(\mathfrak p(x,x';\vartheta))=\vartheta+\mathbb E\max(U-V-\vartheta,0)$ for $x,x'\in\mathcal P$, $\vartheta\in\R$, with $(U,V)\sim\nu_{F''(x),F''(x')}$; with $\mathbb EX^2=2\int_0^\infty(\mathbb E(X-\vartheta)_++\mathbb E(-X-\vartheta)_+)\,d\vartheta$ and \eqref{md:eq:pairU} for $(x,x')$ and $(x',x)$,
\begin{equation}\label{md:eq:disttransfer}
 \operatorname{dist}(F''(x),F''(x'))=\operatorname{dist}(F'(x),F'(x'))\qquad(x,x'\in\mathcal P).
\end{equation}
(Z7)(b): by (Z1), $F''(2x)=2\cdot F''(x)$; by \eqref{md:eq:disttransfer}, (Z7)(b) for $F'$ and \eqref{md:eq:boxchar}, $\operatorname{dist}(F''(x+x'),2\cdot F''(x))=\operatorname{dist}(F'(x)\boxplus F'(x'),2\cdot F'(x))=\operatorname{dist}(F'(x),F'(x'))=\operatorname{dist}(F''(x),F''(x'))$, and, with $x,x'$ exchanged ($x+x'=x'+x$, $F'(x)\boxplus F'(x')=F'(x')\boxplus F'(x)$), $\operatorname{dist}(F''(x+x'),2\cdot F''(x'))=\operatorname{dist}(F''(x'),F''(x))$; so $F''(x+x')=F''(x)\boxplus F''(x')$ by \eqref{md:eq:boxchar}; the same argument with $(\varrho1_I,x)$ in place of $(x,x')$ gives the translation law, and \eqref{md:eq:disttransfer} the isometry. (Z7)(c): $\lambda(F''(x)_a\cap F''(x')_b)=\lim_{\mathcal U}\nu_n([a,\infty)\times[b,\infty))$, where $\nu_n$ is the law in \eqref{md:eq:smlaw} for $W_n$; by the bivariate central limit theorem (Cram\'er--Wold and Lindeberg, \cite[\S\S27, 29]{Billingsley}) $\nu_n$ tends to the centered Gaussian law with the covariance of $\nu_{F'(x),F'(x')}$, which is the law of $(pZ_1,qZ_1+rZ_2)$ for suitable $p,q,r$; its marginals are continuous unless $F'(x)=0$ or $F'(x')=0$.

If $F'(x)=0\ne F'(x')$, then $F''(x)=0$ by \eqref{md:eq:disttransfer}, the first marginal of $\nu_n$ is $\delta_0$, and both sides are $\mathbf 1_{a\le0}$ times their values for the pair $(x',x')$ at $(b,b)$, which is covered; if $F'(x')=0\ne F'(x)$, then $F''(x')=0$, the second marginal of $\nu_n$ is $\delta_0$, and both sides are $\mathbf 1_{b\le0}$ times their values for the pair $(x,x)$ at $(a,a)$; if both vanish, both sides are $\mathbf 1_{a\le0}\mathbf 1_{b\le0}$. (Z7)(a): for $x$ depending on $I$, $\operatorname{sm}_{W_n}x$ depends on $\bigcup_c\iota_c(I)$, disjoint from $\bigcup_c\iota_c(I')$; $S\otimes S'$ is an expression, so (Z7)(a) for $F'$ and the continuity of expressions give it for $F''$.
\end{proof}

\begin{theorem}\label{md:thm:premodel}
If there is a pre-model, then there are functional data with (Z1)--(Z7).
\end{theorem}

\begin{proof}
Proposition~\ref{md:prop:reindex} gives a pre-model on $\Omega$, Proposition~\ref{md:prop:transl} gives $J,\Delta_\ell$ with (Z4), (Z6), Proposition~\ref{md:prop:realJ} gives $(\mathcal M',F')$ with (Z1), (Z2), (Z3), (Z5), Proposition~\ref{md:prop:trsum} gives (Z7)(b), Proposition~\ref{md:prop:prodlaw} (with Proposition~\ref{md:inp:realQ}) gives (Z7)(a), and Proposition~\ref{md:prop:smear} gives the functional data.
\end{proof}

\clearpage
\paperpart{Tensor valuations and realized ranks}\label{part:tensor}
\medskip\noindent Theorem~\ref{pm:thm:premodel} combines a homogeneous flat, its realization and the local functionals. We state the three ingredients together, then construct the realization by tensor valuations and cuts.

\section{Existence of a pre-model}\label{pm:ss:premodel}
\sectionopening{We reduce Proposition~\ref{c0:inp:model} (the existence of a pre-model, Definition~\ref{md:def:premodel}) to three statements on flats of tensor valuations: the existence of a minimal flat with the Liouville property (Proposition~\ref{pm:inp:min}), the realization of a homogeneous flat by a filtered space (Proposition~\ref{pm:inp:real}), and the existence of local functionals with the star inequality (Proposition~\ref{pm:inp:loc}). In \S\ref{pm:sss:notation} we fix the notation for tensors with positions, tensor valuations and flats, which is used in the rest of this section and in the following subsections on the construction of the pre-model. In \S\ref{pm:sss:inputs} we state the interfaces: Proposition~\ref{pm:inp:obs} and Propositions~\ref{pm:inp:4pt}, \ref{pm:inp:flat} (a finite obstruction, proved in \S\S\ref{od:sss:defs}--\ref{oe:sss:close}, and its consequences for valuations on four points and on the plane, proved in \S\S\ref{fl:sss:flat}--\ref{fl:sss:cycle}) and Propositions~\ref{pm:inp:min}, \ref{pm:inp:real} and~\ref{pm:inp:loc}. In \S\ref{pm:sss:pm5} we prove that the clause (PM5) of Definition~\ref{md:def:premodel} follows from (PM1)--(PM4) (Proposition~\ref{pm:prop:pm5}). In \S\ref{pm:sss:asm} we assemble a pre-model (Theorem~\ref{pm:thm:premodel}). In \S\ref{pm:sss:add} we reduce Proposition~\ref{pm:inp:loc} to the construction of subadditive local functions at every finite level (Propositions~\ref{pm:prop:Ladd}, \ref{pm:prop:Lfin}). In \cite{abcQ} this is the content of \S\S28.3--48.6.}

\subsection{Notation}\label{pm:sss:notation}
We define tensors with positions, tensor valuations, threshold classes, the integral comparison of tensors, flats and the test tensors of configurations of chains. Configurations of chains, admissibility and $J_F$ are those of \S\ref{md:sss:premodel} on $\Omega_1=\{0,1\}^{\N}$, with the chains $\mathcal C_1$ and the group $\mathcal G_1$.

\emph{Tensors with positions.} Let $P$ be a set. A \emph{tensor with positions} on $P$ is $x=(T;y)$, where $V$ is a finite set (the \emph{legs}), $X_v$ $(v\in V)$ are finite sets, $T:\prod_{v\in V}X_v\to\Q$ and $y:V\to P$ (the \emph{positions}). $T$ is \emph{integral} if $T$ takes values in $\Z$. For $T:\prod_vX_v\to\Q$, $T':\prod_vX'_v\to\Q$ on the same legs, $n\ge1$ and $h:V\to V'$ put
\[
 \begin{gathered}
 (T\otimes T')(z)=T\bigl((z_v^{(1)})_v\bigr)\,T'\bigl((z_v^{(2)})_v\bigr)\quad(z_v=(z^{(1)}_v,z^{(2)}_v)\in X_v\times X'_v),\\ T^{\otimes n}(z)=\prod_{k<n}T\bigl((z_v(k))_v\bigr)\quad(z_v\in X_v^n),\\
 (h_*T)(z')=T\bigl((z'_{h(v)}(v))_{v\in V}\bigr)\quad\Bigl(z'\in\prod_{v'\in V'}\prod_{v\in V}X_v\Bigr),\\ \mathrm{Eq}^S_A(z)=\mathbf 1[z_u=z_{u'}\ (u,u'\in S)]\quad(z\in A^V,\ S\subseteq V);
 \end{gathered}
\]
so $h_*T$ has the legs $V'$, each with the alphabet $\prod_{v\in V}X_v$.
For matrices $A_v\in\Q^{X_v\times Y_v}$ and $T:\prod_vY_v\to\Q$ let $((\otimes_vA_v)T)(x)=\sum_{z}\prod_vA_v(x_v,z_v)\,T(z)$. We write $S\preceq T$ if $S=(\otimes_vA_v)T$ for some rational $A_v$, and $S\preceq_\Z T$ if the $A_v$ can be chosen integral.

\emph{Tensor valuations.} A \emph{tensor valuation} on $P$ is a function $F$ attaching to every tensor with positions $(T;y)$ on $P$ a real number $F(T;y)$ such that, for all $S,T$ on the same legs and positions $y$:
\begin{enumerate}
\item[(V1)] $F(0;y)=0$;
\item[(V2)] $S\preceq T$ and $S\ne0$ imply $F(S;y)\le F(T;y)$;
\item[(V3)] $F(S\otimes T;y)=F(S;y)+F(T;y)$ if $S,T\ne0$;
\item[(V4)] $F(h_*T;y')=F(T;y'\circ h)$ for $h:V\to V'$, $y':V'\to P$ and $T\ne0$;
\item[(V5)] $F(S+T;y)\le\max(F(S;y),F(T;y))+F(\mathrm{Eq}^V_{\{0,1\}};y)$ if $S,T,S+T\ne0$;
\item[(V6)] $F(T;y)=0$ if $y$ is constant.
\end{enumerate}
Put $g_F(y)=F(\mathrm{Eq}^V_{\{0,1\}};y)/\log2$ and $d_F(p,q)=g_F(p,q)$ for $p,q\in P$ (two legs with positions $p,q$). For tensor valuations $F,G$ on $P$ we write $G\le F$ if $G(x)\le F(x)$ for all tensors with positions $x$.

\emph{Threshold classes and comparison.} A \emph{threshold class} is a set $\mathcal O$ of functions $\R\to\R$ containing the constant functions, such that for $f,g\in\mathcal O$ there is $h\in\mathcal O$ with $f(C),g(C)\le h(C)$ $(C\ge1)$, and for $f\in\mathcal O$ and $K\ge1$ there is $h\in\mathcal O$ with $Kf(KC)+KC\le h(C)$ $(C\ge1)$.

Let $\mathcal O_{\rm univ}$ be the class of all functions and $\mathcal O_3=\{f:\exists n_0\ \forall C\ge1,\ f(C)\le n_0C^3\}$. For $S:\prod_vX_v\to\Q$ and $T:\prod_vY_v\to\Q$ on the same legs, $S\trianglelefteq_{\mathcal O}T$ means: for every $\eta>0$ there is $n_0\in\mathcal O$ such that for all $C\ge1$, integers $n\ge n_0(C)$ and $\theta\in\R$ there are $J\le e^{\eta n}$, matrices $A_{j,v}\in\{0,\pm1\}^{X_v^n\times Y_v^n}$, integers $h_j\ge0$ $(j\le J)$ and an integral $Z:\prod_vX_v^n\to\Z$ with
\[
 \Bigl|\theta S^{\otimes n}(x)-\sum_{j\le J}2^{-h_j}\bigl((\otimes_vA_{j,v})T^{\otimes n}\bigr)(x)-Z(x)\Bigr|\le e^{-Cn}\qquad\Bigl(x\in\prod_vX_v^n\Bigr).
\]
We write $\trianglelefteq=\trianglelefteq_{\mathcal O_{\rm univ}}$. A tensor valuation $F$ is \emph{$\mathcal O$-admissible} if $F(S;y)\le F(T;y)$ whenever $S,T$ are integral and nonzero and $S\trianglelefteq_{\mathcal O}T$; \emph{admissible} means $\mathcal O_{\rm univ}$-admissible.

\emph{Flats.} A \emph{flat} is a tensor valuation $F$ on $\R^2$ (with the Euclidean norm $|\cdot|$) such that $d_F(p,q)=|p-q|$ for $p,q\in\R^2$. It is \emph{homogeneous} if $F(T;ty)=tF(T;y)$ for $t\ge0$. The set of flats carries the topology of pointwise convergence of $F$ on tensors with positions.

\emph{Chains with prescribed jumps.} For a finite $I\subset\N$ and a finite $E\subset(0,\infty)$ let $\mathcal C_{I,E}$ be the set of chains $x\in\mathcal C_1$ depending on $I$ with $x(s)=x(t)$ whenever $0<s\le t$ and $[s,t)\cap E=\varnothing$. Let $\Omega_I=\{0,1\}^I$, embedded in $\Omega_1$ by the coordinates $0$ outside $I$, and for a partition $Y$ of $\Omega_1$ and $a\in\Omega_I$ let $Y[a]=\{b\in\Omega_I:a\sim_Yb\}$. For $j\in\N$ the \emph{balanced words} are
\[
 \Omega^{\rm bal}_{I,j}=\bigl\{\omega\in\Omega_I^{2^j}:\ |\{k:\omega_k=a\}|\cdot|\Omega_I|=2^j\ (a\in\Omega_I)\bigr\},\qquad b_j=\log|\Omega^{\rm bal}_{I,j}|,
\]
and $Y(\omega)=(Y[\omega_k])_{k<2^j}$; in particular $\bot(\omega)=(\{\omega_k\})_{k<2^j}$ for the partition $\bot$ of $\Omega_1$ into single points, so $\bot(\omega)$ determines $\omega$. For $x\in\mathcal C_{I,E}$ put
\[
 c_j(x)=\frac12\sqrt{\frac2{2^j}}\int_0^\infty\log\bigl|\{x(t)(\omega):\omega\in\Omega^{\rm bal}_{I,j}\}\bigr|\,dt .
\]
\emph{Test tensors.} Let $\mathfrak s=(v,x,\beta)$ be a configuration with $v\in\Z^{\rho\times\kappa}$ and $x\in\mathcal C_{I,E}^\kappa$, and $j\in\N$. The legs are $V_E=\{0,1\}\sqcup E$, each with the alphabet $A_{I,j}=(\kappa\sqcup\rho)\times\mathcal S_I^{2^j}$, where $\mathcal S_I$ is the set of subsets of $\Omega_I$. For $r\in\rho$, $i\in\kappa$, $\omega\in\Omega^{\rm bal}_{I,j}$ let $z_{r,i,\omega}\in A_{I,j}^{V_E}$ be
\[
 z_{r,i,\omega}(0)=(i,\bot(\omega)),\qquad z_{r,i,\omega}(1)=(r,\bot(\omega)),\qquad z_{r,i,\omega}(e)=(i,x_i(e)(\omega))\ \ (e\in E),
\]
and put
\[
 T_{\mathfrak s,j}(z)=\sum_{r\in\rho}\sum_{i\in\kappa}\sum_{\omega\in\Omega^{\rm bal}_{I,j}}v_{ri}\,\mathbf 1[z=z_{r,i,\omega}],
\]
\[
 \operatorname{wt}_{\mathfrak s,j}(u,a)=\begin{cases}\beta_i-c_j(x_i),&u=0,\ a\in\{i\}\times\mathcal S_I^{2^j},\ i\in\kappa,\\ 0,&\text{otherwise},\end{cases}
\]
for $u\in V_E$, $a\in A_{I,j}$. The positions are $y_{E,j,L}:V_E\to\R^2$, $L\in\R$,
\[
 y_{E,j,L}(0)=(0,0),\qquad y_{E,j,L}(1)=(0,L),\qquad y_{E,j,L}(e)=\bigl(e\sqrt{2/2^j},\,0\bigr)\ \ (e\in E).
\]
\emph{Regularized values.} For a function $\Phi$ on tensors with legs $V$, a tensor $T:\prod_vA_v\to\Q$ and weights $\operatorname{wt}(u,a)\in\R$ $(u\in V,\ a\in A_u)$, let, for $n\ge1$ and $\tau_u:A_u\to\N$, $T^{(n,\tau)}(z)=T^{\otimes n}(z)$ if $|\{k<n:z_u(k)=a\}|=\tau_u(a)$ for all $u,a$, and $T^{(n,\tau)}(z)=0$ otherwise, and
\[
 \mathcal W_\Phi(T,\operatorname{wt})=\sup\Bigl\{\frac1n\Bigl(\Phi\bigl(T^{(n,\tau)}\bigr)+\sum_{u,a}\operatorname{wt}(u,a)\tau_u(a)\Bigr):\ n\ge1,\ T^{(n,\tau)}\ne0\Bigr\},
\]
where the supremum of a set of real numbers which is empty or not bounded above is taken to be $0$. For a flat $F$ and $y:V\to\R^2$, $F(\cdot;y)$ is the function $T\mapsto F(T;y)$. Throughout, $\mathcal U$ is a fixed nonprincipal ultrafilter on $\N$, chosen once and for all (the statements below refer to this choice).

\subsection{The interfaces}\label{pm:sss:inputs}
We state the six statements between which the construction of a pre-model is divided. Propositions~\ref{pm:inp:min}, \ref{pm:inp:real} and~\ref{pm:inp:loc} give a pre-model by Theorem~\ref{pm:thm:premodel} below; Proposition~\ref{pm:inp:obs} (proved in \S\S\ref{od:sss:defs}--\ref{oe:sss:close}) and Propositions~\ref{pm:inp:4pt}, \ref{pm:inp:flat} are the first steps towards Proposition~\ref{pm:inp:min}: the finite obstruction gives a valuation on four points violating the four-point inequality (Proposition~\ref{pm:inp:4pt}, proved in \S\ref{fl:sss:cycle}), which gives an admissible flat (Proposition~\ref{pm:inp:flat}, proved in \S\ref{fl:sss:flat}), from which a minimal flat with the Liouville property is obtained (\S\ref{mn:sss:min}).

\begin{proposition}[Finite obstruction]\label{pm:inp:obs}
For an integer $N\ge0$ let $S_N(x)=\mathbf 1[x_0=x_2,\ x_1=x_3]$ for $x\in[2^N]^4$, where $[m]=\{0,\dots,m-1\}$. For integers $0\le p\le N$, $h\ge0$ and tables $t_u:[2^N]\times[2^p]\times[2^{N-p}]\to\{0,\pm1\}$ $(u=0,1,2,3)$ put, for $t=(p,h,t_0,\dots,t_3)$,
\[
 \Theta_t(x)=2^{-h}\sum_{i_{01},i_{23}\in[2^p]}\ \sum_{i_{30},i_{12}\in[2^{N-p}]}t_0(x_0,i_{01},i_{30})\,t_1(x_1,i_{01},i_{12})\,t_2(x_2,i_{23},i_{12})\,t_3(x_3,i_{23},i_{30}).
\]
Then there are $\delta>0$ and $C\in\N$ such that for infinitely many $N$ and every integer $0\le J\le2^{\delta N}$ there are no $t^{(1)},\dots,t^{(J)}$ as above and $Z:[2^N]^4\to\Z$ with
\[
 \Bigl|2^{-CN}S_N(x)-\sum_{1\le j\le J}\Theta_{t^{(j)}}(x)-Z(x)\Bigr|\le2^{-2CN}\qquad(x\in[2^N]^4).
\]
\end{proposition}
\begin{proof}This is proved in \S\ref{oe:sss:close} from Proposition~\ref{oe:inp:incomp}, by Corollary~\ref{q3:cor:4pt} and Propositions~\ref{dy:prop:cycle}, \ref{dy:prop:perm}.\end{proof}

\begin{proposition}[Four points]\label{pm:inp:4pt}
There is an admissible tensor valuation $F$ on $\{0,1,2,3\}$ with
\[
 \max\bigl(d_F(0,1)+d_F(2,3),\ d_F(0,3)+d_F(1,2)\bigr)<d_F(0,2)+d_F(1,3).
\]
\end{proposition}
\begin{proof}This is proved in \S\ref{fl:sss:cycle}, after Proposition~\ref{fl:prop:cycle}.\end{proof}

\begin{proposition}[Flat]\label{pm:inp:flat}
There is an admissible flat.
\end{proposition}
\begin{proof}This is proved in \S\ref{fl:sss:flat}, after Theorem~\ref{fl:thm:flat}, from Proposition~\ref{pm:inp:4pt}.\end{proof}

\begin{proposition}[Minimal flat]\label{pm:inp:min}
There are a closed set $\mathcal K$ of homogeneous flats and $F\in\mathcal K$ such that:
\begin{enumerate}
\item[(a)] if $G\in\mathcal K$ and $G\le F$, then $G=F$;
\item[(b)] (Liouville property) for every finite list $\mathcal L$ of tensors with positions on $\R^2$ with positions in the closed unit disc and all $\delta,\kappa>0$ there is $C\in\R$ with the following property. Let $x=(T;y)$ be a tensor with positions with $T$ integral, $T\ne0$ and $|y_u|\le1$ $(u\in V)$; let $N\ge1$ and sets $A_u\subseteq X_u$ with $T(z)\ne0\Rightarrow z_u\in A_u$ $(u\in V)$ and $\sum_u\log|A_u|\le N$; let $S$ be a finite set of primes and $\nu,s,H\in\R$ with $\nu\le G(x)$ for every $G\in\mathcal K$ satisfying $G(l)\le F(l)+\delta$ $(l\in\mathcal L)$.

Suppose that for infinitely many $m\ge1$ there are integers $b_p\ge0$ and integral $Y_p:\prod_uX_u^m\to\Z$ $(p\in S)$ with
\[
 |Y_p(z)|\le e^{Hm},\qquad T^{\otimes m}(z)\equiv Y_p(z)\bmod p^{b_p},\qquad |T^{\otimes m}(z)|\,e^{CNm}\le\prod_{p\in S}p^{b_p}\qquad\Bigl(z\in\prod_uX_u^m\Bigr),
\]
and $F(Y_p;y)\le sm$ if $Y_p\ne0$. Then $\nu-\kappa N\le\max(s,0)$.
\end{enumerate}
\end{proposition}
\begin{proof}By Proposition~\ref{pm:inp:flat} there is an admissible flat, and Theorem~\ref{mn:thm:min} of \S\ref{mn:sss:min} applies.\end{proof}

\begin{proposition}[Realization of a homogeneous flat]\label{pm:inp:real}
Let $F$ be a homogeneous flat. There are a filtered space $\mathcal M$ over $\Q$ and a map $\widetilde F$ from $\mathcal C_1$ to the points of $\mathcal M$ satisfying (PM1)--(PM4) of Definition~\ref{md:def:premodel}, such that for all finite $I\subset\N$, $E\subset(0,\infty)$ and every admissible configuration $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$ and $x\in\mathcal C_{I,E}^\kappa$: with
\[
 \Lambda_{\mathfrak s}(j,L)=|\rho|\Bigl(\mathcal W_{F(\cdot;y_{E,j,L})}\bigl(T_{\mathfrak s,j},\operatorname{wt}_{\mathfrak s,j}\bigr)-L\bigl(\log|\rho|+b_j\bigr)\Bigr),
\]
(with $\log0=0$), for every $\varepsilon>0$ there is $L_0$ such that for all integers $L\ge L_0$ the set $\{j\in\N:|\Lambda_{\mathfrak s}(j,L)-J_{\widetilde F}(\mathfrak s)|<\varepsilon\}$ belongs to $\mathcal U$.
\end{proposition}
\begin{proof}
Proved in \S\ref{rl:sss:real}.
\end{proof}

\begin{proposition}[Local functionals]\label{pm:inp:loc}
Let $\mathcal K$, $F$ be as in Proposition~\ref{pm:inp:min}, and $\mathcal M$, $\widetilde F$ as in Proposition~\ref{pm:inp:real} for $F$. Then there are functions $\Delta_\ell$ $(\ell$ prime$)$ on admissible configurations of chains of $\Omega_1$ such that $(\mathcal M,\widetilde F,\Delta)$ satisfies (PM6) of Definition~\ref{md:def:premodel}.
\end{proposition}
\begin{proof}
Proved in \S\ref{lc:sss:loc}.
\end{proof}

In \cite{abcQ}, Proposition~\ref{pm:inp:obs} is (367) of \S34.1, proved in \S\S36.1--43.5; Proposition~\ref{pm:inp:4pt} is derived from it in \S34.1 and Proposition~\ref{pm:inp:flat} from Proposition~\ref{pm:inp:4pt} in \S34.1 with \S33.3; Proposition~\ref{pm:inp:min} is obtained from an admissible flat in \S\S32.1--33.2 and \S\S34.2--35.3, the Liouville property being (325); Proposition~\ref{pm:inp:real} is \S\S44.1--48.6; Proposition~\ref{pm:inp:loc} is \S\S28.3--31.6.

In Proposition~\ref{pm:inp:loc}, the Liouville property (b) of Proposition~\ref{pm:inp:min} and the limit formula of Proposition~\ref{pm:inp:real} are the hypotheses used, together with (PM2) and the mass condition of Definition~\ref{c0:def:filtered}(1).

\subsection{The rank functional of a pre-model}\label{pm:sss:pm5}
We prove that (PM5) of Definition~\ref{md:def:premodel} follows from (PM1)--(PM4) (Proposition~\ref{pm:prop:pm5}). We use the filtered spaces and points of \S\ref{rp:sss:points}, the calculus of Lemma~\ref{c0:lem:lambda}, and the bound \eqref{md:eq:Jlip}, which holds for arbitrary points of a filtered space. Throughout, $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $\Q$ with normalized length $\lambda$, $v\in\Z^{\rho\times\kappa}$ has every unit column $e_j$ $(j\in\rho)$ among its columns, and for a family $u=(u_i)_{i\in\kappa}$ of points and $\beta\in\R^\kappa$
\[
 S_u^\beta(b)=\sum_{i\in\kappa}v_{\cdot i}(u_i)_{b-\beta_i}\in\mathcal D(\rho),\qquad J(u;\beta)=\int_\R\bigl(\lambda(S^\beta_u(b))-|\rho|\mathbf 1_{b<0}\bigr)\,db ;
\]
the integral converges by Lemma~\ref{md:lem:trbound}. For a point $z$, $m_z=\int a\,d\operatorname{law}(z)=\int_\R(\lambda(z_a)-\mathbf 1_{a<0})\,da$. For a point $z$ and $k\ge1$ let $z^{[k]}$ be the step-finite point with $z^{[k]}_a=W$ $(a\le-k)$, $z^{[k]}_a=z_{\lceil ka\rceil/k}$ $(-k<a\le k)$, $z^{[k]}_a=0$ $(a>k)$; by the proof of Lemma~\ref{rp:lem:densecomplete}(1), $\operatorname{dist}(z,z^{[k]})\to0$, and every step of $z^{[k]}$ is $W$, $0$ or a step of $z$.

Since $|m_z-m_{z'}|\le\int|a-a'|\,d\nu_{z,z'}\le\operatorname{dist}(z,z')$ (Lemma~\ref{rp:lem:metric}(4)), \eqref{md:eq:Jlip} and ($\Phi$2) give, for points $z$ and families $u$,
\begin{equation}\label{pm:eq:approx}
 J(u^{[k]};\beta)\to J(u;\beta),\qquad J\bigl((z^{[k]}\boxplus u_i^{[k]})_i;\beta\bigr)\to J\bigl((z\boxplus u_i)_i;\beta\bigr),\qquad m_{z^{[k]}}\to m_z\qquad(k\to\infty),
\end{equation}
with $u^{[k]}=(u_i^{[k]})_i$.

\begin{lemma}\label{pm:lem:twofilt}
Let $P,Q:\R\to\mathcal D(\rho)$ be nonincreasing, with finitely many values, $P(e)=Q(e)=W^\rho$ for $e\le e_0$ and $P(e)=Q(e)=0$ for $e\ge e_1$. Let $a_0<\dots<a_n$ and $W^\rho=Q_0\supseteq Q_1\supseteq\dots\supseteq Q_n\supseteq Q_{n+1}=0$ with $Q(c)=Q_k$ for $a_{k-1}<c\le a_k$ $(0\le k\le n+1$, $a_{-1}=-\infty$, $a_{n+1}=\infty)$. For $\sigma,\tau>0$ put
\[
 R(c)=\sum_{c'\in\R}P(c'/\sigma)\cap Q\bigl((c-c')/\tau\bigr)\qquad(c\in\R),
\]
a finite sum. Then $R(c)=\sum_{k=0}^nQ_k\cap P((c-\tau a_k)/\sigma)$ and, with $J_P=\int_\R(\lambda(P(e))-|\rho|\mathbf 1_{e<0})\,de$ and $J_Q$ likewise,
\[
 \int_\R\bigl(\lambda(R(c))-|\rho|\mathbf 1_{c<0}\bigr)\,dc=\sigma J_P+\tau J_Q .
\]
\end{lemma}

\begin{proof}
\emph{The sum.} If $(c-c')/\tau\in(a_{k-1},a_k]$ with $k\le n$, then $c'\ge c-\tau a_k$ and $P(c'/\sigma)\subseteq P((c-\tau a_k)/\sigma)$, with equality for $c'=c-\tau a_k$; if $(c-c')/\tau>a_n$, the term is $0$. Hence $R(c)=X_0$, where $A_k=P((c-\tau a_k)/\sigma)$ and $X_k=\sum_{l=k}^nQ_l\cap A_l$ $(X_{n+1}=0)$. Since $a_k$ increases, $A_0\subseteq A_1\subseteq\dots\subseteq A_n$.

\emph{Its length.} $X_{k+1}\subseteq Q_{k+1}$, so $Q_k\cap A_k\cap X_{k+1}\subseteq Q_{k+1}\cap A_k$; conversely $Q_{k+1}\cap A_k\subseteq Q_{k+1}\cap A_{k+1}\subseteq X_{k+1}$ and $Q_{k+1}\cap A_k\subseteq Q_k\cap A_k$. Hence $Q_k\cap A_k\cap X_{k+1}=Q_{k+1}\cap A_k$, and by Lemma~\ref{c0:lem:lambda}(2), with $g_k(e)=\lambda(Q_k\cap P(e))$,
\[
 \lambda(X_k)-\lambda(X_{k+1})=\lambda(Q_k\cap A_k)-\lambda(Q_{k+1}\cap A_k)=g_k\Bigl(\frac{c-\tau a_k}\sigma\Bigr)-g_{k+1}\Bigl(\frac{c-\tau a_k}\sigma\Bigr).
\]
Summing over $0\le k\le n$ and regrouping ($g_{n+1}=0$, $g_0=\lambda\circ P$),
\[
 \lambda(R(c))=g_0\Bigl(\frac{c-\tau a_0}\sigma\Bigr)+\sum_{k=1}^n\Bigl(g_k\Bigl(\frac{c-\tau a_k}\sigma\Bigr)-g_k\Bigl(\frac{c-\tau a_{k-1}}\sigma\Bigr)\Bigr).
\]
\emph{Integration.} Each $g_k$ is nonincreasing, $g_k=\lambda(Q_k)$ on $(-\infty,e_0]$ and $g_k=0$ on $[e_1,\infty)$. For such a function $g$ with value $\Lambda$ near $-\infty$ and $\alpha,\alpha'\in\R$, $\int_\R(g(e-\alpha)-g(e-\alpha'))\,de=(\alpha-\alpha')\Lambda$ (the integrand vanishes outside a bounded interval $[A,B]$, and $\int_A^B=\int_{A-\alpha}^{A-\alpha'}g-\int_{B-\alpha}^{B-\alpha'}g$). Substituting $c=\sigma e+\tau a_0$, resp.\ $c=\sigma e$,
\[
 \int_\R\Bigl(g_0\Bigl(\frac{c-\tau a_0}\sigma\Bigr)-|\rho|\mathbf 1_{c<0}\Bigr)dc=\sigma\int_\R\bigl(g_0(e)-|\rho|\mathbf 1_{e<-\tau a_0/\sigma}\bigr)\,de=\sigma J_P+|\rho|\tau a_0,
\]
\[
 \int_\R\Bigl(g_k\Bigl(\frac{c-\tau a_k}\sigma\Bigr)-g_k\Bigl(\frac{c-\tau a_{k-1}}\sigma\Bigr)\Bigr)dc=\tau(a_k-a_{k-1})\lambda(Q_k)\qquad(1\le k\le n).
\]
Finally $\lambda(Q(c))=\lambda(Q_k)$ on $(a_{k-1},a_k]$ gives
\[
 J_Q=|\rho|a_0+\sum_{k=1}^n(a_k-a_{k-1})\lambda(Q_k).
\]
Adding the integrals gives the claim.
\end{proof}

\begin{lemma}\label{pm:lem:conv}
For every family $u=(u_i)_{i\in\kappa}$ of points of $\mathcal M$, the function $\beta\mapsto J(u;\beta)$ on $\R^\kappa$ is convex.
\end{lemma}

\begin{proof}
Let $\beta,\beta'\in\R^\kappa$, $s,t>0$, $s+t=1$ and $\gamma=s\beta+t\beta'$. First let all $u_i$ be step-finite. Then $P=S^\beta_u$ and $Q=S^{\beta'}_u$ are nonincreasing with finitely many values, constant on the intervals between consecutive points of a finite set and left continuous, equal to $W^\rho$ near $-\infty$ (unit columns) and to $0$ near $\infty$; so Lemma~\ref{pm:lem:twofilt} applies with $\sigma=s$, $\tau=t$. Let
\[
 i\in\kappa,\qquad c\in\R,\qquad a=c-\gamma_i,\qquad c'=s(a+\beta_i).
\]
Then $c-c'=t(a+\beta'_i)$, so
\[
 v_{\cdot i}(u_i)_{c-\gamma_i}=v_{\cdot i}(u_i)_a\subseteq S^\beta_u(a+\beta_i)\cap S^{\beta'}_u(a+\beta'_i)=P(c'/s)\cap Q((c-c')/t)\subseteq R(c).
\]
Hence $S^\gamma_u(c)\subseteq R(c)$, and by Lemma~\ref{c0:lem:lambda}(3) and Lemma~\ref{pm:lem:twofilt}, $J(u;\gamma)\le sJ(u;\beta)+tJ(u;\beta')$. In general, $J(u^{[k]};\cdot)$ is convex and tends pointwise to $J(u;\cdot)$ by \eqref{pm:eq:approx}.
\end{proof}

\begin{lemma}\label{pm:lem:indep}
Let $\mathcal U_1,\mathcal U_2\subseteq\mathcal D(\{1\})$ contain $0$ and $W$, let $\mathrm{St}_1(\iota),\mathrm{St}_2(\iota)$ be the standard families generated by them as in (RM1) of Definition~\ref{c0:def:ratmodel}, and suppose that $\lambda(S\otimes S')=\lambda(S)\lambda(S')$ for $S\in\mathrm{St}_1(\iota)$, $S'\in\mathrm{St}_2(\iota')$, with $S\otimes S'$ as in (Z7)(a). Let $Z\in\mathrm{St}_2(\{1\})$ and $Y\in\mathrm{St}_1(\kappa)$. Then
\[
 v\bigl(Z^\kappa\cap Y\bigr)=Z^\rho\cap vY ,
\]
where $Z^\iota=\bigoplus_{\iota}Z\subseteq W^\iota$ and $v:W^\kappa\to W^\rho$.
\end{lemma}

\begin{proof}
For $w\in Z^\kappa\cap Y$, $(vw)_j=\sum_iv_{ji}w_i\in Z$, so $v(Z^\kappa\cap Y)\subseteq Z^\rho\cap vY$. For $A\in\mathcal D(\iota)$, $Z^\iota\cap A=A\otimes Z$ (with $\iota'=\{1\}$). The families $\mathrm{St}_1$ contain $Y\cap v^{-1}0$ and $vY$, as they are closed under $\cap$ and under images and preimages by integer matrices ((RM1) of Definition~\ref{c0:def:ratmodel}).

By rank--nullity (Lemma~\ref{c0:lem:lambda}(1) and (C5) with $B'=0$: $\lambda(tA)=\lambda(A)-\lambda(A\cap t^{-1}0)$) and the product law,
\[
 \begin{aligned}\lambda\bigl(v(Z^\kappa\cap Y)\bigr)&=\lambda(Y\otimes Z)-\lambda\bigl((Y\cap v^{-1}0)\otimes Z\bigr)\\&=\bigl(\lambda(Y)-\lambda(Y\cap v^{-1}0)\bigr)\lambda(Z)=\lambda(vY)\lambda(Z)=\lambda(Z^\rho\cap vY).\end{aligned}
\]
By Lemma~\ref{c0:lem:lambda}(3) the inclusion is an equality.
\end{proof}

\begin{lemma}\label{pm:lem:context}
In the situation of Lemma~\ref{pm:lem:indep}, let $z$ be a point all of whose steps lie in $\mathcal U_2$ and $u=(u_i)_{i\in\kappa}$ points all of whose steps lie in $\mathcal U_1$. Then, for $\beta\in\R^\kappa$,
\[
 J\bigl((z\boxplus u_i)_{i\in\kappa};\beta\bigr)=J(u;\beta)+|\rho|\,m_z .
\]
\end{lemma}

\begin{proof}
First let $z$ and the $u_i$ be step-finite; let $z$ take the values $Z_k$ on $(a_{k-1},a_k]$ $(0\le k\le n+1$, $a_{-1}=-\infty$, $a_{n+1}=\infty)$ with $Z_0=W\supseteq Z_1\supseteq\dots\supseteq Z_{n+1}=0$, $Z_k\in\mathcal U_2$. By Proposition~\ref{rp:prop:points}(1) and the sum of step-finite points (as in the proof of Lemma~\ref{md:lem:trbound}),
\[
 (z\boxplus u_i)_c=\sum_{k=0}^nZ_k\cap(u_i)_{c-a_k}.
\]

With $Y_k(b)=\bigoplus_{i\in\kappa}(u_i)_{b-\beta_i-a_k}\in\mathrm{St}_1(\kappa)$, $vY_k(b)=S^\beta_u(b-a_k)$, and by Lemma~\ref{pm:lem:indep}
\[
 S^\beta_{z\boxplus u}(b)=\sum_{k=0}^n\sum_iv_{\cdot i}\bigl(Z_k\cap(u_i)_{b-\beta_i-a_k}\bigr)=\sum_{k=0}^nv\bigl(Z_k^\kappa\cap Y_k(b)\bigr)=\sum_{k=0}^nZ_k^\rho\cap S^\beta_u(b-a_k).
\]
This is $R(b)$ of Lemma~\ref{pm:lem:twofilt} for $P=S^\beta_u$, $Q(c)=(z_c)^\rho$ (values $Q_k=Z_k^\rho$) and $\sigma=\tau=1$. Since $\lambda(Z^\rho)=|\rho|\lambda(Z)$ (Lemma~\ref{c0:lem:lambda}(5)), $J_Q=|\rho|m_z$, and Lemma~\ref{pm:lem:twofilt} gives the claim. In general, the steps of $z^{[k]}$ lie in $\mathcal U_2$ and those of $u_i^{[k]}$ in $\mathcal U_1$, and \eqref{pm:eq:approx} gives the claim in the limit.
\end{proof}

\begin{proposition}\label{pm:prop:pm5}
Let $\mathcal M$ be a filtered space over $\Q$ and $F$ a map from $\mathcal C_1$ to the points of $\mathcal M$ satisfying (PM1)--(PM4) of Definition~\ref{md:def:premodel}. Then $J_F$ is a rank functional on chains, and $\beta'\mapsto J_F(\mathfrak s[\beta'])$ is convex for every admissible configuration $\mathfrak s$ of chains; that is, (PM5) holds.
\end{proposition}

\begin{proof}
For $\mathfrak s=(v,x,\beta)$ write $S_{\mathfrak s}(b)=S^F_{\mathfrak s}(b)=S^\beta_u(b)$ with $u_i=F(x_i)$, so $J_F(\mathfrak s)=J(u;\beta)$.

\emph{Laws.} A chain $x$ depending on $I$ is comparable with itself on $I$; (PM2) for $(x,x)$ with $p=q=\|x\|_I$, $r=0$ and $a=b$, and ($\Phi$4), give $\lambda(F(x)_b)=\Pr(b\le\|x\|_IZ_1)$. Hence $m_{F(x)}=0$.

\emph{(F1).} The matrix of $\mathfrak s\oplus\mathfrak s'$ is block diagonal, so $S_{\mathfrak s\oplus\mathfrak s'}(b)=S_{\mathfrak s}(b)\oplus S_{\mathfrak s'}(b)$, and Lemma~\ref{c0:lem:lambda}(5) and $|\rho\sqcup\rho'|=|\rho|+|\rho'|$ give $J_F(\mathfrak s\oplus\mathfrak s')=J_F(\mathfrak s)+J_F(\mathfrak s')$.

Let $\pi:W^{\rho\sqcup\rho'}\to W^{\rho'}$ be the projection and $X=S_{\mathfrak s\oplus_u\mathfrak s'}(b)$. Then $\pi X=S_{\mathfrak s'}(b)$ and $X\cap\pi^{-1}0\supseteq S_{\mathfrak s}(b)\oplus0$, so by rank--nullity
\[
 \lambda(X)=\lambda(\pi X)+\lambda(X\cap\pi^{-1}0)\ge\lambda(S_{\mathfrak s'}(b))+\lambda(S_{\mathfrak s}(b))=\lambda(S_{\mathfrak s\oplus\mathfrak s'}(b));
\]
integration gives $J_F(\mathfrak s\oplus\mathfrak s')\le J_F(\mathfrak s\oplus_u\mathfrak s')$.

\emph{(F2).} $S_{\operatorname{diag}(x,\beta)}(b)=\bigoplus_jF(x_j)_{b-\beta_j}$, so by Lemma~\ref{c0:lem:lambda}(5)
\[
 J_F(\operatorname{diag}(x,\beta))=\sum_j\int_\R\bigl(\lambda(F(x_j)_{b-\beta_j})-\mathbf 1_{b<0}\bigr)\,db=\sum_j\bigl(\beta_j+m_{F(x_j)}\bigr)=\sum_j\beta_j .
\]
$S_{\mathfrak s[\beta+c\mathbf 1]}(b)=S_{\mathfrak s}(b-c)$, and
\[
 \int_\R(\lambda(S_{\mathfrak s}(b-c))-|\rho|\mathbf 1_{b<0})\,db=J_F(\mathfrak s)+|\rho|c.
\]

\emph{(F3).} Let $v'=pvq$ as in (F3). For $k'\in\kappa'$ let $A'=F(x'_{k'})_{b-\beta'_{k'}}$. If $q_{kk'}\ne0$, then $x'_{k'}=x_k$ and $b-\beta'_{k'}\ge b-\beta_k$, so $q_{kk'}A'\subseteq A'\subseteq F(x_k)_{b-\beta_k}$. Hence
\[
 v'_{\cdot k'}A'\subseteq p\sum_{k:\,q_{kk'}\ne0}v_{\cdot k}(q_{kk'}A')\subseteq pS_{\mathfrak s}(b),\qquad S_{\mathfrak s'}(b)\subseteq pS_{\mathfrak s}(b).
\]
As $p$ is invertible over $\Z$, $|\rho'|=|\rho|$ and $\lambda(pA)=\lambda(A)$ (Lemma~\ref{c0:lem:lambda}(4) for $p$ and $p^{-1}$); so
\[
 \lambda(S_{\mathfrak s'}(b))\le\lambda(S_{\mathfrak s}(b)),\qquad J_F(\mathfrak s')\le J_F(\mathfrak s).
\]

\emph{(F4).} For $h\in\mathcal G_1$, (PM1) with $v'=v$, $x'=x$ and $b_i=b-\beta_i$ gives $\lambda(S_{h\mathfrak s}(b))=\lambda(S_{\mathfrak s}(b))$ for all $b$, so $J_F(h\mathfrak s)=J_F(\mathfrak s)$. Let $\mathfrak s$ depend on $I$ and the chain $y$ on $I'$, $I\cap I'=\varnothing$. By (PM3), $F(x_i+y)=F(y)\boxplus F(x_i)$.

Let $\mathcal U_1$, resp.\ $\mathcal U_2$, be the set of steps $F(x)_b$ of chains $x$ depending on $I$, resp.\ $I'$; both contain $0$ and $W$ (the chain $0$ depends on every finite set, $\langle0,0\rangle_I=0$, and by the laws above and Lemma~\ref{c0:lem:lambda}(3) the steps of $F(0)$ are $W$ and $0$), and (PM4) is the product law of Lemma~\ref{pm:lem:indep}. Lemma~\ref{pm:lem:context} with $z=F(y)$ and $u_i=F(x_i)$ gives
\[
 J_F(\mathfrak s+y)=J_F(\mathfrak s)+|\rho|m_{F(y)}=J_F(\mathfrak s).
\]

\emph{Convexity.} Lemma~\ref{pm:lem:conv} with $u_i=F(x_i)$.
\end{proof}

\subsection{Assembly}\label{pm:sss:asm}
We assemble a pre-model from Propositions~\ref{pm:inp:min}, \ref{pm:inp:real}, \ref{pm:inp:loc} and~\ref{pm:prop:pm5}. This proves Proposition~\ref{c0:inp:model}.

\begin{theorem}\label{pm:thm:premodel}
There is a pre-model (Definition~\ref{md:def:premodel}).
\end{theorem}

\begin{proof}
Let $\mathcal K$, $F$ be as in Proposition~\ref{pm:inp:min}. Since $F\in\mathcal K$, $F$ is a homogeneous flat; let $\mathcal M$, $\widetilde F$ be as in Proposition~\ref{pm:inp:real} for $F$, and $\Delta=(\Delta_\ell)_\ell$ as in Proposition~\ref{pm:inp:loc} for $(\mathcal K,F)$ and $(\mathcal M,\widetilde F)$.

Then $\mathcal M$ is a filtered space over $\Q$ and $\widetilde F$ maps $\mathcal C_1$ to its points; (PM1)--(PM4) hold by Proposition~\ref{pm:inp:real}, (PM5) by Proposition~\ref{pm:prop:pm5} and (PM6) by Proposition~\ref{pm:inp:loc}.

Hence $(\mathcal M,\widetilde F,\Delta)$ is a pre-model on $\Omega_1$, that is, a pre-model.
\end{proof}

\subsection{Additive local functionals}\label{pm:sss:add}
We prove two steps of the construction of the functions $\Delta_\ell$ of Proposition~\ref{pm:inp:loc}: at a fixed level $(I,E)$ and for a fixed finite set $P$ of primes, subadditive functions with the star inequality can be replaced by additive ones (Proposition~\ref{pm:prop:Ladd}); and functions given at every level $(I,E,P)$ give, by an ultralimit, functions with (PM6) (Proposition~\ref{pm:prop:Lfin}).

The first rests on a separation theorem for abelian groups (Lemmas~\ref{pm:lem:minorant}, \ref{pm:lem:hb}) and its form for monoids with several subadditive functions (Lemmas~\ref{pm:lem:groth}--\ref{pm:lem:multi2}). In \cite{abcQ} this is \S28.3.

\emph{Separation in abelian groups.} A function $p$ on an abelian group or a commutative monoid is \emph{subadditive} if $p(a+b)\le p(a)+p(b)$.

\begin{lemma}\label{pm:lem:minorant}
Let $A$ be an abelian group and $p:A\to\R$ subadditive. Then there is a homomorphism $f:A\to\R$ with $f\le p$.
\end{lemma}

\begin{proof}
\emph{Homogenization.} For subadditive $t:A\to\R$, $t(0)\le2t(0)$ gives $t(0)\ge0$, and
\[
 0\le t(na)+t(-na)\le t(na)+nt(-a),
\]
so $t(na)/n\ge-t(-a)$. Put
\[
 \bar t(a)=\inf_{n\ge1}t(na)/n\in[-t(-a),t(a)].
\]
Since $t(nma)/(nm)\le t(na)/n$, the infimum over the multiples of any $k\ge1$ equals $\bar t(a)$; hence $\bar t(ka)=k\bar t(a)$, and $\bar t(a+b)\le t(nm(a+b))/(nm)\le t(na)/n+t(mb)/m$ gives the subadditivity of $\bar t$.

\emph{A minimal element.} Let $\mathcal S$ be the set of subadditive $s:A\to\R$ with $s\le\bar p$ and $s(ka)=ks(a)$ $(k\ge1)$, ordered pointwise; $\bar p\in\mathcal S$. For $s\in\mathcal S$,
\[
 s(0)=0,\qquad s(a)\ge-s(-a)\ge-\bar p(-a).
\]
A chain $\mathcal T\subseteq\mathcal S$ has the lower bound $s_*=\inf_{s\in\mathcal T}s$ in $\mathcal S$: it is finite, homogeneous, and for $s_1,s_2\in\mathcal T$ the smaller one $s$ gives
\[
 s_*(a+b)\le s(a)+s(b)\le s_1(a)+s_2(b).
\]
By Zorn's lemma $\mathcal S$ has a minimal element $s$.

\emph{$s$ is additive.} Fix $a\in A$ and put $t(x)=\inf_{n\ge0}(s(x+na)-ns(a))$. As $s(na)=ns(a)\le s(x+na)+s(-x)$, $t(x)\ge-s(-x)$; $t\le s$ ($n=0$); and $t$ is subadditive, since $s(x+na)-ns(a)+s(y+ma)-ms(a)\ge s(x+y+(n+m)a)-(n+m)s(a)$.

Then $\bar t\in\mathcal S$ and $\bar t\le t\le s$, so $\bar t=s$ by minimality and $t=s$. With $n=1$, $s(-a)=t(-a)\le s(0)-s(a)=-s(a)$, while $0=s(0)\le s(a)+s(-a)$; so $s(-a)=-s(a)$ for all $a$. Then
\[
 s(a)=s((a+b)-b)\le s(a+b)-s(b),
\]
and $s$ is additive. Put $f=s$.
\end{proof}

\begin{lemma}\label{pm:lem:hb}
Let $A$ be an abelian group, $p:A\to\R$ subadditive with $p(0)\le0$, and $(e_i,c_i)_{i\in\iota}$ a family in $A\times\R$ such that $\sum_in_ic_i\le p(\sum_in_ie_i)$ for every finitely supported $n:\iota\to\N$. Then there is a homomorphism $f:A\to\R$ with $f\le p$ and $c_i\le f(e_i)$ $(i\in\iota)$.
\end{lemma}

\begin{proof}
Put $p'(a)=\inf_n\bigl(p(a+\sum_in_ie_i)-\sum_in_ic_i\bigr)$ over finitely supported $n\ge0$. By subadditivity and the hypothesis,
\[
 p(a+\sum n_ie_i)-\sum n_ic_i\ge p(\sum n_ie_i)-p(-a)-\sum n_ic_i\ge-p(-a),
\]
so $p'$ is real; $p'\le p$ ($n=0$); $p'$ is subadditive (add the $n$); and $p'(-e_i)\le p(0)-c_i\le-c_i$. Lemma~\ref{pm:lem:minorant} gives a homomorphism $f\le p'\le p$, and
\[
 f(e_i)=-f(-e_i)\ge-p'(-e_i)\ge c_i.
\]
\end{proof}

\emph{Comparisons in a monoid.} Let $M$ be a commutative monoid, $G(M)$ its Grothendieck group and $a\mapsto[a]$ the canonical map; $[a]=[b]$ if and only if $z+a=z+b$ for some $z\in M$. For $q:M\to\R$, $a,b\in M$ and $c\in\R$ we write $a\preceq_qb+c$ if $q(a+u)\le q(b+u)+c$ for all $u\in M$. Then $a\preceq_qa+0$, and $a\preceq_qb+c$, $a'\preceq_qb'+c'$ imply $a+a'\preceq_qb+b'+(c+c')$, since $q(a+a'+u)\le q(b+a'+u)+c\le q(b+b'+u)+c+c'$.

\begin{lemma}\label{pm:lem:groth}
Let $q:M\to\R$ be subadditive with $2q(a)\le q(a+a)$ $(a\in M)$, and suppose that for every $b\in M$ there is $r_b\in\R$ with $q(u)+r_b\le q(b+u)$ $(u\in M)$. Then there is a subadditive $p:G(M)\to\R$ with $p([a]-[b])\le c$ whenever $a\preceq_qb+c$, and $q(a)\le p([a])$ $(a\in M)$.
\end{lemma}

\begin{proof}
\emph{A cancellation bound.} If $a+w\preceq_qw+c$, then $q(a)\le c$. Indeed, by induction on $n\in\N$, $q(w+na)\le q(w)+nc$: for $n=0$ this is an equality, and the comparison with $u=na$ gives
\[
 q\bigl(w+(n+1)a\bigr)=q\bigl((a+w)+na\bigr)\le q(w+na)+c\le q(w)+(n+1)c .
\]
By induction on $k$, $2^kq(a)\le q(2^ka)$: for $k=0$ this is an equality, and
\[
 2^{k+1}q(a)\le2q(2^ka)\le q(2^ka+2^ka)=q(2^{k+1}a).
\]
So $2^kq(a)+r_w\le q(w+2^ka)\le q(w)+2^kc$ for all $k$, and $q(a)\le c$.

For $\xi\in G(M)$ let $S(\xi)$ be the set of $c\in\R$ for which there are $a,b\in M$ with $\xi+[b]=[a]$ and $a\preceq_qb+c$. Every $\xi$ is $[a]-[b]$, and
\[
 q(a+u)\le q(a)+q(u)\le q(b+u)+q(a)-r_b,
\]
so $S(\xi)\ne\varnothing$. By the composition of comparisons, $S(\xi)+S(\eta)\subseteq S(\xi+\eta)$. If $c\in S(0)$, then $[a]=[b]$, $z+a=z+b$, and $q(a+z)\le q(b+z)+c$ gives $c\ge0$.

Hence $S(\xi)\ge-c'$ for $c'\in S(-\xi)$, and $p(\xi)=\inf S(\xi)$ is real and subadditive, with $p([a]-[b])\le c$ if $a\preceq_qb+c$. Let $c\in S([a])$, with $[a]+[b]=[a']$ and $a'\preceq_qb+c$. Then $z+a+b=z+a'$ for some $z$, and with $w=z+b$, $a+w=z+a'\preceq_qz+b+c=w+c$; the cancellation bound gives $q(a)\le c$. So $q(a)\le p([a])$.
\end{proof}

\begin{lemma}\label{pm:lem:multi}
Let $L$ be a finite set, $w_\ell>0$ $(\ell\in L)$, $q_\ell:M\to\R$ functions as in Lemma~\ref{pm:lem:groth}, and $B\subseteq M\times\R$ a submonoid with $r\le\sum_\ell w_\ell q_\ell(a)$ for $(a,r)\in B$. Then there are additive $\Delta_\ell:M\to\R$ with $\Delta_\ell(a)\le\Delta_\ell(b)+c$ whenever $a\preceq_{q_\ell}b+c$, and $r\le\sum_\ell w_\ell\Delta_\ell(a)$ for $(a,r)\in B$.
\end{lemma}

\begin{proof}
Let $p_\ell$ be as in Lemma~\ref{pm:lem:groth}; $p_\ell(0)\le0$ by $a\preceq_{q_\ell}a+0$, and $p_\ell(0)\ge0$ by subadditivity. On $A=G(M)^L$ the function $\bar p(\xi)=\sum_\ell w_\ell p_\ell(\xi_\ell)$ is subadditive with $\bar p(0)=0$. Take the family $e_{(a,r)}=([a])_{\ell\in L}$, $c_{(a,r)}=r$ indexed by $(a,r)\in B$.

For finitely many $(a_k,r_k)\in B$ (with multiplicities) the sum $(a,r)=\sum_k(a_k,r_k)$ lies in $B$, so
\[
 \sum_kr_k=r\le\sum_\ell w_\ell q_\ell(a)\le\sum_\ell w_\ell p_\ell([a])=\bar p(\sum_ke_{(a_k,r_k)}).
\]
Lemma~\ref{pm:lem:hb} gives a homomorphism $f\le\bar p$ with $r\le f(([a])_\ell)$ on $B$. Let $\iota_\ell:G(M)\to A$ be the inclusion of the $\ell$-th factor and $\Delta_\ell(a)=f(\iota_\ell[a])/w_\ell$.

Then $\Delta_\ell$ is additive, $f(\iota_\ell\xi)\le w_\ell p_\ell(\xi)$, so $a\preceq_{q_\ell}b+c$ gives
\[
 w_\ell(\Delta_\ell(a)-\Delta_\ell(b))\le w_\ell p_\ell([a]-[b])\le w_\ell c,
\]
and $\sum_\ell w_\ell\Delta_\ell(a)=f(([a])_\ell)\ge r$ on $B$.
\end{proof}

\begin{lemma}\label{pm:lem:multi2}
Let $L$, $w_\ell>0$, $W=\sum_\ell w_\ell$ and the submonoid $B\subseteq M\times\R$ be as in Lemma~\ref{pm:lem:multi}, and let $q_\ell:M\to\R$ be subadditive with $q_\ell(a+a)=2q_\ell(a)$, $r\le\sum_\ell w_\ell q_\ell(a)$ for $(a,r)\in B$, and such that for every $a\in M$ there are $d\in M$, $r\in\R$ with $(d,Wr)\in B$, $q_\ell(d)\le r$ and $d\preceq_{q_\ell}a+0$ $(\ell\in L)$. Then the conclusion of Lemma~\ref{pm:lem:multi} holds.
\end{lemma}

\begin{proof}
$q_\ell(0)=0$ by doubling. Let $X$ be the set of $(d,r)\in M\times\R$ with $(d,Wr)\in B$ and $q_\ell(d)\le r$ for all $\ell$; it is a submonoid. For $(d,r)\in X$, $Wr\le\sum_\ell w_\ell q_\ell(d)\le\sum_\ell w_\ell r=Wr$, so
\begin{equation}\label{pm:eq:Xeq}
 q_\ell(d)=r\qquad((d,r)\in X,\ \ell\in L).
\end{equation}
Put $\tilde q_\ell(a)=\inf_{(d,r)\in X}(q_\ell(a+d)-r)$. For $a\in M$ choose $(d_a,r_a)\in X$ with $d_a\preceq_{q_\ell}a+0$; for $(d,r)\in X$, $(d_a+d,r_a+r)\in X$ and by \eqref{pm:eq:Xeq} $q_\ell(a+d)-r\ge q_\ell(d_a+d)-r=r_a$; so $\tilde q_\ell$ is real, and $\tilde q_\ell\le q_\ell$.
\begin{enumerate}
\item[(a)] $a\preceq_{q_\ell}b+c$ implies $a\preceq_{\tilde q_\ell}b+c$ (apply the comparison to $u+d$).
\item[(b)] $\tilde q_\ell$ is subadditive: $\tilde q_\ell(a+b)\le q_\ell(a+b+d+d')-r-r'\le(q_\ell(a+d)-r)+(q_\ell(b+d')-r')$.
\item[(c)] $2\tilde q_\ell(a)\le\tilde q_\ell(a+a)$: for $(d,r)\in X$,
\[
 2q_\ell(a+d)=q_\ell(2a+2d)\le q_\ell(2a+d)+q_\ell(d)=q_\ell(2a+d)+r,
\]
so $q_\ell(2a+d)-r\ge2(q_\ell(a+d)-r)\ge2\tilde q_\ell(a)$.
\item[(d)] For $(d,r)\in X$ and $u\in M$, $\tilde q_\ell(d+u)\ge\tilde q_\ell(u)+r$ (as $X$ is a submonoid); with (a) for $d_b\preceq_{q_\ell}b+0$,
\[
 \tilde q_\ell(u)+r_b\le\tilde q_\ell(d_b+u)\le\tilde q_\ell(b+u).
\]
\item[(e)] $r\le\sum_\ell w_\ell\tilde q_\ell(a)$ for $(a,r)\in B$. Let $\eta>0$ and $(d_\ell,r_\ell)\in X$ with $q_\ell(a+d_\ell)-r_\ell\le\tilde q_\ell(a)+\eta$; put $(D,R)=\sum_\ell(d_\ell,r_\ell)\in X$. Then $(a+D,r+WR)\in B$, and by subadditivity and \eqref{pm:eq:Xeq} for $\sum_{m\ne\ell}(d_m,r_m)\in X$,
\[
 q_\ell(a+D)\le q_\ell(a+d_\ell)+\sum_{m\ne\ell}r_m\le\tilde q_\ell(a)+\eta+R.
\]
Hence
\[
 r+WR\le\sum_\ell w_\ell q_\ell(a+D)\le\sum_\ell w_\ell\tilde q_\ell(a)+W\eta+WR.
\]
\end{enumerate}
By (b)--(e), Lemma~\ref{pm:lem:multi} applies to $(\tilde q_\ell)$; by (a), its conclusion for $\tilde q_\ell$ implies that for $q_\ell$.
\end{proof}

\emph{Functions at a level.} Let $I\subset\N$ and $E\subset(0,\infty)$ be finite, and let $\mathfrak A_{I,E}$ be the set of admissible configurations $\mathfrak s=(v,x,\beta)$ with $x\in\mathcal C_{I,E}^\kappa$ (\S\ref{pm:sss:notation}). Let $f$ and $J$ be real functions on configurations of chains and $\ell$ a prime. We consider the following properties, each required whenever all configurations involved lie in $\mathfrak A_{I,E}$:
\begin{enumerate}
\item[(L1)] $f(\mathfrak s')\le f(\mathfrak s)$ if $v'=pvq$ with $p\in\Z^{\rho'\times\rho}$ invertible over $\Z$, $q\in\Z^{\kappa\times\kappa'}$, and $q_{kk'}\ne0\Rightarrow x'_{k'}=x_k,\ \beta'_{k'}\le\beta_k$;
\item[(L2)] $f(\mathfrak s\oplus\mathfrak s')\le f(\mathfrak s\oplus_u\mathfrak s')$;
\item[(L3)] $f(\mathfrak s^i_{\ell,1})=f(\mathfrak s)$;
\item[(L4)] $f(h\mathfrak s\oplus\mathfrak s')=f(\mathfrak s\oplus\mathfrak s')$ for $h\in\mathcal G_1$ acting through $I$ (Definition~\ref{md:def:G} on $\Omega_1$);
\item[(L5)] $f((\mathfrak s+y)\oplus\mathfrak s')=f(\mathfrak s\oplus\mathfrak s')$ if $\mathfrak s$ depends on $I_1$, $y\in\mathcal C_{I,E}$ depends on $I_2$, $I_1\cap I_2=\varnothing$ and $I_1,I_2\subseteq I$;
\item[(L6)] $f(\mathfrak s[\beta+c\mathbf 1]\oplus\mathfrak s')=f(\mathfrak s\oplus\mathfrak s')+|\rho|c$ $(c\in\R)$;
\item[(L7)] $f(\mathfrak s)\le J(\mathfrak s)$;
\item[(A)] $f(\mathfrak s\oplus\mathfrak s')=f(\mathfrak s)+f(\mathfrak s')$; \quad (Sb) $f(\mathfrak s\oplus\mathfrak s')\le f(\mathfrak s)+f(\mathfrak s')$; \quad (Db) $f(\mathfrak s\oplus\mathfrak s)=2f(\mathfrak s)$;
\item[(D)] $f(\operatorname{diag}(x,\beta))=\sum_j\beta_j$.
\end{enumerate}
For a finite set $P$ of primes and functions $f_\ell$ $(\ell\in P)$, (St$_P$) is the star inequality at level $(I,E)$: for $\mathfrak s\in\mathfrak A_{I,E}$ and $\varepsilon>0$ there are a subgradient $c$ of $J$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with $\sum_{\ell\in P}\log\ell\,(J(\mathfrak s)-f_\ell(\mathfrak s))\le E_v(w)+\varepsilon$.

Two configurations are \emph{equivalent} if they differ by bijections of the target and source index sets (transporting $x$ and $\beta$ with the columns). By (L1) for permutation matrices in both directions, a function with (L1) is constant on equivalence classes in $\mathfrak A_{I,E}$. Let $M_{I,E}$ be the set of classes $[\mathfrak s]$ of $\mathfrak s\in\mathfrak A_{I,E}$ (every class contains a configuration with $\rho=\{1,\dots,m\}$, $\kappa=\{1,\dots,n\}$); with $[\mathfrak s]+[\mathfrak s']=[\mathfrak s\oplus\mathfrak s']$ it is a commutative monoid whose zero is the class of the empty configuration.

A function $f$ with (L1) defines $\bar f([\mathfrak s])=f(\mathfrak s)$ on $M_{I,E}$, and if $f(\mathfrak s_1\oplus\mathfrak t)\le f(\mathfrak s_2\oplus\mathfrak t)+c$ for all $\mathfrak t\in\mathfrak A_{I,E}$, then $[\mathfrak s_1]\preceq_{\bar f}[\mathfrak s_2]+c$.

For $W\ge0$, $r\in\R$ is a \emph{lower value} of $\mathfrak s\in\mathfrak A_{I,E}$ if $r+E_v(w)\le WJ(\mathfrak s)$ for every subgradient $c$ of $J$ at $\mathfrak s$ and every $w\in\mathcal W(v;c)$.

\begin{lemma}\label{pm:lem:lower}
Let $J$ satisfy (A) and (D) at level $(I,E)$, and $W\ge0$.
\begin{enumerate}
\item $W\sum_j\beta_j$ is a lower value of $\operatorname{diag}(x,\beta)\in\mathfrak A_{I,E}$.
\item If $r$, $r'$ are lower values of $\mathfrak s$, $\mathfrak s'$, then $r+r'$ is a lower value of $\mathfrak s\oplus\mathfrak s'$. Hence $B_W=\{([\mathfrak s],r):\mathfrak s\in\mathfrak A_{I,E},\ r$ a lower value of $\mathfrak s\}$ is a submonoid of $M_{I,E}\times\R$.
\item Let $W=\sum_{\ell\in P}\log\ell$. Functions $f_\ell$ satisfy (St$_P$) if and only if $r\le\sum_{\ell\in P}\log\ell\,f_\ell(\mathfrak s)$ for every $\mathfrak s\in\mathfrak A_{I,E}$ and every lower value $r$ of $\mathfrak s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $w\in\mathcal W(1_\rho;c)$, then $w$ vanishes off the diagonal and has horizontal sums $1$, so $w=1_\rho$ and $E_{1_\rho}(w)=0$; and $J(\operatorname{diag}(x,\beta))=\sum_j\beta_j$ by (D).

(2) Let $c=(c_1,c_2)$ be a subgradient of $J$ at $\mathfrak s\oplus\mathfrak s'$. By (A), $J(\mathfrak s[\beta'']\oplus\mathfrak s')=J(\mathfrak s[\beta''])+J(\mathfrak s')$ and $J(\mathfrak s\oplus\mathfrak s')=J(\mathfrak s)+J(\mathfrak s')$, so $c_1$ is a subgradient of $J$ at $\mathfrak s$, and likewise $c_2$ at $\mathfrak s'$.

A $w\in\mathcal W(v\oplus v';c)$ vanishes on the zero blocks, so its diagonal blocks lie in $\mathcal W(v;c_1)$, $\mathcal W(v';c_2)$ and $E_{v\oplus v'}(w)=E_v(w_{11})+E_{v'}(w_{22})$; adding the two inequalities gives the claim. With (1) for $\rho=\varnothing$, $(0,0)\in B_W$.

(3) If (St$_P$) holds and $r$ is a lower value, then for $\varepsilon>0$ and $(c,w)$ as in (St$_P$),
\[
 r\le WJ(\mathfrak s)-E_v(w)\le\sum_\ell\log\ell\,f_\ell(\mathfrak s)+\varepsilon.
\]
Conversely, if (St$_P$) fails for $\mathfrak s$ and $\varepsilon$, then $r=\sum_\ell\log\ell\,f_\ell(\mathfrak s)+\varepsilon$ is a lower value, and $r\le\sum_\ell\log\ell\,f_\ell(\mathfrak s)$ is false.
\end{proof}

\begin{proposition}\label{pm:prop:Ladd}
Let $I\subset\N$, $E\subset(0,\infty)$ be finite, $J$ a real function on configurations of chains with (A) and (D) at level $(I,E)$, $P$ a finite set of primes, and $q_\ell$ $(\ell\in P)$ functions with (L1)--(L7) (for $\ell$ and $J$), (Sb) and (Db) at level $(I,E)$, such that $(q_\ell)_{\ell\in P}$ satisfies (St$_P$). Then there are functions $\Delta_\ell$ $(\ell\in P)$ with (L1)--(L7), (A) and (D) at level $(I,E)$ such that $(\Delta_\ell)_{\ell\in P}$ satisfies (St$_P$).
\end{proposition}

\begin{proof}
Let $M=M_{I,E}$, $L=P$, $w_\ell=\log\ell>0$, $W=\sum_\ell w_\ell$, $B=B_W$ (Lemma~\ref{pm:lem:lower}(2)) and $q_\ell$ also for $\bar q_\ell$ on $M$. We check the hypotheses of Lemma~\ref{pm:lem:multi2}. Subadditivity and doubling are (Sb), (Db). For $([\mathfrak s],r)\in B$, $r\le\sum_\ell w_\ell q_\ell(\mathfrak s)$ by (St$_P$) and Lemma~\ref{pm:lem:lower}(3).

For $a=[\mathfrak s]$ choose unit columns $v_{\cdot c(j)}=e_j$ and put $\mathfrak d=\operatorname{diag}((x_{c(j)})_j,(\beta_{c(j)})_j)$, $d=[\mathfrak d]$, $r=\sum_j\beta_{c(j)}$; $\mathfrak d\in\mathfrak A_{I,E}$, as its matrix $1_\rho$ has only unit columns (admissibility, \S\ref{md:sss:fdata}) and its chains are chains of $\mathfrak s$.

Then $(d,Wr)\in B$ by Lemma~\ref{pm:lem:lower}(1); $q_\ell(\mathfrak d)\le J(\mathfrak d)=r$ by (L7) and (D) for $J$; and $1_\rho=vq$ with $q_{c(j)j}=1$, $q_{kj}=0$ otherwise, so (L1) applied to $\mathfrak d\oplus\mathfrak t$ and $\mathfrak s\oplus\mathfrak t$ (with $q\oplus1$) gives $d\preceq_{q_\ell}a+0$. Lemma~\ref{pm:lem:multi2} gives additive $D_\ell:M\to\R$ with
\begin{equation}\label{pm:eq:Dcomp}
 a\preceq_{q_\ell}b+c\ \Rightarrow\ D_\ell(a)\le D_\ell(b)+c,\qquad r\le\sum_\ell w_\ell D_\ell(a)\quad((a,r)\in B).
\end{equation}
Put $\Delta_\ell(\mathfrak s)=D_\ell([\mathfrak s])$ for $\mathfrak s\in\mathfrak A_{I,E}$ and $\Delta_\ell(\mathfrak s)=0$ otherwise. (A) holds as $D_\ell$ is additive, and (St$_P$) by \eqref{pm:eq:Dcomp} and Lemma~\ref{pm:lem:lower}(3).

Comparisons of the form $q_\ell(\mathfrak s_1\oplus\mathfrak t)\le q_\ell(\mathfrak s_2\oplus\mathfrak t)+c$ $(\mathfrak t\in\mathfrak A_{I,E})$ give $\Delta_\ell(\mathfrak s_1)\le\Delta_\ell(\mathfrak s_2)+c$; equalities give equalities. We use:
\begin{enumerate}
\item[(i)] $q_\ell(\mathfrak s\oplus\mathfrak t)\le q_\ell(\mathfrak s)+q_\ell(\mathfrak t)$ by (Sb), so $\Delta_\ell(\mathfrak s)\le q_\ell(\mathfrak s)\le J(\mathfrak s)$: (L7).
\item[(ii)] (L1) for $q_\ell$ applied to $\mathfrak s\oplus\mathfrak t$, $\mathfrak s'\oplus\mathfrak t$ with $p\oplus1$, $q\oplus1$: (L1) for $\Delta_\ell$.
\item[(iii)] $(\mathfrak s\oplus\mathfrak s')\oplus\mathfrak t$ is equivalent to $\mathfrak s\oplus(\mathfrak s'\oplus\mathfrak t)$, and $(\mathfrak s\oplus_u\mathfrak s')\oplus\mathfrak t$ to $\mathfrak s\oplus_{(u\,0)}(\mathfrak s'\oplus\mathfrak t)$; (L2) for $q_\ell$ gives (L2) for $\Delta_\ell$.
\item[(iv)] $(\mathfrak s\oplus\mathfrak t)^i_{\ell,1}=\mathfrak s^i_{\ell,1}\oplus\mathfrak t$: (L3).
\item[(v)] By (A) for $\Delta_\ell$, (L4)--(L6) for $\Delta_\ell$ reduce to $\Delta_\ell(h\mathfrak s)=\Delta_\ell(\mathfrak s)$, $\Delta_\ell(\mathfrak s+y)=\Delta_\ell(\mathfrak s)$, $\Delta_\ell(\mathfrak s[\beta+c\mathbf 1])=\Delta_\ell(\mathfrak s)+|\rho|c$, which follow from (L4)--(L6) for $q_\ell$ with $\mathfrak s'=\mathfrak t$.
\end{enumerate}
(D): for $\mathfrak d=\operatorname{diag}(x,\beta)\in\mathfrak A_{I,E}$, $\Delta_\ell(\mathfrak d)\le q_\ell(\mathfrak d)\le J(\mathfrak d)=\sum_j\beta_j=:r$ by (i), and $Wr\le\sum_\ell w_\ell\Delta_\ell(\mathfrak d)$ by \eqref{pm:eq:Dcomp} and Lemma~\ref{pm:lem:lower}(1). As $w_\ell>0$, $\Delta_\ell(\mathfrak d)=r$ for every $\ell$.
\end{proof}

\begin{proposition}\label{pm:prop:Lfin}
Let $J$ be a real function on admissible configurations of chains of $\Omega_1$. Suppose that for all finite $I\subset\N$, $E\subset(0,\infty)$ and finite sets $P$ of primes there are functions $\Delta^{I,E,P}_\ell$ $(\ell\in P)$ with (L1)--(L7), (A) and (D) at level $(I,E)$, such that $(\Delta^{I,E,P}_\ell)_{\ell\in P}$ satisfies (St$_P$).

Then there are functions $\Delta_\ell$ $(\ell$ prime$)$ on admissible configurations of chains such that (PM6) of Definition~\ref{md:def:premodel} holds with $J$ in place of $J_F$: every $\Delta_\ell$ is a rank functional on chains, $\Delta_\ell(\mathfrak s^i_{\ell,1})=\Delta_\ell(\mathfrak s)$ if $\mathfrak s^i_{\ell,1}$ is admissible, $\Delta_\ell\le J$, and the star inequality of (Z4) holds.
\end{proposition}

\begin{proof}
Let $\mathfrak T$ be the set of triples $\tau=(I,E,P)$ as in the hypothesis, ordered by inclusion in each component; it is directed, so the sets $\{\tau\ge\tau_0\}$ have the finite intersection property, and there is an ultrafilter $\mathcal V$ on $\mathfrak T$ containing all of them. Write $\Delta^\tau_\ell=\Delta^{I,E,P}_\ell$, and $\Delta^\tau_\ell=0$ for $\ell\notin P$.

\emph{Every configuration is eventually at the level.} A chain $x$ depending on $I_0$ depends on every finite $I\supseteq I_0$ (Lemma~\ref{md:lem:points}(1) on $\Omega_1$); it has finitely many values and is left continuous, so for the finite set $E_0\subset(0,\infty)$ of $t>0$ with $x(t')\ne x(t)$ for $t'>t$ arbitrarily close, $x\in\mathcal C_{I,E}$ for $I\supseteq I_0$, $E\supseteq E_0$.

Hence, for an admissible configuration $\mathfrak s$ of chains and a prime $\ell$, the set of $\tau$ with $\mathfrak s\in\mathfrak A_{I,E}$ and $\ell\in P$ belongs to $\mathcal V$, and for these $\tau$, with unit columns $v_{\cdot c(j)}=e_j$ and $\operatorname{diag}((x_{c(j)})_j,(\beta_{c(j)})_j)\in\mathfrak A_{I,E}$ (as above), (L1) for the selection of the unit columns, (D) and (L7) give
\[
 \sum_j\beta_{c(j)}\le\Delta^\tau_\ell(\mathfrak s)\le J(\mathfrak s).
\]
Put $\Delta_\ell(\mathfrak s)=\lim_{\tau\to\mathcal V}\Delta^\tau_\ell(\mathfrak s)$. An identity or inequality between finitely many values $\Delta^\tau_\ell(\mathfrak s_k)$ which holds for $\mathcal V$-almost all $\tau$ holds for the $\Delta_\ell(\mathfrak s_k)$.

\emph{(PM6) without the star inequality.} Given finitely many admissible configurations of chains, for $\mathcal V$-almost all $\tau$ they lie in $\mathfrak A_{I,E}$ and $\ell\in P$. (F1) follows from (A) and (L2); (F2) from (D), and from (L6) with $\mathfrak s'$ empty together with the invariance under equivalence ((L1)); (F3) from (L1).

For (F4): $h\in\mathcal G_1$ acts through a finite set, hence through every larger finite set (Lemma~\ref{md:lem:G}(1), on $\Omega_1$), and $hx$ is a chain (Lemma~\ref{md:lem:points}(2), on $\Omega_1$; cf.\ the paragraph on coins and chains before Definition~\ref{md:def:premodel}); so (L4) with $\mathfrak s'$ empty applies for $\mathcal V$-almost all $\tau$.

If $\mathfrak s$ depends on $I_1$ and the chain $y$ on $I_2$, $I_1\cap I_2=\varnothing$, then (L5) with $\mathfrak s'$ empty applies for $\tau$ with $I\supseteq I_1\cup I_2$ and $y\in\mathcal C_{I,E}$. The rule for $\mathfrak s^i_{\ell,1}$ follows from (L3), and $\Delta_\ell\le J$ from (L7).

\emph{The star inequality.} Let $\mathfrak s=(v,x,\beta)$ be admissible, $P_0$ a finite set of primes and $\varepsilon>0$. For $\mathcal V$-almost all $\tau$, $\mathfrak s\in\mathfrak A_{I,E}$, $P_0\subseteq P$ and $\sum_{\ell\in P_0}\log\ell\,|\Delta^\tau_\ell(\mathfrak s)-\Delta_\ell(\mathfrak s)|<\varepsilon/2$; fix such a $\tau$.

By (St$_P$) at $\tau$ there are a subgradient $c$ of $J$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with
\[
 \sum_{\ell\in P}\log\ell\,(J(\mathfrak s)-\Delta^\tau_\ell(\mathfrak s))\le E_v(w)+\varepsilon/2.
\]
The terms with $\ell\in P\setminus P_0$ are nonnegative by (L7), so
\[
 \sum_{\ell\in P_0}\log\ell\,\bigl(J(\mathfrak s)-\Delta_\ell(\mathfrak s)\bigr)<\sum_{\ell\in P_0}\log\ell\,\bigl(J(\mathfrak s)-\Delta^\tau_\ell(\mathfrak s)\bigr)+\frac\varepsilon2\le E_v(w)+\varepsilon .\qedhere
\]
\end{proof}

By Propositions~\ref{pm:prop:Ladd} and~\ref{pm:prop:Lfin}, Proposition~\ref{pm:inp:loc} follows once, for $(\mathcal K,F)$ and $(\mathcal M,\widetilde F)$ as there and for all $(I,E,P)$, functions $q_\ell$ $(\ell\in P)$ with (L1)--(L7) for $J=J_{\widetilde F}$, (Sb), (Db) and (St$_P$) at level $(I,E)$ are constructed: $J_{\widetilde F}$ satisfies (A) and (D) at every level by Proposition~\ref{pm:prop:pm5} ((F1), (F2)).

\section{Tensor valuations and pseudometrics}\label{nf:heading223}
\sectionopening{In this section, we study tensor valuations under changes of the indexing sets and derive the associated pseudometrics. We begin in \S\ref{pt:sss:tensor} with calculus of tensor valuations.}

\subsection{Calculus of tensor valuations}\label{pt:sss:tensor}
We derive from the axioms (V1)--(V6) of \S\ref{pm:sss:notation} the elementary rules for a tensor valuation: monotonicity, the value of a diagonal, the effect of moving a leg, the value of a sum, and the stability of valuations under pull-back and limits. These rules are used in \S\S\ref{pt:sss:label}--\ref{pt:sss:flat} and in the later subsections on the construction of a pre-model. In \cite{abcQ} this material is spread over \S\S29.2--29.4.

Throughout, $F$ is a tensor valuation on a set $P$ and, for a tensor with positions $(T;y)$, $V$ denotes its set of legs and $X_v$ its alphabets. We write $S\simeq T$ if $S\preceq T$ and $T\preceq S$; for $S\subseteq V$ we write $y|_S$ for the restriction of $y$, so that $g_F(y|_S)=F(\mathrm{Eq}^S_{\{0,1\}};y|_S)/\log2$ with the diagonal on the legs $S$; for $S=\varnothing$ this is $0$.

For a finite set $A$ and $x\in\prod_vX_v$, $\mathbf 1_x$ is the indicator of the point $x$. We use the convention $\log0=0$. The \emph{trivial extension} of $T$ to a finite set $W\supseteq V$ is the tensor $\widetilde T(z)=T(z|_V)$ with the alphabet $\{*\}$ at the legs $W\setminus V$.

The following facts on domination are immediate from the definition, and are used without comment:
$\preceq$ and $\preceq_\Z$ are transitive ($(\otimes_vA_v)(\otimes_vB_v)T=(\otimes_vA_vB_v)T$); $S\preceq T$ and $S'\preceq T'$ imply $S\otimes S'\preceq T\otimes T'$ and $S^{\otimes n}\preceq T^{\otimes n}$ (if $S=(\otimes_vA_v)T$ and $S'=(\otimes_vA'_v)T'$, then $S\otimes S'=(\otimes_v(A_v\otimes A'_v))(T\otimes T')$ with the Kronecker products $A_v\otimes A'_v$, integral if $A_v,A'_v$ are; induction on $n$); renaming the letters of each alphabet by bijections and permuting the factors of a tensor product give $\simeq$-equivalent tensors (permutation matrices); adjoining to an alphabet $X_v$ a factor on which $T$ does not depend gives an equivalent tensor (use the all-ones vector and the evaluation at one letter); $cT\simeq T$ for $c\in\Q^\times$ if $V\ne\varnothing$ (scale the matrix at one leg); if $T(x)\ne0$ then $c\,\mathbf 1_x\preceq T$ for every $c\in\Q$ (matrices $A_v(*,z_v)=\mathbf 1[z_v=x_v]$, one of them multiplied by $c/T(x)$), where $\mathbf 1_x$ is regarded as a tensor with one-letter alphabets.

\begin{lemma}\label{pt:lem:basic}
Let $S,T$ be tensors on the legs $V$ and $y:V\to P$.
\begin{enumerate}
\item[(a)] $F(T;y)\ge0$. If $V=\varnothing$, or if $T$ is a nonzero constant, then $F(T;y)=0$.
\item[(b)] If $S\preceq T$ then $F(S;y)\le F(T;y)$; if $S\simeq T$ then $F(S;y)=F(T;y)$; $F(cT;y)=F(T;y)$ for $c\in\Q^\times$.
\item[(c)] $F(S\otimes T;y)\le F(S;y)+F(T;y)$ for all $S,T$, and $F(T^{\otimes n};y)=nF(T;y)$ for $n\ge1$.
\item[(d)] If $W\supseteq V$ is finite and $y':W\to P$ extends $y$, then $F(\widetilde T;y')=F(T;y)$. If $S$ has the legs $V$, $T$ has the legs $V'$, $V\cap V'=\varnothing$, both are nonzero and $(S\boxtimes T)(z)=S(z|_V)T(z|_{V'})$, then $F(S\boxtimes T;y)=F(S;y|_V)+F(T;y|_{V'})$ for $y:V\sqcup V'\to P$.
\item[(e)] Let $h:V\to V'$, let $S$ be a tensor on the legs $V'$ with alphabets $X'_{v'}$, $a_{v'}:X'_{v'}\to\Q$ and $r_v:X'_{h(v)}\to X_v$ with
\[
 S(z)=\prod_{v'\in V'}a_{v'}(z_{v'})\cdot T\bigl((r_v(z_{h(v)}))_{v\in V}\bigr)\qquad\Bigl(z\in\prod_{v'}X'_{v'}\Bigr).
\]
Then $F(S;y')\le F(T;y'\circ h)$ for every $y':V'\to P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $V=\varnothing$ then $y$ is constant and (V6) applies. Let $\mathbf 1$ be the tensor with value $1$ on one-letter alphabets. Then $\mathbf 1\otimes\mathbf 1\simeq\mathbf 1$, so (V2) and (V3) give $F(\mathbf 1;y)=2F(\mathbf 1;y)$, i.e.\ $F(\mathbf 1;y)=0$. If $T\ne0$ then $\mathbf 1\preceq T$, hence $F(T;y)\ge0$ by (V2); if $T=0$ then $F(T;y)=0$ by (V1). A nonzero constant $T$ satisfies $T\simeq\mathbf 1$.
(b) If $S=0$ use (a) and (V1); otherwise (V2). The second claim follows, since $S=0$ if and only if $T=0$ when $S\simeq T$. The third follows from $cT\simeq T$ ($V\ne\varnothing$) and (a) ($V=\varnothing$).
(c) If $S=0$ or $T=0$ then $S\otimes T=0$ and the claim follows from (a). Otherwise use (V3). For $T\ne0$ and $n\ge2$, $T^{\otimes(n-1)}\ne0$ (its value at $(x,\dots,x)$ is $T(x)^{n-1}\ne0$ if $T(x)\ne0$), so (V3) gives $F(T^{\otimes n};y)=F(T^{\otimes(n-1)};y)+F(T;y)$, and induction on $n$ from $n=1$ gives $F(T^{\otimes n};y)=nF(T;y)$; both sides vanish for $T=0$.
(e) If $T=0$ then $S=0$ and $F(S;y')=0\le F(T;y'\circ h)$ by (V1) and (a). Let $T\ne0$, so every $X_v$ is nonempty; fix $\xi_v\in X_v$. The alphabet of $h_*T$ at $v'$ is $\prod_{v\in V}X_v$. Put
\[
 B_{v'}(z_{v'},w)=a_{v'}(z_{v'})\prod_{v\in h^{-1}(v')}\mathbf 1[w(v)=r_v(z_{v'})]\prod_{v\notin h^{-1}(v')}\mathbf 1[w(v)=\xi_v].
\]
Then
\[
 ((\otimes_{v'}B_{v'})h_*T)(z)=\prod_{v'}a_{v'}(z_{v'})\,T((r_v(z_{h(v)}))_v)=S(z),
\]
so $S\preceq h_*T$, and (b) and (V4) give $F(S;y')\le F(h_*T;y')=F(T;y'\circ h)$.
(d) Let $\iota:V\to W$ be the inclusion. By (e) with $h=\iota$, $a=1$ and the identity maps $r_v$, $F(\widetilde T;y')\le F(T;y)$. Conversely $\iota_*T\preceq\widetilde T$: at $v\in V$ use $B_v(w,x_v)=\mathbf 1[w(v)=x_v]$ and at $u\in W\setminus V$ use $B_u(w,*)=1$; hence $F(T;y)=F(\iota_*T;y')\le F(\widetilde T;y')$ for $T\ne0$, and both values vanish for $T=0$.

For the second claim, $S\boxtimes T=\widetilde S\otimes\widetilde T$ with the trivial extensions to $V\sqcup V'$, so (V3) and the first claim apply.
\end{proof}

\begin{lemma}\label{pt:lem:diag}
Let $y:V\to P$, $S\subseteq V$ and let $A$ be a finite set. Then
\begin{equation}\label{pt:eq:diag}
 F(\mathrm{Eq}^S_A;y)=g_F(y|_S)\log|A| .
\end{equation}
Moreover $g_F(y)\ge0$; if $y:V\to P$, $y':V'\to P$ and $y(V)\subseteq y'(V')$, then $g_F(y)\le g_F(y')$, so $g_F(y)$ depends only on the set $y(V)$; and for $p,q,r\in P$ and $u,v\in V$
\[
 d_F(p,p)=0,\qquad d_F(p,q)=d_F(q,p),\qquad d_F(p,r)\le d_F(p,q)+d_F(q,r),\qquad d_F(y_u,y_v)\le g_F(y).
\]
\end{lemma}

\begin{proof}
\emph{Monotonicity of $g_F$.} If $V=\varnothing$ then $g_F(y)=0\le g_F(y')$ by Lemma~\ref{pt:lem:basic}(a). Let $V\ne\varnothing$. Choose $f:V\to V'$ with $y=y'\circ f$. The tensor $f_*\mathrm{Eq}^V_{\{0,1\}}$ has the value $\mathbf 1[w_{f(v)}(v)\text{ is independent of }v]$ at $w\in\prod_{v'}\{0,1\}^V$.

With $B_{v'}(w,b)=\prod_{v\in f^{-1}(v')}\mathbf 1[w(v)=b]$ $(b\in\{0,1\})$ we get $(\otimes_{v'}B_{v'})\mathrm{Eq}^{V'}_{\{0,1\}}=f_*\mathrm{Eq}^V_{\{0,1\}}$, hence by (V4) and Lemma~\ref{pt:lem:basic}(b) $F(\mathrm{Eq}^V_{\{0,1\}};y)=F(f_*\mathrm{Eq}^V_{\{0,1\}};y')\le F(\mathrm{Eq}^{V'}_{\{0,1\}};y')$. Also $g_F\ge0$ by Lemma~\ref{pt:lem:basic}(a).

\emph{The diagonal.} First let $S=V$. If $A=\varnothing$ both sides of \eqref{pt:eq:diag} vanish. The tensor $(\mathrm{Eq}^V_A)^{\otimes n}$ is $\mathrm{Eq}^V_{A^n}$, and $\mathrm{Eq}^V_B\preceq\mathrm{Eq}^V_{B'}$ if $|B|\le|B'|$ (restriction along an injection $B\to B'$). Given $n\ge1$, let $k\ge0$ with $2^k\le|A|^n<2^{k+1}$. Since $\mathrm{Eq}^V_{\{0,1\}^k}=(\mathrm{Eq}^V_{\{0,1\}})^{\otimes k}$, Lemma~\ref{pt:lem:basic}(b),(c) give
\[
 k\,g_F(y)\log2\le nF(\mathrm{Eq}^V_A;y)\le(k+1)\,g_F(y)\log2,\qquad k\log2\le n\log|A|<(k+1)\log2 .
\]
Hence $|F(\mathrm{Eq}^V_A;y)-g_F(y)\log|A||\le g_F(y)\log2/n$ for all $n$, which gives \eqref{pt:eq:diag}. For general $S$, the free letters of $\mathrm{Eq}^S_A$ at the legs $V\setminus S$ can be removed, so $\mathrm{Eq}^S_A$ is equivalent to the trivial extension of the diagonal on the legs $S$, and Lemma~\ref{pt:lem:basic}(d) reduces \eqref{pt:eq:diag} to the case $S=V$ (for $S=\varnothing$ the tensor is constant and both sides vanish).

\emph{The distance.} $d_F(p,p)=0$ by (V6); symmetry and $d_F(y_u,y_v)\le g_F(y)$ follow from the monotonicity of $g_F$. The triangle inequality is the case $T=\mathrm{Eq}^{\{1,2\}}_{\{0,1\}}$, $y=(p,q)$, $y'=(p,r)$, $A_1=A_2=\{0,1\}$ of Lemma~\ref{pt:lem:move} below, whose proof uses only (V1), (V6), Lemma~\ref{pt:lem:basic}(a)--(d) and \eqref{pt:eq:diag} (and $d_F(p,p)=0$ from (V6) for the leg at $p$), not the symmetry or the triangle inequality of $d_F$.
\end{proof}

\begin{lemma}\label{pt:lem:move}
Let $T$ be a tensor on the legs $V$, and $A_v\subseteq X_v$ with $T(z)\ne0\Rightarrow z_v\in A_v$ $(v\in V)$. For $y,y':V\to P$
\[
 F(T;y')\le F(T;y)+\sum_{v\in V}\log|A_v|\,d_F(y_v,y'_v).
\]
In particular, if $N\ge\sum_v\log|A_v|$ and $r\ge0$: $d_F(y_v,y'_v)\le r$ $(v\in V)$ implies $F(T;y')\le F(T;y)+rN$, and $d_F(p,y_v)\le r$ $(v\in V)$ for some $p\in P$ implies $F(T;y)\le rN$. Also $g_F(y)\le\sum_vd_F(p,y_v)$ for every $p\in P$.
\end{lemma}

\begin{proof}
It suffices to move one leg $v$ to a position $q$, i.e.\ to show $F(T;y[v\mapsto q])\le F(T;y)+\log|A_v|\,d_F(y_v,q)$. Indeed, for $V=\{v_1,\dots,v_n\}$ let $y^{(k)}=y[v_1\mapsto y'_{v_1},\dots,v_k\mapsto y'_{v_k}]$; then $y^{(0)}=y$, $y^{(n)}=y'$, $y^{(k)}=y^{(k-1)}[v_k\mapsto y'_{v_k}]$ and $y^{(k-1)}_{v_k}=y_{v_k}$, so
\[
 F(T;y')-F(T;y)=\sum_{k=1}^n\bigl(F(T;y^{(k)})-F(T;y^{(k-1)})\bigr)\le\sum_{k=1}^n\log|A_{v_k}|\,d_F(y_{v_k},y'_{v_k}).
\]
The first consequence follows from $\log|A_v|\ge0$ and $\sum_v\log|A_v|\le N$; the second from the inequality for the pair $(p,y)$ in place of $(y,y')$ and $F(T;p)=0$ (V6). The last claim is the case $T=\mathrm{Eq}^V_{\{0,1\}}$, $A_v=\{0,1\}$, pair $(p,y)$: $g_F(y)\log2\le F(\mathrm{Eq}^V_{\{0,1\}};p)+\log2\sum_vd_F(p,y_v)$ and $F(\mathrm{Eq}^V_{\{0,1\}};p)=0$ (V6).

If $T=0$ the one-leg inequality holds, as its left side is $0$ (V1) and $d_F(y_v,q)=g_F(y_v,q)\ge0$ (Lemma~\ref{pt:lem:basic}(a)). Let $T\ne0$. Let $k=|A_v|$, fix a bijection $\varphi:A_v\to[k]$, and let $o$ be a new leg with alphabet $[k]$ and position $q$. Let $E=\mathrm{Eq}^{\{v,o\}}_{[k]}$ on the legs $V\sqcup\{o\}$ (with the alphabet $[k]$ at every leg) and let $\widetilde T$ be the trivial extension of $T$ to $V\sqcup\{o\}$. The tensor
\[
 U(x,i)=T(x)\,\mathbf 1[x_v\in A_v,\ \varphi(x_v)=i]\qquad(x\in\textstyle\prod_vX_v,\ i\in[k])
\]
on $V\sqcup\{o\}$ satisfies $U\preceq\widetilde T\otimes E$ (at $v$ use $(x_v)\mapsto(x_v,\varphi(x_v))$ for $x_v\in A_v$, at $o$ the identity, at the other legs evaluate the letter of $E$ at a fixed element of $[k]$). Next let $T'$ be the tensor on $V\sqcup\{o\}$ with the alphabet $\{*\}$ at $v$, $X_v$ at $o$, and $T'(x,a)=T(x[v\mapsto a])$.

Summing over $x_v$ at the leg $v$ and applying $\varphi$ at $o$ shows $T'\preceq U$. Finally $T'$ is, after deleting the one-letter leg $v$ and renaming $o$ as $v$, the tensor $T$ at the positions $y[v\mapsto q]$. By Lemma~\ref{pt:lem:basic}(b)--(d) and \eqref{pt:eq:diag},
\[
 F(T;y[v\mapsto q])=F(T';y\sqcup q)\le F(\widetilde T\otimes E;y\sqcup q)\le F(T;y)+d_F(y_v,q)\log k .\qedhere
\]
\end{proof}

\begin{lemma}\label{pt:lem:sum}
Let $T_i$ $(i\in I)$ be tensors on the legs $V$, $I$ finite, $y:V\to P$.
\begin{enumerate}
\item[(a)] If $F(T_i;y)\le s$ whenever $T_i\ne0$, and $\sum_iT_i\ne0$, then $F(\sum_iT_i;y)\le s+g_F(y)\log|I|$.
\item[(b)] If $G\ge g_F(y)$ and $G>0$, then for nonzero $S,T$
\[
 e^{F(S+T;y)/G}\le e^{F(S;y)/G}+e^{F(T;y)/G},
\]
and $e^{F(\sum_iT_i;y)/G}\le\sum_ie^{F(T_i;y)/G}$ if $I\ne\varnothing$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Step 1.} If $|I|\le2^m$ and the hypothesis holds, then $F(\sum_iT_i;y)\le s+m\,g_F(y)\log2$ for a nonzero sum. Induction on $m$: for $m=0$ the sum is a nonzero $T_i$. For $m\ge1$ split $I=I_1\sqcup I_2$ with $|I_j|\le2^{m-1}$ and put $\Sigma_j=\sum_{i\in I_j}T_i$. If $\Sigma_1=0$ or $\Sigma_2=0$ use the induction hypothesis for the other part; otherwise (V5) and the induction hypothesis give $F(\Sigma_1+\Sigma_2;y)\le s+(m-1)g_F(y)\log2+g_F(y)\log2$.
\emph{Step 2.} Some $T_i$ is nonzero, so $s\ge0$ by Lemma~\ref{pt:lem:basic}(a). For $n\ge1$, $(\sum_iT_i)^{\otimes n}=\sum_{\mathbf i\in I^n}\bigotimes_{k<n}T_{i_k}$ is nonzero, each nonzero term has value $\le ns$ by Lemma~\ref{pt:lem:basic}(c), and $|I|^n\le2^m$ for $m=\lceil n\log_2|I|\rceil$. By Step 1 and Lemma~\ref{pt:lem:basic}(c), $nF(\sum_iT_i;y)\le ns+(n\log|I|+\log2)g_F(y)$. Divide by $n$ and let $n\to\infty$.

(b) If $S+T=0$ the left side is $1$ and the right side is at least $2$. Otherwise, for $n\ge1$ and $0\le i\le n$ let $\Gamma_i$ be the sum of the $\binom ni$ terms of $(S+T)^{\otimes n}$ with $i$ factors $S$. Each term is obtained from $S^{\otimes i}\otimes T^{\otimes(n-i)}$ by permuting the factors, so it is equivalent to it and has the value $iF(S;y)+(n-i)F(T;y)$. By (a), applied twice,
\[
 nF(S+T;y)\le\max_{i:\Gamma_i\ne0}\Bigl(iF(S;y)+(n-i)F(T;y)+G\log\tbinom ni\Bigr)+G\log(n+1)
\]
(the sum $(S+T)^{\otimes n}=\sum_i\Gamma_i$ is nonzero). With $a=e^{F(S;y)/G}$, $b=e^{F(T;y)/G}$ this gives $e^{nF(S+T;y)/G}\le(n+1)\max_i\binom nia^ib^{n-i}\le(n+1)(a+b)^n$. Take $n$-th roots and let $n\to\infty$. The second claim follows by induction on $|I|$; note $e^{F(0;y)/G}=1$ and $e^{F(T;y)/G}\ge1$ for all $T$ (Lemma~\ref{pt:lem:basic}(a), (V1)).

For $|I|=1$ it is an equality. For $|I|\ge2$ fix $i_0\in I$, $I'=I\setminus\{i_0\}$, $\Sigma'=\sum_{i\in I'}T_i$, so $\sum_iT_i=\Sigma'+T_{i_0}$ and, by the induction hypothesis, $e^{F(\Sigma';y)/G}\le\sum_{i\in I'}e^{F(T_i;y)/G}$. If $\Sigma'\ne0$ and $T_{i_0}\ne0$, the first claim gives $e^{F(\Sigma'+T_{i_0};y)/G}\le e^{F(\Sigma';y)/G}+e^{F(T_{i_0};y)/G}\le\sum_ie^{F(T_i;y)/G}$.

If $T_{i_0}=0$, the left side is $e^{F(\Sigma';y)/G}$; if $\Sigma'=0$, it is $e^{F(T_{i_0};y)/G}$; in both cases it is at most one of the two summands $e^{F(\Sigma';y)/G}$, $e^{F(T_{i_0};y)/G}$, hence at most $\sum_ie^{F(T_i;y)/G}$.
\end{proof}

For tensors $T_i$ $(i\in I)$ on the legs $V$ with alphabets $X_{i,v}$, the \emph{direct sum} $\bigoplus_iT_i$ has the alphabets $\bigsqcup_iX_{i,v}=\{(i,x):x\in X_{i,v}\}$ and the value $T_i(x)$ at $((i,x_v))_v$, and $0$ at points whose legs carry different indices.

\begin{lemma}\label{pt:lem:dsum}
$F(T_i;y)\le F(\bigoplus_iT_i;y)$ for every $i$; and $F(\bigoplus_iT_i;y)\le s+g_F(y)\log|I|$ if $s\ge0$ and $F(T_i;y)\le s$ for all $i$.
\end{lemma}

\begin{proof}
$T_i$ is the restriction of $\bigoplus_iT_i$ along the injections $X_{i,v}\to\bigsqcup_jX_{j,v}$. The direct sum is the sum over $i$ of the extensions of $T_i$ by zero, each equivalent to $T_i$; apply Lemma~\ref{pt:lem:sum}(a) (the case of a zero sum is trivial since $s\ge0$).
\end{proof}

\begin{lemma}\label{pt:lem:pull}
\begin{enumerate}
\item[(a)] For a map $f:Q\to P$, $(F\circ f)(T;y)=F(T;f\circ y)$ is a tensor valuation on $Q$ with $g_{F\circ f}(y)=g_F(f\circ y)$; for $c\ge0$, $cF$ is a tensor valuation. If $F$ is $\mathcal O$-admissible, so are $F\circ f$ and $cF$.
\item[(b)] Let $(F_i)_{i\in\mathcal I}$ be tensor valuations on $P$, $\mathcal F$ a proper filter on $\mathcal I$ and $f$ a function on tensors with positions with $F_i(x)\to f(x)$ along $\mathcal F$ for every $x$. Then $f$ is a tensor valuation, and it is $\mathcal O$-admissible if the set of $i$ with $F_i$ $\mathcal O$-admissible belongs to $\mathcal F$.
\item[(c)] If $\mathcal F$ is an ultrafilter and for all $p,q\in P$ there is $b$ with $\{i:d_{F_i}(p,q)\le b\}\in\mathcal F$, then $\lim_{\mathcal F}F_i(x)$ exists for every $x$, so (b) applies.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The axioms (V1)--(V6) and admissibility concern a fixed position map, and $f\circ(y'\circ h)=(f\circ y')\circ h$; for $cF$ all axioms are homogeneous in $F$.
(b) Each of (V1)--(V6) and of the admissibility inequalities is an equality or a non-strict inequality between finitely many values, the function $\max$ is continuous, and limits along a proper filter preserve such relations.
(c) Let $x=(T;y)$. If $V=\varnothing$ then $y$ is constant and $F_i(x)=0$ for all $i$ (V6). Let $V\ne\varnothing$. Fix $v_0\in V$ and $b_v$ with $\{i:d_{F_i}(y_{v_0},y_v)\le b_v\}\in\mathcal F$. By Lemma~\ref{pt:lem:move} with $p=y_{v_0}$, $r=\max_v|b_v|$ and $N=\sum_v\log|X_v|$, the set of $i$ with $0\le F_i(x)\le rN$ belongs to $\mathcal F$; a bounded sequence of reals has a limit along an ultrafilter.
\end{proof}


\subsection{Transport of a common index}\label{pt:sss:label}
We show that recording at a further leg an index which is already determined at the legs of a set $S$ increases the value of a tensor by at most the increase of $g_F$ times the logarithm of the number of indices (Proposition~\ref{pt:prop:upper}), and we derive the matching lower bound for tensors positioned on $S$ (Lemma~\ref{pt:lem:label}), the submodularity of $g_F$ (Lemma~\ref{pt:lem:submod}) and the triangle bound (Lemma~\ref{pt:lem:tri}). We use this transport in \S\ref{pt:sss:avg}.

The tool is a specialization of polynomial matrices (Lemma~\ref{pt:lem:poly}). We use the rules of \S\ref{pt:sss:tensor}. In \cite{abcQ} this is \S29.2 and the first part of \S29.3.

Let $T$ be a tensor on the legs $V$ with alphabets $Y_v$, and let $A_v\in\Q[t]^{X_v\times Y_v}$ be matrices of polynomials. For $e\ge0$ and a tensor $S$ with the alphabets $X_v$ we say that $S$ is a \emph{specialization of order $e$} of $T$ if, for every $x$,
\[
 \bigl((\otimes_vA_v)T\bigr)(x)=\sum_z\prod_vA_v(x_v,z_v)\,T(z)\in t^eS(x)+t^{e+1}\Q[t].
\]

\begin{lemma}\label{pt:lem:poly}
If $S$ is a specialization of order $e$ of $T$, then $F(S;y)\le F(T;y)$.
\end{lemma}

\begin{proof}
If $S=0$ then $F(S;y)=0\le F(T;y)$ by (V1) and Lemma~\ref{pt:lem:basic}(a); if $V=\varnothing$ both values vanish (Lemma~\ref{pt:lem:basic}(a)). Let $S\ne0$ and $V\ne\varnothing$. Let $D=\sum_v\max_{x_v,z_v}\deg A_v(x_v,z_v)$ (with $\deg0=0$). For $n\ge1$ let $A^{(n)}_v(x_v,z_v)=\prod_{k<n}A_v(x_v(k),z_v(k))$ on $X_v^n\times Y_v^n$.

Then $Q_x(t)=((\otimes_vA^{(n)}_v)T^{\otimes n})(x)=\prod_{k<n}((\otimes_vA_v)T)(x(k))$ is a polynomial of degree $\le nD$ with $[t^i]Q_x=0$ for $i<ne$ and $[t^{ne}]Q_x=S^{\otimes n}(x)$. Fix distinct $t_0,\dots,t_{nD}\in\Q$. By Lagrange interpolation there are $\mu_j\in\Q$ with $[t^{ne}]Q=\sum_j\mu_jQ(t_j)$ for every polynomial $Q$ of degree $\le nD$. Hence
\[
 S^{\otimes n}=\sum_{j=0}^{nD}\mu_j\,(\otimes_vA^{(n)}_v(t_j))\,T^{\otimes n},
\]
and each summand is $\preceq T^{\otimes n}$ (absorb $\mu_j$ in the matrix of one leg). By Lemma~\ref{pt:lem:basic}(b),(c) and Lemma~\ref{pt:lem:sum}(a), $nF(S;y)\le nF(T;y)+g_F(y)\log(nD+1)$. Divide by $n$ and let $n\to\infty$.
\end{proof}

Let $T$ be a tensor on the legs $V$, $S\subseteq V$ nonempty, $M$ a finite set and $c_v:X_v\to M$ $(v\in V)$ maps with
\begin{equation}\label{pt:eq:common}
 T(x)\ne0\ \Longrightarrow\ c_u(x_u)=c_{u'}(x_{u'})\qquad(u,u'\in S).
\end{equation}
For $q\in V$ the tensor $T^{S\to q}$ has the alphabets $X_v\times M$ and the values
\[
 T^{S\to q}\bigl((x_v,m_v)_v\bigr)=T(x)\,\mathbf 1[c_u(x_u)=m_q\ (u\in S)],
\]
i.e.\ the common index is recorded at $q$, and the letters $m_v$ $(v\ne q)$ are free.

\begin{proposition}\label{pt:prop:upper}
Under \eqref{pt:eq:common}, for every $q\in V$ and $y:V\to P$
\[
 F(T^{S\to q};y)\le F(T;y)+\bigl(g_F(y|_{S\cup\{q\}})-g_F(y|_S)\bigr)\log|M| .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{pt:lem:diag} the bracket is $\ge0$, and $F(T;y)\ge0$, $\log|M|\ge0$; so the claim holds if $T^{S\to q}=0$ (left side $0$ by (V1)). Let $T^{S\to q}\ne0$; then $M\ne\varnothing$, and we identify $M=[k]$, $k=|M|$.

If $q\in S$, then $T^{S\to q}\preceq T$ by the matrices $B_q((x_q,m_q),x'_q)=\mathbf 1[x'_q=x_q,\ m_q=c_q(x_q)]$ and $B_v((x_v,m_v),x'_v)=\mathbf 1[x'_v=x_v]$ $(v\ne q)$, by \eqref{pt:eq:common}. Let now $q\notin S$, $\sigma=|S|$, $d=(\sigma-1)k$ and $N=2\sigma k+1$.

\emph{Step 1: $F(T^{S\to q};y)+g_F(y|_S)\log k\le F(T;y)+g_F(y|_{S\cup\{q\}})\log N$.} Let $W$ be the tensor with the alphabets $X_v\times[k]$ and
\[
 W\bigl((x_v,b_v)_v\bigr)=T(x)\,\mathbf 1[b_q=c(x)]\,\mathbf 1[b_s=b_{s'}\ (s,s'\in S)],
\]
where $c(x)$ is the common value in \eqref{pt:eq:common}. Evaluating $W$ at $b_q=m_q$ and $b_v=e_v$ $(v\ne q)$ shows $T^{S\to q}\otimes\mathrm{Eq}^S_{[k]}\preceq W$, so by (V3) and \eqref{pt:eq:diag}, $F(T^{S\to q};y)+g_F(y|_S)\log k\le F(W;y)$.

We show that $W$ is a specialization of $T\otimes\mathrm{Eq}^{S\cup\{q\}}_{[N]}$, whose value is at most $F(T;y)+g_F(y|_{S\cup\{q\}})\log N$ by Lemma~\ref{pt:lem:basic}(c) and \eqref{pt:eq:diag}; Lemma~\ref{pt:lem:poly} then gives Step 1.

Fix $s_0\in S$, distinct $z_0,\dots,z_{N-1}\in\Q$, and let $L_b$ $(b\in[k])$ be the Lagrange polynomials of degree $k-1$ with $L_b(b')=\mathbf 1[b=b']$ $(b'\in[k])$, and $R_b(z)=\sum_{i=0}^db^iz^{d-i}$ (with $0^0=1$). For $b\in[k]$ let $\lambda_{b,\rho}\in\Q$ with $[z^{b+d}]Q=\sum_{\rho<N}\lambda_{b,\rho}Q(z_\rho)$ for every polynomial $Q$ of degree $<N$.

The letters of $T\otimes\mathrm{Eq}^{S\cup\{q\}}_{[N]}$ are $(x'_v,\rho_v)$; put $\tau_c=t^{2(k-c)}$ and define $A_v((x_v,b_v),(x'_v,\rho_v))=\mathbf 1[x'_v=x_v]\,a_v$ with
\[
 a_v=\begin{cases}
 t^{c(2k+2d-c)}z_{\rho_v}^{c}\,R_{b_v}(z_{\rho_v}\tau_c),\ c=c_{s_0}(x_v),&v=s_0,\\
 L_{b_v}(z_{\rho_v}\tau_c),\ c=c_v(x_v),&v\in S\setminus\{s_0\},\\
 t^{(k-b_v)^2}\lambda_{b_v,\rho_v},&v=q,\\
 \mathbf 1[\rho_v=0],&v\notin S\cup\{q\}.
 \end{cases}
\]
Let $T(x)\ne0$ and $c=c(x)$. Then
\[
 ((\otimes_vA_v)(T\otimes\mathrm{Eq}^{S\cup\{q\}}_{[N]}))(x,b)=T(x)\,t^{(k-b_q)^2+c(2k+2d-c)}\sum_\rho\lambda_{b_q,\rho}Q(z_\rho),
\]
where
\[
 Q(z)=z^c\,(R_{b_{s_0}}\Pi)(z\tau_c),\qquad \Pi(z)=\prod_{s\in S\setminus\{s_0\}}L_{b_s}(z).
\]
Here $\deg Q\le c+d+(\sigma-1)(k-1)\le2\sigma k-k-1<N$. Write $(R_{b_{s_0}}\Pi)(z)=\sum_ia_iz^i$. Then $\sum_\rho\lambda_{b_q,\rho}Q(z_\rho)=[z^{b_q+d}]Q=a_{b_q+d-c}\,t^{2(k-c)(b_q+d-c)}$ ($=0$ if $b_q+d<c$), and
\[
 (k-b_q)^2+c(2k+2d-c)+2(k-c)(b_q+d-c)=k^2+2kd+(b_q-c)^2 .
\]
Since $\deg\Pi\le d$,
\[
 a_d=\sum_ib_{s_0}^i[z^i]\Pi=\Pi(b_{s_0})=\mathbf 1[b_s=b_{s_0}\ (s\in S)].
\]
Hence the value is $T(x)\,a_{b_q+d-c}\,t^{e+(b_q-c)^2}$ with $e=k^2+2kd$, whose coefficient of $t^e$ is $T(x)\mathbf 1[b_q=c]\mathbf 1[b_s=b_{s_0}\ (s\in S)]=W(x,b)$, and whose coefficients of $t^i$, $i<e$, vanish. For $T(x)=0$ the value is $0=W(x,b)$. So $W$ is a specialization of order $e$.

\emph{Step 2.} For $n\ge1$ the tensor $T^{\otimes n}$ with the indices $c^{(n)}_v(x_v)=(c_v(x_v(i)))_{i<n}\in[k]^n$ satisfies \eqref{pt:eq:common}, and $(T^{\otimes n})^{S\to q}\simeq(T^{S\to q})^{\otimes n}\ne0$ (regroup the letters). Step 1 with $k^n$ indices and Lemma~\ref{pt:lem:basic}(c) give
\[
 nF(T^{S\to q};y)+n\,g_F(y|_S)\log k\le nF(T;y)+g_F(y|_{S\cup\{q\}})\bigl(\log(2\sigma+1)+n\log k\bigr),
\]
since $2\sigma k^n+1\le(2\sigma+1)k^n$. Divide by $n$ and let $n\to\infty$.
\end{proof}

\begin{lemma}\label{pt:lem:label}
Let $M$ be a finite nonempty set, $T_m$ $(m\in M)$ nonzero tensors with the same alphabets $X_v$ and $F(T_m;y)\ge s$ $(m\in M)$, and $S\subseteq V$ nonempty. Let
\[
 U_S\bigl((x_v,m_v)_v\bigr)=\sum_{m\in M}\mathbf 1[m_u=m\ (u\in S)]\,T_m(x)
\]
on the alphabets $X_v\times M$, and, for $m_0\in M$,
\[
 U'_S((x_v,m_v)_v)=\sum_m\mathbf 1[m_u=m\ (u\in S),\ m_u=m_0\ (u\notin S)]T_m(x).
\]
Then
\[
 s+g_F(y|_S)\log|M|\le F(U_S;y)\le F(U'_S;y).
\]
In particular $F(\bigoplus_mT_m;y)\ge s+g_F(y)\log|M|$.
\end{lemma}

\begin{proof}
$U_S\preceq U'_S$ by evaluating the letters $m_u$, $u\notin S$, at $m_0$; $U_V\simeq\bigoplus_mT_m$. Let $k=|M|$.
\emph{Step 1: $F(U_V;y)\ge s+g_F(y)(\log k-1)$.} In $U_V^{\otimes k}$ the factor $j<k$ carries an index $\mu_j\in M$, visible at every leg. Restricting the index words $\mu\in M^k$ at every leg to the bijections $\pi:[k]\to M$ gives a tensor $R\preceq U_V^{\otimes k}$, and renaming the letter $((x_v(j),\pi(j))_{j<k})$ at each leg $v$ as $((x_v(\pi^{-1}(m)))_{m\in M},\pi)$ shows $R\simeq\mathrm{Eq}^V_{\mathfrak S}\otimes\bigotimes_{m\in M}T_m$, with $\mathfrak S$ the set of bijections. By Lemma~\ref{pt:lem:basic}, \eqref{pt:eq:diag} and $\log k!\ge k\log k-k$,
\[
 kF(U_V;y)\ge F(R;y)=\sum_mF(T_m;y)+g_F(y)\log k!\ge ks+g_F(y)(k\log k-k).
\]
\emph{Step 2: $F(U_V;y)\ge s+g_F(y)\log k$.} For $n\ge1$ the tensor $U_V^{\otimes n}$ is equivalent to the tensor $U_V$ built from the family $(\bigotimes_{i<n}T_{w_i})_{w\in M^n}$, whose members have values $\ge ns$. Step 1 for this family gives $nF(U_V;y)\ge ns+g_F(y)(n\log k-1)$; divide by $n$ and let $n\to\infty$.
\emph{Step 3.} The indices $c_v(x_v,m_v)=m_v$ satisfy \eqref{pt:eq:common} for $U_S$, and for $q\notin S$, $(U_S)^{S\to q}$ is $U_{S\cup\{q\}}$ with one free letter at $q$. Proposition~\ref{pt:prop:upper}, applied to the legs of $V\setminus S$ one at a time, gives $F(U_V;y)\le F(U_S;y)+(g_F(y)-g_F(y|_S))\log k$. Combine with Step 2.
\end{proof}

\begin{lemma}\label{pt:lem:submod}
For $y:V\to P$ and $S,S'\subseteq V$ with $S\cap S'\ne\varnothing$,
\[
 g_F(y|_{S\cup S'})+g_F(y|_{S\cap S'})\le g_F(y|_S)+g_F(y|_{S'}).
\]
\end{lemma}

\begin{proof}
\emph{Step 1: for $\varnothing\ne S_0\subseteq A\subseteq V$ and $q\in V$, $g_F(y|_{A\cup\{q\}})-g_F(y|_A)\le g_F(y|_{S_0\cup\{q\}})-g_F(y|_{S_0})$.} The tensor $\mathrm{Eq}^A_{\{0,1\}}$ with the indices $c_v(b)=b$ satisfies \eqref{pt:eq:common} on $S_0$, and $(\mathrm{Eq}^A_{\{0,1\}})^{S_0\to q}\simeq\mathrm{Eq}^{A\cup\{q\}}_{\{0,1\}}$ (the letter recorded at $q$ is the common letter of $A$).

Proposition~\ref{pt:prop:upper} and \eqref{pt:eq:diag} give the claim after division by $\log2$.
\emph{Step 2.} Let $S_0=S\cap S'$ and $S'\setminus S=\{q_1,\dots,q_r\}$. Applying Step 1 with $A=S\cup\{q_1,\dots,q_{i-1}\}\supseteq S_0\cup\{q_1,\dots,q_{i-1}\}$ and summing over $i$,
\[
 g_F(y|_{S\cup S'})-g_F(y|_S)\le g_F(y|_{S'})-g_F(y|_{S\cap S'}).\qedhere
\]
\end{proof}

\begin{lemma}\label{pt:lem:tri}
For $a,b,c\in P$, $2g_F(a,b,c)\le d_F(a,b)+d_F(b,c)+d_F(c,a)$.
\end{lemma}

\begin{proof}
Let $V=\{a,b,c\}$ be three legs with these positions and $k\ge1$. Let $E=\mathrm{Eq}^{\{a,b\}}_{[2k+1]}\otimes\mathrm{Eq}^{\{b,c\}}_{[2k+1]}\otimes\mathrm{Eq}^{\{c,a\}}_{[2k+1]}$, so the letters are $(i,h)$ at $a$, $(i,j)$ at $b$, $(j,h)$ at $c$, and by (V3) and \eqref{pt:eq:diag}, $F(E;y)=(d_F(a,b)+d_F(b,c)+d_F(c,a))\log(2k+1)$. Restrict $i,j$ to $[k+1]$ and $h$ to $[2k+1]$, and multiply by the diagonal polynomial matrices
\[
 t^{4k^2+i^2-2ih}\ \text{at }a,\qquad t^{j^2+2ij}\ \text{at }b,\qquad t^{4k^2+h^2-2jh}\ \text{at }c,
\]
whose exponents are $\ge0$ and add up to $8k^2+(i+j-h)^2$. The result has the order $e=8k^2$, and its coefficient of $t^e$ is the restriction to $h=i+j$. On this set the letter at each leg determines $(i,j)$, so this coefficient is equivalent to $\mathrm{Eq}^V_{[k+1]^2}$. By Lemma~\ref{pt:lem:poly} and \eqref{pt:eq:diag},
\[
 2g_F(a,b,c)\log(k+1)\le(d_F(a,b)+d_F(b,c)+d_F(c,a))\log(2k+1).
\]
Divide by $\log(k+1)$ and let $k\to\infty$.
\end{proof}


\subsection{Multiplicative functionals and extension under an average}\label{pt:sss:avg}
We prove that a tensor valuation on $P$ extends to $P\sqcup Z$ so that the extension is dominated by an average of the substitutions $Z\to P$ (Theorem~\ref{pt:thm:avg}), and we derive the convexity of a valuation along division points (Corollary~\ref{pt:cor:conv}). The proof passes to multiplicative functionals on tensors with named legs (Lemma~\ref{pt:lem:expnorm}), selects a multiplicative functional below a subadditive one (Lemma~\ref{pt:lem:select}), and lifts it to the new names (Lemma~\ref{pt:lem:lift}). We use \S\S\ref{pt:sss:tensor}--\ref{pt:sss:label}. In \cite{abcQ} this is \S29.4.

Let $P$ be a finite set. A \emph{$P$-tensor} is a tensor $U:X^P\to\Q$ on the legs $P$ whose alphabets are all equal to one finite set $X$, its \emph{alphabet}; products, domination and $\simeq$ are those of tensors with positions, and $\mathbf 1$ is the $P$-tensor with alphabet $\{*\}$ and value $1$. For a tensor $T$ on the legs $V$ and $y:V\to P$, $y_*T$ is a $P$-tensor with the alphabet $\prod_vX_v$.

Every $P$-tensor is equivalent to one whose alphabet is $[n]$ for some $n\ge0$; all functionals below are invariant under $\simeq$, and spaces of functionals are taken on these representatives.

\begin{definition}\label{pt:def:mult}
A function $\varphi\ge0$ on $P$-tensors is \emph{subadditive-monotone} if (M1) $U\preceq U'$ implies $\varphi(U)\le\varphi(U')$, (M2) $\varphi(U+U')\le\varphi(U)+\varphi(U')$ for $U,U'$ with the same alphabet, (M3) $\varphi(0)=0$. It is \emph{multiplicative} if moreover $\varphi(\mathbf 1)=1$ and $\varphi(U\otimes U')=\varphi(U)\varphi(U')$. For multiplicative $\varphi$ and $p,q\in P$ put $d_\varphi(p,q)=\log_2\varphi(\mathrm{Eq}^{\{p,q\}}_{\{0,1\}})$.
\end{definition}

A subadditive-monotone $\varphi$ satisfies $0\le\varphi(U)\le|X|^{|P|}\varphi(\mathbf 1)$, since $U=\sum_xU(x)\mathbf 1_x$ and $U(x)\mathbf 1_x\preceq\mathbf 1$. A multiplicative $\varphi$ satisfies $\varphi(U)\ge1$ for $U\ne0$ (as $\mathbf 1\preceq U$), and $\varphi(U)\le1$ if $U$ depends only on the letter at one name $o$ (as $U\preceq\mathbf 1$ by the matrix $U$ at $o$).

\begin{lemma}\label{pt:lem:expnorm}
Let $P$ be finite and nonempty.
\begin{enumerate}
\item[(a)] Let $F$ be a tensor valuation on $P$ and $G\ge g_F(\mathrm{id}_P)$, $G>0$. Then $\varphi_{F,G}(U)=e^{F(U;\mathrm{id}_P)/G}$ $(U\ne0)$, $\varphi_{F,G}(0)=0$, is multiplicative, $d_{\varphi_{F,G}}=d_F/G$, and $F(T;y)=G\log\varphi_{F,G}(y_*T)$ for every tensor with positions $(T;y)$ on $P$.
\item[(b)] Let $\varphi$ be multiplicative. Then $F_\varphi(T;y)=\log\varphi(y_*T)$ is a tensor valuation on $P$, and $F_\varphi(U;\mathrm{id}_P)=\log\varphi(U)$ for $P$-tensors $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) (M1) is Lemma~\ref{pt:lem:basic}(b) for $U\ne0$ and trivial for $U=0$. (M2) is Lemma~\ref{pt:lem:sum}(b) if $U,U'\ne0$, and trivial if $U=0$ or $U'=0$. $\varphi_{F,G}(\mathbf 1)=1$ and multiplicativity follow from Lemma~\ref{pt:lem:basic}(a) and (V3) (both sides vanish if a factor is $0$). By \eqref{pt:eq:diag}, $\varphi_{F,G}(\mathrm{Eq}^{\{p,q\}}_{\{0,1\}})=2^{d_F(p,q)/G}$. Finally $F(T;y)=F(y_*T;\mathrm{id}_P)$ by (V4) for $T\ne0$, and both sides vanish for $T=0$.

(b) We use the following facts on push-forwards. (i) If $S\preceq T$ then $y_*S\preceq y_*T$: if $S=(\otimes_vA_v)T$, if some $Y_v=\varnothing$ then $S=0$ (an empty sum) and $y_*S=0\preceq y_*T$ (zero matrices); otherwise fix $\xi_v\in Y_v$ and use at $p\in P$ the matrix $B_p(z,w)=\prod_{v\in y^{-1}(p)}A_v(z(v),w(v))\prod_{v\notin y^{-1}(p)}\mathbf 1[w(v)=\xi_v]$. (ii) $y_*(S\otimes T)\simeq y_*S\otimes y_*T$ (regroup letters). (iii) For $h:V\to V'$ and $y':V'\to P$, $y'_*(h_*T)\simeq(y'\circ h)_*T$, by Lemma~\ref{pt:lem:basic}(e)-type coordinate maps in both directions. (iv) $(\mathrm{id}_P)_*U\simeq U$.
Now (V1) holds by $\log0=0$; (V2), (V3), (V4) follow from (i)--(iii), the monotonicity and multiplicativity of $\varphi$, and $\varphi\ge1$ on nonzero tensors. If $y$ is constant with value $p$, then $y_*T$ depends only on the letter at $p$, so $\varphi(y_*T)\in\{0\}\cup[1,1]$ and (V6) holds. For (V5) let $S,T,S+T\ne0$, $n\ge1$, and $\Gamma_i$ the sum of the terms of $(S+T)^{\otimes n}$ with $i$ factors $S$.

Fix a bijection $\beta$ from $[\binom ni]$ to the set of words with $i$ letters $S$; applying at each leg $v$ the permutation of the $n$ factors given by $\beta$ of the letter of the diagonal shows
\[
 \Gamma_i\preceq S^{\otimes i}\otimes T^{\otimes(n-i)}\otimes\mathrm{Eq}^V_{[\binom ni]}\preceq S^{\otimes i}\otimes T^{\otimes(n-i)}\otimes\bigl(\mathrm{Eq}^V_{\{0,1\}}\bigr)^{\otimes n},
\]
since $\binom ni\le2^n$ and $(\mathrm{Eq}^V_{\{0,1\}})^{\otimes n}=\mathrm{Eq}^V_{\{0,1\}^n}$. With $\mu=\max(\varphi(y_*S),\varphi(y_*T))$ and $\epsilon=\varphi(y_*\mathrm{Eq}^V_{\{0,1\}})$, (i), (ii) and (M2) give $\varphi(y_*(S+T))^n\le(n+1)\mu^n\epsilon^n$. Take $n$-th roots, let $n\to\infty$, and take logarithms. The last claim is (iv).
\end{proof}

\begin{lemma}\label{pt:lem:select}
Let $\psi$ be subadditive-monotone on $P$-tensors with $\psi(\mathbf 1)=1$, and let $\mathcal R$ be a set of quadruples $r=(a,B,b,B')$, $a,b\in\R$, $B,B'$ $P$-tensors, such that $a\,\psi(B\otimes U)\le b\,\psi(B'\otimes U)$ for all $r\in\mathcal R$ and all $P$-tensors $U$. Then there is a multiplicative $\varphi$ with $a\,\varphi(B)\le b\,\varphi(B')$ for all $(a,B,b,B')\in\mathcal R$.
\end{lemma}

\begin{proof}
For a set $\mathcal R$ of quadruples let $\mathcal C(\mathcal R)$ be the set of subadditive-monotone $\chi$ with $a\chi(B\otimes U)\le b\chi(B'\otimes U)$ ($r\in\mathcal R$, all $U$), and $\mathcal K(\mathcal R)=\{\chi\in\mathcal C(\mathcal R):\chi(\mathbf 1)=1\}$. Let $c(U)=|X|^{|P|}$ for $U$ with alphabet $X$.

Then: $\mathcal C(\mathcal R)$ is closed under sums, multiplication by nonnegative reals and pointwise limits; for $\chi\in\mathcal C(\mathcal R)$ and a $P$-tensor $S$ also $\chi_S=\chi(S\otimes\cdot)\in\mathcal C(\mathcal R)$, because $S\otimes B\otimes U\simeq B\otimes S\otimes U$; $\chi(S\otimes\mathbf 1)=\chi(S)$; and $0\le\chi(U)\le c(U)\chi(\mathbf 1)$.

Hence $\mathcal K(\mathcal R)$ is a closed subset of $\prod_U[0,c(U)]$, which is compact by Tychonoff's theorem. Consequently:

(C) \emph{If $\mathcal R'$ is a set of quadruples, $e_{r'}\ge0$, and for every $\epsilon>0$ there is $\chi\in\mathcal C(\mathcal R)$ with $\chi(\mathbf 1)>0$ and $a'\chi(B_1)\le b'\chi(B_2)+\epsilon e_{r'}\chi(\mathbf 1)$ for all $r'=(a',B_1,b',B_2)\in\mathcal R'$, then some $\chi\in\mathcal K(\mathcal R)$ satisfies $a'\chi(B_1)\le b'\chi(B_2)$ $(r'\in\mathcal R')$.} Indeed, normalize to $\chi(\mathbf 1)=1$ and take an accumulation point as $\epsilon\to0$.

\emph{Step 1. For $\chi\in\mathcal K(\mathcal R)$, a $P$-tensor $S$ and $\lambda>0$ there is $\chi'\in\mathcal K(\mathcal R)$ with $\lambda\chi'(U)\le\chi'(S\otimes U)$ for all $U$, or with $\chi'(S\otimes U)\le\lambda\chi'(U)$ for all $U$.} Let $p_n(U)=\lambda^{-n}\chi(S^{\otimes n}\otimes U)$ and $q_N=\sum_{n<N}p_n\in\mathcal C(\mathcal R)$. Then $p_n(S\otimes U)=\lambda p_{n+1}(U)$, $p_0=\chi$, hence
\[
 q_N(S\otimes U)=\lambda q_N(U)+\lambda p_N(U)-\lambda\chi(U),\qquad q_N(\mathbf 1)\ge1\quad(N\ge1).
\]
If $\inf_Np_{N+1}(\mathbf 1)=0$, then for $\epsilon>0$ there is $N$ with $p_{N+1}(\mathbf 1)\le\epsilon$, and $q_{N+1}(S\otimes U)\le\lambda q_{N+1}(U)+\lambda c(U)p_{N+1}(\mathbf 1)\le\lambda q_{N+1}(U)+\epsilon\lambda c(U)q_{N+1}(\mathbf 1)$; (C) gives $\chi'$ with $\chi'(S\otimes U)\le\lambda\chi'(U)$.

Otherwise $p_{N+1}(\mathbf 1)\ge\eta>0$ for all $N$, so $q_{N+1}(\mathbf 1)\ge N\eta$, and $\lambda q_{N+1}(U)\le q_{N+1}(S\otimes U)+\lambda\chi(U)\le q_{N+1}(S\otimes U)+\lambda c(U)q_{N+1}(\mathbf 1)/(N\eta)$; (C) with $N\ge1/(\epsilon\eta)$ gives $\chi'$ with $\lambda\chi'(U)\le\chi'(S\otimes U)$.

\emph{Step 2.} Let $t_{S,\lambda}$ be the set of $\chi$ with $\lambda\chi(U)\le\chi(S\otimes U)$ for all $U$, or with $\chi(S\otimes U)\le\lambda\chi(U)$ for all $U$; it is closed. For finitely many pairs $(S_i,\lambda_i)$ $(i\le l)$ there is $\chi\in\mathcal K(\mathcal R)\cap\bigcap_it_{S_i,\lambda_i}$: by Step 1 there is $\chi_1\in\mathcal K(\mathcal R)\cap t_{S_1,\lambda_1}$, so $\chi_1\in\mathcal K(\mathcal R_1)$ for $\mathcal R_1=\mathcal R\cup\{(\lambda_1,\mathbf 1,1,S_1)\}$ or $\mathcal R_1=\mathcal R\cup\{(1,S_1,\lambda_1,\mathbf 1)\}$; and $\mathcal K(\mathcal R_1)\subseteq\mathcal K(\mathcal R)\cap t_{S_1,\lambda_1}$.

Hence, by induction on $l$ for all sets of quadruples $\mathcal R$ with $\mathcal K(\mathcal R)\ne\varnothing$ simultaneously, the claim holds: for $l=0$ it is $\mathcal K(\mathcal R)\ne\varnothing$, and for $l\ge1$ the induction hypothesis for $\mathcal R_1$ ($\chi_1\in\mathcal K(\mathcal R_1)$) and the pairs $(S_i,\lambda_i)_{2\le i\le l}$ gives
\[
 \chi\in\mathcal K(\mathcal R_1)\cap\bigcap_{i\ge2}t_{S_i,\lambda_i}\subseteq\mathcal K(\mathcal R)\cap\bigcap_it_{S_i,\lambda_i}.
\]

It applies to the given $\mathcal R$, as $\psi\in\mathcal K(\mathcal R)$. By compactness there is $\chi\in\mathcal K(\mathcal R)\cap\bigcap_{S,\lambda>0}t_{S,\lambda}$.

\emph{Step 3.} We show $\chi(S\otimes U)=\chi(S)\chi(U)$. Let $\epsilon>0$ and $\delta=\epsilon/(\chi(U)+1)$. For $\lambda=\chi(S)+\delta$ the first alternative fails at $U=\mathbf 1$, so $\chi(S\otimes U)\le\chi(S)\chi(U)+\epsilon$. If $\chi(S)>\delta$, for $\lambda=\chi(S)-\delta$ the second alternative fails at $U=\mathbf 1$, so $\chi(S\otimes U)\ge\chi(S)\chi(U)-\epsilon$; if $\chi(S)\le\delta$ this inequality holds since $\chi(S)\chi(U)\le\epsilon$.

Thus $\varphi=\chi$ is multiplicative, and $a\varphi(B)=a\varphi(B\otimes\mathbf 1)\le b\varphi(B'\otimes\mathbf 1)=b\varphi(B')$ for $r\in\mathcal R$.
\end{proof}

Let $P$ be finite and nonempty and $Z$ finite. For a $(P\sqcup Z)$-tensor $W$ with alphabet $X$ and covectors $f=(f_z)_{z\in Z}$, $f_z:X\to\Q$, the \emph{contraction} is the $P$-tensor
\[
 (C_fW)(x)=\sum_{w\in X^Z}\prod_{z\in Z}f_z(w_z)\,W(x,w)\qquad(x\in X^P),
\]
and for a $P$-tensor $T$, $\operatorname{ext}T(x,w)=T(x)$ is a $(P\sqcup Z)$-tensor. We use: (L1) if $S\preceq S'$ then for every $f$ there is $f'$ with $C_fS\preceq C_{f'}S'$ (the matrices at $z\in Z$ are absorbed in the covectors, those at $p\in P$ are kept); (L2) $C_f$ is linear; (L3) $C_f(\operatorname{ext}T\otimes Y)\simeq T\otimes C_{\tilde f}Y$ with $\tilde f_z(w)=\sum_af_z(a,w)$, since $\operatorname{ext}T$ does not depend on the letters at $Z$.

\begin{lemma}\label{pt:lem:lift}
Let $\varphi$ be multiplicative on $P$-tensors and $\mathcal W$ a set of pairs $(W,\beta)$, $W$ a $(P\sqcup Z)$-tensor and $\beta>0$, with $(\mathbf 1,1)\in\mathcal W$, $(W\otimes W',\beta\beta')\in\mathcal W$ for $(W,\beta),(W',\beta')\in\mathcal W$, and $\varphi(C_fW)\le\beta$ for all $(W,\beta)\in\mathcal W$ and all $f$.

Then there is a multiplicative $\varphi'$ on $(P\sqcup Z)$-tensors with $\varphi'(W)\le\beta$ $((W,\beta)\in\mathcal W)$ and $\varphi'(\operatorname{ext}T)=\varphi(T)$ for all $P$-tensors $T$.
\end{lemma}

\begin{proof}
Put $\psi(U)=\sup\{\varphi(C_f(U\otimes W))/\beta:(W,\beta)\in\mathcal W,\ f\}$.
(i) If $U'\preceq\mathbf 1$, then $U'\otimes W\preceq W$ and (L1) give $\varphi(C_f(U'\otimes W))\le\beta$. Writing $U=\sum_xU(x)\mathbf 1_x$, (L2) and (M2) give $\psi(U)\le|X|^{|P\sqcup Z|}<\infty$ (with $X$ the alphabet of $U$), and $\varphi(C_f(U\otimes W))\le\psi(U)\beta$.
(ii) $\psi$ is subadditive-monotone, by (L1), (L2), (M1)--(M3).
(iii) $\psi(\mathbf 1)=1$: $\le1$ by (i); $\ge1$ by $W=\mathbf 1$, $\beta=1$, $f_z=1$, for which $C_f(\mathbf 1\otimes\mathbf 1)$ is a nonzero constant.
(iv) $\psi(W\otimes U)\le\beta\psi(U)$ for $(W,\beta)\in\mathcal W$: for $(W',\beta')\in\mathcal W$, $C_f(W\otimes U\otimes W')\simeq C_{f'}(U\otimes(W\otimes W'))$ has $\varphi$-value $\le\psi(U)\beta\beta'$.
(v) $\psi(\operatorname{ext}T\otimes U)=\varphi(T)\psi(U)$: by (L3), $\varphi(C_f(\operatorname{ext}T\otimes U\otimes W))=\varphi(T)\varphi(C_{\tilde f}(U\otimes W))\le\varphi(T)\psi(U)\beta$; conversely, if $T\ne0$, fix a letter $a_0$ of $T$ and use $f'_z(a,w)=\mathbf 1[a=a_0]f_z(w)$, for which $\tilde f'=f$; this gives $\varphi(T)\varphi(C_f(U\otimes W))\le\psi(\operatorname{ext}T\otimes U)\beta$. For $T=0$ both sides vanish.
Since $\psi(\mathbf 1\otimes U)=\psi(U)$, Lemma~\ref{pt:lem:select} applies to $\psi$ and $\mathcal R=\{(1,W,\beta,\mathbf 1):(W,\beta)\in\mathcal W\}\cup\{(\varphi(T),\mathbf 1,1,\operatorname{ext}T),(1,\operatorname{ext}T,\varphi(T),\mathbf 1):T\}$, and gives $\varphi'$ with $\varphi'(W)\le\beta$ and $\varphi(T)\le\varphi'(\operatorname{ext}T)\le\varphi(T)$.
\end{proof}

\begin{theorem}\label{pt:thm:avg}
Let $F$ be a tensor valuation on $P$, $Z$ a set, $\Omega$ a finite set, $w_\omega\ge0$ with $\sum_\omega w_\omega=1$, and $\sigma_\omega:Z\to P$ $(\omega\in\Omega)$; let $\hat\sigma_\omega=\mathrm{id}_P\sqcup\sigma_\omega:P\sqcup Z\to P$ and $\iota:P\to P\sqcup Z$ the inclusion. There is a tensor valuation $G$ on $P\sqcup Z$ with
\[
 G(T;\iota\circ y)=F(T;y),\qquad G(T;y')\le\sum_{\omega\in\Omega}w_\omega F(T;\hat\sigma_\omega\circ y')
\]
for all tensors $T$ on legs $V$, $y:V\to P$ and $y':V\to P\sqcup Z$.
\end{theorem}

\begin{proof}
For a tensor with positions $x=(T;y')$ on $P\sqcup Z$ put $\mathcal A(x)=\sum_\omega w_\omega F(T;\hat\sigma_\omega\circ y')\ge0$.

\emph{Case $P=\varnothing$.} Then $\Omega\ne\varnothing$ forces $Z=\varnothing$, and $G=F$.

\emph{Case $P$, $Z$ finite, $P\ne\varnothing$.} Let $\Gamma=g_F(\mathrm{id}_P)+1$ and $\varphi=\varphi_{F,\Gamma}$ (Lemma~\ref{pt:lem:expnorm}(a)). For a $(P\sqcup Z)$-tensor $W$ write $\mathcal A(W)=\mathcal A(W;\mathrm{id}_{P\sqcup Z})$, and let $\mathcal W$ be the set of pairs $(W,\beta)$ with $\beta\ge e^{\mathcal A(W)/\Gamma}$.

Then $(\mathbf 1,1)\in\mathcal W$, and $\mathcal W$ is closed under products since $\mathcal A(W\otimes W')\le\mathcal A(W)+\mathcal A(W')$ (Lemma~\ref{pt:lem:basic}(c)). Let $(W,\beta)\in\mathcal W$, $f$ covectors, and $C_fW\ne0$; then $W\ne0$ and its alphabet $X$ is nonempty. For $h=\hat\sigma_\omega$ we have $C_fW\preceq h_*W$, by the matrices
\[
 B_p(x_p,w')=\mathbf 1[w'(p)=x_p]\prod_{z\in h^{-1}(p)\cap Z}f_z(w'(z))\prod_{a\notin h^{-1}(p)}\mathbf 1[w'(a)=\xi]\qquad(\xi\in X\text{ fixed}),
\]
so by (V4) $F(C_fW;\mathrm{id}_P)\le F(W;\hat\sigma_\omega)$ for every $\omega$, hence $F(C_fW;\mathrm{id}_P)\le\mathcal A(W)$ and $\varphi(C_fW)\le\beta$. Lemma~\ref{pt:lem:lift} gives $\varphi'$, and $G=\Gamma F_{\varphi'}$ is a tensor valuation on $P\sqcup Z$ by Lemmas~\ref{pt:lem:expnorm}(b) and~\ref{pt:lem:pull}(a).

Let $T\ne0$. For $y:V\to P$, $(\iota\circ y)_*T=\operatorname{ext}(y_*T)$, so $G(T;\iota\circ y)=\Gamma\log\varphi(y_*T)=F(T;y)$ by Lemma~\ref{pt:lem:expnorm}(a). For $y':V\to P\sqcup Z$, $(y'_*T,e^{\mathcal A(y'_*T)/\Gamma})\in\mathcal W$ gives $G(T;y')\le\mathcal A(y'_*T)=\mathcal A(T;y')$ by (V4). For $T=0$ all values vanish.

\emph{General case, $P\ne\varnothing$.} Fix $p_0\in P$. For a finite set $s\subseteq P\sqcup Z$ let $P_s=(s\cap P)\cup\bigcup_\omega\sigma_\omega(s\cap Z)\cup\{p_0\}$ and $Z_s=s\cap Z$. The finite case, applied to $F\circ\iota_s$ ($\iota_s:P_s\to P$ the inclusion) and $\sigma_\omega|_{Z_s}$, gives $G^0_s$ on $P_s\sqcup Z_s$.

Let $\rho_s:P\sqcup Z\to P_s\sqcup Z_s$ be the identity on $P_s\sqcup Z_s$ and $p_0$ elsewhere, and $G_s=G^0_s\circ\rho_s$ (Lemma~\ref{pt:lem:pull}(a)). If $y'(V)\subseteq s$, then $G_s(T;\iota\circ y)=F(T;y)$ (for $y'=\iota\circ y$) and $0\le G_s(T;y')\le\mathcal A(T;y')$. Let $\mathcal U$ be an ultrafilter on the finite subsets of $P\sqcup Z$ containing $\{s:s\supseteq s_0\}$ for every finite $s_0$.

For each tensor with positions $x$, $G_s(x)\in[0,\mathcal A(x)]$ for $\mathcal U$-almost all $s$, so $G(x)=\lim_{\mathcal U}G_s(x)$ exists; by Lemma~\ref{pt:lem:pull}(b) $G$ is a tensor valuation, and both claimed relations pass to the limit.
\end{proof}

\begin{corollary}\label{pt:cor:conv}
Let $T$ be a tensor on the legs $V$, $y,y',m:V\to P$ and $0\le r\le1$ with
\[
 d_F(y_v,m_v)=r\,d_F(y_v,y'_v),\qquad d_F(m_v,y'_v)=(1-r)\,d_F(y_v,y'_v)\qquad(v\in V).
\]
Then $F(T;m)\le(1-r)F(T;y)+rF(T;y')$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{pt:thm:avg} with $Z=V$, $\Omega=\{0,1\}$, $w_0=1-r$, $w_1=r$, $\sigma_0=y$, $\sigma_1=y'$; let $G$ be the extension, and write $v$ also for the name $v\in Z$. By the restriction property $d_G(\iota p,\iota q)=d_F(p,q)$, and the upper bound applied to the two-point diagonal gives, after division by $\log2$,
\[
 d_G(\iota y_v,v)\le(1-r)d_F(y_v,y_v)+r\,d_F(y_v,y'_v)=r\,d_F(y_v,y'_v),\qquad d_G(v,\iota y'_v)\le(1-r)\,d_F(y_v,y'_v).
\]
By the triangle inequality for $d_G$ (Lemma~\ref{pt:lem:diag}) both are equalities, so $v$ and $\iota m_v$ are both $r$-division points of $(\iota y_v,\iota y'_v)$ for $d_G$. By Proposition~\ref{pg:prop:unique} below, applied to $G$, $d_G(v,\iota m_v)=0$. By Lemma~\ref{pt:lem:move} for $G$ (moving each leg $v$ from the name $v$ to $\iota m_v$) and the two properties of $G$,
\[
 F(T;m)=G(T;\iota\circ m)\le G(T;\mathrm{id}_V)\le(1-r)F(T;y)+rF(T;y').\qedhere
\]
\end{proof}


\subsection{Flats}\label{pt:sss:flat}
We show that the value of a flat is a convex and translation invariant function of the positions (Lemma~\ref{pt:lem:flatconv}), and that the diagonal value $g_F(y)$ of a flat is half the perimeter of the convex hull of $y(V)$ (Theorem~\ref{pt:thm:diag}). We use \S\S\ref{pt:sss:tensor}--\ref{pt:sss:avg}. In \cite{abcQ} this is \S29.3.

Throughout, $F$ is a flat (\S\ref{pm:sss:notation}), so $d_F(p,q)=|p-q|$, and $\langle\cdot,\cdot\rangle$ is the Euclidean scalar product on $\R^2$. Since $g_F(y)$ depends only on the set $y(V)$ (Lemma~\ref{pt:lem:diag}), we write $g_F(Y)$ for finite $Y\subset\R^2$. For finite nonempty $Y\subset\R^2$ and $e_\theta=(\cos\theta,\sin\theta)$ let
\[
 h_Y(\theta)=\max_{a\in Y}\langle a,e_\theta\rangle,\qquad \mathcal P(Y)=\frac12\int_0^{2\pi}h_Y(\theta)\,d\theta .
\]
Then $h_{-Y}(\theta)=h_Y(\theta+\pi)$, so $\mathcal P(-Y)=\mathcal P(Y)$.

\begin{lemma}\label{pt:lem:flatconv}
For a tensor $T$ on the legs $V$ the function $y\mapsto F(T;y)$ on $(\R^2)^V$ is convex, and $F(T;(y_v+c)_v)=F(T;y)$ for $c\in\R^2$. In particular $y\mapsto g_F(y)$ is convex and translation invariant.
\end{lemma}

\begin{proof}
If $T=0$, then $F(T;\cdot)=0$ by (V1). Let $T\ne0$, $y,y'\in(\R^2)^V$, $0\le r\le1$ and $m=(1-r)y+ry'$. Then $|y_v-m_v|=r|y_v-y'_v|$ and $|m_v-y'_v|=(1-r)|y_v-y'_v|$, so Corollary~\ref{pt:cor:conv} gives $F(T;m)\le(1-r)F(T;y)+rF(T;y')$. Hence $\phi(c)=F(T;(y_v+c)_v)$ is convex on $\R^2$. By Lemma~\ref{pt:lem:move} with $p=c$, $r=\sum_v|y_v|$ and $N=\sum_v\log|X_v|$, $\phi(c)\le rN$ for all $c$.

A convex function $\phi$ on $\R^2$ bounded above by $B$ is constant: for $a,b\in\R^2$ and $0<\lambda\le1$, $a=(1-\lambda)b+\lambda(b+\lambda^{-1}(a-b))$ gives $\phi(a)\le(1-\lambda)\phi(b)+\lambda B$, and $\lambda\to0$ gives $\phi(a)\le\phi(b)$.
\end{proof}

\begin{lemma}\label{pt:lem:hull}
Let $Y,Y'\subset\R^2$ be finite and nonempty.
\begin{enumerate}
\item[(a)] If $Y\subseteq\operatorname{conv}Y'$ then $g_F(Y)\le g_F(Y')$.
\item[(b)] For $v_0,\dots,v_n\in\R^2$,
\[
 2g_F(\{v_0,\dots,v_n\})\le\sum_{i<n}|v_i-v_{i+1}|+|v_n-v_0|.
\]
\item[(c)] For $c,s_1,\dots,s_n\in\R^2$, $g_F(\{c+\sum_{i\in B}s_i:B\subseteq\{1,\dots,n\}\})\ge\sum_i|s_i|$.
\item[(d)] $g_F(\{\tfrac12(a-b):a,b\in Y\})\le\frac12(g_F(Y)+g_F(-Y))$.
\end{enumerate}
\end{lemma}

\begin{proof}
For finite $A,B\subset\R^2$ with $A\cap B\ne\varnothing$, Lemma~\ref{pt:lem:submod} with the legs $A\cup B$ at the identical positions gives
\begin{equation}\label{pt:eq:submodset}
 g_F(A\cup B)+g_F(A\cap B)\le g_F(A)+g_F(B).
\end{equation}
(a) Enumerate $Y=y(V)$. The set $C=\{z\in(\R^2)^V:g_F(z)\le g_F(Y')\}$ is convex by Lemma~\ref{pt:lem:flatconv} and contains $(Y')^V$ by Lemma~\ref{pt:lem:diag}; hence it contains $\operatorname{conv}((Y')^V)=(\operatorname{conv}Y')^V\ni y$.
(b) Induction on $n$; for $n=0$, $g_F(\{v_0\})=0$ by (V6). For the step put $A=\{v_0,\dots,v_n\}$, $B=\{v_0,v_n,v_{n+1}\}$. By \eqref{pt:eq:submodset}, Lemma~\ref{pt:lem:diag} ($g_F(A\cap B)\ge|v_0-v_n|$) and Lemma~\ref{pt:lem:tri},
\[
 2g_F(A\cup B)\le2g_F(A)+|v_0-v_n|+|v_n-v_{n+1}|+|v_{n+1}-v_0|-2|v_0-v_n|,
\]
and the induction hypothesis for $A$ gives the claim for $A\cup B=\{v_0,\dots,v_{n+1}\}$.
(c) \emph{Step 1: $g_F(Y)+|s|\le g_F(Y\cup(Y+s))$.} Let $Y_n=\bigcup_{j\le n}(Y+js)$ and $a_n=g_F(Y_n)$. Apply \eqref{pt:eq:submodset} to $A=Y_{n+1}$, $B=Y_{n+1}+s$: $A\cup B=Y_{n+2}$ and $A\cap B\supseteq Y_n+s$, so by Lemmas~\ref{pt:lem:diag} and~\ref{pt:lem:flatconv}, $a_{n+2}+a_n\le2a_{n+1}$. Hence
\[
 a_{n+1}-a_n\le a_1-a_0,\qquad a_n\le a_0+n(a_1-a_0).
\]
Since $Y_n\ni a,a+ns$ for $a\in Y$, $a_n\ge n|s|$. Thus $n|s|\le a_0+n(a_1-a_0)$ for all $n$, i.e.\ $|s|\le a_1-a_0$.
\emph{Step 2.} Starting from $g_F(\{c\})=0$, apply Step 1 to the sets $Z_k=\{c+\sum_{i\in B}s_i:B\subseteq\{1,\dots,k\}\}$, $Z_{k+1}=Z_k\cup(Z_k+s_{k+1})$.
(d) Index the points by $Y\times Y$: the positions $z_{(a,b)}=\frac12a+\frac12(-b)$ are the midpoint of the positions $(a)_{(a,b)}$ and $(-b)_{(a,b)}$, whose sets are $Y$ and $-Y$. Apply Lemma~\ref{pt:lem:flatconv}.
\end{proof}

\begin{lemma}\label{pt:lem:width}
Let $Y\subset\R^2$ be finite with at least two points, and let $v_0,\dots,v_{n-1}$ $(n\ge2)$ be the vertices of $K=\operatorname{conv}Y$ in cyclic order along $\partial K$ (for a segment $K=[v_0,v_1]$, $n=2$), $e_i=v_{i+1}-v_i$ (indices mod $n$). Then for every $\theta$
\[
 \sum_{i<n}|\langle e_i,e_\theta\rangle|=2\bigl(h_Y(\theta)+h_Y(\theta+\pi)\bigr),\qquad \sum_{i<n}|e_i|=2\mathcal P(Y).
\]
\end{lemma}

\begin{proof}
Put $u=e_\theta$, $\alpha=-h_Y(\theta+\pi)=\min_K\langle\cdot,u\rangle$ and $\beta=h_Y(\theta)=\max_K\langle\cdot,u\rangle$. For a segment both sides of the first identity are $2|\langle v_1-v_0,u\rangle|$. Otherwise $K$ has interior points, $\partial K$ is the union of the edges $[v_i,v_{i+1}]$, and $\langle\operatorname{int}K,u\rangle=(\alpha,\beta)$ (an open interval dense in $[\alpha,\beta]$, as $\operatorname{int}K$ is convex, open and dense in $K$).

For $t\in(\alpha,\beta)$ the line $\ell_t=\{\langle\cdot,u\rangle=t\}$ meets $\operatorname{int}K$, so $\ell_t\cap K=[p,q]$ with $p\ne q$ and $\ell_t\cap\partial K=\{p,q\}$: if $x_0\in\ell_t\cap\operatorname{int}K$, every point of $[x_0,p)$ and of $[x_0,q)$ is interior.

For all but finitely many $t$, $t\ne\langle v_i,u\rangle$ for all $i$, and then $\ell_t$ meets $\partial K$ only in relative interiors of edges $[v_i,v_{i+1}]$ with $t$ strictly between $\langle v_i,u\rangle$ and $\langle v_{i+1},u\rangle$, each such edge in exactly one point; so the number of these $i$ is $2$. Hence
\[
 \sum_i|\langle e_i,u\rangle|=\int_\alpha^\beta\#\{i:t\text{ strictly between }\langle v_i,u\rangle,\langle v_{i+1},u\rangle\}\,dt=2(\beta-\alpha).
\]
For the second identity integrate the first over $\theta\in[0,2\pi]$: $\int_0^{2\pi}|\langle e_i,e_\theta\rangle|\,d\theta=4|e_i|$ and $\int_0^{2\pi}(h_Y(\theta)+h_Y(\theta+\pi))\,d\theta=4\mathcal P(Y)$.
\end{proof}

\begin{theorem}\label{pt:thm:diag}
For a flat $F$ and finite nonempty $Y\subset\R^2$, $g_F(Y)=\mathcal P(Y)$; i.e.\ $g_F(y)$ is half the perimeter of $\operatorname{conv}y(V)$ for $y:V\to\R^2$, $V\ne\varnothing$.
\end{theorem}

\begin{proof}
If $|Y|=1$ both sides vanish. Otherwise let $v_i$, $e_i$ be as in Lemma~\ref{pt:lem:width}.
\emph{Upper bound.} By Lemma~\ref{pt:lem:hull}(a),(b) and Lemma~\ref{pt:lem:width}, $g_F(Y)\le g_F(\{v_0,\dots,v_{n-1}\})\le\frac12\sum_i|e_i|=\mathcal P(Y)$ for every finite nonempty $Y$; in particular $g_F(-Y)\le\mathcal P(-Y)=\mathcal P(Y)$.
\emph{Lower bound.} Let $s_i=\frac12e_i$ and $z_B=\sum_{i\in B}s_i$ for $B\subseteq[n]$. Since $\sum_ie_i=0$, for every $\theta$
\[
 \langle z_B,e_\theta\rangle\le\frac12\sum_i\max(0,\langle e_i,e_\theta\rangle)=\frac14\sum_i|\langle e_i,e_\theta\rangle|=\frac12\bigl(h_Y(\theta)+h_Y(\theta+\pi)\bigr)=\max_{a,b\in Y}\Bigl\langle\frac{a-b}2,e_\theta\Bigr\rangle
\]
by Lemma~\ref{pt:lem:width}. By the separation theorem for the compact convex set $\operatorname{conv}\{\frac12(a-b):a,b\in Y\}$, every $z_B$ lies in it. By Lemma~\ref{pt:lem:hull}(c),(a),(d), the upper bound and Lemma~\ref{pt:lem:width},
\[
 \mathcal P(Y)=\sum_i|s_i|\le g_F(\{z_B\}_B)\le g_F\bigl(\{\tfrac12(a-b)\}_{a,b\in Y}\bigr)\le\tfrac12\bigl(g_F(Y)+g_F(-Y)\bigr)\le\tfrac12\bigl(g_F(Y)+\mathcal P(Y)\bigr).
\]
Hence $\mathcal P(Y)\le g_F(Y)$.
\end{proof}


\subsection{The lower rule for a symmetric index}\label{pt:sss:lower}
We prove a lower bound for the value of a tensor of a flat when an index with a transitive symmetry group is recorded at a new position (Proposition~\ref{pt:prop:lower}, Corollary~\ref{pt:cor:lower}); it complements Proposition~\ref{pt:prop:upper}. We use \S\S\ref{pt:sss:tensor}--\ref{pt:sss:flat}. In \cite{abcQ} this is the end of \S29.2.

Throughout, $F$ is a flat, $T:X^V\to\Q$ is a nonzero tensor with one alphabet $X$ at all legs, $u\in V$, $I$ is a finite nonempty set, $c:X\to I$, and $\mathcal G$ is a group acting transitively on $I$ such that
\begin{equation}\label{pt:eq:sym}
 \forall\gamma\in\mathcal G\ \exists r_v:X\to X\ (v\in V):\quad T\bigl((r_v(x_v))_v\bigr)=T(x)\ (x\in X^V),\qquad c(r_u(a))=\gamma\,c(a)\ (a\in X).
\end{equation}
Replacing $\mathcal G$ by its image in the symmetric group of $I$ we may assume $\mathcal G$ finite: the image is transitive on $I$, and \eqref{pt:eq:sym} involves $\gamma$ only through $i\mapsto\gamma i$, so it holds for the image of $\gamma$ with the same $r_v$. For a new leg $o$ with alphabet $I$ and $z\in\R^2$ let $T_\sharp(x,i)=T(x)\mathbf 1[c(x_u)=i]$ on the legs $V\sqcup\{o\}$, and for $y:V\to\R^2$
\[
 f(z)=F(T_\sharp;y\sqcup z),\qquad g_y(z)=g_F(y(V)\cup\{z\}).
\]
By Lemma~\ref{pt:lem:move} (moving the leg $o$; for $g_y$ applied to $\mathrm{Eq}^{V\sqcup\{o\}}_{\{0,1\}}$), $|f(z)-f(z')|\le\log|I|\,|z-z'|$ and $|g_y(z)-g_y(z')|\le|z-z'|$; grouping $o$ with $u$ (by (V4); the letter at $o$ is a function of $x_u$) gives $f(y_u)=F(T;y)$, and $g_y(y_u)=g_F(y)$.

\begin{lemma}\label{pt:lem:perm}
Let $k=|I|$ and $m=\lceil k/2\rceil$. There are $\gamma_j\in\mathcal G$ and $A_j\subseteq I$ $(j<m)$ with $|I\setminus A_j|\le k/2$ such that $i\in A_j\cap A_{j'}$ and $\gamma_ji=\gamma_{j'}i$ imply $j=j'$. If $A\subseteq I$, $|I\setminus A|\le k/2$ and $2^R>k$, there are $h_1,\dots,h_R\in\mathcal G$ with $\bigcup_rh_rA=I$.
\end{lemma}

\begin{proof}
For $\gamma$ uniform in $\mathcal G$ and fixed $i$, $\gamma i$ is uniform on $I$ (transitivity). Choose $\gamma_0,\gamma_1,\dots$ successively: given $\gamma_{j'}$, $A_{j'}$ $(j'<j)$, the expected number of $i\in I$ with $\gamma i=\gamma_{j'}i$ for some $j'<j$ is at most $jk/k=j$; choose $\gamma_j$ with at most $j$ such $i$ and let $A_j$ be the set of the other $i$.

Then $|I\setminus A_j|\le j\le m-1\le k/2$, and the injectivity holds by construction. For the second claim, for $h_1,\dots,h_R$ independent and uniform, $i\notin h_rA$ has probability $|I\setminus A|/k\le1/2$, so the expected number of $i\notin\bigcup_rh_rA$ is at most $k2^{-R}<1$.
\end{proof}

\begin{proposition}\label{pt:prop:lower}
Let $a,p,b\in\R^2$ with $a\in[y_u,p]$, $p\in[y_u,b]$ and $p=\frac12(a+b)$. Then
\[
 f(b)-f(p)\ge\bigl(g_y(p)-g_y(a)\bigr)\log|I| .
\]
\end{proposition}

\begin{proof}
\emph{Step 1: with $k=|I|$ and $2^R>k$, $f(b)-f(p)\ge(g_y(p)-g_y(a))\log k-g_y(p)(\log2+2\log R)$.} Let $\gamma_j$, $A_j$ $(j<m)$ be as in Lemma~\ref{pt:lem:perm}, $J=[m]$, and let $o_1,o_2$ be new legs with alphabet $I$. Let $\Xi$ be the tensor on $V\sqcup\{o_1,o_2\}$ with the alphabets $X\times J$ at $v\in V$ and
\[
 \Xi\bigl((x_v,j_v)_v,i_1,i_2\bigr)=T(x)\,\mathbf 1[j_v=j_u\ (v\in V)]\,\mathbf 1[i_1=c(x_u)]\,\mathbf 1[i_2=\gamma_{j_u}c(x_u)],
\]
and $\Phi(z)=F(\Xi;y\sqcup(o_1\mapsto p)\sqcup(o_2\mapsto z))$. By Lemma~\ref{pt:lem:flatconv}, $2\Phi(p)\le\Phi(a)+\Phi(b)$.

\emph{Bound for $\Phi(p)$.} Group $o_1,o_2$ (both at $p$) into one leg by (V4) and restrict at $u$ to $c(x_u)\in A_{j_u}$. At the grouped leg the letter $(c(x_u),\gamma_{j}c(x_u))$ with $c(x_u)\in A_j$ determines $j$, so the result is equivalent to $\bigoplus_{j\in J}D_j$ with $D_j(x,i)=T_\sharp(x,i)\mathbf 1[i\in A_j]$.

For $j\in J$ choose $h_1,\dots,h_R$ with $\bigcup_rh_rA_j=I$ and a partition $I=\bigsqcup_r\Pi_r$ with $\Pi_r\subseteq h_rA_j$. If $r_v$ are the maps of \eqref{pt:eq:sym} for $h_r^{-1}$, then
\[
 T_\sharp(x,i)\mathbf 1[i\in h_rA_j]=D_j((r_v(x_v))_v,h_r^{-1}i),
\]
so $T_\sharp\mathbf 1[i\in\Pi_r]\preceq D_j$. Since $T_\sharp=\sum_rT_\sharp\mathbf 1[i\in\Pi_r]\ne0$, Lemma~\ref{pt:lem:sum}(a) gives $f(p)\le F(D_j;y\sqcup p)+g_y(p)\log R$; in particular $D_j\ne0$. By Lemma~\ref{pt:lem:label},
\[
 \Phi(p)\ge f(p)+g_y(p)(\log m-\log R).
\]
\emph{Bound for $\Phi(a)$.} Let $\Theta(x,i_1,i_2)=T(x)\mathbf 1[i_1=c(x_u)=i_2]$ on $V\sqcup\{o_1,o_2\}$, and $\theta(z)=F(\Theta;y\sqcup(o_1\mapsto p)\sqcup(o_2\mapsto z))$. Grouping $o_2$ with $u$ (for $z=y_u$) or with $o_1$ (for $z=p$) shows $\theta(y_u)=\theta(p)=f(p)$; $\theta$ is convex (Lemma~\ref{pt:lem:flatconv}), so $\theta(a)\le f(p)$.

With the matrix $\mathbf 1[i'_2=\gamma_{j}i_2]$ at $o_2$ (input letter $(i_2,j)$) we get $\Xi\preceq\Theta\otimes\mathrm{Eq}^{V\cup\{o_2\}}_J$, where the diagonal letter is $j_v$ at $v\in V$. Hence $\Phi(a)\le f(p)+g_y(a)\log m$ by Lemma~\ref{pt:lem:basic}(c) and \eqref{pt:eq:diag}.
\emph{Bound for $\Phi(b)$.} Let $\theta'(z)=F(\Theta;y\sqcup(o_1\mapsto z)\sqcup(o_2\mapsto b))$; grouping $o_1$ with $u$ (for $z=y_u$) or with $o_2$ (for $z=b$) shows $\theta'(y_u)=\theta'(b)=f(b)$; $\theta'$ is convex (Lemma~\ref{pt:lem:flatconv}), so $\theta'(p)\le f(b)$. For $j\in J$ let $s^j_v$ be the maps of \eqref{pt:eq:sym} for $\gamma_j$.

Using at $v\in V$ the matrix $\mathbf 1[j'_v=j_v,\ x_v=s^{j_v}_v(x'_v)]$ (output letter $(x'_v,j'_v)$), at $o_1$ the matrix $\mathbf 1[i'_1=\gamma_j^{-1}i_1]$ (input letter $(i_1,j)$) and the identity at $o_2$, and $T(s^j(x'))=T(x')$, $c(s^j_u(x'_u))=\gamma_jc(x'_u)$, we get $\Xi\preceq\Theta\otimes\mathrm{Eq}^{V\cup\{o_1\}}_J$. Hence $\Phi(b)\le f(b)+g_y(p)\log m$.

Combining, $2f(p)+2g_y(p)(\log m-\log R)\le f(p)+g_y(a)\log m+f(b)+g_y(p)\log m$, i.e.\ $f(b)-f(p)\ge(g_y(p)-g_y(a))\log m-2g_y(p)\log R$. Since $m\le k\le2m$, $g_y(p)\log m\ge g_y(p)(\log k-\log2)$ and $g_y(a)\log m\le g_y(a)\log k$, which gives Step 1.

\emph{Step 2.} For $n\ge1$ apply Step 1 to $T^{\otimes n}$, the indices $c^{(n)}(x)=(c(x(i)))_{i<n}\in I^n$, the group $\mathcal G^n$ (transitive on $I^n$, with \eqref{pt:eq:sym} coordinatewise) and $R=nk$ ($2^{nk}>k^n$). Since $(T^{\otimes n})_\sharp\simeq(T_\sharp)^{\otimes n}$, the values $f$ are multiplied by $n$ (Lemma~\ref{pt:lem:basic}(c)) while $g_y$ is unchanged:
\[
 n(f(b)-f(p))\ge n(g_y(p)-g_y(a))\log k-g_y(p)(\log2+2\log(nk)).
\]
Divide by $n$ and let $n\to\infty$.
\end{proof}

\begin{corollary}\label{pt:cor:lower}
For every $z\in\R^2$, $F(T_\sharp;y\sqcup z)\ge F(T;y)+\bigl(g_F(y(V)\cup\{z\})-g_F(y)\bigr)\log|I|$.
\end{corollary}

\begin{proof}
For $N\ge2$ let $z_i=y_u+\frac iN(z-y_u)$ $(0\le i\le N)$. Proposition~\ref{pt:prop:lower} with $(a,p,b)=(z_{i-1},z_i,z_{i+1})$, summed over $1\le i\le N-1$, gives
\[
 f(z_N)-f(z_1)\ge(g_y(z_{N-1})-g_y(z_0))\log|I|.
\]
Let $N\to\infty$ and use the Lipschitz bounds, $f(y_u)=F(T;y)$ and $g_y(y_u)=g_F(y)$.
\end{proof}


\subsection{Local values and simultaneous congruences}\label{pt:sss:cong}
We attach to a flat $F$ and a prime $\ell$ the local values $\mathrm A_\ell,\mathrm B_\ell,\mathrm F_\ell$ of a tensor with positions (Definition~\ref{pt:def:local}), and we reduce the arithmetic inequality $\sum_\ell\log\ell\,(F-\mathrm F_\ell)\le h+j$ for tensors satisfying a duplication inequality (Theorem~\ref{pt:thm:arith}) to a finite congruence estimate (Proposition~\ref{pt:prop:finite}) for the minimal flat of Proposition~\ref{pm:inp:min}, which is proved in \S\ref{pt:sss:grid} using Proposition~\ref{pt:inp:contr}. We use \S\S\ref{pt:sss:tensor} and~\ref{pt:sss:flat}. In \cite{abcQ} this is \S30.1.

Throughout, $F$ is a flat, $V$ is a finite set of legs, $y:V\to\R^2$, and $\Gamma>0$ with $\Gamma\ge\mathcal P(y(V))$ if $V\ne\varnothing$; by Theorem~\ref{pt:thm:diag}, $\Gamma\ge g_F(y)$. We write $F(T)=F(T;y)$ for tensors $T$ on the legs $V$. For a prime $\ell$ let $\operatorname{ord}_\ell$ be the $\ell$-adic valuation on $\Q$ with $\operatorname{ord}_\ell0=+\infty$, and for $T\ne0$ put $v_\ell(T)=\min_x\operatorname{ord}_\ell T(x)\in\Z$.

For $m\in\Z$ we write $\ell^m\mid T$ if $\operatorname{ord}_\ell T(x)\ge m$ for all $x$, and for integral $T,U$ on the same alphabets and $b\ge0$ we write $T\equiv U\bmod\ell^b$ if $T(x)-U(x)\in\ell^b\Z$ for all $x$. A tensor $S$ is a \emph{relabelling} of $T$ if $S(z)=T((\iota_v(z_v))_v)$ with injective maps $\iota_v$ and $T$ vanishes outside $\prod_v\iota_v(X'_v)$. Then $S\simeq T$ (matrices $\mathbf 1[x_v=\iota_v(z_v)]$ in both directions).

\begin{definition}\label{pt:def:local}
Let $\ell$ be a prime and $T\ne0$ a tensor on the legs $V$. Put
\[
 \begin{gathered}
 \mathrm A_\ell(T)=\inf\Bigl\{\Gamma\log\sum_{j\in J}e^{(F(t_j)-m_j)/\Gamma}\Bigr\},\\
 \mathrm B_\ell(T)=\inf_{n\ge1}\frac{\mathrm A_\ell(T^{\otimes n})}n,\qquad
 \mathrm F_\ell(T)=\inf_Z\bigl\{\mathrm B_\ell(T\otimes Z)-F(Z)\bigr\},
 \end{gathered}
\]
where the first infimum is over finite nonempty $J$, nonzero $t_j$ and $m_j\in\Z$ with $T=\sum_jt_j$ and $\ell^{m_j}\mid t_j$, and the last over the \emph{auxiliary products} $Z=\bigotimes_{i=1}^k\mathrm{Eq}^{S_i}_{\{0,\dots,n_i\}}$ with $k\ge0$, $S_i\subseteq V$, $n_i\ge0$ (for $k=0$, $Z$ is the constant $1$ on one-letter alphabets). The values depend on $(F,y,\Gamma)$.
\end{definition}

The tensor product of two auxiliary products is a relabelling of an auxiliary product (concatenate the lists). An auxiliary product is integral and nonzero, and by Lemma~\ref{pt:lem:basic}(c),(d), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag}, $F'(Z;y)=\sum_i\mathcal P(y(S_i))\log(n_i+1)$ for every flat $F'$ (with $\mathcal P(\varnothing)=0$), independently of $F'$.

\begin{lemma}\label{pt:lem:local}
Let $\ell$ be a prime and $S,T,U\ne0$ tensors on the legs $V$.
\begin{enumerate}
\item[(a)] $-v_\ell(T)\le\mathrm A_\ell(T)\le F(T)-v_\ell(T)$, and $\mathrm A_\ell(S\otimes T)\le\mathrm A_\ell(S)+\mathrm A_\ell(T)$. If $S$ is a relabelling of $T$, then $\mathrm A_\ell(S)=\mathrm A_\ell(T)$.
\item[(b)] $\mathrm B_\ell(T)=\lim_n\mathrm A_\ell(T^{\otimes n})/n$, $-v_\ell(T)\le\mathrm B_\ell(T)\le F(T)-v_\ell(T)$, $\mathrm B_\ell(T^{\otimes n})=n\mathrm B_\ell(T)$, $\mathrm B_\ell(S\otimes T)\le\mathrm B_\ell(S)+\mathrm B_\ell(T)$, and $\mathrm B_\ell$ is invariant under relabelling.
\item[(c)] If $U$ is integral, then $\mathrm B_\ell(U)\le F(U)$ and
\begin{equation}
 F(T\otimes U)-\mathrm B_\ell(T\otimes U)\ge F(T)-\mathrm B_\ell(T).
\end{equation}
\item[(d)] If $T$ is integral, then $\mathrm F_\ell(T)\le F(T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The single summand $t=T$, $m=v_\ell(T)$ gives the upper bound. Let $T=\sum_jt_j$ be admissible in Definition~\ref{pt:def:local}, and $x$ with $\operatorname{ord}_\ell T(x)=v_\ell(T)$. By the ultrametric inequality some $j$ has $m_j\le\operatorname{ord}_\ell t_j(x)\le v_\ell(T)$; by Lemma~\ref{pt:lem:basic}(a),
\[
 \Gamma\log\sum_{j'}e^{(F(t_{j'})-m_{j'})/\Gamma}\ge F(t_j)-m_j\ge-v_\ell(T).
\]
For decompositions $S=\sum_js_j$, $T=\sum_kt_k$ with exponents $m_j,m'_k$ we have $S\otimes T=\sum_{j,k}s_j\otimes t_k$, $s_j\otimes t_k\ne0$, $\ell^{m_j+m'_k}\mid s_j\otimes t_k$ and $F(s_j\otimes t_k)=F(s_j)+F(t_k)$ by (V3), so
\[
 \sum_{j,k}e^{(F(s_j\otimes t_k)-m_j-m'_k)/\Gamma}=\sum_je^{(F(s_j)-m_j)/\Gamma}\cdot\sum_ke^{(F(t_k)-m'_k)/\Gamma}.
\]
Let $S(z)=T((\iota_v(z_v))_v)$ be a relabelling. A decomposition $S=\sum_js_j$ extends by zero to $T=\sum_j\tilde s_j$ with $\tilde s_j\simeq s_j$ and the same $m_j$; thus $\mathrm A_\ell(T)\le\mathrm A_\ell(S)$. Conversely, the restrictions $t_j\circ\iota$ of a decomposition $T=\sum_jt_j$ satisfy $\ell^{m_j}\mid t_j\circ\iota$, $t_j\circ\iota\preceq t_j$ and $\sum_jt_j\circ\iota=S\ne0$; omitting the zero terms decreases the sum, so $\mathrm A_\ell(S)\le\mathrm A_\ell(T)$.
(b) $T^{\otimes(m+n)}$ is a relabelling of $T^{\otimes m}\otimes T^{\otimes n}$, so $a_n=\mathrm A_\ell(T^{\otimes n})$ satisfies $a_{m+n}\le a_m+a_n$ and, by (a) and $v_\ell(T^{\otimes n})=nv_\ell(T)$,
\[
 -nv_\ell(T)\le a_n\le n(F(T)-v_\ell(T)).
\]
By Fekete's lemma $a_n/n\to\inf_na_n/n$; this gives the first two claims, and
\[
 \mathrm B_\ell(T^{\otimes n})=\lim_ma_{mn}/m=n\mathrm B_\ell(T).
\]

Since $(S\otimes T)^{\otimes n}$ is a relabelling of $S^{\otimes n}\otimes T^{\otimes n}$, (a) gives the subadditivity, and the relabelling invariance passes to powers.
(c) $v_\ell(U)\ge0$ gives $\mathrm B_\ell(U)\le F(U)$ by (b). With (V3) and (b),
\[
 F(T\otimes U)-\mathrm B_\ell(T\otimes U)\ge F(T)+F(U)-\mathrm B_\ell(T)-\mathrm B_\ell(U)\ge F(T)-\mathrm B_\ell(T).
\]
(d) Take $k=0$: $T\otimes Z$ is a relabelling of $T$, $F(Z)=0$, and $\mathrm B_\ell(T)\le F(T)$ by (c).
\end{proof}

\begin{lemma}\label{pt:lem:trunc}
Let $T\ne0$ be integral on the legs $V$, $\ell$ a prime and $\varepsilon>0$. There is $n_0$ such that for all $n\ge n_0$ and $\eta>0$ there are an integer $b\ge0$ and an integral $U$ on the alphabets $X_v^n$ with
\[
 b\ge n\bigl(F(T)-\mathrm B_\ell(T)-\varepsilon\bigr)-\eta,\qquad T^{\otimes n}\equiv U\bmod\ell^b,\qquad U\ne0\ \Longrightarrow\ F(U)\le nF(T)-\eta .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{pt:lem:local}(b) there is $n_0$ with $\mathrm A_\ell(T^{\otimes n})<n(\mathrm B_\ell(T)+\varepsilon)$ for $n\ge n_0$. Fix $n\ge n_0$, $\eta>0$ and a decomposition $T^{\otimes n}=\sum_{j\in J}t_j$ with
\[
 \sum_je^{(F(t_j)-m_j)/\Gamma}<e^{n(\mathrm B_\ell(T)+\varepsilon)/\Gamma}.
\]
Put $b_*=n(F(T)-\mathrm B_\ell(T)-\varepsilon)-\eta$. If $b_*\le0$ take $b=0$, $U=0$. Otherwise let $b=\lceil b_*\rceil$ and $R=\sum_{m_j<b_*}t_j$. If $m_j\ge b_*$ then $m_j\ge b$, so $\operatorname{ord}_\ell(T^{\otimes n}-R)(x)\ge b$ and $\operatorname{ord}_\ell R(x)\ge0$ for all $x$. If $R\ne0$, Lemma~\ref{pt:lem:sum}(b) and $F(T^{\otimes n})=nF(T)$ give
\[
 e^{F(R)/\Gamma}\le\sum_{m_j<b_*}e^{F(t_j)/\Gamma}\le e^{b_*/\Gamma}\sum_je^{(F(t_j)-m_j)/\Gamma}<e^{(b_*+n\mathrm B_\ell(T)+n\varepsilon)/\Gamma}=e^{(nF(T)-\eta)/\Gamma}.
\]
Let $d\ge1$ be a common denominator of the entries of $R$ with $\ell\nmid d$, and $M\ge1$ a multiple of $d$ with $M\equiv1\bmod\ell^b$. Then $U=MR$ is integral, $\operatorname{ord}_\ell(U-R)(x)\ge b$, hence
\[
 T^{\otimes n}(x)-U(x)\in\Z\cap\ell^b\Z_{(\ell)}=\ell^b\Z,
\]
and $F(U)=F(R)$ by Lemma~\ref{pt:lem:basic}(b). $R=0 \Longrightarrow U=0$.
\end{proof}

\emph{Orientation and duplication.} Let $\le$ be a total order on $V$. A tensor $T$ on the legs $V$ with alphabets $X_v\times Y_v$ (letters $x_v=(a_v,b_v)$) is \emph{$h$-oriented} ($h\in\R$) if there are $p_v:\prod_u(X_u\times Y_u)\to[0,\infty)$ $(v\in V)$ such that $p_v(x)$ depends only on $a_v$ and on $(x_u)_{u<v}$, and
\begin{equation}\label{pt:eq:orient}
 \sum_{a\in X_v}p_v\bigl(x[v\mapsto(a,b_v)]\bigr)\le1,\qquad |T(x)|\le e^h\prod_{v\in V}p_v(x)\qquad(v\in V,\ x),
\end{equation}
where $x[v\mapsto w]$ replaces the letter at $v$ by $w$. We put $H(T)=\sum_v\log|Y_v|$. For a tensor $T$ on the legs $V$, a finite nonempty set $B$ and $k:B\to\R^2$, the \emph{duplicate} $T^{[B]}$ has the legs $V\times B$, the alphabet $X_v$ at $(v,b)$, the positions $y_v+k_b$, and
\[
 T^{[B]}(z)=\sum_xT(x)\,\mathbf 1\bigl[z_{(v,b)}=x_v\ ((v,b)\in V\times B)\bigr].
\]
For $f_0,c\in\R$ we say that $(T;y)$ satisfies the \emph{duplication inequality with coefficient $c$ above $f_0$} if every flat $F'$ with $F'(T;y)\ge f_0$ satisfies
\begin{equation}\label{pt:eq:dup}
 F'\bigl(T^{[B]};(y_v+k_b)_{(v,b)}\bigr)\ge F'(T;y)+c\,\mathcal P(k(B))
\end{equation}
for all finite nonempty $B$ and $k:B\to\R^2$. If $S$ is a relabelling of $T$ by $(\iota_v)$, then $S^{[B]}$ is the relabelling of $T^{[B]}$ by $(\iota_v)$ at the legs $(v,b)$; and $(S\otimes T)^{[B]}$, $(T^{\otimes n})^{[B]}$ are relabellings of $S^{[B]}\otimes T^{[B]}$, $(T^{[B]})^{\otimes n}$. Since $T\ne0$ implies $T^{[B]}\ne0$, (V3) and Lemma~\ref{pt:lem:basic}(b) show that duplication inequalities are compatible with relabelling, and that $F'((T^{\otimes n})^{[B]})=nF'(T^{[B]})$.

\begin{proposition}[Finite congruence estimate]\label{pt:prop:finite}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min}, $V\ne\varnothing$ totally ordered, $T\ne0$ integral and $h$-oriented with alphabets $X_v\times Y_v$, $y:V\to\R^2$, $\delta>0$ and $c\in\R$ such that $(T;y)$ satisfies the duplication inequality with coefficient $c$ above $F(T;y)-\delta$, and $R\ge1$ an integer with $H(T)\le c+\log R$.

Let $E$ be a finite set of primes, $0<\kappa<1$ and $\eta>0$ with $\mathcal P(y(V))\log4<\kappa\eta$, and for $\ell\in E$ let $b_\ell\ge0$ be integers and $U_\ell$ integral tensors with $T\equiv U_\ell\bmod\ell^{b_\ell}$ and $F(U_\ell;y)\le F(T;y)-\eta$ if $U_\ell\ne0$. Then
\[
 (1-\kappa)\sum_{\ell\in E}b_\ell\log\ell\le h+\log R .
\]
\end{proposition}

Proposition~\ref{pt:prop:finite} is proved in \S\ref{pt:sss:grid} from the Liouville property (b) of Proposition~\ref{pm:inp:min} and Proposition~\ref{pt:prop:boundary}. If all $U_\ell=0$, then $T\equiv0\bmod\ell^{b_\ell}$ $(\ell\in E)$. Since $T$ is integral and $T\ne0$, an entry $T(x)\ne0$ satisfies $\prod_{\ell\in E}\ell^{b_\ell}\mid T(x)$; and $0\le p_v(x)\le\sum_{a\in X_v}p_v(x[v\mapsto(a,b_v)])\le1$ by~\eqref{pt:eq:orient}. Hence
\[
 (1-\kappa)\sum_{\ell\in E}b_\ell\log\ell\le\sum_{\ell\in E}b_\ell\log\ell\le\log|T(x)|\le\log\Bigl(e^h\prod_{v\in V}p_v(x)\Bigr)\le h\le h+\log R .
\]

\begin{proposition}\label{pt:prop:joint}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min}, $V\ne\varnothing$ totally ordered, $T\ne0$ integral and $h$-oriented with alphabets $X_v\times Y_v$, $\delta>0$, $j\ge0$, and suppose that $(T;y)$ satisfies the duplication inequality with coefficient $H(T)-j$ above $F(T;y)-\delta$. Then for every finite set $E$ of primes
\[
 \sum_{\ell\in E}\log\ell\,\bigl(F(T)-\mathrm B_\ell(T)\bigr)\le h+j .
\]
\end{proposition}

\begin{proof}
Fix $0<\kappa<1$ and $\eta=(\mathcal P(y(V))\log4+1)/\kappa$. By Lemma~\ref{pt:lem:trunc} with $\varepsilon=\kappa$ (for the finitely many $\ell\in E$) there is $n_0$ such that for every $n\ge n_0$ there are $b_\ell,U_\ell$ $(\ell\in E)$ with $b_\ell\ge n(F(T)-\mathrm B_\ell(T)-\kappa)-\eta$, $T^{\otimes n}\equiv U_\ell\bmod\ell^{b_\ell}$ and $F(U_\ell)\le nF(T)-\eta$ if $U_\ell\ne0$.

Let $T_n$ be the relabelling of $T^{\otimes n}$ with the alphabets $X_v^n\times Y_v^n$; we transport $U_\ell$ in the same way. Then:
\begin{itemize}
\item $T_n$ is $nh$-oriented with $p^{(n)}_v(x)=\prod_{k<n}p_v(x(k))$, since $\sum_{a\in X_v^n}p^{(n)}_v(x[v\mapsto(a,b_v)])=\prod_k\sum_{a\in X_v}p_v(\cdots)\le1$; and $H(T_n)=nH(T)$.
\item $(T_n;y)$ satisfies the duplication inequality with coefficient $n(H(T)-j)$ above $F(T_n)-\delta$: if $nF'(T)=F'(T_n)\ge nF(T)-\delta$ then $F'(T)\ge F(T)-\delta$, and
\[
 F'(T_n^{[B]})=nF'(T^{[B]})\ge nF'(T)+n(H(T)-j)\mathcal P(k(B)).
\]
\item $R_n=\lceil e^{nj}\rceil$ satisfies $nj\le\log R_n\le nj+\log2$, so $H(T_n)\le n(H(T)-j)+\log R_n$.
\end{itemize}
Proposition~\ref{pt:prop:finite} for $T_n$, with $c=n(H(T)-j)$, $R=R_n$ and $F(T_n)=nF(T)$, gives
\[
 (1-\kappa)\sum_{\ell\in E}\log\ell\,\bigl(n(F(T)-\mathrm B_\ell(T)-\kappa)-\eta\bigr)\le(1-\kappa)\sum_{\ell\in E}b_\ell\log\ell\le nh+nj+\log2\qquad(n\ge n_0).
\]
Dividing by $n$ and letting $n\to\infty$ gives $(1-\kappa)\sum_\ell\log\ell\,(F(T)-\mathrm B_\ell(T)-\kappa)\le h+j$; let $\kappa\downarrow0$.
\end{proof}

\begin{lemma}\label{pt:lem:orient}
Let $V\ne\varnothing$ be totally ordered.
\begin{enumerate}
\item[(a)] Let $O,O'$ be $h$- and $h'$-oriented with alphabets $X_v\times Y_v$, $X'_v\times Y'_v$. The relabelling of $O\otimes O'$ with the alphabets $(X_v\times X'_v)\times(Y_v\times Y'_v)$ is $(h+h')$-oriented, with $H=H(O)+H(O')$.
\item[(b)] Every auxiliary product $Z$ has an oriented relabelling $Z^\circ$ with $h=0$ such that $F'((Z^\circ)^{[B]})=F'(Z^\circ)+H(Z^\circ)\mathcal P(k(B))$ for every flat $F'$, all $B$ and $k$.
\item[(c)] Let $T\ne0$ be integral on the legs $V$, $t=\min V$, $A\subseteq X_t$ with $T(x)\ne0\Rightarrow x_t\in A$, and $h\in\R$ with $\sum_{x:x_t=a}|T(x)|\le e^h$ for all $a\in X_t$. Then $T$ has an $h$-oriented relabelling $T^\circ$ with $H(T^\circ)=\log|A|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $p_v\cdot p'_v$; the sum over $(a,a')\in X_v\times X'_v$ factorizes.
(b) It suffices to treat $Z=\mathrm{Eq}^S_M$ with $M=\{0,\dots,n\}$. Indeed, let $Z=\bigotimes_{i=1}^{s}Z_i$ with factors $Z_i$ of this form having relabellings $Z_i^\circ$ as claimed, and let $Z^\circ$ be the relabelling of $\bigotimes_iZ_i^\circ$ of (a); it is $0$-oriented with $H(Z^\circ)=\sum_iH(Z_i^\circ)$.

As $(Z^\circ)^{[B]}$ is a relabelling of $\bigotimes_i(Z_i^\circ)^{[B]}$ (paragraph before Proposition~\ref{pt:prop:finite}) and all these tensors are nonzero, (V3) and Lemma~\ref{pt:lem:basic}(b) give
\[
 F'\bigl((Z^\circ)^{[B]}\bigr)=\sum_iF'\bigl((Z_i^\circ)^{[B]}\bigr)=\sum_i\bigl(F'(Z_i^\circ)+H(Z_i^\circ)\mathcal P(k(B))\bigr)=F'(Z^\circ)+H(Z^\circ)\mathcal P(k(B)).
\]
For $s=0$, the empty product is $0$-oriented with one-letter alphabets and $H=0$. If $S\ne\varnothing$ let $s=\min S$; put $(X_v,Y_v)=(\{*\},M)$ for $v=s$ and $v\notin S$, $(X_v,Y_v)=(M,\{*\})$ for $v\in S\setminus\{s\}$, $p_v(x)=\mathbf 1[a_v=b_s]$ for $v\in S\setminus\{s\}$ and $p_v=1$ otherwise. Then
\[
 |Z(x)|=\prod_vp_v(x),\qquad H=(1+|V\setminus S|)\log(n+1).
\]

If $S=\varnothing$ let all letters be $Y$-letters, $p_v=1$, $H=|V|\log(n+1)$. Now $Z^{[B]}$ is the indicator that the letters agree on $S\times B$ and on each $\{v\}\times B$ $(v\notin S)$. By Lemma~\ref{pt:lem:basic}(d),~\eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag},
\[
 F'(Z^{[B]})=\log(n+1)\Bigl(\mathcal P\bigl(y(S)+k(B)\bigr)+\sum_{v\notin S}\mathcal P\bigl(y_v+k(B)\bigr)\Bigr)=F'(Z)+H\,\mathcal P(k(B)),
\]
since $h_{Y+K}=h_Y+h_K$ gives
\[
 \begin{gathered}
 \mathcal P(Y+K)=\mathcal P(Y)+\mathcal P(K),\qquad \mathcal P(\{a\})=0,\\
 F'(Z)=\mathcal P(y(S))\log(n+1).
 \end{gathered}
\]
(c) Let $V=\{t=v_0<v_1<\dots<v_r\}$. Put $(X^\circ_t,Y^\circ_t)=(\{*\},A)$ and $(X^\circ_{v},Y^\circ_{v})=(X_v,\{*\})$ for $v\ne t$, and $T^\circ$ the restriction of $T$; it is a relabelling. For $a\in A$ and $0\le i\le r$ let
\[
 M_i(a;x_{v_1},\dots,x_{v_i})=e^{-h}\sum_{x_{v_{i+1}},\dots,x_{v_r}}|T(a,x_{v_1},\dots,x_{v_r})|\quad(i\ge1),\qquad M_0=1,
\]
$p_{v_i}=M_i/M_{i-1}$ if $M_{i-1}\ne0$ and $p_{v_i}=0$ otherwise $(i\ge1)$, and $p_t=1$. Then $p_{v_i}$ depends on $b_t=a$ and $x_{v_1},\dots,x_{v_i}$, and $\sum_{x_{v_i}}p_{v_i}\le1$ since $\sum_{x_{v_1}}M_1\le1$ and $\sum_{x_{v_i}}M_i=M_{i-1}$ $(i\ge2)$. If $r\ge1$ and all $M_{i-1}\ne0$, then $\prod_vp_v=M_r=e^{-h}|T|$; if some $M_{i-1}=0$, then $M_r=0$; for $r=0$, $|T(x)|\le e^h$ is the hypothesis. Thus~\eqref{pt:eq:orient} holds.
\end{proof}

\begin{theorem}\label{pt:thm:arith}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min}, $T\ne0$ integral on the legs $V$, $t\in V$, $A\subseteq X_t$ with $T(x)\ne0\Rightarrow x_t\in A$, $h\in\R$ with $\sum_{x:x_t=a}|T(x)|\le e^h$ $(a\in X_t)$, $\delta>0$, $j\ge0$, and suppose that $(T;y)$ satisfies the duplication inequality with coefficient $\log|A|-j$ above $F(T;y)-\delta$. Then for every finite set $E$ of primes
\[
 \sum_{\ell\in E}\log\ell\,\bigl(F(T)-\mathrm F_\ell(T)\bigr)\le h+j .
\]
\end{theorem}

\begin{proof}
Order $V$ with $t=\min V$ and let $T^\circ$ be as in Lemma~\ref{pt:lem:orient}(c). Let $s_\ell>\mathrm F_\ell(T)$ $(\ell\in E)$, and choose auxiliary products $Z_\ell$ with $\mathrm B_\ell(T\otimes Z_\ell)-F(Z_\ell)<s_\ell$.

Let $W$ be the relabelling of $\bigotimes_{\ell\in E}Z_\ell$ by an auxiliary product, $W^\circ$ as in Lemma~\ref{pt:lem:orient}(b), and $O$ the oriented relabelling of $T^\circ\otimes W^\circ$ of Lemma~\ref{pt:lem:orient}(a): $O$ is $h$-oriented with $H(O)=\log|A|+H(W^\circ)$.

Since $F'(W)=F(W)$ for every flat $F'$, $F'(O)\ge F(O)-\delta$ implies $F'(T)\ge F(T)-\delta$, and then
\[
 \begin{aligned}
 F'(O^{[B]})&=F'(T^{[B]})+F'(W^{[B]})\ge F'(T)+(\log|A|-j)\mathcal P(k(B))+F'(W)+H(W^\circ)\mathcal P(k(B))\\
 &=F'(O)+(H(O)-j)\mathcal P(k(B)).
 \end{aligned}
\]
Proposition~\ref{pt:prop:joint} applies to $O$. By Lemma~\ref{pt:lem:local}(b),(c) (with $U=\bigotimes_{\ell'\ne\ell}Z_{\ell'}$) and (V3),
\[
 F(O)-\mathrm B_\ell(O)\ge F(T\otimes Z_\ell)-\mathrm B_\ell(T\otimes Z_\ell)>F(T)-s_\ell ,
\]
so $\sum_{\ell\in E}\log\ell\,(F(T)-s_\ell)\le h+j$. Since $\log\ell>0$, this shows $\mathrm F_\ell(T)>-\infty$, and letting $s_\ell\downarrow\mathrm F_\ell(T)$ proves the claim.
\end{proof}

\begin{corollary}\label{pt:cor:aux}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min} and $V\ne\varnothing$. Then $\mathrm B_\ell(Z)=F(Z)$ for every prime $\ell$ and every auxiliary product $Z$.
\end{corollary}

\begin{proof}
$\mathrm B_\ell(Z)\le F(Z)$ by Lemma~\ref{pt:lem:local}(c). Fix a total order on $V$ and let $Z^\circ$ be as in Lemma~\ref{pt:lem:orient}(b); it is $0$-oriented and satisfies the duplication inequality with coefficient $H(Z^\circ)$ above every value. Proposition~\ref{pt:prop:joint} with $h=j=0$ and $E=\{\ell\}$ gives $\log\ell\,(F(Z)-\mathrm B_\ell(Z))\le0$.
\end{proof}


\subsection{The grid argument}\label{pt:sss:grid}
We prove Proposition~\ref{pt:prop:finite} from the Liouville property (b) of Proposition~\ref{pm:inp:min} and a lower bound for contracted grids of copies of a tensor (Proposition~\ref{pt:prop:boundary}), which is the subject of \cite[\S\S31.1--31.6]{abcQ}. We use the notation of \S\ref{pt:sss:cong}. In \cite{abcQ} this is \S30.2.

\emph{Grids.} Let $V$ be a finite nonempty set, $d=|V|$, $T\ne0$ a tensor on the legs $V$ with alphabets $X_v\times Y_v$, $m\ge1$ and $R\ge1$ integers. Put
\[
 \begin{gathered}
 \mathcal T=\{0,\dots,m\}^V,\qquad \mathcal Q=\{0,\dots,m-1\}^V,\qquad B=|\mathcal T|=(m+1)^d,\\
 t(q,v)=q+\mathbf 1-e_v\in\mathcal T\qquad(q\in\mathcal Q,\ v\in V),
 \end{gathered}
\]
where $e_v$ is the unit vector. For fixed $v$ the map $q\mapsto t(q,v)$ is injective; let $\partial=\{(t,v)\in\mathcal T\times V:\ t\ne t(q,v)\ (q\in\mathcal Q)\}$. Then
\begin{equation}\label{pt:eq:bdry}
 1\le|\partial|=d\bigl((m+1)^d-m^d\bigr)\le d^2B/(m+1).
\end{equation}
The \emph{grid tensor} $D=D_{T,m,R}$ has node variables $z_q\in Z=(\prod_vX_v)\times[R]$, $w_q\in W=\prod_vY_v$ $(q\in\mathcal Q)$ and letters $x_{(t,v)}\in X_v\times Y_v$ at the legs $(t,v)\in\partial$:
\[
 D(z,w;x)=\prod_{t\in\mathcal T}T\bigl((\xi_{t,v})_{v\in V}\bigr),\qquad \xi_{t,v}=\begin{cases}\bigl(z_q(v),w_q(v)\bigr)&t=t(q,v),\\ x_{(t,v)}&(t,v)\in\partial,\end{cases}
\]
where $z_q(v)\in X_v$ is the $v$-component of the first factor of $z_q$. For $\nu\ge1$, $D^{\otimes\nu}$ is defined in the same way with the node alphabets $Z^\nu,W^\nu$ and the alphabets $(X_v\times Y_v)^\nu$ at $\partial$. For $u_q:Z^\nu\to W^\nu$ and $\theta_q:Z^\nu\to\{0,1\}$ $(q\in\mathcal Q)$ the \emph{contraction} is the tensor on the legs $\partial$
\[
 C_{u,\theta}(D^{\otimes\nu})(x)=\sum_{z\in(Z^\nu)^{\mathcal Q}}\prod_q\theta_q(z_q)\,D^{\otimes\nu}\bigl(z,(u_q(z_q))_q;x\bigr),
\]
with the positions $p_{(t,v)}=\sum_ut_uy_u+y_v$ for $y:V\to\R^2$. The tensor product of contractions of $D^{\otimes\nu}$ and $D^{\otimes\nu'}$ is a relabelling of a contraction of $D^{\otimes(\nu+\nu')}$ (concatenate the copies, apply $u,u'$ on their blocks and multiply the multipliers). The legs $(t(q,v),v)$ $(v\in V)$ of the $d$ translated copies of $T$ lie at the common point $r_q=\sum_u(q_u+1)y_u$ (the \emph{node} $q$).

\begin{proposition}[Boundary estimate]\label{pt:prop:boundary}
Let $F'$ be a flat, $V\ne\varnothing$, $T\ne0$ with alphabets $X_v\times Y_v$, $y:V\to\R^2$ and $c\in\R$ such that $F'(T^{[B]};(y_v+k_b)_{(v,b)})\ge F'(T;y)+c\,\mathcal P(k(B))$ for all finite nonempty $B$ and $k:B\to\R^2$. Let $R\ge1$ be an integer with $H(T)\le c+\log R$, $m\ge1$ and $\varepsilon>0$. Then there are $\nu\ge1$, $u$, and $\theta$ with values in $\{0,1\}$, such that $A=C_{u,\theta}(D_{T,m,R}^{\otimes\nu})\ne0$ and
\[
 F'(A;p)\ge\nu\bigl((m+1)^{|V|}F'(T;y)-\varepsilon\bigr).
\]
\end{proposition}

Proposition~\ref{pt:prop:boundary} is proved in \S\ref{pt:sss:node}; in \cite{abcQ} it is the boundary estimate for the grid, stated in \S30.2 and proved in \S\S31.1--31.6.

\begin{lemma}\label{pt:lem:flatcpt}
For every flat $F'$ and tensor with positions $(T;y)$ with $T\ne0$, $0\le F'(T;y)\le\mathcal P(y(V))\log|\{x:T(x)\ne0\}|$. The set of flats, and the set of homogeneous flats, are compact.
\end{lemma}

\begin{proof}
$T=\sum_{T(x)\ne0}T(x)\mathbf 1_x$ and $T(x)\mathbf 1_x\simeq\mathbf 1$ on one-letter alphabets, so Lemma~\ref{pt:lem:sum}(a) with $s=0$ and Theorem~\ref{pt:thm:diag} give the bound. Hence the flats lie in a product of compact intervals. A pointwise limit of flats along a filter is a tensor valuation by Lemma~\ref{pt:lem:pull}(b), with $d=|\cdot|$ and, if all are homogeneous, homogeneous. By Tychonoff's theorem both sets are compact.
\end{proof}

\begin{lemma}\label{pt:lem:height}
Let $V$ be totally ordered, $T\ne0$ integral and $h$-oriented, and $A=C_{u,\theta}(D_{T,m,R}^{\otimes\nu})$ with $\theta$ valued in $\{0,1\}$. Then $A$ is integral and $|A(x)|\le e^{\nu B(h+\log R)}$ for all $x$.
\end{lemma}

\begin{proof}
Number $V=\{v_1<\dots<v_d\}$ and put $\varphi(q)=\sum_ii\,q_{v_i}$. Fix $x$ and bound $\prod_q\theta_q\le1$ and each factor $|T(\xi)|\le e^h\prod_vp_v(\xi)$; the factors $p_v\le1$ at legs in $\partial$ are bounded by $1$.

The remaining factors are $p_v(\xi^{(i)}_{t(q,v)})$, $q\in\mathcal Q$, $v\in V$, $i\le\nu$. Such a factor depends on $z_q$ only through the $X_v$-letter $z_q(i)(v)$, and on the letters of the legs $(t(q,v),v')$, $v'<v$, which lie in $\partial$ or at the node $q'=q+e_{v'}-e_v$ with $\varphi(q')<\varphi(q)$; the letters at $q'$ are functions of $z_{q'}$.

Sum over $z_q$ in decreasing order of $\varphi$. Each step contributes at most
\[
 R^\nu\prod_{i,v}\sum_{a\in X_v}p_v(\cdots a\cdots)\le R^\nu .
\]
Consequently
\[
 |A(x)|\le e^{h\nu B}R^{\nu m^d}\le e^{\nu B(h+\log R)}.
\]
\end{proof}

\begin{lemma}\label{pt:lem:retain}
Let $F$ be a flat, $T\ne0$ integral, $T=U+E$ with $U$ integral, $\ell^b\mid E$ $(b\ge0)$, $f=F(T;y)$, $F(U;y)\le f-\eta$ if $U\ne0$ $(\eta>0)$, $\Gamma_0=\mathcal P(y(V))$, $\Gamma_\partial=\mathcal P(p(\partial))$, $0<\kappa<1$ and $A=C_{u,\theta}(D_{T,m,R}^{\otimes k})$ with $\theta$ valued in $\{0,1\}$. There is an integral $A'$ with $A\equiv A'\bmod\ell^{b\lfloor(1-\kappa)kB\rfloor}$, $|A'(x)|\le e^{kH_1}$ with $H_1=m^d\log(R\prod_v|X_v|)+B\log(2\max(1,\|U\|_\infty,\|E\|_\infty))$, and, if $A'\ne0$,
\begin{equation}\label{pt:eq:retain}
 F(A';p)\le kB\bigl(f+\Gamma_0\log4-\kappa\eta\bigr)+\Gamma_\partial B\log(k+1).
\end{equation}
\end{lemma}

\begin{proof}
Expanding each of the $kB$ factors $T=U+E$ of $D^{\otimes k}$ writes $A=\sum_\sigma A_\sigma$ over $\sigma:\mathcal T\times[k]\to\{U,E\}$, where $A_\sigma$ is the contraction of the grid product with the factor $\sigma(t,i)$ at the copy $i$ of the site $t$. Let $A'=\sum_{\#\sigma^{-1}(U)\ge\kappa kB}A_\sigma$. An omitted $\sigma$ has more than $(1-\kappa)kB$, hence at least $\lfloor(1-\kappa)kB\rfloor$ factors $E$, and $\theta$ is integral; this gives the congruence.

Each entry of $A'$ is a sum of at most $(R\prod_v|X_v|)^{km^d}2^{kB}$ products of $kB$ entries of $U$ or $E$, which gives the entry bound.

For $0\le i\le k$ let $Q^{(i)}=\sum_\tau\bigotimes_{j\le k}\tau(j)$ over $\tau:[k]\to\{U,E\}$ with $|\tau^{-1}(U)|=i$, a tensor on the legs $V$ with alphabets $(X_v\times Y_v)^k$. If $E\ne0$ then $F(E;y)\le f+\Gamma_0\log2$ by (V5) and Theorem~\ref{pt:thm:diag}, since $E=T+(-U)$. By (V3) and Lemma~\ref{pt:lem:sum}(a), if $Q^{(i)}\ne0$,
\[
 F(Q^{(i)};y)\le i(f-\eta)+(k-i)(f+\Gamma_0\log2)+\Gamma_0\log\tbinom ki\le k(f+\Gamma_0\log4)-i\eta .
\]
For $\iota=(i_t)_{t\in\mathcal T}\in\{0,\dots,k\}^{\mathcal T}$ let $A'_\iota=\sum_\sigma A_\sigma$ over $\sigma$ with $|\{j:\sigma(t,j)=U\}|=i_t$ for all $t$. Then $A'_\iota$ is obtained from the product of the tensors $Q^{(i_t)}$ at the translated positions $y+\sum_ut_uy_u$ (disjoint legs) by grouping the $d$ legs at each node $q$ and applying the covector
\[
 \lambda_q(\xi)=\sum\nolimits_{z_q}\theta_q(z_q)\,\mathbf 1\bigl[\xi=\bigl((z_q(i)(v),u_q(z_q)(i)(v))_{i\le k}\bigr)_{v\in V}\bigr]
\]
to the grouped leg. By (V4), (V2), Lemma~\ref{pt:lem:basic}(d) and Lemma~\ref{pt:lem:flatconv}, if $A'_\iota\ne0$ then
\[
 F(A'_\iota;p)\le\sum_tF(Q^{(i_t)};y)\le kB(f+\Gamma_0\log4)-\eta\sum_ti_t .
\]
Now $A'=\sum_{\sum_ti_t\ge\kappa kB}A'_\iota$ has at most $(k+1)^B$ terms, and Lemma~\ref{pt:lem:sum}(a) with $g_F(p)=\Gamma_\partial$ gives~\eqref{pt:eq:retain}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pt:prop:finite}]
Let the data be as in Proposition~\ref{pt:prop:finite}; put $f=F(T;y)$, $\Gamma_0=\mathcal P(y(V))$, $\Sigma=\sum_{\ell\in E}b_\ell\log\ell\ge0$ and $\gamma=(1-\kappa)\Sigma-h-\log R$, and suppose $\gamma>0$. If all $U_\ell=0$ then $\Sigma\le h$ by the remark after Proposition~\ref{pt:prop:finite}, so $\gamma\le-\kappa\Sigma-\log R\le0$. Hence some $U_\ell\ne0$, and $f\ge F(U_\ell)+\eta\ge\eta$.

Choose $0<\varepsilon\le\delta$ with $8\varepsilon\le\kappa\eta-\Gamma_0\log4$; then $f\ge\eta\ge8\varepsilon$.

\emph{Step 1 (neighbourhood).} There are a finite list $\mathcal L$ of tensors with positions with positions in the closed unit disc and $\delta_0>0$ such that $\mathcal K_0=\{F'\in\mathcal K:F'(l)\le F(l)+\delta_0\ (l\in\mathcal L)\}$ satisfies $F'(T;y)>f-\varepsilon$ for $F'\in\mathcal K_0$. Indeed $\mathcal K_1=\{F'\in\mathcal K:F'(T;y)\le f-\varepsilon\}$ is compact by Lemma~\ref{pt:lem:flatcpt}.

If $F'\in\mathcal K_1$ then $F'\ne F$, so $F'\not\le F$ by Proposition~\ref{pm:inp:min}(a): there is $(S;z)$ with $F'(S;z)>F(S;z)$; with $\mu=\max(1,\max_u|z_u|)$ and $l=(S;z/\mu)$, homogeneity gives $\delta_{F'}:=F'(l)-F(l)>0$.

The open sets $\{F'':F''(l)>F(l)+\delta_{F'}/2\}$ cover $\mathcal K_1$; take a finite subcover, $\mathcal L$ the corresponding $l$, and $\delta_0$ the least $\delta_{F'}/2$ ($\mathcal L=\varnothing$, $\delta_0=1$ if $\mathcal K_1=\varnothing$). Then $\mathcal K_0\cap\mathcal K_1=\varnothing$.

\emph{Step 2 (parameters).} Put $D_0=1+\sum_v|y_v|$, $C_1=1+\sum_v\log|X_v\times Y_v|$, $\lambda=\varepsilon/(d^2D_0C_1)$, and let $C_0\ge0$ be a constant for which Proposition~\ref{pm:inp:min}(b) holds with $(\mathcal L,\delta_0,\lambda)$ (increasing $C$ preserves the property). Only now choose $m\ge1$ with $(m+1)\gamma\ge C_0d^2C_1+\Sigma$, and put $B=(m+1)^d$, $t_0=1/((m+1)D_0)$, $\Gamma_\partial=\mathcal P(p(\partial))$.

\emph{Step 3 (boundary tensors).} For $F'\in\mathcal K_0$, $F'(T;y)\ge f-\delta$, so $(T;y)$ satisfies the duplication inequality for $F'$ with coefficient $c$, and Proposition~\ref{pt:prop:boundary} with $\varepsilon/2$ gives $\nu_{F'}$ and $A_{F'}$ with $F'(A_{F'};p)\ge\nu_{F'}(BF'(T;y)-\varepsilon/2)>\nu_{F'}B(f-2\varepsilon)$.

Since $F''\mapsto F''(A_{F'};p)$ is continuous and $\mathcal K_0$ is compact and contains $F$, there are $A_1,\dots,A_r$ $(r\ge1)$ at powers $\nu_1,\dots,\nu_r$ such that every $F''\in\mathcal K_0$ satisfies $F''(A_i;p)>\nu_iB(f-2\varepsilon)$ for some $i$.

Let $\nu$ be a common multiple of the $\nu_i$ with $\nu\ge r$ and $\Gamma_\partial\log(k+1)\le\varepsilon k$ for $k\ge\nu$, and replace $A_i$ by a relabelling of $A_i^{\otimes\nu/\nu_i}$; these are nonzero contractions of $D^{\otimes\nu}$ with $\{0,1\}$-valued multipliers, and $F''(A_i;p)>\nu B(f-2\varepsilon)$ for some $i$.

\emph{Step 4 (the test tensor).} Let $P=\bigoplus_{i\le r}A_i$ with the positions $t_0p$, $|t_0p_{(t,v)}|\le1$. By Lemma~\ref{pt:lem:dsum} and homogeneity, $v_0:=t_0\nu B(f-2\varepsilon)\le F''(P;t_0p)$ for $F''\in\mathcal K_0$. The alphabet at $(t,v)\in\partial$ has $\log(r|X_v\times Y_v|^\nu)\le\nu C_1$ (as $\log r\le\nu$), so $N_0=|\partial|\nu C_1\ge1$ bounds the sum of their logarithms, and $\lambda N_0\le t_0\nu B\varepsilon$ by~\eqref{pt:eq:bdry}.

For $n\ge1$, $P^{\otimes n}$ is a relabelling of $\bigoplus_{\mathbf i}A_{i_1}\otimes\dots\otimes A_{i_n}$ over $\mathbf i\in[r]^n$, and each summand is a contraction of $D^{\otimes n\nu}$. For $\ell\in E$ let $P_\ell$ be the direct sum of the tensors $A'$ of Lemma~\ref{pt:lem:retain} (with $k=n\nu$, $U=U_\ell$, $E=T-U_\ell$, $b=b_\ell$) for these summands.

Transported to the alphabets of $P^{\otimes n}$, $P_\ell$ is integral, $|P_\ell|\le e^{n\nu H_1}$ with $H_1$ independent of $n$, $P^{\otimes n}\equiv P_\ell\bmod\ell^{d_\ell}$ with $d_\ell=b_\ell\lfloor(1-\kappa)n\nu B\rfloor$, and if $P_\ell\ne0$ then by Lemma~\ref{pt:lem:sum}(a) (for the block embeddings, which are relabellings of the tensors $A'$), \eqref{pt:eq:retain}, homogeneity and the choice of $\nu$,
\[
 F(P_\ell;t_0p)\le t_0\bigl(n\nu B(f+\Gamma_0\log4-\kappa\eta)+\Gamma_\partial B\log(n\nu+1)+\Gamma_\partial n\log r\bigr)\le ns_0,\qquad s_0=t_0\nu B(f-6\varepsilon),
\]
using $\Gamma_0\log4-\kappa\eta\le-8\varepsilon$, $\Gamma_\partial\log(n\nu+1)\le\varepsilon n\nu$ and $\Gamma_\partial\log r\le\Gamma_\partial\log(\nu+1)\le\varepsilon\nu$.

\emph{Step 5 (contradiction).} By Lemma~\ref{pt:lem:height}, $\log\|P^{\otimes n}\|_\infty\le n\nu B(h+\log R)$. Since $N_0\le d^2B\nu C_1/(m+1)$, $C_0\ge0$ and $n\nu B/(m+1)\ge1$, the choice of $m$ gives $n\nu B\gamma\ge C_0N_0n+\Sigma$, hence
\[
 \log\|P^{\otimes n}\|_\infty+C_0N_0n\le n\nu B(h+\log R)+C_0N_0n\le(1-\kappa)n\nu B\Sigma-\Sigma\le\sum_{\ell\in E}d_\ell\log\ell\qquad(n\ge1).
\]
Proposition~\ref{pm:inp:min}(b) (with $x=(P;t_0p)$, $N=N_0$, its $\nu$ equal to $v_0$, $s=s_0$, $H=\nu H_1$, $Y_\ell=P_\ell$) gives $v_0-\lambda N_0\le\max(s_0,0)$, i.e.\ $t_0\nu B(f-3\varepsilon)\le t_0\nu B(f-6\varepsilon)$, as $f\ge8\varepsilon$. This contradiction proves $\gamma\le0$.
\end{proof}


\subsection{Reduction of the boundary estimate to contractions at nodes}\label{pt:sss:node}
We deduce Proposition~\ref{pt:prop:boundary} from a lower bound for contractions of general tensors with nodes (Proposition~\ref{pt:inp:contr}, proved in \S\ref{ct:sss:contr}). We use \S\S\ref{pt:sss:tensor}, \ref{pt:sss:flat} and the notation of \S\ref{pt:sss:grid}. In \cite{abcQ} this is \S31.1.

\emph{Tensors with nodes.} Let $\mathcal Q$, $Z$, $W$ be finite sets and $V'$ a finite set of legs with alphabets $X_s$. A \emph{tensor with nodes} is a function $D(z,w;x)$ of $z\in Z^{\mathcal Q}$, $w\in W^{\mathcal Q}$ and $x\in\prod_sX_s$ with rational values. Its powers $D^{\otimes\nu}$ (node alphabets $Z^\nu,W^\nu$) and contractions $C_{u,\theta}(D^{\otimes\nu})$, tensors on the legs $V'$, are defined as in \S\ref{pt:sss:grid}.

For a finite set $\mathcal A$ and a surjection $\psi:\mathcal A\to\mathcal Q$ let $D[\psi]$ be the tensor on the legs $V'\sqcup\mathcal A$, with the alphabet $Z\times W$ at $a\in\mathcal A$, given by
\[
 D[\psi]\bigl(x,(\zeta_a)_{a\in\mathcal A}\bigr)=\sum_{z,w}\mathbf 1\bigl[\zeta_a=(z_{\psi(a)},w_{\psi(a)})\ (a\in\mathcal A)\bigr]\,D(z,w;x)
\]
(the node letters are recorded at the legs $a$). The grid tensor $D_{T,m,R}$ is a tensor with nodes with $V'=\partial$.

\begin{proposition}[Contraction at nodes]\label{pt:inp:contr}
Let $F$ be a flat, $D\ne0$ a tensor with nodes as above with $V'\ne\varnothing$, $y:V'\to\R^2$ and $s\in\R$ such that
\[
 F\bigl(D[\psi];y\sqcup\pi\bigr)\ge s+\log|W|\sum_{q\in\mathcal Q}\mathcal P\bigl(\pi(\psi^{-1}(q))\bigr)
\]
for all finite sets $\mathcal A$, surjections $\psi:\mathcal A\to\mathcal Q$ and $\pi:\mathcal A\to\R^2$. Then for every $\varepsilon>0$ there are $\nu\ge1$, $u_q:Z^\nu\to W^\nu$ and $\theta_q:Z^\nu\to\{0,1\}$ $(q\in\mathcal Q)$ with $C_{u,\theta}(D^{\otimes\nu})\ne0$ and $F(C_{u,\theta}(D^{\otimes\nu});y)\ge\nu(s-\varepsilon)$.
\end{proposition}

\begin{proof}
Proved in \S\ref{ct:sss:contr}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pt:prop:boundary}]
Let $D=D_{T,m,R}$, $s=BF'(T;y)$; then $V'=\partial\ne\varnothing$, and $D\ne0$, since a letter $\xi$ with $T(\xi)\ne0$ placed at every site (with any index in $[R]$) gives $D(z,w;x)=T(\xi)^B$. By Proposition~\ref{pt:inp:contr} it suffices to show, for finite $\mathcal A$, surjective $\psi:\mathcal A\to\mathcal Q$, $\pi:\mathcal A\to\R^2$ and $P_q=\pi(\psi^{-1}(q))$,
\begin{equation}\label{pt:eq:show}
 F'\bigl(D[\psi];p\sqcup\pi\bigr)\ge BF'(T;y)+(c+\log R)\sum_q\mathcal P(P_q),
\end{equation}
since $\log|W|=H(T)\le c+\log R$ and $\mathcal P\ge0$.

Let $\mathfrak A=\prod_q\psi^{-1}(q)\ne\varnothing$ (choice functions $\alpha$, $\alpha_q\in\psi^{-1}(q)$). Let $S$ be the tensor on the disjoint legs $(t,v,\alpha)\in\mathcal T\times V\times\mathfrak A$ and $a\in\mathcal A$,
\[
 S(\xi,r)=\prod_{t\in\mathcal T}T^{[\mathfrak A]}\bigl((\xi_{t,v,\alpha})_{v,\alpha}\bigr)\cdot\prod_{q\in\mathcal Q}\mathbf 1\bigl[r_a=r_{a'}\ (a,a'\in\psi^{-1}(q))\bigr],\qquad \xi_{t,v,\alpha}\in X_v\times Y_v,\ r_a\in[R],
\]
with the positions $\pi(\alpha_q)$ at $(t(q,v),v,\alpha)$, $p_{(t,v)}$ at $(t,v,\alpha)$ for $(t,v)\in\partial$, and $\pi(a)$ at $a$. Let $h$ map $(t(q,v),v,\alpha)\mapsto\alpha_q\in\mathcal A$, $(t,v,\alpha)\mapsto(t,v)$ for $(t,v)\in\partial$, and $a\mapsto a$; it preserves the positions. Define matrices at the legs of $D[\psi]$ by
\[
 \begin{gathered}
 M_{(t,v)}\bigl((\xi_\alpha)_\alpha,x\bigr)=\prod_\alpha\mathbf 1[\xi_\alpha=x],\\
 M_a\bigl(((\xi_{t(q,v),v,\alpha})_{v,\alpha_q=a},r_a),\zeta\bigr)=\mathbf 1\bigl[\xi_{t(q,v),v,\alpha}=(z(v),w(v))\ (\alpha_q=a),\ r_a=i\bigr]
 \end{gathered}
\]
for $\zeta=((z,i),w)\in Z\times W$, $q=\psi(a)$. Since every $a\in\psi^{-1}(q)$ is $\alpha_q$ for some $\alpha$, the product of these matrices applied to $D[\psi]$ evaluates $D(z,w;x)$ at the unique $(z,w,x)$ determined by the letters if these letters are constant in $\alpha$ at each $(t,v)$ and the $r_a$ are constant on each $\psi^{-1}(q)$, and gives $0$ otherwise. Hence $h_*S=(\otimes M)D[\psi]$, and $S\ne0$.

By (V2), (V4), Lemma~\ref{pt:lem:basic}(d), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag},
\begin{equation}\label{pt:eq:split}
 F'\bigl(D[\psi];p\sqcup\pi\bigr)\ge\sum_{t\in\mathcal T}F'\bigl(T^{[\mathfrak A]};p^t\bigr)+\log R\sum_q\mathcal P(P_q),
\end{equation}
where $p^t_{v,\alpha}$ is the position of $(t,v,\alpha)$. For fixed $(v,\alpha)$, $q\mapsto t(q,v)$ is injective and $\sum_ut(q,v)_uy_u=r_q-y_v$, so
\[
 \frac1B\sum_{t\in\mathcal T}\Bigl(p^t_{v,\alpha}-\sum_ut_uy_u\Bigr)=y_v+k_\alpha,\qquad k_\alpha=\frac1B\sum_q\bigl(\pi(\alpha_q)-r_q\bigr).
\]
By Lemma~\ref{pt:lem:flatconv} and the duplication hypothesis,
\[
 \sum_tF'\bigl(T^{[\mathfrak A]};p^t\bigr)\ge BF'\bigl(T^{[\mathfrak A]};(y_v+k_\alpha)_{(v,\alpha)}\bigr)\ge BF'(T;y)+Bc\,\mathcal P(k(\mathfrak A)).
\]
Now $k(\mathfrak A)=\frac1B\bigl(\sum_qP_q-\sum_qr_q\bigr)$ (Minkowski sum), and $h_{Y+K}=h_Y+h_K$ gives $B\mathcal P(k(\mathfrak A))=\sum_q\mathcal P(P_q)$. With~\eqref{pt:eq:split} this proves~\eqref{pt:eq:show}.
\end{proof}


\subsection{Small groups of points on convex sets}\label{pt:sss:delete}
We prove a configuration lemma for compact convex sets in the plane (Lemma~\ref{pt:lem:delete}); in the proof of Proposition~\ref{pt:inp:contr} it controls the effect of deleting or moving small groups of recorded positions. We use the notation $h_Y$, $\mathcal P$ of \S\ref{pt:sss:flat}, extended to nonempty compact sets $Y\subset\R^2$ by the same formulas: the maximum exists, and $h_Y$ is continuous, as $|h_Y(\theta)-h_Y(\theta')|\le\max_{a\in Y}|\langle a,e_\theta-e_{\theta'}\rangle|\le\max_{a\in Y}|a|\,|e_\theta-e_{\theta'}|$.

For nonempty compact $Y\subseteq Y'$, $h_Y\le h_{Y'}$, so $\mathcal P(Y)\le\mathcal P(Y')$. The set $\operatorname{conv}Y$ is compact (Carath\'eodory), and for $a_k\in Y$, $t_k\ge0$, $\sum_kt_k=1$,
\[
 \Bigl\langle\sum_kt_ka_k,e_\theta\Bigr\rangle=\sum_kt_k\langle a_k,e_\theta\rangle\le h_Y(\theta),
\]
so $h_{\operatorname{conv}Y}=h_Y$ and $\mathcal P(\operatorname{conv}Y)=\mathcal P(Y)$. For the closed disc $Y=\{a:|a-c|\le r\}$, $\langle a,e_\theta\rangle=\langle c,e_\theta\rangle+\langle a-c,e_\theta\rangle\le\langle c,e_\theta\rangle+r$ with equality at $a=c+re_\theta$, and $\int_0^{2\pi}\langle c,e_\theta\rangle\,d\theta=0$; so $\mathcal P(Y)=\frac12\cdot2\pi r=\pi r$. In \cite{abcQ} this is \S31.3.

\begin{lemma}\label{pt:lem:delete}
Let $\mathcal Q$ be finite, $L_q\subset\R^2$ $(q\in\mathcal Q)$ nonempty compact convex sets and $\varepsilon>0$. There is $\gamma_0>0$ such that for all finite $S_q\subseteq L_q$ there are finite sets $S_q\subseteq P_q\subseteq L_q$ with the following properties. If $L_q$ is a point, then $P_q=L_q$, $P^0_q=P_q$, and there are no groups at $q$.

If $L_q$ is not a point, there are pairwise disjoint nonempty subsets $H_i\subseteq P_q$ $(i\in I_q)$, $I_q\ne\varnothing$, and with $P^*_q=\bigcup_{i\in I_q}H_i$, $P^0_q=P_q\setminus P^*_q$,
\[
 P^0_q\ne\varnothing,\qquad \mathcal P(P^*_q)\ge\mathcal P(P_q)-\varepsilon,\qquad\sum_{q}\sum_{i\in I_q}\mathcal P(H_i)\le\varepsilon .
\]
Moreover there are finitely many triples $j=(p_j,y_j,\gamma_j)$, each attached to a group $i(j)$ at $q(j)$, with $p_j\in H_{i(j)}$, $y_j\in P_{q(j)}\setminus H_{i(j)}$ (so $|p_j-y_j|>0$) and $\gamma_j\ge0$, such that every point of every $H_i$ is some $p_j$ with $i(j)=i$,
\begin{equation}\label{pt:eq:del}
 \Gamma_i:=\sum_{i(j)=i}\gamma_j=\mathcal P(P_q)-\mathcal P(P_q\setminus H_i)\ge\gamma_0\qquad(i\in I_q),
\end{equation}
and, for $t=(t_j)\in[0,1]^J$, $p_j(t)=(1-t_j)p_j+t_jy_j$ and $P_q(t)=P^0_q\cup\{p_j(t):q(j)=q\}$,
\begin{equation}\label{pt:eq:mv}
 0\le\mathcal P(P_q)-\mathcal P(P_q(t))\le\sum_{q(j)=q}t_j\gamma_j .
\end{equation}
\end{lemma}

\begin{proof}
Write $u_\alpha=(\cos\alpha,\sin\alpha)$. A point $x\in L$ is \emph{exposed in the direction $\alpha$} if it is the unique maximizer of $\langle\cdot,u_\alpha\rangle$ on $L$.

\emph{Step 1.} For a nonempty compact convex $L$, the directions $\alpha$ with a unique maximizer are dense. Indeed $\phi(\tau)=\max_{x\in L}(x_1+\tau x_2)$ is convex, hence differentiable outside a countable set; if $\phi$ is differentiable at $\tau$, every maximizer $x$ satisfies $\phi(\tau')\ge x_1+\tau'x_2$ with equality at $\tau$, so $x_2=\phi'(\tau)$ and $x_1=\phi(\tau)-\tau x_2$.

This covers the directions proportional to $(1,\tau)$. As $\langle x,(-1,\tau)\rangle=\langle gx,(1,\tau)\rangle$, $\langle x,(\tau,1)\rangle=\langle g'x,(1,\tau)\rangle$, $\langle x,(\tau,-1)\rangle=\langle g''x,(1,\tau)\rangle$ with the linear bijections $g(x)=(-x_1,x_2)$, $g'(x)=(x_2,x_1)$, $g''(x)=(-x_2,x_1)$, the argument applied to the compact convex sets $gL$, $g'L$, $g''L$ shows that for the directions proportional to $(-1,\tau)$, $(\tau,1)$, $(\tau,-1)$ the maximizer on $L$ is unique outside countably many $\tau$.

These four families contain every direction, which leaves a countable exceptional set of directions.

\emph{Step 2 (choice of $\gamma_0$).} Let $L=L_q$ be not a point, $\rho=\max_{x\in L}|x|$, and choose by Step 1 directions $\theta_1,\dots,\theta_n$ $(n\ge1)$ with a unique maximizer $x_{\theta_k}$, such that every $\alpha$ has $|u_\alpha-u_{\theta_k}|\le\varepsilon/(2\pi\rho+1)$ for some $k$. For such $k$,
\[
 h_X(\alpha)\ge\langle x_{\theta_k},u_\alpha\rangle\ge h_L(\theta_k)-\rho|u_\alpha-u_{\theta_k}|\ge h_L(\alpha)-2\rho|u_\alpha-u_{\theta_k}|,\qquad X=\{x_{\theta_1},\dots,x_{\theta_n}\},
\]
so $\mathcal P(X)\ge\mathcal P(L)-\varepsilon$. Let $x_i$ $(i\in I_q)$ be the distinct points of $X$, and choose $c_q$ in the relative interior of $L$. Since $L$ is not a point, a linear function maximized on $L$ at $c_q$ is constant on $L$; so $c_q\ne x_i$. Take $r>0$ (common to all $q$) such that the open discs $B(x_i,r)$ at each $q$ are pairwise disjoint and miss $c_q$, and $\pi r\sum_q|I_q|\le\varepsilon$.

The compact set $L\setminus B(x_i,r)\ni c_q$ does not contain $x_i$, so $\langle x_i,u_{\theta}\rangle>h_{L\setminus B(x_i,r)}(\theta)$ for a direction $\theta$ exposing $x_i$, and by continuity
\[
 g_i=\frac12\int_0^{2\pi}\bigl(\langle x_i,u_\alpha\rangle-h_{L\setminus B(x_i,r)}(\alpha)\bigr)_+\,d\alpha>0 .
\]
Let $\gamma_0$ be the least $g_i$ over all $q$ and $i$ ($\gamma_0=1$ if there are none). It does not depend on the sets $S_q$.

\emph{Step 3 (the sets).} Given $S_q$, put $P_q=S_q\cup\{x_i:i\in I_q\}\cup\{c_q\}$ and $H_i=P_q\cap B(x_i,r)$ if $L_q$ is not a point, and $P_q=L_q$ otherwise. Then $x_i\in H_i$, $c_q\in P^0_q$, and by monotonicity $\mathcal P(P^*_q)\ge\mathcal P(\{x_i\})\ge\mathcal P(L_q)-\varepsilon\ge\mathcal P(P_q)-\varepsilon$ and $\sum\mathcal P(H_i)\le\pi r\sum_q|I_q|\le\varepsilon$.

Since $P_q\setminus H_i\subseteq L_q\setminus B(x_i,r)$, $h_{P_q}\ge\langle x_i,u_\alpha\rangle$ and $h_{P_q}\ge h_{P_q\setminus H_i}$, we get $\mathcal P(P_q)-\mathcal P(P_q\setminus H_i)\ge g_i\ge\gamma_0$.

\emph{Step 4 (the triples).} Fix a total order on each $P_q$. For a direction $\alpha$ let $m(\alpha)$ be the least maximizer of $\langle\cdot,u_\alpha\rangle$ on $P_q$, and if $m(\alpha)\in H_i$ let $y(\alpha)$ be the least maximizer on $P_q\setminus H_i\ni c_q$.

The triples are indexed by the pairs $j=(p,y)$ with $p\in H_i$, $y\in P_q\setminus H_i$: put $p_j=p$, $y_j=y$, $A_j=\{\alpha:m(\alpha)=p,\ y(\alpha)=y\}$ (a Borel set, defined by finitely many linear inequalities in $u_\alpha$) and
\[
 \gamma_j=\frac12\int_{A_j}\langle p_j-y_j,u_\alpha\rangle\,d\alpha\ge0 .
\]
If $m(\alpha)\notin H_i$ then $h_{P_q}(\alpha)=h_{P_q\setminus H_i}(\alpha)$; if $\alpha\in A_j$ with $i(j)=i$ then $h_{P_q}(\alpha)-h_{P_q\setminus H_i}(\alpha)=\langle p_j-y_j,u_\alpha\rangle$. Integration gives the equality in~\eqref{pt:eq:del}. For~\eqref{pt:eq:mv}, $P_q(t)\subseteq\operatorname{conv}P_q$ gives the lower bound. If $m(\alpha)\in P^0_q\subseteq P_q(t)$ then $h_{P_q(t)}(\alpha)\ge h_{P_q}(\alpha)$, and if $\alpha\in A_j$ then
\[
 h_{P_q(t)}(\alpha)\ge\langle p_j(t),u_\alpha\rangle=h_{P_q}(\alpha)-t_j\langle p_j-y_j,u_\alpha\rangle ;
\]
these directions exhaust $[0,2\pi)$, and integration gives the upper bound.
\end{proof}


\subsection{Valuation pseudometrics and the six-point inequality}\label{pg:sss:metric}
We introduce the pseudometrics of valuation type (pointwise limits of rescaled distances $d_F$ of tensor valuations, Definition~\ref{pg:def:vt}) and prove the six-point inequality for them (Proposition~\ref{pg:prop:six}). It is the first of the metric properties of tensor valuations used in \S\S\ref{pg:sss:div}--\ref{pg:sss:para}: uniqueness of division points (Proposition~\ref{pg:prop:unique}), geodesic extensions (Theorem~\ref{pg:thm:geod}), the parallelogram law for valuation norms (Theorem~\ref{pg:thm:para}) and the comparison inequality (Theorem~\ref{pg:thm:cat}).

We use the notation of \S\ref{pm:sss:notation} and the calculus of tensor valuations of \S\ref{pt:sss:tensor}: Lemmas~\ref{pt:lem:basic}, \ref{pt:lem:diag}, \ref{pt:lem:move}, \ref{pt:lem:sum} and~\ref{pt:lem:pull}. In \cite{abcQ} this is \S29.5. Logarithms are natural; for a tensor valuation $F$ we write $d=d_F$, so that $F(\mathrm{Eq}^{\{u,v\}}_A;y)=d(y_u,y_v)\log|A|$ by Lemma~\ref{pt:lem:diag}.

\begin{definition}\label{pg:def:vt}
Let $Y$ be a set. A function $D:Y\times Y\to\R$ is \emph{of valuation type} if for every finite $Y_0\subseteq Y$ and $\varepsilon>0$ there are a set $P$, a tensor valuation $F$ on $P$, a map $f:Y_0\to P$ and $s>0$ with
\[
 |D(a,b)-s\,d_F(f(a),f(b))|\le\varepsilon\qquad(a,b\in Y_0).
\]
For a pseudometric $D$ on $Y$, $r\in[0,1]$ and $x,y\in Y$, a point $c\in Y$ is an \emph{$r$-division point of $(x,y)$} if
\[
 D(x,c)=r\,D(x,y),\qquad D(c,y)=(1-r)\,D(x,y).
\]
\end{definition}

\begin{lemma}\label{pg:lem:vt}
\begin{enumerate}
\item[(a)] For a tensor valuation $F$ on $P$, $d_F$ is of valuation type, and $s\,d_F=d_{sF}$ for $s>0$.
\item[(b)] If $D$ is of valuation type on $Y$, $f:Y'\to Y$ and $t>0$, then $(a,b)\mapsto tD(f(a),f(b))$ is of valuation type on $Y'$.
\item[(c)] If $D_i$ $(i\in\mathcal I)$ are of valuation type on $Y$ and $D_i(a,b)\to D(a,b)$ $(a,b\in Y)$ along a filter on $\mathcal I$, then $D$ is of valuation type.
\item[(d)] A function of valuation type is a pseudometric.
\item[(e)] Let $\Phi(D)$ be a finite system of non-strict inequalities between continuous functions of finitely many values $D(a_k,b_k)$. If $\Phi(d_F\circ(f\times f))$ holds for every tensor valuation $F$ on every set $P$ and every map $f:\{a_k,b_k\}_k\to P$, then $\Phi(D)$ holds for every $D$ of valuation type.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $sF$ is a tensor valuation (Lemma~\ref{pt:lem:pull}) and $d_{sF}=sF(\mathrm{Eq}^{V}_{\{0,1\}};\cdot)/\log2=s\,d_F$; take $f=\mathrm{id}$ on $Y_0$, $s=1$. (b) Approximate $D$ on $f(Y_0')$ by $s\,d_F$ and use $f\circ(\cdot)$ and $ts$. (c) Given $Y_0$ and $\varepsilon$, choose $i$ with $|D_i-D|\le\varepsilon/2$ on $Y_0\times Y_0$ and approximate $D_i$ to $\varepsilon/2$. (d) $d_F$ is a pseudometric (Lemma~\ref{pt:lem:diag}); the conditions $D(a,a)=0$, $D(a,b)=D(b,a)$, $D(a,c)\le D(a,b)+D(b,c)$ involve three points and pass to the approximations of (c). (e) By (a), $s\,d_F\circ(f\times f)=d_{sF}\circ(f\times f)$ satisfies $\Phi$; $\Phi$ is closed under the approximation of Definition~\ref{pg:def:vt} on $Y_0=\{a_k,b_k\}_k$.
\end{proof}

\begin{lemma}\label{pg:lem:rank}
Let $F$ be a tensor valuation on $P$, $V=V_1\sqcup V_2$ a finite set of legs with alphabets $X_v$, $\mathcal I$ a finite set, $\alpha:\prod_{v\in V_1}X_v\times\mathcal I\to\Q$, $\beta:\prod_{v\in V_2}X_v\times\mathcal I\to\Q$, and
\[
 T(z)=\sum_{i\in\mathcal I}\alpha(z|_{V_1},i)\,\beta(z|_{V_2},i).
\]
Then for $y:V\to P$ and $q,q'\in P$
\[
 F(T;y)\le\sum_{v\in V_1}\log|X_v|\,d(y_v,q)+\sum_{v\in V_2}\log|X_v|\,d(y_v,q')+\log|\mathcal I|\,d(q,q').
\]
\end{lemma}

\begin{proof}
If $T=0$ the left side is $0$ and the right side is $\ge0$. Let $T\ne0$, $y'_v=q$ $(v\in V_1)$, $y'_v=q'$ $(v\in V_2)$. By Lemma~\ref{pt:lem:move} with $A_v=X_v$,
\[
 F(T;y)\le F(T;y')+\sum_{v\in V_1}\log|X_v|\,d(y_v,q)+\sum_{v\in V_2}\log|X_v|\,d(y_v,q').
\]
Let $h:V\to\{1,2\}$, $h(V_\nu)=\{\nu\}$, and $y''=(q,q')$, so $y'=y''\circ h$. By (V4), $F(T;y')=F(h_*T;y'')$, and for $z'_\nu\in\prod_{v\in V}X_v$
\[
 \begin{gathered}
 (h_*T)(z'_1,z'_2)=\sum_{i\in\mathcal I}A_1(z'_1,i)A_2(z'_2,i),\\
 A_1(z'_1,i)=\alpha((z'_1(v))_{v\in V_1},i),\ A_2(z'_2,i)=\beta((z'_2(v))_{v\in V_2},i),
 \end{gathered}
\]
that is, $h_*T=(A_1\otimes A_2)\mathrm{Eq}^{\{1,2\}}_{\mathcal I}\preceq\mathrm{Eq}^{\{1,2\}}_{\mathcal I}$. By (V2) and Lemma~\ref{pt:lem:diag}, $F(h_*T;y'')\le d(q,q')\log|\mathcal I|$.
\end{proof}

For integers $m\ge1$ and $0\le v\le m$ put $N=2^m$, $k=2^{m-v}$, let $\mathcal S_j$ be the set of multisets of size $j$ on $[N]$ (functions $t:[N]\to\N$ with $\sum t=j$), $\Delta_j=|\mathcal S_j|=\binom{N+j-1}{j}$ and $\ell_{m,v}=\log \Delta_k$. For $t\in\mathcal S_j$ and $y\in[N]$ write $t_y=t(y)$ and $t+[y]\in\mathcal S_{j+1}$ for $t$ with $t_y$ raised by one. Since $1\le k\le N$,
\begin{equation}\label{pg:eq:Dratio}
 \frac{\Delta_{k+1}}{\Delta_k}=\frac{N+k}{k+1}\le2^v+1\le2^{v+1},\qquad\frac{\Delta_{k-1}}{\Delta_k}=\frac{k}{N+k-1}\le\frac kN=2^{-v}.
\end{equation}

\begin{lemma}\label{pg:lem:sixm}
Let $D$ be a pseudometric of valuation type on $Y$, $a,b,b',c,e,e'\in Y$ and $0\le v\le m$, $m\ge1$, $\ell=\ell_{m,v}$. Then
\begin{equation}\label{pg:eq:sixm}
 \ell D(a,c)+m\log2\,D(b,e)\le\bigl(D(a,b)+D(a,c)+D(a,e)\bigr)\log2+\max(\Lambda_1,\Lambda_2),
\end{equation}
\[
 \begin{aligned}
 \Lambda_1&=\ell\bigl(D(a,b)+D(b,b')+D(b',c)\bigr)+\bigl(m\,D(b',e)+(v+1)D(b,b')\bigr)\log2,\\
 \Lambda_2&=\ell\bigl(D(a,e)+D(e,e')+D(e',c)\bigr)+\bigl(m\,D(b,e')-v\,D(e,e')\bigr)\log2.
 \end{aligned}
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{pg:lem:vt}(e) it suffices to take $D=d=d_F$ for a tensor valuation $F$ on $P$ and $a,\dots,e'\in P$. Take legs $V=\{1,2,3,4\}$ with positions $y=(a,b,c,e)$ and alphabets $X_1=X_3=\mathcal S_k$, $X_2=X_4=[N]$. For $x,z\in\mathcal S_k$ and $y_0,w\in[N]$,
\begin{equation}\label{pg:eq:multiset}
 \mathbf 1[x=z]\,\mathbf 1[y_0=w]=\sum_{t\in\mathcal S_{k+1}}\mathbf 1[x+[y_0]=t]\,t_{y_0}\,\mathbf 1[z+[w]=t]-\sum_{t\in\mathcal S_{k-1}}\mathbf 1[x=t+[w]]\,\mathbf 1[z=t+[y_0]]\,z_{y_0}.
\end{equation}
Indeed the first sum is $\mathbf 1[x+[y_0]=z+[w]](x_{y_0}+1)$ and the second is $\mathbf 1[x+[y_0]=z+[w]]\,z_{y_0}\mathbf 1[w\in x]$ (for $t=x-[w]$, $z=t+[y_0]\iff z+[w]=x+[y_0]$). If $x+[y_0]=z+[w]$ and $y_0\ne w$, then $w\in x$ and $z_{y_0}=x_{y_0}+1$: difference $0$. If $y_0=w$, then $x=z$ and the difference is $x_{y_0}+1-x_{y_0}=1$ (also if $x_{y_0}=0$, where $w\notin x$). Otherwise both sums vanish.

Write \eqref{pg:eq:multiset} as $\Theta=\Theta_1-\Theta_2$ with $\Theta(x,y_0,z,w)$ the left side. Then $\Theta=\mathrm{Eq}^{\{1,3\}}_{\mathcal S_k}\boxtimes\mathrm{Eq}^{\{2,4\}}_{[N]}$, and Lemmas~\ref{pt:lem:basic}(d), \ref{pt:lem:diag} give
\[
 F(\Theta;y)=\ell\,d(a,c)+m\log2\,d(b,e).
\]
$\Theta_1$ has the form of Lemma~\ref{pg:lem:rank} with $V_1=\{1,2\}$, $V_2=\{3,4\}$, $\mathcal I=\mathcal S_{k+1}$, $(q,q')=(b,b')$; $\Theta_2$ with $V_1=\{1,4\}$, $V_2=\{3,2\}$, $\mathcal I=\mathcal S_{k-1}$, $(q,q')=(e,e')$. With $d(b,b)=d(e,e)=0$ and \eqref{pg:eq:Dratio},
\[
 \begin{aligned}
 F(\Theta_1;y)&\le\ell\,d(a,b)+\ell\,d(c,b')+m\log2\,d(e,b')+\log \Delta_{k+1}\,d(b,b')\le\Lambda_1,\\
 F(\Theta_2;y)&\le\ell\,d(a,e)+\ell\,d(c,e')+m\log2\,d(b,e')+\log \Delta_{k-1}\,d(e,e')\le\Lambda_2.
 \end{aligned}
\]
By Lemma~\ref{pt:lem:basic}(a),(b) $F(-\Theta_2;y)=F(\Theta_2;y)$ and $F\ge0$; Lemma~\ref{pt:lem:sum}(a) with two summands and $\Theta\ne0$ gives $F(\Theta;y)\le\max(\Lambda_1,\Lambda_2)+g_F(y)\log2$. Finally $g_F(y)\le d(a,a)+d(a,b)+d(a,c)+d(a,e)$ by Lemma~\ref{pt:lem:move}.
\end{proof}

\begin{proposition}\label{pg:prop:six}
Let $D$ be a pseudometric on $Y$ satisfying \eqref{pg:eq:sixm} for all $a,\dots,e'\in Y$ and all $0\le v\le m$, $m\ge1$ (for instance $D$ of valuation type, or $D=d_F$). If
\[
 D(a,b)+D(b,b')+D(b',c)=D(a,c)=D(a,e)+D(e,e')+D(e',c),\qquad D(b,b')=D(e,e')=s,
\]
then $2D(b,e)\le D(b',e)+D(b,e')$.
\end{proposition}

\begin{proof}
\[
 s=0 \Longrightarrow D(b',e)=D(b,e)=D(b,e').
\]
Let $s>0$. Hypotheses and conclusion are invariant under $(b,b')\leftrightarrow(e,e')$, so we may assume $D(b',e)\le D(b,e')$. By the hypotheses $\Lambda_1=\ell D(a,c)+(mD(b',e)+(v+1)s)\log2$ and $\Lambda_2=\ell D(a,c)+(mD(b,e')-vs)\log2$; \eqref{pg:eq:sixm} becomes, with $K=D(a,b)+D(a,c)+D(a,e)$,
\[
 m\,D(b,e)\le K+\max\bigl(mD(b',e)+(v+1)s,\ mD(b,e')-vs\bigr).
\]
By the triangle inequality $0\le D(b,e')-D(b',e)\le D(b,b')+D(e,e')=2s$; put $\theta=(D(b,e')-D(b',e))/(2s)\in[0,1]$ and $v=\lfloor\theta m\rfloor$. From $\theta m-1<v\le\theta m$ both arguments of the maximum are at most $\tfrac m2(D(b',e)+D(b,e'))+s$. Hence $D(b,e)\le\tfrac12(D(b',e)+D(b,e'))+(K+s)/m$, and $m\to\infty$ gives the claim.
\end{proof}


\subsection{Division points and geodesic extensions}\label{pg:sss:div}
We prove that division points for $d_F$ are unique up to distance zero (Proposition~\ref{pg:prop:unique}), the convexity of distances between division points (Corollary~\ref{pg:cor:conv}), and that every ($\mathcal O$-admissible) tensor valuation extends to a geodesic one (Theorem~\ref{pg:thm:geod}). We use the extension under an average (Theorem~\ref{pt:thm:avg}), ultralimits of tensor valuations (Lemma~\ref{pt:lem:pull}) and Proposition~\ref{pg:prop:six}.

In \cite{abcQ} this is \S29.5 and the first part of \S33.3. Throughout, $\mathcal U$ is a nonprincipal ultrafilter on $\N$. For the admissible forms of Proposition~\ref{pg:prop:sat} and Theorem~\ref{pg:thm:geod} we use the admissible form of Theorem~\ref{pt:thm:avg}, Theorem~\ref{pc:thm:admavg} below, whose proof does not use this section.

\begin{proposition}\label{pg:prop:sat}
Let $F$ be a tensor valuation on $P$, $Z=P\times P\times[0,1]$, $P'=P\sqcup Z$ and $m(p,q,r)=(p,q,r)\in Z$. There is a tensor valuation $G$ on $P'$ with $G(T;y)=F(T;y)$ for $y:V\to P$ such that for $p,q,p',q'\in P$ and $r,r'\in[0,1]$:
\begin{enumerate}
\item[(i)] $m(p,q,r)$ is an $r$-division point of $(p,q)$ for $d_G$;
\item[(ii)] $d_G(m(p,q,r),m(p,q,r'))\le|r-r'|\,d_F(p,q)$;
\item[(iii)] $d_G(m(p,q,r),m(p',q',r))\le(1-r)\,d_F(p,p')+r\,d_F(q,q')$.
\end{enumerate}
If $F$ is $\mathcal O$-admissible for a threshold class $\mathcal O$, then $G$ can be chosen $\mathcal O$-admissible.
\end{proposition}

\begin{proof}
For $N\ge1$ let $\Omega_N=[N]$ with weights $1/N$, $k_r=\lceil rN\rceil\in[rN,rN+1)\cap[0,N]$ and
\[
 \sigma_\omega(p,q,r)=q\ (\omega<k_r),\qquad\sigma_\omega(p,q,r)=p\ (\omega\ge k_r);\qquad\bar\sigma_\omega=\mathrm{id}_P\sqcup\sigma_\omega:P'\to P.
\]
Theorem~\ref{pt:thm:avg} (Theorem~\ref{pc:thm:admavg} in the admissible case) gives a tensor valuation $G_N$ on $P'$, $\mathcal O$-admissible in that case, with $G_N(T;y)=F(T;y)$ for $y$ in $P$ and $G_N(T;y)\le\frac1N\sum_\omega F(T;\bar\sigma_\omega\circ y)$. For $T=\mathrm{Eq}^{\{1,2\}}_{\{0,1\}}$ this gives, for $a,b\in P'$,
\begin{equation}\label{pg:eq:davg}
 d_{G_N}(a,b)\le\frac1N\sum_{\omega<N}d_F(\bar\sigma_\omega a,\bar\sigma_\omega b).
\end{equation}
Counting the $\omega$ with $\omega<k_r$, and using $|k_r-k_{r'}|<|r-r'|N+1$, \eqref{pg:eq:davg} gives, with $d=d_F$,
\[
 \begin{gathered}
 d_{G_N}(p,m(p,q,r))\le\tfrac{k_r}N\,d(p,q)\le(r+\tfrac1N)d(p,q),\\ d_{G_N}(m(p,q,r),q)\le(1-\tfrac{k_r}N)d(p,q)\le(1-r)d(p,q),\\
 d_{G_N}(m(p,q,r),m(p,q,r'))\le\tfrac{|k_r-k_{r'}|}N\,d(p,q)\le(|r-r'|+\tfrac1N)d(p,q),\\
 d_{G_N}(m(p,q,r),m(p',q',r))\le\tfrac{k_r}N\,d(q,q')+(1-\tfrac{k_r}N)d(p,p')\\
 \le(1-r)d(p,p')+(r+\tfrac1N)d(q,q').
 \end{gathered}
\]
Put $\pi(p)=p$, $\rho(p)=0$ for $p\in P$ and $\pi(p,q,r)=p$, $\rho(p,q,r)=d(p,q)$. Then $d(\bar\sigma_\omega a,\pi a)\le\rho(a)$, and \eqref{pg:eq:davg} gives $d_{G_N}(a,b)\le\rho(a)+d(\pi a,\pi b)+\rho(b)$ for all $N$. By Lemma~\ref{pt:lem:pull} the ultralimit $G=\lim_{\mathcal U}G_N$ is a tensor valuation on $P'$, $\mathcal O$-admissible if $F$ is, with $G(T;y)=F(T;y)$ for $y$ in $P$ and $d_G=\lim_{\mathcal U}d_{G_N}$.

The displayed bounds give (ii), (iii), $d_G(p,m)\le r\,d(p,q)$ and $d_G(m,q)\le(1-r)d(p,q)$ for $m=m(p,q,r)$; since $d(p,q)=d_G(p,q)\le d_G(p,m)+d_G(m,q)$, both are equalities, which is (i).
\end{proof}

\begin{proposition}\label{pg:prop:unique}
Let $F$ be a tensor valuation on $P$, $x,y\in P$, $r\in[0,1]$, and $c,c'\in P$ two $r$-division points of $(x,y)$ for $d_F$. Then $d_F(c,c')=0$.
\end{proposition}

\begin{proof}
Let $G$ on $P'$ be as in Proposition~\ref{pg:prop:sat}, $d=d_G$ (so $d=d_F$ on $P$),
\[
 \rho=(1-r)d(x,y)=d(c,y)=d(c',y).
\]
Fix $M\ge1$, $h=\rho/M$, and for $0\le i,j\le M$ put $p_i=m(y,c,i/M)$, $q_j=m(y,c',j/M)$. By (i), (ii) of Proposition~\ref{pg:prop:sat},
\[
 d(y,p_i)=ih,\qquad d(p_i,c)=\rho-ih,\qquad d(p_{i+1},p_i)\le h\qquad(i<M).
\]
For $i<M$, by the triangle inequality and $d(x,c)=rd(x,y)$,
\[
 \begin{aligned}
 d(x,y)&\le d(x,p_{i+1})+d(p_{i+1},p_i)+d(p_i,y)\\
 &\le\bigl(rd(x,y)+\rho-(i+1)h\bigr)+d(p_{i+1},p_i)+ih=d(x,y)-h+d(p_{i+1},p_i),
 \end{aligned}
\]
so $d(p_{i+1},p_i)=h$ and $d(x,p_{i+1})+d(p_{i+1},p_i)+d(p_i,y)=d(x,y)$. The same holds for the $q_j$. Put $D_{ij}=d(p_i,q_j)$. For $i,j\ge1$ Proposition~\ref{pg:prop:six} applies to $d$ (Lemma~\ref{pg:lem:sixm}, Lemma~\ref{pg:lem:vt}(a)) with $(a,b,b',c,e,e')=(x,p_i,p_{i-1},y,q_j,q_{j-1})$ and $s=h$:
\[
 2D_{ij}\le D_{i-1,j}+D_{i,j-1}\quad(i,j\ge1),\qquad D_{i0}=ih,\quad D_{0j}=jh,
\]
the last two since $d(y,q_0)=d(y,p_0)=0$. By induction on $i+j$,
\[
 D_{ij}^2\le h^2\bigl((i-j)^2+i+j\bigr):
\]
on the axes $(ih)^2\le h^2(i^2+i)$; for $i,j\ge1$, $D_{ij}^2\le\frac12(D_{i-1,j}^2+D_{i,j-1}^2)\le\frac{h^2}2\bigl((i-j-1)^2+(i-j+1)^2\bigr)+h^2(i+j-1)=h^2((i-j)^2+i+j)$. As $d(c,p_M)=d(c',q_M)=0$,
\[
 d_F(c,c')\le d(c,p_M)+D_{MM}+d(q_M,c')=D_{MM}\le h\sqrt{2M}=\rho\sqrt{2/M}\xrightarrow[M\to\infty]{}0.\qedhere
\]
\end{proof}

\begin{corollary}\label{pg:cor:conv}
Let $F$ be a tensor valuation on $P$, $d=d_F$, $r,s\in[0,1]$.
\begin{enumerate}
\item[(a)] If $c$ is an $r$-division point of $(x,y)$ and $c'$ an $r$-division point of $(x',y')$, then $d(c,c')\le(1-r)d(x,x')+r\,d(y,y')$.
\item[(b)] If $c_r$, $c_s$ are an $r$- and an $s$-division point of $(x,y)$, then $d(c_r,c_s)=|r-s|\,d(x,y)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $G$ be as in Proposition~\ref{pg:prop:sat}. In $P'$, $c$ and $m(x,y,r)$ are $r$-division points of $(x,y)$ for $d_G$, so $d_G(c,m(x,y,r))=0$ by Proposition~\ref{pg:prop:unique} for $G$; likewise $d_G(c',m(x',y',r))=0$, $d_G(c_r,m(x,y,r))=0$ and $d_G(c_s,m(x,y,s))=0$. As $d_G=d$ on $P$, (a) follows from (iii), and $d(c_r,c_s)\le d_G(m(x,y,r),m(x,y,s))\le|r-s|d(x,y)$ from (ii); conversely $d(c_r,c_s)\ge|d(x,c_s)-d(x,c_r)|=|r-s|d(x,y)$.
\end{proof}

A tensor valuation $G$ on $Q$ is \emph{geodesic} if there is a map $m:Q\times Q\times[0,1]\to Q$ such that $m(p,q,r)$ is an $r$-division point of $(p,q)$ for $d_G$ $(p,q\in Q,\ r\in[0,1])$; such an $m$ is a \emph{division map} of $G$.

\begin{theorem}\label{pg:thm:geod}
Let $F$ be a tensor valuation on $P$. There are a set $Q$, an injection $\iota:P\to Q$ and a geodesic tensor valuation $G$ on $Q$ with $G(T;\iota\circ y)=F(T;y)$ for all tensors with positions $(T;y)$ on $P$; we call $(Q,\iota,G)$ a \emph{geodesic extension} of $F$. If $F$ is $\mathcal O$-admissible for a threshold class $\mathcal O$, then $G$ can be chosen $\mathcal O$-admissible.
\end{theorem}

\begin{proof}
Put $P_0=P$, $F_0=F$, and given $F_n$ on $P_n$ let $P_{n+1}=P_n\sqcup(P_n\times P_n\times[0,1])\supseteq P_n$ and $F_{n+1}$ the valuation $G$ of Proposition~\ref{pg:prop:sat} for $F_n$; then $F_{n+1}(T;y)=F_n(T;y)$ for $y$ in $P_n$, and, in the admissible case, $F_{n+1}$ is $\mathcal O$-admissible if $F_n$ is.

Let $Q=\bigcup_nP_n$, $\iota$ the inclusion, and $G(T;y)=F_n(T;y)$ for any $n$ with $y(V)\subseteq P_n$ (it exists since $V$ is finite, and the value does not depend on $n$).

Each of (V1)--(V6) and $\mathcal O$-admissibility involves finitely many positions, hence holds for $G$ because it holds for $F_n$ with $n$ large. For $p,q\in Q$ let $n(p,q)$ be least with $p,q\in P_n$ and $m(p,q,r)=(p,q,r)\in P_{n(p,q)+1}$; by Proposition~\ref{pg:prop:sat}(i) for $F_{n(p,q)}$ (with output $F_{n(p,q)+1}$, which $G$ extends), $m(p,q,r)$ is an $r$-division point of $(p,q)$ for $d_G$.
\end{proof}

Corollary~\ref{pg:cor:conv} and Theorem~\ref{pg:thm:para} give the comparison inequality for division points (Theorem~\ref{pg:thm:cat} in \S\ref{pg:sss:cat}).


\subsection{A polynomial decomposition with two rank bounds}\label{pg:sss:poly}
We decompose the identity matrix on pairs of vectors of prescribed weight into $D+1$ rational matrices, each of small rank both in the natural grouping of the indices and in a crossed grouping (Proposition~\ref{pg:prop:poly}). It is the algebraic input of the eight-point inequality of \S\ref{pg:sss:para}. In \cite{abcQ} this is \S33.5.

For $n\in\N$ and $I=(I_0,\dots,I_{n-1})\in\N^n$ put
\[
 |I|=\sum_rI_r,\qquad w(I)=\sum_r(2r+1)I_r,\qquad\mathcal P(n,m,l)=\{I\in\N^n:\ w(I)=m,\ |I|=l\},
\]
and let $R(j)$ be the number of pairs $(I,J)$ of finitely supported functions $\N\to\N$ with $w(I)+w(J)\le j$ (finite, since $I_r\ne0$ implies $2r+1\le j$, and $|I|\le w(I)$). For finite sets $X,X'$ and $\Psi:X\times X'\to\Q$, $\operatorname{rank}\Psi\le\varrho$ means $\Psi(\xi,\eta)=\sum_{\iota\in\mathfrak J}\alpha_\iota(\xi)\beta_\iota(\eta)$ with $|\mathfrak J|\le\varrho$.

For a finite set $\Gamma$, $M\in\Q[T]^{\Gamma\times\Gamma}$ and $I,J:\Gamma\to\N$ let
\[
 \langle M;I,J\rangle=[Z^J]\prod_{\gamma\in\Gamma}\Bigl(\sum_{\delta\in\Gamma}M_{\gamma\delta}Z_\delta\Bigr)^{I(\gamma)}\in\Q[T],
\]
the coefficient of $\prod_\delta Z_\delta^{J(\delta)}$ in $\Q[T][Z_\delta:\delta\in\Gamma]$.

\begin{lemma}\label{pg:lem:coef}
\begin{enumerate}
\item[(a)] $\langle M;I,J\rangle=\sum_N\prod_\gamma\binom{I(\gamma)}{(N(\gamma,\delta))_\delta}\prod_{\gamma,\delta}M_{\gamma\delta}^{N(\gamma,\delta)}$, the sum over $N:\Gamma\times\Gamma\to\N$ with $\sum_\delta N(\gamma,\delta)=I(\gamma)$ and $\sum_\gamma N(\gamma,\delta)=J(\delta)$.
\item[(b)] For a bijection $\beta$ of $\Gamma$, $\langle(M_{\beta\gamma,\beta\delta})_{\gamma,\delta};I,J\rangle=\langle M;I\circ\beta^{-1},J\circ\beta^{-1}\rangle$.
\item[(c)] If $M\equiv M'\pmod{T^K}$ entrywise, then $\langle M;I,J\rangle\equiv\langle M';I,J\rangle\pmod{T^K}$.
\item[(d)] If $u,v:\Gamma\to\N$ and $\deg M_{\gamma\delta}\le u(\gamma)+v(\delta)$, then for $D_{I,J}=\sum_\gamma I(\gamma)u(\gamma)+\sum_\delta J(\delta)v(\delta)$
\[
 \deg\langle M;I,J\rangle\le D_{I,J},\qquad T^{D_{I,J}}\langle M;I,J\rangle(T^{-1})=\langle M^*;I,J\rangle,\quad M^*_{\gamma\delta}=T^{u(\gamma)+v(\delta)}M_{\gamma\delta}(T^{-1}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the multinomial expansion. (b) follows from (a) by $N\mapsto N\circ(\beta^{-1}\times\beta^{-1})$. (c) holds because (a) is a polynomial in the entries with integer coefficients. (d) Every $N$ in (a) satisfies $\sum_{\gamma,\delta}N(\gamma,\delta)(u(\gamma)+v(\delta))=D_{I,J}$, so its term has degree $\le D_{I,J}$ and $T^{D_{I,J}}\prod M_{\gamma\delta}(T^{-1})^{N(\gamma,\delta)}=\prod(M^*_{\gamma\delta})^{N(\gamma,\delta)}$.
\end{proof}

\begin{lemma}\label{pg:lem:expand}
Let $C$ be finite, $\Gamma=\{0,1\}\times C$, $n_0\in\N$, $E_{de},L_{dr},K_{re}\in\Q[T]$ $(d,e\in C,\ r<n_0)$ and
\[
 M_{(\sigma,d),(\tau,e)}=E_{de}\ (\sigma=\tau),\qquad M_{(\sigma,d),(\tau,e)}=\sum_{r<n_0}T^{2r+1}L_{dr}K_{re}\ (\sigma\ne\tau).
\]
For $I:\Gamma\to\N$ write $I_\sigma=I(\sigma,\cdot)$. For every $j\in\N$ there are a set $\mathfrak J_j$ with $|\mathfrak J_j|\le(j+1)R(j)$ and functions $\alpha_\iota,\beta_\iota:(\N^C)^2\to\Q$ with
\[
 [T^j]\langle M;I,J\rangle=\sum_{\iota\in\mathfrak J_j}\alpha_\iota(I_0,J_0)\,\beta_\iota(I_1,J_1)\qquad(I,J:\Gamma\to\N).
\]
\end{lemma}

\begin{proof}
In $\Q[T][Z_{\sigma,e},U_{\sigma,r}]$ put $R_{\sigma,d}=\sum_eE_{de}Z_{\sigma,e}+\sum_{r<n_0}L_{dr}U_{\sigma,r}$, so that $\sum_{(\tau,e)}M_{(\sigma,d),(\tau,e)}Z_{\tau,e}=R_{\sigma,d}|_{U_{\sigma,r}=T^{2r+1}\kappa_r(Z_{1-\sigma})}$ with $\kappa_r(Z_{\tau})=\sum_eK_{re}Z_{\tau,e}$. Expand
\[
 \prod_dR_{\sigma,d}^{I_\sigma(d)}=\sum_{I'\in\N^{n_0}}C_{I'}(I_\sigma;Z_\sigma)\,U_\sigma^{I'},
\]
where $C_{I'}(I_\sigma;Z_\sigma)\in\Q[T][Z_\sigma]$ depends on $\sigma$ only through $I_\sigma$, and vanishes unless $|I'|\le|I_\sigma|$. Substituting $U_\sigma^{I'}\mapsto T^{w(I')}\kappa^{I'}(Z_{1-\sigma})$, $\kappa^{I'}=\prod_r\kappa_r^{I'_r}$, and extracting $[Z_0^{J_0}Z_1^{J_1}]$,
\[
 \begin{gathered}
 \langle M;I,J\rangle=\sum_{I',J'\in\N^{n_0}}T^{w(I')+w(J')}\,a_{I',J'}(I_0,J_0)\,a_{J',I'}(I_1,J_1),\\
 a_{I',J'}(I_\sigma,J_\sigma)=[Z^{J_\sigma}]\bigl(C_{I'}(I_\sigma;Z)\kappa^{J'}(Z)\bigr).
 \end{gathered}
\]
Hence $[T^j]\langle M;I,J\rangle=\sum_{(I',J',i)}[T^i]a_{I',J'}(I_0,J_0)\cdot[T^{j-w(I')-w(J')-i}]a_{J',I'}(I_1,J_1)$ over $\mathfrak J_j=\{(I',J',i):w(I')+w(J')\le j,\ 0\le i\le j\}$ (terms with $i>j-w(I')-w(J')$ are $0$), and $|\mathfrak J_j|\le(j+1)R(j)$.
\end{proof}

For $r,b\in\N$ let
\[
 H_{rb}=\sum_{i=0}^b\binom r{b-i}\binom{r+i}i(-T^2)^i\in\Z[T],\quad\sum_{b\ge0}H_{rb}v^b=(1+v)^r(1+T^2v)^{-r-1},\quad\deg H_{rb}\le2b.
\]

\begin{lemma}\label{pg:lem:gram}
For $a,b,n_0\in\N$: $\ \sum_{r<n_0}(1-T^2)T^{2r+1}H_{ra}H_{rb}\equiv\mathbf 1[a=b]\,T^{2a+1}\pmod{T^{2n_0+1}}$.
\end{lemma}

\begin{proof}
In $\Z[[T,u,v]]$ let $h_r(u)=(1+u)^r(1+T^2u)^{-r-1}$ and
\[
 \chi=T^2(1+u)(1+v)(1+T^2u)^{-1}(1+T^2v)^{-1}\in T^2\Z[[T,u,v]].
\]
The series below converge $T$-adically, and
\[
 \begin{aligned}
 \sum_{r\ge0}(1-T^2)T^{2r+1}h_r(u)h_r(v)&=\frac{(1-T^2)T}{(1+T^2u)(1+T^2v)}\sum_{r\ge0}\chi^r\\
 &=\frac{(1-T^2)T}{(1+T^2u)(1+T^2v)-T^2(1+u)(1+v)}=\frac{T}{1-T^2uv},
 \end{aligned}
\]
since the denominator equals $(1-T^2)(1-T^2uv)$. The coefficient of $u^av^b$ gives $\sum_{r\ge0}(1-T^2)T^{2r+1}H_{ra}H_{rb}=\mathbf 1[a=b]T^{2a+1}$ in $\Z[[T]]$, and the terms with $r\ge n_0$ lie in $T^{2n_0+1}\Z[[T]]$.
\end{proof}

\begin{proposition}\label{pg:prop:poly}
Let $n,m,l,n',m',l'\in\N$, $\mathcal A=\mathcal P(n,m,l)^2$, $\mathcal B=\mathcal P(n',m',l')^2$ and $D_*=4(m+m')$. There are $\Psi_0,\dots,\Psi_{D_*}:(\mathcal A\times\mathcal B)\times(\mathcal A\times\mathcal B)\to\Q$ with
\[
 \begin{gathered}
 \sum_{j=0}^{D_*}\Psi_j((x,y),(z,w))=\mathbf 1[x=z]\,\mathbf 1[y=w],\\
 \operatorname{rank}\Psi_j\le(j+1)R(j),\qquad\operatorname{rank}\Psi_j^\natural\le(D_*-j+1)R(D_*-j)\qquad(0\le j\le D_*),
 \end{gathered}
\]
where $\Psi_j^\natural((x,y),(z,w))=\Psi_j((x,w),(z,y))$ and both are viewed as matrices with covectors $(x,y)$ and columns $(z,w)$.
\end{proposition}

\begin{proof}
\emph{The matrix.} Let $C=\{A_i\}_{i<n}\sqcup\{B_b\}_{b<n'}$, $u(A_i)=v(A_i)=2i+1$, $u(B_b)=2b+2$, $v(B_b)=2b$, and
\[
 \begin{gathered}
 P_{A_iA_k}=\mathbf 1[i=k]T^{2i+1},\quad P_{A_iB_b}=T^{2i+1}H_{ib},\\
 P_{B_bA_i}=(1-T^2)T^{2i+1}H_{ib},\quad P_{B_bB_c}=\mathbf 1[b=c]T^{2b+1}.
 \end{gathered}
\]
Then $\deg P_{de}\le u(d)+v(e)$, and $P^*_{de}=T^{u(d)+v(e)}P_{de}(T^{-1})\in\Q[T]$ satisfies $P^*_{de}=P_{de}$ if $d,e$ are of the same kind ($T^{4i+2-(2i+1)}=T^{2i+1}$, $T^{4b+2-(2b+1)}=T^{2b+1}$). On $\Gamma=\{0,1\}\times C$, with $u(\sigma,d)=u(d)$, $v(\tau,e)=v(e)$, let
\[
 M_{(\sigma,d),(\tau,e)}=\begin{cases}P_{de}&\sigma\ne\tau,\\ P^*_{de}&\sigma=\tau,\ d,e\text{ of different kinds},\\ 0&\sigma=\tau,\ d,e\text{ of the same kind}.\end{cases}
\]
Let
\[
 \beta(\sigma,A_i)=(\sigma,A_i),\qquad \beta(\sigma,B_b)=(1-\sigma,B_b).
\]
Then $M^*_{\gamma\delta}=M_{\beta\gamma,\beta\delta}$: for $d,e$ of the same kind $\beta$ preserves whether $\sigma=\tau$ and $M^*=M$ there; for $d,e$ of different kinds $\beta$ changes exactly one bit, and $P\mapsto P^*$, $P^*\mapsto P^{**}=P$.

\emph{Multiplicities.} For $x=(x_1,x_2),z=(z_1,z_2)\in\mathcal A$, $y=(y_1,y_2),w=(w_1,w_2)\in\mathcal B$ define $I,J:\Gamma\to\N$ by
\[
 \begin{array}{c|cccc}&(0,A_i)&(0,B_b)&(1,A_i)&(1,B_b)\\\hline I&x_1(i)&y_1(b)&z_2(i)&w_2(b)\\ J&x_2(i)&y_2(b)&z_1(i)&w_1(b)\end{array}
\]
and $\Phi((x,y),(z,w))=\langle M;I,J\rangle$, $\Psi_j=[T^j]\Phi$. Using $\sum_r(2r+2)I_r=w(I)+|I|$ and $\sum_r2rI_r=w(I)-|I|$,
\[
 D_{I,J}=(2m)+(2m'+2l')+(2m)+(2m'-2l')=D_*,
\]
so $\deg\Phi\le D_*$ by Lemma~\ref{pg:lem:coef}(d), and $\Psi_j=0$ for $j>D_*$.

\emph{Sum.} $\sum_{j\le D_*}\Psi_j=\Phi|_{T=1}$. At $T=1$: $P_{B_bA_i}=P^*_{B_bA_i}=0$, all same-bit same-kind entries vanish, $M_{(\sigma,B_b),(1-\sigma,B_c)}=\mathbf 1[b=c]$ and
\[
 M_{(\sigma,A_i),(1-\sigma,A_k)}=\mathbf 1[i=k].
\]
In a term of Lemma~\ref{pg:lem:coef}(a) that is nonzero at $T=1$, every target index of kind $B$ is matched with columns of kind $B$; there are $|y_1|+|w_2|=2l'$ such target slots and $|y_2|+|w_1|=2l'$ such column slots, so no covector of kind $A$ meets a column of kind $B$.

Hence $N((\sigma,d),(1-\sigma,d))=I(\sigma,d)$, all other $N=0$, the term equals $1$, and it occurs iff $J(1-\sigma,d)=I(\sigma,d)$ for all $(\sigma,d)$, i.e. $z_1=x_1$, $x_2=z_2$, $w_1=y_1$, $y_2=w_2$. Thus $\Phi|_{T=1}=\mathbf 1[x=z]\mathbf 1[y=w]$.

\emph{First rank bound.} Fix $n_0$ with $2n_0+1>D_*$ and put $L_{A_i,r}=K_{r,A_i}=\mathbf 1[i=r]$, $L_{B_b,r}=(1-T^2)H_{rb}$, $K_{r,B_b}=H_{rb}$. Then $\sum_{r<n_0}T^{2r+1}L_{dr}K_{re}\equiv P_{de}\pmod{T^{2n_0+1}}$: for $(d,e)\ne(B_b,B_c)$ both sides agree if the index $i$ of $A_i$ is $<n_0$ and are $\equiv0$ otherwise; for $(B_b,B_c)$ this is Lemma~\ref{pg:lem:gram}.

Let $\widetilde M$ be $M$ with the entries for $\sigma\ne\tau$ replaced by these sums. By Lemma~\ref{pg:lem:coef}(c), $\Psi_j=[T^j]\langle\widetilde M;I,J\rangle$ for $j\le D_*$, and $\widetilde M$ has the form of Lemma~\ref{pg:lem:expand} (its same-bit entries do not depend on the bit). Since $(I_0,J_0)$ is a function of $(x,y)$ and $(I_1,J_1)$ of $(z,w)$, $\operatorname{rank}\Psi_j\le(j+1)R(j)$.

\emph{Second rank bound.} By Lemma~\ref{pg:lem:coef}(d),(b) and $\beta=\beta^{-1}$,
\[
 \Psi_j=[T^{D_*-j}]\langle M^*;I,J\rangle=[T^{D_*-j}]\langle M;I\circ\beta,J\circ\beta\rangle,
\]
where $(I\circ\beta)_0=(x_1,w_2)$, $(J\circ\beta)_0=(x_2,w_1)$, $(I\circ\beta)_1=(z_2,y_1)$, $(J\circ\beta)_1=(z_1,y_2)$ (on $A$ and $B$ respectively). Since $M\equiv\widetilde M\pmod{T^{2n_0+1}}$ and $D_*-j\le D_*<2n_0+1$, Lemma~\ref{pg:lem:coef}(c) gives $\Psi_j=[T^{D_*-j}]\langle\widetilde M;I\circ\beta,J\circ\beta\rangle$, and Lemma~\ref{pg:lem:expand} for $\widetilde M$ and the pair $(I\circ\beta,J\circ\beta)$ gives
\[
 \Psi_j((x,y),(z,w))=\sum_{\iota\in\mathfrak J_{D_*-j}}\alpha_\iota\bigl((I\circ\beta)_0,(J\circ\beta)_0\bigr)\,\beta_\iota\bigl((I\circ\beta)_1,(J\circ\beta)_1\bigr)=\sum_{\iota\in\mathfrak J_{D_*-j}}\alpha'_\iota(x,w)\beta'_\iota(z,y),
\]
because $((I\circ\beta)_0,(J\circ\beta)_0)$ is a function of $(x,w)$ and $((I\circ\beta)_1,(J\circ\beta)_1)$ one of $(z,y)$. Hence
\[
 \begin{gathered}
 \Psi_j^\natural((x,y),(z,w))=\sum_\iota\alpha'_\iota(x,y)\beta'_\iota(z,w),\\
 \operatorname{rank}\Psi_j^\natural\le(D_*-j+1)R(D_*-j).
 \end{gathered}
\]
\end{proof}


\subsection{The eight-point inequality and the parallelogram law}\label{pg:sss:para}
We prove an inequality between eight points for pseudometrics of valuation type (Proposition~\ref{pg:prop:eight}) from Proposition~\ref{pg:prop:poly} and the growth of the sets $\mathcal P(n,m,l)$ (Lemma~\ref{pg:lem:grow}), and deduce that a valuation norm on $\R^2$ satisfies the parallelogram law (Theorem~\ref{pg:thm:para}). In \cite{abcQ} this is \S33.6.

\begin{lemma}\label{pg:lem:grow}
Let $c_0=\sup\{\log|\mathcal P(n,m,l)|/\sqrt m:\ n,l\in\N,\ m\ge1,\ \mathcal P(n,m,l)\ne\varnothing\}$.
\begin{enumerate}
\item[(a)] $0<c_0\le3$, and $\log|\mathcal P(n,m,l)|\le c_0\sqrt m$ whenever $\mathcal P(n,m,l)\ne\varnothing$.
\item[(b)] $R(j)\le(j+1)^4e^{c_0\sqrt{2j}}$ $(j\in\N)$.
\item[(c)] For $0<c_1<c_0$ there are $n,l\in\N$, $m\ge1$ with $c_1k\sqrt m\le\log|\mathcal P(kn,k^2m,kl)|\le c_0k\sqrt m$ for all $k\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $(1,0,1),(0,2,0)\in\mathcal P(3,6,2)$, so $c_0\ge\log2/\sqrt6$. For $t>0$, using $e^{s}-1\ge s$ and $\sum_kk^{-2}=\pi^2/6\le2$,
\[
 |\mathcal P(n,m,l)|\le e^{tm}\sum_{I\in\N^n}e^{-tw(I)}\le e^{tm}\prod_{j\ge1}(1-e^{-jt})^{-1},\qquad\log\prod_{j\ge1}(1-e^{-jt})^{-1}=\sum_{k\ge1}\frac1{k(e^{kt}-1)}\le\frac2t;
\]
$t=m^{-1/2}$ gives $\log|\mathcal P(n,m,l)|\le3\sqrt m$. For $m=0$, $\mathcal P(n,0,l)\subseteq\{0\}$.
(b) Pairs with $w(I)+w(J)\le j$ lie in $(\N^{n_1})^2$, $n_1=\lceil j/2\rceil$. Grouping by $(w(I),|I|,w(J),|J|)=(m_1,l_1,m_2,l_2)\in[0,j]^4$ and using (a) and $\sqrt{m_1}+\sqrt{m_2}\le\sqrt{2(m_1+m_2)}\le\sqrt{2j}$,
\[
 R(j)\le\sum_{m_1+m_2\le j}\sum_{l_1,l_2\le j}|\mathcal P(n_1,m_1,l_1)|\,|\mathcal P(n_1,m_2,l_2)|\le(j+1)^4e^{c_0\sqrt{2j}}.
\]
(c) Choose $n,m,l$ with $m\ge1$ and $\log|\mathcal P(n,m,l)|\ge c_1\sqrt m$. For $k\ge1$ the map $(I^{(0)},\dots,I^{(k-1)})\mapsto J$, $J_{ki+\rho}=I^{(\rho)}_i$ $(i<n,\ \rho<k)$, is injective from $\mathcal P(n,m,l)^k$ to $\mathcal P(kn,k^2m,kl)$, since $|J|=kl$ and
\[
 w(J)=\sum_{\rho<k}\sum_i\bigl(k(2i+1)+(2\rho+1-k)\bigr)I^{(\rho)}_i=\sum_{\rho<k}\bigl(km+(2\rho+1-k)l\bigr)=k^2m.
\]
So $\log|\mathcal P(kn,k^2m,kl)|\ge kc_1\sqrt m$; the upper bound is (a). For $k=0$ both sides are $0$.
\end{proof}

\begin{proposition}\label{pg:prop:eight}
Let $D$ be of valuation type on $Y$, $x,y\ge0$ and $a,b,c,e,p,p',q,q'\in Y$. Then
\[
 2\bigl(x\,D(a,c)+y\,D(e,b)\bigr)\le x\,\Sigma_1+y\,\Sigma_2+x^2+y^2+\tfrac12\bigl(D(p,p')^2+D(q,q')^2\bigr),
\]
\[
 \Sigma_1=D(a,p)+D(c,p')+D(a,q)+D(c,q'),\qquad\Sigma_2=D(b,p)+D(e,p')+D(e,q)+D(b,q').
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{pg:lem:vt}(e) we may take $D=d=d_F$ for a tensor valuation $F$ on $P$. Put $D_0=d(p,p')^2+d(q,q')^2$. Let $c_0$ be as in Lemma~\ref{pg:lem:grow}, $0<c_1<c_0$, and $n,m,l$ as in Lemma~\ref{pg:lem:grow}(c). For $t\ge1$ let $k=\lfloor tx\rfloor$, $k'=\lfloor ty\rfloor$, $\mathcal A=\mathcal P(kn,k^2m,kl)^2$, $\mathcal B=\mathcal P(k'n,k'^2m,k'l)^2$, $X=\log|\mathcal A|$, $Y_0=\log|\mathcal B|$, so
\[
 2c_1k\sqrt m\le X\le2c_0k\sqrt m,\qquad2c_1k'\sqrt m\le Y_0\le2c_0k'\sqrt m,
\]
and let $\Psi_0,\dots,\Psi_E$, $E=4m(k^2+k'^2)$, be given by Proposition~\ref{pg:prop:poly}. View $\Psi_j$ as a tensor on the legs $1,2,3,4$ with alphabets $\mathcal A,\mathcal B,\mathcal A,\mathcal B$ and positions $\mathbf y=(a,e,c,b)$. By Lemmas~\ref{pt:lem:basic}(d), \ref{pt:lem:diag} and~\ref{pt:lem:sum}(a), for some $j\le E$,
\[
 X\,d(a,c)+Y_0\,d(e,b)=F\Bigl(\sum_{i\le E}\Psi_i;\mathbf y\Bigr)\le F(\Psi_j;\mathbf y)+g_F(\mathbf y)\log(E+1).
\]
By Lemma~\ref{pg:lem:grow}(b), $(i+1)R(i)\le(E+1)^5e^{c_0\sqrt{2i}}$ for $i\le E$. Lemma~\ref{pg:lem:rank} with $V_1=\{1,2\}$, $V_2=\{3,4\}$, $(q,q')$, applied to $\Psi_j$, and with $V_1=\{1,4\}$, $V_2=\{3,2\}$, $(p,p')$, applied to $\Psi_j((\hat x,\hat y),(\hat z,\hat w))=\Psi_j^\natural((\hat x,\hat w),(\hat z,\hat y))$, gives
\[
 \begin{aligned}
 F(\Psi_j;\mathbf y)&\le X\bigl(d(a,q)+d(c,q')\bigr)+Y_0\bigl(d(e,q)+d(b,q')\bigr)+\bigl(5\log(E+1)+c_0\sqrt{2j}\bigr)d(q,q'),\\
 F(\Psi_j;\mathbf y)&\le X\bigl(d(a,p)+d(c,p')\bigr)+Y_0\bigl(d(b,p)+d(e,p')\bigr)+\bigl(5\log(E+1)+c_0\sqrt{2(E-j)}\bigr)d(p,p').
 \end{aligned}
\]
Add and use $\sqrt{2j}\,d(q,q')+\sqrt{2(E-j)}\,d(p,p')\le\sqrt{2ED_0}$ (Cauchy--Schwarz):
\[
 \begin{aligned}
 4c_1\sqrt m\bigl(k\,d(a,c)+k'\,d(e,b)\bigr)&\le2c_0\sqrt m\bigl(k\Sigma_1+k'\Sigma_2\bigr)+c_0\sqrt{8m(k^2+k'^2)D_0}\\
 &\quad+\bigl(5d(p,p')+5d(q,q')+2g_F(\mathbf y)\bigr)\log(E+1).
 \end{aligned}
\]
Divide by $2c_0\sqrt m\,t$ and let $t\to\infty$ ($k/t\to x$, $k'/t\to y$, $E=O(t^2)$), then $c_1\uparrow c_0$:
\[
 2\bigl(x\,d(a,c)+y\,d(e,b)\bigr)\le x\Sigma_1+y\Sigma_2+\sqrt{2(x^2+y^2)D_0}\le x\Sigma_1+y\Sigma_2+x^2+y^2+\tfrac12D_0,
\]
the last step by $2(x^2+y^2)D_0\le(x^2+y^2+\frac12D_0)^2$.
\end{proof}

A \emph{valuation norm} on $\R^2$ is a function $\mathsf N:\R^2\to\R$ such that $(u,v)\mapsto\mathsf N(u-v)$ is of valuation type on $\R^2$ and $\mathsf N(tu)=t\,\mathsf N(u)$ for $t\ge0$. By Lemma~\ref{pg:lem:vt}(d), $\mathsf N\ge0$, $\mathsf N(-u)=\mathsf N(u)$ and $\mathsf N(u+v)\le\mathsf N(u)+\mathsf N(v)$.

\begin{lemma}\label{pg:lem:smooth}
Let $\mathsf N$ be a valuation norm, $s,\delta\in\R^2$ and $k\ge1$ an integer. There is $z\in\R^2$ with
\[
 k\bigl(\mathsf N(z+\delta)+\mathsf N(z-\delta)+2\mathsf N(s)\bigr)\le2k\,\mathsf N(z+s)+6\,\mathsf N(\delta).
\]
\end{lemma}

\begin{proof}
Let
\[
 g_i=k^2s+i\delta,\qquad \Delta_i=\mathsf N(g_{i+2})-2\mathsf N(g_{i+1})+\mathsf N(g_i).
\]
Since $|\mathsf N(g_{i+1})-\mathsf N(g_i)|\le\mathsf N(\delta)$,
\[
 \sum_{i<k}\Delta_i=\bigl(\mathsf N(g_{k+1})-\mathsf N(g_k)\bigr)-\bigl(\mathsf N(g_1)-\mathsf N(g_0)\bigr)\le2\mathsf N(\delta),
\]
so $k\Delta_i\le2\mathsf N(\delta)$ for some $i<k$. Let $z=g_{i+1}$. Then $(k^2+1)z=k^2(z+s)+(i+1)\delta$ and $z-(i+1)\delta=k^2s$, whence
\[
 (k^2+1)\mathsf N(z)\le k^2\mathsf N(z+s)+(i+1)\mathsf N(\delta),\qquad k^2\mathsf N(s)\le\mathsf N(z)+(i+1)\mathsf N(\delta).
\]
Adding and using $i+1\le k$: $k(\mathsf N(z)+\mathsf N(s))\le k\,\mathsf N(z+s)+2\mathsf N(\delta)$. Together with $k(\mathsf N(z+\delta)+\mathsf N(z-\delta)-2\mathsf N(z))=k\Delta_i\le2\mathsf N(\delta)$ this is the claim.
\end{proof}

\begin{theorem}\label{pg:thm:para}
For a valuation norm $\mathsf N$ on $\R^2$ and $u,v\in\R^2$:
\[
 \mathsf N(u+v)^2+\mathsf N(u-v)^2=2\,\mathsf N(u)^2+2\,\mathsf N(v)^2.
\]
\end{theorem}

\begin{proof}
First let $s,\delta\in\R^2$, $k\ge1$; take $z$ for $(s,\delta,k)$ and $w$ for $(\delta,s,k)$ in Lemma~\ref{pg:lem:smooth}. Apply Proposition~\ref{pg:prop:eight} to $D(u',v')=\mathsf N(u'-v')$ with $x=2\mathsf N(s)$, $y=2\mathsf N(\delta)$ and
\[
 a=z+s,\ c=-(z+s),\ b=w+\delta,\ e=-(w+\delta),\ p=s+\delta,\ p'=-p,\ q=s-\delta,\ q'=-q.
\]
By $\mathsf N(-u)=\mathsf N(u)$ and $\mathsf N(2u)=2\mathsf N(u)$:
\[
 \begin{gathered}
 D(a,c)=\mathsf N(2(z+s))=2\mathsf N(z+s),\quad D(e,b)=\mathsf N(-2(w+\delta))=2\mathsf N(w+\delta),\\
 D(p,p')=\mathsf N(2(s+\delta))=2\mathsf N(s+\delta),\quad D(q,q')=\mathsf N(2(s-\delta))=2\mathsf N(s-\delta),\\
 D(a,p)=\mathsf N(z-\delta),\ D(c,p')=\mathsf N(-z+\delta),\ D(a,q)=\mathsf N(z+\delta),\ D(c,q')=\mathsf N(-z-\delta),\\
 D(b,p)=\mathsf N(w-s),\ D(e,p')=\mathsf N(-w+s),\ D(e,q)=\mathsf N(-w-s),\ D(b,q')=\mathsf N(w+s),
 \end{gathered}
\]
so $\Sigma_1=2(\mathsf N(z-\delta)+\mathsf N(z+\delta))$ and $\Sigma_2=2(\mathsf N(w-s)+\mathsf N(w+s))$. With Lemma~\ref{pg:lem:smooth}, $\Sigma_1\le4\mathsf N(z+s)-4\mathsf N(s)+12\mathsf N(\delta)/k$ and $\Sigma_2\le4\mathsf N(w+\delta)-4\mathsf N(\delta)+12\mathsf N(s)/k$, so Proposition~\ref{pg:prop:eight} gives
\[
 0\le-4x\mathsf N(s)-4y\mathsf N(\delta)+\frac{12}k\bigl(x\mathsf N(\delta)+y\mathsf N(s)\bigr)+x^2+y^2+2\bigl(\mathsf N(s+\delta)^2+\mathsf N(s-\delta)^2\bigr),
\]
that is, $4\mathsf N(s)^2+4\mathsf N(\delta)^2\le2(\mathsf N(s+\delta)^2+\mathsf N(s-\delta)^2)+48\mathsf N(s)\mathsf N(\delta)/k$. Letting $k\to\infty$,
\[
 2\mathsf N(s)^2+2\mathsf N(\delta)^2\le\mathsf N(s+\delta)^2+\mathsf N(s-\delta)^2\qquad(s,\delta\in\R^2).
\]
With $(s,\delta)=(u,v)$ this is one inequality; with $(s,\delta)=(u+v,u-v)$ it gives $2\mathsf N(u+v)^2+2\mathsf N(u-v)^2\le\mathsf N(2u)^2+\mathsf N(2v)^2=4\mathsf N(u)^2+4\mathsf N(v)^2$, the other.
\end{proof}


\subsection{The comparison inequality}\label{pg:sss:cat}
We prove the comparison inequality $d(c,z)^2\le(1-r)d(x,z)^2+r\,d(v,z)^2-r(1-r)d(x,v)^2$ for an $r$-division point $c$ of $(x,v)$ and every tensor valuation (Theorem~\ref{pg:thm:cat}). A rescaling limit at a point of a geodesic produces a valuation norm on $\R^2$ (Lemma~\ref{pg:lem:cone}, Lemma~\ref{pg:lem:quad}, Proposition~\ref{pg:prop:flatN}), Theorem~\ref{pg:thm:para} gives the inequality along geodesics (Corollary~\ref{pg:cor:CN}), and a maximum argument gives the general case. We use \S\S\ref{pg:sss:metric}--\ref{pg:sss:para}. In \cite{abcQ} this is \S33.3.

\begin{lemma}\label{pg:lem:cone}
Let $G$ be a tensor valuation on $Q$, $o\in Q$, and $\mathcal V$ an ultrafilter on $(0,1)$ containing $(0,\delta)$ for every $\delta>0$. Let $\mathcal Z$ be the set of maps $z:(0,1)\to Q$ with $d_G(o,z(\epsilon ))\le C_z\epsilon$ for $0<\epsilon <\delta_z$, for some $C_z,\delta_z>0$. There is a tensor valuation $G_*$ on $\mathcal Z$ with
\[
 d_*(z,z')=\lim_{\mathcal V}\epsilon ^{-1}d_G(z(\epsilon ),z'(\epsilon ))\qquad(z,z'\in\mathcal Z),\qquad d_*=d_{G_*}.
\]
In particular, for $z,z',y,y'\in\mathcal Z$, $c,\varrho\in\R$ and $g:(0,1)\to\R$ with $g(\epsilon )\to c$ $(\epsilon \downarrow0)$, each of the following, assumed for all small $\epsilon >0$, implies the stated conclusion:
\[
 \begin{gathered}
 d_G(z(\epsilon ),z'(\epsilon ))\le \epsilon \,g(\epsilon )\Rightarrow d_*(z,z')\le c,\qquad d_G(z(\epsilon ),z'(\epsilon ))\ge \epsilon \,g(\epsilon )\Rightarrow d_*(z,z')\ge c,\\
 d_G(z(\epsilon ),z'(\epsilon ))=\varrho\,d_G(y(\epsilon ),y'(\epsilon ))\Rightarrow d_*(z,z')=\varrho\,d_*(y,y').
 \end{gathered}
\]
Moreover, if $z\in\mathcal Z$ and $d_G(z(\epsilon ),z'(\epsilon ))\le \epsilon \,g(\epsilon )$ for small $\epsilon $, then $z'\in\mathcal Z$.
\end{lemma}

\begin{proof}
For $\epsilon \in(0,1)$ let $F_\epsilon (T;y)=\epsilon ^{-1}G(T;(y_v(\epsilon ))_v)$, a tensor valuation on $\mathcal Z$ by Lemma~\ref{pt:lem:pull}(a), with $d_{F_\epsilon }(z,z')=\epsilon ^{-1}d_G(z(\epsilon ),z'(\epsilon ))\le C_z+C_{z'}$ for $\epsilon <\min(\delta_z,\delta_{z'})$. By Lemma~\ref{pt:lem:pull}(c),(b) the limit $G_*=\lim_{\mathcal V}F_\epsilon $ exists and is a tensor valuation, and $d_{G_*}=\lim_{\mathcal V}d_{F_\epsilon }$.

The three implications follow since every $(0,\delta)$ belongs to $\mathcal V$; the last from $d_G(o,z'(\epsilon ))\le \epsilon (C_z+g(\epsilon ))$.
\end{proof}

In Lemma~\ref{pg:lem:quad} and Proposition~\ref{pg:prop:flatN}, $G$ is a geodesic tensor valuation on $Q$ with division map $m$ (\S\ref{pg:sss:div}), $d=d_G$, $\gamma:[-1,2]\to Q$ satisfies $d(\gamma(s),\gamma(t))=|s-t|$, $A\in Q$, $L(s)=d(\gamma(s),A)$ and $h=L(0)$. Corollary~\ref{pg:cor:conv} applies to $G$. Since $\gamma((1-b)s+bt)$ is a $b$-division point of $(\gamma(s),\gamma(t))$ and $A$ one of $(A,A)$, Corollary~\ref{pg:cor:conv}(a) shows that $L$ is convex on $[-1,2]$; it is $1$-Lipschitz. Hence the right derivative $\beta=\lim_{\epsilon \downarrow0}(L(\epsilon )-h)/\epsilon $ exists and
\begin{equation}\label{pg:eq:Lder}
 L(\epsilon s)=h+\epsilon \beta s+o(\epsilon )\qquad(\epsilon \downarrow0,\ s\ge0\text{ fixed}).
\end{equation}
Let $Q_+=[0,\infty)^2$, $o=\gamma(0)$, $\mathcal V$, $\mathcal Z$, $G_*$, $d_*$ as in Lemma~\ref{pg:lem:cone}. For $s\ge0$ let $\gamma_s(\epsilon )=\gamma(\epsilon s)$, and for $x=(x_1,x_2)\in Q_+$ let $\Gamma x(\epsilon )=m(\gamma(\epsilon x_1),A,\epsilon x_2)$ (for $\epsilon $ with $\epsilon x_1\le2$, $\epsilon x_2\le1$; $\Gamma x(\epsilon )=o$ otherwise). Only small $\epsilon $ matter below. For small $\epsilon $
\begin{equation}\label{pg:eq:Gam}
 d(\gamma(\epsilon x_1),\Gamma x(\epsilon ))=\epsilon x_2L(\epsilon x_1),\qquad d(\Gamma x(\epsilon ),A)=(1-\epsilon x_2)L(\epsilon x_1),
\end{equation}
so $\gamma_s,\Gamma x\in\mathcal Z$ by $d(o,\Gamma x(\epsilon ))\le \epsilon x_1+\epsilon x_2(h+\epsilon x_1)$.

\begin{lemma}\label{pg:lem:quad}
Put $w(x,y)=d_*(\Gamma x,\Gamma y)$ for $x,y\in Q_+$. Then:
\begin{enumerate}
\item[(D)] for $x,y\in Q_+$ and $r\in[0,1]$, $\Gamma((1-r)x+ry)$ is an $r$-division point of $(\Gamma x,\Gamma y)$ for $d_*$;
\item[(V)] $w((s,t),(s,t'))=h|t-t'|$;
\item[(H)] $w((s,t),(s',t))\le|s-s'|=w((s,0),(s',0))$;
\item[(T)] $w((1+a,0),(1,1))\le L(a)$ for $a\in[-1,2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Claim.} Let $s,t\ge0$, $z\in\mathcal Z$ and $g_1,g_2\to th$ $(\epsilon \downarrow0)$ with $d(\gamma(\epsilon s),z(\epsilon ))\le \epsilon g_1(\epsilon )$ and $d(z(\epsilon ),A)\le L(\epsilon s)-\epsilon g_2(\epsilon )$ for small $\epsilon $. Put $\hat z(\epsilon )=m(z(\epsilon ),A,\epsilon t)$. Then $\hat z\in\mathcal Z$ and $z$ is a $\tfrac12$-division point of $(\gamma_s,\hat z)$ for $d_*$.

Indeed $d(z(\epsilon ),\hat z(\epsilon ))=\epsilon t\,d(z(\epsilon ),A)\le \epsilon \,t(L(\epsilon s)-\epsilon g_2(\epsilon ))$ with $t(L(\epsilon s)-\epsilon g_2(\epsilon ))\to th$, so $d_*(z,\hat z)\le th$; $d_*(\gamma_s,z)\le th$; and
\[
 \begin{gathered}
 d(\gamma(\epsilon s),\hat z(\epsilon ))\ge L(\epsilon s)-(1-\epsilon t)d(z(\epsilon ),A)\ge \epsilon \bigl(tL(\epsilon s)+(1-\epsilon t)g_2(\epsilon )\bigr),\\
 tL(\epsilon s)+(1-\epsilon t)g_2(\epsilon )\to2th,
 \end{gathered}
\]
so $d_*(\gamma_s,\hat z)\ge2th\ge d_*(\gamma_s,z)+d_*(z,\hat z)$, and all three are equalities.

(D) Let $v=(1-r)x+ry$ and $u(\epsilon )=m(\Gamma x(\epsilon ),\Gamma y(\epsilon ),r)$. As $\gamma(\epsilon v_1)$ is an $r$-division point of $(\gamma(\epsilon x_1),\gamma(\epsilon y_1))$, Corollary~\ref{pg:cor:conv}(a) and \eqref{pg:eq:Gam} give
\[
 \begin{aligned}
 d(\gamma(\epsilon v_1),u(\epsilon ))&\le \epsilon \,g_1(\epsilon ),\qquad g_1(\epsilon )=(1-r)x_2L(\epsilon x_1)+ry_2L(\epsilon y_1)\to v_2h,\\
 d(u(\epsilon ),A)&\le(1-r)(1-\epsilon x_2)L(\epsilon x_1)+r(1-\epsilon y_2)L(\epsilon y_1)=L(\epsilon v_1)-\epsilon \,g_2(\epsilon ),
 \end{aligned}
\]
with $g_2(\epsilon )=g_1(\epsilon )-\epsilon ^{-1}\bigl((1-r)L(\epsilon x_1)+rL(\epsilon y_1)-L(\epsilon v_1)\bigr)\to v_2h$ by \eqref{pg:eq:Lder}. So $u\in\mathcal Z$, and the Claim applies to $(u,v_1,v_2)$ and, by \eqref{pg:eq:Gam} with $g_1=g_2=v_2L(\epsilon v_1)$, to $(\Gamma v,v_1,v_2)$.

Both $u$ and $\Gamma v$ are $\frac12$-division points of $(\gamma_{v_1},\hat u)$, resp. $(\gamma_{v_1},\widehat{\Gamma v})$, so Corollary~\ref{pg:cor:conv}(a) for $G_*$ gives $d_*(u,\Gamma v)\le\frac12d_*(\hat u,\widehat{\Gamma v})$.

As $\hat u(\epsilon )$, $\widehat{\Gamma v}(\epsilon )$ are $\epsilon v_2$-division points of $(u(\epsilon ),A)$, $(\Gamma v(\epsilon ),A)$, Corollary~\ref{pg:cor:conv}(a) for $G$ gives $d(\hat u(\epsilon ),\widehat{\Gamma v}(\epsilon ))\le d(u(\epsilon ),\Gamma v(\epsilon ))$, so $d_*(\hat u,\widehat{\Gamma v})\le d_*(u,\Gamma v)$.

Hence $d_*(u,\Gamma v)=0$. Since $u(\epsilon )$ is an $r$-division point of $(\Gamma x(\epsilon ),\Gamma y(\epsilon ))$, Lemma~\ref{pg:lem:cone} shows that $u$, hence $\Gamma v$, is an $r$-division point of $(\Gamma x,\Gamma y)$ for $d_*$.

(V) By \eqref{pg:eq:Gam}, $d(\gamma(\epsilon s),\Gamma(s,0)(\epsilon ))=0$ and $d(\Gamma(s,0)(\epsilon ),\Gamma(s,t')(\epsilon ))=\epsilon t'L(\epsilon s)$, so $w((s,0),(s,t'))=t'h$. For $0\le t\le t'$, $t'>0$, $(s,t)=(1-\frac t{t'})(s,0)+\frac t{t'}(s,t')$, and (D) gives
\[
 w((s,t),(s,t'))=(1-\frac t{t'})t'h=(t'-t)h.
\]

(H) $\Gamma(s,t)(\epsilon )$, $\Gamma(s',t)(\epsilon )$ are $\epsilon t$-division points of $(\gamma(\epsilon s),A)$, $(\gamma(\epsilon s'),A)$, so
\[
 d(\Gamma(s,t)(\epsilon ),\Gamma(s',t)(\epsilon ))\le(1-\epsilon t)\epsilon |s-s'|;
\]
and $d(\Gamma(s,0)(\epsilon ),\Gamma(s',0)(\epsilon ))=d(\gamma(\epsilon s),\gamma(\epsilon s'))=\epsilon |s-s'|$.

(T) For small $\epsilon $, $\gamma(\epsilon (1+a))$ is an $\epsilon $-division point of $(\gamma(\epsilon ),\gamma(\epsilon +a))$ (as $(1-\epsilon )\epsilon +\epsilon (\epsilon +a)=\epsilon +\epsilon a$ and $\epsilon +a\in[-1,2]$), and $\Gamma(1,1)(\epsilon )$ one of $(\gamma(\epsilon ),A)$.

Corollary~\ref{pg:cor:conv}(a) and the Lipschitz bound give $d(\gamma(\epsilon (1+a)),\Gamma(1,1)(\epsilon ))\le \epsilon L(\epsilon +a)\le \epsilon (L(a)+\epsilon )$; with $d(\gamma(\epsilon (1+a)),\Gamma(1+a,0)(\epsilon ))=0$ this gives (T).
\end{proof}

\begin{proposition}\label{pg:prop:flatN}
In the setting above there is a valuation norm $\mathsf N$ on $\R^2$ with
\[
 \mathsf N(1,0)=1,\qquad\mathsf N(0,-1)=h,\qquad\mathsf N(a,-1)\le L(a)\quad(a\in[-1,2)).
\]
\end{proposition}

\begin{proof}
Let $w$ be as in Lemma~\ref{pg:lem:quad}. By the triangle inequality through $(y_1,x_2)$, (H) and (V),
\begin{equation}\label{pg:eq:wbound}
 w(x,y)\le|x_1-y_1|+h|x_2-y_2|\qquad(x,y\in Q_+).
\end{equation}
\emph{Translation.} For $x,y,z\in Q_+$ and $r\in(0,1]$, $x+z$ is the affine $r$-division point of $(x,x+r^{-1}z)$, and likewise for $y$. By (D) and Corollary~\ref{pg:cor:conv}(a) for $G_*$, and \eqref{pg:eq:wbound},
\[
 w(x+z,y+z)\le(1-r)w(x,y)+r\,w(x+r^{-1}z,y+r^{-1}z)\le(1-r)w(x,y)+r\bigl(|x_1-y_1|+h|x_2-y_2|\bigr);
\]
$r\to0$ gives $w(x+z,y+z)\le w(x,y)$. Put $\mathsf N(v)=\inf\{w(v+x,x):x,v+x\in Q_+\}\ge0$. For $u,v\in\R^2$ and $z\to\infty$ in $Q_+$ (along the filter generated by $\{z\ge z_0\}$), $w(u+z,v+z)$ is defined eventually, non-increasing in $z$, at least $\mathsf N(u-v)$, and below any $w(u-v+x,x)$ once $z\ge v-x$ (apply the translation bound with $v-x+z\in Q_+$). Hence
\[
 \mathsf N(u-v)=\lim_{z\to\infty}w(u+z,v+z).
\]
With $\Gamma_z(u)=\Gamma(u+z)$ for $u+z\in Q_+$ and $\Gamma_z(u)=\Gamma(0)$ otherwise, $d_*(\Gamma_z u,\Gamma_z v)$ is of valuation type on $\R^2$ (Lemma~\ref{pg:lem:vt}(a),(b)) and tends to $\mathsf N(u-v)$, so $(u,v)\mapsto\mathsf N(u-v)$ is of valuation type (Lemma~\ref{pg:lem:vt}(c)).

\emph{Homogeneity.} For $r\in[0,1]$ and $z,v+z\in Q_+$, (D) gives $w(z,z+rv)=r\,w(z,z+v)$; letting $z\to\infty$, $\mathsf N(rv)=r\mathsf N(v)$ (as $\mathsf N(-u)=\mathsf N(u)$ by Lemma~\ref{pg:lem:vt}(d)). For $r>1$ apply this to $r^{-1}$ and $rv$. So $\mathsf N$ is a valuation norm.

\emph{Values.} For $z=(s,t)\in Q_+$ with $t\ge1$, (V) gives $w((s,t-1),(s,t))=h$, so $\mathsf N(0,-1)=h$. By (T),
\[
 \mathsf N(a,-1)\le w((1+a,0),(1,1))\le L(a).
\]
Finally $w((s,t),(s+1,t))\le1$ by \eqref{pg:eq:wbound}, and for $r\in(0,1]$, by (D), (H), (V),
\[
 w((s,t),(s+1,t))=r\,w((s,t),(s+r^{-1},t))\ge r\bigl(w((s,0),(s+r^{-1},0))-2th\bigr)=1-2rth;
\]
$r\to0$ gives $w((s,t)+(1,0),(s,t))=1$ for all $(s,t)\in Q_+$, so $\mathsf N(1,0)=1$.
\end{proof}

\begin{corollary}\label{pg:cor:CN}
Let $F$ be a tensor valuation on $P$, $d=d_F$, $l>0$, $\gamma:[-1,2]\to P$ with $d(\gamma(s),\gamma(t))=l|s-t|$, and $z\in P$. Then
\[
 2d(\gamma(0),z)^2+2l^2\le d(\gamma(1),z)^2+d(\gamma(-1),z)^2.
\]
\end{corollary}

\begin{proof}
Let $(Q,\iota,G)$ be a geodesic extension of $l^{-1}F$ (Theorem~\ref{pg:thm:geod}, Lemma~\ref{pt:lem:pull}(a)), so $d_G(\iota p,\iota q)=l^{-1}d(p,q)$. Apply Proposition~\ref{pg:prop:flatN} to $\iota\circ\gamma$ and $A=\iota z$, so $L(s)=l^{-1}d(\gamma(s),z)$. By Theorem~\ref{pg:thm:para} with $u=(0,-1)$, $v=(1,0)$, and $\mathsf N\ge0$,
\[
 2L(0)^2+2=2\mathsf N(0,-1)^2+2\mathsf N(1,0)^2=\mathsf N(1,-1)^2+\mathsf N(-1,-1)^2\le L(1)^2+L(-1)^2.
\]
Multiply by $l^2$.
\end{proof}

\begin{theorem}\label{pg:thm:cat}
Let $F$ be a tensor valuation on $P$, $d=d_F$, $x,v,z\in P$, $r\in[0,1]$ and $c$ an $r$-division point of $(x,v)$. Then
\[
 d(c,z)^2\le(1-r)\,d(x,z)^2+r\,d(v,z)^2-r(1-r)\,d(x,v)^2.
\]
\end{theorem}

\begin{proof}
If $d(x,v)=0$, then $d(c,x)=d(c,v)=0$ and both sides equal $d(x,z)^2=d(v,z)^2$. Let $\ell_0=d(x,v)>0$, and let $(Q,\iota,G)$ be a geodesic extension of $F$ (Theorem~\ref{pg:thm:geod}); we identify $P$ with $\iota(P)$ and write $d=d_G$. Put $\mu(s)=m(x,v,s)$. By Corollary~\ref{pg:cor:conv}(b) and Proposition~\ref{pg:prop:unique},
\[
 \begin{gathered}
 d(\mu(s),\mu(s'))=|s-s'|\ell_0,\\
 d(\mu(r),c)=d(\mu(0),x)=d(\mu(1),v)=0.
 \end{gathered}
\]
For $\varepsilon>0$ let
\[
 f_\varepsilon(s)=d(\mu(s),z)^2-(1-s)\,d(x,z)^2-s\,d(v,z)^2+s(1-s)(\ell_0^2-\varepsilon)\qquad(s\in[0,1]),
\]
continuous since $s\mapsto d(\mu(s),z)$ is $\ell_0$-Lipschitz, with $f_\varepsilon(0)=f_\varepsilon(1)=0$. Let $s_0$ be a maximum point of $f_\varepsilon$ on $[0,1]$. If $0<s_0<1$, choose $\sigma>0$ with $s_0-\sigma\ge0$, $s_0+2\sigma\le1$; Corollary~\ref{pg:cor:CN} for $\gamma(t)=\mu(s_0+t\sigma)$, $l=\sigma\ell_0$ gives
\[
 f_\varepsilon(s_0+\sigma)+f_\varepsilon(s_0-\sigma)-2f_\varepsilon(s_0)\ge2\sigma^2\ell_0^2-2\sigma^2(\ell_0^2-\varepsilon)=2\sigma^2\varepsilon>0,
\]
since the linear terms cancel and $s\mapsto s(1-s)$ has second difference $-2\sigma^2$; this contradicts maximality. So $\max f_\varepsilon=0$, $f_\varepsilon(r)\le0$, and $\varepsilon\to0$ gives the claim, as $d(c,z)=d(\mu(r),z)$.
\end{proof}


\section{Integral comparison and homogeneous flats}\label{nf:heading238}
\sectionopening{In this section, we develop the integral comparison of tensors and the separation argument that produces admissible valuations. We begin in \S\ref{pc:sss:calc} with calculus of the integral comparison.}

\subsection{Calculus of the integral comparison}\label{pc:sss:calc}
We prove the rules for the integral comparison $\trianglelefteq_{\mathcal O}$ of \S\ref{pm:sss:notation}: an equivalent form with real coefficients (Lemma~\ref{pc:lem:relax}), and invariance under local images, transitivity, compatibility with tensor products, groupings and direct sums, and the removal of a small diagonal (Proposition~\ref{pc:prop:calc}).

They are used in \S\ref{pc:sss:sep} for the separation of tensors by admissible valuations (Theorem~\ref{pc:thm:sep}) and in \S\ref{pc:sss:adm} for the admissible form of the extension under an average (Theorem~\ref{pc:thm:admavg}). We use the notation of \S\ref{pm:sss:notation} and the conventions of \S\ref{pt:sss:tensor}. In \cite{abcQ} this is \S32.4.

Throughout, $\mathcal O$ is a threshold class, tensors are integral and have a common nonempty finite set of legs $V$; $S$ has the alphabets $X_v$, $T$ the alphabets $Y_v$, and a \emph{sign matrix} is a matrix with entries in $\{0,\pm1\}$. Let $\mathcal O^{\le}$ be the set of functions $f$ on $[1,\infty)$ with $f\le h$ on $[1,\infty)$ for some $h\in\mathcal O$; it contains every function below one of its members. By the definition of a threshold class, for $f,g\in\mathcal O^{\le}$ and $K\ge1$:
\begin{equation}\label{pc:eq:thr}
 \text{constants}\in\mathcal O^{\le},\qquad\max(f,g)\in\mathcal O^{\le},\qquad\bigl(C\mapsto Kf(KC)+KC\bigr)\in\mathcal O^{\le}.
\end{equation}
In particular $C\mapsto KC$ and, for $f\ge0$, $C\mapsto Kf(KC)+c$ $(0\le c\le K)$ belong to $\mathcal O^{\le}$.
For $n\ge1$, $\eta>0$, $C\ge1$ and $A\ge0$ we write $\mathfrak A_n(S,T;\eta,C,A)$ if for every $\theta\in\R$ there are $J\le e^{\eta n}$, $\alpha_j\in\R$, matrices $A_{j,v}\in\Z^{X_v^n\times Y_v^n}$ with entries of absolute value at most $e^{An}$ $(j\le J)$ and an integral $Z$ with
\begin{equation}\label{pc:eq:A}
 \Bigl|\theta S^{\otimes n}(x)-\sum_{j\le J}\alpha_j\bigl((\otimes_vA_{j,v})T^{\otimes n}\bigr)(x)-Z(x)\Bigr|\le e^{-Cn}\qquad\Bigl(x\in\prod_vX_v^n\Bigr),
\end{equation}
and $\mathfrak A^\circ_n(S,T;\eta,C)$ if this holds with $\alpha_j\in\{2^{-h}:h\in\N\}$ and sign matrices $A_{j,v}$. Then
\begin{equation}\label{pc:eq:defO}
 S\trianglelefteq_{\mathcal O}T\iff\forall\eta>0\ \exists n_0\in\mathcal O^{\le},\ n_0\ge1:\ \mathfrak A^\circ_n(S,T;\eta,C)\quad(C\ge1,\ n\ge n_0(C)).
\end{equation}
This is the definition of \S\ref{pm:sss:notation}: a threshold $n_0\in\mathcal O$ there gives $\max(n_0,1)\in\mathcal O^{\le}$ here, and $n_0\in\mathcal O^{\le}$ here is bounded by some $h\in\mathcal O$, which serves there.
The statements $\mathfrak A_n$, $\mathfrak A^\circ_n$ do not change if $S^{\otimes n}$ and $T^{\otimes n}$ are composed with bijections of the alphabets $X_v^n$, resp.\ $Y_v^n$, at every leg (conjugate the matrices by permutation matrices). We use this without comment to identify $(S\otimes U)^{\otimes n}$ with $S^{\otimes n}\otimes U^{\otimes n}$, $(S^{\otimes m})^{\otimes l}$ with $S^{\otimes ml}$, and $(h_*S)^{\otimes n}$ with $h_*(S^{\otimes n})$.

Put $\|T\|=\max(1,\max_y|T(y)|)$ and $H_T=\log\bigl(\|T\|\prod_v\max(1,|Y_v|)\bigr)$. For sign matrices $A_v$ the tensor $(\otimes_vA_v)T^{\otimes n}$ is integral with entries of absolute value at most $e^{H_Tn}$.

\begin{lemma}\label{pc:lem:relax}
\begin{enumerate}
\item[(a)] For $\eta>0$, $A\ge0$ there is $n_1=n_1(\eta,A,|V|,H_T)$ such that $\mathfrak A_n(S,T;\allowbreak\eta/2,C+1,A)$ implies $\mathfrak A^\circ_n(S,T;\eta,C)$ for $n\ge\max(C,n_1)$.
\item[(b)] $S\trianglelefteq_{\mathcal O}T$ if and only if for every $\eta>0$ there are $A\ge0$ and $n_0\in\mathcal O^{\le}$ with $\mathfrak A_n(S,T;\eta,C,A)$ for all $C\ge1$ and $n\ge n_0(C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let
\[
 K=\lfloor An/\log2\rfloor+1,\qquad D=\lceil(C+H_T+\eta+2)n/\log2\rceil.
\]
Every integer $a$ with $|a|\le e^{An}$ is $\pm\sum_{i<K}\varepsilon_i2^i$, $\varepsilon_i\in\{0,1\}$; so $A_{j,v}=\sum_{i<K}2^iA_{j,v,i}$ with sign matrices $A_{j,v,i}$ and
\[
 \alpha_j(\otimes_vA_{j,v})T^{\otimes n}=\sum_{\iota\in[K]^V}\beta_{j,\iota}Y_{j,\iota},\qquad\beta_{j,\iota}=2^{\sum_v\iota_v}\alpha_j,\quad Y_{j,\iota}=(\otimes_vA_{j,v,\iota_v})T^{\otimes n},\quad|Y_{j,\iota}|\le e^{H_Tn}.
\]
Write $\beta_{j,\iota}=b+\sum_{h=1}^D\varepsilon_h2^{-h}+r$ with $b\in\Z$, $\varepsilon_h\in\{0,1\}$, $0\le r<2^{-D}$. Then $bY_{j,\iota}$ is integral and $|rY_{j,\iota}|\le e^{H_Tn}2^{-D}\le e^{-(C+\eta+2)n}$. Hence $\theta S^{\otimes n}$ differs from an integral tensor plus $\sum_{j,\iota,h}\varepsilon_h2^{-h}Y_{j,\iota}$ by at most $e^{-(C+1)n}+e^{\eta n/2}K^{|V|}e^{-(C+\eta+2)n}$, with at most $e^{\eta n/2}K^{|V|}D$ terms.

For $n\ge C$ we have $K\le(2A+2)n$ and $D\le c\,n^2$ with $c$ depending on $H_T,\eta$; choose $n_1$ with $K^{|V|}D\le e^{\eta n/2}$ and $K^{|V|}\le e^n$ for $n\ge\max(C,n_1)$. Then the error is at most $2e^{-(C+1)n}\le e^{-Cn}$ and the count at most $e^{\eta n}$.

(b) $\mathfrak A^\circ_n(S,T;\eta,C)$ implies $\mathfrak A_n(S,T;\eta,C,0)$, which gives ``only if''. Conversely, given $\eta$, let $A$, $n_0\ge0$ be as assumed for $\eta/2$. For $n\ge n_0'(C)=\max(2n_0(2C),C,n_1(\eta,A,|V|,H_T))$, $\mathfrak A_n(S,T;\eta/2,2C,A)$ holds and implies $\mathfrak A_n(S,T;\eta/2,C+1,A)$, hence $\mathfrak A^\circ_n(S,T;\eta,C)$ by (a). By \eqref{pc:eq:thr}, $n_0'\in\mathcal O^{\le}$, and \eqref{pc:eq:defO} gives $S\trianglelefteq_{\mathcal O}T$.
\end{proof}

For tensors $T_i$ $(i\in I)$ on the legs $V$ with alphabets $Y_{i,v}$, the \emph{direct sum} $\bigoplus_iT_i$ has the alphabets $\bigsqcup_iY_{i,v}$ and the values $T_i(y)$ at $y\in\prod_vY_{i,v}$ $(i\in I)$, and $0$ at all other points. For $J\ge0$ put $D_J=\mathrm{Eq}^V_{[J]}$.

\begin{proposition}\label{pc:prop:calc}
Let $S,S',T,T',U$ be integral tensors on the legs $V$.
\begin{enumerate}
\item[(a)] $0\trianglelefteq_{\mathcal O}T$; if $S\trianglelefteq_{\mathcal O}0$ then $S=0$.
\item[(b)] If $S=(\otimes_vA_v)T$ with rational matrices $A_v$, then $S\trianglelefteq_{\mathcal O}T$. For nonzero integers $a,b$, $aS\trianglelefteq_{\mathcal O}bT\iff S\trianglelefteq_{\mathcal O}T$. If $S\simeq S'$, $T\simeq T'$, then $S\trianglelefteq_{\mathcal O}T\iff S'\trianglelefteq_{\mathcal O}T'$.
\item[(c)] If $S\trianglelefteq_{\mathcal O}T$ and $T\trianglelefteq_{\mathcal O}U$, then $S\trianglelefteq_{\mathcal O}U$.
\item[(d)] If $S\trianglelefteq_{\mathcal O}T$, then $S\otimes U\trianglelefteq_{\mathcal O}T\otimes U$.
\item[(e)] If $S\trianglelefteq_{\mathcal O}T$ and $h:V\to V'$, then $h_*S\trianglelefteq_{\mathcal O}h_*T$.
\item[(f)] Let $I$ be finite and nonempty, $S_i\trianglelefteq_{\mathcal O}T_i$ $(i\in I)$, where all $S_i$ have the same alphabets. Then $\sum_iS_i\trianglelefteq_{\mathcal O}\bigoplus_iT_i$.
\item[(g)] Let $T\ne0$, and suppose that for every $\xi>0$ there are $m\ge1$ and $1\le J\le e^{\xi m}$ with $S^{\otimes m}\trianglelefteq_{\mathcal O}D_J\otimes T^{\otimes m}$. Then $S\trianglelefteq_{\mathcal O}T$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\mathfrak A^\circ_n(0,T;\eta,C)$ holds with $J=0$, $Z=0$. If $S\trianglelefteq_{\mathcal O}0$ and $S(x)\ne0$, let $n\ge n_0(1)$ for $\eta=1$ and $\theta=\frac12S(x)^{-n}$; at the point $(x,\dots,x)$, \eqref{pc:eq:A} gives $|\frac12-Z|\le e^{-n}<\frac12$ for an integer $Z$, which is impossible.

(b) Choose an integer $d\ge1$ with $dA_v$ integral and $a_0\ge1$ bounding the entries of all $dA_v$. Then $\theta S^{\otimes n}=\theta d^{-|V|n}(\otimes_v(dA_v)^{\otimes n})T^{\otimes n}$, so $\mathfrak A_n(S,T;\eta,C,\log a_0)$ holds for all $n\ge1$ with $J=1$, $Z=0$, and Lemma~\ref{pc:lem:relax}(b) applies. Replacing $\theta$ by $\theta a^n$ shows $\mathfrak A^\circ_n(aS,T;\eta,C)\iff\mathfrak A^\circ_n(S,T;\eta,C)$.

Since $(bT)^{\otimes n}=b^nT^{\otimes n}$, $\mathfrak A^\circ_n(S,bT;\eta,C)$ implies $\mathfrak A_n(S,T;\eta,C,0)$ (coefficients $2^{-h_j}b^n$) and $\mathfrak A^\circ_n(S,T;\eta,C)$ implies $\mathfrak A_n(S,bT;\eta,C,0)$ (coefficients $2^{-h_j}b^{-n}$); Lemma~\ref{pc:lem:relax}(b) gives the second claim. The third follows from the first and (c), which is proved without it.

(c) If $T=0$, then $S=0$ by (a) and $0\trianglelefteq_{\mathcal O}U$. Let $T\ne0$, $\eta>0$, $n_1,n_2\ge1$ the thresholds of \eqref{pc:eq:defO} for $(S,T,\eta/2)$, $(T,U,\eta/2)$, $H=\sum_v\log|Y_v|$, $K=2+\eta+H$ and $n\ge\max(n_1(2C),n_2(KC))$.

Take $\mathfrak A^\circ_n(S,T;\eta/2,2C)$ for $\theta$, with terms $2^{-h_j}(\otimes_vA_{j,v})T^{\otimes n}$, and for each $j$ take $\mathfrak A^\circ_n(T,U;\eta/2,KC)$ for $2^{-h_j}$, with terms $2^{-h_{j,i}}(\otimes_vA_{j,i,v})U^{\otimes n}$, integral $Z_j$ and error $E_j$. Applying $\otimes_vA_{j,v}$,
\[
 \begin{gathered}
 \theta S^{\otimes n}=\sum_{j,i}2^{-h_{j,i}}\bigl(\otimes_vA_{j,v}A_{j,i,v}\bigr)U^{\otimes n}+Z+\sum_j(\otimes_vA_{j,v})Z_j+E,\\
 |E|\le e^{-2Cn}+e^{\eta n/2}e^{Hn}e^{-KCn}\le e^{-Cn},
 \end{gathered}
\]
since the horizontal sums of $|\otimes_vA_{j,v}|$ are at most $e^{Hn}$. The matrices $A_{j,v}A_{j,i,v}$ are integral with entries at most $|Y_v|^n\le e^{Hn}$, and there are at most $e^{\eta n}$ terms. So $\mathfrak A_n(S,U;\eta,C,H)$ holds for $n\ge\max(n_1(2C),n_2(KC))$, a function in $\mathcal O^{\le}$ by \eqref{pc:eq:thr}; Lemma~\ref{pc:lem:relax}(b) applies.

(d) Let $U$ have the alphabets $W_v$, $K=1+\log\|U\|$ and $n\ge n_0(KC)$. Tensoring \eqref{pc:eq:A} for $\mathfrak A^\circ_n(S,T;\eta,KC)$ with $U^{\otimes n}$ gives
\[
 \Bigl|\theta S^{\otimes n}\otimes U^{\otimes n}-\sum_j2^{-h_j}\bigl(\otimes_v(A_{j,v}\otimes\mathrm{id}_{W_v^n})\bigr)(T^{\otimes n}\otimes U^{\otimes n})-Z\otimes U^{\otimes n}\Bigr|\le e^{-KCn}\|U\|^n\le e^{-Cn},
\]
so $\mathfrak A^\circ_n(S\otimes U,T\otimes U;\eta,C)$ holds for $n\ge Kn_0(KC)$.

(e) If some $Y_v$ is empty, then $T=0$, $S=0$ by (a), and $h_*S=0$. Otherwise fix $\xi_v\in Y_v^n$. For matrices $A_v\in\Z^{X_v^n\times Y_v^n}$ and a tensor $T'$ with the alphabets $Y_v^n$, $h_*((\otimes_vA_v)T')=(\otimes_{v'}B_{v'})h_*T'$ with the matrices
\[
 B_{v'}(x',y')=\prod_{v\in h^{-1}(v')}A_v(x'(v),y'(v))\prod_{v\notin h^{-1}(v')}\mathbf 1[y'(v)=\xi_v]\qquad\Bigl(x'\in\prod_{v\in V}X_v^n,\ y'\in\prod_{v\in V}Y_v^n\Bigr),
\]
which are sign matrices if the $A_v$ are: summing over $y'$, the coordinates $y'_{v'}(v)$ with $h(v)\ne v'$ are fixed and those with $h(v)=v'$ give $(\otimes_vA_v)T'$ at $(x'_{h(v)}(v))_v$. Applying $h_*$ to \eqref{pc:eq:A} shows that $\mathfrak A^\circ_n(S,T;\eta,C)$ implies $\mathfrak A^\circ_n(h_*S,h_*T;\eta,C)$.

(f) If $T_i=0$, then $S_i=0$ by (a); omitting these $i$ replaces $\bigoplus_iT_i$ by a tensor $T'$ with $T'\preceq\bigoplus_iT_i$ (restriction to blocks), and (b), (c) reduce the claim to the remaining $i$ (if none remains, $\sum_iS_i=0$). If some $X_v$ is empty, all $S_i$ vanish.

So let all $T_i\ne0$, all $X_v\ne\varnothing$, $k=|I|$, $e_i$ a point with $T_i(e_i)\ne0$, $H\ge1$ with $\log\|S_i\|\le H$ and $H_{T_i}\le H$ $(i\in I)$, $H'=\sum_v\log|X_v|$. Let $\eta>0$, $\beta\in(0,1]$ with $k\beta H'\le\eta/4$, $n_{0,i}\ge1$ the thresholds for $(S_i,T_i,\eta/(4k))$, $K=3+\log k+\eta+H$, and
\[
 n\ge n_0'(C)=\max\Bigl(\max_i\tfrac K\beta\,n_{0,i}\bigl(\tfrac K\beta C\bigr),\ n_2\Bigr),
\]
where $n_2$ is such that $(n+1)^k\le e^{\eta n/2}$ and $k\le e^n$ for $n\ge n_2$. By \eqref{pc:eq:thr}, $n_0'\in\mathcal O^{\le}$.

\emph{Step 1.} Let $m\in\N^I$, $\sum_im_i=n$, $\theta\in\R$. We show: there are at most $e^{\eta n/2}$ terms $c_t(\otimes_vB_{t,v})\bigotimes_iT_i^{\otimes m_i}$, $c_t\in\R$, $B_{t,v}$ sign matrices, and an integral $Z_m$ with
\begin{equation}\label{pc:eq:step1}
 \Bigl|\theta\bigotimes_iS_i^{\otimes m_i}-\sum_tc_t(\otimes_vB_{t,v})\bigotimes_iT_i^{\otimes m_i}-Z_m\Bigr|\le e^{-(C+1+\log k)n}.
\end{equation}
Order $I=\{1,\dots,k\}$. Suppose $\theta\bigotimes_iS_i^{\otimes m_i}=\sum_tc_t\bigl((\otimes_vB_{t,v})\bigotimes_{i'<i}T_{i'}^{\otimes m_{i'}}\bigr)\otimes S_i^{\otimes m_i}\otimes R_i+Z^{(i)}+E^{(i)}$, $R_i=\bigotimes_{i'>i}S_{i'}^{\otimes m_{i'}}$ (true for $i=1$ with one term). For each $t$ we write $c_tS_i^{\otimes m_i}$ as follows.

If $m_i\ge\beta n$, then $m_i\ge n_{0,i}(KC/\beta)$ and $\mathfrak A^\circ_{m_i}(S_i,T_i;\eta/(4k),KC/\beta)$ for $c_t$ gives at most $e^{\eta m_i/(4k)}$ terms and an error at most $e^{-KCm_i/\beta}\le e^{-KCn}$. If $m_i<\beta n$, then exactly
\[
 c_tS_i^{\otimes m_i}=\sum_{x}\frac{c_tS_i^{\otimes m_i}(x)}{T_i(e_i)^{m_i}}\bigl(\otimes_vE_{x_v}\bigr)T_i^{\otimes m_i},\qquad E_{x_v}(x'_v,y_v)=\mathbf 1[x'_v=x_v]\mathbf 1[y_v=(e_{i,v},\dots,e_{i,v})],
\]
with $x$ over $\prod_vX_v^{m_i}$, at most $e^{H'\beta n}$ terms. Substituting, the integral parts stay integral (they are multiplied by integral tensors), and each new error is multiplied by entries of $(\otimes_vB_{t,v})\bigotimes_{i'<i}T_{i'}^{\otimes m_{i'}}$ and of $R_i$, at most $e^{Hn}$ in absolute value. After $k$ steps the number of terms is at most $e^{\eta n/4}e^{k\beta H'n}\le e^{\eta n/2}$ and
\[
 |E^{(k+1)}|\le k\,e^{\eta n/2}e^{Hn}e^{-KCn}\le k\,e^{-(C+2+\log k)n}\le e^{-(C+1+\log k)n},
\]
since $KC\ge C+2+\log k+\eta+H$ and $k\le e^n$.

\emph{Step 2.} At each leg, the letters of $(\bigoplus_iT_i)^{\otimes n}$ are words of length $n$; such a letter has a \emph{block sequence} $u\in I^n$ (the blocks of its letters), and $(\bigoplus_iT_i)^{\otimes n}(y)\ne0$ only if all legs have the same block sequence $u$, in which case it equals $\prod_{k'<n}T_{u_{k'}}(y(k'))$. For $u$ of type $m$ (i.e.\ $|\{k':u_{k'}=i\}|=m_i$) let $\pi_u$ be the permutation of the $n$ factors sorting them by $i$, the same at all legs. Then
\[
 \begin{gathered}
 \theta\Bigl(\sum_iS_i\Bigr)^{\otimes n}=\sum_m\sum_{u\text{ of type }m}\pi_u^*\Bigl(\theta\bigotimes_iS_i^{\otimes m_i}\Bigr),\\
 \sum_{u\text{ of type }m}\pi_u^*\Bigl((\otimes_vB_{t,v})\bigotimes_iT_i^{\otimes m_i}\Bigr)=(\otimes_vB'_{t,m,v})\Bigl(\bigoplus_iT_i\Bigr)^{\otimes n},
 \end{gathered}
\]
where $B'_{t,m,v}$ is $B_{t,v}$ conjugated by $\pi_u$ on the columns of block sequence $u$ of type $m$, and $0$ on columns of other types; it is a sign matrix. Inserting \eqref{pc:eq:step1} for every $m$ gives at most $(n+1)^ke^{\eta n/2}\le e^{\eta n}$ terms, an integral remainder, and an error at most $k^ne^{-(C+1+\log k)n}=e^{-(C+1)n}$. So $\mathfrak A_n(\sum_iS_i,\bigoplus_iT_i;\eta,C,0)$ holds for $n\ge n_0'(C)$, and Lemma~\ref{pc:lem:relax}(b) applies.

(g) Fix $e$ with $T(e)\ne0$. Let $\eta>0$, $\xi=\eta/4$, and $m$, $J$ as assumed; let $n_0\ge1$ be the threshold for $(S^{\otimes m},D_J\otimes T^{\otimes m},\xi)$, $c_m=\prod_v|X_v|^m$, and $n_3$ with $c_me^{\eta n/2}\le e^{\eta n}$ for $n\ge n_3$. Let $n\ge\max\bigl(4mn_0(4mC)+m,\,n_3\bigr)$ and write $n=lm+r$, $0\le r<m$, so $l\ge n_0(4mC)$ and $n<2lm$.

For $z\in\prod_vX_v^r$ take $\mathfrak A^\circ_l(S^{\otimes m},D_J\otimes T^{\otimes m};\xi,4mC)$ for $\theta S^{\otimes r}(z)$, with terms $2^{-h_{z,j}}(\otimes_vA_{z,j,v})(D_{J^l}\otimes T^{\otimes lm})$, integral $Z_z$ and error $E_z$.

Splitting the columns by the letter $a\in[J]^l$ of the diagonal, $(\otimes_vA_{z,j,v})(D_{J^l}\otimes T^{\otimes lm})=\sum_a(\otimes_vA_{z,j,v,a})T^{\otimes lm}$ with sign matrices $A_{z,j,v,a}$. With $E_{z_v}$ as in (f) (column $(e_v,\dots,e_v)$),
\[
 \theta S^{\otimes n}=\sum_z\sum_{j,a}\frac{2^{-h_{z,j}}}{T(e)^r}\bigl(\otimes_v(A_{z,j,v,a}\otimes E_{z_v})\bigr)T^{\otimes n}+\sum_zZ_z\otimes\mathbf 1_z+\sum_zE_z\otimes\mathbf 1_z,
\]
with error at most $e^{-4mCl}\le e^{-2Cn}$ and at most $c_me^{\xi l}J^l\le c_me^{2\xi n}\le e^{\eta n}$ terms. So $\mathfrak A_n(S,T;\eta,C,0)$ holds for $n\ge\max(4mn_0(4mC)+m,n_3)$, a function in $\mathcal O^{\le}$ by \eqref{pc:eq:thr}, and Lemma~\ref{pc:lem:relax}(b) applies.
\end{proof}


\subsection{Separation by an admissible valuation}\label{pc:sss:sep}
We prove that a failure of the comparison $S\trianglelefteq_{\mathcal O}T$ is detected by an $\mathcal O$-admissible tensor valuation (Theorem~\ref{pc:thm:sep}). We use Proposition~\ref{pc:prop:calc} and the multiplicative functionals of \S\ref{pt:sss:avg} (Definition~\ref{pt:def:mult}, Lemmas~\ref{pt:lem:expnorm} and~\ref{pt:lem:select}). In \cite{abcQ} this is \S33.1.

Let $P$ be a finite nonempty set. We apply functions on $P$-tensors (\S\ref{pt:sss:avg}) to arbitrary tensors on the legs $P$ through $\simeq$-equivalent $P$-tensors; subadditive-monotone functions are invariant under $\simeq$ and satisfy $\chi(cU)=\chi(U)$ for $c\in\Q^\times$. A function $\chi$ on $P$-tensors is \emph{$\mathcal O$-monotone} if $\chi(U)\le\chi(U')$ whenever $U,U'$ are integral and nonzero and $U\trianglelefteq_{\mathcal O}U'$.

\begin{lemma}\label{pc:lem:multadm}
\begin{enumerate}
\item[(a)] Let $\psi$ be subadditive-monotone and $\mathcal O$-monotone with $\psi(\mathbf 1)=1$, and $\mathcal R$ as in Lemma~\ref{pt:lem:select}. Then there is a multiplicative $\mathcal O$-monotone $\varphi$ with $a\varphi(B)\le b\varphi(B')$ for all $(a,B,b,B')\in\mathcal R$.
\item[(b)] If $\varphi$ is multiplicative and $\mathcal O$-monotone, then the tensor valuation $F_\varphi$ of Lemma~\ref{pt:lem:expnorm}(b) is $\mathcal O$-admissible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathcal R'=\mathcal R\cup\{(1,U,1,U'):U,U'\text{ integral, nonzero},\ U\trianglelefteq_{\mathcal O}U'\}$. For such $U,U'$ and a $P$-tensor $W\ne0$ choose $c\in\Z\setminus\{0\}$ with $cW$ integral; by Proposition~\ref{pc:prop:calc}(d), $U\otimes cW\trianglelefteq_{\mathcal O}U'\otimes cW$, so $\psi(U\otimes W)=\psi(U\otimes cW)\le\psi(U'\otimes cW)=\psi(U'\otimes W)$; for $W=0$ both sides vanish. Lemma~\ref{pt:lem:select} for $\mathcal R'$ gives $\varphi$.

(b) Let $S,T$ be integral and nonzero on the legs $V$ with $S\trianglelefteq_{\mathcal O}T$, and $y:V\to P$. The tensor $y_*T$ of \S\ref{pt:sss:avg} is $\simeq$-equivalent to the push-forward of \S\ref{pm:sss:notation} along $y$ (adjoin the factors on which it does not depend). By Proposition~\ref{pc:prop:calc}(e),(b), $y_*S\trianglelefteq_{\mathcal O}y_*T$, both nonzero; so $F_\varphi(S;y)=\log\varphi(y_*S)\le\log\varphi(y_*T)=F_\varphi(T;y)$.
\end{proof}

\begin{theorem}\label{pc:thm:sep}
Let $S,T$ be nonzero integral tensors on a finite nonempty set of legs $V$. Then $S\trianglelefteq_{\mathcal O}T$ if and only if $F(S;\mathrm{id}_V)\le F(T;\mathrm{id}_V)$ for every $\mathcal O$-admissible tensor valuation $F$ on the set $V$.
\end{theorem}

\begin{proof}
``Only if'' is the definition of $\mathcal O$-admissibility. Suppose $S\not\trianglelefteq_{\mathcal O}T$; we work with $V$-tensors ($P=V$). For a nonzero integral $V$-tensor $B$ and an integral $V$-tensor $U$ put
\[
 \nu_B(U)=\min\{J\ge0:U\trianglelefteq_{\mathcal O}D_J\otimes B\},
\]
and $\nu_B(cU)=\nu_B(U)$ for $c\in\Q^\times$ with $cU$ integral. If $U$ has $k$ nonzero entries $U(x^1),\dots,U(x^k)$ and $B(e)\ne0$, then $U=(\otimes_vM_v)(D_k\otimes B)$ with $M_v(x_v,(j,b))=\mathbf 1[x_v=x^j_v]\mathbf 1[b=e_v]$, multiplied by $U(x^j)/B(e)$ at one fixed leg; so $\nu_B(U)\le k$ by Proposition~\ref{pc:prop:calc}(b).

By Proposition~\ref{pc:prop:calc}: $\nu_B(U)=0$ iff $U=0$ (a); $\nu_B$ is $\mathcal O$-monotone and monotone for $\preceq$ ((b), (c)); $\nu_B(U+U')\le\nu_B(U)+\nu_B(U')$ for $U,U'$ with the same alphabet ((f), since $(D_J\otimes B)\oplus(D_{J'}\otimes B)\simeq D_{J+J'}\otimes B$); and, for nonzero integral $W$,
\begin{equation}\label{pc:eq:nuT}
 \nu_{B\otimes W}(U\otimes W)\le\nu_B(U)\qquad\text{((d))}.
\end{equation}
By Proposition~\ref{pc:prop:calc}(g) there is $\xi>0$ with $\nu_{T^{\otimes m}}(S^{\otimes m})>e^{\xi m}$ for all $m\ge1$. Put $\lambda=e^\xi$ and
\[
 p_m(W)=\lambda^{-m}\nu_{T^{\otimes m}}(S^{\otimes m}\otimes W)\qquad(m\ge0).
\]
Each $p_m$ is subadditive-monotone (tensoring is linear in $W$ and preserves $\preceq$) and $\mathcal O$-monotone (Proposition~\ref{pc:prop:calc}(d)), $p_m(\mathbf 1)\ge1$ (for $m=0$ by (a)), and by \eqref{pc:eq:nuT} with $W=T$,
\[
 \lambda p_{m+1}(T\otimes W)=\lambda^{-m}\nu_{T^{\otimes m}\otimes T}(S^{\otimes m}\otimes S\otimes W\otimes T)\le\lambda^{-m}\nu_{T^{\otimes m}}(S^{\otimes m}\otimes S\otimes W)=p_m(S\otimes W).
\]
Let $f_M=\sum_{m\le M}p_m/\sum_{m\le M}p_m(\mathbf 1)$. Then $0\le f_M(W)\le c(W)$ (\S\ref{pt:sss:avg}) and
\[
 \lambda f_M(T\otimes W)\le f_M(S\otimes W)+\frac{\lambda p_0(T\otimes W)}{M+1}.
\]
By Tychonoff's theorem the $f_M$ have an accumulation point $f$; it is subadditive-monotone, $\mathcal O$-monotone, $f(\mathbf 1)=1$, and $\lambda f(T\otimes W)\le f(S\otimes W)$ for all $W$. Lemma~\ref{pc:lem:multadm}(a) with $\mathcal R=\{(\lambda,T,1,S)\}$ gives a multiplicative $\mathcal O$-monotone $\varphi$ with $\lambda\varphi(T)\le\varphi(S)$.

By Lemma~\ref{pc:lem:multadm}(b), $F=F_\varphi$ is $\mathcal O$-admissible on $V$, and $F(S;\mathrm{id}_V)=\log\varphi(S)\ge\xi+\log\varphi(T)>F(T;\mathrm{id}_V)$ by Lemma~\ref{pt:lem:expnorm}(b).
\end{proof}


\subsection{Admissible extension under an average}\label{pc:sss:adm}
We prove that the extension under an average of Theorem~\ref{pt:thm:avg} can be chosen $\mathcal O$-admissible when $F$ is (Theorem~\ref{pc:thm:admavg}). The main step is an upper bound for $F$ by comparisons with several groupings (Lemma~\ref{pc:lem:many}). We use Proposition~\ref{pc:prop:calc}, Lemma~\ref{pc:lem:multadm} and \S\ref{pt:sss:avg}. In \cite{abcQ} this is \S33.2.

In Lemma~\ref{pc:lem:many} and the finite case of Theorem~\ref{pc:thm:admavg}, $P$ is finite and nonempty, $Z$ is finite, $F$ is an $\mathcal O$-admissible tensor valuation on $P$, and $\Omega$, $w_\omega$, $\sigma_\omega$, $\hat\sigma_\omega$, $\iota$ are as in Theorem~\ref{pt:thm:avg}. Put $\Gamma=g_F(\mathrm{id}_P)+1$, $\varphi=\varphi_{F,\Gamma}$ (Lemma~\ref{pt:lem:expnorm}(a)) and, for a $(P\sqcup Z)$-tensor $W\ne0$,
\[
 \mathcal A(W)=\sum_\omega w_\omega F(W;\hat\sigma_\omega)\ge0,\qquad A(W)=e^{\mathcal A(W)/\Gamma}\ge1,\qquad A(0)=0.
\]
By (V3), $A(W\otimes W')=A(W)A(W')$ for $W,W'\ne0$. For a $P$-tensor $B$ let $\widetilde B$ be its trivial extension to the legs $P\sqcup Z$; by Lemma~\ref{pt:lem:basic}(d), $A(\widetilde B)=\varphi(B)$.

\begin{lemma}\label{pc:lem:many}
Let $B$ be a nonzero integral $P$-tensor and $T_1,\dots,T_k$ nonzero integral $(P\sqcup Z)$-tensors with $\widetilde B\trianglelefteq_{\mathcal O}\bigoplus_jT_j$. Then $\varphi(B)\le\sum_jA(T_j)$.
\end{lemma}

\begin{proof}
Put $c_j=A(T_j)\ge1$, $H=\sum_jc_j$, and let $T_j$ have the alphabets $X_j$ and $e_j$ be a point with $T_j(e_j)\ne0$. Fix $L\ge1$. For $b\in\N^k$ with $|b|=\sum_jb_j\le L$ let
\[
 M_b=\Bigl\lceil H^L\prod_jc_j^{-b_j}\Bigr\rceil\le2H^L\prod_jc_j^{-b_j},\qquad V_b=\bigotimes_jT_j^{\otimes(b_j+1)},
\]
choose $\omega_b$ minimizing $F(V_b;\hat\sigma_\omega)$, so that $F(V_b;\hat\sigma_{\omega_b})\le\mathcal A(V_b)=\Gamma\sum_j(b_j+1)\log c_j$ by (V3), and put $Q_b=(\hat\sigma_{\omega_b})_*V_b$ (a tensor on the legs $P$) and
\[
 W_L=\bigoplus_{|b|\le L}D_{M_b}\otimes Q_b .
\]
\emph{Claim: $B^{\otimes L}\trianglelefteq_{\mathcal O}W_L$.} Let $\eta>0$, $n_0\ge1$ the threshold for $(\widetilde B,\bigoplus_jT_j,\eta/(2L))$, $n_1$ with $(nL+1)^k\le e^{\eta n/2}$ for $n\ge n_1$, and $n\ge\max(n_0(C),n_1)$, $N=nL$.

Take $\mathfrak A^\circ_N(\widetilde B,\bigoplus_jT_j;\eta/(2L),C)$ for $\theta$, with terms $2^{-h_t}(\otimes_aA_{t,a})(\bigoplus_jT_j)^{\otimes N}$ $(a\in P\sqcup Z)$, integral $Z_0$ and error $E_0$, $|E_0|\le e^{-CN}\le e^{-Cn}$; here $A_{t,z}$ has one covector for $z\in Z$.

As in the proof of Proposition~\ref{pc:prop:calc}(f), $(\bigoplus_jT_j)^{\otimes N}=\sum_u\mathbb T_u$ over block sequences $u\in[k]^N$, where $\mathbb T_u$ is supported on the points of block sequence $u$ at all legs and equals $\pi_u^*\bigotimes_jT_j^{\otimes m_j(u)}$, $m_j(u)=|\{i:u_i=j\}|$.

Give $u$ the type $b(u)$, $b_j=\lfloor m_j(u)/n\rfloor$; then $|b|\le L$ and $n(b_j+1)-m_j(u)\ge1$. Since every word of type $b$ has weight $\prod_jc_j^{m_j(u)}\ge\prod_jc_j^{nb_j}$ and $\sum_u\prod_ic_{u_i}=H^N$,
\[
 |\{u:b(u)=b\}|\le H^{nL}\prod_jc_j^{-nb_j}\le M_b^n ,
\]
so there is an injection $u\mapsto\delta(u)\in[M_b]^n$ on the words of type $b$. For a multiplicity vector $m$ of type $b$ put $s_m=\prod_jT_j(e_j)^{n(b_j+1)-m_j}\ne0$; contracting the surplus factors with the points $e_j$,
\[
 \bigotimes_jT_j^{\otimes m_j}=s_m^{-1}(\otimes_a\Sigma_{m,a})V_b^{\otimes n},\qquad\Sigma_{m,a}\ \text{0/1-matrices}.
\]
For a $(P\sqcup Z)$-tensor $Y$ and matrices $A_a$ with one covector at $z\in Z$,
\[
 (\otimes_aA_a)Y=(\otimes_{p\in P}A'_p)(\hat\sigma_{\omega_b})_*Y,
\]
where $A'_p$ is the product of $A_p$ at the coordinate $p$, of $A_z$ at the coordinates $z\in\sigma_{\omega_b}^{-1}(p)$, and of evaluations at fixed letters at the other coordinates: with $\ast$ the covector of $A_z$ and letters $\xi_a$ of $Y$ at the legs $a$ fixed,
\[
 A'_p(x_p,w)=A_p\bigl(x_p,w(p)\bigr)\prod_{z\in\sigma_{\omega_b}^{-1}(p)}A_z\bigl(\ast,w(z)\bigr)\prod_{a\notin\hat\sigma_{\omega_b}^{-1}(p)}\mathbf 1[w(a)=\xi_a],
\]
the matrix of fact (i) in the proof of Lemma~\ref{pt:lem:expnorm}(b) for the map $\hat\sigma_{\omega_b}$ (in the proof of Theorem~\ref{pt:thm:avg}, $A_p=\mathrm{id}$ and $A_z=f_z$). Indeed, $(\hat\sigma_{\omega_b})_*Y$ has at $p$ the letters $w_p\in\prod_aX_a$ and the value $Y\bigl((w_{\hat\sigma_{\omega_b}(a)}(a))_a\bigr)$ at $(w_p)_p$; summing over the columns $(w_p)_p$, the indicator factors fix the coordinates $w_p(a)$, $a\notin\hat\sigma_{\omega_b}^{-1}(p)$, on which this value does not depend, and, as the sets $\hat\sigma_{\omega_b}^{-1}(p)$ $(p\in P)$ partition $P\sqcup Z$, the remaining factors give $\sum_{w\in\prod_aX_a}\prod_aA_a(x_a,w(a))\,Y(w)$ with $x_z=\ast$ $(z\in Z)$.

If the $A_a$ are sign matrices, so is $A'_p$, as a product of entries in $\{0,\pm1\}$. Let $\Phi_{t,m,p}$ be the matrix on the columns of $W_L^{\otimes n}$ that vanishes outside the columns lying in the block $b$ in all $n$ factors, and on those columns (letters $(\delta,q)$ with $\delta\in[M_b]^n$ and $q$ a letter of $Q_b^{\otimes n}=(\hat\sigma_{\omega_b})_*V_b^{\otimes n}$) equals $\bigl(A_{t}\circ\pi_u^*\circ\Sigma_{m}\bigr)'_p(\cdot,q)$ if $\delta=\delta(u)$ for a word $u$ of multiplicities $m$, and $0$ otherwise.

These are sign matrices, and since the diagonal forces the same $\delta$ at all $p\in P$,
\[
 (\otimes_{p}\Phi_{t,m,p})W_L^{\otimes n}=s_m\sum_{u:\ m(u)=m}(\otimes_aA_{t,a})\mathbb T_u .
\]
Summing over $t$ and the at most $(N+1)^k$ multiplicity vectors, and identifying $\widetilde B^{\otimes N}$ with $(B^{\otimes L})^{\otimes n}$,
\[
 \theta(B^{\otimes L})^{\otimes n}=\sum_t\sum_m\frac{2^{-h_t}}{s_m}(\otimes_p\Phi_{t,m,p})W_L^{\otimes n}+Z_0+E_0,
\]
with at most $e^{\eta N/(2L)}(N+1)^k\le e^{\eta n}$ terms. So $\mathfrak A_n(B^{\otimes L},W_L;\eta,C,0)$ holds for $n\ge\max(n_0(C),n_1)$, and Lemma~\ref{pc:lem:relax}(b) proves the claim.

$B^{\otimes L}$ and $W_L$ are integral and nonzero, so $\mathcal O$-admissibility gives $LF(B;\mathrm{id}_P)\le F(W_L;\mathrm{id}_P)$. $W_L$ is the sum of the $\simeq$-copies of $D_{M_b}\otimes Q_b$ in its blocks, at most $(L+1)^k$ of them, and by \eqref{pt:eq:diag}, (V3), (V4),
\[
\begin{aligned}
 F(D_{M_b}\otimes Q_b;\mathrm{id}_P)&=g_F(\mathrm{id}_P)\log M_b+F(V_b;\hat\sigma_{\omega_b})\\
 &\le\Gamma\Bigl(\log2+L\log H-\sum_jb_j\log c_j+\sum_j(b_j+1)\log c_j\Bigr).
\end{aligned}
\]
Lemma~\ref{pt:lem:sum}(a) gives $LF(B;\mathrm{id}_P)\le\Gamma\bigl(L\log H+\log2+\sum_j\log c_j\bigr)+\Gamma k\log(L+1)$. Dividing by $L\Gamma$ and letting $L\to\infty$, $\log\varphi(B)=F(B;\mathrm{id}_P)/\Gamma\le\log H$.
\end{proof}

\begin{theorem}\label{pc:thm:admavg}
Let $\mathcal O$ be a threshold class and $F$ an $\mathcal O$-admissible tensor valuation on $P$. Let $\Omega$ be finite, $w_\omega\ge0$ $(\omega\in\Omega)$ with $\sum_\omega w_\omega=1$, $Z$ a set and $\sigma_\omega:Z\to P$. Then there is an $\mathcal O$-admissible tensor valuation $G$ on $P\sqcup Z$ with $G(T;y)=F(T;y)$ for $y:V\to P$ and $G(T;y)\le\sum_\omega w_\omega F(T;(\mathrm{id}_P\sqcup\sigma_\omega)\circ y)$ for all tensors with positions $(T;y)$ on $P\sqcup Z$.
\end{theorem}

\begin{proof}
If $P=\varnothing$ then $Z=\varnothing$ and $G=F$. Let $P\ne\varnothing$.

\emph{Case $P$, $Z$ finite.} For a nonzero integral $(P\sqcup Z)$-tensor $U$ let
\[
 p(U)=\inf\Bigl\{\frac{\sum_{j\le k}A(T_j)}{\varphi(B)}:\ k\ge1,\ B,T_1,\dots,T_k\text{ nonzero integral},\ \widetilde B\otimes U\trianglelefteq_{\mathcal O}\bigoplus_jT_j\Bigr\},
\]
with $B$ a $P$-tensor and $T_j$ $(P\sqcup Z)$-tensors; put $p(0)=0$ and $p(cU)=p(U)$ for $c\in\Q^\times$ with $cU$ integral. We use Proposition~\ref{pc:prop:calc}(b)--(d),(f) and the distributivity $\widetilde B'\otimes\bigoplus_jT_j\simeq\bigoplus_j(\widetilde B'\otimes T_j)$.
\begin{enumerate}
\item[(i)] $p(U)\le A(U)$: take $k=1$, $B=\mathbf 1$, $T_1=U$. So $p$ is finite, and $p(\mathbf 1)\le1$.
\item[(ii)] $p(\mathbf 1)\ge1$ by Lemma~\ref{pc:lem:many}, since $\widetilde B\otimes\mathbf 1\simeq\widetilde B$.
\item[(iii)] $p$ is $\mathcal O$-monotone and monotone for $\preceq$: if $U\trianglelefteq_{\mathcal O}U'$, then $\widetilde B\otimes U\trianglelefteq_{\mathcal O}\widetilde B\otimes U'$, and every datum for $U'$ is one for $U$ by transitivity; $U\preceq U'$ implies $U\trianglelefteq_{\mathcal O}U'$ for integral $U,U'$.
\item[(iv)] $p(U+U')\le p(U)+p(U')$ for $U,U'$ with the same alphabet: for data $(B,T_j)$ for $U$ and $(B',T'_i)$ for $U'$, (d) and (f) give $\widetilde{B\otimes B'}\otimes(U+U')\trianglelefteq_{\mathcal O}\bigoplus_j(\widetilde B'\otimes T_j)\oplus\bigoplus_i(\widetilde B\otimes T'_i)$, and
\[
 \frac{\sum_jA(\widetilde B'\otimes T_j)+\sum_iA(\widetilde B\otimes T'_i)}{\varphi(B\otimes B')}=\frac{\sum_jA(T_j)}{\varphi(B)}+\frac{\sum_iA(T'_i)}{\varphi(B')}.
\]
\item[(v)] $p(W\otimes U)\le A(W)p(U)$ for nonzero integral $W$: replace the datum $(B,T_j)$ for $U$ by $(B,T_j\otimes W)$.
\item[(vi)] $p(\widetilde V\otimes U)=\varphi(V)p(U)$ for nonzero integral $P$-tensors $V$: ``$\le$'' by the data $(B,T_j\otimes\widetilde V)$; ``$\ge$'' since a datum $(B,T_j)$ for $\widetilde V\otimes U$ is the datum $(B\otimes V,T_j)$ for $U$, with $\varphi(B\otimes V)=\varphi(B)\varphi(V)$.
\end{enumerate}
By (i)--(iv), $p$ is subadditive-monotone and $\mathcal O$-monotone with $p(\mathbf 1)=1$. By (v), (vi) and Lemma~\ref{pc:lem:multadm}(a) with
\[
 \mathcal R=\{(1,W,A(W),\mathbf 1)\}_W\cup\{(1,\widetilde V,\varphi(V),\mathbf 1),\ (\varphi(V),\mathbf 1,1,\widetilde V)\}_V
\]
($W$, $V$ nonzero integral) there is a multiplicative $\mathcal O$-monotone $\varphi'$ on $(P\sqcup Z)$-tensors with $\varphi'(W)\le A(W)$ and $\varphi'(\widetilde V)=\varphi(V)$, for all $W$, $V$ by scaling. Let $G=\Gamma F_{\varphi'}$; it is an $\mathcal O$-admissible tensor valuation by Lemmas~\ref{pt:lem:expnorm}(b), \ref{pc:lem:multadm}(b) and~\ref{pt:lem:pull}(a).

For $T\ne0$ and $y:V\to P$, $(\iota\circ y)_*T\simeq\widetilde{y_*T}$, so $G(T;\iota\circ y)=\Gamma\log\varphi(y_*T)=F(T;y)$ by Lemma~\ref{pt:lem:expnorm}(a). For $y':V\to P\sqcup Z$, by (V4),
\[
 G(T;y')=\Gamma\log\varphi'(y'_*T)\le\mathcal A(y'_*T)=\sum_\omega w_\omega F(T;\hat\sigma_\omega\circ y').
\]
For $T=0$ all values vanish.

\emph{General case.} As in the proof of Theorem~\ref{pt:thm:avg}, with the finite case above in place of the finite case there. Fix $p_0\in P$; for a finite $s\subseteq P\sqcup Z$, $P_s=(s\cap P)\cup\bigcup_\omega\sigma_\omega(s\cap Z)\cup\{p_0\}$ is finite and nonempty, $Z_s=s\cap Z$ is finite, and $F\circ\iota_s$ is $\mathcal O$-admissible on $P_s$ (Lemma~\ref{pt:lem:pull}(a)), so the finite case applies to $F\circ\iota_s$ and the $\sigma_\omega|_{Z_s}$; the valuations $G^0_s$ it gives are $\mathcal O$-admissible, hence so are $G_s=G^0_s\circ\rho_s$ (Lemma~\ref{pt:lem:pull}(a)) and the limit $G=\lim_{\mathcal U}G_s$ (Lemma~\ref{pt:lem:pull}(b)).
\end{proof}


\subsection{Realization of a homogeneous flat}\label{rl:sss:real}
We reduce Proposition~\ref{pm:inp:real} to statements on tagged ranks: the existence of a tagged rank attached to a flat (Proposition~\ref{rl:prop:rank}, from the ranks at a fixed level of Proposition~\ref{rl:prop:level} and Lemma~\ref{rl:lem:coord}), the inner limit of the test values (Proposition~\ref{rl:prop:inner}, proved from the laws), the laws of the tagged rank (Lemma~\ref{lw:lem:move} for (L-move), Proposition~\ref{rl:inp:laws} for (L-chain) and (L-add), proved from Lemma~\ref{l2:lem:chaineuc}, which identifies the tagged tensors of comparable chains with Euclidean lists, the limits of Euclidean lists of Proposition~\ref{l2:inp:euc} and the product covers of Proposition~\ref{l2:inp:cover}), the realization of a tagged rank by a length category (Proposition~\ref{rl:inp:real}, proved from the modules of generic solutions of Lemma~\ref{md:lem:malc} and the ultraproduct of Lemma~\ref{md:lem:ultraZ}), the Gaussian law of the realized chains (Proposition~\ref{rl:inp:gauss}) and the existence of product ranks (Proposition~\ref{rl:inp:prod}, proved from the list extensions of Proposition~\ref{gp:inp:ext} with the product law of Lemma~\ref{gp:lem:prodlaw}; the list extensions are proved from the estimates for covector lists of Proposition~\ref{om:prop:core} and the slice identity of Proposition~\ref{ex2:inp:core}, with the Gaussian two-column values of Corollary~\ref{cu:cor:G}); the reduction is Proposition~\ref{pm:inp:real}.

We use the notation of \S\ref{pm:sss:notation}, the length categories of Definition~\ref{c0:def:lencat}, the chains, configurations and $J_F$ of \S\ref{md:sss:premodel}, and the regularized values of Lemma~\ref{lc:lem:reg}. The ranks at a fixed level are obtained from the estimates of Lemmas~\ref{rl:lem:bound}--\ref{rl:lem:fin} for the grouped tagged tensors, with the block lower bound of Lemma~\ref{rl:lem:block}.

The outer limit $L\to\infty$ is Lemma~\ref{rl:lem:deg} and Proposition~\ref{rl:prop:outer}; the inner limit $j\to\mathcal U$ is Proposition~\ref{rl:prop:inner}, based on the grouping and transport rules of Lemmas~\ref{rl:lem:group} and~\ref{rl:lem:transport}. In \cite{abcQ} this is \S\S44.4--48.6.

Throughout, $\mathcal C_1$ is the set of chains of $\Omega_1$, $0\in\mathcal C_1$ the trivial chain, $\langle x,x'\rangle_I$ and $\|x\|_I=\langle x,x\rangle_I^{1/2}$ are as in \eqref{md:eq:gram}, and for $x\in\mathcal C_1$ and $y\ge0$
\[
 x^{(y)}=yx\quad(y>0),\qquad x^{(0)}=0 .
\]
$Z,Z_1,Z_2$ are independent standard Gaussian variables, $\Phi(\sigma,b)=\Pr(b\le\sigma Z)$ $(\sigma\ge0$, $b\in\R)$, and $\alpha_j=\sqrt{2/2^j}$.

\emph{Tags and tagged ranks.}

\begin{definition}\label{rl:def:rank}
Let $C$ be a set. A \emph{tag} on $C$ is a pair $a=(c,h)\in C\times\R$; we write $\operatorname{Tag}(C)=C\times\R$, $a+t=(c,h+t)$ $(t\in\R)$, $a\le a'$ if $a=(c,h)$, $a'=(c,h')$ with $h\le h'$, and $f(a)=(f(c),h)$ for a map $f:C\to C'$. For families, $a+t=(a_i+t)_i$. Let $C,R$ be sets.

A \emph{tagged rank} on $(C,R)$ attaches to finite sets $\iota,\kappa$, $b\in\operatorname{Tag}(R)^\kappa$, $a\in\operatorname{Tag}(C)^\iota$ and $m\in\Q^{\kappa\times\iota}$ a number $N(b,a;m)\in[0,\infty)$ such that for all finite $\iota,\iota',\kappa,\kappa'$:
\begin{enumerate}
\item[(N1)] $N(b,a;0)=0$;
\item[(N2)] $N(b,a';mq)\le N(b,a;m)$ for $q\in\Q^{\iota\times\iota'}$ and $a'\in\operatorname{Tag}(C)^{\iota'}$ with $a'_{i'}\le a_i$ whenever $q_{ii'}\ne0$;
\item[(N3)] $N(b',a;pm)\le N(b,a;m)$ for $p\in\Q^{\kappa'\times\kappa}$ and $b'\in\operatorname{Tag}(R)^{\kappa'}$ with $b_k\le b'_{k'}$ whenever $p_{k'k}\ne0$;
\item[(N4)] for $m'\in\Q^{\kappa'\times\iota'}$, $w\in\Q^{\kappa\times\iota'}$ and tags $b',a'$ on $\kappa',\iota'$,
\[
 N\Bigl(b\sqcup b',a\sqcup a';\begin{pmatrix}m&0\\0&m'\end{pmatrix}\Bigr)=N(b,a;m)+N(b',a';m')\le N\Bigl(b\sqcup b',a\sqcup a';\begin{pmatrix}m&w\\0&m'\end{pmatrix}\Bigr).
\]
\end{enumerate}
It has \emph{height scaling} if
\begin{enumerate}
\item[(N5)] $N(b,a+t;m)=e^tN(b,a;m)$ and $N(b+t,a;m)=e^{-t}N(b,a;m)$ $(t\in\R)$.
\end{enumerate}
For one entry we write $N(b_0,a_0)=N((b_0),(a_0);(1))$. For $u,u_0\in C$ we write $u\preceq_N u_0$ if $N(b,a\sqcup(u,h);m)\le N(b,a\sqcup(u_0,h);m)$ for all $\iota,\kappa,b,a$, $m\in\Q^{\kappa\times(\iota\sqcup\{*\})}$ and $h\in\R$ (the tag $(u,h)$, resp.\ $(u_0,h)$, sits at the column $*$); for $\tau,t_0\in R$, $\tau\preceq_N t_0$ is defined in the same way with a target tag.
\end{definition}

\begin{definition}\label{rl:def:realrank}
Let $N$ be a tagged rank on $(C,R)$. A \emph{realization} of $N$ consists of $(W,\mathcal D,\operatorname{rel})$ over $\Q$ with (C1)--(C6) of Definition~\ref{c0:def:lencat} ($\operatorname{rel}$ with values in $[0,\infty]$; (C7) is not required) and maps $U:\operatorname{Tag}(C)\to\mathcal D(\{1\})$, $K:\operatorname{Tag}(R)\to\mathcal D(\{1\})$, monotone for $\le$ and inclusion, such that for finite $\iota,\kappa,\mu$, $a\in\operatorname{Tag}(C)^\iota$, $b\in\operatorname{Tag}(R)^\kappa$, $p\in\Q^{\kappa\times\mu}$ and $q\in\Q^{\mu\times\iota}$
\[
 \operatorname{rel}\Bigl(\sum_{i\in\iota}q_{\cdot i}U(a_i),\ \bigcap_{k\in\kappa}p_{k\cdot}^{-1}K(b_k)\Bigr)=N(b,a;pq),
\]
where $q_{\cdot i}U(a_i)\subseteq W^\mu$ is the image of $U(a_i)$ under $w\mapsto(q_{mi}w)_{m\in\mu}$ and $p_{k\cdot}^{-1}K(b_k)=\{w\in W^\mu:\sum_mp_{km}w_m\in K(b_k)\}$ (an empty sum is $0$, an empty intersection is $W^\mu$).
\end{definition}

\begin{definition}\label{rl:def:euc}
Let $q\ge0$ and $E=\R^q$ with the Euclidean inner product. A tagged rank $N'$ on $(E,E)$ is \emph{Euclidean} if it has height scaling and, for $\xi,\xi',\zeta\in E$, $\beta,\beta'\in\R$, $\theta\in[0,1]$, $\xi_\theta=(1-\theta)\xi+\theta\xi'$, $\beta_\theta=(1-\theta)\beta+\theta\beta'$ and $m\in\Q^{\kappa\times(\iota\sqcup\{*\})}$, $m'\in\Q^{(\kappa\sqcup\{*\})\times\iota}$,
\[
 \begin{gathered}
 N'\bigl(b,a\sqcup(\xi_\theta,\beta_\theta);m\bigr)\le N'\bigl(b,a\sqcup(\xi,\beta);m\bigr)^{1-\theta}N'\bigl(b,a\sqcup(\xi',\beta');m\bigr)^{\theta},\\
 N'\bigl(b\sqcup(\xi_\theta,\beta_\theta),a;m'\bigr)\le N'\bigl(b\sqcup(\xi,\beta),a;m'\bigr)^{1-\theta}N'\bigl(b\sqcup(\xi',\beta'),a;m'\bigr)^{\theta},\\ N'\bigl((\zeta,0),(\xi,0)\bigr)=e^{|\xi-\zeta|^2/2}.
 \end{gathered}
\]
Let $N$ be a tagged rank on $(C,R)$, $J$ a finite set, $c:J\times[0,\infty)\to C$, $d:J\times[0,\infty)\to R$ and $G\in\R^{J\times J}$. $N$ satisfies the \emph{Gram law} for $(c,d,G)$ if there are $q\ge0$, $\xi_j\in\R^q$ $(j\in J)$ with $\langle\xi_j,\xi_{j'}\rangle=G_{jj'}$ and a Euclidean tagged rank $N'$ on $(\R^q,\R^q)$ such that
\[
 N\bigl((d(j_k,y_k),h_k)_{k\in\kappa},(c(j_i,y_i),h_i)_{i\in\iota};m\bigr)=N'\bigl((y_k\xi_{j_k},h_k)_{k\in\kappa},(y_i\xi_{j_i},h_i)_{i\in\iota};m\bigr)
\]
for all finite $\iota,\kappa$, $j_\bullet\in J$, $y_\bullet\ge0$, $h_\bullet\in\R$ and $m\in\Q^{\kappa\times\iota}$.
\end{definition}

\begin{definition}\label{rl:def:laws}
A tagged rank $N$ on $(\mathcal C_1,\mathcal C_1)$ satisfies the \emph{laws} if it has height scaling and:
\begin{enumerate}
\item[(L-move)] $N(hb,ha;m)=N(b,a;m)$ for $h\in\mathcal G_1$, where $h(x,t)=(hx,t)$;
\item[(L-chain)] if $x_0,x_1\in\mathcal C_1$ are comparable on $I$, then $N$ satisfies the Gram law for $J=\{0,1\}$, $c(j,y)=d(j,y)=x_j^{(y)}$ and $G_{jj'}=\langle x_j,x_{j'}\rangle_I$;
\item[(L-add)] if $x$ depends on $I$, $x'$ depends on $I'$ and $I\cap I'=\varnothing$, then $N$ satisfies the Gram law for $J=\{1,2,3\}$, $(x_1,x_2,x_3)=(x,x',x+x')$, $c(j,y)=d(j,y)=x_j^{(y)}$ and
\[
 G=\begin{pmatrix}g&0&g\\0&g'&g'\\g&g'&g+g'\end{pmatrix},\qquad g=\langle x,x\rangle_I,\quad g'=\langle x',x'\rangle_{I'} .
\]
\end{enumerate}
\end{definition}

\begin{definition}\label{rl:def:ext}
Let $N_0$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ and $I$ finite. An \emph{extension} of $N_0$ for $I$ consists of sets $C,R$, a tagged rank $N$ on $(C,R)$ with height scaling and maps $\pi_c:\mathcal C_1\to C$, $\pi_r:\mathcal C_1\to R$, $u:\mathcal C_1\times\R\to C$, $\tau:\mathcal C_1\times\R\to R$ such that, with $o_c=\pi_c(0)$, $o_r=\pi_r(0)$ and $\sigma_x=\|x\|_I$:
\begin{enumerate}
\item[(E1)] $N(\pi_rb,\pi_ca;m)=N_0(b,a;m)$ for all tags $b,a$ on chains depending on $I$;
\item[(E2)] if $x$ depends on $I$ and $\sigma_x>0$, then for $b\in\R$: $u(x,b)\preceq_No_c$, $N((\pi_r(x^{(y)}),0),(u(x,b),0))\le e^{-yb}$ $(y\ge0)$ and $\Phi(\sigma_x,b)\le N((o_r,0),(u(x,b),0))$;
\item[(E3)] if $x$ depends on $I$ and $\sigma_x>0$, then for $b\in\R$: $\tau(x,b)\preceq_No_r$, $N((\tau(x,b),0),(\pi_c(x^{(y)}),0))\le e^{yb}$ $(y\ge0)$ and $1-\Phi(\sigma_x,b)\le N((\tau(x,b),0),(o_c,0))$;
\item[(E4)] for finite $\iota,\varrho$, $a\in C^\iota$ with each $a_i$ equal to $o_c$ or to some $u(x,b)$ as in (E2), $v\in\Q^{\varrho\times\iota}$ and $t\ge0$,
\[
 N\bigl((o_r,0)^\varrho,(a_i,t)_{i\in\iota}\sqcup(o_c,0)^\varrho;[v\,|\,1_\varrho]\bigr)=(e^t-1)\,N\bigl((o_r,0)^\varrho,(a_i,0)_{i\in\iota};v\bigr)+|\varrho| ;
\]
\item[(E5)] for finite $\kappa,\varrho$, $b\in R^\kappa$ with each $b_k$ equal to $o_r$ or to some $\tau(x,\beta)$ as in (E3), $v\in\Q^{\kappa\times\varrho}$ and $t\ge0$,
\[
 N\Bigl((b_k,-t)_{k\in\kappa}\sqcup(o_r,0)^\varrho,(o_c,0)^\varrho;\begin{bmatrix}v\\1_\varrho\end{bmatrix}\Bigr)=(e^t-1)\,N\bigl((b_k,0)_{k\in\kappa},(o_c,0)^\varrho;v\bigr)+|\varrho| .
\]
\end{enumerate}
\end{definition}

\begin{definition}\label{rl:def:prod}
Let $N_0$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ and $I,I'$ finite. \emph{Product data} for $(N_0,I,I')$ consist of an extension $A=(C_A,R_A,N_A,\dots)$ of $N_0$ for $I$, an extension $B=(C_B,R_B,N_B,\dots)$ of $N_0$ for $I'$ and a tagged rank $N$ on $(C_A\times C_B,R_A\times R_B)$ with height scaling such that, with $(c,h)\cdot(c',h')=((c,c'),h+h')$:
\begin{enumerate}
\item[(P1)] $N\bigl((b_k\cdot b'_{k'})_{(k,k')},(a_i\cdot a'_{i'})_{(i,i')};m\otimes m'\bigr)=N_A(b,a;m)\,N_B(b',a';m')$, where $(m\otimes m')_{(k,k'),(i,i')}=m_{ki}m'_{k'i'}$;
\item[(P2)] for tags $b,a$ on pairs $(x,x')$ with $x$ depending on $I$ and $x'$ depending on $I'$, $N((\pi^A_r\times\pi^B_r)b,(\pi^A_c\times\pi^B_c)a;m)=N_0(\Sigma b,\Sigma a;m)$, where $\Sigma(x,x')=x+x'$;
\item[(P3)] if $x$ depends on $I$, $\sigma_x>0$, and $u'\in C_B$, $\tau'\in R_B$, then $(u_A(x,b),u')\preceq_N(o^A_c,u')$ and $(\tau_A(x,b),\tau')\preceq_N(o^A_r,\tau')$; if $x$ depends on $I'$, $\|x\|_{I'}>0$, and $u\in C_A$, $\tau\in R_A$, then $(u,u_B(x,b))\preceq_N(u,o^B_c)$ and $(\tau,\tau_B(x,b))\preceq_N(\tau,o^B_r)$.
\end{enumerate}
\end{definition}

\emph{Tagged tensors.} Let $I$ be finite, $j\ge|I|$ and $A_j=\Omega^{\rm bal}_{I,j}$, so $b_j=\log|A_j|$. For a chain $x$ depending on $I$ let $E(x)$ be the set of $e>0$ with $x(e)\ne x(t)$ for all $t>e$. As $x$ is increasing, left continuous and has finitely many values, $E(x)$ is finite, $x\in\mathcal C_{I,E}$ if and only if $E(x)\subseteq E$, and $x(t)=\top$ for $t>\max(E(x)\cup\{0\})$ (since $x(t_1)=\top$ for some $t_1$); in particular $x(t)(\omega)=(\Omega_I,\dots,\Omega_I)$ for such $t$.

For tags $b=(z_k,h'_k)_{k\in\kappa}$ and $a=(x_i,h_i)_{i\in\iota}$ on chains depending on $I$ and $m\in\Q^{\kappa\times\iota}$, the \emph{tagged tensor} $T^{\rm tag}_j=T^{\rm tag}_j(b,a;m)$ has the legs
\[
 \begin{gathered}V^{\rm tag}=\{o\}\sqcup\{(i,*):i\in\iota\}\sqcup\{(i,e):i\in\iota,\ e\in E(x_i)\}\\ \sqcup\{o'\}\sqcup\{(k,*)':k\in\kappa\}\sqcup\{(k,e)':k\in\kappa,\ e\in E(z_k)\},\end{gathered}
\]
the alphabets $\iota$ at $o$, $\kappa$ at $o'$, $A_j\sqcup\{\varnothing\}$ at $(i,*)$, $(k,*)'$ and $\mathcal S_I^{2^j}\sqcup\{\varnothing\}$ at $(i,e)$, $(k,e)'$, and the positions
\[
 o,(i,*)\mapsto(0,0),\quad (i,e)\mapsto(e\alpha_j,0),\quad o',(k,*)'\mapsto(0,1),\quad (k,e)'\mapsto(e\alpha_j,1).
\]
For $k\in\kappa$, $i\in\iota$, $\omega\in A_j$ let $z^{\rm tag}_{k,i,\omega}$ be the word with the letters $i$ at $o$, $\omega$ at $(i,*)$, $x_i(e)(\omega)$ at $(i,e)$, $k$ at $o'$, $\omega$ at $(k,*)'$, $z_k(e)(\omega)$ at $(k,e)'$, and $\varnothing$ at all other legs; put
\[
 T^{\rm tag}_j=\sum_{k,i,\omega}m_{ki}\mathbf 1[\,\cdot=z^{\rm tag}_{k,i,\omega}],\qquad \operatorname{wt}^{\rm tag}(o,i)=h_i-c_j(x_i),\quad \operatorname{wt}^{\rm tag}(o',k)=-h'_k-c_j(z_k),
\]
and $\operatorname{wt}^{\rm tag}=0$ on all other letters. With $y^{\rm tag}$ the positions above,
\[
 \mathcal N^I_j(b,a;m)=\exp\Bigl(\mathcal W_{F(\cdot;y^{\rm tag})}\bigl(T^{\rm tag}_j,\operatorname{wt}^{\rm tag}\bigr)-b_j\Bigr)\quad(T^{\rm tag}_j\ne0),\qquad \mathcal N^I_j(b,a;m)=0\quad(T^{\rm tag}_j=0).
\]
The regularized value is finite by Lemmas~\ref{lc:lem:Fvs} and~\ref{lc:lem:reg}(a). For $j<|I|$ put $\mathcal N^I_j=0$; this does not affect limits along $\mathcal U$.

\begin{definition}\label{rl:def:inner}
Let $F$ be a flat. A tagged rank $N$ on $(\mathcal C_1,\mathcal C_1)$ has the \emph{inner limit property} for $F$ if for every finite $I\subset\N$ and all tags $b,a$ on chains depending on $I$ and $m\in\Q^{\kappa\times\iota}$
\[
 \lim_{j\to\mathcal U}\mathcal N^I_j(b,a;m)=N(b,a;m).
\]
For a configuration $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$ and $a\ge0$ put
\[
 V_{\mathfrak s}(a)=N\bigl((0,0)^\rho,(x_i^{(a)},a\beta_i)_{i\in\kappa};v\bigr),\qquad f_{\mathfrak s}(\beta)=\lambda\bigl(S^{\widetilde F}_{\mathfrak s}(\beta)\bigr)=\lambda\Bigl(\sum_{i\in\kappa}v_{\cdot i}\widetilde F(x_i)_{\beta-\beta_i}\Bigr)
\]
for a map $\widetilde F$ from $\mathcal C_1$ to the points of a filtered space.
\end{definition}

\emph{Grouping of legs.} For a tensor valuation $F$ on $P$, a tensor $T\ne0$ on the legs $V$ with positions $y$ and weights $\operatorname{wt}$ we write $\mathcal W_F(T,\operatorname{wt};y)=\mathcal W_{F(\cdot;y)}(T,\operatorname{wt})$, and $P_n(T)$ for the maxima $P^{\rm id}_n$ of Lemma~\ref{lc:lem:reg} for the value system $F(\cdot;y)$ of Lemma~\ref{lc:lem:Fvs}.

For a map $\pi:V\to Q$ to a finite set the \emph{grouping} $T_\pi$ is the tensor on the legs $Q$ with the alphabets $\bar X_q=\prod_{v\in\pi^{-1}(q)}X_v$ (one point if $\pi^{-1}(q)=\varnothing$), $T_\pi(\bar x)=T(x)$ for $\bar x_q=(x_v)_{v\in\pi^{-1}(q)}$, and the weights $\operatorname{wt}_\pi(q,\bar x_q)=\sum_{v\in\pi^{-1}(q)}\operatorname{wt}(v,x_v)$.

\begin{lemma}\label{rl:lem:group}
Let $F$ be a tensor valuation on $P$, $T\ne0$ a tensor on $V$ with weights $\operatorname{wt}$, $\pi:V\to Q$ and $\bar y:Q\to P$. Then $\mathcal W_F(T_\pi,\operatorname{wt}_\pi;\bar y)=\mathcal W_F(T,\operatorname{wt};\bar y\circ\pi)$.
\end{lemma}

\begin{proof}
Let $y=\bar y\circ\pi$. \emph{Values.} Let $S\ne0$ on $V$ and $\pi_*S$ as in \S\ref{pm:sss:notation} (the alphabet $\prod_{v\in V}X_v$ at every $q\in Q$). With $A_q(z'_q,\bar x_q)=\mathbf 1[z'_q(v)=\bar x_q(v)\ (v\in\pi^{-1}(q))]$, a fixed $x^0\in\prod_vX_v$ and $B_q(\bar x_q,z'_q)=\mathbf 1[z'_q(v)=\bar x_q(v)\ (v\in\pi^{-1}(q)),\ z'_q(v)=x^0_v\ (v\notin\pi^{-1}(q))]$,
\[
 (\otimes_qA_q)S_\pi=\pi_*S,\qquad(\otimes_qB_q)\pi_*S=S_\pi ,
\]
so (V2), (V4) give $F(S_\pi;\bar y)=F(\pi_*S;\bar y)=F(S;y)$.

\emph{Types.} $(T^{\otimes n})_\pi$ is a relabelling of $(T_\pi)^{\otimes n}$. A type $\bar\tau$ of $T_\pi$ determines the type $\tau$ of $T$ given by the counts of the components, and $(T_\pi)^{(n,\bar\tau)}$ is a restriction of $(T^{(n,\tau)})_\pi$ with $\langle\operatorname{wt}_\pi,\bar\tau\rangle=\langle\operatorname{wt},\tau\rangle$; conversely $(T^{(n,\tau)})_\pi=\sum_{\bar\tau\mapsto\tau}(T_\pi)^{(n,\bar\tau)}$ with at most $(n+1)^{D}$ terms, $D=\sum_q|\bar X_q|$.

By the first part, ($\Phi$1) and ($\Phi$4) of Lemma~\ref{lc:lem:Fvs} (with $\Gamma=g_F(\bar y)$),
\[
 P_n(T_\pi)\le P_n(T)\le P_n(T_\pi)+\Gamma D\frac{\log(n+1)}n .
\]
By Lemma~\ref{lc:lem:reg}(b), $P_m(T)\le P_{qm}(T)\le\mathcal W_F(T_\pi,\operatorname{wt}_\pi;\bar y)+\Gamma D\log(qm+1)/(qm)$ for all $q\ge1$, and $\mathcal W$ is the supremum of the $P_n$; this gives both inequalities.
\end{proof}

\emph{Tagged ranks at a fixed level.} Let $F$ be a flat, $I\subset\N$ finite, $j\ge\max(|I|,1)$, $A=A_j$ and $\alpha=\alpha_j$. Tags are written $b=(z_k,h'_k)_{k\in\kappa}$, $a=(x_i,h_i)_{i\in\iota}$, $a'=(x'_{i'},h''_{i'})_{i'\in\iota'}$, $b'=(z'_{k'},h'''_{k'})_{k'\in\kappa'}$, on chains depending on $I$. Put
\[
 e_*(b,a)=\max\Bigl(\bigcup_kE(z_k)\cup\bigcup_iE(x_i)\cup\{0\}\Bigr),
\]
and let $\Gamma_j(b,a)=g_F(y^{\rm tag})$ for the positions of $T^{\rm tag}_j(b,a;m)$ (they do not depend on $m$). These positions contain $(0,0)$, $(0,1)$ and lie in the rectangle with the vertices $(0,0)$, $(\alpha e_*,0)$, $(0,1)$, $(\alpha e_*,1)$; by Lemma~\ref{pt:lem:diag} and Theorem~\ref{pt:thm:diag},
\begin{equation}\label{rl:eq:Gamma}
 1\le\Gamma_j(b,a)\le1+\alpha_je_*(b,a).
\end{equation}
For finite sets $E_c\supseteq\bigcup_iE(x_i)$, $E_r\supseteq\bigcup_kE(z_k)$ let $Q=\{O,O'\}\sqcup E_c\sqcup E'_r$, where $E'_r=\{e':e\in E_r\}$ is a copy of $E_r$, with the positions $\bar y(O)=(0,0)$, $\bar y(O')=(0,1)$, $\bar y(e)=(e\alpha,0)$, $\bar y(e')=(e\alpha,1)$, and let $\pi:V^{\rm tag}\to Q$ map $o,(i,*)$ to $O$, $o',(k,*)'$ to $O'$, $(i,e)$ to $e$ and $(k,e)'$ to $e'$. Then $\bar y\circ\pi=y^{\rm tag}$, and, for $m\ne0$, by Lemma~\ref{rl:lem:group}
\begin{equation}\label{rl:eq:grp}
 \mathcal W_F\bigl(T^{\rm tag}_j,\operatorname{wt}^{\rm tag};y^{\rm tag}\bigr)=\mathcal W_F\bigl(\bar T,\overline{\operatorname{wt}};\bar y\bigr),\qquad \bar T=(T^{\rm tag}_j)_\pi,\quad\overline{\operatorname{wt}}=\operatorname{wt}^{\rm tag}_\pi .
\end{equation}
We call $\bar T$ the \emph{grouped} tagged tensor. For $\omega\in A$ let $\omega^{(i)}\in(A\sqcup\{\varnothing\})^\iota$ have $\omega$ at $i$ and $\varnothing$ elsewhere, and likewise $Y^{(i)}$ for a letter $Y\in\mathcal S_I^{2^j}$ and the index set $\{l\in\iota:e\in E(x_l)\}$. The letters of $\bar T$ are pairs $(i,w)$, $w\in(A\sqcup\{\varnothing\})^\iota$, at $O$, of weight $h_i-c_j(x_i)$; pairs $(k,w)$, $w\in(A\sqcup\{\varnothing\})^\kappa$, at $O'$, of weight $-h'_k-c_j(z_k)$; and families in $(\mathcal S_I^{2^j}\sqcup\{\varnothing\})^{\{l:e\in E(x_l)\}}$ at $e\in E_c$, resp.\ in $(\mathcal S_I^{2^j}\sqcup\{\varnothing\})^{\{l:e\in E(z_l)\}}$ at $e'$, of weight $0$. We have $\bar T=\sum_{k,i,\omega}m_{ki}\mathbf 1[\cdot=\bar z_{k,i,\omega}]$ with
\[
 \bar z_{k,i,\omega}(O)=(i,\omega^{(i)}),\quad \bar z_{k,i,\omega}(O')=(k,\omega^{(k)}),\quad \bar z_{k,i,\omega}(e)=\begin{cases}x_i(e)(\omega)^{(i)},&e\in E(x_i),\\ (\varnothing,\dots,\varnothing),&e\notin E(x_i),\end{cases}
\]
and $\bar z_{k,i,\omega}(e')$ likewise with $z_k$. The words $\bar z_{k,i,\omega}$ are pairwise distinct ($(k,i,\omega)$ is read off at $O$ and $O'$), so $\bar T\ne0$ if and only if $m\ne0$.

\begin{lemma}[Unused coordinates]\label{rl:lem:coord}
Let $F$ be a flat, $I\subseteq J\subset\N$ finite, $b,a$ tags on chains depending on $I$ and $m\in\Q^{\kappa\times\iota}$. Then $\mathcal N^J_j(b,a;m)=\mathcal N^I_j(b,a;m)$ for $j\ge|J|$. In particular, if $\lim_{j\to\mathcal U}\mathcal N^I_j(b,a;m)$ and $\lim_{j\to\mathcal U}\mathcal N^J_j(b,a;m)$ exist, they are equal.
\end{lemma}

\begin{proof}
$J=\varnothing \Longrightarrow I=J$. Let $J\ne\varnothing$ and $j\ge|J|$. The chains of $b,a$ depend on $J$ (Lemma~\ref{md:lem:points}(1), whose proof applies to $\Omega_1$), so $\mathcal N^J_j(b,a;m)$ is defined. We write $A^I=\Omega^{\rm bal}_{I,j}$, $A^J=\Omega^{\rm bal}_{J,j}$, $b^I_j,b^J_j$, $c^I_j,c^J_j$ for the quantities of \S\ref{pm:sss:notation} at the levels $I$ and $J$, and $Y[a]_I=\{a'\in\Omega_I:a\sim_Ya'\}$ $(a\in\Omega_I)$, $Y[a]_J$ $(a\in\Omega_J)$.

Let $\rho:\Omega_J\to\Omega_I$ be the restriction and $R(\omega)=(\rho(\omega_k))_{k<2^j}$.

\emph{Words.} Every $a\in\Omega_I$ has $2^{|J\setminus I|}$ preimages under $\rho$, so $R(A^J)\subseteq A^I$; and $R$ maps $A^J$ onto $A^I$: given $\omega'\in A^I$ and $a\in\Omega_I$, distribute the preimages of $a$, each $2^j/|\Omega_J|$ times, over the $2^j/|\Omega_I|$ positions $k$ with $\omega'_k=a$.

The symmetric group of $\{0,\dots,2^j-1\}$ acts on words by permuting the positions, transitively on $A^I$ and on $A^J$ (the balanced words of one level have the same letter counts), and $R$ commutes with this action. Hence all fibres of $R$ have the same size. Counting the distributions independently for each $a\in\Omega_I$ gives
\[
 d=\frac{|A^J|}{|A^I|}
 =\left(\frac{(2^{j-|I|})!}
 {((2^{j-|J|})!)^{2^{|J\setminus I|}}}\right)^{2^{|I|}},
 \qquad b^J_j=b^I_j+\log d .
\]
\emph{Classes.} Let $x$ be a chain depending on $I$ and $t>0$. By \eqref{md:eq:ptform} on $\Omega_1$, $x(t)=[q_t]$ for a function $q_t$ on $\Omega_I$; hence $Y[a]_J=\rho^{-1}(Y[\rho(a)]_I)$ for $Y=x(t)$ and $a\in\Omega_J$. Let $\psi(S)=\rho^{-1}(S)$ for $S\in\mathcal S_I$, an injective map $\mathcal S_I\to\mathcal S_J$, applied coordinatewise to $\mathcal S_I^{2^j}$, with $\psi(\varnothing)=\varnothing$. Writing the level as a superscript,
\begin{equation}\label{rl:eq:psi}
 x(t)(\omega)^J=\psi\bigl(x(t)(R\omega)^I\bigr)\qquad(\omega\in A^J).
\end{equation}
As $R$ is onto, $\psi$ maps $\{x(t)(\omega')^I:\omega'\in A^I\}$ bijectively onto $\{x(t)(\omega)^J:\omega\in A^J\}$, so $c^J_j(x)=c^I_j(x)$.

\emph{Tensors.} Let $m\ne0$ (for $m=0$ both values vanish), and let $\bar T^I$, $\bar T^J$ be the grouped tagged tensors of $(b,a;m)$ at the levels $I$ and $J$, with $E_c=\bigcup_iE(x_i)$ and $E_r=\bigcup_kE(z_k)$. They have the same legs $Q$, the same positions $\bar y$, and the same weights, which depend only on the letters $i$, $k$ at $O$, $O'$ (as $c^J_j=c^I_j$).

Put $[d]=\{0,\ldots,d-1\}$. Fix bijections $f_{\omega'}:[d]\to R^{-1}(\omega')$ $(\omega'\in A^I)$ and put $f_\varnothing(s)=\varnothing$. On the letters $(x_q,s_q)$ of $\bar T^I\otimes\mathrm{Eq}^{\{O,O'\}}_{[d]}$ let
\[
 g_O(i,w,s)=\bigl(i,(f_{w_l}(s))_{l\in\iota}\bigr),\quad g_{O'}(k,w,s)=\bigl(k,(f_{w_l}(s))_{l\in\kappa}\bigr),\quad g_q(Y,s)=\psi(Y)\quad(q\in E_c\sqcup E'_r),
\]
with $\psi$ applied to every component, and let $A_q(x',(x,s))=\mathbf 1[x'=g_q(x,s)]$ for $q\in\{O,O'\}$, $A_q(x',(x,s))=\mathbf 1[x'=g_q(x,s),\ s=0]$ for the other $q$, and $B_q((x,s),x')=\mathbf 1[x'=g_q(x,s)]$ for all $q$. The equality tensor leaves $s_q$ free off $\{O,O'\}$. At each such leg $A_q$ selects just one value in the forward sum, whereas $B_q$ reproduces the same coefficient at every value in the reverse map.

By \eqref{rl:eq:psi}, $g(\bar z^I_{k,i,\omega'},s)=\bar z^J_{k,i,f_{\omega'}(s)}$ for the letter $s$ at $O$ and $O'$ (the maps $g_q$, $q\in E_c\sqcup E'_r$, do not depend on the letter $s_q$), and $(\omega',s)\mapsto f_{\omega'}(s)$ is a bijection $A^I\times[d]\to A^J$; hence
\[
 (\otimes_qA_q)\bigl(\bar T^I\otimes\mathrm{Eq}^{\{O,O'\}}_{[d]}\bigr)=\sum_{k,i}\sum_{\omega'\in A^I}\sum_{s\in[d]}m_{ki}\mathbf 1\bigl[\cdot=\bar z^J_{k,i,f_{\omega'}(s)}\bigr]=\bar T^J .
\]
Conversely $((\otimes_qB_q)\bar T^J)(x,s)=\bar T^J(g(x,s))$. If $g(x,s)=\bar z^J_{k,i,\omega}$, then $x_O=(i,(R\omega)^{(i)})$, $x_{O'}=(k,(R\omega)^{(k)})$, $s_O=s_{O'}=f^{-1}_{R\omega}(\omega)$ and, by \eqref{rl:eq:psi}, $x_q=\bar z^I_{k,i,R\omega}(q)$ at the other legs; and if $(\bar T^I\otimes\mathrm{Eq}^{\{O,O'\}}_{[d]})(x,s)\ne0$, then $g(x,s)$ is such a word.

Hence $(\otimes_qB_q)\bar T^J=\bar T^I\otimes\mathrm{Eq}^{\{O,O'\}}_{[d]}$. Both maps keep the letters $i$, $k$ at $O$, $O'$, hence the weights. By Lemma~\ref{lc:lem:reg}(c) in both directions and Lemma~\ref{lc:lem:reg}(d), with $\gamma(\{O,O'\})=\mathcal P(\{(0,0),(0,1)\})=1$ (Lemma~\ref{lc:lem:Fvs}),
\[
 \mathcal W_F(\bar T^J,\overline{\operatorname{wt}};\bar y)=\mathcal W_F\bigl(\bar T^I\otimes\mathrm{Eq}^{\{O,O'\}}_{[d]},\overline{\operatorname{wt}};\bar y\bigr)=\mathcal W_F(\bar T^I,\overline{\operatorname{wt}};\bar y)+\log d .
\]
With \eqref{rl:eq:grp} at both levels and $b^J_j=b^I_j+\log d$, $\mathcal N^J_j(b,a;m)=\mathcal N^I_j(b,a;m)$. The last claim follows as $\{j:j\ge|J|\}\in\mathcal U$.
\end{proof}

\begin{lemma}[Boundedness]\label{rl:lem:bound}
Let $F$ be a flat, $j\ge\max(|I|,1)$, $b,a$ tags on chains depending on $I$, $m\in\Q^{\kappa\times\iota}$ with $m\ne0$, $e_*=e_*(b,a)$ and $\Gamma_j=\Gamma_j(b,a)$. Then
\[
 \log\mathcal N^I_j(b,a;m)\le\max_{(k,i)\in\kappa\times\iota}(h_i-h'_k)+\alpha_j^2e_*^2b_j+\Gamma_j\log(|\kappa||\iota|),\qquad \alpha_j^2b_j\le2|I|\log2 .
\]
\end{lemma}

\begin{proof}
Let $T=T^{\rm tag}_j(b,a;m)$, $y=y^{\rm tag}$, $\mathcal W(\cdot)=\mathcal W_F(\cdot,\operatorname{wt}^{\rm tag};y)$, and for $(k,i)\in\kappa\times\iota$ let $T_{ki}=\sum_{\omega\in A}\mathbf 1[\cdot=z^{\rm tag}_{k,i,\omega}]$, so $T=\sum_{k,i}m_{ki}T_{ki}$ and distinct $(k,i)$ give disjoint supports. Since $(cS)^{(n,\tau)}=c^nS^{(n,\tau)}$, Lemma~\ref{pt:lem:basic}(b) gives $\mathcal W(cS)=\mathcal W(S)$ $(c\in\Q^\times)$.

By Lemma~\ref{lc:lem:reg}(e), applied repeatedly (all partial sums are nonzero), with the value system of Lemma~\ref{lc:lem:Fvs} ($\Gamma=\Gamma_j$),
\[
 e^{\mathcal W(T)/\Gamma_j}\le\sum_{m_{ki}\ne0}e^{\mathcal W(T_{ki})/\Gamma_j},\qquad \mathcal W(T)\le\max_{k,i}\mathcal W(T_{ki})+\Gamma_j\log(|\kappa||\iota|).
\]
Fix $(k,i)$, $x=x_i$, $z=z_k$. Restricting the alphabets of $T_{ki}$ to the letters of its words ($\{i\}$ at $o$, $\{k\}$ at $o'$, $\{\varnothing\}$ at the legs of the other indices) does not change $\mathcal W$ (Lemma~\ref{lc:lem:reg}(c)); then Lemma~\ref{lc:lem:reg}(a) and Lemma~\ref{pt:lem:basic}(d) (deleting the one-letter legs) give
\[
 \mathcal W(T_{ki})\le F(T^\circ;y^\circ)+h_i-c_j(x)-h'_k-c_j(z),
\]
where $T^\circ$ is the tensor on the legs $(i,*)$, $(i,e)$ $(e\in E(x))$, $(k,*)'$, $(k,e)'$ $(e\in E(z))$, with the positions $y^\circ$ of $y^{\rm tag}$ and
\[
 T^\circ(u)=\sum_{\omega\in A}\mathbf 1\bigl[u_{(i,*)}=u_{(k,*)'}=\omega,\ u_{(i,e)}=x(e)(\omega),\ u_{(k,e)'}=z(e)(\omega)\bigr].
\]
\emph{Splitting.} Let $\mu,\mu'$ be new legs with the alphabet $A$ and the position $(0,\frac12)$, let $A^\circ$ be the tensor on the legs $(i,*)$, $(i,e)$, $\mu$ with $A^\circ(u)=\sum_\omega\mathbf 1[u_{(i,*)}=u_\mu=\omega,\ u_{(i,e)}=x(e)(\omega)]$, and $B^\circ$ the tensor on $\mu'$, $(k,*)'$, $(k,e)'$ with
\[
 B^\circ(u)=\sum_\omega\mathbf 1[u_{\mu'}=u_{(k,*)'}=\omega,\ u_{(k,e)'}=z(e)(\omega)].
\]

Identifying $\mu,\mu'$ to one leg $\nu$, the tensor $S(u,w)=A^\circ(u|_{(i,\cdot)},w)\,B^\circ(w,u|_{(k,\cdot)'})=T^\circ(u)\mathbf 1[w=u_{(i,*)}]$ satisfies $F(S)\le F(A^\circ\boxtimes B^\circ)=F(A^\circ)+F(B^\circ)$ by Lemma~\ref{pt:lem:basic}(e),(d); summing over $w$ at $\nu$ and deleting $\nu$ gives $F(T^\circ;y^\circ)\le F(S)$ (Lemma~\ref{pt:lem:basic}(b),(d)). Hence $F(T^\circ;y^\circ)\le F(A^\circ)+F(B^\circ)$.

\emph{Nested classes.} Let $E(x)=\{e_1<\dots<e_r\}$, $e_0=0$, $N_0=|A|$, $N_l=|\{x(e_l)(\omega):\omega\in A\}|$ $(1\le l\le r)$ and $N_{r+1}=1$. As $x$ is increasing, every class of $x(e_l)$ lies in a class of $x(e_{l+1})$, so $x(e_{l+1})(\omega)$ is a function $p_l$ of $x(e_l)(\omega)$ $(1\le l<r)$; $x(e_1)(\omega)$ is a function $p_0$ of $\omega$, and $p_r$ maps to a point.

The symmetric group of the positions acts transitively on $A$ and commutes with $\omega\mapsto x(e)(\omega)$; so each $p_l$ is an equivariant map of transitive sets, and its fibres have one size $d_l=N_l/N_{l+1}$. Choosing bijections compatible with the $p_l$ we obtain a bijection $\Theta:A\to\prod_{l=0}^r[d_l]$ and injections $\theta_l$ with
\[
 \theta_l(x(e_l)(\omega))=(\Theta(\omega)_{l'})_{l'\ge l}.
\]

For $S_l=\{(i,*),\mu\}\cup\{(i,e_{l'}):1\le l'\le l\}$ the matrices $C_{(i,*)}(\omega,u)=C_\mu(\omega,u)=\mathbf 1[u=\Theta(\omega)]$ and $C_{(i,e_l)}(Y,u)=\mathbf 1[(u_{l'})_{l'\ge l}=\theta_l(Y),\ u_{l'}=0\ (l'<l)]$ give
\[
 A^\circ=(\otimes_vC_v)\Bigl(\bigotimes_{l=0}^r\mathrm{Eq}^{S_l}_{[d_l]}\Bigr),
\]
since the right side at $(\omega,(Y_l)_l,\omega')$ equals $1$ if $\Theta(\omega)=\Theta(\omega')$ and $\theta_l(Y_l)=(\Theta(\omega)_{l'})_{l'\ge l}$ for all $l$, and $0$ otherwise. The points $(e_{l'}\alpha,0)$, $l'<l$, lie on the segment from $(0,0)$ to $(e_l\alpha,0)$, so by Lemma~\ref{pt:lem:basic}(b),(c), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag},
\[
 F(A^\circ)\le\sum_{l=0}^r\mathcal P_l\log d_l,\qquad \mathcal P_l=\tfrac12\Bigl(\tfrac12+e_l\alpha+\sqrt{\tfrac14+e_l^2\alpha^2}\Bigr)\le\tfrac12+\tfrac12e_l\alpha+\tfrac12e_l^2\alpha^2 .
\]
Now $\sum_l\log d_l=\log N_0=b_j$, and, as $x(t)=x(e_l)$ for $t\in(e_{l-1},e_l]$ and $x(t)=\top$ for $t>e_r$, summation by parts gives
\[
 \tfrac12\alpha\sum_{l=0}^re_l\log d_l=\tfrac12\alpha\sum_{l=1}^r(e_l-e_{l-1})\log N_l=c_j(x).
\]
Hence $F(A^\circ)\le\frac12b_j+c_j(x)+\frac12\alpha^2e_*^2b_j$. The same computation for $B^\circ$, whose positions are the reflections of those of $A^\circ$ in the line through $(0,\frac12)$ parallel to the first axis (with $(i,*)$, $\mu$, $(i,e)$ corresponding to $(k,*)'$, $\mu'$, $(k,e)'$) ($\mathcal P$ is invariant under isometries), gives $F(B^\circ)\le\frac12b_j+c_j(z)+\frac12\alpha^2e_*^2b_j$.

Combining, $\mathcal W(T_{ki})-b_j\le h_i-h'_k+\alpha^2e_*^2b_j$, and the first claim follows from $\log\mathcal N^I_j=\mathcal W(T)-b_j$. Finally $|A|\le|\Omega_I|^{2^j}$, so $\alpha_j^2b_j\le\frac2{2^j}2^j|I|\log2$.
\end{proof}

\begin{lemma}[Block lower bound]\label{rl:lem:block}
Let $F$ be a tensor valuation on $P$, $y:V\to P$, $S\subseteq V$ with $G=g_F(y|_S)>0$, and $T_1,T_2$ nonzero tensors with the alphabets $X_v$. Let $\lambda_v:X_v\to\{1,2\}$ $(v\in S)$ with $T_\mu(x)\ne0\Rightarrow\lambda_v(x_v)=\mu$ $(v\in S,\ \mu=1,2)$, and let $\operatorname{wt}_v=\beta_v\circ c_v$ with maps $c_v:X_v\to D_v$ such that $|D_v|=1$ for $v\notin S$ and $\lambda_v$ factors through $c_v$ for $v\in S$. Then, with $\mathcal W(\cdot)=\mathcal W_F(\cdot,\operatorname{wt};y)$,
\[
 e^{\mathcal W(T_1+T_2)/G}\ge e^{\mathcal W(T_1)/G}+e^{\mathcal W(T_2)/G}.
\]
\end{lemma}

\begin{proof}
We use the coarse types and maxima $P^c_n$ of \S\ref{lc:sss:loc} for the value system $F(\cdot;y)$. As $S\ne\varnothing$, $T_1$ and $T_2$ have disjoint supports; so $T=T_1+T_2\ne0$, and $T(x)\ne0$ implies $T(x)=T_\mu(x)$ for exactly one $\mu$.

\emph{Step 1.} Let $n_1,n_2\ge1$, $n=n_1+n_2$, and $\tau_\mu$ coarse types with $T_\mu^{(n_\mu,\tau_\mu)}{}_c\ne0$; for $v\in S$, $\tau_\mu$ is supported in $c_v(\lambda_v^{-1}(\mu))$. Put $\tau=\tau_1+\tau_2$, $\mathcal W_n=\{w\in\{1,2\}^n:|w^{-1}(1)|=n_1\}$, let $\sigma_w$ be the bijection of $[n]$ mapping $[n_1]$ increasingly onto $w^{-1}(1)$ and $[n]\setminus[n_1]$ increasingly onto $w^{-1}(2)$, and $Q_w(z)=P((z_v\circ\sigma_w)_v)$, where $P=T_1^{(n_1,\tau_1)}{}_c\otimes T_2^{(n_2,\tau_2)}{}_c$ on $X_v^{n_1}\times X_v^{n_2}=X_v^n$.

We claim $T^{(n,\tau)}_c=\sum_{w\in\mathcal W_n}Q_w$. If $T^{\otimes n}(z)=0$, some $T(z(k))=0$, so $T_1(z(k))=T_2(z(k))=0$ and all $Q_w(z)$ vanish. Otherwise every $z(k)$ has a unique $w_k$ with $T(z(k))=T_{w_k}(z(k))\ne0$, and $\lambda_v(z_v(k))=w_k$ $(v\in S)$; so $Q_{w'}(z)=0$ for $w'\ne w$.

If $z$ has the coarse type $\tau$, then $|w^{-1}(1)|=\sum_{d\in c_v(\lambda_v^{-1}(1))}\tau_v(d)=n_1$ for $v\in S$, and the subwords of $z$ along $w^{-1}(\mu)$ have the coarse types $\tau_\mu$; so
\[
 T^{(n,\tau)}_c(z)=\prod_kT_{w_k}(z(k))=Q_w(z).
\]
Conversely, $Q_w(z)\ne0$ implies that $z$ has the coarse type $\tau$ and $T^{\otimes n}(z)=Q_w(z)$.

Each $Q_w$ is a relabelling of $P\ne0$, so by (V3) $F(Q_w;y)=F(T_1^{(n_1,\tau_1)}{}_c;y)+F(T_2^{(n_2,\tau_2)}{}_c;y)=:s$. For $v\in S$ let $\lambda^n_v(z_v)=(\lambda_v(z_v(k)))_{k<n}$; then $Q_w(z)\ne0$ implies $\lambda^n_v(z_v)=w$ $(v\in S)$. Let $U'$ be the tensor of Lemma~\ref{pt:lem:label} for the family $(Q_w)_{w\in\mathcal W_n}$, the set $S$ and some $w_0\in\mathcal W_n$.

The matrices $B_v((z_v,w_v),z'_v)=\mathbf 1[z'_v=z_v,\ w_v=\lambda^n_v(z_v)]$ $(v\in S)$ and $\mathbf 1[z'_v=z_v,\ w_v=w_0]$ $(v\notin S)$ give $(\otimes_vB_v)T^{(n,\tau)}_c=U'$. By (V2) and Lemma~\ref{pt:lem:label},
\[
 F\bigl(T^{(n,\tau)}_c;y\bigr)\ge F(U';y)\ge s+G\log\tbinom n{n_1}.
\]
As $\langle\beta,\tau\rangle=\langle\beta,\tau_1\rangle+\langle\beta,\tau_2\rangle$, choosing maximal $\tau_\mu$ gives
\[
 nP^c_n(T)\ge n_1P^c_{n_1}(T_1)+n_2P^c_{n_2}(T_2)+G\log\tbinom n{n_1}.
\]
\emph{Step 2.} Let $\mathcal W_\mu=\mathcal W(T_\mu)$ and $\varepsilon>0$. By Lemma~\ref{lc:lem:reg}(b) there is $m\ge1$ with $P^c_m(T_\mu)\ge\mathcal W_\mu-\varepsilon$ $(\mu=1,2)$ (take $m=m_1m_2$, $P^c_{m_\mu}(T_\mu)\ge\mathcal W_\mu-\varepsilon$), and then $P^c_{qm'm}(T_\mu)\ge\mathcal W_\mu-\varepsilon$ for integers $q,m'\ge1$.

Let $a,b',q\ge1$ be integers, $n_1=qam$, $n_2=qb'm$, $n=n_1+n_2$ and $p=n_1/n$. The largest term of $\sum_l\binom nlp^l(1-p)^{n-l}=1$ is the term $l=n_1$, so
\[
 \binom n{n_1}\ge e^{nH(p)}/(n+1),\qquad H(p)=-p\log p-(1-p)\log(1-p).
\]
By Lemma~\ref{lc:lem:reg}(b) and Step 1,
\[
 \mathcal W(T)\ge P^c_n(T)\ge p\mathcal W_1+(1-p)\mathcal W_2-\varepsilon+GH(p)-G\frac{\log(n+1)}n .
\]
Letting $q\to\infty$ and $\varepsilon\to0$, $\mathcal W(T)\ge p\mathcal W_1+(1-p)\mathcal W_2+GH(p)$ for rational $p\in(0,1)$, hence for $p\in[0,1]$ by continuity. For $p=e^{\mathcal W_1/G}/(e^{\mathcal W_1/G}+e^{\mathcal W_2/G})$ the right side equals $G\log(e^{\mathcal W_1/G}+e^{\mathcal W_2/G})$.
\end{proof}

\subsection{Finite levels and tagged tensors}\label{nf:heading243}
We verify the rank identities at a fixed level before passing to the ultralimit. The tags and their order are as in \S\ref{rl:sss:real}.

\begin{lemma}[Finite levels]\label{rl:lem:fin}
Let $F$ be a flat, $j\ge\max(|I|,1)$, all tags on chains depending on $I$, and $\mathcal N_j=\mathcal N^I_j$.
\begin{enumerate}
\item[(a)] $\mathcal N_j(b,a;0)=0$, $\mathcal N_j(b,a+t;m)=e^t\mathcal N_j(b,a;m)$ and $\mathcal N_j(b+t,a;m)=e^{-t}\mathcal N_j(b,a;m)$ $(t\in\R)$.
\item[(b)] If $q\in\Q^{\iota\times\iota'}$ and $a'_{i'}\le a_i$ whenever $q_{ii'}\ne0$, then $\mathcal N_j(b,a';mq)\le e^{\alpha_je_*\log|\iota'|}\mathcal N_j(b,a;m)$, $e_*=e_*(b,a\sqcup a')$.
\item[(c)] If $p\in\Q^{\kappa'\times\kappa}$ and $b_k\le b'_{k'}$ whenever $p_{k'k}\ne0$, then $\mathcal N_j(b',a;pm)\le e^{\alpha_je_*\log|\kappa'|}\mathcal N_j(b,a;m)$, $e_*=e_*(b\sqcup b',a)$.
\item[(d)] $\mathcal N_j(b,a;m+m')^{1/\Gamma}\le\mathcal N_j(b,a;m)^{1/\Gamma}+\mathcal N_j(b,a;m')^{1/\Gamma}$, $\Gamma=\Gamma_j(b,a)$.
\item[(e)] If $\tilde m\in\Q^{(\kappa\sqcup\kappa')\times(\iota\sqcup\iota')}$ vanishes outside $\kappa\times\iota$, then $\mathcal N_j(b\sqcup b',a\sqcup a';\tilde m)=\mathcal N_j(b,a;\tilde m|_{\kappa\times\iota})$.
\item[(f)] For $m'\in\Q^{\kappa'\times\iota'}$ and $w\in\Q^{\kappa\times\iota'}$,
\[
 \mathcal N_j(b,a;m)+\mathcal N_j(b',a';m')\le\mathcal N_j\Bigl(b\sqcup b',a\sqcup a';\begin{pmatrix}m&0\\0&m'\end{pmatrix}\Bigr)\le\mathcal N_j\Bigl(b\sqcup b',a\sqcup a';\begin{pmatrix}m&w\\0&m'\end{pmatrix}\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
All tensors $T^{\rm tag}_j$ below belong to the level $I$; we use \eqref{rl:eq:grp} and the notation of the grouped tensors, and write $\mathcal W$ for regularized values. A value $\mathcal N_j$ vanishes if and only if its matrix vanishes.

(a) $m=0 \Longrightarrow T^{\rm tag}_j=0$. Replacing $h_i$ by $h_i+t$ adds $t$ to the weight of every letter at $o$; for a nonzero $T^{(n,\tau)}$, $\sum_i\tau_o(i)=n$, so every term of the supremum defining $\mathcal W$ increases by $t$, and $\mathcal N_j(b,a+t;m)=e^t\mathcal N_j(b,a;m)$ by the definition of $\mathcal N^I_j$.

Replacing $h'_k$ by $h'_k+t$ changes the weight $-h'_k-c_j(z_k)$ of every letter at $o'$ by $-t$; for a nonzero $T^{(n,\tau)}$, $\sum_k\tau_{o'}(k)=n$, so every term of the supremum changes by $-t$, and $\mathcal N_j(b+t,a;m)=e^{-t}\mathcal N_j(b,a;m)$.

(b) Let $mq\ne0$, so $m\ne0$; write $q=\tilde q/D$ with $\tilde q$ integral and $D\ge1$. Let $\bar T$, $\bar T'$ be the grouped tensors of $(b,a;m)$ and $(b,a';mq)$ on the same legs $Q$, with $E_c=\bigcup_iE(x_i)\cup\bigcup_{i'}E(x'_{i'})$ and $E_r=\bigcup_kE(z_k)$. Let $S=\{O\}\cup E_c$; then $\gamma(S)=\mathcal P(\bar y(S))\le\alpha_je_*$. On the letters $(x_q,i'_q)$ of $\bar T\otimes\mathrm{Eq}^S_{\iota'}$ put
\[
 \begin{gathered}
 A_O\bigl((i'',w'),((i,w),i')\bigr)=\tilde q_{ii'}\,\mathbf 1\bigl[i''=i',\ w'=(w_i)^{(i')}\bigr],\\
 A_e\bigl(Y',(Y,i')\bigr)=\mathbf 1\bigl[Y'=Y^{\to i'}\bigr]\ \ (e\in E_c),\qquad
 A_q\bigl(x',(x,i')\bigr)=\mathbf 1[x'=x,\ i'=i'_0]\ \ (q\in\{O'\}\sqcup E'_r),
 \end{gathered}
\]
where $i'_0\in\iota'$ is fixed and $Y^{\to i'}$ is the family over $\{l':e\in E(x'_{l'})\}$ with the component $Y_l$ at $i'$ if $Y$ has exactly one component $Y_l\ne\varnothing$ and $e\in E(x'_{i'})$, and $\varnothing$ at all other components. If $\tilde q_{ii'}\ne0$, then $a'_{i'}\le a_i$, so $x'_{i'}=x_i$ and $E(x'_{i'})=E(x_i)$, and the matrices map $\bar z_{k,i,\omega}$ with the letter $i'$ to $\bar z'_{k,i',\omega}$. Hence
\[
 (\otimes_qA_q)\bigl(\bar T\otimes\mathrm{Eq}^S_{\iota'}\bigr)=\sum_{k,i',\omega}\Bigl(\sum_im_{ki}\tilde q_{ii'}\Bigr)\mathbf 1[\cdot=\bar z'_{k,i',\omega}]=D\,\bar T'.
\]
If $A_O(\cdot)\ne0$, then $\tilde q_{ii'}\ne0$, so $h''_{i'}-c_j(x'_{i'})\le h_i-c_j(x_i)$; the other weights are $0$ or unchanged. As $(D\bar T')^{(n,\tau)}=D^n\bar T'^{(n,\tau)}$, $\mathcal W(D\bar T')=\mathcal W(\bar T')$ (Lemma~\ref{pt:lem:basic}(b)). By Lemma~\ref{lc:lem:reg}(c),(d), $\mathcal W(\bar T')\le\mathcal W(\bar T)+\gamma(S)\log|\iota'|$; subtract $b_j$ and exponentiate.

(c) The same with $S=\{O'\}\cup E'_r$, $E_r=\bigcup_kE(z_k)\cup\bigcup_{k'}E(z'_{k'})$, $p=\tilde p/D$, $\mathrm{Eq}^S_{\kappa'}$ and $A_{O'}((k'',w'),((k,w),k'))=\tilde p_{k'k}\mathbf 1[k''=k',\ w'=(w_k)^{(k')}]$; if $\tilde p_{k'k}\ne0$, then $z'_{k'}=z_k$ and $-h'''_{k'}-c_j(z'_{k'})\le-h'_k-c_j(z_k)$.

(d) $T^{\rm tag}_j(b,a;m+m')=T^{\rm tag}_j(b,a;m)+T^{\rm tag}_j(b,a;m')$ on the same legs and alphabets, and $\Gamma=g_F(y^{\rm tag})\ge1$ by \eqref{rl:eq:Gamma}. If $m+m'\ne0$, Lemma~\ref{lc:lem:reg}(e) gives $e^{\mathcal W(m+m')/\Gamma}\le\sum e^{\mathcal W(\cdot)/\Gamma}$ over the nonzero summands; divide by $e^{b_j/\Gamma}$.

(e) On the words of $\tilde T=T^{\rm tag}_j(b\sqcup b',a\sqcup a';\tilde m)$ the legs of the indices in $\iota'\sqcup\kappa'$ carry $\varnothing$, and the letters at $o$, $o'$ lie in $\iota$, $\kappa$. So $\tilde T$ is the image of the trivial extension $T^{\rm ext}$ of $T=T^{\rm tag}_j(b,a;\tilde m|_{\kappa\times\iota})$ (alphabet $\{\varnothing\}$ at the new legs) under the inclusions of alphabets, which preserve the weights; by Lemma~\ref{lc:lem:reg}(c), $\mathcal W(\tilde T)=\mathcal W(T^{\rm ext})$.

The types of $T^{\rm ext}$ are those of $T$, with the same weights, $(T^{\rm ext})^{(n,\tau)}=(T^{(n,\tau)})^{\rm ext}$, and Lemma~\ref{pt:lem:basic}(d) gives $\mathcal W(T^{\rm ext})=\mathcal W(T)$.

(f) Write $T_1$, $T_2$, $T_{\rm diag}$, $T_{\rm full}$ for $T^{\rm tag}_j(b\sqcup b',a\sqcup a';\cdot)$ of the matrices $m\oplus0$, $0\oplus m'$, $m\oplus m'$ and $\bigl(\begin{smallmatrix}m&w\\0&m'\end{smallmatrix}\bigr)$. \emph{Lower bound.} If $m=0$ or $m'=0$, it follows from (e). Otherwise apply Lemma~\ref{rl:lem:block} to $T_1+T_2=T_{\rm diag}$ with $S=\{o,o'\}$, $\lambda_o(i)=1$ $(i\in\iota)$, $\lambda_o(i)=2$ $(i\in\iota')$, $\lambda_{o'}(k)=1$ $(k\in\kappa)$, $\lambda_{o'}(k)=2$ $(k\in\kappa')$, $c_o$, $c_{o'}$ the identity and $c_v$ constant at the other legs, where the weights vanish; here $g_F(y^{\rm tag}|_S)=\mathcal P(\{(0,0),(0,1)\})=1$.

Hence $e^{\mathcal W(T_{\rm diag})}\ge e^{\mathcal W(T_1)}+e^{\mathcal W(T_2)}$; divide by $e^{b_j}$ and use (e). \emph{Upper bound.} We may assume $m\oplus m'\ne0$. Let $A_o(t)$ be diagonal with the entry $1$ at $i\in\iota$ and $t$ at $i\in\iota'$, $A_{o'}(t)$ diagonal with the entry $t$ at $k\in\kappa$ and $1$ at $k\in\kappa'$, and $A_v(t)$ the identity at the other legs.

Then $(\otimes_vA_v(t))T_{\rm full}=tT_{\rm diag}+t^2T^{\rm tag}_j(b\sqcup b',a\sqcup a';0\oplus w)$, where $0\oplus w$ has the block $w$ at $\kappa\times\iota'$ and $0$ elsewhere. The matrices are diagonal, so they commute with the restriction to a type $\tau$: $(\otimes_vA_v(t)^{\otimes n})T_{\rm full}^{(n,\tau)}\in t^nT_{\rm diag}^{(n,\tau)}+t^{n+1}\Q[t]$.

By Lemma~\ref{pt:lem:poly}, $F(T_{\rm diag}^{(n,\tau)};y)\le F(T_{\rm full}^{(n,\tau)};y)$ whenever $T_{\rm diag}^{(n,\tau)}\ne0$ (then $T_{\rm full}^{(n,\tau)}\ne0$), with the same weights; so $\mathcal W(T_{\rm diag})\le\mathcal W(T_{\rm full})$.
\end{proof}

\begin{proposition}[Tagged ranks at a fixed level]\label{rl:prop:level}
Let $F$ be a flat and $I\subset\N$ finite. For $x\in\mathcal C_1$ let $\psi_I(x)=x$ if $x$ depends on $I$ and $\psi_I(x)=0$ otherwise. There is a tagged rank $N_I$ on $(\mathcal C_1,\mathcal C_1)$ with height scaling such that $\lim_{j\to\mathcal U}\mathcal N^I_j(\psi_Ib,\psi_Ia;m)=N_I(b,a;m)$ for all tags $b,a$ on $\mathcal C_1$ and all $m$.
\end{proposition}

\begin{proof}
For tags $b,a$ on $\mathcal C_1$ the chains of $\psi_Ib,\psi_Ia$ depend on $I$ (the chain $0$ depends on every finite set). For $m=0$ these numbers vanish; for $m\ne0$, Lemma~\ref{rl:lem:bound}, \eqref{rl:eq:Gamma} and $\alpha_j\le1$ give $\log\mathcal N^I_j(\psi_Ib,\psi_Ia;m)\le\max_{k,i}(h_i-h'_k)+2|I|e_*^2\log2+(1+e_*)\log(|\kappa||\iota|)$ for $j\ge\max(|I|,1)$, $e_*=e_*(\psi_Ib,\psi_Ia)$, and $\{j:j\ge\max(|I|,1)\}\in\mathcal U$; so the limit along $\mathcal U$ exists in $[0,\infty)$.

Let $N_I(b,a;m)$ be this limit. The map $\psi_I$ commutes with $a\mapsto a+t$ and with $\sqcup$, and preserves the order of tags (comparable tags have the same chain). For fixed tags, $\alpha_je_*\to0$ and, by \eqref{rl:eq:Gamma}, $\Gamma_j\to1$ as $j\to\infty$; the map $(u,v,\Gamma)\mapsto(u^{1/\Gamma}+v^{1/\Gamma})^\Gamma$ is continuous on $[0,\infty)^2\times[1,2]$.

Passing to the limit along $\mathcal U$ in Lemma~\ref{rl:lem:fin} for the tags $\psi_Ib,\psi_Ia,\dots$: (a) gives (N1) and (N5), (b) gives (N2), (c) gives (N3), (f) with (e) gives $N_I(b,a;m)+N_I(b',a';m')\le N_I(b\sqcup b',a\sqcup a';m\oplus m')$ and the inequality of (N4), and (d) for $m\oplus m'=(m\oplus0)+(0\oplus m')$ with (e) gives $N_I(b\sqcup b',a\sqcup a';m\oplus m')\le N_I(b,a;m)+N_I(b',a';m')$.
\end{proof}

\emph{The interfaces.}

\begin{lemma}[Moves]\label{lw:lem:move}
Let $F$ be a flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$. Then $N$ satisfies (L-move) of Definition~\ref{rl:def:laws}.
\end{lemma}

\begin{proof}
Let $h\in\mathcal G_1$ act through a finite $U$, and let the chains of $b=(z_k,h'_k)_k$, $a=(x_i,h_i)_i$ depend on a finite $I$. Put $J=I\cup U$. The chains of $b,a,hb,ha$ depend on $J$ (Lemma~\ref{md:lem:points}(1), (2), on $\Omega_1$). By the inner limit property it suffices to show $\mathcal N^J_j(hb,ha;m)=\mathcal N^J_j(b,a;m)$ for $j\ge|J|$.

By Lemma~\ref{md:lem:G}(1), $h$ and $h^{-1}$ fix the coordinates outside $U$, so they map $\Omega_J\subset\Omega_1$ (coordinates $0$ outside $J$) onto itself; let $h_J$ be the restriction. For a partition $Y$ of $\Omega_1$ and $c\in\Omega_J$,
\[
 (hY)[c]=\{d\in\Omega_J:h^{-1}c\sim_Yh^{-1}d\}=h_J\bigl(Y[h_J^{-1}c]\bigr).
\]
Let $H(\omega)=(h_J(\omega_k))_{k<2^j}$, a bijection of $A_j=\Omega^{\rm bal}_{J,j}$, and $\Phi(Y_k)_{k<2^j}=(h_J(Y_k))_k$, a bijection of $\mathcal S_J^{2^j}$. Then for a chain $x$ depending on $J$ and $t>0$,
\[
 (hx)(t)(H\omega)=\Phi\bigl(x(t)(\omega)\bigr)\qquad(\omega\in A_j).
\]
As $Y\mapsto hY$ is injective, $E(hx)=E(x)$, and $|\{(hx)(t)(\omega):\omega\in A_j\}|=|\{x(t)(\omega):\omega\in A_j\}|$, so $c_j(hx)=c_j(x)$. Hence the tagged tensors of $(hb,ha;m)$ and $(b,a;m)$ have the same legs, positions and weights, and $T^{\rm tag}_j(hb,ha;m)=(\otimes_vB_v)T^{\rm tag}_j(b,a;m)$, where $B_v$ is the permutation matrix of $H$ at the legs $(i,*)$, $(k,*)'$, of $\Phi$ at the legs $(i,e)$, $(k,e)'$ (both extended by $\varnothing\mapsto\varnothing$) and the identity at $o,o'$; these relabellings preserve the weights.

If $m=0$ both values are $0$; otherwise Lemma~\ref{lc:lem:reg}(c) gives equal regularized values.
\end{proof}

\begin{proposition}[Laws]\label{rl:inp:laws}
Let $F$ be a homogeneous flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with height scaling and the inner limit property for $F$. Then $N$ satisfies (L-chain) and (L-add) of Definition~\ref{rl:def:laws}.
\end{proposition}

\begin{proposition}[Realization of tagged ranks]\label{rl:inp:real}
Every tagged rank on $(C,R)$, for arbitrary sets $C,R$, has a realization.
\end{proposition}

\begin{proposition}[Gaussian realization]\label{rl:inp:gauss}
Let $F$ be a homogeneous flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$ which satisfies the laws and has a realization $\mathcal R$. Let $\mathcal M=\mathcal M_N$ and $\widetilde F(x)=F_x$ $(x\in\mathcal C_1)$ be the filtered space over $\Q$ and the cut filtrations formed in $\mathcal R$ (Corollary~\ref{gl:cor:laws}). Then $\widetilde F$ maps $\mathcal C_1$ to the points of $\mathcal M$, and (G1)--(G3) hold:
\begin{enumerate}
\item[(G1)] $\widetilde F$ satisfies (PM1)--(PM3) of Definition~\ref{md:def:premodel};
\item[(G2)] if there are product data for $(N,I,I')$ for all finite disjoint $I,I'\subset\N$, then $\widetilde F$ satisfies (PM4);
\item[(G3)] if there is an extension of $N$ for a finite $I$, then for every admissible configuration $\mathfrak s=(v,x,\beta)$ with all $x_i$ depending on $I$ and every $a>0$, $\beta\mapsto e^{a\beta}f_{\mathfrak s}(\beta)$ is integrable on $\R$ and
\[
 V_{\mathfrak s}(a)=\int_\R ae^{a\beta}f_{\mathfrak s}(\beta)\,d\beta .
\]
\end{enumerate}
\end{proposition}

\begin{proposition}[Product ranks]\label{rl:inp:prod}
Let $F$ be a homogeneous flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$ which satisfies the laws. Then for all finite disjoint $I,I'\subset\N$ there are product data for $(N,I,I')$.
\end{proposition}

Parts (G1), (G2), (G3) of Proposition~\ref{rl:inp:gauss} are Propositions~\ref{pa:prop:G1}, \ref{dj:prop:G2} and~\ref{la:prop:G3}; Propositions~\ref{rl:inp:real} and~\ref{rl:inp:laws} are proved below, and Proposition~\ref{rl:inp:prod} is proved below from the list extensions of Proposition~\ref{gp:inp:ext}, which are proved from Proposition~\ref{ex2:inp:core}.

In \cite{abcQ}, Proposition~\ref{rl:inp:laws} is \S\S45.3--45.4, Proposition~\ref{rl:inp:real} is \S\S46.1--46.3, Proposition~\ref{rl:inp:gauss} is \S\S46.4--47.4 together with \cite[(466)]{abcQ} for (G3), and Proposition~\ref{rl:inp:prod} is \S\S47.3, 48.1--48.6. In (G3) the right side is finite and $V_{\mathfrak s}(a)$ is computed through the slice laws (E4), (E5) of the extension, which is where the extension enters.

\emph{Realization of tagged ranks.} We prove Proposition~\ref{rl:inp:real}. Let $C,R$ be sets and $N$ a tagged rank on $(C,R)$. We use only (N1)--(N4). The preorders in the realization theorem are those on $\operatorname{Tag}(C)$ and $\operatorname{Tag}(R)$ of Definition~\ref{rl:def:rank}. In particular, two comparable tags have the same first component.

We first collect consequences of (N1)--(N4) (Lemma~\ref{lw:lem:ops}), then realize $N$ on finite sets of tags through a rank on pairs (Lemmas~\ref{lw:lem:rk} and~\ref{lw:lem:split}) and the modules of generic solutions of Lemma~\ref{md:lem:malc} (Lemma~\ref{lw:lem:malc}), and pass to all tags by the ultraproduct of Lemma~\ref{md:lem:ultraZ} (Lemma~\ref{lw:lem:ultra}).

For matrices we use the notation $[v\,|\,w]$, $\left[\begin{smallmatrix}v\\ w\end{smallmatrix}\right]$, $\operatorname{diag}(v,v')$ and $1_\rho$ of \S\ref{md:sss:realfproof}. A matrix $p\in\Q^{\kappa'\times\kappa}$ is \emph{admissible} from target tags $b\in\operatorname{Tag}(R)^\kappa$ to $b'\in\operatorname{Tag}(R)^{\kappa'}$ if $p_{k'k}\ne0\Rightarrow b_k\le b'_{k'}$; a matrix $q\in\Q^{\iota\times\iota'}$ is admissible from column tags $a\in\operatorname{Tag}(C)^\iota$ to $a'\in\operatorname{Tag}(C)^{\iota'}$ if $q_{ii'}\ne0\Rightarrow a'_{i'}\le a_i$.

\begin{lemma}\label{lw:lem:ops}
Let $b,b',a,a'$ be tags on $\kappa,\kappa',\iota,\iota'$ and $m\in\Q^{\kappa\times\iota}$.
\begin{enumerate}
\item If $p$ is admissible from $b$ to $b'$ and $q$ from $a$ to $a'$, then $N(b',a';pmq)\le N(b,a;m)$. If moreover $p,q$ are invertible and $p^{-1}$, $q^{-1}$ are admissible from $b'$ to $b$ and from $a'$ to $a$, then equality holds.
\item $N\bigl(b\sqcup b'',a;\left[\begin{smallmatrix}m\\0\end{smallmatrix}\right]\bigr)=N(b,a;m)=N\bigl(b,a\sqcup a'';[m\ 0]\bigr)$ for all tags $b'',a''$.
\item Let $m'\in\Q^{\kappa'\times\iota'}$, $f\in\Q^{\iota'\times\iota}$ with $f_{i'i}\ne0\Rightarrow a_i\le a'_{i'}$, $g\in\Q^{\kappa'\times\kappa}$ admissible from $b$ to $b'$, $m'f=gm$, and $d\in\operatorname{Tag}(R)^\delta$, $n\in\Q^{\delta\times\iota'}$. Then
\[
 N\bigl(b\sqcup d,a;\left[\begin{smallmatrix}m\\ nf\end{smallmatrix}\right]\bigr)+N(b',a';m')\le N(b,a;m)+N\bigl(b'\sqcup d,a';\left[\begin{smallmatrix}m'\\ n\end{smallmatrix}\right]\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (N2) and (N3), $N(b',a';p(mq))\le N(b,a';mq)\le N(b,a;m)$; under the second hypothesis the same applies to $m=p^{-1}(pmq)q^{-1}$.

(2) Apply (1) to $\left[\begin{smallmatrix}m\\0\end{smallmatrix}\right]=\left[\begin{smallmatrix}1\\0\end{smallmatrix}\right]m$ and $m=[1\ 0]\left[\begin{smallmatrix}m\\0\end{smallmatrix}\right]$, and to $[m\ 0]=m[1\ 0]$ and $m=[m\ 0]\left[\begin{smallmatrix}1\\0\end{smallmatrix}\right]$; all these matrices are admissible.

(3) Let $Z$ have the horizontal blocks $b,d,b'$ and the column blocks $a,a'$,
\[
 Z=\begin{bmatrix}m&0\\ nf&-n\\0&m'\end{bmatrix},\qquad Q=\begin{bmatrix}1&0\\ f&1\end{bmatrix},\qquad P=\begin{bmatrix}1&0&0\\0&-1&0\\-g&0&1\end{bmatrix},\qquad PZQ=\begin{bmatrix}m&0\\0&n\\0&m'\end{bmatrix}.
\]
$Q^{\pm1}$ (off-diagonal block $\pm f$) is admissible from $a\sqcup a'$ to itself, and $P^{\pm1}$ (off-diagonal block $\mp g$) from $b\sqcup d\sqcup b'$ to itself. By (N4) for the horizontal blocks $b\sqcup d$, $b'$, then (1), then (N4) for the blocks $b$, $d\sqcup b'$ and a relabelling of covectors ((1) with a permutation matrix),
\[
 N\bigl(b\sqcup d,a;\left[\begin{smallmatrix}m\\ nf\end{smallmatrix}\right]\bigr)+N(b',a';m')\le N(\ldots;Z)=N(\ldots;PZQ)=N(b,a;m)+N\bigl(b'\sqcup d,a';\left[\begin{smallmatrix}m'\\ n\end{smallmatrix}\right]\bigr).\qedhere
\]
\end{proof}

\emph{The rank on pairs.} Let $P_c\subseteq\operatorname{Tag}(C)$, $P_r\subseteq\operatorname{Tag}(R)$ be finite, with the induced preorders. A \emph{pair} is $\theta=(v_\theta,p_\theta)\in\Q^{P_c}\times\Q^{P_r\times P_c}$; let $\mathcal T$ be the set of pairs, and $\theta\le\theta'$ if there are $f\in\Q^{P_c\times P_c}$, $g\in\Q^{P_r\times P_r}$ with
\begin{equation}\label{lw:eq:pairorder}
 f_{c'c}\ne0\Rightarrow c\le c',\qquad g_{s's}\ne0\Rightarrow s\le s',\qquad f^{\top}v_{\theta'}=v_\theta,\qquad p_{\theta'}f=g\,p_\theta .
\end{equation}
This is a preorder ($f=1$, $g=1$; composition $f'f$, $g'g$), and $\top=(\mathbf 1,0)$ is a greatest element ($f=\operatorname{diag}(v_\theta)$, $g=0$). (In a realization, $\theta$ stands for the space of the $\sum_cv_{\theta,c}w_c$ with $w_c\in U(c)$ and $\sum_cp_{\theta,sc}w_c\in K(s)$ $(s\in P_r)$, and \eqref{lw:eq:pairorder} for the map $w\mapsto fw$.) For $\theta\in\mathcal T^\nu$ and $t\in\Q^{\rho\times\nu}$ let
\[
 D(\theta)_{(j,s),(j',c)}=[j=j']\,p_{\theta_j,sc},\qquad O(\theta,t)_{(k,s),(j,c)}=t_{kj}\,v_{\theta_j,c}\qquad(j,j'\in\nu,\ k\in\rho,\ s\in P_r,\ c\in P_c),
\]
with the target tag $s$ at the covectors $(j,s)$, $(k,s)$ and the column tag $c$ at the columns $(j,c)$, and
\[
 M(\theta)=N\bigl(\cdot,\cdot;D(\theta)\bigr),\qquad M(\theta,t)=N\Bigl(\cdot,\cdot;\left[\begin{smallmatrix}D(\theta)\\ O(\theta,t)\end{smallmatrix}\right]\Bigr),\qquad\operatorname{rk}(\theta,t)=M(\theta,t)-M(\theta)\ge0,
\]
the inequality by (1) of Lemma~\ref{lw:lem:ops} for the projection onto the covectors of $D(\theta)$.

\begin{lemma}\label{lw:lem:rk}
$\operatorname{rk}$ satisfies (N1)--(N5) of Lemma~\ref{md:lem:malc} on $\mathcal L=\mathcal T$, with integer matrices replaced by rational matrices: for $\theta\in\mathcal T^\nu$, $\theta'\in\mathcal T^{\nu'}$, $t\in\Q^{\rho\times\nu}$, $t'\in\Q^{\rho'\times\nu'}$, $u\in\Q^{\rho\times\nu'}$, $x\in\Q^{\rho'\times\rho}$ and $q\in\Q^{\nu\times\nu'}$ with $q_{jj'}\ne0\Rightarrow\theta'_{j'}\le\theta_j$,
\[
 \begin{gathered}
 \operatorname{rk}(\theta,t)=0\ (\nu=\varnothing),\qquad\operatorname{rk}\bigl(\theta\sqcup\theta',\operatorname{diag}(t,t')\bigr)=\operatorname{rk}(\theta,t)+\operatorname{rk}(\theta',t')\le\operatorname{rk}\Bigl(\theta\sqcup\theta',\left[\begin{smallmatrix}t&u\\0&t'\end{smallmatrix}\right]\Bigr),\\
 \operatorname{rk}(\theta',tq)\le\operatorname{rk}(\theta,t),\qquad\operatorname{rk}(\theta,xt)\le\operatorname{rk}(\theta,t).
 \end{gathered}
\]
\end{lemma}

\begin{proof}
If $\nu=\varnothing$, both matrices have no columns, hence are $0$, and (N1) gives $\operatorname{rk}=0$. Up to a relabelling of target and source indices with equal tags (Lemma~\ref{lw:lem:ops}(1)), $D(\theta\sqcup\theta')=\operatorname{diag}(D(\theta),D(\theta'))$ and
\[
 \begin{bmatrix}D(\theta\sqcup\theta')\\ O\bigl(\theta\sqcup\theta',\left[\begin{smallmatrix}t&u\\0&t'\end{smallmatrix}\right]\bigr)\end{bmatrix}=\begin{bmatrix}D(\theta)&0\\ O(\theta,t)&O(\theta',u)\\0&D(\theta')\\0&O(\theta',t')\end{bmatrix},
\]
which is block upper triangular for the horizontal blocks (the first two, the last two) and the column blocks $\nu\times P_c$, $\nu'\times P_c$, and block diagonal if $u=0$. By (N4), $M(\theta\sqcup\theta')=M(\theta)+M(\theta')$, $M(\theta\sqcup\theta',\operatorname{diag}(t,t'))=M(\theta,t)+M(\theta',t')$ and $M(\theta,t)+M(\theta',t')\le M(\theta\sqcup\theta',\left[\begin{smallmatrix}t&u\\0&t'\end{smallmatrix}\right])$; subtract.

Operations on the left: $\operatorname{diag}(1,x\otimes1_{P_r})$, with the entries $x_{k'k}[s'=s]$ from the covector $(k,s)$ to the covector $(k',s')$, is admissible and maps $\left[\begin{smallmatrix}D(\theta)\\ O(\theta,t)\end{smallmatrix}\right]$ to $\left[\begin{smallmatrix}D(\theta)\\ O(\theta,xt)\end{smallmatrix}\right]$, so $M(\theta,xt)\le M(\theta,t)$ by Lemma~\ref{lw:lem:ops}(1).

Columns: for $q_{jj'}\ne0$ choose $f^{jj'},g^{jj'}$ as in \eqref{lw:eq:pairorder} for $\theta'_{j'}\le\theta_j$, and put $f^{jj'}=0$, $g^{jj'}=0$ if $q_{jj'}=0$. Let
\[
 \begin{gathered}
 F_{(j,c'),(j',c)}=q_{jj'}f^{jj'}_{c'c},\\
 G_{(j,s'),(j',s)}=q_{jj'}g^{jj'}_{s's}.
 \end{gathered}
\]
Then $F_{(j,c'),(j',c)}\ne0\Rightarrow c\le c'$, $G$ is admissible, and
\[
 O(\theta,t)F=O(\theta',tq),\qquad D(\theta)F=G\,D(\theta'),
\]
since $\sum_{j,c'}t_{kj}v_{\theta_j,c'}q_{jj'}f^{jj'}_{c'c}=\sum_jt_{kj}q_{jj'}v_{\theta'_{j'},c}$ and $(p_{\theta_j}f^{jj'})_{sc}=(g^{jj'}p_{\theta'_{j'}})_{sc}$. Lemma~\ref{lw:lem:ops}(3) with $(m,m',n,f,g)=(D(\theta'),D(\theta),O(\theta,t),F,G)$ gives $M(\theta',tq)+M(\theta)\le M(\theta')+M(\theta,t)$.
\end{proof}

For $a\in P_c$ and $b\in P_r$ let $\tau_a=(e_a,0)$ and $\sigma_b=(\mathbf 1,E_b)$, $(E_b)_{sc}=[s=b]$. Then $a\le a'\Rightarrow\tau_a\le\tau_{a'}$ ($f_{c'c}=[c'=a',c=a]$, $g=0$) and $b\le b'\Rightarrow\sigma_b\le\sigma_{b'}$ ($f=1$, $g_{s's}=[s'=b',s=b]$, as $E_{b'}=gE_b$).

\begin{lemma}\label{lw:lem:split}
For $a\in P_c^\iota$, $b\in P_r^\kappa$ and $t\in\Q^{\kappa\times\iota}$, with $\tau_a=(\tau_{a_i})_i$, $\sigma_b=(\sigma_{b_k})_k$,
\[
 \operatorname{rk}\bigl(\tau_a\sqcup\sigma_b,[t\,|\,1_\kappa]\bigr)=N(b,a;t)+\operatorname{rk}(\sigma_b,1_\kappa).
\]
\end{lemma}

\begin{proof}
$D(\tau_a)=0$, so by (N1), (N4), $M(\tau_a\sqcup\sigma_b)=M(\sigma_b)$, and it suffices to show $N(B)=N(b,a;t)+N(A)$ for $B=\left[\begin{smallmatrix}D(\tau_a\sqcup\sigma_b)\\ O(\tau_a\sqcup\sigma_b,[t|1])\end{smallmatrix}\right]$ and $A=\left[\begin{smallmatrix}D(\sigma_b)\\ O(\sigma_b,1)\end{smallmatrix}\right]$. By Lemma~\ref{lw:lem:ops}(2) we delete from $B$ the zero covectors $(i,s)$ and the zero columns $(i,c)$, $c\ne a_i$, and write $i$ for the column $(i,a_i)$, of tag $a_i$. The remaining columns are $i\in\iota$ and $(k,c)$ (tag $c$); the covectors are $(k,s)_D$ and $(k,s)_O$ (tag $s$), with
\[
 B_{(k,s)_D}=[s=b_k]\sum_ce_{(k,c)},\qquad B_{(k,s)_O}=\sum_it_{ki}e_i+\sum_ce_{(k,c)},
\]
and $A$ consists of the same covectors restricted to the columns $(k,c)$. Let $T_0=\operatorname{diag}(t,A)$, with the covectors $k$ of $t$ tagged $b_k$, so $N(T_0)=N(b,a;t)+N(A)$ by (N4). Let $q,q'$ be the column operations with
\[
 (T_0q)_{\cdot i}=(T_0)_{\cdot i}+\sum_kt_{ki}(T_0)_{\cdot(k,a_i)},\qquad(Bq')_{\cdot i}=B_{\cdot i}-\sum_kt_{ki}B_{\cdot(k,a_i)},
\]
identity on the columns $(k,c)$; both are admissible, as $(k,a_i)$ has the tag $a_i$. Then the covectors of $T_0q$ are: $t_{k\cdot}$ (covector $k$ of $t$); $(T_0q)_{(k,s)_D}=[s=b_k](\sum_it_{ki}e_i+\sum_ce_{(k,c)})$; $(T_0q)_{(k,s)_O}=B_{(k,s)_O}$. The covectors of $Bq'$ are: $(Bq')_{(k,s)_D}=[s=b_k](-\sum_it_{ki}e_i+\sum_ce_{(k,c)})$; $(Bq')_{(k,s)_O}=\sum_ce_{(k,c)}$. Hence
\[
 B_{(k,s)_D}=[s=b_k]\bigl((T_0q)_{(k,s)_O}-(T_0q)_k\bigr),\qquad B_{(k,s)_O}=(T_0q)_{(k,s)_O},
\]
\[
 (T_0)_k=(Bq')_{(k,b_k)_O}-(Bq')_{(k,b_k)_D},\quad(T_0)_{(k,s)_D}=[s=b_k](Bq')_{(k,s)_O},\quad(T_0)_{(k,s)_O}=(Bq')_{(k,s)_O}.
\]
The target tags used are $b_k$ for the covector $k$ of $T_0$ and $s=b_k$ resp.\ $s$ for the covectors $(k,s)$, so these operations on the left are admissible, and Lemma~\ref{lw:lem:ops}(1) gives $N(B)\le N(T_0)$ and $N(T_0)\le N(B)$.
\end{proof}

\begin{lemma}\label{lw:lem:malc}
Lemma~\ref{md:lem:malc} holds with $\Z$ replaced by $\Q$ (precategories over $\Q$, rational matrices, subspaces $K_c\subseteq\Q^{[n]}$) and with the finiteness of $\mathcal L$ replaced by the existence of a greatest element $\top\in\mathcal L$. In the resulting precategory, $U(\top)=W$, and $\operatorname{rel}$ takes finite values.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{md:lem:malc} uses of $\Z$ only that it is a commutative ring over which $E_c(m)$ is spanned by the $\bar e_j$, $a^c_j\le m$, and that the matrices in (N1)--(N5) have entries in it; it applies verbatim over $\Q$. Finiteness of $\mathcal L$ enters only in $W=\sum_{m\in\mathcal L}U(m)$ and $W^\iota=\langle a_\ast,\varnothing,\pi\rangle$.

With a greatest element, $E_c(\top)=E_c$ for every component, so $U(\top)=W$ and $W^\iota=\langle(\top)_{i\in\iota},\varnothing,1_\iota\rangle$. The values $\operatorname{rel}(A,B)=\ell(A)-\ell(A\cap B)$ are differences of real numbers.
\end{proof}

\begin{lemma}\label{lw:lem:ultra}
Lemmas~\ref{md:lem:rules} and~\ref{md:lem:ultraZ} hold with $\Z$ replaced by $\Q$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{md:lem:rules} uses only (C1), (C2$'$), (C3)--(C5). The proof of Lemma~\ref{md:lem:ultraZ} uses Lemma~\ref{md:lem:rules} and Lemma~\ref{md:lem:strict}, which holds over every commutative ring, here $K=\Q$; the product $\prod_iW_i$ of $\Q$-vector spaces is a $\Q$-vector space and the sets $\prod A$ are subspaces.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rl:inp:real}]
\emph{Finite sets of tags.} Let $P_c,P_r$ be as above. By Lemmas~\ref{lw:lem:rk} and~\ref{lw:lem:malc} for $N(\theta,t)=\operatorname{rk}(\theta,t)$ on $\mathcal T$ there are a precategory $(W,\mathcal D,\operatorname{rel})$ over $\Q$ and a monotone $U:\mathcal T\to\mathcal D(\{1\})$ with $\operatorname{rel}(\sum_jt_{\cdot j}U(\theta_j),0)=\operatorname{rk}(\theta,t)$.

Put $U'(a)=U(\tau_a)$ $(a\in P_c)$ and $K'(b)=U(\sigma_b)$ $(b\in P_r)$; they are monotone. Let $a\in P_c^\iota$, $b\in P_r^\kappa$, $p\in\Q^{\kappa\times\mu}$, $q\in\Q^{\mu\times\iota}$, $X=\sum_iq_{\cdot i}U'(a_i)$ and $Y=\sum_ke_kK'(b_k)=\{y\in W^\kappa:y_k\in K'(b_k)\}$, so that $\bigcap_kp_{k\cdot}^{-1}K'(b_k)=p^{-1}Y$. By (C5) and (C4) (all values are finite by Lemma~\ref{lw:lem:malc}) and Lemma~\ref{lw:lem:split},
\[
 \begin{aligned}
 \operatorname{rel}(X,p^{-1}Y)&=\operatorname{rel}(pX+Y,Y)=\operatorname{rel}(pX+Y,0)-\operatorname{rel}(Y,0)\\
 &=\operatorname{rk}\bigl(\tau_a\sqcup\sigma_b,[pq\,|\,1_\kappa]\bigr)-\operatorname{rk}(\sigma_b,1_\kappa)=N(b,a;pq),
 \end{aligned}
\]
since $pX+Y=\sum_i(pq)_{\cdot i}U(\tau_{a_i})+\sum_ke_kU(\sigma_{b_k})$.

\emph{Passage to arbitrary sets of tags.} Let $\Xi$ be the set of triples $\xi=(P_{c,\xi},P_{r,\xi},n_\xi)$ with $P_c\subseteq\operatorname{Tag}(C)$, $P_r\subseteq\operatorname{Tag}(R)$ finite and $n\in\N$, ordered componentwise, $\mathcal V$ an ultrafilter on $\Xi$ containing the sets $\{\xi\ge\xi_0\}$ (they have the finite intersection property), and $s_n=\{\xi:n_\xi\ge n\}\in\mathcal V$; then $s_0\supseteq s_1\supseteq\cdots$ and $\bigcap_ns_n=\varnothing$.

For $\xi\in\Xi$ let $(W_\xi,\mathcal D_\xi,\operatorname{rel}_\xi)$, $U'_\xi$, $K'_\xi$ be as above for $(P_c,P_r)=(P_{c,\xi},P_{r,\xi})$, and put $U_\xi(a)=U'_\xi(a)$ $(a\in P_{c,\xi})$, $U_\xi(a)=0$ otherwise, $K_\xi(b)=K'_\xi(b)$ $(b\in P_{r,\xi})$, $K_\xi(b)=W_\xi$ otherwise. Let $(W,\mathcal D,\operatorname{rel})$ and $\psi$ be given by Lemma~\ref{lw:lem:ultra}; it satisfies (C1)--(C6) over $\Q$.

Put
\[
 U(a)=\psi((U_\xi(a))_\xi),\qquad K(b)=\psi((K_\xi(b))_\xi).
\]
If $a\le a'$, then $U_\xi(a)\subseteq U_\xi(a')$ for $\xi\ge(\{a,a'\},\varnothing,0)$, so $\operatorname{rel}(U(a),U(a'))=\lim_{\mathcal V}\operatorname{rel}_\xi(U_\xi(a),U_\xi(a'))=0$ and $U(a)\subseteq U(a')$ by (C2). If $b\le b'$, then $K_\xi(b)=K'_\xi(b)\subseteq K'_\xi(b')=K_\xi(b')$ for $\xi\ge(\varnothing,\{b,b'\},0)$, so $\operatorname{rel}(K(b),K(b'))=\lim_{\mathcal V}\operatorname{rel}_\xi(K_\xi(b),K_\xi(b'))=0$ and $K(b)\subseteq K(b')$ by (C2).

As $\psi$ commutes with sums, images, preimages and intersections, for $a,b,p,q$ as in Definition~\ref{rl:def:realrank},
\[
 \operatorname{rel}\Bigl(\sum_{i\in\iota}q_{\cdot i}U(a_i),\bigcap_kp_{k\cdot}^{-1}K(b_k)\Bigr)=\lim_{\mathcal V}\operatorname{rel}_\xi\Bigl(\sum_{i\in\iota}q_{\cdot i}U_\xi(a_i),\bigcap_kp_{k\cdot}^{-1}K_\xi(b_k)\Bigr)=N(b,a;pq),
\]
Indeed, put $A=\{a_i:i\in\iota\}$ and $B=\{b_k:k\in\kappa\}$. The finite calculation applies on the single set
\[
 \{\xi:\xi\ge (A,B,0)\}
 =\bigcap_{i\in\iota}\{\xi:a_i\in P_{c,\xi}\}
 \cap\bigcap_{k\in\kappa}\{\xi:b_k\in P_{r,\xi}\}\in\mathcal V .
\]
There the expression inside the limit is identically $N(b,a;pq)$.
\end{proof}

\emph{Laws of the tagged rank.} We prove Proposition~\ref{rl:inp:laws}. Tagged tensors are built from lists of letters on a common word set (Definition~\ref{l2:def:list}), and four moves on lists do not change the values (Lemma~\ref{l2:lem:moves}). For two comparable chains the stages of a common chain (Lemma~\ref{l2:lem:common}) and a numbering of the fibres of their class words (Lemma~\ref{l2:lem:fibres}) turn the lists of the chains into Euclidean lists (Lemma~\ref{l2:lem:chaineuc}).

The limits of the values of Euclidean lists form a Euclidean tagged rank (Proposition~\ref{l2:inp:euc}, proved at the end of this block from explicit values of single entries, the convexity of a flat in the positions and a comparison of lists with displaced base legs); this gives (L-chain). For (L-add) the balanced words of $I\cup I'$ are compared with pairs of balanced words of $I$ and $I'$ by a random covering (Proposition~\ref{l2:inp:cover}), and products of Euclidean lists are Euclidean lists (Lemma~\ref{l2:lem:prod}).

\begin{definition}\label{l2:def:list}
Let $A$ be a finite nonempty set. A \emph{list} on $A$ is $\lambda=(L,(X_l,f_l,p_l)_{l\in L},c)$ with a finite set $L$ (the legs of $\lambda$), finite sets $X_l$, maps $f_l:A\to X_l$, numbers $p_l\in\R$ and $c=c(\lambda)\in\R$. For a bijection $\beta:A'\to A$, $\lambda\circ\beta$ is the list on $A'$ with the maps $f_l\circ\beta$ (and the same $L,X_l,p_l,c$).

For lists $\lambda$ on $A$ and $\lambda'$ on $A'$, the \emph{product} $\lambda\times\lambda'$ is the list on $A\times A'$ with the legs $L\sqcup L'$, the maps $(\omega,\omega')\mapsto f_l(\omega)$ $(l\in L)$, $(\omega,\omega')\mapsto f'_{l'}(\omega')$ $(l'\in L')$, the same $X$, $p$, and $c(\lambda)+c(\lambda')$.

Let $\alpha>0$, and let $b=(\lambda'_k,h'_k)_{k\in\kappa}$, $a=(\lambda_i,h_i)_{i\in\iota}$ be families of lists on $A$ and numbers, with legs $L'_k$, $L_i$, and $m\in\Q^{\kappa\times\iota}$. The tensor $T^\alpha(b,a;m)$ has the legs $o$, $(i,l)$ $(i\in\iota$, $l\in L_i)$, $o'$, $(k,l)'$ $(k\in\kappa$, $l\in L'_k)$, the alphabets $\iota$, $X_l\sqcup\{\varnothing\}$, $\kappa$, $X_l\sqcup\{\varnothing\}$ and the positions
\[
 o\mapsto(0,0),\quad(i,l)\mapsto(\alpha p_l,0),\quad o'\mapsto(0,1),\quad(k,l)'\mapsto(\alpha p_l,1)
\]
($X_l$, $f_l$, $p_l$ those of $\lambda_i$, resp.\ $\lambda'_k$). For $k\in\kappa$, $i\in\iota$, $\omega\in A$ let $z_{k,i,\omega}$ be the word with the letters $i$ at $o$, $f_l(\omega)$ at $(i,l)$, $k$ at $o'$, $f_l(\omega)$ at $(k,l)'$ and $\varnothing$ at all other legs, and put
\[
 T^\alpha(b,a;m)=\sum_{k,i,\omega}m_{ki}\mathbf 1[\cdot=z_{k,i,\omega}],\qquad\operatorname{wt}(o,i)=h_i-c(\lambda_i),\quad\operatorname{wt}(o',k)=-h'_k-c(\lambda'_k),
\]
and $\operatorname{wt}=0$ on all other letters. For a flat $F$ let $\mathcal L^\alpha(b,a;m)=\exp\bigl(\mathcal W_F(T^\alpha(b,a;m),\operatorname{wt};y)-\log|A|\bigr)$ if $T^\alpha(b,a;m)\ne0$, with $y$ the positions above, and $\mathcal L^\alpha(b,a;m)=0$ otherwise.
\end{definition}

If $z_{k,i,\omega}=z_{k',i',\omega'}$, then $(k,i)=(k',i')$; so the entry of $T^\alpha(b,a;m)$ at $z_{k,i,\omega}$ is $m_{ki}|\{\omega':z_{k,i,\omega'}=z_{k,i,\omega}\}|$, and $T^\alpha(b,a;m)\ne0$ if and only if $m\ne0$.

\emph{Chain lists and Euclidean lists.} Let $I\subset\N$ be finite, $j\ge|I|$, $A_j=\Omega^{\rm bal}_{I,j}$ and $x$ a chain depending on $I$. The \emph{chain list} $\lambda^{I,j}(x)$ is the list on $A_j$ with the legs $\{*\}\sqcup E(x)$, $X_*=A_j$, $f_*=\mathrm{id}$, $p_*=0$, $X_e=\mathcal S_I^{2^j}$, $f_e(\omega)=x(e)(\omega)$, $p_e=e$, and $c=c_j(x)$.

For tags $b=(z_k,h'_k)_k$, $a=(x_i,h_i)_i$ on chains depending on $I$ put $b^\lambda=(\lambda^{I,j}(z_k),h'_k)_k$, $a^\lambda=(\lambda^{I,j}(x_i),h_i)_i$. Comparing with the definition of the tagged tensor ($(i,*)$ and $(i,e)$ are the legs of $\lambda^{I,j}(x_i)$),
\begin{equation}\label{l2:eq:chainlist}
 T^{\rm tag}_j(b,a;m)=T^{\alpha_j}(b^\lambda,a^\lambda;m),\qquad\mathcal N^I_j(b,a;m)=\mathcal L^{\alpha_j}(b^\lambda,a^\lambda;m)\qquad(j\ge|I|),
\end{equation}
with the same weights. Let $q\ge0$, $n\in\{1,2,\dots\}^q$ and $[n]=\prod_{r<q}[n_r]$. For $\alpha>0$ and $u\in\R^q$ the \emph{Euclidean list} $\varepsilon^\alpha_n(u)$ is the list on $[n]$ with the legs $\{*\}\sqcup\{0,\dots,q-1\}$, $X_*=[n]$, $f_*=\mathrm{id}$, $p_*=0$, $X_r=[n_r]$, $f_r(w)=w_r$, $p_r=u_r$, and $c=\frac12\alpha\sum_{r<q}u_r\log n_r$. For tags $b=(u'_k,h'_k)_k$, $a=(u_i,h_i)_i$ with $u'_k,u_i\in\R^q$ put
\[
 \mathcal E^\alpha_n(b,a;m)=\mathcal L^\alpha\bigl((\varepsilon^\alpha_n(u'_k),h'_k)_k,(\varepsilon^\alpha_n(u_i),h_i)_i;m\bigr).
\]

\subsection{Moves on lists}\label{nf:heading244}
We isolate the changes of lists that preserve the value of a tagged tensor. We use the notation of \S\ref{nf:heading243}.

\begin{lemma}[Moves]\label{l2:lem:moves}
Let $F$ be a flat, $\alpha>0$, and $\lambda,\tilde\lambda$ lists on $A$ with $c(\tilde\lambda)=c(\lambda)$, related by one of the moves
\begin{enumerate}
\item[(M1)] $\tilde\lambda$ is $\lambda$ with one more leg $l$, where $f_l=g_1\circ f_{l_1}=g_2\circ f_{l_2}$ for legs $l_1,l_2$ of $\lambda$ (possibly $l_1=l_2$) and maps $g_1,g_2$, and $p_l$ lies between $p_{l_1}$ and $p_{l_2}$;
\item[(M2)] $\tilde\lambda$ arises from $\lambda$ by replacing legs $l_1,\dots,l_s$ $(s\ge1)$ with $p_{l_1}=\dots=p_{l_s}$ by one leg $l$ with $p_l=p_{l_1}$, $X_l=\prod_{\sigma}X_{l_\sigma}$ and $f_l=(f_{l_1},\dots,f_{l_s})$;
\item[(M3)] $\tilde\lambda$ is $\lambda$ with $f_l$ replaced by $g\circ f_l$ for one leg $l$ and a map $g:X_l\to X'$ which is injective on $f_l(A)$ ($X_l$ replaced by $X'$).
\end{enumerate}
Then replacing $\lambda$ by $\tilde\lambda$ in one tag of $b$ or of $a$ does not change $\mathcal L^\alpha(b,a;m)$. Moreover:\begin{enumerate}\item[(M4)] $\mathcal L^\alpha(b\circ\beta,a\circ\beta;m)=\mathcal L^\alpha(b,a;m)$ for a bijection $\beta:A'\to A$, where all lists are composed with $\beta$.\end{enumerate}
\end{lemma}

We write $\lambda\sim\tilde\lambda$ if $\lambda$ and $\tilde\lambda$ are connected by a finite sequence of moves (M1)--(M3) and their inverses; then $\mathcal L^\alpha$ does not change if lists of any number of tags are replaced by equivalent lists. A move on $\lambda$ is a move on $\lambda\times\lambda'$ and on $\lambda'\times\lambda$ (with the maps composed with the projection), so $\lambda\sim\tilde\lambda$ implies $\lambda\times\lambda'\sim\tilde\lambda\times\lambda'$ and $\lambda'\times\lambda\sim\lambda'\times\tilde\lambda$; also $(\lambda\circ\beta)\times(\lambda'\circ\beta')=(\lambda\times\lambda')\circ(\beta\times\beta')$.

\begin{proof}
If $m=0$ both values vanish; let $m\ne0$. We treat a column tag $i_0$ with $\lambda_{i_0}=\lambda$; for a target tag replace the height $0$ by $1$. Let $T=T^\alpha(b,a;m)$, $\tilde T$ the tensor with $\tilde\lambda$, $y$, $\tilde y$ the positions, and $\mathcal W(\cdot)$ the regularized values with the weights of Definition~\ref{l2:def:list}; all weights at the legs $(i_0,l)$ vanish, and the weights at $o,o'$ are the same for $T$ and $\tilde T$ as $c(\tilde\lambda)=c(\lambda)$.

For a map $g$ on $X_l$ let $\hat g$ be its extension by $\hat g(\varnothing)=\varnothing$.

(M3) With $B_{(i_0,l)}(x',x)=\mathbf 1[x'=\hat g(x)]$ and identity matrices at the other legs, $\tilde T=(\otimes_vB_v)T$; with $B'_{(i_0,l)}(x,x')=\mathbf 1[x'=\hat g(x),\ x\in f_l(A)\sqcup\{\varnothing\}]$, $T=(\otimes_vB'_v)\tilde T$, since $\hat g$ is injective on $f_l(A)\sqcup\{\varnothing\}$, the letters of the words at $(i_0,l)$ lie in this set, and $\tilde T(\ldots,\hat g(x),\ldots)=T(\ldots,x,\ldots)$ for such $x$.

Lemma~\ref{lc:lem:reg}(c) in both directions gives $\mathcal W(\tilde T)=\mathcal W(T)$.

(M2) Let $\pi$ map the legs $(i_0,l_1),\dots,(i_0,l_s)$ to one leg $(i_0,l)$ and fix the other legs; as the positions of the grouped legs coincide, $y=\tilde y\circ\pi$, and Lemma~\ref{rl:lem:group} gives $\mathcal W_F(T_\pi,\operatorname{wt}_\pi;\tilde y)=\mathcal W(T)$, with $\operatorname{wt}_\pi=\operatorname{wt}$ at $o,o'$ and $0$ elsewhere.

On a word of $T_\pi$ the components at $(i_0,l)$ are all in the $X_{l_\sigma}$ (if the word belongs to $i_0$) or all $\varnothing$. The injective map $\iota:(\prod_\sigma X_{l_\sigma})\sqcup\{\varnothing\}\to\prod_\sigma(X_{l_\sigma}\sqcup\{\varnothing\})$, $\iota(\varnothing)=(\varnothing,\dots,\varnothing)$, carries $\tilde T$ to $T_\pi$ at the leg $(i_0,l)$, so $\mathcal W_F(T_\pi,\operatorname{wt}_\pi;\tilde y)=\mathcal W(\tilde T)$ as in (M3).

(M1) Let $q=(i_0,l)$ be the new leg and $T^1$ the tensor $T$ with the leg $q$ added, with the one-letter alphabet $\{\ast\}$, the position $\tilde y(q)=(\alpha p_l,0)$ and the weight $0$, so $T^1(x,\ast)=T(x)$. For every $n$ the types of $T^1$ and of $T$ correspond, with the same weights, and $(T^1)^{(n,\tau)}$ is the trivial extension of $T^{(n,\tau)}$; by Lemma~\ref{pt:lem:basic}(d), $\mathcal W(T^1)=\mathcal W(T)$.

The letter $f_l(\omega)=g_1(f_{l_1}(\omega))$ is a function of the letter of $z_{k,i_0,\omega}$ at $(i_0,l_1)$, so the words $\tilde z_{k,i,\omega}$ of $\tilde T$ are functions of the words $z_{k,i,\omega}$ (with the letter $\hat g_1$ of the letter at $(i_0,l_1)$ at $q$), and $\tilde T(\tilde z_{k,i,\omega})=T(z_{k,i,\omega})$.

Summing out the letter at $q$, i.e.\ the matrix $A_q(\ast,x)=1$ $(x\in X_l\sqcup\{\varnothing\})$ and identity matrices elsewhere, maps $\tilde T$ to $T^1$; by Lemma~\ref{lc:lem:reg}(c), $\mathcal W(T)=\mathcal W(T^1)\le\mathcal W(\tilde T)$. Conversely, if $l_1=l_2$ we take $g_2=g_1$ (this changes neither $f_l$ nor the hypotheses), and let $S=\{(i_0,l_1),(i_0,l_2)\}$, $M=X_l\sqcup\{\varnothing\}$, $c_{(i_0,l_\sigma)}=\hat g_\sigma$ $(\sigma=1,2)$.

On a word $z_{k,i,\omega}$ both indices equal $f_l(\omega)$ if $i=i_0$ and $\varnothing$ otherwise, so \eqref{pt:eq:common} holds for $T^1$, and the tensor $(T^1)^{(q)}$ of Lemma~\ref{rl:lem:transport} is $\tilde T$ up to the relabelling $(\ast,x)\mapsto x$ at $q$, with the same weights.

The point $\tilde y(q)$ lies on the segment from $y(i_0,l_1)$ to $y(i_0,l_2)$, so $\mathcal P(\tilde y(S\cup\{q\}))=\mathcal P(\tilde y(S))$, and by Theorem~\ref{pt:thm:diag} and Lemma~\ref{rl:lem:transport}, $\mathcal W(\tilde T)\le\mathcal W(T^1)=\mathcal W(T)$.

(M4) $T^\alpha(b\circ\beta,a\circ\beta;m)=\sum_{k,i}\sum_{\omega'\in A'}m_{ki}\mathbf 1[\cdot=z_{k,i,\beta\omega'}]=T^\alpha(b,a;m)$, with the same positions and weights, and $|A'|=|A|$.
\end{proof}

\emph{A common chain.} Let $I\subset\N$ be finite and $x_0,x_1\in\mathcal C_1$ depend on $I$ and be comparable on $I$. The partitions $x_o(t)\vee\pi_I$ $(o\in\{0,1\}$, $t\in\R)$ are finitely many and totally ordered by refinement; they include $\pi_I$ ($t\le0$) and $\top$. Let
\[
 \pi_I=Y_0<Y_1<\dots<Y_q=\top
\]
be the distinct ones ($q\ge0$). For $x\in\mathcal C_1$ depending on $I$ with $x(t)\in\{Y_0,\dots,Y_q\}$ for $t>0$ and $r<q$ put $t_r(x)=\sup(\{0\}\cup\{t>0:x(t)\le Y_r\})$, $t(x)=(t_r(x))_{r<q}$, $h_r=H_I(Y_r)$ and $e_r=h_r-h_{r+1}$. Recall that $x(t)\ge\pi_I$ for $t>0$, so $x(t)=x(t)\vee\pi_I$.

\begin{lemma}\label{l2:lem:common}
In this situation, let $x=x_o^{(y)}$ with $o\in\{0,1\}$, $y\ge0$. Then:
\begin{enumerate}
\item[(a)] $x(t)\in\{Y_0,\dots,Y_q\}$ $(t>0)$, $t(x)=y\,t(x_o)$, $0\le t_0(x)\le\dots\le t_{q-1}(x)$, and for $t>0$, $x(t)=Y_{m(t)}$ with $m(t)=\min\{r<q:t\le t_r(x)\}$ ($m(t)=q$ if there is no such $r$);
\item[(b)] $E(x)=\{t_r(x):r<q,\ t_r(x)>0\}$, and $e=t_{m(e)}(x)$ for $e\in E(x)$;
\item[(c)] $h_0=\log|\Omega_I|>h_1>\dots>h_q=0$, so $e_r>0$, and for $x'=x_{o'}^{(y')}$
\[
 \langle x,x'\rangle_I=\sum_{r<q}e_r\,t_r(x)\,t_r(x') .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $y=0$, then $x(t)=\top=Y_q$ for $t>0$ and $t(x)=0$. Let $y>0$, so
\[
 x(t)=x_o(t/y),\qquad t_r(x)=yt_r(x_o).
\]
As $x$ is increasing, $\{t>0:x(t)\le Y_r\}$ is an initial segment of $(0,\infty)$; it is bounded, since $x(t)=\top\not\le Y_r$ for large $t$ ($r<q$); and if it is nonempty it contains its supremum $t_r(x)$, since $x$ is constant on some $(t_r(x)-\epsilon,t_r(x)]$.

So for $t>0$, $x(t)\le Y_r\iff t\le t_r(x)$, and $t_r(x)\le t_{r+1}(x)$ as $Y_r\le Y_{r+1}$. For $t>0$, $x(t)=Y_{m}$ for some $m$, and $Y_m\le Y_r\iff m\le r$; so $m\le r\iff t\le t_r(x)$, which gives $m=m(t)$.

(b) By (a), $m(t)$ is nondecreasing, and $m(t)=m$ exactly for $t\in(t_{m-1}(x),t_m(x)]$ ($t_{-1}=0$, $t_q=\infty$). Let $e>0$ and $m=m(e)$. If $m=q$, then $x(t)=\top$ for $t\ge e$ and $e\notin E(x)$. If $m<q$, then $x(t)\ne x(e)$ for all $t>e$ if and only if $e\ge t_m(x)$, i.e.\ $e=t_m(x)$. Conversely, if $t_r(x)>0$ and $m=m(t_r(x))\le r$, then $t_m(x)\ge t_r(x)\ge t_m(x)$, so $t_r(x)=t_{m}(x)\in E(x)$.

(c) For $Y\le Y'$ in $\{Y_r\}$, $Y[a]\subseteq Y'[a]$ for $a\in\Omega_I$, so
\[
 H_I(Y)-H_I(Y')=\mathbb E_a\log(\mu_I(Y'[a])/\mu_I(Y[a]))\ge0,
\]
with equality only if $Y[a]=Y'[a]$ for all $a\in\Omega_I$, i.e.\ (as $Y,Y'\ge\pi_I$) $Y=Y'$. Also $H_I(\pi_I)=\log|\Omega_I|$ and $H_I(\top)=0$. By \eqref{md:eq:gram}, $q_{x,I}(\eta)=|\{t>0:\eta\le H_I(x(t))\}|$. For $\eta\in(h_{r+1},h_r]$, $H_I(Y_m)\ge\eta\iff m\le r$, so by (a) $q_{x,I}(\eta)=|\{t>0:m(t)\le r\}|=t_r(x)$. Integrating over the intervals $(h_{r+1},h_r]$ gives the formula.
\end{proof}

\begin{lemma}\label{l2:lem:fibres}
In this situation let $j\ge|I|$, $A=A_j$, $N_j=2^j$ and $B_j(Y)=\log|\{Y(\omega):\omega\in A\}|$. Then $n_r=e^{B_j(Y_r)-B_j(Y_{r+1})}$ $(r<q)$ are integers $\ge1$, there are bijections $\Theta:A\to[n]$ and $\theta_s:\{Y_s(\omega):\omega\in A\}\to\prod_{s\le r<q}[n_r]$ $(s\le q)$ with
\[
 \theta_s\bigl(Y_s(\omega)\bigr)=\bigl(\Theta(\omega)_r\bigr)_{s\le r<q}\qquad(\omega\in A,\ s\le q),
\]
and $|B_j(Y)-N_jH_I(Y)|\le|\Omega_I|\log(N_j+1)$ for $Y\in\{Y_r\}$; in particular $|\log n_r-N_je_r|\le2|\Omega_I|\log(N_j+1)$.
\end{lemma}

\begin{proof}
\emph{Fibres.} As $Y_s\le Y_{s+1}$, every class of $Y_s$ lies in a class of $Y_{s+1}$, so $Y_{s+1}(\omega)=p_s(Y_s(\omega))$ for a map $p_s$. The symmetric group of $\{0,\dots,N_j-1\}$ acts on $A$ by permuting the positions, transitively (the balanced words have the same letter counts), and on the class words; $\omega\mapsto Y(\omega)$ and $p_s$ are equivariant.

Hence it acts transitively on $\{Y_s(\omega)\}$, the fibres of $p_s$ have one size, which is $n_s$, and $\prod_{s\le r<q}n_r=|\{Y_s(\omega)\}|$ as $|\{Y_q(\omega)\}|=1$. Let $\theta_q$ be the unique map to the one-point set; for $s<q$, given the bijection $\theta_{s+1}$, choose bijections $\phi_C$ of the fibres $p_s^{-1}(C)$ onto $[n_s]$ and put $\theta_s(Z)=(\phi_{p_s(Z)}(Z),\theta_{s+1}(p_s(Z)))$, a bijection.

As $Y_0=\pi_I$ and $Y_0[a]=\{a\}$, $\omega\mapsto Y_0(\omega)$ is injective, and $\Theta(\omega)=\theta_0(Y_0(\omega))$ is a bijection. By induction on $s$, $\theta_s(Y_s(\omega))=(\Theta(\omega)_r)_{r\ge s}$, as $\theta_s(Y_s(\omega))=\theta_s(p_{s-1}(Y_{s-1}(\omega)))$ is the tail of $\theta_{s-1}(Y_{s-1}(\omega))$.

\emph{Sizes.} Let $Y\ge\pi_I$ have the classes $C_1,\dots,C_K$ on $\Omega_I$ ($K\le|\Omega_I|$), $p_\nu=\mu_I(C_\nu)$, so $N_jp_\nu\in\N$ ($j\ge|I|$). The class words $Y(\omega)$, $\omega\in A$, are exactly the sequences in which every $C_\nu$ occurs $N_jp_\nu$ times (distribute the elements of $C_\nu$ equally over its occurrences), so
\[
 |\{Y(\omega)\}|=M=N_j!/\prod_\nu(N_jp_\nu)!.
\]

In the multinomial expansion of $(\sum_\nu p_\nu)^{N_j}=1$ the term $M\prod_\nu p_\nu^{N_jp_\nu}$ of the counts $(N_jp_\nu)$ is at most $1$, and it is the largest of the at most $(N_j+1)^K$ terms: if counts $u\ne(N_jp_\nu)$ with $\sum_\nu u_\nu=N_j$ have $u_\mu>N_jp_\mu$, $u_\nu<N_jp_\nu$, moving one unit from $\mu$ to $\nu$ multiplies the term by $u_\mu p_\nu/((u_\nu+1)p_\mu)\ge(N_jp_\mu+1)p_\nu/(N_jp_\nu p_\mu)>1$, and finitely many such moves reach $(N_jp_\nu)$.

As $-\log\prod_\nu p_\nu^{N_jp_\nu}=N_jH_I(Y)$,
\[
 N_jH_I(Y)-K\log(N_j+1)\le\log M\le N_jH_I(Y).
\]
\end{proof}

\emph{Centering.} In this situation, for $x=x_o^{(y)}$ and $j\ge|I|$,
\begin{equation}\label{l2:eq:center}
 c_j(x)=\tfrac12\alpha_j\sum_{r<q}t_r(x)\log n_r .
\end{equation}
Indeed $|\{x(t)(\omega):\omega\in A_j\}|=e^{B_j(x(t))}$, $x(t)=Y_m$ for $t\in(t_{m-1}(x),t_m(x)]$ and $x(t)=\top$ for $t>t_{q-1}(x)$ (Lemma~\ref{l2:lem:common}(a)), and $B_j(\top)=0$; so $\int_0^\infty B_j(x(t))\,dt=\sum_{m<q}(t_m(x)-t_{m-1}(x))B_j(Y_m)=\sum_{m<q}t_m(x)(B_j(Y_m)-B_j(Y_{m+1}))$.

\begin{lemma}\label{l2:lem:chaineuc}
In this situation let $j\ge|I|$, $\alpha=\alpha_j$, $n$, $\Theta$ as in Lemma~\ref{l2:lem:fibres}, and $x=x_o^{(y)}$ $(o\in\{0,1\}$, $y\ge0)$. Then $\lambda^{I,j}(x)\sim\varepsilon^\alpha_n(t(x))\circ\Theta$. Consequently, for tags $b=(z_k,h'_k)_k$, $a=(x_i,h_i)_i$ with all $z_k,x_i$ of the form $x_o^{(y)}$, and $m\in\Q^{\kappa\times\iota}$,
\[
 \mathcal N^I_j(b,a;m)=\mathcal E^{\alpha_j}_n(b^t,a^t;m),\qquad b^t=(t(z_k),h'_k)_k,\quad a^t=(t(x_i),h_i)_i .
\]
\end{lemma}

\begin{proof}
Write $t_r=t_r(x)$ and $m(e)$ as in Lemma~\ref{l2:lem:common}. Both lists have the centering \eqref{l2:eq:center}. Starting from $\lambda^{I,j}(x)$:
\begin{enumerate}
\item[(i)] (M3) at the leg $*$ with $g=\Theta$: $f_*=\Theta$.
\item[(ii)] For $r<q$ add a leg $r$ with $f_r=\Theta(\cdot)_r$, $p_r=t_r$ by (M1): if $t_r=0$, take $l_1=l_2=*$ ($p_*=0$, $g$ the coordinate $r$); if $t_r>0$, then $e=t_r\in E(x)$ and $m(e)\le r$ (Lemma~\ref{l2:lem:common}(b)), and $f_e(\omega)=Y_{m(e)}(\omega)$ determines $\Theta(\omega)_r$ through $\theta_{m(e)}$ (Lemma~\ref{l2:lem:fibres}); take $l_1=l_2=e$ ($p_e=e=t_r$).
\item[(iii)] For $e\in E(x)$ and $m(e)\le r<q$ add a leg $(e,r)$ with $f_{(e,r)}=\Theta(\cdot)_r$, $p_{(e,r)}=e$ by (M1) with $l_1=*$, $l_2=r$: here $0\le e=t_{m(e)}\le t_r$.
\item[(iv)] For $e\in E(x)$ group the legs $(e,r)$, $m(e)\le r<q$, by (M2) to one leg $e^\sharp$ at $p=e$ with
\[
 f_{e^\sharp}(\omega)=(\Theta(\omega)_r)_{r\ge m(e)}=\theta_{m(e)}(f_e(\omega)).
\]
\item[(v)] Delete the leg $e$ by (M1) inverse with $l_1=l_2=e^\sharp$ ($f_e=\theta_{m(e)}^{-1}\circ f_{e^\sharp}$); ungroup $e^\sharp$ by (M2) inverse; delete the legs $(e,r)$ by (M1) inverse with $l_1=*$, $l_2=r$ as in (iii).
\end{enumerate}
The result has the legs $*$ (with $f_*=\Theta$, $p_*=0$) and $r<q$ (with $f_r=\Theta(\cdot)_r$, $p_r=t_r$), i.e.\ it is $\varepsilon^\alpha_n(t(x))\circ\Theta$. By \eqref{l2:eq:chainlist} and Lemma~\ref{l2:lem:moves}, including (M4) with $\beta=\Theta$, $\mathcal N^I_j(b,a;m)=\mathcal L^{\alpha}(b^\lambda,a^\lambda;m)=\mathcal E^\alpha_n(b^t,a^t;m)$.
\end{proof}

\begin{proposition}[Euclidean lists]\label{l2:inp:euc}
Let $F$ be a flat, $q\ge0$, $e\in(0,\infty)^q$, and $n_j\in\{1,2,\dots\}^q$ $(j\in\N)$ with $\lim_{j\to\infty}2^{-j}\log n_{j,r}=e_r$ $(r<q)$. Then there is a Euclidean tagged rank $N'$ on $(\R^q,\R^q)$ such that for all finite $\iota,\kappa$, tags $b=(u'_k,h'_k)_{k\in\kappa}$, $a=(u_i,h_i)_{i\in\iota}$ with $u'_k,u_i\in[0,\infty)^q$, and $m\in\Q^{\kappa\times\iota}$,
\[
 \lim_{j\to\mathcal U}\mathcal E^{\alpha_j}_{n_j}(b,a;m)=N'\bigl((Du'_k,h'_k)_k,(Du_i,h_i)_i;m\bigr),\qquad Du=(\sqrt{e_r}\,u_r)_{r<q}.
\]
\end{proposition}

\begin{proposition}\label{l2:prop:chain}
Let $F$ be a flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$. Then $N$ satisfies (L-chain).
\end{proposition}

\begin{proof}
Let $x_0,x_1$ be comparable on $I$, and $Y_r$, $q$, $e_r$, $t(\cdot)$ as above. For $j\ge|I|$ let $n_j=(n_r)_{r<q}$ be as in Lemma~\ref{l2:lem:fibres}, and $n_j=(1,\dots,1)$ for $j<|I|$. By Lemma~\ref{l2:lem:fibres}, $|2^{-j}\log n_{j,r}-e_r|\le2^{1+|I|-j}\log(2^j+1)\to0$, and $e_r>0$ by Lemma~\ref{l2:lem:common}(c). Let $N'$ be given by Proposition~\ref{l2:inp:euc} and $\xi_o=Dt(x_o)\in\R^q$.

By Lemma~\ref{l2:lem:common}(c), $\langle\xi_o,\xi_{o'}\rangle=\sum_re_rt_r(x_o)t_r(x_{o'})=\langle x_o,x_{o'}\rangle_I$. Let
\[
 b=(x_{o_k}^{(y_k)},h'_k)_k,\qquad a=(x_{o_i}^{(y_i)},h_i)_i,\qquad m\in\Q^{\kappa\times\iota}.
\]
The chains $x_o^{(y)}$ depend on $I$ (Lemma~\ref{md:lem:points}(1),(2), whose proofs apply to $\Omega_1$), and $t(x_o^{(y)})=y\,t(x_o)$ (Lemma~\ref{l2:lem:common}(a)). By the inner limit property, Lemma~\ref{l2:lem:chaineuc} for $j\ge|I|$ (a set in $\mathcal U$) and Proposition~\ref{l2:inp:euc},
\[
 N(b,a;m)=\lim_{j\to\mathcal U}\mathcal N^I_j(b,a;m)=\lim_{j\to\mathcal U}\mathcal E^{\alpha_j}_{n_j}(b^t,a^t;m)=N'\bigl((y_k\xi_{o_k},h'_k)_k,(y_i\xi_{o_i},h_i)_i;m\bigr).
\]
This is the Gram law of (L-chain).
\end{proof}

\emph{Products.} For disjoint finite $I,I'\subset\N$, $j\ge\max(|I|,|I'|)$, and tags $b=((z_k,z'_k),h'_k)_k$, $a=((x_i,x'_i),h_i)_i$ on pairs of chains with $z_k,x_i$ depending on $I$ and $z'_k,x'_i$ depending on $I'$, let
\[
 \mathcal Q_j(b,a;m)=\mathcal L^{\alpha_j}\Bigl(\bigl(\lambda^{I,j}(z_k)\times\lambda^{I',j}(z'_k),h'_k\bigr)_k,\bigl(\lambda^{I,j}(x_i)\times\lambda^{I',j}(x'_i),h_i\bigr)_i;m\Bigr),
\]
lists on $\Omega^{\rm bal}_{I,j}\times\Omega^{\rm bal}_{I',j}$, and let $\Sigma b=(z_k+z'_k,h'_k)_k$, $\Sigma a=(x_i+x'_i,h_i)_i$, tags on chains depending on $I\cup I'$ (Lemma~\ref{md:lem:points}(3) on $\Omega_1$).

\begin{proposition}[Product covers]\label{l2:inp:cover}
Let $F$ be a flat, $I,I'\subset\N$ finite and disjoint, $b,a$ tags on pairs of chains as above, $m\in\Q^{\kappa\times\iota}$ and $\eta>1$. Then there is $j_0\ge|I\cup I'|$ such that for $j\ge j_0$
\[
 \mathcal N^{I\cup I'}_j(\Sigma b,\Sigma a;m)\le\eta\,\mathcal Q_j(b,a;m),\qquad\mathcal Q_j(b,a;m)\le\eta\,\mathcal N^{I\cup I'}_j(\Sigma b,\Sigma a;m).
\]
\end{proposition}

We prove Proposition~\ref{l2:inp:cover} by a random covering of word sets (Lemma~\ref{l2:lem:cover}), as in the proof of Proposition~\ref{lc:inp:ctx}. A list on $A$ has a \emph{base leg} $*$ if $p_*=0$ and $f_*=\mathrm{id}_A$.

\begin{lemma}\label{l2:lem:cover}
Let $F$ be a flat, $\alpha>0$, $e_*\ge0$, $R,R'$ finite nonempty sets, and $\lambda_v$, $\lambda'_v$ $(v\in\kappa\sqcup\iota)$ lists on $R$, resp.\ $R'$, with base legs, such that $\lambda_v$ and $\lambda'_v$ have the same legs $L_v$, the same positions $p_l\in[0,e_*]$ and the same centering. Let $D\ge1$ and $\tau_c:R\to R'$ $(c\in[D])$ injective maps with $f'_l\circ\tau_c=\iota_{c,l}\circ f_l$ for $l\in L_v\setminus\{*\}$ and maps $\iota_{c,l}$ injective on $f_l(R)$.

Let $h(\omega')=|\{(c,\omega):\tau_c\omega=\omega'\}|$, $1\le h_-\le h(\omega')\le h_+$ $(\omega'\in R')$, and $p=|R|/|R'|$. Then for $b=(\lambda_k,h'_k)_k$, $a=(\lambda_i,h_i)_i$, $b'=(\lambda'_k,h'_k)_k$, $a'=(\lambda'_i,h_i)_i$ and $m\ne0$
\[
 \begin{gathered}
 \log\mathcal L^\alpha(b',a';m)\le\log\mathcal L^\alpha(b,a;m)+\alpha e_*\log D+\log\frac{Dp}{h_-},\\ \log\mathcal L^\alpha(b,a;m)\le\log\mathcal L^\alpha(b',a';m)+2\alpha e_*\log D+\log\frac{h_+}{Dp}.
 \end{gathered}
\]
\end{lemma}

\begin{proof}
Let $T=T^\alpha(b,a;m)$, $T'=T^\alpha(b',a';m)$, and let $\pi$ map $o$ and the legs $(i,*)$ to a leg $O$, $o'$ and the legs $(k,*)'$ to $O'$, and fix the other legs; the positions of the grouped legs are $(0,0)$, resp.\ $(0,1)$. By Lemma~\ref{rl:lem:group} we may replace $T$, $T'$ by $\bar T=T_\pi$, $\bar T'=T'_\pi$, on the legs $Q=\{O,O'\}\sqcup\{(i,l),(k,l)':l\ne*\}$.

The letter of the word $\bar z_{k,i,\omega}$ at $O$ is $(i,\omega^{(i)})$ ($\omega$ at the component $i$, $\varnothing$ at the others), at $O'$ it is $(k,\omega^{(k)})$, and the words are pairwise distinct. With the value system of Lemma~\ref{lc:lem:Fvs}, $\gamma(\{O,O'\})=\mathcal P(\{(0,0),(0,1)\})=1$ and $\gamma(Q)=\Gamma\le1+\alpha e_*$, as all positions lie in the rectangle with the vertices $(0,0)$, $(\alpha e_*,0)$, $(0,1)$, $(\alpha e_*,1)$ (Theorem~\ref{pt:thm:diag}).

Below, $\hat\iota_{c,l}$ is $\iota_{c,l}$ extended by $\varnothing\mapsto\varnothing$, and all maps keep the first components $i$, $k$ at $O$, $O'$, hence the weights. A diagonal $\mathrm{Eq}^S_M$ carries a free letter of $M$ at the legs outside $S$; in both inequalities the matrices evaluate the free letters of the source at a fixed element $0$ (and send the other values to $0$), and map to the sum over all values of the free letters of the target, as in the proof of Lemma~\ref{lc:lem:cover}; the formulas below give the remaining components.

\emph{First inequality.} For every $\omega'\in R'$ choose an injection $\chi_{\omega'}:[h_-]\to\{(c,\omega):\tau_c\omega=\omega'\}$, and let $\mathcal Q\subseteq[D]\times R$ be the union of the images; $(c,\omega)\mapsto(\tau_c\omega,\chi^{-1}_{\tau_c\omega}(c,\omega))$ is a bijection $\mathcal Q\to R'\times[h_-]$.

On the letters $(x,c)$ of $\bar T\otimes\mathrm{Eq}^Q_{[D]}$ define integral matrices into the letters of $\bar T'\otimes\mathrm{Eq}^{\{O,O'\}}_{[h_-]}$: at $O$, $((i,\omega^{(i)}),c)\mapsto((i,(\tau_c\omega)^{(i)}),a)$ if $(c,\omega)=\chi_{\tau_c\omega}(a)\in\mathcal Q$, and $\mapsto0$ otherwise (also on letters without a component $\omega\ne\varnothing$ at $i$); at $O'$, $((k,\omega^{(k)}),c)\mapsto((k,(\tau_c\omega)^{(k)}),a)$ if $(c,\omega)=\chi_{\tau_c\omega}(a)\in\mathcal Q$, and $\mapsto0$ otherwise (also on letters without a component $\omega\ne\varnothing$ at $k$); at $(i,l)$ and $(k,l)'$, $(Y,c)\mapsto\hat\iota_{c,l}(Y)$.

The entry $m_{ki}$ of $\bar T\otimes\mathrm{Eq}^Q_{[D]}$ at $(\bar z_{k,i,\omega},c)$ goes to $0$ if $(c,\omega)\notin\mathcal Q$, and otherwise to the entry $m_{ki}$ at $(\bar z'_{k,i,\tau_c\omega},a)$, as $\hat\iota_{c,l}(f_l(\omega))=f'_l(\tau_c\omega)$. By the bijection, the image is $\bar T'\otimes\mathrm{Eq}^{\{O,O'\}}_{[h_-]}$. By Lemma~\ref{lc:lem:reg}(c),(d),
\[
 \mathcal W(\bar T')+\log h_-\le\mathcal W(\bar T)+\Gamma\log D .
\]
\emph{Second inequality.} Let $S_0=\{O\}\sqcup\{(i,l):l\ne*\}$ and $S_1=\{O'\}\sqcup\{(k,l)':l\ne*\}$, the legs at the heights $0$ and $1$. Their positions lie on the segments $[0,\alpha e_*]\times\{0\}$, resp.\ $[0,\alpha e_*]\times\{1\}$, so $\gamma(S_0),\gamma(S_1)\le\alpha e_*$. For every $\omega'$ choose an injection $\nu_{\omega'}:\{(c,\omega):\tau_c\omega=\omega'\}\to[h_+]$. Let
\[
 \bar T'_\sharp=\bar T'\otimes\mathrm{Eq}^{\{O,O'\}}_{[h_+]}\otimes\mathrm{Eq}^{S_0}_{[D]}\otimes\mathrm{Eq}^{S_1}_{[D]},
\]
with the components $a$ at $O,O'$, $c_0$ at the legs of $S_0$ and $c_1$ at the legs of $S_1$. On these letters put: at $O$, $((i,\omega'^{(i)}),a,c_0)\mapsto((i,\omega^{(i)}),c_0)$ if $\nu_{\omega'}(c_0,\omega)=a$ for some $\omega$ (unique, as $\nu_{\omega'}$ is injective), and $\mapsto0$ otherwise; at $O'$, $((k,\omega'^{(k)}),a,c_1)\mapsto((k,\omega^{(k)}),c_1)$ if $\nu_{\omega'}(c_1,\omega)=a$, and $\mapsto0$ otherwise; at $(i,l)$, $(Y',c_0)\mapsto\hat\iota_{c_0,l}^{-1}(Y')$ and at $(k,l)'$, $(Y',c_1)\mapsto\hat\iota_{c_1,l}^{-1}(Y')$ if $Y'\in\hat\iota_{c_\sigma,l}(f_l(R)\sqcup\{\varnothing\})$, and $\mapsto0$ otherwise.

A nonzero entry of $\bar T'_\sharp$ sits at the word $\bar z'_{k,i,\omega'}$ with $a$ at $O,O'$, $c_0$ on $S_0$ and $c_1$ on $S_1$. Its image is nonzero only if $a=\nu_{\omega'}(c_0,\omega)=\nu_{\omega'}(c_1,\tilde\omega)$ with $\tau_{c_0}\omega=\tau_{c_1}\tilde\omega=\omega'$; injectivity of $\nu_{\omega'}$ gives $(c_0,\omega)=(c_1,\tilde\omega)=:(c,\omega)$.

Then $f'_l(\omega')=\iota_{c,l}(f_l(\omega))$ at the legs of $\lambda'_i$, $\lambda'_k$, and $\varnothing\mapsto\varnothing$ at the other legs, so the image is the entry $m_{ki}$ at $(\bar z_{k,i,\omega},c)$ of $\bar T\otimes\mathrm{Eq}^{\{O,O'\}}_{[D]}$. Conversely $(c,\omega)\in[D]\times R$ arises only from $\omega'=\tau_c\omega$, $a=\nu_{\omega'}(c,\omega)$, $c_0=c_1=c$.

Hence the image of $\bar T'_\sharp$ is $\bar T\otimes\mathrm{Eq}^{\{O,O'\}}_{[D]}$, and Lemma~\ref{lc:lem:reg}(c) and (d) (three times) give
\[
 \mathcal W(\bar T)+\log D\le\mathcal W(\bar T')+\log h_++\bigl(\gamma(S_0)+\gamma(S_1)\bigr)\log D\le\mathcal W(\bar T')+\log h_++2\alpha e_*\log D .
\]
Subtract $\log|R'|$, resp.\ $\log|R|$, and use $\log|R|=\log|R'|+\log p$; for the first inequality use also $\Gamma-1\le\alpha e_*$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{l2:inp:cover}]
Let $J=I\cup I'$, $j\ge\max(|J|,1)$, $N_j=2^j$, $\alpha=\alpha_j$, $R=\Omega^{\rm bal}_{J,j}$, $R_1=\Omega^{\rm bal}_{I,j}$, $R_2=\Omega^{\rm bal}_{I',j}$, $R'=R_1\times R_2$ and $\tau(\omega)=(\omega^1,\omega^2)$ (restriction of the letters), and let $e_*$ be the largest element of $\{0\}$ and of the sets $E(\cdot)$ of the chains of $b$, $a$.

If $m=0$, all values vanish; let $m\ne0$. As in the proof of Proposition~\ref{lc:inp:ctx} (for $I_1=I$, $I_2=I'$), $\tau$ embeds $R$ in $R'$ and maps $R$ onto $R_1$ and onto $R_2$, $p=|R|/|R'|$ satisfies $0\le-\log p\le2^{|J|}\log(N_j+1)$ (\eqref{lc:eq:p} with $J$ in place of $I$), and for chains $x$ depending on $I$, $x'$ depending on $I'$ and $e>0$
\begin{equation}\label{l2:eq:sumword}
 (x+x')(e)(\omega)=\iota_0\bigl(x(e)(\omega^1),x'(e)(\omega^2)\bigr)\qquad(\omega\in R),
\end{equation}
with $\iota_0$ injective, where $x(e)(\omega^1)$ is the class word of the level $I$; moreover $0\le c_j(x)+c_j(x')-c_j(x+x')\le\frac12\alpha e(x,x')(-\log p)$, $e(x,x')=\max(E(x)\cup E(x')\cup\{0\})$ \eqref{lc:eq:cadd}, with $c_j(x)$, $c_j(x')$ of the levels $I$, $I'$ (they agree with those of the level $J$ by the proof of Lemma~\ref{rl:lem:coord}).

\emph{Jumps.} A class word $Y(\omega^1)$ for all $\omega^1\in R_1$ determines a partition $Y\ge\pi_I$, since every $a\in\Omega_I$ occurs in some $\omega^1$. By \eqref{l2:eq:sumword} and as $\tau$ maps $R$ onto $R_1$ and $R_2$, for $0<s<t$, $(x+x')(s)=(x+x')(t)$ if and only if $x(s)=x(t)$ and $x'(s)=x'(t)$. Hence $E(x+x')=E(x)\cup E(x')$.

\emph{Lists.} Let $\lambda^\Sigma=\lambda^{J,j}(x+x')$ with its centering replaced by $c_j(x)+c_j(x')$, and $\lambda^\times=\lambda^{I,j}(x)\times\lambda^{I',j}(x')$, with the legs $*_1,*_2$ (the words $\omega^1,\omega^2$), $e^1$ $(e\in E(x))$ and $e^2$ $(e\in E(x'))$.

Then $\lambda^\Sigma\sim\lambda^\times\circ\tau$: starting from $\lambda^\Sigma$, apply (M3) at $*$ with $g=\tau$; for $e\in E(x+x')$ apply (M3) with $\iota_0^{-1}$ (injective on the image) and (M2) inverse, which splits the leg $e$ into $e^1$, $e^2$ at the position $e$ with the letters $x(e)(\omega^1)$, $x'(e)(\omega^2)$; delete the legs $e^1$ with $e\notin E(x)$ by (M1) inverse: if $e>\max(E(x)\cup\{0\})$, the letter $x(e)(\omega^1)$ is constant and $l_1=l_2=e^2$; otherwise $x(e)=x(e_1)$ for $e_1=\min(E(x)\cap(e,\infty))$ and $l_1=*$, $l_2=e_1^1$ (positions $0<e<e_1$); delete the legs $e^2$ with $e\notin E(x')$ in the same way, with $x'$, $\omega^2$, $e^2$ in place of $x$, $\omega^1$, $e^1$: if $e>\max(E(x')\cup\{0\})$, the letter $x'(e)(\omega^2)$ is constant and $l_1=l_2=e^1$; otherwise $x'(e)=x'(e_2)$ for $e_2=\min(E(x')\cap(e,\infty))$ and $l_1=*$, $l_2=e_2^2$ (positions $0<e<e_2$); finally split $*$ into $*_1,*_2$ by (M2) inverse.

Grouping $*_1,*_2$ in $\lambda^\times$ by (M2) gives a list $\lambda^\times_*$ on $R'$ with a base leg, and $\lambda^\times_*\circ\tau\sim\lambda^\times\circ\tau$; replacing $f_*=\tau$ by $\mathrm{id}_R$ ((M3) with $\tau^{-1}$ on $\tau(R)$) gives a list $\lambda^\times_R$ on $R$ with a base leg.

\emph{Centerings.} Replacing the centering $c(\lambda_i)$ of a column tag by $c(\lambda_i)-\delta_i$, $\delta_i\ge0$, raises the weight of the letter $i$ at $o$ by $\delta_i$; a nonzero type of length $n$ has $\sum_i\tau_o(i)=n$, so $\mathcal W$ rises by at least $0$ and at most $\max_i\delta_i$.

Replacing the centering $c(\mu_k)$ of a target tag by $c(\mu_k)-\delta'_k$, $\delta'_k\ge0$, raises the weight $-h'_k-c(\mu_k)$ of the letter $k$ at $o'$ by $\delta'_k$; as $\sum_k\tau_{o'}(k)=n$, $\mathcal W$ rises by at least $0$ and at most $\max_k\delta'_k$.

Here $\lambda^{J,j}(x+x')$ arises from $\lambda^\Sigma$ by lowering the centering by $\delta=c_j(x)+c_j(x')-c_j(x+x')\in[0,\frac12\alpha e_*(-\log p)]$, for the column and for the target tags. Hence
\[
 0\le\log\mathcal N^J_j(\Sigma b,\Sigma a;m)-\log\mathcal L^\alpha(b^\Sigma,a^\Sigma;m)\le\alpha e_*(-\log p),
\]
where $b^\Sigma$, $a^\Sigma$ carry the lists $\lambda^\Sigma$; by \eqref{l2:eq:chainlist} and Lemma~\ref{l2:lem:moves}, $\mathcal L^\alpha(b^\Sigma,a^\Sigma;m)=\mathcal L^\alpha(b_R,a_R;m)$ for the lists $\lambda^\times_R$, and $\mathcal Q_j(b,a;m)=\mathcal L^\alpha(b',a';m)$ for the lists $\lambda^\times_*$.

\emph{The covering.} The group $\mathfrak G=\mathfrak S_{N_j}\times\mathfrak S_{N_j}$ acts on $R'$ by $(\omega^1,\omega^2)(\pi_1,\pi_2)=(\omega^1\circ\pi_1,\omega^2\circ\pi_2)$, transitively, and on class words of the levels $I$, $I'$ by the same formula, with $x(e)(\omega^1\circ\pi_1)=x(e)(\omega^1)\circ\pi_1$. For $\pi\in\mathfrak G$ let $\tau_\pi(\omega)=\tau(\omega)\pi$.

For the legs $l=e^1$ of $\lambda^\times_*$, $f'_l\circ\tau_\pi=\iota_{\pi,l}\circ f_l$ with $f_l=f'_l\circ\tau$ and the bijection $\iota_{\pi,l}(C)=C\circ\pi_1$; for $l=e^2$, $f'_l\circ\tau_\pi=\iota_{\pi,l}\circ f_l$ with $f_l=f'_l\circ\tau$ and $\iota_{\pi,l}(C)=C\circ\pi_2$, since $x'(e)(\omega^2\circ\pi_2)=x'(e)(\omega^2)\circ\pi_2$.

For $\pi$ uniform on $\mathfrak G$ and fixed $\omega'$, $\Pr(\omega'\in\tau_\pi(R))=p$ by transitivity. We follow the proof of Proposition~\ref{lc:inp:ctx}. Let $D=\lceil6N_j^2p^{-1}\log(2|R'|)\rceil$ and $\pi^1,\dots,\pi^D$ independent and uniform on $\mathfrak G$.

For fixed $\omega'\in R'$, $h(\omega')=|\{c:\omega'\in\tau_{\pi^c}(R)\}|=|\{(c,\omega):\tau_{\pi^c}\omega=\omega'\}|$ ($\tau_{\pi^c}$ is injective) is binomial with parameters $D,p$, and $\mu=Dp\ge6N_j^2\log(2|R'|)$. Lemma~\ref{lc:lem:chernoff} with $\delta=1/N_j\le\frac12$ gives
\[
 \Pr\bigl(|h(\omega')-\mu|\ge\mu/N_j\bigr)\le2e^{-\mu/(3N_j^2)}\le2(2|R'|)^{-2},
\]
so the expected number of $\omega'\in R'$ with $|h(\omega')-\mu|\ge\mu/N_j$ is at most $(2|R'|)^{-1}<1$. Fix $\pi^1,\dots,\pi^D$ without such $\omega'$ and put $h_-=\min h$, $h_+=\max h$. Then
\[
 (1-N_j^{-1})\mu\le h_-\le h\le h_+\le(1+N_j^{-1})\mu,
\]
so $h_-\ge\mu/2\ge3N_j^2\log2\ge1$, and $\log(1+x)\le x$, $-\log(1-x)\le2x$ $(0\le x\le\frac12)$ give $|\log h_\pm-\log(Dp)|\le2/N_j$.

As $I\cap I'=\varnothing$, $\log|R'|=\log|R_1|+\log|R_2|\le N_j(|I|+|I'|)\log2=N_j|J|\log2$ ($\log|R_1|\le N_j|I|\log2$ and $\log|R_2|\le N_j|I'|\log2$, by the count before \eqref{lc:eq:p}), so $0<\log(2|R'|)\le N_j(|J|+1)$. With $N_j^2p^{-1}\log(2|R'|)\ge4\log2\ge1$ ($N_j\ge2$, $p\le1$), so that $D\le6N_j^2p^{-1}\log(2|R'|)+1\le7N_j^2p^{-1}\log(2|R'|)$, $2\log N_j=2j\log2$ and $-\log p\le2^{|J|}(j+1)\log2$,
\[
 \log D\le\log\bigl(7N_j^2p^{-1}\log(2|R'|)\bigr)\le\log7+3j\log2+2^{|J|}(j+1)\log2+\log(|J|+1)\le C_J(j+1),
\]
$C_J=\log7+3\log2+2^{|J|}\log2+\log(|J|+1)$. Lemma~\ref{l2:lem:cover} for $\tau_c=\tau_{\pi^c}$ gives
\[
 \bigl|\log\mathcal L^\alpha(b',a';m)-\log\mathcal L^\alpha(b_R,a_R;m)\bigr|\le2\alpha e_*\log D+2/N_j .
\]
\emph{Conclusion.} Combining, with $\log(N_j+1)\le(j+1)\log2$,
\[
 \bigl|\log\mathcal N^J_j(\Sigma b,\Sigma a;m)-\log\mathcal Q_j(b,a;m)\bigr|\le\alpha_je_*(j+1)\bigl(2^{|J|}\log2+2C_J\bigr)+2^{1-j}\longrightarrow0\qquad(j\to\infty),
\]
since $\alpha_j(j+1)=\sqrt2\,2^{-j/2}(j+1)\to0$. For $\eta>1$ choose $j_0\ge\max(|J|,1)$ such that the right side is at most $\log\eta$ for $j\ge j_0$.
\end{proof}

\begin{lemma}\label{l2:lem:prod}
Let $q,q'\ge0$, $n\in\{1,2,\dots\}^q$, $n'\in\{1,2,\dots\}^{q'}$, $\alpha>0$, $u\in\R^q$, $u'\in\R^{q'}$, and let $\gamma:[n]\times[n']\to[(n,n')]$ be the concatenation, $(n,n')\in\{1,2,\dots\}^{q+q'}$. Then $\varepsilon^\alpha_n(u)\times\varepsilon^\alpha_{n'}(u')\sim\varepsilon^\alpha_{(n,n')}((u,u'))\circ\gamma$.
\end{lemma}

\begin{proof}
The product has the legs $*_1$, $*_2$ at $p=0$ with the maps $(w,w')\mapsto w$, $w'$, the legs $r<q$ with $w_r$ at $u_r$ and $r'<q'$ with $w'_{r'}$ at $u'_{r'}$, and the centering $\frac12\alpha(\sum_ru_r\log n_r+\sum_{r'}u'_{r'}\log n'_{r'})$. Group $*_1,*_2$ by (M2) and apply (M3) with the bijection $\gamma$; the result is $\varepsilon^\alpha_{(n,n')}((u,u'))\circ\gamma$, the legs $r$, $r'$ being the components $r$ and $q+r'$.
\end{proof}

\begin{proposition}\label{l2:prop:add}
Let $F$ be a flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$. Then $N$ satisfies (L-add).
\end{proposition}

\begin{proof}
Let $x$ depend on $I$, $x'$ on $I'$, $I\cap I'=\varnothing$. Apply the construction of the common chain to $(x_0,x_1)=(x,x)$ on $I$ ($x$ is comparable with itself, as $x$ is increasing), with $q$, $e$, $t(\cdot)$, $n_j$, $\Theta_j$ as in the proof of Proposition~\ref{l2:prop:chain}, and to $(x',x')$ on $I'$, with $q'$, $e'$, $t'(\cdot)$, $n'_j$, $\Theta'_j$.

Let $N'$ be given by Proposition~\ref{l2:inp:euc} for $q+q'$, $(e,e')$ and $(n_j,n'_j)$, and with $(\alpha^o,\alpha'^o)=(1,0),(0,1),(1,1)$ for $o=1,2,3$ put $\xi_o=(\alpha^oDt(x),\alpha'^oD't'(x'))\in\R^{q+q'}$. By Lemma~\ref{l2:lem:common}(c), $\langle\xi_o,\xi_{o'}\rangle=\alpha^o\alpha^{o'}g+\alpha'^o\alpha'^{o'}g'=G_{oo'}$.

For $y\ge0$, $x_o^{(y)}=x^{(\alpha^oy)}+x'^{(\alpha'^oy)}$: $x^{(0)}=0$ is neutral for $+$, and $y(x+x')=yx+yx'$ $(y>0)$. Let $b=(x_{o_k}^{(y_k)},h'_k)_k$, $a=(x_{o_i}^{(y_i)},h_i)_i$, and $\tilde b=((x^{(\alpha^{o_k}y_k)},x'^{(\alpha'^{o_k}y_k)}),h'_k)_k$, $\tilde a$ likewise, so $b=\Sigma\tilde b$, $a=\Sigma\tilde a$.

For $j\ge\max(|I|,|I'|)$, Lemma~\ref{l2:lem:chaineuc} (its chain of moves) for each factor, Lemma~\ref{l2:lem:moves} with $\beta=\Theta_j\times\Theta'_j$ and Lemma~\ref{l2:lem:prod} with $\beta=\gamma$ give, with $t(x^{(s)})=s\,t(x)$,
\[
 \mathcal Q_j(\tilde b,\tilde a;m)=\mathcal E^{\alpha_j}_{(n_j,n'_j)}(\tilde b^t,\tilde a^t;m),\qquad\tilde b^t=\bigl((\alpha^{o_k}y_kt(x),\alpha'^{o_k}y_kt'(x')),h'_k\bigr)_k,
\]
and $\tilde a^t$ likewise. By Proposition~\ref{l2:inp:euc}, $\lim_{j\to\mathcal U}\mathcal Q_j(\tilde b,\tilde a;m)=N'((y_k\xi_{o_k},h'_k)_k,(y_i\xi_{o_i},h_i)_i;m)=:V$. By the inner limit property, $\lim_{j\to\mathcal U}\mathcal N^{I\cup I'}_j(b,a;m)=N(b,a;m)$.

For $\eta>1$, Proposition~\ref{l2:inp:cover} gives a cofinite set of $j$, which belongs to $\mathcal U$, on which $\mathcal N^{I\cup I'}_j(b,a;m)\le\eta\mathcal Q_j(\tilde b,\tilde a;m)$ and $\mathcal Q_j(\tilde b,\tilde a;m)\le\eta\mathcal N^{I\cup I'}_j(b,a;m)$; passing to the limit, $V/\eta\le N(b,a;m)\le\eta V$. Letting $\eta\to1$, $N(b,a;m)=V$, which is the Gram law of (L-add).
\end{proof}

\emph{Limits of Euclidean lists.} We prove Proposition~\ref{l2:inp:euc}. The values of Euclidean lists are defined for all $u\in\R^q$ through lists whose base leg is moved to the left by $\delta_j=\sqrt{\alpha_j}$ (so that $\delta_j\to0$ and $\delta_j/\alpha_j\to\infty$): for $\alpha>0$, $\delta\ge0$ and $u\in\R^q$ let $\varepsilon^{\alpha,\delta}_n(u)$ be the list $\varepsilon^\alpha_n(u)$ with $p_*=-\delta/\alpha$ and the centering $\frac12\sum_{r<q}(\alpha u_r+\delta)\log n_r$, and $\mathcal E^{\alpha,\delta}_n$ the corresponding values; $\varepsilon^{\alpha,0}_n=\varepsilon^\alpha_n$.

For tags $b,a$ on lists we write $e_*(b,a)=\max\{|p_l|\}$ over the legs $l$ of their lists, and $\Gamma^\alpha(b,a)$ for $g_F$ of the positions of $T^\alpha(b,a;m)$; as these contain $(0,0)$, $(0,1)$ and lie in $[-\alpha e_*,\alpha e_*]\times[0,1]$, Theorem~\ref{pt:thm:diag} gives $1\le\Gamma^\alpha(b,a)\le1+2\alpha e_*(b,a)$. Tags $(\lambda,h)\le(\lambda',h')$ if $\lambda=\lambda'$ and $h\le h'$; $(\lambda,h)+t=(\lambda,h+t)$.

\begin{lemma}\label{l2:lem:finlist}
Let $F$ be a flat, $\alpha>0$, $\mathcal L=\mathcal L^\alpha$, and all tags on lists on $A$. Then (a)--(f) of Lemma~\ref{rl:lem:fin} hold for $\mathcal L$ in place of $\mathcal N_j$, with $\alpha_je_*$ replaced by $2\alpha e_*$ in (b), (c), and $\Gamma=\Gamma^\alpha(b,a)$ in (d).
\end{lemma}

\begin{proof}
The proofs of Lemma~\ref{rl:lem:fin}(a), (d), (e), (f) use of the tagged tensors only that the words $z_{k,i,\omega}$ carry the letters $i$ at $o$ and $k$ at $o'$, that $(k,i)$ is determined by the word, that the weights vanish outside $o,o'$ and depend there only on $i$, resp.\ $k$, that the legs of a tag with a zero covector or column of the matrix carry $\varnothing$, that $\Gamma\ge1$ and that $g_F$ of the positions of $o,o'$ is $1$; all this holds for lists (Definition~\ref{l2:def:list}), and these proofs apply verbatim (in (d) and in the upper bound of (f) the words need not be distinct).

For (b), group the legs by their positions: with $P_c$ the set of the points $(\alpha p_l,0)$ of the legs $(i,l)$, $i\in\iota\sqcup\iota'$, and $P'_r$ that of the points $(\alpha p_l,1)$ of the target legs, let $\pi$ map $o$ to $O$, $o'$ to $O'$ and every list leg to its position, $Q=\{O,O'\}\sqcup P_c\sqcup P'_r$, and let $\bar T$, $\bar T'$ be the groupings of $T^\alpha(b,a;m)$, $T^\alpha(b,a';mq)$ (Lemma~\ref{rl:lem:group}); a letter at $z\in P_c$ is a family over the legs $(i,l)$ with $(\alpha p_l,0)=z$.

Let $S=\{O\}\cup P_c$, so $\gamma(S)=\mathcal P(\{(0,0)\}\cup P_c)\le2\alpha e_*$. Write $q=\tilde q/D$ as there, and on the letters of $\bar T\otimes\mathrm{Eq}^S_{\iota'}$ put $A_O(i'',(i,i'))=\tilde q_{ii'}\mathbf 1[i''=i']$, $A_z(Y',(Y,i'))=\mathbf 1[Y'=Y^{\to i'}]$ $(z\in P_c)$, where $Y^{\to i'}$ has the components of $Y$ at the legs $(i,l)$ placed at the legs $(i',l)$ if the components of $Y$ different from $\varnothing$ are exactly those at the legs $(i,l)$, $(\alpha p_l,0)=z$, of one column $i$ whose list is that of $i'$, and is $(\varnothing,\dots)$ otherwise, and $A_v(x',(x,i'))=\mathbf 1[x'=x,\ i'=i'_0]$ at the other legs.

If $\tilde q_{ii'}\ne0$, then $a'_{i'}\le a_i$, the tags carry the same list, and the matrices map $\bar z_{k,i,\omega}$ with the letter $i'$ to $\bar z'_{k,i',\omega}$; so $(\otimes_vA_v)(\bar T\otimes\mathrm{Eq}^S_{\iota'})=D\bar T'$, and the weights decrease as $h''_{i'}\le h_i$ with equal centerings. Lemma~\ref{lc:lem:reg}(c),(d) give (b). (c) is the same at height $1$.
\end{proof}

\begin{lemma}\label{l2:lem:block}
Let $F$ be a flat, $n\in\{1,2,\dots\}^q$, $\alpha>0$, $\delta\ge0$, and $u,u'\in\R^q$ with $\alpha u_r,\alpha u'_r\ge-\delta$ $(r<q)$. Then
\[
 \log\mathcal E^{\alpha,\delta}_n\bigl((u',h'),(u,h)\bigr)=h-h'+\sum_{r<q}\frac{\log n_r}2\Bigl(\sqrt{1+\alpha^2(u_r-u'_r)^2}-1\Bigr).
\]
For tags $b=(u'_k,h'_k)_k$, $a=(u_i,h_i)_i$ with $\alpha u_{i,r},\alpha u'_{k,r}\ge-\delta$ and $m\ne0$,
\[
 \log\mathcal E^{\alpha,\delta}_n(b,a;m)\le\max_{k,i}(h_i-h'_k)+\frac{\alpha^2}4\sum_{r<q}\max_{k,i}(u_{i,r}-u'_{k,r})^2\log n_r+\Gamma\log(|\kappa||\iota|),
\]
$\Gamma=\Gamma^\alpha(b,a)\le1+\alpha\max_{k,i,r}(|u_{i,r}|,|u'_{k,r}|)+\delta$.
\end{lemma}

\begin{proof}
For one entry the tensor has one letter at $o$ and $o'$; deleting these legs (Lemma~\ref{pt:lem:basic}(d)) leaves $S(w_*,(w_r)_r,w'_*,(w'_r)_r)=\sum_{v\in[n]}\mathbf 1[w_*=w'_*=v,\ w_r=w'_r=v_r\ (r<q)]$ (restricting the alphabets to $[n]$, $[n_r]$, Lemma~\ref{lc:lem:reg}(c)).

Let $h:\{*_r,r,*'_r,r'\}_{r<q}\to\{*,r,*',r'\}_{r<q}$ send $*_r\mapsto*$, $*'_r\mapsto*'$; then $S\simeq h_*\bigl(\bigotimes_r\mathrm{Eq}^{\{*_r,r,*'_r,r'\}}_{[n_r]}\bigr)$ (evaluation and diagonal matrices), so by (V3), (V4), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag}, $F(S)=\sum_r\mathcal P_r\log n_r$ with $\mathcal P_r$ the half perimeter of the hull of $(-\delta,0)$, $(\alpha u_r,0)$, $(-\delta,1)$, $(\alpha u'_r,1)$, a trapezoid with a vertical side:
\[
 \mathcal P_r=\tfrac12\Bigl(\alpha u_r+\delta+\alpha u'_r+\delta+1+\sqrt{1+\alpha^2(u_r-u'_r)^2}\Bigr).
\]
Every type of $T^{\otimes n'}$ is the type of the single word, so $\mathcal W=F(S)+h-c(u)-h'-c(u')$; subtracting $\log|[n]|=\sum_r\log n_r$ gives the identity. For the bound, apply Lemma~\ref{lc:lem:reg}(e) to the blocks $T_{ki}$ as in the proof of Lemma~\ref{rl:lem:bound}; each nonzero block is $m_{ki}$ times the tensor of one entry (on the other tags' legs it is a trivial extension, Lemma~\ref{l2:lem:finlist}(e)), and $\sqrt{1+s}-1\le s/2$.
\end{proof}

\begin{lemma}\label{l2:lem:shift}
Let $F$ be a flat, $n\in\{1,2,\dots\}^q$, $\alpha>0$, $\delta\ge0$, tags $b=(u'_k,h'_k)_{k\in\kappa}$, $a=(u_i,h_i)_{i\in\iota}$ with $u'_k,u_i\in[0,\infty)^q$, and $m\ne0$. Then
\[
 \log\mathcal E^{\alpha,\delta}_n(b,a;m)-\delta\log(|\iota||\kappa|)\le\log\mathcal E^\alpha_n(b,a;m)\le\log\mathcal E^{\alpha,\delta}_n(b,a;m).
\]
\end{lemma}

\begin{proof}
Let $T$, $T^\delta$ be the tensors of the lists $\varepsilon^\alpha_n$, $\varepsilon^{\alpha,\delta}_n$, both with the weights of the lists $\varepsilon^\alpha_n$ (centering $c$); the true weights of $T^\delta$ are lower by $\frac12\delta\log|[n]|$ at $o$ and at $o'$, and every nonzero type of length $n'$ has $n'$ letters at $o$ and at $o'$, so
\[
 \log\mathcal E^{\alpha,\delta}_n=\mathcal W(T^\delta)-\delta\beta-\beta,\qquad \log\mathcal E^\alpha_n=\mathcal W(T)-\beta,\qquad \beta=\log|[n]|.
\]

Group $o$ with the base legs $(i,*)$ of $T$ into $O$ at $(0,0)$ and $o'$ with the $(k,*)'$ into $O'$ at $(0,1)$ (Lemma~\ref{rl:lem:group}); restricting the alphabets to the letters of the words (Lemma~\ref{lc:lem:reg}(c)), the letters at $O$ are $(i,w^{(i)})$, at $O'$ they are $(k,w^{(k)})$, $w\in[n]$, and $c_O(i,w^{(i)})=w$, $c_{O'}(k,w^{(k)})=w$ agree on the words.

Let $T_{\sharp\sharp}$ be this tensor with two new legs $s$ at $(-\delta,0)$ and $s'$ at $(-\delta,1)$, both carrying $w$, weight $0$. The positions of $T$ lie in $[0,\infty)\times\{0,1\}$ and contain $(0,0)$, $(0,1)$, so adding $(-\delta,0)$, $(-\delta,1)$ replaces the left side of the hull by a path of length $1+2\delta$ and raises $\mathcal P$ by exactly $\delta$.

\emph{Upper bound for $\mathcal W(T^\delta)$.} Add the legs $s,s'$ and two more legs $s_\iota$ at $(-\delta,0)$, $s'_\kappa$ at $(-\delta,1)$, each with one letter (Lemma~\ref{pt:lem:basic}(d) for every type). Record $w$ at $s$ with $S=\{O,O'\}$, then at $s'$ with $S=\{O,O',s\}$, and record $i$ at $s_\iota$ with $S=\{O\}$ and $k$ at $s'_\kappa$ with $S=\{O'\}$.

By Lemma~\ref{rl:lem:transport} and Theorem~\ref{pt:thm:diag} the value rises by at most $\delta\beta+\delta\log|\iota|+\delta\log|\kappa|$ (the first two increases of $\mathcal P$ add up to $\delta$). Grouping $s$ with $s_\iota$ and $s'$ with $s'_\kappa$ and relabelling $(i,w)\mapsto w^{(i)}$ gives the grouped base legs of $T^\delta$ at $(-\delta,0)$, $(-\delta,1)$; mapping the letters $(i,w^{(i)})\mapsto i$ at $O$ and $(k,w^{(k)})\mapsto k$ at $O'$ (weights depend only on $i$, $k$) gives the grouping of $T^\delta$.

By Lemma~\ref{lc:lem:reg}(c), $\mathcal W(T^\delta)\le\mathcal W(T)+\delta(\beta+\log|\iota|+\log|\kappa|)$; this is the left inequality.

\emph{Lower bound for $\mathcal W(T^\delta)$.} If $q=0$ then $\beta=0$, the base legs of $T$ and of $T^\delta$ carry one letter, and deleting them (Lemma~\ref{pt:lem:basic}(d)) gives $\mathcal W(T^\delta)=\mathcal W(T)$; let $q\ge1$. The weights factor through the maps $c_O(i,\cdot)=i$, $c_{O'}(k,\cdot)=k$ and constant maps at the other legs.

Let $\tau$ be a coarse type of length $n'$ with $T^{(n',\tau)}_c\ne0$. The group $\mathcal G=(\prod_{r<q}\mathfrak S_{[n_r]})^{n'}$ acts on the letters of every leg at the $n'$ factors, by $w\mapsto(\sigma_r(w_r))_r$ on words and by $\sigma_r$ on the letters of the legs $(i,r)$, $(k,r)'$ ($\varnothing$ fixed, $i,k$ fixed); it maps words to words, preserves $T^{(n',\tau)}_c$, and acts transitively on $[n]^{n'}$, and the index $c^{(n')}_O$ (the sequence of the words $w$) is equivariant.

By Lemma~\ref{lc:lem:lowerrule}, applied at $s$ and then at $s'$, $F((T_{\sharp\sharp})^{(n',\tau)}_c)\ge F(T^{(n',\tau)}_c)+n'\delta\beta$, with the same weight; by Lemma~\ref{lc:lem:reg}(b), $\mathcal W(T_{\sharp\sharp})\ge\mathcal W(T)+\delta\beta$.

On the other hand let $\lambda^+$ be $\varepsilon^{\alpha,\delta}_n(u)$ with the legs $(r,0)$ at $p=0$ with $f=w_r$ added by (M1) ($l_1=*$ at $-\delta/\alpha$, $l_2=r$ at $u_r\ge0$) and grouped by (M2) into one leg $*^0$ at $p=0$ with $f=\mathrm{id}$; by Lemma~\ref{l2:lem:moves}, $\mathcal W(T^\delta)=\mathcal W(T^+)$ for the tensor $T^+$ of the lists $\lambda^+$ (weights of $\varepsilon^\alpha_n$).

Grouping $o$ with the legs $(i,*^0)$ into $O$ and mapping the grouped letter $(w^{(i)})_i$ of the base legs at $(-\delta,0)$ to $w$, and the grouped letter $(w^{(k)})_k$ of the base legs at $(-\delta,1)$ to $w$, maps the grouping of $T^+$ to $T_{\sharp\sharp}$, so $\mathcal W(T_{\sharp\sharp})\le\mathcal W(T^+)=\mathcal W(T^\delta)$. Hence $\mathcal W(T)+\delta\beta\le\mathcal W(T^\delta)$; this is the right inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{l2:inp:euc}]
Write
\[
 \alpha=\alpha_j,\qquad \delta=\delta_j,\qquad n=n_j,\qquad \mathcal E_j=\mathcal E^{\alpha_j,\delta_j}_{n_j}.
\]
For tags $b=(v'_k,h'_k)$, $a=(v_i,h_i)$ on $\R^q$ put $D^{-1}b=(D^{-1}v'_k,h'_k)_k$, $D^{-1}a$ likewise. For fixed tags, $\alpha_ju_r\ge-\delta_j$ for all coordinates once $\alpha_j\max|u_r|\le\sqrt{\alpha_j}$, and $\alpha_j^2\log n_{j,r}=2\cdot2^{-j}\log n_{j,r}\to2e_r$; by Lemma~\ref{l2:lem:block} the numbers $\mathcal E_j(D^{-1}b,D^{-1}a;m)$ are bounded for large $j$, and we put
\[
 N'(b,a;m)=\lim_{j\to\mathcal U}\mathcal E_j(D^{-1}b,D^{-1}a;m)\in[0,\infty).
\]
\emph{Tagged rank and height scaling.} As in the proof of Proposition~\ref{rl:prop:level}, Lemma~\ref{l2:lem:finlist} passes to the limit: $2\alpha_je_*+\delta_j\to0$, $\Gamma^{\alpha_j}\to1$, and (a)--(f) give (N1)--(N5) ($\le$ of tags is preserved by $D^{-1}$).

\emph{Pair formula.} By Lemma~\ref{l2:lem:block}, for $\xi,\zeta\in\R^q$ and large $j$, $\log\mathcal E_j((D^{-1}\zeta,0),(D^{-1}\xi,0))=\sum_r\frac{\log n_{j,r}}2(\sqrt{1+s_{j,r}}-1)$, $s_{j,r}=\alpha_j^2(\xi_r-\zeta_r)^2/e_r$. As $(\sqrt{1+s}-1)/(s/2)\to1$ ($s\to0$) and $\frac14\alpha_j^2\log n_{j,r}\to\frac12e_r$, the limit is $\frac12\sum_r(\xi_r-\zeta_r)^2=\frac12|\xi-\zeta|^2$.

\emph{Convexity.} Fix $j$, finite $\iota,\kappa$, $m\in\Q^{\kappa\times(\iota\sqcup\{*\})}$, $m\ne0$, and the tags other than the column $*$. The tensor $T^\alpha$ of the lists $\varepsilon^{\alpha,\delta}_n$ does not depend on the vectors and heights; its positions are affine in the vector $v$ of the column $*$, and its weights are affine in $(v,\beta)$, $\beta$ the height of the column $*$.

For every type $\tau$, $(v,\beta)\mapsto F(T^{(n',\tau)};y)+\langle\operatorname{wt},\tau\rangle$ is convex by Lemma~\ref{pt:lem:flatconv}; so $\mathcal W$, a supremum of such functions divided by $n'$, is convex, and $\log\mathcal E_j(\ldots\sqcup(D^{-1}v,\beta);m)$ is convex in $(v,\beta)$. These values are positive; for $v_\theta=(1-\theta)\xi+\theta\xi'$, $\beta_\theta=(1-\theta)\beta+\theta\beta'$,
\[
 \mathcal E_j(\ldots\sqcup(D^{-1}v_\theta,\beta_\theta);m)\le\mathcal E_j(\ldots\sqcup(D^{-1}\xi,\beta);m)^{1-\theta}\,\mathcal E_j(\ldots\sqcup(D^{-1}\xi',\beta');m)^\theta ,
\]
and the limit along $\mathcal U$ gives the first inequality of Definition~\ref{rl:def:euc}; for $m=0$ both sides vanish. The covector case is the same. Hence $N'$ is Euclidean.

\emph{Nonnegative vectors.} For $u'_k,u_i\in[0,\infty)^q$ and $m\ne0$, Lemma~\ref{l2:lem:shift} gives $|\log\mathcal E^{\alpha_j}_{n_j}(b,a;m)-\log\mathcal E_j(b,a;m)|\le\delta_j\log(|\iota||\kappa|)\to0$, so $\lim_{j\to\mathcal U}\mathcal E^{\alpha_j}_{n_j}(b,a;m)=N'(Db,Da;m)$; for $m=0$ both sides vanish.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rl:inp:laws}]
Propositions~\ref{l2:prop:chain} and~\ref{l2:prop:add}.
\end{proof}


\subsection{Product ranks and list extensions}\label{nf:heading245}
\emph{Product ranks.} We prove Proposition~\ref{rl:inp:prod} from Proposition~\ref{gp:inp:ext}. Extensions are realized as limits of values of lists with positions in the plane and arbitrary rational entries (Definition~\ref{gp:def:plist}); such limits form tagged ranks (Proposition~\ref{gp:prop:limit}); the value of a tagged family of products of lists is the product of the values up to a factor tending to $1$ with the radii (Lemma~\ref{gp:lem:prodlaw}); a list of nonpositive self-value is dominated by the base list (Lemma~\ref{gp:lem:sub}).

The ordinary restriction of a product of extensions is identified with the sum of chains by Proposition~\ref{l2:inp:cover}. In \cite{abcQ} this is \S\S47.3, 48.1--48.6; \S\S48.2--48.6 construct the lists of Proposition~\ref{gp:inp:ext}.

\begin{definition}\label{gp:def:plist}
Let $A$ be a finite nonempty set. A \emph{planar list} on $A$ is $\lambda=(L,(X_l)_{l\in L},y,T,c)$ with finite sets $L$ and $X_l$, positions $y:L\to\R^2$, entries $T:A\times\prod_{l\in L}X_l\to\Q$ and $c=c(\lambda)\in\R$; its \emph{radius} is $r(\lambda)=\max(\{0\}\cup\{|y_l|:l\in L\})$. The \emph{base list} $\beta_A$ has $L=\{*\}$, $X_*=A$, $y_*=0$, $T(\omega,z)=\mathbf 1[z_*=\omega]$, $c=0$.

The \emph{product} $\lambda\times\lambda'$ of planar lists on $A$, $A'$ is the planar list on $A\times A'$ with the legs $L\sqcup L'$, the alphabets and positions of $\lambda$ and $\lambda'$, the entries $T((\omega,\omega'),(z,z'))=T_\lambda(\omega,z)T_{\lambda'}(\omega',z')$ and $c(\lambda)+c(\lambda')$; for a bijection $\gamma:A''\to A$, $\lambda\circ\gamma$ has the entries $T_\lambda(\gamma(\omega''),z)$.

For $\lambda$ with $T_\lambda\ne0$ let $Y_\lambda$ be the tensor on the legs $\{*\}\sqcup L$ with the alphabets $A$, $X_l$, the positions $0$, $y_l$, the entries $Y_\lambda(x,z)=T_\lambda(x,z)$ and the weights $0$, and put $s_F(\lambda)=\mathcal W_F(Y_\lambda,0)-c(\lambda)$ (the \emph{self-value}) for a flat $F$.

A \emph{tag} on planar lists on $A$ is a pair $(\lambda,h)$, $h\in\R$; $(\lambda,h)\le(\lambda',h')$ if $\lambda=\lambda'$ and $h\le h'$, $(\lambda,h)+t=(\lambda,h+t)$ and $(\lambda,h)\cdot(\lambda',h')=(\lambda\times\lambda',h+h')$.

For tags $b=(\mu_k,h'_k)_{k\in\kappa}$, $a=(\lambda_i,h_i)_{i\in\iota}$ and $m\in\Q^{\kappa\times\iota}$ the tensor $T(b,a;m)$ has the legs $o$, $(i,l)$ $(l\in L_{\lambda_i})$, $o'$, $(k,l)'$ $(l\in L_{\mu_k})$, the alphabets $\iota$, $X_l\sqcup\{\varnothing\}$, $\kappa$, $X_l\sqcup\{\varnothing\}$, the positions
\[
 o\mapsto(0,0),\quad(i,l)\mapsto y_l,\quad o'\mapsto(0,1),\quad(k,l)'\mapsto(0,1)+y_l,
\]
the entries
\[
 \begin{split}T(b,a;m)(z)=\sum_{k,i}m_{ki}\,\mathbf 1\bigl[z_o=i,\ z_{o'}=k,\ z_v=\varnothing\ (v\notin\{o,o'\}\cup(i,\cdot)\cup(k,\cdot)')\bigr]\\
 \cdot\sum_{\omega\in A}T_{\lambda_i}\bigl(\omega,z_{(i,\cdot)}\bigr)T_{\mu_k}\bigl(\omega,z_{(k,\cdot)'}\bigr)\end{split}
\]
(the factor $T_{\lambda_i}(\omega,z_{(i,\cdot)})$ is $0$ if a letter $z_{(i,l)}$ is $\varnothing$, likewise for $\mu_k$), and the weights $\operatorname{wt}(o,i)=h_i-c(\lambda_i)$, $\operatorname{wt}(o',k)=-h'_k-c(\mu_k)$, $0$ on all other letters. For a flat $F$ put $\mathcal L(b,a;m)=\exp(\mathcal W_F(T(b,a;m),\operatorname{wt};y)-\log|A|)$ if $T(b,a;m)\ne0$, and $\mathcal L(b,a;m)=0$ otherwise. We write $r(b,a)$ for the largest radius of the lists of $b,a$.
\end{definition}

A list $\lambda$ of Definition~\ref{l2:def:list} with the parameter $\alpha$ is the planar list with $y_l=(\alpha p_l,0)$ and $T(\omega,z)=\mathbf 1[z_l=f_l(\omega)\ (l\in L)]$; then $T(b,a;m)=T^\alpha(b,a;m)$, $\mathcal L(b,a;m)=\mathcal L^\alpha(b,a;m)$, products correspond, and $r(\lambda)=\alpha\max_l|p_l|$. The \emph{planar chain list} $\lambda^{I,j}(x)$ is the chain list with $\alpha=\alpha_j$.

For the trivial chain, $E(0)=\varnothing$ and $c_j(0)=0$, so $\lambda^{I,j}(0)=\beta_{A_j}$. By \eqref{l2:eq:chainlist}, $\mathcal N^I_j(b,a;m)=\mathcal L(b^\lambda,a^\lambda;m)$ for tags $b,a$ on chains depending on $I$ and $j\ge|I|$, and the value $\mathcal Q_j(b,a;m)$ of Proposition~\ref{l2:inp:cover} is $\mathcal L$ of the tags $(\lambda^{I,j}(z_k)\times\lambda^{I',j}(z'_k),h'_k)_k$, $(\lambda^{I,j}(x_i)\times\lambda^{I',j}(x'_i),h_i)_i$.

Positions within distance $r$ of a point $p$ lie in the square with centre $p$ and side $2r$, of half perimeter $4r$; by Lemma~\ref{pt:lem:diag} (adding the corners as legs) and Theorem~\ref{pt:thm:diag}, for a flat, positions $Y$ with $|y-p|\le r$ $(y\in Y)$ and $p\in Y$,
\begin{equation}\label{gp:eq:sq}
 \mathcal P(Y)\le4r,\qquad 1\le\Gamma(b,a):=g_F(y)\le1+4r(b,a)\quad\text{for the positions $y$ of $T(b,a;m)$}.
\end{equation}

\begin{lemma}\label{gp:lem:fin}
Let $F$ be a flat and all tags on planar lists on $A$. Then (a)--(f) of Lemma~\ref{rl:lem:fin} hold for $\mathcal L$ in place of $\mathcal N_j$, with $e^{\alpha_je_*\log|\iota'|}$, $e^{\alpha_je_*\log|\kappa'|}$ replaced by $e^{4r\log|\iota'|}$, $e^{4r\log|\kappa'|}$ in (b), (c), where $r$ is the largest radius of the lists involved, and $\Gamma=\Gamma(b,a)$ in (d).
\end{lemma}

\begin{proof}
Write $T(b,a;m)=\sum_{k,i}m_{ki}T_{ki}$, where $T_{ki}$ has the entries $\mathbf 1[z_o=i,\ z_{o'}=k,\ z_v=\varnothing\ (v\notin\{o,o'\}\cup(i,\cdot)\cup(k,\cdot)')]\sum_\omega T_{\lambda_i}(\omega,z_{(i,\cdot)})T_{\mu_k}(\omega,z_{(k,\cdot)'})$; it is supported on the words with $i$ at $o$, $k$ at $o'$, letters $\ne\varnothing$ exactly at the legs of $\lambda_i$ and $\mu_k$, and $\varnothing$ at the legs of the other tags, and up to the names of the legs it depends only on $(\mu_k,\lambda_i)$.

We go through the proofs of Lemmas~\ref{l2:lem:finlist} and~\ref{rl:lem:fin} and list the changes.

(i) \emph{Vanishing.} For lists of Definition~\ref{l2:def:list}, $T^\alpha(b,a;m)\ne0$ if and only if $m\ne0$; here $T_{ki}$ may vanish ($T_{\lambda_i}=0$, or cancellation in the sum over $\omega$). The proofs use $m\ne0$ only to know that the tensors are nonzero, and we replace it by $T\ne0$; a value with $T=0$ is $0$.

In (a), $T(b,a;0)=0$. In (b), (c), if the tensor of the left side vanishes there is nothing to prove; otherwise the identity $(\otimes_vA_v)(\bar T\otimes\mathrm{Eq}^S_{\iota'})=D\bar T'$ below shows $\bar T\ne0$. In (d), Lemma~\ref{lc:lem:reg}(e) is applied to the nonzero summands. In (e), $\tilde T=0$ if and only if $T=0$.

In (f), the lower bound follows from (e) if $T(b\sqcup b',a\sqcup a';m\oplus0)=0$ or $T(b\sqcup b',a\sqcup a';0\oplus m')=0$, and otherwise from Lemma~\ref{rl:lem:block} with $S=\{o,o'\}$ and $\lambda_o,\lambda_{o'}$ as there; in the upper bound we may assume $T_{\rm diag}\ne0$, and the polynomial identity gives $T_{\rm full}^{(n,\tau)}\ne0$ whenever $T_{\rm diag}^{(n,\tau)}\ne0$.

(ii) \emph{Weights and positions in (a), (d)--(f).} The weights vanish outside $o,o'$ and depend on $i$, resp.\ $k$, alone; $\Gamma(b,a)\ge1$ since the positions contain $(0,0)$, $(0,1)$; and $g_F(\{(0,0),(0,1)\})=1$. No other property of the positions is used there.

(iii) \emph{The grouping in (b).} Let $P_c$ be the set of positions $y_l$ of the column legs $(i,l)$, $i\in\iota\sqcup\iota'$, and $P'_r$ that of the positions $(0,1)+y_l$ of the target legs. Let $\pi(o)=O$, $\pi(o')=O'$, $\pi((i,l))=(\mathrm c,y_l)$, $\pi((k,l)')=(\mathrm r,(0,1)+y_l)$, $Q=\{O,O'\}\sqcup(\{\mathrm c\}\times P_c)\sqcup(\{\mathrm r\}\times P'_r)$, the grouped leg $(\mathrm c,p)$ at the position $p$ (positions of different grouped legs may coincide; Lemma~\ref{rl:lem:group} allows any $\bar y$), and $\bar T$, $\bar T'$ the groupings of $T(b,a;m)$, $T(b,a';mq)$.

A letter at $(\mathrm c,p)$ is a family $Y$ over the column legs $(i,l)$ with $y_l=p$. Let $S=\{O\}\cup(\{\mathrm c\}\times P_c)$; by \eqref{gp:eq:sq}, $\gamma(S)=\mathcal P(\{(0,0)\}\cup P_c)\le4r$. Write $q=\tilde q/D$ with $\tilde q$ integral, $D\ge1$, and on the letters of $\bar T\otimes\mathrm{Eq}^S_{\iota'}$ put $A_O(i'',(i,i'))=\tilde q_{ii'}\mathbf 1[i''=i']$, $A_{(\mathrm c,p)}(Y',(Y,i'))=\mathbf 1[Y'=Y^{\to i'}]$ and $A_v(x',(x,i'))=\mathbf 1[x'=x,\ i'=i'_0]$ at the target legs, $i'_0\in\iota'$ fixed; here $Y^{\to i'}$ has the component $Y_{(i,l)}$ at $(i',l)$ and $\varnothing$ elsewhere if the components of $Y$ different from $\varnothing$ are exactly those at the legs $(i,l)$, $y_l=p$, of one index $i$ with $\lambda_i=\lambda'_{i'}$, and $Y^{\to i'}=(\varnothing,\dots)$ otherwise.

Let $\tilde q_{ii'}\ne0$; then $a'_{i'}\le a_i$, so $\lambda'_{i'}=\lambda_i$ and $h''_{i'}\le h_i$. On the support of $\bar T_{ki}\otimes\mathbf 1[\cdot=i']$ (the letter $i'$ on $S$) the matrices act by the injective map of words renaming the legs $(i,l)$ to $(i',l)$ and fixing the target side, and they map $\bar T_{ki}$ entrywise to $\bar T'_{ki'}$. Hence
\[
 (\otimes_vA_v)\bigl(\bar T\otimes\mathrm{Eq}^S_{\iota'}\bigr)=\sum_{k,i'}\Bigl(\sum_im_{ki}\tilde q_{ii'}\Bigr)\bar T'_{ki'}=D\,\bar T',
\]
and $A_O(i'',(i,i'))\ne0$ implies $h''_{i'}-c(\lambda'_{i'})\le h_i-c(\lambda_i)$. By Lemma~\ref{lc:lem:reg}(c),(d) and $\mathcal W(D\bar T')=\mathcal W(\bar T')$, $\mathcal W(\bar T')\le\mathcal W(\bar T)+4r\log|\iota'|$; subtract $\log|A|$. (c) is the same with $S=\{O'\}\cup(\{\mathrm r\}\times P'_r)$, $\mathcal P(\{(0,1)\}\cup P'_r)\le4r$, and the target legs.
\end{proof}

\begin{proposition}\label{gp:prop:limit}
Let $F$ be a flat, $S$ a set, $\mathcal V$ an ultrafilter on $S$, $A_\sigma$ $(\sigma\in S)$ finite nonempty sets, $C,R$ sets and $\ell^c(c,\sigma)$, $\ell^r(k,\sigma)$ $(c\in C$, $k\in R)$ planar lists on $A_\sigma$ with $\lim_{\mathcal V}r(\ell^c(c,\sigma))=\lim_{\mathcal V}r(\ell^r(k,\sigma))=0$, such that for all $c,k$ there is $B$ with $\{\sigma:\mathcal L((\ell^r(k,\sigma),0),(\ell^c(c,\sigma),0);(1))\le B\}\in\mathcal V$.

For tags $b=(k_\bullet,h'_\bullet)$ on $R$ and $a=(c_\bullet,h_\bullet)$ on $C$ write $\ell^r_\sigma(b)=(\ell^r(k_\kappa,\sigma),h'_\kappa)_\kappa$, $\ell^c_\sigma(a)$ likewise. Then
\[
 N(b,a;m)=\lim_{\mathcal V}\mathcal L\bigl(\ell^r_\sigma(b),\ell^c_\sigma(a);m\bigr)
\]
exists for all $b,a,m$ and is a tagged rank on $(C,R)$ with height scaling.
\end{proposition}

\begin{proof}
Let $m\ne0$, $\mathcal L_\sigma=\mathcal L(\ell^r_\sigma(b),\ell^c_\sigma(a);\cdot)$, $r_\sigma=r(\ell^r_\sigma(b),\ell^c_\sigma(a))$ and $\Gamma_\sigma=\Gamma(\ell^r_\sigma(b),\ell^c_\sigma(a))$; then $r_\sigma\to0$ along $\mathcal V$, so $\{\sigma:\Gamma_\sigma\le2\}\in\mathcal V$ by \eqref{gp:eq:sq}. Let $E_{ki}$ be the matrix units. By Lemma~\ref{gp:lem:fin}(d), (e), $\mathcal W(cT)=\mathcal W(T)$ $(c\in\Q^\times$, Lemma~\ref{pt:lem:basic}(b)) and (a),
\[
 \mathcal L_\sigma(m)^{1/\Gamma_\sigma}\le\sum_{m_{ki}\ne0}\mathcal L_\sigma(m_{ki}E_{ki})^{1/\Gamma_\sigma},\qquad \mathcal L_\sigma(m_{ki}E_{ki})=e^{h_i-h'_k}\mathcal L\bigl((\ell^r(k_k,\sigma),0),(\ell^c(c_i,\sigma),0);(1)\bigr).
\]
Hence, on a set in $\mathcal V$, $\mathcal L_\sigma(m)\le(|\kappa||\iota|)^2\max_{k,i}\max(1,e^{h_i-h'_k}B_{k_k,c_i})^2$, and the limit along $\mathcal V$ exists in $[0,\infty)$. Comparable tags of $C$ (or $R$) have the same first component, hence the same lists; so for every instance of (N1)--(N5) the tags of all its values are tags on the lists at $\sigma$, ordered as required.

Since $4r_\sigma\to0$ and $\Gamma_\sigma\to1$, passing to the limit in Lemma~\ref{gp:lem:fin} as in the proof of Proposition~\ref{rl:prop:level}, (a) gives (N1), (N5), (b) gives (N2), (c) gives (N3), and (d), (e), (f) give (N4).
\end{proof}

\begin{lemma}\label{gp:lem:prodlaw}
Let $F$ be a flat, $b=(\mu_k,h'_k)_{k\in\kappa}$, $a=(\lambda_i,h_i)_{i\in\iota}$ tags on planar lists on $A$, $b'=(\mu'_{k'},g'_{k'})_{k'\in\kappa'}$, $a'=(\lambda'_{i'},g_{i'})_{i'\in\iota'}$ tags on planar lists on $A'$, $m\in\Q^{\kappa\times\iota}$, $m'\in\Q^{\kappa'\times\iota'}$, $R=\max(r(b,a),r(b',a'))$, and $b\cdot b'=(b_k\cdot b'_{k'})_{(k,k')}$, $a\cdot a'=(a_i\cdot a'_{i'})_{(i,i')}$, $(m\otimes m')_{(k,k'),(i,i')}=m_{ki}m'_{k'i'}$. Then
\[
 \mathcal L(b,a;m)\,\mathcal L(b',a';m')\le\mathcal L(b\cdot b',a\cdot a';m\otimes m')\le\mathcal L(b,a;m)\,\mathcal L(b',a';m')\,e^{4R\log(|\iota||\iota'||\kappa||\kappa'|)} .
\]
\end{lemma}

\begin{proof}
Let $T=T(b,a;m)$, $T'=T(b',a';m')$, $T_\times=T(b\cdot b',a\cdot a';m\otimes m')$, and let $T_\boxtimes=T\boxtimes T'$ be the tensor on the disjoint union of the legs of $T$ and $T'$ (those of $T'$ renamed $o_2$, $(i',l')$, $o'_2$, $(k',l')'$), with the weights of $T$ and $T'$; the legs of $T$ and $T'$ keep their positions.

Comparing the definitions, $T_\times$ and $T_\boxtimes$ have the same entries on corresponding words: a word of $T_\times$ with the letters $(i,i')$ at $o$, $(k,k')$ at $o'$, $z,z'$ at the legs $((i,i'),l)$ $(l\in L_{\lambda_i})$, $((i,i'),l')$ $(l'\in L_{\lambda'_{i'}})$, $w,w'$ at the target legs of $(k,k')$ and $\varnothing$ elsewhere corresponds to the word of $T_\boxtimes$ with $i,i',k,k'$ at $o,o_2,o',o'_2$, $z,z',w,w'$ at $(i,l)$, $(i',l')$, $(k,l)'$, $(k',l')'$ and $\varnothing$ elsewhere; both entries are $m_{ki}m'_{k'i'}\sum_\omega T_{\lambda_i}(\omega,z)T_{\mu_k}(\omega,w)\sum_{\omega'}T_{\lambda'_{i'}}(\omega',z')T_{\mu'_{k'}}(\omega',w')$, the words outside these families vanish in both tensors, and the weights at $o$ (resp.\ $o,o_2$) agree: $h_i+g_{i'}-c(\lambda_i)-c(\lambda'_{i'})$; and the weights at $o'$ (resp.\ $o',o'_2$) agree: $-h'_k-g'_{k'}-c(\mu_k)-c(\mu'_{k'})$. In particular $T_\times=0$ if and only if $T=0$ or $T'=0$; let $T,T'\ne0$.

\emph{Product of values.} The legs of $T$ and $T'$ are disjoint, so $(T_\boxtimes)^{\otimes n}=T^{\otimes n}\boxtimes T'^{\otimes n}$, a type of $T_\boxtimes$ is a pair $(\tau,\tau')$ of types, $(T_\boxtimes)^{(n,(\tau,\tau'))}=T^{(n,\tau)}\boxtimes T'^{(n,\tau')}$, and by Lemma~\ref{pt:lem:basic}(d) $P_n(T_\boxtimes)=P_n(T)+P_n(T')$ for the value systems of Lemma~\ref{lc:lem:Fvs}.

As $P_m\le P_{qm}$ and $\mathcal W=\sup_nP_n$ (Lemma~\ref{lc:lem:reg}(b)), $\mathcal W(T_\boxtimes)=\mathcal W(T)+\mathcal W(T')$.

\emph{Grouping.} Let $\pi$ map every column leg (of $T_\times$, resp.\ $T_\boxtimes$: $o$, $o_2$ and the legs $(\cdot,l)$) to $(\mathrm c,p)$, $p$ its position, and every target leg to $(\mathrm r,p)$; the grouped legs keep the positions $p$. By Lemma~\ref{rl:lem:group} the values do not change.

The letter of $(T_\boxtimes)_\pi$ at $(\mathrm c,(0,0))$ contains $(i,i')$ (from $o,o_2$), that of $(T_\times)_\pi$ contains $(i,i')$ at $o$; the letter at $(\mathrm c,p)$ is the family of the letters of the column legs with the position $p$; on the words in the support only the legs of the active pair $(i,i')$ carry letters $\ne\varnothing$.

\emph{Lower bound.} Let $g$ send a letter of $(T_\times)_\pi$ at $(\mathrm c,p)$ to the family over the column legs of $T_\boxtimes$ at $p$ whose components at $(i,l)$, $(i',l')$ are those of $((i,i'),l)$, $((i,i'),l')$ for the pair $(i,i')$ with a component $\ne\varnothing$ (all $\varnothing$ if there is none; $(i,i')$ read at $o$ for $p=(0,0)$); at $(\mathrm r,p)$, $g$ sends a letter to the family over the target legs of $T_\boxtimes$ at $p$ whose components at $(k,l)'$, $(k',l')'$ are those of $((k,k'),l)'$, $((k,k'),l')'$ for the pair $(k,k')$ with a component $\ne\varnothing$ (all $\varnothing$ if there is none; $(k,k')$ read at $o'$ for $p=(0,1)$); letters with components $\ne\varnothing$ for two pairs go to $0$.

The $0/1$ matrices $\mathbf 1[x'=g(x)]$ map $(T_\times)_\pi$ to $(T_\boxtimes)_\pi$ and preserve the weights, so Lemma~\ref{lc:lem:reg}(c) gives
\[
 \mathcal W(T)+\mathcal W(T')=\mathcal W(T_\boxtimes)\le\mathcal W(T_\times).
\]

\emph{Upper bound.} The index $(i,i')$ of the letter at $(\mathrm c,(0,0))$ satisfies \eqref{pt:eq:common} for $S=\{(\mathrm c,(0,0))\}$. Let $q_1,\dots,q_t$ be the other column legs of $(T_\boxtimes)_\pi$ and apply Lemma~\ref{rl:lem:transport} successively with $q=q_s$, $S=\{(\mathrm c,(0,0)),q_1,\dots,q_{s-1}\}$, $M=\iota\times\iota'$ (the index at $q_{s'}$, $s'<s$, is the recorded component).

The increases telescope to $\mathcal P(\{(0,0)\}\cup P_c)\log|M|\le4R\log(|\iota||\iota'|)$ by \eqref{gp:eq:sq}, $P_c$ the column positions. Do the same for the covectors with the index $(k,k')$ at $(\mathrm r,(0,1))$, increase $\le4R\log(|\kappa||\kappa'|)$.

On the result, the map sending a letter at $(\mathrm c,p)$ with the index $(i,i')$ to the family over the legs of $(T_\times)_\pi$ at $p$ with the components of $(i,l)$, $(i',l')$ at $((i,i'),l)$, $((i,i'),l')$ and $\varnothing$ elsewhere, the letter at $(\mathrm c,(0,0))$ to the same with $(i,i')$ at $o$, a letter at $(\mathrm r,p)$ with the index $(k,k')$ to the family over the legs of $(T_\times)_\pi$ at $p$ with the components of $(k,l)'$, $(k',l')'$ at $((k,k'),l)'$, $((k,k'),l')'$ and $\varnothing$ elsewhere, and the letter at $(\mathrm r,(0,1))$ to the same with $(k,k')$ at $o'$, is injective on the supports and maps words to the corresponding words; the $0/1$ matrices of this map give $(T_\times)_\pi$, with the same weights.

By Lemma~\ref{lc:lem:reg}(c),
\[
 \mathcal W(T_\times)\le\mathcal W(T)+\mathcal W(T')+4R\log(|\iota||\iota'||\kappa||\kappa'|).
\]
Subtract $\log|A\times A'|=\log|A|+\log|A'|$.
\end{proof}

For a nonzero tensor $Q$ on the legs $V$, $S\subseteq V$, indices $c_u$ $(u\in S)$ with values in $M$ satisfying \eqref{pt:eq:common} and $q\in V$, let $Q^{(q)}$ be the tensor of Lemma~\ref{rl:lem:transport} (the letter $x_q$ replaced by $(x_q,m)$, $m$ the common index). Summing out the free letters of $Q^{S\to q}$ at $v\ne q$ gives $|M|^{|V|-1}Q^{(q)}$, so by Proposition~\ref{pt:prop:upper} and Lemma~\ref{pt:lem:basic}(b)
\begin{equation}\label{gp:eq:transp}
 F(Q^{(q)};y)\le F(Q;y)+\bigl(g_F(y|_{S\cup\{q\}})-g_F(y|_S)\bigr)\log|M| .
\end{equation}

\begin{lemma}\label{gp:lem:sub}
Let $F$ be a flat, $\mu$ a planar list on $A$ with $T_\mu\ne0$, $\lambda'$ a planar list on $A'$, $r=r(\mu)$, $b=(\mu_k,h'_k)_{k\in\kappa}$, $a=(\lambda_i,h_i)_{i\in\iota}$ tags on planar lists on $A\times A'$, $h\in\R$ and $m\in\Q^{(\kappa\sqcup\{k_0\})\times\iota}$, $m''\in\Q^{\kappa\times(\iota\sqcup\{i_0\})}$. Then
\[
 \begin{gathered}
 \mathcal L\bigl(b\sqcup(\mu\times\lambda',h)_{k_0},a;m\bigr)\le e^{4r\log2}\,\mathcal L\bigl(b\sqcup(\beta_A\times\lambda',h-s_F(\mu))_{k_0},a;m\bigr),\\
 \mathcal L\bigl(b,a\sqcup(\mu\times\lambda',h)_{i_0};m''\bigr)\le e^{4r\log2}\,\mathcal L\bigl(b,a\sqcup(\beta_A\times\lambda',h+s_F(\mu))_{i_0};m''\bigr).
 \end{gathered}
\]
In particular, if $s_F(\mu)\le0$, the right sides may be replaced by the values with $(\beta_A\times\lambda',h)$.
\end{lemma}

\begin{proof}
We prove the first inequality; the second is the same with columns, the leg $o$ at $(0,0)$ and the column weight $h-c(\mu)-c(\lambda')$. The last assertion follows since $\mathcal W$ increases with the weights (Lemma~\ref{lc:lem:reg}(c) with identity matrices), and the weight of the covector $k_0$ is $-h''-c(\lambda')$ at the height $h''$.

Let $T_1$ be the tensor of the left side and $T_0$ that of the tags $b\sqcup(\beta_A\times\lambda',h+c(\mu))$, $a$; we may assume $T_1\ne0$. The covector $k_0$ has the legs $L_\mu\sqcup L'$ in $T_1$ and $\{*\}\sqcup L'$ in $T_0$; the weights of $T_1$ and $T_0$ agree except $\operatorname{wt}_1(o',k_0)=-h-c(\mu)-c(\lambda')=\operatorname{wt}_0(o',k_0)$.

Let $Y$ be $Y_\mu$ with the legs renamed $*_Y$, $l_Y$ $(l\in L_\mu)$ and translated to the positions $(0,1)$, $(0,1)+y_l$, and let $V_Y$ be its legs. Let $T^Y$ be the tensor on the legs of $T_0$ and $V_Y$ with the alphabets of $T_0$ and $A\sqcup\{\varnothing\}$, $X_l\sqcup\{\varnothing\}$ on $V_Y$, the weights of $T_0$ and $0$ on $V_Y$, and
\[
 T^Y(z,w)=T_0(z)\cdot\begin{cases}Y(w),&z_{o'}=k_0,\\ \mathbf 1[w_v=\varnothing\ (v\in V_Y)],&z_{o'}\ne k_0.\end{cases}
\]
\emph{Step 1: $\mathcal W(T^Y)\le\mathcal W(T_0,\operatorname{wt}_0+\mathcal W_F(Y_\mu,0)\mathbf 1[o'=k_0])+4r\log2$.} Let $(T^Y)^{(n,\tau)}\ne0$. On its support the legs of $V_Y$ carry letters $\ne\varnothing$ exactly at the $n_0=\tau_{o'}(k_0)$ copies $t$ with $z_{o'}(t)=k_0$; so $\tau=(\tau_0,\tau_Y)$ with a type $\tau_0$ of $T_0$, and $\tau_Y$ is $n-n_0$ times $\varnothing$ plus a type $\tau'$ of $Y$ of length $n_0$ (if $n_0\ge1$).

Let $Q=T_0^{(n,\tau_0)}\boxtimes Y^{(n_0,\tau')}$ ($Q=T_0^{(n,\tau_0)}$ extended trivially to $V_Y$ if $n_0=0$). The set $P(z)=\{t<n:z_{o'}(t)=k_0\}$ is an index at $o'$, with values in $M=\{P\subseteq[n]\}$. Apply \eqref{gp:eq:transp} successively to the legs $q\in V_Y$, with $S$ consisting of $o'$ and the legs of $V_Y$ already treated; the increases telescope to at most $\mathcal P(\{(0,1)\}\cup((0,1)+y(L_\mu)))\,n\log2\le4rn\log2$ by \eqref{gp:eq:sq}.

Then the matrices $\mathbf 1[w'=\varphi(w,P)]$ at the legs of $V_Y$, where $\varphi(w,P)$ places the $n_0$ letters of $w$ in increasing order at the copies $t\in P$ and $\varnothing$ at the others, map the result onto $(T^Y)^{(n,\tau)}$. By (V2), Lemma~\ref{pt:lem:basic}(d), the translation invariance of Lemma~\ref{pt:lem:flatconv} and $F(Y^{(n_0,\tau')})\le n_0P_{n_0}(Y_\mu)\le n_0\mathcal W_F(Y_\mu,0)$,
\[
 F\bigl((T^Y)^{(n,\tau)}\bigr)+\langle\operatorname{wt},\tau\rangle\le F\bigl(T_0^{(n,\tau_0)}\bigr)+\langle\operatorname{wt}_0,\tau_0\rangle+\tau_0(o')(k_0)\,\mathcal W_F(Y_\mu,0)+4rn\log2 .
\]
Divide by $n$ and take the maxima and the supremum.

\emph{Step 2: $\mathcal W(T_1)\le\mathcal W(T^Y)$.} The legs $o'$, $(k_0,*)'$ and $*_Y$ have the position $(0,1)$; group them to one leg $g$ (Lemma~\ref{rl:lem:group}). Let $A_g$ send $(k,\varnothing,\varnothing)$ to $k$ $(k\ne k_0)$ and $(k_0,\omega,\omega)$ to $k_0$ $(\omega\in A)$, all other letters to $0$, let the legs $l_Y$ be renamed $(k_0,l)'$, and let all other matrices be identities.

On the words with $z_{o'}=k_0$ the entry of $T_0$ is $\sum_im_{k_0i}\sum_{(\omega,\omega')}T_{\lambda_i}((\omega,\omega'),\cdot)\mathbf 1[z_{(k_0,*)'}=\omega]T_{\lambda'}(\omega',\cdot)$; summing over the letter $(k_0,\omega,\omega)$ at $g$ against $Y(\omega,w)=T_\mu(\omega,w)$ gives the entry of $T_1$; the other covectors are unchanged. So the matrices map $(T^Y)_\pi$ to $T_1$ and keep the weights, and Lemma~\ref{lc:lem:reg}(c) applies.

By Steps 1, 2, $\mathcal W(T_1)\le\mathcal W(T_2)+4r\log2$, where $T_2$ is $T_0$ with the weight $-h-c(\mu)-c(\lambda')+\mathcal W_F(Y_\mu,0)=-(h-s_F(\mu))-c(\lambda')$ at $k_0$, i.e.\ the tensor of the right side. Both lists are on $A\times A'$; subtract $\log|A\times A'|$.
\end{proof}

\begin{definition}\label{gp:def:listext}
Let $F$ be a flat, $N_0$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$, $S$ a set, $\mathcal V$ an ultrafilter on $S$ and $j:S\to\N$ with $j_*\mathcal V=\mathcal U$ ($\{\sigma:j(\sigma)\in X\}\in\mathcal V$ for $X\in\mathcal U$).

A \emph{list extension} of $N_0$ for a finite $I\subset\N$ over $(S,\mathcal V,j)$ consists of sets $C,R$, maps $\pi_c,\pi_r,u,\tau$ as in Definition~\ref{rl:def:ext} and planar lists $\ell^c(c,\sigma)$, $\ell^r(k,\sigma)$ on $A_\sigma=\Omega^{\rm bal}_{I,j(\sigma)}$ $(c\in C$, $k\in R$, $\sigma\in S$ with $j(\sigma)\ge|I|)$ such that:
\begin{enumerate}
\item[(X1)] the hypotheses of Proposition~\ref{gp:prop:limit} hold (with $\ell^c$, $\ell^r$ arbitrary for $j(\sigma)<|I|$; $\{\sigma:j(\sigma)\ge|I|\}\in\mathcal V$);
\item[(X2)] $\ell^c(\pi_c(x),\sigma)=\ell^r(\pi_r(x),\sigma)=\lambda^{I,j(\sigma)}(x)$ for every chain $x$ depending on $I$;
\item[(X3)] if $x$ depends on $I$, $\sigma_x>0$ and $\beta\in\R$, then $T\ne0$ and $s_F\le0$ for the lists $\ell^c(u(x,\beta),\sigma)$ and $\ell^r(\tau(x,\beta),\sigma)$, for all $\sigma$ in a set in $\mathcal V$;
\item[(X4)] the tagged rank $N$ of Proposition~\ref{gp:prop:limit} satisfies the two inequalities of (E2) and of (E3) after $\preceq_N$, and (E4), (E5).
\end{enumerate}
\end{definition}

\emph{List extensions.} We prove Proposition~\ref{gp:inp:ext} from Proposition~\ref{ex2:inp:core}. The column lists are the reflections of the target lists of the reflected flat, and reflection exchanges target and source indices (Lemma~\ref{ex2:lem:refl}); the target lists of the pairs $(x,b)$ are dilated lists with one missing word (Definition~\ref{ex2:def:cov}), of self-value $0$ (Lemma~\ref{ex2:lem:cov}).

The upper and the lower estimate for single values of these lists are Proposition~\ref{om:prop:core}; Proposition~\ref{ex2:inp:core} is the slice identity for limits of dilated column lists against base covectors; the Gaussian limits used by the estimates are Lemma~\ref{ex2:lem:gauss}, proved from Corollary~\ref{cu:cor:G}. In \cite{abcQ} this is \S\S48.1--48.6.

For $p=(p_1,p_2)\in\R^2$ let $\rho(p)=(p_1,-p_2)$. For a flat $F$ put $F^\rho(T;y)=F(T;\rho\circ y)$. For a planar list $\lambda$ let $\lambda^\rho$ be $\lambda$ with the positions $\rho\circ y$, and for $t\ge0$ let $\lambda^{[t]}$ be $\lambda$ with the positions $ty$ and the centering $c(\lambda^{[t]})=t\,c(\lambda)$. For tags, $(\lambda,h)^\rho=(\lambda^\rho,h)$, $(\lambda,h)^-=(\lambda,-h)$, and these operations act on families componentwise.

\begin{lemma}\label{ex2:lem:refl}
Let $F$ be a flat.
\begin{enumerate}
\item[(a)] $F^\rho$ is a flat, $(F^\rho)^\rho=F$, and $F^\rho$ is homogeneous if $F$ is.
\item[(b)] For tags $b=(\mu_k,h'_k)_{k\in\kappa}$, $a=(\lambda_i,h_i)_{i\in\iota}$ on planar lists on $A$ and $m\in\Q^{\kappa\times\iota}$,
\[
 \mathcal L_F\bigl(b,a^\rho;m\bigr)=\mathcal L_{F^\rho}\bigl(a^-,(b^\rho)^-;m^{\mathsf T}\bigr).
\]
\item[(c)] $r(\lambda^\rho)=r(\lambda)$, $r(\lambda^{[t]})=t\,r(\lambda)$, $(\lambda^{[t]})^\rho=(\lambda^\rho)^{[t]}$, and $s_F(\lambda^\rho)=s_{F^\rho}(\lambda)$ if $T_\lambda\ne0$. If $F$ is homogeneous, $T_\lambda\ne0$ and $t\ge0$, then $s_F(\lambda^{[t]})=t\,s_F(\lambda)$. Chain lists and base lists satisfy $\lambda^{I,j}(x)^\rho=\lambda^{I,j}(x)$, $\beta_A^\rho=\beta_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{pt:lem:pull}(a) with $f=\rho$, $F^\rho$ is a tensor valuation on $\R^2$ with $g_{F^\rho}(y)=g_F(\rho\circ y)$, so
\[
 d_{F^\rho}(p,q)=|\rho(p)-\rho(q)|=|p-q|.
\]
Further $\rho\circ\rho=\mathrm{id}$ and $\rho(tp)=t\rho(p)$.

(b) Let $T=T(b,a^\rho;m)$ (positions $y$) and $T'=T(a^-,(b^\rho)^-;m^{\mathsf T})$ (positions $y'$). Rename the legs of $T'$: its target index leg (letters $\iota$) and its target legs $(i,l)'$ become $o$ and $(i,l)$, its column index leg (letters $\kappa$) and its column legs $(k,l)$ become $o'$ and $(k,l)'$.

Then $T$ and $T'$ have the same legs and alphabets, and the same entries, since $m^{\mathsf T}_{ik}=m_{ki}$ and the factor $\sum_\omega T_{\lambda_i}(\omega,\cdot)T_{\mu_k}(\omega,\cdot)$ is symmetric in the two lists. The weights agree, as $c(\mu^\rho)=c(\mu)$:
\[
 \operatorname{wt}'(o,i)=-(-h_i)-c(\lambda_i)=\operatorname{wt}(o,i),\qquad \operatorname{wt}'(o',k)=-h'_k-c(\mu^\rho_k)=\operatorname{wt}(o',k).
\]
With $\varphi(p)=\rho(p)+(0,1)$,
\[
 \begin{gathered}y'_o=(0,1)=\varphi(0,0),\qquad y'_{(i,l)}=(0,1)+y_l=\varphi(\rho(y_l)),\\ y'_{o'}=(0,0)=\varphi(0,1),\qquad y'_{(k,l)'}=\rho(y_l)=\varphi((0,1)+y_l),\end{gathered}
\]
so $y'=\varphi\circ y$. As $\rho(\varphi(p))=p-(0,1)$, Lemma~\ref{pt:lem:flatconv} gives $F^\rho(Q;y')=F(Q;y-(0,1))=F(Q;y)$ for every tensor $Q$ on these legs. So the value systems $F^\rho(\cdot;y')$ and $F(\cdot;y)$ coincide, and the regularized values of $(T,\operatorname{wt})$ and $(T',\operatorname{wt}')$ agree; $T=0$ if and only if $T'=0$, and both sides subtract $\log|A|$.

(c) $|\rho(p)|=|p|$ and $|tp|=t|p|$; dilation and reflection act on the positions and commute. $Y_{\lambda^\rho}$ is $Y_\lambda$ with the positions $\rho\circ y$ (the leg $*$ stays at $0$), so
\[
 \mathcal W_F(Y_{\lambda^\rho},0)=\mathcal W_{F^\rho}(Y_\lambda,0),\qquad c(\lambda^\rho)=c(\lambda).
\]
If $F$ is homogeneous, $F(Q;ty)=tF(Q;y)$ for all $Q$; all weights of $Y_\lambda$ vanish, so every term of the supremum defining $\mathcal W_F(Y_{\lambda^{[t]}},0)$ is $t$ times the corresponding term for $Y_\lambda$, and $\mathcal W_F(Y_{\lambda^{[t]}},0)=t\,\mathcal W_F(Y_\lambda,0)$; with $c(\lambda^{[t]})=t\,c(\lambda)$ this gives $s_F(\lambda^{[t]})=t\,s_F(\lambda)$. The positions of chain lists and base lists lie on the first axis, which $\rho$ fixes.
\end{proof}

\begin{definition}\label{ex2:def:cov}
Let $\gamma$ be a planar list on $A$, $n\in\N$ and $\delta,h\in\R$; $[n]=\{0,\dots,n-1\}$, and $s_i:[n]\to[n+1]\setminus\{i\}$ is the increasing bijection $(i\in[n+1])$. The \emph{list with one missing word} $M_n(\gamma;\delta,h)$ is the planar list on $A$ with the legs $\iota$, $\theta$ and $(p,l)$ $(p\in[n]$, $l\in L_\gamma)$, the alphabets $X_\iota=[n+1]$, $X_\theta=A^{[n+1]}$, $X_{(p,l)}=X_l$, the positions $y_\iota=0$, $y_\theta=(0,h)$, $y_{(p,l)}=y_l-(0,\delta)$, the centering $n\,c(\gamma)$ and the entries
\[
 T(\omega,z)=\mathbf 1\bigl[z_\theta(z_\iota)=\omega\bigr]\prod_{p\in[n]}T_\gamma\bigl(z_\theta(s_{z_\iota}(p)),(z_{(p,l)})_{l\in L_\gamma}\bigr).
\]
Let $F$ be a homogeneous flat, $I\subset\N$ finite, $x$ a chain depending on $I$ with $\sigma_x>0$, $b\in\R$, $\varepsilon\in(0,1]$, $\Xi\in\N$ and $j\ge|I|$. Put $n_\Xi=\lfloor e^{\Xi^2\sigma_x^2/2-\Xi b}/\Xi\rfloor$ $(\Xi\ge1)$, $n_0=0$, $\mu=M_{n_\Xi}\bigl(\lambda^{I,j}(x)^{[\Xi(1+\varepsilon)]};1,\varepsilon\bigr)$, and let the \emph{covector list} $\kappa^F_{x,b}(\varepsilon,\Xi,j)$ be $\mu$ with the centering $c(\mu)+s_F(\mu)$.
\end{definition}

\begin{lemma}\label{ex2:lem:cov}
In Definition~\ref{ex2:def:cov}, $\kappa=\kappa^F_{x,b}(\varepsilon,\Xi,j)$ satisfies $T_\kappa\ne0$, $s_F(\kappa^{[t]})=0$ $(t\ge0)$ and $r(\kappa)\le1+2\Xi\alpha_je_x$, $e_x=\max(E(x)\cup\{0\})$.
\end{lemma}

\begin{proof}
Let $\omega\in A_j$, and let $z$ have $z_\iota=0$, $z_\theta=(\omega,\dots,\omega)$, $z_{(p,*)}=\omega$ and $z_{(p,e)}=x(e)(\omega)$ $(e\in E(x))$. Every factor $T_{\lambda^{I,j}(x)}(\omega,(z_{(p,l)})_l)$ equals $1$, so $T_\kappa(\omega,z)=1$. As $Y_\kappa=Y_\mu$,
\[
 s_F(\kappa)=\mathcal W_F(Y_\mu,0)-c(\mu)-s_F(\mu)=0,
\]
and $s_F(\kappa^{[t]})=t\,s_F(\kappa)=0$ by Lemma~\ref{ex2:lem:refl}(c).

The positions of $\kappa$ are $0$, $(0,\varepsilon)$ and $(\Xi(1+\varepsilon)\alpha_je,-1)$, $e\in E(x)\cup\{0\}$; as $\varepsilon\le1$, their norms are at most $1+2\Xi\alpha_je_x$.
\end{proof}

\emph{The data.} Let $S=\N^4$ with the points $z=(m,n,\Xi,j)$, let $\mathcal V$ be the set of $X\subseteq S$ with
\[
 \bigl\{m:\{n:\{\Xi:\{j:(m,n,\Xi,j)\in X\}\in\mathcal U\}\in\mathcal U\}\in\mathcal U\bigr\}\in\mathcal U ,
\]
and $j(z)=j$. By induction on the number of coordinates, $\mathcal V$ is an ultrafilter (the sections of $S\setminus X$ are the complements, those of $X\cap X'$ the intersections of the sections of $X$, $X'$), and $j_*\mathcal V=\mathcal U$. Since $\mathcal U$ contains the cofinite sets,
\begin{equation}\label{ex2:eq:Vset}
 X\supseteq\bigl\{z:m\ge m_0,\ n\ge n_0(m),\ \Xi\ge\Xi_0(m,n),\ j\in X_{m,n,\Xi}\bigr\},\ X_{m,n,\Xi}\in\mathcal U\ \Longrightarrow\ X\in\mathcal V .
\end{equation}
 Fix a finite $I$, let $A_z=A_j=\Omega^{\rm bal}_{I,j}$ (nonempty for $j\ge|I|$), $P_I$ the set of pairs $(x,b)$ with $x$ depending on $I$, $\sigma_x>0$ and $b\in\R$, and
\[
 C=R=\{x\in\mathcal C_1:x\text{ depends on }I\}\sqcup P_I .
\]
Put $\pi_c(x)=\pi_r(x)=x$ if $x$ depends on $I$ and $=0$ otherwise; $u(x,b)=(x,-b)$ and $\tau(x,b)=(x,b)$ if $(x,b)\in P_I$, and $u(x,b)=\tau(x,b)=0$ otherwise. For a homogeneous flat $G$ and $z$ with $j\ge|I|$ put
\[
 \ell_G(x,z)=\lambda^{I,j}(x),\qquad \ell_G((x,b),z)=\kappa^G_{x,b}\bigl(\tfrac1{n+1},\Xi,j\bigr)^{[1/(m+1)]},
\]
and $\ell^r(k,z)=\ell_F(k,z)$, $\ell^c(c,z)=\ell_{F^\rho}(c,z)^\rho$ $(c\in C$, $k\in R$; arbitrary planar lists for $j<|I|$). Then $o_c=o_r=0$ and $\ell^c(0,z)=\ell^r(0,z)=\beta_{A_j}$.

\begin{proposition}[Covector lists]\label{ex2:inp:core}
\begin{enumerate}
\item[(S)] Let $G$ be a homogeneous flat, $S'$ a set with an ultrafilter $\mathcal V'$, $A_\sigma$ $(\sigma\in S')$ finite sets, nonempty for $\sigma$ in a set $S'_0\in\mathcal V'$, $C'$ a set, $c_0\in C'$, and $u(c,\sigma)$ $(c\in C'$, $\sigma\in S'_0)$ planar lists on $A_\sigma$ with $u(c_0,\sigma)=\beta_{A_\sigma}$, such that for every $c$ there is $B$ with $r(u(c,\sigma))\le B$ for $\sigma$ in a set in $\mathcal V'$ and, for every $\eta\in(0,1]$, $\mathcal L_G((\beta_{A_\sigma},0),(u(c,\sigma)^{[\eta]},0);(1))\le B$ for $\sigma$ in a set in $\mathcal V'$.

Let $\mathcal V''$ be the ultrafilter of the sets $X\subseteq\N\times S'$ with $\{m:\{\sigma:(m,\sigma)\in X\}\in\mathcal V'\}\in\mathcal U$, and let $N'$ be a tagged rank on $(C',\{*\})$ with
\[
 N'(b,a;m)=\lim_{\mathcal V''}\mathcal L_G\bigl((\beta_{A_\sigma},h'_k)_{k\in\kappa},(u(c_i,\sigma)^{[1/(m'+1)]},h_i)_{i\in\iota};m\bigr)\qquad\bigl((m',\sigma)\in\N\times S'\bigr)
\]
for all tags $b=(*,h'_k)_k$, $a=(c_i,h_i)_i$ and $m$, such that $c\preceq_{N'}c_0$ for all $c\in C'$. Then for finite $\iota,\varrho$, $a\in(C')^\iota$, $v\in\Q^{\varrho\times\iota}$ and $t\ge0$,
\[
 N'\bigl((*,0)^\varrho,(a_i,t)_{i\in\iota}\sqcup(c_0,0)^\varrho;[v\,|\,1_\varrho]\bigr)=(e^t-1)\,N'\bigl((*,0)^\varrho,(a_i,0)_{i\in\iota};v\bigr)+|\varrho| .
\]
\end{enumerate}
\end{proposition}

\begin{proof}Item (S) is Proposition~\ref{sl:prop:S}, proved in \S\ref{sl:sss:sl} from the comparison at two separations (Proposition~\ref{ts:prop:lists}, \S\ref{ts:sss:ts}).\end{proof}
In \cite{abcQ}, (S) is \S\S48.1--48.2 (comparison at two separations and the height identity for shrinking lists). The estimates (I1), (I2) for covector lists are Proposition~\ref{om:prop:core}, proved in \S\ref{om:sss:om} with the calculus of \S\ref{dm:sss:dm}. The Gaussian values of two-column configurations used below are Corollary~\ref{cu:cor:G}, proved in \S\ref{cu:sss:cu} from the one-variable Gaussian law of a realized Euclidean rank (\cite{abcQ}, \S47.2).

\begin{lemma}\label{ex2:lem:gauss}
Let $F$ be a homogeneous flat, $N_0$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$ which satisfies the laws, and $x$ a chain depending on a finite $I$ with $\sigma_x>0$. Then (G1) and (G2) of Proposition~\ref{om:prop:core} hold for $(F,x)$ and for $(F^\rho,x)$.
\end{lemma}

\begin{proof}
For tags $b,a$ on chains depending on $I$ and $j\ge|I|$, \eqref{l2:eq:chainlist} and Lemma~\ref{ex2:lem:refl}(b) for $F^\rho$ (with $(F^\rho)^\rho=F$ and $\lambda^{I,j}(\cdot)^\rho=\lambda^{I,j}(\cdot)$) give
\[
 \mathcal L_F(b^\lambda,a^\lambda;m)=\mathcal N^I_j(b,a;m),\qquad \mathcal L_{F^\rho}(b^\lambda,a^\lambda;m)=\mathcal L_F\bigl((a^\lambda)^-,(b^\lambda)^-;m^{\mathsf T}\bigr)=\mathcal N^I_j(a^-,b^-;m^{\mathsf T}).
\]
The chains $x^{(y)}$ depend on $I$, and $\lambda^{I,j}(0)=\beta_{A_j}$. By the inner limit property the limits in (G1), (G2) exist and equal, for $F$, $N_0((0,0),(x^{(y)},0))$ and $N_0((0,0),((x^{(y)},\beta),(0,0));(1\ 1))$, and for $F^\rho$, $N_0((x^{(y)},0),(0,0))$ and $N_0(((x^{(y)},-\beta),(0,0)),(0,0);(1\ 1)^{\mathsf T})$.

Corollary~\ref{cu:cor:G} gives (G2). For (G1), $x$ is comparable with itself on $I$, and (L-chain) for $x_0=x_1=x$ gives $\xi_1$ with $|\xi_1|^2=\langle x,x\rangle_I=\sigma_x^2$ and a Euclidean $N'$ with, since $x^{(0)}=0$,
\[
 N_0\bigl((0,0),(x^{(y)},0)\bigr)=N'\bigl((0,0),(y\xi_1,0)\bigr)=e^{y^2\sigma_x^2/2}=N'\bigl((y\xi_1,0),(0,0)\bigr)=N_0\bigl((x^{(y)},0),(0,0)\bigr). \qedhere
\]
\end{proof}

\begin{proposition}[List extensions]\label{gp:inp:ext}
Let $F$ be a homogeneous flat and $N_0$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$ which satisfies the laws. Then there is $(S,\mathcal V,j)$ as in Definition~\ref{gp:def:listext} such that $N_0$ has a list extension over $(S,\mathcal V,j)$ for every finite $I\subset\N$.
\end{proposition}

\begin{proof}
Take $(S,\mathcal V,j)$ and, for a finite $I$, $C,R,\pi_c,\pi_r,u,\tau,\ell^c,\ell^r$ as in the data above. Let $S_I=\{z:j\ge|I|\}\in\mathcal V$; all statements below concern $z\in S_I$. For $(x,b)\in P_I$ and a homogeneous flat $G$ write $\kappa^G_z=\kappa^G_{x,b}(\frac1{n+1},\Xi,j)^{[1/(m+1)]}$. By Lemma~\ref{ex2:lem:cov}, Lemma~\ref{ex2:lem:refl}(a),(c) and $F^\rho$ homogeneous,
\begin{equation}\label{ex2:eq:lists}
 T_{\kappa^G_z}\ne0,\qquad s_F(\kappa^F_z)=0=s_{F^\rho}(\kappa^{F^\rho}_z)=s_F\bigl((\kappa^{F^\rho}_z)^\rho\bigr),\qquad r(\kappa^G_z)\le\frac{1+2\Xi\alpha_je_x}{m+1}.
\end{equation}
Since $\alpha_j\to0$, the last bound is at most $2/(m+1)$ for $j\ge j_0(\Xi)$; hence for $\eta>0$ the set $\{z:r(\kappa^G_z)\le\eta\}$ belongs to $\mathcal V$ by \eqref{ex2:eq:Vset}, and so does $\{z:r(\kappa^G_z)\le2\}$.

(X2) holds by definition and Lemma~\ref{ex2:lem:refl}(c). (X3) is \eqref{ex2:eq:lists}.

(X1) The chain lists have radii $\alpha_je_x\to0$ along $\mathcal U$; hence $\lim_{\mathcal V}r(\ell^c(c,z))=\lim_{\mathcal V}r(\ell^r(k,z))=0$ by \eqref{ex2:eq:lists} and Lemma~\ref{ex2:lem:refl}(c). For single values, let $c\in C$, $k\in R$.

If $k\in P_I$, Lemma~\ref{gp:lem:sub} (covectors, $A'$ a point, $\lambda'$ the list without legs with the entry $1$ and $c=0$, and $A_j\times\{\mathrm{pt}\}=A_j$) and \eqref{ex2:eq:lists} replace the target list $\ell^r(k,z)$ by $\beta_{A_j}$ at the factor $e^{4r\log2}\le2^8$ on the set where $r(\ell^r(k,z))\le2$.

If $c\in P_I$, the second inequality of Lemma~\ref{gp:lem:sub} (columns, with the same $A'$, $\lambda'$) and $s_F(\ell^c(c,z))=0$ from \eqref{ex2:eq:lists} replace the column list $\ell^c(c,z)$ by $\beta_{A_j}$ at the factor $e^{4r\log2}\le2^8$ on the set where $r(\ell^c(c,z))\le2$.

The remaining value is $\mathcal L((\lambda^{I,j}(z'),0),(\lambda^{I,j}(x'),0);(1))=\mathcal N^I_j((z',0),(x',0);(1))$ for chains $z',x'$ depending on $I$, which by Lemma~\ref{rl:lem:bound} (with $|\kappa||\iota|=1$, $\alpha_j^2b_j\le2|I|\log2$) is at most $2^{2|I|e_*^2}$, $e_*=\max(e_{z'},e_{x'})$, for $j\ge\max(|I|,1)$. So the single values are at most $2^{16+2|I|e_*^2}$ on a set in $\mathcal V$.

Let $N$ be the tagged rank of Proposition~\ref{gp:prop:limit} for $(\ell^c,\ell^r)$. Applying the same to $F^\rho$ in place of $F$ (homogeneous, $(F^\rho)^\rho=F$), the lists $\ell'^c(k,z)=\ell^r(k,z)^\rho=\ell_{(F^\rho)^\rho}(k,z)^\rho$ and $\ell'^r(c,z)=\ell^c(c,z)^\rho=\ell_{F^\rho}(c,z)$ are the lists of the data for $F^\rho$, with the tagged rank $N^\rho$ on $(R,C)$. By Lemma~\ref{ex2:lem:refl}(b), for tags $b$ on $R$, $a$ on $C$,
\begin{equation}\label{ex2:eq:transp}
 N(b,a;m)=\lim_{\mathcal V}\mathcal L_F\bigl(\ell^r_z(b),\ell'^r_z(a)^\rho;m\bigr)=\lim_{\mathcal V}\mathcal L_{F^\rho}\bigl(\ell'^r_z(a^-),\ell'^c_z(b^-);m^{\mathsf T}\bigr)=N^\rho(a^-,b^-;m^{\mathsf T}).
\end{equation}

(X4), (E3). Let $(x,b)\in P_I$; by Lemma~\ref{ex2:lem:gauss}, (G1), (G2) hold for $(F,x)$ and $(F^\rho,x)$. Let $y\ge0$ and $p>e^{yb}$. The list of $\pi_c(x^{(y)})$ is $\lambda^{I,j}(x^{(y)})$, and the value at $z$ is that of Proposition~\ref{om:prop:core}(I1) with $\varepsilon=\frac1{n+1}$, $\delta=\frac1{m+1}$.

By Proposition~\ref{om:prop:core}(I1), for all $m,n$ and $\Xi\ge\Xi_0(m,n)$ the set of $j$ with value $\le p$ is in $\mathcal U$; so this set of $z$ is in $\mathcal V$ by \eqref{ex2:eq:Vset}, $N((\tau(x,b),0),(\pi_c(x^{(y)}),0))\le p$, and $p\downarrow e^{yb}$ gives the upper bound of (E3).

Let $p<1-\Phi(\sigma_x,b)$, where $1-\Phi(\sigma_x,b)=\Pr(\sigma_xZ<b)>0$. Then $p<(1-\Phi(\sigma_x,b))^{1+1/(n+1)}$ for $n\ge n_0$, and Proposition~\ref{om:prop:core}(I2) gives, for all $m$, $n\ge n_0$ and $\Xi\ge\Xi_0(m,n)$, a set of $j$ in $\mathcal U$ with value $\ge p$; so $N((\tau(x,b),0),(o_c,0))\ge p$, and $p\uparrow1-\Phi(\sigma_x,b)$ gives the lower bound.

(E2). By \eqref{ex2:eq:transp},
\[
 N((\pi_r(x^{(y)}),0),(u(x,b),0))=N^\rho(((x,-b),0),(x^{(y)},0))
\]
and $N((o_r,0),(u(x,b),0))=N^\rho(((x,-b),0),(o,0))$ (heights $0$), and these are the values of (E3) for the data of $F^\rho$ and the pair $(x,-b)$. The above proof for $F^\rho$, with (G1), (G2) for $(F^\rho,x)$, gives $N((\pi_r(x^{(y)}),0),(u(x,b),0))\le e^{-yb}$ and
\[
 N\bigl((o_r,0),(u(x,b),0)\bigr)\ge1-\Phi(\sigma_x,-b)=\Pr(\sigma_xZ<-b)=\Pr(\sigma_xZ\ge b)=\Phi(\sigma_x,b),
\]
since $Z$ and $-Z$ have the same law and $\Pr(\sigma_xZ=b)=0$.

(E4). Let $S'=\N^3$ with the points $\sigma=(n,\Xi,j)$, $\mathcal V'$ the iterated ultrafilter of the last three coordinates (so that $\mathcal V''=\mathcal V$ in (S)), $S'_0=\{\sigma:j\ge|I|\}$, $A_\sigma=A_j$, $C'=\{o\}\sqcup P_I$, $c_0=o$, $u(o,\sigma)=\beta_{A_j}$ and $u((x,b'),\sigma)=\kappa^{F^\rho}_{x,b'}(\frac1{n+1},\Xi,j)^\rho$. With $\psi(o)=o_c$, $\psi((x,b'))=(x,b')=u(x,-b')$,
\[
 u(c,\sigma)^{[1/(m+1)]}=\ell^c(\psi(c),(m,\sigma))\qquad(c\in C'),
\]
by Lemma~\ref{ex2:lem:refl}(c); the target list of $o_r$ is $\beta_{A_j}$. Hence $N'(b,a;m)=N(b^o,\psi(a);m)$, with $b^o$ the tags $b$ with $*$ replaced by $o_r$, is a tagged rank on $(C',\{*\})$ with the limit formula of (S) for $G=F$.

The hypotheses of (S): $r(u(c,\sigma))\le2$ on a set in $\mathcal V'$ by \eqref{ex2:eq:lists}; for $\eta\in(0,1]$, $s_F(u(c,\sigma)^{[\eta]})=0$ and $r(u(c,\sigma)^{[\eta]})\le2$, so Lemma~\ref{gp:lem:sub} (columns, as in (X1)) and Lemma~\ref{rl:lem:bound} for the trivial chain give $\mathcal L((\beta_{A_j},0),(u(c,\sigma)^{[\eta]},0);(1))\le2^8\mathcal N^I_j((0,0),(0,0);(1))\le2^8$.

Finally $c\preceq_{N'}o$: for tags $b$, $a$, $h\in\R$ and $m$, Lemma~\ref{gp:lem:sub} (columns) and \eqref{ex2:eq:lists} give, on a set in $\mathcal V$,
\[
 \mathcal L\bigl(\cdot,\cdot\sqcup(\ell^c(\psi(c),z),h);m\bigr)\le e^{4r(\ell^c(\psi(c),z))\log2}\,\mathcal L\bigl(\cdot,\cdot\sqcup(\beta_{A_j},h);m\bigr),
\]
and $r(\ell^c(\psi(c),z))\to0$ along $\mathcal V$. By (S), for $a\in(C')^\iota$ the identity of (S) holds for $N'$; as $\psi$ maps $C'$ onto $\{o_c\}\cup\{u(x,b):(x,b)\in P_I\}$, this is (E4).

(E5). The proof of (E4) for $F^\rho$ in place of $F$ gives (E4) for $N^\rho$: for $a\in R^\iota$ with each $a_i$ equal to $o_r$ or to $(x,b')=\tau(x,b')$, $(x,b')\in P_I$,
\[
 N^\rho\bigl((o_c,0)^\varrho,(a_i,t)_i\sqcup(o_r,0)^\varrho;[v\,|\,1_\varrho]\bigr)=(e^t-1)\,N^\rho\bigl((o_c,0)^\varrho,(a_i,0)_i;v\bigr)+|\varrho| .
\]
By \eqref{ex2:eq:transp}, $N^\rho(b',a';m')=N(a'^-,b'^-;m'^{\mathsf T})$, and $[v\,|\,1_\varrho]^{\mathsf T}=\left[\begin{smallmatrix}v^{\mathsf T}\\1_\varrho\end{smallmatrix}\right]$; with $\kappa=\iota$, $b_k=a_k$ and $v^{\mathsf T}\in\Q^{\kappa\times\varrho}$ in place of $v$ this is (E5).
\end{proof}


\begin{proof}[Proof of Proposition~\ref{rl:inp:prod}]
Let $(S,\mathcal V,j)$ be given by Proposition~\ref{gp:inp:ext} (with Proposition~\ref{ex2:inp:core}), and for finite disjoint $I,I'$ let $A=(C_A,R_A,\ell^c_A,\ell^r_A,\dots)$, $B=(C_B,R_B,\ell^c_B,\ell^r_B,\dots)$ be list extensions for $I$, $I'$ over $(S,\mathcal V,j)$, with the tagged ranks $N_A$, $N_B$ of Proposition~\ref{gp:prop:limit}.

\emph{$A$ is an extension of $N_0$ for $I$.} $N_A$ has height scaling. (E1): for tags $b,a$ on chains depending on $I$, by (X2), the identity $\mathcal N^I_j(b,a;m)=\mathcal L(b^\lambda,a^\lambda;m)$ $(j\ge|I|)$, $j_*\mathcal V=\mathcal U$ and the inner limit property, $N_A(\pi_rb,\pi_ca;m)=\lim_{\mathcal V}\mathcal N^I_{j(\sigma)}(b,a;m)=\lim_{j\to\mathcal U}\mathcal N^I_j(b,a;m)=N_0(b,a;m)$. (E2), (E3): the inequalities after $\preceq$ are (X4).

For $u(x,\beta)\preceq_{N_A}o_c$: by (X2), $\ell^c(o_c,\sigma)=\lambda^{I,j(\sigma)}(0)=\beta_{A_\sigma}$; for tags $b,a$ on $C_A,R_A$, $h\in\R$ and $m$, Lemma~\ref{gp:lem:sub} (columns, $A'$ a point, $\lambda'$ the list with no legs, entry $1$ and $c=0$) and (X3) give, on a set in $\mathcal V$,
\[
 \mathcal L\bigl(\ell^r_\sigma(b),\ell^c_\sigma(a)\sqcup(\ell^c(u(x,\beta),\sigma),h);m\bigr)\le e^{4r_\sigma\log2}\mathcal L\bigl(\ell^r_\sigma(b),\ell^c_\sigma(a)\sqcup(\beta_{A_\sigma},h);m\bigr),
\]
$r_\sigma=r(\ell^c(u(x,\beta),\sigma))\to0$; in the limit $N_A(b,a\sqcup(u(x,\beta),h);m)\le N_A(b,a\sqcup(o_c,h);m)$. For $\tau(x,\beta)\preceq_{N_A}o_r$: by (X2), $\ell^r(o_r,\sigma)=\beta_{A_\sigma}$, and for $m\in\Q^{(\kappa\sqcup\{*\})\times\iota}$ the first inequality of Lemma~\ref{gp:lem:sub} (covectors, $A'$ a point, the same $\lambda'$) and $s_F(\ell^r(\tau(x,\beta),\sigma))\le0$ from (X3) give, on a set in $\mathcal V$,
\[
 \mathcal L\bigl(\ell^r_\sigma(b)\sqcup(\ell^r(\tau(x,\beta),\sigma),h),\ell^c_\sigma(a);m\bigr)\le e^{4r'_\sigma\log2}\mathcal L\bigl(\ell^r_\sigma(b)\sqcup(\beta_{A_\sigma},h),\ell^c_\sigma(a);m\bigr),
\]
$r'_\sigma=r(\ell^r(\tau(x,\beta),\sigma))\to0$; in the limit $N_A(b\sqcup(\tau(x,\beta),h),a;m)\le N_A(b\sqcup(o_r,h),a;m)$. (E4), (E5) are (X4). So $A$ is an extension; the same argument with $I'$ in place of $I$ shows that $B$ is an extension.

\emph{The product rank.} The product lists $\ell^c_A(c,\sigma)\times\ell^c_B(c',\sigma)$, $\ell^r_A(k,\sigma)\times\ell^r_B(k',\sigma)$ on $A_\sigma\times B_\sigma$ (where $B_\sigma=\Omega^{\rm bal}_{I',j(\sigma)}$) satisfy the hypotheses of Proposition~\ref{gp:prop:limit} for $C_A\times C_B$, $R_A\times R_B$: the radius of a product is the larger radius, and by Lemma~\ref{gp:lem:prodlaw} (one covector, one column) the single values are at most the products of those of the factors.

Let $N$ be the resulting tagged rank; it has height scaling. (P1): the lists of $b_k\cdot b'_{k'}$ are the products of the lists of $b_k$, $b'_{k'}$, so by Lemma~\ref{gp:lem:prodlaw}, with $R_\sigma\to0$ along $\mathcal V$,
\[
 N\bigl(b\cdot b',a\cdot a';m\otimes m'\bigr)=\lim_{\mathcal V}\mathcal L\bigl(\ell^r_\sigma(b),\ell^c_\sigma(a);m\bigr)\mathcal L\bigl(\ell^r_\sigma(b'),\ell^c_\sigma(a');m'\bigr)=N_A(b,a;m)\,N_B(b',a';m').
\]
(P2): for tags $b,a$ on pairs $(x,x')$ with $x$ depending on $I$, $x'$ on $I'$, (X2) shows that the lists of $(\pi^A_r\times\pi^B_r)b$, $(\pi^A_c\times\pi^B_c)a$ at $\sigma$ are the products $\lambda^{I,j(\sigma)}(\cdot)\times\lambda^{I',j(\sigma)}(\cdot)$, whose value is $\mathcal Q_{j(\sigma)}(b,a;m)$.

By Proposition~\ref{l2:inp:cover} and the inner limit property, as in the proof of Proposition~\ref{l2:prop:add}, $\lim_{j\to\mathcal U}\mathcal Q_j(b,a;m)=N_0(\Sigma b,\Sigma a;m)$; with $j_*\mathcal V=\mathcal U$ this is $N((\pi^A_r\times\pi^B_r)b,(\pi^A_c\times\pi^B_c)a;m)$. (P3): let $x$ depend on $I$, $\sigma_x>0$, and $u'\in C_B$.

For tags $b,a$ on $R_A\times R_B$, $C_A\times C_B$ and $h,m$, Lemma~\ref{gp:lem:sub} (columns, $\mu=\ell^c_A(u_A(x,\beta),\sigma)$, $\lambda'=\ell^c_B(u',\sigma)$) and (X3) give
\[
 \mathcal L\bigl(\cdot,\cdot\sqcup(\mu\times\lambda',h);m\bigr)\le e^{4r(\mu)\log2}\mathcal L\bigl(\cdot,\cdot\sqcup(\beta_{A_\sigma}\times\lambda',h);m\bigr)
\]
on a set in $\mathcal V$, and $\beta_{A_\sigma}\times\lambda'$ is the list of $(o^A_c,u')$; in the limit, $(u_A(x,\beta),u')\preceq_N(o^A_c,u')$. For the covectors, the first inequality of Lemma~\ref{gp:lem:sub} with $\mu=\ell^r_A(\tau_A(x,\beta),\sigma)$, $\lambda'=\ell^r_B(\tau',\sigma)$ and $s_F(\mu)\le0$ from (X3) gives $\mathcal L(\cdot\sqcup(\mu\times\lambda',h),\cdot;m)\le e^{4r(\mu)\log2}\mathcal L(\cdot\sqcup(\beta_{A_\sigma}\times\lambda',h),\cdot;m)$ on a set in $\mathcal V$; $\beta_{A_\sigma}\times\lambda'$ is the list of $(o^A_r,\tau')$, and in the limit $(\tau_A(x,\beta),\tau')\preceq_N(o^A_r,\tau')$.

For $x$ depending on $I'$, compose all lists of the tags with the exchange $\gamma:B_\sigma\times A_\sigma\to A_\sigma\times B_\sigma$; this does not change the tensors $T(b,a;m)$ (their entries are sums over the words) and turns $\lambda\times\mu$ into $(\mu\times\lambda)$ up to the order of the factors, so the same argument applies to the second factor. Hence $(A,B,N)$ are product data for $(N_0,I,I')$.
\end{proof}


\begin{proposition}[Tagged rank of a flat]\label{rl:prop:rank}
For every flat $F$ there is a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with height scaling and the inner limit property for $F$.
\end{proposition}

\begin{proof}
Let $N_I$ be as in Proposition~\ref{rl:prop:level}. For tags $b,a$ on $\mathcal C_1$ there is a finite $I_0$ such that all their chains depend on $I_0$, hence on every finite $J\supseteq I_0$ (Lemma~\ref{md:lem:points}(1), whose proof applies to $\Omega_1$). For such $J$, $\psi_J$ fixes these chains, so $N_J(b,a;m)=\lim_{j\to\mathcal U}\mathcal N^J_j(b,a;m)$, and by Lemma~\ref{rl:lem:coord}
\[
 N_J(b,a;m)=N_{I_0}(b,a;m)\qquad(J\supseteq I_0).
\]
Put $N(b,a;m)=N_{I_0}(b,a;m)$; for two choices $I_0,I'_0$ both values equal $N_{I_0\cup I'_0}(b,a;m)$. Each of (N1)--(N5) involves finitely many values of $N$; for a finite $J$ containing the sets $I_0$ of all of them these values are values of $N_J$, which satisfies (N1)--(N5). Finally, if the chains of $b,a$ depend on $I$, then $I_0=I$ is admissible and $N(b,a;m)=N_I(b,a;m)=\lim_{j\to\mathcal U}\mathcal N^I_j(b,a;m)$.
\end{proof}

\emph{The outer limit.}

\begin{lemma}\label{rl:lem:deg}
Let $m\ge0$ and let $f:\R\to[0,m]$ be measurable. Suppose
\[
 \int_{-\infty}^0(m-f(\beta))\,d\beta<\infty,\qquad
 \int_\R e^{a\beta}f(\beta)\,d\beta<\infty\quad(a>0).
\]
Put
\[
 V(a)=a\int_\R e^{a\beta}f(\beta)\,d\beta\quad(a>0),\qquad
 g=f-m\mathbf 1_{(-\infty,0)}.
\]
Then $g\in L^1(\R)$ and, with $\log0=0$,
\[
 \lim_{L\to\infty}mL\bigl(\log V(1/L)-\log m\bigr)=\int_\R g(\beta)\,d\beta .
\]
\end{lemma}

\begin{proof}
If $m=0$, then $f=g=0$ and $V\equiv0$. Suppose $m>0$. For $0<a\le1$,
\[
 |g(\beta)|,\ |e^{a\beta}g(\beta)|\le
 G(\beta):=\begin{cases}
 m-f(\beta),&\beta<0,\\
 e^\beta f(\beta),&\beta\ge0.
 \end{cases}
\]
The hypotheses give $G\in L^1(\R)$. Since $\int_{-\infty}^0 ae^{a\beta}\,d\beta=1$,
\[
 V(a)=m+aD(a),\qquad
 D(a)=\int_\R e^{a\beta}g(\beta)\,d\beta
 \xrightarrow[a\downarrow0]{} D_0:=\int_\R g(\beta)\,d\beta
\]
by dominated convergence. Thus
\[
 t_L:=\frac{D(1/L)}{mL}\longrightarrow0,\qquad
 V(1/L)=m(1+t_L)>0\quad(L\text{ sufficiently large}).
\]
Extending $\psi(t)=\log(1+t)/t$ continuously by $\psi(0)=1$, we obtain
\[
 mL\bigl(\log V(1/L)-\log m\bigr)=mL\log(1+t_L)=D(1/L)\,\psi(t_L)\longrightarrow D_0 .
\]
\end{proof}

\begin{proposition}\label{rl:prop:outer}
Let $\mathcal M$ be a filtered space over $\Q$, $\widetilde F$ a map from $\mathcal C_1$ to the points of $\mathcal M$ satisfying (PM2), $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$, and $\mathfrak s=(v,x,\beta)$ an admissible configuration with $v\in\Z^{\rho\times\kappa}$ and all $x_i$ depending on a finite $I$, such that the conclusion of (G3) holds for $\mathfrak s$ and every $a>0$. Then
\[
 \lim_{L\to\infty}|\rho|L\bigl(\log V_{\mathfrak s}(1/L)-\log|\rho|\bigr)=J_{\widetilde F}(\mathfrak s).
\]
\end{proposition}

\begin{proof}
We apply Lemma~\ref{rl:lem:deg} with $m=|\rho|$, $f=f_{\mathfrak s}$ and $V=V_{\mathfrak s}$; then $\int_\R g=J_{\widetilde F}(\mathfrak s)$ by the definition of $J_{\widetilde F}$. The steps of a point decrease, so $S^{\widetilde F}_{\mathfrak s}(\beta)$ decreases in $\beta$ and $f_{\mathfrak s}$ is nonincreasing (Lemma~\ref{c0:lem:lambda}(2)), hence measurable; $0\le f_{\mathfrak s}\le\lambda(W^\rho)=|\rho|$ by Lemma~\ref{c0:lem:lambda}(1), (5) and $\lambda(W)=1$.

For every $j\in\rho$ choose $c(j)\in\kappa$ with $v_{\cdot c(j)}=e_j$. Then
\[
 \bigoplus_{j\in\rho}\widetilde F(x_{c(j)})_{\beta-\beta_{c(j)}}\subseteq S^{\widetilde F}_{\mathfrak s}(\beta),
\]
and by Lemma~\ref{c0:lem:lambda}(3), (5) and the proof of Lemma~\ref{md:lem:pmbase}(1), which uses only (PM2),
\[
 0\le|\rho|-f_{\mathfrak s}(\beta)\le\sum_{j\in\rho}\Bigl(1-\lambda\bigl(\widetilde F(x_{c(j)})_{\beta-\beta_{c(j)}}\bigr)\Bigr)=\sum_{j\in\rho}\Pr\bigl(\|x_{c(j)}\|_IZ<\beta-\beta_{c(j)}\bigr).
\]
Each term is integrable on $(-\infty,0)$: for $\sigma>0$, $\int_{-\infty}^0\Pr(\sigma Z<\beta-c)\,d\beta=\mathbb E\max(-c-\sigma Z,0)<\infty$ (Tonelli), and for $\sigma=0$ the term is $\mathbf 1_{\beta>c}$. The remaining hypotheses of Lemma~\ref{rl:lem:deg} are the conclusion of (G3).
\end{proof}

\emph{The inner limit.}

\begin{lemma}\label{rl:lem:transport}
Let $F$ be a tensor valuation on $P$, $T\ne0$ a tensor on $V$ with positions $y$ and weights $\operatorname{wt}$, and $S\subseteq V$, $M$, $c_v$ as in \eqref{pt:eq:common}. For $q\in V$ let $T^{(q)}$ have the alphabet $X_q\times M$ at $q$ and $X_v$ at $v\ne q$, $T^{(q)}(x,m)=T(x)\mathbf 1[c_u(x_u)=m\ (u\in S)]$, with the weights $\operatorname{wt}(q,x_q)$ on $(x_q,m)$. Then
\[
 \mathcal W_F(T^{(q)},\operatorname{wt};y)\le\mathcal W_F(T,\operatorname{wt};y)+\bigl(g_F(y|_{S\cup\{q\}})-g_F(y|_S)\bigr)\log|M| .
\]
\end{lemma}

\begin{proof}
$(T^{(q)})^{\otimes n}$ is the tensor $(T^{\otimes n})^{(q)}$ for the indices $c_v^{\otimes n}:X_v^n\to M^n$. A type $\tau'$ of $T^{(q)}$ determines a type $\tau$ of $T$ (forget the $M$-components at $q$) with the same weight, and $(T^{(q)})^{(n,\tau')}$ is a restriction of $(T^{(n,\tau)})^{(q)}$. The indices satisfy \eqref{pt:eq:common} on the support of $T^{(n,\tau)}$.

Summing out the free letters $m_v$ $(v\ne q)$ maps the tensor $(T^{(n,\tau)})^{S\to q}$ of Proposition~\ref{pt:prop:upper} to $|M|^{n(|V|-1)}(T^{(n,\tau)})^{(q)}$. By Lemma~\ref{pt:lem:basic}(b) and Proposition~\ref{pt:prop:upper},
\[
 F\bigl((T^{(q)})^{(n,\tau')};y\bigr)\le F\bigl(T^{(n,\tau)};y\bigr)+n\bigl(g_F(y|_{S\cup\{q\}})-g_F(y|_S)\bigr)\log|M| .
\]
Add $\langle\operatorname{wt},\tau\rangle$, divide by $n$ and take the supremum.
\end{proof}

\begin{proposition}[Inner limit]\label{rl:prop:inner}
Let $F$ be a homogeneous flat and $N$ a tagged rank on $(\mathcal C_1,\mathcal C_1)$ with the inner limit property for $F$ which satisfies (L-chain). Let $I\subset\N$, $E\subset(0,\infty)$ be finite, $\mathfrak s=(v,x,\beta)$ an admissible configuration with $v\in\Z^{\rho\times\kappa}$, $\rho\ne\varnothing$, $x\in\mathcal C_{I,E}^\kappa$, and $L>0$. Then $V_{\mathfrak s}(1/L)>0$ and
\[
 \lim_{j\to\mathcal U}\Bigl(\mathcal W_{F(\cdot;y_{E,j,L})}\bigl(T_{\mathfrak s,j},\operatorname{wt}_{\mathfrak s,j}\bigr)-Lb_j\Bigr)=L\log V_{\mathfrak s}(1/L).
\]
\end{proposition}

\begin{proof}
\emph{Positivity.} Let $a\ge0$, $r\in\rho$ and $c\in\kappa$ with $v_{\cdot c}=e_r$. By (N3) for the covector $r$ (the target tags are all $(0,0)$) and (N2) for the column $c$, $V_{\mathfrak s}(a)\ge N((0,0),(x_c^{(a)},a\beta_c))$. As $x_c$ is comparable with itself on $I$ and $(0,0)=(x_c^{(0)},0)$, (L-chain) gives $\xi\in\R^q$ with $|\xi|^2=\|x_c\|_I^2$ and a Euclidean $N'$ with
\[
 N\bigl((0,0),(x_c^{(a)},a\beta_c)\bigr)=N'\bigl((0,0),(a\xi,a\beta_c)\bigr)=e^{a\beta_c}N'\bigl((0,0),(a\xi,0)\bigr)=e^{a\beta_c+a^2\|x_c\|_I^2/2}>0 .
\]

Fix $j\ge|I|$, write $A=A_j$, $e_*=\max(E\cup\{0\})$, $y=y_{E,j,L}$, and let $T'$ be the tagged tensor $T^{\rm tag}_j$ for the target tags $(0,0)^\rho$, the column tags $(x_i,\beta_i)_{i\in\kappa}$ and $m=v$, but with the positions $y'$: $(0,L)$ at $o'$ and $(r,*)'$, and $y^{\rm tag}$ at all other legs; $\operatorname{wt}'=\operatorname{wt}^{\rm tag}$.

Since $E(0)=\varnothing$ and $c_j(0)=0$, the target side consists of $o'$ and $(r,*)'$, with weight $0$. Let $\pi:V^{\rm tag}\to V_E$ map $o,(i,*)$ to $0$, $o',(r,*)'$ to $1$ and $(i,e)$ to $e$; this is possible as $E(x_i)\subseteq E$, and $y'=y\circ\pi$. All tensors below are nonzero, since $v\ne0$ ($\mathfrak s$ is admissible and $\rho\ne\varnothing$).

\emph{Lower bound.} Replacing the alphabet $A_{I,j}$ of $T_{\mathfrak s,j}$ by $\kappa\times\mathcal S_I^{2^j}$ at the legs $0$ and $e\in E$ and by $\rho\times\mathcal S_I^{2^j}$ at the leg $1$ does not change the regularized value (Lemma~\ref{lc:lem:reg}(c) for the restriction and for the inclusion, which preserve the weights); we use these alphabets.

Let $f_0(i,\bot(\omega))$ be the letter of $T'_\pi$ at $0$ with $i$ at $o$, $\omega$ at $(i,*)$ and $\varnothing$ at $(i',*)$, $i'\ne i$; $f_1(r,\bot(\omega))$ likewise at $1$; and $f_e(i,Y)$ the letter at $e$ with $Y$ at $(i,e)$ if $e\in E(x_i)$ and $\varnothing$ at the other legs $(i',e)$; extend $f_u$ to the alphabets above, $f_0(i,\cdot)$ with $i$ at $o$.

With $A_u(x',x)=\mathbf 1[x'=f_u(x)]$, $(\otimes_uA_u)T_{\mathfrak s,j}=T'_\pi$, as $f(z_{r,i,\omega})$ is the grouping of $z^{\rm tag}_{r,i,\omega}$ and both families of words are injectively indexed by $(r,i,\omega)$. The weights agree: $\operatorname{wt}'_\pi(0,f_0(i,\cdot))=\beta_i-c_j(x_i)=\operatorname{wt}_{\mathfrak s,j}(0,(i,\cdot))$, and both vanish elsewhere. By Lemma~\ref{lc:lem:reg}(c) and Lemma~\ref{rl:lem:group},
\[
 \mathcal W_F(T',\operatorname{wt}';y')=\mathcal W_F(T'_\pi,\operatorname{wt}'_\pi;y)\le\mathcal W_F(T_{\mathfrak s,j},\operatorname{wt}_{\mathfrak s,j};y).
\]

\emph{Upper bound.} For every $i\in\kappa$ and $e\in E\setminus E(x_i)$ add a leg $(i,e)^\sharp$ with one letter at the position $(e\alpha_j,0)$; by Lemma~\ref{pt:lem:basic}(d), applied to every $T'^{(n,\tau)}$ (at a one-letter leg the type is determined and the weight is $0$), the regularized value does not change. Then apply Lemma~\ref{rl:lem:transport} successively, once for every such $(i,e)$, with $q=(i,e)^\sharp$:
\begin{enumerate}
\item[(a)] if $e<\max E(x_i)$, let $e'=\min\{e''\in E(x_i):e''>e\}$; then $x_i(e)=x_i(e')$, as $[e,e')\cap E(x_i)=\varnothing$. Take $S=\{(i,*),(i,e')\}$, $M=\mathcal S_I^{2^j}\sqcup\{\varnothing\}$, $c_{(i,*)}(\omega)=x_i(e)(\omega)$, $c_{(i,e')}(Y)=Y$, $c(\varnothing)=\varnothing$.

On a word $z^{\rm tag}_{r,i',\omega}$ both indices are $x_i(e)(\omega)$ if $i'=i$ and $\varnothing$ otherwise. The positions $(0,0)$, $(e\alpha_j,0)$, $(e'\alpha_j,0)$ are collinear with the second between the others, so $g_F(y|_{S\cup\{q\}})=g_F(y|_S)$ (Theorem~\ref{pt:thm:diag}) and the transport is free;
\item[(b)] if $e>\max(E(x_i)\cup\{0\})$, then $x_i(e)(\omega)=Y_\top=(\Omega_I,\dots,\Omega_I)$. Take $S=\{(i,*)\}$, $M=\{Y_\top,\varnothing\}$, $c_{(i,*)}(\omega)=Y_\top$, $c(\varnothing)=\varnothing$; by Theorem~\ref{pt:thm:diag} the increase is at most $e\alpha_j\log2\le e_*\alpha_j\log2$.
\end{enumerate}
The result $T^\sharp$ is the tagged sum over $(r,i',\omega)$ in which $(i,e)^\sharp$ carries $x_i(e)(\omega)$ if $i'=i$ and $\varnothing$ otherwise, with $\operatorname{wt}^\sharp=\operatorname{wt}'$ on the old legs and $0$ on the new ones, and
\[
 \mathcal W_F(T^\sharp,\operatorname{wt}^\sharp;y^\sharp)\le\mathcal W_F(T',\operatorname{wt}';y')+|\kappa|\,|E|\,e_*\alpha_j\log2 .
\]
Extend $\pi$ by $(i,e)^\sharp\mapsto e$. At $e\in E$ the letter of $T^\sharp_\pi$ on the word of $(r,i',\omega)$ has the component $x_{i'}(e)(\omega)\in\mathcal S_I^{2^j}$ at the leg $(i',e)$ or $(i',e)^\sharp$ and $\varnothing$ at all other components.

Let $g_e$ send a letter with exactly one component $Y\ne\varnothing$, at a leg indexed by $i'$, to $(i',Y)$; let $g_0$ send a letter at $0$ with $i$ at $o$ and $\omega\ne\varnothing$ at $(i,*)$ to $(i,\bot(\omega))$, and $g_1$ likewise at $1$; extend arbitrarily, keeping the first component $i$ at $0$.

Then
\[
 (\otimes_u\mathbf 1[\cdot=g_u(\cdot)])T^\sharp_\pi=T_{\mathfrak s,j},
\]
and the weights at $0$ agree ($\beta_i-c_j(x_i)$ on both sides), the others vanish. By Lemmas~\ref{lc:lem:reg}(c) and~\ref{rl:lem:group},
\[
 0\le\mathcal W_F(T_{\mathfrak s,j},\operatorname{wt}_{\mathfrak s,j};y)-\mathcal W_F(T',\operatorname{wt}';y')\le\delta_j=|\kappa|\,|E|\,e_*\alpha_j\log2 .
\]

\emph{Dilation.} For $\xi>0$, $E(\xi x)=\xi E(x)$, $(\xi x)(\xi e)(\omega)=x(e)(\omega)$ and $c_j(\xi x)=\xi c_j(x)$ (substitution $t=\xi t'$). Hence $T'$ is, up to renaming the legs $(i,e)\mapsto(i,e/L)$, the tagged tensor $T^{\rm tag}_j(b,a;v)$ of $b=(0,0)^\rho$, $a=(x_i^{(1/L)},\beta_i/L)_i$, with the positions $y^{\rm tag}=L^{-1}y'$ and the weights $\operatorname{wt}^{\rm tag}=L^{-1}\operatorname{wt}'$.

As $F$ is homogeneous, $F(S;L^{-1}y')=L^{-1}F(S;y')$, so $P_n$ and $\mathcal W$ scale by $L^{-1}$ and
\[
 \mathcal W_F(T',\operatorname{wt}';y')-Lb_j=L\log\mathcal N^I_j\bigl((0,0)^\rho,(x_i^{(1/L)},\beta_i/L)_i;v\bigr).
\]
The chains $x_i^{(1/L)}$ depend on $I$, so by the inner limit property the right side tends to $L\log V_{\mathfrak s}(1/L)$ along $\mathcal U$, the limit being positive. Since $\alpha_j\to0$, $\delta_j\to0$, and $\{j:j\ge|I|\}\in\mathcal U$; the claim follows.
\end{proof}

\emph{The reduction.}

\begin{proof}[Proof of Proposition~\ref{pm:inp:real}]
Let $F$ be a homogeneous flat. By Proposition~\ref{rl:prop:rank} there is a tagged rank $N$ on $(\mathcal C_1,\mathcal C_1)$ with height scaling and the inner limit property for $F$; by Lemma~\ref{lw:lem:move} and Proposition~\ref{rl:inp:laws} it satisfies the laws, and by Proposition~\ref{rl:inp:real} it has a realization.

Proposition~\ref{rl:inp:gauss}, for a realization $\mathcal R$ of $N$, gives $\mathcal M=\mathcal M_N$ and $\widetilde F$ (Corollary~\ref{gl:cor:laws}) with (G1)--(G3), (G1) being Proposition~\ref{pa:prop:G1}. By Proposition~\ref{rl:inp:prod} (with Proposition~\ref{ex2:inp:core}) there are product data for $(N,I,I')$ for all finite disjoint $I,I'$; so (G2) gives (PM4), and with (G1), $\widetilde F$ satisfies (PM1)--(PM4).

\emph{The limit formula.} Let $I\subset\N$, $E\subset(0,\infty)$ be finite, $\mathfrak s=(v,x,\beta)$ admissible with $v\in\Z^{\rho\times\kappa}$ and $x\in\mathcal C_{I,E}^\kappa$, and $\varepsilon>0$. If $\rho=\varnothing$, then $\Lambda_{\mathfrak s}(j,L)=0$ for all $j,L$, and $S^{\widetilde F}_{\mathfrak s}(b)\subseteq W^\varnothing=0$, so $J_{\widetilde F}(\mathfrak s)=0$; take $L_0=1$.

Let $\rho\ne\varnothing$. Product data for $(N,I,\varnothing)$ contain an extension of $N$ for $I$, so the conclusion of (G3) holds for $\mathfrak s$ and all $a>0$, and Proposition~\ref{rl:prop:outer} (with (PM2) from (G1)) gives $L_0\ge1$ such that
\[
 \bigl|\ell_L-J_{\widetilde F}(\mathfrak s)\bigr|<\varepsilon/2,\qquad \ell_L=|\rho|L\bigl(\log V_{\mathfrak s}(1/L)-\log|\rho|\bigr)\qquad(L\ge L_0).
\]
Fix an integer $L\ge L_0$. The set of inner indices in $\mathcal U$ may depend on $L$. By Proposition~\ref{rl:prop:inner} ((L-chain) holds by Proposition~\ref{rl:inp:laws}), $V_{\mathfrak s}(1/L)>0$ and
\[
 \Lambda_{\mathfrak s}(j,L)=|\rho|\Bigl(\mathcal W_{F(\cdot;y_{E,j,L})}\bigl(T_{\mathfrak s,j},\operatorname{wt}_{\mathfrak s,j}\bigr)-Lb_j\Bigr)-|\rho|L\log|\rho|\longrightarrow|\rho|L\log V_{\mathfrak s}(1/L)-|\rho|L\log|\rho|=\ell_L
\]
along $\mathcal U$. By this convergence and the triangle inequality,
\[
 \begin{aligned}
 A_L&:=\{j:|\Lambda_{\mathfrak s}(j,L)-\ell_L|<\varepsilon/2\}\in\mathcal U,\\
 A_L&\subseteq\{j:|\Lambda_{\mathfrak s}(j,L)-J_{\widetilde F}(\mathfrak s)|<\varepsilon\}.
 \end{aligned}
\]
The latter set belongs to $\mathcal U$ for each $L\ge L_0$, as required in Proposition~\ref{pm:inp:real}.
\end{proof}

\section{Realized ranks and Gaussian laws}\label{nf:heading246}
\sectionopening{In this section, we describe subspaces by generators and relations. This presentation allows us to compare cuts and to compute the Gaussian laws of the realized points. We begin in \S\ref{rq:sss:rq} with realized ranks: presented subspaces, domination, cuts and intervals.}

\subsection{Realized ranks: presented subspaces, domination, cuts and intervals}\label{rq:sss:rq}
We collect the calculus of a realization of a tagged rank (Definition~\ref{rl:def:realrank}) used for the Gaussian realization of Proposition~\ref{rl:inp:gauss} and for the two-column values of Corollary~\ref{cu:cor:G}: the calculus of relative lengths without the finiteness axiom (C7) (Lemma~\ref{rq:lem:rel}), the subspaces presented by finitely many tags and the agreement of two realizations on them and on their limits (Lemma~\ref{rq:lem:pres}, Proposition~\ref{rq:prop:agree}), invariance under a common height shift (Lemma~\ref{rq:lem:shift}), the consequences of one-tag domination (Lemma~\ref{rq:lem:dom}), greatest lower bounds (Lemma~\ref{rq:lem:glb}), the cuts of a realization (Definition~\ref{rq:def:cut}, Proposition~\ref{rq:prop:cut}) and the length category of an interval (Proposition~\ref{rq:prop:interval}).

The interpolation and splitting for realized Euclidean ranks are \S\ref{ip:sss:ip}. We use Definitions~\ref{c0:def:lencat}, \ref{rl:def:rank}, \ref{rl:def:realrank} and the notation $[v\,|\,w]$, $\left[\begin{smallmatrix}v\\ w\end{smallmatrix}\right]$, $\operatorname{diag}(v,v')$ of \S\ref{md:sss:realfproof}. In \cite{abcQ} this is \S\S46.2--46.3 and the cuts of \S44.4.

\emph{Notation.} Let $N$ be a tagged rank on $(C,R)$ and $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N$. For finite sets $\iota,\kappa,\nu$, $a\in\operatorname{Tag}(C)^\iota$, $b\in\operatorname{Tag}(R)^\kappa$, $q\in\Q^{\nu\times\iota}$ and $p\in\Q^{\kappa\times\nu}$ put
\[
 q_*U(a)=\sum_{i\in\iota}q_{\cdot i}U(a_i)\in\mathcal D(\nu),\qquad p^*K(b)=\bigcap_{k\in\kappa}p_{k\cdot}^{-1}K(b_k)\in\mathcal D(\nu),
\]
so that Definition~\ref{rl:def:realrank} reads $\operatorname{rel}(q_*U(a),p^*K(b))=N(b,a;pq)$. Put $H(a)=\sum_iU(a_i)$ and $L(b)=\bigcap_kK(b_k)$ in $\mathcal D(\{1\})$ ($H(\varnothing)=0$, $L(\varnothing)=W$), let $E_{\kappa\iota}\in\Q^{\kappa\times\iota}$ have all entries $1$, and for $X\in\mathcal D(\{1\})$ and finite $\mu$ let $X^\mu=\{w\in W^\mu:w_j\in X\ (j\in\mu)\}=\bigcap_jr_j^{-1}X\in\mathcal D(\mu)$, $r_j$ the $j$-th coordinate.

For $A,B\in\mathcal D(\mu)$ put $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)\in[0,\infty]$. Sums in $[0,\infty]$ follow $x+\infty=\infty$.

\emph{Main statements.} The results used later are Proposition~\ref{rq:prop:agree} (agreement), Lemma~\ref{rq:lem:shift} (height shift), Lemma~\ref{rq:lem:dom} (domination), Proposition~\ref{rq:prop:cut} (cuts) and Proposition~\ref{rq:prop:interval} (intervals). All of them are proved in this subsection.

\emph{Relative lattices.}

\begin{definition}\label{rq:def:rellat}
A \emph{relative lattice} is a modular lattice $(\mathfrak L,\vee,\wedge)$ with a function $\operatorname{rel}:\mathfrak L\times\mathfrak L\to[0,\infty]$ such that for $A,B,C\in\mathfrak L$:
\begin{enumerate}
\item[(R1)] $A\le B\Rightarrow\operatorname{rel}(A,B)=0$;\quad (R2) $\operatorname{rel}(A,A\wedge B)=\operatorname{rel}(A,B)$;\quad (R3) $\operatorname{rel}(A\vee B,B)=\operatorname{rel}(A,B)$;
\item[(R4)] $C\le B\le A\Rightarrow\operatorname{rel}(A,C)=\operatorname{rel}(A,B)+\operatorname{rel}(B,C)$.
\end{enumerate}
It is \emph{strict} if (R5) $\operatorname{rel}(A,B)=0\Rightarrow A\le B$. The \emph{opposite} relative lattice is $\mathfrak L^{\rm op}$ (the same set with the reversed order, so $\vee$ and $\wedge$ are exchanged) with $\operatorname{rel}^{\rm op}(A,B)=\operatorname{rel}(B,A)$.
\end{definition}

The opposite is a relative lattice: modularity is self-dual, (R1), (R4), (R5) are symmetric, and (R2) for $\operatorname{rel}^{\rm op}$ is $\operatorname{rel}(A\vee B,A)=\operatorname{rel}(B,A)$, which is (R3), and conversely. For a realization, each $\mathcal D(\iota)$ with $+$, $\cap$ is a strict relative lattice: it is a lattice by (C1), modular as a lattice of submodules ($X\subseteq Z\Rightarrow X+(Y\cap Z)=(X+Y)\cap Z$), (R1) and (R5) are (C2), (R2) is (C3), (R3) is (C5) for the identity matrix, (R4) is (C4).

\begin{lemma}\label{rq:lem:rel}
Let $(\mathfrak L,\operatorname{rel})$ be a relative lattice and $A,A',B,B',C,P,P',S,X\in\mathfrak L$.
\begin{enumerate}
\item $A\le A'$, $B'\le B\Rightarrow\operatorname{rel}(A,B)\le\operatorname{rel}(A',B')$; and $\operatorname{rel}(A,C)\le\operatorname{rel}(A,B)+\operatorname{rel}(B,C)$.
\item $B\le C\Rightarrow\operatorname{rel}(A\vee B,C)=\operatorname{rel}(A,C)$;\quad $A\le S\Rightarrow\operatorname{rel}(A,C\wedge S)=\operatorname{rel}(A,C)$.
\item $\operatorname{rel}(X,P\wedge P')=\operatorname{rel}(X,P)+\operatorname{rel}(X\wedge P,P')$.
\item If $B\le A$: $\operatorname{rel}(A\vee X,B\vee X)+\operatorname{rel}(A\wedge X,B\wedge X)=\operatorname{rel}(A,B)$. In general $\operatorname{rel}(A\vee X,B\vee X)\le\operatorname{rel}(A,B)$ and $\operatorname{rel}(A\wedge X,B\wedge X)\le\operatorname{rel}(A,B)$.
\item $\operatorname{rel}(A\vee A',B\vee B')+\operatorname{rel}(A\wedge A',B\wedge B')\le\operatorname{rel}(A,B)+\operatorname{rel}(A',B')$. Hence for finite families, $\operatorname{rel}(\bigvee_jA_j,B)\le\sum_j\operatorname{rel}(A_j,B)$ and $\operatorname{rel}(A,\bigwedge_jB_j)\le\sum_j\operatorname{rel}(A,B_j)$ (when $\mathfrak L$ has a least, resp.\ greatest, element for empty families).
\item If $\mathfrak L$ is strict and $\operatorname{rel}(A\vee B,C)\le\operatorname{rel}(B,C)<\infty$, then $A\le B\vee C$.
\item $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$ is an extended pseudometric, $\operatorname d(A\vee X,A'\vee X)\le\operatorname d(A,A')$, $\operatorname d(A\wedge X,A'\wedge X)\le\operatorname d(A,A')$, and $\operatorname{rel}(A,B)\le\operatorname d(A,A')+\operatorname{rel}(A',B')+\operatorname d(B,B')$.
\end{enumerate}
For a realization and $t\in\Q^{\kappa\times\iota}$, $A,B\in\mathcal D(\iota)$, $Y,Y'\in\mathcal D(\kappa)$: $\operatorname{rel}(tA,tB)\le\operatorname{rel}(A,B)$ and $\operatorname{rel}(t^{-1}Y,t^{-1}Y')\le\operatorname{rel}(Y,Y')$; hence
\[
 \operatorname d(tA,tB)\le\operatorname d(A,B),\qquad \operatorname d(t^{-1}Y,t^{-1}Y')\le\operatorname d(Y,Y').
\]
\end{lemma}

\begin{proof}
(1) Let $A\le A'$. As $C\le A\vee C\le A'\vee C$, (R3), (R4) give $\operatorname{rel}(A',C)=\operatorname{rel}(A'\vee C,A\vee C)+\operatorname{rel}(A\vee C,C)\ge\operatorname{rel}(A,C)$. Let $B'\le B$. As $A\wedge B'\le A\wedge B\le A$, (R2), (R4) give $\operatorname{rel}(A,B')=\operatorname{rel}(A,A\wedge B)+\operatorname{rel}(A\wedge B,A\wedge B')\ge\operatorname{rel}(A,B)$. For the triangle inequality, by monotonicity, (R4) for $B\wedge C\le B\le A\vee B$, (R3) and (R2),
\[
 \operatorname{rel}(A,C)\le\operatorname{rel}(A\vee B,B\wedge C)=\operatorname{rel}(A\vee B,B)+\operatorname{rel}(B,B\wedge C)=\operatorname{rel}(A,B)+\operatorname{rel}(B,C).
\]
(2) $\operatorname{rel}(A\vee B,C)=\operatorname{rel}(A\vee B\vee C,C)=\operatorname{rel}(A\vee C,C)=\operatorname{rel}(A,C)$ by (R3); $\operatorname{rel}(A,C\wedge S)=\operatorname{rel}(A,A\wedge C\wedge S)=\operatorname{rel}(A,A\wedge C)=\operatorname{rel}(A,C)$ by (R2).

(3) By (R2), (R4) for $X\wedge P\wedge P'\le X\wedge P\le X$, and (R2) for the pair $(X\wedge P,P')$:
$\operatorname{rel}(X,P\wedge P')=\operatorname{rel}(X,X\wedge P\wedge P')=\operatorname{rel}(X,X\wedge P)+\operatorname{rel}(X\wedge P,X\wedge P\wedge P')=\operatorname{rel}(X,P)+\operatorname{rel}(X\wedge P,P')$.

(4) Let $B\le A$. By (2), (R2) and modularity, $\operatorname{rel}(A\vee X,B\vee X)=\operatorname{rel}(A,B\vee X)=\operatorname{rel}(A,A\wedge(B\vee X))=\operatorname{rel}(A,B\vee(A\wedge X))$. By (2) and (R3),
\[
 \operatorname{rel}(A\wedge X,B\wedge X)=\operatorname{rel}(A\wedge X,B)=\operatorname{rel}(B\vee(A\wedge X),B).
\]

As $B\le B\vee(A\wedge X)\le A$, (R4) gives the identity. In general, $\operatorname{rel}(A\vee X,B\vee X)=\operatorname{rel}(A,B\vee X)\le\operatorname{rel}(A,B)$ by (2), (1); and with $B_1=A\wedge B\le A$, $\operatorname{rel}(A\wedge X,B\wedge X)=\operatorname{rel}(A\wedge X,B_1\wedge X)\le\operatorname{rel}(A,B_1)=\operatorname{rel}(A,B)$ by (R2) and the identity.

(5) First let $B\le A$, $B'\le A'$. By (R4) for $B\vee B'\le A\vee B'\le A\vee A'$ and for $B\wedge B'\le A\wedge B'\le A\wedge A'$, and by (4) for $(A,B,X=B')$ and $(A',B',X=A)$,
\[
 \begin{aligned}
 &\operatorname{rel}(A\vee A',B\vee B')+\operatorname{rel}(A\wedge A',B\wedge B')\\
 &=\bigl[\operatorname{rel}(A\vee B',B\vee B')+\operatorname{rel}(A\wedge B',B\wedge B')\bigr]\\
 &\quad+\bigl[\operatorname{rel}(A'\vee A,B'\vee A)+\operatorname{rel}(A'\wedge A,B'\wedge A)\bigr]=\operatorname{rel}(A,B)+\operatorname{rel}(A',B').
 \end{aligned}
\]
In general apply this to $(A\vee B,B)$, $(A'\vee B',B')$, use $\operatorname{rel}(A\vee B,B)=\operatorname{rel}(A,B)$ and monotonicity (1) in the first argument. The finite versions follow by induction on the number of members: for the empty family, $\operatorname{rel}(0,B)=0=\operatorname{rel}(A,\top)$ by (R1); and the inequality just proved with $(A',B')=(A_n,B)$, resp.\ $(A',B')=(A,B_n)$, and $\operatorname{rel}\ge0$ give
\[
 \operatorname{rel}(A\vee A_n,B)\le\operatorname{rel}(A,B)+\operatorname{rel}(A_n,B),\qquad \operatorname{rel}(A,B\wedge B_n)\le\operatorname{rel}(A,B)+\operatorname{rel}(A,B_n),
\]
which, applied with $A=\bigvee_{j<n}A_j$, resp.\ $B=\bigwedge_{j<n}B_j$, and the induction hypothesis, give the step from $n$ to $n+1$ members.

(6) By (R3), (R4) for $C\le B\vee C\le A\vee B\vee C$ and (R3), $\operatorname{rel}(A\vee B,C)=\operatorname{rel}(A\vee B\vee C,B\vee C)+\operatorname{rel}(B,C)$. Cancelling the finite term, $\operatorname{rel}(A\vee B\vee C,B\vee C)=0$, so $A\le B\vee C$ by (R5).

(7) By (1) and (4) applied in both orders; the last inequality is the triangle inequality twice.

For a realization: by (C5) with $B'=tB$, (R3) and (1) (as $B\subseteq t^{-1}tB$),
\[
 \operatorname{rel}(tA,tB)=\operatorname{rel}(tA+tB,tB)=\operatorname{rel}(A,t^{-1}tB)\le\operatorname{rel}(A,B).
\]
By (C3), (C5), $tt^{-1}Y\subseteq Y$ and (1),
$\operatorname{rel}(t^{-1}Y,t^{-1}Y')=\operatorname{rel}(t^{-1}Y,t^{-1}(Y\cap Y'))=\operatorname{rel}(tt^{-1}Y+Y\cap Y',Y\cap Y')\le\operatorname{rel}(Y,Y\cap Y')=\operatorname{rel}(Y,Y')$.
\end{proof}

\begin{lemma}\label{rq:lem:one}
For finite families $a$, $b$ and tags $a_0$, $b_0$: $\operatorname{rel}(H(a),L(b))=N(b,a;E_{\kappa\iota})$ and $\operatorname{rel}(U(a_0),K(b_0))=N(b_0,a_0)$.
\end{lemma}

\begin{proof}
Take $\nu=\{1\}$, $q=E_{\{1\}\iota}$, $p=E_{\kappa\{1\}}$ in Definition~\ref{rl:def:realrank}: $q_*U(a)=\sum_iU(a_i)=H(a)$, $p^*K(b)=\bigcap_kK(b_k)=L(b)$ and $(pq)_{ki}=1\cdot1=1$, i.e.\ $pq=E_{\kappa\iota}$; hence $\operatorname{rel}(H(a),L(b))=N(b,a;E_{\kappa\iota})$. For $\iota=\kappa=\{1\}$, $a=(a_0)$, $b=(b_0)$: $H(a)=U(a_0)$, $L(b)=K(b_0)$, $E_{\{1\}\{1\}}=(1)$, so $\operatorname{rel}(U(a_0),K(b_0))=N((b_0),(a_0);(1))=N(b_0,a_0)$.
\end{proof}

\emph{Presented subspaces and agreement.}

\begin{definition}\label{rq:def:pres}
Fix a finite family $b^\circ\in\operatorname{Tag}(R)^{\kappa^\circ}$ and put $L=L(b^\circ)$. \emph{Data} of arity $\mu$ are $\pi=(a,b,q,p,m)$ with finite $\iota,\kappa,\nu$, $a\in\operatorname{Tag}(C)^\iota$, $b\in\operatorname{Tag}(R)^\kappa$, $q\in\Q^{\nu\times\iota}$, $p\in\Q^{\kappa\times\nu}$, $m\in\Q^{\mu\times\nu}$. The \emph{presented subspace} of $\pi$ in $\mathcal R$ is
\[
 P_\pi=mX_\pi+L^\mu\in\mathcal D(\mu),\qquad X_\pi=q_*U(a)\cap p^*K(b)\in\mathcal D(\nu).
\]
For data $\pi$ put $b^\circ_\mu=(b^\circ_k)_{(j,k)\in\mu\times\kappa^\circ}$ and $M_\pi\in\Q^{(\mu\times\kappa^\circ)\times\nu}$, $(M_\pi)_{(j,k),l}=m_{jl}$. For $h\in\R$, $\pi+h$ denotes the data with $a$, $b$ replaced by $a+h$, $b+h$ (and then $L(b^\circ+h)$ in place of $L$).
\end{definition}

\begin{lemma}\label{rq:lem:pres}
Let $b^\circ$ be fixed and $\pi,\pi_1,\pi_2$ data.
\begin{enumerate}
\item If $\pi_1,\pi_2$ have arity $\mu$ and $t\in\Q^{\mu'\times\mu}$, there are data $\pi_1\oplus\pi_2$ and $t\pi_1$, depending only on $(\pi_1,\pi_2,t,b^\circ)$, with $P_{\pi_1\oplus\pi_2}=P_{\pi_1}+P_{\pi_2}$ and $P_{t\pi_1}=tP_{\pi_1}+L^{\mu'}$.

If $\pi_1$ has arity $\mu$, $\pi_2$ arity $\mu'$ and $t\in\Q^{\mu'\times\mu}$, there are data $\pi_1\cap_t\pi_2$, depending only on $(\pi_1,\pi_2,t,b^\circ)$, with $P_{\pi_1\cap_t\pi_2}=P_{\pi_1}\cap t^{-1}P_{\pi_2}$; with $t=1$, $P_{\pi_1}\cap P_{\pi_2}$ is presented.
\item $\operatorname{rel}(P_\pi,L^\mu)=N\bigl(b\sqcup b^\circ_\mu,a;\left[\begin{smallmatrix}pq\\ M_\pi q\end{smallmatrix}\right]\bigr)-N(b,a;pq)\in[0,\infty)$.
\item If $\pi_1,\pi_2$ have arity $\mu$, then
\[
 \operatorname{rel}(P_{\pi_1},P_{\pi_2})=\operatorname{rel}(P_{\pi_1\oplus\pi_2},L^\mu)-\operatorname{rel}(P_{\pi_2},L^\mu)\in[0,\infty).
\]
\end{enumerate}
In particular $\operatorname{rel}(P_{\pi_1},P_{\pi_2})$ is a difference of two sums of values of $N$ determined by $(\pi_1,\pi_2,b^\circ)$, and if $N$ has height scaling, $\operatorname{rel}(P_{\pi_1+h},P_{\pi_2+h})=\operatorname{rel}(P_{\pi_1},P_{\pi_2})$ for $h\in\R$.
\end{lemma}

\begin{proof}
(1) Let $\pi_s=(a^s,b^s,q^s,p^s,m^s)$ on $\iota_s,\kappa_s,\nu_s$ ($s=1,2$). For $a=a^1\sqcup a^2$, $b=b^1\sqcup b^2$, $q=\operatorname{diag}(q^1,q^2)$, $p=\operatorname{diag}(p^1,p^2)$, the column $q_{\cdot i}$ $(i\in\iota_1)$ is $(q^1_{\cdot i},0)$ and the covector $p_{k\cdot}$ $(k\in\kappa_1)$ is $(p^1_{k\cdot},0)$, so
\[
 \begin{gathered}
 q_*U(a)=q^1_*U(a^1)\oplus q^2_*U(a^2),\quad p^*K(b)=p^{1*}K(b^1)\oplus p^{2*}K(b^2),\\
 X:=q_*U(a)\cap p^*K(b)=X_{\pi_1}\oplus X_{\pi_2}.
 \end{gathered}
\]
With $\pi_1\oplus\pi_2=(a,b,q,p,[m^1\,|\,m^2])$,
\[
 P_{\pi_1\oplus\pi_2}=m^1X_{\pi_1}+m^2X_{\pi_2}+L^\mu=P_{\pi_1}+P_{\pi_2}.
\]
As $tL^\mu\subseteq L^{\mu'}$, $t\pi_1=(a^1,b^1,q^1,p^1,tm^1)$ gives $tP_{\pi_1}+L^{\mu'}=tm^1X_{\pi_1}+L^{\mu'}$. For the preimage, with $X=X_{\pi_1}\oplus X_{\pi_2}$ as above and $g=[tm^1\,|\,-m^2]\in\Q^{\mu'\times(\nu_1\sqcup\nu_2)}$,
\[
 P_{\pi_1}\cap t^{-1}P_{\pi_2}=[m^1\,|\,0]\bigl(X\cap g^{-1}L^{\mu'}\bigr)+L^\mu .
\]
Indeed, if $x=m^1y+l$ with $y\in X_{\pi_1}$, $l\in L^\mu$ and $tx=m^2y'+l'$ with $y'\in X_{\pi_2}$, $l'\in L^{\mu'}$, then $g(y,y')=l'-tl\in L^{\mu'}$; conversely, for $(y,y')\in X$ with $g(y,y')\in L^{\mu'}$ and $l\in L^\mu$, $t(m^1y+l)=m^2y'+g(y,y')+tl\in P_{\pi_2}$. Further $g^{-1}L^{\mu'}=G^*K(b^\circ_{\mu'})$ with $G_{(j,k)\cdot}=g_{j\cdot}$, so $X\cap g^{-1}L^{\mu'}=q_*U(a)\cap\left[\begin{smallmatrix}p\\ G\end{smallmatrix}\right]^*K(b\sqcup b^\circ_{\mu'})$ and $\pi_1\cap_t\pi_2=(a,b\sqcup b^\circ_{\mu'},q,\left[\begin{smallmatrix}p\\ G\end{smallmatrix}\right],[m^1\,|\,0])$.

(2) By (C5), $\operatorname{rel}(mX_\pi+L^\mu,L^\mu)=\operatorname{rel}(X_\pi,m^{-1}L^\mu)$, and $m^{-1}L^\mu=\{x:\sum_lm_{jl}x_l\in K(b^\circ_k)\ \forall j,k\}=M_\pi^*K(b^\circ_\mu)$. By Lemma~\ref{rq:lem:rel}(3) with $X=q_*U(a)$, $P=p^*K(b)$, $P'=M_\pi^*K(b^\circ_\mu)$, and $P\cap P'=\left[\begin{smallmatrix}p\\ M_\pi\end{smallmatrix}\right]^*K(b\sqcup b^\circ_\mu)$,
\[
 N\bigl(b\sqcup b^\circ_\mu,a;\left[\begin{smallmatrix}pq\\ M_\pi q\end{smallmatrix}\right]\bigr)=\operatorname{rel}(q_*U(a),P\cap P')=N(b,a;pq)+\operatorname{rel}(X_\pi,P').
\]
All values of $N$ are finite, which gives (2).

(3) As $L^\mu\subseteq P_{\pi_2}\subseteq P_{\pi_1}+P_{\pi_2}$, (C4) and (R3) give $\operatorname{rel}(P_{\pi_1}+P_{\pi_2},L^\mu)=\operatorname{rel}(P_{\pi_1},P_{\pi_2})+\operatorname{rel}(P_{\pi_2},L^\mu)$, all terms finite by (2).

For the last assertion, $\pi_1\oplus\pi_2$, $b^\circ_\mu$ and $M_\pi$ commute with $\pi\mapsto\pi+h$, $b^\circ\mapsto b^\circ+h$, and $N(b+h,a+h;m)=e^he^{-h}N(b,a;m)$ by (N5).
\end{proof}

\begin{proposition}[Agreement]\label{rq:prop:agree}
Let $N,N'$ be tagged ranks on $(C,R)$, let $\mathcal R$, $\mathcal R'$ be realizations of $N$, $N'$, and fix $b^\circ$. For $A\in\mathcal D(\mu)$, $A'\in\mathcal D'(\mu)$ write $A\approx A'$ if there are data $\pi_n$ of arity $\mu$ with $\operatorname d(P_{\pi_n},A)\to0$ and $\operatorname d'(P'_{\pi_n},A')\to0$ ($P'_\pi$ the presented subspace of $\pi$ in $\mathcal R'$). Then:
\begin{enumerate}
\item $P_\pi\approx P'_\pi$ for all data $\pi$; if $A\approx A'$, then $L^\mu\subseteq A$ and $L'^\mu\subseteq A'$, $L'=\bigcap_kK'(b^\circ_k)$.
\item If $A\approx A'$, $B\approx B'$ (arity $\mu$), $t\in\Q^{\mu'\times\mu}$ and $D\approx D'$ (arity $\mu'$), then $A+B\approx A'+B'$, $A\cap B\approx A'\cap B'$, $tA+L^{\mu'}\approx tA'+L'^{\mu'}$ and $A\cap t^{-1}D\approx A'\cap t^{-1}D'$. If $A_n\approx A'_n$, $\operatorname d(A_n,A)\to0$ and $\operatorname d'(A'_n,A')\to0$, then $A\approx A'$.
\item If $A\approx A'$ and $B\approx B'$ (arity $\mu$), then $\operatorname{rel}(A,B)<\infty$; if moreover $c\ge0$ and $N'(b,a;m)=c\,N(b,a;m)$ for all $b,a,m$, then $\operatorname{rel}'(A',B')=c\operatorname{rel}(A,B)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Take $\pi_n=\pi$. If $\operatorname d(P_{\pi_n},A)\to0$, then
\[
 \operatorname{rel}(L^\mu,A)\le\operatorname{rel}(L^\mu,P_{\pi_n})+\operatorname{rel}(P_{\pi_n},A)=\operatorname{rel}(P_{\pi_n},A)\to0,
\]
so $L^\mu\subseteq A$ by (C2).

(2) Let $\pi_n$, $\pi'_n$, $\pi''_n$ realize $A\approx A'$, $B\approx B'$, $D\approx D'$. By Lemma~\ref{rq:lem:rel}(7) and its last assertion, $\operatorname d(P_{\pi_n}+P_{\pi'_n},A+B)\le\operatorname d(P_{\pi_n},A)+\operatorname d(P_{\pi'_n},B)$, $\operatorname d(tP_{\pi_n}+L^{\mu'},tA+L^{\mu'})\le\operatorname d(P_{\pi_n},A)$, $\operatorname d(P_{\pi_n}\cap t^{-1}P_{\pi''_n},A\cap t^{-1}D)\le\operatorname d(P_{\pi_n},A)+\operatorname d(P_{\pi''_n},D)$, and likewise in $\mathcal R'$; by Lemma~\ref{rq:lem:pres}(1) the data $\pi_n\oplus\pi'_n$, $t\pi_n$, $\pi_n\cap_t\pi''_n$ realize the assertions ($A\cap B$ is the case $t=1$).

For limits choose $\pi_n$ with $\operatorname d(P_{\pi_n},A_n)<1/n$ and $\operatorname d'(P'_{\pi_n},A'_n)<1/n$.

(3) For data $\pi_1,\pi_2$ of arity $\mu$, Lemma~\ref{rq:lem:pres}(2), (3) in $\mathcal R$ and in $\mathcal R'$ give finiteness and, if $N'=cN$,
\[
 \operatorname{rel}'(P'_{\pi_1},P'_{\pi_2})=c\operatorname{rel}(P_{\pi_1},P_{\pi_2})<\infty.
\]
Let $\pi_n$, $\pi'_n$ realize $A\approx A'$, $B\approx B'$, and $\delta_n=\operatorname d(P_{\pi_n},A)+\operatorname d(P_{\pi'_n},B)$, finite for $n\ge n_0$, $\delta_n\to0$. By Lemma~\ref{rq:lem:rel}(7),
\[
 \operatorname{rel}(A,B)\le\delta_n+\operatorname{rel}(P_{\pi_n},P_{\pi'_n})<\infty,\qquad \operatorname{rel}(P_{\pi_n},P_{\pi'_n})\le\delta_n+\operatorname{rel}(A,B),
\]
so $\operatorname{rel}(P_{\pi_n},P_{\pi'_n})\to\operatorname{rel}(A,B)$; likewise $\operatorname{rel}'(P'_{\pi_n},P'_{\pi'_n})\to\operatorname{rel}'(A',B')$. Hence, if $N'=cN$,
\[
 \operatorname{rel}'(A',B')=\lim c\operatorname{rel}(P_{\pi_n},P_{\pi'_n})=c\operatorname{rel}(A,B).
\]
\end{proof}

In particular, for two realizations of one tagged rank ($c=1$) the relative lengths of corresponding expressions built from finitely many tags by $+$, $\cap$, rational images (followed by $+L^{\mu'}$), preimages and limits agree; and for a tagged rank with height scaling, the realization $U(\cdot+t)$, $K$ is a realization of $e^tN$, so the relative lengths of the shifted expressions are multiplied by $e^t$.

\begin{lemma}[Common height shift]\label{rq:lem:shift}
Let $N$ have height scaling, $h\in\R$, $u_0,u_1,u\in\operatorname{Tag}(C)$, $k\in\operatorname{Tag}(R)$, $b\in\operatorname{Tag}(R)^\kappa$ and $a\in\operatorname{Tag}(C)^\iota$.
\begin{enumerate}
\item If $b_i\le k$ for some $i$, then $\operatorname{rel}\bigl((U(u_0+h)+L(b+h))\cap(U(u_1+h)+L(b+h)),\,U(u+h)+K(k+h)\bigr)$ does not depend on $h$.
\item If $u\le a_i$ for some $i$ and $k_0,k_1\in\operatorname{Tag}(R)$, then $\operatorname{rel}\bigl(K(k+h)\cap U(u+h),\,(K(k_0+h)\cap H(a+h))+(K(k_1+h)\cap H(a+h))\bigr)$ does not depend on $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write
\[
 L=L(b),\qquad A=(U(u_0)+L)\cap(U(u_1)+L),\qquad S=U(u_0)+U(u).
\]
Then
\[
 A\subseteq S+L,\qquad U(u)\subseteq S,\qquad L\subseteq K(b_i)\subseteq K(k).
\]
By Lemma~\ref{rq:lem:rel}(2) and modularity (twice),
\[
 \operatorname{rel}(A,U(u)+K(k))=\operatorname{rel}\bigl(A,(U(u)+K(k))\cap(S+L)\bigr)=\operatorname{rel}\bigl(A,(U(u)+L)+((S\cap K(k))+L)\bigr).
\]
With $b^\circ=b$, the spaces $U(u_s)+L$, $U(u)+L$ and $(S\cap K(k))+L$ are presented (data $((u_s),\varnothing,(1),\varnothing,(1))$, $((u),\varnothing,(1),\varnothing,(1))$, $((u_0,u),(k),E_{\{1\}\{1,2\}},(1),(1))$), so both arguments are presented by Lemma~\ref{rq:lem:pres}(1), by data $\pi_1,\pi_2$ independent of $h$; the same computation with all tags shifted by $h$ (note $b_i+h\le k+h$) presents them by $\pi_1+h$, $\pi_2+h$. Lemma~\ref{rq:lem:pres} gives the claim.

(2) Put $S=H(a)$, $L=K(k_0)$, $A=U(u)\cap K(k)\subseteq S$ (as $U(u)\subseteq U(a_i)$) and $D=(K(k_0)\cap S)+(K(k_1)\cap S)\subseteq S$. As $L\cap S\subseteq D$, Lemma~\ref{rq:lem:rel}(2) and modularity give
\[
 \operatorname{rel}(A+L,D+L)=\operatorname{rel}(A,D+L)=\operatorname{rel}(A,(D+L)\cap S)=\operatorname{rel}(A,D+(L\cap S))=\operatorname{rel}(A,D).
\]
With $b^\circ=(k_0)$, $A+L$ and $D+L=((S\cap K(k_0))+L)+((S\cap K(k_1))+L)$ are presented, and we conclude as in (1).
\end{proof}

\emph{Domination and greatest lower bounds.}

\begin{lemma}[One-tag domination]\label{rq:lem:dom}
Let $c\in\R$. If $u,u_0\in C$ and $u\preceq_Nu_0$, then $U((u,c))\subseteq U((u_0,c))+L(b)$ for every finite family $b$ of target tags. If $\tau,t_0\in R$ and $\tau\preceq_Nt_0$, then $K((t_0,c))\cap H(a)\subseteq K((\tau,c))$ for every finite family $a$ of column tags.
\end{lemma}

\begin{proof}
By Definition~\ref{rl:def:rank} with the family $a=((u_0,c))$ and $m=E_{\kappa\{1,*\}}$, and Lemma~\ref{rq:lem:one},
\[
 \begin{aligned}
 \operatorname{rel}(U((u,c))+U((u_0,c)),L(b))&=N(b,(u_0,c)\sqcup(u,c);E)\\
 &\le N(b,(u_0,c)\sqcup(u_0,c);E)=\operatorname{rel}(U((u_0,c)),L(b))<\infty,
 \end{aligned}
\]
and Lemma~\ref{rq:lem:rel}(6) gives the first claim. By the definition of $\tau\preceq_Nt_0$ (Definition~\ref{rl:def:rank}) with $b=((t_0,c))$, the tag $(\tau,c)$, resp.\ $(t_0,c)$, at the index $*$, and $m=E_{\{1,*\}\iota}$, and by Lemma~\ref{rq:lem:one},
\[
 \begin{aligned}
 \operatorname{rel}\bigl(H(a),K((t_0,c))\cap K((\tau,c))\bigr)&=N((t_0,c)\sqcup(\tau,c),a;E)\\
 &\le N((t_0,c)\sqcup(t_0,c),a;E)=\operatorname{rel}\bigl(H(a),K((t_0,c))\bigr)<\infty,
 \end{aligned}
\]
and by Lemma~\ref{rq:lem:rel}(3) the left side is $\operatorname{rel}(H(a),K((t_0,c)))+\operatorname{rel}(H(a)\cap K((t_0,c)),K((\tau,c)))$; so the last term is $0$ and (C2) gives the second claim.
\end{proof}

\begin{lemma}[Greatest lower bounds]\label{rq:lem:glb}
Let $\mathcal S\subseteq\mathcal D(\iota)$, $B_0\in\mathcal D(\iota)$ with $B_0\subseteq S$ for all $S\in\mathcal S$, and $A_0\in\mathcal S$ with $\operatorname{rel}(A_0,B_0)<\infty$. Then $\mathcal S$ has a greatest lower bound $G$ in $(\mathcal D(\iota),\subseteq)$, and for every $\varepsilon>0$ there is a finite $\mathcal T\subseteq\mathcal S$ with $A_0\in\mathcal T$ and $\operatorname{rel}(\bigcap\mathcal T,G)\le\varepsilon$.
\end{lemma}

\begin{proof}
For finite $\mathcal T\subseteq\mathcal S$ put $D_{\mathcal T}=A_0\cap\bigcap\mathcal T\supseteq B_0$ and let $\mathfrak m=\inf_{\mathcal T}\operatorname{rel}(D_{\mathcal T},B_0)\le\operatorname{rel}(A_0,B_0)<\infty$. Choose finite $\mathcal T_n$ with $\operatorname{rel}(D_{\mathcal T_n},B_0)\le\mathfrak m+1/n$, put $\mathcal T'_n=\mathcal T_1\cup\dots\cup\mathcal T_n$ and $D_n=D_{\mathcal T'_n}$, a decreasing sequence with $\operatorname{rel}(D_1,D_n)\le\operatorname{rel}(D_1,B_0)<\infty$ (Lemma~\ref{rq:lem:rel}(1)) and $\operatorname{rel}(D_n,B_0)\le\mathfrak m+1/n$.

By (C6) there is $G$ with $G\subseteq D_n$ (by (C2)) and $\operatorname{rel}(D_n,G)\to0$. For $S\in\mathcal S$, $B_0\subseteq S\cap D_n=D_{\mathcal T'_n\cup\{S\}}\subseteq D_n$, so by Lemma~\ref{rq:lem:rel}(1), (R2) and (C4),
\[
 \operatorname{rel}(G,S)+\mathfrak m\le\operatorname{rel}(D_n,S\cap D_n)+\operatorname{rel}(S\cap D_n,B_0)=\operatorname{rel}(D_n,B_0)\le\mathfrak m+1/n ;
\]
hence $\operatorname{rel}(G,S)=0$ and $G\subseteq S$. If $X\subseteq S$ for all $S\in\mathcal S$, then $X\subseteq D_n$ and $\operatorname{rel}(X,G)\le\operatorname{rel}(D_n,G)\to0$, so $X\subseteq G$. Take $\mathcal T=\{A_0\}\cup\mathcal T'_n$ with $\operatorname{rel}(D_n,G)\le\varepsilon$.
\end{proof}

\emph{Cuts.}

\begin{definition}\label{rq:def:cut}
Let $k_0\in\operatorname{Tag}(R)$, $\gamma:[0,\infty)\to C$ and $c,b\in\R$. The \emph{cut} $\operatorname{Ct}^{k_0}_\gamma(c,b)\in\mathcal D(\{1\})$ is the greatest lower bound in $(\mathcal D(\{1\}),\subseteq)$ of
\[
 \mathcal S^{k_0}_\gamma(c,b)=\bigl\{U((\gamma(y),c-yb))+K(k_0):y\ge0\bigr\},
\]
and for finite $Y\subseteq[0,\infty)$ put $V_Y(c,b)=\bigcap_{y\in Y}\bigl(U((\gamma(y),c-yb))+K(k_0)\bigr)$ ($V_\varnothing=W$).
\end{definition}

\begin{proposition}[Cuts]\label{rq:prop:cut}
Let $k_0$, $\gamma$ be as in Definition~\ref{rq:def:cut} and $c,b\in\R$.
\begin{enumerate}
\item $\operatorname{Ct}^{k_0}_\gamma(c,b)$ exists, $K(k_0)\subseteq\operatorname{Ct}^{k_0}_\gamma(c,b)\subseteq U((\gamma(y),c-yb))+K(k_0)$ for $y\ge0$, every $X\in\mathcal D(\{1\})$ contained in all members of $\mathcal S^{k_0}_\gamma(c,b)$ is contained in it, and $\operatorname{rel}(\operatorname{Ct}^{k_0}_\gamma(c,b),K(k_0))\le N(k_0,(\gamma(0),c))$.
\item For every $\varepsilon>0$ there is a finite $Y\subseteq[0,\infty)$ with $0\in Y$ and $\operatorname{rel}(V_{Y'}(c,b),\operatorname{Ct}^{k_0}_\gamma(c,b))\le\varepsilon$ for every finite $Y'$ with $Y\subseteq Y'\subseteq[0,\infty)$.
\item $c\le c',\quad b'\le b \Longrightarrow \operatorname{Ct}^{k_0}_\gamma(c,b)\subseteq\operatorname{Ct}^{k_0}_\gamma(c',b')$.
\item If $N$ has height scaling, then for $x\in\operatorname{Tag}(C)$ and $\delta\ge0$, $\operatorname{rel}(U(x+\delta)+K(k_0),U(x)+K(k_0))=(e^\delta-1)N(k_0,x)$, and $\operatorname{Ct}^{k_0}_\gamma(c,b)$ is the greatest lower bound of $\{\operatorname{Ct}^{k_0}_\gamma(c,b'):b'<b\}$.
\item If $\mathcal R'$ is a realization of a tagged rank $N'$ on $(C,R)$, then $\operatorname{Ct}^{k_0}_\gamma(c,b)\approx\operatorname{Ct}'^{k_0}_\gamma(c,b)$ in the sense of Proposition~\ref{rq:prop:agree} with $b^\circ=(k_0)$, $\operatorname{Ct}'$ the cut in $\mathcal R'$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Apply Lemma~\ref{rq:lem:glb} with $B_0=K(k_0)$ and $A_0=U((\gamma(0),c))+K(k_0)$: by (R3) and Lemma~\ref{rq:lem:one},
\[
 \operatorname{rel}(A_0,B_0)=\operatorname{rel}(U((\gamma(0),c)),K(k_0))=N(k_0,(\gamma(0),c))<\infty.
\]
As $K(k_0)$ is a lower bound, $K(k_0)\subseteq\operatorname{Ct}$, and $\operatorname{rel}(\operatorname{Ct},K(k_0))\le\operatorname{rel}(A_0,K(k_0))$ by Lemma~\ref{rq:lem:rel}(1).

(2) Lemma~\ref{rq:lem:glb} gives $\mathcal T\ni A_0$, i.e.\ $Y\ni0$, with $\operatorname{rel}(V_Y,\operatorname{Ct})\le\varepsilon$; for $Y'\supseteq Y$, $V_{Y'}\subseteq V_Y$ and Lemma~\ref{rq:lem:rel}(1) applies.

(3) For $y\ge0$, $(\gamma(y),c-yb)\le(\gamma(y),c'-yb')$, so $\operatorname{Ct}(c,b)\subseteq U((\gamma(y),c-yb))+K(k_0)\subseteq U((\gamma(y),c'-yb'))+K(k_0)$ by monotonicity of $U$, and (1) for $(c',b')$ applies.

(4) As $U(x)\subseteq U(x+\delta)$, (C4), (R3), Lemma~\ref{rq:lem:one} and (N5) give
\[
 e^\delta N(k_0,x)=\operatorname{rel}(U(x+\delta)+K(k_0),K(k_0))=\operatorname{rel}(U(x+\delta)+K(k_0),U(x)+K(k_0))+N(k_0,x).
\]
By (3), $\operatorname{Ct}(c,b)$ is a lower bound of the family. Let $X$ be a lower bound, $y\ge0$ and $x=(\gamma(y),c-yb)$. For $\eta>0$,
\[
 X\subseteq\operatorname{Ct}(c,b-\eta)\subseteq U(x+y\eta)+K(k_0),
\]
so by Lemma~\ref{rq:lem:rel}(1)
\[
 \operatorname{rel}(X,U(x)+K(k_0))\le\operatorname{rel}(U(x+y\eta)+K(k_0),U(x)+K(k_0))=(e^{y\eta}-1)N(k_0,x)\to0\quad(\eta\to0),
\]
hence $X\subseteq U(x)+K(k_0)$ for all $y\ge0$, and $X\subseteq\operatorname{Ct}(c,b)$ by (1).

(5) By (2) in $\mathcal R$ and in $\mathcal R'$ choose finite $Y_n,Y'_n\ni0$ with the bound $1/n$, and let $Z_n=Y_n\cup Y'_n$. With $b^\circ=(k_0)$, $V_{Z_n}$ is presented (a finite intersection of the presented spaces $U((\gamma(y),c-yb))+L$, $L=K(k_0)$, Lemma~\ref{rq:lem:pres}(1)) by data independent of the realization, and $\operatorname d(V_{Z_n},\operatorname{Ct})=\operatorname{rel}(V_{Z_n},\operatorname{Ct})\le1/n$ by (1), (2); likewise in $\mathcal R'$.
\end{proof}

\emph{The length category of an interval.}

\begin{proposition}[Intervals]\label{rq:prop:interval}
Let $B\subseteq A$ in $\mathcal D(\{1\})$ with $r=\operatorname{rel}(A,B)<\infty$. Put $W_{[B,A]}=A/B$, identify $W_{[B,A]}^\iota=A^\iota/B^\iota$, and let
\[
 \mathcal D_{[B,A]}(\iota)=\{S/B^\iota:S\in\mathcal D(\iota),\ B^\iota\subseteq S\subseteq A^\iota\},\qquad \operatorname{rel}_{[B,A]}(S/B^\iota,T/B^\iota)=\operatorname{rel}(S,T).
\]
Then $\mathcal M_{[B,A]}=(W_{[B,A]},\mathcal D_{[B,A]},\operatorname{rel}_{[B,A]})$ is a length category over $\Q$ (Definition~\ref{c0:def:lencat}) with $\lambda(W_{[B,A]})=r$; if $r>0$, the same data with $\operatorname{rel}_{[B,A]}/r$ form a filtered space over $\Q$.

The map $\operatorname{rd}(S)=((S\cap A^\iota)+B^\iota)/B^\iota$ from $\mathcal D(\iota)$ to $\mathcal D_{[B,A]}(\iota)$ is monotone and surjective, and for $S,T\in\mathcal D(\iota)$ with $B^\iota\subseteq S,T\subseteq A^\iota$ and $t\in\Q^{\kappa\times\iota}$, $T'\in\mathcal D(\kappa)$ with $B^\kappa\subseteq T'\subseteq A^\kappa$:
\[
 \begin{gathered}
 \operatorname{rel}_{[B,A]}(\operatorname{rd}S,\operatorname{rd}T)=\operatorname{rel}(S,T),\quad\operatorname{rd}(S+T)=\operatorname{rd}S+\operatorname{rd}T,\quad\operatorname{rd}(S\cap T)=\operatorname{rd}S\cap\operatorname{rd}T,\\
 \operatorname{rd}(A^\iota)=W_{[B,A]}^\iota,\quad\operatorname{rd}(B^\iota)=0,\quad\operatorname{rd}(tS+B^\kappa)=t\operatorname{rd}(S),\quad\operatorname{rd}(A^\iota\cap t^{-1}T')=t^{-1}\operatorname{rd}(T').
 \end{gathered}
\]
\end{proposition}

\begin{proof}
$A$ is a $\Q$-submodule of $W$, $A^\iota,B^\iota\in\mathcal D(\iota)$ by (C1), and $S\mapsto S/B^\iota$ is an inclusion-preserving bijection from the interval $[B^\iota,A^\iota]$ of $\mathcal D(\iota)$ onto $\mathcal D_{[B,A]}(\iota)$ which commutes with $+$ and $\cap$. A matrix $t\in\Q^{\kappa\times\iota}$ maps $A^\iota$ into $A^\kappa$ and $B^\iota$ into $B^\kappa$ and induces $t:A^\iota/B^\iota\to A^\kappa/B^\kappa$ with
\[
 t(S/B^\iota)=(tS+B^\kappa)/B^\kappa,\qquad t^{-1}(T'/B^\kappa)=(A^\iota\cap t^{-1}T')/B^\iota\qquad(tB^\iota\subseteq B^\kappa\subseteq T'),
\]
and $tS+B^\kappa$, $A^\iota\cap t^{-1}T'$ lie in the respective intervals; with $0=B^\iota/B^\iota$ this gives (C1). (C2)--(C4) for $\operatorname{rel}_{[B,A]}$ are those for $\operatorname{rel}$ on the interval. (C5): by (C5), (C3) and $S\subseteq A^\iota$,
\[
 \operatorname{rel}(tS+B^\kappa+T',T')=\operatorname{rel}(tS+T',T')=\operatorname{rel}(S,t^{-1}T')=\operatorname{rel}(S,S\cap t^{-1}T')=\operatorname{rel}(S,A^\iota\cap t^{-1}T').
\]
(C6): for an increasing sequence $S_n$ in $[B^\iota,A^\iota]$ with bounded $\operatorname{rel}(S_n,S_0)$, (C6) in $\mathcal D(\iota)$ gives $G$ with $S_n\subseteq G$ and $\operatorname{rel}(G,S_n)\to0$; then $G'=G\cap A^\iota$ lies in the interval, $S_n\subseteq G'$, and $\operatorname{rel}(G',S_n)\le\operatorname{rel}(G,S_n)$ by (C4) for $S_n\subseteq G'\subseteq G$.

For a decreasing sequence use $G'=G+B^\iota$ and (C4) for $G\subseteq G'\subseteq S_n$. (C7): $\operatorname{rel}_{[B,A]}(W_{[B,A]},0)=\operatorname{rel}(A,B)=r<\infty$. Dividing $\operatorname{rel}$ by $r>0$ preserves (C1)--(C7) and gives $\lambda=1$.

For the map $\operatorname{rd}$: it is monotone, and $\operatorname{rd}(S)=S/B^\iota$ on the interval, so it is surjective and the displayed identities are the formulas above.
\end{proof}


\subsection{Interpolation and splitting for a realized Euclidean rank}\label{ip:sss:ip}
We prove the interpolation and splitting properties of a realization of a Euclidean tagged rank (Definition~\ref{rl:def:euc}) on which the cuts and the Gaussian law of the realized chains rest: interpolation of columns and kernels (Lemma~\ref{ip:lem:conv}), the approximate common subspace (Theorem~\ref{ip:thm:meet}), splitting in two opposite directions and its dual (Theorem~\ref{ip:thm:split}), and the sum of two opposite cuts (Proposition~\ref{ip:prop:op}).

The proofs use an abstract form, interpolation systems (Definition~\ref{ip:def:sys}), which a realization and its opposite both satisfy (Lemma~\ref{ip:lem:sys}); in such a system we prove a merging lemma for increasing lists (Lemma~\ref{ip:lem:merge}), a finite average (Lemma~\ref{ip:lem:avg}) and the abstract forms of the main statements (Propositions~\ref{ip:prop:meetsys} and~\ref{ip:prop:splitsys}).

We use the calculus of \S\ref{rq:sss:rq} (relative lattices, Lemma~\ref{rq:lem:rel}; presented subspaces and height shifts, Lemma~\ref{rq:lem:shift}; cuts, Proposition~\ref{rq:prop:cut}). In \cite{abcQ} this is \S\S46.4--46.5.

\emph{Setting.} Let $q\ge0$, $E=\R^q$, $N'$ a Euclidean tagged rank on $(E,E)$ and $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N'$, with $H(a)$, $L(b)$ as in \S\ref{rq:sss:rq}. Tags are $(\xi,c)\in E\times\R$. For $\theta\in[0,1]$ and tags $a_0=(\xi_0,c_0)$, $a_1=(\xi_1,c_1)$ put $a_\theta=((1-\theta)\xi_0+\theta\xi_1,(1-\theta)c_0+\theta c_1)$, and for $R\in\R$ put $K_R=K((0,-R))$.

\emph{Main statements.} They are proved at the end of this subsection.

\begin{lemma}[Interpolation of columns and kernels]\label{ip:lem:conv}
For $\xi,\zeta\in E$ and $c,d\in\R$,
\[
 \operatorname{rel}(U((\xi,c)),K((\zeta,d)))=e^{c-d+|\xi-\zeta|^2/2}.
\]
For $\theta\in[0,1]$, tags $a_0,a_1$, $b_0,b_1$ and finite families $a$, $b$,
\[
 U(a_\theta)\subseteq U(a_0)+U(a_1)+L(b),\qquad K(b_0)\cap K(b_1)\cap H(a)\subseteq K(b_\theta).
\]
\end{lemma}

\begin{theorem}[Approximate common subspace]\label{ip:thm:meet}
Let $\theta\in[0,1]$, $a_0,a_1$ tags and $b$ a finite family of tags.
\begin{enumerate}
\item $\lim_{R\to\infty}\operatorname{rel}\bigl((U(a_0)+K_R)\cap(U(a_1)+K_R)\cap(U(a_0)+U(a_1)),\ U(a_\theta)+L(b)\bigr)=0$.
\item For every $\varepsilon>0$ there is a finite family $b'$ with $L(b')\subseteq L(b)$ and $\operatorname{rel}\bigl((U(a_0)+L(b'))\cap(U(a_1)+L(b')),\ U(a_\theta)+L(b)\bigr)\le\varepsilon$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Splitting in opposite directions]\label{ip:thm:split}
Let $\xi,\zeta,e\in E$, $c,d,\beta\in\R$ and $a$, $b$ finite families of tags. Then
\[
 \begin{gathered}
 U((\xi,c))+L(b)=\bigl[(U((\xi,c))+L(b))\cap(U((\xi+e,c-\beta))+L(b))\bigr]\\
 +\bigl[(U((\xi,c))+L(b))\cap(U((\xi-e,c+\beta))+L(b))\bigr],\\
 \bigl[(H(a)\cap K((\zeta+e,d-\beta)))+K((\zeta,d))\bigr]\cap\bigl[(H(a)\cap K((\zeta-e,d+\beta)))+K((\zeta,d))\bigr]\\
 =K((\zeta,d)).
 \end{gathered}
\]
\end{theorem}

For a tag $a=(\xi,c)$, $e\in E$ and $b\in\R$ let $C^a_e(b)=\operatorname{Ct}^{(0,0)}_{\gamma}(c,b)$ (Definition~\ref{rq:def:cut}) with $\gamma(y)=\xi+ye$, i.e.\ the greatest lower bound of the spaces $U((\xi+ye,c-yb))+K((0,0))$, $y\ge0$.

\begin{proposition}[Sum of two opposite cuts]\label{ip:prop:op}
For every tag $a$, $e\in E$ and $b\in\R$, $C^a_e(b)+C^a_{-e}(-b)=U(a)+K((0,0))$.
\end{proposition}

\emph{Interpolation systems.}

\begin{definition}\label{ip:def:sys}
An \emph{interpolation system} over $E$ is a strict relative lattice $(\mathfrak L,\operatorname{rel})$ (Definition~\ref{rq:def:rellat}) with a least element $0$ and a greatest element $1$, and maps $U,K:E\times\R\to\mathfrak L$, such that, with $\mathfrak B$ the set of finite meets $\bigwedge_kK(b_k)$ (the empty meet is $1$) and $\mathfrak S$ the set of finite joins $\bigvee_iU(a_i)$ (the empty join is $0$):
\begin{enumerate}
\item[(S1)] $U$ and $K$ are monotone for the order of tags;
\item[(S2)] $\operatorname{rel}(U((\xi,c)),K((\zeta,d)))=e^{c-d+|\xi-\zeta|^2/2}$;
\item[(S3)] $U(a_\theta)\le U(a_0)\vee U(a_1)\vee B$ for $\theta\in[0,1]$, tags $a_0,a_1$ and $B\in\mathfrak B$;
\item[(S4)] $K(b_0)\wedge K(b_1)\wedge S\le K(b_\theta)$ for $\theta\in[0,1]$, tags $b_0,b_1$ and $S\in\mathfrak S$;
\item[(S5)] $\operatorname{rel}(U(u+h),B)=e^h\operatorname{rel}(U(u),B)$ for tags $u$, $h\in\R$ and $B\in\mathfrak B$;
\item[(S6)] for tags $u_0,u_1,u,k$, a finite family $b$ with $b_i\le k$ for some $i$, and $L_h=\bigwedge_iK(b_i+h)$, the value $\operatorname{rel}\bigl((U(u_0+h)\vee L_h)\wedge(U(u_1+h)\vee L_h),\,U(u+h)\vee K(k+h)\bigr)$ does not depend on $h\in\R$.
\end{enumerate}
\end{definition}

For a tag $t=(\xi,c)$ put $t^-=(\xi,-c)$; then $t\le t'\Rightarrow t'^-\le t^-$, $(t+h)^-=t^--h$ and $(a_\theta)^-=(a_0^-)_\theta$.

\begin{lemma}\label{ip:lem:sys}
\begin{enumerate}
\item $\Sigma(\mathcal R)=(\mathcal D(\{1\}),\operatorname{rel},U,K)$ is an interpolation system, with $\mathfrak B=\{L(b)\}$ and $\mathfrak S=\{H(a)\}$.
\item $\Sigma^{\rm op}(\mathcal R)=(\mathcal D(\{1\})^{\rm op},\operatorname{rel}^{\rm op},U^{\rm op},K^{\rm op})$ with $U^{\rm op}(t)=K(t^-)$, $K^{\rm op}(t)=U(t^-)$ is an interpolation system, with $\mathfrak B^{\rm op}=\{H(a)\}$ and $\mathfrak S^{\rm op}=\{L(b)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\mathcal D(\{1\})$ is a strict relative lattice with $0$ and $W$ (after Definition~\ref{rq:def:rellat}). (S1) is part of Definition~\ref{rl:def:realrank}. (S2): by Lemma~\ref{rq:lem:one}, (N5) and the pair law of Definition~\ref{rl:def:euc}, $\operatorname{rel}(U((\xi,c)),K((\zeta,d)))=N'((\zeta,d),(\xi,c))=e^{c}e^{-d}N'((\zeta,0),(\xi,0))=e^{c-d+|\xi-\zeta|^2/2}$. (S3): for $\theta\in\{0,1\}$ it is trivial.

For $\theta\in(0,1)$ let $\hat a=(a_0,a_1)$ and $X=\operatorname{rel}(H(\hat a),L(b))=N'(b,\hat a;E)<\infty$ (Lemma~\ref{rq:lem:one}). As $U(a_s)\subseteq H(\hat a)$, $N'(b,\hat a\sqcup(a_s);E)=\operatorname{rel}(H(\hat a),L(b))=X$ $(s=0,1)$, and the first inequality of Definition~\ref{rl:def:euc} (with the column family $\hat a$, the extra column $*$ and $m=E$) gives
\[
 \operatorname{rel}(U(a_\theta)+H(\hat a),L(b))=N'(b,\hat a\sqcup(a_\theta);E)\le X^{1-\theta}X^\theta=X=\operatorname{rel}(H(\hat a),L(b))<\infty .
\]
By Lemma~\ref{rq:lem:rel}(6), $U(a_\theta)\subseteq H(\hat a)+L(b)$. (S4): for $\theta\in\{0,1\}$ it is trivial. For $\theta\in(0,1)$ let $\hat b=(b_0,b_1)$, so $L(\hat b)=K(b_0)\cap K(b_1)$, and $Y=\operatorname{rel}(H(a),L(\hat b))=N'(\hat b,a;E)<\infty$ (Lemma~\ref{rq:lem:one}).

As $L(\hat b)\subseteq K(b_s)$, $N'(\hat b\sqcup(b_s),a;E)=\operatorname{rel}(H(a),L(\hat b))=Y$ $(s=0,1)$, and the second inequality of Definition~\ref{rl:def:euc} (with $\hat b$ in place of $b$, the extran index $*$ and $m'=E$) gives
\[
 \operatorname{rel}\bigl(H(a),K(b_0)\cap K(b_1)\cap K(b_\theta)\bigr)=N'(\hat b\sqcup(b_\theta),a;E)\le Y^{1-\theta}Y^\theta=\operatorname{rel}\bigl(H(a),K(b_0)\cap K(b_1)\bigr)<\infty .
\]
By Lemma~\ref{rq:lem:rel}(3) the left side is $\operatorname{rel}(H(a),K(b_0)\cap K(b_1))+\operatorname{rel}(H(a)\cap K(b_0)\cap K(b_1),K(b_\theta))$, so the last term is $0$ and (C2) applies. (S5): by Lemma~\ref{rq:lem:one} and (N5), $\operatorname{rel}(U(u+h),L(b))=N'(b,(u+h);E)=e^hN'(b,(u);E)=e^h\operatorname{rel}(U(u),L(b))$. (S6) is Lemma~\ref{rq:lem:shift}(1).

(2) $\mathcal D(\{1\})^{\rm op}$ is a strict relative lattice with least element $W$ and greatest element $0$; finite meets in it are sums and finite joins are intersections, so
\[
 \mathfrak B^{\rm op}=\{\sum_iU(a_i^-)\}=\{H(a)\},\qquad \mathfrak S^{\rm op}=\{L(b)\}.
\]
(S1): $t\le t'$ gives $K(t'^-)\subseteq K(t^-)$, i.e.\ $U^{\rm op}(t)\le U^{\rm op}(t')$ in the opposite order; and $U(t'^-)\subseteq U(t^-)$, i.e.\ $K^{\rm op}(t)\le K^{\rm op}(t')$ in the opposite order. (S2): $\operatorname{rel}^{\rm op}(U^{\rm op}((\xi,c)),K^{\rm op}((\zeta,d)))=\operatorname{rel}(U((\zeta,-d)),K((\xi,-c)))=e^{c-d+|\xi-\zeta|^2/2}$ by (S2) for $\Sigma(\mathcal R)$. (S3) for $\Sigma^{\rm op}$ reads $K(a_0^-)\cap K(a_1^-)\cap H(a)\subseteq K((a_0^-)_\theta)$, which is (S4) for $\Sigma(\mathcal R)$; (S4) for $\Sigma^{\rm op}$ reads $U((b_0^-)_\theta)\subseteq U(b_0^-)+U(b_1^-)+L(b)$, which is (S3) for $\Sigma(\mathcal R)$. (S5): for $B=H(a)$, by Lemma~\ref{rq:lem:one} and (N5), $\operatorname{rel}^{\rm op}(U^{\rm op}(u+h),B)=\operatorname{rel}(H(a),K(u^--h))=N'((u^--h),a;E)=e^hN'((u^-),a;E)=e^h\operatorname{rel}^{\rm op}(U^{\rm op}(u),B)$. (S6): with $L^{\rm op}_h=\sum_iU(b_i^--h)=H(b^--h)$ the value in (S6) for $\Sigma^{\rm op}$ is
\[
 \operatorname{rel}\Bigl(K(u^--h)\cap U(k^--h),\ \bigl(K(u_0^--h)\cap H(b^--h)\bigr)+\bigl(K(u_1^--h)\cap H(b^--h)\bigr)\Bigr),
\]
and $b_i\le k$ gives $k^-\le b_i^-$; Lemma~\ref{rq:lem:shift}(2) (with the column tag $k^-$, the family $b^-$, the target tags $u^-,u_0^-,u_1^-$ and the shift $-h$) applies.
\end{proof}

\emph{Merging two increasing lists.} In a lattice with least element $\bot$ and greatest element $\top$, for lists $x_0\le\dots\le x_{p-1}$ and $y_0\le\dots\le y_{q-1}$ we use the conventions $x_{-1}=y_{-1}=\bot$ and $x_p=y_q=\top$, and for $0\le m<p+q$ put
\[
 \Lambda_m(x,y)=\bigwedge_{\substack{i+j=m-1\\-1\le i<p,\ -1\le j<q}}(x_i\vee y_j),\qquad \Upsilon_m(x,y)=\bigvee_{\substack{i+j=m\\0\le i\le p,\ 0\le j\le q}}(x_i\wedge y_j)
\]
(both index sets are nonempty).

\begin{lemma}[Merging]\label{ip:lem:merge}
Let $\mathfrak M$ be a modular lattice with least and greatest elements and $f:\mathfrak M\to[0,\infty]$ with $f(x\vee y)+f(x\wedge y)\le f(x)+f(y)$. For lists $x_0\le\dots\le x_{p-1}$ and $y_0\le\dots\le y_{q-1}$ in $\mathfrak M$ there is a list $z_0\le\dots\le z_{p+q-1}$ with
\[
 \Lambda_m(x,y)\le z_m\le\Upsilon_m(x,y)\quad(0\le m<p+q),\qquad \sum_{m<p+q}f(z_m)\le\sum_{i<p}f(x_i)+\sum_{j<q}f(y_j).
\]
\end{lemma}

\begin{proof}
Induction on $q$. For $q=0$ take $z=x$: $\Lambda_m(x,y)=x_m\vee y_{-1}=x_m$ and $\Upsilon_m(x,y)=x_m\wedge y_0=x_m$. Let $z$ be a list for $x$ and $y_0,\dots,y_{q-1}$, and add $y_q\ge y_{q-1}$; let $y'$ be the list $y_0,\dots,y_q$, $n=p+q$, $z_{-1}=\bot$, $z_n=\top$, and
\[
 z'_m=(z_{m-1}\vee y_q)\wedge z_m=z_{m-1}\vee(z_m\wedge y_q)\qquad(0\le m\le n),
\]
the second form by modularity ($z_{m-1}\le z_m$). As $z$ increases, $z'_m\le(z_m\vee y_q)\wedge z_{m+1}=z'_{m+1}$.

\emph{Sum.} Let $c_0=y_q$ and $c_{m+1}=z_m\vee c_m$ $(m<n)$. Then $c_m=z_{m-1}\vee y_q$ $(0\le m\le n)$, by induction on $m$: $c_0=\bot\vee y_q$, and $c_{m+1}=z_m\vee z_{m-1}\vee y_q=z_m\vee y_q$ as $z_{m-1}\le z_m$. Hence $z_m\wedge c_m=z'_m$ and $z_m\vee c_m=c_{m+1}$ $(m<n)$, and $c_n=z_{n-1}\vee y_q=z'_n$ ($z_n=\top$). We show by induction on $n'\le n$
\[
 \sum_{m<n'}f(z'_m)+f(c_{n'})\le\sum_{m<n'}f(z_m)+f(y_q).
\]
For $n'=0$ both sides are $f(y_q)$. For $n'<n$, $f(z'_{n'})+f(c_{n'+1})=f(z_{n'}\wedge c_{n'})+f(z_{n'}\vee c_{n'})\le f(z_{n'})+f(c_{n'})$, so
\[
 \sum_{m\le n'}f(z'_m)+f(c_{n'+1})\le\sum_{m<n'}f(z'_m)+f(c_{n'})+f(z_{n'})\le\sum_{m\le n'}f(z_m)+f(y_q)
\]
(only additions of terms in $[0,\infty]$ are used). For $n'=n$, as $c_n=z'_n$: $\sum_{m\le n}f(z'_m)\le\sum_{m<n}f(z_m)+f(y_q)$.
\emph{Upper bound.} Let $w=\Upsilon_m(x,y')$, $0\le m\le n$ (sentinels $x_p=y'_{q+1}=\top$). If $m\ge1$, every term $x_i\wedge y_j$ of $\Upsilon_{m-1}(x,y)$ with $j<q$ is $\le x_i\wedge y_{j+1}$, a term of $w$, and the term with $j=q$ (sentinel $\top$) is $x_i=x_i\wedge y'_{q+1}$, a term of $w$; so $z_{m-1}\le w$. If $m=n$, $z_m\wedge y_q=y_q=x_p\wedge y_q\le w$.

If $m<n$ and $m<q$, all terms of $\Upsilon_m(x,y)$ are terms of $w$, so $z_m\le w$. If $q\le m<n$, the terms of $\Upsilon_m(x,y)$ with $j<q$ are $\le w\wedge y_q$ and the remaining term is $x_{m-q}$, so by modularity
\[
 z_m\wedge y_q\le\bigl((w\wedge y_q)\vee x_{m-q}\bigr)\wedge y_q=(w\wedge y_q)\vee(x_{m-q}\wedge y_q)\le w,
\]
as $x_{m-q}\wedge y_q$ is a term of $w$. Hence $z'_m=z_{m-1}\vee(z_m\wedge y_q)\le w$.

\emph{Lower bound.} Let $w=\Lambda_m(x,y')$, $0\le m\le n$. The terms of $\Lambda_m(x,y)$ are terms of $w$, so $w\le z_m$ ($z_n=\top$). If $m\le q$, $w\le x_{-1}\vee y_m=y_m\le y_q$. If $m>q$, let $i=m-1-q\in[0,p)$; then $w\le x_i\vee y_q$, and $x_i\le z_{i+q}=z_{m-1}$, because every term $x_{i'}\vee y_{j'}$ of $\Lambda_{i+q}(x,y)$ has $j'<q$, hence $i'\ge i$ and $x_i\le x_{i'}$. In both cases $w\le z_{m-1}\vee y_q$, so $w\le z'_m$.
\end{proof}

\emph{A finite average.}

\begin{lemma}[Finite average]\label{ip:lem:avg}
Let $(\mathfrak L,\operatorname{rel})$ be a relative lattice with least and greatest elements, $s,t>0$ with $s+t=1$, $v,\Gamma\ge0$, $B\in\mathfrak L$, and $P_0,P_1,P,Q_0,Q_1,Q:\R\to\mathfrak L$ nondecreasing such that for all $\alpha,\alpha',\Lambda\in\R$:
\begin{enumerate}
\item[(A1)] $P(s\alpha+t\alpha')\le P_0(\alpha)\vee P_1(\alpha')\vee B$ and $Q_0(\alpha)\wedge Q_1(\alpha')\wedge(P_0(\Lambda)\vee P_1(\Lambda))\le Q(s\alpha+t\alpha')$;
\item[(A2)] $B\le Q_0(0)$, $B\le Q_1(0)$, $B\le Q(0)$;
\item[(A3)] $\operatorname{rel}(P_0(\alpha),Q_0(\alpha'))=\operatorname{rel}(P_1(\alpha),Q_1(\alpha'))=\operatorname{rel}(P(\alpha),Q(\alpha'))=ve^{\alpha-\alpha'}$;
\item[(A4)] $\operatorname{rel}(P_0(\alpha),Q_1(\alpha'))\le\Gamma e^{\alpha-\alpha'}$ and $\operatorname{rel}(P_1(\alpha),Q_0(\alpha'))\le\Gamma e^{\alpha-\alpha'}$.
\end{enumerate}
Then for $\eta>0$ and integers $k\ge0$, $D\ge1$ there is $\alpha\ge0$ with
\[
 \operatorname{rel}\bigl((P_0(\alpha)\vee B)\wedge(P_1(\alpha)\vee B),\,P(\alpha)\vee Q(\alpha+\eta)\bigr)+ve^{-\eta}\le\frac{D+2k+3}{D}\bigl(v+(v+2\Gamma)e^{-k\eta}\bigr),
\]
and for every $\varepsilon>0$ there is $\alpha\ge0$ with $\operatorname{rel}\bigl((P_0(\alpha)\vee B)\wedge(P_1(\alpha)\vee B),\,P(\alpha)\vee Q(\alpha+1)\bigr)\le\varepsilon$.
\end{lemma}

\begin{proof}
The hypotheses are symmetric under $(s,P_0,Q_0)\leftrightarrow(t,P_1,Q_1)$.

\emph{Step 1: two inclusions.} For $\alpha,\alpha'\ge0$, $\Lambda\in\R$ and $\beta\ge s\alpha+t\alpha'$,
\begin{equation}\label{ip:eq:rowB}
 Q_0(\alpha)\wedge Q_1(\alpha')\wedge(P_0(\Lambda)\vee P_1(\Lambda)\vee B)\le Q(\beta):
\end{equation}
by (A2), $B\le Q_0(\alpha)\wedge Q_1(\alpha')=:Y$, so by modularity the left side is $(Y\wedge(P_0(\Lambda)\vee P_1(\Lambda)))\vee B\le Q(s\alpha+t\alpha')\vee Q(0)\le Q(\beta)$ by (A1), (A2), as $\beta\ge0$. For $\alpha\in\R$, $y\ge0$, by (A1) with $(\alpha,\alpha-y)$, $P(\alpha-ty)\le P_0(\alpha)\vee P_1(\alpha-y)\vee B$.

\emph{Step 2: the lists.} Let $n=D+2k+1$, $p=\lceil sn\rceil$, $q=\lceil tn\rceil$, so $n\le p+q\le n+2$; let $Y=k\eta$, $\Lambda=p\eta/s+q\eta/t$, $T=P_0(\Lambda)\vee P_1(\Lambda)\vee B$, and in $\mathfrak L\times\mathfrak L$ (a modular lattice with least and greatest elements)
\[
 \begin{aligned}X(\alpha)&=\bigl(P_0(\alpha)\vee P_1(\alpha-Y)\vee B,\ Q_0(\alpha)\wedge Q_1(\alpha+Y)\wedge T\bigr),\\ X'(\alpha)&=\bigl(P_1(\alpha)\vee P_0(\alpha-Y)\vee B,\ Q_1(\alpha)\wedge Q_0(\alpha+Y)\wedge T\bigr),\end{aligned}
\]
$x_i=X(i\eta/s)$ $(0\le i<p)$, $y_j=X'(j\eta/t)$ $(0\le j<q)$, both increasing. The function $f(A_1,A_2)=\operatorname{rel}(A_1,A_2)$ satisfies the hypothesis of Lemma~\ref{ip:lem:merge} by Lemma~\ref{rq:lem:rel}(5); let $z_m=(z_m^{(1)},z_m^{(2)})$ be the merged list.

\emph{Step 3: $f(x_i),f(y_j)\le w:=v+(v+2\Gamma)e^{-Y}$.} Let $0\le\alpha\le\Lambda$, $X(\alpha)=(A_1,A_2)$. As $A_1\le T$ and $B\le Q_0(\alpha)\wedge Q_1(\alpha+Y)$, Lemma~\ref{rq:lem:rel}(2), (5) and (A3), (A4) give
\[
 \begin{aligned}
 f(X(\alpha))&=\operatorname{rel}\bigl(P_0(\alpha)\vee P_1(\alpha-Y),Q_0(\alpha)\wedge Q_1(\alpha+Y)\bigr)\\
 &\le v+\Gamma e^{-Y}+\Gamma e^{-Y}+ve^{-2Y}\le w .
 \end{aligned}
\]
For $i<p$, $\alpha=i\eta/s\in[0,\Lambda]$; for $y_j$ use the symmetric statement. Hence, by Lemma~\ref{ip:lem:merge},
\[
 \sum_{m<p+q}f(z_m)\le(p+q)w\le(D+2k+3)w .
\]
\emph{Step 4: for $k\le l+1$, $l+1+k\le n$, $l+1<p+q$ and $h=l\eta$, with $J=(P_0(h)\vee B)\wedge(P_1(h)\vee B)$,}
\begin{equation}\label{ip:eq:claim}
 \operatorname{rel}\bigl(J,P(h)\vee Q(h+\eta)\bigr)+ve^{-\eta}\le f(z_{l+1}).
\end{equation}
Let $m=l+1$. We use two elementary inequalities: for $k\le m$,
\[
 l\eta\le m\eta/s-tk\eta,
\]
as $m\eta/s-tk\eta\ge m\eta(1/s-t)$ and $1/s-t=(1-st)/s\ge1$; and for $i+q+k\le n$ (with $q\ge tn$),
\[
 i\eta/s+tk\eta\le(i+q)\eta,
\]
as $q\ge t(i+q+k)$ gives first $sq\ge ti$, i.e.\ $q\ge ti/s$, then
\[
 q\ge ti+tq+tk\ge ti+t^2i/s+tk=ti/s+tk,
\]
and $i/s+tk-i=ti/s+tk$. The symmetric inequalities hold with $(s,p)$ and $(t,q)$ exchanged.

Upper bound for $z^{(2)}_m$: by Lemma~\ref{ip:lem:merge}, $z^{(2)}_m$ is at most the join of the second components of the terms of $\Upsilon_m(x,y)$. For $i+j=m$, $i<p$, $j<q$, the second component of $x_i\wedge y_j$ is $\le Q_0(i\eta/s)\wedge Q_1(j\eta/t)\wedge T\le Q(m\eta)$ by \eqref{ip:eq:rowB}, since $s\cdot i\eta/s+t\cdot j\eta/t=m\eta$.

For the term $x_i$ ($i+q=m$), with $\alpha=i\eta/s$, the second component is $Q_0(\alpha)\wedge Q_1(\alpha+Y)\wedge T\le Q(m\eta)$ by \eqref{ip:eq:rowB}, since $s\alpha+t(\alpha+Y)=i\eta/s+tk\eta\le m\eta$ ($i+q+k=m+k\le n$). The term $y_j$ ($p+j=m$) is symmetric. Hence $z^{(2)}_m\le Q(h+\eta)$.

Lower bound for $z^{(1)}_m$: $z^{(1)}_m$ is at least the meet of the first components of the terms of $\Lambda_m(x,y)$. For $i+j=l$, $0\le i<p$, $0\le j<q$, $\alpha=i\eta/s$, $\alpha'=j\eta/t$, the first component of $x_i\vee y_j$ is $\ge P_0(\alpha)\vee P_1(\alpha')\vee B\ge P(s\alpha+t\alpha')=P(h)$ by (A1), and as $s\alpha+t\alpha'=h$, $\max(\alpha,\alpha')\ge h$, so it is $\ge P_0(h)\vee B\ge J$ or $\ge P_1(h)\vee B\ge J$.

For the term $x_m$ (if $m<p$), $\alpha=m\eta/s$: by Step 1 the first component is $\ge P(\alpha-tY)\ge P(h)$, and $\ge P_0(\alpha)\vee B\ge J$ as $\alpha\ge h$. The term $y_m$ is symmetric. Hence $z^{(1)}_m\ge J\vee P(h)$. By Lemma~\ref{rq:lem:rel}(1), (R3), (R4), (2) and (A3),
\[
 \begin{aligned}
 f(z_m)&\ge\operatorname{rel}(J\vee P(h),Q(h+\eta))\\
 &=\operatorname{rel}(J\vee P(h)\vee Q(h+\eta),P(h)\vee Q(h+\eta))+\operatorname{rel}(P(h),Q(h+\eta))\\
 &=\operatorname{rel}(J,P(h)\vee Q(h+\eta))+ve^{-\eta}.
 \end{aligned}
\]
\emph{Step 5.} The $D$ indices $m=l+1\in[k+1,k+D]$ satisfy the conditions of Step 4 ($l+1+k\le D+2k<n\le p+q$). By Step 3 one of them has $f(z_m)\le(D+2k+3)w/D$, and \eqref{ip:eq:claim} gives the first assertion with $\alpha=l\eta\ge0$. For the second, let $\eta=\min(1,\varepsilon/(3(v+1)))$, choose $k$ with $(v+2\Gamma)e^{-k\eta}\le\varepsilon/3$ and $D>3(2k+3)w/\varepsilon$. Then
\[
 \frac{D+2k+3}Dw=w+\frac{(2k+3)w}D\le v+\frac{2\varepsilon}3,\qquad ve^{-\eta}\ge v(1-\eta)\ge v-\frac\varepsilon3,
\]
so the first assertion gives $\operatorname{rel}(J,P(\alpha)\vee Q(\alpha+\eta))\le\varepsilon$, and $Q(\alpha+\eta)\le Q(\alpha+1)$ with Lemma~\ref{rq:lem:rel}(1) concludes.
\end{proof}

\emph{Interpolation in a system.}

\begin{lemma}\label{ip:lem:deep}
In an interpolation system let $S=\bigvee_{i\in\iota}U((\xi_i,c_i))\in\mathfrak S$, $B=\bigwedge_{k\in\kappa}K((\zeta_k,d_k))\in\mathfrak B$ and $R,y\in\R$. Then
\[
 \begin{gathered}\operatorname{rel}(U((\xi,c-y)),B)=e^{-y}\operatorname{rel}(U((\xi,c)),B)\le e^{-y}\sum_ke^{c-d_k+|\xi-\zeta_k|^2/2},\\ \operatorname{rel}(S\wedge K_R,B)\le e^{-R}\sum_{i,k}e^{c_i-2d_k+|\xi_i-2\zeta_k|^2/2},\end{gathered}
\]
with $K_R=K((0,-R))$.
\end{lemma}

\begin{proof}
The first assertion is (S5), (S2) and Lemma~\ref{rq:lem:rel}(5). For the second, by (S4) with $\theta=\frac12$, $K_R\wedge K((2\zeta_k,2d_k+R))\wedge S\le K((\zeta_k,d_k))$. By Lemma~\ref{rq:lem:rel}(1), (R2), (4), (5) and (S2),
\[
 \begin{aligned}
 \operatorname{rel}(S\wedge K_R,K((\zeta_k,d_k)))&\le\operatorname{rel}\bigl(S\wedge K_R,(S\wedge K((2\zeta_k,2d_k+R)))\wedge K_R\bigr)\\
 &\le\operatorname{rel}(S,K((2\zeta_k,2d_k+R)))\le\sum_ie^{c_i-2d_k-R+|\xi_i-2\zeta_k|^2/2},
 \end{aligned}
\]
and Lemma~\ref{rq:lem:rel}(5) sums over $k$.
\end{proof}

\begin{proposition}\label{ip:prop:meetsys}
In an interpolation system let $\theta\in[0,1]$, $a_0=(\xi_0,c_0)$, $a_1=(\xi_1,c_1)$ and $B\in\mathfrak B$.
\begin{enumerate}
\item If $\theta\in(0,1)$, then for $\zeta\in E$, $d\in\R$ and $\varepsilon>0$ there is $B'\in\mathfrak B$ with $\operatorname{rel}\bigl((U(a_0)\vee B')\wedge(U(a_1)\vee B'),U(a_\theta)\vee K((\zeta,d))\bigr)\le\varepsilon$.
\item For $\varepsilon>0$ there is $B'\in\mathfrak B$ with $B'\le B$ and $\operatorname{rel}\bigl((U(a_0)\vee B')\wedge(U(a_1)\vee B'),U(a_\theta)\vee B\bigr)\le\varepsilon$.
\item $\lim_{R\to\infty}\operatorname{rel}\bigl((U(a_0)\vee K_R)\wedge(U(a_1)\vee K_R)\wedge(U(a_0)\vee U(a_1)),U(a_\theta)\vee B\bigr)=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $s=1-\theta$, $t=\theta$, $(\xi_\theta,c_\theta)=a_\theta$, and
\[
 \zeta_0=\zeta-\theta(\xi_1-\xi_0),\quad\zeta_1=\zeta+(1-\theta)(\xi_1-\xi_0),\quad d_0=d-1-\theta(c_1-c_0),\quad d_1=d-1+(1-\theta)(c_1-c_0).
\]
Then
\[
 \begin{gathered}
 \xi_0-\zeta_0=\xi_1-\zeta_1=\xi_\theta-\zeta,\qquad c_0-d_0=c_1-d_1=c_\theta-(d-1),\\
 s\zeta_0+t\zeta_1=\zeta,\qquad sd_0+td_1=d-1.
 \end{gathered}
\]
Put $P_0(\alpha)=U((\xi_0,c_0+\alpha))$, $P_1(\alpha)=U((\xi_1,c_1+\alpha))$, $P(\alpha)=U((\xi_\theta,c_\theta+\alpha))$, $Q_0(\alpha)=K((\zeta_0,d_0+\alpha))$, $Q_1(\alpha)=K((\zeta_1,d_1+\alpha))$, $Q(\alpha)=K((\zeta,d-1+\alpha))$, $B_0=Q_0(0)\wedge Q_1(0)\wedge Q(0)\in\mathfrak B$,
\[
 v=e^{c_\theta-d+1+|\xi_\theta-\zeta|^2/2},\qquad\Gamma=e^{c_0-d_1+|\xi_0-\zeta_1|^2/2}+e^{c_1-d_0+|\xi_1-\zeta_0|^2/2}.
\]
These functions are nondecreasing by (S1). (A1) is (S3) with $B_0$ (as $P(s\alpha+t\alpha')=U((s\xi_0+t\xi_1,s(c_0+\alpha)+t(c_1+\alpha')))$) and (S4) with $S=P_0(\Lambda)\vee P_1(\Lambda)$ (as $s(\zeta_0,d_0+\alpha)+t(\zeta_1,d_1+\alpha')=(\zeta,d-1+s\alpha+t\alpha')$); (A2) is clear; (A3), (A4) follow from (S2). Lemma~\ref{ip:lem:avg} gives $\alpha\ge0$ with
\[
 \operatorname{rel}\bigl((U((\xi_0,c_0+\alpha))\vee B_0)\wedge(U((\xi_1,c_1+\alpha))\vee B_0),\,U((\xi_\theta,c_\theta+\alpha))\vee K((\zeta,d+\alpha))\bigr)\le\varepsilon .
\]
This is the expression of (S6) for $u_s=(\xi_s,c_s+\alpha)$, $u=(\xi_\theta,c_\theta+\alpha)$, $k=(\zeta,d+\alpha)$, the family $b=((\zeta_0,d_0),(\zeta_1,d_1),(\zeta,d-1))$ (with $(\zeta,d-1)\le k$) and $h=0$; its value at $h=-\alpha$ is the expression in (1) with $B'=\bigwedge_iK(b_i-\alpha)\in\mathfrak B$.

(2) If $\theta\in\{0,1\}$, take $B'=B$: the meet is $\le U(a_\theta)\vee B$ and (R1) applies. Let
\[
 \theta\in(0,1),\qquad u=a_\theta,\qquad S=U(a_0)\vee U(a_1)\vee U(u)\in\mathfrak S.
\]
By Lemma~\ref{ip:lem:deep} choose $R$ with $\operatorname{rel}(S\wedge K_R,B)\le\varepsilon/2$, and by (1) choose $B_0\in\mathfrak B$ with $\operatorname{rel}((U(a_0)\vee B_0)\wedge(U(a_1)\vee B_0),U(u)\vee K_R)\le\varepsilon/3$.

Let
\[
 B'=B_0\wedge K_R\wedge B\in\mathfrak B,\qquad A=(U(a_0)\vee B')\wedge(U(a_1)\vee B').
\]
Then $\operatorname{rel}(A,U(u)\vee K_R)\le\varepsilon/3$ by Lemma~\ref{rq:lem:rel}(1). As $A\le S\vee B'$, $U(u)\le S$ and $B'\le K_R$, Lemma~\ref{rq:lem:rel}(2) and modularity give
\[
 \operatorname{rel}(A,U(u)\vee K_R)=\operatorname{rel}\bigl(A,(U(u)\vee K_R)\wedge(S\vee B')\bigr)=\operatorname{rel}\bigl(A,U(u)\vee B'\vee(S\wedge K_R)\bigr).
\]
As $U(u)\vee B'\le U(u)\vee B$, Lemma~\ref{rq:lem:rel}(1), (2) give $\operatorname{rel}(U(u)\vee B'\vee(S\wedge K_R),U(u)\vee B)=\operatorname{rel}(S\wedge K_R,U(u)\vee B)\le\operatorname{rel}(S\wedge K_R,B)\le\varepsilon/2$, and the triangle inequality gives
\[
 \operatorname{rel}(A,U(u)\vee B)\le\varepsilon/3+\varepsilon/2<\varepsilon.
\]

(3) Let $\varepsilon>0$ and $B'$ as in (2) for $\varepsilon/2$, $S'=U(a_0)\vee U(a_1)$, and by Lemma~\ref{ip:lem:deep} let $R_0$ be such that $\operatorname{rel}(S'\wedge K_R,B')\le\varepsilon/4$ for $R\ge R_0$. Let $R\ge R_0$. For $A\le S'$, by modularity and Lemma~\ref{rq:lem:rel}(2), (1),
\[
 \operatorname{rel}\bigl((A\vee K_R)\wedge S',A\vee B'\bigr)=\operatorname{rel}\bigl((S'\wedge K_R)\vee A,A\vee B'\bigr)=\operatorname{rel}(S'\wedge K_R,A\vee B')\le\varepsilon/4 .
\]
As $(U(a_0)\vee K_R)\wedge(U(a_1)\vee K_R)\wedge S'=[(U(a_0)\vee K_R)\wedge S']\wedge[(U(a_1)\vee K_R)\wedge S']$, Lemma~\ref{rq:lem:rel}(5) gives $\operatorname{rel}(\text{this},(U(a_0)\vee B')\wedge(U(a_1)\vee B'))\le\varepsilon/2$, and with (2) and the triangle inequality the expression in (3) is $\le\varepsilon$.
\end{proof}

\emph{Splitting in a system.}

\begin{lemma}[Sweep]\label{ip:lem:sweep}
In a modular lattice let $a_0\le a_1\le\cdots$, $b_0\ge b_1\ge\cdots$, $n\ge0$ and $u,w$ with $u\le a_i\vee b_{i+1}$ and $a_i\wedge b_i\le w$ for $0\le i\le n$, and $a_0\le w$. Then $u\le w\vee b_{n+1}$.
\end{lemma}

\begin{proof}
We show $u\le(w\wedge a_k)\vee b_{k+1}$ for $0\le k\le n$; $k=n$ gives the claim. For $k=0$, $u\le a_0\vee b_1=(w\wedge a_0)\vee b_1$. If it holds for $k<n$, then, as $w\wedge a_k\le a_{k+1}$ and $b_{k+2}\le b_{k+1}$, modularity twice gives
\[
 u\le\bigl((w\wedge a_k)\vee b_{k+1}\bigr)\wedge\bigl(a_{k+1}\vee b_{k+2}\bigr)=(w\wedge a_k)\vee b_{k+2}\vee(a_{k+1}\wedge b_{k+1})\le(w\wedge a_{k+1})\vee b_{k+2},
\]
using $a_{k+1}\wedge b_{k+1}\le w\wedge a_{k+1}$.
\end{proof}

\begin{proposition}\label{ip:prop:splitsys}
In an interpolation system let $\xi,e\in E$, $c,\beta\in\R$, $B\in\mathfrak B$ and
\[
 W_0=\bigl[(U((\xi,c))\vee B)\wedge(U((\xi+e,c-\beta))\vee B)\bigr]\vee\bigl[(U((\xi,c))\vee B)\wedge(U((\xi-e,c+\beta))\vee B)\bigr].
\]
Then $U((\xi,c))\le W_0$.
\end{proposition}

\begin{proof}
\emph{Step 1: $U((\xi,c-\eta))\le W_0$ for $\eta>0$.} Let $\varepsilon>0$. By Lemma~\ref{ip:lem:deep} choose an integer $k\ge0$ with $\operatorname{rel}(U((\xi+e,c-\beta-k\eta)),B)\le\varepsilon/4$ and $\operatorname{rel}(U((\xi-e,c+\beta-k\eta)),B)\le\varepsilon/4$, and let $\delta=\varepsilon/(2(2k+1))$.

Applying Proposition~\ref{ip:prop:meetsys}(2) with $\theta=\frac12$ to the $2k+1$ pairs $(\xi\pm e,c\mp\beta_i)$, $\beta_i=\beta+(k-i)\eta$ $(0\le i\le2k)$, whose midpoint is $(\xi,c)$, and taking the meet of the $2k+1$ elements of $\mathfrak B$ obtained (Lemma~\ref{rq:lem:rel}(1)), we get $B'\in\mathfrak B$, $B'\le B$, with
\begin{equation}\label{ip:eq:corner}
 \begin{gathered}\operatorname{rel}(a_i\wedge b_i,U((\xi,c))\vee B)\le\delta\quad(0\le i\le2k),\\ a_i=U((\xi+e,c-\beta_i))\vee B',\quad b_i=U((\xi-e,c+\beta_i))\vee B',\end{gathered}
\end{equation}
where $a_i$, $b_i$ are defined by the same formulas for all $i\ge0$; $a_i$ increases and $b_i$ decreases with $i$ by (S1). By (S3) with $\theta=\frac12$, the midpoint of $(\xi+e,c-\beta_i)$ and $(\xi-e,c+\beta_{i+1})$ is $(\xi,c-\eta/2)$, so $U((\xi,c-\eta))\le a_i\vee b_{i+1}$. Lemma~\ref{ip:lem:sweep} with $n=2k$, $u=U((\xi,c-\eta))$ and $w=a_0\vee\bigvee_{i\le2k}(a_i\wedge b_i)$ gives
\[
 U((\xi,c-\eta))\le a_0\vee\bigvee_{i\le2k}(a_i\wedge b_i)\vee b_{2k+1}.
\]
For $i\le k$, $a_i\wedge b_i\le U((\xi+e,c-\beta))\vee B=:S_+$, and $W_0\ge(U((\xi,c))\vee B)\wedge S_+$, so by Lemma~\ref{rq:lem:rel}(1), (2) and \eqref{ip:eq:corner},
\[
 \operatorname{rel}(a_i\wedge b_i,W_0)\le\operatorname{rel}(a_i\wedge b_i,U((\xi,c))\vee B)\le\delta.
\]
For $k\le i\le2k$, $c+\beta_i\le c+\beta$, so by (S1) and $B'\le B$, $a_i\wedge b_i\le b_i\le U((\xi-e,c+\beta))\vee B=:S_-$, and $W_0\ge(U((\xi,c))\vee B)\wedge S_-$ (the second bracket in $W_0$); by Lemma~\ref{rq:lem:rel}(1), (2) and \eqref{ip:eq:corner},
\[
 \operatorname{rel}(a_i\wedge b_i,W_0)\le\operatorname{rel}\bigl(a_i\wedge b_i,(U((\xi,c))\vee B)\wedge S_-\bigr)=\operatorname{rel}(a_i\wedge b_i,U((\xi,c))\vee B)\le\delta .
\]
As $B'\le B\le W_0$, (S1) and Lemma~\ref{rq:lem:rel}(2), (1) give $\operatorname{rel}(a_0,W_0)\le\operatorname{rel}(U((\xi+e,c-\beta-k\eta)),B)\le\varepsilon/4$ and
\[
 \operatorname{rel}(b_{2k+1},W_0)\le\operatorname{rel}(U((\xi-e,c+\beta-(k+1)\eta)),B)\le\varepsilon/4.
\]
By Lemma~\ref{rq:lem:rel}(1), (5),
\[
 \operatorname{rel}(U((\xi,c-\eta)),W_0)\le\varepsilon/4+(2k+1)\delta+\varepsilon/4=\varepsilon.
\]
As $\varepsilon$ is arbitrary, (R5) gives Step 1.

\emph{Step 2.} Let $u=U((\xi,c))$, so $\operatorname{rel}(u,B)<\infty$ by Lemma~\ref{ip:lem:deep}. For $\eta>0$, $U((\xi,c-\eta))\vee B\le W_0$ (as $B\le W_0$), so by (R3), (R4), Lemma~\ref{rq:lem:rel}(1) and (S5),
\[
 \operatorname{rel}(u,B)=\operatorname{rel}(u\vee B,U((\xi,c-\eta))\vee B)+\operatorname{rel}(U((\xi,c-\eta))\vee B,B)\ge\operatorname{rel}(u,W_0)+e^{-\eta}\operatorname{rel}(u,B),
\]
i.e.\ $\operatorname{rel}(u,W_0)\le(1-e^{-\eta})\operatorname{rel}(u,B)\to0$ $(\eta\to0)$. By (R5), $u\le W_0$.
\end{proof}

\emph{Proofs of the main statements.}

\begin{proof}[Proof of Lemma~\ref{ip:lem:conv}]
These are (S2), (S3), (S4) for $\Sigma(\mathcal R)$, proved in Lemma~\ref{ip:lem:sys}(1) ($L(b)\in\mathfrak B$, $H(a)\in\mathfrak S$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ip:thm:meet}]
Apply Proposition~\ref{ip:prop:meetsys}(3), (2) to $\Sigma(\mathcal R)$ (Lemma~\ref{ip:lem:sys}(1)) with $B=L(b)$; there $\vee=+$, $\wedge=\cap$, $\le{}=\subseteq$, and $\mathfrak B=\{L(b')\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ip:thm:split}]
Let $W_0$ be the right side of the first identity. Proposition~\ref{ip:prop:splitsys} for $\Sigma(\mathcal R)$ with $B=L(b)$ gives $U((\xi,c))\subseteq W_0$; as $L(b)\subseteq W_0\subseteq U((\xi,c))+L(b)$, the first identity follows.

For the second, put $H=H(a)$, $K=K((\zeta,d))$, $K_\pm=K((\zeta\pm e,d\mp\beta))$. Proposition~\ref{ip:prop:splitsys} for $\Sigma^{\rm op}(\mathcal R)$ (Lemma~\ref{ip:lem:sys}(2)) with the tag $(\zeta,-d)$, the vector $e$, the number $-\beta$ and $B=H\in\mathfrak B^{\rm op}$ reads, since $U^{\rm op}((\zeta,-d))=K$, $U^{\rm op}((\zeta+e,-d+\beta))=K_+$, $U^{\rm op}((\zeta-e,-d-\beta))=K_-$,
\begin{equation}\label{ip:eq:dualkey}
 \bigl[(K\cap H)+(K_+\cap H)\bigr]\cap\bigl[(K\cap H)+(K_-\cap H)\bigr]\subseteq K .
\end{equation}
Let $X=H\cap K_+$ and $Y=(H\cap K_-)+K\supseteq K$. By modularity the left side of the second identity is $(K+X)\cap Y=K+(X\cap Y)$. Now $X\cap Y\subseteq(K\cap H)+(K_+\cap H)$ (as $X\subseteq K_+\cap H$), and $X\cap Y\subseteq H\cap Y=(H\cap K_-)+(H\cap K)$ by modularity; by \eqref{ip:eq:dualkey}, $X\cap Y\subseteq K$. Hence the left side is contained in $K$; conversely $K\subseteq K+X$ and $K\subseteq Y$ give $K\subseteq(K+X)\cap Y$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ip:prop:op}]
Let $a=(\xi,c)$, $K^0=K((0,0))$, $C_+=C^a_e(b)$ and $C_-=C^a_{-e}(-b)$; the members of the family defining $C_-$ are $U((\xi-ye,c+yb))+K^0$. By Proposition~\ref{rq:prop:cut}(1) (the member $y=0$), $K^0\subseteq C_\pm\subseteq U(a)+K^0$, so it remains to show $U(a)\subseteq C_++C_-$. Let $\varepsilon>0$.

By Proposition~\ref{rq:prop:cut}(2) choose finite $Y,Z\subseteq[0,\infty)$ with $\operatorname{rel}(V_+,C_+)\le\varepsilon/2$, $\operatorname{rel}(V_-,C_-)\le\varepsilon/2$, where $V_+=\bigcap_{y\in Y}(U((\xi+ye,c-yb))+K^0)$ and
\[
 V_-=\bigcap_{y\in Z}(U((\xi-ye,c+yb))+K^0).
\]
Let $x=\max(Y\cup Z\cup\{1\})$, and for $R\ge0$
\[
 I_\pm=(U(a)+K_R)\cap(U((\xi\pm xe,c\mp xb))+K_R).
\]
By Theorem~\ref{ip:thm:split} (first identity, with $xe$, $xb$ and the family $((0,-R))$), $U(a)\subseteq I_++I_-$.

We show $\operatorname{rel}(I_+,V_+)\to0$ as $R\to\infty$. Let $a_1=(\xi+xe,c-xb)$. For $y\in Y$, $\theta=y/x\in[0,1]$ and $a_\theta=(\xi+ye,c-yb)$ (with $a_0=a$). As $K_R\subseteq I_+\subseteq U(a)+K_R\subseteq(U(a)+U(a_1))+K_R$, modularity gives $I_+=(I_+\cap(U(a)+U(a_1)))+K_R$, and $K_R\subseteq K^0$ for $R\ge0$; by Lemma~\ref{rq:lem:rel}(2) and Theorem~\ref{ip:thm:meet}(1) with the family $((0,0))$,
\[
 \operatorname{rel}(I_+,U(a_\theta)+K^0)=\operatorname{rel}\bigl(I_+\cap(U(a)+U(a_1)),U(a_\theta)+K^0\bigr)\to0\quad(R\to\infty).
\]
By Lemma~\ref{rq:lem:rel}(5),
\[
 \operatorname{rel}(I_+,V_+)\le\sum_{y\in Y}\operatorname{rel}(I_+,U(a_\theta)+K^0)\to0.
\]
The same argument with $(e,b,Y)$ replaced by $(-e,-b,Z)$, that is, with $a_1=(\xi-xe,c+xb)$ and $a_\theta=(\xi-ye,c+yb)$ for $y\in Z$, $\theta=y/x$, gives $\operatorname{rel}(I_-,V_-)\to0$. By Lemma~\ref{rq:lem:rel}(1), (5),
\[
 \begin{aligned}
 \operatorname{rel}(U(a),C_++C_-)&\le\operatorname{rel}(I_+,V_+)+\operatorname{rel}(I_-,V_-)+\operatorname{rel}(V_+,C_+)+\operatorname{rel}(V_-,C_-)\\
 &\le\operatorname{rel}(I_+,V_+)+\operatorname{rel}(I_-,V_-)+\varepsilon,
 \end{aligned}
\]
and letting $R\to\infty$, $\operatorname{rel}(U(a),C_++C_-)\le\varepsilon$. Hence it is $0$, and $U(a)\subseteq C_++C_-$ by (C2).
\end{proof}


\subsection{Cuts and the one-variable Gaussian law of a realized Euclidean rank}\label{cu:sss:cu}
We study the cuts of a realization of a Euclidean tagged rank (Definition~\ref{rl:def:euc}) modulo the kernel of the trivial tag: their monotonicity, continuity and limits (Lemma~\ref{cu:lem:mono}), separation of cuts at strictly separated thresholds (Lemma~\ref{cu:lem:sep}), change of the base tag (Lemma~\ref{cu:lem:change}), approximation by moving kernels (Lemma~\ref{cu:lem:kernel}), addition of directions (Lemma~\ref{cu:lem:sum}) and the recovery of a column from its cuts (Lemma~\ref{cu:lem:recover}).

From these we obtain the one-variable law of the cuts (Lemma~\ref{cu:lem:stair}, Proposition~\ref{cu:prop:law}), the value on two columns (Proposition~\ref{cu:prop:max}) and its covector form (Lemma~\ref{cu:lem:dual}, Corollary~\ref{cu:cor:max}); the last result, Corollary~\ref{cu:cor:G}, gives the Gaussian two-column values of the rank of a flat used in Lemma~\ref{ex2:lem:gauss}.

We use the calculus of \S\ref{rq:sss:rq} (relative lattices, Definition~\ref{rq:def:rellat} and Lemma~\ref{rq:lem:rel}; Lemma~\ref{rq:lem:one}; agreement, Proposition~\ref{rq:prop:agree}; greatest lower bounds, Lemma~\ref{rq:lem:glb}; cuts, Proposition~\ref{rq:prop:cut}) and of \S\ref{ip:sss:ip} (Lemma~\ref{ip:lem:conv}, Theorem~\ref{ip:thm:split}, Proposition~\ref{ip:prop:op}). In \cite{abcQ} this is \S47.1 and the first part of \S47.2.

\emph{Setting.} Let $q\ge0$, $E=\R^q$, $N'$ a Euclidean tagged rank on $(E,E)$ and $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N'$ (it exists by Proposition~\ref{rl:inp:real}). Put $K=K((0,0))$ and, for a tag $a$, $\overline U(a)=U(a)+K$. For $a=(\xi,c)$, $e\in E$ and $b\in\R$ let $C^a_e(b)$ be the cut of Proposition~\ref{ip:prop:op}, i.e.\ $C^a_e(b)=\operatorname{Ct}^{(0,0)}_\gamma(c,b)$ with $\gamma(y)=\xi+ye$ (Definition~\ref{rq:def:cut}), the greatest lower bound in $(\mathcal D(\{1\}),\subseteq)$ of
\[
 \overline U\bigl(a+y(e,-b)\bigr)=U((\xi+ye,c-yb))+K,\qquad y\ge0,
\]
and put $D^a_e(b)=C^a_{-e}(-b)$, the greatest lower bound of $\overline U(a-y(e,-b))$, $y\ge0$. Here $a+y(e,-b)=(\xi+ye,c-yb)$. For $c,b\in\R$ put $C_e(c,b)=C^{(0,c)}_e(b)$, $H(c)=\overline U((0,c))$, and $H(-\infty)=K$, $C_e(-\infty,b)=K$, $e^{-\infty}=0$. $Z$ is a standard Gaussian variable.

\emph{Measuring modulo $K$.} Let $\mathcal D_K$ be the set of $X\in\mathcal D(\{1\})$ with $K\subseteq X$ and $\operatorname{rel}(X,K)<\infty$, and $\operatorname d_K(X)=\operatorname{rel}(X,K)$ for $X\in\mathcal D_K$. $\mathcal D(\{1\})$ is a strict relative lattice (after Definition~\ref{rq:def:rellat}).

\begin{lemma}\label{cu:lem:d}
Let $X,Y\in\mathcal D_K$ and $a=(\xi,c)$ a tag.
\begin{enumerate}
\item If $X\subseteq Y$, then $\operatorname{rel}(Y,X)=\operatorname d_K(Y)-\operatorname d_K(X)\ge0$; if moreover $\operatorname d_K(X)=\operatorname d_K(Y)$, then $X=Y$.
\item $X+Y,X\cap Y\in\mathcal D_K$, $\operatorname d_K(X+Y)+\operatorname d_K(X\cap Y)=\operatorname d_K(X)+\operatorname d_K(Y)$ and $\operatorname{rel}(X,Y)=\operatorname d_K(X+Y)-\operatorname d_K(Y)$.
\item $\operatorname d_K(\overline U(a))=e^{c+|\xi|^2/2}$, and every $X\in\mathcal D(\{1\})$ with $K\subseteq X\subseteq\overline U(a)$ lies in $\mathcal D_K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (R4), $\operatorname{rel}(Y,K)=\operatorname{rel}(Y,X)+\operatorname{rel}(X,K)$; if the difference is $0$, (R5) gives $Y\subseteq X$. (2) By (R4), (R3), (R2) and (R4),
\[
 \operatorname{rel}(X+Y,K)=\operatorname{rel}(X+Y,Y)+\operatorname{rel}(Y,K)=\operatorname{rel}(X,X\cap Y)+\operatorname d_K(Y)=\operatorname d_K(X)-\operatorname{rel}(X\cap Y,K)+\operatorname d_K(Y),
\]
all terms finite since
\[
 \operatorname{rel}(X\cap Y,K)\le\operatorname d_K(X),\qquad \operatorname{rel}(X+Y,K)\le\operatorname d_K(X)+\operatorname d_K(Y)
\]
(Lemma~\ref{rq:lem:rel}(1),(5)). By (R3) and (1),
\[
 \operatorname{rel}(X,Y)=\operatorname{rel}(X+Y,Y)=\operatorname d_K(X+Y)-\operatorname d_K(Y).
\]
(3) By (R3) and Lemma~\ref{ip:lem:conv}, $\operatorname{rel}(U(a)+K,K)=\operatorname{rel}(U(a),K((0,0)))=e^{c+|\xi|^2/2}$; the second assertion is Lemma~\ref{rq:lem:rel}(1).
\end{proof}

By Proposition~\ref{rq:prop:cut}(1), $K\subseteq C^a_e(b)\subseteq\overline U(a+y(e,-b))$ $(y\ge0)$, so $C^a_e(b),D^a_e(b)\in\mathcal D_K$, and every $X\in\mathcal D(\{1\})$ contained in all $\overline U(a+y(e,-b))$, $y\ge0$, is contained in $C^a_e(b)$. By Proposition~\ref{ip:prop:op} and Lemma~\ref{cu:lem:d}(2),
\begin{equation}\label{cu:eq:op}
 C^a_e(b)+D^a_e(b)=\overline U(a),\qquad \operatorname d_K(C^a_e(b))+\operatorname d_K(D^a_e(b))\ge\operatorname d_K(\overline U(a)).
\end{equation}

\emph{Monotonicity and limits.}

\begin{lemma}\label{cu:lem:mono}
Let $a=(\xi,c)$ be a tag and $e\in E$.
\begin{enumerate}
\item $b\le b'\Rightarrow C^a_e(b')\subseteq C^a_e(b)$ and $D^a_e(b)\subseteq D^a_e(b')$; $c\le c'\Rightarrow C_e(c,b)\subseteq C_e(c',b)$.
\item $\lim_{b'\uparrow b}\operatorname d_K(C^a_e(b'))=\operatorname d_K(C^a_e(b))$ and $\lim_{b'\downarrow b}\operatorname d_K(D^a_e(b'))=\operatorname d_K(D^a_e(b))$.
\item $\operatorname d_K(C^a_e(b))\le e^{c-b+|\xi+e|^2/2}$, $\operatorname d_K(D^a_e(b))\le e^{c+b+|\xi-e|^2/2}$, and
\[
\begin{gathered} \lim_{b\to+\infty}\operatorname d_K(C^a_e(b))=0=\lim_{b\to-\infty}\operatorname d_K(D^a_e(b)),\\  \lim_{b\to-\infty}\operatorname d_K(C^a_e(b))=\operatorname d_K(\overline U(a))=\lim_{b\to+\infty}\operatorname d_K(D^a_e(b)).\end{gathered}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Proposition~\ref{rq:prop:cut}(3); for $D$ apply it to $C^a_{-e}$ at $-b'\le-b$. (2) By Proposition~\ref{rq:prop:cut}(4) ($N'$ has height scaling), $C^a_e(b)$ is the greatest lower bound of $\mathcal S=\{C^a_e(b'):b'<b\}$. Lemma~\ref{rq:lem:glb} with $B_0=K$ and $A_0=C^a_e(b-1)$ gives, for $\varepsilon>0$, a finite $\mathcal T\subseteq\mathcal S$ with $\operatorname{rel}(\bigcap\mathcal T,C^a_e(b))\le\varepsilon$ (the greatest lower bound is unique).

By (1), $\bigcap\mathcal T=C^a_e(b'_0)$ with $b'_0=\max$ of the thresholds in $\mathcal T$, $b'_0<b$. For $b'\in[b'_0,b)$, (1) and Lemma~\ref{cu:lem:d}(1) give
\[
 0\le\operatorname d_K(C^a_e(b'))-\operatorname d_K(C^a_e(b))\le\operatorname d_K(C^a_e(b'_0))-\operatorname d_K(C^a_e(b))=\operatorname{rel}(C^a_e(b'_0),C^a_e(b))\le\varepsilon .
\]
The statement for $D^a_e$ is the one for $C^a_{-e}$ at $-b'\uparrow-b$. (3) The bounds are $y=1$ and Lemma~\ref{cu:lem:d}(3); they give the two limits $0$. As $C^a_e(b)\subseteq\overline U(a)$, \eqref{cu:eq:op} gives
\[
 \operatorname d_K(\overline U(a))-\operatorname d_K(D^a_e(b))\le\operatorname d_K(C^a_e(b))\le\operatorname d_K(\overline U(a)),
\]
hence the third limit, as $\lim_{b\to-\infty}\operatorname d_K(D^a_e(b))=0$.

As $D^a_e(b)=C^a_{-e}(-b)\subseteq\overline U(a)$ (Proposition~\ref{rq:prop:cut}(1) at $y=0$), \eqref{cu:eq:op} gives
\[
 \operatorname d_K(\overline U(a))-\operatorname d_K(C^a_e(b))\le\operatorname d_K(D^a_e(b))\le\operatorname d_K(\overline U(a)),
\]
and $\lim_{b\to+\infty}\operatorname d_K(C^a_e(b))=0$ gives the fourth limit.
\end{proof}

\emph{Separation, change of base and moving kernels.}

\begin{lemma}[Separated thresholds]\label{cu:lem:sep}
Let $e\in E$, $u<m<v$, $a_0$ a tag and $(a_i)_{i\in\iota}$, $(a'_j)_{j\in\kappa}$ finite families of tags, $a_i=(\xi_i,c_i)$, $a'_j=(\xi'_j,c'_j)$. Put
\[
 P=\sum_{i\in\iota}C^{a_i}_e(v),\qquad Q=\sum_{j\in\kappa}D^{a'_j}_e(u),\qquad T_y=(U(a_0)\cap K((ye,-ym)))+K\quad(y\ge0)
\]
(empty sums are $K$). Then $P,Q,T_y\in\mathcal D_K$ and for $y\ge0$
\begin{equation}\label{cu:eq:sep}
 \operatorname d_K\bigl((T_y+P)\cap Q\bigr)\le\sum_{i\in\iota}e^{c_i+|\xi_i|^2/2-y(v-m)}+\sum_{j\in\kappa}e^{c'_j+|\xi'_j|^2/2-y(m-u)}\xrightarrow[y\to\infty]{}0,\qquad P\cap Q=K .
\end{equation}
\end{lemma}

\begin{proof}
$P,Q,T_y\in\mathcal D_K$ by Lemma~\ref{cu:lem:d}(2),(3). Fix $y\ge0$ and put $t_i=a_i+y(e,-v)=(\xi_i+ye,c_i-yv)$, $t'_j=a'_j-y(e,-u)=(\xi'_j-ye,c'_j+yu)$, $k_\pm=(\pm ye,\mp ym)$, and let $S$ be the sum of $U(a_0)$, the $U(t_i)$ and the $U(t'_j)$. By Theorem~\ref{ip:thm:split} (second identity, with $\zeta=0$, $d=0$, $ye$ and $ym$ in place of $e$ and $\beta$),
\[
 X_+\cap X_-=K,\qquad X_\pm=(S\cap K(k_\pm))+K .
\]
Put
\[
 \begin{gathered}
 P_y=\sum_i((U(t_i)\cap K(k_+))+K),\\
 Q_y=\sum_j((U(t'_j)\cap K(k_-))+K),\qquad P'_y=\sum_i\overline U(t_i),\\
 Q'_y=\sum_j\overline U(t'_j).
 \end{gathered}
\]
Then $T_y+P_y\subseteq X_+$ and $Q_y\subseteq X_-$, so $(T_y+P_y)\cap Q_y\subseteq K$; and $P\subseteq P'_y$, $Q\subseteq Q'_y$ (Proposition~\ref{rq:prop:cut}(1) at the parameter $y$). By Lemma~\ref{rq:lem:rel}(4) (with $X=K$), (R2) and Lemma~\ref{ip:lem:conv},
\begin{gather*}
 \operatorname{rel}\bigl(\overline U(t_i),(U(t_i)\cap K(k_+))+K\bigr)\le\operatorname{rel}(U(t_i),K(k_+))=e^{c_i-yv+ym+|\xi_i|^2/2},\\ \operatorname{rel}\bigl(\overline U(t'_j),(U(t'_j)\cap K(k_-))+K\bigr)\le e^{c'_j+yu-ym+|\xi'_j|^2/2}.
\end{gather*}
By Lemma~\ref{rq:lem:rel}(1), (4), (5),
\[
 \begin{aligned}
 \operatorname d_K((T_y+P)\cap Q)&\le\operatorname{rel}\bigl((T_y+P'_y)\cap Q'_y,(T_y+P_y)\cap Q_y\bigr)+\operatorname{rel}\bigl((T_y+P_y)\cap Q_y,K\bigr)\\
 &\le\operatorname{rel}(P'_y,P_y)+\operatorname{rel}(Q'_y,Q_y)+0\\
 &\le\sum_i\operatorname{rel}\bigl(\overline U(t_i),(U(t_i)\cap K(k_+))+K\bigr)+\sum_j\operatorname{rel}\bigl(\overline U(t'_j),(U(t'_j)\cap K(k_-))+K\bigr),
 \end{aligned}
\]
which is \eqref{cu:eq:sep}. As $P\cap Q\subseteq(T_y+P)\cap Q$ for all $y$, $\operatorname d_K(P\cap Q)=0$, and $P\cap Q=K$ by Lemma~\ref{cu:lem:d}(1).
\end{proof}

\begin{lemma}[Change of the base tag]\label{cu:lem:change}
For tags $a,a'$, $e\in E$ and $b\in\R$: $C^a_e(b)\cap\overline U(a')\subseteq C^{a'}_e(b)$. In particular, for $c''\le c$, $H(c'')\cap C_e(c,b)=C_e(c'',b)$ $(c''\in[-\infty,\infty))$.
\end{lemma}

\begin{proof}
Let $X=C^a_e(b)\cap\overline U(a')\in\mathcal D_K$, and for $u<v<b$ put $A_r=C^{a'}_e(r)$, $D_r=D^{a'}_e(r)$. As $X\subseteq C^a_e(v)$ (Lemma~\ref{cu:lem:mono}(1)), Lemma~\ref{cu:lem:sep} with the families $(a,a')$ and $(a')$ gives
\[
 (X+A_v)\cap D_u\subseteq(C^a_e(v)+A_v)\cap D_u=K.
\]
As $X+A_v+D_u\subseteq\overline U(a')$, Lemma~\ref{cu:lem:d}(2) and \eqref{cu:eq:op} give
\[
 \operatorname d_K(X+A_v)=\operatorname d_K(X+A_v+D_u)-\operatorname d_K(D_u)\le\operatorname d_K(\overline U(a'))-\operatorname d_K(D_u)\le\operatorname d_K(A_u).
\]
As $A_b\subseteq A_v$, $\operatorname d_K(X+A_b)\le\operatorname d_K(X+A_v)\le\operatorname d_K(A_u)\to\operatorname d_K(A_b)$ $(u\uparrow b$, Lemma~\ref{cu:lem:mono}(2)$)$. So $\operatorname d_K(X+A_b)=\operatorname d_K(A_b)$ and $X\subseteq A_b$ (Lemma~\ref{cu:lem:d}(1)).

For the second statement ($c''>-\infty$): $\subseteq$ is the first with $a=(0,c)$, $a'=(0,c'')$; $\supseteq$ holds as $C_e(c'',b)\subseteq C_e(c,b)$ (Lemma~\ref{cu:lem:mono}(1)) and $C_e(c'',b)\subseteq H(c'')$ ($y=0$). For $c''=-\infty$ both sides are $K$.
\end{proof}

\begin{lemma}[Moving kernels]\label{cu:lem:kernel}
For a tag $a$, $e\in E$ and $b<b'$,
\[
 \lim_{y\to\infty}\operatorname{rel}\bigl((U(a)\cap K((ye,-yb')))+K,\ C^a_e(b)\bigr)=0 .
\]
\end{lemma}

\begin{proof}
Let $\varepsilon>0$. Fix $v\in(b,b')$; by Lemma~\ref{cu:lem:mono}(2) choose $u\in(b,v)$ with $\operatorname d_K(C^a_e(u))-\operatorname d_K(C^a_e(v))\le\varepsilon$, and put $m=(u+v)/2$, $A_r=C^a_e(r)$, $D_r=D^a_e(r)$, $Y_y=(U(a)\cap K((ye,-yb')))+K$.

As $-yb'\le-ym$ for $y\ge0$, $Y_y\subseteq T_y$ with $a_0=a$, and Lemma~\ref{cu:lem:sep} with the families $(a)$, $(a)$ gives $\delta_y=\operatorname d_K((T_y+A_v)\cap D_u)\to0$. As $Y_y+A_v\subseteq\overline U(a)$, Lemma~\ref{cu:lem:d}(2) and \eqref{cu:eq:op} give
\[
 \operatorname d_K(Y_y+A_v)=\operatorname d_K(Y_y+A_v+D_u)+\operatorname d_K((Y_y+A_v)\cap D_u)-\operatorname d_K(D_u)\le\operatorname d_K(A_u)+\delta_y .
\]
As $A_v\subseteq A_b$, Lemma~\ref{rq:lem:rel}(1) and Lemma~\ref{cu:lem:d}(2) give $\operatorname{rel}(Y_y,A_b)\le\operatorname{rel}(Y_y,A_v)=\operatorname d_K(Y_y+A_v)-\operatorname d_K(A_v)\le\varepsilon+\delta_y$.
\end{proof}

\begin{lemma}[Addition of directions]\label{cu:lem:sum}
For $e,f\in E$ and $c,b_1,b_2\in\R$: $C_e(c,b_1)\cap C_f(c,b_2)\subseteq C_{e+f}(c,b_1+b_2)$.
\end{lemma}

\begin{proof}
Let $y\ge0$ and $a'=(ye,c-yb_1)$. The left side $X$ lies in $C_e(c,b_1)\subseteq\overline U(a')$, so by Lemma~\ref{cu:lem:change}, $X\subseteq C_f(c,b_2)\cap\overline U(a')\subseteq C^{a'}_f(b_2)\subseteq\overline U(a'+y(f,-b_2))=\overline U((y(e+f),c-y(b_1+b_2)))$. As $y\ge0$ is arbitrary, $X\subseteq C_{e+f}(c,b_1+b_2)$.
\end{proof}

\begin{lemma}[Recovery of a column]\label{cu:lem:recover}
Let $e\in E$ and $c\in\R$. Then $C_e(c+b,b)\subseteq\overline U((e,c))$ for $b\in\R$, and for every $\varepsilon>0$ there is a finite $B\subset\R$ with
\[
 \operatorname{rel}\Bigl(\overline U((e,c)),\ \sum_{b\in B}C_e(c+b,b)\Bigr)\le\varepsilon .
\]
\end{lemma}

\begin{proof}
The inclusion is $y=1$. Let
\[
 \delta>0,\qquad a=(e,c-\delta),\qquad A(b)=C^a_e(b),\qquad D(b)=D^a_e(b).
\]
As $A(b+\delta)\subseteq A(b)\subseteq\overline U(a)=A(b+\delta)+D(b+\delta)$, modularity gives $A(b)=A(b+\delta)+(A(b)\cap D(b+\delta))$. By $y=1$,
\[
 D(b+\delta)\subseteq\overline U(a-(e,-(b+\delta)))=H(c+b),
\]
so Lemma~\ref{cu:lem:change} gives $A(b)\cap D(b+\delta)\subseteq C^a_e(b)\cap\overline U((0,c+b))\subseteq C_e(c+b,b)$, and
\[
 A(b)\subseteq A(b+\delta)+C_e(c+b,b)\quad(b\in\R).
\]
For $n\ge1$ and $S_n=\sum_{l=-n}^{n-1}C_e(c+l\delta,l\delta)$ this gives $A(-n\delta)\subseteq A(n\delta)+S_n$: by induction on $m=1,\dots,2n$,
\[
 A(-n\delta)\subseteq A\bigl((m-n)\delta\bigr)+\sum_{l=-n}^{m-n-1}C_e(c+l\delta,l\delta),
\]
the case $m=1$ being the last display with $b=-n\delta$, and the step $m\to m+1$ that display with $b=(m-n)\delta$, which gives $A((m-n)\delta)\subseteq A((m+1-n)\delta)+C_e(c+(m-n)\delta,(m-n)\delta)$; $m=2n$ is the assertion. So by \eqref{cu:eq:op} $\overline U(a)=A(-n\delta)+D(-n\delta)\subseteq A(n\delta)+D(-n\delta)+S_n$. By Lemma~\ref{rq:lem:rel}(1), (5) and $K\subseteq S_n$,
\[
 \operatorname{rel}(\overline U(a),S_n)\le\operatorname{rel}(A(n\delta),S_n)+\operatorname{rel}(D(-n\delta),S_n)\le\operatorname d_K(A(n\delta))+\operatorname d_K(D(-n\delta))\xrightarrow[n\to\infty]{}0
\]
(Lemma~\ref{cu:lem:mono}(3)). By Lemma~\ref{cu:lem:d}(1),(3), $\operatorname{rel}(\overline U((e,c)),\overline U(a))=(1-e^{-\delta})e^{c+|e|^2/2}$, and by Lemma~\ref{rq:lem:rel}(1),
\[
 \operatorname{rel}(\overline U((e,c)),S_n)\le(1-e^{-\delta})e^{c+|e|^2/2}+\operatorname d_K(A(n\delta))+\operatorname d_K(D(-n\delta)).
\]
Choose $\delta$ with $(1-e^{-\delta})e^{c+|e|^2/2}\le\varepsilon/2$, then $n$ with the last two terms $\le\varepsilon/2$, and $B=\{l\delta:-n\le l<n\}$.
\end{proof}

\emph{The one-variable law.}

\begin{lemma}\label{cu:lem:height}
For $e\in E$ there is a unique Borel probability measure $\mu_e$ on $\R$ with $\mu_e([b,\infty))=\operatorname d_K(C_e(0,b))$ $(b\in\R)$. For $c\in[-\infty,\infty)$, $b\in\R$ and $s>0$,
\[
 \operatorname d_K(C_e(c,b))=e^c\mu_e([b,\infty)),\qquad C_{se}(c,b)=C_e(c,b/s),\qquad \mu_{se}=\text{image of }\mu_e\text{ under }x\mapsto sx .
\]
\end{lemma}

\begin{proof}
Let $R(t)=\operatorname d_K(C_e(0,-t))$. By Lemma~\ref{cu:lem:mono}, $R$ is nondecreasing and right continuous with $R(-\infty)=0$ and $R(+\infty)=\operatorname d_K(H(0))=1$ (Lemma~\ref{cu:lem:d}(3)). By \cite[Theorem~12.4 (3rd ed.)]{Billingsley} there is a probability measure $\nu$ with $\nu((-\infty,t])=R(t)$; its image $\mu_e$ under $x\mapsto-x$ satisfies $\mu_e([b,\infty))=R(-b)$. Uniqueness holds as the sets $[b,\infty)$ form a $\pi$-system generating the Borel sets.

For $c\in\R$, $\mathcal R^{(c)}=(W,\mathcal D,\operatorname{rel},U(\cdot+c),K)$ is a realization of $e^cN'$ by (N5) ($U(\cdot+c)$ is monotone). The cut $C_e(0,b)$ formed in $\mathcal R^{(c)}$ is the greatest lower bound of $U((ye,c-yb))+K$, $y\ge0$, i.e.\ it equals $C_e(c,b)$.

By Proposition~\ref{rq:prop:cut}(5) with $k_0=(0,0)$, the cuts $C_e(0,b)$ in $\mathcal R$ and in $\mathcal R^{(c)}$ correspond under $\approx$ of Proposition~\ref{rq:prop:agree}; so do $K$ and $K$ (Proposition~\ref{rq:prop:agree}(1) for the data with $\iota=\kappa=\nu=\varnothing$, whose presented subspace is $L^{\{1\}}=K$).

Proposition~\ref{rq:prop:agree}(3) with the factor $e^c$ gives
\[
 \operatorname{rel}(C_e(c,b),K)=e^c\operatorname{rel}(C_e(0,b),K).
\]
For $c=-\infty$ both sides are $0$. The substitution $y'=sy$ maps $\{\overline U((yse,c-yb)):y\ge0\}$ onto $\{\overline U((y'e,c-y'b/s)):y'\ge0\}$, so $C_{se}(c,b)=C_e(c,b/s)$, and $\mu_{se}([b,\infty))=\mu_e([b/s,\infty))=\mu_e(\{x:sx\ge b\})$; uniqueness gives the last claim.
\end{proof}

\begin{lemma}[Staircase]\label{cu:lem:stair}
Let $e\in E$, $c'\in[-\infty,\infty)$, $\varphi:\R\to\R$ nondecreasing and $b_1<\dots<b_n$. Then
\[
 \operatorname d_K\Bigl(H(c')+\sum_{i=1}^nC_e(\varphi(b_i),b_i)\Bigr)=\int_\R\max\Bigl(e^{c'},\max_{1\le i\le n}e^{\varphi(b_i)}\mathbf 1_{x\ge b_i}\Bigr)\,d\mu_e(x).
\]
\end{lemma}

\begin{proof}
Put $\varphi_i=\varphi(b_i)$. If $\varphi_i\le c'$, then $C_e(\varphi_i,b_i)\subseteq H(\varphi_i)\subseteq H(c')$ and $e^{\varphi_i}\le e^{c'}$, so the terms with $\varphi_i\le c'$ change neither side; as $\varphi$ is nondecreasing, they are the terms with $i<k$ for some $k\in\{1,\dots,n+1\}$. If $k=n+1$, both sides equal $e^{c'}$ (Lemma~\ref{cu:lem:d}(3), $\mu_e(\R)=1$).

Otherwise put $\psi_{k-1}=c'$, $\psi_i=\varphi_i$ $(k\le i\le n)$, $T_{k-1}=H(c')$ and $T_i=T_{i-1}+C_e(\varphi_i,b_i)$ $(k\le i\le n)$. For $k\le i\le n$,
\begin{equation}\label{cu:eq:overlap}
 T_{i-1}\cap C_e(\varphi_i,b_i)=C_e(\psi_{i-1},b_i).
\end{equation}
Indeed $T_{i-1}\subseteq H(\psi_{i-1})$ (each $C_e(\psi_l,b_l)\subseteq H(\psi_l)$ and $H$ is monotone), so Lemma~\ref{cu:lem:change} ($\psi_{i-1}\le\varphi_i$) gives $\subseteq$; conversely $C_e(\psi_{i-1},b_i)\subseteq C_e(\varphi_i,b_i)$, and $C_e(\psi_{i-1},b_i)\subseteq C_e(\psi_{i-1},b_{i-1})\subseteq T_{i-1}$ if $i>k$, $C_e(c',b_k)\subseteq H(c')=T_{k-1}$ if $i=k$ (Lemma~\ref{cu:lem:mono}(1)). By Lemma~\ref{cu:lem:d}(2), \eqref{cu:eq:overlap} and Lemma~\ref{cu:lem:height},
\[
 \operatorname d_K(T_n)=e^{c'}+\sum_{i=k}^n\bigl(e^{\varphi_i}-e^{\psi_{i-1}}\bigr)\mu_e([b_i,\infty))=\int_\R\Bigl(e^{c'}+\sum_{i=k}^n\bigl(e^{\varphi_i}-e^{\psi_{i-1}}\bigr)\mathbf 1_{x\ge b_i}\Bigr)d\mu_e(x).
\]
For $x\in\R$ let $l$ be the largest $i\in\{k-1,\dots,n\}$ with $i=k-1$ or $b_i\le x$; the integrand telescopes to $e^{\psi_l}=\max(e^{c'},\max_ie^{\varphi_i}\mathbf 1_{x\ge b_i})$.
\end{proof}

\begin{proposition}[Two columns]\label{cu:prop:max0}
For $e\in E$, $c\in\R$ and $c'\in[-\infty,\infty)$,
\[
 \operatorname d_K\bigl(\overline U((e,c))+H(c')\bigr)=\int_\R\max\bigl(e^{c'},e^{c+x}\bigr)\,d\mu_e(x).
\]
\end{proposition}

\begin{proof}
For finite $B\subset\R$ let $S_B=\sum_{b\in B}C_e(c+b,b)$ and
\[
 f_B(x)=\max(e^{c'},\max_{b\in B}e^{c+b}\mathbf 1_{x\ge b}).
\]
By Lemma~\ref{cu:lem:recover}, $S_B+H(c')\subseteq\overline U((e,c))+H(c')$, and for $\varepsilon>0$ there is $B$ with $\operatorname{rel}(\overline U((e,c))+H(c'),S_B+H(c'))\le\operatorname{rel}(\overline U((e,c)),S_B)\le\varepsilon$ (Lemma~\ref{rq:lem:rel}(4)).

By Lemma~\ref{cu:lem:d}(1), $\operatorname d_K(\overline U((e,c))+H(c'))=\sup_B\operatorname d_K(S_B+H(c'))$, and by Lemma~\ref{cu:lem:stair} with $\varphi(b)=c+b$, $\operatorname d_K(S_B+H(c'))=\int f_B\,d\mu_e$. Now $f_B(x)\le\max(e^{c'},e^{c+x})$, and for $B_n=2^{-n}\Z\cap[-n,n]$ the functions $f_{B_n}$ increase pointwise to $\max(e^{c'},e^{c+x})$; by monotone convergence $\sup_B\int f_B\,d\mu_e=\int\max(e^{c'},e^{c+x})\,d\mu_e$.
\end{proof}

\begin{proposition}[One-variable law]\label{cu:prop:law}
For $e\in E$, $\mu_e$ is the law of $|e|Z$; that is, $\operatorname d_K(C_e(c,b))=e^c\Pr(b\le|e|Z)$ for $c,b\in\R$.
\end{proposition}

\begin{proof}
Let $s>0$. By Proposition~\ref{cu:prop:max0} for $se$, $c=0$, $c'=-\infty$, by Lemma~\ref{cu:lem:d}(3) and Lemma~\ref{cu:lem:height},
\[
 \int_\R e^{sx}\,d\mu_e(x)=\int_\R e^{x}\,d\mu_{se}(x)=\operatorname d_K(\overline U((se,0)))=e^{s^2|e|^2/2}=\mathbb E\,e^{s|e|Z}.
\]
So $\mu=\mu_e$ and $\mu'=\operatorname{law}(|e|Z)$ are probability measures with $\int e^{sx}d\mu=\int e^{sx}d\mu'<\infty$ for $s\in(0,2)$. Put $m=\int e^xd\mu\in(0,\infty)$ and $\nu=m^{-1}e^x\mu$, $\nu'=m^{-1}e^x\mu'$, probability measures with $g(t)=\int e^{tx}d\nu=\int e^{tx}d\nu'<\infty$ for $|t|<1$.

For $|t|<1$, $\int e^{|tx|}d\nu\le g(t)+g(-t)<\infty$, so all moments $\alpha_k=\int x^kd\nu$ are finite, $\sum_k|\alpha_k||t|^k/k!\le\int e^{|tx|}d\nu<\infty$ and, by dominated convergence, $g(t)=\sum_k\alpha_kt^k/k!$; the same holds for $\nu'$ with moments $\alpha'_k$.

Equal power series on $(-1,1)$ have equal coefficients, so $\alpha_k=\alpha'_k$ for all $k$, and the series has a positive radius of convergence. By \cite[Theorem~30.1 (3rd ed.)]{Billingsley}, $\nu=\nu'$, hence $\mu(A)=m\int_Ae^{-x}d\nu=\mu'(A)$ for Borel $A$. The second statement is Lemma~\ref{cu:lem:height}.
\end{proof}

\begin{proposition}[Value on two columns]\label{cu:prop:max}
For $e\in E$, $c\in\R$ and $c'\in[-\infty,\infty)$,
\[
 \operatorname d_K\bigl(\overline U((e,c))+H(c')\bigr)=\mathbb E\exp\max\bigl(c+|e|Z,c'\bigr),
\]
and, if $c'\in\R$, $N'((0,0),((e,c),(0,c'));(1\ 1))=\mathbb E\exp\max(c+|e|Z,c')$.
\end{proposition}

\begin{proof}
The first identity is Propositions~\ref{cu:prop:max0} and~\ref{cu:prop:law}. By Lemma~\ref{rq:lem:one} and (R3),
\[
 N'\bigl((0,0),((e,c),(0,c'));(1\ 1)\bigr)=\operatorname{rel}\bigl(U((e,c))+U((0,c')),K\bigr)=\operatorname d_K\bigl(\overline U((e,c))+H(c')\bigr). \qedhere
\]
\end{proof}

\emph{The covector version.} For a tag $t=(\xi,h)$ put $t^-=(\xi,-h)$, componentwise on families.

\begin{lemma}\label{cu:lem:dual}
For a Euclidean tagged rank $N'$ on $(E,E)$, $N^\vee(b,a;m)=N'(a^-,b^-;m^{\mathsf T})$ $(b\in\operatorname{Tag}(E)^\kappa$, $a\in\operatorname{Tag}(E)^\iota$, $m\in\Q^{\kappa\times\iota})$ is a Euclidean tagged rank on $(E,E)$.
\end{lemma}

\begin{proof}
(N1): $N^\vee(b,a;0)=N'(a^-,b^-;0)=0$. (N2): for $q\in\Q^{\iota\times\iota'}$ and $a'$ with $a'_{i'}\le a_i$ whenever $q_{ii'}\ne0$, we have $a^-_i\le a'^-_{i'}$ whenever $(q^{\mathsf T})_{i'i}\ne0$, and (N3) for $N'$ with $p=q^{\mathsf T}$ gives $N^\vee(b,a';mq)=N'(a'^-,b^-;q^{\mathsf T}m^{\mathsf T})\le N'(a^-,b^-;m^{\mathsf T})$. (N3): for $p\in\Q^{\kappa'\times\kappa}$ and $b'$ with $b_k\le b'_{k'}$ whenever $p_{k'k}\ne0$, we have $b'^-_{k'}\le b^-_k$ whenever $(p^{\mathsf T})_{kk'}\ne0$, and (N2) for $N'$ with $q=p^{\mathsf T}\in\Q^{\kappa\times\kappa'}$ gives $N^\vee(b',a;pm)=N'(a^-,b'^-;m^{\mathsf T}p^{\mathsf T})\le N'(a^-,b^-;m^{\mathsf T})=N^\vee(b,a;m)$. (N4): the transpose of $\left(\begin{smallmatrix}m&w\\0&m'\end{smallmatrix}\right)$ (covectors $\kappa\sqcup\kappa'$, columns $\iota\sqcup\iota'$) has the block $w^{\mathsf T}$ in covectors $\iota'$, columns $\kappa$ and $0$ in covectors $\iota$, columns $\kappa'$; listing the groups as $(\iota',\kappa')$ first and $(\iota,\kappa)$ second, it is $\left(\begin{smallmatrix}m'^{\mathsf T}&w^{\mathsf T}\\0&m^{\mathsf T}\end{smallmatrix}\right)$, and (N4) for $N'$ gives (N4) for $N^\vee$. (N5): $(a+t)^-=a^--t$ and $(b+t)^-=b^--t$, so (N5) for $N'$ gives $N^\vee(b,a+t;m)=e^tN^\vee(b,a;m)$ and $N^\vee(b+t,a;m)=e^{-t}N^\vee(b,a;m)$.

As $t\mapsto t^-$ is affine, $((\xi_\theta,\beta_\theta))^-=((1-\theta)\xi+\theta\xi',-\beta_\theta)$, and the first (second) inequality of Definition~\ref{rl:def:euc} for $N^\vee$ is the second (first) for $N'$. Finally
\[
 N^\vee((\zeta,0),(\xi,0))=N'((\xi,0),(\zeta,0))=e^{|\zeta-\xi|^2/2}.
\]
\end{proof}

\begin{corollary}\label{cu:cor:max}
For a Euclidean tagged rank $N'$ on $(E,E)$, $e\in E$ and $c,c'\in\R$,
\[
 N'\Bigl((0,0),\bigl((e,c),(0,c')\bigr);(1\ 1)\Bigr)=\mathbb E\exp\max\bigl(c+|e|Z,c'\bigr)=N'\Bigl(\bigl((e,-c),(0,-c')\bigr),(0,0);\begin{pmatrix}1\\1\end{pmatrix}\Bigr).
\]
\end{corollary}

\begin{proof}
The first identity is Proposition~\ref{cu:prop:max} for a realization of $N'$ (Proposition~\ref{rl:inp:real}). The right side equals $N^\vee((0,0),((e,c),(0,c'));(1\ 1))$, and Proposition~\ref{cu:prop:max} for a realization of the Euclidean rank $N^\vee$ (Lemma~\ref{cu:lem:dual}, Proposition~\ref{rl:inp:real}) gives the second identity.
\end{proof}

\begin{corollary}[Two columns of a single chain]\label{cu:cor:G}
Let $N_0$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws (only (L-chain) is used). If $x$ depends on a finite $I$, $\sigma_x=\|x\|_I>0$, $y\ge0$ and $\beta\in\R$, then, with $M(s,\beta)=\mathbb E\,e^{\max(sZ+\beta,0)}$,
\[
 N_0\Bigl((0,0),\bigl((x^{(y)},\beta),(0,0)\bigr);(1\ 1)\Bigr)=M(y\sigma_x,\beta)=N_0\Bigl(\bigl((x^{(y)},-\beta),(0,0)\bigr),(0,0);\begin{pmatrix}1\\1\end{pmatrix}\Bigr).
\]
\end{corollary}

\begin{proof}
$x$ is comparable with itself on $I$ (Lemma~\ref{md:lem:normI} with $\xi=\eta=1$, on $\Omega_1$; cf.\ the paragraph on coins and chains before Definition~\ref{md:def:premodel}), so (L-chain) for $x_0=x_1=x$ gives $q\ge0$, $\xi_0,\xi_1\in\R^q$ with $|\xi_1|^2=\langle x,x\rangle_I=\sigma_x^2$ and a Euclidean $N'$ on $(\R^q,\R^q)$ with $N_0((x^{(y_k)},h_k)_k,(x^{(y_i)},h_i)_i;m)=N'((y_k\xi_1,h_k)_k,(y_i\xi_1,h_i)_i;m)$. As $x^{(0)}=0$, with $e=y\xi_1$, $|e|=y\sigma_x$,
\begin{gather*}
 N_0\Bigl((0,0),\bigl((x^{(y)},\beta),(0,0)\bigr);(1\ 1)\Bigr)=N'\Bigl((0,0),\bigl((e,\beta),(0,0)\bigr);(1\ 1)\Bigr),\\ N_0\Bigl(\bigl((x^{(y)},-\beta),(0,0)\bigr),(0,0);\begin{pmatrix}1\\1\end{pmatrix}\Bigr)=N'\Bigl(\bigl((e,-\beta),(0,0)\bigr),(0,0);\begin{pmatrix}1\\1\end{pmatrix}\Bigr),
\end{gather*}
and Corollary~\ref{cu:cor:max} with $c=\beta$, $c'=0$ gives the value $\mathbb E\exp\max(\beta+y\sigma_xZ,0)=M(y\sigma_x,\beta)$ for both.
\end{proof}


\subsection{The two-variable Gaussian law of the cuts and the transfer to ordinary tags}\label{gl:sss:gl}
We determine the joint law of two cut filtrations of a realized Euclidean tagged rank and transfer the cut calculus to tagged ranks with a Gram law (Definition~\ref{rl:def:euc}). First, in an arbitrary filtered space, a point dominated by the stepwise meets of two others and of no larger mean has the law of the sum of the coupling (Lemmas~\ref{gl:lem:quad} and~\ref{gl:lem:sumlaw}).

Second, the cuts of \S\ref{cu:sss:cu} at height $0$ form points of one filtered space, an interval in the sense of Proposition~\ref{rq:prop:interval} (Lemma~\ref{gl:lem:flag}); the addition of directions (Lemma~\ref{cu:lem:sum}) gives the law of $X_{e+f}$ (Proposition~\ref{gl:prop:sum}), hence the exponential moments of the coupling (Proposition~\ref{gl:prop:mgf}), and a uniqueness lemma for exponential moments (Lemmas~\ref{gl:lem:mgf1} and~\ref{gl:lem:uniq2}) identifies the coupling as a centred Gaussian law (Theorem~\ref{gl:thm:joint}).

Third, for a tagged rank with a Gram law, the cuts along the ordinary tags correspond to the cuts of the Euclidean rank (Lemma~\ref{gl:lem:pull}, Proposition~\ref{gl:prop:transfer}), which gives the Gaussian cut filtrations of a tagged rank satisfying the laws (Corollary~\ref{gl:cor:laws}). We use the points of a filtered space, their laws and couplings (Definition~\ref{rp:def:points}, Lemma~\ref{rp:lem:coupling}), the calculus of Lemma~\ref{c0:lem:lambda}, the agreement of realizations (Proposition~\ref{rq:prop:agree}), the cuts and intervals of Proposition~\ref{rq:prop:cut} and Proposition~\ref{rq:prop:interval}, and the results of \S\ref{cu:sss:cu}. In \cite{abcQ} this is the second part of \S47.2 (two variables and the return to ordinary tags).

\emph{Notation.} $Z,Z_1,Z_2$ are independent standard Gaussian variables. For $p,q,r,a,b\in\R$ put
\[
 \gamma_{p,q,r}=\operatorname{law}(pZ_1,\,qZ_1+rZ_2),\qquad \Phi(p,q,r;a,b)=\Pr\bigl(a\le pZ_1,\ b\le qZ_1+rZ_2\bigr),
\]
as in (PM2) of Definition~\ref{md:def:premodel}; so $\Phi(p,q,r;a,b)=\gamma_{p,q,r}([a,\infty)\times[b,\infty))$. For a Borel probability measure $\rho$ on $\R$ with $\int|u|\,d\rho<\infty$ put $\operatorname m(\rho)=\int u\,d\rho$; by Tonelli's theorem
\begin{equation}\label{gl:eq:mean}
 \operatorname m(\rho)=\int_0^\infty\rho([c,\infty))\,dc-\int_{-\infty}^0\bigl(1-\rho([c,\infty))\bigr)\,dc .
\end{equation}
For $(a,b)\in\R^2$ let $Q(a,b)=[a,\infty)\times[b,\infty)$.

\emph{Sums of points in a filtered space.} Let $\mathcal M$ be a filtered space over a field (Definition~\ref{c0:def:filtered}), with lattice $\mathfrak L$, $\vee=+$, $\wedge=\cap$ and normalized length $\lambda$, and let $\nu_{x,y}$ be the coupling of points $x,y$ (Lemma~\ref{rp:lem:coupling}).

\begin{lemma}[Unions of quadrants]\label{gl:lem:quad}
Let $x,y$ be points of $\mathcal M$ and $(a_k,b_k)\in\R^2$ $(1\le k\le n)$. Then
\[
 \nu_{x,y}\Bigl(\bigcup_{k=1}^nQ(a_k,b_k)\Bigr)=\lambda\Bigl(\bigvee_{k=1}^nx_{\ge a_k}\wedge y_{\ge b_k}\Bigr).
\]
\end{lemma}

\begin{proof}
Induction on $n$; for $n=0$ both sides vanish. If $a_l\ge a_k$ and $b_l\ge b_k$ for some $l\ne k$, then $Q(a_l,b_l)\subseteq Q(a_k,b_k)$ and $x_{\ge a_l}\wedge y_{\ge b_l}\le x_{\ge a_k}\wedge y_{\ge b_k}$, so omitting the index $l$ changes neither side, and the induction hypothesis applies. Otherwise the $a_k$ are distinct, and after renumbering $a_1<\dots<a_n$ and $b_1>\dots>b_n$.

Put $A_k=x_{\ge a_k}$ (decreasing in $k$), $B_k=y_{\ge b_k}$ (increasing in $k$), $J_k=\bigvee_{l\le k}A_l\wedge B_l$ and $Q_k=Q(a_k,b_k)$. For $2\le k\le n$,
\[
 \begin{gathered}
 J_{k-1}\wedge(A_k\wedge B_k)=A_k\wedge B_{k-1},\\
 \bigcup_{l\le k}Q_l=\bigcup_{l<k}Q_l\ \sqcup\ \bigl([a_k,\infty)\times[b_k,b_{k-1})\bigr).
 \end{gathered}
\]
Indeed, $J_{k-1}\le B_{k-1}\le B_k$ gives $\le$ in the first identity, and $A_k\wedge B_{k-1}\le A_{k-1}\wedge B_{k-1}\le J_{k-1}$, $A_k\wedge B_{k-1}\le A_k\wedge B_k$ give $\ge$. For the second, a point of $Q_k$ with $v\ge b_{k-1}$ lies in $Q_{k-1}$ (as $u\ge a_k>a_{k-1}$), and a point with $v<b_{k-1}$ lies in no $Q_l$, $l<k$ (as $b_l\ge b_{k-1}$). By modularity of $\lambda$ (Lemma~\ref{c0:lem:lambda}(2)) and \eqref{rp:eq:coupling},
\[
 \begin{aligned}
 \lambda(J_k)-\lambda(J_{k-1})&=\lambda(A_k\wedge B_k)-\lambda(A_k\wedge B_{k-1})=\nu_{x,y}(Q_k)-\nu_{x,y}(Q(a_k,b_{k-1}))\\
 &=\nu_{x,y}\bigl([a_k,\infty)\times[b_k,b_{k-1})\bigr),
 \end{aligned}
\]
and $\lambda(J_1)=\nu_{x,y}(Q_1)$. Summing over $k$ gives the assertion.
\end{proof}

\begin{lemma}[Law of a dominated point]\label{gl:lem:sumlaw}
Let $x,y,z$ be points of $\mathcal M$ with
\[
 x_{\ge a}\wedge y_{\ge b}\le z_{\ge a+b}\quad(a,b\in\R),\qquad \operatorname m(\operatorname{law}z)\le\operatorname m(\operatorname{law}x)+\operatorname m(\operatorname{law}y).
\]
Then $\operatorname{law}(z)$ is the image $\pi$ of $\nu_{x,y}$ under $(u,v)\mapsto u+v$, and equality holds in the second condition.
\end{lemma}

\begin{proof}
\emph{Domination.} Let $c\in\R$. Every $(u,v)$ with $u+v>c$ lies in $Q(a,b)$ for some $(a,b)\in\Q^2$ with $a\le u$, $b\le v$, $a+b>c$; so $\{u+v>c\}$ is the increasing union of finite unions $F_n$ of such quadrants. For each of them $x_{\ge a}\wedge y_{\ge b}\le z_{\ge a+b}\le z_{\ge c}$, so Lemma~\ref{gl:lem:quad} gives
\[
 \nu_{x,y}(F_n)\le\lambda(z_{\ge c}),\qquad \pi((c,\infty))\le\operatorname{law}(z)([c,\infty)).
\]
For $c'\uparrow c$, $[c,\infty)=\bigcap_{c'<c}(c',\infty)=\bigcap_{c'<c}[c',\infty)$, hence
\[
 g(c):=\operatorname{law}(z)([c,\infty))-\pi([c,\infty))\ge0\qquad(c\in\R).
\]

\emph{Means.} The laws of points have finite second moments (Definition~\ref{rp:def:points}), and the marginals of $\nu_{x,y}$ are $\operatorname{law}(x)$, $\operatorname{law}(y)$; so $\int|u+v|\,d\nu_{x,y}<\infty$ and $\operatorname m(\pi)=\operatorname m(\operatorname{law}x)+\operatorname m(\operatorname{law}y)$. By \eqref{gl:eq:mean} for $\operatorname{law}(z)$ and $\pi$,
\[
 0\le\int_\R g(c)\,dc=\operatorname m(\operatorname{law}z)-\operatorname m(\operatorname{law}x)-\operatorname m(\operatorname{law}y)\le0 .
\]
So $g=0$ almost everywhere. As $c\mapsto\rho([c,\infty))$ is left continuous for every finite measure $\rho$, $g$ is left continuous; every $c$ is the limit of an increasing sequence of points where $g$ vanishes, so $g\equiv0$. The half lines $[c,\infty)$ form a $\pi$-system generating the Borel sets, so $\operatorname{law}(z)=\pi$.
\end{proof}

\emph{Uniqueness from exponential moments.}

\begin{lemma}\label{gl:lem:mgf1}
Let $\rho,\rho'$ be Borel probability measures on $\R$ and $\delta>0$ with $\int e^{\tau x}d\rho=\int e^{\tau x}d\rho'<\infty$ for $|\tau|<\delta$. Then $\rho=\rho'$.
\end{lemma}

\begin{proof}
Let $g(\tau)=\int e^{\tau x}d\rho$ $(|\tau|<\delta)$. For $|\tau|<\delta$, $\int e^{|\tau x|}d\rho\le g(\tau)+g(-\tau)<\infty$, so the moments $\alpha_k=\int x^kd\rho$ are finite,
\[
 \sum_k|\alpha_k||\tau|^k/k!\le\int e^{|\tau x|}d\rho<\infty,
\]
and $g(\tau)=\sum_k\alpha_k\tau^k/k!$ by dominated convergence; likewise for $\rho'$ with moments $\alpha'_k$.

Equal power series on $(-\delta,\delta)$ have equal coefficients, so $\alpha_k=\alpha'_k$ for all $k$, and $\sum_k\alpha_k\tau^k/k!$ has a positive radius of convergence. By \cite[Theorem~30.1 (3rd ed.)]{Billingsley}, $\rho=\rho'$.
\end{proof}

\begin{lemma}[Two variables]\label{gl:lem:uniq2}
Let $\nu,\gamma$ be Borel probability measures on $\R^2$ with
\[
 M_\nu(s,t):=\int e^{su+tv}\,d\nu(u,v)=\int e^{su+tv}\,d\gamma(u,v)=:M_\gamma(s,t)<\infty\qquad(s,t>0).
\]
Then $\nu=\gamma$.
\end{lemma}

\begin{proof}
Put $m=M_\nu(1,1)\in(0,\infty)$, $\nu'=m^{-1}e^{u+v}\nu$ and $\gamma'=m^{-1}e^{u+v}\gamma$, probability measures on $\R^2$. Let $(\alpha,\beta)\in\R^2$, $\delta=(1+|\alpha|+|\beta|)^{-1}$, and let $\rho,\rho'$ be the images of $\nu',\gamma'$ under $(u,v)\mapsto\alpha u+\beta v$. For $|\tau|<\delta$, $1+\tau\alpha>0$ and $1+\tau\beta>0$, so
\[
 \int e^{\tau x}\,d\rho(x)=m^{-1}M_\nu(1+\tau\alpha,1+\tau\beta)=m^{-1}M_\gamma(1+\tau\alpha,1+\tau\beta)=\int e^{\tau x}\,d\rho'(x)<\infty .
\]
By Lemma~\ref{gl:lem:mgf1}, $\rho=\rho'$. Thus all one-dimensional projections of $\nu'$ and $\gamma'$ have the same law, and the Cram\'er--Wold theorem \cite[Theorem~29.4 (3rd ed.)]{Billingsley}, applied to the constant sequence $\nu'$ and the limit $\gamma'$, gives $\nu'\Rightarrow\gamma'$, i.e.\ $\nu'=\gamma'$. Hence $\nu(A)=m\int_Ae^{-u-v}\,d\nu'=m\int_Ae^{-u-v}\,d\gamma'=\gamma(A)$ for Borel $A\subseteq\R^2$.
\end{proof}

For $p,q,r\in\R$ and $s,t\in\R$, since $sZ_1p+t(qZ_1+rZ_2)=(sp+tq)Z_1+trZ_2$,
\begin{equation}\label{gl:eq:gmgf}
 \int e^{su+tv}\,d\gamma_{p,q,r}=\exp\Bigl(\tfrac12\bigl(s^2p^2+2st\,pq+t^2(q^2+r^2)\bigr)\Bigr)<\infty .
\end{equation}

\emph{The cut filtrations of a realized Euclidean rank.} We keep the setting of \S\ref{cu:sss:cu}: $E=\R^q$, $N'$ a Euclidean tagged rank on $(E,E)$, $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N'$, $K=K((0,0))$, $\overline U(a)=U(a)+K$, $H(c)=\overline U((0,c))$, the cuts $C_e(c,b)$ and $\operatorname d_K$ of Lemma~\ref{cu:lem:d}.

By Lemma~\ref{cu:lem:d}(3), $\operatorname{rel}(H(0),K)=1$, so by Proposition~\ref{rq:prop:interval} with $B=K$, $A=H(0)$ the interval $\mathcal M_{\mathcal R}=\mathcal M_{[K,H(0)]}$ is a filtered space over $\Q$; its lattice is $\mathfrak L_{\mathcal R}=\{X/K:X\in\mathcal D(\{1\}),\ K\subseteq X\subseteq H(0)\}$, with $X/K+Y/K=(X+Y)/K$, $X/K\cap Y/K=(X\cap Y)/K$ and
\begin{equation}\label{gl:eq:lamK}
 \lambda(X/K)=\operatorname{rel}(X,K)=\operatorname d_K(X).
\end{equation}
A nonempty family $\mathcal S$ in $[K,H(0)]$ which has a greatest lower bound $G$ in $(\mathcal D(\{1\}),\subseteq)$ has the greatest lower bound $G/K$ in $\mathfrak L_{\mathcal R}$: $K\subseteq G$ as $K$ is a lower bound, $G\subseteq H(0)$ as $G\subseteq X$ for some $X\in\mathcal S$, and a lower bound $X/K$ in $\mathfrak L_{\mathcal R}$ gives the lower bound $X$ in $\mathcal D(\{1\})$. For $e\in E$ let $X_e$ be the family with steps
\[
 (X_e)_{\ge b}=C_e(0,b)/K\qquad(b\in\R);
\]
here $K\subseteq C_e(0,b)\subseteq\overline U((0,0))=H(0)$ by Proposition~\ref{rq:prop:cut}(1) at $y=0$. For $e,f\in E$ put $\nu_{e,f}=\nu_{X_e,X_f}$.

\begin{lemma}\label{gl:lem:flag}
Let $e,f\in E$ and $s>0$.
\begin{enumerate}
\item $X_e$ is a point of $\mathcal M_{\mathcal R}$ with $\operatorname{law}(X_e)=\operatorname{law}(|e|Z)$; in particular $\operatorname m(\operatorname{law}X_e)=0$.
\item $X_{se}=s\cdot X_e$ (Definition~\ref{rp:def:points}(3)), and $\nu_{se,tf}$ is the image of $\nu_{e,f}$ under $(u,v)\mapsto(su,tv)$ $(t>0)$.
\item $\nu_{e,f}(Q(a,b))=\operatorname d_K\bigl(C_e(0,a)\cap C_f(0,b)\bigr)$ for $a,b\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{cu:lem:mono}(1) the steps decrease. By Proposition~\ref{rq:prop:cut}(4) ($N'$ has height scaling), $C_e(0,b)$ is the greatest lower bound of $\{C_e(0,b'):b'<b\}$ in $\mathcal D(\{1\})$, hence $(X_e)_{\ge b}=\bigwedge_{b'<b}(X_e)_{\ge b'}$ in $\mathfrak L_{\mathcal R}$. By \eqref{gl:eq:lamK} and Proposition~\ref{cu:prop:law},
\[
 \lambda((X_e)_{\ge b})=\operatorname d_K(C_e(0,b))=\Pr(b\le|e|Z)\xrightarrow[b\to-\infty]{}1,\qquad\xrightarrow[b\to+\infty]{}0 .
\]
If $X/K$ is an upper bound of all steps, then
\[
 \lambda(X/K)\ge\sup_b\lambda((X_e)_{\ge b})=1=\lambda(H(0)/K),
\]
so $X/K=H(0)/K$ by strict monotonicity (Lemma~\ref{c0:lem:lambda}(3)); if $X/K$ is a lower bound, $\lambda(X/K)=0$ and $X/K=0$. So $\bigvee_b(X_e)_{\ge b}=H(0)/K$ and $\bigwedge_b(X_e)_{\ge b}=0$, and $X_e$ is a filtration with
\[
 \operatorname{law}(X_e)([b,\infty))=\Pr(b\le|e|Z).
\]
This law has a finite second moment, so $X_e$ is a point (the remark after Definition~\ref{rp:def:points}).

(2) By Lemma~\ref{cu:lem:height},
\[
 (X_{se})_{\ge b}=C_{se}(0,b)/K=C_e(0,b/s)/K=(s\cdot X_e)_{\ge b}.
\]
The second assertion is the scaling rule of Lemma~\ref{rp:lem:coupling}.

(3) By \eqref{rp:eq:coupling}, $\nu_{e,f}(Q(a,b))=\lambda\bigl((C_e(0,a)\cap C_f(0,b))/K\bigr)$, and \eqref{gl:eq:lamK} applies.
\end{proof}

\begin{proposition}[Addition of directions]\label{gl:prop:sum}
For $e,f\in E$, $\operatorname{law}(X_{e+f})$ is the image of $\nu_{e,f}$ under $(u,v)\mapsto u+v$.
\end{proposition}

\begin{proof}
By Lemma~\ref{cu:lem:sum} with $c=0$, $C_e(0,a)\cap C_f(0,b)\subseteq C_{e+f}(0,a+b)$, i.e.\ $(X_e)_{\ge a}\wedge(X_f)_{\ge b}\le(X_{e+f})_{\ge a+b}$ for $a,b\in\R$. The three means vanish (Lemma~\ref{gl:lem:flag}(1)). Lemma~\ref{gl:lem:sumlaw} applies.
\end{proof}

\begin{proposition}[Exponential moments]\label{gl:prop:mgf}
For $e,f\in E$ and $s,t>0$,
\[
 \int_{\R^2}e^{su+tv}\,d\nu_{e,f}(u,v)=\exp\bigl(|se+tf|^2/2\bigr).
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{gl:lem:flag}(2), Proposition~\ref{gl:prop:sum} for $se,tf$ and Lemma~\ref{gl:lem:flag}(1) for $se+tf$,
\[
 \int e^{su+tv}\,d\nu_{e,f}=\int e^{u+v}\,d\nu_{se,tf}=\int_\R e^w\,d\operatorname{law}(X_{se+tf})(w)=\mathbb E\,e^{|se+tf|Z}=e^{|se+tf|^2/2}. \qedhere
\]
\end{proof}

\begin{theorem}[Two-variable law]\label{gl:thm:joint}
Let $e,f\in E$ and $p,q,r\in\R$ with $p^2=|e|^2$, $pq=\langle e,f\rangle$, $q^2+r^2=|f|^2$. Then $\nu_{e,f}=\gamma_{p,q,r}$, and
\[
 \operatorname d_K\bigl(C_e(0,a)\cap C_f(0,b)\bigr)=\Phi(p,q,r;a,b)\qquad(a,b\in\R).
\]
Such $p,q,r$ exist: $(p,q,r)=(|e|,\langle e,f\rangle/|e|,(|f|^2-\langle e,f\rangle^2/|e|^2)^{1/2})$ if $e\ne0$ (Cauchy--Schwarz) and $(0,|f|,0)$ if $e=0$.
\end{theorem}

\begin{proof}
By \eqref{gl:eq:gmgf}, for $s,t>0$, $\int e^{su+tv}d\gamma_{p,q,r}=\exp(\frac12(s^2|e|^2+2st\langle e,f\rangle+t^2|f|^2))=e^{|se+tf|^2/2}$, which is $\int e^{su+tv}d\nu_{e,f}$ by Proposition~\ref{gl:prop:mgf}. Lemma~\ref{gl:lem:uniq2} gives $\nu_{e,f}=\gamma_{p,q,r}$, and Lemma~\ref{gl:lem:flag}(3) gives the identity.
\end{proof}

\emph{Pulled-back realizations and the transfer to ordinary tags.}

\begin{lemma}\label{gl:lem:pull}
Let $N$ be a tagged rank on $(C,R)$ with a realization $(W,\mathcal D,\operatorname{rel},U,K)$, and let $\phi:C'\to C$, $\psi:R'\to R$ be maps. Then $N_{\phi,\psi}(b,a;m)=N(\psi(b),\phi(a);m)$ is a tagged rank on $(C',R')$, with height scaling if $N$ has it, and $(W,\mathcal D,\operatorname{rel},U\circ\phi,K\circ\psi)$ is a realization of $N_{\phi,\psi}$ (with $\phi((c',h))=(\phi(c'),h)$, $\psi((r',h))=(\psi(r'),h)$ on tags).
\end{lemma}

\begin{proof}
$a'\le a$ implies $\phi(a')\le\phi(a)$, and likewise for $\psi$; so (N1)--(N5) for $N_{\phi,\psi}$ are (N1)--(N5) for $N$ at $\psi(b)$, $\phi(a)$, and $U\circ\phi$, $K\circ\psi$ are monotone. The identity of Definition~\ref{rl:def:realrank} for $(U\circ\phi,K\circ\psi)$ at $(a,b,p,q)$ is that for $(U,K)$ at $(\phi(a),\psi(b),p,q)$.
\end{proof}

\emph{Setting for the transfer.} Let $N$ be a tagged rank on $(C,R)$, $J$ a nonempty finite set, $c:J\times[0,\infty)\to C$, $d:J\times[0,\infty)\to R$, $c_0\in C$, $r_0\in R$ with $c(j,0)=c_0$, $d(j,0)=r_0$ $(j\in J)$, and $G\in\R^{J\times J}$, such that $N$ satisfies the Gram law for $(c,d,G)$ with vectors $\xi_j\in E=\R^q$ and a Euclidean tagged rank $N'$ on $(E,E)$ (Definition~\ref{rl:def:euc}); put $\sigma_j=G_{jj}^{1/2}=|\xi_j|$. Let $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ be a realization of $N$, put $K_0=K((r_0,0))$, and for $j\in J$, $c,b\in\R$ let
\[
 C^N_j(c,b)=\operatorname{Ct}^{(r_0,0)}_{c(j,\cdot)}(c,b),
\]
the greatest lower bound of $U((c(j,y),c-yb))+K_0$, $y\ge0$ (Definition~\ref{rq:def:cut}, Proposition~\ref{rq:prop:cut}(1)). Let $\mathcal R'=(W',\mathcal D',\operatorname{rel}',U',K')$ be a realization of $N'$ (Proposition~\ref{rl:inp:real}), with $K'=K'((0,0))$, $\overline U'(a)=U'(a)+K'$, and $C_e(c,b)$, $\operatorname d_K$ formed in $\mathcal R'$ as in \S\ref{cu:sss:cu}.

\begin{proposition}[Transfer]\label{gl:prop:transfer}
In this setting, for $j,j'\in J$, $y,y'\ge0$ and $c,c',\beta,\beta',b\in\R$:
\begin{enumerate}
\item $N\bigl((d(j',y'),c'),(c(j,y),c)\bigr)=\exp\bigl(c-c'+|y\xi_j-y'\xi_{j'}|^2/2\bigr)$; in particular
\[
 N((r_0,c'),(c(j,y),c))=N((d(j,y),c'),(c_0,c))=e^{c-c'+y^2G_{jj}/2}.
\]
\item $N\bigl((r_0,0),((c(j,y),\beta),(c_0,\beta'));(1\ 1)\bigr)=\mathbb E\exp\max(\beta+y\sigma_jZ,\beta')$, and
\[
 N\Bigl(\bigl((d(j,y),-\beta),(r_0,-\beta')\bigr),(c_0,0);\begin{pmatrix}1\\1\end{pmatrix}\Bigr)=\mathbb E\exp\max(\beta+y\sigma_jZ,\beta').
\]
\item $\operatorname{rel}(C^N_j(c,b),K_0)=e^c\Pr(b\le\sigma_jZ)$.
\item If $p,q,r\in\R$, $p^2=G_{jj}$, $pq=G_{jj'}$, $q^2+r^2=G_{j'j'}$, then $\operatorname{rel}\bigl(C^N_j(0,a)\cap C^N_{j'}(0,b),K_0\bigr)=\Phi(p,q,r;a,b)$ $(a,b\in\R)$.
\item If $y>0$, then for every $\varepsilon>0$ there is a finite $B\subset\R$ with
\[
 \operatorname{rel}\bigl(U((c(j,y),c)),\ K_0+\sum_{b''\in B}C^N_j(c+yb'',b'')\bigr)\le\varepsilon.
\]
\item If $b<b'$, then $\lim_{y\to\infty}\operatorname{rel}\bigl((U((c_0,c))\cap K((d(j,y),-yb')))+K_0,\ C^N_j(c,b)\bigr)=0$.
\item For $b'<b$,
\[
 \begin{gathered}
 C^N_j(0,b)\subseteq C^N_j(0,b'),\\
 \operatorname{rel}(C^N_j(0,b'),C^N_j(0,b))=\Pr(b'\le\sigma_jZ<b).
 \end{gathered}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The common rank.} Put $T=J\times[0,\infty)$ and define maps $\phi,\psi:T\to C,R$ and $\phi',\psi':T\to E$ by $\phi(j,y)=c(j,y)$, $\psi(j,y)=d(j,y)$, $\phi'(j,y)=\psi'(j,y)=y\xi_j$. The Gram law says $N_{\phi,\psi}=N'_{\phi',\psi'}=:N_T$, a tagged rank on $(T,T)$ (Lemma~\ref{gl:lem:pull}), and Lemma~\ref{gl:lem:pull} gives two realizations of $N_T$: $\mathcal R_T=(W,\mathcal D,\operatorname{rel},U\circ\phi,K\circ\psi)$ and $\mathcal R'_T=(W',\mathcal D',\operatorname{rel}',U'\circ\phi',K'\circ\psi')$.

Fix $j_0\in J$ and $k_0=((j_0,0),0)\in\operatorname{Tag}(T)$; then $K(\psi(k_0))=K_0$ and $K'(\psi'(k_0))=K'$. We use $\approx$ of Proposition~\ref{rq:prop:agree} for $\mathcal R_T$, $\mathcal R'_T$ and $b^\circ=(k_0)$; by Proposition~\ref{rq:prop:agree}(3) with the factor $1$, $A\approx A'$ and $B\approx B'$ imply $\operatorname{rel}(A,B)=\operatorname{rel}'(A',B')<\infty$.

\emph{Corresponding subspaces.} (i) $K_0\approx K'$ (Proposition~\ref{rq:prop:agree}(1), the data with $\iota=\kappa=\nu=\varnothing$). (ii) For a tag $t=((j,y),h)$ of $T$, $U((c(j,y),h))+K_0\approx U'((y\xi_j,h))+K'$: these are the presented subspaces of the data with $a=(t)$, $\kappa=\varnothing$, $q=m=(1)$ (Definition~\ref{rq:def:pres}). (iii) For tags $t=((j,0),h)$, $t'=((j,y),h')$, $(U((c_0,h))\cap K((d(j,y),h')))+K_0\approx(U'((0,h))\cap K'((y\xi_j,h')))+K'$: the data $a=(t)$, $b=(t')$, $q=p=m=(1)$. (iv) The cut $\operatorname{Ct}^{k_0}_\gamma(c,b)$ of $\mathcal R_T$ for $\gamma(y)=(j,y)$ is the greatest lower bound of $U((c(j,y),c-yb))+K_0$, i.e.\ $C^N_j(c,b)$, and that of $\mathcal R'_T$ is the greatest lower bound of $U'((y\xi_j,c-yb))+K'$, i.e.\ $C_{\xi_j}(c,b)$; by Proposition~\ref{rq:prop:cut}(5), $C^N_j(c,b)\approx C_{\xi_j}(c,b)$.

By Proposition~\ref{rq:prop:agree}(2), finite sums and intersections of corresponding subspaces correspond.

(1) By the Gram law and (N5) for $N'$, $N((d(j',y'),c'),(c(j,y),c))=N'((y'\xi_{j'},c'),(y\xi_j,c))=e^{c-c'}N'((y'\xi_{j'},0),(y\xi_j,0))$, and the last factor is $e^{|y\xi_j-y'\xi_{j'}|^2/2}$ (Definition~\ref{rl:def:euc}). The special cases are $y'=0$, resp.\ $y=0$ with $j$ and $j'$ exchanged.

(2) By the Gram law ($c_0=c(j,0)$, $r_0=d(j,0)$, $0\cdot\xi_j=0$) the two values are
\[
 N'\bigl((0,0),((y\xi_j,\beta),(0,\beta'));(1\ 1)\bigr),\qquad N'\bigl(((y\xi_j,-\beta),(0,-\beta')),(0,0);(1\ 1)^{\mathsf T}\bigr);
\]
Corollary~\ref{cu:cor:max} with $e=y\xi_j$, $|e|=y\sigma_j$, gives both values.

(3) By (i), (iv), $\operatorname{rel}(C^N_j(c,b),K_0)=\operatorname d_K(C_{\xi_j}(c,b))=e^c\Pr(b\le|\xi_j|Z)$ (Proposition~\ref{cu:prop:law}).

(4) By (iv) and Proposition~\ref{rq:prop:agree}(2), $C^N_j(0,a)\cap C^N_{j'}(0,b)\approx C_{\xi_j}(0,a)\cap C_{\xi_{j'}}(0,b)$, so with (i) the left side is $\operatorname d_K(C_{\xi_j}(0,a)\cap C_{\xi_{j'}}(0,b))$, and Theorem~\ref{gl:thm:joint} with $e=\xi_j$, $f=\xi_{j'}$ applies ($|\xi_j|^2=G_{jj}$, $\langle\xi_j,\xi_{j'}\rangle=G_{jj'}$).

(5) By Lemma~\ref{cu:lem:recover} for $e=y\xi_j$ there is a finite $B'$ with
\[
 \operatorname{rel}(\overline U'((y\xi_j,c)),\sum_{b\in B'}C_{y\xi_j}(c+b,b))\le\varepsilon.
\]
By Lemma~\ref{cu:lem:height}, $C_{y\xi_j}(c+b,b)=C_{\xi_j}(c+yb'',b'')$ for $b''=b/y$; let $B=\{b/y:b\in B'\}$, $S=K_0+\sum_{b''\in B}C^N_j(c+yb'',b'')$ and
\[
 S'=K'+\sum_{b''\in B}C_{\xi_j}(c+yb'',b'').
\]
By (i), (ii), (iv),
\[
 U((c(j,y),c))+K_0\approx\overline U'((y\xi_j,c)),\qquad S\approx S'.
\]
By Lemma~\ref{rq:lem:rel}(1),
\[
 \begin{aligned}
 \operatorname{rel}\bigl(U((c(j,y),c)),S\bigr)&\le\operatorname{rel}\bigl(U((c(j,y),c))+K_0,S\bigr)=\operatorname{rel}'\bigl(\overline U'((y\xi_j,c)),S'\bigr)\\
 &\le\operatorname{rel}'\Bigl(\overline U'((y\xi_j,c)),\sum_{b\in B'}C_{y\xi_j}(c+b,b)\Bigr)\le\varepsilon .
 \end{aligned}
\]

(6) For $y\ge0$, by (iii) with $h=c$, $h'=-yb'$ and (iv), the relative length equals $\operatorname{rel}'((U'((0,c))\cap K'((y\xi_j,-yb')))+K',C_{\xi_j}(c,b))$, which tends to $0$ by Lemma~\ref{cu:lem:kernel} with $a=(0,c)$, $e=\xi_j$.

(7) The inclusion is Proposition~\ref{rq:prop:cut}(3). By (iv), Lemma~\ref{cu:lem:d}(1) and Proposition~\ref{cu:prop:law}, 
\[
 \operatorname{rel}(C^N_j(0,b'),C^N_j(0,b))=\operatorname d_K(C_{\xi_j}(0,b'))-\operatorname d_K(C_{\xi_j}(0,b))=\Pr(b'\le\sigma_jZ)-\Pr(b\le\sigma_jZ). \qedhere
\]
\end{proof}

\begin{corollary}[Gaussian cut filtrations]\label{gl:cor:flags}
In the setting of Proposition~\ref{gl:prop:transfer} put $A_0=U((c_0,0))+K_0$. Then $\operatorname{rel}(A_0,K_0)=1$, and $\mathcal M_N=\mathcal M_{[K_0,A_0]}$ (Proposition~\ref{rq:prop:interval}) is a filtered space over $\Q$. For $j\in J$ the family $F^N_j$ with steps $(F^N_j)_{\ge b}=C^N_j(0,b)/K_0$ is a point of $\mathcal M_N$ with $\operatorname{law}(F^N_j)=\operatorname{law}(\sigma_jZ)$, and for $j,j'\in J$ and $p,q,r$ as in Proposition~\ref{gl:prop:transfer}(4),
\[
 \nu_{F^N_j,F^N_{j'}}=\gamma_{p,q,r},\qquad \lambda\bigl((F^N_j)_{\ge a}\cap(F^N_{j'})_{\ge b}\bigr)=\Phi(p,q,r;a,b)\quad(a,b\in\R).
\]
\end{corollary}

\begin{proof}
By (R3), Lemma~\ref{rq:lem:one} and Proposition~\ref{gl:prop:transfer}(1) with $y=y'=0$, $c=c'=0$: $\operatorname{rel}(A_0,K_0)=N((r_0,0),(c_0,0))=1$. By Proposition~\ref{rq:prop:cut}(1) at $y=0$,
\[
 K_0\subseteq C^N_j(0,b)\subseteq U((c(j,0),0))+K_0=A_0,
\]
so the steps lie in the lattice of $\mathcal M_N$, where $\lambda(X/K_0)=\operatorname{rel}(X,K_0)$ and $\wedge$ is induced by $\cap$.

They decrease (Proposition~\ref{gl:prop:transfer}(7)). Let $b\in\R$ and $X$ with $K_0\subseteq X\subseteq C^N_j(0,b')$ for all $b'<b$. By Lemma~\ref{rq:lem:rel}(1) and Proposition~\ref{gl:prop:transfer}(7), $\operatorname{rel}(X,C^N_j(0,b))\le\Pr(b'\le\sigma_jZ<b)\to0$ $(b'\uparrow b)$, so $X\subseteq C^N_j(0,b)$ by (C2); hence $(F^N_j)_{\ge b}=\bigwedge_{b'<b}(F^N_j)_{\ge b'}$.

By Proposition~\ref{gl:prop:transfer}(3), $\lambda((F^N_j)_{\ge b})=\Pr(b\le\sigma_jZ)$, which tends to $1$ and $0$ as $b\to\mp\infty$; as in the proof of Lemma~\ref{gl:lem:flag}(1), $\bigvee_b(F^N_j)_{\ge b}=A_0/K_0$, $\bigwedge_b(F^N_j)_{\ge b}=0$, and $F^N_j$ is a point with the stated law.

By Proposition~\ref{gl:prop:transfer}(4), $\lambda((F^N_j)_{\ge a}\cap(F^N_{j'})_{\ge b})=\Phi(p,q,r;a,b)=\gamma_{p,q,r}(Q(a,b))$, and the uniqueness in Lemma~\ref{rp:lem:coupling} gives $\nu_{F^N_j,F^N_{j'}}=\gamma_{p,q,r}$.
\end{proof}

\begin{corollary}[Cut filtrations of a tagged rank satisfying the laws]\label{gl:cor:laws}
Let $N$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws (Definition~\ref{rl:def:laws}), $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N$, $K_0=K((0,0))$ and $A_0=U((0,0))+K_0$.

For a chain $x$ and $c,b\in\R$ let $C_x(c,b)=\operatorname{Ct}^{(0,0)}_{x^{(\cdot)}}(c,b)$ (Definition~\ref{rq:def:cut} with $\gamma(y)=x^{(y)}$), and let $F_x$ be the family $(F_x)_{\ge b}=C_x(0,b)/K_0$ in $\mathcal M_N=\mathcal M_{[K_0,A_0]}$. Then $\mathcal M_N$ is a filtered space over $\Q$ and:
\begin{enumerate}
\item if $x$ depends on a finite $I$, then $F_x$ is a point of $\mathcal M_N$ with $\operatorname{law}(F_x)=\operatorname{law}(\|x\|_IZ)$, $\|x\|_I=\langle x,x\rangle_I^{1/2}$, and $\operatorname{rel}(C_x(c,b),K_0)=e^c\Pr(b\le\|x\|_IZ)$;
\item if $x,x'$ are comparable on $I$ and $p^2=\langle x,x\rangle_I$, $pq=\langle x,x'\rangle_I$, $q^2+r^2=\langle x',x'\rangle_I$, then $\nu_{F_x,F_{x'}}=\gamma_{p,q,r}$ and $\lambda((F_x)_{\ge a}\cap(F_{x'})_{\ge b})=\Phi(p,q,r;a,b)$;
\item if $x$ depends on $I$, $x'$ on $I'$, $I\cap I'=\varnothing$, $(x_1,x_2,x_3)=(x,x',x+x')$ and $G$ is the matrix of (L-add), then $\nu_{F_{x_j},F_{x_{j'}}}=\gamma_{p,q,r}$ whenever $p^2=G_{jj}$, $pq=G_{jj'}$, $q^2+r^2=G_{j'j'}$ $(j,j'\in\{1,2,3\})$.
\end{enumerate}
\end{corollary}

\begin{proof}
In (L-chain) and (L-add), $c(j,y)=d(j,y)=x_j^{(y)}$ and $x_j^{(0)}=0$, so the setting of Proposition~\ref{gl:prop:transfer} holds with $c_0=r_0=0$, and $C^N_j(c,b)=C_{x_j}(c,b)$, $F^N_j=F_{x_j}$; the space $\mathcal M_N$ of Corollary~\ref{gl:cor:flags} is the one defined here, for all chains.

It is a filtered space over $\Q$ by Corollary~\ref{gl:cor:flags} for (L-chain) with $x_0=x_1=0$ (comparable on every $I$), whose proof gives
\[
 \operatorname{rel}(A_0,K_0)=N((0,0),(0,0))=1.
\]
 (2) is Corollary~\ref{gl:cor:flags} for (L-chain) with $(x_0,x_1)=(x,x')$, $j=0$, $j'=1$. (1): $x$ is comparable with itself on $I$ (Lemma~\ref{md:lem:normI} with $\xi=\eta=1$, on $\Omega_1$; cf.\ the paragraph on coins and chains before Definition~\ref{md:def:premodel}), and Corollary~\ref{gl:cor:flags} and Proposition~\ref{gl:prop:transfer}(3) for (L-chain) with $x_0=x_1=x$ give the assertions, as $\sigma_0^2=\langle x,x\rangle_I$. (3) is Corollary~\ref{gl:cor:flags} for (L-add).
\end{proof}

By Corollary~\ref{gl:cor:laws}(2) and Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(F_x,F_{x'})^2=\mathbb E(pZ_1-qZ_1-rZ_2)^2=p^2-2pq+q^2+r^2=\operatorname{dist}_I(x,x')^2$ for $x,x'$ comparable on $I$, and in (3), $\langle F_{x_j},F_{x_{j'}}\rangle=\mathbb E\,pZ_1(qZ_1+rZ_2)=G_{jj'}$; these are the Gram data of the three points $F_x$, $F_{x'}$, $F_{x+x'}$.


\section{Cut filtrations and independence}\label{nf:heading251}
\sectionopening{In this section, we represent each cut by a filtration and study the joint law of cuts supported on disjoint sets of coordinates. We begin in \S\ref{pa:sss:pa} with the cut filtrations of a tagged rank satisfying the laws: part (G1) of the Gaussian realization.}

\subsection{The cut filtrations of a tagged rank satisfying the laws: part (G1) of the Gaussian realization}\label{pa:sss:pa}
We prove that the cut filtrations of a realized tagged rank satisfying the laws (Corollary~\ref{gl:cor:laws}) have the properties (PM1)--(PM3) of a pre-model (Definition~\ref{md:def:premodel}); this is part (G1) of Proposition~\ref{rl:inp:gauss}, for the filtered space and the map constructed there (Proposition~\ref{pa:prop:G1}). (PM2) is Corollary~\ref{gl:cor:laws}(2); (PM3) follows from the Gram data of (L-add) and the characterization \eqref{md:eq:boxchar} of $\boxplus$; (PM1) follows from (L-move) and the agreement of the cuts of two realizations (Propositions~\ref{rq:prop:agree} and~\ref{rq:prop:cut}(5)).

We use the length category of an interval (Proposition~\ref{rq:prop:interval}), the pulled-back realizations of Lemma~\ref{gl:lem:pull}, the points of a filtered space (\S\ref{rp:sss:points}) and the chains of \S\ref{md:sss:premodel} on $\Omega_1$. In \cite{abcQ} this is the paragraph ``Return to ordinary tags'' of \S47.2.

\emph{Setting.} Let $N$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws (Definition~\ref{rl:def:laws}) and $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N$. As in Corollary~\ref{gl:cor:laws}, $K_0=K((0,0))$, $A_0=U((0,0))+K_0$, $\mathcal M_N=\mathcal M_{[K_0,A_0]}$, $C_x(c,b)=\operatorname{Ct}^{(0,0)}_{x^{(\cdot)}}(c,b)$ and $(F_x)_{\ge b}=C_x(0,b)/K_0$ for chains $x$; put $\widetilde F(x)=F_x$.

Every chain depends on a finite set, so $\widetilde F$ maps $\mathcal C_1$ to the points of $\mathcal M_N$ (Corollary~\ref{gl:cor:laws}(1)). By Proposition~\ref{rq:prop:interval} ($\operatorname{rel}(A_0,K_0)=1$), for finite $\rho$ the elements of $\mathcal D_{\mathcal M_N}(\rho)$ are the $S/K_0^\rho$ with $K_0^\rho\subseteq S\subseteq A_0^\rho$, $S\in\mathcal D(\rho)$, and
\begin{equation}\label{pa:eq:lam}
 \lambda\bigl(S/K_0^\rho\bigr)=\operatorname{rel}(S,K_0^\rho),\qquad t\,(S/K_0)=(tS+K_0^\rho)/K_0^\rho,\qquad S/K_0^\rho+T/K_0^\rho=(S+T)/K_0^\rho
\end{equation}
for $t\in\Q^{\rho\times\{1\}}$, $K_0\subseteq S\subseteq A_0$ in the middle identity and $S,T$ in the interval in the last one.

\begin{lemma}\label{pa:lem:move}
Let $h\in\mathcal G_1$. For a chain $x$, $hx$ is a chain, $h0=0$, $h(x^{(y)})=(hx)^{(y)}$ $(y\ge0)$, and for finite $\rho,\kappa$, $v\in\Q^{\rho\times\kappa}$, chains $x_i$ and $b\in\R^\kappa$,
\[
 \operatorname{rel}\Bigl(K_0^\rho+\sum_{i\in\kappa}v_{\cdot i}C_{hx_i}(0,b_i),\ K_0^\rho\Bigr)=\operatorname{rel}\Bigl(K_0^\rho+\sum_{i\in\kappa}v_{\cdot i}C_{x_i}(0,b_i),\ K_0^\rho\Bigr)<\infty .
\]
\end{lemma}

\begin{proof}
As $(hx)(t)=h(x(t))$ is the image partition, $h\bot=\bot$ and $h\top=\top$; so $(hx)(t)=\bot$ for $t\le0$, $hx$ depends on a finite set by Lemma~\ref{md:lem:points}(2) on $\Omega_1$ (as in the proof of Lemma~\ref{lw:lem:move}), $hx$ is a chain, and $h0=0$; for $y>0$,
\[
 (h(yx))(t)=h(x(t/y))=(y(hx))(t).
\]
Let $\phi(x)=hx$ on chains.

By (L-move), $N_{\phi,\phi}=N$, so by Lemma~\ref{gl:lem:pull}, $\mathcal R_h=(W,\mathcal D,\operatorname{rel},U\circ\phi,K\circ\phi)$ is a second realization of $N$. Use $\approx$ of Proposition~\ref{rq:prop:agree} for $\mathcal R$, $\mathcal R_h$ and $b^\circ=((0,0))$; in both realizations $L=K_0$, as
\[
 K(\phi((0,0)))=K((h0,0))=K_0.
\]

The cut of $\mathcal R_h$ along $\gamma(y)=x^{(y)}$ with $k_0=(0,0)$ is the greatest lower bound of $U((h(x^{(y)}),c-yb))+K_0=U(((hx)^{(y)},c-yb))+K_0$, $y\ge0$, i.e.\ $C_{hx}(c,b)$. By Proposition~\ref{rq:prop:cut}(5), $C_{x_i}(0,b_i)\approx C_{hx_i}(0,b_i)$.

By Proposition~\ref{rq:prop:agree}(1), (2) (images under $v_{\cdot i}$ followed by $+K_0^\rho$, then sums), the two subspaces in the first arguments correspond, and $K_0^\rho\approx K_0^\rho$ (the data with $\nu=\varnothing$).

Proposition~\ref{rq:prop:agree}(3) with the factor $1$ gives the equality and finiteness.
\end{proof}

\begin{proposition}[Part (G1)]\label{pa:prop:G1}
In this setting, $\mathcal M_N$ is a filtered space over $\Q$, and $\widetilde F:\mathcal C_1\to\mathcal P(\mathcal M_N)$ satisfies (PM1)--(PM3) of Definition~\ref{md:def:premodel}.
\end{proposition}

\begin{proof}
$\mathcal M_N$ is a filtered space by Corollary~\ref{gl:cor:laws}; we write $y_b=y_{\ge b}$ for steps.

(PM1) Let $v'\in\Z^{\rho\times\kappa}$, $x'\in\mathcal C_1^\kappa$, $b\in\R^\kappa$ and $h\in\mathcal G_1$. As $K_0\subseteq C_x(0,b)\subseteq A_0$ (Proposition~\ref{rq:prop:cut}(1) at $y=0$, $x^{(0)}=0$) and $v'_{\cdot i}A_0\subseteq A_0^\rho$, \eqref{pa:eq:lam} gives
\[
 \lambda\Bigl(\sum_iv'_{\cdot i}\widetilde F(z_i)_{b_i}\Bigr)=\operatorname{rel}\Bigl(K_0^\rho+\sum_iv'_{\cdot i}C_{z_i}(0,b_i),\ K_0^\rho\Bigr)\qquad(z=x'\text{ or }z=hx'),
\]
and Lemma~\ref{pa:lem:move} gives (PM1).

(PM2) is Corollary~\ref{gl:cor:laws}(2).

(PM3) Let $x$ depend on $I$, $x'$ on $I'$, $I\cap I'=\varnothing$, $g=\langle x,x\rangle_I$, $g'=\langle x',x'\rangle_{I'}$, and $y=\widetilde F(x)$, $y'=\widetilde F(x')$, $w=\widetilde F(x+x')$. By Corollary~\ref{gl:cor:laws}(3) with the triples
\[
 \begin{gathered}
 (p,q,r)=(\sqrt g,\sqrt g,0),\ (\sqrt{g'},\sqrt{g'},0),\ (\sqrt{g+g'},\sqrt{g+g'},0),\\ (\sqrt g,0,\sqrt{g'}),\ (\sqrt g,\sqrt g,\sqrt{g'}),\ (\sqrt{g'},\sqrt{g'},\sqrt g)
 \end{gathered}
\]
for $(j,j')=(1,1),(2,2),(3,3),(1,2),(1,3),(2,3)$, and $\langle u,u'\rangle=\int st\,d\nu_{u,u'}(s,t)$ (Lemma~\ref{rp:lem:metric}(5)), with $\int st\,d\gamma_{p,q,r}=\mathbb E\,pZ_1(qZ_1+rZ_2)=pq$,
\[
 \|y\|^2=g,\quad\|y'\|^2=g',\quad\|w\|^2=g+g',\quad\langle y,y'\rangle=0,\quad\langle y,w\rangle=g,\quad\langle y',w\rangle=g' .
\]
By the scaling rule of Lemma~\ref{rp:lem:coupling}, $\langle w,2\cdot y\rangle=2\langle w,y\rangle$ and $\|2\cdot y\|^2=4\|y\|^2$; with $\operatorname{dist}(u,u')^2=\|u\|^2+\|u'\|^2-2\langle u,u'\rangle$,
\[
 \begin{gathered}
 \operatorname{dist}(w,2\cdot y)^2=(g+g')+4g-4g=g+g'=g+g'-0=\operatorname{dist}(y,y')^2,\\ \operatorname{dist}(w,2\cdot y')^2=(g+g')+4g'-4g'=g+g' .
 \end{gathered}
\]
By \eqref{md:eq:boxchar}, $w=y\boxplus y'$, i.e.\ $\widetilde F(x+x')=\widetilde F(x)\boxplus\widetilde F(x')$.
\end{proof}

Thus, in Proposition~\ref{rl:inp:gauss}, (G1) holds for $\mathcal M=\mathcal M_N$ and $\widetilde F$ formed in any realization of $N$; the remaining assertions are (G2) and (G3) for this $\mathcal M$ and this $\widetilde F$.


\subsection{Representing a cut by one column or one covector}\label{rc:sss:rc}
We prove that a cut of a tagged rank with a Gram law (Proposition~\ref{gl:prop:transfer}) is the space of one column tag, resp.\ the trace on the trivial column of the kernel of one target tag, as soon as these tags satisfy the bounds of (E2), resp.\ (E3), of Definition~\ref{rl:def:ext} (Proposition~\ref{rc:prop:both}); then we apply this to the extensions of Definition~\ref{rl:def:ext} (Lemma~\ref{rc:lem:gram}, Corollary~\ref{rc:cor:ext}).

These representations are used for the Laplace formula (G3) in \S\ref{la:sss:la} and for the product condition (G2) in \S\ref{dj:sss:dj}. We use the calculus of realizations of \S\ref{rq:sss:rq} (Lemmas~\ref{rq:lem:rel}, \ref{rq:lem:one}, \ref{rq:lem:dom}, Propositions~\ref{rq:prop:agree}, \ref{rq:prop:cut}), the pulled-back realizations of Lemma~\ref{gl:lem:pull} and the transfer of Proposition~\ref{gl:prop:transfer}. As in \S\ref{rl:sss:real}, $\Phi(\sigma,b)=\Pr(b\le\sigma Z)$. In \cite{abcQ} this is \S47.3 (the column and the covector).

\begin{proposition}[One column, one covector]\label{rc:prop:both}
In the setting of Proposition~\ref{gl:prop:transfer}, assume that $N$ has height scaling, and let $j\in J$ with $\sigma_j>0$ and $b\in\R$.
\begin{enumerate}
\item Let $u\in C$ with $u\preceq_Nc_0$, $N((d(j,y),0),\allowbreak(u,0))\le e^{-yb}$ $(y\ge0)$ and $\Phi(\sigma_j,b)\le N((r_0,0),(u,0))$. Then for $c\in\R$
\[
 U((u,c))+K_0=C^N_j(c,b).
\]
\item Let $\tau\in R$ with $\tau\preceq_Nr_0$, $N((\tau,0),(c(j,y),0))\le e^{yb}$ $(y\ge0)$ and $1-\Phi(\sigma_j,b)\le N((\tau,0),(c_0,0))$. Then for $c\in\R$
\[
 \bigl(U((c_0,c))\cap K((\tau,0))\bigr)+K_0=C^N_j(c,b).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Write $C(c,b)=C^N_j(c,b)$. By Proposition~\ref{gl:prop:transfer}(3) and Proposition~\ref{rq:prop:cut}(1), (3), for $c\in\R$ and $b_1<b_2$,
\begin{equation}\label{rc:eq:cut}
 K_0\subseteq C(c,b_2)\subseteq C(c,b_1),\qquad \operatorname{rel}(C(c,b_1),C(c,b_2))=e^c\bigl(\Phi(\sigma_j,b_1)-\Phi(\sigma_j,b_2)\bigr),
\end{equation}
the second identity by (C4); as $\sigma_j>0$, $\Phi(\sigma_j,\cdot)$ is continuous.

(1) Put $X=U((u,c))$. Let $b''<b'<b$ and $y\ge0$, and put $L_y=K((d(j,y),-yb'))$. By Lemma~\ref{rq:lem:dom} for the target family $((r_0,0),(d(j,y),-yb'))$, $X\subseteq U((c_0,c))+(K_0\cap L_y)$. As $K_0\cap L_y\subseteq L_y$, modularity gives
\[
 X\cap L_y\subseteq\bigl(U((c_0,c))+(K_0\cap L_y)\bigr)\cap L_y=\bigl(U((c_0,c))\cap L_y\bigr)+(K_0\cap L_y)\subseteq Z_y:=\bigl(U((c_0,c))\cap L_y\bigr)+K_0 .
\]
By Lemma~\ref{rq:lem:one}, (N5) and the hypothesis,
\[
 \operatorname{rel}(X,L_y)=N((d(j,y),-yb'),(u,c))=e^{c+yb'}N((d(j,y),0),(u,0))\le e^{c-y(b-b')} .
\]
By Lemma~\ref{rq:lem:rel}(1) and (R2), $\operatorname{rel}(X,Z_y)\le\operatorname{rel}(X,X\cap L_y)+\operatorname{rel}(X\cap L_y,Z_y)=\operatorname{rel}(X,L_y)+0$, hence
\[
 \operatorname{rel}(X,C(c,b''))\le\operatorname{rel}(X,Z_y)+\operatorname{rel}(Z_y,C(c,b''))\le e^{c-y(b-b')}+\operatorname{rel}(Z_y,C(c,b'')).
\]
By Proposition~\ref{gl:prop:transfer}(6) (with $b''<b'$) the right side tends to $0$ as $y\to\infty$, so $X\subseteq C(c,b'')$ by (C2). This holds for every $b''<b$; by Proposition~\ref{rq:prop:cut}(4), $C(c,b)$ is the greatest lower bound of the $C(c,b'')$, $b''<b$, so $X\subseteq C(c,b)$, and $X+K_0\subseteq C(c,b)$. By (R3), Lemma~\ref{rq:lem:one}, (N5) and \eqref{rc:eq:cut} (with Proposition~\ref{gl:prop:transfer}(3)),
\[
 \operatorname{rel}(X+K_0,K_0)=N((r_0,0),(u,c))=e^cN((r_0,0),(u,0))\ge e^c\Phi(\sigma_j,b)=\operatorname{rel}(C(c,b),K_0)<\infty .
\]
By (C4) for $K_0\subseteq X+K_0\subseteq C(c,b)$, $\operatorname{rel}(C(c,b),X+K_0)\le0$, so $C(c,b)\subseteq X+K_0$ by (C2).

(2) Put
\[
 H=U((c_0,c)),\qquad P=K((\tau,0)),\qquad Y=(H\cap P)+K_0.
\]

\emph{Step 1: $C(c,b')\subseteq Y$ for $b'>b$.} Let $y\ge0$ and $V_y=U((c(j,y),c-yb'))$. By Lemma~\ref{rq:lem:one}, (N5) and the hypothesis,
\[
 \operatorname{rel}(V_y,P)=N((\tau,0),(c(j,y),c-yb'))=e^{c-yb'}N((\tau,0),(c(j,y),0))\le e^{c-y(b'-b)},
\]
and by Lemma~\ref{rq:lem:dom} for the column family $((c_0,c),(c(j,y),c-yb'))$, $K_0\cap(H+V_y)\subseteq P$. We claim
\[
 \bigl((V_y\cap P)+K_0\bigr)\cap(H+K_0)\subseteq Y .
\]
Indeed, if $z=v+k=w+k'$ with $v\in V_y\cap P$, $w\in H$, $k,k'\in K_0$, then $w-v=k-k'\in K_0\cap(H+V_y)\subseteq P$, so $w\in H\cap P$ and $z=w+k'\in Y$. By Proposition~\ref{rq:prop:cut}(1) (at $y$ and at $0$, where $c(j,0)=c_0$), $C(c,b')\subseteq(V_y+K_0)\cap(H+K_0)$. By Lemma~\ref{rq:lem:rel}(1), (2) (as $C(c,b')\subseteq H+K_0$), (4) and (R2),
\[
 \begin{aligned}
 \operatorname{rel}(C(c,b'),Y)&\le\operatorname{rel}\bigl(C(c,b'),((V_y\cap P)+K_0)\cap(H+K_0)\bigr)=\operatorname{rel}\bigl(C(c,b'),(V_y\cap P)+K_0\bigr)\\
 &\le\operatorname{rel}\bigl(V_y+K_0,(V_y\cap P)+K_0\bigr)\le\operatorname{rel}(V_y,V_y\cap P)\le e^{c-y(b'-b)} .
 \end{aligned}
\]
Letting $y\to\infty$ and using (C2), $C(c,b')\subseteq Y$.

\emph{Step 2: $\operatorname{rel}(Y,K_0)\le e^c\Phi(\sigma_j,b)$.} By Lemma~\ref{rq:lem:dom} for the column family $((c_0,c))$, $H\cap K_0\subseteq P$, so $H\cap P\cap K_0=H\cap K_0$. By (R3), Lemma~\ref{rq:lem:rel}(3), (R2), Lemma~\ref{rq:lem:one}, (N5) and Proposition~\ref{gl:prop:transfer}(1),
\[
 \begin{aligned}
 \operatorname{rel}(Y,K_0)&=\operatorname{rel}(H\cap P,K_0)=\operatorname{rel}(H,P\cap K_0)-\operatorname{rel}(H,P)=\operatorname{rel}(H,K_0)-\operatorname{rel}(H,P)\\
 &=N((r_0,0),(c_0,c))-e^cN((\tau,0),(c_0,0))\le e^c-e^c\bigl(1-\Phi(\sigma_j,b)\bigr)=e^c\Phi(\sigma_j,b),
 \end{aligned}
\]
all terms being finite.

\emph{Step 3.} For $b'>b$, by Step 1 and \eqref{rc:eq:cut}, $\operatorname{rel}(C(c,b),Y)\le\operatorname{rel}(C(c,b),C(c,b'))=e^c(\Phi(\sigma_j,b)-\Phi(\sigma_j,b'))\to0$ $(b'\downarrow b)$, so $C(c,b)\subseteq Y$. With $K_0\subseteq C(c,b)\subseteq Y$, (C4), Step 2 and \eqref{rc:eq:cut} give $\operatorname{rel}(Y,C(c,b))=\operatorname{rel}(Y,K_0)-e^c\Phi(\sigma_j,b)\le0$, so $Y=C(c,b)$.
\end{proof}

\emph{Extensions.} Let $N_0$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws, $I$ finite, and $A=(C,R,N_A,\pi_c,\pi_r,u,\tau)$ an extension of $N_0$ for $I$ (Definition~\ref{rl:def:ext}), with $o_c=\pi_c(0)$, $o_r=\pi_r(0)$ and $\sigma_x=\|x\|_I$. Let $\mathcal C_I\subseteq\mathcal C_1$ be the set of chains depending on $I$; for $x\in\mathcal C_I$ and $y\ge0$, $x^{(y)}\in\mathcal C_I$ (Lemma~\ref{md:lem:points}(1), (2) on $\Omega_1$).

For a realization $\mathcal R_A=(W_A,\mathcal D_A,\operatorname{rel}_A,U_A,K_A)$ of $N_A$ put $K^A=K_A((o_r,0))$ and, for $x\in\mathcal C_I$ and $c,b\in\R$,
\[
 C^A_x(c,b)=\operatorname{Ct}^{(o_r,0)}_{\pi_c(x^{(\cdot)})}(c,b),
\]
the greatest lower bound of $U_A((\pi_c(x^{(y)}),c-yb))+K^A$, $y\ge0$ (Definition~\ref{rq:def:cut}).

\begin{lemma}\label{rc:lem:gram}
For $x\in\mathcal C_I$, $N_A$ satisfies the Gram law (Definition~\ref{rl:def:euc}) for $J=\{0,1\}$, $c(j,y)=\pi_c(x^{(y)})$, $d(j,y)=\pi_r(x^{(y)})$ and $G_{jj'}=\sigma_x^2$; here $c(j,0)=o_c$, $d(j,0)=o_r$.
\end{lemma}

\begin{proof}
$x$ is comparable with itself on $I$ (Lemma~\ref{md:lem:normI} with $\xi=\eta=1$, on $\Omega_1$; cf.\ the paragraph on coins and chains before Definition~\ref{md:def:premodel}), so (L-chain) for $x_0=x_1=x$ gives $q$, $\xi_0,\xi_1\in\R^q$ with $\langle\xi_j,\xi_{j'}\rangle=\langle x,x\rangle_I=\sigma_x^2$ and a Euclidean $N'$ with
\[
 N_0\bigl((x^{(y_k)},h_k)_k,(x^{(y_i)},h_i)_i;m\bigr)=N'\bigl((y_k\xi_{j_k},h_k)_k,(y_i\xi_{j_i},h_i)_i;m\bigr).
\]
The chains $x^{(y)}$ depend on $I$, so by (E1) the left side is $N_A((\pi_r(x^{(y_k)}),h_k)_k,(\pi_c(x^{(y_i)}),h_i)_i;m)$. Finally $x^{(0)}=0$.
\end{proof}

\begin{corollary}[Cuts of an extension]\label{rc:cor:ext}
Let $\mathcal R_A$ be a realization of $N_A$, $x\in\mathcal C_I$ and $c,b\in\R$.
\begin{enumerate}
\item Proposition~\ref{gl:prop:transfer} applies to $N_A$, $\mathcal R_A$ and the Gram law of Lemma~\ref{rc:lem:gram}, with $c_0=o_c$, $r_0=o_r$, $K_0=K^A$, $\sigma_j=\sigma_x$ and $C^{N_A}_j=C^A_x$. In particular
\[
 \begin{gathered}
 N_A((o_r,c'),(o_c,c))=e^{c-c'},\\
 \operatorname{rel}_A(C^A_x(c,b),K^A)=e^c\Phi(\sigma_x,b).
 \end{gathered}
\]
\item If $\sigma_x>0$, then
\[
 C^A_x(c,b)=U_A((u(x,b),c))+K^A=\bigl(U_A((o_c,c))\cap K_A((\tau(x,b),0))\bigr)+K^A .
\]
\item If $\sigma_x=0$, then $C^A_x(c,b)=U_A((o_c,c))+K^A$ for $b\le0$ and $C^A_x(c,b)=K^A$ for $b>0$.
\item Let $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ be a realization of $N_0$, $K_0=K((0,0))$ and $C_x(c,b)$ as in Corollary~\ref{gl:cor:laws}. Let $N_I$ be the restriction of $N_0$ to tags on $\mathcal C_I$, $\mathcal R_I$ the realization $\mathcal R$ pulled back along the inclusion $\mathcal C_I\subseteq\mathcal C_1$, and $\mathcal R_A^\pi$ the realization $\mathcal R_A$ pulled back along $\pi_c,\pi_r$ restricted to $\mathcal C_I$.

Then $\mathcal R_I$ and $\mathcal R_A^\pi$ are realizations of $N_I$, and in the sense of Proposition~\ref{rq:prop:agree} for them with $b^\circ=((0,0))$,
\[
 K_0\approx K^A,\qquad U((0,c))+K_0\approx U_A((o_c,c))+K^A,\qquad C_x(c,b)\approx C^A_x(c,b).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(1) $N_A$ has height scaling (Definition~\ref{rl:def:ext}), and the setting of Proposition~\ref{gl:prop:transfer} holds by Lemma~\ref{rc:lem:gram}; its cut $C^{N_A}_j(c,b)$ is the greatest lower bound of $U_A((\pi_c(x^{(y)}),c-yb))+K^A$, i.e.\ $C^A_x(c,b)$. The two identities are Proposition~\ref{gl:prop:transfer}(1) with $y=0$ and (3).

(2) Consider the Gram law of Lemma~\ref{rc:lem:gram}, where $d(j,y)=\pi_r(x^{(y)})$, $c(j,y)=\pi_c(x^{(y)})$, $r_0=o_r$, $c_0=o_c$ and $\sigma_j=\sigma_x$. By (E2), $u(x,b)$ satisfies the hypotheses of Proposition~\ref{rc:prop:both}(1); by (E3), $\tau(x,b)$ satisfies those of Proposition~\ref{rc:prop:both}(2).

(3) By Proposition~\ref{rq:prop:cut}(1) at $y=0$,
\[
 K^A\subseteq C^A_x(c,b)\subseteq U_A((o_c,c))+K^A,
\]
and by (R3), Lemma~\ref{rq:lem:one} and (1), $\operatorname{rel}_A(U_A((o_c,c))+K^A,\allowbreak K^A)=N_A((o_r,0),\allowbreak(o_c,c))=e^c$, while $\operatorname{rel}_A(C^A_x(c,b),K^A)=e^c\Phi(0,b)=e^c\mathbf 1_{b\le0}$. For $b\le0$, (C4) gives $\operatorname{rel}_A(U_A((o_c,c))+K^A,C^A_x(c,b))=0$; for $b>0$, $\operatorname{rel}_A(C^A_x(c,b),K^A)=0$; (C2) gives the assertions.

(4) By Lemma~\ref{gl:lem:pull}, $\mathcal R_I$ realizes $N_I$, and $\mathcal R_A^\pi$ realizes $(N_A)_{\pi_c,\pi_r}$, which is $N_I$ by (E1). For $b^\circ=((0,0))$ the spaces $L$ are $K((0,0))=K_0$ and $K_A((\pi_r(0),0))=K^A$; $K_0\approx K^A$ and $U((0,c))+K_0\approx U_A((o_c,c))+K^A$ are Proposition~\ref{rq:prop:agree}(1) for the data with $\iota=\kappa=\nu=\varnothing$, resp.\ with $a=((0,c))$, $\kappa=\varnothing$, $q=m=(1)$.

For $\gamma(y)=x^{(y)}\in\mathcal C_I$ the cut $\operatorname{Ct}^{(0,0)}_\gamma(c,b)$ of $\mathcal R_I$ is $C_x(c,b)$ and that of $\mathcal R_A^\pi$ is $C^A_x(c,b)$; Proposition~\ref{rq:prop:cut}(5) gives $C_x(c,b)\approx C^A_x(c,b)$.
\end{proof}


\subsection{The Laplace formula: part (G3) of the Gaussian realization}\label{la:sss:la}
We prove part (G3) of Proposition~\ref{rl:inp:gauss} (Proposition~\ref{la:prop:G3}). We realize the extension (Proposition~\ref{rl:inp:real}), identify the functions $f_{\mathfrak s}$ with relative lengths in this realization (Corollary~\ref{rc:cor:ext}(4)), represent the cuts by columns (Corollary~\ref{rc:cor:ext}(2), (3)) so that the slice law (E4) of Definition~\ref{rl:def:ext} computes the lengths of nested staircases (Lemma~\ref{la:lem:stair}), and show that the staircases exhaust the space of $V_{\mathfrak s}(a)$ (Proposition~\ref{gl:prop:transfer}(5)).

We use Definitions~\ref{rl:def:ext} and~\ref{rl:def:inner}, the calculus of \S\ref{rq:sss:rq}, the space $\mathcal M_N$ and the cut filtrations $F_x$ of Corollary~\ref{gl:cor:laws}, and the identity \eqref{pa:eq:lam}. In \cite{abcQ} this is (463), (464), (465) and (466) of \S44.4.

\emph{Setting.} Let $N$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws, $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization of $N$, and $\mathcal M_N$, $K_0$, $C_x(c,b)$ and $\widetilde F(x)=F_x$ as in Corollary~\ref{gl:cor:laws} and \S\ref{pa:sss:pa}. Let $I$ be finite and $A=(C,R,N_A,\pi_c,\pi_r,u,\tau)$ an extension of $N$ for $I$; we use $o_c$, $o_r$, $\sigma_x$, $\mathcal C_I$ and, for a realization of $N_A$, $K^A$ and $C^A_x(c,b)$ as in \S\ref{rc:sss:rc}. In a realization, for $K\subseteq X,Y$ with $\operatorname{rel}(X,K),\operatorname{rel}(Y,K)<\infty$, (R2)--(R4) give
\begin{equation}\label{la:eq:mod}
 \operatorname{rel}(X+Y,K)+\operatorname{rel}(X\cap Y,K)=\operatorname{rel}(X,K)+\operatorname{rel}(Y,K),
\end{equation}
since $\operatorname{rel}(X+Y,K)=\operatorname{rel}(X+Y,Y)+\operatorname{rel}(Y,K)$, $\operatorname{rel}(X+Y,Y)=\operatorname{rel}(X,X\cap Y)$ and $\operatorname{rel}(X,K)=\operatorname{rel}(X,X\cap Y)+\operatorname{rel}(X\cap Y,K)$.

\emph{Staircases.} Let $\mathcal R_A=(W_A,\mathcal D_A,\operatorname{rel}_A,U_A,K_A)$ be a realization of $N_A$, and fix a configuration $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$, $x\in\mathcal C_I^\kappa$, $\beta\in\R^\kappa$. Write $\overline K=(K^A)^\rho$ and, for $t,c\in\R$,
\[
 D(t,c)=\overline K+\sum_{i\in\kappa}v_{\cdot i}C^A_{x_i}(c,t-\beta_i),\qquad B(c)=\bigl(U_A((o_c,c))+K^A\bigr)^\rho,\qquad f(t)=\operatorname{rel}_A\bigl(D(t,0),\overline K\bigr).
\]
By Proposition~\ref{rq:prop:cut}(1) (at $y=0$, $\pi_c(x_i^{(0)})=o_c$) and (3), $D(t,c)\subseteq B(c)$, $D(t,c)$ decreases in $t$ and increases in $c$, and $B(c)$ increases in $c$.

\begin{lemma}\label{la:lem:stair}
\begin{enumerate}
\item For $t,c\in\R$, $\operatorname{rel}_A(D(t,c),\overline K)=e^cf(t)$, $0\le f(t)\le|\rho|$, $f$ is nonincreasing, and $D(t,c)\cap B(c')=D(t,c')$ for $c'\le c$.
\item Let
\[
 a>0,\qquad t_1<\dots<t_s,\qquad r_j=e^{at_j},\qquad r_0=0.
\]
Then
\[
 \operatorname{rel}_A\Bigl(\overline K+\sum_{j=1}^sD(t_j,at_j),\ \overline K\Bigr)=\sum_{j=1}^s(r_j-r_{j-1})f(t_j).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $t$. For $i\in\kappa$ put $b_i=t-\beta_i$. By Corollary~\ref{rc:cor:ext}(2), (3) there are $u_i\in C$ and $q\in\Q^{\rho\times\kappa}$, independent of $c$, with $C^A_{x_i}(c,b_i)=U_A((u_i,c))+K^A$ whenever $q_{\cdot i}\ne0$, namely
\[
 (u_i,q_{\cdot i})=\begin{cases}(u(x_i,b_i),v_{\cdot i})&\sigma_{x_i}>0,\\(o_c,v_{\cdot i})&\sigma_{x_i}=0,\ b_i\le0,\\(o_c,0)&\sigma_{x_i}=0,\ b_i>0\end{cases}
\]
(in the last case $C^A_{x_i}(c,b_i)=K^A$ and $v_{\cdot i}K^A\subseteq\overline K$). Hence, with $q_*U_A=\sum_iq_{\cdot i}U_A(\cdot)$ as in \S\ref{rq:sss:rq},
\[
 D(t,c)=q_*U_A\bigl((u_i,c)_{i\in\kappa}\bigr)+\overline K,\qquad D(t,c)+B(c')=[q\,|\,1_\rho]_*U_A\bigl((u_i,c)_i\sqcup(o_c,c')^\rho\bigr)+\overline K,
\]
and every $u_i$ is $o_c$ or some $u(x,b)$ as in (E2). As $\overline K=1_\rho^*K_A((o_r,0)^\rho)$, Definition~\ref{rl:def:realrank}, (R3) and (N5) give $\operatorname{rel}_A(D(t,c),\overline K)=N_A((o_r,0)^\rho,(u_i,c)_i;q)=e^cf(t)$ with $f(t)=N_A((o_r,0)^\rho,(u_i,0)_i;q)$, and for $c'\le c$, by (E4) with $h=c-c'\ge0$ and (N5),
\[
 \operatorname{rel}_A\bigl(D(t,c)+B(c'),\overline K\bigr)=e^{c'}N_A\bigl((o_r,0)^\rho,(u_i,c-c')_i\sqcup(o_c,0)^\rho;[q\,|\,1_\rho]\bigr)=(e^c-e^{c'})f(t)+e^{c'}|\rho| .
\]
By (N4), (N5) and Corollary~\ref{rc:cor:ext}(1), $\operatorname{rel}_A(B(c'),\overline K)=N_A((o_r,0)^\rho,(o_c,c')^\rho;1_\rho)=e^{c'}|\rho|$. By \eqref{la:eq:mod},
\[
 \operatorname{rel}_A\bigl(D(t,c)\cap B(c'),\overline K\bigr)=e^cf(t)+e^{c'}|\rho|-(e^c-e^{c'})f(t)-e^{c'}|\rho|=e^{c'}f(t)=\operatorname{rel}_A\bigl(D(t,c'),\overline K\bigr).
\]
As $D(t,c')\subseteq D(t,c)\cap B(c')$, (C4) and (C2) give equality. Finally $f(t)\le\operatorname{rel}_A(B(0),\overline K)=|\rho|$, and $f$ is nonincreasing by Lemma~\ref{rq:lem:rel}(1).

(2) Put $S_0=\overline K$ and $S_j=S_{j-1}+D(t_j,at_j)$. For $j\ge2$ and $l<j$,
\[
 D(t_l,at_l)\subseteq B(at_l)\subseteq B(at_{j-1}),
\]
so $S_{j-1}\subseteq B(at_{j-1})$ and, by (1),
\[
 \begin{aligned}
 S_{j-1}\cap D(t_j,at_j)&\subseteq B(at_{j-1})\cap D(t_j,at_j)=D(t_j,at_{j-1})\\
 &\subseteq D(t_{j-1},at_{j-1})\cap D(t_j,at_j)\subseteq S_{j-1}\cap D(t_j,at_j).
 \end{aligned}
\]
So $\operatorname{rel}_A(S_{j-1}\cap D(t_j,at_j),\overline K)=r_{j-1}f(t_j)$, also for $j=1$ (where $S_0\cap D(t_1,at_1)=\overline K$). By \eqref{la:eq:mod} and (1), $\operatorname{rel}_A(S_j,\overline K)=\operatorname{rel}_A(S_{j-1},\overline K)+(r_j-r_{j-1})f(t_j)$; sum over $j$.
\end{proof}

\begin{proposition}[Part (G3)]\label{la:prop:G3}
In this setting, for every configuration $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$, all $x_i$ depending on $I$ and $\beta\in\R^\kappa$, and every $a>0$, the function $\beta'\mapsto e^{a\beta'}f_{\mathfrak s}(\beta')$ is integrable on $\R$ and
\[
 V_{\mathfrak s}(a)=\int_\R ae^{a\beta'}f_{\mathfrak s}(\beta')\,d\beta' .
\]
In particular (G3) of Proposition~\ref{rl:inp:gauss} holds for $\mathcal M=\mathcal M_N$ and $\widetilde F$.
\end{proposition}

\begin{proof}
Let $\mathcal R_A$ be a realization of $N_A$ (Proposition~\ref{rl:inp:real}), and $D$, $B$, $f$, $\overline K$ as above.

\emph{Identification.} By \eqref{pa:eq:lam}, $f_{\mathfrak s}(t)=\lambda(\sum_iv_{\cdot i}\widetilde F(x_i)_{t-\beta_i})=\operatorname{rel}(K_0^\rho+\sum_iv_{\cdot i}C_{x_i}(0,t-\beta_i),K_0^\rho)$. By Corollary~\ref{rc:cor:ext}(4) and Proposition~\ref{rq:prop:agree}(2) (images $v_{\cdot i}(\cdot)+L^\rho$, sums), $K_0^\rho+\sum_iv_{\cdot i}C_{x_i}(0,t-\beta_i)\approx D(t,0)$ and $K_0^\rho\approx\overline K$, so Proposition~\ref{rq:prop:agree}(3) gives $f_{\mathfrak s}=f$.

Put $V_a=\overline K+\sum_iv_{\cdot i}U_A((\pi_c(x_i^{(a)}),a\beta_i))$. Since the chains $x_i^{(a)}$ depend on $I$, we obtain from (E1), Definition~\ref{rl:def:realrank} and (R3)
\[
 V_{\mathfrak s}(a)=N\bigl((0,0)^\rho,(x_i^{(a)},a\beta_i)_i;v\bigr)=N_A\bigl((o_r,0)^\rho,(\pi_c(x_i^{(a)}),a\beta_i)_i;v\bigr)=\operatorname{rel}_A(V_a,\overline K)<\infty .
\]

\emph{Staircases lie in $V_a$.} By Proposition~\ref{rq:prop:cut}(1) at $y=a$, $C^A_{x_i}(at,t-\beta_i)\subseteq U_A((\pi_c(x_i^{(a)}),at-a(t-\beta_i)))+K^A=U_A((\pi_c(x_i^{(a)}),a\beta_i))+K^A$, so $D(t,at)\subseteq V_a$ for all $t$. For finite $T\subset\R$ let $S_T=\overline K+\sum_{t\in T}D(t,at)\subseteq V_a$.

\emph{Staircases exhaust $V_a$.} Let $\varepsilon>0$. By Corollary~\ref{rc:cor:ext}(1) and Proposition~\ref{gl:prop:transfer}(5) (with $y=a>0$, $c=a\beta_i$), for $i\in\kappa$ there is a finite $B_i\subset\R$ with
\[
 \operatorname{rel}_A\Bigl(U_i,\ K^A+\sum_{b\in B_i}C^A_{x_i}(a\beta_i+ab,b)\Bigr)\le\frac{\varepsilon}{|\kappa|+1},\qquad U_i=U_A((\pi_c(x_i^{(a)}),a\beta_i)).
\]
Let $T=\{\beta_i+b:i\in\kappa,\ b\in B_i\}$. For $t=\beta_i+b$,
\[
 C^A_{x_i}(a\beta_i+ab,b)=C^A_{x_i}(at,t-\beta_i),\qquad v_{\cdot i}C^A_{x_i}(at,t-\beta_i)\subseteq S_T.
\]
As images do not increase $\operatorname{rel}$ (Lemma~\ref{rq:lem:rel}, last assertion), Lemma~\ref{rq:lem:rel}(1), (5) give
\[
 \operatorname{rel}_A(V_a,S_T)\le\operatorname{rel}_A(\overline K,S_T)+\sum_{i\in\kappa}\operatorname{rel}_A(v_{\cdot i}U_i,S_T)\le0+\sum_{i\in\kappa}\frac{\varepsilon}{|\kappa|+1}<\varepsilon .
\]
Hence $\operatorname{rel}_A(S_T,\overline K)\le V_{\mathfrak s}(a)\le\operatorname{rel}_A(V_a,S_T)+\operatorname{rel}_A(S_T,\overline K)$ (Lemma~\ref{rq:lem:rel}(1)), and by Lemma~\ref{la:lem:stair}(2)
\begin{equation}\label{la:eq:sup}
 V_{\mathfrak s}(a)=\sup_{t_1<\dots<t_s}\ \sum_{j=1}^s\bigl(e^{at_j}-e^{at_{j-1}}\bigr)f(t_j)\qquad(e^{at_0}:=0).
\end{equation}

\emph{Comparison with the integral.} $f$ is nonincreasing with values in $[0,|\rho|]$ (Lemma~\ref{la:lem:stair}(1)), hence Borel. For $t_1<\dots<t_s$, $f(t)\ge f(t_j)$ on $(t_{j-1},t_j]$ ($t_0=-\infty$), so
\[
 \sum_{j=1}^s\bigl(e^{at_j}-e^{at_{j-1}}\bigr)f(t_j)=\sum_{j=1}^s\int_{t_{j-1}}^{t_j}ae^{at}f(t_j)\,dt\le\int_\R ae^{at}f(t)\,dt .
\]
Conversely let $M,\delta>0$ with $2M/\delta=n\in\N$ and $t_j=-M+j\delta$ $(0\le j\le n)$. For $t\in(t_{j-1},t_j]$, $t+\delta>t_j$ and $f(t+\delta)\le f(t_j)$; the sum in \eqref{la:eq:sup} for $t_0<\dots<t_n$ is at least its terms $j\ge1$, so
\[
 \int_{-M}^Mae^{at}f(t+\delta)\,dt\le\sum_{j=1}^n\int_{t_{j-1}}^{t_j}ae^{at}f(t_j)\,dt\le V_{\mathfrak s}(a).
\]
As $\delta\downarrow0$ (along $\delta=2M/n$), $f(t+\delta)$ increases to $f(t+)=\lim_{t'\downarrow t}f(t')$, which equals $f(t)$ outside the countable set of discontinuities of $f$; by monotone convergence $\int_{-M}^Mae^{at}f(t)\,dt\le V_{\mathfrak s}(a)$, and $M\to\infty$ gives $\int_\R ae^{at}f(t)\,dt\le V_{\mathfrak s}(a)<\infty$. With \eqref{la:eq:sup}, $V_{\mathfrak s}(a)=\int_\R ae^{at}f(t)\,dt$, and $f=f_{\mathfrak s}\ge0$ gives the integrability.
\end{proof}


\subsection{Independence on disjoint supports: part (G2) of the Gaussian realization}\label{dj:sss:dj}
We prove part (G2) of Proposition~\ref{rl:inp:gauss} (Proposition~\ref{dj:prop:G2}). First, in any filtered space over $\Q$, the product law (Z7)(a) for generated families follows from the product law for images of products of generators and for spaces of conditions on generators (Lemmas~\ref{dj:lem:nf} and~\ref{dj:lem:red}).

Second, for product data (Definition~\ref{rl:def:prod}) we realize the product rank, form the interval of its trivial tags, identify the cut filtrations there with those of $\mathcal M_N$ (Lemma~\ref{dj:lem:corr}), represent them by columns or covectors (Corollary~\ref{rc:cor:ext}), compute the lengths of conditions (Lemma~\ref{dj:lem:cond}), and obtain the product law from the multiplicativity (P1), the domination (P3) and the slice laws (E4), (E5) (Proposition~\ref{dj:prop:basic}).

We use the calculus of \S\ref{rq:sss:rq}, Lemma~\ref{c0:lem:lambda}, the interval spaces of Proposition~\ref{rq:prop:interval}, Lemma~\ref{gl:lem:pull}, Corollary~\ref{gl:cor:laws}, \S\ref{rc:sss:rc} and the identity \eqref{la:eq:mod}. In \cite{abcQ} this is \S47.4.

\emph{Arrays.} Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $\Q$ with normalized length $\lambda$. For $U_1,\dots,U_n\in\mathcal D(\{1\})$ put $U_1\times\dots\times U_n=\bigcap_jr_j^{-1}U_j=\sum_je_jU_j\in\mathcal D(\{1,\dots,n\})$ ($r_j$ the $j$-th coordinate, $e_j$ the $j$-th unit column).

For finite $\mu,\mu'$, $S\in\mathcal D(\mu)$ and $T\in\mathcal D(\mu')$, $S\otimes T$ is as in (Z7)(a): with $\operatorname{pr}_l(y)=(y_{il})_{i\in\mu}$ and $\operatorname{pr}'_i(y)=(y_{il})_{l\in\mu'}$ for $y\in W^{\mu\times\mu'}$,
\[
 S\otimes T=\bigcap_{l\in\mu'}\operatorname{pr}_l^{-1}S\cap\bigcap_{i\in\mu}\operatorname{pr}_i'^{-1}T\in\mathcal D(\mu\times\mu').
\]
For $t\in\Q^{\nu\times\mu}$, $t'\in\Q^{\nu'\times\mu'}$ let $t\otimes t'\in\Q^{(\nu\times\nu')\times(\mu\times\mu')}$, $(t\otimes t')_{(k,k'),(i,l)}=t_{ki}t'_{k'l}$; so $\operatorname{pr}_l\circ(t\otimes1_{\mu'})=t\circ\operatorname{pr}_l$. For $\mathcal U\subseteq\mathcal D(\{1\})$ with $0,W\in\mathcal U$, $\mathrm{St}(\mathcal U)$ is the smallest family with $\mathcal U\subseteq\mathrm{St}(\mathcal U)(\{1\})$ and $0\in\mathrm{St}(\mathcal U)(\iota)$, closed under $\cap$, $+$, images and preimages by rational matrices (as in (RM1) of Definition~\ref{c0:def:ratmodel}), and
\[
 \begin{gathered}
 \operatorname{Im}(\mathcal U)(\mu)=\{q(U_1\times\dots\times U_n):q\in\Q^{\mu\times n},\ U_j\in\mathcal U\},\\ \operatorname{Co}(\mathcal U)(\mu)=\Bigl\{\bigcap_{k\in\kappa}p_{k\cdot}^{-1}U_k:p\in\Q^{\kappa\times\mu},\ U_k\in\mathcal U\Bigr\},
 \end{gathered}
\]
the images of products of generators and the spaces of conditions on generators. Note $q(U_1\times\dots\times U_n)=\sum_jq_{\cdot j}U_j$.

\begin{lemma}\label{dj:lem:nf}
Let $\mathcal U\subseteq\mathcal D(\{1\})$ with $0,W\in\mathcal U$.
\begin{enumerate}
\item Every $S\in\mathrm{St}(\mathcal U)(\mu)$ is $S=p(D\cap k^{-1}0)$ with $D=U_1\times\dots\times U_n$, $U_j\in\mathcal U$, $k\in\Q^{m\times n}$, $p\in\Q^{\mu\times n}$; and $D\in\operatorname{Im}(\mathcal U)(n)$, $D\cap k^{-1}0\in\operatorname{Co}(\mathcal U)(n)$.
\item For $X\in\mathcal D(n)$ and $t\in\Q^{\mu\times n}$, $\lambda(X)=\lambda(tX)+\lambda(X\cap t^{-1}0)$.
\item For $X\in\mathcal D(n)$, $T\in\mathcal D(\mu')$ and $t\in\Q^{\mu\times n}$: $(t\otimes1_{\mu'})(X\otimes T)\subseteq(tX)\otimes T$, $(X\otimes T)\cap(t\otimes1_{\mu'})^{-1}0=(X\cap t^{-1}0)\otimes T$, and
\[
 \lambda(X\otimes T)=\lambda\bigl((t\otimes1_{\mu'})(X\otimes T)\bigr)+\lambda\bigl((X\cap t^{-1}0)\otimes T\bigr).
\]
\item $\lambda(T\otimes S)=\lambda(S\otimes T)$ for $S\in\mathcal D(\mu)$, $T\in\mathcal D(\mu')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal N(\mu)$ be the set of such $p(D\cap k^{-1}0)$. $U\in\mathcal U$ is $1\cdot(U\cap0^{-1}0)$ ($m=\varnothing$), and $0\in\mathcal N(\mu)$ ($n=\varnothing$). For $S=p(D\cap k^{-1}0)$, $S'=p'(D'\cap k'^{-1}0)$ and $t$:
\[
 \begin{gathered}
 S+S'=[p\,|\,p']\bigl((D\times D')\cap\operatorname{diag}(k,k')^{-1}0\bigr),\qquad S\cap S'=[p\,|\,0]\Bigl((D\times D')\cap\begin{bmatrix}k&0\\0&k'\\p&-p'\end{bmatrix}^{-1}0\Bigr),\\
 tS=(tp)(D\cap k^{-1}0),\qquad t^{-1}S=[0\,|\,1_{\mu'}]\Bigl((D\times W^{\mu'})\cap\begin{bmatrix}k&0\\p&-t\end{bmatrix}^{-1}0\Bigr)\quad(t\in\Q^{\mu\times\mu'}),
 \end{gathered}
\]
where $D\times W^{\mu'}$ is a product of members of $\mathcal U$ as $W\in\mathcal U$; e.g.\ $z\in t^{-1}S$ iff $tz=pd$ for some $d\in D$ with $kd=0$. So $\mathcal N\supseteq\mathrm{St}(\mathcal U)$. Further $D=1_n(D)$, and $D\cap k^{-1}0=\bigcap_jr_j^{-1}U_j\cap\bigcap_lk_{l\cdot}^{-1}0$ with $0\in\mathcal U$.

(2) By (C5) with $B'=0$ and Lemma~\ref{c0:lem:lambda}(2),
\[
 \lambda(tX)=\operatorname{rel}(X,t^{-1}0)=\lambda(X)-\lambda(X\cap t^{-1}0).
\]

(3) For $y\in X\otimes T$, the columns of $(t\otimes1)y$ are $t\operatorname{pr}_l(y)\in tX$ and its covectors $\sum_it_{ki}\operatorname{pr}'_i(y)\in T$; and $(t\otimes1)y=0$ iff $t\operatorname{pr}_l(y)=0$ for all $l$. Apply (2) to $X\otimes T$ and $t\otimes1_{\mu'}$.

(4) $T\otimes S=\sigma(S\otimes T)$ for the coordinate exchange $\sigma$, and $\sigma^{-1}0=0$; apply (2).
\end{proof}

\begin{lemma}[Reduction to images and conditions]\label{dj:lem:red}
Let $\mathcal U,\mathcal U'\subseteq\mathcal D(\{1\})$ contain $0$ and $W$, and assume $\lambda(S\otimes T)=\lambda(S)\lambda(T)$ for all $S\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U)(\mu)$, $T\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U')(\mu')$ and all finite $\mu,\mu'$. Then $\lambda(S\otimes T)=\lambda(S)\lambda(T)$ for all $S\in\mathrm{St}(\mathcal U)(\mu)$, $T\in\mathrm{St}(\mathcal U')(\mu')$.
\end{lemma}

\begin{proof}
\emph{Claim.} Let $T\in\mathcal D(\mu')$ with $\lambda(X\otimes T)=\lambda(X)\lambda(T)$ for all $X\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U)$. Then $\lambda(S\otimes T)=\lambda(S)\lambda(T)$ for all $S\in\mathrm{St}(\mathcal U)(\mu)$. Write $S=p(S_0)$, $S_0=D\cap k^{-1}0$, as in Lemma~\ref{dj:lem:nf}(1), and $\otimes=\otimes T$, $\bar t=t\otimes1_{\mu'}$.

The spaces $S_0$, $S_1=S_0\cap p^{-1}0=D\cap[\begin{smallmatrix}k\\p\end{smallmatrix}]^{-1}0$ lie in $\operatorname{Co}(\mathcal U)$, and $D$, $D'=[\begin{smallmatrix}k\\p\end{smallmatrix}]D$ in $\operatorname{Im}(\mathcal U)$.

Lower bound: by Lemma~\ref{dj:lem:nf}(3), (2),
\[
 \lambda(S\otimes)\ge\lambda\bigl(\bar p(S_0\otimes)\bigr)=\lambda(S_0\otimes)-\lambda(S_1\otimes)=(\lambda(S_0)-\lambda(S_1))\lambda(T)=\lambda(S)\lambda(T).
\]
Upper bound: let $\pi=[1_m\,|\,0]$ and $e=[\begin{smallmatrix}0\\1_\mu\end{smallmatrix}]$, so $\pi D'=kD$ and $D'\cap\pi^{-1}0=\{(kd,pd):d\in D,\ kd=0\}=e(S)$. By Lemma~\ref{dj:lem:nf}(3) for $D'$, $\pi$, the inclusion $\bar\pi(D'\otimes)\supseteq\bar\pi\,\overline{[\begin{smallmatrix}k\\p\end{smallmatrix}]}(D\otimes)=\bar k(D\otimes)$, and Lemma~\ref{dj:lem:nf}(3) for $D$, $k$,
\[
 \begin{aligned}
 \lambda(e(S)\otimes)&=\lambda(D'\otimes)-\lambda(\bar\pi(D'\otimes))\le\lambda(D')\lambda(T)-\bigl(\lambda(D)-\lambda(S_0)\bigr)\lambda(T)\\
 &=\bigl(\lambda(D')-\lambda(kD)\bigr)\lambda(T)=\lambda(e(S))\lambda(T),
 \end{aligned}
\]
using Lemma~\ref{dj:lem:nf}(2) twice. As $e$ is injective, $\lambda(e(S))=\lambda(S)$ and, by Lemma~\ref{dj:lem:nf}(3) for $S$, $e$ (with $0\otimes T=0$),
\[
 \lambda(S\otimes)=\lambda(\bar e(S\otimes))\le\lambda(e(S)\otimes).
\]
So $\lambda(S\otimes)\le\lambda(S)\lambda(T)$.

\emph{Conclusion.} By the claim, $\lambda(S\otimes T)=\lambda(S)\lambda(T)$ for $S\in\mathrm{St}(\mathcal U)$ and $T\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U')$. Fix $S\in\mathrm{St}(\mathcal U)(\mu)$; by Lemma~\ref{dj:lem:nf}(4), $\lambda(T\otimes S)=\lambda(T)\lambda(S)$ for $T\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U')$, and the claim with $\mathcal U'$ in place of $\mathcal U$ and $S$ in place of $T$ gives $\lambda(T\otimes S)=\lambda(T)\lambda(S)$ for $T\in\mathrm{St}(\mathcal U')$. Lemma~\ref{dj:lem:nf}(4) concludes.
\end{proof}

\emph{Images and conditions in a realization.} Let $N$ be a tagged rank on $(C,R)$ with a realization $(W,\mathcal D,\operatorname{rel},U,K)$, and $c_0\in C$, $r_0\in R$ with $N((r_0,0),(c_0,0))=1$. Put $K_\circ=K((r_0,0))$, $H=U((c_0,0))$ and $A=H+K_\circ$.

\begin{lemma}\label{dj:lem:cond}
Let $\mu$ be finite.
\begin{enumerate}
\item $\operatorname{rel}(A^\mu,K_\circ^\mu)=|\mu|$. If $a_j=(c_j,0)$ with $c_j\preceq_Nc_0$ $(j\in n)$ and $q\in\Q^{\mu\times n}$, then $K_\circ^\mu\subseteq q_*U(a)+K_\circ^\mu\subseteq A^\mu$ and $\operatorname{rel}(q_*U(a)+K_\circ^\mu,K_\circ^\mu)=N((r_0,0)^\mu,a;q)$.
\item Let $b_k=(\tau_k,0)$ with $\tau_k\preceq_Nr_0$ $(k\in\kappa)$, $\widehat C_k=(H\cap K(b_k))+K_\circ$, $L=K_\circ\cap\bigcap_kK(b_k)$ and $p\in\Q^{\kappa\times\mu}$. \[
 X\in\mathcal D(\mu),\quad X\subseteq H^\mu+L^\mu \Longrightarrow X\cap\bigcap_kp_{k\cdot}^{-1}\widehat C_k=X\cap p^*K(b).
\]
\item In (2), $K_\circ^\mu\subseteq A^\mu\cap\bigcap_kp_{k\cdot}^{-1}\widehat C_k$ and $\operatorname{rel}\bigl(A^\mu\cap\bigcap_kp_{k\cdot}^{-1}\widehat C_k,K_\circ^\mu\bigr)=|\mu|-N(b,(c_0,0)^\mu;p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $K_\circ^\mu=1_\mu^*K((r_0,0)^\mu)$, so Definition~\ref{rl:def:realrank} and (R3) give the length; for $q=1_\mu$, $a=(c_0,0)^\mu$ it is $|\mu|N((r_0,0),(c_0,0))=|\mu|$ by (N4), and $q_*U(a)+K_\circ^\mu=A^\mu$. By Lemma~\ref{rq:lem:dom}, $U((c_j,0))\subseteq H+K_\circ$, so $q_*U(a)\subseteq A^\mu$.

(2) By Lemma~\ref{rq:lem:dom} (column family $((c_0,0))$), $K_\circ\cap H\subseteq K(b_k)$. Let
\[
 y=h+l\in X,\qquad h\in H^\mu,\qquad l\in L^\mu,\qquad k\in\kappa.
\]
Then $p_{k\cdot}h\in H$ and $p_{k\cdot}l\in L\subseteq K_\circ\cap K(b_k)$. If $p_{k\cdot}y\in\widehat C_k$, then, as $p_{k\cdot}l\in K_\circ$, $p_{k\cdot}h=p_{k\cdot}y-p_{k\cdot}l=w+z$ with $w\in H\cap K(b_k)$, $z\in K_\circ$; so
\[
 z=p_{k\cdot}h-w\in H\cap K_\circ\subseteq K(b_k),\qquad p_{k\cdot}h\in K(b_k),\qquad p_{k\cdot}y\in K(b_k).
\]
\[
 p_{k\cdot}y\in K(b_k) \Longrightarrow p_{k\cdot}h\in H\cap K(b_k),\quad p_{k\cdot}y\in\widehat C_k.
\]

(3) Put $\widehat P=\bigcap_kp_{k\cdot}^{-1}\widehat C_k\supseteq K_\circ^\mu$. By (C4), (C3), Lemma~\ref{rq:lem:rel}(2) ($K_\circ^\mu\subseteq\widehat P$), (2) for $X=H^\mu$ and Definition~\ref{rl:def:realrank},
\[
 \operatorname{rel}(A^\mu,A^\mu\cap\widehat P)=\operatorname{rel}(H^\mu+K_\circ^\mu,\widehat P)=\operatorname{rel}(H^\mu,H^\mu\cap\widehat P)=\operatorname{rel}(H^\mu,p^*K(b))=N(b,(c_0,0)^\mu;p),
\]
and $\operatorname{rel}(A^\mu\cap\widehat P,K_\circ^\mu)=\operatorname{rel}(A^\mu,K_\circ^\mu)-\operatorname{rel}(A^\mu,A^\mu\cap\widehat P)$, all terms finite.
\end{proof}

For $X_1,X_2\subseteq H'$ in $\mathcal D(\mu)$ with $\operatorname{rel}(H',X_s)<\infty$, by Lemma~\ref{rq:lem:rel}(3), (R3), (R4),
\begin{equation}\label{dj:eq:comod}
 \operatorname{rel}(H',X_1\cap X_2)+\operatorname{rel}(H',X_1+X_2)=\operatorname{rel}(H',X_1)+\operatorname{rel}(H',X_2),
\end{equation}
since $\operatorname{rel}(H',X_1\cap X_2)=\operatorname{rel}(H',X_1)+\operatorname{rel}(X_1,X_2)$ and $\operatorname{rel}(X_1,X_2)=\operatorname{rel}(X_1+X_2,X_2)=\operatorname{rel}(H',X_2)-\operatorname{rel}(H',X_1+X_2)$.

\emph{Setting for (G2).} Let $N$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws, $\mathcal R=(W,\mathcal D,\operatorname{rel},U,K)$ a realization, and $\mathcal M_N$, $K_0$, $A_0$, $C_x(c,b)$, $F_x$, $\widetilde F$ as in Corollary~\ref{gl:cor:laws} and \S\ref{pa:sss:pa}. Let $I,I'$ be disjoint finite sets and $(A,B,N_P)$ product data for $(N,I,I')$, $A=(C_A,R_A,N_A,\pi^A_c,\pi^A_r,u_A,\tau_A)$, $B=(C_B,R_B,N_B,\pi^B_c,\pi^B_r,u_B,\tau_B)$, $o^A_c=\pi^A_c(0)$, etc.

For $u\in C_A$, $u'\in C_B$, $h\in\R$ write $(u,u';h)=((u,u'),h)$, and likewise for covectors; so in (P1), $(u,h)\cdot(u',h')=(u,u';h+h')$. Let
\[
 \mathcal A_A=\{o^A_c\}\cup\{u_A(x,b)\},\quad\mathcal T_A=\{o^A_r\}\cup\{\tau_A(x,b)\}\qquad(x\in\mathcal C_I,\ \sigma_x>0,\ b\in\R),
\]
and $\mathcal A_B$, $\mathcal T_B$ likewise ($x\in\mathcal C_{I'}$, $\|x\|_{I'}>0$).

\begin{lemma}\label{dj:lem:pd}
\begin{enumerate}
\item One has
\[
 N_A((o^A_r,0),(o^A_c,0))=N_B((o^B_r,0),(o^B_c,0))=N_P((o^A_r,o^B_r;0),(o^A_c,o^B_c;0))=1.
\]
\item $N_P\bigl(((\tau_k,o^B_r;h_k))_k,((u_i,o^B_c;h_i))_i;m\bigr)=N_A\bigl((\tau_k,h_k)_k,(u_i,h_i)_i;m\bigr)$, and likewise for $B$ with $(o^A_r,\cdot\,;\cdot)$, $(o^A_c,\cdot\,;\cdot)$.
\item For $u\in\mathcal A_A$, $u'\in C_B$, $\tau\in\mathcal T_A$, $\tau'\in R_B$: $(u,u')\preceq_{N_P}(o^A_c,u')$ and $(\tau,\tau')\preceq_{N_P}(o^A_r,\tau')$; for $u\in C_A$, $u'\in\mathcal A_B$, $\tau\in R_A$, $\tau'\in\mathcal T_B$: $(u,u')\preceq_{N_P}(u,o^B_c)$ and $(\tau,\tau')\preceq_{N_P}(\tau,o^B_r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Corollary~\ref{rc:cor:ext}(1) for $A$, $N_A((o^A_r,0),(o^A_c,0))=1$; likewise for $B$, and (P1) for one covector and one column gives the product. (2) is (P1) with $\kappa'=\iota'=\{*\}$, $m'=(1)$ and (1). (3) is (P3), and $\preceq_{N_P}$ is reflexive.
\end{proof}

Let $\mathcal R_P=(W_P,\mathcal D_P,\operatorname{rel}_P,U_P,K_P)$ be a realization of $N_P$ (Proposition~\ref{rl:inp:real}), and put
\[
 K_\bullet=K_P((o^A_r,o^B_r;0)),\qquad H_\bullet=U_P((o^A_c,o^B_c;0)),\qquad A_\bullet=H_\bullet+K_\bullet .
\]
By Lemma~\ref{dj:lem:cond}(1) and Lemma~\ref{dj:lem:pd}(1), $\operatorname{rel}_P(A_\bullet,K_\bullet)=1$, so $\mathcal M_\bullet=\mathcal M_{[K_\bullet,A_\bullet]}$ is a filtered space over $\Q$ with $\lambda_\bullet(X/K_\bullet^\mu)=\operatorname{rel}_P(X,K_\bullet^\mu)$ (Proposition~\ref{rq:prop:interval}). By Lemma~\ref{dj:lem:pd}(2) and Lemma~\ref{gl:lem:pull}, $\mathcal R_P$ pulled back along $u\mapsto(u,o^B_c)$, $\tau\mapsto(\tau,o^B_r)$ is a realization of $N_A$, with $K^A=K_\bullet$; for $x\in\mathcal C_I$ let $C^{\bullet A}_x(c,b)$ be its cut $C^A_x(c,b)$ of \S\ref{rc:sss:rc}, the greatest lower bound of $U_P((\pi^A_c(x^{(y)}),o^B_c;c-yb))+K_\bullet$, $y\ge0$.

Likewise $C^{\bullet B}_{x'}(c,b)$ for $x'\in\mathcal C_{I'}$, through $u'\mapsto(o^A_c,u')$, $\tau'\mapsto(o^A_r,\tau')$. Corollary~\ref{rc:cor:ext}(2), (3) give, for $x\in\mathcal C_I$,
\begin{equation}\label{dj:eq:rep}
 C^{\bullet A}_x(0,b)=\begin{cases}U_P((u_A(x,b),o^B_c;0))+K_\bullet=\bigl(H_\bullet\cap K_P((\tau_A(x,b),o^B_r;0))\bigr)+K_\bullet,&\sigma_x>0,\\ A_\bullet\ (b\le0),\qquad K_\bullet=(H_\bullet\cap K_\bullet)+K_\bullet\ (b>0),&\sigma_x=0,\end{cases}
\end{equation}
and, by Corollary~\ref{rc:cor:ext}(2), (3) for $B$ in the same way, for $x'\in\mathcal C_{I'}$,
\[
 C^{\bullet B}_{x'}(0,b)=\begin{cases}U_P((o^A_c,u_B(x',b);0))+K_\bullet=\bigl(H_\bullet\cap K_P((o^A_r,\tau_B(x',b);0))\bigr)+K_\bullet,&\|x'\|_{I'}>0,\\ A_\bullet\ (b\le0),\qquad K_\bullet=(H_\bullet\cap K_\bullet)+K_\bullet\ (b>0),&\|x'\|_{I'}=0.\end{cases}
\]

\begin{lemma}[Two realizations of the summed rank]\label{dj:lem:corr}
Let $\mathcal P=\mathcal C_I\times\mathcal C_{I'}$, $\Sigma(x,x')=x+x'$, and $N_\Sigma(b,a;m)=N(\Sigma b,\Sigma a;m)$ for tags on $\mathcal P$. Then $\mathcal R$ pulled back along $\Sigma$ and $\mathcal R_P$ pulled back along $\pi^A_c\times\pi^B_c$, $\pi^A_r\times\pi^B_r$ are realizations of $N_\Sigma$, and in the sense of Proposition~\ref{rq:prop:agree} for them with $b^\circ=(((0,0),0))$: $K_0\approx K_\bullet$, $A_0\approx A_\bullet$, $C_x(0,b)\approx C^{\bullet A}_x(0,b)$ $(x\in\mathcal C_I)$ and $C_{x'}(0,b)\approx C^{\bullet B}_{x'}(0,b)$ $(x'\in\mathcal C_{I'})$.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{gl:lem:pull} and (P2). For a chain $x$, $(x+0)(t)=x(t)\vee\bot=x(t)$ $(t\le0)$ and $(x+0)(t)=x(t)\wedge\top=x(t)$ $(t>0)$, so $x+0=0+x=x$; and $0\in\mathcal C_I\cap\mathcal C_{I'}$ (Lemma~\ref{md:lem:points}(1)).

The spaces $L$ of $b^\circ$ are $K((0,0))=K_0$ and $K_\bullet$. $K_0\approx K_\bullet$ and $A_0\approx A_\bullet$ are Proposition~\ref{rq:prop:agree}(1) for the data with $\iota=\kappa=\nu=\varnothing$, resp.\ $a=(((0,0),0))$, $\kappa=\varnothing$, $q=m=(1)$.

For $x\in\mathcal C_I$ and $\gamma(y)=(x^{(y)},0)\in\mathcal P$, the cut $\operatorname{Ct}^{b^\circ}_\gamma(0,b)$ is $C_x(0,b)$ in the first realization ($x^{(y)}+0=x^{(y)}$) and $C^{\bullet A}_x(0,b)$ in the second ($\pi^B_c(0)=o^B_c$); Proposition~\ref{rq:prop:cut}(5) applies. Likewise with $\gamma(y)=(0,x'^{(y)})$.
\end{proof}

\emph{Transfer of images and conditions.} Let $\mathcal U_I=\{F_{x,\ge b}:x\in\mathcal C_I,\ b\in\R\}$ (writing $F_{x,\ge b}=(F_x)_{\ge b}$), and $\mathcal U_{I'}$ likewise; for each member choose $(x,b)$ with $U=C_x(0,b)/K_0$, and put $U^\bullet=C^{\bullet A}_x(0,b)/K_\bullet$ (resp.\ $C^{\bullet B}_x(0,b)/K_\bullet$).

By Corollary~\ref{gl:cor:laws}(1) for the chain $0$ ($\|0\|_I=0$) and (C2), $F_{0,\ge b}=W$ for $b\le0$ and $=0$ for $b>0$, so $0,W\in\mathcal U_I\cap\mathcal U_{I'}$. For $S=q(U_1\times\dots\times U_n)\in\operatorname{Im}(\mathcal U_I)$, resp.\ $S=\bigcap_kp_{k\cdot}^{-1}U_k\in\operatorname{Co}(\mathcal U_I)$, and for each such representation $(q,(U_j)_j)$, resp.\ $(p,(U_k)_k)$, of $S$ by the chosen generators, let $S^\bullet$ be the space of $\mathcal M_\bullet$ given by the same formula with the $U_j^\bullet$; likewise for $I'$.

Let $\mathcal U^\bullet_I=\{C^{\bullet A}_x(0,b)/K_\bullet\}$ and $\mathcal U^\bullet_{I'}=\{C^{\bullet B}_{x'}(0,b)/K_\bullet\}$; then $S^\bullet\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U^\bullet_I)$.

\begin{lemma}\label{dj:lem:transfer}
For $S\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U_I)(\mu)$ and $T\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U_{I'})(\mu')$: $\lambda(S)=\lambda_\bullet(S^\bullet)$, $\lambda(T)=\lambda_\bullet(T^\bullet)$ and $\lambda(S\otimes T)=\lambda_\bullet(S^\bullet\otimes T^\bullet)$.
\end{lemma}

\begin{proof}
For $K_0^\mu\subseteq X\subseteq A_0^\mu$ the space $X/K_0^\mu$ of $\mathcal M_N$ has $\lambda(X/K_0^\mu)=\operatorname{rel}(X,K_0^\mu)$, and by Proposition~\ref{rq:prop:interval} the interval operations are $t(X/K_0^\mu)=(tX+K_0^\nu)/K_0^\nu$, $t^{-1}(Y/K_0^\nu)=(A_0^\mu\cap t^{-1}Y)/K_0^\mu$, $+$ and $\cap$. Hence, with $\widehat C_j=C_{x_j}(0,b_j)$ for the chosen generators, the representatives (lifts)
\[
 \widehat S=\sum_jq_{\cdot j}\widehat C_j+K_0^\mu,\qquad\text{resp.}\qquad\widehat S=A_0^\mu\cap\bigcap_kp_{k\cdot}^{-1}\widehat C_k,\qquad \widehat{S\otimes T}=A_0^{\mu\times\mu'}\cap\bigcap_{l}\operatorname{pr}_l^{-1}\widehat S\cap\bigcap_i\operatorname{pr}_i'^{-1}\widehat T,
\]
satisfy $S=\widehat S/K_0^\mu$, $S\otimes T=\widehat{S\otimes T}/K_0^{\mu\times\mu'}$; the same formulas in $\mathcal R_P$ with $C^{\bullet A}$, $C^{\bullet B}$, $A_\bullet$, $K_\bullet$ give lifts of $S^\bullet$, $T^\bullet$, $S^\bullet\otimes T^\bullet$. Here $A_0^\mu=\sum_je_jA_0+K_0^\mu$. The spaces $L$ of $b^\circ$ are $K_0$ and $K_\bullet$ (proof of Lemma~\ref{dj:lem:corr}).

By Lemma~\ref{dj:lem:corr}, $K_0\approx K_\bullet$, $A_0\approx A_\bullet$ and $\widehat C_j\approx\widehat C_j^\bullet$ (the corresponding cut $C^{\bullet A}_{x_j}(0,b_j)$, resp.\ $C^{\bullet B}_{x_j}(0,b_j)$). Proposition~\ref{rq:prop:agree}(2) then gives, step by step:
\[
 \begin{gathered}
 K_0^\nu=0\cdot K_0+K_0^\nu\approx0\cdot K_\bullet+K_\bullet^\nu=K_\bullet^\nu,\qquad e_jA_0+K_0^\mu\approx e_jA_\bullet+K_\bullet^\mu,\\ q_{\cdot j}\widehat C_j+K_0^\mu\approx q_{\cdot j}\widehat C_j^\bullet+K_\bullet^\mu
 \end{gathered}
\]
(images followed by $+L^\nu$); their finite sums, so $A_0^\nu\approx A_\bullet^\nu$ for every finite $\nu$ and $\widehat S\approx\widehat S^\bullet$ for an image; for conditions, starting from $A_0^\mu\approx A_\bullet^\mu$, the iterated intersections $X\cap p_{k\cdot}^{-1}\widehat C_k$, so $\widehat S\approx\widehat S^\bullet$; likewise $\widehat T\approx\widehat T^\bullet$; and, starting from $A_0^{\mu\times\mu'}\approx A_\bullet^{\mu\times\mu'}$, the iterated intersections $X\cap\operatorname{pr}_l^{-1}\widehat S$ and $X\cap\operatorname{pr}_i'^{-1}\widehat T$, so $\widehat{S\otimes T}\approx\widehat{S^\bullet\otimes T^\bullet}$.

Both realizations realize $N_\Sigma$, so Proposition~\ref{rq:prop:agree}(3) with $c=1$ gives
\[
 \lambda(S)=\operatorname{rel}(\widehat S,K_0^\mu)=\operatorname{rel}_P(\widehat S^\bullet,K_\bullet^\mu)=\lambda_\bullet(S^\bullet),
\]
and likewise $\lambda(T)=\lambda_\bullet(T^\bullet)$ and $\lambda(S\otimes T)=\lambda_\bullet(S^\bullet\otimes T^\bullet)$.
\end{proof}

\begin{proposition}[Images and conditions on disjoint supports]\label{dj:prop:basic}
$\lambda_\bullet(S\otimes T)=\lambda_\bullet(S)\lambda_\bullet(T)$ for $S\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U^\bullet_I)(\mu)$ and $T\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U^\bullet_{I'})(\mu')$.
\end{proposition}

\begin{proof}
We work in $\mathcal R_P$ and write $\overline K=K_\bullet^{\mu\times\mu'}$, $\overline H=H_\bullet^{\mu\times\mu'}$, $\overline A=A_\bullet^{\mu\times\mu'}$, $\operatorname{rel}=\operatorname{rel}_P$, and apply Lemma~\ref{dj:lem:cond} to $N_P$, $\mathcal R_P$, $c_0=(o^A_c,o^B_c)$, $r_0=(o^A_r,o^B_r)$ (Lemma~\ref{dj:lem:pd}(1)); then $K_\circ=K_\bullet$, $H=H_\bullet$, $A=A_\bullet$.

\emph{Representations.} By \eqref{dj:eq:rep}, an image $S=q(U_1^\bullet\times\dots\times U_n^\bullet)$ has the lift $\widehat S=q_*U_P(a)+K_\bullet^\mu$ with $a_j=(u_j,o^B_c;0)$, $u_j\in\mathcal A_A$, after replacing $q_{\cdot j}$ by $0$ where $U_j^\bullet=0$ ($u_j=o^A_c$ there and where $\sigma_{x_j}=0$, $b_j\le0$, for the chosen generator $(x_j,b_j)$ of $U_j$).

A space of conditions $S=\bigcap_kp_{k\cdot}^{-1}U_k^\bullet$ has the lift $\widehat S=A_\bullet^\mu\cap\bigcap_kp_{k\cdot}^{-1}\widehat C_k$ with $\widehat C_k=(H_\bullet\cap K_P(b_k))+K_\bullet$, $b_k=(\tau_k,o^B_r;0)$, $\tau_k\in\mathcal T_A$, after replacing $p_{k\cdot}$ by $0$ (and $\tau_k$ by $o^A_r$) where $U_k^\bullet=W$.

Likewise for $T$ with $a'_j=(o^A_c,u'_j;0)$, $u'_j\in\mathcal A_B$, and $b'_k=(o^A_r,\tau'_k;0)$, $\tau'_k\in\mathcal T_B$. By Lemma~\ref{dj:lem:pd}(3) all these tags are dominated by $c_0$, resp.\ $r_0$. Put
\[
 \begin{gathered}
 \ell=N_A((o^A_r,0)^\mu,(u_j,0)_j;q),\quad \alpha=N_A((\tau_k,0)_k,(o^A_c,0)^\mu;p),\\ \ell'=N_B((o^B_r,0)^{\mu'},(u'_j,0)_j;q'),\quad \beta=N_B((\tau'_k,0)_k,(o^B_c,0)^{\mu'};p').
 \end{gathered}
\]
By Lemmas~\ref{dj:lem:cond}(1), (3) and~\ref{dj:lem:pd}(2), $\lambda_\bullet(S)=\ell$ for an image and $\lambda_\bullet(S)=|\mu|-\alpha$ for conditions, and $\lambda_\bullet(T)=\ell'$, resp.\ $|\mu'|-\beta$. The lift of $S\otimes T$ is $\overline A\cap\bigcap_l\operatorname{pr}_l^{-1}\widehat S\cap\bigcap_i\operatorname{pr}_i'^{-1}\widehat T$.

For an image, $\bigcap_l\operatorname{pr}_l^{-1}\widehat S=X_A+\overline K$ with $X_A=(q\otimes1_{\mu'})_*U_P((a_j)_{(j,l)})$ (an array lies in it iff each column lies in $\widehat S$), and $X_A+\overline K\subseteq\overline A$; for conditions, $\overline A\cap\bigcap_l\operatorname{pr}_l^{-1}\widehat S=\overline A\cap\bigcap_{k,l}(p_{k\cdot}\otimes e_l^{\mathsf T})^{-1}\widehat C_k$.

Likewise $X_B=(1_\mu\otimes q')_*U_P((a'_j)_{(i,j)})$ and $(e_i^{\mathsf T}\otimes p'_{k\cdot})^{-1}\widehat C'_k$. All values of $N_P$ below are computed by (P1), (N4), (N5) and Lemma~\ref{dj:lem:pd}(1); e.g.\ $N_B((o^B_r,0)^{\mu'},(o^B_c,0)^{\mu'};1_{\mu'})=|\mu'|$. Let $E=e^h$, $h\ge0$.

\emph{Images, images.} The lift of $S\otimes T$ is $(X_A+\overline K)\cap(X_B+\overline K)$. With $X_A(h)$, $X_B(h)$ formed with all heights $h$ and $J=\operatorname{rel}(X_A+X_B,\overline K)$, (N5) gives $\operatorname{rel}(X_A(h)+X_B(h),\overline K)=EJ$, and by \eqref{la:eq:mod}
\begin{equation}\label{dj:eq:ii}
 \lambda_\bullet(S\otimes T)=\operatorname{rel}(X_A+\overline K,\overline K)+\operatorname{rel}(X_B+\overline K,\overline K)-J=\ell|\mu'|+\ell'|\mu|-J .
\end{equation}
Let $D(h)=(q\otimes q')_*U_P((u_j,u'_{j'};h)_{(j,j')})$, so $\operatorname{rel}(D(h)+\overline K,\overline K)=E\ell\ell'$. By Lemma~\ref{dj:lem:pd}(3) and Lemma~\ref{rq:lem:dom}, $U_P((u_j,u'_{j'};h))\subseteq U_P((u_j,o^B_c;h))+K_\bullet$, and $(q_{\cdot j}\otimes q'_{\cdot j'})w=\sum_lq'_{lj'}(q_{\cdot j}\otimes e_l)w$; so $D(h)\subseteq X_A(h)+\overline K$.

Symmetrically, as $u_j\in\mathcal A_A$, Lemma~\ref{dj:lem:pd}(3) and Lemma~\ref{rq:lem:dom} give $U_P((u_j,u'_{j'};h))\subseteq U_P((o^A_c,u'_{j'};h))+K_\bullet$, and $(q_{\cdot j}\otimes q'_{\cdot j'})w=\sum_lq_{lj}(e_l\otimes q'_{\cdot j'})w$, where $e_l\otimes q'_{\cdot j'}$ is the column $(l,j')$ of $1_\mu\otimes q'$; so $D(h)\subseteq X_B(h)+\overline K$.

At $h=0$ this gives $\lambda_\bullet(S\otimes T)\ge\ell\ell'$, i.e.\ $J\le\ell|\mu'|+\ell'|\mu|-\ell\ell'$. Conversely, let $Z=X_A(h)+X_B(h)+\overline H+\overline K$ and $Y=D(2h)+Z$. $Y$ is the image of $[q\,|\,1_\mu]\otimes[q'\,|\,1_{\mu'}]$ on the columns $(u_j,u'_{j'};2h)$, $(u_j,o^B_c;h)$, $(o^A_c,u'_{j'};h)$, $(o^A_c,o^B_c;0)$, plus $\overline K$; by (P1) and (E4) for $A$ and for $B$,
\[
 \operatorname{rel}(Y,\overline K)=\bigl((E-1)\ell+|\mu|\bigr)\bigl((E-1)\ell'+|\mu'|\bigr).
\]
As $D(h)\subseteq D(2h)$ and $D(h)\subseteq Z$, $(D(2h)+\overline K)\cap Z\supseteq D(h)+\overline K$; and $\operatorname{rel}(Z,\overline K)\le EJ+|\mu||\mu'|$ (Lemma~\ref{rq:lem:rel}(5), Lemma~\ref{dj:lem:cond}(1)). By \eqref{la:eq:mod},
\[
 \bigl((E-1)\ell+|\mu|\bigr)\bigl((E-1)\ell'+|\mu'|\bigr)\le E^2\ell\ell'+EJ+|\mu||\mu'|-E\ell\ell',
\]
i.e.\ $(E-1)(\ell|\mu'|+\ell'|\mu|-\ell\ell')\le EJ$. Dividing by $E$ and letting $h\to\infty$, $J\ge\ell|\mu'|+\ell'|\mu|-\ell\ell'$. By \eqref{dj:eq:ii}, $\lambda_\bullet(S\otimes T)=\ell\ell'$.

\emph{Conditions, conditions.} Let $P=[\begin{smallmatrix}p\otimes1_{\mu'}\\1_\mu\otimes p'\end{smallmatrix}]$ with the covectors $(b_k)_{(k,l)}\sqcup(b'_k)_{(i,k)}$. By Lemma~\ref{dj:lem:cond}(3) on the index set $\mu\times\mu'$, $\lambda_\bullet(S\otimes T)=|\mu||\mu'|-J'$ with $J'=N_P(\text{covectors},(o^A_c,o^B_c;0)^{\mu\times\mu'};P)=\operatorname{rel}(\overline H,Q_A\cap Q_B)$, where $Q_A(t)=(p\otimes1)^*K_P((b_k-t)_{(k,l)})$, $Q_B(t)=(1\otimes p')^*K_P((b'_k-t)_{(i,k)})$, $Q_A=Q_A(0)$, $Q_B=Q_B(0)$, and $Q_D(t)=(p\otimes p')^*K_P(((\tau_k,\tau'_{k'};-t))_{(k,k')})$.

Then $\operatorname{rel}(\overline H,Q_A)=\alpha|\mu'|$, $\operatorname{rel}(\overline H,Q_B)=\beta|\mu|$, $\operatorname{rel}(\overline H,Q_D(t))=E\alpha\beta$ for $t=h$, and $\operatorname{rel}(\overline H,Q_A(h)\cap Q_B(h))=EJ'$.

For $y\in\overline H\cap Q_B(t)$, $(p_{k\cdot}\otimes p'_{k'\cdot})y=\sum_ip_{ki}(e_i^{\mathsf T}\otimes p'_{k'\cdot})y\in K_P((o^A_r,\tau'_{k'};-t))\cap H_\bullet\subseteq K_P((\tau_k,\tau'_{k'};-t))$ by Lemma~\ref{dj:lem:pd}(3) and Lemma~\ref{rq:lem:dom}; so $\overline H\cap Q_B(t)\subseteq Q_D(t)$.

For $y\in\overline H\cap Q_A(t)$, $(p_{k\cdot}\otimes p'_{k'\cdot})y=\sum_lp'_{k'l}(p_{k\cdot}\otimes e_l^{\mathsf T})y\in K_P((\tau_k,o^B_r;-t))\cap H_\bullet\subseteq K_P((\tau_k,\tau'_{k'};-t))$, again by Lemma~\ref{dj:lem:pd}(3) ($\tau'_{k'}\in\mathcal T_B$) and Lemma~\ref{rq:lem:dom}; so $\overline H\cap Q_A(t)\subseteq Q_D(t)$.

By \eqref{dj:eq:comod} for $H'=\overline H$, $X_1=\overline H\cap Q_A$, $X_2=\overline H\cap Q_B$ and (R2), $J'=\alpha|\mu'|+\beta|\mu|-\operatorname{rel}(\overline H,X_1+X_2)\le\alpha|\mu'|+\beta|\mu|-\alpha\beta$. Conversely, by (P1) and (E5) for $A$ and for $B$, the covectors $(\tau_k,\tau'_{k'};-2h)$, $(b_k-h)$, $(b'_k-h)$, $(o^A_r,o^B_r;0)$ and the matrix $[\begin{smallmatrix}p\\1_\mu\end{smallmatrix}]\otimes[\begin{smallmatrix}p'\\1_{\mu'}\end{smallmatrix}]$ give
\[
 \operatorname{rel}\bigl(\overline H,Q_D(2h)\cap Q_A(h)\cap Q_B(h)\cap\overline K\bigr)=\bigl((E-1)\alpha+|\mu|\bigr)\bigl((E-1)\beta+|\mu'|\bigr).
\]
Let
\[
 X_1=\overline H\cap Q_D(2h),\qquad X_2=\overline H\cap Q_A(h)\cap Q_B(h)\cap\overline K.
\]
As $K_P$ is monotone, $Q_D(2h)\subseteq Q_D(h)$, so $X_1+X_2\subseteq\overline H\cap Q_D(h)$; $\operatorname{rel}(\overline H,X_1)=E^2\alpha\beta$ and $\operatorname{rel}(\overline H,X_2)\le EJ'+|\mu||\mu'|$ (Lemma~\ref{rq:lem:rel}(5)). By \eqref{dj:eq:comod},
\[
 \bigl((E-1)\alpha+|\mu|\bigr)\bigl((E-1)\beta+|\mu'|\bigr)\le E^2\alpha\beta+EJ'+|\mu||\mu'|-E\alpha\beta,
\]
i.e.\ $(E-1)(\alpha|\mu'|+\beta|\mu|-\alpha\beta)\le EJ'$, since $(E-1)^2-E^2+E=1-E$. Dividing by $E$ and letting $h\to\infty$, $J'\ge\alpha|\mu'|+\beta|\mu|-\alpha\beta$, and
\[
 \lambda_\bullet(S\otimes T)=|\mu||\mu'|-\alpha|\mu'|-\beta|\mu|+\alpha\beta=(|\mu|-\alpha)(|\mu'|-\beta).
\]

\emph{Image, conditions.} The lift of $S\otimes T$ is $(X_A+\overline K)\cap\widehat P$ with
\[
 \widehat P=\bigcap_{i,k}(e_i^{\mathsf T}\otimes p'_{k\cdot})^{-1}\widehat C'_k\supseteq\overline K.
\]
Let $L=K_\bullet\cap\bigcap_kK_P(b'_k)$. By Lemma~\ref{dj:lem:pd}(3) and Lemma~\ref{rq:lem:dom}, $U_P(a_j)\subseteq H_\bullet+L$, so $X_A\subseteq\overline H+L^{\mu\times\mu'}$. By (C4), (C3), Lemma~\ref{rq:lem:rel}(2) and Lemma~\ref{dj:lem:cond}(2),
\[
 \begin{aligned}
 \operatorname{rel}\bigl(X_A+\overline K,(X_A+\overline K)\cap\widehat P\bigr)&=\operatorname{rel}(X_A,X_A\cap\widehat P)=\operatorname{rel}\bigl(X_A,(1_\mu\otimes p')^*K_P((b'_k)_{(i,k)})\bigr)\\
 &=N_P\bigl((b'_k)_{(i,k)},(a_j)_{(j,l)};q\otimes p'\bigr)=\ell\beta,
 \end{aligned}
\]
since $(1_\mu\otimes p')(q\otimes1_{\mu'})=q\otimes p'$ and (P1) applies to the covectors $(o^A_r,0)\cdot(\tau'_k,0)$ and columns $(u_j,0)\cdot(o^B_c,0)$. Hence
\[
 \lambda_\bullet(S\otimes T)=\ell|\mu'|-\ell\beta=\lambda_\bullet(S)\lambda_\bullet(T).
\]

\emph{Conditions, image.} Let $S$ be a space of conditions and $T$ an image. The lift of $S\otimes T$ is $(X_B+\overline K)\cap\widehat P_A$ with
\[
 \widehat P_A=\bigcap_{k,l}(p_{k\cdot}\otimes e_l^{\mathsf T})^{-1}\widehat C_k\supseteq\overline K.
\]
Let $L'=K_\bullet\cap\bigcap_kK_P(b_k)$. By Lemma~\ref{dj:lem:pd}(3) and Lemma~\ref{rq:lem:dom}, $U_P(a'_j)\subseteq H_\bullet+L'$, so $X_B\subseteq\overline H+L'^{\mu\times\mu'}$. By (C4), (C3), Lemma~\ref{rq:lem:rel}(2) and Lemma~\ref{dj:lem:cond}(2),
\[
 \begin{aligned}
 \operatorname{rel}\bigl(X_B+\overline K,(X_B+\overline K)\cap\widehat P_A\bigr)&=\operatorname{rel}(X_B,X_B\cap\widehat P_A)=\operatorname{rel}\bigl(X_B,(p\otimes1_{\mu'})^*K_P((b_k)_{(k,l)})\bigr)\\
 &=N_P\bigl((b_k)_{(k,l)},(a'_j)_{(i,j)};p\otimes q'\bigr)=\alpha\ell',
 \end{aligned}
\]
since $(p\otimes1_{\mu'})(1_\mu\otimes q')=p\otimes q'$ and (P1) applies to the covectors $(\tau_k,0)\cdot(o^B_r,0)$ and columns $(o^A_c,0)\cdot(u'_j,0)$. As $\operatorname{rel}(X_B+\overline K,\overline K)=\ell'|\mu|$ (proof of \eqref{dj:eq:ii}),
\[
 \lambda_\bullet(S\otimes T)=\ell'|\mu|-\alpha\ell'=(|\mu|-\alpha)\ell'=\lambda_\bullet(S)\lambda_\bullet(T).
\]
\end{proof}

\begin{proposition}[Part (G2)]\label{dj:prop:G2}
Let $N$ be a tagged rank on $(\mathcal C_1,\mathcal C_1)$ which satisfies the laws, $\mathcal R$ a realization of $N$, and $\mathcal M_N$, $\widetilde F$ as in Corollary~\ref{gl:cor:laws}. If there are product data for $(N,I,I')$ for all finite disjoint $I,I'\subset\N$, then $\widetilde F$ satisfies (PM4) of Definition~\ref{md:def:premodel}. In particular (G2) of Proposition~\ref{rl:inp:gauss} holds.
\end{proposition}

\begin{proof}
Let $I,I'$ be finite and disjoint, and fix product data. The family generated by the steps $\widetilde F(x)_b$ of chains $x$ depending on $I$ is $\mathrm{St}(\mathcal U_I)$ ($0,W\in\mathcal U_I$), and likewise for $I'$. By Lemma~\ref{dj:lem:red} it suffices to prove $\lambda(S\otimes T)=\lambda(S)\lambda(T)$ for $S\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U_I)$ and $T\in(\operatorname{Im}\cup\operatorname{Co})(\mathcal U_{I'})$; by Lemma~\ref{dj:lem:transfer} this is $\lambda_\bullet(S^\bullet\otimes T^\bullet)=\lambda_\bullet(S^\bullet)\lambda_\bullet(T^\bullet)$, which is Proposition~\ref{dj:prop:basic}.
\end{proof}


\subsection{Two lists at a separation}\label{dm:sss:dm}
We collect the calculus of single values of planar lists (Definition~\ref{gp:def:plist}) used for the estimates of covector lists in \S\ref{om:sss:om}: the value $B_s(\mu,\lambda)$ of a target list $\mu$ against a column list $\lambda$ at the separation $s$ (Definition~\ref{dm:def:sep}), its relation to the values $\mathcal L$, the base list and the self-value, its behaviour under dilation, its convexity in the separation and in the dilation of the column list, and the domination of a target list by a word at the origin (Lemma~\ref{dm:lem:sep}); and the replacement of a dilated chain list by the chain list of the dilated chain (Lemma~\ref{dm:lem:red}).

The products of lists, the transport of an index and the replacement of a list of nonpositive self-value inside a matrix are Lemma~\ref{gp:lem:prodlaw}, \eqref{gp:eq:transp} and Lemma~\ref{gp:lem:sub}; the limits of values of an enlarged family of lists are Proposition~\ref{gp:prop:limit}. We use the notation of \S\ref{pm:sss:notation}, the calculus of tensor valuations of \S\S\ref{pt:sss:tensor}--\ref{pt:sss:flat} and the regularized values of Lemma~\ref{lc:lem:reg}. In \cite{abcQ} this is \S48.3.

Throughout, $F$ is a flat and $A$ a finite nonempty set; $\Lambda=\log|A|$. For a nonzero tensor $T$ on the legs $V$ with positions $y$ and weights constant on each leg, $\operatorname{wt}(v,\cdot)\equiv w_v$,
\begin{equation}\label{dm:eq:const}
 \mathcal W_F(T,\operatorname{wt};y)=F(T;y)+\sum_{v\in V}w_v .
\end{equation}
Indeed, the weights factor through the constant maps $c_v:X_v\to\{*\}$; the only coarse type of length $n$ is $T^{(n,\tau)}_c=T^{\otimes n}$, so $P^c_n=F(T;y)+\sum_vw_v$ by Lemma~\ref{pt:lem:basic}(c), and Lemma~\ref{lc:lem:reg}(b) gives \eqref{dm:eq:const}. In particular $\mathcal W_F(T,0;y)=F(T;y)$, and Lemma~\ref{rl:lem:group} gives $F(T_\pi;\bar y)=F(T;\bar y\circ\pi)$ for a grouping $T_\pi$.

\begin{definition}\label{dm:def:sep}
Let $\mu$, $\lambda$ be planar lists on $A$ and $s\in\R$. The tensor $T_s(\mu,\lambda)$ has the legs $(\mathrm c,l)$ $(l\in L_\lambda)$ and $(\mathrm r,l)$ $(l\in L_\mu)$, the alphabets $X_l$, the positions
\[
 (\mathrm c,l)\mapsto y^\lambda_l,\qquad(\mathrm r,l)\mapsto(0,s)+y^\mu_l,
\]
and the entries
\[
 T_s(\mu,\lambda)(z)=\sum_{\omega\in A}T_\lambda\bigl(\omega,z_{(\mathrm c,\cdot)}\bigr)\,T_\mu\bigl(\omega,z_{(\mathrm r,\cdot)}\bigr).
\]
Put $B_s(\mu,\lambda)=F(T_s(\mu,\lambda))-c(\mu)-c(\lambda)-s\Lambda$ if $T_s(\mu,\lambda)\ne0$, and $B_s(\mu,\lambda)=-\infty$ otherwise; here and below $F(T_s(\mu,\lambda))$ is the value at the positions above.
\end{definition}

The entries of $T_s(\mu,\lambda)$ do not depend on $s$ and do not change if $\mu$ or $\lambda$ is replaced by a dilation $\mu^{[t]}$, $\lambda^{[t]}$ (the dilation defined before Lemma~\ref{ex2:lem:refl}); so the condition $T_s(\mu,\lambda)\ne0$ does not depend on $s$ and on dilations. We write $e^{-\infty}=0$.

\begin{lemma}\label{dm:lem:sep}
Let $\mu,\lambda$ be planar lists on $A$.
\begin{enumerate}
\item[(a)] For $h,h'\in\R$, $\mathcal L((\mu,h'),(\lambda,h);(1))=e^{h-h'+B_1(\mu,\lambda)}$.
\item[(b)] $T_s(\beta_A,\lambda)\ne0$ if and only if $T_\lambda\ne0$, and then $B_0(\beta_A,\lambda)=B_0(\lambda,\beta_A)=s_F(\lambda)$. For $s\ge0$, $B_s(\beta_A,\beta_A)=0$.
\item[(c)] If $F$ is homogeneous and $t\ge0$, then $B_{ts}(\mu^{[t]},\lambda^{[t]})=t\,B_s(\mu,\lambda)$ $(s\in\R)$, with $t\cdot(-\infty)=-\infty$ (both sides are $-\infty$ if $T_s(\mu,\lambda)=0$).
\item[(d)] If $T_0(\mu,\lambda)\ne0$, $\theta\in[0,1]$, $s,s'\in\R$ and $a,a'\ge0$, then, with $s_\theta=(1-\theta)s+\theta s'$ and $a_\theta=(1-\theta)a+\theta a'$,
\[
 B_{s_\theta}\bigl(\mu,\lambda^{[a_\theta]}\bigr)\le(1-\theta)\,B_s\bigl(\mu,\lambda^{[a]}\bigr)+\theta\,B_{s'}\bigl(\mu,\lambda^{[a']}\bigr).
\]
\item[(e)] If $T_\mu\ne0$, then $B_s(\mu,\lambda)\le B_s(\beta_A,\lambda)+s_F(\mu)$ for $s\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $T=T((\mu,h'),(\lambda,h);(1))$. Its legs $o$, $o'$ have one letter, every other leg belongs to the list $\lambda$ or $\mu$, and the factor $T_\lambda(\omega,\cdot)T_\mu(\omega,\cdot)$ vanishes if a letter is $\varnothing$.

So the restriction to the alphabets $X_l$ at the legs $(1,l)$, $(1,l)'$ is a relabelling of $T$ (inclusion and restriction matrices) preserving the weights, and it is the trivial extension of $T_1(\mu,\lambda)$ to $\{o,o'\}$, with the positions of Definition~\ref{dm:def:sep} for $s=1$.

The weights are constant on each leg: $h-c(\lambda)$ at $o$, $-h'-c(\mu)$ at $o'$, $0$ elsewhere. If $T_1(\mu,\lambda)=0$ then $T=0$ and both sides vanish. Otherwise Lemma~\ref{lc:lem:reg}(c), \eqref{dm:eq:const} and Lemma~\ref{pt:lem:basic}(d) give
\[
 \log\mathcal L\bigl((\mu,h'),(\lambda,h);(1)\bigr)=F(T_1(\mu,\lambda))+h-c(\lambda)-h'-c(\mu)-\Lambda=h-h'+B_1(\mu,\lambda).
\]

(b) The base list has one leg $*$ at $0$ with $T_{\beta_A}(\omega,z)=\mathbf 1[z_*=\omega]$ and $c(\beta_A)=0$. Hence
\[
 T_s(\beta_A,\lambda)(z)=T_\lambda\bigl(z_{(\mathrm r,*)},z_{(\mathrm c,\cdot)}\bigr),\qquad T_s(\lambda,\beta_A)(z)=T_\lambda\bigl(z_{(\mathrm c,*)},z_{(\mathrm r,\cdot)}\bigr),
\]
i.e.\ both are $Y_\lambda$ up to the names of the legs, with the leg of $A$ at $(0,s)$, resp.\ $0$, and the legs of $\lambda$ at $y^\lambda_l$, resp.\ $(0,s)+y^\lambda_l$. For $s=0$ the positions are those of $Y_\lambda$, and \eqref{dm:eq:const} gives
\[
 F(T_0(\beta_A,\lambda))=F(T_0(\lambda,\beta_A))=\mathcal W_F(Y_\lambda,0),
\]
so both values are $\mathcal W_F(Y_\lambda,0)-c(\lambda)=s_F(\lambda)$.

Further $T_s(\beta_A,\beta_A)=\mathrm{Eq}_A$ on two legs at $0$ and $(0,s)$, so by \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag}, $B_s(\beta_A,\beta_A)=|s|\Lambda-s\Lambda=0$ for $s\ge0$.

(c) $T_{ts}(\mu^{[t]},\lambda^{[t]})$ is the tensor $T_s(\mu,\lambda)$ with all positions multiplied by $t$, so its value is $t\,F(T_s(\mu,\lambda))$ by homogeneity; and $c(\mu^{[t]})+c(\lambda^{[t]})+ts\Lambda=t(c(\mu)+c(\lambda)+s\Lambda)$.

(d) $T_s(\mu,\lambda^{[a]})$ is the tensor $T_0(\mu,\lambda)$ with the positions $(\mathrm c,l)\mapsto a\,y^\lambda_l$, $(\mathrm r,l)\mapsto(0,s)+y^\mu_l$, which are affine in $(s,a)$; the positions for $(s_\theta,a_\theta)$ are the convex combination of those for $(s,a)$ and $(s',a')$. By Lemma~\ref{pt:lem:flatconv}, $F$ of this tensor is a convex function of $(s,a)$, and $c(\mu)+c(\lambda^{[a]})+s\Lambda=c(\mu)+a\,c(\lambda)+s\Lambda$ is affine.

(e) We may assume $T_s(\mu,\lambda)\ne0$; then $T_\lambda\ne0$. Let $Y'$ be $Y_\mu$ with the legs $*'$, $(\mathrm r',l)$ $(l\in L_\mu)$ at the positions $(0,s)$, $(0,s)+y^\mu_l$; by Lemma~\ref{pt:lem:flatconv} and \eqref{dm:eq:const},
\[
 F(Y')=\mathcal W_F(Y_\mu,0)=s_F(\mu)+c(\mu).
\]
Let $Q=T_s(\beta_A,\lambda)\boxtimes Y'$, on the legs $(\mathrm c,l)$, $(\mathrm r,*)$, $*'$, $(\mathrm r',l)$; by (b) and Lemma~\ref{pt:lem:basic}(d), $F(Q)=F(T_s(\beta_A,\lambda))+s_F(\mu)+c(\mu)$.

Group the legs $(\mathrm r,*)$ and $*'$, both at $(0,s)$, to one leg $g$ with the alphabet $A\times A$, and apply at $g$ the matrix $\mathbf 1[\omega=\omega']\in\Z^{\{*\}\times(A\times A)}$ and the identity at the other legs. The result is
\[
 \sum_{\omega\in A}T_\lambda\bigl(\omega,z_{(\mathrm c,\cdot)}\bigr)T_\mu\bigl(\omega,z_{(\mathrm r',\cdot)}\bigr),
\]
the trivial extension of $T_s(\mu,\lambda)$ (legs $(\mathrm r',l)$ renamed $(\mathrm r,l)$, same positions) to the leg $g$. By the grouping rule after \eqref{dm:eq:const}, Lemma~\ref{pt:lem:basic}(b),(d),
\[
 F(T_s(\mu,\lambda))\le F(Q)=F(T_s(\beta_A,\lambda))+s_F(\mu)+c(\mu).
\]
Subtract $c(\mu)+c(\lambda)+s\Lambda$ and use $c(\beta_A)=0$.
\end{proof}

\begin{lemma}\label{dm:lem:red}
\begin{enumerate}
\item[(a)] Let $\lambda$ be a planar list on $A$, $*\in L_\lambda$ a leg with $y^\lambda_*=0$, $L_0$ a finite set and $g_l:X_*\to X_l$ $(l\in L_0)$ maps to finite sets. Let $\lambda'$ have the legs $L_\lambda\sqcup L_0$, the alphabets and positions of $\lambda$ on $L_\lambda$, the alphabets $X_l$ and the positions $0$ on $L_0$, the centering $c(\lambda)$ and the entries
\[
 T_{\lambda'}(\omega,z,w)=T_\lambda(\omega,z)\prod_{l\in L_0}\mathbf 1\bigl[w_l=g_l(z_*)\bigr].
\]
Then every value $\mathcal L(b,a;m)$ is unchanged if a list $\lambda$ in one tag of $b$ or $a$ is replaced by $\lambda'$, and $B_s(\mu,\lambda')=B_s(\mu,\lambda)$, $B_s(\lambda',\mu)=B_s(\lambda,\mu)$ $(s\in\R)$ for every planar list $\mu$ on $A$.
\item[(b)] Let $I\subset\N$ be finite, $j\ge|I|$, $x$ a chain depending on $I$ and $y\ge0$. Then (a) holds for the planar lists $\lambda^{I,j}(x^{(y)})$ and $\lambda^{I,j}(x)^{[y]}$ in place of $\lambda$ and $\lambda'$. In particular $B_s(\mu,\lambda^{I,j}(x)^{[0]})=B_s(\mu,\beta_{A_j})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In $T(b,a;m)$, resp.\ $T(b',a';m)$ (with $\lambda'$ in place of $\lambda$ in the tag with the index $i$), the legs $(i,*)$ and $(i,l)$ $(l\in L_0)$ have the same position ($0$ for a column, $(0,1)$ for a covector); group them (Lemma~\ref{rl:lem:group}). On the alphabet of $(i,*)$ let $\varphi(x)=(x,(g_l(x))_{l\in L_0})$ for $x\in X_*$ and $\varphi(\varnothing)=(\varnothing,(\varnothing)_{l})$.

The $0/1$ matrix $\mathbf 1[x'=\varphi(x)]$ at the grouped leg (identity elsewhere) maps $T(b,a;m)$ to $T(b',a';m)$, as $T_{\lambda'}(\omega,z,w)=T_\lambda(\omega,z)\mathbf 1[w=g(z_*)]$ and a letter $\varnothing$ at $(i,*)$ forces the letters $\varnothing$ at all legs of the tag $i$ on the support; the projection to the first component maps $T(b',a';m)$ back to $T(b,a;m)$.

The weights live on $o,o'$ and agree, since $c(\lambda')=c(\lambda)$. By Lemma~\ref{lc:lem:reg}(c) both regularized values agree, and $T(b,a;m)=0$ if and only if $T(b',a';m)=0$. The same matrices at the grouped legs $(\mathrm c,*)$, $(\mathrm c,l)$ $(l\in L_0)$, resp.\ $(\mathrm r,*)$, $(\mathrm r,l)$, give $F(T_s(\mu,\lambda'))=F(T_s(\mu,\lambda))$, resp.\ $F(T_s(\lambda',\mu))=F(T_s(\lambda,\mu))$, by the grouping rule and Lemma~\ref{pt:lem:basic}(b).

(b) For $y>0$, $x^{(y)}=yx$ with $(yx)(t)=x(t/y)$, so $E(yx)=yE(x)$, $(yx)(ye)=x(e)$ and, substituting $t=yt'$ in the integral defining $c_j$, $c_j(yx)=y\,c_j(x)$. Hence $\lambda^{I,j}(x^{(y)})$ is $\lambda^{I,j}(x)^{[y]}$ up to the names $e\leftrightarrow ye$ of the legs: the positions $(\alpha_jye,0)=y(\alpha_je,0)$, the alphabets, the entries $\mathbf 1[z_*=\omega]\prod_e\mathbf 1[z_e=x(e)(\omega)]$ and the centering $y\,c_j(x)$ agree; renaming legs does not change any value.

For $y=0$, $x^{(0)}=0$, $E(0)=\varnothing$ and $c_j(0)=0$, so $\lambda^{I,j}(0)=\beta_{A_j}$, while $\lambda^{I,j}(x)^{[0]}$ has the legs $\{*\}\sqcup E(x)$, all at $0$, the centering $0$ and the entries
\[
 \mathbf 1[z_*=\omega]\prod_{e\in E(x)}\mathbf 1\bigl[z_e=x(e)(\omega)\bigr]=\mathbf 1[z_*=\omega]\prod_{e\in E(x)}\mathbf 1\bigl[z_e=x(e)(z_*)\bigr];
\]
this is $\lambda'$ of (a) for $\lambda=\beta_{A_j}$, $L_0=E(x)$ and $g_e=x(e)(\cdot)$.
\end{proof}


\subsection{The covector with one missing word}\label{om:sss:om}
We prove the upper and the lower estimate for the covector lists of Definition~\ref{ex2:def:cov} under the Gaussian limits of single values of chain lists (Proposition~\ref{om:prop:core}; these are the estimates (I1), (I2) used in the proof of Proposition~\ref{gp:inp:ext}). The tensor of a list with one missing word against a column list (Definition~\ref{om:def:sym}) satisfies six rules: the value at the separation of the missing word, moving the index, the index at the tuple, the copy of the index, the lower bound by $\widehat H_n$ of the dilated list, and convexity (Lemma~\ref{om:lem:sym}(a)--(f)).

They give finite estimates for the target list with one missing word in terms of the value of one covector against $n+1$ columns with one missing word each (Proposition~\ref{om:prop:fin}). The limit of the latter value is bounded below through the product law and the two-column values (Lemmas~\ref{om:lem:conc}, \ref{om:lem:alg} and~\ref{om:lem:H}); this gives the limits of the two single values of the covector list (Lemma~\ref{om:lem:lohi}), and convexity in the separation and in the dilation gives Proposition~\ref{om:prop:core}.

We use the planar lists and values $\mathcal L$ of Definition~\ref{gp:def:plist}, Proposition~\ref{gp:prop:limit}, Lemma~\ref{gp:lem:prodlaw}, the lists $M_n(\gamma;\delta,h)$ and $\kappa^F_{x,b}(\varepsilon,\Xi,j)$ of Definition~\ref{ex2:def:cov} with Lemma~\ref{ex2:lem:cov}, and the values $B_s$ of \S\ref{dm:sss:dm}. In \cite{abcQ} this is \S\S48.4--48.6.

\emph{Main statement.} Recall $\Phi(\sigma,b)=\Pr(b\le\sigma Z)$, $\alpha_j=\sqrt{2/2^j}$ and $\sigma_x=\|x\|_I$ (\S\ref{rl:sss:real}); for $s\ge0$ and $\beta\in\R$ put $M(s,\beta)=\mathbb E\,e^{\max(sZ+\beta,0)}$.

\begin{proposition}[Estimates for covector lists]\label{om:prop:core}
Let $F$ be a homogeneous flat, $I\subset\N$ finite and $x$ a chain depending on $I$ with $\sigma_x>0$ such that for all $y\ge0$ and $\beta\in\R$
\begin{equation}\label{om:eq:G}
 \begin{gathered}
 \text{(G1)}\quad \lim_{j\to\mathcal U}\mathcal L\bigl((\beta_{A_j},0),(\lambda^{I,j}(x^{(y)}),0);(1)\bigr)=e^{y^2\sigma_x^2/2},\\
 \text{(G2)}\quad \lim_{j\to\mathcal U}\mathcal L\bigl((\beta_{A_j},0),\bigl((\lambda^{I,j}(x^{(y)}),\beta),(\beta_{A_j},0)\bigr);(1\ 1)\bigr)=M(y\sigma_x,\beta).
 \end{gathered}
\end{equation}
Let $b\in\R$, $\varepsilon,\delta\in(0,1]$ and $\kappa_{\Xi,j}=\kappa^F_{x,b}(\varepsilon,\Xi,j)^{[\delta]}$.
\begin{enumerate}
\item[(I1)] If $y\ge0$ and $p>e^{yb}$, then for all sufficiently large $\Xi$,
\[
 \bigl\{j\ge|I|:\mathcal L((\kappa_{\Xi,j},0),(\lambda^{I,j}(x^{(y)}),0);(1))\le p\bigr\}\in\mathcal U .
\]
\item[(I2)] If $p<(1-\Phi(\sigma_x,b))^{1+\varepsilon}$, then for all sufficiently large $\Xi$, $\{j\ge|I|:\mathcal L((\kappa_{\Xi,j},0),(\beta_{A_j},0);(1))\ge p\}\in\mathcal U$.
\end{enumerate}
\end{proposition}

The proof is at the end of this subsection. Throughout, $F$ is a homogeneous flat, $A$ a finite nonempty set, $\Lambda=\log|A|$, $\beta=\beta_A$ when $A$ is clear, and for $n\in\N$, $[n]=\{0,\dots,n-1\}$, $s_i:[n]\to[n+1]\setminus\{i\}$ is the increasing bijection and $\nu=\log(n+1)$.

\emph{Products of several lists.} For a finite set $P$ and planar lists $\lambda_p$ on $A_p$ $(p\in P)$, $\times_p\lambda_p$ is the planar list on $\prod_pA_p$ with the legs $\bigsqcup_pL_{\lambda_p}$, their alphabets and positions, the entries $\prod_pT_{\lambda_p}(\omega_p,z_{L_{\lambda_p}})$ and the centering $\sum_pc(\lambda_p)$; for tags, $\times_p(\lambda_p,h_p)=(\times_p\lambda_p,\sum_ph_p)$, and for families of tags $b_p=(b_{p,k})_{k\in\kappa_p}$ we write $\times_pb_p=(\times_pb_{p,k_p})_{(k_p)\in\prod_p\kappa_p}$.

Up to the identification of $\prod_pA_p$ with iterated products, this is the iterated product of Definition~\ref{gp:def:plist}; composing all lists of the tags with a bijection of the word sets does not change the tensors $T(b,a;m)$ and $|A|$. So Lemma~\ref{gp:lem:prodlaw} and induction on $|P|$ give, for tags $b_p$, $a_p$ on planar lists on $A_p$ and $m_p\in\Q^{\kappa_p\times\iota_p}$,
\begin{equation}\label{om:eq:prod}
 \prod_p\mathcal L(b_p,a_p;m_p)\le\mathcal L\Bigl(\times_pb_p,\times_pa_p;\bigotimes_pm_p\Bigr),\quad\text{with equality if }|\kappa_p|=|\iota_p|=1\ (p\in P),
\end{equation}
since then the factor $e^{4R\log(|\iota||\iota'||\kappa||\kappa'|)}$ of Lemma~\ref{gp:lem:prodlaw} is $1$. For a planar list $\gamma$ on $A$ and $n\in\N$ let $\beta^{n+1}=\times_{p\in[n+1]}\beta_A$, $\gamma^{(i)}=\times_{p\in[n+1]}\gamma_{i,p}$ with $\gamma_{i,i}=\beta_A$ and $\gamma_{i,p}=\gamma$ $(p\ne i)$, and
\[
 \widehat H_n(\gamma)=\mathcal L\Bigl((\beta^{n+1},0),\bigl((\gamma^{(i)},0)\bigr)_{i\in[n+1]};\mathbf 1_{1\times[n+1]}\Bigr),
\]
where $\mathbf 1_{1\times[n+1]}$ is the covector of $n+1$ ones (the value of one covector against $n+1$ columns, each with one missing word).

\emph{The tensor of a list with one missing word.}

\begin{definition}\label{om:def:sym}
Let $\gamma$, $u$ be planar lists on $A$ and $n\in\N$. The tensor $\Sigma_n(\gamma,u)$ has the legs $\iota$, $\theta$, $(p,l)$ $(p\in[n]$, $l\in L_\gamma)$ and $(\mathrm c,l)$ $(l\in L_u)$, the alphabets $[n+1]$, $A^{[n+1]}$, $X_l$, $X_l$, and the entries
\[
 \Sigma_n(\gamma,u)(z)=T_u\bigl(z_\theta(z_\iota),z_{(\mathrm c,\cdot)}\bigr)\prod_{p\in[n]}T_\gamma\bigl(z_\theta(s_{z_\iota}(p)),z_{(p,\cdot)}\bigr).
\]
For $l_0\in\R$ and $q\in\R^2$ let $y^{l_0,q}$ be the positions $\iota\mapsto q$, $\theta\mapsto(0,l_0)$, $(p,l)\mapsto y^\gamma_l$, $(\mathrm c,l)\mapsto y^u_l$, and $S_n(\gamma,u;l_0,q)=F(\Sigma_n(\gamma,u);y^{l_0,q})$. For $w:L_u\to\R^2$ and $q\in\R^2$ let $Y_u[w,q]$ be the tensor $Y_u$ with the legs of $u$ at $w$ and the leg $*$ at $q$.
\end{definition}

By the proof of Lemma~\ref{dm:lem:sep}(b), $T_{l_0}(\beta_A,u)$ is $Y_u[y^u,(0,l_0)]$ up to the names of the legs.

\begin{lemma}\label{om:lem:sym}
Let $\gamma,u$ be planar lists on $A$ with $T_\gamma\ne0$, $T_u\ne0$, $n\in\N$, $l_0\in\R$ and $r=r(\gamma)$.
\begin{enumerate}
\item[(a)] $\Sigma_n(\gamma,u)\ne0$. For $\delta,h\in\R$ and $\mu=M_n(\gamma;\delta,h)$, $T_\delta(\mu,u)$ is $\Sigma_n(\gamma,u)$ with the positions $y^{\delta+h,(0,\delta)}$, $T_s(\mu,u)\ne0$ $(s\in\R)$, and
\[
 B_\delta(\mu,u)=S_n(\gamma,u;\delta+h,(0,\delta))-n\,c(\gamma)-c(u)-\delta\Lambda,\qquad s_F(\mu)=F\bigl(\Sigma_n(\gamma,\beta_A);y'\bigr)-n\,c(\gamma),
\]
with $y'$ equal to $y^{\delta+h,(0,\delta)}$ except that the leg $(\mathrm c,*)$ of $\beta_A$ is at $(0,\delta)$.
\item[(b)] If the positions of $\Sigma_n(\gamma,u)$ change only at the leg $\iota$, from $q$ to $q'$, then $F$ increases by at most $|q-q'|\nu$.
\item[(c)] For $w:L_u\to\R^2$, with the positions $\iota,\theta\mapsto(0,l_0)$, $(p,l)\mapsto y^\gamma_l$, $(\mathrm c,l)\mapsto w_l$,
\[
 F(\Sigma_n(\gamma,u))\le F\bigl(Y_u[w,(0,l_0)]\bigr)+n\,F\bigl(T_{l_0}(\beta_A,\gamma)\bigr).
\]
\item[(d)] $S_n(\gamma,\gamma;l_0,0)\le(n+1)F(T_{l_0}(\beta_A,\gamma))+4r\nu$.
\item[(e)] If $l_0>0$, then $l_0\log\widehat H_n(\gamma^{[1/l_0]})+l_0(n+1)\Lambda+n\,c(\gamma)\le S_n(\gamma,\beta_A;l_0,0)+4r\nu$.
\item[(f)] If $a,t\ge0$ and $a+t=1$, then $S_n(\gamma,\gamma^{[a]};l_0,(0,tl_0))\le a\,S_n(\gamma,\gamma;l_0,0)+t\,S_n(\gamma,\gamma^{[0]};l_0,(0,l_0))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $D$ be the tensor $\mathrm{Eq}_{[n+1]}$ on the legs $d_0$ at $0$ and $d_l$ $(l\in L_\gamma)$ at $y^\gamma_l$. All these positions lie within $r$ of $0$, so by \eqref{pt:eq:diag}, Theorem~\ref{pt:thm:diag} and \eqref{gp:eq:sq}
\begin{equation}\label{om:eq:D}
 F(D)=\mathcal P\bigl(\{0\}\cup y^\gamma(L_\gamma)\bigr)\,\nu\le4r\nu .
\end{equation}
In (c)--(e) we compare tensors after grouping the legs with equal positions (the grouping rule after \eqref{dm:eq:const}; a tensor is extended trivially to positions it does not occupy, Lemma~\ref{pt:lem:basic}(d)) and apply Lemma~\ref{pt:lem:basic}(b),(d) to $0/1$ matrices $\mathbf 1[x'=\varphi(x)]$ at the grouped legs; such a matrix sends a tensor $Q$ to $\sum_{x:\varphi(x)=x'}Q(x)$ at $x'$, and $\varphi(x)=0$ means a zero column.

(a) Let $T_\gamma(\omega,z^\gamma)\ne0$ and $T_u(\omega',z^u)\ne0$. The word with $z_\iota=0$, $z_\theta=(\omega',\omega,\dots,\omega)$, $z_{(p,\cdot)}=z^\gamma$, $z_{(\mathrm c,\cdot)}=z^u$ has the entry $T_u(\omega',z^u)T_\gamma(\omega,z^\gamma)^n\ne0$, as $s_0(p)=p+1$. Name the target legs of $T_\delta(\mu,u)$ by the legs of $\mu$. By Definition~\ref{ex2:def:cov},
\[
 \sum_{\omega}T_u(\omega,z_{(\mathrm c,\cdot)})\mathbf 1[z_\theta(z_\iota)=\omega]\prod_pT_\gamma\bigl(z_\theta(s_{z_\iota}(p)),z_{(p,\cdot)}\bigr)=\Sigma_n(\gamma,u)(z),
\]
and the positions are $(0,\delta)+0$, $(0,\delta)+(0,h)$, $(0,\delta)+y^\gamma_l-(0,\delta)$ at $\iota$, $\theta$, $(p,l)$, and $y^u_l$ at $(\mathrm c,l)$; with $c(\mu)=n\,c(\gamma)$ this is the formula for $B_\delta$. The entries of $T_s(\mu,u)$ do not depend on $s$. For $s_F(\mu)=B_0(\mu,\beta_A)$ (Lemma~\ref{dm:lem:sep}(b)) translate the positions of $T_0(\mu,\beta_A)$ by $(0,\delta)$ (Lemma~\ref{pt:lem:flatconv}).

(b) Lemma~\ref{pt:lem:move} with $|X_\iota|=n+1$ and $d_F(q,q')=|q-q'|$.

(c) Let $Q=Y_u[w,(0,l_0)]\boxtimes T_{l_0}(\beta_A,\gamma)^{\boxtimes[n]}$, with the legs $(\mathrm c,l)$ at $w_l$, $*_u$ at $(0,l_0)$, and, for $p\in[n]$, $(p,\mathrm c,l)$ at $y^\gamma_l$ and $(p,\mathrm r,*)$ at $(0,l_0)$. Group $*_u$ and the $(p,\mathrm r,*)$ to one leg $G$ with the letters $(\omega_u,(\omega_p)_p)\in A\times A^{[n]}$, group $\iota,\theta$ to one leg $G'$, rename $(p,\mathrm c,l)$ to $(p,l)$, and apply at $G$ the integral matrix
\[
 \mathbf 1\bigl[\omega(i)=\omega_u,\ \omega(s_i(p))=\omega_p\ (p\in[n])\bigr]\qquad\bigl(\text{covectors }(i,\omega)\in[n+1]\times A^{[n+1]}\bigr).
\]
It maps $Q$ to $T_u(\omega(i),z_{(\mathrm c,\cdot)})\prod_pT_\gamma(\omega(s_i(p)),z_{(p,\cdot)})=\Sigma_n(\gamma,u)(i,\omega,z)$. Hence $F(\Sigma_n(\gamma,u))\le F(Q)$, and $F(Q)$ is the right side by Lemma~\ref{pt:lem:basic}(d).

(d) Let $Q=T_{l_0}(\beta_A,\gamma)^{\boxtimes[n+1]}\boxtimes D$, with the legs $(q,\mathrm c,l)$ at $y^\gamma_l$, $(q,\mathrm r,*)$ at $(0,l_0)$ $(q\in[n+1])$, and $d_0$, $d_l$; then $F(Q)\le(n+1)F(T_{l_0}(\beta_A,\gamma))+4r\nu$ by \eqref{om:eq:D}. Group the legs of $Q$ and of $\Sigma_n(\gamma,\gamma)$ (positions $y^{l_0,0}$) by positions.

For a letter $x$ of $Q$ at a position $g$: if the $D$-components of $x$ are not all equal, $\varphi(x)=0$; otherwise, with their common value $i$, $\varphi(x)$ has the components $z_{(i,\mathrm c,l)}$ at $(\mathrm c,l)$ and $z_{(s_i(p),\mathrm c,l)}$ at $(p,l)$ (for the legs $l$ with $y^\gamma_l=g$), $i$ at $\iota$ if $g=0$, and $(\omega_q)_{q}$ at $\theta$ if $g=(0,l_0)$, $\omega_q$ the letter of $(q,\mathrm r,*)$.

On the support of $D$ all $D$-letters agree; a word $x'$ of $\Sigma_n(\gamma,\gamma)$ is $\varphi(x)$ for exactly one such $x$ ($i=x'_\iota$, and $[n+1]=\{i\}\sqcup s_i([n])$), and
\[
 Q(x)=\prod_{q\in[n+1]}T_\gamma\bigl(\omega_q,z_{(q,\mathrm c,\cdot)}\bigr)=T_\gamma\bigl(x'_\theta(i),x'_{(\mathrm c,\cdot)}\bigr)\prod_pT_\gamma\bigl(x'_\theta(s_i(p)),x'_{(p,\cdot)}\bigr)=\Sigma_n(\gamma,\gamma)(x').
\]
So the matrices map $Q$ to $\Sigma_n(\gamma,\gamma)$, and $S_n(\gamma,\gamma;l_0,0)\le F(Q)$.

(e) Let $\gamma'=\gamma^{[1/l_0]}$ and $T_H=T((\beta^{n+1},0),((\gamma'^{(i)},0))_i;\mathbf 1_{1\times[n+1]})$. Its legs are $o$ (letters $[n+1]$) and $(i,i,*)$ at $0$, $(i,p,l)$ $(p\ne i)$ at $y^\gamma_l/l_0$, $o'$ (one letter) and $(p,*)'$ $(p\in[n+1])$ at $(0,1)$; the weights are $-c(\gamma'^{(i)})=-n\,c(\gamma)/l_0$ at $o$ and $0$ elsewhere.

A word has a nonzero entry only if, for one $i$ (the letter at $o$), the legs of the tag $i$ and the target legs carry letters $\ne\varnothing$ and all other legs carry $\varnothing$; then, with $\omega=(z_{(p,*)'})_p\in A^{[n+1]}$,
\[
 T_H(z)=\mathbf 1\bigl[\omega(i)=z_{(i,i,*)}\bigr]\prod_{p\ne i}T_\gamma\bigl(\omega(p),z_{(i,p,\cdot)}\bigr).
\]
In particular $T_H\ne0$ (as $T_\gamma\ne0$). By \eqref{dm:eq:const} and homogeneity, $l_0\log\widehat H_n(\gamma')+l_0(n+1)\Lambda+n\,c(\gamma)=l_0F(T_H;y)=F(T_H;l_0y)$, and $l_0y$ has the positions $0$, $y^\gamma_l$, $(0,l_0)$. Let $Q=\Sigma_n(\gamma,\beta_A)\boxtimes D$ at the positions $y^{l_0,0}$ and those of $D$; by \eqref{om:eq:D}, $F(Q)\le S_n(\gamma,\beta_A;l_0,0)+4r\nu$.

Group the legs of $Q$ and of $T_H$ (at $l_0y$) by positions. For a letter $x$ of $Q$ at a position $g$: if its $D$-components are not all equal, or $g=0$ and the letter at $\iota$ differs from that at $d_0$, put $\varphi(x)=0$.

Otherwise, with the common value $i$, $\varphi(x)$ has $z_{(p,l)}$ at $(i,s_i(p),l)$ and $\varnothing$ at $(i'',p'',l)$, $i''\ne i$ (for $y^\gamma_l=g$); if $g=0$, the letter $i$ at $o$, the letter of $(\mathrm c,*)$ at $(i,i,*)$ and $\varnothing$ at $(i'',i'',*)$, $i''\ne i$; if $g=(0,l_0)$, the components $z_\theta(p)$ at $(p,*)'$ and the letter of $o'$.

Every word $x'$ with $T_H(x')\ne0$ is $\varphi(x)$ for exactly one $x$ in the support of $D$ with $x_\iota=x_{d_0}$ ($i$ is the letter at $o$), the images $\varphi(x)$ of such $x$ are distinct, and
\[
 Q(x)=\mathbf 1\bigl[z_\theta(i)=z_{(\mathrm c,*)}\bigr]\prod_{p\in[n]}T_\gamma\bigl(z_\theta(s_i(p)),z_{(p,\cdot)}\bigr)=T_H(\varphi(x)).
\]
So the matrices map $Q$ to $T_H$, and $F(T_H;l_0y)\le F(Q)$.

(f) $\Sigma_n(\gamma,\gamma^{[a]})$, $\Sigma_n(\gamma,\gamma)$ and $\Sigma_n(\gamma,\gamma^{[0]})$ are the same tensor. Its positions in the left side are $a$ times those in the first and $t$ times those in the second term on the right, plus: $\iota\mapsto(0,tl_0)=a\cdot0+t(0,l_0)$, $\theta\mapsto(0,l_0)$, $(p,l)\mapsto y^\gamma_l$, $(\mathrm c,l)\mapsto a\,y^\gamma_l+t\cdot0$. Apply Lemma~\ref{pt:lem:flatconv}.
\end{proof}

\begin{proposition}\label{om:prop:fin}
Let $\gamma$ be a planar list on $A$ with $T_\gamma\ne0$ and $r(\gamma)\le R$, $n\in\N$, $h\ge0$, $\ell=1+h$, $a=h/\ell$, $\mu=M_n(\gamma;1,h)$, $\kappa$ the list $\mu$ with the centering $c(\mu)+s_F(\mu)$, and
\[
 P=B_\ell(\beta_A,\gamma),\qquad P_0=B_\ell(\beta_A,\gamma^{[0]}),\qquad H=\log\widehat H_n(\gamma^{[1/\ell]}).
\]
These are finite, and
\begin{align}
 &s_F(\mu)\le h\nu+h\Lambda+n(P+\ell\Lambda),\label{om:eq:F1}\\
 &\ell H+\ell(n+1)\Lambda\le B_1(\mu,\beta_A)+\Lambda+(1+4R)\nu,\label{om:eq:F2}\\
 &B_1(\mu,\gamma^{[a]})+\Lambda\le a\bigl((n+1)(P+\ell\Lambda)+4R\nu\bigr)+\ell^{-1}\bigl(n(P+\ell\Lambda)+P_0+\ell\Lambda\bigr),\label{om:eq:F3}\\
 &B_1(\kappa,\beta_A)\ge\ell H-(\ell+4R)\nu-nP,\label{om:eq:lo}\\
 &B_1(\kappa,\gamma^{[a]})\le(n+a)P+\ell^{-1}P_0-\ell H+\bigl(1+4(1+a)R\bigr)\nu .\label{om:eq:hi}
\end{align}
\end{proposition}

\begin{proof}
$T_\ell(\beta_A,\gamma)\ne0$ and $T_\ell(\beta_A,\gamma^{[0]})\ne0$ by Lemma~\ref{dm:lem:sep}(b), $T_1(\mu,u)\ne0$ for $u\in\{\beta_A,\gamma^{[a]}\}$ by Lemma~\ref{om:lem:sym}(a), and $T_H\ne0$ in the proof of Lemma~\ref{om:lem:sym}(e); so all values are finite. By Definition~\ref{dm:def:sep}, $F(T_\ell(\beta_A,\gamma))=P+c(\gamma)+\ell\Lambda$ and $F(T_\ell(\beta_A,\gamma^{[0]}))=P_0+\ell\Lambda$, as $c(\gamma^{[0]})=0$.

\eqref{om:eq:F1}: By Lemma~\ref{om:lem:sym}(a) with $\delta=1$, $s_F(\mu)+n\,c(\gamma)$ is $F(\Sigma_n(\gamma,\beta_A))$ at the positions $\iota,(\mathrm c,*)\mapsto(0,1)$, $\theta\mapsto(0,\ell)$, $(p,l)\mapsto y^\gamma_l$. Move $\iota$ to $(0,\ell)$ (Lemma~\ref{om:lem:sym}(b), increase $\le h\nu$) and apply Lemma~\ref{om:lem:sym}(c) with $w_*=(0,1)$: $Y_{\beta_A}[w,(0,\ell)]=\mathrm{Eq}_A$ on two legs at distance $h$, of value $h\Lambda$ by \eqref{pt:eq:diag}. Hence
\[
 s_F(\mu)+n\,c(\gamma)\le h\nu+h\Lambda+n\bigl(P+c(\gamma)+\ell\Lambda\bigr).
\]

\eqref{om:eq:F2}: By Lemma~\ref{om:lem:sym}(e) with $l_0=\ell$, (b) ($\iota$ from $0$ to $(0,1)$) and (a) with $\delta=1$, $u=\beta_A$,
\[
 \ell H+\ell(n+1)\Lambda+n\,c(\gamma)\le S_n(\gamma,\beta_A;\ell,(0,1))+\nu+4R\nu=B_1(\mu,\beta_A)+n\,c(\gamma)+\Lambda+(1+4R)\nu .
\]

\eqref{om:eq:F3}: Let $t=1/\ell$, so $a+t=1$ and $t\ell=1$. By Lemma~\ref{om:lem:sym}(a), (f), (d) and (c) (with $u=\gamma^{[0]}$, $w=0$, and $Y_{\gamma^{[0]}}[0,(0,\ell)]=T_\ell(\beta_A,\gamma^{[0]})$ up to names),
\[
 \begin{aligned}
 &B_1(\mu,\gamma^{[a]})+n\,c(\gamma)+a\,c(\gamma)+\Lambda=S_n(\gamma,\gamma^{[a]};\ell,(0,1))\\
 &\quad\le a\,S_n(\gamma,\gamma;\ell,0)+t\,S_n(\gamma,\gamma^{[0]};\ell,(0,\ell))\\
 &\quad\le a\bigl((n+1)(P+c(\gamma)+\ell\Lambda)+4R\nu\bigr)+t\bigl(P_0+\ell\Lambda+n(P+c(\gamma)+\ell\Lambda)\bigr).
 \end{aligned}
\]
The terms in $c(\gamma)$ cancel: $a(n+1)+tn=n+a$.

\eqref{om:eq:lo}: $B_1(\kappa,\beta_A)=B_1(\mu,\beta_A)-s_F(\mu)$. By \eqref{om:eq:F2} and \eqref{om:eq:F1},
\[
 B_1(\kappa,\beta_A)\ge\ell H+\ell(n+1)\Lambda-\Lambda-(1+4R)\nu-h\nu-h\Lambda-n(P+\ell\Lambda)=\ell H-(\ell+4R)\nu-nP,
\]
since $\ell(n+1)-1-h-n\ell=0$.

\eqref{om:eq:hi}: By Lemma~\ref{dm:lem:sep}(e),(b) with $s=1$, $B_1(\mu,\beta_A)\le B_1(\beta_A,\beta_A)+s_F(\mu)=s_F(\mu)$; with \eqref{om:eq:F2}, $-s_F(\mu)\le-\ell H-\ell(n+1)\Lambda+\Lambda+(1+4R)\nu$. Add \eqref{om:eq:F3} minus $\Lambda$:
\[
 B_1(\kappa,\gamma^{[a]})\le\bigl(a(n+1)+tn\bigr)P+tP_0-\ell H+\bigl(1+4(1+a)R\bigr)\nu+\bigl(a\ell(n+1)+n+1-\ell(n+1)\bigr)\Lambda,
\]
and $a(n+1)+tn=n+a$, $a\ell=h$, $h+1-\ell=0$.
\end{proof}

\emph{The value of one covector against columns with one missing word.}

\begin{lemma}\label{om:lem:conc}
Let $S$ be a set with an ultrafilter $\mathcal V$, $A_\sigma$ $(\sigma\in S)$ finite nonempty sets, $c_\sigma$ planar lists on $A_\sigma$ with $\lim_{\mathcal V}r(c_\sigma)=0$, $\tilde\beta\in\R$ and $n\in\N$, such that the limits
\[
 \bar P=\lim_{\mathcal V}\mathcal L\bigl((\beta_{A_\sigma},0),(c_\sigma,0);(1)\bigr),\qquad\bar T=\lim_{\mathcal V}\mathcal L\bigl((\beta_{A_\sigma},0),\bigl((c_\sigma,\tilde\beta),(\beta_{A_\sigma},0)\bigr);(1\ 1)\bigr)
\]
exist in $\R$. Then $\bar N=\lim_{\mathcal V}\widehat H_n(c_\sigma)$ exists and, with $Q=e^{\tilde\beta}\bar P$,
\[
 \bar T^{\,n+1}+(n+1)Q^n\le e^{n\tilde\beta}\,\bar N+(Q+1)^{n+1}.
\]
\end{lemma}

\begin{proof}
Let $C=\{0,1\}^{[n+1]}$, $|f|=|\{p:f(p)=1\}|$, $\ell^c(f,\sigma)=\times_{p\in[n+1]}\lambda_{f(p),\sigma}$ with $\lambda_{1,\sigma}=c_\sigma$, $\lambda_{0,\sigma}=\beta_{A_\sigma}$, and $\ell^r(*,\sigma)=\beta^{n+1}$, planar lists on $A_\sigma^{[n+1]}$. Their radii are at most $r(c_\sigma)$, and by \eqref{om:eq:prod} (equality case), Lemma~\ref{dm:lem:sep}(a),(b) ($\mathcal L((\beta_A,0),(\beta_A,0);(1))=e^{B_1(\beta_A,\beta_A)}=1$) and the height scaling of single values (Lemma~\ref{dm:lem:sep}(a)),
\begin{equation}\label{om:eq:single}
 \mathcal L\bigl((\beta^{n+1},0),(\ell^c(f,\sigma),h);(1)\bigr)=e^h\,\mathcal L\bigl((\beta_{A_\sigma},0),(c_\sigma,0);(1)\bigr)^{|f|}\longrightarrow e^h\bar P^{|f|}\quad(\sigma\to\mathcal V).
\end{equation}
So Proposition~\ref{gp:prop:limit} applies to $(\ell^c,\ell^r)$ and gives a tagged rank $N$ on $(C,\{*\})$ with height scaling and $N(b,a;m)=\lim_{\mathcal V}\mathcal L(\ell^r_\sigma(b),\ell^c_\sigma(a);m)$; by \eqref{om:eq:single}, $N((*,0),(f,h))=e^h\bar P^{|f|}$. Let $a_f=(f,\tilde\beta|f|)$ and $e_i\in C$ with $e_i(p)=1$ if and only if $p\ne i$; then $\ell^c(e_i,\sigma)=c_\sigma^{(i)}$, so $\bar N=N((*,0),((e_i,0))_{i};\mathbf 1_{1\times[n+1]})$ exists.

\emph{Lower bound.} Let $a=((c_\sigma,\tilde\beta),(\beta_{A_\sigma},0))$, indexed by $\{1,0\}$. The tags $(\ell^c(f,\sigma),\tilde\beta|f|)$ $(f\in C)$ are the product tags $\times_pa$, further $(\beta^{n+1},0)=\times_p(\beta_{A_\sigma},0)$ and $\mathbf 1_{1\times C}=\bigotimes_p(1\ 1)$. By \eqref{om:eq:prod},
\[
 \mathcal L\bigl((\beta^{n+1},0),(\ell^c(f,\sigma),\tilde\beta|f|)_{f\in C};\mathbf 1_{1\times C}\bigr)\ge\mathcal L\bigl((\beta_{A_\sigma},0),a;(1\ 1)\bigr)^{n+1};
\] in the limit $N((*,0),(a_f)_{f\in C};\mathbf 1_{1\times C})\ge\bar T^{\,n+1}$.

\emph{Splitting.} For tags $a'$ indexed by $\iota=\iota_1\sqcup\iota_2$, (N3) with the covectors $((*,0),(*,0))$, $m=\operatorname{diag}(\mathbf 1_{1\times\iota_1},\mathbf 1_{1\times\iota_2})$ and $p=(1\ 1)$ (so $pm=\mathbf 1_{1\times\iota}$), and (N4), give
\[
 N\bigl((*,0),a';\mathbf 1_{1\times\iota}\bigr)\le N\bigl((*,0),a'|_{\iota_1};\mathbf 1_{1\times\iota_1}\bigr)+N\bigl((*,0),a'|_{\iota_2};\mathbf 1_{1\times\iota_2}\bigr).
\]
Apply this repeatedly with $\iota_1=X=\{e_i:i\in[n+1]\}$ and singletons, use (N5) ($a_{e_i}=(e_i,0)+n\tilde\beta$) and the single values:
\[
 \bar T^{\,n+1}\le e^{n\tilde\beta}\bar N+\sum_{f\in C\setminus X}Q^{|f|}=e^{n\tilde\beta}\bar N+(Q+1)^{n+1}-(n+1)Q^n,
\]
since $\sum_{f\in C}Q^{|f|}=(Q+1)^{n+1}$ and $|e_i|=n$.
\end{proof}

\begin{lemma}\label{om:lem:alg}
Let $T\ge0$, $E,P>0$, $n\in\N$, $Q=EP\ge n+1$ and $N\in\R$ with $T^{n+1}+(n+1)Q^n\le E^nN+(Q+1)^{n+1}$. Then
\[
 (n+1)P^n\Bigl(T-Q-\frac{n+1}Q\Bigr)\le N .
\]
\end{lemma}

\begin{proof}
Let $u=(n+1)/Q\in(0,1]$. By convexity of $t\mapsto t^{n+1}$ on $[0,\infty)$, $T^{n+1}\ge Q^{n+1}+(n+1)Q^n(T-Q)$. As $1+1/Q\le e^{1/Q}$ and $e^u-1-u=\sum_{k\ge2}u^k/k!\le(e-2)u^2\le u^2$,
\[
 (Q+1)^{n+1}\le Q^{n+1}e^u\le Q^{n+1}(1+u+u^2)=Q^{n+1}+(n+1)Q^n+(n+1)Q^nu .
\]
Hence $E^nN\ge(n+1)Q^n(T-Q)+(n+1)Q^n-(n+1)Q^n-(n+1)Q^nu=(n+1)Q^n(T-Q-u)$; divide by $E^n$, as $Q^n/E^n=P^n$.
\end{proof}

\begin{lemma}\label{om:lem:gauss}
Let $\sigma>0$, $b\in\R$, and for integers $\Xi\ge1$ let $K_\Xi=\Xi^2\sigma^2/2$, $Q_\Xi=e^{K_\Xi-\Xi b}$ and $n_\Xi=\lfloor Q_\Xi/\Xi\rfloor$. Then
\[
 \begin{gathered}
 \text{(a)}\ \frac{n_\Xi+1}{Q_\Xi}\le\frac1\Xi+\frac1{Q_\Xi}\to0,\qquad\text{(b)}\ M(\Xi\sigma,-\Xi b)-Q_\Xi\to1-\Phi(\sigma,b)>0,\\
 \text{(c)}\ K_\Xi-\log(n_\Xi+1)\le\Xi b+\log\Xi\qquad(\Xi\to\infty\text{ in (a), (b)}).
 \end{gathered}
\]
\end{lemma}

\begin{proof}
(a) $n_\Xi\le Q_\Xi/\Xi$, and $K_\Xi-\Xi b\to\infty$. (b) As $\mathbb E\,e^{\Xi\sigma Z}=e^{K_\Xi}$, $M(\Xi\sigma,-\Xi b)-Q_\Xi=\mathbb E\bigl(\max(e^{\Xi(\sigma Z-b)},1)-e^{\Xi(\sigma Z-b)}\bigr)=\mathbb E\bigl(1-e^{\Xi(\sigma Z-b)}\bigr)_+$. The integrand lies in $[0,1]$ and tends to $\mathbf 1[\sigma Z<b]$ on $\{\sigma Z\ne b\}$, a set of probability $1$; by dominated convergence the limit is $\Pr(\sigma Z<b)=1-\Phi(\sigma,b)$, which is positive. (c) $n_\Xi+1>Q_\Xi/\Xi$.
\end{proof}

\emph{Limits of the two single values.} In the rest of this subsection $F$, $I$, $x$ are as in Proposition~\ref{om:prop:core}, with \eqref{om:eq:G}; $\sigma=\sigma_x$, $b\in\R$, $e_x=\max(E(x)\cup\{0\})$, $A_j=\Omega^{\rm bal}_{I,j}$, and $K_\Xi,Q_\Xi,n_\Xi$ are as in Lemma~\ref{om:lem:gauss}. Since $\alpha_j\to0$ and $\mathcal U$ contains the cofinite sets, $\lim_{j\to\mathcal U}t\alpha_je_x=0$ for every $t\ge0$. By Lemmas~\ref{dm:lem:sep}(a),(c) and~\ref{dm:lem:red}(b) and (G1), for $s>0$ and $y\ge0$,
\begin{equation}\label{om:eq:Bs}
 B_s\bigl(\beta_{A_j},\lambda^{I,j}(x)^{[y]}\bigr)=s\log\mathcal L\bigl((\beta_{A_j},0),(\lambda^{I,j}(x^{(y/s)}),0);(1)\bigr)\longrightarrow\frac{y^2\sigma^2}{2s}\quad(j\to\mathcal U),
\end{equation}
and $B_s(\beta_{A_j},\lambda^{I,j}(x)^{[0]})=B_s(\beta_{A_j},\beta_{A_j})=0$ by Lemmas~\ref{dm:lem:red}(b) and~\ref{dm:lem:sep}(b).

\begin{lemma}\label{om:lem:H}
Let $0<\vartheta<1-\Phi(\sigma,b)$. There is $\Xi_0\ge1$ such that for every integer $\Xi\ge\Xi_0$, with $n=n_\Xi$,
\[
 \bigl\{j\ge|I|:\log\widehat H_n\bigl(\lambda^{I,j}(x)^{[\Xi]}\bigr)>\log(n+1)+nK_\Xi+\log\vartheta\bigr\}\in\mathcal U .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{om:lem:gauss}(a),(b) there is $\Xi_0\ge1$ with $(n_\Xi+1)/Q_\Xi\le1$ and $M(\Xi\sigma,-\Xi b)-Q_\Xi-(n_\Xi+1)/Q_\Xi>\vartheta$ for $\Xi\ge\Xi_0$. Fix such $\Xi$ and apply Lemma~\ref{om:lem:conc} with $S=\{j:j\ge|I|\}$, $\mathcal V$ the restriction of $\mathcal U$ to $S$, $c_j=\lambda^{I,j}(x)^{[\Xi]}$ (radius $\Xi\alpha_je_x\to0$) and $\tilde\beta=-\Xi b$.

By Lemma~\ref{dm:lem:red}(b), (G1) and (G2) with $y=\Xi$, $\beta=-\Xi b$, $\bar P=e^{K_\Xi}$ and $\bar T=M(\Xi\sigma,-\Xi b)\ge0$; so $Q=e^{-\Xi b}\bar P=Q_\Xi$. Lemma~\ref{om:lem:alg} with $E=e^{-\Xi b}$, $P=e^{K_\Xi}$ gives
\[
 \bar N\ge(n+1)e^{nK_\Xi}\Bigl(M(\Xi\sigma,-\Xi b)-Q_\Xi-\frac{n+1}{Q_\Xi}\Bigr)>(n+1)e^{nK_\Xi}\vartheta>0,
\]
and $\bar N=\lim_{j\to\mathcal U}\widehat H_n(\lambda^{I,j}(x)^{[\Xi]})$.
\end{proof}

\begin{lemma}\label{om:lem:lohi}
Let $\varepsilon\in(0,1]$, $0<\vartheta<1-\Phi(\sigma,b)$, $\Xi_0$ as in Lemma~\ref{om:lem:H}, and $\kappa^0_{\Xi,j}=\kappa^F_{x,b}(\varepsilon,\Xi,j)$. For every integer $\Xi\ge\Xi_0$ and $\eta>0$ the set of $j\ge|I|$ with
\[
 B_1\bigl(\kappa^0_{\Xi,j},\beta_{A_j}\bigr)\ge(1+\varepsilon)\log\vartheta-\eta,\qquad B_1\bigl(\kappa^0_{\Xi,j},\lambda^{I,j}(x)^{[\varepsilon\Xi]}\bigr)\le\varepsilon\Xi b+\varepsilon\log\Xi-(1+\varepsilon)\log\vartheta+\eta
\]
belongs to $\mathcal U$.
\end{lemma}

\begin{proof}
Fix $\Xi\ge\Xi_0$; let $n=n_\Xi$, $\nu=\log(n+1)$, $K=K_\Xi$, $\ell=1+\varepsilon$, $a=\varepsilon/\ell$ and $\gamma_j=\lambda^{I,j}(x)^{[\ell\Xi]}$. By Definition~\ref{ex2:def:cov}, $\kappa^0_{\Xi,j}$ is the list $\kappa$ of Proposition~\ref{om:prop:fin} for $\gamma=\gamma_j$ $(T_{\gamma_j}\ne0)$, $h=\varepsilon$ and this $n$; and $\gamma_j^{[1/\ell]}=\lambda^{I,j}(x)^{[\Xi]}$, $\gamma_j^{[a]}=\lambda^{I,j}(x)^{[\varepsilon\Xi]}$.

Let $R_j=r(\gamma_j)=\ell\Xi\alpha_je_x\to0$, and $P_j$, $P_{0,j}$, $H_j$ the numbers of Proposition~\ref{om:prop:fin}. By \eqref{om:eq:Bs}, $P_j\to\ell K$ and $P_{0,j}=0$; by Lemma~\ref{om:lem:H}, $H_j>\nu+nK+\log\vartheta$ on a set in $\mathcal U$. On this set, by \eqref{om:eq:lo} and \eqref{om:eq:hi},
\[
 \begin{aligned}
 B_1(\kappa^0_{\Xi,j},\beta_{A_j})&>\ell\log\vartheta+n(\ell K-P_j)-4R_j\nu\longrightarrow\ell\log\vartheta,\\
 B_1(\kappa^0_{\Xi,j},\gamma_j^{[a]})&<(n+a)P_j-\ell(\nu+nK+\log\vartheta)+(1+4(1+a)R_j)\nu\longrightarrow a\ell K-\varepsilon\nu-\ell\log\vartheta .
 \end{aligned}
\]
As $a\ell=\varepsilon$, Lemma~\ref{om:lem:gauss}(c) gives $a\ell K-\varepsilon\nu=\varepsilon(K-\nu)\le\varepsilon\Xi b+\varepsilon\log\Xi$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{om:prop:core}]
Let $\kappa^0_{\Xi,j}$ be as in Lemma~\ref{om:lem:lohi}, so $\kappa_{\Xi,j}=(\kappa^0_{\Xi,j})^{[\delta]}$. By Lemma~\ref{ex2:lem:cov}, $s_F(\kappa_{\Xi,j})=0$, and by Lemma~\ref{om:lem:sym}(a) the tensors $T_s(\kappa_{\Xi,j},u)$ are nonzero for $u\in\{\beta_{A_j}\}\cup\{\lambda^{I,j}(x)^{[t]}:t\ge0\}$. We write $\lambda=\lambda^{I,j}(x)$ and $\beta=\beta_{A_j}$.

(I2) If $p\le0$ there is nothing to prove. Let $p>0$; then $\log p<(1+\varepsilon)\log(1-\Phi(\sigma,b))$, and we choose $0<\vartheta<1-\Phi(\sigma,b)$ with $\log p<(1+\varepsilon)\log\vartheta$. Let $\Xi\ge\Xi_0$. By Lemma~\ref{om:lem:lohi} with $\eta=(1+\varepsilon)\log\vartheta-\log p$, $B_1(\kappa^0_{\Xi,j},\beta)\ge\log p$ on a set in $\mathcal U$.

By Lemma~\ref{dm:lem:sep}(c) ($\beta^{[\delta]}=\beta$), (d) (separations $0$, $1$, weight $\delta$, column dilations $1$) and (b),
\[
 \delta B_1(\kappa^0_{\Xi,j},\beta)=B_\delta(\kappa_{\Xi,j},\beta)\le(1-\delta)B_0(\kappa_{\Xi,j},\beta)+\delta B_1(\kappa_{\Xi,j},\beta)=\delta B_1(\kappa_{\Xi,j},\beta).
\]
By Lemma~\ref{dm:lem:sep}(a), $\mathcal L((\kappa_{\Xi,j},0),(\beta,0);(1))=e^{B_1(\kappa_{\Xi,j},\beta)}\ge e^{B_1(\kappa^0_{\Xi,j},\beta)}\ge p$ on this set.

(I1) \emph{Step 1. Let $y\ge0$ and $m>yb$. There is $\Xi_1$ such that for $\Xi\ge\Xi_1$, $B_\delta(\kappa_{\Xi,j},\lambda^{[y]})\le m$ on a set in $\mathcal U$.} Fix $0<\vartheta<1-\Phi(\sigma,b)$ and $C=1-(1+\varepsilon)\log\vartheta$. Choose $\Xi_1\ge\Xi_0$ with $\delta\varepsilon\Xi\ge y$ and $y(b+\Xi^{-1}\log\Xi+C/(\varepsilon\Xi))<m$ for $\Xi\ge\Xi_1$. Let $\Xi\ge\Xi_1$; by Lemma~\ref{om:lem:lohi} with $\eta=1$, on a set in $\mathcal U$,
\[
 B_1(\kappa^0_{\Xi,j},\lambda^{[\varepsilon\Xi]})\le\varepsilon\Xi b+\varepsilon\log\Xi+C .
\]
Let $\varpi=y/(\delta\varepsilon\Xi)\in[0,1]$. Lemma~\ref{dm:lem:sep}(d) (separations $\delta,\delta$, column dilations $0$, $\delta\varepsilon\Xi$, weight $\varpi$), (e), (c) and the last line before Lemma~\ref{om:lem:H} give
\[
 \begin{aligned}
 B_\delta(\kappa_{\Xi,j},\lambda^{[y]})&\le(1-\varpi)B_\delta(\kappa_{\Xi,j},\lambda^{[0]})+\varpi B_\delta(\kappa_{\Xi,j},\lambda^{[\delta\varepsilon\Xi]})\\
 &\le(1-\varpi)B_\delta(\beta,\lambda^{[0]})+\varpi\delta B_1(\kappa^0_{\Xi,j},\lambda^{[\varepsilon\Xi]})\le\varpi\delta(\varepsilon\Xi b+\varepsilon\log\Xi+C)\\
 &=y\Bigl(b+\frac{\log\Xi}\Xi+\frac C{\varepsilon\Xi}\Bigr)<m .
 \end{aligned}
\]
\emph{Step 2.} Let $y\ge0$ and $p>e^{yb}$. Choose $m$ with $yb<m<\log p$, put $K'=y^2\sigma^2/(2\delta)+1$, choose $\varpi\in(0,1]$ with $(1-\varpi)m+\varpi K'<\log p$, and let $S_\varpi=\delta+(1-\delta)/\varpi\ge\delta$, so $(1-\varpi)\delta+\varpi S_\varpi=1$. By Lemma~\ref{dm:lem:sep}(d) (separations $\delta$, $S_\varpi$, column dilations $y,y$) and (e),
\[
 B_1(\kappa_{\Xi,j},\lambda^{[y]})\le(1-\varpi)B_\delta(\kappa_{\Xi,j},\lambda^{[y]})+\varpi B_{S_\varpi}(\beta,\lambda^{[y]}).
\]
By \eqref{om:eq:Bs},
\[
 B_{S_\varpi}(\beta,\lambda^{[y]})\to y^2\sigma^2/(2S_\varpi)\le y^2\sigma^2/(2\delta)<K',
\]
so $B_{S_\varpi}(\beta,\lambda^{[y]})<K'$ on a set in $\mathcal U$. With Step 1 for this $m$, for $\Xi\ge\Xi_1$ we get $B_1(\kappa_{\Xi,j},\lambda^{[y]})<(1-\varpi)m+\varpi K'<\log p$ on a set in $\mathcal U$. By Lemmas~\ref{dm:lem:sep}(a) and~\ref{dm:lem:red}(b), $\mathcal L((\kappa_{\Xi,j},0),(\lambda^{I,j}(x^{(y)}),0);(1))=e^{B_1(\kappa_{\Xi,j},\lambda^{[y]})}<p$ there.
\end{proof}


\section{Separation and the slice identity}\label{nf:heading258}
\sectionopening{In this section, we compare the same lists at two separations. The comparison supplies the lower bound in the slice identity. We begin in \S\ref{ts:sss:ts} with comparison at two separations.}

\subsection{Comparison at two separations}\label{ts:sss:ts}
We compare the regularized values of tensors whose three distinguished legs lie on the vertical axis at the heights $0$, $h$ and $s$, $0<h\le s$, for the two separations $h$ and $s$ of the upper leg (Theorem~\ref{ts:thm:finite}), and we translate the result into an inequality for the values of planar lists at two separations (Definition~\ref{ts:def:sep}, Proposition~\ref{ts:prop:lists}). The two separations will give the estimate for slices in \S\ref{sl:sss:sl}.

The tools are the two rules for sums (Lemma~\ref{ts:lem:basic}(d)), the degeneration of a graded tensor (Lemma~\ref{ts:lem:deg}), the exchange of the two outputs (Lemma~\ref{ts:lem:exch}), and the replacement of a factor in the presence of an arbitrary summand (Lemma~\ref{ts:lem:repl}), which rests on the value of a conditional product (Lemma~\ref{ts:lem:cond}).

Proposition~\ref{ts:prop:lists} is used in \S\ref{sl:sss:sl} for the slice identity. We use the notation of \S\ref{pm:sss:notation}, the calculus of \S\S\ref{pt:sss:tensor}--\ref{pt:sss:flat}, the regularized values of Lemma~\ref{lc:lem:reg}, the grouping and transport rules of Lemmas~\ref{rl:lem:group}, \ref{rl:lem:transport} and \eqref{gp:eq:transp}, the block lower bound of Lemma~\ref{rl:lem:block}, and the planar lists of Definition~\ref{gp:def:plist}. In \cite{abcQ} this is \S48.1.

Throughout, $F$ is a flat. For a tensor $T\ne0$ with weights $\operatorname{wt}$ and positions $y$ we write $\mathcal W(T)=\mathcal W_F(T,\operatorname{wt};y)$ when the weights and positions are clear, and $P_n(T)$ for the maxima of Lemma~\ref{lc:lem:reg}; by Lemma~\ref{lc:lem:reg}(b), $P_n(T)\le\mathcal W(T)\le P_n(T)+g_F(y)D\log(n+1)/n$ with $D=\sum_v|X_v|$, so $P_n(T)\to\mathcal W(T)$.

\emph{Values at a separation and diagonal lists.}

\begin{definition}\label{ts:def:sep}
Let $A$ be a finite nonempty set, $\Lambda=\log|A|$, $b=(\mu_k,h'_k)_{k\in\kappa}$, $a=(\lambda_i,h_i)_{i\in\iota}$ tags on planar lists on $A$, $m\in\Q^{\kappa\times\iota}$ and $s>0$. The tensor $T^{(s)}(b,a;m)$ is $T(b,a;m)$ of Definition~\ref{gp:def:plist} with the positions $o'\mapsto(0,s)$, $(k,l)'\mapsto(0,s)+y_l$ (the other positions unchanged) and the weights
\[
 \operatorname{wt}^{(s)}(o,i)=sh_i-c(\lambda_i),\qquad \operatorname{wt}^{(s)}(o',k)=-sh'_k-c(\mu_k),
\]
$0$ on the other letters. Put $\mathcal L^{(s)}(b,a;m)=\exp\bigl((\mathcal W_F(T^{(s)}(b,a;m),\operatorname{wt}^{(s)})-s\Lambda)/s\bigr)$ if $T(b,a;m)\ne0$ and $\mathcal L^{(s)}(b,a;m)=0$ otherwise. A planar list $\delta$ on $A$ is \emph{diagonal} if $y_l=0$ $(l\in L_\delta)$, $c(\delta)=0$ and $T_\delta(\omega,z)=\mathbf 1[z=f(\omega)]$ for an injective map $f:A\to\prod_{l\in L_\delta}X_l$.
\end{definition}

Thus $\mathcal L^{(1)}=\mathcal L$. The base list $\beta_A$ is diagonal ($f=\mathrm{id}$); a product of diagonal lists is diagonal ($f\times f'$); $\delta^{[t]}=\delta$ for a diagonal $\delta$ and $t\ge0$.

\begin{lemma}\label{ts:lem:diag}
Let $\delta$ be a diagonal list on $A$. Every value $\mathcal L^{(s)}(b,a;m)$ $(s>0)$ is unchanged if $\delta$ is replaced by $\beta_A$ in one tag of $b$ or $a$.
\end{lemma}

\begin{proof}
Let $\delta$ be the list of the column tag $i_0$ (for a target tag replace $(i_0,l)$, $o$ by $(k_0,l)'$, $o'$). The legs $(i_0,l)$, $l\in L_\delta$, all have the position $0$; group them to one leg $g$ (Lemma~\ref{rl:lem:group}), with the alphabet $\prod_l(X_l\sqcup\{\varnothing\})$.

On the support of the grouped tensor the letter at $g$ is $f(\omega)$ for some $\omega\in A$ (if $z_o=i_0$) or $(\varnothing)_l$ (otherwise), since $T_\delta(\omega,\cdot)$ vanishes at letters containing $\varnothing$.

The $0/1$ matrices of the bijection $f(\omega)\mapsto\omega$, $(\varnothing)_l\mapsto\varnothing$ between these letters and $A\sqcup\{\varnothing\}$ (identity at the other legs), and of its inverse, map the grouped tensor to the tensor with $\beta_A$ in place of $\delta$ and back, as $\sum_\omega\mathbf 1[z_g=f(\omega)]T_\mu(\omega,\cdot)=\sum_\omega\mathbf 1[\omega'=\omega]T_\mu(\omega,\cdot)$ for $z_g=f(\omega')$.

The weights live on $o$, $o'$ and agree, as $c(\delta)=c(\beta_A)=0$. Lemma~\ref{lc:lem:reg}(c) in both directions gives equal regularized values, and the two tensors vanish together.
\end{proof}

\emph{Vertical tensors.} An \emph{auxiliary family} $H=(L,(X_l),(\varnothing_l),(d_l))_{l\in L}$ consists of a finite set $L$, finite sets $X_l$ with a letter $\varnothing_l\in X_l$, and positions $d_l\in\R^2$; put $R(H)=\max(\{0\}\cup\{|d_l|\})$. For a finite nonempty set $K$, a \emph{vertical tensor} over $(H,K)$ is $P=(O_P,Z_P,T_P,w_P)$ with finite sets $O_P,Z_P$, entries $T_P:O_P\times Z_P\times K\times\prod_lX_l\to\Q$ and weights $w_P:O_P\to\R$. For $0\le h'\le s'$, $P[h',s']$ is the tensor $T_P$ on the legs $\{o,z,t\}\sqcup L$ with the alphabets $O_P,Z_P,K,X_l$, the positions
\[
 y_{h',s'}:\quad o\mapsto(0,0),\quad z\mapsto(0,h'),\quad t\mapsto(0,s'),\quad l\mapsto d_l,
\]
and the weights $w_P$ at $o$ and $0$ at the other legs. For $G>0$ put $E^{h',s'}_G(P)=\exp(\mathcal W(P[h',s'])/G)$ if $T_P\ne0$ and $E^{h',s'}_G(P)=0$ otherwise. We use:
\begin{enumerate}
\item[(i)] the \emph{sum} $P\boxplus Q$: $O_P\sqcup O_Q$, $Z_P\sqcup Z_Q$, the entries of $T_P$ on $O_P\times Z_P\times K\times\prod_lX_l$, those of $T_Q$ on $O_Q\times Z_Q\times\cdots$, $0$ on the mixed words, and the weights $w_P\sqcup w_Q$; the \emph{empty} tensor $\varnothing$ has $O=Z=\varnothing$, and $P\boxplus\varnothing=P$;
\item[(ii)] \emph{domination}: $P\sqsubseteq P'$ if $T_P(a,b,k,x)=\sum_{a',b'}\alpha_{aa'}\beta_{bb'}T_{P'}(a',b',k,x)$ with integral $\alpha\in\Z^{O_P\times O_{P'}}$, $\beta\in\Z^{Z_P\times Z_{P'}}$ and $w_P(a)\le w_{P'}(a')$ whenever $\alpha_{aa'}\ne0$; $P\simeq P'$ if $P\sqsubseteq P'\sqsubseteq P$;
\item[(iii)] \emph{copies}: for $n\ge1$, $nP$ has $O_P\times[n]$, $Z_P\times[n]$, $T_{nP}((a,j),(b,j'),k,x)=\mathbf 1[j=j']T_P(a,b,k,x)$, $w_{nP}(a,j)=w_P(a)$;
\item[(iv)] \emph{restriction}: for $J:\iota\to O_P$, $P|_J$ has $O=\iota$, $Z_P$, the entries $T_P(J(i),b,k,x)$ and the weights $w_P(J(i))$;
\item[(v)] the \emph{lift}: for $P$ over $(H,K')$, $P^\sharp$ over $(H,K)$ has $O_P$, $Z_P\times K'\times K$, $T_{P^\sharp}(a,(b,k',i),k,x)=T_P(a,b,k',x)\mathbf 1[i=k]$ and $w_P$;
\item[(vi)] the tensors $I_K$ ($O=K$, $Z=\{*\}$, $T(a,*,k,x)=\mathbf 1[a=k,\ x=\varnothing]$, $w=0$), $D_w$ ($O=\{*\}$, $Z=K$, $T(*,b,k,x)=\mathbf 1[b=k,\ x=\varnothing]$, $w(*)=w$) and, for $k_0\in K$, $B_g$ ($O=Z=\{*\}$, $T(*,*,k,x)=\mathbf 1[k=k_0,\ x=\varnothing]$, $w(*)=g$), where $x=\varnothing$ means $x_l=\varnothing_l$ $(l\in L)$.
\end{enumerate}
For $0<h\le s$, $G>0$ and $c\ge0$ we write $E_G=E^{h,s}_G$ and $P\le_cP'$ (at $h,s,G$) if $E_G(P\boxplus Q)\le c\,E_G(P'\boxplus Q)$ for every vertical tensor $Q$ over $(H,K)$, including $Q=\varnothing$.

\emph{Main statements.}

\begin{theorem}\label{ts:thm:finite}
Let $H$ be an auxiliary family, $K$ finite nonempty, $0<h\le s$, $R\ge R(H)$, $G\ge s+4R$ and $c=2^{4R/G}$. Let $Y$ be a vertical tensor over $(H,K)$ with $I_K\sqsubseteq Y$, $J:\iota\to O_Y$, $X=Y|_J$ and $g\in\R$ with
\[
 E^{h,h}_h(Y)\le E^{h,h}_h(X)+e^{g/h}.
\]
Then for every $n\ge1$
\[
 n^{h/G}|K|^{s/G}\le c^{2n}\Bigl[n^{h/G}\Bigl(E^{h,s}_G(X)+e^{g/G}|K|^{(s-h)/G}\Bigr)+E^{h,h}_G(X)\,|K|^{(s-h)/G}\Bigr].
\]
\end{theorem}

\begin{proposition}\label{ts:prop:lists}
Let $A$, $\iota$, $\varrho$ be finite sets with $A,\varrho\ne\varnothing$, $\lambda_i$ $(i\in\iota)$ planar lists on $A$ with $r(\lambda_i)\le R$, $\delta_r$ $(r\in\varrho)$ diagonal lists on $A$, $h_i\in\R$, $v\in\Q^{\varrho\times\iota}$, $0<h\le s$, $G\ge s+4R$, $c=2^{4R/G}$, $p>0$, and $b=((\beta_A,0))_{r\in\varrho}$. Put
\[
 \begin{gathered}
 N_h=\mathcal L^{(h)}\bigl(b,(\lambda_i,h_i)_i;v\bigr),\qquad N^+_h=\mathcal L^{(h)}\bigl(b,(\lambda_i,h_i)_i\sqcup(\delta_r,0)_r;[v\,|\,1_\varrho]\bigr),\\
 N_s=\mathcal L^{(s)}\bigl(b,(\lambda_i,\tfrac hsh_i)_i;v\bigr).
 \end{gathered}
\]
If $N^+_h\le N_h+p$, then for every $n\ge1$
\[
 n^{h/G}|\varrho|^{s/G}\le c^{2n}\Bigl[n^{h/G}\Bigl(N_s^{s/G}+p^{h/G}|\varrho|^{(s-h)/G}\Bigr)+N_h^{h/G}|\varrho|^{(s-h)/G}\Bigr].
\]
\end{proposition}

\emph{Rules for vertical tensors.}

\begin{lemma}\label{ts:lem:basic}
Let $H$, $K$ be as above, $R\ge R(H)$, $0\le h'\le s'$, $G>0$, and $P,P',Q$ vertical tensors over $(H,K)$.
\begin{enumerate}
\item[(a)] If $P\sqsubseteq P'$, then $E^{h',s'}_G(P)\le E^{h',s'}_G(P')$. This applies if there are maps $f:O_P\to O_{P'}$, $f':Z_P\to Z_{P'}$ with $T_P(a,b,\cdot)=T_{P'}(f(a),f'(b),\cdot)$ and $w_P\le w_{P'}\circ f$.
\item[(b)] $P\boxplus Q\simeq Q\boxplus P$, $(P\boxplus Q)\boxplus P'\simeq P\boxplus(Q\boxplus P')$, $P\sqsubseteq P\boxplus Q$, $(n+1)P\simeq P\boxplus nP$, $1P\simeq P$; $P\sqsubseteq P'$ implies $P\boxplus Q\sqsubseteq P'\boxplus Q$.
\item[(c)] $g_F(y_{h',s'})\le s'+4R$, $g_F(y_{h',s'}|_{\{o,z\}})=h'$ and $g_F(y_{h',s'}|_{\{o,z\}\cup L})-h'\le4R$.
\item[(d)] If $G\ge s'+4R$, then $E^{h',s'}_G(P\boxplus Q)\le E^{h',s'}_G(P)+E^{h',s'}_G(Q)$. \[
 0<G\le h' \Longrightarrow E^{h',s'}_G(P)+E^{h',s'}_G(Q)\le E^{h',s'}_G(P\boxplus Q).
\]
\item[(e)] $E^{h',s'}_G(nP)=n^{h'/G}E^{h',s'}_G(P)$ $(n\ge1)$.
\item[(f)] For $P$ over $(H,K')$: $E^{h',s'}_G(P^\sharp)=|K|^{(s'-h')/G}E^{h',h'}_G(P)$; for $P,P'$ over $(H,K')$, $(P\boxplus P')^\sharp\sqsubseteq P^\sharp\boxplus P'^\sharp$.
\item[(g)] $E^{h',s'}_G(I_K)=|K|^{s'/G}$ and $E^{h',s'}_G(B_g)=e^{g/G}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $T_P=0$ the left side is $0$. Otherwise $T_P=(\alpha\otimes\beta\otimes\mathrm{id}\otimes\bigotimes_l\mathrm{id})T_{P'}$ with integral matrices whose nonzero entries respect the weights, so Lemma~\ref{lc:lem:reg}(c) applies (and $T_{P'}\ne0$). For maps take $\alpha_{aa'}=\mathbf 1[a'=f(a)]$, $\beta_{bb'}=\mathbf 1[b'=f'(b)]$.

(b) Each $\simeq$ is given by bijections $f:O\to O'$, $f':Z\to Z'$ with $T(a,b,\cdot)=T'(f(a),f'(b),\cdot)$ and $w=w'\circ f$, and (a) applies to $(f,f')$ and to $(f^{-1},f'^{-1})$: for $P\boxplus Q\simeq Q\boxplus P$ and the associativity, the canonical bijections $O_P\sqcup O_Q\to O_Q\sqcup O_P$, $(O_P\sqcup O_Q)\sqcup O_{P'}\to O_P\sqcup(O_Q\sqcup O_{P'})$ and the same on $Z$ (both sides have the entries of $T_P$, $T_Q$, $T_{P'}$ on their blocks and $0$ on the mixed words); for $(n+1)P\simeq P\boxplus nP$, the bijection $O_P\times[n+1]\to O_P\sqcup(O_P\times[n])$, $(a,n)\mapsto a$, $(a,j)\mapsto(a,j)$ $(j<n)$, and the same on $Z_P$, under which $\mathbf 1[j=j']T_P(a,b,\cdot)$ becomes $T_P(a,b,\cdot)$ on the block of $P$, $T_{nP}$ on the block of $nP$, and $0$ on the mixed words; for $1P\simeq P$, $(a,0)\mapsto a$, $(b,0)\mapsto b$.

For $P\sqsubseteq P\boxplus Q$, (a) applies to the inclusions $O_P\subseteq O_P\sqcup O_Q$, $Z_P\subseteq Z_P\sqcup Z_Q$. If $P\sqsubseteq P'$ by $(\alpha,\beta)$, then $P\boxplus Q\sqsubseteq P'\boxplus Q$ by $\alpha\oplus1$, $\beta\oplus1$.

(c) All positions lie in the rectangle $[-R,R]\times[-R,s'+R]$, and the positions of $\{o,z\}\cup L$ in $[-R,R]\times[-R,h'+R]$. By Lemma~\ref{pt:lem:diag} ($g_F$ increases with the set of positions; add the corners as legs) and Theorem~\ref{pt:thm:diag}, $g_F$ is at most half the perimeter of the rectangle, i.e.\ $2R+s'+2R$, resp.\ $2R+h'+2R$; and $g_F$ of two points is their distance.

(d) We may assume $T_P,T_Q\ne0$ (if $T_P=0$, then $P\boxplus Q\simeq Q$ up to the restriction of the alphabets, which does not change regularized values by Lemma~\ref{lc:lem:reg}(c)). Extending $T_P$, $T_Q$ by $0$ to the alphabets of $P\boxplus Q$ does not change their regularized values (Lemma~\ref{lc:lem:reg}(c) for the inclusion and the restriction), and $T_{P\boxplus Q}$ is the sum of the extensions.

Let $W=\mathcal W(P\boxplus Q)$, $W_1=\mathcal W(P)$, $W_2=\mathcal W(Q)$ at $y_{h',s'}$. Upper bound: by Lemma~\ref{lc:lem:reg}(e) with $\Gamma=g_F(y_{h',s'})\le G$ by (c), $e^{W/\Gamma}\le e^{W_1/\Gamma}+e^{W_2/\Gamma}$, and $(x_1^{1/\Gamma}+x_2^{1/\Gamma})^{\Gamma}\le(x_1^{1/G}+x_2^{1/G})^G$ for $x_1,x_2>0$ (the $\ell^q$ norm decreases in $q$).

Lower bound: if $h'>0$, Lemma~\ref{rl:lem:block} with $S=\{o,z\}$, $\lambda_o(a)=1$ for $a\in O_P$, $=2$ for $a\in O_Q$, likewise $\lambda_z$, $c_o$, $c_z$ the identity and $c_v$ constant at $t$ and $l\in L$ (the weights vanish there), and $g_F(y_{h',s'}|_S)=h'$ give $e^{W/h'}\ge e^{W_1/h'}+e^{W_2/h'}$; and $(x_1^{1/h'}+x_2^{1/h'})^{h'}\ge(x_1^{1/G}+x_2^{1/G})^G$ for $G\le h'$.

(e) Let $T=T_P\ne0$. The tensor $T\otimes\mathrm{Eq}^{\{o,z\}}_{[n]}$ of Lemma~\ref{lc:lem:reg}(d), with the letters $(a,j)$ at $o$ and $(b,j')$ at $z$, has the entries $\mathbf 1[j=j']T_P(a,b,k,x)$ and the weights $w_P(a)$ at $(a,j)$; it is $T_{nP}$. By Lemma~\ref{lc:lem:reg}(d) for the value system of Lemma~\ref{lc:lem:Fvs}, with $\gamma(\{o,z\})=g_F(y_{h',s'}|_{\{o,z\}})=h'$ by (c), $\mathcal W(nP)=\mathcal W(P)+h'\log n$.

(f) Let $T_P\ne0$. Let $\Pi$ be the tensor on the legs $o,z,t',z'',t$ and $L$ with the alphabets $O_P,Z_P,K',K,K,X_l$, the positions $(0,0),(0,h'),(0,h'),(0,h'),(0,s'),d_l$ and weights $w_P$ at $o$. Its entries are
\[
 \Pi(a,b,k',i,k,x)=T_P(a,b,k',x)\mathbf 1[i=k].
\]
Grouping $z,t',z''$ to the leg $z$ gives $P^\sharp[h',s']$, so $\mathcal W(P^\sharp[h',s'])=\mathcal W(\Pi)$ by Lemma~\ref{rl:lem:group}. $\Pi$ is $\widetilde T\otimes\mathrm{Eq}^{\{z'',t\}}_K$ up to the relabelling $(*,i)\mapsto i$ at $z''$, $t$, where $\widetilde T$ is the trivial extension of $P[h',h']$ (legs $o,z,t',L$) to the one-letter legs $z'',t$; the types of $\widetilde T$ are those of $P[h',h']$ with the same values (Lemma~\ref{pt:lem:basic}(d)) and weights.

Lemma~\ref{lc:lem:reg}(d) with $\gamma(\{z'',t\})=s'-h'$ gives
\[
 \mathcal W(P^\sharp[h',s'])=\mathcal W(P[h',h'])+(s'-h')\log|K|.
\]
The domination is (a) with the identity at $o$ and $(b,k',i)\mapsto(b,k',i)$ in the summand of $b$.

(g) The tensor $I_K[h',s']$ vanishes outside the letters $\varnothing_l$ at $l\in L$; restricted to them it is $\mathrm{Eq}^{\{o,t\}}_K$ with one-letter legs $z,l$, with the weights $0$ (Lemma~\ref{lc:lem:reg}(c) for the inclusion and the restriction).

By \eqref{dm:eq:const}, \eqref{pt:eq:diag} and Lemma~\ref{pt:lem:basic}(d), $\mathcal W=s'\log|K|$. $B_g[h',s']$ has one nonzero entry $1$; restricted to its letters it is the constant $1$ with the constant weight $g$ at $o$, so $\mathcal W=g$ by \eqref{dm:eq:const} and Lemma~\ref{pt:lem:basic}(a).
\end{proof}

The relation $\le_c$ satisfies, for $c,c'\ge0$: $P\sqsubseteq P'$ implies $P\le_1P'$ (by (a), (b)); $P\le_cP'\le_{c'}P''$ implies $P\le_{cc'}P''$; $P\le_cP'$ implies $P\boxplus C\le_cP'\boxplus C$ and $C\boxplus P\le_cC\boxplus P'$ (apply the definition to $C\boxplus Q$ and use (b)). Hence
\begin{equation}\label{ts:eq:iter}
 P\boxplus C\le_cP'\boxplus C\ \Longrightarrow\ nP\boxplus C\le_{c^n}nP'\boxplus C\qquad(n\ge1):
\end{equation}
for $n=1$ use $1P\simeq P$; and $(n+1)P\boxplus C\simeq P\boxplus(nP\boxplus C)\le_{c^n}P\boxplus(nP'\boxplus C)\simeq nP'\boxplus(P\boxplus C)\le_cnP'\boxplus(P'\boxplus C)\simeq(n+1)P'\boxplus C$.

\begin{lemma}\label{ts:lem:deg}
Let $T\ne0$ be a tensor on the legs $V$ with positions $y$ and weights $\operatorname{wt}$, $e_v:X_v\to\N$ $(v\in V)$ and $e\in\N$ with $\sum_ve_v(x_v)\ge e$ whenever $T(x)\ne0$, and let $T_e(x)=T(x)\mathbf 1[\sum_ve_v(x_v)=e]$. If $T_e\ne0$, then $\mathcal W(T_e)\le\mathcal W(T)$.
\end{lemma}

\begin{proof}
Let $A_v(t)$ be the diagonal matrix with the entries $t^{e_v(x_v)}$. Then $(\otimes_vA_v(t))T\in t^eT_e+t^{e+1}\Q[t]$ entrywise. The matrices $A_v(t)^{\otimes n}$ are diagonal, so they commute with the restriction to a type: $(\otimes_vA_v(t)^{\otimes n})T^{(n,\tau)}\in t^{ne}T_e^{(n,\tau)}+t^{ne+1}\Q[t]$.

By Lemma~\ref{pt:lem:poly}, $F(T_e^{(n,\tau)};y)\le F(T^{(n,\tau)};y)$ if $T_e^{(n,\tau)}\ne0$ (then $T^{(n,\tau)}\ne0$), with the same weight $\langle\operatorname{wt},\tau\rangle$. So $P_n(T_e)\le P_n(T)$ for all $n$.
\end{proof}

\begin{lemma}[Exchange of the two outputs]\label{ts:lem:exch}
Let $Y$ be a vertical tensor over $(H,K)$, $J:\iota\to O_Y$ and $X=Y|_J$. Then $Y\boxplus X^\sharp\le_1Y^\sharp\boxplus X$ at every $0<h\le s$, $G>0$.
\end{lemma}

\begin{proof}
Let $Q$ be a vertical tensor over $(H,K)$ and $Z^\sharp=Z_Y\times K\times K$. Let $M$ have $O_M=O_Y\sqcup\iota\sqcup O_Q$, $Z_M=Z_Y\sqcup Z^\sharp\sqcup Z_Q$, the weights $w_Y$, $w_Y\circ J$, $w_Q$, and the entries
\[
 T_M(a,b,\cdot)=\begin{cases}T_Y(a,b,\cdot),&a\in O_Y,\ b\in Z_Y,\\ T_{Y^\sharp}(a,b,\cdot),&a\in O_Y,\ b\in Z^\sharp,\\ T_{Y^\sharp}(J(a),b,\cdot),&a\in\iota,\ b\in Z^\sharp,\\ T_Q(a,b,\cdot),&a\in O_Q,\ b\in Z_Q,\end{cases}
\]
and $0$ otherwise. With $e_o=1$ on $O_Y\sqcup O_Q$, $e_o=0$ on $\iota$, $e_z=1$ on $Z^\sharp$, $e_z=0$ on $Z_Y\sqcup Z_Q$ and $0$ at the other legs, the four blocks have the grades $1,2,1,1$, and $(T_M)_1$ is $T_{Y\boxplus X^\sharp\boxplus Q}$ (as $T_{X^\sharp}(i,\cdot)=T_{Y^\sharp}(J(i),\cdot)$), with the same weights. By Lemma~\ref{ts:lem:deg}, $E_G(Y\boxplus X^\sharp\boxplus Q)\le E_G(M)$. Next $M\sqsubseteq Y^\sharp\boxplus X\boxplus Q$ by the integral matrices
\[
 \alpha:\ a\mapsto e_a,\ \ i\mapsto e_{J(i)}-e_i,\ \ q\mapsto e_q;\qquad \beta:\ b\mapsto\sum_{k\in K}e_{(b,k,k)}+e_b,\ \ (b,k',i)\mapsto e_{(b,k',i)},\ \ q\mapsto e_q,
\]
for $a\in O_Y$, $i\in\iota$, $q\in O_Q$ resp.\ $Z_Q$, $b\in Z_Y$, where $e_a,e_{(b,k',i)}$ are letters of $Y^\sharp$ and $e_i,e_b$ letters of $X$. Indeed, for $a\in O_Y$, $b\in Z_Y$: $\sum_kT_{Y^\sharp}(a,(b,k,k),k_t,x)=T_Y(a,b,k_t,x)$; for $i\in\iota$, $b\in Z_Y$: $T_Y(J(i),b,\cdot)-T_X(i,b,\cdot)=0$; for $i\in\iota$, $b'\in Z^\sharp$: $T_{Y^\sharp}(J(i),b',\cdot)$; the other blocks are immediate.

The weights agree along $\alpha$ ($w_{X}(i)=w_Y(J(i))$). By Lemma~\ref{ts:lem:basic}(a),(b), $E_G(M)\le E_G(Y^\sharp\boxplus X\boxplus Q)$.
\end{proof}

\emph{Conditional products and replacement.}

\begin{lemma}\label{ts:lem:cond}
Let $T\ne0$ be a tensor on the legs $V$ with positions $y$ and weights $\operatorname{wt}$, $v_0\in V$, $\mathcal E\subseteq X_{v_0}$, and $S\subseteq V$ with $v_0\in S$ and maps $\lambda_u:X_u\to\{0,1\}$ $(u\in S)$ such that $\lambda_{v_0}=\mathbf 1_{\mathcal E}$ and $T(x)\ne0\Rightarrow\lambda_u(x_u)=\lambda_{v_0}(x_{v_0})$ $(u\in S)$.

Let $P\ne0$ be a tensor on legs $V'$ disjoint from $V$, with alphabets $X'_{v'}$, positions $y'$ and weights $\operatorname{wt}'$, and $-$ a new letter. Let $C$ be the tensor on $V\sqcup V'$ with the alphabets $X_v$, $X'_{v'}\sqcup\{-\}$, the positions $y\sqcup y'$, the weights $\operatorname{wt}$, $\operatorname{wt}'$ ($0$ at $-$) and
\[
 C(x,\eta)=T(x)\cdot\begin{cases}P(\eta),&x_{v_0}\in\mathcal E,\ \eta_{v'}\ne-\ (v'\in V'),\\ 1,&x_{v_0}\notin\mathcal E,\ \eta_{v'}=-\ (v'\in V'),\\ 0,&\text{otherwise}.\end{cases}
\]
Let $T^+$ be $T$ with the weights $\operatorname{wt}(v_0,x)+\mathcal W(P)\mathbf 1_{\mathcal E}(x)$ at $v_0$. Then, with $\Delta=g_F((y\sqcup y')|_{S\sqcup V'})-g_F(y|_S)$,
\[
 \mathcal W(T^+)\le\mathcal W(C)\le\mathcal W(T^+)+\Delta\log2 .
\]
\end{lemma}

\begin{proof}
For a word $x$ of length $n$ at the legs $V$ let $A(x)=\{k<n:x_{v_0}(k)\in\mathcal E\}$. For $A\subseteq[n]$ with $|A|=a$ and a word $w$ of length $a$ over $X'_{v'}$, let $\operatorname{exp}_A(w)$ be the word of length $n$ with the letters of $w$ in increasing order at the places of $A$ and $-$ elsewhere. On the support of $C^{\otimes n}$, $\eta_{v'}=\operatorname{exp}_{A(x)}(w_{v'})$ for a unique $w$, and
\begin{equation}\label{ts:eq:cond}
 C^{\otimes n}\bigl(x,\operatorname{exp}_{A(x)}(w)\bigr)=T^{\otimes n}(x)\,P^{\otimes a}(w),\qquad a=|A(x)| .
\end{equation}
A type $\tau''$ of $C$ consists of a type $\tau$ of $T$ at $V$ and, at $V'$, of $n-a$ letters $-$ and a type $\tau'$ of $P$ of length $a$, where $a=\sum_{x\in\mathcal E}\tau_{v_0}(x)$ is determined by $\tau$; and $\langle\operatorname{wt}_C,\tau''\rangle=\langle\operatorname{wt},\tau\rangle+\langle\operatorname{wt}',\tau'\rangle$.

If $a=0$, then $C^{(n,\tau'')}$ is $T^{(n,\tau)}$ with the single letter $-^n$ at $V'$, so $F(C^{(n,\tau'')})=F(T^{(n,\tau)})$ (Lemma~\ref{pt:lem:basic}(d)); let now $a\ge1$ and write $\Pi=T^{(n,\tau)}\boxtimes P^{(a,\tau')}$ on $V\sqcup V'$, so $F(\Pi)=F(T^{(n,\tau)};y)+F(P^{(a,\tau')};y')$ if $\Pi\ne0$ (Lemma~\ref{pt:lem:basic}(d)).

\emph{Lower bound.} Let $T^{(n,\tau)}\ne0$ and $a\ge1$; choose $\tau'$ with $F(P^{(a,\tau')})+\langle\operatorname{wt}',\tau'\rangle=aP_a(P)\ge a\mathcal W(P)-g_F(y')D'\log(a+1)$, $D'=\sum_{v'}|X'_{v'}|$. The $0/1$ matrices $\mathbf 1[\eta_{v'}=\operatorname{exp}_A(w_{v'})\text{ for some }A]$ at $v'\in V'$ (mapping $\eta$ to the word $w$ of its letters $\ne-$), with the identity at $V$, map $C^{(n,\tau'')}$ to $\Pi$ by \eqref{ts:eq:cond}. By (V2) of \S\ref{pm:sss:notation},
\[
 nP_n(C)\ge F(T^{(n,\tau)})+\langle\operatorname{wt},\tau\rangle+a\mathcal W(P)-g_F(y')D'\log(n+1).
\]
This also holds for $a=0$. Maximizing over $\tau$, $P_n(C)\ge P_n(T^+)-g_F(y')D'\log(n+1)/n$; as $P_n\to\mathcal W$ for both tensors, $\mathcal W(C)\ge\mathcal W(T^+)$.

\emph{Upper bound.} Let $C^{(n,\tau'')}\ne0$ and $a\ge1$. The indices $c_u(x_u)=\{k:\lambda_u(x_u(k))=1\}\in M=\{A\subseteq[n]\}$ $(u\in S)$ satisfy \eqref{pt:eq:common} on the support of $\Pi$, with the common value $A(x)$. Let $V'=\{v'_1,\dots,v'_r\}$ and apply \eqref{gp:eq:transp} successively to $q=v'_j$ with the set $S\cup\{v'_1,\dots,v'_{j-1}\}$ (the index at $v'_{j'}$, $j'<j$, is the recorded component).

The increases telescope to $n\Delta\log2$, as $|M|=2^n$. On the result, with the letters $(w_{v'},A_{v'})$ at $v'\in V'$, the $0/1$ matrices $\mathbf 1[\eta_{v'}=\operatorname{exp}_{A_{v'}}(w_{v'})]$ give $C^{(n,\tau'')}$ by \eqref{ts:eq:cond}. Hence, by (V2) of \S\ref{pm:sss:notation} and $F(P^{(a,\tau')})+\langle\operatorname{wt}',\tau'\rangle\le aP_a(P)\le a\mathcal W(P)$,
\[
 F(C^{(n,\tau'')})+\langle\operatorname{wt}_C,\tau''\rangle\le F(T^{(n,\tau)})+\langle\operatorname{wt},\tau\rangle+a\mathcal W(P)+n\Delta\log2\le n\mathcal W(T^+)+n\Delta\log2,
\]
also for $a=0$. Divide by $n$ and take the supremum.
\end{proof}

\begin{lemma}[Replacement in the presence of a summand]\label{ts:lem:repl}
Let $0<h\le s$, $R\ge R(H)$, $P$, $P'$ vertical tensors over $(H,K')$, $(H,K'')$ with $T_P\ne0$ and $E^{h,h}_h(P)\le E^{h,h}_h(P')$. Then $P^\sharp\le_{c^2}P'^\sharp$ at $h,s,G$ for every $G>0$, $c=2^{4R/G}$.
\end{lemma}

\begin{proof}
Let $Q$ be a vertical tensor over $(H,K)$ and $w=\mathcal W(P[h,h])$. We show
\begin{equation}\label{ts:eq:repl}
 \bigl|\mathcal W\bigl((P^\sharp\boxplus Q)[h,s]\bigr)-\mathcal W\bigl((D_w\boxplus Q)[h,s]\bigr)\bigr|\le4R\log2 .
\end{equation}
The same holds for $P'$ with $w'=\mathcal W(P'[h,h])\ge w$ ($T_{P'}\ne0$, as $E^{h,h}_h(P')\ge E^{h,h}_h(P)>0$), and $D_w\boxplus Q\sqsubseteq D_{w'}\boxplus Q$ by Lemma~\ref{ts:lem:basic}(a); so
\[
 E_G(P^\sharp\boxplus Q)\le2^{4R/G}E_G(D_w\boxplus Q)\le2^{4R/G}E_G(D_{w'}\boxplus Q)\le c^2E_G(P'^\sharp\boxplus Q).
\]

Let $T=(D_0\boxplus Q)[h,s]$ on the legs $V=\{o,z,t\}\sqcup L$, $v_0=o$, $\mathcal E=\{*\}$, $S=\{o,z\}$, $\lambda_o=\mathbf 1[\cdot=*]$, $\lambda_z=\mathbf 1[\cdot\in K]$ (the letters of $Z_{D_0}=K$); then $T^+=(D_w\boxplus Q)[h,s]$. Let $P[h,h]$ be placed on new legs $o',z',t',l'$ $(l\in L)$ with the positions $(0,0),(0,h),(0,h),d_l$, and let $C$ be as in Lemma~\ref{ts:lem:cond}.

The positions of $S\sqcup V'$ are those of $\{o,z\}\cup L$, so $\Delta\le4R$ by Lemma~\ref{ts:lem:basic}(c), and
\[
 \mathcal W(T^+)\le\mathcal W(C)\le\mathcal W(T^+)+4R\log2.
\]

Group $C$ by $o'\mapsto o$, $z',t'\mapsto z$, $l'\mapsto l$ (equal positions); by Lemma~\ref{rl:lem:group} the grouped tensor $C_\pi$ at $y_{h,s}$ has $\mathcal W(C_\pi)=\mathcal W(C)$. Let $X=(P^\sharp\boxplus Q)[h,s]$ and $X^{\rm lab}$ the tensor $X$ with the letter $(x_l,\lambda(x))$ at $l\in L$, $\lambda(x)=1$ if $x_o\in O_P$ and $\lambda(x)=2$ if $x_o\in O_Q$. The letterwise maps
\[
 \begin{gathered}
 o:\ (*,a)\mapsto a,\ (a_Q,-)\mapsto a_Q;\qquad z:\ (k,b,k')\mapsto(b,k',k),\ (b_Q,-,-)\mapsto b_Q;\\
 l:\ (\varnothing_l,x)\mapsto(x,1),\ (x,-)\mapsto(x,2)
 \end{gathered}
\]
($a\in O_P$, $b\in Z_P$, $k'\in K'$, $k\in K$, $x\in X_l$, $a_Q\in O_Q$, $b_Q\in Z_Q$; the identity at $t$) are injective, and every word in the support of $C_\pi$ or $X^{\rm lab}$ consists of letters in their domains, resp.\ images.

On these words the entries agree: $C_\pi=T_{D_0}(*,k,k_t,\varnothing)\,T_P(a,b,k',x)=\mathbf 1[k=k_t]T_P(a,b,k',x)=T_{P^\sharp}(a,(b,k',k),k_t,x)$ in the first summand, and $T_Q$ in the second; and the weights agree ($0+w_P(a)$, resp.\ $w_Q(a_Q)+0$).

By Lemma~\ref{lc:lem:reg}(c) in both directions, $\mathcal W(C_\pi)=\mathcal W(X^{\rm lab})$. Finally $X\preceq_\Z X^{\rm lab}$ by summing out the second component at $l$, so $\mathcal W(X)\le\mathcal W(X^{\rm lab})$; and Lemma~\ref{rl:lem:transport}, applied successively to the legs $l\in L$ with the indices $\lambda$ on $\{o,z\}$, gives $\mathcal W(X^{\rm lab})\le\mathcal W(X)+4R\log2$ by Lemma~\ref{ts:lem:basic}(c). Combining, \eqref{ts:eq:repl} follows.
\end{proof}

\emph{Proof of Theorem~\ref{ts:thm:finite}.} All relations $\le_c$ are at $h,s,G$. Since $I_K\sqsubseteq Y$ and $T_{I_K}\ne0$, $T_Y\ne0$. By the hypothesis, Lemma~\ref{ts:lem:basic}(g) and (d) (lower bound at $(h,h)$ with $G=h$),
\[
 E^{h,h}_h(Y)\le E^{h,h}_h(X)+E^{h,h}_h(B_g)\le E^{h,h}_h(X\boxplus B_g).
\]
Lemma~\ref{ts:lem:repl} with $P=Y$, $P'=X\boxplus B_g$ (both over $(H,K)$) and Lemma~\ref{ts:lem:basic}(f) give $Y^\sharp\le_{c^2}(X\boxplus B_g)^\sharp\le_1X^\sharp\boxplus B_g^\sharp$. With Lemma~\ref{ts:lem:exch} and the rules for $\le_c$,
\[
 I_K\boxplus X^\sharp\le_1Y\boxplus X^\sharp\le_1Y^\sharp\boxplus X\le_{c^2}(X^\sharp\boxplus B_g^\sharp)\boxplus X\simeq(X\boxplus B_g^\sharp)\boxplus X^\sharp .
\]
By \eqref{ts:eq:iter} with $C=X^\sharp$,
\[
 nI_K\boxplus X^\sharp\le_{c^{2n}}n(X\boxplus B_g^\sharp)\boxplus X^\sharp .
\]
Take $Q=\varnothing$. By Lemma~\ref{ts:lem:basic}(a),(b),(e),(g), the left side satisfies $E_G(nI_K\boxplus X^\sharp)\ge E_G(nI_K)=n^{h/G}|K|^{s/G}$. By Lemma~\ref{ts:lem:basic}(d) (upper bound, $G\ge s+4R$), (e), (f), (g),
\[
 E_G\bigl(n(X\boxplus B_g^\sharp)\boxplus X^\sharp\bigr)\le n^{h/G}\bigl(E_G(X)+e^{g/G}|K|^{(s-h)/G}\bigr)+E^{h,h}_G(X)|K|^{(s-h)/G}.\qquad\qed
\]

\emph{Proof of Proposition~\ref{ts:prop:lists}.} By Lemma~\ref{ts:lem:diag} we may assume $\delta_r=\beta_A$. Let $H$ have the legs $(i,l)$ $(i\in\iota$, $l\in L_{\lambda_i})$ with the alphabets $X_l\sqcup\{\varnothing\}$, the letters $\varnothing$ and the positions $y_l$, so $R(H)\le R$; let $K=\varrho\times A$. Let $X$ have $O_X=\iota$, $Z_X=\{*\}$, $w_X(i)=hh_i-c(\lambda_i)$ and
\[
 T_X(i,*,(r,\omega),x)=v_{ri}\,T_{\lambda_i}\bigl(\omega,x_{(i,\cdot)}\bigr)\mathbf 1\bigl[x_{(i',l)}=\varnothing\ (i'\ne i)\bigr],
\]
and let $Y$ have $O_Y=\iota\sqcup K$, $Z_Y=\{*\}$, $Y|_\iota=X$, $T_Y(k',*,k,x)=\mathbf 1[k'=k,\ x=\varnothing]$ and $w_Y(k')=0$ for $k'\in K$. Then $I_K\sqsubseteq Y$ by Lemma~\ref{ts:lem:basic}(a) (inclusion maps).

\emph{Identification.} Let $s'\in\{h,s\}$ and $a=(\lambda_i,\frac h{s'}h_i)_i$. In $T^{(s')}(b,a;v)$ group the legs $o'$ and $(r,*)'$ $(r\in\varrho)$, all at $(0,s')$, to one leg $t$. On the support the letter at $t$ is $(r,(z_{(r',*)'})_{r'})$ with $z_{(r,*)'}=\omega\in A$ and $z_{(r',*)'}=\varnothing$ $(r'\ne r)$; relabel it as $(r,\omega)\in K$.

The weight at $o'$ is $-s'\cdot0-c(\beta_A)=0$, and at $o$ it is $s'\frac h{s'}h_i-c(\lambda_i)=w_X(i)$. The entries become $v_{ri}\sum_{\omega'}T_{\lambda_i}(\omega',x_{(i,\cdot)})\mathbf 1[\omega'=\omega]$ with $\varnothing$ at the other columns, i.e.\ $T_X$; the one-letter leg $z$ at $(0,h)$ does not change values (Lemma~\ref{pt:lem:basic}(d)).

By Lemmas~\ref{rl:lem:group} and~\ref{lc:lem:reg}(c), $\mathcal W(X[h,s'])=\mathcal W_F(T^{(s')}(b,a;v),\operatorname{wt}^{(s')})$, so $E^{h,s}_G(X)=(|A|N_s)^{s/G}$ and $E^{h,h}_G(X)=(|A|N_h)^{h/G}$ (also when they vanish). In $T^{(h)}(b,(\lambda_i,h_i)_i\sqcup(\beta_A,0)_r;[v\,|\,1_\varrho])$ group in addition $o$ with the legs $(r',*)$ of the added columns (all at $0$); on the support the letter at $o$ is $i\in\iota$ (with $\varnothing$ at all $(r',*)$) or $r'\in\varrho$ with $\omega'$ at $(r',*)$ and $\varnothing$ elsewhere; relabel the latter as $(r',\omega')\in K$.

The entry of the added column $r'$ against $t=(r,\omega)$ is $\mathbf 1[r=r']\mathbf 1[\omega'=\omega]$ with $\varnothing$ at all $(i,l)$, and its weight is $h\cdot0-c(\beta_A)=0$. Hence $E^{h,h}_h(Y)=|A|N^+_h$ and $E^{h,h}_h(X)=|A|N_h$.

With $g=h\log(|A|p)$ the hypothesis reads $E^{h,h}_h(Y)\le E^{h,h}_h(X)+e^{g/h}$. Theorem~\ref{ts:thm:finite} gives, with $|K|=|\varrho||A|$ and $e^{g/G}=(|A|p)^{h/G}$,
\[
 n^{h/G}(|\varrho||A|)^{s/G}\le c^{2n}\Bigl[n^{h/G}\Bigl((|A|N_s)^{s/G}+(|A|p)^{h/G}(|\varrho||A|)^{(s-h)/G}\Bigr)+(|A|N_h)^{h/G}(|\varrho||A|)^{(s-h)/G}\Bigr];
\]
divide by $|A|^{s/G}$. \qed


\subsection{The slice identity for covector lists}\label{sl:sss:sl}
We prove item (S) of Proposition~\ref{ex2:inp:core} (Proposition~\ref{sl:prop:S}). The lower bound for the added base columns is obtained from the comparison at two separations (Proposition~\ref{ts:prop:lists}) in the limit of shrinking lists (Lemmas~\ref{sl:lem:sep} and~\ref{sl:lem:fro}), and is sharpened by tensor powers of the system of lists (Lemmas~\ref{sl:lem:prod}--\ref{sl:lem:low}), using a realization (Proposition~\ref{rl:inp:real}) and the modular law of relative lengths (Lemma~\ref{sl:lem:mod}).

The upper bound comes from the domination $c\preceq_{N'}c_0$ in a realization (Lemma~\ref{rq:lem:dom}, Lemma~\ref{sl:lem:up}). We use the planar lists and tags of Definition~\ref{gp:def:plist}, the values at a separation and diagonal lists of Definition~\ref{ts:def:sep}, the dilations $\lambda^{[t]}$ before Lemma~\ref{ex2:lem:refl}, the tagged ranks of Definitions~\ref{rl:def:rank} and~\ref{rl:def:realrank} and the notation $[v\,|\,w]$ of \S\ref{md:sss:realfproof}. In \cite{abcQ} this is \S48.2.

\emph{Main statement.}

\begin{proposition}\label{sl:prop:S}
Let $G$ be a homogeneous flat, $S'$ a set with an ultrafilter $\mathcal V'$, $A_\sigma$ $(\sigma\in S')$ finite sets, nonempty for $\sigma$ in a set $S'_0\in\mathcal V'$, $C'$ a set, $c_0\in C'$, and $u(c,\sigma)$ $(c\in C'$, $\sigma\in S'_0)$ planar lists on $A_\sigma$ with $u(c_0,\sigma)=\beta_{A_\sigma}$, such that for every $c$ there is $B=B_c\ge1$ (fixed for each $c$) with $r(u(c,\sigma))\le B$ for $\sigma$ in a set in $\mathcal V'$ and, for every $\eta\in(0,1]$, $\mathcal L_G((\beta_{A_\sigma},0),(u(c,\sigma)^{[\eta]},0);(1))\le B$ for $\sigma$ in a set in $\mathcal V'$.

Let $\mathcal V''$ be the ultrafilter of the sets $X\subseteq\N\times S'$ with $\{m:\{\sigma:(m,\sigma)\in X\}\in\mathcal V'\}\in\mathcal U$, and let $N'$ be a tagged rank on $(C',\{*\})$ with
\[
 N'(b,a;m)=\lim_{\mathcal V''}\mathcal L_G\bigl((\beta_{A_\sigma},h'_k)_{k\in\kappa},(u(c_i,\sigma)^{[1/(m'+1)]},h_i)_{i\in\iota};m\bigr)\qquad\bigl((m',\sigma)\in\N\times S'\bigr)
\]
for all tags $b=(*,h'_k)_k$, $a=(c_i,h_i)_i$ and $m$, such that $c\preceq_{N'}c_0$ for all $c\in C'$. Then for finite $\iota,\varrho$, $a\in(C')^\iota$, $v\in\Q^{\varrho\times\iota}$ and $t\ge0$,
\[
 N'\bigl((*,0)^\varrho,(a_i,t)_{i\in\iota}\sqcup(c_0,0)^\varrho;[v\,|\,1_\varrho]\bigr)=(e^t-1)\,N'\bigl((*,0)^\varrho,(a_i,0)_{i\in\iota};v\bigr)+|\varrho| .
\]
\end{proposition}

Here $\mathcal U$ is the fixed nonprincipal ultrafilter on $\N$, and $\mathcal V''$ is an ultrafilter: $\N\times S'\in\mathcal V''$, $X\in\mathcal V''$ and $X\subseteq X'$ imply $X'\in\mathcal V''$, and for $X\subseteq\N\times S'$ exactly one of $X$ and its complement lies in $\mathcal V''$, since the sections of the complement are the complements of the sections.

For closure under finite intersections, write $X_m=\{\sigma:(m,\sigma)\in X\}$; for $X,Y\in\mathcal V''$, $(X\cap Y)_m=X_m\cap Y_m$, and as $\mathcal V'$ is an ultrafilter,
\[
 \{m:(X\cap Y)_m\in\mathcal V'\}=\{m:X_m\in\mathcal V'\}\cap\{m:Y_m\in\mathcal V'\}\in\mathcal U,
\]
so $X\cap Y\in\mathcal V''$. The proof is at the end of this subsection.

\emph{Slice systems.} Fix $G$ and $\mathcal U$ as above and write $\mathcal L=\mathcal L_G$, $\mathcal L^{(s)}=\mathcal L^{(s)}_G$, $\eta_{m'}=1/(m'+1)$. A \emph{slice system} $\Sigma=(S',\mathcal V',(A_\sigma),C',c_0,u,N')$ consists of all data of Proposition~\ref{sl:prop:S} with all its hypotheses except the domination $c\preceq_{N'}c_0$. For $\Sigma$, finite $\iota,\varrho$, $a\in\operatorname{Tag}(C')^\iota$, $v\in\Q^{\varrho\times\iota}$ and $l\in\R$ put $la=((c_i,lh_i))_i$ for $a=((c_i,h_i))_i$ and
\[
 \begin{gathered}
 N_\Sigma(a;v)=N'\bigl((*,0)^\varrho,a;v\bigr),\qquad N^+_\Sigma(a;v)=N'\bigl((*,0)^\varrho,a\sqcup(c_0,0)^\varrho;[v\,|\,1_\varrho]\bigr),\\
 J_\Sigma(a;v)=N_\Sigma(a;v)+|\varrho|-N^+_\Sigma(a;v).
 \end{gathered}
\]
For $\sigma\in S'_0$ and tags $a$ on $C'$ write $a^{[\eta]}_\sigma=((u(c_i,\sigma)^{[\eta]},h_i))_i$, and $b_\sigma=((\beta_{A_\sigma},h'_k))_k$ for $b=((*,h'_k))_k$. Since $\beta_A^{[\eta]}=\beta_A$, $(c_0,h)^{[\eta]}_\sigma=(\beta_{A_\sigma},h)$.

\begin{lemma}\label{sl:lem:dil}
Let $F$ be a flat, $b$, $a$ tags on planar lists on $A$ and $m\in\Q^{\kappa\times\iota}$.
\begin{enumerate}
\item[(a)] If $F$ is homogeneous and $s>0$, then $\mathcal L^{(s)}_F(b,a;m)=\mathcal L_F(b^{[1/s]},a^{[1/s]};m)$, where $(\lambda,h)^{[t]}=(\lambda^{[t]},h)$.
\item[(b)] For $\eta,\eta'\ge0$ and $\theta\in[0,1]$, $\mathcal L_F(b,a^{[\eta_\theta]};m)\le\mathcal L_F(b,a^{[\eta]};m)^{1-\theta}\mathcal L_F(b,a^{[\eta']};m)^\theta$ with $\eta_\theta=(1-\theta)\eta+\theta\eta'$.
\end{enumerate}
\end{lemma}

\begin{proof}
The tensors $T^{(s)}(b,a;m)$, $T(b^{[t]},a^{[t]};m)$, $T(b,a^{[\eta]};m)$ have the entries of $T(b,a;m)$; if it vanishes, all values are $0$. Let $T(b,a;m)\ne0$.

(a) The positions of $T^{(s)}(b,a;m)$ are $s$ times those of $T(b^{[1/s]},a^{[1/s]};m)$: $(0,0)$, $y_l=s\cdot s^{-1}y_l$, $(0,s)=s(0,1)$, $(0,s)+y_l=s((0,1)+s^{-1}y_l)$. The weights are $s$ times: $sh_i-c(\lambda_i)=s(h_i-c(\lambda_i^{[1/s]}))$, $-sh'_k-c(\mu_k)=s(-h'_k-c(\mu_k^{[1/s]}))$.

By homogeneity every term $\frac1n(F(T^{(n,\tau)};y)+\langle\operatorname{wt},\tau\rangle)$ of the supremum defining the first regularized value is $s$ times the corresponding term of the second, so $\mathcal W_F(T^{(s)}(b,a;m),\operatorname{wt}^{(s)})=s\,\mathcal W_F(T(b^{[1/s]},a^{[1/s]};m),\operatorname{wt})$, and
\[
 \mathcal L^{(s)}_F(b,a;m)=\exp\bigl(\mathcal W_F(T(b^{[1/s]},a^{[1/s]};m),\operatorname{wt})-\Lambda\bigr)=\mathcal L_F(b^{[1/s]},a^{[1/s]};m).
\]
(b) The positions $y_\eta$ of $T(b,a^{[\eta]};m)$ ($\eta y_l$ at the column legs) and the weights $\operatorname{wt}_\eta(o,i)=h_i-\eta c(\lambda_i)$ are affine in $\eta$, the types do not depend on $\eta$, and by Lemma~\ref{pt:lem:flatconv} every term $\frac1n(F(T^{(n,\tau)};y_\eta)+\langle\operatorname{wt}_\eta,\tau\rangle)$ is convex in $\eta$. So the supremum $\mathcal W_F(T(b,a^{[\eta]};m),\operatorname{wt}_\eta)$ is convex in $\eta$; exponentiate.
\end{proof}

\begin{lemma}\label{sl:lem:sep}
Let $\Sigma$ be a slice system. Then $N'$ has height scaling, $N'((*,0),(c_0,0))=1$, $N_\Sigma((c_0,0)^\varrho;1_\varrho)=|\varrho|$, $N_\Sigma(a;v)\le N^+_\Sigma(a;v)$, and for all tags $b$, $a$, $m$ and $s>0$,
\begin{equation}\label{sl:eq:sep}
 \lim_{\mathcal V''}\mathcal L^{(s)}\bigl(b_\sigma,a^{[\eta_{m'}]}_\sigma;m\bigr)=N'(b,a;m)\qquad\bigl((m',\sigma)\in\N\times S'_0\bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Height scaling.} Proposition~\ref{gp:prop:limit} applies to the index set $\N\times S'_0\in\mathcal V''$ with the restriction of $\mathcal V''$, $\ell^c(c,(m',\sigma))=u(c,\sigma)^{[\eta_{m'}]}$, $\ell^r(*,(m',\sigma))=\beta_{A_\sigma}$: $r(\ell^c(c,(m',\sigma)))=\eta_{m'}r(u(c,\sigma))\le\eta_{m'}B$ on a set in $\mathcal V''$ (Lemma~\ref{ex2:lem:refl}(c)), which tends to $0$ as $\mathcal U$ is nonprincipal, $r(\beta)=0$, and the single values are $\le B$ on the set of $(m',\sigma)$ with $\sigma$ in the set of the hypothesis for $\eta=\eta_{m'}$, which lies in $\mathcal V''$. The limit is $N'$, so $N'$ has height scaling.

\emph{Base values.} By Lemma~\ref{dm:lem:sep}(a),(b), $\mathcal L((\beta,0),(\beta,0);(1))=e^{B_1(\beta,\beta)}=1$ for every $\sigma$, so $N'((*,0),(c_0,0))=1$. By (N4) for block diagonal matrices, $N_\Sigma((c_0,0)^\varrho;1_\varrho)=|\varrho|$. With the inclusion matrix $q\in\Q^{(\iota\sqcup\varrho)\times\iota}$, $[v\,|\,1_\varrho]q=v$, and (N2) gives $N_\Sigma(a;v)\le N^+_\Sigma(a;v)$.

\emph{Every separation.} Fix $b,a,m$ with $m\ne0$ (for $m=0$ both sides vanish) and let $\psi_\sigma(\eta)=\mathcal L(b_\sigma,a^{[\eta]}_\sigma;m)$. By Lemma~\ref{gp:lem:fin}(d), (e), $\mathcal W(cT)=\mathcal W(T)$ $(c\in\Q^\times)$ and (a), as in the proof of Proposition~\ref{gp:prop:limit}, with $\Gamma=\Gamma(b_\sigma,a^{[\eta]}_\sigma)$,
\[\begin{aligned}
 &\psi_\sigma(\eta)^{1/\Gamma}\le\sum_{m_{ki}\ne0}\Bigl(e^{h_i-h'_k}\,\mathcal L\bigl((\beta_{A_\sigma},0),(u(c_i,\sigma)^{[\eta]},0);(1)\bigr)\Bigr)^{1/\Gamma},\quad\text{so}\\
 &\psi_\sigma(\eta)\le(|\kappa||\iota|)^\Gamma\max_{k,i}e^{h_i-h'_k}\mathcal L\bigl((\beta_{A_\sigma},0),(u(c_i,\sigma)^{[\eta]},0);(1)\bigr).
\end{aligned}
\]
Here $r(\beta_{A_\sigma})=0$ and $r(u(c_i,\sigma)^{[\eta]})=\eta\,r(u(c_i,\sigma))\le B_{c_i}$ (Lemma~\ref{ex2:lem:refl}(c)), so $\Gamma\le1+4\max_iB_{c_i}$ by \eqref{gp:eq:sq}, and the values $\mathcal L(\cdots;(1))$ are $\le B_{c_i}$; all this for $\sigma$ in a set in $\mathcal V'$ depending on $\eta$. As $|\kappa||\iota|\ge1$,
\[
 \psi_\sigma(\eta)\le M:=(|\kappa||\iota|)^{1+4\max_iB_{c_i}}\max_{k,i}e^{h_i-h'_k}B_{c_i}\qquad(\eta\in(0,1])
\]
for $\sigma$ in a set in $\mathcal V'$ depending on $\eta$. Hence $\Phi(\eta)=\lim_{\mathcal V'}\psi_\sigma(\eta)\in[0,M]$ exists for $\eta\in(0,1]$, and by Lemma~\ref{sl:lem:dil}(b), $\Phi(\eta_\theta)\le\Phi(\eta)^{1-\theta}\Phi(\eta')^\theta$. So $f=\log\Phi:(0,1]\to[-\infty,\log M]$ is convex.

If $f(\eta_0)=-\infty$ for some $\eta_0\in(0,1)$, then $f=-\infty$ on $(0,1)$: every $\eta\in(0,1)\setminus\{\eta_0\}$ lies strictly between $\eta_0$ and a point $\eta''\in(0,1]$, and $f(\eta)\le(1-\theta)f(\eta'')+\theta f(\eta_0)$ with $\theta>0$.

Otherwise $f$ is finite on $(0,1)$; with $\eta_0=\frac12$, $g(\eta)=(f(\eta)-f(\eta_0))/(\eta-\eta_0)$ is nondecreasing on $(0,\eta_0)$, and, as $f\le\log M$, $g(\eta)\ge g(\eta')\ge-(\log M-f(\eta_0))/(\eta_0-\eta')$ for $0<\eta'<\eta$; letting $\eta'\downarrow0$, $g(\eta)\ge-(\log M-f(\eta_0))/\eta_0$; so $g(\eta)\to g_0\in\R$ as $\eta\downarrow0$, and
\[
 f(\eta)=f(\eta_0)+(\eta-\eta_0)g(\eta)\to f(\eta_0)-\eta_0g_0\in(-\infty,\log M].
\]
In both cases $\Phi(0+)=\lim_{\eta\downarrow0}\Phi(\eta)\in[0,M]$ exists.

Let $t>0$ and $x(m',\sigma)=\psi_\sigma(t\eta_{m'})$. For the $m'$ with $t\eta_{m'}\le1$, a set in $\mathcal U$, $\lim_{\mathcal V'}x(m',\cdot)=\Phi(t\eta_{m'})$, and $\Phi(t\eta_{m'})\to\Phi(0+)$ along $\mathcal U$. Hence $x\to\Phi(0+)$ along $\mathcal V''$: for $\varepsilon>0$ and the $m'$ in the set $\{m':t\eta_{m'}\le1,\ |\Phi(t\eta_{m'})-\Phi(0+)|<\varepsilon\}\in\mathcal U$, the section of $\{(m',\sigma):|x(m',\sigma)-\Phi(0+)|<2\varepsilon\}$ at $m'$ lies in $\mathcal V'$.

For $t=1$ the limit is $N'(b,a;m)$ by hypothesis; so $N'(b,a;m)=\Phi(0+)=\lim_{\mathcal V''}\mathcal L(b_\sigma,a^{[\eta_{m'}/s]}_\sigma;m)$ for $t=1/s$. By Lemma~\ref{sl:lem:dil}(a) and $\beta^{[1/s]}=\beta$, the last value is $\mathcal L^{(s)}(b_\sigma,a^{[\eta_{m'}]}_\sigma;m)$.
\end{proof}

\emph{The first lower bound.}

\begin{lemma}\label{sl:lem:fro}
Let $\Sigma$ be a slice system, $\iota,\varrho$ finite, $a\in\operatorname{Tag}(C')^\iota$, $v\in\Q^{\varrho\times\iota}$ and $0<\vartheta<1$. Then $\vartheta\,J_\Sigma(a;v)\le N_\Sigma(\vartheta a;v)$.
\end{lemma}

\begin{proof}
For $\varrho=\varnothing$, $J_\Sigma=0$. Let $\varrho\ne\varnothing$, $D=N^+_\Sigma(a;v)-N_\Sigma(a;v)\ge0$ (Lemma~\ref{sl:lem:sep}), $p>D$ and $n\ge1$. At $(m',\sigma)\in\N\times S'_0$ apply Proposition~\ref{ts:prop:lists} with $F=G$, $A=A_\sigma$, $\lambda_i=u(c_i,\sigma)^{[\eta_{m'}]}$, $\delta_r=\beta_{A_\sigma}$, the heights $h_i$ of $a$, $h=\vartheta$, $s=1$, $R=R_{m'}=\eta_{m'}\max_iB_{c_i}$, $\Gamma_{m'}=1+4R_{m'}$, $c_{m'}=2^{4R_{m'}/\Gamma_{m'}}$. Then
\[
 \begin{gathered}
 N_h=\mathcal L^{(\vartheta)}\bigl(b_\sigma,a^{[\eta_{m'}]}_\sigma;v\bigr),\qquad N_s=\mathcal L\bigl(b_\sigma,(\vartheta a)^{[\eta_{m'}]}_\sigma;v\bigr),\\
 N^+_h=\mathcal L^{(\vartheta)}\bigl(b_\sigma,(a\sqcup(c_0,0)^\varrho)^{[\eta_{m'}]}_\sigma;[v\,|\,1_\varrho]\bigr),
 \end{gathered}
\]
$b=((*,0))_{r\in\varrho}$. By \eqref{sl:eq:sep} and the hypothesis on $N'$, along $\mathcal V''$: $N_h\to N_\Sigma(a;v)$, $N^+_h\to N^+_\Sigma(a;v)$, $N_s\to N_\Sigma(\vartheta a;v)$, and $R_{m'}\to0$. So on a set in $\mathcal V''$ the radii are $\le R_{m'}$ and $N^+_h\le N_h+p$, and Proposition~\ref{ts:prop:lists} gives
\[
 n^{\vartheta/\Gamma_{m'}}|\varrho|^{1/\Gamma_{m'}}\le c_{m'}^{2n}\Bigl[n^{\vartheta/\Gamma_{m'}}\Bigl(N_s^{1/\Gamma_{m'}}+p^{\vartheta/\Gamma_{m'}}|\varrho|^{(1-\vartheta)/\Gamma_{m'}}\Bigr)+N_h^{\vartheta/\Gamma_{m'}}|\varrho|^{(1-\vartheta)/\Gamma_{m'}}\Bigr].
\]
Along $\mathcal V''$, $\Gamma_{m'}\to1$ and $c_{m'}\to1$:
\[
 n^\vartheta|\varrho|\le n^\vartheta\bigl(N_\Sigma(\vartheta a;v)+p^\vartheta|\varrho|^{1-\vartheta}\bigr)+N_\Sigma(a;v)^\vartheta|\varrho|^{1-\vartheta}.
\]
Divide by $n^\vartheta$, let $n\to\infty$ and $p\downarrow D$: $|\varrho|\le N_\Sigma(\vartheta a;v)+D^\vartheta|\varrho|^{1-\vartheta}$. By the weighted mean inequality $D^\vartheta|\varrho|^{1-\vartheta}\le \vartheta D+(1-\vartheta)|\varrho|$, so $\vartheta(|\varrho|-D)\le N_\Sigma(\vartheta a;v)$, and $|\varrho|-D=J_\Sigma(a;v)$.
\end{proof}

\emph{Products of slice systems.} Let $\Sigma=(S',\mathcal V',(A_\sigma),\allowbreak C',c_0,u,N')$ and $\Sigma_2=(S',\mathcal V',(A^2_\sigma),\allowbreak C'_2,c^2_0,u_2,N'_2)$ be slice systems with the same $(S',\mathcal V')$. The product $\Sigma\otimes\Sigma_2$ has $A_\sigma\times A^2_\sigma$ (nonempty for $\sigma\in S'_0\cap S'_{2,0}\in\mathcal V'$, where $S'_{2,0}$ is the set of $\Sigma_2$), $C'\times C'_2$, $(c_0,c^2_0)$, the lists $u_\otimes((c,c'),\sigma)=u(c,\sigma)\times u_2(c',\sigma)$ for $(c,c')\ne(c_0,c^2_0)$ and $u_\otimes((c_0,c^2_0),\sigma)=\beta_{A_\sigma\times A^2_\sigma}$, and the limit $N'_\otimes$ of Proposition~\ref{gp:prop:limit} as in the proof of Lemma~\ref{sl:lem:sep}.

For $a\in\operatorname{Tag}(C')^\iota$, $a'\in\operatorname{Tag}(C'_2)^{\iota'}$ put $a\cdot a'=(((c_i,c'_{i'}),h_i+h'_{i'}))_{(i,i')}$, and $(v\otimes v')_{(r,r'),(i,i')}=v_{ri}v'_{r'i'}$.

\begin{lemma}\label{sl:lem:prod}
$\Sigma\otimes\Sigma_2$ is a slice system, and for finite $\iota,\varrho,\iota',\varrho'$, $a\in\operatorname{Tag}(C')^\iota$, $v\in\Q^{\varrho\times\iota}$, $a'\in\operatorname{Tag}(C'_2)^{\iota'}$, $v'\in\Q^{\varrho'\times\iota'}$,
\[
 N_{\Sigma\otimes\Sigma_2}(a\cdot a';v\otimes v')=N_\Sigma(a;v)\,N_{\Sigma_2}(a';v').
\]
\end{lemma}

\begin{proof}
$\beta_A\times\beta_{A'}$ is diagonal and $(\lambda\times\lambda')^{[\eta]}=\lambda^{[\eta]}\times\lambda'^{[\eta]}$. By Lemma~\ref{ts:lem:diag}, every value $\mathcal L$ is unchanged if the list $\beta_{A_\sigma}\times\beta_{A^2_\sigma}$ in a tag is replaced by $\beta_{A_\sigma\times A^2_\sigma}$; so the values for $u_\otimes$ are those of the products $u(c,\sigma)\times u_2(c',\sigma)$, also at $(c_0,c^2_0)$.

Let $B=B_c$ and $B_2=B_{c'}$ be the bounds of $c$ and $c'$. Then $r(u_\otimes((c,c'),\sigma))\le\max(B,B_2)$ and, by Lemma~\ref{gp:lem:prodlaw} with $|\iota|=|\kappa|=|\iota'|=|\kappa'|=1$,
\[
 \begin{aligned}\mathcal L\bigl((\beta,0),(u_\otimes((c,c'),\sigma)^{[\eta]},0);(1)\bigr)&\le\mathcal L\bigl((\beta,0),(u(c,\sigma)^{[\eta]},0);(1)\bigr)\\&\quad\cdot\mathcal L\bigl((\beta,0),(u_2(c',\sigma)^{[\eta]},0);(1)\bigr)\le BB_2\end{aligned}
\]
on a set in $\mathcal V'$. With $\max(B,B_2)\le BB_2$, the hypotheses hold, and $N'_\otimes$ is a tagged rank with the required limit (Proposition~\ref{gp:prop:limit}). For the product law, Lemma~\ref{gp:lem:prodlaw} at $(m',\sigma)$ with $b=((\beta_{A_\sigma},0))_\varrho$, $b'=((\beta_{A^2_\sigma},0))_{\varrho'}$, the column tags $a^{[\eta_{m'}]}_\sigma$, $a'^{[\eta_{m'}]}_\sigma$ and $R=\eta_{m'}\max(\max_iB_{c_i},\max_{i'}B_{c'_{i'}})$ gives
\[
 \mathcal L_\sigma\,\mathcal L'_\sigma\le\mathcal L\bigl(b\cdot b',a^{[\eta_{m'}]}_\sigma\cdot a'^{[\eta_{m'}]}_\sigma;v\otimes v'\bigr)\le\mathcal L_\sigma\,\mathcal L'_\sigma\,e^{4R\log(|\iota||\iota'||\varrho||\varrho'|)},
\]
where $\mathcal L_\sigma$, $\mathcal L'_\sigma$ are the values for $\Sigma$, $\Sigma_2$. By the first part, the middle value is the value of $\Sigma\otimes\Sigma_2$ for $(a\cdot a',v\otimes v')$ at $(m',\sigma)$. Pass to the limit along $\mathcal V''$; $R\to0$.
\end{proof}

\emph{Modularity in a realization.} Let $N$ be a tagged rank on $(C,\{*\})$ with a realization $(W,\mathcal D,\operatorname{rel},U,K)$, $\mu$ finite, $K_0=K((*,0))$ and $K_0^\mu\in\mathcal D(\mu)$ as in \S\ref{rq:sss:rq}. For $X\in\mathcal D(\mu)$ with $K_0^\mu\subseteq X$ put $\rho(X)=\operatorname{rel}(X,K_0^\mu)$, and for $a\in\operatorname{Tag}(C)^\iota$, $q\in\Q^{\mu\times\iota}$ put $P(a;q)=q_*U(a)+K_0^\mu$. By Definition~\ref{rl:def:realrank} (with $p=1_\mu$, $p^*K((*,0)^\mu)=K_0^\mu$) and (R3) of Definition~\ref{rq:def:rellat},
\begin{equation}\label{sl:eq:pres}
 \rho\bigl(P(a;q)\bigr)=N\bigl((*,0)^\mu,a;q\bigr),\qquad P(a;q)+P(a';q')=P(a\sqcup a';[q\,|\,q']) .
\end{equation}

\begin{lemma}\label{sl:lem:mod}
Let $X,Y,X_1,\dots,X_4\in\mathcal D(\mu)$ contain $K_0^\mu$.
\begin{enumerate}
\item[(a)] If $X\subseteq Y$, then $\rho(X)\le\rho(Y)$.
\item[(b)] If $\rho(X+Y)<\infty$, then $\rho(X\cap Y)+\rho(X+Y)=\rho(X)+\rho(Y)$.
\item[(c)] If $\rho(X_1+X_2+X_3+X_4)<\infty$, then
\[
 \rho(X_1\cap X_3)+\rho(X_2\cap X_4)-\rho\bigl((X_1+X_2)\cap(X_3+X_4)\bigr)\le\rho(X_1\cap X_4).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{rq:lem:rel}(1). (b) By (a) all terms are finite. By (C4) of Definition~\ref{c0:def:lencat} for $K_0^\mu\subseteq X\subseteq X+Y$, (R3) and (C3), $\rho(X+Y)=\operatorname{rel}(X+Y,X)+\rho(X)=\operatorname{rel}(Y,X\cap Y)+\rho(X)$; by (C4) for $K_0^\mu\subseteq X\cap Y\subseteq Y$, $\rho(Y)=\operatorname{rel}(Y,X\cap Y)+\rho(X\cap Y)$. Subtract.
(c) All terms are finite by (a). By (b) for $X_1\cap X_3$, $X_2\cap X_4$,
\[
 \rho(X_1\cap X_3)+\rho(X_2\cap X_4)=\rho\bigl((X_1\cap X_3)\cap(X_2\cap X_4)\bigr)+\rho\bigl((X_1\cap X_3)+(X_2\cap X_4)\bigr),
\]
and $(X_1\cap X_3)\cap(X_2\cap X_4)\subseteq X_1\cap X_4$, $(X_1\cap X_3)+(X_2\cap X_4)\subseteq(X_1+X_2)\cap(X_3+X_4)$. Apply (a).
\end{proof}

\begin{lemma}\label{sl:lem:super}
In the setting of Lemma~\ref{sl:lem:prod},
\[
 J_\Sigma(a;v)\,J_{\Sigma_2}(a';v')\le J_{\Sigma\otimes\Sigma_2}(a\cdot a';v\otimes v').
\]
\end{lemma}

\begin{proof}
Write $N=N_\Sigma$, $N^+=N^+_\Sigma$, $J=J_\Sigma$, likewise $N_2$, $N^+_2$, $J_2$ for $\Sigma_2$ and $N_\otimes$, $N^+_\otimes$, $J_\otimes$ for $\Sigma\otimes\Sigma_2$. Let $(W,\mathcal D,\operatorname{rel},U,K)$ be a realization of $N'_\otimes$ (Proposition~\ref{rl:inp:real}), $\mu=\varrho\times\varrho'$, and $\rho$, $P$ as above.

Let
\[
 e=((c_0,0))_{r\in\varrho},\qquad e'=((c^2_0,0))_{r'\in\varrho'}.
\]
For $\tilde a\in\operatorname{Tag}(C')^{\tilde\iota}$, $\tilde v\in\Q^{\varrho\times\tilde\iota}$, $\tilde a'\in\operatorname{Tag}(C'_2)^{\tilde\iota'}$, $\tilde v'\in\Q^{\varrho'\times\tilde\iota'}$ put $S(\tilde a,\tilde v;\tilde a',\tilde v')=P(\tilde a\cdot\tilde a';\tilde v\otimes\tilde v')$. By \eqref{sl:eq:pres} and Lemma~\ref{sl:lem:prod},
\begin{equation}\label{sl:eq:S}
 \rho\bigl(S(\tilde a,\tilde v;\tilde a',\tilde v')\bigr)=N(\tilde a;\tilde v)\,N_2(\tilde a';\tilde v'),
\end{equation}
which is finite, and $S(\tilde a,\tilde v;\tilde a',\tilde v')+S(e,1_\varrho;\tilde a',\tilde v')=S(\tilde a\sqcup e,[\tilde v\,|\,1_\varrho];\tilde a',\tilde v')$ (reindex $(\tilde\iota\sqcup\varrho)\times\tilde\iota'=(\tilde\iota\times\tilde\iota')\sqcup(\varrho\times\tilde\iota')$, under which $(\tilde a\sqcup e)\cdot\tilde a'=(\tilde a\cdot\tilde a')\sqcup(e\cdot\tilde a')$ and $[\tilde v\,|\,1_\varrho]\otimes\tilde v'=[\tilde v\otimes\tilde v'\,|\,1_\varrho\otimes\tilde v']$, and apply the second identity of \eqref{sl:eq:pres}); in the second factor, by the reindexing $\tilde\iota\times(\tilde\iota'\sqcup\varrho')=(\tilde\iota\times\tilde\iota')\sqcup(\tilde\iota\times\varrho')$ and \eqref{sl:eq:pres}, $S(\tilde a,\tilde v;\tilde a',\tilde v')+S(\tilde a,\tilde v;e',1_{\varrho'})=S(\tilde a,\tilde v;\tilde a'\sqcup e',[\tilde v'\,|\,1_{\varrho'}])$.

By Lemma~\ref{sl:lem:mod}(b), \eqref{sl:eq:S} and $N(e;1_\varrho)=|\varrho|$ (Lemma~\ref{sl:lem:sep}),
\begin{equation}\label{sl:eq:meet}
 \rho\bigl(S(a,v;\tilde a',\tilde v')\cap S(e,1_\varrho;\tilde a',\tilde v')\bigr)=\bigl(N(a;v)+|\varrho|-N^+(a;v)\bigr)N_2(\tilde a';\tilde v')=J(a;v)\,N_2(\tilde a';\tilde v').
\end{equation}
Let $X_1=S(a,v;a',v')$, $X_2=S(a,v;e',1_{\varrho'})$, $X_3=S(e,1_\varrho;a',v')$, $X_4=S(e,1_\varrho;e',1_{\varrho'})$. Then $X_1+X_2=S(a,v;a'\sqcup e',[v'\,|\,1_{\varrho'}])$, $X_3+X_4=S(e,1_\varrho;a'\sqcup e',[v'\,|\,1_{\varrho'}])$, and by \eqref{sl:eq:meet}
\[
 \begin{gathered}
 \rho(X_1\cap X_3)=J(a;v)N_2(a';v'),\qquad \rho(X_2\cap X_4)=J(a;v)|\varrho'|,\\
 \rho\bigl((X_1+X_2)\cap(X_3+X_4)\bigr)=J(a;v)N^+_2(a';v').
 \end{gathered}
\]
Further $e\cdot e'=(((c_0,c^2_0),0))_{\varrho\times\varrho'}$ and $1_\varrho\otimes1_{\varrho'}=1_{\varrho\times\varrho'}$, so $X_1+X_4=P\bigl((a\cdot a')\sqcup(e\cdot e');[v\otimes v'\,|\,1_{\varrho\times\varrho'}]\bigr)$, $\rho(X_1+X_4)=N^+_\otimes(a\cdot a';v\otimes v')$, and by Lemma~\ref{sl:lem:mod}(b), \eqref{sl:eq:S}, Lemma~\ref{sl:lem:prod},
\[
 \rho(X_1\cap X_4)=N_\otimes(a\cdot a';v\otimes v')+|\varrho||\varrho'|-N^+_\otimes(a\cdot a';v\otimes v')=J_\otimes(a\cdot a';v\otimes v').
\]
As $\rho(X_1+X_2+X_3+X_4)=N^+(a;v)N^+_2(a';v')<\infty$, Lemma~\ref{sl:lem:mod}(c) gives $J(a;v)\bigl(N_2(a';v')+|\varrho'|-N^+_2(a';v')\bigr)\le J_\otimes(a\cdot a';v\otimes v')$.
\end{proof}

\begin{lemma}\label{sl:lem:low}
Let $\Sigma$ be a slice system, $a\in\operatorname{Tag}(C')^\iota$, $v\in\Q^{\varrho\times\iota}$ and $0<l<1$. Then $J_\Sigma(a;v)\le N_\Sigma(la;v)$. In particular, for $a\in(C')^\iota$ and $t\ge0$,
\[
 N^+_\Sigma\bigl((a_i,t)_i;v\bigr)\ge(e^t-1)\,N_\Sigma\bigl((a_i,0)_i;v\bigr)+|\varrho| .
\]
\end{lemma}

\begin{proof}
We show by induction on $k\ge0$: for every slice system $\Sigma$ and all $a,v$,
\[
 l\,J_\Sigma(a;v)^{2^k}\le N_\Sigma(la;v)^{2^k}.
\]
For $k=0$ this is Lemma~\ref{sl:lem:fro}. Let it hold for $k$. Apply it to $\Sigma\otimes\Sigma$ and $(a\cdot a,v\otimes v)$; as $l(a\cdot a)=(la)\cdot(la)$, Lemma~\ref{sl:lem:prod} gives $l\,J_{\Sigma\otimes\Sigma}(a\cdot a;v\otimes v)^{2^k}\le N_\Sigma(la;v)^{2^{k+1}}$. By Lemma~\ref{sl:lem:super}, $0\le J_\Sigma(a;v)^2\le J_{\Sigma\otimes\Sigma}(a\cdot a;v\otimes v)$, so $J_\Sigma(a;v)^{2^{k+1}}\le J_{\Sigma\otimes\Sigma}(a\cdot a;v\otimes v)^{2^k}$. Hence
\[
 l\,J_\Sigma(a;v)^{2^{k+1}}\le l\,J_{\Sigma\otimes\Sigma}(a\cdot a;v\otimes v)^{2^k}\le N_\Sigma(la;v)^{2^{k+1}},
\]
the claim for $k+1$ ($\Sigma\otimes\Sigma$ is a slice system by Lemma~\ref{sl:lem:prod}, so the induction hypothesis applies to it).

If $J_\Sigma(a;v)\le0$, the claim holds as $N_\Sigma\ge0$; otherwise $J_\Sigma(a;v)\le l^{-2^{-k}}N_\Sigma(la;v)\to N_\Sigma(la;v)$ as $k\to\infty$. For $a=((a_i,t))_i$, height scaling (Lemma~\ref{sl:lem:sep}) gives $J_\Sigma(a;v)\le N_\Sigma(((a_i,lt))_i;v)=e^{lt}N_\Sigma(((a_i,0))_i;v)$; let $l\downarrow0$ and use $N_\Sigma(a;v)=e^tN_\Sigma(((a_i,0))_i;v)$:
\[
 N^+_\Sigma(a;v)=N_\Sigma(a;v)+|\varrho|-J_\Sigma(a;v)\ge(e^t-1)N_\Sigma\bigl(((a_i,0))_i;v\bigr)+|\varrho|.\qedhere
\]
\end{proof}

\emph{The upper bound.}

\begin{lemma}\label{sl:lem:up}
Let $\Sigma$ be a slice system with $c\preceq_{N'}c_0$ for all $c\in C'$, $a\in(C')^\iota$, $v\in\Q^{\varrho\times\iota}$ and $t\ge0$. Then
\[
 N^+_\Sigma\bigl((a_i,t)_i;v\bigr)\le(e^t-1)\,N_\Sigma\bigl((a_i,0)_i;v\bigr)+|\varrho| .
\]
\end{lemma}

\begin{proof}
Let $(W,\mathcal D,\operatorname{rel},U,K)$ be a realization of $N'$ (Proposition~\ref{rl:inp:real}), $\mu=\varrho$, $\rho$, $P$ as above, $U_0=U((c_0,0))$, and
\[
 V_\tau=P\bigl(((a_i,\tau))_i;v\bigr)\ (\tau\in\{0,t\}),\qquad T=P\bigl(((c_0,0))_\varrho;1_\varrho\bigr)=\sum_{r\in\varrho}e_rU_0+K_0^\varrho .
\]
By \eqref{sl:eq:pres}, (N5) and Lemma~\ref{sl:lem:sep}, $\rho(V_\tau)=e^\tau N_0$ with $N_0=N_\Sigma(((a_i,0))_i;v)$, $\rho(T)=|\varrho|$ and $\rho(V_t+T)=N^+_\Sigma(((a_i,t))_i;v)<\infty$. As $U$ is monotone, $V_0\subseteq V_t$. By Lemma~\ref{rq:lem:dom} with $b=((*,0))$ and $L(((*,0)))=K((*,0))=K_0$, $U((a_i,0))\subseteq U_0+K_0$; for $w\in U((a_i,0))$, $v_{\cdot i}w=(v_{ri}w)_r\in(U_0+K_0)^\varrho=T$. So $V_0\subseteq V_t\cap T$, and by Lemma~\ref{sl:lem:mod}(a),(b),
\[
 \rho(V_t+T)=\rho(V_t)+\rho(T)-\rho(V_t\cap T)\le e^tN_0+|\varrho|-N_0 .\qedhere
\]
\end{proof}

\emph{Proof of Proposition~\ref{sl:prop:S}.} The data form a slice system $\Sigma$ with $c\preceq_{N'}c_0$ $(c\in C')$. The left side of the claim is $N^+_\Sigma(((a_i,t))_i;v)$ and $N'((*,0)^\varrho,((a_i,0))_i;v)=N_\Sigma(((a_i,0))_i;v)$. Lemmas~\ref{sl:lem:low} and~\ref{sl:lem:up} give the two inequalities. \qed


\clearpage
\paperpart{Contractions and the four-point inequality}\label{part:flat}
\medskip\noindent We turn from the realization of a given flat to its choice. Contraction at the nodes controls the local functionals. The four-point inequality enters the construction of the minimal flat.

\section{Contraction and local functionals}\label{nf:heading261}
\sectionopening{In this section, we study contraction at a node and apply it to the construction of the local functionals. We begin in \S\ref{ct:sss:contr} with contraction at nodes.}

\subsection{Contraction at nodes}\label{ct:sss:contr}
We prove the contraction assertion Proposition~\ref{pt:inp:contr} by extending a flat to tensors with nodes. Proved here are the extension of $F$ to tensors with nodes under listed bounds (Lemma~\ref{ct:lem:extass}), its consequences for the variational value (Propositions~\ref{ct:prop:mono}, \ref{ct:prop:var}, \ref{ct:prop:listb}), the compactness of the extensions and of the tuples of convex sets and the existence of a minimizer of the variational value (Lemmas~\ref{ct:lem:cpt}, \ref{ct:lem:blaschke}, Propositions~\ref{ct:prop:lsc}, \ref{ct:inp:var}), the construction of an action on marked positions through extra names (Lemmas~\ref{ct:lem:pen}, \ref{ct:lem:edge}, \ref{ct:lem:extJ}, Proposition~\ref{ct:inp:act}), and the comparison of a visible power with an action on marked positions (Proposition~\ref{ct:prop:comp}).

We use the notation of \S\ref{pt:sss:node} (tensors with nodes, $D[\psi]$, contractions $C_{u,\theta}$), the half perimeter $\mathcal P$ of \S\ref{pt:sss:flat} and \S\ref{pt:sss:delete}, Lemma~\ref{pt:lem:flatconv}, Theorem~\ref{pt:thm:diag} ($g_F=\mathcal P$ for a flat $F$), Lemma~\ref{pt:lem:delete} and the comparison inequality Theorem~\ref{pg:thm:cat}. In \cite{abcQ} this is the end of \S31.1 and \S\S31.2, 31.4--31.6.

Throughout, $F$ is a flat, $\mathcal Q$ is a finite set of nodes, and a tensor with nodes $D(z,w;x)$ has node alphabets $Z,W$, legs $V'$ and alphabets $X_s$ $(s\in V')$. Its product with a tensor with nodes $D_0$ on the same legs is $(D\otimes D_0)((z,z_0),(w,w_0);(x,x_0))=D(z,w;x)D_0(z_0,w_0;x_0)$, with the node alphabets $Z\times Z_0$, $W\times W_0$; $D^{\otimes0}$ is the constant $1$ with one-point alphabets.

An ordinary tensor $T$ on the legs $V'$ is regarded as the tensor with nodes $\widehat T(z,w;x)=T(x)$ with one-point node alphabets. For $y:V'\to\R^2$ we write $G_0=\mathcal P(y(V'))$ and $R=\operatorname{conv}y(V')$. The contraction $C_{u,\theta}$ of \S\ref{pt:sss:grid} is defined by the same formula for maps $\theta_q$ with rational values, $C_{u,\theta}(D)(x)=\sum_{z\in Z^{\mathcal Q}}\prod_q\theta_q(z_q)\,D(z,(u_q(z_q))_q;x)$; we use it in this generality.

\emph{Lists.} A \emph{list} for $\mathcal Q$ is a triple $(\mathcal A,\psi,\pi)$ with $\mathcal A$ finite, $\psi:\mathcal A\to\mathcal Q$ surjective and $\pi:\mathcal A\to\R^2$; put $P_q=\pi(\psi^{-1}(q))$. Let $D$ be a tensor with nodes, $y:V'\to\R^2$, $\Phi\in\R$ and $r\in\R^{\mathcal Q}$. We say that $D$ satisfies the \emph{list bound} $(\Phi,r)$ at $(y,\psi,\pi)$ if for every finite set $\mathfrak M$, all subsets $M_q\subseteq\mathfrak M$ and all maps $u_q:Z\times\mathfrak M\to W$, $\theta_q:Z\times\mathfrak M\to\Q$ $(q\in\mathcal Q)$, the tensor on the legs $V'\sqcup\mathcal A$, with the alphabet $\mathfrak M$ at $a\in\mathcal A$,
\begin{equation}\label{ct:eq:list}
 L(x,m)=\sum_{z\in Z^{\mathcal Q}}\sum_{\mu\in\mathfrak M^{\mathcal Q}}\prod_{q}\mathbf 1[\mu_q\in M_q]\,\theta_q(z_q,\mu_q)\prod_{a\in\mathcal A}\mathbf 1[m_a=\mu_{\psi(a)}]\;D\bigl(z,(u_q(z_q,\mu_q))_q;x\bigr)
\end{equation}
satisfies $F(L;y\sqcup\pi)\le\Phi+\sum_qr_q\log|M_q|$ whenever $L\ne0$.

\begin{definition}\label{ct:def:conf}
Let $\varepsilon>0$ and $\gamma_0>0$. A \emph{marked configuration} for $\mathcal Q$ with parameters $(\varepsilon,\gamma_0)$ consists of finite nonempty sets $P_q\subset\R^2$ $(q\in\mathcal Q)$, a set $\mathcal Q_0\subseteq\mathcal Q$ of \emph{point nodes}, for $q\notin\mathcal Q_0$ a finite nonempty set $I_q$ of \emph{groups} with pairwise disjoint nonempty sets $H_i\subseteq P_q$ $(i\in I_q)$, and a finite set $J$ of triples $j=(p_j,y_j,\gamma_j)$, each attached to a group $i(j)$, with the following properties.

Write $I=\bigsqcup_qI_q$, $q(i)=q$ for $i\in I_q$, $q(j)=q(i(j))$, $P^*_q=\bigcup_{i\in I_q}H_i$ and $P^0_q=P_q\setminus P^*_q$ for $q\notin\mathcal Q_0$, $P^*_q=P^0_q=P_q$ for $q\in\mathcal Q_0$.
\begin{enumerate}
\item[(K1)] $|P_q|=1$ for $q\in\mathcal Q_0$; $P^0_q\ne\varnothing$ and $\mathcal P(P^*_q)\ge\mathcal P(P_q)-\varepsilon$ for $q\notin\mathcal Q_0$; $\sum_{i\in I}\mathcal P(H_i)\le\varepsilon$.
\item[(K2)] $p_j\in H_{i(j)}$, $y_j\in P_{q(j)}\setminus H_{i(j)}$, $\gamma_j\ge0$; put $d_j=|p_j-y_j|>0$.
\item[(K3)] $\Gamma_i:=\sum_{i(j)=i}\gamma_j=\mathcal P(P_q)-\mathcal P(P_q\setminus H_i)\ge\gamma_0$ for $i\in I_q$.
\item[(K4)] For $t\in[0,1]^J$, with $p_j(t)=(1-t_j)p_j+t_jy_j$ and $P_q(t)=P^0_q\cup\{p_j(t):q(j)=q\}$,
\[
 0\le\mathcal P(P_q)-\mathcal P(P_q(t))\le\sum_{q(j)=q}t_j\gamma_j,\qquad \Delta(t):=\sum_{q\in\mathcal Q}\bigl(\mathcal P(P_q)-\mathcal P(P_q(t))\bigr).
\]
\end{enumerate}
The \emph{list of the configuration} is $\mathcal A=\{(q,p):q\in\mathcal Q,\ p\in P_q\}$, $\psi(q,p)=q$, $\pi(q,p)=p$.
\end{definition}

By Lemma~\ref{pt:lem:delete}, for nonempty compact convex $L_q\subset\R^2$ and $\varepsilon>0$ there is $\gamma_0>0$ such that for all finite nonempty $S_q\subseteq L_q$ there is a marked configuration with parameters $(\varepsilon,\gamma_0)$, $\mathcal Q_0=\{q:L_q\text{ is a point}\}$ and $S_q\subseteq P_q\subseteq L_q$ (for $q\in\mathcal Q_0$ there are no triples, so $P_q(t)=P_q$). Moreover $P_q(t)\subseteq\operatorname{conv}P_q$.

\begin{definition}\label{ct:def:act}
Let a marked configuration be given and let $D$ be a tensor with nodes with node alphabets $Z,W$. An \emph{action} $\mathbf t$ on $D$ consists of finite nonempty sets $L$, $M$, $R_j$ $(j\in J)$ and maps $u_q:L\times Z\to W$, $\theta_q:L\times Z\to\Q$ $(q\in\mathcal Q)$, $\eta_j:L\times R_j\times M\to\Q$ $(j\in J)$. Let $J^-,J^+$ be two copies of $J$.

The tensor $A_{\mathbf t}(D)$ has the legs $V'\sqcup\mathcal A\sqcup J^-\sqcup J^+$ with the alphabets $X_s$, $L$ at $(q,p)\in\mathcal A$, $R_j$ at $j^-$, $M$ at $j^+$, the positions $y^{\mathbf t}=y\sqcup\pi\sqcup(p_j)_j\sqcup(y_j)_j$ for $y:V'\to\R^2$, and the values
\[
\begin{aligned}
 A_{\mathbf t}(D)(x,\ell,c,h)=\sum_{l\in L^{\mathcal Q}}&\prod_{q}\prod_{p\in P^0_q}\mathbf 1[\ell_{(q,p)}=l_q]\prod_{j\in J}\eta_j(l_{q(j)},c_j,h_j)\\
 &\cdot\sum_{z\in Z^{\mathcal Q}}\prod_q\theta_q(l_q,z_q)\,D\bigl(z,(u_q(l_q,z_q))_q;x\bigr).
\end{aligned}
\]
Put
\[
 T_q(\mathbf t)=\mathcal P(P_q)\log|L|+\log|M|\sum_{q(j)=q}d_j,\qquad S_i(\mathbf t)=\Gamma_i\log|L|+\sum_{i(j)=i}d_j\bigl(\log|M|-\log|R_j|\bigr).
\]
\end{definition}

\emph{Extensions with nodes.} Let $\Gamma>0$ and $R\subseteq\R^2$. An \emph{extension with nodes} on $(\mathcal Q,R,\Gamma)$ is a function $\Psi$ which assigns a real number $\Psi(D;y')$ to every tensor with nodes $D$ (node set $\mathcal Q$, arbitrary finite node alphabets, legs and alphabets) and every $y':V'\to R$, such that:
\begin{enumerate}
\item[(N1)] $\Psi(0;y')=0$.
\item[(N2)] If $S(z,w;\cdot)=(\otimes_sA_s)T(z,w;\cdot)$ for all $z,w$, with rational matrices $A_s$, and $S\ne0$, then $\Psi(S;y')\le\Psi(T;y')$.
\item[(N3)] If $S(z',w';x)=\sum_{z:\,f_q(z_q)=z'_q\,(q\in\mathcal Q)}\prod_qc_q(z_q,w'_q)\,T\bigl(z,(k_q(z_q,w'_q))_q;x\bigr)$ for maps $f_q:Z\to Z'$, $k_q:Z\times W'\to W$, $c_q:Z\times W'\to\Q$, and $S\ne0$, then $\Psi(S;y')\le\Psi(T;y')$.
\item[(N4)] $\Psi(S\otimes T;y')=\Psi(S;y')+\Psi(T;y')$ for $S,T\ne0$ on the same legs.
\item[(N5)] $\Psi(h_*T;y'')=\Psi(T;y''\circ h)$ for $T\ne0$, $h:V'\to V''$ and $y'':V''\to R$, where $(h_*T)(z,w;\cdot)=h_*(T(z,w;\cdot))$.
\item[(N6)] $\Psi(\widehat T;y')=0$ for every ordinary tensor $T$ if $y'$ is constant.
\item[(N7)] $e^{\Psi(S+T;y')/\Gamma}\le e^{\Psi(S;y')/\Gamma}+e^{\Psi(T;y')/\Gamma}$ for $S,T,S+T\ne0$ with the same alphabets.
\end{enumerate}
For $q\in\mathcal Q$ and a finite set $\mathcal B$ (possibly empty) let $\Lambda_{q,\mathcal B}$ be the tensor with nodes with $Z=\{0,1\}$, $W$ a point, legs $\mathcal B$ with the alphabet $\{0,1\}$ and $\Lambda_{q,\mathcal B}(z,w;x)=\mathbf 1[z_{q'}=0\ (q'\ne q),\ x_b=z_q\ (b\in\mathcal B)]$ (a free binary letter at the node $q$, recorded at the legs $\mathcal B$); for $\pi':\mathcal B\to R$ put $I^\Psi_q(\pi')=\Psi(\Lambda_{q,\mathcal B};\pi')/\log2$.

\begin{definition}\label{ct:def:E}
Let $D\ne0$ be a tensor with nodes with $V'\ne\varnothing$, and $y:V'\to\R^2$ with $G_0>0$. Let $\mathfrak K$ be the set of tuples $K=(K_q)_{q\in\mathcal Q}$ of nonempty compact convex sets $K_q\subseteq R$, ordered by $K\subseteq K'$ if $K_q\subseteq K'_q$ for all $q$, and $H(K)=\sum_q\mathcal P(K_q)$. For $K\in\mathfrak K$ let $\mathfrak X_F(K)$ be the set of extensions with nodes $\Psi$ on $(\mathcal Q,R,G_0)$ with
\[
 \Psi(\widehat T;y')=F(T;y')\quad(T\text{ ordinary},\ y':V''\to R),\qquad I^\Psi_q(\pi')\le\mathcal P(K_q)\quad(q\in\mathcal Q,\ \pi':\mathcal B\to K_q),
\]
and $E(K)=\inf\{\Psi(D;y):\Psi\in\mathfrak X_F(K)\}$. We write $E(R)$ for $E((R)_{q\in\mathcal Q})$ and $E(\operatorname{conv}P)$ for $E((\operatorname{conv}P_q)_q)$.
\end{definition}

By Proposition~\ref{ct:prop:var}(a) and Lemma~\ref{ct:lem:ext}(a) below, $0\le E(K)<\infty$; by Proposition~\ref{ct:prop:mono} below, $E(K')\le E(K)$ for $K\subseteq K'$. With the support functions $h_{K_q}$ of \S\ref{pt:sss:delete} put
\[
 d(K,K')=\max_{q\in\mathcal Q}\sup_{\theta}\bigl|h_{K_q}(\theta)-h_{K'_q}(\theta)\bigr|\qquad(K,K'\in\mathfrak K);
\]
since $\mathcal P(K_q)=\frac12\int_0^{2\pi}h_{K_q}(\theta)\,d\theta$, $|\mathcal P(K_q)-\mathcal P(K'_q)|\le\pi d(K,K')$ and $|H(K)-H(K')|\le\pi|\mathcal Q|\,d(K,K')$.

\emph{Auxiliary indices.} For a tensor with nodes $D$, a list $(\mathcal A,\psi,\pi)$, a finite set $\mathfrak M$ and $M_q\subseteq\mathfrak M$, let $D^{(M)}$ be the tensor with nodes with the node alphabets $Z\times\mathfrak M$ and $W$, the legs $V'\sqcup\mathcal A$ and the alphabet $\mathfrak M$ at $a\in\mathcal A$,
\[
 D^{(M)}\bigl((z_q,\mu_q)_q,w;x,m\bigr)=\prod_q\mathbf 1[\mu_q\in M_q]\prod_{a\in\mathcal A}\mathbf 1[m_a=\mu_{\psi(a)}]\;D(z,w;x).
\]
The tensor $L$ of \eqref{ct:eq:list} is the contraction $C_{u,\theta}(D^{(M)})$, with $u_q,\theta_q$ regarded as maps on $Z\times\mathfrak M$. A contraction is the node operation of (N3) with one-point $Z',W'$, $k_q(z_q,\ast)=u_q(z_q)$ and $c_q(z_q,\ast)=\theta_q(z_q)$, and its result is $\widehat{C_{u,\theta}(D)}$.

\begin{lemma}\label{ct:lem:ext}
Let $\Psi$ be an extension with nodes on $(\mathcal Q,R,\Gamma)$ with $\Psi(\widehat T;y')=F(T;y')$ for all ordinary $T$ and $y':V''\to R$. Let $D\ne0$ be a tensor with nodes and $y:V'\to R$.
\begin{enumerate}
\item[(a)] $\Psi(D;y)\ge0$, and $\Psi(D^{\otimes n};y)=n\Psi(D;y)$ for $n\ge0$. If $S\simeq T$ by bijections of the leg and node alphabets, then $\Psi(S;y)=\Psi(T;y)$; trivial extensions to further legs do not change $\Psi$; and $\Psi(S\boxtimes T;y)=\Psi(S;y|_{V_S})+\Psi(T;y|_{V_T})$ for nonzero $S,T$ on disjoint legs $V_S,V_T$.
\item[(b)] For a list $(\mathcal A,\psi,\pi)$ with $\pi(\mathcal A)\subseteq R$, a finite set $\mathfrak M$ and nonempty $M_q\subseteq\mathfrak M$,
\[
 \Psi\bigl(D^{(M)};y\sqcup\pi\bigr)=\Psi(D;y)+\sum_qI^\Psi_q\bigl(\pi|_{\psi^{-1}(q)}\bigr)\log|M_q| .
\]
\item[(c)] If $C_{u,\theta}(D)\ne0$, then $F(C_{u,\theta}(D);y)\le\Psi(D;y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A bijection of node alphabets is the node operation (N3) with bijective $f_q$ and $k_q(z,w')=g_q^{-1}(w')$, $c_q=1$, and its inverse is of the same kind; bijections of leg alphabets are matrices in (N2). For a trivial extension $\widetilde D$ of $D$ to a finite $W\supseteq V'$, positions $y':W\to R$ with $y'|_{V'}=y$, and the inclusion $\iota:V'\to W$, fix $\xi_v\in X_v$ $(v\in V')$ (possible as $D\ne0$) and put, for $u\in W$,
\[
\begin{aligned}
 &B_u(x_u,\omega)=\begin{cases}\mathbf 1[\omega(u)=x_u]\prod_{v\in V'\setminus\{u\}}\mathbf 1[\omega(v)=\xi_v],&u\in V',\\ \prod_{v\in V'}\mathbf 1[\omega(v)=\xi_v],&u\notin V',\end{cases}\\
 &B'_u(\omega,x_u)=\begin{cases}\mathbf 1[\omega(u)=x_u],&u\in V',\\ 1,&u\notin V'.\end{cases}
\end{aligned}
\]
These matrices do not depend on $(z,w)$, and $\widetilde D(z,w;\cdot)=(\otimes_uB_u)\,\iota_*(D(z,w;\cdot))$, $\iota_*(D(z,w;\cdot))=(\otimes_uB'_u)\,\widetilde D(z,w;\cdot)$ for all $(z,w)$. Since $\widetilde D\ne0\ne\iota_*D$, (N2) twice and (N5) give
\[
 \Psi(\widetilde D;y')\le\Psi(\iota_*D;y')\le\Psi(\widetilde D;y'),\qquad \Psi(\iota_*D;y')=\Psi(D;y'\circ\iota)=\Psi(D;y).
\]
For nonzero $S,T$ on disjoint legs $V_S,V_T$, $S\boxtimes T=\widetilde S\otimes\widetilde T$ with the trivial extensions to $V_S\sqcup V_T$, both nonzero, so (N4) and the previous identity give $\Psi(S\boxtimes T;y)=\Psi(S;y|_{V_S})+\Psi(T;y|_{V_T})$. Choose $(z^0,w^0,x^0)$ with $D(z^0,w^0;x^0)\ne0$.

The node operation with one-point $Z',W'$, $k_q\equiv w^0_q$ and $c_q(z_q,\ast)=\mathbf 1[z_q=z^0_q]$ gives $\widehat{D(z^0,w^0;\cdot)}\ne0$, so by (N3) $\Psi(D;y)\ge F(D(z^0,w^0;\cdot);y)\ge0$ (Lemma~\ref{pt:lem:basic}(a)). $D^{\otimes0}=\widehat{\mathbf 1}$ has the value $F(\mathbf 1;y)=0$, and $\Psi(D^{\otimes n})=n\Psi(D)$ for $n\ge1$ by (N4) ($D^{\otimes n}\ne0$).
(c) By the remark before the lemma and (N3), $F(C_{u,\theta}(D);y)=\Psi(\widehat{C_{u,\theta}(D)};y)\le\Psi(D;y)$.
(b) Fix $\mu^0\in\mathfrak M$. Let $U$ be the tensor with nodes with node alphabets $\mathfrak M$ and $\{\ast\}$ on the legs $\mathcal A$ given by $U(\mu,\ast;m)=\prod_q\mathbf 1[\mu_q\in M_q]\prod_a\mathbf 1[m_a=\mu_{\psi(a)}]$, and for $q\in\mathcal Q$ let $U^{(q)}$ be the tensor on the legs $\mathcal A_q=\psi^{-1}(q)$ with $U^{(q)}(\mu,\ast;m)=\prod_{q'\ne q}\mathbf 1[\mu_{q'}=\mu^0]\,\mathbf 1[\mu_q\in M_q]\prod_{a\in\mathcal A_q}\mathbf 1[m_a=\mu_q]$.

Then $D^{(M)}\simeq D\boxtimes U$, all are nonzero, and by (a) $\Psi(D^{(M)})=\Psi(D;y)+\Psi(U;\pi)$.

\emph{$\Psi(U)=\sum_q\Psi(U^{(q)})$.} The product $\bigotimes_qU^{(q)}$ (extended trivially to $\mathcal A$) has the node alphabet $\mathfrak M^{\mathcal Q}$; its value at $\tilde\mu=(\tilde\mu_{q'})_{q'}$ is nonzero only if $\tilde\mu_{q'}(q)=\mu^0$ for $q\ne q'$.

The node operation with $f_{q'}(\tilde\mu_{q'})=\tilde\mu_{q'}(q')$, $c=1$, followed by the identification of the letter $(m^{(q)}_a)_q$ at $a$ with its only nontrivial entry $m^{(\psi(a))}_a$, gives $U$; the node operation with $f_{q'}(\mu)=(\mu\text{ at }q',\ \mu^0\text{ elsewhere})$ gives back $\bigotimes_qU^{(q)}$. By (N3), (N2), (N4) and (a) the claim follows.

\emph{$\Psi(U^{(q)})=I^\Psi_q(\pi|_{\mathcal A_q})\log|M_q|$.} For $k\ge1$ let $\Lambda_k$ be the tensor with nodes on the legs $\mathcal A_q$ with node alphabet $\{0,\dots,k-1\}$ (and $\{\ast\}$), $\Lambda_k(z,\ast;x)=\mathbf 1[z_{q'}=0\ (q'\ne q),\ x_a=z_q\ (a\in\mathcal A_q)]$, and $\varphi(k)=\Psi(\Lambda_k;\pi|_{\mathcal A_q})$; thus $\Lambda_2=\Lambda_{q,\mathcal A_q}$ and $\varphi(2)=I^\Psi_q(\pi|_{\mathcal A_q})\log2$.

By node operations with maps $f_{q'}$ which are injective on the relevant letters ($\mu^0\mapsto0$ at $q'\ne q$, $M_q\to\{0,\dots,|M_q|-1\}$ at $q$) and their inverses, $\Psi(U^{(q)})=\varphi(|M_q|)$. Moreover $\Lambda_k^{\otimes n}\simeq\Lambda_{k^n}$ (a bijection $\{0,\dots,k-1\}^n\to\{0,\dots,k^n-1\}$ with $(0,\dots,0)\mapsto0$), and $\Lambda_k$ arises from $\Lambda_{k'}$ for $k\le k'$ by the node operation with $c_q(z)=\mathbf 1[z<k]$.

Hence $\varphi(k^n)=n\varphi(k)$ and $\varphi$ is nondecreasing, and for $2^j\le k^n<2^{j+1}$,
\[
 j\varphi(2)\le n\varphi(k)\le(j+1)\varphi(2),\qquad j\log2\le n\log k<(j+1)\log2,
\]
so $\varphi(k)=\varphi(2)\log k/\log2$, as in the proof of Lemma~\ref{pt:lem:diag}.
\end{proof}

\begin{lemma}\label{ct:lem:label}
Let $\Psi$ be as in Lemma~\ref{ct:lem:ext}, $q\in\mathcal Q$, $\mathcal B\ne\varnothing$ and $\mathcal B'$ finite sets, $\pi:\mathcal B\to R$ and $\pi':\mathcal B'\to R$. Then
\[
 I^\Psi_q(\pi')\le I^\Psi_q(\pi\sqcup\pi')\le I^\Psi_q(\pi)+\mathcal P\bigl(\pi(\mathcal B)\cup\pi'(\mathcal B')\bigr)-\mathcal P\bigl(\pi(\mathcal B)\bigr).
\]
\end{lemma}

\begin{proof}
\emph{First inequality.} $\Lambda_{q,\mathcal B'}$, extended trivially to $\mathcal B\sqcup\mathcal B'$, is obtained from $\Lambda_{q,\mathcal B\sqcup\mathcal B'}$ by the all-ones covector at the legs $b\in\mathcal B$ (as $\sum_{x_b}\mathbf 1[x_b=z_q]=1$); apply (N2) and Lemma~\ref{ct:lem:ext}(a).

\emph{Second inequality.} The proofs of Lemma~\ref{pt:lem:poly} and Proposition~\ref{pt:prop:upper} apply verbatim to tensors with nodes $T(z,w;\cdot)$, all matrices acting on the legs and independently of $(z,w)$, with $\Psi$ in place of $F$.

Indeed they use only: (V2) for such matrices, which is (N2); Lemma~\ref{pt:lem:basic}(b),(c), which hold for $\Psi$ by (N2), (N4) and Lemma~\ref{ct:lem:ext}(a); the value of a product with an ordinary diagonal, $\Psi(T\otimes\widehat{\mathrm{Eq}^S_{[N]}})=\Psi(T)+g_F(y|_S)\log N$ by (N4), the agreement with $F$ and \eqref{pt:eq:diag}; and Lemma~\ref{pt:lem:sum}(a) for the $nD+1$ terms of the interpolation in Lemma~\ref{pt:lem:poly}, which holds for $\Psi$ with $g_F(y)$ replaced by $\Gamma$, since (N7) gives $e^{\Psi(\sum_iT_i)/\Gamma}\le\sum_ie^{\Psi(T_i)/\Gamma}$ as in the last sentence of the proof of Lemma~\ref{pt:lem:sum}(b); the resulting term $\Gamma\log(nD+1)$ disappears after division by $n$.

Now let $\mathcal B_1\supseteq\mathcal B$ be finite, $b\notin\mathcal B_1$, and $T=\Lambda_{q,\mathcal B_1}$ extended trivially to $\mathcal B_1\sqcup\{b\}$. The indices $c_{b'}(x_{b'})=x_{b'}\in\{0,1\}$ $(b'\in\mathcal B_1)$ satisfy \eqref{pt:eq:common} on $S=\mathcal B_1$, and evaluating the free letters of $T^{S\to b}$ at the legs $b'\ne b$ at $0$ gives $\Lambda_{q,\mathcal B_1\sqcup\{b\}}$. Hence, by Theorem~\ref{pt:thm:diag},
\[
 I^\Psi_q(\pi_1\sqcup\pi_b)\le I^\Psi_q(\pi_1)+\mathcal P\bigl(\pi_1(\mathcal B_1)\cup\{\pi_b(b)\}\bigr)-\mathcal P\bigl(\pi_1(\mathcal B_1)\bigr)
\]
for $\pi_1:\mathcal B_1\to R$, $\pi_b(b)\in R$. Adding the legs of $\mathcal B'$ one at a time and summing the telescoping differences proves the claim.
\end{proof}

\begin{proposition}\label{ct:prop:mono}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E} and $K\subseteq K'$ in $\mathfrak K$. Then $\mathfrak X_F(K)\subseteq\mathfrak X_F(K')$; hence $E(K')\le E(K)$.
\end{proposition}

\begin{proof}
Let $\Psi\in\mathfrak X_F(K)$, $q\in\mathcal Q$, $\pi':\mathcal B'\to K'_q$ and $\varepsilon>0$. A finite $\varepsilon/\pi$-net $S\subseteq K_q$ of the compact set $K_q$ satisfies $h_S\ge h_{K_q}-\varepsilon/\pi$, hence $\mathcal P(S)\ge\mathcal P(K_q)-\varepsilon$. By Lemma~\ref{ct:lem:label} with $\pi$ the inclusion of $S$, the constraint for $K$ and the monotonicity of $\mathcal P$ ($S\cup\pi'(\mathcal B')\subseteq K'_q$),
\[
 I^\Psi_q(\pi')\le\mathcal P(K_q)+\mathcal P(K'_q)-\mathcal P(K_q)+\varepsilon .
\]
Let $\varepsilon\to0$. The agreement with $F$ does not depend on $K$.
\end{proof}

\emph{Tensors with nodes on names.} Let $P$ be a finite set of names. A \emph{$P$-tensor with nodes} is a tensor with nodes on the legs $P$ whose leg alphabets are all equal to one finite set $X$; $\mathbf 1$ is the one with one-point alphabets and value $1$. As in \S\ref{pt:sss:avg}, every such tensor is identified with one whose alphabets are of the form $[n]$, and all functions below are invariant under bijections of alphabets.

Write $S\le T$ if $S$ arises from $T$ by a node operation as in (N3) followed by matrices at the legs as in (N2). The relation $\le$ is transitive: matrices at the legs commute with node operations, and the composite of the node operations $(f,k,c)$ and $(f',k',c')$ is the node operation with $f''_q=f'_q\circ f_q$, $k''_q(z,w'')=k_q(z,k'_q(f_q(z),w''))$, $c''_q(z,w'')=c'_q(f_q(z),w'')\,c_q(z,k'_q(f_q(z),w''))$.

Products of node operations are node operations, so $S\le T$, $S'\le T'$ imply $S\otimes S'\le T\otimes T'$. If $T\ne0$, then $\mathbf 1\le T$ (Lemma~\ref{ct:lem:ext}(a), proof); and $c\,\mathbf 1_{(z,w,x)}\le\mathbf 1$ for every elementary tensor, by the node operation with $f_q(\ast)=z_q$, $c_q(\ast,w')=\mathbf 1[w'=w_q]$ and the matrices $\mathbf 1[x'_p=x(p)]$ (one of them multiplied by $c$).

A \emph{reduction} of a $P$-tensor with nodes $Y$ is an ordinary $P$-tensor $C_{u,\theta}(Y)$. Then: (R1) if $S\le S'$, for every reduction $C$ there is a reduction $C'$ with $C(S)\preceq C'(S')$ (a contraction composed with a node operation is a contraction, and the matrices at the legs are kept); (R2) $C_{u,\theta}$ is linear; (R3) $C_{u,\theta}(\widehat T\otimes Y)=T\otimes C_{u',\theta'}(Y)$ for an ordinary $P$-tensor $T$, where $(u',\theta')$ is $(u,\theta)$ under $\{\ast\}\times Z\simeq Z$, and every reduction of $\widehat T\otimes Y$ is of this form.

\begin{lemma}\label{ct:lem:lift}
Let $P$ be finite and nonempty, $\varphi$ multiplicative on ordinary $P$-tensors (Definition~\ref{pt:def:mult}), and $\mathcal W$ a set of pairs $(W,\beta)$, $W$ a $P$-tensor with nodes and $\beta>0$, with $(\mathbf 1,1)\in\mathcal W$, $(W\otimes W',\beta\beta')\in\mathcal W$ for $(W,\beta),(W',\beta')\in\mathcal W$, and $\varphi(C(W))\le\beta$ for all $(W,\beta)\in\mathcal W$ and all reductions $C$.

Then there is a function $\chi\ge0$ on $P$-tensors with nodes with: $S\le T\Rightarrow\chi(S)\le\chi(T)$; $\chi(S+T)\le\chi(S)+\chi(T)$ for equal alphabets; $\chi(0)=0$, $\chi(\mathbf 1)=1$, $\chi(S\otimes T)=\chi(S)\chi(T)$; $\chi(W)\le\beta$ for $(W,\beta)\in\mathcal W$; and $\chi(\widehat T)=\varphi(T)$ for ordinary $T$.
\end{lemma}

\begin{proof}
Lemma~\ref{pt:lem:select} and its proof hold verbatim for functions on $P$-tensors with nodes, with $\le$ in place of $\preceq$ and $c(U)=|Z|^{|\mathcal Q|}|W|^{|\mathcal Q|}|X|^{|P|}$: the proof uses only that $\le$ is a preorder compatible with $\otimes$, that $S\otimes B\otimes U$ and $B\otimes S\otimes U$ are equivalent, that $\mathbf 1$ is a unit, and the bound $\chi(U)\le c(U)\chi(\mathbf 1)$, which follows from $U=\sum U(z,w,x)\mathbf 1_{(z,w,x)}$, subadditivity and $U(z,w,x)\mathbf 1_{(z,w,x)}\le\mathbf 1$.

The proof of Lemma~\ref{pt:lem:lift} then applies with reductions in place of the contractions $C_f$, $\widehat T$ in place of $\operatorname{ext}T$, and (R1)--(R3) in place of (L1)--(L3); in step (v), (R3) gives $\varphi(C(\widehat T\otimes U\otimes W))=\varphi(T)\varphi(C'(U\otimes W))$ for every reduction, hence $\psi(\widehat T\otimes U)=\varphi(T)\psi(U)$ directly.
\end{proof}

\begin{lemma}[Extension assertion]\label{ct:lem:extass}
Let $D\ne0$ be a tensor with nodes with $V'\ne\varnothing$, $y:V'\to\R^2$ with $G_0>0$, $(\mathcal A,\psi,\pi)$ a triple as in a list but with $\psi:\mathcal A\to\mathcal Q$ arbitrary and $\pi(\mathcal A)\subseteq R$, $s\in\R$ and $r\in\R^{\mathcal Q}$. Assume that $D^{\otimes n}$ satisfies the list bound $(ns,r)$ at $(y,\psi,\pi)$ for every $n\ge0$.

Then there is an extension with nodes $\Psi$ on $(\mathcal Q,R,G_0)$ with $\Psi(\widehat T;y')=F(T;y')$ for all ordinary $T$ and $y':V''\to R$, $\Psi(D;y)\le s$, and $I^\Psi_q(\pi|_{\psi^{-1}(q)})\le r_q$ for all $q$.
\end{lemma}

\begin{proof}
\emph{Finite name sets.} Let $P\subseteq R$ be finite with $y(V')\cup\pi(\mathcal A)\subseteq P$. By Theorem~\ref{pt:thm:diag} and monotonicity, $g_F(\mathrm{id}_P)=\mathcal P(P)\le\mathcal P(R)=G_0$, so $\varphi=\varphi_{F,G_0}$ is multiplicative on ordinary $P$-tensors (Lemma~\ref{pt:lem:expnorm}(a)).

For $n\ge0$, a finite set $\mathfrak M$ and nonempty $M_q\subseteq\mathfrak M$ let $W_{n,M}=(y\sqcup\pi)_*\bigl((D^{\otimes n})^{(M)}\bigr)$ and $\beta_{n,M}=\exp((ns+\sum_qr_q\log|M_q|)/G_0)$, and let $\mathcal W$ consist of $(\mathbf 1,1)$ and all finite products of the pairs $(W_{n,M},\beta_{n,M})$, with the products of the numbers.

Since $(D^{\otimes n})^{(M)}\otimes(D^{\otimes n'})^{(M')}\simeq(D^{\otimes(n+n')})^{(M\times M')}$ by bijections of alphabets (with $\mathfrak M\times\mathfrak M'$), every member of $\mathcal W$ is equivalent to some $W_{n,M}$ with the same number.

A reduction commutes with the push-forward, so by (V4) and the list bound, for every reduction $C$ with $C(W_{n,M})\ne0$, $\log\varphi(C(W_{n,M}))=F(C_{u,\theta}((D^{\otimes n})^{(M)});y\sqcup\pi)/G_0\le\log\beta_{n,M}$; by (R1) the same holds for the members of $\mathcal W$, and $\varphi(C(\mathbf 1))\le1$.

Lemma~\ref{ct:lem:lift} gives $\chi_P$. Put $\Psi_P(D';y')=G_0\log\chi_P(y'_*D')$ for $D'\ne0$, $y':V''\to P$, and $\Psi_P(0;y')=0$. Then $\Psi_P$ is an extension with nodes on $(\mathcal Q,P,G_0)$: (N2), (N4), (N5) follow from the facts (i)--(iii) in the proof of Lemma~\ref{pt:lem:expnorm}(b), which hold verbatim for tensors with nodes; node operations commute with push-forwards, which gives (N3); (N7) is the subadditivity of $\chi_P$, since $y'_*(S+T)=y'_*S+y'_*T$; and $\chi_P(y'_*\widehat T)=\varphi(y'_*T)=e^{F(T;y')/G_0}$ gives the agreement with $F$, hence (N6) by (V6).

Moreover $\Psi_P\ge0$ ($\chi_P\ge1$ on nonzero tensors as $\mathbf 1\le$ them), $\Psi_P(D';y')\le G_0\log|\{(z,w,x):D'(z,w;x)\ne0\}|$ (elementary tensors are $\le\mathbf 1$), and $\Psi_P((D^{\otimes n})^{(M)};y\sqcup\pi)\le ns+\sum_qr_q\log|M_q|$.

\emph{Limit.} Fix $p_0\in y(V')$. For finite $P\subseteq R$ containing $P_1=y(V')\cup\pi(\mathcal A)$ let $\rho_P:R\to P$ be the identity on $P$ and $p_0$ elsewhere, and $\Psi'_P(D';y')=\Psi_P(D';\rho_P\circ y')$, an extension with nodes on $(\mathcal Q,R,G_0)$ (all axioms concern a fixed position map) which agrees with $F$ at positions in $P$.

Let $\mathcal U$ be an ultrafilter on the finite subsets of $R$ containing $P_1$ which contains $\{P:P\supseteq P_2\}$ for every finite $P_2$. The values $\Psi'_P(D';y')$ lie in a compact interval independent of $P$, so $\Psi=\lim_{\mathcal U}\Psi'_P$ exists.

Each of (N1)--(N7), the agreement with $F$ at given positions, and the bounds for $(D^{\otimes n})^{(M)}$ is an equality or a non-strict inequality between finitely many values which holds for $\mathcal U$-almost all $P$; hence they hold for $\Psi$.

\emph{Conclusion.} By Lemma~\ref{ct:lem:ext}(a),(b) (whose proof does not use the surjectivity of $\psi$), $\Psi(D;y)+\sum_qI^\Psi_q(\pi|_{\psi^{-1}(q)})\log|M_q|\le s+\sum_qr_q\log|M_q|$ for $n=1$, and $\sum_qI^\Psi_q(\pi|_{\psi^{-1}(q)})\log|M_q|\le\sum_qr_q\log|M_q|$ for $n=0$. The case $n=1$, $|M_q|=1$ gives $\Psi(D;y)\le s$; the case $n=0$, $|M_q|=2$, $|M_{q'}|=1$ $(q'\ne q)$ gives $I^\Psi_q(\pi|_{\psi^{-1}(q)})\le r_q$.
\end{proof}

\begin{proposition}\label{ct:prop:var}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E}.
\begin{enumerate}
\item[(a)] $\mathfrak X_F(K)\ne\varnothing$ for every $K\in\mathfrak K$.
\item[(b)] For every $\varepsilon>0$ there are $\nu\ge1$, $u_q:Z^\nu\to W^\nu$ and $\theta_q:Z^\nu\to\{0,1\}$ with $C_{u,\theta}(D^{\otimes\nu})\ne0$ and $F(C_{u,\theta}(D^{\otimes\nu});y)\ge\nu(E(R)-\varepsilon)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Choose $c_q\in K_q$ and the triple $\mathcal A=\mathcal Q$, $\psi=\mathrm{id}$, $\pi(q)=c_q$. For $n\ge0$ and $\mathfrak M$, $M_q$, $u_q$, $\theta_q$ as in the list bound, the tensor \eqref{ct:eq:list} for $D^{\otimes n}$ is
\[
 L(x,m)=\sum_{z}\prod_q\theta_q(z_q,m_q)\mathbf 1[m_q\in M_q]\,D^{\otimes n}(z,(u_q(z_q,m_q))_q;x),
\]
i.e.\ $L=(\otimes A)D^{\otimes n}[\mathrm{id}]$ with the matrices $A_q(m,(z,w))=\theta_q(z,m)\allowbreak\mathbf 1[m\in M_q]\allowbreak\mathbf 1[w=u_q(z,m)]$ at the legs $q$ and the identity at $V'$. Since $D^{\otimes n}[\mathrm{id}]\simeq D[\mathrm{id}]^{\otimes n}$, Lemma~\ref{pt:lem:basic}(b), (c) give $F(L;y\sqcup\pi)\le nC_0$ with $C_0=F(D[\mathrm{id}];y\sqcup\pi)$.

So the list bound $(nC_0,0)$ holds for all $n\ge0$, and Lemma~\ref{ct:lem:extass} gives $\Psi$ agreeing with $F$ with $I^\Psi_q(c_q)\le0$. For $\pi':\mathcal B'\to K_q$ (possibly $\mathcal B'=\varnothing$), Lemma~\ref{ct:lem:label} with $\pi=c_q$ gives
\[
 I^\Psi_q(\pi')\le0+\mathcal P(\{c_q\}\cup\pi'(\mathcal B'))-0\le\mathcal P(K_q).
\]
Hence $\Psi\in\mathfrak X_F(K)$.

(b) Suppose not: for some $\varepsilon>0$, every $\{0,1\}$-valued contraction $C_{u,\theta}(D^{\otimes\nu})\ne0$ has $F(C_{u,\theta}(D^{\otimes\nu});y)<\nu e_1$, $e_1=E(R)-\varepsilon$ (finite by (a)).

\emph{Step 1: every nonzero contraction $A=C_{u,\theta}(D^{\otimes\nu})$ with rational $\theta$ has $F(A;y)\le\nu e_1$.} For $k\ge1$ expand $A^{\otimes k}$ (a relabelling of a contraction of $D^{\otimes\nu k}$ with the maps $u_q$ on the $k$ blocks) according to the counts $N=(N_{q,\zeta})$, $N_{q,\zeta}=|\{i\le k:z^{(i)}_q=\zeta\}|$ $(\zeta\in Z^\nu)$.

The part with counts $N$ is $\prod_{q,\zeta}\theta_q(\zeta)^{N_{q,\zeta}}$ times the contraction with the $\{0,1\}$-valued multipliers $\mathbf 1[\text{counts}=N_q]$; there are at most $(k+1)^{|\mathcal Q||Z|^\nu}$ parts. By Lemma~\ref{pt:lem:basic}(b),(c), Lemma~\ref{pt:lem:sum}(a) and $g_F(y)=G_0$,
\[
 kF(A;y)\le\nu ke_1+G_0|\mathcal Q||Z|^\nu\log(k+1).
\]
Divide by $k$ and let $k\to\infty$.

\emph{Step 2.} Let $\mathcal A_0=\mathcal Q\times V'$, $\psi_0(q,v)=q$, $\pi_0(q,v)=y_v$. For $n\ge0$ and $\mathfrak M$, $M_q\ne\varnothing$, $u_q$, $\theta_q$, the tensor \eqref{ct:eq:list} for $D^{\otimes n}$ is $\sum_{\mu\in\prod_qM_q}C_{u(\cdot,\mu),\theta(\cdot,\mu)}(D^{\otimes n})\boxtimes\mathbf 1_\mu$, where $\mathbf 1_\mu$ is the indicator of the letters $m_{(q,v)}=\mu_q$; each nonzero summand has value $\le ne_1$ by Step 1 ($n\ge1$) or $0$ ($n=0$, a constant).

By Lemma~\ref{pt:lem:sum}(a) and $g_F(y\sqcup\pi_0)=G_0$, $D^{\otimes n}$ satisfies the list bound $(ne_1,(G_0)_q)$ at $(y,\psi_0,\pi_0)$. Lemma~\ref{ct:lem:extass} gives $\Psi$ agreeing with $F$ with $\Psi(D;y)\le e_1$ and $I^\Psi_q(y)\le G_0$. For $\pi':\mathcal B'\to R$, Lemma~\ref{ct:lem:label} gives
\[
 I^\Psi_q(\pi')\le G_0+\mathcal P(R)-G_0=\mathcal P(R).
\]
Hence $\Psi\in\mathfrak X_F((R)_q)$ and $E(R)\le\Psi(D;y)\le E(R)-\varepsilon$, a contradiction.
\end{proof}

\begin{proposition}[List bound]\label{ct:prop:listb}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E}. For every marked configuration with $P_q\subseteq R$ $(q\in\mathcal Q)$ and all integers $N,n\ge0$, the tensor with nodes $D^{\otimes N}\otimes D^{\otimes n}$ satisfies the list bound $\bigl((N+n)E(\operatorname{conv}P),(\mathcal P(P_q))_q\bigr)$ at $(y,\psi,\pi)$ for the list of the configuration.
\end{proposition}

\begin{proof}
Let $D'=D^{\otimes N}\otimes D^{\otimes n}\ne0$, let $\mathfrak M$, $M_q$, $u_q$, $\theta_q$ be as in the definition of the list bound and $L=C_{u,\theta}(D'^{(M)})\ne0$; then all $M_q\ne\varnothing$. Let $\Psi\in\mathfrak X_F((\operatorname{conv}P_q)_q)$. Since $\pi(\psi^{-1}(q))=P_q\subseteq\operatorname{conv}P_q$,
\[
 I^\Psi_q(\pi|_{\psi^{-1}(q)})\le\mathcal P(\operatorname{conv}P_q)=\mathcal P(P_q).
\]
By Lemma~\ref{ct:lem:ext}(c), (b), (N4) and (a),
\[
\begin{aligned}
 F(L;y\sqcup\pi)\le\Psi(D'^{(M)};y\sqcup\pi)&=(N+n)\Psi(D;y)+\sum_qI^\Psi_q(\pi|_{\psi^{-1}(q)})\log|M_q|\\
 &\le(N+n)\Psi(D;y)+\sum_q\mathcal P(P_q)\log|M_q| .
\end{aligned}
\]
Taking the infimum over $\Psi$ (the set is nonempty by Proposition~\ref{ct:prop:var}(a)) gives the claim.
\end{proof}

\emph{Limits.} Let $\mathcal U$ be a nonprincipal ultrafilter on $\N$; for a bounded real sequence $(a_k)$, $\lim_{\mathcal U}a_k$ is the real $a$ with $\{k:|a_k-a|<\varepsilon\}\in\mathcal U$ for all $\varepsilon>0$. It exists, it commutes with continuous functions of finitely many bounded sequences, it preserves non-strict inequalities which hold for $\mathcal U$-almost all $k$, and it equals $\lim_ka_k$ if this limit exists (cofinite sets lie in $\mathcal U$).

\begin{lemma}\label{ct:lem:cpt}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E}, and let $\Psi_k$ $(k\in\N)$ be extensions with nodes on $(\mathcal Q,R,G_0)$ with $\Psi_k(\widehat T;y')=F(T;y')$ for all ordinary $T$ and $y':V''\to R$.
\begin{enumerate}
\item[(a)] Every extension $\Psi$ with nodes on $(\mathcal Q,R,G_0)$ which agrees with $F$ in this way satisfies $0\le\Psi(D';y')\le G_0\log N(D')$ for $D'\ne0$, where $N(D')=|\{(z,w,x):D'(z,w;x)\ne0\}|$.
\item[(b)] $\Psi(D';y')=\lim_{\mathcal U}\Psi_k(D';y')$ defines an extension with nodes on $(\mathcal Q,R,G_0)$ which agrees with $F$.
\item[(c)] Let $K\in\mathfrak K$. If for all $q\in\mathcal Q$, finite $\mathcal B$, $\pi':\mathcal B\to K_q$ and $\varepsilon>0$ the set $\{k:I^{\Psi_k}_q(\pi')\le\mathcal P(K_q)+\varepsilon\}$ lies in $\mathcal U$, then $\Psi\in\mathfrak X_F(K)$ and $\Psi(D;y)=\lim_{\mathcal U}\Psi_k(D;y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The lower bound is Lemma~\ref{ct:lem:ext}(a). Let $c\in\Q^\times$ and $\mathbf 1_{(z,w,x)}$ the indicator of one point, with the node alphabets and leg alphabets of $D'$. It arises from $\widehat{\mathbf 1}$ (one-point alphabets) by the node operation (N3) with $f_q(\ast)=z_q$, $k_q(\ast,w')=\ast$, $c_q(\ast,w')=\mathbf 1[w'=w_q]$, followed by the matrices $\mathbf 1[x'_s=x_s]$ at the legs (N2).

Moreover $c\,\mathbf 1_{(z,w,x)}\simeq\widehat c\otimes\mathbf 1_{(z,w,x)}$ by bijections of alphabets, and $F(c;y')=0$ (Lemma~\ref{pt:lem:basic}(a)). By (N2)--(N4) and Lemma~\ref{ct:lem:ext}(a),
\[
 \Psi\bigl(c\,\mathbf 1_{(z,w,x)};y'\bigr)=\Psi\bigl(\mathbf 1_{(z,w,x)};y'\bigr)\le\Psi(\widehat{\mathbf 1};y')=F(\mathbf 1;y')=0 .
\]
Write $D'=\sum_{i=1}^{N}c_i\mathbf 1_{\xi_i}$ over the $N=N(D')$ points $\xi_i$ of the support. The partial sums are nonzero (disjoint supports), so $N-1$ applications of (N7) give $e^{\Psi(D';y')/G_0}\le\sum_ie^{\Psi(c_i\mathbf 1_{\xi_i};y')/G_0}\le N$.

(b) By (a) and (N1) the sequence $(\Psi_k(D';y'))_k$ is bounded, so $\Psi$ is defined. For given tensors with nodes and positions, each of (N1)--(N7) and the agreement with $F$ is an equality or a non-strict inequality between continuous functions (sums, $e^{t/G_0}$) of finitely many values $\Psi_k(\cdot\,;\cdot)$, which holds for every $k$; it passes to $\lim_{\mathcal U}$.

(c) For $\pi':\mathcal B\to K_q$ and $\varepsilon>0$,
\[
 I^\Psi_q(\pi')=\lim_{\mathcal U}I^{\Psi_k}_q(\pi')\le\mathcal P(K_q)+\varepsilon.
\]
The second claim is the definition of $\Psi$.
\end{proof}

\begin{lemma}\label{ct:lem:cont}
Let $\Psi$ be as in Lemma~\ref{ct:lem:ext} and $q\in\mathcal Q$.
\begin{enumerate}
\item[(a)] For $\mathcal B\ne\varnothing$ and $\pi:\mathcal B\to R$, $I^\Psi_q(\pi)$ depends only on $\pi(\mathcal B)$. For finite nonempty $Y\subseteq R$ we write $I^\Psi_q(Y)$ for $I^\Psi_q$ of the inclusion $Y\to R$.
\item[(b)] For finite nonempty $Y\subseteq R$, compact $L\subseteq R$, a finite set $\mathcal B'$ and $\pi':\mathcal B'\to L$,
\[
 I^\Psi_q(\pi')\le I^\Psi_q(Y)+\pi\sup_\theta\bigl(h_L(\theta)-h_Y(\theta)\bigr)_+ .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\pi_i:\mathcal B_i\to R$ $(i=1,2)$, $\mathcal B_i\ne\varnothing$, with $\pi_1(\mathcal B_1)=\pi_2(\mathcal B_2)=Y$. By Lemma~\ref{ct:lem:label} with $(\pi,\pi')=(\pi_2,\pi_1)$, $I^\Psi_q(\pi_1)\le I^\Psi_q(\pi_2\sqcup\pi_1)\le I^\Psi_q(\pi_2)+\mathcal P(Y)-\mathcal P(Y)$; by symmetry equality holds.
(b) Put $\delta=\sup_\theta(h_L-h_Y)_+$. By Lemma~\ref{ct:lem:label} with $\pi$ the inclusion of $Y$, and $h_{Y\cup\pi'(\mathcal B')}\le\max(h_Y,h_L)\le h_Y+\delta$,
\[
 I^\Psi_q(\pi')\le I^\Psi_q(Y)+\mathcal P\bigl(Y\cup\pi'(\mathcal B')\bigr)-\mathcal P(Y)\le I^\Psi_q(Y)+\frac12\int_0^{2\pi}\delta\,d\theta=I^\Psi_q(Y)+\pi\delta .\qedhere
\]
\end{proof}

\begin{lemma}\label{ct:lem:blaschke}
Let $R\subset\R^2$ be nonempty, compact and convex, and $\mathfrak K$ as in Definition~\ref{ct:def:E}.
\begin{enumerate}
\item[(a)] For $K\in\mathfrak K$ and $\delta>0$ there are finite nonempty $Y_q\subseteq K_q$ with $h_{Y_q}\ge h_{K_q}-\delta$ $(q\in\mathcal Q)$.
\item[(b)] Every sequence $(K^{(k)})$ in $\mathfrak K$ has a subsequence along which $d(K^{(k)},K)\to0$ for some $K\in\mathfrak K$. If $L\in\mathfrak K$ and $K^{(k)}\subseteq L$ for all $k$, then $K\subseteq L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Cover the compact set $K_q$ by finitely many discs of radius $\delta$ with centres in $K_q$, and let $Y_q$ be the set of centres; then $h_{Y_q}(\theta)\ge\langle x,e_\theta\rangle-\delta$ for every $x\in K_q$.
(b) Let $\rho=\max_{x\in R}|x|$ and $h_{k,q}=h_{K^{(k)}_q}$. Then
\[
 |h_{k,q}|\le\rho,\qquad |h_{k,q}(\theta)-h_{k,q}(\theta')|\le\rho|e_\theta-e_{\theta'}|\le\rho|\theta-\theta'|.
\]
By the Arzel\`a--Ascoli theorem a subsequence, again written $(K^{(k)})$, satisfies $h_{k,q}\to h_q$ uniformly on $[0,2\pi]$ for every $q$. Let $C_q$ be the set of limits $x=\lim_jx_j$ of convergent sequences $x_j\in K^{(k_j)}_q$, $k_1<k_2<\cdots$.

For such $x$, $\langle x,e_\theta\rangle=\lim_j\langle x_j,e_\theta\rangle\le\lim_jh_{k_j,q}(\theta)=h_q(\theta)$. For fixed $\theta$ let $x_k\in K^{(k)}_q$ maximize $\langle\cdot,e_\theta\rangle$; a convergent subsequence ($x_k\in R$) has a limit $x\in C_q$ with $\langle x,e_\theta\rangle=h_q(\theta)$. Let $K_q$ be the closed convex hull of $C_q\ne\varnothing$.

It is compact, $K_q\subseteq R$ (as $C_q\subseteq R$), and $h_{K_q}=\sup_{x\in C_q}\langle x,e_\theta\rangle=h_q$. Hence $K\in\mathfrak K$ and $d(K^{(k)},K)\to0$. If $K^{(k)}_q\subseteq L_q$ for all $k$, then $C_q\subseteq L_q$, and $K_q\subseteq L_q$ since $L_q$ is closed and convex.
\end{proof}

\begin{proposition}\label{ct:prop:lsc}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E}, and let $K^{(k)},K\in\mathfrak K$ with $d(K^{(k)},K)\to0$. Then $E(K)\le\liminf_kE(K^{(k)})$.
\end{proposition}

\begin{proof}
Let $\ell=\liminf_kE(K^{(k)})$; we may assume $\ell<\infty$ and, passing to a subsequence, $E(K^{(k)})\to\ell$. By Proposition~\ref{ct:prop:var}(a) choose $\Psi_k\in\mathfrak X_F(K^{(k)})$ with $\Psi_k(D;y)\le E(K^{(k)})+1/k$, and by Lemma~\ref{ct:lem:blaschke}(a) finite nonempty $Y_{k,q}\subseteq K^{(k)}_q$ with $h_{Y_{k,q}}\ge h_{K^{(k)}_q}-1/k$.

Put $d_k=d(K^{(k)},K)$. Then $I^{\Psi_k}_q(Y_{k,q})\le\mathcal P(K^{(k)}_q)\le\mathcal P(K_q)+\pi d_k$ and $h_{K_q}-h_{Y_{k,q}}\le d_k+1/k$, so Lemma~\ref{ct:lem:cont}(b) with $L=K_q$ gives, for $\pi':\mathcal B\to K_q$,
\[
 I^{\Psi_k}_q(\pi')\le\mathcal P(K_q)+\pi(2d_k+1/k)\longrightarrow\mathcal P(K_q).
\]
By Lemma~\ref{ct:lem:cpt}(c), $\Psi=\lim_{\mathcal U}\Psi_k\in\mathfrak X_F(K)$ and $E(K)\le\Psi(D;y)=\lim_{\mathcal U}\Psi_k(D;y)=\ell$.
\end{proof}

\begin{proposition}[Variational value]\label{ct:inp:var}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E}.
\begin{enumerate}
\item[(a)] There is $K\in\mathfrak K$ with $E(K)=E(R)$ such that for every $\delta>0$ there is $\vartheta>0$ with $E(K')\ge E(K)+\vartheta$ for all $K'\in\mathfrak K$ with $K'\subseteq K$ and $H(K)-H(K')\ge\delta$.
\item[(b)] For $K\in\mathfrak K$ and $\varepsilon>0$ there are finite nonempty $S_q\subseteq K_q$ with $E((\operatorname{conv}S_q)_q)\le E(K)+\varepsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $e=E(R)$. By Proposition~\ref{ct:prop:mono}, $E(K)\ge e$ for all $K\in\mathfrak K$. Let $\Sigma=\{K\in\mathfrak K:E(K)\le e\}\ni(R)_q$ and $h_*=\inf_{K\in\Sigma}H(K)\ge0$. Choose $K^{(k)}\in\Sigma$ with $H(K^{(k)})\to h_*$. By Lemma~\ref{ct:lem:blaschke}(b) a subsequence satisfies $d(K^{(k)},K)\to0$ with $K\in\mathfrak K$; by Proposition~\ref{ct:prop:lsc}, $E(K)\le e$, so $E(K)=e$, and $H(K)=h_*$ as $|H(K)-H(K^{(k)})|\le\pi|\mathcal Q|d(K^{(k)},K)$.

Suppose that for some $\delta>0$ there are $K'^{(k)}\in\mathfrak K$ $(k\ge1)$ with $K'^{(k)}\subseteq K$, $H(K)-H(K'^{(k)})\ge\delta$ and $E(K'^{(k)})<e+1/k$. By Lemma~\ref{ct:lem:blaschke}(b) a subsequence satisfies $d(K'^{(k)},K'')\to0$ with $K''\in\mathfrak K$, $K''\subseteq K$; then $H(K'')\le H(K)-\delta<h_*$, and $E(K'')\le e$ by Proposition~\ref{ct:prop:lsc}, i.e.\ $K''\in\Sigma$, a contradiction.

(b) \emph{Choices.} Choose $\Psi\in\mathfrak X_F(K)$ with $\Psi(D;y)\le E(K)+\varepsilon/2$. For $q\in\mathcal Q$ let $U_q\subseteq\R^2$ be the linear subspace parallel to the affine hull of $K_q$, and choose $c_q$ in the relative interior of $K_q$ and $r>0$ with $c_q+ru\in K_q$ for all $q$ and all unit vectors $u\in U_q$.

Let $c:\mathcal Q\to R$, $c(q)=c_q$, $C_*=F(D[\mathrm{id}];y\sqcup c)\ge0$, and $0<\tau<1$ with $\tau C_*\le\varepsilon/2$. Put $K^\tau_q=(1-\tau)K_q+\tau c_q$; then $K^\tau=(K^\tau_q)_q\in\mathfrak K$, $K^\tau_q\subseteq K_q$, and, as $\int_0^{2\pi}\langle c_q,e_\theta\rangle\,d\theta=0$,
\[
 h_{K^\tau_q}(\theta)=(1-\tau)h_{K_q}(\theta)+\tau\langle c_q,e_\theta\rangle,\qquad\mathcal P(K^\tau_q)=(1-\tau)\mathcal P(K_q).
\]
Put $s=(1-\tau)\Psi(D;y)+\tau C_*$.

\emph{Step 1: for every $k\ge1$ there are finite nonempty $Q_{k,q}\subseteq K^\tau_q$ with $h_{K^\tau_q}-h_{Q_{k,q}}\le1/k$, and an extension with nodes $\Psi_k$ on $(\mathcal Q,R,G_0)$ which agrees with $F$, with $\Psi_k(D;y)\le s$ and $I^{\Psi_k}_q(Q_{k,q})\le(1-\tau)\mathcal P(K_q)$ $(q\in\mathcal Q)$.} Let $S_{k,q}\subseteq K_q$ be as in Lemma~\ref{ct:lem:blaschke}(a) for $\delta=1/k$, and $Q_{k,q}=(1-\tau)S_{k,q}+\tau c_q$; then $h_{K^\tau_q}-h_{Q_{k,q}}=(1-\tau)(h_{K_q}-h_{S_{k,q}})\le1/k$.

Every $p\in Q_{k,q}$ is $p=(1-\tau)\sigma(p)+\tau c_q$ with a unique $\sigma(p)\in S_{k,q}$. Consider the list $\mathcal A=\{(q,p):q\in\mathcal Q,\ p\in Q_{k,q}\}$, $\psi(q,p)=q$, $\pi(q,p)=p$, and the maps $\pi_1(q,p)=\sigma(p)$, $\pi_2(q,p)=c_q$, so that $y\sqcup\pi=(1-\tau)(y\sqcup\pi_1)+\tau(y\sqcup\pi_2)$.

Let $n\ge0$, let $\mathfrak M$, $M_q$, $u_q$, $\theta_q$ be as in the list bound, and let $L\ne0$ be the tensor \eqref{ct:eq:list} for $D^{\otimes n}$; then all $M_q\ne\varnothing$. By Lemma~\ref{pt:lem:flatconv},
\[
 F(L;y\sqcup\pi)\le(1-\tau)F(L;y\sqcup\pi_1)+\tau F(L;y\sqcup\pi_2).
\]
Since $\pi_1(\psi^{-1}(q))=S_{k,q}\subseteq K_q$ and $\Psi\in\mathfrak X_F(K)$, the computation in the proof of Proposition~\ref{ct:prop:listb} (Lemma~\ref{ct:lem:ext}(c), (b), (a)) gives $F(L;y\sqcup\pi_1)\le n\Psi(D;y)+\sum_q\mathcal P(K_q)\log|M_q|$.

Let $g:V'\sqcup\mathcal A\to V'\sqcup\mathcal Q$ be the identity on $V'$ and $g(q,p)=q$; then $y\sqcup\pi_2=(y\sqcup c)\circ g$, and $g_*L\simeq(\otimes_sB_s)L'$ (equality up to relabelling of the alphabets), where $L'$ is the tensor \eqref{ct:eq:list} for $D^{\otimes n}$ with the triple $(\mathcal Q,\mathrm{id},c)$ and the same $\mathfrak M,M_q,u_q,\theta_q$, $B_q(\bar m,\mu)=\mathbf 1[\bar m_a=\mu\ (a\in\psi^{-1}(q))]$ for $\bar m\in\mathfrak M^{\psi^{-1}(q)}$, and $B_s$ is the identity for $s\in V'$.

By (V4), Lemma~\ref{pt:lem:basic}(b) and the first two sentences of the proof of Proposition~\ref{ct:prop:var}(a) (with these $c_q$), $F(L;y\sqcup\pi_2)=F(g_*L;y\sqcup c)\le F(L';y\sqcup c)\le nC_*$. Hence
\[
 F(L;y\sqcup\pi)\le ns+\sum_q(1-\tau)\mathcal P(K_q)\log|M_q| ,
\]
i.e.\ $D^{\otimes n}$ satisfies the list bound $(ns,((1-\tau)\mathcal P(K_q))_q)$ at $(y,\psi,\pi)$ for all $n\ge0$. Lemma~\ref{ct:lem:extass} gives $\Psi_k$, and $I^{\Psi_k}_q(\pi|_{\psi^{-1}(q)})=I^{\Psi_k}_q(Q_{k,q})$ by Lemma~\ref{ct:lem:cont}(a).

\emph{Step 2: $\Psi'=\lim_{\mathcal U}\Psi_k\in\mathfrak X_F(K^\tau)$ and $\Psi'(D;y)\le s$.} For $\pi':\mathcal B\to K^\tau_q$, Lemma~\ref{ct:lem:cont}(b) with $Y=Q_{k,q}$ and $L=K^\tau_q$ gives
\[
 I^{\Psi_k}_q(\pi')\le(1-\tau)\mathcal P(K_q)+\pi/k=\mathcal P(K^\tau_q)+\pi/k.
\]
Apply Lemma~\ref{ct:lem:cpt}(c).

\emph{Step 3: finite sets $S_q\subseteq K_q$ with $K^\tau_q\subseteq\operatorname{conv}S_q$.} Let $S_q\subseteq K_q$ be finite such that every $x\in K_q$ has distance $\le r\tau/2$ from $S_q$ (Lemma~\ref{ct:lem:blaschke}(a), proof). For a unit vector $u=e_\theta$ write $u=u_1+u_2$ with $u_1\in U_q$, $u_2\perp U_q$.

For $x\in K_q$ and $p\in S_q$ we have $x-p\in U_q$, so $h_{S_q}(\theta)\ge h_{K_q}(\theta)-\frac{r\tau}2|u_1|$. If $u_1\ne0$, then $c_q+ru_1/|u_1|\in K_q$ gives $h_{K_q}(\theta)\ge\langle c_q,u\rangle+r|u_1|$, hence
\[
 h_{K^\tau_q}(\theta)=h_{K_q}(\theta)-\tau\bigl(h_{K_q}(\theta)-\langle c_q,u\rangle\bigr)\le h_{K_q}(\theta)-\tau r|u_1|\le h_{S_q}(\theta);
\]
if $u_1=0$, then $\langle\cdot,u\rangle$ is constant on $K_q$ and $h_{K^\tau_q}(\theta)=h_{K_q}(\theta)=h_{S_q}(\theta)$. By the separation theorem for the compact convex set $\operatorname{conv}S_q$, $K^\tau_q\subseteq\operatorname{conv}S_q$.

\emph{Conclusion.} By Proposition~\ref{ct:prop:mono} with $K^\tau\subseteq(\operatorname{conv}S_q)_q$, $\Psi'\in\mathfrak X_F((\operatorname{conv}S_q)_q)$. Since $\Psi(D;y)\ge0$,
\[
 E\bigl((\operatorname{conv}S_q)_q\bigr)\le\Psi'(D;y)\le(1-\tau)\Psi(D;y)+\tau C_*\le E(K)+\tfrac\varepsilon2+\tfrac\varepsilon2 .\qedhere
\]
\end{proof}

\emph{Extra names.} Let $J$ be a finite set disjoint from $\R^2$ and $R^\sharp=R\sqcup J$. An \emph{extension with nodes on $(\mathcal Q,R^\sharp,\Gamma)$} is a function $\Psi$ satisfying (N1)--(N7) with positions in $R^\sharp$ in place of $R$; its \emph{ordinary restriction} is $G_\Psi(T;y')=\Psi(\widehat T;y')$ for ordinary $T$ and $y':V''\to R^\sharp$, and $I^\Psi_q(\pi')=\Psi(\Lambda_{q,\mathcal B};\pi')/\log2$ for $\pi':\mathcal B\to R^\sharp$.

It is \emph{compatible} if $G_\Psi$ is a tensor valuation on $R^\sharp$ with $G_\Psi(T;y')=F(T;y')$ for $y'$ with values in $R$. Then the restriction $\Psi|_R$ of $\Psi$ to positions in $R$ is an extension with nodes on $(\mathcal Q,R,\Gamma)$ which agrees with $F$. Lemma~\ref{ct:lem:ext}(a),(b) and their proofs hold for compatible $\Psi$, positions and lists in $R^\sharp$, with $G_\Psi$ in place of $F$: they use only (N2)--(N5) and Lemma~\ref{pt:lem:basic} for the tensor valuation $G_\Psi$.

\begin{lemma}\label{ct:lem:moveN}
Let $\Psi$ be compatible on $(\mathcal Q,R^\sharp,\Gamma)$ and $d=d_{G_\Psi}$. Let $T$ be a tensor with nodes on the legs $V''$, $v\in V''$, $A_v\subseteq X_v$ with $T(z,w;x)\ne0\Rightarrow x_v\in A_v$, $y':V''\to R^\sharp$ and $p\in R^\sharp$. Then $\Psi(T;y'[v\mapsto p])\le\Psi(T;y')+\log|A_v|\,d(y'_v,p)$.
\end{lemma}

\begin{proof}
If $T=0$, both values of $\Psi$ vanish (N1) and $d(y'_v,p)\ge0$ (Lemma~\ref{pt:lem:basic}(a) for $G_\Psi$). Let $T\ne0$, $k=|A_v|$, $\varphi:A_v\to[k]$ a bijection, $o$ a new leg with the alphabet $[k]$ and position $p$, $E=\mathrm{Eq}^{\{v,o\}}_{[k]}$, and $\widetilde T$ the trivial extension of $T$ to $V''\sqcup\{o\}$. As in the proof of Lemma~\ref{pt:lem:move}, by matrices at the legs which do not depend on $(z,w)$,
\[
 U(z,w;x,i)=T(z,w;x)\,\mathbf 1[x_v\in A_v,\ \varphi(x_v)=i]
\]
satisfies $U(z,w;\cdot)=(\otimes B)(\widetilde T\otimes\widehat E)(z,w;\cdot)$, and the tensor $T'(z,w;x,a)=T(z,w;x[v\mapsto a])$ with the alphabet $\{\ast\}$ at $v$ and $X_v$ at $o$ satisfies $T'(z,w;\cdot)=(\otimes B')U(z,w;\cdot)$. After deleting the one-letter leg $v$ and renaming $o$ as $v$, $T'$ is $T$ at the positions $y'[v\mapsto p]$. By (N2), (N4), Lemma~\ref{ct:lem:ext}(a) and \eqref{pt:eq:diag} for $G_\Psi$,
\[
 \Psi(T;y'[v\mapsto p])=\Psi(T';y'\sqcup p)\le\Psi(\widetilde T\otimes\widehat E;y'\sqcup p)=\Psi(T;y')+d(y'_v,p)\log k .\qedhere
\]
\end{proof}

\begin{lemma}\label{ct:lem:Ilow}
Let $\Psi$ be as in Lemma~\ref{ct:lem:ext}, $q\in\mathcal Q$ and $Y\subseteq R$ finite and nonempty. Then $I^\Psi_q(Y)\ge\mathcal P(Y)$.
\end{lemma}

\begin{proof}
With $u_q\equiv\ast$ and $\theta_q\equiv1$,
\[
 C_{u,\theta}(\Lambda_{q,Y})(x)=\sum_{a\in\{0,1\}}\mathbf 1[x_b=a\ (b\in Y)]=\mathrm{Eq}^Y_{\{0,1\}}(x).
\]
By Lemma~\ref{ct:lem:ext}(c), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag}, $\mathcal P(Y)\log2=F(\mathrm{Eq}^Y_{\{0,1\}};\mathrm{id}_Y)\le\Psi(\Lambda_{q,Y};\mathrm{id}_Y)=I^\Psi_q(Y)\log2$.
\end{proof}

In Lemma~\ref{ct:lem:pen} and Proposition~\ref{ct:inp:act}, $F$, $D$, $y$ are as in Definition~\ref{ct:def:E} and a marked configuration with parameters $(\varepsilon,\gamma_0)$ with $P_q\subseteq R$ $(q\in\mathcal Q)$ is given; then $P_q(t)\subseteq\operatorname{conv}P_q\subseteq R$, $J_q=\{j:q(j)=q\}$, and $\Delta$ is as in (K4). Since $|p_j(t)-p_j(t')|\le d_j|t_j-t'_j|$ and $|\mathcal P(Y)-\mathcal P(Y')|\le\pi\sup_\theta|h_Y-h_{Y'}|$, $t\mapsto\mathcal P(P_q(t))$ and $\Delta$ are continuous on $[0,1]^J$.

\begin{lemma}\label{ct:lem:pen}
Let $\kappa\ge0$ and $e_0\in\R$ with $e_0+\kappa\Delta(t)\le E((\operatorname{conv}P_q(t))_q)$ for $t\in[0,1]^J$, and let $\eta>0$. There is $\lambda_0\ge0$ such that for all $\lambda\ge\lambda_0$, all extensions with nodes $\Psi$ on $(\mathcal Q,R,G_0)$ agreeing with $F$ and all $t\in[0,1]^J$
\[
 \Psi(D;y)+\lambda\sum_q\bigl(I^\Psi_q(P_q(t))-\mathcal P(P_q(t))\bigr)\ge e_0-\eta+\kappa\Delta(t).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{ct:lem:Ilow} the sum is $\ge0$, so it suffices to find $\lambda_0$ for which the inequality holds at $\lambda=\lambda_0$. Suppose that for every $k\in\N$ there are $\Psi_k$ and $t_k$ with
\[
 \Psi_k(D;y)+k\sum_q\delta_{k,q}<e_0-\eta+\kappa\Delta(t_k),\qquad\delta_{k,q}=I^{\Psi_k}_q(P_q(t_k))-\mathcal P(P_q(t_k))\ge0 .
\]
As $\Psi_k(D;y)\ge0$ and $\Delta(t_k)\le\sum_q\mathcal P(P_q)$, we get $\delta_{k,q}\le(|e_0|+\kappa\sum_q\mathcal P(P_q))/k$. Let $t_*=\lim_{\mathcal U}t_k$ (coordinatewise) and $\Psi=\lim_{\mathcal U}\Psi_k$ (Lemma~\ref{ct:lem:cpt}(b)). Put $\sigma_k=\max_jd_j|t_{k,j}-t_{*,j}|$. By Lemma~\ref{ct:lem:cont}(b) with $Y=P_q(t_k)$ and $L=P_q(t_*)$,
\[
 I^{\Psi_k}_q(P_q(t_*))\le\mathcal P(P_q(t_k))+\delta_{k,q}+\pi\sigma_k\le\mathcal P(P_q(t_*))+\delta_{k,q}+2\pi\sigma_k ,
\]
and $\lim_{\mathcal U}\sigma_k=\lim_{\mathcal U}\delta_{k,q}=0$. Hence $I^\Psi_q(P_q(t_*))\le\mathcal P(P_q(t_*))$, and by Lemma~\ref{ct:lem:cont}(b) with $Y=P_q(t_*)$, $L=\operatorname{conv}Y$ ($h_L=h_Y$), $I^\Psi_q(\pi')\le\mathcal P(\operatorname{conv}P_q(t_*))$ for all $\pi':\mathcal B\to\operatorname{conv}P_q(t_*)$; so $\Psi\in\mathfrak X_F((\operatorname{conv}P_q(t_*))_q)$. By continuity of $\Delta$,
\[
 E\bigl((\operatorname{conv}P_q(t_*))_q\bigr)\le\Psi(D;y)=\lim_{\mathcal U}\Psi_k(D;y)\le e_0-\eta+\kappa\Delta(t_*),
\]
contrary to the hypothesis.
\end{proof}

\begin{lemma}\label{ct:lem:edge}
Let $G$ be a tensor valuation on a set $\Pi$, $d=d_G$, $k,x,w\in\Pi$ with $L=d(k,x)>0$, and for $s\in[0,1]$ let $m_s\in\Pi$ be an $s$-division point of $(k,x)$. Let $c\ge0$, $\lambda\ge0$, $\rho>0$, $M\ge\rho+\lambda\bigl(L/(4\rho)+1/2\bigr)$ and $A\ge M+c/L-\rho$. Put
\[
 a=d(k,w),\qquad b=d(w,x),\qquad s=a/(a+b).
\]
Then $s\in[0,1]$ and
\[
 ML+sc-\rho(L+\lambda)+\lambda\,d(w,m_s)\le aA+bM .
\]
\end{lemma}

\begin{proof}
By the triangle inequality $a+b\ge L>0$; let $e=a+b-L\ge0$. By Theorem~\ref{pg:thm:cat} (with $c=m_s$, $r=s$, $z=w$) and $ab\le(a+b)^2/4$,
\[
 d(w,m_s)^2\le(1-s)a^2+sb^2-s(1-s)L^2=ab\,\frac{(a+b)^2-L^2}{(a+b)^2}\le\frac{e(2L+e)}4 ,
\]
so $d(w,m_s)\le\frac12(\sqrt{2Le}+e)$, and $\frac12\sqrt{2Le}=\sqrt{Le/2}\le\rho+Le/(8\rho)$. Hence
\[
 \lambda\,d(w,m_s)\le\lambda\rho+e\lambda(L/(8\rho)+1/2)\le\lambda\rho+e(M-\rho).
\]
On the other hand $a\le L+e$, $ac/L\ge ac/(a+b)=sc$, so
\[
 aA+bM\ge a(M+c/L-\rho)+bM\ge(L+e)M+sc-(L+e)\rho .
\]
Subtracting, $aA+bM-\bigl(ML+sc-\rho(L+\lambda)+\lambda d(w,m_s)\bigr)\ge e(M-\rho)+\lambda\rho-\lambda d(w,m_s)\ge0$.
\end{proof}

\emph{Reductions at extra names.} Let $D'$ be a tensor with nodes on the legs $V''$ and $y'':V''\to R^\sharp$; put $V''_R=y''^{-1}(R)$ and $V''_j=y''^{-1}(j)$. A \emph{reduction} of $D'$ at $y''$ consists of maps $u_q:Z\to W$, $\theta_q:Z\to\Q$ and functions $\phi_j:\prod_{v\in V''_j}X_v\to\Q$ $(j\in J)$; its value is the ordinary tensor on the legs $V''_R$
\[
 \rho(D')(x)=\sum_{x'\in\prod_{v\notin V''_R}X_v}\prod_{j\in J}\phi_j\bigl(x'|_{V''_j}\bigr)\,C_{u,\theta}(D')(x,x') .
\]

\begin{lemma}\label{ct:lem:extJ}
Let $F$, $y$ (hence $R$, $G_0$) be as in Definition~\ref{ct:def:E}, $D'\ne0$ a tensor with nodes on the legs $V''$, $y'':V''\to R^\sharp$ and $s\in\R$. Assume that for every $n\ge1$ and every reduction $\rho$ of $D'^{\otimes n}$ at $y''$ with $\rho(D'^{\otimes n})\ne0$, $F(\rho(D'^{\otimes n});y''|_{V''_R})\le ns$. Then there is a compatible extension with nodes $\Psi$ on $(\mathcal Q,R^\sharp,G_0)$ with $\Psi(D';y'')\le s$.
\end{lemma}

\begin{proof}
\emph{Finite name sets.} Let $P\subseteq R$ be finite and nonempty with $y''(V''_R)\subseteq P$, and $\varphi=\varphi_{F,G_0}$ on ordinary $P$-tensors (multiplicative, as in the proof of Lemma~\ref{ct:lem:extass}). Consider $(P\sqcup J)$-tensors with nodes, the preorder $\le$ of the paragraph before Lemma~\ref{ct:lem:lift}, and as reductions the maps $C(Y)(x)=\sum_{x'\in X^J}\prod_j f_j(x'_j)C_{u,\theta}(Y)(x,x')$ to ordinary $P$-tensors ($f_j:X\to\Q$).

For an ordinary $P$-tensor $T$ let $\operatorname{ext}T$ be the $(P\sqcup J)$-tensor $T(x)$ independent of the letters at $J$. Then (R1), (R2) hold for these reductions (matrices at $j\in J$ are absorbed into $f_j$, those at $P$ are kept), and (R3) holds in the form $C(\widehat{\operatorname{ext}T}\otimes Y)=T\otimes C'(Y)$ with $f'_j(w)=\sum_af_j(a,w)$, every $C'$ arising in this way (use $f_j(a,w)=\mathbf 1[a=a_0]f'_j(w)$ for a letter $a_0$ of $T\ne0$), as in (L3) and (R3).

Hence Lemma~\ref{ct:lem:lift} and its proof hold for $(P\sqcup J)$-tensors with nodes, these reductions, and $\widehat{\operatorname{ext}T}$ in place of $\widehat T$. Apply it with $\mathcal W$ consisting of $(\mathbf 1,1)$ and all finite products of the pairs $(W_n,e^{ns/G_0})$, $W_n=y''_*(D'^{\otimes n})$ $(n\ge1)$, with the products of the numbers; $W_n\otimes W_{n'}\simeq W_{n+n'}$ by bijections of alphabets, so a product $W=\bigotimes_iW_{n_i}$, with the number $\prod_ie^{n_is/G_0}=e^{Ns/G_0}$, $N=\sum_in_i$, satisfies $W\le W_N$, and for every reduction $C$ (R1) gives $C'$ with $\varphi(C(W))\le\varphi(C'(W_N))$ (monotonicity of $\varphi$).

Hence it suffices to check $\varphi(C(W_n))\le e^{ns/G_0}$ (and $\varphi(C(\mathbf 1))\le1$, as $C(\mathbf 1)$ is constant). For a reduction $C$, $C(W_n)\simeq(y''|_{V''_R})_*\rho(D'^{\otimes n})$ for the reduction $\rho$ at $y''$ with the same $u_q,\theta_q$ and with $\phi_j$ obtained from $f_j$ by summing over the components of the letter at $j$ on which $W_n$ does not depend; by (V4) and the hypothesis, $\varphi(C(W_n))=e^{F(\rho(D'^{\otimes n});y''|_{V''_R})/G_0}\le e^{ns/G_0}$ if $C(W_n)\ne0$.

Let $\chi_P$ be the resulting function and $\Psi_P(D'';y')=G_0\log\chi_P(y'_*D'')$ for $D''\ne0$ and $y'$ with values in $P\sqcup J$, $\Psi_P(0;y')=0$. As in the proof of Lemma~\ref{ct:lem:extass}, $\Psi_P$ satisfies (N1)--(N5) and (N7) with positions in $P\sqcup J$, $0\le\Psi_P(D'';y')\le G_0\log N(D'')$, and $\Psi_P(D';y'')\le s$.

The function $U\mapsto\chi_P(\widehat U)$ on ordinary $(P\sqcup J)$-tensors is multiplicative ($U\preceq U'$ implies $\widehat U\le\widehat{U'}$; $\widehat{U\otimes U'}\simeq\widehat U\otimes\widehat{U'}$), so $G_{\Psi_P}$ is a tensor valuation on $P\sqcup J$ by Lemmas~\ref{pt:lem:expnorm}(b) and~\ref{pt:lem:pull}(a); in particular (N6) holds by (V6) for $G_{\Psi_P}$, and $\Psi_P$ is an extension with nodes on $(\mathcal Q,P\sqcup J,G_0)$.

For $y'$ with values in $P$, $y'_*\widehat T=\widehat{\operatorname{ext}(y'_*T)}$ as in the proof of Theorem~\ref{pt:thm:avg}, so $G_{\Psi_P}(T;y')=G_0\log\varphi(y'_*T)=F(T;y')$.

\emph{Limit.} Fix $p_0\in P_1=y''(V''_R)\cup\{y(v_0)\}$ ($v_0\in V'$). For finite $P\supseteq P_1$ let $\rho_P:R^\sharp\to P\sqcup J$ be the identity on $P\sqcup J$ and $p_0$ on $R\setminus P$, and $\Psi'_P(D'';y')=\Psi_P(D'';\rho_P\circ y')$. Let $\mathcal U'$ be an ultrafilter on the finite subsets of $R$ containing $P_1$ which contains $\{P:P\supseteq P_2\}$ for every finite $P_2$.

The values lie in $[0,G_0\log N(D'')]$, so $\Psi=\lim_{\mathcal U'}\Psi'_P$ exists; (N1)--(N7), the bound $\Psi(D';y'')\le s$ and the agreement with $F$ at given positions in $R$ pass to the limit as in the proof of Lemma~\ref{ct:lem:extass}, and $G_\Psi=\lim_{\mathcal U'}G_{\Psi_P}\circ\rho_P$ is a tensor valuation on $R^\sharp$ by Lemma~\ref{pt:lem:pull}(a),(b).
\end{proof}

\begin{proposition}[Action on marked positions]\label{ct:inp:act}
Let $F$, $D$, $y$ be as in Definition~\ref{ct:def:E}, and let a marked configuration with parameters $(\varepsilon,\gamma_0)$ and $P_q\subseteq R$ $(q\in\mathcal Q)$ be given; we regard $J$ as a set of names disjoint from $\R^2$. Let $\kappa\ge0$ and $e_0\in\R$ with
\[
 e_0+\kappa\,\Delta(t)\le E\bigl((\operatorname{conv}P_q(t))_q\bigr)\qquad(t\in[0,1]^J),
\]
and let $\varepsilon'>0$ and $n_1\ge1$. Then there are $N\ge1$ with $n_1\mid N$ and an action $\mathbf t$ on $D^{\otimes N}$ with $A_{\mathbf t}(D^{\otimes N})\ne0$,
\[
 S_i(\mathbf t)\ge\kappa N\Gamma_i\quad(i\in I),\qquad \sum_qT_q(\mathbf t)+N(e_0-\varepsilon')\le F\bigl(A_{\mathbf t}(D^{\otimes N});y^{\mathbf t}\bigr).
\]
\end{proposition}

\begin{proof}
\emph{Choices.} In this order choose: $\lambda_0$ by Lemma~\ref{ct:lem:pen} with $\eta=\varepsilon'/3$; an integer $l_1\ge1$ with $\lambda=\log l_1\ge\max(\kappa,\lambda_0)$; $\rho>0$ with $\rho\sum_j(d_j+\lambda)\le\varepsilon'/3$; an integer $m_1\ge1$ such that $\beta=\log m_1$ satisfies $\beta\ge\rho+\lambda(d_j/(4\rho)+1/2)$ $(j\in J)$ and $m_1(1-e^{-\rho})\ge1$; and $R^\circ_j=\lfloor e^{\beta+c_j/d_j}\rfloor$ with $c_j=(\lambda-\kappa)\gamma_j\ge0$. Since $e^{\beta+c_j/d_j}(1-e^{-\rho})\ge1$,
\begin{equation}\label{ct:eq:Rj}
 \beta+c_j/d_j-\rho\le\log R^\circ_j\le\beta+c_j/d_j .
\end{equation}
Put $T_1=\lambda\sum_q\mathcal P(P_q)+\beta\sum_jd_j$.

\emph{The tensor $U$.} Let $\mathcal A_\Lambda=\{(q,p):p\in P^0_q\}\sqcup J$, $\psi(q,p)=q$, $\psi(j)=q(j)$ (surjective, as $P^0_q\ne\varnothing$), and $\pi_\Lambda(q,p)=p$, $\pi_\Lambda(j)=j\in R^\sharp$. With $\mathfrak M=M_q=[l_1]$ let $D^{(M)}$ be as before Lemma~\ref{ct:lem:ext} for this list. Let $E$ be the ordinary tensor on the legs $j^-,j^\circ,j^\bullet,j^+$ $(j\in J)$ with positions $p_j,j,j,y_j$,
\[
 E=\mathop{\boxtimes}_{j\in J}\Bigl(\mathrm{Eq}^{\{j^-,j^\circ\}}_{[R^\circ_j]}\boxtimes\mathrm{Eq}^{\{j^\bullet,j^+\}}_{[m_1]}\Bigr),
\]
and $U=D^{(M)}\boxtimes\widehat E$, a nonzero tensor with nodes with positions $y_U=y\sqcup\pi_\Lambda\sqcup(p_j,j,j,y_j)_j$ in $R^\sharp$.

\emph{Step 1: reductions of $U^{\otimes N}$ are actions.} Let $N\ge1$, $L=[l_1]^N$, and identify the node alphabet $(Z\times[l_1])^N$ of $U^{\otimes N}$ with $L\times Z^N$. A reduction $\mathfrak r$ of $U^{\otimes N}$ at $y_U$ consists of $u_q:L\times Z^N\to W^N$, $\theta_q:L\times Z^N\to\Q$ and functions $\phi_j$ of the letters at the legs with position $j$, namely the letter in $L$ at the leg $j\in\mathcal A_\Lambda$, which equals the node letter $l_{q(j)}$, the letter at $j^\circ$, which equals the letter $c_j\in[R^\circ_j]^N$ at $j^-$, and the letter at $j^\bullet$, which equals the letter $h_j\in[m_1]^N$ at $j^+$. Summing these letters gives
\[
\begin{aligned}
 \mathfrak r(U^{\otimes N})(x,\ell,c,h)=\sum_{l\in L^{\mathcal Q}}&\prod_q\prod_{p\in P^0_q}\mathbf 1[\ell_{(q,p)}=l_q]\prod_j\phi_j(l_{q(j)},c_j,h_j)\\
 &\cdot\sum_{z}\prod_q\theta_q(l_q,z_q)\,D^{\otimes N}\bigl(z,(u_q(l_q,z_q))_q;x\bigr),
\end{aligned}
\]
which is $A_{\mathbf t}(D^{\otimes N})$ for the action $\mathbf t$ with $L$, $M=[m_1]^N$, $R_j=[R^\circ_j]^N$, $u_q,\theta_q$ and $\eta_j=\phi_j$, except that $A_{\mathbf t}(D^{\otimes N})$ has in addition the legs $(q,p)$, $p\in P^*_q$, with the alphabet $L$, on whose letters it does not depend.

By Lemma~\ref{pt:lem:basic}(d), $F(\mathfrak r(U^{\otimes N});y_U|_R)=F(A_{\mathbf t}(D^{\otimes N});y^{\mathbf t})$. Moreover $\sum_qT_q(\mathbf t)=NT_1$, and by \eqref{ct:eq:Rj} and (K3)
\[
 S_i(\mathbf t)=N\Bigl(\lambda\Gamma_i+\sum_{i(j)=i}d_j(\beta-\log R^\circ_j)\Bigr)\ge N\Bigl(\lambda\Gamma_i-\sum_{i(j)=i}c_j\Bigr)=\kappa N\Gamma_i .
\]

\emph{Step 2: upper bound for an extension.} Suppose the proposition is false. By Step 1, for every $N\ge1$ with $n_1\mid N$ and every reduction $\mathfrak r$ of $U^{\otimes N}$ at $y_U$ with $\mathfrak r(U^{\otimes N})\ne0$, $F(\mathfrak r(U^{\otimes N});y_U|_R)<N(T_1+e_0-\varepsilon')$.

Lemma~\ref{ct:lem:extJ} for $D'=U^{\otimes n_1}$ (with $(U^{\otimes n_1})^{\otimes n}\simeq U^{\otimes nn_1}$) and $s=n_1(T_1+e_0-\varepsilon')$ gives a compatible $\Psi$ on $(\mathcal Q,R^\sharp,G_0)$ with $\Psi(U^{\otimes n_1};y_U)\le s$, hence by (N4)
\begin{equation}\label{ct:eq:Uup}
 \Psi(U;y_U)\le T_1+e_0-\varepsilon' .
\end{equation}

\emph{Step 3: lower bound.} Let $G=G_\Psi$, $d=d_G$; on $R$, $d(p,p')=d_F(p,p')=|p-p'|$, so $p_j(s)=(1-s)p_j+sy_j$ is an $s$-division point of $(p_j,y_j)$ for $d$. Put $a_j=d(p_j,j)$, $b_j=d(j,y_j)$, $t_j=a_j/(a_j+b_j)$ (Lemma~\ref{ct:lem:edge}), $t=(t_j)\in[0,1]^J$ and $v_j=d(j,p_j(t))$. By Lemma~\ref{ct:lem:ext}(a),(b) for $\Psi$ and Lemma~\ref{pt:lem:basic}(d), \eqref{pt:eq:diag} for $G$,
\[
 \Psi(U;y_U)=\Psi(D;y)+\lambda\sum_qI^\Psi_q\bigl(\pi_\Lambda|_{\psi^{-1}(q)}\bigr)+\sum_j\bigl(a_j\log R^\circ_j+b_j\beta\bigr).
\]
Moving the leg $j$ of $\Lambda_{q,\psi^{-1}(q)}$ from $j$ to $p_j(t)$ for every $j\in J_q$ (Lemma~\ref{ct:lem:moveN}, $A=\{0,1\}$) gives a list with image $P_q(t)$, so by Lemma~\ref{ct:lem:cont}(a) for $\Psi|_R$,
\[
 I^\Psi_q(\pi_\Lambda|_{\psi^{-1}(q)})\ge I^{\Psi|_R}_q(P_q(t))-\sum_{j\in J_q}v_j.
\]
Lemma~\ref{ct:lem:edge} with $k=p_j$, $x=y_j$, $w=j$, $L=d_j$, $c=c_j$, $M=\beta$, $A=\log R^\circ_j$ (admissible by \eqref{ct:eq:Rj}) gives
\[
 a_j\log R^\circ_j+b_j\beta\ge\beta d_j+t_jc_j-\rho(d_j+\lambda)+\lambda v_j.
\]
Hence
\[
 \Psi(U;y_U)\ge\Psi(D;y)+\lambda\sum_qI^{\Psi|_R}_q(P_q(t))+\beta\sum_jd_j+(\lambda-\kappa)\sum_jt_j\gamma_j-\rho\sum_j(d_j+\lambda).
\]
By Lemma~\ref{ct:lem:pen} for $\Psi|_R$ ($\lambda\ge\lambda_0$), $\lambda\sum_q\mathcal P(P_q(t))=\lambda\sum_q\mathcal P(P_q)-\lambda\Delta(t)$, the choice of $\rho$, $\lambda\ge\kappa$ and $\Delta(t)\le\sum_jt_j\gamma_j$ (K4),
\[
 \Psi(U;y_U)\ge T_1+e_0-\tfrac{\varepsilon'}3-\tfrac{\varepsilon'}3+(\lambda-\kappa)\Bigl(\sum_jt_j\gamma_j-\Delta(t)\Bigr)\ge T_1+e_0-\tfrac{2\varepsilon'}3 ,
\]
which contradicts \eqref{ct:eq:Uup}.
\end{proof}

\begin{proposition}[Comparison with a visible power]\label{ct:prop:comp}
Let a marked configuration with parameters $(\varepsilon,\gamma_0)$ be given, with its list $(\mathcal A,\psi,\pi)$. Let $D'$ and $D_0\ne0$ be tensors with nodes on the legs $V'\ne\varnothing$, with node alphabets $Z,W$ and $Z_0,W_0$, let $y:V'\to\R^2$, $\mathbf t$ an action on $D'$ with $A_{\mathbf t}(D')\ne0$, and $G_*\ge\mathcal P(y^{\mathbf t}(V'\sqcup\mathcal A\sqcup J^-\sqcup J^+))$.

Assume that $D'\otimes D_0$ satisfies the list bound $(\Phi,(\mathcal P(P_q))_q)$ at $(y,\psi,\pi)$, and $S_i(\mathbf t)\ge G_*\log|Z_0|$ for all $i\in I$. Then
\[
 F(D_0[\psi];y\sqcup\pi)+F\bigl(A_{\mathbf t}(D');y^{\mathbf t}\bigr)\le\Phi+\sum_qT_q(\mathbf t)+\log|W_0|\sum_q\mathcal P(P_q)+(1+|\mathcal Q|)\,\varepsilon\log|Z_0|+|I|\,G_*\log2 .
\]
\end{proposition}

\begin{proof}
Write $k=|Z_0|\ge1$, $l=|L|$, $m=|M|$, $r_j=|R_j|$, $\mathcal A_q=\{q\}\times P_q$, $J_q=\{j:q(j)=q\}$, and $y^{\mathbf t}$ for the positions of all tensors below, which live on the legs $V'\sqcup\mathcal A\sqcup J^-\sqcup J^+$ (a tensor defined on fewer legs is extended trivially, which does not change its value by Lemma~\ref{pt:lem:basic}(d)).

All positions lie in $Y_\ast:=y^{\mathbf t}(V'\sqcup\mathcal A\sqcup J^-\sqcup J^+)$, so $g_F\le G_*$ for every subfamily by Lemma~\ref{pt:lem:diag} and Theorem~\ref{pt:thm:diag}. We use the following rule. \emph{(Loc) If $S,T$ are tensors on legs $V_S,V_T$, $f:V_S\to U_\ast$, $g:V_T\to U_\ast$ and $y_\ast:U_\ast\to\R^2$ satisfy $y_S=y_\ast\circ f$, $y_T=y_\ast\circ g$ and $f_*S=(\otimes_uB_u)g_*T$ for rational matrices $B_u$, then $F(S;y_S)\le F(T;y_T)$}; indeed, for $S\ne0$ this is (V4) and Lemma~\ref{pt:lem:basic}(b).

We apply it with $U_\ast=Y_\ast$ and $f,g$ given by the positions (grouping all legs at a common position).

\emph{The copies.} For $q\in\mathcal Q$ let $H'_q$ be the tensor on the legs $\mathcal A_q\sqcup\{j^\pm:j\in J_q\}$
\[
 H'_q(\alpha,\lambda,h)=\sum_{a\in L}\prod_{p\in P_q}\mathbf 1[\alpha_{(q,p)}=a]\prod_{j\in J_q}\mathbf 1[\lambda_j=h_j]\qquad(\alpha_{(q,p)}\in L,\ \lambda_j,h_j\in M),
\]
i.e.\ $\mathrm{Eq}^{\mathcal A_q}_L\boxtimes\boxtimes_{j\in J_q}\mathrm{Eq}^{\{j^-,j^+\}}_M$. By Lemma~\ref{pt:lem:basic}(d), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag} ($g_F(p_j,y_j)=d_j$), $H'_q\ne0$ and $F(H'_q;y^{\mathbf t})=T_q(\mathbf t)$.

\emph{The tensors $X(I',U)$.} Let $\ast$ be a new symbol. For $I'\subseteq I$ and $U=(U_q)_q$, $U_q\subseteq Z_0$, let $X(I',U)$ be the tensor with the alphabets $X_s\times X_{0,s}$ at $s\in V'$, $(L\sqcup\{\ast\})^{Z_0}\times W_0\times(Z_0\sqcup\{\ast\})$ at $(q,p)$, $(M\sqcup R_j)^{Z_0}$ at $j^-$ and $M^{Z_0}$ at $j^+$, defined as follows.

The summation variables are $a=(a_{q,\iota})\in L^{\mathcal Q\times Z_0}$, $h=(h_{j,\iota})\in M^{J\times Z_0}$, $v\in\prod_qU_q$, $w\in W_0^{\mathcal Q}$ and $c\in\prod_{j:\,i(j)\in I'}R_j$; put $a^v_q=a_{q,v_q}$ and
\[
 C^v(x)=\sum_{z\in Z^{\mathcal Q}}\prod_q\theta_q(a^v_q,z_q)\,D'\bigl(z,(u_q(a^v_q,z_q))_q;x\bigr),\qquad \kappa_j=\begin{cases}\eta_j(a^v_{q(j)},c_j,h_{j,v_{q(j)}})&i(j)\in I',\\1&i(j)\notin I'.\end{cases}
\]
Then
\[
 X(I',U)(x,x_0,\ldots)=\sum_{a,h,v,w,c}D_0(v,w;x_0)\,C^v(x)\prod_j\kappa_j\cdot\mathbf 1[\text{letters}=\Lambda_{I'}(a,h,v,w,c)],
\]
where $\Lambda_{I'}$ prescribes: at $(q,p)$ the letter $((\alpha_\iota)_\iota,w_q,\beta)$ with $\alpha_\iota=a_{q,\iota}$, except $\alpha_{v_q}=\ast$ if $p\in H_i$ for some $i\in I'$; $\beta=v_q$ if $q\in\mathcal Q_0$ or $p\in H_i$ for some $i\in I'$, and $\beta=\ast$ otherwise; at $j^-$ the tuple $(h_{j,\iota})_\iota$ with the entry $\iota=v_{q(j)}$ replaced by $c_j$ if $i(j)\in I'$; at $j^+$ the tuple $(h_{j,\iota})_\iota$. Put
\[
 B(I')=\Phi+\log|W_0|\sum_q\mathcal P(P_q)+k\sum_qT_q(\mathbf t)+\sum_{i\in I'}\bigl(\mathcal P(H_i)\log k+G_*\log2\bigr).
\]
We show by induction on $|I'|$, for all $U$ simultaneously:
\begin{equation}\label{ct:eq:ind}
 X(I',U)\ne0\ \Longrightarrow\ F(X(I',U);y^{\mathbf t})\le B(I').
\end{equation}

\emph{Case $I'=\varnothing$.} Then $X(\varnothing,U)=L_0\boxtimes E_0$, where $E_0(\lambda,h)=\prod_j\mathbf 1[\lambda_j=h_j]$ on the legs $J^-\sqcup J^+$ with the alphabet $M^{Z_0}$ (the restriction of the alphabet at $j^-$ to $M^{Z_0}$ is an injection), and $L_0$ is the tensor \eqref{ct:eq:list} for $D'\otimes D_0$ with $\mathfrak M=L^{Z_0}\times W_0\times(Z_0\sqcup\{\ast\})$, $M_q=L^{Z_0}\times W_0\times\{\ast\}$ for $q\notin\mathcal Q_0$, $M_q=L^{Z_0}\times W_0\times Z_0$ for $q\in\mathcal Q_0$, and, for $\mu_q=(\alpha,\omega,\beta)$,
\[
 u'_q((z,v),\mu_q)=(u_q(\alpha_v,z),\omega),\qquad \theta'_q((z,v),\mu_q)=\theta_q(\alpha_v,z)\,\mathbf 1[v\in U_q]\cdot\begin{cases}\mathbf 1[\beta=v]&q\in\mathcal Q_0,\\1&q\notin\mathcal Q_0.\end{cases}
\]
Indeed, substituting these maps in \eqref{ct:eq:list} gives the sum over $a,v,w$ of $D_0(v,w;x_0)C^v(x)$ with the letter $((a_{q,\iota})_\iota,w_q,\beta)$ recorded at every $(q,p)$. Since $|M_q|=l^k|W_0|$ for $q\notin\mathcal Q_0$ and $\mathcal P(P_q)=0$ for $q\in\mathcal Q_0$, the list bound gives $F(L_0)\le\Phi+\sum_q\mathcal P(P_q)(k\log l+\log|W_0|)$ if $L_0\ne0$.

Also $E_0\simeq\boxtimes_j\mathrm{Eq}^{\{j^-,j^+\}}_{M^{Z_0}}$ has the value $k\sum_jd_j\log m$. By Lemma~\ref{pt:lem:basic}(d), $F(X(\varnothing,U))\le B(\varnothing)$ if $X(\varnothing,U)\ne0$.

\emph{Induction step.} Let $i\in I\setminus I'$, $q=q(i)$ (so $q\notin\mathcal Q_0$), and assume \eqref{ct:eq:ind} for $I'$ and all $U$. Let $Y$ be defined as $X(I'\cup\{i\},U)$, but with an additional summation variable $\iota\in Z_0$ which replaces $v_q$ in everything that concerns the group $i$: at $(q,p)$ with $p\in H_i$ the letter has $\alpha_\iota=\ast$ and $\beta=\iota$; at $j^-$ with $i(j)=i$ the entry $\iota$ is replaced by $c_j$; and $\kappa_j=\eta_j(a_{q,\iota},c_j,h_{j,\iota})$ for $i(j)=i$.

(1) $Y$ arises from $X(I',U)\otimes\mathrm{Eq}^{\{q\}\times H_i}_{Z_0}$ (the diagonal letter $\iota$ at the legs $(q,p)$, $p\in H_i$) by a local operation as in (Loc): at the position $p\in H_i$ the grouped leg contains $(q,p)$, whose letter in $X(I',U)$ is $((a_{q,\iota'})_{\iota'},w_q,\ast)$ (no group of $I'$ meets $H_i$, and $q\notin\mathcal Q_0$), together with the legs $j^-$, $i(j)=i$, $p_j=p$; apply the matrix which replaces $\alpha_\iota$ by $\ast$, the entry $\iota$ at each such $j^-$ by $c_j$, records $\iota$ as $\beta$, and has the coefficient $\prod_j\eta_j(\alpha_\iota,c_j,h_{j,\iota})$ (all its arguments are letters of the grouped leg).

Every $j$ with $i(j)=i$ has $p_j\in H_i$. By (Loc), (V3), \eqref{pt:eq:diag} and Theorem~\ref{pt:thm:diag}, if $Y\ne0$ then $X(I',U)\ne0$ and
\[
 F(Y)\le F(X(I',U))+\mathcal P(H_i)\log k\le B(I')+\mathcal P(H_i)\log k .
\]
(2) Splitting the summation in $Y$ according to $\iota=v_q$ or $\iota\ne v_q$,
\[
 X(I'\cup\{i\},U)=Y-\sum_{\iota\in Z_0}Y_\iota,
\]
where $Y_\iota$ is the part of $Y$ with this fixed $\iota$ and $v_q\in U_q\setminus\{\iota\}$; for $\iota=v_q$ the letters and coefficients of $Y$ are those of $X(I'\cup\{i\},U)$.

(3) Let $\iota\in Z_0$ with $Y_\iota\ne0$, and let $U'$ agree with $U$ except $U'_q=U_q\setminus\{\iota\}$. In $X(I',U')$ we have $v_q\ne\iota$, so the variables $a_{q,\iota}$ and $h_{j,\iota}$ $(j\in J_q)$ occur in no coefficient and in no replaced entry; they occur exactly as the entries $\iota$ of the letters at $\mathcal A_q$ and $j^\pm$, $j\in J_q$.

Separating these entries by bijections of the alphabets gives $X(I',U')\simeq\mathcal R\otimes H'_q$ for a tensor $\mathcal R$ (the entries $\iota$ never take the value $\ast$ or a value in $R_j$, and restriction along an injection of alphabets preserves values).

The same separation in $Y_\iota$ gives $Y_\iota\simeq\mathcal R'\otimes H''$, where $\mathcal R'$ is $\mathcal R$ with the letter $\beta=\ast$ at the legs $(q,p)$, $p\in H_i$, renamed $\iota$ (so $\mathcal R'\simeq\mathcal R$), and
\[
 H''(\alpha,\lambda,h)=\sum_{a\in L}\prod_{p\in P_q\setminus H_i}\mathbf 1[\alpha_{(q,p)}=a]\prod_{p\in H_i}\mathbf 1[\alpha_{(q,p)}=\ast]\prod_{j\in J_q,\,i(j)\ne i}\mathbf 1[\lambda_j=h_j]\prod_{i(j)=i}\eta_j(a,\lambda_j,h_j),
\]
with $\lambda_j\in R_j$ for $i(j)=i$; indeed, summing the old letter $h_{j,\iota}$ of the left end against the equal letter of the right end leaves $\eta_j(a_{q,\iota},c_j,h_{j,\iota})$ with $h_{j,\iota}$ at $j^+$. Since $y_j\in P_q\setminus H_i$ for $i(j)=i$, $H''$ arises from
\[
 \mathrm{Eq}^{\{q\}\times(P_q\setminus H_i)}_L\boxtimes\boxtimes_{i(j)=i}\mathrm{Eq}^{\{j^-,j^+\}}_{R_j}\boxtimes\boxtimes_{j\in J_q,\,i(j)\ne i}\mathrm{Eq}^{\{j^-,j^+\}}_M
\]
by the local matrices at the positions $y_j$ which send the letter $a$ at $(q,y_j)$ and $c$ at $j^+$ to $a$ and $h$ with the coefficient $\eta_j(a,c,h)$ (product over the $j$ with the same $y_j$). By (Loc), \eqref{pt:eq:diag}, Theorem~\ref{pt:thm:diag} and (K3),
\[
 F(H'')\le\mathcal P(P_q\setminus H_i)\log l+\sum_{i(j)=i}d_j\log r_j+\sum_{j\in J_q,\,i(j)\ne i}d_j\log m=T_q(\mathbf t)-S_i(\mathbf t).
\]
Since $Y_\iota\ne0$, $\mathcal R\ne0$ and $X(I',U')\ne0$. By Lemma~\ref{pt:lem:basic}(b),(c), (V3), the induction hypothesis and $S_i(\mathbf t)\ge G_*\log k$,
\[
 F(Y_\iota)\le F(\mathcal R)+T_q(\mathbf t)-S_i(\mathbf t)=F(X(I',U'))-S_i(\mathbf t)\le B(I')-G_*\log k .
\]
(4) If $\sum_\iota Y_\iota\ne0$, Lemma~\ref{pt:lem:sum}(a) gives $F(\sum_\iota Y_\iota)\le B(I')$. If $Y\ne0$, $\sum_\iota Y_\iota\ne0$ and $X(I'\cup\{i\},U)\ne0$, then (V5) (with $F(-S)=F(S)$ and $g_F\le G_*$) and (1) give $F(X(I'\cup\{i\},U))\le B(I')+\mathcal P(H_i)\log k+G_*\log2=B(I'\cup\{i\})$; if $\sum_\iota Y_\iota=0$, then $X(I'\cup\{i\},U)=Y$ and (1) gives $F(X(I'\cup\{i\},U))\le B(I')+\mathcal P(H_i)\log k\le B(I'\cup\{i\})$; if $Y=0$, then $X(I'\cup\{i\},U)=-\sum_\iota Y_\iota$ and
\[
 F(X(I'\cup\{i\},U))=F(\sum_\iota Y_\iota)\le B(I')\le B(I'\cup\{i\}),
\]
as $\mathcal P(H_i)\log k+G_*\log2\ge0$. This proves \eqref{ct:eq:ind}.

\emph{Recovering the factors.} Let $X=X(I,(Z_0)_q)$. In $X$ the entry $\beta$ at $(q,p)$ equals $v_q$ for all $p\in P^*_q$, for every $q$. For $q\notin\mathcal Q_0$ record this common index also at the legs $(q,p)$, $p\in P^0_q$, one at a time; by Proposition~\ref{pt:prop:upper} (with the indices $\beta$, $|M|=k$; the free letters at the other legs are evaluated at a fixed letter, Lemma~\ref{pt:lem:basic}(b)), Theorem~\ref{pt:thm:diag} and (K1), the resulting tensor $X'$ satisfies
\[
 F(X')\le F(X)+\sum_{q\notin\mathcal Q_0}\bigl(\mathcal P(P_q)-\mathcal P(P^*_q)\bigr)\log k\le F(X)+|\mathcal Q|\,\varepsilon\log k .
\]
In $X'$ the letter $v_q$ is recorded at every leg $(q,p)$, hence at the positions $p_j\in H_{i(j)}$ and $y_j\in P_{q(j)}$ of $j^\pm$. Fix bijections $\sigma_v:\{1,\dots,k-1\}\to Z_0\setminus\{v\}$. At every position apply the bijection of alphabets which lists a tuple $(\cdot_\iota)_{\iota\in Z_0}$ of a node $q$ as $(\cdot_{v_q},\cdot_{\sigma_{v_q}(1)},\dots,\cdot_{\sigma_{v_q}(k-1)})$, using the recorded $v_q$; this gives an equivalent tensor $X''$.

After renaming $l_q=a_{q,v_q}$, $a'_{q,\rho}=a_{q,\sigma_{v_q}(\rho)}$ and $h'_{j,\rho}=h_{j,\sigma_{v_q}(\rho)}$, the summand of $X''$ is $D_0(v,w;x_0)$ times the summand of $A_{\mathbf t}(D')$ (the first entries are $l_q$ at $P^0_q$, $\ast$ at $P^*_q$ for $q\notin\mathcal Q_0$, $c_j$ at $j^-$ and $h_{j,v_{q(j)}}$ at $j^+$, with the coefficient $C^v(x)\prod_j\kappa_j$, which depends on $v$ only through $l$) times the indicators of the copies $\rho=1,\dots,k-1$, which carry no coefficient. Summing over $v,w$, $l$ and $(a',h')$ separately,
\[
 X''\simeq D_0[\psi]\otimes A_{\mathbf t}(D')\otimes\bigotimes_q(H'_q)^{\otimes(k-1)},
\]
where the letters $(v_q,w_q)$ recorded on $\mathcal A_q$ form $D_0[\psi]$, and the legs of $\mathcal A\setminus\bigcup_q(\{q\}\times P^0_q)$, which carry $\ast$, are trivial in $A_{\mathbf t}(D')$ (whose letters at these legs are free; Lemma~\ref{pt:lem:basic}(d) and the remarks before it). All factors are nonzero ($D_0\ne0$), so $X'\ne0$, hence $X\ne0$, and by (V3), \eqref{ct:eq:ind} and (K1),
\[
\begin{aligned}
 F(D_0[\psi])+F(A_{\mathbf t}(D'))+(k-1)\sum_qT_q(\mathbf t)&\le B(I)+|\mathcal Q|\varepsilon\log k\\
 &\le\Phi+\log|W_0|\sum_q\mathcal P(P_q)+k\sum_qT_q(\mathbf t)\\
 &\quad+(1+|\mathcal Q|)\varepsilon\log k+|I|G_*\log2 .
\end{aligned}
\]
Subtracting $(k-1)\sum_qT_q(\mathbf t)$ proves the proposition.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pt:inp:contr}]
\emph{Degenerate case $G_0=0$.} Then $y$ is constant, $y\equiv p$. The hypothesis with $\mathcal A=\mathcal Q$, $\psi=\mathrm{id}$, $\pi\equiv p$ and (V6) give $s\le F(D[\mathrm{id}];p)=0$. Choose $(z^0,w^0,x^0)$ with $D(z^0,w^0;x^0)\ne0$ and put $\nu=1$, $\theta_q(z)=\mathbf 1[z=z^0_q]$, $u_q\equiv w^0_q$. Then $C_{u,\theta}(D)(x)=D(z^0,w^0;x)$ is nonzero at $x^0$, and $F(C_{u,\theta}(D);y)\ge0\ge s-\varepsilon$ by Lemma~\ref{pt:lem:basic}(a).

\emph{Case $G_0>0$.} By Proposition~\ref{ct:prop:var}(b) it suffices to show $s\le e:=E(R)$. Let $K\in\mathfrak K$ be as in Proposition~\ref{ct:inp:var}(a); then $E(K)=e$. We show, for every $\varepsilon>0$,
\begin{equation}\label{ct:eq:main}
 s\le e+\varepsilon\bigl(2+(1+|\mathcal Q|)\log|Z|\bigr),
\end{equation}
which gives $s\le e$. Fix $\varepsilon>0$ and choose, in this order:
\begin{enumerate}
\item[(i)] $\gamma_0>0$ by Lemma~\ref{pt:lem:delete} for $(K_q)_q$ and $\varepsilon$, and $c>0$ with $c\gamma_0=G_0(1+\log|Z|)$;
\item[(ii)] $\vartheta>0$ by Proposition~\ref{ct:inp:var}(a) for $\delta=\varepsilon/c$, and an integer $n_1\ge1$ with $n_1\vartheta>cH(K)$; put $\kappa=c/n_1$, so $\kappa H(K)\le\vartheta$, and $\varepsilon'=\varepsilon/(2n_1+1)$, $e_0=e-\varepsilon/n_1$;
\item[(iii)] finite nonempty $S_q\subseteq K_q$ with $E((\operatorname{conv}S_q)_q)\le e+\varepsilon'$ by Proposition~\ref{ct:inp:var}(b), and a marked configuration with parameters $(\varepsilon,\gamma_0)$ and $S_q\subseteq P_q\subseteq K_q$ by Lemma~\ref{pt:lem:delete}.
\end{enumerate}
By Proposition~\ref{ct:prop:mono}, $E(\operatorname{conv}P)\le e+\varepsilon'$ and $E(K')\ge e$ for $K'\subseteq K$.

\emph{Step 1: $e_0+\kappa\Delta(t)\le E(X(t))$ for $t\in[0,1]^J$, where $X(t)=(\operatorname{conv}P_q(t))_q\in\mathfrak K$.} We have $X(t)\subseteq K$ and, by $\mathcal P(P_q)\le\mathcal P(K_q)$, $\Delta(t)\le H(K)-H(X(t))$. If $H(K)-H(X(t))\ge\varepsilon/c$, then $E(X(t))\ge e+\vartheta\ge e+\kappa H(K)\ge e+\kappa\Delta(t)$ (as $H(X(t))\ge0$). Otherwise $E(X(t))\ge e$ and $\kappa\Delta(t)\le\kappa\varepsilon/c=\varepsilon/n_1$. In both cases the claim holds.

\emph{Step 2: for every $\eta>0$,}
\[
 s+n_1(e_0-\varepsilon')\le(n_1+1)E(\operatorname{conv}P)+(1+|\mathcal Q|)\varepsilon\log|Z|+\eta .
\]
Let $n_2$ be an integer with $n_2\eta>|I|G_0\log2$, $n_2\ge1$. Proposition~\ref{ct:inp:act} with $n_1n_2$ in place of $n_1$ (and Step 1) gives $N=n_1n$ with $n_2\mid n$, $n\ge n_2$, and an action $\mathbf t$ on $D^{\otimes N}$ with $A=A_{\mathbf t}(D^{\otimes N})\ne0$, $S_i(\mathbf t)\ge\kappa N\Gamma_i$ and $\sum_qT_q(\mathbf t)+N(e_0-\varepsilon')\le F(A;y^{\mathbf t})$.

Apply Proposition~\ref{ct:prop:comp} with $D'=D^{\otimes N}$, $D_0=D^{\otimes n}$ (node alphabets $Z^n,W^n$), $G_*=G_0$ (all positions lie in $R$, and $\mathcal P(R)=G_0$), and $\Phi=(N+n)E(\operatorname{conv}P)$ by Proposition~\ref{ct:prop:listb}. Its hypothesis on $S_i$ holds:
\[
 G_0\log|Z^n|=nG_0\log|Z|\le nc\gamma_0=\kappa N\gamma_0\le\kappa N\Gamma_i\le S_i(\mathbf t)
\]
by (K3). Since $D^{\otimes n}[\psi]\simeq D[\psi]^{\otimes n}$ (regroup the letters), the hypothesis of the proposition and Lemma~\ref{pt:lem:basic}(c) give $F(D^{\otimes n}[\psi];y\sqcup\pi)\ge ns+n\log|W|\sum_q\mathcal P(P_q)$. Proposition~\ref{ct:prop:comp} yields
\[
\begin{aligned}
 &ns+n\log|W|\sum_q\mathcal P(P_q)+\sum_qT_q(\mathbf t)+N(e_0-\varepsilon')\\
 &\quad\le(N+n)E(\operatorname{conv}P)+\sum_qT_q(\mathbf t)+n\log|W|\sum_q\mathcal P(P_q)+(1+|\mathcal Q|)\varepsilon n\log|Z|+|I|G_0\log2 .
\end{aligned}
\]
Divide by $n$ and use $N/n=n_1$ and $|I|G_0\log2\le n\eta$.

\emph{Step 3.} Letting $\eta\to0$ in Step 2 and inserting $E(\operatorname{conv}P)\le e+\varepsilon'$, $e_0=e-\varepsilon/n_1$,
\[
 s\le(n_1+1)(e+\varepsilon')-n_1(e-\varepsilon/n_1-\varepsilon')+(1+|\mathcal Q|)\varepsilon\log|Z|=e+\varepsilon+(2n_1+1)\varepsilon'+(1+|\mathcal Q|)\varepsilon\log|Z|,
\]
which is \eqref{ct:eq:main}. Hence $s\le e$, and Proposition~\ref{ct:prop:var}(b) gives the contraction.
\end{proof}

\subsection{Local functionals}\label{lc:sss:loc}
We construct the functions $\Delta_\ell$ of Proposition~\ref{pm:inp:loc}. By Propositions~\ref{pm:prop:Ladd} and~\ref{pm:prop:Lfin} it suffices to construct, at every level $(I,E)$ and for every finite set $P$ of primes, functions $q_\ell$ with (L1)--(L7), (Sb), (Db) and (St$_P$) of \S\ref{pm:sss:add}. We take for $q_\ell$ the iterated limit of the normalized regularized values of the test tensors of \S\ref{pm:sss:notation} for the local value $\mathrm F_\ell$ of Definition~\ref{pt:def:local}.

The laws of a regularized value are derived from six axioms of a \emph{value system} (Definition~\ref{lc:def:vs}, Lemmas~\ref{lc:lem:Fvs}--\ref{lc:lem:reg}); the level properties follow at finite level (Lemma~\ref{lc:lem:test}) and pass to the limit (Theorem~\ref{lc:thm:levels}); the star inequality follows from the arithmetic inequality of Theorem~\ref{pt:thm:arith}, two geometric estimates for test tensors, proved with the transport rules of \S\S\ref{pt:sss:label} and~\ref{pt:sss:lower} (Proposition~\ref{lc:inp:geom}), and a compactness argument for the weights (Propositions~\ref{lc:prop:weights}--\ref{lc:prop:star}).

Proposition~\ref{pm:inp:loc} assembles the construction. The independence of an added chain in one block (Proposition~\ref{lc:inp:ctx}) is proved by a random covering of word sets. In \cite{abcQ} this is \S\S28.4--29.1 and \S\S44.1--44.3.

Throughout, the notation is that of \S\ref{pm:sss:notation}; $\mathcal P(Y)$ is half the perimeter of the convex hull of a finite set $Y\subset\R^2$ (the length of a segment, $0$ for a point), so that $g_F(y)=\mathcal P(y(V))$ for a flat $F$ by Theorem~\ref{pt:thm:diag}. For a tensor $T$ with alphabets $X_v$, a \emph{relabelling} is as in \S\ref{pt:sss:cong}. For $p\in[0,1]^\rho$ with $\sum_rp_r=1$ put $H(p)=-\sum_rp_r\log p_r$ ($0\log0=0$); $0\le H(p)\le\log|\rho|$, with $H(p)=\log|\rho|$ only for $p_r=1/|\rho|$.

\emph{Value systems and regularized values.}

\begin{definition}\label{lc:def:vs}
Let $V$ be a finite set. A \emph{value system} on $V$ is a triple $(\varphi,\Gamma,\gamma)$ of a real function $\varphi$ on the nonzero tensors with rational entries on the legs $V$, a number $\Gamma$ and a function $\gamma$ on the subsets of $V$ with $0\le\gamma(S)\le\Gamma$, such that for nonzero $S,T$:
\begin{enumerate}
\item[($\Phi$1)] $S\preceq_\Z T$ implies $\varphi(S)\le\varphi(T)$;
\item[($\Phi$2)] $\varphi(S\otimes T)\le\varphi(S)+\varphi(T)$;
\item[($\Phi$3)] $\varphi(T^{\otimes n})=n\varphi(T)$ $(n\ge1)$;
\item[($\Phi$4)] if $T_i$ $(i\in\iota$, $\iota$ finite$)$ are tensors with the same alphabets, $\varphi(T_i)\le s$ whenever $T_i\ne0$, and $\sum_iT_i\ne0$, then $\varphi(\sum_iT_i)\le s+\Gamma\log|\iota|$;
\item[($\Phi$5)] if $S$ is an \emph{integral specialization} of order $e$ of $T$, that is, a specialization of order $e$ in the sense of \S\ref{pt:sss:label} with matrices $A_v\in\Z[t]^{X_v\times Y_v}$, then $\varphi(S)\le\varphi(T)$;
\item[($\Phi$6)] $\varphi(T\otimes\mathrm{Eq}^S_M)=\varphi(T)+\gamma(S)\log|M|$ for $S\subseteq V$ and finite nonempty $M$.
\end{enumerate}
\end{definition}

By ($\Phi$1), $\varphi(S)=\varphi(T)$ if $S$ is a relabelling of $T$ (then $S\preceq_\Z T\preceq_\Z S$). We write $\varphi$ for the value system. For a tensor $T\ne0$ with alphabets $X_v$ and weights $\operatorname{wt}_v:X_v\to\R$, the regularized value $\mathcal W_\varphi(T,\operatorname{wt})$ is defined as in \S\ref{pm:sss:notation}.

More generally, let $c_v:X_v\to D_v$ be maps to finite sets with $\operatorname{wt}_v=\beta_v\circ c_v$. For $n\ge1$ and $\tau_v:D_v\to\N$ let $T^{(n,\tau)}_c(z)=T^{\otimes n}(z)$ if $|\{k<n:c_v(z_v(k))=d\}|=\tau_v(d)$ for all $v,d$, and $T^{(n,\tau)}_c(z)=0$ otherwise (a \emph{coarse type}; for $c_v=\mathrm{id}$ these are the types of \S\ref{pm:sss:notation}), $\langle\beta,\tau\rangle=\sum_{v,d}\beta_v(d)\tau_v(d)$, and
\[
 P^c_n=\max\Bigl\{\frac{\varphi(T^{(n,\tau)}_c)+\langle\beta,\tau\rangle}n:\ T^{(n,\tau)}_c\ne0\Bigr\}.
\]
If $T^{(n,\tau)}_c\ne0$, then $\sum_d\tau_v(d)=n$ and $\langle\beta,\tau\rangle=\sum_{v,k}\operatorname{wt}_v(z_v(k))$ for every $z$ with $T^{(n,\tau)}_c(z)\ne0$.

\begin{lemma}\label{lc:lem:Fvs}
Let $F$ be a tensor valuation on a set $P$ and $y:V\to P$. Then $\varphi(T)=F(T;y)$, $\Gamma=g_F(y)$, $\gamma(S)=g_F(y|_S)$ define a value system on $V$. If $F$ is a flat, $\Gamma=\mathcal P(y(V))$ and $\gamma(S)=\mathcal P(y(S))$.
\end{lemma}

\begin{proof}
$0\le g_F(y|_S)\le g_F(y)$ by Lemma~\ref{pt:lem:diag}. ($\Phi$1)--($\Phi$3) are Lemma~\ref{pt:lem:basic}(b),(c) (as $\preceq_\Z$ implies $\preceq$), ($\Phi$4) is Lemma~\ref{pt:lem:sum}(a), ($\Phi$5) is Lemma~\ref{pt:lem:poly}, and ($\Phi$6) follows from (V3) and \eqref{pt:eq:diag}. The last sentence is Theorem~\ref{pt:thm:diag}.
\end{proof}

\begin{lemma}\label{lc:lem:Flvs}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min}, $V\ne\varnothing$, $y:V\to\R^2$, $\Gamma>0$ with $\Gamma\ge\mathcal P(y(V))$, and $\ell$ a prime. Then $\varphi(T)=\mathrm F_\ell(T)$ (Definition~\ref{pt:def:local}, for $(F,y,\Gamma)$), $\Gamma$ and $\gamma(S)=g_F(y|_S)$ define a value system on $V$, and for nonzero $T$
\[
 -v_\ell(T)\le\mathrm F_\ell(T)\le F(T)-v_\ell(T),\qquad \mathrm F_\ell(aT)=\mathrm F_\ell(T)-\operatorname{ord}_\ell a\quad(a\in\Q^\times);
\]
in particular $\mathrm F_\ell(T)\le F(T)$ if $T$ is integral, and $\mathrm F_\ell(\ell T)=\mathrm F_\ell(T)-1$.
\end{lemma}

\begin{proof}
All tensors are nonzero; zero summands of a decomposition are omitted. Products of auxiliary products are relabellings of auxiliary products, and $F(Z\otimes Z')=F(Z)+F(Z')$, $\mathrm B_\ell(Z)=F(Z)$ (Corollary~\ref{pt:cor:aux}) for auxiliary products $Z,Z'$. By Lemma~\ref{pt:lem:local}(b), $\mathrm F_\ell$ is invariant under relabelling.

\emph{Scaling.} $T=\sum_jt_j$ with $\ell^{m_j}\mid t_j$ if and only if $aT=\sum_jat_j$ with $\ell^{m_j+\operatorname{ord}_\ell a}\mid at_j$, and $F(at_j)=F(t_j)$ (Lemma~\ref{pt:lem:basic}(b)); so $\mathrm A_\ell(aT)=\mathrm A_\ell(T)-\operatorname{ord}_\ell a$. With $(aT)^{\otimes n}=a^nT^{\otimes n}$ and $(aT)\otimes Z=a(T\otimes Z)$ the same identity follows for $\mathrm B_\ell$ and $\mathrm F_\ell$.

\emph{Bounds.} $Z=1$ and Lemma~\ref{pt:lem:local}(b) give $\mathrm F_\ell(T)\le\mathrm B_\ell(T)\le F(T)-v_\ell(T)$. Let $T(x)=\lambda$ with $\operatorname{ord}_\ell\lambda=v_\ell(T)$. For an auxiliary product $Z$, $\lambda Z$ is a relabelling of $(\otimes_v(\delta_{x_v}\otimes\mathrm{id}))(T\otimes Z)$, so by ($\Phi$1) for $\mathrm B_\ell$ (proved below) and scaling,
\[
 \mathrm B_\ell(T\otimes Z)\ge\mathrm B_\ell(\lambda Z)=F(Z)-v_\ell(T).
\]
Hence $\mathrm F_\ell(T)\ge-v_\ell(T)$.

\emph{($\Phi$1).} Let $S=(\otimes_vA_v)T\ne0$ with integral $A_v$. A decomposition $T=\sum_jt_j$ with $\ell^{m_j}\mid t_j$ gives $S=\sum_j(\otimes_vA_v)t_j$, where $\ell^{m_j}\mid(\otimes_vA_v)t_j$ (integral combinations of entries of $t_j$) and $F((\otimes_vA_v)t_j)\le F(t_j)$ for the nonzero terms; so $\mathrm A_\ell(S)\le\mathrm A_\ell(T)$.

As $S^{\otimes n}=(\otimes_vA_v^{\otimes n})T^{\otimes n}$ and $S\otimes Z=(\otimes_v(A_v\otimes\mathrm{id}))(T\otimes Z)$, $\mathrm B_\ell(S)\le\mathrm B_\ell(T)$ and $\mathrm F_\ell(S)\le\mathrm F_\ell(T)$.

\emph{($\Phi$6) and $\gamma\le\Gamma$.} $0\le g_F(y|_S)\le g_F(y)=\mathcal P(y(V))\le\Gamma$ (Lemma~\ref{pt:lem:diag}, Theorem~\ref{pt:thm:diag}). Let $Y$ be an auxiliary product. For every $Z$, $T\otimes Y\otimes Z$ is a relabelling of $T\otimes(Y\otimes Z)$, so $\mathrm B_\ell(T\otimes Y\otimes Z)-F(Z)=\mathrm B_\ell(T\otimes(Y\otimes Z))-F(Y\otimes Z)+F(Y)\ge\mathrm F_\ell(T)+F(Y)$; and
\[
 \mathrm B_\ell(T\otimes Z\otimes Y)\le\mathrm B_\ell(T\otimes Z)+\mathrm B_\ell(Y)=\mathrm B_\ell(T\otimes Z)+F(Y).
\]
Hence
\begin{equation}\label{lc:eq:unit}
 \mathrm F_\ell(T\otimes Y)=\mathrm F_\ell(T)+F(Y).
\end{equation}
$\mathrm{Eq}^S_M$ is a relabelling of the auxiliary product $\mathrm{Eq}^S_{\{0,\dots,|M|-1\}}$, of value $g_F(y|_S)\log|M|$ by \eqref{pt:eq:diag}.

\emph{($\Phi$2).} For auxiliary $Z,Z'$, $\mathrm B_\ell(S\otimes T\otimes Z\otimes Z')-F(Z\otimes Z')\le(\mathrm B_\ell(S\otimes Z)-F(Z))+(\mathrm B_\ell(T\otimes Z')-F(Z'))$.

\emph{($\Phi$3).} By ($\Phi$2), $\mathrm F_\ell(T^{\otimes a})\le a\mathrm F_\ell(T)$. Conversely, for $a\ge2$ and auxiliary $Z$, by Lemma~\ref{pt:lem:local}(b),
\[
 \begin{aligned}
 a\mathrm F_\ell(T)&\le a\mathrm B_\ell(T\otimes Z)-aF(Z)=\mathrm B_\ell(T^{\otimes a}\otimes Z^{\otimes a})-aF(Z)\\
 &\le\mathrm B_\ell(T^{\otimes a}\otimes Z)+\mathrm B_\ell(Z^{\otimes(a-1)})-aF(Z)=\mathrm B_\ell(T^{\otimes a}\otimes Z)-F(Z).
 \end{aligned}
\]

\emph{($\Phi$4).} We show, for nonzero $T_i$ $(i\in\iota)$ with $\sum_iT_i\ne0$,
\begin{equation}\label{lc:eq:expsum}
 e^{\Phi(\sum_iT_i)/\Gamma}\le\sum_ie^{\Phi(T_i)/\Gamma}\qquad(\Phi=\mathrm A_\ell,\mathrm B_\ell,\mathrm F_\ell),
\end{equation}
which gives ($\Phi$4) (terms with $T_i=0$ are omitted). For $\mathrm A_\ell$, concatenate decompositions of the $T_i$. For $\mathrm B_\ell$ let $\varepsilon>0$; by Lemma~\ref{pt:lem:local}(b) there are $C_i$ with $\mathrm A_\ell(T_i^{\otimes m})\le m(\mathrm B_\ell(T_i)+\varepsilon)+C_i$ for all $m\ge0$ ($T^{\otimes0}=1$, $\mathrm A_\ell(1)=0$).

The power $(\sum_iT_i)^{\otimes n}$ is the sum over words $(i_1,\dots,i_n)$ of $\bigotimes_kT_{i_k}$, a relabelling of $\bigotimes_iT_i^{\otimes m_i}$, $m_i$ the counts; by \eqref{lc:eq:expsum} for $\mathrm A_\ell$, Lemma~\ref{pt:lem:local}(a) and the multinomial theorem,
\[
 e^{\mathrm A_\ell((\sum_iT_i)^{\otimes n})/\Gamma}\le\sum_{i_1,\dots,i_n}\prod_ie^{(m_i(\mathrm B_\ell(T_i)+\varepsilon)+C_i)/\Gamma}\le e^{(\sum_iC_i+n\varepsilon)/\Gamma}\Bigl(\sum_ie^{\mathrm B_\ell(T_i)/\Gamma}\Bigr)^n .
\]
Take $\Gamma\log$, divide by $n$, let $n\to\infty$ and then $\varepsilon\to0$. For $\mathrm F_\ell$ choose $Z_i$ with $\mathrm B_\ell(T_i\otimes Z_i)-F(Z_i)\le\mathrm F_\ell(T_i)+\varepsilon$ and put $Z=\bigotimes_iZ_i$; then
\[
 \mathrm B_\ell(T_i\otimes Z)-F(Z)\le\mathrm B_\ell(T_i\otimes Z_i)-F(Z_i)\le\mathrm F_\ell(T_i)+\varepsilon,
\]
and \eqref{lc:eq:expsum} for $\mathrm B_\ell$ applied to $(\sum_iT_i)\otimes Z=\sum_i T_i\otimes Z$ gives
\[
 e^{\mathrm F_\ell(\sum_iT_i)/\Gamma}\le e^{\varepsilon/\Gamma}\sum_ie^{\mathrm F_\ell(T_i)/\Gamma}.
\]

\emph{($\Phi$5).} Let $D=\max\deg A_v(x_v,z_v)$ and write $A_v(t)=\sum_{d\le D}t^dA_{v,d}$ with integral $A_{v,d}$. As $((\otimes_vA_v(t))T)^{\otimes n}\in t^{ne}S^{\otimes n}+t^{ne+1}\Q[t]$ entrywise, $S^{\otimes n}=\sum(\otimes_vA^{(n)}_{v,d_v})T^{\otimes n}$, the sum over the at most $(nD+1)^{|V|}$ tuples $(d_v)$ with $\sum_vd_v=ne$, where $A_v(t)^{\otimes n}=\sum_dt^dA^{(n)}_{v,d}$ with integral $A^{(n)}_{v,d}$.

By ($\Phi$1), ($\Phi$3), ($\Phi$4), $n\mathrm F_\ell(S)\le n\mathrm F_\ell(T)+\Gamma|V|\log(nD+1)$; let $n\to\infty$.
\end{proof}

\begin{lemma}\label{lc:lem:reg}
Let $\varphi$ be a value system on $V$, $T\ne0$ a tensor with alphabets $X_v$ and weights $\operatorname{wt}_v=\beta_v\circ c_v$ as above.
\begin{enumerate}
\item[(a)] For every $n$ there is a nonzero coarse type, and $P^c_n\le\varphi(T)+\sum_v\max\operatorname{wt}_v$. In particular $\mathcal W_\varphi(T,\operatorname{wt})=\sup_nP^{\mathrm{id}}_n$ is the supremum of a nonempty set bounded above.
\item[(b)] $P^c_m\le P^c_{qm}$ $(q\ge1)$, $\mathcal W_\varphi(T,\operatorname{wt})=\sup_nP^c_n$, and for every $n\ge1$
\[
 \mathcal W_\varphi(T,\operatorname{wt})\le P^c_n+\Gamma\sum_v|D_v|\,\frac{\log(n+1)}n .
\]
\item[(c)] Let $T'=(\otimes_vA_v)T\ne0$ with integral $A_v\in\Z^{X'_v\times X_v}$ and weights $\operatorname{wt}'_v$ on $X'_v$ with $\operatorname{wt}'_v(x')\le\operatorname{wt}_v(x)$ whenever $A_v(x',x)\ne0$. Then $\mathcal W_\varphi(T',\operatorname{wt}')\le\mathcal W_\varphi(T,\operatorname{wt})$. In particular $\mathcal W_\varphi$ is unchanged under a relabelling which preserves the weights of the letters in its image.
\item[(d)] For $S\subseteq V$ and finite nonempty $M$, with the weights $\operatorname{wt}_v(x)$ on the letters $(x,m)$ of $T\otimes\mathrm{Eq}^S_M$, $\mathcal W_\varphi(T\otimes\mathrm{Eq}^S_M,\operatorname{wt})=\mathcal W_\varphi(T,\operatorname{wt})+\gamma(S)\log|M|$.
\item[(e)] If $\Gamma>0$ and $T_1,T_2$ have the alphabets $X_v$ and $T_1+T_2\ne0$, then $e^{\mathcal W_\varphi(T_1+T_2,\operatorname{wt})/\Gamma}\le\sum_{i:T_i\ne0}e^{\mathcal W_\varphi(T_i,\operatorname{wt})/\Gamma}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mathcal W=\mathcal W_\varphi(T,\operatorname{wt})$.
(a) If $T(x)\ne0$, the word $(x,\dots,x)$ has $T^{\otimes n}(x,\dots,x)\ne0$, so its coarse type is nonzero. $T^{(n,\tau)}_c=(\otimes_vR_v)T^{\otimes n}$ with diagonal $0/1$ matrices $R_v$, so $\varphi(T^{(n,\tau)}_c)\le n\varphi(T)$ by ($\Phi$1), ($\Phi$3), and $\langle\beta,\tau\rangle\le n\sum_v\max\operatorname{wt}_v$.

(b) Identifying $X_v^{qm}=(X_v^m)^q$, $(T^{(m,\tau)}_c)^{\otimes q}$ is the restriction of $T^{(qm,q\tau)}_c$ to the words whose $q$ blocks of length $m$ have the coarse type $\tau$; by ($\Phi$1), ($\Phi$3), $q\varphi(T^{(m,\tau)}_c)\le\varphi(T^{(qm,q\tau)}_c)$, so $P^c_m\le P^c_{qm}$. Let $n,m\ge1$ and $T^{(mn,\tau)}_c\ne0$.

Splitting the positions into $m$ blocks of length $n$, $T^{(mn,\tau)}_c=\sum R_{\tau_1,\dots,\tau_m}$ over the at most $(n+1)^{m\sum_v|D_v|}$ tuples with $\sum_k\tau_k=\tau$, where $R_{\tau_1,\dots,\tau_m}$ is the restriction to the words whose $k$-th block has the coarse type $\tau_k$, a relabelling of $\bigotimes_kT^{(n,\tau_k)}_c$.

By ($\Phi$2), a nonzero $R$ has $\varphi(R)\le\sum_k(nP^c_n-\langle\beta,\tau_k\rangle)=mnP^c_n-\langle\beta,\tau\rangle$, and ($\Phi$4) gives
\begin{equation}\label{lc:eq:block}
 P^c_m\le P^c_{mn}\le P^c_n+\Gamma\sum_v|D_v|\frac{\log(n+1)}n .
\end{equation}
A type $\tau$ refines the coarse type $c_*\tau$, $T^{(n,\tau)}$ is a restriction of $T^{(n,c_*\tau)}_c$, and the weights agree; so $P^{\mathrm{id}}_n\le P^c_n$. Conversely $T^{(n,\tau')}_c=\sum_{c_*\tau=\tau'}T^{(n,\tau)}$ has at most $(n+1)^{\sum_v|X_v|}$ terms, so $P^c_n\le P^{\mathrm{id}}_n+\Gamma\sum_v|X_v|\log(n+1)/n$ by ($\Phi$4).

Hence $P^c_m\le P^c_{qm}\le\mathcal W+\Gamma\sum_v|X_v|\log(qm+1)/(qm)$ for all $q$, and $\mathcal W=\sup_nP^c_n$; with \eqref{lc:eq:block} this gives the bound.

(c) Let $T'^{(n,\tau')}\ne0$ and $\Pi_{\tau'}$ the restriction to the type $\tau'$. Then $T'^{(n,\tau')}=\sum_\tau S_\tau$, $S_\tau=\Pi_{\tau'}(\otimes_vA_v^{\otimes n})T^{(n,\tau)}\preceq_\Z T^{(n,\tau)}$, with at most $(n+1)^{\sum_v|X_v|}$ terms.

If $S_\tau\ne0$, there are $x'$ of type $\tau'$ and $x$ with $T^{(n,\tau)}(x)\ne0$ and $\prod_{v,k}A_v(x'_v(k),x_v(k))\ne0$, so $\langle\operatorname{wt}',\tau'\rangle=\sum_{v,k}\operatorname{wt}'_v(x'_v(k))\le\sum_{v,k}\operatorname{wt}_v(x_v(k))=\langle\operatorname{wt},\tau\rangle$ and $\varphi(S_\tau)+\langle\operatorname{wt}',\tau'\rangle\le n\mathcal W$.

By ($\Phi$4), $P'_n\le\mathcal W+\Gamma\sum_v|X_v|\log(n+1)/n$ for the maxima $P'_n$ of $T'$; by (b), $P'_m\le P'_{qm}\le\mathcal W+\Gamma\sum_v|X_v|\log(qm+1)/(qm)$ for all $q\ge1$, so $P'_m\le\mathcal W$ for every $m$ ($q\to\infty$) and $\mathcal W_\varphi(T',\operatorname{wt}')=\sup_mP'_m\le\mathcal W$. For a relabelling apply this to the matrices of the relabelling and of its inverse on the image.

(d) Take $c_v(x,m)=x$. For a coarse type $\tau$ on $X_v$, $(T\otimes\mathrm{Eq}^S_M)^{(n,\tau)}_c$ is a relabelling of $T^{(n,\tau)}\otimes\mathrm{Eq}^S_{M^n}$, of value $\varphi(T^{(n,\tau)})+n\gamma(S)\log|M|$ by ($\Phi$6), with the weight $\langle\operatorname{wt},\tau\rangle$. Apply (b).

(e) Write $\mathcal W_i=\mathcal W_\varphi(T_i,\operatorname{wt})$ and $\epsilon_i=e^{\mathcal W_i/\Gamma}$ if $T_i\ne0$, $\epsilon_i=0$ if $T_i=0$. Let $(T_1+T_2)^{(n,\tau)}\ne0$. Expanding, $(T_1+T_2)^{(n,\tau)}=\sum_{a=0}^nS_a$, where $S_a$ is the sum over $A\subseteq[n]$ with $|A|=a$ and types $\tau_1,\tau_2$ with $\tau_1+\tau_2=\tau$ of the restriction of $\bigotimes_{k\in A}T_1\otimes\bigotimes_{k\notin A}T_2$ (factor $k$ at position $k$) to the words whose $A$-part has type $\tau_1$ and whose complement has type $\tau_2$; each term is a relabelling of $T_1^{(a,\tau_1)}\otimes T_2^{(n-a,\tau_2)}$ (one factor if $a\in\{0,n\}$), so a nonzero term has $\varphi+\langle\operatorname{wt},\tau\rangle\le a\mathcal W_1+(n-a)\mathcal W_2$ by ($\Phi$2), and there are at most $\binom na(n+1)^{2\sum_v|X_v|}$ terms. By ($\Phi$4) twice, with $N=1+2\sum_v|X_v|$,
\[
 \begin{aligned}
 \varphi\bigl((T_1+T_2)^{(n,\tau)}\bigr)+\langle\operatorname{wt},\tau\rangle&\le\max_{a:S_a\ne0}\Bigl(a\mathcal W_1+(n-a)\mathcal W_2+\Gamma\log\binom na\Bigr)+N\Gamma\log(n+1)\\
 &\le n\Gamma\log(\epsilon_1+\epsilon_2)+N\Gamma\log(n+1),
 \end{aligned}
\]
since $S_a\ne0$ forces $T_1\ne0$ if $a>0$ and $T_2\ne0$ if $a<n$, and $\sum_a\binom na\epsilon_1^a\epsilon_2^{n-a}=(\epsilon_1+\epsilon_2)^n$. Divide by $n$ and apply (b).
\end{proof}

\emph{Test values.} Fix finite $I\subset\N$ and $E\subset(0,\infty)$, put $\alpha_j=\sqrt{2/2^j}$, $e_*=\max(E\cup\{0\})$ and, for $L>0$, $y=y_{E,j,L}$ and $\Gamma_{j,L}=\mathcal P(y_{E,j,L}(V_E))$. The convex hull of $y_{E,j,L}(V_E)$ is the triangle (or segment) with vertices $(0,0)$, $(0,L)$, $(\alpha_je_*,0)$, so
\begin{equation}\label{lc:eq:Gamma}
 L\le\Gamma_{j,L}=\tfrac12\bigl(L+\alpha_je_*+\sqrt{L^2+\alpha_j^2e_*^2}\bigr)\le L+\alpha_je_*,\qquad \mathcal P\bigl(y_{E,j,L}(\{0\}\cup E)\bigr)=\alpha_je_* .
\end{equation}
For a value system $\varphi$ on $V_E$, a configuration $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$, $x\in\mathcal C_{I,E}^\kappa$, and $j\ge|I|$ put $W_\varphi(\mathfrak s,j)=\mathcal W_\varphi(T_{\mathfrak s,j},\operatorname{wt}_{\mathfrak s,j})$ if $v\ne0$ and
\[
 \Lambda_\varphi(\mathfrak s,j,L)=|\rho|\bigl(W_\varphi(\mathfrak s,j)-L(\log|\rho|+b_j)\bigr)\quad(v\ne0),\qquad \Lambda_\varphi(\mathfrak s,j,L)=0\quad(v=0);
\]
for $\rho=\varnothing$ the matrix is $v=0$, so $\Lambda_\varphi(\mathfrak s,j,L)=0$.
For $j<|I|$ we put $\Lambda_\varphi(\mathfrak s,j,L)=0$; only $j\ge|I|$ matters below.
As $j\ge|I|$, $\Omega^{\rm bal}_{I,j}\ne\varnothing$, $T_{\mathfrak s,j}(z_{r,i,\omega})=v_{ri}$ (the legs $0,1$ of $z_{r,i,\omega}$ determine $(r,i,\omega)$, since $\bot(\omega)$ determines $\omega$), and $T_{\mathfrak s,j}\ne0$ if and only if $v\ne0$; for admissible $\mathfrak s$ with $\rho\ne\varnothing$, $v\ne0$. For $\varphi=F(\cdot;y_{E,j,L})$, $\Lambda_\varphi(\mathfrak s,j,L)=\Lambda_{\mathfrak s}(j,L)$ of Proposition~\ref{pm:inp:real}.

Let $c_u:A_{I,j}\to\kappa\sqcup\rho$ be the first projection at every leg; the weights factor through $c$. If a coarse type of $T_{\mathfrak s,j}$ of length $n$ is nonzero, its counts are $a\in\N^\kappa$ at the legs $0$ and $e\in E$ and $b\in\N^\rho$ at the leg $1$, with $\sum_ia_i=\sum_rb_r=n$, and its weight is $\sum_ia_i(\beta_i-c_j(x_i))$; we write $X^{n;a,b}_{\mathfrak s,j}$ for this restriction of $T_{\mathfrak s,j}^{\otimes n}$ (it does not depend on $\beta$) and
\[
 C_\varphi(X)=\frac{\varphi(X)-\sum_ia_ic_j(x_i)}n-L(\log|\rho|+b_j)\qquad(X=X^{n;a,b}_{\mathfrak s,j}\ne0).
\]
By Lemma~\ref{lc:lem:reg}(b) (with $|D_u|=|\kappa\sqcup\rho|$), for $\rho\ne\varnothing$, every $\beta'\in\R^\kappa$, every nonzero $X=X^{n;a,b}_{\mathfrak s,j}$ and every $n'\ge1$ there is a nonzero $X'=X^{n';a',b'}_{\mathfrak s,j}$ with
\begin{equation}\label{lc:eq:types}
 \begin{gathered}
 \Lambda_\varphi(\mathfrak s[\beta'],j,L)\ge|\rho|\Bigl(C_\varphi(X)+\sum_i\frac{a_i}n\beta'_i\Bigr),\\ \Lambda_\varphi(\mathfrak s,j,L)\le|\rho|\Bigl(C_\varphi(X')+\sum_i\frac{a'_i}{n'}\beta_i+\Gamma(|E|+2)|\kappa\sqcup\rho|\frac{\log(n'+1)}{n'}\Bigr).
 \end{gathered}
\end{equation}
A \emph{table} of $X=X^{n;a,b}_{\mathfrak s,j}$ is a $\pi\in\N^{\rho\times\kappa}$ with $\pi_{ri}=0$ if $v_{ri}=0$, $\sum_i\pi_{ri}=b_r$ and $\sum_r\pi_{ri}=a_i$. If $X\ne0$, choose $z$ with $X(z)\ne0$; then $(z_u(k))_u=z_{r_k,i_k,\omega_k}$ with $v_{r_ki_k}\ne0$ $(k<n)$, and $\pi_{ri}=|\{k:(r_k,i_k)=(r,i)\}|$ is a table of $X$.

\begin{lemma}\label{lc:lem:test}
Let $\varphi$ be a value system on $V_E$, $j\ge|I|$, and let $\mathfrak s=(v,x,\beta)$, $\mathfrak s'=(v',x',\beta')$ be configurations with $x\in\mathcal C^\kappa_{I,E}$, $x'\in\mathcal C^{\kappa'}_{I,E}$; write $W=W_\varphi(\cdot,j)$.
\begin{enumerate}
\item[(a)] If $v'=pvq$ with integral $p,q$, $q_{kk'}\ne0\Rightarrow x'_{k'}=x_k,\ \beta'_{k'}\le\beta_k$, and $v,v'\ne0$, then $W(\mathfrak s')\le W(\mathfrak s)+\gamma(\{0\}\cup E)\log|\kappa'|$.
\item[(b)] If $v\oplus v'\ne0$, then $W(\mathfrak s\oplus\mathfrak s')\le W(\mathfrak s\oplus_u\mathfrak s')$ for every integral $u$.
\item[(c)] If $v\ne0$ and $\varphi(\ell T)=\varphi(T)-1$ for all $T\ne0$, then $W(\mathfrak s^i_{\ell,1})=W(\mathfrak s)$.
\item[(d)] If $v\oplus v'\ne0$ and $h\in\mathcal G_1$ acts through $I$, then $W(h\mathfrak s\oplus\mathfrak s')=W(\mathfrak s\oplus\mathfrak s')$.
\item[(e)] If $v'\ne0$ and $\rho=\varnothing$, then $W(\mathfrak s\oplus\mathfrak s')=W(\mathfrak s')$; if $v\ne0$ and $\rho'=\varnothing$, then $W(\mathfrak s\oplus\mathfrak s')=W(\mathfrak s)$.
\item[(f)] If $\Gamma>0$ and $v,v'\ne0$, then $e^{W(\mathfrak s\oplus\mathfrak s')/\Gamma}\le e^{W(\mathfrak s)/\Gamma}+e^{W(\mathfrak s')/\Gamma}$.
\item[(g)] If $v\ne0$, then $W(\mathfrak s\oplus\mathfrak s)=W(\mathfrak s)+\gamma(V_E)\log2$.
\item[(h)] If $v\ne0$, then $W(\mathfrak s[\beta+c\mathbf 1])=W(\mathfrak s)+c$ $(c\in\R)$, and if $v\oplus v'\ne0$, then $c\mapsto W(\mathfrak s[\beta+c\mathbf 1]\oplus\mathfrak s')$ is convex on $\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
All alphabets are $(\kappa_0\sqcup\rho_0)\times\mathcal S_I^{2^j}$ for the relevant column and target sets; we write a letter as $(k,C)$.

(a) $\kappa'\ne\varnothing$ as $v'\ne0$. Let $S=\{0\}\cup E$ and $T=T_{\mathfrak s,j}\otimes\mathrm{Eq}^S_{\kappa'}$, with the weights of $T_{\mathfrak s,j}$; by Lemma~\ref{lc:lem:reg}(d), $\mathcal W_\varphi(T)=W(\mathfrak s)+\gamma(S)\log|\kappa'|$. Fix $m_0\in\kappa'$ and define integral matrices on basis letters by
\[
\begin{gathered}
 ((k,C),m)\mapsto\mathbf 1[k\in\kappa]\,q_{km}\,(m,C)\ \ (\text{leg }0),\\
 ((r,C),m)\mapsto\mathbf 1[r\in\rho,\,m=m_0]\sum_{b\in\rho'}p_{br}\,(b,C)\ \ (\text{leg }1),
\end{gathered}
\]
\[
 ((k,C),m)\mapsto\mathbf 1[k\in\kappa]\,(m,C)\ \ (\text{legs }e\in E).
\]
A letter tuple of $T$ with nonzero entry is $z_{r,i,\omega}$ with the letter $m$ at the legs of $S$. Its image is $p_{br}v_{ri}q_{im}$ times the tuple $((m,\bot(\omega)),(b,\bot(\omega)),((m,x_i(e)(\omega)))_e)$, which is $z'_{b,m,\omega}$ for $\mathfrak s'$ when $q_{im}\ne0$, as then $x'_m=x_i$. Summing, the image of $T$ is $\sum_{b,m,\omega}(pvq)_{bm}\mathbf 1[z=z'_{b,m,\omega}]=T_{\mathfrak s',j}$.

At the leg $0$ a nonzero matrix entry from $((i,C),m)$ to $(m,C)$ has $q_{im}\ne0$, so $\beta'_m-c_j(x'_m)\le\beta_i-c_j(x_i)$; the other weights are $0$. Lemma~\ref{lc:lem:reg}(c) gives (a).

(b) Let $A_0(t)$ multiply the letters $(k,C)$ with $k\in\kappa'$ by $t$, $A_1(t)$ multiply the letters $(r,C)$ with $r\in\rho$ by $t$, and $A_e=\mathrm{id}$. Then $(\otimes_uA_u(t))T_{\mathfrak s\oplus_u\mathfrak s',j}=tT_{\mathfrak s\oplus\mathfrak s',j}+t^2U$, $U$ the part from the block $u$.

The diagonal matrices $A_u(t)^{\otimes n}$ commute with the restriction to a type $\tau$, so the type-$\tau$ restriction of $T_{\mathfrak s\oplus\mathfrak s',j}^{\otimes n}$ is an integral specialization of order $n$ of that of $T_{\mathfrak s\oplus_u\mathfrak s',j}^{\otimes n}$, with the same weight.

By ($\Phi$5) the maxima $P_n$ for $\mathfrak s\oplus\mathfrak s'$ are at most those for $\mathfrak s\oplus_u\mathfrak s'$.

(c) $T_{\mathfrak s^i_{\ell,1},j}$ is $T_{\mathfrak s,j}$ with the entries at $z_{r,i,\omega}$ multiplied by $\ell$, and the weight of the letters $(i,C)$ at the leg $0$ raised by $1$. For a type $\tau$ with $a_i$ letters of the form $(i,C)$ at the leg $0$, the restrictions are $\ell^{a_i}X$ and $X$ and the weights $\langle\operatorname{wt},\tau\rangle+a_i$ and $\langle\operatorname{wt},\tau\rangle$; as $\varphi(\ell^{a_i}X)=\varphi(X)-a_i$, all $P_n$ agree.

(d) Let $h_I$ be the bijection of $\Omega_I$ with $(h\omega)|_I=h_I(\omega|_I)$ (Lemma~\ref{md:lem:G}(1) on $\Omega_1$); $h$ maps $\Omega_I\subset\Omega_1$ onto itself by $h_I$. For a partition $Y$ and $a\in\Omega_I$, $b\in(hY)[h_Ia]$ if and only if $h_I^{-1}b\in Y[a]$, so $(hY)[h_Ia]=h_I(Y[a])$. Let $\psi(C)=(h_I(C_k))_k$ on $\mathcal S_I^{2^j}$ and $h_I\omega=(h_I\omega_k)_k$, a bijection of $\Omega^{\rm bal}_{I,j}$.

Then $\bot(h_I\omega)=\psi(\bot(\omega))$ and $(hx_i)(e)(h_I\omega)=\psi(x_i(e)(\omega))$, so the bijection $(k,C)\mapsto(k,\psi(C))$ for $k\in\kappa\sqcup\rho$ and the identity on the letters of $\mathfrak s'$, at every leg, carries $T_{\mathfrak s\oplus\mathfrak s',j}$ to $T_{h\mathfrak s\oplus\mathfrak s',j}$. Since $\{(hx_i)(t)(\omega)\}=\psi(\{x_i(t)(\omega)\})$, $c_j(hx_i)=c_j(x_i)$ and the weights are preserved; apply Lemma~\ref{lc:lem:reg}(c).

(e) If $\rho=\varnothing$, $T_{\mathfrak s\oplus\mathfrak s',j}$ is the extension by zero of $T_{\mathfrak s',j}$ along the inclusions of alphabets, with the same weights on the letters of $\mathfrak s'$; apply Lemma~\ref{lc:lem:reg}(c). The case $\rho'=\varnothing$ is the same.

(f) $T_{\mathfrak s\oplus\mathfrak s',j}=T_1+T_2$ with $T_1,T_2$ the extensions by zero of $T_{\mathfrak s,j}$, $T_{\mathfrak s',j}$; with the weights of $\mathfrak s\oplus\mathfrak s'$, $\mathcal W_\varphi(T_1)=W(\mathfrak s)$, $\mathcal W_\varphi(T_2)=W(\mathfrak s')$ by Lemma~\ref{lc:lem:reg}(c). Apply Lemma~\ref{lc:lem:reg}(e).

(g) $(k,C,m)\mapsto(k^{(m)},C)$, with $k^{(1)},k^{(2)}$ the two copies of $k$ in $\mathfrak s\oplus\mathfrak s$, is a weight preserving relabelling of $T_{\mathfrak s,j}\otimes\mathrm{Eq}^{V_E}_{\{1,2\}}$ onto $T_{\mathfrak s\oplus\mathfrak s,j}$. Apply Lemma~\ref{lc:lem:reg}(c),(d).

(h) The tensors do not depend on $\beta$. A nonzero type of $\mathfrak s$ has $\sum_ia_i=n$, so its weight increases by $nc$. For $\mathfrak s[\beta+c\mathbf 1]\oplus\mathfrak s'$ the weight of a type increases by $ca^{(1)}$, $a^{(1)}$ the number of letters $(k,C)$, $k\in\kappa$, at the leg $0$; $W$ is the supremum of the affine functions $c\mapsto(\varphi(X)+\langle\operatorname{wt},\tau\rangle+ca^{(1)})/n$, finite by Lemma~\ref{lc:lem:reg}(a).
\end{proof}

\emph{Local value systems.} Let $\mathfrak F$ be the filter on $\N_{\ge1}\times\N$ of the sets $A$ such that $\{j:(L,j)\in A\}\in\mathcal U$ for all sufficiently large $L$, and fix an ultrafilter $\mathcal U'\supseteq\mathfrak F$ on $\N_{\ge1}\times\N$. Along $\mathfrak F$, $L\to\infty$ and $j\to\infty$ ($\mathcal U$ is nonprincipal); in particular $\alpha_j\to0$, and $L\ge2$, $j\ge|I|$ on a set of $\mathfrak F$.

By Proposition~\ref{pm:inp:real}, if $\widetilde F$ is as there for a homogeneous flat $F$, then $\Lambda_{F(\cdot;y_{E,j,L})}(\mathfrak s,j,L)\to J_{\widetilde F}(\mathfrak s)$ along $\mathfrak F$, hence along $\mathcal U'$, for every $\mathfrak s\in\mathfrak A_{I,E}$ (for $\rho=\varnothing$ the left side is $0$ by definition, and $\Lambda_{\mathfrak s}(j,L)=0$ for all $(j,L)$, so $J_{\widetilde F}(\mathfrak s)=0$ by Proposition~\ref{pm:inp:real}).

\begin{definition}\label{lc:def:lvs}
Let $F$ be a flat. A \emph{local value system} at level $(I,E)$ for $F$ is a family $\Phi=(\varphi_{L,j})_{L\ge1,j\in\N}$ of value systems on $V_E$ such that $\Gamma(\varphi_{L,j})=\Gamma_{j,L}$, $\gamma_{L,j}(S)=g_F(y_{E,j,L}|_S)$, $\varphi_{L,j}(T)\le F(T;y_{E,j,L})$ for integral $T\ne0$, and for every $\mathfrak s\in\mathfrak A_{I,E}$ there is $K$ with $|\Lambda_{\varphi_{L,j}}(\mathfrak s,j,L)|\le K$ on a set of $\mathfrak F$.

Then $q_\Phi(\mathfrak s)=\lim_{(L,j)\to\mathcal U'}\Lambda_{\varphi_{L,j}}(\mathfrak s,j,L)$ for $\mathfrak s\in\mathfrak A_{I,E}$, and $q_\Phi(\mathfrak s)=0$ otherwise.
\end{definition}

The limit exists, as the values lie in $[-K,K]$ on a set of $\mathcal U'$. By Lemma~\ref{lc:lem:Fvs} and \eqref{lc:eq:Gamma}, $\gamma_{L,j}(V_E)=\Gamma_{j,L}$ and $\gamma_{L,j}(\{0\}\cup E)=\alpha_je_*$.

\begin{proposition}[An added chain in one block]\label{lc:inp:ctx}
Let $F$ be a flat, $I=I_1\sqcup I_2$, $\Phi$ a local value system at level $(I,E)$ for $F$, $\mathfrak s,\mathfrak s'\in\mathfrak A_{I,E}$ with $\mathfrak s$ depending on $I_1$, and $y\in\mathcal C_{I,E}$ depending on $I_2$. Then $\Lambda_{\varphi_{L,j}}((\mathfrak s+y)\oplus\mathfrak s',j,L)-\Lambda_{\varphi_{L,j}}(\mathfrak s\oplus\mathfrak s',j,L)\to0$ along $\mathfrak F$.
\end{proposition}

The proof compares the word set $\Omega^{\rm bal}_{I,j}$ with $\Omega^{\rm bal}_{I_1,j}\times\Omega^{\rm bal}_{I_2,j}$ by a random covering, and then removes the component on $I_2$ by numbering the fibres of its class words. Fix $(L,j)$ with $j\ge|I|$ and $L\ge1$, write $\varphi=\varphi_{L,j}$, $\Gamma=\Gamma_{j,L}$, $\gamma=\gamma_{L,j}$, $N=2^j$, $\xi_*=\alpha_je_*$, $E=\{e_1<\dots<e_s\}$, $e_0=0$, $\xi_\nu=\alpha_je_\nu$, and let $\mathfrak s=(v,x,\beta)$ with $v\in\Z^{\rho\times\kappa}$, $T_2=T_{\mathfrak s',j}$ with the weights $\operatorname{wt}_{\mathfrak s',j}$. By Definition~\ref{lc:def:lvs}, Theorem~\ref{pt:thm:diag} and \eqref{lc:eq:Gamma},
\begin{equation}\label{lc:eq:gam}
 \begin{gathered}
 \gamma(\{0,1\})=L,\qquad\gamma(\{0\}\cup E)=\xi_*,\qquad\gamma(V_E)=\Gamma\le L+\xi_*,\\ \gamma(\{0,1,e_1,\dots,e_\nu\})=\tfrac12\bigl(L+\xi_\nu+\sqrt{L^2+\xi_\nu^2}\bigr).
 \end{gathered}
\end{equation}
A chain $z\in\mathcal C_{I,E}$ is increasing, constant on $(e_{\nu-1},e_\nu]$ and equal to $\top$ on $(e_*,\infty)$; with $B_j(Y)=\log|\{Y(\omega):\omega\in\Omega^{\rm bal}_{I,j}\}|$ for partitions $Y$, $B_j(\top)=0$ gives
\begin{equation}\label{lc:eq:cj}
 c_j(z)=\tfrac12\alpha_j\sum_{\nu=1}^s(e_\nu-e_{\nu-1})B_j(z(e_\nu)).
\end{equation}

\emph{Blocks over a word set.} Let $R$ be a finite nonempty set and $\theta=(\theta_{i,e})_{i\in\kappa,e\in E}$ maps $\theta_{i,e}:R\to\Theta_{i,e}$ to finite sets. Let $T_{R,\theta}$ be the tensor on the legs $V_E$ with the alphabets $\kappa\times R$ (leg $0$), $\rho\times R$ (leg $1$), $\bigsqcup_i\{i\}\times\Theta_{i,e}$ (leg $e$) and
\[
 T_{R,\theta}=\sum_{r\in\rho}\sum_{i\in\kappa}\sum_{\omega\in R}v_{ri}\,\mathbf 1_{((i,\omega),(r,\omega),((i,\theta_{i,e}(\omega)))_e)} .
\]
For $b\in\R^\kappa$ let $W_{R,\theta}(b)=\mathcal W_\varphi(T_{R,\theta}\oplus T_2,\operatorname{wt}_b)$ (direct sum of \S\ref{pt:sss:tensor}), where $\operatorname{wt}_b$ is $b_i$ on the letters $(i,\omega)$ at the leg $0$, $0$ on the other letters of $T_{R,\theta}$, and $\operatorname{wt}_{\mathfrak s',j}$ on those of $T_2$.

We assume $\rho\ne\varnothing$, so $v\ne0$ and $T_{R,\theta}\ne0$. In a nonzero type of $T_{R,\theta}\oplus T_2$ of length $n$, every factor of a nonzero entry lies in one summand at all legs; let $n_1\le n$ be the number of factors in $T_{R,\theta}$. Changing $b$ changes the weight of the type by $\sum_ia_i(b'_i-b_i)$ with $\sum_ia_i=n_1$, so
\begin{equation}\label{lc:eq:lip}
 b\le b'\ \Longrightarrow\ W_{R,\theta}(b)\le W_{R,\theta}(b')\le W_{R,\theta}(b)+\max_i(b'_i-b_i).
\end{equation}

\begin{lemma}\label{lc:lem:attach}
Let $T_1,T_2$ be tensors on the legs $V_E$ with $T_1\oplus T_2\ne0$, $\operatorname{wt}$ weights on the alphabets of $T_1\oplus T_2$, $S\subseteq V_E$, $M$ finite nonempty, and give the letter $(x,m)$ of $T_1\otimes\mathrm{Eq}^S_M$ the weight of $x$. Then
\[
 \mathcal W_\varphi\bigl((T_1\otimes\mathrm{Eq}^S_M)\oplus T_2,\operatorname{wt}\bigr)=\mathcal W_\varphi\bigl(T_1\oplus T_2,\operatorname{wt}+\gamma(S)\log|M|\cdot\mathbf 1_{X^{(1)}_0}\bigr),
\]
where $X^{(1)}_0$ is the alphabet of $T_1$ at the leg $0$. In particular $W_{R,\theta}(b)$ for $T_{R,\theta}\otimes\mathrm{Eq}^S_M$ in place of $T_{R,\theta}$ equals $W_{R,\theta}(b+\gamma(S)\log|M|\,\mathbf 1)$.
\end{lemma}

\begin{proof}
Use the coarse types $c_u(x,m)=x$ on the letters of the first summand and $c_u(x)=x$ on those of $T_2$. For a type $\tau$ of $T_1\oplus T_2$ of length $n$ with $a$ letters of $X^{(1)}_0$, the restriction of $((T_1\otimes\mathrm{Eq}^S_M)\oplus T_2)^{(n,\tau)}_c$ to the words with $a$ letters of the first summand at every leg (an equivalence) is a relabelling of $(T_1\oplus T_2)^{(n,\tau)}\otimes\mathrm{Eq}^S_{M^a}$: at every leg send $((x_k,m_k)_{k\in K},(x_k)_{k\notin K})$, $K$ the set of positions of the first summand, to $((x_k)_k,(m_k)_{k\in K})$ with $K$ listed increasingly; a nonzero entry has the same $K$ at all legs.

By ($\Phi$1) and ($\Phi$6) the two sides have the same nonzero coarse types, with $\varphi$ differing by $a\gamma(S)\log|M|$, which is the change of the weight. Apply Lemma~\ref{lc:lem:reg}(b).
\end{proof}

\begin{lemma}\label{lc:lem:cover}
Let $(R,\theta)$, $(R',\theta')$ be as above, with the same index sets, $D\ge1$, and $\tau_c:R\to R'$ $(c\le D)$ injective maps such that $\theta'_{i,e}\circ\tau_c=\iota_{c,i,e}\circ\theta_{i,e}$ for injective maps $\iota_{c,i,e}$. Let $h(\omega')=|\{(c,\omega):\tau_c\omega=\omega'\}|$ and $1\le h_-\le h(\omega')\le h_+$ for all $\omega'\in R'$. Then for $b\in\R^\kappa$
\[
 W_{R',\theta'}(b+L\log h_-)\le W_{R,\theta}(b+\Gamma\log D),\qquad W_{R,\theta}(b+L\log D)\le W_{R',\theta'}(b+L\log h_++\xi_*\log D).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lc:lem:attach} and \eqref{lc:eq:gam} the first inequality compares $T^\flat=(T_{R',\theta'}\otimes\mathrm{Eq}^{\{0,1\}}_{[h_-]})\oplus T_2$ with $T^\sharp=(T_{R,\theta}\otimes\mathrm{Eq}^{V_E}_{[D]})\oplus T_2$ at the weights $\operatorname{wt}_b$, and the second compares $(T_{R,\theta}\otimes\mathrm{Eq}^{\{0,1\}}_{[D]})\oplus T_2$ with $(T_{R',\theta'}\otimes\mathrm{Eq}^{\{0,1\}}_{[h_+]}\otimes\mathrm{Eq}^{\{0\}\cup E}_{[D]})\oplus T_2$.

By Lemma~\ref{lc:lem:reg}(c) it suffices to map the second tensor of each pair to the first by integral matrices which are the identity on the letters of $T_2$, send a letter with first component $i$ at the leg $0$ to letters with first component $i$, and are $0$ or a $0/1$ choice on the free letters of the diagonals.

First inequality: for every $\omega'$ choose an injection $\chi_{\omega'}:[h_-]\to\{(c,\omega):\tau_c\omega=\omega'\}$ and let $Q$ be the union of the images. Map $(i,\omega,c)\mapsto(i,\tau_c\omega,a)$ at the leg $0$ and $(r,\omega,c)\mapsto(r,\tau_c\omega,a)$ at the leg $1$ if $(c,\omega)=\chi_{\tau_c\omega}(a)\in Q$, and to $0$ otherwise; at the leg $e$ map $(i,C,c)$ to the sum over $a_e\in[h_-]$ of $(i,\iota_{c,i,e}(C),a_e)$.

A nonzero entry of $T_{R,\theta}\otimes\mathrm{Eq}^{V_E}_{[D]}$, at $((i,\omega,c),(r,\omega,c),((i,\theta_{i,e}(\omega),c))_e)$, goes to $0$ if $(c,\omega)\notin Q$, and otherwise, with $\omega'=\tau_c\omega$ and $\iota_{c,i,e}\theta_{i,e}(\omega)=\theta'_{i,e}(\omega')$, to the entries of $T_{R',\theta'}\otimes\mathrm{Eq}^{\{0,1\}}_{[h_-]}$ at $((i,\omega',a),(r,\omega',a),((i,\theta'_{i,e}(\omega'),a_e))_e)$; as $(c,\omega)\mapsto(\tau_c\omega,a)$ is a bijection of $Q$ onto $R'\times[h_-]$, the image is $T^\flat$.

Second inequality: for every $\omega'$ choose an injection $\nu_{\omega'}$ of $\{(c,\omega):\tau_c\omega=\omega'\}$ into $[h_+]$. At the leg $0$ map $(i,\omega',a,c)\mapsto(i,\omega,c)$ if $\nu_{\omega'}(c,\omega)=a$ for some $\omega$, and to $0$ otherwise; at the leg $1$ map $(r,\omega',a,c_1)\mapsto(r,\omega,c)$ if $c_1=0$ and $\nu_{\omega'}(c,\omega)=a$, and to $0$ otherwise; at the leg $e$ map $(i,C',a_e,c)$ to the sum over $c_e\in[D]$ of $(i,\iota_{c,i,e}^{-1}(C'),c_e)$ if $a_e=0$ and $C'\in\iota_{c,i,e}(\Theta_{i,e})$, and to $0$ otherwise.

A nonzero entry at $((i,\omega',a,c),(r,\omega',a,c_1),((i,\theta'_{i,e}(\omega'),a_e,c))_e)$ survives only if $c_1=a_e=0$ and $a=\nu_{\omega'}(c,\omega)$, and then goes to the entries at $((i,\omega,c),(r,\omega,c),((i,\theta_{i,e}(\omega),c_e))_e)$, as $\theta'_{i,e}(\omega')=\iota_{c,i,e}\theta_{i,e}(\omega)$; every $(c,\omega)$ arises from exactly one $(\omega',a)$, so the image is $T_{R,\theta}\otimes\mathrm{Eq}^{\{0,1\}}_{[D]}$, summed with $T_2$.
\end{proof}

\begin{lemma}\label{lc:lem:chernoff}
Let $X$ be binomial with parameters $D,p$, $\mu=Dp$ and $0<\delta\le\frac12$. Then $\Pr(|X-\mu|\ge\delta\mu)\le2e^{-\mu\delta^2/3}$.
\end{lemma}

\begin{proof}
For $t\in\R$,
\[
 \mathbb Ee^{tX}=(1+p(e^t-1))^D\le e^{\mu(e^t-1)}.
\]
Markov's inequality with $t=\log(1+\delta)$, resp.\ $t=\log(1-\delta)$, gives $\Pr(X\ge(1+\delta)\mu)\le e^{-\mu f_+(\delta)}$ and $\Pr(X\le(1-\delta)\mu)\le e^{-\mu f_-(\delta)}$, $f_\pm(\delta)=(1\pm\delta)\log(1\pm\delta)\mp\delta$. Here $f_\pm(0)=f_\pm'(0)=0$ and $f_\pm''(\delta)=1/(1\pm\delta)\ge2/3$ on $[0,\frac12]$, so $f_\pm(\delta)\ge\delta^2/3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lc:inp:ctx}]
If $I_2=\varnothing$, then $y(t)\ge\pi_\varnothing=\top$ for $t>0$, so $x_i+y=x_i$. Let $\rho=\varnothing$. Both configurations have the matrix $v\oplus v'$ with the covectors $\rho\sqcup\rho'=\rho'$. If $v'=0$, both values of $\Lambda$ are $0$.

If $v'\ne0$, Lemma~\ref{lc:lem:test}(e) gives
\[
 W_\varphi((\mathfrak s+y)\oplus\mathfrak s',j)=W_\varphi(\mathfrak s',j)=W_\varphi(\mathfrak s\oplus\mathfrak s',j),
\]
so the two values of $\Lambda$ coincide. Let $I_2\ne\varnothing$, $\rho\ne\varnothing$; the factor $|\rho|+|\rho'|$ and $b_j$ in $\Lambda$ are the same for both configurations.

\emph{Word sets.} Let $R=\Omega^{\rm bal}_{I,j}$, $R_a=\Omega^{\rm bal}_{I_a,j}$, $R'=R_1\times R_2$; with $\Omega_I=\Omega_{I_1}\times\Omega_{I_2}$, $\omega\mapsto(\omega^1,\omega^2)$ (restriction of the letters) embeds $R$ in $R'$, and maps $R$ onto $R_a$ (distribute the letters of $\Omega_{I_{3-a}}$ equally). Put $p=|R|/|R'|$.

For a chain $z$ depending on $I_a$ and $e>0$, $z(e)[\omega_l]=C\times\Omega_{I_{3-a}}$ (in the order of the factors) with $C$ the class of $\omega^a_l$ for the partition induced on $\Omega_{I_a}$; we write $z(e)(\omega^a)$ for the word of these $C$. For $z=x_i+y$, $z(e)[\omega_l]=x_i(e)[\omega_l]\cap y(e)[\omega_l]$, so
\[
 (x_i+y)(e)(\omega)=\iota_0\bigl(x_i(e)(\omega^1),y(e)(\omega^2)\bigr),\qquad \iota_0\bigl((C_l)_l,(C'_l)_l\bigr)=(C_l\times C'_l)_l
\]
with $\iota_0$ injective. Let $\theta^y_{i,e}(\omega)=(x_i+y)(e)(\omega)$ on $R$, $\theta'^y_{i,e}(\omega^1,\omega^2)=(x_i(e)(\omega^1),y(e)(\omega^2))$ on $R'$ and $\theta^1_{i,e}(\omega^1)=x_i(e)(\omega^1)$ on $R_1$. Encoding $\omega$ by $\bot(\omega)$ shows that $T_{(\mathfrak s+y)\oplus\mathfrak s',j}$ is a weight preserving relabelling of $T_{R,\theta^y}\oplus T_2$ with the weights $\operatorname{wt}_b$, $b=\beta-c_j(x+y)$; by Lemma~\ref{lc:lem:reg}(c),
\begin{equation}\label{lc:eq:WR}
 W_{\varphi}((\mathfrak s+y)\oplus\mathfrak s',j)=W_{R,\theta^y}\bigl(\beta-c_j(x+y)\bigr).
\end{equation}
The same holds for $y=0$ (the chain with $0(t)=\top$, $t>0$), with $x_i+0=x_i$.

\emph{Sizes.} For an alphabet of $A$ letters with $A\mid N$, the multinomial coefficient of the uniform type is the largest of the at most $(N+1)^A$ multinomial coefficients, whose sum is $A^N$ (moving one letter from a more to a less frequent value does not decrease a coefficient $N!/\prod_l\tau_l!$). Hence $N|I|\log2-2^{|I|}\log(N+1)\le\log|R|\le N|I|\log2$, likewise for $R_a$, and
\begin{equation}\label{lc:eq:p}
 0\le-\log p\le2^{|I|}\log(N+1)\le2^{|I|}(j+1)\log2,\qquad\log|R'|\le N|I|\log2 .
\end{equation}
Let $\mathfrak G=\mathfrak S_N\times\mathfrak S_N$ act on $R'$ by $(\omega^1,\omega^2)(\pi_1,\pi_2)=(\omega^1\circ\pi_1,\omega^2\circ\pi_2)$; it is transitive, since $\mathfrak S_N$ is transitive on $R_1$ and on $R_2$. The map $\omega'\mapsto\theta'^y_{i,e}(\omega')$ is equivariant ($\mathfrak G$ acting on pairs of words by the same formula), so its fibres all have $|R'|/|P|$ elements, $P$ its image; the image $P^y_{i,e}$ of $R$ satisfies $|P^y_{i,e}|\ge|R|\,|P|/|R'|=p|P|$.

As $\iota_0$ is injective and $R\to R_a$ is onto, $\log|P|=B_j(x_i(e))+B_j(y(e))$ and $\log|P^y_{i,e}|=B_j((x_i+y)(e))$. By \eqref{lc:eq:cj} and \eqref{lc:eq:p},
\begin{equation}\label{lc:eq:cadd}
 0\le c_j(x_i)+c_j(y)-c_j(x_i+y)\le\tfrac12\xi_*(-\log p)\le\tfrac12\xi_*2^{|I|}(j+1)\log2 .
\end{equation}

\emph{The covering.} For $\pi\in\mathfrak G$ let $\tau_\pi(\omega)=(\omega^1,\omega^2)\pi$, an injection $R\to R'$ with $\theta'^y_{i,e}\circ\tau_\pi=\iota_{\pi,i,e}\circ\theta^y_{i,e}$, where $\iota_{\pi,i,e}=(\cdot)\pi\circ\iota_0^{-1}$ on $\theta^y_{i,e}(R)$ (extended injectively). For $\pi$ uniform on $\mathfrak G$ and fixed $\omega'\in R'$, $\Pr(\omega'\in\tau_\pi(R))=|R|/|R'|=p$, by transitivity.

Let $D=\lceil6N^2p^{-1}\log(2|R'|)\rceil$ and $\pi^1,\dots,\pi^D$ independent and uniform; then $h(\omega')=|\{c:\omega'\in\tau_{\pi^c}(R)\}|$ is binomial with parameters $D,p$, $\mu=Dp\ge6N^2\log(2|R'|)$, and by Lemma~\ref{lc:lem:chernoff} with $\delta=1/N$ the expected number of $\omega'$ with $|h(\omega')-\mu|\ge\mu/N$ is at most $2|R'|(2|R'|)^{-2}=(2|R'|)^{-1}<1$.

Fix such $\pi^c$ with no such $\omega'$, and put $h_-=\min h$, $h_+=\max h$. Then $h_-\ge\mu/2\ge1$, $|\log h_\pm-\log(Dp)|\le2/N$, and by \eqref{lc:eq:p}, with $C_I=\log7+3\log2+2^{|I|}\log2+\log(|I|+1)$,
\[
 \log D\le\log\bigl(7N^2p^{-1}\log(2|R'|)\bigr)\le C_I(j+1).
\]
Lemma~\ref{lc:lem:cover} (for the same $\pi^c$ and every $y$), \eqref{lc:eq:lip} and $\Gamma-L\le\xi_*$ give, for $b\in\R^\kappa$,
\[
 \begin{aligned}
 W_{R',\theta'^y}(b+L\log p)&\le W_{R',\theta'^y}(b-L\log D+L\log h_-+2L/N)\\ &\le W_{R,\theta^y}(b)+\xi_*\log D+2L/N,\\
 W_{R,\theta^y}(b)&\le W_{R',\theta'^y}(b-L\log D+L\log h_++\xi_*\log D)\\ &\le W_{R',\theta'^y}(b+L\log p)+2L/N+\xi_*\log D .
 \end{aligned}
\]
\emph{The component on $I_2$.} Let $\Pi_0=R_2$, $\Pi_\nu=\{y(e_\nu)(\omega^2):\omega^2\in R_2\}$ $(1\le\nu\le s)$, $\Pi_{s+1}=\{*\}$, and $\varpi_\nu:\Pi_{\nu-1}\to\Pi_\nu$ the coarsening maps ($y$ is increasing). They are $\mathfrak S_N$-equivariant and $\mathfrak S_N$ is transitive on every $\Pi_\nu$, so the fibres of $\varpi_{\nu+1}$ all have $d_\nu$ elements $(0\le\nu\le s)$.

Numbering the elements of every fibre identifies $\Pi_0$ with $\prod_{\nu=0}^s[d_\nu]$ so that the image in $\Pi_a$ corresponds to the coordinates $\nu\ge a$. Hence $T_{R',\theta'^y}$ is a weight preserving relabelling of $T_{R_1,\theta^1}\otimes Y$,
\[
 Y=\sum_{\omega^2\in R_2}\mathbf 1_{(\omega^2,\omega^2,(y(e)(\omega^2))_e)},
\]
and $Y$ is equivalent by integral matrices (evaluations and sums over free letters) to $\bigotimes_{\nu=0}^s\mathrm{Eq}^{S_\nu}_{[d_\nu]}$, $S_\nu=\{0,1,e_1,\dots,e_\nu\}$.

By Lemmas~\ref{lc:lem:reg}(c) and~\ref{lc:lem:attach}, $W_{R',\theta'^y}(b)=W_{R_1,\theta^1}(b+\Gamma_y\mathbf 1)$ with $\Gamma_y=\sum_\nu\gamma(S_\nu)\log d_\nu$. Here $\sum_{\nu\ge a}\log d_\nu=\log|\Pi_a|=B_j(y(e_a))$, $\sum_\nu\log d_\nu=\log|R_2|$, so by \eqref{lc:eq:gam}, \eqref{lc:eq:cj}, $\sqrt{L^2+\xi^2}-L\le\xi^2/(2L)$ and $\log|R_2|\le N|I|\log2$,
\[
 \Gamma_y=L\log|R_2|+c_j(y)+\epsilon_y,\qquad 0\le\epsilon_y\le\frac{\xi_*^2\log|R_2|}{4L}\le\frac{e_*^2|I|\log2}{2L} .
\]
\emph{Conclusion.} Let $b^\circ=\beta-c_j(x)+L(\log|R_2|+\log p)\mathbf 1$. By \eqref{lc:eq:WR}, the covering estimate, the last identity, \eqref{lc:eq:cadd} and \eqref{lc:eq:lip},
\[
 \bigl|W_\varphi((\mathfrak s+y)\oplus\mathfrak s',j)-W_{R_1,\theta^1}(b^\circ)\bigr|\le\frac{2L}N+\xi_*\log D+\tfrac12\xi_*2^{|I|}(j+1)\log2+\frac{e_*^2|I|\log2}{2L},
\]
and for $y=0$ ($c_j(0)=0$, $\Gamma_0=L\log|R_2|$) $|W_\varphi(\mathfrak s\oplus\mathfrak s',j)-W_{R_1,\theta^1}(b^\circ)|\le2L/N+\xi_*\log D$. Hence
\[
 \bigl|\Lambda_\varphi((\mathfrak s+y)\oplus\mathfrak s',j,L)-\Lambda_\varphi(\mathfrak s\oplus\mathfrak s',j,L)\bigr|\le(|\rho|+|\rho'|)\Bigl(\frac{4L}{2^j}+\alpha_je_*(j+1)\bigl(2C_I+2^{|I|}\bigr)+\frac{e_*^2|I|}{L}\Bigr).
\]
For $\varepsilon>0$ the last term is $<\varepsilon/2$ for large $L$, and for each such $L$ the others are $<\varepsilon/2$ for all large $j$, a set in $\mathcal U$; so the left side tends to $0$ along $\mathfrak F$.
\end{proof}

\begin{theorem}\label{lc:thm:levels}
Let $F$ be a flat and $\Phi$ a local value system at level $(I,E)$ for $F$. Then $q_\Phi$ satisfies (L1), (L2), (L4), (L6), (Sb) and (Db) at level $(I,E)$; (L3) for a prime $\ell$ if $\varphi_{L,j}(\ell T)=\varphi_{L,j}(T)-1$ for all $L,j$ and $T\ne0$; (L5); and (L7) with $J=J_{\widetilde F}$ if $F$ is homogeneous and $\widetilde F$ is as in Proposition~\ref{pm:inp:real} for $F$.
\end{theorem}

\begin{proof}
Write $q=q_\Phi$, $\Lambda(\mathfrak s)=\Lambda_{\varphi_{L,j}}(\mathfrak s,j,L)$, $W(\mathfrak s)=W_{\varphi_{L,j}}(\mathfrak s,j)$, $\Gamma=\Gamma_{j,L}$; all configurations below lie in $\mathfrak A_{I,E}$, and $(L,j)$ ranges over a set of $\mathfrak F$ on which $j\ge|I|$, $L\ge1$ and the bounds of Definition~\ref{lc:def:lvs} hold for the finitely many configurations involved.

An inequality $\Lambda(\mathfrak s_1)\le\Lambda(\mathfrak s_2)+\epsilon_{L,j}$ with $\epsilon_{L,j}\to0$ along $\mathfrak F$ gives $q(\mathfrak s_1)\le q(\mathfrak s_2)$. If $\rho=\varnothing$, then $\Lambda(\mathfrak s)=0$ and $q(\mathfrak s)=0$; and by Lemma~\ref{lc:lem:test}(e), $\Lambda(\mathfrak s\oplus\mathfrak s')=\Lambda(\mathfrak s')$, so $q(\mathfrak s\oplus\mathfrak s')=q(\mathfrak s)+q(\mathfrak s')$ if $\rho$ or $\rho'$ is empty.

Below the target sets of the blocks considered are nonempty, so their matrices are nonzero.

(L1) $p$ is invertible over $\Z$, so $|\rho'|=|\rho|$, and $p,q$ are integral; if $\rho\ne\varnothing$, Lemma~\ref{lc:lem:test}(a) gives $\Lambda(\mathfrak s')\le\Lambda(\mathfrak s)+|\rho|\alpha_je_*\log|\kappa'|$.

(L2) Lemma~\ref{lc:lem:test}(b) ($\Lambda$ has the factor $|\rho|+|\rho'|$ on both sides). (L3) Lemma~\ref{lc:lem:test}(c). (L4) Lemma~\ref{lc:lem:test}(d): $h\mathfrak s\in\mathfrak A_{I,E}$, as $hx_i$ depends on $I$ (Lemma~\ref{md:lem:G}(3) on $\Omega_1$) and $(hx_i)(t)=h\cdot x_i(t)$ has the same jumps as $x_i$.

(Sb) Let $\rho,\rho'\ne\varnothing$, $b=|\rho|$, $b'=|\rho'|$, $\lambda=\Lambda(\mathfrak s)$, $\lambda'=\Lambda(\mathfrak s')$, $K\ge|\lambda|,|\lambda'|$, $L\ge K$, and $A=W(\mathfrak s\oplus\mathfrak s')-Lb_j$. Then $W(\mathfrak s)-Lb_j=\lambda/b+L\log b$, and by Lemma~\ref{lc:lem:test}(f), $L\le\Gamma$ and $b^{L/\Gamma}\le b$,
\[
\begin{aligned}
 e^{A/\Gamma}&\le b^{L/\Gamma}e^{\lambda/(b\Gamma)}+b'^{L/\Gamma}e^{\lambda'/(b'\Gamma)}\le b+b'+\frac{\lambda+\lambda'}\Gamma+\frac{\lambda^2/b+\lambda'^2/b'}{\Gamma^2}\\
 &\le(b+b')\Bigl(1+\frac{\lambda+\lambda'}{(b+b')\Gamma}+\frac{2K^2}{(b+b')\Gamma^2}\Bigr),
\end{aligned}
\]
using $e^\xi\le1+\xi+\xi^2$ for $|\xi|\le1$ (here $|\lambda/(b\Gamma)|\le K/L\le1$). By $\log(1+\xi)\le\xi$, $L\le\Gamma\le L+\alpha_je_*$,
\[
 \Lambda(\mathfrak s\oplus\mathfrak s')=(b+b')\bigl(A-L\log(b+b')\bigr)\le\lambda+\lambda'+(b+b')\log(b+b')\,\alpha_je_*+2K^2/L .
\]

(Db) By Lemma~\ref{lc:lem:test}(g) and $\gamma(V_E)=\Gamma$, $\Lambda(\mathfrak s\oplus\mathfrak s)=2|\rho|(W(\mathfrak s)+\Gamma\log2-L(\log(2|\rho|)+b_j))=2\Lambda(\mathfrak s)+2|\rho|(\Gamma-L)\log2$, and $0\le\Gamma-L\le\alpha_je_*$.

(L6) By Lemma~\ref{lc:lem:test}(h), $\Lambda(\mathfrak s[\beta+c\mathbf 1])=\Lambda(\mathfrak s)+|\rho|c$, so $q(\mathfrak s[\beta+c\mathbf 1])=q(\mathfrak s)+|\rho|c$; and $c\mapsto\Lambda(\mathfrak s[\beta+c\mathbf 1]\oplus\mathfrak s')-|\rho|c$ is convex, so its limit $f(c)=q(\mathfrak s[\beta+c\mathbf 1]\oplus\mathfrak s')-|\rho|c$ is convex.

By (Sb), $f(c)\le q(\mathfrak s)+q(\mathfrak s')$ for all $c$. A convex function on $\R$ bounded above is constant: if $f(c_1)\ne f(c_2)$ with $c_1<c_2$, the secant inequality gives $f(c)\ge f(c_2)+(c-c_2)\frac{f(c_2)-f(c_1)}{c_2-c_1}\to\infty$ as $c\to+\infty$ or $c\to-\infty$. So $f(c)=f(0)$, which is (L6).

(L5) Let $\mathfrak s$ depend on $I_1$, $y$ on $I_2$, $I_1\cap I_2=\varnothing$, $I_1,I_2\subseteq I$. Put $I'_1=I\setminus I_2\supseteq I_1$; $\mathfrak s$ depends on $I'_1$ (Lemma~\ref{md:lem:points}(1) on $\Omega_1$). Proposition~\ref{lc:inp:ctx} for $I=I'_1\sqcup I_2$ gives $q((\mathfrak s+y)\oplus\mathfrak s')=q(\mathfrak s\oplus\mathfrak s')$.

(L7) For integral $T\ne0$, $\varphi_{L,j}(T)\le F(T;y_{E,j,L})$; the types of $T_{\mathfrak s,j}$ are integral, so $W(\mathfrak s)\le W_{F(\cdot;y_{E,j,L})}(\mathfrak s,j)$ and $\Lambda(\mathfrak s)\le\Lambda_{\mathfrak s}(j,L)\to J_{\widetilde F}(\mathfrak s)$.
\end{proof}

\emph{The star inequality.} For $\mathfrak s=(v,x,\beta)$ and $w\in\R_{\ge0}^{\rho\times\kappa}$ with $w_{ri}=0$ if $v_{ri}=0$, $E_v(w)=\sum_{w_{ri}>0}w_{ri}\log(|v_{ri}|/w_{ri})$ as in \S\ref{md:sss:fdata}. For a tensor $X$ let $A_1(X)$ be the set of letters at the leg $1$ of the tuples $z$ with $X(z)\ne0$. Duplication inequalities are those of \eqref{pt:eq:dup}.

\begin{proposition}[Two geometric estimates]\label{lc:inp:geom}
Let $\mathfrak s=(v,x,\beta)\in\mathfrak A_{I,E}$ with $\rho\ne\varnothing$. There is $K\ge0$ such that for all $j\ge|I|$, $n\ge1$, nonzero $X=X^{n;a,b}_{\mathfrak s,j}$ and $y=y_{E,j,L}$:
\begin{enumerate}
\item[(G1)] if $L\ge1$, then $G(X;y)\le nL\bigl(b_j+H(b/n)\bigr)+\sum_ia_ic_j(x_i)+Kn$ for every flat $G$;
\item[(G2)] if $L\ge2$, $D\ge0$, $f\in\R$ and $nL(b_j+\log|\rho|)+\sum_ia_ic_j(x_i)-D\le f$, then $(X;y)$ satisfies the duplication inequality with coefficient $\log|A_1(X)|-K(D+n)/L$ above $f-1$.
\end{enumerate}
\end{proposition}

The proof occupies the rest of this paragraph. We first record three tools for flats: the lower rule of \S\ref{pt:sss:lower} for tensors with several alphabets, duplicated legs, and an upper bound for the value of a test type when the leg $1$ is at height $t$.

\begin{lemma}\label{lc:lem:lowerrule}
Let $F$ be a flat, $T\ne0$ a tensor on the legs $V$ with alphabets $X_v$, $u\in V$, $I$ a finite nonempty set, $c:X_u\to I$, and $\mathcal G$ a group acting on every $X_v$ and on $I$, transitively on $I$, with $T((\gamma x_v)_v)=T(x)$ and $c(\gamma a)=\gamma c(a)$ $(\gamma\in\mathcal G,\ a\in X_u)$. Let $T_\sharp(x,i)=T(x)\mathbf 1[c(x_u)=i]$ on the legs $V\sqcup\{o\}$, with the alphabet $I$ at $o$. Then for $y:V\to\R^2$ and $z\in\R^2$
\[
 F(T_\sharp;y\sqcup z)\ge F(T;y)+\bigl(\mathcal P(y(V)\cup\{z\})-\mathcal P(y(V))\bigr)\log|I| ,
\]
and $T_\sharp$, with the action of $\mathcal G$ on $I$ at $o$, again satisfies the hypotheses on $T$.
\end{lemma}

\begin{proof}
Let $\bar X=\prod_{w\in V}X_w$, $\bar T(\bar x)=T((\bar x_v(v))_v)$ for $\bar x\in\bar X^V$, $\bar c(\bar a)=c(\bar a(u))$, and let $\gamma$ act on $\bar X$ coordinatewise. Then $\bar T((\gamma\bar x_v)_v)=\bar T(\bar x)$ and $\bar c(\gamma\bar a)=\gamma\bar c(\bar a)$, so \eqref{pt:eq:sym} holds for $\bar T,\bar c$ with $r_v=\gamma$. $\bar T$ and $\bar T_\sharp$ arise from $T$ and $T_\sharp$ by adjoining to the alphabets factors on which they do not depend, so $\bar T\simeq T$, $\bar T_\sharp\simeq T_\sharp$, and Corollary~\ref{pt:cor:lower} and Theorem~\ref{pt:thm:diag} give the inequality.

For the last claim,
\[
 T_\sharp((\gamma x_v)_v,\gamma i)=T(x)\mathbf 1[\gamma c(x_u)=\gamma i]=T_\sharp(x,i).
\]
\end{proof}

For a tensor $T$ on the legs $V$, a finite set $W$ and a surjection $p:W\to V$ put
\[
 T^{p}(z)=\sum_xT(x)\prod_{w\in W}\mathbf 1[z_w=x_{p(w)}]
\]
on the legs $W$, with the alphabet $X_{p(w)}$ at $w$; for $W=V\times B$ and $p$ the projection, $T^p=T^{[B]}$.

\begin{lemma}\label{lc:lem:dup}
Let $F$ be a tensor valuation on $P$, $T\ne0$, $p:W\to V$ surjective and $y':W\to P$. Then $F(T^p;y\circ p)=F(T;y)$ for $y:V\to P$, and $F(T^{p|W'};y'|_{W'})\le F(T^p;y')$ for $W'\subseteq W$ with $p(W')=V$.
\end{lemma}

\begin{proof}
$T(z)=T^p((z_{p(w)})_w)$, so Lemma~\ref{pt:lem:basic}(e) (with $h=p$, $a=1$, $r_w=\mathrm{id}$) gives $F(T;y)\le F(T^p;y\circ p)$. With $A_v(z'_v,x_v)=\prod_{w\in p^{-1}(v)}\mathbf 1[z'_v(w)=x_v]$ we get $(\otimes_vA_v)T=p_*T^p$, so (V4) and Lemma~\ref{pt:lem:basic}(b) give $F(T^p;y\circ p)=F(p_*T^p;y)\le F(T;y)$.

Summing over the letters at the legs of $W\setminus W'$ (matrices with all entries $1$) maps $T^p$ to the trivial extension of $T^{p|W'}$; apply Lemma~\ref{pt:lem:basic}(b),(d).
\end{proof}

\emph{Supports of types.} Let $\mathfrak s$, $j$, $X=X^{n;a,b}_{\mathfrak s,j}\ne0$ be as in Proposition~\ref{lc:inp:geom}, $k_0=|\kappa|$, $m_0=|\rho|$, $E=\{e_1<\dots<e_s\}$, $e_0=0$, $\xi_\nu=\alpha_je_\nu$ and $\xi_*=\alpha_je_*$. Let $\Sigma$ be the set of $z$ with $X(z)\ne0$, $\lambda_u(z)=z_u$ and $A_u(X)=\lambda_u(\Sigma)$ $(u\in V_E)$, and
\[
 N_u=\log|A_u(X)|,\qquad W=\tfrac12\sum_{\nu=1}^s(\xi_\nu-\xi_{\nu-1})N_{e_\nu}
\]
with $B_j$ as in \eqref{lc:eq:cj}. The legs $0,1$ of $z_{r,i,\omega}$ determine $(r,i,\omega)$, so
\[
 \Sigma=\bigl\{(z_{r_k,i_k,\omega_k})_{k<n}:\ v_{r_ki_k}\ne0,\ \omega_k\in\Omega^{\rm bal}_{I,j},\ |\{k:i_k=i\}|=a_i,\ |\{k:r_k=r\}|=b_r\bigr\}.
\]
For partitions $Y\le Y'$ and $a\in\Omega_I$, $Y[a]\subseteq Y'[a]$ and $Y'[a]=Y'[b]$ for $b\in Y[a]$. Hence $\lambda_0$ determines $\lambda_{e_1}$, and $\lambda_{e_\nu}$ determines $\lambda_{e_{\nu+1}}$, on $\Sigma$:
\begin{equation}\label{lc:eq:chainmaps}
 \lambda_{e_1}=\psi_1\circ\lambda_0,\qquad\lambda_{e_{\nu+1}}=\psi_{\nu+1}\circ\lambda_{e_\nu}\quad(1\le\nu<s)
\end{equation}
for maps $\psi_\nu$ of $A_{I,j}^n$. Counting the words in the description of $\Sigma$, with $|\Omega^{\rm bal}_{I,j}|\le|\Omega_I|^{2^j}$ and $\frac{n!}{\prod_rb_r!}\prod_rb_r^{b_r}\le n^n$,
\begin{equation}\label{lc:eq:sizes}
 \begin{gathered}
 nb_j\le N_1\le nb_j+\log\frac{n!}{\prod_rb_r!}\le n\bigl(b_j+H(b/n)\bigr)\le n(b_j+\log m_0),\qquad b_j\le2^j|I|\log2,\\
 N_{e_\nu}\le N_0\le nb_j+\log\frac{n!}{\prod_ia_i!}\le n(b_j+\log k_0),\qquad N_{e_\nu}\le\log\frac{n!}{\prod_ia_i!}+\sum_ia_iB_j(x_i(e_\nu));
 \end{gathered}
\end{equation}
for the first inequality fix $z\in\Sigma$ and vary the $\omega_k$. By \eqref{lc:eq:cj}, \eqref{lc:eq:sizes}, $\xi_*\le\sqrt2e_*$ and $2^j\ge1$, with $\delta=n\log k_0$ and $Q=2ne_*^2(|I|\log2+\log k_0+\log m_0)$,
\begin{equation}\label{lc:eq:WQ}
 W\le\sum_ia_ic_j(x_i)+\tfrac{\sqrt2}2e_*n\log k_0,\qquad N_0\le N_1+\delta,\qquad \xi_*^2\max(N_0,N_1)\le Q .
\end{equation}
\emph{Symmetries.} For a permutation $\varsigma$ of $\{0,\dots,n-1\}$ and permutations $\pi_k$ of $\{0,\dots,2^j-1\}$ let $\gamma=\gamma_{\varsigma,\pi}$ act on $A_{I,j}^n$ by $\gamma((d_k,C_k))_k=((d_{\varsigma(k)},C_{\varsigma(k)}\circ\pi_k))_k$, where $(C\circ\pi)(l)=C(\pi(l))$. These maps form a group $\mathcal G_X$.

As $\omega\mapsto\omega\circ\pi$ permutes $\Omega^{\rm bal}_{I,j}$, $\bot(\omega\circ\pi)=\bot(\omega)\circ\pi$ and $x_i(e)(\omega\circ\pi)=x_i(e)(\omega)\circ\pi$, the action at every leg preserves $T_{\mathfrak s,j}$ factorwise and the counts, so $X((\gamma z_u)_u)=X(z)$; hence $\mathcal G_X$ acts on $\Sigma$ and on every $A_u(X)$, with $\lambda_u(\gamma z)=\gamma\lambda_u(z)$.

It acts transitively on $A_u(X)$: for $z=(z_{r_k,i_k,\omega_k})_k$, $z'=(z_{r'_k,i'_k,\omega'_k})_k$ in $\Sigma$ and $u=1$ choose $\varsigma$ with $r_{\varsigma(k)}=r'_k$ and $\pi_k$ with $\omega_{\varsigma(k)}\circ\pi_k=\omega'_k$ (balanced words have the same letter counts); for $u=0$ the same with $i$; for $u=e$ choose $\varsigma$ with $i_{\varsigma(k)}=i'_k$ and $\pi_k$ with $Y(\omega_{\varsigma(k)})\circ\pi_k=Y(\omega'_k)$, $Y=x_{i'_k}(e)$, which exists since for balanced $\omega$ the class $Q$ of $Y$ occurs $|Q|2^j/|\Omega_I|$ times in $Y(\omega)$.

If $\mathcal Q\ge\mathcal Q'$ are $\mathcal G_X$-invariant partitions of $\Sigma$ and $\mathcal G_X$ is transitive on the classes of $\mathcal Q'$, then $\mathcal G_X$ is transitive on the classes of $\mathcal Q$, and $\gamma$ with $\gamma C_1=C_2$ maps the $\mathcal Q'$-classes in $C_1$ bijectively onto those in $C_2$; so every $\mathcal Q$-class contains the same number of $\mathcal Q'$-classes.

\begin{lemma}\label{lc:lem:chainup}
For a flat $F'$ and $t\in\R$ put $\phi(t)=F'(X;y_{E,j,t})$. Then $\phi$ is convex, $\phi(t')\le\phi(t)+|t'-t|N_1$, and for $t>0$
\[
 \phi(t)\le tN_0+W+N_0\,\xi_*^2/(4t).
\]
\end{lemma}

\begin{proof}
$t\mapsto y_{E,j,t}$ is affine, so $\phi$ is convex by Lemma~\ref{pt:lem:flatconv}; the Lipschitz bound is Lemma~\ref{pt:lem:move} for the leg $1$ with $A_1=A_1(X)$. Let $t>0$ and $y=y_{E,j,t}$. Let $R_0$ be the tensor with the alphabet $\Sigma$ at the leg $1$, $\{*\}$ at the other legs, and $R_0(\sigma,*,\dots)=X(\sigma)$; it is a trivial extension of a tensor on one leg, so $F'(R_0;y)=0$ by Lemma~\ref{pt:lem:basic}(d) and (V6).

Let $R_1=R_0^{\{1\}\to0}$ for the index $\lambda_0$ with values in $\mathcal M_0=A_0(X)$, and for $1\le\nu\le s$ let $R_{\nu+1}=R_\nu^{S_\nu\to e_\nu}$, $S_\nu=\{1,0,e_{\nu-1}\}$ ($S_1=\{1,0\}$), for the index $\lambda_{e_\nu}$ with values in $\mathcal M_\nu=A_{e_\nu}(X)$: at the leg $1$ it is $\lambda_{e_\nu}(\sigma)$, at the legs $0$ and $e_{\nu-1}$ it is the image of the recorded letter under the composite of the maps \eqref{lc:eq:chainmaps}.

On the support these indices agree, so \eqref{pt:eq:common} holds. Free letters are removed by equivalence. The convex hull of $y(\{0,1,e_\nu\})$ is the triangle with vertices $(0,0)$, $(0,t)$, $(\xi_\nu,0)$, with $\mathcal P=\frac12(t+\xi_\nu+\sqrt{t^2+\xi_\nu^2})$, and $y(e_{\nu-1})$ lies on its base. Proposition~\ref{pt:prop:upper} and Theorem~\ref{pt:thm:diag} give
\[
 F'(R_{s+1};y)\le tN_0+\sum_{\nu=1}^s\frac{N_{e_\nu}}2\Bigl(\xi_\nu-\xi_{\nu-1}+\sqrt{t^2+\xi_\nu^2}-\sqrt{t^2+\xi_{\nu-1}^2}\Bigr).
\]
The matrices $\mathbf 1[x_1=\lambda_1(\sigma)]$ at the leg $1$ and the inclusions $\mathcal M_\nu\subseteq A_{I,j}^n$ at the other legs map $R_{s+1}$ to $X$, since $\sigma=(\lambda_u(\sigma))_u$; so $\phi(t)\le F'(R_{s+1};y)$. Finally
\[
 N_{e_\nu}\le N_0,\qquad \sqrt{t^2+\xi_*^2}-t\le\xi_*^2/(2t).
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lc:inp:geom}]
Put $K=\max(K_1,K_2)$ with
\[
 \begin{gathered}
 K_1=\log k_0+\tfrac{\sqrt2}2e_*\log k_0+\tfrac12e_*^2(|I|\log2+\log k_0),\\ K_2=3+\tfrac{3\sqrt2}2e_*\log k_0+2\log k_0+\tfrac32e_*^2(|I|\log2+\log k_0+\log m_0).
 \end{gathered}
\]
\emph{(G1).} By Lemma~\ref{lc:lem:chainup} for $F'=G$ and $L\ge1$, \eqref{lc:eq:sizes} and \eqref{lc:eq:WQ},
\[
 G(X;y)\le\phi(1)+(L-1)N_1\le LN_1+\delta+W+\tfrac14N_0\xi_*^2\le nL\bigl(b_j+H(b/n)\bigr)+\sum_ia_ic_j(x_i)+K_1n,
\]
since
\[
 \tfrac14N_0\xi_*^2\le\tfrac12ne_*^2(b_j2^{-j}+\log k_0)\le\frac12ne_*^2(|I|\log2+\log k_0).
\]

\emph{(G2): one leg.} Let $F'$ be a flat with $F'(X;y)\ge f-1$ and $\phi$ as in Lemma~\ref{lc:lem:chainup}, and $D_0=D+1+\frac{\sqrt2}2e_*n\log k_0$. By \eqref{lc:eq:sizes}, \eqref{lc:eq:WQ}, $\phi(L)\ge LN_1+W-D_0$. With Lemma~\ref{lc:lem:chainup} at $t=L$ and $L\ge2$,
\begin{equation}\label{lc:eq:N0}
 L(N_0-N_1)\ge-D_0-N_0\xi_*^2/(4L)\ \Longrightarrow\ N_0\ge N_1-(D_0+Q/8)/L .
\end{equation}
As $L/2\ge1$,
\[
 \phi(L/2)\le\phi(1)+(L/2-1)N_1\le N_0+W+Q/4+(L/2-1)N_1,
\]
so $\phi(L)-\phi(L/2)\ge\frac L2N_1-\delta-D_0-Q/4$, and convexity gives
\begin{equation}\label{lc:eq:slope}
 \phi(L+a)\ge\phi(L)+a\Bigl(N_1-\frac{2(D_0+\delta+Q/4)}L\Bigr)\qquad(a\ge0).
\end{equation}
\emph{(G2): the copies.} Let $B$ be finite nonempty and $k:B\to\R^2$. By Lemma~\ref{pt:lem:flatconv} and the translation invariance of $\mathcal P$ we may translate $k$; let $Z=k(B)$ have largest first coordinate $0$ and smallest second coordinate $0$, let $-w$ be its smallest first coordinate, and $k_{b_0}=(0,a_0)$. Put
\[
 g=\mathcal P(Z),\qquad g_+=\frac12\int_0^\pi h_Z,\qquad g_-=\frac12\int_\pi^{2\pi}h_Z.
\]

Comparing with the points $(0,a_0)\in Z$ and a point $(c,0)\in Z$ (it exists, as the least second coordinate of $Z$ is $0$), $g_+\ge\frac12\int_0^\pi a_0\sin\theta\,d\theta=a_0\ge0$ and $g_-\ge0$; so $a_0,g_-\le g$; and $|z-z'|=\mathcal P(\{z,z'\})\le g$ for $z,z'\in Z$, so $w\le g$ and the second coordinates of $Z$ are $\le g$.

Let $\widehat Z=Z\cup\{(0,0),(-w,0)\}$. For $\theta\in[0,\pi]$ the point $(0,0)$ is dominated by $(0,a_0)$ and $(-w,0)$ by the point $(-w,c')\in Z$, $c'\ge0$; for $\theta\in[\pi,2\pi]$ and $(p,q)\in Z$, $\langle(p,q),e_\theta\rangle\le p\cos\theta\le\max(0,-w\cos\theta)$. Hence
\begin{equation}\label{lc:eq:hatZ}
 \mathcal P(\widehat Z)-\mathcal P(Z)=\tfrac12\int_\pi^{2\pi}\max(0,-w\cos\theta)\,d\theta-g_-=\tfrac w2-g_- .
\end{equation}
Let $\mathbb H=\{0\}\cup E$, $\widehat B=B\sqcup\{\beta_1,\beta_2\}$, $k_{\beta_1}=(0,0)$, $k_{\beta_2}=(-w,0)$, $\mathbb W=(\mathbb H\times\widehat B)\sqcup(\{1\}\times B)$ with the projection $p$ to $V_E$, $\widehat X=X^p$ and the positions $y_u+k_b$ at $(u,b)$.

\emph{Upper bound for $\widehat X$.} Let $\mathcal Q_0>\mathcal Q_1>\dots>\mathcal Q_{\bar\mu}$ be the distinct partitions of $\Sigma$ among the trivial one and the fibres of $\lambda_u$, $u\in\mathbb H$; by \eqref{lc:eq:chainmaps} they form a chain, and $\mathcal Q_{\bar\mu}$ is the partition by $\lambda_0$.

They are $\mathcal G_X$-invariant, and $\mathcal G_X$ is transitive on the classes of each; so every $\mathcal Q_{\nu-1}$-class contains $M_\nu$ classes of $\mathcal Q_\nu$, $\prod_\nu M_\nu=|A_0(X)|$.

Number the $\mathcal Q_\nu$-classes in each $\mathcal Q_{\nu-1}$-class, and let $n_\nu(\sigma)\in\{1,\dots,M_\nu\}$ be the number of the class of $\sigma$; $(n_1,\dots,n_\nu)(\sigma)$ determines the $\mathcal Q_\nu$-class of $\sigma$. For $u\in\mathbb H$ let $\mu(u)$ be the index of the partition by $\lambda_u$.

Let $R_\nu$ be the tensor on the legs $\mathbb W$ with value $X(\sigma)$ at the point with the letters $\lambda_u(\sigma)$ at $(u,b)$, $b\in B$, and $(n_1,\dots,n_{\min(\nu,\mu(u))})(\sigma)$ at $(u,\beta_i)$, and $0$ elsewhere. $R_0$ is a trivial extension of $X^{[B]}$, and the matrices which decode $(n_1,\dots,n_{\mu(u)})$ into $\lambda_u$ at the legs $(u,\beta_i)$ map $R_{\bar\mu}$ to $\widehat X$.

For $\nu\ge1$, $R_\nu$ arises from $R_{\nu-1}$ by recording $n_\nu$, one leg after the other, at the legs $(u,\beta_i)$ with $\mu(u)\ge\nu$; it is determined by the letters at the legs $(u,b)$, $b\in B$, $\mu(u)\ge\nu$, whose positions form $D_\nu+Z$, $D_\nu=\{y_u:\mu(u)\ge\nu\}\ni y_0$, and by the legs already updated.

By Proposition~\ref{pt:prop:upper}, Theorem~\ref{pt:thm:diag}, $\mathcal P(D+Z)=\mathcal P(D)+\mathcal P(Z)$ ($h_{D+Z}=h_D+h_Z$) and \eqref{lc:eq:hatZ},
\[
 F'(R_\nu)-F'(R_{\nu-1})\le\bigl(\mathcal P(D_\nu+\widehat Z)-\mathcal P(D_\nu+Z)\bigr)\log M_\nu=\bigl(\tfrac w2-g_-\bigr)\log M_\nu .
\]
Summing, Lemma~\ref{pt:lem:basic}(b),(d) give
\begin{equation}\label{lc:eq:hatup}
 F'(\widehat X)\le F'(X^{[B]})+\bigl(\tfrac w2-g_-\bigr)N_0 .
\end{equation}
\emph{Lower bound for $\widehat X$.} Let $W'=(\mathbb H\times\{\beta_1\})\cup\{(0,\beta_2)\}\cup(\{1\}\times B)$. By Lemma~\ref{lc:lem:dup}, $F'(\widehat X)\ge F'(X^{p|W'})$. Restricting the alphabets of $X$ to the $A_u(X)$ (an equivalence), $X^{p|W'}$ arises from $X$ on the legs $(u,\beta_1)$, $u\in\mathbb H$, and $(1,b_0)$, at the positions $y_{E,j,L+a_0}$, by recording $\lambda_0$ at $(0,\beta_2)$ and then $\lambda_1$ at the legs $(1,b)$, $b\ne b_0$.

Lemma~\ref{lc:lem:lowerrule} applies at each step with $\mathcal G_X$ and $c=\mathrm{id}$. Let $S=y_{E,j,L+a_0}(V_E)$, with convex hull the triangle $(0,0)$, $(\xi_*,0)$, $(0,L+a_0)$, $S'=S\cup\{(-w,0)\}$ and $S''=S'\cup((0,L)+Z)$. Then
\[
 \mathcal P(S')-\mathcal P(S)=\tfrac12\bigl(w+\sqrt{w^2+(L+a_0)^2}-(L+a_0)\bigr)\ge\tfrac w2 .
\]
For $\theta\in[0,\pi]$ outside $\Theta=\{\theta:(L+a_0)\sin\theta<\max(\xi_*\cos\theta,-w\cos\theta)\}$, $h_{S'}(\theta)=(L+a_0)\sin\theta$ and $h_{S''}(\theta)-h_{S'}(\theta)\ge h_Z(\theta)-a_0\sin\theta\ge0$; on $\Theta$ the difference is $\ge0$. $\Theta\cap[0,\frac\pi2]\subseteq[0,\xi_*/L]$, where $h_Z(\theta)\le g\sin\theta\le g\theta$; $\Theta\cap[\frac\pi2,\pi]\subseteq[\pi-w/L,\pi]$, where $h_Z(\theta)-a_0\sin\theta\le\max_{z\in Z}|z-(0,a_0)|\le g$. Hence
\[
 \mathcal P(S'')-\mathcal P(S')\ge g_+-a_0-\tfrac14g(\xi_*/L)^2-\tfrac12gw/L,
\]
and, by Lemma~\ref{lc:lem:lowerrule} with $\log|A_0(X)|=N_0$, $\log|A_1(X)|=N_1$,
\[
 F'(\widehat X)\ge\phi(L+a_0)+\tfrac w2N_0+\bigl(g_+-a_0-\tfrac14g(\xi_*/L)^2-\tfrac12gw/L\bigr)N_1 .
\]
\emph{Conclusion.} With \eqref{lc:eq:hatup}, \eqref{lc:eq:slope}, \eqref{lc:eq:N0}, $g_++g_-=g$, $a_0,g_-,w\le g$, $\xi_*^2N_1\le Q$ and $L\ge2$,
\[
 \begin{aligned}
 F'(X^{[B]})&\ge\phi(L+a_0)+g_-N_0+\bigl(g_+-a_0-\tfrac14g(\xi_*/L)^2-\tfrac12gw/L\bigr)N_1\\
 &\ge\phi(L)+gN_1-\frac{2a_0(D_0+\delta+Q/4)+g_-(D_0+Q/8)}L-\frac{gQ}{4L^2}-\frac{gwN_1}{2L}\\
 &\ge F'(X;y)+\Bigl(N_1-\frac{c_1}L\Bigr)g-\frac{N_1}{2L}g^2,\qquad c_1=3D_0+2\delta+\tfrac34Q .
 \end{aligned}
\]
This holds for every $k$; apply it to $\tau k$, $0<\tau<1$ (then $g$ becomes $\tau g$). The positions $y_u+\tau k_b=(1-\tau)y_u+\tau(y_u+k_b)$, Lemma~\ref{pt:lem:flatconv} and Lemma~\ref{lc:lem:dup} give $F'(X^{[B]};(y_u+\tau k_b))\le(1-\tau)F'(X;y)+\tau F'(X^{[B]};(y_u+k_b))$.

Hence $\tau F'(X^{[B]};(y_u+k_b))\ge\tau F'(X;y)+(N_1-c_1/L)\tau g-\frac{N_1}{2L}\tau^2g^2$; divide by $\tau$ and let $\tau\to0$. Finally $c_1\le3D+3+n\bigl(\frac{3\sqrt2}2e_*\log k_0+2\log k_0+\frac32e_*^2(|I|\log2+\log k_0+\log m_0)\bigr)\le K_2(D+n)$, as $n\ge1$.
\end{proof}

\begin{lemma}\label{lc:lem:fibre}
Let $\mathfrak s$ be as in Proposition~\ref{lc:inp:geom}, $j\ge|I|$ and $X=X^{n;a,b}_{\mathfrak s,j}\ne0$. There is a table $\pi$ of $X$ with
\[
 \sum_{z:\,z_1=\alpha}|X(z)|\le\exp\Bigl(n\bigl(E_v(\pi/n)-H(b/n)\bigr)+|\rho||\kappa|\log(n+1)\Bigr)\qquad(\alpha\in A_{I,j}^n).
\]
\end{lemma}

\begin{proof}
The set of tables of $X$ is finite, of size $\le(n+1)^{|\rho||\kappa|}$, and nonempty; let $\pi$ maximize $E_v(\pi/n)$ on it. Let $\alpha=((r_k,\bot(\omega_k)))_{k<n}$ with $|\{k:r_k=r\}|=b_r$ (otherwise the sum is $0$). A tuple $z$ with $z_1=\alpha$ and $X(z)\ne0$ is $(z_{r_k,i_k,\omega_k})_k$ for a word $(i_k)$ with counts $a$, and $|X(z)|=\prod_k|v_{r_ki_k}|$.

Group the words by $N_{ri}=|\{k:r_k=r,\,i_k=i\}|$, a table of $X$; there are $\prod_rb_r!/\prod_iN_{ri}!$ words for $N$. In the multinomial expansion of $(\sum_iN_{ri}/b_r)^{b_r}=1$ the term of $N_{r\cdot}$ gives $\frac{b_r!}{\prod_iN_{ri}!}\prod_i(N_{ri}/b_r)^{N_{ri}}\le1$, so
\[
 \begin{aligned}
 \log\Bigl(\prod_r\frac{b_r!}{\prod_iN_{ri}!}\prod_{r,i}|v_{ri}|^{N_{ri}}\Bigr)&\le\sum_{N_{ri}>0}N_{ri}\log\frac{b_r|v_{ri}|}{N_{ri}}\\ &=n\Bigl(E_v(N/n)-H(b/n)\Bigr)\le n\Bigl(E_v(\pi/n)-H(b/n)\Bigr).
 \end{aligned}
\]
Summing over the at most $(n+1)^{|\rho||\kappa|}$ tables gives the claim.
\end{proof}

\begin{proposition}\label{lc:prop:arith}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min}, $\mathfrak s$ as in Proposition~\ref{lc:inp:geom} and $K$ as there. Let $j\ge|I|$, $L\ge2$, $D\ge0$, $y=y_{E,j,L}$, and $X=X^{n;a,b}_{\mathfrak s,j}\ne0$ with $F(X;y)\ge nL(b_j+\log|\rho|)+\sum_ia_ic_j(x_i)-D$. Then there is a table $\pi$ of $X$ such that for every finite set $P$ of primes, with $\mathrm F_\ell$ for $(F,y,\Gamma_{j,L})$,
\[
 \sum_{\ell\in P}\log\ell\,\bigl(F(X;y)-\mathrm F_\ell(X)\bigr)\le n\bigl(E_v(\pi/n)-H(b/n)\bigr)+|\rho||\kappa|\log(n+1)+K(D+n)/L .
\]
\end{proposition}

\begin{proof}
Let $\pi$ be as in Lemma~\ref{lc:lem:fibre} and $h=n(E_v(\pi/n)-H(b/n))+|\rho||\kappa|\log(n+1)$. Apply Theorem~\ref{pt:thm:arith} to $T=X$ (integral, nonzero), $t=1$, $A=A_1(X)$, $h$, $\delta=1$ and $K(D+n)/L\ge0$ in place of $j$, with $\Gamma=\Gamma_{j,L}=\mathcal P(y(V_E))>0$: the fibre bound is Lemma~\ref{lc:lem:fibre}, and the duplication inequality with coefficient $\log|A|-K(D+n)/L$ above $F(X;y)-1$ is (G2) with $f=F(X;y)$.
\end{proof}

\begin{proposition}\label{lc:prop:weights}
Let $F$ be a flat, $\mathfrak s=(v,x,\beta)\in\mathfrak A_{I,E}$ with $\rho\ne\varnothing$, $\varphi_p$ $(p=(L,j))$ value systems on $V_E$ with $\varphi_p(T)\le F(T;y_{E,j,L})$ for integral $T\ne0$, and $J$ a real function on $\{\mathfrak s[\beta']:\beta'\in\R^\kappa\}$ with $\Lambda_{\varphi_p}(\mathfrak s[\beta'],j,L)\to J(\mathfrak s[\beta'])$ along $\mathcal U'$ for every $\beta'$.

Suppose that for $\mathcal U'$-almost all $p$ there are a nonzero $X_p=X^{n_p;a_p,b_p}_{\mathfrak s,j}$ and a table $\pi_p$ of $X_p$ with
\begin{equation}\label{lc:eq:nearopt}
 \Lambda_{\varphi_p}(\mathfrak s,j,L)\le|\rho|\Bigl(C_{\varphi_p}(X_p)+\sum_i\frac{a_{p,i}}{n_p}\beta_i+\frac1L\Bigr).
\end{equation}
Then there are a subgradient $c$ of $J$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with $|\rho|\bigl(E_v(\pi_p/n_p)-H(b_p/n_p)\bigr)\to E_v(w)$ along $\mathcal U'$.
\end{proposition}

\begin{proof}
Let $K$ be as in Proposition~\ref{lc:inp:geom}, $D_0=|J(\mathfrak s)-1|/|\rho|+\sum_i|\beta_i|+1$. For $\mathcal U'$-almost all $p$: $L\ge2$, $j\ge|I|$, $\Lambda_{\varphi_p}(\mathfrak s,j,L)\ge J(\mathfrak s)-1$ and \eqref{lc:eq:nearopt} holds. As $\sum_ia_{p,i}=n_p$, \eqref{lc:eq:nearopt} gives $C_{\varphi_p}(X_p)\ge-D_0$; as $X_p$ is integral, $C_{\varphi_p}(X_p)\le C_{F(\cdot;y)}(X_p)$, and (G1) for $G=F$ gives $C_{F(\cdot;y)}(X_p)\le L(H(b_p/n_p)-\log|\rho|)+K$. Hence
\[
 0\le\log|\rho|-H(b_p/n_p)\le(K+D_0)/L .
\]
The matrices $\varpi_p=\pi_p/n_p$ lie in the compact set of $\varpi\in\R_{\ge0}^{\rho\times\kappa}$ with $\varpi_{ri}=0$ if $v_{ri}=0$ and $\sum_{r,i}\varpi_{ri}=1$; let $\varpi_0=\lim_{\mathcal U'}\varpi_p$. Its horizontal sums $q_0=\lim b_p/n_p$ satisfy $H(q_0)=\log|\rho|$ (continuity of $H$, $L\to\infty$), so $q_0=(1/|\rho|)_r$.

Put
\[
 w=|\rho|\varpi_0,\qquad c_i=\sum_rw_{ri}=\lim_{\mathcal U'}|\rho|a_{p,i}/n_p.
\]
Then $w\ge0$, $w_{ri}=0$ if $v_{ri}=0$, $\sum_iw_{ri}=1$, so $w\in\mathcal W(v;c)$, and by continuity of $E_v$ and $E_v(|\rho|\varpi_0)=|\rho|E_v(\varpi_0)-|\rho|\log|\rho|$,
\[
 |\rho|\bigl(E_v(\varpi_p)-H(b_p/n_p)\bigr)\to|\rho|E_v(\varpi_0)-|\rho|\log|\rho|=E_v(w).
\]
For $\beta'\in\R^\kappa$, the first inequality of \eqref{lc:eq:types} for $X_p$ and \eqref{lc:eq:nearopt} give
\[
 \Lambda_{\varphi_p}(\mathfrak s[\beta'],j,L)\ge\Lambda_{\varphi_p}(\mathfrak s,j,L)+|\rho|\sum_i\frac{a_{p,i}}{n_p}(\beta'_i-\beta_i)-\frac{|\rho|}L ,
\]
and the limit along $\mathcal U'$ is $J(\mathfrak s[\beta'])\ge J(\mathfrak s)+\sum_ic_i(\beta'_i-\beta_i)$.
\end{proof}

\begin{proposition}\label{lc:prop:star}
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min}, $\widetilde F$ as in Proposition~\ref{pm:inp:real} for $F$, and $J=J_{\widetilde F}$. For a prime $\ell$ let $\Phi^\ell=(\varphi^\ell_{L,j})$, where $\varphi^\ell_{L,j}$ is the value system $\mathrm F_\ell$ for $(F,y_{E,j,L},\Gamma_{j,L})$ of Lemma~\ref{lc:lem:Flvs}.

Then $\Phi^\ell$ is a local value system at level $(I,E)$ for $F$, $\varphi^\ell_{L,j}(\ell T)=\varphi^\ell_{L,j}(T)-1$, and for every finite set $P$ of primes $(q_{\Phi^\ell})_{\ell\in P}$ satisfies (St$_P$) at level $(I,E)$.
\end{proposition}

\begin{proof}
$\Gamma_{j,L}\ge L>0$ and $\Gamma_{j,L}=\mathcal P(y_{E,j,L}(V_E))$, so Lemma~\ref{lc:lem:Flvs} applies; it gives the value system, $\gamma_{L,j}(S)=g_F(y_{E,j,L}|_S)$, $\varphi^\ell_{L,j}\le F(\cdot;y_{E,j,L})$ on integral nonzero tensors and the scaling rule. Write
\[
 \Lambda_F(\mathfrak s)=\Lambda_{\mathfrak s}(j,L),\qquad \Lambda_\ell(\mathfrak s)=\Lambda_{\varphi^\ell_{L,j}}(\mathfrak s,j,L).
\]

\emph{The main estimate.} Let $\mathfrak s\in\mathfrak A_{I,E}$, $\rho\ne\varnothing$, $P$ a finite set of primes, $K$ as in Proposition~\ref{lc:inp:geom} and $D_0=|J(\mathfrak s)-1|/|\rho|+\sum_i|\beta_i|+1$. On a set of $\mathfrak F$, $L\ge2$, $j\ge|I|$ and $\Lambda_F(\mathfrak s)\ge J(\mathfrak s)-1$.

For such $(L,j)$ choose $n$ with $(L+2e_*)(|E|+2)|\kappa\sqcup\rho|\log(n+1)/n\le1/L$ and $|\rho||\kappa|\log(n+1)/n\le1/L$; by \eqref{lc:eq:types} for $\varphi=F(\cdot;y)$, \eqref{lc:eq:Gamma} and $\alpha_j\le2$ there is a nonzero $X=X^{n;a,b}_{\mathfrak s,j}$ with
\begin{equation}\label{lc:eq:optF}
 \Lambda_F(\mathfrak s)\le|\rho|\Bigl(C_F(X)+\sum_i\frac{a_i}n\beta_i+\frac1L\Bigr),
\end{equation}
so $C_F(X)\ge-D_0$, that is, $F(X;y)\ge nL(b_j+\log|\rho|)+\sum_ia_ic_j(x_i)-nD_0$. Let $\pi$ be the table of Proposition~\ref{lc:prop:arith} for $D=nD_0$. By \eqref{lc:eq:optF} and \eqref{lc:eq:types} for $\varphi^\ell_{L,j}$, $\Lambda_F(\mathfrak s)-\Lambda_\ell(\mathfrak s)\le|\rho|\bigl((F(X;y)-\mathrm F_\ell(X))/n+1/L\bigr)$ for every $\ell$, and Proposition~\ref{lc:prop:arith} gives
\begin{equation}\label{lc:eq:keystar}
 \sum_{\ell\in P}\log\ell\,\bigl(\Lambda_F(\mathfrak s)-\Lambda_\ell(\mathfrak s)\bigr)\le|\rho|\bigl(E_v(\pi/n)-H(b/n)\bigr)+\frac{|\rho|}L\Bigl(1+K(D_0+1)+\sum_{\ell\in P}\log\ell\Bigr).
\end{equation}

\emph{Boundedness.} Let $\mathfrak s\in\mathfrak A_{I,E}$; if $\rho=\varnothing$, $\Lambda_\ell(\mathfrak s)=0$. Otherwise $\Lambda_\ell(\mathfrak s)\le\Lambda_F(\mathfrak s)$ (as in the proof of (L7) in Theorem~\ref{lc:thm:levels}), and $\Lambda_F(\mathfrak s)\to J(\mathfrak s)$.

Conversely, $E_v(\varpi)=\sum\varpi_{ri}\log|v_{ri}|+H(\varpi)\le\log\max_{r,i}|v_{ri}|+\log(|\rho||\kappa|)$ for $\varpi$ as in the proof of Proposition~\ref{lc:prop:weights}, and $H\ge0$; so \eqref{lc:eq:keystar} for $P=\{\ell\}$ bounds $\Lambda_\ell(\mathfrak s)$ from below on a set of $\mathfrak F$. Hence $\Phi^\ell$ is a local value system.

\emph{(St$_P$).} Let $\mathfrak s\in\mathfrak A_{I,E}$ and $\varepsilon>0$. If $\rho=\varnothing$, then $\Lambda_{\mathfrak s[\beta']}(j,L)=0$ for all $(j,L)$, so $J(\mathfrak s[\beta'])=0$ for all $\beta'$ by Proposition~\ref{pm:inp:real}, and $q_{\Phi^\ell}(\mathfrak s)=0$; $c=0$ is a subgradient, the empty matrix $w$ lies in $\mathcal W(v;0)$, $E_v(w)=0$, and the star inequality holds.

Let $\rho\ne\varnothing$. For $\mathcal U'$-almost all $p$ the type $X_p=X$ and the table $\pi_p=\pi$ above satisfy \eqref{lc:eq:nearopt} for $\varphi_p=F(\cdot;y_{E,j,L})$, by \eqref{lc:eq:optF}; and $\Lambda_F(\mathfrak s[\beta'])\to J(\mathfrak s[\beta'])$ (Proposition~\ref{pm:inp:real}). Proposition~\ref{lc:prop:weights} gives a subgradient $c$ of $J$ at $\mathfrak s$ and $w\in\mathcal W(v;c)$ with $|\rho|(E_v(\pi_p/n_p)-H(b_p/n_p))\to E_v(w)$.

The limit of \eqref{lc:eq:keystar} along $\mathcal U'$ is $\sum_{\ell\in P}\log\ell\,(J(\mathfrak s)-q_{\Phi^\ell}(\mathfrak s))\le E_v(w)\le E_v(w)+\varepsilon$.
\end{proof}

\emph{Assembly.}

\begin{proof}[Proof of Proposition~\ref{pm:inp:loc}]
Let $\mathcal K,F$ be as in Proposition~\ref{pm:inp:min} and $\mathcal M,\widetilde F$ as in Proposition~\ref{pm:inp:real} for $F$ (a homogeneous flat, as $F\in\mathcal K$); $J=J_{\widetilde F}$ satisfies (A) and (D) at every level by Proposition~\ref{pm:prop:pm5} ((F1), (F2)). Let $(I,E,P)$ be finite and $q_\ell=q_{\Phi^\ell}$ $(\ell\in P)$ with $\Phi^\ell$ as in Proposition~\ref{lc:prop:star}.

By Proposition~\ref{lc:prop:star} and Theorem~\ref{lc:thm:levels}, the $q_\ell$ satisfy (L1)--(L7) (for $\ell$ and $J$), (Sb) and (Db) at level $(I,E)$, and $(q_\ell)_{\ell\in P}$ satisfies (St$_P$). Proposition~\ref{pm:prop:Ladd} gives $\Delta^{I,E,P}_\ell$ with (L1)--(L7), (A), (D) and (St$_P$), and Proposition~\ref{pm:prop:Lfin} gives $\Delta_\ell$ such that $(\mathcal M,\widetilde F,\Delta)$ satisfies (PM6).
\end{proof}

\section{Minimal flats and opposite distances}\label{nf:heading264}
\sectionopening{In this section, we choose a minimal flat and study pairs of points whose opposite distances are nearly maximal. We begin in \S\ref{mn:sss:min} with the minimal flat.}

\subsection{The minimal flat}\label{mn:sss:min}
We prove Proposition~\ref{pm:inp:min} from the existence of an admissible flat (Proposition~\ref{pm:inp:flat}) (Theorem~\ref{mn:thm:min}); a statement on approximations of half a product of two diagonals, Proposition~\ref{mn:inp:half}, is proved in \S\ref{hf:sss:half}, and a statement on admissible tensor valuations with nearly maximal opposite distances, Proposition~\ref{mn:inp:cert}, is proved in \S\ref{mn:sss:cert} from \S\S\ref{pg:sss:div}--\ref{pg:sss:cat}.

An admissible flat is first made homogeneous by rescaling, and a pointwise minimal element of the closed set of admissible homogeneous flats exists by compactness (Lemmas~\ref{mn:lem:homog}, \ref{mn:lem:zorn}). The Liouville property (b) of Proposition~\ref{pm:inp:min} holds for every admissible homogeneous flat (Proposition~\ref{mn:prop:liou}): the congruences give approximations modulo one with a uniform scalar (Lemma~\ref{mn:lem:rules}); an auxiliary tensor, constructed by means of Proposition~\ref{mn:inp:cert} and the separation Theorem~\ref{pc:thm:sep}, makes half a product of two diagonals comparable with a power of the given tensor (Proposition~\ref{mn:prop:aux}); substituting the approximations into this comparison and applying Proposition~\ref{mn:inp:half} gives the inequality (Lemma~\ref{mn:lem:subst}).

We use the notation of \S\ref{pm:sss:notation}, the rules of \S\S\ref{pt:sss:tensor}, \ref{pt:sss:avg}, \ref{pt:sss:flat}, Lemma~\ref{pt:lem:flatcpt}, and Theorem~\ref{pc:thm:sep}. In \cite{abcQ} this is \S\S32.1--32.3.

\emph{Notation.} Let $V_4=\{1,2\}\times\{+,-\}$, $e_1=(1,0)$, $e_2=(0,1)$, and
\[
 u_{i,\pm}=(0,-3)\pm8e_i\quad(i=1,2),\qquad c_*=(0,-3).
\]
For a finite nonempty set $Q$ let $R_Q:Q^{V_4}\to\Q$, $R_Q(z)=\mathbf 1[z_{1,+}=z_{1,-},\ z_{2,+}=z_{2,-}]$. Then $R_Q=\mathrm{Eq}^{\{(1,+),(1,-)\}}_Q\boxtimes\mathrm{Eq}^{\{(2,+),(2,-)\}}_Q$, so by Lemma~\ref{pt:lem:basic}(d) and~\eqref{pt:eq:diag}, for a tensor valuation $f$ on a set $P$ and $y:V_4\to P$,
\begin{equation}\label{mn:eq:R}
 f(R_Q;y)=\bigl(d_f(y_{1,+},y_{1,-})+d_f(y_{2,+},y_{2,-})\bigr)\log|Q| ;\qquad F(R_Q;u)=32\log|Q|\ \text{ for a flat }F.
\end{equation}
Let $\mathcal K_0$ be the set of admissible homogeneous flats. For a tensor with positions $(T;y)$ put $\|T\|=\max(1,\max_z|T(z)|)$. Recall that $h_*T$ denotes the push-forward along a map $h$ of legs (\S\ref{pm:sss:notation}); for a map $\pi$ into a finite set $\Lambda$ and $y:V\to\R^2$ we write $(\pi\circ y)_*T$ for the push-forward along $\pi\circ y:V\to\Lambda$, a tensor on the legs $\Lambda$.

\begin{proposition}[Nearly maximal opposite distances]\label{mn:inp:cert}
For every $\kappa>0$ there is $\gamma>0$ with the following property. Let $\mathcal O$ be a threshold class, $\Lambda$ a set, $\mathrm{pos}:\Lambda\to\R^2$ and $e:V_4\to\Lambda$ with $\mathrm{pos}(e(l))=u_l$ $(l\in V_4)$, and let $f$ be an $\mathcal O$-admissible tensor valuation on $\Lambda$ with
\[
 \begin{gathered}
 d_f(p,q)\le|\mathrm{pos}(p)-\mathrm{pos}(q)|\qquad\bigl(p,q\in\Lambda,\ \{p,q\}\ne\{e(i,+),e(i,-)\}\ (i=1,2)\bigr),\\
 \sum_{i=1,2}d_f\bigl(e(i,+),e(i,-)\bigr)\ge32-\gamma .
 \end{gathered}
\]
Then there is an $\mathcal O$-admissible homogeneous flat $G$ such that $G(T;\mathrm{pos}\circ y)\le f(T;y)+\kappa N$ for every tensor with positions $(T;y)$ on $\Lambda$ with $|\mathrm{pos}(y_v)|\le1$ $(v\in V)$ and every $N\ge\sum_v\log|A_v|$, where $A_v\subseteq X_v$ are sets with $T(z)\ne0\Rightarrow z_v\in A_v$ $(v\in V)$.
\end{proposition}

\begin{proposition}[Half of a product of two diagonals]\label{mn:inp:half}
For all $K\in\R$ and $\varepsilon>0$ there is $q_0\in\N$ with the following property. Let $Q$ be a finite set with $|Q|\ge q_0$, $F$ an admissible flat and $s\in\R$, and suppose that there are $D:Q^{V_4}\to\Q$ and $Z:Q^{V_4}\to\Z$ with
\[
 \bigl|\tfrac12R_Q(z)-D(z)-Z(z)\bigr|\le|Q|^{-6},\qquad|D(z)|\le|Q|^K\qquad(z\in Q^{V_4}),\qquad F(D;u)\le s .
\]
Then $8(4-\varepsilon)\log|Q|\le s$.
\end{proposition}

Proposition~\ref{mn:inp:cert} is proved in \S\ref{mn:sss:cert} below; there $\gamma$ depends only on $\kappa$, and for $\mathcal O=\mathcal O_{\rm univ}$ it is the statement used in Proposition~\ref{mn:prop:aux}. Proposition~\ref{mn:inp:half} is proved in \S\ref{hf:sss:half} below. In \cite{abcQ}, Proposition~\ref{mn:inp:cert} is the approximation assertion (350)$\Rightarrow$(351) of \S32.3, proved in \S\S33.3--33.6, and Proposition~\ref{mn:inp:half} is (344), proved in \S\S34.2--35.3.

By~\eqref{mn:eq:R}, Proposition~\ref{mn:inp:half} says that half of $R_Q$ cannot be approximated modulo one by tensors of value much smaller than that of $R_Q$; in Proposition~\ref{mn:inp:cert} the sum of the two opposite distances is at most $32$ (by~\eqref{mn:eq:512} in the proof of Proposition~\ref{mn:inp:cert}).

\emph{Homogeneity and minimality.}

\begin{lemma}\label{mn:lem:homog}
Let $\mathcal O$ be a threshold class, $f$ an $\mathcal O$-admissible tensor valuation on a set $P$, $H\subseteq\R^2$ convex, $c$ an interior point of $H$, and $\iota:H\to P$ with $d_f(\iota(p),\iota(q))=|p-q|$ $(p,q\in H)$. For every tensor with positions $(T;y)$ on $\R^2$ the limit
\[
 G(T;y)=\lim_{t\downarrow0}t^{-1}f\bigl(T;\iota\circ(c+ty)\bigr)
\]
exists; $G$ is an $\mathcal O$-admissible homogeneous flat, and $G(T;y)\le f(T;\iota\circ(c+y))$ whenever $c+y_v\in H$ $(v\in V)$. In particular, for an admissible flat $F$ ($P=H=\R^2$, $\iota=\mathrm{id}$, $c=0$) we get $G\in\mathcal K_0$ with $G\le F$.
\end{lemma}

\begin{proof}
Let $\overline B(c,\varrho_0)\subseteq H$ with $\varrho_0>0$. Fix $(T;y)$, put $t_0=1$ if $c+y_v\in H$ for all $v$, and $t_0=\varrho_0/(1+\max_v|y_v|)$ otherwise; then $c+ty_v\in H$ for $0\le t\le t_0$ by convexity. Let $\phi(t)=f(T;\iota\circ(c+ty))$ $(0\le t\le t_0)$.

For $0\le t_1\le t_2\le t_0$, $r\in[0,1]$ and $t=(1-r)t_1+rt_2$ the points $\iota(c+t_1y_v)$, $\iota(c+ty_v)$, $\iota(c+t_2y_v)$ have the mutual $d_f$-distances $(t_2-t_1)|y_v|$, $r(t_2-t_1)|y_v|$, $(1-r)(t_2-t_1)|y_v|$, so Corollary~\ref{pt:cor:conv} gives $\phi(t)\le(1-r)\phi(t_1)+r\phi(t_2)$. Also $\phi(0)=0$ by (V6) and $\phi\ge0$ (Lemma~\ref{pt:lem:basic}(a)). Hence
\[
 0\le t^{-1}\phi(t)\le t'^{-1}\phi(t')\qquad(0<t\le t'\le t_0),
\]
so the limit $G(T;y)=\inf_{0<t\le t_0}t^{-1}\phi(t)$ exists, and $G(T;y)\le\phi(1)$ if $c+y_v\in H$ for all $v$.

Put $F_t(T;y)=t^{-1}f(T;\iota\circ(c+ty))$ whenever $c+ty_v\in H$ $(v\in V)$. Each of (V1)--(V6), and each $\mathcal O$-admissibility inequality, for $G$ involves finitely many tensors with positions, whose positions form a finite set $Y\subset\R^2$.

For $t>0$ with $c+tY\subseteq H$ the same relation holds for $F_t$, because it holds for $f$ at the positions $\iota\circ(c+ty)$ (note $\iota\circ(c+t(y'\circ h))=(\iota\circ(c+ty'))\circ h$, and constant $y$ give constant positions) and is preserved under multiplication by $t^{-1}$; it passes to the limit $t\downarrow0$ as in Lemma~\ref{pt:lem:pull}(b).

Hence $G$ is an $\mathcal O$-admissible tensor valuation, and
\[
 d_G(p,q)=\lim_tt^{-1}|tp-tq|=|p-q|.
\]
For $a>0$,
\[
 G(T;ay)=\lim_{t\downarrow0}t^{-1}f\bigl(T;\iota\circ(c+tay)\bigr)=a\lim_{t\downarrow0}(at)^{-1}f\bigl(T;\iota\circ(c+(at)y)\bigr)=a\,G(T;y),
\]
and $G(T;0\cdot y)=0$ by (V6). So $G$ is a homogeneous $\mathcal O$-admissible flat.
\end{proof}

\begin{lemma}\label{mn:lem:zorn}
$\mathcal K_0$ is closed and compact. If $\mathcal K\subseteq\mathcal K_0$ is closed and nonempty, there is $F\in\mathcal K$ such that $G\in\mathcal K$, $G\le F$ imply $G=F$.
\end{lemma}

\begin{proof}
Every tensor with positions $(T;y)$ is $\simeq$-equivalent, after renaming the legs (by (V4) and Lemma~\ref{pt:lem:basic}(b)) and the letters, to one with legs and letters in $\N$; so a flat is determined by its values on a set $\mathcal X$ of tensors with positions, and the topology of pointwise convergence is the product topology on $\R^{\mathcal X}$.

Let $F\in\overline{\mathcal K_0}$ and let $\mathcal F$ be a filter on $\mathcal K_0$ converging to $F$. By Lemma~\ref{pt:lem:pull}(b), $F$ is an admissible tensor valuation; $d_F(p,q)=|p-q|$ and $F(T;ty)=tF(T;y)$ are limits of identities. Hence $\mathcal K_0$ is closed, and compact since the set of flats is compact (Lemma~\ref{pt:lem:flatcpt}).

Let $\mathcal K$ be closed and nonempty, ordered by $G\le H$. Let $\mathcal C\subseteq\mathcal K$ be a nonempty chain. For $H\in\mathcal C$ the set $\mathcal K_H=\{G\in\mathcal K:G\le H\}$ is closed (each condition $G(x)\le H(x)$ is closed) and contains $H$. For $H_1,\dots,H_n\in\mathcal C$ the least $H_k$ lies in $\mathcal K_{H_1}\cap\dots\cap\mathcal K_{H_n}$.

By compactness of $\mathcal K$ (a closed subset of $\mathcal K_0$) there is $G\in\bigcap_{H\in\mathcal C}\mathcal K_H$, a lower bound of $\mathcal C$ in $\mathcal K$. By Zorn's lemma (for the reversed order) there is $F\in\mathcal K$ such that $G\in\mathcal K$, $G\le F$ imply $F\le G$, hence $G=F$.
\end{proof}

\emph{Approximations modulo one.} Let $f$ be a tensor valuation on a set $P$, $T:\prod_{v\in V}X_v\to\Q$ a tensor and $y:V\to P$. For $\theta,\delta,h,s\in\R$ we write $\mathfrak B_f(T;y\,|\,\theta,\delta,h,s)$ if there are $D:\prod_vX_v\to\Q$ and $Z:\prod_vX_v\to\Z$ with
\begin{equation}\label{mn:eq:B}
 |\theta T(z)-D(z)-Z(z)|\le\delta,\qquad|D(z)|\le h\qquad\Bigl(z\in\prod_vX_v\Bigr),\qquad f(D;y)\le s .
\end{equation}
Then $s\ge f(D;y)\ge0$ (Lemma~\ref{pt:lem:basic}(a)). For $s,H,c\in\R$ we write $\mathfrak A_f(T;y;s,H,c)$ if for infinitely many $n\ge1$
\[
 \mathfrak B_f\bigl(T^{\otimes n};y\,|\,\theta,e^{-cn},e^{Hn},sn\bigr)\quad\text{for every }\theta\in\R .
\]
As in \S\ref{pc:sss:calc}, $(T\otimes T')^{\otimes n}$, $(T^{\otimes m})^{\otimes l}$ and $(h_*T)^{\otimes n}$ are identified with $T^{\otimes n}\otimes T'^{\otimes n}$, $T^{\otimes ml}$ and $h_*(T^{\otimes n})$ by bijections of the alphabets; these preserve~\eqref{mn:eq:B} (with the same $D$, $Z$ composed with the bijections) and the values (Lemma~\ref{pt:lem:basic}(b)).

\begin{lemma}\label{mn:lem:rules}
Let $f$ be a tensor valuation on $P$, $T$ an integral tensor on the legs $V$ with alphabets $X_v$, $y:V\to P$ and $s,H,c\in\R$.
\begin{enumerate}
\item[(a)] If $\mathfrak A_f(T;y;s,H,c)$ and $A_v\subseteq X_v$, then $\mathfrak A_f(T|_A;y;s,H,c)$ for the restriction $T|_A$ of $T$ to $\prod_vA_v$.
\item[(b)] If $\mathfrak A_f(T;y;s,H,c)$, $\sum_v\log|X_v|\le N$, $r\ge0$ and $y':V\to P$ with $d_f(y_v,y'_v)\le r$ $(v\in V)$, then $\mathfrak A_f(T;y';s+rN,H,c)$.
\item[(c)] If $h:V\to V'$, $y':V'\to P$ and $\mathfrak A_f(T;y'\circ h;s,H,c)$, then $\mathfrak A_f(h_*T;y';s,H,c)$.
\item[(d)] If $\mathfrak A_f(T;y;s,H,c)$, $\varrho\ge1$ is an integer and $\varepsilon>0$, then $\mathfrak A_f(T^{\otimes\varrho};y;\varrho s+\varepsilon,\varrho H+\varepsilon,\varrho c-\varepsilon)$.
\item[(e)] Let $S$ be a finite set of primes, and suppose that for infinitely many $m\ge1$ there are integers $b_p\ge0$ and integral $Y_p:\prod_vX_v^m\to\Z$ $(p\in S)$ with
\[
 |Y_p(z)|\le e^{Hm},\qquad T^{\otimes m}(z)\equiv Y_p(z)\bmod p^{b_p},\qquad|T^{\otimes m}(z)|\,e^{cm}\le\prod_{p\in S}p^{b_p}\qquad\Bigl(z\in\prod_vX_v^m\Bigr),
\]
and $f(Y_p;y)\le sm$ if $Y_p\ne0$. Then $\mathfrak A_f(T;y;\max(s,0)+\varepsilon,H+\varepsilon,c)$ for every $\varepsilon>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $(T|_A)^{\otimes n}=T^{\otimes n}|_{A^n}$; restrict $D$ and $Z$ to $\prod_vA_v^n$. Since $D|_{A^n}\preceq D$, $f(D|_{A^n};y)\le f(D;y)$ by Lemma~\ref{pt:lem:basic}(b).

(b) Keep $D$, $Z$. The alphabets $X_v^n$ of $D$ satisfy $\sum_v\log|X_v^n|\le nN$, so $f(D;y')\le f(D;y)+rnN\le(s+rN)n$ by Lemma~\ref{pt:lem:move}.

(c) Replace $D$, $Z$ by $h_*D$, $h_*Z$. At every point $z'$, $\theta\,h_*(T^{\otimes n})(z')-h_*D(z')-h_*Z(z')$ is a value of $\theta T^{\otimes n}-D-Z$, and $|h_*D(z')|$ a value of $|D|$; and $f(h_*D;y')=f(D;y'\circ h)$ by (V4) (both vanish if $D=0$).

(d) Let $M$ be the infinite set of $m$ in $\mathfrak A_f(T;y;s,H,c)$, $a=\log\|T\|\ge0$, and $L_0$ with $\varrho(|s|+|H|+|c|+a+f(T;y))\le\varepsilon L_0$. For $m\in M$ let $l=\lfloor m/\varrho\rfloor+1$ and $r=l\varrho-m\in[1,\varrho]$; then $\{l(m):m\in M\}$ is infinite. Let $l\ge L_0$, $\theta\in\R$, and $D,Z$ as in $\mathfrak B_f(T^{\otimes m};y\,|\,\theta,e^{-cm},e^{Hm},sm)$.

With $(T^{\otimes\varrho})^{\otimes l}=T^{\otimes m}\otimes T^{\otimes r}$ put $D'=D\otimes T^{\otimes r}$, $Z'=Z\otimes T^{\otimes r}$ (integral). Then, by Lemma~\ref{pt:lem:basic}(c) and $m=\varrho l-r$,
\[
 \begin{gathered}
 |\theta(T^{\otimes\varrho})^{\otimes l}-D'-Z'|\le e^{-cm}\|T\|^r=e^{-\varrho cl+(c+a)r}\le e^{-(\varrho c-\varepsilon)l},\qquad|D'|\le e^{Hm+ar}\le e^{(\varrho H+\varepsilon)l},\\
 f(D';y)\le sm+rf(T;y)=\varrho sl+r(f(T;y)-s)\le(\varrho s+\varepsilon)l,
 \end{gathered}
\]
since $r\le\varrho$ and $\varrho(|c|+a),\varrho(|H|+a),\varrho(|s|+f(T;y))\le\varepsilon l$.

(e) Fix such an $m$, put $q_p=p^{b_p}$, $q=\prod_{p\in S}q_p$, and let $\theta\in\R$. Choose $k\in\Z$ with $|q\theta-k|\le\frac12$ and, for $p\in S$, $0\le k_p<q_p$ with $k_p\,q/q_p\equiv k\bmod q_p$ (possible since $q/q_p$ is prime to $q_p$). For each $p'\in S$, $k-\sum_pk_pq/q_p\equiv k-k_{p'}q/q_{p'}\equiv0\bmod q_{p'}$; hence, the $q_{p'}$ being pairwise coprime, $n=k/q-\sum_pk_p/q_p\in\Z$. Write $T^{\otimes m}-Y_p=q_pW_p$ with integral $W_p$ and put
\[
 D=\sum_{p\in S}\frac{k_p}{q_p}Y_p,\qquad Z=\sum_{p\in S}k_pW_p+nT^{\otimes m}.
\]
Then $\theta T^{\otimes m}-D-Z=(\theta-k/q)T^{\otimes m}$, so
\[
 |\theta T^{\otimes m}-D-Z|\le\frac1{2q}|T^{\otimes m}|\le e^{-cm},
\]
and $|D|\le|S|e^{Hm}$ since $0\le k_p/q_p<1$. Each nonzero term $(k_p/q_p)Y_p$ has value $f(Y_p;y)\le\max(s,0)m$ (Lemma~\ref{pt:lem:basic}(b)), so $f(D;y)\le\max(s,0)m+g_f(y)\log|S|$ by Lemma~\ref{pt:lem:sum}(a) (and $f(0;y)=0$).

For $m$ so large that $\log|S|\le\varepsilon m$ and $g_f(y)\log|S|\le\varepsilon m$ (no condition if $S=\varnothing$), this gives $\mathfrak B_f(T^{\otimes m};y\,|\,\theta,e^{-cm},e^{(H+\varepsilon)m},(\max(s,0)+\varepsilon)m)$.
\end{proof}

\emph{Substitution.}

\begin{lemma}\label{mn:lem:subst}
Let $F$ be an admissible flat, $\Lambda$ a finite set, $\mathrm{pos}:\Lambda\to\R^2$ and $e:V_4\to\Lambda$ with $\mathrm{pos}\circ e=u$. Let $X:\prod_{p\in\Lambda}X_p\to\Q$ and $b:\prod_{p\in\Lambda}Y_p\to\Z$ be tensors on the legs $\Lambda$, $Q$ a finite set with $|Q|\ge2$, and $B,s,H,c\in\R$ with
\[
 e_*R_Q\trianglelefteq X\otimes b,\qquad\sum_p\log|X_p|\le B,\quad\sum_p\log|Y_p|\le B,\quad|b(z)|\le e^B,\quad\log|Q|\le B,\quad10B\le c,
\]
and $\mathfrak A_F(X;\mathrm{pos};s,H,c)$. Then $32\log|Q|\le s+F(b;\mathrm{pos})$.
\end{lemma}

\begin{proof}
Since $\mathrm{pos}\circ e=u$ is injective, so is $e$; and $B\ge\log|Q|\ge\log2$. Let $0<\eta\le\frac12\log2$, $K=|\eta+3B+H|/\log2$, $q_0$ as in Proposition~\ref{mn:inp:half} for $(K,\eta)$, and $n_0$ as in the definition of $e_*R_Q\trianglelefteq X\otimes b$ for $\eta$. Put $C=7B+1$ and choose $n\ge\max(2,q_0,n_0(C))$ in the infinite set of $\mathfrak A_F(X;\mathrm{pos};s,H,c)$.

By the definition of $\trianglelefteq$ with $\theta=\frac12$ there are $J\le e^{\eta n}$, sign matrices $A_{j,p}$, integers $h_j\ge0$ and an integral $Z$ with
\[
 \Bigl|\tfrac12(e_*R_Q)^{\otimes n}-\sum_{j\le J}2^{-h_j}(\otimes_pA_{j,p})(X^{\otimes n}\otimes b^{\otimes n})-Z\Bigr|\le e^{-Cn}.
\]
For $j\le J$ take $D_j$, $Z_j$ as in $\mathfrak B_F(X^{\otimes n};\mathrm{pos}\,|\,2^{-h_j},e^{-cn},e^{Hn},sn)$, write $2^{-h_j}X^{\otimes n}=D_j+Z_j+E_j$ with $|E_j|\le e^{-cn}$, and put
\[
 D=\sum_{j\le J}(\otimes_pA_{j,p})(D_j\otimes b^{\otimes n}),\qquad Z'=Z+\sum_{j\le J}(\otimes_pA_{j,p})(Z_j\otimes b^{\otimes n}).
\]
$Z'$ is integral. Since the entries of $A_{j,p}$ lie in $\{0,\pm1\}$ and $|\prod_p(X_p\times Y_p)^n|\le e^{2Bn}$,
\[
 \bigl|(\otimes_pA_{j,p})(E_j\otimes b^{\otimes n})\bigr|\le e^{2Bn}e^{-cn}e^{Bn},\qquad\bigl|(\otimes_pA_{j,p})(D_j\otimes b^{\otimes n})\bigr|\le e^{2Bn}e^{Hn}e^{Bn}.
\]
Each term of $D$ is dominated by $D_j\otimes b^{\otimes n}$, of value at most $sn+nF(b;\mathrm{pos})$ (Lemma~\ref{pt:lem:basic}(b),(c)), and $s+F(b;\mathrm{pos})\ge0$. By Lemma~\ref{pt:lem:sum}(a),
\[
 \begin{gathered}
 \bigl|\tfrac12(e_*R_Q)^{\otimes n}-D-Z'\bigr|\le e^{-Cn}+e^{(\eta+3B-c)n},\qquad|D|\le e^{(\eta+3B+H)n},\\
 F(D;\mathrm{pos})\le n\bigl(s+F(b;\mathrm{pos})+\eta\,g_F(\mathrm{pos})\bigr).
 \end{gathered}
\]
\emph{Restriction to the four legs.} The alphabet of $(e_*R_Q)^{\otimes n}$ at every $p$ is $(Q^{V_4})^n$. Fix $q_*\in Q$; for $l\in V_4$ and $w\in Q^n$ let $\iota_l(w)\in(Q^{V_4})^n$ have $k$-th letter with coordinate $l$ equal to $w_k$ and all other coordinates $q_*$, and let $o\in(Q^{V_4})^n$ be the constant word $q_*$.

For $W\in(Q^n)^{V_4}$ let $\zeta(W)_{e(l)}=\iota_l(W_l)$ and $\zeta(W)_p=o$ for $p\notin e(V_4)$. By the definition of the push-forward, $(e_*R_Q)^{\otimes n}(\zeta(W))=R_{Q^n}(W)$. The tensor $D\circ\zeta$ on the legs $V_4$ arises from $D$ by restriction along the injections $\iota_l$ at $e(l)$ and to $\{o\}$ at $p\notin e(V_4)$, followed by deleting the legs with one letter; by Lemma~\ref{pt:lem:basic}(b),(d) and $\mathrm{pos}\circ e=u$, $F(D\circ\zeta;u)\le F(D;\mathrm{pos})$. Hence $D'=D\circ\zeta$, $Z''=Z'\circ\zeta$ satisfy
\[
 \begin{gathered}
 \bigl|\tfrac12R_{Q^n}-D'-Z''\bigr|\le e^{-Cn}+e^{(\eta+3B-c)n},\qquad|D'|\le e^{(\eta+3B+H)n},\\
 F(D';u)\le n\bigl(s+F(b;\mathrm{pos})+\eta\,g_F(\mathrm{pos})\bigr).
 \end{gathered}
\]
\emph{Application of Proposition~\ref{mn:inp:half}.} Let $\lambda=\log|Q|\in[\log2,B]$. Since $c\ge10B$ and $C=7B+1$, both exponents $-C$ and $\eta+3B-c$ are at most $\eta-7B$, and
\[
 \log2+(\eta-7B)n\le\log2+(\eta-\lambda)n-6\lambda n\le\log2-\tfrac12n\log2-6\lambda n\le-6\lambda n\qquad(n\ge2),
\]
so the error is at most $|Q^n|^{-6}$. Also $\eta+3B+H\le K\log2\le K\lambda$, so $|D'|\le|Q^n|^K$, and $|Q^n|\ge2^n>n\ge q_0$. Proposition~\ref{mn:inp:half} for $Q^n$ gives
\[
 8(4-\eta)\,n\lambda\le n\bigl(s+F(b;\mathrm{pos})+\eta\,g_F(\mathrm{pos})\bigr).
\]
Divide by $n$ and let $\eta\downarrow0$.
\end{proof}

\emph{The auxiliary tensor.}

\begin{proposition}\label{mn:prop:aux}
Let $F\in\mathcal K_0$, $\mathcal L$ a finite list of tensors with positions on $\R^2$ with positions in the closed unit disc $\overline{\mathbb D}$, and $\delta,\kappa>0$. There are a finite set $\Lambda\subset\R^2$ (with $\mathrm{pos}$ the inclusion), an injection $e:V_4\to\Lambda$ with $e(l)=u_l$, a map $\pi:\overline{\mathbb D}\to\Lambda$ with $|p-\pi(p)|\le\kappa$, an integer $\varrho\ge1$ and $B\ge\varrho|\Lambda|$ with the following property.

Let $x=(T;y)$ be a tensor with positions with $T$ integral, $T\ne0$, $|y_v|\le1$ $(v\in V)$, let $N\ge1$ with $\sum_v\log|X_v|\le N$, and $\nu\in\R$ with $\nu\le G(x)$ for every $G\in\mathcal K_0$ satisfying $G(l)\le F(l)+\delta$ $(l\in\mathcal L)$. Then there are an integer $w\ge2$ and an integral tensor $b:\prod_{p\in\Lambda}Y_p\to\Z$ with
\[
 e_*R_{[w]}\trianglelefteq\bigl((\pi\circ y)_*T\bigr)^{\otimes\varrho}\otimes b,\qquad F(b;\mathrm{pos})\le32\log w-\varrho(\nu-\kappa N),
\]
\[
 \sum_p\log|Y_p|\le BN,\qquad|b(z)|\le e^{BN},\qquad\log w\le BN .
\]
\end{proposition}

\begin{proof}
\emph{Step 1 (the list).} Tensors with positions $l=(T_l;y_l)$ of $\mathcal L$ with $T_l=0$ satisfy $G(l)=0\le F(l)+\delta$ for every $G$ and are discarded. Let $\mathbf 1$ be the tensor with one leg at the position $0$, one letter and the value $1$, $\mathcal L'=\mathcal L\cup\{\mathbf 1\}$, and $M_l=\sum_v\log|X_{l,v}|$ for $l\in\mathcal L'$.

Choose $\kappa'>0$ with $4\kappa'\le\kappa$ and $4\kappa'M_l\le\delta$ $(l\in\mathcal L')$, and let $\gamma>0$ be as in Proposition~\ref{mn:inp:cert} for $\kappa'$. Let $\Sigma\subset\overline{\mathbb D}$ be a finite $\kappa'$-net of $\overline{\mathbb D}$, $\Lambda=\Sigma\cup\{u_l:l\in V_4\}\cup\{c_*\}$, $e(l)=u_l$, and $\pi(p)\in\Sigma$ with $|p-\pi(p)|\le\kappa'$ $(p\in\overline{\mathbb D})$.

Let $E$ be the set of pairs $(p,q)\in\Lambda^2$ with $p\ne q$ and $\{p,q\}\ne\{u_{i,+},u_{i,-}\}$ $(i=1,2)$, $\mathrm{len}(p,q)=|p-q|>0$, $L_+=\max_E\mathrm{len}$, $L_-=\min_E\mathrm{len}$. Write $F_\Lambda=F\circ\mathrm{pos}$, a tensor valuation on $\Lambda$ with $d_{F_\Lambda}(p,q)=|p-q|$.

For $l\in\mathcal L'$ choose an integer $q_l\ge1$ with $q_lT_l$ integral, and let $U_l=(\pi\circ y_l)_*(q_lT_l)$, a nonzero integral tensor on the legs $\Lambda$. By (V4) and Lemma~\ref{pt:lem:basic}(b), for every tensor valuation $f$ on $\Lambda$,
\[
 f(U_l;\mathrm{id}_\Lambda)=f(T_l;\pi\circ y_l),\qquad f(U_{\mathbf 1};\mathrm{id}_\Lambda)=0
\]
(the latter by (V6), since $\mathbf 1$ has one leg). We write $f(U)$ for $f(U;\mathrm{id}_\Lambda)$.

\emph{Step 2 (block tensor).} For $(p,q)\in E$ and an integer $k\ge1$ let $\Delta_{p,q}(k)$ be the tensor on the legs $\Lambda$ with the alphabet $[k]$ at $p$ and $q$, one letter at the other legs, and the value $\mathbf 1[z_p=z_q]$; by Lemma~\ref{pt:lem:basic}(d) and~\eqref{pt:eq:diag}, $f(\Delta_{p,q}(k))=d_f(p,q)\log k$.

For an integer $a\ge1$ and $\Gamma\in\R$ with $aF_\Lambda(U_l)\le\Gamma$ $(l\in\mathcal L')$ put $\rho_l=\Gamma-aF_\Lambda(U_l)\ge0$, $k_{l,\epsilon}=\lceil e^{\rho_l/\mathrm{len}(\epsilon)}\rceil$ $(\epsilon\in E)$ and
\[
 b=\bigoplus_{l\in\mathcal L'}\bigl(U_l^{\otimes a}\otimes\Delta_l\bigr),\qquad\Delta_l=\bigoplus_{\epsilon\in E}\Delta_\epsilon(k_{l,\epsilon}),
\]
a nonzero integral tensor on the legs $\Lambda$ ($\Gamma\ge aF_\Lambda(U_{\mathbf 1})=0$). For a tensor valuation $f$ on $\Lambda$ let $\sigma_f=\max_{\epsilon\in E}d_f(\epsilon)/\mathrm{len}(\epsilon)\ge0$. By Lemma~\ref{pt:lem:dsum}, (V3) and $\log k_{l,\epsilon}\ge\rho_l/\mathrm{len}(\epsilon)$,
\begin{equation}\label{mn:eq:lower}
 f(b)\ge af(U_l)+\max_{\epsilon\in E}d_f(\epsilon)\log k_{l,\epsilon}\ge af(U_l)+\rho_l\,\sigma_f\qquad(l\in\mathcal L').
\end{equation}
Since $\log k_{l,\epsilon}\le\rho_l/\mathrm{len}(\epsilon)+\log2$, $F_\Lambda(\Delta_\epsilon(k_{l,\epsilon}))\le\rho_l+L_+\log2$, and Lemma~\ref{pt:lem:dsum} (twice) gives, with $g_\Lambda=g_F(\Lambda)$,
\[
 F_\Lambda(b)\le\Gamma+c_0,\qquad c_0=L_+\log2+g_\Lambda\log|E|+g_\Lambda\log|\mathcal L'| .
\]
Let $\alpha_0\ge1$ bound the sizes of the alphabets of all $U_l$ and $h_0=\max_l\log\|U_l\|$. The alphabet of $b$ at $p$ has at most $|\mathcal L'|\alpha_0^a\sum_\epsilon k_{l,\epsilon}\le2|\mathcal L'||E|\alpha_0^ae^{\Gamma/L_-}$ letters, and $|b|\le e^{ah_0}$. Hence, with $c=\max\bigl(c_0,\ h_0,\ |\Lambda|\log(2|\mathcal L'||E|),\ |\Lambda|\log\alpha_0,\ |\Lambda|/L_-\bigr)$,
\begin{equation}\label{mn:eq:sizes}
 F_\Lambda(b)\le\Gamma+c,\qquad\sum_p\log|Y_p|\le c(\Gamma+a+1),\qquad|b|\le e^{c(\Gamma+a+1)} .
\end{equation}
$c$ depends only on $F$, $\mathcal L$, $\Lambda$, $\pi$, not on $a$, $\Gamma$.

\emph{Step 3 (constants).} Choose an integer $\varrho>2c/\kappa$ and put
\[
 \begin{gathered}
 M=\sum_{l\in\mathcal L'}F_\Lambda(U_l)\ge0,\qquad\alpha=\frac{4\varrho}\delta+1,\qquad t=\frac\varrho\gamma+\varrho+\alpha M,\\
 B=\varrho|\Lambda|+(t+1)+c\bigl(32(t+1)+\alpha+1\bigr).
 \end{gathered}
\]
Let $x$, $N$, $\nu$ be as in the statement. Since $F$ satisfies the condition on $G$, Lemma~\ref{pt:lem:move} with $A_v=X_v$, $y'=0$ ($F(T;0)=0$ by (V6)) and $d_F(y_v,0)\le|y_v|\le1$ gives $\nu\le F(x)\le\sum_v\log|X_v|\le N$. Put
\[
 w=\lceil e^{tN}\rceil,\qquad u_0=\max(0,\nu-2\kappa'N)\le N,\qquad a=\lceil4\varrho N/\delta\rceil,\qquad\Gamma=32\log w-\varrho u_0 .
\]
Then $w\ge2$, $tN\le\log w\le tN+1\le(t+1)N$, $\varrho N\le a\delta/4$, $1\le a\le\alpha N$, and $\varrho N\le\gamma\log w$. Moreover
\[
 aF_\Lambda(U_l)\le\alpha NM\le tN-\varrho N\le32\log w-\varrho u_0=\Gamma.
\]
Let $b$ be the tensor of Step 2. By~\eqref{mn:eq:sizes} and $N\ge1$,
\[
 \begin{gathered}
 c(\Gamma+a+1)\le c\bigl(32(t+1)+\alpha+1\bigr)N\le BN,\\
 F(b;\mathrm{pos})\le32\log w-\varrho\nu+2\varrho\kappa'N+c\le32\log w-\varrho(\nu-\kappa N),
 \end{gathered}
\]
since $2\kappa'\le\kappa/2$ and $c<\varrho\kappa/2\le\varrho\kappa N/2$. The size bounds of the statement hold.

\emph{Step 4 (a trichotomy).} Let $f$ be an admissible tensor valuation on $\Lambda$ with $d_f(\epsilon)\le\mathrm{len}(\epsilon)$ $(\epsilon\in E)$, and $\mathcal D(f)=\sum_id_f(u_{i,+},u_{i,-})$. Then $\mathcal D(f)\le32$, since $d_f(u_{i,+},u_{i,-})\le d_f(u_{i,+},c_*)+d_f(c_*,u_{i,-})\le16$, and one of the following holds:
\[
 \begin{gathered}
 \text{(i) }\mathcal D(f)\le32-\gamma;\qquad\text{(ii) }f(T_l;\pi\circ y_l)\ge F(T_l;\pi\circ y_l)+\delta/4\text{ for some }l\in\mathcal L;\\
 \text{(iii) }f(T;\pi\circ y)\ge\nu-2\kappa'N.
 \end{gathered}
\]
Indeed, suppose (i) fails. The hypotheses of Proposition~\ref{mn:inp:cert} for $\mathcal O=\mathcal O_{\rm univ}$ hold ($d_f(p,p)=0$), so there is $G\in\mathcal K_0$ with $G(S;\mathrm{pos}\circ z)\le f(S;z)+\kappa'N_S$ for tensors with positions $(S;z)$ on $\Lambda$ with $|z_v|\le1$ and $N_S\ge\sum_v\log|X_{S,v}|$.

For a tensor with positions $(S;z)$ on $\R^2$ with $|z_v|\le1$ and $N_S\ge\sum_v\log|X_{S,v}|$, Lemma~\ref{pt:lem:move} and $|z_v-\pi(z_v)|\le\kappa'$, $|\pi(z_v)|\le1$ give
\[
 G(S;z)\le G(S;\pi\circ z)+\kappa'N_S\le f(S;\pi\circ z)+2\kappa'N_S,\qquad F(S;\pi\circ z)\le F(S;z)+\kappa'N_S .
\]
If (ii) fails too, then for $l\in\mathcal L$: $G(l)\le F(T_l;\pi\circ y_l)+\delta/4+2\kappa'M_l\le F(l)+\delta/4+3\kappa'M_l\le F(l)+\delta$. Hence $\nu\le G(x)\le f(T;\pi\circ y)+2\kappa'N$, which is (iii).

\emph{Step 5 (the comparison).} Let $X_\varrho=((\pi\circ y)_*T)^{\otimes\varrho}$; $X_\varrho\otimes b$ and $e_*R_{[w]}$ are nonzero integral tensors on the legs $\Lambda$. By Theorem~\ref{pc:thm:sep} (for $\mathcal O_{\rm univ}$) it suffices to show $f(e_*R_{[w]})\le f(X_\varrho\otimes b)$ for every admissible tensor valuation $f$ on $\Lambda$. By (V4), (V3), Lemma~\ref{pt:lem:basic}(c) and~\eqref{mn:eq:R},
\[
 f(e_*R_{[w]})=f(R_{[w]};e)=\mathcal D(f)\log w,\qquad f(X_\varrho\otimes b)=\varrho f(T;\pi\circ y)+f(b).
\]
If $\sigma_f=0$, then $d_f(u_{i,\pm},c_*)=0$, so $\mathcal D(f)=0$ and the claim holds by Lemma~\ref{pt:lem:basic}(a). Let $\sigma_f>0$ and $f'=\sigma_f^{-1}f$, an admissible tensor valuation with $\sigma_{f'}=1$ (Lemma~\ref{pt:lem:pull}(a)).

As $f=\sigma_ff'$, $d_f=\sigma_fd_{f'}$ and $\mathcal D(f)=\sigma_f\mathcal D(f')$, and $\sigma_f>0$, the claim for $f$ is $\sigma_f$ times the claim for $f'$; so it suffices to prove $\mathcal D(f')\log w\le\varrho f'(T;\pi\circ y)+f'(b)$. By~\eqref{mn:eq:lower} for $f'$ and $l=\mathbf 1$, $f'(b)\ge\Gamma$. In case (i) of Step 4 for $f'$,
\[
 \mathcal D(f')\log w\le32\log w-\gamma\log w\le32\log w-\varrho N\le\Gamma\le f'(b).
\]
In case (ii), $U_l\ne0$, $f'(U_l)=f'(T_l;\pi\circ y_l)$ and $F_\Lambda(U_l)=F(T_l;\pi\circ y_l)$, so by~\eqref{mn:eq:lower}
\[
 f'(b)\ge af'(U_l)+\Gamma-aF_\Lambda(U_l)\ge\Gamma+a\delta/4\ge\Gamma+\varrho N\ge32\log w\ge\mathcal D(f')\log w .
\]
In case (iii), $f'(T;\pi\circ y)\ge\max(0,\nu-2\kappa'N)=u_0$, so $\varrho f'(T;\pi\circ y)+f'(b)\ge\varrho u_0+\Gamma=32\log w\ge\mathcal D(f')\log w$. In each case $\varrho f'(T;\pi\circ y)\ge0$ by Lemma~\ref{pt:lem:basic}(a).
\end{proof}

\emph{The Liouville property and the theorem.}

\begin{proposition}\label{mn:prop:liou}
Let $F\in\mathcal K_0$. Then (b) of Proposition~\ref{pm:inp:min} holds for $\mathcal K=\mathcal K_0$ and $F$.
\end{proposition}

\begin{proof}
Let $\mathcal L$, $\delta$, $\kappa$ be given, and let $\Lambda$, $e$, $\pi$, $\varrho$, $B$ be as in Proposition~\ref{mn:prop:aux} for $(F,\mathcal L,\delta,\kappa/6)$. Put $C=10B+1$.

\emph{Step A (full alphabets).} Let $x=(T;y)$, $N$, $\nu$ be as in Proposition~\ref{mn:prop:aux}, and suppose $\mathfrak A_F(T;y;s',H',CN)$ for some $s',H'\in\R$. We show $\nu-\frac\kappa2N\le s'$. Let $\kappa_1=\kappa/2$ and $\varepsilon=\min(\kappa_1/3,1)$. Since $|y_v-\pi(y_v)|\le\kappa_1/3$, Lemma~\ref{mn:lem:rules}(b),(c),(d) give successively
\[
 \begin{gathered}
 \mathfrak A_F\bigl(T;\pi\circ y;s'+\tfrac{\kappa_1}3N,H',CN\bigr),\qquad\mathfrak A_F\bigl((\pi\circ y)_*T;\mathrm{pos};s'+\tfrac{\kappa_1}3N,H',CN\bigr),\\
 \mathfrak A_F\bigl(X_\varrho;\mathrm{pos};s'',\varrho H'+\varepsilon,\varrho CN-\varepsilon\bigr)
 \end{gathered}
\]
with $X_\varrho=((\pi\circ y)_*T)^{\otimes\varrho}$ and $s''=\varrho(s'+\frac{\kappa_1}3N)+\varepsilon$. Let $w$, $b$ be as in Proposition~\ref{mn:prop:aux}. The alphabets of $X_\varrho$ satisfy $\sum_{p\in\Lambda}\log|(\prod_vX_v)^\varrho|=\varrho|\Lambda|\sum_v\log|X_v|\le BN$, and $\varrho CN-\varepsilon\ge10BN+N-1\ge10BN$. Lemma~\ref{mn:lem:subst} with $Q=[w]$ and $BN$ in place of $B$ gives
\[
 32\log w\le s''+F(b;\mathrm{pos})\le\varrho\bigl(s'+\tfrac{\kappa_1}3N\bigr)+\varepsilon+32\log w-\varrho\bigl(\nu-\tfrac{\kappa_1}3N\bigr).
\]
Since $\varepsilon\le\kappa_1/3\le\varrho\kappa_1N/3$, this gives $\varrho\nu\le\varrho s'+\varrho\kappa_1N$, i.e.\ $\nu-\frac\kappa2N\le s'$.

\emph{Step B (general case).} Let $x=(T;y)$, $N$, $A_u$, $S$, $\nu$, $s$, $H$ be as in (b) of Proposition~\ref{pm:inp:min}. Let $T'=T|_A$ be the restriction of $T$ to $\prod_uA_u$ and $x'=(T';y)$. Then $T'\preceq T$, and $T\preceq T'$ (extension by zero along the inclusions $A_u\subseteq X_u$, which recovers $T$), so $G(x')=G(x)$ for every tensor valuation $G$ (Lemma~\ref{pt:lem:basic}(b)); $T'$ is integral and nonzero with the alphabets $A_u$, $\sum_u\log|A_u|\le N$, and $\nu\le G(x')$ for every $G\in\mathcal K_0$ with $G(l)\le F(l)+\delta$ $(l\in\mathcal L)$.

By Lemma~\ref{mn:lem:rules}(e) with $c=CN$ and $\varepsilon=\kappa/2$, and Lemma~\ref{mn:lem:rules}(a),
\[
 \mathfrak A_F\bigl(T';y;\max(s,0)+\tfrac\kappa2,H+\tfrac\kappa2,CN\bigr).
\]
Step A for $x'$ gives $\nu-\frac\kappa2N\le\max(s,0)+\frac\kappa2\le\max(s,0)+\frac\kappa2N$, i.e.\ $\nu-\kappa N\le\max(s,0)$.
\end{proof}

\begin{theorem}\label{mn:thm:min}
Assume that there is an admissible flat (by Proposition~\ref{pm:inp:flat} this follows from Proposition~\ref{pm:inp:obs}). Then the statement of Proposition~\ref{pm:inp:min} holds, with $\mathcal K=\mathcal K_0$ the set of admissible homogeneous flats.
\end{theorem}

\begin{proof}
Let $F_0$ be an admissible flat (by hypothesis); by Lemma~\ref{mn:lem:homog}, $\mathcal K_0\ne\varnothing$. By Lemma~\ref{mn:lem:zorn}, $\mathcal K_0$ is a closed set of homogeneous flats and has an element $F$ with (a) of Proposition~\ref{pm:inp:min}. Property (b) holds by Proposition~\ref{mn:prop:liou}.
\end{proof}


\subsection{Nearly maximal opposite distances}\label{mn:sss:cert}
We prove Proposition~\ref{mn:inp:cert} of \S\ref{mn:sss:min}. A rescaling limit at a point of a geodesic where the distance to a fixed point is differentiable produces a valuation norm on a half-plane (Lemma~\ref{mn:lem:cone2}); this is the two-sided form of Lemma~\ref{pg:lem:quad} and Proposition~\ref{pg:prop:flatN}. The norm is Euclidean by Theorem~\ref{pg:thm:para} (Lemma~\ref{mn:lem:quadform}).

In the proof of Proposition~\ref{mn:inp:cert} the comparison inequality (Theorem~\ref{pg:thm:cat}) first shows that the four points $e(l)$ form a nearly rigid configuration, then places the contracted images of the points of $\Lambda$ near their positions in the half-plane, and Lemma~\ref{mn:lem:homog} gives the flat. We use Proposition~\ref{pg:prop:unique}, Corollary~\ref{pg:cor:conv}, Theorem~\ref{pg:thm:geod}, Lemma~\ref{pg:lem:cone}, Theorems~\ref{pg:thm:para} and~\ref{pg:thm:cat}, and Lemmas~\ref{pt:lem:move}, \ref{pt:lem:pull}, Corollary~\ref{pt:cor:conv}. In \cite{abcQ} this is \S\S33.3--33.4.

\emph{Setting.} Let $\mathcal O$ be a threshold class, $G$ an $\mathcal O$-admissible geodesic tensor valuation on a set $Q$ with division map $m$ (\S\ref{pg:sss:div}), $d=d_G$, $\sigma>0$, $\gamma:[-\sigma,\sigma]\to Q$ with $d(\gamma(s),\gamma(s'))=|s-s'|$, $A\in Q$, $L(s)=d(\gamma(s),A)$ and $h=L(0)>0$. Assume that $L$ is differentiable at $0$ and put $\beta=L'(0)$:
\begin{equation}\label{mn:eq:Lder2}
 L(\epsilon s)=h+\epsilon \beta s+o(\epsilon )\qquad(\epsilon \downarrow0,\ s\in\R\text{ fixed}).
\end{equation}
Let $H=\R\times[0,\infty)$, $o=\gamma(0)$, and let $\mathcal V$, $\mathcal Z$, $d_*$ be as in Lemma~\ref{pg:lem:cone}. For $\epsilon \in(0,1)$ let $F_\epsilon (T;z)=\epsilon ^{-1}G(T;(z_v(\epsilon ))_v)$ for tensors with positions $(T;z)$ on $\mathcal Z$; it is an $\mathcal O$-admissible tensor valuation on $\mathcal Z$ with $d_{F_\epsilon }(z,z')=\epsilon ^{-1}d(z(\epsilon ),z'(\epsilon ))\le C_z+C_{z'}$ for $\epsilon <\min(\delta_z,\delta_{z'})$ (Lemma~\ref{pt:lem:pull}(a)). By Lemma~\ref{pt:lem:pull}(c),(b),
\[
 G_*(T;z)=\lim_{\mathcal V}F_\epsilon (T;z)
\]
exists and is an $\mathcal O$-admissible tensor valuation on $\mathcal Z$ with $d_{G_*}=d_*$; so the implications of Lemma~\ref{pg:lem:cone} hold for $d_{G_*}$. For $s\in\R$ let $\gamma_s(\epsilon )=\gamma(\epsilon s)$ if $\epsilon |s|\le\sigma$ and $\gamma_s(\epsilon )=o$ otherwise, and for $x=(x_1,x_2)\in H$ let $\Gamma x(\epsilon )=m(\gamma(\epsilon x_1),A,\epsilon x_2)$ if $\epsilon |x_1|\le\sigma$ and $\epsilon x_2\le1$, and $\Gamma x(\epsilon )=o$ otherwise. For small $\epsilon $,
\begin{equation}\label{mn:eq:Gam2}
 d(\gamma(\epsilon x_1),\Gamma x(\epsilon ))=\epsilon x_2L(\epsilon x_1),\qquad d(\Gamma x(\epsilon ),A)=(1-\epsilon x_2)L(\epsilon x_1),
\end{equation}
and $\gamma_s,\Gamma x\in\mathcal Z$, since $d(o,\gamma(\epsilon s))=\epsilon |s|$ and $d(o,\Gamma x(\epsilon ))\le \epsilon |x_1|+\epsilon x_2(h+\epsilon |x_1|)$. Put $w(x,y)=d_*(\Gamma x,\Gamma y)$ $(x,y\in H)$.

\begin{lemma}\label{mn:lem:cone2}
In this setting:
\begin{enumerate}
\item[(a)] for $x,y\in H$ and $r\in[0,1]$, $\Gamma((1-r)x+ry)$ is an $r$-division point of $(\Gamma x,\Gamma y)$ for $d_*$;
\item[(b)] there is a valuation norm $\mathsf N$ on $\R^2$ with $w(x,y)=\mathsf N(x-y)$ $(x,y\in H)$ and
\[
 \mathsf N(1,0)=1,\qquad\mathsf N(0,1)=h,\qquad\mathsf N(s,t)\ge|\beta s-ht|\quad((s,t)\in\R^2).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Claim.} Let $s\in\R$, $t\ge0$, $z\in\mathcal Z$ and $g_1,g_2:(0,1)\to\R$ with $g_1(\epsilon ),g_2(\epsilon )\to th$ $(\epsilon \downarrow0)$, such that for small $\epsilon $
\[
 d(\gamma(\epsilon s),z(\epsilon ))\le \epsilon \,g_1(\epsilon ),\qquad d(z(\epsilon ),A)\le L(\epsilon s)-\epsilon \,g_2(\epsilon ).
\]
Put $\hat z(\epsilon )=m(z(\epsilon ),A,\epsilon t)$ for small $\epsilon $ ($\hat z(\epsilon )=o$ otherwise). Then $\hat z\in\mathcal Z$ and $z$ is a $\frac12$-division point of $(\gamma_s,\hat z)$ for $d_*$. Indeed $d(z(\epsilon ),\hat z(\epsilon ))=\epsilon t\,d(z(\epsilon ),A)\le \epsilon \,t(L(\epsilon s)-\epsilon g_2(\epsilon ))$ and $t(L(\epsilon s)-\epsilon g_2(\epsilon ))\to th$, so $\hat z\in\mathcal Z$ and $d_*(z,\hat z)\le th$ (Lemma~\ref{pg:lem:cone}); $d_*(\gamma_s,z)\le th$; and
\[
 \begin{gathered}
 d(\gamma(\epsilon s),\hat z(\epsilon ))\ge L(\epsilon s)-(1-\epsilon t)\,d(z(\epsilon ),A)\ge \epsilon \bigl(tL(\epsilon s)+(1-\epsilon t)g_2(\epsilon )\bigr),\\
 tL(\epsilon s)+(1-\epsilon t)g_2(\epsilon )\to2th,
 \end{gathered}
\]
so $d_*(\gamma_s,\hat z)\ge2th\ge d_*(\gamma_s,z)+d_*(z,\hat z)\ge d_*(\gamma_s,\hat z)$, and
\[
 d_*(\gamma_s,z)=d_*(z,\hat z)=th=\frac12d_*(\gamma_s,\hat z).
\]

(a) Let
\[
 v=(1-r)x+ry,\qquad u(\epsilon )=m(\Gamma x(\epsilon ),\Gamma y(\epsilon ),r).
\]
Since $\gamma(\epsilon v_1)$ is an $r$-division point of $(\gamma(\epsilon x_1),\gamma(\epsilon y_1))$ and $A$ one of $(A,A)$, Corollary~\ref{pg:cor:conv}(a) and~\eqref{mn:eq:Gam2} give for small $\epsilon $
\[
 \begin{gathered}
 d(\gamma(\epsilon v_1),u(\epsilon ))\le \epsilon \,g_1(\epsilon ),\qquad g_1(\epsilon )=(1-r)x_2L(\epsilon x_1)+ry_2L(\epsilon y_1),\\
 d(u(\epsilon ),A)\le(1-r)(1-\epsilon x_2)L(\epsilon x_1)+r(1-\epsilon y_2)L(\epsilon y_1)=L(\epsilon v_1)-\epsilon \,g_2(\epsilon ),
 \end{gathered}
\]
with $g_2(\epsilon )=g_1(\epsilon )-\epsilon ^{-1}\bigl((1-r)L(\epsilon x_1)+rL(\epsilon y_1)-L(\epsilon v_1)\bigr)$. By~\eqref{mn:eq:Lder2} for $s=x_1,y_1,v_1$,
\[
 (1-r)L(\epsilon x_1)+rL(\epsilon y_1)-L(\epsilon v_1)=o(\epsilon ),\qquad g_1(\epsilon ),\ g_2(\epsilon )\to v_2h .
\]
So $u\in\mathcal Z$ (last assertion of Lemma~\ref{pg:lem:cone}), and the Claim applies to $(u,v_1,v_2)$ and, by~\eqref{mn:eq:Gam2} with $g_1=g_2=v_2L(\epsilon v_1)$, to $(\Gamma v,v_1,v_2)$. As $u$, $\Gamma v$ are $\frac12$-division points of $(\gamma_{v_1},\hat u)$, $(\gamma_{v_1},\widehat{\Gamma v})$, Corollary~\ref{pg:cor:conv}(a) for $G_*$ gives $d_*(u,\Gamma v)\le\frac12d_*(\hat u,\widehat{\Gamma v})$.

As $\hat u(\epsilon )$, $\widehat{\Gamma v}(\epsilon )$ are $\epsilon v_2$-division points of $(u(\epsilon ),A)$, $(\Gamma v(\epsilon ),A)$, Corollary~\ref{pg:cor:conv}(a) for $G$ gives $d(\hat u(\epsilon ),\widehat{\Gamma v}(\epsilon ))\le d(u(\epsilon ),\Gamma v(\epsilon ))$, so $d_*(\hat u,\widehat{\Gamma v})\le d_*(u,\Gamma v)$ (limit along $\mathcal V$).

Hence $d_*(u,\Gamma v)=0$. Since $u(\epsilon )$ is an $r$-division point of $(\Gamma x(\epsilon ),\Gamma y(\epsilon ))$ for small $\epsilon $, Lemma~\ref{pg:lem:cone} gives $d_*(\Gamma x,u)=r\,w(x,y)$ and $d_*(u,\Gamma y)=(1-r)\,w(x,y)$; with $d_*(u,\Gamma v)=0$ this is (a).

\emph{Vertical and horizontal distances.} For $s,s'\in\R$ and $t,t'\ge0$,
\begin{equation}\label{mn:eq:VH}
 w((s,t),(s,t'))=h|t-t'|,\qquad w((s,t),(s',t))\le|s-s'|=w((s,0),(s',0)).
\end{equation}
Indeed, by~\eqref{mn:eq:Gam2}, $d(\gamma(\epsilon s),\Gamma(s,0)(\epsilon ))=0$ and $d(\Gamma(s,0)(\epsilon ),\Gamma(s,t')(\epsilon ))=\epsilon t'L(\epsilon s)$, so $w((s,0),(s,t'))=t'h$; for $0\le t\le t'$, $t'>0$, (a) with $(s,t)=(1-\frac t{t'})(s,0)+\frac t{t'}(s,t')$ gives $w((s,t),(s,t'))=(t'-t)h$. Next, $\Gamma(s,t)(\epsilon )$, $\Gamma(s',t)(\epsilon )$ are $\epsilon t$-division points of $(\gamma(\epsilon s),A)$, $(\gamma(\epsilon s'),A)$, so $d(\Gamma(s,t)(\epsilon ),\Gamma(s',t)(\epsilon ))\le(1-\epsilon t)\epsilon |s-s'|$ by Corollary~\ref{pg:cor:conv}(a), and $d(\Gamma(s,0)(\epsilon ),\Gamma(s',0)(\epsilon ))=d(\gamma(\epsilon s),\gamma(\epsilon s'))=\epsilon |s-s'|$. By~\eqref{mn:eq:VH} and the triangle inequality through $(y_1,x_2)$,
\begin{equation}\label{mn:eq:wb2}
 w(x,y)\le|x_1-y_1|+h|x_2-y_2|\qquad(x,y\in H).
\end{equation}

\emph{Horizontal translation.} Let $x,y\in H$ and $\phi(\theta)=w(x+\theta e_1,y+\theta e_1)$ $(\theta\in\R)$. For $\theta=(1-r)\theta_1+r\theta_2$, $r\in[0,1]$, (a) shows that $\Gamma(x+\theta e_1)$, $\Gamma(y+\theta e_1)$ are $r$-division points of $(\Gamma(x+\theta_1e_1),\Gamma(x+\theta_2e_1))$, $(\Gamma(y+\theta_1e_1),\Gamma(y+\theta_2e_1))$, so Corollary~\ref{pg:cor:conv}(a) for $G_*$ gives $\phi(\theta)\le(1-r)\phi(\theta_1)+r\phi(\theta_2)$.

By~\eqref{mn:eq:wb2}, $0\le\phi\le B:=|x_1-y_1|+h|x_2-y_2|$. For $\theta,\theta'\in\R$ and $0<\lambda\le1$, $\theta=(1-\lambda)\theta'+\lambda\bigl(\theta'+\lambda^{-1}(\theta-\theta')\bigr)$ gives $\phi(\theta)\le(1-\lambda)\phi(\theta')+\lambda B$; $\lambda\to0$ gives $\phi(\theta)\le\phi(\theta')$. Hence
\begin{equation}\label{mn:eq:hor}
 w(x+\theta e_1,y+\theta e_1)=w(x,y)\qquad(x,y\in H,\ \theta\in\R).
\end{equation}

\emph{General translation.} For $\delta\in\R\times[0,\infty)$ put $\mathsf N(\delta)=w(0,\delta)$. We show $w(x,x+\delta)=\mathsf N(\delta)$ for $x\in H$. Let $\delta_2>0$ and $x_0=x-\mu_0\delta$, $\mu_0=x_2/\delta_2\ge0$, so that $x_0\in\R\times\{0\}$ and $x_0+\mu\delta\in H$ $(\mu\ge0)$. For $0\le\mu\le\mu'$, $\mu'>0$, (a) with $r=\mu/\mu'$ gives
\[
 w(x_0,x_0+\mu\delta)=\tfrac\mu{\mu'}\,w(x_0,x_0+\mu'\delta),\qquad w(x_0+\mu\delta,x_0+\mu'\delta)=\bigl(1-\tfrac\mu{\mu'}\bigr)w(x_0,x_0+\mu'\delta);
\]
the first identity gives $w(x_0,x_0+\mu\delta)=\mu\,w(x_0,x_0+\delta)$ $(\mu\ge0)$, and then the second gives
\[
 w(x_0+\mu\delta,x_0+\mu'\delta)=(\mu'-\mu)\,w(x_0,x_0+\delta).
\]
With $\mu=\mu_0$, $\mu'=\mu_0+1$ and~\eqref{mn:eq:hor},
\[
 w(x,x+\delta)=w(x_0,x_0+\delta)=w(0,\delta)=\mathsf N(\delta).
\]
Let $\delta_2=0$. By~\eqref{mn:eq:hor}, $w(x,x+\delta)$ depends only on $x_2$, and by~\eqref{mn:eq:VH} and the case just treated, for $\eta>0$,
\[
 |w(x,x+\delta)-\mathsf N(\delta+\eta e_2)|=|w(x,x+\delta)-w(x,x+\delta+\eta e_2)|\le w(x+\delta,x+\delta+\eta e_2)=\eta h,
\]
so $w(x,x+\delta)=\lim_{\eta\downarrow0}\mathsf N(\delta+\eta e_2)$ does not depend on $x$, and equals $\mathsf N(\delta)$ ($x=0$). In particular, for $\delta_2=0$,
\[
 \mathsf N(-\delta)=w(\delta,\delta-\delta)=w(\delta,0)=\mathsf N(\delta).
\]
Put $\mathsf N(\delta)=\mathsf N(-\delta)$ for $\delta_2<0$. Then $\mathsf N$ is even and, by the symmetry of $w$,
\[
 w(x,y)=\mathsf N(y-x)=\mathsf N(x-y)\qquad(x,y\in H).
\]

(b) For a finite set $Y_0\subset\R^2$ choose $t_0\ge0$ with $Y_0+t_0e_2\subset H$; then $\mathsf N(u-v)=d_{G_*}\bigl(\Gamma(u+t_0e_2),\Gamma(v+t_0e_2)\bigr)$ for $u,v\in Y_0$, so $(u,v)\mapsto\mathsf N(u-v)$ is of valuation type (Definition~\ref{pg:def:vt} with $F=G_*$ and $s=1$).

For $\delta_2\ge0$ and $t\in[0,1]$, (a) with $x=0$, $y=\delta$ gives $\mathsf N(t\delta)=w(0,t\delta)=t\,w(0,\delta)=t\,\mathsf N(\delta)$; for $t>1$ apply this to $t^{-1}$ and $t\delta$, and for $\delta_2<0$ use evenness.

So $\mathsf N$ is a valuation norm. By~\eqref{mn:eq:VH}, $\mathsf N(1,0)=w(0,e_1)=1$ and $\mathsf N(0,1)=w(0,e_2)=h$. Finally let $x,y\in H$. By~\eqref{mn:eq:Gam2} and~\eqref{mn:eq:Lder2},
\[
 d(\Gamma x(\epsilon ),A)=(1-\epsilon x_2)L(\epsilon x_1)=h+\epsilon (\beta x_1-hx_2)+o(\epsilon ),
\]
and the same for $y$, so
\[
 d(\Gamma x(\epsilon ),\Gamma y(\epsilon ))\ge|d(\Gamma x(\epsilon ),A)-d(\Gamma y(\epsilon ),A)|=\epsilon \bigl(|\beta(x_1-y_1)-h(x_2-y_2)|+o(1)\bigr),
\]
and Lemma~\ref{pg:lem:cone} gives
\[
 \mathsf N(x-y)=w(x,y)\ge|\beta(x_1-y_1)-h(x_2-y_2)|.
\]
Every $(s,t)\in\R^2$ has the form $x-y$ with $x,y\in H$.
\end{proof}

\begin{lemma}\label{mn:lem:quadform}
Let $\mathsf N$ be a valuation norm on $\R^2$ and $\beta,h\in\R$ with $\mathsf N(1,0)=1$, $\mathsf N(0,1)=h$ and $\mathsf N(s,t)\ge|\beta s-ht|$ $((s,t)\in\R^2)$. Then
\[
 \mathsf N(s,t)^2=(s-\beta ht)^2+h^2(1-\beta^2)t^2\qquad((s,t)\in\R^2).
\]
\end{lemma}

\begin{proof}
Let $B(u,v)=\frac14\bigl(\mathsf N(u+v)^2-\mathsf N(u-v)^2\bigr)$. Theorem~\ref{pg:thm:para} for the pairs $(x+v,y)$ and $(x-v,y)$ gives
\[
 \begin{gathered}
 \mathsf N(x+y+v)^2+\mathsf N(x-y+v)^2=2\mathsf N(x+v)^2+2\mathsf N(y)^2,\\
 \mathsf N(x+y-v)^2+\mathsf N(x-y-v)^2=2\mathsf N(x-v)^2+2\mathsf N(y)^2;
 \end{gathered}
\]
subtracting, $B(x+y,v)+B(x-y,v)=2B(x,v)$. Since $\mathsf N$ is even, $B(0,v)=0$; $y=x$ gives $B(2x,v)=2B(x,v)$, and $x=\frac{u_1+u_2}2$, $y=\frac{u_1-u_2}2$ give $B(u_1,v)+B(u_2,v)=B(u_1+u_2,v)$. As $|\mathsf N(u)-\mathsf N(u')|\le\mathsf N(u-u')\le|u_1-u'_1|+|h||u_2-u'_2|$, $B(\cdot,v)$ is continuous and additive, hence linear; $B(u,v)=B(v,u)$ by evenness, and
\[
 B(u,u)=\frac14\mathsf N(2u)^2=\mathsf N(u)^2.
\]
With $b=B(e_1,e_2)$,
\[
 \mathsf N(s,t)^2=s^2+2bst+h^2t^2 .
\]
The lower bound gives $\mathsf N(s,t)^2-(\beta s-ht)^2=(1-\beta^2)s^2+2(b+\beta h)st\ge0$ for all $s,t$; with $t=1$ and $s\to0$ of the sign of $-(b+\beta h)$ we get
\[
 b=-\beta h,\qquad s^2-2\beta hst+h^2t^2=(s-\beta ht)^2+h^2(1-\beta^2)t^2.
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mn:inp:cert}]
Since $N\ge\sum_v\log|A_v|\ge0$, decreasing $\kappa$ strengthens the conclusion, so we may assume $\kappa\le1$ (for $\kappa>1$ take the $\gamma$ obtained for $\kappa=1$). Put
\[
 \gamma=10^{-8}\kappa^4,\qquad\tau=\tfrac\gamma2+4\sqrt\gamma\le5\sqrt\gamma=\tfrac{\kappa^2}{2000}\le\tfrac1{2000}.
\]
Let $\mathcal O$, $\Lambda$, $\mathrm{pos}$, $e$, $f$ be as in the statement.

\emph{Step 1 (the four points).} Let $(Q,\iota,\widetilde f)$ be a geodesic extension of $f$ with $\widetilde f$ $\mathcal O$-admissible (Theorem~\ref{pg:thm:geod}), with division map $m$. We identify $\Lambda$ with $\iota(\Lambda)$ and write $d=d_{\widetilde f}$, so $d=d_f$ on $\Lambda$. Let
\[
 a=e(1,-),\qquad b=e(1,+),\qquad q=e(2,+),\qquad q'=e(2,-),
\]
at the positions $(-8,-3)$, $(8,-3)$, $(0,5)$, $(0,-11)$.
No two of these form a pair $\{e(i,+),e(i,-)\}$ except $\{a,b\}$ and $\{q,q'\}$, so the hypothesis gives
\begin{equation}\label{mn:eq:side}
 d(a,q),\ d(b,q),\ d(a,q'),\ d(b,q')\le8\sqrt2 .
\end{equation}
Let
\[
 \ell=d(a,b),\qquad y_0=d(q,q'),\qquad \mu=m(a,b,\frac12).
\]
Theorem~\ref{pg:thm:cat} with $r=\frac12$ and~\eqref{mn:eq:side} give, for $z\in\{q,q'\}$,
\begin{equation}\label{mn:eq:mid}
 d(\mu,z)^2\le\tfrac12d(a,z)^2+\tfrac12d(b,z)^2-\tfrac14\ell^2\le128-\tfrac14\ell^2 ,
\end{equation}
and $y_0\le d(q,\mu)+d(\mu,q')$ gives $y_0^2\le4(128-\frac14\ell^2)$, i.e.
\begin{equation}\label{mn:eq:512}
 \ell^2+y_0^2\le512,\qquad\text{hence}\qquad \ell+y_0\le\bigl(2(\ell^2+y_0^2)\bigr)^{1/2}\le32 .
\end{equation}
With $\ell+y_0\ge32-\gamma$: $(\ell-y_0)^2=2(\ell^2+y_0^2)-(\ell+y_0)^2\le1024-(32-\gamma)^2\le64\gamma$, so $\ell,y_0\ge\frac12(32-\gamma-8\sqrt\gamma)=16-\tau$, and $\ell,y_0\le32-(16-\tau)$:
\begin{equation}\label{mn:eq:lens}
 |\ell-16|\le\tau,\qquad|y_0-16|\le\tau .
\end{equation}
By~\eqref{mn:eq:mid}, \eqref{mn:eq:lens}: $d(\mu,z)^2\le128-\frac14(16-\tau)^2\le64+8\tau\le(8+\frac\tau2)^2$ for $z=q,q'$, and $d(\mu,q)\ge y_0-d(\mu,q')\ge8-\frac{3\tau}2$. Thus
\begin{equation}\label{mn:eq:muq}
 |d(\mu,q)-8|\le\tfrac{3\tau}2 .
\end{equation}

\emph{Step 2 (a differentiability point).} Let $\zeta_0(s)=m(a,b,s/\ell)$ $(0\le s\le\ell)$. By the definition of division points and Corollary~\ref{pg:cor:conv}(b),
\begin{equation}\label{mn:eq:base}
 d(\zeta_0(s),\zeta_0(s'))=|s-s'|,\qquad d(a,\zeta_0(s))=s,\qquad d(\zeta_0(s),b)=\ell-s\qquad(s,s'\in[0,\ell]).
\end{equation}
Hence $\zeta_0((1-\theta)s+\theta s')$ is a $\theta$-division point of $(\zeta_0(s),\zeta_0(s'))$ $(\theta\in[0,1])$, and $q$ one of $(q,q)$, so by Corollary~\ref{pg:cor:conv}(a) the function $L_0(s)=d(\zeta_0(s),q)$ is convex on $[0,\ell]$; it is $1$-Lipschitz by~\eqref{mn:eq:base}, and $L_0(\ell/2)=d(\mu,q)$.

A convex function on an open interval has one-sided derivatives at every point, the right derivative is nondecreasing, and the two agree outside the countable set of its discontinuities.

So there is $r$ with $|r-\ell/2|<\tau$ at which $L_0$ is differentiable. Put $h=L_0(r)$ and $\sigma=\min(r,\ell-r)$. By~\eqref{mn:eq:lens}, \eqref{mn:eq:muq} and $|L_0(r)-L_0(\ell/2)|\le\tau$,
\begin{equation}\label{mn:eq:rh}
 |r-8|\le\tfrac{3\tau}2,\qquad|\ell-r-8|\le\tfrac{3\tau}2,\qquad|h-8|\le\tfrac{5\tau}2;\qquad\text{so }\sigma\ge7,\ 7\le h\le9 .
\end{equation}

\emph{Step 3 (the half-plane).} Apply Lemma~\ref{mn:lem:cone2} to $G=\widetilde f$, the curve $s\mapsto\zeta_0(r+s)$ $(|s|\le\sigma)$ in place of the curve of the setting and $A=q$; then $L(s)=L_0(r+s)$ is differentiable at $0$, $\beta=L_0'(r)$, and $h$ is as above. Let $\mathcal Z$, $\widetilde f_*=G_*$, $d_*$, $\Gamma$, $w$ and $\mathsf N$ be as there; $\widetilde f_*$ is $\mathcal O$-admissible. By Lemma~\ref{mn:lem:quadform},
\begin{equation}\label{mn:eq:Nform}
 \mathsf N(s,t)^2=(s-\beta ht)^2+h^2(1-\beta^2)t^2 .
\end{equation}
For $p\in\Lambda$ let $p^*(\epsilon )=m(o,p,\epsilon )$; then $d(o,p^*(\epsilon ))=\epsilon \,d(o,p)$, so $p^*\in\mathcal Z$. For a tensor with positions $(T;y)$ on $\Lambda$, $y^*_v(\epsilon )$ is an $\epsilon $-division point of $(o,y_v)$, so Corollary~\ref{pt:cor:conv} and (V6) give $\epsilon ^{-1}\widetilde f(T;(y_v^*(\epsilon ))_v)\le \epsilon ^{-1}\bigl((1-\epsilon )\widetilde f(T;(o)_v)+\epsilon \widetilde f(T;y)\bigr)=f(T;y)$. Taking the limit along $\mathcal V$, and then $T=\mathrm{Eq}^{\{1,2\}}_{\{0,1\}}$,
\begin{equation}\label{mn:eq:rad}
 \widetilde f_*\bigl(T;(y_v^*)_v\bigr)\le f(T;y),\qquad d_*(p^*,p'^*)\le d(p,p')\qquad(p,p'\in\Lambda).
\end{equation}
Moreover
\begin{equation}\label{mn:eq:abq}
 d_*\bigl(a^*,\Gamma(-r,0)\bigr)=0,\qquad d_*\bigl(b^*,\Gamma(\ell-r,0)\bigr)=0,\qquad q^*=\Gamma(0,1).
\end{equation}
Indeed, for small $\epsilon $, by~\eqref{mn:eq:base} both $\zeta_0((1-\epsilon )r)$ and $a^*(\epsilon )$ are $\epsilon $-division points of $(o,a)$, so $d(a^*(\epsilon ),\zeta_0((1-\epsilon )r))=0$ by Proposition~\ref{pg:prop:unique}, and $d(\zeta_0((1-\epsilon )r),\Gamma(-r,0)(\epsilon ))=0$ by~\eqref{mn:eq:Gam2}.

For $b$: by~\eqref{mn:eq:base}, $d(o,\zeta_0(r+\epsilon (\ell-r)))=\epsilon (\ell-r)$ and $d(\zeta_0(r+\epsilon (\ell-r)),b)=(1-\epsilon )(\ell-r)=(1-\epsilon )d(o,b)$, so $\zeta_0(r+\epsilon (\ell-r))$ and $b^*(\epsilon )$ are $\epsilon $-division points of $(o,b)$, $d(b^*(\epsilon ),\zeta_0(r+\epsilon (\ell-r)))=0$ by Proposition~\ref{pg:prop:unique}, and $d(\zeta_0(r+\epsilon (\ell-r)),\Gamma(\ell-r,0)(\epsilon ))=0$ by~\eqref{mn:eq:Gam2}, as $\zeta_0(r+\epsilon (\ell-r))$ is the point of parameter $\epsilon (\ell-r)$ of the curve $s\mapsto\zeta_0(r+s)$; and
\[
 q^*(\epsilon )=m(\zeta_0(r),q,\epsilon )=\Gamma(0,1)(\epsilon ).
\]

\emph{Step 4 (the triangle).} By Lemma~\ref{mn:lem:cone2}(b), \eqref{mn:eq:abq}, \eqref{mn:eq:rad} and~\eqref{mn:eq:side},
\[
 \mathsf N(-r,-1)=w\bigl((-r,0),(0,1)\bigr)=d_*(a^*,q^*)\le d(a,q)\le8\sqrt2,\qquad\mathsf N(\ell-r,-1)=d_*(b^*,q^*)\le8\sqrt2 .
\]
By~\eqref{mn:eq:Nform} this is $r^2-2\beta hr+h^2\le128$ and $(\ell-r)^2+2\beta h(\ell-r)+h^2\le128$. By~\eqref{mn:eq:rh}, $r^2,(\ell-r)^2\ge(8-\frac{3\tau}2)^2\ge64-24\tau$, $h^2\ge64-40\tau$ and $hr,h(\ell-r)\ge36$, so $-2\beta hr\le64\tau$ and $2\beta h(\ell-r)\le64\tau$:
\begin{equation}\label{mn:eq:beta}
 |\beta|\le\tfrac{32}{36}\tau\le\tau .
\end{equation}
Let $\Phi(s,t)=(s-\beta ht,\ h\sqrt{1-\beta^2}\,t)$, a linear bijection of $\R^2$ with $\Phi(H)=H$ and $|\Phi(u)|=\mathsf N(u)$ by~\eqref{mn:eq:Nform}. Then $\iota_*=\Gamma\circ\Phi^{-1}:H\to\mathcal Z$ satisfies
\[
 d_*(\iota_*z,\iota_*z')=\mathsf N\bigl(\Phi^{-1}(z-z')\bigr)=|z-z'|\qquad(z,z'\in H).
\]
Let
\[
 \begin{gathered}
 \hat a=\Phi(-r,0)=(-r,0),\qquad \hat b=\Phi(\ell-r,0)=(\ell-r,0),\\
 \hat q=\Phi(0,1)=(-\beta h,h\sqrt{1-\beta^2}),\qquad \bar a=(-8,0),\\
 \bar b=(8,0),\qquad \bar q=(0,8).
 \end{gathered}
\]
By~\eqref{mn:eq:abq}, $\iota_*\hat a$, $\iota_*\hat b$, $\iota_*\hat q$ are at $d_*$-distance $0$ from $a^*$, $b^*$, $q^*$. By~\eqref{mn:eq:rh}, \eqref{mn:eq:beta} and $1-\sqrt{1-\beta^2}\le\beta^2$,
\[
 |\hat a-\bar a|,\ |\hat b-\bar b|\le\tfrac{3\tau}2,\qquad|\hat q-\bar q|\le|\beta|h+|h-8|+h\beta^2\le9\tau+\tfrac{5\tau}2+9\tau^2\le12\tau ;
\]
put $\varrho=\max(|\hat a-\bar a|,|\hat b-\bar b|,|\hat q-\bar q|)\le12\tau$.

\emph{Step 5 (the other points).} Let $c=-c_*=(0,3)$, $p\in\Lambda$ with $|\mathrm{pos}(p)|\le1$, and $\omega=\mathrm{pos}(p)+c$, so $\omega_2\in[2,4]$, $|\omega_1|\le1$. Put
\[
 \lambda_q=\tfrac{\omega_2}8,\qquad\lambda_a=\tfrac12\bigl(1-\lambda_q-\tfrac{\omega_1}8\bigr),\qquad\lambda_b=\tfrac12\bigl(1-\lambda_q+\tfrac{\omega_1}8\bigr);
\]
then $\lambda_a,\lambda_b\ge\frac3{16}$, $\lambda_q\ge\frac14$, $\lambda_a+\lambda_b+\lambda_q=1$ and $\lambda_a\bar a+\lambda_b\bar b+\lambda_q\bar q=\omega$. Let $\omega'=\sum_{k}\lambda_k\hat k\in H$ (here and below $k$ runs over $a,b,q$); then $|\omega-\omega'|\le\varrho$.

The function $\varphi(z)=d_*(p^*,\iota_*z)^2-|z|^2$ is convex on $H$: for $z_1,z_2\in H$ and $r'\in[0,1]$, $\iota_*((1-r')z_1+r'z_2)$ is an $r'$-division point of $(\iota_*z_1,\iota_*z_2)$, and Theorem~\ref{pg:thm:cat} for $\widetilde f_*$ together with
\[
 |(1-r')z_1+r'z_2|^2=(1-r')|z_1|^2+r'|z_2|^2-r'(1-r')|z_1-z_2|^2
\]
gives $\varphi((1-r')z_1+r'z_2)\le(1-r')\varphi(z_1)+r'\varphi(z_2)$. Hence $\varphi(\omega')\le\sum_k\lambda_k\varphi(\hat k)$, and with $\sum_k\lambda_k|\hat k|^2-|\omega'|^2=\sum_k\lambda_k|\hat k-\omega'|^2$,
\[
 d_*(p^*,\iota_*\omega')^2\le\sum_k\lambda_k\bigl(d_*(p^*,\iota_*\hat k)^2-|\hat k-\omega'|^2\bigr).
\]
Since $|\mathrm{pos}(p)|\le1<|u_l|$, $p\notin e(V_4)$, so by~\eqref{mn:eq:abq}, \eqref{mn:eq:rad} and the hypothesis, $d_*(p^*,\iota_*\hat k)=d_*(p^*,k^*)\le d(p,k)\le|\mathrm{pos}(p)-\mathrm{pos}(k)|=|\omega-\bar k|=:X_k$; and
\[
 |\hat k-\omega'|\ge X_k-|\hat k-\bar k|-|\omega'-\omega|\ge X_k-2\varrho.
\]
As $X^2-\max(X-2\varrho,0)^2\le4\varrho X$ $(X\ge0)$ and $X_k\le|c-\bar k|+1\le\sqrt{73}+1<10$,
\[
 d_*(p^*,\iota_*\omega')^2\le40\varrho,\qquad d_*(p^*,\iota_*\omega)\le\sqrt{40\varrho}+\varrho\le\sqrt{480\tau}+12\tau\le\kappa,
\]
the last since $\tau\le\kappa^2/2000$ and $\kappa\le1$: $\sqrt{480\tau}\le\kappa\sqrt{0.24}<\frac\kappa2$ and $12\tau<\frac\kappa2$.

\emph{Step 6 (the flat).} Lemma~\ref{mn:lem:homog} for the $\mathcal O$-admissible tensor valuation $\widetilde f_*$ on $\mathcal Z$, the convex set $H$, its interior point $c$ and $\iota_*$ gives an $\mathcal O$-admissible homogeneous flat $G$ with $G(T;y')\le\widetilde f_*(T;\iota_*\circ(c+y'))$ whenever $c+y'_v\in H$ $(v\in V)$.

Let $(T;y)$ be a tensor with positions on $\Lambda$ with $|\mathrm{pos}(y_v)|\le1$, and $A_v$, $N$ as in the statement. Then $c+\mathrm{pos}(y_v)\in H$. Since $G$ and $\widetilde f_*$ take the same values on $T$ and on its restriction $T|_A$ to $\prod_vA_v$ (Lemma~\ref{pt:lem:basic}(b), as in Step~B of the proof of Proposition~\ref{mn:prop:liou}), Lemma~\ref{pt:lem:move} applied to $T|_A$, Step~5 and~\eqref{mn:eq:rad} give
\[
 G(T;\mathrm{pos}\circ y)\le\widetilde f_*\bigl(T;(\iota_*(c+\mathrm{pos}(y_v)))_v\bigr)\le\widetilde f_*\bigl(T;(y_v^*)_v\bigr)+\kappa\sum_v\log|A_v|\le f(T;y)+\kappa N.\qedhere
\]
\end{proof}


\subsection{Half of a product of two diagonals}\label{hf:sss:half}
We prove Proposition~\ref{mn:inp:half} of \S\ref{mn:sss:min} (Proposition~\ref{hf:prop:unit} and the proof at the end of this subsection). After a rescaling, half of $R_Q$ at the four unit positions $\pm e_i$ is compared with a product $S$ of diagonals along the boundary of a square: if $D$ approximates $\frac12R_Q$ modulo one, then $S\trianglelefteq T_1^{\otimes(2m+1)}\otimes T_2^{\otimes\beta}$ for a direct sum $T_1$ of translates of $D$ and a direct sum $T_2$ of diagonals (Proposition~\ref{hf:prop:cross}), and the values of a flat on both sides give the inequality.

The comparison is obtained from a grid of cells, each carrying a copy of $R_Q$ (an all-$R_Q$ grid propagates letters along lines and gives $S$), by expanding $R_Q=L_0+L_1+L_2$ and discarding the terms with many factors $L_2$ (divisible by a large power of $2$) or $L_1$ (small). The remaining terms are bounded for every tensor valuation (Proposition~\ref{hf:prop:cell}), by a rigidity property of the large square (Lemma~\ref{hf:lem:sq}) and a summation over a refined grid (Lemma~\ref{hf:lem:ref}); a linear form of the separation Theorem~\ref{pc:thm:sep} (Lemma~\ref{hf:lem:linsep}) turns these bounds into representations by bounded integral matrices (Lemma~\ref{hf:lem:words}).

We use \S\S\ref{pt:sss:tensor}--\ref{pt:sss:flat}, \S\S\ref{pg:sss:div}, \ref{pg:sss:cat} and \S\ref{pc:sss:calc}. In \cite{abcQ} this is \S\S34.2--35.3.

\emph{Conventions.} For $l=(i,\pm)\in V_4$ put $\vec l=\pm e_i\in\R^2$; so $u_l=c_*+8\vec l$ in the notation of \S\ref{mn:sss:min}, and $\vec{\cdot}:V_4\to\R^2$ is a position map. For a finite set $Q$ with $w=|Q|\ge2$ we write $\ell=\log w$ and $R=R_Q$. For a tensor $T$ let $\|T\|_1=\sum_z|T(z)|$. Tensors on a finite set $\Lambda\subset\R^2$ of legs are positioned by the inclusion $\Lambda\subset\R^2$, written $\mathrm{id}$, when $\Lambda$ is regarded as a set of positions; $D_J=\mathrm{Eq}^V_{[J]}$ as in \S\ref{pc:sss:calc}, and $\mathfrak A_n(S,T;\eta,C,A)$, $\mathfrak A_n^\circ(S,T;\eta,C)$ are as in~\eqref{pc:eq:A}.

A matrix is a \emph{selection matrix} if its entries are $0$ or $1$ and every covector has exactly one entry $1$; for selection matrices $A_v$ the map $Y\mapsto(\otimes_vA_v)Y$ maps integral tensors to integral tensors and does not increase $\max_z|Y(z)|$, and $A_vA'_v$ has the entries of $A'_v$ in permuted and repeated positions.

\paragraph*{Comparison with bounded integral matrices.}

\begin{lemma}\label{hf:lem:relaxU}
Let $S,T$ be integral tensors on a finite nonempty set of legs $V$. Suppose that for all $\eta>0$ and $C\ge1$ there are $A\ge0$ and $n_1\in\N$ with $\mathfrak A_n(S,T;\eta,C,A)$ for all $n\ge n_1$. Then $S\trianglelefteq T$.
\end{lemma}

\begin{proof}
Let $\eta>0$. For $C\ge1$ let $A_C$, $n_1(C)$ be as assumed for $(\eta/2,C+1)$, and $n_0(C)=\max\bigl(n_1(C),\lceil C\rceil,n_1'(C),1\bigr)$, where $n_1'(C)=n_1(\eta,A_C,|V|,H_T)$ is the number of Lemma~\ref{pc:lem:relax}(a). For $n\ge n_0(C)$, $\mathfrak A_n(S,T;\eta/2,C+1,A_C)$ holds, hence $\mathfrak A_n^\circ(S,T;\eta,C)$ by Lemma~\ref{pc:lem:relax}(a). Every function belongs to $\mathcal O_{\rm univ}^{\le}$, so~\eqref{pc:eq:defO} gives $S\trianglelefteq T$.
\end{proof}

\begin{lemma}[Linear separation]\label{hf:lem:linsep}
Let $\Lambda$ be a finite nonempty set and $U,V$ tensors on the legs $\Lambda$ with $V\ne0$ and $F(U;\mathrm{id})\le F(V;\mathrm{id})$ for every tensor valuation $F$ on $\Lambda$. Then for every $\xi>0$ there are $l\ge1$, $J\le e^{\xi l}$ and rational matrices $A_{a,p}$ $(a<J,\ p\in\Lambda)$ with $U^{\otimes l}=\sum_{a<J}(\otimes_pA_{a,p})V^{\otimes l}$.
\end{lemma}

\begin{proof}
We use $\Lambda$-tensors and the functions on them of \S\ref{pt:sss:avg}, applied to arbitrary tensors on the legs $\Lambda$ through $\simeq$-equivalent $\Lambda$-tensors. For a nonzero $\Lambda$-tensor $B$ and a $\Lambda$-tensor $W$ let $\nu_B(W)=\min\{J\ge0:W\preceq D_J\otimes B\}$.

If $W$ has $k$ nonzero entries $W(x^1),\dots,W(x^k)$ and $B(e)\ne0$, then $W=(\otimes_pM_p)(D_k\otimes B)$ with $M_p(x_p,(j,b))=\mathbf 1[x_p=x^j_p]\mathbf 1[b=e_p]$, multiplied by $W(x^j)/B(e)$ at one fixed leg; so $\nu_B(W)\le k<\infty$. Moreover:
(i) $\nu_B(W)=0$ iff $W=0$ ($D_0\otimes B=0$);
(ii) $W\preceq W'$ implies $\nu_B(W)\le\nu_B(W')$, and $\nu_B(cW)=\nu_B(W)$ for $c\in\Q^\times$;
(iii) $\nu_B(W+W')\le\nu_B(W)+\nu_B(W')$ for $W,W'$ with the same alphabet: if $W=(\otimes_pA_p)(D_J\otimes B)$ and $W'=(\otimes_pA'_p)(D_{J'}\otimes B)$, then $W+W'=(\otimes_p[A_p\,|\,A'_p])\bigl((D_J\otimes B)\oplus(D_{J'}\otimes B)\bigr)$, and $(D_J\otimes B)\oplus(D_{J'}\otimes B)\simeq D_{J+J'}\otimes B$;
(iv) $\nu_{B\otimes Y}(W\otimes Y)\le\nu_B(W)$ for $Y\ne0$ (tensor the matrices with identity matrices).
If $U=0$ take $l=1$, $J=0$. Let $U\ne0$ and suppose that the claim fails for some $\xi>0$: $\nu_{V^{\otimes l}}(U^{\otimes l})>e^{\xi l}$ for all $l\ge1$. Put $\lambda=e^\xi$ and $p_l(W)=\lambda^{-l}\nu_{V^{\otimes l}}(U^{\otimes l}\otimes W)$ $(l\ge0$; $U^{\otimes0}=V^{\otimes0}=\mathbf 1)$.

By (i)--(iii), each $p_l$ is subadditive-monotone (Definition~\ref{pt:def:mult}); $p_0(\mathbf 1)=1$ and $p_l(\mathbf 1)\ge1$ $(l\ge1)$; and by (iv) with $Y=V$ (after reordering factors, which gives $\simeq$-equivalent tensors)
\[
 \lambda\,p_{l+1}(V\otimes W)=\lambda^{-l}\nu_{V^{\otimes l}\otimes V}(U^{\otimes l}\otimes U\otimes W\otimes V)\le p_l(U\otimes W).
\]
Let $f_M=\sum_{l\le M}p_l/\sum_{l\le M}p_l(\mathbf 1)$. Then $0\le f_M(W)\le c(W)$ (\S\ref{pt:sss:avg}), $f_M(\mathbf 1)=1$, and, since the denominator is at least $M+1$,
\[
 \lambda f_M(V\otimes W)\le f_M(U\otimes W)+\lambda p_0(V\otimes W)/(M+1).
\]
By Tychonoff's theorem the $f_M$ have an accumulation point $f$ in $\prod_W[0,c(W)]$; it is subadditive-monotone with $f(\mathbf 1)=1$ and $\lambda f(V\otimes W)\le f(U\otimes W)$ for all $W$. Lemma~\ref{pt:lem:select} with $\mathcal R=\{(\lambda,V,1,U)\}$ gives a multiplicative $\varphi$ with $\lambda\varphi(V)\le\varphi(U)$.

By Lemma~\ref{pt:lem:expnorm}(b), $F_\varphi$ is a tensor valuation on $\Lambda$, and $F_\varphi(U;\mathrm{id})=\log\varphi(U)\ge\xi+\log\varphi(V)>F_\varphi(V;\mathrm{id})$ ($\varphi(V)\ge1$ as $V\ne0$), contrary to the hypothesis. Hence $U^{\otimes l}\preceq D_J\otimes V^{\otimes l}$ for some $l\ge1$, $J\le e^{\xi l}$; splitting the columns of the matrices by the letter $a<J$ of the diagonal gives the claim.
\end{proof}

\begin{lemma}[Products of a finite family]\label{hf:lem:words}
Let $\Lambda$ be a finite nonempty set, $U_1,U_2$ nonzero integral tensors on the legs $\Lambda$, and $B_\iota$ $(\iota\in I$, $I$ finite$)$ tensors on the legs $\Lambda$ with $a_\iota,b_\iota\ge0$ and
\[
 F(B_\iota;\mathrm{id})\le a_\iota F(U_1;\mathrm{id})+b_\iota F(U_2;\mathrm{id})\qquad(\iota\in I)
\]
for every tensor valuation $F$ on $\Lambda$. There are $C_1,C_2\ge1$ such that for all $j\ge1$, $\iota_1,\dots,\iota_j\in I$ and integers $\alpha\ge j+\sum_\nu a_{\iota_\nu}$, $\alpha'\ge j+\sum_\nu b_{\iota_\nu}$
\[
 \bigotimes_{\nu=1}^jB_{\iota_\nu}=\sum_{t<J}c_t\,(\otimes_pA_{t,p})\bigl(U_1^{\otimes\alpha}\otimes U_2^{\otimes\alpha'}\bigr),\qquad J\le C_2e^{j/2},
\]
with $c_t\in\Q$ and integral matrices $A_{t,p}$ whose entries have absolute value at most $e^{C_1j}$.
\end{lemma}

\begin{proof}
If some $B_{\iota_\nu}=0$, take $J=0$; let $I_0=\{\iota:B_\iota\ne0\}$. For $\iota\in I_0$ put $A_\iota=\lceil a_\iota\rceil$, $A'_\iota=\lceil b_\iota\rceil$ and $V_\iota=U_1^{\otimes A_\iota}\otimes U_2^{\otimes A'_\iota}\ne0$.

By Lemma~\ref{pt:lem:basic}(a),(c), $F(B_\iota;\mathrm{id})\le A_\iota F(U_1;\mathrm{id})+A'_\iota F(U_2;\mathrm{id})=F(V_\iota;\mathrm{id})$, so Lemma~\ref{hf:lem:linsep} with $\xi=\frac12$ gives $l_\iota\ge1$ and $B_\iota^{\otimes l_\iota}=\sum_{a<J_\iota}(\otimes_pA^\iota_{a,p})V_\iota^{\otimes l_\iota}$ with $J_\iota\le e^{l_\iota/2}$; write $A^\iota_{a,p}=c^\iota_{a,p}\widetilde A^\iota_{a,p}$ with $c^\iota_{a,p}\in\Q$ and $\widetilde A^\iota_{a,p}$ integral. For $0<\varrho<l_\iota$ fix $e^\iota$ with $V_\iota(e^\iota)\ne0$; then
\[
 B_\iota^{\otimes\varrho}=\sum_{x}\frac{B_\iota^{\otimes\varrho}(x)}{V_\iota(e^\iota)^\varrho}\bigl(\otimes_pE_{x_p}\bigr)V_\iota^{\otimes\varrho},\qquad E_{x_p}(x'_p,y_p)=\mathbf 1[x'_p=x_p]\,\mathbf 1[y_p=(e^\iota_p,\dots,e^\iota_p)],
\]
a sum of at most $c_{\iota,\varrho}<\infty$ terms. Let $C_2=\prod_{\iota\in I_0}\max(1,\max_{\varrho<l_\iota}c_{\iota,\varrho})$, and let $M_0\ge1$ bound the absolute values of the entries of all $\widetilde A^\iota_{a,p}$.

Let $n_\iota=\#\{\nu:\iota_\nu=\iota\}=l_\iota k_\iota+\varrho_\iota$ with $0\le\varrho_\iota<l_\iota$. Reordering the factors (the same permutation at every leg) gives $\bigotimes_\nu B_{\iota_\nu}=(\otimes_p\Pi_p)\bigotimes_\iota\bigl((B_\iota^{\otimes l_\iota})^{\otimes k_\iota}\otimes B_\iota^{\otimes\varrho_\iota}\bigr)$ with permutation matrices $\Pi_p$.

Inserting the representations above and multiplying out, this is a sum of at most $C_2\prod_\iota e^{k_\iota l_\iota/2}\le C_2e^{j/2}$ terms $c\,(\otimes_pA_p)\bigotimes_\iota V_\iota^{\otimes n_\iota}$, $c\in\Q$, where each $A_p$ is the product of $\Pi_p$ with a Kronecker product of at most $\sum_\iota k_\iota\le j$ matrices $\widetilde A^\iota_{a,p}$ and of $0,1$-matrices.

Up to a permutation of factors,
\[
 \bigotimes_\iota V_\iota^{\otimes n_\iota}=U_1^{\otimes a'}\otimes U_2^{\otimes a''},\qquad
 a'=\sum_\nu A_{\iota_\nu}\le\alpha,\qquad a''\le\alpha'.
\]
Choose $e_i$ with $U_i(e_i)\ne0$. For $(i,b,c)=(1,a',\alpha)$ or $(2,a'',\alpha')$,
\[
 U_i^{\otimes b}(x)=U_i(e_i)^{b-c}U_i^{\otimes c}(x,\underbrace{e_i,\dots,e_i}_{c-b}).
\]
Thus each factor is the image under selection matrices multiplied by a rational scalar.

Absorbing all scalars into $c_t$ and composing with these selection matrices and with permutation matrices (which only permute and repeat entries), the entries of the resulting integral matrices are products of at most $j$ entries of the $\widetilde A^\iota_{a,p}$ and of entries $0,\pm1$, so they are at most $M_0^j=e^{C_1j}$ with $C_1=\max(1,\log M_0)$.
\end{proof}

\paragraph*{Grids.}
Let $m\ge1$, $\Lambda_m=\{-2+j/m:0\le j\le4m\}^2\subset\R^2$, $P_m=\{-1+j/m:0\le j<2m\}^2$, $t_j=-1+j/m$, and let
\[
 \begin{gathered}
 o_1=(-2,-2),\quad o_2=(2,-2),\quad o_3=(2,2),\quad o_4=(-2,2),\\ \mathcal E_m=\bigl\{\{p,p'\}\subseteq\Lambda_m:p\ne p'\bigr\}\setminus\bigl\{\{o_1,o_3\},\{o_2,o_4\}\bigr\}.\end{gathered}
\]
For $z\in P_m$ let $\iota_z:V_4\to\Lambda_m$, $\iota_z(l)=z+\vec l$. For a tensor valuation $f$ on $\Lambda_m$ put $\Delta_f=d_f(o_1,o_3)+d_f(o_2,o_4)$ and $s_f=\max_{\{p,p'\}\in\mathcal E_m}d_f(p,p')/|p-p'|$. For $Q$ as above, $D':Q^{V_4}\to\Z$ nonzero and $r,q\in\N$ let, on the legs $\Lambda_m$,
\[
 \begin{gathered}
 T_1=\bigoplus_{z\in P_m}(\iota_z)_*D',\qquad T_2=\bigoplus_{\{p,p'\}\in\mathcal E_m}\mathrm{Eq}^{\{p,p'\}}_{[n_{pp'}]},\quad n_{pp'}=\bigl\lceil e^{\ell/|p-p'|}\bigr\rceil,\\
 S=\bigotimes_{j<2m}\Bigl(\mathrm{Eq}^{\{(-1,t_j),(1,t_j)\}}_{Q^r}\otimes\mathrm{Eq}^{\{(t_j,-1),(t_j,1)\}}_{Q^r}\Bigr)\otimes\mathrm{Eq}^{\{o_1,o_3\}}_{Q^{rq}}\otimes\mathrm{Eq}^{\{o_2,o_4\}}_{Q^{rq}} .
 \end{gathered}
\]
These are nonzero integral tensors, and $S$ takes the values $0,1$.

\begin{lemma}\label{hf:lem:vals}
\begin{enumerate}
\item[(a)] For every tensor valuation $f$ on $\Lambda_m$: $f(T_1;\mathrm{id})\ge f(D';\iota_z)$ $(z\in P_m)$ and $f(T_2;\mathrm{id})\ge\ell\,s_f$.
\item[(b)] There is $c_m\ge0$ such that for every flat $F$, all $Q$, $D'$, $r$, $q$ as above,
\[
 F(S;\mathrm{id})=(8m+8\sqrt2\,q)\,r\ell,\qquad F(T_1;\mathrm{id})\le F(D';\vec\cdot)+c_m,\qquad F(T_2;\mathrm{id})\le\ell+c_m .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{pt:lem:dsum}, (V4) and~\eqref{pt:eq:diag}, $f(T_1;\mathrm{id})\ge f((\iota_z)_*D';\mathrm{id})=f(D';\iota_z)$ and $f(T_2;\mathrm{id})\ge d_f(p,p')\log n_{pp'}\ge d_f(p,p')\,\ell/|p-p'|$.
(b) All factors of $S$ are nonzero; by (V3) and~\eqref{pt:eq:diag}, $F(S;\mathrm{id})=\sum_{j<2m}(2+2)r\ell+2\cdot4\sqrt2\,rq\ell$. By Theorem~\ref{pt:thm:diag}, $g_F(\Lambda_m)=8$. By Lemma~\ref{pt:lem:flatconv} and Lemma~\ref{pt:lem:basic}(b), $F((\iota_z)_*D';\mathrm{id})=F(D';z+\vec\cdot)=F(D';\vec\cdot)\ge0$, and $\log n_{pp'}\le\ell/|p-p'|+\log2$ (as $\lceil e^x\rceil\le2e^x$ for $x\ge0$), so $F(\mathrm{Eq}^{\{p,p'\}}_{[n_{pp'}]};\mathrm{id})\le\ell+4\sqrt2\log2$.

Lemma~\ref{pt:lem:dsum} gives the claim with $c_m=8\log(4m^2)+8\log|\mathcal E_m|+4\sqrt2\log2$.
\end{proof}

Let $h\ge1$ and $g=2mh$. The \emph{cells} are $s=(s_1,s_2)\in[g]^2$, with centre and coarse corner
\[
 z_s=\Bigl(-1+\frac{2s_1+1}g,\ -1+\frac{2s_2+1}g\Bigr),\qquad a_s=\Bigl(-1+\frac{\lfloor s_1/h\rfloor}m,\ -1+\frac{\lfloor s_2/h\rfloor}m\Bigr)\in P_m ;
\]
so $z_s-a_s\in(0,\frac1m)^2$. The \emph{side} $(s,l)$ $(l\in V_4)$ has the midpoint $z_s+\vec l/g$. The midpoints form the set $\mathfrak E_g$ of \emph{edges}; an edge is the midpoint of two sides ($(s,l)$ and $(s+\vec l,\bar l)$, $\bar l$ the opposite of $l$) or, if it lies on the boundary of $[-1,1]^2$, of one side. Let $\mathfrak E_g^\partial$ be the $4g$ boundary edges, $\mathfrak E_g^\circ$ the others, and $[s,l]\in\mathfrak E_g$ the midpoint of $(s,l)$.

A boundary edge $e=[s,l]$ gets the position $y_e\in\Lambda_m$: $y_e=(\pm1,a_{s,2})$ if $\vec l=\pm e_1$, $y_e=(a_{s,1},\pm1)$ if $\vec l=\pm e_2$. Then $|e-y_e|<\frac1m$.

For a finite set $X$ and tensors $B_s:X^{V_4}\to\Q$ $(s\in[g]^2)$ the \emph{contraction} is
\[
 \Gamma\bigl((B_s)_s\bigr)(x)=\sum_{y\in X^{\mathfrak E^\circ_g}}\ \prod_{s\in[g]^2}B_s\Bigl(\bigl((x\sqcup y)([s,l])\bigr)_{l\in V_4}\Bigr)\qquad\bigl(x\in X^{\mathfrak E^\partial_g}\bigr),
\]
a tensor on the legs $\mathfrak E^\partial_g$; it is multilinear in $(B_s)_s$. For $L=(L_0,L_1,L_2)$, $L_c:Q^{V_4}\to\Q$, $k\ge1$ and $\tau=(\tau_0,\tau_1,\tau_2)\in\N^3$ with $\tau_0+\tau_1+\tau_2=k$ put
\[
 L^{[\tau]}=\sum_{\omega}\ \bigotimes_{\nu<k}L_{\omega_\nu}:(Q^k)^{V_4}\to\Q,
\]
the sum over $\omega\in\{0,1,2\}^k$ with $\#\omega^{-1}(c)=\tau_c$ $(c=0,1,2)$. For a family $\tau=(\tau_s)_{s\in[g]^2}$ of such triples and $q\in\N$ let $\mathbf B=\mathbf B_{h,k,q}(L;\tau)$ be the tensor on the legs $\Lambda_m$
\[
 \mathbf B=y_*\Gamma\bigl((L^{[\tau_s]})_s\bigr)\otimes\mathrm{Eq}^{\{o_1,o_3\}}_{Q^{hkq}}\otimes\mathrm{Eq}^{\{o_2,o_4\}}_{Q^{hkq}} .
\]

\begin{lemma}\label{hf:lem:net}
Let $X$ be a finite set and $B_s:X^{V_4}\to\Q$ $(s\in[g]^2)$.
\begin{enumerate}
\item[(a)] For a tensor valuation $G$ on a set $P'$ and $\pi:\mathfrak E_g\to P'$,\\ $G(\Gamma((B_s)_s);\pi|_{\mathfrak E_g^\partial})\le\sum_sG\bigl(B_s;(\pi[s,l])_{l\in V_4}\bigr)$.
\item[(b)] $|\Gamma((B_s)_s)(x)|\le\prod_s\|B_s\|_1$ for every $x$.
\item[(c)] If $X=Q^{k'}$ and $B_s=R^{\otimes k'}$ for all $s$, then $\Gamma((B_s)_s)(x)=1$ if the letters of $x$ at the two boundary edges of every horizontal line of cells (fixed $s_2$) agree, and those at the two boundary edges of every vertical line agree, and $\Gamma((B_s)_s)(x)=0$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\widetilde B_s$ be the tensor on the legs $\mathfrak E_g$ with the alphabet $X$ at the four edges $[s,l]$ and $\{*\}$ elsewhere, $\widetilde B_s(z)=B_s((z[s,l])_l)$. The tensor $\bigotimes_s\widetilde B_s$ has the alphabet $X\times X$ at interior edges (up to factors $\{*\}$) and $X$ at boundary edges.

Applying at each interior edge the covector $(x,x')\mapsto\mathbf 1[x=x']$ (a matrix to $\{*\}$) and the identity at boundary edges gives the trivial extension of $\Gamma((B_s)_s)$ to $\mathfrak E_g$. By Lemma~\ref{pt:lem:basic}(b),(c),(d),
\[
 G\bigl(\Gamma((B_s)_s);\pi|_{\mathfrak E^\partial_g}\bigr)\le G\Bigl(\bigotimes_s\widetilde B_s;\pi\Bigr)\le\sum_sG(\widetilde B_s;\pi)=\sum_sG\bigl(B_s;(\pi[s,l])_l\bigr).
\]
(b) The map $y\mapsto\bigl(((x\sqcup y)([s,l]))_l\bigr)_s$ is injective (every interior edge is a side of a cell), so
\[
 |\Gamma(x)|\le\sum_{(z_s)_s}\prod_s|B_s(z_s)|=\prod_s\|B_s\|_1.
\]
(c) $R^{\otimes k'}=R_{Q^{k'}}$, so a nonzero product requires that in every cell the letters at the sides $(s,(i,+))$ and $(s,(i,-))$ agree $(i=1,2)$; along a horizontal (vertical) line of cells all letters at its edges are then equal to the letter at its left (lower) boundary edge. Hence there is exactly one $y$ with a nonzero product, with the value $1$, if the stated equalities hold, and none otherwise.
\end{proof}

\paragraph*{Rigidity of the large square.}
Let $G$ be a geodesic tensor valuation on a set $P'$ with division map $m$ (\S\ref{pg:sss:div}); we write $d=d_G$ and $[x,x']_r=m(x,x',r)$. By Corollary~\ref{pg:cor:conv}, $d([x,x']_r,[x,x']_{r'})=|r-r'|\,d(x,x')$, so $[x,x']_{(1-\varrho)r+\varrho r'}$ is a $\varrho$-division point of $([x,x']_r,[x,x']_{r'})$, and $d([x,x']_r,[x',x'']_r)\le(1-r)d(x,x')+r\,d(x',x'')$ for $r$-division points of two pairs.

\begin{lemma}\label{hf:lem:sq}
Let $G$ be a geodesic tensor valuation on $P'$, $\Lambda\subset[-2,2]^2$ a finite set containing $o_1,\dots,o_4$, and $\varphi:\Lambda\to P'$ with $d(\varphi p,\varphi p')\le|p-p'|$ for all $p\ne p'$ in $\Lambda$ with $\{p,p'\}\ne\{o_1,o_3\},\{o_2,o_4\}$. Let
\[
 A_i=\varphi(o_i),\qquad \Delta=d(A_1,A_3)+d(A_2,A_4).
\]
\begin{enumerate}
\item[(a)] $d(A_1,A_3)^2+d(A_2,A_4)^2\le\sum_{i=1}^4d(A_i,A_{i+1})^2\le64$ $(A_5=A_1)$, and $\Delta\le8\sqrt2$.
\item[(b)] Let $0<t\le\frac14$ and $\Delta\ge8\sqrt2-t^2$. For $a\in[-2,2]^2$ let $(x,y)=\frac14(a+(2,2))\in[0,1]^2$ and
\[
 \Phi(a)=\bigl[[A_1,A_2]_x,[A_4,A_3]_x\bigr]_y .
\]
Then for $a,a'\in[-2,2]^2$ and $p\in\Lambda$
\[
 d(\Phi(a),\Phi(a'))\le|a_1-a'_1|+|a_2-a'_2|,\qquad\bigl|d(\Phi(a),\varphi p)-|a-p|\bigr|\le108\sqrt t .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mu=[A_1,A_3]_{1/2}$ and $a_0=d(A_1,A_3)$. Theorem~\ref{pg:thm:cat} gives $d(\mu,A_j)^2\le\frac12d(A_1,A_j)^2+\frac12d(A_3,A_j)^2-\frac14a_0^2$ $(j=2,4)$, and $d(A_2,A_4)^2\le(d(A_2,\mu)+d(\mu,A_4))^2\le2d(A_2,\mu)^2+2d(A_4,\mu)^2$. Adding gives the first inequality; the sides are at most $4$. Then $\Delta^2\le2(d(A_1,A_3)^2+d(A_2,A_4)^2)\le128$.

(b) We replace $G$ by $G/4$ (Lemma~\ref{pt:lem:pull}(a); the division map is unchanged) and prove $d(\Phi(a),\Phi(a'))\le|x-x'|+|y-y'|$ and $|d(\Phi(a),\varphi p)-|v-\hat p||\le27\sqrt t$ with $v=(x,y)$, $\hat p=\frac14(p+(2,2))$; this is the claim.

Now the corners have the positions $\hat o_1=(0,0)$, $\hat o_2=(1,0)$, $\hat o_3=(1,1)$, $\hat o_4=(0,1)$, the distances $d(\varphi p,\varphi p')\le|\hat p-\hat p'|$ hold except for the diagonals, and $a_0+b_0\ge2\sqrt2-\frac{t^2}4$ for $a_0=d(A_1,A_3)$, $b_0=d(A_2,A_4)$.

All hypotheses are invariant under the symmetries of the square permuting the corners. By (a), $a_0^2+b_0^2\le\sum_id(A_i,A_{i+1})^2\le4$, and
\[
 0\le4-a_0^2-b_0^2\le4-\tfrac12(a_0+b_0)^2\le t^2,\qquad(a_0-\sqrt2)^2+(b_0-\sqrt2)^2\le8-2\sqrt2(a_0+b_0)\le t^2 ;
\]
so each side has $d(A_i,A_{i+1})^2\in[1-t^2,1]$, $|a_0-\sqrt2|\le t$, $|b_0-\sqrt2|\le t$, and, as $a_0,b_0\le2$ ($a_0^2+b_0^2\le4$), $|a_0^2-2|=|a_0-\sqrt2|(a_0+\sqrt2)\le(2+\sqrt2)t\le4t$ and $|b_0^2-2|\le4t$.

\emph{Side to corner.} Let $X_s=[A_1,A_3]_s$ and, for $V\in\{A_2,A_4\}$,
\[
 \psi_V(s)=(1-s)d(V,A_1)^2+s\,d(V,A_3)^2-s(1-s)a_0^2-d(V,X_s)^2\qquad(s\in[0,1]).
\]
By Theorem~\ref{pg:thm:cat}, applied to $X_s$ as a division point of $(X_{s_1},X_{s_2})$, $s\mapsto d(V,X_s)^2-a_0^2s^2$ is convex, so $\psi_V$ is concave; $\psi_V\ge0$ by Theorem~\ref{pg:thm:cat}, and $\psi_V(0)=\psi_V(1)=0$. Since $d(A_2,X_{1/2})^2+d(A_4,X_{1/2})^2\ge\frac12b_0^2$,
\[
 \psi_{A_2}(\tfrac12)+\psi_{A_4}(\tfrac12)\le2-\tfrac12(a_0^2+b_0^2)\le\tfrac{t^2}2 .
\]
For $s\le\frac12$, $\frac12=(1-\varrho)s+\varrho$ with $1-\varrho\ge\frac12$, so concavity and $\psi_V(1)=0$ give $\psi_V(\frac12)\ge(1-\varrho)\psi_V(s)$, i.e.\ $\psi_V(s)\le2\psi_V(\frac12)\le t^2$ (as $\psi_{A_2},\psi_{A_4}\ge0$).

For $s\ge\frac12$, $\frac12=(1-\varrho)s+\varrho\cdot0$ with $1-\varrho=\frac1{2s}\ge\frac12$, and concavity and $\psi_V(0)=0$ give $\psi_V(\frac12)\ge(1-\varrho)\psi_V(s)$, i.e.\ $\psi_V(s)\le2\psi_V(\frac12)\le t^2$. Hence, with $a_0^2\le2+4t$ and $t\le\frac14$,
\[
 d(A_2,X_t)^2\ge(1-t^2)-t(1-t)(2+4t)-t^2\ge1-2t-5t^2\ge(1-t)^2-6t^2,
\]
and since $1-t\ge\frac34$, $d(A_2,X_t)\ge1-t-8t^2$. For $E_x=[A_1,A_2]_x$, $d(A_2,E_x)\le1-x$, so $d(E_x,X_t)\ge x-t-8t^2$, hence $d(E_x,X_t)^2\ge(x-t)^2-16t^2$ (if $x<t$ the right side is negative; otherwise use $(\varrho-\sigma)_+^2\ge\varrho^2-2\varrho\sigma$ with $\varrho=x-t\le1$, $\sigma=8t^2$). Theorem~\ref{pg:thm:cat} for the $t$-division point $X_t$ of $(A_1,A_3)$ gives
\[
 d(E_x,X_t)^2\le(1-t)x^2+t\,d(E_x,A_3)^2-t(1-t)(2-4t).
\]
Comparing and dividing by $t$,
\[
 d(E_x,A_3)^2\ge1+(1-x)^2-21t+4t^2\ge|\hat E_x-\hat o_3|^2-21t,\qquad\hat E_x=(x,0).
\]
The symmetries of the square act transitively on the triples $(i,j,k)$ of corners with $j$ adjacent to $i$ and $k$ opposite to $i$, and carry $\hat o_1,\hat o_2,\hat o_3$ to $\hat o_i,\hat o_j,\hat o_k$; the argument above for $(1,2,3)$ therefore gives
\[
 d([A_i,A_j]_x,A_k)^2\ge|(1-x)\hat o_i+x\hat o_j-\hat o_k|^2-21t\qquad(x\in[0,1]).
\]
For the side $[A_i,A_{i+1}]$ (indices modulo $4$) the corners not on it are $A_{i+2}$, opposite to $A_i$, and $A_{i+3}$, opposite to $A_{i+1}$. The triple $(i,i+1,i+2)$ gives the bound for $A_{i+2}$. For $A_{i+3}$ the triple $(i+1,i,i+3)$ with $1-x$ in place of $x$ gives $d([A_{i+1},A_i]_{1-x},A_{i+3})^2\ge|(1-x)\hat o_i+x\hat o_{i+1}-\hat o_{i+3}|^2-21t$; both $[A_{i+1},A_i]_{1-x}$ and $[A_i,A_{i+1}]_x$ are $x$-division points of $(A_i,A_{i+1})$, so their distance is $0$ (Corollary~\ref{pg:cor:conv}(b)).

Hence for every side $[A_i,A_{i+1}]$, every $x\in[0,1]$ and each of the two corners $A_j$ not on it, $d([A_i,A_{i+1}]_x,A_j)^2\ge|(1-x)\hat o_i+x\hat o_{i+1}-\hat o_j|^2-21t$.

\emph{Opposite sides.} Let $H_x=[A_4,A_3]_x$, $\hat H_x=(x,1)$. The inequality~(a) for the four points $A_1,E_x,H_x,A_4$ (its proof uses only Theorem~\ref{pg:thm:cat}) and the side-to-corner bounds give
\[
 \begin{aligned}
 2(1+x^2)-42t&\le d(A_1,H_x)^2+d(E_x,A_4)^2\le d(A_1,E_x)^2+d(E_x,H_x)^2+d(H_x,A_4)^2+d(A_4,A_1)^2\\&\le2x^2+d(E_x,H_x)^2+1,
 \end{aligned}
\]
and $d(E_x,H_x)\le(1-x)d(A_1,A_4)+x\,d(A_2,A_3)\le1$. So $1-42t\le d(E_x,H_x)^2\le1$. The symmetry of the square exchanging $\hat o_2$ and $\hat o_4$ fixes $\hat o_1,\hat o_3$ and carries $[A_1,A_2]_y$, $[A_4,A_3]_y$ to $[A_1,A_4]_y$, $[A_2,A_3]_y$; as the side-to-corner bounds hold for all sides, the same argument gives
\[
 1-42t\le d([A_1,A_4]_y,[A_2,A_3]_y)^2\le1.
\]

\emph{Lipschitz bound.} Write $P(v)=\Phi(a)=[E_x,H_x]_y$. Then
\[
 \begin{gathered}
 d(P(x,y),P(x',y))\le(1-y)d(E_x,E_{x'})+y\,d(H_x,H_{x'})\le|x-x'|,\\
 d(P(x,y),P(x,y'))=|y-y'|d(E_x,H_x)\le|y-y'|.
 \end{gathered}
\]

\emph{Upper bound.} Let $z\in P'$, $\hat z\in[0,1]^2$ and $e\ge0$ with $d(z,A_i)^2\le|\hat z-\hat o_i|^2+e$ $(i=1,\dots,4)$. For a point $c=(1-\varrho)c_0+\varrho c_1$ of a segment in $\R^2$, $|\hat z-c|^2=(1-\varrho)|\hat z-c_0|^2+\varrho|\hat z-c_1|^2-\varrho(1-\varrho)|c_0-c_1|^2$. Theorem~\ref{pg:thm:cat} on $E_x$, $H_x$ (sides of squared length at least $1-t^2$), then on $P(v)$ (with $d(E_x,H_x)^2\ge1-42t$), gives
\begin{equation}\label{hf:eq:upper}
 d(P(v),z)^2\le|v-\hat z|^2+e+x(1-x)t^2+42\,y(1-y)\,t\le|v-\hat z|^2+e+12t .
\end{equation}
For $p\in\Lambda$ the hypothesis and $a_0^2,b_0^2\le2+4t$ give $d(\varphi p,A_i)^2\le|\hat p-\hat o_i|^2+4t$; so~\eqref{hf:eq:upper} with $z=\varphi p$, $e=4t$, $v=\hat p$ gives $d(P(\hat p),\varphi p)\le4\sqrt t$. For $w\in[0,1]^2$, \eqref{hf:eq:upper} with $z=A_i$, $\hat z=\hat o_i$, $e=4t$, $v=w$ gives $d(P(w),A_i)^2\le|w-\hat o_i|^2+16t$; so~\eqref{hf:eq:upper} with $z=P(w)$, $e=16t$ gives, for $\mathcal D(v,w)=d(P(v),P(w))^2-|v-w|^2$,
\[
 \mathcal D(v,w)\le28t\qquad(v,w\in[0,1]^2).
\]

\emph{Lower bound.} By the opposite-sides bound and Proposition~\ref{pg:prop:unique} ($P(0,\frac12)$ and $[A_1,A_4]_{1/2}$ are $\frac12$-division points of $(A_1,A_4)$, as $d(E_0,A_1)=d(H_0,A_4)=0$; and $P(1,\frac12)$ and $[A_2,A_3]_{1/2}$ are $\frac12$-division points of $(A_2,A_3)$, as $d(E_1,A_2)=d(H_1,A_3)=0$), $d(P(0,\frac12),P(1,\frac12))=d([A_1,A_4]_{1/2},[A_2,A_3]_{1/2})\ge1-42t$, since the square of the middle term is $\ge1-42t$ and $\sqrt u\ge u$ for $u\in[0,1]$.

As $x\mapsto P(x,\frac12)$ is $1$-Lipschitz, $d(P(x_1,\frac12),P(x_2,\frac12))\ge|x_1-x_2|-42t$, hence $\mathcal D(v,w)\ge-84t$ for $v,w$ on the line $y=\frac12$. Fix $x$ and $w$, put $c_x=1-d(E_x,H_x)^2\in[0,42t]$ and $\chi(y)=\mathcal D((x,y),w)+c_x(y-\frac12)^2$. Since $y\mapsto P(x,y)$ has $d(P(x,y),P(x,y'))=|y-y'|d(E_x,H_x)$, Theorem~\ref{pg:thm:cat} shows that $y\mapsto d(P(x,y),P(w))^2-(1-c_x)y^2$ is convex, so $\chi$ is convex, and $\chi\le28t+\frac{42}4t\le39t$.

If $\chi(\frac12)\ge-Kt$, then for $y\le\frac12$, writing $\frac12=(1-\varrho)y+\varrho\cdot1$ with $\varrho\le\frac12$, $-Kt\le(1-\varrho)\chi(y)+39\varrho t$ gives $\chi(y)\ge-(2K+39)t$; for $y\ge\frac12$, writing $\frac12=(1-\varrho)y+\varrho\cdot0$ with $\varrho=1-\frac1{2y}\le\frac12$, $-Kt\le(1-\varrho)\chi(y)+39\varrho t$ gives the same bound; so $\mathcal D((x,y),w)\ge-(2K+50)t$.

For $w$ on the line $y=\frac12$ we may take $K=84$ and get $\mathcal D\ge-218t$; by the symmetry $\mathcal D(v,w)=\mathcal D(w,v)$ this gives $K=218$ for every $w$, and then $\mathcal D\ge-486t$ everywhere.

Since $|\varrho-\sigma|^2\le|\varrho^2-\sigma^2|$ for $\varrho,\sigma\ge0$, $|d(P(v),P(w))-|v-w||\le\sqrt{486t}\le23\sqrt t$. With $w=\hat p$ and $d(P(\hat p),\varphi p)\le4\sqrt t$, $|d(P(v),\varphi p)-|v-\hat p||\le27\sqrt t$.
\end{proof}

\begin{lemma}[Refined grid]\label{hf:lem:ref}
Let $m\ge2$, $G$ a geodesic tensor valuation on $P'$, $\varphi:\Lambda_m\to P'$ and $\Phi:[-2,2]^2\to P'$ with
\[
 d(\Phi(a),\Phi(a'))\le|a_1-a'_1|+|a_2-a'_2|,\qquad\bigl|d(\Phi(a),\varphi p)-|a-p|\bigr|\le m^{-2}\qquad(a,a'\in[-2,2]^2,\ p\in\Lambda_m).
\]
Let $h\ge1$, $g=2mh$, $\vartheta=1/g$, $Z_s=\Phi(z_s)$, $P_{s,l}=\Phi(z_s+\vartheta\vec l)$ and $E_{s,l}=d\bigl([Z_s,\varphi(a_s+\vec l)]_\vartheta,P_{s,l}\bigr)$. Then
\[
 \sum_{s\in[g]^2}\sum_{l\in V_4}E_{s,l}\le\Bigl(\frac{12}m+\frac{24}{\sqrt m}\Bigr)g,\qquad d(\Phi(e),\varphi(y_e))\le\frac1m+\frac1{m^2}\quad(e\in\mathfrak E^\partial_g).
\]
\end{lemma}

\begin{proof}
The second claim follows from $|e-y_e|<\frac1m$. Fix $(s,l)$, write $Z=Z_s$, $P=P_{s,l}$, $c=\varphi(a_s+\vec l)$, $\alpha=d(Z,c)$, $\delta=\alpha-d(P,c)$ and $\lambda_{s,l}=\vartheta-\delta$. As $d(Z,P)\le\vartheta$, $|\delta|\le\vartheta$ and $\lambda_{s,l}\ge0$. Since $|z_s-a_s|<\sqrt2/m$, $||z_s-a_s-\vec l|-1|\le\sqrt2/m$, so $|\alpha-1|\le\sqrt2/m+m^{-2}\le3/m$ and $\alpha\le3$. Theorem~\ref{pg:thm:cat} and $d(P,c)^2=\alpha^2-2\alpha\delta+\delta^2$ give
\[
 E_{s,l}^2\le(1-\vartheta)\vartheta^2+\vartheta(\alpha^2-2\alpha\delta+\delta^2)-\vartheta(1-\vartheta)\alpha^2\le\vartheta^2(\alpha-1)^2+2\vartheta\alpha\lambda_{s,l}\le\frac{9\vartheta^2}{m^2}+6\vartheta\lambda_{s,l}.
\]
Fix $l$ and a line of cells in the direction $\vec l$ (fixed $s_{3-i}$ if $\vec l=\pm e_i$), and split it into the $2m$ blocks of $h$ consecutive cells with the same $a_s$; on a block $c$ is constant. Traverse a block in the direction $\vec l$ through the points $b_0,z_{s^{(1)}},z_{s^{(1)}}+\vartheta\vec l=z_{s^{(2)}}-\vartheta\vec l,\dots,z_{s^{(h)}}+\vartheta\vec l=b_1$; these are $2h$ steps of Euclidean length $\vartheta$, so each step $\Phi(\beta)\to\Phi(\beta')$ has $\vartheta-(d(\Phi(\beta),c)-d(\Phi(\beta'),c))\ge0$, and for the steps from a centre this quantity is $\lambda_{s,l}$. Summing,
\[
 \sum_{s\text{ in the block}}\lambda_{s,l}\le\frac1m-d(\Phi(b_0),c)+d(\Phi(b_1),c)\le\frac1m-|b_0-c|+|b_1-c|+\frac2{m^2}.
\]
Let $\xi_k$ and $\zeta_k$ be the components of $c-b_k$ along $\vec l$ and transverse to it $(k=0,1)$. Then $\xi_0\ge\xi_1\ge1-\frac1m\ge\frac12$, $\xi_0-\xi_1=\frac1m$ (as $b_1-b_0=\frac1m\vec l$), and $\zeta_0=\zeta_1=:\zeta$ with $|\zeta|\le\frac1m$. For $\xi\ge\frac12$,
\[
 0\le\sqrt{\xi^2+\zeta^2}-\xi=\frac{\zeta^2}{\sqrt{\xi^2+\zeta^2}+\xi}\le\zeta^2 ;
\]
hence
\[
 -|b_0-c|+|b_1-c|\le-\xi_0+\xi_1+\zeta^2=-\frac1m+\zeta^2,
\]
and the sum is at most $\zeta^2+\frac2{m^2}\le\frac3{m^2}$. There are $4\cdot g\cdot2m$ blocks, so $\sum_{s,l}\lambda_{s,l}\le24g/m$, and by $\sqrt{u+u'}\le\sqrt u+\sqrt{u'}$ $(u,u'\ge0)$ and the Cauchy--Schwarz inequality over the $4g^2$ pairs $(s,l)$,
\[
 \sum_{s,l}E_{s,l}\le4g^2\frac{3\vartheta}m+\Bigl(4g^2\cdot6\vartheta\cdot\frac{24g}m\Bigr)^{1/2}=\Bigl(\frac{12}m+\frac{24}{\sqrt m}\Bigr)g .\qedhere
\]
\end{proof}

\paragraph*{The value of a grid with prescribed counts.}

\begin{proposition}\label{hf:prop:cell}
For every $\varepsilon>0$ there is $m_0$ such that for every integer $m\ge m_0$ there is $q\in\N$ with the following property. Let $h,k\ge1$, $g=2mh$, $Q$ a finite set with $\log2\le\varepsilon\ell$, $L=(L_0,L_1,L_2)$ with $L_c:Q^{V_4}\to\Q$, $\tau=(\tau_s)_s$ triples with sum $k$, and $\mu:[g]^2\to\N$ with $\mu_s\le\tau_{s,0}$; put $M_\mu=\sum_s\mu_s$ and
\[
 b_\mu=\frac{4(kg^2-M_\mu)}g+5\varepsilon kg+8\sqrt2\,hkq\ \ge0 .
\]
\begin{enumerate}
\item[(a)] For every tensor valuation $f$ on $\Lambda_m$ and $\sigma\ge0$ with $f(L_0;\iota_z)\le\sigma$ $(z\in P_m)$,\\ $f(\mathbf B_{h,k,q}(L;\tau);\mathrm{id})\le(M_\mu/g)\,\sigma+b_\mu\,\ell\,s_f$.
\item[(b)] If $L_0=cD'$ with $c\in\Q^\times$ and $D'$ as above, then for every tensor valuation $f$ on $\Lambda_m$
\[
 f(\mathbf B_{h,k,q}(L;\tau);\mathrm{id})\le\frac{M_\mu}g\,f(T_1;\mathrm{id})+b_\mu\,f(T_2;\mathrm{id}).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\eta=\varepsilon/5$, let $m_0\ge2$ with $\frac{12}m+\frac{24}{\sqrt m}\le\eta$ and $\frac1m+\frac1{m^2}\le\eta$ for $m\ge m_0$, and for $m\ge m_0$ let $t=(108m^2)^{-2}\le\frac14$, $\gamma=t^2$ and $q=\lceil32m/\gamma\rceil$, so that $108\sqrt t=m^{-2}$ and $q\gamma\ge32m$. Write $\mathbf B=\mathbf B_{h,k,q}(L;\tau)$ and $\Gamma=\Gamma((L^{[\tau_s]})_s)$, and put $\vartheta=1/g$.

\emph{Step 1: $s_f\le1$.} By Lemma~\ref{pt:lem:basic}(c),(a), (V4) and~\eqref{pt:eq:diag},
\[
 f(\mathbf B;\mathrm{id})\le f(\Gamma;y)+hkq\ell\Delta_f .
\]
We show $f(\mathbf B;\mathrm{id})\le\frac1g\bigl(M_\mu\sigma+4(kg^2-M_\mu)\ell+4\sum_s\log\binom k{\mu_s}\bigr)+(\varepsilon kg+8\sqrt2\,hkq)\ell$; the right side is at least $8\sqrt2\,hkq\ell$.
\emph{Case $\Delta_f<8\sqrt2-\gamma$.} The origin $0$ lies in $\Lambda_m$ and $1\le|y_e|\le\sqrt2$, so $d_f(0,y_e)\le\sqrt2$; Lemma~\ref{pt:lem:move} (with the constant position $0$; $\Gamma$ has $4g$ legs with the alphabet $Q^k$) gives $f(\Gamma;y)\le4\sqrt2gk\ell\le8gk\ell$. Since $hkq\gamma\ell\ge32mhk\ell=16gk\ell$, $f(\mathbf B;\mathrm{id})\le8\sqrt2\,hkq\ell$.
\emph{Case $\Delta_f\ge8\sqrt2-\gamma$.} Let $(P',\varphi,G)$ be a geodesic extension of $f$ (Theorem~\ref{pg:thm:geod}). Lemma~\ref{hf:lem:sq} for $\Lambda=\Lambda_m$ gives $\Phi$, and Lemma~\ref{hf:lem:ref} applies with $Z_s$, $P_{s,l}$, $E_{s,l}$ as there. Let $X_{s,l}=[Z_s,\varphi(\iota_{a_s}(l))]_\vartheta$. By Corollary~\ref{pt:cor:conv}, (V6) and the hypothesis,
\[
 G(L_0;X_s)\le(1-\vartheta)G(L_0;Z_s,\dots,Z_s)+\vartheta\,G(L_0;\varphi\circ\iota_{a_s})\le\vartheta\sigma,
\]
and by Lemma~\ref{pt:lem:move}, $G(L_0;P_s)\le\vartheta\sigma+\ell\sum_lE_{s,l}$, where $P_s=(P_{s,l})_l$. Split the words $\omega$ of $L^{[\tau_s]}$ by the set $I\subseteq[k]$ of the positions of their first $\mu_s$ letters $0$; then
\[
 L^{[\tau_s]}=\sum_{|I|=\mu_s}L_0^{\otimes I}\otimes R_I ,
\]
where $R_I$ is the sum of $\bigotimes_{\nu\notin I}L_{\omega_\nu}$ over the words on $[k]\setminus I$ with the counts $(\tau_{s,0}-\mu_s,\tau_{s,1},\tau_{s,2})$ having no letter $0$ before $\max I$; here $L_0^{\otimes I}\otimes R_I\simeq L_0^{\otimes\mu_s}\otimes R_I$.

Moving the legs of $R_I$ (alphabet $Q^{k-\mu_s}$) to the constant position $Z_s$ (Lemma~\ref{pt:lem:move}; $d(Z_s,P_{s,l})\le\vartheta$) gives $G(R_I;P_s)\le4\vartheta(k-\mu_s)\ell$. By Lemma~\ref{pt:lem:basic}(c) and Lemma~\ref{pt:lem:sum}(a), with $g_G(P_s)\le\sum_ld(Z_s,P_{s,l})\le4\vartheta$,
\[
 G(L^{[\tau_s]};P_s)\le\vartheta\mu_s\sigma+4\vartheta(k-\mu_s)\ell+k\ell\sum_lE_{s,l}+4\vartheta\log\tbinom k{\mu_s}
\]
(also if $L^{[\tau_s]}=0$, by Lemma~\ref{pt:lem:basic}(a)). Adjacent sides have the same midpoint, so $P_{s,l}=\Phi([s,l])$; Lemma~\ref{hf:lem:net}(a) with $\pi=\Phi|_{\mathfrak E_g}$, Lemma~\ref{pt:lem:move} for the boundary legs and Lemma~\ref{hf:lem:ref} give
\[
 \begin{aligned}
 f(\Gamma;y)=G(\Gamma;\varphi\circ y)&\le\sum_sG(L^{[\tau_s]};P_s)+k\ell\sum_{e\in\mathfrak E^\partial_g}d(\Phi(e),\varphi(y_e))\\&\le\frac{M_\mu\sigma+4(kg^2-M_\mu)\ell+4\sum_s\log\binom k{\mu_s}}g+5\eta gk\ell ,\end{aligned}
\]
and $hkq\ell\Delta_f\le8\sqrt2\,hkq\ell$ by Lemma~\ref{hf:lem:sq}(a).

\emph{Step 2: general $f$.} By Lemma~\ref{pt:lem:diag}, $s_f\ge0$. For $s'>s_f$, $f'=f/s'$ is a tensor valuation with $s_{f'}\le1$ (Lemma~\ref{pt:lem:pull}(a)), and $f'(L_0;\iota_z)\le\sigma/s'$. By Step 1 and $4\sum_s\log\binom k{\mu_s}\le4g^2k\log2\le4g^2k\varepsilon\ell$,
\[
 f(\mathbf B;\mathrm{id})=s'f'(\mathbf B;\mathrm{id})\le\frac{M_\mu}g\sigma+s'\ell\Bigl(\frac{4(kg^2-M_\mu)}g+4\varepsilon kg+\varepsilon kg+8\sqrt2\,hkq\Bigr)=\frac{M_\mu}g\sigma+b_\mu\ell s'.
\]
Letting $s'\downarrow s_f$ gives (a). (b) follows from (a) with $\sigma=f(T_1;\mathrm{id})$ and Lemma~\ref{hf:lem:vals}(a), since $f(L_0;\iota_z)=f(D';\iota_z)$ (Lemma~\ref{pt:lem:basic}(b)) and $b_\mu\ge0$, $\ell s_f\le f(T_2;\mathrm{id})$.
\end{proof}

\paragraph*{The comparison.}

\begin{proposition}\label{hf:prop:cross}
Let $\varepsilon>0$, $m\ge m_0$ and $q$ be as in Proposition~\ref{hf:prop:cell}, and let $\rho\ge1$, $r=\rho+2$, $\beta\in\N$ with
\[
 \beta\ge H+1,\qquad H=8m(r-1)+10\varepsilon mr+8\sqrt2\,rq .
\]
Let $Q$ be a finite set with $w=|Q|\ge2$ and $\log2\le\varepsilon\ell$, and $L_0,L_1,L_2:Q^{V_4}\to\Q$, $b\ge1$ with
\[
 \begin{gathered}
 L_0+L_1+L_2=R,\quad L_2\in2\Z\text{ and }L_0+L_1\in\Z\text{ pointwise},\\ \|L_1\|_1\le w^{-1},\quad\|L_0\|_1,\|L_2\|_1\le b,\quad3^rw^{-\rho}b^2\le\tfrac12,\end{gathered}
\]
and $L_0=cD'$ with $c\in\Q^\times$ and $D':Q^{V_4}\to\Z$ nonzero. Then $S\trianglelefteq T_1^{\otimes(2m+1)}\otimes T_2^{\otimes\beta}$.
\end{proposition}

\begin{proof}
Put $T=T_1^{\otimes(2m+1)}\otimes T_2^{\otimes\beta}$, a nonzero integral tensor. We verify the hypothesis of Lemma~\ref{hf:lem:relaxU}. Let $\eta>0$ and $C\ge1$. Choose an integer $h\ge C+1$, put $g=2mh$, and choose an integer $k\ge1$ with
\[
 3g^2\log(kr+1)+1\le\eta hk/4 .
\]
Let $\mathcal T$ be the finite set of pairs $(\tau,\mu)$, $\tau=(\tau_s)_{s\in[g]^2}$ triples with sum $kr$, $\mu:[g]^2\to\N$, $\mu_s\le\tau_{s,0}$, and for $(\tau,\mu)\in\mathcal T$ let $B_{\tau,\mu}=\mathbf B_{h,kr,q}(L;\tau)$, $a_{\tau,\mu}=M_\mu/g$ and $b_{\tau,\mu}=4(krg^2-M_\mu)/g+5\varepsilon krg+8\sqrt2\,hkrq$.

By Proposition~\ref{hf:prop:cell}(b) (word length $kr$), Lemma~\ref{hf:lem:words} applies to this family with $U_1=T_1$, $U_2=T_2$ on $\Lambda_m$; let $C_1,C_2$ be its constants. Let $n\ge hk$ and $j=\lfloor n/(hk)\rfloor+1$, so $n<hkj\le n+hk$ and $j\le n$, and put
\[
 M=jkg^2,\qquad N=jkrg^2=rM .
\]

\emph{The all-$R$ grid.} Let $\mathbf W=\mathbf B_{h,kr,q}(L';\tau^R)$ with $L'=(R,0,0)$ and $\tau^R_s=(kr,0,0)$, so that every cell carries $R^{\otimes kr}$. By Lemma~\ref{hf:lem:net}(c), $\mathbf W(x)=1$ if, for each of the $4m$ pairs $\{(-1,t_j),(1,t_j)\}$, $\{(t_j,-1),(t_j,1)\}$, the words formed at its two points by the letters of the $h$ lines ending there agree, and the words at $o_1,o_3$ and at $o_2,o_4$ agree, and $\mathbf W(x)=0$ otherwise.

These words lie in $(Q^{kr})^h$, resp.\ $Q^{hkrq}$, and $S^{\otimes hk}$ is the indicator of the same equalities for words in $(Q^r)^{hk}$, resp.\ $(Q^{rq})^{hk}$. Matching these letters by bijections, choosing fixed letters at the coordinates on which one of the tensors does not depend, and fixing the last $hkj-n$ factors of $S^{\otimes hkj}$ at a point where $S=1$, we get selection matrices $Y_p$ $(p\in\Lambda_m)$ with
\[
 S^{\otimes n}=(\otimes_pY_p)\,\mathbf W^{\otimes j}.
\]

\emph{Expansion.} Number the $N$ factors $R$ of $\mathbf W^{\otimes j}$ (grid $i<j$, cell $s$, position $\nu<kr$). For $\omega:[N]\to\{0,1,2\}$ let $\mathbf W_\omega=\bigotimes_{i<j}\mathbf B_{h,kr,q}(\cdot)$ be the tensor obtained by replacing the factor number $\kappa$ by $L_{\omega(\kappa)}$; similarly $\mathbf W_\pi$ for $\pi:[N]\to\{01,2\}$, with $L_{01}=L_0+L_1$.

By multilinearity of $\Gamma$, push-forward and $\otimes$, $\mathbf W^{\otimes j}=\sum_\pi\mathbf W_\pi$ and $\mathbf W_\pi=\sum_{\omega\le\pi}\mathbf W_\omega$, where $\omega\le\pi$ means $\omega(\kappa)=2$ iff $\pi(\kappa)=2$. Let $\theta\in\R$, $\theta_1=2^{-M}\lfloor2^M(\theta-\lfloor\theta\rfloor)\rfloor\in[0,1)$, so $\theta-\theta_1=\lfloor\theta\rfloor+\delta$ with $0\le\delta<2^{-M}$. Since $\mathbf W^{\otimes j}$ takes the values $0,1$,
\[
 \theta\,\mathbf W^{\otimes j}=\theta_1\sum_\pi\mathbf W_\pi+\lfloor\theta\rfloor\mathbf W^{\otimes j}+\delta\mathbf W^{\otimes j},\qquad|\delta\mathbf W^{\otimes j}|\le2^{-M}.
\]
If $\#\pi^{-1}(2)\ge M$, then $\mathbf W_\pi\in2^M\Z$ pointwise, being built from the integral tensors $L_0+L_1$ and $L_2/2$ by products, sums and push-forwards, with at least $M$ factors $2$; so $\theta_1\mathbf W_\pi$ is integral. Let $\Omega$ be the set of $\omega$ with $\#\omega^{-1}(2)<M$; for $\omega\in\Omega$ with $\#\omega^{-1}(1)=a\ge\rho M$, Lemma~\ref{hf:lem:net}(b) (the corner factors take the values $0,1$) gives
\[
 |\mathbf W_\omega(x)|\le w^{-a}b^{N-a}\le w^{-\rho M}b^{N-\rho M}=(w^{-\rho}b^2)^M,
\]
and there are at most $3^N=(3^r)^M$ such $\omega$; their total is at most $(3^rw^{-\rho}b^2)^M\le2^{-M}$. Let $\Omega'=\{\omega\in\Omega:\#\omega^{-1}(1)<\rho M\}$. Then
\[
 \theta\,\mathbf W^{\otimes j}=\theta_1\sum_{\omega\in\Omega'}\mathbf W_\omega+Z+E,\qquad Z\text{ integral},\quad|E|\le2^{1-M}.
\]
\emph{Grouping.} For $\omega\in\Omega'$ let $\tau^\omega_{i,s}$ be the triple of the numbers of letters $0,1,2$ of $\omega$ at the factors of the cell $s$ of the grid $i$. By multilinearity, $\sum_{\omega\in\Omega',\tau^\omega=\tau}\mathbf W_\omega=\bigotimes_{i<j}\mathbf B_{h,kr,q}(L;\tau_i)$; the condition $\omega\in\Omega'$ depends only on $\tau^\omega$, and there are at most $(kr+1)^{3g^2j}$ arrays $\tau$.

For such $\tau$ the number of letters $0$ is $N-\#\omega^{-1}(1)-\#\omega^{-1}(2)>N-\rho M-M=M$; choose $\mu_{i,s}\le\tau_{i,s,0}$ with $\sum_{i,s}\mu_{i,s}=M$, so
\[
 (\tau_i,\mu_i)\in\mathcal T,\qquad \sum_ia_{\tau_i,\mu_i}=M/g=jkg.
\]
With $g=2mh$,
\[
 \sum_ib_{\tau_i,\mu_i}=\frac{4(jkrg^2-M)}g+5\varepsilon jkrg+8\sqrt2\,jhkrq=hkj\,H .
\]
For $n\ge n_2=\max(4mhk+2,\ 2hkH+2)$ we have, using $hkj\le n+hk$ and $j\le n/2+1$,
\[
 (2m+1)n\ge j+2mhkj=j+\sum_ia_{\tau_i,\mu_i},\qquad\beta n\ge(H+1)n\ge j+hkjH=j+\sum_ib_{\tau_i,\mu_i}.
\]
By Lemma~\ref{hf:lem:words} with $\alpha=(2m+1)n$, $\alpha'=\beta n$, and since $T_1^{\otimes\alpha}\otimes T_2^{\otimes\alpha'}$ is the image of $T^{\otimes n}$ under permutation matrices, each $\theta_1\bigotimes_i\mathbf B_{h,kr,q}(L;\tau_i)$ is a sum of at most $C_2e^{j/2}$ terms $c_t(\otimes_pA_{t,p})T^{\otimes n}$, $c_t\in\R$, $A_{t,p}$ integral with entries at most $e^{C_1j}\le e^{C_1n}$.

\emph{Conclusion.} Applying $\otimes_pY_p$, $\theta S^{\otimes n}$ is the sum of at most
\[
 (kr+1)^{3g^2j}C_2e^{j/2}\le C_2\exp\bigl(j(3g^2\log(kr+1)+1)\bigr)\le C_2e^{\eta hkj/4}\le C_2e^{\eta(n+hk)/4}
\]
terms $c_t(\otimes_pY_pA_{t,p})T^{\otimes n}$, with $Y_pA_{t,p}$ integral with entries at most $e^{C_1n}$, an integral tensor and an error at most $2^{1-M}$. As $M\ge(n/hk)kg^2=4m^2hn\ge4hn$ and $4h\log2\ge C+1$, $2^{1-M}\le2e^{-(C+1)n}\le e^{-Cn}$. Hence $\mathfrak A_n(S,T;\eta,C,C_1)$ holds for all $n\ge\max(hk,n_2,n_3)$, where $n_3$ is such that $C_2e^{\eta(n+hk)/4}\le e^{\eta n}$ for $n\ge n_3$, and Lemma~\ref{hf:lem:relaxU} gives the claim.
\end{proof}

\paragraph*{The unit positions and the proof of Proposition~\ref{mn:inp:half}.}

\begin{proposition}\label{hf:prop:unit}
For all $K\in\N$ and $\varepsilon>0$ there is $q_0\in\N$ with the following property. Let $Q$ be a finite set with $|Q|\ge q_0$, $F$ an admissible flat, $D:Q^{V_4}\to\Q$ and $Z:Q^{V_4}\to\Z$ with $|\frac12R(z)-D(z)-Z(z)|\le|Q|^{-6}$ and $|D(z)|\le|Q|^K$ $(z\in Q^{V_4})$. Then $F(D;\vec\cdot)\ge(4-\varepsilon)\log|Q|$.
\end{proposition}

\begin{proof}
Put
\[
 \rho=2(K+7)+1,\qquad r=\rho+2,\qquad \varepsilon'=\varepsilon/(10r).
\]
Let $m_0$ be as in Proposition~\ref{hf:prop:cell} for $\varepsilon'$, fix an integer $m\ge\max(m_0,7/\varepsilon)$, let $q$ be as there, $c_m$ as in Lemma~\ref{hf:lem:vals}(b), $H=8m(r-1)+10\varepsilon'mr+8\sqrt2\,rq$ and $\beta=\lceil H+1\rceil$. Choose $q_0\ge2\cdot3^r$ with $\log q_0\ge\log2/\varepsilon'$ and $\log q_0\ge(2m+1+\beta)c_m$. Let $w=|Q|\ge q_0$ and $Q,F,D,Z$ as in the statement.

At a point $z$ with $R(z)=1$, $|\frac12-D(z)-Z(z)|\le w^{-6}<\frac12$, so $D\ne0$. Put $L_0=2D$, $L_2=2Z$, $L_1=R-L_0-L_2$, $b=w^{K+7}$, and let $D'=dD$ with $d\in\N$, $D'$ integral. Then $L_0+L_1=R-2Z$ is integral, $\|L_1\|_1=2\sum_z|\frac12R(z)-D(z)-Z(z)|\le2w^4w^{-6}\le w^{-1}$, $\|L_0\|_1\le2w^{K+4}\le b$, and $|L_2(z)|\le1+2w^K+2w^{-6}\le8w^K$, so $\|L_2\|_1\le8w^{K+4}\le b$ as $w^3\ge8$.

Moreover $3^rw^{-\rho}b^2=3^r/w\le\frac12$ and $\log2\le\varepsilon'\ell$. Proposition~\ref{hf:prop:cross} gives $S\trianglelefteq T_1^{\otimes(2m+1)}\otimes T_2^{\otimes\beta}$ on the legs $\Lambda_m$. The restriction of $F$ to $\Lambda_m$ is an admissible tensor valuation (Lemma~\ref{pt:lem:pull}(a)); with Lemma~\ref{pt:lem:basic}(c) and Lemma~\ref{hf:lem:vals}(b), and $F(D';\vec\cdot)=F(D;\vec\cdot)$,
\[
 (8m+8\sqrt2\,q)r\ell=F(S;\mathrm{id})\le(2m+1)\bigl(F(D;\vec\cdot)+c_m\bigr)+\beta(\ell+c_m).
\]
Since $\beta\le H+2=(8m+8\sqrt2\,q)r-8m+\varepsilon m+2$, this gives $(2m+1)F(D;\vec\cdot)\ge(8m-\varepsilon m-2)\ell-(2m+1+\beta)c_m$. As $\varepsilon m\ge7$ and $\ell\ge(2m+1+\beta)c_m$,
\[
 (2m+1)F(D;\vec\cdot)\ge(8m-\varepsilon m-3)\ell\ge(8m+4-2\varepsilon m-\varepsilon)\ell=(2m+1)(4-\varepsilon)\ell .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mn:inp:half}]
Let $K\in\R$, $\varepsilon>0$, and let $q_0$ be as in Proposition~\ref{hf:prop:unit} for $K'=\max(0,\lceil K\rceil)$ and $\varepsilon$. Let $Q$, $F$, $s$, $D$, $Z$ be as in Proposition~\ref{mn:inp:half}. Then $|D(z)|\le|Q|^K\le|Q|^{K'}$. Let $\phi(p)=c_*+8p$ and $G=\frac18F\circ\phi$.

By Lemma~\ref{pt:lem:pull}(a), $G$ is an admissible tensor valuation on $\R^2$, and
\[
 d_G(p,p')=\frac18|8p-8p'|=|p-p'|,
\]
so $G$ is an admissible flat. Since $\phi\circ\vec\cdot=u$, Proposition~\ref{hf:prop:unit} gives
\[
 s\ge F(D;u)=8\,G(D;\vec\cdot)\ge8(4-\varepsilon)\log|Q| .\qedhere
\]
\end{proof}


\section{The four-point inequality}\label{nf:heading268}
\sectionopening{In this section, we deduce the existence of an admissible flat from a strict four-point inequality and relate this inequality to approximation on a four-cycle. We begin in \S\ref{fl:sss:flat} with an admissible flat from a violation of the four-point inequality.}

\subsection{An admissible flat from a violation of the four-point inequality}\label{fl:sss:flat}
We prove that an $\mathcal O$-admissible tensor valuation violating the four-point inequality gives an $\mathcal O$-admissible homogeneous flat (Theorem~\ref{fl:thm:flat}); for $\mathcal O=\mathcal O_{\rm univ}$ this derives Proposition~\ref{pm:inp:flat} from Proposition~\ref{pm:inp:4pt}. On a geodesic extension (Theorem~\ref{pg:thm:geod}), if the distance to a point along every geodesic has slope of absolute value at least the length of the geodesic wherever it is differentiable and positive, then the four-point inequality holds (Lemmas~\ref{fl:lem:slope} and~\ref{fl:lem:tree}); otherwise the tangent construction of \S\ref{mn:sss:cert} (Lemmas~\ref{mn:lem:cone2}, \ref{mn:lem:quadform}) and Lemma~\ref{mn:lem:homog} give the flat.

We use Proposition~\ref{pg:prop:unique}, Corollary~\ref{pg:cor:conv} and Theorem~\ref{pg:thm:geod} of \S\ref{pg:sss:div}, and the notation of \S\ref{pm:sss:notation}. In \cite{abcQ} this is the last part of \S34.1, with \S33.3.

Throughout, $G$ is a geodesic tensor valuation on a set $Q$ with division map $m$ (\S\ref{pg:sss:div}), and $d=d_G$. For $a,b,q\in Q$ put
\[
 \ell_{ab}=d(a,b),\qquad\varphi_{abq}(s)=d\bigl(q,m(a,b,s)\bigr)\qquad(s\in[0,1]).
\]
We say that $G$ has \emph{steep slopes} if for all $a,b,q\in Q$ with $\ell_{ab}>0$ and every $r\in(0,1)$ at which $\varphi_{abq}$ is differentiable and $\varphi_{abq}(r)>0$,
\begin{equation}\label{fl:eq:steep}
 |\varphi_{abq}'(r)|\ge\ell_{ab}.
\end{equation}

\begin{lemma}\label{fl:lem:slope}
Let $a,b,q\in Q$, $\ell=\ell_{ab}$ and $\varphi=\varphi_{abq}$.
\begin{enumerate}
\item[(a)] $\varphi$ is convex and $\ell$-Lipschitz on $[0,1]$, $\varphi(0)=d(q,a)$, $\varphi(1)=d(q,b)$, and
\[
 d\bigl(m(a,b,s),m(a,b,s')\bigr)=|s-s'|\ell\qquad(s,s'\in[0,1]).
\]
\item[(b)] If $\ell>0$ and \eqref{fl:eq:steep} holds for $(a,b,q)$ at every $r\in(0,1)$ at which $\varphi$ is differentiable and positive, then
\[
 \varphi(s)\le\max\bigl(\varphi(0)-s\ell,\ \varphi(1)-(1-s)\ell\bigr)\qquad(s\in[0,1]).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $m_s=m(a,b,s)$, an $s$-division point of $(a,b)$. By Corollary~\ref{pg:cor:conv}(b), $d(m_s,m_{s'})=|s-s'|\ell$; in particular $d(m_0,a)=d(m_1,b)=0$, so
\[
 \begin{gathered}
 \varphi(0)=d(q,a),\qquad \varphi(1)=d(q,b),\\
 |\varphi(s)-\varphi(s')|\le d(m_s,m_{s'})=|s-s'|\ell.
 \end{gathered}
\]
For $s,s'\in[0,1]$ and $\lambda\in[0,1]$ let $c=m_{(1-\lambda)s+\lambda s'}$. Then
\[
 d(m_s,c)=\lambda|s-s'|\ell,\qquad d(c,m_{s'})=(1-\lambda)|s-s'|\ell,\qquad d(m_s,m_{s'})=|s-s'|\ell,
\]
so $c$ is a $\lambda$-division point of $(m_s,m_{s'})$, and $q$ is one of $(q,q)$. Corollary~\ref{pg:cor:conv}(a) gives $\varphi((1-\lambda)s+\lambda s')\le(1-\lambda)\varphi(s)+\lambda\varphi(s')$.

(b) Let $M(s)=\max(\varphi(0)-s\ell,\varphi(1)-(1-s)\ell)$. First let $r\in(0,1)$ be a point at which $\varphi$ is differentiable. If $\varphi(r)=0$, then
\[
 r\ell=d(a,m_r)\le d(a,q)+\varphi(r)=\varphi(0),
\]
so $\varphi(r)\le\varphi(0)-r\ell\le M(r)$. If $\varphi(r)>0$, let $\kappa=\varphi'(r)$; by convexity $\varphi(s)\ge\varphi(r)+\kappa(s-r)$ $(s\in[0,1])$, and $|\kappa|\ge\ell$ by \eqref{fl:eq:steep}. Hence
\[
 \kappa\le-\ell\ \Rightarrow\ \varphi(0)\ge\varphi(r)-\kappa r\ge\varphi(r)+r\ell,\qquad\kappa\ge\ell\ \Rightarrow\ \varphi(1)\ge\varphi(r)+\kappa(1-r)\ge\varphi(r)+(1-r)\ell,
\]
and in both cases $\varphi(r)\le M(r)$. A convex function on $(0,1)$ is differentiable outside a countable set, so these $r$ are dense in $[0,1]$; $\varphi$ and $M$ are continuous on $[0,1]$, hence $\varphi\le M$ on $[0,1]$.
\end{proof}

\begin{lemma}\label{fl:lem:tree}
If $G$ has steep slopes, then for all $a,p,b,q\in Q$
\[
 d(a,b)+d(p,q)\le\max\bigl(d(a,p)+d(b,q),\ d(a,q)+d(p,b)\bigr).
\]
\end{lemma}

\begin{proof}
Let $\ell=d(a,b)$. \[
 \ell=0 \Longrightarrow d(a,q)\le d(b,q),\quad d(p,q)\le d(p,a)+d(a,q)\le d(a,p)+d(b,q).
\]
Let $\ell>0$. As $|d(p,a)-d(p,b)|\le\ell$,
\[
 s=\frac{\ell+d(p,a)-d(p,b)}{2\ell}\in[0,1],\qquad d(p,a)-s\ell=d(p,b)-(1-s)\ell=\tfrac12\bigl(d(p,a)+d(p,b)-\ell\bigr)=:\mu .
\]
Let $c=m(a,b,s)$. Lemma~\ref{fl:lem:slope}(b) for $(a,b,p)$ gives $d(p,c)\le\mu$, and for $(a,b,q)$ it gives
\[
 d(q,c)\le\max(d(q,a)-s\ell,\ d(q,b)-(1-s)\ell).
\]
By the triangle inequality $d(p,q)\le d(p,c)+d(c,q)$:
\[
 \begin{aligned}
 d(q,c)\le d(q,a)-s\ell&\ \Rightarrow\ d(p,q)\le\bigl(d(p,b)-(1-s)\ell\bigr)+\bigl(d(q,a)-s\ell\bigr)\\
 &\hphantom{{}\ \Rightarrow\ d(p,q)}=d(a,q)+d(p,b)-\ell,\\
 d(q,c)\le d(q,b)-(1-s)\ell&\ \Rightarrow\ d(p,q)\le\bigl(d(p,a)-s\ell\bigr)+\bigl(d(q,b)-(1-s)\ell\bigr)\\
 &\hphantom{{}\ \Rightarrow\ d(p,q)}=d(a,p)+d(b,q)-\ell.
 \end{aligned}
\]
In either case $\ell+d(p,q)$ is at most the maximum.
\end{proof}

\begin{theorem}\label{fl:thm:flat}
Let $\mathcal O$ be a threshold class, $f$ an $\mathcal O$-admissible tensor valuation on a set $P$, and $a_0,a_1,a_2,a_3\in P$ with
\[
 \max\bigl(d_f(a_0,a_1)+d_f(a_2,a_3),\ d_f(a_0,a_3)+d_f(a_1,a_2)\bigr)<d_f(a_0,a_2)+d_f(a_1,a_3).
\]
Then there is an $\mathcal O$-admissible homogeneous flat.
\end{theorem}

\begin{proof}
\emph{Step 1 (a point with a flat slope).} Let $(Q,\iota,G)$ be a geodesic extension of $f$ with $G$ $\mathcal O$-admissible (Theorem~\ref{pg:thm:geod}), with division map $m$, and $d=d_G$. Since $G(T;\iota\circ y)=f(T;y)$, $d(\iota x,\iota x')=d_f(x,x')$ $(x,x'\in P)$. Lemma~\ref{fl:lem:tree} with $(a,p,b,q)=(\iota a_0,\iota a_1,\iota a_2,\iota a_3)$ would give
\[
 d_f(a_0,a_2)+d_f(a_1,a_3)\le\max\bigl(d_f(a_0,a_1)+d_f(a_2,a_3),\ d_f(a_0,a_3)+d_f(a_1,a_2)\bigr),
\]
contrary to the hypothesis. So $G$ does not have steep slopes: there are $a,b,q\in Q$ and $r\in(0,1)$ with
\[
 \ell=\ell_{ab}>0,\qquad h=\varphi_{abq}(r)>0,\qquad\varphi_{abq}\text{ differentiable at }r,\qquad\beta=\ell^{-1}\varphi_{abq}'(r)\in(-1,1).
\]

\emph{Step 2 (the tangent half-plane).} Let $\sigma=\ell\min(r,1-r)>0$ and $\gamma(s)=m(a,b,r+s/\ell)$ $(|s|\le\sigma)$. By Lemma~\ref{fl:lem:slope}(a), $d(\gamma(s),\gamma(s'))=|s-s'|$. With $A=q$, $L(s)=d(\gamma(s),A)=\varphi_{abq}(r+s/\ell)$ we have $L(0)=h>0$, and $L$ is differentiable at $0$ with $L'(0)=\beta$. So $(G,\gamma,A)$ is in the setting of \S\ref{mn:sss:cert}.

Let $H=\R\times[0,\infty)$, $\mathcal Z$, $G_*$, $d_*$, $\Gamma$, $w$ and $\mathsf N$ be as there; $G_*$ is an $\mathcal O$-admissible tensor valuation on $\mathcal Z$ with $d_{G_*}=d_*$, and by Lemmas~\ref{mn:lem:cone2}(b) and~\ref{mn:lem:quadform}
\[
 d_*(\Gamma x,\Gamma y)=\mathsf N(x-y)\quad(x,y\in H),\qquad\mathsf N(s,t)^2=(s-\beta ht)^2+h^2(1-\beta^2)t^2\quad((s,t)\in\R^2).
\]

\emph{Step 3 (the flat).} Since $h>0$ and $|\beta|<1$, $\Phi(s,t)=(s-\beta ht,\ h\sqrt{1-\beta^2}\,t)$ is a linear bijection of $\R^2$ with $\Phi(H)=H$ and $|\Phi(u)|=\mathsf N(u)$. Hence $\iota_*=\Gamma\circ\Phi^{-1}:H\to\mathcal Z$ satisfies
\[
 d_{G_*}(\iota_*z,\iota_*z')=\mathsf N\bigl(\Phi^{-1}(z-z')\bigr)=|z-z'|\qquad(z,z'\in H).
\]
Lemma~\ref{mn:lem:homog} for the $\mathcal O$-admissible tensor valuation $G_*$ on $\mathcal Z$, the convex set $H$, its interior point $(0,1)$ and $\iota_*$ gives an $\mathcal O$-admissible homogeneous flat.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pm:inp:flat}]
By Proposition~\ref{pm:inp:4pt} there is an admissible tensor valuation $f$ on $\{0,1,2,3\}$ with the strict inequality of Theorem~\ref{fl:thm:flat} for $a_i=i$. Theorem~\ref{fl:thm:flat} with $\mathcal O=\mathcal O_{\rm univ}$ gives an admissible (homogeneous) flat.
\end{proof}


\subsection{Four-cycle approximations and the four-point inequality}\label{fl:sss:cycle}
We prove that if every $\mathcal O$-admissible tensor valuation on four points satisfies the four-point inequality, then the product of two diagonals on a four-cycle has approximations modulo one by few four-cycle tensors (Proposition~\ref{fl:prop:cycle}); for $\mathcal O=\mathcal O_{\rm univ}$ this contradicts Proposition~\ref{pm:inp:obs} and proves Proposition~\ref{pm:inp:4pt}.

We use the separation Theorem~\ref{pc:thm:sep}, the description~\eqref{pc:eq:defO} of $\trianglelefteq_{\mathcal O}$ and the rules~\eqref{pc:eq:thr}, Lemmas~\ref{pt:lem:basic}(d), \ref{pt:lem:diag} and~\ref{pt:lem:dsum}. In \cite{abcQ} this is the second part of \S34.1.

Throughout, tensors have the legs $V=\{0,1,2,3\}$, with the same alphabet $X$ at every leg. For a finite set $X$ and $x\in X^4$ put
\[
 S_X(x)=\mathbf 1[x_0=x_2,\ x_1=x_3],\quad U_X(x)=\mathbf 1[x_0=x_1,\ x_2=x_3],\quad U'_X(x)=\mathbf 1[x_0=x_3,\ x_1=x_2].
\]

\begin{definition}\label{fl:def:cycle}
Let $X$ be a finite set and $0\le p\le N$ integers. A \emph{four-cycle tensor of size $(p,N)$ on $X$} is a function $\Theta:X^4\to\Z$ of the form
\[
 \Theta(x)=\sum_{i_{01},i_{23}\in[2^p]}\ \sum_{i_{30},i_{12}\in[2^{N-p}]}t_0(x_0,i_{01},i_{30})\,t_1(x_1,i_{01},i_{12})\,t_2(x_2,i_{23},i_{12})\,t_3(x_3,i_{23},i_{30})
\]
with tables $t_u:X\times[2^p]\times[2^{N-p}]\to\{0,\pm1\}$ $(u\in V)$. For real $J\ge0$, $\theta\in\R$ and $\varepsilon\ge0$ we write $\mathfrak M_X(N,J,\theta,\varepsilon)$ if there are an integer $0\le k\le J$, four-cycle tensors $\Theta_1,\dots,\Theta_k$ on $X$ of sizes $(p_1,N),\dots,(p_k,N)$, integers $h_1,\dots,h_k\ge0$ and $Z:X^4\to\Z$ with
\[
 \Bigl|\theta S_X(x)-\sum_{1\le j\le k}2^{-h_j}\Theta_j(x)-Z(x)\Bigr|\le\varepsilon\qquad(x\in X^4).
\]
\end{definition}

For $X=[2^N]$ the functions $2^{-h}\Theta$, $\Theta$ of size $(p,N)$, are the functions $\Theta_t$ of Proposition~\ref{pm:inp:obs}, so Proposition~\ref{pm:inp:obs} says: there are $\delta>0$ and $C\in\N$ such that
\[
 \mathfrak M_{[2^N]}\bigl(N,2^{\delta N},2^{-CN},2^{-2CN}\bigr)\ \text{fails for infinitely many }N.
\]

\begin{lemma}\label{fl:lem:cycle}
Let $X$, $Y$, $R$ be finite sets.
\begin{enumerate}
\item[(a)] A four-cycle tensor of size $(p,N)$ on $X$ is one of size $(p,N')$ for every $N'\ge N$.
\item[(b)] If $\Theta$ is a four-cycle tensor of size $(p,N)$ on $X$, $g:Y\to X$ and $a_u:Y\to\{0,1\}$ $(u\in V)$, then $y\mapsto\prod_ua_u(y_u)\,\Theta(g(y_0),\dots,g(y_3))$ is a four-cycle tensor of size $(p,N)$ on $Y$.
\item[(c)] If $\mathfrak M_X(N,J,\theta,\varepsilon)$ and $\beta:Y\to X\times R$ is a bijection, then $\mathfrak M_Y(N,J|R|^2,\theta,\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Given tables $t_u$ for $(p,N)$, put $t'_u(x,i,i')=t_u(x,i,i')$ for $i'<2^{N-p}$ and $t'_u(x,i,i')=0$ for $2^{N-p}\le i'<2^{N'-p}$. A term of the sum for $t'$ contains $t'_0(x_0,i_{01},i_{30})\,t'_1(x_1,i_{01},i_{12})$, which vanishes unless $i_{30},i_{12}<2^{N-p}$, and then all four factors are those of $t$. So the two sums agree.

(b) Use the tables $t'_u(y,i,i')=a_u(y)\,t_u(g(y),i,i')\in\{0,\pm1\}$.

(c) Write $\beta(y)=(\xi(y),\rho(y))$ and, for $y\in Y^4$, $\xi(y)=(\xi(y_u))_u$, $\rho(y)=(\rho(y_u))_u$. Then $S_Y(y)=S_X(\xi(y))\,S_R(\rho(y))$ and
\[
 S_R(z)=\sum_{\sigma,\tau\in R}\mathbf 1[z_0=\sigma]\,\mathbf 1[z_1=\tau]\,\mathbf 1[z_2=\sigma]\,\mathbf 1[z_3=\tau]\qquad(z\in R^4).
\]
Let $\Theta_j$, $h_j$, $Z$ be as in $\mathfrak M_X(N,J,\theta,\varepsilon)$. For $\sigma,\tau\in R$ let $\Theta_{j,\sigma,\tau}(y)=a_0(y_0)a_1(y_1)a_2(y_2)a_3(y_3)\,\Theta_j(\xi(y))$ with $a_0=a_2=\mathbf 1[\rho(\cdot)=\sigma]$, $a_1=a_3=\mathbf 1[\rho(\cdot)=\tau]$, a four-cycle tensor of size $(p_j,N)$ on $Y$ by (b), and $Z'(y)=S_R(\rho(y))\,Z(\xi(y))$. Then $\sum_{\sigma,\tau}\Theta_{j,\sigma,\tau}(y)=S_R(\rho(y))\,\Theta_j(\xi(y))$ and
\[
 \theta S_Y(y)-\sum_{j,\sigma,\tau}2^{-h_j}\Theta_{j,\sigma,\tau}(y)-Z'(y)=S_R(\rho(y))\Bigl(\theta S_X(\xi(y))-\sum_j2^{-h_j}\Theta_j(\xi(y))-Z(\xi(y))\Bigr),
\]
of absolute value at most $\varepsilon$, with $k|R|^2\le J|R|^2$ terms.
\end{proof}

\begin{proposition}\label{fl:prop:cycle}
Let $\mathcal O$ be a threshold class such that every $\mathcal O$-admissible tensor valuation $F$ on $\{0,1,2,3\}$ satisfies
\begin{equation}\label{fl:eq:4pt}
 d_F(0,2)+d_F(1,3)\le\max\bigl(d_F(0,1)+d_F(2,3),\ d_F(0,3)+d_F(1,2)\bigr).
\end{equation}
Then for every $\eta>0$ there is $n_0\in\mathcal O^{\le}$ such that $\mathfrak M_{[2^n]}(n,e^{\eta n},\theta,e^{-Cn})$ holds for all $C\ge1$, integers $n\ge n_0(C)$ and $\theta\in\R$.
\end{proposition}

\begin{proof}
\emph{Step 1 (separation).} Fix an integer $L\ge1$ with $\log2\le\eta L/3$ and let $Q=[2^L]$. Let $T=U_Q\oplus U'_Q$, the direct sum with the block $1$ for $U_Q$ and the block $0$ for $U'_Q$; its alphabet at every leg is $\{0,1\}\times Q$. Let $F$ be an $\mathcal O$-admissible tensor valuation on $V$.

Since $S_Q=\mathrm{Eq}^{\{0,2\}}_Q\boxtimes\mathrm{Eq}^{\{1,3\}}_Q$, $U_Q=\mathrm{Eq}^{\{0,1\}}_Q\boxtimes\mathrm{Eq}^{\{2,3\}}_Q$, $U'_Q=\mathrm{Eq}^{\{0,3\}}_Q\boxtimes\mathrm{Eq}^{\{1,2\}}_Q$, Lemma~\ref{pt:lem:basic}(d) and~\eqref{pt:eq:diag} give
\[
 \begin{gathered}
 F(S_Q;\mathrm{id}_V)=\bigl(d_F(0,2)+d_F(1,3)\bigr)L\log2,\qquad F(U_Q;\mathrm{id}_V)=\bigl(d_F(0,1)+d_F(2,3)\bigr)L\log2,\\
 F(U'_Q;\mathrm{id}_V)=\bigl(d_F(0,3)+d_F(1,2)\bigr)L\log2 .
 \end{gathered}
\]
By~\eqref{fl:eq:4pt} and Lemma~\ref{pt:lem:dsum}, $F(S_Q;\mathrm{id}_V)\le\max(F(U_Q;\mathrm{id}_V),F(U'_Q;\mathrm{id}_V))\le F(T;\mathrm{id}_V)$. As $S_Q$, $T$ are integral and nonzero, Theorem~\ref{pc:thm:sep} gives $S_Q\trianglelefteq_{\mathcal O}T$.

\emph{Step 2 (threshold).} By~\eqref{pc:eq:defO} for $\eta/3$ there is $n_1\in\mathcal O^{\le}$, $n_1\ge1$, with $\mathfrak A^\circ_l(S_Q,T;\eta/3,C')$ for all $C'\ge1$ and integers $l\ge n_1(C')$. Put
\[
 n_0(C)=\max\Bigl(Ln_1(2LC)+L,\ \frac{3L\log4}{\eta}\Bigr)\qquad(C\ge1).
\]
Since $Ln_1(2LC)+L\le2Ln_1(2LC)+2LC$, \eqref{pc:eq:thr} gives $n_0\in\mathcal O^{\le}$. Let $C\ge1$, $n\ge n_0(C)$ an integer, $\theta\in\R$, and write $n=Ll+r$ with $0\le r<L$. Then $n/L\ge n_1(2LC)+1\ge2$, so $l\ge\max(n_1(2LC),1)$ and
\begin{equation}\label{fl:eq:nl}
 n<L(l+1)\le2Ll .
\end{equation}

\emph{Step 3 (expansion of the blocks).} By $\mathfrak A^\circ_l(S_Q,T;\eta/3,2LC)$ for $\theta$ there are $J\le e^{\eta l/3}$, sign matrices $A_{j,u}$ with first index ranging over $Q^l$ and columns by $(\{0,1\}\times Q)^l$, integers $h_j\ge0$ $(j\le J)$ and an integral $Z$ with, by~\eqref{fl:eq:nl},
\begin{equation}\label{fl:eq:appl}
 \Bigl|\theta S_Q^{\otimes l}(x)-\sum_{j\le J}2^{-h_j}\bigl((\otimes_uA_{j,u})T^{\otimes l}\bigr)(x)-Z(x)\Bigr|\le e^{-2LCl}\le e^{-Cn}\qquad\bigl(x\in(Q^l)^4\bigr).
\end{equation}
Here $S_Q^{\otimes l}=S_{Q^l}$. Write a letter of $T^{\otimes l}$ at the leg $u$ as $(\omega_u,q_u)$ with $\omega_u\in\{0,1\}^l$, $q_u\in Q^l$. Then $T^{\otimes l}$ vanishes unless $\omega_0=\dots=\omega_3=:\omega$, and then it equals $\prod_{k:\omega_k=1}U_Q(q(k))\prod_{k:\omega_k=0}U'_Q(q(k))$.

Fix $\omega$, let $K_1=\omega^{-1}(1)$, $K_0=\omega^{-1}(0)$, $p_\omega=L|K_1|$, and for $i\in Q^{K_1}$, $i'\in Q^{K_0}$ let $(i,i')\in Q^l$ be the word with these restrictions. The product above is $1$ if and only if there are (unique) $i_{01},i_{23}\in Q^{K_1}$ and $i_{30},i_{12}\in Q^{K_0}$ with
\[
 q_0=(i_{01},i_{30}),\qquad q_1=(i_{01},i_{12}),\qquad q_2=(i_{23},i_{12}),\qquad q_3=(i_{23},i_{30}),
\]
and $0$ otherwise. Identifying $Q^{K_1}$ with $[2^{p_\omega}]$ and $Q^{K_0}$ with $[2^{Ll-p_\omega}]$ by fixed bijections,
\[
 \bigl((\otimes_uA_{j,u})T^{\otimes l}\bigr)(x)=\sum_{\omega\in\{0,1\}^l}\Theta_{j,\omega}(x),
\]
where $\Theta_{j,\omega}$ is the four-cycle tensor of size $(p_\omega,Ll)$ on $Q^l$ with the tables
\[
 t_u(x_u,i,i')=A_{j,u}\bigl(x_u,(\omega,(i,i'))\bigr)\in\{0,\pm1\}.
\] With~\eqref{fl:eq:appl} this is $\mathfrak M_{Q^l}(Ll,J2^l,\theta,e^{-Cn})$.

\emph{Step 4 (the remaining digits).} Fix a bijection $[2^n]\to Q^l\times[2^r]$. Lemma~\ref{fl:lem:cycle}(c) with $R=[2^r]$ and then (a) with $Ll\le n$ give $\mathfrak M_{[2^n]}(n,J2^l4^r,\theta,e^{-Cn})$. Finally
\[
 J\le e^{\eta l/3}\le e^{\eta n/3},\qquad2^l=e^{l\log2}\le e^{\eta Ll/3}\le e^{\eta n/3},\qquad4^r\le4^L=e^{L\log4}\le e^{\eta n/3},
\]
the last since $n\ge3L\log4/\eta$; so $J2^l4^r\le e^{\eta n}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pm:inp:4pt}]
Let $\delta>0$ and $C\in\N$ be as in Proposition~\ref{pm:inp:obs}, and suppose that every admissible tensor valuation on $\{0,1,2,3\}$ satisfies~\eqref{fl:eq:4pt}. Proposition~\ref{fl:prop:cycle} with $\mathcal O=\mathcal O_{\rm univ}$ and $\eta=\delta\log2$ gives $n_0$.

Choose $N\ge n_0(2C+1)$ among the infinitely many $N$ of Proposition~\ref{pm:inp:obs}. With $\theta=2^{-CN}$, Proposition~\ref{fl:prop:cycle} gives $\mathfrak M_{[2^N]}(N,e^{\delta N\log2},2^{-CN},e^{-(2C+1)N})$, and
\[
 e^{\delta N\log2}=2^{\delta N},\qquad e^{-(2C+1)N}\le e^{-2CN\log2}=2^{-2CN},
\]
so $\mathfrak M_{[2^N]}(N,2^{\delta N},2^{-CN},2^{-2CN})$ holds, contrary to Proposition~\ref{pm:inp:obs}. Hence some admissible tensor valuation $F$ on $\{0,1,2,3\}$ violates~\eqref{fl:eq:4pt}, which is the assertion.
\end{proof}


\clearpage
\paperpart{The finite obstruction}\label{part:finite}
\medskip\noindent Proposition~\ref{pm:inp:obs} asks whether the scaled indicator of $x_0=x_2$, $x_1=x_3$ can be approximated modulo integers by a short sum of four-cycle expressions. The proof passes from the two diagonal identities to tables, word equalities and a rank contradiction.

\section{The cubic threshold and diagonal identities}\label{nf:heading271}
\sectionopening{In this section, we argue by contradiction. Failure of the finite obstruction gives a cubic comparison, from which we deduce the two diagonal identities. We begin in \S\ref{od:sss:defs} with common notation for the finite obstruction.}

\subsection{Common notation for the finite obstruction}\label{od:sss:defs}
We fix the notation used in the following sections for the proof of Proposition~\ref{pm:inp:obs} (\S\ref{pm:sss:inputs}). The proof is by contradiction: the failure of the conclusion of Proposition~\ref{pm:inp:obs} gives two integer identities, Assertions~(C) and~(P) of Definition~\ref{od:def:CP}, for a four-cycle array and for permutation arrays, and Proposition~\ref{oe:inp:incomp} asserts that these two identities are incompatible; its proof is a finite argument on matrices with entries in a Laurent ring, given in \S\S\ref{q3:sss:cubic}--\ref{oe:sss:close}.

We define sign contractions on multigraphs and the integer identity (Definitions~\ref{od:def:contr}, \ref{od:def:int}, \ref{od:def:CP}); the Laurent ring with its norms and truncations (Definitions~\ref{od:def:laurent}, \ref{od:def:frame}); the low-rank and local comparisons of arrays and the matrix chains (Definitions~\ref{od:def:compare}, \ref{od:def:chain}); binary arrays, formula sizes and translated formulas (Definitions~\ref{od:def:tables}--\ref{od:def:subst}); and the boxes and the three record indicators (Definitions~\ref{od:def:box}, \ref{od:def:records}).

Only elementary lemmas are proved here (Lemmas~\ref{od:lem:close}, \ref{od:lem:contr}, \ref{od:lem:norm}, \ref{od:lem:count}, \ref{od:lem:trunc}). In \cite{abcQ} this notation is introduced in \S\S36.4, 36.6, 37.1, 37.3, 37.4, 38.2, 38.4, 41.1, 41.2 and~42.1.

\emph{Conventions.} $[m]=\{0,\dots,m-1\}$ for $m\in\N$. For a statement $\mathsf P$, $[\mathsf P]\in\{0,1\}$ is its indicator, read in whichever ring is needed. For $x\in\R$, $\|x\|_{\R/\Z}=\min_{z\in\Z}|x-z|$. For $\varepsilon\ge0$ and $a,b\in\Q$ we write
\begin{equation}\label{od:eq:close}
 a\equiv_\varepsilon b\quad:\Longleftrightarrow\quad\exists z\in\Z:\ |a-b-z|\le\varepsilon\quad\Longleftrightarrow\quad\|a-b\|_{\R/\Z}\le\varepsilon .
\end{equation}
For arrays $A,B$ on the same index set, $A\equiv_\varepsilon B$ means $A(x)\equiv_\varepsilon B(x)$ for all $x$; $\|A\|_\infty=\max_x|A(x)|$.

\begin{lemma}\label{od:lem:close}
For $a,b,c,d\in\Q$ and $\varepsilon,\eta\ge0$: (a) $a\equiv_\varepsilon b\Leftrightarrow b\equiv_\varepsilon a\Leftrightarrow a+d\equiv_\varepsilon b+d$; (b) $a\equiv_\varepsilon b$, $\varepsilon\le\eta$ $\Rightarrow$ $a\equiv_\eta b$; (c) $a\equiv_\varepsilon b$, $b\equiv_\eta c$ $\Rightarrow$ $a\equiv_{\varepsilon+\eta}c$; (d) $a-b\in\Z$ $\Rightarrow$ $a\equiv_0 b$.
\end{lemma}
\begin{proof}
(a) $|b-a-(-z)|=|a-b-z|$ and $(a+d)-(b+d)=a-b$. (b) is clear. (c) $|a-c-(z+z')|\le|a-b-z|+|b-c-z'|\le\varepsilon+\eta$. (d) take $z=a-b$.
\end{proof}

\paragraph{Sign contractions and the integer identity}
\begin{definition}[Sign contractions]\label{od:def:contr}
A \emph{multigraph} is $(V,P,\partial)$ with $V,P$ finite and $\partial:P\times\{0,1\}\to V$; $p\in P$ is an edge from $\partial(p,0)$ to $\partial(p,1)$, and $p$ is \emph{incident} to $v$ if $v\in\{\partial(p,0),\partial(p,1)\}$. Let $l:P\to\N$ (the \emph{lengths}), $Y_l=\prod_{p\in P}[2^{l_p}]$, and let $X_v$ $(v\in V)$ be finite sets.

An array $t:\prod_{v\in V}X_v\to\Z$ is a \emph{sign contraction of lengths $l$} if there are $A_v:X_v\times Y_l\to\{-1,0,1\}$ $(v\in V)$ such that $A_v(x,y)=A_v(x,y')$ whenever $y_p=y'_p$ for all $p$ incident to $v$, and
\begin{equation}\label{od:eq:contr}
 t(x)=\sum_{y\in Y_l}\prod_{v\in V}A_v(x_v,y)\qquad\Bigl(x\in\prod_vX_v\Bigr).
\end{equation}
The \emph{four-cycle} is $V=P=[4]$ with $\partial(0,\cdot)=(0,1)$, $\partial(1,\cdot)=(2,3)$, $\partial(2,\cdot)=(0,3)$, $\partial(3,\cdot)=(1,2)$ (edges $01,23,03,12$). For $k,D\ge1$ and $g=(g_0,\dots,g_{D-1})\in(\F_2^k)^D$ the \emph{Cayley multigraph} $\mathrm{Cay}(g)$ is $V=\F_2^k$, $P=V\times[D]$, $\partial((v,i),0)=v$, $\partial((v,i),1)=v+g_i$.
\end{definition}

\begin{lemma}\label{od:lem:contr}
Let $t$ be a sign contraction of lengths $l$ on $(V,P,\partial)$. (a) $|t(x)|\le2^{\sum_pl_p}$. (b) If $V\ne\emptyset$, then $0$ and $-t$ are sign contractions of lengths $l$. (c) For $0\le p\le N$, $h\ge0$ and tables $t_u$ $(u\in[4])$ as in Proposition~\ref{pm:inp:obs}, $2^h\Theta_t$ is a sign contraction of lengths $(p,p,N-p,N-p)$ on the four-cycle with $X_v=[2^N]$; conversely every such sign contraction equals $2^h\Theta_t$ for some tables $t_u$.
\end{lemma}
\begin{proof}
(a) Each product in \eqref{od:eq:contr} lies in $\{-1,0,1\}$ and $|Y_l|=2^{\sum_pl_p}$. (b) Fix $v_0\in V$; replacing $A_{v_0}$ by $0$, resp.\ by $-A_{v_0}$, keeps the incidence condition and gives $0$, resp.\ $-t$. (c) Edge $0$ ($01$, length $p$) carries $i_{01}$, edge $1$ ($23$, length $p$) carries $i_{23}$, edge $2$ ($03$, length $N-p$) carries $i_{30}$, edge $3$ ($12$, length $N-p$) carries $i_{12}$.

The edges incident to $0,1,2,3$ are $\{0,2\},\{0,3\},\{1,3\},\{1,2\}$, so $A_0(x_0,y)=t_0(x_0,i_{01},i_{30})$, $A_1(x_1,y)=t_1(x_1,i_{01},i_{12})$, $A_2(x_2,y)=t_2(x_2,i_{23},i_{12})$, $A_3(x_3,y)=t_3(x_3,i_{23},i_{30})$ is the general family of functions with the incidence condition, and \eqref{od:eq:contr} is $2^h\Theta_t$.
\end{proof}

\begin{definition}[Integer identity]\label{od:def:int}
Let $X$ be a finite set, $a:X\to\Z$, $\mathcal T$ a set of arrays $X\to\Z$ and $J,L,H,A,Z_0\in\N$. We say that $a$ satisfies $\mathrm{Int}(\mathcal T;J,L,H,A,Z_0)$ if there are $t_1,\dots,t_J\in\mathcal T$, $h_1,\dots,h_J\in\Z\cap[-L,H)$ and $E,Z:X\to\Z$ with, for all $x\in X$,
\begin{equation}\label{od:eq:int}
 a(x)=\sum_{j=1}^J2^{h_j}t_j(x)+2^{-L}E(x)+2^HZ(x),\qquad|2^{-L}E(x)|\le2^{-A},\qquad|Z(x)|\le2^{Z_0}.
\end{equation}
\end{definition}

\begin{definition}[The two assertions]\label{od:def:CP}
For $N\ge0$ let $S_N(x)=[x_0=x_2,\ x_1=x_3]$ on $X=[2^N]^4$ (as in Proposition~\ref{pm:inp:obs}) and let $\mathcal T^{\rm cyc}_N$ be the set of arrays on $[2^N]^4$ that are, for some $0\le p\le N$, sign contractions of lengths $(p,p,N-p,N-p)$ on the four-cycle.
\begin{itemize}
\item[(C)] For every integer $\rho\ge1$ there are $n_0,\beta\in\N$ such that for all integers $C,C'\ge1$ and $n\ge n_0(C+C')^3$, $S_n$ satisfies $\mathrm{Int}(\mathcal T^{\rm cyc}_n;\,2^{\lfloor n/\rho\rfloor},(C+\beta)n,C'n,Cn,\beta n)$.
\item[(P)] There is $K\in\N$ such that for all $\nu,k_0\in\N$ there are $k\ge k_0$, $D\ge1$, $g\in(\F_2^k)^D$ and $\beta,l\in\N$ with $D^\nu\le2^k$, $D\le\beta$, $g_0,\dots,g_{D-1}$ spanning $\F_2^k$, $lD\le K\beta$, and $n_0,b\in\N$ such that for all integers $C,C'\ge1$, $n\ge n_0(C+C')^3$ and every permutation $\pi$ of $\F_2^k$ the array
\[
 a_\pi(x)=[\,\forall v\in\F_2^k:\ x_{v,2}=x_{\pi(v),1}\,],\qquad x=(x_{v,1},x_{v,2})_{v\in\F_2^k}\in\prod_{v\in\F_2^k}[2^{\beta n}]^2,
\]
satisfies $\mathrm{Int}(\mathcal T;\,(C+C'+b)n,(C+b)n,C'n,Cn,bn)$, where $\mathcal T$ is the set of sign contractions on $\mathrm{Cay}(g)$ with all lengths $ln$ and $X_v=[2^{\beta n}]^2$.
\end{itemize}
\end{definition}

\paragraph{The Laurent ring}
\begin{definition}[Laurent ring, norms, truncations]\label{od:def:laurent}
Let $\Z^{(\N)}$ be the group of finitely supported $\alpha:\N\to\Z$, and $\mathcal R=\Z[\Z^{(\N)}]=\Z[X_0^{\pm1},X_1^{\pm1},\dots]$, $W=\sum_\alpha w_\alpha X^\alpha$. Put
\[
 |\alpha|_1=\sum_i|\alpha_i|,\qquad S(\alpha)=\sum_i\alpha_i,\qquad S_j(\alpha)=\sum_{i\le j}\alpha_i ,
\]
and $\mathrm{supp}\,W=\{\alpha:w_\alpha\ne0\}$. For $(\sigma,d)\in\{-1,0,1\}\times\Z$ and $i\in\N$, $\sigma X_i^d$ is a \emph{signed monomial}; $W$ is a \emph{sign} if $W\in\{-1,0,1\}\subset\mathcal R$.
\begin{enumerate}
\item For $0\le i\le j$, $\mathcal R_{[i,j)}$ is the set of $W$ with $\alpha_t=0$ for all $\alpha\in\mathrm{supp}\,W$ and $t\notin[i,j)$; $\mathcal R_{<j}=\mathcal R_{[0,j)}$.
\item For $D\ge1$: $|W|_D=\sum_\alpha|w_\alpha|\,2^{|\alpha|_1/D}$.
\item For a condition $\mathsf P$ on $\Z^{(\N)}$: $[W]_{\mathsf P}=\sum_{\alpha:\mathsf P(\alpha)}w_\alpha2^{-S(\alpha)}\in\Q$, and $\mathrm{ev}\,W=[W]_{\rm true}$ (substitution $X_i=1/2$).
\item For \emph{ceilings} $H=(H_j)_{j\in\N}$, $H_j\in\N$, and $i\in\N$, the \emph{truncation} is $\mathcal T_iW=[W]_{\mathsf P_i}$ with $\mathsf P_i(\alpha):\Leftrightarrow 0<S_j(\alpha)\le H_j$ for all $j<i$. Thus $\mathcal T_0=\mathrm{ev}$.
\item For $i\in\N$ and $W,W'\in\mathcal R$: $W'\sim_iW$ if $[LW']_{\mathsf P}=[LW]_{\mathsf P}$ for every $L\in\mathcal R$ and every condition $\mathsf P$ with $\mathsf P(\alpha+de_i)\Leftrightarrow\mathsf P(\alpha)$ $(\alpha\in\Z^{(\N)},d\in\Z)$; here $e_i$ is the $i$-th unit vector.
\item For $k\in\Z$ and $q\in\Q$: $q\in2^k\Z$ means $q=2^kz$ with $z\in\Z$.
\end{enumerate}
All these notions are applied to arrays entrywise.
\end{definition}

\begin{lemma}\label{od:lem:norm}
Let $D\ge1$, $W,W'\in\mathcal R$. (a) $|W+W'|_D\le|W|_D+|W'|_D$, $|WW'|_D\le|W|_D|W'|_D$, $|\sigma|_D=|\sigma|$ for $\sigma\in\Z$, and $|W|_D\le1$ if $W$ is a sign. (b) For finite families, $|\sum_{c\in C}W_c|_D\le|C|\max_c|W_c|_D$ and $|\prod_{c\in C}W_c|_D\le\prod_c|W_c|_D$; in particular $|W_c|_D\le2^b$ for all $c$ gives $|\sum_cW_c|_D\le2^{a+b}$ if $|C|\le2^a$, and $|\prod_cW_c|_D\le2^{|C|b}$. (c) $|X_0^h|_D=2^{h/D}\le2^{\lfloor h/D\rfloor+1}$ for $h\in\N$. (d) $\mathcal R_{[i,j)}$ is a subring, $\mathcal R_{[i,j)}\subseteq\mathcal R_{[i',j')}$ for $i'\le i\le j\le j'$, and $X_0^h\in\mathcal R_{<1}$. (e) $W\mapsto[W]_{\mathsf P}$ is $\Z$-linear and $|[W]_{\mathsf P}|\le\sum_{\alpha:\mathsf P(\alpha)}|w_\alpha|2^{-S(\alpha)}$.
\end{lemma}
\begin{proof}
(a) The coefficients satisfy $|w_\alpha+w'_\alpha|\le|w_\alpha|+|w'_\alpha|$ and
\[
 |(WW')_\gamma|\le\sum_{\alpha+\beta=\gamma}|w_\alpha||w'_\beta|,
\]
and $2^{|\alpha+\beta|_1/D}\le2^{|\alpha|_1/D}2^{|\beta|_1/D}$. A sign has $|\alpha|_1=0$. (b) follows from (a) by induction. (c) $|(h,0,0,\dots)|_1=h$ and $h/D<\lfloor h/D\rfloor+1$. (d) $\mathrm{supp}(WW')\subseteq\mathrm{supp}\,W+\mathrm{supp}\,W'$. (e) is the definition.
\end{proof}

\begin{lemma}\label{od:lem:count}
Let $D\ge1$, $h,i\in\N$ and $W\in\mathcal R_{<i}$ with $|W|_D\le2^h$. Then $|\alpha|_1\le Dh$ for $\alpha\in\mathrm{supp}\,W$, and $\mathrm{supp}\,W$ lies in a set of at most $(2Dh+1)^i$ exponents depending only on $(D,h,i)$.
\end{lemma}
\begin{proof}
For $\alpha\in\mathrm{supp}\,W$, $|w_\alpha|\ge1$, so $2^{|\alpha|_1/D}\le|W|_D\le2^h$. Hence $\alpha\in\{\alpha:\alpha_t=0\ (t\ge i),\ |\alpha_t|\le Dh\ (t<i)\}$, a set with at most $(2\lfloor Dh\rfloor+1)^i\le(2Dh+1)^i$ elements.
\end{proof}

\begin{lemma}\label{od:lem:trunc}
Let $H$ be ceilings and $i\in\N$. (a) $\mathcal T_i$ is $\Z$-linear. (b) If $i\ge1$, $W\in\mathcal R_{<i}$, $j\ge i$ and $H_t\ge H_{i-1}$ for $i\le t<j$, then $\mathcal T_jW=\mathcal T_iW$; this holds in particular if $\mathfrak F$ is flat on $[i,j)$ (Definition~\ref{od:def:frame}). (c) If $W'\sim_iW$ and $\mathsf P$ does not depend on $\alpha_i$, then $[LW']_{\mathsf P}=[LW]_{\mathsf P}$; in particular $\mathcal T_i(LW')=\mathcal T_i(LW)$ for all $L\in\mathcal R$.
\end{lemma}
\begin{proof}
(a) $\mathcal T_i=[\,\cdot\,]_{\mathsf P_i}$ is $\Z$-linear by Lemma~\ref{od:lem:norm}(e). (b) For $\alpha$ with $\alpha_t=0$ $(t\ge i)$ and $i\le t<j$: $S_t(\alpha)=S_{i-1}(\alpha)$, so $0<S_{i-1}(\alpha)\le H_{i-1}$ implies $0<S_t(\alpha)\le H_t$; thus $\mathsf P_j(\alpha)\Leftrightarrow\mathsf P_i(\alpha)$ on $\mathrm{supp}\,W$. (c) $\mathsf P_i$ reads only $S_j(\alpha)$ for $j<i$, hence not $\alpha_i$; apply the definition of $\sim_i$.
\end{proof}

\paragraph{Truncation data and comparisons}
\begin{definition}[Truncation data]\label{od:def:frame}
A \emph{truncation datum} is $\mathfrak F=(H,D,s,\Delta)$ with ceilings $H=(H_j)_j$, $D\ge1$ and $s,\Delta\in\N$ (the precision and the rank exponent). Put $\rho(h,i)=2(2Dh+1)^i$ for $h,i\in\N$; it is nondecreasing in $i$. For $1\le i\le i'$ and $h\in\N$, $\mathfrak F$ is \emph{flat at height $h$ on $[i,i')$} if $H_{i-1}\le h$ and $H_j=h$ for $i\le j<i'$; then it is flat at height $h$ on $[j,j')$ for all $i\le j\le j'\le i'$.
\end{definition}

The last assertion holds since $H_{j-1}=h$ for $j>i$ and $H_{i-1}\le h$.

\begin{definition}[Comparisons]\label{od:def:compare}
Fix a truncation datum $\mathfrak F=(H,D,s,\Delta)$.
\begin{enumerate}
\item A table $T:X\times Y\to\mathcal R$ has a \emph{factorization of length $a$} $(a\in\R)$ if
\[
 T(x,y)=\sum_{m\in M}A_m(x)B_m(y)
\]
with $M$ finite, $|M|\le a$, $A_m:X\to\mathcal R$, $B_m:Y\to\mathcal R$.
\item Let $X,Y,Z,T$ be finite sets, $i,c\in\N$, $a\in\R$. A \emph{test of type $(i,c,a)$} is $L:X\times Y\times Z\times T\times T\to\mathcal R_{<i}$ with $\sum_{z,t,t'}|L(x,y,z,t,t')|_D\le2^c$ for all $(x,y)$, such that both groupings $(x,t)\mid(y,z,t')$ and $(x,z,t)\mid(y,t')$ of $L$ have factorizations of length $a$. For $\Phi:Z\times T\times T\to\mathcal R$ put $(L\Phi)(x,y)=\sum_{z,t,t'}L(x,y,z,t,t')\Phi(z,t,t')$.
\item For $h,k\in\N$, $r\in\R$ and $A,B:X\times Y\to\Q$ we write $A\leadsto_{k,r}B$ (at $(s,h)$) if there is $P\in\Q^{X\times Y}$ with
\[
 \operatorname{rank}P\le r,\qquad\|P\|_\infty\le k2^{h+1},\qquad A\equiv_{2k2^{-s}}B+P .
\]
\item For $h,i,k,c\in\N$ and $\Phi,\Phi':Z\times T\times T\to\mathcal R$ we write $\Phi\Longrightarrow_{i,k,c}\Phi'$ (at height $h$) if for all finite $X,Y$, all $a\ge0$ and all tests $L$ of type $(i,c,a)$,
\begin{equation}\label{od:eq:local}
 \mathcal T_i(L\Phi)\ \leadsto_{k,\;k\rho(h,i+k)a|T|/2^\Delta}\ \mathcal T_{i+k}(L\Phi')\qquad(\text{at }(s,h)).
\end{equation}
\end{enumerate}
For a scalar $f:Z\to\mathcal R$ we use $T=\{\ast\}$ and identify $f$ with $(z,\ast,\ast)\mapsto f(z)$.
\end{definition}

\begin{definition}[Chains]\label{od:def:chain}
Let $\Gamma,S,O,T,X,Y$ be finite, $B\in\N$, $e_j:S\to O\times T$ bijections $(j<B)$, $P:\Gamma\times X\times S\to\mathcal R$, $Q:\Gamma\times Y\times S\to\mathcal R$ (the end arrays) and cells $C_j:(\Gamma\times O\times O)\times T\times T\to\mathcal R$ $(j<B)$. The \emph{chain} is
\begin{equation}\label{od:eq:chain}
 \mathcal M(C)(x,y)=\sum_{\gamma\in\Gamma}\ \sum_{s_0,\dots,s_B\in S}P(\gamma,x,s_0)\,Q(\gamma,y,s_B)\prod_{j<B}C_j\bigl((\gamma,o_j,o'_j),t_j,t'_j\bigr),
\end{equation}
where $(o_j,t_j)=e_j(s_j)$ and $(o'_j,t'_j)=e_j(s_{j+1})$. Equivalently, with the matrices $C_j^\gamma(u,v)=C_j((\gamma,o,o'),t,t')$ for $e_j(u)=(o,t)$, $e_j(v)=(o',t')$, $\mathcal M(C)=\sum_\gamma P_\gamma C_0^\gamma\cdots C_{B-1}^\gamma Q_\gamma^{\mathsf t}$.
\end{definition}

\paragraph{Binary arrays and formulas}
Let $\F=\F_2=\{0,1\}$ and $G_d=\F^d$ $(d\in\N)$, an additive group. For a finite set $\iota$ an \emph{array over $G_T$ with $\iota$ digits per site} is $x:G_T\to\F^\iota$; the elements $g\in G_T$ are the \emph{sites}. A \emph{word} of length $2^l$ is $w:G_l\to\F$. For $a\in\F^n$, $\mathrm{num}(a)=\sum_{i<n}2^ia_i$; this is a bijection $\F^n\to[2^n]$. A map $r:\F^\iota\to\F$ is \emph{unary} if $r(x)=\phi(x_i)$ for some $i\in\iota$ and $\phi:\F\to\F$.

\begin{definition}[Table families and factors]\label{od:def:tables}
A \emph{table family} $\mathcal V$ consists of an arity $a\in\N$, a finite set $\mathcal V$, a variable index $i:\mathcal V\to\N$ and tables $\phi_v:\F^a\to\{-1,0,1\}\times\Z$. It is \emph{bounded by $D$ on $[i_0,i_1)$} if $i_0\le i(v)<i_1$ and $|\phi_v(\cdot)_2|\le D$ for all $v$.

The \emph{empty family} $\mathcal V_\emptyset$ has $a=0$, $\mathcal V=\emptyset$. $\mathcal V$ \emph{offers $\psi:\F^\kappa\to\{-1,0,1\}\times\Z$ at $i$} if there are $v\in\mathcal V$ with $i(v)=i$ and an injection $\epsilon:\kappa\hookrightarrow[a]$ with $\phi_v(w)=\psi(w\circ\epsilon)$ for all $w\in\F^a$; $\mathcal V\le\mathcal V'$ if $\mathcal V'$ offers each $\phi_v$ at $i(v)$.

A \emph{factor} has the slots $[3]\sqcup[a]$; slot values are written $w=(w_0,w_1,w_2;w'_0,\dots,w'_{a-1})$. A factor is either
\begin{itemize}
\item a \emph{ternary factor} $\sigma:\F^3\to\{-1,0,1\}$, with value $\sigma(w_0,w_1,w_2)$ on slot values $w$, or
\item a \emph{table factor} $(v,\gamma,(f_k)_{k<a})$ with $v\in\mathcal V$ and $\gamma,f_k:\F\to\F$, with value $\sigma X_{i(v)}^d$, $(\sigma,d)=\phi_v\bigl((f_k(w'_k))_{k<a}\bigr)$, if $\gamma(w_0)=1$, and value $1$ otherwise.
\end{itemize}
\end{definition}

\begin{definition}[Formula size]\label{od:def:size}
Let $\mathcal V$ be a table family and $s\in\N$.
\begin{enumerate}
\item $\Phi:\F^\iota\to\mathcal R$ has \emph{size} $\le s$ (over $\mathcal V$) if there are finite sets $A$ (auxiliary digits) and $C$ (factors) with $|A|,|C|\le s$, factors $f_c$ and maps $\mathrm{arg}_c:[3]\sqcup[a]\to\iota\sqcup A$ $(c\in C)$ with
\[
 \Phi(x)=\sum_{u\in\F^A}\prod_{c\in C}f_c\bigl((x\sqcup u)\circ\mathrm{arg}_c\bigr)\qquad(x\in\F^\iota).
\]
Over $\mathcal V_\emptyset$ we speak of \emph{plain size}.
\item $\Theta:(\F^\iota)^{G_T}\to\mathcal R$ is a \emph{translated formula of size} $\le s$ if there are $A,C$ with $|A|,|C|\le s$, factors $f_c$ and $\mathrm{arg}_c=(d_c,j_c):[3]\sqcup[a]\to G_T\times(\iota\sqcup A)$ with
\[
 \Theta(x)=\sum_{u:G_T\to\F^A}\ \prod_{g\in G_T}\prod_{c\in C}f_c\Bigl(\bigl((x\sqcup u)(g+d_c(\tau))\bigr)_{j_c(\tau)}\ :\ \tau\in[3]\sqcup[a]\Bigr).
\]
\item A family $(\Phi_\lambda)_{\lambda\in I}$ of maps $(\F^\iota)^{G_T}\to\mathcal R$ has \emph{translated size $s$ with $\alpha$ parameters} if there are a finite set $\delta$ with $|\delta|\le\alpha$, a translated formula $\Theta$ of size $\le s$ on $\delta\sqcup\iota$ digits per site and $d_\lambda:G_T\to\F^\delta$ with $\Theta(d_\lambda\sqcup x)=\Phi_\lambda(x)$ for all $\lambda,x$. A single map is the case $|I|=1$.
\item $g:\F^\iota\to\F^\kappa$ has \emph{graph size} $\le s$ if $x\mapsto[x_\kappa=g(x_\iota)]$ on $\F^{\iota\sqcup\kappa}$ has plain size $\le s$.
\end{enumerate}
\end{definition}

\begin{definition}[Local substitution]\label{od:def:subst}
For $f:(\F^\iota)^{G_T}\to\mathcal R$, $g:(\F^\kappa)^{G_T}\to\mathcal R$ and $s,\alpha,a\in\N$ we write $f\hookrightarrow_{s,\alpha,a}g$ if there are a finite set $A$ with $|A|\le a$, $L:(\F^{\iota\sqcup A})^{G_T}\to\mathcal R$ of translated size $s$ with $\alpha$ parameters over $\mathcal V_\emptyset$ with sign values, and $r:\F^{\iota\sqcup A}\to\F^\kappa$ with unary coordinates $r(\cdot)_k$, such that
\[
 f(x)=\sum_{u:G_T\to\F^A}L(x\sqcup u)\;g\bigl(g'\mapsto r((x\sqcup u)(g'))\bigr).
\]
\end{definition}

\paragraph{Boxes and records}
\begin{definition}[Boxes]\label{od:def:box}
A \emph{box tuple} is $p=(k_p,m_p,s_p,\alpha_p,a_p)\in\N^5$; tuples are added and compared componentwise. Fix a truncation datum $\mathfrak F=(H,D,s,\Delta)$, a table family $\mathcal V$ and $T\in\N$. For $f:(\F^\iota)^{G_T}\to\mathcal R$ and $h,i\in\N$, $\mathrm{Box}_{h,i}(p,f)$ means: there are a finite set $S$ with $|S|\le a_p$ and $B:(\F^{\iota\sqcup(\{0,1\}\times S)})^{G_T}\to\mathcal R$ of translated size $s_p$ with $\alpha_p$ parameters over $\mathcal V$ with
\[
 |B(x)|_D\le2^{m_p2^T},\qquad B(x)\in\mathcal R_{<i+k_p}\qquad\text{for all }x,
\]
such that for every $c\in\N$ with $c+m_p2^T+s\le h$, at height $h$,
\[
 \bigl(z,u,v\bigr)\mapsto f(z)\,[u=v]\ \Longrightarrow_{i,k_p,c}\ \bigl(z,u,v\bigr)\mapsto B(z\sqcup u\sqcup v)\qquad(z\in(\F^\iota)^{G_T},\ u,v\in(\F^S)^{G_T}),
\]
where $z\sqcup u\sqcup v$ puts $u$ on $\{0\}\times S$ and $v$ on $\{1\}\times S$; here $Z=(\F^\iota)^{G_T}$ and $T=(\F^S)^{G_T}$ in Definition~\ref{od:def:compare}. Further, $f\to_{i,c,p}g$ (for $g:(\F^\kappa)^{G_T}\to\mathcal R$) means: there are $A$ with $|A|\le a_p$, $L:(\F^{\iota\sqcup A})^{G_T}\to\mathcal R$ of translated size $s_p$ with $\alpha_p$ parameters over $\mathcal V$, with $|L(x)|_D\le2^{m_p2^T}$, $L(x)\in\mathcal R_{<i+k_p}$, and $r:\F^{\iota\sqcup A}\to\F^\kappa$ with unary coordinates such that for every $h$, at height $h$, the scalars satisfy $f\Longrightarrow_{i,k_p,c}\bigl(z\mapsto\sum_{u}L(z\sqcup u)\,g(g'\mapsto r((z\sqcup u)(g')))\bigr)$.
\end{definition}

\begin{definition}[Records and the three indicators]\label{od:def:records}
Let $J$ (records), $\tau$ (name digits) and $\kappa$ (word digits) be finite sets. A \emph{record datum} is $c:J\to\F^{\{\mathrm{act},\mathrm{side}\}\sqcup\tau}$ together with words $w:J\to\F^\kappa$; record $j$ is \emph{active} if $c_j(\mathrm{act})=1$, has side $c_j(\mathrm{side})$ and name $c_j|_\tau$. Records $i,j$ are \emph{mates}, $i\approx j$, if both are active with equal names.

The datum is \emph{matched}, $\mathrm{Mt}(c)$, if every active $i$ has a mate $j$ of the opposite side such that every mate of $i$ is $i$ or $j$. Put
\[
 \mathsf m_J(c,w)=\bigl[\mathrm{Mt}(c)\ \text{and}\ (i\approx j\Rightarrow w_i=w_j)\bigr],\qquad\mathsf k_J(c',w)=\bigl[c'_i=c'_j\Rightarrow w_i=w_j\ (i,j\in J)\bigr]
\]
for $c':J\to\F^\tau$. For finite $Q$ and arrays over $G_T$:
\begin{align*}
 \mathsf{Match}_{J,\tau,\kappa}(x)&=\mathsf m_{G_T\times J}\bigl((g,j)\mapsto x(g)_j\bigr),\\
 \mathsf{Loc}_{Q,J,\tau,\kappa}(x)&=\prod_{g\in G_T}\prod_{q\in Q}\mathsf m_J\bigl(j\mapsto x(g)_{q,j}\bigr),\\
 \mathsf{Cons}_{Q,J,\tau,\kappa}(x)&=\prod_{g\in G_T}\prod_{q\in Q}\mathsf k_J\bigl(j\mapsto x(g)_{q,j}\bigr),
\end{align*}
where $x(g)_j$, resp.\ $x(g)_{q,j}$, is a record (flags, name, word) for $\mathsf{Match}$ and $\mathsf{Loc}$, and a pair (name in $\F^\tau$, word) for $\mathsf{Cons}$. All three take values in $\{0,1\}$. For $W,N,\tau,v\in\N$ and a box tuple $p$, $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W,N,\tau,v)$ means $\mathrm{Box}_{h,i}(p,\mathsf{Loc}_{Q,J,\tau',\kappa})$ for all $Q,J,\tau',\kappa$ with $|Q|\le W$, $|J|\le N$, $|\tau'|\le\tau$, $|\kappa|\le v$; similarly $\mathrm{Box}_{h,i}(p,\mathsf{Match};N,\tau,v)$ (all $|J|\le N$, $|\tau'|\le\tau$, $|\kappa|\le v$) and $\mathrm{Box}_{h,i}(p,\mathsf{Cons};W,N,b)$ (all $|Q|\le W$, $|J|\le N$, $|\tau'|+|\kappa|\le b$).
\end{definition}

The indicator of a conjunction is the product of the indicators: $\prod_{c}[\mathsf P_c]=[\forall c:\mathsf P_c]$; in particular $\mathsf{Loc}$ and $\mathsf{Cons}$ are indicators, and $\mathsf{Match}_{J,\tau,\kappa}$ with names read globally over all sites differs from $\mathsf{Loc}_{\{\ast\},J,\tau,\kappa}$, which matches only within a site.

\subsection{The cubic threshold excludes a flat}\label{q3:sss:cubic}
We prove that if the conclusion of Proposition~\ref{pm:inp:obs} fails, then there is no $\mathcal O_3$-admissible flat (Theorem~\ref{q3:thm:noflat}), and hence every $\mathcal O_3$-admissible tensor valuation on four points satisfies the four-point inequality~\eqref{fl:eq:4pt} (Corollary~\ref{q3:cor:4pt}); here $\mathcal O_3$ is the threshold class of \S\ref{pm:sss:notation}.

The failure of Proposition~\ref{pm:inp:obs} gives a decomposition $R_X=L_0+L_1+L_2$ with $L_0$ a short sum of four-cycle tensors (Lemma~\ref{q3:lem:neg}). As in Proposition~\ref{hf:prop:cross}, a grid of cells carrying $R_X$ gives a product $U$ of $2\kappa$ diagonals of length $\kappa$; expanding $R_X$, every remaining term is represented explicitly by products of diagonals along the edges of the four-cycles of the cells (Lemma~\ref{q3:lem:route}), which are placed on a fixed finite set $\Lambda$ (Lemma~\ref{q3:lem:place}) and fed into a power of a direct sum $V$ of diagonals (Lemmas~\ref{q3:lem:graph}, \ref{q3:lem:intoV}, \ref{q3:lem:net}).

The explicit matrices have heights $e^{O(n^2)}$ and the number of terms is $e^{O(C^2\log n)}$, which gives $U\trianglelefteq_{\mathcal O_3}V^{\otimes12000}$ (Lemma~\ref{q3:lem:relax}, Proposition~\ref{q3:prop:comp}); on a flat the value of $U$ exceeds $12000$ times that of $V$. We use the notation of \S\ref{pm:sss:notation}, \S\ref{pt:sss:tensor}, \S\ref{pc:sss:calc}, the four-cycle tensors and the sets $\mathfrak M_X$ of Definition~\ref{fl:def:cycle}, Theorem~\ref{fl:thm:flat}, and the cells, edges, contraction $\Gamma$, tensors $L^{[\tau]}$ and Lemma~\ref{hf:lem:net} of \S\ref{hf:sss:half}. In \cite{abcQ} this is \S\S36.1--36.3.

\begin{theorem}\label{q3:thm:noflat}
If the conclusion of Proposition~\ref{pm:inp:obs} fails, then there is no $\mathcal O_3$-admissible flat.
\end{theorem}

\begin{corollary}\label{q3:cor:4pt}
If the conclusion of Proposition~\ref{pm:inp:obs} fails, then every $\mathcal O_3$-admissible tensor valuation $F$ on $\{0,1,2,3\}$ satisfies~\eqref{fl:eq:4pt}.
\end{corollary}

\begin{proof}
$\mathcal O_3$ is a threshold class: it contains the constants; for $f,g\in\mathcal O_3$, $\max(f,g)\in\mathcal O_3$; and if $f(C)\le n_0C^3$ $(C\ge1)$ and $K\ge1$, then $Kf(KC)+KC\le(K^4n_0+K)C^3$ $(C\ge1)$. If some $\mathcal O_3$-admissible $F$ on $\{0,1,2,3\}$ violates~\eqref{fl:eq:4pt}, Theorem~\ref{fl:thm:flat} with $\mathcal O=\mathcal O_3$, $P=\{0,1,2,3\}$, $a_i=i$ gives an $\mathcal O_3$-admissible flat, contrary to Theorem~\ref{q3:thm:noflat}.
\end{proof}

Theorem~\ref{q3:thm:noflat} is proved at the end of this subsection.

\paragraph*{Products of diagonals on a multigraph.}
Let $V$ be a finite set of legs. A \emph{multigraph} on $V$ is $\mathfrak G=(W,\mathrm{en},a)$ with a finite set $W$, ends $\mathrm{en}(w)=(w^-,w^+)\in V^2$ and sizes $a:W\to\N_{\ge1}$. Put $W(v)=\{w\in W:v\in\{w^-,w^+\}\}$, $A_{\mathfrak G}=\prod_{w\in W}[a_w]$ and
\[
 D_{\mathfrak G}(z)=\prod_{w\in W}\mathbf 1\bigl[z_{w^-}(w)=z_{w^+}(w)\bigr]\qquad\bigl(z\in A_{\mathfrak G}^V\bigr),
\]
an integral tensor with the alphabet $A_{\mathfrak G}$ at every leg. A tensor $S:\prod_vX_v\to\Q$ has a \emph{representation on $\mathfrak G$ with denominator $q\in\N_{\ge1}$} if there are integral matrices $A_v\in\Z^{X_v\times\prod_{w\in W(v)}[a_w]}$ with
\begin{equation}\label{q3:eq:rep}
 q\,S(x)=\sum_{y\in A_{\mathfrak G}}\ \prod_{v\in V}A_v\bigl(x_v,y|_{W(v)}\bigr)\qquad\Bigl(x\in\prod_vX_v\Bigr).
\end{equation}
On the legs $V_4=\{1,2\}\times\{+,-\}$ of \S\ref{mn:sss:min} let $C_4=\{c_{01},c_{12},c_{23},c_{30}\}$ with the ends
\[
 c_{01}=\bigl((1,-),(2,-)\bigr),\quad c_{12}=\bigl((2,-),(1,+)\bigr),\quad c_{23}=\bigl((1,+),(2,+)\bigr),\quad c_{30}=\bigl((2,+),(1,-)\bigr);
\]
for $a:C_4\to\N_{\ge1}$ we write $(C_4,a)$ for this multigraph. We identify $\{0,1,2,3\}$ with $V_4$ by $0\mapsto(1,-)$, $1\mapsto(2,-)$, $2\mapsto(1,+)$, $3\mapsto(2,+)$. Then $S_X=R_X$, and by Definition~\ref{fl:def:cycle} (with $y=(i_{01},i_{12},i_{23},i_{30})$ in~\eqref{q3:eq:rep}) a four-cycle tensor of size $(p,N)$ on $X$ has a representation on $(C_4,a)$ with denominator $1$, where $a(c_{01})=a(c_{23})=2^p$, $a(c_{12})=a(c_{30})=2^{N-p}$, and the matrices are the tables $t_u$.

\begin{lemma}\label{q3:lem:graph}
Let $\mathfrak G=(W,\mathrm{en},a)$ be a multigraph on $V$.
\begin{enumerate}
\item[(a)] If $S$ has a representation on $\mathfrak G$ with denominator $q$, then $qS\preceq_\Z D_{\mathfrak G}$.
\item[(b)] For a tensor valuation $F$ on a set $P$ and $y:V\to P$, $F(D_{\mathfrak G};y)=\sum_{w\in W}d_F(y_{w^-},y_{w^+})\log a_w$.
\item[(c)] If $S,S'$ have representations on $\mathfrak G$, $\mathfrak G'$ with denominators $q,q'$, then $S\otimes S'$ has one on the disjoint union $\mathfrak G\sqcup\mathfrak G'$ with denominator $qq'$. If all $w\in W_0\subseteq W$ have the same ends $(v,v')$, then a representation on $\mathfrak G$ gives one with the same denominator on the multigraph in which $W_0$ is replaced by one edge with the ends $(v,v')$ and the size $\prod_{w\in W_0}a_w$.
\item[(d)] Let $N$ be a finite nonempty set and let $S_\nu$ $(\nu\in N)$ have representations on $(C_4,a)$ with a common denominator $q$. Then $\sum_\nu S_\nu$ has a representation with denominator $q$ on $(C_4,a')$, $a'(c)=|N|a(c)$ $(c\ne c_{30})$, $a'(c_{30})=a(c_{30})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $z_v\in A_{\mathfrak G}$ put
\[
 A'_v(x_v,z_v)=A_v(x_v,z_v|_{W(v)})\prod_{w\notin W(v)}\mathbf 1[z_v(w)=0].
\]
In $\sum_z\prod_vA'_v(x_v,z_v)D_{\mathfrak G}(z)$ the nonzero terms have $z_v(w)=y_w$ $(w\in W(v))$ and $z_v(w)=0$ $(w\notin W(v))$ for a unique $y\in A_{\mathfrak G}$, namely $y_w=z_{w^-}(w)$; so the sum is the right side of~\eqref{q3:eq:rep}.

(b) With the alphabet $A_{\mathfrak G}$ at every leg, $D_{\mathfrak G}=\bigotimes_{w\in W}\mathrm{Eq}^{\{w^-,w^+\}}_{[a_w]}$, all factors nonzero. By (V3) and~\eqref{pt:eq:diag}, $F(D_{\mathfrak G};y)=\sum_wg_F(y|_{\{w^-,w^+\}})\log a_w$, and $g_F(y|_{\{w^-,w^+\}})=d_F(y_{w^-},y_{w^+})$ (if $w^-=w^+$ both sides vanish by (V6)). For $W=\varnothing$ both sides are $0$.

(c) Multiply~\eqref{q3:eq:rep} for $S$ and $S'$:
\[
 qq'(S\otimes S')(x,x')=\sum_{(y,y')}\prod_v(A_v\otimes A'_v)\bigl((x_v,x'_v),(y,y')|_{W(v)\sqcup W'(v)}\bigr).
\]
For the second claim compose the matrices at the legs $v,v'$ with a bijection $\prod_{w\in W_0}[a_w]\to[\prod_{w\in W_0}a_w]$.

(d) Let $A_{\nu,l}$ $(l\in V_4)$ be the matrices for $S_\nu$. Write a letter of $[a'(c)]$, $c\ne c_{30}$, as $(y_c,\nu_c)\in[a(c)]\times N$, and put
\[
 \begin{aligned}
 B_{1,-}(x,(y_{30},y_{01},\nu_{01}))&=A_{\nu_{01},(1,-)}(x,(y_{30},y_{01})),\\
 B_{2,-}(x,(y_{01},\nu_{01},y_{12},\nu_{12}))&=\mathbf 1[\nu_{01}=\nu_{12}]\,A_{\nu_{12},(2,-)}(x,(y_{01},y_{12})),\\
 B_{1,+}(x,(y_{12},\nu_{12},y_{23},\nu_{23}))&=\mathbf 1[\nu_{12}=\nu_{23}]\,A_{\nu_{23},(1,+)}(x,(y_{12},y_{23})),\\
 B_{2,+}(x,(y_{23},\nu_{23},y_{30}))&=A_{\nu_{23},(2,+)}(x,(y_{23},y_{30})).
 \end{aligned}
\]
In~\eqref{q3:eq:rep} for the $B_l$ the indicators force $\nu_{01}=\nu_{12}=\nu_{23}=\nu$, and the sum is $\sum_\nu qS_\nu(x)$.
\end{proof}

\begin{lemma}\label{q3:lem:intoV}
Let $\Lambda\subset\R^2$ be finite with $|\Lambda|\ge2$, $E=\{(p,q)\in\Lambda^2:p\ne q\}$, $u>0$, and $V_u=\bigoplus_{(p,q)\in E}\mathrm{Eq}^{\{p,q\}}_{[n_{pq}]}$ on the legs $\Lambda$, $n_{pq}=\lceil e^{u/|p-q|}\rceil$. Let $\mathfrak G=(W,\mathrm{en},a)$ be a multigraph on $\Lambda$ and $m\in\N$ with
\[
 \sum_{w\in W}|w^+-w^-|\log a_w+u|E|\le um .
\]
Then $D_{\mathfrak G}\preceq_\Z V_u^{\otimes m}$, with selection matrices.
\end{lemma}

\begin{proof}
For $e\in E$ let $W_e=\{w:(w^-,w^+)=e\}$, $N_e=\sum_{w\in W_e}\log a_w$ and $k_e=\lceil|p-q|N_e/u\rceil$ for $e=(p,q)$. Then $\sum_ek_e\le\sum_e(|p-q|N_e/u+1)\le m$, and $\prod_{w\in W_e}a_w=e^{N_e}\le e^{k_eu/|p-q|}\le n_{pq}^{k_e}$; fix injections $\varphi_e:\prod_{w\in W_e}[a_w]\to[n_{pq}]^{k_e}$ and disjoint sets $K_e\subseteq[m]$ with $|K_e|=k_e$.

The edges $w$ with $w^-=w^+$ contribute the factor $1$ to $D_{\mathfrak G}$, and
\[
 \mathbf 1[z_p|_{W_e}=z_q|_{W_e}]=\mathbf 1[\varphi_e(z_p|_{W_e})=\varphi_e(z_q|_{W_e})].
\]
Fix $e_0=(p_0,q_0)\in E$. For $z\in A_{\mathfrak G}^\Lambda$ let $\sigma(z)$ have, at the leg $r$ and the factor $\kappa\in[m]$, the letter $(e,\varphi_e(z_r|_{W_e})(\kappa))$ if $\kappa\in K_e$ and $r\in\{p,q\}$, $(e,0)$ if $\kappa\in K_e$ and $r\notin\{p,q\}$, and $(e_0,0)$ if $\kappa\notin\bigcup_eK_e$.

At the factor $\kappa\in K_e$, $V_u$ takes the value $\mathbf 1[\varphi_e(z_p|_{W_e})(\kappa)=\varphi_e(z_q|_{W_e})(\kappa)]$, and at the other factors the value $1$. Hence $D_{\mathfrak G}(z)=V_u^{\otimes m}(\sigma(z))$, and $\sigma$ acts leg by leg.
\end{proof}

\paragraph*{Comparison with polynomial heights.}

\begin{lemma}\label{q3:lem:relax}
Let $\mathcal O$ be a threshold class and $S,T$ integral tensors on a finite nonempty set of legs $V$. Suppose that for every $\eta>0$ there are $K\ge0$ and $n_0\in\mathcal O^{\le}$, $n_0\ge0$, such that for all $C\ge1$, integers $n\ge n_0(C)$ and $\theta\in\R$ there are a finite set $I$ with $|I|\le e^{\eta n}$, $c_i\in\R$, integers $1\le q_i\le e^{Kn^2}$, integral matrices $A_{i,v}$ $(i\in I,\ v\in V)$ and an integral $Z$ such that $R_i=q_i^{-1}(\otimes_vA_{i,v})T^{\otimes n}$ satisfies $|R_i|\le e^{Kn^2}$ and
\[
 \Bigl|\theta S^{\otimes n}(x)-\sum_{i\in I}c_iR_i(x)-Z(x)\Bigr|\le e^{-Cn}\qquad\Bigl(x\in\prod_vX_v^n\Bigr).
\]
Then $S\trianglelefteq_{\mathcal O}T$.
\end{lemma}

\begin{proof}
Let $\eta>0$, and let $K$, $n_0$ be as assumed for $\eta/2$. Let $b_0=(2K+3+\eta)/\log2$ and $n_2\ge1$ with $(b_0n^2)^{|V|+1}\le e^{\eta n/2}$ for $n\ge n_2$. By~\eqref{pc:eq:thr}, $n_0'(C)=\max\bigl(2n_0(2C)+2C,\ C,\ n_2\bigr)$ belongs to $\mathcal O^{\le}$. Let $C\ge1$, $n\ge n_0'(C)$, $\theta\in\R$; as $n\ge n_0(2C)$, take the data above for $\eta/2$ and $2C$ (error $e^{-2Cn}\le e^{-(C+1)n}$), and put
\[
 a=\Bigl\lceil\frac{(C+1)n+2Kn^2+\eta n}{\log2}\Bigr\rceil\le b_0n^2\qquad(1\le C\le n).
\]
\emph{Rounding.} With $z_i=\lfloor2^ac_i/q_i\rfloor$, $c_iR_i=2^{-a}z_i\,(\otimes_vA_{i,v})T^{\otimes n}+\phi_i$ and $|\phi_i|\le2^{-a}q_i|R_i|\le2^{-a}e^{2Kn^2}$.
\emph{Digits.} Every integer $m$ is $\sum_{b<a}\epsilon_b(m)2^b+2^am'$ with $\epsilon_b(m)\in\{0,1\}$, $m'\in\Z$. So $A_{i,v}=\sum_{b<a}2^bA_{i,v,b}+2^aA'_{i,v}$ with $0,1$-matrices $A_{i,v,b}$ and integral $A'_{i,v}$; expanding the tensor product and using that $T$ is integral,
\[
 (\otimes_vA_{i,v})T^{\otimes n}=\sum_{\beta\in[a]^V}2^{|\beta|}Y_{i,\beta}+2^aW_i,\qquad Y_{i,\beta}=(\otimes_vA_{i,v,\beta_v})T^{\otimes n},\quad|\beta|=\sum_v\beta_v,
\]
with $W_i$ integral. Writing $z_i2^{|\beta|}=\sum_{b<a}\epsilon_{i,\beta,b}2^b+2^az'_{i,\beta}$ as above,
\[
 c_iR_i=\sum_{\beta\in[a]^V}\ \sum_{b<a:\ \epsilon_{i,\beta,b}=1}2^{-(a-b)}Y_{i,\beta}+Z_i+\phi_i,\qquad Z_i=\sum_\beta z'_{i,\beta}Y_{i,\beta}+z_iW_i\ \text{integral}.
\]
Hence $\theta S^{\otimes n}$ is the sum of at most $|I|a^{|V|+1}\le e^{\eta n/2}(b_0n^2)^{|V|+1}\le e^{\eta n}$ terms $2^{-h}(\otimes_vA_v)T^{\otimes n}$ with $h\ge1$ and $0,1$-matrices $A_v$, an integral tensor, and an error at most
\[
 e^{-(C+1)n}+e^{\eta n/2}\,2^{-a}e^{2Kn^2}\le e^{-(C+1)n}+e^{-(C+1)n-\eta n/2}\le2e^{-(C+1)n}\le e^{-Cn}.
\]
So $\mathfrak A^\circ_n(S,T;\eta,C)$ holds for $n\ge n_0'(C)$, and~\eqref{pc:eq:defO} gives $S\trianglelefteq_{\mathcal O}T$.
\end{proof}

\paragraph*{The failure of the finite obstruction.}
For a tensor $T$ let $\|T\|_1=\sum_z|T(z)|$.

\begin{lemma}\label{q3:lem:neg}
Suppose that the conclusion of Proposition~\ref{pm:inp:obs} fails. There is $u_0$ such that for every integer $u\ge u_0$, with $X=[2^u]$, there are an integer $J$ with $1\le J\le2^{u/100}$, integers $0\le p_j\le u$, four-cycle tensors $\Theta_j$ of size $(p_j,u)$ on $X$ and $c_j\in\Q$ $(j<J)$, and $L_0,L_1,L_2:X^{V_4}\to\Q$ with
\[
 \begin{gathered}
 L_0=\sum_{j<J}c_j\Theta_j,\qquad L_0+L_1+L_2=R_X,\qquad L_2\in2\Z\ \text{pointwise},\\
 \|L_1\|_1\le2^{-1100u},\qquad\|L_0\|_1\le2^{8u},\qquad\|L_2\|_1\le2^{8u}.
 \end{gathered}
\]
\end{lemma}

\begin{proof}
By the reformulation of Proposition~\ref{pm:inp:obs} after Definition~\ref{fl:def:cycle}, its failure for $\delta=1/100$, $C=1105$ gives an integer $u_0\ge1$ such that for $u\ge u_0$, $\mathfrak M_X(u,2^{u/100},2^{-1105u},2^{-2210u})$ holds. Index the summands by $[k]$, with empty sum zero.

Thus there are $0\le k\le2^{u/100}$, four-cycle tensors $\Theta_j$ of sizes $(p_j,u)$, integers $h_j\ge0$ and an integral $Z$ with $|2^{-1105u}S_X-\sum_{j<k}2^{-h_j}\Theta_j-Z|\le2^{-2210u}$.

Multiply by $2^{1105u-1}$; let $J_0=\{j:h_j\ge1105u\}$ and $Z'=2^{1105u-1}Z+\sum_{j\notin J_0}2^{1105u-1-h_j}\Theta_j$, an integral tensor. Then
\[
 \Bigl|\tfrac12R_X-\sum_{j\in J_0}2^{1105u-1-h_j}\Theta_j-Z'\Bigr|\le2^{-1105u-1}.
\]
Put $c_j=2^{1105u-h_j}\in(0,1]$ $(j\in J_0)$, $L_0=\sum_{j\in J_0}c_j\Theta_j$, $L_2=2Z'$, $L_1=R_X-L_0-L_2$; if $J_0=\varnothing$ use one four-cycle tensor $\Theta_0=0$ (tables $0$, size $(0,u)$) with $c_0=1$. Then $J=\max(|J_0|,1)\le2^{u/100}$. A four-cycle tensor of size $(p,u)$ has $|\Theta|\le2^{2p}2^{2(u-p)}=2^{2u}$, and $|X^{V_4}|=2^{4u}$. Hence
\[
 \|L_1\|_1\le2\cdot2^{4u}2^{-1105u-1}=2^{-1101u}\le2^{-1100u},\qquad\|L_0\|_1\le J2^{6u}\le2^{6.01u}\le2^{8u},
\]
and $\|L_2\|_1\le\|R_X\|_1+\|L_0\|_1+\|L_1\|_1\le2^{2u}+2^{6.01u}+1\le3\cdot2^{6.01u}\le2^{8u}$.
\end{proof}

\paragraph*{Representation of a cell.}
For $L=(L_0,L_1,L_2)$, $k\ge1$ and $\tau\in\N^3$ with $\tau_0+\tau_1+\tau_2=k$, $L^{[\tau]}$ is the tensor of \S\ref{hf:sss:half}.

\begin{lemma}\label{q3:lem:route}
Let $u,J\ge1$, $X=[2^u]$, and $L=(L_0,L_1,L_2)$, $L_c:X^{V_4}\to\Q$, with $L_0=\sum_{j<J}c_j\Theta_j$, $c_j\in\Q$, $\Theta_j$ four-cycle tensors of size $(p_j,u)$, $0\le p_j\le u$. There is $H\ge1$ such that for all $k\ge1$ and $\tau\in\N^3$ with $\tau_0+\tau_1+\tau_2=k$ there are $R_P:(X^k)^{V_4}\to\Q$ $(0\le P\le uk)$ with $L^{[\tau]}=\sum_PR_P$, and for every $P$: $\|R_P\|_1\le H^k$, and $R_P$ has a representation on some $(C_4,a_P)$ with a denominator $q_P\le H^k$, where
\begin{equation}\label{q3:eq:load}
 \sum_{c\in C_4}\log a_P(c)\le\bigl(2uk+2u(k-\tau_0)+3k\bigr)\log2+3k\log J .
\end{equation}
\end{lemma}

\begin{proof}
Let $d\in\N_{\ge1}$ with $dc_j\in\Z$ $(j<J)$ and $dL_1,dL_2$ integral, $B=\sum_j\|c_j\Theta_j\|_1+\|L_1\|_1+\|L_2\|_1$ and $H=d+B$. Let $\mathcal N=([J]\sqcup\{*\})^k$, $M_{0,j}=c_j\Theta_j$, $M_{c,*}=L_c$ $(c=1,2)$ and $M_{0,*}=M_{c,j}=0$ $(c=1,2)$. For $\nu\in\mathcal N$ let $I_\nu=\{i:\nu_i\ne*\}$, $P(\nu)=\sum_{i\in I_\nu}p_{\nu_i}$ and
\[
 \Phi_\nu(x)=\sum_\omega\prod_{i<k}M_{\omega_i,\nu_i}\bigl(x(i)\bigr)\qquad\bigl(x\in(X^k)^{V_4},\ x(i)=(x_l(i))_l\bigr),
\]
the sum over $\omega\in\{0,1,2\}^k$ with $\#\omega^{-1}(c)=\tau_c$. Expanding $L_0=\sum_jc_j\Theta_j$ at the letters $0$ of each word gives $L^{[\tau]}=\sum_{\nu\in\mathcal N}\Phi_\nu$; put $R_P=\sum_{P(\nu)=P}\Phi_\nu$. If $\Phi_\nu\ne0$ then $|I_\nu|=\tau_0$, so $0\le P(\nu)\le u\tau_0\le uk$, and
\[
 \Phi_\nu(x)=\prod_{i\in I_\nu}c_{\nu_i}\Theta_{\nu_i}\bigl(x(i)\bigr)\cdot G_\nu\bigl(x|_{[k]\setminus I_\nu}\bigr),\qquad G_\nu=\sum_{\omega'}\ \bigotimes_{i\notin I_\nu}L_{\omega'_i},
\]
the sum over $\omega':[k]\setminus I_\nu\to\{1,2\}$ with $\#\omega'^{-1}(1)=\tau_1$. Let
\[
 D=k-\tau_0,\qquad X'=X^{[k]\setminus I_\nu},\qquad |X'|=2^{uD}.
\]

\emph{Fixed $\nu$.} $dc_{\nu_i}\Theta_{\nu_i}$ has a representation with denominator $1$ on $(C_4,a)$, $a=(2^{p_{\nu_i}},2^{u-p_{\nu_i}},2^{p_{\nu_i}},2^{u-p_{\nu_i}})$ on $(c_{01},c_{12},c_{23},c_{30})$. As $d^DG_\nu$ is integral, $G_\nu$ has a representation with denominator $d^D$ on $(C_4,(|X'|,|X'|^2,|X'|,1))$ along the path $(1,-),(2,-),(1,+),(2,+)$:
\[
 \begin{aligned}d^DG_\nu(x)=\sum_{y_{01}\in X',\ y_{12}\in X'^2,\ y_{23}\in X'}&\mathbf 1[y_{01}=x_{1,-}]\,\mathbf 1[y_{12}=(y_{01},x_{2,-})]\\&\cdot d^DG_\nu\bigl(y_{12},x_{1,+},y_{23}\bigr)\,\mathbf 1[y_{23}=x_{2,+}],\end{aligned}
\]
where $G_\nu(y_{12},x_{1,+},y_{23})$ is the value at the letters $(y_{12,1},y_{12,2},x_{1,+},y_{23})$ at $((1,-),\allowbreak(2,-),\allowbreak(1,+),\allowbreak(2,+))$. By Lemma~\ref{q3:lem:graph}(c) (tensor product over the positions $i<k$, then merging parallel edges), $\Phi_\nu$ has a representation with denominator $d^{\tau_0}d^D=d^k$ on $(C_4,a'_{P(\nu)})$,
\[
 a'_P=\bigl(2^{P+uD},\ 2^{u\tau_0-P+2uD},\ 2^{P+uD},\ 2^{u\tau_0-P}\bigr).
\]
\emph{Sum over $\nu$.} The $\Phi_\nu$ with $P(\nu)=P$, and $0$ for the other $\nu\in\mathcal N$, have representations on $(C_4,a'_P)$ with the denominator $d^k$. Lemma~\ref{q3:lem:graph}(d) with $N=\mathcal N$, $|\mathcal N|=(J+1)^k$, gives a representation of $R_P$ with denominator $q_P=d^k\le H^k$ on $(C_4,a_P)$,
\[
 \sum_c\log a_P(c)=3k\log(J+1)+(2u\tau_0+4uD)\log2\le\bigl(2uk+2u(k-\tau_0)+3k\bigr)\log2+3k\log J,
\]
by $\log(J+1)\le\log2+\log J$. Finally
\[
 \|R_P\|_1\le\sum_{\nu,\omega}\prod_i\|M_{\omega_i,\nu_i}\|_1\le\prod_{i<k}\sum_{c,o}\|M_{c,o}\|_1=B^k\le H^k.
\]
\end{proof}

\paragraph*{The grid and the finite list.}
Let $\kappa,h\ge1$ be integers and $g=\kappa h$. We use the cells $s\in[g]^2$, the sides $(s,l)$, the edges $\mathfrak E_g=\mathfrak E_g^\circ\sqcup\mathfrak E_g^\partial$, the midpoints $[s,l]$, the contraction $\Gamma$ and the tensors $L^{[\tau]}$ of \S\ref{hf:sss:half}, with the integer $g$ in place of $2mh$; Lemma~\ref{hf:lem:net} holds for every $g\ge1$ with the same proof, which uses only the incidence of cells, sides and edges.

For $c\in C_4$ with ends $(c^-,c^+)$ we write $[s,c^\pm]$ for the midpoints of the sides $(s,c^\pm)$. Let $\Psi(a)=\frac\kappa2(a+(1,1))$, so that
\[
 \Psi(z_s)=\Bigl(\frac{s_1+\frac12}h,\frac{s_2+\frac12}h\Bigr),\qquad\Psi[s,l]=\Psi(z_s)+\frac{\vec l}{2h},\qquad\bigl|\Psi[s,c^-]-\Psi[s,c^+]\bigr|=\frac1{\sqrt2\,h}\quad(c\in C_4).
\]
Let $B_\kappa=\{1,2\}\times\{+,-\}\times[\kappa]$ and
\[
 b(1,-,j)=(0,j+\tfrac12),\quad b(1,+,j)=(\kappa,j+\tfrac12),\quad b(2,-,j)=(j+\tfrac12,0),\quad b(2,+,j)=(j+\tfrac12,\kappa).
\]
A boundary edge $e\in\mathfrak E^\partial_g$ is the midpoint $[s,(i,\pm)]$ of exactly one side, with $s_i=0$ (sign $-$) or $s_i=g-1$ (sign $+$); put $\mathrm c(e)=(i,\pm,\lfloor s_{3-i}/h\rfloor)\in B_\kappa$ and $t(e)=s_{3-i}-h\lfloor s_{3-i}/h\rfloor\in[h]$. Since $(s_{3-i}+\frac12)/h\in(j,j+1)$ for $j=\lfloor s_{3-i}/h\rfloor$, $|\Psi(e)-b(\mathrm c(e))|\le\frac12$.

\begin{lemma}\label{q3:lem:place}
Let $\kappa\ge1$ be an integer. There is a finite set $\Lambda\subset\R^2$ containing $b(B_\kappa)$, $b$ injective, with:
\begin{enumerate}
\item[(a)] $|b(i,+,j)-b(i,-,j)|=\kappa$ for $(i,j)\in\{1,2\}\times[\kappa]$;
\item[(b)] $|p-q|\le4\kappa+8$ for $p,q\in\Lambda$;
\item[(c)] for every integer $h\ge1$ and $\lambda:[g]^2\times C_4\to[0,\infty)$, $g=\kappa h$, there is $\pi:\mathfrak E_g\to\Lambda$ with
\[
 \sum_{s,c}\lambda_{s,c}\,\bigl|\pi[s,c^-]-\pi[s,c^+]\bigr|\le\frac{\sqrt2}{2h}\sum_{s,c}\lambda_{s,c},\qquad\bigl|\pi(e)-b(\mathrm c(e))\bigr|\le3\quad(e\in\mathfrak E^\partial_g).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\varrho(x)=\bigl((x_1+x_2)/\sqrt2,(x_1-x_2)/\sqrt2\bigr)$, an isometry of $\R^2$, $\Lambda_0=\{\varrho^{-1}(m):m\in\Z^2,\ \mathrm{dist}(\varrho^{-1}(m),[0,\kappa]^2)\le2\}$ and $\Lambda=\Lambda_0\cup b(B_\kappa)$. The points $b(i,\pm,j)$ are distinct, and (a) holds as $b(1,+,j)-b(1,-,j)=(\kappa,0)$, $b(2,+,j)-b(2,-,j)=(0,\kappa)$. Every point of $\Lambda$ has distance at most $2$ from $[0,\kappa]^2$, so $|p-q|\le\sqrt2\kappa+4\le4\kappa+8$.

(c) For $t\in[0,1)^2$ and $x\in[0,\kappa]^2$ let $\pi_t(x)=\varrho^{-1}\bigl(\lfloor\varrho_1(x)+t_1\rfloor,\lfloor\varrho_2(x)+t_2\rfloor\bigr)$. Then $|\pi_t(x)-x|<\sqrt2$, so $\pi_t(x)\in\Lambda_0$. For $c\in C_4$ the points $\Psi[s,c^\pm]$ differ in exactly one coordinate $\varrho_r$, by $1/(\sqrt2h)$, so $|\pi_t\Psi[s,c^-]-\pi_t\Psi[s,c^+]|=|\lfloor\varrho_r(\Psi[s,c^-])+t_r\rfloor-\lfloor\varrho_r(\Psi[s,c^+])+t_r\rfloor|$.

Since $t\mapsto\lfloor x+t\rfloor$ is monotone in $x$ and $\int_0^1\lfloor x+t\rfloor\,dt=x$ $(x\in\R)$,
\[
 \int_0^1\bigl|\lfloor y+t\rfloor-\lfloor x+t\rfloor\bigr|\,dt=|y-x|,\qquad\int_{[0,1)^2}\sum_{s,c}\lambda_{s,c}\bigl|\pi_t\Psi[s,c^-]-\pi_t\Psi[s,c^+]\bigr|\,dt=\frac{\sqrt2}{2h}\sum_{s,c}\lambda_{s,c}.
\]
The integrand is a bounded step function of $t$; choose $t$ where it is at most its mean, and put $\pi=\pi_t\circ\Psi$. For $e\in\mathfrak E^\partial_g$, $|\pi(e)-b(\mathrm c(e))|\le\sqrt2+\frac12\le3$.
\end{proof}

\begin{lemma}\label{q3:lem:net}
Let $g\ge1$, $Q$ a finite nonempty set, $\Lambda$ a finite set, $\pi:\mathfrak E_g\to\Lambda$, $\psi:\mathfrak E_g^\partial\to\Lambda$, and let $R_s:Q^{V_4}\to\Q$ $(s\in[g]^2)$ have representations on $(C_4,a_s)$ with denominators $q_s$.

Let $\mathfrak G$ be the multigraph on $\Lambda$ with the edges $W=([g]^2\times C_4)\sqcup\mathfrak E^\partial_g$, the ends $(s,c)\mapsto(\pi[s,c^-],\pi[s,c^+])$, $e\mapsto(\pi(e),\psi(e))$ and the sizes $a_s(c)$, $|Q|$. Then $\bigl(\prod_sq_s\bigr)\psi_*\Gamma((R_s)_s)\preceq_\Z D_{\mathfrak G}$.
\end{lemma}

\begin{proof}
Let $A_{s,l}$ be the matrices of~\eqref{q3:eq:rep} for $q_sR_s$; write $y_{s,l}=(y_{(s,c)})_{c\in C_4,\ l\in\{c^-,c^+\}}$. The alphabet of $\psi_*\Gamma$ at $p\in\Lambda$ is $Q^{\mathfrak E^\partial_g}$, and $(\psi_*\Gamma)(x)=\Gamma\bigl((x_{\psi(e)}(e))_e\bigr)$. For $p\in\Lambda$ and $y\in A_{\mathfrak G}$ put
\[
 \begin{aligned}
 B_p(x_p,y|_{W(p)})=\sum_{\epsilon:\pi^{-1}(p)\to Q}\ &\prod_{(s,l):\,\pi[s,l]=p}A_{s,l}\bigl(\epsilon[s,l],y_{s,l}\bigr)\\
 &\times\prod_{e\in\mathfrak E^\partial_g:\,\pi(e)=p}\mathbf 1[\epsilon(e)=y_e]\prod_{e\in\mathfrak E^\partial_g:\,\psi(e)=p}\mathbf 1[y_e=x_p(e)],
 \end{aligned}
\]
an integral matrix; all letters of $y$ used here belong to edges in $W(p)$. Since $\pi$ partitions $\mathfrak E_g$, combining the $\epsilon$'s and summing over $y$,
\[
 \sum_{y\in A_{\mathfrak G}}\prod_pB_p(x_p,y|_{W(p)})=\sum_{\epsilon\in Q^{\mathfrak E_g}:\ \epsilon(e)=x_{\psi(e)}(e)\ (e\in\mathfrak E^\partial_g)}\ \prod_s\sum_{y_s}\prod_lA_{s,l}(\epsilon[s,l],y_{s,l})=\Bigl(\prod_sq_s\Bigr)(\psi_*\Gamma)(x).
\]
This is a representation with denominator $1$; Lemma~\ref{q3:lem:graph}(a) applies.
\end{proof}

\paragraph*{The comparison.}

\begin{lemma}\label{q3:lem:num}
\begin{enumerate}
\item[(a)] Let $u,n\ge1$ be integers, $C\ge1$, $N\ge400Cn$ an integer and $A=\lfloor N/100\rfloor+1$. Then
\[
 2^{-A}+3^N\,2^{-1100uA}\,2^{8u(N-A)}\le e^{-Cn}.
\]
\item[(b)] For $K\ge0$, $a\ge1$ and $\eta>0$ there is $n_1\ge1$ with $KC^2\log(an)\le\eta n$ for all real $C\ge1$ and $n\ge n_1C^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $N\ge400$, so $A\le N\le100A$ and $3^N\le2^{2N}$. The exponent of $2$ in the second term is at most $2N+8uN-1100uA\le(200+800u-1100u)A\le-A$. So the left side is at most $2^{1-A}=2^{-\lfloor N/100\rfloor}\le2^{-(4Cn-1)}\le2^{-3Cn}\le e^{-Cn}$, as $Cn\ge1$ and $3\log2\ge1$.
(b) Let $M\ge1$ with $K(\log a+3)\le\eta M$ and $n_1=M^3$. For $n\ge n_1C^3$ let $t=n^{1/3}\ge MC\ge1$. Then $\log(an)=\log a+3\log t\le(\log a+3)t$ and $C\le MC\le t$, so $KC^2\log(an)\le\eta MC\cdot C\cdot t\le\eta t^3=\eta n$.
\end{proof}

\begin{proposition}\label{q3:prop:comp}
Let $\kappa=100$, $\beta=12000$, $\Lambda$, $b$ as in Lemma~\ref{q3:lem:place}, $E=\{(p,q)\in\Lambda^2:p\ne q\}$, and let $u\ge300$ be an integer for which the conclusion of Lemma~\ref{q3:lem:neg} holds, with $J$, $c_j$, $\Theta_j$, $L=(L_0,L_1,L_2)$.

Let $U=D_{\mathfrak U}$ for the multigraph $\mathfrak U$ on $\Lambda$ with the edges $\{1,2\}\times[\kappa]$, the ends $(i,j)\mapsto(b(i,+,j),b(i,-,j))$ and all sizes $2^u$, and let $V_u$ be as in Lemma~\ref{q3:lem:intoV}. Then $U\trianglelefteq_{\mathcal O_3}V_u^{\otimes\beta}$.
\end{proposition}

\begin{proof}
We verify the hypothesis of Lemma~\ref{q3:lem:relax} for $S=U$, $T=V_u^{\otimes\beta}$, identifying $(V_u^{\otimes\beta})^{\otimes n}$ with $V_u^{\otimes\beta n}$. Let $H$ be as in Lemma~\ref{q3:lem:route} for $L$, $K=2\kappa^2\log H$, and for $\eta>0$ let $n_1$ be as in Lemma~\ref{q3:lem:num}(b) for $(16\kappa^2,3u,\eta)$, $n_*=\max(200,|E|,n_1)$ and $n_0(C)=n_*C^3$, so $n_0\in\mathcal O_3$. Let $C\ge1$, $n\ge n_0(C)$ an integer and $\theta\in\R$. Put
\[
 h=\lceil C\rceil,\quad k=\lfloor n/h\rfloor+1,\quad g=\kappa h,\quad N=kg^2,\quad A=\lfloor N/100\rfloor+1,\quad Q=[2^u].
\]
Then $C\le h\le2C$, $n\ge200C\ge100h$, $n<hk\le n+h$, so $100hk\le101n$, $k\le2n$, $h\le n$, and
\begin{equation}\label{q3:eq:par}
 N=\kappa^2h\cdot hk\ge10^4Cn\ge400Cn,\qquad N\le\kappa^2\cdot n\cdot2n=2\kappa^2n^2.
\end{equation}
\emph{Step 1 (the all-$R$ grid).} Let $\psi=b\circ\mathrm c:\mathfrak E^\partial_g\to\Lambda$, $\Gamma_R=\Gamma((R_{Q^k})_s)$ and fix an injection $\iota:[n]\to[h]\times[k]$. The alphabet of $U^{\otimes n}$ at every leg is $\prod_{(i,j)}Q^n$. For $z\in(\prod_{(i,j)}Q^n)^\Lambda$ and $e\in\mathfrak E^\partial_g$ with $\mathrm c(e)=(i,\pm,j)$ let $x(z)_e\in Q^k$, $x(z)_e(\nu)=z_{\psi(e)}(i,j)(\mu)$ if $\iota(\mu)=(t(e),\nu)$ and $x(z)_e(\nu)=0$ if $(t(e),\nu)\notin\iota([n])$.

The lines of cells in the direction $i$ correspond to the pairs $(i,s_{3-i})=(i,hj+t)$, and the boundary edges of such a line have the images $(i,\pm,j)$ under $\mathrm c$ and $t$ under $t(\cdot)$. As $\iota$ is injective, Lemma~\ref{hf:lem:net}(c) gives
\[
 \Gamma_R(x(z))=\prod_{(i,j)}\mathbf 1\bigl[z_{b(i,+,j)}(i,j)=z_{b(i,-,j)}(i,j)\bigr]=U^{\otimes n}(z).
\]
Since $x(z)_e$ depends only on $z_{\psi(e)}$, $U^{\otimes n}=(\otimes_pY_p)\psi_*\Gamma_R$ with selection matrices $Y_p$, i.e.\ $U^{\otimes n}(z)=(\psi_*\Gamma_R)(\sigma(z))$ for a map $\sigma$ acting leg by leg.

\emph{Step 2 (expansion).} As in the proof of Proposition~\ref{hf:prop:cross}, number the $N$ factors $R_Q$ of the cells $s$ and positions $\nu<k$; for $\omega:[g]^2\times[k]\to\{0,1,2\}$ let $\Gamma_\omega=\Gamma\bigl((\bigotimes_{\nu<k}L_{\omega(s,\nu)})_s\bigr)$, and for $\varpi:[g]^2\times[k]\to\{01,2\}$ let $\Gamma_\varpi$ be defined with $L_{01}=L_0+L_1$.

By multilinearity $\Gamma_R=\sum_\varpi\Gamma_\varpi$ and $\Gamma_\varpi=\sum_{\omega\le\varpi}\Gamma_\omega$ ($\omega(\cdot)=2$ iff $\varpi(\cdot)=2$). Let $\theta_1=2^{-A}\lfloor2^A(\theta-\lfloor\theta\rfloor)\rfloor\in[0,1)$, so $\theta=\lfloor\theta\rfloor+\theta_1+\delta$, $0\le\delta<2^{-A}$.

Since $L_2/2$ and $L_{01}=R_Q-L_2$ are integral, $\Gamma_\varpi\in2^A\Z$ if $\#\varpi^{-1}(2)\ge A$, and then $\theta_1\Gamma_\varpi$ is integral. If $\#\omega^{-1}(2)<A\le\#\omega^{-1}(1)$, Lemma~\ref{hf:lem:net}(b) and $\|L_1\|_1\le e:=2^{-1100u}\le1\le b:=2^{8u}$ give
\[
 |\Gamma_\omega|\le\prod_{s,\nu}\|L_{\omega(s,\nu)}\|_1\le e^{\#\omega^{-1}(1)}b^{N-\#\omega^{-1}(1)}\le e^Ab^{N-A},
\]
and there are at most $3^N$ such $\omega$. Grouping the remaining $\omega$ by the triples $\tau_s=(\#\{\nu:\omega(s,\nu)=c\})_{c=0,1,2}$, $\sum_{\omega:\tau^\omega=\tau}\Gamma_\omega=\Gamma((L^{[\tau_s]})_s)$. Let $\mathcal T$ be the set of families $\tau=(\tau_s)_{s\in[g]^2}$ of triples with sum $k$ and $\sum_s\tau_{s,2}<A$, $\sum_s\tau_{s,1}<A$; $|\mathcal T|\le(k+1)^{3g^2}$.

As $\Gamma_R$ takes the values $0,1$ (Lemma~\ref{hf:lem:net}(c)), Lemma~\ref{q3:lem:num}(a) and~\eqref{q3:eq:par} give
\begin{equation}\label{q3:eq:exp}
 \theta\Gamma_R=\theta_1\sum_{\tau\in\mathcal T}\Gamma\bigl((L^{[\tau_s]})_s\bigr)+Z_1+\mathcal E,\qquad Z_1\text{ integral},\quad|\mathcal E|\le2^{-A}+3^Ne^Ab^{N-A}\le e^{-Cn}.
\end{equation}
\emph{Step 3 (cells).} For $\tau\in\mathcal T$ and $s$, Lemma~\ref{q3:lem:route} gives $L^{[\tau_s]}=\sum_{P\le uk}R_{s,\tau_s,P}$; by multilinearity
\[
 \Gamma\bigl((L^{[\tau_s]})_s\bigr)=\sum_{P:[g]^2\to[uk+1]}\Gamma_{\tau,P},\qquad\Gamma_{\tau,P}=\Gamma\bigl((R_{s,\tau_s,P_s})_s\bigr).
\]
The number of pairs $(\tau,P)$ is at most $(k+1)^{3g^2}(uk+1)^{g^2}\le(3un)^{4g^2}$, and $4g^2\log(3un)\le16\kappa^2C^2\log(3un)\le\eta n$ by Lemma~\ref{q3:lem:num}(b).

\emph{Step 4 (one pair).} Fix $(\tau,P)$, let $R_s=R_{s,\tau_s,P_s}$ with representations on $(C_4,a_s)$ and denominators $q_s\le H^k$, and let $\pi$ be given by Lemma~\ref{q3:lem:place}(c) for $\lambda_{s,c}=\log a_s(c)\ge0$. By~\eqref{q3:eq:load}, $\sum_s(k-\tau_{s,0})=\sum_s(\tau_{s,1}+\tau_{s,2})\le2N/100$, $\log J\le\frac u{100}\log2$ and $3k\le\frac{uk}{100}$ ($u\ge300$),
\[
 \sum_{s,c}\lambda_{s,c}\le\Bigl(2+\frac1{100}+\frac3{100}\Bigr)uN\log2+2u\frac{2N}{100}\log2=2.08\,uN\log2 .
\]
Let $\mathfrak G$ be the multigraph of Lemma~\ref{q3:lem:net} for $\pi$, $\psi$ and the sizes $a_s(c)$, $|Q^k|=2^{uk}$. By Lemma~\ref{q3:lem:place}(c), $|\pi(e)-\psi(e)|\le3$, $|\mathfrak E^\partial_g|=4g$, $hk\le1.01n$ and $|E|\le n$,
\[
 \begin{aligned}
 \sum_{w}|w^+-w^-|\log a_w+u|E|&\le\frac{\sqrt2}{2h}\,2.08\,uk\kappa^2h^2\log2+3\cdot4\kappa h\cdot uk\log2+un\\
 &\le\Bigl(\frac{2.08\cdot1.01}{\sqrt2}\kappa^2+12.12\,\kappa\Bigr)un\log2+un\\
 &\le\Bigl(\bigl(\tfrac32\kappa^2+13\kappa\bigr)\log2+1\Bigr)un\le\beta un .
 \end{aligned}
\]
Lemmas~\ref{q3:lem:net} and~\ref{q3:lem:intoV} with $m=\beta n$ give $q_{\tau,P}\psi_*\Gamma_{\tau,P}\preceq_\Z V_u^{\otimes\beta n}$ with $q_{\tau,P}=\prod_sq_s\le H^{kg^2}=H^N\le e^{Kn^2}$ by~\eqref{q3:eq:par}. Put $R_{\tau,P}=(\otimes_pY_p)\psi_*\Gamma_{\tau,P}$; then $q_{\tau,P}R_{\tau,P}=(\otimes_pA_{\tau,P,p})V_u^{\otimes\beta n}$ with integral $A_{\tau,P,p}$, and by Lemma~\ref{hf:lem:net}(b) $|R_{\tau,P}|\le\prod_s\|R_s\|_1\le H^N\le e^{Kn^2}$.

\emph{Conclusion.} The map $Y\mapsto(\otimes_pY_p)\psi_*Y$, $Y$ a tensor on the legs $\mathfrak E^\partial_g$ with the alphabet $Q^k$, is linear, maps integral tensors to integral tensors and does not increase $\max|Y|$. Applying it to~\eqref{q3:eq:exp} and using Steps 1 and 3,
\[
 \Bigl|\theta U^{\otimes n}-\sum_{(\tau,P)}\theta_1R_{\tau,P}-(\otimes_pY_p)\psi_*Z_1\Bigr|\le e^{-Cn},
\]
with at most $e^{\eta n}$ terms and an integral tensor $(\otimes_pY_p)\psi_*Z_1$. This is the hypothesis of Lemma~\ref{q3:lem:relax} with $K$, $n_0$, and the lemma gives $U\trianglelefteq_{\mathcal O_3}V_u^{\otimes\beta}$.
\end{proof}

\paragraph*{Proof of Theorem~\ref{q3:thm:noflat}.}
Suppose that the conclusion of Proposition~\ref{pm:inp:obs} fails and that $F$ is an $\mathcal O_3$-admissible flat. Let $\kappa=100$, $\beta=12000$, $\Lambda$, $b$ as in Lemma~\ref{q3:lem:place}, $E$ as in Proposition~\ref{q3:prop:comp}, and regard $\Lambda\subset\R^2$ as positions by the inclusion $\mathrm{id}$. Put
\[
 c=4\kappa+8+g_F(\mathrm{id})\log|E|,
\]
and choose an integer $u\ge\max(u_0,300,10c)$, $u_0$ as in Lemma~\ref{q3:lem:neg}. Proposition~\ref{q3:prop:comp} gives $U\trianglelefteq_{\mathcal O_3}V_u^{\otimes\beta}$; both tensors are integral and nonzero, so $\mathcal O_3$-admissibility and Lemma~\ref{pt:lem:basic}(c) give $F(U;\mathrm{id})\le\beta F(V_u;\mathrm{id})$. By Lemma~\ref{q3:lem:graph}(b), Lemma~\ref{q3:lem:place}(a) and $d_F(p,q)=|p-q|$,
\[
 F(U;\mathrm{id})=\sum_{(i,j)\in\{1,2\}\times[\kappa]}|b(i,+,j)-b(i,-,j)|\,u\log2=2\kappa^2u\log2 .
\]
For $(p,q)\in E$, $0<|p-q|\le4\kappa+8$ (Lemma~\ref{q3:lem:place}(b)) and $\log\lceil e^x\rceil\le x+1$ $(x\ge0)$, so by~\eqref{pt:eq:diag}
\[
 F\bigl(\mathrm{Eq}^{\{p,q\}}_{[n_{pq}]};\mathrm{id}\bigr)=|p-q|\log n_{pq}\le|p-q|\Bigl(\frac u{|p-q|}+1\Bigr)\le u+4\kappa+8,
\]
and Lemma~\ref{pt:lem:dsum} gives $F(V_u;\mathrm{id})\le u+c$. Since $u\ge10c$ and $u>0$,
\[
 20000\,u\log2=2\kappa^2u\log2\le\beta(u+c)\le13200\,u,
\]
which contradicts $20000\log2>13862$. Hence there is no $\mathcal O_3$-admissible flat. \qed


\subsection{Two integer identities from the four-point inequality}\label{dy:sss:dyad}
We prove that the four-point inequality~\eqref{fl:eq:4pt} for all $\mathcal O_3$-admissible tensor valuations on four points gives two integer identities with prescribed dyadic exponents: one for the product $S_n$ of two diagonals on a four-cycle (Proposition~\ref{dy:prop:cycle}) and one for permutation tensors on a binary vector space (Proposition~\ref{dy:prop:perm}).

The first follows from Proposition~\ref{fl:prop:cycle} of \S\ref{fl:sss:cycle} by an integer conversion (Lemma~\ref{dy:lem:int}); the second is proved in \S\ref{dy:sss:cut} from the separation Theorem~\ref{pc:thm:sep}, a cut decomposition and an explicit choice of generators. We use the notation of \S\ref{pm:sss:notation}, the threshold class $\mathcal O_3$, the description~\eqref{pc:eq:defO} of $\trianglelefteq_{\mathcal O}$, and Lemmas~\ref{pt:lem:basic}, \ref{pt:lem:diag} and~\ref{pt:lem:pull}. In \cite{abcQ} this is \S\S36.4--36.5.

\emph{Notation.} We use multigraphs $\Gamma=(V,P,\partial)$, sign contractions, the four-cycle and the Cayley multigraph $\mathrm{Cay}(g)$ of Definition~\ref{od:def:contr}, the integer identity $\mathrm{Int}(\mathcal T;J,L,H,A,Z_0)$ of Definition~\ref{od:def:int}, and $S_n$, $\mathcal T^{\rm cyc}_n$, $a_\pi$ and Assertions~(C), (P) of Definition~\ref{od:def:CP}.

We write $p\ni v$ if the edge $p$ is incident to $v$, and $\mathcal T(\Gamma;l;X)$ for the set of sign contractions on $\Gamma$ of lengths $l$ with the vertex alphabets $X_v$; $\mathcal T(\Gamma;m;X)$ if $l_p=m$ for all $p$. By Lemma~\ref{od:lem:contr}, $|t|\le2^{\sum_pl_p}$ for $t\in\mathcal T(\Gamma;l;X)$, and $0\in\mathcal T(\Gamma;l;X)$ if $V\ne\varnothing$; by Lemma~\ref{od:lem:contr}(c), $\mathcal T^{\rm cyc}_n$ is the set of four-cycle tensors of size $(p,n)$ on $[2^n]$, $0\le p\le n$ (Definition~\ref{fl:def:cycle}). $\Gamma$ is \emph{connected} if every $S\subseteq V$ with
\[
 \partial(p,0)\in S\iff\partial(p,1)\in S\qquad(p\in P)
\]
is $\varnothing$ or $V$. We consider the hypothesis
\begin{equation}\label{dy:eq:H}
 \text{every $\mathcal O_3$-admissible tensor valuation $F$ on $\{0,1,2,3\}$ satisfies~\eqref{fl:eq:4pt}.}
\end{equation}

\begin{proposition}\label{dy:prop:cycle}
Assume~\eqref{dy:eq:H}. Then Assertion~\textup{(C)} of Definition~\ref{od:def:CP} holds: for every integer $\rho\ge1$ there are $n_0,\beta\in\N$ such that for all integers $C,C'\ge1$ and $n\ge n_0(C+C')^3$, $S_n$ satisfies $\mathrm{Int}(\mathcal T^{\rm cyc}_n;2^{\lfloor n/\rho\rfloor},(C+\beta)n,C'n,Cn,\beta n)$.
\end{proposition}

\begin{proposition}\label{dy:prop:perm}
Assume~\eqref{dy:eq:H}. Then Assertion~\textup{(P)} of Definition~\ref{od:def:CP} holds.
\end{proposition}

The proofs give $\beta=5$, $n_0=8c+\rho$ in Proposition~\ref{dy:prop:cycle} (with the integer $c$ of its proof) and $K=5$, $k=a^2$, $D=\beta=4^a$, $l=5$, $b=4\cdot2^kD+3$ with $a=2\nu+k_0+1$ in Proposition~\ref{dy:prop:perm}.

\begin{lemma}[Integer conversion]\label{dy:lem:int}
Let $X$ be finite, $a:X\to\Z$, $\mathcal T$ a set of functions $X\to\Z$ with $0\in\mathcal T$, and $J,J',L,H,A,Z_0,b\in\N$ with
\[
 J\le J',\qquad H\ge1,\qquad L\ge A+b+1,\qquad Z_0\ge b+2 .
\]
Let $t_1,\dots,t_J\in\mathcal T$, $d_1,\dots,d_J\in\N$ and $Z':X\to\Z$ with, for $x\in X$,
\[
 |a(x)|\le2^b,\qquad\sum_{j\le J}|t_j(x)|\le2^b,\qquad\Bigl|2^{-H}a(x)-\sum_{j\le J}2^{-d_j}t_j(x)-Z'(x)\Bigr|\le2^{-(H+A+1)}.
\]
Then $a$ satisfies $\mathrm{Int}(\mathcal T;J',L,H,A,Z_0)$.
\end{lemma}

\begin{proof}
Let $s=\{j:0<d_j\le H+L\}$ and, for $x\in X$,
\[
 Z(x)=Z'(x)+\sum_{d_j=0}t_j(x),\qquad M(x)=\sum_{j\in s}2^{H-d_j}t_j(x),\qquad E(x)=2^L\bigl(a(x)-M(x)-2^HZ(x)\bigr).
\]
Since $L+H-d_j\ge0$ for $j\in s$, $E$ is integral. Let $\varepsilon(x)=2^{-H}a(x)-\sum_j2^{-d_j}t_j(x)-Z'(x)$. Then
\[
 2^{-L}E=2^H\varepsilon+\sum_{d_j>H+L}2^{H-d_j}t_j,\qquad|2^{-L}E|\le2^{-A-1}+2^{-L-1}2^b\le2^{-A-1}+2^{-A-2}\le2^{-A},
\]
by $L\ge A+b+1$. Since $d_j\ge1$ for $j\in s$, $|M|\le2^{H-1}2^b$, hence, with $H\ge1$,
\[
 2^H|Z|\le|a|+|M|+|2^{-L}E|\le2^b+2^{H-1+b}+1\le2^{H+b+2},\qquad|Z|\le2^{b+2}\le2^{Z_0}.
\]
So $a=\sum_{j\in s}2^{H-d_j}t_j+2^{-L}E+2^HZ$ with $-L\le H-d_j\le H-1$ $(j\in s)$. As $|s|\le J\le J'$, complete the family $(t_j,H-d_j)_{j\in s}$ by $J'-|s|$ pairs $(0,0)$; $0\in[-L,H)$ since $H\ge1$. This is~\eqref{od:eq:int} with $J'$ terms.
\end{proof}

\begin{lemma}[Grouping by exponent]\label{dy:lem:group}
Let $\mathcal T,\mathcal T'$ be sets of functions $X\to\Z$ such that $\sum_{j\in s}t_j\in\mathcal T'$ for all $t_1,\dots,t_J\in\mathcal T$ and $s\subseteq\{1,\dots,J\}$. If $a$ satisfies $\mathrm{Int}(\mathcal T;J,L,H,A,Z_0)$, then $a$ satisfies $\mathrm{Int}(\mathcal T';L+H,L,H,A,Z_0)$.
\end{lemma}

\begin{proof}
For $e\in\{0,\dots,L+H-1\}$ put $t'_e=\sum_{j:h_j=e-L}t_j\in\mathcal T'$ and $h'_e=e-L\in[-L,H)$. Since every $h_j$ lies in $[-L,H)$, $\sum_e2^{h'_e}t'_e=\sum_j2^{h_j}t_j$, and $E,Z$ are unchanged.
\end{proof}

\begin{lemma}[Common index]\label{dy:lem:common}
Let $\Gamma=(V,P,\partial)$ be a connected multigraph with $P\ne\varnothing$, $X_v$ finite sets, $l,w\in\N$, $m\le2^w$ and $t_1,\dots,t_m\in\mathcal T(\Gamma;l;X)$. Then $\sum_{j\le m}t_j\in\mathcal T(\Gamma;l+w;X)$.
\end{lemma}

\begin{proof}
$V\ne\varnothing$, so $t_j=0\in\mathcal T(\Gamma;l;X)$ for $m<j\le2^w$ does not change the sum; index the $t_j$ by $c\in[2^w]$, with functions $A^{(c)}_v$ as in~\eqref{od:eq:contr}. Every $v\in V$ has an incident edge: otherwise $\{v\}$ satisfies the condition of connectedness, so $V=\{v\}$, and every edge is incident to $v$. Identify $[2^{l+w}]$ with $[2^l]\times[2^w]$, write the letter of $p$ as $(y_p,c_p)$, and put
\[
 A'_v\bigl(x_v,(y,c)\bigr)=\sum_{c'\in[2^w]}\mathbf 1[c_p=c'\ (p\ni v)]\,A^{(c')}_v(x_v,y).
\]
Since $v$ has an incident edge, at most one $c'$ contributes, so $A'_v\in\{0,\pm1\}$, and $A'_v$ depends only on $(y_p,c_p)_{p\ni v}$. If $\prod_vA'_v(x_v,(y,c))\ne0$, there are $c'(v)$ with $c_p=c'(v)$ for $p\ni v$; then
\[
 c'(\partial(p,0))=c_p=c'(\partial(p,1)),
\]
so $\{v:c'(v)=c'(v_0)\}$ satisfies the condition of connectedness, $c'$ is constant, and all $c_p$ are equal to it. Hence
\[
\begin{gathered}
 \prod_vA'_v\bigl(x_v,(y,c)\bigr)=\sum_{c^*\in[2^w]}\mathbf 1[c_p=c^*\ (p\in P)]\prod_vA^{(c^*)}_v(x_v,y),\\
 \sum_{y,c}\prod_vA'_v\bigl(x_v,(y,c)\bigr)=\sum_{c^*}t_{c^*}(x).
\end{gathered}\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dy:prop:cycle}]
Let $\rho\ge1$ and $\eta=\log2/(2\rho)$. Proposition~\ref{fl:prop:cycle} with $\mathcal O=\mathcal O_3$ and~\eqref{dy:eq:H} gives $n_1\in\mathcal O_3^{\le}$ with $\mathfrak M_{[2^n]}(n,e^{\eta n},\theta,e^{-\widetilde Cn})$ for all real $\widetilde C\ge1$, integers $n\ge n_1(\widetilde C)$ and $\theta\in\R$. By the definitions of $\mathcal O^{\le}$ and $\mathcal O_3$ there is an integer $c\ge0$ with $n_1(\widetilde C)\le c\widetilde C^3$ $(\widetilde C\ge1)$. Put
\[
 n_0=8c+\rho,\qquad\beta=5 .
\]
Let $C,C'\ge1$ and $n\ge n_0(C+C')^3$ be integers. Then $n\ge\rho\ge1$ and, by $C+C'+1\le2(C+C')$,
\[
 n_1(C+C'+1)\le c(C+C'+1)^3\le8c(C+C')^3\le n .
\]
So $\mathfrak M_{[2^n]}(n,e^{\eta n},2^{-C'n},e^{-(C+C'+1)n})$ holds: there are $k\le e^{\eta n}$, $\Theta_1,\dots,\Theta_k\in\mathcal T^{\rm cyc}_n$, $d_1,\dots,d_k\in\N$ and an integral $Z'$ with
\[
\begin{aligned}
 \Bigl|2^{-C'n}S_n(x)-\sum_{j\le k}2^{-d_j}\Theta_j(x)-Z'(x)\Bigr|&\le e^{-(C+C'+1)n}\le e^{-(Cn+C'n+1)}\\
 &\le2^{-(C'n+Cn+1)}\qquad(x\in[2^n]^4),
\end{aligned}
\]
using $n\ge1$ and $\log2\le1$. Since $n\ge\rho$, $q=\lfloor n/\rho\rfloor\ge1$ and $n<\rho(q+1)\le2\rho q$; hence
\[
 k\le e^{\eta n}=2^{n/(2\rho)}\le2^{q}\le2^n .
\]
A four-cycle tensor of size $(p,n)$ is a sum of $2^{2p}2^{2(n-p)}$ terms of absolute value at most $1$, so $|\Theta_j|\le4^n$, $\sum_j|\Theta_j|\le2^n4^n=2^{3n}$, and $|S_n|\le1\le2^{3n}$. Lemma~\ref{dy:lem:int} with $\mathcal T=\mathcal T^{\rm cyc}_n\ni0$, $J=k$, $J'=2^q$, $b=3n$, $H=C'n\ge1$, $A=Cn$, $L=(C+5)n$, $Z_0=5n$ applies, since
\[
 (C+5)n\ge Cn+3n+1,\qquad5n\ge3n+2\qquad(n\ge1),
\]
and shows that $S_n$ satisfies $\mathrm{Int}(\mathcal T^{\rm cyc}_n;2^{\lfloor n/\rho\rfloor},(C+5)n,C'n,Cn,5n)$.
\end{proof}

\subsection{Permutation tensors on a binary vector space}\label{dy:sss:cut}
We prove Proposition~\ref{dy:prop:perm}. Under~\eqref{dy:eq:H} the distance of an $\mathcal O_3$-admissible valuation is a nonnegative combination of cut pseudometrics (Lemmas~\ref{dy:lem:ultra} and~\ref{dy:lem:cut}); an explicit Cayley multigraph with a spectral gap (Lemma~\ref{dy:lem:gen}) then dominates every permutation (Lemma~\ref{dy:lem:route}), and the comparison is converted into the identity by Lemmas~\ref{dy:lem:int}, \ref{dy:lem:group} and~\ref{dy:lem:common} of \S\ref{dy:sss:dyad}. For $S\subseteq V$ let $\delta_S(u,v)=|\mathbf 1_S(u)-\mathbf 1_S(v)|$.

\begin{lemma}\label{dy:lem:ultra}
Let $V$ be finite and $G:V\times V\to[0,\infty)$ symmetric with
\begin{equation}\label{dy:eq:ultra}
 \min\bigl(G(u,v),G(v,w)\bigr)\le G(u,w)\qquad(u,v,w\in V).
\end{equation}
Then there are $m\in\N$, $c_1,\dots,c_m>0$ and $S_1,\dots,S_m\subseteq V$ with
\[
 G(u,u)+G(v,v)-2G(u,v)=\sum_{i\le m}c_i\,\delta_{S_i}(u,v)\qquad(u,v\in V).
\]
\end{lemma}

\begin{proof}
Induction on $N(G)=|\{(u,v):G(u,v)\ne0\}|$. If $N(G)=0$ take $m=0$. Otherwise let $\mu=G(a,b)>0$ be the least nonzero value and $S=\{u:G(a,u)>0\}$. By~\eqref{dy:eq:ultra}, $G(a,a)\ge\min(G(a,b),G(b,a))=\mu$, so $a,b\in S$; and for $u,v\in S$,
\[
 G(u,v)\ge\min(G(u,a),G(a,v))>0,
\]
so $G(u,v)\ge\mu$. Put $G'=G-\mu\mathbf 1_{S\times S}$.

Then $G'\ge0$ is symmetric, $G'(a,b)=0$ and $G'(u,v)=0$ whenever $G(u,v)=0$, so $N(G')<N(G)$. $G'$ satisfies~\eqref{dy:eq:ultra}: if $u\notin S$ or $w\notin S$, then $G'(u,w)=G(u,w)\ge\min(G(u,v),G(v,w))\ge\min(G'(u,v),G'(v,w))$; if $u,w,v\in S$, subtract $\mu$ from~\eqref{dy:eq:ultra}; if $u,w\in S$, $v\notin S$, then $0=G(a,v)\ge\min(G(a,u),G(u,v))$ and $G(a,u)>0$ give $G'(u,v)=G(u,v)=0\le G'(u,w)$. Finally
\[
 G(u,u)+G(v,v)-2G(u,v)=G'(u,u)+G'(v,v)-2G'(u,v)+\mu\bigl(\mathbf 1_S(u)+\mathbf 1_S(v)-2\mathbf 1_S(u)\mathbf 1_S(v)\bigr),
\]
and the last bracket is $\delta_S(u,v)$; apply the induction hypothesis to $G'$.
\end{proof}

\begin{lemma}[Cut comparison]\label{dy:lem:cut}
Let $\mathcal O$ be a threshold class such that every $\mathcal O$-admissible tensor valuation on $\{0,1,2,3\}$ satisfies~\eqref{fl:eq:4pt}. Let $F$ be an $\mathcal O$-admissible tensor valuation on a finite set $V$, $d=d_F$, and let $(V,E,\partial)$, $(V,E',\partial')$ be multigraphs with weights $\alpha\in\R^E$, $\alpha'\in\R^{E'}$ such that
\begin{equation}\label{dy:eq:cuthyp}
 \sum_{e\in E}\alpha_e\,\delta_S(\partial(e,0),\partial(e,1))\le\sum_{e\in E'}\alpha'_e\,\delta_S(\partial'(e,0),\partial'(e,1))\qquad(S\subseteq V).
\end{equation}
Then
\[
 \sum_{e\in E}\alpha_e\,d(\partial(e,0),\partial(e,1))\le\sum_{e\in E'}\alpha'_e\,d(\partial'(e,0),\partial'(e,1)).
\]
\end{lemma}

\begin{proof}
$V=\varnothing \Longrightarrow E=E'=\varnothing$. Otherwise fix $o\in V$. For $u_0,u_1,u_2,u_3\in V$ and $f(i)=u_i$, $F\circ f$ is an $\mathcal O$-admissible tensor valuation on $\{0,1,2,3\}$ with $d_{F\circ f}(i,j)=d(u_i,u_j)$ (Lemma~\ref{pt:lem:pull}(a)), so~\eqref{fl:eq:4pt} gives
\begin{equation}\label{dy:eq:4ptV}
 d(u_0,u_2)+d(u_1,u_3)\le\max\bigl(d(u_0,u_1)+d(u_2,u_3),\ d(u_0,u_3)+d(u_1,u_2)\bigr).
\end{equation}
Put $G(u,v)=\frac12(d(u,o)+d(v,o)-d(u,v))$. By Lemma~\ref{pt:lem:diag}, $d(u,u)=0$, $d$ is symmetric and satisfies the triangle inequality; hence $G\ge0$, $G$ is symmetric, $G(u,u)=d(u,o)$ and
\[
 G(u,u)+G(v,v)-2G(u,v)=d(u,v).
\]
\eqref{dy:eq:4ptV} with $(u_0,u_1,u_2,u_3)=(u,v,w,o)$ gives
\[
 \begin{aligned}
 2G(u,w)&\ge d(u,o)+d(w,o)+d(v,o)-\max\bigl(d(u,v)+d(w,o),\ d(u,o)+d(v,w)\bigr)\\
 &=\min\bigl(2G(u,v),2G(v,w)\bigr),
 \end{aligned}
\]
which is~\eqref{dy:eq:ultra}. By Lemma~\ref{dy:lem:ultra}, $d=\sum_ic_i\delta_{S_i}$ with $c_i>0$, and~\eqref{dy:eq:cuthyp} for $S=S_i$ multiplied by $c_i$ and summed over $i$ is the assertion.
\end{proof}

\begin{lemma}[Generators]\label{dy:lem:gen}
Let $a\ge1$, $k=a^2$, $D=4^a$ and $V=\F_2^k=\F_2^{a\times a}$ (matrices). Index $[D]$ by $\F_2^a\times\F_2^a$ through a fixed bijection and put $g_{(u,w)}=uw^{\mathsf T}$. For $S\subseteq V$ let $N(S)=|\{(v,i)\in V\times[D]:\delta_S(v,v+g_i)=1\}|$. Then
\begin{equation}\label{dy:eq:gap}
 D\min\bigl(|S|,|V\setminus S|\bigr)\le2N(S)\qquad(S\subseteq V).
\end{equation}
Consequently $\mathrm{Cay}(g)$ is connected and the $g_i$ $(i\in[D])$ span $V$.
\end{lemma}

\begin{proof}
For $\xi\in V$ let $\chi_\xi(v)=(-1)^{\langle\xi,v\rangle}$, $\langle\xi,v\rangle=\sum_{r,r'}\xi_{rr'}v_{rr'}$. If $\xi\ne0$ and $\langle\xi,v_0\rangle=1$, translation by $v_0$ gives $\sum_v\chi_\xi(v)=-\sum_v\chi_\xi(v)=0$; hence
\[
 \sum_v\chi_\xi(v)\chi_{\xi'}(v)=2^k\mathbf 1[\xi=\xi'].
\]
For $f:V\to\R$ and $\hat f(\xi)=\sum_vf(v)\chi_\xi(v)$ this gives $f=2^{-k}\sum_\xi\hat f(\xi)\chi_\xi$ and
\begin{equation}\label{dy:eq:pars}
 \sum_\xi\hat f(\xi)^2=2^k\sum_vf(v)^2,\qquad\widehat{f(\cdot+g)}(\xi)=\chi_\xi(g)\hat f(\xi).
\end{equation}
\emph{Character sums.} For $\xi\ne0$, $\langle\xi,uw^{\mathsf T}\rangle=\langle\xi^{\mathsf T}u,w\rangle_{\F_2^a}$, so
\[
 \sum_{i\in[D]}\chi_\xi(g_i)=\sum_{u\in\F_2^a}\sum_{w\in\F_2^a}(-1)^{\langle\xi^{\mathsf T}u,w\rangle}=2^a\bigl|\ker\xi^{\mathsf T}\bigr|=2^a2^{a-\operatorname{rk}\xi}\le2^{2a-1}=\frac D2 .
\]
\emph{Spectral gap.} Let $f=\mathbf 1_S$, $s=|S|$, $s'=|V\setminus S|$. Since $\chi_\xi(g)\in\{\pm1\}$, $(1-\chi_\xi(g))^2=2(1-\chi_\xi(g))$, and~\eqref{dy:eq:pars} gives
\[
 \begin{aligned}
 N(S)&=\sum_{i}\sum_v\bigl(f(v)-f(v+g_i)\bigr)^2=2^{1-k}\sum_\xi\hat f(\xi)^2\Bigl(D-\sum_i\chi_\xi(g_i)\Bigr)\\
 &\ge2^{-k}D\sum_{\xi\ne0}\hat f(\xi)^2=2^{-k}D\bigl(2^ks-s^2\bigr)=\frac{Dss'}{2^k}.
 \end{aligned}
\]
With $2^k\min(s,s')=(s+s')\min(s,s')\le2ss'$ this gives $D\min(s,s')\le2Dss'/2^k\le2N(S)$.

\emph{Consequences.} If $S$ satisfies the condition of connectedness for $\mathrm{Cay}(g)$, then $N(S)=0$, so $\min(s,s')=0$ by~\eqref{dy:eq:gap}. The span $S=\operatorname{span}\{g_i\}$ satisfies $v\in S\iff v+g_i\in S$ and contains $0$, so $S=V$.
\end{proof}

For a multigraph $(V,E,\partial)$ and finite nonempty sets $Y_e$ $(e\in E)$ let $I_v=\{(e,\epsilon)\in E\times\{0,1\}:\partial(e,\epsilon)=v\}$ and define tensors on the legs $V$ by
\[
 \begin{gathered}
 \Pi_{E,Y}(z)=\prod_{e\in E}\mathbf 1\bigl[z_{\partial(e,0)}(e)=z_{\partial(e,1)}(e)\bigr]\qquad\Bigl(z_v\in\prod_{e\in E}Y_e\Bigr),\\
 W_{E,Y}(z)=\prod_{e\in E}\mathbf 1\bigl[z_{\partial(e,0)}(e,0)=z_{\partial(e,1)}(e,1)\bigr]\qquad\Bigl(z_v\in\prod_{(e,\epsilon)\in I_v}Y_e\Bigr).
 \end{gathered}
\]
If $Y_e=Y$ for all $e$ we write $\Pi_{E,Y}$, $W_{E,Y}$ with the set $Y$.

\begin{lemma}\label{dy:lem:edge}
For a tensor valuation $F$ on a set $Q$ and $y:V\to Q$,
\[
 F(\Pi_{E,Y};y)\le\sum_{e\in E}d_F\bigl(y(\partial(e,0)),y(\partial(e,1))\bigr)\log|Y_e|\le F(W_{E,Y};y).
\]
\end{lemma}

\begin{proof}
Let $I=E\times\{0,1\}$ and $T=\boxtimes_{e\in E}\mathrm{Eq}^{\{(e,0),(e,1)\}}_{Y_e}$, a nonzero tensor on the legs $I$. By Lemma~\ref{pt:lem:basic}(d) (induction on $|E|$; for $E=\varnothing$ use Lemma~\ref{pt:lem:basic}(a)) and~\eqref{pt:eq:diag} for two legs, $F(T;y\circ\partial)$ equals the middle term.

The tensor $\partial_*T$ has the alphabet $\prod_{(e,\epsilon)\in I}Y_e$ at every leg and the value $\prod_e\mathbf 1[z_{\partial(e,0)}(e,0)=z_{\partial(e,1)}(e,1)]$, and $F(\partial_*T;y)=F(T;y\circ\partial)$ by (V4). With
\[
 B_v(z_v,w)=\prod_{(e,\epsilon)\in I}\mathbf 1[w(e,\epsilon)=z_v(e)],\qquad B'_v(w,z_v)=\prod_{(e,\epsilon)\in I_v}\mathbf 1[z_v(e,\epsilon)=w(e,\epsilon)],
\]
we get $(\otimes_vB_v)\partial_*T=\Pi_{E,Y}$ and $(\otimes_vB'_v)W_{E,Y}=\partial_*T$ (the latter evaluates $W_{E,Y}$ at the restrictions $w|_{I_v}$). Lemma~\ref{pt:lem:basic}(b) gives both inequalities.
\end{proof}

\begin{lemma}[Domination of permutations]\label{dy:lem:route}
Let $\mathcal O$ be as in Lemma~\ref{dy:lem:cut}, $V$ a finite nonempty set, $(V,P,\partial)$ a multigraph and $D\ge1$ an integer with
\begin{equation}\label{dy:eq:gap2}
 D\min\bigl(|S|,|V\setminus S|\bigr)\le2\,\bigl|\{p\in P:\delta_S(\partial(p,0),\partial(p,1))=1\}\bigr|\qquad(S\subseteq V).
\end{equation}
For a permutation $\pi$ of $V$ let $U_\pi$ be the tensor on the legs $V$ with the alphabet $[2^D]^2$ at every leg and
\[
 U_\pi(x)=\mathbf 1[x_{v,2}=x_{\pi(v),1}\ (v\in V)].
\]
Then $U_\pi\trianglelefteq_{\mathcal O}W_{P,[16]}$.
\end{lemma}

\begin{proof}
\emph{Cut inequality.} For $S\subseteq V$, $|\{v:v\notin S,\pi(v)\in S\}|\le|\pi^{-1}(S)|=|S|$ and $|\{v:v\in S,\pi(v)\notin S\}|\le|S|$, so $|\{v:\delta_S(v,\pi(v))=1\}|\le2|S|$; as $\delta_{V\setminus S}=\delta_S$, this bound for $V\setminus S$ in place of $S$ gives $|\{v:\delta_S(v,\pi(v))=1\}|\le2|V\setminus S|$, hence $|\{v:\delta_S(v,\pi(v))=1\}|\le2\min(|S|,|V\setminus S|)$. With~\eqref{dy:eq:gap2},
\[
 \sum_{v\in V}D\,\delta_S(v,\pi(v))\le2D\min\bigl(|S|,|V\setminus S|\bigr)\le\sum_{p\in P}4\,\delta_S(\partial(p,0),\partial(p,1)).
\]
\emph{Values.} Let $E_\pi=V$ with $\partial_\pi(v,0)=v$, $\partial_\pi(v,1)=\pi(v)$, and $Y=[2^D]$. For $x_v\in Y^2$ put $r_v(x_v)(e)=x_{v,2}$ if $e=v$, $r_v(x_v)(e)=x_{v,1}$ if $e\ne v$, and $\alpha_v(x_v)=\mathbf 1[\pi(v)=v\Rightarrow x_{v,1}=x_{v,2}]$. For $\pi(e)\ne e$ the factor of $e$ in $\Pi_{E_\pi,Y}((r_v(x_v))_v)$ is $\mathbf 1[x_{e,2}=x_{\pi(e),1}]$; for $\pi(e)=e$ it is $1$ and $\alpha_e(x_e)=\mathbf 1[x_{e,2}=x_{\pi(e),1}]$. So
\[
 U_\pi(x)=\prod_v\alpha_v(x_v)\cdot\Pi_{E_\pi,Y}\bigl((r_v(x_v))_v\bigr).
\]
Let $F$ be an $\mathcal O$-admissible tensor valuation on $V$ and $d=d_F$. Lemma~\ref{pt:lem:basic}(e) with $h=\mathrm{id}_V$, Lemma~\ref{dy:lem:edge} twice and Lemma~\ref{dy:lem:cut} with $\alpha\equiv D$ on $E_\pi$, $\alpha'\equiv4$ on $P$ give
\[
 \begin{aligned}
 F(U_\pi;\mathrm{id}_V)&\le F(\Pi_{E_\pi,Y};\mathrm{id}_V)\le D\log2\sum_vd(v,\pi(v))\\
 &\le4\log2\sum_{p}d(\partial(p,0),\partial(p,1))\le F(W_{P,[16]};\mathrm{id}_V).
 \end{aligned}
\]
$U_\pi$ and $W_{P,[16]}$ are integral and nonzero, so Theorem~\ref{pc:thm:sep} gives $U_\pi\trianglelefteq_{\mathcal O}W_{P,[16]}$.
\end{proof}

\begin{lemma}\label{dy:lem:expand}
Let $(V,P,\partial)$ be a multigraph, $l,n\ge1$, $X_v$ finite sets and $A_v\in\{0,\pm1\}^{X_v\times(Y^{I_v})^n}$ with $Y=[2^l]$. Then $(\otimes_vA_v)W_{P,Y}^{\otimes n}\in\mathcal T((V,P,\partial);ln;X)$.
\end{lemma}

\begin{proof}
A point $z=(z_v)_v$, $z_v\in(Y^{I_v})^n$, has $W_{P,Y}^{\otimes n}(z)=1$ if and only if $z_{\partial(p,0)}(\kappa)(p,0)=z_{\partial(p,1)}(\kappa)(p,1)$ for all $p,\kappa$, and $W_{P,Y}^{\otimes n}(z)=0$ otherwise. These points correspond bijectively to $y\in\prod_p Y^n$ by $z_v(\kappa)(p,\epsilon)=y_p(\kappa)$; write $\zeta_v(y)$ for the resulting $z_v$, which depends only on $(y_p)_{p\ni v}$. Hence
\[
 \bigl((\otimes_vA_v)W_{P,Y}^{\otimes n}\bigr)(x)=\sum_{y\in\prod_pY^n}\prod_vA_v\bigl(x_v,\zeta_v(y)\bigr),
\]
which is~\eqref{od:eq:contr} after a fixed identification $Y^n\cong[2^{ln}]$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dy:prop:perm}]
Let $K=5$. Given $\nu,k_0\in\N$ put
\[
 a=2\nu+k_0+1,\qquad k=a^2,\qquad D=\beta=4^a,\qquad\ell=5,\qquad V=\F_2^k,\qquad P=V\times[D],
\]
and let $g$ be as in Lemma~\ref{dy:lem:gen}; $\ell$ is the number $l$ of Assertion~(P). Then $k\ge a\ge k_0$, $D^\nu=2^{2a\nu}\le2^{a^2}=2^k$ by $2\nu\le a$, $D\le\beta$, $\ell D=5\beta=K\beta$, and $g$ spans $V$. Let $b=4|P|+3=4\cdot2^kD+3$. By~\eqref{dy:eq:H} and Lemma~\ref{dy:lem:gen}, Lemma~\ref{dy:lem:route} with $\mathcal O=\mathcal O_3$ and $\mathrm{Cay}(g)$ gives $U_\pi\trianglelefteq_{\mathcal O_3}W_{P,[16]}$ for every permutation $\pi$ of $V$.

By~\eqref{pc:eq:defO} with $\eta=\log2$ there is $n_\pi\in\mathcal O_3^{\le}$ with $\mathfrak A^\circ_n(U_\pi,W_{P,[16]};\log2,\widetilde C)$ for all $\widetilde C\ge1$ and integers $n\ge n_\pi(\widetilde C)$; choose an integer $c\ge0$ with $n_\pi(\widetilde C)\le c\widetilde C^3$ for all $\pi$ and $\widetilde C\ge1$ (finitely many $\pi$), and put $n_0=8c+1$.

Let $C,C'\ge1$ and $n\ge n_0(C+C')^3$ be integers and $\pi$ a permutation of $V$. Then $n\ge1$ and
\[
 n\ge c(2(C+C'))^3\ge n_\pi(2(C+C')).
\]
 $\mathfrak A^\circ_n(U_\pi,W_{P,[16]};\log2,2(C+C'))$ for $\theta=2^{-C'n}$ gives $J\le e^{n\log2}=2^n$, sign matrices $A_{j,v}\in\{0,\pm1\}^{([2^D]^2)^n\times([16]^{I_v})^n}$, $d_j\in\N$ and an integral $Z''$ with
\[
 \Bigl|2^{-C'n}U_\pi^{\otimes n}(\xi)-\sum_{j\le J}2^{-d_j}\bigl((\otimes_vA_{j,v})W_{P,[16]}^{\otimes n}\bigr)(\xi)-Z''(\xi)\Bigr|\le e^{-2(C+C')n}\le2^{-(C'n+Cn+1)},
\]
the last by $m=(C+C')n\ge1$: $2^{m+1}\le2^{2m}\le e^{2m}$. Fix a bijection $\omega:[2^{Dn}]\to[2^D]^n$ and put $r(x)=(((\omega(x_{v,1})(\kappa),\omega(x_{v,2})(\kappa)))_{\kappa<n})_v$ for $x\in([2^{Dn}]^2)^V$. Then $U_\pi^{\otimes n}(r(x))=a_\pi(x)$, and by Lemma~\ref{dy:lem:expand} (applied to the matrices $(x_v,z)\mapsto A_{j,v}(r(x)_v,z)$)
\[
 t_j=\bigl((\otimes_vA_{j,v})W_{P,[16]}^{\otimes n}\bigr)\circ r\in\mathcal T\bigl(\mathrm{Cay}(g);4n;[2^{Dn}]^2\bigr),\qquad|t_j|\le2^{4n|P|} .
\]
Lemma~\ref{dy:lem:int} for the function $a_\pi$, with $\mathcal T=\mathcal T(\mathrm{Cay}(g);4n;[2^{Dn}]^2)\ni0$, $J'=2^n$, $b_1=4n|P|+n$ (for its $b$), $Z'=Z''\circ r$, $H=C'n\ge1$, $A=Cn$, $L=(C+b)n$, $Z_0=bn$ applies: $|a_\pi|\le1\le2^{b_1}$, $\sum_j|t_j|\le2^n2^{4n|P|}=2^{b_1}$, and
\[
 (C+b)n\ge Cn+4n|P|+n+1,\qquad bn\ge4n|P|+n+2\qquad(n\ge1).
\]
So $a_\pi$ satisfies $\mathrm{Int}(\mathcal T(\mathrm{Cay}(g);4n;[2^{Dn}]^2);2^n,(C+b)n,C'n,Cn,bn)$. By Lemma~\ref{dy:lem:gen}, $\mathrm{Cay}(g)$ is connected, and $P\ne\varnothing$; so Lemma~\ref{dy:lem:common} with $l=4n$, $w=n$ shows that every sum of a subfamily of $2^n$ elements of $\mathcal T(\mathrm{Cay}(g);4n;[2^{Dn}]^2)$ lies in $\mathcal T(\mathrm{Cay}(g);5n;[2^{Dn}]^2)$. Lemma~\ref{dy:lem:group} gives
\[
 a_\pi\ \text{satisfies}\ \mathrm{Int}\bigl(\mathcal T(\mathrm{Cay}(g);\ell n;[2^{\beta n}]^2);(C+b)n+C'n,(C+b)n,C'n,Cn,bn\bigr),
\]
and $(C+b)n+C'n=(C+C'+b)n$.
\end{proof}


\section{Matrix chains and elimination of tables}\label{nf:heading276}
\sectionopening{In this section, we estimate the change of rank along a chain of matrices. The estimate allows us to eliminate the tables and obtain the box contradiction. We begin in \S\ref{lr:sss:chain} with the rank bound for a chain of matrices.}

\subsection{Rank bound, truncations and the matrix chain}\label{lr:sss:chain}
We prove the matrix part of the incompatibility of Assertions~(C) and~(P) of Definition~\ref{od:def:CP}, in the notation of \S\ref{od:sss:defs}. A rational matrix close to half the identity modulo one has large rank (Proposition~\ref{lr:prop:pack}); comparisons of small rank compose, which gives an explicit impossibility (Lemma~\ref{lr:lem:leadsto}, Proposition~\ref{lr:prop:end}).

Truncations of Laurent polynomials differ by little modulo one (Lemma~\ref{lr:lem:trunc}); the local comparisons $\Longrightarrow$ are reflexive, transitive and stable under the changes of variables used later (Lemmas~\ref{lr:lem:local}, \ref{lr:lem:transfer}). Along a chain of matrices, local comparisons of the cells give a comparison of small rank of the truncated chains (Proposition~\ref{lr:prop:chain}).

Finally we fix the binary layout of the chain used in the finite obstruction, prove its size and norm bounds and the specialized chain comparison (\S\ref{lr:par:layout}, Lemmas~\ref{lr:lem:sizes}, \ref{lr:lem:BE}, Corollary~\ref{lr:cor:planchain}), and express the sum of the values of a family of plans as a chain with one common cell function (Proposition~\ref{lr:inp:split}). In \cite{abcQ} this is \S\S36.6--37.4.

\paragraph{The rank of an approximation to half the identity}
\begin{proposition}\label{lr:prop:pack}
Let $X$ be finite, $N=|X|$ and $A\in\Q^{X\times X}$. If $N=0$, then $\operatorname{rank}A=0$. For $N\ge1$ suppose that $h\in\N$ and
\[
 |A(x,y)|\le 2^h,\qquad A(x,y)\equiv_{1/(16N)}\tfrac12[x=y]\qquad(x,y\in X).
\]
Then
\begin{equation}
 4^N\le\bigl(2^h\cdot16N\bigr)^{\operatorname{rank}A},\qquad N\le\operatorname{rank}(A)\,\bigl(h+\lfloor\log_2N\rfloor+8\bigr).
\end{equation}
In particular, for $N=2^n$ and $h,r\in\N$,
\[
 \|A\|_\infty\le2^{h+1+r},\quad A\equiv_{1/(32N)}\tfrac12 I_N
 \quad\Longrightarrow\quad N\le\operatorname{rank}(A)(h+r+n+9).
\]
\end{proposition}
\begin{proof}
Assume $N\ge1$ and put
\[
 d=\operatorname{rank}A,\qquad a=2^h,\qquad \eta=(16N)^{-1}.
\]
Choose $Z\in\Z^{X\times X}$ with $\|E\|_\infty\le\eta$ for $E=\tfrac12 I-Z-A$. Since
\[
 2(A+E)=I-2Z,\qquad \det(I-2Z)\equiv1\pmod 2,
\]
we have $1\le|\det(I-2Z)|=2^N|\det(A+E)|$.

For $S\subseteq X$ let $B_S$ have the covectors of $A$ at $x\in S$ and those of $E$ elsewhere. Multilinearity and the rank bound give
\[
 \det(A+E)=\sum_{S\subseteq X}\det B_S
 =\sum_{|S|\le d}\det B_S.
\]
For $|S|\le d$, the permutation expansion and $a\ge1\ge\eta$ give
\[
 |\det B_S|\le N!\,a^{|S|}\eta^{N-|S|}
 \le N!\,\eta^N(a/\eta)^d.
\]
With $N!\le N^N$ this yields
\[
 1\le2^N\cdot2^N\cdot N^N\eta^N(a/\eta)^d=(4N\eta)^N(a/\eta)^d=4^{-N}(16Na)^d ,
\]
which proves the first bound. Putting $m=\lfloor\log_2N\rfloor$, we have
\[
 N<2^{m+1},\qquad 2^N\le4^N\le(16Na)^d\le2^{d(h+m+5)}.
\]
Thus $N\le d(h+m+5)\le d(h+m+8)$. For $N=2^n$ apply this bound with $m=n$ and $h$ replaced by $h+1+r$, using $1/(32N)\le1/(16N)$ and Lemma~\ref{od:lem:close}(b).
\end{proof}

\begin{lemma}\label{lr:lem:leadsto}
Fix $s,h\in\N$ and $A,B,C:X\times Y\to\Q$ with $Y$ finite. At $(s,h)$ we have
\[
 \begin{aligned}
 \textup{(a)}\quad A\equiv_{2k2^{-s}}B,\quad r\ge0
   &\ \Longrightarrow\ A\leadsto_{k,r}B,\\
 \textup{(b)}\quad A\leadsto_{k,r}B,\quad r\le r'
   &\ \Longrightarrow\ A\leadsto_{k,r'}B,\\
 \textup{(c)}\quad A\leadsto_{k,r}B,\quad B\leadsto_{k',r'}C
   &\ \Longrightarrow\ A\leadsto_{k+k',r+r'}C.
 \end{aligned}
\]
\textup{(d)} If $A\leadsto_{k,r}B$ at $(s,h)$ and $h\le h'$, then $A\leadsto_{k,r}B$ at $(s,h')$.
\end{lemma}
\begin{proof}
Take $P=0$ in (a). Parts (b) and (d) follow by monotonicity. For (c) choose $P,P'$ as in the definition, so that
\[
 A\equiv_{2k2^{-s}}B+P,\qquad B\equiv_{2k'2^{-s}}C+P'.
\]
By Lemma~\ref{od:lem:close}(a),(c),
\[
 B+P\equiv_{2k'2^{-s}}C+P'+P,\qquad
 A\equiv_{2(k+k')2^{-s}}C+(P+P').
\]
It remains to note that
\[
 \operatorname{rank}(P+P')\le\operatorname{rank}P+\operatorname{rank}P'\le r+r',\qquad
 \|P+P'\|_\infty\le(k+k')2^{h+1}.\qedhere
\]
\end{proof}

\begin{proposition}\label{lr:prop:end}
Let $X$ be a finite set with $|X|=N=2^n$, $s,h,k_0,k_1,k_2,r,R,\Delta\in\N$, $\rho_1,\rho_2\ge0$ and $A_1,\dots,A_4\in\Q^{X\times X}$ with
\[
 \tfrac12I+A_4\equiv_{2k_02^{-s}}A_1,\qquad A_1\leadsto_{k_1,\rho_1}A_2,\qquad A_2\equiv_{2^{-s}}A_3,\qquad A_3\leadsto_{k_2,\rho_2}A_4\quad(\text{at }(s,h)),
\]
$k_0+k_1+1+k_2\le r$ and $\rho_1+\rho_2\le RN/2^\Delta$. Then there is $P\in\Q^{X\times X}$ with $\operatorname{rank}P\le\rho_1+\rho_2$, $\|P\|_\infty\le2^{h+1+r}$ and $P\equiv_{2r2^{-s}}\frac12I$, and the two inequalities
\begin{equation}\label{lr:eq:end}
 64r\,2^n\le2^s,\qquad R(h+r+n+9)<2^\Delta
\end{equation}
do not both hold.
\end{proposition}
\begin{proof}
Let $A_1\equiv_{2k_12^{-s}}A_2+P_1$, $A_3\equiv_{2k_22^{-s}}A_4+P_2$ with $\operatorname{rank}P_\nu\le\rho_\nu$, $\|P_\nu\|_\infty\le k_\nu2^{h+1}$, and $P=P_1+P_2$. By Lemma~\ref{od:lem:close},
\[
 \tfrac12I+A_4\equiv_{2k_02^{-s}}A_1\equiv_{2k_12^{-s}}A_2+P_1\equiv_{2^{-s}}A_3+P_1\equiv_{2k_22^{-s}}A_4+P_2+P_1 ,
\]
so $\frac12I\equiv_\varepsilon P$ with $\varepsilon=(2k_0+2k_1+1+2k_2)2^{-s}\le2r2^{-s}$. Further $\operatorname{rank}P\le\rho_1+\rho_2$ and
\[
 \|P\|_\infty\le(k_1+k_2)2^{h+1}\le r2^{h+1}\le2^{h+1+r}.
\]
Suppose \eqref{lr:eq:end}. Since $r\ge1$,
\[
 2r2^{-s}\le\frac{2r}{64r2^n}=\frac1{32N}.
\]
Proposition~\ref{lr:prop:pack} now gives the contradiction
\[
 N\le\operatorname{rank}(P)(h+r+n+9)\le\frac{RN}{2^\Delta}(h+r+n+9)<N.\qedhere
\]
\end{proof}

\paragraph{Truncations and local comparisons}
Throughout, $\mathfrak F=(H,D,s,\Delta)$ is a truncation datum (Definition~\ref{od:def:frame}) and $h\in\N$ is the height at which $\leadsto$ and $\Longrightarrow$ are taken (Definition~\ref{od:def:compare}).

\begin{lemma}\label{lr:lem:trunc}
Let $i,c\in\N$ and $W\in\mathcal R_{<i+1}$ with $|W|_D\le2^c$ and $c+s\le H_i$. Then $\mathcal T_iW\equiv_{2^{-s}}\mathcal T_{i+1}W$.
\end{lemma}
\begin{proof}
For $\alpha\in\mathrm{supp}\,W$, $S_i(\alpha)=S(\alpha)$, so $\mathsf P_{i+1}(\alpha)\Leftrightarrow\mathsf P_i(\alpha)\wedge0<S(\alpha)\le H_i$ and
\[
 \mathcal T_iW-\mathcal T_{i+1}W=\sum_{\mathsf P_i(\alpha),\,S(\alpha)\le0}w_\alpha2^{-S(\alpha)}+\sum_{\mathsf P_i(\alpha),\,S(\alpha)>H_i}w_\alpha2^{-S(\alpha)} .
\]
The first sum is an integer. In the second, $2^{-S(\alpha)}<2^{-H_i}\le2^{-c-s}$ and $|w_\alpha|\le|w_\alpha|2^{|\alpha|_1/D}$, so its absolute value is at most $2^{-c-s}|W|_D\le2^{-s}$.
\end{proof}
The proof uses of $\mathfrak F$ only the ceilings $H_i$, $D\ge1$ and $s$; hence Lemma~\ref{lr:lem:trunc} holds for arbitrary $D\ge1$ and $s\in\N$ in place of the values of $\mathfrak F$ (with the norm $|\cdot|_D$ for this $D$).

\begin{lemma}\label{lr:lem:test}
Let $L$ be a test of type $(i,c,a)$ on $X\times Y\times Z\times T\times T$ and $\Phi:Z\times T\times T\to\mathcal R_{<i'}$ with $i\le i'$ and $|\Phi(z,t,t')|_D\le2^m$. Then $L\Phi\in\mathcal R_{<i'}$ and $|L\Phi(x,y)|_D\le2^{c+m}$. A test of type $(i,c,a)$ is of type $(i',c',a')$ for $i\le i'$, $c\le c'$, $a\le a'$.
\end{lemma}
\begin{proof}
Lemma~\ref{od:lem:norm}(a),(d): $|L\Phi(x,y)|_D\le\sum_{z,t,t'}|L(x,y,z,t,t')|_D\,2^m\le2^{c+m}$. For the last assertion: $\mathcal R_{<i}\subseteq\mathcal R_{<i'}$ (Lemma~\ref{od:lem:norm}(d)), $2^c\le2^{c'}$, and a factorization of length $a$ has $|M|\le a\le a'$, so it is one of length $a'$.
\end{proof}

\begin{lemma}\label{lr:lem:local}
Let $\Phi,\Phi',\Phi'':Z\times T\times T\to\mathcal R$ and $i,k,k',c\in\N$.
\begin{itemize}
\item[(a)] $\Phi\Longrightarrow_{i,0,c}\Phi$; if $\Phi\Longrightarrow_{i,k,c}\Phi'$ and $c'\le c$, then $\Phi\Longrightarrow_{i,k,c'}\Phi'$.
\item[(b)] If $\Phi\Longrightarrow_{i,k,c}\Phi'$ and $\Phi'\Longrightarrow_{i+k,k',c}\Phi''$, then $\Phi\Longrightarrow_{i,k+k',c}\Phi''$.
\item[(c)] If $\mathfrak F$ is flat at some height on $[i,i+k)$ and $\Phi$ takes values in $\mathcal R_{<i}$, then $\Phi\Longrightarrow_{i,k,c}\Phi$.
\item[(d)] Let $m,h'\in\N$. If $\mathfrak F$ is flat at height $h'$ on $[i,i+1)$, $\Phi'(z,t,t')\sim_i\Phi(z,t,t')$, $\Phi'(z,t,t')\in\mathcal R_{<i+1}$ and $|\Phi'(z,t,t')|_D\le2^m$ for all $(z,t,t')$, and $c+m+s\le h'$, then $\Phi\Longrightarrow_{i,1,c}\Phi'$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $L$ be a test of type $(i,c,a)$. (a) $\mathcal T_i(L\Phi)\leadsto_{0,0}\mathcal T_i(L\Phi)$ by Lemma~\ref{lr:lem:leadsto}(a); a test of type $(i,c',a)$ is of type $(i,c,a)$. (b) $L$ is of type $(i+k,c,a)$ (Lemma~\ref{lr:lem:test}), so $\mathcal T_i(L\Phi)\leadsto_{k,r_1}\mathcal T_{i+k}(L\Phi')\leadsto_{k',r_2}\mathcal T_{i+k+k'}(L\Phi'')$ with $r_1=k\rho(h,i+k)a|T|/2^\Delta$, $r_2=k'\rho(h,i+k+k')a|T|/2^\Delta$, and $r_1+r_2\le(k+k')\rho(h,i+k+k')a|T|/2^\Delta$ since $\rho$ is nondecreasing; apply Lemma~\ref{lr:lem:leadsto}(c),(b). (c) $L\Phi\in\mathcal R_{<i}$ (Lemma~\ref{lr:lem:test}), so $\mathcal T_{i+k}(L\Phi)=\mathcal T_i(L\Phi)$ by Lemma~\ref{od:lem:trunc}(b) (note $i\ge1$ by flatness); apply Lemma~\ref{lr:lem:leadsto}(a). (d) The relation $\sim_i$ is preserved by multiplication by elements of $\mathcal R$ and by sums, by linearity of $[\cdot]_{\mathsf P}$; hence $L\Phi'\sim_iL\Phi$ entrywise and $\mathcal T_i(L\Phi)=\mathcal T_i(L\Phi')$ (Lemma~\ref{od:lem:trunc}(c)).

By Lemma~\ref{lr:lem:test}, $L\Phi'\in\mathcal R_{<i+1}$ and $|L\Phi'|_D\le2^{c+m}$; flatness gives $H_i=h'\ge c+m+s$, so Lemma~\ref{lr:lem:trunc} gives $\mathcal T_i(L\Phi')\equiv_{2^{-s}}\mathcal T_{i+1}(L\Phi')$. Thus $\mathcal T_i(L\Phi)\equiv_{2\cdot1\cdot2^{-s}}\mathcal T_{i+1}(L\Phi')$, and Lemma~\ref{lr:lem:leadsto}(a) gives the comparison with $k=1$.
\end{proof}

\begin{lemma}\label{lr:lem:transfer}
Let $\Phi,\Phi':Z\times T\times T\to\mathcal R$, $Z',T',A$ finite, $i,k,c,m\in\N$, $M:Z'\times T'\times T'\times A\to\mathcal R_{<i}$ with $\sum_{y\in A}|M(z,a,b,y)|_D\le2^m$ for all $(z,a,b)$, and $\lambda:Z'\times T'\times T'\times A\to Z$. For $\Psi\in\{\Phi,\Phi'\}$ put, on $Z'\times(T'\times T)\times(T'\times T)$,
\[
 \Psi^\lambda\bigl(z,(a,t),(b,t')\bigr)=\sum_{y\in A}M(z,a,b,y)\,\Psi(\lambda(z,a,b,y),t,t') .
\]
\begin{itemize}
\item[(a)] If $\Phi\Longrightarrow_{i,k,c+m}\Phi'$, then $\Phi^\lambda\Longrightarrow_{i,k,c}\Phi'^\lambda$.
\item[(b)] If $\Phi\Longrightarrow_{i,k,c}\Phi'$ and $\epsilon:T'\to T$ is a bijection, then $(z,a,b)\mapsto\Phi(z,\epsilon a,\epsilon b)\Longrightarrow_{i,k,c}(z,a,b)\mapsto\Phi'(z,\epsilon a,\epsilon b)$.
\item[(c)] If $\Phi\Longrightarrow_{i,k,c}\Phi'$ and $\lambda:Z'\to Z$, then $(z,t,t')\mapsto\Phi(\lambda z,t,t')\Longrightarrow_{i,k,c}(z,t,t')\mapsto\Phi'(\lambda z,t,t')$.
\item[(d)] If $f,f':Z\to\mathcal R$ satisfy $f\Longrightarrow_{i,k,c}f'$ (scalars), then $(z,t,t')\mapsto f(z)[t=t']\Longrightarrow_{i,k,c}(z,t,t')\mapsto f'(z)[t=t']$ on $Z\times T\times T$.
\item[(e)] If $W:Z'\times A\to\mathcal R_{<i}$ with $\sum_y|W(z,y)|_D\le2^m$, $\lambda:Z'\times A\to Z$ and $\Phi\Longrightarrow_{i,k,c+m}\Phi'$, then $\sum_yW(z,y)\Phi(\lambda(z,y),t,t')\Longrightarrow_{i,k,c}\sum_yW(z,y)\Phi'(\lambda(z,y),t,t')$ on $Z'\times T\times T$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $L$ be a test of type $(i,c,\ell)$ on $X\times Y\times Z'\times(T'\times T)\times(T'\times T)$ and put, for $\zeta\in Z$,
\[
 L'(x,y,\zeta,t,t')=\sum_{(z,a,b,y'):\,\lambda(z,a,b,y')=\zeta}L\bigl(x,y,z,(a,t),(b,t')\bigr)M(z,a,b,y') .
\]
Then $L'\Psi=L\Psi^\lambda$ for every $\Psi$, by summing first over $(z,a,b,y')$ with $\lambda(z,a,b,y')=\zeta$. $L'$ takes values in $\mathcal R_{<i}$, and by Lemma~\ref{od:lem:norm}
\[
 \sum_{\zeta,t,t'}|L'(x,y,\zeta,t,t')|_D\le\sum_{z,(a,t),(b,t')}|L(x,y,z,(a,t),(b,t'))|_D\sum_{y'}|M(z,a,b,y')|_D\le2^{c+m}.
\]
If $L=\sum_{\mu\le\ell}F_\mu(x,(a,t))G_\mu(y,z,(b,t'))$ is the factorization of the first grouping, then
\[
 L'(x,y,\zeta,t,t')=\sum_{a\in T'}\sum_{\mu}F_\mu(x,(a,t))\Bigl(\sum_{z,b,y':\,\lambda(z,a,b,y')=\zeta}G_\mu(y,z,(b,t'))M(z,a,b,y')\Bigr),
\]
a factorization of the grouping $(x,t)\mid(y,\zeta,t')$ of length $|T'|\ell$; the second grouping is symmetric. So $L'$ is a test of type $(i,c+m,|T'|\ell)$ on $X\times Y\times Z\times T\times T$, and $\Phi\Longrightarrow_{i,k,c+m}\Phi'$ gives $\mathcal T_i(L\Phi^\lambda)\leadsto_{k,r}\mathcal T_{i+k}(L\Phi'^\lambda)$ with $r=k\rho(h,i+k)\,|T'|\ell\,|T|/2^\Delta=k\rho(h,i+k)\,\ell\,|T'\times T|/2^\Delta$, the bound required for the state set $T'\times T$.
(b) For a test $L$ on states $T'$, $L'(x,y,z,t,t')=L(x,y,z,\epsilon^{-1}t,\epsilon^{-1}t')$ is a test of the same type on states $T$ with $L'\Phi=L(\Phi\circ\epsilon)$, and $|T'|=|T|$.
(c) Apply (a) with $T'=A=\{\ast\}$, $M=1$, $m=0$ ($1\in\mathcal R_{<i}$), and then (b) with $\{\ast\}\times T\cong T$.
(d) Apply (a) to the scalars ($T=\{\ast\}$) with $T'=T$, $A=\{\ast\}$, $M(z,a,b,\ast)=[a=b]$, $m=0$, $\lambda(z,a,b,\ast)=z$, and then (b) with $T\times\{\ast\}\cong T$.
(e) Apply (a) with $T'=\{\ast\}$, $M(z,\ast,\ast,y)=W(z,y)$ and (b).
\end{proof}

\paragraph{Comparison along a chain}
\begin{lemma}\label{lr:lem:chainnorm}
In Definition~\ref{od:def:chain}, let $g,m,i'\in\N$ with $|\Gamma|,|S|\le2^g$, and let $P,Q,C_j$ take values in $\mathcal R_{<i'}$ with norms $|\cdot|_D\le2^m$. Then $\mathcal M(C)(x,y)\in\mathcal R_{<i'}$ and $|\mathcal M(C)(x,y)|_D\le2^{(B+2)(g+m)}$. If moreover $i'\le i+1$ and $(B+2)(g+m)+s\le H_i$, then $\mathcal T_i\mathcal M(C)\equiv_{2^{-s}}\mathcal T_{i+1}\mathcal M(C)$.
\end{lemma}
\begin{proof}
\eqref{od:eq:chain} is a sum of $|\Gamma||S|^{B+1}\le2^{(B+2)g}$ products of $B+2$ factors of norm $\le2^m$ in $\mathcal R_{<i'}$; apply Lemma~\ref{od:lem:norm}(b),(d). The last assertion is Lemma~\ref{lr:lem:trunc} with $c=(B+2)(g+m)$.
\end{proof}

\begin{proposition}\label{lr:prop:chain}
In Definition~\ref{od:def:chain}, let $h,i,k,c,m,g\in\N$, and let $C_j,C'_j$ $(j<B)$ be two families of cells. Assume
\begin{itemize}
\item $P,Q$ and all $C_j$ take values in $\mathcal R_{<i}$, and $C'_j$ in $\mathcal R_{<i+(j+1)k}$;
\item all values of $P,Q,C_j,C'_j$ have norm $|\cdot|_D\le2^m$, and $|\Gamma|,|S|\le2^g$;
\item $C_j\Longrightarrow_{i+jk,k,c}C'_j$ at height $h$ for $j<B$, with $Z=\Gamma\times O\times O$, and $(B+2)(g+m)\le c$.
\end{itemize}
Then, at $(s,h)$,
\begin{equation}\label{lr:eq:chain}
 \mathcal T_i\mathcal M(C)\ \leadsto_{Bk,\;Bk\,\rho(h,i+Bk)\,|\Gamma||S|/2^\Delta}\ \mathcal T_{i+Bk}\mathcal M(C') .
\end{equation}
\end{proposition}
\begin{proof}
We prove, by induction on $B$, the following claim for all $i,l\in\N$ and all left end arrays $P$ with values in $\mathcal R_{<i}$ of norm $\le2^l$ (the other hypotheses being as stated, with $m$ bounding $Q,C_j,C'_j$): if $l+2g+B(g+m)\le c$, then \eqref{lr:eq:chain} holds. The proposition is the case $l=m$, since $m+2g+B(g+m)\le(B+2)(g+m)$.

For $B=0$, $\mathcal M(C)=\mathcal M(C')$ and \eqref{lr:eq:chain} holds with $P=0$ (Lemma~\ref{lr:lem:leadsto}(a)). Let $B\ge1$ and assume the claim for $B-1$. Put
\begin{align*}
 R_\gamma(y,s_1)&=\sum_{s_2,\dots,s_B\in S}Q(\gamma,y,s_B)\prod_{1\le j<B}C_j\bigl((\gamma,o_j,o'_j),t_j,t'_j\bigr),\\ L\bigl(x,y,(\gamma,o,o'),t,t'\bigr)&=P(\gamma,x,e_0^{-1}(o,t))\,R_\gamma(y,e_0^{-1}(o',t')) .
\end{align*}
Since $e_0$ is a bijection, $\mathcal M(C)=LC_0$, and $LC'_0=\mathcal M(C'_0,C_1,\dots,C_{B-1})$.

\emph{$L$ is a test of type $(i,c,|\Gamma||O|)$.} Its values lie in $\mathcal R_{<i}$. $R_\gamma$ is a sum of $|S|^{B-1}$ products of $B$ factors of norm $\le2^m$, so $|R_\gamma|_D\le2^{(B-1)(g+m)+m}$ and
\[
 \sum_{z,t,t'}|L(x,y,z,t,t')|_D=\sum_{\gamma}\sum_{u,v\in S}|P(\gamma,x,u)R_\gamma(y,v)|_D\le2^{3g+l+(B-1)(g+m)+m}=2^{l+2g+B(g+m)}\le2^c .
\]
The two groupings factor through the index $(\gamma_1,o_1)\in\Gamma\times O$:
\begin{align*}
 L&=\sum_{(\gamma_1,o_1)}P(\gamma_1,x,e_0^{-1}(o_1,t))\cdot[\gamma=\gamma_1,o=o_1]R_\gamma(y,e_0^{-1}(o',t'))\\&=\sum_{(\gamma_1,o_1)}[\gamma=\gamma_1,o'=o_1]P(\gamma,x,e_0^{-1}(o,t))\cdot R_{\gamma_1}(y,e_0^{-1}(o_1,t')) .
\end{align*}

\emph{First replacement.} $C_0\Longrightarrow_{i,k,c}C'_0$ and $|\Gamma||O||T|=|\Gamma||S|$ give
\[
 \mathcal T_i\mathcal M(C)\leadsto_{k,\;k\rho(h,i+k)|\Gamma||S|/2^\Delta}\mathcal T_{i+k}\mathcal M(C'_0,C_1,\dots,C_{B-1}).
\]
\emph{Remaining replacements.} $\mathcal M(C'_0,C_1,\dots,C_{B-1})$ is the chain of the $B-1$ cells $C_1,\dots,C_{B-1}$ (bijections $e_1,\dots,e_{B-1}$) with left end array $P'(\gamma,x,s_1)=\sum_{s_0}P(\gamma,x,s_0)C'_0((\gamma,o_0,o'_0),t_0,t'_0)$, which has values in $\mathcal R_{<i+k}$ of norm $\le2^{l'}$, $l'=g+l+m$.

The hypotheses hold at $i+k$ for the cells $C_{j+1},C'_{j+1}$ $(j<B-1)$: $C_{j+1}\in\mathcal R_{<i}\subseteq\mathcal R_{<i+k}$, $C'_{j+1}\in\mathcal R_{<(i+k)+(j+1)k}$, $C_{j+1}\Longrightarrow_{(i+k)+jk,k,c}C'_{j+1}$, and
\[
 l'+2g+(B-1)(g+m)=l+2g+B(g+m)\le c.
\]
By induction
\[
 \mathcal T_{i+k}\mathcal M(C'_0,C_1,\dots,C_{B-1})\leadsto_{(B-1)k,\;(B-1)k\rho(h,i+Bk)|\Gamma||S|/2^\Delta}\mathcal T_{i+Bk}\mathcal M(C').
\]
Since $\rho(h,i+k)\le\rho(h,i+Bk)$, Lemma~\ref{lr:lem:leadsto}(c),(b) give \eqref{lr:eq:chain}.
\end{proof}

\paragraph{The binary layout of the chain}\label{lr:par:layout}
We fix the index sets of Definition~\ref{od:def:chain} used in the finite obstruction, the plans which describe the matrix entries, and the endpoint indicators; we use the binary arrays of \S\ref{od:sss:defs}. For a partial map $\nu$ we write $\nu(f)=\bot$ if $\nu$ is undefined at $f$. For finite sets $\mathcal J,\mathcal P$, $\nu:\mathcal J\to\mathcal P$ and $v:\mathcal J\to\F$, the \emph{transfer} is $\nu_*v(p)=\sum_{j:\nu(j)=p}v(j)\in\F$; if $\nu$ is injective, $\nu_*v(\nu(j))=v(j)$. For a partial map $\nu$ the sum runs over the domain of $\nu$.

\begin{definition}[Layouts]\label{lr:def:layout}
A \emph{layout} $\mathfrak L$ consists of $T',l,T,H,\pi,b,n_R,n_P,n_A,k_0\in\N$, an additive bijection $\varepsilon:G_{T'}\times G_{l+1}\to G_T$, finite sets $\mathsf J,\mathsf U,\mathsf W$, a map $\psi$ attaching to every $\kappa:G_T\times Q\to\F^b$ a map $\psi_\kappa:G_T\times Q\to G_T\times(Q\sqcup[n_R])$, where $Q=[H+1]\times[\pi]$, and an injection $\mathrm{cn}:Q\sqcup([n_P]\times\{0,1\})\sqcup[n_A]\hookrightarrow G_T$.

We put $B=H+1$ (the number of cells), $\mathcal N=G_T\times(Q\sqcup([n_P]\times\{0,1\})\sqcup[n_A])$ (the \emph{nodes}; nodes in $G_T\times Q$ are \emph{ordinary}), $\mathrm{nm}(g,\theta)=(g,\mathrm{cn}(\theta))\in G_T\times G_T=\F^{[T]\sqcup[T]}$ (the \emph{name}, injective), and
\[
 S=\F^{G_T\times Q\times G_l},\quad O=\F^{G_T\times[\pi]\times G_l},\quad T_\circ=\F^{G_T\times[H]\times[\pi]\times G_l},\quad\Gamma=\F^{G_T\times([k_0]\sqcup([n_R]\sqcup[n_P]\sqcup[n_A])\times G_{l+1})}.
\]
For $c\in[B]$, $e_c:S\to O\times T_\circ$ is $e_c(s)=\bigl((g,q,j)\mapsto s(g,(c,q),j),\ (g,(k,q),j)\mapsto s(g,(\sigma_c(k),q),j)\bigr)$ with $\sigma_c:[H]\to[B]\smallsetminus\{c\}$ increasing. For $\gamma\in\Gamma$ write $\kappa_\gamma\in\F^{G_T\times[k_0]}$ (the \emph{selector}) and $\gamma_R(g,r),\gamma_P(g,r'),\gamma_A(g,a)\in\F^{G_{l+1}}$ for its restrictions.

The layout is \emph{routing} if for every $\kappa$ with $\mathrm{num}(\kappa(o))<B$ $(o\in G_T\times Q)$ and $|\{o:\mathrm{num}(\kappa(o))=c\}|\le(\pi+1)2^T$ $(c\in[B])$, $\psi_\kappa$ is injective and $\psi_\kappa(o)=(g,(c,q))$ implies $\mathrm{num}(\kappa(o))=c$.
\end{definition}

\begin{definition}[Plans]\label{lr:def:plan}
Let $\mathfrak L$ be a layout and $\mathsf F=G_T\times[B]\times\mathsf J$ (the \emph{factor places}). A \emph{plan} is $\mathfrak p=(u,\nu)$ with $u:\mathsf F\to\F^{\mathsf U}$ and a partial map $\nu:\mathsf F\times\mathsf W\to\mathcal N$.

The \emph{color} of a node $n$ is the least $c\in[B]$ with $n=\nu((g,c,a),d)$ for some $(g,a,d)$, and $\mathrm{col}(n)=\bot$ if there is no such $c$; $\kappa_{\mathfrak p}(o)\in\F^b$ is the binary expansion of $\mathrm{col}(o)$ for ordinary $o$ (zero if $\mathrm{col}(o)=\bot$).

The plan is \emph{valid} if $\nu$ is injective on its domain, every ordinary node and every node in $G_T\times[n_A]$ has a color,
\[
 \mathrm{col}(g,(r,0))=\bot\Leftrightarrow\mathrm{col}(g,(r,1))=\bot,
\]
and $|\{o\in G_T\times Q:\mathrm{col}(o)=c\}|\le(\pi+1)2^T$ for $c\in[B]$. For $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l+1})}\to\mathcal R$ and $w:G_T\times(Q\sqcup[n_A])\to\F^{G_{l+1}}$, the \emph{value} is
\[
 V_{\mathfrak p}(E,w)=\sum_{y:G_T\times[n_P]\to\F^{G_{l+1}}}\bigl[\mathrm{col}(g,(r,0))=\bot\Rightarrow y(g,r)=0\bigr]\prod_{f\in\mathsf F}E\bigl(u_f,(v_{f,d})_{d\in\mathsf W}\bigr),
\]
where $v_{f,d}=0$ if $\nu(f,d)=\bot$, and $v_{f,d}=w(g,q)$, $y(g,r)$, $w(g,a)$ if $\nu(f,d)=(g,q)$, $(g,(r,\cdot))$, $(g,a)$ respectively. A \emph{family of plans} of graph size $x$ is a set $\mathcal G$ of \emph{good} selectors $\kappa\in\F^{G_T\times[k_0]}$ with a valid plan $\mathfrak p_\kappa$ for $\kappa\in\mathcal G$ (and an arbitrary plan otherwise), such that the map sending $\kappa$ to the array with the values $[\kappa\in\mathcal G]$ and $[\kappa\in\mathcal G]\cdot\omega_g$ at every site $g$ has graph size $\le x2^T$; here $\omega_g$ lists the controls $u_{(g,c,a)}$, for each $((g,c,a),d)$ the digit $[\nu((g,c,a),d)\ne\bot]$ and the name digits of $\nu((g,c,a),d)$ (zero if undefined), and for each node $(g,\theta)$ the digit $[\mathrm{col}(g,\theta)\ne\bot]$ and the $b$ digits of $\mathrm{col}(g,\theta)$ (zero if undefined).
\end{definition}

\begin{definition}[The common cell function and the plan chain]\label{lr:def:BE}
Let $\mathfrak L$ be a layout. The \emph{record kinds} at a site are $\mathcal K=(\mathsf J\times\mathsf W)\sqcup[\pi]\sqcup[n_R]\sqcup([n_P]\times\{0,1\})\sqcup[n_A]$. A \emph{datum} is $\mathbf d:G_T\to\F^{\Delta_0}$ with $\Delta_0=(\mathsf J\times\mathsf U)\sqcup\mathcal K\times(\{\mathrm{act},\mathrm{side}\}\sqcup[T]\sqcup[T])\sqcup([n_R]\sqcup[n_P]\sqcup[n_A])\times G_{l+1}\sqcup\{0,1\}\times[\pi]\times G_l$: controls $\mathbf d_g(a,\cdot)\in\F^{\mathsf U}$, record flags and names, words $\mathbf d_g(R,r),\mathbf d_g(P,r'),\mathbf d_g(A,a)\in\F^{G_{l+1}}$ and two arrays $\mathbf d_g(0,\cdot),\mathbf d_g(1,\cdot)\in\F^{[\pi]\times G_l}$.

For $\mathrm{sl}:G_T\to\F^{(\mathsf J\times\mathsf W)\times G_{l+1}}$ the record $(g,k)$ carries the word $\mathrm{sl}_g(k,\cdot)$ for $k\in\mathsf J\times\mathsf W$; $j\mapsto\mathbf d_g(j_0,q,(j_1,\dots,j_l))$ for $k=q\in[\pi]$; $\mathbf d_g(R,r)$, $\mathbf d_g(P,r')$, $\mathbf d_g(A,a)$ for $k=r$, $(r',\cdot)$, $a$. For $E$ as in Definition~\ref{lr:def:plan} put
\begin{multline*}
 B_E(\mathbf d)=\sum_{\mathrm{sl}}\bigl[\mathbf d_g((a,d),\mathrm{act})=0\Rightarrow\mathrm{sl}_g((a,d),\cdot)=0\bigr]\ \mathsf{Match}(\mathbf d,\mathrm{sl})\\ \times\prod_{g\in G_T}\prod_{a\in\mathsf J}E\bigl(\mathbf d_g(a,\cdot),(\mathrm{sl}_g((a,d),\cdot))_{d\in\mathsf W}\bigr),
\end{multline*}
where $\mathsf{Match}$ is $\mathsf{Match}_{\mathcal K,[T]\sqcup[T],G_{l+1}}$ (Definition~\ref{od:def:records}) on the records $(g,k)$ with the flags and names of $\mathbf d$ and the words above. For a plan $\mathfrak p$, $c\in[B]$ and $(\gamma,o,o')\in\Gamma\times O\times O$, the datum $\mathbf d^{\mathfrak p}_c(\gamma,o,o')$ has controls $u_{(g,c,a)}$; words $\gamma_R,\gamma_P,\gamma_A$; arrays $o,o'$; and at the record $(g,k)$ the name $\mathrm{nm}(n)$, the active flag $1$ and the side flag $[k\in\mathsf J\times\mathsf W]$ if $n=\nu_c(g,k)\ne\bot$, all zero otherwise, where
\begin{align*}
 \nu_c(g,(a,d))&=\nu((g,c,a),d),&\nu_c(g,q)&=o\ \text{if}\ \psi_{\kappa_{\mathfrak p}}(o)=(g,(c,q)),\\
 \nu_c(g,r)&=o\ \text{if}\ \psi_{\kappa_{\mathfrak p}}(o)=(g,r),\ \mathrm{col}(o)=c,&\nu_c(g,\theta)&=(g,\theta)\ \text{if}\ \mathrm{col}(g,\theta)=c
\end{align*}
for $\theta\in([n_P]\times\{0,1\})\sqcup[n_A]$, and $\bot$ in all other cases; in the second and third case $o$ is a fixed choice among the ordinary nodes with the stated property (unique if $\psi_{\kappa_{\mathfrak p}}$ is injective). For a family of plans, $w_A:G_T\times[n_A]\to\F^{G_{l+1}}$, $\gamma\in\Gamma$, $\mathfrak p=\mathfrak p_{\kappa_\gamma}$, $\sigma\in\{0,1\}$ and $x,s\in S$ put
\begin{align*}
 \mathrm{End}_\sigma(\gamma,x,s)&=\bigl[\forall g,j:\ s(g,q,j)=\bigl((\psi_{\kappa_{\mathfrak p}})_*x(\cdot,j)\bigr)(g,q)\ (q\in Q)\\
 &\qquad\qquad\text{and}\ \gamma_R(g,r)(\sigma,j)=(\psi_{\kappa_{\mathfrak p}})_*x(\cdot,j)(g,r)\bigr],\\
 \mathrm{Aux}(\gamma,w_A)&=\bigl[\forall g:\ (\mathrm{col}(g,(r,0))=\bot\Rightarrow\gamma_P(g,r)=0)\ \text{and}\ \gamma_A(g,a)=w_A(g,a)\bigr],
\end{align*}
with $x(\cdot,j)(o)=x(o,j)$ on $G_T\times Q$ and $(\sigma,j)\in G_{l+1}$ for $j\in G_l$. For cells $C_c:(\Gamma\times O\times O)\times T_\circ\times T_\circ\to\mathcal R$ which are functions of a datum, $C_c(\mathbf d,t,t')$, the \emph{plan chain} $\mathcal M_{\mathcal G}(C)(x,y)$ is the chain of Definition~\ref{od:def:chain} with these $\Gamma,S,O,T_\circ$, bijections $e_c$, end arrays
\[
 P(\gamma,x,s)=[\kappa_\gamma\in\mathcal G]\,\mathrm{Aux}(\gamma,w_A)\,\mathrm{End}_0(\gamma,x,s),\qquad Q(\gamma,y,s)=\mathrm{End}_1(\gamma,y,s),
\]
and cells $((\gamma,o,o'),t,t')\mapsto C_c(\mathbf d^{\mathfrak p_{\kappa_\gamma}}_c(\gamma,o,o'),t,t')$.
\end{definition}

\begin{lemma}\label{lr:lem:sizes}
For a layout, $\log_2|S|=B\pi2^l2^T$ and $\log_2|\Gamma|=(k_0+(n_R+n_P+n_A)2^{l+1})2^T$; and $e_c$ is a bijection $S\to O\times T_\circ$.
\end{lemma}
\begin{proof}
$|G_T\times Q\times G_l|=2^T(H+1)\pi2^l$ and $|G_T\times([k_0]\sqcup(\dots)\times G_{l+1})|=2^T(k_0+(n_R+n_P+n_A)2^{l+1})$. $e_c$ is the restriction to the coordinates $c$ and $[B]\smallsetminus\{c\}=\sigma_c([H])$.
\end{proof}

\begin{lemma}\label{lr:lem:BE}
Let $D\ge1$, $m_E,i\in\N$ and $E$ with values in $\mathcal R_{<i}$ of norm $|E(\cdot)|_D\le2^{m_E}$. Then for every datum $\mathbf d$, $B_E(\mathbf d)\in\mathcal R_{<i}$ and
\[
 |B_E(\mathbf d)|_D\le2^{|\mathsf J|\,(|\mathsf W|2^{l+1}+m_E)\,2^T}.
\]
\end{lemma}
\begin{proof}
The sum runs over $2^{|\mathsf J||\mathsf W|2^{l+1}2^T}$ arrays $\mathrm{sl}$. Each term is a product of two indicators (norm $\le1$, in $\mathcal R_{<1}$) and of $2^T|\mathsf J|$ values of $E$; by Lemma~\ref{od:lem:norm}(b),(d) it lies in $\mathcal R_{<i}$ and has norm $\le2^{m_E|\mathsf J|2^T}$. Summation gives the bound $2^{|\mathsf J||\mathsf W|2^{l+1}2^T+m_E|\mathsf J|2^T}$.
\end{proof}

\begin{corollary}\label{lr:cor:planchain}
Let $\mathfrak L$ be a layout with a family of plans, $w_A$ as above, $\mathfrak F$ a truncation datum, $h,i,k,c',m,g\in\N$ with $i\ge1$, $\lfloor h/D\rfloor+1\le m$, $|\Gamma|,|S|\le2^g$, and let $C_c,C'_c$ $(c\in[B])$ be cells on data with values in $\mathcal R_{<i}$, resp.\ $\mathcal R_{<i+(c+1)k}$, of norm $\le2^m$, with $C_c\Longrightarrow_{i+ck,k,c'}C'_c$ at height $h$ on the state set $T_\circ$ (with $Z$ the set of data), where $c'\ge(H+3)(g+m)$. Then for $r\ge i+(H+1)k$, at $(s,h)$,
\[
 \mathcal T_i\bigl(X_0^h\mathcal M_{\mathcal G}(C)\bigr)\leadsto_{(H+1)k,\ (H+1)k\,\rho(h,r)|\Gamma||S|/2^\Delta}\mathcal T_{i+(H+1)k}\bigl(X_0^h\mathcal M_{\mathcal G}(C')\bigr).
\]
If $(H+3)(g+m)+s\le H_i$, then $\mathcal T_i(X_0^h\mathcal M_{\mathcal G}(C))\equiv_{2^{-s}}\mathcal T_{i+1}(X_0^h\mathcal M_{\mathcal G}(C))$.
\end{corollary}
\begin{proof}
$X_0^h\mathcal M_{\mathcal G}(C)$ is the chain with left end array $X_0^hP$. By Lemma~\ref{od:lem:norm}(c),(d), $X_0^hP$ has values in $\mathcal R_{<1}\subseteq\mathcal R_{<i}$ of norm $\le2^{\lfloor h/D\rfloor+1}\le2^m$, and $Q$ is an indicator. The cells $(\gamma,o,o')\mapsto C_c(\mathbf d^{\mathfrak p_{\kappa_\gamma}}_c(\gamma,o,o'),\cdot,\cdot)$ are pullbacks, so Lemma~\ref{lr:lem:transfer}(c) gives the local comparisons on $Z=\Gamma\times O\times O$.

Proposition~\ref{lr:prop:chain} with $B=H+1$ and $\rho(h,i+Bk)\le\rho(h,r)$ (Lemma~\ref{lr:lem:leadsto}(b)) gives the first assertion, Lemma~\ref{lr:lem:chainnorm} the second.
\end{proof}

\begin{proposition}[Factorization by colors]\label{lr:inp:split}
Let $\mathfrak L$ be a routing layout with $H+1\le2^b$, a family of plans $(\mathcal G,(\mathfrak p_\kappa))$, $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l+1})}\to\mathcal R$ and $w:G_T\times(Q\sqcup[n_A])\to\F^{G_{l+1}}$. Let $w_A=w|_{G_T\times[n_A]}$, $x(g,q,j)=w(g,q)(0,j)$, $y(g,q,j)=w(g,q)(1,j)$ $(j\in G_l)$, and $C_c(\mathbf d,t,t')=B_E(\mathbf d)[t=t']$ for all $c$. Then
\[
 \sum_{\kappa\in\mathcal G}V_{\mathfrak p_\kappa}(E,w)=\mathcal M_{\mathcal G}(C)(x,y).
\]
\end{proposition}
\begin{proof}
Write $\gamma=(\kappa,\beta)$ with $\beta=(\gamma_R,\gamma_P,\gamma_A)$. Terms with $\kappa\notin\mathcal G$ vanish on both sides; fix $\kappa\in\mathcal G$, $\mathfrak p=\mathfrak p_\kappa=(u,\nu)$ (valid) and $\psi=\psi_{\kappa_{\mathfrak p}}$. Every ordinary $o$ has $\mathrm{col}(o)\in[B]$ and $B\le2^b$, so $\mathrm{num}(\kappa_{\mathfrak p}(o))=\mathrm{col}(o)$; by validity and the routing property, $\psi$ is injective and $\psi(o)=(g,(c,q))\Rightarrow\mathrm{col}(o)=c$.

For $n'\in G_T\times(Q\sqcup[n_R])$ put $W(n')=\sum_{o:\psi(o)=n'}w(o)\in\F^{G_{l+1}}$, so $W(\psi(o))=w(o)$, and let $s^\sigma(g,q,j)=W(g,q)(\sigma,j)$ $(\sigma\in\{0,1\})$.

\emph{Endpoints.} Since $x(o,j)=w(o)(0,j)$ and $y(o,j)=w(o)(1,j)$, $(\psi_*x(\cdot,j))(n')=W(n')(0,j)$ and similarly for $y$. Hence $\mathrm{End}_0(\gamma,x,s_0)\mathrm{End}_1(\gamma,y,s_B)=[s_0=s^0][s_B=s^1][\gamma_R=W|_{G_T\times[n_R]}]$, the last factor collecting the digits $(0,j)$ and $(1,j)$. Consequently
\[
 \mathrm{Aux}(\gamma,w_A)\,\mathrm{End}_0\,\mathrm{End}_1=[s_0=s^0][s_B=s^1]\,[\beta=\beta(\gamma_P)]\,\bigl[\mathrm{col}(g,(r,0))=\bot\Rightarrow\gamma_P(g,r)=0\bigr],
\]
with $\beta(Y)=(W|_{G_T\times[n_R]},Y,w_A)$. Summing over $\beta$ with $\gamma_P=Y$ therefore replaces $\beta$ by $\beta(Y)$ and leaves the sum over $Y:G_T\times[n_P]\to\F^{G_{l+1}}$ with the factor $[\mathrm{col}(g,(r,0))=\bot\Rightarrow Y(g,r)=0]$.

\emph{The path.} If $[t_c=t'_c]=1$ for all $c$, where $e_c(s_c)=(o_c,t_c)$, $e_c(s_{c+1})=(o'_c,t'_c)$, then $s_{c+1}$ and $s_c$ agree off the block $\{c\}\times[\pi]$ of $Q$. With $s_0=s^0$ and $s_B=s^1$ this forces $s_c$ to equal $s^1$ on the blocks $c'<c$ and $s^0$ on the blocks $c'\ge c$: the block $c'$ can change only from $s_{c'}$ to $s_{c'+1}$, so $s_c|_{\{c'\}\times[\pi]}=s_0|_{\{c'\}\times[\pi]}$ for $c'\ge c$ and $s_c|_{\{c'\}\times[\pi]}=s_B|_{\{c'\}\times[\pi]}$ for $c'<c$.

Conversely this sequence satisfies all equality factors. Hence the sum over $s_0,\dots,s_B$ reduces to this single sequence, with $o_c=o^0_c$, $o'_c=o^1_c$, $o^\sigma_c(g,q,j)=W(g,(c,q))(\sigma,j)$.

\emph{One color.} Fix $c$, $Y$, $\gamma=(\kappa,\beta(Y))$ and $\mathbf d=\mathbf d^{\mathfrak p}_c(\gamma,o^0_c,o^1_c)$. For a node $n$ put $\mathrm{val}(n)=w(o)$, $Y(g,r)$, $w(g,a)$ for $n=o$ ordinary, $(g,(r,\cdot))$, $(g,a)$. We claim $B_E(\mathbf d)=\prod_{g,a}E(u_{(g,c,a)},(v_{(g,c,a),d})_d)$ with $v$ as in Definition~\ref{lr:def:plan} for this $Y$. The record $(g,k)$ is active iff $n=\nu_c(g,k)\ne\bot$, with name $\mathrm{nm}(n)$, and $\mathrm{nm}$ is injective.
\begin{itemize}
\item First side ($k=(a,d)$): $\nu_c(g,(a,d))=n$ means $\nu((g,c,a),d)=n$; by injectivity of $\nu$ at most one record has node $n$, and then $\mathrm{col}(n)=c$.
\item Second side: let $\mathrm{loc}(o)=(g',q)$ if $\psi(o)=(g',(c',q))$, $\mathrm{loc}(o)=(g',r)$ if $\psi(o)=(g',r)$, and $\mathrm{loc}(g,\theta)=(g,\theta)$. By the definition of $\nu_c$, injectivity of $\psi$ and $\psi(o)=(g',(c',q))\Rightarrow\mathrm{col}(o)=c'$: $\nu_c(g,k)=n$ iff $(g,k)=\mathrm{loc}(n)$ and $\mathrm{col}(n)=c$.

Its word is $W(\psi(o))=w(o)$ for $k=q$ or $k=r$ (the word of the record $q$ is $j\mapsto\mathbf d_g(j_0,q,(j_1,\dots,j_l))=o^{j_0}_c(g,q,\dots)=W(g,(c,q))(j)$, that of $r$ is $\gamma_R(g,r)=W(g,r)$), and $Y(g,r)$, $w_A(g,a)$ for $k=(r,\cdot)$, $a$; in all cases $\mathrm{val}(n)$.
\item If $\mathrm{col}(n)=c$, then $n=\nu((g,c,a),d)$ for some $((g,c,a),d)$, so a node $n$ carried by an active record of either side is carried by exactly one record of each side.
\end{itemize}
Thus the matched condition $\mathrm{Mt}$ holds, mates are exactly the pairs of records carrying the same node, and $\mathsf{Match}(\mathbf d,\mathrm{sl})=1$ iff $\mathrm{sl}_g((a,d),\cdot)=\mathrm{val}(\nu((g,c,a),d))$ whenever $\nu((g,c,a),d)\ne\bot$; the first factor of $B_E$ forces $\mathrm{sl}_g((a,d),\cdot)=0$ otherwise.

So exactly one $\mathrm{sl}$ contributes, namely $\mathrm{sl}_g((a,d),\cdot)=v_{(g,c,a),d}$, and the controls of $\mathbf d$ are $u_{(g,c,a)}$; this proves the claim.

Multiplying over $c\in[B]$ gives $\prod_{f\in\mathsf F}E(u_f,(v_{f,d})_d)$, and summing over $Y$ and $\kappa\in\mathcal G$ gives $\sum_\kappa V_{\mathfrak p_\kappa}(E,w)$.
\end{proof}

\subsection{Elimination of tables and the box contradiction}\label{bx:sss:box}
We prove the box contradiction, the step of the finite obstruction which combines the two passages along the plan chain of \S\ref{lr:sss:chain} with an integer formula for the terminal chain (Theorem~\ref{bx:thm:box}); we use the notation of \S\ref{od:sss:defs} and the layouts, plans and plan chains of Definitions~\ref{lr:def:layout}, \ref{lr:def:plan}, \ref{lr:def:BE}.

The main statements are collected first (Definition~\ref{bx:def:data}, Theorem~\ref{bx:thm:box}, Propositions~\ref{bx:prop:formula}, \ref{bx:inp:translate}, \ref{bx:inp:tables}, \ref{bx:inp:prog}). We then prove elementary rules for formula sizes (Lemma~\ref{bx:lem:calc}), the rules for site programs, sums and plain formulas (Definition~\ref{b2:def:prog}, Lemmas~\ref{b2:lem:gates}--\ref{b2:lem:plain}), a sorting network and a simultaneous table lookup (Lemmas~\ref{b2:lem:sortnet}, \ref{b2:lem:lookup}), Propositions~\ref{bx:inp:tables} and~\ref{bx:inp:prog}, the simulation of plain formulas by translated formulas with parameters (Lemma~\ref{b2:lem:benes}, Proposition~\ref{b2:prop:sim}), Proposition~\ref{bx:inp:translate} (Definition~\ref{b3:def:ctrl}, Lemmas~\ref{b3:lem:ind}, \ref{b3:lem:tr}), the encoding of a pair of arrays and the diagonal formula (Lemmas~\ref{bx:lem:enc}, \ref{bx:lem:diag}), the enlargement of the state set of a box (Lemma~\ref{bx:lem:pad}), Proposition~\ref{bx:prop:formula} from Propositions~\ref{bx:inp:translate}, \ref{bx:inp:tables}, \ref{bx:inp:prog}, and Theorem~\ref{bx:thm:box} from Proposition~\ref{bx:prop:formula}, Corollary~\ref{lr:cor:planchain}, Proposition~\ref{lr:inp:split} and Proposition~\ref{lr:prop:end}. In \cite{abcQ} this is \S\S38.1--38.4.

\paragraph{Statements}
Throughout, $\mathfrak L$ is a layout (Definition~\ref{lr:def:layout}) with the notation $T'$, $l$, $T$, $H$, $\pi$, $n_R$, $n_P$, $n_A$, $\varepsilon$, $\mathsf J$, $\mathsf U$, $\mathsf W$, $\psi$, $Q=[H+1]\times[\pi]$, $B=H+1$, $S,O,T_\circ,\Gamma$ of that definition; its selector length $k_0$ and color length $b$ are written $k_{\mathfrak L}$ and $b_{\mathfrak L}$. Put
\[
 \begin{gathered}K_n=n_R+n_P+n_A,\qquad d_0=|\mathsf J||\mathsf U|+|\mathcal K|(2T+2),\\ \Lambda=G_{l+1}\times(Q\sqcup[n_A]),\qquad |\Lambda|=2^{l+1}(|Q|+n_A),\end{gathered}
\]
with the record kinds $\mathcal K$ of Definition~\ref{lr:def:BE}; $d_0$ is the number of control, flag and name digits of a datum, and $\Delta_0$ denotes the digit set of a datum. A datum together with two states $t,t'\in T_\circ$ is an array over $G_T$ with digits $\Delta_0\sqcup\{0,1\}\times([H]\times[\pi]\times G_l)$, written $\mathbf d\sqcup t\sqcup t'$ ($t$ on $\{0\}\times\cdot$, $t'$ on $\{1\}\times\cdot$). We write $G_{l+1}=\F\times G_l$, $j=(j_0,j_{\ge1})$, and $e_0=(1,0)\in G_{l+1}$.

\begin{definition}[Encoded pairs]\label{bx:def:enc}
An \emph{input array} is $z:G_T\to\F^\Lambda$. For $g\in G_T$ write $\varepsilon^{-1}(g)=(g',g'')\in G_{T'}\times G_{l+1}$. Put
\begin{align*}
 \hat z(g,o)(j)&=z\bigl(\varepsilon(g',j)\bigr)(g'',o)&&(o\in Q\sqcup[n_A],\ j\in G_{l+1}),\\
 z^{(\sigma)}(g,q,j)&=\hat z(g,q)(\sigma,j)&&(\sigma\in\F,\ q\in Q,\ j\in G_l),
\end{align*}
so $\hat z:G_T\times(Q\sqcup[n_A])\to\F^{G_{l+1}}$ and $z^{(0)},z^{(1)}\in S$. For $\delta:G_T\to\F^{G_{l+1}\times[n_A]}$ and $\xi^0,\xi^1\in S$ the \emph{encoded pair} $z_\delta(\xi^0,\xi^1)$ is the input array
\[
 z_\delta(\xi^0,\xi^1)(g)(j,q)=\xi^{g''_0}\bigl(\varepsilon(g',j),q,g''_{\ge1}\bigr),\qquad z_\delta(\xi^0,\xi^1)(g)(j,a)=\delta(g)(j,a)\qquad(q\in Q,\ a\in[n_A]),
\]
and $\hat\delta(g,a)(j)=\delta(\varepsilon(g',j))(g'',a)$.
\end{definition}

\begin{definition}[Box data]\label{bx:def:data}
Let $\mathfrak L$ be a layout, $c_\psi\in\N$, $\mathcal V$ a table family with arity $a$ (Definition~\ref{od:def:tables}), $\mathfrak F=(H_\bullet,D,s,\Delta)$ a truncation datum (Definition~\ref{od:def:frame}, ceilings $H_j$), $p=(k_p,m_p,s_p,\alpha_p,a_p)$ a box tuple (Definition~\ref{od:def:box}), and
\[
 \bar y,k_\circ,k_1,r,h,h_0,\bar x,c_1,c,m,m_E,g,m_1,m_3,b,\omega,\bar s\in\N .
\]
\begin{enumerate}
\item $\mathfrak L$ \emph{has transfer formulas of constant $c_\psi$} if for every finite set $K$ there is a translated formula $\Theta_K$ over $\mathcal V_\emptyset$ of size $\le c_\psi|Q|(|K|+(T+1)^4)$ on arrays $x$ over $G_T$ with digits $(Q\times[b_{\mathfrak L}])\sqcup(Q\sqcup Q\sqcup[n_R])\times K$ such that, with $\kappa_x(g,q)=(x(g)(q,t))_{t<b_{\mathfrak L}}$, the following holds for every $x$ with $\mathrm{num}\,\kappa_x(o)<H+1$ $(o\in G_T\times Q)$ and $|\{o\in G_T\times Q:\mathrm{num}\,\kappa_x(o)=\gamma\}|\le(\pi+1)2^T$ $(\gamma\in[H+1])$:
\[
 \Theta_K(x)=\Bigl[\forall g\in G_T,\ \theta\in Q\sqcup[n_R],\ v\in K:\ x(g)(\theta^{(2)},v)=(\psi_{\kappa_x})_*\bigl(o\mapsto x(o_1)(o_2^{(1)},v)\bigr)(g,\theta)\Bigr],
\]
where $q^{(1)}$ denotes $q$ in the first copy of $Q$ and $\theta^{(2)}$ denotes $\theta$ in $Q\sqcup[n_R]$, and $\nu_*$ is the transfer of \S\ref{lr:par:layout}.
\item The parameters are \emph{box data} if
\begin{align}
 &r=1+k_\circ+(H+1)k_1+1+(H+1)k_p,\qquad h=h_0 2^T+1,\label{bx:eq:d1a}\\
 &H_0=H_{1+k_\circ+(H+1)k_1}=H_{r-1}=h,\qquad H_j<2^\omega\ (j\in\N),\label{bx:eq:d1}\\
 &\mathcal V\ \text{is bounded by $D$ on $[0,r)$},\quad|\mathcal V|2^a\le2^b,\quad 2D<2^b,\label{bx:eq:d2a}\\
 &H+1\le2^{b_{\mathfrak L}},\qquad 10^8\le T,\qquad b_{\mathfrak L}\le T,\label{bx:eq:d2}\\
 &\bigl(k_{\mathfrak L}+(H+1)(d_0+1)+(c_\psi+1)(|Q|+1)\bigr)T^5\le\bar x\le2^T,\qquad a_p\le H\pi2^l,\label{bx:eq:d3}\\
 &20\bar xT^4+(H+1)(s_p+H\pi2^l)+10^42^l\bigl((c_\psi+l+H+2)|Q|+(l+2)K_n\bigr)\le\bar s,\label{bx:eq:d4}\\
 &\bigl(10^5(\bar s+2^b)(b+1)^3+1\bigr)2^{b+T}+D<2^\omega,\label{bx:eq:d5}\\
 &10^7\bigl(10^5(\bar s+2^b)(b+1)^4+r(T+r+1)(\omega+r+1)+h_0+|\Lambda|+T\bigr)\le\bar y,\label{bx:eq:d6}\\
 &3\bar xT^2+(H+1)\alpha_p+T\le2^{l+1}n_A,\qquad\lfloor h/D\rfloor+1\le c_1,\label{bx:eq:d7a}\\
 &\bigl(k_{\mathfrak L}+K_n2^{l+1}+|Q|2^l\bigr)2^T\le g,\label{bx:eq:d7}\\
 &|\mathsf J|\bigl(|\mathsf W|2^{l+1}+m_E\bigr)2^T+m_3\le m_1,\qquad(H+3)(g+m_1)\le c,\label{bx:eq:d8a}\\
 &(m+m_p)2^T+\lfloor h/D\rfloor+1\le m_3,\label{bx:eq:d8}\\
 &(H+4)(g+m_3)+s\le h,\qquad 64r\,2^{|Q|2^l2^T}\le2^s,\label{bx:eq:d9}\\
 &4r(2Dh+1)^r\,2^{(k_{\mathfrak L}+K_n2^{l+1})2^T}\bigl(h+r+|Q|2^l2^T+9\bigr)<2^\Delta.\label{bx:eq:d10}
\end{align}
\end{enumerate}
\end{definition}

\begin{theorem}[Box contradiction]\label{bx:thm:box}
Let the parameters of Definition~\ref{bx:def:data} be box data, let $\mathfrak L$ be a routing layout with transfer formulas of constant $c_\psi$, and let $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l+1})}\to\mathcal R$ satisfy $|E(\cdot)|_D\le2^{m_E}$ and $E(\cdot)\in\mathcal R_{<1+k_\circ}$. The following two assertions do not both hold.
\begin{itemize}
\item[(i)] For every translated formula $f$ of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays there is a family of plans $\mathcal G$ of graph size $\bar x$ such that for every $L:(\F^\Lambda)^{G_T}\to\mathcal R_{<1}$ with $\sum_z|L(z)|_D\le2^{c_1}$,
\begin{equation}\label{bx:eq:conv}
 \mathcal T_1\Bigl(\sum_zL(z)f(z)\Bigr)\equiv_{2k_\circ2^{-s}}\mathcal T_{1+k_\circ}\Bigl(\sum_zL(z)\sum_{\kappa\in\mathcal G}V_{\mathfrak p_\kappa}(E,\hat z)\Bigr).
\end{equation}
\item[(ii)] For every color $j\in[B]$ there is $M_j:(\F^{\Delta_0})^{G_T}\to\mathcal R$ such that, with $i_j=1+k_\circ+jk_1$ and at height $h$ on scalars,
\[
 B_E\Longrightarrow_{i_j,k_1,c}M_j,\qquad|M_j(\mathbf d)|_D\le2^{m2^T},\quad M_j(\mathbf d)\in\mathcal R_{<i_j+k_1}\ (\text{all }\mathbf d),
\]
and $\mathrm{Box}_{h,i}(p,M_j)$ (over $\mathcal V$, Definition~\ref{od:def:box}) for every $i$ with $2+k_\circ+(H+1)k_1\le i$ and $i+k_p\le r$.
\end{itemize}
\end{theorem}

\begin{proposition}[Formula for the terminal chain]\label{bx:prop:formula}
Let the parameters be box data and let $\mathfrak L$ be a routing layout with transfer formulas of constant $c_\psi$. For $j\in[B]$ let $\mathsf B_j$ be maps on arrays over $G_T$ with digits $\Delta_0\sqcup\{0,1\}\times([H]\times[\pi]\times G_l)$ of translated size $s_p+H\pi2^l$ with $\alpha_p$ parameters over $\mathcal V$, and $C''_j(\mathbf d,t,t')=\mathsf B_j(\mathbf d\sqcup t\sqcup t')$.

Then there is a translated formula $U$ of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays such that for every family of plans $\mathcal G$ of graph size $\bar x$ there is $\delta:G_T\to\F^{G_{l+1}\times[n_A]}$ with, for all $\xi^0,\xi^1\in S$,
\begin{equation}\label{bx:eq:formula}
 \mathcal T_1\bigl(X_0^hU(z_\delta(\xi^0,\xi^1))\bigr)=\tfrac12[\xi^0=\xi^1]+\mathcal T_r\bigl(X_0^h\mathcal M_{\mathcal G}(C'')(\xi^0,\xi^1)\bigr),
\end{equation}
where the plan chain $\mathcal M_{\mathcal G}$ (Definition~\ref{lr:def:BE}) is taken with $w_A=\hat\delta$.
\end{proposition}

\begin{proposition}[Translated formula for the plan chain]\label{bx:inp:translate}
Let $\mathfrak L$ be a routing layout with transfer formulas of constant $c_\psi$, $H+1\le2^{b_{\mathfrak L}}$, $10^8\le T$, $b_{\mathfrak L}\le T$, and $\bar x$ as in \eqref{bx:eq:d3} (first part). Let $\mathcal V$ be a table family, $s',\alpha'\in\N$, and $\mathsf B_j$ $(j\in[B])$ maps on arrays over $G_T$ with digits $\Delta_0\sqcup\{0,1\}\times([H]\times[\pi]\times G_l)$ of translated size $s'$ with $\alpha'$ parameters over $\mathcal V$; $C''_j(\mathbf d,t,t')=\mathsf B_j(\mathbf d\sqcup t\sqcup t')$.

Then the family, indexed by the families of plans $\mathcal G$ of graph size $\bar x$, of the maps on input arrays
\[
 z\longmapsto\mathcal M_{\mathcal G}(C'')\bigl(z^{(0)},z^{(1)}\bigr)\qquad(\text{plan chain with }w_A=\hat z|_{G_T\times[n_A]})
\]
has translated size $20\bar xT^4+(H+1)s'+10^42^l((c_\psi+l+H+2)|Q|+(l+2)K_n)$ with $3\bar xT^2+(H+1)\alpha'$ parameters over $\mathcal V$.
\end{proposition}
Proposition~\ref{bx:inp:translate} is proved in the last paragraph before the encoded pairs, after Proposition~\ref{b2:prop:sim}: the control, flag and name digits of the data are read from the selector by Proposition~\ref{b2:prop:sim} and one transfer formula (Lemma~\ref{b3:lem:ind}), the input array is rearranged by a transposition network (Lemma~\ref{b3:lem:tr}), and the end arrays and the cells are multiplied. In \cite{abcQ} this is \S38.3.

For $r,b,D\in\N$, the table family $\mathcal V_{r,b,D}$ has arity $b+2$, set $[r]$, variable index $i(t)=t$ and tables
\[
 \phi_t(v)=\bigl(\sigma(v_0,v_1),\ \mathrm{num}(v_2,\dots,v_{b+1})-D\bigr),\qquad\sigma(0,\cdot)=0,\ \sigma(1,0)=1,\ \sigma(1,1)=-1 .
\]
\begin{proposition}[One table per variable]\label{bx:inp:tables}
Let $\mathcal V$ be a table family of arity $a$ bounded by $D$ on $[0,r)$, $|\mathcal V|2^a\le2^b$ and $2D<2^b$. If a family $(\Phi_\lambda)_{\lambda\in I}$ has translated size $s'$ with $\alpha'$ parameters over $\mathcal V$, then it has translated size $10^5(s'+2^b)(b+1)^3$ with $\alpha'$ parameters over $\mathcal V_{r,b,D}$.
\end{proposition}
\begin{proposition}[Formula for the selected integer]\label{bx:inp:prog}
Let $r\ge1$, $T,b,D,\omega,h_0,s',\alpha'\in\N$ and ceilings $H_\bullet$ with $H_0=h_02^T+1$, $H_{r-1}=H_0$, $H_j<2^\omega$ $(j\in\N)$, $(s'+1)2^{b+T}+D<2^\omega$ and $D\le2^b$. If a family $(\Phi_\lambda)_{\lambda\in I}$ of maps on arrays over $G_T$ with digits $\iota$ has translated size $s'$ with $\alpha'$ parameters over $\mathcal V_{r,b,D}$, then there are $\Psi_\lambda:(\F^\iota)^{G_T}\to\Z$ such that $(\Psi_\lambda)_\lambda$ (as maps to $\mathcal R$) has translated size $10^5\bigl(s'(b+1)+r(T+r+1)(\omega+r+1)+h_0\bigr)$ with $\alpha'+T$ parameters over $\mathcal V_\emptyset$, and
\[
 \Psi_\lambda(x)=2^{H_0}\,\mathcal T_r\bigl(X_0^{H_0}\Phi_\lambda(x)\bigr)\qquad(\lambda\in I,\ x\in(\F^\iota)^{G_T}).
\]
\end{proposition}
Propositions~\ref{bx:inp:tables} and~\ref{bx:inp:prog} are proved below, after Lemma~\ref{b2:lem:lookup}, by site programs (Definition~\ref{b2:def:prog}): a simultaneous table lookup by a sorting network, and binary addition of the exponents, the $r$ truncation tests and a formula for the final power of two. They are \cite[Lemmas~38.1 and~38.2]{abcQ} (both in \S38.2 there).

\paragraph{Rules for formula sizes}
\begin{lemma}\label{bx:lem:calc}
Let $\mathcal V$ be a table family, $T\in\N$ and $\iota,\kappa$ finite sets. Sizes are over $\mathcal V$ unless stated.
\begin{itemize}
\item[(a)] If $(\Phi_\lambda)$ has translated size $s$ with $\alpha$ parameters, $s\le s'$, $\alpha\le\alpha'$, then it has translated size $s'$ with $\alpha'$ parameters.
\item[(b)] Let $\phi:\F^\kappa\to\F^\iota$ have unary coordinates. If $(\Phi_\lambda)$ on arrays with digits $\iota$ has translated size $s$ with $\alpha$ parameters, so has $x\mapsto\Phi_\lambda(g\mapsto\phi(x(g)))$ on arrays with digits $\kappa$.
\item[(c)] If $(\Phi_\lambda)$, $(\Phi'_\lambda)$ have translated sizes $s,s'$ with $\alpha,\alpha'$ parameters, then $(\Phi_\lambda\Phi'_\lambda)$ has translated size $s+s'$ with $\alpha+\alpha'$ parameters.
\item[(d)] If $\Theta$ is a translated formula of size $\le s$ on digits $\iota\sqcup\beta$, then $x\mapsto\sum_{u:G_T\to\F^\beta}\Theta(x\sqcup u)$ is a translated formula of size $\le|\beta|+s$. In particular $2^{h_02^T}\Theta$ is a translated formula of size $\le h_0+s$.

Likewise, if $(\Theta_\lambda)$ on digits $\iota\sqcup\beta$ has translated size $s$ with $\alpha$ parameters, then $(x\mapsto\sum_{u}\Theta_\lambda(x\sqcup u))_\lambda$ has translated size $|\beta|+s$ with $\alpha$ parameters (the summation over $u$ does not involve the parameter digits).
\item[(e)] If $\Psi:\F^{G_T\times\iota}\to\mathcal R$ has size $\le s$ (Definition~\ref{od:def:size}(1)), then $x\mapsto\prod_{g\in G_T}\Psi\bigl((d,i)\mapsto x(g+d)(i)\bigr)$ is a translated formula of size $\le s$.
\item[(f)] For a finite set $P$, $d:P\to G_T$ and $\lambda,\mu:P\to\iota$, $x\mapsto[\forall g,\varpi:\ x(g)(\lambda\varpi)=x(g+d\varpi)(\mu\varpi)]$ is a translated formula of size $\le|P|$ over $\mathcal V_\emptyset$.
\item[(g)] If $\Theta,\Theta'$ are translated formulas of sizes $\le s,s'$, then $\Theta+\Theta'$ is a translated formula of size $\le10(s+s')+T+1$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) is clear. (b) If $\phi(y)_i=\phi_i(y_{\mu(i)})$, replace every slot reading digit $i$ (at some offset) by the slot reading $\mu(i)$ at the same offset, and compose: a ternary factor $\sigma$ becomes $(w_0,w_1,w_2)\mapsto\sigma(\phi_{i_0}(w_0),\phi_{i_1}(w_1),\phi_{i_2}(w_2))$, a table factor $(v,\gamma,(f_k))$ becomes $(v,\gamma\circ\phi_{i_0},(f_k\circ\phi_{i_k}))$, where $i_\tau$ is the digit read by slot $\tau$ (slots reading auxiliary or parameter digits are unchanged).

The auxiliary and factor sets and the parameter maps $d_\lambda$ are unchanged. (c) Take the disjoint unions of the parameter sets, of the auxiliary sets and of the factor sets; the sum over the auxiliary digits of the union is the product of the two sums. (d) Declare $\beta$ auxiliary. For the second assertion take $|\beta|=h_0$ and $\Theta$ independent of $u$: $|(\F^{h_0})^{G_T}|=2^{h_02^T}$.

For the third, let $\delta$, $d_\lambda$ and $\Theta$ on digits $\delta\sqcup\iota\sqcup\beta$ with $\Theta(d_\lambda\sqcup x\sqcup u)=\Theta_\lambda(x\sqcup u)$ be as in the definition of translated size; by the first assertion with $\delta\sqcup\iota$ in place of $\iota$, $\Theta'(y)=\sum_{u:G_T\to\F^\beta}\Theta(y\sqcup u)$ is a translated formula of size $\le|\beta|+s$ on digits $\delta\sqcup\iota$, and $\Theta'(d_\lambda\sqcup x)=\sum_u\Theta_\lambda(x\sqcup u)$ for all $\lambda,x$. (e) Let
\[
 \Psi(y)=\sum_{u\in\F^A}\prod_{c\in C}f_c((y\sqcup u)\circ\mathrm{arg}_c).
\]

Put $d_c(\tau)=d$, $j_c(\tau)=i$ if $\mathrm{arg}_c(\tau)=(d,i)$, and $d_c(\tau)=0$, $j_c(\tau)=\mathrm{arg}_c(\tau)$ if it lies in $A$. The factors at site $g$ read $u$ only at $g$, so
\[
 \sum_{u:G_T\to\F^A}\prod_g\prod_cf_c(\cdots)=\prod_g\sum_{u_g\in\F^A}\prod_cf_c(\cdots)=\prod_g\Psi\bigl((d,i)\mapsto x(g+d)(i)\bigr).
\]
(f) Apply (e) to $\Psi(y)=\prod_{\varpi\in P}[y(0,\lambda\varpi)=y(d\varpi,\mu\varpi)]$: $|P|$ ternary factors $(w_0,w_1,w_2)\mapsto[w_0=w_1]$, no auxiliary digits.

(g) \emph{Gating.} Let $\Theta(x)=\sum_u\prod_g\prod_{c\in C}f_c(\cdots)$ with auxiliary set $A$, $|A|,|C|\le s$, and $v\in\F$; let $e$ be a new digit. We define a translated formula $\Theta^{v}$ on digits $\iota\sqcup\{e\}$ with at most $6s$ factors and $4s$ auxiliary digits such that $\Theta^v(x\sqcup e)=\Theta(x)$ if $e\equiv v$ and $=1$ if $e\equiv1-v$.

Each factor $f_c$, with slot values $w$ and $\epsilon=e(g)$ read at offset $0$, is replaced as follows; all new factors are ternary or table factors.
\begin{itemize}
\item $f_c$ a table factor $(t,\gamma,(f_k))$: one new auxiliary digit $a_c$, the ternary factor $[a_c=\gamma(w_0)[\epsilon=v]]$ and the table factor $(t,\mathrm{id},(f_k))$ with control slot reading $a_c$. The product is $f_c(w)$ if $\epsilon=v$ and $1$ otherwise; $a_c$ is determined.
\item $f_c=\sigma$ ternary, $\sigma\equiv0$: the factor $[\epsilon\ne v]$.
\item $f_c=\sigma$ ternary, $\sigma(\gamma)=\pm1$ for some $\gamma\in\F^3$: new auxiliary digits $b_1,b_2,b_3$, the factors $[b_\nu=w_{\nu-1}]$ if $\epsilon=v$, $[b_\nu=\gamma_{\nu-1}]$ if $\epsilon\ne v$ (as ternary factors of $(w_{\nu-1},\epsilon,b_\nu)$), the factor $\sigma(b_1,b_2,b_3)$ and the factor $1$ if $\epsilon=v$, $\sigma(\gamma)$ if $\epsilon\ne v$. The product is $\sigma(w)$ if $\epsilon=v$ and $\sigma(\gamma)^2=1$ otherwise; the $b_\nu$ are determined.
\end{itemize}
Further, for each $\alpha\in A$ add the factor $[\epsilon\ne v\Rightarrow u_\alpha=0]$. This gives at most $5|C|+|A|\le6s$ factors and $|A|+3|C|\le4s$ auxiliary digits; for $e\equiv v$ the new digits are determined and the old sum is unchanged, for $e\equiv1-v$ all auxiliary digits are determined and every factor equals $1$.

\emph{Sum.} Let $e$ be auxiliary and add the $T$ factors $[e(g)=e(g+\mathbf u_\nu)]$ $(\nu<T$, $\mathbf u_\nu$ the unit vectors of $G_T)$. They force $e$ to be constant, since the $\mathbf u_\nu$ generate $G_T$. Then
\[
 \sum_{e:G_T\to\F}\prod_{g,\nu}[e(g)=e(g+\mathbf u_\nu)]\ \Theta^0(x\sqcup e)\,\Theta'^1(x\sqcup e)=\Theta(x)\cdot1+1\cdot\Theta'(x),
\]
with $6s+6s'+T$ factors and $4s+4s'+1$ auxiliary digits (disjoint unions), both $\le10(s+s')+T+1$.
\end{proof}

\paragraph{Site programs}
In this paragraph, we show that a calculation with binary digits carried out at every site adds to the size of a translated formula only the number of its elementary steps (Definition~\ref{b2:def:prog}, Lemma~\ref{b2:lem:gates}); we count the steps of binary arithmetic, of sums over the sites and of sums of several formulas (Lemmas~\ref{b2:lem:arith}, \ref{b2:lem:global}, \ref{b2:lem:sumk}), and we collect the corresponding rules for plain size (Lemma~\ref{b2:lem:plain}).

These rules complement Lemma~\ref{bx:lem:calc}. Throughout, $T\in\N$ and $\mathcal V$ is a table family of arity $a$; the slots of a factor are $[3]\sqcup[a]$, and we write $\bar k$ for the slot $k\in[a]$.

\begin{definition}[Site programs]\label{b2:def:prog}
Let $\kappa$ be a finite set. A \emph{reference} to $\kappa$ is $\rho=(\rho_1,\rho_2)\in G_T\times\kappa$; for $v:G_T\to\F^\kappa$ put $v[\rho](g)=v(g+\rho_1)_{\rho_2}$, and for $h\in G_T$ let $\rho^{+h}=(\rho_1+h,\rho_2)$, so $v[\rho^{+h}](g)=v[\rho](g+h)$. Let $\iota$ be a finite set.

A \emph{site program on $\iota$ of length $n$} is a sequence $(y_k,\mathrm{op}_k,\rho_k,\rho'_k)_{k<n}$ of distinct symbols $y_k\notin\iota$ (the \emph{gates}), maps $\mathrm{op}_k:\F^2\to\F$ and references $\rho_k,\rho'_k$ to $\iota\sqcup\{y_0,\dots,y_{k-1}\}$. Put $Y=\{y_k:k<n\}$. For $v:G_T\to\F^\iota$ the \emph{evaluation} is the unique $y=y(v):G_T\to\F^Y$ with
\begin{equation}\label{b2:eq:gate}
 y(g)_{y_k}=\mathrm{op}_k\bigl((v\sqcup y)[\rho_k](g),\,(v\sqcup y)[\rho'_k](g)\bigr)\qquad(g\in G_T,\ k<n);
\end{equation}
the right side involves only $v$ and the coordinates $y_{y_0},\dots,y_{y_{k-1}}$, so the coordinate $y_{y_k}$ is defined by \eqref{b2:eq:gate} by induction on $k$, and uniquely. We write $y_k(g)$ for $y(g)_{y_k}$. A \emph{register of width $m$} is a sequence $e=(e_0,\dots,e_{m-1})$ of references to $\iota\sqcup Y$; its \emph{digits} at $g$ are $\vec e(g)=((v\sqcup y)[e_i](g))_{i<m}\in\F^m$ and its \emph{value} is $e(g)=\mathrm{num}\,\vec e(g)\in[2^m]$; the \emph{shift} $e^{+h}$ has the references $e_i^{+h}$, so $e^{+h}(g)=e(g+h)$.

Programs are concatenated, the second referring to gates of the first; lengths add. Every program below begins with two gates $\mathbf0,\mathbf1$ with $\mathrm{op}\equiv0$, $\mathrm{op}\equiv1$; a \emph{constant register} of width $m$ and value $c\in[2^m]$ has the references $(0,\mathbf0)$, $(0,\mathbf1)$ given by the binary digits of $c$.

A gate with $\mathrm{op}_k(w_0,w_1)=w_0\wedge w_1$ is written $y_k=w_0\wedge w_1$, and similarly with $\vee$, $\oplus$ (addition in $\F$) and $\neg$.
\end{definition}

\begin{lemma}\label{b2:lem:gates}
Let $\iota,A,C$ be finite sets, $P$ a site program on $\iota\sqcup A$ of length $n$ with gates $Y$ and evaluation $v\mapsto y(v)$, and for $c\in C$ let $f_c$ be a factor and $\mathrm{arg}_c(\tau)$ $(\tau\in[3]\sqcup[a])$ references to $\iota\sqcup A\sqcup Y$. If $|A|+n\le s$ and $|C|+n\le s$, then
\[
 \Theta(x)=\sum_{u:G_T\to\F^A}\ \prod_{g\in G_T}\prod_{c\in C}f_c\Bigl(\bigl((v\sqcup y(v))[\mathrm{arg}_c(\tau)](g)\bigr)_{\tau\in[3]\sqcup[a]}\Bigr),\qquad v=x\sqcup u,
\]
is a translated formula of size $\le s$ over $\mathcal V$ on arrays $x:G_T\to\F^\iota$.
\end{lemma}
\begin{proof}
Take the auxiliary set $A\sqcup Y$ and the factors $C\sqcup\{c_k:k<n\}$, where $c_k$ is the ternary factor $(w_0,w_1,w_2)\mapsto[w_2=\mathrm{op}_k(w_0,w_1)]$ with the references $\rho_k,\rho'_k,(0,y_k)$ on the slots $0,1,2$ (and $(0,y_k)$ on the slots $[a]$). For fixed $x,u$ and every $y':G_T\to\F^Y$,
\[
 \prod_{g\in G_T}\prod_{k<n}\bigl[y'(g)_{y_k}=\mathrm{op}_k\bigl((v\sqcup y')[\rho_k](g),(v\sqcup y')[\rho'_k](g)\bigr)\bigr]=[y'=y(v)]
\]
by the uniqueness in Definition~\ref{b2:def:prog}. Hence the sum over $u$ and $y'$ of the product of all factors is $\Theta(x)$; there are $|A|+n\le s$ auxiliary digits and $|C|+n\le s$ factors.
\end{proof}

If $\Theta$ in Lemma~\ref{b2:lem:gates} is defined on $\delta\sqcup\iota$ and $\Phi_\lambda(x)=\Theta(d_\lambda\sqcup x)$ for $d_\lambda:G_T\to\F^\delta$, then $(\Phi_\lambda)$ has translated size $s$ with $|\delta|$ parameters (Definition~\ref{od:def:size}(3)).

\begin{lemma}[Arithmetic]\label{b2:lem:arith}
Let $e,e'$ be registers of width $m$ of a site program and $\rho$ a reference to its digits and gates. The program extends by
\begin{itemize}
\item[(a)] $5m$ gates, among them a register of width $m+1$ with value $e(g)+e'(g)$ whose first $m$ digits form a register with value $e(g)+e'(g)\bmod2^m$;
\item[(b)] $6m$ gates, among them a register of width $m$ with value $e(g)-e'(g)\bmod2^m$ and a gate with value $[e'(g)\le e(g)]$; with one more gate, $[e(g)<e'(g)]$;
\item[(c)] $3m+1$ gates, among them a register $e''$ with $\vec e''(g)=\vec e(g)$ if $\rho$ has value $1$ at $g$ and $\vec e''(g)=\vec e'(g)$ otherwise;
\item[(d)] $4m$ gates, among them registers $f,f'$ with $(\vec f,\vec f')(g)=(\vec e',\vec e)(g)$ if $\rho$ has value $1$ at $g$ and $=(\vec e,\vec e')(g)$ otherwise.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $c_0=(0,\mathbf0)$ and, for $i<m$, $t_i=e_i\oplus e'_i$, $\sigma_i=t_i\oplus c_i$, $\pi_i=e_i\wedge e'_i$, $\pi'_i=t_i\wedge c_i$, $c_{i+1}=\pi_i\vee\pi'_i$ ($5m$ gates). In $\Z$, at each site, $e_i+e'_i+c_i=\sigma_i+2c_{i+1}$ (the digit $c_{i+1}$ is $1$ iff at least two of $e_i,e'_i,c_i$ are $1$), hence
\[
 \begin{gathered}
 e(g)+e'(g)=\mathrm{num}(\sigma_0,\dots,\sigma_{m-1},c_m),\\
 \mathrm{num}(\sigma_0,\dots,\sigma_{m-1})=e(g)+e'(g)-2^mc_m.
 \end{gathered}
\]
(b) Form $\neg e'_i$ ($m$ gates) and apply the construction of (a) to $e$ and $\neg e'$ with $c_0=(0,\mathbf1)$: $e(g)+(2^m-1-e'(g))+1=\mathrm{num}(\sigma)+2^mc_m$, and $0\le e(g)-e'(g)+2^m<2^{m+1}$, so $\mathrm{num}(\sigma)=e(g)-e'(g)\bmod2^m$ and $c_m=[e'(g)\le e(g)]$; $\neg c_m$ is one more gate. (c) $\neg\rho$, and $(\rho\wedge e_i)\vee(\neg\rho\wedge e'_i)$ for $i<m$. (d) $t_i=e_i\oplus e'_i$, $\mu_i=\rho\wedge t_i$, $f_i=e_i\oplus\mu_i$, $f'_i=e'_i\oplus\mu_i$.
\end{proof}

\begin{lemma}[Sums]\label{b2:lem:global}
(a) Let $k\ge1$ and $e^1,\dots,e^k$ registers of width $m$ of a site program. The program extends by at most $10k(m+2)$ gates, among them a register with value $\sum_{i\le k}e^i(g)$.
(b) Let $e$ be a register of width $W$. The program extends by $5WT$ gates, among them a register of width $W$ with value $\sum_{h\in G_T}e(h)\bmod2^W$ at every site.
\end{lemma}
\begin{proof}
(a) Let $k\le2^{\ell}<2k$ and add $2^{\ell}-k$ constant registers of value $0$. At level $d=1,\dots,\ell$ add the $2^{\ell-d}$ pairs of registers of level $d-1$ (width $m+d-1$) by Lemma~\ref{b2:lem:arith}(a) ($5(m+d-1)\le5(m+d)$ gates per pair), with results of width $m+d$. The last level is one register with value $\sum_ie^i(g)$, and the number of gates is at most
\[
 \sum_{d=1}^{\ell}2^{\ell-d}\,5(m+d)\le5\cdot2^{\ell}\sum_{d\ge1}(m+d)2^{-d}=5\cdot2^{\ell}(m+2)<10k(m+2).
\]
(b) Let $e^0=e$ and let $e^{i+1}$ be the first $W$ digits of $e^i+(e^i)^{+u_i}$ (Lemma~\ref{b2:lem:arith}(a), $5W$ gates), where $u_0,\dots,u_{T-1}$ are the unit vectors of $G_T$. With $\Sigma_i=\mathrm{span}(u_0,\dots,u_{i-1})$ we have $\Sigma_{i+1}=\Sigma_i\sqcup(u_i+\Sigma_i)$, hence by induction $e^i(g)\equiv\sum_{h\in\Sigma_i}e(g+h)\pmod{2^W}$, and $g+\Sigma_T=G_T$.
\end{proof}

\begin{lemma}[Sums of formulas]\label{b2:lem:sumk}
Let $k\ge1$ and let $\Theta_c$ $(c<k)$ be translated formulas of sizes $\le s_c$ over $\mathcal V$ on $\iota$ digits per site. Then $\sum_{c<k}\Theta_c$ is a translated formula of size $\le10\sum_cs_c+k(T+3)$ over $\mathcal V$. If the families $(\Phi^c_\lambda)_{\lambda\in I}$ have translated sizes $s_c$ with $\alpha_c$ parameters over $\mathcal V$, then $(\sum_c\Phi^c_\lambda)_\lambda$ has translated size $10\sum_cs_c+k(T+3)$ with $\sum_c\alpha_c$ parameters.
\end{lemma}
\begin{proof}
For $c<k$ let $\Theta_c^1$ be the formula on $\iota\sqcup\{\epsilon_c\}$ constructed in the proof of Lemma~\ref{bx:lem:calc}(g) (gating with $v=1$): it has at most $6s_c$ factors and $4s_c$ auxiliary digits, $\Theta^1_c(x\sqcup\epsilon_c)=\Theta_c(x)$ if $\epsilon_c\equiv1$ and $=1$ if $\epsilon_c\equiv0$. Declare $\epsilon_c$ $(c<k)$ and $o_c$ $(1\le c<k)$ auxiliary, put $o_0=\epsilon_0$, take the auxiliary digits and factors of the $\Theta^1_c$ disjoint, and add the factors
\[
 [\epsilon_c(g)=\epsilon_c(g+u_\nu)]\ (c<k,\ \nu<T),\qquad[o_c=o_{c-1}\vee\epsilon_c],\ \ [\neg(o_{c-1}\wedge\epsilon_c)]\ (1\le c<k),\qquad[o_{k-1}=1]
\]
(at offset $0$ unless indicated; $u_\nu$ the unit vectors). The first factors force every $\epsilon_c$ to be constant; then $o_c=\bigvee_{c'\le c}\epsilon_{c'}$, and the remaining factors equal $1$ iff exactly one $\epsilon_c$ equals $1$. Hence the total sum is $\sum_c\Theta_c(x)\prod_{c'\ne c}1$. There are $4\sum_cs_c+2k-1$ auxiliary digits and $6\sum_cs_c+kT+2k-1$ factors.

For families take disjoint parameter sets $\delta_c$, $\Theta_c$ on $\delta_c\sqcup\iota$ read through $\delta_c$ only, and the parameters $d_\lambda=\bigsqcup_cd^c_\lambda$.
\end{proof}

For $T=0$ we have $G_0=\{0\}$, arrays over $G_0$ with $\iota$ digits are elements of $\F^\iota$, all offsets are $0$, and Definition~\ref{od:def:size}(2) becomes Definition~\ref{od:def:size}(1). Thus a map $\F^\iota\to\mathcal R$ has size $\le s$ over $\mathcal V$ iff it is a translated formula of size $\le s$ over $\mathcal V$ for $T=0$, and the preceding rules for $T=0$ give the following rules for plain formulas. For a map on $\W_l^\beta=\F^{\beta\times G_l}$ we use the digits $\beta\times G_l$.

\begin{lemma}[Plain formulas]\label{b2:lem:plain}
Let $\iota,\iota',\beta,\kappa$ be finite sets; sizes are over $\mathcal V$ (Definition~\ref{od:def:size}(1)).
\begin{itemize}
\item[(a)] A map of size $\le s$ over $\mathcal V_\emptyset$ has size $\le s$ over $\mathcal V$.
\item[(b)] If $\Phi,\Phi'$ on $\F^\iota$ have sizes $\le s,s'$, then $\Phi\Phi'$ has size $\le s+s'$.
\item[(c)] If $\Phi$ on $\F^{\iota\sqcup\beta}$ has size $\le s$, then $x\mapsto\sum_{y\in\F^\beta}\Phi(x\sqcup y)$ has size $\le|\beta|+s$.
\item[(d)] If $\Phi_c$ $(c<k$, $k\ge1)$ on $\F^\iota$ have sizes $\le s_c$, then $\sum_{c<k}\Phi_c$ has size $\le10\sum_cs_c+3k$.
\item[(e)] If $\phi:\F^\kappa\to\F^\iota$ has unary coordinates and $\Phi$ on $\F^\iota$ has size $\le s$, then $\Phi\circ\phi$ has size $\le s$.
\item[(f)] For a finite set $P$ and $\lambda,\mu:P\to\iota$, the map $x\mapsto[x_{\lambda\varpi}=x_{\mu\varpi}\ (\varpi\in P)]$ has size $\le|P|$ over $\mathcal V_\emptyset$. In particular the equality $[y=y']$ of $y,y'\in\W_l^\beta$ has size $\le|\beta|2^l$.
\item[(g)] (Sums over shared words.) If $\Phi$ on $\F^\iota\times\W_l^\beta$ and $\Phi'$ on $\W_l^\beta\times\F^{\iota'}$ have sizes $\le s,s'$, then $(x,x')\mapsto\sum_{y\in\W_l^\beta}\Phi(x,y)\Phi'(y,x')$ has size $\le s+s'+|\beta|2^l$.
\item[(h)] If $P$ is a site program on $\iota\sqcup A$ for $T=0$ and $C,f_c,\mathrm{arg}_c$ are as in Lemma~\ref{b2:lem:gates} with $|A|+n,|C|+n\le s$, then the map $\Theta$ of Lemma~\ref{b2:lem:gates} has size $\le s$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) A formula over $\mathcal V_\emptyset$ has only ternary factors; give their slots $[a]$ arbitrary arguments. (b), (c), (e), (f): Lemma~\ref{bx:lem:calc}(c), (d), (b), (f) for $T=0$ (single maps, no parameters) and (a). (d): Lemma~\ref{b2:lem:sumk} for $T=0$. (g): (b) on $\iota\sqcup(\beta\times G_l)\sqcup\iota'$, then (c) with the digits $\beta\times G_l$. (h): Lemma~\ref{b2:lem:gates} for $T=0$.
\end{proof}

\paragraph{Comparator networks and table lookup}
In this paragraph, we construct a sorting network (Lemma~\ref{b2:lem:sortnet}) and use it to look up a fixed table at many addresses at once by a site program (Lemma~\ref{b2:lem:lookup}).

\begin{definition}[Comparator networks]
Let $N\ge1$. A \emph{comparator} on $[N]$ is an ordered pair $(p,q)$ of distinct elements of $[N]$, and a \emph{network} is a finite sequence of comparators. For a totally ordered set $K$ and $z\in K^N$, the comparator $(p,q)$ maps $z$ to $z'$ with $z'_p=\min(z_p,z_q)$, $z'_q=\max(z_p,z_q)$ and $z'_i=z_i$ $(i\ne p,q)$; a network $\mathsf N$ maps $z$ to $\mathsf N(z)$ by applying its comparators in order.

It \emph{sorts} $z$ if $\mathsf N(z)_0\le\mathsf N(z)_1\le\dots\le\mathsf N(z)_{N-1}$.
\end{definition}

\begin{lemma}\label{b2:lem:sortnet}
For every $u\in\N$ there is a network $\mathsf S_u$ on $[2^u]$ with $2^{u-2}u(u+1)$ comparators which sorts every $z\in K^{2^u}$, for every totally ordered set $K$.
\end{lemma}
\begin{proof}
\emph{Reduction to $K=\F$} ($0<1$). If $\phi:K\to K'$ is nondecreasing, then $\min(\phi z_p,\phi z_q)=\phi\min(z_p,z_q)$ and $\max(\phi z_p,\phi z_q)=\phi\max(z_p,z_q)$, hence $\mathsf N(\phi\circ z)=\phi\circ\mathsf N(z)$ for every network $\mathsf N$. Let $\mathsf N$ sort every element of $\F^N$ and $z\in K^N$.

If $z'=\mathsf N(z)$ had $z'_i>z'_{i+1}$, then $\phi=[\,\cdot\ge z'_i\,]:K\to\F$ is nondecreasing and $\mathsf N(\phi\circ z)=\phi\circ z'$ has $\phi(z'_i)=1>0=\phi(z'_{i+1})$, a contradiction.

\emph{Mergers.} Let $N=2n$ and identify $[N]$ with $\Z/N$. A \emph{cyclic interval} of $\Z/N$ is $\{t,t+1,\dots,t+m-1\}$ with $t\in\Z/N$, $0\le m\le N$. The half-cleaner is $\mathsf H_N=((i,i+n))_{i<n}$. Let $z\in\F^N$ with $O=\{i:z_i=1\}$ a cyclic interval and $z'=\mathsf H_N(z)$; then for $i<n$
\[
 z'_i=[i\in O\text{ and }i+n\in O],\qquad z'_{n+i}=[i\in O\text{ or }i+n\in O].
\]
Let $\pi:\Z/N\to\Z/n$ be the reduction. A cyclic interval $\{t,\dots,t+m-1\}$ with $m\le n$ contains no pair $\{i,i+n\}$ ($t+k\equiv t+k'+n\pmod N$ with $0\le k,k'<n$ is impossible), and $\pi$ maps it onto the cyclic interval $\{\pi t,\dots,\pi t+m-1\}$ of $\Z/n$. If $|O|\le n$, then $z'_i=0$ $(i<n)$ and $\{i<n:z'_{n+i}=1\}=\pi(O)$.

If $|O|>n$, then $O^c$ is a cyclic interval with $|O^c|<n$, so $z'_{n+i}=1$ $(i<n)$ and $\{i<n:z'_i=0\}=\pi(O^c)$, whose complement in $\Z/n$ is a cyclic interval. In both cases the ones of each half form a cyclic interval of $\Z/n$, and $z'_i\le z'_{n+j}$ for all $i,j<n$.

Let $\mathsf M_0=\emptyset$ and, for $u\ge1$, $n=2^{u-1}$, let $\mathsf M_u$ be $\mathsf H_{2^u}$ followed by $\mathsf M_{u-1}$ on $[0,n)$ and by $\mathsf M_{u-1}$ shifted by $n$ (comparators $(p+n,q+n)$). By induction on $u$, $\mathsf M_u$ sorts every $z\in\F^{2^u}$ whose ones form a cyclic interval: for $u=0$ every $z\in\F^1$ is sorted; for $u\ge1$, after $\mathsf H_{2^u}$ both halves have this property and are sorted by the two copies of $\mathsf M_{u-1}$; these permute entries within each half, so every entry of the lower half stays $\le$ every entry of the upper half.

\emph{Sorters.} Let $\mathsf S_0=\emptyset$ and, for $u\ge1$, let $\mathsf S_u$ be $\mathsf S_{u-1}$ on $[0,n)$, then $\mathsf S_{u-1}$ with every comparator $(p,q)$ replaced by $(2^u-1-p,2^u-1-q)$, then $\mathsf M_u$. By induction on $u$, $\mathsf S_u$ sorts every $z\in\F^{2^u}$: for $u=0$ every $z\in\F^1$ is sorted.

For $u\ge1$ and $z\in\F^{2^u}$, by the induction hypothesis the first copy sorts $(z_0,\dots,z_{n-1})$ and the second sorts $(z_{2^u-1},\dots,z_n)$, so afterwards the ones form $\{i:a\le i<n+c\}$ for some $a\le n$, $c\ge0$, a cyclic interval, and $\mathsf M_u$ sorts. Finally
\[
 \begin{gathered}
 |\mathsf M_u|=2^{u-1}+2|\mathsf M_{u-1}|=u2^{u-1},\\
 |\mathsf S_u|=2|\mathsf S_{u-1}|+u2^{u-1}=2^{u-2}u(u+1).
 \end{gathered}
\]
\end{proof}

\subsection{Simultaneous lookup and table elimination}\label{nf:heading279}
We evaluate several binary tables simultaneously to eliminate them from the terminal expression. We use the notation of \S\ref{bx:sss:box}.

\begin{lemma}[Simultaneous lookup]\label{b2:lem:lookup}
Let $b,m,k\in\N$ with $k\le2^b$, $F:\F^b\to\F^m$ a map, and $e^1,\dots,e^k$ registers of width $b$ of a site program. The program extends by at most $10\cdot2^b(b+2)^2(b+m+2)$ gates, among them registers $R^1,\dots,R^k$ of width $m$ with $\vec R^i(g)=F(\vec e^i(g))$ for all $g$ and $i$.
\end{lemma}
\begin{proof}
Put $N=2^{b+1}$ and fix $g$ in the following description; all registers are formed at every site at once. \emph{Records.} For $\alpha\in\F^b$, the position $\mathrm{num}\,\alpha<2^b$ carries the \emph{answer record}: the key register $(0,\mathbf0)$ followed by the constant register $\alpha$, and the payload, the constant register $F(\alpha)$.

For $i<k$ the position $2^b+i$ carries the \emph{query}: key $(0,\mathbf1)$ followed by $e^{i+1}$, payload the constant register $0$; the positions $2^b+i$ with $k\le i<2^b$ carry key $(0,\mathbf1)$ followed by the constant register $0$, payload $0$. Thus a key has value $2\,\mathrm{num}\,\alpha$ for an answer record and $2\,\mathrm{num}\,\vec e^{i+1}+1$ (or $1$) for a query; the keys of answer records are distinct and even.

\emph{Forward pass.} Let $(p_1,q_1),\dots,(p_M,q_M)$ be the comparators of $\mathsf S_{b+1}$ (Lemma~\ref{b2:lem:sortnet}), $M=2^{b-1}(b+1)(b+2)$. For $j=1,\dots,M$, with the current key and payload registers $\kappa_p,P_p$ at $p\in\{p_j,q_j\}$, form the gate $c_j=[\kappa_{q_j}<\kappa_{p_j}]$ (Lemma~\ref{b2:lem:arith}(b), $6(b+1)+1$ gates) and exchange $(\kappa,P)_{p_j}$ and $(\kappa,P)_{q_j}$ where $c_j=1$ (Lemma~\ref{b2:lem:arith}(d), $4(b+1+m)$ gates).

Let $\varpi_j$ be the transposition of $p_j,q_j$ if $c_j(g)=1$ and the identity otherwise, and let $z^j$ be the list of records after step $j$. Then $z^j=z^{j-1}\circ\varpi_j$, so $z^M=z^0\circ\varrho$ with $\varrho=\varpi_1\circ\dots\circ\varpi_M$. On keys, step $j$ is the comparator $(p_j,q_j)$; hence the final keys $\kappa^*_p$ are $\mathsf S_{b+1}$ applied to the initial keys, and $\kappa^*_0\le\dots\le\kappa^*_{N-1}$ by Lemma~\ref{b2:lem:sortnet} with $K=[2^{b+1}]$.

\emph{Carry.} Let $P^*_p$ be the final payloads, $R^*_0=P^*_0$ and, for $1\le p<N$, $R^*_p=R^*_{p-1}$ if the first digit of $\kappa^*_p$ is $1$ and $R^*_p=P^*_p$ otherwise (Lemma~\ref{b2:lem:arith}(c), $3m+1$ gates each). By induction on $p$, $R^*_p=P^*_{p^*}$ with $p^*=\max\{p''\le p:z^M(p'')\text{ is an answer record}\}$; it exists since $\kappa^*_0=0$ is the key of the answer record of $\alpha=0$ (query keys are odd).

Indeed, the first digit of $\kappa^*_p$ is $1$ iff $z^M(p)$ is a query. For $p=0$, $p^*=0$ and $R^*_0=P^*_0$. For $p\ge1$: if $z^M(p)$ is a query, then $p^*(p)=p^*(p-1)$ and $R^*_p=R^*_{p-1}=P^*_{p^*(p-1)}$; otherwise $p^*(p)=p$ and $R^*_p=P^*_p$. Let $z^M(p)$ be a query with address $\alpha$.

The answer record of $\alpha$ is at a position $p'$ with $\kappa^*_{p'}=2\,\mathrm{num}\,\alpha<\kappa^*_p$, so $p'<p$; an answer record at $p''\in(p',p]$ has even key in $[2\,\mathrm{num}\,\alpha,2\,\mathrm{num}\,\alpha+1]$, hence equal to that of $\alpha$, so $p''=p'$. Thus $p^*=p'$ and $\vec R^*_p=F(\alpha)$.

\emph{Reverse pass.} Put $\mathrm{Res}^M_p=R^*_p$ and, for $j=M,\dots,1$, let $\mathrm{Res}^{j-1}$ be $\mathrm{Res}^j$ with the entries at $p_j,q_j$ exchanged where $c_j=1$ (Lemma~\ref{b2:lem:arith}(d), $4m$ gates). Then
\[
 \mathrm{Res}^{j-1}=\mathrm{Res}^j\circ\varpi_j,\qquad \mathrm{Res}^0=R^*\circ\varrho^{-1}.
\]
For $p=2^b+i-1$ $(1\le i\le k)$ put $R^i=\mathrm{Res}^0_p$: since $z^M(\varrho^{-1}p)=z^0(p)$ is the query with address $\vec e^i(g)$,
\[
 \vec R^i(g)=\vec R^*_{\varrho^{-1}p}=F(\vec e^i(g)).
\]

\emph{Count.} Per comparator $6(b+1)+1+4(b+1+m)+4m\le10(b+m+2)$ gates, and $(N-1)(3m+1)\le2^b(6m+2)$ gates for the carry:
\[
 5\cdot2^b(b+1)(b+2)(b+m+2)+2^b(6m+2)\le10\cdot2^b(b+2)^2(b+m+2).\qedhere
\]
\end{proof}

\paragraph{Proof of Proposition~\ref{bx:inp:tables}}
\begin{proof}[Proof of Proposition~\ref{bx:inp:tables}]
Let $\delta,\Theta,d_\lambda$ give the translated size of $(\Phi_\lambda)$ over $\mathcal V$: $|\delta|\le\alpha'$, $\Theta$ on $\delta\sqcup\iota$ digits per site with auxiliary set $A$, factors $f_c$ $(c\in C)$ and references $\mathrm{arg}_c$, $|A|,|C|\le s'$. Let $C_{\rm t}\subseteq C$ be the set of table factors, $f_c=(v_c,\gamma_c,(f_{c,k})_{k<a})$.

If $C_{\rm t}=\emptyset$, $\Theta$ has only ternary factors and is a translated formula of size $\le s'$ over $\mathcal V_{r,b,D}$ (arbitrary references on the slots $[b+2]$). Let $C_{\rm t}\ne\emptyset$; then $\mathcal V\ne\emptyset$ and $a\le b$.

Fix a bijection $\mathrm{enc}:\mathcal V\to[|\mathcal V|]$ and for $(t,w')\in\mathcal V\times\F^a$ let $\mathrm{ad}(t,w')\in\F^b$ be the binary digits of $\mathrm{num}\,w'+2^a\mathrm{enc}(t)<2^a|\mathcal V|\le2^b$; $\mathrm{ad}$ is injective.

Define $F:\F^b\to\F^{b+2}$ by $F=0$ off the image of $\mathrm{ad}$ and $F(\mathrm{ad}(t,w'))=(\epsilon_0,\epsilon_1,\eta)$, where $\phi_t(w')=(\sigma,e)$, $(\epsilon_0,\epsilon_1)=(0,0),(1,0),(1,1)$ for $\sigma=0,1,-1$, and $\eta\in\F^b$ are the binary digits of $e+D\in[0,2D]\subseteq[2^b)$ ($|e|\le D<2^{b-1}$ as $\mathcal V$ is bounded by $D$ and $2D<2^b$). For every table $\phi^\circ_{t'}$ $(t'\in[r])$ of $\mathcal V_{r,b,D}$,
\begin{equation}\label{b2:eq:tabenc}
 \phi^\circ_{t'}\bigl(F(\mathrm{ad}(t,w'))\bigr)=\bigl(\sigma(\epsilon_0,\epsilon_1),\ \mathrm{num}\,\eta-D\bigr)=\phi_t(w').
\end{equation}

Let $P$ be the site program on $\delta\sqcup\iota\sqcup A$ consisting of $\mathbf0,\mathbf1$; for $c\in C_{\rm t}$ and $k<a$ the gate $y_{c,k}$ with $\mathrm{op}(w_0,w_1)=f_{c,k}(w_0)$ and both references $\mathrm{arg}_c(\bar k)$; and, for each part of a partition of $C_{\rm t}$ into at most $|C_{\rm t}|2^{-b}+1$ parts of at most $2^b$ elements, the extension of Lemma~\ref{b2:lem:lookup} with $m=b+2$, the map $F$ and the registers $e^c$ $(c$ in the part$)$, where $e^c$ consists of $(0,y_{c,k})_{k<a}$ followed by the constant register of value $\mathrm{enc}(v_c)$ and width $b-a$.

Then
\[
 \vec e^c(g)=\mathrm{ad}(v_c,(f_{c,k}(w'_k))_{k<a}),
\]
where $w'_k=(v\sqcup y)[\mathrm{arg}_c(\bar k)](g)$, $v=d_\lambda\sqcup x\sqcup u$, and $\vec R^c(g)=F(\vec e^c(g))$. The length of $P$ is
\[
 n\le2+bs'+(s'2^{-b}+1)\cdot10\cdot2^b(b+2)^2(2b+4)\le2+bs'+160(s'+2^b)(b+1)^3 .
\]
Keep the ternary factors of $\Theta$, and replace each $f_c$, $c\in C_{\rm t}$, by the table factor $(i(v_c),\gamma_c,(\mathrm{id})_{k<b+2})$ of $\mathcal V_{r,b,D}$ ($i(v_c)\in[r]$ as $\mathcal V$ is bounded on $[0,r)$) with the reference $\mathrm{arg}_c(0)$ on the slot $0$ and $(0,R^c_k)$ on the slot $\bar k$.

At a site where $\gamma_c(w_0)=1$ its value is $\sigma X_{i(v_c)}^e$ with $(\sigma,e)=\phi^\circ(\vec R^c(g))=\phi_{v_c}((f_{c,k}(w'_k))_k)$ by \eqref{b2:eq:tabenc}, the value of $f_c$; elsewhere both values are $1$.

By Lemma~\ref{b2:lem:gates} the resulting $\Theta'$ is a translated formula over $\mathcal V_{r,b,D}$ of size $\le s'+n\le10^5(s'+2^b)(b+1)^3$ on $\delta\sqcup\iota$, and $\Theta'(d_\lambda\sqcup x)=\Theta(d_\lambda\sqcup x)=\Phi_\lambda(x)$.
\end{proof}

\paragraph{Proof of Proposition~\ref{bx:inp:prog}}
\begin{proof}[Proof of Proposition~\ref{bx:inp:prog}]
Let $\delta,\Theta,d_\lambda,A,C,f_c,\mathrm{arg}_c$ give the translated size of $(\Phi_\lambda)$ over $\mathcal V_{r,b,D}$, $|\delta|\le\alpha'$, $|A|,|C|\le s'$; let $C_{\rm t}\subseteq C$ be the table factors $f_c=(t_c,\gamma_c,(f_{c,k})_{k<b+2})$, $t_c\in[r]$, and $k_t=|\{c\in C_{\rm t}:t_c=t\}|$. Put $W=\omega+2$ and $Y_0=r(T+r+1)(\omega+r+1)$; as $2^{b+T}<2^\omega$, $T<W$.

\emph{Exponents.} Fix $\lambda,x$ and $u:G_T\to\F^A$, put $v=d_\lambda\sqcup x\sqcup u$ and let $w=(w_0,w_1,w_2;w'_0,\dots,w'_{b+1})$ be the slot values of $c$ at $g$. For $c\in C_{\rm t}$ put $\epsilon_c(g)=[\gamma_c(w_0)=0]+[\gamma_c(w_0)=1]\,\sigma(f_{c,0}(w'_0),f_{c,1}(w'_1))$, and $n_c(g)=\mathrm{num}(f_{c,2}(w'_2),\dots,f_{c,b+1}(w'_{b+1}))$ if $\gamma_c(w_0)=1$, $n_c(g)=D$ otherwise; for a ternary factor put $\epsilon_c(g)=f_c(w)$. Then $f_c(w)=\epsilon_c(g)X_{t_c}^{n_c(g)-D}$ for $c\in C_{\rm t}$, hence
\begin{gather*}
 \prod_{g}\prod_{c\in C}f_c(w)=\varepsilon(u)X^{\alpha(u)},\qquad\varepsilon(u)=\prod_{g,c}\epsilon_c(g),\qquad\alpha(u)=\sum_{t<r}\bigl(N^{(t)}-2^TDk_t\bigr)e_t,\\
 N^{(t)}=\sum_{g\in G_T}\ \sum_{c\in C_{\rm t},\,t_c=t}n_c(g),\qquad N_j=\sum_{t\le j}N^{(t)},\qquad L_j=2^TD\sum_{t\le j}k_t,\qquad p_j=h+N_j-L_j,
\end{gather*}
with $h=H_0$. Thus $S_j(\alpha(u)+he_0)=p_j$ for $j<r$ and $S(\alpha(u)+he_0)=p_{r-1}$. As $0\le n_c(g)\le\max(2^b-1,D)\le2^b$,
\begin{equation}\label{b2:eq:Nbound}
 \sum_{c\in C_{\rm t},\,t_c\le j}n_c(g)\le s'2^b,\qquad0\le N_j\le2^Ts'2^b<2^\omega,\qquad0\le L_j\le2^TDs'<2^\omega .
\end{equation}
By Lemma~\ref{od:lem:trunc}(a) and Definition~\ref{od:def:laurent}(3), (4),
\begin{equation}\label{b2:eq:target}
 2^h\mathcal T_r\bigl(X_0^h\Phi_\lambda(x)\bigr)=\sum_u\varepsilon(u)\,2^{h-p_{r-1}}\,\bigl[0<p_j\le H_j\ (j<r)\bigr]\qquad(p_j=p_j(u)).
\end{equation}
If the bracket is $1$, then $0<p_{r-1}\le H_{r-1}=h$, so $d(u)=h-p_{r-1}=L_{r-1}-N_{r-1}$ satisfies $0\le d(u)\le h-1=h_02^T$.

\emph{Program.} Let $\tau=[T]$ and let $P$ be the following site program on $\delta\sqcup\tau\sqcup\iota\sqcup A$, where the parameter digits $\tau$ will carry $g$ itself.
\begin{itemize}
\item[(i)] $\mathbf0,\mathbf1$; for $c\in C_{\rm t}$ and $i\le b$ the gate $n_{c,i}$ with references $\mathrm{arg}_c(0),\mathrm{arg}_c(\overline{2+i})$ ($\mathrm{arg}_c(0)$ twice if $i=b$) and $\mathrm{op}(w_0,w_1)=\gamma_c(w_0)f_{c,2+i}(w_1)\oplus(1\oplus\gamma_c(w_0))D_i$ for $i<b$, $\mathrm{op}=(1\oplus\gamma_c(w_0))D_b$ for $i=b$, where $D=\sum_{i\le b}2^iD_i$. The register $(n_{c,i})_{i\le b}$ has value $n_c(g)$. Gates: $(b+1)s'$.
\item[(ii)] For $t<r$ with $k_t\ge1$, Lemma~\ref{b2:lem:global}(a): a register with value $\sum_{t_c=t}n_c(g)<2^W$, at most $10k_t(b+3)$ gates; $S_t$ is the register of its first $W$ digits (completed by $(0,\mathbf0)$), with the same value. For $k_t=0$, $S_t$ is the constant register $0$. Gates: $\le10s'(b+3)$.
\item[(iii)] $P_0=S_0$ and $P_j$ the first $W$ digits of $P_{j-1}+S_j$ $(1\le j<r)$; by \eqref{b2:eq:Nbound}, $P_j(g)=\sum_{t_c\le j}n_c(g)$. Gates: $5W(r-1)$.
\item[(iv)] Lemma~\ref{b2:lem:global}(b) for each $P_j$: registers $\mathcal N_j$ with value $N_j\bmod2^W=N_j$ by \eqref{b2:eq:Nbound}. Gates: $5WTr$.
\item[(v)] For $j<r$: the register $X_j=\mathcal N_j+h$ of width $W+1$ with value $h+N_j$ ($h<2^\omega$, Lemma~\ref{b2:lem:arith}(a)); the gates $[L_j<X_j]$, $[X_j\le H_j+L_j]$ (Lemma~\ref{b2:lem:arith}(b), constant registers of width $W+1$, as $L_j,H_j+L_j<2^{\omega+1}$) and $\pi_j=\pi_{j-1}\wedge[L_j<X_j]\wedge[X_j\le H_j+L_j]$ ($\pi_{-1}=\mathbf1$).

As $L_j<h+N_j\le H_j+L_j\iff0<p_j\le H_j$, the gate $\pi_{r-1}$ has value $[0<p_j\le H_j\ (j<r)]$. Gates: $\le r(5W+(6(W+1)+1)+6(W+1)+2)=r(17W+15)\le19r(W+1)$.
\item[(vi)] The register $\Delta$ of width $W$ with value $L_{r-1}-N_{r-1}\bmod2^W$ (Lemma~\ref{b2:lem:arith}(b)), and the gate $\theta=[\mathrm{num}\,g<\Delta'(g)]$, where $\Delta'$ is formed by the first $T$ digits of $\Delta$ and $\mathrm{num}\,g$ is the value of the register $((0,i))_{i\in\tau}$. Gates: $6W+6T+1$.
\item[(vii)] Let $\ell$ be least with $h_0<2^\ell$, and $Q_i$ $(i<\ell)$ the digit $T+i$ of $\Delta$ if $T+i<W$, $Q_i=(0,\mathbf0)$ otherwise. Gates $\neg Q_i$, $E^{(0)}_0=\mathbf1$, $E^{(i+1)}_m=E^{(i)}_{m\bmod2^i}\wedge Q_i$ or $\wedge\neg Q_i$ according as the digit $i$ of $m$ is $1$ or $0$ $(m<2^{i+1})$; with $E_m=E^{(\ell)}_m$: $G_{2^\ell-1}=\mathbf0$, $G_k=G_{k+1}\vee E_{k+1}$ $(k<2^\ell-1)$, and $a_k=G_k\vee(E_k\wedge\theta)$ $(k<h_0)$. With $q'=\sum_{i<\ell}2^iQ_i$: $E_m=[q'=m]$, $G_k=[q'>k]$.

As $2^\ell\le2h_0+1$ and $\ell\le h_0$, gates: $\le\ell+2^{\ell+1}+2^\ell+2h_0\le10h_0+3$.
\end{itemize}

\emph{Formula.} Let $\Theta'$ be given by Lemma~\ref{b2:lem:gates} with the program $P$, the auxiliary set $A\sqcup\{\varphi_k:k<h_0\}$ and the factors: the ternary factors of $\Theta$; for $c\in C_{\rm t}$ the ternary factor $(w_0,w_1,w_2)\mapsto[\gamma_c(w_0)=0]+[\gamma_c(w_0)=1]\sigma(f_{c,0}(w_1),f_{c,1}(w_2))$ with references $\mathrm{arg}_c(0),\mathrm{arg}_c(\bar0),\mathrm{arg}_c(\bar1)$, of value $\epsilon_c(g)$; the factor $[\pi_{r-1}=1]$; and the factors $[a_k=1\text{ or }\varphi_k=0]$ $(k<h_0)$.

Put
\[
 d'_\lambda(g)=d_\lambda(g)\sqcup g,\qquad \Psi_\lambda(x)=\Theta'(d'_\lambda\sqcup x)\in\Z.
\]
For fixed $u$, the sum over $\varphi$ of the product of these factors is
\[
 \varepsilon(u)\,[0<p_j\le H_j\ (j<r)]\prod_{g\in G_T}\prod_{k<h_0}\bigl(1+a_k(g)\bigr).
\]
If the bracket is $1$, then $\Delta(g)=d(u)$ as $0\le d(u)<2^W$; write $d(u)=q2^T+u'$ with $0\le u'<2^T$. Then $u'=\Delta'(g)$, $0\le q\le h_0<2^\ell$, and $q'=q$, as the digits of $d(u)$ at positions $\ge T+\ell$ vanish.

So
\[
 a_k(g)=[k<q]+[k=q][\mathrm{num}\,g<u'],
\]
and if $q=h_0$ then $u'=0$; hence $\sum_g\sum_{k<h_0}a_k(g)=q2^T+|\{g:\mathrm{num}\,g<u'\}|=d(u)$ and the product is $2^{d(u)}=2^{h-p_{r-1}}$. Summing over $u$ gives \eqref{b2:eq:target}, i.e.\ $\Psi_\lambda(x)=2^{H_0}\mathcal T_r(X_0^{H_0}\Phi_\lambda(x))$.

\emph{Size.} By (i)--(vii), using $W+1=\omega+3\le2(\omega+r+1)$, $T+1\le T+r+1$ and $T+2\le Y_0$,
\begin{align*}
 n&\le2+(b+1)s'+10s'(b+3)+(W+1)\bigl(5(r-1)+5Tr+19r+6\bigr)+6T+1+10h_0+3\\
 &\le31s'(b+1)+30r(T+1)(W+1)+6(T+1)+10h_0\le31s'(b+1)+66Y_0+10h_0 .
\end{align*}
Hence $\Theta'$ has at most $s'+h_0+n$ auxiliary digits and $s'+h_0+1+n$ factors, both $\le10^5(s'(b+1)+Y_0+h_0)$, over $\mathcal V_\emptyset$, with the $|\delta|+T\le\alpha'+T$ parameter digits $\delta\sqcup\tau$.
\end{proof}

\paragraph{Simulation of plain formulas by translated formulas}
In this paragraph, we show that every map on arrays over $G_T$ given by a plain formula of size $\le x2^T$ is a member of one family of translated size $O(xT)$ with $O(xT)$ parameters (Proposition~\ref{b2:prop:sim}); the parameters describe a permutation network (Lemma~\ref{b2:lem:benes}) which brings the occurrences of each variable together. This is the first step of the proof of Proposition~\ref{bx:inp:translate}.

\begin{lemma}[Permutation networks]\label{b2:lem:benes}
Let $n\ge1$, number the coordinates of $\F^n$ by $0,\dots,n-1$, let $u_i$ be the unit vectors, and put $c_j=j-1$ for $1\le j\le n$ and $c_j=2n-1-j$ for $n<j<2n$. For every permutation $\beta$ of $\F^n$ there are maps $s_j:\F^n\to\F$ $(1\le j<2n)$ with $s_j(P+u_{c_j})=s_j(P)$ such that, with the involutions $\pi_j(P)=P+s_j(P)u_{c_j}$, $\beta=\pi_{2n-1}\circ\dots\circ\pi_1$.
\end{lemma}
\begin{proof}
Induction on $n$. For $n=1$, $\beta$ is the identity or $P\mapsto P+u_0$; take $s_1\equiv0$ or $\equiv1$. Let $n\ge2$ and write $P=(P_0,\bar P)$ with $\bar P\in\F^{n-1}$. Consider the bipartite multigraph with two copies of $\F^{n-1}$ as vertex classes and one edge $\bar P\to\overline{\beta(P)}$ for each $P\in\F^n$.

Every vertex has degree $2$ (the edges of $P$ and $P+u_0$ on the left, of $\beta^{-1}(Q)$ and $\beta^{-1}(Q+u_0)$ on the right), so the multigraph is a disjoint union of cycles of even length, and coloring the edges of each cycle alternately gives $\chi:\F^n\to\F$ with
\[
 \chi(P+u_0)\ne\chi(P),\qquad\chi\bigl(\beta^{-1}(\beta(P)+u_0)\bigr)\ne\chi(P)\qquad(P\in\F^n).
\]
Put $s_1(P)=P_0\oplus\chi(P)$ and $s_{2n-1}(Q)=Q_0\oplus\chi(\beta^{-1}Q)$; by the two inequalities, $s_1(P+u_0)=s_1(P)$ and $s_{2n-1}(Q+u_0)=s_{2n-1}(Q)$. Then
\[
 \pi_1(P)=(\chi(P),\bar P),\qquad \pi_{2n-1}(\chi(P),\overline{\beta(P)})=\beta(P).
\]
The map $\beta'(\chi(P),\bar P)=(\chi(P),\overline{\beta(P)})$ is a well defined permutation of $\F^n$ (both $(\chi(P),\bar P)$ and $(\chi(P),\overline{\beta(P)})$ determine $P$, by the two inequalities) preserving the first coordinate.

By induction, applied in each half $\{P_0=0\}$, $\{P_0=1\}$ with the coordinates $1,\dots,n-1$, there are $s_2,\dots,s_{2n-2}$ with $s_j(P+u_{c_j})=s_j(P)$ and $\beta'=\pi_{2n-2}\circ\dots\circ\pi_2$ (the coordinate sequence for $n-1$, shifted by one, is $c_2,\dots,c_{2n-2}$). Hence $\beta=\pi_{2n-1}\circ\beta'\circ\pi_1$.
\end{proof}

\begin{proposition}[Simulation]\label{b2:prop:sim}
Let $T,x\ge1$ with $x\le2^T$, $\kappa$ a finite set with $|\kappa|\le4x$, and $\mathcal P$ the set of maps $\Phi:(\F^\kappa)^{G_T}\to\mathcal R$ which, as maps on $\F^{G_T\times\kappa}$, have size $\le x2^T$ over $\mathcal V_\emptyset$. Then $(\Phi)_{\Phi\in\mathcal P}$ has translated size $300x(T+3)$ with $100x(T+3)$ parameters over $\mathcal V_\emptyset$.
\end{proposition}
\begin{proof}
Let $\mu$ be least with $8x\le2^\mu=:m$; then $m<16x$ and $\mu\le T+4$. Identify $[m]$ with $\F^\mu$ by binary digits, and the set of \emph{positions} $G_T\times[m]$ with $\F^n$, $n=T+\mu$, the coordinates $0,\dots,T-1$ being those of $G_T$ (unit vectors $u_0,\dots,u_{T-1}$) and the coordinate $T+i$ the digit $i$ of $p\in[m]$.

Order the positions by $(g,p)\mapsto m\,\mathrm{num}\,g+p$. The successor of $(g,p)$ is $(g,p+1)$ if $p<m-1$, and $(g+t_k,0)$ if $p=m-1$ and $\mathrm{num}\,g<2^T-1$, where $k\ge1$ is determined by $g_0=\dots=g_{k-2}=1$, $g_{k-1}=0$, and $t_k=u_0+\dots+u_{k-1}$. Fix a bijection $\kappa\to[|\kappa|]$, $i\mapsto\bar\imath$.

Let $\Phi\in\mathcal P$: $\Phi(y)=\sum_{u\in\F^A}\prod_{c\in C}\sigma_c\bigl(((y\sqcup u)(\mathrm{arg}_c(\tau)))_{\tau<3}\bigr)$ with $|A|,|C|\le x2^T$ and $\mathrm{arg}_c(\tau)\in(G_T\times\kappa)\sqcup A$. Fix injections $\iota_A:A\to G_T\times[x]$ and $\iota_C:C\to G_T\times[x]$.

The \emph{items} at $g\in G_T$ are: the input $y(g)_i$ at position $(g,\bar\imath)$ $(i\in\kappa)$; the auxiliary digit $\mathsf a_{j}(g)$ at $(g,|\kappa|+j)$ $(j<x)$; the occurrence digit $\mathsf o_{j,\tau}(g)$ at $(g,|\kappa|+x+3j+\tau)$ $(j<x,\tau<3)$; and the constant $0$ at the remaining positions ($|\kappa|+4x\le m$).

The \emph{group} of a variable $z\in(G_T\times\kappa)\sqcup A$ consists of its own item ($y(g)_i$ if $z=(g,i)$, $\mathsf a_j(g)$ if $\iota_A(z)=(g,j)$) and the occurrence items $\mathsf o_{j,\tau}(g)$ with $\iota_C(c)=(g,j)$, $\mathrm{arg}_c(\tau)=z$.

Let $\beta$ be a permutation of $\F^n$ mapping the initial positions of the items onto positions such that, after $\beta$, every group occupies an interval of consecutive positions, and let $s_j$ be given by Lemma~\ref{b2:lem:benes}.

\emph{Parameters} at $g$: $s_j(g,p)$ $(1\le j<2n$, $p<m)$; $\mathsf e(g,p)=1$ iff $(g,p)$ and its successor lie in the same group (positions after $\beta$) ($p<m$); $\mathsf e_k(g)=\mathsf e(g,m-1)\,[g_0=\dots=g_{k-2}=1,\ g_{k-1}=0]$ $(1\le k\le T)$; $\mathsf f_j(g)=[(g,j)\in\iota_A(A)]$, $\mathsf f'_{j}(g)=[(g,j)\in\iota_C(C)]$ $(j<x)$; and $\mathsf t_j(g)\in\F^{\F^3\times\F}$ with $(\mathsf t_j(g)(w,0),\mathsf t_j(g)(w,1))=(0,0),(1,0),(1,1)$ for $\sigma_c(w)=0,1,-1$ if $\iota_C(c)=(g,j)$, and $=(1,0)$ if $(g,j)\notin\iota_C(C)$.

In all, at most $16x(4T+7)+16x+T+2x+16x\le100x(T+3)$ parameter digits per site, as $2n-1\le4T+7$.

\emph{Program} on the parameter digits, $\kappa$, and the auxiliary digits $\mathsf a_j,\mathsf o_{j,\tau}$: $\mathbf0,\mathbf1$; the layer $0$ consists of the references $\Lambda^{(0)}(g,p)$ to the items at $(g,p)$; for $j=1,\dots,2n-1$ and every $p$, the gate $\Lambda^{(j)}(p)=s_j(p)\,?\,\Lambda^{(j-1)}(p')^{+h}:\Lambda^{(j-1)}(p)$ (Lemma~\ref{b2:lem:arith}(c), $4$ gates), where $(h,p')=(u_{c_j},p)$ if $c_j<T$, and $h=0$ and $p'$ is $p$ with the digit $c_j-T$ changed if $c_j\ge T$; thus $\Lambda^{(j)}(g,p)$ is the entry at $(g,p)$ of the list $\Lambda^{(j-1)}\circ\pi_j$, and $\Lambda^{(2n-1)}=\Lambda^{(0)}\circ\beta^{-1}$ by Lemma~\ref{b2:lem:benes}.

Further, for $j<x$ and $\epsilon<2$, a tree of $7$ gates of the form of Lemma~\ref{b2:lem:arith}(c) selecting $\mathsf v_{j,\epsilon}=\mathsf t_j((\mathsf o_{j,\tau})_\tau,\epsilon)$ ($45$ gates per $j$, with the negations of the $\mathsf o_{j,\tau}$ shared). Gates: $\le2+4m(2n-1)+45x\le256xT+495x+2$.

\emph{Factors}: $[\mathsf e(p)\Rightarrow\Lambda^{(2n-1)}(p)=\Lambda^{(2n-1)}(p+1)]$ $(p<m-1)$ and $[\mathsf e_k\Rightarrow\Lambda^{(2n-1)}(m-1)=\Lambda^{(2n-1)}(0)^{+t_k}]$ $(1\le k\le T)$, ternary; $[\mathsf f_j\text{ or }\mathsf a_j=0]$ and $[\mathsf f'_j\text{ or }\mathsf o_{j,\tau}=0]$; and $\sigma(\mathsf v_{j,0},\mathsf v_{j,1})$ with $\sigma(0,\cdot)=0$, $\sigma(1,0)=1$, $\sigma(1,1)=-1$.

Let $\Theta$ be given by Lemma~\ref{b2:lem:gates}; it has at most $4x+256xT+495x+2$ auxiliary digits and $256xT+495x+2+m+T+4x+x$ factors, both $\le300x(T+3)$.

\emph{Value.} Fix $y$ and the auxiliary arrays $\mathsf a,\mathsf o$. Since the groups are intervals, the product of the first factors is $1$ iff $\Lambda^{(2n-1)}=\Lambda^{(0)}\circ\beta^{-1}$ is constant on every group, i.e.\ iff every item of a group equals the item of its variable.

With $u_\alpha=\mathsf a(\iota_A\alpha)$ $(\alpha\in A)$, the product of all factors is therefore nonzero only if $\mathsf a_j(g)=0$ for $(g,j)\notin\iota_A(A)$, $\mathsf o_{j,\tau}(g)=0$ for $(g,j)\notin\iota_C(C)$ and $\mathsf o_{j,\tau}(g)=(y\sqcup u)(\mathrm{arg}_c(\tau))$ for $\iota_C(c)=(g,j)$; for these arrays it equals $\prod_{c\in C}\sigma_c\bigl(((y\sqcup u)(\mathrm{arg}_c(\tau)))_\tau\bigr)$, since unused positions give the factor $\sigma(1,0)=1$.

Summing over $\mathsf a,\mathsf o$ gives $\Theta(d_\Phi\sqcup y)=\Phi(y)$, where $d_\Phi$ is the array of the parameters above.
\end{proof}

\paragraph{The plan chain as a translated formula}
In this paragraph, we prove Proposition~\ref{bx:inp:translate}. The control, flag and name digits of the data $\mathbf d^{\mathfrak p}_c$ of Definition~\ref{lr:def:BE} are read from the selector by Proposition~\ref{b2:prop:sim} and one transfer formula (Definition~\ref{b3:def:ctrl}, Lemma~\ref{b3:lem:ind}), the input array is rearranged by a transposition network (Lemma~\ref{b3:lem:tr}), and the end arrays and the cells are multiplied.

Throughout, $\mathfrak L$ is a routing layout with transfer formulas of constant $c_\psi$ (Definition~\ref{bx:def:data}(1)), $H+1\le2^{b}$, $b\le T$ and $10^8\le T$, where $b=b_{\mathfrak L}$ is the color length; $\Theta_K$ denotes the transfer formulas. For $c\in[B]$ let $\mathrm{bin}(c)\in\F^b$ be the binary expansion, $\mathrm{num}\,\mathrm{bin}(c)=c$.

A translated formula over $\mathcal V_\emptyset$ is a translated formula over every table family $\mathcal V$ (give the slots $[a]$ arbitrary arguments, as in Lemma~\ref{b2:lem:plain}(a)). If a family on digits $\iota\sqcup\beta$ has translated size $s$ with $\alpha$ parameters, then the family of the sums over $u:G_T\to\F^\beta$ has translated size $|\beta|+s$ with $\alpha$ parameters (Lemma~\ref{bx:lem:calc}(d) on $\delta\sqcup\iota\sqcup\beta$). Put
\[
 u_{\mathfrak L}=k_{\mathfrak L}+(H+1)(d_0+1)+(c_\psi+1)(|Q|+1),\qquad\text{so that}\quad u_{\mathfrak L}T^5\le\bar x\le2^T
\]
under \eqref{bx:eq:d3} (first part).

\begin{definition}[Control digits]\label{b3:def:ctrl}
Let $\Delta_0'=(\mathsf J\times\mathsf U)\sqcup\mathcal K\times(\{\mathrm{act},\mathrm{side}\}\sqcup[T]\sqcup[T])\subseteq\Delta_0$, so $|\Delta_0'|=d_0$, and let $\mathcal N_0=Q\sqcup([n_P]\times\{0,1\})\sqcup[n_A]$, so that the nodes at $g$ are the $(g,\theta)$, $\theta\in\mathcal N_0$. Put
\begin{align*}
 \Omega&=([B]\times\mathsf J\times\mathsf U)\sqcup\bigl([B]\times\mathsf J\times\mathsf W\times(\{\mathrm{def}\}\sqcup[T]\sqcup[T])\bigr)\sqcup\bigl(\mathcal N_0\times(\{\mathrm{def}\}\sqcup[b])\bigr),\\
 \Xi&=([B]\times\Delta_0')\sqcup(Q\times[b])\sqcup[n_P].
\end{align*}
For a plan $\mathfrak p=(u,\nu)$ and $g\in G_T$, $\omega_g(\mathfrak p)\in\F^\Omega$ is the list of Definition~\ref{lr:def:plan}: $\omega_g(c,a,\cdot)=u_{(g,c,a)}$; $\omega_g(c,a,d,\mathrm{def})=[\nu((g,c,a),d)\ne\bot]$ and $\omega_g(c,a,d,\cdot)|_{[T]\sqcup[T]}$ the name digits of $\nu((g,c,a),d)$ (zero if undefined); $\omega_g(\theta,\mathrm{def})=[\mathrm{col}(g,\theta)\ne\bot]$ and $\omega_g(\theta,\cdot)|_{[b]}=\mathrm{bin}(\mathrm{col}(g,\theta))$ (zero if undefined). The array $\mathbf v_{\mathfrak p}:G_T\to\F^\Xi$ is
\[
 \mathbf v_{\mathfrak p}(g)(c,k)=\mathbf d^{\mathfrak p}_c(\gamma,o,o')_g(k),\qquad\mathbf v_{\mathfrak p}(g)(q,t)=\kappa_{\mathfrak p}(g,q)_t,\qquad\mathbf v_{\mathfrak p}(g)(r)=[\mathrm{col}(g,(r,0))\ne\bot]
\]
$(k\in\Delta_0',\ q\in Q,\ t<b,\ r<n_P)$; the controls, flags and names of $\mathbf d^{\mathfrak p}_c(\gamma,o,o')$ do not depend on $(\gamma,o,o')$ (Definition~\ref{lr:def:BE}).
\end{definition}

We have, using $b\le T$, $|\mathcal K|=|\mathsf J||\mathsf W|+\pi+n_R+2n_P+n_A$ and $d_0=|\mathsf J||\mathsf U|+|\mathcal K|(2T+2)$,
\begin{equation}\label{b3:eq:card}
\begin{aligned}
 |\Omega|&=(H+1)|\mathsf J|\bigl(|\mathsf U|+|\mathsf W|(2T+1)\bigr)+(|Q|+2n_P+n_A)(b+1)\le(H+1)d_0,\\
 |\Xi|&=(H+1)d_0+|Q|b+n_P\le3(H+1)d_0,\qquad n_R+n_P+|Q|T\le(H+1)d_0,
\end{aligned}
\end{equation}
since $|Q|(b+1)=(H+1)\pi(b+1)\le(H+1)\pi(2T+2)$ and $(2n_P+n_A)(b+1)\le(H+1)(2n_P+n_A)(2T+2)$.

\begin{lemma}[Control digits of the plans]\label{b3:lem:ind}
Let $\bar x$ be as in \eqref{bx:eq:d3} (first part). The family, indexed by the families of plans $\mathcal G$ of graph size $\bar x$, of the maps $\Psi_{\mathcal G}$ on arrays over $G_T$ with digits $[k_{\mathfrak L}]\sqcup\Xi$,
\[
 \Psi_{\mathcal G}(\kappa\sqcup v)=[\kappa\in\mathcal G]\,[v=\mathbf v_{\mathfrak p_\kappa}],
\]
has translated size $302\bar xT$ with $100\bar x(T+3)+T$ parameters over $\mathcal V_\emptyset$.
\end{lemma}
\begin{proof}
\emph{The plan graph.} Let $\mathcal G$ be a family of plans of graph size $\bar x$ and
\[
 F_{\mathcal G}(\kappa)(g)=([\kappa\in\mathcal G],[\kappa\in\mathcal G]\,\omega_g(\mathfrak p_\kappa))\in\F^{\{\mathrm{good}\}\sqcup\Omega}.
\]
By Definition~\ref{lr:def:plan}, $\Gamma_{\mathcal G}(\kappa\sqcup\omega)=[\omega=F_{\mathcal G}(\kappa)]$, on arrays with digits $\kappa_0=[k_{\mathfrak L}]\sqcup\{\mathrm{good}\}\sqcup\Omega$, has size $\le\bar x2^T$ over $\mathcal V_\emptyset$ as a map on $\F^{G_T\times\kappa_0}$.

By \eqref{b3:eq:card},
\[
 |\kappa_0|\le k_{\mathfrak L}+1+(H+1)d_0\le u_{\mathfrak L}\le\bar x\le4\bar x,\qquad 1\le\bar x\le2^T.
\]
Proposition~\ref{b2:prop:sim} gives: $(\Gamma_{\mathcal G})_{\mathcal G}$ has translated size $300\bar x(T+3)$ with $100\bar x(T+3)$ parameters over $\mathcal V_\emptyset$.

\emph{The transfer.} Let $K^\sharp=\{\star\}\sqcup[b]\sqcup[T]\sqcup[T]$, $|K^\sharp|=1+b+2T\le4T$, and let $\Theta^\sharp=\Theta_{K^\sharp}$, of size $\le c_\psi|Q|(|K^\sharp|+(T+1)^4)$ on the digits $(Q\times[b])\sqcup(Q\sqcup Q\sqcup[n_R])\times K^\sharp$; we read its digits $Q\times[b]$ from $v|_{Q\times[b]}$ and call the digits $Q^{(1)}\times K^\sharp$ the \emph{sources} $\mathrm{src}$ and $(Q\sqcup[n_R])^{(2)}\times K^\sharp$ the \emph{targets} $\mathrm{tgt}$.

\emph{The local conditions.} Let $\xi:G_T\to\F^{[T]}$, $\xi(g)=g$ (the parameters). At a site, with digits $v\in\F^\Xi$, $\omega\in\F^{\{\mathrm{good}\}\sqcup\Omega}$, $\mathrm{src}$, $\mathrm{tgt}$ and $\xi$, consider the equalities
\begin{itemize}
\item[(L1)] $\omega(\mathrm{good})=1$;\quad $v(q,t)=\omega(q,t)$, $v(r)=\omega((r,0),\mathrm{def})$ $(q\in Q,t<b,r<n_P)$;
\item[(L2)] $\mathrm{src}(q,\star)=1$, $\mathrm{src}(q,t)=v(q,t)$, $\mathrm{src}(q,\cdot)|_{[T]\sqcup[T]}=(\xi,\mathrm{cn}(q))$ $(q\in Q)$;
\item[(L3)] for $c\in[B]$, $a\in\mathsf J$, $d\in\mathsf W$: $v(c,(a,\cdot))=\omega(c,a,\cdot)$ on $\mathsf U$; $v(c,((a,d),\mathrm{act}))=v(c,((a,d),\mathrm{side}))=\omega(c,a,d,\mathrm{def})$ and $v(c,((a,d),\cdot))=\omega(c,a,d,\cdot)$ on $[T]\sqcup[T]$;
\item[(L4)] for $c\in[B]$, $q'\in[\pi]$: $v(c,(q',\mathrm{act}))=\mathrm{tgt}((c,q'),\star)$, $v(c,(q',\mathrm{side}))=0$, $v(c,(q',\cdot))=\mathrm{tgt}((c,q'),\cdot)$ on $[T]\sqcup[T]$;
\item[(L5)] for $c\in[B]$ and $k\in[n_R]\sqcup([n_P]\times\{0,1\})\sqcup[n_A]$: $v(c,(k,\mathrm{act}))=e_{c,k}$, $v(c,(k,\mathrm{side}))=0$, $v(c,(k,i))=e_{c,k}\wedge\eta_k(i)$ $(i\in[T]\sqcup[T])$, where for $k\in[n_R]$
\[
 e_{c,k}=\mathrm{tgt}(k,\star)\wedge[(\mathrm{tgt}(k,t))_{t<b}=\mathrm{bin}(c)],\qquad\eta_k=\mathrm{tgt}(k,\cdot)|_{[T]\sqcup[T]},
\]
and for $k=\theta\in([n_P]\times\{0,1\})\sqcup[n_A]$, $e_{c,k}=\omega(\theta,\mathrm{def})\wedge[(\omega(\theta,t))_{t<b}=\mathrm{bin}(c)]$ and $\eta_k=(\xi,\mathrm{cn}(\theta))$.
\end{itemize}
These form a site program with the gates $\mathbf0,\mathbf1$ and, for each of the $(H+1)(n_R+2n_P+n_A)$ pairs $(c,k)$ in (L5), at most $b$ negations and $b$ conjunctions for $e_{c,k}$ and $2T$ conjunctions $e_{c,k}\wedge\eta_k(i)$, all at offset $0$; and one ternary factor $(w_0,w_1,w_2)\mapsto[w_0=w_1]$ for each equality, constants being read from $\mathbf0,\mathbf1$. The numbers of gates and of factors are
\[
 n\le2+(H+1)|\mathcal K|(2b+2T),\qquad|C|=1+|Q|b+n_P+|Q||K^\sharp|+(H+1)d_0,
\]
and $n+|C|\le3+2(H+1)d_0+2(H+1)d_0+d_0+(H+1)d_0\le6u_{\mathfrak L}$, since $(H+1)|\mathcal K|4T\le2(H+1)d_0$ and $|Q|(1+2b+2T)\le(H+1)\pi(4T+1)\le2(H+1)d_0$. By Lemma~\ref{b2:lem:gates} (with $A=\emptyset$), the map $\mathrm{Loc}$ with value $1$ if (L1)--(L5) hold at every site and $0$ otherwise is a translated formula of size $\le6u_{\mathfrak L}$ over $\mathcal V_\emptyset$; with the parameters $\xi$ it is a single map of translated size $6u_{\mathfrak L}$ with $T$ parameters.

\emph{The formula.} Put
\[
 \Psi_{\mathcal G}'(\kappa\sqcup v\sqcup\omega\sqcup\mathrm{src}\sqcup\mathrm{tgt})=\Gamma_{\mathcal G}(\kappa\sqcup\omega)\,\Theta^\sharp(v|_{Q\times[b]}\sqcup\mathrm{src}\sqcup\mathrm{tgt})\,\mathrm{Loc}(\xi\sqcup v\sqcup\omega\sqcup\mathrm{src}\sqcup\mathrm{tgt}),
\]
and let $\Psi''_{\mathcal G}(\kappa\sqcup v)$ be the sum of $\Psi'_{\mathcal G}$ over $\omega,\mathrm{src},\mathrm{tgt}$. By Lemma~\ref{bx:lem:calc}(b), (c), (d), $(\Psi''_{\mathcal G})_{\mathcal G}$ has translated size $s_\Psi$ with $100\bar x(T+3)+T$ parameters over $\mathcal V_\emptyset$, where, by \eqref{b3:eq:card}, $c_\psi|Q|+|Q|+d_0\le u_{\mathfrak L}$ and $(T+1)^4\le2T^4$,
\begin{align*}
 s_\Psi&=(1+|\Omega|)+(2|Q|+n_R)|K^\sharp|+300\bar x(T+3)+c_\psi|Q|\bigl(|K^\sharp|+(T+1)^4\bigr)+6u_{\mathfrak L}\\
 &\le u_{\mathfrak L}\bigl(1+8T+4T+2T^4+6\bigr)+300\bar x(T+3)\le3\bar x/T+300\bar x(T+3)\le302\bar xT.
\end{align*}

\emph{Value.} Fix $\kappa,v$. If $\kappa\notin\mathcal G$, then $\Gamma_{\mathcal G}(\kappa\sqcup\omega)\ne0$ only for $\omega=F_{\mathcal G}(\kappa)=0$, for which (L1) fails at every site; so $\Psi''_{\mathcal G}(\kappa\sqcup v)=0=\Psi_{\mathcal G}(\kappa\sqcup v)$. Let $\kappa\in\mathcal G$, $\mathfrak p=\mathfrak p_\kappa$ (valid), and $\psi=\psi_{\kappa_{\mathfrak p}}$.

Only $\omega(g)=(1,\omega_g(\mathfrak p))$ contributes. Every ordinary node has a color and $H+1\le2^b$, so $\omega_g(\mathfrak p)(q,\cdot)|_{[b]}=\kappa_{\mathfrak p}(g,q)$ and $\mathrm{num}\,\kappa_{\mathfrak p}(o)=\mathrm{col}(o)<H+1$; by validity $|\{o:\mathrm{col}(o)=c\}|\le(\pi+1)2^T$; by the routing property $\psi$ is injective and $\psi(o)=(g,(c,q'))\Rightarrow\mathrm{col}(o)=c$.

If (L1) fails somewhere the term is $0$, and $[v=\mathbf v_{\mathfrak p}]=0$ as well. If (L1) holds everywhere, then $v|_{Q\times[b]}=\kappa_{\mathfrak p}$, so the hypotheses of Definition~\ref{bx:def:data}(1) hold and $\Theta^\sharp=[\mathrm{tgt}=\psi_*\mathrm{src}]$ (target digits at $(g,\theta)$ equal to the transfer, digit by digit); (L2) determines $\mathrm{src}$, namely $\mathrm{src}(o_1)(o_2,\cdot)=(1,\kappa_{\mathfrak p}(o),\mathrm{nm}(o))$; hence, by injectivity of $\psi$,
\[
 \mathrm{tgt}(g)(\theta,\cdot)=\bigl(1,\kappa_{\mathfrak p}(o),\mathrm{nm}(o)\bigr)\ \text{if}\ \psi(o)=(g,\theta),\qquad\mathrm{tgt}(g)(\theta,\cdot)=0\ \text{if}\ (g,\theta)\notin\psi(G_T\times Q).
\]
So exactly one $(\omega,\mathrm{src},\mathrm{tgt})$ remains, and $\Psi''_{\mathcal G}(\kappa\sqcup v)=1$ iff (L1)--(L5) hold for it. (L1) says $v|_{Q\times[b]}=\mathbf v_{\mathfrak p}|_{Q\times[b]}$ and $v|_{[n_P]}=\mathbf v_{\mathfrak p}|_{[n_P]}$.

For (L3)--(L5) compare with Definition~\ref{lr:def:BE}: the record $(g,k)$ of $\mathbf d^{\mathfrak p}_c$ has flags $(1,[k\in\mathsf J\times\mathsf W])$ and name $\mathrm{nm}(n)$ if $n=\nu_c(g,k)\ne\bot$, and zero otherwise, and the controls $u_{(g,c,a)}$.
\begin{itemize}
\item $k=(a,d)$: $\nu_c(g,k)=\nu((g,c,a),d)$; flags and name are $\omega_g(\mathfrak p)(c,a,d,\cdot)$: (L3).
\item $k=q'\in[\pi]$: $\nu_c(g,q')=o$ iff $\psi(o)=(g,(c,q'))$; the flags are $(\mathrm{tgt}((c,q'),\star),0)$, the name $\mathrm{tgt}((c,q'),\cdot)|_{[T]\sqcup[T]}$: (L4).
\item $k=r\in[n_R]$: $\nu_c(g,r)=o$ iff $\psi(o)=(g,r)$ and $\mathrm{col}(o)=\mathrm{num}\,\kappa_{\mathfrak p}(o)=c$, i.e.\ iff $e_{c,r}=1$, with name $\eta_r=\mathrm{nm}(o)$: (L5).
\item $k=\theta\in([n_P]\times\{0,1\})\sqcup[n_A]$: $\nu_c(g,\theta)=(g,\theta)$ iff $\mathrm{col}(g,\theta)=c$, i.e.\ iff $e_{c,\theta}=1$, with name $\mathrm{nm}(g,\theta)=(g,\mathrm{cn}(\theta))=\eta_\theta$: (L5).
\end{itemize}
Hence $\Psi''_{\mathcal G}(\kappa\sqcup v)=[v=\mathbf v_{\mathfrak p}]=\Psi_{\mathcal G}(\kappa\sqcup v)$ in all cases, and Lemma~\ref{bx:lem:calc}(a) gives the assertion.
\end{proof}

\begin{lemma}[Transposition]\label{b3:lem:tr}
The map $Z$ on arrays over $G_T$ with digits $\Lambda\sqcup\Lambda'$, $\Lambda'$ a copy of $\Lambda=G_{l+1}\times(Q\sqcup[n_A])$,
\[
 Z(z\sqcup w)=\bigl[\forall g\in G_T,\ (j,o)\in\Lambda:\ w(g)(j,o)=\hat z(g,o)(j)\bigr],
\]
has translated size $2+5(l+1)|\Lambda|$ with $l+1$ parameters over $\mathcal V_\emptyset$.
\end{lemma}
\begin{proof}
Let $e_0,\dots,e_l$ be the unit vectors of $G_{l+1}$ and, for $h\in G_T$ with $\varepsilon^{-1}(h)=(h',a)$, let $\varpi(h)=a\in\F^{l+1}$ (the parameters). Let $L_0(j,o)$ be the reference $(0,(j,o))$ to the digits of $z$. For $i=0,\dots,l$ and $(j,o)\in\Lambda$ let $L_{i+1}(j,o)$ be the register of width one given by Lemma~\ref{b2:lem:arith}(c) ($4$ gates) with $\rho=(0,\varpi_i)$ and
\[
 (e,e')=\bigl(L_i(j+e_i,o)^{+\varepsilon(0,e_i)},L_i(j,o)\bigr)\ \text{if}\ j_i=0,\qquad(e,e')=\bigl(L_i(j,o),L_i(j+e_i,o)^{+\varepsilon(0,e_i)}\bigr)\ \text{if}\ j_i=1 .
\]
Thus $L_{i+1}(j,o)(h)=L_i(j+e_i,o)(h+\varepsilon(0,e_i))$ if $\varpi_i(h)\ne j_i$, and $=L_i(j,o)(h)$ otherwise. With the $|\Lambda|$ factors $[w(j,o)=L_{l+1}(j,o)]$, Lemma~\ref{b2:lem:gates} gives a translated formula of size $\le2+4(l+1)|\Lambda|+|\Lambda|$ on the digits $\{\varpi_0,\dots,\varpi_l\}\sqcup\Lambda\sqcup\Lambda'$, whose value is $[\forall g,(j,o):\ w(g)(j,o)=L_{l+1}(j,o)(g)]$.

Fix $h'\in G_{T'}$, $o$, and put $M(a,j)=z(\varepsilon(h',a))(j,o)$ $(a,j\in G_{l+1})$. Let $\tau_i(a,j)=(a+(a_i+j_i)e_i,\,j+(a_i+j_i)e_i)$; it exchanges the $i$-th coordinates of $a$ and $j$. We show $L_i(j,o)(\varepsilon(h',a))=M(\tau_0\circ\dots\circ\tau_{i-1}(a,j))$ by induction on $i$. For $i=0$ this is the definition. Since $\varepsilon$ is additive, $\varepsilon(h',a)+\varepsilon(0,e_i)=\varepsilon(h',a+e_i)$, and $\varpi_i(\varepsilon(h',a))=a_i$; so
\[
 L_{i+1}(j,o)(\varepsilon(h',a))=\begin{cases}L_i(j+e_i,o)(\varepsilon(h',a+e_i))&(a_i\ne j_i)\\ L_i(j,o)(\varepsilon(h',a))&(a_i=j_i)\end{cases}\ =M\bigl(\tau_0\circ\dots\circ\tau_{i-1}(\tau_i(a,j))\bigr).
\]
The $\tau_i$ act on distinct coordinates, so $\tau_0\circ\dots\circ\tau_l(a,j)=(j,a)$ and $L_{l+1}(j,o)(\varepsilon(h',a))=z(\varepsilon(h',j))(a,o)=\hat z(\varepsilon(h',a),o)(j)$ by Definition~\ref{bx:def:enc}. As $(h',a)$ runs over $G_{T'}\times G_{l+1}$, $\varepsilon(h',a)$ runs over $G_T$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{bx:inp:translate}]
Let $\Gamma_0=[k_{\mathfrak L}]\sqcup([n_R]\sqcup[n_P]\sqcup[n_A])\times G_{l+1}$, so that $\Gamma=\F^{G_T\times\Gamma_0}$, and $\Sigma_c=Q\times G_l$ $(c\le B)$, so that $S=\F^{G_T\times\Sigma_c}$. We use arrays over $G_T$ with the digits
\[
 \mathsf D=\Lambda\sqcup\Lambda'\sqcup\Xi\sqcup\Gamma_0\sqcup\textstyle\bigsqcup_{c\le B}\Sigma_c,
\]
written $z\sqcup w\sqcup v\sqcup\gamma\sqcup(s_c)_{c\le B}$, with $\gamma_R(g,r)(j)=\gamma(g)(r,j)$ etc. and $\kappa_\gamma=\gamma|_{[k_{\mathfrak L}]}$. All maps below are composed with unary-coordinate maps $\F^{\mathsf D}\to\F^{\iota}$ reading the stated digits, which keeps sizes and parameters (Lemma~\ref{bx:lem:calc}(b)).
\begin{itemize}
\item[(1)] $Z(z\sqcup w)$: size $2+5(l+1)|\Lambda|$, $l+1$ parameters (Lemma~\ref{b3:lem:tr}).
\item[(2)] $\Psi_{\mathcal G}(\kappa_\gamma\sqcup v)$: size $302\bar xT$, $100\bar x(T+3)+T$ parameters (Lemma~\ref{b3:lem:ind}).
\item[(3)] $\mathrm{A}(v,\gamma,w)=\prod_g\prod_{r,j}[v(g)(r)=1\ \text{or}\ \gamma_P(g,r)(j)=0]\prod_{a,j}[\gamma_A(g,a)(j)=w(g)(j,a)]$: size $(n_P+n_A)2^{l+1}$, no parameters (Lemma~\ref{bx:lem:calc}(e), ternary factors).
\item[(4)] For $\sigma\in\{0,1\}$, $\Theta^{(\sigma)}=\Theta_{G_l}$ read on the digits: $(q,t)\mapsto v(q,t)$; $(q^{(1)},j)\mapsto w((\sigma,j),q)$; $(q^{(2)},j)\mapsto s_{\sigma B}(q,j)$; $(r^{(2)},j)\mapsto\gamma(r,(\sigma,j))$ $(r\in[n_R])$: size $c_\psi|Q|(2^l+(T+1)^4)$, no parameters.
\item[(5)] For $c\in[B]$, $\mathsf B_c$ read on the digits: $k\mapsto v(c,k)$ $(k\in\Delta_0')$; the words of $\Delta_0$ from $\gamma$; $(0,(q',j))\mapsto s_c((c,q'),j)$, $(1,(q',j))\mapsto s_{c+1}((c,q'),j)$ (the two arrays); $(0,(k,q',j))\mapsto s_c((\sigma_c(k),q'),j)$, $(1,(k,q',j))\mapsto s_{c+1}((\sigma_c(k),q'),j)$ (the states): size $s'$, $\alpha'$ parameters over $\mathcal V$.
\end{itemize}
Let $\Phi'_{\mathcal G}$ be the product of (1)--(5) and $\Phi_{\mathcal G}(z)$ the sum of $\Phi'_{\mathcal G}(z\sqcup w\sqcup v\sqcup\gamma\sqcup(s_c))$ over $w,v,\gamma,(s_c)_{c\le B}$.

\emph{Value.} Fix $z$. By (1) only $w(g)(j,o)=\hat z(g,o)(j)$ contributes; then $w(o_1)((\sigma,j),o_2)=z^{(\sigma)}(o_1,o_2,j)$ and $w(g)(j,a)=\hat z(g,a)(j)$. By (2) only $\kappa_\gamma\in\mathcal G$ and $v=\mathbf v_{\mathfrak p}$, $\mathfrak p=\mathfrak p_{\kappa_\gamma}$, contribute. For these,
\[
 v(g)(r)=[\mathrm{col}(g,(r,0))\ne\bot],
\]
so (3) equals $\mathrm{Aux}(\gamma,w_A)$ with $w_A=\hat z|_{G_T\times[n_A]}$.

As in the proof of Lemma~\ref{b3:lem:ind}, $v|_{Q\times[b]}=\kappa_{\mathfrak p}$ (definition of $\mathbf v_{\mathfrak p}$), $\mathrm{num}\,\kappa_{\mathfrak p}(o)=\mathrm{col}(o)<H+1$ and, by validity of $\mathfrak p$, $|\{o:\mathrm{col}(o)=c\}|\le(\pi+1)2^T$; so the hypotheses of Definition~\ref{bx:def:data}(1) hold, and (4) equals
\begin{multline*}
 \bigl[\forall g,j:\ s_{\sigma B}(g,\cdot,j)=(\psi_{\kappa_{\mathfrak p}})_*z^{(\sigma)}(\cdot,j)|_{G_T\times Q},\ \gamma_R(g,r)(\sigma,j)=(\psi_{\kappa_{\mathfrak p}})_*z^{(\sigma)}(\cdot,j)(g,r)\bigr]\\=\mathrm{End}_\sigma\bigl(\gamma,z^{(\sigma)},s_{\sigma B}\bigr).
\end{multline*}
With $(o_c,t_c)=e_c(s_c)$ and $(o'_c,t'_c)=e_c(s_{c+1})$, the array read in (5) is $\mathbf d^{\mathfrak p}_c(\gamma,o_c,o'_c)\sqcup t_c\sqcup t'_c$ (controls, flags and names by $v=\mathbf v_{\mathfrak p}$, words from $\gamma$, arrays $o_c,o'_c$), so (5) equals $C''_c(\mathbf d^{\mathfrak p}_c(\gamma,o_c,o'_c),t_c,t'_c)$. Therefore
\begin{multline*}
 \Phi_{\mathcal G}(z)=\sum_{\gamma}\ \sum_{s_0,\dots,s_B}[\kappa_\gamma\in\mathcal G]\,\mathrm{Aux}(\gamma,w_A)\,\mathrm{End}_0(\gamma,z^{(0)},s_0)\,\mathrm{End}_1(\gamma,z^{(1)},s_B)\\
 \times\prod_{c<B}C''_c\bigl(\mathbf d^{\mathfrak p_{\kappa_\gamma}}_c(\gamma,o_c,o'_c),t_c,t'_c\bigr),
\end{multline*}
which is $\mathcal M_{\mathcal G}(C'')(z^{(0)},z^{(1)})$ by Definitions~\ref{od:def:chain} and~\ref{lr:def:BE}.

\emph{Size.} By Lemma~\ref{bx:lem:calc}(b), (c), (d) and the remark at the beginning of this paragraph, $(\Phi_{\mathcal G})_{\mathcal G}$ has translated size
\begin{multline*}
 s_\Phi=|\Lambda'|+|\Xi|+|\Gamma_0|+(H+2)|Q|2^l+\bigl(2+5(l+1)|\Lambda|\bigr)+302\bar xT\\
 +(n_P+n_A)2^{l+1}+2c_\psi|Q|\bigl(2^l+(T+1)^4\bigr)+(H+1)s'
\end{multline*}
with $(l+1)+100\bar x(T+3)+T+(H+1)\alpha'\le3\bar xT^2+(H+1)\alpha'$ parameters over $\mathcal V$ ($l+1\le T$, $\bar x\ge1$, $T\ge10^8$). With $|\Lambda|=|\Lambda'|=2^{l+1}(|Q|+n_A)$, $|\Gamma_0|=k_{\mathfrak L}+K_n2^{l+1}$, $n_A\le K_n$ and \eqref{b3:eq:card}, the terms containing $2^l$ are at most
\[
 2^l\bigl((10l+14+H+2c_\psi)|Q|+(10l+16)K_n\bigr)\le10^42^l\bigl((c_\psi+l+H+2)|Q|+(l+2)K_n\bigr),
\]
and the others are at most $3(H+1)d_0+k_{\mathfrak L}+2+302\bar xT+4c_\psi|Q|T^4\le7u_{\mathfrak L}T^4+302\bar xT\le303\bar xT\le20\bar xT^4$. Lemma~\ref{bx:lem:calc}(a) gives the assertion.
\end{proof}

\paragraph{Encoded pairs and the diagonal formula}
\begin{lemma}\label{bx:lem:enc}
Let $\delta:G_T\to\F^{G_{l+1}\times[n_A]}$, $\xi^0,\xi^1\in S$ and $z=z_\delta(\xi^0,\xi^1)$. Then
\begin{itemize}
\item[(a)] $z^{(\sigma)}=\xi^\sigma$ $(\sigma\in\F)$ and $\hat z(g,a)=\hat\delta(g,a)$ $(g\in G_T,a\in[n_A])$;
\item[(b)] $z(g)(j,q)=z(g+\varepsilon(0,e_0))(j,q)$ for all $g\in G_T$, $j\in G_{l+1}$, $q\in Q$ $\iff$ $\xi^0=\xi^1$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $\varepsilon^{-1}(g)=(g',g'')$ and $j\in G_{l+1}$; then $\varepsilon^{-1}(\varepsilon(g',j))=(g',j)$, so by Definition~\ref{bx:def:enc}
\begin{align*}
 \hat z(g,q)(j)&=z(\varepsilon(g',j))(g'',q)=\xi^{j_0}\bigl(\varepsilon(g',g''),q,j_{\ge1}\bigr)=\xi^{j_0}(g,q,j_{\ge1}),\\
 \hat z(g,a)(j)&=\delta(\varepsilon(g',j))(g'',a)=\hat\delta(g,a)(j).
\end{align*}
(b) $\varepsilon$ is additive, so
\[
 \begin{gathered}
 \varepsilon^{-1}(g+\varepsilon(0,e_0))=(g',g''+e_0),\\
 (g''+e_0)_0=1-g''_0,\qquad (g''+e_0)_{\ge1}=g''_{\ge1}.
 \end{gathered}
\]
Hence the identity at $(g,j,q)$ reads $\xi^{g''_0}(\varepsilon(g',j),q,g''_{\ge1})=\xi^{1-g''_0}(\varepsilon(g',j),q,g''_{\ge1})$. As $(g',j)$ runs over $G_{T'}\times G_{l+1}$, $\varepsilon(g',j)$ runs over $G_T$, and $g''_{\ge1}$ runs over $G_l$; so the identities for all $(g,j,q)$ are equivalent to $\xi^0=\xi^1$.
\end{proof}

\begin{lemma}[Diagonal formula]\label{bx:lem:diag}
Let $I$ be a set, $s',\alpha',h_0,\bar y\in\N$, and $\Psi_\lambda:(\F^\Lambda)^{G_T}\to\Z$ $(\lambda\in I)$ such that $(\Psi_\lambda)$ has translated size $s'$ with $\alpha'$ parameters over $\mathcal V_\emptyset$, $\alpha'\le2^{l+1}n_A$ and $10(h_0+|\Lambda|+s')+T+1\le\bar y$. Then there is a translated formula $U$ of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays such that for every $\lambda$ there is $\delta$ with
\[
 U\bigl(z_\delta(\xi^0,\xi^1)\bigr)=2^{h_02^T}[\xi^0=\xi^1]+\Psi_\lambda\bigl(z_\delta(\xi^0,\xi^1)\bigr)\qquad(\xi^0,\xi^1\in S).
\]
\end{lemma}
\begin{proof}
Let $\Theta$ on digits $\beta\sqcup\Lambda$, $|\beta|\le\alpha'$, and $d_\lambda:G_T\to\F^\beta$ give the translated size of $(\Psi_\lambda)$: $\Theta(d_\lambda\sqcup x)=\Psi_\lambda(x)$. Since $|\beta|\le|G_{l+1}\times[n_A]|$, fix an injection $\mathrm{em}:\beta\hookrightarrow G_{l+1}\times[n_A]$, and define $\phi:\F^\Lambda\to\F^{\beta\sqcup\Lambda}$ by $\phi(y)_\varsigma=y_{\mathrm{em}(\varsigma)}$ $(\varsigma\in\beta)$ and $\phi(y)_\varpi=y_\varpi$ $(\varpi\in\Lambda)$; it has unary coordinates. Put
\[
 U(z)=2^{h_02^T}\bigl[\forall g\in G_T,\ (j,q)\in G_{l+1}\times Q:\ z(g)(j,q)=z(g+\varepsilon(0,e_0))(j,q)\bigr]+\Theta\bigl(g\mapsto\phi(z(g))\bigr).
\]
By Lemma~\ref{bx:lem:calc}(f), (d), the first summand has size $\le h_0+|G_{l+1}\times Q|\le h_0+|\Lambda|$; by (b) the second has size $\le s'$; by (g), (a), $U$ has size $\le10(h_0+|\Lambda|+s')+T+1\le\bar y$. Given $\lambda$, let $\delta(g)(\mathrm{em}(\varsigma))=d_\lambda(g)(\varsigma)$ and $\delta(g)=0$ off the image of $\mathrm{em}$.

For $z=z_\delta(\xi^0,\xi^1)$, Definition~\ref{bx:def:enc} gives $\phi(z(g))=d_\lambda(g)\sqcup z(g)$, so the second summand is $\Theta(d_\lambda\sqcup z)=\Psi_\lambda(z)$, and the first is $2^{h_02^T}[\xi^0=\xi^1]$ by Lemma~\ref{bx:lem:enc}(b).
\end{proof}

\paragraph{Enlarging the state set of a box}
\begin{lemma}\label{bx:lem:pad}
Let $\mathfrak F$ be a truncation datum, $\mathcal V$ a table family, $p$ a box tuple, $h,i\in\N$, $f:(\F^\iota)^{G_T}\to\mathcal R$ with $\mathrm{Box}_{h,i}(p,f)$, and $S'$ a finite set with $a_p\le|S'|$. Then there is $\mathsf B:(\F^{\iota\sqcup\{0,1\}\times S'})^{G_T}\to\mathcal R$ of translated size $s_p+|S'|$ with $\alpha_p$ parameters over $\mathcal V$, with $|\mathsf B(x)|_D\le2^{m_p2^T}$ and $\mathsf B(x)\in\mathcal R_{<i+k_p}$ for all $x$, such that for every $c$ with $c+m_p2^T+s\le h$, at height $h$,
\[
 (z,u,u')\mapsto f(z)[u=u']\ \Longrightarrow_{i,k_p,c}\ (z,u,u')\mapsto\mathsf B(z\sqcup u\sqcup u')\qquad(u,u'\in(\F^{S'})^{G_T}).
\]
\end{lemma}
\begin{proof}
Let $S_0$, $\mathsf B_0$ be as in Definition~\ref{od:def:box}, $|S_0|\le a_p\le|S'|$; fix an injection $\mathrm{em}:S_0\hookrightarrow S'$ and let $R=S'\smallsetminus\mathrm{em}(S_0)$. Put
\[
 \mathsf B(x)=\mathsf B_0\bigl(g\mapsto x(g)\circ\rho\bigr)\cdot\bigl[\forall g\in G_T,\ \varsigma\in R:\ x(g)(0,\varsigma)=x(g)(1,\varsigma)\bigr],
\]
with $\rho=\mathrm{id}_\iota\sqcup(\mathrm{id}_{\{0,1\}}\times\mathrm{em})$. By Lemma~\ref{bx:lem:calc}(b), (f), (c), (a), $\mathsf B$ has translated size $s_p+|R|\le s_p+|S'|$ with $\alpha_p$ parameters. The second factor is $0$ or $1$, so the bounds on $|\mathsf B(x)|_D$ and the range follow from those of $\mathsf B_0$ (Lemma~\ref{od:lem:norm}(a)).

For $u\in(\F^{S'})^{G_T}$ write $u_0=u\circ\mathrm{em}$ and $u_R=u|_R$; then $u\mapsto(u_R,u_0)$ is a bijection $(\F^{S'})^{G_T}\to(\F^R)^{G_T}\times(\F^{S_0})^{G_T}$, and
\[
 f(z)[u=u']=[u_R=u'_R]\,f(z)[u_0=u'_0],\qquad\mathsf B(z\sqcup u\sqcup u')=[u_R=u'_R]\,\mathsf B_0(z\sqcup u_0\sqcup u'_0).
\]
Let $c+m_p2^T+s\le h$. By Definition~\ref{od:def:box}, $(z,u_0,u'_0)\mapsto f(z)[u_0=u'_0]\Longrightarrow_{i,k_p,c}\mathsf B_0(z\sqcup u_0\sqcup u'_0)$. Lemma~\ref{lr:lem:transfer}(a) with $T'=(\F^R)^{G_T}$, $A=\{\ast\}$, $M(z,u_R,u'_R,\ast)=[u_R=u'_R]$, $m=0$, $\lambda(z,\cdot)=z$, followed by Lemma~\ref{lr:lem:transfer}(b) with the above bijection, gives the assertion.
\end{proof}

\paragraph{Proof of Proposition~\ref{bx:prop:formula}}
\begin{proof}[Proof of Proposition~\ref{bx:prop:formula}]
Let $I$ be the set of families of plans of graph size $\bar x$ and, for $\mathcal G\in I$, $\Phi_{\mathcal G}(z)=\mathcal M_{\mathcal G}(C'')(z^{(0)},z^{(1)})$ with $w_A=\hat z|_{G_T\times[n_A]}$. The hypotheses of Proposition~\ref{bx:inp:translate} are contained in \eqref{bx:eq:d2}, \eqref{bx:eq:d3}; with $s'=s_p+H\pi2^l$, $\alpha'=\alpha_p$ and \eqref{bx:eq:d4}, Lemma~\ref{bx:lem:calc}(a) gives: $(\Phi_{\mathcal G})_{\mathcal G\in I}$ has translated size $\bar s$ with $\alpha_1=3\bar xT^2+(H+1)\alpha_p$ parameters over $\mathcal V$.

By \eqref{bx:eq:d2a} and Proposition~\ref{bx:inp:tables}, it has translated size $s_1=10^5(\bar s+2^b)(b+1)^3$ with $\alpha_1$ parameters over $\mathcal V_{r,b,D}$. By \eqref{bx:eq:d1a}, \eqref{bx:eq:d1}, $r\ge1$, $H_0=h=h_02^T+1=H_{r-1}$ and $H_j<2^\omega$; by \eqref{bx:eq:d5}, $(s_1+1)2^{b+T}+D<2^\omega$; and $D\le2^b$ by \eqref{bx:eq:d2a}.

Proposition~\ref{bx:inp:prog} gives $\Psi_{\mathcal G}:(\F^\Lambda)^{G_T}\to\Z$ with $\Psi_{\mathcal G}(z)=2^h\mathcal T_r(X_0^h\Phi_{\mathcal G}(z))$, of translated size $s_2=10^5(s_1(b+1)+r(T+r+1)(\omega+r+1)+h_0)$ with $\alpha_1+T\le2^{l+1}n_A$ parameters \eqref{bx:eq:d7a} over $\mathcal V_\emptyset$. Put $X=10^5(\bar s+2^b)(b+1)^4$ and $Y=r(T+r+1)(\omega+r+1)$; then $s_1(b+1)=X$ and, as $T\ge1$,
\begin{align*}
 10(h_0+|\Lambda|+s_2)+T+1&\le10^6X+10^6Y+(10^6+10)h_0+10|\Lambda|+2T\\&\le10^7\bigl(X+Y+h_0+|\Lambda|+T\bigr)\le\bar y
\end{align*}
by \eqref{bx:eq:d6}. Lemma~\ref{bx:lem:diag} gives $U$ of size $\le\bar y$ over $\mathcal V_\emptyset$ such that for each $\mathcal G\in I$ there is $\delta$ with $U(z)=2^{h_02^T}[\xi^0=\xi^1]+\Psi_{\mathcal G}(z)$ for $z=z_\delta(\xi^0,\xi^1)$. For such $z$, Lemma~\ref{bx:lem:enc}(a) gives $z^{(0)}=\xi^0$, $z^{(1)}=\xi^1$, $\hat z|_{G_T\times[n_A]}=\hat\delta$, hence $\Phi_{\mathcal G}(z)=\mathcal M_{\mathcal G}(C'')(\xi^0,\xi^1)$ with $w_A=\hat\delta$.

Finally, for $N\in\Z$ the element $X_0^hN$ has the single exponent $he_0$ with $0<S_0(he_0)=h\le H_0$, so $\mathcal T_1(X_0^hN)=N2^{-h}$ (Definition~\ref{od:def:laurent}(4)). As $U(z)\in\Z$ and $h=h_02^T+1$,
\[
 \mathcal T_1\bigl(X_0^hU(z)\bigr)=2^{-h}\bigl(2^{h_02^T}[\xi^0=\xi^1]+2^h\mathcal T_r(X_0^h\Phi_{\mathcal G}(z))\bigr)=\tfrac12[\xi^0=\xi^1]+\mathcal T_r\bigl(X_0^h\mathcal M_{\mathcal G}(C'')(\xi^0,\xi^1)\bigr).\qedhere
\]
\end{proof}

\paragraph{Proof of Theorem~\ref{bx:thm:box}}
\begin{proof}[Proof of Theorem~\ref{bx:thm:box}]
Assume (i) and (ii). Put $i_\star=1+k_\circ+(H+1)k_1$, so that $r=i_\star+1+(H+1)k_p$ and $H_{i_\star}=h$ by \eqref{bx:eq:d1}; let $N=|S|=2^n$ with $n=|Q|2^l2^T$ (Lemma~\ref{lr:lem:sizes}).

\emph{Terminal cells.} For $j\in[B]$ put $i'_j=i_\star+1+jk_p$; then $i'_j\ge2+k_\circ+(H+1)k_1$ and $i'_j+k_p\le r$, so $\mathrm{Box}_{h,i'_j}(p,M_j)$ by (ii). By \eqref{bx:eq:d3} and Lemma~\ref{bx:lem:pad} with $S'=[H]\times[\pi]\times G_l$ (so $(\F^{S'})^{G_T}=T_\circ$) there is $\mathsf B_j$ of translated size $s_p+H\pi2^l$ with $\alpha_p$ parameters over $\mathcal V$, with $|\mathsf B_j|_D\le2^{m_p2^T}$, values in $\mathcal R_{<i'_j+k_p}$, and $M_j(\mathbf d)[t=t']\Longrightarrow_{i'_j,k_p,c'}\mathsf B_j(\mathbf d\sqcup t\sqcup t')$ whenever $c'+m_p2^T+s\le h$.

Let
\[
 \begin{gathered}
 C''_j(\mathbf d,t,t')=\mathsf B_j(\mathbf d\sqcup t\sqcup t'),\\
 C'_j(\mathbf d,t,t')=M_j(\mathbf d)[t=t'],\\
 C_j(\mathbf d,t,t')=B_E(\mathbf d)[t=t'].
 \end{gathered}
\]

\emph{The identity at the ends.} Let $U$ be given by Proposition~\ref{bx:prop:formula} for these $\mathsf B_j$, let $\mathcal G$ be given by (i) for $f=U$, and let $\delta$ be given by Proposition~\ref{bx:prop:formula} for $\mathcal G$; all plan chains below are taken with $w_A=\hat\delta$. Fix $\xi^0,\xi^1\in S$ and put $L(z)=[z=z_\delta(\xi^0,\xi^1)]X_0^h$.

Then $L(z)\in\mathcal R_{<1}$ and $\sum_z|L(z)|_D=2^{h/D}\le2^{\lfloor h/D\rfloor+1}\le2^{c_1}$ by Lemma~\ref{od:lem:norm}(c) and \eqref{bx:eq:d7a}. With $w=\hat z$ for $z=z_\delta(\xi^0,\xi^1)$, Lemma~\ref{bx:lem:enc}(a) gives $w(g,q)(0,j)=\xi^0(g,q,j)$, $w(g,q)(1,j)=\xi^1(g,q,j)$ and $w|_{G_T\times[n_A]}=\hat\delta$, so Proposition~\ref{lr:inp:split} (routing, $H+1\le2^{b_{\mathfrak L}}$) gives
\[
 \sum_{\kappa\in\mathcal G}V_{\mathfrak p_\kappa}(E,\hat z)=\mathcal M_{\mathcal G}(C)(\xi^0,\xi^1).
\]
Thus \eqref{bx:eq:conv} and \eqref{bx:eq:formula} give, with
\begin{align*}
 A_1&=\mathcal T_{1+k_\circ}\bigl(X_0^h\mathcal M_{\mathcal G}(C)\bigr),&A_2&=\mathcal T_{i_\star}\bigl(X_0^h\mathcal M_{\mathcal G}(C')\bigr),\\
 A_3&=\mathcal T_{i_\star+1}\bigl(X_0^h\mathcal M_{\mathcal G}(C')\bigr),&A_4&=\mathcal T_r\bigl(X_0^h\mathcal M_{\mathcal G}(C'')\bigr),
\end{align*}
the relation $\tfrac12I+A_4\equiv_{2k_\circ2^{-s}}A_1$ on $S\times S$.

\emph{Bounds.} By Lemma~\ref{lr:lem:sizes} and \eqref{bx:eq:d7}, $|\Gamma|=2^{(k_{\mathfrak L}+K_n2^{l+1})2^T}\le2^g$ and $|S|=2^n\le2^g$. By Lemma~\ref{lr:lem:BE}, $B_E(\mathbf d)\in\mathcal R_{<1+k_\circ}$ and $|B_E(\mathbf d)|_D\le2^{|\mathsf J|(|\mathsf W|2^{l+1}+m_E)2^T}\le2^{m_1}$ by \eqref{bx:eq:d8a}.

Further $|M_j|_D\le2^{m2^T}\le2^{m_3}$, $|\mathsf B_j|_D\le2^{m_p2^T}\le2^{m_3}$ and $\lfloor h/D\rfloor+1\le m_3\le m_1$ by \eqref{bx:eq:d8}, \eqref{bx:eq:d8a}; indicators have norm $\le1$. By \eqref{bx:eq:d9}, $c'':=(H+3)(g+m_3)$ satisfies $c''+m_3+s\le h$, hence $c''+m_p2^T+s\le h$.

\emph{First passage.} By (ii) and Lemma~\ref{lr:lem:transfer}(d), $C_j\Longrightarrow_{i_j,k_1,c}C'_j$ on the state set $T_\circ$, where $i_j=(1+k_\circ)+jk_1$. Corollary~\ref{lr:cor:planchain} with $i=1+k_\circ\ge1$, $k=k_1$, $m=m_1$, $c'=c\ge(H+3)(g+m_1)$ \eqref{bx:eq:d8a} and $r\ge i_\star$ gives $A_1\leadsto_{(H+1)k_1,\rho_1}A_2$ at $(s,h)$, with $\rho_1=(H+1)k_1\rho(h,r)|\Gamma|N/2^\Delta$.

\emph{Middle step.} The cells $C'_j$ take values in $\mathcal R_{<i_\star}$ with norm $\le2^{m_3}$, the left end array $X_0^hP$ takes values in $\mathcal R_{<1}$ with norm $\le2^{\lfloor h/D\rfloor+1}\le2^{m_3}$, and $|\Gamma|,|S|\le2^g$. As $(H+3)(g+m_3)+s\le h=H_{i_\star}$ \eqref{bx:eq:d9}, Lemma~\ref{lr:lem:chainnorm}, with $i=i_\star$, $m=m_3$ and the cells $C'_j$, gives $A_2\equiv_{2^{-s}}A_3$.

\emph{Second passage.} Corollary~\ref{lr:cor:planchain} with $i=i_\star+1$, $k=k_p$, $m=m_3$, $c'=c''$, the cells $C'_j$ (values in $\mathcal R_{<i_\star}\subseteq\mathcal R_{<i_\star+1}$) and $C''_j$ (values in $\mathcal R_{<(i_\star+1)+(j+1)k_p}$), the comparisons $C'_j\Longrightarrow_{(i_\star+1)+jk_p,k_p,c''}C''_j$ and $r=i_\star+1+(H+1)k_p$ gives $A_3\leadsto_{(H+1)k_p,\rho_2}A_4$, $\rho_2=(H+1)k_p\rho(h,r)|\Gamma|N/2^\Delta$.

\emph{Contradiction.} We have $k_\circ+(H+1)k_1+1+(H+1)k_p=r-1\le r$ and, with $R=4r(2Dh+1)^r|\Gamma|$ and $\rho(h,r)=2(2Dh+1)^r$,
\[
 \rho_1+\rho_2=\frac{(H+1)(k_1+k_p)\,2(2Dh+1)^r|\Gamma|N}{2^\Delta}\le\frac{2r\cdot2(2Dh+1)^r|\Gamma|N}{2^\Delta}=\frac{RN}{2^\Delta} .
\]
By Proposition~\ref{lr:prop:end} with $X=S$, the inequalities $64r2^n\le2^s$ and $R(h+r+n+9)<2^\Delta$ do not both hold. But they are \eqref{bx:eq:d9} and \eqref{bx:eq:d10}, as $|\Gamma|=2^{(k_{\mathfrak L}+K_n2^{l+1})2^T}$. This contradiction proves the theorem.
\end{proof}

\section{Selectors and Laurent representations}\label{nf:heading280}
\sectionopening{In this section, we construct the selectors that transport the variables and express the two diagonal identities by Laurent polynomials. We begin in \S\ref{lp:sss:route} with selector representations, the conversion and the translated injection.}

\subsection{Selector representations, the conversion and the translated injection}\label{lp:sss:route}
We supply the two hypotheses on the layout and on the plan family which enter the box contradiction of \S\ref{bx:sss:box}: the conversion identity \eqref{bx:eq:conv}, i.e.\ hypothesis~(i) of Theorem~\ref{bx:thm:box}, and the existence of routing layouts with transfer formulas (Definition~\ref{bx:def:data}(1)). We use the notation of \S\ref{od:sss:defs} and the layouts, plans and families of plans of Definitions~\ref{lr:def:layout}, \ref{lr:def:plan}.

The main statements are collected first: selector representations (Definitions~\ref{lp:def:addr}, \ref{lp:def:rep}), the conversion (Proposition~\ref{lp:prop:conv}, Corollary~\ref{lp:cor:conv}), the reindexing of addresses (Proposition~\ref{lp:inp:reindex}) and the translated injection with prescribed colors (Proposition~\ref{lp:inp:route}, Corollary~\ref{lp:cor:route}).

We then prove the transport of the comparison to input arrays (Lemma~\ref{lp:lem:single}), the numerical consequences of the hypotheses (Lemma~\ref{lp:lem:num}), two plain formulas (Lemmas~\ref{lp:lem:mult}, \ref{lp:lem:good}) and Proposition~\ref{lp:prop:conv} from Proposition~\ref{lp:inp:reindex}, Proposition~\ref{lp:inp:reindex} (\S\ref{lp:par:reindex}), and Proposition~\ref{lp:inp:route} (\S\ref{r3:par:route}).

The record lemmas used in the last two proofs (Lemmas~\ref{p2:lem:sortrec}--\ref{p2:lem:deliver}) are proved in the last paragraph of \S\ref{pk:sss:select}, using only Lemmas~\ref{b2:lem:sortnet}, \ref{b2:lem:arith} and~\ref{b2:lem:lookup}. In \cite{abcQ} this is \S38.1 (equation (396) there), \S38.5 and \S39.1 (equation (404) there and the specialization to the chain).

\paragraph{Statements}
Throughout, $\mathfrak L$ is a layout with the notation of Definition~\ref{lr:def:layout}; its selector length and color length are written $k_{\mathfrak L}$ and $b_{\mathfrak L}$ (as in \S\ref{bx:sss:box}), $Q=[B]\times[\pi]$, and $\mathsf F=G_T\times[B]\times\mathsf J$ is the set of factor places, $|\mathsf F|=2^TB|\mathsf J|$. The \emph{input nodes} are $\mathcal N_{\rm in}=G_T\times(Q\sqcup[n_A])$, the \emph{inputs} are $I_{\mathfrak L}=\Lambda\times G_{T'}$ with $\Lambda=G_{l+1}\times(Q\sqcup[n_A])$, and
\[
 \nu_{\mathfrak L}:I_{\mathfrak L}\to\mathcal N_{\rm in},\qquad\nu_{\mathfrak L}\bigl((j,\theta),g'\bigr)=\bigl(\varepsilon(g',j),\theta\bigr),
\]
a bijection. For an input array $z:G_T\to\F^\Lambda$ let $w_z:I_{\mathfrak L}\to\F^{G_{l+1}}$, $w_z(o)=\hat z(\nu_{\mathfrak L}(o))$ (Definition~\ref{bx:def:enc}); explicitly $w_z((j,\theta),g')(j'')=z(\varepsilon(g',j''))(j,\theta)$. For $f:(\F^\Lambda)^{G_T}\to\mathcal R$ the \emph{transported map} is $\tilde f:(\F^{G_{l+1}})^{I_{\mathfrak L}}\to\mathcal R$,
\[
 \tilde f(w)=f\Bigl(g\mapsto\bigl((j,\theta)\mapsto w\bigl((j,\theta),g'\bigr)(g'')\bigr)\Bigr),\qquad(g',g'')=\varepsilon^{-1}(g).
\]
The \emph{input code} of $\mathfrak L$ is $\iota_{\mathfrak L}:I_{\mathfrak L}\sqcup\{\bot\}\to\F^{\{\mathrm{pr},\mathrm{or}\}\sqcup[T]\sqcup[T]}$, $\iota_{\mathfrak L}(\bot)=0$ and $\iota_{\mathfrak L}(o)=\bigl(1,[\nu_{\mathfrak L}(o)\in G_T\times Q],\mathrm{nm}(\nu_{\mathfrak L}(o))\bigr)$; it is injective since $\nu_{\mathfrak L}$ and $\mathrm{nm}$ are.

For a finite set $R$, a \emph{tag map} is $\tau:R\to(\N\times\{0,1\})\sqcup\{\bot\}$. For $\xi\in\F^R$ and $\lambda\in\N\times\{0,1\}$ put $n_\lambda(\xi)=|\{r\in R:\tau(r)=\lambda,\ \xi_r=1\}|$; $\xi$ is \emph{$\sigma$-admissible} if $n_\lambda(\xi)\le\sigma$ for all $\lambda$.

\begin{definition}[Addresses]\label{lp:def:addr}
Let $\mathsf U,\mathsf W,\mathcal J,I,P_0$ be finite sets (control digits, positions of a factor, factors, inputs, pairs), $l'\in\N$, and $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l'})}\to\mathcal R$. An \emph{address system} is $(c,t)$ with $c:\mathcal J\to\F^{\mathsf U}$ and $t:\mathcal J\times\mathsf W\to I\sqcup(P_0\times\{0,1\})\sqcup\{\bot\}$.

A position $(j,d)$ is a \emph{pair position} if $t(j,d)\in P_0\times\{0,1\}$; a pair $p$ is \emph{used} if $t(j,d)=(p,\beta)$ for some $(j,d)$ and $\beta$.
\begin{enumerate}
\item $(c,t)$ \emph{represents} $v:(\F^{G_{l'}})^I\to\mathcal R$ \emph{through} $E$ if (a) for every $o\in I$ there is exactly one position $(j,d)$ with $t(j,d)=o$; (b) for every used pair $p$ and every $\beta\in\{0,1\}$ there is exactly one position $(j,d)$ with $t(j,d)=(p,\beta)$; (c) for all $x\in(\F^{G_{l'}})^I$,
\[
 v(x)=\sum_{y:P_0\to\F^{G_{l'}}}\bigl[\,y(p)=0\ \text{for every unused }p\,\bigr]\prod_{j\in\mathcal J}E\bigl(c_j,(\mathrm{wd}_{j,d})_{d\in\mathsf W}\bigr),
\]
where $\mathrm{wd}_{j,d}=0$, $x(o)$, $y(p)$ according as $t(j,d)=\bot$, $o$, $(p,\beta)$.
\item For injections $\iota_I:I\sqcup\{\bot\}\to\F^{C_I}$ and $\iota_P:P_0\sqcup\{\bot\}\to\F^{C_P}$ with $\iota_I(\bot)=0$, $\iota_P(\bot)=0$ (the \emph{codes}), the \emph{address array} of $(c,t)$ is the map on $\mathcal J\times\bigl(\mathsf U\sqcup\mathsf W\times(C_I\sqcup C_P\sqcup\{\mathrm{e}\})\bigr)$ with the entries $c_j(a)$ at $(j,a)$, and at $(j,(d,\cdot))$ the digits of $\iota_I(o)$ if $t(j,d)=o\in I$ (of $\iota_I(\bot)$ otherwise), of $\iota_P(p)$ if $t(j,d)=(p,\beta)$ (of $\iota_P(\bot)$ otherwise), and $[t(j,d)\in P_0\times\{1\}]$ at $\mathrm{e}$.
\end{enumerate}
\end{definition}

A \emph{comparison datum} is a tuple $P=(\mathfrak F,h_P,i_0,Q_\ast,c_P,\sigma)$, where $\mathfrak F=(H_\bullet,D,s,\Delta)$ is a truncation datum and $h_P$, $i_0$, $Q_\ast$, $c_P$, $\sigma\in\N$.

\begin{definition}[Selector representations]\label{lp:def:rep}
Let $P$ be a comparison datum, $X$ a finite set and $k\in\N$. For $f:X\to\mathcal R$, a finite set $R$, a tag map $\tau$ on $R$ and $V:\F^R\times X\to\mathcal R$, we say that $(R,\tau,V)$ is a \emph{comparison with selectors of $k$ steps} for $f$ if $\tau(r)\in[i_0,i_0+k)\times\{0,1\}$ whenever $\tau(r)\ne\bot$, and for every finite set $Q'$ with $|Q'|\le Q_\ast$ and every $L:X^{Q'}\to\mathcal R_{<i_0}$ with $\sum_x|L(x)|_D\le2^{c_P}$,
\begin{equation}\label{lp:eq:tensor}
 \mathcal T_{i_0}\Bigl(\sum_{x}L(x)\prod_{q\in Q'}f(x_q)\Bigr)\equiv_{2k2^{-s}}\mathcal T_{i_0+k}\Bigl(\sum_xL(x)\sum_{\substack{(\xi_q)\in(\F^R)^{Q'}\\ \forall\lambda:\ \sum_qn_\lambda(\xi_q)\le\sigma}}\ \prod_{q\in Q'}V(\xi_q,x_q)\Bigr).
\end{equation}
Let further $I$ be a finite set, $l'\in\N$, $X=(\F^{G_{l'}})^I$, $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l'})}\to\mathcal R$, and $\sigma_1,n_R,M_\ast,G_\ast,q_0,u\in\N$, $F_0,F_1\in\N$. A \emph{selector representation} of $f$ with parameters $(P,k,\sigma_1,n_R,M_\ast,G_\ast,q_0,u,F_0,F_1)$ through $E$ consists of finite sets $R,P_0$, a tag map $\tau$ on $R$ and $V$ such that $(R,\tau,V)$ is a comparison with selectors of $k$ steps for $f$, $|R|\le n_R$, $|P_0|\le n_R$, and the following holds for every $e\in\{0,1\}$, all finite sets $\mathcal J,C_I,C_P$ with $F_e\le|\mathcal J|$, all codes $\iota_I,\iota_P$ as in Definition~\ref{lp:def:addr}(2) and all $N,q,\sigma'\in\N$ with
\[
 |\mathcal J|u\le N,\qquad q_0+|C_I|+|C_P|+\sigma'\le q,\qquad 2N\le2^{\sigma'},\qquad q_0\le2^{\sigma'} :
\]
there are address systems $(c_\xi,t_\xi)$ $(\xi\in\F^R)$ for $(\mathsf U,\mathsf W,\mathcal J,I,P_0)$ such that the map sending $\xi$ to the address array of $(c_\xi,t_\xi)$ has graph size $\le Nq^{1020}$ (Definition~\ref{od:def:size}(4)), $G_\ast\cdot|\{\text{pair positions of }t_\xi\}|\le M_\ast$ for every $\sigma_1$-admissible $\xi$, and $(c_\xi,t_\xi)$ represents $V(\xi,\cdot)$ through $E$ for every $\xi$ which is $\sigma_1$-admissible or if $e=1$.
\end{definition}

For a layout put
\begin{equation}\label{lp:eq:A}
 A_{\mathfrak L}(k,u)=k_{\mathfrak L}+k+n_P+n_A+B\bigl(\pi+|\mathsf J|(u+|\mathsf U|+|\mathsf W|)+1\bigr).
\end{equation}

\begin{proposition}[Conversion]\label{lp:prop:conv}
Let $\mathfrak L$ be a layout, $P=(\mathfrak F,h_P,i_0,Q_\ast,c_P,\sigma)$ a comparison datum with $Q_\ast\ge1$, $k,n_R,M_\ast,G_\ast,q_0,u,x,F_0,F_1\in\N$, $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l+1})}\to\mathcal R$ and $f:(\F^\Lambda)^{G_T}\to\mathcal R$.

Assume that $\tilde f$ has a selector representation with parameters $(P,k,\sigma,n_R,M_\ast,G_\ast,q_0,u,F_0,F_1)$ through $E$ (with $I=I_{\mathfrak L}$, $l'=l+1$; here and in Corollary~\ref{lp:cor:conv}, $n_R$ denotes this parameter of the selector representation, not the number $n_R$ of the layout $\mathfrak L$), and
\begin{align}
 &F_0\le|\mathsf F|,\quad n_R\le k_{\mathfrak L}2^T,\quad M_\ast\le G_\ast n_P2^T,\quad G_\ast\ge1,\quad|\mathsf W|\le2^T,\label{lp:eq:h1}\\
 &B\le2^{b_{\mathfrak L}},\quad 10^8\le T,\quad b_{\mathfrak L}\le T,\quad A_{\mathfrak L}(k,u)\,(q_0+10T)^{1030}\le x\le2^T.\label{lp:eq:h2}
\end{align}
Then there is a family of plans $\mathcal G$ of graph size $x$ such that for every $L:(\F^\Lambda)^{G_T}\to\mathcal R_{<i_0}$ with $\sum_z|L(z)|_D\le2^{c_P}$,
\begin{equation}\label{lp:eq:conv}
 \mathcal T_{i_0}\Bigl(\sum_zL(z)f(z)\Bigr)\equiv_{2k2^{-s}}\mathcal T_{i_0+k}\Bigl(\sum_zL(z)\sum_{\kappa\in\mathcal G}V_{\mathfrak p_\kappa}(E,\hat z)\Bigr).
\end{equation}
\end{proposition}

\begin{corollary}[Hypothesis (i) of the box contradiction]\label{lp:cor:conv}
Let $\mathfrak L$, $\mathfrak F$, $E$, $\bar y,k_\circ,c_1,\bar x$ be as in Theorem~\ref{bx:thm:box}. Let $h_P,\sigma,n_R,M_\ast,G_\ast,q_0,u,F_0,F_1\in\N$ satisfy \eqref{lp:eq:h1}, \eqref{lp:eq:h2} with $k=k_\circ$ and $x=\bar x$, and assume that for every translated formula $f$ of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays, $\tilde f$ has a selector representation with parameters $\bigl((\mathfrak F,h_P,1,1,c_1,\sigma),k_\circ,\sigma,n_R,M_\ast,G_\ast,q_0,u,F_0,F_1\bigr)$ through $E$. Then assertion~(i) of Theorem~\ref{bx:thm:box} holds.
\end{corollary}
\begin{proof}
Let $f$ be a translated formula of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays. Proposition~\ref{lp:prop:conv} with $P=(\mathfrak F,h_P,1,1,c_1,\sigma)$, $i_0=1$, $Q_\ast=1$, $c_P=c_1$, $k=k_\circ$, $x=\bar x$ gives a family of plans $\mathcal G$ of graph size $\bar x$ with \eqref{lp:eq:conv}, which for $i_0=1$, $k=k_\circ$ and $L$ with values in $\mathcal R_{<1}$, $\sum_z|L(z)|_D\le2^{c_1}$, is \eqref{bx:eq:conv}.
\end{proof}

For a finite set $R$, an injection $e:R\hookrightarrow G_T\times[k_{\mathfrak L}]$, a tag map $\tau$ on $R$ and $\sigma\in\N$ put
\[
 \mathcal G_{e,\tau,\sigma}=\bigl\{\kappa\in\F^{G_T\times[k_{\mathfrak L}]}:\ \kappa=0\ \text{off}\ e(R),\ \kappa\circ e\ \text{is $\sigma$-admissible}\bigr\}.
\]
For a plan $\mathfrak p$ let $\beta(\mathfrak p):G_T\times(\{\ast\}\sqcup\Omega)\to\F$ be the array with $\beta(\mathfrak p)(g,\ast)=1$ and the site list $\omega_g$ of $\mathfrak p$ (Definition~\ref{lr:def:plan}) on $\{g\}\times\Omega$; thus a set $\mathcal G$ with plans $\mathfrak p_\kappa$ ($\mathfrak p_\kappa$ valid for $\kappa\in\mathcal G$) is a family of plans of graph size $x$ iff $\kappa\mapsto[\kappa\in\mathcal G]\,\beta(\mathfrak p_\kappa)$ has graph size $\le x2^T$. By the definition of $\omega_g$,
\begin{equation}\label{lp:eq:Omega}
 |G_T\times(\{\ast\}\sqcup\Omega)|=2^T\Bigl(1+B|\mathsf J|\bigl(|\mathsf U|+|\mathsf W|(1+2T)\bigr)+\bigl(B\pi+2n_P+n_A\bigr)(1+b_{\mathfrak L})\Bigr).
\end{equation}

\begin{proposition}[Reindexing of addresses]\label{lp:inp:reindex}
Let $\mathfrak L$ be a layout, $E:\F^{\mathsf U\sqcup(\mathsf W\times G_{l+1})}\to\mathcal R$, $\mathcal I$ a finite set, $\mathcal G\subseteq\F^{\mathcal I}$, $P_0$ a finite set with a code $\iota_P:P_0\sqcup\{\bot\}\to\F^{\{\bot\}\sqcup C_P}$, $\iota_P(\bot)=0$, $\iota_P(p)(\bot)=1$ $(p\in P_0)$, and $s,N,q,\sigma'\in\N$.
Let $(c_\kappa,t_\kappa)_{\kappa\in\F^{\mathcal I}}$ be address systems for $(\mathsf U,\mathsf W,\mathsf F,I_{\mathfrak L},P_0)$, with values $v_\kappa:(\F^{G_{l+1}})^{I_{\mathfrak L}}\to\mathcal R$, such that $\kappa\mapsto$ (address array of $(c_\kappa,t_\kappa)$ for the codes $\iota_{\mathfrak L},\iota_P$) has graph size $\le s$; for $\kappa\in\mathcal G$, $(c_\kappa,t_\kappa)$ represents $v_\kappa$ through $E$ and has at most $n_P2^T$ pair positions; and
\[
 \begin{gathered}|\mathsf F|(|\mathsf U|+|\mathsf W|)+2^T(B\pi+n_P+n_A+1)\le N,\quad 2Nq\le2^{\sigma'},\\ |C_P|+\sigma'+b_{\mathfrak L}+4T+10^5\le q,\quad|\mathsf W|\le2^T,\quad B\le2^{b_{\mathfrak L}}.\end{gathered}
\]
Then there are plans $\mathfrak p_\kappa$ $(\kappa\in\F^{\mathcal I})$ such that for $\kappa\in\mathcal G$, $\mathfrak p_\kappa$ is valid and $V_{\mathfrak p_\kappa}(E,w)=v_\kappa(w\circ\nu_{\mathfrak L})$ for all $w:\mathcal N_{\rm in}\to\F^{G_{l+1}}$; and there is $\Phi:\F^{\mathcal I\sqcup(G_T\times(\{\ast\}\sqcup\Omega))}\to\mathcal R$ of plain size $\le s+Nq^{50}+Nq^{100}$ with $\Phi(\kappa\sqcup\beta)=[\beta=\beta(\mathfrak p_\kappa)]$ for $\kappa\in\mathcal G$.
\end{proposition}
Proposition~\ref{lp:inp:reindex} is proved in \S\ref{lp:par:reindex}: the factors are sorted by their number of ordinary positions and dealt to the colors cyclically, and the pair occurrences are sorted and renamed into $G_T\times[n_P]\times\{0,1\}$ (in \cite{abcQ}, \S39.1, \emph{Balancing and reindexing}).

\begin{proposition}[Translated injection with prescribed colors]\label{lp:inp:route}
There is $c_0\in\N$ such that for all $T,B,\pi,q,b,R\in\N$ with
\begin{equation}\label{lp:eq:routenum}
 \begin{gathered}
 q\ge1,\quad B\ge1,\quad B\le2^b,\quad b\le T,\quad qB\,2^{\lfloor T/2\rfloor+3}\le B\pi\le2^T,\\
 c_0\bigl(\lfloor\log_2q\rfloor+1\bigr)B\,(B\pi)\le qR,\quad R\le B\pi,
 \end{gathered}
\end{equation}
there is a map $\psi$ attaching to every $\kappa:G_T\times[B]\times[\pi]\to\F^b$ a map $\psi_\kappa:G_T\times[B]\times[\pi]\to G_T\times\bigl([B]\times[\pi]\sqcup[R]\bigr)$ with the following properties.
\begin{itemize}
\item[(a)] If $\mathrm{num}\,\kappa(o)<B$ for all $o$ and $|\{o:\mathrm{num}\,\kappa(o)=\gamma\}|\le(\pi+1)2^T$ for all $\gamma\in[B]$, then $\psi_\kappa$ is injective, and $\psi_\kappa(o)=(g,(\gamma,p))$ implies $\mathrm{num}\,\kappa(o)=\gamma$.
\item[(b)] For every finite set $K$ there is a translated formula $\Theta_K$ over $\mathcal V_\emptyset$ of size $\le c_0q^2(B\pi)(|K|+(T+1)^4)$ on arrays $x$ over $G_T$ with digits $(([B]\times[\pi])\times[b])\sqcup([B]\times[\pi]\sqcup[B]\times[\pi]\sqcup[R])\times K$ such that, with $\kappa_x(g,o_2)=(x(g)(o_2,t))_{t<b}$, for every $x$ for which $\kappa_x$ satisfies the two conditions of (a),
\[
\begin{gathered} \Theta_K(x)=\Bigl[\forall g\in G_T,\ \theta\in[B]\times[\pi]\sqcup[R],\ v\in K:\\ \qquad x(g)(\theta^{(2)},v)=(\psi_{\kappa_x})_*\bigl(o\mapsto x(o_1)(o_2^{(1)},v)\bigr)(g,\theta)\Bigr],\end{gathered}
\]
with $o_2^{(1)}$ in the first copy of $[B]\times[\pi]$ and $\theta^{(2)}$ in $[B]\times[\pi]\sqcup[R]$.
\end{itemize}
\end{proposition}
Proposition~\ref{lp:inp:route} is proved in \S\ref{r3:par:route}, with $c_0=7680$. At every site the records are matched with places of their colors along $2q^2$ fixed permutations of $[B]\times[\pi]$ (Lemmas~\ref{r3:lem:perm}, \ref{r3:lem:match}); in the first two steps the places carry the sorted colors of the site and are translated by the subgroups $\mathrm{span}(u_0,\dots,u_{\lfloor T/2\rfloor-1})$ and $\mathrm{span}(u_{\lfloor T/2\rfloor},\dots,u_{T-1})$ of $G_T$ according to their residues, which equalizes the numbers of records of each color at the sites up to $3\cdot2^{\lfloor T/2\rfloor}$ (Lemma~\ref{r3:lem:stages}); in the third step the places are those of $[B]\times[\pi]$.

The records left unmatched in each step are placed injectively in at most $7680q^{-1}(\lfloor\log_2q\rfloor+1)B^2\pi\le R$ further places of the same site by successive separation (Lemmas~\ref{r3:lem:hash}, \ref{r3:lem:sep}). In \cite{abcQ} it is \S38.5, with probabilistic constructions of the matchings and of the separating maps.

\begin{corollary}[Routing layouts]\label{lp:cor:route}
Let $c_0$ be as in Proposition~\ref{lp:inp:route} and let $\mathfrak L$ be a layout whose parameters satisfy \eqref{lp:eq:routenum} with $(T,B,\pi,q,b,R)=(T,H+1,\pi,q,b_{\mathfrak L},n_R)$, whose map $\psi$ is the map of Proposition~\ref{lp:inp:route}. Then $\mathfrak L$ is a routing layout with transfer formulas of constant $c_\psi=c_0q^2$.
\end{corollary}
\begin{proof}
$Q=[H+1]\times[\pi]$, so $|Q|=B\pi$. Proposition~\ref{lp:inp:route}(a) is the routing condition of Definition~\ref{lr:def:layout} verbatim. For a finite set $K$, $\Theta_K$ of Proposition~\ref{lp:inp:route}(b) has size $\le c_0q^2|Q|(|K|+(T+1)^4)=c_\psi|Q|(|K|+(T+1)^4)$, its digits are $(Q\times[b_{\mathfrak L}])\sqcup(Q\sqcup Q\sqcup[n_R])\times K$, $\kappa_x$ is the map of Definition~\ref{bx:def:data}(1), and its identity is the identity there, the transfer $(\psi_{\kappa_x})_*$ being that of \S\ref{lr:par:layout}.
\end{proof}

\paragraph{Transport to input arrays}
\begin{lemma}\label{lp:lem:single}
Let $\mathfrak L$ be a layout, $P$ a comparison datum with $Q_\ast\ge1$, $f:(\F^\Lambda)^{G_T}\to\mathcal R$, and $(R,\tau,V)$ a comparison with selectors of $k$ steps for $\tilde f$. Let $e:R\hookrightarrow G_T\times[k_{\mathfrak L}]$ be an injection and $L:(\F^\Lambda)^{G_T}\to\mathcal R_{<i_0}$ with $\sum_z|L(z)|_D\le2^{c_P}$. Then
\[
 \mathcal T_{i_0}\Bigl(\sum_zL(z)f(z)\Bigr)\equiv_{2k2^{-s}}\mathcal T_{i_0+k}\Bigl(\sum_zL(z)\sum_{\kappa\in\mathcal G_{e,\tau,\sigma}}V(\kappa\circ e,w_z)\Bigr).
\]
\end{lemma}
\begin{proof}
\emph{The bijection $z\mapsto w_z$.} For $o=((j,\theta),g')$ and $j''\in G_{l+1}$ we have $w_z(o)(j'')=z(\varepsilon(g',j''))(j,\theta)$ (Definition~\ref{bx:def:enc}, as $\varepsilon^{-1}(\varepsilon(g',j))=(g',j)$). Conversely, for $w\in(\F^{G_{l+1}})^{I_{\mathfrak L}}$ let $z^w(g)(j,\theta)=w((j,\theta),g')(g'')$, $(g',g'')=\varepsilon^{-1}(g)$. Then $w_{z^w}=w$ and $z^{w_z}=z$, since $\varepsilon$ is a bijection; and $\tilde f(w)=f(z^w)$, i.e.\ $\tilde f(w_z)=f(z)$.

\emph{Comparison on a singleton.} Apply \eqref{lp:eq:tensor} for $\tilde f$ with $Q'=\{\ast\}$ ($|Q'|=1\le Q_\ast$) and $L'(w)=L(z^w)$ on $X=(\F^{G_{l+1}})^{I_{\mathfrak L}}$. As $w\mapsto z^w$ is a bijection, $L'$ has values in $\mathcal R_{<i_0}$ and $\sum_w|L'(w)|_D=\sum_z|L(z)|_D\le2^{c_P}$. Reindexing both sums by $w=w_z$ gives
\[
 \mathcal T_{i_0}\Bigl(\sum_zL(z)f(z)\Bigr)\equiv_{2k2^{-s}}\mathcal T_{i_0+k}\Bigl(\sum_zL(z)\sum_{\xi\in\F^R,\ \xi\ \sigma\text{-admissible}}V(\xi,w_z)\Bigr),
\]
since for $Q'=\{\ast\}$ the condition $\sum_qn_\lambda(\xi_q)\le\sigma$ $(\forall\lambda)$ is $\sigma$-admissibility of $\xi_\ast$.

\emph{Selectors.} The map $\kappa\mapsto\kappa\circ e$ is a bijection from $\{\kappa\in\F^{G_T\times[k_{\mathfrak L}]}:\kappa=0\ \text{off}\ e(R)\}$ onto $\F^R$ ($e$ is injective); it maps $\mathcal G_{e,\tau,\sigma}$ onto the set of $\sigma$-admissible $\xi$. Hence $\sum_{\xi\ \sigma\text{-adm.}}V(\xi,w_z)=\sum_{\kappa\in\mathcal G_{e,\tau,\sigma}}V(\kappa\circ e,w_z)$.
\end{proof}

\paragraph{Numerical consequences}
\begin{lemma}\label{lp:lem:num}
Assume \eqref{lp:eq:h1}, \eqref{lp:eq:h2} and put $A=A_{\mathfrak L}(k,u)$, $q=q_0+10T$, $N=A2^T$. Then
\begin{itemize}
\item[(a)] $k_{\mathfrak L}+k+1\le A$, $|\mathsf F|u\le N$ and $|\mathsf F|(|\mathsf U|+|\mathsf W|)+2^T(B\pi+n_P+n_A+1)\le N$;
\item[(b)] $1\le N\le2^{2T}$, $2Nq\le2^{2T+1}$, $q_0\le q\le2^{2T+1}$, $1000\le q$ and $k_{\mathfrak L}2^T+k+1\le N$;
\item[(c)] $q_0+(2T+2)+(2T+1)+(2T+1)\le q$ and $2T+(2T+1)+b_{\mathfrak L}+4T+10^5\le q$;
\item[(d)] with $|\mu|$ the number \eqref{lp:eq:Omega}: $|\mu|\le5Nq$;
\item[(e)] $1+150Nq+10(Nq^{1020}+Nq^{50}+Nq^{100})+10\cdot5Nq\le Nq^{1030}\le x2^T$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) $|\mathsf F|=2^TB|\mathsf J|$ and, expanding \eqref{lp:eq:A},
\[
 A=k_{\mathfrak L}+k+n_P+n_A+B\pi+B|\mathsf J|u+B|\mathsf J|(|\mathsf U|+|\mathsf W|)+B,\qquad B\ge1 .
\]
Hence $A\ge k_{\mathfrak L}+k+1$, $|\mathsf F|u=2^TB|\mathsf J|u\le2^TA$ and $|\mathsf F|(|\mathsf U|+|\mathsf W|)+2^T(B\pi+n_P+n_A+1)=2^T\bigl(B|\mathsf J|(|\mathsf U|+|\mathsf W|)+B\pi+n_P+n_A+1\bigr)\le2^TA$.

(b) $q\ge10T\ge10^9$, so $q\ge1000$, and $A\ge1$ by (a). By \eqref{lp:eq:h2}, $Aq\le Aq^{1030}\le x\le2^T$, so
\[
 N=A2^T\le2^{2T},\qquad 2Nq=2\cdot2^T(Aq)\le2^{2T+1},\qquad q_0\le q\le Aq\le2^T.
\]
By (a), $N\ge(k_{\mathfrak L}+k+1)2^T\ge k_{\mathfrak L}2^T+k+1$ and $N\ge1$.

(c) $q-q_0=10T\ge6T+4$, and $8T+1+b_{\mathfrak L}+10^5\le9T+10^5+1\le10T\le q$ as $b_{\mathfrak L}\le T$ and $T\ge10^8$.

(d) By (a), $2^T\le N$, $2^TB|\mathsf J||\mathsf U|\le N$, $2^TB|\mathsf J||\mathsf W|\le N$ and $2^T(B\pi+2n_P+n_A)\le2N$; and $1+2T\le q$, $1+b_{\mathfrak L}\le q$ by (c). Hence by \eqref{lp:eq:Omega}, $|\mu|\le N+N+Nq+2Nq\le5Nq$.

(e) For $N\ge1$, $q\ge1000$: $Nq,\,Nq^{50},\,Nq^{100}\le Nq^{1020}$, so the left side is $\le(1+150+30+50)Nq^{1020}\le231Nq^{1020}\le Nq^{1021}\le Nq^{1030}$; and $Nq^{1030}=2^TAq^{1030}\le x2^T$ by \eqref{lp:eq:h2}.
\end{proof}

\paragraph{Two plain formulas}
A ternary factor reading fewer than three digits is written with fewer arguments (the remaining slots read an arbitrary digit). For $\mathcal G\subseteq\F^{\mathcal I}$ and $g:\F^{\mathcal I}\to\F^\mu$, a \emph{conditional graph formula of size $\le s$ for $g$ on $\mathcal G$} is $\Phi:\F^{\mathcal I\sqcup\mu}\to\mathcal R$ of plain size $\le s$ with $\Phi(\kappa\sqcup\beta)=[\beta=g(\kappa)]$ for $\kappa\in\mathcal G$, $\beta\in\F^\mu$.

\begin{lemma}[Multiplication by an indicator]\label{lp:lem:mult}
Let $\mathcal G\subseteq\F^{\mathcal I}$, $\mu$ a finite set, $g:\F^{\mathcal I}\to\F^\mu$. If $\kappa\mapsto[\kappa\in\mathcal G]\in\F^{\{\ast\}}$ has graph size $\le a$ and $g$ has a conditional graph formula of size $\le s$ on $\mathcal G$, then $\kappa\mapsto[\kappa\in\mathcal G]\,g(\kappa)$ has graph size $\le1+a+10s+10|\mu|$.
\end{lemma}
\begin{proof}
Let $\Psi(\kappa\sqcup b)=[b=[\kappa\in\mathcal G]]$ $(b\in\F)$ have plain size $\le a$, $\Phi$ the conditional graph formula, and $Z(\beta)=\prod_{m\in\mu}[\beta_m=0]$ ($|\mu|$ ternary factors, plain size $\le|\mu|$). The gating construction in the proof of Lemma~\ref{bx:lem:calc}(g) is defined factor by factor and applies verbatim to plain formulas (over $\mathcal V_\emptyset$ only ternary factors occur): for a new digit $e$ it gives $\Phi^1$, $Z^0$ with at most $6s$, resp.\ $6|\mu|$ factors and $4s$, resp.\ $4|\mu|$ auxiliary digits, such that $\Phi^1(\cdot\sqcup e)=\Phi$ if $e=1$, $=1$ if $e=0$, and $Z^0(\cdot\sqcup e)=Z$ if $e=0$, $=1$ if $e=1$. Put
\[
 \Theta(\kappa\sqcup\beta)=\sum_{b\in\F}\Psi(\kappa\sqcup b)\,\Phi^1(\kappa\sqcup\beta\sqcup b)\,Z^0(\beta\sqcup b),
\]
with $b$ auxiliary. The factors and auxiliary digits are at most $a+6s+6|\mu|$, resp.\ $1+a+4s+4|\mu|$, both $\le1+a+10s+10|\mu|$. If $\kappa\in\mathcal G$, only $b=1$ contributes and $\Theta=\Phi(\kappa\sqcup\beta)=[\beta=g(\kappa)]$; if $\kappa\notin\mathcal G$, only $b=0$ contributes and $\Theta=Z(\beta)=[\beta=0]$. In both cases $\Theta(\kappa\sqcup\beta)=[\beta=[\kappa\in\mathcal G]g(\kappa)]$.
\end{proof}

\begin{lemma}[Admissibility indicator]\label{lp:lem:good}
Let $R$ be a finite set, $e:R\hookrightarrow G_T\times[k_{\mathfrak L}]$ an injection, $\tau$ a tag map on $R$ with values in $([i_0,i_0+k)\times\{0,1\})\sqcup\{\bot\}$, $\sigma\in\N$, and $\omega\in\N$ with $|R|<2^\omega$. Then $\kappa\mapsto[\kappa\in\mathcal G_{e,\tau,\sigma}]$ has graph size $\le2\omega(|R|+4k)+k_{\mathfrak L}2^T+6k+2$.
\end{lemma}
\begin{proof}
All auxiliary digits below are determined by $\kappa$ through the listed factors, each of which is an indicator $[\text{digit}=\varphi(\text{at most two digits})]$; hence the sum over the auxiliary digits of the product of the factors and of the output factor is $[y=[\kappa\in\mathcal G_{e,\tau,\sigma}]]$.

\emph{Counters.} Let $\Lambda_k=[i_0,i_0+k)\times\{0,1\}$ and, for $\lambda\in\Lambda_k$, $r^\lambda_1,\dots,r^\lambda_{m_\lambda}$ the elements of $\tau^{-1}(\lambda)$. Binary counters $c^{\lambda,i}\in\F^{[\omega]}$, $0\le i\le m_\lambda$: the factors $[c^{\lambda,0}_j=0]$ and, with $\gamma_0=\kappa(e(r^\lambda_i))$ and carries $\gamma_1,\dots,\gamma_{\omega-1}$,
\[
 [c^{\lambda,i}_j=c^{\lambda,i-1}_j+\gamma_j\bmod2],\qquad[\gamma_{j+1}=c^{\lambda,i-1}_j\gamma_j]\qquad(j<\omega).
\]
Then $\mathrm{num}\,c^{\lambda,i}=\mathrm{num}\,c^{\lambda,i-1}+\gamma_0$ as long as no overflow occurs, and $\mathrm{num}\,c^{\lambda,m_\lambda}=n_\lambda(\kappa\circ e)\le|R|<2^\omega$ (for $j=\omega-1$ the carry factor is omitted). This uses $\le2k\omega+2\omega|R|$ digits and factors.

\emph{Comparison.} Let $\sigma'=\min(\sigma,2^\omega-1)$ with digits $\sigma'_j$; then $n\le\sigma\iff n\le\sigma'$ for $n<2^\omega$. For $n=c^{\lambda,m_\lambda}$ define $\mathrm{eq}_\omega=1$, $\mathrm{gt}_\omega=0$ (two factors) and, for $j=\omega-1,\dots,0$,
\[
 \mathrm{eq}_j=\mathrm{eq}_{j+1}[n_j=\sigma'_j],\qquad t_j=\mathrm{eq}_{j+1}\,n_j(1-\sigma'_j),\qquad\mathrm{gt}_j=\max(\mathrm{gt}_{j+1},t_j),
\]
three ternary factors per $j$ ($\sigma'_j$ is a constant). By descending induction on $j$, $\mathrm{eq}_j=[n_{\ge j}=\sigma'_{\ge j}]$ and $\mathrm{gt}_j=[\mathrm{num}\,n_{\ge j}>\mathrm{num}\,\sigma'_{\ge j}]$ (top digits from $j$ on; for $j=\omega$ these are empty, of value $0$): with $\mathrm{num}\,n_{\ge j}=\sum_{i\ge j}n_i2^{i-j}=2\,\mathrm{num}\,n_{\ge j+1}+n_j$, the same for $\sigma'$, and $n_j,\sigma'_j\in\{0,1\}$,
\[
 \mathrm{num}\,n_{\ge j}>\mathrm{num}\,\sigma'_{\ge j}\iff\mathrm{num}\,n_{\ge j+1}>\mathrm{num}\,\sigma'_{\ge j+1}\ \text{or}\ \bigl(n_{\ge j+1}=\sigma'_{\ge j+1},\ n_j=1,\ \sigma'_j=0\bigr),
\]
since $\mathrm{num}\,n_{\ge j+1}\ge\mathrm{num}\,\sigma'_{\ge j+1}+1$ gives
\[
 \mathrm{num}\,n_{\ge j}\ge2\,\mathrm{num}\,\sigma'_{\ge j+1}+2>\mathrm{num}\,\sigma'_{\ge j},
\]
and symmetrically; so $1-\mathrm{gt}_0=[n_\lambda(\kappa\circ e)\le\sigma]$. This uses $\le2k(3\omega+2)$ digits and factors.

\emph{Conjunction.} List the literals $1-\kappa(p)$ $(p\notin e(R))$ and $1-\mathrm{gt}^\lambda_0$ $(\lambda\in\Lambda_k)$ as $\ell_1,\dots,\ell_M$, $M\le k_{\mathfrak L}2^T+2k$, and put $a_0=1$, $a_i=a_{i-1}\ell_i$ (one factor each), and the output factor $[y=a_M]$. Then $a_M=[\kappa\in\mathcal G_{e,\tau,\sigma}]$. This uses $\le M+1$ digits and $M+2$ factors.

In total there are at most $2k\omega+2\omega|R|+6k\omega+4k+k_{\mathfrak L}2^T+2k+2=2\omega(|R|+4k)+k_{\mathfrak L}2^T+6k+2$ digits and factors.
\end{proof}

\paragraph{Proof of Proposition~\ref{lp:prop:conv}}
\begin{proof}[Proof of Proposition~\ref{lp:prop:conv}]
Let $(R,P_0,\tau,V)$ be the selector representation of $\tilde f$, and put $A=A_{\mathfrak L}(k,u)$, $q=q_0+10T$, $N=A2^T$; Lemma~\ref{lp:lem:num} applies.

\emph{Codes and selectors.} By \eqref{lp:eq:h1} and Lemma~\ref{lp:lem:num}(b), $|P_0|\le n_R\le k_{\mathfrak L}2^T\le N\le2^{2T}$, so there is an injection $e_P:P_0\hookrightarrow\F^{[2T]}$; put $C_P=[2T]$, $\iota_P(\bot)=0$, $\iota_P(p)=(1,e_P(p))\in\F^{\{\bot\}\sqcup[2T]}$, an injective code with $\iota_P(p)(\bot)=1$. Likewise $|R|\le n_R\le k_{\mathfrak L}2^T=|G_T\times[k_{\mathfrak L}]|$ gives an injection $e:R\hookrightarrow G_T\times[k_{\mathfrak L}]$.

\emph{Addresses.} Apply the last clause of Definition~\ref{lp:def:rep} with $e=0$, $\mathcal J=\mathsf F$, the codes $\iota_{\mathfrak L}$ ($|C_I|=2T+2$) and $\iota_P$ ($|\{\bot\}\sqcup C_P|=2T+1$), $N$, $q$ and $\sigma'=2T+1$. The conditions hold: $F_0\le|\mathsf F|$ by \eqref{lp:eq:h1}; $|\mathsf F|u\le N$ by Lemma~\ref{lp:lem:num}(a); $q_0+(2T+2)+(2T+1)+(2T+1)\le q$ by (c); $2N\le2^{2T+1}$ and $q_0\le2^{2T+1}$ by (b).

We obtain address systems $(c_\xi,t_\xi)_{\xi\in\F^R}$ such that $\xi\mapsto$ (address array) has graph size $\le Nq^{1020}$, and, for $\sigma$-admissible $\xi$, $(c_\xi,t_\xi)$ represents $V(\xi,\cdot)$ through $E$ and $G_\ast|\{\text{pair positions}\}|\le M_\ast\le G_\ast n_P2^T$, i.e.\ there are at most $n_P2^T$ pair positions ($G_\ast\ge1$).

\emph{Reindexing.} Let $\mathcal I=G_T\times[k_{\mathfrak L}]$, $(c_\kappa,t_\kappa)=(c_{\kappa\circ e},t_{\kappa\circ e})$ and $v_\kappa=V(\kappa\circ e,\cdot)$ for $\kappa\in\F^{\mathcal I}$, and $\mathcal G=\mathcal G_{e,\tau,\sigma}$. Composition with the coordinate map $\kappa\mapsto\kappa\circ e$ (unary coordinates) keeps the graph size: substitute the digits $\kappa(e(r))$ for $\xi_r$ in a plain formula of the graph.

Hence $\kappa\mapsto$ (address array of $(c_\kappa,t_\kappa)$) has graph size $\le s:=Nq^{1020}$; for $\kappa\in\mathcal G$, $\kappa\circ e$ is $\sigma$-admissible, so $(c_\kappa,t_\kappa)$ represents $v_\kappa$ through $E$ with at most $n_P2^T$ pair positions.

The numerical hypotheses of Proposition~\ref{lp:inp:reindex} with $\sigma'=2T+1$ are Lemma~\ref{lp:lem:num}(a), (b) ($2Nq\le2^{2T+1}$), (c) (with $|C_P|=2T$), $|\mathsf W|\le2^T$, and $B\le2^{b_{\mathfrak L}}$ by \eqref{lp:eq:h2}.

Proposition~\ref{lp:inp:reindex} gives plans $\mathfrak p_\kappa$, valid for $\kappa\in\mathcal G$, with
\begin{equation}\label{lp:eq:val}
 V_{\mathfrak p_\kappa}(E,w)=V(\kappa\circ e,w\circ\nu_{\mathfrak L})\qquad(\kappa\in\mathcal G,\ w:\mathcal N_{\rm in}\to\F^{G_{l+1}}),
\end{equation}
and $\Phi$ of plain size $\le Nq^{1020}+Nq^{50}+Nq^{100}$ with $\Phi(\kappa\sqcup\beta)=[\beta=\beta(\mathfrak p_\kappa)]$ for $\kappa\in\mathcal G$. The tags of $\tau$ lie in $[i_0,i_0+k)\times\{0,1\}$ (Definition~\ref{lp:def:rep}); with $\omega=2T+1$ we have $|R|\le N<2^\omega$ and $\omega\le q$ (Lemma~\ref{lp:lem:num}(b), (c)), so Lemma~\ref{lp:lem:good} gives graph size $\le a:=2\omega(|R|+4k)+k_{\mathfrak L}2^T+6k+2$ for $\kappa\mapsto[\kappa\in\mathcal G]$, and
\[
 a\le2q\cdot4N+6N\le150Nq,
\]
as $|R|+4k\le4(k_{\mathfrak L}2^T+k+1)\le4N$ and $k_{\mathfrak L}2^T+6k+2\le6N$ (Lemma~\ref{lp:lem:num}(b)). Lemma~\ref{lp:lem:mult} with $g(\kappa)=\beta(\mathfrak p_\kappa)$, $\mu=G_T\times(\{\ast\}\sqcup\Omega)$ and Lemma~\ref{lp:lem:num}(d), (e) give graph size
\[
 \le1+150Nq+10\bigl(Nq^{1020}+Nq^{50}+Nq^{100}\bigr)+10\cdot5Nq\le x2^T
\]
for $\kappa\mapsto[\kappa\in\mathcal G]\,\beta(\mathfrak p_\kappa)$. Thus $\mathcal G$ with the plans $\mathfrak p_\kappa$ is a family of plans of graph size $x$.

\emph{Conversion.} Let $L$ be as in the statement. By \eqref{lp:eq:val} with $w=\hat z$ and $\hat z\circ\nu_{\mathfrak L}=w_z$,
\[
 \sum_{\kappa\in\mathcal G}V_{\mathfrak p_\kappa}(E,\hat z)=\sum_{\kappa\in\mathcal G_{e,\tau,\sigma}}V(\kappa\circ e,w_z),
\]
and Lemma~\ref{lp:lem:single} gives \eqref{lp:eq:conv}.
\end{proof}

\paragraph{Proof of Proposition~\ref{lp:inp:reindex}}\label{lp:par:reindex}
In this paragraph, we prove Proposition~\ref{lp:inp:reindex}. We use the site programs of Definition~\ref{b2:def:prog} over the one-point group $G_0$ (one site; references are digits and gates) with the conventions of the paragraph ``Formula sizes of the packed factor and of the addresses'' of \S\ref{pk:sss:select}, before Lemma~\ref{p2:lem:sortrec}, their formulas (Lemma~\ref{b2:lem:plain}(b), (c), (e), (h)), the arithmetic of Lemma~\ref{b2:lem:global}, the lookup of Lemma~\ref{b2:lem:lookup}, and Lemmas~\ref{p2:lem:sortrec}, \ref{p2:lem:deliver}. ``For every input'' in these lemmas refers to the inputs on which the program is evaluated; the gates constructed there do not depend on the inputs.

\emph{Fixed data.} Let $\mathsf X=Q\sqcup([n_P]\times\{0,1\})\sqcup[n_A]$, so $\mathcal N=G_T\times\mathsf X$ and $|\mathcal N|=2^T|\mathsf X|=2^T(B\pi+2n_P+n_A)\le2N$. The \emph{color} of a factor place $(g,c,a)\in\mathsf F$ is $c$. Fix bijections $i\mapsto(g_i,a_i)$ of $[2^T|\mathsf J|]$ onto $G_T\times\mathsf J$, $\chi:[n_P2^T]\to G_T\times[n_P]$, $\mathrm{ord}:\mathsf X\to[|\mathsf X|]$, enumerations $\varepsilon_F:[|\mathsf F|]\to\mathsf F$, $\varepsilon_P:[M]\to\mathsf F\times\mathsf W$ ($M=|\mathsf F||\mathsf W|$), and put
\[
 \lambda(iB+c)=(g_i,c,a_i)\quad(c\in[B]),\qquad\mathrm{idx}(g,x)=\mathrm{num}(g)+2^T\mathrm{ord}(x)\quad((g,x)\in\mathcal N).
\]
Thus $\lambda:[|\mathsf F|]\to\mathsf F$ is a bijection, $\lambda(s)$ has color $s\bmod B$, and $\mathrm{idx}:\mathcal N\to[|\mathcal N|]$ is a bijection. Let $m_{\mathsf X}$ be least with $|\mathsf X|\le2^{m_{\mathsf X}}$ and $F_{\mathsf X}:\F^T\to\F^{m_{\mathsf X}}$ the map with $F_{\mathsf X}(\mathrm{cn}(x))=$ the digits of $\mathrm{ord}(x)$ $(x\in\mathsf X)$ and $F_{\mathsf X}=0$ off $\mathrm{cn}(\mathsf X)$; then $\mathrm{num}\,F_{\mathsf X}(y)=\mathrm{ord}(x)$ whenever $\mathrm{nm}(g,x)=(g,y)$. Numerically, by the hypotheses,
\begin{equation}\label{r2:eq:num}
 \begin{gathered}1\le N,\quad M\le N,\quad 2^T\le N,\quad 2^T|\mathsf X|\le2N,\quad 10N<2^{\sigma'},\\ m_{\mathsf X}\le\sigma',\quad|C_P|+\sigma'+b_{\mathfrak L}+4T+10^5\le q .\end{gathered}
\end{equation}

\emph{Digits.} For $\kappa\in\F^{\mathcal I}$ let $\alpha_\kappa$ be the address array of $(c_\kappa,t_\kappa)$ for the codes $\iota_{\mathfrak L},\iota_P$. At a position $(j,d)$ it has the digits $\mathrm{pr},\mathrm{or}$, $\mathrm{nm}_i$ $(i\in[T]\sqcup[T])$ of $\iota_{\mathfrak L}$, the digits $\bot$ and $C_P$ of $\iota_P$, and $\mathrm e$; we write them $\alpha_{j,d}(\cdot)$, and $\alpha_j(x)=c_{\kappa,j}(x)$ $(x\in\mathsf U)$. By Definition~\ref{lp:def:addr}(2) and the definitions of the codes:
\begin{itemize}
\item[(D1)] if $t_\kappa(j,d)=o\in I_{\mathfrak L}$: $(\alpha_{j,d}(\mathrm{pr}),\alpha_{j,d}(\mathrm{or}),\alpha_{j,d}(\mathrm{nm}))=(1,[\nu_{\mathfrak L}(o)\in G_T\times Q],\mathrm{nm}(\nu_{\mathfrak L}(o)))$, and the digits $\bot$, $C_P$, $\mathrm e$ are $0$;
\item[(D2)] if $t_\kappa(j,d)=(p,\beta)$: $\alpha_{j,d}(\mathrm{pr},\mathrm{or},\mathrm{nm})=0$, $(\alpha_{j,d}(\bot),\alpha_{j,d}(C_P))=\iota_P(p)$ with $\alpha_{j,d}(\bot)=1$, and $\alpha_{j,d}(\mathrm e)=\beta$;
\item[(D3)] if $t_\kappa(j,d)=\bot$: all digits at $(j,d)$ are $0$.
\end{itemize}

\emph{The program.} The following site program $\mathcal P$ over $G_0$ on the digits of address arrays does not depend on $\kappa$.
\begin{itemize}
\item[(P1)] The gates $\mathbf0,\mathbf1$.
\item[(P2)] \emph{Pair sort.} Let $u_1$ be least with $2^{u_1}\ge M$. For $p<M$, $(j,d)=\varepsilon_P(p)$, the key $\kappa^1_p$ has the digits $\alpha_{j,d}(\mathrm e)$, $\alpha_{j,d}(C_P)$ (in a fixed order) and the gate $\neg\alpha_{j,d}(\bot)$, in increasing significance, so
\[
 \kappa^1_p=\alpha_{j,d}(\mathrm e)+2\,\mathrm{num}\,\alpha_{j,d}(C_P)+2^{|C_P|+1}\bigl(1-\alpha_{j,d}(\bot)\bigr);
\]
for $M\le p<2^{u_1}$, $\kappa^1_p$ is the constant $2^{|C_P|+1}$. Lemma~\ref{p2:lem:sortrec}(a) (payload width $0$) gives sorted keys and a permutation $\varrho_1$ of $[2^{u_1}]$. For $s<2^{u_1}$ let $\theta_s$ be the constant register of width $2T$ with the digits of $\mathrm{nm}(g,(r,s-2\lfloor s/2\rfloor))$ if $\lfloor s/2\rfloor<n_P2^T$, $\chi(\lfloor s/2\rfloor)=(g,r)$, and $0$ otherwise. Lemma~\ref{p2:lem:sortrec}(b) gives registers $\theta^\#_p$ with $\vec\theta^\#_{\varrho_1(s)}=\vec\theta_s$.
\item[(P3)] \emph{Names.} For $p<M$, $(j,d)=\varepsilon_P(p)$, $i\in[T]\sqcup[T]$:
\[
 N_{j,d,i}=\alpha_{j,d}(\mathrm{nm}_i)\vee\bigl(\alpha_{j,d}(\bot)\wedge\theta^\#_{p,i}\bigr),\qquad F_{j,d}=\alpha_{j,d}(\mathrm{pr})\vee\alpha_{j,d}(\bot).
\]
\item[(P4)] \emph{Loads} (if $\mathsf W\ne\emptyset$). For $j\in\mathsf F$, Lemma~\ref{b2:lem:global}(a) with the $|\mathsf W|\le2^T$ registers $\alpha_{j,d}(\mathrm{or})$ of width $1$ gives a register $m_j$ of width $\le T+1$ (completed by $\mathbf0$ to width $T+1$) with value $\sum_d\alpha_{j,d}(\mathrm{or})$; let $K_j$ be the register $(\neg m_{j,0},\dots,\neg m_{j,T},\mathbf0)$, of value $2^{T+1}-1-m_j$.
\item[(P5)] \emph{Factor sort} (if $\mathsf W\ne\emptyset$). Let $u_2$ be least with $2^{u_2}\ge|\mathsf F|$. For $p<|\mathsf F|$, $j=\varepsilon_F(p)$: key $K_j$ and payload $\bigl((\alpha_j(x))_{x\in\mathsf U},(F_{j,d},N_{j,d,\cdot})_{d\in\mathsf W}\bigr)$ of width $P_2=|\mathsf U|+|\mathsf W|(2T+1)$; for $|\mathsf F|\le p<2^{u_2}$: the constant key $2^{T+1}$ and payload $0$. Lemma~\ref{p2:lem:sortrec}(a) gives sorted records with payload parts $U_s\in\F^{\mathsf U}$, $F^*_{s,d}$, $N^*_{s,d,\cdot}$ and a permutation $\varrho_2$. If $\mathsf W=\emptyset$, put $\varrho_2=\mathrm{id}$ and $U_s=(\alpha_{\varepsilon_F(s)}(x))_x$.
\item[(P6)] \emph{Node indices.} For $s<|\mathsf F|$, $d\in\mathsf W$ let $e_{s,d}$ be the register of the $T$ digits of $N^*_{s,d}$ in the second copy of $[T]$. These $|\mathsf F||\mathsf W|=2^T\cdot B|\mathsf J||\mathsf W|$ registers are split into $B|\mathsf J||\mathsf W|$ groups of $2^T$; Lemma~\ref{b2:lem:lookup} ($b=T$, $m=m_{\mathsf X}$, $F=F_{\mathsf X}$) for each group gives $\vec R_{s,d}=F_{\mathsf X}(\vec e_{s,d})$. Let $\delta_{s,d}$ be the register formed by the digits of $N^*_{s,d}$ in the first copy of $[T]$ followed by $R_{s,d}$; its width is $k_3=T+m_{\mathsf X}$.
\item[(P7)] \emph{Colors of nodes.} Lemma~\ref{p2:lem:deliver} with $\mathcal A=[|\mathsf F|]\times\mathsf W$, $k=k_3$, $L=|\mathcal N|\le2^{k_3}$, flags $F^*_{s,d}$, registers $\delta_{s,d}$ and the constant payloads $\pi_{s,d}=(\mathbf1,\text{digits of }s\bmod B)$ of width $P=b_{\mathfrak L}+1$ ($s\bmod B<B\le2^{b_{\mathfrak L}}$) gives registers $O_\sigma$ $(\sigma<|\mathcal N|)$.
\end{itemize}
\emph{Outputs.} For $o\in G_T\times(\{\ast\}\sqcup\Omega)$ let $G_o$ be the reference: $\mathbf1$ at $(g,\ast)$; $U_s(x)$ at the control $x$ of the factor place $\lambda(s)$; $F^*_{s,d}$ at the digit and $N^*_{s,d,i}$ at the name digits of $(\lambda(s),d)$; the digits of $O_{\mathrm{idx}(n)}$ at the digit and the $b_{\mathfrak L}$ color digits of the node $n$.

\emph{The plans.} For $\kappa\in\F^{\mathcal I}$ evaluate $\mathcal P$ at $\alpha_\kappa$ and let $\mathfrak p_\kappa=(u,\nu)$ with $u_{\lambda(s)}=U_s$ and $\nu(\lambda(s),d)=\mathrm{nm}^{-1}(N^*_{s,d})$ if $F^*_{s,d}=1$ and $N^*_{s,d}\in\mathrm{nm}(\mathcal N)$, $\nu(\lambda(s),d)=\bot$ otherwise.

\emph{Pairs.} Let $\kappa\in\mathcal G$, $(c,t)=(c_\kappa,t_\kappa)$, $P_u\subseteq P_0$ the set of used pairs, $U=|P_u|$. By Definition~\ref{lp:def:addr}(1)(b) there are exactly $2U$ pair positions, so $2U\le n_P2^T$. As $\iota_P$ is injective and $\iota_P(p)(\bot)=1$ $(p\in P_0)$, $p\mapsto\mathrm{num}\,\iota_P(p)|_{C_P}$ is injective; let $p_0,\dots,p_{U-1}$ be the used pairs in increasing order of this number.

By (D1)--(D3) the key of the position with $t=(p_i,\beta)$ is $\beta+2\,\mathrm{num}\,\iota_P(p_i)|_{C_P}<2^{|C_P|+1}$, and all other keys are $\ge2^{|C_P|+1}$. These $2U$ keys are distinct and increase with $(i,\beta)$ in lexicographic order; as the sorted keys are nondecreasing, $\varepsilon_P(\varrho_1(2i+\beta))$ is the position with $t=(p_i,\beta)$ $(i<U)$.

Since $i<U\le n_P2^{T-1}$, $\theta_{2i+\beta}$ has the digits of $\mathrm{nm}(g,(r,\beta))$ with $(g,r)=\chi(i)=:\rho(p_i)$; $\rho:P_u\to G_T\times[n_P]$ is injective. Define $\eta(j,d)\in\mathcal N$ for $t(j,d)\ne\bot$ by
\[
 \eta(j,d)=\nu_{\mathfrak L}(o)\ \text{ if }t(j,d)=o,\qquad\eta(j,d)=(g,(r,\beta))\ \text{ if }t(j,d)=(p,\beta),\ \rho(p)=(g,r).
\]
By (D1)--(D3) and (P3): $F_{j,d}=[t(j,d)\ne\bot]$, $N_{j,d}=\mathrm{nm}(\eta(j,d))$ if $t(j,d)\ne\bot$ and $N_{j,d}=0$ otherwise. By Definition~\ref{lp:def:addr}(1)(a), (b) and the injectivity of $\nu_{\mathfrak L}$, $\rho$, the map $\eta$ is injective.

\emph{Factors.} Let $\kappa\in\mathcal G$ and $\mathsf W\ne\emptyset$. The keys $K_j$ are $<2^{T+1}$, the other keys equal $2^{T+1}$, so the sorted records at $s<|\mathsf F|$ are those of $j_s:=\varepsilon_F(\varrho_2(s))$, $s\mapsto j_s$ is a bijection $[|\mathsf F|]\to\mathsf F$, and $m_{j_s}=2^{T+1}-1-K_{j_s}$ is nonincreasing in $s$. If $\mathsf W=\emptyset$, put $j_s=\varepsilon_F(s)$ and $m_j=0$. In both cases
\[
 U_s=c_{j_s},\qquad F^*_{s,d}=F_{j_s,d},\qquad N^*_{s,d}=N_{j_s,d}.
\]
Let $\phi:\mathsf F\to\mathsf F$ be the bijection $\phi(j_s)=\lambda(s)$. Hence, by the definition of $\mathfrak p_\kappa$,
\begin{equation}\label{r2:eq:plan}
 u_{\phi(j)}=c_j,\qquad\nu(\phi(j),d)=\eta(j,d)\ \text{if}\ t(j,d)\ne\bot,\qquad\nu(\phi(j),d)=\bot\ \text{if}\ t(j,d)=\bot .
\end{equation}

\emph{Validity.} Let $\kappa\in\mathcal G$. By \eqref{r2:eq:plan}, $\nu$ is injective ($\eta$ and $\phi$ are), and $\mathrm{col}(\eta(j,d))$ is the color of $\phi(j)$. Every $n\in\mathcal N_{\rm in}=G_T\times(Q\sqcup[n_A])$ is $\nu_{\mathfrak L}(o)$ for one $o\in I_{\mathfrak L}$, and $o=t(j,d)$ for one position, so $n=\eta(j,d)$ has a color.

A pair node $(g,(r,\beta))$ is in the image of $\eta$ iff $(g,r)\in\rho(P_u)$ (both $(p,0)$ and $(p,1)$ occur for $p\in P_u$), a condition independent of $\beta$. For the count, let $\mu_s=m_{j_s}$, the number of positions $(j_s,d)$ with $\eta(j_s,d)$ ordinary (by (D1)); $\mu_s$ is nonincreasing, $\mu_s\le|\mathsf W|\le2^T$, and $\sum_s\mu_s=|G_T\times Q|=2^TB\pi$ since every ordinary node is $\eta$ of exactly one position.

For $c\in[B]$ the factor places of color $c$ are $\lambda(c+iB)$, $0\le i<2^T|\mathsf J|$, and for $i\ge1$, $\mu_{c+iB}\le\mu_{s'}$ for the $B$ indices $s'\in(c+(i-1)B,c+iB]$, which are disjoint for distinct $i$. Hence
\[
 |\{o\in G_T\times Q:\mathrm{col}(o)=c\}|=\sum_{i}\mu_{c+iB}\le\mu_c+\frac1B\sum_{s}\mu_s\le2^T+\pi2^T=(\pi+1)2^T .
\]
Thus $\mathfrak p_\kappa$ is valid.

\emph{Value.} Let $\kappa\in\mathcal G$, $w:\mathcal N_{\rm in}\to\F^{G_{l+1}}$ and $x=w\circ\nu_{\mathfrak L}$. By the above, $\mathrm{col}(g,(r,0))\ne\bot$ iff $(g,r)\in\rho(P_u)$, so $y\mapsto y\circ\rho$ (extended by $0$ on $P_0\smallsetminus P_u$) is a bijection from $\{y:G_T\times[n_P]\to\F^{G_{l+1}}:\ y=0\ \text{off}\ \rho(P_u)\}$ onto $\{y':P_0\to\F^{G_{l+1}}:\ y'=0\ \text{on}\ P_0\smallsetminus P_u\}$.

For such $y$, $y'=y\circ\rho$ and $f=\phi(j)$, \eqref{r2:eq:plan} gives $u_f=c_j$ and $v_{f,d}=\mathrm{wd}_{j,d}$ (Definitions~\ref{lr:def:plan}, \ref{lp:def:addr}(1) with $x$, $y'$): $w(\nu_{\mathfrak L}(o))=x(o)$ if $t(j,d)=o$, $y(\rho(p))=y'(p)$ if $t(j,d)=(p,\beta)$, $0$ if $t(j,d)=\bot$. As $\phi$ is a bijection,
\[
 V_{\mathfrak p_\kappa}(E,w)=\sum_{y=0\ \text{off}\ \rho(P_u)}\ \prod_{j\in\mathsf F}E\bigl(c_j,(\mathrm{wd}_{j,d})_{d}\bigr)=\sum_{y'}\bigl[y'(p)=0\ (p\notin P_u)\bigr]\prod_{j\in\mathsf F}E\bigl(c_j,(\mathrm{wd}_{j,d})_d\bigr)=v_\kappa(x).
\]

\emph{Outputs.} Let $\kappa\in\mathcal G$. If $F^*_{s,d}=1$, then $N^*_{s,d}=\mathrm{nm}(n)$, $n=\eta(j_s,d)=(g,x')$, so $\vec e_{s,d}=\mathrm{cn}(x')$ and $\delta_{s,d}=\mathrm{num}(g)+2^T\mathrm{ord}(x')=\mathrm{idx}(n)<|\mathcal N|$; these values are distinct for distinct flagged $(s,d)$, since $\eta$ is injective. Lemma~\ref{p2:lem:deliver}, for the inputs $\alpha_\kappa$ $(\kappa\in\mathcal G)$, gives $\vec O_{\mathrm{idx}(n)}=(1,\text{digits of }s\bmod B)$ if $n=\nu(\lambda(s),d)$, i.e.\ if $\mathrm{col}(n)=s\bmod B$, and $\vec O_{\mathrm{idx}(n)}=0$ if $\mathrm{col}(n)=\bot$. With \eqref{r2:eq:plan} ($N^*_{s,d}=0$ if $\nu(\lambda(s),d)=\bot$) and Definition~\ref{lr:def:plan},
\begin{equation}\label{r2:eq:out}
 (G_o(\alpha_\kappa))_{o\in G_T\times(\{\ast\}\sqcup\Omega)}=\beta(\mathfrak p_\kappa)\qquad(\kappa\in\mathcal G).
\end{equation}

\emph{Count.} By \eqref{r2:eq:num}, for each of the three sorts with $2^{u}\ge2$ we have $2^{u-2}<\tfrac12\max(M,|\mathsf F|,5N)\le\tfrac52N$, $2^u<10N<2^{\sigma'}$, $u\le q$ and $u(u+1)\le2q^2$ (for $2^u=1$ the sorting terms vanish); if $\mathsf W\ne\emptyset$, then $|\mathsf F|\le M\le N$. The numbers of gates are at most
\begin{align*}
 &\text{(P1)--(P3)}:&&2+M+Nq^2\bigl(10(|C_P|+2)+1+8T\bigr)+(4T+1)M\le10Nq^3+(4T+4)N,\\
 &\text{(P4), (P5)}:&&|\mathsf F|(30|\mathsf W|+T+1)+q^2|\mathsf F|(10T+21)+4q^2|\mathsf F|P_2\le(T+31)N+3Nq^3,\\
 &\text{(P6)}:&&B|\mathsf J||\mathsf W|\cdot10\cdot2^T(T+2)^2(T+m_{\mathsf X}+2)\le10Nq^3,\\
 &\text{(P7)}:&&\tfrac52N\cdot2q^2\bigl(10k_3+8b_{\mathfrak L}+39\bigr)+10N(3b_{\mathfrak L}+4)+M(3k_3+4)\le50Nq^3+33Nq,
\end{align*}
using $10(|C_P|+2)+1+8T\le10q$, $10T+21\le q$, $|\mathsf F|P_2\le(2T+1)|\mathsf F|(|\mathsf U|+|\mathsf W|)\le(2T+1)N$, $4(2T+1)\le2q$, $T+m_{\mathsf X}+2\le q$, $10k_3+8b_{\mathfrak L}+39\le10q$, $3b_{\mathfrak L}+4,\,3k_3+4\le3q$. Hence $\mathcal P$ has $n\le73Nq^3+(5T+35+33q)N\le74Nq^3$ gates. By \eqref{lp:eq:Omega} and \eqref{r2:eq:num},
\[
 |\mu|:=|G_T\times(\{\ast\}\sqcup\Omega)|\le2^T+|\mathsf F||\mathsf U|+|\mathsf F||\mathsf W|(2T+1)+2N(1+b_{\mathfrak L})\le N(2T+2b_{\mathfrak L}+4)\le2Nq,
\]
and the address arrays have $|\mathsf F||\mathsf U|+|\mathsf F||\mathsf W|(2T+4+|C_P|)\le Nq$ digits.

\emph{The formula.} Let $\Gamma(\kappa\sqcup\alpha)=[\alpha=\alpha_\kappa]$, of plain size $\le s$ by hypothesis, and $\Psi(\alpha\sqcup\beta)=\prod_o[\beta_o=G_o(\alpha)]$, which by Lemma~\ref{b2:lem:plain}(h) (no auxiliary digits, the $|\mu|$ ternary output factors) has plain size $\le n+|\mu|$. Put
\[
 \Phi(\kappa\sqcup\beta)=\sum_{\alpha}\Gamma(\kappa\sqcup\alpha)\,\Psi(\alpha\sqcup\beta).
\]
By Lemma~\ref{b2:lem:plain}(e), (b), (c), $\Phi$ has plain size $\le s+n+|\mu|+Nq\le s+74Nq^3+3Nq\le s+75Nq^3\le s+Nq^{50}+Nq^{100}$, and for $\kappa\in\mathcal G$, $\Phi(\kappa\sqcup\beta)=\Psi(\alpha_\kappa\sqcup\beta)=[\beta=\beta(\mathfrak p_\kappa)]$ by \eqref{r2:eq:out}. Together with the validity and the value of $\mathfrak p_\kappa$ $(\kappa\in\mathcal G)$ this proves Proposition~\ref{lp:inp:reindex}.\qed

\paragraph{Proof of Proposition~\ref{lp:inp:route}}\label{r3:par:route}
In this paragraph, we prove Proposition~\ref{lp:inp:route}. We use the site programs of Definition~\ref{b2:def:prog} over $G_T$ and their translated formulas (Lemma~\ref{b2:lem:gates}), the sorting of Lemma~\ref{p2:lem:sortrec} carried out at every site (Lemma~\ref{r3:lem:site}), and the transfer $\nu_*$ of \S\ref{lr:par:layout}.

We first prove the existence of permutations meeting all large rectangles (Lemma~\ref{r3:lem:perm}), the approximate matching along them with its program (Lemma~\ref{r3:lem:match}), the existence of separating maps (Lemma~\ref{r3:lem:hash}) and the injective placement of few marked positions by successive separation (Lemma~\ref{r3:lem:sep}), and a count of residues in intervals (Lemma~\ref{r3:lem:res}).

Then we define the three steps of $\psi_\kappa$, prove the color counts (Lemma~\ref{r3:lem:stages}), and prove (a) and (b). Throughout, $u_0,\dots,u_{T-1}$ are the unit vectors of $G_T$, gates may have any operation $\F^2\to\F$, and a \emph{copy} of a reference $\rho$ is the gate with $\mathrm{op}(w_0,w_1)=w_0$ and both references $\rho$.

\begin{lemma}[Sitewise programs]\label{r3:lem:site}
Let $P$ be a site program over $G_T$ on $\iota$ with gates $Y$ and evaluation $y(v)$, and let $P_0$ be a site program for $T=0$ on $\iota\sqcup Y$ with gates $Y_0$ and evaluation $y_0$. Replacing every reference $\rho$ of $P_0$ by $(0,\rho)$ and appending to $P$ gives a site program over $G_T$ on $\iota$ whose gates in $Y_0$ have the values $y_0\bigl((v\sqcup y(v))(g)\bigr)$ at every site $g$.
\end{lemma}
\begin{proof}
Write $P_0=(y'_k,\mathrm{op}'_k,(0,\rho_k),(0,\rho'_k))_{k<m_0}$ with $\rho_k,\rho'_k\in\iota\sqcup Y\sqcup\{y'_0,\dots,y'_{k-1}\}$ ($G_0=\{0\}$). The concatenation has the gates $Y\sqcup Y_0$, and its $k$-th appended gate refers to $(0,\rho_k),(0,\rho'_k)\in G_T\times(\iota\sqcup Y\sqcup\{y'_0,\dots,y'_{k-1}\})$, i.e.\ to digits and earlier gates; so it is a site program over $G_T$ on $\iota$.

By \eqref{b2:eq:gate}, its evaluation $\tilde y$ restricts to $y(v)$ on $Y$ (the gates of $P$ refer only to $\iota\sqcup Y$), and, with $w=v\sqcup y(v)$ and $(0,\rho)$ evaluated at the offset $0$,
\[
 \tilde y(g)_{y'_k}=\mathrm{op}'_k\bigl((w\sqcup\tilde y|_{Y_0})(g)_{\rho_k},\,(w\sqcup\tilde y|_{Y_0})(g)_{\rho'_k}\bigr)\qquad(g\in G_T,\ k<m_0).
\]
For $T=0$ this is the recursion \eqref{b2:eq:gate} defining $y_0$ at the input $w(g)\in\F^{\iota\sqcup Y}$; induction on $k$ gives $\tilde y(g)_{y'_k}=y_0(w(g))_{y'_k}$ for all $g$.
\end{proof}
In particular, Lemma~\ref{p2:lem:sortrec} applies at every site: for registers of $P$ at offset $0$, for every input and every site $g$ there is a permutation $\varrho_g$ with the properties stated there.

\begin{lemma}[Permutations meeting rectangles]\label{r3:lem:perm}
Let $J$ be a finite set, $N'=|J|\ge1$, $q\ge1$, $\eta=\lfloor N'/q\rfloor+1$ and $M=2q^2$. There are permutations $\pi_1,\dots,\pi_M$ of $J$ such that for all $A,A'\subseteq J$ with $|A|=|A'|=\eta$ there are $i\in[1,M]$ and $j\in A$ with $\pi_i(j)\in A'$.
\end{lemma}
\begin{proof}
If $\eta>N'$ there is nothing to prove; let $\eta\le N'$ and $x=N'/\eta$, so $1\le x<q$. For fixed $A,A'$ of size $\eta$, $\pi(A)$ is a set of size $\eta$, each such set arising from $\eta!(N'-\eta)!$ permutations; hence
\[
 \frac{|\{\pi:\pi(A)\cap A'=\emptyset\}|}{N'!}=\binom{N'-\eta}{\eta}\binom{N'}{\eta}^{-1}=\prod_{k<\eta}\frac{N'-\eta-k}{N'-k}\le\Bigl(1-\frac\eta{N'}\Bigr)^\eta\le e^{-\eta^2/N'}=e^{-\eta/x}
\]
(the product is $0$ if $2\eta>N'$, and $(N'-\eta-k)N'\le(N'-\eta)(N'-k)$). As $\eta^\eta/\eta!\le e^\eta$, $\binom{N'}{\eta}\le(eN'/\eta)^\eta=(ex)^\eta$. So the number of $M$-tuples of permutations for which some pair $(A,A')$ violates the assertion is at most
\[
 (N'!)^M\binom{N'}{\eta}^2e^{-M\eta/x}\le(N'!)^M\exp\Bigl(\frac\eta x\bigl(2x(1+\ln x)-M\bigr)\Bigr)<(N'!)^M,
\]
since $1+\ln x\le x$ gives $2x(1+\ln x)\le2x^2<2q^2=M$. Hence some $M$-tuple satisfies the assertion.
\end{proof}

Fix $J,N',q,\eta,M$ and $\pi_1,\dots,\pi_M$ as in Lemma~\ref{r3:lem:perm}, and $b'\in\N$. The elements of $J$ serve both as positions of \emph{records} and as positions of \emph{places}. For $r,s:J\to\F$ (presence of records and of places) and $c,\lambda:J\to\F^{b'}$ (their keys) put $U^0=\{j:r(j)=1\}$, $V^0=\{p:s(p)=1\}$ and, for $i=1,\dots,M$,
\begin{equation}\label{r3:eq:greedy}
 \begin{gathered}
 m_i(j)=\bigl[j\in U^{i-1},\ \pi_i(j)\in V^{i-1},\ c(j)=\lambda(\pi_i(j))\bigr],\\
 U^i=U^{i-1}\smallsetminus m_i^{-1}(1),\qquad V^i=V^{i-1}\smallsetminus\pi_i(m_i^{-1}(1)).
 \end{gathered}
\end{equation}
Let $\mu(j)=\pi_i(j)$ if $m_i(j)=1$, and $\mu(j)=\bot$ if $m_i(j)=0$ for all $i$.

\begin{lemma}[Approximate matching]\label{r3:lem:match}
\begin{itemize}
\item[(a)] For every $j$ at most one $m_i(j)$ equals $1$; $\mu$ is an injective partial map with domain $U^0\smallsetminus U^M$ and image $V^0\smallsetminus V^M$, and $c(j)=\lambda(\mu(j))$ on its domain.
\item[(b)] For every $\gamma\in\F^{b'}$: $q\,|\{j\in U^M:c(j)=\gamma\}|\le N'$ or $q\,|\{p\in V^M:\lambda(p)=\gamma\}|\le N'$.
\item[(c)] Let a site program over $G_T$ have references $\varrho_j,\varsigma_p$, registers $\kappa_j,\lambda_p$ of width $b'$ $(j,p\in J)$ and references $\theta_{j,v}$ $(j\in J,v\in K)$, $K$ a finite set. It extends by at most $2MN'(b'+|K|+3)$ gates, among them gates $\mathsf u_j,\mathsf m_p,\mathsf Y_{p,v}$ such that for every input and every site, with $r,s,c,\lambda,y$ the values there of $\varrho,\varsigma,\vec\kappa,\vec\lambda,\theta$ and $\mu,U^M$ as above,
\[
 \mathsf u_j=[j\in U^M],\qquad\mathsf m_p=[p\in\mu(J)],\qquad\mathsf Y_{p,v}=\mu_*\bigl(y(\cdot,v)\bigr)(p).
\]
\end{itemize}
\end{lemma}
\begin{proof}
(a) The sets $U^i$, $V^i$ decrease in $i$. If $m_{i'}(j)=m_i(j)=1$ with $i'<i$, then $j\notin U^{i'}\supseteq U^{i-1}$, contradicting $m_i(j)=1$. Let $\mu(j)=\mu(j')=p$ with $m_i(j)=m_{i'}(j')=1$, $i\le i'$. \[
 i=i' \Longrightarrow \pi_i(j)=\pi_i(j'),\quad j=j'.
\]
If $i<i'$, then $p\notin V^i\supseteq V^{i'-1}$, contradicting $m_{i'}(j')=1$. The domain and the image are the elements removed from $U^0$ and $V^0$, and $c(j)=\lambda(\pi_i(j))$ by \eqref{r3:eq:greedy}.

(b) Let $X=\{j\in U^M:c(j)=\gamma\}$, $X'=\{p\in V^M:\lambda(p)=\gamma\}$, and assume $q|X|>N'$ and $q|X'|>N'$, i.e.\ $|X|,|X'|\ge\eta$. Lemma~\ref{r3:lem:perm} for subsets of size $\eta$ gives $i$ and $j\in X$ with $p=\pi_i(j)\in X'$. Then $j\in U^M\subseteq U^{i-1}$, $p\in V^M\subseteq V^{i-1}$, $c(j)=\gamma=\lambda(p)$, so $m_i(j)=1$ and $j\notin U^i\supseteq U^M$, a contradiction.

(c) Put $\mathsf U^0_j=\varrho_j$, $\mathsf V^0_p=\varsigma_p$ (references). For $i=1,\dots,M$ and $j\in J$, with $p=\pi_i(j)$: the gates $E_t=1\oplus\kappa_{j,t}\oplus\lambda_{p,t}$ $(t<b')$, their conjunction $E$ ($b'-1$ gates; $E=\mathbf1$ if $b'=0$), $\mathsf m^i_j=(\mathsf U^{i-1}_j\wedge\mathsf V^{i-1}_p)\wedge E$, $\mathsf U^i_j=\mathsf U^{i-1}_j\wedge\neg\mathsf m^i_j$, $\mathsf V^i_p=\mathsf V^{i-1}_p\wedge\neg\mathsf m^i_j$; at most $2b'+4$ gates.

As $p=\pi_i(j)$ runs over $J$ with $j$, by induction on $i$ the values are $[j\in U^i]$, $[p\in V^i]$, $m_i(j)$: for $i=0$ these are $r(j)=[j\in U^0]$, $s(p)=[p\in V^0]$; if they hold for $i-1$, then
\[
 E=\prod_t[c(j)_t=\lambda(p)_t]=[c(j)=\lambda(p)],
\]
so $\mathsf m^i_j=m_i(j)$ by \eqref{r3:eq:greedy}, and, as $\pi_i$ is a bijection, $p\in\pi_i(m_i^{-1}(1))\iff m_i(j)=1$; hence
\[
 \mathsf U^i_j=[j\in U^{i-1}]\,(1-m_i(j))=[j\in U^i],\qquad\mathsf V^i_p=[p\in V^{i-1}]\,(1-m_i(j))=[p\in V^i].
\]
Put $\mathsf u_j=\mathsf U^M_j$, $\mathsf m_p=\varsigma_p\wedge\neg\mathsf V^M_p$ and $\mathsf Y_{p,v}=\bigvee_{i\le M}\bigl(\mathsf m^i_{\pi_i^{-1}(p)}\wedge\theta_{\pi_i^{-1}(p),v}\bigr)$ ($2M$ gates). By (a), $m_i(\pi_i^{-1}(p))=1$ for at most one $i$, and then $\mu^{-1}(p)=\pi_i^{-1}(p)$; hence $\mathsf Y_{p,v}=y(\mu^{-1}(p),v)$ if $p\in\mu(J)$ and $0$ otherwise, which is $\mu_*(y(\cdot,v))(p)$. Gates: $MN'(2b'+4)+N'+2MN'|K|\le2MN'(b'+|K|+3)$.
\end{proof}

For a finite set $J$, a map $g:J\to[L]$ and $A\subseteq J$ put $D_g(A)=\{j\in A:\exists j'\in A\smallsetminus\{j\},\ g(j')=g(j)\}$. Then $D_g(A)\subseteq A$, and $A'\subseteq A$ implies $D_g(A')\subseteq D_g(A)$.

\begin{lemma}[Separating maps]\label{r3:lem:hash}
Let $J$ be a finite set and $a\ge1$, $i\in\N$ with $|J|\le2^ia$; put $d=i+4$ and $L=256a$. There are $g_0,\dots,g_{d-1}:J\to[L]$ such that every $A\subseteq J$ with $1\le|A|\le a$ has some $r<d$ with $2|D_{g_r}(A)|\le|A|$.
\end{lemma}
\begin{proof}
Fix $A=\{j_1,\dots,j_n\}$ with $1\le n\le a$ and put $n'=\lfloor n/4\rfloor+1$. For $g:J\to[L]$ let $R_g=\{k\le n:g(j_k)\in g(\{j_1,\dots,j_{k-1}\})\}$. Then
\[
 |R_g|=n-|g(A)|=\sum_{l<L}\bigl(|A\cap g^{-1}(l)|-1\bigr)_+\ge\tfrac12|D_g(A)|,
\]
since $D_g(A)$ is the union of the sets $A\cap g^{-1}(l)$ with at least two elements, and $m-1\ge m/2$ for $m\ge2$. Thus $2|D_g(A)|>n$ implies $|R_g|>n/4$, i.e.\ $|R_g|\ge n'$. For a fixed $R\subseteq[1,n]$ with $|R|=n'$, choosing $g(j_1),\dots,g(j_n)$ in turn, the value $g(j_k)$, $k\in R$, lies in a set of at most $k-1<n$ elements; so at most $L^{|J|}(n/L)^{n'}\le L^{|J|}(n/L)^{n/4}$ maps $g$ have $R\subseteq R_g$ (as $n/L\le1/256<1$). Summing over the at most $2^n$ sets $R$, and putting $\varrho=n/a\in(0,1]$,
\[
 \bigl|\{(g_r)_{r<d}:\ 2|D_{g_r}(A)|>n\ (r<d)\}\bigr|\le L^{d|J|}\bigl(2^n(n/L)^{n/4}\bigr)^d=L^{d|J|}\bigl(\varrho^{1/4}/2\bigr)^{nd}.
\]
There are $\binom{|J|}{n}\le(e|J|/n)^n\le(e2^i/\varrho)^n$ sets $A$ of size $n$. As $d=i+4\ge4$ and $\varrho\le1$, the number of $d$-tuples violating the assertion is at most
\[
 L^{d|J|}\sum_{n=1}^{a}\bigl(e\,2^i\varrho^{-1}\varrho^{d/4}2^{-d}\bigr)^n\le L^{d|J|}\sum_{n\ge1}\Bigl(\frac e{16}\Bigr)^n=L^{d|J|}\frac e{16-e}<L^{d|J|}.\qedhere
\]
\end{proof}

\begin{lemma}[Placement by successive separation]\label{r3:lem:sep}
Let $J,a,i,d,L,g_0,\dots,g_{d-1}$ be as in Lemma~\ref{r3:lem:hash}, $k\in\N$ with $a\le2^k$, $J'=[d]\times[L]$, so $|J'|=256(i+4)a$. For $S\subseteq J$ let $A_0=S$, $A_{t+1}=D_{g_{\bar t}}(A_t)$ with $\bar t=t\bmod d$ $(t<d(k+1))$, and for $j\in S\smallsetminus A_{d(k+1)}$ let $\tau(j)$ be the $t$ with $j\in A_t\smallsetminus A_{t+1}$ and
\[
 \nu_S(j)=(\overline{\tau(j)},g_{\overline{\tau(j)}}(j))\in J'.
\]
\begin{itemize}
\item[(a)] $\nu_S$ is injective on $S\smallsetminus A_{d(k+1)}$, and if $|S|\le a$ then $A_{d(k+1)}=\emptyset$.
\item[(b)] Let a site program over $G_T$ have references $f_j$ and $\theta_{j,v}$ $(j\in J$, $v\in K)$. It extends by at most $6d(k+1)|J|+2d|J||K|$ gates, among them gates $\mathsf Z_{(r,l),v}$ $((r,l)\in J'$, $v\in K)$ with value $(\nu_S)_*(y(\cdot,v))(r,l)$ at every site, where $S=\{j:f_j=1\}$, $y$ is the value of $\theta$ there, and $\nu_S$ is taken on $S\smallsetminus A_{d(k+1)}$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) As $A_{t+1}\subseteq A_t$, $\tau$ is well defined. Let $j\ne j'$ with $\nu_S(j)=\nu_S(j')=(r,l)$ and $\tau(j)\le\tau(j')$. Then $j'\in A_{\tau(j')}\subseteq A_{\tau(j)}$ and $g_r(j')=l=g_r(j)$ with $r=\overline{\tau(j)}$, so $j\in D_{g_r}(A_{\tau(j)})=A_{\tau(j)+1}$, contradicting the definition of $\tau(j)$. Let $|S|\le a$.

For $k'\le k$ let $A=A_{dk'}\ne\emptyset$; Lemma~\ref{r3:lem:hash} gives $r<d$ with $2|D_{g_r}(A)|\le|A|$, and by monotonicity $A_{d(k'+1)}\subseteq A_{dk'+r+1}=D_{g_r}(A_{dk'+r})\subseteq D_{g_r}(A)$. Hence $|A_{dk'}|\le2^{-k'}|S|$ for all $k'\le k+1$, and $|A_{d(k+1)}|\le2^{-k-1}a<1$.

(b) Put $\mathsf A^0_j=f_j$. For $t<d(k+1)$, $r=\bar t$, and each $l<L$ with $g_r^{-1}(l)=\{j_1,\dots,j_h\}\ne\emptyset$: $\sigma_1=\mathsf A^t_{j_1}$, $\delta_1=\mathbf0$ and $\delta_e=\delta_{e-1}\vee(\sigma_{e-1}\wedge\mathsf A^t_{j_e})$, $\sigma_e=\sigma_{e-1}\vee\mathsf A^t_{j_e}$ $(2\le e\le h)$; given $\mathsf A^t_j=[j\in A_t]$, induction on $e$ gives $\sigma_e=[|A_t\cap\{j_1,\dots,j_e\}|\ge1]$, $\delta_e=[|A_t\cap\{j_1,\dots,j_e\}|\ge2]$ (a set meets $\{j_1,\dots,j_e\}$ in $\ge2$ points iff it meets $\{j_1,\dots,j_{e-1}\}$ in $\ge2$ points, or in $\ge1$ point and contains $j_e$), so $\delta_h=[|A_t\cap g_r^{-1}(l)|\ge2]=:\Delta_l$; then $\mathsf A^{t+1}_j=\mathsf A^t_j\wedge\Delta_{g_r(j)}$ and $\mathsf E^t_j=\mathsf A^t_j\wedge\neg\Delta_{g_r(j)}$.

By induction on $t$, $\mathsf A^t_j=[j\in A_t]$ and $\mathsf E^t_j=[\tau(j)=t]$: $\mathsf A^0_j=f_j=[j\in S]$, and if $\mathsf A^t_j=[j\in A_t]$, then $\mathsf A^{t+1}_j=[j\in A_t,\ |A_t\cap g_r^{-1}(g_r(j))|\ge2]=[j\in D_{g_r}(A_t)]=[j\in A_{t+1}]$ and $\mathsf E^t_j=[j\in A_t\smallsetminus A_{t+1}]=[\tau(j)=t]$; at most $5|J|$ gates per $t$.

Further $\mathsf P_{r,j}=\bigvee_{t\equiv r}\mathsf E^t_j$ ($k$ gates; value $[j\notin A_{d(k+1)},\ \overline{\tau(j)}=r]$) and $\mathsf Z_{(r,l),v}=\bigvee_{j\in g_r^{-1}(l)}(\mathsf P_{r,j}\wedge\theta_{j,v})$ ($\le2|g_r^{-1}(l)|$ gates). The terms with value $1$ have $\nu_S(j)=(r,l)$; by (a) there is at most one such $j$, so $\mathsf Z_{(r,l),v}=(\nu_S)_*(y(\cdot,v))(r,l)$. Gates: $5d(k+1)|J|+dk|J|+2d|J||K|$.
\end{proof}

\begin{lemma}[Residues in intervals]\label{r3:lem:res}
Let $t\le T$, $m=2^t$, $\iota:[m]\to G_T$, $\iota(j)=\sum_{\tau<t}j_\tau w_\tau$ ($j_\tau$ the binary digits of $j$) for linearly independent $w_0,\dots,w_{t-1}\in G_T$, and $H=\iota([m])$. Let $n:G_T\to\N$, $I(h)\subseteq\N$ an interval of $n(h)$ consecutive integers $(h\in G_T)$, and $X\subseteq G_T\times\N$ with $p\in I\bigl(g+\iota(p\bmod m)\bigr)$ for $(g,p)\in X$. Then for every $g$,
\[
 m\,|\{p:(g,p)\in X\}|\le\sum_{h\in H}n(g+h)+m(m-1).
\]
\end{lemma}
\begin{proof}
If $p_1<\dots<p_e$ lie in an interval of $n'$ integers and are congruent modulo $m$, then $(e-1)m\le p_e-p_1\le n'-1$, so $me\le n'+m-1$. Now $\{p:(g,p)\in X\}\subseteq\bigcup_{j<m}\{p\in I(g+\iota(j)):p\equiv j\bmod m\}$, and $\iota$ is a bijection $[m]\to H$.
\end{proof}

\emph{Parameters.} Let $c_0=7680$ and let $T,B,\pi,q,b,R$ satisfy \eqref{lp:eq:routenum}. Put $N=B\pi$, $Q=[B]\times[\pi]$, $\mathrm{ix}:Q\to[N]$, $\mathrm{ix}(\gamma,p')=\gamma\pi+p'$ (a bijection), $t_1=\lfloor T/2\rfloor$, $t_2=T-t_1$, $m_s=2^{t_s}$,
\[
 \iota_1(j)=\sum_{\tau<t_1}j_\tau u_\tau,\quad\iota_2(j)=\sum_{\tau<t_2}j_\tau u_{t_1+\tau},\quad H_s=\iota_s([m_s]),\quad\delta_s(p)=\iota_s(p\bmod m_s)\ \ (p\in[N]),
\]
with $j_\tau$ the binary digits of $j$; every $h\in G_T$ is $h_1+h_2$ with unique $h_s\in H_s$. Let $M=2q^2$ and $\pi_1,\dots,\pi_M$ be given by Lemma~\ref{r3:lem:perm} for $J=[N]$; let $i=\lfloor\log_2q\rfloor+1$, $a=\min(N,\lfloor2BN/q\rfloor)$, $d=i+4$, $L=256a$, $g_0,\dots,g_{d-1}$ given by Lemma~\ref{r3:lem:hash} for $J=[N]$, $J'=[d]\times[L]$, and $w$ least with $2^w\ge N$. Then
\begin{equation}\label{r3:eq:num}
 8q\le N\le2^T,\quad1\le a\le N\le2^ia,\quad w\le T,\quad m_1+m_2-1<3\cdot2^{t_1},\quad3qB2^{t_1}\le\tfrac38N,\quad3|J'|\le R .
\end{equation}
Indeed $N\ge qB2^{t_1+3}\ge8q$; $\lfloor2BN/q\rfloor\ge16$; if $a<N$, then $a\ge2BN/q-1\ge BN/q\ge N/q$ and $2^i>q$ give $2^ia>N$; $m_2\le2^{t_1+1}$; $qB2^{t_1+3}\le N$; and $|J'|=256(\lfloor\log_2q\rfloor+5)a\le1280(\lfloor\log_2q\rfloor+1)\cdot2BN/q$, so $q\cdot3|J'|\le c_0(\lfloor\log_2q\rfloor+1)B(B\pi)\le qR$. Fix an injection $\rho:[3]\times J'\hookrightarrow[R]$.

\emph{The three steps.} Let $\kappa:G_T\times Q\to\F^b$ satisfy the two conditions of~(a), and $\mathrm{col}(o)=\mathrm{num}\,\kappa(o)$. For $s=1,2,3$ we define the \emph{records of step $s$}: $r_s:G_T\times[N]\to\F$, $c_s:G_T\times[N]\to\F^b$ and $\omega_s:P_s\to G_T\times Q$ on $P_s=\{r_s=1\}$; the \emph{places of step $s$} at $g$: $\varsigma_s(g,\cdot):[N]\to\F$ and $\lambda_s(g,\cdot):[N]\to\F^b$; the map $\mu_{s,g}$ of \eqref{r3:eq:greedy} for $J=[N]$, $b'=b$ and $(r,c,s,\lambda)=(r_s,c_s,\varsigma_s,\lambda_s)(g,\cdot)$; the set $U_{s,g}=\{p:r_s(g,p)=1\}\smallsetminus\mathrm{dom}\,\mu_{s,g}$; and $\nu_{s,g}=\nu_{U_{s,g}}$ of Lemma~\ref{r3:lem:sep} for $J=[N]$, $k=T$.
\begin{itemize}
\item[(S1)] $r_1\equiv1$, $c_1(g,p)=\kappa(g,\mathrm{ix}^{-1}p)$, $\omega_1(g,p)=(g,\mathrm{ix}^{-1}p)$.
\item[(S2)] Places for $s\le2$: let $k_s(g,p)=\mathrm{num}\,c_s(g,p)$ if $p<N$, $r_s(g,p)=1$, and $k_s(g,p)=2^{b+1}-1$ otherwise $(p<2^w)$; let $(k^*_{s,p}(g))_{p<2^w}$ be its nondecreasing rearrangement, $\varsigma_s(g,p)=[k^*_{s,p}(g)<2^b]$ and $\lambda_s(g,p)$ the first $b$ binary digits of $k^*_{s,p}(g)$ $(p<N)$. Places for $s=3$: $\varsigma_3\equiv1$ and $\lambda_3(g,\mathrm{ix}(\gamma,p'))$ the binary digits of $\gamma$ ($\gamma<B\le2^b$).
\item[(S3)] For $s\le2$, with $h=g+\delta_s(p)$: $r_{s+1}(g,p)=[p\in\mu_{s,h}([N])]$, $c_{s+1}(g,p)=\lambda_s(h,p)$, $\omega_{s+1}(g,p)=\omega_s\bigl(h,\mu_{s,h}^{-1}(p)\bigr)$.
\end{itemize}
Let $n_{s,\gamma}(g)=|\{p:r_s(g,p)=1,\ \mathrm{num}\,c_s(g,p)=\gamma\}|$, $U_s=\{(g,p):p\in U_{s,g}\}$ and $D_s=\{(g,p):p\in\mathrm{dom}\,\mu_{s,g}\}$.

\begin{lemma}[Color counts]\label{r3:lem:stages}
Let $\kappa$ satisfy the two conditions of~(a) and $s\in\{1,2,3\}$.
\begin{itemize}
\item[(i)] $\omega_s$ is injective, $\mathrm{num}\,c_s(g,p)=\mathrm{col}(\omega_s(g,p))<B$ on $P_s$, $P_s=U_s\sqcup D_s$, and $\omega_{s+1}(P_{s+1})=\omega_s(D_s)$ $(s\le2)$.
\item[(ii)] For $s\le2$, $h\in G_T$, $\gamma<B$, the set $I_{s,\gamma}(h)=\{p<N:\varsigma_s(h,p)=1,\ \mathrm{num}\,\lambda_s(h,p)=\gamma\}$ is an interval of $n_{s,\gamma}(h)$ integers.
\item[(iii)] $n_{3,\gamma}(g)\le\pi+m_1+m_2-1$ for all $g$ and $\gamma$.
\item[(iv)] $|U_{s,g}|\le a$ for all $g$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Induction on $s$; $s=1$ is (S1) and the hypothesis $\mathrm{col}<B$. $P_s=U_s\sqcup D_s$ as $\mathrm{dom}\,\mu_{s,g}\subseteq\{r_s(g,\cdot)=1\}$ (Lemma~\ref{r3:lem:match}(a)). For $s\le2$ the map $\beta(g,p)=(g+\delta_s(p),\mu_{s,g+\delta_s(p)}^{-1}(p))$ is a bijection $P_{s+1}\to D_s$ with inverse $(h,j)\mapsto(h+\delta_s(\mu_{s,h}(j)),\mu_{s,h}(j))$ (as $2\delta_s(p)=0$), $\omega_{s+1}=\omega_s\circ\beta$, and $c_{s+1}(g,p)=\lambda_s(h,\mu_{s,h}(j))=c_s(h,j)$ for $(h,j)=\beta(g,p)$ by Lemma~\ref{r3:lem:match}(a).

As $D_s\subseteq P_s$, the assertions for $s$ give: $\omega_{s+1}=\omega_s\circ\beta$ is injective with image $\omega_s(D_s)$, and $\mathrm{num}\,c_{s+1}(g,p)=\mathrm{num}\,c_s(\beta(g,p))=\mathrm{col}(\omega_s(\beta(g,p)))=\mathrm{col}(\omega_{s+1}(g,p))<B$ on $P_{s+1}$; with the decomposition $P_{s+1}=U_{s+1}\sqcup D_{s+1}$ shown above, (i) holds for $s+1$.

(ii) By (i) and $B\le2^b$, the values $k_s(h,p)$ $(p<2^w)$ are the colors of the records of step $s$ at $h$, all $<2^b$, and $2^{b+1}-1$ at the other $2^w-|P_s\cap(\{h\}\times[N])|$ positions. The rearrangement is nondecreasing, so the positions with $k^*_{s,p}(h)=\gamma$ form an interval of $n_{s,\gamma}(h)$ integers in $[0,|P_s\cap(\{h\}\times[N])|)\subseteq[N]$; and for $p<N$, $k^*_{s,p}(h)\in[2^b)\cup\{2^{b+1}-1\}$, so $\varsigma_s(h,p)=1$ iff $k^*_{s,p}(h)<2^b$, and then $\mathrm{num}\,\lambda_s(h,p)=k^*_{s,p}(h)$.

(iii) By (i) $n_{s,\gamma}=0$ for $\gamma\ge B$; let $\gamma<B$ and $s\le2$. Let $X=\{(g,p)\in P_{s+1}:\mathrm{num}\,c_{s+1}(g,p)=\gamma\}$. For $(g,p)\in X$ and $h=g+\iota_s(p\bmod m_s)$, $p\in\mu_{s,h}([N])$ gives $\varsigma_s(h,p)=1$ and $\mathrm{num}\,\lambda_s(h,p)=\gamma$, i.e.\ $p\in I_{s,\gamma}(h)$. Lemma~\ref{r3:lem:res} with (ii) gives
\[
 m_s\,n_{s+1,\gamma}(g)\le\sum_{h\in H_s}n_{s,\gamma}(g+h)+m_s(m_s-1)\qquad(g\in G_T,\ s=1,2).
\]
Using it for $s=2$, then for $s=1$ at the points $g+h_2$, and $m_1m_2=2^T$,
\[
 2^Tn_{3,\gamma}(g)\le\sum_{h_2\in H_2}\sum_{h_1\in H_1}n_{1,\gamma}(g+h_1+h_2)+2^T(m_1+m_2-2)=|\mathrm{col}^{-1}(\gamma)|+2^T(m_1+m_2-2),
\]
and $|\mathrm{col}^{-1}(\gamma)|\le(\pi+1)2^T$ by hypothesis.

(iv) For $\gamma<B$ let $X_\gamma=\{p\in U_{s,g}:\mathrm{num}\,c_s(g,p)=\gamma\}$, $Y_\gamma=\{p:\varsigma_s(g,p)=1,\ \mathrm{num}\,\lambda_s(g,p)=\gamma\}$ and $X'_\gamma=Y_\gamma\smallsetminus\mu_{s,g}([N])$. By Lemma~\ref{r3:lem:match}(a), $\mu_{s,g}$ maps the matched records of color $\gamma$ bijectively onto $Y_\gamma\cap\mu_{s,g}([N])$, so $|X_\gamma|-|X'_\gamma|=n_{s,\gamma}(g)-|Y_\gamma|$.

This is $0$ for $s\le2$ by (ii), and $\le m_1+m_2-1$ for $s=3$ by (iii), as $Y_\gamma=\mathrm{ix}(\{\gamma\}\times[\pi])$. By Lemma~\ref{r3:lem:match}(b) for the key with digits of $\gamma$, $q\min(|X_\gamma|,|X'_\gamma|)\le N$; hence $q|X_\gamma|\le N+q(m_1+m_2-1)$. By (i) every $p\in U_{s,g}$ lies in some $X_\gamma$, $\gamma<B$, so by \eqref{r3:eq:num}
\[
 q|U_{s,g}|\le BN+3qB2^{t_1}\le BN+\tfrac38N\le2BN .
\]
As also $|U_{s,g}|\le N$, $|U_{s,g}|\le\min(N,\lfloor2BN/q\rfloor)=a$.
\end{proof}

\emph{The map $\psi$.} Let $\kappa$ satisfy the two conditions of (a). By Lemma~\ref{r3:lem:stages}(i),
\[
 G_T\times Q=\omega_1(P_1)=\omega_1(U_1)\sqcup\omega_2(U_2)\sqcup\omega_3(U_3)\sqcup\omega_3(D_3),
\]
and by Lemma~\ref{r3:lem:stages}(iv) and Lemma~\ref{r3:lem:sep}(a) (with $a\le N\le2^T$), $\nu_{s,g}$ is defined and injective on $U_{s,g}$. Put
\[
 \psi_\kappa(\omega_s(g,p))=\bigl(g,\rho(s,\nu_{s,g}(p))\bigr)\ \ ((g,p)\in U_s),\qquad\psi_\kappa(\omega_3(g,p))=\bigl(g,\mathrm{ix}^{-1}(\mu_{3,g}(p))\bigr)\ \ ((g,p)\in D_3),
\]
with $\rho(s,\cdot)\in[R]$ and $\mathrm{ix}^{-1}(\cdot)\in Q$ in $Q\sqcup[R]$. For every other $\kappa$ put $\psi_\kappa(g,o)=(g,o)$.

\emph{Proof of (a).} Let $\kappa$ satisfy the conditions of (a). The four parts of $G_T\times Q$ are mapped into the disjoint sets $G_T\times\rho(\{s\}\times J')$ $(s=1,2,3)$ and $G_T\times Q$. On $\omega_s(U_s)$, $(g,\rho(s,\nu_{s,g}(p)))$ determines $g$, then $p$ ($\rho$, $\nu_{s,g}$ injective), then $\omega_s(g,p)$; on $\omega_3(D_3)$, $(g,\mathrm{ix}^{-1}\mu_{3,g}(p))$ determines $g$ and $p$ (Lemma~\ref{r3:lem:match}(a)).

So $\psi_\kappa$ is injective. If $\psi_\kappa(o)=(g,(\gamma,p'))$, then $o=\omega_3(g,p)$ with $\mu_{3,g}(p)=\mathrm{ix}(\gamma,p')$, so $c_3(g,p)=\lambda_3(g,\mathrm{ix}(\gamma,p'))$ has the digits of $\gamma$ and $\mathrm{num}\,\kappa(o)=\mathrm{num}\,c_3(g,p)=\gamma$ by Lemma~\ref{r3:lem:stages}(i).

\emph{The program for (b).} Let $K$ be a finite set, $W=|K|$, and $\iota$ the digit set of (b). We define a site program over $G_T$ on $\iota$; for an input $x$ we write $y_v(o)=x(o_1)(o_2^{(1)},v)$ $(o\in G_T\times Q)$.
\begin{itemize}
\item[(Q1)] $\mathbf0,\mathbf1$; the references $R^1_p=(0,\mathbf1)$, $C^1_{p,\tau}=(0,(\mathrm{ix}^{-1}p,\tau))$ $(\tau<b)$, $Y^1_{p,v}=(0,((\mathrm{ix}^{-1}p)^{(1)},v))$ $(p<N,v\in K)$.
\item[(Q2)] For $s\le2$: the gates $\neg R^s_p$ and $C^s_{p,\tau}\vee\neg R^s_p$; the key registers $\kappa_p=(C^s_{p,\tau}\vee\neg R^s_p)_{\tau<b}$ followed by $\neg R^s_p$ $(p<N)$ and the constant registers of value $2^{b+1}-1$ $(N\le p<2^w)$; Lemma~\ref{p2:lem:sortrec}(a) at every site (Lemma~\ref{r3:lem:site}) with $u=w$, widths $b+1$ and $0$, giving registers $\kappa^*_p$; and $\Sigma_p=\neg\kappa^*_{p,b}$, $\Lambda_p=(\kappa^*_{p,\tau})_{\tau<b}$ $(p<N)$. For $s=3$: $\Sigma_p=\mathbf1$ and $\Lambda_{\mathrm{ix}(\gamma,p')}$ the constant register with the digits of $\gamma$.
\item[(Q3)] Lemma~\ref{r3:lem:match}(c) with $J=[N]$, $b'=b$ and $(\varrho,\varsigma,\kappa,\lambda,\theta)=(R^s,\Sigma,C^s,\Lambda,Y^s)$: gates $\mathsf u^s_p,\mathsf m^s_p,\mathsf Y^s_{p,v}$.
\item[(Q4)] Lemma~\ref{r3:lem:sep}(b) with $J=[N]$, $k=T$, $f=\mathsf u^s$, $\theta=Y^s$: gates $\mathsf Z^s_{j',v}$ $(j'\in J')$.
\item[(Q5)] For $s\le2$: $R^{s+1}_p$, $C^{s+1}_{p,\tau}$, $Y^{s+1}_{p,v}$ the copies of $\mathsf m^s_p$, $\Lambda_{p,\tau}$, $\mathsf Y^s_{p,v}$ at the offset $\delta_s(p)$.
\end{itemize}
The steps are carried out for $s=1,2,3$ in turn, (Q5) after (Q4). The \emph{outputs} are $O_{\theta,v}=\mathsf Y^3_{\mathrm{ix}(\theta),v}$ $(\theta\in Q)$, $O_{\rho(s,j'),v}=\mathsf Z^s_{j',v}$, and $O_{\theta,v}=\mathbf0$ for $\theta\in[R]\smallsetminus\rho([3]\times J')$.

Let $x$ be an input with $\kappa=\kappa_x$ satisfying the two conditions of (a). We show by induction on $s$ that at every site $g$
\begin{equation}\label{r3:eq:data}
 R^s_p=r_s(g,p),\qquad\vec C^s_p=c_s(g,p),\qquad Y^s_{p,v}=\bigl[r_s(g,p)=1\bigr]\,y_v(\omega_s(g,p)).
\end{equation}
For $s=1$ this is (S1). Let \eqref{r3:eq:data} hold for $s$. By (Q2), $\mathrm{num}\,\kappa_p(g)=k_s(g,p)$; Lemma~\ref{p2:lem:sortrec}(a) rearranges these values nondecreasingly, and the nondecreasing rearrangement is unique, so $\mathrm{num}\,\kappa^*_p(g)=k^*_{s,p}(g)$ and $(\Sigma_p,\vec\Lambda_p)(g)=(\varsigma_s,\lambda_s)(g,p)$; for $s=3$ this holds by (S2).

By Lemma~\ref{r3:lem:match}(c), $\mathsf u^s_p(g)=[p\in U_{s,g}]$, $\mathsf m^s_p(g)=[p\in\mu_{s,g}([N])]$ and $\mathsf Y^s_{p,v}(g)=y_v(\omega_s(g,\mu_{s,g}^{-1}p))$ if $p\in\mu_{s,g}([N])$, $0$ otherwise. For $s\le2$ the copies at offset $\delta_s(p)$ read these values at $h=g+\delta_s(p)$, which by (S3) gives \eqref{r3:eq:data} for $s+1$.

By Lemma~\ref{r3:lem:sep}(b), with $U_{s,g}$ entirely placed (Lemma~\ref{r3:lem:sep}(a)), $\mathsf Z^s_{j',v}(g)=y_v(\omega_s(g,p))$ if $p\in U_{s,g}$, $\nu_{s,g}(p)=j'$, and $0$ if there is no such $p$. Comparing with the definition of $\psi_\kappa$: the preimage of $(g,\theta)$ under $\psi_\kappa$ is $\{\omega_3(g,\mu_{3,g}^{-1}\mathrm{ix}(\theta))\}$ or empty for $\theta\in Q$, $\{\omega_s(g,p)\}$ with $\nu_{s,g}(p)=j'$ or empty for $\theta=\rho(s,j')$, and empty otherwise. Hence
\begin{equation}\label{r3:eq:out}
 O_{\theta,v}(g)=(\psi_\kappa)_*(y_v)(g,\theta)\qquad(g\in G_T,\ \theta\in Q\sqcup[R],\ v\in K).
\end{equation}

\emph{The formula and its size.} Let $\Theta_K$ be given by Lemma~\ref{b2:lem:gates} over $\mathcal V_\emptyset$ with this program, no auxiliary digits, and the factors $f_{\theta,v}(w_0,w_1,w_2)=[w_0=w_1]$ with the references $(0,(\theta^{(2)},v))$, $O_{\theta,v}$, $(0,\mathbf0)$ $((\theta,v)\in(Q\sqcup[R])\times K)$. Then $\Theta_K(x)=\prod_{g,\theta,v}[x(g)(\theta^{(2)},v)=O_{\theta,v}(g)]$, which by \eqref{r3:eq:out} is the identity of (b) whenever $\kappa_x$ satisfies the conditions of (a).

By Lemmas~\ref{p2:lem:sortrec}(a), \ref{r3:lem:match}(c), \ref{r3:lem:sep}(b) and \eqref{r3:eq:num} ($2^{w-2}<N/2$, $w\le T$, $b\le T$), the number of gates is
\[
 n\le2+2\bigl[(b+2)N+\tfrac N2w(w+1)(10b+11)+N(1+b+W)\bigr]+3\bigl[2MN(b+W+3)+6d(T+1)N+2dNW\bigr].
\]
With $M=2q^2$, $d=\lfloor\log_2q\rfloor+5\le5q^2$, $\tfrac12w(w+1)(10b+11)\le6(T+1)^3$ and $q\ge1$,
\[
 n\le q^2N\bigl(2W+6(T+1)+12(T+1)^3+2\bigr)+3q^2N\bigl(14W+42(T+1)\bigr)\le q^2N\bigl(44W+146(T+1)^4\bigr),
\]
and there are $(N+R)W\le2NW$ factors. Hence $\Theta_K$ has size $\le146q^2N(W+(T+1)^4)\le c_0q^2(B\pi)(|K|+(T+1)^4)$. This proves (b) and Proposition~\ref{lp:inp:route}.\qed

\begin{remark}\label{lp:rem:chain}
In the finite obstruction, Corollary~\ref{lp:cor:conv} is applied with the selector representations of translated formulas of size $\le\bar y$ constructed from the two integer identities (Assertions~(C) and~(P) of Definition~\ref{od:def:CP}), and Corollary~\ref{lp:cor:route} supplies the routing layout with transfer formulas required in Theorem~\ref{bx:thm:box}, with $c_\psi=c_0q^2$.
\end{remark}

\subsection{Laurent representations of the two identities}\label{cr:sss:tables}
We turn Assertions~(C) and~(P) of Definition~\ref{od:def:CP} into tables of signed monomials whose formulas represent the four-cycle condition and the translation conditions by three Laurent polynomials (Definition~\ref{cr:def:rep}). The main statements are Propositions~\ref{cr:prop:cycle}, \ref{cr:prop:perm}, \ref{cr:inp:cross} and Theorem~\ref{cr:thm:common}; they are stated first, for use in the following subsections.

Proposition~\ref{cr:inp:cross} is proved by elementary rules for formula sizes of word maps (Lemmas~\ref{c2:lem:digit}, \ref{c2:lem:calc}) and a factorization along a cut of the four-cycle (Lemmas~\ref{c2:lem:cut}--\ref{c2:lem:back}). The algebraic core, the selection of letters on a list of blocks, is Proposition~\ref{cr:prop:select}.

The construction of the formulas themselves is Propositions~\ref{cr:inp:cycenc} and~\ref{cr:inp:permenc}; they are proved by a counting formula, a compaction formula and one table for all letters (Lemmas~\ref{c3:lem:count}--\ref{c3:lem:SZ} and~\ref{c3:lem:cletters}--\ref{c3:lem:cU}). We use the notation of \S\ref{od:sss:defs}: sign contractions, $\mathrm{Int}$, $S_n$, $\mathcal T^{\rm cyc}_n$, $a_\pi$ (Definitions~\ref{od:def:contr}--\ref{od:def:CP}), the Laurent ring $\mathcal R$, $\mathcal R_{[i,j)}$, $|\cdot|_D$, $\mathrm{ev}$, $2^k\Z$ (Definition~\ref{od:def:laurent}), table families, offering, and formula size (Definitions~\ref{od:def:tables}, \ref{od:def:size}), words $\W_l=\F^{G_l}$. In \cite{abcQ} this is \S\S39.2--39.4.

\emph{Conventions.} A \emph{table} is a map $\varphi:\F^\kappa\to\{-1,0,1\}\times\Z$; $\varphi(y)_2$ is its exponent. For $w\ge1$ put $\Lambda(w)=(\lfloor\log_2w\rfloor+1)^3$, and $\Lambda(0)=1$; thus $\Lambda(2^l)=(l+1)^3$. A \emph{parameter tuple} is $p=(e,b,\zeta,m)\in\N^4$; we write $p\preceq p'$ if $e'\le e$, $b\le b'$, $\zeta'\le\zeta$ and $m\le m'$.

A map $f:\W_l^{\iota}\to\mathcal R$ \emph{has size $\le s$} if $(y_{t,g})_{(t,g)\in\iota\times G_l}\mapsto f\bigl((y_{t,\cdot})_{t\in\iota}\bigr)$ has size $\le s$ over the table family under consideration (Definition~\ref{od:def:size}(1)). The four edges of the four-cycle are numbered $0,1,2,3$ ($01,23,03,12$) as in Definition~\ref{od:def:contr}; for a vertex $v\in[4]$ let
\[
 \epsilon_0(v)=(0,0,1,1)_v,\qquad\epsilon_1(v)=(2,3,3,2)_v
\]
be its incident edge among $01,23$ and among $03,12$.

\paragraph{Representations and tables}
In this paragraph, we define representations of a condition by three Laurent polynomials and the four-cycle, cross and permutation tables (Definitions~\ref{cr:def:rep}--\ref{cr:def:permtab}).
\begin{definition}[Representation]\label{cr:def:rep}
Let $D\ge1$, $i\in\N$, $p=(e,b,\zeta,m)$ and let $\mathsf I$ be a statement. A triple $(U,S,Z)\in\mathcal R^3$ is a \emph{representation of $\mathsf I$ at $i$ with parameters $p$} if $U,S,Z\in\mathcal R_{[i,i+1)}$ and
\begin{equation}\label{cr:eq:rep}
 \begin{gathered}
 \mathrm{ev}\,U+\mathrm{ev}\,S+\mathrm{ev}\,Z=[\mathsf I],\quad|\mathrm{ev}\,S|\le2^{-e},\quad\mathrm{ev}\,S\in2^{-b}\Z,\\
 \mathrm{ev}\,Z\in2^{\zeta}\Z,\quad\max(|U|_D,|S|_D,|Z|_D)\le2^m .
 \end{gathered}
\end{equation}
\end{definition}

\begin{definition}[Four-cycle tables]\label{cr:def:cyctab}
Fix a table family $\mathcal V$, and $D,i,x',w,s\in\N$, a parameter tuple $p$. Put
\[
 \Theta=[w],\qquad \Xi=[x']\times[w],\qquad \Upsilon=\{0,1\}\times[x'+1]\times[w].
\]
\begin{enumerate}
\item $\mathrm{Cyc}_{D,i}(p;x',w,s)$ means: there are $A_{c,v}:\F^{\Theta\sqcup\Xi\sqcup\Upsilon}\to\mathcal R$ $(c\in[x'+1],\ v\in[4])$ and $G_S,G_Z:\F^{[4]\times\Xi}\to\mathcal R$ such that
 \begin{enumerate}
 \item[(a)] all $A_{c,v}$, $G_S$, $G_Z$ have size $\le s$ over $\mathcal V$; $A_{c,v}(y)\in\mathcal R_{[i,i+1)}$, $|A_{c,v}(y)|_D\le2^{2s}$ and $|G_\sigma(y)|_D\le2^{2s}$ for all $y$;
 \item[(b)] if $A_{c,v}(y)\ne0$, $A_{c',v'}(y')\ne0$ and $y|_\Theta=y'|_\Theta$, then $c=c'$;
 \item[(c)] if $A_{c,v}(y)\ne0$, then $y(0,q,k)=0$ for $q\ge c$ and $y(1,q,k)=0$ for $q<c$;
 \item[(d)] for every $X:[4]\times\Xi\to\F$, with $X_v=X(v,\cdot)$, the triple $(U(X),G_S(X),G_Z(X))$ is a representation of $[X_0=X_2\text{ and }X_1=X_3]$ at $i$ with parameters $p$, where
 \begin{equation}\label{cr:eq:mainU}
 U(X)=\sum_{c\in[x'+1]}\ \sum_{\theta\in\F^\Theta}\ \sum_{u:[4]\times[x'+1]\times[w]\to\F}\ \prod_{v\in[4]}A_{c,v}\bigl(\theta,\,X_v,\,(b,q,k)\mapsto u(\epsilon_b(v),q,k)\bigr).
 \end{equation}
 \end{enumerate}
\item For $x,K,C,C',\beta,n\in\N$, a table $\varphi:\F^{[8n+8]}\to\{-1,0,1\}\times\Z$ is a \emph{four-cycle table for $(x,K,C,C',\beta,n)$} if $|\varphi(y)_2|\le(C+C'+\beta)n$ for all $y$, and for every table family $\mathcal V$ and all $D,i,w,x'\in\N$ with
 \[
 \mathcal V\text{ offers }\varphi\text{ at }i,\qquad(C+C'+\beta)n\le D,\qquad n\mid w,\qquad48n\le w,\qquad x'\le x,
 \]
 $\mathrm{Cyc}_{D,i}(p;x',w,s)$ holds with $s=Kw\Lambda(w)$ and $p=(\lfloor Cw/32\rfloor,\,(C+\beta)xw,\,\lfloor C'w/32\rfloor,\,s)$.
\end{enumerate}
\end{definition}

In~\eqref{cr:eq:mainU} the vertex $v$ reads the two strings $u_{\epsilon_0(v)},u_{\epsilon_1(v)}$ of its incident edges, each consisting of $x'+1$ words of $w$ digits; by~(c) the edges $01,23$ use only the words $q<c$, the edges $03,12$ only the words $q\ge c$, and by~(b) a nonzero product determines $c$ from $\theta$.

\begin{definition}[Tables for the two cuts]\label{cr:def:crosstab}
Fix $\mathcal V$, $D,j,l,s\in\N$ and $p$. For $r\in\{0,1\}$ (the \emph{cut}) and $\sigma\in\{0,1\}$ (the \emph{side}) put
\[
 (v^0_0(1),v^0_0(0))=(0,1),\quad(v^0_1(1),v^0_1(0))=(2,3),\quad(v^1_0(1),v^1_0(0))=(0,3),\quad(v^1_1(1),v^1_1(0))=(2,1),
\]
so that the cut $0$ is $\{0,1\}\mid\{2,3\}$ and the cut $1$ is $\{0,3\}\mid\{1,2\}$. For $\tau\in\{U_0,U_1,S,Z\}$ let $n(0,U_0)=3$, $n(1,U_1)=7$ and $n(r,\tau)=8$ otherwise. $\mathrm{Cross}_{D,j}(p;l,s)$ means: there are $A_{r,\tau,\sigma}:\W_l^{(\{0,1\}\times[4])\sqcup[n(r,\tau)]}\to\mathcal R$ and $\psi_\tau:\W_l^{[4]\times[4]}\to\mathcal R$ such that
\begin{enumerate}
\item[(a)] for every $x=(x_{v,t})\in\W_l^{[4]\times[4]}$, with $x_v=(x_{v,t})_{t\in[4]}$, the triple $(\psi_{U_0}(x)+\psi_{U_1}(x),\allowbreak\psi_S(x),\allowbreak\psi_Z(x))$ is a representation of $[x_0=x_2\text{ and }x_1=x_3]$ at $j$ with parameters $p$;
\item[(b)] for all $r,\tau,x$:
 \begin{equation}\label{cr:eq:cut}
 \psi_\tau(x)=\sum_{\theta\in\W_l^{[n(r,\tau)]}}\ \prod_{\sigma\in\{0,1\}}A_{r,\tau,\sigma}\bigl((b,t)\mapsto x_{v^r_\sigma(b),t},\ \theta\bigr);
 \end{equation}
\item[(c)] every $A_{r,\tau,\sigma}$ has size $\le s$, takes values in $\mathcal R_{[j,j+1)}$, and $|A_{r,\tau,\sigma}(\cdot)|_D\le2^{2s}$.
\end{enumerate}
\end{definition}

\begin{definition}[Translation tables]\label{cr:def:permtab}
Let $H=\F_2^k$, $d\ge1$, $g\in H^d$ and $\beta,\ell\in\N$; put $m_U=\ell+1$ and $m_S=m_Z=2\beta|H|$.
\begin{enumerate}
\item Fix $\mathcal V$, $D,j,l,s\in\N$ and $p$. $\mathrm{Perm}_{D,j}(p;l,s)$ (for $g,\beta,\ell$) means: for every $q\in H$ there are $A_{\tau,v}:\W_l^{(\{0,1\}\times[\beta])\sqcup(\{0,1\}\times[d]\times[m_\tau])}\to\mathcal R$ $(\tau\in\{U,S,Z\},\ v\in H)$, each of size $\le s$, with values in $\mathcal R_{[j,j+1)}$ and $|A_{\tau,v}(\cdot)|_D\le2^{2s}$, such that for every $x=(x_{v,c,t})\in\W_l^{H\times\{0,1\}\times[\beta]}$ the triple $(\Psi_U(x),\Psi_S(x),\Psi_Z(x))$ is a representation of $[x_{v,1,t}=x_{v+q,0,t}\text{ for all }v\in H,\ t\in[\beta]]$ at $j$ with parameters $p$, where
 \begin{equation}\label{cr:eq:permpsi}
 \Psi_\tau(x)=\sum_{\vartheta:H\times[d]\times[m_\tau]\to\W_l}\ \prod_{v\in H}A_{\tau,v}\bigl(x_{v,\cdot,\cdot},\ (0,i,r)\mapsto\vartheta(v,i,r),\ (1,i,r)\mapsto\vartheta(v+g_i,i,r)\bigr).
 \end{equation}
\item For $K,C,C',b,n\in\N$, a table $\varphi:\F^{[Kn]}\to\{-1,0,1\}\times\Z$ is a \emph{translation table for $(g,\beta,\ell,K,C,C',b,n)$} if $|\varphi(y)_2|\le(C+C'+b)n$ for all $y$, and for every table family $\mathcal V$ and all $D,j,l\in\N$ with $\mathcal V$ offering $\varphi$ at $j$, $(C+C'+b)n\le D$, $n\mid2^l$ and $Kn\le2^l$, $\mathrm{Perm}_{D,j}(p;l,s)$ holds with $s=K2^l(l+1)^3$ and $p=(\lfloor C2^l/K\rfloor,\,(C+b)2^l,\,\lfloor C'2^l/K\rfloor,\,s)$.
\end{enumerate}
\end{definition}

In~\eqref{cr:eq:permpsi} the string $\vartheta(u,i,\cdot)$ sits on the edge $(u,i)$ of $\mathrm{Cay}(g)$ from $u$ to $u+g_i$, and the vertex $v$ reads its outgoing edges $(v,i)$ and its incoming edges $(v+g_i,i)$ (note $v+g_i+g_i=v$).

\paragraph{Main statements}
In this paragraph, we state the existence of the tables (Propositions~\ref{cr:prop:cycle}, \ref{cr:inp:cross}, \ref{cr:prop:perm}) and the common table family (Theorem~\ref{cr:thm:common}); Proposition~\ref{cr:inp:cross} is proved in the paragraph on the two cuts, the others in the last paragraph of this subsection.
\begin{proposition}[Four-cycle tables]\label{cr:prop:cycle}
Assume Assertion~\textup{(C)} of Definition~\ref{od:def:CP}. For every $x\in\N$ there are $n_0,\beta,K\in\N$, $K\ge1$, such that for all $C,C',n\in\N$ with
\[
 C\ge1,\qquad C'\ge32(x+1)(C+\beta),\qquad n\ge n_0(C+C')^3
\]
there is a four-cycle table for $(x,K,C,C',\beta,n)$.
\end{proposition}

\begin{proposition}[The two cuts]\label{cr:inp:cross}
Let $\mathcal V$ be a table family, $D,j,l,s\in\N$, $p$ a parameter tuple, and identify $[2^l]$ with $G_l$ by a bijection. If $\mathrm{Cyc}_{D,j}(p;4,2^l,s)$ holds, then $\mathrm{Cross}_{D,j}(p;l,1000(s+2^l))$ holds.
\end{proposition}

Proposition~\ref{cr:inp:cross} is proved in the paragraph ``The two cuts'' below. In \cite{abcQ} it is the last paragraph of \S39.3; we follow a different grouping of the terms of~\eqref{cr:eq:mainU} (the terms $c\le3$ form $\psi_{U_1}$, the term $c=4$ forms $\psi_{U_0}$).

\begin{proposition}[Translation tables]\label{cr:prop:perm}
Assume Assertion~\textup{(P)} of Definition~\ref{od:def:CP}. There is $K_0\in\N$ such that for all $\nu,k_0\in\N$ there are $k\ge k_0$, $d\ge1$, $g\in(\F_2^k)^d$ and $\beta,\ell\in\N$ with
\[
 \beta\ge1,\qquad d^\nu\le2^k,\qquad(\ell+1)d\le K_0\beta,
\]
and $n_0,b,K\in\N$, $K\ge1$, such that for all $C,C',n\in\N$ with $C\ge1$, $C'\ge K(C+b)$ and $n\ge n_0(C+C')^3$ there is a translation table for $(g,\beta,\ell,K,C,C',b,n)$.
\end{proposition}

\begin{theorem}[A common choice of bounds]\label{cr:thm:common}
Assume Assertion~\textup{(C)} of Definition~\ref{od:def:CP}. Let $k\in\N$, $d\ge1$, $g\in(\F_2^k)^d$, $\beta,\ell,n_1,b,K_0\in\N$ with $K_0\ge1$, and suppose that for all $C,C',n$ with $C\ge1$, $C'\ge K_0(C+b)$, $n\ge n_1(C+C')^3$ there is a translation table for $(g,\beta,\ell,K_0,C,C',b,n)$. Then there are $K\ge1$ and $n_0\in\N$ with the following property. Let $D,l,C,C',n\in\N$ with
\begin{equation}\label{cr:eq:commonhyp}
 C\ge1,\quad C'\ge KC,\quad n\ge n_0(C+C')^3,\quad n\mid2^l,\quad Kn\le2^l,\quad K(C+C')n\le D .
\end{equation}
Then there are $a_1,a_2\in\N$ with $a_1+a_2\le Kn$ and tables $\varphi_r:\F^{[a_r]}\to\{-1,0,1\}\times\Z$ with $|\varphi_r(y)_2|\le D$ $(r=1,2)$, such that for every table family $\mathcal V$ and every $j\in\N$ such that $\mathcal V$ offers $\varphi_1$ and $\varphi_2$ at $j$, with
\begin{equation}\label{cr:eq:common}
 s=K2^l(l+1)^3,\qquad p_K=\bigl(\lfloor C2^l/K\rfloor,\ KC2^l,\ \lfloor C'2^l/K\rfloor,\ s\bigr),
\end{equation}
both $\mathrm{Cross}_{D,j}(p_K;l,s)$ and $\mathrm{Perm}_{D,j}(p_K;l,s)$ (for $g,\beta,\ell$) hold.
\end{theorem}

Propositions~\ref{cr:prop:cycle}, \ref{cr:prop:perm} and Theorem~\ref{cr:thm:common} are proved in \S\ref{nf:auxpolys}. The hypothesis of Theorem~\ref{cr:thm:common} is the conclusion of Proposition~\ref{cr:prop:perm} for fixed $(k,d,g,\beta,\ell)$, with $(n_1,b,K_0)=(n_0,b,K)$ there; thus $K_0$ in Theorem~\ref{cr:thm:common} is the constant $K$ of Proposition~\ref{cr:prop:perm}, not the constant $K_0$ of the inequality $(\ell+1)d\le K_0\beta$ there.

\begin{lemma}\label{cr:lem:mono}
(a) If $p\preceq p'$, every representation of $\mathsf I$ at $i$ with parameters $p$ is one with parameters $p'$. (b) If $p\preceq p'$ and $s\le s'$, then $\mathrm{Cross}_{D,j}(p;l,s)\Rightarrow\mathrm{Cross}_{D,j}(p';l,s')$ and $\mathrm{Perm}_{D,j}(p;l,s)\Rightarrow\mathrm{Perm}_{D,j}(p';l,s')$.
\end{lemma}
\begin{proof}
(a) $2^{-e}\le2^{-e'}$, $2^{-b}\Z\subseteq2^{-b'}\Z$, $2^{\zeta}\Z\subseteq2^{\zeta'}\Z$ and $2^m\le2^{m'}$. (b) Size $\le s$ implies size $\le s'$ (Definition~\ref{od:def:size}: $|A|,|C|\le s\le s'$), $2^{2s}\le2^{2s'}$, and the representations are kept by~(a); the identities~\eqref{cr:eq:cut}, \eqref{cr:eq:permpsi} do not involve $p,s$.
\end{proof}

\paragraph{Selection of letters on a list of blocks}
In this paragraph, we define digit data and prove the selection of letters on a list of blocks (Proposition~\ref{cr:prop:select}).
\begin{definition}[Digit data]\label{cr:def:datum}
Let $X$ be a finite set and $J,z\in\N$. A \emph{digit datum} $B=(t,h,\varepsilon)$ consists of $t_j:X\to\Z$, $h_j\in\Z$ $(j\in[J])$ and $\varepsilon_{c,k}:X\to\{-1,0,1\}$ $(c\in\{0,1\},\ k\in[z+1])$. For $\mathrm{lo},\mathrm{hi},\mathrm{acc}\in\N$ and a condition $\mathsf I$ on $X$, $B$ \emph{represents $\mathsf I$ with exponents $(\mathrm{lo},\mathrm{hi},\mathrm{acc})$} if $-\mathrm{lo}\le h_j<\mathrm{hi}$ for all $j$ and, for all $y\in X$, with $\pi_B(y)=\sum_{k\le z}\varepsilon_{0,k}(y)2^{k-\mathrm{lo}}$,
\begin{equation}\label{cr:eq:spec}
 [\mathsf I(y)]=\sum_{j<J}2^{h_j}t_j(y)+\pi_B(y)+\sum_{k\le z}\varepsilon_{1,k}(y)2^{\mathrm{hi}+k},\qquad|\pi_B(y)|\le2^{-\mathrm{acc}} .
\end{equation}
The \emph{alphabet} is $\mathcal L_{J,z}=[J]\sqcup\{\mathsf I\}\sqcup(\{\mathsf P,\mathsf Q,\mathsf N\}\times[z+1])$, so $|\mathcal L_{J,z}|=J+3z+4$. For $i\in\N$ the \emph{letters} at $y\in X$ are
\[
 \begin{gathered}M_j(y)=t_j(y)X_i^{-h_j},\qquad\mathsf I(y)=[\mathsf I(y)],\\ \mathsf P_k(y)=\varepsilon_{0,k}(y)X_i^{\mathrm{lo}-k},\quad\mathsf Q_k(y)=\varepsilon_{1,k}(y)X_i^{-\mathrm{hi}-k},\quad\mathsf N_k(y)=-\mathsf P_k(y),\end{gathered}
\]
all in $\mathcal R_{[i,i+1)}$. For a finite set $\mathcal B$ (the \emph{blocks}), $\lambda:\mathcal B\to\mathcal L_{J,z}$ and a type $T\in\{\mathsf P,\mathsf Q,\mathsf N,\mathsf M,\mathsf I\}$ let $\#_T\lambda$ be the number of blocks whose letter has type $T$. For $\kappa\in\N$ the admissible sets are
\begin{align*}
 \mathrm{Ad}_U&=\{\lambda:\ \#_{\mathsf I}\lambda=\#_{\mathsf N}\lambda=0,\ \#_{\mathsf P}\lambda\le\kappa,\ \#_{\mathsf Q}\lambda\le\kappa\},\\
 \mathrm{Ad}_Z&=\{\lambda:\ \#_{\mathsf I}\lambda=\#_{\mathsf N}\lambda=0,\ \#_{\mathsf P}\lambda\le\kappa,\ \#_{\mathsf Q}\lambda>\kappa\},\\
 \mathrm{Ad}_S&=\{\lambda:\ \#_{\mathsf M}\lambda=\#_{\mathsf Q}\lambda=0,\ \#_{\mathsf P}\lambda>\kappa\},
\end{align*}
and for $y\in X^{\mathcal B}$ and $\tau\in\{U,S,Z\}$ the \emph{selected polynomials} are
\begin{equation}\label{cr:eq:select}
 g_\tau(y)=\sum_{\lambda\in\mathrm{Ad}_\tau}\ \prod_{o\in\mathcal B}\lambda_o(y_o)\ \in\mathcal R_{[i,i+1)} .
\end{equation}
\end{definition}

\begin{lemma}[Digits]\label{cr:lem:digits}
Let $X$ be finite, $\mathsf I$ a condition on $X$, $\mathcal T$ a set of arrays $X\to\Z$, and $J,\mathrm{lo},\mathrm{hi},\mathrm{acc},z\in\N$ with $\mathrm{lo}\le\mathrm{acc}+z$. If $y\mapsto[\mathsf I(y)]$ satisfies $\mathrm{Int}(\mathcal T;J,\mathrm{lo},\mathrm{hi},\mathrm{acc},z)$, then there is a digit datum $B$ with $J$ terms, $t_j\in\mathcal T$, which represents $\mathsf I$ with exponents $(\mathrm{lo},\mathrm{hi},\mathrm{acc})$.
\end{lemma}
\begin{proof}
Take $t_j,h_j,E,Z$ from~\eqref{od:eq:int} with $(L,H,A,Z_0)=(\mathrm{lo},\mathrm{hi},\mathrm{acc},z)$. Then $|E(y)|\le2^{\mathrm{lo}-\mathrm{acc}}\le2^z$ and $|Z(y)|\le2^z$. An integer $N$ with $|N|\le2^z$ is $N=\sum_{k\le z}\epsilon_k2^k$ with $\epsilon_k=\mathrm{sgn}(N)a_k\in\{-1,0,1\}$, where $|N|=\sum_{k\le z}a_k2^k$, $a_k\in\{0,1\}$ (binary expansion, $|N|<2^{z+1}$).

Let $\varepsilon_{0,k}(y)$, $\varepsilon_{1,k}(y)$ be these digits of $E(y)$, $Z(y)$. Then $\pi_B(y)=2^{-\mathrm{lo}}E(y)$, $\sum_k\varepsilon_{1,k}(y)2^{\mathrm{hi}+k}=2^{\mathrm{hi}}Z(y)$, and~\eqref{od:eq:int} is~\eqref{cr:eq:spec}.
\end{proof}

\begin{proposition}[Selection]\label{cr:prop:select}
Let $B$ be a digit datum on $X$ representing $\mathsf I$ with exponents $(\mathrm{lo},\mathrm{hi},\mathrm{acc})$, $\mathcal B$ a finite set with $|\mathcal B|=d$, $y\in X^{\mathcal B}$, $D\ge1$, $i,\kappa\in\N$, and $p=(e,b,\zeta,m)$ with
\begin{equation}\label{cr:eq:params}
 e+2d\le\mathrm{acc}\,\kappa,\qquad\mathrm{lo}\,d\le b,\qquad\zeta+\mathrm{lo}\,d\le\mathrm{hi}\,\kappa,\qquad|g_\tau(y)|_D\le2^m\ (\tau\in\{U,S,Z\}).
\end{equation}
Then $(g_U(y),g_S(y),g_Z(y))$ is a representation of $[\mathsf I(y_o)\text{ for all }o\in\mathcal B]$ at $i$ with parameters $p$. Moreover, if $|\lambda(y_o)|_D\le2^\mu$ for all letters $\lambda$ and all $o$, and $|\mathcal L_{J,z}|\le2^a$, then $|g_\tau(y)|_D\le2^{d(a+\mu)}$.
\end{proposition}
\begin{proof}
Write $\pi_o=\pi_B(y_o)$ and $I_o=[\mathsf I(y_o)]$. The letters evaluate to
\begin{equation}\label{cr:eq:evletters}
 \mathrm{ev}\,M_j=2^{h_j}t_j,\quad\mathrm{ev}\,\mathsf I=[\mathsf I],\quad\mathrm{ev}\,\mathsf P_k=\varepsilon_{0,k}2^{k-\mathrm{lo}}=-\mathrm{ev}\,\mathsf N_k,\quad\mathrm{ev}\,\mathsf Q_k=\varepsilon_{1,k}2^{\mathrm{hi}+k},
\end{equation}
so by~\eqref{cr:eq:spec}, at each block $o$,
\begin{equation}\label{cr:eq:blocksum}
 \sum_k\mathrm{ev}\,\mathsf P_k=\pi_o,\qquad\sum_j\mathrm{ev}\,M_j+\sum_k\mathrm{ev}\,\mathsf Q_k=I_o-\pi_o=\mathrm{ev}\,\mathsf I+\sum_k\mathrm{ev}\,\mathsf N_k .
\end{equation}
$\mathrm{ev}$ is a ring homomorphism. Group the $\lambda$ in~\eqref{cr:eq:select} by the set $\Sigma=\{o:\lambda_o\text{ has type }\mathsf P\}$. In $\mathrm{Ad}_U\cup\mathrm{Ad}_Z$ the blocks outside $\Sigma$ carry an arbitrary letter of type $\mathsf M$ or $\mathsf Q$, and in $\mathrm{Ad}_S$ an arbitrary letter of type $\mathsf I$ or $\mathsf N$; by~\eqref{cr:eq:blocksum}
\begin{equation}\label{cr:eq:expand}
 \mathrm{ev}\,g_U+\mathrm{ev}\,g_Z=\sum_{|\Sigma|\le\kappa}\ \prod_{o\in\Sigma}\pi_o\prod_{o\notin\Sigma}(I_o-\pi_o),\qquad\mathrm{ev}\,g_S=\sum_{|\Sigma|>\kappa}\ \prod_{o\in\Sigma}\pi_o\prod_{o\notin\Sigma}(I_o-\pi_o).
\end{equation}
\emph{Sum.} Adding, $\mathrm{ev}(g_U+g_S+g_Z)=\prod_o(\pi_o+I_o-\pi_o)=\prod_o I_o=[\mathsf I(y_o)\ \forall o]$.

\emph{Smallness.} $|\pi_o|\le2^{-\mathrm{acc}}\le1$ and $|I_o-\pi_o|\le2$. There are at most $2^d$ sets $\Sigma$, so by~\eqref{cr:eq:expand}
\[
 |\mathrm{ev}\,g_S|\le2^d\cdot2^{-\mathrm{acc}(\kappa+1)}\cdot2^d\le2^{2d-\mathrm{acc}\,\kappa}\le2^{-e}.
\]
\emph{Divisibility.} By~\eqref{cr:eq:evletters} and $h_j\ge-\mathrm{lo}$, every letter evaluates in $2^{-\mathrm{lo}}\Z$, and every letter of type $\mathsf Q$ in $2^{\mathrm{hi}}\Z$. A product of $d$ letters with $n_{\mathsf Q}$ letters of type $\mathsf Q$ evaluates in $2^{\mathrm{hi}\,n_{\mathsf Q}-\mathrm{lo}(d-n_{\mathsf Q})}\Z\subseteq2^{\mathrm{hi}\,n_{\mathsf Q}-\mathrm{lo}\,d}\Z$.

For $\mathrm{Ad}_S$ ($n_{\mathsf Q}=0$): $\mathrm{ev}\,g_S\in2^{-\mathrm{lo}\,d}\Z\subseteq2^{-b}\Z$. For $\mathrm{Ad}_Z$ ($n_{\mathsf Q}\ge\kappa$): $\mathrm{ev}\,g_Z\in2^{\mathrm{hi}\,\kappa-\mathrm{lo}\,d}\Z\subseteq2^{\zeta}\Z$, by~\eqref{cr:eq:params}.

\emph{Support and norm.} All letters lie in the subring $\mathcal R_{[i,i+1)}$ (Lemma~\ref{od:lem:norm}(d)), hence so do the $g_\tau(y)$; the norm bound is assumed in~\eqref{cr:eq:params}. Finally, $|\mathrm{Ad}_\tau|\le|\mathcal L_{J,z}|^d\le2^{ad}$ and each product has norm $\le2^{d\mu}$ by Lemma~\ref{od:lem:norm}(b), so $|g_\tau(y)|_D\le2^{d(a+\mu)}$.
\end{proof}

For example, if $D\ge\mathrm{lo}+\mathrm{hi}+z$, then
\[
 |M_j(y)|_D\le|t_j(y)|2^{|h_j|/D}\le2|t_j(y)|,\qquad|\mathsf P_k(y)|_D,\ |\mathsf Q_k(y)|_D,\ |\mathsf N_k(y)|_D\le2;
\] for a sign contraction $t_j$ of total length $\le\mu n$, Lemma~\ref{od:lem:contr}(a) gives $|t_j(y)|\le2^{\mu n}$. In \cite{abcQ} Proposition~\ref{cr:prop:select} is~(406).

\paragraph{The two encodings}
In this paragraph, we state the two encodings (Propositions~\ref{cr:inp:cycenc}, \ref{cr:inp:permenc}). They construct the tables of Definitions~\ref{cr:def:cyctab} and~\ref{cr:def:permtab} from a digit datum, by applying Proposition~\ref{cr:prop:select} to the blocks of $n$ consecutive digits of the inputs and writing the selected polynomials as formulas over one table of signed monomials.

\begin{proposition}[Four-cycle encoding]\label{cr:inp:cycenc}
Let $x,C,C',\beta,n,b,J\in\N$, and let $B$ be a digit datum on $X=[2^n]^4$ with $J$ terms and $z=\beta n$ such that $t_j\in\mathcal T^{\rm cyc}_n$ for all $j$, and $B$ represents $\mathsf I(y)=[y_0=y_2\text{ and }y_1=y_3]$ with exponents $((C+\beta)n,C'n,Cn)$. Assume
\[
 C\ge1,\qquad32(x+1)(C+\beta)\le C',\qquad11\le b,\qquad6(x+1)b\le n,\qquad J+3\beta n+4\le2^{b+2}.
\]
Then there is a four-cycle table for $(x,K_x,C,C',\beta,n)$, where $K_x=384\cdot10^6(x+1)(x+6)^3+6(x+1)$.
\end{proposition}

Proposition~\ref{cr:inp:cycenc} is proved in the paragraph ``Proof of Proposition~\ref{cr:inp:cycenc}'' below; the proof gives the constant $259(x+1)(x+2)^3\le K_x$. In \cite{abcQ} it is (407)--(408) of \cite[39.1]{abcQ} (with $\beta_0=5$), where the letters are coded by $b+2$ digits, the input of $x'$ words is cut into $d=x'w/n$ blocks, $\kappa=\lfloor w/(12n)\rfloor$, and the variable-length edge strings are extracted by sorting.

\begin{proposition}[Translation encoding]\label{cr:inp:permenc}
Let $k\in\N$, $d,\beta\ge1$, $g\in(\F_2^k)^d$ with $g_0,\dots,g_{d-1}$ spanning $\F_2^k$, and $\ell\in\N$. Put $\bar h=2^k$ and
\[
 K_*=\bar h^2+4d\beta\bar h+2d\ell\bar h+30\beta\bar h+2d\ell+2d+22\beta+2\bar h+140 .
\]
Let $b,K,C,C',n,J\in\N$ with
\[
 K\ge K_*,\qquad C\ge1,\qquad K(C+b)\le C',\qquad2K\le n,\qquad J+3(bn+1)+1\le2^{\lfloor n/4\rfloor},
\]
and suppose that for every permutation $\pi$ of $\F_2^k$ the array $a_\pi$ of Definition~\ref{od:def:CP} satisfies $\mathrm{Int}(\mathcal T;J,(C+b)n,C'n,Cn,bn)$, where $\mathcal T$ is the set of sign contractions on $\mathrm{Cay}(g)$ with all lengths $\ell n$ and $X_v=[2^{\beta n}]^2$. Then there is a translation table for $(g,\beta,\ell,K,C,C',b,n)$.
\end{proposition}

Proposition~\ref{cr:inp:permenc} is proved in the paragraph ``Proof of Proposition~\ref{cr:inp:permenc}'' below. In \cite{abcQ} it is (409) of \cite[39.2]{abcQ}: only the translations $\pi(v)=v+q$ are used, Lemma~\ref{cr:lem:digits} and Proposition~\ref{cr:prop:select} are applied to $m=2^l/n$ blocks, and the common word on the edges of $\mathrm{Cay}(g)$ is unique because the generators span $\F_2^k$. The constant $K_*$ is ours.

\paragraph{Formula sizes of word maps}
In this paragraph, we prove the rules for formula sizes (Definition~\ref{od:def:size}(1)) used in the proof of Proposition~\ref{cr:inp:cross}: substitution, products, auxiliary digits, equality tests and finite sums (Lemma~\ref{c2:lem:digit}), and their versions for word maps with the support and norm conditions of Definitions~\ref{cr:def:cyctab}(1)(a) and~\ref{cr:def:crosstab}(c) (Lemma~\ref{c2:lem:calc}). A table family $\mathcal V$ of arity $a$ is fixed; sizes are over $\mathcal V$.

\begin{lemma}\label{c2:lem:digit}
Let $\iota,\kappa,\beta$ be finite sets and $s,s_c\in\N$.
\begin{enumerate}
\item[(i)] If $\Phi:\F^\iota\to\mathcal R$ has size $\le s$ and $\phi:\F^\kappa\to\F^\iota$ has unary coordinates, then $\Phi\circ\phi$ has size $\le s$.
\item[(ii)] If $\Phi_c:\F^\iota\to\mathcal R$ has size $\le s_c$ $(c\in J$, $J$ finite$)$, then $\prod_{c\in J}\Phi_c$ has size $\le\sum_{c\in J}s_c$.
\item[(iii)] If $\Phi:\F^{\iota\sqcup\beta}\to\mathcal R$ has size $\le s$, then $x\mapsto\sum_{u\in\F^\beta}\Phi(x\sqcup u)$ has size $\le|\beta|+s$.
\item[(iv)] For a finite set $P$ and $a',b':P\to\iota$, $x\mapsto[x_{a'(\varpi)}=x_{b'(\varpi)}\ \forall\varpi\in P]$ has size $\le|P|$.
\item[(v)] If $\Phi:\F^\iota\to\mathcal R$ has size $\le s$, there is $\Phi^\natural:\F^{\iota\sqcup\{e\}}\to\mathcal R$ of size $\le6s$ with $\Phi^\natural(x\sqcup1)=\Phi(x)$ and $\Phi^\natural(x\sqcup0)=1$.
\item[(vi)] If $J$ is finite, $k=|J|\ge1$, and $\Phi_c:\F^\iota\to\mathcal R$ has size $\le s$ $(c\in J)$, then $\sum_{c\in J}\Phi_c$ has size $\le(k+1)^2+6ks$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write a formula of size $\le s$ as $\Phi(x)=\sum_{u\in\F^A}\prod_{c\in C}f_c((x\sqcup u)\circ\mathrm{arg}_c)$ with $|A|,|C|\le s$. A ternary factor with values in $\{0,1\}$ is called an \emph{indicator factor}; we write it as the condition it tests.

(i) Let $\phi(y)_i=\phi_i(y_{\mu(i)})$ with $\mu:\iota\to\kappa$, $\phi_i:\F\to\F$. For a slot $\tau$ of $f_c$ put $\phi'_\tau=\phi_i$ and $\mathrm{arg}'_c(\tau)=\mu(i)$ if $\mathrm{arg}_c(\tau)=i\in\iota$, and $\phi'_\tau=\mathrm{id}$, $\mathrm{arg}'_c(\tau)=\mathrm{arg}_c(\tau)$ if $\mathrm{arg}_c(\tau)\in A$.

Replace a ternary factor $\sigma$ by $(w_0,w_1,w_2)\mapsto\sigma(\phi'_0(w_0),\phi'_1(w_1),\phi'_2(w_2))$ and a table factor $(v,\gamma,(f_k)_{k<a})$ by $(v,\gamma\circ\phi'_0,(f_k\circ\phi'_k)_{k<a})$, where $\phi'_k$ refers to the slot $k\in[a]$.

Each new factor at $(y\sqcup u)\circ\mathrm{arg}'_c$ equals the old one at $(\phi(y)\sqcup u)\circ\mathrm{arg}_c$; $A$ and $C$ are unchanged.

(ii) Take the disjoint unions $A=\bigsqcup_cA_c$, $C=\bigsqcup_cC_c$; by distributivity $\sum_{u\in\F^A}\prod_c\prod_{c'\in C_c}(\cdots)=\prod_c\sum_{u_c\in\F^{A_c}}\prod_{c'\in C_c}(\cdots)$.

(iii) Declare the digits $\beta$ auxiliary: the auxiliary set becomes $\beta\sqcup A$.

(iv) No auxiliary digits; for each $\varpi\in P$ the indicator factor $[w_0=w_1]$ with $\mathrm{arg}(0)=a'(\varpi)$, $\mathrm{arg}(1)=b'(\varpi)$ and all other slots sent to $a'(\varpi)$.

(v) Let $\epsilon$ denote the digit $e$. Replace each factor $f_c$ as follows.
\begin{itemize}
\item $f_c=(v,\gamma,(f_k))$ a table factor whose control slot reads the digit $w_0$: a new auxiliary digit $a_c$, the indicator factor $[a_c=\gamma(w_0)\epsilon]$ on the slots $(w_0,\epsilon,a_c)$ and the table factor $(v,\mathrm{id},(f_k))$ with control slot reading $a_c$ and the other slots as before.
\item $f_c=\sigma$ ternary with $\sigma\equiv0$: the factor $[\epsilon=0]$.
\item $f_c=\sigma$ ternary and $\sigma(\gamma)\ne0$ for some $\gamma\in\F^3$: new auxiliary digits $b_1,b_2,b_3$, the indicator factors $[b_\nu=\epsilon w_{\nu-1}+(1-\epsilon)\gamma_{\nu-1}]$ on $(w_{\nu-1},\epsilon,b_\nu)$ $(\nu=1,2,3)$, the factor $\sigma(b_1,b_2,b_3)$ and the factor $\epsilon+(1-\epsilon)\sigma(\gamma)$ on $\epsilon$.
\end{itemize}
Finally add, for each $\alpha\in A$, the indicator factor $[\epsilon=1\text{ or }u_\alpha=0]$. For $\epsilon=1$ the new digits are determined ($a_c=\gamma(w_0)$, $b_\nu=w_{\nu-1}$), every replacement has the value of $f_c$, and the added factors equal $1$: $\Phi^\natural(x\sqcup1)=\Phi(x)$. For $\epsilon=0$ all auxiliary digits are determined ($u=0$, $a_c=0$, $b=\gamma$) and each replacement has product $1$.

In the third case the two sign factors both equal $\sigma(\gamma)$, so their product is $\sigma(\gamma)^2=1$: $\Phi^\natural(x\sqcup0)=1$. There are $\le|A|+3|C|\le4s$ auxiliary digits and $\le5|C|+|A|\le6s$ factors.

(vi) Let $J=\{c_1,\dots,c_k\}$, $b\in\F^J$ and $o\in\F^k$ auxiliary. The indicator factors
\[
 [o_1=b_{c_1}],\qquad[o_m=\max(o_{m-1},b_{c_m})]\ (2\le m\le k),\qquad[o_k=1],\qquad[b_{c_i}b_{c_j}=0]\ (i<j)
\]
determine $o$ and give $\sum_{o}\prod(\cdots)=E(b):=[\,|\{c:b_c=1\}|=1\,]$; there are $k+1+\binom k2\le(k+1)^2$ factors. With $\Phi_c^\natural$ from~(v) (and the digit $e$ of $\Phi_c^\natural$ read from $b_c$, by (i)),
\[
 \sum_{b\in\F^J}E(b)\prod_{c\in J}\Phi_c^\natural(x\sqcup b_c)=\sum_{c'\in J}\prod_{c\in J}\Phi_c^\natural(x\sqcup[c=c'])=\sum_{c'\in J}\Phi_{c'}(x).
\]
Counting digits and factors in the constructions of (i)--(iii), the left side has $\le2k+4ks$ auxiliary digits ($b$, $o$ and those of the $\Phi^\natural_c$) and $\le(k+1)^2+6ks$ factors; $2k\le(k+1)^2$.
\end{proof}

\subsection{Bounds for Laurent polynomial maps}\label{nf:heading283}
We bound the size of Laurent polynomial maps under substitution, products and finite sums. We use the notation of \S\ref{od:sss:defs}.

Fix $l\in\N$, put $\lambda=2^l$ and $\W=\W_l$. For $D\ge1$, $j,s\in\N$ and a finite set $\Lambda$, a map $f:\W^\Lambda\to\mathcal R$ is \emph{$(D,j,s)$-bounded} if $f$ has size $\le s$ (Conventions), $f(y)\in\mathcal R_{[j,j+1)}$ and $|f(y)|_D\le2^{2s}$ for all $y$. A map $T:\W^{\Lambda'}\to\W^\Lambda$ is a \emph{selection} if each coordinate $T(\cdot)_i$ is $y\mapsto y_{\rho(i)}$ for some $\rho(i)\in\Lambda'$, or the zero word.

\begin{lemma}\label{c2:lem:calc}
Let $D\ge1$, $j,s,s_c\in\N$ and $\Lambda,\Lambda',B$ finite sets.
\begin{enumerate}
\item[(a)] A $(D,j,s)$-bounded map is $(D,j,s')$-bounded for $s'\ge s$.
\item[(b)] If $f:\W^\Lambda\to\mathcal R$ is $(D,j,s)$-bounded, $\Lambda'\ne\emptyset$ and $T:\W^{\Lambda'}\to\W^\Lambda$ is a selection, then $f\circ T$ is $(D,j,s)$-bounded.
\item[(c)] If $f_c$ is $(D,j,s_c)$-bounded $(c\in J)$, then $\prod_cf_c$ is $(D,j,\sum_cs_c)$-bounded.
\item[(d)] If $f:\W^{\Lambda\sqcup B}\to\mathcal R$ is $(D,j,s)$-bounded, then $y\mapsto\sum_{b\in\W^B}f(y\sqcup b)$ is $(D,j,|B|\lambda+s)$-bounded.
\item[(e)] If $|J|=k\ge1$ and $f_c$ is $(D,j,s)$-bounded $(c\in J)$, then $\sum_cf_c$ is $(D,j,(k+1)^2+6ks)$-bounded.
\item[(f)] For a finite set $P$ and $a',b':P\to\Lambda$, $y\mapsto[y_{a'(\varpi)}=y_{b'(\varpi)}\ \forall\varpi]$ is $(D,j,|P|\lambda)$-bounded.
\end{enumerate}
\end{lemma}
\begin{proof}
On digits, $\W^\Lambda=\F^{\Lambda\times G_l}$ and $|G_l|=\lambda$. (a) Definition~\ref{od:def:size} and $2^{2s}\le2^{2s'}$. (b) On digits $T$ has the coordinates $(i,g)\mapsto y_{\rho(i)}(g)$ or the constant $0=\phi(y_{(i',g')})$ ($\phi\equiv0$, any digit $(i',g')$; $\Lambda'\times G_l\ne\emptyset$), which are unary; apply Lemma~\ref{c2:lem:digit}(i).

Values are values of $f$. (c) Lemma~\ref{c2:lem:digit}(ii); $\mathcal R_{[j,j+1)}$ is a ring and $|\prod_cf_c|_D\le\prod_c2^{2s_c}$ (Lemma~\ref{od:lem:norm}(b),(d)). (d) Lemma~\ref{c2:lem:digit}(iii) with $|\beta|=|B|\lambda$; $|\W^B|=2^{|B|\lambda}$, so $|\sum_bf(y\sqcup b)|_D\le2^{|B|\lambda+2s}\le2^{2(|B|\lambda+s)}$. (e) Lemma~\ref{c2:lem:digit}(vi); $|\sum_cf_c|_D\le k2^{2s}\le2^{k+2s}\le2^{2((k+1)^2+6ks)}$. (f) Lemma~\ref{c2:lem:digit}(iv) with $P\times G_l$; the values $0,1$ lie in $\mathcal R_{[j,j+1)}$ and have norm $\le1$.
\end{proof}

\paragraph{The two cuts}
In this paragraph, we prove Proposition~\ref{cr:inp:cross}: the factorization of a sum of the form~\eqref{cr:eq:mainU} along a cut with few nonzero crossing words (Lemma~\ref{c2:lem:cut}), the factorization by copying the words of one side (Lemma~\ref{c2:lem:copy}) and the size of a factorized sum (Lemma~\ref{c2:lem:back}).

Notation: $\lambda=2^l$, $\W=\W_l$, $O=\{\bullet\}\sqcup[4]\sqcup(\{0,1\}\times[5])$; for $F:\W^O\to\mathcal R$ we write $F(\theta,\xi,\eta)$ with $\theta\in\W$, $\xi\in\W^{[4]}$, $\eta\in\W^{\{0,1\}\times[5]}$. For $x\in\W^{[4]\times[4]}$, a cut $r$ and a side $\sigma$ put $x^{r,\sigma}=(x_{v^r_\sigma(b),t})_{(b,t)\in\{0,1\}\times[4]}$ (Definition~\ref{cr:def:crosstab}). For a family $B=(B_v)_{v\in[4]}$ of maps $\W^O\to\mathcal R$ put
\begin{equation}\label{c2:eq:VB}
 V_B(x)=\sum_{\theta\in\W}\ \sum_{u\in\W^{[4]\times[5]}}\ \prod_{v\in[4]}B_v\bigl(\theta,\,x_v,\,(b,q)\mapsto u(\epsilon_b(v),q)\bigr).
\end{equation}
For the cut $r$ let $(\kappa^0_0,\kappa^0_1,\chi^0_0,\chi^0_1)=(0,1,2,3)$ and $(\kappa^1_0,\kappa^1_1,\chi^1_0,\chi^1_1)=(2,3,0,1)$ (edges numbered as in Definition~\ref{cr:def:cyctab}). The values $(v^r_\sigma(b))_{(\sigma,b)=(0,1),(0,0),(1,1),(1,0)}$ are $(0,1,2,3)$ for $r=0$ and $(0,3,2,1)$ for $r=1$; with $\epsilon_0=(0,0,1,1)$, $\epsilon_1=(2,3,3,2)$ this gives
\begin{equation}\label{c2:eq:edges}
 \epsilon_r\bigl(v^r_\sigma(b)\bigr)=\kappa^r_\sigma,\qquad\epsilon_{1-r}\bigl(v^r_\sigma(b)\bigr)=\chi^r_{[b=\sigma]}\qquad(r,\sigma,b\in\{0,1\}):
\end{equation}
$\kappa^r_\sigma$ is the edge inside the side $\sigma$, and $\chi^r_0,\chi^r_1$ are the two edges crossing the cut.

\begin{lemma}[Sparse cut]\label{c2:lem:cut}
Let $D\ge1$, $j,s_B\in\N$, $r\in\{0,1\}$, $Q\subseteq[5]$, $M=1+2|Q|$, and let $B_v:\W^O\to\mathcal R$ $(v\in[4])$ be $(D,j,s_B)$-bounded with
\begin{equation}\label{c2:eq:sparse}
 B_v(\theta,\xi,\eta)\ne0\ \Longrightarrow\ \eta(1-r,q)=0\quad(q\in[5]\smallsetminus Q).
\end{equation}
Then there are $(D,j,5\lambda+2s_B)$-bounded $C_\sigma:\W^{(\{0,1\}\times[4])\sqcup[M]}\to\mathcal R$ $(\sigma\in\{0,1\})$ with
\[
 V_B(x)=\sum_{\vartheta\in\W^{[M]}}\ \prod_{\sigma\in\{0,1\}}C_\sigma\bigl(x^{r,\sigma},\vartheta\bigr)\qquad(x\in\W^{[4]\times[4]}).
\]
\end{lemma}
\begin{proof}
Write $u\in\W^{[4]\times[5]}$ as $(i_0,i_1,z_0,z_1)$ with $i_\sigma=u(\kappa^r_\sigma,\cdot)$, $z_t=u(\chi^r_t,\cdot)\in\W^{[5]}$; this is a bijection. For $\xi\in\W^{\{0,1\}\times[4]}$, $\theta\in\W$, $z=(z_0,z_1)$ and $i\in\W^{[5]}$ let $\eta^\sigma_b(i,z)\in\W^{\{0,1\}\times[5]}$ be given by $\eta^\sigma_b(r,q)=i(q)$, $\eta^\sigma_b(1-r,q)=z_{[b=\sigma]}(q)$, and
\[
 E_\sigma(\xi;\theta,z)=\sum_{i\in\W^{[5]}}\ \prod_{b\in\{0,1\}}B_{v^r_\sigma(b)}\bigl(\theta,\,\xi_{b,\cdot},\,\eta^\sigma_b(i,z)\bigr).
\]
By~\eqref{c2:eq:edges}, the third argument of $B_{v^r_\sigma(b)}$ in~\eqref{c2:eq:VB} is $\eta^\sigma_b(i_\sigma,z)$. As $(\sigma,b)\mapsto v^r_\sigma(b)$ is a bijection onto $[4]$, distributing the sums over $i_0,i_1$ gives
\begin{equation}\label{c2:eq:Efac}
 V_B(x)=\sum_{\theta\in\W}\ \sum_{z\in(\W^{[5]})^2}\ E_0(x^{r,0};\theta,z)\,E_1(x^{r,1};\theta,z).
\end{equation}
If a term of~\eqref{c2:eq:Efac} is nonzero, then $E_0\ne0$, so for some $i$ both factors $B_{v^r_0(b)}(\cdots)$ $(b=0,1)$ are nonzero, and~\eqref{c2:eq:sparse} gives $z_{[b=0]}(q)=0$ for $q\notin Q$ and $b=0,1$. Fix a bijection $[M]\cong\{\bullet\}\sqcup(\{0,1\}\times Q)$ and let $\vartheta\mapsto(\vartheta_\bullet,z(\vartheta))$, $z(\vartheta)_t(q)=\vartheta_{t,q}$ $(q\in Q)$, $z(\vartheta)_t(q)=0$ $(q\notin Q)$; it is a bijection from $\W^{[M]}$ onto the pairs $(\theta,z)$ with $z_0,z_1$ vanishing off $Q$. Hence the identity holds with
\[
 C_\sigma(\xi,\vartheta)=E_\sigma(\xi;\vartheta_\bullet,z(\vartheta))=\sum_{i\in\W^{[5]}}\prod_{b\in\{0,1\}}B_{v^r_\sigma(b)}\bigl(T_b(\xi,\vartheta,i)\bigr),
\]
where $T_b:\W^{(\{0,1\}\times[4])\sqcup[M]\sqcup[5]}\to\W^O$ is a selection. By Lemma~\ref{c2:lem:calc}(b), (c), (d), $C_\sigma$ is $(D,j,5\lambda+2s_B)$-bounded.
\end{proof}

\begin{lemma}[Copying one side]\label{c2:lem:copy}
Let $D\ge1$, $j,s_\psi\in\N$, $r\in\{0,1\}$ and $\psi:\W^{[4]\times[4]}\to\mathcal R$ $(D,j,s_\psi)$-bounded. There are $(D,j,s_\psi+8\lambda)$-bounded $C_\sigma:\W^{(\{0,1\}\times[4])\sqcup[8]}\to\mathcal R$ with $\psi(x)=\sum_{\vartheta\in\W^{[8]}}\prod_\sigma C_\sigma(x^{r,\sigma},\vartheta)$ for all $x$.
\end{lemma}
\begin{proof}
Fix a bijection $\varkappa:\{0,1\}\times[4]\to[8]$. Put $C_1(\xi,\vartheta)=[\xi_{b,t}=\vartheta_{\varkappa(b,t)}\ \forall b,t]$ and $C_0(\xi,\vartheta)=\psi(y)$ with $y_{v^r_0(b),t}=\xi_{b,t}$, $y_{v^r_1(b),t}=\vartheta_{\varkappa(b,t)}$. By Lemma~\ref{c2:lem:calc}(f), (b), (a) both are $(D,j,s_\psi+8\lambda)$-bounded.

The factor $C_1(x^{r,1},\vartheta)$ selects the single $\vartheta$ with $\vartheta_{\varkappa(b,t)}=x_{v^r_1(b),t}$, and for it $C_0(x^{r,0},\vartheta)=\psi(x)$.
\end{proof}

\begin{lemma}[Size of a factorized sum]\label{c2:lem:back}
Let $D\ge1$, $j,s_C,M\in\N$, $r\in\{0,1\}$ and $C_\sigma:\W^{(\{0,1\}\times[4])\sqcup[M]}\to\mathcal R$ $(D,j,s_C)$-bounded. Then $\psi(x)=\sum_{\vartheta\in\W^{[M]}}\prod_\sigma C_\sigma(x^{r,\sigma},\vartheta)$ is $(D,j,M\lambda+2s_C)$-bounded on $\W^{[4]\times[4]}$.
\end{lemma}
\begin{proof}
$(x,\vartheta)\mapsto(x^{r,\sigma},\vartheta)$ is a selection; apply Lemma~\ref{c2:lem:calc}(b), (c), (d).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cr:inp:cross}]
\emph{Words.} Under the bijection $[2^l]\cong G_l$, $\F^\Theta=\W$, $\F^\Xi=\W^{[4]}$, $\F^\Upsilon=\W^{\{0,1\}\times[5]}$ and $\F^{[4]\times\Xi}=\W^{[4]\times[4]}$ (for $x'=4$, $w=2^l$); sizes are kept by Lemma~\ref{c2:lem:digit}(i) (a bijection of digits has unary coordinates). Let $A_{c,v},G_S,G_Z$ be as in Definition~\ref{cr:def:cyctab}(1) for $\mathrm{Cyc}_{D,j}(p;4,2^l,s)$, viewed as maps $\W^O\to\mathcal R$ and $\W^{[4]\times[4]}\to\mathcal R$.

By (a), the $A_{c,v}$ are $(D,j,s)$-bounded; by (a) and (d) (a representation has components in $\mathcal R_{[j,j+1)}$), so are $G_S,G_Z$. By~\eqref{cr:eq:mainU}, $U=\sum_{c\in[5]}V_{A_c}$ with $A_c=(A_{c,v})_v$.

\emph{Grouping.} Put $B^0_v=A_{4,v}$ and $B^1_v=\sum_{c\in[4]}A_{c,v}$. Fix $\theta,x,u$ and write $A_{c,v}(\cdots)$ for the factor of~\eqref{c2:eq:VB}. If $\prod_vA_{c_v,v}(\cdots)\ne0$ for some $(c_v)\in[4]^4$, then all $c_v$ are equal by Definition~\ref{cr:def:cyctab}(1)(b) (all four arguments have the first component $\theta$). Hence
\[
 \prod_vB^1_v(\cdots)=\sum_{(c_v)\in[4]^4}\prod_vA_{c_v,v}(\cdots)=\sum_{c\in[4]}\prod_vA_{c,v}(\cdots),\qquad U=V_{B^0}+V_{B^1}.
\]
By Lemma~\ref{c2:lem:calc}(e) with $k=4$, the $B^1_v$ are $(D,j,s_1)$-bounded, $s_1=25+24s$; the $B^0_v$ are $(D,j,s)$-bounded. Put $Q_0=\{4\}$, $Q_1=\{0,1,2\}$. Then $B^h$ satisfies~\eqref{c2:eq:sparse} with $r=h$, $Q=Q_h$: if $A_{4,v}(\theta,\xi,\eta)\ne0$ then $\eta(1,q)=0$ for $q<4$, and if $A_{c,v}(\theta,\xi,\eta)\ne0$ with $c\le3$ then $\eta(0,q)=0$ for $q\ge c$, in particular for $q\ge3$ (Definition~\ref{cr:def:cyctab}(1)(c)).

\emph{Tables.} Put $\psi_{U_0}=V_{B^0}$, $\psi_{U_1}=V_{B^1}$, $\psi_S=G_S$, $\psi_Z=G_Z$. Then $(\psi_{U_0}+\psi_{U_1},\psi_S,\psi_Z)(x)=(U,G_S,G_Z)(X)$ is a representation of $[x_0=x_2\text{ and }x_1=x_3]$ at $j$ with parameters $p$ by Definition~\ref{cr:def:cyctab}(1)(d): this is Definition~\ref{cr:def:crosstab}(a). The maps $A_{r,\tau,\sigma}$ of~\eqref{cr:eq:cut} are obtained as follows ($|Q_0|=1$, $|Q_1|=3$, so $1+2|Q_h|=n(h,U_h)$):
\begin{itemize}
\item $(r,\tau)=(0,U_0)$: Lemma~\ref{c2:lem:cut} with $(r,Q,B)=(0,Q_0,B^0)$, $M=3$; bound $5\lambda+2s$.
\item $(1,U_1)$: Lemma~\ref{c2:lem:cut} with $(1,Q_1,B^1)$, $M=7$; bound $5\lambda+2s_1=5\lambda+48s+50$.
\item $(1,U_0)$: by the case $(0,U_0)$ and Lemma~\ref{c2:lem:back}, $\psi_{U_0}$ is $(D,j,3\lambda+2(5\lambda+2s))$-bounded; Lemma~\ref{c2:lem:copy} with $r=1$, $M=8$; bound $21\lambda+4s$.
\item $(0,U_1)$: by the case $(1,U_1)$ and Lemma~\ref{c2:lem:back}, $\psi_{U_1}$ is $(D,j,7\lambda+2(5\lambda+2s_1))$-bounded; Lemma~\ref{c2:lem:copy} with $r=0$; bound $25\lambda+96s+100$.
\item $\tau\in\{S,Z\}$: Lemma~\ref{c2:lem:copy}; bound $s+8\lambda$.
\end{itemize}
Since $\lambda\ge1$, every bound is $\le25\lambda+96s+100\le1000(s+\lambda)$, and Lemma~\ref{c2:lem:calc}(a) gives Definition~\ref{cr:def:crosstab}(c) with size $1000(s+2^l)$.
\end{proof}

\paragraph{Counting and compaction formulas}
In this paragraph, we bound the plain size (Definition~\ref{od:def:size}(1)) of two conditions used in the proof of Proposition~\ref{cr:inp:permenc}: the number of ones of a binary vector lies in an interval (Lemma~\ref{c3:lem:count}), and a list of slots holds the active entries of a list in their order (Definition~\ref{c3:def:comp}, Lemma~\ref{c3:lem:comp}).

Both are site programs for $T=0$ (Definition~\ref{b2:def:prog}, Lemma~\ref{b2:lem:plain}(h)); the second uses the sorting network of Lemma~\ref{b2:lem:sortnet} as in the proof of Lemma~\ref{b2:lem:lookup}. We also pass from a single table to a table family offering it (Lemma~\ref{c3:lem:lift}). For $x\in\F^M$ put $|x|=|\{b<M:x_b=1\}|$.

\begin{lemma}[Counting]\label{c3:lem:count}
Let $M,w\ge1$ with $M<2^w$ and $\mathrm{lo},\mathrm{hi}\in\N$. Then $x\mapsto[\mathrm{lo}\le|x|\le\mathrm{hi}]$ on $\F^M$ has plain size $\le21wM$.
\end{lemma}
\begin{proof}
If $\mathrm{lo}>M$, the map is $0$, a single ternary factor. Let $\mathrm{lo}\le M$ and $\mathrm{hi}'=\min(\mathrm{hi},M)$; then $[|x|\le\mathrm{hi}]=[|x|\le\mathrm{hi}']$ and $\mathrm{lo},\mathrm{hi}'<2^w$. Consider the site program for $T=0$ on the digits $[M]$: the gates $\mathbf0,\mathbf1$; $r^0$ the constant register $0$ of width $w$; for $b<M$, $r^{b+1}$ the first $w$ digits of the register of Lemma~\ref{b2:lem:arith}(a) for $r^b$ and the register $(x_b,\mathbf0,\dots,\mathbf0)$ of width $w$ ($5w$ gates).

By induction on $b$, $r^b$ has value $\sum_{b'<b}x_{b'}\le M<2^w$, so $r^M$ has value $|x|$. Lemma~\ref{b2:lem:arith}(b) for $(r^M,\mathrm{lo})$ and for $(\mathrm{hi}',r^M)$, with constant registers of width $w$, gives gates of values $[\mathrm{lo}\le|x|]$ and $[|x|\le\mathrm{hi}']$ ($6w$ gates each). The two ternary factors $[w_0=1]$ on these gates give the map, and Lemma~\ref{b2:lem:plain}(h) gives size $\le2+5wM+12w+2\le21wM$.
\end{proof}

\begin{definition}[Compaction]\label{c3:def:comp}
Let $M\ge1$, $\Delta'$ a finite set, $\mathrm{act}\in\F^M$ and $\mathrm{val}=(\mathrm{val}_b)_{b<M}\in(\F^{\Delta'})^M$. Let $b_0<\dots<b_{|\mathrm{act}|-1}$ be the $b$ with $\mathrm{act}_b=1$. For $i\in\N$ put
\[
 \mathrm{Comp}(\mathrm{act},\mathrm{val})_i=\mathrm{val}_{b_i}\quad(i<|\mathrm{act}|),\qquad\mathrm{Comp}(\mathrm{act},\mathrm{val})_i=0\quad(i\ge|\mathrm{act}|).
\]
For $\kappa'\in\N$ let $\mathrm{Cp}_{\kappa'}(\mathrm{act},\mathrm{val},\mathrm{out})=[\mathrm{out}_i=\mathrm{Comp}(\mathrm{act},\mathrm{val})_i\ (i<\kappa')]$ on $\F^M\times(\F^{\Delta'})^M\times(\F^{\Delta'})^{\kappa'}$.
\end{definition}

Compaction acts coordinatewise: for $\delta\in\Delta'$, $\mathrm{Comp}(\mathrm{act},\mathrm{val})_i(\delta)=\mathrm{Comp}(\mathrm{act},(\mathrm{val}_b(\delta))_b)_i$. If $|\mathrm{act}|\le\kappa'$ and $\mathrm{val}_b=\mathrm{val}'_b=0$ for all $b$ with $\mathrm{act}_b=0$, then
\begin{equation}\label{c3:eq:compinj}
 \mathrm{Comp}(\mathrm{act},\mathrm{val})_i=\mathrm{Comp}(\mathrm{act},\mathrm{val}')_i\ (i<\kappa')\ \Longleftrightarrow\ \mathrm{val}=\mathrm{val}',
\end{equation}
since the left side says $\mathrm{val}_{b_i}=\mathrm{val}'_{b_i}$ for $i<|\mathrm{act}|$.

\begin{lemma}[Compaction formula]\label{c3:lem:comp}
Let $M\ge1$, $\Delta'$ a finite set with $K=|\Delta'|\ge1$, $\kappa'\in\N$, $u$ least with $2^u\ge M$ and $w=u+1$. Then $\mathrm{Cp}_{\kappa'}$ has plain size $\le10Mw^2(w+K)+\max(\kappa'-M,0)K$.
\end{lemma}
\begin{proof}
If $\kappa'>M$, then $\mathrm{Comp}(\mathrm{act},\mathrm{val})_i=0$ for $i\ge M\ge|\mathrm{act}|$, so $\mathrm{Cp}_{\kappa'}=\mathrm{Cp}_M\cdot\prod_{M\le i<\kappa'}[\mathrm{out}_i=0]$, a product with $(\kappa'-M)K$ further ternary factors (Lemma~\ref{b2:lem:plain}(b)). Let $\kappa'\le M$. Identify $\Delta'$ with $[K]$ and put $N=2^u$.

Consider the following site program for $T=0$ on the digits of $(\mathrm{act},\mathrm{val},\mathrm{out})$: the gates $\mathbf0,\mathbf1$, and for $p<M$ the gates $\neg\mathrm{act}_p$ and $\mathrm{act}_p\wedge\mathrm{val}_{p,k}$ $(k<K)$.

The \emph{record} at $p\in[N]$ consists of a key register of width $w$ and a payload register of width $K$: for $p<M$ the key is the constant digits of $p$ followed by $\neg\mathrm{act}_p$, and the payload is $(\mathrm{act}_p\wedge\mathrm{val}_{p,k})_{k<K}$; for $M\le p<N$ the key is the constant register of value $2^u+p$ and the payload is $0$. Thus the key values are
\[
 \kappa^0_p=p\ \ (p<M,\ \mathrm{act}_p=1),\qquad\kappa^0_p=2^u+p\ \ (\text{otherwise}),
\]
pairwise distinct and $<2^w$. For the comparators $(p_1,q_1),\dots,(p_{M'},q_{M'})$ of the network $\mathsf S_u$ of Lemma~\ref{b2:lem:sortnet}, $M'=2^{u-2}u(u+1)$, form in turn the gate $c_j=[\kappa_{q_j}<\kappa_{p_j}]$ of the current keys (Lemma~\ref{b2:lem:arith}(b), $6w+1$ gates) and exchange the records at $p_j$ and $q_j$ where $c_j=1$ (Lemma~\ref{b2:lem:arith}(d), $4(w+K)$ gates).

As in the forward pass of the proof of Lemma~\ref{b2:lem:lookup}, the list of records after step $j$ is the list before it composed with the transposition of $p_j,q_j$ or with the identity, and on keys step $j$ is the comparator $(p_j,q_j)$. Hence the final list is a permutation of the initial list with increasing keys (Lemma~\ref{b2:lem:sortnet} with the ordered set $[2^w]$), and, the keys being distinct, its record at $i$ is the record with the $i$-th smallest key.

The keys of the active $p<M$ are smaller than all other keys and increase with $p$; so the final payload $P^*_i$ at $i<M$ is the payload $\mathrm{val}_{b_i}$ of $b_i$ if $i<|\mathrm{act}|$, and the payload $0$ of an inactive or added record if $i\ge|\mathrm{act}|$: $P^*_i=\mathrm{Comp}(\mathrm{act},\mathrm{val})_i$. The ternary factors $[\mathrm{out}_{i,k}=P^*_{i,k}]$ $(i<\kappa'\le M,\ k<K)$ give $\mathrm{Cp}_{\kappa'}$.

There are at most $2+M(K+1)+M'(10w+4K+1)$ gates and $\kappa'K\le MK$ factors. If $u=0$, then $M=1$, $M'=0$ and Lemma~\ref{b2:lem:plain}(h) gives size $\le3+2K\le10(1+K)$. If $u\ge1$, then $2^{u-1}<M$, so $M'\le\frac M2w^2$, and with $10w+4K+1\le11w+4K$ and $2+M\le3Mw^3$, Lemma~\ref{b2:lem:plain}(h) gives size
\[
 \le2+M+2MK+\tfrac M2w^2(11w+4K)\le Mw^2\bigl(3w+2K+\tfrac{11}2w+2K\bigr)\le10Mw^2(w+K).\qedhere
\]
\end{proof}

\begin{lemma}[One table]\label{c3:lem:lift}
Let $a',j\in\N$, $D\ge1$ and $\varphi:\F^{[a']}\to\{-1,0,1\}\times\Z$ with $|\varphi(\cdot)_2|\le D$. Let $\mathcal V_\varphi^j$ be the table family with arity $a'$, set $\{\ast\}$, $i(\ast)=j$ and table $\varphi$.
\begin{enumerate}
\item[(a)] $\mathcal V^j_\varphi$ is bounded by $D$ on $[j,j+1)$; every map and every word map of size $\le s$ over $\mathcal V^j_\varphi$ has values in $\mathcal R_{[j,j+1)}$ of norm $|\cdot|_D\le2^{2s}$.
\item[(b)] If a table family $\mathcal V$ offers $\varphi$ at $j$, every map of size $\le s$ over $\mathcal V^j_\varphi$ has size $\le s$ over $\mathcal V$; the same holds for word maps.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Definition~\ref{od:def:tables} and Lemma~\ref{pk:lem:val}. (b) Let $v\in\mathcal V$ with $i(v)=j$ and $\epsilon:[a']\hookrightarrow[a]$ with $\phi_v(w)=\varphi(w\circ\epsilon)$. Replace every table factor $(\ast,\gamma,(f_k)_{k<a'})$ with arguments $\mathrm{arg}$ by $(v,\gamma,(f'_{k'})_{k'<a})$ with $f'_{\epsilon(k)}=f_k$, $f'_{k'}\equiv0$ for $k'\notin\epsilon([a'])$, and arguments $\mathrm{arg}'(\epsilon(k))=\mathrm{arg}(k)$, $\mathrm{arg}'=\mathrm{arg}$ on the control slot and on the other slots any argument.

On slot values $w$ with $\gamma(w_0)=1$ the new factor has the value $\sigma X_j^{d'}$ with $(\sigma,d')=\phi_v((f'_{k'}(w'_{k'}))_{k'})=\varphi((f_k(w'_k))_{k})$, the value of the old one. The auxiliary digits and the number of factors are unchanged.

By Definition~\ref{it:def:wside}, a word map $\psi:W_l^\Lambda\to\mathcal R$ has size $\le s$ over a table family if and only if its digit version $x\mapsto\psi\bigl(i\mapsto(g\mapsto x_{(i,g)})\bigr)$ on $\F^{\Lambda\times G_l}$ does; the digit version has size $\le s$ over $\mathcal V^j_\varphi$, hence over $\mathcal V$ by the case of maps, and so has $\psi$.
\end{proof}

\paragraph{Proof of Proposition~\ref{cr:inp:permenc}}
In this paragraph, we prove Proposition~\ref{cr:inp:permenc}. Only the translations $\pi_q(v)=v+q$ are used. For each $q$, Lemma~\ref{cr:lem:digits} gives a digit datum $B_q$; its letters are coded by $5+\lfloor n/4\rfloor$ digits, and each letter is written as a sum over the edge strings of $\mathrm{Cay}(g)$ of a product of one root value and one value per vertex, all read from one table $\varphi$ (Definition~\ref{c3:def:local}, Lemmas~\ref{c3:lem:letters}, \ref{c3:lem:table}).

The selected polynomials of Proposition~\ref{cr:prop:select} for the blocks of $n$ consecutive digits are then distributed over the vertices: for $U$ the word $0$ of every edge carries one common word with the codes of all blocks and the compacted inputs of the blocks with exceptional letters (Lemma~\ref{c3:lem:U}); for $S,Z$ the edges carry a copy of the whole input (Lemma~\ref{c3:lem:SZ}). That the common word is common is Lemma~\ref{c3:lem:conn}, since the generators span $\F_2^k$.

\emph{Notation.} Let $k,d,\beta,g,\ell,b,K,C,C',n,J$ be as in Proposition~\ref{cr:inp:permenc}, $H=\F_2^k$, $\bar h=|H|=2^k$, and
\[
 \mathrm{lo}=(C+b)n,\quad\mathrm{hi}=C'n,\quad\mathrm{acc}=Cn,\quad z=bn,\quad D_0=(C+C'+b)n,\quad a=\lfloor n/4\rfloor,
\]
\[
 \Delta=\{0,1\}\times[\beta]\times[n],\qquad\Delta_E=\{0,1\}\times[d]\times[\ell]\times[n],\qquad E=\F^{H\times[d]\times[\ell]\times[n]} .
\]
Fix bijections $\mathrm{num}_\beta:\F^{[\beta]\times[n]}\to[2^{\beta n}]$ and $\mathrm{num}_\ell:\F^{[\ell]\times[n]}\to[2^{\ell n}]$. We identify $\F^\Delta$ with $X_v=[2^{\beta n}]^2$ by $y'\mapsto(\mathrm{num}_\beta y'(0,\cdot),\mathrm{num}_\beta y'(1,\cdot))$, and $\F^{H\times\Delta}$ with $X=\prod_{v\in H}X_v$ by $y\mapsto(y(v))_v$, $y(v)=y(v,\cdot)$.

Let $\mathsf Y=\prod_{p\in H\times[d]}[2^{\ell n}]$, the edge strings of $\mathrm{Cay}(g)$ of length $\ell n$; $\mathrm{dec}:E\to\mathsf Y$, $\mathrm{dec}(\eta)_{(u,i)}=\mathrm{num}_\ell\,\eta(u,i,\cdot)$, is a bijection. For $\eta\in E$ and $v\in H$ let $\eta_v\in\F^{\Delta_E}$ be the data of the edges at $v$: $\eta_v(0,i,\cdot)=\eta(v,i,\cdot)$, $\eta_v(1,i,\cdot)=\eta(v+g_i,i,\cdot)$.

For $\xi\in\F^{\Delta_E}$ let $\mathrm w^v(\xi)\in\mathsf Y$ be given by $\mathrm w^v(\xi)_{(u,i)}=\mathrm{num}_\ell\,\xi(0,i,\cdot)$ if $u=v$, $=\mathrm{num}_\ell\,\xi(1,i,\cdot)$ if $u=v+g_i\ne v$, and $=0$ otherwise. The edges incident to $v$ are the $(u,i)$ with $u=v$ or $u=v+g_i$, so
\begin{equation}\label{c3:eq:wv}
 \mathrm w^v(\eta_v)_p=\mathrm{dec}(\eta)_p\qquad(p\text{ incident to }v,\ \eta\in E).
\end{equation}

\emph{Digit data.} For $q\in H$ put $\mathsf I_q(y)=a_{\pi_q}(y)=[y(v,1,\cdot)=y(v+q,0,\cdot)\ \forall v]$ on $X$. By hypothesis $a_{\pi_q}$ satisfies $\mathrm{Int}(\mathcal T;J,\mathrm{lo},\mathrm{hi},\mathrm{acc},z)$, and $\mathrm{lo}=\mathrm{acc}+z$; Lemma~\ref{cr:lem:digits} gives a digit datum $B_q=(t^q,h^q,\varepsilon^q)$ on $X$ with $J$ terms $t^q_\nu\in\mathcal T$ which represents $\mathsf I_q$ with exponents $(\mathrm{lo},\mathrm{hi},\mathrm{acc})$.

Choose $\alpha^{q,\nu}_v:\F^\Delta\times\mathsf Y\to\{-1,0,1\}$ for $t^q_\nu$ as in Definition~\ref{od:def:contr}. We write $\mathcal L=\mathcal L_{J,z}$ and use the letters of $B_q$ at the variable $X_j$ (Definition~\ref{cr:def:datum} with $i=j$, the term index written $\nu$): $M_\nu(y)=t^q_\nu(y)X_j^{-h^q_\nu}$, etc. A letter of type $\mathsf P,\mathsf Q,\mathsf N$ or $\mathsf I$ is \emph{exceptional}. For an exceptional letter $\lambda$ let $\hat\lambda_q(y)\in\{-1,0,1\}\times\Z$ be
\begin{gather*}
 \hat{\mathsf I}_q(y)=([\mathsf I_q(y)],0),\qquad\hat{\mathsf P}_{k,q}(y)=(\varepsilon^q_{0,k}(y),\mathrm{lo}-k),\\
 \hat{\mathsf Q}_{k,q}(y)=(\varepsilon^q_{1,k}(y),-\mathrm{hi}-k),\qquad\hat{\mathsf N}_{k,q}(y)=(-\varepsilon^q_{0,k}(y),\mathrm{lo}-k),
\end{gather*}
so that $\lambda(y)=\sigma X_j^{d'}$ for $(\sigma,d')=\hat\lambda_q(y)$.

\emph{Codes.} Let $\mathrm{Fl}=\{\mathsf p,\mathsf q,\mathsf n,\mathsf e,\mathsf i\}$ and $\Gamma=\mathrm{Fl}\sqcup[a]$. As $|\mathcal L|=J+3(bn+1)+1\le2^a$, there is an injection $\mathrm{nm}:\mathcal L\to\F^a$. For $\lambda\in\mathcal L$ let $\mathrm{cd}(\lambda)\in\F^\Gamma$ be $\mathrm{nm}(\lambda)$ on $[a]$ and
\[
 \mathrm{cd}(\lambda)_{\mathsf p},\ \mathrm{cd}(\lambda)_{\mathsf q},\ \mathrm{cd}(\lambda)_{\mathsf n},\ \mathrm{cd}(\lambda)_{\mathsf i}=[\lambda\text{ has type }\mathsf P,\ \mathsf Q,\ \mathsf N,\ \mathsf I],\qquad\mathrm{cd}(\lambda)_{\mathsf e}=[\lambda\text{ is exceptional}];
\]
$\mathrm{cd}$ is injective. For $m\ge1$, $c=(c_o)_{o<m}\in(\F^\Gamma)^m$ and $f\in\mathrm{Fl}$ put $\#_f(c)=|\{o:c_o(f)=1\}|$, and for $\kappa\in\N$ and $\tau\in\{U,S,Z\}$ let $\mathrm{adm}_\tau(c)$ mean $\mathrm{lo}_\tau(f)\le\#_f(c)\le\mathrm{hi}_\tau(f)$ for all $f\in\mathrm{Fl}$, where $\mathrm{lo}_\tau(f)=0$ and $\mathrm{hi}_\tau(f)=m$ except for
\begin{gather*}
 \mathrm{hi}_U(\mathsf p)=\mathrm{hi}_U(\mathsf q)=\kappa,\quad\mathrm{hi}_U(\mathsf n)=\mathrm{hi}_U(\mathsf i)=0,\quad\mathrm{hi}_U(\mathsf e)=2\kappa;\\
 \mathrm{lo}_S(\mathsf p)=\kappa+1,\quad\mathrm{lo}_S(\mathsf e)=m,\quad\mathrm{hi}_S(\mathsf q)=0;\\
 \mathrm{lo}_Z(\mathsf q)=\kappa+1,\quad\mathrm{hi}_Z(\mathsf p)=\kappa,\quad\mathrm{hi}_Z(\mathsf n)=\mathrm{hi}_Z(\mathsf i)=0 .
\end{gather*}

\begin{definition}[Root and vertex values]\label{c3:def:local}
For $q,v\in H$ define $\hat\rho_q:\F^\Gamma\times\F^{H\times\Delta}\to\{-1,0,1\}\times\Z$ and $\hat\omega_{q,v}:\F^\Gamma\times\F^\Delta\times\F^{\Delta_E}\to\{-1,0,1\}\times\Z$ by
\begin{align*}
 \hat\rho_q(c,y)&=(1,0)\ \text{if }c_{\mathsf e}=0;\quad\hat\lambda_q(y)\ \text{if }c=\mathrm{cd}(\lambda),\ \lambda\text{ exceptional};\quad(0,0)\ \text{otherwise};\\
 \hat\omega_{q,v}(c,y',\xi)&=\bigl(\alpha^{q,\nu}_v(y',\mathrm w^v(\xi)),\,-[v=0]h^q_\nu\bigr)\ \text{if }c=\mathrm{cd}(M_\nu);\\
 &=\bigl([\xi(0,i,\cdot)=0\ \forall i<d],0\bigr)\ \text{if }c=\mathrm{cd}(\lambda),\ \lambda\text{ exceptional};\\
 &=(0,0)\ \text{if }c\notin\mathrm{cd}(\mathcal L),\ v=0;\qquad(1,0)\ \text{if }c\notin\mathrm{cd}(\mathcal L),\ v\ne0 .
\end{align*}
For $j\in\N$ let $\rho^j_q(c,y)$, $\omega^j_{q,v}(c,y',\xi)$ be $\sigma X_j^{d'}$ for $(\sigma,d')=\hat\rho_q(c,y)$, $\hat\omega_{q,v}(c,y',\xi)$, and
\[
 L^j_q(c,y)=\sum_{\eta\in E}\rho^j_q(c,y)\prod_{v\in H}\omega^j_{q,v}\bigl(c,y(v),\eta_v\bigr)\qquad(c\in\F^\Gamma,\ y\in\F^{H\times\Delta}).
\]
For $m\ge1$, $\kappa\in\N$ and $\tau\in\{U,S,Z\}$ let $\mathrm{Sel}^j_{q,\tau}(y)=\sum_{c\in(\F^\Gamma)^m}[\mathrm{adm}_\tau(c)]\prod_{o<m}L^j_q(c_o,y_o)$ for $y=(y_o)_{o<m}\in(\F^{H\times\Delta})^m$.
\end{definition}

\begin{lemma}[Letters]\label{c3:lem:letters}
Let $q\in H$ and $j\in\N$.
\begin{enumerate}
\item[(a)] All second components of $\hat\rho_q$, $\hat\omega_{q,v}$ have absolute value $\le D_0$, and $\rho^j_q(c,\cdot)\equiv1$ if $c_{\mathsf e}=0$.
\item[(b)] $L^j_q(\mathrm{cd}(\lambda),y)=\lambda(y)$ for $\lambda\in\mathcal L$, and $L^j_q(c,y)=0$ for $c\notin\mathrm{cd}(\mathcal L)$.
\item[(c)] For $m\ge1$ and $\kappa\in\N$, $\mathrm{Sel}^j_{q,\tau}=g_\tau$, the selected polynomial~\eqref{cr:eq:select} of $B_q$ for the blocks $\mathcal B=[m]$, $\kappa$ and $i=j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $-\mathrm{lo}\le h^q_\nu<\mathrm{hi}$ gives $|h^q_\nu|\le D_0$; for $k\le z$, $\mathrm{lo}-k\in[Cn,(C+b)n]$ and $-\mathrm{hi}-k\in[-(C'+b)n,-C'n]$. The second assertion is the definition.

(b) Let $c=\mathrm{cd}(M_\nu)$. Then $\rho^j_q=1$, and by~\eqref{c3:eq:wv}, the incidence property of $\alpha^{q,\nu}_v$ and the bijection $\mathrm{dec}$,
\[
 L^j_q(c,y)=X_j^{-h^q_\nu}\sum_{\eta\in E}\prod_v\alpha^{q,\nu}_v\bigl(y(v),\mathrm{dec}(\eta)\bigr)=X_j^{-h^q_\nu}\sum_{\mathrm y\in\mathsf Y}\prod_v\alpha^{q,\nu}_v(y(v),\mathrm y)=X_j^{-h^q_\nu}t^q_\nu(y)=M_\nu(y).
\]
Let $c=\mathrm{cd}(\lambda)$, $\lambda$ exceptional. Every edge $(u,i)$ is outgoing at exactly one vertex, so $\prod_v[\eta_v(0,i,\cdot)=0\ \forall i]=[\eta=0]$ and $L^j_q(c,y)=\rho^j_q(c,y)=\lambda(y)$. For $c\notin\mathrm{cd}(\mathcal L)$ the factor $\omega^j_{q,0}$ vanishes.

(c) By~(b), only $c=\mathrm{cd}\circ\lambda$ with $\lambda\in\mathcal L^m$ contribute, and $\prod_oL^j_q(c_o,y_o)=\prod_o\lambda_o(y_o)$. For such $c$, $\#_{\mathsf p},\#_{\mathsf q},\#_{\mathsf n},\#_{\mathsf i}$ are $\#_{\mathsf P}\lambda,\#_{\mathsf Q}\lambda,\#_{\mathsf N}\lambda,\#_{\mathsf I}\lambda$ and $\#_{\mathsf e}=m-\#_{\mathsf M}\lambda$.

Hence $\mathrm{adm}_U(c)$ says $\#_{\mathsf P}\lambda,\#_{\mathsf Q}\lambda\le\kappa$, $\#_{\mathsf N}\lambda=\#_{\mathsf I}\lambda=0$ and $\#_{\mathsf P}\lambda+\#_{\mathsf Q}\lambda\le2\kappa$, i.e.\ $\lambda\in\mathrm{Ad}_U$; $\mathrm{adm}_S(c)$ says $\#_{\mathsf P}\lambda>\kappa$, $\#_{\mathsf M}\lambda=0$, $\#_{\mathsf Q}\lambda=0$, i.e.\ $\lambda\in\mathrm{Ad}_S$; $\mathrm{adm}_Z(c)$ says $\#_{\mathsf P}\lambda\le\kappa<\#_{\mathsf Q}\lambda$ and $\#_{\mathsf N}\lambda=\#_{\mathsf I}\lambda=0$, i.e.\ $\lambda\in\mathrm{Ad}_Z$.

As $\mathrm{cd}$ is injective,
\[
 \mathrm{Sel}^j_{q,\tau}(y)=\sum_{\lambda\in\mathrm{Ad}_\tau}\prod_o\lambda_o(y_o)=g_\tau(y).
\]
\end{proof}

\begin{lemma}[The table]\label{c3:lem:table}
Assume $(\bar h(\bar h+1)+6+2\beta\bar h+2\beta+2d\ell)\le K$. There is $\varphi:\F^{[Kn]}\to\{-1,0,1\}\times\Z$ with $|\varphi(\cdot)_2|\le D_0$ such that for all $j\in\N$ and $q,v\in H$ the maps $\rho^j_q$ on $\F^{\Gamma\sqcup(H\times\Delta)}$ and $\omega^j_{q,v}$ on $\F^{\Gamma\sqcup\Delta\sqcup\Delta_E}$ have size $\le1$ over $\mathcal V^j_\varphi$ (Lemma~\ref{c3:lem:lift}).
\end{lemma}
\begin{proof}
Let
\[
 \mathrm{Md}=H\times(\{\ast\}\sqcup H),\qquad \Omega=\mathrm{Md}\sqcup\Gamma\sqcup(H\times\Delta)\sqcup\Delta\sqcup\Delta_E.
\]
Then
\[
 |\Omega|=\bar h(\bar h+1)+5+a+2\beta\bar hn+2\beta n+2d\ell n\le Kn,
\]
as $n\ge1$ and $a\le n$; fix an injection $\iota_\Omega:\Omega\to[Kn]$ and write $\tilde w=w\circ\iota_\Omega$. For $\mu\in\mathrm{Md}$ let $1_\mu\in\F^{\mathrm{Md}}$ be its indicator.

Put $\varphi(w)=\hat\rho_q(\tilde w|_\Gamma,\tilde w|_{H\times\Delta})$ if $\tilde w|_{\mathrm{Md}}=1_{(q,\ast)}$, $\varphi(w)=\hat\omega_{q,v}(\tilde w|_\Gamma,\tilde w|_\Delta,\tilde w|_{\Delta_E})$ if $\tilde w|_{\mathrm{Md}}=1_{(q,v)}$, and $\varphi(w)=(0,0)$ otherwise; $|\varphi(\cdot)_2|\le D_0$ by Lemma~\ref{c3:lem:letters}(a).

The table factor $(\ast,\gamma,(f_k)_{k<Kn})$ with $\gamma\equiv1$, $f_{\iota_\Omega(\mu)}\equiv[\mu=(q,\ast)]$ $(\mu\in\mathrm{Md})$, $f_{\iota_\Omega(o)}=\mathrm{id}$ with argument $o$ $(o\in\Gamma\sqcup(H\times\Delta))$, and $f_k\equiv0$ on the other slots (the control slot and the constant slots read any argument), has the value $\rho^j_q(c,y)$ at $(c,y)$. The same with $(q,v)$ and $\Gamma\sqcup\Delta\sqcup\Delta_E$ gives $\omega^j_{q,v}$.
\end{proof}

\begin{lemma}[Common edge values]\label{c3:lem:conn}
Let $g_0,\dots,g_{d-1}$ span $H$, $Z$ a finite set and $F_v:Z\to\mathcal R$ $(v\in H)$. Then
\[
 \sum_{\theta:H\times[d]\to Z}\ \prod_{v\in H}\Bigl([\theta(v,i)=\theta(v+g_i,i)=\theta(v,0)\ \forall i<d]\,F_v\bigl(\theta(v,0)\bigr)\Bigr)=\sum_{\zeta\in Z}\prod_{v\in H}F_v(\zeta).
\]
\end{lemma}
\begin{proof}
A constant $\theta\equiv\zeta$ satisfies all brackets. If all brackets hold for $\theta$, then $\theta(v,0)=\theta(v,i)=\theta(v+g_i,0)$ for all $v,i$ (the bracket at $v+g_i$, as $v+g_i+g_i=v$); so $\{v:\theta(v,0)=\theta(0,0)\}$ contains $0$ and is stable under $v\mapsto v+g_i$, hence equals $H$, and $\theta(v,i)=\theta(v,0)=\theta(0,0)$ for all $(v,i)$. Thus the nonzero terms are those of the constant $\theta$.
\end{proof}

\emph{Blocks.} From now on let $\varphi$ be as in Lemma~\ref{c3:lem:table}, and let $\mathcal V$, $D,j,l$ be as in Definition~\ref{cr:def:permtab}(2): $\mathcal V$ offers $\varphi$ at $j$, $D_0\le D$, $n\mid2^l$, $Kn\le2^l$. Put $m=2^l/n$, so $K\le m$, $\W=\W_l$, $\kappa=\lfloor m/(8\beta\bar h)\rfloor$, let $u$ be least with $2^u\ge m$, $w=u+1\le l+1$, and fix a bijection $\epsilon:[m]\times[n]\to G_l$.

For $x=(x_{v,c,t})\in\W^{H\times\{0,1\}\times[\beta]}$ and $o<m$ let $y_o(x)\in\F^{H\times\Delta}$, $y_o(x)(v,c,t,i)=x_{v,c,t}(\epsilon(o,i))$, be the block $o$ of $x$, and $x_v^{(o)}=y_o(x)(v)\in\F^\Delta$. Then
\begin{equation}\label{c3:eq:blocks}
 \bigl[x_{v,1,t}=x_{v+q,0,t}\ \forall v\in H,\ t<\beta\bigr]=\bigl[\mathsf I_q(y_o(x))\ \forall o<m\bigr].
\end{equation}
In Lemmas~\ref{c3:lem:U} and~\ref{c3:lem:SZ}, $q\in H$ is fixed, $\rho=\rho^j_q$, $\omega_v=\omega^j_{q,v}$, $L=L^j_q$, $\mathrm{Sel}_\tau=\mathrm{Sel}^j_{q,\tau}$ (with $m,\kappa$ as above), sizes are over $\mathcal V^j_\varphi$, and $\Psi_\tau$ is given by~\eqref{cr:eq:permpsi}.

\begin{lemma}[The polynomial $U$]\label{c3:lem:U}
Assume $n\ge20$. There are maps $A_{U,v}$ $(v\in H)$ as in Definition~\ref{cr:def:permtab}(1) for $\tau=U$ ($m_U=\ell+1$) of size $\le(128+2d+24\beta\bar h+20\beta)2^l(l+1)^3$ with $\Psi_U(x)=\mathrm{Sel}_U((y_o(x))_o)$ for all $x$.
\end{lemma}
\begin{proof}
\emph{Layout of the common word.} Since $8\beta\bar h\kappa\le m$ and $n\ge20$,
\[
 m(5+a)+2\kappa\cdot2\beta\bar hn\le m\bigl(5+\tfrac n4\bigr)+\tfrac{mn}2\le mn=2^l ;
\]
fix an injection $\iota_\Theta:([m]\times\Gamma)\sqcup([2\kappa]\times H\times\Delta)\to G_l$. For $\Theta\in\W$ let $c(\Theta)_o=(\Theta(\iota_\Theta(o,\gamma)))_{\gamma\in\Gamma}$ (the code of block $o$), $\mathrm{act}(\Theta)_o=c(\Theta)_o(\mathsf e)$ and $\mathrm{sl}(\Theta)_i=(\Theta(\iota_\Theta(i,v,\delta)))_{(v,\delta)}\in\F^{H\times\Delta}$ $(i<2\kappa)$.

Then $\Theta\mapsto(c(\Theta),\mathrm{sl}(\Theta))$ is a bijection from the words vanishing off $\iota_\Theta(\cdot)$ onto $(\F^\Gamma)^m\times(\F^{H\times\Delta})^{2\kappa}$.

\emph{The factors.} The arguments of $A_{U,v}$ are $x_v=(x_{v,c,t})$ and $\vartheta_v(\varsigma,i,r)\in\W$ $(\varsigma\in\{0,1\},\ i<d,\ r\le\ell)$; put $\Theta_v=\vartheta_v(0,0,0)$ and $\zeta^{(o)}_v(\varsigma,i,r,i')=\vartheta_v(\varsigma,i,r+1)(\epsilon(o,i'))$ $(r<\ell)$, so $\zeta^{(o)}_v\in\F^{\Delta_E}$. Let
\begin{align*}
 \mathrm{Ext}(c,\mathrm{sl})&=\sum_{Y\in(\F^{H\times\Delta})^m}\ \prod_{o<m}[c_o(\mathsf e)=1\text{ or }Y_o=0]\cdot\mathrm{Cp}_{2\kappa}\bigl((c_o(\mathsf e))_o,Y,\mathrm{sl}\bigr)\cdot\prod_{o<m}\rho(c_o,Y_o),\\
 \mathrm{Root}(\Theta)&=[\Theta=0\text{ off }\iota_\Theta(\cdot)]\cdot[\mathrm{adm}_U(c(\Theta))]\cdot\mathrm{Ext}\bigl(c(\Theta),\mathrm{sl}(\Theta)\bigr),\\
 \mathrm{Vt}_v(\Theta,x_v,\vartheta_v)&=\mathrm{Cp}_{2\kappa}\bigl(\mathrm{act}(\Theta),(x^{(o)}_v)_o,(\mathrm{sl}(\Theta)_i(v))_i\bigr)\cdot\prod_{o<m}\omega_v\bigl(c(\Theta)_o,x^{(o)}_v,\zeta^{(o)}_v\bigr),\\
 A_{U,v}(x_v,\vartheta_v)&=[\vartheta_v(\varsigma,i,0)=\Theta_v\ \forall\varsigma,i]\cdot\bigl(\mathrm{Root}(\Theta_v)\text{ if }v=0,\ 1\text{ if }v\ne0\bigr)\cdot\mathrm{Vt}_v(\Theta_v,x_v,\vartheta_v),
\end{align*}
with $\mathrm{Cp}$ of Definition~\ref{c3:def:comp} ($\Delta'=H\times\Delta$, resp.\ $\Delta$).

\emph{Identity.} Write $\vartheta(u,i,r)$ for the edge words in~\eqref{cr:eq:permpsi}; the argument of $A_{U,v}$ is $\vartheta_v(0,i,r)=\vartheta(v,i,r)$, $\vartheta_v(1,i,r)=\vartheta(v+g_i,i,r)$. Apply Lemma~\ref{c3:lem:conn} to the words $\theta(u,i)=\vartheta(u,i,0)$, $Z=\W$, the words $r\ge1$ being fixed. Then, with $y_o=y_o(x)$,
\begin{gather*}
 \Psi_U(x)=\sum_{\Theta\in\W}\mathrm{Root}(\Theta)\prod_v\mathrm{Cp}_{2\kappa}\bigl(\mathrm{act}(\Theta),(y_o(v))_o,(\mathrm{sl}(\Theta)_i(v))_i\bigr)\cdot\Sigma_\Theta,\\
 \Sigma_\Theta=\sum_{\vartheta|_{r\ge1}}\prod_v\prod_o\omega_v\bigl(c(\Theta)_o,y_o(v),\zeta^{(o)}_v\bigr).
\end{gather*}
The words $r\ge1$ correspond bijectively, through $\epsilon$, to families $(\eta^{(o)})_{o<m}\in E^m$, $\eta^{(o)}(u,i,r,i')=\vartheta(u,i,r+1)(\epsilon(o,i'))$, and $\zeta^{(o)}_v=(\eta^{(o)})_v$. Hence
\[
 \Sigma_\Theta=\prod_o\sum_{\eta\in E}\prod_v\omega_v(c(\Theta)_o,y_o(v),\eta_v),
\]
and $\rho(c(\Theta)_o,y_o)$ times the factor of block $o$ is $L(c(\Theta)_o,y_o)$.

Compaction acts coordinatewise. Hence the product of the $\mathrm{Cp}$ factors is
\[
 [\mathrm{sl}(\Theta)_i=\mathrm{Comp}(\mathrm{act}(\Theta),(y_o)_o)_i\ (i<2\kappa)] .
\]
Let $\Theta$ vanish off $\iota_\Theta(\cdot)$ and satisfy $\mathrm{adm}_U(c)$, $c=c(\Theta)$, and $\mathrm{sl}(\Theta)_i=\mathrm{Comp}(\mathrm{act},y)_i$ $(i<2\kappa)$.

Then $|\mathrm{act}|=\#_{\mathsf e}(c)\le2\kappa$, and by~\eqref{c3:eq:compinj} the only $Y$ in $\mathrm{Ext}$ with a nonzero term is $Y^0$, $Y^0_o=y_o$ if $c_o(\mathsf e)=1$ and $Y^0_o=0$ otherwise; by Lemma~\ref{c3:lem:letters}(a), $\mathrm{Ext}(c,\mathrm{sl}(\Theta))=\prod_o\rho(c_o,y_o)$. Summing over $\Theta$ by the bijection above,
\[
 \Psi_U(x)=\sum_{c\in(\F^\Gamma)^m}[\mathrm{adm}_U(c)]\prod_o\rho(c_o,y_o)\sum_{\eta\in E}\prod_v\omega_v(c_o,y_o(v),\eta_v)=\mathrm{Sel}_U((y_o)_o).
\]

\emph{Size.} By Lemma~\ref{c3:lem:table} and Lemma~\ref{b2:lem:plain}(e), each $\rho(c_o,Y_o)$ and $\omega_v(\cdots)$ has size $\le1$. By Lemma~\ref{b2:lem:plain}(b), (c), (e), (f), Lemma~\ref{c3:lem:count} (five factors, $M=m<2^w$) and Lemma~\ref{c3:lem:comp}: the first bracket of $A_{U,v}$ has size $\le2d2^l$; $[\Theta=0\text{ off }\iota_\Theta(\cdot)]$ is a product of $\le2^l$ ternary factors; $\mathrm{Root}$ has size $\le2^l+105wm+2\beta\bar h2^l+\bigl(2\beta\bar h2^l+10mw^2(w+2\beta\bar hn)+m\bigr)$; $\mathrm{Vt}_v$ has size $\le10mw^2(w+2\beta n)+m$.

With $mn=2^l$, $m\le2^l$ and $w\le l+1$, the sum is $\le(2d+1+105+4\beta\bar h+10+20\beta\bar h+1+10+20\beta+1)2^l(l+1)^3$.
\end{proof}

\subsection{The two auxiliary polynomials}\label{nf:auxpolys}
We construct the polynomials $S$ and $Z$ used in the Laurent representation. We use the notation of \S\ref{cr:sss:tables}.

\begin{lemma}[The polynomials $S$ and $Z$]\label{c3:lem:SZ}
For $\tau\in\{S,Z\}$ there are maps $A_{\tau,v}$ $(v\in H)$ as in Definition~\ref{cr:def:permtab}(1) ($m_\tau=2\beta\bar h$) of size $\le(112+4d\beta\bar h+2\beta+d\ell\bar h+\bar h)2^l(l+1)^3$ with $\Psi_\tau(x)=\mathrm{Sel}_\tau((y_o(x))_o)$ for all $x$.
\end{lemma}
\begin{proof}
Fix a bijection $e':H\times\{0,1\}\times[\beta]\to[2\beta\bar h]$. For $\Theta=(\Theta_r)_{r<2\beta\bar h}\in\W^{[2\beta\bar h]}$ let $y(\Theta)_o(u,c,t,i)=\Theta_{e'(u,c,t)}(\epsilon(o,i))$. With the arguments $x_v$ and $\vartheta_v(\varsigma,i,r)$ $(r<2\beta\bar h)$, and $\Theta_v=(\vartheta_v(0,0,r))_r$, put
\begin{multline*}
 A_{\tau,v}=[\vartheta_v(\varsigma,i,r)=\vartheta_v(0,0,r)\ \forall\varsigma,i,r]\cdot[\vartheta_v(0,0,e'(v,c,t))=x_{v,c,t}\ \forall c,t]\\
 \cdot\bigl(\mathrm{Sel}_\tau(y(\Theta_v))\text{ if }v=0,\ 1\text{ if }v\ne0\bigr).
\end{multline*}
Lemma~\ref{c3:lem:conn} with $Z=\W^{[2\beta\bar h]}$ gives $\Psi_\tau(x)=\sum_\Theta\prod_v[\Theta_{e'(v,c,t)}=x_{v,c,t}\ \forall c,t]\,\mathrm{Sel}_\tau(y(\Theta))=\mathrm{Sel}_\tau((y_o(x))_o)$, as exactly one $\Theta$ satisfies all brackets and $y(\Theta)_o=y_o(x)$ for it.

\emph{Size.} $\mathrm{Sel}_\tau$ is a sum over $m|\Gamma|=m(5+a)\le6\cdot2^l$ code digits of the product of $[\mathrm{adm}_\tau]$ (size $\le105wm$, Lemma~\ref{c3:lem:count}) and the $m$ maps $L(c_o,y_o)$, each a sum over $|H\times[d]\times[\ell]\times[n]|=d\ell\bar hn$ digits of a product of $1+\bar h$ maps of size $\le1$ (Lemma~\ref{c3:lem:table}); by Lemma~\ref{b2:lem:plain}(b), (c), (e), $\mathrm{Sel}_\tau$ has size $\le6\cdot2^l+105wm+d\ell\bar h2^l+(1+\bar h)m$.

The brackets have size $\le2d\cdot2\beta\bar h2^l+2\beta2^l$ (Lemma~\ref{b2:lem:plain}(f)). The sum is $\le(4d\beta\bar h+2\beta+6+105+d\ell\bar h+1+\bar h)2^l(l+1)^3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cr:inp:permenc}]
Let $K\ge K_*$ and the other hypotheses hold. Since $K_*$ dominates each of $\bar h(\bar h+1)+6+2\beta\bar h+2\beta+2d\ell$, $24\beta\bar h$, $10$, $128+2d+24\beta\bar h+20\beta$, $112+4d\beta\bar h+2\beta+d\ell\bar h+\bar h$ and $2+d\ell\bar h$ termwise, Lemmas~\ref{c3:lem:table}, \ref{c3:lem:U}, \ref{c3:lem:SZ} apply ($n\ge2K\ge20$).

Let $\varphi$ be given by Lemma~\ref{c3:lem:table}; then $|\varphi(\cdot)_2|\le D_0$. Let $\mathcal V,D,j,l$ be as in Definition~\ref{cr:def:permtab}(2), with the notation of the paragraph \emph{Blocks}, $s=K2^l(l+1)^3$ and
\[
 p=(e_p,b_p,\zeta_p,m_p)=(\lfloor C2^l/K\rfloor,(C+b)2^l,\lfloor C'2^l/K\rfloor,s).
\]
Let $q\in H$ and $A_{\tau,v}$ be given by Lemmas~\ref{c3:lem:U}, \ref{c3:lem:SZ}.

\emph{Sizes, supports, norms.} Each $A_{\tau,v}$ has size $\le K2^l(l+1)^3=s$ over $\mathcal V^j_\varphi$, hence over $\mathcal V$, and has values in $\mathcal R_{[j,j+1)}$ with $|A_{\tau,v}(\cdot)|_D\le2^{2s}$, by Lemma~\ref{c3:lem:lift} ($D_0\le D$).

\emph{Representation.} Let $c_0=8\beta\bar h$. Since $3c_0\le K\le m$, $\lfloor m/c_0\rfloor\ge3$ and $m<c_0(\lfloor m/c_0\rfloor+1)$, so $2m<2c_0\kappa+2c_0\le\frac83c_0\kappa\le K\kappa$. With $n\ge2K$, $C\ge1$ and $K(C+b)\le C'$:
\begin{align*}
 K(e_p+2m)&\le Cmn+2Km\le2Cmn\le K\cdot Cn\kappa,&&\text{so }e_p+2m\le\mathrm{acc}\,\kappa;\\
 \mathrm{lo}\cdot m&=(C+b)2^l=b_p;\\
 K(\zeta_p+\mathrm{lo}\cdot m)&\le C'mn+K(C+b)mn\le2C'mn\le K\cdot C'n\kappa,&&\text{so }\zeta_p+\mathrm{lo}\cdot m\le\mathrm{hi}\,\kappa .
\end{align*}
Every letter satisfies $|\lambda(y)|_D\le2^\mu$ with $\mu=d\ell\bar hn+1$: $|t^q_\nu(y)|\le2^{d\ell\bar hn}$ (Lemma~\ref{od:lem:contr}(a), $|H\times[d]|=d\bar h$ edges of length $\ell n$), $|X_j^{d'}|_D=2^{|d'|/D}\le2$ for $|d'|\le D_0$, and the other letters are signs times such monomials. As $|\mathcal L|\le2^a$, Proposition~\ref{cr:prop:select} gives $|g_\tau(y)|_D\le2^{m(a+\mu)}\le2^{(2+d\ell\bar h)2^l}\le2^s$ for $y\in X^{[m]}$.

Thus~\eqref{cr:eq:params} holds for $B_q$, $\mathcal B=[m]$ and $\kappa$, and Proposition~\ref{cr:prop:select} shows that $(g_U,g_S,g_Z)(y)$ is a representation of $[\mathsf I_q(y_o)\ \forall o]$ at $j$ with parameters $p$.

By Lemmas~\ref{c3:lem:U}, \ref{c3:lem:SZ}, \ref{c3:lem:letters}(c) and~\eqref{c3:eq:blocks}, $(\Psi_U,\Psi_S,\Psi_Z)(x)=(g_U,g_S,g_Z)((y_o(x))_o)$ is a representation of $[x_{v,1,t}=x_{v+q,0,t}\ \forall v,t]$ at $j$ with parameters $p$.

This is $\mathrm{Perm}_{D,j}(p;l,s)$, and $\varphi$ is a translation table for $(g,\beta,\ell,K,C,C',b,n)$.
\end{proof}

\paragraph{Proof of Proposition~\ref{cr:inp:cycenc}}
In this paragraph, we prove Proposition~\ref{cr:inp:cycenc} by the scheme of the preceding paragraph on the four-cycle. The input of $x'$ words of $w$ digits per vertex is cut into $d=x'w/n$ blocks; the common word $\theta$ carries the codes of all blocks and the compacted inputs of the blocks with exceptional letters; the polynomials $S,Z$ are computed directly.

The new point is that the contraction letters have edge strings of variable lengths $p,p,n-p,n-p$: the strings of all blocks are concatenated on each edge, from word $0$ on the edges $01,23$ and from word $c$ on the edges $03,12$, and each vertex recovers the strings of its blocks by marks read from the table and by the compaction formula (Lemma~\ref{c3:lem:comp}; see Lemma~\ref{c3:lem:cU}).

\emph{Notation.} Let $x,C,C',\beta,n,b,J$ and $B=(t,h,\varepsilon)$ be as in Proposition~\ref{cr:inp:cycenc}, and
\[
 \mathrm{lo}=(C+\beta)n,\quad\mathrm{hi}=C'n,\quad\mathrm{acc}=Cn,\quad z=\beta n,\quad D_0=(C+C'+\beta)n,\quad a=b+2 .
\]
We identify $\F^n$ with $[2^n]$ by a bijection, so $X=[2^n]^4=\F^{[4]\times[n]}$, $y(v)=y(v,\cdot)$, and $\mathsf I(y)=[y(0)=y(2),\ y(1)=y(3)]$. For $\nu<J$ choose $p_\nu\in[0,n]$ such that $t_\nu$ is a sign contraction of lengths $(p_\nu,p_\nu,n-p_\nu,n-p_\nu)$ on the four-cycle, and put $l^\nu_0=p_\nu$, $l^\nu_1=n-p_\nu$; the edges $0,1$ ($01,23$) have length $l^\nu_0$ and the edges $2,3$ ($03,12$) length $l^\nu_1$, and vertex $v$ is incident to the edges $\epsilon_0(v)$ and $\epsilon_1(v)$. Hence there are $\alpha^\nu_v:\F^n\times[2^{l^\nu_0}]\times[2^{l^\nu_1}]\to\{-1,0,1\}$ with
\begin{equation}\label{c3:eq:ccontr}
 t_\nu(y)=\sum_{\iota\in\prod_{e<4}[2^{l^\nu_{\sigma(e)}}]}\ \prod_{v<4}\alpha^\nu_v\bigl(y(v),\iota_{\epsilon_0(v)},\iota_{\epsilon_1(v)}\bigr),\qquad\sigma(e)=[e\ge2]
\end{equation}
(Definition~\ref{od:def:contr}). For $p\le n$ let $\mathrm{num}_p:\F^{[p]}\to[2^p]$ be a bijection. Letters, $\mathcal L=\mathcal L_{J,z}$, exceptional letters, $\hat\lambda(y)$, $\mathrm{Fl}$, $\Gamma=\mathrm{Fl}\sqcup[a]$, $\mathrm{nm}$, $\mathrm{cd}$, $\#_f$ and $\mathrm{adm}_\tau$ are as in the preceding paragraph (with $B$ in place of $B_q$, $\mathsf I$ in place of $\mathsf I_q$, the variable $X_i$, and $d$ blocks in place of $m$); $\mathrm{nm}$ exists as $|\mathcal L|=J+3\beta n+4\le2^a$.

For $\sigma\in\{0,1\}$, $c\in\F^\Gamma$ and $t<n$ put $\mu^\sigma(c,t)=[c=\mathrm{cd}(M_\nu)\text{ for some }\nu\text{ with }t<l^\nu_\sigma]$ (the \emph{marks}).

\begin{definition}[Root and vertex values on the four-cycle]\label{c3:def:clocal}
Let $\hat\rho(c,y)=(1,0)$ if $c_{\mathsf e}=0$, $\hat\lambda(y)$ if $c=\mathrm{cd}(\lambda)$ with $\lambda$ exceptional, and $(0,0)$ otherwise $(c\in\F^\Gamma,\ y\in\F^{[4]\times[n]})$. For $v<4$, $y'\in\F^n$ and $\xi^0,\xi^1\in\F^n$ let
\begin{align*}
 \hat\omega_v(c,y',\xi^0,\xi^1)&=\bigl(\alpha^\nu_v(y',\iota^\nu_0,\iota^\nu_1)\,[\xi^\sigma(t)=0\ (t\ge l^\nu_\sigma,\ \sigma<2)],\ -[v=0]h_\nu\bigr)\ \text{if }c=\mathrm{cd}(M_\nu),\\
 &\qquad\text{where }\iota^\nu_\sigma=\mathrm{num}_{l^\nu_\sigma}\bigl(\xi^\sigma|_{[l^\nu_\sigma]}\bigr)\ (\sigma<2);\\
 &=\bigl([\xi^0=\xi^1=0],0\bigr)\ \text{if }c=\mathrm{cd}(\lambda),\ \lambda\text{ exceptional};\\
 &=(0,0)\ \text{if }c\notin\mathrm{cd}(\mathcal L),\ v=0;\qquad(1,0)\ \text{if }c\notin\mathrm{cd}(\mathcal L),\ v\ne0 .
\end{align*}
For $i\in\N$ let $\rho^i$, $\omega^i_v$ be the corresponding signed monomials $\sigma X_i^{d'}$, and
\[
\begin{aligned}
 &L^i(c,y)=\sum_{e\in\F^{[4]\times[n]}}\rho^i(c,y)\prod_{v<4}\omega^i_v\bigl(c,y(v),e(\epsilon_0(v)),e(\epsilon_1(v))\bigr),\\
 &\mathrm{Sel}^i_\tau(y)=\sum_{c\in(\F^\Gamma)^d}[\mathrm{adm}_\tau(c)]\prod_{o<d}L^i(c_o,y_o)
\end{aligned}
\]
for $d\ge1$, $\kappa\in\N$ and $y=(y_o)_{o<d}\in(\F^{[4]\times[n]})^d$.
\end{definition}

\begin{lemma}[Letters on the four-cycle]\label{c3:lem:cletters}
Let $i\in\N$.
\begin{enumerate}
\item[(a)] All second components of $\hat\rho$, $\hat\omega_v$ have absolute value $\le D_0$, and $\rho^i(c,\cdot)\equiv1$ if $c_{\mathsf e}=0$.
\item[(b)] $L^i(\mathrm{cd}(\lambda),y)=\lambda(y)$ for $\lambda\in\mathcal L$, and $L^i(c,y)=0$ for $c\notin\mathrm{cd}(\mathcal L)$. In every nonzero term of $L^i(c,y)$, $e(e',t)=0$ unless $\mu^{\sigma(e')}(c,t)=1$.
\item[(c)] For $d\ge1$ and $\kappa\in\N$, $\mathrm{Sel}^i_\tau=g_\tau$, the selected polynomial of $B$ for $\mathcal B=[d]$, $\kappa$ and the variable $X_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) As in Lemma~\ref{c3:lem:letters}(a), with $k\le z=\beta n$: $\mathrm{lo}-k\in[Cn,(C+\beta)n]$, $-\mathrm{hi}-k\in[-(C'+\beta)n,-C'n]$.

(b) Let $c=\mathrm{cd}(M_\nu)$. Each edge is checked by its two endpoints, so the brackets restrict the sum to the $e$ with $e(e',t)=0$ for $t\ge l^\nu_{\sigma(e')}$, i.e.\ $e(e',t)=0$ unless $\mu^{\sigma(e')}(c,t)=1$; these $e$ correspond bijectively to the $\iota$ of~\eqref{c3:eq:ccontr} by $\iota_{e'}=\mathrm{num}\,e(e',\cdot)|_{[l^\nu_{\sigma(e')}]}$.

Hence
\[
 L^i(c,y)=X_i^{-h_\nu}t_\nu(y)=M_\nu(y).
\]
For $c=\mathrm{cd}(\lambda)$, $\lambda$ exceptional, only $e=0$ contributes, the marks vanish, and $L^i(c,y)=\rho^i(c,y)=\lambda(y)$. For $c\notin\mathrm{cd}(\mathcal L)$ the factor $\omega^i_0$ vanishes.

(c) As in Lemma~\ref{c3:lem:letters}(c).
\end{proof}

\begin{lemma}[The four-cycle table]\label{c3:lem:ctable}
There is $\varphi:\F^{[8n+8]}\to\{-1,0,1\}\times\Z$ with $|\varphi(\cdot)_2|\le D_0$ such that for every $i\in\N$ the maps $\rho^i$ on $\F^{\Gamma\sqcup([4]\times[n])}$, $\omega^i_v$ on $\F^{\Gamma\sqcup[n]\sqcup[n]\sqcup[n]}$ $(v<4)$ and, for $\sigma<2$ and $t<n$, $(c,\mathrm m)\mapsto[\mathrm m=\mu^\sigma(c,t)]$ on $\F^{\Gamma\sqcup\{\ast\}}$ have size $\le1$ over $\mathcal V^i_\varphi$ (Lemma~\ref{c3:lem:lift}).
\end{lemma}
\begin{proof}
Let $\mathrm{Md}=\{\ast\}\sqcup[4]\sqcup\{0,1\}$ and $\Omega=\mathrm{Md}\sqcup\Gamma\sqcup[4n]$; $|\Omega|=4n+b+14\le8n+8$ as $b+6\le n$. Fix an injection $\iota_\Omega:\Omega\to[8n+8]$, write $\tilde w=w\circ\iota_\Omega$ and
\[
 \tilde w|_{[4n]}=(r_0,r_1,r_2,r_3)\in(\F^n)^4.
\]
Put $\varphi(w)=\hat\rho(\tilde w|_\Gamma,(r_0,\dots,r_3))$ if $\tilde w|_{\mathrm{Md}}=1_\ast$; $\hat\omega_v(\tilde w|_\Gamma,r_0,r_1,r_2)$ if $\tilde w|_{\mathrm{Md}}=1_v$; $([r_1(0)=\mu^\sigma(\tilde w|_\Gamma,t)],0)$ if $\tilde w|_{\mathrm{Md}}=1_\sigma$ and $r_0=1_t$ is the indicator of some $t<n$; and $(0,0)$ otherwise.

By Lemma~\ref{c3:lem:cletters}(a), $|\varphi(\cdot)_2|\le D_0$. As in the proof of Lemma~\ref{c3:lem:table}, a single table factor with $\gamma\equiv1$, constant functions on the slots of $\mathrm{Md}$ (and of $r_0$ for the marks), the identity on the slots read, and $0$ elsewhere, gives each of the maps.
\end{proof}

\emph{Blocks.} From now on let $\varphi$ be as in Lemma~\ref{c3:lem:ctable}, and $\mathcal V,D,i,w,x'$ as in Definition~\ref{cr:def:cyctab}(2): $\mathcal V$ offers $\varphi$ at $i$, $D_0\le D$, $n\mid w$, $48n\le w$, $x'\le x$. Put $m_0=w/n\ge48$, $d=x'm_0$, $\kappa=\lfloor m_0/12\rfloor$, $L_w=\lfloor\log_2w\rfloor+1$, so $w<2^{L_w}$ and $\Lambda(w)=L_w^3$.

Sizes are over $\mathcal V^i_\varphi$, and $\rho=\rho^i$, $\omega_v=\omega^i_v$, $L=L^i$, $\mathrm{Sel}_\tau=\mathrm{Sel}^i_\tau$. For $x'\ge1$ let $\epsilon:[d]\times[n]\to[x']\times[w]$, $\epsilon(qm_0+r,t)=(q,rn+t)$ $(q<x',\ r<m_0)$, a bijection; for $X:[4]\times\Xi\to\F$ let $y_o(X)\in\F^{[4]\times[n]}$, $y_o(X)(v,t)=X(v,\epsilon(o,t))$. Then
\begin{equation}\label{c3:eq:cblocks}
 [X_0=X_2\text{ and }X_1=X_3]=\bigl[\mathsf I(y_o(X))\ \forall o<d\bigr].
\end{equation}
If $x\ge1$, let $\lambda_x$ be least with $2^{\lambda_x}\ge x$; then $\lambda_x\le x$, and for $1\le M'\le xw$ the least $u'$ with $2^{u'}\ge M'$ satisfies $u'+1\le L_w+\lambda_x+1\le(x+2)L_w$.

\begin{lemma}[The polynomial $U$ on the four-cycle]\label{c3:lem:cU}
Let $x'\ge1$. There are $A_{c,v}$ $(c\le x',\ v<4)$ as in Definition~\ref{cr:def:cyctab}(1) with~(b), (c), of size $\le259(x+1)(x+2)^3wL_w^3$, such that $U(X)$ of~\eqref{cr:eq:mainU} equals $\mathrm{Sel}_U((y_o(X))_o)$ for all $X$.
\end{lemma}
\begin{proof}
\emph{Layout.} By $n\ge6(x+1)b$, $b\ge11$ and $n\kappa\le w/12$,
\[
 d(a+5)+2\kappa\cdot4n\le\frac{xw(b+7)}{6(x+1)b}+\frac{2w}3\le\Bigl(\frac{18}{66}+\frac23\Bigr)w\le w ;
\]
fix an injection $\iota_\Theta:([d]\times\Gamma)\sqcup([2\kappa]\times[4]\times[n])\to[w]$, and define $c(\theta)_o$, $\mathrm{act}(\theta)_o=c(\theta)_o(\mathsf e)$ and $\mathrm{sl}(\theta)_j\in\F^{[4]\times[n]}$ $(j<2\kappa)$ for $\theta\in\F^{[w]}$ as in the proof of Lemma~\ref{c3:lem:U}.

For $c\le x'$ put $\kappa'_0=cw$, $\kappa'_1=(x'+1-c)w$, and for $u^0,u^1\in\F^{[x'+1]\times[w]}$ let $\mathrm{pk}_0(u^0)_j=u^0(\lfloor j/w\rfloor,j-w\lfloor j/w\rfloor)$ $(j<\kappa'_0)$ and $\mathrm{pk}_1(u^1)_j=u^1(c+\lfloor j/w\rfloor,j-w\lfloor j/w\rfloor)$ $(j<\kappa'_1)$ (the packed strings).

Index $\F^{[d]\times[n]}$ by $(o,t)\mapsto on+t$ for compaction (Definition~\ref{c3:def:comp}, $\Delta'$ a point).

\emph{The factors.} The arguments of $A_{c,v}$ are $\theta$, $X_v\in\F^{[x']\times[w]}$ and $u^\sigma=u(\epsilon_\sigma(v),\cdot,\cdot)$ $(\sigma<2)$; put $y^{(o)}_v=X_v\circ\epsilon(o,\cdot)\in\F^n$. Let $\mathrm{lo}_c=(c-1)w+1$ for $c\ge1$ and $\mathrm{lo}_0=0$, $\mathrm{Ext}$ be as in the proof of Lemma~\ref{c3:lem:U} (with $(\F^{[4]\times[n]})^d$ in place of $(\F^{H\times\Delta})^m$), and
\begin{align*}
 \mathrm{In}_v(\theta,X_v)&=[\theta=0\text{ off }\iota_\Theta(\cdot)]\,[\mathrm{adm}_U(c(\theta))]\,\mathrm{Cp}_{2\kappa}\bigl(\mathrm{act}(\theta),(y^{(o)}_v)_o,(\mathrm{sl}(\theta)_j(v))_j\bigr)\\
 &\qquad\cdot\bigl(\mathrm{Ext}(c(\theta),\mathrm{sl}(\theta))\text{ if }v=0,\ 1\text{ if }v\ne0\bigr),\\
 \mathrm{Mk}(\theta,\mathrm{mk}^0,\mathrm{mk}^1)&=\prod_{\sigma<2,\ o<d,\ t<n}\bigl[\mathrm{mk}^\sigma_{o,t}=\mu^\sigma(c(\theta)_o,t)\bigr]\cdot[\mathrm{lo}_c\le|\mathrm{mk}^0|\le cw],\\
 \mathrm{Ex}_\sigma(\mathrm{mk}^\sigma,P^\sigma,u^\sigma)&=\prod_{o,t}[\mathrm{mk}^\sigma_{o,t}=1\text{ or }P^\sigma_{o,t}=0]\cdot\mathrm{Cp}_{\kappa'_\sigma}\bigl(\mathrm{mk}^\sigma,P^\sigma,\mathrm{pk}_\sigma(u^\sigma)\bigr),\\
 \mathrm{Ed}_v(\theta,X_v,u^0,u^1)&=\sum_{\mathrm{mk}^0,\mathrm{mk}^1,P^0,P^1\in\F^{[d]\times[n]}}\mathrm{Mk}(\theta,\mathrm{mk}^0,\mathrm{mk}^1)\prod_{\sigma<2}\mathrm{Ex}_\sigma(\mathrm{mk}^\sigma,P^\sigma,u^\sigma)\\
 &\qquad\cdot\prod_{o<d}\omega_v\bigl(c(\theta)_o,y^{(o)}_v,P^0_o,P^1_o\bigr),\\
 A_{c,v}&=\bigl[u^0(q,\cdot)=0\ (q\ge c),\ u^1(q,\cdot)=0\ (q<c)\bigr]\cdot\mathrm{In}_v(\theta,X_v)\cdot\mathrm{Ed}_v(\theta,X_v,u^0,u^1),
\end{align*}
where $P^\sigma_o=(P^\sigma_{o,t})_{t<n}$. Property~(c) holds by the first bracket.

\emph{Marks and the index $c$.} Let $\bar{\mathrm{mk}}^\sigma(\theta)_{o,t}=\mu^\sigma(c(\theta)_o,t)$ and $P_*(\theta)=|\bar{\mathrm{mk}}^0(\theta)|\le dn=x'w$. In a nonzero term of $\mathrm{Ed}_v$, $\mathrm{mk}^\sigma=\bar{\mathrm{mk}}^\sigma(\theta)$ and $\mathrm{lo}_c\le P_*(\theta)\le cw$, i.e.\ $c=\lceil P_*(\theta)/w\rceil$. Hence $A_{c,v}(\theta,\dots)\ne0$ implies $c=c_*(\theta):=\lceil P_*(\theta)/w\rceil\le x'$, which is~(b). For $c=c_*(\theta)$,
\begin{equation}\label{c3:eq:ckappa}
 |\bar{\mathrm{mk}}^0|=P_*\le\kappa'_0,\qquad|\bar{\mathrm{mk}}^1|\le dn-P_*\le\kappa'_1,
\end{equation}
the second as $P_*>(c-1)w$ for $c\ge1$ and $P_*=0$ for $c=0$; here $|\bar{\mathrm{mk}}^1|=\sum(n-p_\nu)$ and $P_*=\sum p_\nu$ over the blocks with letter $M_\nu$.

\emph{Extraction.} Let $\mathrm{mk}\in\F^{[d]\times[n]}$, $\kappa'\ge|\mathrm{mk}|$. By~\eqref{c3:eq:compinj}, $P\mapsto(\mathrm{Comp}(\mathrm{mk},P)_j)_{j<\kappa'}$ is a bijection from the $P$ vanishing off $\mathrm{mk}$ onto the $\mathrm{pk}\in\F^{\kappa'}$ with $\mathrm{pk}_j=0$ for $j\ge|\mathrm{mk}|$; write $P(\mathrm{pk})$ for the inverse.

Fix $\theta$ with $c=c_*(\theta)$. In $\mathrm{Ed}_v$ the sum over $P^\sigma$ has the single term $P^\sigma=P(\mathrm{pk}_\sigma(u^\sigma))$ (with $\mathrm{mk}=\bar{\mathrm{mk}}^\sigma$) if $\mathrm{pk}_\sigma(u^\sigma)$ vanishes from $|\bar{\mathrm{mk}}^\sigma|$ on, and is $0$ otherwise.

\emph{Identity.} In~\eqref{cr:eq:mainU} the edge $e'$ is $\epsilon_\sigma(v)$ for its two endpoints $v$, with $\sigma=\sigma(e')$. Fix $\theta$ and $c=c_*(\theta)$ (other $c$ give $0$). By the first bracket, the sum over $u$ is a sum over the packed strings $\mathrm{pk}_{e'}\in\F^{\kappa'_{\sigma(e')}}$, and by the extraction both endpoints of $e'$ use the same $P_{e'}=P(\mathrm{pk}_{e'})$; as $\mathrm{pk}_{e'}$ runs over the strings vanishing from $|\bar{\mathrm{mk}}^{\sigma(e')}|$ on, $P_{e'}$ runs over the vectors vanishing off $\bar{\mathrm{mk}}^{\sigma(e')}$. Thus, with $c_o=c(\theta)_o$, $y_o=y_o(X)$,
\[
\begin{aligned}
 &\sum_u\prod_v\bigl([u^0(q,\cdot)=0\ (q\ge c),\ u^1(q,\cdot)=0\ (q<c)]\,\mathrm{Ed}_v\bigr)\\
 &\qquad=\prod_{o<d}\ \sum_{e}\prod_{v<4}\omega_v\bigl(c_o,y_o(v),e(\epsilon_0(v)),e(\epsilon_1(v))\bigr),
\end{aligned}
\]
the inner sum over the $e\in\F^{[4]\times[n]}$ with $e(e',t)=0$ unless $\mu^{\sigma(e')}(c_o,t)=1$; by Lemma~\ref{c3:lem:cletters}(b) it equals the sum over all $e$. The factors $\mathrm{In}_v$ are treated as in the proof of Lemma~\ref{c3:lem:U}.

The brackets $[\theta=0\text{ off }\iota_\Theta(\cdot)]$ and $[\mathrm{adm}_U(c(\theta))]$ occur in all four factors and take the values $0,1$, so their product over $v$ is the single bracket. As compaction acts coordinatewise and $y_o(v)=y^{(o)}_v$,
\[
 \prod_{v<4}\mathrm{Cp}_{2\kappa}\bigl(\mathrm{act}(\theta),(y^{(o)}_v)_o,(\mathrm{sl}(\theta)_j(v))_j\bigr)=\bigl[\mathrm{sl}(\theta)_j=\mathrm{Comp}(\mathrm{act}(\theta),(y_o)_o)_j\ (j<2\kappa)\bigr].
\]
If these brackets are $1$, then $|\mathrm{act}(\theta)|=\#_{\mathsf e}(c(\theta))\le2\kappa$ by $\mathrm{adm}_U$, so by~\eqref{c3:eq:compinj} the only $Y$ with a nonzero term in $\mathrm{Ext}(c(\theta),\mathrm{sl}(\theta))$ is $Y^0_o=y_o$ $(c_o(\mathsf e)=1)$, $Y^0_o=0$ $(c_o(\mathsf e)=0)$, and
\[
 \mathrm{Ext}=\prod_o\rho(c_o,Y^0_o)=\prod_o\rho(c_o,y_o),
\]
as $\rho(c_o,\cdot)\equiv1$ for $c_o(\mathsf e)=0$ (Lemma~\ref{c3:lem:cletters}(a)).

So $\prod_v\mathrm{In}_v$ is nonzero only if $\theta$ vanishes off $\iota_\Theta(\cdot)$, $\mathrm{adm}_U(c(\theta))$ and $\mathrm{sl}(\theta)_j=\mathrm{Comp}(\mathrm{act}(\theta),(y_o)_o)_j$ $(j<2\kappa)$, and then equals $\prod_o\rho(c_o,y_o)$. Summing over $\theta$,
\[
 U(X)=\sum_{c}[\mathrm{adm}_U(c)]\prod_oL(c_o,y_o)=\mathrm{Sel}_U((y_o)_o).
\]

\emph{Size.} Put $\ell_x=x+2$, so every compaction and counting formula below has width $\le\ell_xL_w$ (its length is $\le xw$). By Lemmas~\ref{b2:lem:plain}, \ref{c3:lem:count}, \ref{c3:lem:comp}, \ref{c3:lem:ctable}, with $d\le xw/n$ and $dn\le xw$, the sizes are: first bracket $\le2(x+1)w$; $[\theta=0\text{ off}\cdots]$ $\le w$; $\mathrm{adm}_U$ $\le105\ell_xL_wd$; vertex compaction $\le10d\ell_x^2L_w^2(\ell_xL_w+n)$; $\mathrm{Ext}$ $\le4xw+4xw+10d\ell_x^2L_w^2(\ell_xL_w+4n)+d$; marks $2xw$ digits and $2xw$ factors; count $\le21\ell_xL_wxw$; $P^0,P^1$: $2xw$ digits and $2xw$ factors; the two compactions $\le2\bigl(10xw\ell_x^2L_w^2(\ell_xL_w+1)+w\bigr)$; $\omega_v$: $d$ factors.

The sum is $\le(2+1+105+10+10+8+10+40+1+4+21+4+40+2+1)(x+1)\ell_x^3wL_w^3\le259(x+1)(x+2)^3wL_w^3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cr:inp:cycenc}]
Let $\varphi$ be given by Lemma~\ref{c3:lem:ctable}, and $\mathcal V,D,i,w,x'$ as in the paragraph \emph{Blocks}; $s=K_xw\Lambda(w)=K_xwL_w^3$ and
\[
 p=(e_p,b_p,\zeta_p,m_p)=(\lfloor Cw/32\rfloor,(C+\beta)xw,\lfloor C'w/32\rfloor,s).
\] Then $|\varphi(\cdot)_2|\le D_0$.

\emph{Case $x'=0$.} Then $\Xi=\emptyset$, $[X_0=X_2,X_1=X_3]=1$, and $A_{0,v}=[\theta=0][u^0=0][u^1=0]$ (size $\le3w$), $G_S=G_Z=0$ (single ternary factors) give $U=1$ and the representation $(1,0,0)$ of $1$; (b), (c) hold.

\emph{Case $x'\ge1$} (so $x\ge1$). Let $A_{c,v}$ be given by Lemma~\ref{c3:lem:cU}, and $G_\tau(X)=\mathrm{Sel}_\tau((y_o(X))_o)$ $(\tau\in\{S,Z\})$. By Lemma~\ref{b2:lem:plain}, \ref{c3:lem:count} and~\ref{c3:lem:ctable}, $\mathrm{Sel}_\tau$ has size $\le d(a+5)+105(x+2)L_wd+d(4n+5)\le120(x+1)(x+2)wL_w$ ($d(a+5)\le xw$, $L$ a sum over $4n$ digits of $5$ maps of size $\le1$).

As $259(x+1)(x+2)^3\le K_x$, all $A_{c,v}$, $G_S$, $G_Z$ have size $\le s$ over $\mathcal V^i_\varphi$, hence over $\mathcal V$, with values in $\mathcal R_{[i,i+1)}$ and norms $\le2^{2s}$ (Lemma~\ref{c3:lem:lift}); this is Definition~\ref{cr:def:cyctab}(1)(a), and (b), (c) are in Lemma~\ref{c3:lem:cU}.

\emph{Representation.} Since $m_0\ge48$, $\kappa\ge m_0/12-1\ge m_0/16$, so $n\kappa\ge w/16$. Since $n\ge6(x+1)b\ge66(x+1)>64x$, $2d\le2xw/n\le w/32$. With $C\ge1$ and $32x(C+\beta)\le C'$:
\begin{align*}
 e_p+2d&\le\tfrac{Cw}{32}+\tfrac{Cw}{32}\le Cn\kappa=\mathrm{acc}\,\kappa,\qquad\mathrm{lo}\cdot d=(C+\beta)x'w\le b_p,\\
 \zeta_p+\mathrm{lo}\cdot d&\le\tfrac{C'w}{32}+(C+\beta)xw\le\tfrac{C'w}{16}\le C'n\kappa=\mathrm{hi}\,\kappa .
\end{align*}
Every letter has $|\lambda(y)|_D\le2^{2n+1}$ ($|t_\nu(y)|\le2^{2n}$ by Lemma~\ref{od:lem:contr}(a), total length $2n$; $|X_i^{d'}|_D\le2$ for $|d'|\le D_0$), and $|\mathcal L|\le2^a$ with $a+2n+1\le4n$, so Proposition~\ref{cr:prop:select} gives $|g_\tau(y)|_D\le2^{4dn}\le2^{4xw}\le2^s$. Thus~\eqref{cr:eq:params} holds for $B$, $\mathcal B=[d]$ and $\kappa$, and $(g_U,g_S,g_Z)(y)$ is a representation of $[\mathsf I(y_o)\ \forall o]$ at $i$ with parameters $p$.

By Lemmas~\ref{c3:lem:cU}, \ref{c3:lem:cletters}(c) and~\eqref{c3:eq:cblocks}, $(U(X),G_S(X),G_Z(X))=(g_U,g_S,g_Z)((y_o(X))_o)$ is a representation of $[X_0=X_2\text{ and }X_1=X_3]$ at $i$ with parameters $p$. This is $\mathrm{Cyc}_{D,i}(p;x',w,s)$, so $\varphi$ is a four-cycle table for $(x,K_x,C,C',\beta,n)$.
\end{proof}

\paragraph{Proofs of the main statements}
In this paragraph, we prove Propositions~\ref{cr:prop:cycle}, \ref{cr:prop:perm} and Theorem~\ref{cr:thm:common}.
\begin{proof}[Proof of Proposition~\ref{cr:prop:cycle}]
Fix $x$ and put $\rho=6(x+1)$. Assertion~(C) with this $\rho$ gives $n_1,\beta$. Choose $b_0\in\N$ with $12(x+1)\beta b+2\le2^b$ for all $b\ge b_0$ (possible as $2^b/b\to\infty$), and put
\[
 n_0=n_1+\rho(b_0+11),\qquad K=K_x\ge1 .
\]
Let $C\ge1$, $C'\ge32(x+1)(C+\beta)$, $n\ge n_0(C+C')^3$. Then $C'\ge1$ and $n\ge n_1(C+C')^3$, so by~(C), with $b=\lfloor n/\rho\rfloor$, $S_n$ satisfies $\mathrm{Int}(\mathcal T^{\rm cyc}_n;2^b,(C+\beta)n,C'n,Cn,\beta n)$. Since $(C+\beta)n=Cn+\beta n$, Lemma~\ref{cr:lem:digits} gives a digit datum $B$ on $[2^n]^4$ with $J=2^b$ terms in $\mathcal T^{\rm cyc}_n$ and $z=\beta n$ which represents $y_0=y_2\wedge y_1=y_3$ with exponents $((C+\beta)n,C'n,Cn)$. Now
\[
 n\ge\rho(b_0+11)\ \Rightarrow\ b\ge b_0+11\ge11,\qquad\rho b\le n<\rho(b+1)\le2\rho b\ \Rightarrow\ \beta n\le12(x+1)\beta b,
\]
hence
\[
 J+3\beta n+4\le2^b+3\bigl(12(x+1)\beta b+2\bigr)-2<2^b+3\cdot2^b=2^{b+2}.
\]
All hypotheses of Proposition~\ref{cr:inp:cycenc} hold, and it gives a four-cycle table for $(x,K,C,C',\beta,n)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cr:prop:perm}]
Let $K_P$ be the constant of Assertion~(P) and $K_0=K_P+1$. Given $\nu,k_0$, (P) gives $k\ge k_0$, $d\ge1$ (called $D$ there), $g$ spanning $\F_2^k$, $\beta\ge d$, $\ell$ (called $l$ there) with $d^\nu\le2^k$, $\ell d\le K_P\beta$, and $n_0',b$. Then $\beta\ge1$ and $(\ell+1)d\le K_P\beta+\beta=K_0\beta$. Let $K=K_*\ge1$ be the constant of Proposition~\ref{cr:inp:permenc} for $(k,d,\beta,\ell)$, and
\[
 n_0=n_0'+n_1+2K,\qquad n_1=4\cdot21+4b+4 .
\]
Let $C\ge1$, $C'\ge K(C+b)$, $n\ge n_0(C+C')^3$. Then $C'\ge1$, $n\ge n_0'(C+C')^3$, and by~(P) every $a_\pi$ satisfies $\mathrm{Int}(\mathcal T;J,(C+b)n,C'n,Cn,bn)$ with $J=(C+C'+b)n$. Further $2K\le n$. Put $S=C+C'$ and $m=\lfloor n/4\rfloor$. Then $S\le S^3\le n$, $n\ge4\cdot21+4b+4$, so $m\ge21+b+1$, $(4b+4)n\le n^2$ and $n\le4m+3\le5m+2$; hence
\[
 J+3(bn+1)+1=Sn+4bn+4\le n^2+(4b+4)n\le2n^2\le2(5m+2)^2\le(5m+2)^3\le2^m,
\]
the last inequality because $(5m+2)^3\le2^m$ holds for $m=21$ and $\bigl((5m+7)/(5m+2)\bigr)^3\le(112/107)^3<2$ for $m\ge21$. Proposition~\ref{cr:inp:permenc} gives a translation table for $(g,\beta,\ell,K,C,C',b,n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cr:thm:common}]
Proposition~\ref{cr:prop:cycle} with $x=4$ gives $n_0',\beta',K'\ge1$. Put
\[
 K=160(1+\beta')+1000(K'+1)+K_0(1+b)+16+K_0,\qquad n_0=n_0'+n_1 .
\]
For $c,b''\in\N$ with $c(1+b'')\le K$ and $C\ge1$,
\begin{equation}\label{cr:eq:CK}
 c(C+b'')\le c(1+b'')C\le KC .
\end{equation}
Let $D,l,C,C',n$ satisfy~\eqref{cr:eq:commonhyp}. Then $n\ge1$ (as $n\mid2^l$), and by~\eqref{cr:eq:CK} with $(c,b'')=(160,\beta')$ and $(K_0,b)$:
\[
 32(4+1)(C+\beta')\le KC\le C',\qquad K_0(C+b)\le KC\le C' .
\]
As $n\ge n_0'(C+C')^3$ and $n\ge n_1(C+C')^3$, Proposition~\ref{cr:prop:cycle} gives a four-cycle table $\varphi_1$ for $(4,K',C,C',\beta',n)$, of arity $a_1=8n+8$, and the hypothesis gives a translation table $\varphi_2$ for $(g,\beta,\ell,K_0,C,C',b,n)$, of arity $a_2=K_0n$. Then $a_1+a_2\le(16+K_0)n\le Kn$. For $b''\in\{\beta',b\}$ we have $1+b''\le K$ and $C+C'\ge1$, so
\begin{equation}\label{cr:eq:Dbound}
 (C+C'+b'')n\le(1+b'')(C+C')n\le K(C+C')n\le D,
\end{equation}
which gives $|\varphi_r(y)_2|\le D$. Let $\mathcal V$ offer $\varphi_1,\varphi_2$ at $j$, and let $s,p_K$ be as in~\eqref{cr:eq:common}.

\emph{Cuts.} Apply Definition~\ref{cr:def:cyctab}(2) to $\varphi_1$ with $w=2^l$, $x'=4$: $D\ge(C+C'+\beta')n$ by~\eqref{cr:eq:Dbound}, $n\mid2^l$, $48n\le Kn\le2^l$. This gives $\mathrm{Cyc}_{D,j}(p_1;4,2^l,s_1)$ with $s_1=K'2^l(l+1)^3$, $p_1=(\lfloor C2^l/32\rfloor,4(C+\beta')2^l,\lfloor C'2^l/32\rfloor,s_1)$. Proposition~\ref{cr:inp:cross} gives $\mathrm{Cross}_{D,j}(p_1;l,1000(s_1+2^l))$. Now
\[
 1000(s_1+2^l)\le1000(K'+1)2^l(l+1)^3\le s,\qquad4(C+\beta')\le KC\ \text{by~\eqref{cr:eq:CK}},\qquad K\ge32,\qquad s_1\le s,
\]
so $p_1\preceq p_K$, and Lemma~\ref{cr:lem:mono}(b) gives $\mathrm{Cross}_{D,j}(p_K;l,s)$.

\emph{Translations.} Apply Definition~\ref{cr:def:permtab}(2) to $\varphi_2$: $D\ge(C+C'+b)n$ by~\eqref{cr:eq:Dbound}, $n\mid2^l$, $K_0n\le Kn\le2^l$. This gives $\mathrm{Perm}_{D,j}(p_2;l,s_2)$ with $s_2=K_02^l(l+1)^3\le s$ and $p_2=(\lfloor C2^l/K_0\rfloor,(C+b)2^l,\lfloor C'2^l/K_0\rfloor,s_2)$. Since $1\le K_0\le K$ and $C+b\le KC$ by~\eqref{cr:eq:CK} with $(c,b'')=(1,b)$, $p_2\preceq p_K$, and Lemma~\ref{cr:lem:mono}(b) gives $\mathrm{Perm}_{D,j}(p_K;l,s)$.
\end{proof}

\section{Local sums and joins of words}\label{nf:heading285}
\sectionopening{In this section, we sum over the new variable and then join the resulting words. The distribution of the endpoints controls the size of these sums. We begin in \S\ref{pk:sss:select} with selection at a new variable and packing of local sums over words.}

\subsection{Selection at a new variable and packing of local sums over words}\label{pk:sss:select}
We combine the tables of \S\ref{cr:sss:tables} (Proposition~\ref{cr:prop:perm}, Theorem~\ref{cr:thm:common}) with the graph of word equalities of \S\ref{it:sss:iter} (Theorem~\ref{it:thm:graph}) into a single statement, the \emph{triple representation} (Theorem~\ref{pk:thm:triple}): from Assertions~(C) and~(P) of Definition~\ref{od:def:CP} it produces a table family and one packed factor $E$ through which every transported translated formula has a selector representation in the sense of Definition~\ref{lp:def:rep}; this is the hypothesis of Corollary~\ref{lp:cor:conv} of \S\ref{lp:sss:route} (Corollary~\ref{pk:cor:rep}).

The packed factor is a product of local sums over words with a common multiplier (Definition~\ref{pk:def:factor}); the passage from the final local form of Definition~\ref{it:def:final} to a selector representation through it is Proposition~\ref{pk:prop:fin}. We also prove the replacement of conditions by their representations at a new variable under truncation (Lemma~\ref{pk:lem:step}) and the count of factors of a table family (Lemma~\ref{pk:lem:fac}).

We use the notation of \S\ref{od:sss:defs} (Definitions~\ref{od:def:laurent}--\ref{od:def:subst}), the representations and tables of Definitions~\ref{cr:def:rep}, \ref{cr:def:crosstab}, \ref{cr:def:permtab}, the plans, splittings, side and vertex hypotheses, base families, final local forms and the core property of Definitions~\ref{it:def:plan}--\ref{it:def:core}, which are stated in \S\ref{it:sss:iter} below (that section uses from the present one only \eqref{pk:eq:ineq} and Lemma~\ref{pk:lem:step}, whose proofs use only Definition~\ref{cr:def:rep}, \S\ref{od:sss:defs}, Lemma~\ref{lr:lem:trunc}, the balance conditions \eqref{it:eq:bal} and Lemmas~\ref{pk:lem:trT}, \ref{pk:lem:select} below, which use only Definition~\ref{od:def:laurent}), and the address systems and selector representations of Definitions~\ref{lp:def:addr}, \ref{lp:def:rep}.

The two size estimates (Propositions~\ref{pk:inp:size}, \ref{pk:inp:graph}) are proved in the last paragraph with sorting networks (Lemmas~\ref{p2:lem:sortrec}--\ref{p2:lem:deliver}). In \cite{abcQ} this material is \S39.5 (selection at a new variable) and \S39.6 (a common factor for local sums over words).

\emph{Conventions.} $\F=\{0,1\}$, $G_d=\F^d$, $\W_l=\F^{G_l}$ (the words $W_l$ of \S\ref{it:sss:iter}), $[m]=\{0,\dots,m-1\}$. For a table family $\mathcal V$, $a_{\mathcal V}$ is its arity, $|\mathcal V|$ the number of its tables and $\mathrm{Fac}(\mathcal V)$ its set of factors (Definition~\ref{od:def:tables}). A plan $(\mathfrak F,h,i_0,Q,c,\sigma)$ (Definition~\ref{it:def:plan}) and a comparison datum $(\mathfrak F,h_P,i_0,Q_\ast,c_P,\sigma)$ (\S\ref{lp:sss:route}) are the same kind of tuple, and for such a tuple $\mathsf P$ the selection identity $\mathrm{Sel}_{\mathsf P,k}(f;\tau,V)$ of Definition~\ref{it:def:select} is, word for word, the statement that $(R,\tau,V)$ is a comparison with selectors of $k$ steps for $f$ (Definition~\ref{lp:def:rep}; a tagging is a tag map, $\mathrm{none}=\bot$, $c_\tau(\kappa,\jmath)=n_\jmath(\kappa)$, and $\sigma_1$-sparse means $\sigma_1$-admissible). For $H=G_k$, $d\ge1$ and $g\in H^d$ let $\mathrm{fl}_g:[d]\to\mathrm{Perm}(H)$, $\mathrm{fl}_g(i)(v)=v+g_i$.

\paragraph{Main statements}
In this paragraph, we define the packed factor and the triple representation and state Theorem~\ref{pk:thm:triple} and Corollary~\ref{pk:cor:rep}.
\begin{definition}[Packed factor]\label{pk:def:factor}
Let $l,\omega\in\N$, $r_0\ge1$, $J\le M$, $\gamma\ge1$, let $\mathcal M$ be a base family over words of length $2^l$ (Definition~\ref{it:def:base}), $e_\kappa:\Lambda_\kappa\hookrightarrow[r_0]$ injections and $\mathrm{cd}:T_{\mathcal M}\to\F^\omega$ a map (the \emph{names}).
\begin{enumerate}
\item For $n\in\N$ put $\mathsf D_n=[\omega]\sqcup([r_0]\times[l])\sqcup([r_0]\times[n])$. A \emph{record} is $\rho\in\F^{\mathsf D_n}$; its \emph{name} is $\mathrm{nm}(\rho)=\rho|_{[\omega]}$, its \emph{shifts} are $\delta_r(\rho)=(\rho(r,t))_{t<l}\in G_l$ and its \emph{indices} are $\iota_r(\rho)=(\rho(r,t))_{t<n}\in\F^n$ $(r\in[r_0])$.
\item For a record $\rho$ and $u:[r_0]\to\W_l$ put $\beta(\rho;u)=\prod_{\kappa\in T_{\mathcal M}}\beta_\kappa(\rho;u)$, where
\[
\begin{gathered} \beta_\kappa(\rho;u)=\mathrm{base}_\kappa\Bigl(\lambda\mapsto\bigl(g\mapsto u_{e_\kappa(\lambda)}\bigl(g+\delta_{e_\kappa(\lambda)}(\rho)\bigr)\bigr)\Bigr)\ \text{if }\mathrm{nm}(\rho)=\mathrm{cd}(\kappa),\\ \beta_\kappa(\rho;u)=1\ \text{otherwise}.\end{gathered}
\]
\item For finite sets $S,O$, records $\rho:S\to\F^{\mathsf D_n}$, $\eta:O\to\F^n$ and $w:O\to\W_l$ put $Y=(S\times[r_0])\sqcup O\sqcup\{\bot\}$ and, for $u:S\times[r_0]\to\W_l$, the codes and words $\bar\kappa,\bar w$ on $Y$: $\bar\kappa(s,r)=\iota_r(\rho_s)$, $\bar\kappa(o)=\eta_o$, $\bar\kappa(\bot)=0$, $\bar w(s,r)=u(s,r)$, $\bar w(o)=w_o$, $\bar w(\bot)=0$. The \emph{group sum} is
\[
 \Gamma(\rho,\eta,w)=\sum_{u:S\times[r_0]\to\W_l}\bigl[\forall y,y'\in Y:\ \bar\kappa(y)=\bar\kappa(y')\Rightarrow\bar w(y)=\bar w(y')\bigr]\prod_{s\in S}\beta\bigl(\rho_s;u(s,\cdot)\bigr).
\]
\item Put $\mathsf P_{J,M}=\{(j,t):j\in[J+1],\ t\in[2^{M-j}]\}$, $\mathsf W=\mathsf W_{J,M}=\{(p,s):p=(j,t)\in\mathsf P_{J,M},\ s\in[2^j]\}$ and $\mathsf U=\mathsf P_{J,M}\times\F\times[2^J\gamma+1]\times\mathsf D_J$. For $z\in\F^{\mathsf U\sqcup(\mathsf W\times G_l)}$ the \emph{packed factor} is
\[
 E(z)=\prod_{p=(j,t)\in\mathsf P_{J,M}}\Gamma(\rho^z_p,\eta^z_p,w^z_p),\qquad S=[2^j\gamma],\ O=[2^j],
\]
with $\rho^z_p(s)=z(p,0,s,\cdot)\in\F^{\mathsf D_J}$, $\eta^z_p(s)=\iota_0\bigl(z(p,1,s,\cdot)\bigr)\in\F^J$ and $w^z_p(s)=z((p,s),\cdot)\in\W_l$; here $s<2^j\gamma\le2^J\gamma$, so $s\in[2^J\gamma+1]$. We write $E=E[\mathcal M,e,\mathrm{cd};J,M,\gamma]$.
\end{enumerate}
\end{definition}

Thus $E$ has one group for every $p=(j,t)$; a group has $2^j\gamma$ operation records, $2^j$ external positions with an index each, and words on the external positions; inside a group equal indices force equal words and the index $0$ forces the zero word, and a record whose name is the name of a type $\kappa$ contributes the base map of $\kappa$ on shifted words.

\begin{lemma}\label{pk:lem:layout}
In Definition~\ref{pk:def:factor}, $|\mathsf W_{J,M}|=(J+1)2^M$, $|\mathsf P_{J,M}|\le(J+1)2^M$ and $|\mathsf U|\le(J+1)2^M\cdot2(2^J\gamma+1)\bigl(\omega+r_0(l+J)\bigr)$. Moreover
\[
 \sum_{(j,t)\in\mathsf P_{J,M}}2^j\gamma=(J+1)2^M\gamma.
\]
\end{lemma}
\begin{proof}
$\sum_{(j,t)}2^j=\sum_{j\le J}2^{M-j}2^j=(J+1)2^M$ $(J\le M)$, which gives $|\mathsf W|$ and the last identity; $|\mathsf P|\le|\mathsf W|$ since $2^j\ge1$; $|\mathsf D_J|=\omega+r_0l+r_0J$ and $|\mathsf U|=|\mathsf P|\cdot2\cdot(2^J\gamma+1)|\mathsf D_J|$.
\end{proof}

\begin{proposition}[Size of the packed factor]\label{pk:inp:size}
Let the data be as in Definition~\ref{pk:def:factor}, $\mathcal V$ a table family and $s,q\in\N$. Assume that every $\mathrm{base}_\kappa$ has size $\le s$ over $\mathcal V$ (Definition~\ref{it:def:wside}), and
\[
 2^J\gamma\le2^l,\quad J\le l,\quad2^l\le s,\quad|T_{\mathcal M}|+\omega\le q,\quad r_0+999\le q,\quad l\le q .
\]
Then $E[\mathcal M,e,\mathrm{cd};J,M,\gamma]$, as a map on $\F^{\mathsf U\sqcup(\mathsf W\times G_l)}$, has size $\le(J+1)2^M\gamma\,s\,q^{50}$ over $\mathcal V$ (Definition~\ref{od:def:size}(1)).
\end{proposition}
Proposition~\ref{pk:inp:size} is proved in the paragraph on formula sizes at the end of this subsection. In \cite{abcQ} it is the paragraph after Lemma ``Norm of the common factor'' of \S39.6: in a group of $m=2^j\gamma$ records the at most $m(r_0+1)$ pairs (index, word) are sorted by index with a sorting network, adjacent equal indices are compared word by word, zero indices are tested, each shift is realized by $l$ switch layers, and each base map is evaluated under a name test.

\begin{definition}[Triple representation]\label{pk:def:tri}
Let $a,e,K,n_0\in\N$. $\mathrm{Tri}(a,e,K,n_0)$ means: for every table family $\mathcal V_0$ and all $D_1,i_0,l,I,C,C',n,M,\gamma,\omega\in\N$ with
\begin{gather*}
 \mathcal V_0\text{ bounded by }D_1\text{ on }[0,i_0),\quad I\ge1,\quad a_{\mathcal V_0}+3\le2^I,\quad C\ge1,\quad C'\ge KC,\quad n\ge n_0(C+C')^3,\\
 n\mid2^l,\quad Kn\le2^l,\quad K(C+C')n\le D_1,\quad1\le\gamma\le2^I,\quad aI+1\le M,\quad|\mathrm{Fac}(\mathcal V_0)|+aI<2^\omega,
\end{gather*}
with $J=aI+1$, $r_0=a_{\mathcal V_0}+a+1$, $s=K2^l(l+1)^3$, $p_K=(\lfloor C2^l/K\rfloor,KC2^l,\lfloor C'2^l/K\rfloor,s)$ (as in~\eqref{cr:eq:common}) and $\mathsf U,\mathsf W$ as in Definition~\ref{pk:def:factor} for $(\omega,l,r_0,J,M,\gamma)$, there are a table family $\mathcal V$ and $E:\F^{\mathsf U\sqcup(\mathsf W\times G_l)}\to\mathcal R$ such that:
\begin{enumerate}
\item[(i)] $\mathcal V$ is bounded by $D_1$ on $[0,i_0+eI)$, $a_{\mathcal V}=a_{\mathcal V_0}+Kn$ and $|\mathcal V|\le|\mathcal V_0|+2eI$;
\item[(ii)] $E(0)=1$, and $E(z)\in\mathcal R_{[0,i_0+eI)}$, $|E(z)|_{D_1}\le2^{(aI+2)2^M\gamma(r_02^l+2s)}$ for all $z$;
\item[(iii)] for every $q\in\N$ with $2^{aI+1}\gamma\le2^l$, $|\mathrm{Fac}(\mathcal V_0)|+aI+\omega\le q$, $a_{\mathcal V_0}+a+1000\le q$ and $l\le q$, $E$ has size $\le(aI+2)2^M\gamma\,s\,q^{50}$ over $\mathcal V$;
\item[(iv)] let $T',T,y,n_1,\sigma_1\in\N$, $\varepsilon:G_{T'}\times G_l\to G_T$ an additive isomorphism, $U$ a finite set, $P=(\mathfrak F,h,i'_0,Q_\ast,c_P,\sigma)$ a comparison datum with $\mathfrak F=(H,D,s_{\mathfrak F},\Delta)$, and $F_0,F_1\in\N$ with
\begin{gather*}
 y\ge1,\quad|U|\le y,\quad n_1=(a_{\mathcal V_0}+3)^2y2^{T'},\quad(a_{\mathcal V_0}+3)^2y2^{aI}\le2^{T'},\\ 2^{aI}\sigma_1\le n_1,\quad D_1\le D,\quad i'_0=i_0,\quad\mathfrak F\text{ flat at height }h\text{ on }[i_0,i_0+eI),\\
 c_P+Q_\ast2^{aI}n_1(4s+3)+s_{\mathfrak F}\le h,\quad p_K\text{ balanced for }(h,Q_\ast2^{aI}n_1,\sigma),\\
 2\bigl(a(I+2)n_1+\gamma|U|2^{T'}\bigr)\le F_0\,2^M\gamma,\qquad16a\,2^{aI}n_1\le F_1\,2^M .
\end{gather*}
Then for every translated formula $f:(\F^U)^{G_T}\to\mathcal R$ of size $\le y$ over $\mathcal V_0$ (Definition~\ref{od:def:size}(2)) the transported map
\[
 \tilde f:\W_l^{U\times G_{T'}}\to\mathcal R,\qquad\tilde f(x)=f\Bigl(g\mapsto\bigl(u\mapsto x_{(u,g')}(g'')\bigr)\Bigr),\quad(g',g'')=\varepsilon^{-1}(g),
\]
has a selector representation with parameters $(P,eI,\sigma_1,2^{aI}n_1,an_1,2^I,q_0,2^M,F_0,F_1)$ through $E$ (Definition~\ref{lp:def:rep}, with $I=U\times G_{T'}$, $l'=l$, $(\mathsf U,\mathsf W)$ as above), where $q_0=10^5+4\cdot2^J\gamma+\omega+r_0(l+J)$.
\end{enumerate}
\end{definition}

\begin{theorem}[Triple representation]\label{pk:thm:triple}
Assume Assertions~\textup{(C)} and~\textup{(P)} of Definition~\ref{od:def:CP}. Then there are $a,e,K\ge1$ and $n_0\in\N$ with $\mathrm{Tri}(a,e,K,n_0)$.
\end{theorem}

The proof is given at the end of this subsection; it uses Proposition~\ref{cr:prop:perm}, Theorem~\ref{cr:thm:common}, Theorem~\ref{it:thm:graph} and Proposition~\ref{pk:prop:pack}.

\begin{corollary}[Selector representations for the conversion]\label{pk:cor:rep}
Let $a,e,K,n_0$ satisfy $\mathrm{Tri}(a,e,K,n_0)$, and let $D_1,l,I,C,C',n,M,\gamma,\omega$ satisfy the hypotheses of Definition~\ref{pk:def:tri} with $\mathcal V_0=\mathcal V_\emptyset$, $i_0=1$; these read $I\ge2$ and $3^8+aI<2^\omega$ besides the conditions on $C,C',n,l,D_1,\gamma,M$.

Let $\mathcal V,E$ be as in Definition~\ref{pk:def:tri}, and let $T',T,y,n_1,\varepsilon,U,F_0,F_1$ and $P=(\mathfrak F,h,1,1,c_P,\sigma)$ satisfy the hypotheses of~(iv) with $\sigma_1=\sigma$, $i'_0=1$, $Q_\ast=1$ (so $n_1=9y2^{T'}$).

Then for every translated formula $f$ of size $\le y$ over $\mathcal V_\emptyset$ on $(\F^U)^{G_T}$, $\tilde f$ has a selector representation with parameters $\bigl((\mathfrak F,h,1,1,c_P,\sigma),eI,\sigma,2^{aI}n_1,an_1,2^I,q_0,2^M,F_0,F_1\bigr)$ through $E$.

In particular, for a layout $\mathfrak L$ with $U=\Lambda$, $l=l_{\mathfrak L}+1$ and $\varepsilon$ the isomorphism of $\mathfrak L$, this is the assumption of Corollary~\ref{lp:cor:conv} with $k_\circ=eI$, $c_1=c_P$, $\bar y=y$, $n_R=2^{aI}n_1$, $M_\ast=an_1$, $G_\ast=2^I$, $u=2^M$ and $(\mathsf U,\mathsf W)$ of Definition~\ref{pk:def:factor}.
\end{corollary}
\begin{proof}
$\mathcal V_\emptyset$ has $a_{\mathcal V_\emptyset}=0$, no tables, and is bounded by $D_1$ on $[0,1)$; by Lemma~\ref{pk:lem:fac} below $|\mathrm{Fac}(\mathcal V_\emptyset)|=3^8$. Hence $a_{\mathcal V_0}+3\le2^I$ is $I\ge2$, $n_1=9y2^{T'}$, and Definition~\ref{pk:def:tri}(iv) gives the selector representation.

For a layout, $\tilde f$ is the transported map of \S\ref{lp:sss:route} (inputs $I_{\mathfrak L}=\Lambda\times G_{T'}$, $(g',g'')=\varepsilon^{-1}(g)$), and the parameters are those required in Corollary~\ref{lp:cor:conv}.
\end{proof}

The numerical conditions~\eqref{lp:eq:h1}, \eqref{lp:eq:h2} of Corollary~\ref{lp:cor:conv} for these parameters (with $|\mathsf W|=(J+1)2^M$ and the bound on $|\mathsf U|$ of Lemma~\ref{pk:lem:layout}) are part of the choice of parameters in \S\ref{oe:sss:close}.

\paragraph{Selection at a new variable}
In this paragraph, we prove the replacement of a product of conditions by a sum over choices of components of their representations (Definition~\ref{cr:def:rep}) at a new variable, with the error of the truncation controlled by the conditions
\begin{equation}\label{pk:eq:ineq}
 c+u(m+2)+s\le h,\qquad h+2u\le e\sigma,\qquad h+bu\le\zeta\sigma ,
\end{equation}
where the last two say that $p=(e,b,\zeta,m)$ is balanced for $(h,u,\sigma)$ (\eqref{it:eq:bal}); this is \cite[(411), (412)]{abcQ}. For a representation $(U,S,Z)$ we write $g(\mathsf u)=U$, $g(\mathsf s)=S$, $g(\mathsf z)=Z$, and for a finite set $U_0$ and $\sigma\in\N$ let $\mathcal A_\sigma(U_0)$ be the set of $\omega:U_0\to\{\mathsf u,\mathsf s,\mathsf z\}$ with $|\omega^{-1}(\mathsf s)|\le\sigma$ and $|\omega^{-1}(\mathsf z)|\le\sigma$. Ceilings $H=(H_j)$ are fixed and $\mathcal T_i$ is the truncation of Definition~\ref{od:def:laurent}(4).

\begin{lemma}\label{pk:lem:trT}
Let $i\ge1$, $D\ge1$, $L\in\mathcal R_{<i}$ and $B\in\mathcal R_{[i,i+1)}$. Then $\mathcal T_i(LB)=\mathcal T_i(L)\,\mathrm{ev}\,B$, $|\mathcal T_iL|\le|L|_D$ and $\mathcal T_iL\in2^{-H_{i-1}}\Z$.
\end{lemma}
\begin{proof}
Write $L=\sum_\alpha l_\alpha X^\alpha$, $B=\sum_\beta b_\beta X^\beta$; $\alpha_t=0$ for $t\ge i$ and $\beta_t=0$ for $t\ne i$. Then $S_j(\alpha+\beta)=S_j(\alpha)$ for $j<i$, so $\mathsf P_i(\alpha+\beta)\Leftrightarrow\mathsf P_i(\alpha)$, and by linearity $\mathcal T_i(LB)=\sum_{\alpha,\beta:\mathsf P_i(\alpha)}l_\alpha b_\beta2^{-S(\alpha)}2^{-S(\beta)}=\mathcal T_i(L)\,\mathrm{ev}\,B$.

For $\alpha\in\mathrm{supp}\,L$ with $\mathsf P_i(\alpha)$, $S(\alpha)=S_{i-1}(\alpha)\in(0,H_{i-1}]$; hence $2^{-S(\alpha)}\le1\le2^{|\alpha|_1/D}$, which gives
\[
 |\mathcal T_iL|\le\sum_\alpha|l_\alpha|2^{|\alpha|_1/D}=|L|_D,\qquad 2^{H_{i-1}}2^{-S(\alpha)}\in\Z.
\]
\end{proof}

\begin{lemma}[Selection of components]\label{pk:lem:select}
Let $Y,U_0$ be finite, $p=(e,b,\zeta,m)\in\N^4$, $c,s,h,\sigma\in\N$ and $\ell:Y\to\Q$ with $\sum_y|\ell_y|\le2^c$ and $\ell_y\in2^{-h}\Z$. For $(y,u)\in Y\times U_0$ let $\mathsf I_{yu}$ be a statement and $g_{yu}:\{\mathsf u,\mathsf s,\mathsf z\}\to\Q$ with
\[
 g_{yu}(\mathsf u)+g_{yu}(\mathsf s)+g_{yu}(\mathsf z)=[\mathsf I_{yu}],\quad|g_{yu}(\mathsf s)|\le2^{-e},\quad g_{yu}(\mathsf s)\in2^{-b}\Z,\quad g_{yu}(\mathsf z)\in2^\zeta\Z .
\]
If $c+s\le h$ and $p$ is balanced for $(h,|U_0|,\sigma)$, then
\[
 \sum_y\ell_y\prod_{u\in U_0}[\mathsf I_{yu}]\ \equiv_{2^{-s}}\ \sum_y\ell_y\sum_{\omega\in\mathcal A_\sigma(U_0)}\prod_{u\in U_0}g_{yu}(\omega_u).
\]
\end{lemma}
\begin{proof}
Put $\Pi_y(\omega)=\prod_ug_{yu}(\omega_u)$. By distributivity
\begin{gather*}
 \prod_u[\mathsf I_{yu}]=\prod_u\sum_\tau g_{yu}(\tau)=\sum_{\omega\in\mathcal A_\sigma(U_0)}\Pi_y(\omega)+E'_y+E''_y,\\
 E'_y=\sum_{|\omega^{-1}(\mathsf s)|>\sigma}\Pi_y(\omega),\qquad E''_y=\sum_{|\omega^{-1}(\mathsf s)|\le\sigma<|\omega^{-1}(\mathsf z)|}\Pi_y(\omega).
\end{gather*}
\emph{The term $E'$.} Grouping by $A=\omega^{-1}(\mathsf s)$ and using $|g_{yu}(\mathsf u)+g_{yu}(\mathsf z)|=|[\mathsf I_{yu}]-g_{yu}(\mathsf s)|\le1+2^{-e}\le2$,
\[
 |E'_y|\le\sum_{\substack{A\subseteq U_0\\|A|>\sigma}}\ \prod_{u\in A}|g_{yu}(\mathsf s)|\prod_{u\notin A}|g_{yu}(\mathsf u)+g_{yu}(\mathsf z)|\le2^{|U_0|}\cdot2^{-e\sigma}2^{|U_0|}\le2^{-h},
\]
since $|A|\ge\sigma$, $e\ge0$ and $h+2|U_0|\le e\sigma$. Hence $|\sum_y\ell_yE'_y|\le2^{c-h}\le2^{-s}$.

\emph{The term $E''$.} $g_{yu}(\mathsf u)=[\mathsf I_{yu}]-g_{yu}(\mathsf s)-g_{yu}(\mathsf z)\in2^{-b}\Z$, since $\Z\cup2^{\zeta}\Z\subseteq2^{-b}\Z$. For $\omega$ with $k=|\omega^{-1}(\mathsf z)|>\sigma$,
\[
 \Pi_y(\omega)\in2^{\zeta k-b(|U_0|-k)}\Z\subseteq2^{\zeta\sigma-b|U_0|}\Z\subseteq2^h\Z,
\]
using $\zeta,b\ge0$, $k\ge\sigma$ and $h+b|U_0|\le\zeta\sigma$. Hence
\[
 \ell_yE''_y\in2^{-h}2^h\Z=\Z,\qquad \sum_y\ell_yE''_y\in\Z.
\]

Therefore $\sum_y\ell_y\prod_u[\mathsf I_{yu}]-\sum_y\ell_y\sum_{\omega\in\mathcal A_\sigma}\Pi_y(\omega)=\sum_y\ell_yE'_y+z$ with $z\in\Z$ and $|\sum_y\ell_yE'_y|\le2^{-s}$.
\end{proof}

\begin{lemma}[Selection at a new variable]\label{pk:lem:step}
Let $D\ge1$, $i\ge1$, $h$ with $H_{i-1}\le h\le H_i$, $Y,U_0$ finite, $u\ge|U_0|$, $p=(e,b,\zeta,m)\in\N^4$, $c,s,\sigma\in\N$ with~\eqref{pk:eq:ineq}, and $L:Y\to\mathcal R_{<i}$ with $\sum_y|L_y|_D\le2^c$. For $(y,t)\in Y\times U_0$ let $g_{yt}$ be a representation of a statement $\mathsf I_{yt}$ at $i$ with parameters $p$ (Definition~\ref{cr:def:rep}). Then
\[
 \mathcal T_i\Bigl(\sum_yL_y\prod_{t\in U_0}[\mathsf I_{yt}]\Bigr)\ \equiv_{2\cdot2^{-s}}\ \mathcal T_{i+1}\Bigl(\sum_yL_y\sum_{\omega\in\mathcal A_\sigma(U_0)}\prod_{t\in U_0}g_{yt}(\omega_t)\Bigr).
\]
\end{lemma}
\begin{proof}
Put $B_y=\sum_{\omega\in\mathcal A_\sigma(U_0)}\prod_tg_{yt}(\omega_t)\in\mathcal R_{[i,i+1)}$ (Lemma~\ref{od:lem:norm}(d)) and $\ell_y=\mathcal T_iL_y$. By Lemma~\ref{pk:lem:trT}, $\ell_y\in2^{-H_{i-1}}\Z\subseteq2^{-h}\Z$, $\sum_y|\ell_y|\le2^c$, and, with the constant $\prod_t[\mathsf I_{yt}]\in\Z\subseteq\mathcal R_{[i,i+1)}$,
\[
 \mathcal T_i\Bigl(\sum_yL_y\prod_t[\mathsf I_{yt}]\Bigr)=\sum_y\ell_y\prod_t[\mathsf I_{yt}],\qquad\mathcal T_i\Bigl(\sum_yL_yB_y\Bigr)=\sum_y\ell_y\,\mathrm{ev}\,B_y=\sum_y\ell_y\sum_{\omega\in\mathcal A_\sigma}\prod_t\mathrm{ev}\,g_{yt}(\omega_t).
\]
The numbers $\mathrm{ev}\,g_{yt}(\cdot)$ satisfy the hypotheses of Lemma~\ref{pk:lem:select} by~\eqref{cr:eq:rep}; $c+s\le h$ and $p$ is balanced for $(h,|U_0|,\sigma)$ by~\eqref{pk:eq:ineq} and $|U_0|\le u$. Hence the two right sides are $\equiv_{2^{-s}}$. Next, $W=\sum_yL_yB_y\in\mathcal R_{<i+1}$ and, by Lemma~\ref{od:lem:norm}(a),(b),
\[
 |B_y|_D\le\sum_{\omega}\prod_t|g_{yt}(\omega_t)|_D\le\prod_t\sum_{\tau}|g_{yt}(\tau)|_D\le(3\cdot2^m)^{|U_0|}\le2^{u(m+2)},\qquad|W|_D\le2^{c+u(m+2)} .
\]
Since $c+u(m+2)+s\le h\le H_i$, Lemma~\ref{lr:lem:trunc}, in the form for arbitrary $D\ge1$ and $s$ stated after its proof, gives $\mathcal T_iW\equiv_{2^{-s}}\mathcal T_{i+1}W$. Lemma~\ref{od:lem:close}(c) combines the two steps.
\end{proof}

\paragraph{Packing local sums into the factor}
In this paragraph, we assign the vertices of a final local form (Definition~\ref{it:def:final}) to the groups of the packed factor, prove that the product of the packed factors over the addresses is the product of the local sums (Lemma~\ref{pk:lem:group}), and deduce the selector representation (Proposition~\ref{pk:prop:fin}) from the size estimate for the addresses (Proposition~\ref{pk:inp:graph}); this is \cite[(413), (415), (416)]{abcQ}.

Throughout, the data of Definition~\ref{pk:def:factor} are fixed with $\mathrm{cd}$ injective and $\mathrm{cd}(\kappa)\ne0$ for all $\kappa$, and $\mathfrak P$ is a plan; $f:\W_l^\Xi\to\mathcal R$ satisfies $\mathrm{Fin}_{\mathcal M,\mathfrak P}(k,\sigma_1,a,I,n;f)$ with finite sets $R,X,\Lambda,C,\Theta$, tagging $\tau$, maps $\mathrm{st},\mathrm{op},V$ as in Definition~\ref{it:def:final}; put $\mathsf T=\Xi\sqcup(\Theta\times\F)$, so $\mathrm{st}$ takes values in $\mathsf T^\circ=\{\varnothing,\ast\}\sqcup\mathsf T$.

For $\xi\in\F^R$ and $v\in X$ write $\mathrm{st}_v(i)=\mathrm{st}(v,i,\xi)$, $\mathrm{op}_v(c)=\mathrm{op}(v,c,\xi)$ when $\xi$ is fixed, and
\[
 A_1(v)=\{i\in\Lambda:\mathrm{st}_v(i)\in\mathsf T\},\qquad A_0(v)=\{c\in C:\mathrm{op}_v(c)\ne1\}\sqcup\{i\in\Lambda:\mathrm{st}_v(i)\ne\varnothing\},
\]
subsets of $C\sqcup\Lambda$, $b_v=|A_1(v)|$, $d_v=|A_0(v)|$. For $\varpi\in\mathsf T^\circ$ and $x\sqcup y\in\W_l^{\Xi}\times\W_l^\Theta$ we write $\mathrm{wd}(\varpi)=0$ for $\varpi\in\{\varnothing,\ast\}$, $\mathrm{wd}(\xi')=x_{\xi'}$ for $\xi'\in\Xi$ and $\mathrm{wd}(\vartheta,b)=y_\vartheta$. The \emph{local sum} of $v$ is
\[
 \mathrm{loc}_v(x\sqcup y)=\sum_{u\in\W_l^\Lambda}\bigl[\forall i:\ u_i\models_{x\sqcup y}\mathrm{st}_v(i)\bigr]\prod_{c\in C}\mathrm{op}_v(c)(u),
\]
the factor of~\eqref{it:eq:final}.

\begin{definition}[Packing]\label{pk:def:addr}
Let $J=aI+1$, $J\le M$, $\gamma\ge1$, $|\Lambda|,|C|\le2^{aI}$, let $\mathcal J$ be a finite set and $\mathrm{cl}:\Lambda\sqcup\{\bot\}\hookrightarrow\F^J$ an injection with $\mathrm{cl}(\bot)=0$. Fix total orders on $X$, on $C\sqcup\Lambda$ and on each $\mathsf G_j=\mathcal J\times[2^{M-j}]$ $(j\le J)$, and for every $\phi\in\mathcal M(\Lambda)$ a description $(\kappa_\phi,\mathrm{arg}_\phi,\mathrm{sh}_\phi)$ as in Definition~\ref{it:def:base}; extend it to $[r_0]$ by $\mathrm{arg}'_\phi(e_{\kappa_\phi}(\lambda))=\mathrm{arg}_\phi(\lambda)$, $\mathrm{sh}'_\phi(e_{\kappa_\phi}(\lambda))=\mathrm{sh}_\phi(\lambda)$, and $\mathrm{arg}'_\phi(r)=\bullet$, $\mathrm{sh}'_\phi(r)=0$ for $r\notin e_{\kappa_\phi}(\Lambda_{\kappa_\phi})$. Fix $\xi\in\F^R$.
\begin{enumerate}
\item The \emph{size} of $v\in X$ is the least $j(v)\in[J+1]$ with $b_v\le2^{j(v)}$ and $d_v\le2^{j(v)}\gamma$; it exists since $b_v,d_v\le|C\sqcup\Lambda|\le2^J$. The $m$-th vertex of size $j$ (in the order of $X$, $m=0,1,\dots$) is \emph{placed} at the $m$-th element of $\mathsf G_j$ if $m<|\mathsf G_j|$, and is not placed otherwise.

For $(\mathfrak j,p)\in\mathcal J\times\mathsf P_{J,M}$, $p=(j,t)$, let $\mathrm{occ}(\mathfrak j,p)$ be the vertex placed at $(\mathfrak j,t)\in\mathsf G_j$, or $\bot$.
\item The \emph{record} of $c\in C$ with $\phi=\mathrm{op}_v(c)\in\mathcal M(\Lambda)$ is $\mathrm{rec}_v(c)\in\F^{\mathsf D_J}$ with name $\mathrm{cd}(\kappa_\phi)$, shifts $\delta_r=\mathrm{sh}'_\phi(r)$ and indices $\iota_r=\mathrm{cl}(\mathrm{ix}(r))$, where $\mathrm{ix}(r)=\mathrm{arg}'_\phi(r)$ if $\mathrm{arg}'_\phi(r)=i\in\Lambda$ with $\mathrm{st}_v(i)\ne\varnothing$, and $\mathrm{ix}(r)=\bot$ otherwise.

The record of $i\in\Lambda$ is $\mathrm{rec}_v(i)$ with name $0$, shifts $0$ and all indices $\mathrm{cl}(i)$.
\item The control $c_{\mathfrak j}\in\F^{\mathsf U}$ is: $c_{\mathfrak j}(p,b,s,\cdot)=\mathrm{rec}_v(a)$ if $\mathrm{occ}(\mathfrak j,p)=v$ and $a$ is the $s$-th element of $A_b(v)$ (in the order of $C\sqcup\Lambda$), and $c_{\mathfrak j}(p,b,s,\cdot)=0$ otherwise $(b\in\F)$.

The target $t_{\mathfrak j}(p,s)\in\mathsf T\sqcup\{\bot\}$ for $(p,s)\in\mathsf W$ is $\mathrm{st}_v(i)$ if $\mathrm{occ}(\mathfrak j,p)=v$ and $i$ is the $s$-th element of $A_1(v)$, and $\bot$ otherwise.
\end{enumerate}
Then $(c,t)=(c_\xi,t_\xi)$ is an address system for $(\mathsf U,\mathsf W,\mathcal J,\Xi,\Theta)$ (Definition~\ref{lp:def:addr}, with $\mathsf T=\Xi\sqcup(\Theta\times\{0,1\})$).
\end{definition}

The record of $i\in A_0(v)\cap\Lambda$ is a record of name $0$ which contributes the factor $1$ and makes the index $\mathrm{cl}(i)$ occur, also when no operation reads $i$; an argument prescribed zero is replaced by the index $\bot$, whose word is $0$.

\begin{proposition}[Size of the addresses]\label{pk:inp:graph}
Let the data be as in Definition~\ref{pk:def:addr}, and assume that every $\mathrm{st}(v,i,\cdot)$ and every $\mathrm{op}(v,c,\cdot)$ is $(aI,2^{aI})$-coded (Definition~\ref{it:def:wside}). Let $\iota_I:\Xi\sqcup\{\bot\}\hookrightarrow\F^{C_I}$, $\iota_P:\Theta\sqcup\{\bot\}\hookrightarrow\F^{C_P}$ be codes with $\iota_I(\bot)=0$, $\iota_P(\bot)=0$, and $N,q,\sigma'\in\N$ with
\begin{gather*}
 |\mathcal J|2^M\le N,\quad|X|\le N,\quad2^J\gamma+1\le q,\quad\omega+r_0(l+J)+|C_I|+|C_P|+1\le q,\\
 \sigma'\le q,\quad10^5\le q,\quad2N\le2^{\sigma'},\quad2(2^J\gamma+1)\le2^{\sigma'} .
\end{gather*}
Then the map sending $\xi\in\F^R$ to the address array of $(c_\xi,t_\xi)$ for the codes $\iota_I,\iota_P$ (Definition~\ref{lp:def:addr}(2)) has graph size $\le Nq^{1020}$.
\end{proposition}
Proposition~\ref{pk:inp:graph} is proved in the paragraph on formula sizes at the end of this subsection. In \cite{abcQ} it is the paragraph ``Size of the graph of the packing'' of \S39.6: the codes of the prescriptions and operations are decoded by equality tests, the two lists of a vertex are counted and rounded to a size, the vertices of each size are moved to the front by a stable sort and copied to the available groups, all with sorting networks on indices of width $\le\sigma'+1$.

\begin{lemma}[Placement]\label{pk:lem:assign}
In Definition~\ref{pk:def:addr}, $2^{j(v)}\gamma\le2(\gamma(1+b_v)+d_v)$ for every $v$. If
\begin{equation}\label{pk:eq:place}
 2\sum_{v\in X}\bigl(\gamma(1+b_v)+d_v\bigr)\le|\mathcal J|\,2^M\gamma,
\end{equation}
then every vertex is placed, and $v\mapsto$ (its place) is a bijection from $X$ onto $\{(\mathfrak j,p):\mathrm{occ}(\mathfrak j,p)\ne\bot\}$.
\end{lemma}
\begin{proof}
If $j(v)=0$, $\gamma\le2\gamma(1+b_v)$. If $j(v)\ge1$, minimality gives $b_v>2^{j(v)-1}$ or $d_v>2^{j(v)-1}\gamma$, hence $2^{j(v)}\gamma<2\gamma b_v$ or $2^{j(v)}\gamma<2d_v$. Summing over the vertices of size $j$,
\[
 \#\{v:j(v)=j\}\cdot2^j\gamma\le2\sum_v\bigl(\gamma(1+b_v)+d_v\bigr)\le|\mathcal J|2^M\gamma=|\mathsf G_j|\,2^j\gamma,
\]
so $\#\{v:j(v)=j\}\le|\mathsf G_j|$ and all vertices of size $j$ are placed. Distinct vertices of equal size occupy distinct elements of $\mathsf G_j$, and the sizes determine $j$ in $p=(j,t)$.
\end{proof}

\begin{lemma}[Counts]\label{pk:lem:sum}
Fix $\xi$ and assume $\gamma\le2^I$. (a) $\sum_vd_v=\#\{(v,i):\mathrm{st}_v(i)\ne\varnothing\}+\#\{(v,c):\mathrm{op}_v(c)\ne1\}$ and $\sum_vb_v\le|\Xi|+\#\{(v,i):\mathrm{st}_v(i)\in\Theta\times\F\}$. (b) If $\xi$ is $\sigma_1$-sparse, $\sum_v(\gamma(1+b_v)+d_v)\le a(I+2)n+\gamma|\Xi|$. (c) $\sum_v(\gamma(1+b_v)+d_v)\le5\cdot2^{aI}\gamma|X|$, and $|X|\le an$.
\end{lemma}
\begin{proof}
(a) The first identity is the definition of $A_0(v)$. By Definition~\ref{it:def:final}(3) every $\xi'\in\Xi$ is $\mathrm{st}_v(i)$ for exactly one $(v,i)$, so the pairs with $\mathrm{st}_v(i)\in\Xi$ number $|\Xi|$. (b) By Definition~\ref{it:def:final}(1),(2) and $\gamma\le2^I$: $\gamma|X|\le2^I|X|\le an$, $\gamma\sum_vb_v\le\gamma|\Xi|+2^I\#\{(v,i):\mathrm{st}_v(i)\in\Theta\times\F\}\le\gamma|\Xi|+an$ and $\sum_vd_v\le aIn$; the sum is $\le a(I+2)n+\gamma|\Xi|$. (c) $b_v,d_v\le|C\sqcup\Lambda|\le2Z$ with $Z=2^{aI}\ge1$, so $\gamma(1+b_v)+d_v\le\gamma+2Z\gamma+2Z\le5Z\gamma$; and $|X|\le2^I|X|\le an$ by Definition~\ref{it:def:final}(1).
\end{proof}

\begin{lemma}[Group sums]\label{pk:lem:group}
Fix $\xi$, $\mathfrak j\in\mathcal J$ and $x\sqcup y\in\W_l^\Xi\times\W_l^\Theta$, and let $z_{\mathfrak j}\in\F^{\mathsf U\sqcup(\mathsf W\times G_l)}$ be $c_{\mathfrak j}$ on $\mathsf U$ and $z_{\mathfrak j}((p,s),\cdot)=\mathrm{wd}(t_{\mathfrak j}(p,s))$ (with $\mathrm{wd}(\bot)=0$).

For $p\in\mathsf P_{J,M}$ let $\Gamma_p$ be the $p$-th factor of $E(z_{\mathfrak j})$. Then $\Gamma_p=1$ if $\mathrm{occ}(\mathfrak j,p)=\bot$, and $\Gamma_p=\mathrm{loc}_v(x\sqcup y)$ if $\mathrm{occ}(\mathfrak j,p)=v$.
\end{lemma}
\begin{proof}
Let
\[
 p=(j,t),\qquad S=[2^j\gamma],\qquad O=[2^j].
\]
Since $\mathrm{cl}$ is injective with $\mathrm{cl}(\bot)=0$, every code $\bar\kappa(y')$ $(y'\in Y)$ in Definition~\ref{pk:def:factor}(3) equals $\mathrm{cl}(\mathrm{ix}(y'))$ for a unique $\mathrm{ix}(y')\in\Lambda\sqcup\{\bot\}$, with $\mathrm{ix}(\bot)=\bot$. Hence the consistency indicator holds iff there is $w:\Lambda\to\W_l$ with
\begin{equation}\label{pk:eq:cons}
 \bar w(y')=w_{\mathrm{ix}(y')}\ (y'\in Y),\ \ w_\bot:=0,\qquad w_i=0\ \text{for }i\notin\mathrm{ix}(Y),
\end{equation}
and then $w$ is unique ($w_i=\bar w(y')$ for any $y'$ with $\mathrm{ix}(y')=i$).

\emph{Unoccupied group.} All records and indices are $0$ and $z_{\mathfrak j}$ vanishes on the positions of $p$, so~\eqref{pk:eq:cons} forces $u=0$, which is consistent; $\mathrm{nm}=0\ne\mathrm{cd}(\kappa)$ gives $\beta=1$. Thus $\Gamma_p=1$.

\emph{Occupied group, $\mathrm{occ}(\mathfrak j,p)=v$.} Then $v$ has size $j$, so $d_v\le2^j\gamma=|S|$ and $b_v\le2^j=|O|$. The records are $\rho_s=\mathrm{rec}_v(a_s)$ for $s<d_v$, $a_s$ the $s$-th element of $A_0(v)$, and $\rho_s=0$ for $s\ge d_v$; the external indices are $\eta_o=\mathrm{cl}(i_o)$ and the words $w_o=\mathrm{wd}(\mathrm{st}_v(i_o))$ for $o<b_v$, $i_o$ the $o$-th element of $A_1(v)$, and $\eta_o=0$, $w_o=0$ for $o\ge b_v$.

We claim $\mathrm{ix}(Y)\setminus\{\bot\}=\{i:\mathrm{st}_v(i)\ne\varnothing\}$. Indeed, if $\mathrm{st}_v(i)\ne\varnothing$ then $i\in A_0(v)$, $i=a_s$ for some $s<d_v$, and $\mathrm{ix}(s,0)=i$; conversely the indices of operation records avoid every $i$ with $\mathrm{st}_v(i)=\varnothing$ (Definition~\ref{pk:def:addr}(2)), the records of $i\in A_0(v)\cap\Lambda$ carry $i$ with $\mathrm{st}_v(i)\ne\varnothing$, and $\mathrm{st}_v(i_o)\in\mathsf T$. Hence~\eqref{pk:eq:cons} reads
\[
 u(s,r)=w_{\mathrm{ix}(s,r)},\qquad\mathrm{wd}(\mathrm{st}_v(i))=w_i\ (i\in A_1(v)),\qquad w_i=0\ \text{if }\mathrm{st}_v(i)=\varnothing ,
\]
i.e.\ $u$ is determined by $w$, and $w$ ranges over the $w$ with $w_i\models_{x\sqcup y}\mathrm{st}_v(i)$ for all $i$ (\eqref{it:eq:presc}: zero, free, or equal to $\mathrm{wd}(\mathrm{st}_v(i))$). Conversely every such $w$ defines a consistent $u$ by the first equation. So $\Gamma_p=\sum_{w}[\forall i:w_i\models_{x\sqcup y}\mathrm{st}_v(i)]\prod_{s\in S}\beta(\rho_s;(w_{\mathrm{ix}(s,r)})_r)$.

For $s\ge d_v$ and for the records of $i\in\Lambda$ the name is $0$, so $\beta=1$. For $s<d_v$ with $a_s=c\in C$, $\phi=\mathrm{op}_v(c)\ne1$, hence $\phi\in\mathcal M(\Lambda)$ (Definition~\ref{it:def:final}(1)), and by injectivity of $\mathrm{cd}$ only $\kappa=\kappa_\phi$ contributes:
\[
 \beta\bigl(\rho_s;(w_{\mathrm{ix}(s,r)})_r\bigr)=\mathrm{base}_{\kappa_\phi}\Bigl(\lambda\mapsto\bigl(g\mapsto w_{\mathrm{ix}(s,e(\lambda))}(g+\mathrm{sh}_\phi(\lambda))\bigr)\Bigr)=\phi(w),
\]
because $w_{\mathrm{ix}(s,e(\lambda))}=w_{\mathrm{arg}_\phi(\lambda)}$ in all cases: if $\mathrm{arg}_\phi(\lambda)=\bullet$ both are $0$ ($a_\bullet=0$), and if $\mathrm{arg}_\phi(\lambda)=i$ with $\mathrm{st}_v(i)=\varnothing$ then $\mathrm{ix}=\bot$ and $w_i=0=w_\bot$. Every $c$ with $\mathrm{op}_v(c)\ne1$ occurs exactly once among $a_0,\dots,a_{d_v-1}$, so $\prod_s\beta(\cdots)=\prod_{c:\mathrm{op}_v(c)\ne1}\mathrm{op}_v(c)(w)=\prod_{c\in C}\mathrm{op}_v(c)(w)$, and $\Gamma_p=\mathrm{loc}_v(x\sqcup y)$.
\end{proof}

\begin{proposition}[From the final local form to a selector representation]\label{pk:prop:fin}
Let $\mathcal M,e,\mathrm{cd}$ be as in Definition~\ref{pk:def:factor} with $\mathrm{cd}$ injective and $\mathrm{cd}(\kappa)\ne0$, $\mathfrak P$ a plan, and $f:\W_l^\Xi\to\mathcal R$ with $\mathrm{Fin}_{\mathcal M,\mathfrak P}(k,\sigma_1,a,I,n;f)$. Let $J=aI+1\le M$, $1\le\gamma\le2^I$ and $F_0,F_1\in\N$ with
\[
 2\bigl(a(I+2)n+\gamma|\Xi|\bigr)\le F_0\,2^M\gamma,\qquad16a\,2^{aI}n\le F_1\,2^M .
\]
Then $f$ has a selector representation with parameters $(\mathfrak P,k,\sigma_1,2^{aI}n,an,2^I,q_0,2^M,F_0,F_1)$ through $E=E[\mathcal M,e,\mathrm{cd};J,M,\gamma]$, with $I=\Xi$, $P_0=\Theta$, $l'=l$ and $q_0=10^5+4\cdot2^J\gamma+\omega+r_0(l+J)$.
\end{proposition}
\begin{proof}
Take $R,\tau,V$ of Definition~\ref{it:def:final}. $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$ is the statement that $(R,\tau,V)$ is a comparison with selectors of $k$ steps for $f$ (Conventions), and $|R|,|\Theta|\le2^{aI}n$. Let $\epsilon\in\{0,1\}$, $\mathcal J,C_I,C_P$ finite with $F_\epsilon\le|\mathcal J|$, codes $\iota_I,\iota_P$, and $N,q,\sigma'$ with $|\mathcal J|2^M\le N$, $q_0+|C_I|+|C_P|+\sigma'\le q$, $2N\le2^{\sigma'}$, $q_0\le2^{\sigma'}$.

Since $|\Lambda|+1\le2^{aI}+1\le2^J$ there is an injection $\mathrm{cl}$ as in Definition~\ref{pk:def:addr}; let $(c_\xi,t_\xi)$ be the packing. Call $\xi$ \emph{relevant} if $\epsilon=1$ or $\xi$ is $\sigma_1$-sparse.

\emph{Placement.} Let $\xi$ be relevant. If $\epsilon=0$, Lemma~\ref{pk:lem:sum}(b) gives
\[
 2\sum_v(\gamma(1+b_v)+d_v)\le2(a(I+2)n+\gamma|\Xi|)\le F_02^M\gamma\le|\mathcal J|2^M\gamma.
\]
If $\epsilon=1$, Lemma~\ref{pk:lem:sum}(c) gives
\[
 2\sum_v\bigl(\gamma(1+b_v)+d_v\bigr)\le10\cdot2^{aI}\gamma\,an\le16a2^{aI}n\gamma\le F_12^M\gamma\le|\mathcal J|2^M\gamma .
\]
So~\eqref{pk:eq:place} holds and Lemma~\ref{pk:lem:assign} applies.

\emph{Graph size.} We check the hypotheses of Proposition~\ref{pk:inp:graph}. The codings and $|\Lambda|,|C|\le2^{aI}$ are Definition~\ref{it:def:final}(1). If $\epsilon=0$: $\gamma|X|\le2^I|X|\le an\le F_02^M\gamma$, so $|X|\le F_02^M$; if $\epsilon=1$: $|X|\le an\le16a2^{aI}n\le F_12^M$. In both cases $|X|\le|\mathcal J|2^M\le N$.

Further $2^J\gamma+1\le q_0\le q$, $\omega+r_0(l+J)+|C_I|+|C_P|+1\le q_0+|C_I|+|C_P|\le q$, $\sigma'\le q$, $10^5\le q$, and $2(2^J\gamma+1)\le4\cdot2^J\gamma\le q_0\le2^{\sigma'}$. Hence $\xi\mapsto$ (address array) has graph size $\le Nq^{1020}$.

\emph{Positions.} Let $\xi$ be relevant. By Lemma~\ref{pk:lem:assign} and the definition of $t_{\mathfrak j}$, $(\mathfrak j,(p,s))\mapsto(v,i)$, where $v=\mathrm{occ}(\mathfrak j,p)$ and $i$ is the $s$-th element of $A_1(v)$, is a bijection from the positions with $t_\xi\ne\bot$ onto $\{(v,i):\mathrm{st}_v(i)\in\mathsf T\}$, and $t_\xi(\mathfrak j,(p,s))=\mathrm{st}_v(i)$.

Hence the pair positions correspond to $\{(v,i):\mathrm{st}_v(i)\in\Theta\times\F\}$, and for $\sigma_1$-sparse $\xi$, $2^I\cdot\#\{\text{pair positions}\}\le an$ (Definition~\ref{it:def:final}(2)).

\emph{Representation.} Let $\xi$ be relevant. Conditions (a), (b) of Definition~\ref{lp:def:addr}(1) follow from Definition~\ref{it:def:final}(3) through the bijection of the preceding step; a pair $\vartheta$ is used by $t_\xi$ iff $\mathrm{st}_v(i)\in\{\vartheta\}\times\F$ for some $(v,i)$, i.e.\ iff it is not unused at $\xi$. For (c), by~\eqref{it:eq:final}, Lemma~\ref{pk:lem:group} and the bijection of Lemma~\ref{pk:lem:assign},
\[
 V(\xi,x)=\sum_{y\in\W_l^\Theta}\bigl[y_\vartheta=0\text{ for unused }\vartheta\bigr]\prod_{v\in X}\mathrm{loc}_v(x\sqcup y)=\sum_{y}\bigl[\cdots\bigr]\prod_{\mathfrak j\in\mathcal J}\ \prod_{p\in\mathsf P_{J,M}}\Gamma_p=\sum_y\bigl[\cdots\bigr]\prod_{\mathfrak j\in\mathcal J}E(z_{\mathfrak j}),
\]
and $z_{\mathfrak j}$ is $(c_{\mathfrak j},(\mathrm{wd}_{\mathfrak j,d})_{d\in\mathsf W})$ of Definition~\ref{lp:def:addr}(1)(c). So $(c_\xi,t_\xi)$ represents $V(\xi,\cdot)$ through $E$.
\end{proof}

\paragraph{Assembly}
In this paragraph, we prove the elementary facts on table families used in the assembly (Lemmas~\ref{pk:lem:fac}--\ref{pk:lem:bridge}), the packing step (Proposition~\ref{pk:prop:pack}) and Theorem~\ref{pk:thm:triple}.

\begin{lemma}[Number of factors]\label{pk:lem:fac}
For every table family $\mathcal V$, $|\mathrm{Fac}(\mathcal V)|=3^8+|\mathcal V|\,4^{a_{\mathcal V}+1}$. In particular $|\mathrm{Fac}(\mathcal V_\emptyset)|=3^8=6561$.
\end{lemma}
\begin{proof}
By Definition~\ref{od:def:tables} a factor is a ternary factor $\F^3\to\{-1,0,1\}$ ($3^{2^3}=3^8$ of them) or a table factor $(v,\gamma,(f_k)_{k<a_{\mathcal V}})$ with $v\in\mathcal V$ and $\gamma,f_k\in\F^\F$ ($|\mathcal V|\cdot4\cdot4^{a_{\mathcal V}}$ of them).
\end{proof}

\begin{lemma}\label{pk:lem:val}
Let $\mathcal V$ be bounded by $D$ on $[i,i')$ and $\Phi:\F^\iota\to\mathcal R$ of size $\le s$ over $\mathcal V$. Then $\Phi(x)\in\mathcal R_{[i,i')}$ and $|\Phi(x)|_D\le2^{2s}$ for all $x$. The same holds for word maps of size $\le s$ over $\mathcal V$.
\end{lemma}
\begin{proof}
A factor takes values in $\{-1,0,1\}$ or $\{\sigma X_{i(v)}^d\}$ with $i\le i(v)<i'$, $|d|\le D$, so each value lies in $\mathcal R_{[i,i')}$ and has norm $|\sigma X_{i(v)}^d|_D\le2^{|d|/D}\le2$ (Definition~\ref{od:def:laurent}(2)). In $\Phi(x)=\sum_{u\in\F^A}\prod_{c\in C}f_c(\cdots)$, $|A|,|C|\le s$; by Lemma~\ref{od:lem:norm}(b),(d), $\Phi(x)\in\mathcal R_{[i,i')}$ and $|\Phi(x)|_D\le2^{|A|}2^{|C|}\le2^{2s}$. A word map has the values of its digit version.
\end{proof}

\begin{lemma}[Packed factor]\label{pk:lem:Enorm}
In Definition~\ref{pk:def:factor}: (a) if $\mathrm{cd}(\kappa)\ne0$ for all $\kappa$, then $E(0)=1$; (b) if $\mathrm{cd}$ is injective and $\mathrm{base}_\kappa(x)\in\mathcal R_{[i,i')}$, $|\mathrm{base}_\kappa(x)|_D\le2^w$ for all $\kappa,x$, then $E(z)\in\mathcal R_{[i,i')}$ and $|E(z)|_D\le2^{(J+1)2^M\gamma(r_02^l+w)}$ for all $z$.
\end{lemma}
\begin{proof}
(a) For $z=0$ all records, indices and words vanish; as in the proof of Lemma~\ref{pk:lem:group} (unoccupied group) every group sum is $1$. (b) By injectivity at most one $\beta_\kappa(\rho;u)$ differs from $1$, so $\beta(\rho;u)\in\{1\}\cup\{\mathrm{base}_\kappa(\cdot)\}$ lies in $\mathcal R_{[i,i')}$ with norm $\le2^w$.

A group sum with $|S|=2^j\gamma$ is a sum of $(2^{2^l})^{|S|r_0}$ terms, each an indicator times $|S|$ such factors, so it lies in $\mathcal R_{[i,i')}$ with norm $\le2^{|S|r_02^l}2^{|S|w}$ (Lemma~\ref{od:lem:norm}(b),(d)). By Lemma~\ref{pk:lem:layout}, $\sum_p|S_p|=(J+1)2^M\gamma$, and the product over $p$ gives the bound.
\end{proof}

\begin{lemma}[Adjoining tables]\label{pk:lem:pad}
Let $\mathcal V_0$ be bounded by $D$ on $[0,i_0)$, $m,A,a_1,a_2\in\N$ with $a_1+a_2\le A$, and $\varphi_r:\F^{[a_r]}\to\{-1,0,1\}\times\Z$ with $|\varphi_r(\cdot)_2|\le D$ $(r=1,2)$. Then there is a table family $\mathcal V$ bounded by $D$ on $[0,i_0+m)$ with $a_{\mathcal V}=a_{\mathcal V_0}+A$, $|\mathcal V|=|\mathcal V_0|+2m$, $\mathcal V_0\le\mathcal V$, which offers $\varphi_1$ and $\varphi_2$ at every $j\in[i_0,i_0+m)$.
\end{lemma}
\begin{proof}
Let $\mathcal V=\mathcal V_0\sqcup([m]\times\{1,2\})$ with arity $a_{\mathcal V_0}+A$; $v\in\mathcal V_0$ keeps $i(v)$ and reads the first $a_{\mathcal V_0}$ digits by $\phi_v$; $(t,r)$ has index $i_0+t$ and table $w\mapsto\varphi_r(w\circ\epsilon_r)$, $\epsilon_1(k)=a_{\mathcal V_0}+k$ $(k<a_1)$, $\epsilon_2(k)=a_{\mathcal V_0}+a_1+k$ $(k<a_2)$.

The bounds are clear; $\mathcal V$ offers $\phi_v$ at $i(v)$ through $k\mapsto k$ and $\varphi_r$ at $i_0+t$ through $\epsilon_r$ (Definition~\ref{od:def:tables}).
\end{proof}

\begin{lemma}\label{pk:lem:codes}
If $T_0$ is finite with $|T_0|<2^\omega$, there is an injection $\mathrm{cd}:T_0\to\F^\omega\setminus\{0\}$.
\end{lemma}
\begin{proof}
$|\F^\omega\setminus\{0\}|=2^\omega-1\ge|T_0|$.
\end{proof}

\begin{lemma}[Tables as side and vertex hypotheses]\label{pk:lem:bridge}
Let $\mathcal V$ be a table family, $D\ge1$, $j,l,s\in\N$ and $p$ an exponent datum. (a) $\mathrm{Cross}_{D,j}(p;l,s)$ (Definition~\ref{cr:def:crosstab}) implies $\mathrm{Side}^{\mathcal V}_{D,j,p}(l,s)$ (Definition~\ref{it:def:wside}(1)). (b) For $H=G_k$, $d\ge1$, $g\in H^d$ and $\beta,\ell\in\N$, $\mathrm{Perm}_{D,j}(p;l,s)$ for $(g,\beta,\ell)$ (Definition~\ref{cr:def:permtab}(1)) implies $\mathrm{Vert}^{\mathcal V}_{D,j,p}(l,s;\mathrm{fl}_g,\beta,\ell)$ (Definition~\ref{it:def:wside}(2), with $G=[d]$).
\end{lemma}
\begin{proof}
A triple splits $[\mathsf I]$ at level $j$ (Definition~\ref{it:def:split}) iff it is a representation of $\mathsf I$ at $j$ with parameters $p$ (Definition~\ref{cr:def:rep}). (a) Put $\epsilon=r$, $\varsigma=\sigma$, and $\mathsf a_0,\mathsf a_1,\mathsf b_0,\mathsf b_1\leftrightarrow U_0,U_1,S,Z$.

Then $m(0,\mathsf a_0)=3=n(0,U_0)$, $m(1,\mathsf a_1)=7=n(1,U_1)$ and all other values are $8$; and $\mathrm v(\epsilon,\varsigma,b)=v^\epsilon_\varsigma(b)$ in all eight cases: $\mathrm v(0,0,1)=0$, $\mathrm v(0,0,0)=1$, $\mathrm v(0,1,1)=2$, $\mathrm v(0,1,0)=3$, $\mathrm v(1,0,1)=0$, $\mathrm v(1,0,0)=3$, $\mathrm v(1,1,1)=2$, $\mathrm v(1,1,0)=1$.

Thus $A_{\epsilon,s,\varsigma}=A_{r,\tau,\sigma}$ and $\psi_s=\psi_\tau$ turn~\eqref{cr:eq:cut} into~\eqref{it:eq:side}, Definition~\ref{cr:def:crosstab}(a) into the splitting condition of $\mathrm{FC}_{D,j,p}$, and Definition~\ref{cr:def:crosstab}(c) into the size, support and norm conditions of $\mathrm{Side}^{\mathcal V}$. (b) Put $\ast,0,1\leftrightarrow U,S,Z$; then $n_\ast=\ell+1=m_U$, $n_0=n_1=2\beta|H|=m_S=m_Z$.

Since $\mathrm{fl}_g(i)^{-1}(v)=v-g_i=v+g_i$, the argument of $A_{s,v}$ in~\eqref{it:eq:vertex} at $((b,i),t)$ is $\theta(v,i)(t)$ for $b=0$ and $\theta(v+g_i,i)(t)$ for $b=1$, as in~\eqref{cr:eq:permpsi} with $\vartheta(u,i,t)=\theta(u,i)(t)$; the condition is $[x_v(1,t)=x_{v+q}(0,t)\ \forall v,t]$ in both, and the size, support and norm conditions coincide.
\end{proof}

\begin{proposition}[Packing step]\label{pk:prop:pack}
Let $k\in\N$, $d\ge1$, $g\in G_k^d$, $\beta,\ell,a,e,K,n_0\in\N$ with $K\ge1$, such that $\mathrm{Core}(a,e;\mathrm{fl}_g,\beta,\ell)$ holds (Definition~\ref{it:def:core}, $H=G_k$, $G=[d]$) and the conclusion of Theorem~\ref{cr:thm:common} holds for $(g,\beta,\ell)$ with these $K,n_0$. Then $\mathrm{Tri}(a,e,K,n_0)$ holds.
\end{proposition}
\begin{proof}
Let $\mathcal V_0,D_1,i_0,l,I,C,C',n,M,\gamma,\omega$ be as in Definition~\ref{pk:def:tri}, with $J,r_0,s,p_K$. Since $n\mid2^l$, $n\ge1$, and $D_1\ge K(C+C')n\ge1$; $2^l\le K2^l(l+1)^3=s$.

\emph{Tables and the family $\mathcal V$.} By~\eqref{cr:eq:commonhyp} the conclusion of Theorem~\ref{cr:thm:common} gives $a_1+a_2\le Kn$ and $\varphi_1,\varphi_2$ with $|\varphi_r(\cdot)_2|\le D_1$. Lemma~\ref{pk:lem:pad} with $m=eI$, $A=Kn$ gives $\mathcal V$ with~(i), $\mathcal V_0\le\mathcal V$, offering $\varphi_1,\varphi_2$ at every $j\in[i_0,i_0+eI)$.

For such $j$, both $\mathrm{Cross}_{D_1,j}(p_K;l,s)$ and $\mathrm{Perm}_{D_1,j}(p_K;l,s)$ hold. Lemma~\ref{pk:lem:bridge} gives
\[
 \mathrm{Side}^{\mathcal V}_{D_1,j,p_K}(l,s),\qquad
 \mathrm{Vert}^{\mathcal V}_{D_1,j,p_K}(l,s;\mathrm{fl}_g,\beta,\ell).
\]

\emph{The base family.} The hypotheses of $\mathrm{Core}(a,e;\mathrm{fl}_g,\beta,\ell)$ hold with $(\mathcal V_0,\mathcal V,D_0,i_0,l,s,I,p)=(\mathcal V_0,\mathcal V,D_1,i_0,l,s,I,p_K)$. It gives a base family $\mathcal M$ with $|T_{\mathcal M}|\le|\mathrm{Fac}(\mathcal V_0)|+aI<2^\omega$, $|\Lambda_\kappa|\le a_{\mathcal V_0}+a<r_0$ and every $\mathrm{base}_\kappa$ of size $\le s$ over $\mathcal V$.

Choose injections $e_\kappa:\Lambda_\kappa\hookrightarrow[r_0]$ and $\mathrm{cd}$ by Lemma~\ref{pk:lem:codes}, and put $E=E[\mathcal M,e,\mathrm{cd};J,M,\gamma]$.

\emph{(ii), (iii).} By Lemma~\ref{pk:lem:val} ($\mathcal V$ bounded by $D_1$ on $[0,i_0+eI)$), $\mathrm{base}_\kappa(x)\in\mathcal R_{[0,i_0+eI)}$ and $|\mathrm{base}_\kappa(x)|_{D_1}\le2^{2s}$; Lemma~\ref{pk:lem:Enorm} with $w=2s$ and $J+1=aI+2$ gives~(ii). For~(iii) let $q$ be as there.

Then $2^J\gamma=2^{aI+1}\gamma\le2^l$, hence $2^J\le2^l$ and $J\le l$; $2^l\le s$; $|T_{\mathcal M}|+\omega\le|\mathrm{Fac}(\mathcal V_0)|+aI+\omega\le q$; $r_0+999=a_{\mathcal V_0}+a+1000\le q$; $l\le q$; $J\le M$. Proposition~\ref{pk:inp:size} gives size $\le(J+1)2^M\gamma sq^{50}=(aI+2)2^M\gamma sq^{50}$.

\emph{(iv).} Let the data of~(iv) be given. Since $m_{p_K}=s$ and $2^l\le s$,
\[
 c_P+Q_\ast2^{aI}n_1\bigl(2^l+2s+m_{p_K}+3\bigr)+s_{\mathfrak F}\le c_P+Q_\ast2^{aI}n_1(4s+3)+s_{\mathfrak F}\le h ,
\]
so the second part of $\mathrm{Core}$, applied to $(T',T,y,n_1,\sigma_1,\varepsilon,U,P)$ ($P$ read as a plan), gives
\[
 \mathrm{Fin}_{\mathcal M,P}(eI,\sigma_1,a,I,n_1;\tilde f)
\]
for every translated formula $f$ of size $\le y$ over $\mathcal V_0$, where $\tilde f$ is the map of~(iv). Proposition~\ref{pk:prop:fin} with $k=eI$, $n=n_1$, $\Xi=U\times G_{T'}$ ($|\Xi|=|U|2^{T'}$), $J=aI+1\le M$, $1\le\gamma\le2^I$ and the hypotheses on $F_0,F_1$ gives the selector representation with parameters $(P,eI,\sigma_1,2^{aI}n_1,an_1,2^I,q_0,2^M,F_0,F_1)$ through $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pk:thm:triple}]
Proposition~\ref{cr:prop:perm} gives $K_0$. Theorem~\ref{it:thm:graph} with $C=K_0$ gives $n,k_0$. Proposition~\ref{cr:prop:perm} with $(\nu,k_0)=(n,k_0)$ gives $k\ge k_0$, $d\ge1$, $g\in G_k^d$, $\beta\ge1$, $\ell$ with $d^n\le2^k$, $(\ell+1)d\le K_0\beta$, and $n_1,b,K'$, $K'\ge1$, such that for all $C\ge1$, $C'\ge K'(C+b)$, $n'\ge n_1(C+C')^3$ there is a translation table for $(g,\beta,\ell,K',C,C',b,n')$.

Theorem~\ref{it:thm:graph} for $G=[d]$, $\mathrm{fl}=\mathrm{fl}_g$ ($|G|=d>0$, $|G|^n\le2^k$, $\beta>0$, $(\ell+1)|G|\le K_0\beta$) gives $a,e\ge1$ with $\mathrm{Core}(a,e;\mathrm{fl}_g,\beta,\ell)$. Theorem~\ref{cr:thm:common} with $(n_1,b,K_0)$ there equal to $(n_1,b,K')$ gives $K\ge1$ and $n_0$ with its conclusion. Proposition~\ref{pk:prop:pack} gives $\mathrm{Tri}(a,e,K,n_0)$.
\end{proof}

\paragraph{Formula sizes of the packed factor and of the addresses}
In this paragraph, we prove Propositions~\ref{pk:inp:size} and~\ref{pk:inp:graph}. We use the site programs of Definition~\ref{b2:def:prog} for $T=0$ and their formulas (Lemma~\ref{b2:lem:plain}(h)), the arithmetic of Lemmas~\ref{b2:lem:arith} and~\ref{b2:lem:global}, the sorting networks of Lemma~\ref{b2:lem:sortnet}, the lookup of Lemma~\ref{b2:lem:lookup} and the rules of Lemma~\ref{c2:lem:digit}.

We first sort lists of registers (Lemma~\ref{p2:lem:sortrec}) and deduce a consistency test, a stable compaction and a delivery to fixed places (Lemmas~\ref{p2:lem:cons}, \ref{p2:lem:compact}, \ref{p2:lem:deliver}). Throughout, $T=0$: there is one site, references are elements of $\iota\sqcup Y$, and for a register $e$ we write $\vec e\in\F^m$ and $e=\mathrm{num}\,\vec e$ for its digits and its value at the input under consideration. ``For every input'' means for every $v\in\F^\iota$ on which the program is evaluated.

\begin{lemma}[Sorting records]\label{p2:lem:sortrec}
Let $u,k,P\in\N$ and, for $p<2^u$, let $\kappa_p,\pi_p$ be registers of widths $k,P$ of a site program.
\begin{enumerate}
\item[(a)] The program extends by at most $2^{u-2}u(u+1)(10k+4P+1)$ gates, among them registers $\kappa^*_p,\pi^*_p$ $(p<2^u)$ of widths $k,P$, such that for every input there is a permutation $\varrho$ of $[2^u]$ with
\[
 (\vec\kappa^*_p,\vec\pi^*_p)=(\vec\kappa_{\varrho(p)},\vec\pi_{\varrho(p)})\ \ (p<2^u),\qquad\kappa^*_0\le\kappa^*_1\le\dots\le\kappa^*_{2^u-1}.
\]
\item[(b)] If $\theta_p$ $(p<2^u)$ are registers of width $P'$ of the extended program, it extends further by at most $2^{u-2}u(u+1)\cdot4P'$ gates, among them registers $\theta^\#_p$ with $\vec\theta^\#_{\varrho(p)}=\vec\theta_p$ $(p<2^u)$, for the same $\varrho$.
\end{enumerate}
\end{lemma}
\begin{proof}
These are the forward and the reverse pass of the proof of Lemma~\ref{b2:lem:lookup}. (a) Let $(p_j,q_j)_{1\le j\le M}$ be the comparators of $\mathsf S_u$, $M=2^{u-2}u(u+1)$ (Lemma~\ref{b2:lem:sortnet}). For $j=1,\dots,M$, with the current registers $(\kappa,\pi)_{p_j}$, $(\kappa,\pi)_{q_j}$, form $c_j=[\kappa_{q_j}<\kappa_{p_j}]$ ($6k+1$ gates, Lemma~\ref{b2:lem:arith}(b)) and exchange $(\kappa,\pi)_{p_j}$ and $(\kappa,\pi)_{q_j}$ where $c_j=1$ ($4(k+P)$ gates, Lemma~\ref{b2:lem:arith}(d)).

Let $\varpi_j$ be the transposition of $p_j,q_j$ if $c_j=1$ and the identity otherwise. The list $z^j$ after step $j$ satisfies $z^j=z^{j-1}\circ\varpi_j$, hence $z^M=z^0\circ\varrho$ with $\varrho=\varpi_1\circ\dots\circ\varpi_M$; on keys step $j$ is the comparator $(p_j,q_j)$, so the final keys are nondecreasing by Lemma~\ref{b2:lem:sortnet} with $K=[2^k]$. (b) Put $\theta^M=\theta$ and let $\theta^{j-1}$ be $\theta^j$ with the entries at $p_j,q_j$ exchanged where $c_j=1$ ($4P'$ gates).

Then $\theta^{j-1}=\theta^j\circ\varpi_j$, so $\theta^\#:=\theta^0=\theta\circ\varrho^{-1}$.
\end{proof}

\begin{lemma}[Consistency]\label{p2:lem:cons}
Let $Y\ne\emptyset$ be finite, $k,P\in\N$, $\kappa_y,w_y$ $(y\in Y)$ registers of widths $k,P$ of a site program, and $u$ least with $2^u\ge|Y|$. The program extends by at most $2^{u-2}u(u+1)(10k+4P+1)+2^{u+1}k$ gates, among them references $D_p$ $(p<2^u-1)$ and registers $w^*_p$ $(p<2^u)$ of width $P$ such that for every input
\begin{equation}\label{p2:eq:cons}
 \bigl[\forall y,y'\in Y:\ \kappa_y=\kappa_{y'}\Rightarrow\vec w_y=\vec w_{y'}\bigr]=\prod_{p<2^u-1}\ \prod_{t<P}\bigl[D_p=1\ \text{or}\ w^*_{p,t}=w^*_{p+1,t}\bigr].
\end{equation}
\end{lemma}
\begin{proof}
Fix a surjection $\mathrm y:[2^u]\to Y$ and apply Lemma~\ref{p2:lem:sortrec}(a) to $(\kappa_{\mathrm y(p)},w_{\mathrm y(p)})_{p<2^u}$. Put $D_p=\bigvee_{t<k}(\kappa^*_{p,t}\oplus\kappa^*_{p+1,t})$ ($2k-1$ gates; $D_p=(0,\mathbf0)$ if $k=0$), so $D_p=[\kappa^*_p\ne\kappa^*_{p+1}]$.

As $\mathrm y\circ\varrho$ is onto $Y$, the left side of~\eqref{p2:eq:cons} is $[\forall p,p':\kappa^*_p=\kappa^*_{p'}\Rightarrow\vec w^*_p=\vec w^*_{p'}]$, and the right side is $[\forall p<2^u-1:\kappa^*_p=\kappa^*_{p+1}\Rightarrow\vec w^*_p=\vec w^*_{p+1}]$.

The first implies the second. Conversely, if $p<p'$ and $\kappa^*_p=\kappa^*_{p'}$, then $\kappa^*_p=\kappa^*_{p+1}=\dots=\kappa^*_{p'}$ by monotonicity, and the second gives $\vec w^*_p=\dots=\vec w^*_{p'}$.
\end{proof}

\begin{lemma}[Compaction]\label{p2:lem:compact}
Let $u,P\in\N$, $K\le2^u$, and for $a<K$ let $f_a$ be a reference and $\pi_a$ a register of width $P$ of a site program. The program extends by at most $2^{u-2}u(u+1)(10u+4P+11)+2^u(P+2)$ gates, among them registers $\pi'_s$ $(s<2^u)$ of width $P$ such that for every input, with $a_0<\dots<a_{F-1}$ the $a<K$ with $f_a=1$,
\[
 \vec\pi'_s=\vec\pi_{a_s}\ \ (s<F),\qquad\vec\pi'_s=0\ \ (F\le s<2^u).
\]
\end{lemma}
\begin{proof}
For $a<K$ let $\kappa_a$ be the register of width $u+1$ formed by the constant digits of $a$ followed by the gate $\neg f_a$, so $\kappa_a=a+2^u(1-f_a)$; for $K\le a<2^u$ let $\kappa_a$ be the constant register of value $a+2^u$ and $\pi_a$ the constant register $0$. Apply Lemma~\ref{p2:lem:sortrec}(a). The keys are pairwise distinct, so $\kappa^*_s$ is the $s$-th smallest key; the keys $<2^u$ are $a_0<\dots<a_{F-1}$.

Hence the record at $s<F$ is that of $a_s$, and for $s\ge F$ the last digit $\kappa^*_{s,u}$ is $1$. Put $\pi'_{s,t}=\pi^*_{s,t}\wedge\neg\kappa^*_{s,u}$. Gates: $K+2^u(P+1)\le2^u(P+2)$ besides the sorting.
\end{proof}

\begin{lemma}[Delivery]\label{p2:lem:deliver}
Let $k,P,L\in\N$ with $L\le2^k$, $\mathcal A$ a finite set, and for $\alpha\in\mathcal A$ let $f_\alpha$ be a reference and $\delta_\alpha,\pi_\alpha$ registers of widths $k,P$ of a site program. Let $u$ be least with $2^u\ge|\mathcal A|+2L$. The program extends by at most
\[
 2^{u-2}u(u+1)(10k+8P+31)+2^u(3P+1)+|\mathcal A|(3k+4)
\]
gates, among them registers $O_\sigma$ $(\sigma<L)$ of width $P$ with, at every input at which the values $\delta_\alpha$ with $f_\alpha=1$ are pairwise distinct and $<L$, $\vec O_\sigma=\vec\pi_\alpha$ if $f_\alpha=1$ and $\delta_\alpha=\sigma$, and $\vec O_\sigma=0$ if there is no such $\alpha$.
\end{lemma}
\begin{proof}
If $L=0$ there is nothing to prove; let $L\ge1$. Keys have width $k+3$. The records are: for $\alpha\in\mathcal A$, the key formed by the digits $(0,\mathbf1),(0,\mathbf0)$ followed by the $k+1$ digits of the register equal to $(\vec\delta_\alpha,0)$ if $f_\alpha=1$ and to the constant $L$ otherwise (Lemma~\ref{b2:lem:arith}(c), $3k+4$ gates), and the payload $\pi_\alpha$; thus the key is $4\delta_\alpha+1$ or $4L+1$.

For $\sigma<L$, the \emph{default} record with constant key $4\sigma$ and the \emph{query} with constant key $4\sigma+2$, both with payload $0$. The remaining $2^u-|\mathcal A|-2L$ positions carry the key $4L+1$ and the payload $0$. All keys are $<2^{k+3}$, and the digit $1$ of a key is $1$ exactly for the queries. Let $q_\sigma$ be the position of the query of $\sigma$.

Apply Lemma~\ref{p2:lem:sortrec}(a). Put $R^*_0=\pi^*_0$ and $R^*_p=R^*_{p-1}$ if $\kappa^*_{p,1}=1$, $R^*_p=\pi^*_p$ otherwise (Lemma~\ref{b2:lem:arith}(c), $3P+1$ gates each). The least key is $0$, the key of the default record of $0$, so $\kappa^*_{0,1}=0$ and $p^*=\max\{p''\le p:\kappa^*_{p'',1}=0\}$ is defined for every $p$.

By induction on $p$, $R^*_p=\pi^*_{p^*}$: for $p=0$, $p^*=0$ and $R^*_0=\pi^*_0$; for $p\ge1$, if $\kappa^*_{p,1}=0$ then $p^*=p$ and $R^*_p=\pi^*_p$, and if $\kappa^*_{p,1}=1$ then $p^*$ is the index $(p-1)^*$ for $p-1$ and $R^*_p=R^*_{p-1}=\pi^*_{(p-1)^*}$. Apply Lemma~\ref{p2:lem:sortrec}(b) to $\theta_p=R^*_p$ and put $O_\sigma=\theta^\#_{q_\sigma}$.

Let $\varrho(p)=q_\sigma$, so the record at $p$ is the query of $\sigma$ and $\vec O_\sigma=\vec\pi^*_{p^*}$. Let $p_d$ be the position of the default record of $\sigma$; as $4\sigma<4\sigma+2$ and the keys are nondecreasing, $p_d<p$, and every record at a position in $(p_d,p]$ has key in $\{4\sigma+1,4\sigma+2\}$ (the key $4\sigma$ belongs to one record only).

Key $4\sigma+1$ belongs exactly to the $\alpha$ with $f_\alpha=1$, $\delta_\alpha=\sigma$, of which there is at most one; key $4\sigma+2$ is a query. Hence $p^*$ is the position of that $\alpha$ if it exists, and $p^*=p_d$ otherwise; the payloads are $\pi_\alpha$ and $0$. Gates: the sorting with $10(k+3)+4P+1$ per comparator, the reverse pass with $4P$ per comparator, $2^u(3P+1)$ for $R^*$ and $|\mathcal A|(3k+4)$ for the keys.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pk:inp:size}]
Fix $p=(j,t)\in\mathsf P_{J,M}$ and put $m=2^j\gamma$, $S=[m]$, $O=[2^j]$, $\rho_{s'}=\rho^z_p(s')$, $\eta_o=\eta^z_p(o)$, $w_o=w^z_p(o)$. We show that $\Gamma_p:z\mapsto\Gamma(\rho^z_p,\eta^z_p,w^z_p)$ has size $\le40\,msq^4$ over $\mathcal V$. Then Lemma~\ref{c2:lem:digit}(ii) and Lemma~\ref{pk:lem:layout} give the size bound $\sum_{(j,t)}40\cdot2^j\gamma sq^4=40(J+1)2^M\gamma sq^4\le(J+1)2^M\gamma sq^{50}$ for $E=\prod_p\Gamma_p$. By hypothesis,
\begin{equation}\label{p2:eq:hypsize}
 1\le m\le2^J\gamma\le2^l\le s,\qquad r_0+2\le q,\qquad l,\ J,\ \omega,\ |T_{\mathcal M}|\le q,\qquad q\ge1000 .
\end{equation}
For $\kappa\in T_{\mathcal M}$ let $\Phi_\kappa$ be a formula of size $\le s$ for $\mathrm{base}_\kappa$ on $\F^{\Lambda_\kappa\times G_l}$ and $\Phi^\natural_\kappa$ on $\F^{(\Lambda_\kappa\times G_l)\sqcup\{e\}}$ the formula of Lemma~\ref{c2:lem:digit}(v), of size $\le6s$, with $\Phi^\natural_\kappa(x\sqcup1)=\mathrm{base}_\kappa(x)$, $\Phi^\natural_\kappa(x\sqcup0)=1$.

\emph{Program.} The input is $z$; the auxiliary digits are $u(s',r)(g)$ $((s',r,g)\in S\times[r_0]\times G_l)$. Let $e_0,\dots,e_{l-1}$ be the unit vectors of $G_l$.
\begin{itemize}
\item[(P1)] $\mathbf0,\mathbf1$.
\item[(P2)] Shifts. For $(s',r)\in S\times[r_0]$ let $v^0_{s',r}(g)=u(s',r)(g)$ and, for $\tau<l$, with $\delta=\delta_r(\rho_{s'})_\tau$ (a digit of $z$): the gate $\neg\delta$ and, for $g\in G_l$, $v^{\tau+1}_{s',r}(g)=(\delta\wedge v^\tau_{s',r}(g+e_\tau))\vee(\neg\delta\wedge v^\tau_{s',r}(g))$.

By induction on $\tau$,
\[
 v^\tau_{s',r}(g)=u(s',r)\bigl(g+\sum_{\tau'<\tau}\delta_r(\rho_{s'})_{\tau'}e_{\tau'}\bigr),
\]
so $v^l_{s',r}(g)=u(s',r)(g+\delta_r(\rho_{s'}))$. Gates: $mr_0l(3\cdot2^l+1)\le4mr_0l2^l$.
\item[(P3)] Names. For $(s',\kappa)\in S\times T_{\mathcal M}$: $\epsilon^0=\mathbf1$ and $\epsilon^{i+1}=\epsilon^i\wedge[\mathrm{nm}(\rho_{s'})_i=\mathrm{cd}(\kappa)_i]$ $(i<\omega)$, one gate each; $\epsilon_{s',\kappa}:=\epsilon^\omega=[\mathrm{nm}(\rho_{s'})=\mathrm{cd}(\kappa)]$. Gates: $m|T_{\mathcal M}|\omega$.
\item[(P4)] Consistency. Lemma~\ref{p2:lem:cons} for the set $Y$ of Definition~\ref{pk:def:factor}(3), $k=J$, $P=2^l$: $\kappa_{(s',r)}$ the digits of $\iota_r(\rho_{s'})$, $\kappa_o$ those of $\eta_o$, $\kappa_\bot$ the constant $0$; $w_{(s',r)}=(u(s',r)(g))_{g\in G_l}$, $w_o=(w_o(g))_g$, $w_\bot$ the constant $0$ (for a fixed order of $G_l$). As $\mathrm{num}$ is injective on $\F^J$, the left side of~\eqref{p2:eq:cons} is the indicator in $\Gamma$.
\end{itemize}
\emph{Factors.} (F1) For $(s',\kappa)\in S\times T_{\mathcal M}$ a copy of the factors of $\Phi^\natural_\kappa$, with new auxiliary digits $A_{s',\kappa}$, the digit $(\lambda,g)$ replaced by the reference $v^l_{s',e_\kappa(\lambda)}(g)$ and $e$ by $\epsilon_{s',\kappa}$. (F2) The ternary factors $[D_{p'}=1\text{ or }w^*_{p',g}=w^*_{p'+1,g}]$ $(p'<2^{u'}-1$, $g\in G_l)$ of~\eqref{p2:eq:cons}, $u'$ the exponent of Lemma~\ref{p2:lem:cons}.

By Lemma~\ref{b2:lem:plain}(h), distributivity over the disjoint sets $A_{s',\kappa}$, \eqref{p2:eq:cons} and Definition~\ref{pk:def:factor}(2),
\begin{multline*}
 \sum_{u}\bigl[\bar\kappa(y)=\bar\kappa(y')\Rightarrow\bar w(y)=\bar w(y')\bigr]\\
 \times\prod_{s'\in S}\prod_{\kappa}\Phi^\natural_\kappa\Bigl(\lambda\mapsto\bigl(g\mapsto u(s',e_\kappa(\lambda))(g+\delta_{e_\kappa(\lambda)}(\rho_{s'}))\bigr),\ \epsilon_{s',\kappa}\Bigr)=\Gamma_p(z),
\end{multline*}
since the product over $\kappa$ is $\prod_\kappa\beta_\kappa(\rho_{s'};u(s',\cdot))=\beta(\rho_{s'};u(s',\cdot))$.

\emph{Size.} $|Y|=mr_0+2^j+1\le m(r_0+2)\le mq$; $u'$ least with $2^{u'}\ge|Y|$ gives $2^{u'-2}<mq/2$ and $2^{u'-1}<mq\le2^{l+q}\le2^{2q}$, so $u'(u'+1)\le2q(2q+1)\le5q^2$; and $10J+4\cdot2^l+1\le15sq$. By~\eqref{p2:eq:hypsize} the number of gates is
\[
 n\le2+\tfrac{mq}2\cdot5q^2\cdot15sq+4mqJ+4mr_0l2^l+m|T_{\mathcal M}|\omega\le2+37.5\,msq^4+4mq^2+4msq^2+mq^2\le39\,msq^4,
\]
the auxiliary digits number $\le mr_02^l+m|T_{\mathcal M}|\cdot6s\le7msq$ and the factors $\le m|T_{\mathcal M}|\cdot6s+2^{u'}2^l\le8msq$. Hence $\Gamma_p$ has size $\le8msq+39msq^4\le40\,msq^4$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pk:inp:graph}]
If $\mathcal J=\emptyset$, the address array has no digits and its graph is the constant $1$, of plain size $0$. Let $\mathcal J\ne\emptyset$, so $N\ge2^M\ge1$. Put
\[
 \begin{gathered}
 Z=2^J,\qquad \epsilon=|\mathsf D_J|=\omega+r_0(l+J),\qquad \tau_0=|C_I|+|C_P|+1,\\
 W_*=\sigma'+2.
 \end{gathered}
\]
By hypothesis, $J=aI+1\ge1$, and $J(J+1)\le q$ (from $2^J\le q$, $q\ge10^5$ and $J(J+1)\le2^J$ for $J\ge5$, while $J(J+1)\le20<q$ for $J\le4$),
\begin{equation}\label{p2:eq:hypgraph}
 Z\le q,\quad J(J+1)\le q,\quad\epsilon+\tau_0\le q,\quad r_0\le q,\quad|\Lambda|,|C|\le Z/2,\quad W_*\le q+2,\quad q\ge10^5 .
\end{equation}
Let $\mathsf S=\bigsqcup_{j\le J}\mathsf G_j$, ordered by $j$ and then by the order of $\mathsf G_j$; put $O_j=\sum_{j'<j}|\mathsf G_{j'}|$ and let $\sigma(\mathfrak j,p)=O_j+(\text{index of }(\mathfrak j,t)\text{ in }\mathsf G_j)$ for $p=(j,t)$, a bijection $\mathcal J\times\mathsf P_{J,M}\to[|\mathsf S|]$.

Then $|\mathsf S|=|\mathcal J|\,|\mathsf P_{J,M}|\le2|\mathcal J|2^M\le2N\le2^{\sigma'}$, and every number below is $\le|\mathsf S|+|X|\le3N$ or $\le2^J\gamma$, hence $<2^{W_*}$ (as $2N,\,2(2^J\gamma+1)\le2^{\sigma'}$). Registers of smaller width are completed by $(0,\mathbf0)$ to width $W_*$.

\emph{Codes.} For $(v,a)\in X\times(\Lambda\sqcup C)$ write $\mathrm{st}(v,a,\cdot)$ resp.\ $\mathrm{op}(v,a,\cdot)$ as $\mathrm{dec}_{v,a}\circ\mu_{v,a}$ with $\mu_{v,a}:\F^R\to\F^{I_{v,a}}$ of graph size $\le2^{aI}=Z/2$ and $|I_{v,a}|\le aI=J-1$.

The auxiliary digits are $\zeta_{v,a}\in\F^{I_{v,a}}$ and the auxiliary digits $A'_{v,a}$ of formulas $\Psi_{v,a}$ of plain size $\le Z/2$ for $[\zeta_{v,a}=\mu_{v,a}(\xi)]$; the factors are those of the $\Psi_{v,a}$ and the factors of the output below.

The program is on $\xi$ and the $\zeta_{v,a}$; we describe it for $\zeta=\mu(\xi)$, the only case that contributes.

\emph{Step 1 (local data).} For $i\in\Lambda$ let $F_{v,i}:\F^{I_{v,i}}\to\F^{2+\tau_0}$ map $\alpha$, with $\varpi=\mathrm{dec}_{v,i}(\alpha)$, to $[\varpi\ne\varnothing]$, $[\varpi\in\mathsf T]$, the digits of $\iota_I(\varpi)$ if $\varpi\in\Xi$ and $0$ otherwise, of $\iota_P(\vartheta)$ if $\varpi=(\vartheta,b)$ and $0$ otherwise, and $[\varpi\in\Theta\times\{1\}]$.

For $c\in C$ let $F_{v,c}:\F^{I_{v,c}}\to\F^{1+\omega+r_0l+r_0|\Lambda|}$ map $\alpha$, with $\phi=\mathrm{dec}_{v,c}(\alpha)$, to $[\phi\ne1]$, $\mathrm{cd}(\kappa_\phi)$, $(\mathrm{sh}'_\phi(r))_{r<r_0}$ and $([\mathrm{arg}'_\phi(r)=i])_{r<r_0,i\in\Lambda}$ if $\phi\in\mathcal M(\Lambda)\setminus\{1\}$, and to $([\phi\ne1],0)$ otherwise.

Lemma~\ref{b2:lem:lookup} with $k=1$ gives registers $n_{v,i}$, $m_{v,i}$ (width $1$), $\tau_{v,i}$ (width $\tau_0$), $o_{v,c}$, $\mathrm{nm}_{v,c}$, $\mathrm{sh}_{v,c,r}$, $\chi_{v,c,r,i}$ with these values at $\alpha=\zeta_{v,a}$.

Hence $n_{v,i}=[\mathrm{st}_v(i)\ne\varnothing]$, $m_{v,i}=[i\in A_1(v)]$, $o_{v,c}=[c\in A_0(v)\cap C]$, and $\tau_{v,i}$ are the digits of the address array at a position with target $\mathrm{st}_v(i)$ (Definition~\ref{lp:def:addr}(2)) if $i\in A_1(v)$. For $c\in C$, $r<r_0$, $t<J$ form
\[
 \iota_{v,c,r,t}=\bigvee_{i\in\Lambda:\ \mathrm{cl}(i)_t=1}\bigl(\chi_{v,c,r,i}\wedge n_{v,i}\bigr).
\]
If $c\in A_0(v)$, then $\chi_{v,c,r,i}=1$ for at most one $i$, namely $i=\mathrm{arg}'_\phi(r)$ if this is in $\Lambda$, so $(\iota_{v,c,r,t})_t=\mathrm{cl}(\mathrm{ix}(r))$ ($\mathrm{cl}(\bot)=0$), and the register $\rho_{v,c}=(\mathrm{nm}_{v,c},\mathrm{sh}_{v,c,\cdot},\iota_{v,c,\cdot,\cdot})$ of width $\epsilon$ has the digits of $\mathrm{rec}_v(c)$ (Definition~\ref{pk:def:addr}(2)).

For $i\in\Lambda$ let $\rho_{v,i}$ be the constant register $\mathrm{rec}_v(i)$, and $\tau_{v,c}$ the constant register $0$. By~\eqref{p2:eq:hypgraph}, per item at most $10\cdot\frac q2\cdot q^2\cdot3q^2+q^3\le16q^5$ gates ($2^{|I_{v,a}|}\le q/2$, $|I_{v,a}|+2\le q$, output width $\le1+\epsilon+r_0|\Lambda|\le2q^2$, $r_0|\Lambda|(J+1)\le q^3$), at most $16q^6$ per vertex.

\emph{Step 2 (lists).} Enumerate $C\sqcup\Lambda$ in its order as $a_0,\dots,a_{K-1}$, $K\le Z$. Lemma~\ref{p2:lem:compact} with $u=J$ for the flags $o_{v,c}$ ($c\in C$), $n_{v,i}$ ($i\in\Lambda$) and payloads $\rho_{v,a}$, and for the flags $(0,\mathbf0)$ ($c\in C$), $m_{v,i}$ ($i\in\Lambda$) and payloads $(\rho_{v,a},\tau_{v,a})$, gives registers $\pi^0_{v,s},\pi^1_{v,s}$ $(s<Z)$ with $\vec\pi^0_{v,s}=\mathrm{rec}_v(s\text{-th element of }A_0(v))$ for $s<d_v$, $\vec\pi^1_{v,s}=(\mathrm{rec}_v(i_s),\vec\tau_{v,i_s})$ with $i_s$ the $s$-th element of $A_1(v)$ for $s<b_v$, and $0$ otherwise. Gates per vertex: $\le2\bigl(\frac q4\cdot q\cdot15q+q(q+2)\bigr)\le10q^3$.

\emph{Step 3 (sizes).} Lemma~\ref{b2:lem:global}(a) (or the constant $0$ if there are no summands) gives registers $b_v=\sum_im_{v,i}$ and $d_v=\sum_co_{v,c}+\sum_in_{v,i}$; then $S_{v,j}=[b_v\le2^j]\wedge[d_v\le2^j\gamma]$ (Lemma~\ref{b2:lem:arith}(b) with constant registers) and $h_{v,j}=S_{v,j}\wedge\neg S_{v,j-1}$ ($S_{v,-1}=\mathbf0$), $j\le J$. As $S_{v,j}$ is nondecreasing in $j$ and $S_{v,J}=1$, $h_{v,j}=[j=j(v)]$. Gates per vertex: $\le60Z+(J+1)(12W_*+3)\le14q^2$.

\emph{Step 4 (places).} Enumerate $X$ in its order as $v_0,v_1,\dots$. For $j\le J$ let $K^{(0)}_j$ be the constant $0$ and $K^{(\nu+1)}_j$ the first $W_*$ digits of $K^{(\nu)}_j+h_{v_\nu,j}$ (Lemma~\ref{b2:lem:arith}(a)); then $K^{(\nu)}_j=\#\{\nu'<\nu:j(v_{\nu'})=j\}$. For $v=v_\nu$ form $f_v=\bigvee_j\bigl(h_{v,j}\wedge[K^{(\nu)}_j<|\mathsf G_j|]\bigr)$ and the register $\delta_v$ with digits $\bigvee_j(h_{v,j}\wedge\text{digit of }O_j+K^{(\nu)}_j)$.

By Definition~\ref{pk:def:addr}(1), $f_v=1$ iff $v$ is placed, and then $\delta_v=\sigma(\mathfrak j,(j(v),t))$ for its place $(\mathfrak j,t)\in\mathsf G_{j(v)}$; distinct placed vertices have distinct places, so the $\delta_v$ with $f_v=1$ are distinct and $<|\mathsf S|$. Gates per vertex: $\le(J+1)(18W_*+3)\le19q^2$.

\emph{Step 5 (delivery).} Lemma~\ref{p2:lem:deliver} with $\mathcal A=X$, $k=W_*$, $L=|\mathsf S|\le2^{W_*}$ and payloads $\pi_v=(\pi^0_{v,s})_{s<Z}(\pi^1_{v,s})_{s<Z}$ of width $P\le2Z(\epsilon+\tau_0)\le2q^2$ gives registers $O_\sigma$ with $\vec O_{\sigma(\mathfrak j,p)}=\vec\pi_v$ if $\mathrm{occ}(\mathfrak j,p)=v$ and $=0$ if $\mathrm{occ}(\mathfrak j,p)=\bot$.

Here $|X|+2L\le5N$, so $2^{u-2}<5N/2$ and $u\le\sigma'+3$, $u(u+1)\le2q^2$; with $10k+8P+31\le17q^2$ the number of gates is $\le\frac{5N}2\cdot2q^2\cdot17q^2+10N(6q^2+1)+N(3q+10)\le86Nq^4$.

\emph{Output.} For $\mathfrak j\in\mathcal J$, $p=(j,t)$ and $\sigma=\sigma(\mathfrak j,p)$ let $G_o$ be the following reference: for $o=(\mathfrak j,(p,b,s,d))\in\mathcal J\times\mathsf U$, the digit $d$ of the part $\pi^b_{\cdot,s}$ of $O_\sigma$ (its first $\epsilon$ digits if $b=1$) if $s<Z$, and $(0,\mathbf0)$ if $s\ge Z$; for $o=(\mathfrak j,((p,s),x))$, $s<2^j$, $x\in C_I\sqcup C_P\sqcup\{\mathrm e\}$, the digit $x$ of the $\tau$-part of $\pi^1_{\cdot,s}$ in $O_\sigma$.

If $\mathrm{occ}(\mathfrak j,p)=v$, then $|A_b(v)|\le K\le Z$, $d_v\le2^j\gamma$ and $b_v\le2^j$, so $G_o$ is $c_{\mathfrak j}(p,b,s,d)$, resp.\ the digit $x$ of the codes of $t_{\mathfrak j}(p,s)$ (all $0$ for $t_{\mathfrak j}(p,s)=\bot$, i.e.\ $s\ge b_v$), by Definition~\ref{pk:def:addr}(3); if $\mathrm{occ}(\mathfrak j,p)=\bot$, all these entries and all $G_o$ are $0$.

Thus $(G_o)_o$ is the address array of $(c_\xi,t_\xi)$. The output factors are the ternary factors $[y_o=G_o]$ $(o\in\mathcal O)$, $\mathcal O=\mathcal J\times(\mathsf U\sqcup\mathsf W\times(C_I\sqcup C_P\sqcup\{\mathrm e\}))$.

\emph{Conclusion.} By Lemma~\ref{b2:lem:plain}(h) the formula has the value
\[
 \sum_{\zeta}\prod_{v,a}[\zeta_{v,a}=\mu_{v,a}(\xi)]\prod_{o\in\mathcal O}[y_o=G_o(\xi,\zeta)]=\bigl[y=\text{address array of }(c_\xi,t_\xi)\bigr].
\]
By Steps 1--5 and~\eqref{p2:eq:hypgraph} the number of gates is $n\le2+N(16q^6+10q^3+33q^2)+86Nq^4\le17Nq^6$. The auxiliary digits number $\le|X|Z(J-1)+|X|Z\cdot Z/2\le2Nq^2$; with $|\mathsf U|\le2^{M+1}\cdot2q\cdot\epsilon\le4q^22^M$ and $|\mathsf W|\tau_0=(J+1)2^M\tau_0\le q^22^M$ we have $|\mathcal O|\le5Nq^2$, and the factors number $\le|X|Z\cdot Z/2+|\mathcal O|\le6Nq^2$. Hence the graph has plain size $\le17Nq^6+6Nq^2\le Nq^{1020}$.
\end{proof}

\subsection{Distribution of endpoints and joining of word equalities}\label{wg:sss:words}
We prove the two estimates on a binary vector space that are used when equalities between words at the vertices of a graph are transported along translations: the distribution of endpoints by a fixed family of $2\cdot4^a$ translations (Theorem~\ref{wg:thm:spread}) and the realization of a family of word equalities by local data on the translation multigraph together with translation conditions (Theorem~\ref{wg:thm:local}). We use the local joining theorem in the iteration of \S\ref{it:sss:iter}.

We use the multigraphs of Definition~\ref{od:def:contr}, the Laurent ring $\mathcal R$ of Definition~\ref{od:def:laurent}, and $G_k=\F^k$ of \S\ref{od:sss:defs}. The main statements are stated first (Definitions~\ref{wg:def:class}--\ref{wg:def:transport}, Theorems~\ref{wg:thm:spread}, \ref{wg:thm:local}); the proofs follow in the paragraphs on characters, distribution and joining.

In \cite{abcQ} this is \S40.5 (the assertion (424) and the bound (425)); here the translations are constructed explicitly for every $k\le a^2$, and every constant is given explicitly.

\emph{Notation.} $E,J$ denote finite sets; for $e=(j,\epsilon)\in J\times\{0,1\}$ we write $e_1=j$. For a statement $\mathsf P(e)$ on $E$, $\#\{e:\mathsf P(e)\}$ is the number of $e\in E$ with $\mathsf P(e)$. We fix a linear order on every finite set; for $S\subseteq E$ and $e\in S$, $\mathrm{rk}_S(e)=\#\{e'\in S:e'<e\}\in[\#S]$ is the \emph{rank} of $e$ in $S$, so $\mathrm{rk}_S:S\to[\#S]$ is a bijection.

For $\xi,x\in G_k$ put $\xi\cdot x=\sum_{s<k}\xi_sx_s\in\F$ and $\chi_\xi(x)=(-1)^{\xi\cdot x}$. For a finite abelian group $H$ and $g=(g_o)_{o\in O}\in H^O$ ($O$ finite), the \emph{translation multigraph} $\mathrm{Tr}(g)$ has vertices $H$, edges $P=H\times O$ and $\partial((u,o),0)=u$, $\partial((u,o),1)=u+g_o$. A \emph{schedule of $m$ stages} for $g$ on $E$ consists of maps $\mathrm{pos}_i:E\to H$ $(0\le i\le m)$ and $\mathrm{mv}_i:E\to O\sqcup\{\ast\}$ $(i<m)$ with
\begin{equation}\label{wg:eq:sched}
 \mathrm{pos}_{i+1}(e)=\mathrm{pos}_i(e)+g_{\mathrm{mv}_i(e)}\qquad(i<m,\ e\in E),\qquad g_\ast:=0 .
\end{equation}
Its \emph{translation counts} are $b(u,o)=\sum_{i<m}\#\{e:\mathrm{pos}_i(e)=u,\ \mathrm{mv}_i(e)=o\}$ $(u\in H,\ o\in O)$.

\paragraph{Main statements}
In this paragraph, we state the distribution of endpoints (Theorem~\ref{wg:thm:spread}) and, after the definitions of word classes, local maps and transport, the joining of word equalities (Theorem~\ref{wg:thm:local}).
\begin{theorem}[Distribution of endpoints]\label{wg:thm:spread}
Let $k,a\in\N$ with $k\le a^2$, $d_1=2\cdot4^a$ and $h=2^k$. Let $m\in\N$ be minimal with $h(45/64)^m<1$ and
\[
 c_0=\Bigl\lceil 40\,h\,(d_1+1)^2\bigl((5/4)^m-1\bigr)\Bigr\rceil .
\]
There are $g_0,\dots,g_{d_1-1}\in G_k$ with $g_o=0$ for $o\ge4^a$ such that for every finite set $E$ and every $\mathrm{loc}:E\to G_k$ there is a schedule of $m$ stages for $g$ on $E$ with $\mathrm{pos}_0=\mathrm{loc}$ whose translation counts $b$ satisfy, with $A^2=\sum_u\#\{e:\mathrm{loc}(e)=u\}^2$ and $M=\max_v\#\{e:\mathrm{pos}_m(e)=v\}$,
\begin{equation}\label{wg:eq:spread}
 d_1\sum_{u\in G_k}\sum_{o<d_1}b(u,o)^2\le40A^2+c_0,\qquad h\,M^2\le41A^2+c_0 .
\end{equation}
In particular, for $a=\lfloor\sqrt k\rfloor+1$ the bounds $d_1\sum_{u,o}b(u,o)^2\le1000A^2+c_0$ and $hM^2\le1000A^2+c_0$ of \cite[(424)]{abcQ} hold for every $k\in\N$, with $c_0$ depending only on $k$.
\end{theorem}

\begin{definition}[Word classes]\label{wg:def:class}
A \emph{word class} $\mathcal W$ is a finite set $W$ with an element $0$ and, for every set $\Lambda$, a set $\mathcal W(\Lambda)$ of maps $W^\Lambda\to\mathcal R$ (the \emph{admissible} maps) such that: (a) if $f\in\mathcal W(\Lambda)$ and $r:\Lambda\to\Lambda'\sqcup\{\ast\}$, then $a\mapsto f\bigl(i\mapsto a_{r(i)}\bigr)$, with $a_\ast:=0$, lies in $\mathcal W(\Lambda')$; (b) $a\mapsto[a_i=a_j]$ lies in $\mathcal W(\Lambda)$ for $i,j\in\Lambda$; (c) the constant maps $0$ and $1$ lie in $\mathcal W(\Lambda)$.
\end{definition}

\begin{definition}[Local maps]\label{wg:def:loc}
Let $\Gamma=(V,P,\partial)$ be a multigraph with $V$ finite, $\mathcal W$ a word class, $\Lambda$ a set, $N\in\N$ and $n:P\to\N$. A map $g:(W^\Lambda)^V\to\mathcal R$ is \emph{$(N,n)$-local on $\Gamma$} if there are finite sets $\Theta,C$, maps $\kappa:\Theta\to P\sqcup V$, $\eta:C\to V$ and $A_c\in\mathcal W(\Lambda\sqcup\Theta)$ $(c\in C)$ with
\begin{enumerate}
\item $\#\Theta+\#C\le N$ and $\#\kappa^{-1}(p)\le n_p$ for $p\in P$;
\item $A_c(z\sqcup\theta)=A_c(z\sqcup\theta')$ whenever $\theta_t=\theta'_t$ for all $t$ with $\kappa(t)=\eta(c)$ or $\kappa(t)=p\in P$, $\eta(c)\in\{\partial(p,0),\partial(p,1)\}$;
\item $g(x)=\sum_{\theta\in W^\Theta}\prod_{c\in C}A_c\bigl(x(\eta(c))\sqcup\theta\bigr)$ for all $x\in(W^\Lambda)^V$.
\end{enumerate}
\end{definition}

Thus an auxiliary word $\theta_t$ sits at a vertex or on an edge, and a factor at a vertex $v$ reads the words of $v$, the auxiliary words at $v$, and those on the edges at $v$.

\begin{definition}[Transport]\label{wg:def:transport}
For $a,b:J\to V$ we write $a\leadsto^{\Gamma}_{N,n}b$ if for every word class $\mathcal W$, every set $\Lambda$ and all $\ell,\ell':J\to\Lambda$ the map $x\mapsto\bigl[\forall j\in J:\ x(a_j)(\ell_j)=x(b_j)(\ell'_j)\bigr]$ is $(N,n)$-local on $\Gamma$.
\end{definition}

\begin{theorem}[Joining the two ends of word equalities]\label{wg:thm:local}
Let $C\in\N$ and $\lambda_C=4000(1+C^2)$. Let $k,a,d,\beta,L_0\in\N$ with $k\le a^2$, $\beta>0$ and $L_0d\le C\beta$; let $d_1,h,m,c_0$ and $g$ be as in Theorem~\ref{wg:thm:spread}, $t=2h^2+h\beta$ and
\[
 c=8m+9+h(t+2)+c_0+C^2(2c_0+2ht^2).
\]
For every finite set $J$ and all $a,b:J\to G_k$ (written $j\mapsto a_j,b_j$; the map $a$ is not the integer $a$ of $k\le a^2$) there are $r\in\N$ and $n:G_k\times[d_1]\to\N$ with $r\le c(\#J+1)$, $n(u,o)\le c(\#J+1)$,
\begin{equation}\label{wg:eq:local}
 d_1\sum_{u,o}n(u,o)^2+d^2h\,\bigl(r\,h\,L_0\bigr)^2\le\lambda_C\,Z+c,\qquad Z=\sum_u\#\{j:a_j=u\}^2+\sum_u\#\{j:b_j=u\}^2,
\end{equation}
such that, with $Y=([r]\times G_k)\times\{0,1\}\times[\beta]$, for every word class $\mathcal W$, every set $\Lambda$ and all $\ell,\ell':J\to\Lambda$ there is a map $g^\sharp:(W^{\Lambda\sqcup Y})^{G_k}\to\mathcal R$ which is $(c(\#J+1),n)$-local on $\mathrm{Tr}(g)$ and satisfies, for all $x\in(W^\Lambda)^{G_k}$,
\begin{multline}\label{wg:eq:join}
 \bigl[\forall j:\ x(a_j)(\ell_j)=x(b_j)(\ell'_j)\bigr]\\
 =\sum_{y\in(W^Y)^{G_k}}g^\sharp(x\sqcup y)\prod_{q\in[r]\times G_k}\bigl[\forall v\in G_k,\ \tau<\beta:\ y(v)(q,1,\tau)=y(v+q_2)(q,0,\tau)\bigr],
\end{multline}
where $(x\sqcup y)(v)=x(v)\sqcup y(v)$ and $q=(q_1,q_2)$.
\end{theorem}

In \cite[(425)]{abcQ} the second term of~\eqref{wg:eq:local} is written $d_2^2h_V(rh_VL_0)^2$ with $d_2=d$; the right side of~\eqref{wg:eq:join} is the product of local data and of $r$ copies of the translation conditions $\prod_{u,\tau}[Y_{u,1,\tau}=Y_{u+q,0,\tau}]$ $(q\in G_k)$.

\paragraph{Characters and the averaging operator}
In this paragraph, we choose the translations by a bound for character sums (Lemma~\ref{wg:lem:char}) and bound the averaging operator over them (Lemma~\ref{wg:lem:spec}).
\begin{lemma}\label{wg:lem:char}
Let $k\le a^2$. There are $g_0,\dots,g_{4^a-1}\in G_k$ with $2\sum_{o<4^a}\chi_\xi(g_o)\le4^a$ for every $\xi\in G_k\setminus\{0\}$.
\end{lemma}
\begin{proof}
Fix an injection $\varepsilon=(\varepsilon_1,\varepsilon_2):[k]\to[a]\times[a]$ and a bijection $[4^a]\to G_a\times G_a$, $o\mapsto(u^o,w^o)$. Put $g_o(s)=u^o_{\varepsilon_1(s)}w^o_{\varepsilon_2(s)}$ $(s<k)$. For $\xi\in G_k$ define the linear map $L:G_a\to G_a$, $L(u)_j=\sum_{s:\varepsilon_2(s)=j}\xi_su_{\varepsilon_1(s)}$. Then $\xi\cdot g_o=\sum_{j<a}w^o_jL(u^o)_j$ and
\[
 \sum_{o<4^a}\chi_\xi(g_o)=\sum_{u\in G_a}\sum_{w\in G_a}(-1)^{\sum_jw_jL(u)_j}=2^a\,\#\ker L .
\]
If $\xi_s=1$, then $L(e_{\varepsilon_1(s)})_{\varepsilon_2(s)}=\xi_s=1$ by injectivity of $\varepsilon$, so $L\ne0$, $\#\ker L\le2^{a-1}$ and $2\sum_o\chi_\xi(g_o)\le2^a\cdot2^a=4^a$.
\end{proof}

\begin{lemma}\label{wg:lem:spec}
Let $k\le a^2$, $d_1=2\cdot4^a$, $h=2^k$, and extend the family of Lemma~\ref{wg:lem:char} by $g_o=0$ for $4^a\le o<d_1$. For every $f:G_k\to\R$,
\[
 \sum_{v\in G_k}\Bigl(\frac1{d_1}\sum_{o<d_1}f(v+g_o)-\frac1h\sum_{u\in G_k}f(u)\Bigr)^2\le\frac9{16}\sum_{v\in G_k}f(v)^2 .
\]
\end{lemma}
\begin{proof}
Write $f=\sum_\xi\hat f(\xi)\chi_\xi$ with $\hat f(\xi)=h^{-1}\sum_uf(u)\chi_\xi(u)$; then $\hat f(0)=h^{-1}\sum_uf(u)$ and $\sum_v(\sum_\xi c_\xi\chi_\xi(v))^2=h\sum_\xi c_\xi^2$ for $c\in\R^{G_k}$ (orthogonality of characters). Since $\chi_\xi(v+g_o)=\chi_\xi(v)\chi_\xi(g_o)$,
\[
 \frac1{d_1}\sum_of(v+g_o)-\hat f(0)=\sum_{\xi\ne0}\lambda_\xi\hat f(\xi)\chi_\xi(v),\qquad\lambda_\xi=\frac{\sum_{o<4^a}\chi_\xi(g_o)+4^a}{2\cdot4^a}.
\]
For $\xi\ne0$, $-4^a\le\sum_{o<4^a}\chi_\xi(g_o)\le4^a/2$ by Lemma~\ref{wg:lem:char}, so $0\le\lambda_\xi\le3/4$. Hence the left side equals $h\sum_{\xi\ne0}\lambda_\xi^2\hat f(\xi)^2\le\frac9{16}h\sum_\xi\hat f(\xi)^2=\frac9{16}\sum_vf(v)^2$.
\end{proof}

\paragraph{Distribution}
In this paragraph, we prove Theorem~\ref{wg:thm:spread} by iterating the averaging operator (Lemma~\ref{wg:lem:iter}).
\begin{lemma}\label{wg:lem:iter}
Let $H$ be a finite abelian group, $h=\#H$, $D\ge1$ and $g\in H^{[D]}$ such that for all $f:H\to\R$
\begin{equation}\label{wg:eq:specH}
 \sum_{v}\Bigl(\frac1D\sum_{o<D}f(v-g_o)-\frac1h\sum_uf(u)\Bigr)^2\le\frac9{16}\sum_vf(v)^2 .
\end{equation}
Put
\[
 C_0=0,\qquad C_{i+1}=\frac54C_i+10h(D+1)^2.
\]
For every $m\in\N$, every finite $E$, $\mathrm{loc}:E\to H$ and $S\subseteq E$ there is a schedule of $m$ stages for $g$ on $E$ with $\mathrm{pos}_0=\mathrm{loc}$, $\mathrm{pos}_m(e)=\mathrm{loc}(e)$ for $e\notin S$, and, with $\gamma(u)=\#\{e\in S:\mathrm{loc}(e)=u\}$,
\begin{align}
 D\sum_{u,o}b(u,o)^2&\le40\sum_u\gamma(u)^2+C_m,\label{wg:eq:it1}\\
 h\,\#\{e\in S:\mathrm{pos}_m(e)=v\}^2&\le\bigl(40+h(45/64)^m\bigr)\sum_u\gamma(u)^2+C_m\qquad(v\in H).\label{wg:eq:it2}
\end{align}
\end{lemma}
\begin{proof}
Induction on $m$. For $m=0$ take no moves: $b=0$, and $h\gamma(v)^2\le h\sum_u\gamma(u)^2$.

Step $m\to m+1$. \emph{Stage $0$.} For $e\in S$ put $\mathrm{mv}_0(e)=\mathrm{rk}_{S_u}(e)\bmod D$, $S_u=\{e'\in S:\mathrm{loc}(e')=\mathrm{loc}(e)\}$, and $\mathrm{mv}_0(e)=\ast$ for $e\notin S$; let $\mathrm{loc}'=\mathrm{pos}_1=\mathrm{loc}+g_{\mathrm{mv}_0}$. Since the ranks in $S_u$ are $0,\dots,\gamma(u)-1$,
\begin{equation}\label{wg:eq:st0}
 \#\{e:\mathrm{loc}(e)=u,\ \mathrm{mv}_0(e)=o\}\le\gamma(u)/D+1,\qquad\#\{e\in S:\mathrm{loc}'(e)=v\}\le\frac1D\sum_o\gamma(v-g_o)+D .
\end{equation}
Let $\mu=h^{-1}\sum_u\gamma(u)$, $T_v=\{e\in S:\mathrm{loc}'(e)=v\}$ and $S'=\{e\in S:\mathrm{rk}_{T_{\mathrm{loc}'(e)}}(e)\ge\lceil\mu\rceil+D\}$,
\[
 \gamma'(v)=\#(S'\cap T_v)=\max(0,\#T_v-\lceil\mu\rceil-D).
\]
If $\gamma'(v)>0$, then by~\eqref{wg:eq:st0} $0<\gamma'(v)\le\frac1D\sum_o\gamma(v-g_o)-\mu$; hence by~\eqref{wg:eq:specH} with $f=\gamma$
\begin{equation}\label{wg:eq:exc}
 \sum_v\gamma'(v)^2\le\frac9{16}\sum_u\gamma(u)^2 .
\end{equation}
\emph{Later stages.} Apply the case $m$ to $(\mathrm{loc}',S')$; this gives $\mathrm{pos}'_i,\mathrm{mv}'_i$ $(i\le m)$, and we put $\mathrm{pos}_{i+1}=\mathrm{pos}'_i$, $\mathrm{mv}_{i+1}=\mathrm{mv}'_i$. Then~\eqref{wg:eq:sched} holds, and $e\notin S$ implies $e\notin S'$, $\mathrm{mv}_0(e)=\ast$, so
\[
 \mathrm{pos}_{m+1}(e)=\mathrm{loc}'(e)=\mathrm{loc}(e).
\]
We use, for $x,y,z,w\ge0$ with $x\le y+z+w$ (Cauchy--Schwarz with weights $\frac1{10},\frac1{10},\frac45$),
\begin{equation}\label{wg:eq:cs}
 x^2\le10y^2+10z^2+\tfrac54w^2 .
\end{equation}
\emph{Counts.} $b(u,o)=\#\{e:\mathrm{loc}(e)=u,\mathrm{mv}_0(e)=o\}+b'(u,o)$, with $b'$ the counts of the later stages. By~\eqref{wg:eq:st0}, \eqref{wg:eq:cs}, the case $m$ and~\eqref{wg:eq:exc},
\begin{align*}
 D\sum_{u,o}b(u,o)^2&\le D\sum_{u,o}\Bigl(\frac{10\gamma(u)^2}{D^2}+10\Bigr)+\frac54\Bigl(40\cdot\frac9{16}\sum_u\gamma(u)^2+C_m\Bigr)\\
 &\le\Bigl(10+\frac{225}8\Bigr)\sum_u\gamma(u)^2+10hD^2+\frac54C_m,
\end{align*}
which is at most $40\sum_u\gamma(u)^2+C_{m+1}$.
\emph{Final positions.} An $e\in S\setminus S'$ stays at $\mathrm{loc}'(e)$ after stage $0$, and at most $\lceil\mu\rceil+D$ elements of $S\setminus S'$ have $\mathrm{loc}'(e)=v$. Hence $\#\{e\in S:\mathrm{pos}_{m+1}(e)=v\}\le\mu+(D+1)+\#\{e\in S':\mathrm{pos}'_m(e)=v\}$, and by~\eqref{wg:eq:cs}, $h\mu^2\le\sum_u\gamma(u)^2$ (Cauchy--Schwarz), the case $m$ and~\eqref{wg:eq:exc},
\[
 h\,\#\{e\in S:\mathrm{pos}_{m+1}(e)=v\}^2\le10\sum_u\gamma(u)^2+10h(D+1)^2+\frac54\Bigl(\bigl(40+h(\tfrac{45}{64})^m\bigr)\frac9{16}\sum_u\gamma(u)^2+C_m\Bigr).
\]
Since $\frac54\cdot\frac9{16}=\frac{45}{64}$ and $10+\frac{45}{64}\cdot40=\frac{305}8\le40$, the right side is at most $(40+h(45/64)^{m+1})\sum_u\gamma(u)^2+C_{m+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wg:thm:spread}]
Take $g$ as in Lemma~\ref{wg:lem:spec}. In $G_k$, $v-g_o=v+g_o$, so~\eqref{wg:eq:specH} holds with $H=G_k$, $D=d_1$. Apply Lemma~\ref{wg:lem:iter} with $S=E$ and the given $m$; then $\sum_u\gamma(u)^2=A^2$ and
\[
 C_m=10h(d_1+1)^2\sum_{i<m}(5/4)^i=40h(d_1+1)^2((5/4)^m-1)\le c_0.
\]
Now~\eqref{wg:eq:it1} is the first bound of~\eqref{wg:eq:spread}, and~\eqref{wg:eq:it2} with $h(45/64)^m<1$ gives $hM^2\le41A^2+c_0$. For $a=\lfloor\sqrt k\rfloor+1$ we have $k<a^2$, and $40,41\le1000$.
\end{proof}

\paragraph{Local maps and transport}
In this paragraph, we prove the rules for local maps (Lemma~\ref{wg:lem:loccalc}) and the transport along a schedule (Lemma~\ref{wg:lem:path}).
\begin{lemma}\label{wg:lem:loccalc}
Let $\Gamma=(V,P,\partial)$, $\mathcal W$ and $\Lambda$ be as in Definition~\ref{wg:def:loc}.
\begin{enumerate}
\item If $g$ is $(N,n)$-local, $N\le N'$ and $n\le n'$, then $g$ is $(N',n')$-local; the same holds for $\leadsto^\Gamma_{N,n}$.
\item If $g_i$ is $(N_i,n_i)$-local $(i\in I$, $I$ finite$)$, then $\prod_ig_i$ is $(\sum_iN_i,\sum_in_i)$-local.
\item If $f\in\mathcal W(\Lambda)$ and $v\in V$, then $x\mapsto f(x(v))$ is $(1,0)$-local.
\item Let $\Lambda'$ be finite, $\mu:\Lambda'\to V$ and $g:(W^{\Lambda\sqcup\Lambda'})^V\to\mathcal R$ $(N,n)$-local. Then $x\mapsto\sum_{y\in W^{\Lambda'}}g\bigl(v\mapsto x(v)\sqcup y^{(v)}\bigr)$, where $y^{(v)}_l=y_l$ if $\mu(l)=v$ and $y^{(v)}_l=0$ otherwise, is $(\#\Lambda'+N,n)$-local.
\item For finite $S$, $T\subseteq S$, $v:S\to V$ and $l:S\to\Lambda$, the map $x\mapsto[\forall s\in T:\ x(v_s)(l_s)=0]$ is $(\#S,0)$-local.
\item Let $a,b:J\to V$ and $\kappa:J\to P\sqcup\{\ast\}$ with $a_j=b_j$ if $\kappa(j)=\ast$ and $a_j,b_j\in\{\partial(p,0),\partial(p,1)\}$ if $\kappa(j)=p$. Then $a\leadsto^\Gamma_{3\#J,n}b$ with $n_p=\#\kappa^{-1}(p)$.
\item If $a\leadsto^\Gamma_{N,n}b$ and $b\leadsto^\Gamma_{N',n'}c$, then $a\leadsto^\Gamma_{\#J+N+N',n+n'}c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) is clear. (2) Take the disjoint unions of the sets $\Theta_i$, $C_i$ with the induced $\kappa,\eta$; each $A_c$ is admissible on $\Lambda\sqcup\bigsqcup_i\Theta_i$ by Definition~\ref{wg:def:class}(a) (inclusion), the reading condition is unchanged, and the sum over $\theta$ factors as the product of the sums. (3) $\Theta=\emptyset$, $C=\{\ast\}$, $\eta(\ast)=v$, $A_\ast=f$ (extended to $\Lambda\sqcup\emptyset$). (4) Replace $\Theta$ by $\Lambda'\sqcup\Theta$, with $\kappa(l)=\mu(l)\in V$, and $A_c$ by $z\sqcup(y,\theta)\mapsto A_c(z\sqcup y^{(\eta(c))}\sqcup\theta)$; this is admissible by Definition~\ref{wg:def:class}(a) (send $l$ to $\ast$ if $\mu(l)\ne\eta(c)$), it reads $y_l$ only if $\kappa(l)=\eta(c)$, and $x(\eta(c))\sqcup y^{(\eta(c))}$ is the value at $\eta(c)$ of $v\mapsto x(v)\sqcup y^{(v)}$. (5) By (2), (3) applied to the factors $a\mapsto[a_{l_s}=0]$ $(s\in T)$, admissible by Definition~\ref{wg:def:class}(b),(a) (send one index of an equality test to $\ast$), and the constant $1$ $(s\notin T)$. (6) Take $\Theta=J$, $\kappa'(j)=a_j\in V$ if $\kappa(j)=\ast$ and $\kappa'(j)=\kappa(j)$ otherwise (the attachment map), $C=J\times\{0,1\}$, $\eta(j,0)=a_j$, $\eta(j,1)=b_j$, $A_{(j,0)}=[z_{\ell_j}=\theta_j]$, $A_{(j,1)}=[z_{\ell'_j}=\theta_j]$.

These are admissible by Definition~\ref{wg:def:class}(a),(b); they read only $\theta_j$, which is attached to $a_j=b_j$ or to an edge with endpoints $a_j,b_j$; $\#\Theta+\#C=3\#J$; and $\sum_\theta\prod_j[x(a_j)(\ell_j)=\theta_j][x(b_j)(\ell'_j)=\theta_j]=\prod_j[x(a_j)(\ell_j)=x(b_j)(\ell'_j)]$. (7) Given $\mathcal W,\Lambda,\ell,\ell'$, use the indices $\Lambda\sqcup J$: $f_1=[\forall j:x(a_j)(\ell_j)=x(b_j)(j)]$ is $(N,n)$-local and $f_2=[\forall j:x(b_j)(j)=x(c_j)(\ell'_j)]$ is $(N',n')$-local.

By (2) and by (4) with $\Lambda'=J$, $\mu=b$, the map $x\mapsto\sum_{y\in W^J}f_1f_2(v\mapsto x(v)\sqcup y^{(v)})=\sum_y\prod_j[x(a_j)(\ell_j)=y_j=x(c_j)(\ell'_j)]=[\forall j:x(a_j)(\ell_j)=x(c_j)(\ell'_j)]$ is $(\#J+N+N',n+n')$-local.
\end{proof}

\begin{lemma}\label{wg:lem:path}
Let $H$ be a finite abelian group, $g\in H^O$, and $(\mathrm{pos}_i,\mathrm{mv}_i)$ a schedule of $m$ stages on $E$ with translation counts $b$. Then $\mathrm{pos}_0\leadsto^{\mathrm{Tr}(g)}_{(4m+3)\#E,\,b}\mathrm{pos}_m$.
\end{lemma}
\begin{proof}
For $m=0$ apply Lemma~\ref{wg:lem:loccalc}(6) with $\kappa\equiv\ast$. For the step, apply Lemma~\ref{wg:lem:loccalc}(6) to $\mathrm{pos}_m,\mathrm{pos}_{m+1}$ with $\kappa(e)=(\mathrm{pos}_m(e),\mathrm{mv}_m(e))$ if $\mathrm{mv}_m(e)\ne\ast$ and $\kappa(e)=\ast$ otherwise: by~\eqref{wg:eq:sched} the endpoints of $\kappa(e)$ are $\mathrm{pos}_m(e)$ and $\mathrm{pos}_{m+1}(e)$, and $n_{(u,o)}=\#\{e:\mathrm{pos}_m(e)=u,\mathrm{mv}_m(e)=o\}$.

Then Lemma~\ref{wg:lem:loccalc}(7) gives the parameters $(\#E+(4m+3)\#E+3\#E,\,b)=((4(m+1)+3)\#E,\,b)$ for $m+1$ stages.
\end{proof}

\paragraph{Destinations and indices}
In this paragraph, we choose destinations and indices (Lemmas~\ref{wg:lem:dest}, \ref{wg:lem:index}) and join word equalities along a transport (Lemma~\ref{wg:lem:join}).
\begin{lemma}\label{wg:lem:dest}
Let $H$ be a finite set, $h=\#H\ge1$, and $p:J\times\{0,1\}\to H$. There is $c:J\to H$ with
\[
 h\,\#\{e\in J\times\{0,1\}:p(e)=u,\ c(e_1)=w\}\le\#\{e:p(e)=u\}+2h^2\qquad(u,w\in H).
\]
\end{lemma}
\begin{proof}
Fix a bijection $\phi:[h]\to H$. For $j\in J$ let $K_j=\{j'\in J:p(j',\epsilon)=p(j,\epsilon)\ (\epsilon=0,1)\}$ and $c(j)=\phi(\mathrm{rk}_{K_j}(j)\bmod h)$. Fix $\epsilon\in\{0,1\}$, $u,w$, and split $\{j:p(j,\epsilon)=u\}$ by the value $v=p(j,1-\epsilon)$; each part is one class $K_j$, and in a class of size $s$ at most $s/h+1$ ranks are $\equiv\phi^{-1}(w)\bmod h$.

Summing over $v\in H$: $h\,\#\{j:p(j,\epsilon)=u,c(j)=w\}\le\#\{j:p(j,\epsilon)=u\}+h^2$. Adding $\epsilon=0,1$ gives the claim.
\end{proof}

\begin{lemma}\label{wg:lem:index}
Let $H$ be a finite abelian group, $p,c:E\to H$ and $r,\beta\in\N$ with $\#\{e:p(e)=u,c(e)=w\}\le r\beta$ for all $u,w$. There is $s:E\to([r]\times H)\times[\beta]$ such that $e\mapsto(p(e),s(e))$ is injective and $p(e)+s(e)_{1,2}=c(e)$, where $s(e)=((s(e)_{1,1},s(e)_{1,2}),s(e)_2)$.
\end{lemma}
\begin{proof}
Fix a bijection $\psi:[r\beta]\to[r]\times[\beta]$. For $e\in E$ let $K_e=\{e':p(e')=p(e),c(e')=c(e)\}$, $(\sigma_1,\sigma_2)=\psi(\mathrm{rk}_{K_e}(e))$ and $s(e)=((\sigma_1,c(e)-p(e)),\sigma_2)$. If $(p(e),s(e))=(p(e'),s(e'))$, then $c(e)=c(e')$, so $K_e=K_{e'}$ and $\mathrm{rk}_{K_e}(e)=\mathrm{rk}_{K_e}(e')$, i.e.\ $e=e'$.
\end{proof}

\begin{lemma}\label{wg:lem:join}
Let $H$ be a finite abelian group, $h=\#H$, $g\in H^O$, $Q,B$ finite, $Y=(Q\times H)\times\{0,1\}\times B$, $a,b:J\to H$, $E=J\times\{0,1\}$, $\mathrm{loc}(j,1)=a_j$, $\mathrm{loc}(j,0)=b_j$, and let $p:E\to H$ with $\mathrm{loc}\leadsto^{\mathrm{Tr}(g)}_{N,n}p$. Let $c:J\to H$ and $s:E\to(Q\times H)\times B$ with $e\mapsto(p(e),s(e))$ injective and $p(e)+s(e)_{1,2}=c(e_1)$.

Then for every word class $\mathcal W$, set $\Lambda$ and $\ell,\ell':J\to\Lambda$ there is a map $g^\sharp:(W^{\Lambda\sqcup Y})^H\to\mathcal R$ which is $(N+3\#J+h^2\#Q\#B,\,n)$-local on $\mathrm{Tr}(g)$ and satisfies~\eqref{wg:eq:join} with $G_k$ replaced by $H$, $[r]$ by $Q$ and $[\beta]$ by $B$.
\end{lemma}
\begin{proof}
Write $s(e)=(q_e,\tau_e)$ with $q_e\in Q\times H$, $\tau_e\in B$, and $\tilde\ell(j,1)=\ell_j$, $\tilde\ell(j,0)=\ell'_j$. Let $g^\sharp=g_1g_2g_3$ with
\begin{align*}
 g_1(x\sqcup y)&=\bigl[\forall e\in E:\ x(\mathrm{loc}(e))(\tilde\ell(e))=y(p(e))(q_e,1,\tau_e)\bigr],\\
 g_2(x\sqcup y)&=\bigl[\forall j\in J:\ y(c_j)(q_{(j,1)},0,\tau_{(j,1)})=y(c_j)(q_{(j,0)},0,\tau_{(j,0)})\bigr],\\
 g_3(x\sqcup y)&=\bigl[\forall z=(v,q,\tau)\in H\times(Q\times H)\times B\ \text{not of the form}\ (p(e),s(e)):\ y(v)(q,1,\tau)=0\bigr].
\end{align*}
By the hypothesis (with indices $\Lambda\sqcup Y$), $g_1$ is $(N,n)$-local; by Lemma~\ref{wg:lem:loccalc}(6) with $\kappa\equiv\ast$, $g_2$ is $(3\#J,0)$-local; by Lemma~\ref{wg:lem:loccalc}(5), $g_3$ is $(h^2\#Q\#B,0)$-local; by Lemma~\ref{wg:lem:loccalc}(2) so is $g^\sharp$ with the sum of the parameters.

For~\eqref{wg:eq:join} put $\omega(e)=x(\mathrm{loc}(e))(\tilde\ell(e))$. Every summand on the right of~\eqref{wg:eq:join} is in $\{0,1\}$. Let $y$ give a nonzero summand. The translation condition for $q_e=(q_{e,1},\delta_e)$, $\delta_e=c(e_1)-p(e)$, and $g_1$ give $y(c(e_1))(q_e,0,\tau_e)=y(p(e))(q_e,1,\tau_e)=\omega(e)$; then $g_2$ gives $\omega(j,1)=\omega(j,0)$ for all $j$, i.e.\ the left side of~\eqref{wg:eq:join} is $1$.

Conversely, assume $\omega(j,1)=\omega(j,0)$ for all $j$. By injectivity there is a unique $y^1:H\times(Q\times H)\times B\to W$ with $y^1(p(e),s(e))=\omega(e)$ and $y^1=0$ elsewhere; $g_1g_3=1$ forces $y(v)(q,1,\tau)=y^1(v,q,\tau)$, and the translation conditions force $y(v)(q,0,\tau)=y^1(v-q_2,q,\tau)$. This $y$ satisfies $g_1,g_3$ and the translation conditions, and $g_2$ by the computation above. Hence exactly one summand equals $1$.
\end{proof}

\paragraph{Proof of Theorem~\ref{wg:thm:local}}
In this paragraph, we prove Theorem~\ref{wg:thm:local}.
Let $E=J\times\{0,1\}$, $\mathrm{loc}(j,1)=a_j$, $\mathrm{loc}(j,0)=b_j$, so $\#E=2\#J$ and
\begin{equation}\label{wg:eq:A2Z}
 A^2:=\sum_u\#\{e:\mathrm{loc}(e)=u\}^2=\sum_u\bigl(\#\{j:a_j=u\}+\#\{j:b_j=u\}\bigr)^2\le2Z .
\end{equation}
Take the schedule of Theorem~\ref{wg:thm:spread} for $\mathrm{loc}$, put $p=\mathrm{pos}_m$, $n=b$ (its translation counts) and $M=\max_v\#\{e:p(e)=v\}\le2\#J$. By~\eqref{wg:eq:spread} and~\eqref{wg:eq:A2Z},
\begin{equation}\label{wg:eq:twoM}
 d_1\sum_{u,o}n(u,o)^2\le80Z+c_0,\qquad hM^2\le82Z+c_0 .
\end{equation}
Let $c_J:J\to G_k$ be given by Lemma~\ref{wg:lem:dest} for $p$, and $r=\lfloor(M+2h^2)/(h\beta)\rfloor+1$, so that
\begin{equation}\label{wg:eq:r}
 M+2h^2\le hr\beta\le M+2h^2+h\beta=M+t .
\end{equation}
By Lemma~\ref{wg:lem:dest} and~\eqref{wg:eq:r}, $\#\{e:p(e)=u,c_J(e_1)=w\}\le(M+2h^2)/h\le r\beta$, so Lemma~\ref{wg:lem:index} (with $c(e)=c_J(e_1)$) gives $s:E\to([r]\times G_k)\times[\beta]$ as required in Lemma~\ref{wg:lem:join}. By Lemma~\ref{wg:lem:path}, $\mathrm{loc}\leadsto^{\mathrm{Tr}(g)}_{(4m+3)\#E,\,n}p$, so Lemma~\ref{wg:lem:join} with $Q=[r]$, $B=[\beta]$ gives $g^\sharp$, $(N^\sharp,n)$-local with~\eqref{wg:eq:join}, where by~\eqref{wg:eq:r}
\[
 \begin{aligned}
 N^\sharp=(8m+6)\#J+3\#J+h\cdot hr\beta&\le(8m+9)\#J+h(2\#J+t)\\
 &\le\bigl(8m+9+h(t+2)\bigr)(\#J+1)\le c(\#J+1).
 \end{aligned}
\]
Further $n(u,o)\le m\#E\le(8m+9)(\#J+1)$ and $r\le hr\beta\le2\#J+t\le(t+2)(\#J+1)$, both $\le c(\#J+1)$. Finally, by $L_0d\le C\beta$, \eqref{wg:eq:r}, $(x+y)^2\le2x^2+2y^2$ and~\eqref{wg:eq:twoM},
\[
 d^2h\,(rhL_0)^2=h\,(rh\cdot L_0d)^2\le C^2h\,(hr\beta)^2\le C^2(2hM^2+2ht^2)\le C^2(164Z+2c_0+2ht^2),
\]
and adding the first bound of~\eqref{wg:eq:twoM} gives the left side of~\eqref{wg:eq:local} $\le(80+164C^2)Z+c_0+C^2(2c_0+2ht^2)\le\lambda_CZ+c$. \qed


\section{Iteration of the graph estimates}\label{it:sss:iter}
\sectionopening{We define graph data for word equalities along permutations of a vertex set, the transfer of graph data from one set of directions to another, and the iteration property, and we prove the iteration theorem (Theorem~\ref{it:thm:iter}) from the joining theorem (Theorem~\ref{wg:thm:local} of \S\ref{wg:sss:words}). We use the Laurent ring $\mathcal R$, its truncations $\mathcal T_i$, the norms $|\cdot|_D$, truncation data, graph sizes and table families of \S\ref{od:sss:defs} (Definitions~\ref{od:def:laurent}, \ref{od:def:frame}, \ref{od:def:size}, \ref{od:def:tables}), the relation $\equiv_\varepsilon$ of~\eqref{od:eq:close}, and word classes and local maps (Definitions~\ref{wg:def:class}, \ref{wg:def:loc}). The main statements are given first (Theorems~\ref{it:thm:iter}, \ref{it:thm:graph}); the proofs follow in the paragraphs on transfers and on the assembly. In \cite{abcQ} this material is \S\S40.1--40.6 (the graph of word equalities, the iteration estimate of \S40.2, the merging of lists, the four-cycle operation and the return to a fixed set of directions).}

\emph{Notation.} $\F=\{0,1\}$, $G_t=\F^t$, $[m]=\{0,\dots,m-1\}$. For a finite set $R$ the elements $\kappa\in\F^R$ are \emph{selectors}. For a statement $\mathsf P$, $[\mathsf P]\in\{0,1\}$. For a set $T$ put $T^\circ=\{\varnothing,\ast\}\sqcup T$ (the \emph{prescriptions} on $T$); for a set $W$ with $0\in W$, $x\in W^T$, $\varpi\in T^\circ$ and $w\in W$ write
\begin{equation}\label{it:eq:presc}
 w\models_x\varpi\quad:\Longleftrightarrow\quad\begin{cases}w=0,&\varpi=\varnothing,\\ \text{true},&\varpi=\ast,\\ w=x_t,&\varpi=t\in T.\end{cases}
\end{equation}

\subsection{Level families, plans and splittings}\label{nf:heading289}
We organize the directions at each level into families and specify the allowed splittings. We use the notation of \S\ref{wg:sss:words}.

\begin{definition}[Level families]\label{it:def:family}
A \emph{level family} $\mathcal F=(W,(\mathcal F_i)_{i\in\N},D,w,\lambda)$ consists of a finite set $W$ with an element $0$, $|W|\le2^\lambda$, integers $D\ge1$, $w,\lambda\ge0$, and for every $i\in\N$ and every set $\Lambda$ a set $\mathcal F_i(\Lambda)$ of maps $W^\Lambda\to\mathcal R$ such that
\begin{enumerate}
\item for each $i$, $(W,\mathcal F_i)$ is a word class (Definition~\ref{wg:def:class});
\item $\mathcal F_i(\Lambda)\subseteq\mathcal F_{i'}(\Lambda)$ for $i\le i'$;
\item $f(a)\in\mathcal R_{<i}$ and $|f(a)|_D\le2^w$ for $f\in\mathcal F_i(\Lambda)$ and $a\in W^\Lambda$.
\end{enumerate}
\end{definition}

\begin{definition}[Plans and exponent data]\label{it:def:plan}
A \emph{plan} is $\mathfrak P=(\mathfrak F,h,i_0,Q,c,\sigma)$ with a truncation datum $\mathfrak F=(H,D,s,\Delta)$ (Definition~\ref{od:def:frame}) and $h,i_0,Q,c,\sigma\in\N$. An \emph{exponent datum} is $p=(e,b,\zeta,m)\in\N^4$; it is \emph{balanced for} $(h,u,\sigma)\in\N^3$ if
\begin{equation}\label{it:eq:bal}
 h+2u\le e\sigma,\qquad h+bu\le\zeta\sigma .
\end{equation}
\end{definition}

\begin{definition}[Splittings]\label{it:def:split}
Let $D\ge1$, $j\in\N$, $p=(e,b,\zeta,m)$ an exponent datum and $\mathsf I$ a statement. A triple $(g_\ast,g_0,g_1)\in\mathcal R^3$ \emph{splits $[\mathsf I]$ at level $j$} (for $D,p$) if
\begin{gather*}
 g_\ast,g_0,g_1\in\mathcal R_{[j,j+1)},\qquad\mathrm{ev}\,g_\ast+\mathrm{ev}\,g_0+\mathrm{ev}\,g_1=[\mathsf I],\qquad|\mathrm{ev}\,g_0|\le2^{-e},\\
 \mathrm{ev}\,g_0\in2^{-b}\Z,\qquad\mathrm{ev}\,g_1\in2^{\zeta}\Z,\qquad|g_\ast|_D,|g_0|_D,|g_1|_D\le2^m .
\end{gather*}
\end{definition}

\begin{definition}[Four-cycle side functions and translation vertex functions]\label{it:def:side}
Let $W$ be a finite set with an element $0$, $D\ge1$, $p$ an exponent datum and $j\in\N$.
\begin{enumerate}
\item Put $\Sigma=\{\mathsf a_0,\mathsf a_1,\mathsf b_0,\mathsf b_1\}$, $m(\epsilon,\mathsf a_b)=3+4\epsilon$ if $b=\epsilon$, $m(\epsilon,\mathsf a_b)=8$ if $b\ne\epsilon$, and $m(\epsilon,\mathsf b_b)=8$ $(\epsilon,b\in\F)$; let $\mathrm v(\epsilon,\varsigma,\tau)\in[4]$ $(\epsilon,\varsigma,\tau\in\F)$ be given by $\mathrm v(\epsilon,1,1)=2$, $\mathrm v(\epsilon,0,1)=0$, $\mathrm v(1,1,0)=\mathrm v(0,0,0)=1$, $\mathrm v(0,1,0)=\mathrm v(1,0,0)=3$.

A \emph{side family} over $W$ is $A=(A_{\epsilon,s,\varsigma})$ $(\epsilon,\varsigma\in\F,\ s\in\Sigma)$ with $A_{\epsilon,s,\varsigma}:W^{(\F\times[4])\sqcup[m(\epsilon,s)]}\to\mathcal R$. It satisfies the \emph{four-cycle relation} $\mathrm{FC}_{D,j,p}(A)$ if there is $\psi:\Sigma\times W^{[4]\times[4]}\to\mathcal R$ such that for all $x=(x_v(t))_{v,t<4}\in W^{[4]\times[4]}$ the triple $\bigl(\psi_{\mathsf a_0}(x)+\psi_{\mathsf a_1}(x),\psi_{\mathsf b_0}(x),\psi_{\mathsf b_1}(x)\bigr)$ splits $[x_0=x_2,\ x_1=x_3]$ at level $j$ (for $D,p$), and for all $\epsilon\in\F$, $s\in\Sigma$ and $x$,
\begin{equation}\label{it:eq:side}
 \psi_s(x)=\sum_{\theta\in W^{[m(\epsilon,s)]}}\ \prod_{\varsigma\in\F}A_{\epsilon,s,\varsigma}\Bigl(\bigl((\tau,t)\mapsto x_{\mathrm v(\epsilon,\varsigma,\tau)}(t)\bigr)\sqcup\theta\Bigr).
\end{equation}
\item Let $H$ be a finite abelian group, $G$ a finite set, $\mathrm{fl}:G\to\mathrm{Perm}(H)$ and $\beta,\ell\in\N$; put $n_\ast=\ell+1$, $n_0=n_1=2\beta|H|$. A \emph{vertex family} over $W$ is $A=(A_{s,v})$ $(s\in\{\ast,0,1\},\ v\in H)$ with $A_{s,v}:W^{(\F\times[\beta])\sqcup((\F\times G)\times[n_s])}\to\mathcal R$. For $\pi:H\to H$ it satisfies the \emph{vertex relation} $\mathrm{VR}_{D,j,p}(A;\pi)$ if for all $x\in(W^{\F\times[\beta]})^H$ the triple $(g_\ast,g_0,g_1)$,
\begin{equation}\label{it:eq:vertex}
 g_s=\sum_{\theta:H\times G\to W^{[n_s]}}\ \prod_{v\in H}A_{s,v}\Bigl(x_v\sqcup\bigl(((b,\gamma),t)\mapsto\theta\bigl(b=1\,?\,\mathrm{fl}(\gamma)^{-1}(v):v,\ \gamma\bigr)(t)\bigr)\Bigr),
\end{equation}
splits $[\forall v\in H,\ t<\beta:\ x_v(1,t)=x_{\pi(v)}(0,t)]$ at level $j$ (for $D,p$).
\item For a level family $\mathcal F$ with word set $W$: $\mathrm{Side}_{\mathcal F}(p,j)$ means that there is a side family $A$ over $W$ with $\mathrm{FC}_{D_{\mathcal F},j,p}(A)$ and $A_{\epsilon,s,\varsigma}\in\mathcal F_{j+1}((\F\times[4])\sqcup[m(\epsilon,s)])$ for all $\epsilon,s,\varsigma$; $\mathrm{Vert}_{\mathcal F}(p,j;\mathrm{fl},\beta,\ell)$ means that for every $q\in H$ there is a vertex family $A$ over $W$ with $\mathrm{VR}_{D_{\mathcal F},j,p}(A;v\mapsto v+q)$ and $A_{s,v}\in\mathcal F_{j+1}$ for all $s,v$.
\end{enumerate}
\end{definition}

Here $b=1\,?\,y:y'$ denotes $y$ if $b=1$ and $y'$ if $b=0$. A \emph{level hypothesis} is a condition $\mathsf H(\mathcal F,p,j)$ on level families, exponent data and levels; the one used below is
\begin{equation}\label{it:eq:Hfl}
 \mathsf H_{\mathrm{fl},\beta,\ell}(\mathcal F,p,j)\ :\Longleftrightarrow\ \mathrm{Side}_{\mathcal F}(p,j)\ \text{and}\ \mathrm{Vert}_{\mathcal F}(p,j;\mathrm{fl},\beta,\ell).
\end{equation}

\subsection{Selection identities, factorizations and states}\label{nf:heading290}
We express the selection identities in terms of the data at two consecutive levels. We use the notation of \S\ref{od:sss:defs}.

\begin{definition}[Factorizations and tags]\label{it:def:dec}
Let $R$ be a finite set and $N$ a set. A map $\nu:\F^R\to N$ is \emph{$(M,S)$-decoded} $(M,S\in\N)$ if $\nu=\mathrm{dec}\circ\mu$ for a finite set $I$, a map $\mu:\F^R\to\F^I$ of graph size $\le S$ (Definition~\ref{od:def:size}) and a map $\mathrm{dec}:\F^I\to N$, with $2^{|I|}\le M$.

A \emph{tagging} of $R$ is $\tau:R\to\{\mathrm{none}\}\sqcup(\N\times\F)$; for $\kappa\in\F^R$ and $\jmath\in\N\times\F$ put $c_\tau(\kappa,\jmath)=\#\{r:\tau(r)=\jmath,\ \kappa_r=1\}$; $\kappa$ is \emph{$\sigma_1$-sparse} if $c_\tau(\kappa,\jmath)\le\sigma_1$ for all $\jmath$.
\end{definition}

\begin{definition}[Selection identities]\label{it:def:select}
Let $\mathfrak P=(\mathfrak F,h,i_0,Q,c,\sigma)$ be a plan, $\mathfrak F=(H,D,s,\Delta)$, $k\in\N$, $X,R$ finite, $f:X\to\mathcal R$, $\tau$ a tagging of $R$ and $V:\F^R\times X\to\mathcal R$. We write $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$ if $\tau(r)=(j,b)$ implies $i_0\le j<i_0+k$, and for every finite set $Q'$ with $|Q'|\le Q$ and every $L:X^{Q'}\to\mathcal R_{<i_0}$ with $\sum_x|L(x)|_D\le2^c$,
\begin{equation}\label{it:eq:select}
 \mathcal T_{i_0}\Bigl(\sum_{x}L(x)\prod_{q\in Q'}f(x_q)\Bigr)\equiv_{2k/2^{s}}\mathcal T_{i_0+k}\Bigl(\sum_xL(x)\sum_{\kappa:Q'\to\F^R}\Bigl[\forall\jmath:\sum_{q}c_\tau(\kappa_q,\jmath)\le\sigma\Bigr]\prod_{q\in Q'}V(\kappa_q,x_q)\Bigr),
\end{equation}
with the truncations for the ceilings $H$.
\end{definition}

\begin{definition}[States]\label{it:def:state}
A \emph{state} is $\mathcal A=(\mathcal F,\Xi,z,S,\mathfrak P,p,k,k^{\max},\sigma_1,n_b,f)$ with a level family $\mathcal F=(W,(\mathcal F_i),D_{\mathcal F},w,\lambda)$, a finite set $\Xi$, $z\ge2$, $S\in\N$ (the \emph{code size}), a plan $\mathfrak P=(\mathfrak F,h,i_0,Q,c,\sigma)$, an exponent datum $p=(e,b,\zeta,m)$, $k,k^{\max},\sigma_1,n_b\in\N$ and $f:W^\Xi\to\mathcal R$. Put
\[
 L_{c'}(\mathcal A)=2^{c'}(S+z^{c'})\qquad(c'\in\N),
\]
let $\mathcal A^{+e'}$ be $\mathcal A$ with $k$ replaced by $k+e'$, and $\mathcal A[S']$ be $\mathcal A$ with $S$ replaced by $S'$. The state is \emph{admissible} if $D_{\mathcal F}=D_{\mathfrak F}$, $\mathfrak F$ is flat at height $h$ on $[i_0,i_0+k^{\max})$, $c+Qn_b(\lambda+w+m+3)+s_{\mathfrak F}\le h$ and $p$ is balanced for $(h,Qn_b,\sigma)$.

For a level hypothesis $\mathsf H$, $\mathcal A$ \emph{satisfies $\mathsf H$} if $\mathsf H(\mathcal F,p,j)$ for $i_0\le j<i_0+k^{\max}$.
\end{definition}

Admissibility and $\mathsf H$ do not involve $k$ and $S$; hence they pass from $\mathcal A$ to $\mathcal A^{+e'}[S']$.

\begin{definition}[Local data and graph data]\label{it:def:graph}
Let $\mathcal A$ be a state as in Definition~\ref{it:def:state} and $c,N,n_R,K,b',t\in\N$, $\bar X,\Phi\in\R$.
\begin{enumerate}
\item Let $X,\Lambda,R$ be finite, $\tau$ a tagging of $R$, $V:\F^R\times W^\Xi\to\mathcal R$ and $E:\F^R\times(W^\Lambda)^X\to\mathcal R$. \emph{Local data} $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ are a finite set $C$ and maps $\mathrm{st}:X\times\Lambda\times\F^R\to\Xi^\circ$, $\mathrm{op}:X\times C\times\F^R\to\mathcal F_{i_0+k}(\Lambda)$ with $|\Lambda|,|C|\le L_c(\mathcal A)$; each $\mathrm{st}(v,i,\cdot)$ and $\mathrm{op}(v,i',\cdot)$ is $(L_c(\mathcal A),L_c(\mathcal A))$-decoded; for every $\sigma_1$-sparse $\kappa$,
\[
 \sum_{v\in X}\bigl(\#\{i:\mathrm{st}(v,i,\kappa)\ne\varnothing\}+\#\{i':\mathrm{op}(v,i',\kappa)\ne1\}\bigr)\le N ;
\]
for all $\kappa$ and $\xi\in\Xi$ there is exactly one $(v,i)$ with $\mathrm{st}(v,i,\kappa)=\xi$; and for all $\kappa$ and $x\in W^\Xi$,
\begin{equation}\label{it:eq:loc}
 V(\kappa,x)=\sum_{a\in(W^\Lambda)^X}\ \prod_{v\in X}\Bigl(\bigl[\forall i:\ a_v(i)\models_x\mathrm{st}(v,i,\kappa)\bigr]\prod_{i'\in C}\mathrm{op}(v,i',\kappa)(a_v)\Bigr)\;E(\kappa,a).
\end{equation}
\item Let $D$ be a finite set, $X$ a finite set and $\pi:D\to\mathrm{Perm}(X)$. \emph{Lists of equalities} $\mathrm{Lists}_{\mathcal A,c}(\pi;n_R,N,K,\Psi)$ $(\Psi\in\R)$ are finite sets $R,\Lambda$, a tagging $\tau$ of $R$, maps $\mathrm{cl}:D\times\F\times[z]\to\Lambda$, $n:D\times X\times\F^R\to\N$ and $V:\F^R\times W^\Xi\to\mathcal R$ with $|R|\le n_R$, $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$, local data $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ for
\begin{equation}\label{it:eq:lists}
 E(\kappa,a)=\bigl[\forall d\in D,\ o\in X,\ j\in[z],\ j<n(d,o,\kappa):\ a_o(\mathrm{cl}(d,0,j))=a_{\pi_d(o)}(\mathrm{cl}(d,1,j))\bigr],
\end{equation}
each $n(d,o,\cdot)$ $(z^{c+2},L_c(\mathcal A))$-decoded, $n\le K$, and $\sum_{d,o}n(d,o,\kappa)^2\le\Psi$ for every $\sigma_1$-sparse $\kappa$.
\item \emph{Graph data} $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t,\bar X,\Phi)$ are a nonempty finite set $X$, $\pi:D\to\mathrm{Perm}(X)$ and $\Psi\in\R$ with $|X|\le\bar X$, lists $\mathrm{Lists}_{\mathcal A,c}(\pi;n_R,N,K,\Psi)$, $|X|\,|D|\,\Psi\le\Phi$, and the \emph{shear condition}: there are a finite set $Y$ with $|Y|\le b'$ and a bijection $\varepsilon:Y\times G_t\to X$ such that every $\pi_d$ commutes with the translations $\varepsilon(y,g)\mapsto\varepsilon(y,g+g')$ $(g'\in G_t)$.
\end{enumerate}
\end{definition}

The shear condition says $\pi_d(\varepsilon(y,g))=\varepsilon(\sigma_dy,g+\delta_d(y))$ for some $\sigma_d:Y\to Y$, $\delta_d:Y\to G_t$: put $\varepsilon(\sigma_dy,\delta_d(y))=\pi_d(\varepsilon(y,0))$ and apply the commutation with $g'=g$; conversely maps of this form commute with the translations. This is \cite[(418)]{abcQ}; \eqref{it:eq:lists} is \cite[(417)]{abcQ}.

\begin{definition}[Transfers and the iteration property]\label{it:def:transfer}
Let $\mathsf H$ be a level hypothesis, $D,D'$ finite sets, $e\in\N$ and $l,w\in\R$.
\begin{enumerate}
\item $D\Rightarrow D'\ (\mathsf H;e,l,w)$ means: for every $c\in\N$ there are $c',f\in\N$ such that for every admissible state $\mathcal A$ satisfying $\mathsf H$ and all $n_R,N,K,b',t,B\in\N$, $\bar X,\Phi\in\R$ with
\begin{gather}
 k+e\le k^{\max},\quad c'(K+1)<z,\quad c'b'<2^t,\quad\bar X\le B,\quad\Phi\le B^2,\notag\\
 n_R+c'Bz\le n_b,\quad c'B\,L_{c'}(\mathcal A)\le n_b,\quad c'z\sigma_1\le\bar X,\label{it:eq:trhyp}
\end{gather}
graph data $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t+f,\bar X,\Phi)$ imply graph data
\[
 \mathrm{GD}_{\mathcal A^{+e}}\bigl(c',D';\ n_R+c'Bz,\ N+c'B,\ c'(K+1),\ c'b',\ t,\ w\bar X,\ l\Phi+c'\bar X^2\bigr).
\]
\item The \emph{iteration property} $\mathrm{It}_{\mathsf H}(D;C,f,e)$ $(C,f,e\in\N)$ means: for every $I\in\N$, every admissible state $\mathcal A$ satisfying $\mathsf H$ and all $n_R,N,K,b',t,B\in\N$ with
\begin{gather}
 k+eI\le k^{\max},\quad C^I(K+2)\le z,\quad C^Ib'<2^t,\quad n_R+CIBz\le n_b,\notag\\
 C^{I+1}B(S+z^C)\le n_b,\quad C2^Iz\sigma_1\le B,\label{it:eq:ithyp}
\end{gather}
graph data $\mathrm{GD}_{\mathcal A}(0,D;n_R,N,K,b',t+fI,B,B^2)$ imply that there is $S'\le C^I(S+z^C)$ with graph data
\[
 \mathrm{GD}_{\mathcal A^{+eI}[S']}\bigl(0,D;\ n_R+CIBz,\ N+CIB,\ z-1,\ C^Ib',\ t,\ B/2^I,\ (CB/2^I)^2\bigr).
\]
\end{enumerate}
\end{definition}

In \cite[\S40.2]{abcQ} the iteration property is the statement that the number of vertices is halved $I$ times while the quantity $|X|\,|D|\,\Psi$ stays below the square of the vertex bound; the side conditions~\eqref{it:eq:ithyp} bound the growth of the selector digits, the prescriptions and the code size.

\subsection{Main statements}\label{nf:heading291}
We state the iteration estimate for finite direction sets before applying it to the graph of word equalities. We use the notation of \S\ref{wg:sss:words}.

For finite sets $G_1,G$ put $\mathrm{Dir}(G_1,G)=(\{\ast\}\times[|G_1||G|])\sqcup(G_1\times[|G|])\sqcup(G\times[|G_1|])$, so $|\mathrm{Dir}(G_1,G)|=3|G_1||G|$.

\begin{theorem}[Iteration]\label{it:thm:iter}
For every $C\in\N$ there are $n,k_0\in\N$ such that for all $k\ge k_0$, all finite sets $G$, all $\mathrm{fl}:G\to\mathrm{Perm}(G_k)$ and all $\beta,\ell\in\N$ with
\[
 |G|>0,\qquad|G|^n\le2^k,\qquad\beta>0,\qquad(\ell+1)|G|\le C\beta,
\]
there are a finite set $D$ with $|D|\ge4$ and $c,f,e\in\N$ with $\mathrm{It}_{\mathsf H_{\mathrm{fl},\beta,\ell}}(D;c,f,e)$. One can take $D=\mathrm{Dir}([2\cdot4^{a}],G)$ with $a=\lfloor\sqrt k\rfloor+1$, $n=2\cdot5^{j}$ and $k_0=(2+2(6\cdot40960+2)5^{j}+4\cdot5^{j})^2$, where $j\ge1$ satisfies $16(192\lambda_C+24)(1-1/40960)^{j}<1$ and $\lambda_C=4000(1+C^2)$.
\end{theorem}

The proof is given in \S\ref{nf:iter}; it uses Theorem~\ref{wg:thm:local}, Propositions~\ref{it:inp:dreset}, \ref{it:inp:split}, \ref{it:inp:round} and~\ref{it:inp:return} below; the last two are proved from Propositions~\ref{i3:inp:merge}, \ref{i3:inp:star} and~\ref{i3:inp:port}, and Proposition~\ref{i3:inp:star} is proved from Proposition~\ref{i5:inp:cells}.

\subsection{The graph of word equalities}\label{nf:heading292}
Fix $l\in\N$ and let $W_l=\F^{G_l}$ be the set of words of length $2^l$, with $0\in W_l$ the zero word. For a table family $\mathcal V$ of arity $a_{\mathcal V}$ (Definition~\ref{od:def:tables}) let $\mathrm{Fac}(\mathcal V)$ be its set of factors; the slots of a factor are $[3]\sqcup[a_{\mathcal V}]$, and for $\phi\in\mathrm{Fac}(\mathcal V)$ the \emph{factor product} is $\Pi_\phi:W_l^{[3]\sqcup[a_{\mathcal V}]}\to\mathcal R$, $\Pi_\phi(u)=\prod_{g\in G_l}\phi\bigl((u_r(g))_r\bigr)$, where $\phi(\cdot)$ is the value of the factor on slot values.

\begin{definition}[Base families]\label{it:def:base}
A \emph{base family} $\mathcal M$ (over words of length $2^l$) is a finite set $T_{\mathcal M}$ of \emph{types}, finite sets $\Lambda_\kappa$ and maps $\mathrm{base}_\kappa:W_l^{\Lambda_\kappa}\to\mathcal R$ $(\kappa\in T_{\mathcal M})$. For a set $\Lambda$, $\mathcal M(\Lambda)$ is the set of maps $f:W_l^\Lambda\to\mathcal R$ for which there are $\kappa\in T_{\mathcal M}$, $\mathrm{arg}:\Lambda_\kappa\to\Lambda\sqcup\{\bullet\}$ and $\mathrm{sh}:\Lambda_\kappa\to G_l$ with
\[
 f(a)=\mathrm{base}_\kappa\bigl(r\mapsto(g\mapsto a_{\mathrm{arg}(r)}(g+\mathrm{sh}(r)))\bigr)\qquad(a\in W_l^\Lambda,\ a_\bullet:=0).
\]
$\mathcal M$ is \emph{closed for} a table family $\mathcal V_0$ if $\Pi_\phi\in\mathcal M([3]\sqcup[a_{\mathcal V_0}])$ for all $\phi\in\mathrm{Fac}(\mathcal V_0)$. For $D\ge1$ and $w\in\N$, $\mathcal F(\mathcal M;D,w)$ consists of $W_l$, $D$, $w$, $\lambda=2^l$ and the sets $\mathcal F_i(\Lambda)$ of maps $f:W_l^\Lambda\to\mathcal R$ with $f=1$ or $f\in\mathcal M(\Lambda)$, and $f(a)\in\mathcal R_{<i}$, $|f(a)|_D\le2^w$ for all $a$.
\end{definition}

\begin{definition}[Sizes of word maps; side and vertex hypotheses for words]\label{it:def:wside}
Let $\mathcal V$ be a table family and $s\in\N$. A map $\varphi:W_l^\Lambda\to\mathcal R$ ($\Lambda$ finite) has \emph{size $\le s$ over $\mathcal V$} if $x\mapsto\varphi\bigl(i\mapsto(g\mapsto x_{(i,g)})\bigr)$ on $\F^{\Lambda\times G_l}$ has size $\le s$ over $\mathcal V$ (Definition~\ref{od:def:size}). For $D\ge1$, $j\in\N$ and an exponent datum $p$:
\begin{enumerate}
\item $\mathrm{Side}^{\mathcal V}_{D,j,p}(l,s)$: there is a side family $A$ over $W_l$ with $\mathrm{FC}_{D,j,p}(A)$ such that every $A_{\epsilon,s',\varsigma}$ has size $\le s$ over $\mathcal V$, values in $\mathcal R_{[j,j+1)}$ and $|A_{\epsilon,s',\varsigma}(\cdot)|_D\le2^{2s}$;
\item $\mathrm{Vert}^{\mathcal V}_{D,j,p}(l,s;\mathrm{fl},\beta,\ell)$ (with $H,G,\mathrm{fl},\beta,\ell$ as in Definition~\ref{it:def:side}(2)): for every $q\in H$ there is a vertex family $A$ over $W_l$ with $\mathrm{VR}_{D,j,p}(A;v\mapsto v+q)$ such that every $A_{s',v}$ has size $\le s$ over $\mathcal V$, values in $\mathcal R_{[j,j+1)}$ and $|A_{s',v}(\cdot)|_D\le2^{2s}$.
\end{enumerate}
A map $\nu:\F^R\to N$ is \emph{$(m,S)$-coded} if $\nu=\mathrm{dec}\circ\mu$ with $\mu:\F^R\to\F^I$ of graph size $\le S$, $\mathrm{dec}:\F^I\to N$ and $|I|\le m$.
\end{definition}

\begin{definition}[Final local form]\label{it:def:final}
Let $\mathcal M$ be a base family, $\mathfrak P$ a plan and $k,\sigma_1,a,I,n\in\N$, $\Xi$ finite and $f:W_l^\Xi\to\mathcal R$. $\mathrm{Fin}_{\mathcal M,\mathfrak P}(k,\sigma_1,a,I,n;f)$ means: there are finite sets $R,X,\Lambda,C,\Theta$, a tagging $\tau$ of $R$, maps $\mathrm{st}:X\times\Lambda\times\F^R\to(\Xi\sqcup(\Theta\times\F))^\circ$, $\mathrm{op}:X\times C\times\F^R\to\mathcal R^{W_l^\Lambda}$ and $V:\F^R\times W_l^\Xi\to\mathcal R$ with $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$ and
\begin{enumerate}
\item $|R|,|\Theta|\le2^{aI}n$, $2^I|X|\le an$, $|\Lambda|,|C|\le2^{aI}$; each $\mathrm{st}(v,i,\cdot)$ and $\mathrm{op}(v,i',\cdot)$ is $(aI,2^{aI})$-coded; $\mathrm{op}(v,i',\kappa)=1$ or $\mathrm{op}(v,i',\kappa)\in\mathcal M(\Lambda)$;
\item for every $\sigma_1$-sparse $\kappa$: $\#\{(v,i):\mathrm{st}(v,i,\kappa)\ne\varnothing\}+\#\{(v,i'):\mathrm{op}(v,i',\kappa)\ne1\}\le aIn$ and $2^I\#\{(v,i):\mathrm{st}(v,i,\kappa)\in\Theta\times\F\}\le an$;
\item for all $\kappa$ and $\xi\in\Xi$ there is exactly one $(v,i)$ with $\mathrm{st}(v,i,\kappa)=\xi$; for all $\kappa$ and $\vartheta\in\Theta$, either for each $b\in\F$ there is exactly one $(v,i)$ with $\mathrm{st}(v,i,\kappa)=(\vartheta,b)$, or $\mathrm{st}(v,i,\kappa)\notin\{\vartheta\}\times\F$ for all $(v,i)$ ($\vartheta$ is \emph{unused} at $\kappa$);
\item for all $\kappa$ and $x\in W_l^\Xi$, with $(x\sqcup y)_\xi=x_\xi$, $(x\sqcup y)_{(\vartheta,b)}=y_\vartheta$,
\begin{equation}\label{it:eq:final}
 V(\kappa,x)=\sum_{y\in W_l^\Theta}\bigl[y_\vartheta=0\text{ for unused }\vartheta\bigr]\prod_{v\in X}\ \sum_{u\in W_l^\Lambda}\bigl[\forall i:\ u_i\models_{x\sqcup y}\mathrm{st}(v,i,\kappa)\bigr]\prod_{i'\in C}\mathrm{op}(v,i',\kappa)(u).
\end{equation}
\end{enumerate}
\end{definition}

Thus each equality of the selection identity is carried by one pair of prescriptions $(\vartheta,0),(\vartheta,1)$ sharing the summed word $y_\vartheta$; this is the conversion of final edges to pairs in \cite[\S40.1]{abcQ}.

\begin{definition}[Core property]\label{it:def:core}
Let $H$ be a finite abelian group, $G$ a finite set, $\mathrm{fl}:G\to\mathrm{Perm}(H)$ and $a,e,\beta,\ell\in\N$. $\mathrm{Core}(a,e;\mathrm{fl},\beta,\ell)$ means: for all table families $\mathcal V_0,\mathcal V$, all $D_0,i_0,l,s,I\in\N$ and exponent data $p=(e_p,b_p,\zeta_p,m_p)$ with
\[
 D_0>0,\quad\mathcal V_0\le\mathcal V,\quad\mathcal V_0\text{ bounded by }D_0\text{ on }[0,i_0),\quad2^l\le s,\quad I\ge1,\quad a_{\mathcal V_0}+3\le2^I,
\]
and $\mathrm{Side}^{\mathcal V}_{D_0,j,p}(l,s)$, $\mathrm{Vert}^{\mathcal V}_{D_0,j,p}(l,s;\mathrm{fl},\beta,\ell)$ for $i_0\le j<i_0+eI$, there is a base family $\mathcal M$ over words of length $2^l$, closed for $\mathcal V_0$, with
\[
 |T_{\mathcal M}|\le|\mathrm{Fac}(\mathcal V_0)|+aI,\qquad|\Lambda_\kappa|\le a_{\mathcal V_0}+a,\qquad\mathrm{base}_\kappa\text{ of size }\le s\text{ over }\mathcal V\quad(\kappa\in T_{\mathcal M}),
\]
such that the following holds. Let $T',T,y,n,\sigma_1\in\N$, $\varepsilon:G_{T'}\times G_l\to G_T$ an additive isomorphism, $U$ a finite set and $\mathfrak P=(\mathfrak F,h,i_0',Q,c,\sigma)$ a plan with
\begin{gather*}
 y\ge1,\quad|U|\le y,\quad n=(a_{\mathcal V_0}+3)^2y2^{T'},\quad(a_{\mathcal V_0}+3)^2y2^{aI}\le2^{T'},\quad2^{aI}\sigma_1\le n,\\ D_0\le D_{\mathfrak F},\quad i_0'=i_0,\quad
 \mathfrak F\text{ flat at height }h\text{ on }[i_0,i_0+eI),\\ c+Q2^{aI}n(2^l+2s+m_p+3)+s_{\mathfrak F}\le h,\quad p\text{ balanced for }(h,Q2^{aI}n,\sigma).
\end{gather*}
Then for every translated formula $f_0:(\F^{U})^{G_T}\to\mathcal R$ of size $\le y$ over $\mathcal V_0$ (Definition~\ref{od:def:size}), $\mathrm{Fin}_{\mathcal M,\mathfrak P}(eI,\sigma_1,a,I,n;\tilde f_0)$ holds, where $\tilde f_0:W_l^{U\times G_{T'}}\to\mathcal R$, $\tilde f_0(x)=f_0\bigl(g\mapsto(q\mapsto x_{(q,g_1)}(g_2))\bigr)$ with $(g_1,g_2)=\varepsilon^{-1}(g)$.
\end{definition}

\begin{theorem}[Graph of word equalities]\label{it:thm:graph}
For every $C\in\N$ there are $n,k_0\in\N$ such that for all $k\ge k_0$, all finite sets $G$, all $\mathrm{fl}:G\to\mathrm{Perm}(G_k)$ and all $\beta,\ell\in\N$ with $|G|>0$, $|G|^n\le2^k$, $\beta>0$ and $(\ell+1)|G|\le C\beta$ there are $a,e\ge1$ with $\mathrm{Core}(a,e;\mathrm{fl},\beta,\ell)$. Here $n,k_0$ are those of Theorem~\ref{it:thm:iter}.
\end{theorem}

The proof is given in \S\ref{nf:graph}; it uses Theorem~\ref{it:thm:iter}, Propositions~\ref{it:prop:base}, \ref{it:inp:init} and~\ref{it:inp:conv}. In \cite{abcQ} Theorem~\ref{it:thm:graph} is \S40.1 together with the choice of parameters in (419).

\subsection{Transfers}\label{nf:heading293}
We prove monotonicity and the composition law for transfers. We use the notation of \S\ref{nf:heading290}.

\begin{lemma}[Monotonicity]\label{it:lem:mono}
Let $\mathcal A$ be a state. (a) If $\nu$ is $(M,S)$-decoded and $M\le M'$, $S\le S'$, then $\nu$ is $(M',S')$-decoded, and so is $\phi\circ\nu$ for every map $\phi$. (b) $L_c(\mathcal A)\le L_{c'}(\mathcal A)$ and $z^{c+2}\le z^{c'+2}$ for $c\le c'$. (c) Graph data $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t,\bar X,\Phi)$ imply $\mathrm{GD}_{\mathcal A}(c',D;n_R',N',K',b'',t,\bar X',\Phi')$ whenever $c\le c'$, $n_R\le n_R'$, $N\le N'$, $K\le K'$, $b'\le b''$, $\bar X\le\bar X'$, $\Phi\le\Phi'$. (d) Graph data imply $\bar X\ge1$.
\end{lemma}
\begin{proof}
(a) Keep $I,\mu$ and replace $\mathrm{dec}$ by $\phi\circ\mathrm{dec}$. (b) $2^c\le2^{c'}$ and $z^c\le z^{c'}$ as $z\ge2$. (c) Keep $X,\pi,\Psi,Y,\varepsilon$ and all maps of Definition~\ref{it:def:graph}: every condition there is an upper bound by one of $L_c(\mathcal A)$, $z^{c+2}$, $n_R,N,K,b',\bar X,\Phi$, and these increase by (a), (b). (d) $X\ne\emptyset$ and $|X|\le\bar X$.
\end{proof}

\begin{lemma}[Identity and composition]\label{it:lem:trans}
Let $\mathsf H$ be a level hypothesis and $D,D',D''$ finite sets. (a) $D\Rightarrow D\ (\mathsf H;0,1,1)$. (b) If $D\Rightarrow D'\ (\mathsf H;e,l,w)$ and $D'\Rightarrow D''\ (\mathsf H;e',l',w')$ with $l,l'\ge0$ and $0<w\le1$, then $D\Rightarrow D''\ (\mathsf H;e+e',l'l,w'w)$.
\end{lemma}
\begin{proof}
(a) Given $c$ take $c'=c+1$, $f=0$. Since $K\le c'(K+1)$, $b'\le c'b'$, $\Phi\le\Phi+c'\bar X^2$, the claim follows from Lemma~\ref{it:lem:mono}(c).

(b) Let $c\in\N$. The first transfer gives $(a,f)$ for $c$, the second gives $(b,g)$ for $a$. Choose $m\in\N$ with $m\ge l'+l+a+1$ and $u\in\N$ with $u\ge b/w$, and put
\[
 t_\ast=(ab+b)+(a+bm)+(am+b)+u .
\]
Then $m\ge1$, $l+a\le m$, $l'\le m$, $ab+b\le t_\ast$, $a+bm\le t_\ast$, $am+b\le t_\ast$ and $b\le wt_\ast$. We show that $(c',f')=(t_\ast,g+f)$ satisfies Definition~\ref{it:def:transfer}(1) for $D\Rightarrow D''$. Let $\mathcal A$, $n_R,N,K,b',t,B,\bar X,\Phi$ satisfy~\eqref{it:eq:trhyp} with $c'=t_\ast$, $e+e'$ in place of $e$, and $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t+g+f,\bar X,\Phi)$. As $X$ is nonempty and $|X|\le\bar X$ (graph data), $\bar X\ge1$.

\emph{First step.} Since $a\le t_\ast$ and $L_a\le L_{t_\ast}$, \eqref{it:eq:trhyp} holds with $c'=a$ and $t+g$ in place of $t$ ($ab'\le t_\ast b'<2^t\le2^{t+g}$). Hence
\[
 \mathrm{GD}_{\mathcal A^{+e}}\bigl(a,D';\ n_R+aBz,\ N+aB,\ a(K+1),\ ab',\ t+g,\ w\bar X,\ l\Phi+a\bar X^2\bigr).
\]
\emph{Second step.} Apply the second transfer to $\mathcal A^{+e}$ (admissible, satisfying $\mathsf H$) with $n_R+aBz,N+aB,a(K+1),ab',t$, $mB$, $w\bar X$, $l\Phi+a\bar X^2$ in place of $n_R,N,K,b',t,B,\bar X,\Phi$. The hypotheses~\eqref{it:eq:trhyp} with $c'=b$ hold:
\begin{gather*}
 k+e+e'\le k^{\max},\qquad b(a(K+1)+1)\le(ab+b)(K+1)\le t_\ast(K+1)<z,\\ b\cdot ab'\le t_\ast b'<2^t,\qquad
 w\bar X\le\bar X\le B\le mB,\qquad l\Phi+a\bar X^2\le(l+a)B^2\le m^2B^2,\\
 n_R+aBz+b(mB)z\le n_R+t_\ast Bz\le n_b,\qquad b(mB)L_b\le t_\ast B\,L_{t_\ast}\le n_b,\qquad bz\sigma_1\le wt_\ast z\sigma_1\le w\bar X .
\end{gather*}
Hence, as $(\mathcal A^{+e})^{+e'}=\mathcal A^{+(e+e')}$,
\begin{multline*}
 \mathrm{GD}_{\mathcal A^{+(e+e')}}\bigl(b,D'';\ n_R+(a+bm)Bz,\ N+(a+bm)B,\ b(a(K+1)+1),\ bab',\\ t,\ w'w\bar X,\ l'(l\Phi+a\bar X^2)+b(w\bar X)^2\bigr).
\end{multline*}
\emph{Comparison.} $b\le t_\ast$, $(a+bm)\le t_\ast$, $b(a(K+1)+1)\le t_\ast(K+1)$, $bab'\le t_\ast b'$, and, by $l'\le m$, $w\le1$,
\[
 l'(l\Phi+a\bar X^2)+b(w\bar X)^2\le l'l\Phi+(am+b)\bar X^2\le l'l\Phi+t_\ast\bar X^2 .
\]
Lemma~\ref{it:lem:mono}(c) gives $\mathrm{GD}_{\mathcal A^{+(e+e')}}(t_\ast,D'';n_R+t_\ast Bz,N+t_\ast B,t_\ast(K+1),t_\ast b',t,w'w\bar X,l'l\Phi+t_\ast\bar X^2)$.
\end{proof}

\begin{lemma}[Graph sizes of tables and composites]\label{i2:lem:gsize}
Let $R,I,J$ be finite sets. (a) Every map $g:\F^I\to\F^J$ has graph size $\le2^{|I|}(|I|+|J|)$ (Definition~\ref{od:def:size}(4)). (b) If $\mu:\F^R\to\F^I$ has graph size $\le S$ and $g:\F^I\to\F^J$ has graph size $\le S'$, then $g\circ\mu$ has graph size $\le S+S'+|I|$.
\end{lemma}
\begin{proof}
All factors below are ternary factors $\sigma:\F^3\to\{0,1\}$; we write $\sigma(x_p,x_{p'},x_{p''})$ for the factor with $\mathrm{arg}=(p,p',p'')$.

(a) We represent $P(u,y)=[y=g(u)]$ on $\F^{I\sqcup J}$. If $I=\emptyset$, $P(y)=\prod_{j\in J}[y_j=g_j]$ with the factors $(y_j,y_j,y_j)\mapsto[y_j=g_j]$: no auxiliary digits and $|J|$ factors. Let $I=\{i_1,\dots,i_n\}$, $n\ge1$. For every $\alpha\in\F^I$ take auxiliary digits $t_{\alpha,1},\dots,t_{\alpha,n}$ and the factors
\[
 \begin{gathered}
 [t_{\alpha,1}=[u_{i_1}=\alpha_{i_1}]],\qquad[t_{\alpha,k}=t_{\alpha,k-1}[u_{i_k}=\alpha_{i_k}]]\ (2\le k\le n),\\
 1-t_{\alpha,n}+t_{\alpha,n}[y_j=g_j(\alpha)]\ (j\in J),
 \end{gathered}
\]
read on $(u_{i_1},u_{i_1},t_{\alpha,1})$, $(t_{\alpha,k-1},u_{i_k},t_{\alpha,k})$ and $(t_{\alpha,n},y_j,y_j)$. For fixed $(u,y)$ the first two kinds of factors are all $1$ exactly for $t_{\alpha,k}=[u_{i_l}=\alpha_{i_l}\ (l\le k)]$; then $t_{\alpha,n}=[u=\alpha]$ and the product of the third kind is $\prod_{\alpha}[u=\alpha\Rightarrow y=g(\alpha)]=[y=g(u)]$. Hence the sum over the auxiliary digits is $P(u,y)$, with $n2^n$ auxiliary digits and $2^n(n+|J|)$ factors.

(b) Let $(A,C)$ represent $[u=\mu(x)]$ on $\F^{R\sqcup I}$ and $(A',C')$ represent $[y=g(u)]$ on $\F^{I\sqcup J}$. Since $[y=g(\mu(x))]=\sum_{u\in\F^I}[u=\mu(x)][y=g(u)]$,
\[
 [y=g(\mu(x))]=\sum_{u\in\F^I}\ \sum_{v\in\F^A}\ \sum_{v'\in\F^{A'}}\ \prod_{c\in C}f_c\bigl((x\sqcup u\sqcup v)\circ\mathrm{arg}_c\bigr)\prod_{c'\in C'}f_{c'}\bigl((u\sqcup y\sqcup v')\circ\mathrm{arg}_{c'}\bigr),
\]
a representation with auxiliary digits $I\sqcup A\sqcup A'$ and factors $C\sqcup C'$, of plain size $\le\max(|I|+S+S',S+S')$.
\end{proof}

\begin{proposition}[Resetting the code size]\label{it:inp:dreset}
Let $z\ge2$ and $S,c,q\in\N$ with $2c+412\le q$; put $L_c=2^c(S+z^c)$. Let $R$ be finite and $\nu:\F^R\to\N$ with $\nu(\kappa)\le z$ for all $\kappa$. If $\nu$ is $(z^{c+2},L_c)$-decoded, then $\nu$ is $(z^2,L_q+1)$-decoded.
\end{proposition}
\begin{proof}
Let $\nu=\mathrm{dec}\circ\mu$ with $\mu:\F^R\to\F^I$ of graph size $\le L_c$ and $2^{|I|}\le z^{c+2}$. Let $w=\lfloor\log_2z\rfloor$ and $J=[w+1]$, so $2^w\le z<2^{w+1}$ and $2^{|J|}\le2z\le z^2$. Define $g:\F^I\to\F^J$ by $\mathrm{num}(g(u))=\mathrm{dec}(u)$ if $\mathrm{dec}(u)<2^{w+1}$ and $g(u)=0$ otherwise. Since $\nu(\kappa)\le z<2^{w+1}$, $\nu=\mathrm{num}\circ(g\circ\mu)$.

By Lemma~\ref{i2:lem:gsize}, $g\circ\mu$ has graph size $\le L_c+2^{|I|}(|I|+w+1)+|I|$. Now $|I|<2^{|I|}\le z^{c+2}$ and $w+1\le2^w\le z$, so
\[
 2^{|I|}(|I|+w+1)+|I|\le z^{c+2}(z^{c+2}+z)+z^{c+2}\le3z^{2c+4},
\]
and, by $q\ge2c+4$ and $2^c+3\le2^{c+2}\le2^q$,
\[
 L_c+3z^{2c+4}\le2^qS+(2^c+3)z^{2c+4}\le2^qS+2^qz^q=L_q\le L_q+1 .
\]
Hence $\nu$ is $(z^2,L_q+1)$-decoded.
\end{proof}

\begin{lemma}[Reset of graph data]\label{it:lem:reset}
Let $\mathcal A$ be a state, $c,q\in\N$ with $2c+412\le q$, and $K<z$. Then $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t,\bar X,\Phi)$ implies $\mathrm{GD}_{\mathcal A[L_q(\mathcal A)]}(0,D;n_R,N,K,b',t,\bar X,\Phi)$.
\end{lemma}
\begin{proof}
Put $\mathcal A'=\mathcal A[L_q(\mathcal A)]$; then $L_0(\mathcal A')=L_q(\mathcal A)+1\ge L_c(\mathcal A)$ by Lemma~\ref{it:lem:mono}(b). Keep all data. The bounds $|\Lambda|,|C|\le L_c(\mathcal A)$ and the $(L_c(\mathcal A),L_c(\mathcal A))$-decodings of $\mathrm{st},\mathrm{op}$ are bounds by $L_0(\mathcal A')$ (Lemma~\ref{it:lem:mono}(a)); $\mathcal F_{i_0+k}$, $\Xi$, $\sigma_1$, $\mathfrak P$, $f$ and all other bounds are unchanged.

Each $n(d,o,\cdot)$ is $(z^{c+2},L_c(\mathcal A))$-decoded with values $\le K<z$, hence $(z^{0+2},L_0(\mathcal A'))$-decoded by Proposition~\ref{it:inp:dreset}.
\end{proof}

\begin{proposition}[Iteration of a halving transfer]\label{it:prop:iterate}
Let $\mathsf H$ be a level hypothesis, $D$ a finite set and $D\Rightarrow D\ (\mathsf H;e,l,w)$ with $0\le l\le1/8$ and $0\le w\le1/2$. Then there are $C,f\in\N$ with $\mathrm{It}_{\mathsf H}(D;C,f,e)$.
\end{proposition}
\begin{proof}
Apply Definition~\ref{it:def:transfer}(1) with the input constant $0$ in place of $c$; it gives an output pair, denoted $(c,f)$ from now on. Put $q=2c+412$ and $C=2\cdot2^q+c(c+8)$. Then
\begin{gather}
 c+8\le q<2^q\le C,\qquad c(c+8)\le C,\qquad c(K+1)+2\le C(K+2)\quad(K\in\N),\notag\\
 L_c(\mathcal A)\le L_q(\mathcal A)\le C(S+z^C),\qquad L_q(\mathcal A)+z^C\le C(S+z^C)\quad(\text{all states }\mathcal A),\label{it:eq:C}
\end{gather}
the last two since $L_q=2^q(S+z^q)\le2^q(S+z^C)$ and $z^C\le2^q(S+z^C)$.

\emph{Claim.} For every $I\in\N$, every admissible $\mathcal A$ satisfying $\mathsf H$, all $n_R,N,K,b',s,B\in\N$ and $x\in\R$ with
\begin{gather}
 k+eI\le k^{\max},\quad C^I(K+2)\le z,\quad C^Ib'<2^s,\quad x\le B,\quad n_R+CIBz\le n_b,\notag\\
 C^{I+1}B(S+z^C)\le n_b,\quad C2^Iz\sigma_1\le x,\label{it:eq:sd}
\end{gather}
graph data $\mathrm{GD}_{\mathcal A}(0,D;n_R,N,K,b',s+fI,x,((c+8)x)^2)$ imply that there is $S'\le C^I(S+z^C)$ with
\[
 \mathrm{GD}_{\mathcal A^{+eI}[S']}\bigl(0,D;\ n_R+CIBz,\ N+CIB,\ z-1,\ C^Ib',\ s,\ x/2^I,\ ((c+8)x/2^I)^2\bigr).
\]
For $I=0$ take $S'=S$ and use $K\le z-2$ and Lemma~\ref{it:lem:mono}(c). Let the claim hold for $I$ and let~\eqref{it:eq:sd} hold for $I+1$. Note $x\ge0$. We apply the transfer $D\Rightarrow D$ to $\mathcal A$ with $s+fI$ in place of $t$, $(c+8)B$ in place of $B$, $\bar X=x$, $\Phi=((c+8)x)^2$. Its hypotheses~\eqref{it:eq:trhyp} (with $c'=c$) hold by~\eqref{it:eq:C}:
\begin{gather*}
 k+e\le k+e(I+1)\le k^{\max},\qquad c(K+1)+2\le C(K+2)\le C^{I+1}(K+2)\le z,\\ cb'\le C^{I+1}b'<2^s\le2^{s+fI},\qquad
 x\le(c+8)B,\qquad((c+8)x)^2\le((c+8)B)^2,\\ n_R+c(c+8)Bz\le n_R+C(I+1)Bz\le n_b,\\
 c(c+8)B\,L_c(\mathcal A)\le CB\cdot C(S+z^C)\le C^{I+2}B(S+z^C)\le n_b,\qquad cz\sigma_1\le C2^{I+1}z\sigma_1\le x .
\end{gather*}
Hence $\mathrm{GD}_{\mathcal A^{+e}}(c,D;n_R',N',K',b'',s+fI,wx,l((c+8)x)^2+cx^2)$ with $n_R'=n_R+c(c+8)Bz$, $N'=N+c(c+8)B$, $K'=c(K+1)$, $b''=cb'$. As $K'<z$ and $2c+412=q$, Lemma~\ref{it:lem:reset} gives the same graph data for $\mathcal A'=\mathcal A^{+e}[L_q(\mathcal A)]$ with $0$ in place of $c$. Since $wx\le x/2$ and, by $8c\le(c+8)^2$ and $l\le1/8$,
\[
 l((c+8)x)^2+cx^2\le\tfrac18(c+8)^2x^2+\tfrac18(c+8)^2x^2=\bigl((c+8)(x/2)\bigr)^2,
\]
Lemma~\ref{it:lem:mono}(c) gives $\mathrm{GD}_{\mathcal A'}(0,D;n_R',N',K',b'',s+fI,x/2,((c+8)(x/2))^2)$. The hypotheses~\eqref{it:eq:sd} for $I$, $\mathcal A'$, $n_R',K',b''$ and $x/2$ hold: $k+e+eI\le k^{\max}$; $C^I(c(K+1)+2)\le C^{I+1}(K+2)\le z$; $C^Icb'\le C^{I+1}b'<2^s$; $x/2\le B$; $n_R'+CIBz\le n_R+C(I+1)Bz\le n_b$; $C^{I+1}B(L_q(\mathcal A)+z^C)\le C^{I+2}B(S+z^C)\le n_b$; $C2^Iz\sigma_1\le x/2$.

The claim for $I$ gives $S''\le C^I(L_q(\mathcal A)+z^C)\le C^{I+1}(S+z^C)$ with graph data for $\mathcal A'^{+eI}[S'']=\mathcal A^{+e(I+1)}[S'']$ and parameters $n_R'+CIBz\le n_R+C(I+1)Bz$, $N'+CIB\le N+C(I+1)B$, $z-1$, $C^Icb'\le C^{I+1}b'$, $s$, $x/2^{I+1}$, $((c+8)x/2^{I+1})^2$; Lemma~\ref{it:lem:mono}(c) proves the claim for $I+1$.

\emph{Conclusion.} Let~\eqref{it:eq:ithyp} hold. Then~\eqref{it:eq:sd} holds with $s=t$, $x=B$, and $B^2\le((c+8)B)^2$, so Lemma~\ref{it:lem:mono}(c) and the claim give $S'\le C^I(S+z^C)$ and graph data with last parameter $((c+8)B/2^I)^2\le(CB/2^I)^2$.
\end{proof}

\subsection{The three transfers}\label{nf:heading294}
We distinguish the three transfers used in the iteration and state their hypotheses separately. We use the notation of \S\ref{wg:sss:words}.

\begin{definition}[Joining property]\label{it:def:join}
Let $H$ be a finite abelian group, $O$ a finite set, $f=(f_o)_{o\in O}$ with $f_o\in\mathrm{Perm}(H)$, and $d,\beta,L_0,\lambda\in\N$. Let $\mathrm{Tr}(f)$ be the multigraph with vertices $H$, edges $H\times O$, $\partial((u,o),0)=u$, $\partial((u,o),1)=f_o(u)$.

The \emph{joining property} $\mathrm{J}(f;d,\beta,L_0,\lambda)$ holds if there is $c\in\N$ such that for every finite $J$ and all $a,b:J\to H$ there are $r\in\N$ and $n:H\times O\to\N$ with $r\le c(|J|+1)$, $n\le c(|J|+1)$,
\[
 |O|\sum_{u,o}n(u,o)^2+d^2|H|\,\bigl(r\,|H|\,L_0\bigr)^2\le\lambda\Bigl(\sum_u\#\{j:a_j=u\}^2+\sum_u\#\{j:b_j=u\}^2\Bigr)+c,
\]
such that, with $Y=([r]\times H)\times\F\times[\beta]$, for every word class $\mathcal W$, every set $\Lambda$ and all $\ell,\ell':J\to\Lambda$ there is a map $g^\sharp:(W^{\Lambda\sqcup Y})^H\to\mathcal R$ which is $(c(|J|+1),n)$-local on $\mathrm{Tr}(f)$ and satisfies~\eqref{wg:eq:join} with $G_k$ replaced by $H$.
\end{definition}

Transfers are invariant under bijections of the target set of directions (compose $\pi$ with the bijection). For translations $f_o(u)=u+g_o$, $\mathrm{Tr}(f)=\mathrm{Tr}(g)$ of \S\ref{wg:sss:words}, and Theorem~\ref{wg:thm:local} states: \emph{for $C\in\N$, $k\le a^2$, $\beta>0$, $L_0d\le C\beta$ and the translations $g\in G_k^{[2\cdot4^a]}$ of Theorem~\ref{wg:thm:spread}, $\mathrm{J}(u\mapsto u+g_o;d,\beta,L_0,\lambda_C)$ holds with $\lambda_C=4000(1+C^2)$}, because $|O|=d_1$ and $|H|=h$, so that $d^2|H|(r|H|L_0)^2=d^2h(rhL_0)^2$ is the second term of~\eqref{wg:eq:local}.

\subsection{Lists along endpoint maps and shear structures}\label{nf:heading295}
In this paragraph, we generalize the lists of Definition~\ref{it:def:graph}(2) to arbitrary endpoint maps, record their reindexing, separate a binary factor from a shear structure (\cite[(422)]{abcQ}) and count the directions produced by one round (\cite[\S40.4]{abcQ}). These are the parts of the proofs of Propositions~\ref{it:inp:round} and~\ref{it:inp:return} below which do not involve local data.

\begin{definition}[Lists along endpoint maps; shear structures]\label{i3:def:glists}
Let $\mathcal A$ be a state, $c,n_R,N,K\in\N$, $\Psi\in\R$, and $D,\Omega,X$ finite sets.
\begin{enumerate}
\item For $\mathrm{en}:D\times\F\times\Omega\to X$, \emph{lists along $\mathrm{en}$}, $\mathrm{Lists}_{\mathcal A,c}[\mathrm{en}](n_R,N,K,\Psi)$, are the data of Definition~\ref{it:def:graph}(2) with $n:D\times\Omega\times\F^R\to\N$ in place of $n:D\times X\times\F^R\to\N$, local data $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ on the vertex set $X$ for
\begin{equation}\label{i3:eq:glists}
\begin{gathered} E(\kappa,a)=\bigl[\forall d\in D,\ \omega\in\Omega,\ j\in[z],\ j<n(d,\omega,\kappa):\\ \qquad a_{\mathrm{en}(d,0,\omega)}(\mathrm{cl}(d,0,j))=a_{\mathrm{en}(d,1,\omega)}(\mathrm{cl}(d,1,j))\bigr],\end{gathered}
\end{equation}
each $n(d,\omega,\cdot)$ $(z^{c+2},L_c(\mathcal A))$-decoded, $n\le K$, and $\sum_{d,\omega}n(d,\omega,\kappa)^2\le\Psi$ for every $\sigma_1$-sparse $\kappa$. For $\pi:D\to\mathrm{Perm}(X)$ put $\mathrm{en}_\pi(d,0,o)=o$, $\mathrm{en}_\pi(d,1,o)=\pi_d(o)$ $(\Omega=X)$; then $\mathrm{Lists}_{\mathcal A,c}[\mathrm{en}_\pi](\cdot)=\mathrm{Lists}_{\mathcal A,c}(\pi;\cdot)$.

For a finite set $P$ and $\pi:D\to\mathrm{Perm}(X)$ put $\mathrm{en}^P_\pi:(D\times P\times P)\times\F\times X\to X\times P$,
\[
 \mathrm{en}^P_\pi((d,p,q),0,o)=(o,p),\qquad\mathrm{en}^P_\pi((d,p,q),1,o)=(\pi_d(o),q).
\]
\item For $b',t\in\N$, $\pi:D\to\mathrm{Perm}(X)$ is \emph{$(b',t)$-sheared} if there are a finite set $Y$ with $|Y|\le b'$ and a bijection $\varepsilon:Y\times G_t\to X$ such that every $\pi_d$ commutes with the translations $\varepsilon(y,g)\mapsto\varepsilon(y,g+g')$ $(g'\in G_t)$ (the shear condition of Definition~\ref{it:def:graph}(3)).
\item Let $X'$ be a finite set, $F$ a finite abelian group, $\varepsilon:X'\times F\to X$ a bijection, $\pi:D\to\mathrm{Perm}(X)$, $\pi':D\to\mathrm{Perm}(X')$ and $v:D\times X'\to F$. Then $(\pi',\varepsilon,v)$ is a \emph{lifting} of $\pi$ if
\begin{equation}\label{i3:eq:lift}
 \pi_d(\varepsilon(o,u))=\varepsilon(\pi'_d(o),u+v_d(o))\quad(d\in D,\ o\in X',\ u\in F),\qquad\pi'_d(o)=o\ \Longrightarrow\ v_d(o)=0 .
\end{equation}
\end{enumerate}
\end{definition}

Thus graph data $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t,\bar X,\Phi)$ are a nonempty $X$ with $|X|\le\bar X$, a $(b',t)$-sheared $\pi:D\to\mathrm{Perm}(X)$ and $\Psi$ with $\mathrm{Lists}_{\mathcal A,c}(\pi;n_R,N,K,\Psi)$ and $|X||D|\Psi\le\Phi$. As in Lemma~\ref{it:lem:mono}(c), $\mathrm{Lists}_{\mathcal A,c}[\mathrm{en}](n_R,N,K,\Psi)$ implies $\mathrm{Lists}_{\mathcal A,c'}[\mathrm{en}](n_R',N',K',\Psi')$ for $c\le c'$, $n_R\le n_R'$, $N\le N'$, $K\le K'$, $\Psi\le\Psi'$; and $\Psi\ge0$, since $\kappa=0$ is $\sigma_1$-sparse.

\begin{lemma}[Reindexing lists]\label{i3:lem:reindex}
Let $\mathrm{Lists}_{\mathcal A,c}[\mathrm{en}](n_R,N,K,\Psi)$ hold for $\mathrm{en}:D\times\F\times\Omega\to X$.
(a) Let $e:D'\to D$ be a bijection, $\psi_d$ $(d\in D')$ permutations of $\Omega$ and $\mathrm{en}'(d,b,\omega)=\mathrm{en}(e(d),b,\psi_d(\omega))$. Then $\mathrm{Lists}_{\mathcal A,c}[\mathrm{en}'](n_R,N,K,\Psi)$.
(b) If $\Omega=X$ and $\mathrm{en}(d,b,\cdot)=\rho_{d,b}$ with $\rho_{d,b}\in\mathrm{Perm}(X)$, then $\mathrm{Lists}_{\mathcal A,c}(\pi'';n_R,N,K,\Psi)$ for $\pi''_d=\rho_{d,1}\circ\rho_{d,0}^{-1}$.
\end{lemma}
\begin{proof}
(a) Keep $R,\Lambda,\tau,V$ and the local data; put $\mathrm{cl}'(d,b,j)=\mathrm{cl}(e(d),b,j)$ and $n'(d,\omega,\kappa)=n(e(d),\psi_d(\omega),\kappa)$. As $(d,\omega)\mapsto(e(d),\psi_d(\omega))$ is a bijection $D'\times\Omega\to D\times\Omega$, the conjunction~\eqref{i3:eq:glists} for $(\mathrm{en}',\mathrm{cl}',n')$ is the conjunction for $(\mathrm{en},\mathrm{cl},n)$, so $E'=E$; each $n'(d,\omega,\cdot)$ is one of the maps $n(d_1,\omega_1,\cdot)$; $n'\le K$; and $\sum_{d,\omega}n'(d,\omega,\kappa)^2=\sum_{d,\omega}n(d,\omega,\kappa)^2$.
(b) Apply (a) with $e=\mathrm{id}$, $\psi_d=\rho_{d,0}^{-1}$: $\mathrm{en}'(d,0,o)=o$ and $\mathrm{en}'(d,1,o)=\pi''_d(o)$, i.e.\ $\mathrm{en}'=\mathrm{en}_{\pi''}$.
\end{proof}

\begin{lemma}[Sheared composites]\label{i3:lem:shearcomp}
Let $\pi:D\to\mathrm{Perm}(X')$ be $(b',t)$-sheared by $(Y,\varepsilon)$, and let $\mathcal G$ be the group generated by the $\pi_d$.
(a) Every family $(\pi''_q)_{q\in Q}$ with $\pi''_q\in\mathcal G$ is $(b',t)$-sheared by $(Y,\varepsilon)$.
(b) Let $H,Q$ be finite, $\varepsilon':X'\times H\to X$ a bijection, $\mathrm{pm}:Q\times H\to\mathrm{Perm}(X')$ with $\mathrm{pm}(q,u)\in\{\mathrm{id}\}\cup\{\pi_d:d\in D\}$, and $\mathrm{fl}':Q\to\mathrm{Perm}(H)$. Then $\pi^\natural_q(\varepsilon'(o,u))=\varepsilon'(\mathrm{pm}(q,u)(o),\mathrm{fl}'_q(u))$ defines a $(|H|b',t)$-sheared family $\pi^\natural:Q\to\mathrm{Perm}(X)$.
\end{lemma}
\begin{proof}
(a) The permutations of $X'$ commuting with all translations form a subgroup, which contains every $\pi_d$, hence $\mathcal G$.
(b) $\pi^\natural_q$ is a permutation (with inverse $\varepsilon'(o',u')\mapsto\varepsilon'(\mathrm{pm}(q,u)^{-1}(o'),u)$, $u=\mathrm{fl}_q'^{-1}(u')$). Put $Y^\natural=H\times Y$, $\varepsilon^\natural((u,y),g)=\varepsilon'(\varepsilon(y,g),u)$, a bijection $Y^\natural\times G_t\to X$ with $|Y^\natural|\le|H|b'$.

By the remark after Definition~\ref{it:def:graph} and (a), $\mathrm{pm}(q,u)(\varepsilon(y,g))=\varepsilon(\sigma_{q,u}(y),g+\delta_{q,u}(y))$ for some $\sigma_{q,u}:Y\to Y$, $\delta_{q,u}:Y\to G_t$. Hence
\[
 \pi^\natural_q\bigl(\varepsilon^\natural((u,y),g)\bigr)=\varepsilon^\natural\bigl((\mathrm{fl}'_q(u),\sigma_{q,u}(y)),\ g+\delta_{q,u}(y)\bigr),
\]
which commutes with $g\mapsto g+g'$.
\end{proof}

\begin{lemma}[Separating a binary factor]\label{i3:lem:sep}
Let $D,X$ be finite, $X\ne\emptyset$, $s,r,b'\in\N$, $F$ an $\F_2$-vector space of dimension $r$, and $\pi:D\to\mathrm{Perm}(X)$ $(b',s+r)$-sheared with $|D|\,b'<2^s$. Then there are a nonempty finite set $X'$, a $(b',s)$-sheared $\pi':D\to\mathrm{Perm}(X')$, a bijection $\varepsilon':X'\times F\to X$ and $v:D\times X'\to F$ such that $(\pi',\varepsilon',v)$ is a lifting of $\pi$.
\end{lemma}
\begin{proof}
Let $(Y,\varepsilon)$ shear $\pi$, $|Y|\le b'$. By the remark after Definition~\ref{it:def:graph}, $\pi_d(\varepsilon(y,g))=\varepsilon(\sigma_d(y),g+\delta_d(y))$ with $\sigma_d:Y\to Y$, $\delta_d:Y\to G_{s+r}$. Each $\sigma_d$ is injective: $\sigma_d(y)=\sigma_d(y')$ gives
\[
 \pi_d(\varepsilon(y,0))=\varepsilon(\sigma_d(y),\delta_d(y))=\pi_d(\varepsilon(y',\delta_d(y)+\delta_d(y'))),
\]
so $y=y'$. Fix an $\F_2$-linear bijection $\theta:G_{s+r}\to G_s\times F$ and write $\theta(\delta_d(y))=(b_{d,y},b'_{d,y})$.

\emph{Choice of a linear map.} There are $2^{sr}$ linear maps $\phi:F\to G_s$; for fixed $(d,y)$ with $b'_{d,y}\ne0$, extending $b'_{d,y}$ to a basis shows that exactly $2^{s(r-1)}$ of them satisfy $\phi(b'_{d,y})=b_{d,y}$. As $\#(D\times Y)\le|D|b'<2^s$, fewer than $2^s\cdot2^{s(r-1)}=2^{sr}$ maps satisfy one of these equations ($r\ge1$; for $r=0$ all $b'_{d,y}=0$). Fix $\phi$ with
\[
 b'_{d,y}\ne0\ \Longrightarrow\ \phi(b'_{d,y})\ne b_{d,y}\qquad(d\in D,\ y\in Y).
\]
\emph{The lifting.} Put $X'=Y\times G_s\ne\emptyset$ and $\varepsilon'((y,g),u)=\varepsilon(y,\theta^{-1}(g+\phi(u),u))$, a bijection $X'\times F\to X$. By linearity of $\theta^{-1}$ and $\phi$ (all groups have exponent $2$),
\[
 \pi_d(\varepsilon'((y,g),u))=\varepsilon\bigl(\sigma_d(y),\theta^{-1}(g+\phi(u)+b_{d,y},\,u+b'_{d,y})\bigr)=\varepsilon'\bigl((\sigma_d(y),\,g+b_{d,y}+\phi(b'_{d,y})),\ u+b'_{d,y}\bigr).
\]
Hence~\eqref{i3:eq:lift} holds with $\pi'_d(y,g)=(\sigma_d(y),g+b_{d,y}+\phi(b'_{d,y}))$, a permutation of $X'$, and $v_d(y,g)=b'_{d,y}$. If $\pi'_d(y,g)=(y,g)$ then $b_{d,y}=\phi(b'_{d,y})$, hence $b'_{d,y}=0$. Each $\pi'_d$ commutes with the translations of $G_s$ on $X'=Y\times G_s$, so $\pi'$ is $(b',s)$-sheared by $(Y,\mathrm{id})$.
\end{proof}

\begin{definition}[Positions and kinds of one round]\label{i3:def:kinds}
Let $D,U$ be finite sets. Put $P=P(D,U)=(\F\times D\times D)\sqcup U$ (the \emph{positions}), $D_2=D\times D\times D\times U$ and
\begin{gather*}
 D_1=\{(d,p,q)\in D\times P\times P:\ \neg\,(p\in\F\times D\times D\ \text{and}\ q\in U)\},\\ D^\star=D^\star(D,U)=(D_1\times[640])\sqcup(D_2\times[1279]).
\end{gather*}
For $\pi:D\to\mathrm{Perm}(X)$ put $\pi_{(s,a,b)}^P=\pi_a$ $((s,a,b)\in\F\times D\times D)$, $\pi_u^P=\mathrm{id}$ $(u\in U)$, and define $\rho:(D_1\sqcup D_2)\times\F\to\mathrm{Perm}(X)$ and $\pi^\star:D^\star\to\mathrm{Perm}(X)$ by
\[
 \rho_{(d,p,q),0}=\pi^P_p,\quad\rho_{(d,p,q),1}=\pi^P_q\circ\pi_d,\quad\rho_{(a,b,c,u),0}=\pi_a,\quad\rho_{(a,b,c,u),1}=\pi_b,\qquad\pi^\star_{(\varkappa,i)}=\rho_{\varkappa,1}\circ\rho_{\varkappa,0}^{-1}.
\]
Let $\mathrm{en}^\star_\pi((\varkappa,i),b,o)=\rho_{\varkappa,b}(o)$ on $D^\star\times\F\times X$.
\end{definition}

The kinds $(d,p,q)$ with $p\in\F\times D\times D$, $q\in U$ are the \emph{paired} kinds of \cite[\S40.4]{abcQ}: they are $(b,(0,a,c),u)$ and $(a,(1,b,c),u)$ for $(a,b,c,u)\in D_2$, so there are $2|D_2|$ of them, and $|D_1|=|D|\,|P|^2-2|D_2|$.

\begin{lemma}[Counting directions]\label{i3:lem:count}
Let $D\ne\emptyset$ be finite and $\delta=40960^{-1}$. There are $a,\sigma\in\N$ such that $U=[\sigma]$ and $P=P(D,U)$ satisfy $|P|=2^a$, $4|D|^2<|P|\le8|D|^2$ and $|P|\le2\sigma$. For these,
\[
 |D^\star|>0,\qquad40960\,|D^\star|\le(40960\,|D|)^5,\qquad|D^\star|\le(1-4\delta)\,640\,|D|\,|P|^2 .
\]
\end{lemma}
\begin{proof}
Let $a$ be minimal with $2^a>4|D|^2$; then $2^a\le8|D|^2$. Put $\sigma=2^a-2|D|^2$; then $|P|=2|D|^2+\sigma=2^a$ and $2\sigma=2^{a+1}-4|D|^2>2^a$. Now
\[
 |D^\star|=640|D_1|+1279|D_2|=640|D||P|^2-|D_2|,
\]
and $|D_2|=|D|^3\sigma>0$. Since $|D_1|\ge0$, $|D_2|\le640|D||P|^2-|D_2|=|D^\star|$; so $|D^\star|>0$, and
\[
 40960|D^\star|\le40960\cdot640\,|D|(8|D|^2)^2=40960^2|D|^5\le(40960|D|)^5 .
\]
Finally $|D||P|^2\le|D|\cdot8|D|^2\cdot2\sigma=16|D_2|$, so
\[
 \begin{gathered}
 |D^\star|\le640|D||P|^2-\tfrac1{16}|D||P|^2=(1-\tfrac{1}{10240})640|D||P|^2,\\
 \tfrac1{10240}=4\delta.
 \end{gathered}
\]
\end{proof}

\subsection{Merging, the four-cycle operation and the port}\label{nf:heading296}
In this paragraph, we state the three operations on lists of \cite[\S\S40.3, 40.4, 40.6]{abcQ} which use local data, and we prove Propositions~\ref{it:inp:round} and~\ref{it:inp:return} from them, Lemmas~\ref{i3:lem:reindex}--\ref{i3:lem:count} and the joining property (Definition~\ref{it:def:join}).

\begin{proposition}[Merging lists on a binary factor]\label{i3:inp:merge}
Let $D,C$ be finite sets with $2|D|<|C|$, $L$ a finite abelian group, $P$ a finite set with $|P|=|L|$, $c\in\N$ and $\delta>0$. There is $c'\in\N$ such that for every state $\mathcal A$, all finite sets $X$ and $X'\ne\emptyset$, every $\pi:D\to\mathrm{Perm}(X)$ with a lifting $(\pi',\varepsilon,v)$, $\varepsilon:X'\times L^C\to X$, all $n_R,N,K,B\in\N$ and $\Psi\in\R$ with
\[
 \mathrm{Lists}_{\mathcal A,c}(\pi;n_R,N,K,\Psi),\qquad c'(K+1)<z,\qquad|X|\,|D|\,\Psi\le B^2,
\]
there is $\Psi'\in\R$ with $\mathrm{Lists}_{\mathcal A,c'}[\mathrm{en}^P_{\pi'}](n_R,\,N+6B,\,c'(K+1),\,\Psi')$ and
\[
 |X'|\,|P|^2\,\Psi'\le(1+\delta)\,|X|\,\Psi+c'|X'|^2 .
\]
\end{proposition}

The proof is given in the paragraph on rewriting local data below (Lemmas~\ref{i4:lem:code}--\ref{i4:lem:color}); in \cite{abcQ} it is \S40.3: $X'$ is colored with $|C|$ colors so that $o\ne\pi'_d(o)$ have different colors, $(o,u)$ is sent to the position $u_{\chi(o)}$ of $o$ (through a bijection $L\to P$), and the lists of each kind are concatenated and redistributed with a loss $1+\delta$.

\begin{proposition}[The four-cycle operation]\label{i3:inp:star}
Let $D,U$ be finite sets, $P=P(D,U)$, $c\in\N$ and $\delta>0$. There is $c'\in\N$ such that for every admissible state $\mathcal A$ with $k<k^{\max}$ and $\mathrm{Side}_{\mathcal F}(p,i_0+k)$, every finite set $X$, every $\pi:D\to\mathrm{Perm}(X)$, all $n_R,N,K,B\in\N$ and $\Psi\in\R$ with
\[
 \begin{gathered}
 \mathrm{Lists}_{\mathcal A,c}[\mathrm{en}^P_\pi](n_R,N,K,\Psi),\quad c'(K+1)<z,\quad|X|\,|D|\,|P|^2\,\Psi\le B^2,\\
 n_R\le n_b,\quad c'|X|\,L_{c'}(\mathcal A)\le n_b,
 \end{gathered}
\]
one has
\[
 \mathrm{Lists}_{\mathcal A^{+1},c'}[\mathrm{en}^\star_\pi]\Bigl(n_R+c'|X|z,\ N+c'(B+|X|),\ c'(K+1),\ (1+\delta)\frac{\Psi}{640}+c'|X|+c'z\sigma_1\Bigr).
\]
\end{proposition}

The proof is given in the paragraph on selection at the next level below (Lemmas~\ref{i5:lem:level}--\ref{i5:lem:quad}, Proposition~\ref{i5:inp:cells}, Lemma~\ref{i4:lem:norm}); in \cite{abcQ} it is \S40.4: the lists of the paired kinds $(b,(0,a,c),u)$, $(a,(1,b,c),u)$ are cut into groups of four equalities, the side functions of $\mathrm{Side}_{\mathcal F}(p,i_0+k)$ are applied to these groups at the new level $i_0+k$ through the selection identity, and one of two placements is chosen at each vertex; the inequality $4(A+B+C+D)^2\le\frac{17}2(A^2+B^2+16C^2+16D^2)$ and the splitting of the unpaired and paired kinds into $640$ and $1279$ copies give the factor $(1+\delta)/640$.

\begin{proposition}[Port to a fixed set of directions]\label{i3:inp:port}
Let $H$ be a finite abelian group, $G_1,G$ nonempty finite sets, $f=(f_o)_{o\in G_1}$ with $f_o\in\mathrm{Perm}(H)$, $\mathrm{fl}:G\to\mathrm{Perm}(H)$, $\beta,\ell,\lambda\in\N$, $D$ a finite set with an injection $D\times\F\hookrightarrow H$, $\mathrm J(f;|G|,\beta,\ell+1,\lambda)$, and $c\in\N$.

There is $c'\in\N$ such that for every admissible state $\mathcal A$ with $k<k^{\max}$ and $\mathrm{Vert}_{\mathcal F}(p,i_0+k;\mathrm{fl},\beta,\ell)$, all finite sets $X,X'$, every $\pi:D\to\mathrm{Perm}(X)$ with a lifting $(\pi',\varepsilon,v)$, $\varepsilon:X'\times H\to X$, all $n_R,N,K,B\in\N$ and $\Psi\in\R$ with
\[
 \mathrm{Lists}_{\mathcal A,c}(\pi;n_R,N,K,\Psi),\quad c'(K+1)<z,\quad|X|\,|D|\,\Psi\le B^2,\quad n_R\le n_b,\quad c'(B+|X|)\,L_{c'}(\mathcal A)\le n_b,
\]
there are $\mathrm{pm}:\mathrm{Dir}(G_1,G)\times H\to\mathrm{Perm}(X')$ with $\mathrm{pm}(\varkappa,u)\in\{\mathrm{id}\}\cup\{\pi'_d:d\in D\}$, $\mathrm{fl}':\mathrm{Dir}(G_1,G)\to\mathrm{Perm}(H)$ and $\Psi'\in\R$ such that, for $\pi^\natural_\varkappa(\varepsilon(o,u))=\varepsilon(\mathrm{pm}(\varkappa,u)(o),\mathrm{fl}'_\varkappa(u))$,
\begin{gather*}
 \mathrm{Lists}_{\mathcal A^{+1},c'}\bigl(\pi^\natural;\ n_R+c'|X|z,\ N+c'(B+|X|+\sigma_1),\ c'(K+1),\ \Psi'\bigr),\\ |G_1|\,|G|\,\Psi'\le(16\lambda+2)|H|\Psi+c'|X|+c'z\sigma_1 .
\end{gather*}
\end{proposition}

The proof is given in the paragraph on counts and forms with a condition below (Lemmas~\ref{i6:lem:count}--\ref{i6:lem:finish}); in \cite{abcQ} it is \S40.6: each list of a direction $d$ is carried along the $H$-fibres to the two points of $H$ given by the injection $D\times\F\hookrightarrow H$, the equalities are joined by the joining property along $\mathrm{Tr}(f)$, and the vertex functions of $\mathrm{Vert}_{\mathcal F}$ at the new level $i_0+k$ realize the translation conditions of~\eqref{wg:eq:join}.

\begin{proposition}[One round: merging and the four-cycle operation]\label{it:inp:round}
Let $\mathsf H$ be a level hypothesis such that $\mathsf H(\mathcal F,p,j)$ implies $\mathrm{Side}_{\mathcal F}(p,j)$, and let $D$ be a nonempty finite set. There is a nonempty finite set $D'$ with
\[
 40960\,|D'|\le(40960\,|D|)^5\qquad\text{and}\qquad D\Rightarrow D'\ \bigl(\mathsf H;\ 1,\ 1-40960^{-1},\ 1/2\bigr).
\]
\end{proposition}
\begin{proof}
Let $\delta=40960^{-1}$, take $a,\sigma,U,P$ as in Lemma~\ref{i3:lem:count} and $D'=D^\star(D,U)$; then $D'\ne\emptyset$ and $40960|D'|\le(40960|D|)^5$. Let $L=G_a$, so $|L|=|P|$, and $C=[2|D|+1]$; $L^C$ is an $\F_2$-vector space of dimension $r=a(2|D|+1)$, and $|L^C|\ge|L|\ge2$.

\emph{Constants.} Let $c\in\N$. Proposition~\ref{i3:inp:merge} (for $D,C,L,P,c,\delta$) gives $c_1$; Proposition~\ref{i3:inp:star} (for $D,U,c_1,\delta$) gives $c_2$. Put $u=|D|c_1$ and
\[
 c_\star=c_1+(c_1c_2+c_2)+(|D|+1)+(u+2|D'|c_2)+(6+c_2(u+3)),\qquad f=r .
\]
We verify Definition~\ref{it:def:transfer}(1) with $(c',f)=(c_\star,r)$, $e=1$, $l=1-\delta$, $w=1/2$. Let $\mathcal A$ be admissible satisfying $\mathsf H$, let $n_R,N,K,b',t,B,\bar X,\Phi$ satisfy~\eqref{it:eq:trhyp} with $c'=c_\star$, $e=1$, and let $X,\pi,\Psi$ be graph data $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t+r,\bar X,\Phi)$; so $\pi$ is $(b',t+r)$-sheared, $\mathrm{Lists}_{\mathcal A,c}(\pi;n_R,N,K,\Psi)$, $|X|\le\bar X\le B$, $|X||D|\Psi\le\Phi\le B^2$, and $\Psi,\Phi\ge0$.

\emph{Separation.} $|D|b'\le c_\star b'<2^t$. Lemma~\ref{i3:lem:sep} (with $s=t$, $F=L^C$) gives a nonempty $X'$, a $(b',t)$-sheared $\pi'$ and a lifting $(\pi',\varepsilon,v)$ of $\pi$, $\varepsilon:X'\times L^C\to X$. Then $2|X'|\le|L^C||X'|=|X|\le\bar X$, so $|X'|\le\bar X/2\le B$.

\emph{Merging.} $c_1(K+1)\le c_\star(K+1)<z$ and $|X||D|\Psi\le B^2$, so Proposition~\ref{i3:inp:merge} gives $\Psi_1$ with $\mathrm{Lists}_{\mathcal A,c_1}[\mathrm{en}^P_{\pi'}](n_R,N+6B,c_1(K+1),\Psi_1)$ and $|X'||P|^2\Psi_1\le(1+\delta)|X|\Psi+c_1|X'|^2$. Multiplying by $|D|$ and using $|X||D|\Psi\le\Phi$, $|X'|\le\bar X$,
\begin{equation}\label{i3:eq:r1}
 |X'|\,|D|\,|P|^2\,\Psi_1\le(1+\delta)\Phi+u\bar X^2\le(1+\delta)B^2+uB^2\le\bigl((u+2)B\bigr)^2 .
\end{equation}
\emph{The four-cycle operation.} Apply Proposition~\ref{i3:inp:star} to $\mathcal A$, $X'$, $\pi'$, $n_R$, $N+6B$, $K_1=c_1(K+1)$, $B_1=(u+2)B$ and $\Psi_1$. Its hypotheses hold: $\mathcal A$ is admissible; $k<k+1\le k^{\max}$; $\mathrm{Side}_{\mathcal F}(p,i_0+k)$ by $\mathsf H(\mathcal F,p,i_0+k)$, as $i_0\le i_0+k<i_0+k^{\max}$; $c_2(K_1+1)\le(c_1c_2+c_2)(K+1)\le c_\star(K+1)<z$; \eqref{i3:eq:r1}; $n_R\le n_R+c_\star Bz\le n_b$; and
\[
 c_2|X'|L_{c_2}(\mathcal A)\le c_\star B\,L_{c_\star}(\mathcal A)\le n_b.
\]
Hence, with $\Psi_2=(1+\delta)\Psi_1/640+c_2|X'|+c_2z\sigma_1$,
\[
 \mathrm{Lists}_{\mathcal A^{+1},c_2}[\mathrm{en}^\star_{\pi'}]\bigl(n_R+c_2|X'|z,\ N+6B+c_2(B_1+|X'|),\ c_2(K_1+1),\ \Psi_2\bigr).
\]
By Lemma~\ref{i3:lem:reindex}(b) the same holds for $\mathrm{Lists}_{\mathcal A^{+1},c_2}(\pi'^\star;\cdot)$, $\pi'^\star:D'\to\mathrm{Perm}(X')$ of Definition~\ref{i3:def:kinds}. Since $c_2\le c_\star$, $|X'|\le B$, $n_R+c_2|X'|z\le n_R+c_\star Bz$, $N+6B+c_2((u+2)B+|X'|)\le N+(6+c_2(u+3))B\le N+c_\star B$ and $c_2(K_1+1)\le c_\star(K+1)$, monotonicity gives
\[
 \mathrm{Lists}_{\mathcal A^{+1},c_\star}\bigl(\pi'^\star;\ n_R+c_\star Bz,\ N+c_\star B,\ c_\star(K+1),\ \Psi_2\bigr).
\]
\emph{Graph data.} Every $\pi'^\star_{\varkappa}$ lies in the group generated by the $\pi'_d$, so $\pi'^\star$ is $(b',t)$-sheared by Lemma~\ref{i3:lem:shearcomp}(a), and $b'\le c_\star b'$; $X'\ne\emptyset$ and $|X'|\le\frac12\bar X$. It remains to show $|X'||D'|\Psi_2\le(1-\delta)\Phi+c_\star\bar X^2$. Put $y=z\sigma_1$; then $0\le y\le c_\star z\sigma_1\le\bar X$.

By Lemma~\ref{i3:lem:count}, \eqref{i3:eq:r1}, $(1-4\delta)(1+\delta)\le1$ and $(1-4\delta)(1+\delta)^2=1-2\delta-7\delta^2-4\delta^3\le1-\delta$,
\begin{align*}
 |X'||D'|(1+\delta)\frac{\Psi_1}{640}&\le(1-4\delta)(1+\delta)\,|X'||D||P|^2\Psi_1\\&\le(1-4\delta)(1+\delta)\bigl((1+\delta)\Phi+u\bar X^2\bigr)\le(1-\delta)\Phi+u\bar X^2,\\
 |X'||D'|\bigl(c_2|X'|+c_2y\bigr)&\le2|D'|c_2\,\bar X^2 .
\end{align*}
Since $u+2|D'|c_2\le c_\star$, the sum gives $|X'||D'|\Psi_2\le(1-\delta)\Phi+c_\star\bar X^2$. Hence $\mathrm{GD}_{\mathcal A^{+1}}(c_\star,D';n_R+c_\star Bz,N+c_\star B,c_\star(K+1),c_\star b',t,\frac12\bar X,(1-\delta)\Phi+c_\star\bar X^2)$.
\end{proof}

\begin{proposition}[Splitting directions]\label{it:inp:split}
Let $\mathsf H$ be a level hypothesis, $D$ a finite set and $r\ge1$. Then $D\Rightarrow D\times[r]\ (\mathsf H;0,2,1)$.
\end{proposition}
\begin{proof}
Let $c\in\N$; put $c'=c+1+r^2|D|^2$ and $f=0$. Let $\mathcal A$, $n_R,N,K,b',t,B,\bar X,\Phi$ satisfy~\eqref{it:eq:trhyp} and let $X,\pi,\Psi$, $(Y,\varepsilon)$ and the lists $R,\Lambda,\tau,\mathrm{cl},n,V$ (with local data for $E$ of~\eqref{it:eq:lists}) be graph data $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t,\bar X,\Phi)$. Then $K<z$, as $c'(K+1)<z$ and $c'\ge1$. Put $D'=D\times[r]$, $\pi_{(d,i)}=\pi_d$, and for $m\in\N$, $i<r$,
\[
 \nu_i(m)=\#\{j<m:\ j\equiv i\ (\mathrm{mod}\ r)\},\qquad n'((d,i),o,\kappa)=\nu_i(n(d,o,\kappa)),
\]
\[
 \mathrm{cl}'((d,i),b,j')=\mathrm{cl}(d,b,i+rj')\quad(i+rj'<z),\qquad\mathrm{cl}'((d,i),b,j')=\mathrm{cl}(d,b,0)\quad(i+rj'\ge z).
\]
\emph{The equalities are unchanged.} For $m\le K<z$ and $i<r$, $\{j':j'<\nu_i(m)\}=\{j':i+rj'<m\}$, and $(i,j')\mapsto i+rj'$ is a bijection $\{(i,j'):i<r,\ i+rj'<m\}\to[m]$. Hence, with $m=n(d,o,\kappa)$, the equalities $a_o(\mathrm{cl}'((d,i),0,j'))=a_{\pi_{(d,i)}(o)}(\mathrm{cl}'((d,i),1,j'))$ $(i<r,\ j'<n'((d,i),o,\kappa))$ are exactly the equalities $a_o(\mathrm{cl}(d,0,j))=a_{\pi_d(o)}(\mathrm{cl}(d,1,j))$ $(j<n(d,o,\kappa))$, so $E'=E$ for the function $E'$ of~\eqref{it:eq:lists} built from $(D',\pi',n',\mathrm{cl}')$.

\emph{The new lists.} Keep $X,R,\Lambda,\tau,V$ and the local data. By $E'=E$ and Lemma~\ref{it:lem:mono}(a),(b), $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$, $|R|\le n_R\le n_R+c'Bz$ and $\mathrm{Loc}_{\mathcal A,c',N+c'B}(V;E')$ hold; $n'((d,i),o,\cdot)=\nu_i\circ n(d,o,\cdot)$ is $(z^{c+2},L_c(\mathcal A))$-decoded, hence $(z^{c'+2},L_{c'}(\mathcal A))$-decoded; $n'\le n\le K\le c'(K+1)$.

For $m\in\N$, $\nu_i(m)\le\lceil m/r\rceil\le m/r+1$ and $\sum_{i<r}\nu_i(m)=m$, so, by $m\le m^2/r+r$,
\[
 \sum_{i<r}\nu_i(m)^2\le\Bigl(\frac mr+1\Bigr)m\le\frac{2m^2}r+r .
\]
For $\sigma_1$-sparse $\kappa$ this gives $\sum_{(d,i),o}n'((d,i),o,\kappa)^2\le\Psi'$ with $\Psi'=2\Psi/r+r|D||X|$.

\emph{Graph data.} $X\ne\emptyset$, $|X|\le\bar X=1\cdot\bar X$; $(Y,\varepsilon)$ is a shear structure for $\pi'$ with $|Y|\le b'\le c'b'$ and $t+f=t$; and, by $|X||D|\Psi\le\Phi$, $|X|\le\bar X$ and $r^2|D|^2\le c'$,
\[
 |X|\,|D'|\,\Psi'=2|X||D|\Psi+r^2|D|^2|X|^2\le2\Phi+c'\bar X^2 .
\]
Hence $\mathrm{GD}_{\mathcal A^{+0}}(c',D';n_R+c'Bz,N+c'B,c'(K+1),c'b',t,\bar X,2\Phi+c'\bar X^2)$.
\end{proof}

\begin{proposition}[Return to a fixed set of directions]\label{it:inp:return}
Let $\mathsf H$ be a level hypothesis, $D,G_1,G$ finite sets with $G_1,G\ne\emptyset$, $k,\lambda,\beta,\ell\in\N$, $\mathrm{fl}:G\to\mathrm{Perm}(G_k)$ and $f=(f_o)_{o\in G_1}$, $f_o\in\mathrm{Perm}(G_k)$, such that $\mathsf H(\mathcal F,p,j)$ implies $\mathrm{Vert}_{\mathcal F}(p,j;\mathrm{fl},\beta,\ell)$, $2^k\le4|D|$, there is an injection $D\times\F\hookrightarrow G_k$, and $\mathrm J(f;|G|,\beta,\ell+1,\lambda)$ holds. Then
\[
 D\Rightarrow\mathrm{Dir}(G_1,G)\ \bigl(\mathsf H;\ 1,\ 192\lambda+24,\ 1\bigr).
\]
\end{proposition}
\begin{proof}
Let $c\in\N$ and let $c_1$ be given by Proposition~\ref{i3:inp:port} for $H=G_k$, $G_1,G,f,\mathrm{fl},\beta,\ell,\lambda,D$, the injection and $c$. Put $c_\star=6c_1+4|D|+1$. We verify Definition~\ref{it:def:transfer}(1) with $c'=c_\star$, $k$ in place of $f$, $e=1$, $l=192\lambda+24$, $w=1$.

Let $\mathcal A$ be admissible satisfying $\mathsf H$, let $n_R,N,K,b',t,B,\bar X,\Phi$ satisfy~\eqref{it:eq:trhyp} with $c'=c_\star$, $e=1$, and let $X,\pi,\Psi$ be graph data $\mathrm{GD}_{\mathcal A}(c,D;n_R,N,K,b',t+k,\bar X,\Phi)$.

Then $|X|\le\bar X\le B$, $|X||D|\Psi\le\Phi\le B^2$, $\Psi\ge0$, and $y=z\sigma_1$ satisfies $0\le y\le c_\star z\sigma_1\le\bar X\le B$, so $\sigma_1\le y\le B$.

\emph{Separation.} $|D|b'\le c_\star b'<2^t$, so Lemma~\ref{i3:lem:sep} (with $s=t$, $F=G_k$, $r=k$) gives $X'$, a $(b',t)$-sheared $\pi'$ and a lifting $(\pi',\varepsilon,v)$ of $\pi$ with $\varepsilon:X'\times G_k\to X$.

\emph{Port.} In this step, $k$ in $k<k+1\le k^{\max}$ and in $i_0+k$ is the level counter of the state $\mathcal A$ (Definition~\ref{it:def:state}); elsewhere in this proof $k$ is the exponent of $G_k$. The hypotheses of Proposition~\ref{i3:inp:port} hold: $k<k+1\le k^{\max}$; $\mathrm{Vert}_{\mathcal F}(p,i_0+k;\mathrm{fl},\beta,\ell)$ by $\mathsf H(\mathcal F,p,i_0+k)$; $c_1(K+1)\le c_\star(K+1)<z$; $|X||D|\Psi\le B^2$; $n_R\le n_b$; and
\[
 c_1(B+|X|)L_{c_1}(\mathcal A)\le2c_1B\,L_{c_\star}(\mathcal A)\le c_\star B\,L_{c_\star}(\mathcal A)\le n_b.
\]
It gives $\mathrm{pm},\mathrm{fl}',\Psi'$ with
\begin{gather*}
 \mathrm{Lists}_{\mathcal A^{+1},c_1}\bigl(\pi^\natural;\ n_R+c_1|X|z,\ N+c_1(B+|X|+\sigma_1),\ c_1(K+1),\ \Psi'\bigr),\\ |G_1||G|\Psi'\le(16\lambda+2)2^k\Psi+c_1|X|+c_1y .
\end{gather*}
As $c_1(B+|X|+\sigma_1)\le3c_1B\le c_\star B$, $c_1|X|z\le c_\star Bz$ and $c_1(K+1)\le c_\star(K+1)$, monotonicity gives $\mathrm{Lists}_{\mathcal A^{+1},c_\star}(\pi^\natural;n_R+c_\star Bz,N+c_\star B,c_\star(K+1),\Psi')$.

\emph{Graph data.} By Lemma~\ref{i3:lem:shearcomp}(b), $\pi^\natural$ is $(2^kb',t)$-sheared, and $2^kb'\le4|D|b'\le c_\star b'$. $X\ne\emptyset$ and $|X|\le1\cdot\bar X$. Finally, by $|\mathrm{Dir}(G_1,G)|=3|G_1||G|$, $2^k\le4|D|$ and $6c_1\le c_\star$,
\begin{align*}
 |X|\cdot3|G_1||G|\,\Psi'&\le3|X|\bigl((16\lambda+2)4|D|\Psi+c_1\bar X+c_1\bar X\bigr)\\&=(192\lambda+24)|X||D|\Psi+6c_1|X|\bar X\le(192\lambda+24)\Phi+c_\star\bar X^2 .
\end{align*}
Hence $\mathrm{GD}_{\mathcal A^{+1}}(c_\star,\mathrm{Dir}(G_1,G);n_R+c_\star Bz,N+c_\star B,c_\star(K+1),c_\star b',t,\bar X,(192\lambda+24)\Phi+c_\star\bar X^2)$.
\end{proof}

\subsection{Rewriting local data and the proof of Proposition~\ref{i3:inp:merge}}\label{nf:heading297}
In this paragraph, we prove Proposition~\ref{i3:inp:merge}. We first record the calculus of decoded maps (Lemma~\ref{i4:lem:code}), write local maps (Definition~\ref{wg:def:loc}) through auxiliary words copied to both ends of each edge (Lemma~\ref{i4:lem:edge}), replace a product of local maps in local data by such edge equalities (Lemma~\ref{i4:lem:rewrite}), move local data along a placement of vertices (Lemma~\ref{i4:lem:transport}) and redistribute lists among parallel copies of a direction (Lemma~\ref{i4:lem:norm}), and color a finite set so that the permutations $\pi'_d$ move no point to a point of its color (Lemma~\ref{i4:lem:color}).

Throughout, $\mathcal A$ is a state as in Definition~\ref{it:def:state}, $L_c=L_c(\mathcal A)$, $W$ is the word set of $\mathcal F$, and local maps refer to the word class $\mathcal W_{\mathcal A}=(W,\mathcal F_{i_0+k})$ (Definition~\ref{it:def:family}(1)). Local data $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ are monotone in $c$ and $N$, as in Lemma~\ref{it:lem:mono}(c).

\begin{lemma}[Decoded maps]\label{i4:lem:code}
Let $R$ be a finite set and $c,c'\in\N$.
\begin{enumerate}
\item $L_c\le L_{c'}$ for $c\le c'$; $z^c\le L_c$; $nL_c\le L_{n+c}$ $(n\in\N)$; $a\le L_c$, $b\le L_{c'}$ imply $a+b\le L_{2+c+c'}$.
\item Constant maps are $(1,0)$-decoded, hence $(z^{c+2},L_c)$-decoded. A $(z^{c+2},L_c)$-decoded map is $(L_{c+2},L_{c+2})$-decoded.
\item If $\nu$ is $(M,S)$-decoded and $\nu'$ is $(M',S')$-decoded, then $\kappa\mapsto(\nu(\kappa),\nu'(\kappa))$ is $(MM',S+S')$-decoded. If $\nu_i$ $(i\in I$, $I$ finite$)$ are $(z^{c+2},L_c)$-decoded, then $\kappa\mapsto(\nu_i(\kappa))_{i\in I}$ is $(z^{c_I+2},L_{c_I})$-decoded with $c_I=|I|(c+2)+c$.
\item Let $p:\F^R\to\F$ be $(z^{c'+2},L_{c'})$-decoded, $\nu:\F^R\to N$ $(L_c,L_c)$-decoded, $\phi:N\to N'$ and $d\in N'$. Then $\kappa\mapsto\bigl(p(\kappa)=1\,?\,\phi(\nu(\kappa)):d\bigr)$ is $(L_{c+2c'+6},L_{c+2c'+6})$-decoded.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $L_c=2^c(S+z^c)$ and $z\ge2$. $nL_c\le2^nL_c=2^{n+c}(S+z^c)\le L_{n+c}$. $a+b\le2L_{\max(c,c')}\le L_{1+\max(c,c')}\le L_{2+c+c'}$.

(2) Take $I=\emptyset$: the graph of $\mu:\F^R\to\F^\emptyset$ is the constant $1$, of plain size $0$, and $2^0=1$. Then $1\le z^{c+2}$, and Lemma~\ref{it:lem:mono}(a) applies. For the second claim use $z^{c+2}\le L_{c+2}$ and $L_c\le L_{c+2}$.

(3) Let $\nu=\mathrm{dec}\circ\mu$, $\nu'=\mathrm{dec}'\circ\mu'$ with $\mu:\F^R\to\F^I$, $\mu':\F^R\to\F^{I'}$ and representations $(A,C)$, $(A',C')$ of their graphs (Definition~\ref{od:def:size}(4)). Then $[(u,u')=(\mu(x),\mu'(x))]=[u=\mu(x)][u'=\mu'(x)]$ is represented with auxiliary digits $A\sqcup A'$ and factors $C\sqcup C'$, so $(\mu,\mu')$ has graph size $\le S+S'$; $2^{|I|+|I'|}\le MM'$; decode by $(u,u')\mapsto(\mathrm{dec}(u),\mathrm{dec}'(u'))$.

By induction the family $(\nu_i)$ is $(z^{(c+2)|I|},|I|L_c)$-decoded, and $(c+2)|I|\le c_I+2$, $|I|L_c\le L_{|I|+c}\le L_{c_I}$ by (1).

(4) Let $p=\mathrm{dec}\circ\mu$ with $\mu:\F^R\to\F^I$, $2^{|I|}\le z^{c'+2}$, graph size $\le L_{c'}$, and let $h:\F^I\to\F^{[1]}$, $h(u)=\mathrm{dec}(u)$. By Lemma~\ref{i2:lem:gsize} and $|I|<2^{|I|}\le z^{c'+2}$, $h\circ\mu$ has graph size
\[
 \le L_{c'}+2^{|I|}(|I|+1)+|I|\le L_{c'}+2z^{2c'+4}\le2^{2c'+4}S+(2^{c'}+2)z^{2c'+4}\le L_{2c'+4}.
\]
Let $\nu=\mathrm{dec}'\circ\mu'$, $2^{|I'|}\le L_c$, graph size $\le L_c$. By (3) and (1), $(h\circ\mu,\mu')$ has graph size $\le L_{2c'+4}+L_c\le L_{c+2c'+6}$ and $2^{1+|I'|}\le2L_c\le L_{c+2c'+6}$; decode by $(u_0,u')\mapsto(u_0=1\,?\,\phi(\mathrm{dec}'(u')):d)$.
\end{proof}

\begin{definition}[Edge forms]\label{i4:def:edge}
Let $\Gamma=(\mathsf V,P,\partial)$ be a multigraph with $\mathsf V,P$ finite, $\Lambda$ a set, $z\ge1$ and $U=U_{P,z}=(P\times[z])\sqcup[z]$. Let $N\in\N$ and $n:P\to\N$ with $n\le z$. A map $g:(W^\Lambda)^{\mathsf V}\to\mathcal R$ has an \emph{edge form with bounds $(N,n)$} if there are subsets $\mathrm{lv}_v\subseteq U$ and maps $\mathrm{op}_{v,i}\in\mathcal W_{\mathcal A}(\Lambda\sqcup U)$ $(v\in\mathsf V$, $i\in[z])$ with $\sum_v\bigl(\#\mathrm{lv}_v+\#\{i:\mathrm{op}_{v,i}\ne1\}\bigr)\le N$ and, for all $x\in(W^\Lambda)^{\mathsf V}$,
\begin{multline}\label{i4:eq:edge}
 g(x)=\sum_{y\in(W^U)^{\mathsf V}}\prod_{v\in\mathsf V}\Bigl([\forall u\notin\mathrm{lv}_v:\ y_v(u)=0]\prod_{i\in[z]}\mathrm{op}_{v,i}(x_v\sqcup y_v)\Bigr)\\
 \cdot\bigl[\forall p\in P,\ j<n_p:\ y_{\partial(p,0)}(p,j)=y_{\partial(p,1)}(p,j)\bigr].
\end{multline}
\end{definition}

\begin{lemma}[Edge forms of local maps]\label{i4:lem:edge}
Let $\Gamma,\Lambda,z,U$ be as in Definition~\ref{i4:def:edge}, $N\le z$ and $n\le z$. Every $(N,n)$-local map $g$ on $\Gamma$ has an edge form with bounds $(|\mathsf V|N,n)$.
\end{lemma}
\begin{proof}
Let $\Theta,C,\kappa,\eta,(A_c)$ be as in Definition~\ref{wg:def:loc}. Say that $t\in\Theta$ is \emph{attached} to $v\in\mathsf V$ if $\kappa(t)=v$, or $\kappa(t)=p\in P$ and $v\in\{\partial(p,0),\partial(p,1)\}$; put $w(t)=\kappa(t)$ if $\kappa(t)\in\mathsf V$ and $w(t)=\partial(p,1)$ if $\kappa(t)=p$, so $t$ is attached to $w(t)$.

Fix injections $f:\Theta\to[z]$, $f':C\to[z]$ ($|\Theta|,|C|\le N\le z$) and an enumeration of each $\kappa^{-1}(p)$; let $j_t<\#\kappa^{-1}(p)\le n_p\le z$ be the index of $t$ in it. Define an injection $e:\Theta\to U$ by $e(t)=(p,j_t)$ if $\kappa(t)=p\in P$ and $e(t)=f(t)$ if $\kappa(t)\in\mathsf V$, and put
\[
 \mathrm{lv}_v=\{e(t):t\text{ attached to }v\},\qquad\mathrm{op}_{v,f'(c)}(x\sqcup y)=\begin{cases}A_c\bigl(x\sqcup(t\mapsto y_{e(t)})\bigr),&\eta(c)=v,\\ 1,&\eta(c)\ne v,\end{cases}
\]
and $\mathrm{op}_{v,i}=1$ for $i\notin f'(C)$. These maps are admissible by Definition~\ref{wg:def:class}(a),(c), and $\sum_v(\#\mathrm{lv}_v+\#\{i:\mathrm{op}_{v,i}\ne1\})\le|\mathsf V|(|\Theta|+|C|)\le|\mathsf V|N$.

For $\theta\in W^\Theta$ let $Y(\theta)_v(e(t))=\theta_t$ if $t$ is attached to $v$, and $Y(\theta)_v(u)=0$ for $u\notin\mathrm{lv}_v$. Since $Y(\theta)_{w(t)}(e(t))=\theta_t$, $Y$ is injective. Let $\Sigma(y)$ be the summand of~\eqref{i4:eq:edge}. (i) If $\Sigma(y)\ne0$, put $\theta_t=y_{w(t)}(e(t))$; then $y=Y(\theta)$: for $u\notin\mathrm{lv}_v$, $y_v(u)=0$; for $u=e(t)$, $t$ attached to $v$, either $\kappa(t)=v=w(t)$, or $\kappa(t)=p$, $e(t)=(p,j_t)$ with $j_t<n_p$ and $v\in\{\partial(p,0),\partial(p,1)\}$, and the edge equality gives
\[
 y_v(e(t))=y_{\partial(p,1)}(e(t))=\theta_t.
\]
 (ii) At $y=Y(\theta)$ the zero conditions hold; for $j<n_p$, either $(p,j)=e(t)$ with $\kappa(t)=p$ and both sides equal $\theta_t$, or $(p,j)\notin\mathrm{lv}_{\partial(p,0)}\cup\mathrm{lv}_{\partial(p,1)}$ and both sides vanish; and $\prod_{v,i}\mathrm{op}_{v,i}(x_v\sqcup Y(\theta)_v)=\prod_cA_c\bigl(x_{\eta(c)}\sqcup(t\mapsto Y(\theta)_{\eta(c)}(e(t)))\bigr)=\prod_cA_c(x_{\eta(c)}\sqcup\theta)$ by Definition~\ref{wg:def:loc}(2), since $Y(\theta)_{\eta(c)}(e(t))=\theta_t$ for $t$ attached to $\eta(c)$.

Hence the right side of~\eqref{i4:eq:edge} is $\sum_\theta\prod_cA_c(x_{\eta(c)}\sqcup\theta)=g(x)$ by Definition~\ref{wg:def:loc}(3).
\end{proof}

\begin{lemma}[Rewriting local data]\label{i4:lem:rewrite}
Let $\Gamma=(\mathsf V,P,\partial)$ be a multigraph with $\mathsf V,P$ finite, $z\ge2$, $U=U_{P,z}$, and let $c,c_1,N,N'\in\N$, $R,\Lambda,X,\Omega,Q$ finite sets, $\mathrm{pl}:Q\times\mathsf V\times\Omega\to X$ with $o\mapsto\mathrm{pl}(q,v,o)$ injective for all $(q,v)$, $T$ a set and $\nu_{q,o}:\F^R\to T$ $(z^{c_1+2},L_{c_1})$-decoded $(q\in Q$, $o\in\Omega)$.

For $q\in Q$, $\beta\in T$ let $g_{q,\beta}:(W^\Lambda)^{\mathsf V}\to\mathcal R$, $\mathrm{ld}_{q,\beta}:P\to\N$ and $m_{q,\beta}\in\N$ be such that, whenever $\beta=\nu_{q,o}(\kappa)$ for some $o,\kappa$, $\mathrm{ld}_{q,\beta}\le z$, $m_{q,\beta}\le z$ and $g_{q,\beta}$ is $(m_{q,\beta},\mathrm{ld}_{q,\beta})$-local on $\Gamma$.

Let $E_0:\F^R\times(W^\Lambda)^X\to\mathcal R$, let $\sum_{q,o}m_{q,\nu_{q,o}(\kappa)}\le N'$ for every $\sigma_1$-sparse $\kappa$, and let $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ hold for
\[
 E(\kappa,a)=E_0(\kappa,a)\prod_{q\in Q,\,o\in\Omega}g_{q,\nu_{q,o}(\kappa)}\bigl(v\mapsto a_{\mathrm{pl}(q,v,o)}\bigr).
\]
Then $\mathrm{Loc}_{\mathcal A,c^\sharp,N+|\mathsf V|N'}(V;E^\sharp)$ holds with indices $\Lambda^\sharp=\Lambda\sqcup((Q\times\mathsf V)\times U)$, $c^\sharp=c+c_1+|Q||\mathsf V|+|P|+3$ and
\begin{multline*}
 E^\sharp(\kappa,a)=E_0(\kappa,a|_\Lambda)\Bigl[\forall q,o,p,\ j<\mathrm{ld}_{q,\nu_{q,o}(\kappa)}(p):\\ a_{\mathrm{pl}(q,\partial(p,0),o)}\bigl((q,\partial(p,0)),(p,j)\bigr)=a_{\mathrm{pl}(q,\partial(p,1),o)}\bigl((q,\partial(p,1)),(p,j)\bigr)\Bigr],
\end{multline*}
where $(a|_\Lambda)_x=a_x|_\Lambda$.
\end{lemma}
\begin{proof}
Let $C,\mathrm{st},\mathrm{op}$ be the local data for $E$. For $(q,\beta)$ with $\beta=\nu_{q,o}(\kappa)$ for some $(o,\kappa)$, Lemma~\ref{i4:lem:edge} (with $m_{q,\beta}\le z$) gives an edge form of $g_{q,\beta}$ with bounds $(|\mathsf V|m_{q,\beta},\mathrm{ld}_{q,\beta})$, given by $\mathrm{lv}_{q,\beta,v}\subseteq U$ and $\mathrm{op}'_{q,\beta,v,i}$; for other $(q,\beta)$ put $\mathrm{lv}_{q,\beta,v}=\emptyset$, $\mathrm{op}'_{q,\beta,v,i}=1$.

For $x\in X$ and $(q,v)\in Q\times\mathsf V$ let $o_{q,v}(x)$ be the unique $o$ with $\mathrm{pl}(q,v,o)=x$, if it exists. Put $C^\sharp=C\sqcup((Q\times\mathsf V)\times[z])$ and, writing $\beta=\nu_{q,o_{q,v}(x)}(\kappa)$,
$\mathrm{st}^\sharp(x,i,\kappa)=\mathrm{st}(x,i,\kappa)$ $(i\in\Lambda)$, $\mathrm{op}^\sharp(x,c,\kappa)(b)=\mathrm{op}(x,c,\kappa)(b|_\Lambda)$ $(c\in C)$, and
\begin{gather*}
 \mathrm{st}^\sharp(x,((q,v),u),\kappa)=\begin{cases}\ast,&o_{q,v}(x)\text{ exists and }u\in\mathrm{lv}_{q,\beta,v},\\ \varnothing,&\text{otherwise},\end{cases}\\
 \mathrm{op}^\sharp(x,((q,v),i),\kappa)(b)=\begin{cases}\mathrm{op}'_{q,\beta,v,i}\bigl(b|_\Lambda\sqcup b((q,v),\cdot)\bigr),&o_{q,v}(x)\text{ exists},\\ 1,&\text{otherwise}.\end{cases}
\end{gather*}
\emph{Bounds.} $|U|=(|P|+1)z\le z^{|P|+1}$, so by Lemma~\ref{i4:lem:code}(1) $|\Lambda^\sharp|\le L_c+|Q||\mathsf V|L_{|P|+1}\le L_c+L_{|Q||\mathsf V|+|P|+1}\le L_{c^\sharp}$, and, as $z\le L_1$, $|C^\sharp|=|C|+|Q||\mathsf V|z\le L_c+|Q||\mathsf V|L_1\le L_c+L_{|Q||\mathsf V|+1}\le L_{c+|Q||\mathsf V|+3}\le L_{c^\sharp}$.

The new values lie in $\mathcal F_{i_0+k}(\Lambda^\sharp)$ by Definition~\ref{wg:def:class}(a),(c). Each $\mathrm{st}^\sharp(x,i,\cdot)$, $\mathrm{op}^\sharp(x,c,\cdot)$ $(i\in\Lambda,c\in C)$ is a function of $\mathrm{st}(x,i,\cdot)$, resp.\ $\mathrm{op}(x,c,\cdot)$; each of the other maps is constant or a function of $\nu_{q,o}$ for $o=o_{q,v}(x)$, hence $(L_{c_1+2},L_{c_1+2})$-decoded by Lemma~\ref{i4:lem:code}(2).

As $c,c_1+2\le c^\sharp$, all are $(L_{c^\sharp},L_{c^\sharp})$-decoded. For $\sigma_1$-sparse $\kappa$, since $(q,v,o)\mapsto(\mathrm{pl}(q,v,o),q,v)$ is injective, the number of active prescriptions and operations is
\[
 \le N+\sum_{q,o}\sum_v\bigl(\#\mathrm{lv}_{q,\nu_{q,o}(\kappa),v}+\#\{i:\mathrm{op}'_{q,\nu_{q,o}(\kappa),v,i}\ne1\}\bigr)\le N+\sum_{q,o}|\mathsf V|m_{q,\nu_{q,o}(\kappa)}\le N+|\mathsf V|N'.
\]
The new prescriptions are $\ast$ or $\varnothing$, so each $\xi\in\Xi$ is still prescribed at exactly one $(x,i)$.

\emph{The identity.} Fix $\kappa$ and $\bar x\in W^\Xi$, write $\beta_{q,o}=\nu_{q,o}(\kappa)$, and expand each $g_{q,\beta_{q,o}}$ in~\eqref{it:eq:loc} by~\eqref{i4:eq:edge} with a summation variable $y_{q,o}\in(W^U)^{\mathsf V}$. Families $(y_{q,o,v})$ correspond bijectively to $b\in(W^{(Q\times\mathsf V)\times U})^X$ with $b_x((q,v),\cdot)=0$ whenever $o_{q,v}(x)$ does not exist, via $b_{\mathrm{pl}(q,v,o)}((q,v),\cdot)=y_{q,o,v}$.

For $a^\sharp=a\sqcup b$ the new factors at $x$ are: $[b_x((q,v),u)=0]$ for $u\notin\mathrm{lv}_{q,\beta,v}$ or $o_{q,v}(x)$ undefined, the operations $\mathrm{op}'_{q,\beta,v,i}(a_x\sqcup y_{q,o,v})$ for $x=\mathrm{pl}(q,v,o)$, and $1$ otherwise. Hence
\begin{multline*}
 V(\kappa,\bar x)=\sum_{a^\sharp\in(W^{\Lambda^\sharp})^X}\prod_x\Bigl(\bigl[\forall i:a^\sharp_x(i)\models_{\bar x}\mathrm{st}^\sharp(x,i,\kappa)\bigr]\prod_{c\in C^\sharp}\mathrm{op}^\sharp(x,c,\kappa)(a^\sharp_x)\Bigr)\\ \cdot E_0(\kappa,a^\sharp|_\Lambda)\prod_{q,o}\mathrm{Ed}_{q,o}(a^\sharp),
\end{multline*}
where $\mathrm{Ed}_{q,o}(a^\sharp)=[\forall p,\ j<\mathrm{ld}_{q,\beta_{q,o}}(p):\ y_{q,o,\partial(p,0)}(p,j)=y_{q,o,\partial(p,1)}(p,j)]$ and $y_{q,o,v}(p,j)=a^\sharp_{\mathrm{pl}(q,v,o)}((q,v),(p,j))$. Thus $E_0\prod_{q,o}\mathrm{Ed}_{q,o}=E^\sharp(\kappa,\cdot)$.
\end{proof}

\begin{lemma}[Transport of local data]\label{i4:lem:transport}
Let $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ hold with vertex set $X$ and indices $\Lambda$. Let $\hat X,T$ be finite, $\mathrm{pl}:\F^R\times X\to\hat X\times T$ and $\mathrm{cand}:\hat X\times T\to X$ with $\mathrm{cand}(\mathrm{pl}(\kappa,x))=x$, and let $c_0\in\N$ be such that $\kappa\mapsto[\mathrm{pl}(\kappa,\mathrm{cand}(y))=y]$ is $(z^{c_0+2},L_{c_0})$-decoded for every $y\in\hat X\times T$.

Then $\mathrm{Loc}_{\mathcal A,|T|+c+2c_0+6,N}(V;\hat E)$ holds with vertex set $\hat X$, indices $T\times\Lambda$ and
\[
 \hat E(\kappa,\hat a)=E\bigl(\kappa,\ x\mapsto\hat a_{\hat x}(t,\cdot)\bigr),\qquad(\hat x,t)=\mathrm{pl}(\kappa,x).
\]
\end{lemma}
\begin{proof}
Let $C,\mathrm{st},\mathrm{op}$ be the local data for $E$. For fixed $\kappa$, $\mathrm{pl}_\kappa=\mathrm{pl}(\kappa,\cdot)$ is injective; call $(\hat x,t)$ \emph{active} if $\mathrm{pl}(\kappa,\mathrm{cand}(\hat x,t))=(\hat x,t)$, i.e.\ $(\hat x,t)\in\mathrm{pl}_\kappa(X)$. Put $\hat C=T\times C$ and
\begin{gather*}
 \hat{\mathrm{st}}(\hat x,(t,i),\kappa)=\begin{cases}\mathrm{st}(\mathrm{cand}(\hat x,t),i,\kappa),&\text{active},\\ \varnothing,&\text{else},\end{cases}\\ \hat{\mathrm{op}}(\hat x,(t,c),\kappa)(b)=\begin{cases}\mathrm{op}(\mathrm{cand}(\hat x,t),c,\kappa)(b(t,\cdot)),&\text{active},\\ 1,&\text{else}.\end{cases}
\end{gather*}
Then $|T\times\Lambda|,|\hat C|\le|T|L_c\le L_{|T|+c}$; the values are admissible by Definition~\ref{wg:def:class}(a),(c); by Lemma~\ref{i4:lem:code}(4) all new maps are $(L_{c+2c_0+6},L_{c+2c_0+6})$-decoded. Active pairs are $\mathrm{pl}_\kappa(x)$ with the prescriptions and operations of $x$, inactive pairs carry only $\varnothing$ and $1$; so the number of active objects is unchanged and each $\xi$ is prescribed exactly once.

In~\eqref{it:eq:loc} for $\hat E$, an inactive pair $(\hat x,t)$ forces $\hat a_{\hat x}(t,\cdot)=0$, and the remaining $\hat a$ correspond bijectively to $a\in(W^\Lambda)^X$ by $a_x=\hat a_{\mathrm{pl}_\kappa(x)}$; the factors at $\mathrm{pl}_\kappa(x)$ are those of $x$ at $a_x$, and $\hat E(\kappa,\hat a)=E(\kappa,a)$. Hence the sum in~\eqref{it:eq:loc} for $\hat E$ equals $V(\kappa,\cdot)$.
\end{proof}

A \emph{list item} over $\Lambda$ is $\beta=(m,s,t,\mathrm{cl})$ with $m\in\N$, $s,t\in\F$ and $\mathrm{cl}:\F\times[z]\to\Lambda$; its \emph{weight} is $\mathrm{wt}(\beta)=0$ if $s=t$ and $\mathrm{wt}(\beta)=m$ if $s\ne t$.

\begin{lemma}[Redistribution of lists]\label{i4:lem:norm}
Let $Q,B$ be finite sets, $r:Q\to\N$ with $r_q\ge1$, $c\in\N$ and $\delta>0$; put $\bar r=\sum_qr_q$ and $D_r=\{(q,i):q\in Q,\ i<r_q\}$. There is $c'\in\N$ such that the following holds. Let $X,\Omega,R,\Lambda$ be finite, $\mathrm{en}:Q\times\F\times\Omega\to X$ with $o\mapsto\mathrm{en}(q,b,o)$ injective, $\nu(q,b,o,\kappa)=(m,s,t,\mathrm{cl})$ list items over $\Lambda$ $(q\in Q,b\in B,o\in\Omega,\kappa\in\F^R)$ with each $\nu(q,b,o,\cdot)$ $(z^{c+2},L_c)$-decoded, $K,N,M\in\N$, $\Psi\in\R$, $\tau$ a tagging of $R$ and $V$ with $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$ and $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$,
\[
 E(\kappa,a)=\bigl[\forall q,b,o,\ j\in[z],\ j<m:\ a_{\mathrm{en}(q,s,o)}(\mathrm{cl}(0,j))=a_{\mathrm{en}(q,t,o)}(\mathrm{cl}(1,j))\bigr],
\]
where $(m,s,t,\mathrm{cl})=\nu(q,b,o,\kappa)$ inside the bracket.
Assume $m\le K$ for all items, $c'(K+1)<z$, and, for every $\sigma_1$-sparse $\kappa$,
\[
 \sum_{q,b,o}m(\nu(q,b,o,\kappa))\le M,\qquad\sum_{q,o}\frac1{r_q}\Bigl(\sum_b\mathrm{wt}(\nu(q,b,o,\kappa))\Bigr)^2\le\Psi .
\]
Then $\mathrm{Lists}_{\mathcal A,c'}[\mathrm{en}_r](|R|,\,N+6M,\,c'(K+1),\,(1+\delta)\Psi+c'|\Omega|)$ for $\mathrm{en}_r:D_r\times\F\times\Omega\to X$, $\mathrm{en}_r((q,i),b,o)=\mathrm{en}(q,b,o)$.
\end{lemma}
\begin{proof}
Choose $t_\delta\in\N$ with $t_\delta\ge1+\delta^{-1}$, put $c_1=|B|(c+2)+c$ and $c'=c+c_1+2|Q|+\bar r+3+3|B|+t_\delta\bar r$.

\emph{The local maps.} Let $\Gamma=(\F,[\bar r],\partial)$ with $\partial(p,b)=b$ (parallel edges from $0$ to $1$), $T$ the set of families $\beta=(\beta_b)_{b\in B}$ of list items, $w(\beta)=\sum_b\mathrm{wt}(\beta_b)$, and for $q\in Q$
\begin{gather*}
 g_{q,\beta}(x)=\bigl[\forall b,\ j\in[z],\ j<m_b:\ x_{s_b}(\mathrm{cl}_b(0,j))=x_{t_b}(\mathrm{cl}_b(1,j))\bigr],\\ m_{q,\beta}=3\sum_bm_b,\qquad\mathrm{ld}_{q,\beta}(p)=[p<r_q]\Bigl(\Bigl\lfloor\frac{w(\beta)}{r_q}\Bigr\rfloor+1\Bigr).
\end{gather*}
$g_{q,\beta}$ is $(m_{q,\beta},\mathrm{ld}_{q,\beta})$-local on $\Gamma$: let $J=\{(b,j):j\in[z],\ j<m_b\}$ and $J_1=\{(b,j)\in J:s_b\ne t_b\}$; then $\#J\le\sum_bm_b$ and
\[
 \#J_1\le w(\beta)<r_q(\lfloor w(\beta)/r_q\rfloor+1),
\]
so there is $\kappa:J\to[\bar r]\sqcup\{\ast\}$ with $\kappa=\ast$ on $J\setminus J_1$, $\kappa(J_1)\subseteq[r_q]$ and $\#\kappa^{-1}(p)\le\mathrm{ld}_{q,\beta}(p)$. As every edge has endpoints $\{0,1\}\ni s_b,t_b$, Lemma~\ref{wg:lem:loccalc}(6),(1) applies.

\emph{Rewriting.} Apply Lemma~\ref{i4:lem:rewrite} with $\mathsf V=\F$, $P=[\bar r]$, $\mathrm{pl}=\mathrm{en}$, $\nu_{q,o}=(\nu(q,b,o,\cdot))_{b\in B}$, $E_0=1$, $N'=3M$. Its hypotheses hold: $\nu_{q,o}$ is $(z^{c_1+2},L_{c_1})$-decoded by Lemma~\ref{i4:lem:code}(3); $m\le K$ gives $\mathrm{ld}_{q,\beta}\le|B|K+1\le z$ and $m_{q,\beta}\le3|B|K\le z$ since $(3|B|+1)(K+1)\le c'(K+1)<z$; $\sum_{q,o}m_{q,\nu_{q,o}(\kappa)}=3\sum_{q,b,o}m\le3M$; and $E(\kappa,a)=\prod_{q,o}g_{q,\nu_{q,o}(\kappa)}(v\mapsto a_{\mathrm{en}(q,v,o)})$.

With $w_{q,o}(\kappa)=w(\nu_{q,o}(\kappa))$ we get $\mathrm{Loc}_{\mathcal A,c^\sharp,N+6M}(V;E^\sharp)$, $c^\sharp=c+c_1+2|Q|+\bar r+3\le c'$, indices $\Lambda^\sharp=\Lambda\sqcup((Q\times\F)\times U)$ and
\[
 E^\sharp(\kappa,a)=\Bigl[\forall q,o,\ i<r_q,\ j<\Bigl\lfloor\frac{w_{q,o}(\kappa)}{r_q}\Bigr\rfloor+1:\ a_{\mathrm{en}(q,0,o)}((q,0),(i,j))=a_{\mathrm{en}(q,1,o)}((q,1),(i,j))\Bigr].
\]
\emph{Lists.} Keep $R,\tau,V$, take the indices $\Lambda^\sharp$, $\mathrm{cl}^\sharp((q,i),b,j)=((q,b),(i,j))$ and
\[
 n^\sharp((q,i),o,\kappa)=\lfloor w_{q,o}(\kappa)/r_q\rfloor+1\le z.
\]
Then~\eqref{i3:eq:glists} for $(\mathrm{en}_r,\mathrm{cl}^\sharp,n^\sharp)$ is $E^\sharp$. Each $n^\sharp((q,i),o,\cdot)$ is a function of $\nu_{q,o}$, hence $(z^{c'+2},L_{c'})$-decoded; $n^\sharp\le|B|K+1\le c'(K+1)$. For $u\in\N$ and $s=u/r$, $r\ge1$: $\delta s^2-2s+t_\delta-1=\delta(s-\delta^{-1})^2+t_\delta-1-\delta^{-1}\ge0$, so
\[
 r\Bigl(\Bigl\lfloor\frac ur\Bigr\rfloor+1\Bigr)^2\le r(s+1)^2\le(1+\delta)\frac{u^2}r+t_\delta r .
\]
Hence, for $\sigma_1$-sparse $\kappa$, $\sum_{(q,i),o}n^\sharp((q,i),o,\kappa)^2=\sum_{q,o}r_q(\lfloor w_{q,o}/r_q\rfloor+1)^2\le(1+\delta)\Psi+t_\delta\bar r|\Omega|\le(1+\delta)\Psi+c'|\Omega|$.
\end{proof}

\begin{lemma}[Coloring]\label{i4:lem:color}
Let $D,C,X'$ be finite with $2|D|<|C|$ and $\pi':D\to\mathrm{Perm}(X')$. There is $\chi:X'\to C$ with $\chi(\pi'_d(o))\ne\chi(o)$ whenever $\pi'_d(o)\ne o$.
\end{lemma}
\begin{proof}
Enumerate $X'=\{o_1,\dots,o_n\}$. Recursively choose $\chi(o_l)$ different from the colors of all points $\pi'_d(o_l)$ and $\pi_d'^{-1}(o_l)$ $(d\in D)$ which lie in $\{o_1,\dots,o_{l-1}\}$; at most $2|D|<|C|$ colors are excluded. If $o'=\pi'_d(o)\ne o$, the later of $o,o'$ avoided the color of the other, since $o'=\pi'_d(o)$ and $o=\pi_d'^{-1}(o')$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{i3:inp:merge}]
Fix a bijection $e:L\to P$. Let $c_0$ be given by Lemma~\ref{i4:lem:norm} for $Q=D\times P\times P$, $B=L^C$, $r\equiv1$, $c+|L^C|+6$ and $\delta$, and put $c'=c_0+c_0|P|^2$. Let $\mathcal A,X,X',\pi,(\pi',\varepsilon,v),n_R,N,K,B_0,\Psi$ be as in the statement (we write $B_0$ for the bound $B$) and let $R,\Lambda,\tau,\mathrm{cl},n,V$ be the lists, with local data for $E$ of~\eqref{it:eq:lists}. Let $\chi$ be as in Lemma~\ref{i4:lem:color}. For $f\in L^C$ write $f_\gamma=f(\gamma)$.

\emph{Transport.} Apply Lemma~\ref{i4:lem:transport} with $\hat X=X'\times P$, $T=L^C$, $\mathrm{pl}(\kappa,x)=((o,e(f_{\chi(o)})),f)$ for $x=\varepsilon(o,f)$, and $\mathrm{cand}((o,p),f)=\varepsilon(o,f)$; the conditions are constant, hence $(z^2,L_0)$-decoded (Lemma~\ref{i4:lem:code}(2)), $c_0$ there being $0$.

This gives $\mathrm{Loc}_{\mathcal A,c+|L^C|+6,N}(V;\hat E)$ on $X'\times P$ with indices $L^C\times\Lambda$. By~\eqref{i3:eq:lift}, $\pi_d(\varepsilon(o,f))=\varepsilon(\pi'_d(o),f+v_d(o))$, so
\begin{multline*}
 \hat E(\kappa,\hat a)=\bigl[\forall d,o,f,\ j<n(d,\varepsilon(o,f),\kappa):\\ \hat a_{(o,e(f_{\chi(o)}))}(f,\mathrm{cl}(d,0,j))=\hat a_{(\pi'_d(o),e(f'_{\chi(\pi'_d(o))}))}(f',\mathrm{cl}(d,1,j))\bigr],\qquad f'=f+v_d(o).
\end{multline*}
\emph{Items.} For $q=(d,p,p')\in Q$, $f\in L^C$, $o\in X'$ let $\mathrm{act}(q,f,o)$ mean $(e(f_{\chi(o)}),e((f+v_d(o))_{\chi(\pi'_d(o))}))=(p,p')$; for each $(d,f,o)$ exactly one $(p,p')$ is active. Put $\mathrm{en}(q,0,o)=(o,p)$, $\mathrm{en}(q,1,o)=(\pi'_d(o),p')$ and
\[
 \begin{aligned}
 \nu(q,f,o,\kappa)=\bigl(&[\mathrm{act}(q,f,o)]\,n(d,\varepsilon(o,f),\kappa),\ 0,\ [\pi'_d(o)\ne o],\\
 &(b,j)\mapsto(b=1\,?\,f+v_d(o):f,\ \mathrm{cl}(d,b,j))\bigr).
 \end{aligned}
\]
Then $E(\kappa,\cdot)$ of Lemma~\ref{i4:lem:norm} equals $\hat E(\kappa,\cdot)$: the items with $\mathrm{act}$ false have length $0$; if $\pi'_d(o)\ne o$ the active item compares $(o,p)$ and $(\pi'_d(o),p')$ as in $\hat E$; if $\pi'_d(o)=o$ then $v_d(o)=0$ by~\eqref{i3:eq:lift}, $p=p'$, and both sides of $\hat E$ sit at $(o,p)=\mathrm{en}(q,0,o)$.

Each $\nu(q,f,o,\cdot)$ is a function of $n(d,\varepsilon(o,f),\cdot)$, hence $(z^{c+|L^C|+8},L_{c+|L^C|+6})$-decoded; $m\le n\le K$; $c_0(K+1)\le c'(K+1)<z$.

\emph{Sums.} Let $\kappa$ be $\sigma_1$-sparse. By Cauchy--Schwarz, $|X|=|X'||L^C|$ and $|X||D|\Psi\le B_0^2$,
\[
 \Bigl(\sum_{q,f,o}m\Bigr)^2=\Bigl(\sum_{d,x}n(d,x,\kappa)\Bigr)^2\le|D||X|\sum_{d,x}n(d,x,\kappa)^2\le|D||X|\Psi\le B_0^2,
\]
so $\sum_{q,f,o}m\le B_0$. Let $q=(d,p,p')$ and $o\in X'$. If $\pi'_d(o)=o$, all weights vanish. Otherwise $\chi(o)\ne\chi(\pi'_d(o))$, and $\mathrm{act}(q,f,o)$ fixes the two coordinates $f_{\chi(o)}=e^{-1}(p)$ and $f_{\chi(\pi'_d(o))}=e^{-1}(p')-v_d(o)_{\chi(\pi'_d(o))}$, so $\#\{f:\mathrm{act}(q,f,o)\}=|L^C|/|L|^2$. By Cauchy--Schwarz,
\[
 \Bigl(\sum_f\mathrm{wt}(\nu(q,f,o,\kappa))\Bigr)^2=\Bigl(\sum_{f:\mathrm{act}(q,f,o)}n(d,\varepsilon(o,f),\kappa)\Bigr)^2\le\frac{|L^C|}{|L|^2}\sum_{f:\mathrm{act}(q,f,o)}n(d,\varepsilon(o,f),\kappa)^2 .
\]
Summing over $(p,p')$ (each $f$ is active for one pair), $d$ and $o$, and using $|L|=|P|$, $\sum_{q,o}(\sum_f\mathrm{wt})^2\le\Psi_1:=|L^C||P|^{-2}\Psi$.

\emph{Conclusion.} Lemma~\ref{i4:lem:norm} (with $M=B_0$, $\Omega=X'$, $\Psi_1$) gives $\mathrm{Lists}_{\mathcal A,c_0}[\mathrm{en}_r](|R|,N+6B_0,c_0(K+1),(1+\delta)\Psi_1+c_0|X'|)$, where $D_r=Q\times[1]$ and $\mathrm{en}_r((q,0),b,o)=\mathrm{en}^P_{\pi'}(q,b,o)$ (Definition~\ref{i3:def:glists}(1)).

By Lemma~\ref{i3:lem:reindex}(a) (for $Q\to Q\times[1]$) and monotonicity ($c_0\le c'$, $|R|\le n_R$), $\mathrm{Lists}_{\mathcal A,c'}[\mathrm{en}^P_{\pi'}](n_R,N+6B_0,c'(K+1),\Psi')$ with $\Psi'=(1+\delta)\Psi_1+c_0|X'|$, and
\[
 |X'||P|^2\Psi'=(1+\delta)|X'||L^C|\Psi+c_0|P|^2|X'|^2\le(1+\delta)|X|\Psi+c'|X'|^2 .\qedhere
\]
\end{proof}

\subsection{Selection at the next level and the proof of Proposition~\ref{i3:inp:star}}\label{nf:heading298}
In this paragraph, we prove Proposition~\ref{i3:inp:star} from Proposition~\ref{i5:inp:cells} below. We first replace a product of conditions in local data by functions of new selector digits at the level $i_0+k$ (Lemma~\ref{i5:lem:level}); this uses the selection identity of Definition~\ref{it:def:select} and Lemma~\ref{pk:lem:step}, and it is the step at a new level used in \cite[\S\S40.4, 40.6]{abcQ}.

We then cut the paired lists into groups of four equalities and apply the side functions of $\mathrm{Side}_{\mathcal F}$ to the groups (Definition~\ref{i5:def:groups}, Lemma~\ref{i5:lem:select4}), and we prove the quadratic estimate for the two placements of \cite[\S40.4]{abcQ} (Lemma~\ref{i5:lem:quad}). The rewriting of the groups into list items is Proposition~\ref{i5:inp:cells}, proved in the paragraph on two placements below; the redistribution is Lemma~\ref{i4:lem:norm}.

The notation is that of the preceding paragraph; for a state $\mathcal A$ the constant of its plan is written $c_{\mathfrak P}$, its word set $W$, and $s=s_{\mathfrak F}$ is the precision of its truncation datum.

\begin{lemma}[Selection at the next level]\label{i5:lem:level}
Let $\mathcal A$ be an admissible state with $k<k^{\max}$ and put $i_1=i_0+k$. Let $R,X,\Lambda,\mathsf U,\mathsf B$ be finite sets, $c,N\in\N$, $\tau$ a tagging of $R$ and $V:\F^R\times W^\Xi\to\mathcal R$ with $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$. For $\kappa\in\F^R$, $a\in(W^\Lambda)^X$ and $u\in\mathsf U$ let $\mathsf Q(\kappa,a)$, $\mathsf I(\kappa,a,u)$ be statements, let $(g_{\kappa,a,u}(\ast),g_{\kappa,a,u}(0),g_{\kappa,a,u}(1))$ split $[\mathsf I(\kappa,a,u)]$ at level $i_1$ (for $D_{\mathcal F},p$; Definition~\ref{it:def:split}), and let $g'_{\kappa,a,u}:\F^{\F\sqcup\mathsf B}\to\mathcal R$ satisfy, for $\varsigma\in\{\ast,0,1\}$ and $b\in\F^{\F\sqcup\mathsf B}$,
\begin{equation}\label{i5:eq:flags}
 g_{\kappa,a,u}(\varsigma)=\sum_{b\in\F^{\F\sqcup\mathsf B}}\bigl[b_0=[\varsigma=0],\ b_1=[\varsigma=1]\bigr]\,g'_{\kappa,a,u}(b),\qquad b_0=b_1=1\ \Longrightarrow\ g'_{\kappa,a,u}(b)=0 .
\end{equation}
Assume $|R|\le n_b$, $|X|\,L_c(\mathcal A)\le n_b$, $|\mathsf U|\le n_b$, and $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ with vertex set $X$, indices $\Lambda$ and
\[
 E(\kappa,a)=[\mathsf Q(\kappa,a)]\prod_{u\in\mathsf U}[\mathsf I(\kappa,a,u)].
\]
Put $R'=R\sqcup(\mathsf U\times(\F\sqcup\mathsf B))$, let $\tau'$ be the tagging of $R'$ with $\tau'|_R=\tau$, $\tau'(u,\vartheta)=(i_1,\vartheta)$ $(\vartheta\in\F)$ and $\tau'(u,\vartheta)=\mathrm{none}$ $(\vartheta\in\mathsf B)$, and for $\omega\in\F^{R'}$ write $\bar\omega=\omega|_R$ and $\omega_u=(\omega(u,\vartheta))_{\vartheta\in\F\sqcup\mathsf B}$.

Then there is $V':\F^{R'}\times W^\Xi\to\mathcal R$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$ and $\mathrm{Loc}_{\mathcal A^{+1},c,N}(V';E')$ with vertex set $X$, indices $\Lambda$ and
\[
 E'(\omega,a)=[\mathsf Q(\bar\omega,a)]\prod_{u\in\mathsf U}g'_{\bar\omega,a,u}(\omega_u).
\]
\end{lemma}
\begin{proof}
Let $C,\mathrm{st},\mathrm{op}$ be the local data for $E$. For $\kappa\in\F^R$, $\bar x\in W^\Xi$ and $a\in(W^\Lambda)^X$ put
\[
 M(\kappa,\bar x,a)=[\mathsf Q(\kappa,a)]\prod_{v\in X}\Bigl(\bigl[\forall j\in\Lambda:\ a_v(j)\models_{\bar x}\mathrm{st}(v,j,\kappa)\bigr]\prod_{i'\in C}\mathrm{op}(v,i',\kappa)(a_v)\Bigr),
\]
so that~\eqref{it:eq:loc} reads $V(\kappa,\bar x)=\sum_aM(\kappa,\bar x,a)\prod_u[\mathsf I(\kappa,a,u)]$, and define
\[
 V'(\omega,\bar x)=\sum_{a\in(W^\Lambda)^X}M(\bar\omega,\bar x,a)\prod_{u\in\mathsf U}g'_{\bar\omega,a,u}(\omega_u).
\]
\emph{Local data.} Keep $C$ and put $\mathrm{st}'(v,j,\omega)=\mathrm{st}(v,j,\bar\omega)$, $\mathrm{op}'(v,i',\omega)=\mathrm{op}(v,i',\bar\omega)$. The values of $\mathrm{op}'$ lie in $\mathcal F_{i_1}(\Lambda)\subseteq\mathcal F_{i_1+1}(\Lambda)$ (Definition~\ref{it:def:family}(2)), and $L_c(\mathcal A^{+1})=L_c(\mathcal A)$.

If $\mu:\F^R\to\F^I$ has graph size $\le S$, then so has $\omega\mapsto\mu(\bar\omega)$: compose the maps $\mathrm{arg}_c$ of a plain formula for $[x_I=\mu(x_R)]$ (Definition~\ref{od:def:size}(1),(4)) with the inclusion $R\sqcup I\subseteq R'\sqcup I$. Hence $\mathrm{st}'(v,j,\cdot)$, $\mathrm{op}'(v,i',\cdot)$ are $(L_c,L_c)$-decoded.

Since $\tau'|_R=\tau$, $c_\tau(\bar\omega,\jmath)\le c_{\tau'}(\omega,\jmath)$, so $\bar\omega$ is $\sigma_1$-sparse if $\omega$ is, and the bound $N$ for the active prescriptions and operations persists; each $\xi\in\Xi$ is prescribed exactly once since this holds at $\bar\omega$. Finally~\eqref{it:eq:loc} for $(V',E')$ is the definition of $V'$.

\emph{Selection identity.} Tags of $\tau'$ have first coordinate in $[i_0,i_1+1)$, since those of $\tau$ lie in $[i_0,i_1)$. Let $Q'$ be finite with $|Q'|\le Q$ and $L:(W^\Xi)^{Q'}\to\mathcal R_{<i_0}$ with $\sum_{\bar x}|L(\bar x)|_D\le2^{c_{\mathfrak P}}$. Put $\mathsf Y=(W^\Xi)^{Q'}\times(\F^R)^{Q'}\times((W^\Lambda)^X)^{Q'}$, $U_0=Q'\times\mathsf U$, and for $y=(\bar x,\kappa,a)\in\mathsf Y$, $(q,u)\in U_0$,
\[
 \begin{gathered}
 L_y=L(\bar x)\Bigl[\forall\jmath:\ \sum_qc_\tau(\kappa_q,\jmath)\le\sigma\Bigr]\prod_{q\in Q'}M(\kappa_q,\bar x_q,a_q),\\
 \mathsf I_{y,(q,u)}=\mathsf I(\kappa_q,a_q,u),\qquad g_{y,(q,u)}=g_{\kappa_q,a_q,u}.
 \end{gathered}
\]
Expanding $\prod_qV(\kappa_q,\bar x_q)$, $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$ gives
\begin{equation}\label{i5:eq:lev1}
 \mathcal T_{i_0}\Bigl(\sum_{\bar x}L(\bar x)\prod_qf(\bar x_q)\Bigr)\equiv_{2k/2^s}\mathcal T_{i_1}\Bigl(\sum_{y\in\mathsf Y}L_y\prod_{v\in U_0}[\mathsf I_{y,v}]\Bigr).
\end{equation}
We apply Lemma~\ref{pk:lem:step} with $i=i_1$, $h$, $Y=\mathsf Y$, $U_0$, $u=Qn_b$, $p$, $s$, $\sigma$ and $c_{\mathfrak P}+Qn_b(1+\lambda+w)$ in place of $c$. (i) By Definition~\ref{od:def:frame}, $i_0\ge1$, $H_{i_0-1}\le h$ and $H_j=h$ for $i_0\le j<i_0+k^{\max}$; as $i_0\le i_1<i_0+k^{\max}$, $i_1\ge1$ and $H_{i_1-1}\le h=H_{i_1}$. (ii) $L(\bar x)\in\mathcal R_{<i_0}\subseteq\mathcal R_{<i_1}$, indicators are integers and $\mathrm{op}$ takes values in $\mathcal R_{<i_1}$ (Definition~\ref{it:def:family}(3)); so $L_y\in\mathcal R_{<i_1}$ by Lemma~\ref{od:lem:norm}(d). (iii) By Lemma~\ref{od:lem:norm}(a),(b) and Definition~\ref{it:def:family}(3), $|M(\kappa,\bar x,a)|_D\le2^{w|X||C|}$, so, by $|W|\le2^\lambda$, $|R|\le n_b$ and $|X||\Lambda|,|X||C|\le|X|L_c\le n_b$,
\begin{gather*}
 \sum_{\kappa,a}|M(\kappa,\bar x,a)|_D\le2^{|R|}\,2^{\lambda|X||\Lambda|}\,2^{w|X||C|}\le2^{n_b(1+\lambda+w)},\\
 \sum_y|L_y|_D\le2^{c_{\mathfrak P}}\bigl(2^{n_b(1+\lambda+w)}\bigr)^{|Q'|}\le2^{c_{\mathfrak P}+Qn_b(1+\lambda+w)} .
\end{gather*}
(iv) A splitting at level $i_1$ is a representation at $i_1$ with parameters $p$ (Definition~\ref{cr:def:rep}, $(U,S,Z)=(g(\ast),g(0),g(1))$), and $|U_0|\le Qn_b$. (v) \eqref{pk:eq:ineq} reads $c_{\mathfrak P}+Qn_b(1+\lambda+w)+Qn_b(m+2)+s\le h$, $h+2Qn_b\le e\sigma$, $h+bQn_b\le\zeta\sigma$, which is the admissibility of $\mathcal A$. Hence
\begin{equation}\label{i5:eq:lev2}
 \mathcal T_{i_1}\Bigl(\sum_yL_y\prod_{v\in U_0}[\mathsf I_{y,v}]\Bigr)\equiv_{2/2^s}\mathcal T_{i_1+1}\Bigl(\sum_yL_y\sum_{\varpi\in\mathcal A_\sigma(U_0)}\prod_{v\in U_0}g_{y,v}(\varpi_v)\Bigr),
\end{equation}
where $\varpi_v\in\{\ast,0,1\}$ and $\mathcal A_\sigma(U_0)$ is the set of $\varpi$ with $|\varpi^{-1}(0)|,|\varpi^{-1}(1)|\le\sigma$.

\emph{Digits.} Fix $y$. Inserting~\eqref{i5:eq:flags} and expanding,
\[
 \sum_{\varpi\in\mathcal A_\sigma(U_0)}\prod_vg_{y,v}(\varpi_v)=\sum_{\beta:U_0\to\F^{\F\sqcup\mathsf B}}\ \sum_{\varpi\in\mathcal A_\sigma(U_0)}\prod_v\bigl[\beta_v(0)=[\varpi_v=0],\ \beta_v(1)=[\varpi_v=1]\bigr]\prod_vg'_{y,v}(\beta_v).
\]
If $\beta_v(0)=\beta_v(1)=1$ for some $v$, then $\prod_vg'_{y,v}(\beta_v)=0$. Otherwise exactly one $\varpi$ satisfies the brackets ($\varpi_v=0$ if $\beta_v(0)=1$, $\varpi_v=1$ if $\beta_v(1)=1$, $\varpi_v=\ast$ else), and $\varpi\in\mathcal A_\sigma(U_0)$ if and only if $\#\{v:\beta_v(\vartheta)=1\}\le\sigma$ for $\vartheta\in\F$. Therefore
\begin{equation}\label{i5:eq:lev3}
 \sum_{\varpi\in\mathcal A_\sigma(U_0)}\prod_vg_{y,v}(\varpi_v)=\sum_{\beta:U_0\to\F^{\F\sqcup\mathsf B}}\bigl[\forall\vartheta\in\F:\ \#\{v:\beta_v(\vartheta)=1\}\le\sigma\bigr]\prod_{v\in U_0}g'_{y,v}(\beta_v).
\end{equation}
\emph{Reassembly.} The pairs $(\kappa,\beta)\in(\F^R)^{Q'}\times(\F^{\F\sqcup\mathsf B})^{U_0}$ correspond bijectively to $\omega\in(\F^{R'})^{Q'}$ by $\bar\omega_q=\kappa_q$, $(\omega_q)_u=\beta_{(q,u)}$. The tags of $\tau$ have first coordinate $<i_1$, so $c_{\tau'}(\omega_q,\jmath)=c_\tau(\kappa_q,\jmath)$ for $\jmath=(j,\vartheta)$ with $j\ne i_1$, and $c_{\tau'}(\omega_q,(i_1,\vartheta))=\#\{u:\beta_{(q,u)}(\vartheta)=1\}$.

The two sparsity indicators have product $[\forall\jmath:\sum_qc_{\tau'}(\omega_q,\jmath)\le\sigma]$. Summing independently over the $a_q$ gives
\[
 \sum_a\prod_qM(\kappa_q,\bar x_q,a_q)\prod_{(q,u)}g'_{\kappa_q,a_q,u}(\beta_{(q,u)})=\prod_qV'(\omega_q,\bar x_q).
\]
By~\eqref{i5:eq:lev3}, the right side of~\eqref{i5:eq:lev2} is
\[
 \mathcal T_{i_1+1}\Bigl(\sum_{\bar x}L(\bar x)\sum_{\omega:Q'\to\F^{R'}}\Bigl[\forall\jmath:\,\sum_qc_{\tau'}(\omega_q,\jmath)\le\sigma\Bigr]\prod_qV'(\omega_q,\bar x_q)\Bigr).
\]
By~\eqref{i5:eq:lev1}, \eqref{i5:eq:lev2} and Lemma~\ref{od:lem:close}(c) the error is $2k/2^s+2/2^s=\allowbreak2(k+1)/2^s$; this is $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$.
\end{proof}

\begin{definition}[Groups of four]\label{i5:def:groups}
Let $D,U$ be finite sets, $P=P(D,U)$ and $D_1,D_2,\rho$ as in Definition~\ref{i3:def:kinds}; let $X,\Lambda,R$ be finite, $\pi:D\to\mathrm{Perm}(X)$, $z\ge2$, $\mathrm{cl}:(D\times P\times P)\times\F\times[z]\to\Lambda$, $n:(D\times P\times P)\times X\times\F^R\to\N$ with $n\le z$, $W$ a finite set with an element $0$, and $\psi:\Sigma\times W^{[4]\times[4]}\to\mathcal R$ (Definition~\ref{it:def:side}(1)).
\begin{enumerate}
\item For $g=(a,b,c,u)\in D_2$ put $k_0(g)=(b,(0,a,c),u)$, $k_1(g)=(a,(1,b,c),u)$, $g^x=(a,c,b,u)$ and $g^y=(c,b,a,u)$; for $o\in X$ put
\[
 y_0(g,o)=(o,(0,a,c)),\quad y_1(g,o)=(o,(1,b,c)),\quad y_2(g,o)=(\pi_bo,u),\quad y_3(g,o)=(\pi_ao,u),
\]
so that $\mathrm{en}^P_\pi(k_\iota(g),s,o)=y_{\iota+2s}(g,o)$ $(\iota,s\in\F)$. For $v\in[4]$ write $v=\iota_v+2s_v$ with $\iota_v,s_v\in\F$.
\item For $\kappa\in\F^R$ put $n_\iota=n(k_\iota(g),o,\kappa)$, $t=t(g,o,\kappa)=\lfloor\min(n_0,n_1)/4\rfloor$ and $w_\iota=n_\iota-4t$. For $j<t$ and $a\in(W^\Lambda)^{X\times P}$ the \emph{group} $x^{g,o,j}(a)\in W^{[4]\times[4]}$ is
\[
 x^{g,o,j}_v(r)=a_{y_v(g,o)}\bigl(\mathrm{cl}(k_{\iota_v}(g),s_v,w_{\iota_v}+4j+r)\bigr)\qquad(v,r\in[4]).
\]
\item $\mathsf H(\kappa,a)$ is the statement: $a_{\mathrm{en}^P_\pi(k,0,o)}(\mathrm{cl}(k,0,j))=a_{\mathrm{en}^P_\pi(k,1,o)}(\mathrm{cl}(k,1,j))$ for all $k\in D_1$, $o\in X$, $j<n(k,o,\kappa)$, and $a_{y_\iota(g,o)}(\mathrm{cl}(k_\iota(g),0,j))=a_{y_{\iota+2}(g,o)}(\mathrm{cl}(k_\iota(g),1,j))$ for all $g\in D_2$, $o\in X$, $\iota\in\F$, $j<w_\iota$.
\item Put $\mathsf U=D_2\times X\times[z]$. For $\beta=(\beta_0,\beta_1,\beta_\ast)\in\F^{\F\sqcup\{\ast\}}$ the \emph{letter} $\ell(\beta)\in\Sigma$ is $\mathsf b_0$ if $\beta_0=1$, $\mathsf b_1$ if $\beta_0=0$ and $\beta_1=1$, and $\mathsf a_{\beta_\ast}$ if $\beta_0=\beta_1=0$; $\beta$ is \emph{valid} if $\beta_0=1\Rightarrow\beta_1=\beta_\ast=0$ and $\beta_1=1\Rightarrow\beta_\ast=0$.

For a statement $\mathsf a$, $\mathrm{ok}(\mathsf a,\beta)$ means: $\beta$ is valid if $\mathsf a$ holds, and $\beta=0$ if $\mathsf a$ fails.
\item Let $R'=R\sqcup(\mathsf U\times(\F\sqcup\{\ast\}))$ and $\bar\omega,\omega_u$ be as in Lemma~\ref{i5:lem:level}. For $\omega\in\F^{R'}$ and $a\in(W^\Lambda)^{X\times P}$, with $t=t(g,o,\bar\omega)$,
\[
 E^{\mathrm{grp}}(\omega,a)=[\mathsf H(\bar\omega,a)]\prod_{g\in D_2,\,o\in X}\Bigl(\bigl[\forall j\in[z]:\ \mathrm{ok}(j<t,\omega_{(g,o,j)})\bigr]\prod_{j<t}\psi_{\ell(\omega_{(g,o,j)})}\bigl(x^{g,o,j}(a)\bigr)\Bigr).
\]
\item Let $G$ be a finite set with bijections $g\mapsto g^x$, $g\mapsto g^y$ of $G$, and $n_0,n_1,J,f:G\to\N$ with $J\le t:=\lfloor\min(n_0,n_1)/4\rfloor$; put $w_\iota=n_\iota-4t$, $C_1=8t-J$, $C_0=3t+5J+5f$ and
\begin{gather*}
 S_0(g)=C_1(g)+w_0(g)+w_1(g),\qquad S_1(g)=4t(g)+C_0(g^y)+w_0(g^y)+w_1(g^x),\\
 W(b)=\sum_{g\in G}S_b(g)^2\qquad(b\in\F).
\end{gather*}
For $o\in X$ and $\omega\in\F^{R'}$, $W_{o,\omega}(b)$ is $W(b)$ for $G=D_2$ with $g^x,g^y$ of (1), $n_\iota(g)=n(k_\iota(g),o,\bar\omega)$, $J(g)=\#\{j<t:\ell(\omega_{(g,o,j)})=\mathsf a_1\}$ and $f(g)=f(g,o,\omega)=\#\{j<t:\ell(\omega_{(g,o,j)})\in\{\mathsf b_0,\mathsf b_1\}\}$, where $t=t(g,o,\bar\omega)$.
\end{enumerate}
\end{definition}

The maps $g\mapsto g^x,g^y$ of (1) are involutions of $D_2$. In \cite[\S40.4]{abcQ}, $J$ is the number of groups with letter $\mathsf a_1$ and $f$ the number of error groups; $S_0$ is the length of the joined list for the placement $\eta=0$ and $S_1$ the joined length for $\eta=1$ after the reindexing of the third indices.

\begin{lemma}[Cutting into groups at the next level]\label{i5:lem:select4}
Let $\mathcal A$ be an admissible state with $k<k^{\max}$, $i_1=i_0+k$, and let $\psi:\Sigma\times W^{[4]\times[4]}\to\mathcal R$ be such that $(\psi_{\mathsf a_0}(x)+\psi_{\mathsf a_1}(x),\psi_{\mathsf b_0}(x),\psi_{\mathsf b_1}(x))$ splits $[x_0=x_2,\ x_1=x_3]$ at level $i_1$ for every $x\in W^{[4]\times[4]}$.

Let $D,U,X,\Lambda,R,\pi,\mathrm{cl},n$ be as in Definition~\ref{i5:def:groups}, $\tau$ a tagging of $R$ and $V$ with $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$ and $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$, $E$ given by~\eqref{i3:eq:glists} for $(\mathrm{en}^P_\pi,\mathrm{cl},n)$ (vertex set $X\times P$, indices $\Lambda$).

Assume $|R|\le n_b$, $|X||P|L_c(\mathcal A)\le n_b$ and $|D_2||X|z\le n_b$. Then, with $R'$ and $\tau'$ of Lemma~\ref{i5:lem:level} for $\mathsf U=D_2\times X\times[z]$ and $\mathsf B=\{\ast\}$, there is $V'$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$ and $\mathrm{Loc}_{\mathcal A^{+1},c,N}(V';E^{\mathrm{grp}})$.
\end{lemma}
\begin{proof}
\emph{The conditions.} For $u=(g,o,j)\in\mathsf U$ let $\mathsf I(\kappa,a,u)$ be the statement $j<t(g,o,\kappa)\Rightarrow(x^{g,o,j}_0(a)=x^{g,o,j}_2(a)\text{ and }x^{g,o,j}_1(a)=x^{g,o,j}_3(a))$. Then
\[
 E(\kappa,a)=[\mathsf H(\kappa,a)]\prod_{u\in\mathsf U}[\mathsf I(\kappa,a,u)].
\]
Indeed, $D\times P\times P=D_1\sqcup k_0(D_2)\sqcup k_1(D_2)$ (the remark after Definition~\ref{i3:def:kinds}); for $k=k_\iota(g)$ we have $\mathrm{en}^P_\pi(k,s,o)=y_{\iota+2s}(g,o)$, and since $n_\iota=w_\iota+4t$, every $j<n_\iota$ is either $<w_\iota$ or $w_\iota+4j'+r$ with unique $j'<t$, $r<4$; the equality of list $k_\iota(g)$ at index $w_\iota+4j'+r$ is $x^{g,o,j'}_\iota(r)=x^{g,o,j'}_{\iota+2}(r)$. All indices are $<n_\iota\le z$, and $t\le z$.

\emph{Splittings and digits.} Let $u=(g,o,j)$, $\mathsf a=[j<t(g,o,\kappa)]$ and $x=x^{g,o,j}(a)$ (any value if $\mathsf a$ fails). If $\mathsf a$ holds put $g_{\kappa,a,u}=(\psi_{\mathsf a_0}(x)+\psi_{\mathsf a_1}(x),\psi_{\mathsf b_0}(x),\psi_{\mathsf b_1}(x))$ and $g'_{\kappa,a,u}(\beta)=[\mathrm{ok}(\mathsf a,\beta)]\,\psi_{\ell(\beta)}(x)$; otherwise $g_{\kappa,a,u}=(1,0,0)$ and $g'_{\kappa,a,u}(\beta)=[\beta=0]$.

If $\mathsf a$ holds, $g_{\kappa,a,u}$ splits $[\mathsf I(\kappa,a,u)]=[x_0=x_2,\ x_1=x_3]$ by hypothesis; otherwise $[\mathsf I]=1$, and $(1,0,0)$ splits $1$ at level $i_1$ ($1,0\in\mathcal R_{[i_1,i_1+1)}$, $|1|_D=1\le2^m$). We check~\eqref{i5:eq:flags}. Let $\mathsf a$ hold.

For $\varsigma=\ast$ the admissible $\beta$ are $(0,0,\beta_\ast)$, valid with letters $\mathsf a_0,\mathsf a_1$, and the sum is $\psi_{\mathsf a_0}(x)+\psi_{\mathsf a_1}(x)$; for $\varsigma=0$ they are $(1,0,\beta_\ast)$, valid only for $\beta_\ast=0$, with letter $\mathsf b_0$; for $\varsigma=1$ they are $(0,1,\beta_\ast)$, valid only for $\beta_\ast=0$, with letter $\mathsf b_1$.

If $\mathsf a$ fails, the sum is $\sum_{\beta_\ast}[(0,0,\beta_\ast)=0]=1$ for $\varsigma=\ast$ and $0$ for $\varsigma\in\F$, since then $\beta\ne0$. If $\beta_0=\beta_1=1$, $\beta$ is neither valid nor $0$, so $g'_{\kappa,a,u}(\beta)=0$.

\emph{Next level.} The hypotheses of Lemma~\ref{i5:lem:level} hold with vertex set $X\times P$, $\mathsf Q=\mathsf H$, $|\mathsf U|=|D_2||X|z\le n_b$. It gives $V'$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\allowbreak\tau',\allowbreak V')$ and $\mathrm{Loc}_{\mathcal A^{+1},c,N}(V';\allowbreak E')$, $E'(\omega,a)=\allowbreak[\mathsf H(\bar\omega,a)]\allowbreak\prod_ug'_{\bar\omega,a,u}(\omega_u)$.

For $u=(g,o,j)$ with $j\ge t(g,o,\bar\omega)$ the factor is $[\omega_u=0]=[\mathrm{ok}(j<t,\omega_u)]$, and for $j<t$ it is $[\mathrm{ok}(j<t,\omega_u)]\psi_{\ell(\omega_u)}(x^{g,o,j}(a))$. Hence $E'=E^{\mathrm{grp}}$.
\end{proof}

\begin{lemma}[The quadratic estimate for two placements]\label{i5:lem:quad}
In the situation of Definition~\ref{i5:def:groups}(6), for every $\delta>0$,
\[
 \frac1{1279}\min_{b\in\F}W(b)\le(1+\delta)\Bigl(\frac1{640}\sum_{g\in G}\bigl(n_0(g)^2+n_1(g)^2\bigr)+|G|\Bigr)+(1+\delta^{-1})\sum_{g\in G}f(g)^2 .
\]
\end{lemma}
\begin{proof}
\emph{An inequality.} Let $c,J,w,s\in\R$ with $0\le J\le c$, $w,s\ge0$ and $\min(w,s)\le4$. Then
\begin{equation}\label{i5:eq:qnum}
 316(8c-J+w+s)^2+\tfrac{17}2\bigl(16c^2+(3c+5J)^2+16(w^2+s^2)\bigr)\le\tfrac{1279}2\bigl((4c+w)^2+(4c+s)^2\bigr)+10240 .
\end{equation}
Indeed, with $Z=8c+w+s$: $(Z-J)^2=Z^2-12cJ-J(4c+2w+2s-J)\le Z^2-12cJ$; $(3c+5J)^2=9c^2+30cJ+25J^2\le12c^2+64cJ$; and if $s\le4$, $2ws=\frac12(w^2+s^2)-\frac12(w-2s)^2+\frac32s^2\le\frac12(w^2+s^2)+24$ (symmetrically if $w\le4$). Hence the left side is at most
\[
 20462c^2+5056c(w+s)+610(w^2+s^2)-3248cJ+7584,
\]
while the right side is $20464c^2+5116c(w+s)+\frac{1279}2(w^2+s^2)+10240$; all terms compare since $c,w,s,J\ge0$.

\emph{No errors.} Let $f'\equiv0$ and let $S'_b,W'$ be the quantities of Definition~\ref{i5:def:groups}(6) for $(n_0,n_1,J,f')$. By $(A+B+C+D)^2\le(1+1+\frac1{16}+\frac1{16})(A^2+B^2+16C^2+16D^2)$ (Cauchy--Schwarz) and since $g\mapsto g^x,g^y$ are bijections,
\[
 4W'(1)\le\frac{17}2\sum_g\bigl(16t^2+C_0'(g^y)^2+16w_0(g^y)^2+16w_1(g^x)^2\bigr)=\frac{17}2\sum_g\bigl(16t^2+(3t+5J)^2+16w_0^2+16w_1^2\bigr),
\]
with $C_0'=3t+5J$. As $\min(w_0,w_1)=\min(n_0,n_1)-4t\le3$, \eqref{i5:eq:qnum} with $(c,J,w,s)=(t,J,w_0,w_1)$ and $n_\iota=4t+w_\iota$ gives
\begin{gather*}
 316W'(0)+4W'(1)\le\sum_g\Bigl(\frac{1279}2\bigl(n_0^2+n_1^2\bigr)+10240\Bigr),\\
 \min_bW'(b)\le\frac{316W'(0)+4W'(1)}{320}\le\frac{1279}{640}\sum_g(n_0^2+n_1^2)+32|G| .
\end{gather*}
\emph{Errors.} $S_0=S'_0$ and $S_1(g)=S'_1(g)+5f(g^y)$, with $S'_b\ge0$. By $2\cdot5S'\varphi\le\delta S'^2+25\delta^{-1}\varphi^2$, $S_b(g)^2\le(1+\delta)S'_b(g)^2+25(1+\delta^{-1})f(g^y)^2$, so $W(b)\le(1+\delta)W'(b)+25(1+\delta^{-1})\sum_gf(g)^2$ for $b\in\F$. Taking $b$ with $W'(b)=\min W'$ and dividing by $1279$,
\[
 \frac{\min_bW(b)}{1279}\le(1+\delta)\Bigl(\frac1{640}\sum_g(n_0^2+n_1^2)+\frac{32}{1279}|G|\Bigr)+\frac{25}{1279}(1+\delta^{-1})\sum_gf^2,
\]
which implies the claim.
\end{proof}

\begin{proposition}[Two placements of the groups]\label{i5:inp:cells}
Let $D,U$ be finite sets, $P=P(D,U)$, $D_1,D_2,\rho$ as in Definition~\ref{i3:def:kinds}, $Q^\star=D_1\sqcup D_2$, $r_q=640$ $(q\in D_1)$, $r_q=1279$ $(q\in D_2)$, and $c\in\N$. There is $c_3\in\N$ such that the following holds.

Let $\mathcal A$ be a state, $A$ a side family over $W$ with $A_{\epsilon,s,\varsigma}\in\mathcal F_{i_0+k}((\F\times[4])\sqcup[m(\epsilon,s)])$ for all $\epsilon,s,\varsigma$, and $\psi:\Sigma\times W^{[4]\times[4]}\to\mathcal R$ with~\eqref{it:eq:side} for all $\epsilon,s,x$.

Let $X,R,\Lambda,\pi,\mathrm{cl},n$ be as in Definition~\ref{i5:def:groups} with each $n(k,o,\cdot)$ $(z^{c+2},L_c(\mathcal A))$-decoded, $K,B,N\in\N$ with $n\le K$ and $2K\le z$, $R'$ as in Definition~\ref{i5:def:groups}(5), $\tau'$ a tagging of $R'$ and $V':\F^{R'}\times W^\Xi\to\mathcal R$, such that $\sum_{k,o}n(k,o,\bar\omega)\le B$ for every $\sigma_1$-sparse $\omega\in\F^{R'}$ and $\mathrm{Loc}_{\mathcal A,c,N}(V';E^{\mathrm{grp}})$ holds (vertex set $X\times P$).

Then there are a finite set $\Lambda''$ and list items $\nu(q,p,o,\omega)=(m,s,t,\mathrm{cl}'')$ over $\Lambda''$ $(q\in Q^\star$, $p\in[5]$, $o\in X$, $\omega\in\F^{R'})$ such that:
\begin{enumerate}
\item[(a)] each $\nu(q,p,o,\cdot)$ is $(z^{c_3+2},L_{c_3}(\mathcal A))$-decoded;
\item[(b)] $\mathrm{Loc}_{\mathcal A,c_3,N+c_3(B+|X|)}(V';E'')$ holds with vertex set $X$, indices $\Lambda''$ and
\[
 E''(\omega,a)=\bigl[\forall q,p,o,\ j\in[z],\ j<m:\ a_{\rho_{q,s}(o)}(\mathrm{cl}''(0,j))=a_{\rho_{q,t}(o)}(\mathrm{cl}''(1,j))\bigr],
\]
where $(m,s,t,\mathrm{cl}'')=\nu(q,p,o,\omega)$ inside the bracket;
\item[(c)] $m(\nu(q,p,o,\omega))\le2K$, and $\sum_{q,p,o}m(\nu(q,p,o,\omega))\le3\sum_{k,o}n(k,o,\bar\omega)$ for all $\omega$;
\item[(d)] for all $o\in X$ and $\omega\in\F^{R'}$,
\[
 \sum_{q\in Q^\star}\frac1{r_q}\Bigl(\sum_{p\in[5]}\mathrm{wt}(\nu(q,p,o,\omega))\Bigr)^2=\frac1{640}\sum_{k\in D_1}n(k,o,\bar\omega)^2+\frac1{1279}\min_{b\in\F}W_{o,\omega}(b).
\]
\end{enumerate}
\end{proposition}

The proof is given in the paragraph on two placements below (Lemmas~\ref{i7:lem:count}--\ref{i7:lem:cut}, Definition~\ref{i7:def:place}, Lemma~\ref{i7:lem:items}). In \cite[\S40.4]{abcQ} it is the paragraph on two placements: by~\eqref{it:eq:side} each factor $\psi_{\ell}(x^{g,o,j}(a))$ is a sum over auxiliary words of products of two side functions, which are moved with the data of their positions; at each $o$ the placement $b=b(o,\omega)$ minimizing $W_{o,\omega}$ is chosen, the data at $(o,(s,a',c'))$ are sent to $\pi_{a'}o$ for $b=0$ and to $\pi_{c'}o$ for $b=1$, the data at $(o,u)$ stay at $o$, and the joined lists of the paired kinds are written as five list items per kind with lengths $4t$, $4t$, $C_{1-b}$, $w_0$, $w_1$ at the kinds $g$ or $g^x,g^y$ (for $b=1$), the unpaired lists keeping their lengths up to an involution of $D_1$.

\begin{proof}[Proof of Proposition~\ref{i3:inp:star}]
Choose $\varepsilon>0$ with $(1+\varepsilon)^2=1+\delta$ and $t_\ast\in\N$ with $t_\ast\ge1+\delta$ and $t_\ast\ge2(1+\varepsilon)(1+\varepsilon^{-1})$. Let $c_3$ be given by Proposition~\ref{i5:inp:cells} for $(D,U,c)$, and $c_2$ by Lemma~\ref{i4:lem:norm} for $Q^\star$, the index set $[5]$ in place of $B$, $r$, $c_3$ and $\varepsilon$ (in place of $\delta$). Put
\[
 c'=2c_2+c_3+c+|P|+(t_\ast+3)|D_2|+t_\ast+18 .
\]
Let $\mathcal A,X,\pi,n_R,N,K,B,\Psi$ be as in the statement and let $R,\Lambda,\tau,\mathrm{cl},n,V$ be the lists along $\mathrm{en}^P_\pi$: $|R|\le n_R$, $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$, $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ for $E$ of~\eqref{i3:eq:glists}, each $n(k,o,\cdot)$ $(z^{c+2},L_c)$-decoded, $n\le K$, and $\sum_{k,o}n(k,o,\kappa)^2\le\Psi$ for $\sigma_1$-sparse $\kappa$.

\emph{Next level.} $c'(K+1)<z$ gives $n\le K<z$. Further $|R|\le n_R\le n_b$, $|X||P|L_c\le c'|X|L_{c'}\le n_b$, and $|D_2||X|z\le c'|X|L_{c'}\le n_b$ by $z\le L_1\le L_{c'}$ (Lemma~\ref{i4:lem:code}(1)). $\mathrm{Side}_{\mathcal F}(p,i_0+k)$ gives a side family $A$ with $A_{\epsilon,s,\varsigma}\in\mathcal F_{i_0+k+1}$ and $\psi$ satisfying $\mathrm{FC}_{D_{\mathcal F},i_0+k,p}(A)$.

Lemma~\ref{i5:lem:select4} gives $V'$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$ and $\mathrm{Loc}_{\mathcal A^{+1},c,N}(V';E^{\mathrm{grp}})$.

\emph{Sums.} Let $\omega\in\F^{R'}$ be $\sigma_1$-sparse for $\tau'$. Then $\bar\omega$ is $\sigma_1$-sparse for $\tau$, and by Cauchy--Schwarz
\[
 \Bigl(\sum_{k,o}n(k,o,\bar\omega)\Bigr)^2\le|D||P|^2|X|\sum_{k,o}n(k,o,\bar\omega)^2\le|X||D||P|^2\Psi\le B^2 ,
\]
so $\sum_{k,o}n(k,o,\bar\omega)\le B$. Only the digits $(u,\vartheta)$ $(u\in\mathsf U)$ carry the tag $(i_0+k,\vartheta)$, so $\#\{u:\omega(u,\vartheta)=1\}\le\sigma_1$ for $\vartheta\in\F$. Since $\ell(\omega_u)\in\{\mathsf b_0,\mathsf b_1\}$ requires $\omega(u,0)=1$ or $\omega(u,1)=1$, we get $\sum_{g,o}f(g,o,\omega)\le2\sigma_1$; with $f\le t\le z$,
\[
 \sum_{g,o}f(g,o,\omega)^2\le z\sum_{g,o}f(g,o,\omega)\le2z\sigma_1 .
\]
\emph{Items.} Proposition~\ref{i5:inp:cells} applies to $\mathcal A^{+1}$ (its word class is $\mathcal F_{i_0+k+1}$, and $L_c(\mathcal A^{+1})=L_c(\mathcal A)$), $A$, $\psi$, $X$, $R$, $\Lambda$, $\pi$, $\mathrm{cl}$, $n$, $K$, $B$, $N$, $\tau'$ and $V'$, since $2K\le c'(K+1)<z$. It gives $\Lambda''$ and items $\nu$ with (a)--(d).

Let $\omega$ be $\sigma_1$-sparse. By (d), Lemma~\ref{i5:lem:quad} (with $\varepsilon$ in place of $\delta$) at each $o$, the partition $D\times P\times P=D_1\sqcup k_0(D_2)\sqcup k_1(D_2)$ and the two bounds above,
\[
 \sum_{q,o}\frac1{r_q}\Bigl(\sum_p\mathrm{wt}(\nu(q,p,o,\omega))\Bigr)^2\le(1+\varepsilon)\Bigl(\frac{\Psi}{640}+|D_2||X|\Bigr)+2(1+\varepsilon^{-1})z\sigma_1=:\Psi'' .
\]
\emph{Redistribution.} Apply Lemma~\ref{i4:lem:norm} to $\mathcal A^{+1}$ with $Q^\star$, the index set $[5]$ in place of $B$, $r$, $X$, $\Omega=X$, $\mathrm{en}(q,b,o)=\rho_{q,b}(o)$ (injective in $o$), $R'$, $\Lambda''$, $\nu$, $2K$ in place of $K$, $N+c_3(B+|X|)$ in place of $N$, $M=3B$, $\Psi''$, $\tau'$ and $V'$.

Its hypotheses hold: $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$; (a), (b); $m\le2K$ and $\sum m\le3B$ by (c) and the sums above; $c_2(2K+1)\le2c_2(K+1)\le c'(K+1)<z$; and the bound $\Psi''$.

Since $D_r=D^\star$ and $\mathrm{en}_r((q,i),b,o)=\rho_{q,b}(o)=\mathrm{en}^\star_\pi((q,i),b,o)$ (Definition~\ref{i3:def:kinds}), we obtain
\[
 \mathrm{Lists}_{\mathcal A^{+1},c_2}[\mathrm{en}^\star_\pi]\bigl(|R'|,\ N+c_3(B+|X|)+18B,\ c_2(2K+1),\ (1+\varepsilon)\Psi''+c_2|X|\bigr).
\]
\emph{Constants.} $|R'|=|R|+3|D_2||X|z\le n_R+c'|X|z$; $N+c_3(B+|X|)+18B\le N+c'(B+|X|)$; $c_2(2K+1)\le c'(K+1)$; and
\[
 (1+\varepsilon)\Psi''+c_2|X|=(1+\delta)\frac{\Psi}{640}+\bigl((1+\delta)|D_2|+c_2\bigr)|X|+2(1+\varepsilon)(1+\varepsilon^{-1})z\sigma_1\le(1+\delta)\frac{\Psi}{640}+c'|X|+c'z\sigma_1 .
\]
Monotonicity (after Definition~\ref{i3:def:glists}) and $c_2\le c'$ give the assertion.
\end{proof}


\subsection{Counts, forms with a condition and the proof of Proposition~\ref{i3:inp:port}}\label{nf:heading299}
In this paragraph, we prove Proposition~\ref{i3:inp:port}. We show that counts of selector digits are decoded maps (Lemma~\ref{i6:lem:count}), extend Lemma~\ref{i4:lem:rewrite} to maps written with auxiliary words subject to a condition (Definition~\ref{i6:def:tform}, Lemma~\ref{i6:lem:rewrite}), replace translation conditions by the vertex functions of $\mathrm{Vert}_{\mathcal F}$ at the level $i_0+k$ (Lemma~\ref{i6:lem:vert}, through Lemma~\ref{i5:lem:level}), and distribute the resulting lists among the directions $\mathrm{Dir}(G_1,G)$ (Lemma~\ref{i6:lem:finish}, through Lemma~\ref{i4:lem:norm}).

The proof of Proposition~\ref{i3:inp:port} combines the lists of each direction along the fibres of $\varepsilon$, applies the joining property of Definition~\ref{it:def:join} in each fibre, and then these lemmas. The notation is that of the two preceding paragraphs; for a multigraph $\Gamma=(\mathsf V,P,\partial)$, $U_{P,z}=(P\times[z])\sqcup[z]$ as in Definition~\ref{i4:def:edge}. In \cite{abcQ} this is \S40.6.

\begin{lemma}[Decoded counts]\label{i6:lem:count}
Let $\mathcal A$ be a state, $R$ a finite set and $c,c'\in\N$.
\begin{enumerate}
\item For $r\in R$ the map $\kappa\mapsto\kappa_r$ is $(z^2,L_0)$-decoded.
\item Let $\nu:\F^R\to N$ be $(z^{c+2},L_c)$-decoded, $\iota$ a finite set with $|\iota|\le z^{c'}$, $r:\iota\to R$ and $f_j:N\times\F\to\N$ $(j\in\iota)$ with $\sum_jf_j(n,t_j)\le z^{c'}$ for all $n\in N$, $t\in\F^\iota$. Then $\kappa\mapsto\sum_{j\in\iota}f_j(\nu(\kappa),\kappa_{r_j})$ is $(z^{c''+2},L_{c''})$-decoded with $c''=3c+3c'+7$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Take $I=\{r\}$, $\mu(\kappa)=\kappa|_I$ and $\mathrm{dec}$ the identification $\F^I=\F$: $[y=\kappa_r]$ is the single factor $[x_r=y]$ read on $(x_r,y,y)$, of plain size $1\le L_0$, and $2^1\le z^2$.

(2) For $\iota=\emptyset$ the map is constant (Lemma~\ref{i4:lem:code}(2)). Otherwise write $\nu=\mathrm{dec}\circ\mu$ with $\mu:\F^R\to\F^I$ of graph size $\le L_c$ and $2^{|I|}\le z^{c+2}$, enumerate $\iota=\{j_1,\dots,j_n\}$, put $m=z^{c'}$, let $b\ge1$ be minimal with $2^b>m$ (so $2^b\le2m$) and $\mathrm{num}(s)=\sum_{i<b}s_i2^i$ for $s\in\F^{[b]}$. Put $S_l(\kappa)=\sum_{l'\le l}f_{j_{l'}}(\nu(\kappa),\kappa_{r_{j_{l'}}})\le m$ and
\[
 g_l(u,s,t)=\mathrm{num}^{-1}\bigl(\min(\mathrm{num}(s)+f_{j_l}(\mathrm{dec}(u),t),\,2^b-1)\bigr)\qquad(u\in\F^I,\ s\in\F^{[b]},\ t\in\F).
\]
Then $\mathrm{num}^{-1}(S_l(\kappa))=g_l\bigl(\mu(\kappa),\mathrm{num}^{-1}(S_{l-1}(\kappa)),\kappa_{r_{j_l}}\bigr)$ with $S_0=0$; hence, for $y\in\F^{[b]}$, with $s_0=0$ and $s_n=y$,
\[
 \bigl[y=\mathrm{num}^{-1}(S_n(x))\bigr]=\sum_{u\in\F^I}\ \sum_{s_1,\dots,s_{n-1}\in\F^{[b]}}[u=\mu(x)]\prod_{l=1}^n\bigl[s_l=g_l(u,s_{l-1},x_{r_{j_l}})\bigr],
\]
since the only nonzero term has $u=\mu(x)$ and $s_l=\mathrm{num}^{-1}(S_l(x))$ $(l<n)$. Represent $[u=\mu(x)]$ with at most $L_c$ auxiliary digits and factors, and each $[s_l=g_l(\cdot)]$ by Lemma~\ref{i2:lem:gsize}(a) with at most $(|I|+2b+1)2^{|I|+b+1}$ auxiliary digits and factors (for $l=1$ use the map $(u,t)\mapsto g_1(u,0,t)$); together with the auxiliary digits $u,s_1,\dots,s_{n-1}$ this is a representation as in the proof of Lemma~\ref{i2:lem:gsize}(b).

As $|I|<2^{|I|}\le z^{c+2}$, $b<2^b\le2z^{c'}$ and $n\le z^{c'}$, its plain size is at most
\[
\begin{aligned}
 L_c+|I|+nb+n\,2^{|I|+b+1}(|I|+2b+1)&\le L_c+3z^{2c+3c'+4}+24z^{2c+3c'+4}\\&\le L_c+2^5z^{2c+3c'+5}\le L_c+L_{2c+3c'+5}\le L_{c''}
\end{aligned}
\]
by Lemma~\ref{i4:lem:code}(1). Decode by $\mathrm{num}$; $2^b\le2z^{c'}\le z^{c''+2}$.
\end{proof}

\begin{definition}[Forms with a condition]\label{i6:def:tform}
Let $\mathcal A$ be a state, $\mathsf V,U,C'$ finite sets, $\Lambda$ a set, $m\in\N$ and $T:(W^{\Lambda\sqcup U})^{\mathsf V}\to\{0,1\}$. A map $g:(W^\Lambda)^{\mathsf V}\to\mathcal R$ has a \emph{$T$-form over $(U,C')$ with bound $m$} if there are subsets $\mathrm{lv}_v\subseteq U$ and maps $\mathrm{op}_{v,i}\in\mathcal W_{\mathcal A}(\Lambda\sqcup U)$ $(v\in\mathsf V,\ i\in C')$ with $\sum_v(\#\mathrm{lv}_v+\#\{i:\mathrm{op}_{v,i}\ne1\})\le m$ and, for all $x\in(W^\Lambda)^{\mathsf V}$,
\begin{equation}\label{i6:eq:tform}
 g(x)=\sum_{y\in(W^U)^{\mathsf V}}\prod_{v\in\mathsf V}\Bigl([\forall u\notin\mathrm{lv}_v:\ y_v(u)=0]\prod_{i\in C'}\mathrm{op}_{v,i}(x_v\sqcup y_v)\Bigr)\,T(x\sqcup y),
\end{equation}
where $(x\sqcup y)_v=x_v\sqcup y_v$.
\end{definition}

If $T(x\sqcup y)$ depends only on $y$ we write $T(y)$. An edge form with bounds $(N,n)$ (Definition~\ref{i4:def:edge}) is a $T$-form over $(U_{P,z},[z])$ with bound $N$ for $T(y)=[\forall p,\ j<n_p:\ y_{\partial(p,0)}(p,j)=y_{\partial(p,1)}(p,j)]$.

\begin{lemma}[Rewriting with forms]\label{i6:lem:rewrite}
Let $\mathcal A$ be a state, $\mathsf V,U,C',Q,\Omega,X,R,\Lambda$ finite sets, $c,c_1,c_2,N,N'\in\N$ with $|U|,|C'|\le z^{c_2}$, and $\mathrm{pl}:Q\times\mathsf V\times\Omega\to X$ with $o\mapsto\mathrm{pl}(q,v,o)$ injective for all $(q,v)$.

For $q\in Q$, $o\in\Omega$ and $\kappa\in\F^R$ let $g_{q,o,\kappa}:(W^\Lambda)^{\mathsf V}\to\mathcal R$ have a $T_{q,o,\kappa}$-form over $(U,C')$ with bound $m_{q,o,\kappa}$, given by $\mathrm{lv}_{q,o,\kappa,v}$ and $\mathrm{op}_{q,o,\kappa,v,i}$, such that the maps $\kappa\mapsto[u\in\mathrm{lv}_{q,o,\kappa,v}]$ and $\kappa\mapsto\mathrm{op}_{q,o,\kappa,v,i}$ are $(z^{c_1+2},L_{c_1})$-decoded for all $q,o,v,u,i$.

Let $\sum_{q,o}m_{q,o,\kappa}\le N'$ for every $\sigma_1$-sparse $\kappa$, $E_0:\F^R\times(W^\Lambda)^X\to\mathcal R$, and let $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ hold with vertex set $X$, indices $\Lambda$ and
\[
 E(\kappa,a)=E_0(\kappa,a)\prod_{q\in Q,\,o\in\Omega}g_{q,o,\kappa}\bigl(v\mapsto a_{\mathrm{pl}(q,v,o)}\bigr).
\]
Then $\mathrm{Loc}_{\mathcal A,c^\sharp,N+N'}(V;E^\sharp)$ holds with indices $\Lambda^\sharp=\Lambda\sqcup((Q\times\mathsf V)\times U)$, $c^\sharp=c+c_1+c_2+|Q||\mathsf V|+2$ and
\[
 E^\sharp(\kappa,a)=E_0(\kappa,a|_\Lambda)\prod_{q,o}T_{q,o,\kappa}\bigl(v\mapsto a_{\mathrm{pl}(q,v,o)}|_\Lambda\sqcup a_{\mathrm{pl}(q,v,o)}((q,v),\cdot)\bigr).
\]
\end{lemma}
\begin{proof}
Let $C,\mathrm{st},\mathrm{op}$ be the local data for $E$; for $x\in X$ and $(q,v)\in Q\times\mathsf V$ let $o_{q,v}(x)$ be the unique $o$ with $\mathrm{pl}(q,v,o)=x$, if it exists. Put $C^\sharp=C\sqcup((Q\times\mathsf V)\times C')$, $\mathrm{st}^\sharp=\mathrm{st}$ on $\Lambda$, $\mathrm{op}^\sharp(x,c,\kappa)(b)=\mathrm{op}(x,c,\kappa)(b|_\Lambda)$ $(c\in C)$ and, with $o=o_{q,v}(x)$,
\begin{gather*}
 \mathrm{st}^\sharp(x,((q,v),u),\kappa)=\begin{cases}\ast,&o\text{ exists and }u\in\mathrm{lv}_{q,o,\kappa,v},\\ \varnothing,&\text{otherwise},\end{cases}\\
 \mathrm{op}^\sharp(x,((q,v),i),\kappa)(b)=\begin{cases}\mathrm{op}_{q,o,\kappa,v,i}\bigl(b|_\Lambda\sqcup b((q,v),\cdot)\bigr),&o\text{ exists},\\ 1,&\text{otherwise}.\end{cases}
\end{gather*}
\emph{Bounds.} By Lemma~\ref{i4:lem:code}(1), $|\Lambda^\sharp|,|C^\sharp|\le L_c+|Q||\mathsf V|z^{c_2}\le L_c+L_{|Q||\mathsf V|+c_2}\le L_{c^\sharp}$. The new operations lie in $\mathcal F_{i_0+k}(\Lambda^\sharp)$ by Definition~\ref{wg:def:class}(a),(c).

The old maps keep their decodings; each new map is constant or a function of a $(z^{c_1+2},L_{c_1})$-decoded map, hence $(L_{c_1+2},L_{c_1+2})$-decoded (Lemma~\ref{i4:lem:code}(2), Lemma~\ref{it:lem:mono}(a)); as $c,c_1+2\le c^\sharp$, all are $(L_{c^\sharp},L_{c^\sharp})$-decoded.

For $\sigma_1$-sparse $\kappa$, since $(q,v,o)\mapsto(\mathrm{pl}(q,v,o),q,v)$ is injective, the active prescriptions and operations number at most $N+\sum_{q,o}m_{q,o,\kappa}\le N+N'$. The new prescriptions are $\ast$ or $\varnothing$, so every $\xi\in\Xi$ is still prescribed at exactly one $(x,i)$.

\emph{The identity.} Fix $\kappa$ and $\bar x\in W^\Xi$, and expand each $g_{q,o,\kappa}$ in~\eqref{it:eq:loc} by~\eqref{i6:eq:tform} with a summation variable $y_{q,o}\in(W^U)^{\mathsf V}$. Families $(y_{q,o,v})$ correspond bijectively to $b\in(W^{(Q\times\mathsf V)\times U})^X$ with $b_x((q,v),\cdot)=0$ whenever $o_{q,v}(x)$ does not exist, via $b_{\mathrm{pl}(q,v,o)}((q,v),\cdot)=y_{q,o,v}$.

For $a^\sharp=a\sqcup b$, the conditions $y_{q,o,v}(u)=0$ $(u\notin\mathrm{lv}_{q,o,\kappa,v})$ and $b_x((q,v),\cdot)=0$ ($o_{q,v}(x)$ undefined) are the prescriptions $\varnothing$ of $\mathrm{st}^\sharp$, and the factors $\mathrm{op}_{q,o,\kappa,v,i}(a_x\sqcup y_{q,o,v})$ at $x=\mathrm{pl}(q,v,o)$ are those of $\mathrm{op}^\sharp$.

Hence $V(\kappa,\bar x)$ is the sum~\eqref{it:eq:loc} for $(C^\sharp,\mathrm{st}^\sharp,\mathrm{op}^\sharp)$ with the last factor $E_0(\kappa,a^\sharp|_\Lambda)\prod_{q,o}T_{q,o,\kappa}(v\mapsto a_{\mathrm{pl}(q,v,o)}\sqcup b_{\mathrm{pl}(q,v,o)}((q,v),\cdot))=E^\sharp(\kappa,a^\sharp)$.
\end{proof}

For a finite set $G$ and $\mathrm{fl}:G\to\mathrm{Perm}(H)$ we use the multigraph $\mathrm{Tr}(\mathrm{fl})$ of Definition~\ref{it:def:join}: vertices $H$, edges $H\times G$, $\partial((v,\gamma),0)=v$, $\partial((v,\gamma),1)=\mathrm{fl}(\gamma)(v)$. Thus in~\eqref{it:eq:vertex} the vertex $v$ reads $\theta$ on the edge $(v,\gamma)$, which starts at $v$, and on the edge $(\mathrm{fl}(\gamma)^{-1}v,\gamma)$, which ends at $v$.

\begin{lemma}[Vertex functions at the next level]\label{i6:lem:vert}
Let $H$ be a finite abelian group, $G$ a finite set, $\mathrm{fl}:G\to\mathrm{Perm}(H)$, $\beta,\ell,c\in\N$, $n_\ast=\ell+1$, $n_0=n_1=2\beta|H|$, and $U_{\mathrm{fl}}=(H\times G)\times[z]$. There is $c_V\ge c$ such that the following holds.

Let $\mathcal A$ be an admissible state with $k<k^{\max}$ and $\mathrm{Vert}_{\mathcal F}(p,i_0+k;\mathrm{fl},\beta,\ell)$; let $X,X',R,\Lambda$ be finite, $\varepsilon:X'\times H\to X$ a bijection, $\tau$ a tagging of $R$, $V$ with $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$, $N,N'\in\N$, $r:X'\times\F^R\to\N$ with each $r(o,\cdot)$ $(z^{c+2},L_c)$-decoded, $\mathsf Q(\kappa,a)$ statements and $\mathrm{lb}:H\times([z]\times H)\times(\F\times[\beta])\to\Lambda$. For $\rho\in\N$ and $x\in(W^\Lambda)^H$ put
\[
 \begin{aligned}
 \mathsf T_\rho(x)=\bigl[&\forall(i,q)\in[z]\times H,\ i<\rho,\ v\in H,\ t<\beta:\\
 &x_v(\mathrm{lb}(v,(i,q),(1,t)))=x_{v+q}(\mathrm{lb}(v+q,(i,q),(0,t)))\bigr].
 \end{aligned}
\]
Assume $c_Vr(o,\kappa)\le z$, $|R|\le n_b$, $|X|L_{c_V}\le n_b$, $\sum_o(r(o,\kappa)+1)\le N'$ for $\sigma_1$-sparse $\kappa$, and $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ with vertex set $X$, indices $\Lambda$ and
\[
 E(\kappa,a)=[\mathsf Q(\kappa,a)]\prod_{o\in X'}\mathsf T_{r(o,\kappa)}(v\mapsto a_{\varepsilon(o,v)}).
\]
Let $R',\tau',\bar\omega$ be as in Lemma~\ref{i5:lem:level} for $\mathsf U=X'\times[z]\times H$ and $\mathsf B=\{\ast\}$.

Then there are $V'$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$ and $M:X'\times\F^{R'}\to\N$ with each $M(o,\cdot)$ $(z^{c_V+2},L_{c_V})$-decoded, $M(o,\omega)\le c_Vr(o,\bar\omega)$,
\[
 \sum_{o}M(o,\omega)^2\le2\sum_o\bigl(r(o,\bar\omega)\,|H|(\ell+1)\bigr)^2+c_Vz\sigma_1\qquad(\omega\ \sigma_1\text{-sparse for }\tau'),
\]
such that $\mathrm{Loc}_{\mathcal A^{+1},c_V,N+c_VN'}(V';E^{\mathrm V})$ holds with vertex set $X$, indices $\Lambda\sqcup(H\times U_{\mathrm{fl}})$ and, with $\partial$ of $\mathrm{Tr}(\mathrm{fl})$,
\[
 \begin{aligned}E^{\mathrm V}(\omega,a)=[\mathsf Q(\bar\omega,a|_\Lambda)]\prod_{o\in X'}\bigl[&\forall p\in H\times G,\ j<M(o,\omega):\\ &a_{\varepsilon(o,\partial(p,0))}(\partial(p,0),(p,j))=a_{\varepsilon(o,\partial(p,1))}(\partial(p,1),(p,j))\bigr].\end{aligned}
\]
\end{lemma}
\begin{proof}
Put $h=|H|$, $L'=\ell+1+2\beta h$, $c_S=3hL'+1$, $c_3=3c+3c_S+7$, $c_4=c+c_3+4$, $c_2=h|G|+4h+2$, $n_1=h(h^2|G|(\ell+1+4\beta h)+4h+1)$ and
\[
 c_V=c+c_4+c_2+h+2+n_1+h(\ell+1+4\beta h)+8h(2\beta h)^2 .
\]
For $x\in(W^\Lambda)^H$ and $\sigma=(i,q)\in\mathsf S:=[z]\times H$ let $x^\sigma\in(W^{\F\times[\beta]})^H$, $x^\sigma_v(b,t)=x_v(\mathrm{lb}(v,\sigma,(b,t)))$, and $i_1=i_0+k$.

\emph{Splittings.} For $q\in H$ let $A^q$ be a vertex family with $\mathrm{VR}_{D_{\mathcal F},i_1,p}(A^q;v\mapsto v+q)$ and $A^q_{s,v}\in\mathcal F_{i_1+1}$ (Definition~\ref{it:def:side}(3)), and let $\Phi^q_s(y)$ $(s\in\{\ast,0,1\})$ be the sum $g_s$ of~\eqref{it:eq:vertex} for $A^q$ at $y\in(W^{\F\times[\beta]})^H$; so $(\Phi^q_\ast,\Phi^q_0,\Phi^q_1)(y)$ splits $[\forall v,t:\ y_v(1,t)=y_{v+q}(0,t)]$ at level $i_1$ (for $D_{\mathcal F},p$).

For $\mathsf u=(o,\sigma)\in\mathsf U$, $\sigma=(i,q)$, let $\mathsf I(\kappa,a,\mathsf u)$ be the statement $i<r(o,\kappa)\Rightarrow\forall v,t:\ y_v(1,t)=y_{v+q}(0,t)$ for $y=(v\mapsto a_{\varepsilon(o,v)})^\sigma$; then $E(\kappa,a)=[\mathsf Q(\kappa,a)]\prod_{\mathsf u}[\mathsf I(\kappa,a,\mathsf u)]$. We write $\beta'\in\F^{\F\sqcup\mathsf B}$ as $(\beta'_0,\beta'_1,\beta'_\ast)$.

If $i<r(o,\kappa)$ put $g_{\kappa,a,\mathsf u}(s)=\Phi^q_s(y)$ and $g'_{\kappa,a,\mathsf u}(\beta')=[\#\{s:\beta'_s=1\}=1]\,\Phi^q_{s(\beta')}(y)$, $s(\beta')$ the $s$ with $\beta'_s=1$; otherwise $g_{\kappa,a,\mathsf u}=(1,0,0)$ and $g'_{\kappa,a,\mathsf u}(\beta')=[\beta'=0]$.

Then $g_{\kappa,a,\mathsf u}$ splits $[\mathsf I(\kappa,a,\mathsf u)]$ at level $i_1$ (for $i\ge r$ as in the proof of Lemma~\ref{i5:lem:select4}), and~\eqref{i5:eq:flags} holds: for $\varsigma=\ast$ the admissible $\beta'$ are $(0,0,\beta'_\ast)$, and the factor of $g'$ selects $\beta'_\ast=1$ if $i<r$ and $\beta'_\ast=0$ if $i\ge r$; for $\varsigma\in\F$ they have $\beta'_\varsigma=1$, $\beta'_{1-\varsigma}=0$, and the factor selects $\beta'_\ast=0$ if $i<r$ and nothing if $i\ge r$; if $\beta'_0=\beta'_1=1$ both factors vanish.

Since $|R|\le n_b$, $|X|L_c\le n_b$ and $|\mathsf U|=|X|z\le|X|L_{c_V}\le n_b$ (Lemma~\ref{i4:lem:code}(1)), Lemma~\ref{i5:lem:level} gives $V'$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$ and $\mathrm{Loc}_{\mathcal A^{+1},c,N}(V';E')$,
\[
 E'(\omega,a)=[\mathsf Q(\bar\omega,a)]\prod_{o\in X'}g_{o,\omega}\bigl(v\mapsto a_{\varepsilon(o,v)}\bigr),\qquad g_{o,\omega}(x)=\prod_{\sigma\in\mathsf S}g'_{(o,\sigma)}(\omega_{(o,\sigma)};x^\sigma),
\]
where $g'_{(o,(i,q))}(\beta';y)$ is $[\#\{s:\beta'_s=1\}=1]\Phi^q_{s(\beta')}(y)$ if $i<r(o,\bar\omega)$ and $[\beta'=0]$ otherwise.

\emph{Forms.} Fix $o,\omega$, write $r=r(o,\bar\omega)$, $\beta'_\sigma=\omega_{(o,\sigma)}$, and fix a total order of $\iota=\mathsf S\times\{\ast,0,1\}$. For $d=(\sigma,s)\in\iota$, $\sigma=(i,q)$, put
\[
 \mathrm{on}(d)=[i<r,\ \beta'_\sigma(s)=1],\quad\mathrm{wd}(d)=\mathrm{on}(d)\,n_s,\quad\mathrm{off}(d)=\sum_{d'<d}\mathrm{wd}(d'),\quad M(o,\omega)=\sum_{d\in\iota}\mathrm{wd}(d);
\]
let $\mathrm{bad}(\ast)$ be the statement $\exists(i,q),s:\ i\ge r,\ \beta'_{(i,q)}(s)=1$, and $\mathrm{bad}(\sigma)$, for $\sigma=(i,q)$, the statement $i<r$ and $\#\{s:\beta'_\sigma(s)=1\}\ne1$. If no $\mathrm{bad}(e)$ holds, $\beta'_\sigma=0$ for $i\ge r$, and for $i<r$ there is exactly one $d=(\sigma,s)$ with $\mathrm{on}(d)$; if some $\mathrm{bad}(e)$ holds, a factor of $g_{o,\omega}$ vanishes. Hence
\begin{equation}\label{i6:eq:gprod}
 g_{o,\omega}(x)=\prod_{e\in\{\ast\}\sqcup\mathsf S}[\neg\mathrm{bad}(e)]\prod_{d=((i,q),s):\ \mathrm{on}(d)}\Phi^q_s(x^{(i,q)}).
\end{equation}
Moreover
\[
 M(o,\omega)\le rh(n_\ast+n_0+n_1)=rh(\ell+1+4\beta h)\le c_Vr\le z,
\]
and the intervals $[\mathrm{off}(d),\mathrm{off}(d)+\mathrm{wd}(d))$ with $\mathrm{on}(d)$ partition $[M(o,\omega)]$. Put $C'=\iota\sqcup\{\ast\}\sqcup\mathsf S$, $T_{o,\omega}(y)=[\forall p\in H\times G,\ j<M(o,\omega):\ y_{\partial(p,0)}(p,j)=y_{\partial(p,1)}(p,j)]$ on $(W^{U_{\mathrm{fl}}})^H$,
\begin{gather*}
 \mathrm{lv}_v=\{(p,j):\ v\in\{\partial(p,0),\partial(p,1)\},\ j<M(o,\omega)\},\qquad\mathrm{op}_{v,e}=[\neg\mathrm{bad}(e)]\quad(e\in\{\ast\}\sqcup\mathsf S),\\
 \mathrm{op}_{v,d}(x_v\sqcup y_v)=A^q_{s,v}\Bigl(x^{(i,q)}_v\sqcup\bigl(((b,\gamma),t)\mapsto y_v\bigl((b=1\,?\,\mathrm{fl}(\gamma)^{-1}v:v,\ \gamma),\ \mathrm{off}(d)+t\bigr)\bigr)\Bigr),
\end{gather*}
for $d=((i,q),s)$ with $\mathrm{on}(d)$, and $\mathrm{op}_{v,d}=1$ if $\neg\mathrm{on}(d)$. These maps are admissible for $\mathcal A^{+1}$ by Definition~\ref{wg:def:class}(a),(c), and $\mathrm{op}_{v,d}$ reads $y_v$ only on $\mathrm{lv}_v$, since $\mathrm{off}(d)+t<M(o,\omega)$ for $t<n_s$. We claim that they form a $T_{o,\omega}$-form of $g_{o,\omega}$ over $(U_{\mathrm{fl}},C')$ with bound $n_1(r+1)$.

If some $\mathrm{bad}(e)$ holds, both sides of~\eqref{i6:eq:tform} vanish ($H\ne\emptyset$). Otherwise the $y$ with $y_v=0$ off $\mathrm{lv}_v$ and $T_{o,\omega}(y)=1$ correspond bijectively to $\theta\in W^{(H\times G)\times[M(o,\omega)]}$ by $y_v(p,j)=\theta_p(j)$ $(v$ an endpoint of $p$, $j<M(o,\omega))$, and $\theta$ corresponds bijectively to $(\theta^d)_{\mathrm{on}(d)}$, $\theta^d:H\times G\to W^{[n_s]}$, by $\theta^d_p(t)=\theta_p(\mathrm{off}(d)+t)$. Then
\[
 \prod_v\prod_{d}\mathrm{op}_{v,d}(x_v\sqcup y_v)=\prod_{d:\,\mathrm{on}(d)}\ \prod_vA^q_{s,v}\Bigl(x^{(i,q)}_v\sqcup\bigl(((b,\gamma),t)\mapsto\theta^d\bigl(b=1\,?\,\mathrm{fl}(\gamma)^{-1}v:v,\ \gamma\bigr)(t)\bigr)\Bigr),
\]
and summation over $(\theta^d)$ gives $\prod_{\mathrm{on}(d)}\Phi^q_s(x^{(i,q)})$ by~\eqref{it:eq:vertex}, i.e.~\eqref{i6:eq:gprod}. As $\#\mathrm{lv}_v\le h|G|M(o,\omega)$ ($v$ is an endpoint of at most $2|G|\le h|G|$ edges $p\in H\times G$ if $h\ge2$, and of the $|G|$ edges if $h=1$), $\#\{d:\mathrm{on}(d)\}\le3rh$ and $\#\{e:\mathrm{bad}(e)\}\le1+rh$, the bound is $\le h(h|G|\cdot rh(\ell+1+4\beta h)+4rh+1)\le n_1(r+1)$.

\emph{Decoding.} $|\iota|=3zh$ and $\sum_d\mathrm{wd}(d)\le3zhL'$ are $\le z^{c_S}$, as $3hL'\le2^{3hL'}\le z^{3hL'}$. The map $\omega\mapsto r(o,\bar\omega)$ is $(z^{c+2},L_c)$-decoded (compose with $\omega\mapsto\bar\omega$, as in the proof of Lemma~\ref{i5:lem:level}).

By Lemma~\ref{i6:lem:count}(2) the maps $\omega\mapsto\mathrm{off}(d)$, $\omega\mapsto M(o,\omega)$ and $\omega\mapsto\#\{((i,q),s):\ i\ge r(o,\bar\omega),\ \omega(o,(i,q),s)=1\}$ are $(z^{c_3+2},L_{c_3})$-decoded, and by Lemma~\ref{i6:lem:count}(1) the digits $\omega\mapsto\omega(o,\sigma,s)$ are $(z^2,L_0)$-decoded.

Each $[u\in\mathrm{lv}_v]$ is a function of $M(o,\cdot)$; $\mathrm{op}_{v,d}$ a function of $r(o,\bar\omega)$, $\omega(o,\sigma,s)$ and $\mathrm{off}(d)$; $[\neg\mathrm{bad}(\ast)]$ a function of the last count; $[\neg\mathrm{bad}(\sigma)]$ a function of $r(o,\bar\omega)$ and three digits. By Lemma~\ref{i4:lem:code}(1),(3) and Lemma~\ref{it:lem:mono}(a) all are $(z^{c_4+2},L_{c_4})$-decoded. Finally
\[
 |U_{\mathrm{fl}}|=h|G|z\le z^{c_2},\qquad |C'|=4zh+1\le z^{c_2}.
\]

\emph{Rewriting.} For $\sigma_1$-sparse $\omega$, $\bar\omega$ is $\sigma_1$-sparse, so $\sum_on_1(r(o,\bar\omega)+1)\le n_1N'$. Lemma~\ref{i6:lem:rewrite} for $\mathcal A^{+1}$ with $Q=\{\ast\}$, $\mathsf V=H$, $\Omega=X'$, $\mathrm{pl}(\ast,v,o)=\varepsilon(o,v)$, the forms above, $c,c_4,c_2$, $E_0(\omega,a)=[\mathsf Q(\bar\omega,a)]$ and $n_1N'$ in place of $N'$ gives $\mathrm{Loc}_{\mathcal A^{+1},c+c_4+c_2+h+2,N+n_1N'}(V';E^{\mathrm V})$, where $(\{\ast\}\times H)\times U_{\mathrm{fl}}$ is identified with $H\times U_{\mathrm{fl}}$; monotonicity gives the constants $c_V$.

\emph{The lengths.} $M(o,\cdot)$ is $(z^{c_3+2},L_{c_3})$-decoded and $M(o,\omega)\le c_Vr(o,\bar\omega)$. Let $\omega$ be $\sigma_1$-sparse for $\tau'$ and $\varphi_o=\#\{((i,q),b)\in\mathsf S\times\F:\ i<r(o,\bar\omega),\ \omega(o,(i,q),b)=1\}$.

Only the digits $(\mathsf u,b)$ $(\mathsf u\in\mathsf U)$ carry the tag $(i_1,b)$, so $\sum_o\varphi_o\le2\sigma_1$; and $\varphi_o\le2rh\le2zh$. The $d=(\sigma,\ast)$ with $\mathrm{on}(d)$ number $\le rh$, so $M(o,\omega)\le rh(\ell+1)+2\beta h\varphi_o$ and
\[
 \sum_oM(o,\omega)^2\le\sum_o\Bigl(2\bigl(rh(\ell+1)\bigr)^2+2(2\beta h)^2\varphi_o\cdot2zh\Bigr)\le2\sum_o\bigl(rh(\ell+1)\bigr)^2+8h(2\beta h)^2z\sigma_1 .\qedhere
\]
\end{proof}

\begin{lemma}[Distribution among the directions of $\mathrm{Dir}(G_1,G)$]\label{i6:lem:finish}
Let $H,D,G_1,G$ be finite sets with $G_1,G\ne\emptyset$, $\mathrm{pt}:D\times\F\to H$ injective, $g=(g_i)_{i\in G_1\sqcup G}$ with $g_i\in\mathrm{Perm}(H)$, and $c\in\N$. There is $c_F\in\N$ such that the following holds.

Let $\mathcal A$ be a state, $X,X',R,\Lambda$ finite sets, $\varepsilon:X'\times H\to X$ a bijection, $\pi':D\to\mathrm{Perm}(X')$, $\tau$ a tagging of $R$, $V$ with $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$, $\mathrm{ne}:D\times X'\times\F^R\to\N$, $\mathrm{be}:X'\times\F^R\times(H\times(G_1\sqcup G))\to\N$, $\mathrm{ce}:D\times\F\times[z]\to\Lambda$, $\mathrm{cm}:H\times((H\times(G_1\sqcup G))\times[z])\to\Lambda$, $K,N,M\in\N$ and $\Psi\in\R$ such that each $\mathrm{ne}(d,o,\cdot)$ and $\mathrm{be}(o,\cdot,p)$ is $(z^{c+2},L_c)$-decoded, $\mathrm{ne},\mathrm{be}\le K$, $c_F(K+1)<z$, $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ holds with vertex set $X$, indices $\Lambda$ and
\begin{multline*}
 E(\kappa,a)=\bigl[\forall d,o,\ j<\mathrm{ne}(d,o,\kappa):\ a_{\varepsilon(o,\mathrm{pt}(d,0))}(\mathrm{ce}(d,0,j))=a_{\varepsilon(\pi'_do,\mathrm{pt}(d,1))}(\mathrm{ce}(d,1,j))\bigr]\\
 \cdot\bigl[\forall o,\ p=(u,i),\ j<\mathrm{be}(o,\kappa,p):\ a_{\varepsilon(o,u)}(\mathrm{cm}(u,(p,j)))=a_{\varepsilon(o,g_iu)}(\mathrm{cm}(g_iu,(p,j)))\bigr],
\end{multline*}
and for every $\sigma_1$-sparse $\kappa$, $\sum_{d,o}\mathrm{ne}(d,o,\kappa)+\sum_{o,p}\mathrm{be}(o,\kappa,p)\le M$ and
\[
 \sum_{d,o}\mathrm{ne}(d,o,\kappa)^2+\sum_o\Bigl(|G_1|\sum_{u,\,i\in G_1}\mathrm{be}(o,\kappa,(u,i))^2+|G|\sum_{u,\,i\in G}\mathrm{be}(o,\kappa,(u,i))^2\Bigr)\le\Psi .
\]
Then there are $\mathrm{pm}:\mathrm{Dir}(G_1,G)\times H\to\mathrm{Perm}(X')$ with values in $\{\mathrm{id}\}\cup\{\pi'_d:d\in D\}$ and $\mathrm{fl}':\mathrm{Dir}(G_1,G)\to\mathrm{Perm}(H)$ such that, for $\pi^\natural_\varkappa(\varepsilon(o,u))=\varepsilon(\mathrm{pm}(\varkappa,u)(o),\mathrm{fl}'_\varkappa(u))$,
\[
 \mathrm{Lists}_{\mathcal A,c_F}\Bigl(\pi^\natural;\ |R|,\ N+6M,\ c_F(K+1),\ \frac{2\Psi}{|G_1||G|}+c_F|X|\Bigr).
\]
\end{lemma}
\begin{proof}
Let $Q=\{\ast\}\sqcup G_1\sqcup G$, $r_\ast=|G_1||G|$, $r_i=|G|$ $(i\in G_1)$, $r_i=|G_1|$ $(i\in G)$, and let $c_F$ be the constant of Lemma~\ref{i4:lem:norm} for $Q$, a one-point set in place of $B$, $r$, $c$ and $\delta=1$. Then $D_r=\mathrm{Dir}(G_1,G)$.

Let $\mathrm{fl}\in\mathrm{Perm}(H)$ exchange $\mathrm{pt}(d,0)$ and $\mathrm{pt}(d,1)$ for every $d\in D$ and fix all other points (well defined since $\mathrm{pt}$ is injective); let $\mathrm{pm}_\ast(u)=\pi'_d$ if $u=\mathrm{pt}(d,0)$ and $\mathrm{pm}_\ast(u)=\mathrm{id}$ if $u\notin\mathrm{pt}(D\times\{0\})$.

Put $\pi^\natural_\ast(\varepsilon(o,u))=\varepsilon(\mathrm{pm}_\ast(u)(o),\mathrm{fl}(u))$ and $\pi^\natural_i(\varepsilon(o,u))=\varepsilon(o,g_iu)$ $(i\in G_1\sqcup G)$, permutations of $X$, and $\mathrm{en}(q,0,x)=x$, $\mathrm{en}(q,1,x)=\pi^\natural_q(x)$. Fix $i_0\in G_1$, write $g_i^0u=u$, $g_i^1u=g_iu$, and define list items (one for each $(q,x)$), for $x=\varepsilon(o,u)$,
\begin{gather*}
 \nu(\ast,x,\kappa)=\begin{cases}\bigl(\mathrm{ne}(d,o,\kappa),0,1,(b,j)\mapsto\mathrm{ce}(d,b,j)\bigr),&u=\mathrm{pt}(d,0),\\ \bigl(0,0,1,(b,j)\mapsto\mathrm{cm}(u,((u,i_0),0))\bigr),&u\notin\mathrm{pt}(D\times\{0\}),\end{cases}\\
 \nu(i,x,\kappa)=\bigl(\mathrm{be}(o,\kappa,(u,i)),0,1,(b,j)\mapsto\mathrm{cm}(g_i^bu,((u,i),j))\bigr)\qquad(i\in G_1\sqcup G).
\end{gather*}
Since $\pi^\natural_\ast(\varepsilon(o,\mathrm{pt}(d,0)))=\varepsilon(\pi'_do,\mathrm{pt}(d,1))$ and $\pi^\natural_i(\varepsilon(o,u))=\varepsilon(o,g_iu)$, the condition of Lemma~\ref{i4:lem:norm} for $(\mathrm{en},\nu)$ and $\Omega=X$ is $E$.

Each item is a function of some $\mathrm{ne}(d,o,\cdot)$ or $\mathrm{be}(o,\cdot,(u,i))$ or constant, hence $(z^{c+2},L_c)$-decoded; the lengths are $\le K$ and their sum is $\le M$ for sparse $\kappa$; all weights equal the lengths; and every $(d,o)$ occurs at exactly one $x=\varepsilon(o,\mathrm{pt}(d,0))$. Hence, for sparse $\kappa$,
\[
 \sum_{q,x}\frac{\mathrm{wt}(\nu(q,x,\kappa))^2}{r_q}=\frac{\sum_{d,o}\mathrm{ne}^2}{|G_1||G|}+\sum_{o,u,\,i\in G_1}\frac{\mathrm{be}^2}{|G|}+\sum_{o,u,\,i\in G}\frac{\mathrm{be}^2}{|G_1|}\le\frac{\Psi}{|G_1||G|}.
\]
Lemma~\ref{i4:lem:norm} gives $\mathrm{Lists}_{\mathcal A,c_F}[\mathrm{en}_r](|R|,\allowbreak N+6M,\allowbreak c_F(K+1),\allowbreak 2\Psi/(|G_1||G|)+c_F|X|)$ with $\mathrm{en}_r((q,j),b,x)=\mathrm{en}(q,b,x)$, i.e.\ lists $\mathrm{Lists}_{\mathcal A,c_F}(\pi^\natural;\dots)$ for $\pi^\natural_{(q,j)}=\pi^\natural_q$ (Definition~\ref{i3:def:glists}(1)).

This is the assertion with $\mathrm{pm}((\ast,j),u)=\mathrm{pm}_\ast(u)$, $\mathrm{fl}'_{(\ast,j)}=\mathrm{fl}$, $\mathrm{pm}((i,j),u)=\mathrm{id}$ and $\mathrm{fl}'_{(i,j)}=g_i$ $(i\in G_1\sqcup G)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{i3:inp:port}]
Write $h=|H|$, $\mathrm{pt}:D\times\F\to H$ for the injection, $P_0=(D\times\F)\times H$, $\Gamma_f=\mathrm{Tr}(f)$ (edges $H\times G_1$), $Y_\rho=([\rho]\times H)\times\F\times[\beta]$ $(\rho\in\N)$ and $U_f=Y_z\sqcup U_{H\times G_1,z}$; let $C_J$ be the constant of $\mathrm J(f;|G|,\beta,\ell+1,\lambda)$. Put
\begin{gather*}
 c_1=h(c+2)+c,\quad c_a=c+c_1+(2h+2)|D|+2h+4,\quad c_2=|P_0|(c+2)+c,\\ c_f=2\beta h+h|G_1|+2,\quad c_b=c_a+c_2+c_f+h+2,
\end{gather*}
let $c_V\ge c_b$ be the constant of Lemma~\ref{i6:lem:vert} for $H,G,\mathrm{fl},\beta,\ell$ and $c_b$, $c_F$ by Lemma~\ref{i6:lem:finish} for $(H,D,G_1,G,\mathrm{pt},g,c_V)$ with $g_i=f_i$ $(i\in G_1)$, $g_\gamma=\mathrm{fl}(\gamma)$ $(\gamma\in G)$, and put $m_\ast=h+(c_V+1)C_J(|P_0|+1)$,
\begin{gather*}
 c_N=22(h+1)+2hC_J(2\beta h+1)+c_V(2C_J+1)+6+12hC_J(|G_1|+|G|c_V),\\
 c'=c_F(m_\ast+1)+c_N+4C_J+|G_1||G|c_F+2|G|^2hc_V+11h+c_V\bigl(C_J(|P_0|+1)+1\bigr)+3 .
\end{gather*}
Let $\mathcal A,X,X',\pi,(\pi',\varepsilon,v),n_R,N,K,B,\Psi$ satisfy the hypotheses, and let $R,\Lambda,\tau,\mathrm{cl},n,V$ be the lists: $|R|\le n_R$, $\mathrm{Sel}_{\mathfrak P,k}(f;\tau,V)$, $\mathrm{Loc}_{\mathcal A,c,N}(V;E)$ for $E$ of~\eqref{it:eq:lists}, each $n(d,x,\cdot)$ $(z^{c+2},L_c)$-decoded, $n\le K$, and $\sum_{d,x}n(d,x,\kappa)^2\le\Psi$ for $\sigma_1$-sparse $\kappa$.

For such $\kappa$, by Cauchy--Schwarz, $(\sum_{d,x}n)^2\le|D||X|\Psi\le B^2$, so $\sum_{d,x}n(d,x,\kappa)\le B$. Also $|X'|\le|X|$.

\emph{Step 1: one list per direction and fibre.} Let $\Gamma_1$ have vertices $\mathsf V_1=(\F\times H)\sqcup\F$ and edges $P_1=\{\star\}\sqcup(\F\times H)$, $\partial(\star,b)=b$, $\partial((b,u),0)=(b,u)$, $\partial((b,u),1)=b$. For $d\in D$ and $s\in\N^H$ let $|s|=\sum_us_u$ and
\[
 g_{d,s}(x)=\bigl[\forall u\in H,\ j<s_u:\ x_{(0,u)}(\mathrm{cl}(d,0,j))=x_{(1,u)}(\mathrm{cl}(d,1,j))\bigr]\qquad(x\in(W^\Lambda)^{\mathsf V_1}).
\]
For $J_s=\{(u,j):j<s_u\}$, Lemma~\ref{wg:lem:loccalc}(6) gives the transports $(0,u)\leadsto0$ along the edges $(0,u)$, $0\leadsto1$ along $\star$ and $1\leadsto(1,u)$ along the edges $(1,u)$, each with first bound $3|s|$; by Lemma~\ref{wg:lem:loccalc}(7) twice, $g_{d,s}$ is $(11|s|,\mathrm{ld}_s)$-local on $\Gamma_1$ with $\mathrm{ld}_s(\star)=|s|$, $\mathrm{ld}_s((b,u))=s_u$.

Apply Lemma~\ref{i4:lem:rewrite} with $\Gamma_1$, $Q=D$, $\Omega=X'$, $\mathrm{pl}(d,(b,u),o)=\mathrm{en}_\pi(d,b,\varepsilon(o,u))$, $\mathrm{pl}(d,b,o)=\varepsilon(\mathrm{en}_{\pi'}(d,b,o),\mathrm{pt}(d,b))$, $T=\N^H$, $\nu_{d,o}(\kappa)=(n(d,\varepsilon(o,u),\kappa))_{u\in H}$, $g_{d,s}$, $\mathrm{ld}_s$, $m_{d,s}=11|s|$, $E_0=1$ and $11B$ in place of $N'$.

The hypotheses hold: $\mathrm{pl}$ is injective in $o$; $\nu_{d,o}$ is $(z^{c_1+2},L_{c_1})$-decoded (Lemma~\ref{i4:lem:code}(3)); $|\nu_{d,o}(\kappa)|\le hK$ and $11hK<c'(K+1)<z$; $\sum_{d,o}11|\nu_{d,o}(\kappa)|=11\sum_{d,x}n(d,x,\kappa)\le11B$ for sparse $\kappa$; and $E(\kappa,a)=\prod_{d,o}g_{d,\nu_{d,o}(\kappa)}(w\mapsto a_{\mathrm{pl}(d,w,o)})$, since $\mathrm{pl}(d,(0,u),o)=\varepsilon(o,u)$ runs over $X$ and $\mathrm{pl}(d,(1,u),o)=\pi_d(\varepsilon(o,u))$.

This gives $\mathrm{Loc}_{\mathcal A,c_a,N+22(h+1)B}(V;E_1)$ with indices $\Lambda_1=\Lambda\sqcup((D\times\mathsf V_1)\times U_{P_1,z})$ and $E_1$ the conjunction of the edge equalities of $\Gamma_1$ in each copy $(d,o)$. For the edge $\star$ they read, with $N_{d,o}(\kappa)=\sum_un(d,\varepsilon(o,u),\kappa)$ and $\mathrm{ce}(d,b,j)=((d,b),(\star,j))$,
\[
 \mathrm{comb}(\kappa,a)=\bigl[\forall d,o,\ j<N_{d,o}(\kappa):\ a_{\varepsilon(o,\mathrm{pt}(d,0))}(\mathrm{ce}(d,0,j))=a_{\varepsilon(\pi'_do,\mathrm{pt}(d,1))}(\mathrm{ce}(d,1,j))\bigr].
\]
For the edge $(b,u)$ of the copy $(d,o)$ they compare $a_{\mathrm{en}_\pi(d,b,\varepsilon(o,u))}$ and $a_{\varepsilon(\mathrm{en}_{\pi'}(d,b,o),\mathrm{pt}(d,b))}$ at indices $j<n(d,\varepsilon(o,u),\kappa)$. By~\eqref{i3:eq:lift}, $\mathrm{en}_\pi(d,b,\varepsilon(o,u))=\varepsilon(o_1,u_1)$ with $o_1=\mathrm{en}_{\pi'}(d,b,o)$, $u_1=u+b\,v_d(o)$, and $(o,u)\mapsto(o_1,u_1)$ is a bijection of $X'\times H$.

Put $e(p,0)=u_1$, $e(p,1)=\mathrm{pt}(d,b)$ and $\mathrm{al}(o_1,\kappa,p)=n(d,\varepsilon(o,u),\kappa)$ for $p=((d,b),u_1)\in P_0$, and let $\mathrm{ci}(o_1,p,0,j)=((d,(b,u)),((b,u),j))$, $\mathrm{ci}(o_1,p,1,j)=((d,b),((b,u),j))$. Then $E_1=\mathrm{comb}\cdot\mathrm{fib}$ with
\[
 \mathrm{fib}(\kappa,a)=\bigl[\forall o\in X',\ p\in P_0,\ j<\mathrm{al}(o,\kappa,p):\ a_{\varepsilon(o,e(p,0))}(\mathrm{ci}(o,p,0,j))=a_{\varepsilon(o,e(p,1))}(\mathrm{ci}(o,p,1,j))\bigr].
\]
We record: (i) each $\mathrm{al}(o,\cdot,p)$ is one of the maps $n(d,x,\cdot)$, so $\mathrm{al}(o,\cdot)=(\mathrm{al}(o,\cdot,p))_p$ is $(z^{c_2+2},L_{c_2})$-decoded; (ii) $\sum_{o,p}\phi(\mathrm{al}(o,\kappa,p))=2\sum_{d,x}\phi(n(d,x,\kappa))$ for every $\phi:\N\to\R$, as $(o,u)\mapsto(o_1,u_1)$ is bijective for each $(d,b)$; (iii) $\#\{p:e(p,0)=u\}=2|D|\le h$ and $\#\{p:e(p,1)=u\}\le h$ for $u\in H$, by injectivity of $\mathrm{pt}$; (iv) $\mathrm{al}\le K$ and $N_{d,o}\le hK$.

\emph{Step 2: joining in the fibres.} For $s\in\N^{P_0}$ let $|s|=\sum_ps_p$, $J_s=\{(p,j):j<s_p\}$ and $a_{(p,j)}=e(p,0)$, $b_{(p,j)}=e(p,1)$. By $\mathrm J(f;|G|,\beta,\ell+1,\lambda)$ choose $r(s)\in\N$ and $\mathrm{be}(s):H\times G_1\to\N$ with $r(s),\mathrm{be}(s)\le C_J(|s|+1)$ and the maps $g^\sharp$ of Definition~\ref{it:def:join}.

By (iii) and Cauchy--Schwarz, $\#\{(p,j):e(p,0)=u\}^2=(\sum_{p:e(p,0)=u}s_p)^2\le h\sum_{p:e(p,0)=u}s_p^2$, and likewise for $e(p,1)$; hence
\begin{equation}\label{i6:eq:J}
 |G_1|\sum_{u,i}\mathrm{be}(s)(u,i)^2+|G|^2h\bigl(r(s)h(\ell+1)\bigr)^2\le2\lambda h\sum_ps_p^2+C_J .
\end{equation}
Let $o\in X'$ and $s$ with $C_J(|s|+1)\le z$, and $h_{o,s}(x)=[\forall p,\ j<s_p:\ x_{e(p,0)}(\mathrm{ci}(o,p,0,j))=x_{e(p,1)}(\mathrm{ci}(o,p,1,j))]$ on $(W^{\Lambda_1})^H$. The joining property (for $\mathcal W_{\mathcal A}$, $\Lambda_1$ and the indices $\mathrm{ci}(o,p,0,j)$, $\mathrm{ci}(o,p,1,j)$ on $J_s$) gives $g^\sharp$ on $(W^{\Lambda_1\sqcup Y_{r(s)}})^H$, $(C_J(|s|+1),\mathrm{be}(s))$-local on $\Gamma_f$, with~\eqref{wg:eq:join}.

By Lemma~\ref{i4:lem:edge} $g^\sharp$ has an edge form with bounds $(hC_J(|s|+1),\mathrm{be}(s))$. Inserting it into~\eqref{wg:eq:join} and combining the summation variables $y\in(W^{Y_{r(s)}})^H$ and $y'\in(W^{U_{H\times G_1,z}})^H$ into one family over $U_f$ ($Y_{r(s)}\subseteq Y_z$ as $r(s)\le z$, the family vanishing on $Y_z\setminus Y_{r(s)}$), $h_{o,s}$ has a $T_{s}$-form over $(U_f,[z])$ with $\mathrm{lv}'_v=Y_{r(s)}\sqcup\mathrm{lv}_v$, the operations of the edge form (relabelled by Definition~\ref{wg:def:class}(a)), bound $h|Y_{r(s)}|+hC_J(|s|+1)\le h(2\beta h+1)C_J(|s|+1)$ and
\[
 \begin{aligned}T_{s}(y)=&\bigl[\forall p\in H\times G_1,\ j<\mathrm{be}(s)(p):\ y_{\partial(p,0)}(p,j)=y_{\partial(p,1)}(p,j)\bigr]\\&\cdot\bigl[\forall(i,q),\ i<r(s),\ v,\ t<\beta:\ y_v((i,q),1,t)=y_{v+q}((i,q),0,t)\bigr].\end{aligned}
\]
For $s=\mathrm{al}(o,\kappa)$ we have
\[
 C_J(|s|+1)\le C_J(|P_0|+1)(K+1)\le z.
\]
Apply Lemma~\ref{i6:lem:rewrite} with $Q=\{\ast\}$, $\mathsf V=H$, $\Omega=X'$, $\mathrm{pl}(\ast,v,o)=\varepsilon(o,v)$, $g_{\ast,o,\kappa}=h_{o,\mathrm{al}(o,\kappa)}$ with these forms (functions of $\mathrm{al}(o,\cdot)$, hence decoded with $c_2$), $|U_f|=2\beta hz+(h|G_1|+1)z\le z^{c_f}$, $E_0=\mathrm{comb}$, and $N''=2hC_J(2\beta h+1)(B+|X|)$ in place of $N'$; indeed, by (ii), $\sum_oh(2\beta h+1)C_J(|\mathrm{al}(o,\kappa)|+1)\le h(2\beta h+1)C_J(2B+|X'|)\le N''$ for sparse $\kappa$.

Since $\mathrm{fib}=\prod_oh_{o,\mathrm{al}(o,\kappa)}(v\mapsto a_{\varepsilon(o,v)})$, this gives $\mathrm{Loc}_{\mathcal A,c_b,N+22(h+1)B+N''}(V;E_2)$ with indices $\Lambda_2=\Lambda_1\sqcup(H\times U_f)$ and
\[
 E_2(\kappa,a)=\mathrm{comb}(\kappa,a|_{\Lambda_1})\cdot\prod_{o\in X'}\mathrm{tr}_o(\kappa,a)\cdot\prod_{o\in X'}\mathsf T_{r(\mathrm{al}(o,\kappa))}\bigl(v\mapsto a_{\varepsilon(o,v)}\bigr),
\]
where $\mathrm{tr}_o(\kappa,a)=[\forall p=(u,i)\in H\times G_1,\ j<\mathrm{be}(\mathrm{al}(o,\kappa))(p):\ a_{\varepsilon(o,u)}(u,(p,j))=a_{\varepsilon(o,f_iu)}(f_iu,(p,j))]$ and $\mathsf T_\rho$ is as in Lemma~\ref{i6:lem:vert} with
\[
 \mathrm{lb}(v,(i,q),(b,t))=(v,((i,q),b,t))\in H\times Y_z.
\]

\emph{Step 3: vertex functions.} Apply Lemma~\ref{i6:lem:vert} with $c_b$, $\Lambda_2$, $r(o,\kappa)=r(\mathrm{al}(o,\kappa))$ (a function of $\mathrm{al}(o,\cdot)$, decoded with $c_2\le c_b$), $\mathsf Q=\mathrm{comb}\cdot\prod_o\mathrm{tr}_o$ and $N'=(2C_J+1)(B+|X|)$.

Its hypotheses hold: $\mathrm{Vert}_{\mathcal F}(p,i_0+k;\mathrm{fl},\beta,\ell)$; $c_Vr(o,\kappa)\le c_VC_J(|P_0|+1)(K+1)\le c'(K+1)<z$; $|R|\le n_R\le n_b$; $|X|L_{c_V}\le c'(B+|X|)L_{c'}\le n_b$; and $\sum_o(r(o,\kappa)+1)\le C_J(2B+|X'|)+|X'|\le N'$ for sparse $\kappa$.

It gives $R',\tau'$ with $|R'|=|R|+3|X|z$, $V'$ with $\mathrm{Sel}_{\mathfrak P,k+1}(f;\tau',V')$, lengths $M(o,\omega)$ and $\mathrm{Loc}_{\mathcal A^{+1},c_V,N_V}(V';E^{\mathrm V})$, $N_V=N+22(h+1)B+N''+c_VN'$, where $E^{\mathrm V}$ is $\mathrm{comb}(\bar\omega,\cdot)\prod_o\mathrm{tr}_o(\bar\omega,\cdot)$ times the edge equalities of $\mathrm{Tr}(\mathrm{fl})$ in each fibre with lengths $M(o,\omega)$ and indices $(v,(p,j))\in H\times U_{\mathrm{fl}}$.

\emph{Step 4: distribution.} Apply Lemma~\ref{i6:lem:finish} to $\mathcal A^{+1}$, $g$, $R',\tau',V'$, the indices of $E^{\mathrm V}$, $\mathrm{ne}(d,o,\omega)=N_{d,o}(\bar\omega)$, $\mathrm{be}(o,\omega,(u,i))=\mathrm{be}(\mathrm{al}(o,\bar\omega))(u,i)$ $(i\in G_1)$, $\mathrm{be}(o,\omega,(u,\gamma))=M(o,\omega)$ $(\gamma\in G)$, $\mathrm{ce}$ of Step~1, $\mathrm{cm}(v,(p,j))=(v,(p,j))$ (in $H\times U_f$ for $p\in H\times G_1$, in $H\times U_{\mathrm{fl}}$ for $p\in H\times G$), $K_F=m_\ast(K+1)$, $M_F=B+2hC_J(|G_1|+|G|c_V)(B+|X|)$, $N_V$ and
\[
 \Psi_F=(8\lambda+1)h\Psi+2C_J|X|+|G|^2hc_Vz\sigma_1 .
\]
The condition of Lemma~\ref{i6:lem:finish} is $E^{\mathrm V}$, since $g_iu=f_iu$ $(i\in G_1)$ and $g_\gamma u=\partial((u,\gamma),1)$ in $\mathrm{Tr}(\mathrm{fl})$. The maps $\mathrm{ne},\mathrm{be}$ are decoded with $c_1,c_2,c_V\le c_V$.

By (iv), $\mathrm{ne}\le hK$, $\mathrm{be}\le C_J(|P_0|K+1)$ on $H\times G_1$ and $M\le c_VC_J(|P_0|K+1)$, so all are $\le K_F$, and
\[
 c_F(K_F+1)\le c_F(m_\ast+1)(K+1)\le c'(K+1)<z.
\]
Let $\omega$ be $\sigma_1$-sparse for $\tau'$; then $\bar\omega$ is $\sigma_1$-sparse for $\tau$. By (ii),
\[
 \begin{aligned}\sum_{d,o}\mathrm{ne}+\sum_{o,p}\mathrm{be}&\le\sum_{d,x}n+\sum_oh\bigl(|G_1|+|G|c_V\bigr)C_J\bigl(|\mathrm{al}(o,\bar\omega)|+1\bigr)\\&\le B+h(|G_1|+|G|c_V)C_J(2B+|X|)\le M_F .\end{aligned}
\]
For the quadratic sum write $\kappa=\bar\omega$, $s_o=\mathrm{al}(o,\kappa)$, $w_o=|G_1|\sum_{u,i}\mathrm{be}(s_o)(u,i)^2$, $A_o=r(s_o)h(\ell+1)$. By Cauchy--Schwarz over $u\in H$,
\[
 \sum_{d,o}N_{d,o}(\kappa)^2\le h\sum_{d,x}n(d,x,\kappa)^2\le h\Psi.
\]
By~\eqref{i6:eq:J}, (ii) and Lemma~\ref{i6:lem:vert},
\begin{align*}
 \sum_o\bigl(w_o+|G|\cdot h|G|M(o,\omega)^2\bigr)&\le\sum_o\bigl(w_o+2|G|^2hA_o^2\bigr)+|G|^2hc_Vz\sigma_1\\&\le2\sum_o\bigl(w_o+|G|^2hA_o^2\bigr)+|G|^2hc_Vz\sigma_1\\
 &\le4\lambda h\sum_{o,p}\mathrm{al}(o,\kappa,p)^2+2C_J|X'|+|G|^2hc_Vz\sigma_1\\&\le8\lambda h\Psi+2C_J|X|+|G|^2hc_Vz\sigma_1 .
\end{align*}
Hence the quadratic sum of Lemma~\ref{i6:lem:finish} is $\le\Psi_F$. That lemma gives $\mathrm{pm}$ with values in $\{\mathrm{id}\}\cup\{\pi'_d\}$, $\mathrm{fl}'$ and $\mathrm{Lists}_{\mathcal A^{+1},c_F}(\pi^\natural;|R'|,N_V+6M_F,c_F(K_F+1),\Psi')$ with $\Psi'=2\Psi_F/(|G_1||G|)+c_F|X|$.

\emph{Constants.} $|R'|\le n_R+c'|X|z$; $N_V+6M_F\le N+c_N(B+|X|)\le N+c'(B+|X|+\sigma_1)$; $c_F(K_F+1)\le c'(K+1)$; $c_F\le c'$; and
\[
 |G_1||G|\Psi'=(16\lambda+2)h\Psi+(4C_J+|G_1||G|c_F)|X|+2|G|^2hc_Vz\sigma_1\le(16\lambda+2)|H|\Psi+c'|X|+c'z\sigma_1 .
\]
Monotonicity (after Definition~\ref{i3:def:glists}) gives the assertion.
\end{proof}


\subsection{Two placements and the proof of Proposition~\ref{i5:inp:cells}}\label{nf:heading300}
In this paragraph, we prove Proposition~\ref{i5:inp:cells}. We extend the decoded counts of Lemma~\ref{i6:lem:count} to digit tuples (Lemma~\ref{i7:lem:count}), compute the numbers of auxiliary words of the side functions (Lemma~\ref{i7:lem:letters}), write the factor of $E^{\mathrm{grp}}$ attached to one group of four vertices as a form with a condition in the sense of Definition~\ref{i6:def:tform} (Lemma~\ref{i7:lem:cut}), define the two placements and the list items (Definition~\ref{i7:def:place}) and identify the transported condition with the simultaneous conditions (Lemma~\ref{i7:lem:items}).

The proof of Proposition~\ref{i5:inp:cells} applies Lemma~\ref{i6:lem:rewrite} and Lemma~\ref{i4:lem:transport}. The notation is that of Definitions~\ref{it:def:side}, \ref{i3:def:kinds} and~\ref{i5:def:groups}; $\mathrm v(\epsilon,\varsigma,\tau)$ is the vertex map of Definition~\ref{it:def:side}(1), so that $\mathrm v(\epsilon,\varsigma,1)=2\varsigma$ and $\mathrm v(\epsilon,\varsigma,0)\in\{1,3\}$. In \cite{abcQ} this is the paragraph on two placements in \S40.4.

\begin{lemma}[Decoded counts of digit tuples]\label{i7:lem:count}
Let $\mathcal A$ be a state, $R,\mathsf B$ finite sets with $|\mathsf B|\le3$, $c,c'\in\N$, $\nu:\F^R\to N$ a $(z^{c+2},L_c)$-decoded map, $\iota$ a finite set with $|\iota|\le z^{c'}$, $r:\iota\times\mathsf B\to R$ and $f_j:N\times\F^{\mathsf B}\to\N$ $(j\in\iota)$ with $\sum_jf_j(n,t_j)\le z^{c'}$ for all $n\in N$ and $t\in(\F^{\mathsf B})^\iota$.

Then $\kappa\mapsto\sum_{j\in\iota}f_j\bigl(\nu(\kappa),\kappa_{r(j,\cdot)}\bigr)$, where $\kappa_{r(j,\cdot)}=(\kappa_{r(j,\beta)})_{\beta\in\mathsf B}$, is $(z^{c''+2},L_{c''})$-decoded with $c''=3c+3c'+10$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{i6:lem:count}(2) applies with $t\in\F^{\mathsf B}$ in place of $t\in\F$ in the definition of $g_l$ and $x_{r(j_l,\cdot)}$ in place of $x_{r_{j_l}}$. By Lemma~\ref{i2:lem:gsize}(a) the factor $[s_l=g_l(u,s_{l-1},x_{r(j_l,\cdot)})]$ is represented with at most $(|I|+2b+|\mathsf B|)2^{|I|+b+|\mathsf B|}$ auxiliary digits and factors. With $|I|<2^{|I|}\le z^{c+2}$, $b<2^b\le2z^{c'}$, $n\le z^{c'}$, $|\mathsf B|\le3$ and $z\ge2$,
\begin{gather*}
 |I|+2b+3\le z^{c+2}+4z^{c'}+3\le8z^{c+c'+2},\\
 n\,2^{|I|+b+3}(|I|+2b+3)\le z^{c'}\cdot z^{c+2}\cdot2z^{c'}\cdot8\cdot8z^{c+c'+2}=128z^{2c+3c'+4},
\end{gather*}
and the plain size is at most
\[
 L_c+|I|+nb+128z^{2c+3c'+4}\le L_c+131z^{2c+3c'+4}\le L_c+2^{2c+3c'+8}z^{2c+3c'+8}\le L_c+L_{2c+3c'+8}\le L_{c''}
\]
by Lemma~\ref{i4:lem:code}(1). Decode by $\mathrm{num}$; $2^b\le2z^{c'}\le z^{c''+2}$.
\end{proof}

\begin{lemma}[Numbers of auxiliary words]\label{i7:lem:letters}
Let $t\in\N$, $\ell_j\in\Sigma$ $(j<t)$, $J=\#\{j:\ell_j=\mathsf a_1\}$ and $f=\#\{j:\ell_j\in\{\mathsf b_0,\mathsf b_1\}\}$. Then
\[
 \sum_{j<t}m(1,\ell_j)=8t-J,\qquad\sum_{j<t}m(0,\ell_j)=3t+5J+5f,\qquad m(\epsilon,\ell_j)\le8 .
\]
\end{lemma}
\begin{proof}
By Definition~\ref{it:def:side}(1), $m(1,\ell)=7$ for $\ell=\mathsf a_1$ and $m(1,\ell)=8$ otherwise; $m(0,\ell)=3$ for $\ell=\mathsf a_0$ and $m(0,\ell)=8$ otherwise. Hence the sums are $8t-J$ and $8t-5\#\{j:\ell_j=\mathsf a_0\}=8t-5(t-J-f)$.
\end{proof}

\begin{lemma}[Two cuts of a group]\label{i7:lem:cut}
Let $\mathcal A$ be a state, $A$ a side family over $W$ with $A_{\epsilon,s,\varsigma}\in\mathcal W_{\mathcal A}((\F\times[4])\sqcup[m(\epsilon,s)])$ and $\psi:\Sigma\times W^{[4]\times[4]}\to\mathcal R$ with~\eqref{it:eq:side} for all $\epsilon,s,x$.

Let $\Lambda$ be a set, $\epsilon\in\F$, $t\in\N$ with $8t\le z$, $\ell_j\in\Sigma$ $(j<t)$, $\mathsf o$ a statement and $\mathrm{cl}_v:[z]\to\Lambda$ $(v\in[4])$. For $x\in(W^\Lambda)^{[4]}$ and $j<t$ put $x^{(j)}_v(r)=x_v(\mathrm{cl}_v(4j+r))$ $(v,r\in[4])$, and
\[
 M=\sum_{j<t}m(\epsilon,\ell_j),\qquad\rho_j=\sum_{j'<j}m(\epsilon,\ell_{j'}),\qquad v'_\varsigma=\mathrm v(\epsilon,\varsigma,0)\quad(\varsigma\in\F).
\]
Let $U_\sharp=\F\times[z]$, $C_\sharp=\{\ast\}\sqcup[z]$, $\mathrm{lv}_0=\mathrm{lv}_2=\{(0,p):p<4t\}\cup\{(1,p):p<M\}$, $\mathrm{lv}_1=\mathrm{lv}_3=\emptyset$, $\mathrm{op}_{0,\ast}=[\mathsf o]$ (a constant map), and for $\varsigma\in\F$, $j<t$, $\eta\in W^{\Lambda\sqcup U_\sharp}$,
\[
 \mathrm{op}_{2\varsigma,j}(\eta)=A_{\epsilon,\ell_j,\varsigma}\Bigl(\bigl((1,r)\mapsto\eta(\mathrm{cl}_{2\varsigma}(4j+r)),\ (0,r)\mapsto\eta(0,4j+r)\bigr)\sqcup\bigl(i\mapsto\eta(1,\rho_j+i)\bigr)\Bigr);
\]
all other $\mathrm{op}_{v,i}$ are $1$. Then
\[
 g(x)=[\mathsf o]\prod_{j<t}\psi_{\ell_j}\bigl(x^{(j)}\bigr)
\]
has a $T$-form over $(U_\sharp,C_\sharp)$ with bound $26t+1$, given by $\mathrm{lv}_v$ and $\mathrm{op}_{v,i}$, where
\[
 T(x\sqcup y)=\bigl[\forall\varsigma\in\F,\ p<4t:\ y_{2\varsigma}(0,p)=x_{v'_\varsigma}(\mathrm{cl}_{v'_\varsigma}(p))\bigr]\,\bigl[\forall p<M:\ y_0(1,p)=y_2(1,p)\bigr].
\]
\end{lemma}
\begin{proof}
\emph{Admissibility and bound.} All indices lie in $[z]$: $4j+r<4t\le z$ and $\rho_j+i<M\le8t\le z$ (Lemma~\ref{i7:lem:letters}). So $\mathrm{op}_{2\varsigma,j}$ is $A_{\epsilon,\ell_j,\varsigma}$ composed with a map of indices $(\F\times[4])\sqcup[m(\epsilon,\ell_j)]\to\Lambda\sqcup U_\sharp$, hence in $\mathcal W_{\mathcal A}(\Lambda\sqcup U_\sharp)$ by Definition~\ref{wg:def:class}(a); the constants $0,1$ are admissible by Definition~\ref{wg:def:class}(c). Further
\[
 \sum_v\bigl(\#\mathrm{lv}_v+\#\{i:\mathrm{op}_{v,i}\ne1\}\bigr)\le2(4t+M)+2t+1\le2(4t+8t)+2t+1=26t+1 .
\]
\emph{The identity.} If $\mathsf o$ fails, both sides of~\eqref{i6:eq:tform} vanish, since $\mathrm{op}_{0,\ast}=0$. Let $\mathsf o$ hold. Put $S=\{(j,i):j<t,\ i<m(\epsilon,\ell_j)\}$; then $(j,i)\mapsto\rho_j+i$ is a bijection $S\to[M]$. For $\theta\in W^S$ define $Y(\theta)\in(W^{U_\sharp})^{[4]}$ by
\[
 Y(\theta)_{2\varsigma}(0,p)=x_{v'_\varsigma}(\mathrm{cl}_{v'_\varsigma}(p))\ (p<4t),\qquad Y(\theta)_{2\varsigma}(1,\rho_j+i)=\theta_{j,i}\ ((j,i)\in S),
\]
and $Y(\theta)_v(u)=0$ for all other $(v,u)$. Let $y\in(W^{U_\sharp})^{[4]}$ satisfy $y_v(u)=0$ for $u\notin\mathrm{lv}_v$ and $T(x\sqcup y)=1$. Then $y_1=y_3=0$, $y_{2\varsigma}(0,p)$ is prescribed by $T$ for $p<4t$ and vanishes for $p\ge4t$, $y_{2\varsigma}(1,p)=0$ for $p\ge M$, and $y_0(1,p)=y_2(1,p)$ for $p<M$; hence $y=Y(\theta)$ with $\theta_{j,i}=y_0(1,\rho_j+i)$.

Conversely every $Y(\theta)$ satisfies these conditions, and $\theta\mapsto Y(\theta)$ is injective. So the sum in~\eqref{i6:eq:tform} runs over $y=Y(\theta)$, $\theta\in W^S$. At $y=Y(\theta)$, for $j<t$, $r\in[4]$ and $\varsigma\in\F$: $x_{2\varsigma}(\mathrm{cl}_{2\varsigma}(4j+r))=x^{(j)}_{\mathrm v(\epsilon,\varsigma,1)}(r)$ and $y_{2\varsigma}(0,4j+r)=x^{(j)}_{\mathrm v(\epsilon,\varsigma,0)}(r)$, so
\[
 \mathrm{op}_{2\varsigma,j}(x_{2\varsigma}\sqcup y_{2\varsigma})=A_{\epsilon,\ell_j,\varsigma}\Bigl(\bigl((\tau,r)\mapsto x^{(j)}_{\mathrm v(\epsilon,\varsigma,\tau)}(r)\bigr)\sqcup\theta_{j,\cdot}\Bigr),\qquad\theta_{j,\cdot}=(\theta_{j,i})_{i<m(\epsilon,\ell_j)} .
\]
Since $W^S=\prod_{j<t}W^{[m(\epsilon,\ell_j)]}$, the right side of~\eqref{i6:eq:tform} is
\[
 \sum_{\theta\in W^S}\prod_{j<t}\prod_{\varsigma\in\F}A_{\epsilon,\ell_j,\varsigma}\Bigl(\bigl((\tau,r)\mapsto x^{(j)}_{\mathrm v(\epsilon,\varsigma,\tau)}(r)\bigr)\sqcup\theta_{j,\cdot}\Bigr)=\prod_{j<t}\psi_{\ell_j}\bigl(x^{(j)}\bigr)=g(x)
\]
by~\eqref{it:eq:side} for $\epsilon$.
\end{proof}

\begin{definition}[Placements and list items]\label{i7:def:place}
Let $D,U,P,D_1,D_2,\rho,X,R,\Lambda,\pi,\mathrm{cl},n,z,R'$ be as in Proposition~\ref{i5:inp:cells}, $o\in X$ and $\omega\in\F^{R'}$.
\begin{enumerate}
\item For $g\in D_2$ let $n_\iota,t,w_\iota$ be as in Definition~\ref{i5:def:groups}(2) at $(g,o,\bar\omega)$, $\ell_j=\ell(\omega_{(g,o,j)})$, $M_\epsilon(g,o,\omega)=\sum_{j<t}m(\epsilon,\ell_j)$ $(\epsilon\in\F)$, $\mathsf o_{g,o}(\omega)$ the statement $\forall j\in[z]:\mathrm{ok}(j<t,\omega_{(g,o,j)})$, and $\mathrm{cl}^{g,o,\omega}_v(p)=\mathrm{cl}(k_{\iota_v}(g),s_v,w_{\iota_v}+p)$ if $w_{\iota_v}+p<z$, $\mathrm{cl}^{g,o,\omega}_v(p)=\mathrm{cl}(k_{\iota_v}(g),s_v,0)$ otherwise $(v\in[4],\ p\in[z])$.

By Lemma~\ref{i7:lem:letters}, $M_1(g,o,\omega)=C_1(g)$ and $M_0(g,o,\omega)=C_0(g)$ for the quantities $C_b$ of $W_{o,\omega}$ (Definition~\ref{i5:def:groups}(6)).
\item $b(o,\omega)=1$ if $W_{o,\omega}(1)<W_{o,\omega}(0)$ and $b(o,\omega)=0$ otherwise; $\epsilon(o,\omega)=1-b(o,\omega)$. Thus
\[
 W_{o,\omega}(b(o,\omega))=\min_{b\in\F}W_{o,\omega}(b).
\]
\item For $p\in P$ and $b\in\F$ put $p^b=(s,c',a')$ if $b=1$ and $p=(s,a',c')\in\F\times D\times D$, and $p^b=p$ otherwise; then $(p^b)^b=p$ and $\pi^P_{p^1}=\pi_{c'}$ for $p=(s,a',c')$. The \emph{placement} is $\mathrm{pl}(\omega,(o,p))=(\pi^P_{p^b}(o),(p,p^b))\in X\times(P\times P)$ with $b=b(o,\omega)$.
\item $\Lambda^\sharp=\Lambda\sqcup((D_2\times[4])\times(\F\times[z]))$ and $\Lambda''=(P\times P)\times\Lambda^\sharp$. For $g'\in D_2$ let $P_v(g')\in P$ be the second component of $y_v(g',o)$ (Definition~\ref{i5:def:groups}(1)), and for $\lambda\in\Lambda^\sharp$ put $[v,\lambda]_{g',b}=((P_v(g'),P_v(g')^b),\lambda)\in\Lambda''$.
\item Let $b=b(o,\omega)$, $\epsilon=1-b$. For $g'\in D_2$ the \emph{five lists} of $(g',o,\omega)$ are the tuples $L_p=(m;v,v';\ell_0,\ell_1)$, $p\in[5]$, with $\ell_0,\ell_1:[z]\to\Lambda^\sharp$, all cell data of~(1) taken at $(g',o,\omega)$ and $\mathrm{cl}_v=\mathrm{cl}^{g',o,\omega}_v$:
\begin{align*}
 L_0&=\bigl(4t;\ 0,\mathrm v(\epsilon,0,0);\ j\mapsto((g',0),(0,j)),\ j\mapsto\mathrm{cl}_{\mathrm v(\epsilon,0,0)}(j)\bigr),\\
 L_1&=\bigl(4t;\ 2,\mathrm v(\epsilon,1,0);\ j\mapsto((g',2),(0,j)),\ j\mapsto\mathrm{cl}_{\mathrm v(\epsilon,1,0)}(j)\bigr),\\
 L_2&=\bigl(M_\epsilon;\ 0,2;\ j\mapsto((g',0),(1,j)),\ j\mapsto((g',2),(1,j))\bigr),\\
 L_{3+\iota}&=\bigl(w_\iota;\ \iota,\iota+2;\ j\mapsto\mathrm{cl}(k_\iota(g'),0,j),\ j\mapsto\mathrm{cl}(k_\iota(g'),1,j)\bigr)\qquad(\iota\in\F).
\end{align*}
\item Put $h_{0,p}(g)=g$ $(p\in[5])$, $(h_{1,p}(g))_{p\in[5]}=(g^y,g,g^y,g^y,g^x)$ and
\[
\begin{gathered} (\sigma_{0,p})_{p\in[5]}=((0,0),(1,1),(0,1),(0,1),(1,0)),\\ (\sigma_{1,p})_{p\in[5]}=((0,0),(1,0),(0,1),(0,1),(1,0)).\end{gathered}
\] For $g\in D_2$ and $p\in[5]$ let $g'=h_{b,p}(g)$, $(m;v,v';\ell_0,\ell_1)$ the list $L_p$ of $(g',o,\omega)$ and $(s,t)=\sigma_{b,p}$; the \emph{item} is
\[
 \nu(g,p,o,\omega)=\bigl(m,s,t,\mathrm{cl}''\bigr),\qquad\mathrm{cl}''(0,j)=[v,\ell_0(j)]_{g',b},\quad\mathrm{cl}''(1,j)=[v',\ell_1(j)]_{g',b}.
\]
\item For $k=(d,p_1,p_2)\in D_1$ let $b'=b(\pi_do,\omega)$ and $k^\ast=(d,p_1^b,p_2^{b'})\in D_1$. The items are $\nu(k,0,o,\omega)=(n(k^\ast,o,\bar\omega),0,1,\mathrm{cl}'')$ with $\mathrm{cl}''(0,j)=((p_1^b,p_1),\mathrm{cl}(k^\ast,0,j))$, $\mathrm{cl}''(1,j)=((p_2^{b'},p_2),\mathrm{cl}(k^\ast,1,j))$, and $\nu(k,p,o,\omega)=(0,0,0,\mathrm{cl}''_0)$ for $p\ne0$, with a fixed $\mathrm{cl}''_0:\F\times[z]\to\Lambda''$.
\end{enumerate}
\end{definition}

Here $k^\ast\in D_1$ since $p\mapsto p^b$ preserves $\F\times D\times D$ and $U$; for fixed $o$ the map $k\mapsto k^\ast$ is an involution of $D_1$, and for fixed $(b,p)$ the map $h_{b,p}$ is an involution of $D_2$.

\begin{lemma}[The transported condition]\label{i7:lem:items}
In the situation of Definition~\ref{i7:def:place}, let $\omega\in\F^{R'}$, $\hat a\in(W^{\Lambda''})^X$, and define $a\in(W^{\Lambda^\sharp})^{X\times P}$ by $a_y=\hat a_{\hat x}(\varpi,\cdot)$ for $(\hat x,\varpi)=\mathrm{pl}(\omega,y)$. For $(g,o)\in D_2\times X$ let $\mathsf L(g,o)$ be the statement: for all $p\in[5]$ and $j\in[z]$ with $j<m$, $a_{y_v(g,o)}(\ell_0(j))=a_{y_{v'}(g,o)}(\ell_1(j))$, where $(m;v,v';\ell_0,\ell_1)$ is the list $L_p$ of $(g,o,\omega)$.

Let $\mathsf H_1$ be the part of $\mathsf H(\bar\omega,a|_\Lambda)$ (Definition~\ref{i5:def:groups}(3)) concerning the kinds $k\in D_1$. Then
\[
 [\mathsf H_1]\prod_{g,o}[\mathsf L(g,o)]=\bigl[\forall q,p,o,\ j\in[z],\ j<m:\ \hat a_{\rho_{q,s}(o)}(\mathrm{cl}''(0,j))=\hat a_{\rho_{q,t}(o)}(\mathrm{cl}''(1,j))\bigr],
\]
with $(m,s,t,\mathrm{cl}'')=\nu(q,p,o,\omega)$ inside the bracket. Moreover, with $b=b(o,\omega)$,
\[
 \sum_{p\in[5]}\mathrm{wt}(\nu(g,p,o,\omega))=S_b(g)\quad(g\in D_2),\qquad\sum_{p\in[5]}\mathrm{wt}(\nu(k,p,o,\omega))=n(k^\ast,o,\bar\omega)\quad(k\in D_1),
\]
where $S_b$ is the quantity of Definition~\ref{i5:def:groups}(6) for $W_{o,\omega}$.
\end{lemma}
\begin{proof}
\emph{Places.} Let $g'=(a',b',c',u')\in D_2$, $b=b(o,\omega)$, and write $y_v=y_v(g',o)$. By Definition~\ref{i7:def:place}(3),(4), $a_{y_v}(\lambda)=\hat a_{\pi_{e_v}(o)}([v,\lambda]_{g',b})$ for $\lambda\in\Lambda^\sharp$, where
\[
 (e_0,e_1,e_2,e_3)=(a',b',b',a')\ \ (b=0),\qquad(e_0,e_1,e_2,e_3)=(c',c',b',a')\ \ (b=1).
\]
Indeed $y_0=(o,(0,a',c'))$, $y_1=(o,(1,b',c'))$ are placed by $\pi^P_{P_v^b}$, which is $\pi_{a'},\pi_{b'}$ for $b=0$ and $\pi_{c'},\pi_{c'}$ for $b=1$, while $y_2=(\pi_{b'}o,u')$, $y_3=(\pi_{a'}o,u')$ are placed by $\pi^P_{u'}=\mathrm{id}$, and $u'^b=u'$ for every value of $b$ at $\pi_{b'}o,\pi_{a'}o$.

\emph{Paired kinds.} Let $g=(a_0,b_0,c_0,u_0)\in D_2$ and $p\in[5]$, $g'=h_{b,p}(g)$, $(s,t)=\sigma_{b,p}$, and $(m;v,v';\ell_0,\ell_1)=L_p$ for $(g',o,\omega)$. We claim $\pi_{e_v}=\rho_{g,s}$ and $\pi_{e_{v'}}=\rho_{g,t}$, where $\rho_{g,0}=\pi_{a_0}$, $\rho_{g,1}=\pi_{b_0}$ (Definition~\ref{i3:def:kinds}).

For $b=0$, $\epsilon=1$, $g'=g$, $\mathrm v(1,0,0)=3$, $\mathrm v(1,1,0)=1$ and $e=(a_0,b_0,b_0,a_0)$; the pairs $(v,v')$ of $L_0,\dots,L_4$ are $(0,3),(2,1),(0,2),(0,2),(1,3)$, with $(e_v,e_{v'})=(a_0,a_0),(b_0,b_0),(a_0,b_0),(a_0,b_0),(b_0,a_0)$.

For $b=1$, $\epsilon=0$, $\mathrm v(0,0,0)=1$, $\mathrm v(0,1,0)=3$, the pairs are $(0,1),(2,3),(0,2),(0,2),(1,3)$ with $e(g')=(c',c',b',a')$: for $g'=g^y=(c_0,b_0,a_0,u_0)$ $(p=0,2,3)$ this gives $(a_0,a_0),(a_0,b_0),(a_0,b_0)$; for $g'=g$ $(p=1)$, $(e_2,e_3)=(b_0,a_0)$; for $g'=g^x=(a_0,c_0,b_0,u_0)$ $(p=4)$, $(e_1,e_3)=(b_0,a_0)$.

In all cases this is $(\rho_{g,s},\rho_{g,t})$ with $(s,t)=\sigma_{b,p}$. Hence the equality of the item $\nu(g,p,o,\omega)$ at $j$ is the equality $a_{y_v(g',o)}(\ell_0(j))=a_{y_{v'}(g',o)}(\ell_1(j))$ of the list $L_p$ of $(g',o,\omega)$. As $h_{b,p}$ is a bijection of $D_2$, for fixed $(o,p)$ the simultaneous conditions $\nu(g,p,o,\omega)$ over $g$ is the conjunction of the lists $L_p$ of $(g',o,\omega)$ over $g'$.

\emph{Unpaired kinds.} Let $k=(d,p_1,p_2)\in D_1$, $b=b(o,\omega)$, $b'=b(\pi_do,\omega)$. The list of the kind $k^\ast$ at $o$ in $\mathsf H_1$ reads $a_{(o,p_1^b)}(\mathrm{cl}(k^\ast,0,j))=a_{(\pi_do,p_2^{b'})}(\mathrm{cl}(k^\ast,1,j))$ for $j<n(k^\ast,o,\bar\omega)$. By Definition~\ref{i7:def:place}(3), $(o,p_1^b)$ is placed at $\pi^P_{p_1}(o)=\rho_{k,0}(o)$ with tag $(p_1^b,p_1)$ and $(\pi_do,p_2^{b'})$ at $\pi^P_{p_2}\pi_d(o)=\rho_{k,1}(o)$ with tag $(p_2^{b'},p_2)$.

So it is the item $\nu(k,0,o,\omega)$, and the items $\nu(k,p,o,\omega)$, $p\ne0$, are empty. As $k\mapsto k^\ast$ is a bijection of $D_1$ for fixed $o$, the identity follows.

\emph{Weights.} $\mathrm{wt}=0$ for $s=t$ and $\mathrm{wt}=m$ for $s\ne t$. For $b=0$ the weights of $p=0,\dots,4$ are $0,0,M_1(g),w_0(g),w_1(g)$, with sum $C_1(g)+w_0(g)+w_1(g)=S_0(g)$; for $b=1$ they are $0,4t(g),M_0(g^y),w_0(g^y),w_1(g^x)$, with sum $4t(g)+C_0(g^y)+w_0(g^y)+w_1(g^x)=S_1(g)$ (Definition~\ref{i7:def:place}(1)). For $k\in D_1$ the weight is that of $\nu(k,0,o,\omega)$, as $0\ne1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{i5:inp:cells}]
Put
\begin{gather*}
 c_1=|D||P|^2(c+2)+c,\quad c_2=3c_1+22,\quad c_\mu=(1+3|D_2|)(c_2+2)+c_2,\\
 c_\rho=3c_\mu+22,\quad c_\Theta=5(c_\rho+2)+c_\rho,\quad c^\sharp=c+c_\Theta+4|D_2|+4,\\
 c_T=|P|^2+c^\sharp+2c_\mu+6,\quad c_\nu=3c_\mu+4,\quad c_3=c_T+c_\nu+|D_2|+4 .
\end{gather*}
Let the data be as in the statement and $L_c=L_c(\mathcal A)$. All cell data are those of Definition~\ref{i7:def:place}(1).

\emph{Decoding.} Let $o\in X$. Each $\omega\mapsto n(k,o,\bar\omega)$ is $(z^{c+2},L_c)$-decoded on $\F^{R'}$, since composing with $\omega\mapsto\bar\omega$ does not increase graph sizes (proof of Lemma~\ref{i5:lem:level}); by Lemma~\ref{i4:lem:code}(3), $\nu_o(\omega)=(n(k,o,\bar\omega))_{k\in D\times P\times P}$ is $(z^{c_1+2},L_{c_1})$-decoded. For $g\in D_2$, $t$ and $w_\iota$ are functions of $\nu_o$, and
\[
 M_\epsilon(g,o,\omega)=\sum_{j\in[z]}[j<t]\,m\bigl(\epsilon,\ell(\omega_{(g,o,j)})\bigr),\qquad N^{\mathsf o}_{g,o}(\omega)=\sum_{j\in[z]}\bigl[\neg\,\mathrm{ok}(j<t,\omega_{(g,o,j)})\bigr]
\]
are sums as in Lemma~\ref{i7:lem:count} for $\nu_o$, $\mathsf B=\F\sqcup\{\ast\}$, $\iota=[z]$, $r(j,\beta)=((g,o,j),\beta)$ and $c'=4$ (the sums are $\le8z\le z^4$); so they are $(z^{c_2+2},L_{c_2})$-decoded. By Lemma~\ref{i4:lem:code}(3) and Lemma~\ref{it:lem:mono}, $\mu_o(\omega)=(\nu_o(\omega),(M_\epsilon(g,o,\omega))_{g,\epsilon},(N^{\mathsf o}_{g,o}(\omega))_g)$ is $(z^{c_\mu+2},L_{c_\mu})$-decoded.

The quantities $t,w_\iota,M_\epsilon$, $[\mathsf o_{g,o}(\omega)]=[N^{\mathsf o}_{g,o}(\omega)=0]$, $\mathrm{cl}^{g,o,\omega}_v$, $W_{o,\omega}(b)$ (by Definition~\ref{i7:def:place}(1)), $b(o,\omega)$ and $\epsilon(o,\omega)$ are functions of $\mu_o(\omega)$.

Next, $\rho_{g,o,j}(\omega)=\sum_{j'\in[z]}[j'<\min(j,t)]\,m(\epsilon(o,\omega),\ell(\omega_{(g,o,j')}))$ is a sum as in Lemma~\ref{i7:lem:count} for $\mu_o$ and $c'=4$, hence $(z^{c_\rho+2},L_{c_\rho})$-decoded, and with Lemma~\ref{i6:lem:count}(1) and Lemma~\ref{i4:lem:code}(3), $\Theta_{g,o,j}(\omega)=(\mu_o(\omega),\rho_{g,o,j}(\omega),(\omega((g,o,j),\beta))_{\beta\in\F\sqcup\{\ast\}})$ is $(z^{c_\Theta+2},L_{c_\Theta})$-decoded.

\emph{Forms.} For $g\in D_2$, $o\in X$, $\omega\in\F^{R'}$ let $G_{g,o,\omega}$ be the map $g$ of Lemma~\ref{i7:lem:cut} for $\epsilon=\epsilon(o,\omega)$, $t$, $\ell_j$ $(j<t)$, $\mathsf o=\mathsf o_{g,o}(\omega)$ and $\mathrm{cl}_v=\mathrm{cl}^{g,o,\omega}_v$; here $8t\le2\min(n_0,n_1)\le2K\le z$, and the indices $w_\iota+p$ $(p<4t)$ are $<n_\iota\le z$.

By Definition~\ref{i5:def:groups}(2), $x^{g,o,j}(a)=(v\mapsto a_{y_v(g,o)})^{(j)}$, so Definition~\ref{i5:def:groups}(5) reads
\[
 E^{\mathrm{grp}}(\omega,a)=[\mathsf H(\bar\omega,a)]\prod_{g\in D_2,\,o\in X}G_{g,o,\omega}\bigl(v\mapsto a_{y_v(g,o)}\bigr).
\]
Lemma~\ref{i7:lem:cut} gives a $T_{g,o,\omega}$-form of $G_{g,o,\omega}$ over $(\F\times[z],\{\ast\}\sqcup[z])$ with bound $26t+1$. In it, $[u\in\mathrm{lv}_v]$ and $\mathrm{op}_{0,\ast}$ are functions of $\mu_o(\omega)$, $\mathrm{op}_{2\varsigma,j}$ $(j\in[z])$ is a function of $\Theta_{g,o,j}(\omega)$ (it is $1$ for $j\ge t$), and the other operations are constant; so all are $(z^{c_\Theta+2},L_{c_\Theta})$-decoded.

\emph{Rewriting.} Apply Lemma~\ref{i6:lem:rewrite} with $\mathsf V=[4]$, $U_\sharp=\F\times[z]$ and $C_\sharp=\{\ast\}\sqcup[z]$ in place of $U$ and $C'$, $Q=D_2$, $\Omega=X$, vertex set $X\times P$, $R'$, $\mathrm{pl}(g,v,o)=y_v(g,o)$ (injective in $o$), the forms above, $E_0(\omega,a)=[\mathsf H(\bar\omega,a)]$, $c_\Theta$ and $2$ in place of $c_1,c_2$ ($|U_\sharp|=2z\le z^2$, $|C_\sharp|=z+1\le z^2$) and $N'=4B+|D_2||X|$.

For $\sigma_1$-sparse $\omega$, as $26t\le\frac{26}8(n_0+n_1)$ and $k_0,k_1$ are injective with disjoint images,
\[
 \sum_{g,o}(26t+1)\le4\sum_{g,o}\bigl(n(k_0(g),o,\bar\omega)+n(k_1(g),o,\bar\omega)\bigr)+|D_2||X|\le4B+|D_2||X| .
\]
This gives $\mathrm{Loc}_{\mathcal A,c^\sharp,N+N'}(V';E^\sharp)$ with vertex set $X\times P$, indices $\Lambda^\sharp$ and, writing $a^\flat=a|_\Lambda$,
\[
 E^\sharp(\omega,a)=[\mathsf H(\bar\omega,a^\flat)]\prod_{g,o}T_{g,o,\omega}\bigl(v\mapsto a^\flat_{y_v(g,o)}\sqcup a_{y_v(g,o)}((g,v),\cdot)\bigr).
\]
By the definition of $T$ in Lemma~\ref{i7:lem:cut} and of $\mathsf H$, $E^\sharp(\omega,a)=[\mathsf H_1]\prod_{g,o}[\mathsf L(g,o)]$ in the notation of Lemma~\ref{i7:lem:items}: the two factors of $T_{g,o,\omega}$ are the lists $L_0,L_1$ and $L_2$ of $(g,o,\omega)$, and the paired part of $\mathsf H$ for $(g,o)$ is $L_3,L_4$.

\emph{Transport.} Apply Lemma~\ref{i4:lem:transport} with $\hat X=X$, $T=P\times P$, $\mathrm{pl}$ of Definition~\ref{i7:def:place}(3) and $\mathrm{cand}(\hat x,(p,p'))=((\pi^P_{p'})^{-1}\hat x,p)$. Then $\mathrm{cand}(\mathrm{pl}(\omega,y))=y$, and for $y'=(\hat x,(p,p'))$ and $o=(\pi^P_{p'})^{-1}\hat x$, $[\mathrm{pl}(\omega,\mathrm{cand}(y'))=y']=[p^{b(o,\omega)}=p']$ is a function of $\mu_o(\omega)$, hence $(z^{c_\mu+2},L_{c_\mu})$-decoded.

This gives $\mathrm{Loc}_{\mathcal A,c_T,N+N'}(V';\hat E)$ with vertex set $X$, indices $\Lambda''$ and $\hat E(\omega,\hat a)=E^\sharp(\omega,a)$, $a$ as in Lemma~\ref{i7:lem:items}. By that lemma $\hat E=E''$. As $c_T\le c_3$ and $N'\le c_3(B+|X|)$, (b) follows.

\emph{Items.} (a) $\nu(g,p,o,\cdot)$ is a function of $\mu_o$ and $\nu(k,p,o,\cdot)$ of $(\mu_o,\mu_{\pi_do})$; by Lemma~\ref{i4:lem:code}(3) these are $(z^{c_\nu+2},L_{c_\nu})$-decoded, and $c_\nu\le c_3$. (c) The lengths are $n(k^\ast,o,\bar\omega)\le K$, $0$, $4t\le K$, $M_\epsilon\le8t\le2K$ and $w_\iota\le K$. For fixed $o$, as $k\mapsto k^\ast$ and $h_{b,p}$ are bijections and $M_\epsilon\le8t$,
\[
 \sum_{q,p}m(\nu(q,p,o,\omega))\le\sum_{k\in D_1}n(k,o,\bar\omega)+\sum_{g\in D_2}\bigl(8t+8t+w_0+w_1\bigr)\le3\sum_{k\in D\times P\times P}n(k,o,\bar\omega),
\]
since $16t+w_0+w_1\le3(n_0+n_1)$ and $D\times P\times P=D_1\sqcup k_0(D_2)\sqcup k_1(D_2)$; sum over $o$. (d) By Lemma~\ref{i7:lem:items}, $r_q=640$ on $D_1$, $r_q=1279$ on $D_2$, the bijection $k\mapsto k^\ast$ and Definition~\ref{i7:def:place}(2),
\[
 \sum_{q\in Q^\star}\frac1{r_q}\Bigl(\sum_p\mathrm{wt}(\nu(q,p,o,\omega))\Bigr)^2=\frac1{640}\sum_{k\in D_1}n(k,o,\bar\omega)^2+\frac1{1279}\sum_{g\in D_2}S_{b(o,\omega)}(g)^2,
\]
and $\sum_gS_{b(o,\omega)}(g)^2=W_{o,\omega}(b(o,\omega))=\min_bW_{o,\omega}(b)$.
\end{proof}


\subsection{Assembly}\label{nf:iter}
We choose the parameters of the iteration and compose the transfers. We use the notation of \S\ref{nf:heading291}.

\begin{lemma}\label{it:lem:arith}
(a) Let $e\ge2$, $p,k,g,d\in\N$ with $(2+2(6e+2)p+4p)^2\le k$, $g^{2p}\le2^k$ and $ed\le\bigl(e\cdot6\cdot4^{\lfloor\sqrt k\rfloor+1}g\bigr)^p$. Then $2d\le2^k$.
(b) Let $D$ be finite, $|D|>0$ and $2|D|\le2^k$. Then $r=\lfloor2^k/(2|D|)\rfloor$ satisfies $r\ge1$, $2^k\le4|D\times[r]|$, and there is an injection $(D\times[r])\times\F\hookrightarrow G_k$.
\end{lemma}
\begin{proof}
(a) Put $\rho=\lfloor\sqrt k\rfloor$ and $r_0=2+2(6e+2)p+4p$; then $r_0\le\rho$ and $\rho^2\le k$. As $\rho\ge1$,
\[
 (6e+2\rho+2)\,2p=12ep+4p+4p\rho\le2\rho+(12e+4)p\rho+4p\rho=\rho\,r_0\le\rho^2\le k .
\]
Since $6e<2^{6e}$, $6e\cdot4^{\rho+1}\le2^{6e+2\rho+2}$, so $(6e\cdot4^{\rho+1})^{2p}\le2^k$ and $\bigl((6e\cdot4^{\rho+1}g)^p\bigr)^2\le2^k\cdot2^k$. Hence $2d\le ed\le(6e\cdot4^{\rho+1}g)^p\le2^k$.
(b) $r\ge1$ as $2|D|\le2^k$. By $2^k<2|D|(r+1)\le4|D|r$ we get $2^k\le4|D|r$, and
\[
 |(D\times[r])\times\F|=2|D|r\le2^k=|G_k|.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{it:thm:iter}]
Let $C\in\N$, $\lambda=\lambda_C$, $\eta=1-40960^{-1}$. Since $0<\eta<1$ there is $j$ with $\eta^j<1/(16(192\lambda+24))$; as $16(192\lambda+24)>1$, $j\ge1$. Put
\[
 n=2\cdot5^j,\qquad k_0=(2+2(6\cdot40960+2)5^j+4\cdot5^j)^2.
\]
Let $k,G,\mathrm{fl},\beta,\ell$ be as in the theorem, $\mathsf H=\mathsf H_{\mathrm{fl},\beta,\ell}$, $a=\lfloor\sqrt k\rfloor+1$ (so $k\le a^2$), $G_1=[2\cdot4^a]$ and $D_0=\mathrm{Dir}(G_1,G)$, $|D_0|=6\cdot4^a|G|$.

\emph{Joining.} By Theorem~\ref{wg:thm:local} with $(k,a,d,\beta,L_0)=(k,a,|G|,\beta,\ell+1)$, $L_0d=(\ell+1)|G|\le C\beta$, the translations $f_o(u)=u+g_o$ $(o\in G_1)$ satisfy $\mathrm J(f;|G|,\beta,\ell+1,\lambda)$.

\emph{Rounds.} We show by induction on $i$: there is a nonempty $D_i'$ with $40960|D_i'|\le(40960|D_0|)^{5^i}$ and $D_0\Rightarrow D_i'\ (\mathsf H;i,\eta^i,2^{-i})$. For $i=0$ take $D_0'=D_0$ and Lemma~\ref{it:lem:trans}(a).

Given $D_i'$, Proposition~\ref{it:inp:round} (applicable by~\eqref{it:eq:Hfl}) gives $D_{i+1}'$ with $40960|D_{i+1}'|\le(40960|D_i'|)^5\le(40960|D_0|)^{5^{i+1}}$ and $D_i'\Rightarrow D_{i+1}'\ (\mathsf H;1,\eta,1/2)$, and Lemma~\ref{it:lem:trans}(b) ($\eta^i\ge0$, $0<2^{-i}\le1$) gives $D_0\Rightarrow D_{i+1}'\ (\mathsf H;i+1,\eta^{i+1},2^{-i-1})$.

\emph{Splitting and return.} Let $D=D_j'$. Lemma~\ref{it:lem:arith}(a) with $e=40960$, $p=5^j$, $g=|G|$, $d=|D|$ applies: $k\ge k_0$, $|G|^{2\cdot5^j}=|G|^n\le2^k$, and $40960|D|\le(40960\cdot6\cdot4^a|G|)^{5^j}$. Hence $2|D|\le2^k$, and Lemma~\ref{it:lem:arith}(b) gives $r\ge1$ with $2^k\le4|D\times[r]|$ and an injection $(D\times[r])\times\F\hookrightarrow G_k$.

Proposition~\ref{it:inp:split} gives $D\Rightarrow D\times[r]\ (\mathsf H;0,2,1)$, and Proposition~\ref{it:inp:return} (with $D\times[r]$, $G_1$, $G$ and the exponent $k$ of $G_k$, applicable by~\eqref{it:eq:Hfl} and the joining step) gives $D\times[r]\Rightarrow D_0\ (\mathsf H;1,192\lambda+24,1)$. By Lemma~\ref{it:lem:trans}(b) twice,
\[
 D_0\Rightarrow D_0\ \bigl(\mathsf H;\ j+1,\ 2(192\lambda+24)\eta^j,\ 2^{-j}\bigr),\qquad2(192\lambda+24)\eta^j<\tfrac18,\qquad2^{-j}\le\tfrac12 .
\]
Proposition~\ref{it:prop:iterate} gives $c,f$ with $\mathrm{It}_{\mathsf H}(D_0;c,f,j+1)$, and $|D_0|=6\cdot4^a|G|\ge4$.
\end{proof}

\subsection{Initialization and conversion}\label{nf:graph}
We construct the initial family and convert the last family into a graph of word equalities. We use the notation of \S\ref{wg:sss:words}.

\begin{lemma}\label{it:lem:Mfam}
Let $\mathcal M$ be a base family closed for a table family $\mathcal V_0$, $D\ge1$ and $w\in\N$. Then $\mathcal M(\Lambda)$ is closed under the substitutions of Definition~\ref{wg:def:class}(a), and $\mathcal F(\mathcal M;D,w)$ is a level family.
\end{lemma}
\begin{proof}
Let $f\in\mathcal M(\Lambda)$ via $(\kappa,\mathrm{arg},\mathrm{sh})$ and $r:\Lambda\to\Lambda'\sqcup\{\ast\}$; extend $r$ by $r(\bullet)=\bullet$ and identify $\ast$ with $\bullet$. Since the zero word is invariant under shifts, $f(i\mapsto a_{r(i)})=\mathrm{base}_\kappa\bigl(r'\mapsto(g\mapsto a_{r(\mathrm{arg}(r'))}(g+\mathrm{sh}(r')))\bigr)$, so the substituted map lies in $\mathcal M(\Lambda')$ via $(\kappa,r\circ\mathrm{arg},\mathrm{sh})$.

Now check Definition~\ref{it:def:family}: $|W_l|=2^{2^l}=2^\lambda$; (b), (c) hold by definition. (a): substitution preserves $f=1$, membership in $\mathcal M$ (just shown) and the sets of values, hence the conditions $f(a)\in\mathcal R_{<i}$, $|f(a)|_D\le2^w$.

For the ternary factors $\phi_=(w_0,w_1,w_2)=[w_0=w_1]$ and $\phi_0=0$, $\Pi_{\phi_=}(u)=[u_0=u_1]$ and $\Pi_{\phi_0}=0$ ($G_l\ne\emptyset$) lie in $\mathcal M([3]\sqcup[a_{\mathcal V_0}])$ by closedness; substituting $0\mapsto i$, $1\mapsto j$ and all other slots $\mapsto\ast$ gives $a\mapsto[a_i=a_j]$ and $a\mapsto0$ in $\mathcal M(\Lambda)$.

Their values lie in $\{0,1\}\subset\mathcal R_{<0}$ and have norm $\le1\le2^w$, and the constant $1$ is allowed by definition.
\end{proof}

\begin{proposition}[Base family]\label{it:prop:base}
Let $H$ be a finite abelian group, $G$ a finite set, $\mathrm{fl}:G\to\mathrm{Perm}(H)$, $\beta,\ell\in\N$, $\mathcal V_0\le\mathcal V$ table families, $D,i_0,s,m,l\in\N$ with $D>0$, $2^l\le s$, $p$ an exponent datum, and assume $\mathrm{Side}^{\mathcal V}_{D,j,p}(l,s)$ and $\mathrm{Vert}^{\mathcal V}_{D,j,p}(l,s;\mathrm{fl},\beta,\ell)$ for $i_0\le j<i_0+m$. Then there is a base family $\mathcal M$ over words of length $2^l$, closed for $\mathcal V_0$, with
\[
 |T_{\mathcal M}|\le|\mathrm{Fac}(\mathcal V_0)|+m(16+3|H|^2),\qquad|\Lambda_\kappa|\le a_{\mathcal V_0}+16+2\beta+2|G|(\ell+1+2\beta|H|),
\]
every $\mathrm{base}_\kappa$ of size $\le s$ over $\mathcal V$, and $\mathsf H_{\mathrm{fl},\beta,\ell}(\mathcal F(\mathcal M;D',2s),p,j)$ for all $D'\ge D$ and $i_0\le j<i_0+m$.
\end{proposition}
\begin{proof}
For each $j\in[i_0,i_0+m)$ fix a side family $A^j$ as in $\mathrm{Side}^{\mathcal V}_{D,j,p}(l,s)$ and, for each $q\in H$, a vertex family $B^{j,q}$ as in $\mathrm{Vert}^{\mathcal V}_{D,j,p}(l,s;\mathrm{fl},\beta,\ell)$. Let
\[
 T_{\mathcal M}=\mathrm{Fac}(\mathcal V_0)\ \sqcup\bigsqcup_{i_0\le j<i_0+m}\bigl((\F\times\Sigma\times\F)\sqcup(H\times\{\ast,0,1\}\times H)\bigr),
\]
with $\mathrm{base}_\phi=\Pi_\phi$ on $\Lambda_\phi=[3]\sqcup[a_{\mathcal V_0}]$, $\mathrm{base}_{(j,\epsilon,s',\varsigma)}=A^j_{\epsilon,s',\varsigma}$ and $\mathrm{base}_{(j,q,s',v)}=B^{j,q}_{s',v}$ on their domains. Then $|T_{\mathcal M}|=|\mathrm{Fac}(\mathcal V_0)|+m(16+3|H|^2)$, and $|\Lambda_\kappa|$ is $3+a_{\mathcal V_0}$, $8+m(\epsilon,s')\le16$, or $2\beta+2|G|n_{s'}\le2\beta+2|G|(\ell+1+2\beta|H|)$.

Every $f=\mathrm{base}_\kappa$ lies in $\mathcal M(\Lambda_\kappa)$ (take $\mathrm{arg}=\mathrm{id}$, $\mathrm{sh}=0$); in particular $\mathcal M$ is closed for $\mathcal V_0$.

\emph{Sizes.} The maps $A^j_{\epsilon,s',\varsigma}$, $B^{j,q}_{s',v}$ have size $\le s$ over $\mathcal V$ by hypothesis. For $\phi\in\mathrm{Fac}(\mathcal V_0)$, $x\mapsto\Pi_\phi(i\mapsto(g\mapsto x_{(i,g)}))=\prod_{g\in G_l}\phi\bigl((x_{(r,g)})_r\bigr)$ has size $\le|G_l|=2^l\le s$ over $\mathcal V_0$ (no auxiliary digits, one factor $\phi$ with $\mathrm{arg}(r)=(r,g)$ for each $g$).

A size representation over $\mathcal V_0$ gives one over $\mathcal V$ with the same $A$, $C$: a ternary factor is kept (its slots $[3]\sqcup[a_{\mathcal V}]$ beyond $[3]$ are sent to any index); for a table factor $(v,\gamma,(f_k)_{k<a_{\mathcal V_0}})$, $\mathcal V$ offers $\phi_v$ at $i(v)$ by some $v'$ and an injection $\epsilon:[a_{\mathcal V_0}]\hookrightarrow[a_{\mathcal V}]$ with $\phi_{v'}(w)=\phi_v(w\circ\epsilon)$; the factor $(v',\gamma,(f'_{k'}))$ with $f'_{\epsilon(k)}=f_k$, $f'_{k'}=0$ for $k'\notin\epsilon([a_{\mathcal V_0}])$, and slot $\epsilon(k)$ read at the index of slot $k$ (other slots at any index), has the same value $\sigma X_{i(v)}^d$ since $i(v')=i(v)$.

\emph{Hypothesis $\mathsf H$.} Let $D'\ge D$ and $i_0\le j<i_0+m$, $\mathcal F=\mathcal F(\mathcal M;D',2s)$. Since $2^{|\alpha|_1/D'}\le2^{|\alpha|_1/D}$, $|W|_{D'}\le|W|_D$ for $W\in\mathcal R$. Hence a triple splitting $[\mathsf I]$ at level $j$ for $D,p$ also splits it for $D',p$ (Definition~\ref{it:def:split}), so $\mathrm{FC}_{D',j,p}(A^j)$ and $\mathrm{VR}_{D',j,p}(B^{j,q};v\mapsto v+q)$ hold.

Each $A^j_{\epsilon,s',\varsigma}$ and $B^{j,q}_{s',v}$ lies in $\mathcal M$, has values in $\mathcal R_{[j,j+1)}\subseteq\mathcal R_{<j+1}$ and norms $|\cdot|_{D'}\le|\cdot|_D\le2^{2s}$, hence lies in $\mathcal F_{j+1}$. Thus $\mathrm{Side}_{\mathcal F}(p,j)$ and $\mathrm{Vert}_{\mathcal F}(p,j;\mathrm{fl},\beta,\ell)$ hold.
\end{proof}

\begin{proposition}[Initialization from a translated formula]\label{it:inp:init}
Let $\mathcal M$ be a base family over words of length $2^l$ closed for $\mathcal V_0$, $w\ge2\cdot2^l$, $z\ge\max(2,a_{\mathcal V_0}+3)$, $\mathfrak P$ a plan, $p$ an exponent datum, $D_0\ge1$ with $\mathcal V_0$ bounded by $D_0$ on $[0,i_0)$ ($i_0$ the initial level of $\mathfrak P$), $D$ a finite set with $|D|\ge4$, $\varepsilon:G_{T'}\times G_l\to G_T$ an additive isomorphism, $y\ge1$, $U$ a finite set with $|U|\le y$, $f_0:(\F^U)^{G_T}\to\mathcal R$ a translated formula of size $\le y$ over $\mathcal V_0$ and $B=2|D|(a_{\mathcal V_0}+3)^2y2^{T'}$.

Then for all $k^{\max},\sigma_1,n_b\in\N$ the state $\mathcal A_0=(\mathcal F(\mathcal M;D_0,w),U\times G_{T'},z,z,\mathfrak P,p,0,k^{\max},\sigma_1,n_b,\tilde f_0)$, with $\tilde f_0$ as in Definition~\ref{it:def:core}, has graph data
\[
 \mathrm{GD}_{\mathcal A_0}\bigl(0,D;\ 0,\ B,\ a_{\mathcal V_0}+3,\ 2(a_{\mathcal V_0}+3)y,\ T',\ B,\ B^2\bigr).
\]
\end{proposition}
\begin{proof}
Put $S=[3]\sqcup[a_{\mathcal V_0}]$ (the slots), $\alpha=|S|=a_{\mathcal V_0}+3\ge3$, and let $f_0$ be represented as in Definition~\ref{od:def:size}(2) by auxiliary digits $A_0$ and factors $C_0$ with $|A_0|,|C_0|\le y$, factors $f_c$ over $\mathcal V_0$ and $\mathrm{arg}_c=(d_c,j_c):S\to G_T\times(U\sqcup A_0)$ $(c\in C_0)$.

Write $\varepsilon^{-1}(d_c(s))=(\delta_c(s),e_c(s))\in G_{T'}\times G_l$, and for $x\in W_l^{U\times G_{T'}}$ let $\hat x:G_T\to\F^U$, $\hat x(G)_o=x_{(o,G_1)}(G_2)$ with $(G_1,G_2)=\varepsilon^{-1}(G)$, so that $\tilde f_0(x)=f_0(\hat x)$.

\emph{Vertices and directions.} Let $Y=(C_0\times S)\sqcup\{\star\}\sqcup U\sqcup A_0$, $X=Y\times G_{T'}$, and define $\mathrm{ind}:Y\to\{\star\}\sqcup U\sqcup A_0\subseteq Y$ and $\mathrm{disp}:Y\to G_{T'}$ by $\mathrm{ind}(c,s)=j_c(s)$, $\mathrm{disp}(c,s)=\delta_c(s)$, $\mathrm{ind}(o)=o$, $\mathrm{disp}(o)=0$.

Choose a permutation $\varsigma$ of $Y$ with $\mathrm{ind}\circ\varsigma=\mathrm{ind}$ whose cycles are the fibres of $\mathrm{ind}$, and a cyclic permutation $\rho$ of $S$; then a map $h$ on $Y$ with $h\circ\varsigma=h$ is constant on each fibre of $\mathrm{ind}$, and a map $h$ on $S$ with $h\circ\rho=h$ is constant. Put
\[
 \pi^0(p,g)=\bigl(\varsigma p,\ g+\mathrm{disp}(p)-\mathrm{disp}(\varsigma p)\bigr),\qquad\pi^1((c,s),g)=((c,\rho s),g),\qquad\pi^1(o,g)=(o,g)
\]
$(p\in Y,\ g\in G_{T'},\ o\in\{\star\}\sqcup U\sqcup A_0)$. Both have the form $(p,g)\mapsto(\sigma p,g+\delta(p))$, so the shear condition holds with $Y$, $t=T'$ and $\varepsilon=\mathrm{id}$, and
\[
 |Y|=\alpha|C_0|+1+|U|+|A_0|\le\alpha y+1+2y\le2\alpha y,\qquad|X|\le2\alpha y2^{T'}\le B .
\]
As $|D|\ge2$ choose a surjection $\varphi:D\to\F$ and put $\pi_d=\pi^{\varphi_d}$.

\emph{Lists.} Let $\Lambda=\{\mathsf o\}\sqcup S$ ($\mathsf o$ the \emph{distinguished position}), $R=\emptyset$, $\tau$ empty, $V(\kappa,x)=\tilde f_0(x)$, enumerate $S=\{s_0,\dots,s_{\alpha-1}\}$, and put $n(d,o,\kappa)=1$, $\mathrm{cl}(d,b,j)=\mathsf o$ if $\varphi_d=0$; $n(d,o,\kappa)=\alpha$, $\mathrm{cl}(d,b,j)=s_j$ $(j<\alpha)$, $\mathrm{cl}(d,b,j)=\mathsf o$ $(j\ge\alpha)$ if $\varphi_d=1$ (recall $\alpha\le z$). Since $\varphi$ is onto, $E(\kappa,a)=1$ iff
\begin{gather}
 a_{(p,g)}(\mathsf o)=a_{\pi^0(p,g)}(\mathsf o)\quad(p\in Y,\ g\in G_{T'}),\tag{E0}\\
 a_{((c,s),g)}(r)=a_{((c,\rho s),g)}(r)\quad(c\in C_0,\ s,r\in S,\ g\in G_{T'});\tag{E1}
\end{gather}
the equalities of $\pi^1$ at the vertices $(o,g)$ are trivial. As $R=\emptyset$, both sides of~\eqref{it:eq:select} (with $k=0$) are equal, so $\mathrm{Sel}_{\mathfrak P,0}(\tilde f_0;\tau,V)$ holds. $|R|=0$, each $n(d,o,\cdot)$ is constant, hence decoded with $I=\emptyset$ ($2^0=1$, and the empty map has graph size $0$), $n\le\alpha=K$, and $\sum_{d,o}n^2\le\Psi:=|D||X|\alpha^2$. Moreover $|X||D|\Psi=(|D||X|\alpha)^2\le B^2$, since $|X|\alpha\le2\alpha^2y2^{T'}$.

\emph{Local data.} Let $C=\{\mathrm{own},\mathrm{fac}\}$. For $c\in C_0$, $s\in S$, $o\in\{\star\}\sqcup U\sqcup A_0$, $g\in G_{T'}$ and $r\in S$:
\begin{gather*}
 \mathrm{st}(((c,s),g),i)=\ast\ (i\in\Lambda),\qquad\mathrm{st}((o,g),r)=\varnothing,\qquad\mathrm{st}((o,g),\mathsf o)=\begin{cases}(o,g),&o\in U,\\ \ast,&o\in A_0,\\ \varnothing,&o=\star,\end{cases}\\
 \mathrm{op}(((c,s),g),\mathrm{own})(u)=[u_s=u_{\mathsf o}],\qquad\mathrm{op}(((c,s_0),g),\mathrm{fac})=F_c,\\ \mathrm{op}(((c,s),g),\mathrm{fac})=1\ (s\ne s_0),\qquad\mathrm{op}((o,g),\cdot)=1,
\end{gather*}
where $F_c(u)=\prod_{q\in G_l}f_c\bigl((u_r(q+e_c(r)))_{r\in S}\bigr)$ $(u\in W_l^\Lambda)$; none depends on $\kappa$. Put $\mathcal F=\mathcal F(\mathcal M;D_0,w)$, a level family by Lemma~\ref{it:lem:Mfam}. Then $[u_s=u_{\mathsf o}]\in\mathcal F_{i_0}(\Lambda)$ (Lemma~\ref{it:lem:Mfam}, Definition~\ref{wg:def:class}(b)).

By closedness, $\Pi_{f_c}\in\mathcal M(S)$ via some $(\kappa,\mathrm{arg},\mathrm{sh})$; as the zero word is invariant under shifts, $F_c(u)=\Pi_{f_c}\bigl(r\mapsto u_r(\cdot+e_c(r))\bigr)$ lies in $\mathcal M(\Lambda)$ via $(\kappa,\mathrm{arg},\mathrm{sh}+e_c\circ\mathrm{arg})$ (with $e_c:=0$ at the zero argument).

Each value of $f_c$ is a sign, or $1$, or $\sigma X_{i(v)}^d$ with $i(v)<i_0$ and $|d|\le D_0$, so $F_c(u)\in\mathcal R_{<i_0}$ and, by Lemma~\ref{od:lem:norm}(b),
\[
 |F_c(u)|_{D_0}\le(2^{D_0/D_0})^{2^l}=2^{2^l}\le2^w.
\]

Hence all operations lie in $\mathcal F_{i_0+0}(\Lambda)$. Further $|\Lambda|=\alpha+1\le z+1=L_0(\mathcal A_0)$, $|C|=2\le L_0(\mathcal A_0)$, all $\mathrm{st}(v,i,\cdot)$, $\mathrm{op}(v,i',\cdot)$ are constant, hence $(L_0(\mathcal A_0),L_0(\mathcal A_0))$-decoded, each $(o,g)$ with $o\in U$ is prescribed at exactly one $(v,i)$, and
\[
 \sum_{v\in X}\bigl(\#\{i:\mathrm{st}\ne\varnothing\}+\#\{i':\mathrm{op}\ne1\}\bigr)\le|X|(\alpha+3)\le4|X|\alpha\le|D||X|\alpha\le B .
\]
\emph{The identity~\eqref{it:eq:loc}.} The summand of~\eqref{it:eq:loc} at $a\in(W_l^\Lambda)^X$ is $[\mathrm{Val}(a)]\prod_{g,c}F_c(a_{((c,s_0),g)})$, where $\mathrm{Val}(a)$ means: the prescriptions hold, (E0), (E1), and $a_{((c,s),g)}(s)=a_{((c,s),g)}(\mathsf o)$ for all $c,s,g$. For $u:G_T\to\F^{A_0}$ define words $\omega_u(\star,g)=0$, $\omega_u(o,g)(q)=(\hat x\sqcup u)(\varepsilon(g,q))_o$ $(o\in U\sqcup A_0)$ and $a^u\in(W_l^\Lambda)^X$ by
\[
 a^u_{(p,g)}(\mathsf o)=\omega_u(\mathrm{ind}\,p,\ g+\mathrm{disp}\,p),\qquad a^u_{((c,s),g)}(r)=a^u_{((c,r),g)}(\mathsf o),\qquad a^u_{(o,g)}(r)=0 .
\]
(i) $\mathrm{Val}(a^u)$: the prescriptions hold by construction; $a^u_{\pi^0(p,g)}(\mathsf o)=\omega_u(\mathrm{ind}\,\varsigma p,g+\mathrm{disp}\,p)=a^u_{(p,g)}(\mathsf o)$; (E1) and the last condition hold since $a^u_{((c,s),g)}(r)$ does not depend on $s$ and equals $a^u_{((c,r),g)}(\mathsf o)$.
(ii) If $\mathrm{Val}(a)$, then $a=a^u$ for $u(\varepsilon(g,q))_o=a_{(o,g)}(\mathsf o)(q)$ $(o\in A_0)$. Indeed, for fixed $g$, (E0) at $(p,g-\mathrm{disp}\,p)$ says that $p\mapsto a_{(p,g-\mathrm{disp}\,p)}(\mathsf o)$ is $\varsigma$-invariant, hence $a_{(p,g)}(\mathsf o)=a_{(\mathrm{ind}\,p,g+\mathrm{disp}\,p)}(\mathsf o)$, and the prescriptions at the vertices $(o,g)$ give $a_{(o,g)}(\mathsf o)=\omega_u(o,g)$.

By (E1), $s\mapsto a_{((c,s),g)}(r)$ is $\rho$-invariant, so
\[
 a_{((c,s),g)}(r)=a_{((c,r),g)}(r)=a_{((c,r),g)}(\mathsf o),
\]
and $a_{(o,g)}(r)=0$ by prescription.
(iii) $u\mapsto a^u$ is injective, as $u$ is read off at the vertices $(o,g)$, $o\in A_0$.
(iv) Since $\varepsilon(g+\delta_c(r),q+e_c(r))=\varepsilon(g,q)+d_c(r)$,
\[
 a^u_{((c,s_0),g)}(r)(q+e_c(r))=\omega_u(j_c(r),g+\delta_c(r))(q+e_c(r))=(\hat x\sqcup u)\bigl(\varepsilon(g,q)+d_c(r)\bigr)_{j_c(r)} .
\]
By (i)--(iv) and the substitution $G=\varepsilon(g,q)$,
\begin{multline*}
 \sum_a[\mathrm{Val}(a)]\prod_{g,c}F_c(a_{((c,s_0),g)})=\sum_{u:G_T\to\F^{A_0}}\ \prod_{G\in G_T}\prod_{c\in C_0}f_c\Bigl(\bigl((\hat x\sqcup u)(G+d_c(r))\bigr)_{j_c(r)}:r\in S\Bigr)\\
 =f_0(\hat x)=\tilde f_0(x)=V(\kappa,x).
\end{multline*}
This gives $\mathrm{Lists}_{\mathcal A_0,0}(\pi;0,B,\alpha,\Psi)$, and with $|X|\le B$, $|X||D|\Psi\le B^2$, $|Y|\le2\alpha y$ the graph data.
\end{proof}

\begin{proposition}[Conversion of final edges to pairs]\label{it:inp:conv}
Let $\mathcal M$ be a base family over words of length $2^l$ closed for $\mathcal V_0$, $D_0\ge1$, $w\in\N$, and let $\mathcal A=(\mathcal F(\mathcal M;D_0,w),\Xi,z,S,\mathfrak P,p,k,k^{\max},\sigma_1,n_b,f)$ be a state with plan $\mathfrak P=(\mathfrak F,h,i_0,Q,c,\sigma)$. Let $D$ be a finite set and $n_R,N,K,b',t,B,B',a,I,n,k'\in\N$ with graph data $\mathrm{GD}_{\mathcal A}(0,D;n_R,N,K,b',t,B/2^I,(B'/2^I)^2)$, $\mathfrak F$ flat at height $h$ on $[i_0,i_0+k+k')$, $K\le z$, and
\[
 n_R\le2^{aI}n,\quad|D|Bz\le2^{aI}n,\quad B\le an,\quad S+1+2|D|z+z^2\le2^{aI},\quad N+4B'\le aIn,\quad2B'\le an .
\]
Then $\mathrm{Fin}_{\mathcal M,\mathfrak P}(k+k',\sigma_1,a,I,n;f)$.
\end{proposition}
\begin{proof}
Let $X,\pi,\Psi$, the shear structure and the lists $R,\Lambda,\tau,\mathrm{cl},n,V$ with local data $C,\mathrm{st},\mathrm{op}$ for $E$ of~\eqref{it:eq:lists} be the given graph data, and put $\mathcal F=\mathcal F(\mathcal M;D_0,w)$, $L_0=L_0(\mathcal A)=S+1$. Then
\begin{equation}\label{i2:eq:conv1}
 L_0\le2^{aI},\quad z^2\le2^{aI},\quad2^I|X|\le B,\quad2^I\sum_{d,o}n(d,o,\kappa)\le B'\ \ (\kappa\ \sigma_1\text{-sparse}):
\end{equation}
the first two by $S+1+2|D|z+z^2\le2^{aI}$, the third by $|X|\le B/2^I$, the last by Cauchy--Schwarz,
\[
 (\sum_{d,o}n)^2\le|D||X|\sum_{d,o}n^2\le|X||D|\Psi\le(B'/2^I)^2.
\]

\emph{New data.} For $d\in D$, $b\in\F$ and $v\in X$ put $o_b(d,v)=v$ if $b=0$ and $o_b(d,v)=\pi_d^{-1}(v)$ if $b=1$; thus $o_b(d,v)=o$ iff $v=o$ $(b=0)$, resp.\ $v=\pi_d(o)$ $(b=1)$. Let
\[
 \Theta=D\times X\times[z],\qquad\Lambda'=\Lambda\sqcup(D\times\F\times[z]),\qquad C'=C\sqcup(D\times\F\times[z]),
\]
and, for $v\in X$, $i\in\Lambda$, $i'\in C$, $\lambda=(d,b,j)\in D\times\F\times[z]$, $u\in W_l^{\Lambda'}$ and with $m_\lambda(v,\kappa)=n(d,o_b(d,v),\kappa)$,
\begin{gather*}
 \mathrm{st}'(v,i,\kappa)=\mathrm{st}(v,i,\kappa),\qquad\mathrm{st}'(v,\lambda,\kappa)=\begin{cases}((d,o_b(d,v),j),b),&j<m_\lambda(v,\kappa),\\ \varnothing,&j\ge m_\lambda(v,\kappa),\end{cases}\\
 \mathrm{op}'(v,i',\kappa)(u)=\mathrm{op}(v,i',\kappa)(u|_\Lambda),\qquad\mathrm{op}'(v,\lambda,\kappa)(u)=\begin{cases}[u_{\mathrm{cl}(d,b,j)}=u_\lambda],&j<m_\lambda(v,\kappa),\\ 1,&j\ge m_\lambda(v,\kappa).\end{cases}
\end{gather*}
Keep $R,\tau,V$. The pair $\vartheta=(d,o,j)\in\Theta$ is prescribed at $(v,\lambda)$ with second component $b$ iff $j<n(d,o,\kappa)$, $\lambda=(d,b,j)$ and $v=o$ $(b=0)$, resp.\ $v=\pi_d(o)$ $(b=1)$.

\emph{Selection identity.} By~\eqref{it:eq:loc}, $V(\kappa,x)$ is a sum of products of indicators and of values of $\mathrm{op}(v,i',\kappa)\in\mathcal F_{i_0+k}(\Lambda)$, so $V(\kappa,x)\in\mathcal R_{<i_0+k}$; for $L$ as in Definition~\ref{it:def:select}, the argument of $\mathcal T_{i_0+k}$ in~\eqref{it:eq:select} lies in $\mathcal R_{<i_0+k}$.

Flatness on $[i_0,i_0+k+k')$ gives $i_0\ge1$ and $H_t=h\ge H_{i_0+k-1}$ for $i_0+k\le t<i_0+k+k'$, so Lemma~\ref{od:lem:trunc}(b) replaces $\mathcal T_{i_0+k}$ by $\mathcal T_{i_0+k+k'}$, and Lemma~\ref{od:lem:close}(b) replaces $2k/2^s$ by $2(k+k')/2^s$. The condition on $\tau$ persists as $i_0+k\le i_0+k+k'$. Hence $\mathrm{Sel}_{\mathfrak P,k+k'}(f;\tau,V)$.

\emph{Condition~(1) of Definition~\ref{it:def:final}.} $|R|\le n_R\le2^{aI}n$; $|\Theta|=|D||X|z\le|D|Bz\le2^{aI}n$; $2^I|X|\le B\le an$; $|\Lambda'|,|C'|\le L_0+2|D|z\le2^{aI}$. A $(M,S_1)$-decoded map with $M,S_1\le2^{aI}$ is $(aI,2^{aI})$-coded ($2^{|I|}\le2^{aI}$), and so is $\phi\circ\nu$ for every map $\phi$.

Now $\mathrm{st}'(v,i,\cdot)$, $\mathrm{op}'(v,i',\cdot)$ are maps of the $(L_0,L_0)$-decoded $\mathrm{st}(v,i,\cdot)$, $\mathrm{op}(v,i',\cdot)$, and $\mathrm{st}'(v,\lambda,\cdot)$, $\mathrm{op}'(v,\lambda,\cdot)$ are maps of the $(z^2,L_0)$-decoded $n(d,o_b(d,v),\cdot)$; by~\eqref{i2:eq:conv1} all are $(aI,2^{aI})$-coded.

Since $\mathcal F_{i_0+k}$ is a word class (Lemma~\ref{it:lem:Mfam}), $\mathrm{op}'(v,i',\kappa)$ (a substitution of $\mathrm{op}(v,i',\kappa)$ along $\Lambda\hookrightarrow\Lambda'$) and $[u_{\mathrm{cl}(d,b,j)}=u_\lambda]$ lie in $\mathcal F_{i_0+k}(\Lambda')$, hence are $1$ or lie in $\mathcal M(\Lambda')$.

\emph{Conditions~(2), (3).} For $\sigma_1$-sparse $\kappa$, the new positions with $\mathrm{st}'\ne\varnothing$ and the new operations $\ne1$ are both indexed by $\{(v,d,b,j):j<n(d,o_b(d,v),\kappa)\}$, which has at most $\sum_{d,b}\sum_vn(d,o_b(d,v),\kappa)=2\sum_{d,o}n(d,o,\kappa)\le2B'/2^I$ elements. Hence the count of~(2) is $\le N+4B'\le aIn$, and $2^I\#\{(v,i):\mathrm{st}'(v,i,\kappa)\in\Theta\times\F\}\le2B'\le an$.

Each $\xi\in\Xi$ is prescribed at exactly one $(v,i)$, $i\in\Lambda$ (old local data) and at no new position. For $\vartheta=(d,o,j)$: if $j<n(d,o,\kappa)$, $(\vartheta,0)$ and $(\vartheta,1)$ are prescribed exactly at $(o,(d,0,j))$ and $(\pi_d(o),(d,1,j))$; otherwise $\vartheta$ is unused.

\emph{Condition~(4).} Fix $\kappa$, $x$ and $y\in W_l^\Theta$. At a vertex $v$ the new coordinates $u_\lambda$ are prescribed ($u_\lambda=y_{(d,o_b(d,v),j)}$ if $j<m_\lambda(v,\kappa)$, $u_\lambda=0$ otherwise), so
\begin{multline*}
 \sum_{u\in W_l^{\Lambda'}}\Bigl[\forall i:u_i\models_{x\sqcup y}\mathrm{st}'(v,i,\kappa)\Bigr]\prod_{i''\in C'}\mathrm{op}'(v,i'',\kappa)(u)\\
 =\sum_{u\in W_l^\Lambda}\Bigl[\forall i:u_i\models_x\mathrm{st}(v,i,\kappa)\Bigr]\prod_{i'\in C}\mathrm{op}(v,i',\kappa)(u)\cdot Q_v(u,y),
\end{multline*}
with
\[
 Q_v(u,y)=\prod_{(d,b,j):\,j<n(d,o_b(d,v),\kappa)}[u_{\mathrm{cl}(d,b,j)}=y_{(d,o_b(d,v),j)}].
\] Taking the product over $v$, expanding it as a sum over $a\in(W_l^\Lambda)^X$, and summing over $y$ with $y_\vartheta=0$ for unused $\vartheta$, the right side of~\eqref{it:eq:final} becomes
\[
 \sum_a\prod_v\Bigl(\bigl[\forall i:a_v(i)\models_x\mathrm{st}(v,i,\kappa)\bigr]\prod_{i'}\mathrm{op}(v,i',\kappa)(a_v)\Bigr)\sum_{y}[y_\vartheta=0\text{ for unused }\vartheta]\prod_vQ_v(a_v,y).
\]
Grouping the factors of $\prod_vQ_v$ by $\vartheta=(d,o,j)$, a used $\vartheta$ contributes two factors, and
\[
 \sum_{y_\vartheta\in W_l}[a_o(\mathrm{cl}(d,0,j))=y_\vartheta]\,[a_{\pi_d(o)}(\mathrm{cl}(d,1,j))=y_\vartheta]=[a_o(\mathrm{cl}(d,0,j))=a_{\pi_d(o)}(\mathrm{cl}(d,1,j))];
\]
an unused $\vartheta$ contributes the single term $y_\vartheta=0$. Hence the inner sum is $E(\kappa,a)$, and by~\eqref{it:eq:loc} the expression is $V(\kappa,x)$. This proves $\mathrm{Fin}_{\mathcal M,\mathfrak P}(k+k',\sigma_1,a,I,n;f)$.
\end{proof}

In \cite{abcQ} Propositions~\ref{it:inp:init} and~\ref{it:inp:conv} are the initialization from a translated formula and the conversion of final edges to pairs in \S40.1, the latter with the conditions (419).

\begin{lemma}\label{it:lem:zpar}
Let $c,d,a,I,f,T',y,\alpha\in\N$ with $I\ge1$, $(c+3)(2c+2d+20)\le a$, and $z=2^{(c+3)I}$. Then $z\ge2$, $2^I\le z$ and
\begin{gather*}
 c^I(\alpha'+2)\le z\ (\alpha'\le2^I),\qquad cI(2d)z\le2^{aI},\qquad c^{I+1}(2d)(z+z^c)\le2^{aI},\\
 c2^Iz\le2^{aI},\qquad d(2d)z\le2^{aI},\qquad c^I(z+z^c)+1+2dz+z^2\le2^{aI}.
\end{gather*}
If moreover $c+f\le a$, $\alpha\ge3$, $y\ge1$ and $\alpha^2y2^{aI}\le2^{T'}$, then $T'=s'+fI$ for some $s'\in\N$ with $c^I\cdot2\alpha y<2^{s'}$.
\end{lemma}
\begin{proof}
As $I\ge1$ and $c+3\ge3$, $z=2^{(c+3)I}\ge2^{3}$ and $2^I\le2^{(c+3)I}=z$. We use $c^I\le2^{cI}$ (as $c<2^c$), $t<2^t\le z^t$ for $t\in\N$, $2d\le2^{d+1}\le z^{d+2}$, and: \emph{if $x\le z^i$ with $i\le2c+2d+20$, then $x\le z^{2c+2d+20}=2^{(c+3)(2c+2d+20)I}\le2^{aI}$.} First, $c^I(\alpha'+2)\le2^{cI}(2^I+2)\le2^{cI}2^{I+1}\le2^{(c+3)I}=z$. Next
\begin{gather*}
 cI(2d)z\le z^c\cdot z\cdot z^{d+2}\cdot z=z^{c+d+4},\qquad c^{I+1}(2d)(z+z^c)\le z\cdot z^c\cdot z^{d+2}\cdot z^{c+2}=z^{2c+d+5},\\
 c2^Iz\le z^{c+2},\qquad d(2d)z\le z^{2d+3},
\end{gather*}
using $c^{I+1}=c^Ic\le z\cdot z^c$ and $z+z^c\le2z^{c+1}\le z^{c+2}$. With $M=c+d+3$: $c^I(z+z^c)\le z\cdot z^{c+2}\le z^M$, $1\le z^M$, $2dz\le z^{d+3}\le z^M$, $z^2\le z^M$, so the sum is $\le4z^M\le z^{M+2}$, and $M+2\le2c+2d+20$. For the last assertion,
\[
 2^{fI}\le\alpha^2y2^{cI+fI}\le\alpha^2y2^{aI}\le2^{T'},
\]
so $s'=T'-fI\ge0$ and $\alpha^2y2^{cI}\le2^{s'}$; since $2\alpha<\alpha^2$ and $y\ge1$, $c^I2\alpha y\le2^{cI}2\alpha y<2^{cI}\alpha^2y\le2^{s'}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{it:thm:graph}]
Let $C\in\N$ and let $n,k_0$ be given by Theorem~\ref{it:thm:iter}. Let $k\ge k_0$ and $G,\mathrm{fl},\beta,\ell$ be as in the theorem, $H=G_k$, $|H|=2^k$, $\mathsf H=\mathsf H_{\mathrm{fl},\beta,\ell}$. Theorem~\ref{it:thm:iter} gives a finite set $D$ with $d:=|D|\ge4$ and $c,f,e$ with $\mathrm{It}_{\mathsf H}(D;c,f,e)$. Choose $a\in\N$ with
\[
 a\ge\max\bigl\{(c+3)(2c+2d+20),\ (5c+1)2d,\ c+f+1,\ (e+1)(16+3\cdot4^k),\ 16+2\beta+2|G|(\ell+1+2^{k+1}\beta)\bigr\}.
\]
We show $\mathrm{Core}(a,e+1;\mathrm{fl},\beta,\ell)$; here $a\ge(c+3)(2c+2d+20)\ge60$ and $e+1\ge1$. Let $\mathcal V_0,\mathcal V,D_0,i_0,l,s,I,p$ be as in Definition~\ref{it:def:core} (with $e+1$ in place of $e$) and put $\alpha=a_{\mathcal V_0}+3$, so $3\le\alpha\le2^I$.

Proposition~\ref{it:prop:base} with $m=(e+1)I$ gives $\mathcal M$, closed for $\mathcal V_0$, with $|T_{\mathcal M}|\le|\mathrm{Fac}(\mathcal V_0)|+(e+1)I(16+3\cdot4^k)\le|\mathrm{Fac}(\mathcal V_0)|+aI$, $|\Lambda_\kappa|\le a_{\mathcal V_0}+a$ and $\mathrm{base}_\kappa$ of size $\le s$ over $\mathcal V$.

Let $T',T,y,n',\sigma_1,\varepsilon,U,\mathfrak P$ and $f_0$ be as in Definition~\ref{it:def:core} ($n'=\alpha^2y2^{T'}$), $\mathfrak P=(\mathfrak F,h,i_0,Q,c_{\mathfrak P},\sigma)$. Put $z=2^{(c+3)I}$ and apply Lemma~\ref{it:lem:zpar}; it gives $s'$ with $T'=s'+fI$ and $c^I2\alpha y<2^{s'}$. Put $B=2dn'$ and
\[
 \mathcal A_0=\bigl(\mathcal F(\mathcal M;D_{\mathfrak F},2s),\ U\times G_{T'},\ z,\ z,\ \mathfrak P,\ p,\ 0,\ (e+1)I,\ \sigma_1,\ 2^{aI}n',\ \tilde f_0\bigr).
\]
By Lemma~\ref{it:lem:Mfam} ($D_{\mathfrak F}\ge D_0\ge1$) this is a state. It is admissible: $D_{\mathcal F}=D_{\mathfrak F}$, $\mathfrak F$ is flat at height $h$ on $[i_0,i_0+(e+1)I)$, $c_{\mathfrak P}+Q2^{aI}n'(2^l+2s+m_p+3)+s_{\mathfrak F}\le h$ with $\lambda=2^l$, $w=2s$, and $p$ is balanced for $(h,Q2^{aI}n',\sigma)$.

It satisfies $\mathsf H$ by Proposition~\ref{it:prop:base} with $D'=D_{\mathfrak F}\ge D_0$. Proposition~\ref{it:inp:init} with $D_{\mathfrak F}$ in place of $D_0$ ($2\cdot2^l\le2s$, $z\ge2^I\ge\alpha$, $\mathcal V_0$ bounded by $D_0\le D_{\mathfrak F}$ on $[0,i_0)$, $d\ge4$) gives $\mathrm{GD}_{\mathcal A_0}(0,D;0,B,\alpha,2\alpha y,s'+fI,B,B^2)$.

We apply $\mathrm{It}_{\mathsf H}(D;c,f,e)$ with $n_R=0$, $N=B$, $K=\alpha$, $b'=2\alpha y$, $t=s'$ and $B$. By Lemma~\ref{it:lem:zpar}, $S=z$, $B=2dn'$ and $2^{aI}\sigma_1\le n'\le B$, the conditions~\eqref{it:eq:ithyp} hold:
\begin{gather*}
 eI\le(e+1)I,\qquad c^I(\alpha+2)\le z,\qquad c^I2\alpha y<2^{s'},\qquad cIBz=cI(2d)z\,n'\le2^{aI}n',\\
 c^{I+1}B(z+z^c)=c^{I+1}(2d)(z+z^c)\,n'\le2^{aI}n',\qquad c2^Iz\sigma_1\le2^{aI}\sigma_1\le B .
\end{gather*}
Hence there is $S'\le c^I(z+z^c)$ with $\mathrm{GD}_{\mathcal A_0^{+eI}[S']}(0,D;cIBz,B+cIB,z-1,c^I2\alpha y,s',B/2^I,(cB/2^I)^2)$. Apply Proposition~\ref{it:inp:conv} to $\mathcal A_0^{+eI}[S']$ with $k=eI$, $k'=I$, $B'=cB$ and $n=n'$: $\mathfrak F$ is flat on $[i_0,i_0+(e+1)I)$, and
\begin{gather*}
 cIBz\le2^{aI}n',\qquad dBz=d(2d)z\,n'\le2^{aI}n',\qquad B=2dn'\le an',\qquad S'+1+2dz+z^2\le2^{aI},\\
 B+cIB+4cB=2dn'(1+cI+4c)\le2d(5c+1)\,In'\le aIn',\qquad2cB\le(5c+1)2d\,n'\le an',
\end{gather*}
using $I\ge1$ and Lemma~\ref{it:lem:zpar}. Hence $\mathrm{Fin}_{\mathcal M,\mathfrak P}((e+1)I,\sigma_1,a,I,n';\tilde f_0)$.
\end{proof}

\section{Coefficient recovery and balanced colorings}\label{nf:heading303}
\sectionopening{In this section, we recover a coefficient by imposing three conditions on the records. We then use balanced colorings to reduce the matching condition to smaller sets. We begin in \S\ref{cf:sss:coef} with coefficient recovery and reduction to three indicators.}

\subsection{Coefficient recovery and reduction to three indicators}\label{cf:sss:coef}
We prove assertion~(ii) of the box contradiction (Theorem~\ref{bx:thm:box} of \S\ref{bx:sss:box}) for every color from the matching and consistency estimates for boxes of the indicators $\mathsf{Match}$ and $\mathsf{Cons}$ of Definition~\ref{od:def:records} (Theorem~\ref{cf:thm:local}). The common cell function $B_E$ of Definition~\ref{lr:def:BE} is carried by three arrows (Definition~\ref{od:def:box}) to a product of two matching indicators and one consistency indicator: the reading of the words by records (Lemma~\ref{cf:lem:first}), the separation of the exceptional selectors (Propositions~\ref{cf:inp:slots}, \ref{cf:inp:first}) applied to the triple representation of Definition~\ref{pk:def:tri}, and the recovery of the Laurent coefficients by consistency (Lemma~\ref{cf:inp:digit}).

We first prove the rules for arrows and boxes (Lemmas~\ref{cf:lem:arrow}--\ref{cf:lem:boxprod}) and the passage from an arrow and terminal boxes to assertion~(ii) (Proposition~\ref{cf:prop:mid}); the terminal boxes are obtained from the two estimates (Definitions~\ref{cf:def:env}, \ref{cf:def:est}, Proposition~\ref{cf:prop:term}).

We use the notation of \S\ref{od:sss:defs}, the comparisons of \S\ref{lr:sss:chain} (Lemmas~\ref{lr:lem:local}, \ref{lr:lem:transfer}), the formula sizes of Lemma~\ref{bx:lem:calc}, the selector representations of Definition~\ref{lp:def:rep} and the four-cycle tables of Definition~\ref{cr:def:cyctab}. In \cite{abcQ} this is \S\S41.1--41.3.

\emph{Conventions.} A truncation datum $\mathfrak F=(H_\bullet,D,s,\Delta)$, a table family $\mathcal V$ and $T\in\N$ are fixed unless stated; arrows $\to_{i,c,p}$ and boxes $\mathrm{Box}_{h,i}(p,\cdot)$ are those of Definition~\ref{od:def:box} over $\mathcal V$, and $\Longrightarrow$ is taken in $\mathfrak F$. A map with values in $\mathcal R$ is \emph{sign valued} if its values lie in $\{-1,0,1\}\subset\mathcal R$.

For a box tuple $p$ we write $p=(k_p,m_p,s_p,\alpha_p,a_p)$; $p\le q$ is meant componentwise. For $t\ge1$ put $b(t)=\lfloor\log_2t\rfloor+1$, and $b(0)=1$.

\begin{definition}[Products]\label{cf:def:prod}
For finite sets $J,Y$ and $E:\F^Y\to\mathcal R$ let $\Pi_JE:(\F^{J\times Y})^{G_T}\to\mathcal R$,
\[
 \Pi_JE(x)=\prod_{g\in G_T}\prod_{j\in J}E\bigl(x(g)(j,\cdot)\bigr).
\]
For $f:(\F^\iota)^{G_T}\to\mathcal R$ and $g:(\F^\kappa)^{G_T}\to\mathcal R$ let $f\otimes g:(\F^{\iota\sqcup\kappa})^{G_T}\to\mathcal R$, $(f\otimes g)(x)=f(x|_\iota)\,g(x|_\kappa)$, where $x|_\iota(g')=x(g')|_\iota$.
\end{definition}

\paragraph{Rules for arrows and boxes}
\begin{lemma}\label{cf:lem:arrow}
Let $f,g,k$ be maps on arrays over $G_T$ with digits $\iota,\kappa,\kappa'$, $i,c,c'\in\N$ and $p,q$ box tuples.
\begin{itemize}
\item[(a)] If $f\to_{i,c,p}g$, $c'\le c$, $p\le q$ and $k_p=k_q$, then $f\to_{i,c',q}g$.
\item[(b)] If $f\hookrightarrow_{s',\alpha',a'}g$ (Definition~\ref{od:def:subst}), then $f\to_{i,c,(0,0,s',\alpha',a')}g$.
\item[(c)] If $f\to_{i,c,p}g$ and $g\to_{i+k_p,\,c+(a_p+m_p)2^T,\,q}k$, then $f\to_{i,c,p+q}k$.
\item[(d)] If $f\to_{i,c,p}g$ and $k$ is sign valued, then $k\otimes f\to_{i,c,p}k\otimes g$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $f\to_{i,c,p}g$ be given by $A$, $L$, $r$ as in Definition~\ref{od:def:box}, and write $(Lg)(z)=\sum_{u:G_T\to\F^A}L(z\sqcup u)\,g\bigl(g'\mapsto r((z\sqcup u)(g'))\bigr)$.

(a) Keep $A,L,r$: $|A|\le a_p\le a_q$; $L$ has translated size $s_q$ with $\alpha_q$ parameters (Lemma~\ref{bx:lem:calc}(a)); $|L|_D\le2^{m_p2^T}\le2^{m_q2^T}$; $L\in\mathcal R_{<i+k_q}$; and $f\Longrightarrow_{i,k_p,c'}Lg$ by Lemma~\ref{lr:lem:local}(a).

(b) Take $A,L,r$ of Definition~\ref{od:def:subst}. A translated formula over $\mathcal V_\emptyset$ has only ternary factors; letting the slots in $[a_{\mathcal V}]$ read the digit read by slot $0$, it is a translated formula over $\mathcal V$ of the same size, with the same parameters. As $L$ is sign valued, $|L|_D\le1=2^{0}$ and $L\in\mathcal R_{<0}\subseteq\mathcal R_{<i}$. Since $f=Lg$, Lemma~\ref{lr:lem:local}(a) gives $f\Longrightarrow_{i,0,c}Lg$ at every height.

(c) Let $g\to k$ be given by $A',L',r'$. Put $A''=A\sqcup A'$ and, for $x$ on $\iota\sqcup A\sqcup A'$,
\[
 L''(x)=L(x|_{\iota\sqcup A})\,L'\bigl(g'\mapsto r(x(g')|_{\iota\sqcup A})\sqcup x(g')|_{A'}\bigr),\qquad r''(y)=r'\bigl(r(y|_{\iota\sqcup A})\sqcup y|_{A'}\bigr).
\]
The map $y\mapsto r(y|_{\iota\sqcup A})\sqcup y|_{A'}$ has unary coordinates, hence so has $r''$, and by Lemma~\ref{bx:lem:calc}(b),(c) $L''$ has translated size $s_p+s_q$ with $\alpha_p+\alpha_q$ parameters. Further $|A''|\le a_p+a_q$, $|L''|_D\le2^{(m_p+m_q)2^T}$ (Lemma~\ref{od:lem:norm}(a)) and $L''\in\mathcal R_{<i+k_p+k_q}$. Fix $h$. By Lemma~\ref{lr:lem:transfer}(e) with $W(z,u)=L(z\sqcup u)\in\mathcal R_{<i+k_p}$, $\lambda(z,u)=(g'\mapsto r((z\sqcup u)(g')))$ and
\[
 \textstyle\sum_u|L(z\sqcup u)|_D\le2^{a_p2^T}2^{m_p2^T},
\]
the comparison $g\Longrightarrow_{i+k_p,k_q,c+(a_p+m_p)2^T}L'k$ gives $Lg\Longrightarrow_{i+k_p,k_q,c}L(L'k)$, and $L(L'k)=L''k$ by distributing the sums. With $f\Longrightarrow_{i,k_p,c}Lg$, Lemma~\ref{lr:lem:local}(b) gives $f\Longrightarrow_{i,k_p+k_q,c}L''k$.

(d) Put $\tilde L(x)=L(x|_{\iota\sqcup A})$ on $\kappa'\sqcup\iota\sqcup A$ and $\tilde r(y)=y|_{\kappa'}\sqcup r(y|_{\iota\sqcup A})$; $\tilde L$ has the size, norm and membership of $L$ (Lemma~\ref{bx:lem:calc}(b)) and $\tilde r$ has unary coordinates.

Lemma~\ref{lr:lem:transfer}(e) with $A=\{\ast\}$, $W(z,\ast)=k(z|_{\kappa'})\in\{-1,0,1\}$ $(m=0)$ and $\lambda(z,\ast)=z|_\iota$ turns $f\Longrightarrow_{i,k_p,c}Lg$ into $k\otimes f\Longrightarrow_{i,k_p,c}(z\mapsto k(z|_{\kappa'})(Lg)(z|_\iota))=\tilde L(k\otimes g)$.
\end{proof}

\begin{lemma}\label{cf:lem:boxmono}
If $\mathrm{Box}_{h,i}(p,f)$, $p\le q$ and $k_p=k_q$, then $\mathrm{Box}_{h,i}(q,f)$.
\end{lemma}
\begin{proof}
Keep $S$ and $B$: $|S|\le a_q$, Lemma~\ref{bx:lem:calc}(a), $|B|_D\le2^{m_q2^T}$, and $c+m_q2^T+s\le h$ implies $c+m_p2^T+s\le h$.
\end{proof}

\begin{lemma}[Composition with a box]\label{cf:lem:boxcomp}
Let $f,g$ be maps on arrays over $G_T$ with digits $\iota,\kappa$, $S,A$ finite sets, $h,i,e,m,s',\alpha'\in\N$, $L:(\F^{\iota\sqcup(\{0,1\}\times S)\sqcup A})^{G_T}\to\mathcal R$ of translated size $s'$ with $\alpha'$ parameters over $\mathcal V$ with $|L(x)|_D\le2^{m2^T}$, $L(x)\in\mathcal R_{<i+e}$, and $r:\F^{\iota\sqcup(\{0,1\}\times S)\sqcup A}\to\F^\kappa$ with unary coordinates.

Write $z\sqcup u\sqcup v$ as in Definition~\ref{od:def:box}. Assume that for every $c$ with $c+m2^T+s\le h$, at height $h$ on the states $(\F^S)^{G_T}$,
\[
 f(z)[u=v]\ \Longrightarrow_{i,e,c}\ \sum_{w:G_T\to\F^A}L(z\sqcup u\sqcup v\sqcup w)\,g\bigl(r\circ(z\sqcup u\sqcup v\sqcup w)\bigr),
\]
and that $\mathrm{Box}_{h,i+e}(p,g)$. Then $\mathrm{Box}_{h,i}\bigl((e,m+|A|,s'+|A|,\alpha',|S|)+p,\,f\bigr)$.
\end{lemma}
\begin{proof}
Let $S'$, $B$ realize $\mathrm{Box}_{h,i+e}(p,g)$. For the states $S\sqcup S'$ and $x=z\sqcup(u,a)\sqcup(v,b)$ ($u,v$ on $S$, $a,b$ on $S'$) put
\[
 B'(x)=\sum_{w:G_T\to\F^A}L(z\sqcup u\sqcup v\sqcup w)\,B\bigl((r\circ(z\sqcup u\sqcup v\sqcup w))\sqcup a\sqcup b\bigr).
\]
By Lemma~\ref{bx:lem:calc}(b),(c),(d), $B'$ has translated size $s'+s_p+|A|$ with $\alpha'+\alpha_p$ parameters; $|S\sqcup S'|\le|S|+a_p$; $|B'(x)|_D\le2^{|A|2^T}2^{m2^T}2^{m_p2^T}$ (Lemma~\ref{od:lem:norm}(b)) and $B'(x)\in\mathcal R_{<i+e+k_p}$. Let $c+(m+|A|+m_p)2^T+s\le h$. \emph{First step}: by hypothesis and Lemma~\ref{lr:lem:transfer}(a),(b) with the new states $(a,b)$, $M(z,a,b,\ast)=[a=b]$, $m=0$,
\[
 f(z)[(u,a)=(v,b)]\ \Longrightarrow_{i,e,c}\ [a=b]\sum_wL(z\sqcup u\sqcup v\sqcup w)\,g\bigl(r\circ(z\sqcup u\sqcup v\sqcup w)\bigr).
\]
\emph{Second step}: $\mathrm{Box}_{h,i+e}(p,g)$ with $c+(m+|A|)2^T$ in place of $c$ gives $g(y)[a=b]\Longrightarrow_{i+e,k_p,c+(m+|A|)2^T}B(y\sqcup a\sqcup b)$; Lemma~\ref{lr:lem:transfer}(a),(b) with the states $(u,v)$, the summation set $(\F^A)^{G_T}$, $M(z,u,v,w)=L(z\sqcup u\sqcup v\sqcup w)\in\mathcal R_{<i+e}$, $\sum_w|M|_D\le2^{(|A|+m)2^T}$ and $\lambda(z,u,v,w)=r\circ(z\sqcup u\sqcup v\sqcup w)$ gives
\[
 [a=b]\sum_wL(\cdots)\,g(r\circ\cdots)\ \Longrightarrow_{i+e,k_p,c}\ B'\bigl(z\sqcup(u,a)\sqcup(v,b)\bigr).
\]
Lemma~\ref{lr:lem:local}(b) composes the two steps to $f(z)[(u,a)=(v,b)]\Longrightarrow_{i,e+k_p,c}B'$.
\end{proof}

\begin{lemma}[Product of boxes]\label{cf:lem:boxprod}
Let $f,g$ be sign valued maps on arrays with digits $\iota,\kappa$. If $\mathrm{Box}_{h,i}(p,f)$ and $\mathrm{Box}_{h,i+k_p}(q,g)$, then $\mathrm{Box}_{h,i}(p+q,f\otimes g)$.
\end{lemma}
\begin{proof}
Let $S,B$ realize $\mathrm{Box}_{h,i}(p,f)$. Apply Lemma~\ref{cf:lem:boxcomp} to $f\otimes g$, $g$, $S$, $A=\emptyset$, $e=k_p$, $m=m_p$, $L(z\sqcup u\sqcup v)=B(z|_\iota\sqcup u\sqcup v)$ (Lemma~\ref{bx:lem:calc}(b)), $r(y)=y|_\kappa$.

Its hypothesis holds: for $c+m_p2^T+s\le h$, $f(z|_\iota)[u=v]\Longrightarrow_{i,k_p,c}B(z|_\iota\sqcup u\sqcup v)$, and Lemma~\ref{lr:lem:transfer}(e) with $W(z,\ast)=g(z|_\kappa)$ $(m=0)$, $\lambda(z,\ast)=z|_\iota$ multiplies both sides by $g(z|_\kappa)$. The tuple is $(k_p,m_p,s_p,\alpha_p,a_p)+q$.
\end{proof}

\paragraph{The first arrow and the terminal step}
Let $\mathfrak L$ be a layout (Definition~\ref{lr:def:layout}) with record kinds $\mathcal K$ and $E:\F^{Y}\to\mathcal R$, $Y=\mathsf U\sqcup(\mathsf W\times G_{l+1})$. Then $B_E$ (Definition~\ref{lr:def:BE}) is a map on data, i.e.\ arrays over $G_T$ with digits $\Delta_0$, and $\mathsf{Match}_{\mathcal K}:=\mathsf{Match}_{\mathcal K,[T]\sqcup[T],G_{l+1}}$.

\begin{lemma}\label{cf:lem:first}
\textup{(a)} $B_E\hookrightarrow_{A_1,0,A_1}\mathsf{Match}_{\mathcal K}\otimes\Pi_{\mathsf J}E$ with $A_1=|\mathsf J||\mathsf W|2^{l+1}$. \textup{(b)} For finite $Q$, $t\in\N$ and $E:\F^Y\to\mathcal R$, $\Pi_{Q\times G_t}E\hookrightarrow_{0,0,0}\Pi_Q f_t$, where $f_t:\F^{G_t\times Y}\to\mathcal R$,
\[
 f_t(y)=\prod_{g''\in G_t}E(y(g'',\cdot)).
\]
\end{lemma}
\begin{proof}
(a) Let $A=(\mathsf J\times\mathsf W)\times G_{l+1}$, so that $\mathrm{sl}:G_T\to\F^A$ are the arrays of Definition~\ref{lr:def:BE}. Let $L(\mathbf d\sqcup\mathrm{sl})=\prod_{g}\prod_{(a,d,j)\in A}[\mathbf d_g((a,d),\mathrm{act})=1\ \text{or}\ \mathrm{sl}_g((a,d),j)=0]$, a translated formula over $\mathcal V_\emptyset$ of size $|A|$ with sign values and no parameters (one ternary factor per element of $A$, Lemma~\ref{bx:lem:calc}(e)).

Let $r(\mathbf d_g\sqcup\mathrm{sl}_g)$ be the digits of the following site value: for $\mathsf{Match}_{\mathcal K}$, the flags and names of the records $(g,k)$ copied from $\mathbf d_g$, the word $\mathrm{sl}_g(k,\cdot)$ for $k\in\mathsf J\times\mathsf W$ and the words of the other records copied from $\mathbf d_g$ as in Definition~\ref{lr:def:BE}; for $\Pi_{\mathsf J}E$, at $a\in\mathsf J$ the controls $\mathbf d_g(a,\cdot)$ and the words $\mathrm{sl}_g((a,d),\cdot)$ $(d\in\mathsf W)$. Every coordinate of $r$ is a copy of one digit, hence unary. The definition of $B_E$ reads
\[
 B_E(\mathbf d)=\sum_{\mathrm{sl}}L(\mathbf d\sqcup\mathrm{sl})\,(\mathsf{Match}_{\mathcal K}\otimes\Pi_{\mathsf J}E)\bigl(r\circ(\mathbf d\sqcup\mathrm{sl})\bigr),\qquad|A|=A_1 .
\]
(b) $A=\emptyset$, $L=1$ and $r$ the relabeling of digits $(Q\times G_t)\times Y\cong Q\times(G_t\times Y)$: $\Pi_{Q\times G_t}E(x)=\prod_g\prod_{q}\prod_{g''}E(x(g)((q,g''),\cdot))=\Pi_Qf_t(r\circ x)$.
\end{proof}

\begin{proposition}\label{cf:prop:mid}
Let $f,g$ be maps on arrays with digits $\iota,\kappa$, $g$ sign valued, $h,i_1,c,i_2,r\in\N$, and $p,q$ box tuples with $f\to_{i_1,c,p}g$, $i_1+k_p\le i_2$ and $\mathrm{Box}_{h,i}(q,g)$ for all $i$ with $i_2\le i$ and $i+k_q\le r$.

Then there is $M:(\F^\iota)^{G_T}\to\mathcal R$ with $f\Longrightarrow_{i_1,k_p,c}M$ at height $h$ (scalars), $|M(z)|_D\le2^{(a_p+m_p)2^T}$, $M(z)\in\mathcal R_{<i_1+k_p}$ for all $z$, and $\mathrm{Box}_{h,i}\bigl(q+(0,a_p+m_p,s_p+a_p,\alpha_p,0),M\bigr)$ for all $i$ with $i_2\le i$, $i+k_q\le r$.
\end{proposition}
\begin{proof}
Let $A,L,r'$ realize $f\to_{i_1,c,p}g$ and $M(z)=\sum_uL(z\sqcup u)\,g(r'\circ(z\sqcup u))$. Then $f\Longrightarrow_{i_1,k_p,c}M$; since $|g|_D\le1$, $|M(z)|_D\le2^{a_p2^T}2^{m_p2^T}$, and $M(z)\in\mathcal R_{<i_1+k_p}$. Fix $i$ with $i_2\le i$, $i+k_q\le r$.

Apply Lemma~\ref{cf:lem:boxcomp} with $S=\emptyset$, $e=0$, $m=m_p$, the set $A$ and $L,r'$ (independent of the empty states): $L(x)\in\mathcal R_{<i_1+k_p}\subseteq\mathcal R_{<i}$, and $M(z)[u=v]=M(z)\Longrightarrow_{i,0,c}M(z)$ for every $c$ by Lemma~\ref{lr:lem:local}(a).

It gives $\mathrm{Box}_{h,i}((0,m_p+|A|,s_p+|A|,\alpha_p,0)+q,M)$, and Lemma~\ref{cf:lem:boxmono} with $|A|\le a_p$ gives the claim.
\end{proof}

\begin{definition}[Environment]\label{cf:def:env}
For a table family $\mathcal V$, a truncation datum $\mathfrak F=(H_\bullet,D,s,\Delta)$ and $x,\allowbreak C,\allowbreak T,\allowbreak h,\allowbreak i_0,\allowbreak i_1,\allowbreak v_0,\allowbreak K,\allowbreak n\in\N$, $\mathrm{Env}(\mathcal V,\mathfrak F;x,\allowbreak C,\allowbreak T,\allowbreak h,\allowbreak i_0,\allowbreak i_1,\allowbreak v_0,\allowbreak K,\allowbreak n)$ means: $\mathfrak F$ is flat at height $h$ on $[i_0,i_1)$, $\Delta\le v_02^T$, $10^8\le T$, $1\le n\le T$, $K\ge1$, and there are $C_0,C'_0,\beta\in\N$ and a four-cycle table $\varphi$ for $(x+1,K,C_0,C'_0,\beta,n)$ (Definition~\ref{cr:def:cyctab}(2)) such that $\mathcal V$ offers $\varphi$ at every $j\in[i_0,i_1)$ and
\[
 256Ch\le C_0v_02^T,\qquad512C^2\le C_0,\qquad256C^2(x+2)(C_0+\beta)\le C'_0,\qquad(C_0+C'_0+\beta)n\le D .
\]
\end{definition}

\begin{definition}[The two estimates]\label{cf:def:est}
Let $x,C,C',e'\in\N$. For $K,L,v,u,\tau,T\in\N$ put
\begin{gather*}
 q_{\rm M}(K,L,v,u,\tau,T)=\bigl(3L,\ C'KLv\,b(u)^3,\ C'KLv\,b(u)^3,\ \lfloor v/u\rfloor(\tau+T)^{11},\ C'Lv\bigr),\\
 q_{\rm C}(\lambda,z,k_0,K,v)=\bigl(\lambda,\ z^2\lambda Kv,\ z^2\lambda Kv(k_0+1)^2,\ 0,\ z^2\lambda v\bigr)
\end{gather*}
($q_{\rm C}$ for $\lambda,z,k_0\in\N$). Below, $\mathcal V,\mathfrak F,T,h,i_0,i_1,v_0,K,n$ range over all data with $\mathrm{Env}(\mathcal V,\mathfrak F;x,\allowbreak C,\allowbreak T,\allowbreak h,\allowbreak i_0,\allowbreak i_1,\allowbreak v_0,\allowbreak K,\allowbreak n)$, and $\mathrm{Box}$ is taken over $\mathcal V$ in $\mathfrak F$ (Definition~\ref{od:def:records}).
\begin{enumerate}
\item The \emph{matching estimate} $\mathrm{ME}(x,C,C')$: for all such data and all $i,N,\tau,u,v\in\N$ with $i_0\le i$, $i+3L\le i_1$ where $L=b(T)$, and
\[
 (\tau+T)^{C'}\le u,\quad Nu\le v,\quad2^{\lfloor3T/4\rfloor+C'}u\le v,\quad C'v_0\le v,\quad C'v\le2^T,
\]
$\mathrm{Box}_{h,i}(q_{\rm M}(K,L,v,u,\tau,T),\mathsf{Match};N,\tau,u)$ holds.
\item The \emph{consistency estimate} $\mathrm{CE}(e',x,C,C')$: for all such data and all $i,W,k,k_0,z,\lambda,v\in\N$ with $i_0\le i$, $i+\lambda\le i_1$ and, with $L=b(T)$,
\begin{gather*}
 k\le T,\quad k^2\le z^{e'},\quad C'\le z,\quad(L+1)^{C'}\le\lambda,\quad C'\bigl(n+(L+1)^2\bigr)\le k_0,\quad W2^{2k}(k+1)\le v,\\
 2^{\lfloor T/2\rfloor+2k+k_0}T^{C'}\le v,\quad C'v_0\le v,\quad z^2\lambda v\le2^T,
\end{gather*}
$\mathrm{Box}_{h,i}(q_{\rm C}(\lambda,z,k_0,K,v),\mathsf{Cons};W,2^{2k},k)$ holds.
\end{enumerate}
\end{definition}

The estimates $\mathrm{ME}$ and $\mathrm{CE}$ are \cite[(434), (435)]{abcQ}; they are the subject of the following sections.

\begin{proposition}[Terminal boxes]\label{cf:prop:term}
Assume $\mathrm{ME}(x,C,C_{\rm M})$ and $\mathrm{CE}(e',x,C,C_{\rm C})$ for some $x,C,C_{\rm M},C_{\rm C},e'\in\N$, and $\mathrm{Env}(\mathcal V,\mathfrak F;x,\allowbreak C,\allowbreak T,\allowbreak h,\allowbreak i_0,\allowbreak i_1,\allowbreak v_0,\allowbreak K,\allowbreak n)$.

Let $L=b(T)$, $N_1,\allowbreak N_2,\allowbreak u_1,\allowbreak u_2,\allowbreak W,\allowbreak k,\allowbreak k_0,\allowbreak z,\allowbreak \lambda,\allowbreak v\in\N$ with $k\ge2$ satisfy the hypotheses of $\mathrm{ME}$ for $(N,\tau,u)=(N_\nu,2T,u_\nu)$ $(\nu=1,2)$ with $C'=C_{\rm M}$ and of $\mathrm{CE}$ for $(W,k,k_0,z,\lambda,v)$ with $C'=C_{\rm C}$.

Let $J_\nu,\kappa_\nu$ be finite sets with $|J_\nu|\le N_\nu$, $|\kappa_\nu|\le u_\nu$, and
\begin{gather*}
 g=\mathsf{Match}_{J_1,[T]\sqcup[T],\kappa_1}\otimes\bigl(\mathsf{Match}_{J_2,[T]\sqcup[T],\kappa_2}\otimes\mathsf{Cons}_{[W],[2^{2k}],[k-2],[2]}\bigr),\\
 q=q_{\rm M}(K,L,v,u_1,2T,T)+q_{\rm M}(K,L,v,u_2,2T,T)+q_{\rm C}(\lambda,z,k_0,K,v).
\end{gather*}
Then $\mathrm{Box}_{h,i}(q,g)$ for every $i$ with $i_0\le i$ and $i+6L+\lambda\le i_1$.
\end{proposition}
\begin{proof}
$\mathrm{ME}$ at $i$ and at $i+3L$ gives $\mathrm{Box}_{h,i}(q_{\rm M}(\cdot,u_1,\cdot),\allowbreak\mathsf{Match}_{J_1,\dots})$ and $\mathrm{Box}_{h,i+3L}(q_{\rm M}(\cdot,u_2,\cdot),\allowbreak\mathsf{Match}_{J_2,\dots})$ ($|[T]\sqcup[T]|=2T$); $\mathrm{CE}$ at $i+6L$ gives $\mathrm{Box}_{h,i+6L}(q_{\rm C},\mathsf{Cons}_{[W],[2^{2k}],[k-2],[2]})$, as $(k-2)+2=k$. All three indicators are sign valued, so are their products, and $k_{q_{\rm M}}=3L$. Lemma~\ref{cf:lem:boxprod} applied at $i+3L$ and then at $i$ gives the claim.
\end{proof}

\paragraph{Exceptional selectors and coefficients}
\begin{definition}[Two-size representations]\label{cf:def:two}
Let $P=(\mathfrak F,h_P,i_0,Q_\ast,c_P,\sigma)$ be a comparison datum, $k,\sigma_1,n_R\in\N$, $F,s:\{0,1\}\to\N$, $X,Y$ finite sets, $E:\F^Y\to\mathcal R$ and $f:\F^X\to\mathcal R$. A \emph{two-size representation} of $f$ with parameters $(P,\allowbreak k,\allowbreak \sigma_1,\allowbreak n_R,\allowbreak F,\allowbreak s)$ through $E$ consists of a finite set $R$ with $|R|\le n_R$, a tag map $\tau$ on $R$ and $V:\F^R\times\F^X\to\mathcal R$ such that $(R,\tau,V)$ is a comparison with selectors of $k$ steps for $f$ (Definition~\ref{lp:def:rep}), and for each $e\in\{0,1\}$ a sign valued $H_e:\F^{R\sqcup X\sqcup([F(e)]\times Y)}\to\mathcal R$ of plain size $\le s(e)$ (Definition~\ref{od:def:size}(1)) with
\[
 V(\xi,x)=\sum_{w\in\F^{[F(e)]\times Y}}H_e(\xi\sqcup x\sqcup w)\prod_{j<F(e)}E\bigl(w(j,\cdot)\bigr)\qquad(x\in\F^X)
\]
for every $\xi$ if $e=1$, and for every $\sigma_1$-admissible $\xi$ if $e=0$.
\end{definition}

\begin{proposition}[Exceptional selectors: two sizes]\label{cf:inp:slots}
Let $P$ be a comparison datum, $k,\allowbreak \sigma_1,\allowbreak n_R,\allowbreak M_\ast,\allowbreak G_\ast,\allowbreak q_0,\allowbreak u,\allowbreak l,\allowbreak \Lambda\in\N$, $F:\{0,1\}\to\N$, $X,I,Y_0,W_0$ finite sets, $e:X\to I\times G_l$ a bijection, $Y=Y_0\sqcup(W_0\times G_l)$, $E:\F^Y\to\mathcal R$ and $f:\F^X\to\mathcal R$.

Assume that $w\mapsto f\bigl(o\mapsto w(e(o)_1)(e(o)_2)\bigr)$ on $(\F^{G_l})^I$ has a selector representation with parameters $(P,\allowbreak k,\allowbreak \sigma_1,\allowbreak n_R,\allowbreak M_\ast,\allowbreak G_\ast,\allowbreak q_0,\allowbreak u,\allowbreak F(0),\allowbreak F(1))$ through $E$ (Definition~\ref{lp:def:rep}, with $\mathsf U=Y_0$, $\mathsf W=W_0$, $l'=l$), and that for $\epsilon\in\{0,1\}$
\[
 2\bigl(F(\epsilon)(u+|Y|)+|X|+1\bigr)\le2^\Lambda,\qquad n_R<2^\Lambda,\qquad q_0\le2^\Lambda .
\]
Then $f$ has a two-size representation with parameters $(P,\allowbreak k,\allowbreak \sigma_1,\allowbreak n_R,\allowbreak F,\allowbreak s)$ through $E$, where
\[
 s(\epsilon)=2F(\epsilon)u(q_0+3\Lambda)^{1020}+n_R+10^6\bigl(F(\epsilon)|Y|+|X|+1\bigr)(\Lambda+l+1)^3 .
\]
\end{proposition}
We prove Proposition~\ref{cf:inp:slots} as follows: with codes of the inputs and pairs (Definition~\ref{lp:def:addr}(2)), the address array of a selector representation is summed over, and the words at equal addresses are forced to agree by a consistency test on records (Lemma~\ref{c4:lem:addr}), computed by sorting (Lemma~\ref{p2:lem:cons}). In \cite{abcQ} this is the paragraph ``Forcing the positions by an integer test'' of \S41.1 \cite[(427), (428)]{abcQ}.

\begin{lemma}[Addresses by consistency]\label{c4:lem:addr}
Let $\mathsf U,\mathsf W,\mathcal J,I,P_0,C_I,C_P$ be finite sets, $l'\in\N$, $E:\F^{Y}\to\mathcal R$ with $Y=\mathsf U\sqcup(\mathsf W\times G_{l'})$, $\iota_I,\iota_P$ codes as in Definition~\ref{lp:def:addr}(2), and $(c,t)$ an address system representing $v$ through $E$ with address array $a$. For $x\in(\F^{G_{l'}})^I$ and $w\in\F^{\mathcal J\times Y}$ consider the following records, each with a key in $\F^{C_I}\times\F^{C_P}\times G_{l'}$ and a word in $\F$:
\begin{itemize}
\item for $(j,d,g)\in\mathcal J\times\mathsf W\times G_{l'}$: the record with key $(a(j,(d,C_I)),a(j,(d,C_P)),g)$ and word $w(j,(d,g))$, and the record with key $(0,0,g)$ and word $0$;
\item for $(o,g)\in I\times G_{l'}$: the record with key $(\iota_I(o),0,g)$ and word $x(o)(g)$; and one record with key $(0,0,0)$ and word $0$.
\end{itemize}
Let $K(a,x,w)\in\{0,1\}$ be the indicator that records with equal keys have equal words, and
\[
 \Gamma(a,x,w)=K(a,x,w)\prod_{(j,b)\in\mathcal J\times\mathsf U}[w(j,b)=a(j,b)].
\]
Then
\[
 \sum_{w\in\F^{\mathcal J\times Y}}\Gamma(a,x,w)\prod_{j\in\mathcal J}E\bigl(w(j,\cdot)\bigr)=v(x)\qquad(x\in(\F^{G_{l'}})^I).
\]
\end{lemma}
\begin{proof}
For a position $(j,d)$ put $\theta(j,d)=o$, $p$, $\bot$ according as $t(j,d)=o\in I$, $t(j,d)\in\{p\}\times\{0,1\}$, $t(j,d)=\bot$. By Definition~\ref{lp:def:addr}(2), the key of the first record of $(j,d,g)$ is $(\iota_I(\theta),0,g)$, $(0,\iota_P(\theta),g)$, $(0,0,g)$ in the three cases. Give the second record of $(j,d,g)$ and the last record the class $\bot$, and the record of $(o,g)$ the class $o$.

As $\iota_I,\iota_P$ are injective with $\iota_I(\bot)=0$, $\iota_P(\bot)=0$, two records have equal keys if and only if they have the same class in $I\sqcup P_0\sqcup\{\bot\}$ and the same $g$; every class $(\bot,g)$ with a first record contains a record with word $0$, and every class $(o,g)$ contains a record with word $x(o)(g)$.

For $y:P_0\to\F^{G_{l'}}$ let $w^y(j,b)=c_j(b)$ $(b\in\mathsf U)$ and $w^y(j,(d,g))=\mathrm{wd}_{j,d}(g)$ (Definition~\ref{lp:def:addr}(1)), and let $\mathcal Y$ be the set of $y$ with $y(p)=0$ for every unused $p$. We claim that $y\mapsto w^y$ is a bijection from $\mathcal Y$ onto $\{w:\Gamma(a,x,w)=1\}$. (i) For $y\in\mathcal Y$ the word of every record is $0$, $x(o)(g)$, $y(p)(g)$ according as its class is $\bot$, $o$, $p$ at $g$; hence
\[
 K(a,x,w^y)=1,\qquad w^y(j,b)=c_j(b)=a(j,b).
\]
(ii) Let $\Gamma(a,x,w)=1$.

For a used $p$ choose $(j,d)$ with $\theta(j,d)=p$ and put $y(p)(g)=w(j,(d,g))$; put $y(p)=0$ for unused $p$. By $K=1$, $w(j,(d,g))$ equals the word of any record of the same class at $g$, i.e.\ $0$, $x(o)(g)$, $y(p)(g)$; with $w(j,b)=a(j,b)=c_j(b)$ this is $w=w^y$. (iii) If $w^y=w^{y'}$ with $y,y'\in\mathcal Y$, then $y(p)=y'(p)$ for used $p$ (read at a position of $p$) and for unused $p$. Hence, by Definition~\ref{lp:def:addr}(1)(c),
\[
 \sum_w\Gamma(a,x,w)\prod_jE(w(j,\cdot))=\sum_{y\in\mathcal Y}\prod_jE\bigl(c_j,(\mathrm{wd}_{j,d})_{d\in\mathsf W}\bigr)=v(x).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cf:inp:slots}]
Let $(R,P_0,\tau,V)$ be the selector representation of $\tilde f(w)=f(o\mapsto w(e(o)_1)(e(o)_2))$, and $\varepsilon:\F^X\to(\F^{G_l})^I$, $\varepsilon(x)(o')(g)=x(e^{-1}(o',g))$, a bijection with $f=\tilde f\circ\varepsilon$. Put $V'(\xi,x)=V(\xi,\varepsilon(x))$.

\emph{Comparison.} $(R,\tau,V')$ is a comparison with selectors of $k$ steps for $f$: for $L:(\F^X)^{Q'}\to\mathcal R_{<i_0}$ apply \eqref{lp:eq:tensor} for $\tilde f$ to $\tilde L=L\circ(\varepsilon^{-1})^{Q'}$; then $\sum|\tilde L|_D=\sum|L|_D\le2^{c_P}$, and the substitution $x=\varepsilon^{-1}\circ\tilde x$ turns both sides of \eqref{lp:eq:tensor} for $(\tilde f,\tilde L,V)$ into those for $(f,L,V')$. Also $|R|\le n_R$.

\emph{Data.} Fix $\epsilon\in\{0,1\}$, put $F=F(\epsilon)$, $\mathcal J=[F]$, $C_I=C_P=[\Lambda]$, $N=Fu$, $q=q_0+3\Lambda$, $\sigma'=\Lambda$, and $M=F|Y|+|X|+1$, $m=\Lambda+l+1$. Since $|X|=|I|2^l$, the hypotheses give
\[
 |I|+1\le|X|+1<2^\Lambda,\quad|P_0|+1\le n_R+1\le2^\Lambda,\quad2N\le2^\Lambda,\quad q_0\le2^\Lambda,\quad q_0+|C_I|+|C_P|+\sigma'=q .
\]
Hence there are injective codes $\iota_I:I\sqcup\{\bot\}\to\F^{[\Lambda]}$, $\iota_P:P_0\sqcup\{\bot\}\to\F^{[\Lambda]}$ with $\iota_I(\bot)=\iota_P(\bot)=0$, and Definition~\ref{lp:def:rep} (with $F\le|\mathcal J|$, $|\mathcal J|u\le N$) gives address systems $(c_\xi,t_\xi)$ whose address arrays $\mathrm{ad}(\xi)\in\F^{\mathcal A}$, $\mathcal A=\mathcal J\times(\mathsf U\sqcup\mathsf W\times(C_I\sqcup C_P\sqcup\{\mathrm e\}))$, form a map of graph size $\le Nq^{1020}$, and $(c_\xi,t_\xi)$ represents $V(\xi,\cdot)$ through $E$ if $\epsilon=1$ or $\xi$ is $\sigma_1$-admissible.

\emph{The representation.} With $\Gamma$ of Lemma~\ref{c4:lem:addr} (for $l'=l$, $\mathsf U=Y_0$, $\mathsf W=W_0$) put
\[
 H_\epsilon(\xi\sqcup x\sqcup w)=\sum_{a\in\F^{\mathcal A}}\bigl[a=\mathrm{ad}(\xi)\bigr]\,\Gamma\bigl(a,\varepsilon(x),w\bigr)=\Gamma\bigl(\mathrm{ad}(\xi),\varepsilon(x),w\bigr)\in\{0,1\}.
\]
Lemma~\ref{c4:lem:addr} gives $V'(\xi,x)=\sum_wH_\epsilon(\xi\sqcup x\sqcup w)\prod_{j<F}E(w(j,\cdot))$ whenever $(c_\xi,t_\xi)$ represents $V(\xi,\cdot)$.

\emph{Size of $\Gamma$.} We use a site program for $T=0$ on the digits $\mathcal A\sqcup X\sqcup(\mathcal J\times Y)$. The records of Lemma~\ref{c4:lem:addr} number
\[
 N_{\rm r}=2F|\mathsf W|2^l+|I|2^l+1\le2F|Y|+|X|+1\le\min(2M,2^\Lambda),
\]
their keys are registers of width $k_{\rm r}=2\Lambda+l\le2m$ and their words registers of width $1$; all are references to the digits or to the constant gates (the digits of $\iota_I(o)$ and of $g$ are constants). Let $u_{\rm r}$ be least with $2^{u_{\rm r}}\ge N_{\rm r}$; then $u_{\rm r}\le\Lambda<m$ and $2^{u_{\rm r}}\le\max(1,2N_{\rm r}-1)<4M$. Lemma~\ref{p2:lem:cons} gives a program of length
\[
 n\le2+2^{u_{\rm r}-2}u_{\rm r}(u_{\rm r}+1)(10k_{\rm r}+5)+2^{u_{\rm r}+1}k_{\rm r}\le2+Mm^2\cdot25m+16Mm\le2+41Mm^3
\]
and $2^{u_{\rm r}}-1$ ternary factors with product $K(a,\varepsilon(x),w)$, by \eqref{p2:eq:cons}. With the $F|\mathsf U|\le M$ ternary factors $[w(j,b)=a(j,b)]$ there are $|C|\le5M$ factors and no auxiliary digits, so Lemma~\ref{b2:lem:plain}(h),(e) gives plain size $\le5M+2+41Mm^3\le48Mm^3$ for $(a,x,w)\mapsto\Gamma(a,\varepsilon(x),w)$.

\emph{Size of $H_\epsilon$.} The graph of $\mathrm{ad}$ has plain size $\le Nq^{1020}$, and
\[
 |\mathcal A|=F(|\mathsf U|+|\mathsf W|(2\Lambda+1))\le F|Y|(2\Lambda+1)\le2Mm.
\]
By Lemma~\ref{b2:lem:plain}(e),(b),(c), $H_\epsilon$ has plain size
\[
 \le|\mathcal A|+Nq^{1020}+48Mm^3\le Fu(q_0+3\Lambda)^{1020}+50Mm^3\le s(\epsilon),
\]
and it is sign valued. Thus $(R,\tau,V')$ and $H_0,H_1$ form a two-size representation with parameters $(P,k,\sigma_1,n_R,F,s)$ through $E$.
\end{proof}

\begin{proposition}[Separating the exceptional factors]\label{cf:inp:first}
Let $f$ have a two-size representation with parameters $(P,\allowbreak k,\allowbreak \sigma_1,\allowbreak n_R,\allowbreak F,\allowbreak s)$ through $E:\F^Y\to\mathcal R$, $f:\F^X\to\mathcal R$, $P=(\mathfrak F,h_P,i_0,Q_\ast,c_P,\sigma)$, and let $E(0)=1$. Let $T,R,x\in\N$ and $Q$ a finite set with
\[
 10^8\le T,\quad|Q|2^T\le Q_\ast,\quad2k\sigma\le\sigma_1R2^T,\quad(|Q|+R+1)T^5\le x\le2^T,\quad|Q|n_R\le2^T .
\]
Then, for every table family $\mathcal V$,
\[
 \Pi_Qf\ \to_{i_0,c_P,p_2}\ \mathsf{Match}_{Q\sqcup[R],\,[T]\sqcup[T],\,[n_R]\sqcup X}\otimes\Pi_{(Q\times[F(0)])\sqcup([R]\times[F(1)])}E,
\]
where $p_2=(k,0,s_2,xT^2,a_2)$ with
\begin{align*}
 s_2&=10^6\bigl(|Q|(s(0)+F(0)|Y|+n_R+(k+1)T)+R(s(1)+F(1)|Y|+n_R+|X|)\\
 &\qquad\qquad+(k+1)T^2\bigr)+2xT^4,\\
 a_2&=|Q|(n_R+F(0)|Y|+3T)+R(n_R+|X|+F(1)|Y|+3T).
\end{align*}
\end{proposition}
We prove Proposition~\ref{cf:inp:first} as follows. Exceptional occurrences (those whose selector values are not $\sigma_1$-admissible) number at most $R2^T$ (Lemma~\ref{c4:lem:sep}(a)); they are listed in order and joined to the first extra positions by matched records whose names are the ranks (Lemma~\ref{c4:lem:order}); the representation $H_0$ is used at ordinary occurrences and $H_1$ at the extra positions (Lemma~\ref{c4:lem:sep}(b)).

The global conditions are written as translated formulas by Lemma~\ref{c4:lem:tags} and by the simulation of Proposition~\ref{b2:prop:sim}. In \cite{abcQ} the statement is \cite[(429), (430)]{abcQ} of \S41.1.

\emph{Notation.} Let $\Lambda_k=[i_0,i_0+k)\times\{0,1\}$. For a tag map $\tau$ on a finite set $R_\circ$ with values in $\Lambda_k\sqcup\{\bot\}$ and $\lambda\in\Lambda_k$ put $R_\lambda=\tau^{-1}(\lambda)$; then $n_\lambda(\xi)=0$ for $\lambda\notin\Lambda_k$, and $\xi\in\F^{R_\circ}$ is not $\sigma_1$-admissible iff $n_\lambda(\xi)>\sigma_1$ for some $\lambda\in\Lambda_k$ with $R_\lambda\ne\emptyset$. For a set $\tau'$ of name digits, a \emph{control} is an element of $\F^{\{\mathrm{act},\mathrm{side}\}\sqcup\tau'}$.

\begin{lemma}[Ordered assignment]\label{c4:lem:order}
Let $J,J'$ be finite sets with bijections $\nu:J\to[|J|]$, $\nu':J'\to[|J'|]$, $W\in\N$ with $|J|+|J'|<2^W$, $\tau'$ a set with a bijection $[W]\to\tau'$, and $\mathrm{cd}(n)\in\F^{\tau'}$ the binary digits of $n<2^W$. For controls $c:J\to\F^{\{\mathrm{act},\mathrm{side}\}\sqcup\tau'}$, $c':J'\to\F^{\{\mathrm{act},\mathrm{side}\}\sqcup\tau'}$ let $S_c=\{j:c_j(\mathrm{act})=1\}$, $\varrho_c(j)=|\{i\in S_c:\nu(i)<\nu(j)\}|$, and let $\mathrm{Ord}(c,c')\in\{0,1\}$ be the indicator of
\[
\begin{gathered}
 c_j(\mathrm{side})=0,\quad c_j|_{\tau'}=\mathrm{cd}(\varrho_c(j))\qquad(j\in J),\\
 c'_{j'}(\mathrm{side})=1,\quad c'_{j'}|_{\tau'}=\mathrm{cd}(\nu'(j')),\quad c'_{j'}(\mathrm{act})=[\nu'(j')<|S_c|]\qquad(j'\in J').
\end{gathered}
\]
Then $\mathrm{Ord}$ has plain size $\le2+(7W+3)(|J|+|J'|)$ over $\mathcal V_\emptyset$.
\end{lemma}
\begin{proof}
We use a site program for $T=0$ on the digits of $(c,c')$. Let $j_t=\nu^{-1}(t)$. Let $r_0$ be the constant register $0$ of width $W$ and, for $t<|J|$, $r_{t+1}$ the first $W$ digits of the register of Lemma~\ref{b2:lem:arith}(a) for $r_t$ and the register $(c_{j_t}(\mathrm{act}),\mathbf0,\dots,\mathbf0)$ of width $W$ ($5W$ gates).

We show $r_t=|\{t'<t:j_{t'}\in S_c\}|$ $(0\le t\le|J|)$ by induction on $t$. For $t=0$ both sides are $0$. If it holds for $t<|J|$, then $r_t+c_{j_t}(\mathrm{act})\le t+1\le|J|<2^W$, so the reduction modulo $2^W$ in Lemma~\ref{b2:lem:arith}(a) is trivial and
\[
 r_{t+1}=r_t+c_{j_t}(\mathrm{act})=|\{t'<t:j_{t'}\in S_c\}|+[j_t\in S_c]=|\{t'<t+1:j_{t'}\in S_c\}| .
\]
As $\nu(i)<\nu(j_t)=t$ iff $i=j_{t'}$ with $t'<t$, $r_t=\varrho_c(j_t)$ $(t<|J|)$, and $r_{|J|}=|S_c|$. For $j'\in J'$, Lemma~\ref{b2:lem:arith}(b) for the registers $(e,e')=(\text{the constant }\nu'(j'),r_{|J|})$ gives a gate $b_{j'}=[\nu'(j')<|S_c|]$ ($6W+1$ gates).

The factors are the ternary factors $[c_{j_t}(\tau'_i)=r_{t,i}]$ $(i<W)$, $[c_{j_t}(\mathrm{side})=0]$, $[c'_{j'}(\tau'_i)=\mathrm{cd}(\nu'(j'))_i]$, $[c'_{j'}(\mathrm{side})=1]$, $[c'_{j'}(\mathrm{act})=b_{j'}]$.

Their product is $\mathrm{Ord}(c,c')$. With $n=2+5W|J|+(6W+1)|J'|$ gates and $(W+1)|J|+(W+2)|J'|$ factors, Lemma~\ref{b2:lem:plain}(h) (all factors ternary) gives the size bound.
\end{proof}

\begin{lemma}[Tag counts]\label{c4:lem:tags}
Let $Q,R_\circ$ be finite, $\tau$ a tag map on $R_\circ$ with values in $\Lambda_k\sqcup\{\bot\}$, and $\sigma,T\in\N$ with $|Q||R_\circ|\le2^T$. Then
\[
 \mathrm{Cnt}(\xi)=\Bigl[\forall\lambda:\ \sum_{g\in G_T}\sum_{q\in Q}n_\lambda\bigl(\xi(g)(q,\cdot)\bigr)\le\sigma\Bigr]\qquad(\xi:G_T\to\F^{Q\times R_\circ})
\]
is a translated formula of size $\le2+30|Q||R_\circ|+2k(10T^2+17T+7)$ over $\mathcal V_\emptyset$.
\end{lemma}
\begin{proof}
Only $\lambda\in\Lambda_k$ with $R_\lambda\ne\emptyset$ matter. Put $W=2T+1$. For such $\lambda$: Lemma~\ref{b2:lem:global}(a) for the $|Q||R_\lambda|$ registers $\xi_{q,r}$ $(r\in R_\lambda)$ of width $1$ gives, with $\le30|Q||R_\lambda|$ gates, a register $e_\lambda$ with $e_\lambda(g)=\sum_qn_\lambda(\xi(g)(q,\cdot))\le|Q||R_\lambda|\le2^T$, of width $\le T+1$ (completed by $(0,\mathbf0)$ to width $W$); Lemma~\ref{b2:lem:global}(b) gives, with $5WT$ gates, a register with value $N_\lambda\bmod2^W$ at every site, $N_\lambda=\sum_ge_\lambda(g)\le2^T|Q||R_\lambda|\le2^{2T}<2^W$; Lemma~\ref{b2:lem:arith}(b) with the constant register $\min(\sigma,2^W-1)$ gives a gate $b_\lambda=[N_\lambda\le\sigma]$ ($6W$ gates).

The factors are the ternary factors $[b_\lambda=1]$ at offset $0$; their product over $g$ and $\lambda$ is $\mathrm{Cnt}(\xi)$. There are no auxiliary digits, $\le2k$ factors and $\le2+30|Q||R_\circ|+2k(5WT+6W)$ gates; Lemma~\ref{b2:lem:gates} gives the bound, as $5WT+6W+1=10T^2+17T+7$.
\end{proof}

\begin{lemma}[Local factors]\label{c4:lem:site}
\textup{(a)} Let $\tau$ be a tag map on $R_\circ$ with values in $\Lambda_k\sqcup\{\bot\}$ and $\sigma_1\in\N$. Then $(\xi,a)\mapsto[a=1\Leftrightarrow\xi\text{ is not }\sigma_1\text{-admissible}]$ on $\F^{R_\circ\sqcup\{a\}}$ has plain size $\le44|R_\circ|+2k+3$ over $\mathcal V_\emptyset$.
\textup{(b)} Let $P,W'$ be finite and $H$ on $\F^{P\sqcup W'}$ of plain size $\le s$. Then on $\F^{\{a\}\sqcup P\sqcup W'}$
\[
\begin{gathered}
 O_H(a,p,w)=[a=1][w=0]+[a=0]H(p\sqcup w),\\
 X_H(a,p,w)=[a=1]H(p\sqcup w)+[a=0][p=0][w=0]
\end{gathered}
\]
have plain sizes $\le10(s+|W'|)+26$ and $\le10(s+|P|+|W'|)+26$.
\end{lemma}
\begin{proof}
(a) For $\lambda\in\Lambda_k$ with $R_\lambda\ne\emptyset$, Lemma~\ref{b2:lem:global}(a) gives with $\le30|R_\lambda|$ gates a register of value $n_\lambda(\xi)$ and width $W_\lambda\le|R_\lambda|+1$, and Lemma~\ref{b2:lem:arith}(b) with the constant register $\min(\sigma_1,2^{W_\lambda}-1)$ gives with $6W_\lambda+1$ gates a gate $b_\lambda=[\sigma_1<n_\lambda(\xi)]$.

Let $o$ be the disjunction of the $b_\lambda$ ($\le2k$ gates; $o=\mathbf0$ if there are none). The single factor is $[a=o]$. There are $\le2+\sum_\lambda(36|R_\lambda|+7)+2k\le2+43|R_\circ|+2k$ gates; apply Lemma~\ref{b2:lem:plain}(h). (b) $[a=1][w=0]$ has size $\le1+|W'|$ (the $|W'|+1$ ternary factors $[w_t=0]$ and $[a=1]$, Definition~\ref{od:def:size}(1)) and $[a=0]H(p\sqcup w)$ size $\le s+1$ (Lemma~\ref{b2:lem:plain}(b), $[a=0]$ being one ternary factor); Lemma~\ref{b2:lem:plain}(d) with two summands gives $\le10(s+|W'|+2)+6$.

For $X_H$, $[a=1]H(p\sqcup w)$ has size $\le s+1$ (Lemma~\ref{b2:lem:plain}(b)) and $[a=0][p=0][w=0]$ size $\le1+|P|+|W'|$ (the ternary factors $[a=0]$, $[p_t=0]$, $[w_t=0]$); Lemma~\ref{b2:lem:plain}(d) gives
\[
 \le10\bigl((s+1)+(1+|P|+|W'|)\bigr)+6=10(s+|P|+|W'|)+26.
\]
\end{proof}

\begin{lemma}[Separation identity]\label{c4:lem:sep}
Let $f$ have a two-size representation $(R_\circ,\tau,V,H_0,H_1)$ with parameters $(P,k,\sigma_1,n_R,F,s)$ through $E:\F^Y\to\mathcal R$, $E(0)=1$, $f:\F^X\to\mathcal R$, $\sigma$ the last entry of $P$, $J,J'$ finite sets, $\xi:J\to\F^{R_\circ}$ and $S=\{j:\xi_j\text{ not }\sigma_1\text{-admissible}\}$.
\begin{itemize}
\item[(a)] If $\sum_{j\in J}n_\lambda(\xi_j)\le\sigma$ for all $\lambda$ and $2k\sigma\le\sigma_1|J'|$, then $|S|\le|J'|$.
\item[(b)] Assume $|S|\le|J'|$ and the setting of Lemma~\ref{c4:lem:order} with $\tau'=[T]\sqcup[T]$, $W=2T$. Let $\epsilon:R_\circ\hookrightarrow[n_R]$, and $\iota(p)\in\F^{[n_R]\sqcup X}$ for $p\in\F^{R_\circ\sqcup X}$ the extension by $0$ along $\epsilon$; $\iota$ is injective. For $x:J\to\F^X$ put $p_j=\xi_j\sqcup x_j$.

For controls $c,c'$, $y:J'\to\F^{R_\circ\sqcup X}$, $w:J\to\F^{[F(0)]\times Y}$, $w':J'\to\F^{[F(1)]\times Y}$ consider the records $j\in J$ with control $c_j$ and word $\iota(p_j)$, and $j'\in J'$ with control $c'_{j'}$ and word $\iota(y_{j'})$, and let $\mathsf m=\mathsf m_{J\sqcup J'}$ be their matching indicator (Definition~\ref{od:def:records}). Then
\[
 \sum_{c,c',y,w,w'}\ \prod_{j\in J}[c_j(\mathrm{act})=[j\in S]]\,\mathrm{Ord}(c,c')\,\Omega\,\mathsf m\,\prod_{j\in J}E^{(0)}(w_j)\prod_{j'\in J'}E^{(1)}(w'_{j'})=\prod_{j\in J}V(\xi_j,x_j),
\]
where
\[
 \Omega=\prod_jO_{H_0}(c_j(\mathrm{act}),p_j,w_j)\prod_{j'}X_{H_1}(c'_{j'}(\mathrm{act}),y_{j'},w'_{j'})
\]
and $E^{(e)}(v)=\prod_{t<F(e)}E(v(t,\cdot))$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Each $j\in S$ has $\lambda\in\Lambda_k$ with $n_\lambda(\xi_j)\ge\sigma_1+1$, and $|\Lambda_k|=2k$. Hence
\[
 (\sigma_1+1)|S|\le\sum_{j\in J}\sum_{\lambda\in\Lambda_k}n_\lambda(\xi_j)\le2k\sigma\le\sigma_1|J'|\le(\sigma_1+1)|J'| .
\]
(b) $\iota$ is injective since $\epsilon$ is. The first factor forces $S_c=S$, and $\mathrm{Ord}$ then determines $c,c'$; for these, active records are the $j\in S$ (side $0$, name $\mathrm{cd}(\varrho(j))$, $\varrho=\varrho_c$) and the $j'$ with $\nu'(j')<|S|$ (side $1$, name $\mathrm{cd}(\nu'(j'))$).

The map $\varrho:S\to[|S|]$ is a bijection, $\psi=\nu'^{-1}\circ\varrho:S\to\{j':\nu'(j')<|S|\}$ is a bijection (as $|S|\le|J'|$), and $\mathrm{cd}$ is injective on $[2^W]\ni\varrho(j),\nu'(j')$.

So the mates of $j\in S$ are $j$ and $\psi(j)$, those of an active $j'$ are $j'$ and $\psi^{-1}(j')$, the matching condition $\mathrm{Mt}$ holds, and
\[
 \mathsf m=\prod_{j\in S}\bigl[\iota(p_j)=\iota(y_{\psi(j)})\bigr]=\prod_{j\in S}\bigl[y_{\psi(j)}=p_j\bigr].
\]
The sum over $(y,w,w')$ factors over $j\notin S$, over $j\in S$ together with $\psi(j)$, and over the inactive $j'$. Using $E(0)=1$ and Definition~\ref{cf:def:two} ($H_0$ for the $\sigma_1$-admissible $\xi_j$, $j\notin S$; $H_1$ for all $\xi$):
\begin{align*}
 j\notin S:&\quad\sum_{w}H_0(p_j\sqcup w)E^{(0)}(w)=V(\xi_j,x_j);\\
 j\in S:&\quad\sum_w[w=0]E^{(0)}(w)\cdot\sum_{y,w'}[y=p_j]H_1(y\sqcup w')E^{(1)}(w')=1\cdot V(\xi_j,x_j);\\
 \nu'(j')\ge|S|:&\quad\sum_{y,w'}[y=0][w'=0]E^{(1)}(w')=1 .
\end{align*}
The product of these factors is $\prod_jV(\xi_j,x_j)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cf:inp:first}]
Let $(R_\circ,\tau,V,H_0,H_1)$ be the two-size representation, $|R_\circ|\le n_R$, $\epsilon:R_\circ\hookrightarrow[n_R]$, $B=[R]$, $J=G_T\times Q$, $J'=G_T\times B$ with bijections $\nu,\nu'$ onto $[2^T|Q|]$, $[2^TR]$, $\tau'=[T]\sqcup[T]$, $W=2T$. By $10^8\le T$ and $(|Q|+R+1)T^5\le x\le2^T$,
\begin{equation}\label{c4:eq:firstnum}
 |Q|+R+1\le2^T,\quad|J|+|J'|<2^{2T},\quad(|Q|+R)(2T+2)\le4x,\quad2+(14T+3)2^T(|Q|+R)\le x2^T .
\end{equation}

\emph{The arrow.} Let $\iota_0=Q\times X$ be the digits of $\Pi_Qf$ and
\[
 A=Q\times R_\circ\ \sqcup\ (Q\sqcup B)\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau')\ \sqcup\ B\times(R_\circ\sqcup X)\ \sqcup\ Q\times[F(0)]\times Y\ \sqcup\ B\times[F(1)]\times Y,
\]
whose parts at a site $g$ are $\xi_{(g,q)}$, the controls $c_{(g,q)},c'_{(g,b)}$, $y_{(g,b)}$, $w_{(g,q)}$, $w'_{(g,b)}$. As $2T+2\le3T$ and $|R_\circ|\le n_R$, $|A|\le a_2$. Let $r$ send $(z\sqcup u)(g)$ to the following digits of the target: at $q\in Q$ the record with control $c_{(g,q)}$ and word $\iota(\xi_{(g,q)}\sqcup z(g)(q,\cdot))$, at $b\in B$ the record with control $c'_{(g,b)}$ and word $\iota(y_{(g,b)})$, and the words $w_{(g,q)}(t,\cdot)$, $w'_{(g,b)}(t,\cdot)$ at $(q,t)$, $(b,t)$; each coordinate is a copy of a digit or $0$, hence unary.

Then the target $g^\ast=\mathsf{Match}_{Q\sqcup[R],\tau',[n_R]\sqcup X}\otimes\Pi_{(Q\times[F(0)])\sqcup([R]\times[F(1)])}E$ satisfies $g^\ast(r\circ(z\sqcup u))=\mathsf m\prod_jE^{(0)}(w_j)\prod_{j'}E^{(1)}(w'_{j'})$ with $\mathsf m$ as in Lemma~\ref{c4:lem:sep}(b). Put
\[
 L(z\sqcup u)=\mathrm{Cnt}(\xi)\,\mathrm{Ord}(c,c')\prod_{j\in J}\bigl[c_j(\mathrm{act})=1\Leftrightarrow\xi_j\text{ not }\sigma_1\text{-admissible}\bigr]\,\Omega,
\]
with $p_j=\xi_j\sqcup z(g)(q,\cdot)$ for $j=(g,q)$ in $\Omega$. $L$ is sign valued, so $|L|_D\le1=2^{0\cdot2^T}$ and $L\in\mathcal R_{<i_0+k}$.

\emph{Identity.} Fix $z$ and $\xi$. If $\mathrm{Cnt}(\xi)=1$, then $\sum_{j\in J}n_\lambda(\xi_j)\le\sigma$ for all $\lambda$ ($n_\lambda=0$ for $\lambda\notin\Lambda_k$), and $2k\sigma\le\sigma_1R2^T=\sigma_1|J'|$, so Lemma~\ref{c4:lem:sep}(a),(b) apply. Summing over the remaining digits of $u$,
\[
 \Phi'(z):=\sum_{u:G_T\to\F^A}L(z\sqcup u)\,g^\ast\bigl(r\circ(z\sqcup u)\bigr)=\sum_{\xi:J\to\F^{R_\circ}}\Bigl[\forall\lambda:\ \sum_{j\in J}n_\lambda(\xi_j)\le\sigma\Bigr]\prod_{(g,q)\in J}V\bigl(\xi_{(g,q)},z(g)(q,\cdot)\bigr).
\]

\emph{Comparison.} Let $L'$ be a test of type $(i_0,c_P,a)$ on $X'\times Y'\times Z\times\{\ast\}\times\{\ast\}$, $Z=(\F^{\iota_0})^{G_T}$. For fixed $(x',y')$ apply \eqref{lp:eq:tensor} with $Q'=J$ ($|J|=|Q|2^T\le Q_\ast$) and $L'(x',y',\cdot)$, read on $(\F^X)^{J}\cong Z$; as $\Pi_Qf(z)=\prod_{(g,q)}f(z(g)(q,\cdot))$,
\[
 \mathcal T_{i_0}(L'\,\Pi_Qf)\equiv_{2k2^{-s}}\mathcal T_{i_0+k}(L'\Phi')\quad\text{entrywise}.
\]
Lemma~\ref{lr:lem:leadsto}(a) gives $\Pi_Qf\Longrightarrow_{i_0,k,c_P}\Phi'$ at every height.

\emph{Size.} By Lemma~\ref{c4:lem:tags} ($|Q||R_\circ|\le|Q|n_R\le2^T$), $\mathrm{Cnt}$ composed with the projection to the digits $\xi$ (Lemma~\ref{bx:lem:calc}(b)) is a translated formula of size $s_{\rm C}=2+30|Q|n_R+2k(10T^2+17T+7)$.

By Lemma~\ref{c4:lem:order} for $(J,J',W)$ and \eqref{c4:eq:firstnum}, $\mathrm{Ord}$, as a map on $\F^{G_T\times\kappa}$ with $\kappa=(Q\sqcup B)\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau')$, $|\kappa|\le4x$, has size $\le x2^T$ over $\mathcal V_\emptyset$; Proposition~\ref{b2:prop:sim} gives translated size $300x(T+3)$ with $100x(T+3)$ parameters over $\mathcal V_\emptyset$.

The remaining factors are $\prod_g\Psi((z\sqcup u)(g))$ with $\Psi$ a product of $|Q|$ factors of Lemma~\ref{c4:lem:site}(a), $|Q|$ factors $O_{H_0}$ and $R$ factors $X_{H_1}$, of plain size
\[
 s_\Psi\le|Q|\bigl(44n_R+2k+29+10s(0)+10F(0)|Y|\bigr)+R\bigl(10s(1)+10n_R+10|X|+10F(1)|Y|+26\bigr)
\]
(Lemmas~\ref{c4:lem:site}, \ref{b2:lem:plain}(b),(e)); by Lemma~\ref{bx:lem:calc}(e) it is a translated formula of size $s_\Psi$. Formulas over $\mathcal V_\emptyset$ are formulas over $\mathcal V$ (slots $[a]$ read as slot $0$). By Lemma~\ref{bx:lem:calc}(c),(a), $L$ has translated size $s_{\rm C}+300x(T+3)+s_\Psi$ with $100x(T+3)\le xT^2$ parameters over $\mathcal V$. Since $T\ge10^8$, $x\ge T^5$ and $R\le x$,
\[
 2+26R+300x(T+3)\le2xT^4,\quad2k(10T^2+17T+7)\le22kT^2,\quad|Q|(2k+29)\le31|Q|(k+1)T,
\]
and comparing the remaining terms coefficientwise gives $s_{\rm C}+300x(T+3)+s_\Psi\le s_2$. Hence $(A,L,r)$ realize $\Pi_Qf\to_{i_0,c_P,p_2}g^\ast$ with $p_2=(k,0,s_2,xT^2,a_2)$.
\end{proof}

\paragraph{Coefficient recovery}
In this paragraph, we prove Lemma~\ref{cf:inp:digit}: the Laurent coefficients of $E(y)$ are written in signed binary digits placed at the monomials $X^\alpha X_i^{-j}$ (Lemma~\ref{c4:lem:digits}), the digits are read from constant records of consistency groups (Lemma~\ref{c4:lem:groups}), and the passage from $E$ to the digit sum is Lemma~\ref{lr:lem:local}(d). In \cite{abcQ} this is \cite[(431)]{abcQ} of \S41.2.

For $d\in\N$ let $w_d:\F^{[d+1]}\to\{-1,0,1\}\times\Z$, $w_d(v)=(1,\mathrm{num}(v)-2^d)$. For $i,d\in\N$ put $\Phi_{i,d}=[i+1]\times[d+1]$ and, for $\varphi\in\F^{\Phi_{i,d}}$,
\[
 X^{[\varphi]}=\prod_{t\le i}X_t^{\mathrm{num}(\varphi(t,\cdot))-2^d}\in\mathcal R_{<i+1},\qquad\bigl|\mathrm{num}(\varphi(t,\cdot))-2^d\bigr|\le2^d .
\]

\begin{lemma}[Signed binary digits]\label{c4:lem:digits}
Let $i,m,d,D_1\in\N$, $D_1\ge1$, $D_1m+m<2^d$, and $V\in\mathcal R_{<i}$ with $|V|_{D_1}\le2^m$. Then there is $\beta:\F^{\Phi_{i,d}}\to\{-1,0,1\}$ with
\[
 V^\ast:=\sum_{\varphi\in\F^{\Phi_{i,d}}}\beta(\varphi)\,X^{[\varphi]}\ \sim_i\ V .
\]
\end{lemma}
\begin{proof}
Write $V=\sum_\alpha v_\alpha X^\alpha$. By Lemma~\ref{od:lem:count} (with $D=D_1$, $h=m$) and $|v_\alpha|\le|V|_{D_1}$,
\[
 \alpha\in\mathrm{supp}\,V\ \Longrightarrow\ |\alpha|_1\le D_1m,\quad\alpha_t=0\ (t\ge i),\quad|v_\alpha|\le2^m<2^{m+1}.
\]
Let $|v_\alpha|=\sum_{j=0}^m b_{\alpha,j}2^j$ with $b_{\alpha,j}\in\{0,1\}$. For $\alpha\in\mathrm{supp}\,V$ and $0\le j\le m$ put $\lambda(\alpha,j)=\alpha-je_i$. Since $\alpha_i=0$, $(\alpha,j)\mapsto\lambda(\alpha,j)$ is injective. Further $\lambda(\alpha,j)_t=0$ for $t>i$, $|\lambda(\alpha,j)_t|\le D_1m<2^d$ for $t<i$ and
\[
 \lambda(\alpha,j)_i=-j\in[-m,0]\subseteq[-2^d,0].
\]

Hence $\lambda(\alpha,j)_t+2^d\in[0,2^{d+1})$ $(t\le i)$, and since $\mathrm{num}:\F^{d+1}\to[2^{d+1}]$ is a bijection there is a unique $\varphi_{\alpha,j}$ with $X^{[\varphi_{\alpha,j}]}=X^{\lambda(\alpha,j)}$; the map $(\alpha,j)\mapsto\varphi_{\alpha,j}$ is injective. Put $\beta(\varphi_{\alpha,j})=\mathrm{sgn}(v_\alpha)b_{\alpha,j}$ and $\beta=0$ elsewhere. Then
\[
 V^\ast=\sum_{\alpha\in\mathrm{supp}V}\mathrm{sgn}(v_\alpha)\sum_{j=0}^mb_{\alpha,j}X^{\alpha-je_i}.
\]
Let $L=\sum_\gamma l_\gamma X^\gamma\in\mathcal R$ and $\mathsf P$ with $\mathsf P(\gamma+de_i)\Leftrightarrow\mathsf P(\gamma)$. Since $S(\gamma+\alpha-je_i)=S(\gamma+\alpha)-j$,
\[
 [LX^{\alpha-je_i}]_{\mathsf P}=\sum_\gamma l_\gamma[\mathsf P(\gamma+\alpha-je_i)]\,2^{-S(\gamma+\alpha)+j}=2^j[LX^\alpha]_{\mathsf P}.
\]
By linearity (Lemma~\ref{od:lem:norm}(e)),
\[
 [LV^\ast]_{\mathsf P}=\sum_\alpha\mathrm{sgn}(v_\alpha)\sum_jb_{\alpha,j}2^j[LX^\alpha]_{\mathsf P}=\sum_\alpha v_\alpha[LX^\alpha]_{\mathsf P}=[LV]_{\mathsf P}.
\]
\end{proof}

The relation $\sim_i$ is multiplicative: if $V'_\nu\sim_iV_\nu$ $(\nu=1,2)$, then for $L$ and $\mathsf P$ as in Definition~\ref{od:def:laurent}(5)
\begin{equation}\label{c4:eq:simprod}
 [LV'_1V'_2]_{\mathsf P}=[(LV'_2)V'_1]_{\mathsf P}=[(LV'_2)V_1]_{\mathsf P}=[(LV_1)V'_2]_{\mathsf P}=[LV_1V_2]_{\mathsf P},
\end{equation}
so $V'_1V'_2\sim_iV_1V_2$, and by induction $\prod_cV'_c\sim_i\prod_cV_c$ for finite families.

\begin{lemma}[Consistency groups]\label{c4:lem:groups}
Let $Q,N,J,K$ be finite sets, $K\ne\emptyset$, and $n\in\N$ with $|J|\le|Q|n$ and $|K|+n\le|N|$.
\begin{itemize}
\item[(a)] There is $\rho:Q\times N\to J\sqcup K$ such that every $j\in J$ equals $\rho(q,a)$ for some $(q,a)$, and for every $q\in Q$ and $t\in K$ there is $a\in N$ with $\rho(q,a)=t$.
\item[(b)] Let $\rho$ be as in (a), $\kappa$ a finite set, $\nu:K\to\F^\kappa$, and $\tau:J\to K$, $\omega:J\to\F^\kappa$. For $q\in Q$ let the pairs $(c_q(a),w_q(a))_{a\in N}$ be $(\tau_j,\omega_j)$ if $\rho(q,a)=j\in J$ and $(t,\nu(t))$ if $\rho(q,a)=t\in K$. Then
\[
 \prod_{q\in Q}\mathsf k_N(c_q,w_q)=\prod_{j\in J}\bigl[\omega_j=\nu(\tau_j)\bigr].
\]
\end{itemize}
\end{lemma}
\begin{proof}
(a) Choose injections $\epsilon:J\hookrightarrow Q\times[n]$ and $\epsilon':K\sqcup[n]\hookrightarrow N$, and $t_0\in K$. Put $\rho(q,\epsilon'(t))=t$; $\rho(q,\epsilon'(b))=j$ if $b\in[n]$ and $\epsilon(j)=(q,b)$; and $\rho(q,a)=t_0$ in all other cases. Then $j=\rho(\epsilon(j)_1,\epsilon'(\epsilon(j)_2))$.
(b) Both sides lie in $\{0,1\}$. If the left side is $1$, let $j\in J$, $\rho(q,a)=j$ and $\rho(q,b)=\tau_j$; then $c_q(a)=\tau_j=c_q(b)$, so $\omega_j=w_q(a)=w_q(b)=\nu(\tau_j)$. If the right side is $1$, then $w_q(a)=\nu(c_q(a))$ for all $(q,a)$, so $c_q(a)=c_q(b)$ implies $w_q(a)=w_q(b)$.
\end{proof}

\begin{lemma}[Coefficient recovery by consistency]\label{cf:inp:digit}
Let $T,i,c,h,D_1,m,d,k,W\in\N$, $J,Y$ finite sets and $E:\F^Y\to\mathcal R$ with $|E(y)|_{D_1}\le2^m$ and $E(y)\in\mathcal R_{<i}$ for all $y$. Assume
\[
 1\le D_1,\quad D_1m+m<2^d\le D,\quad|Y|+(i+1)(d+1)+3\le k,\quad2|J|\le W2^{2k},
\]
that $\mathcal V$ offers $w_d$ at every $j\le i$, that $\mathfrak F$ is flat at height $h$ on $[i,i+1)$ and $c+2(|J|k+1)2^T+s\le h$. Then
\[
 \Pi_JE\ \to_{i,c,p_3}\ \mathsf{Cons}_{[W],[2^{2k}],[k-2],[2]},\qquad p_3=\bigl(1,\ |J|k,\ 10(|J|k+1),\ 0,\ |J|k+1\bigr).
\]
\end{lemma}
\begin{proof}
\emph{Digits.} For $y\in\F^Y$ let $\beta_y$ be given by Lemma~\ref{c4:lem:digits} for $V=E(y)$, and $E^\ast(y)=\sum_\varphi\beta_y(\varphi)X^{[\varphi]}\sim_iE(y)$. Put $\Phi=\Phi_{i,d}$. As $k\ge|Y|+|\Phi|+3$ there is an injection $e:Y\sqcup\Phi\hookrightarrow[k-2]$. Let $K=\F^{[k-2]}$ and, for $t\in K$, $y_t=t\circ e|_Y$, $\varphi_t=t\circ e|_\Phi$.

Encode signs by $\mathrm{code}(0)=(0,0)$, $\mathrm{code}(1)=(1,0)$, $\mathrm{code}(-1)=(1,1)$ and put $\mathrm{dec}(v_0,v_1)=v_0(1-2v_1)$ on $\F^2$; then $\mathrm{dec}\circ\mathrm{code}=\mathrm{id}$. Let $\nu(t)=\mathrm{code}(\beta_{y_t}(\varphi_t))\in\F^{[2]}$.

\emph{Groups.} We have $k\ge3$, so $2^{k-2}+2^{2k-1}\le2^{2k}$, and $2|J|\le W2^{2k}$ gives $|J|\le W2^{2k-1}$. Lemma~\ref{c4:lem:groups}(a) with $(Q,N,n)=([W],[2^{2k}],2^{2k-1})$ gives $\rho$.

\emph{The arrow.} Let $\iota=J\times Y$ and $A=\{\ast\}\sqcup J\times(\Phi\sqcup[2])$; then
\[
 |A|=1+|J|\bigl((i+1)(d+1)+2\bigr)\le|J|k+1 .
\]
For $x\in\F^\iota$, $u\in\F^A$ and $j\in J$ let $\tau_j\in K$ be $\tau_j(e(y))=x(j,y)$ $(y\in Y)$, $\tau_j(e(\phi))=u(j,\phi)$ $(\phi\in\Phi)$ and $\tau_j=0$ off the image of $e$; let $\omega_j=(u(j,0),u(j,1))\in\F^{[2]}$ (the coordinates $[2]$ of $u(j,\cdot)$) and $\varphi_j=u(j,\cdot)|_\Phi$. Let $r(x\sqcup u)\in\F^{[W]\times[2^{2k}]\times([k-2]\sqcup[2])}$ consist of the pairs of Lemma~\ref{c4:lem:groups}(b) for $\rho,\nu,\tau,\omega$.

Every coordinate of $r$ is a copy of a digit of $x\sqcup u$ or a constant ($\nu$ does not depend on $x,u$), hence unary ($\ast\in A$). Put
\[
 \Psi(x\sqcup u)=[u(\ast)=0]\prod_{j\in J}\mathrm{dec}(\omega_j)\,X^{[\varphi_j]},\qquad L(z\sqcup u)=\prod_{g\in G_T}\Psi\bigl(z(g)\sqcup u(g)\bigr).
\]
$\Psi$ has size $\le1+|J|(i+2)$ over $\mathcal V$ without auxiliary digits: the ternary factor $[w_0=0]$ on $u(\ast)$; for each $j$ the ternary factor $\mathrm{dec}(w_0,w_1)$ on $\omega_j$; and for each $j$ and $t\le i$ the table factor with $v\in\mathcal V$, $i(v)=t$, $\phi_v(w)=w_d(w\circ\epsilon)$ offered at $t$, control $\gamma\equiv1$, $f_k=\mathrm{id}$, the slots $\epsilon(b)$ reading $u(j,(t,b))$ $(b\le d)$ and the other slots reading $u(\ast)$; its value is $X_t^{\mathrm{num}(\varphi_j(t,\cdot))-2^d}$.

By Lemma~\ref{bx:lem:calc}(e),(a), $L$ has translated size $10(|J|k+1)$ with $0$ parameters over $\mathcal V$, as $1+|J|(i+2)\le|J|k+1$. As $2^d\le D$, $|X_t^{e'}|_D=2^{|e'|/D}\le2$ for $|e'|\le2^d$, so by Lemma~\ref{od:lem:norm}(a),(b) and $|\mathrm{dec}|\le1$,
\[
 |\Psi|_D\le2^{|J|(i+1)}\le2^{|J|k},\qquad|L(z\sqcup u)|_D\le2^{|J|k2^T},\qquad L(z\sqcup u)\in\mathcal R_{<i+1}.
\]

\emph{Identity.} Fix $x\in\F^\iota$ and put $x_j=x(j,\cdot)$. For every $u$, $y_{\tau_j}=x_j$ and $\varphi_{\tau_j}=\varphi_j$, so Lemma~\ref{c4:lem:groups}(b) gives
\[
 \prod_q\mathsf k_{[2^{2k}]}(r(x\sqcup u)_q)=\prod_j[\omega_j=\mathrm{code}(\beta_{x_j}(\varphi_j))].
\]
The digits $u(\ast)$, $(\varphi_j,\omega_j)_{j\in J}$ are independent, hence
\[
 \sum_{u\in\F^A}\Psi(x\sqcup u)\prod_q\mathsf k_{[2^{2k}]}\bigl(r(x\sqcup u)_q\bigr)=\prod_{j\in J}\ \sum_{\varphi\in\F^\Phi}\sum_{\omega\in\F^2}\mathrm{dec}(\omega)X^{[\varphi]}\bigl[\omega=\mathrm{code}(\beta_{x_j}(\varphi))\bigr]=\prod_{j\in J}E^\ast(x_j).
\]
Since the sum over $u:G_T\to\F^A$ of a product over $g$ of factors depending on $u(g)$ is the product over $g$ of the sums,
\[
 \Phi'(z):=\sum_{u:G_T\to\F^A}L(z\sqcup u)\,\mathsf{Cons}_{[W],[2^{2k}],[k-2],[2]}\bigl(g'\mapsto r((z\sqcup u)(g'))\bigr)=\prod_{g\in G_T}\prod_{j\in J}E^\ast\bigl(z(g)(j,\cdot)\bigr).
\]
By \eqref{c4:eq:simprod}, $\Phi'(z)\sim_i\Pi_JE(z)$. Further $\Phi'(z)\in\mathcal R_{<i+1}$ ($\mathcal R_{<i+1}$ is a subring, Lemma~\ref{od:lem:norm}(d)), and $\Phi'(z)$ is a sum of $|\F^A|^{|G_T|}=2^{|A|2^T}$ terms $L(z\sqcup u)\,\mathsf{Cons}(\cdot)$ with $|L(z\sqcup u)|_D\le2^{|J|k2^T}$ and $|\mathsf{Cons}(\cdot)|_D\le1$ (a sign); by Lemma~\ref{od:lem:norm}(a),(b) and $|A|\le|J|k+1$,
\[
 |\Phi'(z)|_D\le2^{|A|2^T}2^{|J|k2^T}\le2^{(2|J|k+1)2^T}\le2^{2(|J|k+1)2^T}.
\]
Lemma~\ref{lr:lem:local}(d) with $m=2(|J|k+1)2^T$, $h'=h$ and $c+m+s\le h$ gives $\Pi_JE\Longrightarrow_{i,1,c}\Phi'$ at every height. With $|A|\le|J|k+1$ this is the arrow $\to_{i,c,p_3}$ of Definition~\ref{od:def:box}.
\end{proof}

\paragraph{Reduction of assertion (ii) of the box contradiction}
\begin{definition}[Reduction data]\label{cf:def:data}
Let $a,e,K,n_0\in\N$ with $\mathrm{Tri}(a,e,K,n_0)$ (Definition~\ref{pk:def:tri}), $\mathfrak L$ a layout with $T=T'+l+1$, $Q$, $\pi$, $H$, $n_R,n_P,n_A$, record kinds $\mathcal K$, and $\mathsf J=[W_0]\times G_{T_2+l_2}$, $\mathsf U,\mathsf W$; $Y=\mathsf U\sqcup(\mathsf W\times G_{l+1})$, $n_E=|Y|$, $n_x=2^{T_2+l_2}n_E$, $N_1=|\mathcal K|=W_02^{T_2+l_2}|\mathsf W|+\pi+n_R+2n_P+n_A$, $A_1=W_02^{T_2+l_2}|\mathsf W|2^{l+1}$.

Let $\mathfrak F=(H_\bullet,D,s,\Delta)$ be a truncation datum, $\mathcal V,\mathcal V_1$ table families, $E:\F^Y\to\mathcal R$, and
\[
 I_1,I_2,T_2,l_2,y_2,\alpha,D_1,\hat C,\hat C',\hat n,\gamma_2,\omega_2,h,h_2,c,c_2,\sigma_2,\sigma_3,F_0,F_1,R,x_2,\Lambda,d,k_3,W_3,W_0\in\N,
\]
$\varepsilon_2:G_{T_2}\times G_{l_2}\to G_{T_2+l_2}$ an additive isomorphism, and $x,C,C_{\rm M},C_{\rm C},e',K',n,v_0,v,z,\lambda,k_t\in\N$. Put $L=b(T)$ and
\begin{gather*}
 i_1=1+eI_1,\quad k_1=eI_2+1,\quad i_2=i_1+(H+1)k_1+1,\quad n_2=(\alpha+3)^2y_22^{T_2},\\
 n_\ast=2^{aI_2}n_2,\quad J_3=W_0F_0+RF_1,\quad q_2=10^5+4\cdot2^{aI_2+1}\gamma_2+\omega_2+(\alpha+a+1)(l_2+aI_2+1),\\
 m_2=(aI_2+2)2^{aI_2+1}\gamma_2\bigl((\alpha+a+1)2^{l_2}+2K2^{l_2}(l_2+1)^3\bigr),
\end{gather*}
$Y_2=\mathsf U_2\sqcup(\mathsf W_2\times G_{l_2})$ with $(\mathsf U_2,\mathsf W_2)$ of Definition~\ref{pk:def:factor} for $(\omega_2,l_2,\alpha+a+1,aI_2+1,aI_2+1,\gamma_2)$, $F(0)=F_0$, $F(1)=F_1$,
\[
 s(\epsilon)=2F(\epsilon)2^{aI_2+1}(q_2+3\Lambda)^{1020}+n_\ast+10^6\bigl(F(\epsilon)|Y_2|+n_x+1\bigr)(\Lambda+l_2+1)^3\qquad(\epsilon\in\{0,1\}),
\]
$p_1=(0,0,A_1,0,A_1)$, $p_2$ as in Proposition~\ref{cf:inp:first} for $(Q,\allowbreak k,\allowbreak n_R,\allowbreak F,\allowbreak s,\allowbreak X,\allowbreak Y,\allowbreak R,\allowbreak x)=([W_0],\allowbreak eI_2,\allowbreak n_\ast,\allowbreak F,\allowbreak s,\allowbreak G_{T_2+l_2}\times Y,\allowbreak Y_2,\allowbreak R,\allowbreak x_2)$, $p_3=(1,J_3k_3,10(J_3k_3+1),0,J_3k_3+1)$, $p_{\rm pre}=p_1+p_2+p_3$, $m=a_{p_{\rm pre}}+m_{p_{\rm pre}}$,
\begin{gather*}
 q=q_{\rm M}(K',L,v,2^{l+1},2T,T)+q_{\rm M}(K',L,v,n_\ast+n_x,2T,T)+q_{\rm C}(\lambda,z,k_t,K',v),\\
 p=q+(0,m,s_{p_{\rm pre}}+a_{p_{\rm pre}},\alpha_{p_{\rm pre}},0),\qquad r=i_2+(H+1)k_p .
\end{gather*}
These are \emph{reduction data} if the following hold.
\begin{itemize}
\item[(H1)] $\mathcal V_1$ is bounded by $D_1$ on $[0,i_1)$, has arity $\alpha$ and $|\mathcal V_1|\le2eI_1$; $E$ has size $\le y_2$ over $\mathcal V_1$; for every $j\in[H+1]$ the hypotheses of Definition~\ref{pk:def:tri} hold for $(\mathcal V_0,\allowbreak D_1,\allowbreak i_0,\allowbreak l,\allowbreak I,\allowbreak C,\allowbreak C',\allowbreak n,\allowbreak M,\allowbreak \gamma,\allowbreak \omega)=(\mathcal V_1,\allowbreak D_1,\allowbreak i_1+jk_1,\allowbreak l_2,\allowbreak I_2,\allowbreak \hat C,\allowbreak \hat C',\allowbreak \hat n,\allowbreak aI_2+1,\allowbreak \gamma_2,\allowbreak \omega_2)$, and the hypotheses of~(iv) there hold for $(T',\allowbreak T,\allowbreak y,\allowbreak n_1,\allowbreak \sigma_1,\allowbreak \varepsilon,\allowbreak U,\allowbreak P,\allowbreak F_0,\allowbreak F_1)=(T_2,\allowbreak T_2+l_2,\allowbreak y_2,\allowbreak n_2,\allowbreak \sigma_3,\allowbreak \varepsilon_2,\allowbreak Y,\allowbreak (\mathfrak F,\allowbreak h_2,\allowbreak i_1+jk_1,\allowbreak W_02^T,\allowbreak c_2,\allowbreak \sigma_2),\allowbreak F_0,\allowbreak F_1)$.
\item[(H2)] $\mathfrak F$ is flat at height $h_2$ on $[i_1,i_1+(H+1)k_1)$.
\item[(H3)] $2\bigl(F(\epsilon)(2^{aI_2+1}+|Y_2|)+n_x+1\bigr)\le2^\Lambda$ $(\epsilon\in\{0,1\})$, $n_\ast<2^\Lambda$, $q_2\le2^\Lambda$, $10^8\le T$, $2eI_2\sigma_2\le\sigma_3R2^T$, $(W_0+R+1)T^5\le x_2\le2^T$, $W_0n_\ast\le2^T$.
\item[(H4)] $1\le D_1$, $D_1m_2+m_2<2^d\le D$, $|Y_2|+i_2(d+1)+3\le k_3$, $2J_3\le W_32^{2k_3}$, $c+A_12^T\le c_2$, $c+(A_1+a_{p_2})2^T+2(J_3k_3+1)2^T+s\le h_2$, and $\mathcal V$ offers $w_d$ at every $j<i_2$.
\item[(H5)] $\mathrm{ME}(x,C,C_{\rm M})$, $\mathrm{CE}(e',x,C,C_{\rm C})$, $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_2,r,v_0,K',n)$, and the hypotheses of $\mathrm{ME}$ for $(N,\tau,u,v)=(N_1,2T,2^{l+1},v)$ and $(W_0+R,2T,n_\ast+n_x,v)$ with $C'=C_{\rm M}$, and of $\mathrm{CE}$ for $(W,k,k_0,z,\lambda,v)=(W_3,k_3,k_t,z,\lambda,v)$ with $C'=C_{\rm C}$.
\end{itemize}
\end{definition}

\begin{theorem}[Reduction to three indicators]\label{cf:thm:local}
Let the parameters be reduction data. Then for every $j\in[H+1]$ there is $M_j:(\F^{\Delta_0})^{G_T}\to\mathcal R$ such that, with $i_j'=i_1+jk_1$, at height $h$ on scalars
\[
 B_E\Longrightarrow_{i'_j,k_1,c}M_j,\qquad|M_j(\mathbf d)|_D\le2^{m2^T},\qquad M_j(\mathbf d)\in\mathcal R_{<i'_j+k_1}\ \ (\text{all }\mathbf d),
\]
and $\mathrm{Box}_{h,i}(p,M_j)$ over $\mathcal V$ for every $i$ with $i_2\le i$ and $i+k_p\le r$. In particular, assertion~\textup{(ii)} of Theorem~\ref{bx:thm:box} holds with $k_\circ=eI_1$, these $k_1,c,m,p$ and $r=1+k_\circ+(H+1)k_1+1+(H+1)k_p$.
\end{theorem}
\begin{proof}
Fix $j\in[H+1]$ and put $i_a=i'_j$; then $i_1\le i_a$ and $i_a+k_1\le i_1+(H+1)k_1<i_2$.

\emph{Step 1 (triple representation).} Let $f(x)=\prod_{g''\in G_{T_2+l_2}}E(x(g''))$ on arrays over $G_{T_2+l_2}$ with digits $Y$; by Lemma~\ref{bx:lem:calc}(e) and (H1) it is a translated formula of size $\le y_2$ over $\mathcal V_1$, and $\mathcal V_1$ is bounded by $D_1$ on $[0,i_a)$ (by (H1), since the indices $i(v)$ of $\mathcal V_1$ satisfy $i(v)<i_1\le i_a$).

By $\mathrm{Tri}(a,e,K,n_0)$ and (H1) there are $\mathcal V_2$ and $E':\F^{Y_2}\to\mathcal R$ with $E'(0)=1$, $E'(y)\in\mathcal R_{<i_a+eI_2}$ and $|E'(y)|_{D_1}\le2^{m_2}$ (Definition~\ref{pk:def:tri}(ii) with $r_0=\alpha+a+1$, $M=aI_2+1$, $s=K2^{l_2}(l_2+1)^3$), such that $\tilde f$ has a selector representation with parameters $(P_2,\allowbreak eI_2,\allowbreak \sigma_3,\allowbreak n_\ast,\allowbreak an_2,\allowbreak 2^{I_2},\allowbreak q_2,\allowbreak 2^{aI_2+1},\allowbreak F_0,\allowbreak F_1)$ through $E'$, where $P_2=(\mathfrak F,h_2,i_a,W_02^T,c_2,\sigma_2)$ (Definition~\ref{pk:def:tri}(iv), $q_0=q_2$, $u=2^M$).

\emph{Step 2 (two sizes).} Let $X=G_{T_2+l_2}\times Y$ and $f_X(x)=\prod_{g''}E(x(g'',\cdot))$ on $\F^X$, and $e(g'',y)=((y,g'),g)$ with $(g',g)=\varepsilon_2^{-1}(g'')$. Then $w\mapsto f_X(o\mapsto w(e(o)_1)(e(o)_2))$ is $\tilde f$, $|X|=n_x$, and (H3) gives the hypotheses of Proposition~\ref{cf:inp:slots} with $u=2^{aI_2+1}$, $q_0=q_2$.

Hence $f_X$ has a two-size representation with parameters $(P_2,\allowbreak eI_2,\allowbreak \sigma_3,\allowbreak n_\ast,\allowbreak F,\allowbreak s)$ through $E'$.

\emph{Step 3 (exceptional factors).} By (H3), Proposition~\ref{cf:inp:first} with $Q=[W_0]$ ($|Q|2^T=W_02^T$) gives
\[
 \Pi_{[W_0]}f_X\to_{i_a,c_2,p_2}\mathsf{Match}_2\otimes\Pi_{J'_3}E',\qquad\mathsf{Match}_2=\mathsf{Match}_{[W_0]\sqcup[R],[T]\sqcup[T],[n_\ast]\sqcup X},\quad|J'_3|=J_3 .
\]

\emph{Step 4 (coefficients).} Lemma~\ref{cf:inp:digit} at $i_a+eI_2$ with $(c,\allowbreak D_1,\allowbreak m,\allowbreak d,\allowbreak k,\allowbreak W,\allowbreak J)=(c+(A_1+a_{p_2})2^T,\allowbreak D_1,\allowbreak m_2,\allowbreak d,\allowbreak k_3,\allowbreak W_3,\allowbreak J'_3)$ applies: $E'\in\mathcal R_{<i_a+eI_2}$; $(i_a+eI_2+1)(d+1)\le i_2(d+1)$; $\mathcal V$ offers $w_d$ at $j'\le i_a+eI_2<i_2$; $\mathfrak F$ is flat at height $h_2$ on $[i_a+eI_2,i_a+k_1)\subseteq[i_1,i_1+(H+1)k_1)$ by (H2) and Definition~\ref{od:def:frame}; the remaining conditions are (H4).

Thus $\Pi_{J'_3}E'\to_{i_a+eI_2,\,c+(A_1+a_{p_2})2^T,\,p_3}\mathsf{Cons}$ with $\mathsf{Cons}=\mathsf{Cons}_{[W_3],[2^{2k_3}],[k_3-2],[2]}$.

\emph{Step 5 (composition).} By Lemma~\ref{cf:lem:arrow}(a) and $c+A_12^T\le c_2$, Step~3 holds with test exponent $c+A_12^T$. By Lemma~\ref{cf:lem:arrow}(d), Step~4 gives $\mathsf{Match}_2\otimes\Pi_{J'_3}E'\to\mathsf{Match}_2\otimes\mathsf{Cons}$ with the same indices; as $k_{p_2}=eI_2$ and $m_{p_2}=0$, Lemma~\ref{cf:lem:arrow}(c) gives
\[
 \Pi_{[W_0]}f_X\to_{i_a,\,c+A_12^T,\,p_2+p_3}\mathsf{Match}_2\otimes\mathsf{Cons}.
\]
Lemma~\ref{cf:lem:first}(b) with $(Q,t)=([W_0],T_2+l_2)$ ($f_t=f_X$), Lemma~\ref{cf:lem:arrow}(b),(c) give
\[
 \Pi_{\mathsf J}E\to_{i_a,c+A_12^T,p_2+p_3}\mathsf{Match}_2\otimes\mathsf{Cons}.
\]
Lemma~\ref{cf:lem:arrow}(d) with $\mathsf{Match}_{\mathcal K}$, Lemma~\ref{cf:lem:first}(a), Lemma~\ref{cf:lem:arrow}(b) and (c) (here $a_{p_1}+m_{p_1}=A_1$) give
\[
 B_E\ \to_{i_a,c,p_{\rm pre}}\ g:=\mathsf{Match}_{\mathcal K}\otimes\bigl(\mathsf{Match}_2\otimes\mathsf{Cons}\bigr),\qquad k_{p_{\rm pre}}=0+eI_2+1=k_1 .
\]

\emph{Step 6 (terminal boxes).} $g$ is sign valued. By (H5), Proposition~\ref{cf:prop:term} with $(i_0,i_1)=(i_2,r)$, $(J_1,\kappa_1)=(\mathcal K,G_{l+1})$, $(J_2,\kappa_2)=([W_0]\sqcup[R],[n_\ast]\sqcup X)$, $|\mathcal K|=N_1$, $|[n_\ast]\sqcup X|=n_\ast+n_x$, $k=k_3\ge3$ gives $\mathrm{Box}_{h,i}(q,g)$ for $i_2\le i$, $i+k_q\le r$ (note $k_q=6L+\lambda$).

Proposition~\ref{cf:prop:mid} with $(i_1,i_2)=(i_a,i_2)$, $i_a+k_1\le i_2$, gives $M_j$ with the stated properties and the box tuple $q+(0,m,s_{p_{\rm pre}}+a_{p_{\rm pre}},\alpha_{p_{\rm pre}},0)=p$; $k_p=k_q$. Finally $i_2=2+k_\circ+(H+1)k_1$ and $i'_j=1+k_\circ+jk_1$ are the indices of Theorem~\ref{bx:thm:box}(ii).
\end{proof}

In the application (\S\ref{oe:sss:close}) the truncation datum has ceilings $H_0=h$, $H_j=h_1$ for $0<j<i_1$, $H_j=h_2$ for $i_1\le j<i_1+(H+1)k_1$ and $H_j=h$ otherwise, with $h\le h_1\le h_2$; then (H2) and the flatness at height $h$ on $[i_2,r)$ contained in (H5) hold, and $\mathcal V$ is the family offering $w_d$ on $[0,i_2)$ and the four-cycle table of $\mathrm{Env}$ on $[i_2,r)$.

\subsection{Balanced colorings and iteration for matching}\label{ma:sss:match}
We prove the local matching estimate $\mathrm{LE}$ of Definition~\ref{cs:def:hyp}(2) from the group step $\mathrm{GS}$ of Definition~\ref{cs:def:hyp}(1) (Theorem~\ref{ma:thm:local}), and the matching estimate $\mathrm{ME}$ of Definition~\ref{cf:def:est}(1) from $\mathrm{LE}$ (Theorem~\ref{ma:thm:match}). The hypotheses $\mathrm{GS}$, $\mathrm{LE}$ (Definition~\ref{cs:def:hyp}), the substitutions at one site (Definition~\ref{cs:def:sub}) and the rules for boxes and substitutions (Lemmas~\ref{cs:lem:box}, \ref{cs:lem:sub}, \ref{cs:lem:ksize}, \ref{cs:lem:pad}, \ref{cs:lem:signed}) are stated and proved at the beginning of \S\ref{cs:sss:cons}, from \S\S\ref{od:sss:defs}--\ref{cf:sss:coef} only; they use nothing from this subsection or from \S\S\ref{mb:sss:match2}--\ref{ht:sss:host}.

The proofs use two local substitutions between the indicators $\mathsf{Match}$ and $\mathsf{Loc}$ of Definition~\ref{od:def:records}, obtained from balanced colorings of the records: a division of the groups of $\mathsf{Loc}$ (Proposition~\ref{ma:inp:split}) and a passage from the global indicator $\mathsf{Match}$ to three local ones (Proposition~\ref{ma:inp:move}), the proof of $\mathrm{LE}$ only the division; both rest on a balanced coloring (Lemma~\ref{m2:lem:color}) and are proved at the end of this subsection.

The estimate $\mathrm{LE}$ is proved by iterating the division together with $\mathrm{GS}$ (Proposition~\ref{ma:prop:iter}); the estimate $\mathrm{ME}$ follows from one passage and two divisions (Proposition~\ref{ma:prop:global}) together with $\mathrm{LE}$ (Theorem~\ref{ma:thm:match}). We use the notation of \S\ref{od:sss:defs}, the formula sizes of Lemma~\ref{bx:lem:calc} and Lemma~\ref{b2:lem:plain}, the conventions, the environment $\mathrm{Env}$ (Definition~\ref{cf:def:env}) and the rules for boxes of \S\ref{cf:sss:coef} (Lemma~\ref{cf:lem:boxmono}), and the rules for boxes and substitutions of \S\ref{cs:sss:cons} (Lemmas~\ref{cs:lem:box}, \ref{cs:lem:sub}, \ref{cs:lem:ksize}, \ref{cs:lem:signed}), site programs with sorting and delivery (Lemmas~\ref{b2:lem:plain}, \ref{p2:lem:sortrec}, \ref{p2:lem:deliver}) and the simulation of Proposition~\ref{b2:prop:sim}. In \cite{abcQ} this is \S\S42.1--42.2.

\emph{Conventions.} As in \S\ref{cf:sss:coef}, $b(t)=\lfloor\log_2t\rfloor+1$ $(t\ge1)$ and $b(0)=1$. For $a\ge1$ let $\lceil\log_2a\rceil$ be the least $e\in\N$ with $a\le2^e$; then $2^{\lceil\log_2a\rceil}\le2a$. Boxes are taken over a table family $\mathcal V$ in a truncation datum $\mathfrak F$ with $T$ fixed (Definitions~\ref{od:def:box}, \ref{od:def:records}).

Directly from Definition~\ref{od:def:records}, $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W,N,\tau,u)$ implies $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W',N',\tau',u')$ for $W'\le W$, $N'\le N$, $\tau'\le\tau$, $u'\le u$; similarly for $\mathsf{Match}$.

\begin{lemma}\label{ma:lem:b}
For $w,w'\in\N$,
\[
 b(w)^3\ge1,\qquad w\le w'\ \Longrightarrow\ b(w)\le b(w'),\qquad
 b(2w)^3\le8\,b(w)^3,\qquad w<2^{b(w)}.
\]
\end{lemma}
\begin{proof}
Since $b(0)=b(1)=1$ and $\lfloor\log_2 w\rfloor$ is nondecreasing for $w\ge1$, so is $b$ on $\N$. For $w\ge1$,
\[
 2^{b(w)-1}\le w<2^{b(w)},\qquad b(2w)=b(w)+1\le2b(w).
\]
For $w=0$ the assertions follow from $b(0)=1$.
\end{proof}

\paragraph{The two substitutions}
The following two statements are the divisions \cite[(436), (437)]{abcQ}. Both rest on the balanced coloring of Lemma~\ref{m2:lem:color} (mates receive equal colors and every class and side is divided evenly among the colors) and are proved in the paragraphs on the division of groups and on the passage to three local indicators below.

\begin{proposition}[Division of groups]\label{ma:inp:split}
Let $T,\eta\in\N$ and let $Q,J,\tau,\kappa$ be finite sets with $|J|\le2^{2\eta}$. Then
\[
 \mathsf{Loc}_{Q,J,\tau,\kappa}\ \hookrightarrow_{s,0,a}\ \mathsf{Loc}_{Q\times\F\times G_\eta,\ [3]\times G_\eta,\ [\eta],\ \kappa}
\]
(Definition~\ref{od:def:subst}, arrays over $G_T$) with
\[
 s=10^{15}|Q|\,2^{2\eta}\bigl(|\kappa|+(|\tau|+\eta+1)^5\bigr),\qquad a=20|Q|\,2^{2\eta}\bigl(|\kappa|+|\tau|+\eta+1\bigr).
\]
\end{proposition}

\begin{proposition}[Passage to three local indicators]\label{ma:inp:move}
Let $T,N\in\N$ and let $J,\tau,\kappa$ be finite sets with
\[
 10^8\le T,\qquad|J|\le N,\qquad2^{\lfloor T/2\rfloor+1}\le N,\qquad N(|\tau|+T)^8\le2^T .
\]
Then
\[
 \mathsf{Match}_{J,\tau,\kappa}\ \hookrightarrow_{s,\alpha,a}\ \mathsf{Loc}_{[3],\,[16N],\,[T],\,\kappa}
\]
with $s=100N\bigl(|\kappa|+(|\tau|+T)^{12}\bigr)$, $\alpha=N(|\tau|+T)^{10}$, $a=100N(|\kappa|+|\tau|+T)$.
\end{proposition}

\begin{corollary}[Division of boxes]\label{ma:cor:split}
Let $W,N,\tau,u,\eta,m\in\N$, $h,i\in\N$ and $p$ a box tuple with
\[
 N\le2^{2\eta},\qquad(\tau+\eta+1)^5\le u,\qquad W2^{2\eta}u\le m .
\]
If $\mathrm{Box}_{h,i}(p,\mathsf{Loc};2W2^\eta,3\cdot2^\eta,\eta,u)$, then $\mathrm{Box}_{h,i}\bigl(p+(0,40m,(2\cdot10^{15}+40)m,0,0),\mathsf{Loc};W,N,\tau,u\bigr)$.
\end{corollary}
\begin{proof}
Let
\[
 |Q|\le W,\qquad |J|\le N,\qquad |\tau'|\le\tau,\qquad |\kappa|\le u.
\]
Then $|\tau'|+\eta+1\le(\tau+\eta+1)^5\le u$, so $|\kappa|+(|\tau'|+\eta+1)^5\le2u$ and $|\kappa|+|\tau'|+\eta+1\le2u$. Proposition~\ref{ma:inp:split} gives $\mathsf{Loc}_{Q,J,\tau',\kappa}\hookrightarrow_{s,0,a}\mathsf{Loc}_{Q\times\F\times G_\eta,[3]\times G_\eta,[\eta],\kappa}$ with
\[
 s\le10^{15}W2^{2\eta}\cdot2u\le2\cdot10^{15}m,\qquad a\le20W2^{2\eta}\cdot2u\le40m .
\]
As $|Q\times\F\times G_\eta|\le2W2^\eta$ and $|[3]\times G_\eta|=3\cdot2^\eta$, the hypothesis gives $\mathrm{Box}_{h,i}(p,\cdot)$ of the target. Lemma~\ref{cs:lem:box}(b) gives $\mathrm{Box}_{h,i}(p+(0,a,s+a,0,0),\mathsf{Loc}_{Q,J,\tau',\kappa})$, and Lemma~\ref{cf:lem:boxmono} the claim.
\end{proof}

\begin{corollary}[Passage for boxes]\label{ma:cor:move}
Let $T,N,N',\tau,u,m\in\N$, $h,i\in\N$ and $p$ a box tuple with
\[
 10^8\le T,\quad N\le N',\quad2^{\lfloor T/2\rfloor+1}\le N',\quad(\tau+T)^{12}\le u,\quad N'u\le m\le2^T .
\]
If $\mathrm{Box}_{h,i}(p,\mathsf{Loc};3,16N',T,u)$, then $\mathrm{Box}_{h,i}\bigl(p+(0,200m,400m,N'(\tau+T)^{11},0),\mathsf{Match};N,\tau,u\bigr)$.
\end{corollary}
\begin{proof}
Let
\[
 |J|\le N,\qquad |\tau'|\le\tau,\qquad |\kappa|\le u,\qquad y=|\tau'|+T\ge1.
\]
Then $y^e\le(\tau+T)^{12}\le u$ for $e\le12$, so $N'y^8\le N'u\le m\le2^T$, and Proposition~\ref{ma:inp:move} (with $N'$ in place of $N$) gives $\mathsf{Match}_{J,\tau',\kappa}\hookrightarrow_{s,\alpha,a}\mathsf{Loc}_{[3],[16N'],[T],\kappa}$ with
\[
 s\le100N'\cdot2u\le200m,\qquad\alpha=N'y^{10}\le N'(\tau+T)^{11},\qquad a\le100N'\cdot2u\le200m .
\]
The hypothesis gives $\mathrm{Box}_{h,i}(p,\mathsf{Loc}_{[3],[16N'],[T],\kappa})$. Lemma~\ref{cs:lem:box}(b) and Lemma~\ref{cf:lem:boxmono} give the claim.
\end{proof}

\paragraph{Few records}
\begin{lemma}\label{ma:lem:msize}
Let $J,\tau,\kappa$ be finite, $k,b'\in\N$, $|J|\le2^k$ and $|\tau|+|\kappa|+2k+4\le b'$. Then $\mathsf m_J$ on $\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)}$ has plain size $\le1002|J|\,b'(k+1)^2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{cs:lem:signed}, $\mathsf m_J(x)=\sum_{u\in\F^A}L(x\sqcup u)\,\mathsf k_J(r(x\sqcup u))$ with $|A|\le|J|(|\kappa|+2k+2)$, $L$ of plain size $\le|J|(|\kappa|+2k+3)$, $r$ with unary coordinates, and $\mathsf k_J$ on $\F^{J\times(\tau^+\sqcup\kappa^+)}$, $|\tau^+|+|\kappa^+|=|\tau|+|\kappa|+2k+3$.

By Lemma~\ref{cs:lem:ksize} with $\sigma=k$, $\mathsf k_J$ has plain size $\le1000|J|(|\tau|+|\kappa|+2k+4)(k+1)^2\le1000|J|b'(k+1)^2$. By Lemma~\ref{b2:lem:plain}(e), (b), (c),
\[
\begin{aligned}
 \text{plain size of }\mathsf m_J&\le|J|(2|\kappa|+4k+5)+1000|J|b'(k+1)^2\\
 &\le2|J|b'+1000|J|b'(k+1)^2\le1002|J|b'(k+1)^2 .
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Few records]\label{ma:lem:base}
Let $W,N,\tau,u,k,b'\in\N$ with $N\le2^k$ and $\tau+u+2k+4\le b'$. Then $\mathrm{Box}_{h,i}\bigl((0,0,1002WNb'(k+1)^2,0,0),\mathsf{Loc};W,N,\tau,u\bigr)$ for all $h,i$.
\end{lemma}
\begin{proof}
Let
\[
 |Q|\le W,\qquad |J|\le N,\qquad |\tau'|\le\tau,\qquad |\kappa|\le u.
\]
By Lemma~\ref{ma:lem:msize} and Lemma~\ref{b2:lem:plain}(a), (b), (e), $x\mapsto\prod_{q\in Q}\mathsf m_J(x_{q,\cdot})$ has size $\le1002WNb'(k+1)^2$ over $\mathcal V$; by Lemma~\ref{bx:lem:calc}(e), $\mathsf{Loc}_{Q,J,\tau',\kappa}$ is a translated formula of this size. It takes values in $\{0,1\}$; Lemma~\ref{cs:lem:box}(a) gives the claim.
\end{proof}

\paragraph{Iteration of the division}
In this paragraph, we iterate Corollary~\ref{ma:cor:split} and $\mathrm{GS}$: one step halves the number of name digits up to an additive constant and multiplies the word length by $x$ (Lemma~\ref{ma:lem:arith}, Lemma~\ref{ma:lem:step}); $l$ steps end at Lemma~\ref{ma:lem:base} (Proposition~\ref{ma:prop:iter}). In \cite{abcQ} this is \S42.2, (438), (439), (440).

\begin{lemma}\label{ma:lem:arith}
Let $x,c,c_2,C,\eta,k,W,G,w,v\in\N$ with
\[
 64c\le x,\quad c,c_2,w\ge1,\quad c_2\le2^C,\quad c_2\le G,\quad2\eta\le k+1,\quad W2^kxw\le v,\quad G2^\eta xw\le v .
\]
Then there are $W_1,W',k'\in\N$ with
\begin{gather*}
 2W2^\eta\le W_1,\qquad G\le W_1,\qquad v\le3xW_12^\eta w\le12v,\qquad cW_1\le c_2W',\\
 3c_22^\eta\le2^{k'},\qquad k'\le\eta+2+C,\qquad W'2^{k'}w\le v .
\end{gather*}
\end{lemma}
\begin{proof}
Put
\[
 \begin{gathered}
 d=2^\eta xw\ge1,\qquad W_1=\lfloor4v/d\rfloor,\qquad W'=\lfloor cW_1/c_2\rfloor+1,\\
 e=\lceil\log_2c_2\rceil,\qquad k'=\eta+2+e.
 \end{gathered}
\]
Then $W_1d\le4v<W_1d+d$ and
\begin{itemize}
\item $2W2^\eta d=2W2^{2\eta}xw\le2W2^{k+1}xw=4W2^kxw\le4v$, so $2W2^\eta\le W_1$;
\item $Gd\le v\le4v$, so $G\le W_1$; in particular $W_1\ge1$ and $d\le W_1d$;
\item $3xW_12^\eta w=3W_1d\le12v$, and $4v<W_1d+d\le2W_1d$ gives $v\le3W_1d$;
\item $cW_1<c_2W'$ and $W'c_2\le cW_1+c_2\le2cW_1$, as $c_2\le G\le W_1\le cW_1$;
\item $3c_22^\eta\le2^e\cdot4\cdot2^\eta=2^{k'}$, and $c_2\le2^C$ gives $e\le C$;
\item $xW'2^{k'}w=4W'2^ed\le8W'c_2d\le16cW_1d\le64cv\le xv$; divide by $x\ge1$.\qedhere
\end{itemize}
\end{proof}

\begin{lemma}[One step]\label{ma:lem:step}
Let $\mathcal V$ be a table family, $\mathfrak F$ a truncation datum and
\[
 x,c,c_2,C,T,h,i_0,i_1,v_0,K,n,v,M\in\N
\]
satisfy $\mathrm{GS}(x,c,c_2,C)$, $\mathrm{Env}(\mathcal V,\mathfrak F;\allowbreak x,C,T,h,\allowbreak i_0,i_1,v_0,K,n)$ and
\[
 64c\le x,\qquad c,c_2\ge1,\qquad c_2\le2^C,\qquad xv_0\le v,\qquad Cv\le2^T .
\]
Let $i,W,N,k,\eta,\tau,w\in\N$ and $p$ a box tuple with
\begin{gather*}
 i_0\le i,\quad i+3+k_p\le i_1,\quad N\le2^k,\quad k\le2\eta\le k+1,\quad(\tau+\eta+1)^5\le w,\quad C(2\eta+5)\le w,\\
 n\mid w,\quad48T\le w,\quad W2^kxw\le v,\quad2^{\lfloor T/2\rfloor+C}2^\eta xw\le v,\quad(C+5\cdot10^{15})Kv\,b(w)^3\le M,
\end{gather*}
and assume: $(\ast)$ $\mathrm{Box}_{h,i+3}(p,\mathsf{Loc};W',2^{k'},2\eta+4+C,w)$ for all $W',k'\in\N$ with $k'\le\eta+2+C$ and $W'2^{k'}w\le v$. Then
\[
 \mathrm{Box}_{h,i}\bigl((3,M,M,0,12v)+p,\mathsf{Loc};W,N,\tau,xw\bigr).
\]
\end{lemma}
\begin{proof}
By $\mathrm{Env}$, $\mathfrak F$ is flat at height $h$ on $[i_0,i_1)$, $10^8\le T$, $1\le n\le T$ and $K\ge1$; so $w\ge48T\ge1$. Apply Lemma~\ref{ma:lem:arith} with $G=2^{\lfloor T/2\rfloor+C}$ (note $c_2\le2^C\le G$); let $W_1,W',k'$ be as there and $v_1=3W_12^\eta w$. Then $xv_1\le12v$ and $x\ge64$ give $v_1\le v$; $3W_12^\eta\le v_1$; $xv_0\le v\le xv_1$ gives $v_0\le v_1$.

\emph{Application of $\mathrm{GS}$.} Take $(i,W_1,W',3\cdot2^\eta,\eta+2,2\eta+4,w,p)$ for $(i,W,W',N,k,\tau,w,p)$ in Definition~\ref{cs:def:hyp}(1). Its hypotheses hold: $i+3\le i_1$; $3\cdot2^\eta\le2^{\eta+2}$; $2(\eta+2)\le2\eta+4$; $C(2\eta+5)\le w$; $n\mid w$; $48n\le48T\le w$; $2^{\lfloor T/2\rfloor+C}\le W_1$; $CW_13\cdot2^\eta\le Cv_1\le Cv\le2^T$; $T\le w\le3\cdot2^\eta w$; $v_0\le v_1=W_1\cdot3\cdot2^\eta\cdot w$; $cW_1\le c_2W'$.

Its premise $\mathrm{Box}_{h,i+3}(p,\mathsf{Loc};W',3c_22^\eta,2\eta+4+C,w)$ follows from $(\ast)$ for $(W',k')$, since $k'\le\eta+2+C$, $W'2^{k'}w\le v$ and $3c_22^\eta\le2^{k'}$. Hence
\[
 \mathrm{Box}_{h,i}\bigl(p+(3,CKv_1b(w)^3,CKv_1b(w)^3,0,xv_1),\mathsf{Loc};W_1,3\cdot2^\eta,2\eta+4,xw\bigr).
\]
\emph{Division.} As $2W2^\eta\le W_1$ and $\eta\le2\eta+4$, this box holds for $(2W2^\eta,3\cdot2^\eta,\eta,xw)$. Apply Corollary~\ref{ma:cor:split} with $u=xw$ and $m=2v$: $N\le2^k\le2^{2\eta}$, $(\tau+\eta+1)^5\le w\le xw$, $W2^{2\eta}xw\le2W2^kxw\le2v$. It gives $\mathrm{Box}_{h,i}(q,\mathsf{Loc};W,N,\tau,xw)$ with
\[
 q=p+\bigl(3,\ CKv_1b(w)^3+80v,\ CKv_1b(w)^3+(4\cdot10^{15}+80)v,\ 0,\ xv_1\bigr).
\]
Since $v_1\le v\le Kv\,b(w)^3$ (Lemma~\ref{ma:lem:b}),
\[
 CKv_1b(w)^3+(4\cdot10^{15}+80)v\le(C+5\cdot10^{15})Kv\,b(w)^3\le M,
\]
and $xv_1\le12v$. So $q\le(3,M,M,0,12v)+p$ with equal first entries; Lemma~\ref{cf:lem:boxmono} gives the claim.
\end{proof}

\begin{proposition}[Iteration]\label{ma:prop:iter}
Let
\[
 x,c,c_2,C,\mathcal V,\mathfrak F,T,h,i_0,i_1,v_0,K,n,v
\]
be as in Lemma~\ref{ma:lem:step}. Suppose that $B,R,w,u,M\in\N$ satisfy
\begin{gather*}
 2C+5\le B,\quad2B\le R,\quad(R+2B+4)^5\le w,\quad C(B+6)\le w,\quad n\mid w,\quad48T\le w,\\
 2^{\lfloor T/2\rfloor+C}2^Bu\le v,\quad(C+5\cdot10^{15})Kv\,b(u)^3\le M,\quad2004(2C+7)^2v\le M .
\end{gather*}
Then for all $l,i,W,N,k,\tau\in\N$ with
\[
 i_0\le i,\quad i+3l\le i_1,\quad N\le2^k,\quad k\le2^l+2C+5,\quad k\le B,\quad\tau\le R,\quad x^lw\le u,\quad W2^kx^lw\le v,
\]
we have $\mathrm{Box}_{h,i}\bigl((3l,(l+1)M,(l+1)M,0,12lv),\mathsf{Loc};W,N,\tau,x^lw\bigr)$.
\end{proposition}
\begin{proof}
Induction on $l$.

\emph{$l=0$.} Here $k\le2C+6$, and $\tau+w+2k+4\le R+2B+4+w\le2w$. Lemma~\ref{ma:lem:base} with $b'=2w$ gives the box with tuple $(0,0,s_0,0,0)$,
\[
 s_0=1002WN\cdot2w(k+1)^2\le2004(2C+7)^2W2^kw\le2004(2C+7)^2v\le M .
\]
Lemma~\ref{cf:lem:boxmono} gives the tuple $(0,M,M,0,0)$.

\emph{$l\to l+1$.} Let $i,W,N,k,\tau$ satisfy the hypotheses for $l+1$; put $\bar w=x^lw$ and $\eta=\lfloor(k+1)/2\rfloor$, so $k\le2\eta\le k+1$, $x^{l+1}w=x\bar w$ and $w\le\bar w\le x\bar w\le u$. We apply Lemma~\ref{ma:lem:step} with $\bar w$ for $w$ and $p=(3l,(l+1)M,(l+1)M,0,12lv)$. Its hypotheses hold:
\begin{itemize}
\item $i+3+3l\le i_1$; $N\le2^k$; $k\le2\eta\le k+1$;
\item $\tau+\eta+1\le R+B+1$, so $(\tau+\eta+1)^5\le w\le\bar w$; $2\eta+5\le k+6\le B+6$, so $C(2\eta+5)\le w\le\bar w$; $n\mid w\mid\bar w$; $48T\le\bar w$;
\item $W2^kx\bar w\le v$; $2^{\lfloor T/2\rfloor+C}2^\eta x\bar w\le2^{\lfloor T/2\rfloor+C}2^Bu\le v$; $b(\bar w)\le b(u)$ (Lemma~\ref{ma:lem:b}), so $(C+5\cdot10^{15})Kv\,b(\bar w)^3\le M$.
\end{itemize}
For $(\ast)$, let $k'\le\eta+2+C$ and $W'2^{k'}\bar w\le v$. Then
\[
 2k'\le k+1+4+2C\le\begin{cases}2^{l+1}+4C+10,\\ B+2C+5\le2B,\end{cases}\qquad2\eta+4+C\le k+5+C\le B+5+C\le2B\le R,
\]
so $k'\le2^l+2C+5$, $k'\le B$, and the induction hypothesis for $(l,i+3,W',2^{k'},k',2\eta+4+C)$ gives $\mathrm{Box}_{h,i+3}(p,\mathsf{Loc};W',2^{k'},2\eta+4+C,\bar w)$ (here $i+3+3l\le i_1$, $x^lw=\bar w\le u$). Lemma~\ref{ma:lem:step} gives the box with tuple $(3,M,M,0,12v)+p=(3(l+1),(l+2)M,(l+2)M,0,12(l+1)v)$.
\end{proof}

\begin{theorem}[Local matching estimate]\label{ma:thm:local}
Let $x,c,c_2,C\in\N$ with $c\ge2$, $c^8\le x$, $c_2\ge2$, $c_2^2\le2^C$, $x\le C$ and $\mathrm{GS}(x,c,c_2,C)$. Put
\[
 A=C+5\cdot10^{15}+2004(2C+7)^2,\qquad C'=(8C+28)^5+C(2C+12)+2A+3C+48 .
\]
Then $\mathrm{LE}(x,C,C')$ (Definition~\ref{cs:def:hyp}(2)).
\end{theorem}
\begin{proof}
Fix data with
\[
 \mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)
\]
and $i,W,N,k,\tau,w,v$ as in Definition~\ref{cs:def:hyp}(2) for $C'$, with $L=b(k)$. Then
\[
 \begin{gathered}
 64c\le c^7c\le x,\qquad 1\le c_2\le c_2^2\le2^C,\qquad xv_0\le Cv_0\le C'v_0\le v,\\
 Cv\le C'v\le2^T.
 \end{gathered}
\]
Put $S=\tau+k+T\ge1$, so $aS\le C'S^5\le w$ for $a\le C'$. Put
\[
 B=k+2C+5,\quad R=\tau+2B,\quad u=x^Lw,\quad y=Kv\,b(u)^3,\quad M=Ay .
\]
The hypotheses of Proposition~\ref{ma:prop:iter} hold:
\begin{itemize}
\item $2C+5\le B$, $2B\le R$;
\item $R+2B+4=\tau+4k+8C+24\le(8C+28)S$, so $(R+2B+4)^5\le(8C+28)^5S^5\le w$;
\item $C(B+6)=C(k+2C+11)\le C(2C+12)S\le w$; $n\mid w$; $48T\le48S\le w$;
\item $2^{\lfloor T/2\rfloor+C}2^Bu=2^{\lfloor T/2\rfloor+3C+5}2^kx^Lw\le2^{\lfloor T/2\rfloor+C'}2^kx^Lw\le v$;
\item $(C+5\cdot10^{15})y\le Ay=M$ and, as $v\le y$ (Lemma~\ref{ma:lem:b}, $K\ge1$), $2004(2C+7)^2v\le M$.
\end{itemize}
Proposition~\ref{ma:prop:iter} for $(L,i,W,N,k,\tau)$ applies: $i+3L\le i_1$, $N\le2^k$, $k<2^L$ (Lemma~\ref{ma:lem:b}), $k\le B$, $\tau\le R$, $x^Lw=u$, $W2^kx^Lw\le v$. It gives the box with tuple $(3L,(L+1)M,(L+1)M,0,12Lv)$. As $L\ge1$,
\[
 (L+1)M\le2LAy\le C'KLv\,b(x^Lw)^3,\qquad12Lv\le C'Lv,
\]
and Lemma~\ref{cf:lem:boxmono} gives $\mathrm{Box}_{h,i}\bigl((3L,C'KLv\,b(x^Lw)^3,C'KLv\,b(x^Lw)^3,0,C'Lv),\mathsf{Loc};W,N,\tau,x^Lw\bigr)$.
\end{proof}

\paragraph{From local to global matching}
In this paragraph, we reduce $\mathsf{Match}$ to $\mathsf{Loc}$ with few records per group (Proposition~\ref{ma:prop:global}), choose the word length (Lemma~\ref{ma:lem:width}) and prove $\mathrm{ME}$ (Theorem~\ref{ma:thm:match}). In \cite{abcQ} this is the last paragraph of \S42.2.

\begin{proposition}\label{ma:prop:global}
Let $T,N,N',\tau,u,v\in\N$ with
\[
 10^8\le T,\quad N\le N',\quad2^{\lfloor T/2\rfloor+1}\le N',\quad16N'\le2^T,\quad(\tau+T)^{12}\le u,\quad N'u\le v\le2^T .
\]
Then there are $W,k\in\N$ with $k\le\lfloor T/4\rfloor+4$ and $W2^k\le24576N'$ such that for all $h,i$ and every box tuple $p$: if $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W,2^k,k,u)$, then
\[
 \mathrm{Box}_{h,i}\bigl(p+(0,10^{19}v,10^{19}v,N'(\tau+T)^{11},0),\mathsf{Match};N,\tau,u\bigr).
\]
\end{proposition}
\begin{proof}
Let
\[
 m=\lceil\log_216N'\rceil,\qquad \eta=\lfloor(m+1)/2\rfloor,\qquad \theta=\lfloor(\eta+3)/2\rfloor.
\]
Then $16N'\le2^m\le32N'$, $m\le T$, $m\le2\eta\le m+1$, $\eta+2\le2\theta\le\eta+3$, and
\[
 2^{2\eta}\le2^{m+1}\le64N',\qquad6\cdot2^\eta2^{2\theta}\le6\cdot2^{2\eta+3}\le3072N' .
\]
Put $W=12\cdot2^\eta2^\theta$ and $k=\theta+2$. Since $\eta\le\lfloor(T+1)/2\rfloor$, $\theta\le\lfloor(T+7)/4\rfloor\le\lfloor T/4\rfloor+2$, so $k\le\lfloor T/4\rfloor+4$; and $W2^k=8\cdot6\cdot2^\eta2^{2\theta}\le24576N'$. As $\eta,\theta\le T$ and $T\ge3$, every $a\le3T\le T^2$ satisfies $a^5\le T^{10}\le(\tau+T)^{12}\le u$.

Assume $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W,2^k,k,u)$. Since $3\cdot2^\theta\le2^{\theta+2}$, it holds for $(2\cdot6\cdot2^\eta\cdot2^\theta,3\cdot2^\theta,\theta,u)$.

\emph{Second division.} Corollary~\ref{ma:cor:split} for $(W,N,\tau,u,\eta,m)=(6\cdot2^\eta,3\cdot2^\eta,\eta,u,\theta,3072v)$: $3\cdot2^\eta\le2^{\eta+2}\le2^{2\theta}$, $(\eta+\theta+1)^5\le u$, $6\cdot2^\eta2^{2\theta}u\le3072N'u\le3072v$. It gives $\mathrm{Box}_{h,i}(p+q_2,\mathsf{Loc};6\cdot2^\eta,3\cdot2^\eta,\eta,u)$, $q_2=(0,40\cdot3072v,(2\cdot10^{15}+40)3072v,0,0)$.

\emph{First division.} Corollary~\ref{ma:cor:split} for $(W,N,\tau,u,\eta,m)=(3,16N',T,u,\eta,192v)$: $16N'\le2^m\le2^{2\eta}$, $(T+\eta+1)^5\le u$, $3\cdot2^{2\eta}u\le192N'u\le192v$; its premise is the box just obtained ($2\cdot3\cdot2^\eta=6\cdot2^\eta$). It gives $\mathrm{Box}_{h,i}(p+q_2+q_1,\mathsf{Loc};3,16N',T,u)$, $q_1=(0,40\cdot192v,(2\cdot10^{15}+40)192v,0,0)$.

\emph{Passage.} Corollary~\ref{ma:cor:move} with $m=v$ gives $\mathrm{Box}_{h,i}(p+q_2+q_1+q_0,\mathsf{Match};N,\tau,u)$ with $q_0=(0,200v,400v,N'(\tau+T)^{11},0)$. Finally
\[
 40\cdot3264v+200v\le10^{19}v,\qquad(2\cdot10^{15}+40)3264v+400v\le10^{19}v,
\]
and Lemma~\ref{cf:lem:boxmono} gives the claim.
\end{proof}

\begin{lemma}[Word length]\label{ma:lem:width}
Let $x,C,n,L,T,u\in\N$ with $x\ge1$, $T\ge2$, $1\le n\le T$, $L\le b(T)$ and $T^{2x+C+10}\le u$. Then there is $w\in\N$ with
\[
 n\mid w,\qquad u\le x^Lw\le2u,\qquad C(2T)^5\le w .
\]
\end{lemma}
\begin{proof}
As $x<2^x$ and $2^{b(T)}\le2T\le T^2$: $x^L\le(2^{b(T)})^x\le T^{2x}$. Put $d=x^Ln\ge1$; then $d\le T^{2x+1}\le u$. Let $w=(\lfloor u/d\rfloor+1)n$, so
\[
 n\mid w,\qquad x^Lw=\lfloor u/d\rfloor d+d\in(u,u+d]\subseteq[u,2u].
\]
Further $C<2^C\le T^C$ and $2T\le T^2$, so
\[
 x^L\,C(2T)^5\le T^{2x}T^{C+10}\le u\le x^Lw,\qquad C(2T)^5\le w.
\]
\end{proof}

\begin{theorem}[Matching estimate]\label{ma:thm:match}
Let $x,C,C'\in\N$ with $x\ge2$ and $\mathrm{LE}(x,C,C')$ (Definition~\ref{cs:def:hyp}(2)). Put $C''=10^6C'+10^{19}+2x$. Then $\mathrm{ME}(x,C,C'')$ (Definition~\ref{cf:def:est}(1)).
\end{theorem}
\begin{proof}
Fix data with $\mathrm{Env}(\mathcal V,\mathfrak F;\allowbreak x,C,T,h,\allowbreak i_0,i_1,v_0,K,n)$ and $i,N,\tau,u,v$ as in Definition~\ref{cf:def:est}(1) for $C''$; $L=b(T)$. By $\mathrm{Env}$, $\mathfrak F$ is flat at height $h$ on $[i_0,i_1)$, $10^8\le T$, $1\le n\le T$, $K\ge1$. As $\tau+T\ge1$, $(\tau+T)^e\le u$ for $e\le C''$; in particular $u\ge1$. Put $N'=\lfloor v/u\rfloor$. Then
\begin{itemize}
\item $N\le N'$ (from $Nu\le v$); $2^{\lfloor T/2\rfloor+1}\le2^{\lfloor3T/4\rfloor+C''}\le N'$; $16N'\le16v\le C''v\le2^T$;
\item $(\tau+T)^{12}\le u$; $N'u\le v\le2^T$.
\end{itemize}
Proposition~\ref{ma:prop:global} gives $W,k$ with $k\le\lfloor T/4\rfloor+4$, $W2^k\le24576N'$ and the reduction stated there. Lemma~\ref{ma:lem:width} for $(x,C',n,b(k),T,u)$ applies: $k\le T$ gives $l:=b(k)\le L$, and $T^{2x+C'+10}\le(\tau+T)^{C''}\le u$. Let $w$ be as there: $n\mid w$, $u\le x^lw\le2u$, $C'(2T)^5\le w$.

Apply $\mathrm{LE}(x,C,C')$ to $(i,W,2^k,k,k,w,49152v)$ for $(i,W,N,k,\tau,w,v)$ in Definition~\ref{cs:def:hyp}(2): $i+3l\le i+3L\le i_1$; $2^k\le2^k$; $2k+T\le2T$, so $C'(2k+T)^5\le C'(2T)^5\le w$; $n\mid w$;
\begin{gather*}
 W2^kx^lw\le24576N'\cdot2u\le49152v,\qquad2^{\lfloor T/2\rfloor+C'}2^kx^lw\le2^{\lfloor T/2\rfloor+C'+k+1}u\le2^{\lfloor3T/4\rfloor+C''}u\le v,\\
 C'v_0\le C''v_0\le v,\qquad C'\cdot49152v\le C''v\le2^T,
\end{gather*}
using
\[
 \lfloor T/2\rfloor+k+1\le\lfloor T/2\rfloor+\lfloor T/4\rfloor+5\le\lfloor3T/4\rfloor+5.
\]
Hence, with $y_0=49152C'Klv\,b(x^lw)^3$ and $p_0=(3l,y_0,y_0,0,49152C'lv)$, $\mathrm{Box}_{h,i}(p_0,\mathsf{Loc};W,2^k,k,x^lw)$, and so $\mathrm{Box}_{h,i}(p_0,\mathsf{Loc};W,2^k,k,u)$. Proposition~\ref{ma:prop:global} gives
\[
 \mathrm{Box}_{h,i}\bigl(p_0+(0,10^{19}v,10^{19}v,N'(\tau+T)^{11},0),\mathsf{Match};N,\tau,u\bigr).
\] By Lemma~\ref{ma:lem:b}, $b(x^lw)^3\le b(2u)^3\le8b(u)^3$, and $v\le KLv\,b(u)^3$; hence
\[
 y_0+10^{19}v\le(393216C'+10^{19})KLv\,b(u)^3\le C''KLv\,b(u)^3,\qquad49152C'lv\le C''Lv .
\]
The tuple obtained is therefore $\le q_{\rm M}(K,L,v,u,\tau,T)$ (Definition~\ref{cf:def:est}) in the last four entries, with first entry $3l\le3L$. As $\mathfrak F$ is flat at height $h$ on $[i,i+3L)$, Lemma~\ref{cs:lem:box}(c) gives $\mathrm{Box}_{h,i}(q_{\rm M}(K,L,v,u,\tau,T),\mathsf{Match};N,\tau,u)$.
\end{proof}

Theorems~\ref{ma:thm:local} and~\ref{ma:thm:match} together give: if $\mathrm{GS}(x,c,c_2,C)$ holds with $c,c_2\ge2$, $c^8\le x\le C$, $c_2^2\le2^C$, then $\mathrm{ME}(x,C,C'')$ holds for some $C''$.

\paragraph{Balanced colorings}
In this paragraph, we construct the balanced coloring used in Propositions~\ref{ma:inp:split} and~\ref{ma:inp:move} (Lemma~\ref{m2:lem:color}). One color digit is obtained from two fixed-point-free involutions of the doubled set of records, the mate involution and a pairing inside every class and side, and from the orbits of their product (Lemmas~\ref{m2:lem:label}, \ref{m2:lem:alt}, \ref{m2:lem:bit}); $\eta$ digits are obtained by iteration, each digit refining the classes.

The formula sizes are bounded by site programs for $T=0$ (Definition~\ref{b2:def:prog}, Lemma~\ref{b2:lem:plain}(h)) with the arithmetic of Lemma~\ref{b2:lem:arith}, the sorting of Lemma~\ref{p2:lem:sortrec} and the delivery of Lemma~\ref{p2:lem:deliver}; a indexing of the orbits enters as auxiliary digits, determined by local conditions.

In \cite{abcQ} this is the first paragraph of \S42.1. Lemma~\ref{i4:lem:color} is a different statement (a proper coloring for a family of permutations).

\emph{Records with class digits.} Let $J,\tau,K$ be finite sets. A \emph{record datum with class digits $K$} is $c:J\to\F^{\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup K}$; we write $a_j=c_j(\mathrm{act})$, $\varsigma_j=c_j(\mathrm{side})$, $\nu_j=c_j|_\tau$, $\gamma_j=c_j|_K$ (the \emph{class} of $j$). Activity, mates $i\approx j$ and $\mathrm{Mt}(c)$ refer to $c|_{\{\mathrm{act},\mathrm{side}\}\sqcup\tau}$ (Definition~\ref{od:def:records}).

If $\mathrm{Mt}(c)$ and $j$ is active, the mates of $j$ are $j$ and one $\pi_cj\ne j$, of side $1-\varsigma_j$; then $\pi_c\pi_cj=j$. For $\gamma\in\F^K$ and $\rho\in\F$ put
\[
 C_{\gamma,\rho}(c)=\{j\in J:\ a_j=1,\ \varsigma_j=\rho,\ \gamma_j=\gamma\}.
\]

\begin{lemma}[Orbit indices]\label{m2:lem:label}
Let $X$ be finite, $e:X\to\N$ injective and $\rho$ a permutation of $X$; let $O_y$ be the $\rho$-orbit of $y$. For $m,d:X\to\N$ consider, for all $y\in X$,
\begin{equation}\label{m2:eq:label}
 m(\rho y)=m(y),\qquad m(y)\le e(y),\qquad d(\rho y)=\begin{cases}0,&e(\rho y)=m(\rho y),\\ d(y)+1,&e(\rho y)\ne m(\rho y).\end{cases}
\end{equation}
Exactly one pair $(m,d)$ satisfies~\eqref{m2:eq:label}: $m(y)=\min e(O_y)$ and $d(y)=\min\{k\in\N:e(\rho^{-k}y)=m(y)\}$. For it, $m(y)\in e(X)$, $d(y)<|X|$, and $m(y)=m(y')\Leftrightarrow O_y=O_{y'}$.
\end{lemma}
\begin{proof}
\emph{Existence.} $m$ is constant on orbits and $m(y)\le e(y)$. The point $z$ of $O_y$ with $e(z)=m(y)$ is $\rho^{-k}y$ for some $0\le k<|O_y|$, so $d(y)<|O_y|\le|X|$. $e(\rho y)=m(\rho y) \Longrightarrow d(\rho y)=0$. Otherwise $k=0$ is excluded for $\rho y$, and $\rho^{-k}\rho y=\rho^{-(k-1)}y$ gives $d(\rho y)=1+d(y)$. Since $e$ is injective, $m(y)=m(y')$ iff the minimizing points coincide iff $O_y=O_{y'}$.

\emph{Uniqueness.} Let $(m,d)$ satisfy~\eqref{m2:eq:label} and let $O$ be an orbit; $m=m_O$ on $O$ and $m_O\le\min e(O)$. If $e(z)\ne m_O$ for all $z\in O$, then $d(\rho y)=d(y)+1$ for $y\in O$, and summing over $y\in O$ ($\rho O=O$) gives $\sum_Od=\sum_Od+|O|$, impossible. Hence $m_O=e(z_0)$ for some $z_0\in O$, so $m_O=\min e(O)$ and $z_0$ is unique.

The third condition for $y=\rho^{-1}z_0$ gives $d(z_0)=0$, and for $y=\rho^{k-1}z_0$, $1\le k<|O|$ ($\rho^kz_0\ne z_0$), $d(\rho^kz_0)=d(\rho^{k-1}z_0)+1$; so $d(\rho^kz_0)=k$ $(0\le k<|O|)$.
\end{proof}

\begin{lemma}\label{m2:lem:alt}
Let $\mu,\sigma$ be fixed-point-free involutions of a finite set $X$ and $\rho=\mu\circ\sigma$. For $z\in X$: $\rho(\sigma z)=\mu z$, and $\mu z\ne\rho^kz$ for all $k\in\N$.
\end{lemma}
\begin{proof}
$\rho\sigma z=\mu\sigma\sigma z=\mu z$. Suppose $\rho^kz=\mu z$ with $k$ least among all $z\in X$. $k=0$ gives $\mu z=z$, and $k=1$ gives $\mu\sigma z=\mu z$, i.e.\ $\sigma z=z$. For $k\ge2$, $\mu\sigma\rho^{k-1}z=\mu z$ gives $\rho^{k-1}z=\sigma z$, i.e.\ $\rho^{k-2}(\rho z)=\sigma z=\mu(\mu\sigma z)=\mu(\rho z)$, contradicting the choice of $k$.
\end{proof}

\begin{lemma}[One color digit]\label{m2:lem:bit}
Let $J,\tau,K$ be finite, $\sigma\in\N$, $|J|\le2^\sigma$, and $\beta=|\tau|+|K|+\sigma+1$. There is $t:\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup K)}\to\F^J$ of graph size $\le2\cdot10^5|J|\beta^3$ such that for every $c$ with $\mathrm{Mt}(c)$:
\begin{itemize}
\item[(i)] $t(c)_i=t(c)_j$ for $i\approx j$;
\item[(ii)] $2\,|\{j\in C_{\gamma,\rho}(c):t(c)_j=v\}|\le|C_{\gamma,\rho}(c)|+1$ for all $\gamma\in\F^K$, $\rho,v\in\F$.
\end{itemize}
\end{lemma}
\begin{proof}
If $J=\emptyset$, take the empty map; its graph indicator is $1$, of plain size $0$. Let $n=|J|\ge1$, fix a bijection $\mathrm{idx}:J\to[n]$, and put $X=J\times\F$, $N=2n$, $e(j,b)=\mathrm{idx}(j)+bn$ (a bijection $X\to[N]$), $W=\sigma+2$ (so $N\le2^{\sigma+1}<2^W$), $h=|\tau|$, $g=|K|$. For $y=(j,b)$ put $\mathrm{K}(y)=\mathrm{num}(\gamma_j,\varsigma_j,a_j)\in[2^{g+2}]$ (for a fixed order of $K$).

\emph{The coloring.} Order $X$ by $y<y'$ iff $(\mathrm K(y),e(y))<(\mathrm K(y'),e(y'))$ lexicographically, write $X=\{y_0<\dots<y_{N-1}\}$ and put $\sigma_c(y_p)=y_{p\oplus1}$, where $p\oplus1$ exchanges $2i$ and $2i+1$.

For a value $\kappa$ of $\mathrm K$ the set $B_\kappa=\{y:\mathrm K(y)=\kappa\}=\{j:\mathrm K(j,0)=\kappa\}\times\F$ has even size and is an interval of the order, consisting of the points $(j,0)$ followed by the points $(j,1)$ (as $e(j,0)<n\le e(j',1)$). By induction over the intervals, each $B_\kappa$ starts at an even position. Hence:
\begin{equation}\label{m2:eq:sigma}
 \begin{gathered}
 \sigma_c\text{ is a fixed-point-free involution},\quad\mathrm K\circ\sigma_c=\mathrm K,\\
 \#\{j:\mathrm K(j,0)=\kappa,\ \sigma_c(j,0)\in J\times\{1\}\}\le1\ \ (\kappa\in\N),
 \end{gathered}
\end{equation}
the last since the pairs $\{2i,2i+1\}$ inside $B_\kappa$ meet both halves of $B_\kappa$ at most once. If $\mathrm{Mt}(c)$, let $\mu_c(j,b)=(\pi_cj,b)$ for active $j$ and $\mu_c(j,b)=(j,1-b)$ otherwise, a fixed-point-free involution of $X$; put $\rho_c=\mu_c\circ\sigma_c$, let $(m_c,d_c)$ be the pair of Lemma~\ref{m2:lem:label} for $(X,e,\rho_c)$, and
\[
 \mathrm{bt}_c(z)=[m_c(z)<m_c(\mu_cz)]\quad(z\in X),\qquad t(c)_j=\mathrm{bt}_c(j,0)+\varsigma_j\in\F .
\]
If $\mathrm{Mt}(c)$ fails, $t(c)=0$.

\emph{Properties.} Let $\mathrm{Mt}(c)$ and $z\in X$. By Lemma~\ref{m2:lem:alt}, $\mu_cz$ is not in the $\rho_c$-orbit of $z$, and $\sigma_cz$ lies in the orbit of $\rho_c\sigma_cz=\mu_cz$, while $\mu_c\sigma_cz=\rho_cz$ lies in the orbit of $z$. By Lemma~\ref{m2:lem:label}, $m_c(\mu_cz)\ne m_c(z)$, $m_c(\sigma_cz)=m_c(\mu_cz)$ and $m_c(\mu_c\sigma_cz)=m_c(z)$; hence
\begin{equation}\label{m2:eq:flip}
 \mathrm{bt}_c(\mu_cz)=1+\mathrm{bt}_c(z),\qquad\mathrm{bt}_c(\sigma_cz)=[m_c(\mu_cz)<m_c(z)]=1+\mathrm{bt}_c(z).
\end{equation}
(i) If $i\approx j$, $i\ne j$, then $j=\pi_ci$, $(j,0)=\mu_c(i,0)$ and $\varsigma_j=1+\varsigma_i$, so
\[
 t(c)_j=\mathrm{bt}_c(i,0)+1+\varsigma_i+1=t(c)_i.
\]
 (ii) Let $C=C_{\gamma,\rho}(c)$, $A=\{j\in C:t(c)_j=v\}=\{j\in C:\mathrm{bt}_c(j,0)=v+\rho\}$, and for $j\in A$ write $\sigma_c(j,0)=(j',b')$. By~\eqref{m2:eq:sigma}, $\mathrm K(j',b')=\mathrm K(j,0)$, so $j'\in C$.

Let $A_0=\{j\in A:b'=0\}$; for $j\in A_0$, \eqref{m2:eq:flip} gives $\mathrm{bt}_c(j',0)=1+v+\rho$, so $j'\in C\setminus A$, and $j\mapsto j'$ is injective on $A_0$. By~\eqref{m2:eq:sigma}, $|A\setminus A_0|\le1$. Thus $|A|\le|C\setminus A|+1$, i.e.\ $2|A|\le|C|+1$.

\emph{A formula under the promise $\mathrm{Mt}$.} We write a site program for $T=0$ on the digits of $c$, the digits $o_j$ $(j\in J)$ of a candidate value, and auxiliary digits forming registers $\hat m_y,\hat d_y$ of width $W$ $(y\in X)$. Let $u$ be least with $2^u\ge N$; then $u\ge1$, $2^{u-2}<n$ and $u\le\sigma+1$.
\begin{itemize}
\item[(P1)] The gates $\mathbf0,\mathbf1$.
\item[(P2)] \emph{Pairing.} Lemma~\ref{p2:lem:sortrec}(a) with $2^u$ positions: position $p=e(y)<N$ carries the key with digits $(e(y),\gamma_j,\varsigma_j,a_j,0)$ (width $W+g+3$; $e(y)$ as constant digits) and the payload $e(y)$ (constant, width $W$); a position $p\ge N$ carries a constant key with last digit $1$ and payload $0$. Then Lemma~\ref{p2:lem:sortrec}(b) with $\theta_p=\pi^*_{p\oplus1}$; put $s_y=\theta^\#_{e(y)}$.
\item[(P3)] \emph{Mates.} The gates $\neg a_j$, and Lemma~\ref{p2:lem:sortrec}(a) with $2^u$ positions: position $\mathrm{idx}(j)$ carries the key $(\mathrm{idx}(j),\nu_j,\neg a_j,0)$ (width $W+h+2$) and the payload $\mathrm{idx}(j)$ (width $W$); a position $p\ge n$ carries a constant key with last digit $1$ and payload $0$. Then Lemma~\ref{p2:lem:sortrec}(b) with $\theta'_p=\pi^*_{p\oplus1}$; put $\tilde m_j=\theta'^\#_{\mathrm{idx}(j)}$.
\item[(P4)] \emph{Mate involution.} $M_{(j,0)}$ equal to $\tilde m_j$ if $a_j=1$ and to the constant $e(j,1)$ otherwise (Lemma~\ref{b2:lem:arith}(c)); $M_{(j,1)}$ equal to the first $W$ digits of $\tilde m_j+n$ if $a_j=1$ and to the constant $e(j,0)$ otherwise (Lemma~\ref{b2:lem:arith}(a),(c)).
\item[(P5)] \emph{Deliveries.} Lemma~\ref{p2:lem:deliver} with $\mathcal A=X$, $f_y=\mathbf1$, $\delta_y=M_y$, $\pi_y=(\hat m_y,\hat d_y)$, $k=W$, $L=N$; put $R_y=O_{e(y)}$. Then Lemma~\ref{p2:lem:deliver} with $\mathcal A=X$, $f_y=\mathbf1$, $\delta_y=s_y$, $\pi_y=(R_y,M_y)$, $k=W$, $L=N$; write its output at $e(y)$ as $(\hat m'_y,\hat d'_y,E_y)$ (widths $W,W,W$).
\item[(P6)] \emph{Checks.} With Lemma~\ref{b2:lem:arith}: $c^1_y=[\hat m'_y=\hat m_y]$, $c^2_y=[\hat m_y\le e(y)]$, $c^3_y=[E_y=\hat m'_y]$, $c^4_y=[\hat d'_y=0]$, $c^5_y=[\hat d'_y=\hat d_y+1]$ (the sum of width $W+1$), and $\mathrm{ch}_y=c^1_y\wedge c^2_y\wedge\bigl((c^3_y\wedge c^4_y)\vee(\neg c^3_y\wedge c^5_y)\bigr)$.
\item[(P7)] \emph{Output.} $\tau_j=[\hat m_{(j,0)}<R'_{(j,0)}]\oplus\varsigma_j$, where $R'_y$ consists of the first $W$ digits of $R_y$.
\end{itemize}
The factors are $[\mathrm{ch}_y=1]$ $(y\in X)$ and $[o_j=\tau_j]$ $(j\in J)$; let $\Psi(c\sqcup o)$ be the sum over the auxiliary digits of their product, as in Lemma~\ref{b2:lem:gates} for $T=0$.

\emph{Values under $\mathrm{Mt}(c)$.} (P2): the keys at positions $p<N$ have the value $e(y)+2^W\mathrm K(y)$, are pairwise distinct and smaller than the keys at $p\ge N$; so after sorting, position $p<N$ carries $y_p$, i.e.\ $\varrho(p)=e(y_p)$, and $s_{y_p}=\theta^\#_{\varrho(p)}=\theta_p=e(y_{p\oplus1})=e(\sigma_cy_p)$ ($N$ is even). (P3): the keys at $p<n$ are distinct; after sorting the active records come first, ordered by $\mathrm{num}\,\nu_j$ and then by $\mathrm{idx}(j)$.

As every active $j$ has exactly one other active record with the name $\nu_j$, namely $\pi_cj$, the active records occupy consecutive pairs $\{2i,2i+1\}$, so $\tilde m_j=\mathrm{idx}(\pi_cj)$ for active $j$ as in (P2). (P4): $M_y=e(\mu_cy)$ (note $\mathrm{idx}(\pi_cj)+n<2^W$). (P5): the program of Lemma~\ref{p2:lem:deliver} does not depend on the values of the registers, and its proof gives the conclusion at every input at which the $\delta_\alpha$ with $f_\alpha=1$ are pairwise distinct and $<L$; here $\delta=e\circ\mu_c$, resp.\ $e\circ\sigma_c$, are bijections $X\to[N]$.

As $\mu_c,\sigma_c$ are involutions, $R_y=(\hat m,\hat d)(\mu_cy)$ and $(\hat m'_y,\hat d'_y,E_y)=\bigl(\hat m(\rho_cy),\hat d(\rho_cy),e(\rho_cy)\bigr)$. (P6): $\prod_y[\mathrm{ch}_y=1]=1$ iff $(\hat m,\hat d)$ satisfies~\eqref{m2:eq:label} for $(X,e,\rho_c)$ (all values are integers $<2^W$ and $\hat d_y+1$ is formed without reduction).

By Lemma~\ref{m2:lem:label} exactly one choice of the auxiliary digits contributes, $(\hat m,\hat d)=(m_c,d_c)$ (values $<N<2^W$), and then $\tau_j=t(c)_j$ by (P7). Hence
\begin{equation}\label{m2:eq:Psi}
 \Psi(c\sqcup o)=[o=t(c)]\qquad\text{whenever }\mathrm{Mt}(c).
\end{equation}

\emph{Size of $\Psi$.} Put $\beta$ as in the statement; then $W\le2\beta$, $u(u+1)\le(\sigma+1)(\sigma+2)\le2\beta^2$. Gates: (P1) $2$. (P2) $2^{u-2}u(u+1)\bigl(10(W+g+3)+4W+1+4W\bigr)\le n\cdot2\beta^2\cdot77\beta$, as $18W+10g+31\le77\beta$. (P3) $n+2^{u-2}u(u+1)\bigl(10(W+h+2)+4W+1+4W\bigr)\le n+n\cdot2\beta^2\cdot77\beta=154n\beta^3+n$, as $18W+10h+21\le77\beta$. (P4) $n(3W+1+5W+3W+1)\le24n\beta$. (P5) Let $u'$ be least with $2^{u'}\ge|X|+2L=6n$; then $2^{u'-2}<3n$, $2^{u'}<12n$, $u'\le\sigma+3$, $u'(u'+1)\le12\beta^2$, and with payload widths $P\le3W$ each delivery uses at most
\[
 3n\cdot12\beta^2(10W+8P+31)+12n(3P+1)+2n(3W+4)\le3564n\beta^3+248n\beta
\]
gates, as $10W+24W+31\le99\beta$, $9W+1\le19\beta$, $3W+4\le10\beta$. (P6) per $y$: $2W+6W+2W+W+(5W+2W+2)+6\le44\beta$, in all $\le88n\beta$. (P7) $n(6W+2)\le14n\beta$. The total is $\le7436n\beta^3+n+622n\beta+2\le8100n\beta^3$. There are $|X|\cdot2W\le8n\beta$ auxiliary digits and $3n$ factors, so by Lemma~\ref{b2:lem:plain}(h) $\Psi$ has plain size $\le8200n\beta^3$.

\emph{The graph.} By Lemma~\ref{ma:lem:msize} with $\kappa=\emptyset$, $k=\sigma$, $b'=h+2\sigma+4\le4\beta$, the indicator $[\mathrm{Mt}(c)]=\mathsf m_J(c|_{\{\mathrm{act},\mathrm{side}\}\sqcup\tau})$ has plain size $\le4008n\beta^3$ (Lemma~\ref{b2:lem:plain}(e)). By~\eqref{m2:eq:Psi} and the definition of $t$,
\[
 [o=t(c)]=[\mathrm{Mt}(c)]\,\Psi(c\sqcup o)+\prod_j[o_j=0]+(-1)\,[\mathrm{Mt}(c)]\prod_j[o_j=0],
\]
the sign $-1$ being one constant ternary factor. By Lemma~\ref{b2:lem:plain}(b), (d) the plain size is $\le10\bigl((4008+8200)n\beta^3+n+4008n\beta^3+n+1\bigr)+9\le2\cdot10^5n\beta^3$.
\end{proof}

\begin{lemma}[Balanced coloring]\label{m2:lem:color}
Let $J,\tau,K$ be finite and $\sigma,\eta\in\N$ with $|J|\le2^\sigma$ and $\eta\le\sigma$. There is
\[
 \mathrm{col}:\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup K)}\to\F^{J\times[\eta]}
\]
of graph size $\le10^{12}|J|(|\tau|+|K|+\sigma+1)^5$ such that for every $c$ with $\mathrm{Mt}(c)$:
\begin{itemize}
\item[(i)] $\mathrm{col}(c)_i=\mathrm{col}(c)_j$ for $i\approx j$;
\item[(ii)] for all $\gamma\in\F^K$, $\rho\in\F$ and $\xi\in\F^{[\eta]}$, with $C=C_{\gamma,\rho}(c)$,
\[
 2^\eta\,|\{j\in C:\mathrm{col}(c)_j=\xi\}|<|C|+2^\eta,\qquad\text{i.e.}\quad|\{j\in C:\mathrm{col}(c)_j=\xi\}|\le\lceil|C|/2^\eta\rceil .
\]
\end{itemize}
\end{lemma}
\begin{proof}
For $l<\eta$ let $K_l=K\sqcup[l]$ and $t^{(l)}$ the map of Lemma~\ref{m2:lem:bit} for $(J,\tau,K_l,\sigma)$. Define $\mathrm{col}(c)_{\cdot,l}$ recursively: $\mathrm{col}(c)_{\cdot,l}=t^{(l)}(c^{(l)})$, where $c^{(l)}$ has the digits of $c$ and the class digits $\mathrm{col}(c)_{j,l'}$ $(l'<l)$ on $[l]$. For $o\in\F^{J\times[\eta]}$,
\[
 [o=\mathrm{col}(c)]=\prod_{l<\eta}\bigl[o_{\cdot,l}=t^{(l)}\bigl(c\sqcup o_{\cdot,[l]}\bigr)\bigr]
\]
(if all factors are $1$, then $o_{\cdot,l}=\mathrm{col}(c)_{\cdot,l}$ by induction on $l$). Put $\beta=|\tau|+|K|+\sigma+1$. By Lemma~\ref{m2:lem:bit} and Lemma~\ref{b2:lem:plain}(b), (e), the graph size is $\le\sum_{l<\eta}2\cdot10^5|J|(\beta+l)^3\le\eta\cdot2\cdot10^5|J|(2\beta)^3\le1.6\cdot10^6|J|\beta^4\le10^{12}|J|\beta^5$, as $\eta\le\sigma<\beta$.

Let $\mathrm{Mt}(c)$. Since $c^{(l)}$ and $c$ have the same flags and names, $\mathrm{Mt}(c^{(l)})$ holds, and (i) holds digit by digit by Lemma~\ref{m2:lem:bit}(i). For (ii) let $\gamma,\rho$ be fixed, $D=|C_{\gamma,\rho}(c)|$ and, for $l\le\eta$ and $\xi'\in\F^{[l]}$, $A_l(\xi')=|\{j\in C_{\gamma,\rho}(c):\mathrm{col}(c)_{j,l'}=\xi'_{l'}\ (l'<l)\}|$.

We show $2^lA_l(\xi')<D+2^l$ by induction on $l$: $A_0=D<D+1$. The set counted by $A_l(\xi')$ is $C_{(\gamma,\xi'),\rho}(c^{(l)})$, so Lemma~\ref{m2:lem:bit}(ii) gives $2A_{l+1}(\xi',v)\le A_l(\xi')+1$ and
\[
 2^{l+1}A_{l+1}(\xi',v)\le2^lA_l(\xi')+2^l<D+2^{l+1}.\qedhere
\]
\end{proof}

\paragraph{The division of groups}
In this paragraph, we prove Proposition~\ref{ma:inp:split}. For one group with $2^{2\eta}$ records, the balanced coloring places every active record into a slot indexed by its block, its side and its color; then one indicator per block compares the records with their slots, and one indicator per color compares the slots of mates, identified by the block of the record of side $0$ (identity~\eqref{m2:eq:split}).

We use the one-site substitutions of Definition~\ref{cs:def:sub} and Lemma~\ref{cs:lem:sub}, Lemma~\ref{cs:lem:pad}, Lemma~\ref{ma:lem:msize} and Lemma~\ref{m2:lem:color}. In \cite{abcQ} this is (436). For a record datum $(c,w)$ on $J$ we keep the notation $a_j,\varsigma_j,\nu_j$ and $\pi_cj$ of the preceding paragraph.

\begin{lemma}[Leads]\label{m2:lem:lead}
Let $J,\tau,\theta$ be finite, $|J|\le2^k$, $|\tau|+|\theta|+2k+4\le b'$, and let $f=(f_{j,t})_{j\in J,t\in\theta}$ be digits (of the input or constants, each possibly composed with a map $\F\to\F$). For a record datum $c$ on $J$ with $\mathrm{Mt}(c)$ let $\ell_f(c)_j=0$ for inactive $j$, $\ell_f(c)_j=f_j$ for active $j$ with $\varsigma_j=0$, and $\ell_f(c)_j=f_{\pi_cj}$ for active $j$ with $\varsigma_j=1$. Then for $\lambda:J\to\F^\theta$
\begin{equation}\label{m2:eq:lead}
 \begin{split}
 \bigl[\mathrm{Mt}(c)\text{ and }\lambda=\ell_f(c)\bigr]&=\sum_{e\in\F^J}\mathsf m_J(c,\lambda)\prod_{j\in J}\Bigl([e_j=a_j\wedge\neg\varsigma_j]\\
 &\qquad\times\prod_{t\in\theta}\bigl[a_j=0\Rightarrow\lambda_{j,t}=0\bigr]\bigl[e_j=1\Rightarrow\lambda_{j,t}=f_{j,t}\bigr]\Bigr),
 \end{split}
\end{equation}
and the right side has plain size $\le1002|J|b'(k+1)^2+2|J||\theta|+2|J|$.
\end{lemma}
\begin{proof}
The digits $e_j$ are determined, $e_j=[a_j=1,\ \varsigma_j=0]$. $\mathsf m_J(c,\lambda)=[\mathrm{Mt}(c)\text{ and }\lambda_i=\lambda_j\ (i\approx j)]$. If $\mathrm{Mt}(c)$ and $\lambda=\ell_f(c)$, then for $i\approx j$, $i\ne j$, one of $i,j=\pi_ci$ has side $0$, say $i$, and $\lambda_i=f_i=\lambda_j$; the other factors are $1$.

Conversely, if the right side is $1$, then $\mathrm{Mt}(c)$, $\lambda=0$ on inactive records, $\lambda_j=f_j$ for active $j$ of side $0$, and $\lambda_j=\lambda_{\pi_cj}=f_{\pi_cj}$ for active $j$ of side $1$, as $\pi_cj$ has side $0$. The size: Lemma~\ref{ma:lem:msize} with $\kappa=\theta$, $|J|(2|\theta|+1)$ ternary factors and $|J|$ summed digits (Lemma~\ref{b2:lem:plain}(b), (c), (e)).
\end{proof}

\begin{lemma}[Placement]\label{m2:lem:place}
Let $I,S,\theta,R$ be finite, $\mathrm{nm}:S\to\F^\theta$ injective, $\nu:I\to S$, $a\in\F^I$ with $\nu$ injective on $\{i:a_i=1\}$, and $\mathrm{val}:I\to\F^R$. Let $\mathrm{pl}:S\to\F^{\{\ast\}\sqcup R}$ be $\mathrm{pl}_s=(1,\mathrm{val}_i)$ if $s=\nu(i)$ with $a_i=1$, and $\mathrm{pl}_s=(0,0)$ otherwise.

For $\mathrm{out}:S\to\F^{\{\ast\}\sqcup R}$ let $(c',w')$ be the record datum on $I\sqcup S$ (names $\F^\theta$, words $\F^R$) with $i\mapsto(a_i,0,\mathrm{nm}(\nu i);\mathrm{val}_i)$ and $s\mapsto(\mathrm{out}_s(\ast),1,\mathrm{nm}(s);\mathrm{out}_s|_R)$. Then
\[
 [\mathrm{out}=\mathrm{pl}]=\mathsf m_{I\sqcup S}(c',w')\prod_{s\in S}\prod_{r\in R}\bigl[\mathrm{out}_s(\ast)=0\Rightarrow\mathrm{out}_s(r)=0\bigr].
\]
\end{lemma}
\begin{proof}
As $\mathrm{nm}$ is injective, two active records of $(c',w')$ are mates iff their slots ($\nu(i)$ for $i\in I$, $s$ for $s\in S$) coincide. If $\mathrm{out}=\mathrm{pl}$, the active $s\in S$ are the $\nu(i)$, $a_i=1$, and since $\nu$ is injective on active records, the mates of an active $i$ are $i$ and $\nu(i)$, of sides $0$ and $1$, with words $\mathrm{val}_i=\mathrm{out}_{\nu(i)}|_R$; the zero factors hold.

Conversely, if the right side is $1$: every active $s\in S$ has a mate of side $0$, an active $i$ with $\nu(i)=s$, and $\mathrm{out}_s|_R=\mathrm{val}_i$; every active $i$ has a mate of side $1$, which is $\nu(i)$, so $\mathrm{out}_{\nu(i)}(\ast)=1$; the remaining $s$ have $\mathrm{out}_s=(0,0)$ by the zero factors. Hence $\mathrm{out}=\mathrm{pl}$.
\end{proof}

\emph{One group.} Let $\eta\in\N$, $H=G_\eta=\F^{[\eta]}$, $J_0=H\times H$ (record $(a,n)$ lies in the \emph{block} $a$), $S=H\times\F\times H$ (the \emph{slots} $(a,\rho,\mu)$), $J'=H\sqcup(\F\times H)$, $D=\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa$ and $D'=\{\mathrm{act},\mathrm{side}\}\sqcup[\eta]\sqcup\kappa$.

For a record datum $x=(c,w)$ on $J_0$ let $c^\natural$ be $c$ with the class digits $K=[\eta]$ equal to $a$ at $(a,n)$, and $\chi(c)=\mathrm{col}(c^\natural)\in H^{J_0}$ with $\mathrm{col}$ of Lemma~\ref{m2:lem:color} for $(J_0,\tau,[\eta],\sigma,\eta)=(J_0,\tau,[\eta],2\eta,\eta)$. If $\mathrm{Mt}(c)$, then mates have equal $\chi$, and for every block $a$, side $\rho$ and color $\mu$ at most one active record of block $a$ has side $\rho$ and color $\mu$: by Lemma~\ref{m2:lem:color}(ii) with $|C_{a,\rho}(c^\natural)|\le|H|=2^\eta$ the count $A$ satisfies $2^\eta A<2\cdot2^\eta$. Hence
\[
 \nu_c(a,n)=\bigl(a,\varsigma_{(a,n)},\chi(c)_{(a,n)}\bigr)\in S
\]
is injective on active records. Let $\ell(c)=\ell_f(c)$ with $f_{(a,n)}=a$ (constants; Lemma~\ref{m2:lem:lead}, $\theta=[\eta]$), and let $\mathrm{pl}(c):S\to\F^{\{\ast\}\sqcup[\eta]\sqcup[\eta]}$ be the placement of Lemma~\ref{m2:lem:place} for $\nu=\nu_c$, the flags $a$ and $\mathrm{val}_{(a,n)}=(n,\ell(c)_{(a,n)})$. The auxiliary digits are $A_0=S\times(\{\ast\}\sqcup[\eta]\sqcup[\eta]\sqcup\kappa)$, written $u_s=(\mathrm{oc}_s,N_s,\Lambda_s,U_s)$, and
\[
 L(x\sqcup u)=\bigl[\mathrm{Mt}(c)\text{ and }(\mathrm{oc},N,\Lambda)=\mathrm{pl}(c)\bigr]\prod_{s\in S}\prod_{k\in\kappa}\bigl[\mathrm{oc}_s=0\Rightarrow U_{s,k}=0\bigr].
\]
Let $r(x\sqcup u)\in\F^{(\F\times H)\times J'\times D'}$ give, for $p=(0,a)$ (\emph{block check}), the record $n\in H$ the digits $(a_{(a,n)},0,n;w_{(a,n)})$ and the record $(\rho,\mu)$ the digits $(\mathrm{oc}_s,1,N_s;U_s)$, $s=(a,\rho,\mu)$; and, for $p=(1,\mu)$ (\emph{color check}), the record $n\in H$ the digits $(0,0,0;0)$ and the record $(\rho,a)$ the digits $(\mathrm{oc}_s,\rho,\Lambda_s;U_s)$, $s=(a,\rho,\mu)$. Each coordinate of $r$ is a digit of $x\sqcup u$ or a constant.

\begin{lemma}\label{m2:lem:group}
For every record datum $x=(c,w)$ on $J_0$ with words $\F^\kappa$,
\begin{equation}\label{m2:eq:split}
 \mathsf m_{J_0}(x)=\sum_{u\in\F^{A_0}}L(x\sqcup u)\prod_{p\in\F\times H}\mathsf m_{J'}\bigl(r(x\sqcup u)_p\bigr).
\end{equation}
With $y=|\tau|+\eta+1$, $L$ is $\{0,1\}$-valued of plain size $\le2^{2\eta}(2.44\cdot10^{14}y^5+2|\kappa|)$, and $|A_0|=2\cdot2^{2\eta}(2\eta+1+|\kappa|)$.
\end{lemma}
\begin{proof}
If $\mathrm{Mt}(c)$ fails, both sides vanish. Let $\mathrm{Mt}(c)$, and let $u$ have $(\mathrm{oc},N,\Lambda)=\mathrm{pl}(c)$ and $U_s=0$ for $\mathrm{oc}_s=0$; other $u$ give $L=0$. Write $\nu=\nu_c$, $\pi=\pi_c$, $\ell=\ell(c)$; so $\mathrm{oc}_s=1$ iff $s=\nu(i)$ with $i$ active, and then $N_s=n$ for $i=(a,n)$ and $\Lambda_s=\ell_i$.

\emph{Block check $p=(0,a)$.} The active records are the active $n\in H$ (record $(a,n)$, side $0$, name $n$) and the slot records $(\rho,\mu)$ with $(a,\rho,\mu)=\nu(a,n')$, $(a,n')$ active (side $1$, name $n'$). Distinct active records of equal side have distinct names, and the name $n$ is carried by $n$ and by the slot of $\nu(a,n)$.

So the datum is matched with the mate pairs $\{n,\nu(a,n)\}$, and $\mathsf m_{J'}(r_p)=\prod_{n:(a,n)\text{ active}}[U_{\nu(a,n)}=w_{(a,n)}]$.

\emph{Color check $p=(1,\mu)$.} The active records are the slot records of $\nu(i)$, $i$ active with $\chi_i=\mu$, with side $\varsigma_i$ and name $\ell_i$. For such $i$, $\pi i$ has color $\mu$, side $1-\varsigma_i$ and $\ell_{\pi i}=\ell_i$, so $\nu(\pi i)$ is a mate of $\nu(i)$ of the opposite side.

If $\nu(i')$ is a mate of $\nu(i)$, let $i_0,i'_0$ be the records of side $0$ in $\{i,\pi i\}$, $\{i',\pi i'\}$; they have color $\mu$, side $0$, and blocks $\ell_i=\ell_{i'}$, so
\[
 \nu(i_0)=\nu(i'_0),\qquad i_0=i'_0,\qquad i'\in\{i,\pi i\}.
\]

So the datum is matched with the mate pairs $\{\nu(i),\nu(\pi i)\}$, and $\mathsf m_{J'}(r_p)=\prod_{i\text{ active},\ \chi_i=\mu}[U_{\nu(i)}=U_{\nu(\pi i)}]$.

Hence the product over $p$ is $\prod_{i\text{ active}}[U_{\nu(i)}=w_i]\,[U_{\nu(i)}=U_{\nu(\pi i)}]=\prod_{i\text{ active}}[U_{\nu(i)}=w_i]\,[w_i=w_{\pi i}]$. The $U$ with $U_s=0$ for $\mathrm{oc}_s=0$ and $U_{\nu(i)}=w_i$ is unique, so the sum is $\prod_{i\text{ active}}[w_i=w_{\pi i}]=\mathsf m_{J_0}(x)$.

\emph{Size.} For $\chi',\lambda\in\F^{J_0\times[\eta]}$ let $\Gamma(c,\chi')=[\chi'=\chi(c)]$, let $\Lambda(c,\lambda)$ be the right side of~\eqref{m2:eq:lead} for $f_{(a,n)}=a$, and let $P(c,\chi',\lambda,u)$ be the right side of Lemma~\ref{m2:lem:place} for $I=J_0$, $S$, $\mathrm{nm}(a,\rho,\mu)=(a,\rho,\mu)\in\F^{[\eta]\sqcup\{\ast\}\sqcup[\eta]}$, $\nu(a,n)=(a,\varsigma_{(a,n)},\chi'_{(a,n)})$, $\mathrm{val}_{(a,n)}=(n,\lambda_{(a,n)})$, $\mathrm{out}=(\mathrm{oc},N,\Lambda)$; all record digits there are digits of $c,\chi',\lambda,u$ or constants. Then
\[
 L(x\sqcup u)=\sum_{\chi',\lambda}\Gamma(c,\chi')\,\Lambda(c,\lambda)\,P(c,\chi',\lambda,u)\prod_{s,k}\bigl[\mathrm{oc}_s=0\Rightarrow U_{s,k}=0\bigr]:
\]
$\Gamma$ forces $\chi'=\chi(c)$, $\Lambda$ forces $\mathrm{Mt}(c)$ and $\lambda=\ell(c)$, and then $\nu$ is injective on active records and Lemma~\ref{m2:lem:place} applies. Sizes ($2^{2\eta}=|J_0|$, $|S|=2\cdot2^{2\eta}$): $\Gamma$ has plain size $\le10^{12}2^{2\eta}(|\tau|+3\eta+1)^5\le243\cdot10^{12}2^{2\eta}y^5$ (Lemma~\ref{m2:lem:color}, Lemma~\ref{b2:lem:plain}(e)); $\Lambda$ has plain size $\le1002\cdot2^{2\eta}\cdot5y\cdot(2\eta+1)^2+2\cdot2^{2\eta}(\eta+1)\le2^{2\eta}(20040y^3+4y)$ (Lemma~\ref{m2:lem:lead}, $k=2\eta$, $b'=|\tau|+5\eta+4\le5y$); $P$ has plain size $\le1002\cdot3\cdot2^{2\eta}\cdot9y\cdot(2\eta+3)^2+|S|\cdot2\eta\le2^{2\eta}(243486y^3+4y)$ (Lemma~\ref{ma:lem:msize} for $|I\sqcup S|=3\cdot2^{2\eta}\le2^{2\eta+2}$, $k=2\eta+2$, names $2\eta+1$, words $2\eta$, $b'=8\eta+9\le9y$); the last factors number $2\cdot2^{2\eta}|\kappa|$; and $\chi',\lambda$ are $2\cdot2^{2\eta}\eta$ summed digits. By Lemma~\ref{b2:lem:plain}(b), (c), (e) the plain size of $L$ is
\[
 \le2^{2\eta}\bigl(243\cdot10^{12}y^5+263526y^3+10y\bigr)+2\cdot2^{2\eta}|\kappa|\le2^{2\eta}\bigl(2.44\cdot10^{14}y^5+2|\kappa|\bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ma:inp:split}]
Let
\[
 \begin{gathered}
 y=|\tau|+\eta+1,\qquad s_0=2^{2\eta}(2.44\cdot10^{14}y^5+2|\kappa|),\\
 a_0=2\cdot2^{2\eta}(2\eta+1+|\kappa|).
 \end{gathered}
\]
By~\eqref{m2:eq:split}, $\mathsf m_{J_0}\hookrightarrow^\circ_{s_0,a_0}g_0$ with $g_0(z)=\prod_{p\in\F\times H}\mathsf m_{J'}(z_p)$ on $\F^{(\F\times H)\times J'\times D'}$. Fix an injection $J\hookrightarrow J_0$ ($|J|\le2^{2\eta}$).

By Lemma~\ref{cs:lem:pad}, $\mathsf m_J=\mathsf m_{J_0}\circ\varphi$, where $\varphi$ copies the digits of the records of $J$ and gives the other records of $J_0$ the digits $0$; $\varphi$ has unary coordinates, so $\mathsf m_J\hookrightarrow^\circ_{s_0,a_0}g_0$ (Lemma~\ref{cs:lem:sub}(b)). Lemma~\ref{cs:lem:sub}(f) gives $\Pi_Q\mathsf m_J\hookrightarrow^\circ_{|Q|s_0,|Q|a_0}\Pi_Qg_0$.

A bijection $J'\to[3]\times G_\eta$ and the identification $Q\times(\F\times H)=Q\times\F\times G_\eta$ give $\Pi_Qg_0(z)=\prod_{q'\in Q\times\F\times G_\eta}\mathsf m_{[3]\times G_\eta}(\psi(z)_{q'})$ with $\psi$ a bijection of digits ($\mathsf m$ is invariant under bijections of the record set), so Lemma~\ref{cs:lem:sub}(c) and~(g) give
\[
 \mathsf{Loc}_{Q,J,\tau,\kappa}\hookrightarrow_{|Q|s_0,\,0,\,|Q|a_0}\mathsf{Loc}_{Q\times\F\times G_\eta,\,[3]\times G_\eta,\,[\eta],\,\kappa}.
\]
Finally
\[
 \begin{gathered}
 |Q|s_0\le10^{15}|Q|2^{2\eta}(|\kappa|+y^5)=s,\\
 |Q|a_0\le4|Q|2^{2\eta}(|\kappa|+|\tau|+\eta+1)\le a.
 \end{gathered}
\]
\end{proof}

\paragraph{The passage to three local indicators}
In this paragraph, we prove Proposition~\ref{ma:inp:move}. The records of $\mathsf{Match}$ at all sites are colored twice by Lemma~\ref{m2:lem:color}; the colors move every active record in two stages, each changing one half of the site coordinates, to a site depending only on its colors, where it meets its mate (Lemma~\ref{m2:lem:route}).

Every stage stores the records in slots at the sites of departure; copies of the slots at the sites of arrival are compared by three indicators $\mathsf{Loc}$ (identity~\eqref{m2:eq:move}). The global part of the substitution is a plain formula over all sites, made translated by Proposition~\ref{b2:prop:sim}. In \cite{abcQ} this is (437); we do not follow the sketch there. We keep the notation of the two preceding paragraphs; arrays are over $G_T$, and $g_t$ $(t<T)$ are the coordinates of $g\in G_T$.

\emph{Route.} Let $T,\eta\in\N$ with $\lfloor T/2\rfloor+1\le\eta\le T$, $H=G_\eta$, $T_0=\{t<\lfloor T/2\rfloor\}$, $T_1=[T]\setminus T_0$, and $\varphi:[T]\to[\eta]$, $\varphi(t)=t$ on $T_0$, $\varphi(t)=t-\lfloor T/2\rfloor$ on $T_1$; $\varphi$ is injective on $T_0$ and on $T_1$ ($|T_1|\le\lfloor T/2\rfloor+1\le\eta$).

For $\epsilon\in\F$, $d\in H$, $g\in G_T$ let $\mathrm{emb}_\epsilon(d)_t=d_{\varphi(t)}$ for $t\in T_\epsilon$ and $=0$ otherwise, and $\mathrm{pr}_\epsilon(g)\in H$ with $\mathrm{pr}_\epsilon(g)_{\varphi(t)}=g_t$ $(t\in T_\epsilon)$ and $=0$ outside $\varphi(T_\epsilon)$. Then $\mathrm{emb}_\epsilon(\mathrm{pr}_\epsilon(g))=g|_{T_\epsilon}$ (extended by $0$), and $g+\mathrm{emb}_\epsilon(\mathrm{pr}_\epsilon(g)+d)$ is $g$ with the coordinates in $T_\epsilon$ replaced by those of $\mathrm{emb}_\epsilon(d)$.

\emph{Global records.} Let $\tau,\kappa$ be finite, $J_{\rm gl}=G_T\times H$ and $x$ an array with $H$ records per site, i.e.\ a record datum $(c,w)$ on $J_{\rm gl}$, record $(g,n)$ at the site $g$; $\mathsf{Match}_{H,\tau,\kappa}(x)=\mathsf m_{J_{\rm gl}}(c,w)$. Let $\mathrm{col}$ be the map of Lemma~\ref{m2:lem:color} for $(J_{\rm gl},\tau,K=[T],\sigma=2T,\eta)$ (note $|J_{\rm gl}|=2^{T+\eta}\le2^{2T}$, $\eta\le2T$). For $i=(g,n)$ put
\begin{gather*}
 \chi_0=\mathrm{col}(c^{(0)}),\quad\lambda_0(i)=\chi_0(i)+\mathrm{pr}_0(g),\quad g'(i)=g+\mathrm{emb}_0(\lambda_0(i)),\\
 \chi_1=\mathrm{col}(c^{(1)}),\quad\lambda_1(i)=\chi_1(i)+\mathrm{pr}_1(g'(i)),\quad g''(i)=g'(i)+\mathrm{emb}_1(\lambda_1(i)),
\end{gather*}
where $c^{(0)}$, $c^{(1)}$ are $c$ with the class digits $g$, resp.\ $g'(i)$, at $i$. Thus $g'(i)$ is $g$ with the coordinates in $T_0$ replaced by $\chi_0(i)_{\varphi(t)}$, and $g''(i)_t=\chi_\epsilon(i)_{\varphi(t)}$ for $t\in T_\epsilon$. Put $\mathrm{src}_0(i)=g$, $\mathrm{src}_1(i)=g'(i)$ and $\nu_\epsilon(i)=(\mathrm{src}_\epsilon(i),\varsigma_i,\lambda_\epsilon(i))\in S=G_T\times\F\times H$.

\begin{lemma}\label{m2:lem:route}
Let $\mathrm{Mt}(c)$ and $i,j$ active. Then: (a) $\chi_\epsilon(\pi_ci)=\chi_\epsilon(i)$ and $g''(\pi_ci)=g''(i)$; (b) $\nu_0$ and $\nu_1$ are injective on active records; (c) $i\mapsto(g'(i),\varsigma_i,\lambda_0(i))$ is injective on active records.
\end{lemma}
\begin{proof}
(a) Lemma~\ref{m2:lem:color}(i) for $c^{(0)}$ and $c^{(1)}$ (same flags and names as $c$), and $g''$ is a function of $(\chi_0,\chi_1)$. (b), (c) A site carries $2^\eta$ records, so $|C_{g,\rho}(c^{(0)})|\le2^\eta$ and Lemma~\ref{m2:lem:color}(ii) allows at most one active record of site $g$, side $\rho$ and color $\chi_0=\mu$; as $\nu_0(i)$ determines $(g,\varsigma_i,\chi_0(i))$, $\nu_0$ is injective.

The triple $(g'(i),\varsigma_i,\lambda_0(i))$ determines $g=g'(i)+\mathrm{emb}_0(\lambda_0(i))$ and $\chi_0(i)=\lambda_0(i)+\mathrm{pr}_0(g)$, hence $\nu_0(i)$, hence $i$: this is (c). By (c), at most $|H|=2^\eta$ active records have a given $g'(i)$ and side, so $|C_{g',\rho}(c^{(1)})|\le2^\eta$, and Lemma~\ref{m2:lem:color}(ii) for $c^{(1)}$ allows at most $\lceil|C_{g',\rho}(c^{(1)})|/2^\eta\rceil\le1$ active record of class digits $g'$, side $\rho$ and color $\chi_1=\mu$; so $(g'(i),\varsigma_i,\chi_1(i))$ determines $i$.

As $\nu_1(i)=(g'(i),\varsigma_i,\lambda_1(i))$ and $\chi_1(i)=\lambda_1(i)+\mathrm{pr}_1(g'(i))$, $\nu_1(i)$ determines $(g'(i),\varsigma_i,\chi_1(i))$, hence $i$: $\nu_1$ is injective.
\end{proof}

\emph{Slots and the substitution.} If $\mathrm{Mt}(c)$, let $\ell=\ell_f(c)$ with $f=\lambda_1$ (Lemma~\ref{m2:lem:lead}) and let $\mathrm{pl}_\epsilon(c):S\to\F^{\{\ast\}\sqcup[\eta]\sqcup[\eta]}$ be the placement of Lemma~\ref{m2:lem:place} for $\nu_\epsilon$ with $\mathrm{val}_i=(n,\ell_i)$ for $\epsilon=0$ and $\mathrm{val}_i=(\lambda_0(i),\ell_i)$ for $\epsilon=1$ ($i=(g,n)$).

The auxiliary digits at a site are $A=\F\times\F\times(\F\times H)\times(\{\ast\}\sqcup[\eta]\sqcup[\eta]\sqcup\kappa)$; for an array $u$ we write $u(g)_{\epsilon,e,(\rho,\mu)}=(\mathrm{oc},N,\Lambda,U)$, the \emph{stored} slot $(g,\rho,\mu)$ of stage $\epsilon$ for $e=0$ and its \emph{copy} for $e=1$. Put
\begin{gather*}
 \Gamma(x\sqcup u)=\bigl[\mathrm{Mt}(c)\text{ and }(\mathrm{oc},N,\Lambda)(u(g)_{\epsilon,0,(\rho,\mu)})=\mathrm{pl}_\epsilon(c)(g,\rho,\mu)\ \ \forall\epsilon,g,\rho,\mu\bigr],\\
 \Delta(u)=\prod_{g,\epsilon,\rho,\mu}\ \prod_{k\in\kappa}\bigl[\mathrm{oc}^{g}_{\epsilon,\rho,\mu}=0\Rightarrow U^{g}_{\epsilon,\rho,\mu,k}=0\bigr]\ \bigl[u(g)_{\epsilon,1,(\rho,\mu)}=u\bigl(g+\mathrm{emb}_\epsilon(\mu)\bigr)_{\epsilon,0,(\rho,\mu)}\bigr],
\end{gather*}
where $(\mathrm{oc}^g_{\epsilon,\rho,\mu},N^g_{\epsilon,\rho,\mu},\Lambda^g_{\epsilon,\rho,\mu},U^g_{\epsilon,\rho,\mu})=u(g)_{\epsilon,0,(\rho,\mu)}$,
and $L=\Gamma\Delta$. Let $J''=(\F\times H)\sqcup(\F\times H)$, with names in $\F^{\{\ast\}\sqcup[\eta]}$ (a pair $(\rho,\mu)$ is the name with digits $\rho$ and $\mu$) and words in $\F^\kappa$, and let $r$ give at the site $g$ the three record data on $J''$ ($q\in[3]$), with $(\mathrm{oc},N,\Lambda,U)$ read from $u(g)$:
\begin{itemize}
\item[$q=0$:] first family $(b,n)$: $([b=0]a_{(g,n)},0,(b,n);w_{(g,n)})$; second family $(\rho,\mu)$: $(\mathrm{oc},1,(0,N);U)$ of $u(g)_{0,0,(\rho,\mu)}$;
\item[$q=1$:] first family $(\rho,\mu)$: $(\mathrm{oc},0,(\rho,\mu);U)$ of $u(g)_{0,1,(\rho,\mu)}$; second family $(\rho,\mu)$: $(\mathrm{oc},1,(\rho,N);U)$ of $u(g)_{1,0,(\rho,\mu)}$;
\item[$q=2$:] first family: $(0,0,0;0)$; second family $(\rho,\mu)$: $(\mathrm{oc},\rho,(0,\Lambda);U)$ of $u(g)_{1,1,(\rho,\mu)}$.
\end{itemize}
Each coordinate of $r$ is a digit at the site $g$ or a constant.

\begin{lemma}\label{m2:lem:move}
For every array $x$ with $H$ records per site,
\begin{equation}\label{m2:eq:move}
 \mathsf{Match}_{H,\tau,\kappa}(x)=\sum_{u:G_T\to\F^A}L(x\sqcup u)\prod_{g\in G_T}\prod_{q\in[3]}\mathsf m_{J''}\bigl(r((x\sqcup u)(g))_q\bigr).
\end{equation}
\end{lemma}
\begin{proof}
If $\mathrm{Mt}(c)$ fails, both sides vanish. Let $\mathrm{Mt}(c)$ and $L(x\sqcup u)=1$: the stored $(\mathrm{oc},N,\Lambda)$ are $\mathrm{pl}_\epsilon(c)$, stored $U$ vanish on unoccupied slots, and the copies are determined by the stored slots. Write $\pi=\pi_c$, $U_\epsilon(s)$ for the stored word of the slot $s$ of stage $\epsilon$; the stored slot $s$ of stage $\epsilon$ is occupied iff $s=\nu_\epsilon(i)$, $i$ active. Fix $g$.

$q=0$: the active records are the active $(g,n)$ (side $0$, name $(0,n)$) and the occupied $\nu_0(i)$, $i=(g,n)$ (side $1$, name $(0,n)$); names within one side are distinct. So the datum is matched with the pairs $\{(g,n),\nu_0(g,n)\}$, and $\mathsf m_{J''}=\prod[U_0(\nu_0i)=w_i]$ over the active $i$ at $g$.

$q=1$: the copy $(\rho,\mu)$ at $g$ is the stored slot $(g+\mathrm{emb}_0(\mu),\rho,\mu)$ of stage $0$; it is occupied iff it equals $\nu_0(i)$ for an active $i$, i.e.\ $\varsigma_i=\rho$, $\lambda_0(i)=\mu$ and $g=\mathrm{src}_0(i)+\mathrm{emb}_0(\lambda_0(i))=g'(i)$; its name is $(\varsigma_i,\lambda_0(i))$, side $0$.

The stored slot $(g,\rho,\mu)$ of stage $1$ is occupied iff it equals $\nu_1(i)$, i.e.\ $g'(i)=g$, $\varsigma_i=\rho$, and its name is $(\varsigma_i,\lambda_0(i))$, side $1$. By Lemma~\ref{m2:lem:route}(c) the names of the active $i$ with $g'(i)=g$ are distinct. So the datum is matched, and $\mathsf m_{J''}=\prod[U_0(\nu_0i)=U_1(\nu_1i)]$ over the active $i$ with $g'(i)=g$.

$q=2$: the copy $(\rho,\mu)$ at $g$ is the stored slot $(g+\mathrm{emb}_1(\mu),\rho,\mu)$ of stage $1$, occupied iff it equals $\nu_1(i)$, i.e.\ $\varsigma_i=\rho$, $\lambda_1(i)=\mu$ and $g=g'(i)+\mathrm{emb}_1(\lambda_1(i))=g''(i)$; its side is $\varsigma_i$ and its name $(0,\ell_i)$. For such $i$, $\pi i$ has $g''(\pi i)=g$, side $1-\varsigma_i$ and $\ell_{\pi i}=\ell_i$ (Lemma~\ref{m2:lem:route}(a)), so its copy is a mate.

If the copy of $i'$ is a mate of that of $i$, let $i_0,i'_0$ be the records of side $0$ in $\{i,\pi i\}$, $\{i',\pi i'\}$: $\lambda_1(i_0)=\ell_i=\ell_{i'}=\lambda_1(i'_0)$ and $g''(i_0)=g''(i'_0)=g$, so $g'(i_0)=g+\mathrm{emb}_1(\ell_i)=g'(i'_0)$, $\nu_1(i_0)=\nu_1(i'_0)$, $i_0=i'_0$ (Lemma~\ref{m2:lem:route}(b)) and $i'\in\{i,\pi i\}$. So the datum is matched, and $\mathsf m_{J''}=\prod[U_1(\nu_1i)=U_1(\nu_1\pi i)]$ over the active $i$ with $g''(i)=g$.

Every active $i$ occurs once in each of the three products over $g$, so the product in~\eqref{m2:eq:move} is $\prod_{i\text{ active}}[U_0(\nu_0i)=w_i]\,[U_1(\nu_1i)=w_i]\,[w_i=w_{\pi i}]$. Exactly one choice of the stored words with $L=1$ satisfies the first two conditions, so the sum is $\prod_i[w_i=w_{\pi i}]=\mathsf m_{J_{\rm gl}}(c,w)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ma:inp:move}]
Let $y=|\tau|+T$, so $y\ge10^8$, and let $\eta$ be least with $N<2^\eta$; then $2^\eta\le2N$ ($N\ge2^{\lfloor T/2\rfloor+1}\ge1$), $\lfloor T/2\rfloor+1\le\eta$, and $2^\eta\le2N\le2^{T+1}y^{-8}<2^T$, so $\eta<T$. Put $x'=10^{16}2^\eta y^5$; then $1\le x'\le2\cdot10^{16}Ny^5\le Ny^8\le2^T$.

\emph{Size of $\Gamma$.} Let $\chi'_0,\chi'_1,\lambda'\in\F^{J_{\rm gl}\times[\eta]}$ be summed digits. With $g'$, $\lambda_\epsilon$, $\nu_\epsilon$ computed from $\chi'_0,\chi'_1$ in place of $\chi_0,\chi_1$ (each digit of $g'(i)$, $\lambda_\epsilon(i)$ is a constant or a digit of $\chi'_0,\chi'_1$ plus a constant), $\Gamma$ is the sum over $\chi'_0,\chi'_1,\lambda'$ of the product of: the graph indicators $[\chi'_0=\mathrm{col}(c^{(0)})]$ and $[\chi'_1=\mathrm{col}(c^{(1)})]$ (class digits of $c^{(1)}$ from $\chi'_0$), each of plain size $\le10^{12}2^{T+\eta}(|\tau|+3T+1)^5\le1.03\cdot10^{15}2^{T+\eta}y^5$; the right side of~\eqref{m2:eq:lead} for $J_{\rm gl}$, $\theta=[\eta]$, $f=\lambda_1$, $\lambda=\lambda'$, of plain size $\le1002\cdot2^{T+\eta}\cdot6y\cdot(2T+1)^2+2^{T+\eta}(2\eta+2)\le2^{T+\eta}(54108y^3+4y)$ ($k=T+\eta\le2T$, $b'=|\tau|+3\eta+2T+4\le6y$); and for $\epsilon=0,1$ the right side of Lemma~\ref{m2:lem:place} for $I=J_{\rm gl}$, $S$, $\mathrm{nm}$ the digits of $(g,\rho,\mu)$, $\nu_\epsilon$, the values above with $\ell$ replaced by $\lambda'$, and $\mathrm{out}$ the stored $(\mathrm{oc},N,\Lambda)$ of stage $\epsilon$, each of plain size $\le1002\cdot3\cdot2^{T+\eta}\cdot9y\cdot9y^2+2^{T+1+\eta}2\eta\le2^{T+\eta}(243486y^3+4y)$ (Lemma~\ref{ma:lem:msize}, $|I\sqcup S|=3\cdot2^{T+\eta}$, $k=T+\eta+2$, $b'=3T+5\eta+9\le9y$, $k+1\le3y$).

Indeed, the graph indicators force $\chi'_\epsilon=\chi_\epsilon$, \eqref{m2:eq:lead} forces $\mathrm{Mt}(c)$ and $\lambda'=\ell$, and then Lemma~\ref{m2:lem:route}(b) and Lemma~\ref{m2:lem:place} apply. With the $3\cdot2^{T+\eta}\eta$ summed digits, Lemma~\ref{b2:lem:plain}(b), (c), (e) give for $\Gamma$, as a map of the digits of all sites, the plain size
\[
 \le2^{T+\eta}\bigl(2.06\cdot10^{15}y^5+541080y^3+15y\bigr)\le x'2^T .
\]
$\Gamma$ reads per site the flags and names of $x$ and the digits $(\mathrm{oc},N,\Lambda)$ of the stored slots, $\le2^\eta(|\tau|+2)+4\cdot2^\eta(2\eta+1)\le4x'$ digits. By Proposition~\ref{b2:prop:sim} and Lemma~\ref{bx:lem:calc}(b), $\Gamma$ has translated size $300x'(T+3)$ with $100x'(T+3)$ parameters over $\mathcal V_\emptyset$.

By Lemma~\ref{bx:lem:calc}(e), (f), $\Delta$ is a translated formula of size $\le4\cdot2^\eta|\kappa|+4\cdot2^\eta(2\eta+1+|\kappa|)$ over $\mathcal V_\emptyset$, and by Lemma~\ref{bx:lem:calc}(c) $L=\Gamma\Delta$, with values in $\{0,1\}$, has translated size $s_1=300x'(T+3)+4\cdot2^\eta(2|\kappa|+2\eta+1)$ with $\alpha_1=100x'(T+3)$ parameters; $|A|=8\cdot2^\eta(2\eta+1+|\kappa|)$.

\emph{Records and names.} Fix injections $J\hookrightarrow H$ ($|J|\le N<2^\eta$) and $J''\hookrightarrow[16N]$ ($|J''|=4\cdot2^\eta\le8N$), and pad names in $\F^{\{\ast\}\sqcup[\eta]}$ by zeros to $\F^{[T]}$ ($\eta+1\le T$).

By Lemma~\ref{cs:lem:pad}, $\mathsf{Match}_{J,\tau,\kappa}(x)=\mathsf{Match}_{H,\tau,\kappa}(\bar x)$, where $\bar x$ copies the records of $J$ and gives the other records the digits $0$, and $\mathsf m_{J''}(z)=\mathsf m_{[16N]}(\bar z)$ for the record datum $\bar z$ with padded names and inactive added records (equal names stay equal and distinct names distinct).

Both paddings have unary coordinates at each site. Substituting $\bar x$ for $x$ in~\eqref{m2:eq:move} (Lemma~\ref{bx:lem:calc}(b) for $L$) and composing $r$ with the second padding gives
\[
 \mathsf{Match}_{J,\tau,\kappa}\hookrightarrow_{s_1,\alpha_1,|A|}\mathsf{Loc}_{[3],[16N],[T],\kappa}
\]
(Definition~\ref{od:def:subst}). Finally, with $T+3\le2y$, $y^3\ge10^{24}$ and $2\eta+1\le2T+1$,
\begin{gather*}
 s_1\le1.2\cdot10^{19}Ny^6+8N(2|\kappa|+2T+1)\le100N\bigl(|\kappa|+y^{12}\bigr),\qquad\alpha_1\le4\cdot10^{18}Ny^6\le Ny^{10},\\
 |A|\le16N(2T+1+|\kappa|)\le100N(|\kappa|+|\tau|+T).\qedhere
\end{gather*}
\end{proof}

\section{Four-cycles and the group step}\label{nf:heading306}
\sectionopening{In this section, we divide the four-cycle in two ways. The resulting estimates for sparse groups enter the proof of the group step. We begin in \S\ref{mb:sss:match2} with two divisions of the four-cycle and packing of sparse groups.}

\subsection{Two divisions of the four-cycle and packing of sparse groups}\label{mb:sss:match2}
We prove two consequences of the four-cycle tables of Definition~\ref{cr:def:cyctab}(1) and a packing of groups of records with few active records. The first two are factorizations of the three polynomials of a four-cycle table with prescribed lengths across two cuts: a cut separating the two states (Definition~\ref{mb:def:st}, Proposition~\ref{mb:prop:first}) and a cut between the inputs and the outputs of an exchange of two words (Definition~\ref{mb:def:ex}, Proposition~\ref{mb:prop:second}).

The third is a reduction of the indicator $\mathsf{Loc}$ of Definition~\ref{od:def:records} on many groups with a bounded number of active records to $\mathsf{Loc}$ on fewer groups (Proposition~\ref{mb:prop:pack}, Theorem~\ref{mb:thm:sparse}); it rests on the routing of the groups of one size class (Proposition~\ref{mb:inp:class}, proved in \S\ref{m3:par:class}).

We use the notation of \S\ref{od:sss:defs}: representations and four-cycle tables (Definitions~\ref{cr:def:rep}, \ref{cr:def:cyctab}), formula sizes (Definition~\ref{od:def:size}), factorizations (Definition~\ref{od:def:compare}(1)), local substitutions (Definition~\ref{od:def:subst}), boxes and records (Definitions~\ref{od:def:box}, \ref{od:def:records}), the rules for sizes of Lemmas~\ref{c2:lem:digit} and~\ref{bx:lem:calc} and the rule for boxes of Lemma~\ref{cs:lem:box}. In \cite{abcQ} this is \S\S42.3 and~42.5.

\emph{Conventions.} A table family $\mathcal V$ is fixed; sizes are over $\mathcal V$ unless stated. For $x,w\in\N$ put $\Xi_x=[x]\times[w]$; an element of $\F^{\Xi_x}$ is a list of $x$ words of $w$ digits. For a finite set $\Pi$ and $a\in\F^\Pi$, $|a|=|\{\pi:a_\pi=1\}|$. The \emph{states} are $U,S,Z$; for a statement $\mathsf I$ and $E:\{U,S,Z\}\to\mathcal R$ we say that $E$ is a representation of $\mathsf I$ at $i$ with parameters $p$ if $(E(U),E(S),E(Z))$ is one (Definition~\ref{cr:def:rep}).

An \emph{indicator set} is $\Pi=\{e_S,e_Z\}\sqcup\Pi^\circ$ with \emph{error digits} $e_S,e_Z$ and \emph{ordinary digits} $\Pi^\circ$; for $a\in\F^\Pi$ put $\phi(a)=a(e_S)+a(e_Z)$, and write $a\models t$ $(t\in\{U,S,Z\})$ if $a(e_S)=[t=S]$ and $a(e_Z)=[t=Z]$. A word array $\theta\in\F^{\Pi\times[w]}$ is \emph{adapted} to $a$ if $\theta(\pi,k)=0$ whenever $\pi\in\{e_S,e_Z\}$ or $a(\pi)=0$.

\paragraph{Bounded maps and factorizations}
\begin{definition}\label{mb:def:bdd}
Let $D\ge1$, $i,s\in\N$ and $\iota$ finite. A map $f:\F^\iota\to\mathcal R$ is \emph{$(D,i,s)$-bounded} if $f$ has size $\le s$, $f(y)\in\mathcal R_{[i,i+1)}$ and $|f(y)|_D\le2^{2s}$ for all $y$. For a finite set $\Lambda$, a map $\mathrm{sd}:\Lambda\to\{0,1\}$ (the \emph{sides}) and $b\in\R$, a map $F:\F^\Lambda\to\mathcal R$ \emph{has length $\le2^b$ across $\mathrm{sd}$} if the table $(y_0,y_1)\mapsto F(y_0\sqcup y_1)$ on $\F^{\mathrm{sd}^{-1}(0)}\times\F^{\mathrm{sd}^{-1}(1)}$ has a factorization of length $2^b$ (Definition~\ref{od:def:compare}(1)).
\end{definition}

\begin{lemma}\label{mb:lem:bdd}
Let $D\ge1$, $i,s,s'\in\N$ and $\iota,\kappa,\beta,J,P$ finite.
\begin{itemize}
\item[(a)] A $(D,i,s)$-bounded map is $(D,i,s')$-bounded for $s'\ge s$.
\item[(b)] If $f:\F^\iota\to\mathcal R$ is $(D,i,s)$-bounded and $\phi:\F^\kappa\to\F^\iota$ has unary coordinates, then $f\circ\phi$ is $(D,i,s)$-bounded.
\item[(c)] If $f_c$ is $(D,i,s_c)$-bounded $(c\in J)$, then $\prod_cf_c$ is $(D,i,\sum_cs_c)$-bounded.
\item[(d)] If $f:\F^{\iota\sqcup\beta}\to\mathcal R$ is $(D,i,s)$-bounded, then $x\mapsto\sum_{u\in\F^\beta}f(x\sqcup u)$ is $(D,i,|\beta|+s)$-bounded.
\item[(e)] If $|J|=k\ge1$ and $f_c$ is $(D,i,s)$-bounded $(c\in J)$, then $\sum_cf_c$ is $(D,i,(k+1)^2+6ks)$-bounded.
\item[(f)] If $\chi_\varpi:\F^3\to\{0,1\}$ and $\mathrm{arg}_\varpi:[3]\to\iota$ $(\varpi\in P)$, then $x\mapsto\prod_{\varpi\in P}\chi_\varpi(x\circ\mathrm{arg}_\varpi)$ is $(D,i,|P|)$-bounded. In particular $x\mapsto[x_{a'(\varpi)}=x_{b'(\varpi)}\ \forall\varpi\in P]$ is $(D,i,|P|)$-bounded for $a',b':P\to\iota$.
\item[(g)] Let $|J|=k\ge1$, $\kappa_c\in\F^\kappa$ $(c\in J)$ and $B_c:\F^{\kappa\sqcup\iota}\to\mathcal R$ $(D,i,s)$-bounded. Then $(u,x)\mapsto\sum_{c\in J}[u=\kappa_c]B_c(u,x)$ is $(D,i,(k+1)^2+6k(|\kappa|+s))$-bounded.
\end{itemize}
\end{lemma}
\begin{proof}
The sizes: (a) Definition~\ref{od:def:size}; (b)--(e) Lemma~\ref{c2:lem:digit}(i), (ii), (iii), (vi); (f) no auxiliary digits and the $|P|$ ternary factors $\chi_\varpi$ (if $\iota=\emptyset$ then $P=\emptyset$); (g) by (f), $[u=\kappa_c]=\prod_{r\in\kappa}[u_r=\kappa_c(r)]$ is $(D,i,|\kappa|)$-bounded, then (c) and (e).

The values: $\mathcal R_{[i,i+1)}$ is a subring containing $0,1$ (Lemma~\ref{od:lem:norm}(d)), and by Lemma~\ref{od:lem:norm}(a),(b): (c) $\prod_c2^{2s_c}$; (d) $2^{|\beta|}2^{2s}\le2^{2(|\beta|+s)}$; (e) $k2^{2s}\le2^{k+2s}\le2^{2((k+1)^2+6ks)}$; (f) values in $\{0,1\}$.
\end{proof}

\begin{lemma}\label{mb:lem:fac}
Let $\Lambda$ be finite, $\mathrm{sd}:\Lambda\to\{0,1\}$, $b,b'\in\R$ and $F,F':\F^\Lambda\to\mathcal R$.
\begin{itemize}
\item[(a)] If $F$ has length $\le2^b$ and $b\le b'$, then $F$ has length $\le2^{b'}$; $F\equiv0$ has length $\le2^b$ for every $b$.
\item[(b)] If $F$ depends only on the digits of one side, then $F$ has length $\le2^0$.
\item[(c)] If $F,F'$ have lengths $\le2^b,2^{b'}$, then $FF'$ has length $\le2^{b+b'}$.
\item[(d)] If $F_u$ $(u\in\F^A$, $A$ finite$)$ have length $\le2^b$, then $\sum_uF_u$ has length $\le2^{b+|A|}$.
\end{itemize}
All lengths are across $\mathrm{sd}$.
\end{lemma}
\begin{proof}
(a) Take the same factorization, resp.\ $M=\emptyset$. (b) $M=\{\ast\}$ with one factor $\equiv1$. (c) $\sum_mA_mB_m\cdot\sum_{m'}A'_{m'}B'_{m'}=\sum_{(m,m')}(A_mA'_{m'})(B_mB'_{m'})$ and $|M\times M'|\le2^{b+b'}$. (d) Take the disjoint union of the index sets: $\le2^{|A|}2^b$ elements.
\end{proof}

\paragraph{The structured four-cycle table}
\begin{lemma}\label{mb:lem:struct}
Let $D\ge1$, $i,x,w,s\in\N$, a parameter tuple $p$, and let $A_{c,v},G_S,G_Z$ realize $\mathrm{Cyc}_{D,i}(p;x,w,s)$ (Definition~\ref{cr:def:cyctab}(1)). For $c\in[x+1]$ and $v\in[4]$ define, for $\theta\in\F^{[w]}$, $X\in\F^{\Xi_x}$, $f\in\F^{[c]\times[w]}$, $t\in\F^{[x+1-c]\times[w]}$,
\begin{gather*}
 P_{c,v}(\theta,X,f,t)=A_{c,v}\bigl(\theta,X,\iota_c(f,t)\bigr),\\
 \iota_c(f,t)(0,q,k)=[q<c]\,f(q,k),\qquad\iota_c(f,t)(1,q,k)=[q\ge c]\,t(q-c,k)
\end{gather*}
(with $f(q,k)$ read only for $q<c$ and $t(q-c,k)$ only for $q\ge c$),
and, for $X=(X_v)_{v\in[4]}\in(\F^{\Xi_x})^4$,
\begin{equation}\label{mb:eq:hat}
 \widehat P_c(X)=\sum_{\theta,f_0,f_1,t_0,t_1}P_{c,0}(\theta,X_0,f_0,t_0)\,P_{c,1}(\theta,X_1,f_0,t_1)\,P_{c,2}(\theta,X_2,f_1,t_1)\,P_{c,3}(\theta,X_3,f_1,t_0),
\end{equation}
the sum over $\theta\in\F^{[w]}$, $f_0,f_1\in\F^{[c]\times[w]}$, $t_0,t_1\in\F^{[x+1-c]\times[w]}$. Then:
\begin{itemize}
\item[(i)] if $\Theta,\mathcal X,\mathcal F,\mathcal T$ are maps from $\F^\iota$ to the four argument spaces with unary coordinates, then $z\mapsto P_{c,v}(\Theta(z),\mathcal X(z),\mathcal F(z),\mathcal T(z))$ is $(D,i,s)$-bounded; if $\mathcal X':\F^\iota\to(\F^{\Xi_x})^4$ has unary coordinates, $z\mapsto G_\sigma(\mathcal X'(z))$ is $(D,i,s)$-bounded $(\sigma=S,Z)$;
\item[(ii)] for all $X\in(\F^{\Xi_x})^4$, $\bigl(\sum_{c\in[x+1]}\widehat P_c(X),G_S(X),G_Z(X)\bigr)$ is a representation of $[X_0=X_2\text{ and }X_1=X_3]$ at $i$ with parameters $p$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By Definition~\ref{cr:def:cyctab}(1)(a), $A_{c,v}$ is $(D,i,s)$-bounded, and so is $G_\sigma$: size $\le s$, norm $\le2^{2s}$, and $G_\sigma(X)\in\mathcal R_{[i,i+1)}$ as a component of a representation. Each coordinate of $\iota_c$ is a coordinate of $f$ or $t$ or the constant $0$; composed with $\mathcal F,\mathcal T$ it is unary (if $w=0$ the domain of $A_{c,v}$ beyond $\Xi_x$ is empty; if $w\ge1$ and $\iota=\emptyset$, $\Theta$ cannot have unary coordinates, so $\iota\neq\emptyset$ and constants are unary). Lemma~\ref{mb:lem:bdd}(b).

(ii) By Definition~\ref{cr:def:cyctab}(1)(d) it suffices to show $U(X)=\sum_c\widehat P_c(X)$ for $U$ in~\eqref{cr:eq:mainU}. Fix $c,\theta$ and $u:[4]\times[x+1]\times[w]\to\F$. Vertex $v$ reads $\eta_v=(b,q,k)\mapsto u(\epsilon_b(v),q,k)$ with $\epsilon_0=(0,0,1,1)$, $\epsilon_1=(2,3,3,2)$.

If $\prod_vA_{c,v}(\theta,X_v,\eta_v)\ne0$, Definition~\ref{cr:def:cyctab}(1)(c) gives $u(e,q,\cdot)=0$ for $e\in\{0,1\}=\epsilon_0([4])$, $q\ge c$, and for $e\in\{2,3\}=\epsilon_1([4])$, $q<c$.

The $u$ with these vanishing conditions correspond bijectively to $(f_0,f_1,t_0,t_1)$, $f_e=u(e,\cdot)|_{q<c}$, $t_{e-2}(q,k)=u(e,c+q,k)$, and for them $\eta_v=\iota_c(f_{\epsilon_0(v)},t_{\epsilon_1(v)-2})$ with $(\epsilon_0(v),\epsilon_1(v)-2)_{v}=(0,0),(0,1),(1,1),(1,0)$. Hence the summand of~\eqref{cr:eq:mainU} for $c$ is $\widehat P_c(X)$.
\end{proof}

\paragraph{The cut between the two states}
\begin{definition}[Division of the states]\label{mb:def:st}
Let $D\ge1$, $i,x,w,s\in\N$ and $p$ a parameter tuple. Put $\Pi=\{e_S,e_Z\}\sqcup[x+1]$, $\Sigma_x=\{(h,d,q,k):h\in\{0,1\},\ d\in[x+2],\ q\in[d],\ k\in[w]\}$ and
\[
 \Lambda_{\rm st}=\Pi\sqcup(\{0,1\}\times[x+2])\sqcup(\Pi\times[w])\sqcup\Xi_x\sqcup\Sigma_x\sqcup(\{0,1\}\times\Xi_x),
\]
with elements $(a,m,\theta,y,\sigma,t)$ of $\F^{\Lambda_{\rm st}}$; for $m\in\F^{\{0,1\}\times[x+2]}$ put $d_h(m)=\sum_dd\,m(h,d)$. Then $\mathrm{Div}^{\rm st}_{D,i}(p;x,w,s)$ means: there are $A_0,A_1:\F^{\Lambda_{\rm st}}\to\mathcal R$ such that
\begin{itemize}
\item[(a)] $A_0,A_1$ are $(D,i,s)$-bounded;
\item[(b)] $A_1(a,m,\theta,y,\sigma,t)$ does not depend on $t$;
\item[(c)] if $A_b(a,m,\theta,y,\sigma,t)\ne0$, then $\theta(\pi,\cdot)=0$ whenever $a(\pi)=0$, $\sigma(h,d,\cdot,\cdot)=0$ whenever $m(h,d)=0$, $|m(h,\cdot)|\le1$ $(h=0,1)$, $\phi(a)\le1$ and $|a|\le1+(x+1)\phi(a)$;
\item[(d)] for all $y_0,y_1\in\F^{\Xi_x}$ and $t\in\F^{\{0,1\}\times\Xi_x}$, the map
\[
 t'\longmapsto\sum_{a\models t'}\ \sum_{m,\theta,\sigma}\ \prod_{b\in\{0,1\}}A_b(a,m,\theta,y_b,\sigma,t)
\]
 is a representation of $[y_0=y_1\text{ and }t(0,\cdot)=t(1,\cdot)]$ at $i$ with parameters $p$;
\item[(e)] for all $h\in\{0,1\}$, $a,m$, the map $\bigl((y_b,\sigma_b)_{b\in\{0,1\}},t\bigr)\mapsto\sum_\theta\prod_bA_b(a,m,\theta,y_b,\sigma_b,t)$ on $\F^{(\{0,1\}\times(\Xi_x\sqcup\Sigma_x))\sqcup(\{0,1\}\times\Xi_x)}$ has length $\le2^{xw-d_h(m)w+2w}$ across the sides: the digits of $t(h,\cdot)$ and of $\sigma_0(h,\cdot,\cdot,\cdot)$ on side $1$, all others on side $0$.
\end{itemize}
\end{definition}

In~(e) the two owners $b=0,1$ hold separate copies $\sigma_0,\sigma_1$ of the arrays; side $1$ consists of the word list $t(h,\cdot)$ and of the arrays $\sigma_0(h,d,\cdot,\cdot)$ of the owner $0$ for this $h$. This is \cite[(441)]{abcQ}.

\begin{proposition}[First division]\label{mb:prop:first}
Let $D\ge1$, $i,x,w,s\in\N$ and $p$ a parameter tuple with $w\le s$. If $\mathrm{Cyc}_{D,i}(p;x,w,s)$ holds, then $\mathrm{Div}^{\rm st}_{D,i}(p;x,w,1000(x+2)^2(s+1))$ holds.
\end{proposition}
\begin{proof}
Let $P_{c,v},\widehat P_c,G_S,G_Z$ be as in Lemma~\ref{mb:lem:struct}, and $M=[x+1]\sqcup\{S,Z\}$.

\emph{Codes.} For $c\in[x+1]$ let $a_c\in\F^\Pi$ have the single digit $x\in[x+1]$ set, and $m_c(h,d)=[d=d_h^c]$ with $d^c_1=c$, $d^c_0=x+1-c$. For $\varsigma\in\{S,Z\}$ let $a_\varsigma(e_{\varsigma'})=[\varsigma=\varsigma']$, $a_\varsigma(q)=[q<x]$ $(q\in[x+1])$, and $m_\varsigma=0$. The codes $\gamma_n=(a_n,m_n)$ $(n\in M)$ are pairwise distinct ($\phi(a_c)=0<1=\phi(a_\varsigma)$, the error digit separates $S,Z$, and $m_c(1,\cdot)$ separates the $c$), and
\[
 a_c\models U,\quad a_\varsigma\models\varsigma,\quad|a_c|=1,\quad|a_\varsigma|=x+1,\quad d_h(m_c)=d^c_h,\quad d_h(m_\varsigma)=0 .
\]
\emph{Owner maps.} For $c\in[x+1]$, $\theta'\in\F^{[w]}$, $y\in\F^{\Xi_x}$, $f_1\in\F^{[c]\times[w]}$, $t_1\in\F^{[x+1-c]\times[w]}$ and $t\in\F^{\{0,1\}\times\Xi_x}$ put
\begin{align*}
 B_{c,1}(\theta',y,f_1,t_1,t)&=P_{c,2}(\theta',y,f_1,t_1),\\
 B_{c,0}(\theta',y,f_1,t_1,t)&=\sum_{f_0,t_0}P_{c,0}(\theta',y,f_0,t_0)\,P_{c,1}(\theta',t(0,\cdot),f_0,t_1)\,P_{c,3}(\theta',t(1,\cdot),f_1,t_0),
\end{align*}
and for $\varsigma\in\{S,Z\}$, $z,y\in\F^{\Xi_x}$: $B_{\varsigma,1}(z,y,t)=[z=y]$, $B_{\varsigma,0}(z,y,t)=G_\varsigma(y,t(0,\cdot),z,t(1,\cdot))$. Comparing with~\eqref{mb:eq:hat},
\begin{equation}\label{mb:eq:stsum}
 \sum_{\theta',f_1,t_1}\prod_bB_{c,b}(\theta',y_b,f_1,t_1,t)=\widehat P_c(X),\qquad\sum_z\prod_bB_{\varsigma,b}(z,y_b,t)=G_\varsigma(X),
\end{equation}
where $X=(y_0,t(0,\cdot),y_1,t(1,\cdot))$.
For $(a,m,\theta,y,\sigma,t)\in\F^{\Lambda_{\rm st}}$ and $n\in M$ let $\beta_n$ be the arguments of $B_{n,b}$ read off from it: $\theta'=\theta(x,\cdot)$, $f_1=\sigma(1,c,\cdot,\cdot)$, $t_1=\sigma(0,x+1-c,\cdot,\cdot)$ for $n=c$, and $z=\theta|_{[x]\times[w]}$ for $n=\varsigma$, together with $y,t$. Define
\[
 A_b(a,m,\theta,y,\sigma,t)=[\theta\text{ adapted to }a]\,[\sigma(h,d,\cdot,\cdot)=0\text{ if }m(h,d)=0]\,\sum_{n\in M}[(a,m)=\gamma_n]\,B_{n,b}(\beta_n).
\]
\emph{(a)} By Lemma~\ref{mb:lem:struct}(i) and Lemma~\ref{mb:lem:bdd}(b),(c),(d),(f), with $w\le s$: $B_{c,1}$ is $(D,i,s)$-bounded, $B_{c,0}$ is $(D,i,(x+1)w+3s)$-bounded, $B_{\varsigma,1}$ is $(D,i,xw)$-bounded and $B_{\varsigma,0}$ is $(D,i,s)$-bounded, all as maps on $\F^{\Lambda_{\rm st}}$ through $\beta_n$; hence all are $(D,i,(x+4)s)$-bounded.

The first indicator is a product of $|\Pi|w=(x+3)w$ ternary factors, the second of $|\Sigma_x|=(x+1)(x+2)w$ ternary factors (Lemma~\ref{mb:lem:bdd}(f)). By Lemma~\ref{mb:lem:bdd}(g) with $k=x+3$ and $|\Pi|+2(x+2)=3x+7$ code digits, and (c), $A_b$ is $(D,i,s_A)$-bounded with
\[
 s_A=(x+3)s+(x+1)(x+2)s+(x+4)^2+6(x+3)\bigl(3x+7+(x+4)s\bigr)\le1000(x+2)^2(s+1),
\]
using $x+3\le\frac32(x+2)$, $x+4\le2(x+2)$, $3x+7\le\frac72(x+2)$: $s_A\le(\frac32+1+18)(x+2)^2s+(4+\frac{63}2)(x+2)^2$. Lemma~\ref{mb:lem:bdd}(a).

\emph{(b)} $B_{n,1}$ does not read $t$.

\emph{(c)} If $A_b(\cdots)\ne0$, then $\theta$ is adapted to $a$, $\sigma$ vanishes where $m$ does, and $(a,m)=\gamma_n$ for some $n$; then $|m(h,\cdot)|\le1$, $\phi(a)\le1$ and $|a|\le1+(x+1)\phi(a)$ by the list above.

\emph{(d)} Only $(a,m)\in\{\gamma_n\}$ contribute. For $n=c$, $\theta$ adapted to $a_c$ and $\sigma$ vanishing off $m_c$ correspond bijectively to $(\theta',f_1,t_1)$; for $n=\varsigma$, $\sigma=0$ and $\theta$ corresponds to $z$. As the indicators are idempotent, \eqref{mb:eq:stsum} gives
\[
 \sum_{\theta,\sigma}\prod_bA_b(\gamma_c,\theta,y_b,\sigma,t)=\widehat P_c(X),\qquad\sum_{\theta,\sigma}\prod_bA_b(\gamma_\varsigma,\theta,y_b,\sigma,t)=G_\varsigma(X).
\]
Hence the map of~(d) is $t'\mapsto\sum_c\widehat P_c(X)$, $G_S(X)$, $G_Z(X)$ for $t'=U,S,Z$, a representation of $[X_0=X_2\text{ and }X_1=X_3]=[y_0=y_1\text{ and }t(0,\cdot)=t(1,\cdot)]$ by Lemma~\ref{mb:lem:struct}(ii).

\emph{(e)} Let $F(Y)=\sum_\theta\prod_bA_b(a,m,\theta,y_b,\sigma_b,t)$. If $(a,m)$ is no code, $F\equiv0$; Lemma~\ref{mb:lem:fac}(a). For $(a,m)=\gamma_c$, as in~(d),
\begin{multline*}
 F(Y)=\prod_b[\sigma_b\text{ vanishes off }m_c]\\
 \cdot\sum_{\theta'}B_{c,1}\bigl(\theta',y_1,\sigma_1(1,c),\sigma_1(0,x+1-c),t\bigr)\,B_{c,0}\bigl(\theta',y_0,\sigma_0(1,c),\sigma_0(0,x+1-c),t\bigr).
\end{multline*}
The indicator is a product of maps of one digit each, of length $\le2^0$ (Lemma~\ref{mb:lem:fac}(b),(c)); $B_{c,1}(\cdots)$ reads only digits of side $0$. For $h=0$, side $1$ contains $t(0,\cdot)$ and $\sigma_0(0,x+1-c)$, and
\[
 B_{c,0}=\sum_{f_0}\Bigl[P_{c,1}\bigl(\theta',t(0,\cdot),f_0,\sigma_0(0,x+1-c)\bigr)\Bigr]\Bigl[\sum_{t_0}P_{c,0}(\theta',y_0,f_0,t_0)P_{c,3}\bigl(\theta',t(1,\cdot),\sigma_0(1,c),t_0\bigr)\Bigr],
\]
the first bracket on side $1$, the second on side $0$; by Lemma~\ref{mb:lem:fac}(b)--(d), $F$ has length $\le2^{w+cw}=2^{xw-d_0(m_c)w+2w}$. For $h=1$, side $1$ contains $t(1,\cdot)$ and $\sigma_0(1,c)$, and
\[
 B_{c,0}=\sum_{t_0}\Bigl[P_{c,3}\bigl(\theta',t(1,\cdot),\sigma_0(1,c),t_0\bigr)\Bigr]\Bigl[\sum_{f_0}P_{c,0}(\theta',y_0,f_0,t_0)P_{c,1}\bigl(\theta',t(0,\cdot),f_0,\sigma_0(0,x+1-c)\bigr)\Bigr],
\]
so $F$ has length $\le2^{w+(x+1-c)w}=2^{xw-d_1(m_c)w+2w}$. For $(a,m)=\gamma_\varsigma$, $F(Y)=\prod_b[\sigma_b=0]\,G_\varsigma(y_0,t(0,\cdot),y_1,t(1,\cdot))$ and
\[
 G_\varsigma(y_0,t(0,\cdot),y_1,t(1,\cdot))=\sum_{u\in\F^{\Xi_x}}[t(h,\cdot)=u]\cdot G_\varsigma(\cdots)|_{t(h,\cdot)=u},
\]
each summand a product of a map of side $1$ and a map of side $0$; with Lemma~\ref{mb:lem:fac}(b)--(d) for the indicator factors, $F$ has length $\le2^{xw}\le2^{xw-d_h(0)w+2w}$.
\end{proof}

\paragraph{The cut of an exchange}
\begin{definition}[Division of an exchange]\label{mb:def:ex}
Let $D\ge1$, $i,x,x',w,s\in\N$ and $p$ a parameter tuple. Put $\Pi=\{e_S,e_Z\}\sqcup[2x+1]$ and $\Lambda_{\rm ex}=\Pi\sqcup(\Pi\times[w])\sqcup(\{0,1\}\times\Xi_{x'})$, with elements $(a,\theta,Y)$, $Y(\epsilon,\cdot)\in\F^{\Xi_{x'}}$ ($\epsilon=0$: input, $\epsilon=1$: output). Then $\mathrm{Div}^{\rm ex}_{D,i}(p;x,x',w,s)$ means: there are $A_0,A_1:\F^{\Lambda_{\rm ex}}\to\mathcal R$ such that
\begin{itemize}
\item[(a)] $A_0,A_1$ are $(D,i,s)$-bounded;
\item[(b)] if $A_b(a,\theta,Y)\ne0$, then $\theta(\pi,\cdot)=0$ whenever $a(\pi)=0$, and $\phi(a)\le1$;
\item[(c)] for every $y:\{0,1\}\times\{0,1\}\times\Xi_{x'}\to\F$, with $y_b=y(b,\cdot,\cdot)$ (the owner $b$), the map
\[
 t\longmapsto\sum_{a\models t}\ \sum_\theta\ \prod_{b\in\{0,1\}}A_b(a,\theta,y_b)
\]
 is a representation of $[y(b,0,\cdot)=y(1-b,1,\cdot)\text{ for }b=0,1]$ at $i$ with parameters $p$;
\item[(d)] for every $a\in\F^\Pi$, the map $y\mapsto\sum_\theta\prod_bA_b(a,\theta,y_b)$ has length $\le2^{2x'w+4w-|a|w+(2x+2)w\phi(a)}$ across the sides $(b,\epsilon,q)\mapsto\epsilon$ (inputs on side $0$, outputs on side $1$).
\end{itemize}
\end{definition}

This is \cite[(442)]{abcQ} with $d=x'$, $X=x$.

\begin{proposition}[Second division]\label{mb:prop:second}
Let $D\ge1$, $i,x,x',w,s\in\N$ and $p$ a parameter tuple with $x'\le x$ and $w\le s$. If $\mathrm{Cyc}_{D,i}(p;x',w,s)$ holds, then $\mathrm{Div}^{\rm ex}_{D,i}(p;x,x',w,1000(x+2)^2(s+1))$ holds.
\end{proposition}
\begin{proof}
Let $P_{c,v},\widehat P_c,G_S,G_Z$ be as in Lemma~\ref{mb:lem:struct} for $x'$, and $M=[x'+1]\sqcup\{S,Z\}$. For $X$ as below put $X(y)=(y(0,0,\cdot),y(1,0,\cdot),y(1,1,\cdot),y(0,1,\cdot))$; then $[X_0=X_2\text{ and }X_1=X_3]=[y(b,0,\cdot)=y(1-b,1,\cdot)\ (b=0,1)]$.

\emph{Codes.} As $1+2c\le2x'+1\le2x+1$ for $c\le x'$, there are injections $e_c:\{\bullet\}\sqcup(\{0,1\}\times[c])\to[2x+1]$ and $e_\ast:\{0,1\}\times[x']\to[2x+1]$. Let $a_c\in\F^\Pi$ have no error digit and the ordinary digits $e_c(\cdot)$, and $a_\varsigma$ $(\varsigma\in\{S,Z\})$ the error digit $e_\varsigma$ and the ordinary digits $e_\ast(\cdot)$. Then
\[
 a_c\models U,\quad a_\varsigma\models\varsigma,\quad|a_c|=2c+1,\quad\phi(a_c)=0,\quad|a_\varsigma|=2x'+1,\quad\phi(a_\varsigma)=1,
\]
and the $a_n$ $(n\in M)$ are pairwise distinct (by $\phi$, the error digit, and $|a_c|$). For $n\in M$, a $\theta$ adapted to $a_n$ is determined by $z=\theta(e_n(\cdot),\cdot)$ ($e_\varsigma=e_\ast$), and every $z$ occurs.

\emph{Owner maps.} For $c\in[x'+1]$ and $z=(\theta',f'_0,f'_1)\in\F^{[w]}\times(\F^{[c]\times[w]})^2$, $Y\in\F^{\{0,1\}\times\Xi_{x'}}$ put
\begin{gather*}
 B_{c,0}(z,Y)=\sum_tP_{c,0}(\theta',Y(0),f'_0,t)\,P_{c,3}(\theta',Y(1),f'_1,t),\\
 B_{c,1}(z,Y)=\sum_tP_{c,1}(\theta',Y(0),f'_0,t)\,P_{c,2}(\theta',Y(1),f'_1,t),
\end{gather*}
$t\in\F^{[x'+1-c]\times[w]}$; for $\varsigma\in\{S,Z\}$ and $z\in\F^{\{0,1\}\times\Xi_{x'}}$ put $B_{\varsigma,1}(z,Y)=[z=Y]$ and $B_{\varsigma,0}(z,Y)=G_\varsigma(Y(0),z(0),z(1),Y(1))$. By~\eqref{mb:eq:hat},
\begin{equation}\label{mb:eq:exsum}
 \sum_z\prod_bB_{c,b}(z,y_b)=\widehat P_c(X(y)),\qquad\sum_z\prod_bB_{\varsigma,b}(z,y_b)=G_\varsigma(X(y)).
\end{equation}
Define
\[
 A_b(a,\theta,Y)=[\theta\text{ adapted to }a]\sum_{n\in M}[a=a_n]\,B_{n,b}\bigl(\theta(e_n(\cdot),\cdot),Y\bigr).
\]
\emph{(a)} By Lemma~\ref{mb:lem:struct}(i) and Lemma~\ref{mb:lem:bdd}, with $w\le s$: $B_{c,b}$ is $(D,i,(x'+1)w+2s)$-bounded, $B_{\varsigma,1}$ is $(D,i,2x'w)$-bounded, $B_{\varsigma,0}$ is $(D,i,s)$-bounded; all are $(D,i,(2x+3)s)$-bounded. The adaptation indicator has $|\Pi|w=(2x+3)w$ ternary factors. Lemma~\ref{mb:lem:bdd}(g) with $k=x'+3\le x+3$, $|\Pi|=2x+3$, and (c) give the size
\[
 (2x+3)s+(x+4)^2+6(x+3)(2x+3)(s+1)\le(2+4+18)(x+2)^2(s+1)\le1000(x+2)^2(s+1).
\]
\emph{(b)} If $A_b(a,\theta,Y)\ne0$, then $\theta$ is adapted to $a$ and $a=a_n$, so $\phi(a)\le1$.

\emph{(c)} Only $a\in\{a_n\}$ contribute, and by the bijection $\theta\leftrightarrow z$ and~\eqref{mb:eq:exsum}, $\sum_\theta\prod_bA_b(a_c,\theta,y_b)=\widehat P_c(X(y))$ and $\sum_\theta\prod_bA_b(a_\varsigma,\theta,y_b)=G_\varsigma(X(y))$. So the map of~(c) is $(\sum_c\widehat P_c,G_S,G_Z)(X(y))$; Lemma~\ref{mb:lem:struct}(ii).

\emph{(d)} If $a$ is no code, the map is $0$. For $a=a_c$ it is $\widehat P_c(X(y))$, with $X_0,X_1$ inputs and $X_2,X_3$ outputs:
\[
 \widehat P_c(X)=\sum_{\theta,t_0,t_1}\Bigl[\sum_{f_0}P_{c,0}(\theta,X_0,f_0,t_0)P_{c,1}(\theta,X_1,f_0,t_1)\Bigr]\Bigl[\sum_{f_1}P_{c,2}(\theta,X_2,f_1,t_1)P_{c,3}(\theta,X_3,f_1,t_0)\Bigr];
\]
by Lemma~\ref{mb:lem:fac}(b)--(d) its length is $\le2^{w+2(x'+1-c)w}=2^{2x'w+4w-|a_c|w}$. For $a=a_\varsigma$ it is
\[
 G_\varsigma(X(y))=\sum_{u}[(X_0,X_1)=u]\,G_\varsigma(u,X_2,X_3)
\]
over $u\in(\F^{\Xi_{x'}})^2$: length $\le2^{2x'w}\le2^{2x'w+4w-(2x'+1)w+(2x+2)w}$.
\end{proof}

\paragraph{Size classes of groups}
In this paragraph, we pack groups of records with few active records into fewer groups. The groups are sorted into classes by their number of active records (Definition~\ref{mb:def:class}); the groups of one class are routed into few groups of a common length (Proposition~\ref{mb:inp:class}), and the lists of one class are concatenated with distinguishing name digits (Lemma~\ref{mb:lem:concat}).

For an array $x$ over $G_T$ with $Q\times J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)$ digits per site (Definition~\ref{od:def:records}) let $\mathrm{act}(x)\in\F^{G_T\times Q\times J}$, $\mathrm{act}(x)(g,q,j)=x(g)_{q,j,\mathrm{act}}$, and $n_{g,q}(x)=|\{j:x(g)_{q,j,\mathrm{act}}=1\}|$.

\begin{definition}[Classes]\label{mb:def:class}
For $a,r,n\in\N$ put $c_0(a)=0$, $c_{r+1}(a)=2^ra+1$, and $\mathrm{Cl}_{a,r}(n):\Leftrightarrow c_r(a)\le n<c_{r+1}(a)$.
\end{definition}

\begin{lemma}\label{mb:lem:class}
Let $a,j,n\in\N$ with $n\le2^ja$. (a) There is $r\in[j+1]$ with $\mathrm{Cl}_{a,r}(n)$. (b) For $\mu\in\{0,1\}$,
\[
 \prod_{r\in[j+1]}\bigl([\mathrm{Cl}_{a,r}(n)]\mu+1-[\mathrm{Cl}_{a,r}(n)]\bigr)=\mu.
\]
 (c) If $\mathrm{Cl}_{a,r}(n)$, then $n\le2^ra$; if moreover $r\ge1$, then $n>2^{r-1}a$.
\end{lemma}
\begin{proof}
(a) $n<c_{j+1}(a)$; let $r\le j$ be least with $n<c_{r+1}(a)$. If $r=0$, $c_0(a)=0\le n$; if $r\ge1$, $n\ge c_r(a)$ by minimality. (b) If $\mu=1$ all factors are $1$; if $\mu=0$ the factor at $r$ from (a) is $0$. (c) $n<2^ra+1$ and, for $r\ge1$, $n\ge2^{r-1}a+1$.
\end{proof}

For a binary array $S$ on a finite set $A$ we identify $S$ with its support. Thus
\[
 |S|=\#\{a\in A:S(a)=1\}=\mathrm{wt}(S).
\]

\begin{proposition}[Routing of one class]\label{mb:inp:class}
There is $c_\ast\in\N$ with the following property. Let $T,W,a,j,k,r\in\N$ and $Q,J,\tau,\kappa$ finite sets with
\[
 |Q|\le W,\quad|J|\le2^ja,\quad1\le a\le2^k,\quad r\le j,\quad2^{\lfloor T/2\rfloor+1+j}\le W\le2^T,\quad T\le a(|\tau|+|\kappa|+1).
\]
Then there are finite sets $Q_1,J_1$, a condition $\mathsf P$ on $\F^{G_T\times Q\times J}$ and a map $\mathcal Z$ from arrays over $G_T$ with $Q\times J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)$ digits to arrays over $G_T$ with $Q_1\times J_1\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)$ digits such that
\begin{itemize}
\item[(i)] $2^r|Q_1|\le c_\ast(j+1)^3W$ and $|J_1|\le c_\ast(j+1)2^ra$;
\item[(ii)] $\mathsf P(S)$ holds for every $S$ with $|S|\le aW2^T$;
\item[(iii)] for every $x$ with $\mathsf P(\mathrm{act}(x))$,
\[
 \mathsf{Loc}_{Q_1,J_1,\tau,\kappa}(\mathcal Z(x))=\prod_{g\in G_T}\prod_{q\in Q}\Bigl([\mathrm{Cl}_{a,r}(n_{g,q}(x))]\,\mathsf m_J\bigl(j'\mapsto x(g)_{q,j'}\bigr)+1-[\mathrm{Cl}_{a,r}(n_{g,q}(x))]\Bigr);
\]
\item[(iv)] $x\sqcup y\mapsto[\mathsf P(\mathrm{act}(x))\text{ and }y=\mathcal Z(x)]$ is a translated formula of size $\le c_\ast(j+1)^52^jWa(|\tau|+|\kappa|+k+1)$ over $\mathcal V_\emptyset$.
\end{itemize}
\end{proposition}

Proposition~\ref{mb:inp:class} is proved in \S\ref{m3:par:class}: the active records of each group of class $r$ are placed injectively in $O((j+1)2^ra)$ records by successive separation, and the groups of class $r$, at most $2W2^T/2^r$ of them when $|\mathrm{act}(x)|\le aW2^T$ (Lemma~\ref{mb:lem:class}(c)), are spread over the sites by two translations along complementary subgroups of $G_T$ and placed injectively in $O((j+1)^3W/2^r)$ groups per site.

In \cite{abcQ} this is the paragraph ``Compressing active groups'' of \S42.5 together with the compaction within a group of the paragraph ``Separating by the number of active records''.

\begin{lemma}[Concatenation]\label{mb:lem:concat}
Let $Q,J,\tau,\kappa$ be finite, $r\le j$ and $N\in\N$ with $2^{j-r}|J|\le N$. There are $m\in\N$ with $2^jm\le2^r|Q|+2^j$ and, for each $(b,j',\delta)\in[m]\times[N]\times(\{\mathrm{act},\mathrm{side}\}\sqcup[j]\sqcup\tau\sqcup\kappa)$, either a constant in $\F$ or an element of $Q\times J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)$, defining $\rho:\F^{Q\times J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)}\to\F^{[m]\times[N]\times(\{\mathrm{act},\mathrm{side}\}\sqcup[j]\sqcup\tau\sqcup\kappa)}$ (each coordinate the constant or the digit read), such that for all $z$
\[
 \prod_{b\in[m]}\mathsf m_{[N]}\bigl(\rho(z)_{b,\cdot}\bigr)=\prod_{q\in Q}\mathsf m_J(z_{q,\cdot}).
\]
\end{lemma}
\begin{proof}
Put $\ell=j-r$ and $m=\lfloor|Q|/2^\ell\rfloor+1$. Since $|Q|<m2^\ell$ and $2^\ell|J|\le N$ there are injections $e=(e_1,e_2):Q\to[m]\times[2^\ell]$ and $e':[2^\ell]\times J\to[N]$; and $2^jm=2^r2^\ell m\le2^r|Q|+2^j$. Let $\mathrm{tg}(q)\in\F^{[j]}$ be the binary digits of $e_2(q)<2^\ell\le2^j$. The map $E(q,j_0)=(e_1(q),e'(e_2(q),j_0))$ is injective.

Put, for $(b,j')=E(q,j_0)$: the flags, the name digits of $\tau$ and the word digits of $(b,j')$ are those of $(q,j_0)$, and the name digits of $[j]$ are the constants $\mathrm{tg}(q)$; for $(b,j')$ outside the image of $E$ all digits are the constant $0$.

Fix $b$ and $z$. The records of group $b$ outside the image of $E$ are inactive. Two records $E(q,j_0)$, $E(q',j'_0)$ of group $b$ have equal names only if $\mathrm{tg}(q)=\mathrm{tg}(q')$, hence $e_2(q)=e_2(q')$, $e(q)=e(q')$ and $q=q'$; then they are mates if and only if $(q,j_0),(q,j'_0)$ are mates in $z_{q,\cdot}$, with the same sides and words.

So the mate relation on the active records of group $b$ is the disjoint union of those of the groups $z_{q,\cdot}$ with $e_1(q)=b$, and both conditions in the definition of $\mathsf m$ (Definition~\ref{od:def:records}) decompose: $\mathsf m_{[N]}(\rho(z)_{b,\cdot})=\prod_{q:e_1(q)=b}\mathsf m_J(z_{q,\cdot})$. Take the product over $b$.
\end{proof}

\begin{lemma}\label{mb:lem:subst}
Let $T,s,a\in\N$, $\iota,\kappa,A$ finite with $|A|\le a$, $f$ on arrays with $\iota$ digits, $g$ on arrays with $\kappa$ digits, $\mathsf P$ a condition on arrays with $\iota$ digits, $\mathcal U$ a map to arrays with $A$ digits, and $\varrho:\F^{\iota\sqcup A}\to\F^\kappa$ with unary coordinates.

If $x\sqcup u\mapsto[\mathsf P(x)\text{ and }u=\mathcal U(x)]$ is a translated formula of size $\le s$ over $\mathcal V_\emptyset$ and $f(x)=g\bigl(g'\mapsto\varrho((x\sqcup\mathcal U(x))(g'))\bigr)$ whenever $\mathsf P(x)$, then $x\mapsto[\mathsf P(x)]f(x)\hookrightarrow_{s,0,a}g$.
\end{lemma}
\begin{proof}
With $L(x\sqcup u)=[\mathsf P(x)\text{ and }u=\mathcal U(x)]$ (sign valued, translated size $s$ with $0$ parameters), $\sum_uL(x\sqcup u)\,g(\varrho\circ(x\sqcup u))=[\mathsf P(x)]\,g(\varrho\circ(x\sqcup\mathcal U(x)))=[\mathsf P(x)]f(x)$. Definition~\ref{od:def:subst}.
\end{proof}

\begin{proposition}[Packing]\label{mb:prop:pack}
There is $c\in\N$ with the following property. Let $T,W,a,j,k\in\N$ and $Q,J,\tau,\kappa$ finite with
\[
 |Q|\le W,\quad|J|\le2^ja,\quad a\le2^k,\quad2^{\lfloor T/2\rfloor+1+j}\le W\le2^T,\quad2j\le T,\quad T\le a(|\tau|+|\kappa|+1).
\]
Then there are finite $Q',J'$ and a condition $\mathsf P$ on $\F^{G_T\times Q\times J}$ with $|J'|\le c(j+1)2^ja$, $2^j|Q'|\le c(j+1)^4W$, $\mathsf P(S)$ for all $|S|\le aW2^T$, and
\[
 x\mapsto[\mathsf P(\mathrm{act}(x))]\,\mathsf{Loc}_{Q,J,\tau,\kappa}(x)\ \hookrightarrow_{s,0,a'}\ \mathsf{Loc}_{Q',J',[j]\sqcup\tau,\kappa},
\]
where $s=c\,8^jWa(|\tau|+|\kappa|+k+1)$ and $a'=c\,8^jWa(|\tau|+|\kappa|+1)$.
\end{proposition}
\begin{proof}
Let $c_\ast$ be as in Proposition~\ref{mb:inp:class} and $c=128(c_\ast+1)^2$. Write $\Delta=\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa$.

\emph{Empty case.} If $Q=\emptyset$ or $J=\emptyset$, then $\mathsf{Loc}_{Q,J,\tau,\kappa}\equiv1$. Take $Q'=J'=\emptyset$, $\mathsf P$ true, $A=\emptyset$, $L\equiv1$ (no factors) and $\varrho$ the empty map; $\mathsf{Loc}_{\emptyset,\emptyset,\dots}\equiv1$.

\emph{Classes.} Let $Q,J\neq\emptyset$. From $2^{\lfloor T/2\rfloor+1+j}\le2^T$, $T\ge1$, hence $a\ge1$, and $2^j\le W$. For $r\in[j+1]$ Proposition~\ref{mb:inp:class} gives $Q_r,J_r,\mathsf P_r,\mathcal Z_r$. Put $N=c_\ast(j+1)2^ja$; then $2^{j-r}|J_r|\le N$, and Lemma~\ref{mb:lem:concat} for $(Q_r,J_r)$ gives $m_r$ and $\rho_r$. Put
\[
 Q'=\bigsqcup_{r\in[j+1]}[m_r],\quad J'=[N],\quad\mathsf P=\bigwedge_r\mathsf P_r,\quad A=\bigsqcup_rQ_r\times J_r\times\Delta,\quad\mathcal U(x)=(\mathcal Z_r(x))_r,
\]
and let $\varrho(x\sqcup u)$ at the digit $((r,b),j',\delta)$ be the coordinate $\rho_r(\cdot)_{b,j',\delta}$ applied to $u_r$ (a constant or a digit of $u_r$); $\varrho$ has unary coordinates as $Q\times J\times\Delta\ne\emptyset$.

\emph{Bounds.} $|J'|=N\le c(j+1)2^ja$. $2^j|Q'|=\sum_r2^jm_r\le\sum_r(2^r|Q_r|+2^j)\le(j+1)(c_\ast(j+1)^3W+W)\le c(j+1)^4W$. $|S|\le aW2^T$ gives every $\mathsf P_r(S)$. With $|Q_r|\le c_\ast(j+1)^3W$, $|J_r|\le c_\ast(j+1)2^ja$, $|\Delta|\le2(|\tau|+|\kappa|+1)$ and $(j+1)^62^j\le64\cdot8^j$ (from $(j+1)^3\le8\cdot2^j$):
\[
 |A|\le2c_\ast^2(j+1)^52^jWa(|\tau|+|\kappa|+1)\le a' .
\]
\emph{Size.} $[\mathsf P(\mathrm{act}(x))\text{ and }u=\mathcal U(x)]=\prod_r[\mathsf P_r(\mathrm{act}(x))\text{ and }u_r=\mathcal Z_r(x)]$; by Proposition~\ref{mb:inp:class}(iv) and Lemma~\ref{bx:lem:calc}(b),(c) it is a translated formula over $\mathcal V_\emptyset$ of size $\le(j+1)c_\ast(j+1)^52^jWa(|\tau|+|\kappa|+k+1)\le64c_\ast8^jWa(\cdots)\le s$.

\emph{Identity.} Let $\mathsf P(\mathrm{act}(x))$ and $y=\varrho\circ(x\sqcup\mathcal U(x))$. By Lemma~\ref{mb:lem:concat} at each site and each $r$, Proposition~\ref{mb:inp:class}(iii), and Lemma~\ref{mb:lem:class}(b) with $n_{g,q}(x)\le|J|\le2^ja$,
\begin{align*}
 \mathsf{Loc}_{Q',J',[j]\sqcup\tau,\kappa}(y)&=\prod_r\mathsf{Loc}_{Q_r,J_r,\tau,\kappa}(\mathcal Z_r(x))\\
 &=\prod_{g,q}\prod_r\bigl([\mathrm{Cl}_{a,r}(n_{g,q})]\,\mathsf m_J(x(g)_{q,\cdot})+1-[\mathrm{Cl}_{a,r}(n_{g,q})]\bigr)=\mathsf{Loc}_{Q,J,\tau,\kappa}(x).
\end{align*}
Lemma~\ref{mb:lem:subst} gives the substitution with $(s,0,|A|)$, and $|A|\le a'$.
\end{proof}

\begin{theorem}[Sparse groups]\label{mb:thm:sparse}
There is $l\ge1$ with the following property. Fix $\mathcal V$, a truncation datum $\mathfrak F$ and $T$ (Definition~\ref{od:def:box}). Let $h,i,W,W',N,j,k,\tau,\tau',w\in\N$, $p$ a box tuple and $Q,J$ finite with
\begin{gather*}
 |Q|\le W,\quad|J|\le2^j64N,\quad N\le2^k,\quad2^{\lfloor T/2\rfloor+1+j}\le W\le2^T,\quad2j\le T,\quad T\le Nw,\\
 \tau+1\le w,\quad k+6\le w,\quad j+\tau\le\tau',\quad64l^2(j+1)^5W\le l(j+1)2^j64W',
\end{gather*}
and $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W',l(j+1)2^j64N,\tau',w)$. Then there is a condition $\mathsf P$ on $\F^{G_T\times Q\times J}$ with $\mathsf P(S)$ for all $|S|\le64NW2^T$ and, with $M=l\,8^j64WN$,
\[
 \mathrm{Box}_{h,i}\bigl(p+(0,\,2wM,\,3wM+2wM,\,0,\,0),\ x\mapsto[\mathsf P(\mathrm{act}(x))]\,\mathsf{Loc}_{Q,J,[\tau],[w]}(x)\bigr).
\]
\end{theorem}
\begin{proof}
Let $c$ be as in Proposition~\ref{mb:prop:pack} and $l=c+1$. Apply Proposition~\ref{mb:prop:pack} with $(T,W,64N,j,k+6,Q,J,[\tau],[w])$: $|J|\le2^j64N$, $64N\le2^{k+6}$, $T\le Nw\le64N(\tau+w+1)$. It gives $Q',J',\mathsf P$ with $\mathsf P(S)$ for $|S|\le64NW2^T$, $|J'|\le c(j+1)2^j64N\le l(j+1)2^j64N$,
\[
 2^j|Q'|\le c(j+1)^4W\le l(j+1)^4W,
\]
and the substitution with
\[
 s=c8^jW64N(\tau+w+k+7)\le3wM,\qquad a'=c8^jW64N(\tau+w+1)\le2wM,
\]
as $\tau+w+k+7\le3w$ and $\tau+w+1\le2w$. Further $64l(j+1)2^j|Q'|\le64l^2(j+1)^5W\le l(j+1)2^j64W'$, so $|Q'|\le W'$; and $|[j]\sqcup[\tau]|=j+\tau\le\tau'$. The hypothesis gives $\mathrm{Box}_{h,i}(p,\mathsf{Loc}_{Q',J',[j]\sqcup[\tau],[w]})$, and Lemma~\ref{cs:lem:box}(b) with the substitution for $(3wM,0,2wM)$ (Definition~\ref{od:def:subst} is monotone in $s,a$) gives the claim.
\end{proof}

\paragraph{Routing of one class}\label{m3:par:class}
In this paragraph, we prove Proposition~\ref{mb:inp:class}. We use the site programs of Definition~\ref{b2:def:prog} over $G_T=\F^T$ with unit vectors $u_0,\dots,u_{T-1}$, their translated formulas (Lemma~\ref{b2:lem:gates}), the arithmetic of Lemma~\ref{b2:lem:arith}, the separating maps and the placement by successive separation (Lemmas~\ref{r3:lem:hash}, \ref{r3:lem:sep}), and the transfer $\nu_*v(p)=\sum_{j:\nu(j)=p}v(j)$ of \S\ref{lr:par:layout} for partial maps $\nu$; for partial maps $\nu,\nu'$ the sum over fibres gives $\nu'_*\nu_*=(\nu'\circ\nu)_*$.

The active records of each group of class $r$ are placed by successive separation (Step~1 below); the marked groups are placed at every site at one of $j+1$ scales into places carrying colors, translated by the elements of $G_T$ attached to the colors, twice (Lemma~\ref{m3:lem:spread}), and placed once more by successive separation. We write $\Delta=\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa$.

\begin{lemma}\label{m3:lem:push}
Let $J,J'$ be finite, $z:J\to\F^\Delta$ a record datum with words, $S=\{i:z_i(\mathrm{act})=1\}$, $\nu:S\to J'$ injective and $z'(p)_\delta=\nu_*(z(\cdot)_\delta)(p)$ $(p\in J',\delta\in\Delta)$. Then $\mathsf m_{J'}(z')=\mathsf m_J(z)$. If no record of $z'$ is active, $\mathsf m_{J'}(z')=1$.
\end{lemma}
\begin{proof}
$z'(\nu(i))=z(i)$ for $i\in S$ and $z'(p)=0$ for $p\notin\nu(S)$. So the active records of $z'$ are $\nu(S)$, and $\nu$ is a bijection from the active records of $z$ onto those of $z'$ preserving sides, names and words. $\mathrm{Mt}$ and the condition on the words of mates involve only active records, their sides, names and words (Definition~\ref{od:def:records}); hence $\mathsf m_{J'}(z')=\mathsf m_J(z)$. Without active records both conditions hold.
\end{proof}

\begin{lemma}\label{m3:lem:sepE}
In Lemma~\ref{r3:lem:sep}(b) the program extends by at most $6d(k+1)|J|+2d|J||K|+|J|+1$ gates, among them the gates $\mathsf Z_{(r,l),v}$ and a gate $\mathsf E$ with value $[A_{d(k+1)}=\emptyset]$ at every site.
\end{lemma}
\begin{proof}
The program of the proof of Lemma~\ref{r3:lem:sep}(b) contains the gates $\mathsf A^{d(k+1)}_j$ with value $[j\in A_{d(k+1)}]$ $(j\in J)$. For $J=\{j_1,\dots,j_m\}$, $m\ge1$, put $\mathsf E=\neg(\mathsf A^{d(k+1)}_{j_1}\vee\dots\vee\mathsf A^{d(k+1)}_{j_m})$ ($m$ gates); for $J=\emptyset$, $\mathsf E=\neg\mathbf0$.
\end{proof}

\begin{lemma}[Colored placement]\label{m3:lem:spread}
Let $Q'$ be finite and $j,t,k',\alpha\in\N$ with $\alpha\ge1$, $|Q'|\le2^j\alpha$, $2^t\le\alpha$, $2^j\alpha\le2^{k'}$. Put $\Pi_l=\{l\}\times[j-l+4]\times[2^{l+8}\alpha]$ $(l\in[j+1])$ and $\Pi=\bigsqcup_l\Pi_l$. Then $|\Pi|\le2^{11}(j+1)2^j\alpha$, and there are $\mathrm{col}:\Pi\to[2^t]$ and, for every $S\subseteq Q'$, an injective map $\nu_S:S\to\Pi$ such that:
\begin{itemize}
\item[(a)] $2^t\,|\{q\in S:\mathrm{col}(\nu_S(q))=e\}|\le2^{11}(j+1)(2|S|+\alpha)$ for every $e\in[2^t]$;
\item[(b)] a site program over $G_T$ with references $f_q$, $\theta_{q,v}$ $(q\in Q'$, $v\in K$, $K$ finite$)$ extends by at most
\[
 (j+1)\bigl(24(j+1)(k'+1)+8(j+1)|K|+1\bigr)|Q'|+4(j+1)+|\Pi||K|
\]
gates, among them gates $\mathsf V_{p,v}$ $(p\in\Pi,v\in K)$ with value $(\nu_S)_*(y(\cdot,v))(p)$ at every site, where $S=\{q:f_q=1\}$ and $y$ is the value of $\theta$ there.
\end{itemize}
\end{lemma}
\begin{proof}
$|\Pi|=\sum_{l\le j}(j-l+4)2^{l+8}\alpha\le(j+4)2^8\alpha(2^{j+1}-1)<2^9(j+4)2^j\alpha\le2^{11}(j+1)2^j\alpha$. Let $l\in[j+1]$. Then $|Q'|\le2^{j-l}(2^l\alpha)$, $2^l\alpha\ge1$ and $2^l\alpha\le2^{k'}$; Lemma~\ref{r3:lem:hash} for $(Q',2^l\alpha,j-l)$ gives $d_l=j-l+4$ maps $Q'\to[2^{l+8}\alpha]$, and Lemma~\ref{r3:lem:sep} with $k'$ gives sets $A^{(l)}_t(S)$ and an injective map $\nu^{(l)}_S:S\smallsetminus A^{(l)}_{d_l(k'+1)}(S)\to[d_l]\times[2^{l+8}\alpha]\cong\Pi_l$.

Put $E_l(S)=[A^{(l)}_{d_l(k'+1)}(S)=\emptyset]$. As $|S|\le2^j\alpha$, $E_j(S)=1$ (Lemma~\ref{r3:lem:sep}(a)); let $l(S)$ be the least $l$ with $E_l(S)=1$ and $\nu_S=\nu^{(l(S))}_S$, defined and injective on $S$. Enumerate $\Pi_l=\{p_{l,0},p_{l,1},\dots\}$ and put $\mathrm{col}(p_{l,i})=i\bmod2^t$; then $2^t|\mathrm{col}^{-1}(e)\cap\Pi_l|\le|\Pi_l|+2^t$.

(a) Let $l=l(S)$. As $\nu_S(S)\subseteq\Pi_l$ and $2^t\le\alpha$,
\[
 2^t|\{q\in S:\mathrm{col}(\nu_S(q))=e\}|\le|\Pi_l|+\alpha=(j-l+4)2^{l+8}\alpha+\alpha .
\]
If $l\ge1$, then $E_{l-1}(S)=0$, so $|S|>2^{l-1}\alpha$ by Lemma~\ref{r3:lem:sep}(a), i.e.\ $2^l\alpha<2|S|$; if $l=0$, $2^l\alpha=\alpha$. Hence the right side is $\le2^8(j+4)(2|S|+\alpha)+\alpha\le(2^{10}(j+1)+1)(2|S|+\alpha)\le2^{11}(j+1)(2|S|+\alpha)$.

(b) For each $l$, Lemma~\ref{m3:lem:sepE} with $(Q',2^l\alpha,j-l,k')$, $f$, $\theta$ gives gates $\mathsf Z^{(l)}_{p,v}$ $(p\in\Pi_l)$ and $\mathsf E_l$ with values $(\nu^{(l)}_S)_*(y(\cdot,v))(p)$ and $E_l(S)$, in at most $6d_l(k'+1)|Q'|+2d_l|Q'||K|+|Q'|+1$ gates.

With $\mathsf O_{-1}=\mathbf0$ put $\neg\mathsf O_{l-1}$, $\mathsf S_l=\mathsf E_l\wedge\neg\mathsf O_{l-1}$, $\mathsf O_l=\mathsf O_{l-1}\vee\mathsf E_l$ $(3$ gates$)$, so $\mathsf S_l=[l=l(S)]$, and $\mathsf V_{p,v}=\mathsf S_l\wedge\mathsf Z^{(l)}_{p,v}$ $(p\in\Pi_l$; $|\Pi||K|$ gates in all$)$.

For $l=l(S)$, $\mathsf V_{p,v}=(\nu_S)_*(y(\cdot,v))(p)$; for $l\ne l(S)$, $\mathsf V_{p,v}=0=(\nu_S)_*(y(\cdot,v))(p)$ as $\nu_S(S)\cap\Pi_l=\emptyset$. With $d_l\le4(j+1)$ the number of gates is as stated.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mb:inp:class}]
Let
\[
 c_\ast=2^{50},\qquad \Lambda=|\tau|+|\kappa|+k+1,\qquad U=(j+1)^52^jWa\Lambda.
\]
From the hypotheses,
\begin{equation}\label{m3:eq:num}
 |\Delta|\le2\Lambda,\quad k+1\le\Lambda,\quad T+1\le2a\Lambda,\quad j+1\le2^j,\quad2^j\le W,\quad2^{\lfloor T/2\rfloor+1}\le W/2^j .
\end{equation}
Put
\[
 \begin{gathered}
 a_0=\lfloor W/2^j\rfloor+1,\qquad a_1=2^{11}(j+1)a_0,\qquad a'=\lfloor W/2^r\rfloor+1,\\
 a_3=2^{26}(j+1)^2a',\qquad T_1=\lfloor T/2\rfloor,\qquad T_2=T-T_1.
 \end{gathered}
\]
Then
\[
 W<2^ja_0\le2W,\qquad W<2^ra'\le2W,\qquad a_0\le a',\qquad2^{T_1}\le2^{T_2}\le2^{\lfloor T/2\rfloor+1}<a_0\le a_1 .
\]
For $e\in[2^{T_1}]$, $e'\in[2^{T_2}]$ with binary digits $e_\tau,e'_\tau$ put $\iota_1(e)=\sum_{\tau<T_1}e_\tau u_\tau$, $\iota_2(e')=\sum_{\tau<T_2}e'_\tau u_{T_1+\tau}$; $(e,e')\mapsto\iota_1(e)+\iota_2(e')$ is a bijection $[2^{T_1}]\times[2^{T_2}]\to G_T$.

\emph{Step 1: placement within a group.} Since $|J|\le2^{j-r}(2^ra)$ and $2^ra\le2^{k+r}$, Lemmas~\ref{r3:lem:hash} and~\ref{r3:lem:sep} for $(J,2^ra,j-r,k+r)$ give $J_1=[j-r+4]\times[2^{r+8}a]$, $|J_1|\le2^{10}(j+1)2^ra$, and for a group $z:J\to\F^\Delta$ with active set $S(z)$ the placement $\nu^A_z$ on $S(z)\smallsetminus A_{(j-r+4)(k+r+1)}(S(z))$.

Put $Y(z)(p)_\delta=(\nu^A_z)_*(z(\cdot)_\delta)(p)$ $(p\in J_1,\delta\in\Delta)$. If $\mathrm{Cl}_{a,r}(|S(z)|)$, then $|S(z)|\le2^ra$ (Lemma~\ref{mb:lem:class}(c)), so $\nu^A_z$ is defined and injective on $S(z)$ (Lemma~\ref{r3:lem:sep}(a)) and by Lemma~\ref{m3:lem:push}
\begin{equation}\label{m3:eq:Y}
 \mathrm{Cl}_{a,r}(|S(z)|)\ \Longrightarrow\ \mathsf m_{J_1}(Y(z))=\mathsf m_J(z).
\end{equation}

\emph{Step 2: three placements of marked groups.} Lemma~\ref{m3:lem:spread} applies to $(Q,j,T_1,T+1,a_0)$, as $|Q|\le W<2^ja_0$ and $2^ja_0\le2W\le2^{T+1}$; it gives $\Pi^1$, $\mathrm{col}_1$, $\nu^1_S$. It applies to $(\Pi^1,j,T_2,T+j+12,a_1)$, as $|\Pi^1|\le2^{11}(j+1)2^ja_0=2^ja_1$ and $2^ja_1\le2^{11}2^j\cdot2W\le2^{T+j+12}$; it gives $\Pi^2$, $\mathrm{col}_2$, $\nu^2_S$.

Further $|\Pi^2|\le2^{11}(j+1)2^ja_1\le2^{23}(j+1)^2W<2^ra_3$ and $a_3\le2^{26}2^{2j}\cdot2W\le2^{k_3}$ with $k_3=T+2j+27$; Lemmas~\ref{r3:lem:hash} and~\ref{r3:lem:sep} for $(\Pi^2,a_3,r,k_3)$ give $Q_1=[r+4]\times[2^8a_3]$ and placements $\nu^3_S$ on $S\smallsetminus A^3(S)$, $A^3(S)=A_{(r+4)(k_3+1)}(S)$ $(S\subseteq\Pi^2)$. By \eqref{m3:eq:num}, $2^r|Q_1|=2^{34}(r+4)(j+1)^22^ra'\le2^{37}(j+1)^3W$, which with $|J_1|\le2^{10}(j+1)2^ra$ is~(i).

For $S\in\F^{G_T\times Q\times J}$ let $n_{g,q}=|\{i:S(g,q,i)=1\}|$, $M_0(g)=\{q:\mathrm{Cl}_{a,r}(n_{g,q})\}$ and
\[
 \mu_1(g,q)=\bigl(g+\iota_1(\mathrm{col}_1(p)),p\bigr),\quad p=\nu^1_{M_0(g)}(q)\qquad(q\in M_0(g)),
\]
$M_1(h)=\{p:(h,p)\in\mu_1(M_0)\}$, where $M_0=\{(g,q):q\in M_0(g)\}$; likewise $\mu_2(h,p)=(h+\iota_2(\mathrm{col}_2(p')),p')$, $p'=\nu^2_{M_1(h)}(p)$ $(p\in M_1(h))$, $M_2(h)=\{p':(h,p')\in\mu_2(M_1)\}$, and $\mu_3(h,p')=(h,\nu^3_{M_2(h)}(p'))$ for $p'\in M_2(h)\smallsetminus A^3(M_2(h))$.

Each $\mu_s$ is injective on its domain: equal images have equal second coordinates $p$, hence equal first coordinates $g$ (resp.\ $h$), and $\nu^s$ is injective. Let $\mathsf P(S)$ mean $A^3(M_2(h))=\emptyset$ for all $h\in G_T$.

\emph{Step 3: (ii).} Let $|S|\le aW2^T$, $n_s(h)=|M_s(h)|$ and $N=|M_0|$. If $r\ge1$, every $(g,q)\in M_0$ has $n_{g,q}>2^{r-1}a$ (Lemma~\ref{mb:lem:class}(c)), so $2^{r-1}aN\le|S|\le aW2^T$; if $r=0$, $N\le|Q|2^T$. Thus $2^rN\le2W2^T$. By injectivity of $\mu_1$ and of $\iota_1$, $n_1(h)=\sum_{e}|\{q\in M_0(h-\iota_1(e)):\mathrm{col}_1(\nu^1(q))=e\}|$, and Lemma~\ref{m3:lem:spread}(a) gives
\[
 \begin{gathered}
 2^{T_1}n_1(h)\le2^{11}(j+1)\sum_{e\in[2^{T_1}]}\bigl(2n_0(h-\iota_1(e))+a_0\bigr),\\
 2^{T_2}n_2(h)\le2^{11}(j+1)\sum_{e'\in[2^{T_2}]}\bigl(2n_1(h-\iota_2(e'))+a_1\bigr).
 \end{gathered}
\]
Since $\sum_{e'}\sum_en_0(h-\iota_2(e')-\iota_1(e))=N$, multiplying the second inequality by $2^{T_1}$ and inserting the first,
\[
 2^Tn_2(h)\le2^{11}(j+1)\bigl(2^{12}(j+1)(2N+2^Ta_0)+2^Ta_1\bigr).
\]
With $2N\le2^{T+2}W/2^r<2^{T+2}a'$, $a_0\le a'$ and $a_1\le2^{11}(j+1)a'$: $n_2(h)\le2^{22}(j+1)^2(10+1)a'\le a_3$. Lemma~\ref{r3:lem:sep}(a) gives $A^3(M_2(h))=\emptyset$ for all $h$, i.e.\ $\mathsf P(S)$.

\emph{Step 4: the program.} Let $w=j+k+2$; then $n_{g,q}\le|J|\le2^ja<2^w$ and $c_{r+1}(a)\le2^ja+1<2^w$. The following site program is on the digits $\iota=(Q\times J\times\Delta)\sqcup(Q_1\times J_1\times\Delta)$ of $x\sqcup y$.
\begin{itemize}
\item[(R0)] $\mathbf0,\mathbf1$.
\item[(R1)] For $q\in Q$ and $J=\{i_1,\dots,i_m\}$: $R^0_q$ the constant register of width $w$ and value $0$; $R^\mu_q$ the first $w$ digits of the register of value $R^{\mu-1}_q+e_\mu$ of Lemma~\ref{b2:lem:arith}(a), $e_\mu=((0,(q,i_\mu,\mathrm{act})),(0,\mathbf0),\dots,(0,\mathbf0))$; then by Lemma~\ref{b2:lem:arith}(b) with the constant registers of values $c_r(a),c_{r+1}(a)$ the gates $[c_r(a)\le R^m_q]$, $[R^m_q<c_{r+1}(a)]$ and their conjunction $\mathsf F_q$. As $n_{g,q}<2^w$,
\[
 R^m_q(g)=n_{g,q},\qquad \mathsf F_q(g)=[\mathrm{Cl}_{a,r}(n_{g,q})].
\]
Gates: $\le|Q|(5w|J|+12w+2)$.
\item[(R2)] For $q\in Q$: Lemma~\ref{r3:lem:sep}(b) with $(J,2^ra,j-r,k+r)$, $f_i=(0,(q,i,\mathrm{act}))$, $\theta_{i,\delta}=(0,(q,i,\delta))$, $K=\Delta$: gates $\mathsf Y_{q,(p,\delta)}$ with value $Y(x(g)_q)(p)_\delta$. Gates: $\le|Q|\bigl(6(j-r+4)(k+r+1)|J|+2(j-r+4)|J||\Delta|\bigr)$.
\item[(R3)] Lemma~\ref{m3:lem:spread}(b) for $(Q,j,T_1,T+1,a_0)$ with $K_1=\{\circ\}\sqcup(J_1\times\Delta)$, $f_q=\theta_{q,\circ}=(0,\mathsf F_q)$, $\theta_{q,(p,\delta)}=(0,\mathsf Y_{q,(p,\delta)})$: gates $\mathsf V^1_{p,v}$ $(p\in\Pi^1,v\in K_1)$.
\item[(R4)] Lemma~\ref{m3:lem:spread}(b) for $(\Pi^1,j,T_2,T+j+12,a_1)$ with $K_1$, $f_p=\theta_{p,\circ}=(-\iota_1(\mathrm{col}_1(p)),\mathsf V^1_{p,\circ})$, $\theta_{p,v}=(-\iota_1(\mathrm{col}_1(p)),\mathsf V^1_{p,v})$: gates $\mathsf V^2_{p',v}$ $(p'\in\Pi^2)$.
\item[(R5)] Lemma~\ref{m3:lem:sepE} for $(\Pi^2,a_3,r,k_3)$ with $K=J_1\times\Delta$, $f_{p'}=(-\iota_2(\mathrm{col}_2(p')),\mathsf V^2_{p',\circ})$, $\theta_{p',v}=(-\iota_2(\mathrm{col}_2(p')),\mathsf V^2_{p',v})$: gates $\mathsf Z_{o,v}$ $(o\in Q_1)$ and $\mathsf E$.
\end{itemize}
Put $\mathcal Z(x)(h)_{(o,p,\delta)}=\mathsf Z_{o,(p,\delta)}(h)$. For $v\in K_1$ let $Y_v(g,q)=[\mathrm{Cl}_{a,r}(n_{g,q}(x))]$ for $v=\circ$ and $Y_v(g,q)=Y(x(g)_q)(p)_\delta$ for $v=(p,\delta)$; let $M_s$, $\mu_s$ be those of $S=\mathrm{act}(x)$. By Lemma~\ref{m3:lem:spread}(b), $\mathsf V^1_{p,v}(g)=(\nu^1_{M_0(g)})_*(Y_v(g,\cdot))(p)$; the references of (R4) read it at $g=h-\iota_1(\mathrm{col}_1(p))$, which is $(\mu_1)_*(Y_v)(h,p)$.

For $v=\circ$ this is $[p\in M_1(h)]$, as $\mu_1$ is injective and $Y_\circ=1$ on $M_0$. So in (R4) the site $h$ has $S=\{p:\mathsf V^1_{p,\circ}(h-\iota_1(\mathrm{col}_1(p)))=1\}=M_1(h)$ and $y(p,v)=(\mu_1)_*(Y_v)(h,p)$, and Lemma~\ref{m3:lem:spread}(b) gives
\[
 \mathsf V^2_{p',v}(h)=(\nu^2_{M_1(h)})_*\bigl((\mu_1)_*(Y_v)(h,\cdot)\bigr)(p').
\]

The references of (R5) read it at $h_0=h-\iota_2(\mathrm{col}_2(p'))$. By the definition of $\mu_2$, $(h,p')\in\mu_2(M_1)$ if and only if $p'=\nu^2_{M_1(h_0)}(p)$ for some $p\in M_1(h_0)$, and then $\mu_2(h_0,p)=(h,p')$; hence, with $F=(\mu_1)_*(Y_v)$,
\[
 \mathsf V^2_{p',v}(h_0)=(\nu^2_{M_1(h_0)})_*\bigl(F(h_0,\cdot)\bigr)(p')=(\mu_2)_*(F)(h,p')=(\mu_2\mu_1)_*(Y_v)(h,p') .
\]
For $v=\circ$, $F=\mathbf 1_{\mu_1(M_0)}$, and this is $[(h,p')\in\mu_2(M_1)]=[p'\in M_2(h)]$, as $\mu_2$ is injective. By Lemmas~\ref{r3:lem:sep}(b), \ref{m3:lem:sepE}
\begin{equation}\label{m3:eq:out}
 \mathcal Z(x)(h)_{(o,v)}=(\mu_3\mu_2\mu_1)_*(Y_v)(h,o),\qquad\mathsf E(h)=\bigl[A^3(M_2(h))=\emptyset\bigr].
\end{equation}
In particular $\prod_h\mathsf E(h)=[\mathsf P(\mathrm{act}(x))]$.

\emph{Step 5: (iii).} Let $\mathsf P(\mathrm{act}(x))$. Then $\mu=\mu_3\mu_2\mu_1$ is defined and injective on $M_0$, and by \eqref{m3:eq:out} $\mathcal Z(x)(h)_o=Y(x(g)_q)$ if $(h,o)=\mu(g,q)$ with $(g,q)\in M_0$, and $\mathcal Z(x)(h)_o=0$ if $(h,o)\notin\mu(M_0)$. By Lemma~\ref{m3:lem:push} (no active records) and \eqref{m3:eq:Y},
\[
 \mathsf{Loc}_{Q_1,J_1,\tau,\kappa}(\mathcal Z(x))=\prod_{(g,q)\in M_0}\mathsf m_{J_1}\bigl(Y(x(g)_q)\bigr)=\prod_{(g,q)\in M_0}\mathsf m_J\bigl(j'\mapsto x(g)_{q,j'}\bigr),
\]
which is the right side of (iii).

\emph{Step 6: (iv).} Lemma~\ref{b2:lem:gates} over $\mathcal V_\emptyset$ with this program, no auxiliary digits, the factors $f(w_0,w_1,w_2)=[w_0=w_1]$ with the references $(0,(o,p,\delta))$, $(0,\mathsf Z_{o,(p,\delta)})$, $(0,\mathbf0)$ $((o,p,\delta)\in Q_1\times J_1\times\Delta)$ and one factor $[w_0=w_1]$ with the references $(0,\mathsf E)$, $(0,\mathbf1)$, $(0,\mathbf0)$, gives
\[
 \Theta(x\sqcup y)=\prod_{h}\mathsf E(h)\prod_{h,o,p,\delta}\bigl[y(h)_{(o,p,\delta)}=\mathcal Z(x)(h)_{(o,p,\delta)}\bigr]=\bigl[\mathsf P(\mathrm{act}(x))\text{ and }y=\mathcal Z(x)\bigr].
\]
\emph{Size.} We use \eqref{m3:eq:num}, $|J|\le2^ja$, $|Q|\le W$, $w\le2(j+1)\Lambda$, $d\le4(j+1)$ for the numbers $d$ of separating maps, and
\[
 |K_1|\le1+2^{11}(j+1)2^ra\Lambda\le2^{12}(j+1)2^ja\Lambda,\quad|\Pi^1|\le2^{12}(j+1)W,\quad|\Pi^2|\le2^{23}(j+1)^2W,
\]
$T+2\le4a\Lambda$, $T+j+13\le26(j+1)a\Lambda$, $k_3+1\le56(j+1)a\Lambda$, $k+r+1\le(j+1)\Lambda$. The numbers of gates in (R1)--(R5) are at most
\begin{gather*}
 W\bigl(10(j+1)\Lambda2^ja+26(j+1)\Lambda\bigr)\le2^6U,\qquad W\bigl(24(j+1)^2\Lambda2^ja+16(j+1)2^ja\Lambda\bigr)\le2^6U,\\
 (j+1)\bigl(96(j+1)a\Lambda+2^{15}(j+1)^22^ja\Lambda+1\bigr)W+4(j+1)+2^{24}(j+1)^22^jWa\Lambda\le2^{25}U,\\
 \begin{aligned}
 &(j+1)\bigl(624(j+1)^2a\Lambda+2^{15}(j+1)^22^ja\Lambda+1\bigr)2^{12}(j+1)W\\
 &\qquad+4(j+1)+2^{35}(j+1)^32^jWa\Lambda\le2^{36}U,
 \end{aligned}\\
 2^{23}(j+1)^2W\bigl(1344(j+1)^2a\Lambda+2^{14}(j+1)^22^ra\Lambda+1\bigr)+1\le2^{38}U,
\end{gather*}
and there are $|Q_1||J_1||\Delta|+1\le2^{37}(j+1)^3W2^{-r}\cdot2^{10}(j+1)2^ra\cdot2\Lambda+1\le2^{48}U+1$ factors. Hence the number $n$ of gates satisfies $n\le2+2^{39}U$ and $n+2^{48}U+1\le2^{49}U\le c_\ast(j+1)^52^jWa(|\tau|+|\kappa|+k+1)$, which is~(iv).
\end{proof}

\subsection{The group step}\label{mc:sss:gs}
We prove that for every $e\in\N$ the group step $\mathrm{GS}(x,c,c_2,C)$ of Definition~\ref{cs:def:hyp}(1) holds for suitable $x,c,c_2,C$ with $c^e\le x$ (Theorem~\ref{mc:thm:gs}); with Theorems~\ref{ma:thm:local}, \ref{ma:thm:match} and~\ref{cs:thm:cons} this gives the estimates $\mathrm{LE}$, $\mathrm{ME}$ and $\mathrm{CE}$ (Corollary~\ref{mc:cor:est}).

The proof combines three statements: one-group length data obtained from the four-cycle tables of the environment through the two divisions of \S\ref{mb:sss:match2} (Definitions~\ref{mc:def:sel}, \ref{mc:def:len}, \ref{m4:def:host}, Proposition~\ref{mc:inp:length} from Proposition~\ref{m4:inp:host} and Proposition~\ref{m4:inp:assemble} (proved in the last paragraph); Lemma~\ref{mc:lem:group}), the deletion of the terms with many active records together with the passage to a succeeding box (Proposition~\ref{mc:inp:dense}, proved in the paragraph after the proof of Theorem~\ref{mc:thm:gs}, with its counting core Lemma~\ref{mc:lem:count}), and the packing of groups with few active records (Theorem~\ref{mb:thm:sparse}).

We use the notation of \S\ref{od:sss:defs} (Laurent ring, truncation data, comparisons, formula size, boxes, records), the representations of Definition~\ref{cr:def:rep}, balanced exponent data~\eqref{it:eq:bal}, the environment of Definition~\ref{cf:def:env}, the four-cycle tables of Definition~\ref{cr:def:cyctab}, lengths across sides (Definition~\ref{mb:def:bdd}), and the rules for boxes of Lemmas~\ref{cf:lem:boxmono} and~\ref{cs:lem:box}. In \cite{abcQ} this is \S\S42.6--42.7.

\emph{Conventions.} $b(t)=\lfloor\log_2t\rfloor+1$ $(t\ge1)$, $b(0)=1$, as in \S\ref{cf:sss:coef}. For a finite set $Y$ and $a\in\F^Y$, $\mathrm{wt}(a)=|\{y:a_y=1\}|$. For $x,w,K,C_0,C'_0,\beta\in\N$ put
\[
 s_w=Kw\,b(w)^3,\qquad p_w=p_w(K,x,C_0,C'_0,\beta)=\bigl(\lfloor C_0w/32\rfloor,\ (C_0+\beta)(x+1)w,\ \lfloor C'_0w/32\rfloor,\ s_w\bigr),
\]
the exponent datum of Definition~\ref{cr:def:cyctab}(2) for $(x+1,K,C_0,C'_0,\beta,n)$. For finite sets $J$ (records), $\Theta$ (name digits) and $x,w\in\N$ put $\Xi=[x]\times[w]$ (word digits), $R_\Theta=\{\mathrm{act},\mathrm{side}\}\sqcup\Theta\sqcup\Xi$ and
\[
 Z(J,\Theta)=(J\times R_\Theta)\ \sqcup\ (\{0,1\}\times J\times\Xi) .
\]
An element $z\in\F^{Z(J,\Theta)}$ is a record datum $(c,y)$ on $J$ (Definition~\ref{od:def:records}, words $y_j\in\F^\Xi$) together with two \emph{states} $t_0,t_1:J\to\F^\Xi$; $[t_0=t_1]$ is the indicator of $t_0=t_1$. For $\tau'\in\N$ a \emph{new record set} $J'$ carries the digits $R'=\{\mathrm{act},\mathrm{side}\}\sqcup[\tau']\sqcup[w]$.

\paragraph{Statements}
In this paragraph, we define selection data and one-group length data, state the propositions and the main theorem.

\begin{definition}[Selection data]\label{mc:def:sel}
Let $D\ge1$, $i,u,m'\in\N$, $p=(e,b,\zeta,m)$ an exponent datum, $X$ a set, $A$ a finite set, $f:X\to\mathcal R$, $f':X\times A\to\mathcal R$ and $n:X\times A\times\F\to\N$. $\mathrm{Sel}_{D,i,p}(u,m';f,f',n)$ means: for every $\xi\in X$ there are finite sets $Y,U$ with $|U|\le u$, $L:Y\to\mathcal R_{<i}$ with $\sum_y|L(y)|_D\le2^{m'}$, statements $\mathsf I_{yv}$ and representations $g_{yv}=(g_{yv}(\mathsf u),g_{yv}(\mathsf s),g_{yv}(\mathsf z))$ of $\mathsf I_{yv}$ at $i$ with parameters $p$ $((y,v)\in Y\times U)$ such that
\begin{gather*}
 f(\xi)=\sum_{y\in Y}L(y)\prod_{v\in U}[\mathsf I_{yv}],\\
 \sum_{y\in Y}L(y)\sum_{\omega:U\to\{\mathsf u,\mathsf s,\mathsf z\}}\bigl[|\omega^{-1}(\mathsf s)|=k_0,\ |\omega^{-1}(\mathsf z)|=k_1\bigr]\prod_{v\in U}g_{yv}(\omega_v)\\
 =\sum_{a\in A}\bigl[n(\xi,a,0)=k_0,\ n(\xi,a,1)=k_1\bigr]f'(\xi,a)
\end{gather*}
for all $k_0,k_1\in\N$.
\end{definition}

\begin{definition}[One-group length data]\label{mc:def:len}
Let $\mathcal V$ be a table family, $D\ge1$, $i,x,w,s,C\in\N$ and $p$ an exponent datum. $\mathrm{LD}_{\mathcal V}(D,i,p;x,w,s,C)$ means: for all finite sets $J,\Theta$ and $N,k,\tau\in\N$ with
\[
 |J|\le N\le2^k,\qquad|\Theta|\le\tau,\qquad2k\le\tau,\qquad C(\tau+1)\le w,
\]
there are finite sets $A_1,A_2,J',Y,\mathrm N$, maps $F_1:\F^{Z}\times\F^{A_1}\to\mathcal R$, $G:\F^{Z\sqcup A_1\sqcup A_2}\to\mathcal R$, $r:\F^{Z\sqcup A_1\sqcup A_2}\to\F^{J'\times R'}$ with $\tau'=\tau+C$, $f_\nu:\F\times Y\to A_\nu$ $(\nu=1,2)$ and $\mathrm{nm}:\F^{Z\sqcup A_1\sqcup A_2}\to\F^{\mathrm N}$, where $Z=Z(J,\Theta)$, such that, writing $\zeta=z\sqcup a_1\sqcup a_2$ and $G^\sharp(\zeta)=G(\zeta)\,\mathsf m_{J'}(r(\zeta))$:
\begin{enumerate}
\item[(a)] $|A_1|+|A_2|\le CNw$, $|J'|\le100(x+2)^2N$, $|Y|\le CN$, $|\mathrm N|\le CN(\tau+1)$;
\item[(b)] $G$ has size $\le CN(s+w)$ over $\mathcal V$, and $G(\zeta)\in\mathcal R_{[i,i+2)}$, $|G(\zeta)|_D\le2^{CN(s+w)}$ for all $\zeta$; all coordinates of $r$ are unary;
\item[(c)] $\mathrm{Sel}_{D,i,p}\bigl(N,CNw;\ z\mapsto\mathsf m_J(c,y)[t_0=t_1],\ F_1,\ (z,a_1,\epsilon)\mapsto\mathrm{wt}(a_1\circ f_1(\epsilon,\cdot))\bigr)$ on $X=\F^Z$, $A=\F^{A_1}$;
\item[(d)] $\mathrm{Sel}_{D,i+1,p}\bigl(CN,CN(s+w);\ F_1,\ ((z,a_1),a_2)\mapsto G^\sharp(z\sqcup a_1\sqcup a_2),\ ((z,a_1),a_2,\epsilon)\mapsto\mathrm{wt}(a_2\circ f_2(\epsilon,\cdot))\bigr)$ on $X=\F^Z\times\F^{A_1}$, $A=\F^{A_2}$;
\item[(e)] if $\mathrm{nm}(\zeta)=\mathrm{nm}(\zeta')$, then $r(\zeta)_{j,\mathrm{act}}=r(\zeta')_{j,\mathrm{act}}$ $(j\in J')$ and $\zeta(f_\nu(\epsilon,y))=\zeta'(f_\nu(\epsilon,y))$ $(\nu=1,2,\ \epsilon\in\F,\ y\in Y)$;
\item[(f)] for every $\mu\in\F^{\mathrm N}$ there are $b_0,b_1\in\R$ such that for $h\in\{0,1\}$ the map $\Psi_\mu(z)=\sum_{a_1,a_2}[\mathrm{nm}(\zeta)=\mu]\,G^\sharp(\zeta)$ on $\F^Z$ has length $\le2^{b_h}$ across $\mathrm{sd}_h$ (Definition~\ref{mb:def:bdd}), where $\mathrm{sd}_h=1$ exactly on the digits $\{h\}\times J\times\Xi$ of $t_h$, and for all $\zeta$ with $\mathrm{nm}(\zeta)=\mu$ and $G^\sharp(\zeta)\ne0$
\[
 b_0+b_1\le2|J|xw+9Nw-\tfrac14w\,\mathrm{wt}\bigl(r(\zeta)_{\cdot,\mathrm{act}}\bigr)+2(x+2)w\sum_{\epsilon\in\F}\bigl(\mathrm{wt}(\zeta\circ f_1(\epsilon,\cdot))+\mathrm{wt}(\zeta\circ f_2(\epsilon,\cdot))\bigr).
\]
\end{enumerate}
\end{definition}

In (f), $\mu$ is the string of \cite[\S42.6]{abcQ} (auxiliary indices, first indicators, second active flags and the four lists of counted errors $\zeta\circ f_\nu(\epsilon,\cdot)$), and $\mathrm{wt}(r(\zeta)_{\cdot,\mathrm{act}})$ is the number of active new records.

\begin{definition}[Host data]\label{m4:def:host}
Let $\mathcal V$ be a table family, $D\ge1$, $i,x,x',w,s,q,C\in\N$ and $p$ an exponent datum. For a finite set $J$ put $J^\natural=J\times\bigl((\F\times\F)\sqcup[4x+6]\bigr)$, and for $y\in\F^{J^\natural\times R'}$ (records on $J^\natural$ with the digits $R'=\{\mathrm{act},\mathrm{side}\}\sqcup[\tau+C]\sqcup[w]$) and $\epsilon\in\F$ put
\[
 n_\epsilon(y)=\#\bigl\{(j,b)\in J\times\F:\ y_{(j,(b,\epsilon)),\mathrm{act}}=y_{(j,(b,\epsilon)),\mathrm{side}}=1\bigr\}.
\]
$\mathrm{H}_{D,i,p}(x,x',w,s,q,C)$ means: for all finite sets $J,\Theta$ and $N,k,\tau\in\N$ with $|J|\le N\le2^k$, $|\Theta|\le\tau$, $2k\le\tau$, $C(\tau+1)\le w$ there is $G:\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\Theta)}\times\F^{J\times\Xi_{x'}}\times\F^{J^\natural\times R'}\to\mathcal R$, $\Xi_{x'}=[x']\times[w]$, such that
\begin{enumerate}
\item[(a)] $G$ has size $\le CN(s+w)$ over $\mathcal V$, and $G(c,z,y)\in\mathcal R_{[i,i+1)}$, $|G(c,z,y)|_D\le2^{CN(s+w)}$ for all $(c,z,y)$;
\end{enumerate}
and for every $c$ with $\mathrm{Mt}(c)$ (Definition~\ref{od:def:records}), with mates $\approx$ for $c$:
\begin{enumerate}
\item[(b)] $\mathrm{Sel}_{D,i,p}\bigl(2N,Nxw;\ z\mapsto[j\approx j'\Rightarrow z_j=z_{j'}],\ (z,y)\mapsto G(c,z,y)\,\mathsf m_{J^\natural}(y),\ (z,y,\epsilon)\mapsto n_\epsilon(y)\bigr)$ on $\F^{J\times\Xi_{x'}}$ with answer set $\F^{J^\natural\times R'}$;
\item[(c)] if $G(c,z,y)\mathsf m_{J^\natural}(y)\ne0$, then $\#\{(j,b):y_{(j,(b,\epsilon)),\mathrm{act}}=1\}\le2n_\epsilon(y)$ for $\epsilon\in\F$;
\item[(d)] there is $\varrho:J\times\F\times\F\to\F$ with $y_{(j,(b,\epsilon)),\mathrm{side}}=\varrho(j,b,\epsilon)$ whenever $G(c,z,y)\mathsf m_{J^\natural}(y)\ne0$;
\item[(e)] for every $\alpha\in\F^{J^\natural}$ the map $z\mapsto\sum_y[y_{\cdot,\mathrm{act}}=\alpha]\,G(c,z,y)\,\mathsf m_{J^\natural}(y)$ has length $\le2^\beta$ across $(j,\xi)\mapsto c_j(\mathrm{side})$ (Definition~\ref{mb:def:bdd}), where
\[
 \beta=\mathrm{wt}(c_{\cdot,\mathrm{act}})\Bigl(\frac{x'w}2+2w\Bigr)+\frac{Nw}q-\frac{w\,\mathrm{wt}(\alpha)}4+(x+1)w\,\#\bigl\{(j,b,\epsilon):\alpha(j,(b,\epsilon))=1\bigr\}.
\]
\end{enumerate}
\end{definition}

\begin{proposition}[Permutation of the intermediate words]\label{m4:inp:host}
For all $x,q\in\N$ with $q\ge1$ there is $C\in\N$ such that for every table family $\mathcal V$, all $D\ge1$, $i,x',w,s\in\N$ with $x'\le x$ and every exponent datum $p$: if $\mathrm{Div}^{\rm ex}_{D,i}(p;x,x',w,s)$ (Definition~\ref{mb:def:ex}), then $\mathrm H_{D,i,p}(x,x',w,s,q,C)$.
\end{proposition}
\begin{proof}
Proved in \S\ref{ht:sss:host}.
\end{proof}

\begin{proposition}[Assembly of the two divisions]\label{m4:inp:assemble}
For all $x,C_1\in\N$ there is $C\in\N$ such that for every table family $\mathcal V$, all $D\ge1$, $i,w,s\in\N$ and every exponent datum $p$: if $\mathrm{Div}^{\rm st}_{D,i}(p;x,w,s)$ (Definition~\ref{mb:def:st}) and $\mathrm H_{D,i+1,p}(x+1,x',w,s,2(x+2),C_1)$ for all $x'\le x+1$, then $\mathrm{LD}_{\mathcal V}(D,i,p;x,w,s,C)$.
\end{proposition}

\begin{proposition}[Length estimate for one group]\label{mc:inp:length}
For every $x\in\N$ there is $C_2\in\N$ such that for every table family $\mathcal V$, all $D\ge1$, $i,w,s\in\N$ and every exponent datum $p$ the following holds: if $\mathrm{Div}^{\rm st}_{D,i}(p;x,w,s)$ (Definition~\ref{mb:def:st}) and $\mathrm{Div}^{\rm ex}_{D,i+1}(p;x+1,x',w,s)$ for all $x'\le x+1$ (Definition~\ref{mb:def:ex}), then $\mathrm{LD}_{\mathcal V}(D,i,p;x,w,s,C_2)$.
\end{proposition}
\begin{proof}
Let $C_1$ be given by Proposition~\ref{m4:inp:host} for $(x+1,2(x+2))$, and $C_2$ by Proposition~\ref{m4:inp:assemble} for $(x,C_1)$. Under the hypotheses, Proposition~\ref{m4:inp:host} at $i+1$ gives $\mathrm H_{D,i+1,p}(x+1,x',w,s,2(x+2),C_1)$ for all $x'\le x+1$, and Proposition~\ref{m4:inp:assemble} gives $\mathrm{LD}_{\mathcal V}(D,i,p;x,w,s,C_2)$.
\end{proof}

\begin{proposition}[Deleting dense terms]\label{mc:inp:dense}
Let $\mathcal V$ be a table family, $\mathfrak F=(H,D,s_0,\Delta)$ a truncation datum, $h,i,x,w,s,C,E,N,k,\tau,W,\sigma,m,T\in\N$, $p$ an exponent datum, $p'$ a box tuple and $Q,J,\Theta$ finite sets with $\mathrm{LD}_{\mathcal V}(D,i,p;x,w,s,C)$, $\mathfrak F$ flat at height $h$ on $[i,i+3)$, and
\begin{gather*}
 |Q|\le W,\quad|J|\le N\le2^k,\quad|\Theta|\le\tau,\quad2k\le\tau,\quad C\le E,\quad1\le E,\quad E(\tau+1)\le w,\\
 WEN\le2^T,\quad p\ \text{balanced for}\ (h,2^TWEN,\sigma),\quad8(x+2)\sigma\le2^TWN,\quad\Delta\le2^TWNw,\\
 W\bigl(ENw+EN(s+w)+EN(m_p+2)\bigr)\le m .
\end{gather*}
Assume that for every finite $J'$ with $|J'|\le100(x+2)^2N$ there is a condition $\mathsf P$ on $\F^{G_T\times Q\times J'}$ such that $\mathsf P(S)$ holds whenever $\mathrm{wt}(S)\le64NW2^T$, and
\[
 \mathrm{Box}_{h,i+3}\bigl(p',\ y\mapsto[\mathsf P((g,q,j)\mapsto y(g)_{q,j,\mathrm{act}})]\,\mathsf{Loc}_{Q,J',[\tau+C],[w]}(y)\bigr).
\]
Then, over $\mathcal V$ in $\mathfrak F$,
\begin{gather*}
 \mathrm{Box}_{h,i}\bigl(q+p',\ \mathsf{Loc}_{Q,J,\Theta,[x]\times[w]}\bigr),\\
 q=\bigl(3,\ m+WENw,\ 4\cdot10^5\bigl(WEN+(T+1)^2\bigr)+WEN(s+w)+WENw,\ 0,\ WNxw\bigr).
\end{gather*}
\end{proposition}

Proposition~\ref{m4:inp:host} is proved in \S\ref{ht:sss:host}; Proposition~\ref{mc:inp:dense} is proved in the paragraph following the proof of Theorem~\ref{mc:thm:gs}, and Proposition~\ref{m4:inp:assemble} in the last paragraph of this subsection. Proposition~\ref{m4:inp:host} is the permutation of the intermediate words of \cite[\S42.4]{abcQ}; Proposition~\ref{mc:inp:length} combines the permutation of the intermediate words of \cite[\S42.4]{abcQ}, applied at $i+1$ with $x+1$ in place of $x$ and $q=2(x+2)$, which yields a constant $C_1$ depending on $x$ only, with the length estimate \cite[(446)]{abcQ}, where $C_2=2000(x+2)^2(C_1+1)$.

Proposition~\ref{mc:inp:dense} is \cite[(447), (448)]{abcQ} and the last two paragraphs of \cite[\S42.7]{abcQ}; its numerical core is Lemma~\ref{mc:lem:count} below. The packing of groups with few active records is Theorem~\ref{mb:thm:sparse} (\cite[(445)]{abcQ}).

\begin{lemma}[One-group length data from the four-cycle tables]\label{mc:lem:group}
For every $x\in\N$ there is $C_2\in\N$ with the following property. Let $\mathcal V$ be a table family, $D,K,n\ge1$, $C_0,C'_0,\beta\in\N$, $\varphi$ a four-cycle table for $(x+1,K,C_0,C'_0,\beta,n)$ (Definition~\ref{cr:def:cyctab}(2)) with $(C_0+C'_0+\beta)n\le D$, and $i,w\in\N$ such that $\mathcal V$ offers $\varphi$ at $i$ and at $i+1$, $n\mid w$ and $48n\le w$. Then
\[
 \mathrm{LD}_{\mathcal V}\bigl(D,i,p_w;\ x,w,1000(x+3)^2(s_w+1),C_2\bigr),\qquad p_w=p_w(K,x,C_0,C'_0,\beta).
\]
\end{lemma}
\begin{proof}
Take $C_2$ from Proposition~\ref{mc:inp:length} for $x$, and put $s'=1000(x+3)^2(s_w+1)$. As $K\ge1$ and $b(w)\ge1$, $w\le s_w$. By Definition~\ref{cr:def:cyctab}(2) (with $x+1$ in place of $x$), $\mathrm{Cyc}_{D,i'}(p_w;x',w,s_w)$ holds for $i'\in\{i,i+1\}$ and all $x'\le x+1$.

Proposition~\ref{mb:prop:first} at $i$ with $x'=x$ gives $\mathrm{Div}^{\rm st}_{D,i}(p_w;x,w,1000(x+2)^2(s_w+1))$; as $1000(x+2)^2(s_w+1)\le s'$ and the size enters Definition~\ref{mb:def:st} only through~(a), Lemma~\ref{mb:lem:bdd}(a) gives $\mathrm{Div}^{\rm st}_{D,i}(p_w;x,w,s')$.

Proposition~\ref{mb:prop:second} at $i+1$ with $x+1$ in place of $x$ and $x'\le x+1$ gives $\mathrm{Div}^{\rm ex}_{D,i+1}(p_w;x+1,x',w,s')$. Proposition~\ref{mc:inp:length} gives the claim.
\end{proof}

\begin{theorem}[Group step]\label{mc:thm:gs}
For every $e\in\N$ there are $x,c,c_2,C\in\N$ with $2\le c$, $c^e\le x$, $2\le c_2$, $c_2^2\le2^C$, $x\le C$ and $\mathrm{GS}(x,c,c_2,C)$ (Definition~\ref{cs:def:hyp}(1)).
\end{theorem}

\begin{corollary}\label{mc:cor:est}
For every $e'\ge1$ there are $x,C,C',C''\in\N$ with $x\ge2$ and $\mathrm{LE}(x,C,C')$, $\mathrm{ME}(x,C,10^6C'+10^{19}+2x)$, $\mathrm{CE}(e',x,C,C'')$ (Definitions~\ref{cs:def:hyp}(2), \ref{cf:def:est}).
\end{corollary}
\begin{proof}
Let $e=\max(8,e')$ and take $x,c,c_2,C$ from Theorem~\ref{mc:thm:gs}. As $c\ge2$, $c^8\le c^e\le x$ and $c^{e'}\le c^e\le x$; in particular $x\ge256$. Theorem~\ref{ma:thm:local} gives $\mathrm{LE}(x,C,C')$ with $C'$ as there; Theorem~\ref{ma:thm:match} gives $\mathrm{ME}(x,C,10^6C'+10^{19}+2x)$; Theorem~\ref{cs:thm:cons} with $e'\ge1$, $c\ge2$, $c^{e'}\le x$, $c_2\ge2\ge1$, $x\le C$ (Theorem~\ref{mc:thm:gs}), $\mathrm{GS}(x,c,c_2,C)$ and $\mathrm{LE}(x,C,C')$ gives $C''$ with $\mathrm{CE}(e',x,C,C'')$.
\end{proof}

\paragraph{Arithmetic and digit lemmas}
In this paragraph, we prove the numerical facts used in the proof of Theorem~\ref{mc:thm:gs} and the reduction of the word digits of a box of $\mathsf{Loc}$.

\begin{lemma}\label{mc:lem:xj}
For all $e,l\in\N$ there are $x,j\in\N$ with $100(x+2)^2\le64\cdot2^j$ and $\bigl(64l^2(j+1)^5\bigr)^e\le x$.
\end{lemma}
\begin{proof}
Put
\[
 A=8(64l^2+1),\qquad r=10\max(e,1)A,\qquad t=2^r,\qquad x=2^t,\qquad j=2t+5.
\]
Since $t\ge1$, $x+2\le2\cdot2^t$ and $100(x+2)^2\le400\cdot4^t\le2048\cdot4^t=64\cdot2^j$. Next $2t+6\le8t$ and $64l^2\le(64l^2+1)^5$, so
\[
 64l^2(j+1)^5\le\bigl((64l^2+1)8t\bigr)^5=(At)^5.
\]
For $e=0$ the claim is $1\le x$. For $e\ge1$: $r\ge80$, so $2^r\ge r^2$; $r\ge5e+5eA$ (as $A\ge1$), so $r^2\ge5er+5erA\ge5e(r+A)$; with $\log_2A\le A$,
\[
 (At)^{5e}=2^{5e(\log_2A+r)}\le2^{5e(A+r)}\le2^{2^r}=x .\qedhere
\]
\end{proof}

\begin{lemma}\label{mc:lem:bal}
Let $x,K,C,C_0,C'_0,\beta,w,h,M\in\N$ with $8(x+2)\le C\le M$, $w\ge1$ and
\[
 256Ch\le C_0Mw,\qquad512C^2\le C_0,\qquad256C^2(x+2)(C_0+\beta)\le C'_0 .
\]
Then $p_w(K,x,C_0,C'_0,\beta)$ is balanced for $(h,CM,\sigma)$, $\sigma=\lfloor M/(8(x+2))\rfloor$, and hence for $(h,u,\sigma)$ for every $u\le CM$.
\end{lemma}
\begin{proof}
For $a\ge d\ge1$, $\lfloor a/d\rfloor\ge a/(2d)$. As $M\ge8(x+2)$, $C_0w\ge512$ and $C'_0w\ge C_0w\ge32$:
\[
 \sigma\ge\frac M{16(x+2)},\qquad\Bigl\lfloor\frac{C_0w}{32}\Bigr\rfloor\sigma\ge\frac{C_0Mw}{1024(x+2)},\qquad\Bigl\lfloor\frac{C'_0w}{32}\Bigr\rfloor\sigma\ge\frac{C'_0Mw}{1024(x+2)}\ge\frac{C^2(C_0+\beta)Mw}4 .
\]
First condition of~\eqref{it:eq:bal}: $h\le C_0Mw/(256C)$ and $2CM\le2CMw\le C_0Mw/(256C)$, so $h+2CM\le C_0Mw/(128C)\le C_0Mw/(1024(x+2))$ by $C\ge8(x+2)$. Second: $h\le(C_0+\beta)Mw/4$, and $C\ge16$ gives $C^2\ge8(x+2)C\ge4(x+1)C+1$, so
\[
 h+(C_0+\beta)(x+1)w\cdot CM\le(C_0+\beta)Mw\bigl(\tfrac14+(x+1)C\bigr)\le\tfrac14C^2(C_0+\beta)Mw .
\]
Both conditions of~\eqref{it:eq:bal} decrease in $u$.
\end{proof}

\begin{lemma}\label{mc:lem:sizes}
Let $E,R,B,C,W,N,w,s,t,T\in\N$ with $4\cdot10^5(E+2)+E(2R+6)+5B\le C$, $1\le w\le s$, $t\le2WNw$, and put $U=CWNs$. Then
\begin{gather*}
 W\bigl(ENw+EN(R(s+1)+w)+EN(s+2)\bigr)+WENw+2BWNw\le U,\\
 4\cdot10^5(WEN+t)+WEN(R(s+1)+w)+WENw+5BWNw\le U .
\end{gather*}
If moreover $C\ge1$, $1\le T\le Nw$ and $2^{\lfloor T/2\rfloor+C}\le W$, then $(T+1)^2\le2WNw$.
\end{lemma}
\begin{proof}
Put $P=WNs$; then $WNw\le P$ and $WN\le P$. The first left side is $3EWNw+ERWNs+ERWN+EWNs+2EWN+2BWNw\le(6E+2ER+2B)P\le CP$. The second is $\le4\cdot10^5EP+8\cdot10^5P+2ERP+2EP+5BP\le(4\cdot10^5(E+2)+E(2R+6)+5B)P\le CP$. Finally $\lfloor T/2\rfloor<2^{\lfloor T/2\rfloor}$ and $2^{\lfloor T/2\rfloor+1}\le2^{\lfloor T/2\rfloor+C}\le W$, so $T+1\le2\lfloor T/2\rfloor+2\le2^{\lfloor T/2\rfloor+1}\le W$; and $T+1\le2Nw$ as $1\le T\le Nw$. Hence $(T+1)^2\le2WNw$.
\end{proof}

\begin{lemma}\label{mc:lem:digits}
Let $Q,J,\Theta,\kappa,\kappa'$ be finite sets with $|\kappa|\le|\kappa'|$. Then
\[
 \mathrm{Box}_{h,i}(p,\mathsf{Loc}_{Q,J,\Theta,\kappa'})\quad\Longrightarrow\quad \mathrm{Box}_{h,i}(p,\mathsf{Loc}_{Q,J,\Theta,\kappa}).
\]
\end{lemma}
\begin{proof}
Fix an injection $\epsilon:\kappa\hookrightarrow\kappa'$, put $R_0=\{\mathrm{act},\mathrm{side}\}\sqcup\Theta$ and define $\phi:\F^{Q\times J\times(R_0\sqcup\kappa)}\to\F^{Q\times J\times(R_0\sqcup\kappa')}$ by $\phi(y)_{q,j,d}=y_{q,j,d}$ $(d\in R_0)$, $\phi(y)_{q,j,\epsilon(k)}=y_{q,j,k}$ and $\phi(y)_{q,j,k'}=0$ $(k'\notin\epsilon(\kappa))$; its coordinates are unary (a constant coordinate occurs only if $Q\times J\ne\emptyset$, and then the domain is nonempty).

Flags and names are unchanged, and words are padded injectively, so $\mathsf m_J$ and hence $\mathsf{Loc}$ are unchanged: $\mathsf{Loc}_{Q,J,\Theta,\kappa}(x)=\mathsf{Loc}_{Q,J,\Theta,\kappa'}(\phi\circ x)$. With $A=\emptyset$ and $L\equiv1$ (the translated formula with no factors, of size $0$ with $0$ parameters, sign valued) this is $\mathsf{Loc}_{Q,J,\Theta,\kappa}\hookrightarrow_{0,0,0}\mathsf{Loc}_{Q,J,\Theta,\kappa'}$ (Definition~\ref{od:def:subst}), and Lemma~\ref{cs:lem:box}(b) gives the claim.
\end{proof}

\begin{lemma}[Counting the dense terms]\label{mc:lem:count}
Let $Y$ be finite, $b:Y\to\R$, $\mathrm{ac},\mathrm{fl}:Y\to\N$, $S\in\R$ and $N,w,x,\sigma,M,\Delta,\nu\in\N$ with
\begin{gather*}
 b(t)\le2S+9Nw-\tfrac14w\,\mathrm{ac}(t)+2(x+2)w\,\mathrm{fl}(t)\quad(t\in Y),\\
 64M\le\sum_t\mathrm{ac}(t),\quad\sum_t\mathrm{fl}(t)\le4\sigma,\quad8(x+2)\sigma\le M,\quad|Y|N\le M,\quad\Delta\le Mw,\quad\nu\le Mw .
\end{gather*}
Then $\sum_tb(t)\le2(|Y|S-\Delta-\nu)$.
\end{lemma}
\begin{proof}
Summing, $\sum_tb(t)\le2|Y|S+9|Y|Nw-\frac14w\sum_t\mathrm{ac}(t)+2(x+2)w\sum_t\mathrm{fl}(t)$, and
\[
 9|Y|Nw\le9Mw,\qquad\tfrac14w\sum_t\mathrm{ac}(t)\ge16Mw,\qquad2(x+2)w\sum_t\mathrm{fl}(t)\le w\cdot8(x+2)\sigma\le Mw .
\]
Hence $\sum_tb(t)\le2|Y|S-6Mw\le2|Y|S-2\Delta-2\nu$.
\end{proof}

\begin{lemma}[Products over strings]\label{mc:lem:prodcut}
Let $Y,\Lambda,A,\mathrm N$ be finite, $\mathrm{sd}:\Lambda\to\F$, $G:\F^\Lambda\times A\to\mathcal R$, $\mathrm{nm}:\F^\Lambda\times A\to\F^{\mathrm N}$ and $b:\F^{\mathrm N}\to\R$ such that for every $\mu\in\F^{\mathrm N}$ the map $\Psi_\mu(z')=\sum_{a\in A}[\mathrm{nm}(z',a)=\mu]\,G(z',a)$ has length $\le2^{b(\mu)}$ across $\mathrm{sd}$.

Let $\mathsf P$ be a condition on $(\F^\Lambda)^Y\times A^Y$ with $\mathsf P(z,a)\Rightarrow\mathsf P(z',a')$ whenever $\mathrm{nm}(z_t,a_t)=\mathrm{nm}(z'_t,a'_t)$ for all $t\in Y$, and let $B\in\R$ with $\sum_tb(\mathrm{nm}(z_t,a_t))\le B$ whenever $\mathsf P(z,a)$ and $G(z_t,a_t)\ne0$ for all $t$. Then
\[
 \Phi(z)=\sum_{a\in A^Y}[\mathsf P(z,a)]\prod_{t\in Y}G(z_t,a_t)\qquad(z\in\F^{Y\times\Lambda},\ z_t=z(t,\cdot))
\]
has length $\le2^{B+|Y||\mathrm N|}$ across $(t,\lambda)\mapsto\mathrm{sd}(\lambda)$.
\end{lemma}
\begin{proof}
Call $\nu\in(\F^{\mathrm N})^Y$ \emph{good} if there are $z',a'$ with $\mathrm{nm}(z'_t,a'_t)=\nu_t$ and $G(z'_t,a'_t)\ne0$ for all $t$, and $\mathsf P(z',a')$. We claim
\[
 \Phi(z)=\sum_{\nu\ \mathrm{good}}\ \prod_{t\in Y}\Psi_{\nu_t}(z_t).
\]
Expanding, the right side is $\sum_{a\in A^Y}[\nu(a)\ \text{good}]\prod_tG(z_t,a_t)$ with $\nu(a)_t=\mathrm{nm}(z_t,a_t)$. If $G(z_t,a_t)=0$ for some $t$, both summands at $a$ vanish. Otherwise $\mathsf P(z,a)$ implies that $\nu(a)$ is good (take $z,a$), and conversely a pair $z',a'$ of $\nu(a)$ gives $\mathsf P(z,a)$ by the invariance of $\mathsf P$.

For good $\nu$ with pair $z',a'$, $\sum_tb(\nu_t)\le B$; the map $z\mapsto\Psi_{\nu_t}(z_t)$ has length $\le2^{b(\nu_t)}$ across $(t',\lambda)\mapsto\mathrm{sd}(\lambda)$ (compose the factorization with $z\mapsto z_t$, which maps each side into the same side), so by Lemma~\ref{mb:lem:fac}(c),(a) the product has length $\le2^B$.

Extending the sum to all $\nu\in\F^{Y\times\mathrm N}$ by zero summands (Lemma~\ref{mb:lem:fac}(a)), Lemma~\ref{mb:lem:fac}(d) gives the length $\le2^{B+|Y||\mathrm N|}$.
\end{proof}

In the proof of Proposition~\ref{mc:inp:dense}, the index set $Y$ of Lemmas~\ref{mc:lem:count} and~\ref{mc:lem:prodcut} is the set $\mathcal G$ of pairs (site, group), $b(t)=b_0+b_1$ for the string at $t$ (Definition~\ref{mc:def:len}(f)), $S=|J|xw$, $M=2^TWN$, and the restriction to at most $\sigma$ counted errors at each of the two selection steps gives $\sum_t\mathrm{fl}(t)\le4\sigma$; then one of the two cuts has total length exponent at most $|\mathcal G|S-\Delta-\nu$, which is the deletion of \cite[\S42.7]{abcQ}; Lemma~\ref{mc:lem:prodcut}, applied with the set $\mathcal G$ of pairs (site, group) in place of its index set $Y$ (not the set $Y$ of Definition~\ref{mc:def:len}) and $b=b_0$ or $b=b_1$ according to the cut with the smaller total, gives the corresponding factorization of the product over all groups.

\paragraph{Proof of Theorem~\ref{mc:thm:gs}}
In this paragraph, we prove Theorem~\ref{mc:thm:gs}. The proof uses Proposition~\ref{m4:inp:host} (through Proposition~\ref{mc:inp:length}) and Proposition~\ref{mc:inp:dense}. Let $e\in\N$. Let $l\ge1$ be given by Theorem~\ref{mb:thm:sparse}, and $x,j$ by Lemma~\ref{mc:lem:xj} for $(e,l)$:
\begin{equation}\label{mc:eq:xj}
 100(x+2)^2\le64\cdot2^j,\qquad c^e\le x,\qquad c=64l^2(j+1)^5 .
\end{equation}
Let $C_2$ be given by Lemma~\ref{mc:lem:group} for $x$, and put $E=C_2+1$, $c_2=64l(j+1)2^j$, $B=64l\,8^j$, $R=1000(x+3)^2$ and
\[
 C=\max\bigl(c_2^2,\ 8(x+2)+j+E,\ 4\cdot10^5(E+2)+E(2R+6)+5B\bigr).
\]
Then $c\ge64\ge2$, $c^e\le x$, $c_2\ge2$, $c_2^2\le C<2^C$ and $x\le8(x+2)\le C$. We prove $\mathrm{GS}(x,c,c_2,C)$.

Fix data with $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)$, $\mathfrak F=(H,D,s_0,\Delta)$, witnessed by $C_0,C'_0,\beta,\varphi$ (Definition~\ref{cf:def:env}), and $i,W,W',N,k,\tau,w,p$ as in Definition~\ref{cs:def:hyp}(1) with
\[
 \mathrm{Box}_{h,i+3}(p,\mathsf{Loc};W',c_2N,\tau+C,w).
\] Put
\[
 v=WNw,\quad M=2^TWN,\quad\sigma=\lfloor M/(8(x+2))\rfloor,\quad s'=R(s_w+1),\quad p_w=p_w(K,x,C_0,C'_0,\beta).
\]
\emph{Elementary consequences.} From $10^8\le T\le Nw$, $N\ge1$. From $C\ge E$ and $C(\tau+1)\le w$: $E(\tau+1)\le w$, hence $\tau+C_2+1\le(C_2+1)(\tau+1)\le w$; from $C\ge6$ and $2k\le\tau$: $k+6\le6(2k+1)\le w$; $w\ge C\ge1$; $w\le s_w$ as $K,b(w)\ge1$. Next $C<2^C\le2^{\lfloor T/2\rfloor+C}\le W\le CWN\le2^T$, so $\lfloor T/2\rfloor+C\le T$ and $C\le M$; since $j+1\le j+E\le C$, $2^{\lfloor T/2\rfloor+1+j}\le W$ and $2j\le2C-2\le2(T-\lfloor T/2\rfloor)-2\le T-1$. Finally $v_0\le v$ gives $v_02^T\le Mw$, so $\Delta\le Mw$ and $256Ch\le C_0v_02^T\le C_0Mw$, and $WEN\le CWN\le2^T$, $2^TWEN\le CM$.

\emph{Step 1: length data.} $\mathcal V$ offers $\varphi$ at $i$ and $i+1$ (as $i_0\le i<i+1<i+3\le i_1$), $(C_0+C'_0+\beta)n\le D$, $n\mid w$, $48n\le w$ and $K,n\ge1$. Lemma~\ref{mc:lem:group} gives $\mathrm{LD}_{\mathcal V}(D,i,p_w;x,w,s',C_2)$.

\emph{Step 2: balance.} Lemma~\ref{mc:lem:bal} (with $8(x+2)\le C\le M$, $w\ge1$ and the three inequalities of $\mathrm{Env}$) shows that $p_w$ is balanced for $(h,2^TWEN,\sigma)$; also $8(x+2)\sigma\le M$.

\emph{Step 3: sparse groups.} Fix finite $Q,J,\Theta,\kappa$ with $|Q|\le W$, $|J|\le N$, $|\Theta|\le\tau$, $|\kappa|\le xw$. Let $J'$ be finite with $|J'|\le100(x+2)^2N$. Apply Theorem~\ref{mb:thm:sparse} with $Q$, $J'$, $j$, $k$, $\tau+C_2$ in place of $\tau$, $\tau'=\tau+C$, $W,W',N,w,p$: indeed $|J'|\le64\cdot2^jN$ by~\eqref{mc:eq:xj}; $N\le2^k$; $2^{\lfloor T/2\rfloor+1+j}\le W\le2^T$; $2j\le T$; $T\le Nw$; $\tau+C_2+1\le w$; $k+6\le w$; $j+\tau+C_2\le\tau+C$ (as $j+E\le C$); $64l^2(j+1)^5W=cW\le c_2W'=64l(j+1)2^jW'$; and the box of $\mathrm{GS}$ is the required box for $64l(j+1)2^jN=c_2N$. This gives $\mathsf P_{J'}$ with $\mathsf P_{J'}(S)$ for $\mathrm{wt}(S)\le64NW2^T$ and
\[
 \mathrm{Box}_{h,i+3}\bigl(p',\ [\mathsf P_{J'}(\mathrm{act})]\,\mathsf{Loc}_{Q,J',[\tau+C_2],[w]}\bigr),\quad p'=p+(0,2BWNw,5BWNw,0,0).
\]
\emph{Step 4: deletion.} For these $Q,J,\Theta,\kappa$ apply Proposition~\ref{mc:inp:dense} with $C_2$ in place of $C$, $E$, $s=s'$, $\sigma$, $p=p_w$ (so $m_p=s_w$), $p'$ and $m=W(ENw+EN(s'+w)+EN(s_w+2))$: $\mathfrak F$ is flat at height $h$ on $[i,i+3)\subseteq[i_0,i_1)$, and all other hypotheses were verified above. With Lemma~\ref{mc:lem:digits} ($|\kappa|\le|[x]\times[w]|$):
\begin{gather*}
 \mathrm{Box}_{h,i}\bigl(q_1+p',\ \mathsf{Loc}_{Q,J,\Theta,\kappa}\bigr),\\
 q_1=\bigl(3,\ m+WENw,\ 4\cdot10^5(WEN+(T+1)^2)+WEN(s'+w)+WENw,\ 0,\ xv\bigr).
\end{gather*}
\emph{Step 5: sizes.} Lemma~\ref{mc:lem:sizes} with $s=s_w$, $t=(T+1)^2$ (its last assertion, with $C\ge1$, $1\le T\le Nw$, $2^{\lfloor T/2\rfloor+C}\le W$) and $U=CWNs_w=CKv\,b(w)^3$ gives
\[
 q_1+p'\le p+\bigl(3,\ CKv\,b(w)^3,\ CKv\,b(w)^3,\ 0,\ xv\bigr)
\]
componentwise, with equal first components. Lemma~\ref{cf:lem:boxmono} gives
\[
 \mathrm{Box}_{h,i}\bigl(p+(3,CKv\,b(w)^3,CKv\,b(w)^3,0,xv),\mathsf{Loc}_{Q,J,\Theta,\kappa}\bigr)
\]
for all such $Q,J,\Theta,\kappa$, that is, the conclusion of Definition~\ref{cs:def:hyp}(1). \qed

\subsection{Proof of Proposition~\ref{mc:inp:dense}}\label{nf:heading309}
We bound the rank of the truncation of a table with a short factorization (Lemma~\ref{m4:lem:rank}) and deduce the deletion of two terms with short factorizations across the two states (Lemma~\ref{m4:lem:drop}); we prove rules for selection data (Definition~\ref{mc:def:sel}, Lemma~\ref{m4:lem:sel}), turn selection data into comparisons by Lemma~\ref{pk:lem:step} (Lemmas~\ref{m4:lem:selcmp}, \ref{m4:lem:two}), delete the terms violating a condition with Lemmas~\ref{mc:lem:prodcut} and~\ref{m4:lem:drop} (Lemma~\ref{m4:lem:del}), bound the size of a count over all sites with the site programs of \S\ref{bx:sss:box} (Lemma~\ref{m4:lem:cnt}), and conclude with Lemma~\ref{cf:lem:boxcomp}.

Throughout, $\mathfrak F=(H,D,s_0,\Delta)$ is a truncation datum, $h\in\N$, and $\Longrightarrow$, $\leadsto$ are taken in $\mathfrak F$ at height $h$ (Definition~\ref{od:def:compare}). In \cite{abcQ} this is \S42.7 with the deletion lemma \cite[Lemma~39.4]{abcQ}.

\begin{lemma}[Rank of a truncated table]\label{m4:lem:rank}
Let $D\ge1$, $h,i\in\N$, $a\ge0$, $X,Y$ finite and $A:X\times Y\to\mathcal R_{<i}$ with a factorization of length $a$ and $|A(x,y)|_D\le2^h$ for all $(x,y)$. For every condition $\mathsf P$ on $\Z^{(\N)}$,
\[
 \operatorname{rank}\bigl([A(x,y)]_{\mathsf P}\bigr)_{(x,y)\in X\times Y}\le(2Dh+1)^ia .
\]
\end{lemma}
\begin{proof}
Put $d=Dh$, $E=\{1,\dots,2d+1\}\subset\Q$ and $B_d=\{\alpha:\alpha_t=0\ (t\ge i),\ |\alpha_t|\le d\ (t<i)\}$, so $|B_d|=|E^i|=(2d+1)^i$. By Lemma~\ref{od:lem:count}, $\mathrm{supp}\,A(x,y)\subseteq B_d$. Let $V$ be the $\Q$-space of the sums $\sum_{\alpha\in B_d}c_\alpha X^\alpha$, $c_\alpha\in\Q$, and extend $W\mapsto[W]_{\mathsf P}=\sum_{\mathsf P(\alpha)}c_\alpha2^{-S(\alpha)}$ $\Q$-linearly to $V$.

For $u\in E^i$ the homomorphism $\alpha\mapsto\prod_{t<i}u_t^{\alpha_t}$ from $\Z^{(\N)}$ to $\Q^\times$ induces ring homomorphisms $\mathrm{ev}_u:\mathcal R\to\Q$ and $\mathrm{ev}_u:\Q[\Z^{(\N)}]\to\Q$ ($X_t\mapsto u_t$ for $t<i$, $X_t\mapsto1$ for $t\ge i$).

\emph{Interpolation.} The map $V\to\Q^{E^i}$, $W\mapsto(\mathrm{ev}_uW)_u$, is injective: if $\mathrm{ev}_uW=0$ for all $u$, then $W'=\prod_{t<i}X_t^d\,W$ is a polynomial in $X_0,\dots,X_{i-1}$ of degree $\le2d$ in each variable vanishing on $E^i$; writing $W'=\sum_{k\le2d}c_kX_{i-1}^k$, for each $u'\in E^{i-1}$ the polynomial $\sum_kc_k(u')X_{i-1}^k$ has the $2d+1$ roots $E$, so $c_k(u')=0$, and $c_k=0$ by induction on $i$ (the statement: a polynomial in $X_0,\dots,X_{i-1}$ of degree $\le2d$ in each variable vanishing on $E^i$ is $0$; for $i=0$ it is a constant, equal to its value at the unique point of $E^0$; for $i\ge1$ the $c_k$ are polynomials in $X_0,\dots,X_{i-2}$ of degree $\le2d$ in each variable vanishing on $E^{i-1}$). Hence $W'=0$ and $W=\prod_{t<i}X_t^{-d}\,W'=0$. As $\dim V=|E^i|$, the map is bijective, so there are $\lambda_u\in\Q$ with
\[
 [W]_{\mathsf P}=\sum_{u\in E^i}\lambda_u\,\mathrm{ev}_uW\qquad(W\in V).
\]
\emph{Rank.} Let $A(x,y)=\sum_{m\in M}A_m(x)B_m(y)$ with $|M|\le a$. As $A(x,y)\in V$,
\[
 [A(x,y)]_{\mathsf P}=\sum_{u\in E^i}\lambda_u\sum_{m\in M}\mathrm{ev}_u\bigl(A_m(x)\bigr)\,\mathrm{ev}_u\bigl(B_m(y)\bigr),
\]
a sum of $|E^i|$ matrices of rank $\le|M|\le a$.
\end{proof}

\begin{lemma}[Deletion by two factorizations]\label{m4:lem:drop}
Let $\mathfrak F$ be flat at height $h$ on $[i,i+1)$, $c,m\in\N$ with $c+m\le h$, $Z,T$ finite and $\Phi,\Phi',E_0,E_1:Z\times T\times T\to\mathcal R_{<i}$ with
\[
 \Phi=\Phi'+E_0+E_1,\qquad|E_\nu(z,t,t')|_D\le2^m\quad(\nu\in\F).
\]
Assume that the tables $(t,(z,t'))\mapsto E_0(z,t,t')$ and $((z,t),t')\mapsto E_1(z,t,t')$ have factorizations of length $|T|/2^\Delta$. Then $\Phi\Longrightarrow_{i,1,c}\Phi'$.
\end{lemma}
\begin{proof}
Let $L$ be a test of type $(i,c,a)$ on $X\times Y\times Z\times T\times T$, with factorizations $L=\sum_{\mu\in M}F_\mu(x,t)G_\mu(y,z,t')$ and $L=\sum_{\mu\in M'}F'_\mu(x,z,t)G'_\mu(y,t')$, $|M|,|M'|\le a$, and let $E_0=\sum_{\nu\in N}A_\nu(t)B_\nu(z,t')$, $E_1=\sum_{\nu\in N'}A'_\nu(z,t)B'_\nu(t')$, $|N|,|N'|\le|T|/2^\Delta$. Then
\begin{gather*}
 (LE_0)(x,y)=\sum_{(\mu,\nu)\in M\times N}\Bigl(\sum_tF_\mu(x,t)A_\nu(t)\Bigr)\Bigl(\sum_{z,t'}G_\mu(y,z,t')B_\nu(z,t')\Bigr),\\
 (LE_1)(x,y)=\sum_{(\mu,\nu)\in M'\times N'}\Bigl(\sum_{z,t}F'_\mu(x,z,t)A'_\nu(z,t)\Bigr)\Bigl(\sum_{t'}G'_\mu(y,t')B'_\nu(t')\Bigr)
\end{gather*}
are factorizations of length $a|T|/2^\Delta$. By Lemma~\ref{lr:lem:test}, $L\Phi',LE_\nu\in\mathcal R_{<i}$ and $|LE_\nu(x,y)|_D\le2^{c+m}\le2^h$. Put $P=\mathcal T_i(LE_0)+\mathcal T_i(LE_1)$. Flatness gives $i\ge1$; Lemma~\ref{m4:lem:rank} with $\mathsf P=\mathsf P_i$ (Definition~\ref{od:def:laurent}(4)) and Lemma~\ref{pk:lem:trT} give
\[
 \operatorname{rank}P\le2(2Dh+1)^i\frac{a|T|}{2^\Delta}=\rho(h,i)\frac{a|T|}{2^\Delta}\le\rho(h,i+1)\frac{a|T|}{2^\Delta},\qquad\|P\|_\infty\le2\cdot2^h=2^{h+1}.
\]
By Lemma~\ref{od:lem:trunc}(a),(b) (flatness on $[i,i+1)$ and $L\Phi'\in\mathcal R_{<i}$),
\[
 \mathcal T_i(L\Phi)=\mathcal T_i(L\Phi')+P=\mathcal T_{i+1}(L\Phi')+P.
\]
Hence $\mathcal T_i(L\Phi)\equiv_{2\cdot2^{-s_0}}\mathcal T_{i+1}(L\Phi')+P$ (Lemma~\ref{od:lem:close}(d),(b)), that is $\mathcal T_i(L\Phi)\leadsto_{1,\rho(h,i+1)a|T|/2^\Delta}\mathcal T_{i+1}(L\Phi')$, which is~\eqref{od:eq:local} for $k=1$.
\end{proof}

For selection data (Definition~\ref{mc:def:sel}) at $\xi$ and $\omega:U\to\{\mathsf u,\mathsf s,\mathsf z\}$ write $\#_{\mathsf s}\omega=|\omega^{-1}(\mathsf s)|$, $\#_{\mathsf z}\omega=|\omega^{-1}(\mathsf z)|$. Comparing the coefficients of $\vartheta_0^{k_0}\vartheta_1^{k_1}$ in the polynomial ring $\mathcal R[\vartheta_0,\vartheta_1]$, the second identity of Definition~\ref{mc:def:sel} for all $k_0,k_1$ is equivalent to
\begin{equation}\label{m4:eq:gen}
 \sum_{y\in Y}L(y)\sum_{\omega:U\to\{\mathsf u,\mathsf s,\mathsf z\}}\vartheta_0^{\#_{\mathsf s}\omega}\vartheta_1^{\#_{\mathsf z}\omega}\prod_{v\in U}g_{yv}(\omega_v)=\sum_{a\in A}\vartheta_0^{n(\xi,a,0)}\vartheta_1^{n(\xi,a,1)}f'(\xi,a).
\end{equation}

\begin{lemma}[Rules for selection data]\label{m4:lem:sel}
Let $D\ge1$, $i,u,m,m'\in\N$ and $p$ an exponent datum; $\mathrm{Sel}$ means $\mathrm{Sel}_{D,i,p}$.
\begin{itemize}
\item[(a)] If $\mathrm{Sel}(u,m;f,f',n)$, $u\le u_1$ and $m\le m_1$, then $\mathrm{Sel}(u_1,m_1;f,f',n)$; for every $\xi$ the data can be chosen with $U=[u]$.
\item[(b)] If $\mathrm{Sel}(u,m;f,f',n)$ on $X$ and $\lambda:X'\to X$, then
\[
 \mathrm{Sel}\bigl(u,m;f\circ\lambda,(\xi',a)\mapsto f'(\lambda\xi',a),(\xi',a,\epsilon)\mapsto n(\lambda\xi',a,\epsilon)\bigr)\quad\text{on }X'.
\]
\item[(c)] Let $J$ be finite and $\mathrm{Sel}(u,m;f_j,f'_j,n_j)$ on $X$ with answer sets $A_j$ $(j\in J)$. Then on $X$ with answer set $\prod_jA_j$,
\[
 \mathrm{Sel}\Bigl(|J|u,|J|m;\ \xi\mapsto\prod_jf_j(\xi),\ (\xi,a)\mapsto\prod_jf'_j(\xi,a_j),\ (\xi,a,\epsilon)\mapsto\sum_jn_j(\xi,a_j,\epsilon)\Bigr).
\]
\item[(d)] Let $\mathrm{Sel}(u,m;f,f',n)$ on $X$ with answer set $A$, $B$ finite, $M:X'\times B\to\mathcal R_{<i}$ with $\sum_b|M(\xi',b)|_D\le2^{m'}$ for all $\xi'$, and $\lambda:X'\times B\to X$. Then on $X'$ with answer set $B\times A$,
\begin{multline*}
 \mathrm{Sel}\Bigl(u,m'+m;\ \xi'\mapsto\sum_bM(\xi',b)f(\lambda(\xi',b)),\ (\xi',(b,a))\mapsto M(\xi',b)f'(\lambda(\xi',b),a),\\
 (\xi',(b,a),\epsilon)\mapsto n(\lambda(\xi',b),a,\epsilon)\Bigr).
\end{multline*}
\end{itemize}
\end{lemma}
\begin{proof}
(a) Monotonicity is clear. Given data at $\xi$, fix an injection $U\hookrightarrow[u]$ and for $v\in[u]$ outside its image put $\mathsf I_{yv}=$ true and $g_{yv}=(1,0,0)$, a representation of a true statement at $i$ with parameters $p$ by~\eqref{cr:eq:rep} ($1+0+0=1$, $0\in2^{-b}\Z\cap2^\zeta\Z$, norms $\le1\le2^{m_p}$, $1,0\in\mathcal R_{[i,i+1)}$).

The products $\prod_v[\mathsf I_{yv}]$ do not change, and in~\eqref{m4:eq:gen} only $\omega$ with $\omega_v=\mathsf u$ at the new $v$ contribute, with the factor $1$ and the same counts.
(b) Take at $\xi'$ the data at $\lambda\xi'$.
(c) Fix $\xi$ and data $Y_j,U_j,L_j,\mathsf I^j,g^j$ at $\xi$. Put
\[
 \begin{gathered}
 Y=\prod_jY_j,\qquad U=\bigsqcup_jU_j,\qquad L(y)=\prod_jL_j(y_j),\\
 \mathsf I_{y,(j,v)}=\mathsf I^j_{y_jv},\qquad g_{y,(j,v)}=g^j_{y_jv}.
 \end{gathered}
\]
Then $|U|\le|J|u$, $L(y)\in\mathcal R_{<i}$ and $\sum_y|L(y)|_D\le\prod_j\sum_{y_j}|L_j(y_j)|_D\le2^{|J|m}$ (Lemma~\ref{od:lem:norm}(a),(d)); distributivity gives
\[
 \prod_jf_j(\xi)=\sum_yL(y)\prod_{(j,v)}[\mathsf I_{y,(j,v)}].
\]

Since $\omega\mapsto(\omega|_{U_j})_j$ is a bijection with $\#_{\mathsf s}\omega=\sum_j\#_{\mathsf s}\omega|_{U_j}$ and $\#_{\mathsf z}\omega=\sum_j\#_{\mathsf z}\omega|_{U_j}$, the left side of~\eqref{m4:eq:gen} for the new data is the product over $j$ of the left sides for the data $j$, hence equals
\begin{multline*}
 \prod_j\sum_{a_j\in A_j}\vartheta_0^{n_j(\xi,a_j,0)}\vartheta_1^{n_j(\xi,a_j,1)}f'_j(\xi,a_j)\\=\sum_{a}\vartheta_0^{\sum_jn_j(\xi,a_j,0)}\vartheta_1^{\sum_jn_j(\xi,a_j,1)}\prod_jf'_j(\xi,a_j).
\end{multline*}
(d) Fix $\xi'$ and choose by (a), for every $b\in B$, data $Y_b,[u],L_b,\mathsf I^b,g^b$ at $\lambda(\xi',b)$. Put
\[
 \begin{gathered}
 Y'=\bigsqcup_bY_b,\qquad L'(b,y)=M(\xi',b)L_b(y)\in\mathcal R_{<i},\\
 \mathsf I'_{(b,y)v}=\mathsf I^b_{yv},\qquad g'_{(b,y)v}=g^b_{yv}.
 \end{gathered}
\]
Then
\[
 \begin{aligned}
 \sum_{(b,y)}|L'(b,y)|_D&\le 2^m\sum_b|M(\xi',b)|_D\le2^{m'+m},\\
 \sum_b M(\xi',b)f(\lambda(\xi',b))&=\sum_{(b,y)}L'(b,y)\prod_v[\mathsf I'_{(b,y)v}].
 \end{aligned}
\]
Summing \eqref{m4:eq:gen} at $\lambda(\xi',b)$ with coefficients $M(\xi',b)$ gives the following expression for the new left side
\[
 \sum_{(b,a)}\vartheta_0^{n(\lambda(\xi',b),a,0)}\vartheta_1^{n(\lambda(\xi',b),a,1)}M(\xi',b)f'(\lambda(\xi',b),a).\qedhere
\]
\end{proof}

\begin{lemma}[Selection as a comparison]\label{m4:lem:selcmp}
Let $Z,T,A$ be finite, $X=Z\times T\times T$, $p=(e,b,\zeta,m_p)$ an exponent datum and $\mathrm{Sel}_{D,i,p}(u,m;f,f',n)$ on $X$ with answer set $A$. Let $\mathfrak F$ be flat at height $h$ on $[i,i+1)$, $c,\sigma\in\N$ with $c+m+u(m_p+2)+s_0\le h$, and $p$ balanced for $(h,u,\sigma)$. Then
\[
 f\Longrightarrow_{i,1,c}\Phi',\qquad\Phi'(\xi)=\sum_{a\in A}\bigl[n(\xi,a,0)\le\sigma,\ n(\xi,a,1)\le\sigma\bigr]f'(\xi,a).
\]
\end{lemma}
\begin{proof}
For $\xi\in X$ choose data $Y_\xi,[u],L_\xi,\mathsf I^\xi,g^\xi$ (Lemma~\ref{m4:lem:sel}(a)). Let $L$ be a test of type $(i,c,a_0)$ on $X'\times Y'\times Z\times T\times T$ and fix $(x,y)$. Put $\tilde Y=\{(\xi,y'):\xi\in X,\ y'\in Y_\xi\}$, $\tilde L(\xi,y')=L(x,y,\xi)L_\xi(y')\in\mathcal R_{<i}$; then $\sum_{\tilde Y}|\tilde L|_D\le\sum_\xi|L(x,y,\xi)|_D2^m\le2^{c+m}$.

Flatness gives $i\ge1$ and $H_{i-1}\le h=H_i$. Lemma~\ref{pk:lem:step} with $\tilde Y$, $U_0=[u]$, $c+m$ in place of $c$, $s=s_0$ (its conditions~\eqref{pk:eq:ineq} are our hypotheses) gives
\[
 \mathcal T_i\Bigl(\sum_\xi L(x,y,\xi)f(\xi)\Bigr)\equiv_{2\cdot2^{-s_0}}\mathcal T_{i+1}\Bigl(\sum_\xi L(x,y,\xi)\sum_{y'\in Y_\xi}L_\xi(y')\sum_{\omega\in\mathcal A_\sigma([u])}\prod_vg^\xi_{y'v}(\omega_v)\Bigr),
\]
using the first identity of Definition~\ref{mc:def:sel}. By its second identity,
\[
 \sum_{y'}L_\xi(y')\sum_{\omega\in\mathcal A_\sigma([u])}\prod_vg^\xi_{y'v}(\omega_v)=\sum_{k_0,k_1\le\sigma}\sum_a\bigl[n(\xi,a,0)=k_0,\ n(\xi,a,1)=k_1\bigr]f'(\xi,a)=\Phi'(\xi).
\]
Thus $\mathcal T_i(Lf)\equiv_{2\cdot2^{-s_0}}\mathcal T_{i+1}(L\Phi')$ entrywise, and Lemma~\ref{lr:lem:leadsto}(a) gives~\eqref{od:eq:local} with $k=1$.
\end{proof}

\begin{lemma}[Two selection steps]\label{m4:lem:two}
Let $Z_0,T_0,Y_0,A_1,A_2$ be finite, $X$ a set, $p$ an exponent datum, $u,m,m',c,\sigma\in\N$, $f:X\to\mathcal R$, $F_1:X\times A_1\to\mathcal R$, $G:(X\times A_1)\times A_2\to\mathcal R$ and $n_\nu:A_\nu\times\F\to\N$ $(\nu=1,2)$ with
\[
 \mathrm{Sel}_{D,i,p}\bigl(u,m;f,F_1,(\xi,a_1,\epsilon)\mapsto n_1(a_1,\epsilon)\bigr),\qquad\mathrm{Sel}_{D,i+1,p}\bigl(u,m;F_1,G,((\xi,a_1),a_2,\epsilon)\mapsto n_2(a_2,\epsilon)\bigr)
\]
on $X$ and on $X\times A_1$. Assume that $\mathfrak F$ is flat at height $h$ on $[i,i+2)$, $|A_1|\le2^{m'}$, $c+|Y_0|(m'+m+u(m_p+2))+s_0\le h$ and $p$ is balanced for $(h,|Y_0|u,\sigma)$, and let $\rho:Z_0\times T_0\times T_0\to X^{Y_0}$. For $a\in A_\nu^{Y_0}$ let $\mathsf N_\nu(a)$ mean $\sum_{y}n_\nu(a(y),\epsilon)\le\sigma$ for $\epsilon\in\F$. Then, with $\rho_y=\rho(z,t,t')_y$,
\[
 \prod_{y\in Y_0}f(\rho_y)\ \Longrightarrow_{i,2,c}\ \sum_{a_1\in A_1^{Y_0}}\sum_{a_2\in A_2^{Y_0}}\bigl[\mathsf N_1(a_1)\wedge\mathsf N_2(a_2)\bigr]\prod_{y\in Y_0}G\bigl((\rho_y,a_1(y)),a_2(y)\bigr).
\]
\end{lemma}
\begin{proof}
\emph{First step.} Lemma~\ref{m4:lem:sel}(b) for $\xi'\mapsto\rho(\xi')_y$ and (c) over $y\in Y_0$ give on $Z_0\times T_0\times T_0$, with answer set $A_1^{Y_0}$,
\[
 \mathrm{Sel}_{D,i,p}\Bigl(|Y_0|u,|Y_0|m;\ \prod_yf(\rho_y),\ (\xi',a_1)\mapsto\prod_yF_1(\rho_y,a_1(y)),\ (\xi',a_1,\epsilon)\mapsto\sum_yn_1(a_1(y),\epsilon)\Bigr).
\]
$\mathfrak F$ is flat at height $h$ on $[i,i+1)$ and $c+|Y_0|m+|Y_0|u(m_p+2)+s_0\le h$; Lemma~\ref{m4:lem:selcmp} gives $\prod_yf(\rho_y)\Longrightarrow_{i,1,c}\Phi_1$, $\Phi_1=\sum_{a_1}[\mathsf N_1(a_1)]\prod_yF_1(\rho_y,a_1(y))$.

\emph{Second step.} Lemma~\ref{m4:lem:sel}(b),(c) on $(X\times A_1)^{Y_0}$ give
\[
 \mathrm{Sel}_{D,i+1,p}\Bigl(|Y_0|u,|Y_0|m;\ \zeta\mapsto\prod_yF_1(\zeta_y),\ (\zeta,a_2)\mapsto\prod_yG(\zeta_y,a_2(y)),\ (\zeta,a_2,\epsilon)\mapsto\sum_yn_2(a_2(y),\epsilon)\Bigr).
\] Apply Lemma~\ref{m4:lem:sel}(d) with $B=A_1^{Y_0}$, $M(\xi',a_1)=[\mathsf N_1(a_1)]\in\mathcal R_{<i+1}$, $\sum_{a_1}|M(\xi',a_1)|_D\le|A_1|^{|Y_0|}\le2^{|Y_0|m'}$ and $\lambda(\xi',a_1)=(y\mapsto(\rho(\xi')_y,a_1(y)))$: on $Z_0\times T_0\times T_0$ with answer set $A_1^{Y_0}\times A_2^{Y_0}$,
\begin{multline*}
 \mathrm{Sel}_{D,i+1,p}\Bigl(|Y_0|u,|Y_0|(m'+m);\ \Phi_1,\ (\xi',(a_1,a_2))\mapsto[\mathsf N_1(a_1)]\prod_yG((\rho_y,a_1(y)),a_2(y)),\\ (\xi',(a_1,a_2),\epsilon)\mapsto\sum_yn_2(a_2(y),\epsilon)\Bigr).
\end{multline*}
$\mathfrak F$ is flat at height $h$ on $[i+1,i+2)$ and $c+|Y_0|(m'+m)+|Y_0|u(m_p+2)+s_0\le h$; Lemma~\ref{m4:lem:selcmp} at $i+1$ gives $\Phi_1\Longrightarrow_{i+1,1,c}$ the right side of the claim. Lemma~\ref{lr:lem:local}(b) composes the two steps.
\end{proof}

For finite sets $Q,\Lambda,S$ put $\hat\Lambda=\Lambda\sqcup(\{0,1\}\times S)$ and $\mathcal G=G_T\times Q$. For $z:G_T\to\F^{Q\times\Lambda}$ and $u,v:G_T\to\F^{Q\times S}$ the \emph{slices} $x_t=x_t(z,u,v)\in\F^{\hat\Lambda}$ $(t=(g,q)\in\mathcal G)$ are
\[
 x_t(\lambda)=z(g)_{q,\lambda},\qquad x_t(0,\varsigma)=u(g)_{q,\varsigma},\qquad x_t(1,\varsigma)=v(g)_{q,\varsigma}\qquad(\lambda\in\Lambda,\ \varsigma\in S).
\]
For $h'\in\F$ let $\mathrm{sd}_{h'}:\hat\Lambda\to\F$ be $1$ exactly on $\{h'\}\times S$.

\begin{lemma}[Deletion of the terms violating a condition]\label{m4:lem:del}
Let $Q,\Lambda,S,A,\mathrm N$ be finite, $\mathfrak F$ flat at height $h$ on $[i,i+1)$, $c,m,m'\in\N$, $G:\F^{\hat\Lambda}\times A\to\mathcal R_{<i}$ with $|G(\hat z,a)|_D\le2^m$, $|A|\le2^{m'}$, $c+|\mathcal G|(m'+m)\le h$, $\mathrm{nm}:\F^{\hat\Lambda}\times A\to\F^{\mathrm N}$ and $b:\F^{\mathrm N}\times\F\to\R$ such that for all $\mu,h'$ the map $\Psi_\mu(\hat z)=\sum_a[\mathrm{nm}(\hat z,a)=\mu]G(\hat z,a)$ has length $\le2^{b(\mu,h')}$ across $\mathrm{sd}_{h'}$.

Let $\mathsf P_1,\mathsf P_2$ be conditions on $(\F^{\hat\Lambda})^{\mathcal G}\times A^{\mathcal G}$ with $\mathsf P_\nu(\hat z,a)\Leftrightarrow\mathsf P_\nu(\hat z',a')$ whenever $\mathrm{nm}(\hat z_t,a_t)=\mathrm{nm}(\hat z'_t,a'_t)$ for all $t$, and assume that, whenever $\mathsf P_1(\hat z,a)$, not $\mathsf P_2(\hat z,a)$ and $G(\hat z_t,a_t)\ne0$ for all $t$, with $\mu_t=\mathrm{nm}(\hat z_t,a_t)$,
\begin{equation}\label{m4:eq:delb}
 \sum_{t\in\mathcal G}\bigl(b(\mu_t,0)+b(\mu_t,1)\bigr)\le2\bigl(|Q||S|2^T-\Delta-|\mathcal G||\mathrm N|\bigr).
\end{equation}
Then on $Z=(\F^{Q\times\Lambda})^{G_T}$ and the state set $\mathbb T=(\F^{Q\times S})^{G_T}$, with $x=(x_t(z,u,v))_t$,
\[
 \sum_{a\in A^{\mathcal G}}[\mathsf P_1(x,a)]\prod_tG(x_t,a_t)\ \Longrightarrow_{i,1,c}\ \sum_{a\in A^{\mathcal G}}[\mathsf P_1(x,a)\wedge\mathsf P_2(x,a)]\prod_tG(x_t,a_t).
\]
\end{lemma}
\begin{proof}
Put $B=|Q||S|2^T-\Delta-|\mathcal G||\mathrm N|$, $\delta(\hat z,a)=[\sum_tb(\mu_t,1)\le\sum_tb(\mu_t,0)]$ and $\mathsf P^{h'}=\mathsf P_1\wedge\neg\mathsf P_2\wedge(\delta=h')$ $(h'\in\F)$; $\mathsf P^{h'}$ depends only on $(\mu_t)_t$.

If $\mathsf P^{h'}(\hat z,a)$ and $G(\hat z_t,a_t)\ne0$ for all $t$, then by~\eqref{m4:eq:delb} and the choice of $\delta$,
\[
 \sum_tb(\mu_t,h')\le\frac12\sum_t(b(\mu_t,0)+b(\mu_t,1))\le B.
\]
Lemma~\ref{mc:lem:prodcut} (with $\mathcal G,\hat\Lambda,\mathrm{sd}_{h'},b(\cdot,h'),\mathsf P^{h'}$) shows that
\[
 E^{h'}(\hat z)=\sum_a[\mathsf P^{h'}(\hat z,a)]\prod_tG(\hat z_t,a_t)\qquad(\hat z\in\F^{\mathcal G\times\hat\Lambda})
\]
has length $\le2^{B+|\mathcal G||\mathrm N|}=2^{|Q||S|2^T-\Delta}=|\mathbb T|/2^\Delta$ across $(t,\hat\lambda)\mapsto\mathrm{sd}_{h'}(\hat\lambda)$. The digits of $x$ on the side $1$ of $\mathrm{sd}_1$ are exactly the digits of $v$, and the others those of $(z,u)$; for $\mathrm{sd}_0$ the side $1$ consists of the digits of $u$.

Hence $E_{h'}(z,u,v)=E^{h'}(x)$ has factorizations of length $|\mathbb T|/2^\Delta$ of $((z,u),v)\mapsto E_1$ and $(u,(z,v))\mapsto E_0$. Splitting each summand by $\mathsf P_2$ and $\delta$, $\Phi=\Phi'+E_0+E_1$ for the two sides $\Phi,\Phi'$ of the claim.

All of $\Phi,\Phi',E_0,E_1$ are sums over $a$ of products of values in $\mathcal R_{<i}$ with indicators, and by Lemma~\ref{od:lem:norm}(b) their norms are $\le|A|^{|\mathcal G|}2^{m|\mathcal G|}\le2^{|\mathcal G|(m'+m)}$. Lemma~\ref{m4:lem:drop} with $|\mathcal G|(m'+m)$ in place of $m$ gives the claim.
\end{proof}

\begin{lemma}[Size of a count over all sites]\label{m4:lem:cnt}
Let $\mathcal V$ be a table family, $\iota,K$ finite with $|K|\le2^T$, $a:\F^\iota\to\F^K$ with unary coordinates and $\sigma\in\N$. Then $x\mapsto\bigl[\sum_{g\in G_T}\mathrm{wt}(a(x(g)))\le\sigma\bigr]$ on arrays $x:G_T\to\F^\iota$ is a translated formula of size $\le40(|K|+(T+1)^2)$ over $\mathcal V$.
\end{lemma}
\begin{proof}
Put
\[
 W'=2T+1,\qquad n(x)=\sum_g\mathrm{wt}(a(x(g)))\le2^T|K|\le4^T<2^{W'}.
\]
If $K=\emptyset$ or $\sigma\ge2^{W'}$, the map is $\equiv1$, a translated formula without auxiliary digits and factors. Otherwise we build a site program on $\iota$ (Definition~\ref{b2:def:prog}): the gates $\mathbf0,\mathbf1$; for $k\in K$ with $a(y)_k=\phi_k(y_{\mu(k)})$ a gate $y_k$ with $\mathrm{op}_k(w_0,w_1)=\phi_k(w_0)$ and references $(0,\mu(k))$ ($|K|$ gates); by Lemma~\ref{b2:lem:global}(a) for the $|K|$ registers $(y_k)$ of width $1$, at most $30|K|$ gates and a register with value $\mathrm{wt}(a(x(g)))<2^{W'}$, whose first $W'$ references, completed by references $(0,\mathbf0)$, form a register $R$ of width $W'$ with the same value; by Lemma~\ref{b2:lem:global}(b), $5W'T$ gates and a register with value $\sum_{g'}R(g')\bmod2^{W'}=n(x)$ at every site; by Lemma~\ref{b2:lem:arith}(b) with the constant register $\sigma$ of width $W'$, $6W'$ gates and a gate $\gamma$ with value $[n(x)\le\sigma]$ at every site.

With the single ternary factor $[w_0=1]$ reading $\gamma$ at offset $0$ and no auxiliary digits, Lemma~\ref{b2:lem:gates} gives $\prod_g[\gamma(g)=1]=[n(x)\le\sigma]$ as a translated formula of size
\[
 \le3+31|K|+5W'T+6W'=31|K|+10T^2+17T+9\le40\bigl(|K|+(T+1)^2\bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mc:inp:dense}]
Put $\Lambda=J\times R_\Theta$, $S_J=J\times\Xi$, so that $Z=Z(J,\Theta)=\Lambda\sqcup(\{0,1\}\times S_J)=\hat\Lambda$, $\mathcal G=G_T\times Q$ and $M=2^TWN$. The digits of $\mathsf{Loc}_{Q,J,\Theta,\Xi}$ are $Q\times\Lambda$, and for $z:G_T\to\F^{Q\times\Lambda}$, $u,v:G_T\to\F^{Q\times S_J}$ with slices $x_t$,
\begin{equation}\label{m4:eq:loc}
 \mathsf{Loc}_{Q,J,\Theta,\Xi}(z)\,[u=v]=\prod_{t\in\mathcal G}f(x_t),\qquad f(\xi)=\mathsf m_J(c,y)\,[t_0=t_1]\quad(\xi=(c,y,t_0,t_1)\in\F^Z).
\end{equation}
\emph{Data.} As $|J|\le N\le2^k$, $|\Theta|\le\tau$, $2k\le\tau$ and $C(\tau+1)\le E(\tau+1)\le w$, Definition~\ref{mc:def:len} gives $A_1,A_2,J',Y,\mathrm N,F_1,G,r,f_1,f_2,\mathrm{nm}$ with (a)--(f). Let $\mathsf P$ be the condition of the hypothesis for $J'$ ($|J'|\le100(x+2)^2N$ by (a)) and $g(y')=[\mathsf P((g',q,j)\mapsto y'(g')_{q,j,\mathrm{act}})]\,\mathsf{Loc}_{Q,J',[\tau+C],[w]}(y')$, so $\mathrm{Box}_{h,i+3}(p',g)$.

Put $\mathfrak A=A_1\sqcup A_2$ and $G^\sharp(\zeta)=G(\zeta)\mathsf m_{J'}(r(\zeta))$ for $\zeta\in\F^{Z\sqcup\mathfrak A}$. As $C\le E$ and $1\le E$: $|A_1|+|A_2|\le ENw$, $|Y|\le EN$, $|\mathrm N|\le EN(\tau+1)\le Nw$, $G^\sharp(\zeta)\in\mathcal R_{[i,i+2)}$ and $|G^\sharp(\zeta)|_D\le2^{EN(s+w)}$. Further $|\mathcal G|\le2^TW$. Fix $c$ with $c+m2^T+s_0\le h$. The last hypothesis gives
\begin{equation}\label{m4:eq:room}
 c+|\mathcal G|\bigl(ENw+EN(s+w)+EN(m_p+2)\bigr)+s_0\le c+2^Tm+s_0\le h .
\end{equation}
\emph{Step 1: two selection steps.} By Definition~\ref{mc:def:len}(c),(d) and Lemma~\ref{m4:lem:sel}(a) ($N\le EN$, $CN\le EN$, $CNw\le EN(s+w)$), $\mathrm{Sel}_{D,i,p}(EN,EN(s+w);f,F_1,n_1)$ on $\F^Z$ with answer set $\F^{A_1}$ and $\mathrm{Sel}_{D,i+1,p}(EN,EN(s+w);F_1,((\xi,a_1),a_2)\mapsto G^\sharp(\xi\sqcup a_1\sqcup a_2),n_2)$ on $\F^Z\times\F^{A_1}$ with answer set $\F^{A_2}$, where $n_\nu(a_\nu,\epsilon)=\mathrm{wt}(a_\nu\circ f_\nu(\epsilon,\cdot))$.

Apply Lemma~\ref{m4:lem:two} with $Y_0=\mathcal G$, $\rho(z,u,v)=(x_t)_t$, $u=EN$, $m=EN(s+w)$, $m'=ENw$ ($|\F^{A_1}|=2^{|A_1|}\le2^{ENw}$) and $\sigma$: $\mathfrak F$ is flat at height $h$ on $[i,i+2)$, \eqref{m4:eq:room} holds, and $p$ is balanced for $(h,|\mathcal G|EN,\sigma)$ since $|\mathcal G|EN\le2^TWEN$ and the two inequalities of~\eqref{it:eq:bal} persist when $u$ decreases.

Identifying $(a_1,a_2)\in(\F^{A_1})^{\mathcal G}\times(\F^{A_2})^{\mathcal G}$ with $a\in(\F^{\mathfrak A})^{\mathcal G}$, \eqref{m4:eq:loc} gives
\begin{gather*}
 \mathsf{Loc}(z)[u=v]\Longrightarrow_{i,2,c}\Phi_1=\sum_{a}[\mathsf P_1(a)]\prod_{t\in\mathcal G}G^\sharp(x_t\sqcup a_t),\\ \mathsf P_1(a):\Leftrightarrow\sum_t\mathrm{wt}(a_t\circ f_\nu(\epsilon,\cdot))\le\sigma\ \ (\nu\in\{1,2\},\ \epsilon\in\F).
\end{gather*}
\emph{Step 2: deletion.} Let $\mathsf P_2(x,a)$ mean $\mathsf P\bigl((g,q,j)\mapsto r(x_{(g,q)}\sqcup a_{(g,q)})_{j,\mathrm{act}}\bigr)$. Apply Lemma~\ref{m4:lem:del} at $i+2$ with $Q,\Lambda,S_J$, $A=\F^{\mathfrak A}$, $G^\sharp$, $m=EN(s+w)$, $m'=ENw$, $\mathrm{nm}$, $b(\mu,h')=b_{h'}$ of Definition~\ref{mc:def:len}(f) for $\mu$, and $\mathsf P_1,\mathsf P_2$. $\mathfrak F$ is flat at height $h$ on $[i+2,i+3)$, $c+|\mathcal G|(m'+m)\le h$ by~\eqref{m4:eq:room}, the lengths are Definition~\ref{mc:def:len}(f), and $\mathsf P_1,\mathsf P_2$ depend only on $(\mathrm{nm}(x_t\sqcup a_t))_t$ by Definition~\ref{mc:def:len}(e).

For~\eqref{m4:eq:delb} let $\mathsf P_1(a)$, not $\mathsf P_2(x,a)$, $G^\sharp(x_t\sqcup a_t)\ne0$ for all $t$, and put $\mathrm{ac}(t)=\mathrm{wt}(r(x_t\sqcup a_t)_{\cdot,\mathrm{act}})$, $\mathrm{fl}(t)=\sum_{\epsilon}(\mathrm{wt}(a_t\circ f_1(\epsilon,\cdot))+\mathrm{wt}(a_t\circ f_2(\epsilon,\cdot)))$.

By Definition~\ref{mc:def:len}(f), $b(\mu_t,0)+b(\mu_t,1)\le2|J|xw+9Nw-\frac14w\,\mathrm{ac}(t)+2(x+2)w\,\mathrm{fl}(t)$; as $\mathsf P$ fails, $\sum_t\mathrm{ac}(t)>64NW2^T=64M$; $\mathsf P_1$ gives $\sum_t\mathrm{fl}(t)\le4\sigma$; and $8(x+2)\sigma\le M$, $|\mathcal G|N\le M$, $\Delta\le Mw$, $|\mathcal G||\mathrm N|\le2^TW\cdot Nw=Mw$.

Lemma~\ref{mc:lem:count} with $\mathcal G$, $|J|xw$ in place of $S$ and $\nu=|\mathcal G||\mathrm N|$ gives~\eqref{m4:eq:delb}, since $|\mathcal G||J|xw=|Q||S_J|2^T$. Hence $\Phi_1\Longrightarrow_{i+2,1,c}\Phi_2=\sum_a[\mathsf P_1(a)\wedge\mathsf P_2(x,a)]\prod_tG^\sharp(x_t\sqcup a_t)$, and Lemma~\ref{lr:lem:local}(b) gives $\mathsf{Loc}(z)[u=v]\Longrightarrow_{i,3,c}\Phi_2$.

\emph{Step 3: the succeeding box.} Let $\mathfrak a=Q\times\mathfrak A$; $\omega:G_T\to\F^{\mathfrak a}$ corresponds bijectively to $a\in(\F^{\mathfrak A})^{\mathcal G}$ by $a_{(g,q)}=\omega(g)_{q,\cdot}$. On arrays $x\sqcup \omega$ (digits $(Q\times\Lambda)\sqcup(\{0,1\}\times Q\times S_J)\sqcup\mathfrak a$) put
\begin{gather*}
 L_\ast(x\sqcup \omega)=[\mathsf P_1(a)]\prod_{t\in\mathcal G}G(x_t\sqcup a_t),\\ r_\ast\bigl(x(g)\sqcup \omega(g)\bigr)_{q,j,d}=r(x_{(g,q)}\sqcup a_{(g,q)})_{j,d}\quad((q,j,d)\in Q\times J'\times R').
\end{gather*}
As $\prod_t\mathsf m_{J'}(r(x_t\sqcup a_t))=\mathsf{Loc}_{Q,J',[\tau+C],[w]}(r_\ast\circ(x\sqcup \omega))$, $\Phi_2=\sum_{\omega}L_\ast(x\sqcup \omega)\,g(r_\ast\circ(x\sqcup \omega))$. By Definition~\ref{mc:def:len}(b), $r_\ast$ has unary coordinates, $L_\ast(x\sqcup \omega)\in\mathcal R_{<i+3}$ and $|L_\ast|_D\le2^{|\mathcal G|EN(s+w)}\le2^{m2^T}$ (as $WEN(s+w)\le m$).

Size: $[\mathsf P_1(a)]$ is the product over $(\nu,\epsilon)$ of $[\sum_g\mathrm{wt}((\omega(g)_{q,f_\nu(\epsilon,y)})_{(q,y)\in Q\times Y})\le\sigma]$ with $|Q\times Y|\le WEN\le2^T$, a translated formula of size $\le4\cdot40(WEN+(T+1)^2)$ (Lemma~\ref{m4:lem:cnt}, Lemma~\ref{bx:lem:calc}(c)); the map $x(g)\sqcup \omega(g)\mapsto\prod_qG(x_{(g,q)}\sqcup a_{(g,q)})$ has size $\le|Q|EN(s+w)\le WEN(s+w)$ over $\mathcal V$ (Definition~\ref{mc:def:len}(b), Lemma~\ref{c2:lem:digit}(i),(ii)), so Lemma~\ref{bx:lem:calc}(e),(c) make $L_\ast$ a translated formula of size $s_\ast\le4\cdot10^5(WEN+(T+1)^2)+WEN(s+w)$, i.e.\ of translated size $s_\ast$ with $0$ parameters.

Lemma~\ref{cf:lem:boxcomp} with $\iota=Q\times\Lambda$, the states $Q\times S_J$, $A=\mathfrak a$, $e=3$, $m$, $L_\ast$, $r_\ast$, $f=\mathsf{Loc}_{Q,J,\Theta,\Xi}$ and $g$ (its comparison hypothesis is Steps~1--2 for every $c$ with $c+m2^T+s_0\le h$) gives
\[
 \mathrm{Box}_{h,i}\bigl((3,m+|\mathfrak a|,s_\ast+|\mathfrak a|,0,|Q||S_J|)+p',\ \mathsf{Loc}_{Q,J,\Theta,\Xi}\bigr).
\]
Since $|\mathfrak a|\le WENw$ and $|Q||S_J|\le WNxw$, Lemma~\ref{cf:lem:boxmono} gives the claim.
\end{proof}

\paragraph{Proof of Proposition~\ref{m4:inp:assemble}}
In this paragraph, we prove Proposition~\ref{m4:inp:assemble}. We record the mate involution of a matched record datum (Lemma~\ref{m5:lem:mate}), two rules for selection data and one rule for lengths (Lemma~\ref{m5:lem:rules}), build from the division of the states (Definition~\ref{mb:def:st}) and the host data (Definition~\ref{m4:def:host}) the objects of Definition~\ref{mc:def:len} (Definition~\ref{m5:con:data}), split the matching indicator of the new records (Lemma~\ref{m5:lem:split}), and verify (a)--(f) of Definition~\ref{mc:def:len}.

We use the rules for selection data of Lemma~\ref{m4:lem:sel}, for sizes of Lemma~\ref{c2:lem:digit}, for norms of Lemma~\ref{od:lem:norm} and for lengths of Lemma~\ref{mb:lem:fac}. In \cite{abcQ} this is \S42.6 with \cite[(446)]{abcQ}.

\begin{lemma}[Mate involution]\label{m5:lem:mate}
Let $(c,v)$ be a record datum on $J$ with $\mathrm{Mt}(c)$ (Definition~\ref{od:def:records}). For active $j$ let $\pi_cj$ be the mate of $j$ of the opposite side, and $\pi_cj=j$ for inactive $j$. Then $\pi_c$ is an involution, $\pi_cj\ne j$ for active $j$, and the mates of an active $j$ are $j,\pi_cj$.

If $b:J\to\F$ satisfies $b_j=1\Rightarrow c_j(\mathrm{act})=1$ and $b\circ\pi_c=b$, and $c^b$ is $c$ with the activity replaced by $b$, then $\mathrm{Mt}(c^b)$ and, for all words $v'$ on $J$,
\[
 \mathsf m_J(c^b,v')=\bigl[v'_j=v'_{\pi_cj}\ \text{whenever}\ b_j=1\bigr],\qquad
 \mathrm{wt}(b)\le2\,\mathrm{wt}\bigl(j\mapsto b_j\,c_j(\mathrm{side})\bigr).
\]
\end{lemma}
\begin{proof}
For active $j$, $\pi_cj$ exists and every mate of $j$ is $j$ or $\pi_cj$, so $\pi_cj$ is unique; it is $\ne j$ (opposite side) and active, and $j$ is a mate of $\pi_cj$ of the opposite side, so $\pi_c\pi_cj=j$. Mates of $c^b$ are mates of $c$. If $b_j=1$, then $j$ is active, $b_{\pi_cj}=b_j=1$, so $\pi_cj$ is a mate of $j$ in $c^b$ of the opposite side and every mate of $j$ in $c^b$ lies in $\{j,\pi_cj\}$.

This gives $\mathrm{Mt}(c^b)$ and the formula for $\mathsf m_J$. Finally $\pi_c$ maps $\{j:b_j=1,\ c_j(\mathrm{side})=0\}$ injectively into $\{j:b_j=1,\ c_j(\mathrm{side})=1\}$.
\end{proof}

\begin{lemma}\label{m5:lem:rules}
Let $D\ge1$, $i,u,m\in\N$, $p$ an exponent datum and $\mathrm{Sel}=\mathrm{Sel}_{D,i,p}$.
\begin{itemize}
\item[(a)] $\mathrm{Sel}(u,m;f,f',n)$ on $X$ holds iff it holds on every one-point set $\{\xi\}\subseteq X$; it holds if $f(\xi)=0$ and $f'(\xi,\cdot)=0$; it is unchanged if $n(\xi,a,\cdot)$ is changed only at $(\xi,a)$ with $f'(\xi,a)=0$; and it is unchanged if the answer set $A$ is replaced by $A'$ through a bijection $\beta:A\to A''\subseteq A'$, with $f'(\xi,\beta a)=f'(\xi,a)$, $n(\xi,\beta a,\cdot)=n(\xi,a,\cdot)$ and $f'=0$ on $X\times(A'\setminus A'')$.
\item[(b)] Let $Y'$ be finite, $g:X\times A\to\F^{\F\times Y'}$ and $n(\xi,a,\epsilon)=\mathrm{wt}(g(\xi,a)(\epsilon,\cdot))$. If $\mathrm{Sel}(u,m;f,f',n)$ with answer set $A$, then $\mathrm{Sel}(u,m;f,f'',n'')$ with answer set $A\times\F^{\F\times Y'}$, where $f''(\xi,(a,e))=[e=g(\xi,a)]f'(\xi,a)$ and $n''(\xi,(a,e),\epsilon)=\mathrm{wt}(e(\epsilon,\cdot))$.
\item[(c)] Let $\mathrm{sd}:\Lambda\to\{0,1\}$, $\mathrm{sd}':\Lambda'\to\{0,1\}$ and let $F:\F^{\Lambda\sqcup\Lambda'}\to\mathcal R$ have length $\le2^b$ across $\mathrm{sd}\sqcup\mathrm{sd}'$. Then $y\mapsto\sum_{v\in\F^{\Lambda'}}F(y\sqcup v)$ has length $\le2^b$ across $\mathrm{sd}$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Definition~\ref{mc:def:sel} is a condition at each $\xi$; for $f(\xi)=0=f'(\xi,\cdot)$ take $Y=U=\emptyset$; the right side of the second identity does not see $n$ where $f'=0$; it is a sum over $A$ of terms in $f'(\xi,a)$ and $n(\xi,a,\cdot)$, which is invariant under $\beta$ and under adding answers with $f'=0$. (b) Take the data of $\mathrm{Sel}(u,m;f,f',n)$; $\sum_{(a,e)}[\mathrm{wt}(e(\epsilon,\cdot))=k_\epsilon\ (\epsilon\in\F)][e=g(\xi,a)]f'(\xi,a)=\sum_a[n(\xi,a,\epsilon)=k_\epsilon\ (\epsilon\in\F)]f'(\xi,a)$. (c) Write $v=v_0\sqcup v_1$, $y=y_0\sqcup y_1$ by sides and $F(y\sqcup v)=\sum_{\ell\in M}P_\ell(y_0,v_0)Q_\ell(y_1,v_1)$, $|M|\le2^b$. Then
\[
 \sum_vF(y\sqcup v)=\sum_\ell\bigl(\sum_{v_0}P_\ell(y_0,v_0)\bigr)\bigl(\sum_{v_1}Q_\ell(y_1,v_1)\bigr).
\]
\end{proof}

\emph{Setting.} Fix $x,C_1\in\N$ and put $C=2000(x+2)^2(C_1+1)$. Let $\mathcal V,D,i,w,s,p$ be as in Proposition~\ref{m4:inp:assemble}, $A_0,A_1$ as in Definition~\ref{mb:def:st} for $\mathrm{Div}^{\rm st}_{D,i}(p;x,w,s)$, and $J,\Theta,N,k,\tau$ as in Definition~\ref{mc:def:len} with $|J|\le N\le2^k$, $|\Theta|\le\tau$, $2k\le\tau$, $C(\tau+1)\le w$. Then
\begin{equation}\label{m5:eq:const}
 C\ge\max\bigl(3x+8+C_1,\ 100(x+2)^2\bigr),\qquad w\ge C+\tau\ge\max\bigl(3x+7,\ \tau+C_1+2\bigr),\qquad C_1(\tau+1)\le w .
\end{equation}
Write $\Pi=\{e_0,e_1\}\sqcup[x+1]$ with $e_0=e_S$, $e_1=e_Z$, $\Xi=\Xi_x$, $K=\{0,1\}\times[x+2]$ $(|K|=2(x+2))$, $\Lambda_u=\Pi\sqcup K\sqcup(\Pi\times[w])$ (elements $u=(a,m,\theta)$), $\Sigma=\Sigma_x$; so $\Lambda_{\rm st}=\Lambda_u\sqcup\Xi\sqcup\Sigma\sqcup(\{0,1\}\times\Xi)$, $|\Lambda_u|=3x+7+(x+3)w$ and $|\Sigma|=(x+1)(x+2)w$.

For $\kappa=(h,d)\in K$ and $\sigma\in\F^\Sigma$ let $\sigma(\kappa)=\sigma(h,d,\cdot,\cdot)\in\F^{\Xi_d}$. For $d\in[x+2]$ let $G_d$ be the map of Definition~\ref{m4:def:host} for $\mathrm H_{D,i+1,p}(x+1,d,w,s,2(x+2),C_1)$ and $(J,\Theta,N,k,\tau)$ (admissible by~\eqref{m5:eq:const}); here $J^\natural=J\times((\F\times\F)\sqcup[4x+10])$ and the host records $\psi\in\F^{J^\natural\times R'_1}$ have the digits $R'_1=\{\mathrm{act},\mathrm{side}\}\sqcup[\tau+C_1]\sqcup[w]$. Put $\gamma=Nw/(2(x+2))$; with $q=2(x+2)$ and $x+1$ in place of $x$, Definition~\ref{m4:def:host}(e) for $G_d$ reads
\begin{equation}\label{m5:eq:beta}
 \beta=\mathrm{wt}(c_{\cdot,\mathrm{act}})\Bigl(\frac{dw}2+2w\Bigr)+\gamma+\beta'(\alpha),\qquad \beta'(\alpha)=(x+2)w\,\#\{(j,b,\epsilon):\alpha(j,(b,\epsilon))=1\}-\frac{w\,\mathrm{wt}(\alpha)}4 .
\end{equation}

\begin{definition}[The assembled data]\label{m5:con:data}
In the setting above let
\begin{gather*}
 Y=J\sqcup(K\times J\times\F),\qquad J'=\bigl((\{\ast\}\sqcup\Pi)\times J\bigr)\sqcup(K\times J^\natural),\\
 A_1=\bigl(J\times(\Lambda_u\sqcup\Sigma)\bigr)\sqcup(\F\times Y),\qquad A_2=(K\times J^\natural\times R'_1)\sqcup(\F\times Y),\\
 \mathrm N=\bigl(J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\Theta)\bigr)\sqcup(J\times(\Pi\sqcup K))\sqcup(K\times J^\natural)\sqcup(\{1,2\}\times\F\times Y),
\end{gather*}
and $f_\nu(\epsilon,y)=(\epsilon,y)\in\F\times Y\subseteq A_\nu$. Write $z=(c,y,t_0,t_1)\in\F^Z$ (record datum $(c,y)$ on $J$, states $t_0,t_1$; $t_j=(t_0(j),t_1(j))\in\F^{\{0,1\}\times\Xi}$), $a_1=((u_j,\sigma_j)_{j\in J},e^1)$ with $u_j=(a_j,m_j,\theta_j)\in\F^{\Lambda_u}$, $\sigma_j\in\F^\Sigma$, $e^1\in\F^{\F\times Y}$, and $a_2=((\psi_\kappa)_{\kappa\in K},e^2)$ with host records $\psi_\kappa\in\F^{J^\natural\times R'_1}$, $e^2\in\F^{\F\times Y}$. Define:
\begin{enumerate}
\item the record factor $E_j(\zeta)=E(c_j,u_j,\sigma_j,y_j,t_j)$, where
\[
 E(c_j,u,\sigma,y_j,t_j)=\begin{cases}A_0(u,y_j,\sigma,t_j)&c_j(\mathrm{act})=c_j(\mathrm{side})=1,\\ A_1(u,y_j,\sigma,t_j)\,[t_0(j)=t_1(j)]&c_j(\mathrm{act})=1,\ c_j(\mathrm{side})=0,\\ [u=0][\sigma=0]\,[t_0(j)=t_1(j)]&c_j(\mathrm{act})=0;\end{cases}
\]
\item for $\kappa=(h,d)\in K$ the host datum $c^\kappa$ on $J$: activity $m_j(\kappa)$, side $c_j(\mathrm{side})$, name $c_j|_\Theta$; and $H_\kappa(\zeta)=G_d(c^\kappa,\sigma(\kappa),\psi_\kappa)$ with $\sigma(\kappa)=(\sigma_j(\kappa))_j$;
\item the counted errors $g_1(c,a)(\epsilon,j)=a_j(e_\epsilon)c_j(\mathrm{side})$, $g_1(c,a)(\epsilon,(\kappa,j,b))=0$, and $g_2(\psi)(\epsilon,j)=0$, $g_2(\psi)(\epsilon,(\kappa,j,b))=\psi_\kappa((j,(b,\epsilon)),\mathrm{act})\,\psi_\kappa((j,(b,\epsilon)),\mathrm{side})$;
\item $F_1(z,a_1)=[e^1=g_1(c,a)]\,[\mathrm{Mt}(c)]\,[(u_j,\sigma_j)=(u_{\pi_cj},\sigma_{\pi_cj})\ \forall j]\prod_{j\in J}E_j$ (read as $0$ if $\neg\mathrm{Mt}(c)$), and
\[
 G(\zeta)=[e^1=g_1(c,a)]\,[e^2=g_2(\psi)]\prod_{j\in J}E_j(\zeta)\prod_{\kappa\in K}H_\kappa(\zeta);
\]
\item $r(\zeta)$: fix injections $\Theta\hookrightarrow[\tau+C_1]$, $\Pi\sqcup K\hookrightarrow[w]$ and $L\sqcup[\tau+C_1]\hookrightarrow[\tau+C]$, $L=(\{\ast\}\sqcup\Pi)\sqcup K$ (\emph{indices}; $|L|=3x+8$), which exist by~\eqref{m5:eq:const}.

The record of $J'$ with index $\ell$ has the name digit $1$ at $\ell$, $0$ at the other indices and at the digits outside the images, and inner name digits $[\tau+C_1]$ as follows: $(\ast,j)$ has activity $c_j(\mathrm{act})$, side $c_j(\mathrm{side})$, inner name $c_j|_\Theta$ and word $(a_j,m_j)$ (via $\Pi\sqcup K\hookrightarrow[w]$, zero elsewhere); $(\pi,j)$ $(\pi\in\Pi)$ has activity $a_j(\pi)$, side $c_j(\mathrm{side})$, inner name $c_j|_\Theta$ and word $\theta_j(\pi,\cdot)$; $(\kappa,\iota)$ is the record $\psi_\kappa(\iota)$ (flags, inner name, word);
\item $\mathrm{nm}(\zeta)$: the flags and names $c$, the indicators $(a_j,m_j)_j$, the activities $\psi_\kappa(\iota,\mathrm{act})$, and $e^1,e^2$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{m5:lem:split}
Let $\zeta$ be as in Definition~\ref{m5:con:data}.
\begin{itemize}
\item[(a)] If $E_j(\zeta)\ne0$, then: $c_j(\mathrm{act})=0\Rightarrow(u_j,\sigma_j)=0$; $|m_j(h,\cdot)|\le1$ $(h=0,1)$; $\phi(a_j)\le1$; $|a_j|\le1+(x+1)\phi(a_j)$; $\theta_j(\pi,\cdot)=0$ if $a_j(\pi)=0$; $\sigma_j(\kappa)=0$ if $m_j(\kappa)=0$.
\item[(b)] If $\prod_jE_j(\zeta)\ne0$, then $\mathsf m_{J'}(r(\zeta))=[\mathrm{Mt}(c)]\,[u_j=u_{\pi_cj}\ \forall j]\prod_{\kappa\in K}\mathsf m_{J^\natural}(\psi_\kappa)$; hence
\begin{equation}\label{m5:eq:Gsharp}
 G^\sharp(\zeta)=[e^1=g_1(c,a)]\,[e^2=g_2(\psi)]\,[\mathrm{Mt}(c)]\,[u\circ\pi_c=u]\prod_jE_j(\zeta)\prod_\kappa H_\kappa(\zeta)\,\mathsf m_{J^\natural}(\psi_\kappa).
\end{equation}
\item[(c)] If $\mathrm{Mt}(c)$, (a) holds for all $j$ and $m\circ\pi_c=m$, then $c^\kappa$ is matched with mates $j,\pi_cj$ for $m_j(\kappa)=1$ $(\kappa\in K)$, and $[\sigma\circ\pi_c=\sigma]=\prod_{\kappa}[j\approx_{c^\kappa}j'\Rightarrow\sigma_j(\kappa)=\sigma_{j'}(\kappa)]$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) If $c_j(\mathrm{act})=0$, $E_j\ne0$ forces $u_j=0$, $\sigma_j=0$ and all assertions hold. Otherwise $A_b(u_j,y_j,\sigma_j,t_j)\ne0$ for some $b$, and Definition~\ref{mb:def:st}(c) gives them.

(b) Records of $J'$ with different indices have different names, so they are never mates; hence $\mathsf m_{J'}(r)$ is the product of $\mathsf m$ over the lists of one index. The list $\kappa$ is $\psi_\kappa$ with an injectively relabelled name, so it contributes $\mathsf m_{J^\natural}(\psi_\kappa)$. The list $\ast$ has the flags of $c$ and injectively embedded names; if $\neg\mathrm{Mt}(c)$ it is not matched and both sides vanish.

If $\mathrm{Mt}(c)$, Lemma~\ref{m5:lem:mate} with $b=c_{\cdot,\mathrm{act}}$ gives the factor $[(a_j,m_j)=(a_{\pi_cj},m_{\pi_cj})\ \forall j]$ (for inactive $j$, $\pi_cj=j$). Under this equality, $b=a(\pi)$ satisfies $b_j=1\Rightarrow c_j(\mathrm{act})=1$ by (a) and $b\circ\pi_c=b$, so by Lemma~\ref{m5:lem:mate} the list $\pi$ contributes $[\theta_j(\pi,\cdot)=\theta_{\pi_cj}(\pi,\cdot)$ whenever $a_j(\pi)=1]$; if $a_j(\pi)=0=a_{\pi_cj}(\pi)$, both words vanish by (a).

The product over $\pi\in\Pi$ and the list $\ast$ is $[u\circ\pi_c=u]$. For~\eqref{m5:eq:Gsharp} multiply by $G$; both sides vanish if $\prod_jE_j=0$.

(c) Apply Lemma~\ref{m5:lem:mate} to $b=m(\kappa)$ ($b_j=1\Rightarrow c_j(\mathrm{act})=1$ by (a)): the right side is $\prod_\kappa[\sigma_j(\kappa)=\sigma_{\pi_cj}(\kappa)\text{ whenever }m_j(\kappa)=1]$, and for $m_j(\kappa)=0=m_{\pi_cj}(\kappa)$ both arrays vanish by (a).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{m4:inp:assemble}]
With $C=2000(x+2)^2(C_1+1)$ and the data of Definition~\ref{m5:con:data}, $\tau'=\tau+C$, we verify (a)--(f) of Definition~\ref{mc:def:len}. Numerical inequalities use~\eqref{m5:eq:const}, $x+2\le(x+2)^2$ and $|J|\le N$.

(a) With $|\Lambda_u|\le(x+4)w\le2(x+2)w$, $|\Sigma|\le2(x+2)^2w$, $|J^\natural|=(4x+14)|J|\le10(x+2)|J|$, $|R'_1|=2+\tau+C_1+w\le2w$ and $|Y|=(4x+9)|J|\le5(x+2)N$:
\begin{gather*}
 |A_1|+|A_2|\le N\bigl(2(x+2)w+2(x+2)^2w\bigr)+2(x+2)\cdot10(x+2)N\cdot2w+4\cdot5(x+2)N,\\
 |A_1|+|A_2|\le100(x+2)^2Nw\le CNw,\\
 |J'|=(x+4)|J|+2(x+2)(4x+14)|J|\le100(x+2)^2N,\qquad|Y|\le CN,\\
 |\mathrm N|=|J|(2+|\Theta|)+(3x+7)|J|+2(x+2)(4x+14)|J|+4|Y|,\\
 |\mathrm N|\le100(x+2)^2N(\tau+1)\le CN(\tau+1).
\end{gather*}

(b) \emph{Size.} $[e^\nu=g_\nu]$ is a product of $2|Y|$ ternary indicator factors $[e^\nu(\epsilon,y)=0]$ or $[e^\nu(\epsilon,y)=\zeta_{\lambda}\zeta_{\lambda'}]$: size $\le2|Y|$. $E_j$ is the sum of three terms, each the product of one ternary indicator factor in $c_j(\mathrm{act}),c_j(\mathrm{side})$, of $A_b$ composed with a map with unary coordinates (size $\le s$, Lemma~\ref{c2:lem:digit}(i)) or of $[u_j=0][\sigma_j=0]$ (size $\le|\Lambda_u|+|\Sigma|$), and of $[t_0(j)=t_1(j)]$ (size $\le xw$, Lemma~\ref{c2:lem:digit}(iv)); with $S_0=s+xw+|\Lambda_u|+|\Sigma|\ge1$, Lemma~\ref{c2:lem:digit}(ii),(vi) give size $\le16+18(1+S_0)\le200S_0$. $H_\kappa$ is $G_d$ composed with a map with unary coordinates: size $\le C_1N(s+w)$. By Lemma~\ref{c2:lem:digit}(ii), with $S_0\le s+(x+2)(x+3)w\le5(x+2)^2(s+w)$,
\[
 \mathrm{size}(G)\le4|Y|+200|J|S_0+2(x+2)C_1N(s+w)\le(1020+2C_1)(x+2)^2N(s+w)\le CN(s+w).
\]
\emph{Values.} $E_j(\zeta)\in\mathcal R_{[i,i+1)}$ with $|E_j|_D\le2^{2s}$ (Definition~\ref{mb:def:st}(a), indicators in $\{0,1\}$), $H_\kappa(\zeta)\in\mathcal R_{[i+1,i+2)}$ with $|H_\kappa|_D\le2^{C_1N(s+w)}$ (Definition~\ref{m4:def:host}(a) at $i+1$). By Lemma~\ref{od:lem:norm}(b),(d), $G(\zeta)\in\mathcal R_{[i,i+2)}$ and
\begin{equation}
 |G(\zeta)|_D\le2^{2s|J|+2(x+2)C_1N(s+w)}\le2^{CN(s+w)} .
\end{equation}
Each coordinate of $r$ is a digit of $\zeta$ or a constant, hence unary.

(c) Fix $z=(c,y,t_0,t_1)$ (Lemma~\ref{m5:lem:rules}(a)). If $\neg\mathrm{Mt}(c)$, then $\mathsf m_J(c,y)=0=F_1(z,\cdot)$. Let $\mathrm{Mt}(c)$, $\pi=\pi_c$, $R=\{j:\pi j=j\}\cup\{j:\pi j\ne j,\ c_j(\mathrm{side})=1\}$ (one element of each orbit of $\pi$), $V=\Lambda_u\sqcup\Sigma$, and for $v=(u,\sigma)\in\F^V$, $u=(a,m,\theta)$, put $n_0(v,\epsilon)=a(e_\epsilon)$. For $j\in R$ we claim
\begin{gather}
 \mathrm{Sel}_{D,i,p}\bigl(1,0;\ f_j,\ f'_j,\ n_0\bigr)\ \text{at}\ z,\qquad f_j=[t_0(j)=t_1(j)]\,\bigl([y_j=y_{\pi j}][t_0(\pi j)=t_1(\pi j)]\bigr)^{[\pi j\ne j]},\label{m5:eq:selj}\\
 f'_j(u,\sigma)=E(c_j,u,\sigma,y_j,t_j)\,E(c_{\pi j},u,\sigma,y_{\pi j},t_{\pi j})^{[\pi j\ne j]}.\notag
\end{gather}
If $\pi j=j$ ($j$ inactive): $Y=\{\ast\}$, $U=\emptyset$, $L=f_j\in\{0,1\}$; both sides of the second identity of Definition~\ref{mc:def:sel} equal $[k_0=k_1=0]f_j$, since $E=[v=0]f_j$. If $\pi j\ne j$: $c_j(\mathrm{side})=1$, $c_{\pi j}(\mathrm{side})=0$, and by Definition~\ref{mb:def:st}(b) the answer at $v=(u,\sigma)$ is $A_0(u,y_j,\sigma,t_j)A_1(u,y_{\pi j},\sigma,t_j)\,[t_0(\pi j)=t_1(\pi j)]$.

By Definition~\ref{mb:def:st}(d) with $(y_0,y_1,t)=(y_j,y_{\pi j},t_j)$, $Y=U=\{\ast\}$, $L=1$ and $g$ the representation $t'\mapsto\sum_{a\models t'}\sum_{m,\theta,\sigma}\prod_bA_b$ of $[y_j=y_{\pi j}\text{ and }t_0(j)=t_1(j)]$, the counts of $t'=U,S,Z$ being $(0,0),(1,0),(0,1)$, we get $\mathrm{Sel}(1,0;\ [y_j=y_{\pi j}][t_0(j)=t_1(j)],\ v\mapsto\prod_bA_b,\ n_0)$: for $\prod_bA_b\ne0$, $\phi(a)\le1$ (Definition~\ref{mb:def:st}(c)), so exactly one $t'$ satisfies $a\models t'$, and its counts are $(a(e_S),a(e_Z))$.

Lemma~\ref{m4:lem:sel}(d) with the factor $M=[t_0(\pi j)=t_1(\pi j)]$ ($m'=0$) gives~\eqref{m5:eq:selj}.

Lemma~\ref{m4:lem:sel}(c) over $R$ ($|R|\le|J|$) gives
\[
 \mathrm{Sel}\Bigl(|J|,0;\ \prod_{j\in R}f_j,\ (v_j)_{j\in R}\mapsto\prod_{j\in R}f'_j(v_j),\ \sum_{j\in R}n_0(v_j,\cdot)\Bigr).
\] By Lemma~\ref{m5:lem:mate}, $\prod_{j\in R}f_j=\mathsf m_J(c,y)[t_0=t_1]$. The map $(v_j)_{j\in R}\mapsto(v_{\rho(j)})_{j\in J}$, $\rho(j)\in R\cap\{j,\pi j\}$, is a bijection onto $\{v\in\F^{J\times V}:v\circ\pi=v\}$, under which $\prod_{j\in R}f'_j(v_j)=\prod_{j\in J}E_j$ and, on its support, $\sum_{j\in R}n_0(v_j,\epsilon)=\sum_{j\in J}a_j(e_\epsilon)c_j(\mathrm{side})=\mathrm{wt}(g_1(c,a)(\epsilon,\cdot))$ (inactive $j$ have $a_j=0$; of an orbit $\{j,\pi j\}$ only the element of $R$ has side $1$).

Thus $\mathrm{Sel}(|J|,0;\mathsf m_J(c,y)[t_0=t_1],\ [v\circ\pi=v]\prod_jE_j,\ \mathrm{wt}(g_1(c,a)(\epsilon,\cdot)))$ with answer set $\F^{J\times V}$ (Lemma~\ref{m5:lem:rules}(a)); Lemma~\ref{m5:lem:rules}(b) with $g=g_1$ and Lemma~\ref{m4:lem:sel}(a) ($|J|\le N$, $0\le CNw$) give~(c).

(d) Fix $\xi=(z,a_1)$ and put $\mathcal M(\xi)=[e^1=g_1(c,a)][\mathrm{Mt}(c)][u\circ\pi_c=u]\prod_jE_j(\xi)$. Then $F_1(\xi)=\mathcal M(\xi)[\sigma\circ\pi_c=\sigma]$ and, by~\eqref{m5:eq:Gsharp},
\[
 G^\sharp(\xi,a_2)=\mathcal M(\xi)[e^2=g_2(\psi)]\prod_\kappa H_\kappa\,\mathsf m_{J^\natural}(\psi_\kappa).
\]
If $\mathcal M(\xi)=0$, Lemma~\ref{m5:lem:rules}(a) applies.

Otherwise $\mathrm{Mt}(c)$, Lemma~\ref{m5:lem:split}(a) holds for all $j$, and $m\circ\pi_c=m$; by Lemma~\ref{m5:lem:split}(c) each $c^\kappa$ is matched, and Definition~\ref{m4:def:host}(b) for $G_d$ at $c^\kappa$ (at $i+1$, with $x+1$ for $x$) gives $\mathrm{Sel}_{D,i+1,p}(2N,N(x+1)w;\ [j\approx_{c^\kappa}j'\Rightarrow\sigma_j(\kappa)=\sigma_{j'}(\kappa)],\ \psi\mapsto G_d(c^\kappa,\sigma(\kappa),\psi)\mathsf m_{J^\natural}(\psi),\ n_\epsilon(\psi))$ at $\sigma(\kappa)$.

Lemma~\ref{m4:lem:sel}(b),(c) over $K$ and Lemma~\ref{m5:lem:split}(c) give, at $\xi$,
\[
 \mathrm{Sel}_{D,i+1,p}\Bigl(4(x+2)N,\ 2(x+2)N(x+1)w;\ [\sigma\circ\pi_c=\sigma],\ \prod_\kappa H_\kappa\,\mathsf m_{J^\natural}(\psi_\kappa),\ \sum_\kappa n_\epsilon(\psi_\kappa)\Bigr).
\]
As $\mathcal M(\xi)\in\mathcal R_{[i,i+1)}\subseteq\mathcal R_{<i+1}$ and $|\mathcal M(\xi)|_D\le2^{2s|J|}$, Lemma~\ref{m4:lem:sel}(d) (one-point $B$) multiplies target and answers by $\mathcal M(\xi)$ and adds $2s|J|$ to the norm exponent.

Since $\mathrm{wt}(g_2(\psi)(\epsilon,\cdot))=\sum_\kappa n_\epsilon(\psi_\kappa)$, Lemma~\ref{m5:lem:rules}(b) with $g=g_2$ gives answers $G^\sharp(\xi,a_2)$ and counts $\mathrm{wt}(a_2\circ f_2(\epsilon,\cdot))$. Finally $4(x+2)N\le CN$ and $2s|J|+2(x+2)N(x+1)w\le CN(s+w)$; Lemma~\ref{m4:lem:sel}(a) gives~(d).

(e) $\mathrm{nm}(\zeta)$ contains every activity of $r(\zeta)$ ($c_j(\mathrm{act})$, $a_j(\pi)$, $\psi_\kappa(\iota,\mathrm{act})$) and $\zeta\circ f_\nu=e^\nu$.

(f) Fix $\mu\in\F^{\mathrm N}$. If $\mathrm{nm}(\zeta)=\mu$ implies $G^\sharp(\zeta)=0$, then $\Psi_\mu=0$ and $b_0=b_1=0$ serve (Lemma~\ref{mb:lem:fac}(a)). Otherwise fix $\zeta^0$ with $\mathrm{nm}(\zeta^0)=\mu$ and $G^\sharp(\zeta^0)\ne0$, with components $c^0,a^0,m^0,e^{1,0},e^{2,0},\psi^0$; let $\pi=\pi_{c^0}$, $\alpha_\kappa=\psi^0_\kappa(\cdot,\mathrm{act})\in\F^{J^\natural}$ (read off $\mu$), and
\[
 b_h=|J|xw+3|J|w+\frac{Nw}2+\sum_{d\in[x+2]}\beta'(\alpha_{(h,d)})\qquad(h=0,1).
\]
By~\eqref{m5:eq:Gsharp} and Lemma~\ref{m5:lem:split}(a),(c): $\mathrm{Mt}(c^0)$, $(a^0,m^0)\circ\pi=(a^0,m^0)$, $e^{1,0}=g_1(c^0,a^0)$, (a) of Lemma~\ref{m5:lem:split} holds for all $j$, every $c^{0,\kappa}$ is matched, and $H_\kappa(\zeta^0)\mathsf m(\psi^0_\kappa)\ne0$.

\emph{Identity.} $\mathrm{nm}(\zeta)=\mu$ iff $c=c^0$, $(a,m)=(a^0,m^0)$, $\psi_\kappa(\cdot,\mathrm{act})=\alpha_\kappa$ and $e^\nu=e^{\nu,0}$. For such $\zeta$ with $\prod_\kappa H_\kappa\mathsf m(\psi_\kappa)\ne0$, Definition~\ref{m4:def:host}(d) for $G_d$ at $c^{0,\kappa}$ gives
\[
 \psi_\kappa((j,(b,\epsilon)),\mathrm{side})=\varrho_\kappa(j,b,\epsilon)=\psi^0_\kappa((j,(b,\epsilon)),\mathrm{side}),
\]
so $g_2(\psi)=g_2(\psi^0)=e^{2,0}$; also $g_1(c^0,a^0)=e^{1,0}$ and $[u\circ\pi=u]=[\theta\circ\pi=\theta]$. By~\eqref{m5:eq:Gsharp}, summing over $\theta,\sigma,\psi$,
\begin{gather*}
 \Psi_\mu(z)=[c=c^0]\sum_{\sigma\in\F^{J\times\Sigma}}P(\sigma,z)\prod_{\kappa\in K}Q_\kappa(\sigma),\qquad P(\sigma,z)=\sum_{\theta:\theta\circ\pi=\theta}\prod_{j\in J}E(c^0_j,(a^0_j,m^0_j,\theta_j),\sigma_j,y_j,t_j),\\
 Q_\kappa(\sigma)=\sum_{\psi:\psi(\cdot,\mathrm{act})=\alpha_\kappa}G_d(c^{0,\kappa},\sigma(\kappa),\psi)\,\mathsf m_{J^\natural}(\psi)\qquad(\kappa=(h',d)).
\end{gather*}
\emph{Lengths.} Extend $\mathrm{sd}_h$ to the digits of $\sigma$ by $\mathrm{sd}_h(\sigma_j(h',d,q,k))=[c^0_j(\mathrm{side})=1\text{ and }h'=h]$, and put $\ell_h(m_j)=xw-\frac w2\sum_dd\,m_j(h,d)+w$. A factor $[t_0(j)=t_1(j)]=\prod_{q\in\Xi}\sum_{v\in\F}[t_0(j,q)=v][t_1(j,q)=v]$ has length $\le2^{xw}$, and a map of digits of one side has length $\le2^0$ (Lemma~\ref{mb:lem:fac}(b),(c),(d)). As in (c), $P=\prod_{j\in R}P_j$ with $R$ for $\pi$.
\begin{itemize}
\item $\pi j=j$: $c^0_j$ inactive, so $a^0_j=0$, $m^0_j=0$ and $P_j=[\sigma_j=0][t_0(j)=t_1(j)]$, of length $\le2^{xw}\le2^{\ell_h(m^0_j)}$.
\item $\pi j\ne j$, $c^0_j(\mathrm{side})=1$: $P_j=\sum_{\theta'}A_0((a^0_j,m^0_j,\theta'),y_j,\sigma_j,t_j)A_1((a^0_j,m^0_j,\theta'),y_{\pi j},\sigma_{\pi j},t_j)\cdot[t_0(\pi j)=t_1(\pi j)]$ by Definition~\ref{mb:def:st}(b).

By Definition~\ref{mb:def:st}(e) (owners $0=j$, $1=\pi j$, $t=t_j$; side $1$ consists of $t_h(j)$ and $\sigma_j(h,\cdot,\cdot,\cdot)$, as for the extended $\mathrm{sd}_h$) and Lemma~\ref{mb:lem:fac}(c), $P_j$ has length $\le2^{xw-d_h(m^0_j)w+2w+xw}=2^{\ell_h(m^0_j)+\ell_h(m^0_{\pi j})}$, as $m^0_{\pi j}=m^0_j$.
\item $Q_\kappa$, $\kappa=(h',d)$: if $h'\ne h$ it depends on digits of side $0$ only; if $h'=h$, Definition~\ref{m4:def:host}(e) and~\eqref{m5:eq:beta} for $G_d$ at $c^{0,\kappa}$ (side $(j,\xi)\mapsto c^0_j(\mathrm{side})$) give length $\le2^{\beta_\kappa}$, $\beta_\kappa=\mathrm{wt}(m^0(\kappa))(\frac{dw}2+2w)+\gamma+\beta'(\alpha_\kappa)$.
\end{itemize}
Since $|m^0_j(h,\cdot)|\le1$,
\[
 \sum_j\ell_h(m^0_j)+\sum_{d}\mathrm{wt}(m^0(h,d))\Bigl(\frac{dw}2+2w\Bigr)=|J|xw+|J|w+2w\sum_j|m^0_j(h,\cdot)|\le|J|xw+3|J|w,
\]
and $(x+2)\gamma=Nw/2$. By Lemma~\ref{mb:lem:fac}(a),(c), $P\prod_\kappa Q_\kappa$ has length $\le2^{b_h}$ across the extended $\mathrm{sd}_h$; by Lemma~\ref{m5:lem:rules}(c) so has $\sum_\sigma$, and $[c=c^0]$ (side $0$) does not change it. Thus $\Psi_\mu$ has length $\le2^{b_h}$ across $\mathrm{sd}_h$.

\emph{Inequality.} Let $\mathrm{nm}(\zeta)=\mu$ and $G^\sharp(\zeta)\ne0$; then $\zeta$ has the components $c^0,a^0,m^0,\alpha_\kappa$, and $n^\nu=\sum_\epsilon\mathrm{wt}(\zeta\circ f_\nu(\epsilon,\cdot))$ satisfy $n^1=\sum_\epsilon\sum_ja^0_j(e_\epsilon)c^0_j(\mathrm{side})$, $n^2=\sum_\epsilon\sum_\kappa n_\epsilon(\psi_\kappa)$. By Lemma~\ref{m5:lem:mate} for $b=a^0(e_\epsilon)$ and Lemma~\ref{m5:lem:split}(a),
\[
 \sum_{\pi\in\Pi}\mathrm{wt}(a^0(\pi))=\sum_j|a^0_j|\le|J|+(x+1)\sum_j\phi(a^0_j)\le|J|+2(x+1)n^1,
\]
and by Definition~\ref{m4:def:host}(c) for $G_d$ at $c^{0,\kappa}$, $S_2=\sum_\kappa\#\{(j,b,\epsilon):\alpha_\kappa(j,(b,\epsilon))=1\}\le2n^2$. With $S_\alpha=\sum_\kappa\mathrm{wt}(\alpha_\kappa)$ and $\mathrm{wt}(r(\zeta)_{\cdot,\mathrm{act}})=\mathrm{wt}(c^0_{\cdot,\mathrm{act}})+\sum_\pi\mathrm{wt}(a^0(\pi))+S_\alpha$:
\begin{align*}
 &2|J|xw+9Nw-\tfrac w4\,\mathrm{wt}(r(\zeta)_{\cdot,\mathrm{act}})+2(x+2)w(n^1+n^2)-(b_0+b_1)\\
 &\quad=9Nw-6|J|w-Nw-\tfrac w4\Bigl(\mathrm{wt}(c^0_{\cdot,\mathrm{act}})+\sum_\pi\mathrm{wt}(a^0(\pi))\Bigr)+2(x+2)w(n^1+n^2)-(x+2)wS_2\\
 &\quad\ge2Nw-\tfrac w4\bigl(2N+2(x+1)n^1\bigr)+2(x+2)wn^1\ \ge0 .
\end{align*}
This is~(f), and $\mathrm{LD}_{\mathcal V}(D,i,p;x,w,s,C)$ holds.
\end{proof}

\section{Permutations and consistency}\label{nf:heading310}
\sectionopening{In this section, we construct the required permutations and impose consistency by sorting the records. We then combine the two estimates to exclude the simultaneous diagonal identities. We begin in \S\ref{ht:sss:host} with permutation of the intermediate words.}

\subsection{Permutation of the intermediate words}\label{ht:sss:host}
We prove the statement of Proposition~\ref{m4:inp:host}. The proof replaces the equality tests between mates by a permutation $\pi$ of the record positions: the records are grouped along $2Q^2$ fixed permutations meeting all large rectangles (Lemma~\ref{r3:lem:perm}), the remaining records receive dummies named by their ranks (Lemma~\ref{ht:lem:pair}), $\pi$ is written as a product of two involutions with verified cycle triples (Lemma~\ref{ht:lem:cyc}), and every transposition of an involution is replaced by the exchange of Definition~\ref{mb:def:ex} (Definition~\ref{ht:def:local}, Lemma~\ref{ht:lem:collapse}, Proposition~\ref{ht:prop:one}).

We use records, mates, $\mathrm{Mt}$ and $\mathsf m_J$ (Definition~\ref{od:def:records}), sizes and graph sizes (Definition~\ref{od:def:size}), bounded maps and lengths across sides (Definition~\ref{mb:def:bdd}), the division of an exchange (Definition~\ref{mb:def:ex}), selection data (Definition~\ref{mc:def:sel}) and host data (Definition~\ref{m4:def:host}), with the rules of Lemmas~\ref{mb:lem:fac}, \ref{c2:lem:digit}, \ref{i2:lem:gsize} and~\ref{m4:lem:sel}. In \cite{abcQ} this is \S42.4.

\emph{Conventions.} $\mathrm{wt}(a)=|\{t:a_t=1\}|$ for $a\in\F^S$; we identify $a$ with the set $\{t:a_t=1\}$. For $n,m\in\N$ with $m<2^n$, $\mathrm{bin}_n(m)\in\F^{[n]}$ is the binary expansion, and $\mathrm{num}(a)=\sum_t2^ta_t$ for $a\in\F^{[n]}$. For an injection $e:S\hookrightarrow S'$ and $a\in\F^S$, $e_\ast a\in\F^{S'}$ is $a\circ e^{-1}$ on $e(S)$ and $0$ elsewhere.

The \emph{error digits} of $\Pi=\{e_S,e_Z\}\sqcup[2x+1]$ (Definition~\ref{mb:def:ex}) are written $e_0=e_S$, $e_1=e_Z$, and $\phi(a)=a(e_0)+a(e_1)$. Plain sizes bound sizes over every table family.

\paragraph{Rules for lengths and selection data}
In this paragraph, we add four rules for lengths to Lemma~\ref{mb:lem:fac} and three rules for selection data to Lemma~\ref{m4:lem:sel}, and a running count.

\begin{lemma}\label{ht:lem:rules}
Let $\Lambda,\Lambda'$ be finite, $\mathrm{sd}:\Lambda\to\F$, $\mathrm{sd}':\Lambda'\to\F$, $b\in\R$; lengths are across the indicated sides.
\begin{itemize}
\item[(a)] If $F:\F^\Lambda\to\mathcal R$ has length $\le2^b$ across $\mathrm{sd}$ and $\psi:\F^{\Lambda'}\to\F^\Lambda$ is such that $\psi(\xi)_\lambda$ depends only on the digits $\xi_{\lambda'}$ with $\mathrm{sd}'(\lambda')=\mathrm{sd}(\lambda)$ $(\lambda\in\Lambda)$, then $F\circ\psi$ has length $\le2^b$ across $\mathrm{sd}'$.
\item[(b)] If $F:\F^{\Lambda\sqcup\Lambda'}\to\mathcal R$ has length $\le2^b$ across $\mathrm{sd}\sqcup\mathrm{sd}'$, then $\xi\mapsto\sum_{\eta\in\F^{\Lambda'}}F(\xi\sqcup\eta)$ has length $\le2^b$ across $\mathrm{sd}$.
\item[(c)] For $\lambda,\lambda'\in\Lambda$, $\xi\mapsto[\xi_\lambda=\xi_{\lambda'}]$ has length $\le2^{[\mathrm{sd}\lambda\ne\mathrm{sd}\lambda']}$ across $\mathrm{sd}$.
\item[(d)] If $F_c$ has length $\le2^{b_c}$ across $\mathrm{sd}$ $(c\in S$, $S$ finite$)$, then $\prod_cF_c$ has length $\le2^{\sum_cb_c}$.
\end{itemize}
\end{lemma}
\begin{proof}
Write $\xi=\xi_0\sqcup\xi_1$ by sides. (a) $\psi(\xi)|_{\mathrm{sd}^{-1}(h)}=\psi_h(\xi_h)$ $(h\in\F)$, so $F=\sum_mA_mB_m$ gives
\[
 F(\psi(\xi))=\sum_mA_m(\psi_0(\xi_0))B_m(\psi_1(\xi_1)).
\]
(b) From $F(\xi\sqcup\eta)=\sum_mA_m(\xi_0,\eta_0)B_m(\xi_1,\eta_1)$: $\sum_\eta F=\sum_m\bigl(\sum_{\eta_0}A_m\bigr)\bigl(\sum_{\eta_1}B_m\bigr)$. (c) Equal sides: Lemma~\ref{mb:lem:fac}(b); else $[\xi_\lambda=\xi_{\lambda'}]=\sum_{t\in\F}[\xi_\lambda=t][\xi_{\lambda'}=t]$. (d) Induction with Lemma~\ref{mb:lem:fac}(b),(c) (the empty product is $1$).
\end{proof}

\begin{lemma}\label{ht:lem:selrules}
Let $D\ge1$, $i\in\N$, $p$ an exponent datum, $X,A$ sets, $A$ finite; $\mathrm{Sel}=\mathrm{Sel}_{D,i,p}$.
\begin{itemize}
\item[(a)] Let $\mathsf I_\xi$ be statements and $g_\xi=(g_\xi(\mathsf u),g_\xi(\mathsf s),g_\xi(\mathsf z))$ representations of $\mathsf I_\xi$ at $i$ with parameters $p$ $(\xi\in X)$, and $f':X\times A\to\mathcal R$, $n:X\times A\times\F\to\N$ with, for all $\xi$ and $k_0,k_1\in\N$,
\[
\begin{gathered} \sum_{a}[n(\xi,a,0)=k_0,\,n(\xi,a,1)=k_1]f'(\xi,a)\\ {}=[k=(0,0)]g_\xi(\mathsf u)+[k=(1,0)]g_\xi(\mathsf s)+[k=(0,1)]g_\xi(\mathsf z).\end{gathered}
\]
Then $\mathrm{Sel}(1,0;\xi\mapsto[\mathsf I_\xi],f',n)$.
\item[(b)] If $f:X\to\{0,1\}$ and $a_0\in A$, then $\mathrm{Sel}(0,0;f,(\xi,a)\mapsto[a=a_0]f(\xi),0)$.
\item[(c)] If $\mathrm{Sel}(u,m;f,f',n)$ with answer set $A$, and $\tilde f':X\times\tilde A\to\mathcal R$, $\tilde n:X\times\tilde A\times\F\to\N$ ($\tilde A$ finite) satisfy $\sum_{\tilde a}[\tilde n(\xi,\tilde a,\cdot)=k]\tilde f'(\xi,\tilde a)=\sum_a[n(\xi,a,\cdot)=k]f'(\xi,a)$ for all $\xi,k$, then $\mathrm{Sel}(u,m;f,\tilde f',\tilde n)$ with answer set $\tilde A$.
\end{itemize}
\end{lemma}
\begin{proof}
In Definition~\ref{mc:def:sel} take, at $\xi$: (a) $Y=U=\{\ast\}$, $L(\ast)=1$, $\mathsf I_{\ast\ast}=\mathsf I_\xi$, $g_{\ast\ast}=g_\xi$; the left side of the second identity is $\sum_{\omega:\{\ast\}\to\{\mathsf u,\mathsf s,\mathsf z\}}[\cdots]g_\xi(\omega_\ast)$, the right side of the hypothesis. (b) $Y=\{\ast\}$, $U=\emptyset$, $L(\ast)=f(\xi)\in\{0,1\}\subseteq\mathcal R_{<i}$; both sides of the second identity equal $[k=(0,0)]f(\xi)$.

In (a), (b), $\sum_y|L(y)|_D\le1=2^0$. (c) The data at $\xi$ are unchanged; the second identity only involves the sums in the hypothesis.
\end{proof}

\begin{lemma}[Running count]\label{ht:lem:rank}
Let $J$ be finite, $\mathrm{idx}:J\to[|J|]$ a bijection, $n\in\N$ with $|J|<2^n$, and for $S\in\F^J$ let $\mathrm{rk}_S(y)=|\{y'\in S:\mathrm{idx}(y')<\mathrm{idx}(y)\}|$. Then $S\mapsto(\mathrm{bin}_n(\mathrm{rk}_S(y)))_{y\in J}\in\F^{J\times[n]}$ has graph size $\le2(|J|+1)(n+1)$.
\end{lemma}
\begin{proof}
Let $y_t=\mathrm{idx}^{-1}(t)$ and write $\kappa_t$ for the output digits at $y_t$ $(t<|J|)$. Auxiliary digits: $\kappa_{|J|}\in\F^{[n]}$ and $c_{t,l}$ $(t<|J|,\ l\le n)$. Ternary indicator factors:
\[
 [\kappa_{0,l}=0],\quad[c_{t,0}=S(y_t)],\quad[\kappa_{t+1,l}=\kappa_{t,l}+c_{t,l}],\quad[c_{t,l+1}=\kappa_{t,l}c_{t,l}],\quad[c_{t,n}=0]\qquad(l<n).
\]
For fixed $(S,\kappa_{<|J|})$ they are all $1$ for at most one choice of the auxiliary digits, namely the binary addition $\mathrm{num}(\kappa_{t+1})=\mathrm{num}(\kappa_t)+S(y_t)$ without overflow; by induction on $t$ this happens if and only if $\mathrm{num}(\kappa_t)=\mathrm{rk}_S(y_t)$ for all $t$ (no overflow occurs as $\mathrm{rk}_S\le|J|<2^n$): indeed $\mathrm{num}(\kappa_0)=0=\mathrm{rk}_S(y_0)$, and
\[
 \mathrm{rk}_S(y_{t+1})=\mathrm{rk}_S(y_t)+S(y_t)\qquad(t+1<|J|),
\]
so $\mathrm{num}(\kappa_t)=\mathrm{rk}_S(y_t)$ for all $t<|J|$ is equivalent to $\mathrm{num}(\kappa_0)=0$ and $\mathrm{num}(\kappa_{t+1})=\mathrm{num}(\kappa_t)+S(y_t)$ for $t+1<|J|$, and the last sum $\mathrm{num}(\kappa_{|J|})=\mathrm{rk}_S(y_{|J|-1})+S(y_{|J|-1})\le|J|$ does not overflow either. There are $n+|J|(n+1)$ auxiliary digits and $n+|J|(2n+2)$ factors.
\end{proof}

\paragraph{Pairing of the records}
In this paragraph, we group the active records along fixed permutations and define the permutation $\pi$ of the positions.

Let $J$ be finite with a bijection $\mathrm{idx}:J\to[|J|]$, $\Theta$ finite, $c\in\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\Theta)}$ a record datum (Definition~\ref{od:def:records}), $M\in\N$ and $g_0,\dots,g_{M-1}$ permutations of $J$; put $g_M=\mathrm{id}$. Let $P_h=\{j:c_j(\mathrm{act})=1,\ c_j(\mathrm{side})=h\}$ $(h\in\F)$ and define $F_0=J$ and, for $r<M$,
\[
 E_r=\{j\in P_0\cap F_r:\ g_rj\in P_1\cap F_r\},\qquad F_{r+1}=F_r\smallsetminus\bigl(E_r\cup g_r(E_r)\bigr).
\]
Put $E_M=P_0\cap F_M$, $H_r=g_r(E_r)$ $(r\le M)$, $H=\bigcup_{r\le M}H_r$, $h(y)=g_r^{-1}y$ for $y\in H_r$, and
\[
 D_0=P_1\cap F_M,\qquad D_1=P_0\cap F_M=H_M,\qquad O=P_1\cup D_1 .
\]
For $v:J\to\F$ put $\mathrm{in}_v(y)=v(h(y))$ for $y\in H$, $\mathrm{in}_v(y)=0$ otherwise, and $\mathrm{out}_v(y)=[y\in P_1]v(y)$. Fix $k,\tau\in\N$ with $|J|\le2^k$ and injections $e_4:\Theta\hookrightarrow[\tau+1]$, $e_5:[k+1]\hookrightarrow[\tau+1]$, and put $B=\{\mathrm d\}\sqcup[\tau+1]$. The \emph{tag} of $y$ is $c'_y\in\F^{\{\mathrm{occ}\}\sqcup(\F\times B)}$ with $c'_y(\mathrm{occ})=[y\in O]$, $c'_y(b,\mathrm d)=[y\in D_b]$ and
\[
 c'_y(b,\cdot)|_{[\tau+1]}=\begin{cases}e_{5\ast}\mathrm{bin}_{k+1}(\mathrm{rk}_{D_b}(y)),&y\in D_b,\\ e_{4\ast}\bigl(c_{h(y)}|_\Theta\bigr),&b=0,\ y\in H,\\ e_{4\ast}\bigl(c_y|_\Theta\bigr),&b=1,\ y\in P_1,\\ 0,&\text{otherwise},\end{cases}
\]
with $\mathrm{rk}$ as in Lemma~\ref{ht:lem:rank}. The \emph{tag property} of $(c',\pi)$, for a permutation $\pi$ of $J$, is: $\pi y=y$ for $y\notin O$, and for $y,z\in O$: $c'_y(0,\cdot)=c'_z(1,\cdot)\iff z=\pi y$.

\begin{lemma}\label{ht:lem:pair}
In this setting:
\begin{itemize}
\item[(a)] the sets $E_r$ $(r\le M)$ partition $P_0$, the sets $H_r$ are pairwise disjoint, $h:H\to P_0$ is a bijection, $H=(P_1\smallsetminus F_M)\sqcup D_1$, $O=H\sqcup D_0$, $D_0\cap H=\emptyset$ and $D_1\cap P_1=\emptyset$;
\item[(b)] if $\mathrm{Mt}(c)$, then $|D_0|=|D_1|$, and there is a permutation $\pi$ of $J$ such that $(c',\pi)$ has the tag property, $\pi(O)=O$, and for every $v:J\to\F$
\[
 \bigl[\,i\approx j\Rightarrow v_i=v_j\ (i,j\in J)\,\bigr]=\bigl[\,\mathrm{in}_v(y)=\mathrm{out}_v(\pi y)\ (y\in J)\,\bigr];
\]
\item[(c)] if $\mathrm{Mt}(c)$, then $2|O|=\mathrm{wt}(c_{\cdot,\mathrm{act}})+2|D_1|$; if moreover $Q\ge1$ and for all $A,A'\subseteq J$ with $Q|A|>|J|$, $Q|A'|>|J|$ there are $r<M$ and $a\in A$ with $g_ra\in A'$, then $Q|D_1|\le|J|$;
\item[(d)] let $B_0(y)=\{y\}$ and
\[
 B_{r+1}(y)=B_r(y)\cup B_r(g_ry)\cup B_r(g_r^{-1}y),\qquad B^\ast(y)=B_M(y)\cup\textstyle\bigcup_{r<M}B_M(g_r^{-1}y);
\]
then $|B^\ast(y)|\le(M+1)3^M$, and each of the indicators $[y\in H_r]$ $(r\le M)$, $[y\in D_b]$, $[y\in H]$, $[y\in O]$ is a function of the digits $c_{j}(\mathrm{act}),c_j(\mathrm{side})$, $j\in B^\ast(y)$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) $E_r\cup H_r\subseteq F_r\smallsetminus F_{r+1}$ for $r<M$, $E_r\subseteq P_0$, $H_r\subseteq P_1$ $(r<M)$ and $P_0\cap P_1=\emptyset$; hence the $E_r$ $(r<M)$ are pairwise disjoint and disjoint from $E_M\subseteq F_M$, and similarly for the $H_r$, $H_M=E_M\subseteq P_0$.

An element of $P_0$ leaves $F$ at step $r$ exactly if it lies in $E_r$, so $\bigsqcup_{r\le M}E_r=P_0$; an element of $P_1$ leaves $F$ at step $r$ exactly if it lies in $H_r$, so $\bigsqcup_{r<M}H_r=P_1\smallsetminus F_M$. $h|_{H_r}=g_r^{-1}:H_r\to E_r$ is bijective. Finally
\[
 O=P_1\cup D_1=(P_1\smallsetminus F_M)\sqcup D_0\sqcup D_1=H\sqcup D_0.
\]

(b) Under $\mathrm{Mt}(c)$ every active $i$ has a unique mate $\mu(i)$ of the opposite side, and $\mu(\mu(i))=i$ (the mates of $\mu(i)$ are mates of $i$); so $\mu:P_0\to P_1$ is a bijection. By (a),
\[
 |P_0\smallsetminus F_M|=\sum_{r<M}|E_r|=\sum_{r<M}|H_r|=|P_1\smallsetminus F_M|,
\]
hence $|D_1|=|D_0|$. Then $\mathrm{rk}_{D_b}:D_b\to[|D_b|]$ are bijections; put
\[
 \pi y=\mu(h(y))\ (y\in H),\qquad\pi y=\mathrm{rk}_{D_1}^{-1}(\mathrm{rk}_{D_0}(y))\ (y\in D_0),\qquad\pi y=y\ (y\notin O).
\]
$\pi$ maps $H$ bijectively onto $P_1$ and $D_0$ onto $D_1$; as $O=P_1\sqcup D_1=H\sqcup D_0$, $\pi$ is a permutation with $\pi(O)=O$. \emph{Tag property.} Let $y,z\in O$. The digit $\mathrm d$ gives
\[
 c'_y(0,\mathrm d)=[y\in D_0],\qquad c'_z(1,\mathrm d)=[z\in D_1].
\]
If $y\in D_0$, $z\in D_1$: equality $\iff\mathrm{rk}_{D_0}(y)=\mathrm{rk}_{D_1}(z)\iff z=\pi y$ ($e_5$, $\mathrm{bin}$ injective).

If $y\in H$, $z\in P_1$: equality $\iff c_{h(y)}|_\Theta=c_z|_\Theta\iff z\approx h(y)\iff z=\mu(h(y))=\pi y$ ($z\ne h(y)$ by sides). In the mixed cases both sides are false ($\pi y\in P_1$ for $y\in H$, $\pi y\in D_1$ for $y\in D_0$).

\emph{Values.} If $v$ is constant on mates: for $y\in H$, $\mathrm{in}_v(y)=v(h(y))=v(\mu h(y))=\mathrm{out}_v(\pi y)$; for $y\in D_0$, $\mathrm{in}_v(y)=0=\mathrm{out}_v(\pi y)$ as $\pi y\in D_1$; for $y\notin O$, $y\notin H\cup P_1$ and both sides vanish.

Conversely, let $\mathrm{in}_v=\mathrm{out}_v\circ\pi$ and $i\approx j$; then $j\in\{i,\mu(i)\}$. If $i\in P_0$, then $i=h(y)$ with $y=h^{-1}(i)$ and $v_i=\mathrm{in}_v(y)=\mathrm{out}_v(\mu(i))=v_{\mu(i)}$; if $i\in P_1$ apply this to $\mu(i)\in P_0$.

(c) $|P_0|=|P_1|$ gives
\[
 \mathrm{wt}(c_{\cdot,\mathrm{act}})=2|P_1|,\qquad |O|=|P_1|+|D_1|.
\]
If $Q|D_1|>|J|$, then $Q|D_0|>|J|$ and there are $r<M$, $a\in D_1$ with $g_ra\in D_0$; then $a\in P_0\cap F_r$ and $g_ra\in P_1\cap F_r$ (the $F_r$ decrease), so $a\in E_r$, $a\notin F_{r+1}\supseteq F_M$, a contradiction.

(d) $|B_r(y)|\le3^r$ and $B_r(y)\subseteq B_{r+1}(y)$. By induction on $r$, $[y\in F_r]$ depends only on the flags at $B_r(y)$, for all $y$: for $r=0$, $F_0=J$; and $y\in F_{r+1}$ iff $y\in F_r$ and neither ($y\in P_0\cap F_r$, $g_ry\in P_1\cap F_r$) nor ($g_r^{-1}y\in P_0\cap F_r$, $y\in P_1\cap F_r$), where by the induction hypothesis $[z\in F_r]$ for $z\in\{y,g_ry,g_r^{-1}y\}$ and the flags at $z\in B_r(z)$ depend only on the flags at $B_r(y)\cup B_r(g_ry)\cup B_r(g_r^{-1}y)=B_{r+1}(y)$.

Then $[y\in H_r]=[g_r^{-1}y\in P_0\cap F_r][y\in P_1\cap F_r]$ $(r<M)$ depends on $B_M(g_r^{-1}y)\cup B_M(y)$, and $[y\in D_b]$ on $B_M(y)$.
\end{proof}

\paragraph{Cycle triples and two involutions}
In this paragraph, we write $\pi$ as a product of two involutions whose addresses are verified by local tests. For $e,k\in\N$ and $\beta,\alpha\in[2^k]^3$ let $\mathrm{Cyc}_e(\beta,\alpha)$ mean
\[
 \alpha_0=\beta_0,\quad\alpha_0\le e,\quad(\alpha_0=e\Rightarrow\alpha_1=0,\ \beta_2=0),\quad(\alpha_0\ne e\Rightarrow\alpha_1\equiv\beta_1+1,\ \beta_2\equiv\alpha_2+1\ (\mathrm{mod}\ 2^k)).
\]

\begin{lemma}\label{ht:lem:cyc}
Let $\pi$ be a permutation of a finite set $J$, $k\in\N$ with $|J|\le2^k$, and $\mathrm{idx}:J\to[|J|]$ injective. There are $a:J\to[|J|]^3$ and involutions $\sigma_0,\sigma_1$ of $J$ such that:
\begin{itemize}
\item[(i)] for $\beta:J\to[2^k]^3$: $\mathrm{Cyc}_{\mathrm{idx}(\pi y)}(\beta(y),\beta(\pi y))$ for all $y$ $\iff\beta=a$;
\item[(ii)] $(a(y)_0,a(y)_1)$ determines $y$;
\item[(iii)] $a(\sigma_sy)_0=a(y)_0$, $a(\sigma_0y)_1=a(y)_2$, $a(\sigma_1y)_1=a(\pi^{-1}y)_2$, $\sigma_sy=y$ if $\pi y=y$, and $\sigma_1\sigma_0=\pi$.
\end{itemize}
\end{lemma}
\begin{proof}
Let a cycle of $\pi$ have length $l$ and let $r$ be its element of least index; its elements are $\pi^pr$ $(0\le p<l)$. Put
\[
 \begin{gathered}
 a(\pi^pr)=(\mathrm{idx}(r),p,l-1-p),\qquad \sigma_0(\pi^pr)=\pi^{l-1-p}r,\\
 \sigma_1(\pi^pr)=\pi^{(l-p)\bmod l}r.
 \end{gathered}
\]
\emph{$a$ solves the tests.} Let $y=\pi^pr$, $\beta=a(y)$, $\alpha=a(\pi y)$. Then $\alpha_0=\beta_0=\mathrm{idx}(r)\le\mathrm{idx}(\pi y)$; $\alpha_0=\mathrm{idx}(\pi y)$ iff $\pi y=r$ iff $p=l-1$, and then $\alpha_1=0$, $\beta_2=0$; otherwise $\alpha_1=p+1=\beta_1+1$ and $\beta_2=l-1-p=\alpha_2+1$.

As $l\le|J|\le2^k$, $a(y)_t<|J|\le2^k$, and the identities above hold in $\N$, hence mod $2^k$. 

\emph{Uniqueness.} The increments in \src{w527648} (\src{M72641}) are equalities in $\N$. We must check that reduction modulo $2^k$ introduces no further solutions on a cycle. Let $\beta:J\to[2^k]^3$ solve the tests. On a cycle $\beta_0$ is constant, and $\beta_0\le\mathrm{idx}(z)$ for all $z$ of the cycle. If $\beta_0\ne\mathrm{idx}(z)$ for all $z$ of the cycle, then $\beta(y)_2\equiv\beta(\pi y)_2+1$ $(\mathrm{mod}\ 2^k)$ for all $y$ of the cycle; summing over the cycle,
\[
 l\equiv0\ (\mathrm{mod}\ 2^k),\quad1\le l\le|J|\le2^k\ \Rightarrow\ l=|J|=2^k\ \Rightarrow\ \mathrm{idx}(J)=[|J|]\ni0\ \Rightarrow\ \beta_0=0=\mathrm{idx}(z_0)
\]
for the $z_0\in J$ (on the cycle) with $\mathrm{idx}(z_0)=0$, a contradiction. So $\beta_0=\mathrm{idx}(z)$ for some $z$ of the cycle, and $z=r$ by minimality and injectivity. Then $\beta(r)_1=0$, $\beta(\pi^{p+1}r)_1\equiv\beta(\pi^pr)_1+1$ $(p+1<l)$, $\beta(\pi^{l-1}r)_2=0$, $\beta(\pi^pr)_2\equiv\beta(\pi^{p+1}r)_2+1$ $(p+1<l)$; hence $\beta(\pi^pr)_1\equiv p$, $\beta(\pi^pr)_2\equiv l-1-p$ mod $2^k$, and as all these numbers lie in $[2^k]$, $\beta=a$. (ii) $a(y)_0$ determines the cycle and $a(y)_1$ the element. (iii) Both maps preserve cycles and are involutions: $l-1-(l-1-p)=p$, $(l-((l-p)\bmod l))\bmod l=p$. $a(\sigma_0\pi^pr)_1=l-1-p=a(\pi^pr)_2$; $a(\sigma_1\pi^pr)_1=(l-p)\bmod l=l-1-((p-1)\bmod l)=a(\pi^{-1}\pi^pr)_2$.

Fixed points of $\pi$ have $l=1$. $\sigma_1\sigma_0\pi^pr=\pi^{(l-(l-1-p))\bmod l}r=\pi^{(p+1)\bmod l}r$.
\end{proof}

\paragraph{The local factor}
In this paragraph, we define the factor attached to one position and bound its size.

Fix $D\ge1$, $i,x,x',w,s,k,\tau\in\N$, an exponent datum $p$ and $A_0,A_1$ realizing $\mathrm{Div}^{\rm ex}_{D,i}(p;x,x',w,s)$ (Definition~\ref{mb:def:ex}); put $L=\Xi_{x'}=[x']\times[w]$ and $\gamma=(x+1)w$. Assume $3k\le w$, $2x+3\le w$, $2k\le\tau+1$ and fix injections $e_1:\F\times[k]\hookrightarrow[\tau+1]$, $e_2:[3]\times[k]\hookrightarrow[w]$, $e_3:\Pi\hookrightarrow[w]$.

A \emph{mark} is $\mu=(\mu^\flat,\mu^\sharp)\in\mathrm{Mk}=\F^\Pi\times\F^{\Pi\times[w]}$, and we write $A_b(\mu,Y)=A_b(\mu^\flat,\mu^\sharp,Y)$. The \emph{local records} are
\[
 R^\circ=\{\langle\mathrm{cyc},0\rangle,\langle\mathrm{cyc},1\rangle\}\sqcup\{\langle s,o\rangle:s\in\F,\ o\in\{\ast\}\sqcup\Pi\},\qquad|R^\circ|=4x+10,
\]
with digits $\{\mathrm{act},\mathrm{side}\}\sqcup P^\circ\sqcup B\sqcup[w]$, names on $P^\circ\sqcup B$, where $P^\circ=\{\mathrm{cyc}\}\sqcup(\F\times(\{\ast\}\sqcup\Pi))$ (initial blocks with a single nonzero entry) and $B=\{\mathrm d\}\sqcup[\tau+1]$. For $u\in\F^{\F\times[3]\times[k]}$ write $u_b=(\mathrm{num}\,u(b,t,\cdot))_{t\in[3]}\in\N^3$ ($u_0$: own triple, $u_1$: received triple) and
\[
 \mathrm{lo}_s(u)=[u_{0,1}<u_{s,2}],\qquad\mathrm{up}_s(u)=[u_{s,2}<u_{0,1}]\qquad(s\in\F).
\]

\begin{definition}[Local factor]\label{ht:def:local}
For a tag $c'\in\F^{\{\mathrm{occ}\}\sqcup(\F\times B)}$, $u$ as above and $m=(m_0,m_1)\in\mathrm{Mk}^\F$, the \emph{local records} $Y(c',u,m)\in\F^{R^\circ\times(\{\mathrm{act},\mathrm{side}\}\sqcup P^\circ\sqcup B\sqcup[w])}$ are:
\begin{itemize}
\item $\langle\mathrm{cyc},b\rangle$: $\mathrm{act}=c'(\mathrm{occ})$, $\mathrm{side}=b$, initial block $\mathrm{cyc}$, body $c'(b,\cdot)$, word $e_{2\ast}u(b,\cdot,\cdot)$;
\item $\langle s,o\rangle$: $\mathrm{act}=(\mathrm{lo}_s(u)+\mathrm{up}_s(u))\cdot(1$ if $o=\ast$, $m_s^\flat(o)$ if $o\in\Pi)$, $\mathrm{side}=\mathrm{lo}_s(u)$, initial block $(s,o)$, body $e_{1\ast}(u(0,0,\cdot),u(0,1,\cdot))$ if $\mathrm{lo}_s(u)=1$ and $e_{1\ast}(u(0,0,\cdot),u(s,2,\cdot))$ otherwise (and $0$ at $\mathrm d$), word $e_{3\ast}m_s^\flat$ if $o=\ast$ and $m_s^\sharp(o,\cdot)$ if $o\in\Pi$.
\end{itemize}
For $\mathfrak l,\mathfrak l'\in\F$, $\mu\in\mathrm{Mk}$ and $X\in\F^{\F\times L}$ the \emph{exchange factor} is
\[
 \mathrm{Ex}(\mathfrak l,\mathfrak l',\mu,X)=\begin{cases}A_1(\mu,X),&\mathfrak l=1,\\ A_0(\mu,X),&\mathfrak l=0,\ \mathfrak l'=1,\\ [\mu=0]\,[X(0,\cdot)=X(1,\cdot)],&\mathfrak l=\mathfrak l'=0.\end{cases}
\]
For $e\in\N$, $x\in\F^{\F\times L}$ and $\tilde y\in\F^{R^\circ\times(\{\mathrm{act},\mathrm{side}\}\sqcup P^\circ\sqcup B\sqcup[w])}$ the \emph{local factor} is
\begin{multline*}
 W_e(c',x,\tilde y)=\sum_{u,v,m}[\tilde y=Y(c',u,m)]\,[\mathrm{Cyc}_e(u_1,u_0)]\,[c'(\mathrm{occ})=1\text{ or }u_1=u_0]\\
 \cdot\prod_{s\in\F}\mathrm{Ex}\bigl(\mathrm{lo}_s(u),\mathrm{up}_s(u),m_s,X_s\bigr),
\end{multline*}
the sum over $u\in\F^{\F\times[3]\times[k]}$, $v\in\F^L$, $m\in\mathrm{Mk}^\F$, where $X_s(b,\ell)=x(s,\ell)$ for $b=s$ and $X_s(b,\ell)=v(\ell)$ for $b\ne s$.
\end{definition}

Thus at a position the involution $\sigma_0$ exchanges the pair (input word, intermediate word) and $\sigma_1$ the pair (intermediate word, output word); the lower position of a transposition is owner $1$ and carries side $1$.

\begin{lemma}\label{ht:lem:localsize}
Assume $4x+15\le w$, $\tau\le w$, $k\le w$, $x'\le x$. Then $W_e$ (a map of $(c',x,\tilde y)$) has size $\le36s+10^3(x+3)w$, $W_e(\cdot)\in\mathcal R_{[i,i+1)}$ and $|W_e(\cdot)|_D\le2^{4s+12(x+2)w}$.
\end{lemma}
\begin{proof}
\emph{Size.} We write $W_e$ as a sum over $(u,v,m)$ and over four auxiliary digits $\mathfrak l=(\mathrm{lo}_s,\mathrm{up}_s)_s$ of the product of $[\mathfrak l=(\mathrm{lo}_s(u),\mathrm{up}_s(u))_s]$, $[\tilde y=Y(c',u,m)]$ (with $\mathfrak l$ in place of $\mathrm{lo},\mathrm{up}$), the two tests and $\prod_s\mathrm{Ex}$, and count with Lemma~\ref{c2:lem:digit}(i)--(iii),(vi) and Lemma~\ref{i2:lem:gsize}(a) (a map $\F^3\to\F$ has graph size $\le32$).
\begin{itemize}
\item A comparison $[\mathfrak t=[\mathrm{num}\,\alpha<\mathrm{num}\,\beta]]$ of $k$-digit numbers (or of a $k$-digit number and a constant) has plain size $\le32(k+1)$: auxiliary $t_0,\dots,t_{k-1}$, $t_k=\mathfrak t$, factors $[t_0=0]$ and $[t_{l+1}=[\alpha_l<\beta_l]\vee([\alpha_l=\beta_l]\wedge t_l)]$. The four comparisons: $\le128(k+1)$.
\item Every digit of $Y(c',u,m)$ is a constant or a function of at most three digits of $(c',u,m,\mathfrak l)$: $\le32|R^\circ|(4x+13+\tau+w)\le96(4x+10)w$.
\item $[\mathrm{Cyc}_e(u_1,u_0)]$: $k$ factors for $u_{0,0}=u_{1,0}$; a comparison with $e$ for $u_{0,0}\le e$ and one equality chain $\mathfrak q=[u_{0,0}=e]$; $2k$ factors $[\mathfrak q=0\vee\cdot=0]$; two increment chains ($d=\mathrm{bin}_k(\mathrm{num}\,\beta+1\bmod2^k)$ with carries, $2k+1$ factors and $2k+1$ digits each; the congruences mod $2^k$ in $\mathrm{Cyc}_e$ are exactly these) and $2k+2$ factors $[\mathfrak q=1\vee\cdot=\cdot]$: $\le100(k+1)$. The second test: $3k$ factors.
\item $\mathrm{Ex}(\mathfrak l_s,\mathfrak l'_s,m_s,X_s)=[\mathfrak l=1]A_1+[\mathfrak l=0][\mathfrak l'=1]A_0+[\mathfrak l=\mathfrak l'=0][m_s=0][X_s(0,\cdot)=X_s(1,\cdot)]$, where $A_b(m_s,X_s)$ has size $\le s$ ($X_s$ has unary coordinates): by Lemma~\ref{c2:lem:digit}(vi) with three summands of sizes $\le s+2$ and $\le2+(2x+3)(w+1)+x'w$, size $\le16+18(s+2+(2x+3)(w+1)+xw)$.
\item The summation digits: $6k+x'w+2(2x+3)(w+1)+4$.
\end{itemize}
With $k,\tau\le w$, $w+1\le2w$, $4x+13\le w$ and $1\le w$ the total is $\le36s+(573x+1761)w\le36s+10^3(x+3)w$.
\emph{Values.} Each $\mathrm{Ex}$ lies in $\mathcal R_{[i,i+1)}$ with $|\mathrm{Ex}|_D\le2^{2s}$ (Definition~\ref{mb:def:ex}(a)); all other factors are $0$ or $1$. Lemma~\ref{od:lem:norm}(b),(d) and $6k+x'w+2(2x+3)(w+1)\le2w+xw+4(2x+3)w\le12(x+2)w$ give the norm bound.
\end{proof}

\paragraph{The collapse of the local factors}
In this paragraph, we sum the product of the local factors against the matching indicator of the new records.

Fix, besides the data of the last paragraph, a finite set $J$ with $|J|\le2^k$, a bijection $\mathrm{idx}:J\to[|J|]$, a permutation $\pi$ of $J$, a set $O\subseteq J$ and tags $c'_y$ $(y\in J)$ with $c'_y(\mathrm{occ})=[y\in O]$ such that $(c',\pi)$ has the tag property and $\pi(O)=O$. The \emph{new records} are $y\in\F^{(J\times R^\circ)\times(\{\mathrm{act},\mathrm{side}\}\sqcup P^\circ\sqcup B\sqcup[w])}$, with local parts $y_j$; for $x\in\F^{J\times\F\times L}$ put
\[
 W^J(x,y)=\prod_{j\in J}W_{\mathrm{idx}(j)}(c'_j,x_j,y_j),\qquad x_j=x(j,\cdot,\cdot).
\]
Let $a,\sigma_0,\sigma_1$ be given by Lemma~\ref{ht:lem:cyc} for $(\pi,k,\mathrm{idx})$, $\bar u_y\in\F^{\F\times[3]\times[k]}$ with $\bar u_{y,0}=a(y)$, $\bar u_{y,1}=a(\pi^{-1}y)$, and on $J\times\F$ put $\sigma(y,s)=(\sigma_sy,s)$ and
\[
 \mathrm{lo}(y,s)=[a(y)_1<a(\sigma_sy)_1],\qquad\mathrm{Rep}=\{p\in J\times\F:\mathrm{lo}(p)=0\},
\]
and $\mathrm{rep}(p)=p$ if $p\in\mathrm{Rep}$, $\mathrm{rep}(p)=\sigma p$ otherwise.
By Lemma~\ref{ht:lem:cyc}(ii),(iii), $\mathrm{lo}(p)+\mathrm{lo}(\sigma p)=[\sigma p\ne p]$, and $\mathrm{lo}_s(\bar u_y)=\mathrm{lo}(y,s)$, $\mathrm{up}_s(\bar u_y)=\mathrm{lo}(\sigma(y,s))$, since $\bar u_{y,0,1}=a(y)_1$ and $\bar u_{y,s,2}=a(\sigma_sy)_1$. For $\nu:\mathrm{Rep}\to\mathrm{Mk}$ let $Y(\nu)$ be the new records with local parts $Y(c'_y,\bar u_y,(\nu_{\mathrm{rep}(y,s)})_s)$.

For $x$ and $v\in\F^{J\times L}$ let $X^v_{(y,s)}=X_s$ of Definition~\ref{ht:def:local} built from $x_y$ and $v(y,\cdot)$, and for $r\in\mathrm{Rep}$, $\mu\in\mathrm{Mk}$
\[
 E_r(X,\mu)=\begin{cases}[\mu=0]\,[X_r(0,\cdot)=X_r(1,\cdot)],&\sigma r=r,\\ A_1(\mu,X_{\sigma r})\,A_0(\mu,X_r),&\sigma r\ne r.\end{cases}
\]

\begin{lemma}\label{ht:lem:collapse}
For every $x$ and every map $\Gamma$ on the new records,
\begin{equation}\label{ht:eq:collapse}
 \sum_y\Gamma(y)\,W^J(x,y)\,\mathsf m_{J\times R^\circ}(y)=\sum_{v\in\F^{J\times L}}\ \sum_{\nu:\mathrm{Rep}\to\mathrm{Mk}}\Gamma(Y(\nu))\prod_{r\in\mathrm{Rep}}E_r(X^v,\nu_r),
\end{equation}
and if $W^J(x,y)\mathsf m_{J\times R^\circ}(y)\ne0$, then $y=Y(\nu)$ for some $\nu$.
\end{lemma}
\begin{proof}
Expanding the product of the sums, $W^J(x,y)=\sum_{u,v,m}\prod_j(\cdots)$ over $u=(u_j)$, $v\in\F^{J\times L}$, $m=(m_{j,s})$, and a term is nonzero only if $y=Y(c',u,m)$ (local parts).

\emph{Step 1: only $u=\bar u$ contributes.} Let the term of $(u,v,m)$ be nonzero and $\mathsf m(Y(c',u,m))\ne0$. For $z\in O$ the record $(z,\langle\mathrm{cyc},0\rangle)$ is active; let $(j,\rho)$ be its mate of side $1$. The initial block digits force $\rho=\langle\mathrm{cyc},1\rangle$, so $j\in O$ and $c'_z(0,\cdot)=c'_j(1,\cdot)$, hence $j=\pi z$, and equal words give $u_{\pi z,1}=u_{z,0}$.

For $z\notin O$, $\pi z=z$ and the second test gives $u_{z,1}=u_{z,0}$. So $\beta(z)=u_{z,0}$ satisfies $\mathrm{Cyc}_{\mathrm{idx}(\pi z)}(\beta(z),\beta(\pi z))$ (the first test at $\pi z$), and $\beta=a$ by Lemma~\ref{ht:lem:cyc}(i) ($u_{z,0}\in[2^k]^3$, $|J|\le2^k$); then $u_{z,1}=u_{\pi^{-1}z,0}=a(\pi^{-1}z)$, i.e.\ $u=\bar u$. Conversely $\bar u$ passes both tests (Lemma~\ref{ht:lem:cyc}(i); $\pi z=z$ for $z\notin O$).

\emph{Step 2: $\mathsf m$ at $\bar u$.} Let every factor $\mathrm{Ex}(\mathrm{lo}(y,s),\mathrm{lo}(\sigma(y,s)),m_{y,s},X^v_{(y,s)})$ be nonzero. By Definition~\ref{mb:def:ex}(b) and the third case of $\mathrm{Ex}$, $m^\sharp_{y,s}(o,\cdot)=0$ whenever $m^\flat_{y,s}(o)=0$. We claim
\[
 \mathsf m_{J\times R^\circ}(Y(c',\bar u,m))=\bigl[m_p=m_{\sigma p}\ (p\in J\times\F)\bigr].
\]
Mates have equal initial blocks with a single nonzero entry, so $\mathrm{Mt}$ and the word condition hold for all records iff they hold within each initial block class; $\mathsf m$ is the product over the classes. \emph{Class $\mathrm{cyc}$.} $(y,\langle\mathrm{cyc},b\rangle)$ is active iff $y\in O$.

For active $(y,0)$, $(\pi y,1)$ is active ($\pi O=O$) with the same name; an active $(z,b')$ with the same name has $z=\pi y$ if $b'=1$, and
\[
 c'_{\pi z}(1,\cdot)=c'_z(0,\cdot)=c'_{\pi y}(1,\cdot),
\]
so $z=y$, if $b'=0$ (tag property).

The words agree: $\bar u_{y,0}=a(y)=\bar u_{\pi y,1}$. For active $(y,1)$, $(\pi^{-1}y,0)$ is active with the same name, as $c'_{\pi^{-1}y}(0,\cdot)=c'_y(1,\cdot)$; an active $(z,b')$ with the same name has $z=\pi^{-1}y$ if $b'=0$ (tag property, $c'_z(0,\cdot)=c'_y(1,\cdot)$), and
\[
 c'_z(1,\cdot)=c'_y(1,\cdot)=c'_{\pi^{-1}y}(0,\cdot),
\]
so $z=y$, if $b'=1$ (tag property); the words agree: $\bar u_{\pi^{-1}y,0}=a(\pi^{-1}y)=\bar u_{y,1}$.

So this class contributes $1$. \emph{Class $(s,\ast)$.} $y$ is active iff $\sigma_sy\ne y$, with side $\mathrm{lo}(y,s)$ and name $(a(y)_0,\min(a(y)_1,a(\sigma_sy)_1))$; by Lemma~\ref{ht:lem:cyc}(ii),(iii) the active records with the name of $y$ are $y,\sigma_sy$, of opposite sides. So the class contributes $[m^\flat_{y,s}=m^\flat_{\sigma_sy,s}\ (\sigma_sy\ne y)]$.

\emph{Class $(s,o)$, $o\in\Pi$.} If the previous factor is $1$, the active set $\{y:\sigma_sy\ne y,\ m^\flat_{y,s}(o)=1\}$ is $\sigma_s$-stable; side and name of an active $(y,\langle s,o\rangle)$ are those of $(y,\langle s,\ast\rangle)$ (the side and the body do not depend on $o$), so the active records with the name of $y$ are among $y,\sigma_sy$, both active, of opposite sides, and the class contributes $[m^\sharp_{y,s}(o,\cdot)=m^\sharp_{\sigma_sy,s}(o,\cdot)$ for these $y]$; for the other nonfixed $y$ both arrays vanish. Fixed points satisfy $m_p=m_{\sigma p}$ trivially.

\emph{Step 3.} The symmetric $m$ correspond bijectively to $\nu:\mathrm{Rep}\to\mathrm{Mk}$ by $m_p=\nu_{\mathrm{rep}(p)}$, and then $Y(c',\bar u,m)=Y(\nu)$. For $r\in\mathrm{Rep}$ fixed by $\sigma$, $\mathrm{lo}(r)=\mathrm{lo}(\sigma r)=0$ and the factor at $r$ is $[\nu_r=0][X_r(0,\cdot)=X_r(1,\cdot)]$; for $r$ not fixed, $\mathrm{lo}(\sigma r)=1$, and the factors at $\sigma r$ and $r$ are $A_1(\nu_r,X_{\sigma r})$ and $A_0(\nu_r,X_r)$.

As $\{r,\sigma r\}$ $(r\in\mathrm{Rep})$ partition $J\times\F$, the product of all factors is $\prod_rE_r(X^v,\nu_r)$. Summing $\Gamma(y)W^J\mathsf m$ over $y$ with Steps 1--2 gives~\eqref{ht:eq:collapse} and the last assertion.
\end{proof}

\paragraph{Selection, counts, sides and lengths for one permutation}
In this paragraph, we derive the four properties of host data for the product of the local factors, in terms of the position words $x$.

For new records $y$ and $\epsilon\in\F$ let $n_\epsilon(y)=|\{(j,s):y_{(j,\langle s,e_\epsilon\rangle),\mathrm{act}}=y_{(j,\langle s,e_\epsilon\rangle),\mathrm{side}}=1\}|$, and for $\alpha\in\F^{J\times R^\circ}$ let $\mathrm{err}(\alpha)=|\{(j,s,\epsilon):\alpha(j,\langle s,e_\epsilon\rangle)=1\}|$.

\begin{proposition}\label{ht:prop:one}
In the setting of the last paragraph:
\begin{itemize}
\item[(a)] $\mathrm{Sel}_{D,i,p}\bigl(2|J|,|J|x'w;\allowbreak\ x\mapsto[x(y,0,\cdot)=x(\pi y,1,\cdot)\ (y\in J)],\allowbreak\ (x,y)\mapsto W^J(x,y)\mathsf m(y),\allowbreak\ (x,y,\epsilon)\mapsto n_\epsilon(y)\bigr)$ on $\F^{J\times\F\times L}$ with answer set the new records;
\item[(b)] if $W^J(x,y)\mathsf m(y)\ne0$, then $|\{(j,s):y_{(j,\langle s,e_\epsilon\rangle),\mathrm{act}}=1\}|=2n_\epsilon(y)$ and $y_{(j,\langle s,o\rangle),\mathrm{side}}=\mathrm{lo}(j,s)$ for all $j,s,o$;
\item[(c)] for every $\alpha\in\F^{J\times R^\circ}$, the map $x\mapsto\sum_y[y_{\cdot,\mathrm{act}}=\alpha]W^J(x,y)\mathsf m(y)$ has length $\le2^{\beta'}$ across $(y,b,\ell)\mapsto[y\in O]b$, where
\[
 \beta'=|O|(x'w+3w)-\tfrac w4\mathrm{wt}(\alpha)+\tfrac\gamma2\,\mathrm{err}(\alpha).
\]
\end{itemize}
\end{proposition}
\begin{proof}
(a) \emph{One transposition.} Let $r\in\mathrm{Rep}$, $\sigma r\ne r$. Definition~\ref{mb:def:ex}(c) with $y(1,\cdot)=X_{\sigma r}$, $y(0,\cdot)=X_r$ gives representations of $[X_{\sigma r}(0,\cdot)=X_r(1,\cdot),\ X_r(0,\cdot)=X_{\sigma r}(1,\cdot)]$; for a mark $\mu=(\mu^\flat,\mu^\sharp)$ with $A_1(\mu,\cdot)A_0(\mu,\cdot)\ne0$ we have $\phi(\mu^\flat)\le1$, so $(\mu^\flat(e_0),\mu^\flat(e_1))=(0,0),(1,0),(0,1)$ exactly when $\mu^\flat\models U,S,Z$.

Lemma~\ref{ht:lem:selrules}(a) gives, on $\F^{J\times\F\times\F\times L}\ni X$ with answer set $\mathrm{Mk}$,
\[
 \mathrm{Sel}\bigl(1,0;\ [X_{\sigma r}(0,\cdot)=X_r(1,\cdot),\ X_r(0,\cdot)=X_{\sigma r}(1,\cdot)],\ E_r(X,\mu),\ n_r(\mu,\epsilon)=\mu^\flat(e_\epsilon)\bigr).
\]
For $\sigma r=r$ Lemma~\ref{ht:lem:selrules}(b) gives $\mathrm{Sel}(0,0;[X_r(0,\cdot)=X_r(1,\cdot)],E_r(X,\mu),n_r=0)$. \emph{Product and intermediate words.} Lemma~\ref{m4:lem:sel}(a) and (c) over $\mathrm{Rep}$ ($|\mathrm{Rep}|\le2|J|$), then (d) with $X'=\F^{J\times\F\times L}$, $B=\F^{J\times L}$, $M\equiv1$ ($\sum_v|1|_D=2^{|J|x'w}$), $\lambda(x,v)=X^v$, give $\mathrm{Sel}(2|J|,|J|x'w;f,f',n)$ on $\F^{J\times\F\times L}$ with answer set $\F^{J\times L}\times\mathrm{Mk}^{\mathrm{Rep}}$, where $f'(x,(v,\nu))=\prod_rE_r(X^v,\nu_r)$, $n(x,(v,\nu),\epsilon)=\sum_r[\sigma r\ne r]\nu_r^\flat(e_\epsilon)$ and
\begin{align*}
 f(x)&=\sum_v\bigl[X^v_p(0,\cdot)=X^v_{\sigma p}(1,\cdot)\ (p\in J\times\F)\bigr]\\
 &=\sum_v\bigl[x(y,0,\cdot)=v(\sigma_0y,\cdot),\ v(y,\cdot)=x(\sigma_1y,1,\cdot)\ (y\in J)\bigr].
\end{align*}
Here the first equality collects the conditions of the pairs $\{r,\sigma r\}$; in the second, $s=0$ gives $X^v_{(y,0)}(0,\cdot)=x(y,0,\cdot)$, $X^v_{(\sigma_0y,0)}(1,\cdot)=v(\sigma_0y,\cdot)$, and $s=1$ gives
\[
 X^v_{(y,1)}(0,\cdot)=v(y,\cdot),\qquad X^v_{(\sigma_1y,1)}(1,\cdot)=x(\sigma_1y,1,\cdot).
\]
As $\sigma_0^2=1$, the first conditions force $v(y,\cdot)=x(\sigma_0y,0,\cdot)$, and the second become $x(\sigma_0y,0,\cdot)=x(\sigma_1y,1,\cdot)$, i.e.\ $x(y',0,\cdot)=x(\sigma_1\sigma_0y',1,\cdot)=x(\pi y',1,\cdot)$.

Hence
\[
 f(x)=[x(y,0,\cdot)=x(\pi y,1,\cdot)\ (y\in J)].
\]
\emph{Answer set.} In $Y(\nu)$ the record $(j,\langle s,e_\epsilon\rangle)$ has $\mathrm{act}=[\sigma_sj\ne j]\nu^\flat_{\mathrm{rep}(j,s)}(e_\epsilon)$ and $\mathrm{side}=\mathrm{lo}(j,s)$; each nonfixed pair $\{r,\sigma r\}$ has exactly one member with $\mathrm{lo}=1$.

Hence $n_\epsilon(Y(\nu))=n(x,(v,\nu),\epsilon)$, and~\eqref{ht:eq:collapse} with $\Gamma(y)=[n_\cdot(y)=k]$ is the hypothesis of Lemma~\ref{ht:lem:selrules}(c).

(b) By Lemma~\ref{ht:lem:collapse}, $y=Y(\nu)$. The active records $(j,\langle s,e_\epsilon\rangle)$ are those with $\sigma_sj\ne j$ and $\nu^\flat_{\mathrm{rep}(j,s)}(e_\epsilon)=1$, a set stable under $(j,s)\mapsto(\sigma_sj,s)$ without fixed points, and exactly one point of each orbit has side $1$. The sides are $\mathrm{lo}(j,s)$.

(c) Put $\mathrm{oc}(y)=[y\in O]$. In $Y(\nu)$ the $\mathrm{act}$ digits are $\mathrm{oc}(y)$ at $\langle\mathrm{cyc},b\rangle$, $[\sigma_sy\ne y]$ at $\langle s,\ast\rangle$ and $[\sigma_sy\ne y]\nu^\flat_{\mathrm{rep}(y,s)}(o)$ at $\langle s,o\rangle$.

Call $\mu\in\mathrm{Mk}$ \emph{consistent at $p=(y,s)$} if $\alpha(y,\langle s,\ast\rangle)=[\sigma_sy\ne y]$ and $\alpha(y,\langle s,o\rangle)=[\sigma_sy\ne y]\mu^\flat(o)$ $(o\in\Pi)$. By~\eqref{ht:eq:collapse} with $\Gamma(y)=[y_{\cdot,\mathrm{act}}=\alpha]$,
\begin{equation}\label{ht:eq:alpha}
 \begin{gathered}
 \sum_y[y_{\cdot,\mathrm{act}}=\alpha]W^J\mathsf m=\bigl[\alpha(y,\langle\mathrm{cyc},b\rangle)=\mathrm{oc}(y)\ \forall y,b\bigr]\sum_v\prod_{r\in\mathrm{Rep}}K_r(X^v),\\
 K_r(X)=\sum_{\mu}\chi_r(\mu)E_r(X,\mu),
 \end{gathered}
\end{equation}
with $\chi_r(\mu)=[\mu$ consistent at $r$ and at $\sigma r]$. If the first bracket vanishes, the map is $0$; let it be $1$. Then $\mathrm{wt}(\alpha)=2|O|+\sum_{(y,s)}\mathrm{wt}_o\alpha(y,\langle s,o\rangle)$, the last weight over $o\in\{\ast\}\sqcup\Pi$. For $p=(y,s)$ put
\[
 \kappa(p)=\mathrm{oc}(y)\bigl(x'w+\tfrac52w\bigr)-\tfrac w2\,\mathrm{wt}_o\alpha(y,\langle s,o\rangle)+\gamma\,\mathrm{wt}_\epsilon\alpha(y,\langle s,e_\epsilon\rangle).
\]
Fix $t\in\F$ and give the digits $x(y,b,\ell)$ the side $\mathrm{oc}(y)b$ and the digits $v(y,\ell)$ the side $\mathrm{oc}(y)(1-t)$. Then $X^v_{(y,s)}(b,\ell)$ has side $\mathrm{oc}(y)b$ if $s=t$, and $\mathrm{oc}(y)s$ if $s\ne t$.

A position $y$ with $\sigma_sy\ne y$ lies in $O$ (else $\pi y=y$ and $\sigma_sy=y$), and so does $\sigma_sy$. We claim that $K_r(X^v)$, as a map of $(x,v)$, has length $\le2^{\kappa_t(r)}$, where $\kappa_t(r)=\kappa(r)+[\sigma r\ne r]\kappa(\sigma r)$ if $r=(y,t)$ and $\kappa_t(r)=0$ otherwise.
\begin{itemize}
\item $r=(y,s)$, $s\ne t$: $K_r$ reads only $X_r,X_{\sigma r}$, whose digits all have side $\mathrm{oc}(y)s$ ($=s$ if $\sigma r\ne r$); Lemma~\ref{mb:lem:fac}(b).
\item $r=(y,t)$, $\sigma r=r$: consistency means $\alpha(y,\langle t,\cdot\rangle)=0$, and then $K_r=[X_r(0,\cdot)=X_r(1,\cdot)]$, of length $\le2^{\mathrm{oc}(y)x'w}\le2^{\kappa(r)}$ by Lemma~\ref{ht:lem:rules}(c),(d); otherwise $K_r=0$.
\item $r=(y,t)$, $\sigma r\ne r$: if $\alpha(y,\langle t,\cdot\rangle)$ and $\alpha(\sigma_ty,\langle t,\cdot\rangle)$ are not both of the form $(1,a)$ (value $1$ at $\ast$, $a\in\F^\Pi$ on $\Pi$) for one $a$, then $K_r=0$.

Otherwise $K_r(X)=\sum_\theta A_1(a,\theta,X_{\sigma r})A_0(a,\theta,X_r)$, and the digits of $X_r,X_{\sigma r}$ at $(b,\ell)$ have side $b$. By Definition~\ref{mb:def:ex}(d) and Lemma~\ref{ht:lem:rules}(a), $K_r$ has length $\le2^{2x'w+4w-\mathrm{wt}(a)w+2\gamma\phi(a)}$, and $2x'w+4w-\mathrm{wt}(a)w+2\gamma\phi(a)=\kappa(r)+\kappa(\sigma r)$ as $\mathrm{wt}_o=1+\mathrm{wt}(a)$ and $\mathrm{wt}_\epsilon=\phi(a)$ at both.
\end{itemize}
By Lemma~\ref{ht:lem:rules}(d),(b) (the digits $v$ carry sides), the map~\eqref{ht:eq:alpha} has length $\le2^{\sum_r\kappa_t(r)}=2^{\sum_{y}\kappa(y,t)}$ across $(y,b,\ell)\mapsto\mathrm{oc}(y)b$, as every $p$ with second coordinate $t$ is $r$ or $\sigma r$ for exactly one $r\in\mathrm{Rep}$. Finally
\[
 \sum_{y,s}\kappa(y,s)=2|O|\bigl(x'w+\tfrac52w\bigr)-\tfrac w2\bigl(\mathrm{wt}(\alpha)-2|O|\bigr)+\gamma\,\mathrm{err}(\alpha)=2\beta',
\]
so $\sum_y\kappa(y,t)\le\beta'$ for some $t$.
\end{proof}

\paragraph{Proof of the proposition}
In this paragraph, we assemble the pairing, the tags and the local factors into host data.

\begin{proof}[Proof of Proposition~\ref{m4:inp:host}]
\emph{Constants.} Let $Q=q(x+3)$, $M=2Q^2$, $K_0=2(M+1)3^M+M+2$ and $C=10^5(x+3)^2\,2^{K_0}(K_0+1)$.

\emph{Data.} Let $A_0,A_1$ realize $\mathrm{Div}^{\rm ex}_{D,i}(p;x,x',w,s)$, and let $J,\Theta,N,k,\tau$ satisfy $|J|\le N\le2^k$, $|\Theta|\le\tau$, $2k\le\tau$, $C(\tau+1)\le w$. If $J=\emptyset$, take $G\equiv1$: (a) holds with size $0$; (b) is Lemma~\ref{ht:lem:selrules}(b) and Lemma~\ref{m4:lem:sel}(a) ($\mathsf m_\emptyset=1$); (c), (d) are empty; in (e) the map is constant, of length $\le2^0$, and $\beta=Nw/q\ge0$.

Let $J\ne\emptyset$; fix a bijection $\mathrm{idx}:J\to[|J|]$, and permutations $g_0,\dots,g_{M-1}$ of $J$ by Lemma~\ref{r3:lem:perm} for $(J,Q)$; if $Q|A|>|J|$ and $Q|A'|>|J|$, then $|A|,|A'|\ge\lfloor|J|/Q\rfloor+1$, so subsets of that size give $r<M$, $a\in A$ with $g_ra\in A'$. As $w\ge C(\tau+1)$ and $C\ge4x+15$: $w\ge4x+15$, $\tau\le w$, $3k\le w$, $2x+3\le w$, $2k\le\tau+1$, $|\Theta|,k+1\le\tau+1$, and
\[
 |P^\circ\sqcup B|=1+2(2x+4)+\tau+2=\tau+4x+11\le\tau+C .
\]
Fix the injections $e_1,\dots,e_5$ of the last paragraphs, a bijection $e_6:R^\circ\to(\F\times\F)\sqcup[4x+6]$ with $e_6\langle s,e_\epsilon\rangle=(s,\epsilon)$ (both sides have $4x+10$ elements), and an injection $e_7:\{\mathrm{act},\mathrm{side}\}\sqcup P^\circ\sqcup B\sqcup[w]\hookrightarrow R'=\{\mathrm{act},\mathrm{side}\}\sqcup[\tau+C]\sqcup[w]$ which is the identity on $\{\mathrm{act},\mathrm{side}\}\sqcup[w]$.

Then $\mathcal E=e_6\times e_7$ embeds the new record digits into $J^\natural\times R'$ ($J^\natural=J\times((\F\times\F)\sqcup[4x+6])$); write $\tilde y=y\circ\mathcal E$ for $y\in\F^{J^\natural\times R'}$, and $\mathrm{Un}$ for the digits outside the image of $\mathcal E$.

\emph{The map $G$.} For $(c,z)\in\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\Theta)}\times\F^{J\times L}$ let $c'$ be the tags of the pairing paragraph (for $c$, $g_r$, $e_4,e_5$) and $\mathrm{Pos}(z)\in\F^{J\times\F\times L}$ with $\mathrm{Pos}(z)(y,0,\ell)=\mathrm{in}_{z(\cdot,\ell)}(y)$, $\mathrm{Pos}(z)(y,1,\ell)=\mathrm{out}_{z(\cdot,\ell)}(y)$; put
\[
 G(c,z,y)=\bigl[y_d=0\ (d\in\mathrm{Un})\bigr]\prod_{j\in J}W_{\mathrm{idx}(j)}\bigl(c'_j,\mathrm{Pos}(z)_j,\tilde y_j\bigr).
\]
For $y$ vanishing on $\mathrm{Un}$, $\mathsf m_{J^\natural}(y)=\mathsf m_{J\times R^\circ}(\tilde y)$ (names are compared on all digits; the added digits vanish) and $n_\epsilon(y)$ of Definition~\ref{m4:def:host} equals $n_\epsilon(\tilde y)$ of Proposition~\ref{ht:prop:one} (by $e_6\langle s,e_\epsilon\rangle=(s,\epsilon)$); $y\mapsto\tilde y$ is a bijection from these $y$ onto the new records.

\emph{(a)} Let $\Lambda(c,z)$ be the array of $[y\in D_b]$, $\mathrm{bin}_{k+1}(\mathrm{rk}_{D_b}(y))$, $c'_y$, $\mathrm{Pos}(z)_y$ $(y\in J,\ b\in\F)$; it has $\le|J|(2k+2\tau+2x'w+9)\le|J|(2x+12)w$ digits. By Lemma~\ref{ht:lem:pair}(d), each digit of $\Lambda$ other than the ranks is a function of at most $K_0$ digits of $(c,z)$ and of the rank array (the flags on $B^\ast(y)$, at most $M+1$ digits $c_{g_r^{-1}y}(\theta)$, $c_y(\theta)$ or $z(g_r^{-1}y,\ell)$, $z(y,\ell)$, and one rank digit), hence its graph has plain size $\le2^{K_0}(K_0+1)$ (Lemma~\ref{i2:lem:gsize}(a), Lemma~\ref{c2:lem:digit}(i)); the ranks are given from the indicator arrays by Lemma~\ref{ht:lem:rank} with $n=k+1$, plain size $\le2\cdot2(|J|+1)(k+2)\le24|J|w$.

So $[\lambda=\Lambda(c,z)]$ has plain size $\le|J|(2x+12)w\,2^{K_0}(K_0+1)+24|J|w$ (Lemma~\ref{c2:lem:digit}(ii)), and
\[
 G(c,z,y)=\bigl[y|_{\mathrm{Un}}=0\bigr]\sum_\lambda[\lambda=\Lambda(c,z)]\prod_jW_{\mathrm{idx}(j)}(\lambda_j,\tilde y_j)
\]
has size, by Lemma~\ref{c2:lem:digit}(i)--(iv) and Lemma~\ref{ht:lem:localsize}, at most
\[
 |J|(4x+10)C+|J|(2x+12)w\bigl(1+2^{K_0}(K_0+1)\bigr)+24|J|w+|J|\bigl(36s+10^3(x+3)w\bigr)\le C|J|(s+w),
\]
using $|\mathrm{Un}|\le|J|(4x+10)C$ and $C\le w$: the left side is $\le|J|(s+w)\bigl(36+(4x+10)+(2x+12)2^{K_0+1}(K_0+1)+24+10^3(x+3)\bigr)$. The values lie in $\mathcal R_{[i,i+1)}$ and $|G|_D\le2^{|J|(4s+12(x+2)w)}\le2^{CN(s+w)}$ (Lemma~\ref{ht:lem:localsize}, Lemma~\ref{od:lem:norm}(b)).

Now fix $c$ with $\mathrm{Mt}(c)$, and let $\pi$ be given by Lemma~\ref{ht:lem:pair}(b); $(c',\pi)$ satisfy the hypotheses of the collapse paragraph with $O$.

\emph{(b)} Proposition~\ref{ht:prop:one}(a), Lemma~\ref{m4:lem:sel}(b) with $\lambda=\mathrm{Pos}$, and Lemma~\ref{ht:lem:selrules}(c) for the bijection $y\mapsto\tilde y$ (the factor $[y|_{\mathrm{Un}}=0]$ removes the other $y$) give $\mathrm{Sel}(2|J|,|J|x'w;f\circ\mathrm{Pos},(z,y)\mapsto G(c,z,y)\mathsf m_{J^\natural}(y),(z,y,\epsilon)\mapsto n_\epsilon(y))$, where by Lemma~\ref{ht:lem:pair}(b), applied to $v=z(\cdot,\ell)$ for every $\ell$,
\[
 f(\mathrm{Pos}(z))=\bigl[\mathrm{in}_{z(\cdot,\ell)}(y)=\mathrm{out}_{z(\cdot,\ell)}(\pi y)\ \forall y,\ell\bigr]=\bigl[j\approx j'\Rightarrow z_j=z_{j'}\bigr].
\]
Lemma~\ref{m4:lem:sel}(a) with $2|J|\le2N$, $|J|x'w\le Nxw$.

\emph{(c), (d)} If $G(c,z,y)\mathsf m(y)\ne0$, Proposition~\ref{ht:prop:one}(b) for $\tilde y$ gives $|\{(j,b):y_{(j,(b,\epsilon)),\mathrm{act}}=1\}|=2n_\epsilon(y)$ and $y_{(j,(b,\epsilon)),\mathrm{side}}=\varrho(j,b,\epsilon):=\mathrm{lo}(j,b)$, which depends on $c$ only.

\emph{(e)} Let $\alpha\in\F^{J^\natural}$ and $\tilde\alpha=\alpha\circ e_6$; then $\mathrm{wt}(\tilde\alpha)=\mathrm{wt}(\alpha)$ and $\mathrm{err}(\tilde\alpha)=|\{(j,b,\epsilon):\alpha(j,(b,\epsilon))=1\}|$. The map of Definition~\ref{m4:def:host}(e) is $z\mapsto\Phi(\mathrm{Pos}(z))$ with $\Phi$ the map of Proposition~\ref{ht:prop:one}(c) for $\tilde\alpha$.

The digit $\mathrm{Pos}(z)(y,0,\ell)$ (side $0$) is $0$ or $z(h(y),\ell)$ with $h(y)\in P_0$, of side $c_{h(y)}(\mathrm{side})=0$; the digit $\mathrm{Pos}(z)(y,1,\ell)$ (side $\mathrm{oc}(y)$) is $0$ or, for $y\in P_1\subseteq O$, $z(y,\ell)$ of side $1$. Lemma~\ref{ht:lem:rules}(a) gives length $\le2^{\beta'}$ across $(j,\xi)\mapsto c_j(\mathrm{side})$.

With $f=|D_1|$, Lemma~\ref{ht:lem:pair}(c) gives $2|O|=\mathrm{wt}(c_{\cdot,\mathrm{act}})+2f$ and $q(x+3)f\le|J|\le N$, so, as $x'\le x$,
\[
 |O|(x'w+3w)=\bigl(\tfrac12\mathrm{wt}(c_{\cdot,\mathrm{act}})+f\bigr)(x'+3)w\le\mathrm{wt}(c_{\cdot,\mathrm{act}})\Bigl(\frac{x'w}2+2w\Bigr)+\frac{Nw}q,
\]
and $\beta'\le\beta$ of Definition~\ref{m4:def:host}(e) (also $\frac\gamma2\mathrm{err}\le(x+1)w\,\mathrm{err}$). Lemma~\ref{mb:lem:fac}(a).
\end{proof}

\subsection{Consistency by sorting}\label{cs:sss:cons}
We prove the consistency estimate $\mathrm{CE}$ of Definition~\ref{cf:def:est}(2) (\S\ref{cf:sss:coef}) from two estimates for boxes of the indicator $\mathsf{Loc}$ of Definition~\ref{od:def:records}: a step which trades groups for records (Definition~\ref{cs:def:hyp}(1)) and a local matching estimate (Definition~\ref{cs:def:hyp}(2)); this is Theorem~\ref{cs:thm:cons}.

Consistency of a list of records is reduced to local matching by two kinds of sorting: a signed reduction which turns $\mathsf{Loc}$ into $\mathsf{Cons}$ (Lemma~\ref{cs:lem:signed}), and a sorting of the records by blocks of name digits in which every pass is a stable sort expressed by a matching indicator (Lemmas~\ref{cs:lem:sort}--\ref{cs:lem:radix1}, Proposition~\ref{cs:prop:radix}).

One application of both reductions replaces a consistency problem with $2^{2k}$ records by one with $2^{2\lfloor k/\mu\rfloor}$ records and a controlled increase of the volume $W2^{2k}(k+1)$ (Proposition~\ref{cs:prop:step}); iterating it gives the estimate (Proposition~\ref{cs:prop:iter}). We use the notation of \S\ref{od:sss:defs}, the comparisons of \S\ref{lr:sss:chain}, the formula sizes of Lemma~\ref{bx:lem:calc} and \S\ref{bx:sss:box} (Definition~\ref{b2:def:prog}, Lemmas~\ref{b2:lem:gates}, \ref{b2:lem:arith}, \ref{b2:lem:plain}), the consistency program of Lemma~\ref{p2:lem:cons}, and the conventions, the environment $\mathrm{Env}$ and the rules for boxes of \S\ref{cf:sss:coef} (Lemmas~\ref{cf:lem:boxmono}, \ref{cf:lem:boxcomp}, \ref{cf:lem:boxprod}). In \cite{abcQ} this is \S\S43.1--43.2.

\emph{Conventions.} As in \S\ref{cf:sss:coef}, $b(t)=\lfloor\log_2t\rfloor+1$ $(t\ge1)$, $b(0)=1$; $b$ is nondecreasing. For $W,k\in\N$ put $V(W,k)=W2^{2k}(k+1)$, and for $K,E,Y\in\N$ let $q_K(E,Y)=(E,KY,KY,0,Y)$. For $C\in\N$ put $B_0=B_0(C)=5C+60$. Boxes of the families $\mathsf{Loc}$, $\mathsf{Cons}$ are those of Definition~\ref{od:def:records}; directly from the definition, $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W,N,\tau,v)$ implies $\mathrm{Box}_{h,i}(p,\mathsf{Loc};W',N',\tau',v')$ for $W'\le W$, $N'\le N$, $\tau'\le\tau$, $v'\le v$, and similarly for $\mathsf{Cons}$.

A record of $\mathsf{Loc}$ or $\mathsf{Match}$ has the digits $\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa$; a record of $\mathsf{Cons}$ has the digits $\tau\sqcup\kappa$.

\begin{definition}[The two hypotheses]\label{cs:def:hyp}
Let $x,c,c_2,C,C'\in\N$. Below, $\mathcal V,\mathfrak F,T,h,i_0,i_1,v_0,K,n$ range over all data with $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)$ (Definition~\ref{cf:def:env}), and boxes are taken over $\mathcal V$ in $\mathfrak F$.
\begin{enumerate}
\item The \emph{group step} $\mathrm{GS}(x,c,c_2,C)$: for all such data, all $i,W,W',N,k,\tau,w\in\N$ and all box tuples $p$ with
\begin{gather*}
 i_0\le i,\quad i+3\le i_1,\quad N\le2^k,\quad2k\le\tau,\quad C(\tau+1)\le w,\\
 n\mid w,\quad48n\le w,\quad2^{\lfloor T/2\rfloor+C}\le W,\quad CWN\le2^T,\quad T\le Nw,\quad v_0\le WNw,\quad cW\le c_2W',
\end{gather*}
$\mathrm{Box}_{h,i+3}(p,\mathsf{Loc};W',c_2N,\tau+C,w)$ implies, with $v=WNw$,
\[
 \mathrm{Box}_{h,i}\bigl(p+(3,\,CKv\,b(w)^3,\,CKv\,b(w)^3,\,0,\,xv),\mathsf{Loc};W,N,\tau,xw\bigr).
\]
\item The \emph{local matching estimate} $\mathrm{LE}(x,C,C')$: for all such data and all $i,W,N,k,\tau,w,v\in\N$ with $L=b(k)$ and
\begin{gather*}
 i_0\le i,\quad i+3L\le i_1,\quad N\le2^k,\quad C'(\tau+k+T)^5\le w,\quad n\mid w,\\
 W2^kx^Lw\le v,\quad2^{\lfloor T/2\rfloor+C'}2^kx^Lw\le v,\quad C'v_0\le v,\quad C'v\le2^T,
\end{gather*}
$\mathrm{Box}_{h,i}\bigl((3L,\,C'KLv\,b(x^Lw)^3,\,C'KLv\,b(x^Lw)^3,\,0,\,C'Lv),\mathsf{Loc};W,N,\tau,x^Lw\bigr)$ holds.
\end{enumerate}
\end{definition}

\begin{theorem}[Consistency estimate]\label{cs:thm:cons}
Let $e,x,c,c_2,C,C'\in\N$ with $e\ge1$, $c\ge2$, $c^e\le x$, $c_2\ge1$, $x\le C$, $\mathrm{GS}(x,c,c_2,C)$ and $\mathrm{LE}(x,C,C')$. Then there is $C''\in\N$ with $\mathrm{CE}(e,x,C,C'')$.
\end{theorem}

Theorem~\ref{cs:thm:cons} supplies the hypothesis $\mathrm{CE}$ of Proposition~\ref{cf:prop:term}. The proof is at the end of this subsection.

\paragraph{Boxes and substitutions}
In this paragraph, we add three rules for boxes to those of \S\ref{cf:sss:coef} (Lemma~\ref{cs:lem:box}) and collect the rules for substitutions at one site (Definition~\ref{cs:def:sub}, Lemma~\ref{cs:lem:sub}).

\begin{lemma}\label{cs:lem:box}
Fix $\mathcal V$, $\mathfrak F$, $T$, maps $f,g$ on arrays over $G_T$, $h,i\in\N$ and box tuples $p\le q$.
\begin{itemize}
\item[(a)] If $f$ is sign valued of translated size $s$ with $\alpha$ parameters over $\mathcal V$, then $\mathrm{Box}_{h,i}((0,0,s,\alpha,0),f)$.
\item[(b)] If $f\hookrightarrow_{s,\alpha,a}g$ (Definition~\ref{od:def:subst}) and $\mathrm{Box}_{h,i}(p,g)$, then $\mathrm{Box}_{h,i}(p+(0,a,s+a,\alpha,0),f)$.
\item[(c)] If $\mathrm{Box}_{h,i}(p,f)$ and, in case $k_p<k_q$, $\mathfrak F$ is flat at height $h$ on $[i,i+k_q)$, then $\mathrm{Box}_{h,i}(q,f)$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Take $S=\emptyset$ and $B(z\sqcup u\sqcup v)=f(z)$. Then $|B|_D\le1$, $B(x)\in\{-1,0,1\}\subset\mathcal R_{<i}$, $[u=v]=1$, and $f(z)[u=v]\Longrightarrow_{i,0,c}B$ by Lemma~\ref{lr:lem:local}(a).
(b) Let $A,L,r$ be as in Definition~\ref{od:def:subst}. Apply Lemma~\ref{cf:lem:boxcomp} with $S=\emptyset$, $e=0$, $m=0$ and these $A,L,r$: $L$ is a translated formula over $\mathcal V$ of the same size with the same parameters, and sign valued, so $|L|_D\le1$ and $L(x)\in\mathcal R_{<i}$ (as in the proof of Lemma~\ref{cf:lem:arrow}(b)), and $f(z)=\sum_wL(z\sqcup w)g(r\circ(z\sqcup w))$ gives the comparison hypothesis by Lemma~\ref{lr:lem:local}(a).

This yields $\mathrm{Box}_{h,i}((0,|A|,s+|A|,\alpha,0)+p,f)$; as $|A|\le a$, Lemma~\ref{cf:lem:boxmono} gives the claim.
(c) By Lemma~\ref{cf:lem:boxmono}, $\mathrm{Box}_{h,i}((k_p,m_q,s_q,\alpha_q,a_q),f)$; let $S,B$ realize it. If $k_q=k_p$ we are done. Otherwise $B(x)\in\mathcal R_{<i+k_p}\subseteq\mathcal R_{<i+k_q}$ (Lemma~\ref{od:lem:norm}(d)); $\mathfrak F$ is flat at height $h$ on $[i+k_p,i+k_q)$ (Definition~\ref{od:def:frame}), so $B\Longrightarrow_{i+k_p,k_q-k_p,c}B$ by Lemma~\ref{lr:lem:local}(c), and Lemma~\ref{lr:lem:local}(b) composes it with $f(z)[u=v]\Longrightarrow_{i,k_p,c}B$.
\end{proof}

\begin{definition}[Substitutions at one site]\label{cs:def:sub}
Let $\iota,\kappa$ be finite sets, $f:\F^\iota\to\mathcal R$, $g:\F^\kappa\to\mathcal R$ and $s,a\in\N$. We write $f\hookrightarrow^\circ_{s,a}g$ if there are a finite set $A$ with $|A|\le a$, a sign valued $L:\F^{\iota\sqcup A}\to\mathcal R$ of plain size $\le s$ and $r:\F^{\iota\sqcup A}\to\F^\kappa$ with unary coordinates such that $f(x)=\sum_{u\in\F^A}L(x\sqcup u)\,g(r(x\sqcup u))$ for all $x$.

For $\varphi:\F^\iota\to\F^\mu$ we write $\varphi\hookrightarrow^\circ_{s,a}g$ if the graph indicator $\Gamma_\varphi(x\sqcup y)=[y=\varphi(x)]$ on $\F^{\iota\sqcup\mu}$ satisfies $\Gamma_\varphi\hookrightarrow^\circ_{s,a}g$. For a finite set $Q$ and $f$ as above, $\Pi_Qf(x)=\prod_{q\in Q}f(x(q,\cdot))$ on $\F^{Q\times\iota}$; $f\otimes g$ on $\F^{\iota\sqcup\kappa}$ is $x\mapsto f(x|_\iota)g(x|_\kappa)$; $1$ denotes the constant map on $\F^\emptyset$.
\end{definition}

A constant map $\F^\iota\to\F$ is unary if $\iota\ne\emptyset$; all maps with unary coordinates below have nonempty domains.

\begin{lemma}\label{cs:lem:sub}
Let $f,f'$ on $\F^\iota$, $g$ on $\F^\kappa$, $g'$ on $\F^{\kappa'}$.
\begin{itemize}
\item[(a)] If $f\hookrightarrow^\circ_{s,a}g$, $s\le s'$, $a\le a'$, then $f\hookrightarrow^\circ_{s',a'}g$.
\item[(b)] If $f\hookrightarrow^\circ_{s,a}g$ and $\rho:\F^{\iota'}\to\F^\iota$ has unary coordinates, then $f\circ\rho\hookrightarrow^\circ_{s,a}g$.
\item[(c)] If $f\hookrightarrow^\circ_{s,a}g$, $\rho:\F^\kappa\to\F^{\kappa'}$ has unary coordinates and $g=g'\circ\rho$, then $f\hookrightarrow^\circ_{s,a}g'$.
\item[(d)] If $f\hookrightarrow^\circ_{s,a}g$ and $f'\hookrightarrow^\circ_{s',a'}g'$, then $ff'\hookrightarrow^\circ_{s+s',a+a'}g\otimes g'$.
\item[(e)] If $f$ is defined on $\F^{\iota\sqcup\mu}$ and $f\hookrightarrow^\circ_{s,a}g$, then $x\mapsto\sum_{y\in\F^\mu}f(x\sqcup y)$ satisfies $\hookrightarrow^\circ_{s,|\mu|+a}g$.
\item[(f)] If $f\hookrightarrow^\circ_{s,a}g$ and $Q$ is finite, then $\Pi_Qf\hookrightarrow^\circ_{|Q|s,|Q|a}\Pi_Qg$.
\item[(g)] If $f\hookrightarrow^\circ_{s,a}g$ and $T\in\N$, then $x\mapsto\prod_{g''\in G_T}f(x(g''))$ on $(\F^\iota)^{G_T}$ satisfies $\hookrightarrow_{s,0,a}$ (Definition~\ref{od:def:subst}) the map $y\mapsto\prod_{g''\in G_T}g(y(g''))$ on $(\F^\kappa)^{G_T}$.
\item[(h)] If $f$ is sign valued of plain size $\le s$, then $f\hookrightarrow^\circ_{s,0}1$.
\item[(i)] If $\varphi:\F^\iota\to\F^\mu$ satisfies $\varphi\hookrightarrow^\circ_{s,a}g$ and $f$ on $\F^\mu$ satisfies $f\hookrightarrow^\circ_{s',a'}g'$, then $f\circ\varphi\hookrightarrow^\circ_{s+s',|\mu|+a+a'}g\otimes g'$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $A,L,r$ (and $A',L',r'$) realize the hypotheses. Compositions of maps with unary coordinates have unary coordinates, and by Lemma~\ref{b2:lem:plain}(e) composing $L$ with such a map keeps its plain size.
(a) is clear. (b) Use $A$, $L\circ(\rho\sqcup\mathrm{id}_A)$, $r\circ(\rho\sqcup\mathrm{id}_A)$. (c) Use $A$, $L$, $\rho\circ r$. (d) Use $A\sqcup A'$, $L(x\sqcup u)L'(x\sqcup u')$ (Lemma~\ref{b2:lem:plain}(b),(e)) and $r(x\sqcup u)\sqcup r'(x\sqcup u')$; the product of the two sums is the sum over $\F^{A\sqcup A'}$. (e) Use $\mu\sqcup A$ with the same $L,r$. (f) Use $Q\times A$, $\prod_qL(x(q,\cdot)\sqcup u(q,\cdot))$ (Lemma~\ref{b2:lem:plain}(b),(e)) and $(q,k)\mapsto r(x(q,\cdot)\sqcup u(q,\cdot))_k$; $\prod_q\sum_{u_q}=\sum_u\prod_q$. (g) The map $x\sqcup u\mapsto\prod_{g''}L(x(g'')\sqcup u(g''))$ is a translated formula of size $\le s$ over $\mathcal V_\emptyset$ with sign values (Lemma~\ref{bx:lem:calc}(e)); apply $r$ at every site and interchange $\prod_{g''}$ and $\sum_u$ as in (f). (h) Use $A=\emptyset$, $L=f$, $r$ the empty map. (i) $f(\varphi(x))=\sum_{y\in\F^\mu}\Gamma_\varphi(x\sqcup y)f(y)$; apply (b) to $f$ with $\rho(x\sqcup y)=y$, then (d) and (e).
\end{proof}

\paragraph{The signed reduction and the base case}
In this paragraph, we bound the plain size of the consistency indicator $\mathsf k_J$, prove that adding inactive records does not change $\mathsf m_J$, and reduce $\mathsf{Loc}$ to $\mathsf{Cons}$ by a signed sum (Lemmas~\ref{cs:lem:ksize}--\ref{cs:lem:signed}, Corollary~\ref{cs:cor:signed}); this gives the boxes for few records (Lemma~\ref{cs:lem:base}).

\begin{lemma}\label{cs:lem:ksize}
Let $J,\tau,\kappa$ be finite and $\sigma\in\N$ with $|J|\le2^\sigma$. Then $\mathsf k_J$ on $\F^{J\times(\tau\sqcup\kappa)}$ has plain size $\le1000|J|(|\tau|+|\kappa|+1)(\sigma+1)^2$.
\end{lemma}
\begin{proof}
If $J=\emptyset$, $\mathsf k_J=1$ is the empty formula. Let $|J|\ge1$, $t=|\tau|+|\kappa|$, and $u$ least with $2^u\ge|J|$; then $u\le\sigma$ and $2^u\le2|J|$. Consider the site program for $T=0$ on $J\times(\tau\sqcup\kappa)$ consisting of the two constant gates and the extension of Lemma~\ref{p2:lem:cons} for $Y=J$ and the registers $\kappa_j=(j,\cdot)|_\tau$, $w_j=(j,\cdot)|_\kappa$ of widths $|\tau|,|\kappa|$. Its length is
\[
 n_0\le2+2^{u-2}u(u+1)(10|\tau|+4|\kappa|+1)+2^{u+1}|\tau|\le2|J|+5|J|(\sigma+1)^2(t+1)+4|J|(t+1).
\]
The right side of \eqref{p2:eq:cons} is a product of $(2^u-1)|\kappa|\le2|J|(t+1)$ ternary factors reading gates, and equals $\mathsf k_J$. By Lemma~\ref{b2:lem:plain}(h), $\mathsf k_J$ has plain size $\le n_0+2|J|(t+1)\le13|J|(t+1)(\sigma+1)^2$.
\end{proof}

\begin{lemma}\label{cs:lem:pad}
Let $J\subseteq J'$ be finite, and let a record datum $(c',w')$ on $J'$ restrict to $(c,w)$ on $J$, with $c'_j(\mathrm{act})=0$ for $j\in J'\setminus J$. Then $\mathsf m_{J'}(c',w')=\mathsf m_J(c,w)$.
\end{lemma}
\begin{proof}
An inactive record is no mate of any record. Hence the mates of an active record are the same in $J$ and $J'$, and $\mathrm{Mt}$ and the condition on the words quantify over active records and their mates only.
\end{proof}

\begin{lemma}\label{cs:lem:signed}
Let $J,\tau,\kappa$ be finite, $k\in\N$, $|J|\le2^k$, $\tau^+=\{\ast\}\sqcup\tau$ and $\kappa^+=\kappa\sqcup(\{0,1\}\times[k+1])$. Then $\mathsf m_J$ on $\F^{J\times(\{\mathrm{act},\mathrm{side}\}\sqcup\tau\sqcup\kappa)}$ satisfies
\[
 \mathsf m_J\hookrightarrow^\circ_{|J|(|\kappa|+2k+3),\;|J|(|\kappa|+2k+2)}\mathsf k_J\quad\text{on }\F^{J\times(\tau^+\sqcup\kappa^+)} .
\]
\end{lemma}
\begin{proof}
Fix an injection $j\mapsto e_j$ of $J$ into $\{\epsilon\in\F^{[k+1]}:\epsilon(0)=0\}$. For a datum $x$ write $a_j=x(j,\mathrm{act})$, $\varsigma_j=x(j,\mathrm{side})$, $\nu_j=x(j,\cdot)|_\tau$, $w_j=x(j,\cdot)|_\kappa$. The auxiliary digits are $A=J\times(\kappa\sqcup(\{0,1\}\times[k+1]))$, written $u=(\omega_j,\beta_{j,0},\beta_{j,1})_j$ with $\omega_j\in\F^\kappa$, $\beta_{j,\epsilon}\in\F^{[k+1]}$; $|A|=|J|(|\kappa|+2k+2)$.

Let $r(x\sqcup u)$ give record $j$ the name $(a_j,\nu_j)\in\F^{\tau^+}$ and the word $(\omega_j,\beta_{j,0},\beta_{j,1})\in\F^{\kappa^+}$ (copies of digits), and
\[
 L(x\sqcup u)=\prod_{j\in J}(-1)^{\beta_{j,0}(0)+\beta_{j,1}(0)}\prod_{t\in\kappa}[\omega_j(t)=a_jw_j(t)]\prod_{\epsilon\in\{0,1\}}\prod_{t\le k}\Bigl[\begin{array}{l}a_j=0\Rightarrow\beta_{j,\epsilon}(t)=0,\\ a_j=1,\ \varsigma_j=\epsilon\Rightarrow\beta_{j,\epsilon}(t)=e_j(t)\end{array}\Bigr],
\]
a product of $|J|(1+|\kappa|+2(k+1))$ ternary factors with values in $\{-1,0,1\}$. Call $u$ \emph{contributing} if $L(x\sqcup u)\,\mathsf k_J(r(x\sqcup u))\ne0$. For contributing $u$: $\omega_j=0=\beta_{j,\epsilon}$ if $a_j=0$; $\omega_j=w_j$ and $\beta_{j,\varsigma_j}=e_j$ if $a_j=1$. Two records have equal new names iff both are inactive with equal names, or $i\approx j$; inactive records have equal (zero) words.

Hence $u$ satisfying the factors of $L$ is contributing iff for all $i\approx j$: $w_i=w_j$, $\beta_{i,0}=\beta_{j,0}$, $\beta_{i,1}=\beta_{j,1}$. In particular, for contributing $u$ and $i\approx j$ with $\varsigma_i=\varsigma_j$: $e_i=\beta_{i,\varsigma_i}=\beta_{j,\varsigma_j}=e_j$, so $i=j$. $(\ast)$

\emph{Case 1: every active $i$ has a mate $j$ with $\varsigma_j\ne\varsigma_i$.} Let $u$ be contributing and $i$ active. By $(\ast)$ the mates of $i$ other than $i$ have the side $1-\varsigma_i$, and two of them, $j,j'$, satisfy $e_j=\beta_{j,1-\varsigma_i}=\beta_{j',1-\varsigma_i}=e_{j'}$; so $i$ has exactly one further mate $j$, of the opposite side.

Thus $\mathrm{Mt}(c)$ holds, words of mates agree, $\mathsf m_J=1$, and $u$ is determined: $\beta_{i,\epsilon}=\beta_{j,\epsilon}$ is $e$ of the record of side $\epsilon$ in $\{i,j\}$; its sign is $(-1)^{e_i(0)+e_j(0)}=1$. Conversely, if $\mathsf m_J=1$ this $u$ is contributing. Hence the sum equals $\mathsf m_J$.

\emph{Case 2: some active $i$ has all its mates of side $\varsigma_i$.} Then $\mathrm{Mt}(c)$ fails and $\mathsf m_J=0$. Let $M_i$ be the set of mates of $i$ and $u\mapsto u'$ the involution toggling $\beta_{j,1-\varsigma_i}(0)$ for $j\in M_i$. If no assignment contributes, the sum vanishes. Otherwise fix a contributing $u$.

By $(\ast)$, $M_i=\{i\}$; the factors of $L$ do not restrict $\beta_{i,1-\varsigma_i}$, the new-name class of $i$ is $M_i$, so $u'$ is contributing, and $L(x\sqcup u')=-L(x\sqcup u)$. As $u\mapsto u'$ is an involution ($M_i$ depends on $x$ only), $u$ is contributing iff $u'$ is, the terms of $u$ and $u'$ cancel, and the sum is $0=\mathsf m_J$.
\end{proof}

\begin{corollary}\label{cs:cor:signed}
Let $T,k\in\N$.
\begin{itemize}
\item[(a)] For finite $Q,J,\tau,\kappa$ with $|J|\le2^k$, $\mathsf{Loc}_{Q,J,\tau,\kappa}\hookrightarrow_{s,0,a}\mathsf{Cons}_{Q,J,\tau^+,\kappa^+}$ with $s=|Q||J|(|\kappa|+2k+3)$, $a=|Q||J|(|\kappa|+2k+2)$.
\item[(b)] If $\mathrm{Box}_{h,i}(p,\mathsf{Cons};W,N,b)$, $N\le2^k$ and $\tau+v+2k+3\le b$, then
\[
 \mathrm{Box}_{h,i}\bigl(p+(0,WNb,2WNb,0,0),\mathsf{Loc};W,N,\tau,v\bigr).
\]
\end{itemize}
\end{corollary}
\begin{proof}
(a) Lemma~\ref{cs:lem:signed}, Lemma~\ref{cs:lem:sub}(f) for $Q$ and (g). (b) Let
\[
 |Q|\le W,\qquad |J|\le N,\qquad |\tau'|\le\tau,\qquad |\kappa|\le v.
\]
Then
\[
 |\tau'^+|+|\kappa^+|=|\tau'|+|\kappa|+2k+3\le b,
\]
so $\mathrm{Box}_{h,i}(p,\mathsf{Cons}_{Q,J,\tau'^+,\kappa^+})$; by (a) and Lemma~\ref{cs:lem:box}(b), $\mathrm{Box}_{h,i}(p+(0,a,s+a,0,0),\mathsf{Loc}_{Q,J,\tau',\kappa})$ with $s,a\le WNb$, and Lemma~\ref{cf:lem:boxmono} gives the claim.
\end{proof}

\begin{lemma}\label{cs:lem:base}
If $N\le2^\sigma$, then $\mathrm{Box}_{h,i}\bigl((0,0,1000WN(b+1)(\sigma+1)^2,0,0),\mathsf{Cons};W,N,b\bigr)$ for all $h,i$.
\end{lemma}
\begin{proof}
For $|Q|\le W$, $|J|\le N$, $|\tau|+|\kappa|\le b$, $\Pi_Q\mathsf k_J$ has plain size $\le1000WN(b+1)(\sigma+1)^2$ over $\mathcal V$ (Lemma~\ref{cs:lem:ksize}, Lemma~\ref{b2:lem:plain}(a),(b),(e)). By Lemma~\ref{bx:lem:calc}(e), $\mathsf{Cons}_{Q,J,\tau,\kappa}$ is a translated formula of this size; it is sign valued. Apply Lemma~\ref{cs:lem:box}(a).
\end{proof}

\paragraph{Sorting by matching}
In this paragraph, we express a stable sort by a matching indicator (Lemma~\ref{cs:lem:sort}), test consistency of a list in which equal names are adjacent (Lemma~\ref{cs:lem:scan}), and sort a list of records by blocks of name digits, each pass consisting of stable sorts of strips and of whole blocks (Definition~\ref{cs:def:layout}, Lemmas~\ref{cs:lem:pass}, \ref{cs:lem:radix1}). This gives an arrow from $\mathsf{Cons}$ to a product of two indicators $\mathsf{Loc}$ (Proposition~\ref{cs:prop:radix}, Corollary~\ref{cs:cor:radix}).

For a finite set $D$ (the \emph{record digits}), $R\in\F^D$ and a sequence $\vartheta=(\vartheta_0,\dots,\vartheta_{h-1})$ in $D$ put $\mathrm{key}_\vartheta(R)=\mathrm{num}(R(\vartheta_0),\dots,R(\vartheta_{h-1}))\in[2^h]$. For a finite totally ordered set $I$ and $X\in(\F^D)^I$, the \emph{stable sort} of $X$ by $\vartheta$ is the unique permutation $\sigma_X$ of $I$ such that $p\mapsto(\mathrm{key}_\vartheta(X_{\sigma_Xp}),\sigma_Xp)$ is strictly increasing for the lexicographic order; $\mathrm{Sort}_\vartheta(X)=X\circ\sigma_X$.

It exists and is unique since the pairs $(\mathrm{key}_\vartheta(X_q),q)$ $(q\in I)$ are distinct. Thus $\mathrm{key}_\vartheta(X_{\sigma_Xp})\le\mathrm{key}_\vartheta(X_{\sigma_Xp'})$ for $p<p'$, with $\sigma_Xp<\sigma_Xp'$ in case of equality.

\begin{lemma}[Stable sort]\label{cs:lem:sort}
Let $I$ be a finite totally ordered set, $1\le|I|\le N\le2^\tau$, $D$ finite and $\vartheta\in D^h$. Then $\mathrm{Sort}_\vartheta:\F^{I\times D}\to\F^{I\times D}$ satisfies $\mathrm{Sort}_\vartheta\hookrightarrow^\circ_{N(6(h+\tau)+4),\,N\tau}\mathsf m_{[2N]}$, for records with name digits $[\tau]$ and word digits $D$.
\end{lemma}
\begin{proof}
Identify $I$ with $[m]$, $m=|I|$, by the increasing bijection, and $\{0,1\}\times[m]$ with a subset of $[2N]$. For $q<m$ let $\bar q\in\F^{[\tau]}$ be the binary digits of $q$ ($q<2^\tau$). The auxiliary digits are $a=(a_p)_{p<m}$, $a_p\in\F^{[\tau]}$.

On $X\sqcup Y\sqcup a$ let $r$ give the record $(0,q)$ the flags $\mathrm{act}=1$, $\mathrm{side}=0$, the name $\bar q$ and the word $X_q$, the record $(1,p)$ the flags $1,1$, the name $a_p$ and the word $Y_p$, and the remaining records of $[2N]$ zero digits; these are copies of digits or constants. Let
\[
 L(X\sqcup Y\sqcup a)=\prod_{p<m-1}\bigl[\mathrm{key}_\vartheta(Y_p)2^\tau+\mathrm{num}(a_p)<\mathrm{key}_\vartheta(Y_{p+1})2^\tau+\mathrm{num}(a_{p+1})\bigr].
\]
Each factor compares two registers of width $h+\tau$ (digits of $a_p$ first): by Lemma~\ref{b2:lem:arith}(b) it is the output of a program of $2+6(h+\tau)+1$ gates, hence of plain size $\le6(h+\tau)+4$ (Lemma~\ref{b2:lem:plain}(h)); so $L$ has plain size $\le N(6(h+\tau)+4)$ and values in $\{0,1\}$, and $|[m]\times[\tau]|\le N\tau$. By Lemma~\ref{cs:lem:pad} the inactive records do not change $\mathsf m_{[2N]}$.

Let $L\,\mathsf m_{[2N]}(r(X\sqcup Y\sqcup a))=1$. The names $\bar q$ of the inputs are distinct. By $\mathrm{Mt}$, each output $(1,p)$ has a unique mate of side $0$, the input $(0,\pi p)$ with $\bar{\pi p}=a_p$, and no output mate; so $\pi:[m]\to[m]$ is injective, hence bijective, and $Y_p=X_{\pi p}$. By $L$, $p\mapsto(\mathrm{key}_\vartheta(X_{\pi p}),\pi p)$ is strictly increasing, so
\[
 \pi=\sigma_X,\qquad Y=\mathrm{Sort}_\vartheta(X),\qquad a_p=\overline{\sigma_Xp}.
\]

Conversely, for $Y=\mathrm{Sort}_\vartheta(X)$ and $a_p=\overline{\sigma_Xp}$ the records $(1,p)$, $(0,\sigma_Xp)$ are the only mates, of opposite sides and equal words, and $L=1$. Hence
\[
 \sum_aL\,\mathsf m_{[2N]}(r(\cdots))=[Y=\mathrm{Sort}_\vartheta(X)].
\]
\end{proof}

For record digits $D'=N'\sqcup\{\pi\}\sqcup\kappa$ (names $N'$, presence $\pi$, values $\kappa$), a record $R\in\F^{D'}$ is \emph{present} if $R(\pi)=1$. For $X\in(\F^{D'})^I$ ($I$ finite, totally ordered) put
\[
 \mathrm{Cs}(X)=\bigl[\forall p,q\in I:\ X_p,X_q\text{ present},\ X_p|_{N'}=X_q|_{N'}\ \Rightarrow\ X_p=X_q\bigr].
\]
For $\Lambda\subseteq N'$, $X$ is \emph{$\Lambda$-contiguous} if for all $p<q<u$ in $I$ with $X_p,X_q,X_u$ present and $X_p|_\Lambda=X_u|_\Lambda$ also $X_q|_\Lambda=X_p|_\Lambda$. Every $X$ is $\emptyset$-contiguous.

\begin{lemma}[Scan]\label{cs:lem:scan}
For $I,D'$ as above with $|I|\ge1$ there is a sign valued $\Phi$ on $\F^{I\times D'}$ of plain size $\le10|I|(|D'|+1)$ with $\Phi(X)=\mathrm{Cs}(X)$ for every $N'$-contiguous $X$.
\end{lemma}
\begin{proof}
Let $p_0<\dots<p_{m-1}$ be the elements of $I$. A site program ($T=0$) on $I\times D'$ forms registers $U_0,\dots,U_{m-1}$ of width $|D'|$: $U_0=X_{p_0}$ (input references), and $U_{t+1}$ equal to $X_{p_{t+1}}$ if $X_{p_{t+1}}(\pi)=1$ and to $U_t$ otherwise ($3|D'|+1$ gates, Lemma~\ref{b2:lem:arith}(c)).

For $t<m-1$ it forms $g_t=[X_{p_{t+1}}(\pi)=1,\ U_t(\pi)=1,\ X_{p_{t+1}}|_{N'}=U_t|_{N'}]$ and $f_t=[X_{p_{t+1}}|_\kappa=U_t|_\kappa]$ (at most $2|D'|+2$ gates: one equality gate per digit and conjunctions).

With the $m-1$ ternary factors $[g_t=0\ \text{or}\ f_t=1]$, Lemma~\ref{b2:lem:plain}(h) gives a formula $\Phi$ of plain size $\le2+m(5|D'|+3)+m\le10m(|D'|+1)$ with values in $\{0,1\}$. By induction, $U_t$ is the record at the largest $p_s\le p_t$ with $X_{p_s}$ present, and $U_t=X_{p_0}$ (not present) if there is none. Hence $\Phi(X)=1$ iff every present $X_q$ with a preceding present record $X_{q'}$ ($q'<q$ largest) satisfies $X_q|_{N'}=X_{q'}|_{N'}\Rightarrow X_q=X_{q'}$.

This follows from $\mathrm{Cs}(X)=1$. Conversely let $X$ be $N'$-contiguous, $\Phi(X)=1$, and $q<q'$ present with equal names. By contiguity all present records between $q$ and $q'$ have the same names, and the consecutive present records from $q$ to $q'$ are equal by $\Phi(X)=1$; so $X_q=X_{q'}$.
\end{proof}

\begin{definition}[Layouts and passes]\label{cs:def:layout}
Fix $L,d\ge1$, a finite set $\kappa$ and the record digits $D=([L]\times[d])\sqcup\{\pi\}\sqcup\kappa$ (names $N'=[L]\times[d]$). For $l<L$ let $\vartheta^l=((l,0),\dots,(l,d-1))$, $\mathrm{key}_l=\mathrm{key}_{\vartheta^l}$ and $\Lambda_l=\{l,\dots,L-1\}\times[d]$.

For $G,B,\beta\ge1$ the \emph{layout positions} are $P(G,B,\beta)=[G]\times[B]\times[\beta]$, ordered lexicographically; $\{g\}\times[B]\times[\beta]$ is the \emph{strip} $g$ and $\{(g,b)\}\times[\beta]$ the \emph{block} $(g,b)$.

A \emph{layout} is $X\in(\F^D)^{P(G,B,\beta)}$. For $j<2^d$ the \emph{blank} $\epsilon_j\in\F^D$ has $\epsilon_j(l,t)=$ the $t$-th binary digit of $j$ $(l<L,t<d)$, $\epsilon_j(\pi)=0$ and $\epsilon_j|_\kappa=0$; so $\mathrm{key}_l(\epsilon_j)=j$. The \emph{pass} on $l$ maps a layout $X$ on $P(G,B,\beta)$ to $Y=\mathrm{Pass}_l(X)$ on $P(G,B+2^d,\beta)$:
\begin{enumerate}
\item for $g<G$ let $E_g\in(\F^D)^{[B+2^d]\times[\beta]}$ be $E_g(b,i)=X_{(g,b,i)}$ $(b<B)$, $E_g(B+j,i)=\epsilon_j$ $(j<2^d)$, and $a_g=\mathrm{Sort}_{\vartheta^l}(E_g)$ with the permutation $\sigma_g$;
\item the blocks $(g,b)\in[G]\times[B+2^d]$ (ordered lexicographically) carry the words $\bar a_{(g,b)}=(a_g(b,i))_{i<\beta}\in(\F^D)^{[\beta]}$; let $\varrho$ be the stable sort of $(\bar a_{(g,b)})$ by $\bar\vartheta^l=((\beta-1,(l,t)))_{t<d}$, i.e.\ by $\mathrm{key}_l$ of the last record of the block, and $Y_{(g',b',i)}=\bar a_{\varrho(g',b')}(i)$.
\end{enumerate}
\end{definition}

\begin{lemma}[One pass]\label{cs:lem:pass}
In Definition~\ref{cs:def:layout} let $l<L$, $X$ a layout on $P(G,B,\beta)$ and $Y=\mathrm{Pass}_l(X)$.
\begin{itemize}
\item[(a)] $\mathrm{Cs}(Y)=\mathrm{Cs}(X)$.
\item[(b)] If $X$ is $\Lambda_{l+1}$-contiguous, then $Y$ is $\Lambda_l$-contiguous.
\item[(c)] If $B+2^d\le n$, $n\beta\le2^{\tau_1}$, $Gn\le2^{\tau_2}$, then $\mathrm{Pass}_l\hookrightarrow^\circ_{s,a}(\Pi_{[G]}\mathsf m^{(1)})\otimes\mathsf m^{(2)}$ with $s=Gn\beta(6(d+\tau_1)+4)+Gn(6(d+\tau_2)+4)$ and $a=Gn\beta\tau_1+Gn\tau_2+Gn\beta|D|$, where $\mathsf m^{(1)}=\mathsf m_{[2n\beta]}$ with names $[\tau_1]$ and words $D$, and $\mathsf m^{(2)}=\mathsf m_{[2Gn]}$ with names $[\tau_2]$ and words $[\beta]\times D$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Sources.} If $Y_P$ is present, $P=(g',b',i)$, let $(g,b)=\varrho(g',b')$; then $Y_P=a_g(b,i)=E_g(\sigma_g(b,i))$ is present, so $\sigma_g(b,i)=(c,j)$ with $c<B$ (blanks are not present) and $Y_P=X_{\mathrm{src}(P)}$ with $\mathrm{src}(P)=(g,c,j)$. Since $\sigma_g$ and $\varrho$ are bijections, every $X_{(g,c,j)}$ equals some $Y_P$.

(a) By the sources, $\{Y_P:Y_P\text{ present}\}=\{X_p:X_p\text{ present}\}$, and $\mathrm{Cs}$ depends only on this set.

\emph{Key of a block.} If $a_g(b,i)$ is present, then $\mathrm{key}_l(a_g(b,i))=\mathrm{key}_l(a_g(b,\beta-1))$. Indeed, let $j=\mathrm{key}_l(a_g(b,i))$ and $\sigma_g(b,i)=(c,t)$, $c<B$. The positions of $a_g$ with key $j$ form an interval (keys are nondecreasing), on which $\sigma_g$ is increasing.

It contains the $\beta$ positions $\sigma_g^{-1}(B+j,i')$ $(i'<\beta)$, all after $(b,i)$ since $(B+j,i')>(c,t)$. So the interval contains $(b,i)$ and at least $\beta$ later positions, hence $(b,\beta-1)$.

\emph{Order.} Let $P=(g',b',i)<P'=(g'',b'',i')$ with $Y_P,Y_{P'}$ present, $(g_1,b_1)=\varrho(g',b')$, $(g_2,b_2)=\varrho(g'',b'')$. We claim $\mathrm{key}_l(Y_P)\le\mathrm{key}_l(Y_{P'})$, and $\mathrm{src}(P)<\mathrm{src}(P')$ in case of equality. If $(g',b')<(g'',b'')$, stability of $\varrho$ and the key of a block give $\mathrm{key}_l(Y_P)\le\mathrm{key}_l(Y_{P'})$, and $(g_1,b_1)<(g_2,b_2)$ in case of equality.

If $(g',b')=(g'',b'')$, then $i<i'$ and both keys equal the key of the block. In case of equal keys thus $(g_1,b_1,i)<(g_2,b_2,i')$. If $g_1<g_2$, then $\mathrm{src}(P)<\mathrm{src}(P')$ as the strips are compared first. If $g_1=g_2$, then $(b_1,i)<(b_2,i')$ with equal keys, so $\sigma_{g_1}(b_1,i)<\sigma_{g_1}(b_2,i')$ by stability, and again $\mathrm{src}(P)<\mathrm{src}(P')$.

(b) Let $P<Q<U$ with $Y_P,Y_Q,Y_U$ present and $Y_P|_{\Lambda_l}=Y_U|_{\Lambda_l}$. Then $\mathrm{key}_l(Y_P)=\mathrm{key}_l(Y_U)$; by the order, $\mathrm{key}_l(Y_Q)$ equals it and $\mathrm{src}(P)<\mathrm{src}(Q)<\mathrm{src}(U)$. As $X$ is $\Lambda_{l+1}$-contiguous,
\[
 Y_Q|_{\Lambda_{l+1}}=X_{\mathrm{src}(Q)}|_{\Lambda_{l+1}}=Y_P|_{\Lambda_{l+1}},
\]
and equal keys give equal digits on $\{l\}\times[d]$.

(c) $\mathrm{Pass}_l=S_2\circ S_1$ with $S_1(X)=(a_g)_{g<G}$ and $S_2((a_g)_g)=Y$. Each $X\mapsto E_g$ has coordinates which are copies of digits or constants; $|[B+2^d]\times[\beta]|\le n\beta\le2^{\tau_1}$; by Lemma~\ref{cs:lem:sort} with $N=n\beta$, $h=d$, and Lemma~\ref{cs:lem:sub}(b) for each $g$ and (d) iterated over $g<G$, $S_1\hookrightarrow^\circ_{Gn\beta(6(d+\tau_1)+4),\,Gn\beta\tau_1}\Pi_{[G]}\mathsf m^{(1)}$ (the graph of $S_1$ is the product over $g$ of the graphs of $\mathrm{Sort}_{\vartheta^l}\circ E_g$).

The block sort has $|[G]\times[B+2^d]|\le Gn\le2^{\tau_2}$ items with record digits $[\beta]\times D$, and $S_2$ is the block sort followed by a relabeling; Lemma~\ref{cs:lem:sort} with $N=Gn$, $h=d$ and Lemma~\ref{cs:lem:sub}(b) give $S_2\hookrightarrow^\circ_{Gn(6(d+\tau_2)+4),\,Gn\tau_2}\mathsf m^{(2)}$.

The graph of $S_2\circ S_1$ is $\sum_{a}\Gamma_{S_1}(X\sqcup a)\Gamma_{S_2}(a\sqcup Y)$, so Lemma~\ref{cs:lem:sub}(b),(d),(e) give the claim, the summed digits $a$ being $|P(G,B+2^d,\beta)\times D|\le Gn\beta|D|$ in number.
\end{proof}

\begin{lemma}[Sorting by digit blocks]\label{cs:lem:radix1}
Let $G,B,\beta,L,d,n,b\ge1$, $\tau_1,\tau_2\in\N$ and $J,\tau,\kappa$ finite with
\[
 |J|\le GB\beta,\quad|\tau|+1\le Ld,\quad Ld+|\kappa|+1\le b,\quad B+L2^d\le n,\quad n\beta\le2^{\tau_1},\quad Gn\le2^{\tau_2}.
\]
With $D$, $\mathsf m^{(1)},\mathsf m^{(2)}$ as in Definition~\ref{cs:def:layout} and Lemma~\ref{cs:lem:pass}(c),
\[
 \mathsf k_J\hookrightarrow^\circ_{s,a}\Pi_{[L]}\bigl((\Pi_{[G]}\mathsf m^{(1)})\otimes\mathsf m^{(2)}\bigr)\quad\text{on }\F^{J\times(\tau\sqcup\kappa)},
\]
$s=1+10Gn\beta(b+1)+L\bigl(Gn\beta(6(d+\tau_1)+4)+Gn(6(d+\tau_2)+4)\bigr)$, $a=1+L(2Gn\beta b+Gn\beta\tau_1+Gn\tau_2)$.
\end{lemma}
\begin{proof}
Note $|D|=Ld+1+|\kappa|\le b$. Let
\[
 s_1=Gn\beta(6(d+\tau_1)+4)+Gn(6(d+\tau_2)+4),\qquad a_1=2Gn\beta b+Gn\beta\tau_1+Gn\tau_2.
\]
We show by induction on $r\le L$: for every $B'\ge1$ with $B'+r2^d\le n$ there is $\Phi_r$ on layouts of $P(G,B',\beta)$ with $\Phi_r\hookrightarrow^\circ_{10Gn\beta(b+1)+rs_1,\,ra_1}\Pi_{[r]}\bigl((\Pi_{[G]}\mathsf m^{(1)})\otimes\mathsf m^{(2)}\bigr)$ and $\Phi_r(X)=\mathrm{Cs}(X)$ for every $\Lambda_r$-contiguous $X$ ($\Lambda_L=\emptyset$).

For $r=0$ take $\Phi$ of Lemma~\ref{cs:lem:scan} on $I=P(G,B',\beta)$, $|I|\le Gn\beta$, and Lemma~\ref{cs:lem:sub}(h) ($\Pi_\emptyset=1$). For $r\to r+1$ let $B'+(r+1)2^d\le n$, take $\Phi_r$ for $B'+2^d$ and put $\Phi_{r+1}=\Phi_r\circ\mathrm{Pass}_r$. If $X$ is $\Lambda_{r+1}$-contiguous, $\mathrm{Pass}_r(X)$ is $\Lambda_r$-contiguous and $\Phi_{r+1}(X)=\mathrm{Cs}(\mathrm{Pass}_r X)=\mathrm{Cs}(X)$ (Lemma~\ref{cs:lem:pass}(a),(b)).

Lemma~\ref{cs:lem:pass}(c) ($B'+2^d\le n$), Lemma~\ref{cs:lem:sub}(i) and a relabeling of the target (Lemma~\ref{cs:lem:sub}(c),(a)) give the size bounds: the arrow of Lemma~\ref{cs:lem:pass}(c) has the bounds $s_1$ and $a_1-Gn\beta b$, and the summed digits of $\mathrm{Pass}_r(X)$ number $\le Gn\beta|D|\le Gn\beta b$.

Fix an injection $\iota_0:J\to P(G,B,\beta)$ and a surjection $f_0:[L]\times[d]\to\tau\sqcup\{\ast\}$. For $x\in\F^{J\times(\tau\sqcup\kappa)}$ and $z\in\F$ let $X(x,z)$ be the layout with $X_{\iota_0(j)}(l,t)=x(j,f_0(l,t))$ if $f_0(l,t)\in\tau$, $=z$ if $f_0(l,t)=\ast$, $X_{\iota_0(j)}(\pi)=1+z$, $X_{\iota_0(j)}|_\kappa=x(j,\cdot)|_\kappa$, and all digits $z$ at the other positions; its coordinates are unary.

For $z=0$ the present records are the $X_{\iota_0(j)}$, two of them have equal names iff $x(j,\cdot)|_\tau=x(j',\cdot)|_\tau$ ($f_0$ is onto $\tau$), and they are equal iff their values are; so $\mathrm{Cs}(X(x,0))=\mathsf k_J(x)$. Every layout is $\Lambda_L$-contiguous, so with $r=L$, $B'=B$,
\[
 \mathsf k_J(x)=\sum_{z\in\F}[z=0]\,\Phi_L(X(x,z)) .
\]
Lemma~\ref{cs:lem:sub}(b) for $\Phi_L\circ X$, (d) with $[z=0]\hookrightarrow^\circ_{1,0}1$ (Lemma~\ref{cs:lem:sub}(h)) and (e) for the digit $z$ give the claim; $Ls_1$ and $La_1$ are the stated terms.
\end{proof}

\begin{proposition}[Consistency by two sortings]\label{cs:prop:radix}
Let $T\in\N$, $Q$ finite, $G$, $B$, $\beta$, $L$, $d$, $n$, $b$, $\tau_1$, $\tau_2$, $J$, $\tau$, $\kappa$ be as in Lemma~\ref{cs:lem:radix1}, and $w=b+\tau_1+\tau_2$. Then
\[
 \mathsf{Cons}_{Q,J,\tau,\kappa}\hookrightarrow_{s,0,a}\mathsf L_1\otimes\mathsf L_2,\qquad\mathsf L_1=\mathsf{Loc}_{Q\times[L]\times[G],[2n\beta],[\tau_1],D},\quad\mathsf L_2=\mathsf{Loc}_{Q\times[L],[2Gn],[\tau_2],[\beta]\times D},
\]
with $s=10^8(L+1)|Q|Gn\beta w$ and $a=10L|Q|Gn\beta w$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{cs:lem:sub}(f) for $Q$ to Lemma~\ref{cs:lem:radix1}, relabel the target $\Pi_Q\Pi_{[L]}((\Pi_{[G]}\mathsf m^{(1)})\otimes\mathsf m^{(2)})=(\Pi_{Q\times[L]\times[G]}\mathsf m^{(1)})\otimes(\Pi_{Q\times[L]}\mathsf m^{(2)})$ (Lemma~\ref{cs:lem:sub}(c)) and apply Lemma~\ref{cs:lem:sub}(g); the products over sites are the two indicators $\mathsf{Loc}$.

For the sizes: $d\le Ld\le b$, so $6(d+\tau_\nu)+4\le10w$, and $1\le Gn\beta w$, $Gn\le Gn\beta$, $b+1\le2w$. Hence
\begin{gather*}
 1+10Gn\beta(b+1)+L\bigl(Gn\beta(6(d+\tau_1)+4)+Gn(6(d+\tau_2)+4)\bigr)\le(21+20L)Gn\beta w,\\
 (21+20L)Gn\beta w\le10^8(L+1)Gn\beta w,\\
 1+L(2Gn\beta b+Gn\beta\tau_1+Gn\tau_2)\le1+2LGn\beta w\le10LGn\beta w,
\end{gather*}
and multiplication by $|Q|$ gives $s,a$.
\end{proof}

\begin{corollary}\label{cs:cor:radix}
Let $G,\beta,L,B,n,d,\tau_1,\tau_2,b,b',W,N,s,a\in\N$ with $G,\beta,B\ge1$ and
\begin{gather*}
 N\le GB\beta,\quad b'+1\le Ld,\quad Ld+b'+1\le b,\quad B+L2^d\le n,\quad n\beta\le2^{\tau_1},\quad Gn\le2^{\tau_2},\\
 10^8(L+1)WGn\beta(b+\tau_1+\tau_2)\le s,\qquad10LWGn\beta(b+\tau_1+\tau_2)\le a .
\end{gather*}
If $\mathrm{Box}_{h,i}(p,\mathsf{Loc};WLG,2n\beta,\tau_1,b)$ and $\mathrm{Box}_{h,i+k_p}(q,\mathsf{Loc};WL,2Gn,\tau_2,\beta b)$, then $\mathrm{Box}_{h,i}(p+q+(0,a,s+a,0,0),\mathsf{Cons};W,N,b')$.
\end{corollary}
\begin{proof}
Let
\[
 |Q|\le W,\qquad |J|\le N,\qquad |\tau|+|\kappa|\le b'.
\]
Then $L,d\ge1$, $n\ge B\ge1$, $b\ge Ld\ge1$, $|\tau|+1\le Ld$, $Ld+|\kappa|+1\le b$, $|D|\le b$ and $|[\beta]\times D|\le\beta b$, so Lemma~\ref{cs:lem:radix1} applies. The hypotheses give boxes for the two indicators $\mathsf{Loc}$ of Proposition~\ref{cs:prop:radix}; both are sign valued, so Lemma~\ref{cf:lem:boxprod} gives $\mathrm{Box}_{h,i}(p+q,\cdot)$ for their product.

Proposition~\ref{cs:prop:radix}, Lemma~\ref{cs:lem:box}(b) and Lemma~\ref{cf:lem:boxmono} give the claim.
\end{proof}

\paragraph{One recursive step}
In this paragraph, we combine the signed reduction and the two sortings with the hypotheses $\mathrm{GS}$ and $\mathrm{LE}$ of Definition~\ref{cs:def:hyp}: the first sorting is reduced to a consistency problem with fewer records by $r$ applications of $\mathrm{GS}$ (Lemma~\ref{cs:lem:first}), the second is covered by $\mathrm{LE}$ (Lemma~\ref{cs:lem:second}), and together they give one step of the recursion (Definition~\ref{cs:def:step}, Proposition~\ref{cs:prop:step}).

\begin{lemma}\label{cs:lem:arith}
\begin{itemize}
\item[(a)] Let $\gamma,L'\ge1$ and $k'\le k$ with $L'\gamma\le2^{k'}$. Then there are $B,G\ge1$ with $L'2^{k'}\le B$, $\gamma B\le2^{2k'}$, $G2^{2k'}=8\cdot2^{2k}$ and $4\cdot2^{2k}\le G\gamma B\le8\cdot2^{2k}$.
\item[(b)] Let $C\in\N$, $\mu,k'\ge1$, $\mu k'\le k\le2\mu k'$, $L_*=2\mu B_0+1$ and $(4B_0+2)\mu\le X$. Then $B_0k+1\le L_*k'$, $L_*k'+B_0k+1\le Xk'$ and $L_*(k'+1)\le2(2B_0+1)(k+1)$.
\item[(c)] Let $C,r\in\N$ and $1\le n\le k$ with $rC+1\le k$. Then $w=n(\lfloor(5C+48)k/n\rfloor+1)$ satisfies $n\mid w$, $48n\le w$, $C(4k+rC+1)\le w$, $k\le w$ and $8k+rC+w+3\le B_0k$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) $B=\lfloor2^{2k'}/\gamma\rfloor$, $G=2^{2(k-k')+3}$. Then $\gamma B\le2^{2k'}<\gamma(B+1)$, so $2^{2k'}\le2\gamma B$; and $B\ge L'2^{k'}$ since $\gamma L'2^{k'}\le2^{2k'}$. Multiplying $2^{2k'}\le2\gamma B\le2\cdot2^{2k'}$ by $G$ gives the last claim.
(b) $B_0k+1\le2\mu B_0k'+k'=L_*k'$; $L_*k'+B_0k+1\le(2\mu B_0+1)k'+2\mu B_0k'+k'\le(4B_0+2)\mu k'\le Xk'$; $L_*(k'+1)\le2L_*k'\le(4B_0+2)\mu k'\le2(2B_0+1)(k+1)$.
(c) $(5C+48)k<w\le(5C+48)k+n\le(5C+49)k$. Hence $48n\le48k<w$, $C(4k+rC+1)\le5Ck<w$, $k\le w$, and $8k+rC+w+3\le(5C+57)k+rC+3\le(5C+60)k$ as $rC+3\le3k$.
\end{proof}

\begin{lemma}[First sorting]\label{cs:lem:first}
Assume $\mathrm{GS}(x,c,c_2,C)$ and $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)$, $1\le c\le x\le C$ and $c_2\ge1$. Let $i,U,N,k,r,w,\Lambda,R\in\N$ and a box tuple $p$ satisfy
\begin{gather*}
 n\mid w,\quad48n\le w,\quad C(4k+rC+1)\le w,\quad8k+rC+w+3\le B_0k,\quad i_0\le i,\quad i+3r+k_p\le i_1,\\
 c_2^rN\le2^{2k},\quad2^{\lfloor T/2\rfloor+C}\le U,\quad T\le N,\quad v_0\le c_2^rUNw,\quad c_2^rUNx^rw\le R,\\
 c^rU2^{2k}B_0k\le R,\quad CR\le2^T,\quad b(x^rw)^3\le\Lambda .
\end{gather*}
If $\mathrm{Box}_{h,i+3r}(p,\mathsf{Cons};c^rU,2^{2k},B_0k)$, then $\mathrm{Box}_{h,i}\bigl(p+q_K(3r,(rC+2)\Lambda R),\mathsf{Loc};c_2^rU,N,4k,x^rw\bigr)$.
\end{lemma}
\begin{proof}
Note $w\ge48n\ge1$, $\Lambda\ge1$, $K\ge1$. \emph{Claim.} For $r'\in\N$, $i',U',N',\tau'\in\N$ and a box tuple $p'$ with $i_0\le i'$, $i'+3r'+k_{p'}\le i_1$, $c_2^{r'}N'\le2^{2k}$, $4k\le\tau'$, $C(\tau'+r'C+1)\le w$, $2^{\lfloor T/2\rfloor+C}\le U'$, $Cc^{r'}c_2^{r'}U'N'\le2^T$, $T\le N'$, $v_0\le c_2^{r'}U'N'w$, $c_2^{r'}U'N'x^{r'}w\le R$, $b(x^{r'}w)^3\le\Lambda$:
\begin{multline*}
 \mathrm{Box}_{h,i'+3r'}(p',\mathsf{Loc};c^{r'}U',c_2^{r'}N',\tau'+r'C,w)\\
 \Rightarrow\ \mathrm{Box}_{h,i'}\bigl(p'+(3r',r'CKR\Lambda,r'CKR\Lambda,0,r'xR),\mathsf{Loc};c_2^{r'}U',N',\tau',x^{r'}w\bigr).
\end{multline*}
For $r'=0$ there is nothing to prove. For $r'+1$: the data $(i'+3,cU',c_2N',\tau'+C)$ satisfy the hypotheses for $r'$ ($c,c_2\ge1$, $c\le x$, $b$ nondecreasing), and $c^{r'}(cU')=c^{r'+1}U'$, $c_2^{r'}(c_2N')=c_2^{r'+1}N'$; so we get $\mathrm{Box}_{h,i'+3}(p'',\mathsf{Loc};c_2^{r'}cU',c_2N',\tau'+C,x^{r'}w)$ with $p''=p'+(3r',r'CKR\Lambda,r'CKR\Lambda,0,r'xR)$.

Apply $\mathrm{GS}$ at $i'$ with $W=c_2^{r'+1}U'$, $W'=c_2^{r'}cU'$, $N'$, $2k$, $\tau'$, $x^{r'}w$: $N'\le2^{2k}$, $4k\le\tau'$, $C(\tau'+1)\le w\le x^{r'}w$, $n\mid x^{r'}w$, $48n\le x^{r'}w$, $2^{\lfloor T/2\rfloor+C}\le W$, $CWN'\le2^T$, $T\le N'x^{r'}w$, $v_0\le WN'x^{r'}w$ and $cW=c_2W'$. With $v'=WN'x^{r'}w\le R$ and $\theta=CKv'b(x^{r'}w)^3$ it gives $\mathrm{Box}_{h,i'}(p''+(3,\theta,\theta,0,xv'),\mathsf{Loc};W,N',\tau',x^{r'+1}w)$, and Lemma~\ref{cf:lem:boxmono} ($\theta\le CKR\Lambda$, $xv'\le xR$) proves the claim for $r'+1$.

By Corollary~\ref{cs:cor:signed}(b) with $N=2^{2k}\le2^{2k}$, $\tau=4k+rC$, $v=w$ ($4k+rC+w+4k+3\le B_0k$), $\mathrm{Box}_{h,i+3r}(p+(0,R,2R,0,0),\mathsf{Loc};c^rU,c_2^rN,4k+rC,w)$, using $c^rU2^{2k}B_0k\le R$, Lemma~\ref{cf:lem:boxmono} and $c_2^rN\le2^{2k}$. The claim with $r'=r$, $i'=i$, $U'=U$, $N'=N$, $\tau'=4k$, $p'=p+(0,R,2R,0,0)$ applies: $Cc^rc_2^rUN\le Cc_2^rUNx^rw\le CR\le2^T$.

It gives the tuple $p+(3r,rCKR\Lambda+R,rCKR\Lambda+2R,0,rxR)\le p+q_K(3r,(rC+2)\Lambda R)$ (as $x\le C$, $\Lambda,K\ge1$), with equal first components; Lemma~\ref{cf:lem:boxmono} concludes.
\end{proof}

\begin{lemma}[Second sorting]\label{cs:lem:second}
Assume $\mathrm{LE}(x,C,C')$ and $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)$. Let $i,W,N,\tau,w,l,\Lambda,R\in\N$ with $x\ge1$ and
\begin{gather*}
 i_0\le i,\quad i+3l\le i_1,\quad\lfloor\log_2T\rfloor+3\le l,\quad1\le N\le2^{3T},\quad\tau\le3T,\quad n\mid w,\quad C'(7T)^5\le w,\\
 2^{\lfloor T/2\rfloor+C'}\le W,\quad C'v_0\le WNx^lw,\quad WNx^lw\le R,\quad2C'R\le2^T,\quad b(x^lw)^3\le\Lambda .
\end{gather*}
Then $\mathrm{Box}_{h,i}(q_K(3l,2C'l\Lambda R),\mathsf{Loc};W,N,\tau,x^lw)$.
\end{lemma}
\begin{proof}
Let $k$ be least with $N\le2^k$; then $2^k\le2N$ and $k\le3T$. Let $L=b(k)$; as $k<4T$, $L\le\lfloor\log_2T\rfloor+3\le l$. Put $w'=x^{l-L}w$, so
\[
 \begin{gathered}
 x^Lw'=x^lw,\qquad n\mid w',\qquad C'(\tau+k+T)^5\le C'(7T)^5\le w',\\
 v=W2^kx^lw\le2WNx^lw\le2R.
 \end{gathered}
\]
Then $\mathrm{LE}$ with $(i,W,N,k,\tau,w',v)$ applies: $2^{\lfloor T/2\rfloor+C'}2^kx^lw\le v$, $C'v_0\le v$, $C'v\le2^T$.

It gives
\[
 \mathrm{Box}_{h,i}((3L,C'KLvb(x^lw)^3,\ldots,0,C'Lv),\mathsf{Loc};W,N,\tau,x^lw) .
\]
Since $3L\le3l$, $C'KLvb(x^lw)^3\le K\cdot2C'l\Lambda R$, $C'Lv\le2C'l\Lambda R$, and $\mathfrak F$ is flat at height $h$ on $[i,i+3l)\subseteq[i_0,i_1)$, Lemma~\ref{cs:lem:box}(c) concludes.
\end{proof}

\begin{definition}[Recursive step]\label{cs:def:step}
Fix $\mathcal V,\mathfrak F,T,h,i_0,i_1,K$. For $b,\mu,e,A,E,D,k_0,W_0,v_1\in\N$, $\mathrm{Step}(b,\mu,e,A,E,D,k_0,W_0,v_1)$ means: for all $i,W,k$ with $i_0\le i$, $k_0<k\le T$, $W_0\le W$, $v_1\le V(W,k)$, $DV(W,k)\le2^T$, there is $W'\ge W$ with, for $k'=\lfloor k/\mu\rfloor$,
\[
 V(W,k)\le V(W',k'),\qquad2V(W',k')\le AV(W,k),
\]
such that for every box tuple $p$ with $i+k_p+E\le i_1$,
\[
 \mathrm{Box}_{h,i+e}(p,\mathsf{Cons};W',2^{2k'},bk')\ \Rightarrow\ \mathrm{Box}_{h,i}\bigl(p+q_K(E,DV(W,k)),\mathsf{Cons};W,2^{2k},bk\bigr).
\]
\end{definition}

\begin{proposition}[One step]\label{cs:prop:step}
Assume $\mathrm{GS}(x,c,c_2,C)$, $\mathrm{LE}(x,C,C')$, $1\le c\le x\le C$, $c_2\ge1$ and $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)$. Let $r,\mu\ge1$ and $l,w_0,\Lambda,\kappa,k_0,W_0,v_1\in\N$; put $L_*=2\mu B_0+1$ and assume
\begin{gather*}
 (4B_0+2)\mu\le x^r,\quad\lfloor\log_2T\rfloor+3\le l,\quad n\mid w_0,\quad C'(7T)^5\le w_0,\quad T\le w_0,\\
 b\bigl(x^lw_0\,x^rB_0T\bigr)^3\le\Lambda,\quad\kappa\mu\le k_0,\quad n\le\kappa,\quad rC+1\le\kappa,\quad4L_*x^lw_0c_2^r\le2^\kappa,\\
 2^{\lfloor T/2\rfloor+C}\le W_0,\quad2^{\lfloor T/2\rfloor+C'}\le W_0,\quad(C'+1)v_0\le v_1 .
\end{gather*}
Then $\mathrm{Step}(B_0,\mu,3r,A,3r+3l,D,k_0,W_0,v_1)$ holds with $A=32(2B_0+1)c^r$ and $D=(rC+2+2C'l+3\cdot10^8)\Lambda\cdot8L_*x^rB_0$.
\end{proposition}
\begin{proof}
Let $i,W,k$ be as in Definition~\ref{cs:def:step}, $V=V(W,k)$, $k'=\lfloor k/\mu\rfloor$. From $\kappa\mu\le k_0<k$: $\kappa\le k'$, $k'\ge1$, $\mu k'\le k\le2\mu k'$, $k'\le k$. Let $w$ be as in Lemma~\ref{cs:lem:arith}(c) for $(k',r)$ ($n\le\kappa\le k'$, $rC+1\le k'$). Put
\[
 \beta=x^lw_0,\quad\gamma=4\beta c_2^r,\quad b_*=x^rw,\quad R=8L_*x^rB_0V .
\]
By $4L_*x^lw_0c_2^r\le2^\kappa\le2^{k'}$, Lemma~\ref{cs:lem:arith}(a) with $(\gamma,L_*,k',k)$ gives $B,G$; put $g=c_2^rG\cdot2B\cdot\beta$, so $G\gamma B=2g$ and $2^{2k}\le c_2^rGB\beta$, $2g\le2^{2k+3}$. By Lemma~\ref{cs:lem:arith}(b),(c) ($X=x^r$; $k'\le k\le T$; $B_0\ge60$):
\begin{gather*}
 w\le B_0k,\quad B_0k+1\le L_*k',\quad L_*k'+B_0k+1\le b_*,\quad b_*\le x^rB_0T,\quad b_*+4k'+2k+3\le2b_*,\\
 k+1\le L_*k',\quad WL_*(2g)b_*\le R,\quad V\le WL_*(2g)w,\quad c^r(WL_*G)2^{2k'}B_0k'\le R ;
\end{gather*}
for instance $WL_*(2g)b_*\le WL_*\cdot8\cdot2^{2k}\cdot x^rB_0(k+1)=R$ and $V=W2^{2k}(k+1)\le W\cdot2g\cdot L_*w$. Further $b(\beta b_*)^3\le b(x^lw_0x^rB_0T)^3\le\Lambda$ and $b(b_*)^3\le\Lambda$, $\Lambda\ge1$, $T\le\beta$, and $(C'+1)v_0\le v_1\le V\le WL_*(2g)w$.

Put $W'=c^r\,W L_*G$. Then $W\le W'$, and as $G2^{2k'}=8\cdot2^{2k}$,
\[
\begin{gathered}
 V(W',k')=8c^rWL_*2^{2k}(k'+1)\ge V,\\
 2V(W',k')=16c^rW2^{2k}L_*(k'+1)\le32(2B_0+1)c^rV=AV .
\end{gathered}
\]
Let $p$ be a box tuple with $i+k_p+3r+3l\le i_1$ and $\mathrm{Box}_{h,i+3r}(p,\mathsf{Cons};W',2^{2k'},B_0k')$.

\emph{First sorting.} Lemma~\ref{cs:lem:first} with $(i,U,N,k,r,w,\Lambda,R)=(i,WL_*G,4B\beta,k',r,w,\Lambda,R)$: $c_2^r4B\beta\le\gamma B\le2^{2k'}$, $2^{\lfloor T/2\rfloor+C}\le W_0\le WL_*G$, $T\le\beta\le4B\beta$, $v_0\le c_2^r(WL_*G)(4B\beta)w=WL_*(2g)w$, $c_2^r(WL_*G)(4B\beta)b_*=WL_*(2g)b_*\le R$, $CR\le DV\le2^T$. It gives
\[
 \mathrm{Box}_{h,i}\bigl(p_1,\mathsf{Loc};W L_*(c_2^rG),2(2B)\beta,4k',b_*\bigr),\qquad p_1=p+q_K(3r,(rC+2)\Lambda R).
\]
\emph{Second sorting.} Lemma~\ref{cs:lem:second} at $i+k_{p_1}=i+k_p+3r$ with $(W,N,\tau,w,l)=(WL_*,2c_2^rG\cdot2B,2k+3,w_0b_*,l)$: $1\le N\le2g\le2^{2k+3}\le2^{3T}$, $2k+3\le3T$, $n\mid w_0b_*$, $C'(7T)^5\le w_0b_*$, $2^{\lfloor T/2\rfloor+C'}\le W_0\le WL_*$, $WL_*Nx^lw_0b_*=WL_*(2g)b_*\le R$, $C'v_0\le WL_*(2g)w\le WL_*(2g)b_*$, $2C'R\le DV\le2^T$. It gives
\[
 \mathrm{Box}_{h,i+k_{p_1}}\bigl(p_2,\mathsf{Loc};WL_*,2(c_2^rG)(2B),2k+3,\beta b_*\bigr),\qquad p_2=q_K(3l,2C'l\Lambda R).
\]
\emph{Consistency.} Corollary~\ref{cs:cor:radix} with
\[
 (G,\beta,L,B,n,d,\tau_1,\tau_2,b,b',W,N)=(c_2^rG,\beta,L_*,B,2B,k',4k',2k+3,b_*,B_0k,W,2^{2k}),
\]
$s=2\cdot10^8R$, $a=10R$: $2^{2k}\le c_2^rGB\beta$, $B_0k+1\le L_*k'$, $L_*k'+B_0k+1\le b_*$, $B+L_*2^{k'}\le2B$, $2B\beta\le\gamma B\le2^{2k'}\le2^{4k'}$, $c_2^rG\cdot2B\le g\le2^{2k+3}$, and with $c_2^rG\cdot2B\cdot\beta=g$, $L_*+1\le2L_*$, $b_*+4k'+2k+3\le2b_*$,
\[
 10^8(L_*+1)Wg(b_*+4k'+2k+3)\le2\cdot10^8\,WL_*(2g)b_*\le s,\qquad10L_*Wg(2b_*)\le a .
\]
It gives $\mathrm{Box}_{h,i}(p_1+p_2+(0,10R,2\cdot10^8R+10R,0,0),\mathsf{Cons};W,2^{2k},B_0k)$. Finally $DV=(rC+2+2C'l+3\cdot10^8)\Lambda R$ and $K,\Lambda\ge1$, so
\[
 p_1+p_2+(0,10R,2\cdot10^8R+10R,0,0)\le p+q_K(3r+3l,DV)
\]
with equal first components, and Lemma~\ref{cf:lem:boxmono} concludes.
\end{proof}

\paragraph{Iteration and proof of Theorem~\ref{cs:thm:cons}}
In this paragraph, we iterate Proposition~\ref{cs:prop:step} (Proposition~\ref{cs:prop:iter}), collect elementary inequalities (Lemma~\ref{cs:lem:num}) and choose the constants.

\begin{proposition}[Iteration]\label{cs:prop:iter}
Fix $\mathcal V,\mathfrak F,T,h,i_0,i_1,K$ with $\mathfrak F$ flat at height $h$ on $[i_0,i_1)$, $K\ge1$, and $b,\mu,e,A,E,D,k_0,W_0,v_1$ with $\mathrm{Step}(b,\mu,e,A,E,D,k_0,W_0,v_1)$, $\mu\ge1$, $e\le E$, $A\ge2$, $4000(b+1)\le D$. Let $j\in\N$ and $i,W,k$ with $i_0\le i$, $i+jE\le i_1$, $k<\mu^j$, $k\le T$, $W_0\le W$, $v_1\le V(W,k)$ and $Y:=A^jDV(W,k)\le2^T$. Then
\[
 \mathrm{Box}_{h,i}\bigl((jE,KY,KY(k_0+1)^2,0,Y),\mathsf{Cons};W,2^{2k},bk\bigr).
\]
\end{proposition}
\begin{proof}
\emph{Small $k$.} If $k\le k_0$, Lemma~\ref{cs:lem:base} with $N=2^{2k}$, $\sigma=2k$ and the field width $bk$ gives the tuple $(0,0,s_0,0,0)$,
\[
 s_0=1000W2^{2k}(bk+1)(2k+1)^2\le4000(b+1)\,W2^{2k}(k+1)(k_0+1)^2\le KY(k_0+1)^2,
\]
and Lemma~\ref{cs:lem:box}(c) (flatness on $[i,i+jE)$) gives the claim.
\emph{Induction on $j$.} For $j=0$, $k<1$, so $k\le k_0$. Let the claim hold for $j$, and let $i,W,k$ satisfy the hypotheses for $j+1$ with $k>k_0$. As $2DV(W,k)\le A^{j+1}DV(W,k)\le2^T$, $\mathrm{Step}$ gives $W'$ with $V(W,k)\le V(W',k')$, $2V(W',k')\le AV(W,k)$, $k'=\lfloor k/\mu\rfloor<\mu^j$. The claim for $j$ at $(i+e,W',k')$ applies: $i+e+jE\le i+(j+1)E\le i_1$, $k'\le T$, $W_0\le W\le W'$, $v_1\le V(W',k')$, $Y':=A^jDV(W',k')\le\frac12A^{j+1}DV(W,k)\le2^T$.

It gives $\mathrm{Box}_{h,i+e}(p',\mathsf{Cons};W',2^{2k'},bk')$ with $p'=(jE,KY',KY'(k_0+1)^2,0,Y')$, and $\mathrm{Step}$ (with $i+jE+E\le i_1$) gives $\mathrm{Box}_{h,i}(p'+q_K(E,DV(W,k)),\mathsf{Cons};W,2^{2k},bk)$. Since $Y'+DV(W,k)\le\frac12Y+\frac12Y=Y$,
\[
 p'+q_K(E,DV(W,k))\le\bigl((j+1)E,KY,KY(k_0+1)^2,0,Y\bigr),
\]
with equal first components; Lemma~\ref{cf:lem:boxmono} concludes.
\end{proof}

\begin{lemma}\label{cs:lem:num}
\begin{itemize}
\item[(a)] Let $e,x,c,a,d\in\N$ with $a,d\ge1$, $x\ge2$, $c^e\le x$. There are $r\ge1$, $\mu\ge2$ with $d\mu\le x^r$ and $(ac^r)^e\le\mu^2$.
\item[(b)] Let $e\ge1$, $A,\mu,k,z\in\N$, $\mu\ge2$, $A^e\le\mu^2$, $k^2\le z^e$, $1\le z$, $A\le z$. Then $A^{\lfloor\log_\mu k\rfloor+1}\le z^2$ (with $\lfloor\log_\mu0\rfloor=0$).
\item[(c)] For $l\ge2$ and $a\in\N$: $a\le l^a$ and $a\le2^{al}$.
\item[(d)] If $l\ge3$, $T\le2^l$, $n\le T$, then $x^{l+1}n\,a(7T)^5\le2^{(2x+a+11)l}$ for $x,a\in\N$.
\item[(e)] If $l\ge1$ and $y\le2^{gl}$, then $b(y)^3\le(g+1)^3l^3$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $r=2a^ed^2$ and $\mu=\lfloor x^r/d\rfloor$. As $r\le x^r$, $\mu\ge2a^ed\ge2$; $d\mu\le x^r<d(\mu+1)\le2d\mu$, and
\[
 (ac^r)^e=a^e(c^e)^r\le a^ex^r\le2a^ed\mu\le\mu^2.
\]
(b) $A^{\lfloor\log_\mu k\rfloor+1}=A^{\lfloor\log_\mu k\rfloor}A$ and $A\le z$. If $k=0$, $A^0=1\le z$. Otherwise $(A^{\lfloor\log_\mu k\rfloor})^e\le\mu^{2\lfloor\log_\mu k\rfloor}\le k^2\le z^e$, so $A^{\lfloor\log_\mu k\rfloor}\le z$.
(c) $a<2^a\le l^a$ and $2^a\le2^{al}$.
(d) $x\le2^x$ and $l+1\le2l$ give $x^{l+1}\le2^{2xl}$; $n\le2^l$; $a\le2^{al}$ by (c); $7T\le2^l2^l$ as $7\le2^l$; so the product is $\le2^{2xl+l+al+10l}$.
(e) $\lfloor\log_2y\rfloor\le gl$ for $y\ge1$, so $b(y)\le gl+1\le(g+1)l$; $b(0)=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cs:thm:cons}]
\emph{Constants.} $B_0=5C+60$; $r\ge1$, $\mu\ge2$ by Lemma~\ref{cs:lem:num}(a) with $a=32(2B_0+1)$, $d=4B_0+2$ ($x\ge c^e\ge2$): $(4B_0+2)\mu\le x^r$ and $A^e\le\mu^2$ for $A=32(2B_0+1)c^r$. Further $L_*=2\mu B_0+1$, $g_0=2x+C'+12$, $\gamma=rC+1+4L_*c_2^r+g_0$, $D_1=8L_*x^rB_0$, $\delta=(rC+2+4C'+3\cdot10^8)(g_0+x^rB_0+2)^3D_1$, and
\[
 C''=\gamma\mu+A+(\delta+4)+(3r+8)+2(C'+1)+C .
\]
Let $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_0,i_1,v_0,K,n)$ hold and let $i,W,k,k_0,z,\lambda,v$ satisfy the hypotheses of $\mathrm{CE}(e,x,C,C'')$ in Definition~\ref{cf:def:est}(2). Put $l=\lfloor\log_2T\rfloor+2$; then $l\ge3$ ($T\ge10^8$), $T\le2^l$, and $l^a\le\lambda$ for $a\le C''$.

\emph{Applying Proposition~\ref{cs:prop:step}.} Let $w_0=n(C'+1)(7T)^5$; then $n\mid w_0$, $C'(7T)^5\le w_0$, $T\le w_0$, and by Lemma~\ref{cs:lem:num}(d) $x^{l+1}w_0\le2^{g_0l}$. Let $\Lambda=b(x^{l+1}w_0x^rB_0T)^3$; by Lemma~\ref{cs:lem:num}(c),(e), $x^{l+1}w_0x^rB_0T\le2^{(g_0+x^rB_0+1)l}$ and $\Lambda\le(g_0+x^rB_0+2)^3l^3$.

Let
\[
 \kappa=\gamma(n+l^2),\qquad W_0=2^{\lfloor T/2\rfloor+k_0},\qquad v_1=(C'+1)v_0.
\]
The hypotheses of Proposition~\ref{cs:prop:step} with $l+1$ in place of $l$ hold: $\kappa\mu\le C''(n+l^2)\le k_0$; $n\le\kappa$; $rC+1\le\gamma\le\kappa$;
\[
 4L_*x^{l+1}w_0c_2^r\le2^{4L_*c_2^rl}\,2^{g_0l}\le2^{\gamma l}\le2^\kappa
\]
(Lemma~\ref{cs:lem:num}(c)); $C,C'\le C''\le k_0$. So $\mathrm{Step}(B_0,\mu,3r,A,E,D,k_0,W_0,v_1)$ with $E=3r+3(l+1)$, $D=(rC+2+2C'(l+1)+3\cdot10^8)\Lambda D_1$. Here $4000(B_0+1)\le3\cdot10^8\cdot8B_0\le D$ and
\[
 D\le(rC+2+4C'+3\cdot10^8)\,l\cdot(g_0+x^rB_0+2)^3l^3\,D_1=\delta l^4\le l^{\delta+4}\le\lambda .
\]
\emph{Applying Proposition~\ref{cs:prop:iter}.} Let $j=\lfloor\log_\mu k\rfloor+1$, so $k<\mu^j$. As $\lfloor\log_\mu k\rfloor\le\lfloor\log_2T\rfloor=l-2$ and $3r+3l+3\le(3r+6)l$: $jE\le l(3r+6)l\le l^{3r+8}\le\lambda$. By Lemma~\ref{cs:lem:num}(b) ($A\le C''\le z$), $A^j\le z^2$. Let $W'=\lfloor v/(2^{2k}(k+1))\rfloor$.

Then $W\le W'$ (as $V(W,k)\le v$), $V(W',k)\le v<V(W',k)+2^{2k}(k+1)$; from $2^{\lfloor T/2\rfloor+2k+k_0}T^{C''}\le v$ and $k+1\le T^2\le T^{C''}$, $W_0\le W'$, hence $W'\ge1$ and $v\le2V(W',k)$; so
\[
 v_1=(C'+1)v_0\le\frac12C''v_0\le\frac12v\le V(W',k).
\]
Finally
\[
 A^jDV(W',k)\le z^2\lambda v\le2^T,\qquad i+jE\le i+\lambda\le i_1,\qquad k\le T.
\]
Proposition~\ref{cs:prop:iter} ($\mathfrak F$ flat on $[i_0,i_1)$, $K\ge1$, $3r\le E$, $A\ge2$) gives
\[
 \mathrm{Box}_{h,i}\bigl((jE,KY,KY(k_0+1)^2,0,Y),\mathsf{Cons};W',2^{2k},B_0k\bigr)
\]
with $Y=A^jDV(W',k)\le z^2\lambda v$.
As $jE\le\lambda$, $W\le W'$, $k\le B_0k$, Lemma~\ref{cs:lem:box}(c) (flatness on $[i,i+\lambda)$) gives $\mathrm{Box}_{h,i}(q_{\rm C}(\lambda,z,k_0,K,v),\mathsf{Cons};W,2^{2k},k)$.
\end{proof}

\subsection{Parameters and the closing of the finite obstruction}\label{oe:sss:close}
We prove Proposition~\ref{pm:inp:obs} of \S\ref{pm:sss:inputs}. By Corollary~\ref{q3:cor:4pt} of \S\ref{q3:sss:cubic} and Propositions~\ref{dy:prop:cycle}, \ref{dy:prop:perm} of \S\ref{dy:sss:dyad} it suffices to show that the two integer identities of Definition~\ref{od:def:CP} are incompatible (Proposition~\ref{oe:inp:incomp}).

We choose the parameters of \S\S\ref{lr:sss:chain}--\ref{cs:sss:cons}, most of them powers of two, with exponents linear in three scales $\nu\ll\zeta\ll\tau$ and in $2^\tau$ (paragraph \emph{Choice of the parameters}), verify the numerical hypotheses of the triple representation (Definition~\ref{pk:def:tri}), of the conversion (Corollary~\ref{lp:cor:conv}), of the routing layouts (Corollary~\ref{lp:cor:route}), of the reduction data (Definition~\ref{cf:def:data}) and of the box data (Definition~\ref{bx:def:data}), and conclude with the box contradiction (Theorem~\ref{bx:thm:box}). In \cite{abcQ} this is \S\S43.3--43.5, where the parameter inequalities are verified asymptotically; here all choices are explicit.

\begin{proposition}[Incompatibility of the two identities]\label{oe:inp:incomp}
Assertions~\textup{(C)} and~\textup{(P)} of Definition~\ref{od:def:CP} do not both hold.
\end{proposition}

\emph{Dependencies.} Proposition~\ref{oe:inp:incomp} involves no tensor valuations. Its proof below uses: the triple representation (Theorem~\ref{pk:thm:triple}, \S\ref{pk:sss:select}), which rests on the tables of \S\ref{cr:sss:tables} and on the graph of word equalities (Theorem~\ref{it:thm:graph}, \S\ref{it:sss:iter}, from Propositions~\ref{i5:inp:cells} and~\ref{i3:inp:port}); the conversion (Corollary~\ref{lp:cor:conv}) and the routing layouts (Corollary~\ref{lp:cor:route}, Proposition~\ref{lp:inp:route}) of \S\ref{lp:sss:route}; the four-cycle tables (Proposition~\ref{cr:prop:cycle}); the reduction to three indicators (Theorem~\ref{cf:thm:local}, \S\ref{cf:sss:coef}); the matching and consistency estimates of Definition~\ref{cf:def:est} in the form of Corollary~\ref{mc:cor:est} (\S\ref{mc:sss:gs}), obtained from the group step (Theorem~\ref{mc:thm:gs}, which rests on the two divisions of the four-cycle and the packing of sparse groups: Propositions~\ref{mb:prop:first}, \ref{mb:prop:second}, Theorem~\ref{mb:thm:sparse}, \S\ref{mb:sss:match2}) through the local matching estimate, the matching estimate (Theorems~\ref{ma:thm:local}, \ref{ma:thm:match} of \S\ref{ma:sss:match}, with Propositions~\ref{ma:inp:split}, \ref{ma:inp:move}) and the consistency estimate (Theorem~\ref{cs:thm:cons}, \S\ref{cs:sss:cons}); and the box contradiction (Theorem~\ref{bx:thm:box}, \S\ref{bx:sss:box}) with the rank bound and the chains of comparisons of \S\ref{lr:sss:chain}.

Every statement in this chain is proved; Propositions~\ref{m4:inp:host} (\S\ref{ht:sss:host}) and~\ref{m4:inp:assemble} give Proposition~\ref{mc:inp:length}, used in Theorem~\ref{mc:thm:gs} together with Proposition~\ref{mc:inp:dense}.

\begin{proof}[Proof of Proposition~\ref{pm:inp:obs}]
Suppose that the conclusion of Proposition~\ref{pm:inp:obs} fails. By Corollary~\ref{q3:cor:4pt}, \eqref{dy:eq:H} holds. By Propositions~\ref{dy:prop:cycle} and~\ref{dy:prop:perm}, Assertions~\textup{(C)} and~\textup{(P)} of Definition~\ref{od:def:CP} hold, contrary to Proposition~\ref{oe:inp:incomp}.
\end{proof}

\paragraph{Choice of the parameters}
In this paragraph, we fix the parameters, assuming~(C) and~(P).

\emph{Constants.} By Theorem~\ref{pk:thm:triple} (which uses (C) and (P)) there are $a,e,K\ge1$ and $n_0$ with $\mathrm{Tri}(a,e,K,n_0)$; let $c_0$ be the constant of Proposition~\ref{lp:inp:route}. Put
\[
 \theta_a=11184a+486,\qquad\varpi_a=(1022a+1021)\theta_a+1,\qquad e'=2\varpi_a+8 .
\]
Corollary~\ref{mc:cor:est} with $e'$ gives $x\ge2$, $C$, $C'$ and $C_{\rm C}$ with $\mathrm{ME}(x,C,C_{\rm M})$, $C_{\rm M}=10^6C'+10^{19}+2x$, and $\mathrm{CE}(e',x,C,C_{\rm C})$. Proposition~\ref{cr:prop:cycle} (which uses (C)) with $x+1$ in place of $x$ gives $n_{\rm c},\beta\in\N$ and $K'\ge1$. Put $S=1000+a+e+K+n_0+c_0+x+C+C_{\rm M}+C_{\rm C}+n_{\rm c}+\beta+K'$, $c_\ast=(10400+20C_{\rm M}+2C_{\rm C})\varpi_a(10^4+C_{\rm C})+S$, and fix $\nu\ge10^4$ with $c_\ast\nu\le2^\nu$ (possible as $2^\nu/\nu\to\infty$).

\emph{Scales.} Put
\begin{gather*}
 \zeta=(10^4+C_{\rm C})\nu,\quad I_1=466\zeta,\quad I_2=\theta_a\zeta=24aI_1+486\zeta,\quad l_2=1021(a+1)I_2,\\
 \tau=\varpi_a\zeta=aI_2+l_2+\zeta,\qquad l=(1040+2C_{\rm M})\tau,\qquad\mu=10l+S+2C_{\rm C}\tau,\qquad\Omega_\ast=10\cdot2^\tau,\\
 \varrho=\Omega_\ast-(2aI_1+2aI_2+2I_2+l_2+2l+2),\\
 t_W=\varrho+aI_2+I_2,\quad t_\pi=\Omega_\ast-l-1,\quad T'=\Omega_\ast+465\zeta+aI_1,\quad T=T'+l+1,\\
 T_2=aI_1+I_2+aI_2+l+1+\zeta,\qquad\Lambda=T_2+l_2+aI_1+l+1+aI_2+I_2+2\zeta .
\end{gather*}

\emph{Layout.} $H=2^{10\zeta}-1$ (so $B=H+1=2^{10\zeta}$), $b_{\mathfrak L}=10\zeta$, $\pi=2^{t_\pi}$, $q=2^{22\zeta}$, $n_R=n_P=n_A=2^{t_\pi-\zeta}$, $k_{\mathfrak L}=2^{aI_1+465\zeta+t_\pi}$, $W_0=2^{t_W}$, $\mathsf J=[W_0]\times G_{T_2+l_2}$, $(\mathsf U,\mathsf W)$ of Definition~\ref{pk:def:factor} for $(\omega,l,r_0,J,M,\gamma)=(\zeta,l+1,a+1,aI_1+1,aI_1+1,\gamma_1)$ with $\gamma_1=2^{464\zeta}$; $\varepsilon:G_{T'}\times G_{l+1}\to G_T$ the concatenation of coordinates; $\psi$ the map of Proposition~\ref{lp:inp:route} for $(T,B,\pi,q,b_{\mathfrak L},n_R)$; $\mathrm{cn}$ any injection (it exists by~\eqref{oe:eq:cn} below).

\emph{First level.} $D_1=2^{25(aI_2+I_2)}$, $C_o=2^{2aI_1+2\zeta}$, $C'_o=2^{4aI_1+3\zeta}$, $n_o=2^{12aI_1+10\zeta}$, $y=\bar y=2^{\Omega_\ast+464\zeta}$, $n_1=9y2^{T'}$, $\sigma=2^{2\Omega_\ast+929\zeta}$, $h_1=2^{\Omega_\ast+T+aI_1+465\zeta}$, $c_1=2^{\Omega_\ast+T+23\zeta}$, $\bar x=2^{t_\pi+1032\tau}$, $s_1=K2^{l+1}(l+2)^3$,
\[
 F^\flat_0=|\mathsf F|=2^{T+10\zeta}|\mathsf J|,\quad F^\flat_1=16a2^{aI_1}n_1,\quad q_0=10^5+2^{aI_1+464\zeta+3}+\zeta+(a+1)(l+aI_1+2),
\]
\[
 m_E=(aI_1+2)2^{aI_1+1}\gamma_1\bigl((a+1)2^{l+1}+2s_1\bigr),\qquad y_2=(aI_1+2)2^{aI_1+1}\gamma_1s_1\mu^{50}.
\]

\emph{Second level.} $\alpha=Kn_o$, $\gamma_2=2^{I_2}$, $\omega_2=4\alpha+\zeta$, $\hat C=2^{3aI_2+2I_2+3\zeta}$, $\hat C'=2^{6aI_2+4I_2+5\zeta}$, $\hat n=2^{18aI_2+12I_2+16\zeta}$, $\sigma_3=2^{2aI_1+465\zeta+2l+2+I_2}$, $\sigma_2=2^{\varrho+2aI_1+I_2+2l+2+T+464\zeta}$, $h_2=2^{\Omega_\ast+T+aI_2+I_2+2\zeta}$, $c=2^{\Omega_\ast+T+477\zeta}$, $c_2=2^{\Omega_\ast+T+478\zeta}$, $F_0=2^{2aI_1+2l+2+I_2+2\zeta}$, $F_1=2^{2aI_1+2l+2+2I_2+aI_2+2\zeta}$, $R=2^\varrho$, $x_2=2^{t_W+5\tau+\zeta}$, $d=2l_2$, $k_3=2^\tau$, $W_3=2^{8\cdot2^\tau+4\zeta-\tau}$, $\varepsilon_2$ the concatenation $G_{T_2}\times G_{l_2}\to G_{T_2+l_2}$.

\emph{Estimates and truncation datum.} $v_0=2^{\Omega_\ast}$, $v=2^{\Omega_\ast+5\zeta}$, $z=\lambda=2^\zeta$, $k_t=2^{74\zeta}$, $C_0=2^{23\zeta}$, $C'_0=2^{24\zeta}$, $n=2^{73\zeta}$, $D=2^{2l_2}$, $s=2^{\Omega_\ast+T+11\zeta}$, $\Delta=2^{\Omega_\ast+T}$, $h_0=2^{\Omega_\ast+22\zeta}$, $h=h_02^T+1$, $g=2^{\Omega_\ast+T+11\zeta}$, $m_1=2^{\Omega_\ast+T+466\zeta}$, $m_3=2^{\Omega_\ast+T+9\zeta}$, $b=2^{74\zeta}$, $\omega=3T$, $\bar s=2^{\Omega_\ast+167\zeta}$, $k_\circ=eI_1$, $k_1=eI_2+1$, $i_1=1+eI_1$, $i_2=i_1+(H+1)k_1+1$, $c_\psi=c_0q^2$. The truncation datum is $\mathfrak F=(H_\bullet,D,s,\Delta)$ with
\[
 H_j=\begin{cases}h_1,&1\le j<i_1,\\ h_2,&i_1\le j<i_1+(H+1)k_1,\\ h,&j=0\text{ or }j\ge i_1+(H+1)k_1.\end{cases}
\]
The remaining quantities $n_2,n_\ast,J_3,q_2,m_2,Y_2,s(\cdot),p_1,p_2,p_3,p_{\rm pre},m,q,p,r$ and $L=b(T)$ are those of Definition~\ref{cf:def:data} for these values (with $(x,C,C_{\rm M},C_{\rm C},e',K',n,v_0,v,z,\lambda,k_t)$ as above); $\varphi$ is a four-cycle table for $(x+1,K',C_0,C'_0,\beta,n)$ (it exists by Proposition~\ref{cr:prop:cycle}, see (F) below), and $\mathcal V$ is the table family of arity $8n+8$ with one table $v_j$ for each $j<r$, $i(v_j)=j$, $\phi_{v_j}(w)=w_d(w|_{[d+1]})$ for $j<i_2$ and $\phi_{v_j}(w)=\varphi(w|_{[8n+8]})$ for $i_2\le j<r$ (here $d+1\le8n+8$ by (S2) below); thus $\mathcal V$ offers $w_d$ at every $j<i_2$ and $\varphi$ at every $j\in[i_2,r)$.

\paragraph{Elementary bounds}
In this paragraph, we collect the bounds used in the verification. A \emph{small factor} is a product of at most $10^3$ factors from $\{2,\dots,10^{12}\}$, from $\{a,e,K,n_0,c_0,x,\allowbreak C,C_{\rm M},C_{\rm C},n_{\rm c},\beta,K'\}$, from $\{l,l_2,T_2,\Lambda,\mu\}$ and of numbers $t+1$, $t\le\mu$.

\begin{lemma}\label{oe:lem:small}
The following hold.

\textup{(S1)} $\mu\le2^\nu$; each of $a,e,K,n_0,c_0,x,C,C_{\rm M},C_{\rm C},n_{\rm c},\beta,K'$ is $\le S\le\mu$; $aI_1,I_2,aI_2,l_2,\tau,T_2,\Lambda\le3l\le\mu$; every small factor is $\le2^{\zeta/8}$.

\textup{(S2)} $\zeta\ge10^4\nu$, $\tau\ge10^7\zeta$, $l\ge1040\tau+2C_{\rm M}\tau$, $2\tau\le e'\zeta$, $2^{74\zeta}\le2^\tau/100$, $\log_2(\tau+6)\le\nu$, $8n+8\ge d+1$.

\textup{(S3)} $10^8\le10\cdot2^\tau\le T\le2^{\tau+4}$, $L=b(T)\le\tau+5$, $q_0+10T\le2^{\tau+9}$, and $\varrho\ge2^\tau$.

\textup{(S4)} $t_\pi+l+1=\Omega_\ast$; $T=\Omega_\ast+aI_1+465\zeta+l+1=t_\pi+aI_1+465\zeta+2(l+1)$; $t_W+T_2+l_2=\Omega_\ast-aI_1-l-1+\zeta$; $t_W+2aI_1+2l+2+I_2+2\zeta=\varrho+2aI_1+2l+2+2I_2+aI_2+2\zeta=\Omega_\ast-\tau+3\zeta$.
\end{lemma}
\begin{proof}
(S1) $\mu=(10(1040+2C_{\rm M})+2C_{\rm C})\varpi_a\zeta+S=(10400+20C_{\rm M}+2C_{\rm C})\varpi_a(10^4+C_{\rm C})\nu+S\le c_\ast\nu\le2^\nu$. $\tau=aI_2+l_2+\zeta$, $T_2\le\tau+l+1$, $\Lambda\le2\tau+2l+2$ and $l\ge1040\tau$ give the second line, and $\mu\ge10l$. A small factor is $\le(10^{12}+2^\nu)^{10^3}\le2^{10^3(\nu+1)}\le2^{\zeta/8}$ by (S2).
(S2) $\zeta\ge10^4\nu$ by definition; $\varpi_a\ge1022\cdot11670$; $e'\zeta=2\tau+8\zeta$; $74\zeta+7\le\tau$; $\tau+6\le\mu\le2^\nu$; $d+1=2l_2+1\le2\mu\le2^{73\zeta}$.
(S3) $T=10\cdot2^\tau+aI_1+465\zeta+l+1$ and $aI_1+465\zeta+l+1\le\mu\le2^\nu\le2^\tau$; $b(T)=\lfloor\log_2T\rfloor+1$; $q_0\le2^{aI_1+464\zeta+4}\le2^{\tau}$; $2aI_1+2aI_2+2I_2+l_2+2l+2\le4\mu\le2^{\tau}$.
(S4) are the definitions together with $I_2=24aI_1+486\zeta$ and $\tau=aI_2+l_2+\zeta$.
\end{proof}

\begin{lemma}\label{oe:lem:derived}
With $|Y|=|\mathsf U|+|\mathsf W|2^{l+1}$, $N_1=|\mathcal K|$, $A^{\rm cf}_1=|\mathsf J||\mathsf W|2^{l+1}$ \textup{(}the quantity $A_1$ of Definition~\ref{cf:def:data}\textup{)}, $n_x=2^{T_2+l_2}|Y|$ and $p=(k_p,m_p,s_p,\alpha_p,a_p)$:
\begin{gather*}
 |\mathsf W|=(aI_1+2)2^{aI_1+1},\quad|\mathsf U|\le2^{2aI_1+465\zeta+\zeta/8},\quad 2^{aI_1+l+2}\le|Y|\le2^{aI_1+l+3+\zeta/8},\quad|\mathsf J|=2^{t_\pi-aI_1+\zeta},\\
 N_1\le2^{t_\pi+\zeta+\zeta/8+2},\quad A^{\rm cf}_1\le2^{\Omega_\ast+\zeta+\zeta/8},\quad|Y_2|\le2^{\tau-\zeta+\zeta/8+2}\le2^{\tau-\zeta/2},\quad n_\ast\le2^{T_2+aI_2+25aI_1+486\zeta+l},\\
 J_3=2^{\Omega_\ast-\tau+3\zeta+1},\quad m\le2^{\Omega_\ast+3\zeta+3},\quad s_{p_{\rm pre}}+a_{p_{\rm pre}}\le2^{\Omega_\ast+3\zeta+6},\quad a_2\le2^{\Omega_\ast+2\zeta+\zeta/4},\\
 m_p\le2^{\Omega_\ast+8\zeta+\zeta/4},\quad s_p\le2^{\Omega_\ast+156\zeta+\zeta/4},\\
 \alpha_p\le2^{t_\pi+5\zeta+12\tau},\quad a_p\le2^{\Omega_\ast+8\zeta+1},\quad k_p\le2^{\zeta+1},\quad r\le2^{12\zeta},
\end{gather*}
and $m_E\le2^{aI_1+464\zeta+l+\zeta/4}$, $y_2\le2^{aI_1+464\zeta+l+\zeta/4}$, $n_2\le2^{25aI_1+486\zeta+l+T_2}$, $W_0n_\ast\le2^{\Omega_\ast+aI_2+I_2+\zeta-l_2}$, $(\alpha+3)^2\le2^{24aI_1+21\zeta}$.
\end{lemma}
\begin{proof}
Lemma~\ref{pk:lem:layout} gives $|\mathsf W|$ and $|\mathsf U|\le|\mathsf W|\cdot2(2^{aI_1+1}\gamma_1+1)(\zeta+(a+1)(l+aI_1+2))$; (S1) bounds the small factors. $|\mathsf W|2^{l+1}\ge2^{aI_1+l+2}$ dominates $|\mathsf U|$ as $l\ge aI_1+466\zeta$. By (S4),
\[
 |\mathsf J|=2^{t_W+T_2+l_2}=2^{t_\pi-aI_1+\zeta},\qquad
 |\mathsf J||\mathsf W|=(aI_1+2)2^{t_\pi+\zeta+1}.
\] It follows that
\[
 N_1=|\mathsf J||\mathsf W|+\pi+n_R+2n_P+n_A,\qquad
 A^{\rm cf}_1=(aI_1+2)2^{\Omega_\ast+\zeta+1}.
\] $|\mathsf W_2|2^{l_2}=(aI_2+2)2^{aI_2+1+l_2}=(aI_2+2)2^{\tau-\zeta+1}$, and $|\mathsf U_2|\le(aI_2+2)2^{aI_2+2}(2^{aI_2+I_2+1}+1)(\omega_2+(\alpha+a+1)(l_2+aI_2+1))\le2^{2aI_2+I_2+12aI_1+11\zeta+\zeta/8}\le2^{\tau-\zeta}$ as $l_2\ge1021aI_2$; hence $|Y_2|=|\mathsf U_2|+|\mathsf W_2|2^{l_2}\le2^{\tau-\zeta+\zeta/8+2}$. $\alpha+3\le K2^{12aI_1+10\zeta}+3$. $y_2$, $m_E$: definition and (S1). $n_2=(\alpha+3)^2y_22^{T_2}$, $n_\ast=2^{aI_2}n_2$. $J_3=W_0F_0+RF_1$ and (S4). $m=a_{p_{\rm pre}}+m_{p_{\rm pre}}$ with $m_{p_{\rm pre}}=J_3k_3=2^{\Omega_\ast+3\zeta+1}$ and $a_{p_{\rm pre}}=A^{\rm cf}_1+a_2+J_3k_3+1$.

We estimate the terms in
\[
 a_2=W_0(n_\ast+F_0|Y_2|+3T)+R(n_\ast+n_x+F_1|Y_2|+3T).
\]
By (S4) and $l_2=1021(aI_2+I_2)$,
\begin{align*}
 W_0F_0|Y_2|=RF_1|Y_2|&\le 2^{\Omega_\ast-\tau+3\zeta+\tau-\zeta+\zeta/8+2}
 =2^{\Omega_\ast+2\zeta+\zeta/8+2},\\
 W_0n_\ast&\le2^{t_W+T_2+aI_2+25aI_1+486\zeta+l}
 =2^{\Omega_\ast+aI_2+I_2+\zeta-l_2-1}\le2^{\Omega_\ast},\\
 Rn_x&\le2^{\varrho+T_2+l_2+aI_1+l+3+\zeta/8}
 =2^{\Omega_\ast-aI_2-I_2+\zeta+2+\zeta/8}.
\end{align*}
Also $3T(W_0+R)\le2^{\Omega_\ast}$. Since $I_2=24aI_1+486\zeta$,
\[
 n_\ast\le2^{T_2+aI_2+I_2+aI_1+l}\le2^{T_2+l_2+aI_1+l+2}\le n_x .
\]

For $s_2$ in Proposition~\ref{cf:inp:first}, the terms in $W_0s(0)$ and $Rs(1)$ involving $|Y_2|$, $n_\ast$ and $n_x$ satisfy the preceding bounds up to small factors, with
\[
 W_0n_x\le2^{t_W+T_2+l_2+aI_1+l+3+\zeta/8}=2^{\Omega_\ast+\zeta+2+\zeta/8}.
\]
Using $q_2+3\Lambda\le2^{aI_2+I_2+5}$ and $W_0F_0=RF_1$, we obtain
\begin{align*}
 W_0F_02^{aI_2+1}(q_2+3\Lambda)^{1020}
 &\le2^{\Omega_\ast-\tau+3\zeta+aI_2+1+1020(aI_2+I_2+5)}\\
 &=2^{\Omega_\ast-aI_2-I_2+2\zeta+5101},\\
 2x_2T^4&\le2^{t_W+9\tau+\zeta+17}\le2^{\Omega_\ast}.
\end{align*}

So every term of $s_2$ is $\le2^{\Omega_\ast+2\zeta+\zeta/8}$ times $2^2$ (from $|Y_2|\le2^{\tau-\zeta+\zeta/8+2}$) times small factors, and $s_2\le2^{\Omega_\ast+2\zeta+\zeta/8}P$, where $P$ is one product of at most $10^3$ factors, each $\le10^{12}+2^\nu$ (the constants $10^6$, $2^2$ and the number of terms included); by the proof of (S1), $P\le2^{\zeta/8}$.

Hence $s_2\le2^{\Omega_\ast+2\zeta+\zeta/4}$, $a_{p_{\rm pre}}\le2^{\Omega_\ast+3\zeta+2}$, $m\le2^{\Omega_\ast+3\zeta+3}$ and $s_{p_{\rm pre}}+a_{p_{\rm pre}}=2A^{\rm cf}_1+s_2+a_2+11J_3k_3+11\le2^{\Omega_\ast+3\zeta+6}$. For $p=q+(0,m,s_{p_{\rm pre}}+a_{p_{\rm pre}},\alpha_{p_{\rm pre}},0)$ with $q=q_{\rm M}(K',L,v,2^{l+1},2T,T)+q_{\rm M}(K',L,v,n_\ast+n_x,2T,T)+q_{\rm C}(\lambda,z,k_t,K',v)$: $k_p=6L+\lambda$; put $w_1=2^{l+1}$ and $w_2=n_\ast+n_x$. Then
\[
 m_p=C_{\rm M}K'Lv\bigl(b(w_1)^3+b(w_2)^3\bigr)+z^2\lambda K'v+m .
\]
Since $n_\ast\le n_x$ and $n_x=2^{T_2+l_2}|Y|$, we have
\[
 b(w_1)=l+2,\qquad b(w_2)\le T_2+l_2+aI_1+l+5+\zeta/8\le 4l\le\mu .
\]
Thus $m_p\le2^{\Omega_\ast+8\zeta+\zeta/4}$; $s_p\le2^{\Omega_\ast+5\zeta+\zeta/4}+K'2^{\Omega_\ast+8\zeta}(2^{74\zeta}+1)^2+2^{\Omega_\ast+3\zeta+6}$; $\alpha_p=\lfloor v/2^{l+1}\rfloor(3T)^{11}+\lfloor v/(n_\ast+n_x)\rfloor(3T)^{11}+x_2T^2$ with $v/2^{l+1}=2^{t_\pi+5\zeta}$, $n_x\ge2^{l}$ and $x_2T^2\le2^{t_\pi}$; $a_p=2C_{\rm M}Lv+z^2\lambda v$. Finally $r=i_2+(H+1)k_p$ with $i_2\le2^{10\zeta}(eI_2+3)\le2^{11\zeta}$.
\end{proof}

\paragraph{Verification}
In this paragraph, we verify the hypotheses of the results applied in the proof of Proposition~\ref{oe:inp:incomp}. In each item the left side is bounded by Lemmas~\ref{oe:lem:small}, \ref{oe:lem:derived} and compared exponent by exponent with the right side.

\emph{(L) Layout and routing.} \eqref{lp:eq:routenum} for $(T,B,\pi,q,b_{\mathfrak L},n_R)$: $q,B\ge1$, $B=2^{b_{\mathfrak L}}$, $b_{\mathfrak L}=10\zeta\le T$; $qB2^{\lfloor T/2\rfloor+3}\le2^{32\zeta+T/2+3}\le2^{10\zeta+t_\pi}=B\pi\le2^T$ by (S4), (S3); $c_0(\lfloor\log_2q\rfloor+1)B(B\pi)=c_0(22\zeta+1)2^{20\zeta+t_\pi}\le2^{21\zeta+t_\pi}=qn_R$ and $n_R\le B\pi$. Further
\begin{equation}\label{oe:eq:cn}
 (H+1)\pi+2n_P+n_A\le2^{10\zeta+t_\pi+1}\le2^T,
\end{equation}
so $\mathrm{cn}$ exists, and $\mathfrak L$ is a layout with $T=T'+l+1$. By Corollary~\ref{lp:cor:route}, $\mathfrak L$ is a routing layout with transfer formulas of constant $c_\psi=c_0q^2$.

\emph{(T1) First triple representation.} The hypotheses of Definition~\ref{pk:def:tri} for the tuple $(\mathcal V_\emptyset,D_1,1,l+1,I_1,C_o,C'_o,n_o,aI_1+1,\gamma_1,\zeta)$: $I_1\ge2$; $C'_o\ge KC_o$; $n_0(C_o+C'_o)^3\le2^{12aI_1+9\zeta+3+\nu}\le n_o$; $n_o\mid2^{l+1}$ (as $12aI_1+10\zeta\le I_2\le\tau\le l$), $Kn_o\le2^{l+1}$; $K(C_o+C'_o)n_o\le2^{16aI_1+13\zeta+1+\nu}\le D_1$; $1\le\gamma_1\le2^{I_1}$; $aI_1+1\le M$; $3^8+aI_1<2^\zeta$.

For~(iii) with $q=\mu$: $2^{aI_1+1}\gamma_1\le2^{l+1}$, $3^8+aI_1+\zeta\le\mu$, $a+1000\le\mu$, $l+1\le\mu$; hence $E$ has size $\le y_2$ over the family $\mathcal V_1$ of~(i), and by~(ii) and $D_1\le D$, $E(z)\in\mathcal R_{<1+k_\circ}$ and $|E(z)|_D\le|E(z)|_{D_1}\le2^{m_E}$. For~(iv) with $(T',T,y,n_1,\sigma,\varepsilon,\Lambda,(\mathfrak F,h_1,1,1,c_1,\sigma),F^\flat_0,F^\flat_1)$, $s_1=K2^{l+1}(l+2)^3$ and $u_1=2^{aI_1}n_1=9\cdot2^{2aI_1+2\Omega_\ast+929\zeta}$:
\begin{itemize}
\item $|\Lambda|=2^{l+1}(B\pi+n_A)\le2^{\Omega_\ast+10\zeta+1}\le y$ and
\[
 9y2^{aI_1}\le2^{\Omega_\ast+465\zeta+aI_1}=2^{T'},\qquad 2^{aI_1}\sigma=2^{aI_1+2\Omega_\ast+929\zeta}\le n_1;
\]
$D_1\le D$ as $25\le2042$;
\item $\mathfrak F$ is flat at height $h_1$ on $[1,i_1)$, as $H_0=h<h_1$;
\item $c_1+u_1(4s_1+3)+s\le2^{\Omega_\ast+T+23\zeta+1}+2^{aI_1+464\zeta+\Omega_\ast+T+\zeta/8}\le h_1$, using $u_12^{l+1}=9\cdot2^{aI_1+464\zeta+\Omega_\ast+T}$;
\item Write
\[
 p_K=(\lfloor C_o2^{l+1}/K\rfloor,KC_o2^{l+1},\lfloor C'_o2^{l+1}/K\rfloor,s_1).
\]
This is balanced for $(h_1,u_1,\sigma)$ since $\lfloor C_o2^{l+1}/K\rfloor\sigma\ge2^{2aI_1+2\zeta+l-\nu+2\Omega_\ast+929\zeta}\ge2(h_1+2u_1)$, as $h_1=2^{2\Omega_\ast+2aI_1+930\zeta+l+1}$; $\lfloor C'_o2^{l+1}/K\rfloor\sigma\ge2^{4aI_1+3\zeta+l-\nu+2\Omega_\ast+929\zeta}\ge h_1+KC_o2^{l+1}u_1$, as $KC_o2^{l+1}u_1\le2^{4aI_1+2\Omega_\ast+931\zeta+l+5+\nu}$;
\item $2(a(I_1+2)n_1+\gamma_1|\Lambda|2^{T'})\le2^{464\zeta+\Omega_\ast+T'+10\zeta+3}\le F^\flat_02^{aI_1+1}\gamma_1=2^{T+10\zeta+t_\pi-aI_1+\zeta+aI_1+1+464\zeta}$, by (S4); and $16a2^{aI_1}n_1=F^\flat_1\le F^\flat_12^{aI_1+1}$.
\end{itemize}
By Corollary~\ref{pk:cor:rep} (with $\mathcal V_0=\mathcal V_\emptyset$, $i_0=1$, $Q_\ast=1$, $\sigma_1=\sigma$, $h_P=h_1$, $c_P=c_1$), every translated formula of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays has a transported map with a selector representation with parameters $((\mathfrak F,h_1,1,1,c_1,\sigma),eI_1,\sigma,2^{aI_1}n_1,an_1,2^{I_1},q_0,2^{aI_1+1},F^\flat_0,F^\flat_1)$ through $E$.

\emph{(Cv) Conversion.} \eqref{lp:eq:h1} for $(F^\flat_0,2^{aI_1}n_1,an_1,2^{I_1})$ (the second entry is the representation parameter of Proposition~\ref{lp:prop:conv}, not the layout's $n_R$): $F^\flat_0=|\mathsf F|$; $2^{aI_1}n_1\le2^{aI_1+465\zeta+\Omega_\ast+T'}=k_{\mathfrak L}2^T$; $an_1\le2^{464\zeta+\Omega_\ast+T'+\nu+4}\le2^{I_1}n_P2^T=2^{465\zeta+\Omega_\ast+T'}$; $|\mathsf W|\le2^T$. \eqref{lp:eq:h2} with $k=k_\circ=eI_1$, $u=2^{aI_1+1}$, $x=\bar x$: $B\le2^{b_{\mathfrak L}}$, $10^8\le T$, $b_{\mathfrak L}\le T$, and, as $B|\mathsf J|(u+|\mathsf U|+|\mathsf W|)\le2^{10\zeta+t_\pi-aI_1+\zeta+2aI_1+465\zeta+\zeta/8+2}$,
\[
 A_{\mathfrak L}(k_\circ,u)(q_0+10T)^{1030}\le2^{t_\pi+aI_1+477\zeta}\cdot2^{1030\tau+9270}\le\bar x=2^{t_\pi+1032\tau}\le2^T
\]
by (S2)--(S4) ($T-t_\pi\ge2l$).

\emph{(T2) Second triple representation, (H1)--(H3).} For every $j\in[H+1]$ the hypotheses of Definition~\ref{pk:def:tri} for $(\mathcal V_1,D_1,i_1+jk_1,l_2,I_2,\hat C,\hat C',\hat n,aI_2+1,\gamma_2,\omega_2)$: $\mathcal V_1$ is bounded by $D_1$ on $[0,i_1)$, hence on $[0,i_1+jk_1)$ (Definition~\ref{od:def:tables}), and has arity $\alpha$ and $|\mathcal V_1|\le2eI_1$ by~(T1)(i); $I_2\ge1$; $\alpha+3\le2^{12aI_1+11\zeta}\le2^{I_2}$; $\hat C\ge1$, $\hat C'\ge K\hat C$; $n_0(\hat C+\hat C')^3\le2^{18aI_2+12I_2+15\zeta+3+\nu}\le\hat n$; $\hat n\mid2^{l_2}$, $K\hat n\le2^{l_2}$; $K(\hat C+\hat C')\hat n\le2^{24aI_2+16I_2+21\zeta+1+\nu}\le D_1$; $\gamma_2=2^{I_2}$; $aI_2+1\le M=aI_2+1$; $|\mathrm{Fac}(\mathcal V_1)|+aI_2\le3^8+2eI_14^{\alpha+1}+aI_2<16^\alpha2^\zeta=2^{\omega_2}$ by Lemma~\ref{pk:lem:fac}.

Hypotheses of~(iv) for $(T_2,T_2+l_2,y_2,n_2,\sigma_3,\varepsilon_2,Y,(\mathfrak F,h_2,i_1+jk_1,W_02^T,c_2,\sigma_2),F_0,F_1)$, with $s_2'=K2^{l_2}(l_2+1)^3$ and $u_2=W_02^Tn_\ast$:
\begin{itemize}
\item $|Y|\le y_2$ (Lemma~\ref{oe:lem:derived}: $|Y|\le2^{aI_1+l+3+\zeta/8}$ and $y_2\ge2^{aI_1+464\zeta+l+2}$); $(\alpha+3)^2y_22^{aI_2}\le2^{25aI_1+485\zeta+l+aI_2+\zeta/4}\le2^{T_2}$; $2^{aI_2}\sigma_3=2^{aI_2+26aI_1+951\zeta+2l+2}\le y_22^{T_2}\le n_2$;
\item flatness at height $h_2$ on $[i_1+jk_1,i_1+jk_1+eI_2)\subseteq[i_1,i_1+(H+1)k_1)$, where $H_{i_1-1}\le h_1\le h_2$;
\item $c_2+u_2(4s'_2+3)+s\le2^{\Omega_\ast+T+478\zeta+1}+2^{\Omega_\ast+T+aI_2+I_2+\zeta+\zeta/8}\le h_2$, since $u_2\le2^{\Omega_\ast+T+aI_2+I_2+\zeta-l_2}$ (Lemma~\ref{oe:lem:derived}) and $4s'_2+3\le2^{l_2+\zeta/8}$;
\item the tuple $p_{\hat K}=(\lfloor\hat C2^{l_2}/K\rfloor,K\hat C2^{l_2},\lfloor\hat C'2^{l_2}/K\rfloor,s_2')$ is balanced for $(h_2,u_2,\sigma_2)$: $\sigma_2=2^{\Omega_\ast+T-2aI_2-I_2-l_2+464\zeta}$ by (S4), so $\lfloor\hat C2^{l_2}/K\rfloor\sigma_2\ge2^{\Omega_\ast+T+aI_2+I_2+467\zeta-\nu-1}\ge2(h_2+2u_2)$, as $u_2=W_02^Tn_\ast\le2^{\Omega_\ast+T+aI_2+I_2+\zeta-l_2}$; and $\lfloor\hat C'2^{l_2}/K\rfloor\sigma_2\ge2^{\Omega_\ast+T+4aI_2+3I_2+469\zeta-\nu-1}\ge h_2+K\hat C2^{l_2}u_2$;
\item $2(a(I_2+2)n_2+\gamma_2|Y|2^{T_2})\le2^{25aI_1+487\zeta+l+T_2}\le F_02^{aI_2+1}\gamma_2=2^{25aI_1+487\zeta+l+T_2+2}$ (as $\gamma_2|Y|\le2^{25aI_1+486\zeta+l+3+\zeta/8}$); $16a2^{aI_2}n_2\le F_12^{aI_2+1}=2^{aI_2+25aI_1+487\zeta+l+T_2+2}$; here $T_2=aI_1+I_2+aI_2+l+1+\zeta$ and $I_2=24aI_1+486\zeta$.
\end{itemize}
(H2) holds by the choice of the ceilings. (H3): $2(F_\epsilon(2^{aI_2+1}+|Y_2|)+n_x+1)\le2^{\Lambda-\zeta/4}$, since $F_1|Y_2|\le2^{2aI_1+2l+2+2I_2+aI_2+2\zeta+\tau-\zeta/2}=2^{\Lambda-\zeta/2}$ (as $\tau=aI_2+l_2+\zeta$), $F_0\le F_1$ and $n_x\le2^{T_2+l_2+aI_1+l+3+\zeta/8}\le2^{\Lambda-I_2}$; $n_\ast<2^\Lambda$; $q_2\le2^{aI_2+I_2+4}\le2^\Lambda$; $10^8\le T$; $2eI_2\sigma_2\le\sigma_3R2^T$, the exponent difference being $(2aI_1+465\zeta+2l+2+I_2+\varrho+T)-(\varrho+2aI_1+I_2+2l+2+T+464\zeta)=\zeta$; $(W_0+R+1)T^5\le2^{t_W+5\tau+22}\le x_2\le2^T$ (as $\varrho\le t_W$); $W_0n_\ast\le2^{\Omega_\ast}\le2^T$.

\emph{(H4).} $1\le D_1$; $D_1m_2+m_2\le2^{25(aI_2+I_2)+1}\cdot2^{aI_2+I_2+l_2+12aI_1+12\zeta}<2^{2l_2}=2^d=D$ (as $\alpha+a+1\le2^{12aI_1+11\zeta}$ and $l_2\ge1021(aI_2+I_2)$); $|Y_2|+i_2(d+1)+3\le2^{\tau-\zeta/2}+2^{12\zeta}\le k_3$; $2J_3=2^{\Omega_\ast-\tau+3\zeta+2}\le W_32^{2k_3}=2^{\Omega_\ast+4\zeta-\tau}$; $c+A^{\rm cf}_12^T\le c_2$; $c+(A^{\rm cf}_1+a_{p_2})2^T+2(J_3k_3+1)2^T+s\le2^{\Omega_\ast+T+477\zeta+2}\le h_2$, since $a_{p_2}=a_2$; $\mathcal V$ offers $w_d$ at every $j<i_2$.

\emph{(H5) and (F).} $\mathrm{ME}(x,C,C_{\rm M})$ and $\mathrm{CE}(e',x,C,C_{\rm C})$ hold by the choice of constants. Proposition~\ref{cr:prop:cycle} (for $x+1$) applies to $(C_0,C'_0,n)$: $C_0\ge1$, $C'_0=2^{24\zeta}\ge32(x+2)(C_0+\beta)$, $n=2^{73\zeta}\ge n_{\rm c}(C_0+C'_0)^3$; this is (F). $\mathrm{Env}(\mathcal V,\mathfrak F;x,C,T,h,i_2,r,v_0,K',n)$: $\mathfrak F$ is flat at height $h$ on $[i_2,r)$ ($H_{i_2-1}=h$); $\Delta=v_02^T$; $10^8\le T$; $1\le n\le T$; $K'\ge1$; $\mathcal V$ offers $\varphi$ on $[i_2,r)$; $256Ch\le2^{\Omega_\ast+T+22\zeta+\nu+9}\le C_0v_02^T$; $512C^2\le C_0$; $256C^2(x+2)(C_0+\beta)\le C'_0$; $(C_0+C'_0+\beta)n\le2^{98\zeta}\le D$.

Hypotheses of $\mathrm{ME}$ (with $C'=C_{\rm M}$, $\tau_{\rm ME}=2T$) for $(N,u)=(N_1,2^{l+1})$ and $(W_0+R,n_\ast+n_x)$: $(3T)^{C_{\rm M}}\le2^{C_{\rm M}(\tau+6)}\le2^{l}\le u$ (as $n_x\ge2^{T_2}\ge2^l$); $N_12^{l+1}\le2^{\Omega_\ast+\zeta+\zeta/8+2}\le v$; $(W_0+R)(n_\ast+n_x)\le4W_0n_x\le2^{t_W+T_2+l_2+aI_1+l+5+\zeta/8}=2^{\Omega_\ast+\zeta+4+\zeta/8}\le v$ ($R\le W_0$, $n_\ast\le n_x$); $2^{\lfloor3T/4\rfloor+C_{\rm M}}u\le2^{8\cdot2^\tau}\le v$; $C_{\rm M}v_0\le v$; $C_{\rm M}v\le2^T$.

Hypotheses of $\mathrm{CE}$ (with $C'=C_{\rm C}$) for $(W_3,k_3,k_t,z,\lambda,v)$: $k_3=2^\tau\le T$; $k_3^2=2^{2\tau}\le2^{e'\zeta}=z^{e'}$; $C_{\rm C}\le2^\zeta=z$; $(L+1)^{C_{\rm C}}\le2^{C_{\rm C}\nu}\le\lambda$; $C_{\rm C}(n+(L+1)^2)\le2^{73\zeta+1+\nu}\le k_t$; $W_32^{2k_3}(k_3+1)\le2^{\Omega_\ast+4\zeta+1}\le v$; $2^{\lfloor T/2\rfloor+2k_3+k_t}T^{C_{\rm C}}\le2^{5\cdot2^\tau+l+2^{\tau+1}+2^\tau/100+2^\nu(\tau+4)}\le v$; $C_{\rm C}v_0\le v$; $z^2\lambda v=2^{\Omega_\ast+8\zeta}\le2^T$. Thus the parameters are reduction data (Definition~\ref{cf:def:data}).

\emph{(B) Box data.} Definition~\ref{bx:def:data}(2), using Lemma~\ref{oe:lem:derived}:
\begin{itemize}
\item \eqref{bx:eq:d1a}, \eqref{bx:eq:d1}: $r=1+k_\circ+(H+1)k_1+1+(H+1)k_p$ and $h=h_02^T+1$ by definition; $H_0=H_{1+k_\circ+(H+1)k_1}=H_{r-1}=h$ by the choice of the ceilings ($1+k_\circ=i_1$); $H_j\le h_2<2^{3T}=2^\omega$.
\item \eqref{bx:eq:d2a}: $\mathcal V$ is bounded by $D$ on $[0,r)$: $|w_d(\cdot)_2|\le2^d=D$ and $|\varphi(\cdot)_2|\le(C_0+C'_0+\beta)n\le D$; $|\mathcal V|2^{8n+8}=r2^{8n+8}\le2^{12\zeta+2^{73\zeta+3}+8}\le2^b$; $2D=2^{2l_2+1}<2^b$.
\item \eqref{bx:eq:d2}: $H+1=2^{b_{\mathfrak L}}$, $10^8\le T$, $b_{\mathfrak L}\le T$.
\item \eqref{bx:eq:d3}: with $|\mathsf J||\mathsf U|\le2^{t_\pi+aI_1+466\zeta+\zeta/8}$, $N_1\le2^{t_\pi+\zeta+\zeta/8+2}$ and $2T+2\le2^{\tau+6}$ ((S1), (S3)), $d_0=|\mathsf J||\mathsf U|+N_1(2T+2)\le2^{t_\pi+\tau+aI_1+467\zeta}$, and $(c_\psi+1)(B\pi+1)\le2^{t_\pi+55\zeta}$, $(k_{\mathfrak L}+(H+1)(d_0+1)+(c_\psi+1)(|Q|+1))T^5\le2^{t_\pi+aI_1+478\zeta+6\tau+21}\le\bar x\le2^T$; $a_p\le2^{\Omega_\ast+8\zeta+1}\le2^{10\zeta-1}2^{t_\pi+l}\le H\pi2^l$.
\item \eqref{bx:eq:d4}: $20\bar xT^4\le2^{t_\pi+1036\tau+21}\le2^{\Omega_\ast}$; $(H+1)(s_p+H\pi2^l)\le2^{10\zeta}(2^{\Omega_\ast+156\zeta+\zeta/4}+2^{\Omega_\ast+10\zeta})$; $10^42^l((c_\psi+l+H+2)|Q|+(l+2)K_n)\le2^{\Omega_\ast+56\zeta+15}$; the sum is $\le2^{\Omega_\ast+167\zeta}=\bar s$.
\item \eqref{bx:eq:d5}: $2^b\le2^{2^\tau/100}\le\bar s$ and $(b+1)^3\le2^{222\zeta+3}$, so the left side is
\[
 \le2^{\Omega_\ast+167\zeta+222\zeta+21+2^\tau/100+T}+D<2^{3T}=2^\omega .
\]
\item \eqref{bx:eq:d6}: $10^{12}(\bar s+2^b)(b+1)^4\le2^{\Omega_\ast+167\zeta+296\zeta+45}$, $r(T+r+1)(\omega+r+1)\le2^{2\tau+40\zeta}$, $h_0=2^{\Omega_\ast+22\zeta}$, $|\Lambda|\le2^{\Omega_\ast+10\zeta+1}$; with the factor $10^7$ the sum is $\le2^{\Omega_\ast+464\zeta}=\bar y$.
\item \eqref{bx:eq:d7a}: $3\bar xT^2+(H+1)\alpha_p+T\le2^{t_\pi+1035\tau}\le2^{l+1}n_A=2^{\Omega_\ast-\zeta}$; $\lfloor h/D\rfloor+1\le2^{\Omega_\ast+T+23\zeta-2l_2+2}\le c_1$.
\item \eqref{bx:eq:d7}: $(k_{\mathfrak L}+K_n2^{l+1}+|Q|2^l)2^T\le(2^{\Omega_\ast-\zeta}+3\cdot2^{\Omega_\ast-\zeta}+2^{\Omega_\ast+10\zeta-1})2^T\le g$, as $k_{\mathfrak L}=2^{aI_1+465\zeta+t_\pi}\le2^{\Omega_\ast-\zeta}$.
\item \eqref{bx:eq:d8a}: $|\mathsf J|(|\mathsf W|2^{l+1}+m_E)2^T+m_3\le2^{t_\pi-aI_1+\zeta+aI_1+464\zeta+l+\zeta/4+1}2^T+m_3\le2^{\Omega_\ast+T+465\zeta+\zeta/4}+m_3\le m_1$; $(H+3)(g+m_1)\le2^{10\zeta+1}\cdot2^{\Omega_\ast+T+466\zeta+1}\le c$.
\item \eqref{bx:eq:d8}: $(m+m_p)2^T+\lfloor h/D\rfloor+1\le2^{\Omega_\ast+T+8\zeta+\zeta/4+1}+2^{\Omega_\ast+T+23\zeta-2l_2+2}\le m_3$.
\item \eqref{bx:eq:d9}: $(H+4)(g+m_3)+s\le2^{10\zeta+2}\cdot2^{\Omega_\ast+T+11\zeta+1}+s\le h$; with $|Q|2^l2^T=2^{\Omega_\ast+T+10\zeta-1}$, $64r2^{|Q|2^l2^T}\le2^{12\zeta+6+2^{\Omega_\ast+T+10\zeta-1}}\le2^s$.
\item \eqref{bx:eq:d10}: $\log_2(2Dh+1)\le3T$, so $\log_2\bigl(4r(2Dh+1)^r(h+r+|Q|2^l2^T+9)\bigr)\le2^{12\zeta}\cdot3T+3T\le2^{\Omega_\ast+T-2}$, and $(k_{\mathfrak L}+K_n2^{l+1})2^T\le2^{\Omega_\ast+T-\zeta+2}$; the sum is $<2^{\Omega_\ast+T}=\Delta$.
\end{itemize}
Moreover $c_\psi=c_0q^2$ is the constant of~(L), and $E$ satisfies $|E(\cdot)|_D\le2^{m_E}$, $E(\cdot)\in\mathcal R_{<1+k_\circ}$ by~(T1). Hence the parameters are box data for $\mathfrak L$, $c_\psi$, $\mathcal V$, $\mathfrak F$, $p$ and the tuple
\[
 (\bar y,k_\circ,k_1,r,h,h_0,\bar x,c_1,c,m,m_E,g,m_1,m_3,b,\omega,\bar s).
\]

\paragraph{Proof of Proposition~\ref{oe:inp:incomp}}
In this paragraph, we combine the verified items into the proof of Proposition~\ref{oe:inp:incomp}.
\begin{proof}[Proof of Proposition~\ref{oe:inp:incomp}]
Assume~(C) and~(P), and choose the parameters as above. By~(L), $\mathfrak L$ is a routing layout with transfer formulas of constant $c_\psi$, and by~(B) the parameters are box data; $E$ is as in Theorem~\ref{bx:thm:box}.

\emph{Assertion (i).} By~(T1), every translated formula $f$ of size $\le\bar y$ over $\mathcal V_\emptyset$ on input arrays has $\tilde f$ with a selector representation with parameters $((\mathfrak F,h_1,1,1,c_1,\sigma),k_\circ,\sigma,2^{aI_1}n_1,an_1,2^{I_1},q_0,2^{aI_1+1},F^\flat_0,F^\flat_1)$ through $E$; by~(Cv), \eqref{lp:eq:h1} and~\eqref{lp:eq:h2} hold with $k=k_\circ$, $x=\bar x$. Corollary~\ref{lp:cor:conv} gives assertion~(i) of Theorem~\ref{bx:thm:box}.

\emph{Assertion (ii).} By~(T2), (H4), (H5) the parameters are reduction data (with $\mathrm{Tri}(a,e,K,n_0)$, the layout $\mathfrak L$, the truncation datum $\mathfrak F$, the families $\mathcal V$, $\mathcal V_1$ and $E$). Theorem~\ref{cf:thm:local} gives assertion~(ii) of Theorem~\ref{bx:thm:box} with $k_\circ=eI_1$, $k_1=eI_2+1$, $c$, $m$, $p$ and $r=1+k_\circ+(H+1)k_1+1+(H+1)k_p$.

Both assertions hold, contrary to Theorem~\ref{bx:thm:box}.
\end{proof}


\clearpage
\paperpart{Reduction at primes and comparison of lengths}\label{part:residue}
\medskip\noindent We fix the reduction maps and the realization functors before comparing lengths. Proposition~\ref{rp:prop:transfer} treats atoms. Lemma~\ref{lem:transferprop} then passes to sums and intersections.

\section{Reduction at the primes: transfer for atoms and the realization axioms}\label{ss:redp}
\sectionopening{We prove the transfer estimate for atoms, Lemma~\ref{inp:engtransfer} of \S\ref{sssec:engproof}, and we prove the conditions (R3), (R5), (R6) and most identities of (R2) for the filtration functors of \S\ref{sssec:engine} from the others and from congruence, torus, extension and shear properties, the existence of the projective interpolation with (I1), (I2), and the passage of a functor from a core. The transfer estimate is derived from four sources: the properties (Rep) and (Cls) of the characteristic zero datum of Proposition~\ref{inp:engchar0}, the reduction maps of Proposition~\ref{rp:inp:model}, the realization functors of Proposition~\ref{rp:prop:realization}, and Proposition~\ref{inp:qchar0}(Q5). Everything else is proved here: the metric, the sum $\boxplus$ and the properties ($\Phi$1)--($\Phi$5) of the spaces of points of filtered spaces (\S\ref{rp:sss:points}), a Gaussian estimate for steps (Lemma~\ref{rp:lem:gauss}), a rounding lemma (Lemma~\ref{rp:lem:round}), a calculus of realized filtrations (Lemmas~\ref{rp:lem:calcP} and~\ref{rp:lem:calc}), identities for the translated matrices including their nondegeneracy (Lemma~\ref{rp:lem:frames}), and the invariance under a change of the translation (Lemma~\ref{rp:lem:zinv}). The assembly is Proposition~\ref{rp:prop:transfer}. In \S\ref{rp:sss:axioms} we construct the functors from the Gaussian data on the cores and realizing models (Proposition~\ref{rp:prop:data}), state the existence of transvection jets for them as Proposition~\ref{rp:inp:realization}, and deduce (R6); (R3), (R5), the convexity (R4) and the passage from a core are proved in \S\S\ref{rp:sss:R3R5}, \ref{cv:sss:R4}, \ref{rp:sss:core} (Propositions~\ref{cv:prop:R4} and~\ref{rp:prop:realization}).}

\subsection{Points of filtered spaces}\label{rp:sss:points}
We define the metric, the scalar multiplication and the sum $\boxplus$ on the filtrations of a filtered space, and prove the properties ($\Phi$1)--($\Phi$5) used below (Proposition~\ref{rp:prop:points}). We use the filtered spaces, filtrations and morphisms of Definition~\ref{c0:def:filtered} and the calculus of Lemma~\ref{c0:lem:lambda}.

Let $\mathcal M$ be a filtered space over a field, with lattice $\mathfrak L$, join $\vee=+$, meet $\wedge=\cap$ and normalized length $\lambda$; $\operatorname{rel}$ and $\mathrm d$ are as in \S\ref{sssec:engproof}, so \eqref{eq:relrules} and Lemma~\ref{lem:symdist} hold, and $\lambda$ is strictly monotone. For a filtration $y$ we write $y_{\ge a}$ for its step at $a\in\R$.

Two facts are used throughout. If $(A_k)$, $(B_k)$ are decreasing sequences in $\mathfrak L$, then $\bigwedge_k(A_k\wedge B_k)=\bigwedge_kA_k\wedge\bigwedge_kB_k$ (the two sides have the same lower bounds), and $\lambda(\bigwedge_kA_k)=\lim_k\lambda(A_k)$ by Lemma~\ref{c0:lem:lambda}(6); similarly for increasing sequences and joins.

If $y$ is a filtration and $a_k\uparrow a$ strictly, then $y_{\ge a}=\bigwedge_ky_{\ge a_k}$; if $a_k\to-\infty$, then $\bigvee_ky_{\ge a_k}=W$, and if $a_k\to\infty$, then $\bigwedge_ky_{\ge a_k}=0$.

\begin{definition}\label{rp:def:points}
\begin{enumerate}
\item A \emph{point} of $\mathcal M$ is a filtration $y$ with $\int_0^\infty a\,\lambda(y_{\ge a})\,da<\infty$ and
\[
 \int_{-\infty}^0|a|\,(1-\lambda(y_{\ge a}))\,da<\infty.
\]
The set of points is $\mathcal P(\mathcal M)$. A point is \emph{step-finite} if it has finitely many distinct steps.
\item The \emph{law} of a point $y$ is the Borel probability measure on $\R$ with $\operatorname{law}(y)([a,\infty))=\lambda(y_{\ge a})$ for all $a$.
\item The \emph{origin} $0$ has steps $0_{\ge a}=W$ for $a\le0$ and $0_{\ge a}=0$ for $a>0$. For $\vartheta>0$, $(\vartheta\cdot y)_{\ge a}=y_{\ge a/\vartheta}$, and $0\cdot y=0$.
\end{enumerate}
\end{definition}

The law exists: $a\mapsto\lambda(y_{\ge a})$ is nonincreasing, left continuous (by the two facts above) and tends to $1$ at $-\infty$ and to $0$ at $\infty$. By the layer cake formula $\int u^2\,d\operatorname{law}(y)=2\int_0^\infty a\bigl(\lambda(y_{\ge a})+1-\lambda(y_{\ge-a})\bigr)\,da$, so a filtration is a point if and only if its law has a finite second moment.

The origin and $\vartheta\cdot y$ are points, with $\operatorname{law}(0)=\delta_0$ and $\operatorname{law}(\vartheta\cdot y)$ the image of $\operatorname{law}(y)$ under $u\mapsto\vartheta u$.

\begin{lemma}[Couplings]\label{rp:lem:coupling}
For $x,y\in\mathcal P(\mathcal M)$ there is a unique Borel probability measure $\nu_{x,y}$ on $\R^2$ with
\begin{equation}\label{rp:eq:coupling}
 \nu_{x,y}\bigl([a,\infty)\times[b,\infty)\bigr)=\lambda(x_{\ge a}\wedge y_{\ge b})\qquad(a,b\in\R).
\end{equation}
Its marginals are $\operatorname{law}(x)$ and $\operatorname{law}(y)$; $\nu_{y,x}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(v,u)$; $\nu_{x,x}$ is the image of $\operatorname{law}(x)$ under $u\mapsto(u,u)$; for $\vartheta,\vartheta'>0$, $\nu_{\vartheta\cdot x,\vartheta'\cdot y}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(\vartheta u,\vartheta' v)$; $\nu_{x,0}=\operatorname{law}(x)\otimes\delta_0$; and $\nu_{\phi_*x,\phi_*y}=\nu_{x,y}$ if $\phi:\mathfrak L\to\mathfrak L'$ is a lattice homomorphism with $\lambda'\circ\phi=\lambda$ (for instance a morphism preserving normalized length, Definition~\ref{c0:def:filtered}(3), or a lattice automorphism $\phi$ of $\mathfrak L$ with $\lambda\circ\phi=\lambda$), where $(\phi_*x)_{\ge a}=\phi(x_{\ge a})$.
\end{lemma}

\begin{proof}
Put $F(a,b)=\lambda(x_{\ge-a}\wedge y_{\ge-b})$. It is nondecreasing in each variable. It is continuous from above: if $a_k\downarrow a$ and $b_k\downarrow b$, then $x_{\ge-a_k}\downarrow x_{\ge-a}$ and $y_{\ge-b_k}\downarrow y_{\ge-b}$ (the first fact above, and the left continuity of $x,y$), so $F(a_k,b_k)\to F(a,b)$.

For $a<a'$, $b<b'$ put $A=x_{\ge-a}\le A'=x_{\ge-a'}$ and $B=y_{\ge-b}\le B'=y_{\ge-b'}$. Since $(A'\wedge B)\vee(A\wedge B')\le A'\wedge B'$ and $(A'\wedge B)\wedge(A\wedge B')=A\wedge B$, modularity gives
\[
 F(a',b')-F(a,b')-F(a',b)+F(a,b)=\lambda(A'\wedge B')-\lambda\bigl((A'\wedge B)\vee(A\wedge B')\bigr)\ge0 .
\]
By \cite[Theorem~12.5 (3rd ed.)]{Billingsley} there is a unique Borel measure $\mu$ on $\R^2$ whose value on each rectangle $(a,a']\times(b,b']$ is the left side. Since $0\le F(a,b)\le\min(\lambda(x_{\ge-a}),\lambda(y_{\ge-b}))$ tends to $0$ if $a\to-\infty$ or $b\to-\infty$, and $F(a,b)\ge\lambda(x_{\ge-a})+\lambda(y_{\ge-b})-1\to1$ if $a,b\to\infty$,
\[
 \mu((-\infty,a]\times(-\infty,b])=F(a,b),\qquad \mu(\R^2)=1.
\]

Let $\nu_{x,y}$ be the image of $\mu$ under $(u,v)\mapsto(-u,-v)$; it satisfies \eqref{rp:eq:coupling}. Uniqueness holds because the quadrants $[a,\infty)\times[b,\infty)$ form a $\pi$-system generating the Borel sets.

The marginal: $\nu_{x,y}([a,\infty)\times\R)=\lim_{b\to-\infty}\lambda(x_{\ge a}\wedge y_{\ge b})=\lambda(x_{\ge a})$, as
\[
 \lambda(x_{\ge a})+\lambda(y_{\ge b})-1\le\lambda(x_{\ge a}\wedge y_{\ge b})\le\lambda(x_{\ge a}).
\]
The other assertions follow from uniqueness, since the stated measures have the quadrant values $\lambda(y_{\ge b}\wedge x_{\ge a})$; $\lambda(x_{\ge\max(a,b)})$, as $x_{\ge a}\wedge x_{\ge b}=x_{\ge\max(a,b)}$; $\lambda(x_{\ge a/\vartheta}\wedge y_{\ge b/\vartheta'})$; $\lambda(x_{\ge a})[b\le0]$; and
\[
 \lambda'(\varphi(x_{\ge a})\wedge\varphi(y_{\ge b}))=\lambda'(\varphi(x_{\ge a}\wedge y_{\ge b}))=\lambda(x_{\ge a}\wedge y_{\ge b}).
\]
 (By the first paragraph of the proof of Lemma~\ref{rp:lem:monotone} below, which uses only Definition~\ref{rp:def:points} and Lemma~\ref{c0:lem:lambda}, $\phi_*x$ is a point.)
\end{proof}

For points $x,y$ and $r\in\R$ put
\[
 \operatorname{dist}(x,y)=\Bigl(\int(u-v)^2\,d\nu_{x,y}\Bigr)^{1/2},\qquad e_{x,y}(r)=\int_\R\operatorname{rel}\bigl(x_{\ge a},y_{\ge a-r}\bigr)\,da .
\]
The integral is finite, as $(u-v)^2\le2u^2+2v^2$ and the marginals have finite second moments.

\begin{lemma}[The metric]\label{rp:lem:metric}
For $x,y,z\in\mathcal P(\mathcal M)$ and $r\ge0$:
\begin{enumerate}
\item $\operatorname{rel}(x_{\ge a},y_{\ge b})=\nu_{x,y}(\{u\ge a,\ v<b\})$,
\[
 \mathrm d(x_{\ge a},y_{\ge a})=\nu_{x,y}(\{[u\ge a]\ne[v\ge a]\}),
\]
and $e_{x,y}(r)=\int(u-v-r)_+\,d\nu_{x,y}$;
\item $\operatorname{dist}(x,y)^2=2\int_0^\infty\bigl(e_{x,y}(r)+e_{y,x}(r)\bigr)\,dr$;
\item $\operatorname{dist}$ is a metric on $\mathcal P(\mathcal M)$;
\item $\int_\R\mathrm d(x_{\ge a},y_{\ge a})\,da=\int|u-v|\,d\nu_{x,y}\le\operatorname{dist}(x,y)$;
\item $\|x\|^2:=\operatorname{dist}(x,0)^2=\int u^2\,d\operatorname{law}(x)$ and $\langle x,y\rangle:=\frac12(\|x\|^2+\|y\|^2-\operatorname{dist}(x,y)^2)=\int uv\,d\nu_{x,y}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{c0:lem:lambda}(2) and \eqref{rp:eq:coupling}, $\operatorname{rel}(x_{\ge a},y_{\ge b})=\lambda(x_{\ge a})-\lambda(x_{\ge a}\wedge y_{\ge b})=\nu_{x,y}(\{u\ge a\})-\nu_{x,y}(\{u\ge a,v\ge b\})$. The second identity follows by adding the same identity for $(y,x)$. For the third, integrate the first with $b=a-r$ and use Tonelli's theorem and
\[
 \int_\R[v+r<a\le u]\,da=(u-v-r)_+.
\]

(2) By (1) and Tonelli's theorem, $2\int_0^\infty e_{x,y}(r)\,dr=\int(u-v)_+^2\,d\nu_{x,y}$, and the same for $(y,x)$ gives $\int(v-u)_+^2\,d\nu_{x,y}$ by the swap symmetry of Lemma~\ref{rp:lem:coupling}.

(3) Symmetry is the swap symmetry. $\operatorname{dist}(x,x)=0$ since $\nu_{x,x}$ lives on the diagonal. If $\operatorname{dist}(x,y)=0$, then $\nu_{x,y}$ lives on the diagonal, so $\lambda(x_{\ge a}\wedge y_{\ge a})=\nu_{x,y}(\{u\ge a\})=\lambda(x_{\ge a})$ and likewise $=\lambda(y_{\ge a})$; strict monotonicity gives $x_{\ge a}=x_{\ge a}\wedge y_{\ge a}=y_{\ge a}$.

For the triangle inequality put $E_{x,y}=e_{x,y}+e_{y,x}$. By \eqref{eq:relrules}, $\operatorname{rel}(x_{\ge a},z_{\ge a-r-s})\le\operatorname{rel}(x_{\ge a},y_{\ge a-r})+\operatorname{rel}(y_{\ge a-r},z_{\ge a-r-s})$; integrating in $a$,
\[
 E_{x,z}(r+s)\le E_{x,y}(r)+E_{y,z}(s)\qquad(r,s\ge0).
\]
For $0<\theta<1$, by (2) with $r=\theta\rho$, $s=(1-\theta)\rho$,
\[
 \operatorname{dist}(x,z)^2\le2\int_0^\infty E_{x,y}(\theta\rho)\,d\rho+2\int_0^\infty E_{y,z}((1-\theta)\rho)\,d\rho=\frac{\operatorname{dist}(x,y)^2}\theta+\frac{\operatorname{dist}(y,z)^2}{1-\theta}.
\]
If $\operatorname{dist}(x,y)\operatorname{dist}(y,z)=0$ the triangle inequality holds by the second assertion; otherwise take $\theta=\operatorname{dist}(x,y)/(\operatorname{dist}(x,y)+\operatorname{dist}(y,z))$.

(4) By (1) and Tonelli's theorem,
\[
 \int_\R\nu_{x,y}(\{[u\ge a]\ne[v\ge a]\})\,da=\int|u-v|\,d\nu_{x,y},
\]
which is at most $\operatorname{dist}(x,y)$ by the Cauchy--Schwarz inequality.

(5) By $\nu_{x,0}=\operatorname{law}(x)\otimes\delta_0$, $\|x\|^2=\int u^2\,d\operatorname{law}(x)$. Expand $(u-v)^2$ and use the marginals.
\end{proof}

\begin{lemma}[Monotone maps]\label{rp:lem:monotone}
Let $\mathcal M,\mathcal M'$ be filtered spaces with lattices $\mathfrak L,\mathfrak L'$, and $\phi:\mathfrak L\to\mathfrak L'$ monotone with $\lambda'(\phi A)=\lambda(A)$ for all $A$. For a point $y$ of $\mathcal M$ put $(\phi_*y)_{\ge a}=\phi(y_{\ge a})$.

Then $\phi_*y$ is a point of $\mathcal M'$ with $\operatorname{law}(\phi_*y)=\operatorname{law}(y)$, $\phi_*(\vartheta\cdot y)=\vartheta\cdot\phi_*y$ for $\vartheta\ge0$, and $\operatorname{dist}(\phi_*x,\phi_*y)\le\operatorname{dist}(x,y)$ for points $x,y$.
\end{lemma}

\begin{proof}
Strict monotonicity of $\lambda'$ gives $\phi(W)=W'$ and $\phi(0)=0$. Let $(A_k)$ be decreasing in $\mathfrak L$ with greatest lower bound $A$. Then $\phi(A)\le\bigwedge_k\phi(A_k)$, and both have the length $\lim_k\lambda(A_k)$; so $\phi(A)=\bigwedge_k\phi(A_k)$, and likewise for increasing sequences and joins. Hence $\phi_*y$ is a filtration, and it has the law of $y$, since $\lambda'(\phi(y_{\ge a}))=\lambda(y_{\ge a})$, so it is a point.

For $\vartheta>0$, $(\phi_*(\vartheta\cdot y))_{\ge a}=\phi(y_{\ge a/\vartheta})=(\vartheta\cdot\phi_*y)_{\ge a}$; for $\vartheta=0$, $\phi(W)=W'$ and $\phi(0)=0$ give $(\phi_*0)_{\ge a}=0_{\ge a}$ for all $a$, i.e.\ $\phi_*(0\cdot y)=0=0\cdot\phi_*y$.

Let $\nu=\nu_{x,y}$ and $\nu'=\nu_{\phi_*x,\phi_*y}$; they have the same marginals $\mu_1=\operatorname{law}(x)$, $\mu_2=\operatorname{law}(y)$. Since $\phi(x_{\ge a})\wedge\phi(y_{\ge b})\ge\phi(x_{\ge a}\wedge y_{\ge b})$,
\[
 \nu'([a,\infty)\times[b,\infty))\ge\nu([a,\infty)\times[b,\infty))\qquad(a,b\in\R).
\]
Put $s_a(u)=[u\ge a]-[a\le0]$, so
\[
 u=\int_\R s_a(u)\,da,\qquad \int_\R|s_a(u)|\,da=|u|.
\]
By Fubini's theorem ($\int|uv|\,d\nu<\infty$),
\[
 \int uv\,d\nu=\iint\Bigl(\nu([a,\infty)\times[b,\infty))-[b\le0]\mu_1([a,\infty))-[a\le0]\mu_2([b,\infty))+[a\le0][b\le0]\Bigr)\,da\,db ,
\]
with an integrable integrand, and the same for $\nu'$. Hence $\langle\phi_*x,\phi_*y\rangle\ge\langle x,y\rangle$ by Lemma~\ref{rp:lem:metric}(5), while $\|\phi_*x\|=\|x\|$ and $\|\phi_*y\|=\|y\|$. So $\operatorname{dist}(\phi_*x,\phi_*y)\le\operatorname{dist}(x,y)$.
\end{proof}

The metric space $\mathcal P(\mathcal M)$ with the origin $0$ is the space of points of \S\ref{sssec:engine} and of (i) before Proposition~\ref{inp:qchar0}; $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$ are those defined there. A point $y$ is normal if $\operatorname{law}(y)$ is the centred Gaussian measure of variance $\|y\|^2$.

\emph{Step-finite points and sums.} Let $x,y$ be step-finite. List the distinct steps of $x$ as $X_0\supsetneq X_1\supsetneq\dots\supsetneq X_n\supsetneq X_{n+1}=0$; since $x$ is left continuous with $\bigvee x=W$ and $\bigwedge x=0$, we have $X_0=W$ and there are reals $\beta_0<\dots<\beta_n$ with $x_{\ge a}=X_i$ for $\beta_{i-1}<a\le\beta_i$ ($\beta_{-1}=-\infty$) and $x_{\ge a}=0$ for $a>\beta_n$.

Likewise $y$ has steps $W=Y_0\supsetneq\dots\supsetneq Y_m\supsetneq Y_{m+1}=0$ at $\gamma_0<\dots<\gamma_m$. On the grid $\Gamma=\{0,\dots,n\}\times\{0,\dots,m\}$ with the product order put, for $D\subseteq\Gamma$ and $p=(i,j)$,
\[
 F(D)=\bigvee_{(i,j)\in D}X_i\wedge Y_j,\qquad f_1(p)=\beta_i,\quad f_2(p)=\gamma_j,\quad f=f_1+f_2,
\]
\[
 \mu_p=\lambda(X_i\wedge Y_j)-\lambda(X_{i+1}\wedge Y_j)-\lambda(X_i\wedge Y_{j+1})+\lambda(X_{i+1}\wedge Y_{j+1}).
\]
The functions $f_1,f_2$ are nondecreasing and $f$ is strictly increasing. For a nondecreasing $u:\Gamma\to\R$ the level sets $\{u\ge a\}$ are upper sets, and
\begin{equation}\label{rp:eq:levels}
 x_{\ge a}=F(\{f_1\ge a\}),\qquad y_{\ge b}=F(\{f_2\ge b\})\qquad(a,b\in\R),
\end{equation}
since $X_0=Y_0=W$ and the join of a chain is its largest element. The \emph{sum} $x+y$ is the family with steps
\[
 (x+y)_{\ge c}=\bigvee_{a\in\R}x_{\ge a}\wedge y_{\ge c-a}\qquad(c\in\R).
\]

\begin{lemma}[Sums of step-finite points]\label{rp:lem:sum}
Let $x,y$ be step-finite points, with the notation above.
\begin{enumerate}
\item $\lambda(F(D))=\sum_{p\in D}\mu_p$ and $F(D\cap D')=F(D)\wedge F(D')$ for upper sets $D,D'\subseteq\Gamma$.
\item $\nu_{x,y}=\sum_{p\in\Gamma}\mu_p\,\delta_{(f_1(p),f_2(p))}$; in particular $\mu_p\ge0$.
\item $(x+y)_{\ge c}=F(\{f\ge c\})$; $x+y$ is a step-finite point, and $\operatorname{law}(x+y)$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto u+v$. Hence $\|x+y\|^2=\|x\|^2+\|y\|^2+2\langle x,y\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The minimal elements of a nonempty upper set $D$ are $(i_1,j_1),\dots,(i_r,j_r)$ with $i_1<\dots<i_r$ and $j_1>\dots>j_r$, and $F(D)=\bigvee_kA_k\wedge B_k$ with $A_k=X_{i_k}$ decreasing and $B_k=Y_{j_k}$ increasing in $k$. Put $J_k=\bigvee_{l\le k}A_l\wedge B_l$.

Then $J_{k-1}\le B_{k-1}$, so $J_{k-1}\wedge A_k\wedge B_k\le A_k\wedge B_{k-1}$; conversely $A_k\wedge B_{k-1}\le A_{k-1}\wedge B_{k-1}\le J_{k-1}$ and $A_k\wedge B_{k-1}\le A_k\wedge B_k$. Hence $J_{k-1}\wedge(A_k\wedge B_k)=A_k\wedge B_{k-1}$, and modularity gives, with $Y_{j_0}:=0$ ($j_0=m+1$),
\[
 \lambda(F(D))=\sum_{k=1}^r\bigl(\lambda(X_{i_k}\wedge Y_{j_k})-\lambda(X_{i_k}\wedge Y_{j_{k-1}})\bigr).
\]
On the other hand $D$ is the disjoint union of the blocks $\{i\ge i_k\}\times\{j_k\le j<j_{k-1}\}$, and $\sum_{i\ge i',\,j'\le j<j''}\mu_{(i,j)}=\lambda(X_{i'}\wedge Y_{j'})-\lambda(X_{i'}\wedge Y_{j''})$ by telescoping, as $X_{n+1}=0$. This is the first assertion (for $D=\varnothing$ both sides vanish). For the second, $F(D\cap D')\le F(D)\wedge F(D')$, and by modularity and $F(D)\vee F(D')=F(D\cup D')$,
\[
 \lambda(F(D)\wedge F(D'))=\mu(D)+\mu(D')-\mu(D\cup D')=\mu(D\cap D')=\lambda(F(D\cap D')),
\]
with $\mu(D)=\sum_{p\in D}\mu_p$; strict monotonicity of $\lambda$ gives equality.

(2) $\operatorname{law}(x)([a,\infty))=\lambda(x_{\ge a})$ is constant for $a$ in each of $(-\infty,\beta_0]$, $(\beta_{i-1},\beta_i]$ and $(\beta_n,\infty)$, so $\operatorname{law}(x)$ is carried by $\{\beta_0,\dots,\beta_n\}$, and likewise $\operatorname{law}(y)$ by $\{\gamma_j\}$.

Hence $\nu_{x,y}$ is carried by the points $(\beta_i,\gamma_j)$, and by \eqref{rp:eq:coupling},
\[
 \nu_{x,y}(\{u\ge\beta_i,v\ge\gamma_j\})=\lambda(X_i\wedge Y_j).
\]
Inclusion--exclusion gives $\nu_{x,y}(\{(\beta_i,\gamma_j)\})=\mu_{(i,j)}$.

(3) For $a\in\R$, $x_{\ge a}\wedge y_{\ge c-a}=X_i\wedge Y_j$ with $i=\min\{i:\beta_i\ge a\}$, $j=\min\{j:\gamma_j\ge c-a\}$, and then $\beta_i+\gamma_j\ge c$; if one of these sets is empty, the term is $0$. Conversely, for $(i,j)$ with $\beta_i+\gamma_j\ge c$ the choice $a=\beta_i$ gives a term $\ge X_i\wedge Y_j$. Hence $(x+y)_{\ge c}=F(\{f\ge c\})$.

As $\Gamma$ is finite, $c\mapsto\{f\ge c\}$ is constant on the intervals between consecutive values of $f$, closed on the right, and equals $\Gamma$ for small $c$ and $\varnothing$ for large $c$; so $x+y$ is a step-finite filtration with $F(\Gamma)=X_0\wedge Y_0=W$.

By (1) and (2),
\[
 \lambda((x+y)_{\ge c})=\mu(\{f\ge c\})=\nu_{x,y}(\{u+v\ge c\}),
\]
which identifies the law; its second moment is $\int(u+v)^2\,d\nu_{x,y}<\infty$, so $x+y$ is a point, and Lemma~\ref{rp:lem:metric}(5) gives the last identity.
\end{proof}

\begin{lemma}[Superadditivity]\label{rp:lem:superadd}
For a point $z$ and $S\in\mathfrak L$ put $\Upsilon_z(S)=\int_\R\bigl(\lambda(z_{\ge b}\wedge S)-[b\le0]\lambda(S)\bigr)\,db$. Then:
\begin{enumerate}
\item $\Upsilon_z(0)=0$ and $\Upsilon_z(S)+\Upsilon_z(T)\le\Upsilon_z(S\vee T)+\Upsilon_z(S\wedge T)$;
\item $\langle z,w\rangle=\int_\R\bigl(\Upsilon_z(w_{\ge a})-[a\le0]\Upsilon_z(W)\bigr)\,da$ for every point $w$;
\item $\langle z,x\rangle+\langle z,y\rangle\le\langle z,x+y\rangle$ for step-finite points $x,y$.
\end{enumerate}
\end{lemma}

\begin{proof}
The integrand of $\Upsilon_z(S)$ is bounded by $\lambda(z_{\ge b})$ for $b>0$ and by $\operatorname{rel}(S,z_{\ge b})\le1-\lambda(z_{\ge b})$ for $b\le0$; both are integrable since $\operatorname{law}(z)$ has a first moment.

(1) $\Upsilon_z(0)=0$ is clear. Since $(z_{\ge b}\wedge S)\vee(z_{\ge b}\wedge T)\le z_{\ge b}\wedge(S\vee T)$ and $(z_{\ge b}\wedge S)\wedge(z_{\ge b}\wedge T)=z_{\ge b}\wedge S\wedge T$, modularity gives $\lambda(z_{\ge b}\wedge S)+\lambda(z_{\ge b}\wedge T)\le\lambda(z_{\ge b}\wedge(S\vee T))+\lambda(z_{\ge b}\wedge S\wedge T)$; also $\lambda(S)+\lambda(T)=\lambda(S\vee T)+\lambda(S\wedge T)$. Integrate in $b$.

(2) Let $\nu=\nu_{z,w}$. With $u=\int_0^\infty[u\ge b]\,db-\int_{-\infty}^0[u<b]\,db$, Fubini's theorem ($\int|u|\,d\nu<\infty$) and \eqref{rp:eq:coupling},
\[
 \int u\,[v\ge a]\,d\nu=\int_0^\infty\lambda(z_{\ge b}\wedge w_{\ge a})\,db-\int_{-\infty}^0\bigl(\lambda(w_{\ge a})-\lambda(z_{\ge b}\wedge w_{\ge a})\bigr)\,db=\Upsilon_z(w_{\ge a}),
\]
and $\int u\,d\nu=\Upsilon_z(W)$. With $v=\int_0^\infty[v\ge a]\,da-\int_{-\infty}^0(1-[v\ge a])\,da$ and Fubini's theorem ($\int|uv|\,d\nu<\infty$), Lemma~\ref{rp:lem:metric}(5) gives the assertion.

(3) In the notation of Lemma~\ref{rp:lem:sum} put $g(D)=\Upsilon_z(F(D))$ for upper sets $D\subseteq\Gamma$. By (1) and Lemma~\ref{rp:lem:sum}(1),
\[
 g(\varnothing)=0,\qquad g(D)+g(D')\le g(D\cup D')+g(D\cap D').
\]
For a nondecreasing $u:\Gamma\to\R$ put
\[
 I(u)=\int_\R\bigl(g(\{u\ge a\})-[a\le0]\,g(\Gamma)\bigr)\,da .
\]
If $w$ is a point with $w_{\ge a}=F(\{u\ge a\})$ for all $a$, then $\langle z,w\rangle=I(u)$ by (2). By \eqref{rp:eq:levels} and Lemma~\ref{rp:lem:sum}(3), therefore, $\langle z,x\rangle=I(f_1)$, $\langle z,y\rangle=I(f_2)$ and $\langle z,x+y\rangle=I(f)$. Enumerate $\Gamma=\{p_1,\dots,p_N\}$ with $f(p_1)\le\dots\le f(p_N)$, put $P_k=\{p_k,\dots,p_N\}$, $P_{N+1}=\varnothing$ and $m_{p_k}=g(P_k)-g(P_{k+1})$.

Each $P_k$ is an upper set: if $q>p_l$, then $f(q)>f(p_l)$, so $q=p_{l'}$ with $l'>l$. We claim $g(D)\le m(D):=\sum_{p\in D}m_p$ for every upper set $D$. By downward induction on $k=N+1,N,\dots,1$ we show it for all upper sets $D\subseteq P_k$; $k=1$ gives the claim, as $P_1=\Gamma$. For $k=N+1$, $D=\varnothing$ and $g(\varnothing)=0=m(\varnothing)$.

Let $k\le N$ and $D\subseteq P_k$ an upper set. If $p_k\notin D$, then $D\subseteq P_{k+1}$ and the induction hypothesis applies. If $p_k\in D$, then $D\cup P_{k+1}=P_k$, and $D\cap P_{k+1}$ is an upper set, so
\[
 g(D)\le g(P_k)-g(P_{k+1})+g(D\cap P_{k+1})\le m_{p_k}+m(D\cap P_{k+1})=m(D).
\]
Also $g(\Gamma)=m(\Gamma)$ by telescoping. For nondecreasing $u$ it follows that
\[
 I(u)\le\int_\R\bigl(m(\{u\ge a\})-[a\le0]\,m(\Gamma)\bigr)\,da=\sum_{p\in\Gamma}m_p\,u(p),
\]
the identity because $\int_\R([u(p)\ge a]-[a\le0])\,da=u(p)$. For $u=f$ every level set $\{f\ge a\}$ is one of the $P_k$, on which $g=m$; so $I(f)=\sum_pm_pf(p)$. Hence
\[
 I(f_1)+I(f_2)\le\sum_pm_p(f_1(p)+f_2(p))=I(f).
\]
\end{proof}

\begin{lemma}[Midpoints]\label{rp:lem:midpoint}
For points $x,y$ call $m$ a \emph{midpoint} of $(x,y)$ if
\begin{equation}\label{rp:eq:CN}
 \operatorname{dist}(z,m)^2\le\tfrac12\operatorname{dist}(z,x)^2+\tfrac12\operatorname{dist}(z,y)^2-\tfrac14\operatorname{dist}(x,y)^2\qquad\text{for all }z\in\mathcal P(\mathcal M).
\end{equation}
\begin{enumerate}
\item If $x,y$ are step-finite, then $\frac12\cdot(x+y)$ is a midpoint of $(x,y)$.
\item A pair has at most one midpoint.
\item If $m,m'$ are midpoints of $(x,y)$ and $(x,y')$, then $\operatorname{dist}(m,m')\le\frac12\operatorname{dist}(y,y')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $s=x+y$ and $m=\frac12\cdot s$. By Lemma~\ref{rp:lem:metric}(5) and the scaling in Lemma~\ref{rp:lem:coupling} ($\langle z,\frac12\cdot s\rangle=\frac12\langle z,s\rangle$, $\|\frac12\cdot s\|^2=\frac14\|s\|^2$), $\operatorname{dist}(z,m)^2=\|z\|^2+\frac14\|s\|^2-\langle z,s\rangle$. By Lemmas~\ref{rp:lem:sum}(3) and~\ref{rp:lem:superadd}(3),
\[
\begin{aligned}
 \operatorname{dist}(z,m)^2&\le\|z\|^2+\tfrac14\bigl(\|x\|^2+\|y\|^2+2\langle x,y\rangle\bigr)-\langle z,x\rangle-\langle z,y\rangle\\
 &=\tfrac12\operatorname{dist}(z,x)^2+\tfrac12\operatorname{dist}(z,y)^2-\tfrac14\operatorname{dist}(x,y)^2 .
\end{aligned}
\]

(2) \eqref{rp:eq:CN} with $z=x$ and $z=y$ gives $\operatorname{dist}(x,m)^2,\operatorname{dist}(y,m)^2\le\frac14\operatorname{dist}(x,y)^2$. If $m,m'$ are midpoints, \eqref{rp:eq:CN} for $m$ at $z=m'$ gives
\[
 \operatorname{dist}(m',m)^2\le(\frac18+\frac18-\frac14)\operatorname{dist}(x,y)^2=0.
\]

(3) By \eqref{rp:eq:CN} for $m$ at $z=m'$, then for $m'$ at $z=x$ and $z=y$,
\begin{align*}
 \operatorname{dist}(m,m')^2&\le\tfrac18\operatorname{dist}(x,y')^2+\tfrac12\Bigl(\tfrac12\operatorname{dist}(y,x)^2+\tfrac12\operatorname{dist}(y,y')^2-\tfrac14\operatorname{dist}(x,y')^2\Bigr)-\tfrac14\operatorname{dist}(x,y)^2\\
 &=\tfrac14\operatorname{dist}(y,y')^2.\qedhere
\end{align*}
\end{proof}

\begin{lemma}[Density and completeness]\label{rp:lem:densecomplete}
\begin{enumerate}
\item The step-finite points are dense in $\mathcal P(\mathcal M)$.
\item $\mathcal P(\mathcal M)$ is complete.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $x$ be a point, $k\ge1$, $\delta=1/k$, and $\psi(u)=\min(k,\max(-k,\delta\lfloor u/\delta\rfloor))$. Let $w_{\ge a}=W$ for $a\le-k$, $w_{\ge a}=x_{\ge\delta\lceil a/\delta\rceil}$ for $-k<a\le k$, and $w_{\ge a}=0$ for $a>k$. Then $w$ is a step-finite filtration, and $\{\psi(u)\ge a\}=\{u\ge h(a)\}$ with $h(a)=-\infty$, $\delta\lceil a/\delta\rceil$, $+\infty$ in the three ranges, while $w_{\ge a}=x_{\ge h(a)}$ (with $x_{\ge-\infty}=W$, $x_{\ge\infty}=0$).

Hence
\[
 \lambda(x_{\ge b}\wedge w_{\ge a})=\lambda(x_{\ge\max(b,h(a))})=\operatorname{law}(x)(\{u\ge b,\ \psi(u)\ge a\}),
\]
so by uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{x,w}$ is the image of $\operatorname{law}(x)$ under $u\mapsto(u,\psi(u))$, $w$ is a point, and
\[
 \operatorname{dist}(x,w)^2=\int(u-\psi(u))^2\,d\operatorname{law}(x)\le\delta^2+4\int_{|u|\ge k}u^2\,d\operatorname{law}(x)\longrightarrow0\qquad(k\to\infty).
\]

(2) \emph{Completeness of $\mathfrak L$.} Let $(S_k)$ in $\mathfrak L$ with $\varepsilon_k=\sum_{l\ge k}\mathrm d(S_l,S_{l+1})<\infty$. By Lemma~\ref{lem:symdist}(2),
\[
 \mathrm d(\bigwedge_{k\le l\le M}S_l,\bigwedge_{k\le l<M}S_l)\le\mathrm d(S_M,S_{M-1}),
\]
so $T_k=\bigwedge_{l\ge k}S_l$ satisfies $\mathrm d(S_k,T_k)=\lambda(S_k)-\lambda(T_k)\le\varepsilon_k$.

The $T_k$ increase; for $S=\bigvee_kT_k$, $\mathrm d(T_k,S)=\lambda(S)-\lambda(T_k)\to0$. Hence $\mathrm d(S_k,S)\to0$. Limits preserve inclusion: if $B_k\le A_k$, $A_k\to A$ and $B_k\to B$, then $\mathrm d(B,A\wedge B)\le\mathrm d(B,B_k)+\mathrm d(A_k\wedge B_k,A\wedge B)\le2\mathrm d(B,B_k)+\mathrm d(A_k,A)\to0$, so $B\le A$.

\emph{A limit filtration.} Let $(x_k)$ be a Cauchy sequence of points. It suffices to show that a subsequence converges; so assume $\operatorname{dist}(x_k,x_l)\le2^{-k}$ for $l\ge k$. By Lemma~\ref{rp:lem:metric}(4) and Tonelli's theorem, $\int_\R\sum_k\mathrm d(x_{k,\ge a},x_{k+1,\ge a})\,da\le2$, where $x_{k,\ge a}$ is the step of $x_k$.

Hence for $a$ outside a null set $N$, $x_{k,\ge a}\to s(a)$ in $\mathfrak L$, and $s(a)\ge s(a')$ for $a<a'$ in $D=\R\smallsetminus N$. For $a\in\R$ choose $b_l\in D$ increasing to $a$ and put $y_{\ge a}=\bigwedge_ls(b_l)$; this is the greatest lower bound of $\{s(b):b\in D,\ b<a\}$, so it does not depend on the choice.

Then $y$ is decreasing, and left continuous: for $b\in D$, $b<a$, and $a'\in(b,a)$, $\bigwedge_{a''<a}y_{\ge a''}\le y_{\ge a'}\le s(b)$. For $a\in D$ we have $y_{\ge a'}\le s(a)\le y_{\ge a}$ for $a'>a$; at the (all but countably many) $a$ where $a'\mapsto\lambda(y_{\ge a'})$ is continuous this forces $\lambda(s(a))=\lambda(y_{\ge a})$, hence $s(a)=y_{\ge a}$. So $\mathrm d(x_{k,\ge a},y_{\ge a})\to0$ for almost every $a$.

\emph{$y$ is a point.} Since $u^2\le2(u-v)^2+2v^2$, $\int u^2\,d\operatorname{law}(x_k)\le2\operatorname{dist}(x_k,x_0)^2+2\|x_0\|^2\le B:=2+2\|x_0\|^2$. By the layer cake formula,
\[
 \int_0^\infty a\lambda(x_{k,\ge a})\,da\le B/2,\qquad \int_{-\infty}^0|a|(1-\lambda(x_{k,\ge a}))\,da\le B/2.
\]
As $|\lambda(A)-\lambda(A')|\le\mathrm d(A,A')$, $\lambda(y_{\ge a})=\lim_k\lambda(x_{k,\ge a})$ for almost every $a$, and Fatou's lemma gives
\[
 \int_0^\infty a\lambda(y_{\ge a})\,da\le\liminf_k\int_0^\infty a\lambda(x_{k,\ge a})\,da\le\tfrac B2,\qquad \int_{-\infty}^0|a|\bigl(1-\lambda(y_{\ge a})\bigr)\,da\le\tfrac B2 .
\]
In particular $\lambda(y_{\ge a})\to0$ as $a\to\infty$ and $\to1$ as $a\to-\infty$, so $\bigwedge_ay_{\ge a}=0$ and $\bigvee_ay_{\ge a}=W$ by strict monotonicity and Lemma~\ref{c0:lem:lambda}(6). Thus $y$ is a point.

\emph{Convergence.} By \eqref{eq:relrules}, $|\operatorname{rel}(A,B)-\operatorname{rel}(A,B')|\le\mathrm d(B,B')$ and $|\operatorname{rel}(B,A)-\operatorname{rel}(B',A)|\le\mathrm d(B,B')$, so for points $x,v,w$
\[
 |E_{x,v}(r)-E_{x,w}(r)|\le2\int_\R\mathrm d(v_{\ge a},w_{\ge a})\,da .
\]
By Fatou's lemma and Lemma~\ref{rp:lem:metric}(4),
\[
 \int_\R\mathrm d(x_{l,\ge a},y_{\ge a})\,da\le\liminf_j\operatorname{dist}(x_l,x_j)\le2^{-l}.
\]
Hence $E_{x_k,x_l}(r)\to E_{x_k,y}(r)$ as $l\to\infty$, for every $r$, and Fatou's lemma with Lemma~\ref{rp:lem:metric}(2) gives
\[
 \operatorname{dist}(x_k,y)^2\le\liminf_l\operatorname{dist}(x_k,x_l)^2\le4^{-k}.
\]
\end{proof}

\begin{definition}\label{rp:def:boxplus}
For points $x,y$ let $m(x,y)$ be the midpoint of $(x,y)$, which exists and is unique by Proposition~\ref{rp:prop:points}(1) below, and put $x\boxplus y=2\cdot m(x,y)$.
\end{definition}

\begin{proposition}\label{rp:prop:points}
Let $\mathcal M$ be a filtered space over a field.
\begin{enumerate}
\item Every pair of points has a unique midpoint. For step-finite $x,y$, $x\boxplus y=x+y$.
\item For points $y,y',u,u'$, $x,x'\in\R$, $r>0$, $\vartheta>0$, and $g=\phi_*$ for a lattice automorphism $\phi$ of $\mathfrak L$ with $\lambda\circ\phi=\lambda$, the properties ($\Phi$1)--($\Phi$5) below hold.
\end{enumerate}
\begin{enumerate}
\item[($\Phi$1)] $(\vartheta\cdot y)_{\ge x}=y_{\ge x/\vartheta}$ and $\operatorname{dist}(\vartheta\cdot y,\vartheta\cdot y')=\vartheta\operatorname{dist}(y,y')$;
\item[($\Phi$2)] $\operatorname{dist}(y\boxplus y',u\boxplus u')\le\operatorname{dist}(y,u)+\operatorname{dist}(y',u')$;
\item[($\Phi$3)] $r^2\operatorname{rel}\bigl(y_{\ge x},y'_{\ge x-r}\bigr)\le\operatorname{dist}(y,y')^2$;
\item[($\Phi$4)] $\lambda(y_{\ge x})=\operatorname{law}(y)\bigl([x,\infty)\bigr)$;
\item[($\Phi$5)] $g$ is an isometry, $\lambda(gT)=\lambda(T)$ for $T\in\mathfrak L$, and $(g\cdot y)_{\ge x}=g\,(y_{\ge x})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Uniqueness is Lemma~\ref{rp:lem:midpoint}(2). Let $x,y$ be points, and choose step-finite $x_k\to x$, $y_k\to y$ (Lemma~\ref{rp:lem:densecomplete}(1)). By Lemma~\ref{rp:lem:midpoint}(1), $m_k=\frac12\cdot(x_k+y_k)$ is the midpoint of $(x_k,y_k)$, and by Lemma~\ref{rp:lem:midpoint}(3), applied to $(x_k,y_k),(x_k,y_l)$ and to $(y_l,x_k),(y_l,x_l)$,
\[
 \operatorname{dist}(m_k,m_l)\le\tfrac12\operatorname{dist}(y_k,y_l)+\tfrac12\operatorname{dist}(x_k,x_l).
\]
By Lemma~\ref{rp:lem:densecomplete}(2), $m_k\to m$, and \eqref{rp:eq:CN} for $(x_k,y_k,m_k)$ passes to the limit. For step-finite $x,y$, $m(x,y)=\frac12\cdot(x+y)$ by Lemma~\ref{rp:lem:midpoint}(1),(2), so $x\boxplus y=x+y$ by Lemma~\ref{rp:lem:coupling} (scaling: $2\cdot(\frac12\cdot s)=s$ for every point $s$).

(2) ($\Phi$1) is Definition~\ref{rp:def:points}(3) and the scaling in Lemma~\ref{rp:lem:coupling}; the distance identity holds also for $\vartheta=0$, where both sides vanish ($0\cdot y=0$). ($\Phi$2): by Lemma~\ref{rp:lem:midpoint}(3), applied twice as in (1), and ($\Phi$1),
\[
 \operatorname{dist}(y\boxplus y',u\boxplus u')=2\operatorname{dist}(m(y,y'),m(u,u'))\le\operatorname{dist}(y,u)+\operatorname{dist}(y',u').
\]
($\Phi$3): by Lemma~\ref{rp:lem:metric}(1) and Chebyshev's inequality,
\[
 r^2\operatorname{rel}(y_{\ge x},y'_{\ge x-r})=r^2\nu_{y,y'}(\{u\ge x,\ v<x-r\})\le r^2\nu_{y,y'}(\{u-v>r\})\le\int(u-v)^2\,d\nu_{y,y'} .
\]
($\Phi$4) is Definition~\ref{rp:def:points}(2). ($\Phi$5): $(g\cdot y)_{\ge x}=\phi(y_{\ge x})$ by definition, $\lambda(\phi T)=\lambda(T)$ by hypothesis, $g\cdot y$ is a point by Lemma~\ref{rp:lem:monotone}, and $g$ is an isometry by the last assertion of Lemma~\ref{rp:lem:coupling}.
\end{proof}

The spaces $\mathfrak F$ and $\mathfrak F_P$ below are spaces of points: $\mathfrak F$ is $\mathcal P$ of the filtered space $\mathcal M_F$ over $F$ of Definition~\ref{c0:def:char0data} (Lemma~\ref{c0:lem:nfmodel}(1)), and $\mathfrak F_P$ is $\mathcal P$ of the filtered space over $\overline\F_P$ underlying the realization (the convention after Definition~\ref{c0:def:filtered}).

The group $\mathcal G$ acts on $\mathfrak L$ by lattice automorphisms $h$ with $\lambda\circ h=\lambda$ by (G) of Proposition~\ref{bt:inp:building}, and on $\mathfrak L_P$ by automorphisms preserving normalized length ((RQ) of Proposition~\ref{c0:prop:model}; the action is fixed in \S\ref{rp:sss:axioms}); on points it acts by $g\cdot y=h_*y$.

So Proposition~\ref{rp:prop:points} applies to both, and the maps $\Phi,\Psi$ of (R6) and the action of $\mathcal G$ are isometries. Throughout, $\operatorname{dist}$, $\|\cdot\|$, $\langle\cdot,\cdot\rangle$, $\boxplus$ and the scalar multiplication on $\mathfrak F$ and $\mathfrak F_P$ are those of this subsection, and all statements that refer to them (in particular (Cls), (Rep), (Q2)--(Q6), (R1)--(R7)) are read with these definitions.

\subsection{Setting, reduction maps and realization functors}\label{rp:sss:setting}
We fix the data, prove the properties of the reduction maps (Proposition~\ref{rp:inp:model}) and state the realization functors (Proposition~\ref{rp:prop:realization}), proved in \S\S\ref{rp:sss:axioms}--\ref{rp:sss:core} using the realization propositions (Definition~\ref{rp:def:inputs}).

Throughout, the data are those of \S\ref{sssec:engproof}: $n\le m$, $\mathcal T$, $\mathfrak s$, $F$, $J\ge Q_m\delta_F(E_n)$, $Q=100m^3$, $\mu=J^6$, the parameters $t,\pi,\lambda,\sigma$ of Lemma~\ref{ea:lem:params} and the set $\mathcal S$ of Proposition~\ref{inp:engparams}, the prime $q$ and the exponents $\epsilon_l$ of Proposition~\ref{inp:engq}, the integer $\rho_*$, the real $D_0$, the family $Z^0$, the matrix $w^0$ and the elements $g(c)$ of (iii)--(v) before Proposition~\ref{inp:qchar0}. We put $\kappa=\sigma^2$ and $\eta_i=\lambda/Q^i$. Recall
\begin{equation}\label{rp:eq:params}
 Q\ge100,\qquad Q^{60}\le\lambda,\qquad \tfrac{57}{100}\lambda\le\sigma,\qquad D_0\ge J\ge Q^{100},\qquad \pi>0 .
\end{equation}
For $(P,\tau)\in\mathcal S$ write $K=\overline{\F}_P$, $\W=\W(K)$, and $\tau:\OO_F\to\W$ for the ring homomorphism. For a matrix $w$ over $\OO_F$, $\tau(w)$ is the matrix of the images. The \emph{covectors} are the pairs $\alpha=(\beta,\varepsilon)$ of \S\ref{sssec:engine}; $\mathcal A$ is the set of pairs $(\alpha,I)$, $I\in\mathcal C$, as in Lemma~\ref{inp:coordsizes}, so that $Z^0$ is indexed by $\mathcal A$ and $w^0\in\OO_F^{\text{covectors}\times\mathcal A}$. For a weight vector $a\ge0$ on (covectors)$\times\{0,\dots,n-1\}$ and $l\ge0$ put $a_\alpha^{\ge l}=\sum_{l\le j<n}a_{\alpha,j}$.

\emph{Spaces of filtrations.} Let $\mathfrak F$ be the space of points of the characteristic zero construction ((i) before Proposition~\ref{inp:qchar0}) and, for $(P,\tau)\in\mathcal S$, let $\mathfrak F_P$ be the space of points in which the realization functor at $P$ takes its values, with lattice of subspaces $\mathfrak L_P$ and normalized dimension $\lambda$ (we use the same letter).

As explained at the end of \S\ref{rp:sss:points}, both are spaces of points of filtered spaces, with the steps $y_{\ge x}$, the scalar multiplication, the sum $\boxplus$ of Definition~\ref{rp:def:boxplus}, the action of $\mathcal G$ and the laws $\operatorname{law}(y)$; they satisfy ($\Phi$1)--($\Phi$5) of Proposition~\ref{rp:prop:points}.

On $\mathfrak L$ and $\mathfrak L_P$ we use $\operatorname{rel}$ and $\mathrm d$ of \S\ref{sssec:engproof}. A point $y$ is \emph{normal of variance $v>0$} if $\operatorname{law}(y)$ is the centred Gaussian measure of variance $v$.

\begin{proposition}[Reduction maps]\label{rp:inp:model}
Assume (E0) of Proposition~\ref{inp:engchar0}. For every prime $P$ and every ring homomorphism $\tau:\OO_F\to\W(\overline\F_P)$ the map $\mathfrak L\to\mathfrak L_P=\overline{\mathcal D}_P(\{1\})$, $A\mapsto A_P:=\operatorname{red}_\tau(A)$, is monotone, and for $A\in\mathfrak L$ and $g\in\mathcal G$, with the action of $\mathcal G$ on $\mathfrak L$ of (G) in Proposition~\ref{bt:inp:building}:
\begin{enumerate}
\item[(M1)] $\lambda(A_P)=\lambda(A)$, i.e.\ \eqref{eq:reddim};
\item[(M0)] $(gA)_P=g(A_P)$.
\end{enumerate}
For $y\in\mathfrak F$, the reduction $y_P$ at $(P,\tau)$ is the point of $\mathcal P(\overline{\mathcal M}_P)$ with the steps
\begin{enumerate}
\item[(M2)] $(y_P)_{\ge x}=(y_{\ge x})_P$ $(x\in\R)$.
\end{enumerate}
For $(P,\tau)\in\mathcal S$ these are the reductions of Definition~\ref{c0:def:char0data}, with values in $\mathfrak L_P$ and $\mathfrak F_P$.
\end{proposition}

\begin{proof}
For $(P,\tau)\in\mathcal S$, $A_P=\operatorname{red}_\tau(A)$ is the reduction of Definition~\ref{c0:def:char0data} by Proposition~\ref{c0:prop:model}(2), and $\mathfrak F_P=\mathcal P(\mathfrak W_P)$ with $\mathfrak W_P=\overline{\mathcal M}_P$ (the notation fixed in \S\ref{rp:sss:axioms}).

For every $\tau$, $\operatorname{red}_\tau$ is monotone by Lemma~\ref{c0:lem:nfmodel}(4); (M1) and (M0), with $g$ acting on $\mathfrak L_P$ by $g_{P,\{1\}}$ (Proposition~\ref{c0:prop:model}(RQ)), are Lemma~\ref{c0:lem:reddim}.
\end{proof}

By Lemma~\ref{rp:lem:monotone}, $y_P$ is a point of $\mathcal P(\overline{\mathcal M}_P)$ ($=\mathfrak F_P$ for $(P,\tau)\in\mathcal S$) with $\operatorname{law}(y_P)=\operatorname{law}(y)$, and for $y,y'\in\mathfrak F$, $\vartheta\ge0$, $g\in\mathcal G$:
\begin{enumerate}
\item[(M3)] $\operatorname{dist}(y_P,y'_P)\le\operatorname{dist}(y,y')$, $(\vartheta\cdot y)_P=\vartheta\cdot y_P$ and $(g\cdot y)_P=g\cdot y_P$;
\end{enumerate}
the last identity follows from (M0) and (M2), as $\mathcal G$ acts on steps.

\begin{proposition}[Realization functors]\label{rp:prop:realization}
For every $(P,\tau)\in\mathcal S$ there is a filtration functor $\xi_P$ with values in $\mathfrak F_P$, together with auxiliary data $\zeta_P$, satisfying (R1)--(R7) of \S\ref{sssec:engine} at the parameter $\kappa=\sigma^2$, with $p=P$, with the constants $\kappa_1=\kappa_1(\gamma_{\rm int})$, $l_1=\lambda$ in (R1) and $l=\lambda$ in (R3), and with Frobenius block data in (R1) and (R7) whose blocks satisfy (B) of (R7) with $\kappa=\sigma^2$.
\end{proposition}

The realization propositions (Definition~\ref{rp:def:inputs}), Proposition~\ref{rp:inp:realization} and the weight function $\gamma_{\rm int}$ are stated in \S\ref{rp:sss:axioms}, and Proposition~\ref{rp:prop:realization} is proved there. Below, $\xi_P$ and $\zeta_P$ denote the functors of Proposition~\ref{rp:prop:realization}.

For $(P,\tau)\in\mathcal S$ and a $\pi$-close $\mathcal Z$ modulo $P^n$, the realization $\mathcal R(P,\mathcal Z)$ of Lemma~\ref{inp:engtransfer} is $(\mathcal Z,w_P,\xi_P)$ with $w_P=\tau(w^0)$; its nondegeneracy is Lemma~\ref{rp:lem:frames}(4).

\emph{Realized filtrations.} Let $A$ be a finite set and $Z=(Z_a)_{a\in A}$ a family of random integers on $\Omega$, each depending on a finite set. A \emph{reduction of $Z$ modulo $P^n$ with closeness $p\ge0$} is a jointly uniform family $E=(E_a)_{a\in A}$ of random variables with values in $\Z/P^n\Z$ with
\[
 \Pr\bigl(\exists a:\ E_a\ne Z_a\bmod P^n\bigr)\le p .
\]
For $Z^0$ this is (vii) before Proposition~\ref{inp:qchar0}; a $\pi$-close $\mathcal Z$ is a reduction of $Z^0$ with closeness $90\pi$.

\begin{definition}\label{rp:def:real}
Let $Z$ be indexed by $A$ as above, $\Sigma$ a finite set of covectors, $w\in\OO_F^{\Sigma\times A}$, $a\ge0$ a weight vector on $\Sigma\times\{0,\dots,n-1\}$, $y\in\mathfrak F$ and $e,p\ge0$.
\begin{enumerate}
\item For $(P,\tau)\in\mathcal S$, $y$ is \emph{realized at $(P,\tau)$ by $(Z,w,a)$ with error $e$ and closeness $p$} if $\tau(w)$ is nondegenerate and
\[
 \operatorname{dist}\bigl(y_P,\ \xi_P(E,\tau(w),a)\bigr)\le e\qquad\text{for every reduction $E$ of $Z$ modulo $P^n$ with closeness $p$.}
\]
\item For $c\in\N$, $y$ is \emph{of class $c$} if it is $(c\rho_*,cD_0)$-bounded in the sense of (viii) before Proposition~\ref{inp:qchar0}.
\item For $i,c\in\N$ we write $\operatorname{Rz}(Z,w,a;\,y,e,i,c)$ if $y$ is of class $c$ and the following holds on $\mathcal S$ outside $c\mu$: $y$ is realized at $(P,\tau)$ by $(Z,w,a)$ with error $e$ and closeness $i\pi$.
\end{enumerate}
\end{definition}

The classes obey a calculus, and the atoms of the length datum come from realized filtrations. Both are properties of the characteristic zero datum; they are the items (Cls) and (Rep) of Proposition~\ref{inp:engchar0}:
\begin{enumerate}
\item[(Cls)] For $y,y'\in\mathfrak F$, $c,c',N\in\N$, $g\in\mathcal G$ and $l\in\Z$:
 \begin{enumerate}
 \item[(Cl1)] if $y$ is of class $c$, then $g\cdot y$ is of class $c$, and $N\cdot y$ is of class $Nc$;
 \item[(Cl2)] if $y,y'$ are of classes $c,c'$ and $c+c'\le Q^{60}$, then $y\boxplus y'$ is of class $c+c'+1$;
 \item[(Cl3)] if $y$ is of class $c$, then $y_{\ge l}\in\mathfrak L^{\rm st}$ and $-\deg y_{\ge l}\le cD_0$;
 \item[(Cl4)] if $y,y'$ are of classes at most $Q^{200}$, then $\operatorname{dist}\bigl((y\boxplus y')_P,\ y_P\boxplus y'_P\bigr)\le1$ holds on $\mathcal S$ outside $\mu$.
 \end{enumerate}
\item[(Rep)] There are filtrations $x(s,t)\in\mathfrak F$ for $s,t:\{\beta\}\to[0,\infty)$, and integers $l(s,t,b)$ for $b\in\R$, such that:
 \begin{enumerate}
 \item[(Rep1)] $b\sigma\le l(s,t,b)\le b\sigma+2\eta_4$;
 \item[(Rep2)] for every lifted atom $\mathsf a=\langle(v,\epsilon),s,t,b\rangle$ (\S\ref{ec:sss:lift}), $[\mathsf a]=g(c_v)\,x(s,t)_{\ge l(s,t,b)}$, with $c_v$ the coordinates of Lemma~\ref{lem:engnum} ($c_o=0$);
 \item[(Rep3)] if $s,t\le1$, then $\operatorname{Rz}\bigl(Z^0,w^0,\varpi(s,t);\ x(s,t),\eta_{60},100,1\bigr)$.
 \end{enumerate}
\end{enumerate}
Class is monotone, since $(R,D)$-boundedness is monotone in $(R,D)$: a filtration of class $c$ is of class $c'$ for $c\le c'$. Property (Rep3) is the generic representation of the characteristic zero filtrations at the primes of $\mathcal S$: the filtration $x(s,t)$ is close to the realized point at all reductions of $Z^0$, at all pairs outside an exceptional set.

\subsection{Matrices, transport and shears}\label{rp:sss:matrices}
We collect the matrix identities used to transport the filtrations in \S\ref{rp:sss:calculus}.

\begin{definition}\label{rp:def:transport}
Let $A,A'$ be finite sets and $\phi:\Z^{A'}\to\Z^A$ an additive surjective map. For a family $Z'$ indexed by $A'$ put $\phi(Z')(\omega)=\phi(Z'(\omega))$. For a ring $R$, a matrix $w'\in R^{\Sigma\times A'}$ is the \emph{transport} of $w\in R^{\Sigma\times A}$ by $\phi$ if
\[
 \sum_{a'\in A'}w'_{\alpha,a'}v_{a'}=\sum_{a\in A}w_{\alpha,a}\,\phi(v)_a\qquad(\alpha\in\Sigma,\ v\in\Z^{A'}).
\]
\end{definition}

Since $\phi$ is additive, $\phi(v)=Lv$ for the integer matrix $L\in\Z^{A\times A'}$ with columns $\phi(e_{a'})$, and $w'$ is the transport of $w$ by $\phi$ if and only if $w'=wL$.

For maps $\operatorname{top},\operatorname{bot}:B\to\Sigma$, call the pair \emph{separated} if $\operatorname{top}$ is injective and $\operatorname{top}(\beta)\ne\operatorname{bot}(\beta')$ for all $\beta,\beta'\in B$. For $c\in R^B$ and $M\in R^{\Sigma\times A}$ let $T_cM$ be the matrix with covectors
\[
 (T_cM)_\alpha=M_\alpha+\sum_{\beta:\operatorname{top}\beta=\alpha}c_\beta M_{\operatorname{bot}\beta}\qquad(\alpha\in\Sigma).
\]

\begin{lemma}\label{rp:lem:nondeg}
Let $(\operatorname{top},\operatorname{bot})$ be separated, $c\in\W^B$ and $M\in\W^{\Sigma\times A}$.
\begin{enumerate}
\item $T_cM$ is nondegenerate if and only if $M$ is.
\item Let $\beta_1,\dots,\beta_k$ be an enumeration of $B$, $M^{(0)}=M$ and $M^{(i)}=M^{(i-1)}+c_{\beta_i}e_{\operatorname{top}\beta_i}M^{(i-1)}_{\operatorname{bot}\beta_i}$. Then $M^{(k)}=T_cM$, and $M^{(i)}_{\operatorname{bot}\beta}=M_{\operatorname{bot}\beta}$ for all $i$ and $\beta$.
\item Let $\phi:\Z^{A'}\to\Z^A$ be additive and surjective and $M'$ the transport of $M$ by $\phi$. If $M$ is nondegenerate, so is $M'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\bar M=((M_{\alpha,a})_0)\in K^{\Sigma\times A}$. Since $u\mapsto u_0$ is a ring homomorphism $\W\to K$,
\[
 \overline{T_cM}=U\bar M,\qquad U=1+N,\qquad N=\sum_{\beta\in B}(c_\beta)_0\,E_{\operatorname{top}\beta,\operatorname{bot}\beta},
\]
with $E_{\alpha,\gamma}$ the matrix units. Since $E_{\alpha,\gamma}E_{\alpha',\gamma'}=[\gamma=\alpha']E_{\alpha,\gamma'}$ and $\operatorname{bot}\beta\ne\operatorname{top}\beta'$, $N^2=0$, so $U^{-1}=1-N$. Hence the covectors of $\overline{T_cM}$ are linearly independent if and only if those of $\bar M$ are. This is (1).

(2) No covector $\operatorname{bot}\beta$ is of the form $\operatorname{top}\beta'$, so no step changes a covector $\operatorname{bot}\beta$. The step $i$ changes only the covector $\operatorname{top}\beta_i$, by $c_{\beta_i}M_{\operatorname{bot}\beta_i}$, and $\operatorname{top}$ is injective; so after $k$ steps the covector $\alpha=\operatorname{top}\beta$ is $M_\alpha+c_\beta M_{\operatorname{bot}\beta}$, and the covectors outside $\operatorname{top}(B)$ are unchanged.

(3) $M'=ML$ with $L$ as after Definition~\ref{rp:def:transport}, and $\overline{M'}=\bar M\bar L$ with $\bar L$ the image of $L$ in $\F_P^{A\times A'}\subset K^{A\times A'}$. Since $\phi$ is surjective, $\bar L:K^{A'}\to K^A$ is surjective. If $x^{\rm T}\bar M\bar L=0$, then the covector $x^{\rm T}\bar M$ vanishes on $\bar LK^{A'}=K^A$, so $x^{\rm T}\bar M=0$ and $x=0$.
\end{proof}

\begin{lemma}\label{rp:lem:Rshear}
Let $(P,\tau)\in\mathcal S$, $E$ jointly uniform, $M$ nondegenerate, $(\operatorname{top},\operatorname{bot})$ separated, $c\in\W^B$, and $a$ a weight vector such that for every $\beta\in B$
\begin{equation}\label{rp:eq:tails}
 c_\beta=0\qquad\text{or}\qquad a_{\operatorname{top}\beta}^{\ge l}\le a_{\operatorname{bot}\beta}^{\ge l}\quad(0\le l<n).
\end{equation}
Then $\xi_P(E,T_cM,a)=\xi_P(E,M,a)$.
\end{lemma}

\begin{proof}
Enumerate the $\beta\in B$ with $c_\beta\ne0$ as $\beta_1,\dots,\beta_k$; then $T_cM=M^{(k)}$ in the notation of Lemma~\ref{rp:lem:nondeg}(2). Each $M^{(i)}$ is $T_{c'}M$ for $c'=c\cdot1_{\{\beta_1,\dots,\beta_i\}}$, hence nondegenerate by Lemma~\ref{rp:lem:nondeg}(1). For $1\le i\le k$, with $\alpha=\operatorname{top}\beta_i\ne\gamma=\operatorname{bot}\beta_i$,
\[
 M^{(i)}=M^{(i-1)}+c_{\beta_i}\,e_\alpha M^{(i-1)}_\gamma,\qquad a_\alpha^{\ge l}\le a_\gamma^{\ge l}\quad(0\le l<n),
\]
so the shear invariance of (R2) with $p^0\chi=c_{\beta_i}$ gives $\xi_P(E,M^{(i)},a)=\xi_P(E,M^{(i-1)},a)$. Induct on $i$.
\end{proof}

\begin{lemma}\label{rp:lem:unif}
Let $(P,\tau)\in\mathcal S$ (the statement and the proof use only the modulus $P^n$, so the lemma holds for every prime $P$ in place of $(P,\tau)\in\mathcal S$).
\begin{enumerate}
\item If $E'$ is a jointly uniform family indexed by $A'$ and $\phi:\Z^{A'}\to\Z^A$ is additive and surjective, then $\phi(E')$, computed modulo $P^n$, is jointly uniform.
\item If $E$ is jointly uniform and $g\in\mathcal G$, then $g\cdot E=E\circ g^{-1}$ is jointly uniform, and $\Pr(g\cdot Y\ne g\cdot Y')=\Pr(Y\ne Y')$ for all random variables $Y,Y'$.
\item Let $\phi,\psi:\Z^A\to\Z^A$ be additive with $\psi\circ\phi=\mathrm{id}$, $Z$ indexed by $A$, $g\in\mathcal G$ and $\Pr(g\cdot Z\ne\phi(Z))\le p$. Then $\Pr(g^{-1}\cdot Z\ne\psi(Z))\le p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\phi$ induces a group homomorphism $\bar\phi:(\Z/P^n\Z)^{A'}\to(\Z/P^n\Z)^A$, surjective since $\phi$ is. The image of the uniform measure under a surjective homomorphism of finite groups is uniform, as all fibres are cosets of $\ker\bar\phi$. The family $\phi(E')$ depends on the finite set on which $E'$ depends.

(2) $g$ is measure preserving and determined by finitely many factors, so $E\circ g^{-1}$ has the law of $E$ and depends on a finite set; and $\{g\cdot Y\ne g\cdot Y'\}=g(\{Y\ne Y'\})$.

(3) Let $G=\{\omega:Z(g^{-1}\omega)=\phi(Z(\omega))\}$, so $\Pr(\Omega\smallsetminus G)\le p$. For $\omega\in G$, applying $\psi$ gives $\psi(Z(g^{-1}\omega))=Z(\omega)$; with $\omega'=g^{-1}\omega$ this reads $\psi(Z(\omega'))=Z(g\omega')=(g^{-1}\cdot Z)(\omega')$. Hence $\{g^{-1}\cdot Z\ne\psi(Z)\}\subseteq g^{-1}(\Omega\smallsetminus G)$, which has probability at most $p$.
\end{proof}

\subsection{The calculus of realized filtrations}\label{rp:sss:calculus}
We derive the rules for realized filtrations, first at one pair $(P,\tau)$ from (R2), then for the relation $\operatorname{Rz}$. In \S\S\ref{rp:sss:calculus}--\ref{rp:sss:round}, the reductions are those of Proposition~\ref{rp:inp:model}, $\xi_P$ has the properties (R1)--(R7) of Proposition~\ref{rp:prop:realization} (with the transvection jets of Proposition~\ref{rp:inp:realization}), and (G) is that of Proposition~\ref{bt:inp:building}; these propositions hold under (E0) of Proposition~\ref{inp:engchar0}, which holds (the paragraph after Proposition~\ref{inp:engchar0}), and are proved without the results of \S\S\ref{rp:sss:calculus}--\ref{rp:sss:round}.

\begin{lemma}\label{rp:lem:calcP}
Let $(P,\tau)\in\mathcal S$. Let $Z,w,a,y,e,p$ be as in Definition~\ref{rp:def:real}, and assume that $y$ is realized at $(P,\tau)$ by $(Z,w,a)$ with error $e$ and closeness $p$.
\begin{enumerate}
\item (\emph{mono}) If $y'\in\mathfrak F$, $\operatorname{dist}(y',y)+e\le e'$ and $0\le p'\le p$, then $y'$ is realized by $(Z,w,a)$ with error $e'$ and closeness $p'$.
\item (\emph{smul}) For $\vartheta\ge0$, $\vartheta\cdot y$ is realized by $(Z,w,\vartheta a)$ with error $\vartheta e$ and closeness $p$.
\item (\emph{box}) If $y'$ is realized by $(Z,w,b)$ with error $e'$ and closeness $p$, and $\operatorname{dist}((y\boxplus y')_P,y_P\boxplus y'_P)\le\theta$, then $y\boxplus y'$ is realized by $(Z,w,a+b)$ with error $e+e'+\theta$ and closeness $p$.
\item (\emph{carry}) Let $Z'$ be indexed by $A'$, $\phi:\Z^{A'}\to\Z^A$ additive and surjective, $w'$ the transport of $w$ by $\phi$, $g\in\mathcal G$ and $p'\ge0$ with $\Pr(g\cdot Z\ne\phi(Z'))\le p'$. Then $g\cdot y$ is realized by $(Z',w',a)$ with error $e$ and closeness $p-p'$ (this is used only for $p'\le p$).
\item (\emph{shear}) Let $(\operatorname{top},\operatorname{bot})$ be separated and $c\in\OO_F^B$ such that \eqref{rp:eq:tails} holds with $\tau(c_\beta)$ in place of $c_\beta$. Then, for all $e,p\ge0$, $y$ is realized by $(Z,T_cw,a)$ with error $e$ and closeness $p$ if and only if it is realized by $(Z,w,a)$ with error $e$ and closeness $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use (R1)--(R7) for the functor $\xi_P$ of Proposition~\ref{rp:prop:realization} (with the transvection jets of Proposition~\ref{rp:inp:realization}) and (M1)--(M3) of Proposition~\ref{rp:inp:model}. Write $M=\tau(w)$; it is nondegenerate. Let $E$ be a reduction of $Z$ with closeness $p$, so $\operatorname{dist}(y_P,\xi_P(E,M,a))\le e$.

(1) A reduction with closeness $p'$ has closeness $p$. By (M3) and the triangle inequality,
\[
 \operatorname{dist}(y'_P,\xi_P(E,M,a))\le\operatorname{dist}(y',y)+e\le e'.
\]

(2) By (M3), (R2) and ($\Phi$1),
\[
 \operatorname{dist}\bigl((\vartheta\cdot y)_P,\xi_P(E,M,\vartheta a)\bigr)=\operatorname{dist}\bigl(\vartheta\cdot y_P,\vartheta\cdot\xi_P(E,M,a)\bigr)=\vartheta\operatorname{dist}\bigl(y_P,\xi_P(E,M,a)\bigr)\le\vartheta e
\]
for $\vartheta>0$; for $\vartheta=0$ both points are $0\cdot(\ )$, the origin.

(3) By (R2), $\xi_P(E,M,a+b)=u\boxplus u'$ with $u=\xi_P(E,M,a)$, $u'=\xi_P(E,M,b)$. By the triangle inequality and ($\Phi$2),
\[
 \operatorname{dist}\bigl((y\boxplus y')_P,u\boxplus u'\bigr)\le\theta+\operatorname{dist}(y_P\boxplus y'_P,u\boxplus u')\le\theta+e+e' .
\]

(4) Let $L$ be the integer matrix of $\phi$; then $\tau(w')=ML$, nondegenerate by Lemma~\ref{rp:lem:nondeg}(3). Let $E'$ be a reduction of $Z'$ with closeness $p-p'$, and put $E=g^{-1}\cdot\phi(E')$, i.e.\ $g\cdot E=\phi(E')=LE'$ modulo $P^n$. By Lemma~\ref{rp:lem:unif}(1),(2), $E$ is jointly uniform. By Lemma~\ref{rp:lem:unif}(2), and since $\phi(E')\ne\phi(Z')\bmod P^n$ implies $E'\ne Z'\bmod P^n$,
\[
 \Pr(E\ne Z)=\Pr\bigl(\phi(E')\ne g\cdot Z\bigr)\le\Pr\bigl(\phi(E')\ne\phi(Z')\bigr)+\Pr\bigl(\phi(Z')\ne g\cdot Z\bigr)\le(p-p')+p'=p,
\]
all inequalities of random variables taken modulo $P^n$. So $E$ is a reduction of $Z$ with closeness $p$, and $\operatorname{dist}(y_P,\xi_P(E,M,a))\le e$. By (R2) (equivariance, then the pull identity, applicable as $E'$ and $LE'$ are jointly uniform),
\[
 g\cdot\xi_P(E,M,a)=\xi_P(g\cdot E,M,a)=\xi_P(LE',M,a)=\xi_P(E',ML,a)=\xi_P(E',\tau(w'),a).
\]
By (M3) and ($\Phi$5), $\operatorname{dist}((g\cdot y)_P,\xi_P(E',\tau(w'),a))=\operatorname{dist}(g\cdot y_P,g\cdot\xi_P(E,M,a))\le e$.

(5) $\tau(T_cw)=T_{\tau(c)}M$. By Lemma~\ref{rp:lem:nondeg}(1), $T_{\tau(c)}M$ is nondegenerate if and only if $M$ is, and then $\xi_P(E,T_{\tau(c)}M,a)=\xi_P(E,M,a)$ for every jointly uniform $E$ by Lemma~\ref{rp:lem:Rshear}. Hence the two conditions coincide.
\end{proof}

\begin{lemma}[Calculus]\label{rp:lem:calc}
Assume (Cls) of Proposition~\ref{inp:engchar0}. Let $Z$ be indexed by $A$, $w\in\OO_F^{\Sigma\times A}$, and let $a,b$ be weight vectors, $y,y'\in\mathfrak F$, $e,e'\ge0$, $i,i',c,c'\in\N$.
\begin{enumerate}
\item (\emph{mono}) If $\operatorname{Rz}(Z,w,a;y,e,i,c)$, $e\le e'$, $i'\le i$ and $c\le c'$, then $\operatorname{Rz}(Z,w,a;y,e',i',c')$.
\item (\emph{carry}) Let $Z',\phi,w',g$ be as in Lemma~\ref{rp:lem:calcP}(4) with $\Pr(g\cdot Z\ne\phi(Z'))\le i'\pi$. If $\operatorname{Rz}(Z,w,a;y,e,i+i',c)$, then $\operatorname{Rz}(Z',w',a;g\cdot y,e,i,c)$.
\item (\emph{back}) Let $\phi,\psi:\Z^A\to\Z^A$ be additive with $\psi\circ\phi=\mathrm{id}$, $w'$ the transport of $w$ by $\psi$, $g\in\mathcal G$ with $\Pr(g\cdot Z\ne\phi(Z))\le\pi$. If $\operatorname{Rz}(Z,w,a;y,e,i+1,c)$, then $\operatorname{Rz}(Z,w',a;g^{-1}\cdot y,e,i,c)$.
\item (\emph{box}) If $\operatorname{Rz}(Z,w,a;y,e,i,c)$, $\operatorname{Rz}(Z,w,b;y',e',i,c')$ and $c+c'\le Q^{60}$, then $\operatorname{Rz}(Z,w,a+b;y\boxplus y',e+e'+1,i,c+c'+1)$.
\item (\emph{smul}) If $\operatorname{Rz}(Z,w,a;y,e,i,c)$ and $N\in\N$, then $\operatorname{Rz}(Z,w,Na;N\cdot y,Ne,i,(N+1)c)$.
\item (\emph{shear}) For $(\operatorname{top},\operatorname{bot})$ separated and $c''\in\OO_F^B$ with $c''_\beta=0$ or $a^{\ge l}_{\operatorname{top}\beta}\le a^{\ge l}_{\operatorname{bot}\beta}$ $(0\le l<n)$ for each $\beta$: $\operatorname{Rz}(Z,T_{c''}w,a;y,e,i,c)$ if and only if $\operatorname{Rz}(Z,w,a;y,e,i,c)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In each case the class assertion and the exceptional sets are treated first; the assertion at a pair outside the exceptional set is the corresponding part of Lemma~\ref{rp:lem:calcP}. All unions of exceptional sets are bounded by Lemma~\ref{lem:pairs}(1), and an assertion holding outside $m$ holds outside every $m'\ge m$.

(1) Class $c'$ by monotonicity of class; outside $c\mu\le c'\mu$ apply Lemma~\ref{rp:lem:calcP}(1) with $y'=y$ and $p'=i'\pi\le i\pi$.

(2) $g\cdot y$ is of class $c$ by (Cl1). Outside $c\mu$, Lemma~\ref{rp:lem:calcP}(4) with $p=(i+i')\pi$, $p'=i'\pi$ gives closeness $i\pi$.

(3) $\psi$ is surjective, as $\psi\circ\phi=\mathrm{id}$. By Lemma~\ref{rp:lem:unif}(3), $\Pr(g^{-1}\cdot Z\ne\psi(Z))\le\pi$. Apply (2) with $Z'=Z$, $\psi$ in place of $\phi$, $g^{-1}$ in place of $g$ and $i'=1$.

(4) $y\boxplus y'$ is of class $c+c'+1$ by (Cl2). Since $c,c'\le Q^{60}\le Q^{200}$, (Cl4) holds outside $\mu$. Outside $c\mu+c'\mu+\mu$, Lemma~\ref{rp:lem:calcP}(3) with $\theta=1$ applies.

(5) $N\cdot y$ is of class $Nc\le(N+1)c$ by (Cl1). Outside $c\mu\le(N+1)c\mu$ apply Lemma~\ref{rp:lem:calcP}(2) with $\vartheta=N$.

(6) The class condition is the same on both sides, and outside $c\mu$ the two realization properties coincide by Lemma~\ref{rp:lem:calcP}(5), since $\tau(c''_\beta)=0$ if $c''_\beta=0$.
\end{proof}

\subsection{The translated matrices}\label{rp:sss:frames}
We prove the identities for the matrices $M(Y,w^0)$ of \eqref{eq:realmatrix} at integer points, and the nondegeneracy of $w_P$.

For $z\in\Z^{\iota\times\mathcal C}$ and $l\in\iota$ put $\operatorname{val}(z_l)=\sum_{I\in\mathcal C}z_{l,I}\beta_I\in\OO_F$, with $\beta_I$ from Proposition~\ref{inp:monbasis}, and let $w^0(z)\in\OO_F^{\text{covectors}\times\mathcal A}$ and $\phi_z:\Z^{\mathcal A}\to\Z^{\mathcal A}$ be given by, for $\beta=(l,h)$,
\begin{align*}
 w^0(z)_{(\beta,0)}&=w^0_{(\beta,0)}+\operatorname{val}(z_l)\,w^0_{(\beta,1)}, & w^0(z)_{(\beta,1)}&=w^0_{(\beta,1)},\\
 \phi_z(v)_{((\beta,0),I)}&=v_{((\beta,0),I)}+z_{l,I}\,v_{((\beta,1),\varnothing)}, & \phi_z(v)_{((\beta,1),I)}&=v_{((\beta,1),I)} .
\end{align*}
Thus $w^0(z)$ is the matrix $M(\operatorname{val}\circ z,w^0)$ of \eqref{eq:realmatrix} over $\OO_F$, $\tau(w^0(z))=M(\tau(\operatorname{val}\circ z),\tau(w^0))$, and $\phi_z(Z^0)=Z^0[z]$ is the family twisted by $z$ of (v) before Proposition~\ref{inp:qchar0}.

\begin{lemma}\label{rp:lem:frames}
For $z,z'\in\Z^{\iota\times\mathcal C}$:
\begin{enumerate}
\item $w^0(0)=w^0$, $\phi_0=\mathrm{id}$ and $\phi_z\circ\phi_{z'}=\phi_{z+z'}$; in particular $\phi_z$ is additive and bijective, with inverse $\phi_{-z}$;
\item $w^0(z'+z)$ is the transport of $w^0(z')$ by $\phi_z$;
\item $w^0(z)=T_cw^0$ for $\operatorname{top}\beta=(\beta,0)$, $\operatorname{bot}\beta=(\beta,1)$, $c_\beta=\operatorname{val}(z_l)$ $(\beta=(l,h))$, and $(\operatorname{top},\operatorname{bot})$ is separated;
\item for every ring homomorphism $\tau:\OO_F\to\W$, $\tau(w^0(z))$ is nondegenerate; in particular $w_P=\tau(w^0)$ is nondegenerate for every $(P,\tau)\in\mathcal S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\operatorname{val}(0)=0$ gives the first two identities. The coordinates $((\beta,1),I)$ are fixed by every $\phi_z$, so
\[
 \phi_z(\phi_{z'}(v))_{((\beta,0),I)}=v_{((\beta,0),I)}+z'_{l,I}v_{((\beta,1),\varnothing)}+z_{l,I}v_{((\beta,1),\varnothing)}=\phi_{z+z'}(v)_{((\beta,0),I)} .
\]
Additivity is clear from the formula.

(2) Recall $w^0_{(\beta,0),(\alpha',I)}=[\alpha'=(\beta,0)]\beta_I$ and
\[
 w^0_{(\beta,1),(\alpha',I)}=[\alpha'=(\beta,1),\,I=\varnothing].
\]
For $v\in\Z^{\mathcal A}$ and $\beta=(l,h)$,
\begin{align*}
 \sum_{x\in\mathcal A}w^0(z')_{(\beta,0),x}\,\phi_z(v)_x&=\sum_I\beta_I\bigl(v_{((\beta,0),I)}+z_{l,I}v_{((\beta,1),\varnothing)}\bigr)+\operatorname{val}(z'_l)\,v_{((\beta,1),\varnothing)}\\
 &=\sum_I\beta_Iv_{((\beta,0),I)}+\operatorname{val}(z'_l+z_l)\,v_{((\beta,1),\varnothing)}=\sum_xw^0(z'+z)_{(\beta,0),x}\,v_x,
\end{align*}
using $\operatorname{val}(z_l)+\operatorname{val}(z'_l)=\operatorname{val}(z_l+z'_l)$, and $\sum_xw^0(z')_{(\beta,1),x}\phi_z(v)_x=\phi_z(v)_{((\beta,1),\varnothing)}=v_{((\beta,1),\varnothing)}=\sum_xw^0(z'+z)_{(\beta,1),x}v_x$.

(3) The first assertion is the definition. $\operatorname{top}$ is injective, and $(\beta,0)\ne(\beta',1)$.

(4) By (3) and Lemma~\ref{rp:lem:nondeg}(1), with $\tau(T_cw^0)=T_{\tau(c)}\tau(w^0)$, it suffices to treat $z=0$. Since $\beta_\varnothing=1$, the column $(\gamma,\varnothing)$ of $w^0$ is the unit vector at the covector $\gamma$: $w^0_{\alpha,(\gamma,\varnothing)}=[\alpha=\gamma]$. If $\sum_\alpha g_\alpha\,(\tau(w^0_{\alpha,x}))_0=0$ for all $x$, with $g_\alpha\in K$, then the column $x=(\gamma,\varnothing)$ gives $g_\gamma\cdot(\tau(1))_0=g_\gamma=0$.
\end{proof}

\begin{lemma}[Change of translation]\label{rp:lem:zinv}
Assume (Cls) of Proposition~\ref{inp:engchar0}. Let $z,z'\in\Z^{\iota\times\mathcal C}$, $s,t:\{\beta\}\to[0,\infty)$ and $\vartheta\ge0$ such that for every $\beta=(l,h)$, $s_\beta\le t_\beta$ or $z_l=z'_l$. Then for every $Z$ indexed by $\mathcal A$ and all $y,e,i,c$,
\[
 \operatorname{Rz}\bigl(Z,w^0(z),\vartheta\varpi(s,t);y,e,i,c\bigr)\iff\operatorname{Rz}\bigl(Z,w^0(z'),\vartheta\varpi(s,t);y,e,i,c\bigr).
\]
\end{lemma}

\begin{proof}
Since $w^0(z)_{(\beta,1)}=w^0_{(\beta,1)}$,
\[
 w^0(z')_{(\beta,0)}=w^0(z)_{(\beta,0)}+\bigl(\operatorname{val}(z'_l)-\operatorname{val}(z_l)\bigr)w^0(z)_{(\beta,1)},
\]
i.e.\ $w^0(z')=T_{c''}w^0(z)$ with $\operatorname{top},\operatorname{bot}$ as in Lemma~\ref{rp:lem:frames}(3) and $c''_\beta=\operatorname{val}(z'_l)-\operatorname{val}(z_l)$. For $a=\vartheta\varpi(s,t)$ and $0\le l'<n$, $a^{\ge l'}_{(\beta,0)}=\vartheta s_\beta[h\ge l']$ and $a^{\ge l'}_{(\beta,1)}=\vartheta t_\beta[h\ge l']$. Hence for each $\beta$ either $c''_\beta=0$ or $a^{\ge l'}_{(\beta,0)}\le a^{\ge l'}_{(\beta,1)}$ for all $l'$. Apply Lemma~\ref{rp:lem:calc}(6).
\end{proof}

\subsection{Gaussian steps and rounding}\label{rp:sss:round}
Using the notation of \S\ref{nf:heading61}, we compare the steps of a filtration with those of a nearby normal point, and round the threshold of a realized step to an integer.

\begin{lemma}[Gaussian steps]\label{rp:lem:gauss}
Let $x,w$ be points of $\mathfrak F$ or of $\mathfrak F_P$, with $w$ normal of variance $v>0$ and $\operatorname{dist}(x,w)\le e$. Then for $r>0$ and $b,b'\in\R$,
\[
 \mathrm d\bigl(x_{\ge b},w_{\ge b}\bigr)\le2\Bigl(\frac er\Bigr)^2+\frac{2r}{\sqrt{2\pi v}},\qquad \mathrm d\bigl(w_{\ge b},w_{\ge b'}\bigr)\le\frac{|b-b'|}{\sqrt{2\pi v}} .
\]
\end{lemma}

\begin{proof}
The Gaussian density of variance $v$ is at most $(2\pi v)^{-1/2}$. For $b'\le b$, $w_{\ge b}\le w_{\ge b'}$, so by ($\Phi$4)
\begin{equation}\label{rp:eq:gaussint}
 \mathrm d(w_{\ge b},w_{\ge b'})=\lambda(w_{\ge b'})-\lambda(w_{\ge b})=\operatorname{law}(w)\bigl([b',b)\bigr)\le\frac{b-b'}{\sqrt{2\pi v}} .
\end{equation}
This is the second inequality. For the first, by the triangle inequality for $\operatorname{rel}$ \eqref{eq:relrules}, ($\Phi$3) and \eqref{rp:eq:gaussint} (note $\operatorname{rel}(T,T')=\lambda(T)-\lambda(T')$ for $T'\le T$),
\begin{align*}
 \operatorname{rel}(x_{\ge b},w_{\ge b})&\le\operatorname{rel}(x_{\ge b},w_{\ge b-r})+\operatorname{rel}(w_{\ge b-r},w_{\ge b})\le\Bigl(\frac er\Bigr)^2+\frac r{\sqrt{2\pi v}},\\
 \operatorname{rel}(w_{\ge b},x_{\ge b})&\le\operatorname{rel}(w_{\ge b},w_{\ge b+r})+\operatorname{rel}(w_{\ge b+r},x_{\ge b})\le\frac r{\sqrt{2\pi v}}+\Bigl(\frac er\Bigr)^2,
\end{align*}
the last step by ($\Phi$3) for the pair $(w,x)$ at the threshold $b+r$. Add, as $\mathrm d(T,T')=\operatorname{rel}(T,T')+\operatorname{rel}(T',T)$.
\end{proof}

\begin{lemma}[Rounding]\label{rp:lem:round}
Assume (Cls) of Proposition~\ref{inp:engchar0}. Let $N\ge1$ be an integer, $c\in\N$, $z\in\Z^{\iota\times\mathcal C}$, $s,t:\{\beta\}\to[0,1]$ with $\max_\beta\max(s_\beta,t_\beta)\ge\frac12$, and $y\in\mathfrak F$ with
\[
 \operatorname{Rz}\bigl(Z^0,w^0(z),N\varpi(s,t);\ y,N\eta_{52},90,c\bigr).
\]
Let $l\in\Z$, $b\in\R$ and $h\ge0$ with $|l/N-b|\le h$. Then $y_{\ge l}\in\mathfrak L^{\rm st}$, $4-\deg y_{\ge l}\le(c+2)D_0$, and on $\mathcal S$ outside $(c+2)\mu$, for every reduction $E$ of $Z^0$ modulo $P^n$ with closeness $90\pi$,
\[
 \mathrm d\Bigl((y_{\ge l})_P,\ \xi_P\bigl(E,\tau(w^0(z)),\varpi(s,t)\bigr)_{\ge b}\Bigr)\le\frac1{Q^{32}}+\frac{2h}\lambda .
\]
\end{lemma}

\begin{proof}
\emph{Degree.} By (Cl3), $y_{\ge l}\in\mathfrak L^{\rm st}$ and $-\deg y_{\ge l}\le cD_0$. By \eqref{rp:eq:params}, $D_0\ge2$, so $4-\deg y_{\ge l}\le cD_0+2D_0$.

\emph{Distance.} Let $(P,\tau)\in\mathcal S$ lie outside the exceptional set of measure $c\mu\le(c+2)\mu$ of the hypothesis, and let $E$ be a reduction of $Z^0$ with closeness $90\pi$. Put $M=\tau(w^0(z))$, nondegenerate, and
\[
 \varpi=\varpi(s,t),\qquad u=\xi_P(E,M,\varpi),\qquad y'=N^{-1}\cdot y .
\]
By (R2), $\xi_P(E,M,N\varpi)=N\cdot u$, so by the hypothesis, (M3) and ($\Phi$1),
\[
 \operatorname{dist}(y'_P,u)=\operatorname{dist}\bigl(N^{-1}\cdot y_P,N^{-1}\cdot(N\cdot u)\bigr)=N^{-1}\operatorname{dist}(y_P,N\cdot u)\le\eta_{52}.
\]
By (R2), $u$ is normal of variance $v=\|u\|^2=\sum_{x,x'}\varpi_xG_\kappa(x,x')\varpi_{x'}$. All terms are $\ge0$; choose $\beta=(l_0,h_0)$ and $\varepsilon$ with $\varpi_{x_0}\ge\frac12$ for $x_0=((\beta,\varepsilon),h_0)$. Then, by \eqref{rp:eq:params},
\[
 v\ge\varpi_{x_0}^2G_\kappa(x_0,x_0)=\varpi_{x_0}^2(h_0+1)\kappa\ge\frac{\sigma^2}4,\qquad 2\pi v\ge\frac\pi2\Bigl(\frac{57}{100}\Bigr)^2\lambda^2\ge\frac{\lambda^2}4,\qquad \sqrt{2\pi v}\ge\frac\lambda2 .
\]
By ($\Phi$1) and (M2),
\[
 (y'_P)_{\ge l/N}=(y'_{\ge l/N})_P=(y_{\ge l})_P.
\]
Lemma~\ref{rp:lem:gauss} for $y'_P,u$ with $e=\eta_{52}$, $r=\eta_{35}$ at the threshold $l/N$, and its second inequality for $b,l/N$, give
\[
 \mathrm d\bigl((y_{\ge l})_P,u_{\ge l/N}\bigr)\le\frac2{Q^{34}}+\frac{2\eta_{35}}{\lambda/2}=\frac2{Q^{34}}+\frac4{Q^{35}}\le\frac1{Q^{32}},\qquad \mathrm d(u_{\ge l/N},u_{\ge b})\le\frac h{\lambda/2},
\]
as $Q\ge100$. Conclude by the triangle inequality of Lemma~\ref{lem:symdist}(1).
\end{proof}

\subsection{Transfer for atoms}\label{rp:sss:transfer}
Using the notation of \S\ref{nf:heading61}, we assemble the transfer estimate.

\begin{proposition}\label{rp:prop:transfer}
Let the data satisfy (E0) of Proposition~\ref{inp:engchar0} (its item (Bd) is proved later, using this proposition through Lemma~\ref{c0:lem:L6p}), and let $x(s,t)$ and (Rep) be as in Proposition~\ref{c0:prop:rep}. Let $s,t:\{\beta\}\to[0,1]$ with $\max_\beta\max(s_\beta,t_\beta)\ge\frac12$, and write $x=x(s,t)$, $\varpi=\varpi(s,t)$.
\begin{enumerate}
\item Let $g\in\mathcal G$ and $z\in\Z^{\iota\times\mathcal C}$ with $\Pr(g\cdot Z^0\ne Z^0[z])\le\pi$, and $l\in\Z$. Then $T=g\,x_{\ge l}$ satisfies $T\in\mathfrak L^{\rm st}$, $4-\deg T\le3D_0$, and on $\mathcal S$ outside $3\mu$, for every reduction $E$ of $Z^0$ modulo $P^n$ with closeness $90\pi$,
\[
 \mathrm d\bigl(T_P,\ \xi_P(E,\tau(w^0(z)),\varpi)_{\ge l}\bigr)\le\frac1{Q^{32}} .
\]
If moreover $s\le t$, the same holds with $w^0$ in place of $w^0(z)$.
\item Let $c\in\Z^{\iota\times\mathcal C}$ with $|c_{i,I}|\le2q^{\epsilon_i}e^{J/Q^{12}}$ for all $(i,I)$, and $b\in\R$. Then $T=g(c)\,x_{\ge l(s,t,b)}$ satisfies $T\in\mathfrak L^{\rm st}$, $4-\deg T\le3D_0$, and on $\mathcal S$ outside $3\mu$, for every reduction $E$ of $Z^0$ modulo $P^n$ with closeness $90\pi$,
\[
 \mathrm d\bigl(T_P,\ \xi_P(E,\tau(w^0(c)),\varpi)_{\ge b\sigma}\bigr)\le\frac5{Q^4} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Here $Z^0$, $g(c)$ are those of Proposition~\ref{inp:qchar0} and $\xi_P$ is the functor of Proposition~\ref{rp:prop:realization}; Lemma~\ref{rp:lem:calc} is applied with (G) of Proposition~\ref{bt:inp:building}, Propositions~\ref{rp:inp:realization} and~\ref{rp:inp:model}, and (Cls) of Lemmas~\ref{c0:lem:cls} and~\ref{c0:lem:cl24}.

\emph{Step 1: realization in the translated matrix.} Let $g,z$ be as in (1). By (Rep3) of Proposition~\ref{c0:prop:rep},
\[
 \operatorname{Rz}\bigl(Z^0,w^0,\varpi;\ x,\eta_{60},100,1\bigr).
\]
By Lemma~\ref{rp:lem:frames}(1),(2) with $z'=0$, $\phi_z$ is additive and surjective and $w^0(z)$ is the transport of $w^0(0)=w^0$ by $\phi_z$; and $\phi_z(Z^0)=Z^0[z]$, so $\Pr(g\cdot Z^0\ne\phi_z(Z^0))\le1\cdot\pi$. Lemma~\ref{rp:lem:calc}(2) with $i=99$, $i'=1$, and then Lemma~\ref{rp:lem:calc}(1) with $\eta_{60}\le\eta_{52}$, give
\begin{equation}\label{rp:eq:step1}
 \operatorname{Rz}\bigl(Z^0,w^0(z),\varpi;\ g\cdot x,\eta_{52},90,1\bigr).
\end{equation}

\emph{Step 2: (1).} By ($\Phi$5), $(g\cdot x)_{\ge l}=g\,x_{\ge l}=T$. Lemma~\ref{rp:lem:round} with $N=1$, its parameter $c$ equal to $1$, $y=g\cdot x$, $b=l$ and $h=0$ applied to \eqref{rp:eq:step1} gives (1). If $s\le t$, Lemma~\ref{rp:lem:zinv} with $z'=0$ and $\vartheta=1$ turns \eqref{rp:eq:step1} into $\operatorname{Rz}(Z^0,w^0(0),\varpi;g\cdot x,\eta_{52},90,1)$, and $w^0(0)=w^0$; Lemma~\ref{rp:lem:round} with $z=0$ gives the second assertion.

\emph{Step 3: (2).} By Proposition~\ref{inp:qchar0}(Q5), which applies by the hypothesis $|c_{i,I}|\le2q^{\epsilon_i}e^{J/Q^{12}}$, $\Pr(g(c)\cdot Z^0\ne Z^0[c])\le\pi$, so Step 1 applies to $g=g(c)$, $z=c$. Let $k=l(s,t,b)$; by (Rep1), $|k-b\sigma|\le2\eta_4$.

Lemma~\ref{rp:lem:round} with $N=1$, its parameter $c$ equal to $1$, $y=g(c)\cdot x$, $k$ in place of $l$, $b\sigma$ in place of $b$ and $h=2\eta_4$ gives $T\in\mathfrak L^{\rm st}$, $4-\deg T\le3D_0$ and, outside $3\mu$,
\[
 \mathrm d\bigl(T_P,\xi_P(E,\tau(w^0(c)),\varpi)_{\ge b\sigma}\bigr)\le\frac1{Q^{32}}+\frac{4\eta_4}\lambda=\frac1{Q^{32}}+\frac4{Q^4}\le\frac5{Q^4} .\qedhere
\]
\end{proof}

\begin{corollary}\label{rp:cor:transfer}
Let $c$ be as in Lemma~\ref{lem:engnum}. Let $\mathsf a$ be an atom of a lifted test expression of $\mathcal X(\mathcal T,\mathfrak s)$. Then $[\mathsf a]\in\mathfrak L^{\rm st}$, $4-\deg[\mathsf a]\le3D_0$, and on $\mathcal S$ outside $3\mu$, for every $\pi$-close $\mathcal Z$ modulo $P^n$,
\[
 \mathrm d\bigl([\mathsf a]_P,\ \mathcal R(P,\mathcal Z)(\mathsf a;\tau(c))\bigr)\le\frac5{Q^4}.
\]
\end{corollary}

\begin{proof}
Write $\mathsf a=\langle(v,\epsilon),s,t,b\rangle$. By \eqref{ec:eq:lift} the atoms of a lifted test atom $\mathsf a'$ are the atoms of $\mathsf M$, $\mathsf O$ and the step $\langle\mathsf a'\rangle$; by (W3) of \S\ref{ec:sss:lift} every test atom of an expression of \eqref{eq:testlist} is a $\mathrm T$-atom with $S\ne\varnothing$ or a $\mathrm C$-atom with $\omega\le1$, $\max_l\omega_l\ge\frac12$.

Hence, by the formulas for $\langle\mathrm T(v,S,\theta)\rangle$, $\langle\mathrm C(\omega,\gamma)\rangle$, $\mathsf M$, $\mathsf O$, the weights satisfy $s,t\le1$ and $\max_\beta\max(s_\beta,t_\beta)\ge\frac12$. By Lemma~\ref{lem:engnum}, $|c_{v,l,I}|\le q^{\epsilon_l}e^{J/Q^{12}}$ (and $c_o=0$). By (Rep2) of Proposition~\ref{c0:prop:rep},
\[
 [\mathsf a]=g(c_v)\,x(s,t)_{\ge l(s,t,b)}.
\]

The realized subspace is $\mathcal R(P,\mathcal Z)(\mathsf a;\tau(c))=\xi_P(\mathcal Z,M(\tau(c_v),w_P),\varpi(s,t))_{\ge b\sigma}$, where, with the $\beta_I$ of Proposition~\ref{inp:monbasis},
\[
 \tau(c_v)_l=\sum_Ic_{v,l,I}\tau(\beta_I)=\tau(\operatorname{val}(c_{v,l})),
\]
so that $M(\tau(c_v),w_P)=\tau(w^0(c_v))$. A $\pi$-close $\mathcal Z$ is a reduction of $Z^0$ with closeness $90\pi$. Proposition~\ref{rp:prop:transfer}(2) with $c=c_v$ gives the assertion.
\end{proof}

\begin{remark}\label{rp:rem:transfer}
Corollary~\ref{rp:cor:transfer} contains Lemma~\ref{inp:engtransfer} and the degree bound $4-\deg[\mathsf a]\le3D_0$ of Lemma~\ref{inp:localdefect}(c); the nondegeneracy of $w_P$ is Lemma~\ref{rp:lem:frames}(4). The first assertion of Proposition~\ref{rp:prop:transfer}, at the integer threshold $l(s,t,b)$, is the comparison of $[\mathsf a]$ with the realized step at the same integer threshold; the passage to the threshold $b\sigma$ adds $2h/\lambda$ with $h=2\eta_4$ (Lemma~\ref{rp:lem:gauss}).

The variant with $w^0$ in place of $w^0(z)$ for $s\le t$ covers atoms based at the origin with $s\le t$, which are realized with the same matrix at every point (\S\ref{ec:sss:lift}).
\end{remark}

\subsection{The realization functors}\label{rp:sss:axioms}
We fix the data at the primes: the Gaussian data on the cores (\S\ref{rp:sss:core}) of \S\ref{mp:ss:datum} and the Gaussian models realizing their module points (\emph{realizing models}, Definition~\ref{rp:def:data}). We prove that the functor of the line family of a realizing model has the four properties (Z1)--(Z4) of the module points from which the move property follows, the parts of (R1) involving partitions, entropy, the Pythagoras identity and Frobenius block data, and (R7) (Proposition~\ref{rp:prop:data}, from \S\S\ref{mp:ss:datum}--\ref{ex:ss:flat}), and we state the existence of transvection jets for such a functor (Definition~\ref{cv:def:cert}), from which its convexity (R4) follows (Proposition~\ref{cv:prop:R4}), as Proposition~\ref{rp:inp:realization}; the hypotheses are collected in Definition~\ref{rp:def:inputs}.

By \S\ref{ss:gauss}, the functor on the core then has (R1), the base, pull and equivariance identities of (R2), and the properties (T1), (T2$^\circ$), (T3$^\circ$), (T4) of congruence, torus limits, extension and shears of $\zeta$ (\S\ref{rp:sss:core}). We prove that (T1)--(T3) and the pull identity imply the transport property (R6) (Lemmas~\ref{rp:lem:SL}, \ref{rp:lem:complete} and~\ref{rp:lem:transport}), and that (R6), (R1), (T1)--(T4) and these three identities imply (R2) (Lemma~\ref{rp:lem:R2}). The conditions (R3) and (R5) are proved in \S\ref{rp:sss:R3R5}, and (I1), (I2) in \S\ref{rp:sss:interp}.

Fix $(P,\tau)\in\mathcal S$ and write $p=P$; by Lemma~\ref{ea:lem:params}, $p\ge\lambda^3>2$. Let $K=\overline{\F}_p$, $\W=\W(K)$, and $[\,\cdot\,]:K\to\W$ the Teichm\"uller map. Since $K$ is perfect, every $x\in\W$ satisfies $x\equiv\sum_{i<o}p^i[t_i]$ modulo $p^o$ for suitable $t_i\in K$, and $x\in\W^\times$ if and only if $x_0\ne0$.

For $l\in B$ and $t\in K^\times$ let $D_l(t)\in\W^{B\times B}$ be the diagonal matrix with entry $[t]$ at $l$ and $1$ elsewhere, and for $a\ne b$ in $B$ and $x\in\W$ let $T_{ab}(x)=1+xE_{ab}$ be the transvection.

\emph{Functors.} Let $\mathfrak W$ be a filtered space over $K$ (Definition~\ref{c0:def:filtered}) and $\mathcal F=\mathcal P(\mathfrak W)$ its space of points (\S\ref{rp:sss:points}). A \emph{functor} is a pair $(\zeta,\xi)$: $\xi$ attaches to a jointly uniform family $Z$ of $\Z/p^n\Z$-valued random variables indexed by a finite set $A$, a nondegenerate $M\in\W^{\Sigma\times A}$ and a weight vector $a\ge0$ on $\Sigma\times\{0,\dots,n-1\}$ a point $\xi(Z,M,a)\in\mathcal F$; $\zeta$ attaches to a jointly uniform $E$ indexed by $\Sigma$ and $a$ a point $\zeta(E,a)$.

An \emph{admissible pair of maps} $(\Phi,\Psi)$ consists of maps $\mathcal F\to\mathcal F$ induced by morphisms of $\mathfrak W$ preserving normalized length, with $\Phi(\Psi(y))=y$ for all $y$; such maps commute with steps, so they preserve $c$-closeness, and they are isometries (Lemma~\ref{rp:lem:coupling}).
For jointly uniform $Z$ indexed by $A$ and $l\in A$, a \emph{torus family} for $(Z,l)$ is a family $(h_{D,t})_{D\in\N,\,t\in K^\times}$ of automorphisms of $\mathfrak W$ preserving normalized length such that for every $t\in K^\times$, every nondegenerate $M$ with columns $A$ and every $a$ there are $c\in\R$ and $D_0$ with
\[
 h_{D,t}\cdot\xi(Z,M,a)\ \text{ and }\ \xi\bigl(Z,M\,D_l(t),a\bigr)\ \text{ are $c/p^D$-close for all }D\ge D_0 .
\]
and $h_{D,t}\cdot\zeta(Z,b)=\zeta(Z,b)$ for all $D$, $t$ and weights $b$ on $A\times\{0,\dots,n-1\}$.
Consider the following properties of a functor.
\begin{enumerate}
\item[(T1)] (\emph{Congruence.}) $\xi(Z,M,a)=\xi(Z,M',a)$ if $M\equiv M'\bmod p^n$ entrywise.
\item[(T2)] (\emph{Torus limits.}) For every jointly uniform $Z$ indexed by $A$ and every $l\in A$ there is a torus family for $(Z,l)$.
\item[(T3)] (\emph{Extension.}) For all jointly uniform $Z,Z'$ indexed by $A$ and every finite set $B$ there is a family $V=(V_b)_{b\in B}$ of $\Z/p^n\Z$-valued random variables such that $(Z,V)$ and $(Z',V)$ are jointly uniform and, for every $b\in B$, some family is a torus family both for $((Z,V),b)$ and for $((Z',V),b)$.
\item[(T4)] (\emph{Shears of $\zeta$.}) $\zeta(E',a)=\zeta(E,a)$ for $E'_\alpha=E_\alpha+p^icE_\gamma$, $E'_\beta=E_\beta$ ($\beta\ne\alpha$), where $\alpha\ne\gamma$, $i\ge0$, $c\in\Z$ and $a_\alpha^{\ge l+i}\le a_\gamma^{\ge l}$ for all $l$.
\end{enumerate}
The projective interpolation $\mathcal I$ of \S\ref{sssec:engine} is that of Definition~\ref{rp:def:interp} below, at points $\bar s$ distinct from the nodes $\bar N_v$ (as in (R4) and (R5)). It enters only through (R4) and (R5), and of it we use the properties (I1), (I2) of Proposition~\ref{rp:prop:interp}, which follow from the Lipschitz bound of the finite interpolations (Lemma~\ref{rp:lem:Lip}).

\emph{Data at the primes.} For $(P,\tau)$ and $p=P$ as above, $p\ge\lambda^3\ge7$. Let $\mathfrak W_P=\overline{\mathcal M}_P$ be the filtered space over $K=\overline\F_P$ of (RM3) in Definition~\ref{c0:def:char0data}, with its normalized length $\lambda$, so that $\mathfrak L_P=\overline{\mathcal D}_P(\{1\})$ is the target of the reduction maps of Proposition~\ref{rp:inp:model}.

By (RQ) of Proposition~\ref{c0:prop:model}, $\mathcal G$ acts on $\mathfrak W_P$ by automorphisms preserving normalized length; this is the action of $\mathcal G$ on $\mathfrak W_P$ in Proposition~\ref{mp:inp:datum} and below. Let $F_P$ be the partition points of $\mathfrak W_P$ of Proposition~\ref{mp:inp:datum}, $(\mathfrak W'_P,F'_P)$ with the morphism $\phi_P:\mathfrak W'_P\to\mathfrak W_P$ the core of Proposition~\ref{ob:prop:core}, $D_P$ the digit filtration on $\mathfrak W'_P$ of Proposition~\ref{mp:inp:datum}, $S_P$ the Gaussian datum on $D_P$ fixed after Proposition~\ref{pl:inp:int} (a Gaussian datum as in Proposition~\ref{mp:inp:datum}; when Proposition~\ref{pl:inp:int} is not assumed, any Gaussian datum of Proposition~\ref{mp:inp:datum}), (when Proposition~\ref{iv:inp:prime} is assumed, $F_P$, $D_P$, $S_P$ are those of (IP3) of Proposition~\ref{iv:inp:prime}, Remark~\ref{iv:rem:prime}) $\gamma_{\rm int}=\gamma_{U_{\rm int}}$ the weight function of Proposition~\ref{ob:prop:weight}, and
\begin{equation}\label{rp:eq:zP}
 \mathfrak z_{P,o,\iota}=\mathfrak z_{\gamma_{\rm int},\lambda,o,\iota}\quad(o<n,\ \iota:\N\to\N\text{ injective}),\qquad \mathfrak z_P=\mathfrak z_{P,n-1,\mathrm{id}},
\end{equation}
the module points of $S_P$ (Definition~\ref{mp:def:modpts}). By Remark~\ref{mp:rem:effect} (Propositions~\ref{ob:prop:core} and~\ref{ob:prop:weight}), $(\mathfrak W'_P,\phi_P)$ is a core of $\mathfrak W_P$ (Definition~\ref{rp:def:core} below), $(\mathfrak W'_P,F'_P)$ is a dense filtered space with partition points, and (DS) of Definition~\ref{mp:def:DS} holds for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$, $\gamma_{\rm int}$ and $\mathrm{lam}=\lambda$, with
\[
 \kappa(\gamma_{\rm int},\gamma_{\rm int})=\sigma^2 .
\]

\begin{definition}\label{rp:def:data}
Let $(P,\tau)\in\mathcal S$, with $\mathfrak W'_P$ and $\mathfrak z_P$ as above (from Proposition~\ref{mp:inp:datum}). A \emph{realizing model} at $(P,\tau)$ is a triple $(\Omega_P,X_P,\varphi_P)$ of a filtered space $\Omega_P$ over $K$, a Gaussian model $X_P$ of level $n-1$ and variance $\sigma^2$ on $\Omega_P$ with complete coordinate torus data (Definition~\ref{gm:def:model}) and a morphism $\varphi_P:\Omega_P\to\mathfrak W'_P$ preserving normalized length with
\[
 \varphi_{P*}\zeta_{X_P}(N)=\mathfrak z_P(N)\qquad(N\subseteq V_{n-1}\text{ admissible}),
\]
$\zeta_{X_P}$ the Gaussian datum of $X_P$. Its \emph{functors} are: $(\zeta'_P,\xi'_P)=(\zeta_{\Lambda_P},\xi_{\Lambda_P})$, the functor of $(\varphi_P,\Lambda_P)$ on $\mathfrak W'_P$ (Definition~\ref{gm:def:functor}, for a fixed choice of coordinate maps), where $\mathrm{pt}_P$ is the orbit family of $X_P$ and $\Lambda_P$ its line family (Theorem~\ref{ob:thm:orbit}, which proves that they exist and that they are determined by $X_P$ on their arguments; Theorem~\ref{gm:thm:line}); and $(\zeta_P,\xi_P)=\phi_{P*}(\zeta'_P,\xi'_P)$ on $\mathfrak W_P$ (Definition~\ref{rp:def:core}).
\end{definition}

\begin{definition}\label{rp:def:inputs}
The \emph{realization propositions} are: Proposition~\ref{mp:inp:datum} (Proposition~\ref{dg:prop:datum}, through Proposition~\ref{gs:inp:gauss}, \S\ref{gt:ss:gauss}; for $(\mathfrak W'_P,F'_P)$ and $D_P$, Propositions~\ref{gi:inp:jet} and~\ref{gn:inp:interp} hold by Proposition~\ref{jt:inp:jet} on the filtered spaces of the bundles $B_\iota$ of $D_P$, and Proposition~\ref{ex:inp:dcone} then holds by Propositions~\ref{dc:inp:gen}, \ref{dc:prop:a} and~\ref{st:prop:e}); and Proposition~\ref{pl:inp:int}; each at every $(P,\tau)\in\mathcal S$.

All of them are proved; they are used in the proofs of Propositions~\ref{rp:prop:data} and~\ref{rp:inp:realization}.
\end{definition}

\begin{proposition}[Realizing models]\label{rp:prop:data}
Let $(P,\tau)\in\mathcal S$.
\begin{enumerate}
\item There is a realizing model at $(P,\tau)$.
\end{enumerate}
Let $(\Omega_P,X_P,\varphi_P)$ be a realizing model at $(P,\tau)$, with its functors $(\zeta'_P,\xi'_P)$ and $(\zeta_P,\xi_P)$. Then:
\begin{enumerate}
\setcounter{enumi}{1}
\item $X_P$, $\varphi_P$ and the action of $\mathcal G$ on $\mathfrak W'_P$ satisfy (Z1)--(Z4) of Proposition~\ref{gm:prop:move} (properties of the points $\varphi_{P*}\zeta(N)$: equivariance on primitive cyclic modules, support of $\varphi_{P*}\zeta H_l(1)$ and $\varphi_{P*}\zeta L_k(e_l)$ on the factor of $S_l$, splitting of $\varphi_{P*}\zeta(N)$, $N\in\mathcal N_l(1)$, by opposite points supported there, and cancellation);
\item $(\zeta'_P,\xi'_P)$ satisfies, at $\kappa=\sigma^2$ and with $\kappa_1=\kappa_1(\gamma_{\rm int})$, $l_1=\lambda$, the following parts of (R1): the entropy bound, the identity $\langle\zeta(E,a),\eta_1(E,Z_1)\rangle=c_{\kappa_1}(a)$, the identity for $\zeta(E+f(Z_1),a)\boxplus\eta_{l_1}(Z_1)$ and the Pythagoras identity, with measurability with respect to $Z_1$ in the sense of Definition~\ref{rp:def:core};
\item for every $j:\sigma\to\N$ with $j<n$ and every jointly uniform $E$ modulo $p^n$ indexed by $\sigma\times\{0,1\}$ there is a Frobenius block datum $(\Omega_\beta,\phi_\beta,\zeta_\beta)_{\beta\in\sigma}$ for $(\zeta'_P,\xi'_P)$ in the sense of (R1), whose blocks satisfy (B) of (R7) (with $\sigma^2$ the variance and the operators $U_D(x)$ of \eqref{cm:eq:UD}), such that the closeness of (R7) holds for $\xi'_P$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Hypotheses of \S\S\ref{mp:ss:datum}--\ref{ex:ss:flat}.} By the paragraph before Definition~\ref{rp:def:data}, (DS) holds for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$, $\gamma_{\rm int}$, $\lambda$, and $(\mathfrak W'_P,F'_P)$ is dense. Hence (PC1)--(PC3) hold for $(\mathfrak W'_P,F'_P)$ (Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}), and $(\mathfrak W'_P,F'_P)$ has a calculus of partition points (Proposition~\ref{ex:inp:pcalc}(2)).

By Proposition~\ref{mp:inp:modpts} with Proposition~\ref{dc:inp:rep} (and Proposition~\ref{mp:inp:fgub}, Lemma~\ref{mp:inp:pdig}, Proposition~\ref{mp:inp:inv}), for every $o<n$ and every injection $\iota$, $\mathfrak z_{P,o,\iota}$ is a Gaussian datum of level $o$ and variance $\sigma^2$ with invariant joint data, and (c)--(e), (g) of Proposition~\ref{mp:inp:modpts} and the orthogonality of Corollary~\ref{mp:cor:orth} hold for it.

By Proposition~\ref{ex:prop:G3}, $\mathfrak z_{P,o,\iota}$ satisfies (G3) for every $g\in\Gamma_o$. By Proposition~\ref{pl:inp:test} (with Proposition~\ref{pl:inp:int}), (D-test) holds at every level $o<n$ for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$ and $U_{\rm int}$.

(1) Theorem~\ref{mp:thm:model} for $m=n-1$ and $\iota=\mathrm{id}$ gives $\Omega$, a Gaussian model $X$ of level $n-1$ and variance $\kappa(\gamma_{\rm int},\gamma_{\rm int})=\sigma^2$ on $\Omega$ with complete coordinate torus data, and $\varphi:\Omega\to\mathfrak W'_P$ preserving normalized length with $\varphi_*\zeta_X(N)=\mathfrak z_P(N)$ for admissible $N$.

(2) This is the assertion beginning ``Consequently'' in Proposition~\ref{mp:prop:Z} for $m=n-1$, $\iota=\mathrm{id}$ (so $q=p^n$), $X=X_P$ and $\varphi=\varphi_P$.

(3) By Lemma~\ref{ex:lem:ident} for $m=n-1$, $X=X_P$, $\varphi=\varphi_P$ and $(\mathrm{pt},\Lambda)=(\mathrm{pt}_P,\Lambda_P)$, $\zeta'_P=\zeta_S$, formed with $S=S_P$, $\gamma=\gamma_{\rm int}$ and $n$. Proposition~\ref{ex:prop:R1}(2)--(5) for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$, $\gamma_{\rm int}$, $\mathrm{lam}=\lambda$ gives, with $\kappa_1=\kappa_1(\gamma_{\rm int})\in\R$ and $l_1=\lambda\ge0$: the entropy bound $\operatorname{dist}(\zeta'_P(E,a),\zeta'_P(E',a))\le4l_1a^{\ge0}\sqrt{H(E-E')}$ for one coordinate; $\langle\zeta'_P(E,a),\eta((E,Z_1))\rangle=\kappa_1\sum_{j<n}(j+1)a_j=c_{\kappa_1}(a)$, where $\eta((E,Z_1))=\eta_1(E,Z_1)$; the identity $\zeta'_P(E+f(Z_1),a)\boxplus\eta_{l_1}(Z_1)=\zeta'_P(E,a)\boxplus\eta_{l_1}(Z_1)$ for $a^{\ge0}\le1$; and the Pythagoras identity for points measurable with respect to $Z_1$ in the sense of Definition~\ref{ex:def:meas}, which on the core $\mathfrak W'_P$ is the measurability of Definition~\ref{rp:def:core}, as every object of $\mathcal D'_P(\iota)$ counts as standard there.

(4) By Corollary~\ref{mp:cor:Dmodel}, whose hypotheses were verified above ((G6) by Corollary~\ref{pl:cor:G6}), (D-model) of Definition~\ref{mp:def:Dmodel} holds for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$, $\gamma_{\rm int}$, $\lambda$, with models $(\Omega^{o,\iota},X^{o,\iota},\varphi^{o,\iota})$. Replace $(\Omega^{n-1,\mathrm{id}},X^{n-1,\mathrm{id}},\varphi^{n-1,\mathrm{id}})$ by $(\Omega_P,X_P,\varphi_P)$.

Then (D-model) still holds: (a) at $(n-1,\mathrm{id})$ is the identity of Definition~\ref{rp:def:data}, (b) at $o=n-1$ is (2) ($o+1=n$, $S^{(q_{n-1})}_l=S_l$, $f^{(q_{n-1})}_l=f_l$), and (c), (d) concern only the module points. With these models and the coordinate maps of Definition~\ref{rp:def:data}, the functor $(\zeta^{(n-1)},\xi^{(n-1)})$ of \S\ref{fb:sss:setting} is $(\zeta'_P,\xi'_P)$.

Let $r:\sigma\to\{0,\dots,|\sigma|-1\}$ be a bijection and $\iota_\beta(k)=k|\sigma|+r(\beta)$ $(\beta\in\sigma)$; these injections have pairwise disjoint images. Theorem~\ref{fb:thm:R7} (whose hypotheses are (D-model) and Proposition~\ref{ex:inp:dcone}), applied to $j$, $E$ and $(\iota_\beta)_{\beta\in\sigma}$, gives a Frobenius block datum for $(\zeta'_P,\xi'_P)$ in the sense of (R1) satisfying (B) of (R7) and the closeness of (R7).
\end{proof}

\begin{proposition}[Transvection jets of the realization functors]\label{rp:inp:realization}
For every $(P,\tau)\in\mathcal S$ there are a realizing model $(\Omega_P,X_P,\varphi_P)$ at $(P,\tau)$ (Definition~\ref{rp:def:data}) and a jet structure $\mathfrak B_P$ on $\mathfrak W_P$ (Definition~\ref{cv:def:jet}) such that the functor $\xi_P=\phi_{P*}\xi'_P$ has transvection jets in $\mathfrak B_P$ at $\kappa=\sigma^2$ (Definition~\ref{cv:def:cert}(1)).
\end{proposition}
\begin{proof}
This is Proposition~\ref{jx:prop:real} (\S\ref{jx:ss:real}), which uses Proposition~\ref{jx:inp:taylor} (\S\ref{jy:sss:taylor}).
\end{proof}

For every $(P,\tau)\in\mathcal S$ we fix a realizing model and a jet structure as in Proposition~\ref{rp:inp:realization}; below, $X_P$, $\varphi_P$, $\mathrm{pt}_P$, $\Lambda_P$, $(\zeta'_P,\xi'_P)$ and $(\zeta_P,\xi_P)$ refer to it. By Proposition~\ref{iv:inp:prime} and Remark~\ref{iv:rem:prime}, $F_P$, $D_P$ and $S_P$ above are the data of (IP3) at $P$, and (IP3) holds for $\zeta_P=\phi_{P*}\zeta'_P$ of every realizing model (Remark~\ref{iv:rem:prime}).

By Proposition~\ref{rp:prop:data}(1), realizing models exist, and by Proposition~\ref{rp:prop:data}(2)--(4) each of them has (Z1)--(Z4), the listed parts of (R1) and (R7). Proposition~\ref{rp:inp:realization} adds the transvection jets; with the identities (R2) they give the convexity (R4) (Proposition~\ref{cv:prop:R4}, \S\ref{cv:sss:R4}).

The sources of the jet structure and of the interpolating jets in \cite{AAC} are described in Remark~\ref{cv:rem:source}. Proposition~\ref{rp:inp:realization} is proved in \S\ref{jx:ss:real} (Proposition~\ref{jx:prop:real}), using the jet identity $J_t(\mathfrak J(t),\mathfrak J)=\|\mathfrak J\|^2$ outside the nodes for the interpolating elements $\mathfrak J(N_3,u)$ (Proposition~\ref{jx:inp:taylor}).

The projective-line identities (G6) are part of Definition~\ref{gm:def:model}, hence of the assertion that $X_P$ is a Gaussian model; for the module points they are Theorem~\ref{pl:thm:G6}, which enters this section only through Corollary~\ref{pl:cor:G6} in the proof of Proposition~\ref{rp:prop:data}(4).

\begin{lemma}[Generation]\label{rp:lem:SL}
Let $B$ be a finite set and $\mathsf Q$ a property of matrices in $\W^{B\times B}$ such that: $\mathsf Q(T_{ab}(c))$ for $a\ne b$ and $c\in\Z$; $\mathsf Q(D_a(t))$ for $a\in B$, $t\in K^\times$; $\mathsf Q(1)$; $\mathsf Q(g)\wedge\mathsf Q(h)\Rightarrow\mathsf Q(gh)$; and, for some $o\ge1$, $\mathsf Q(g)\Rightarrow\mathsf Q(h)$ whenever $g\equiv h\bmod p^o$. Then $\mathsf Q(T_{ab}(x))$ for all $a\ne b$, $x\in\W$, and $\mathsf Q(g)$ for every $g$ with $\det g=1$.
\end{lemma}

\begin{proof}
\emph{Transvections.} For $t\in K^\times$, $D_a(t)E_{ab}D_a(t^{-1})=[t]E_{ab}$, as $b\ne a$ and $[t][t^{-1}]=1$. Hence
\[
 T_{ab}(p^i[t])=D_a(t)\,T_{ab}(p^i)\,D_a(t^{-1}),\qquad T_{ab}(y)\,T_{ab}(y')=T_{ab}(y+y'),
\]
so $\mathsf Q(T_{ab}(p^i[t]))$ for $i\ge0$, $t\in K^\times$. For $x\in\W$ write $x\equiv\sum_{i<o}p^i[t_i]\bmod p^o$. Then
\[
 T_{ab}(x)\equiv\prod_{i<o,\ t_i\ne0}T_{ab}(p^i[t_i])\bmod p^o,
\]
and $\mathsf Q(T_{ab}(x))$ follows from the closure under products (and $\mathsf Q(1)$ for the empty product) and under congruence.

\emph{Determinant one.} $\W$ is a local ring with residue field $K$. Every $g\in\W^{B\times B}$ with $\det g=1$ is a product of transvections $T_{ab}(x)$: since $\bar g$ is invertible, some entry of the first column is a unit, and if $g_{11}\notin\W^\times$ then $T_{1j}(1)g$ has the unit entry $g_{11}+g_{j1}$ at $(1,1)$; left and right multiplication by transvections then clears the first column and covector, giving $\operatorname{diag}(u,g')$ with $u\in\W^\times$. By the identity
\[
 \operatorname{diag}(u,u^{-1})=T_{12}(u)\,T_{21}(-u^{-1})\,T_{12}(u)\,T_{12}(-1)\,T_{21}(1)\,T_{12}(-1),
\]
applied in the first two coordinates, $g$ is a product of transvections and $\operatorname{diag}(1,g'')$ with $\det g''=1$; induct on $|B|$ (for $|B|\le1$, $\det g=1$ means $g=1$). The first part and the closure under products give $\mathsf Q(g)$.
\end{proof}

\begin{lemma}[Completion]\label{rp:lem:complete}
Let $w\in\W^{\Sigma\times A}$ be nondegenerate. There are an injection $i:\Sigma\to A$ and $g\in\W^{(A\sqcup\{\ast\})\times(A\sqcup\{\ast\})}$ with $\det g=1$, $g_{i(\alpha),\ast}=0$ and $g_{i(\alpha),x}=w_{\alpha,x}$ for $\alpha\in\Sigma$, $x\in A$.
\end{lemma}

\begin{proof}
The matrix $\bar w=((w_{\alpha,x})_0)$ has rank $|\Sigma|$, so there is an injection $i$ with $\Delta_0\ne0$, where $\Delta=\det(w_{\alpha,i(\alpha')})_{\alpha,\alpha'\in\Sigma}$; thus $\Delta\in\W^\times$. Let $g$ have the covectors $(w_\alpha,0)$ at $i(\alpha)$, the unit vector $e_x$ at $x\in A\smallsetminus i(\Sigma)$, and $u\,e_\ast$ at $\ast$, with $u\in\W^\times$ to be chosen.

Expanding along the covectors $e_x$ and $ue_\ast$, $\det g=\pm u\Delta$, with a sign independent of $u$. Take $u=\pm\Delta^{-1}$.
\end{proof}

A matrix $g\in\W^{B\times B}$ is \emph{transportable} for a functor $(\zeta,\xi)$ if $\det g\in\W^\times$ and, for every jointly uniform $Z$ indexed by $B$ and finitely many nondegenerate $L_i\in\W^{\Sigma_i\times B}$ with weights $a_i$, there is a jointly uniform $E$ indexed by $B$ such that for every $\varepsilon>0$ there is an admissible pair $(\Phi,\Psi)$ with $\Phi\,\xi(E,L_i,a_i)$ and $\xi(Z,L_ig,a_i)$ $\varepsilon$-close for all $i$.

\begin{lemma}[Transport]\label{rp:lem:transport}
If a functor $(\zeta,\xi)$ satisfies the identity $\xi(LZ,M,a)=\xi(Z,ML,a)$ of (R2) and (T1)--(T3), then it satisfies (R6).
\end{lemma}

\begin{proof}
\emph{Step 1: closure properties.} Two facts on $c$-closeness are used: if $y,y'$ are $c$-close and $y',y''$ are $c'$-close, then $y,y''$ are $(c+c')$-close; and an admissible map preserves $c$-closeness. Let $B$ be finite.

(a) $1$ is transportable: take $E=Z$, $\Phi=\Psi=\mathrm{id}$. Let $g,h$ be transportable. Then $\det(gh)\in\W^\times$, and $L_ig$ is nondegenerate, since $\overline{L_ig}=\bar L_i\bar g$ with $\bar g$ invertible. Given $Z,L_i,a_i$, transportability of $h$ for $(Z,(L_ig)_i)$ gives $E_1$ and, for $\varepsilon>0$, $(\Phi_1,\Psi_1)$ with $\Phi_1\xi(E_1,L_ig,a_i)$ $\frac\varepsilon2$-close to $\xi(Z,L_igh,a_i)$; transportability of $g$ for $(E_1,(L_i)_i)$ gives $E$ and $(\Phi_2,\Psi_2)$ with $\Phi_2\xi(E,L_i,a_i)$ $\frac\varepsilon2$-close to $\xi(E_1,L_ig,a_i)$.

Then $(\Phi_1\Phi_2,\Psi_2\Psi_1)$ is admissible, and $\Phi_1\Phi_2\xi(E,L_i,a_i)$ is $\varepsilon$-close to $\xi(Z,L_igh,a_i)$. So $gh$ is transportable; $E$ depends only on $Z$ and the $L_i$.

(b) If $g$ is transportable and $h\equiv g\bmod p^n$, then $(\det h)_0=(\det g)_0\ne0$, so $\det h\in\W^\times$, and $L_ih\equiv L_ig\bmod p^n$, so $\xi(Z,L_ih,a_i)=\xi(Z,L_ig,a_i)$ by (T1). The data $E,\Phi,\Psi$ for $g$ serve for $h$.

(c) $T=T_{ab}(c)$ with $c\in\Z$ is transportable: $\det T=1$, $E=TZ$ is jointly uniform by Lemma~\ref{rp:lem:unif}(1) ($T$ is invertible over $\Z$), and $\xi(TZ,L_i,a_i)=\xi(Z,L_iT,a_i)$ by (R2); take $\Phi=\Psi=\mathrm{id}$.

(d) $D=D_l(t)$ with $t\in K^\times$ is transportable: $\det D=[t]\in\W^\times$. Take $E=Z$ and the family $(h_{D',t})$ of (T2) for $(Z,l)$. Since $L_iD$ is $L_i$ with the column $l$ multiplied by $[t]$, (T2) gives $c_i$ with $h_{D',t}\cdot\xi(Z,L_i,a_i)$ and $\xi(Z,L_iD,a_i)$ $c_i/p^{D'}$-close for large $D'$. Given $\varepsilon>0$ choose $D'$ with $c_i/p^{D'}\le\varepsilon$ for all $i$, and let $\Phi,\Psi$ be the actions of $h_{D',t}$ and $h_{D',t}^{-1}$.

By (a)--(d) and Lemma~\ref{rp:lem:SL} (with $o=n$), every $g$ with $\det g=1$ is transportable.

\emph{Step 2: (R6).} Let $Z$ be indexed by $A$, $w\in\W^{\Sigma\times A}$ nondegenerate, and $L_i\in\W^{\Sigma_i\times\Sigma}$ nondegenerate with weights $a_i$. Let $i,g$ be as in Lemma~\ref{rp:lem:complete}, and $V$ a single coordinate with $(Z,V)$ jointly uniform, from (T3) with $Z'=Z$ and $B=\{\ast\}$.

Define $0/1$ matrices $\Pi\in\Z^{\Sigma\times(A\sqcup\{\ast\})}$ and $\Pi'\in\Z^{A\times(A\sqcup\{\ast\})}$ by $\Pi_{\alpha,x}=[x=i(\alpha)]$ and $\Pi'_{y,x}=[x=y]$. The covectors of $g$ at $i(\Sigma)$ give
\[
 \Pi g=w\,\Pi' .
\]
The matrices $L_i\Pi$ are nondegenerate (their columns $i(\alpha)$ are the columns of $L_i$, the others vanish). Transportability of $g$ for $(Z,V)$ and $(L_i\Pi)_i$ gives a jointly uniform $E$ indexed by $A\sqcup\{\ast\}$ and, for $\varepsilon>0$, admissible $(\Phi,\Psi)$ with $\Phi\,\xi(E,L_i\Pi,a_i)$ $\varepsilon$-close to $\xi((Z,V),L_i\Pi g,a_i)$. By (R2), since $\Pi'(Z,V)=Z$ and $\Pi E=(E_{i(\alpha)})_{\alpha\in\Sigma}=:E'$ are jointly uniform,
\[
 \xi\bigl((Z,V),L_i\Pi g,a_i\bigr)=\xi\bigl((Z,V),L_iw\Pi',a_i\bigr)=\xi(Z,L_iw,a_i),\qquad \xi(E,L_i\Pi,a_i)=\xi(E',L_i,a_i).
\]
Hence $E'$, indexed by $\Sigma$, satisfies (R6).
\end{proof}

A square matrix $g\in\W^{B\times B}$ \emph{fixes $\zeta$ at the weight $b$} (on $B\times\{0,\dots,n-1\}$) if $\det g\in\W^\times$ and $\xi(E,g,b)=\zeta(E,b)$ for every jointly uniform $E$ indexed by $B$; let $\mathcal Q_b$ be the set of these matrices. For $g$ with $\det g\in\W^\times$ and nondegenerate $M$ with covectors $B$, $gM$ is nondegenerate, as $\overline{gM}=\bar g\bar M$ with $\bar g$ invertible.

\begin{lemma}[Identities]\label{rp:lem:R2}
Let $(\zeta,\xi)$ satisfy the additivity $\zeta(E,a+a')=\zeta(E,a)\boxplus\zeta(E,a')$, the homogeneity $\zeta(E,ta)=t\cdot\zeta(E,a)$, the Gram identity, the normality and the restriction identity $\zeta(E,a)=\zeta(E\circ\iota,a\circ\iota)$ of (R1), the base identity $\xi(E,1,a)=\zeta(E,a)$, the pull identity and the equivariance of (R2), and (T1)--(T4). Then $(\zeta,\xi)$ satisfies (R2) and (R6).
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:transport}, (R6) holds. Fix $Z$ indexed by $A$, nondegenerate $w$ with covectors $\sigma$, and nondegenerate $L_i$ with columns $\sigma$ and weights $a_i$ ($i\le m$), and let $E$ be as in (R6). For $\varepsilon>0$ and the corresponding $(\Phi,\Psi)$, Lemma~\ref{rp:lem:inner}(4) below gives
\begin{equation}\label{rp:eq:R6dist}
 \operatorname{dist}\bigl(\Phi\,\xi(E,L_i,a_i),\ \xi(Z,L_iw,a_i)\bigr)\le\varepsilon\qquad(i\le m).
\end{equation}
By Lemma~\ref{rp:lem:inner}(6) below, $\Phi$ is an isometry with $\Phi0=0$, $\Phi(t\cdot y)=t\cdot\Phi y$ and $\Phi(y\boxplus y')=\Phi y\boxplus\Phi y'$; so it preserves $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$, and it preserves laws (Lemma~\ref{rp:lem:monotone}).

\emph{Step 1: additivity, homogeneity, Gram identity, normality.} Take $m=3$, $L_i=1$, $(a_1,a_2,a_3)=(a,a',a+a')$, and $y_i=\xi(Z,w,a_i)$. Then $\xi(E,1,a_i)=\zeta(E,a_i)$ and $\zeta(E,a+a')=\zeta(E,a)\boxplus\zeta(E,a')$ by the additivity; by \eqref{rp:eq:R6dist} and ($\Phi$2),
\[
 \operatorname{dist}(y_3,y_1\boxplus y_2)\le\operatorname{dist}\bigl(y_3,\Phi\zeta(E,a+a')\bigr)+\operatorname{dist}\bigl(\Phi\zeta(E,a)\boxplus\Phi\zeta(E,a'),y_1\boxplus y_2\bigr)\le3\varepsilon .
\]
Hence $\xi(Z,w,a+a')=\xi(Z,w,a)\boxplus\xi(Z,w,a')$. With $(a_1,a_2)=(a,ta)$ and ($\Phi$1), $\operatorname{dist}(\xi(Z,w,ta),t\cdot\xi(Z,w,a))\le(1+t)\varepsilon$. With $(a_1,a_2)=(a,a')$, since $\langle\cdot,\cdot\rangle$ is continuous,
\[
 \langle\xi(Z,w,a),\xi(Z,w,a')\rangle=\lim_{\varepsilon\to0}\langle\Phi\zeta(E,a),\Phi\zeta(E,a')\rangle=\langle\zeta(E,a),\zeta(E,a')\rangle=\sum_{x,y}a_xG_\kappa(x,y)a'_y .
\]
For normality let $v=\|\zeta(E,a)\|^2$; $E$ does not depend on $\varepsilon$. The coupling $\nu_{x,y}$ has marginals $\operatorname{law}(x)$, $\operatorname{law}(y)$, so the quadratic Wasserstein distance satisfies $W_2(\operatorname{law}x,\operatorname{law}y)\le\operatorname{dist}(x,y)$. As $\operatorname{law}(\Phi\zeta(E,a))=\operatorname{law}(\zeta(E,a))=\mathcal N(0,v)$ by the normality,
\[
 W_2\bigl(\operatorname{law}\xi(Z,w,a),\mathcal N(0,v)\bigr)\le\varepsilon\quad\forall\varepsilon>0\ \Longrightarrow\ \operatorname{law}\xi(Z,w,a)=\mathcal N(0,v),\quad \|\xi(Z,w,a)\|^2=v .
\]

\emph{Step 2: restriction.} Let $\iota:\tau\to\sigma$ be injective, $a$ vanish outside $\iota(\tau)\times\{0,\dots,n-1\}$, and $P_\iota\in\Z^{\tau\times\sigma}$, $(P_\iota)_{t,\alpha}=[\alpha=\iota(t)]$; it is nondegenerate, $P_\iota w=w\circ\iota$ and $P_\iota E=E\circ\iota$. Take $L_1=1$, $a_1=a$, $L_2=P_\iota$, $a_2=a\circ\iota$. By the pull and base identities and the restriction identity $\zeta(E,a)=\zeta(E\circ\iota,a\circ\iota)$ of (R1),
\[
 \xi(E,P_\iota,a\circ\iota)=\xi(E\circ\iota,1,a\circ\iota)=\zeta(E\circ\iota,a\circ\iota)=\zeta(E,a)=\xi(E,1,a),
\]
so \eqref{rp:eq:R6dist} gives $\operatorname{dist}(\xi(Z,w,a),\xi(Z,w\circ\iota,a\circ\iota))\le2\varepsilon$. Consequently $\xi(Z,M,a)=\xi(Z,M',a)$ whenever $M_\alpha=M'_\alpha$ for all covectors $\alpha$ with $a_{\alpha,\cdot}\ne0$: if $a\ne0$, then for $\tau=\{\alpha:\ a_{\alpha,\cdot}\ne0\}\ne\emptyset$ and the inclusion $\iota:\tau\to\sigma$, $M\circ\iota=M'\circ\iota$ is nondegenerate (its covectors are covectors of $M$), and the above gives
\[
 \xi(Z,M,a)=\xi(Z,M\circ\iota,a\circ\iota)=\xi(Z,M'\circ\iota,a\circ\iota)=\xi(Z,M',a).
\]
For $a=0$, by the homogeneity of Step~1 with $t=0$, $\xi(Z,M,0)=0\cdot\xi(Z,M,0)=0$.

\emph{Step 3: the sets $\mathcal Q_b$.} (a) If $g\in\mathcal Q_b$, then $\xi(Z,gM,b)=\xi(Z,M,b)$ for all $Z$ and nondegenerate $M$ with covectors $B$: take $w=M$, $L_1=1$, $L_2=g$, $a_1=a_2=b$; then
\[
 \xi(E,g,b)=\zeta(E,b)=\xi(E,1,b),
\]
and \eqref{rp:eq:R6dist} gives $\operatorname{dist}(\xi(Z,gM,b),\xi(Z,M,b))\le2\varepsilon$. (b) $1\in\mathcal Q_b$; if $g,h\in\mathcal Q_b$, then $\xi(E,gh,b)=\xi(E,h,b)=\zeta(E,b)$ by (a), so $gh\in\mathcal Q_b$; if $g\in\mathcal Q_b$, $h\equiv g\bmod p^n$, then $h\in\mathcal Q_b$ by (T1). (c) $D_l(t)\in\mathcal Q_b$ for $l\in B$, $t\in K^\times$: for the torus family $(h_{D,t})$ of (T2) for $(E,l)$, $h_{D,t}\cdot\xi(E,1,b)=h_{D,t}\cdot\zeta(E,b)=\zeta(E,b)$ and $\xi(E,D_l(t),b)$ are $c/p^D$-close for large $D$, so their distance vanishes. (d) Let $\alpha\ne\gamma$, $i\ge0$, $b_\alpha^{\ge l+i}\le b_\gamma^{\ge l}$ for all $l$, and $c\in\Z$.

By the pull and base identities and (T4), $T=T_{\alpha\gamma}(p^ic)$ satisfies $\xi(E,T,b)=\zeta(TE,b)=\zeta(E,b)$, and $\det T=1$; so $T\in\mathcal Q_b$.

\emph{Step 4: shears.} Let $\alpha,\gamma,i,b$ be as in (d). For $t\in K^\times$ and $k\ge0$,
\[
 T_{\alpha\gamma}(p^{i+k}[t])=D_\alpha(t)T_{\alpha\gamma}(p^{i+k})D_\alpha(t^{-1})\in\mathcal Q_b
\]
by (b)--(d), as $b_\alpha^{\ge l+i+k}\le b_\alpha^{\ge l+i}\le b_\gamma^{\ge l}$. For $\chi\in\W$ write $\chi\equiv\sum_{k<n}p^k[t_k]\bmod p^n$; then
\[
 T_{\alpha\gamma}(p^i\chi)\equiv\prod_{k<n,\ t_k\ne0}T_{\alpha\gamma}(p^{i+k}[t_k])\bmod p^n ,
\]
so $T_{\alpha\gamma}(p^i\chi)\in\mathcal Q_b$ by (b). Since $M+p^i\chi e_\alpha M_\gamma=T_{\alpha\gamma}(p^i\chi)M$, (a) gives the shear identity of (R2). If $b_{\alpha,j}=b_{\gamma,j}$ for all $j$, then (d) applies to $(\alpha,\gamma)$ and $(\gamma,\alpha)$ with $i=0$, so $T_{\alpha\gamma}(x),T_{\gamma\alpha}(x)\in\mathcal Q_b$ for $x\in\W$, and by the identity in the proof of Lemma~\ref{rp:lem:SL} the diagonal matrix $d_{\alpha\gamma}(u)$ with entries $u$ at $\alpha$, $u^{-1}$ at $\gamma$ and $1$ elsewhere lies in $\mathcal Q_b$ for $u\in\W^\times$.

\emph{Step 5: scaling of covectors by units.} By (a) it suffices to show $\operatorname{diag}(u)\in\mathcal Q_a$ for $u\in(\W^\times)^\sigma$ and every $a$. Let $E$ be indexed by $\sigma$, $N\ge1$, and $V=(V_{\beta,k})$ indexed by $\sigma\times\{1,\dots,N\}$ with $(E,V)$ jointly uniform ((T3) with $Z=Z'=E$). On the covectors $\sigma\sqcup\sigma\times\{1,\dots,N\}$ let
\[
 \Delta=\operatorname{diag}\bigl(u_\beta;\ u_\beta^{-1}\ \text{at }(\beta,k)\bigr),\qquad b_k=a\ \text{on }\sigma,\ a_\beta\ \text{on }(\beta,k),\ 0\ \text{elsewhere},
\]
and $a^{(0)}=(a,0)$, $a^{(1)}=(0,(\frac1Na_\beta)_{(\beta,k)})$, so that $\frac1N\sum_kb_k=a^{(0)}+a^{(1)}$. The covectors of $\Delta$ and of $\prod_\beta d_{\beta,(\beta,k)}(u_\beta)\in\mathcal Q_{b_k}$ (Step 4) agree on the support of $b_k$; by Steps 2 and 3,
\[
 \xi((E,V),\Delta,b_k)=\zeta((E,V),b_k)=\xi((E,V),1,b_k).
\]
By Step 1 (additivity in $k$, homogeneity with $t=\frac1N$, additivity in $a^{(0)}+a^{(1)}$),
\[
 X\boxplus Y=\xi\bigl((E,V),\Delta,a^{(0)}+a^{(1)}\bigr)=\xi\bigl((E,V),1,a^{(0)}+a^{(1)}\bigr)=X'\boxplus Y',
\]
with $X=\xi((E,V),\Delta,a^{(0)})$, $Y=\xi((E,V),\Delta,a^{(1)})$ and $X',Y'$ the same with $1$ in place of $\Delta$. By Step 2 and the pull identity for the projection $\Pi\in\Z^{\sigma\times(\sigma\sqcup\sigma\times\{1,\dots,N\})}$ to $\sigma$, $X=\xi((E,V),\operatorname{diag}(u)\Pi,a)=\xi(E,\operatorname{diag}(u),a)$ and $X'=\zeta(E,a)$. Since $G_\kappa$ vanishes between distinct covectors, Step 1 gives
\[
 \|Y\|^2=\|Y'\|^2=\sum_{k=1}^N\frac1{N^2}\sum_{x,y}a_xG_\kappa(x,y)a_y=\frac{\|\zeta(E,a)\|^2}N .
\]
By ($\Phi$2) with $X\boxplus0=X$ (Lemma~\ref{rp:lem:inner}(2) below),
\[
 \operatorname{dist}\bigl(\xi(E,\operatorname{diag}(u),a),\zeta(E,a)\bigr)\le\operatorname{dist}(X,X\boxplus Y)+\operatorname{dist}(X'\boxplus Y',X')\le\|Y\|+\|Y'\|=\frac{2\|\zeta(E,a)\|}{\sqrt N},
\]
which tends to $0$ as $N\to\infty$. So $\operatorname{diag}(u)\in\mathcal Q_a$, which is \eqref{eq:Runit}.
\end{proof}

\subsection{The Lipschitz bound and the barycentres}\label{rp:sss:R3R5}
We prove (R3) from (R1), (R2), (T1), (T3) (Proposition~\ref{rp:prop:R3}) and (R5) from (R2), (R4), (I1), (I2) (Proposition~\ref{rp:prop:R5}). We first add four rules to the calculus of points of \S\ref{rp:sss:points}.

Let $\mathcal M$ be a filtered space. For points $y_1,\dots,y_m$ put $\boxplus_{i=1}^my_i=y_1\boxplus\bigl(\boxplus_{i=2}^my_i\bigr)$, with $\boxplus_{i=1}^0y_i=0$. Two points $x,y$ are $c$-close as in \S\ref{sssec:engine}: $x_{\ge a}\subseteq y_{\ge a-c}$ and $y_{\ge a}\subseteq x_{\ge a-c}$ for all $a\in\R$.

\begin{lemma}[Calculus of points]\label{rp:lem:inner}
Let $x,y,z,y_i,y'_i$ be points of $\mathcal M$ and $a,b,t_i\ge0$.
\begin{enumerate}
\item $\langle x,y\rangle=\langle y,x\rangle$, $\langle x,a\cdot y\rangle=a\langle x,y\rangle$, $\|a\cdot x\|=a\|x\|$ and $\operatorname{dist}(a\cdot x,b\cdot x)=|a-b|\,\|x\|$.
\item $x\boxplus y=y\boxplus x$, $x\boxplus0=x$ and $a\cdot x\boxplus b\cdot x=(a+b)\cdot x$.
\item $\|x\boxplus y\|^2=\|x\|^2+\|y\|^2+2\langle x,y\rangle$ and $\langle z,x\rangle+\langle z,y\rangle\le\langle z,x\boxplus y\rangle$.
\item If $x,y$ are $c$-close, then $\operatorname{dist}(x,y)\le c$.
\item $\operatorname{dist}\bigl(\boxplus_{i=1}^mt_i\cdot y_i,\boxplus_{i=1}^mt_i\cdot y'_i\bigr)\le\sum_{i=1}^mt_i\operatorname{dist}(y_i,y'_i)$.
\item If $\phi:\mathfrak L\to\mathfrak L'$ is a lattice homomorphism into the lattice of a filtered space $\mathcal M'$ with $\lambda'\circ\phi=\lambda$, then $\phi_*$ is an isometry, $\phi_*0=0$, $\phi_*(a\cdot x)=a\cdot\phi_*x$, $\phi_*(x\boxplus y)=\phi_*x\boxplus\phi_*y$, and $\phi_*x,\phi_*y$ are $c$-close if $x,y$ are.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Symmetry is the swap symmetry of Lemma~\ref{rp:lem:coupling} with Lemma~\ref{rp:lem:metric}(5). For $a>0$, $\nu_{x,a\cdot y}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(u,av)$, so $\langle x,a\cdot y\rangle=\int u\,av\,d\nu_{x,y}=a\langle x,y\rangle$; for $a=0$ both sides vanish since $\nu_{x,0}=\operatorname{law}(x)\otimes\delta_0$.

For $a,b>0$, $\nu_{a\cdot x,b\cdot x}$ is the image of $\operatorname{law}(x)$ under $u\mapsto(au,bu)$, so $\operatorname{dist}(a\cdot x,b\cdot x)^2=(a-b)^2\int u^2\,d\operatorname{law}(x)=(a-b)^2\|x\|^2$; if $b=0$,
\[
 \operatorname{dist}(a\cdot x,0)^2=\int u^2\,d\operatorname{law}(a\cdot x)=a^2\|x\|^2.
\]
This also gives $\|a\cdot x\|=a\|x\|$.

(2) Inequality \eqref{rp:eq:CN} is symmetric in $x,y$, so $m(x,y)=m(y,x)$ by Lemma~\ref{rp:lem:midpoint}(2). Let $x$ be step-finite and $a,b>0$. For $c,s\in\R$, $(a+b)\max(s/a,(c-s)/b)\ge s+(c-s)=c$, with equality for $s=ac/(a+b)$; hence
\[
 (a\cdot x+b\cdot x)_{\ge c}=\bigvee_sx_{\ge s/a}\wedge x_{\ge(c-s)/b}=\bigvee_sx_{\ge\max(s/a,(c-s)/b)}=x_{\ge c/(a+b)}=((a+b)\cdot x)_{\ge c},
\]
and $(x+0)_{\ge c}=\bigvee_{s\ge c}x_{\ge s}=x_{\ge c}$. By Proposition~\ref{rp:prop:points}(1), $a\cdot x\boxplus b\cdot x=(a+b)\cdot x$ and $x\boxplus0=x$ for step-finite $x$ (for $a=0$ or $b=0$ use $0\cdot x=0$). For a general point $x$ take step-finite $x_k\to x$ (Lemma~\ref{rp:lem:densecomplete}); by ($\Phi$1) and ($\Phi$2) both sides are continuous in $x$.

(3) For step-finite $x,y$ this is Lemma~\ref{rp:lem:sum}(3) and Lemma~\ref{rp:lem:superadd}(3), as $x\boxplus y=x+y$. The functions $\|\cdot\|=\operatorname{dist}(\cdot,0)$ and $\langle\cdot,\cdot\rangle$ are continuous, and $\boxplus$ is continuous by ($\Phi$2); approximate $x,y$ by step-finite points.

(4) By Lemma~\ref{rp:lem:metric}(1), $\nu_{x,y}(\{u\ge a,\ v<a-c\})=\operatorname{rel}(x_{\ge a},y_{\ge a-c})=0$ for all $a$. If $u-v>c$, some rational $a$ satisfies $v+c<a\le u$; so $\nu_{x,y}(\{u-v>c\})=0$, and likewise $\nu_{x,y}(\{v-u>c\})=0$ by the swap symmetry. Hence $|u-v|\le c$ $\nu_{x,y}$-almost everywhere, and
\[
 \operatorname{dist}(x,y)^2=\int(u-v)^2\,d\nu_{x,y}\le c^2.
\]

(5) Induction on $m$. For $m=0$ both sums are $0$ and both sides vanish. For $m\ge1$ put $B=\boxplus_{i=2}^mt_i\cdot y_i$ and $B'=\boxplus_{i=2}^mt_i\cdot y'_i$, iterated sums of $m-1$ terms. By ($\Phi$2), ($\Phi$1) (also for $t_1=0$) and the induction hypothesis for $(y_i,y'_i,t_i)_{2\le i\le m}$,
\[
 \operatorname{dist}\bigl(t_1\cdot y_1\boxplus B,t_1\cdot y'_1\boxplus B'\bigr)\le\operatorname{dist}(t_1\cdot y_1,t_1\cdot y'_1)+\operatorname{dist}(B,B')\le t_1\operatorname{dist}(y_1,y'_1)+\sum_{i=2}^mt_i\operatorname{dist}(y_i,y'_i).
\]

(6) $\phi_*$ maps points to points (Lemma~\ref{rp:lem:monotone}) and is an isometry by the last assertion of Lemma~\ref{rp:lem:coupling}; $\phi(W)=W'$, $\phi(0)=0$ give $\phi_*0=0$, and the scaling is Lemma~\ref{rp:lem:monotone}. If $x,y$ are $c$-close, then monotonicity of $\phi$ gives, for all $a\in\R$,
\[
 (\phi_*x)_{\ge a}=\phi(x_{\ge a})\le\phi(y_{\ge a-c})=(\phi_*y)_{\ge a-c},\qquad(\phi_*y)_{\ge a}=\phi(y_{\ge a})\le\phi(x_{\ge a-c})=(\phi_*x)_{\ge a-c},
\]
so $\phi_*x,\phi_*y$ are $c$-close. For step-finite $x,y$ the join defining $(x+y)_{\ge c}$ has finitely many distinct terms, and $\phi$ preserves finite joins and meets, so $\phi_*(x+y)=\phi_*x+\phi_*y$; by Proposition~\ref{rp:prop:points}(1), $\phi_*(x\boxplus y)=\phi_*x\boxplus\phi_*y$. For general $x,y$ approximate by step-finite points (Lemma~\ref{rp:lem:densecomplete}) and use ($\Phi$2) and the isometry.
\end{proof}

\begin{lemma}[Rigidity]\label{rp:lem:rigid}
Let $h,z,V$ be points, $c\ge0$ and $\kappa\in\R$ with
\[
 (c+2)\|z\|^2-\kappa\le\langle h,z\rangle,\qquad \operatorname{dist}(h,V)\le c\|z\|,\qquad \langle z,V\rangle=2\|z\|^2-\kappa .
\]
Then $h=c\cdot z\boxplus V$ and $\operatorname{dist}(h,(c+2)\cdot z)^2\le\operatorname{dist}(V,2\cdot z)^2=\|V\|^2+4\|z\|^2-4\langle z,V\rangle$.
\end{lemma}

\begin{proof}
Put $y=c\cdot z\boxplus V$. By Lemma~\ref{rp:lem:inner}(1), (3),
\[
 \|y\|^2=c^2\|z\|^2+\|V\|^2+2c\langle z,V\rangle,\qquad \langle h,y\rangle\ge c\langle h,z\rangle+\langle h,V\rangle,
\]
\[
 2\langle h,V\rangle=\|h\|^2+\|V\|^2-\operatorname{dist}(h,V)^2\ge\|h\|^2+\|V\|^2-c^2\|z\|^2 .
\]
Hence
\[
 \operatorname{dist}(h,y)^2=\|h\|^2+\|y\|^2-2\langle h,y\rangle\le2c^2\|z\|^2+2c\bigl(2\|z\|^2-\kappa\bigr)-2c\bigl((c+2)\|z\|^2-\kappa\bigr)=0 .
\]
By Lemma~\ref{rp:lem:inner}(2), $(c+2)\cdot z=c\cdot z\boxplus2\cdot z$, so ($\Phi$2) gives
\[
 \operatorname{dist}(h,(c+2)\cdot z)\le\operatorname{dist}(V,2\cdot z).
\]
The last identity is the definition of $\langle\cdot,\cdot\rangle$ with Lemma~\ref{rp:lem:inner}(1).
\end{proof}

From now on $(\zeta,\xi)$ is a functor with values in $\mathcal F=\mathcal P(\mathfrak W)$, $\mathfrak W$ a filtered space over $K=\overline\F_p$. For a vector $v\in\W^A$ and a symbol $\rho$, $[v]_\rho$ is the matrix with a singleton first index set with covector $\rho$ and entries $v$, and $\delta_j$ is the weight $1$ at $(\rho,j)$; $[v]_\rho$ is nondegenerate if and only if $v_0\ne0$.

For $\alpha\in A$, $e_\alpha\in\W^A$ is the unit vector. We read the restriction identity of (R2) for injective maps $\iota:\tau\to\sigma$ of target sets, as in \S\ref{sssec:engine}: $\xi(Z,M,a)=\xi(Z,M\circ\iota,a\circ\iota)$ if $a$ vanishes outside $\iota(\tau)\times\{0,\dots,n-1\}$. By the additivity and homogeneity identities of (R2) and induction on $m$, for nondegenerate $M$, weights $a^{(1)},\dots,a^{(m)}$ and $t\ge0$,
\begin{equation}\label{rp:eq:split}
 \xi\Bigl(Z,M,\sum_{i=1}^ma^{(i)}\Bigr)=\boxplus_{i=1}^m\xi\bigl(Z,M,a^{(i)}\bigr),\qquad \xi\bigl(Z,M,t\,\delta_{(\alpha,j)}\bigr)=t\cdot\xi\bigl(Z,[M_\alpha]_\alpha,\delta_j\bigr),
\end{equation}
where $\delta_{(\alpha,j)}$ is the weight $1$ at $(\alpha,j)$ and the second identity uses restriction; for $m=0$ the left side is $\xi(Z,M,0)=0\cdot\xi(Z,M,0)=0$. Moreover, by the Gram identity of (R2), for weights $a,b$,
\begin{equation}\label{rp:eq:gramdist}
 \operatorname{dist}\bigl(\xi(Z,M,a),\xi(Z,M,b)\bigr)^2=\sum_{x,y}(a-b)_xG_\kappa(x,y)(a-b)_y .
\end{equation}

\begin{lemma}[Averaging]\label{rp:lem:average}
Assume (R2). Let $Z$ be jointly uniform and indexed by $A$, $L$ a finite set, $k:L\to A$, $c:L\to\{0,\dots,n-1\}$, $t:L\to K$, and
\[
 r=\sum_{l\in L}r_l,\qquad r_l=p^{c_l}[t_l]\,e_{k_l}\in\W^A,
\]
with $r_0\ne0$. Let $N\ge1$, $B=\{1,\dots,N\}\times L$, and $V$ indexed by $B$ with $(Z,V)$ jointly uniform. On the columns $A\sqcup B$ write $(r,0)$ and $(r_l,e_b)$ for the vectors with the given parts. For $j<n$ and $1\le i\le N$ put
\[
 x_i=\xi\Bigl((Z,V),\Bigl[\Bigl(0,\sum_{l}e_{(i,l)}\Bigr)\Bigr]_{\ast},\delta_j\Bigr)\boxplus\boxplus_{l\in L}\xi\bigl((Z,V),[(r_l,e_{(i,l)})]_{(i,l)},\delta_j\bigr).
\]
Then
\[
 \operatorname{dist}\Bigl(\xi(Z,[r]_\ast,\delta_j),\ \boxplus_{i=1}^N\tfrac1N\cdot x_i\Bigr)^2=\frac{|L|\,(j+1)\,\kappa}{N}.
\]
\end{lemma}

\begin{proof}
Let $M$ have covectors $\sigma=\{\ast\}\sqcup B$, columns $A\sqcup B$, $M_\ast=(r,0)$ and $M_{(i,l)}=(r_l,e_{(i,l)})$. It is nondegenerate: if $g_\ast(M_\ast)_0+\sum_bg_b(M_b)_0=0$ over $K$, the columns $B$ give $g_b=0$, and then $g_\ast r_0=0$ gives $g_\ast=0$. Let $b_i$ be the weight $1$ at $(\rho,j)$ for $\rho\in\tau_i=\{\ast\}\cup\{i\}\times L$ and $0$ elsewhere.

\emph{Claim: $x_i=\xi((Z,V),M,b_i)$.} By restriction, $\xi((Z,V),M,b_i)=\xi((Z,V),M|_{\tau_i},b_i|_{\tau_i})$. On $\tau_i$ all covectors carry the same weight, so the shear identity of (R2) with exponent $0$ applies in both directions with every $\chi\in\W$.

Adding $-M_{(i,l)}$ to the covector $\ast$ for all $l$ gives the covector $(r-\sum_lr_l,-\sum_le_{(i,l)})=(0,-\sum_le_{(i,l)})$, and \eqref{eq:Runit} with the unit $-1$ on this covector gives the matrix $G_i$ with covectors $(0,\sum_le_{(i,l)})$ at $\ast$ and $M_{(i,l)}$ at $(i,l)$.

Then \eqref{rp:eq:split} for $G_i$ and the decomposition $b_i|_{\tau_i}=\delta_{(\ast,j)}+\sum_l\delta_{((i,l),j)}$, with the sum over $L$ in the order used for $x_i$, gives $x_i$.

\emph{Comparison.} Let $\Pi\in\Z^{A\times(A\sqcup B)}$ be the projection; $\Pi(Z,V)=Z$. By the pull identity and restriction,
\[
 \xi(Z,[r]_\ast,\delta_j)=\xi\bigl((Z,V),[r]_\ast\Pi,\delta_j\bigr)=\xi\bigl((Z,V),[(r,0)]_\ast,\delta_j\bigr)=\xi\bigl((Z,V),M,\delta_{(\ast,j)}\bigr).
\]
By \eqref{rp:eq:split} and homogeneity, $\boxplus_i\frac1N\cdot x_i=\xi((Z,V),M,b)$ with
\[
 b=\sum_i\frac1Nb_i=\delta_{(\ast,j)}+\frac1N\sum_{\rho\in B}\delta_{(\rho,j)}.
\]
By \eqref{rp:eq:gramdist} and $G_\kappa((\rho,j),(\rho',j))=[\rho=\rho'](j+1)\kappa$, the squared distance is $|B|N^{-2}(j+1)\kappa=|L|(j+1)\kappa/N$.
\end{proof}

\begin{lemma}[One digit]\label{rp:lem:leaf}
Assume (R1) with the constants $\kappa_1,l_1$, and (R2). Let $Z,Z'$ be indexed by $A$ and $V$ by $B$, with $(Z,V)$ and $(Z',V)$ jointly uniform, and let $b\in B$ be such that some family is a torus family both for $((Z,V),b)$ and for $((Z',V),b)$. For $k\in A$, $c\in\{0,\dots,n-1\}$, $t\in K$, $j<n$ and $v=(p^c[t]e_k,e_b)\in\W^{A\sqcup B}$,
\[
 \operatorname{dist}\bigl(\xi((Z,V),[v]_\rho,\delta_j),\ \xi((Z',V),[v]_\rho,\delta_j)\bigr)\le4l_1\sqrt{H(Z_k-Z'_k)} .
\]
\end{lemma}

\begin{proof}
For an integer covector $L\in\Z^{A\sqcup B}$ with $L(Z,V)$ uniform, the pull and base identities of (R2) give $\xi((Z,V),[L]_\rho,\delta_j)=\xi(L(Z,V),1,\delta_j)=\zeta(L(Z,V),\delta_j)$, the single coordinate indexed by $\rho$. If $t=0$, take $L=e_b$: both sides equal $\zeta(V_b,\delta_j)$. Let $t\ne0$ and $L=(p^ce_k,e_b)$.

Since $V_b$ is uniform and independent of $Z_k$ and of $Z'_k$, $L(Z,V)=V_b+p^cZ_k$ and $L(Z',V)=V_b+p^cZ'_k$ are uniform, and by the bound of (R1) with $a=\delta_j$, $a^{\ge0}=1$,
\[
 \operatorname{dist}(y,y')\le4l_1\sqrt{H\bigl(p^c(Z_k-Z'_k)\bigr)}\le4l_1\sqrt{H(Z_k-Z'_k)},
\]
with $y=\xi((Z,V),[L]_\rho,\delta_j)$ and $y'=\xi((Z',V),[L]_\rho,\delta_j)$, as the entropy of a function of $Z_k-Z'_k$ is at most $H(Z_k-Z'_k)$. Now $[L]_\rho D_b(t^{-1})=[t^{-1}]\,[v]_\rho$, as $[t^{-1}][t]=1$; by \eqref{eq:Runit}, $\xi((Z,V),[L]_\rho D_b(t^{-1}),\delta_j)=\xi((Z,V),[v]_\rho,\delta_j)$, and likewise for $Z'$.

Let $(h_{D,s})$ be the common torus family. There are $C,D_0$ such that $h_{D,t^{-1}}\cdot y$ and $\xi((Z,V),[v]_\rho,\delta_j)$, and $h_{D,t^{-1}}\cdot y'$ and $\xi((Z',V),[v]_\rho,\delta_j)$, are $C/p^D$-close for $D\ge D_0$. By Lemma~\ref{rp:lem:inner}(4) and since $h_{D,t^{-1}}$ is an isometry (($\Phi$5)),
\[
 \operatorname{dist}\bigl(\xi((Z,V),[v]_\rho,\delta_j),\xi((Z',V),[v]_\rho,\delta_j)\bigr)\le\frac{2C}{p^D}+\operatorname{dist}(y,y')\qquad(D\ge D_0).
\]
Let $D\to\infty$.
\end{proof}

\begin{proposition}[Lipschitz bound]\label{rp:prop:R3}
Let $(\zeta,\xi)$ satisfy (R1) with the constants $\kappa_1,l_1$, (R2), (T1) and (T3). Then (R3) holds with $l=l_1$: for jointly uniform $Z,Z'$ indexed by $A$, nondegenerate $M$ and every $a$,
\[
 \operatorname{dist}\bigl(\xi(Z,M,a),\xi(Z',M,a)\bigr)\le4\,l_1\,n\Bigl(\sum_xa_x\Bigr)\sum_{\alpha\in A}\sqrt{H(Z_\alpha-Z'_\alpha)} .
\]
\end{proposition}

\begin{proof}
\emph{One covector.} Let $v\in\W^A$ with $v_0\ne0$ and $j<n$; we show
\begin{equation}\label{rp:eq:onerow}
 \operatorname{dist}\bigl(\xi(Z,[v]_\ast,\delta_j),\xi(Z',[v]_\ast,\delta_j)\bigr)\le4l_1n\sum_{\alpha\in A}\sqrt{H(Z_\alpha-Z'_\alpha)} .
\end{equation}
Write $v_\alpha\equiv\sum_{c<n}p^c[t_{\alpha,c}]\bmod p^n$ with $t_{\alpha,c}\in K$, and let $L=A\times\{0,\dots,n-1\}$, $k_{(\alpha,c)}=\alpha$, $c_{(\alpha,c)}=c$, $t_{(\alpha,c)}=t_{\alpha,c}$, and $r$ as in Lemma~\ref{rp:lem:average}. Then $r\equiv v\bmod p^n$, so $r_0=v_0\ne0$ and $\xi(Z,[v]_\ast,\delta_j)=\xi(Z,[r]_\ast,\delta_j)$ by (T1); likewise for $Z'$.

Let $N\ge1$ and $B=\{1,\dots,N\}\times L$, and take $V$ from (T3) for $Z,Z',B$. Let $x_i$ be as in Lemma~\ref{rp:lem:average} and $x'_i$ the same points for $(Z',V)$. The first terms of $x_i$ and $x'_i$ agree: by the pull and base identities both equal $\zeta(\sum_lV_{(i,l)},\delta_j)$, as $\sum_lV_{(i,l)}$ is uniform. By Lemma~\ref{rp:lem:leaf} for the remaining terms and Lemma~\ref{rp:lem:inner}(5),
\[
 \operatorname{dist}(x_i,x'_i)\le\sum_{l\in L}4l_1\sqrt{H(Z_{k_l}-Z'_{k_l})}=4l_1n\sum_{\alpha\in A}\sqrt{H(Z_\alpha-Z'_\alpha)}=:\Delta,
\]
and $\operatorname{dist}(\boxplus_i\frac1N\cdot x_i,\boxplus_i\frac1N\cdot x'_i)\le\Delta$. By Lemma~\ref{rp:lem:average} for $Z$ and for $Z'$,
\[
 \operatorname{dist}\bigl(\xi(Z,[v]_\ast,\delta_j),\xi(Z',[v]_\ast,\delta_j)\bigr)\le\Delta+2\sqrt{|L|(j+1)\kappa/N} .
\]
Let $N\to\infty$.

\emph{General $M$.} The covectors of a nondegenerate $M$ have nonzero zeroth components. Write $a=\sum_{x\in S}a_x\delta_x$ over the support $S$ of $a$ in a fixed order. By \eqref{rp:eq:split} for $Z$ and $Z'$, with the same order, Lemma~\ref{rp:lem:inner}(5) and \eqref{rp:eq:onerow} (the index of the covector does not enter its proof),
\[
 \operatorname{dist}\bigl(\xi(Z,M,a),\xi(Z',M,a)\bigr)\le\sum_{(\alpha',j)}a_{\alpha',j}\cdot4l_1n\sum_{\alpha\in A}\sqrt{H(Z_\alpha-Z'_\alpha)} .\qedhere
\]
\end{proof}

For (R5) let $M$ have the covectors $0,1$, $\operatorname{top}=0$, $\operatorname{bot}=1$, so that $T_sM$ has the covectors $M_0+sM_1$, $M_1$; let $j<n$, $\varpi=\varpi^{(j)}$ as in (R5), and $\tilde\varpi_{\alpha,i}=[i=j]+[i+1=j]$ for $\alpha=0,1$.

\begin{lemma}[Two covectors]\label{rp:lem:tworow}
Assume (R2). Let $Z$ be jointly uniform and $M$ nondegenerate with covectors $0,1$.
\begin{enumerate}
\item If $N,N'\in\W$ and $N-N'\in\W^\times$, then $\xi(Z,T_NM,\varpi)\boxplus\xi(Z,T_{N'}M,\varpi)=\xi(Z,T_sM,\tilde\varpi)$ for every $s\in\W$.
\item For $s\in\W$, $y=\xi(Z,T_sM,\varpi)$ and $\tilde y=\xi(Z,T_sM,\tilde\varpi)$: $\|y\|^2=(2j+1)\kappa$, $\langle y,\tilde y\rangle=2\|y\|^2-\kappa$ and $\|\tilde y\|^2+4\|y\|^2-4\langle y,\tilde y\rangle=2\kappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $M''$ have the covectors $M''_0=M_0+NM_1$, $M''_1=M_0+N'M_1$; it is nondegenerate, since $\bigl(\begin{smallmatrix}1&N\\1&N'\end{smallmatrix}\bigr)$ is invertible over $\W$. Let $\varpi^s_{\alpha,i}=\varpi_{1-\alpha,i}$. Since $\varpi_1^{\ge l}=[l\le j-1]\le[l\le j]=\varpi_0^{\ge l}$, the shear identity of (R2) adds $-M''_0$ to the covector $1$ at the weight $\varpi$, and \eqref{eq:Runit} divides the new covector $(N'-N)M_1$ by $N'-N$: $\xi(Z,M'',\varpi)=\xi(Z,T_NM,\varpi)$.

Symmetrically, adding $-M''_1$ to the covector $0$ at the weight $\varpi^s$ and dividing by $N-N'$ gives $\xi(Z,M'',\varpi^s)=\xi(Z,M''',\varpi^s)$ with covectors $M'''_0=M_1$, $M'''_1=M_0+N'M_1$, and restriction along the transposition $\iota$ of $\{0,1\}$ gives $\xi(Z,M''',\varpi^s)=\xi(Z,T_{N'}M,\varpi)$. By additivity, the left side of (1) is $\xi(Z,M'',\varpi+\varpi^s)=\xi(Z,M'',\tilde\varpi)$.

At $\tilde\varpi$ both covectors carry the same weight, so shears with exponent $0$ and every $\chi\in\W$ are allowed in both directions: adding $-M''_0$ to the covector $1$, dividing it by $N'-N$, and adding $(s-N)M_1$ to the covector $0$ gives $T_sM$.

(2) By the Gram identity of (R2), with $g(i,i')=(\min(i,i')+1)\kappa$ and $g(\cdot,-1)=0$:
\[
 \|y\|^2=g(j,j)+g(j-1,j-1)=(2j+1)\kappa,\qquad \langle y,\tilde y\rangle=g(j,j)+2g(j,j-1)+g(j-1,j-1)=(4j+1)\kappa,
\]
\[
 \|\tilde y\|^2=2\bigl(g(j,j)+2g(j,j-1)+g(j-1,j-1)\bigr)=2(4j+1)\kappa,
\]
for $j\ge1$, and $\|y\|^2=\langle y,\tilde y\rangle=\kappa$, $\|\tilde y\|^2=2\kappa$ for $j=0$. In both cases $\langle y,\tilde y\rangle=2\|y\|^2-\kappa$ and $\|\tilde y\|^2+4\|y\|^2-4\langle y,\tilde y\rangle=2\kappa$.
\end{proof}

\begin{proposition}[Barycentres]\label{rp:prop:R5}
Let $(\zeta,\xi)$ satisfy (R2) and (R4), with an interpolation $\mathcal I$ satisfying (I1) and (I2). Then (R5) holds.
\end{proposition}

\begin{proof}
Let $M,j,N_0,\dots,N_{k+1},s,c_v$ be as in (R5), $y_v=\xi(Z,T_{N_v}M,\varpi)$, $u_v=c_v\cdot y_v$, $z=\xi(Z,T_sM,\varpi)$, $h=\mathcal I(\bar N,u;\bar s)$ and $c=\sum_{v\ge2}c_v$, so $\sum_vc_v=c+2$. By Lemma~\ref{rp:lem:tworow}(2), $\|\xi(Z,M',\varpi)\|^2=(2j+1)\kappa$ for every $M'=T_tM$, $t\in\W$ (with $T_0M=M$).

\emph{Inner product.} Apply (R4) to the points $N_0,\dots,N_{k+1}$, the points $u_v$, $B=\{\beta\}$, $\operatorname{top}\beta=0$, $\operatorname{bot}\beta=1$ and $a=\varpi$; here $a_0\bowtie a_1$, since $a_1^{\ge l}=[l\le j-1]\le a_0^{\ge l}=[l\le j]\le a_1^{\ge l}+1$ and $a_0^{\ge l+1}=[l\le j-1]=a_1^{\ge l}$. By Lemma~\ref{rp:lem:inner}(1),
\[
 \begin{gathered}
 \operatorname{dist}(u_v,y_v)=(1-c_v)\|y_v\|=(1-c_v)\|z\|,\\
 c_\kappa(a_0)-c_\kappa(a_1)=(j+1)\kappa-j\kappa=\kappa.
 \end{gathered}
\]
Hence (R4) reads
\[
 (c+2)\|z\|^2-\kappa\le\langle h,z\rangle .
\]

\emph{Distance.} The integers $N_0,N_1$ are distinct modulo $p$, so $N_0-N_1\in\W^\times$, and by Lemma~\ref{rp:lem:tworow}(1), $u_0\boxplus u_1=y_0\boxplus y_1=V$ with $V=\xi(Z,T_sM,\tilde\varpi)$. By (I1), (I2) and Lemma~\ref{rp:lem:inner}(1),
\[
 \operatorname{dist}(h,V)=\operatorname{dist}\bigl(\mathcal I(\bar N,u;\bar s),\mathcal I(\bar N,(u_0,u_1,0,\dots,0);\bar s)\bigr)\le\sum_{v\ge2}\|c_v\cdot y_v\|=c\|z\| .
\]

\emph{Conclusion.} By Lemma~\ref{rp:lem:tworow}(2), $\langle z,V\rangle=2\|z\|^2-\kappa$ and $\|V\|^2+4\|z\|^2-4\langle z,V\rangle=2\kappa$. Lemma~\ref{rp:lem:rigid} gives
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(\bar N,(c_v\cdot y_v)_v;\bar s\bigr),\Bigl(\sum_vc_v\Bigr)\cdot z\Bigr)^2\le2\kappa .\qedhere
\]
\end{proof}

\subsection{The projective interpolation}\label{rp:sss:interp}
We define the finite interpolations and the projective interpolation $\mathcal I$, and we prove the Lipschitz bound of the finite interpolations (Lemma~\ref{rp:lem:Lip}) and, from it, (I1), (I2) and a superadditivity (I3) (Proposition~\ref{rp:prop:interp}). Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$, with lattice $\mathfrak L$. We use the interpolation map again in \S\ref{cv:sss:R4}.

\emph{Polynomials.} Let $S=K[X,Y]$ and $S_n$ its forms of degree $n$ ($S_n=0$ for $n<0$). Put $P_n=W\otimes_KS_n$, identified with $W^{\{0,\dots,n\}}$ through the monomials $X^iY^{n-i}$; a $K$-linear map $S_n\to S_{n'}$ is a matrix over $K$ and acts on $P_n$ coefficientwise. In particular, for $h\in S_d$ the multiplication $f\mapsto hf$, $P_n\to P_{n+d}$, the evaluation $\operatorname{ev}_s:P_n\to W$ at $s=(s_1,s_2)\in K^2\smallsetminus0$, $f\mapsto f(s_1,s_2)$, and the Frobenius twist $F_{\mathfrak q}^*:P_n\to P_{\mathfrak qn}$, $f\mapsto f(X^{\mathfrak q},Y^{\mathfrak q})$ ($\mathfrak q$ a power of $p$), are matrices. For $S'\in\mathfrak L$ write $S'^{(n)}=S'\otimes S_n\in\mathcal D(\{0,\dots,n\})$ (Lemma~\ref{c0:lem:lambda}(5)).

\begin{lemma}[Linear algebra]\label{rp:lem:linalg}
Let
\[
 t\in K^{\kappa\times\iota},\qquad A\in\mathcal D(\iota),\qquad B\in\mathcal D(\kappa),\qquad S'\in\mathfrak L.
\]
\begin{enumerate}
\item $\lambda(A\cap t^{-1}B)=\lambda(A)-\lambda(tA+B)+\lambda(B)$; in particular $\lambda(A)=\lambda(tA)+\lambda(A\cap t^{-1}0)$.
\item If $tr=1$ for some $r\in K^{\iota\times\kappa}$, then $tS'^{\iota}=S'^{\kappa}$. If $u\in K^{\iota\times\mu}$ and $t'u=1$ for some $t'\in K^{\mu\times\iota}$, then $\lambda(uA')=\lambda(A')$ for $A'\in\mathcal D(\mu)$, and $t'(uA'')=A''$ for every subset $A''\subseteq W^\mu$.
\item If $u\in K^{\iota\times\mu}$ is injective over $K$ with image $\ker t$, then $t^{-1}(0)=uW^\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (C5), $\operatorname{rel}(tA+B,B)=\operatorname{rel}(A,t^{-1}B)$; by Lemma~\ref{c0:lem:lambda}(2) the two sides are $\lambda(tA+B)-\lambda(B)$ and $\lambda(A)-\lambda(A\cap t^{-1}B)$. (2) $tS'^\iota\subseteq S'^\kappa$ as $t$ has scalar entries, and $y=t(ry)$. If $t'u=1$, then $u^{-1}0=0$, and (1) gives $\lambda(uA')=\lambda(A')$. (3) Let $C$ be a complement of $\operatorname{im}u$ in $K^\iota$; $t$ is injective on $C$.

There are matrices $u',r$ with $uu'$ the projection onto $\operatorname{im}u$ along $C$ and $rt$ the projection onto $C$ along $\operatorname{im}u$; so $uu'+rt=1$. If $tx=0$, then $x=u(u'x)$; and $tu=0$.
\end{proof}

\emph{Nodes and Taylor coefficients.} A \emph{node set} is a finite set $N\subseteq K$; for $v\in N$ put $l_v=X-vY$, $m_v=Y$. For $s\in\mathbb P^1(K)$ fix a representative $(s_1,s_2)$ and put $l_s=s_2X-s_1Y$, so $\operatorname{ev}_sl_s=0$; for $s\notin N$, $l_s(v,1)\ne0$ for $v\in N$. The forms $l_v^jm_v^{n-j}$ ($0\le j\le n$) are a basis of $S_n$; for $f\in P_n$ let $c^v_j(f)\in W$ be its coordinates, $f=\sum_jc^v_j(f)\,l_v^jm_v^{n-j}$, and $c^v_j(f)=0$ for $j>n$. For $h=\sum_ih_il_v^im_v^{d-i}\in S_d$,
\begin{equation}\label{rp:eq:taylor}
 c^v_j(hf)=\sum_{i\le j}h_i\,c^v_{j-i}(f),\qquad h_0=h(v,1).
\end{equation}
For $r\in\N$ a point $z$ is \emph{$r$-integral} if $z_{\ge a}=z_{\ge\lceil a\rceil}$ for all $a$, $z_{\ge-r}=W$ and $z_{\ge r+1}=0$. Then $z$ is step-finite, and for $S'\in\mathfrak L$ the functional $\Upsilon_z$ of Lemma~\ref{rp:lem:superadd} and the mean $\bar z=\int u\,d\operatorname{law}(z)=\Upsilon_z(W)$ are
\begin{equation}\label{rp:eq:Phiint}
 \Upsilon_z(S')=\sum_{b=-r+1}^{r}\lambda(z_{\ge b}\wedge S')-r\lambda(S').
\end{equation}
For an $r$-integral $z$ and $n\ge0$ put $C^r_v(z)_n=\{f\in P_n:\ c^v_j(f)\in z_{\ge r-j}\ (0\le j\le n)\}$.

\begin{lemma}[Units]\label{rp:lem:units}
Let $z$ be $r$-integral, $v\in K$, $h\in S_d$ and $f\in P_n$. If $f\in C^r_v(z)_n$, then $hf\in C^r_v(z)_{n+d}$; if $h(v,1)\ne0$, the converse holds.
\end{lemma}

\begin{proof}
By \eqref{rp:eq:taylor} and $z_{\ge r-j+i}\subseteq z_{\ge r-j}$, $c^v_j(f)\in z_{\ge r-j}$ for all $j$ implies $c^v_j(hf)\in z_{\ge r-j}$. Conversely, if $h_0\ne0$, then by induction on $j\le n$,
\[
 c^v_j(f)=h_0^{-1}\bigl(c^v_j(hf)-\sum_{1\le i\le j}h_ic^v_{j-i}(f)\bigr)\in z_{\ge r-j},
\]
since $c^v_j(hf)\in z_{\ge r-j}$ and, by the induction hypothesis, $c^v_{j-i}(f)\in z_{\ge r-j+i}\subseteq z_{\ge r-j}$ for $1\le i\le j$ (for $j=0$ the sum is empty).
\end{proof}

\begin{definition}\label{rp:def:interp}
An \emph{interpolation datum} $\mathfrak d=(N,z,r)$ consists of a node set $N$, $r\in\N$ and $r$-integral points $z=(z_v)_{v\in N}$; put $\rho=|N|r$ and
\[
 A_n(\mathfrak d)=\bigcap_{v\in N}C^r_v(z_v)_n\in\mathcal D(\{0,\dots,n\})\quad(n\ge0),\qquad A_n(\mathfrak d)=0\quad(n<0).
\]
For $s\in\mathbb P^1(K)\smallsetminus N$ the \emph{finite interpolation} is the family
\[
 I(\mathfrak d;s)_{\ge a}=\operatorname{ev}_s A_{\rho-\lceil a\rceil}(\mathfrak d)\qquad(a\in\R).
\]
Let $\operatorname{Fr}(x)=x^p$ be the Frobenius of $K$, acting on $\mathbb P^1(K)$. For a point $y$, $r\in\N$ and $D\in\N$ let $\varrho_r(y)$ be the $r$-integral point with $\varrho_r(y)_{\ge a}=W$ ($a\le-r$), $y_{\ge\lceil a\rceil}$ ($-r<a\le r$), $0$ ($a>r$), and $y^{[D]}=p^{-D}\cdot\varrho_{Dp^D}(p^D\cdot y)$. For a node set $N\subseteq\F_p$, points $u=(u_v)_{v\in N}$ and $s\in\mathbb P^1(K)\smallsetminus N$ the \emph{projective interpolation} is
\[
 \mathcal I(N,u;s)=\lim_{D\to\infty}p^{-D}\cdot I\bigl(N,(p^D\cdot u_v^{[D]})_v,Dp^D;\operatorname{Fr}^{-D}(s)\bigr).
\]
\end{definition}

By (C1), $A_n(\mathfrak d)\in\mathcal D(\{0,\dots,n\})$, and $cA_n(\mathfrak d)=A_n(\mathfrak d)$ for $c\in K^\times$, so $I(\mathfrak d;s)$ does not depend on the representative of $s$. Since $\operatorname{Fr}$ fixes $\F_p$, $\operatorname{Fr}^{-D}(s)\notin N$. Let $\psi_r(u)=\min(r,\max(-r,\lfloor u\rfloor))$. Then $\varrho_r(y)_{\ge a}=y_{\ge h(a)}$ and $\{\psi_r\ge a\}=\{u\ge h(a)\}$ with $h(a)=-\infty,\lceil a\rceil,+\infty$ for $a\le-r$, $-r<a\le r$, $a>r$; as in the proof of Lemma~\ref{rp:lem:densecomplete}(1), $\varrho_r(y)$ is a point and $\nu_{y,\varrho_r(y)}$ is the image of $\operatorname{law}(y)$ under $u\mapsto(u,\psi_r(u))$. Since $(u-\psi_r(u))^2\le1+u^2[|u|>r]$, ($\Phi$1) and the scaling of laws give
\begin{equation}\label{rp:eq:roundf}
 \operatorname{dist}(y,\varrho_r(y))^2\le1+\int_{|u|>r}u^2\,d\operatorname{law}(y),\qquad \operatorname{dist}(y,y^{[D]})\le p^{-D}+\Bigl(\int_{|u|>D}u^2\,d\operatorname{law}(y)\Bigr)^{1/2}\longrightarrow0 .
\end{equation}

\begin{lemma}[Finite interpolations]\label{rp:lem:finint}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum, $A_n=A_n(\mathfrak d)$, $s\in\mathbb P^1(K)\smallsetminus N$ and $S'\in\mathfrak L$.
\begin{enumerate}
\item $hA_n\subseteq A_{n+d}$ for $h\in S_d$, and $A_n\cap\operatorname{ev}_s^{-1}(0)=l_sA_{n-1}$, $(A_n\cap S'^{(n)})\cap\operatorname{ev}_s^{-1}(0)=l_s(A_{n-1}\cap S'^{(n-1)})$.
\item $\lambda(A_n\cap S'^{(n)})=\sum_{j=0}^n\lambda\bigl(\operatorname{ev}_s(A_j\cap S'^{(j)})\bigr)$ for $n\ge0$.
\item $\lambda(A_n\cap S'^{(n)})=(n+1-\rho)\lambda(S')+\sum_{v\in N}\Upsilon_{z_v}(S')$ for $n\ge2\rho-1$.
\item $I(\mathfrak d;s)$ is a $\rho$-integral point, $\overline{I(\mathfrak d;s)}=\sum_v\bar z_v$ (the bar is the mean $\bar z=\int u\,d\operatorname{law}(z)$ defined before the lemma, not a centring), and $\Upsilon_{I(\mathfrak d;s)}(S')\ge\sum_v\Upsilon_{z_v}(S')$. Hence $\langle I(\mathfrak d;s),y\rangle\ge\sum_v\langle z_v,y\rangle$ for every point $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first assertion is Lemma~\ref{rp:lem:units}; it gives the inclusions $\supseteq$. The forms of degree $n$ vanishing at $s$ are $l_sS_{n-1}$, so $\operatorname{ev}_s^{-1}(0)=l_sP_{n-1}$ by Lemma~\ref{rp:lem:linalg}(3). For $f=l_sg\in A_n$, $g\in A_{n-1}$ by Lemma~\ref{rp:lem:units}, as $l_s(v,1)\ne0$; and $g=t'f$ for a left inverse $t'$ of $l_s$, so $f\in S'^{(n)}$ implies $g\in S'^{(n-1)}$.

(2) By Lemma~\ref{rp:lem:linalg}(1),(2) and (1), $\lambda(A_n\cap S'^{(n)})=\lambda(\operatorname{ev}_s(A_n\cap S'^{(n)}))+\lambda(A_{n-1}\cap S'^{(n-1)})$; induct, with $A_{-1}=0$.

(3) If $N=\emptyset$, both sides are $(n+1)\lambda(S')$. Otherwise $n+1\ge2\rho\ge2r$. Let $\operatorname{Jet}:P_n\to\bigoplus_{v\in N}W^{\{0,\dots,2r-1\}}$, $f\mapsto(c^v_j(f))_{v,j<2r}$. Over $K$, $\ker\operatorname{Jet}=\pi_N^{2r}S_{n-2\rho}$ with $\pi_N=\prod_vl_v$ (the $l_v$ are pairwise non-proportional), so $\operatorname{Jet}(S_n)$ has dimension $(n+1)-(n+1-2\rho)=2\rho$ and $\operatorname{Jet}$ is onto.

For $j\ge2r$, $z_{v,\ge r-j}=W$; so $A_n=\operatorname{Jet}^{-1}Z$ with $Z=\bigoplus_{v,j<2r}z_{v,\ge r-j}$. By Lemma~\ref{rp:lem:linalg}(1),(2), $\operatorname{Jet}S'^{(n)}=\bigoplus_{v,j<2r}S'$, and by modularity
\[
\begin{aligned}
 \lambda(A_n\cap S'^{(n)})&=(n+1)\lambda(S')-\sum_{v,\,j<2r}\bigl(\lambda(S'\vee z_{v,\ge r-j})-\lambda(z_{v,\ge r-j})\bigr)\\
 &=(n+1-2\rho)\lambda(S')+\sum_v\sum_{b=-r+1}^{r}\lambda(S'\wedge z_{v,\ge b}),
\end{aligned}
\]
which is the assertion by \eqref{rp:eq:Phiint}.

(4) Let $I=I(\mathfrak d;s)$ and $\ell_s$ a linear form with $\ell_s(s)\ne0$. By (1), $\ell_sA_n\subseteq A_{n+1}$ and $\operatorname{ev}_s(\ell_sf)=\ell_s(s)\operatorname{ev}_sf$, so $\operatorname{ev}_sA_n$ increases with $n$, and $I$ is a decreasing family, constant on each interval $(b-1,b]$, $b\in\Z$, with $I_{\ge a}=0$ for $a>\rho$.

By (2) and (3) with $S'=W$, $\lambda(\operatorname{ev}_sA_n)=\lambda(A_n)-\lambda(A_{n-1})=1$ for $n\ge2\rho$, so $I_{\ge a}=W$ for $a\le-\rho$. Hence $I$ is a $\rho$-integral point. For $n\ge2\rho$, by (2), $\operatorname{ev}_s(A_j\cap S'^{(j)})\subseteq I_{\ge\rho-j}\wedge S'$ and \eqref{rp:eq:Phiint} for $I$,
\[
 \lambda(A_n\cap S'^{(n)})\le\sum_{a=\rho-n}^{\rho}\lambda(I_{\ge a}\wedge S')=(n+1-\rho)\lambda(S')+\Upsilon_I(S'),
\]
with equality for $S'=W$. With (3) this gives
\[
 \Upsilon_I(S')\ge\sum_v\Upsilon_{z_v}(S'),\qquad \bar I=\Upsilon_I(W)=\sum_v\bar z_v.
\]
By Lemma~\ref{rp:lem:superadd}(2), $\langle I,y\rangle-\sum_v\langle z_v,y\rangle=\int_\R\bigl(\Upsilon_I(y_{\ge a})-\sum_v\Upsilon_{z_v}(y_{\ge a})\bigr)\,da\ge0$.
\end{proof}

\begin{lemma}[Nodes, bounds and Frobenius]\label{rp:lem:nodes}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum and $s\in\mathbb P^1(K)\smallsetminus N$.
\begin{enumerate}
\item $I(N,z,r';s)=I(N,z,r;s)$ for $r'\ge r$.
\item If $N\subseteq N'$, $s\notin N'$, $z'_v=z_v$ for $v\in N$ and $z'_v=0$ for $v\in N'\smallsetminus N$, then $I(N',z',r;s)=I(N,z,r;s)$.
\item If $N=\{v_0,v_1\}$, then $I(\mathfrak d;s)=z_{v_0}+z_{v_1}$.
\item If $N\subseteq\F_p$ and $\mathfrak q=p^e$, then $I(N,\mathfrak q\cdot z,\mathfrak qr;s)=\mathfrak q\cdot I(N,z,r;\operatorname{Fr}^e(s))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\pi_N=\prod_{v\in N}l_v$. (1) It suffices to take $r'=r+1$. For $f\in A_n(N,z,r+1)$, $c^v_0(f)\in z_{v,\ge r+1}=0$ for all $v$; a form vanishing at all $v\in N$ is divisible by $\pi_N$, so $f=\pi_Ng$ by Lemma~\ref{rp:lem:linalg}(3); at $v$, $f=l_v\cdot(\pi_N/l_v)g$ and $c^v_j(f)=c^v_{j-1}((\pi_N/l_v)g)$, so the conditions $c^v_j(f)\in z_{v,\ge r+1-j}$ ($j\ge1$) say $(\pi_N/l_v)g\in C^r_v(z_v)$, i.e.\ $g\in C^r_v(z_v)$ by Lemma~\ref{rp:lem:units}.

Hence $A_{n}(N,z,r+1)=\pi_NA_{n-|N|}(N,z,r)$, and as $\rho$ increases by $|N|$ and $\pi_N(s)\ne0$, $\operatorname{ev}_sA_{\rho+|N|-\lceil a\rceil}(N,z,r+1)=\operatorname{ev}_sA_{\rho-\lceil a\rceil}(N,z,r)$.

(2) It suffices to add one node $w$. Since $0_{\ge b}=0$ for $b>0$ and $=W$ for $b\le0$, $C^r_w(0)_n=l_w^rP_{n-r}$ (Lemma~\ref{rp:lem:linalg}(3)), and by Lemma~\ref{rp:lem:units}, $A_n(N',z',r)=l_w^rA_{n-r}(N,z,r)$; as above, $\rho$ increases by $r$ and $l_w(s)^r\ne0$.

(3) Let $a,b\in\Z\cap[-r,r]$ and $x\in z_{v_0,\ge a}\wedge z_{v_1,\ge b}$. Then
\[
 f=x\,l_{v_0}^{r-a}l_{v_1}^{r-b}\in P_{\rho-a-b}.
\]
By \eqref{rp:eq:taylor}, $c^{v_0}_j(f)\in Kx$ vanishes for $j<r-a$, and $x\in z_{v_0,\ge a}\subseteq z_{v_0,\ge r-j}$ for $j\ge r-a$; likewise at $v_1$. So $f\in A_{\rho-a-b}$ and $x\in\operatorname{ev}_sA_{\rho-a-b}=I_{\ge a+b}$, as $l_{v_0}(s)l_{v_1}(s)\ne0$.

Since $z_{v_i}$ is $r$-integral and $I=I(\mathfrak d;s)$ is decreasing, $z_{v_0,\ge a}\wedge z_{v_1,\ge b}\subseteq I_{\ge a+b}$ for all real $a,b$, so $(z_{v_0}+z_{v_1})_{\ge c}\subseteq I_{\ge c}$ for all $c$. By Lemmas~\ref{rp:lem:sum}(3) and~\ref{rp:lem:finint}(4) both points have the mean $\bar z_{v_0}+\bar z_{v_1}$; so $\int_\R\bigl(\lambda(I_{\ge c})-\lambda((z_{v_0}+z_{v_1})_{\ge c})\bigr)\,dc=0$, with a nonnegative left continuous step integrand. Hence it vanishes, and strict monotonicity of $\lambda$ gives equality.

(4) Put $\mathfrak d'=(N,\mathfrak q\cdot z,\mathfrak qr)$; $\mathfrak q\cdot z_v$ is $\mathfrak qr$-integral, $(\mathfrak q\cdot z_v)_{\ge b}=z_{v,\ge\lceil b/\mathfrak q\rceil}$, and $\rho'=\mathfrak q\rho$. Let $\Lambda=K[X^{\mathfrak q},Y^{\mathfrak q}]$.

Then $S$ is a free graded $\Lambda$-module with basis $X^iY^j$ ($0\le i,j<\mathfrak q$), and also with basis $l_v^im_v^j$, the image of the first under the automorphism $X\mapsto X-vY$, $Y\mapsto Y$, which preserves $\Lambda$ as $v^{\mathfrak q}=v$; and $F_{\mathfrak q}^*l_v=l_v^{\mathfrak q}$, $F_{\mathfrak q}^*m_v=m_v^{\mathfrak q}$.

Write $f\in P_n$ as $f=\sum_{i,j<\mathfrak q}l_v^im_v^jF_{\mathfrak q}^*(g_{ij})$ with $g_{ij}\in P_{(n-i-j)/\mathfrak q}$ ($g_{ij}=0$ unless $\mathfrak q\mid n-i-j$). Expanding $g_{ij}=\sum_kc^v_k(g_{ij})l_v^km_v^{\deg g_{ij}-k}$ gives $c^v_{i+\mathfrak qk}(f)=c^v_k(g_{ij})$ for the unique $j$ with $\mathfrak q\mid n-i-j$.

As $(\mathfrak q\cdot z_v)_{\ge \mathfrak qr-i-\mathfrak qk}=z_{v,\ge r-k}$ for $0\le i<\mathfrak q$, $f\in C^{\mathfrak qr}_v(\mathfrak q\cdot z_v)$ if and only if all $g_{ij}\in C^r_v(z_v)$. The coefficients $g^\circ_{ij}$ in the basis $X^iY^j$ are combinations of the $g_{ij}$ with coefficients in $S$, and conversely; by Lemma~\ref{rp:lem:units}, $f\in A_n(\mathfrak d')$ if and only if all $g^\circ_{ij}\in A(\mathfrak d)$.

Let $n=\mathfrak qm+n_0$ with $0\le n_0<\mathfrak q$; then $\deg g^\circ_{ij}\le m$, and since $\operatorname{ev}_sF_{\mathfrak q}^*g=\operatorname{ev}_{\operatorname{Fr}^e(s)}g$, $\operatorname{ev}_sA_n(\mathfrak d')\subseteq\operatorname{ev}_{\operatorname{Fr}^e(s)}A_m(\mathfrak d)$ by monotonicity in the degree (proof of Lemma~\ref{rp:lem:finint}(4)).

Conversely, for $g\in A_m(\mathfrak d)$ and a form $h\in S_{n_0}$ with $h(s)\ne0$, $F_{\mathfrak q}^*g\in A_{\mathfrak qm}(\mathfrak d')$ (its only nonzero coefficients are $c^v_{\mathfrak qk}=c^v_k(g)\in z_{v,\ge r-k}$), so
\[
 hF_{\mathfrak q}^*g\in A_n(\mathfrak d'),\qquad \operatorname{ev}_s(hF_{\mathfrak q}^*g)=h(s)\operatorname{ev}_{\operatorname{Fr}^e(s)}g.
\]

Hence
\[
 \operatorname{ev}_sA_n(\mathfrak d')=\operatorname{ev}_{\operatorname{Fr}^e(s)}A_{\lfloor n/\mathfrak q\rfloor}(\mathfrak d).
\]
For $n=\mathfrak q\rho-\lceil a\rceil$, $\lfloor n/\mathfrak q\rfloor=\rho-\lceil a/\mathfrak q\rceil$ (both sides negative together), so $I(\mathfrak d';s)_{\ge a}=I(\mathfrak d;\operatorname{Fr}^e(s))_{\ge a/\mathfrak q}$.
\end{proof}

\begin{lemma}[Lipschitz bound]\label{rp:lem:Lip}
Let $(N,z,r)$ be an interpolation datum, $z'=(z'_v)_{v\in N}$ $r$-integral points and $s\in\mathbb P^1(K)\smallsetminus N$. Then
\begin{equation}\label{rp:eq:L}
 \operatorname{dist}\bigl(I(N,z,r;s),I(N,z',r;s)\bigr)\le\sum_{v\in N}\operatorname{dist}(z_v,z'_v).
\end{equation}
\end{lemma}

\begin{proof}
By the triangle inequality it suffices to treat $z'_w=z_w$ for $w\ne v$. Write $I=I(N,z,r;s)$, $I'=I(N,z',r;s)$; these are $\rho$-integral (Lemma~\ref{rp:lem:finint}(4)).

\emph{Integral points.} If $x,y$ are $R$-integral, then $\operatorname{law}(x)$, $\operatorname{law}(y)$ live on $\Z$, so $\nu_{x,y}$ lives on $\Z^2$, and by Lemma~\ref{rp:lem:metric}(1), $e_{x,y}(r')=\int(u-v-r')_+\,d\nu_{x,y}$ is affine in $r'$ on every interval $[k,k+1]$, $k\in\N$; for $k\in\N$, as $x_{\ge a}=x_{\ge\lceil a\rceil}$ and $y_{\ge a-k}=y_{\ge\lceil a\rceil-k}$,
\[
 e_{x,y}(k)=\sum_{b\in\Z}\operatorname{rel}(x_{\ge b},y_{\ge b-k}),\qquad \bar x=\sum_{b=-R+1}^{R}\lambda(x_{\ge b})-R
\]
(the second by \eqref{rp:eq:Phiint} with $S'=W$). By Lemma~\ref{rp:lem:metric}(2), it suffices to show $e_{I,I'}(k)\le e_{z_v,z'_v}(k)$ and $e_{I',I}(k)\le e_{z'_v,z_v}(k)$ for $k\in\N$; by symmetry we show the first.

\emph{Comparison point.} Fix $k\in\N$ and let $m_{\ge b}=z_{v,\ge b}\wedge z'_{v,\ge b-k}$ for $b\in\R$. Then $m$ is $r$-integral: it is decreasing, $m_{\ge b}=m_{\ge\lceil b\rceil}$, $m_{\ge-r}=W$ and $m_{\ge r+1}=0$. Let $\mathfrak m=(N,z^m,r)$ with $z^m_v=m$, $z^m_w=z_w$ ($w\ne v$), and $I^m=I(\mathfrak m;s)$. Since $m\le z_v$ stepwise, $A_n(\mathfrak m)\subseteq A_n(N,z,r)$, so $I^m_{\ge a}\subseteq I_{\ge a}$.

Let $f\in A_n(\mathfrak m)$. By \eqref{rp:eq:taylor}, $c^v_j(l_v^kf)=c^v_{j-k}(f)\in m_{\ge r-j+k}\subseteq z'_{v,\ge r-j}$ for $j\ge k$, and $c^v_j(l_v^kf)=0$ for $j<k$; for $w\ne v$, $l_v^kf\in C^r_w(z_w)_{n+k}$ by Lemma~\ref{rp:lem:units}. So $l_v^kA_n(\mathfrak m)\subseteq A_{n+k}(N,z',r)$, and as $l_v(s)\ne0$,
\[
 I^m_{\ge a}=\operatorname{ev}_sA_{\rho-\lceil a\rceil}(\mathfrak m)=\operatorname{ev}_s\bigl(l_v^kA_{\rho-\lceil a\rceil}(\mathfrak m)\bigr)\subseteq\operatorname{ev}_sA_{\rho-\lceil a\rceil+k}(N,z',r)=I'_{\ge a-k}.
\]

\emph{Estimate.} By Lemma~\ref{c0:lem:lambda}(2),
\[
 \operatorname{rel}(I_{\ge b},I'_{\ge b-k})=\lambda(I_{\ge b})-\lambda(I_{\ge b}\wedge I'_{\ge b-k})\le\lambda(I_{\ge b})-\lambda(I^m_{\ge b}),
\]
and the right side vanishes for $b\le-\rho$ and $b>\rho$. By Lemma~\ref{rp:lem:finint}(4), $\bar I=\sum_w\bar z_w$ and $\bar I^m=\bar m+\sum_{w\ne v}\bar z_w$. Hence
\[
 e_{I,I'}(k)\le\sum_{b=-\rho+1}^{\rho}\bigl(\lambda(I_{\ge b})-\lambda(I^m_{\ge b})\bigr)=\bar I-\bar I^m=\bar z_v-\bar m=\sum_{b=-r+1}^{r}\bigl(\lambda(z_{v,\ge b})-\lambda(m_{\ge b})\bigr)=e_{z_v,z'_v}(k),
\]
the last step by $\lambda(z_{v,\ge b})-\lambda(z_{v,\ge b}\wedge z'_{v,\ge b-k})=\operatorname{rel}(z_{v,\ge b},z'_{v,\ge b-k})$, which vanishes for $b\le-r$ and $b>r$.
\end{proof}

\begin{proposition}\label{rp:prop:interp}
For every node set $N\subseteq\F_p$, points $u=(u_v)_{v\in N}$ and $s\in\mathbb P^1(K)\smallsetminus N$ the limit $\mathcal I(N,u;s)$ exists, and:
\begin{enumerate}
\item[(I1)] if $N=\{v_0,\dots,v_{k+1}\}$ and $u_{v_i}=0$ for $i\ge2$, then $\mathcal I(N,u;s)=u_{v_0}\boxplus u_{v_1}$;
\item[(I2)] $\operatorname{dist}\bigl(\mathcal I(N,u;s),\mathcal I(N,u';s)\bigr)\le\sum_v\operatorname{dist}(u_v,u'_v)$;
\item[(I3)] $\sum_v\langle u_v,y\rangle\le\langle\mathcal I(N,u;s),y\rangle$ for every point $y$.
\end{enumerate}
\end{proposition}

\begin{proof}
Call $w=(w_v)$ \emph{admissible at $(D,r)$} if every $p^D\cdot w_v$ is $r$-integral, and put $\mathcal J_{D,r}(w)=p^{-D}\cdot I(N,p^D\cdot w,r;\operatorname{Fr}^{-D}(s))$. By Lemma~\ref{rp:lem:nodes}(1), $\mathcal J_{D,r}=\mathcal J_{D,r'}$ for $r'\ge r$, and by Lemma~\ref{rp:lem:nodes}(4) with $\mathfrak q=p^e$ and $\operatorname{Fr}^e\operatorname{Fr}^{-D-e}=\operatorname{Fr}^{-D}$,
\[
 \mathcal J_{D+e,p^er}(w)=p^{-D-e}\cdot\bigl(p^e\cdot I(N,p^D\cdot w,r;\operatorname{Fr}^{-D}(s))\bigr)=\mathcal J_{D,r}(w).
\]
So $\mathcal J(w)=\mathcal J_{D,r}(w)$ does not depend on $(D,r)$. If $w,w'$ are admissible at $(D,r)$, then by Lemma~\ref{rp:lem:Lip} and ($\Phi$1),
\begin{equation}\label{rp:eq:JLip}
 \operatorname{dist}(\mathcal J(w),\mathcal J(w'))\le\sum_v\operatorname{dist}(w_v,w'_v).
\end{equation}
The tuple $u^{[D]}=(u_v^{[D]})$ is admissible at $(D,Dp^D)$, and the sequence in Definition~\ref{rp:def:interp} is $\mathcal J(u^{[D]})$. By \eqref{rp:eq:JLip} and \eqref{rp:eq:roundf} it is a Cauchy sequence; by Lemma~\ref{rp:lem:densecomplete}(2) it converges, and \eqref{rp:eq:JLip} passes to the limit, which is (I2).

(I1) $0^{[D]}=0$, and by Lemma~\ref{rp:lem:nodes}(2),(3), with $w_i=u_{v_i}^{[D]}$ and $(x+y)$ the sum of step-finite points,
\[
 \mathcal J(u^{[D]})=p^{-D}\cdot\bigl(p^D\cdot w_0+p^D\cdot w_1\bigr)=w_0+w_1=w_0\boxplus w_1,
\]
since $(\vartheta\cdot x+\vartheta\cdot y)_{\ge c}=\bigvee_ax_{\ge a/\vartheta}\wedge y_{\ge(c-a)/\vartheta}=(\vartheta\cdot(x+y))_{\ge c}$ and by Proposition~\ref{rp:prop:points}(1). As $D\to\infty$, $w_i\to u_{v_i}$ by \eqref{rp:eq:roundf}, and ($\Phi$2) gives the limit $u_{v_0}\boxplus u_{v_1}$.

(I3) By Lemma~\ref{rp:lem:finint}(4) and Lemma~\ref{rp:lem:inner}(1), $\langle \mathcal J(u^{[D]}),y\rangle\ge p^{-D}\sum_v\langle p^D\cdot u_v^{[D]},y\rangle=\sum_v\langle u_v^{[D]},y\rangle$; let $D\to\infty$, as $\langle\cdot,y\rangle$ is continuous.
\end{proof}

\subsection{Convexity from interpolating jets}\label{cv:sss:R4}
We derive the convexity (R4) of \S\ref{sssec:engine} for a functor with the identities (R2) from \emph{transvection jets}: elements of a jet structure on the filtered space (Definition~\ref{cv:def:jet}) whose fibres over $K$ are the realized points along the translations of one covector by another, with a degree bounded by $\kappa$ (Definition~\ref{cv:def:cert}).

The derivation is Proposition~\ref{cv:prop:R4}: a weight $a$ with $a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta}$ decomposes into the weights of single pairs of covectors and a balanced remainder (Lemma~\ref{cv:lem:weights}); interpolating jets for these weights are obtained from the transvection jets by scaling and from the constant elements, and are added (Lemma~\ref{cv:lem:cert}); an interpolating jet for $a$ gives (R4) through the energy inequality (JS7) and (I2) (Lemma~\ref{cv:lem:final}).

The identities of (R2) used are additivity, homogeneity, the Gram identity, restriction, shears with $i=0$ and the scaling of covectors by units (Lemma~\ref{cv:lem:frame}). The existence of transvection jets for the realization functors is Proposition~\ref{rp:inp:realization}. We use the projective interpolation $\mathcal I$ (Definition~\ref{rp:def:interp}, Proposition~\ref{rp:prop:interp}), the calculus of points (Lemma~\ref{rp:lem:inner}) and the notation for (R1)--(R7) in \S\ref{sssec:engine}.

Let $\mathcal M$ be a filtered space over $K=\overline\F_p$ ($p$ odd), $\mathcal F=\mathcal P(\mathcal M)$, $\W=\W(K)$, $n\ge1$, and let $\xi$ be a functor on $\mathcal M$ in the sense of \S\ref{rp:sss:axioms}, with values in $\mathcal F$, and $\kappa\in\R$.

\emph{Notation.} For a weight $b$ on $\Sigma\times\{0,\dots,n-1\}$ and a covector $\alpha$ write $b_\alpha=(b_{\alpha,i})_{i<n}$ and $b_\alpha^{\ge l}=\sum_{l\le i<n}b_{\alpha,i}$ ($b_\alpha^{\ge l}=0$ for $l\ge n$), and $bGb'=\sum_{x,y}b_xG_\kappa(x,y)b'_y$; so $bGb'$ is bilinear. For covectors $\alpha\ne\gamma$ and $x\in\W$ put $T^{\alpha\gamma}_xM=M+x\,e_\alpha M_\gamma$ (covector $\alpha$ replaced by $M_\alpha+xM_\gamma$), and for $j<n$ let $e^{\alpha\gamma}_j$ be the weight
\[
 e^{\alpha\gamma}_j=\delta_{(\alpha,j)}+[j\ge1]\,\delta_{(\gamma,j-1)} .
\]
For maps $\operatorname{top},\operatorname{bot}:B\to\Sigma$ with $\operatorname{top}\sqcup\operatorname{bot}$ injective put $\Delta_\kappa(b)=\sum_{\beta\in B}\bigl(c_\kappa(b_{\operatorname{top}\beta})-c_\kappa(b_{\operatorname{bot}\beta})\bigr)$, which is additive and homogeneous in $b$. If $\xi$ satisfies (R2) at $\kappa$, then $\langle\xi(Z,M,b),\xi(Z,M,b')\rangle=bGb'$ for all $Z$, $M$ (Gram identity). Since $\operatorname{top}$ is injective and $\operatorname{bot}(B)$ is disjoint from $\operatorname{top}(B)$,
\begin{equation}\label{cv:eq:TM}
 (T_xM)_{\operatorname{top}\beta}=M_{\operatorname{top}\beta}+xM_{\operatorname{bot}\beta}=(T^{\operatorname{top}\beta\,\operatorname{bot}\beta}_xM)_{\operatorname{top}\beta},\qquad (T_xM)_{\operatorname{bot}\beta}=M_{\operatorname{bot}\beta}\qquad(x\in\W).
\end{equation}
The matrices $T^{\alpha\gamma}_xM$, $T_xM$ and $\operatorname{diag}(u)M$ ($u_\alpha\in\W^\times$) arise from $M$ by invertible operations on the left, so their zeroth Witt components arise from those of $M$ by invertible matrices over $K$, and they are nondegenerate if $M$ is.

\begin{definition}\label{cv:def:jet}
A \emph{jet structure} on $\mathcal M$ consists of a metric space $(\mathfrak B,\operatorname{dist})$ with a distinguished element $0$, with $\|\xi\|=\operatorname{dist}(\xi,0)$ and $\langle\xi,\eta\rangle=\frac12(\|\xi\|^2+\|\eta\|^2-\operatorname{dist}(\xi,\eta)^2)$; maps $\boxplus:\mathfrak B\times\mathfrak B\to\mathfrak B$, $(\theta,\xi)\mapsto\theta\cdot\xi$ ($\theta\ge0$) and $\mathcal F\to\mathfrak B$, $z\mapsto z^\flat$ (\emph{constant elements}); maps $\mathfrak B\to\mathcal F$, $\xi\mapsto\xi(s)$, for $s\in\mathbb P^1(K)$ (\emph{fibres}); numbers $J_s(z,\xi)\in\R$ for $s\in\mathbb P^1(K)$, $z\in\mathcal F$, $\xi\in\mathfrak B$ (\emph{jet functionals}); and a \emph{degree} $H(\xi)\in[0,\infty]$, such that for $\xi,\eta\in\mathfrak B$, $y,z,z'\in\mathcal F$, $\theta\ge0$ and $s\in\mathbb P^1(K)$:
\begin{enumerate}
\item[(JS1)] $\|\xi(s)\|=\|\xi\|$, $(\theta\cdot\xi)(s)=\theta\cdot\xi(s)$ and $z^\flat(s)=z$;
\item[(JS2)] for every $\varepsilon>0$, $|\langle\xi(t),\eta(t)\rangle-\langle\xi,\eta\rangle|\le\varepsilon$ for all but finitely many $t\in K$;
\item[(JS3)] if $\langle\xi(s),\eta(s)\rangle\le\langle\xi,\eta\rangle$, then $(\xi\boxplus\eta)(s)=\xi(s)\boxplus\eta(s)$;
\item[(JS4)] $H(\theta\cdot\xi)=\theta H(\xi)$ (with $0\cdot\infty=0$), $H(z^\flat)=0$, $J_s(y,\theta\cdot\xi)=\theta J_s(y,\xi)$ and $J_s(y,z^\flat)=\langle y,z\rangle$;
\item[(JS5)] $J_s(z\boxplus z',\xi)\ge J_s(z,\xi)+\langle z'^\flat,\xi\rangle$ and $J_s(z,\xi)-J_s(z',\xi)\le\operatorname{dist}(z,z')\,\|\xi\|$;
\item[(JS6)] for a finite set $N\subseteq\mathbb P^1(K)$ and points $z=(z_v)_{v\in N}$ put $E_N(z;\xi)=\sum_{v\in N}J_v(z_v,\xi)-H(\xi)$ if $H(\xi)<\infty$; if $H(\xi),H(\eta)<\infty$, then $H(\xi\boxplus\eta)<\infty$ and $E_N(z;\xi)+E_N(z;\eta)\le E_N(z;\xi\boxplus\eta)$;
\item[(JS7)] if $N\subseteq\mathbb P^1(\F_p)$ is finite, $s\notin N$ and $H(\xi)<\infty$, then $E_N(z;\xi)\le\bigl\langle\mathcal I(N,z;s),\xi(s)\bigr\rangle$ (Proposition~\ref{gm:prop:satproj}).
\end{enumerate}
\end{definition}

\begin{definition}\label{cv:def:cert}
Let $\mathfrak B$ be a jet structure on $\mathcal M$, $Z$ jointly uniform indexed by $A$ and $M\in\W^{\Sigma\times A}$ nondegenerate.
\begin{enumerate}
\item For covectors $\alpha\ne\gamma$, $j<n$, $e=e^{\alpha\gamma}_j$ and a finite set $F\subseteq K$, a \emph{transvection jet} for $(Z,M,\alpha,\gamma,j,F)$ is a $c\in\mathfrak B$ with $H(c)\le c_\kappa(e_\alpha)-c_\kappa(e_\gamma)$ for which there is a finite set $B_c\subseteq K\smallsetminus F$ such that for all $t\in K\smallsetminus B_c$ and all $x\in\W$ with $x_0=t$
\[
 c(t)=\xi\bigl(Z,T^{\alpha\gamma}_xM,e\bigr)\qquad\text{and}\qquad\|\xi(Z,M,e)\|^2\le J_t\bigl(c(t),c\bigr).
\]
The functor $\xi$ \emph{has transvection jets in $\mathfrak B$ at $\kappa$} if such a $c$ exists for all $Z$, $M$, $\alpha\ne\gamma$, $j<n$ and $F$.
\item Let $\operatorname{top},\operatorname{bot}:B\to\Sigma$ with $\operatorname{top}\sqcup\operatorname{bot}$ injective, $N_1,\dots,N_k\in\Z$ distinct modulo $p$, $s\in\W$ with $s-N_v\in\W^\times$, $\bar N=\{\bar N_1,\dots,\bar N_k\}\subseteq\F_p$, and $a$, $b$ weights. Put $y_v=\xi(Z,T_{N_v}M,a)$, placed at the node $\bar N_v$.

A \emph{interpolating jet} for $b$ (with respect to these data) is a $c\in\mathfrak B$ with $H(c)<\infty$, $c(s_0)=\xi(Z,T_sM,b)$, $c(t)=\xi(Z,T_{[t]}M,b)$ for all but finitely many $t\in K$, and
\[
 \sum_{v=1}^k\bigl\langle y_v,\xi(Z,T_{N_v}M,b)\bigr\rangle-\Delta_\kappa(b)\le E_{\bar N}(y;c) .
\]
\end{enumerate}
\end{definition}

As $s-N_v\in\W^\times$, $s_0\notin\bar N$. In (2) the points $\xi(Z,T_xM,b)$ are defined, as $T_xM$ is nondegenerate.

\begin{lemma}[Weights]\label{cv:lem:weights}
Let $\alpha\ne\gamma$ be covectors, $j<n$, $e=e^{\alpha\gamma}_j$ and $b$, $r$ weights.
\begin{enumerate}
\item $\sum_ib_{\alpha,i}(\min(i,j)+1)=\sum_{l\le j}b_\alpha^{\ge l}$; hence
\[
 \begin{gathered}
 bGe=\kappa\bigl(\sum_{l\le j}b_\alpha^{\ge l}+\sum_{l\le j-1}b_\gamma^{\ge l}\bigr),\\
 c_\kappa(b_\alpha)=\kappa\sum_{l<n}b_\alpha^{\ge l},\qquad c_\kappa(e_\alpha)-c_\kappa(e_\gamma)=\kappa.
 \end{gathered}
\]
\item $e_\gamma^{\ge l}\le e_\alpha^{\ge l}$ and $e_\alpha^{\ge l+1}=e_\gamma^{\ge l}$ for all $l$.
\item $r_\alpha^{\ge j}=r_\gamma^{\ge j} \Longrightarrow rGe=rGe^{\gamma\alpha}_j$.
\item Let $a$ be a weight with $a_\alpha\bowtie a_\gamma$, $\theta=a_\alpha^{\ge j}-a_\gamma^{\ge j}$ and $r=a-\theta e$. Then $0\le\theta\le1$, $r\ge0$, $r_\gamma^{\ge l}\le r_\alpha^{\ge l}$ for all $l$, and $r_\alpha^{\ge j}=r_\gamma^{\ge j}$.
\item Let $\operatorname{top},\operatorname{bot}:B\to\Sigma$ with $\operatorname{top}\sqcup\operatorname{bot}$ injective and $a$ a weight with $a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta}$ for all $\beta$. Put
\[
 \begin{gathered}
 \theta_{\beta,l}=a_{\operatorname{top}\beta}^{\ge l}-a_{\operatorname{bot}\beta}^{\ge l},\\
 a^\circ=a-\sum_{\beta\in B,\,l<n}\theta_{\beta,l}\,e^{\operatorname{top}\beta\,\operatorname{bot}\beta}_l.
 \end{gathered}
\]
Then $0\le\theta_{\beta,l}\le1$, $a^\circ\ge0$ and $a^\circ_{\operatorname{top}\beta}=a^\circ_{\operatorname{bot}\beta}$ for all $\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\sum_ib_{\alpha,i}(\min(i,j)+1)=\sum_i b_{\alpha,i}\,\#\{l\le\min(i,j)\}=\sum_{l\le j}\sum_{i\ge l}b_{\alpha,i}$. By the definition of $G_\kappa$, $bGe=\kappa\sum_ib_{\alpha,i}(\min(i,j)+1)+[j\ge1]\kappa\sum_ib_{\gamma,i}(\min(i,j-1)+1)$, and $c_\kappa(b_\alpha)=\kappa\sum_i(i+1)b_{\alpha,i}$ is the case $j=n-1$. Finally $c_\kappa(e_\alpha)-c_\kappa(e_\gamma)=\kappa(j+1)-\kappa j$.

(2) $e_\alpha^{\ge l}=[l\le j]$ and $e_\gamma^{\ge l}=[l\le j-1]$.

(3) By (1), $rGe-rGe^{\gamma\alpha}_j=\kappa\bigl(\sum_{l\le j}r_\alpha^{\ge l}+\sum_{l\le j-1}r_\gamma^{\ge l}-\sum_{l\le j}r_\gamma^{\ge l}-\sum_{l\le j-1}r_\alpha^{\ge l}\bigr)=\kappa(r_\alpha^{\ge j}-r_\gamma^{\ge j})=0$.

(4) Write $A_l=a_\alpha^{\ge l}$, $C_l=a_\gamma^{\ge l}$; $a_\alpha\bowtie a_\gamma$ says $C_l\le A_l\le C_l+1$ and $A_{l+1}\le C_l$. So $0\le\theta=A_j-C_j\le1$. The weight $r$ differs from $a$ only at $(\alpha,j)$ and, if $j\ge1$, at $(\gamma,j-1)$:
\[
 r_{\alpha,j}=A_j-A_{j+1}-(A_j-C_j)=C_j-A_{j+1}\ge0,\qquad r_{\gamma,j-1}=C_{j-1}-C_j-(A_j-C_j)=C_{j-1}-A_j\ge0 .
\]
Hence
\[
 r_\alpha^{\ge l}=A_l-\theta[l\le j],\qquad r_\gamma^{\ge l}=C_l-\theta[l\le j-1].
\]
For $l\le j-1$ and $l>j$, $r_\gamma^{\ge l}\le r_\alpha^{\ge l}$ follows from $C_l\le A_l$, and $r_\alpha^{\ge j}=A_j-\theta=C_j=r_\gamma^{\ge j}$.

(5) $0\le\theta_{\beta,l}\le1$ by (4). Since $\operatorname{top}\sqcup\operatorname{bot}$ is injective, at an index $(\operatorname{top}\beta,l)$ only the term $(\beta,l)$ of the sum is nonzero, at $(\operatorname{bot}\beta,l)$ only the term $(\beta,l+1)$ (if $l+1<n$), and $a^\circ=a$ on the other covectors. With $A_l=a_{\operatorname{top}\beta}^{\ge l}$, $C_l=a_{\operatorname{bot}\beta}^{\ge l}$, $A_n=C_n=0$,
\[
 a^\circ_{\operatorname{top}\beta,l}=A_l-A_{l+1}-(A_l-C_l)=C_l-A_{l+1},\qquad a^\circ_{\operatorname{bot}\beta,l}=C_l-C_{l+1}-(A_{l+1}-C_{l+1})=C_l-A_{l+1},
\]
for $l<n$ (for $l=n-1$ the second is $C_{n-1}=C_{n-1}-A_n$), and $C_l-A_{l+1}\ge0$ by $a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta}$.
\end{proof}

\begin{lemma}[Restriction, auxiliary systems and balanced weights]\label{cv:lem:frame}
Assume that $\xi$ satisfies (R2) at $\kappa$. Let $Z$ be jointly uniform indexed by $A$, $M\in\W^{\Sigma\times A}$ nondegenerate and $\alpha\ne\gamma$ covectors.
\begin{enumerate}
\item If $M'\in\W^{\Sigma\times A}$ is nondegenerate with $M'_\alpha=M_\alpha$, $M'_\gamma=M_\gamma$, and $b$ vanishes outside the covectors $\alpha,\gamma$, then $\xi(Z,M',b)=\xi(Z,M,b)$.
\item Let $j<n$, $e=e^{\alpha\gamma}_j$, $d\in\W^\times$, and $r$ a weight with $r_\gamma^{\ge l}\le r_\alpha^{\ge l}$ for all $l$ and $r_\alpha^{\ge j}=r_\gamma^{\ge j}$. Then $\bigl\langle\xi(Z,M,r),\xi(Z,T^{\alpha\gamma}_dM,e)\bigr\rangle=rGe$.
\item If $\operatorname{top},\operatorname{bot}:B\to\Sigma$, $\operatorname{top}\sqcup\operatorname{bot}$ is injective and $b_{\operatorname{top}\beta}=b_{\operatorname{bot}\beta}$ for all $\beta$, then $\xi(Z,T_xM,b)=\xi(Z,M,b)$ for all $x\in\W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\iota:\{\alpha,\gamma\}\to\Sigma$ be the inclusion. By the restriction identity of (R2),
\[
 \xi(Z,M,b)=\xi(Z,M|_{\{\alpha,\gamma\}},b\circ\iota)=\xi(Z,M',b).
\]

(2) Let $M'$ be $M$ with covector $\gamma$ replaced by $M_\alpha+dM_\gamma$. First, $M''=M+d^{-1}e_\gamma M_\alpha$ has covector $\gamma$ equal to $M_\gamma+d^{-1}M_\alpha$; the shear identity of (R2) with $i=0$, the covectors $(\gamma,\alpha)$ in place of $(\alpha,\gamma)$ and $r_\gamma^{\ge l}\le r_\alpha^{\ge l}$ gives $\xi(Z,M'',r)=\xi(Z,M,r)$, and $M'=\operatorname{diag}(u)M''$ with $u_\gamma=d$, $u_{\alpha'}=1$ ($\alpha'\ne\gamma$), so by \eqref{eq:Runit}
\[
 \xi(Z,M,r)=\xi(Z,M',r).
\]
Second, $T^{\alpha\gamma}_dM$ has covectors $M_\alpha+dM_\gamma$ at $\alpha$ and $M_\gamma$ at $\gamma$; adding $-d^{-1}$ times covector $\alpha$ to covector $\gamma$ (shear with $i=0$, allowed for $e$ by Lemma~\ref{cv:lem:weights}(2)) and scaling covector $\gamma$ by the unit $-d$ give the matrix $M'\circ\pi$, where $\pi$ is the transposition of $\alpha$ and $\gamma$ ($(M'\circ\pi)_{\alpha'}=M'_{\pi(\alpha')}$).

By the restriction identity of (R2) for the bijection $\pi$ of $\Sigma$, $\xi(Z,M'\circ\pi,e)=\xi(Z,M',e\circ\pi)$, and $e\circ\pi=e^{\gamma\alpha}_j$, where $(e\circ\pi)_{(\alpha',i)}=e_{(\pi(\alpha'),i)}$. Hence
\[
 \xi(Z,T^{\alpha\gamma}_dM,e)=\xi(Z,M',e^{\gamma\alpha}_j).
\]
By the Gram identity of (R2) for $M'$ and Lemma~\ref{cv:lem:weights}(3), $\langle\xi(Z,M,r),\xi(Z,T^{\alpha\gamma}_dM,e)\rangle=rGe^{\gamma\alpha}_j=rGe$. All matrices are nondegenerate, as they arise from $M$ by invertible operations on the left.

(3) Enumerate $B=\{\beta_1,\dots,\beta_m\}$ and put $M^{(0)}=M$, $M^{(i)}=M^{(i-1)}+x\,e_{\operatorname{top}\beta_i}M_{\operatorname{bot}\beta_i}$. The covectors $\operatorname{bot}\beta$ are never changed, so $M^{(i)}=M^{(i-1)}+x\,e_{\operatorname{top}\beta_i}M^{(i-1)}_{\operatorname{bot}\beta_i}$ and $M^{(m)}=T_xM$ by \eqref{cv:eq:TM}.

The shear identity of (R2) with $i=0$ applies at each step, as $b_{\operatorname{top}\beta_i}^{\ge l}=b_{\operatorname{bot}\beta_i}^{\ge l}$.
\end{proof}

\begin{lemma}[Calculus of interpolating jets]\label{cv:lem:cert}
Assume that $\xi$ satisfies (R2) at $\kappa$, and let $\mathfrak B$ be a jet structure on $\mathcal M$. Fix $Z$, $M$, $\operatorname{top}$, $\operatorname{bot}$, $N_1,\dots,N_k$, $s$ and $a$ as in Definition~\ref{cv:def:cert}(2), and let $y_v=\xi(Z,T_{N_v}M,a)$.
\begin{enumerate}
\item If $b_{\operatorname{top}\beta}=b_{\operatorname{bot}\beta}$ for all $\beta$, then $\xi(Z,M,b)^\flat$ is an interpolating jet for $b$.
\item If $c_1$, $c_2$ are interpolating jets for $b_1$, $b_2$, then $c_1\boxplus c_2$ is an interpolating jet for $b_1+b_2$.
\item Assume $a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta}$ for all $\beta$. Let $\beta\in B$, $j<n$, $\theta\ge0$, $F=\{s_0\}\cup\bar N$, and $c$ a transvection jet for $(Z,M,\operatorname{top}\beta,\operatorname{bot}\beta,j,F)$. Then $\theta\cdot c$ is an interpolating jet for $\theta e^{\operatorname{top}\beta\,\operatorname{bot}\beta}_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $z=\xi(Z,M,b)$. By Lemma~\ref{cv:lem:frame}(3) and (JS1), $z^\flat(t)=z=\xi(Z,T_xM,b)$ for every $t\in\mathbb P^1(K)$ and $x\in\W$; by (JS4), $H(z^\flat)=0$ and $J_{\bar N_v}(y_v,z^\flat)=\langle y_v,z\rangle=\langle y_v,\xi(Z,T_{N_v}M,b)\rangle$; and $\Delta_\kappa(b)=0$. So the inequality of Definition~\ref{cv:def:cert}(2) is an equality.

(2) Let $g=b_1Gb_2$. For all but finitely many $t\in K$, $c_i(t)=\xi(Z,T_{[t]}M,b_i)$ ($i=1,2$), hence $\langle c_1(t),c_2(t)\rangle=g$ by the Gram identity of (R2). By (JS2) and as $K$ is infinite, $|g-\langle c_1,c_2\rangle|\le\varepsilon$ for every $\varepsilon>0$, so $\langle c_1,c_2\rangle=g$. At $s_0$ and at these $t$, $\langle c_1(t),c_2(t)\rangle=g\le\langle c_1,c_2\rangle$, so by (JS3) and the additivity of (R2)
\[
 (c_1\boxplus c_2)(t)=\xi(Z,T_xM,b_1)\boxplus\xi(Z,T_xM,b_2)=\xi(Z,T_xM,b_1+b_2)\qquad(x=s,\ t=s_0;\ x=[t]).
\]
By (JS6), $H(c_1\boxplus c_2)<\infty$ and $E_{\bar N}(y;c_1)+E_{\bar N}(y;c_2)\le E_{\bar N}(y;c_1\boxplus c_2)$. Add the inequalities of Definition~\ref{cv:def:cert}(2) for $c_1$, $c_2$ and use $\langle y_v,\xi(Z,T_{N_v}M,b_1+b_2)\rangle=aG(b_1+b_2)=\langle y_v,\xi(Z,T_{N_v}M,b_1)\rangle+\langle y_v,\xi(Z,T_{N_v}M,b_2)\rangle$ (Gram identity) and $\Delta_\kappa(b_1+b_2)=\Delta_\kappa(b_1)+\Delta_\kappa(b_2)$.

(3) Write $\alpha=\operatorname{top}\beta$, $\gamma=\operatorname{bot}\beta$, $e=e^{\alpha\gamma}_j$, $B_c\subseteq K\smallsetminus F$ as in Definition~\ref{cv:def:cert}(1), and $\theta_1=a_\alpha^{\ge j}-a_\gamma^{\ge j}$, $r=a-\theta_1e$ as in Lemma~\ref{cv:lem:weights}(4). By \eqref{cv:eq:TM}, Lemma~\ref{cv:lem:frame}(1) and homogeneity,
\begin{equation}\label{cv:eq:restr}
 \xi(Z,T_xM,\theta e)=\theta\cdot\xi(Z,T_xM,e)=\theta\cdot\xi(Z,T^{\alpha\gamma}_xM,e)\qquad(x\in\W).
\end{equation}
Since $e$ vanishes on the covectors $\operatorname{top}\beta',\operatorname{bot}\beta'$ for $\beta'\ne\beta$, $\Delta_\kappa(\theta e)=\theta\bigl(c_\kappa(e_\alpha)-c_\kappa(e_\gamma)\bigr)$.

\emph{Degree and fibres.} By (JS4), $H(\theta\cdot c)=\theta H(c)<\infty$. As $s_0\notin B_c$, (JS1) and \eqref{cv:eq:restr} give $(\theta\cdot c)(s_0)=\theta\cdot\xi(Z,T^{\alpha\gamma}_sM,e)=\xi(Z,T_sM,\theta e)$, and likewise $(\theta\cdot c)(t)=\xi(Z,T_{[t]}M,\theta e)$ for $t\in K\smallsetminus B_c$.

\emph{The jet functionals at the nodes.} Fix $v$, put $u=N_v$, $\bar u=\bar N_v\notin B_c$, $M_u=T_uM$ and $f=\xi(Z,M_u,e)$. By \eqref{cv:eq:restr} and Definition~\ref{cv:def:cert}(1) with $x=u$, $f=\xi(Z,T^{\alpha\gamma}_uM,e)=c(\bar u)$. We show
\begin{equation}\label{cv:eq:node}
 \langle y_v,f\rangle\le J_{\bar u}(y_v,c).
\end{equation}
By additivity and homogeneity, $y_v=\theta_1\cdot f\boxplus\xi(Z,M_u,r)$, so by (JS5)
\[
 J_{\bar u}(y_v,c)\ge J_{\bar u}(\theta_1\cdot f,c)+\langle\xi(Z,M_u,r)^\flat,c\rangle\ge J_{\bar u}(f,c)-\operatorname{dist}(f,\theta_1\cdot f)\|c\|+\langle\xi(Z,M_u,r)^\flat,c\rangle .
\]
By Lemma~\ref{rp:lem:inner}(1) and $\theta_1\le1$, $\operatorname{dist}(f,\theta_1\cdot f)=(1-\theta_1)\|f\|$; by (JS1), $\|c\|=\|c(\bar u)\|=\|f\|$; by the Gram identity, $\|f\|^2=eGe=\|\xi(Z,M,e)\|^2$; and
\[
 J_{\bar u}(f,c)=J_{\bar u}(c(\bar u),c)\ge\|\xi(Z,M,e)\|^2.
\]
Hence $J_{\bar u}(f,c)-\operatorname{dist}(f,\theta_1\cdot f)\|c\|\ge\theta_1\,eGe$.

For $t\in K\smallsetminus(B_c\cup\{\bar u\})$ put $d=[t]-u$, a unit as $d_0=t-\bar u\ne0$. The matrices $T^{\alpha\gamma}_{[t]}M$ and $T^{\alpha\gamma}_dM_u$ have the covectors $M_\alpha+[t]M_\gamma$ at $\alpha$ and $M_\gamma$ at $\gamma$ (by \eqref{cv:eq:TM}, $(M_u)_\alpha=M_\alpha+uM_\gamma$, $(M_u)_\gamma=M_\gamma$), so by (JS1), Lemma~\ref{cv:lem:frame}(1),(2) and Lemma~\ref{cv:lem:weights}(4),
\[
 \langle\xi(Z,M_u,r)^\flat(t),c(t)\rangle=\langle\xi(Z,M_u,r),\xi(Z,T^{\alpha\gamma}_{[t]}M,e)\rangle=\langle\xi(Z,M_u,r),\xi(Z,T^{\alpha\gamma}_dM_u,e)\rangle=rGe .
\]
By (JS2), as $K$ is infinite, $\langle\xi(Z,M_u,r)^\flat,c\rangle=rGe$. Therefore $J_{\bar u}(y_v,c)\ge\theta_1eGe+rGe=aGe=\langle y_v,f\rangle$, by the Gram identity for $M_u$; this is \eqref{cv:eq:node}.

\emph{The inequality.} By \eqref{cv:eq:restr}, $\xi(Z,T_{N_v}M,\theta e)=\theta\cdot f$ at the node $\bar N_v$, and $\langle y_v,\theta\cdot f\rangle=\theta\langle y_v,f\rangle$ (Lemma~\ref{rp:lem:inner}(1)). By \eqref{cv:eq:node} at every $v$, $H(c)\le c_\kappa(e_\alpha)-c_\kappa(e_\gamma)$ and (JS4),
\[
 \sum_v\bigl\langle y_v,\xi(Z,T_{N_v}M,\theta e)\bigr\rangle-\Delta_\kappa(\theta e)\le\theta\Bigl(\sum_vJ_{\bar N_v}(y_v,c)-H(c)\Bigr)=E_{\bar N}(y;\theta\cdot c).\qedhere
\]
\end{proof}

\begin{lemma}\label{cv:lem:final}
Assume that $\xi$ satisfies (R2) at $\kappa$, let $\mathfrak B$ be a jet structure on $\mathcal M$, and let the data of Definition~\ref{cv:def:cert}(2) admit an interpolating jet $c$ for $b=a$. Then, with $y=\xi(Z,M,a)$, for all $u_1,\dots,u_k\in\mathcal F$
\[
 \sum_{v=1}^k\|y\|\bigl(\|y\|-\operatorname{dist}(u_v,\xi(Z,T_{N_v}M,a))\bigr)-\Delta_\kappa(a)\le\bigl\langle\mathcal I(\bar N,u;\bar s),\xi(Z,T_sM,a)\bigr\rangle .
\]
\end{lemma}

\begin{proof}
Let
\[
 y_v=\xi(Z,T_{N_v}M,a),\qquad y_s=\xi(Z,T_sM,a)=c(s_0).
\]
By the Gram identity,
\[
 \|y_v\|^2=\|y_s\|^2=aGa=\|y\|^2.
\]
By Definition~\ref{cv:def:cert}(2) and (JS7) ($s_0\notin\bar N$),
\[
 k\|y\|^2-\Delta_\kappa(a)=\sum_v\langle y_v,y_v\rangle-\Delta_\kappa(a)\le E_{\bar N}(y;c)\le\bigl\langle\mathcal I(\bar N,y;\bar s),y_s\bigr\rangle .
\]
By Lemma~\ref{ia:lem:metric}(5) and (I2) of Proposition~\ref{rp:prop:interp},
\[
 \bigl\langle\mathcal I(\bar N,u;\bar s),y_s\bigr\rangle\ge\bigl\langle\mathcal I(\bar N,y;\bar s),y_s\bigr\rangle-\|y\|\sum_v\operatorname{dist}(u_v,y_v).
\]
Combine the two inequalities.
\end{proof}

\begin{proposition}[Convexity]\label{cv:prop:R4}
Let $(\zeta,\xi)$ be a functor on $\mathcal M$ satisfying (R2) at $\kappa$, and $\mathfrak B$ a jet structure on $\mathcal M$ in which $\xi$ has transvection jets at $\kappa$. Then $(\zeta,\xi)$ satisfies (R4) at $\kappa$.
\end{proposition}

\begin{proof}
Let $Z$, $M$, $a$, $\operatorname{top}$, $\operatorname{bot}$, $N_1,\dots,N_k$, $s$ and $u_1,\dots,u_k$ be as in (R4); so $a_{\operatorname{top}\beta}\bowtie a_{\operatorname{bot}\beta}$ for all $\beta$, and $\Delta_\kappa(a)$ is the second sum in (R4). Let $\theta_{\beta,l}$ and $a^\circ$ be as in Lemma~\ref{cv:lem:weights}(5), so that
\[
 a=\sum_{\beta\in B,\,l<n}\theta_{\beta,l}\,e^{\operatorname{top}\beta\,\operatorname{bot}\beta}_l+a^\circ,\qquad a^\circ\ge0,\quad a^\circ_{\operatorname{top}\beta}=a^\circ_{\operatorname{bot}\beta}.
\]
Put $F=\{s_0\}\cup\bar N$. For each $(\beta,l)$ choose a transvection jet $c_{\beta,l}$ for $(Z,M,\operatorname{top}\beta,\operatorname{bot}\beta,l,F)$. By Lemma~\ref{cv:lem:cert}(3), $\theta_{\beta,l}\cdot c_{\beta,l}$ is an interpolating jet for $\theta_{\beta,l}e^{\operatorname{top}\beta\,\operatorname{bot}\beta}_l$; by Lemma~\ref{cv:lem:cert}(1), $\xi(Z,M,a^\circ)^\flat$ is an interpolating jet for $a^\circ$; by Lemma~\ref{cv:lem:cert}(2) and induction on the number of summands, their sum under $\boxplus$ is an interpolating jet for $a$. Lemma~\ref{cv:lem:final} gives the inequality of (R4).
\end{proof}

\begin{remark}\label{cv:rem:source}
In \cite{AAC} the jet structure is the space of points of the lattice of families of subspaces over $\mathbb P^1(K)$ of Remark~\ref{pl:rem:bundle}, with the fibres given by evaluation, the jet functionals and the degree obtained as limits from the graded systems approximating a family (compare Definition~\ref{ia:def:J} and Lemma~\ref{ia:lem:count}, where the jet functionals are computed for the finite interpolations at a node set), and (JS1)--(JS7) are proved for every filtered space over $K$.

The transvection jets of the realization functors are obtained there in two steps: for $M=1$, from the block datum of (R7) with blocks as in its item (B), by transporting along $\phi_\beta$ the element of the jet structure attached to the projective line of the Gaussian model $\zeta_\beta$ (the family whose fibres are the projective interpolations of the triple of points of the model at $0,1,\infty$), whose degree is at most $\kappa$; and for nondegenerate $M$, by the transport (R6) and a passage to the limit in the jet structure.

The jet structure is that of Theorem~\ref{jt:thm:jet} (Proposition~\ref{jt:inp:jet}); the two steps are Propositions~\ref{jx:prop:one} and~\ref{jx:prop:general}, which give Proposition~\ref{rp:inp:realization} with Proposition~\ref{jx:inp:taylor}.
\end{remark}

\subsection{Torus data and the passage to a core}\label{rp:sss:core}
We introduce definable endomorphisms, torus data and cores of filtered spaces, and prove that a functor on a core passes to the filtered space with (R1), (R2), (R3), (R7), (T1), (T2$^\circ$), (T3$^\circ$) and (T4) (Lemma~\ref{rp:lem:core}). Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over a field $K$. For a finite set $\iota$ let $\pi_1,\pi_2:W^{\iota\sqcup\iota}\to W^\iota$ be the two projections; they are matrices with entries $0,1$. We apply the definition of endomorphisms in \S\ref{cm:sss:dimmod}.

\begin{definition}\label{rp:def:end}
A $K$-linear map $f:W\to W$ is \emph{definable} if its graph $\Gamma_f=\{(x,fx)\}$ lies in $\mathcal D(\{1,2\})$. For $S\subseteq W^\iota$ put $f\cdot S=\{(fx_i)_{i\in\iota}:x\in S\}$. A \emph{definable automorphism} is a bijective definable map.
\end{definition}

\begin{lemma}[Definable maps]\label{rp:lem:end}
Let $f,g$ be definable, $\iota,\kappa$ finite, $t\in K^{\kappa\times\iota}$ and $S,S'\in\mathcal D(\iota)$.
\begin{enumerate}
\item $fg$ and $f-g$ are definable, $\ker f\in\mathcal D(\{1\})$, $f\cdot S\in\mathcal D(\iota)$, $f\cdot(tS)=t(f\cdot S)$, $f\cdot(S+S')=f\cdot S+f\cdot S'$, and $S\subseteq S'\Rightarrow f\cdot S\subseteq f\cdot S'$.
\item If $f$ is injective, $\lambda(f\cdot S)=\lambda(S)$. If $f$ is a definable automorphism, $f^{-1}$ is definable and $S\mapsto f\cdot S$ is an automorphism of $\mathcal M$ preserving normalized length.
\item Let $\phi:\mathcal M'\to\mathcal M$ be a morphism (Definition~\ref{c0:def:filtered}(3)). For every definable $f$ on $\mathcal M'$ there is a unique definable $\phi_\#f$ on $\mathcal M$ with $\Gamma_{\phi_\#f}=\phi(\Gamma_f)$. Moreover $\phi(f\cdot S)=(\phi_\#f)\cdot\phi(S)$ for $S\in\mathcal D'(\iota)$, $\phi_\#(fg)=\phi_\#f\,\phi_\#g$ and $\phi_\#1=1$; in particular $\phi_\#$ maps definable automorphisms to definable automorphisms.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $i\in\iota$ let $q_i:W^{\iota\sqcup\iota}\to W^{\{1,2\}}$ pick the coordinates $i$ of the two copies. Then $\Gamma^\iota_f=\{(x,f^\iota x)\}=\bigcap_iq_i^{-1}\Gamma_f\in\mathcal D(\iota\sqcup\iota)$ by (C1), and
\[
 f\cdot S=\pi_2\bigl(\Gamma^\iota_f\cap\pi_1^{-1}S\bigr)\in\mathcal D(\iota).
\]
With the coordinate matrices $q_{ab}:W^3\to W^2$, $\Gamma_{fg}=q_{13}(q_{12}^{-1}\Gamma_g\cap q_{23}^{-1}\Gamma_f)$; with $r:W^3\to W^2$, $r(x,y,z)=(x,y-z)$, $\Gamma_{f-g}=r(q_{12}^{-1}\Gamma_f\cap q_{13}^{-1}\Gamma_g)$; and $\ker f=\pi_1(\Gamma_f\cap\pi_2^{-1}0)$. For the remaining assertions, $f^\iota$ is $K$-linear and $f^\kappa t=tf^\iota$ on $W^\iota$ (both apply $f$ coordinatewise and $t$ has entries in $K$); hence
\[
\begin{aligned}
 &f\cdot(tS)=\{f^\kappa tx:x\in S\}=\{tf^\iota x:x\in S\}=t(f\cdot S),\\
 &f\cdot(S+S')=\{f^\iota x+f^\iota x':x\in S,\ x'\in S'\}=f\cdot S+f\cdot S',
\end{aligned}
\]
and $S\subseteq S'$ gives $f\cdot S=\{f^\iota x:x\in S\}\subseteq\{f^\iota x:x\in S'\}=f\cdot S'$.

(2) Let $A=\Gamma^\iota_f\cap\pi_1^{-1}S$. Then $\pi_1A=S$, $\pi_2A=f\cdot S$, $A\cap\pi_1^{-1}0=0$, and $A\cap\pi_2^{-1}0=0$ as $f$ is injective. For a matrix $u$, (C5) with $B'=0$ and Lemma~\ref{c0:lem:lambda}(2) give $\lambda(uA)=\operatorname{rel}(A,u^{-1}0)=\lambda(A)-\lambda(A\cap u^{-1}0)$. Hence $\lambda(S)=\lambda(A)=\lambda(f\cdot S)$.

If $f$ is bijective, $\Gamma_{f^{-1}}$ is the image of $\Gamma_f$ under the swap of coordinates, so $f^{-1}$ is definable; $f\cdot(S\cap S')=f\cdot S\cap f\cdot S'$, $f\cdot W^\iota=W^\iota$, $f\cdot0=0$ and $f\cdot(t^{-1}B)=t^{-1}(f\cdot B)$ by bijectivity, and $S\mapsto f^{-1}\cdot S$ is the inverse map.

(3) Since $\Gamma_f\cap\pi_1^{-1}0=0$ and $\Gamma_f+\pi_1^{-1}0=W'^2$ (here $\pi_1^{-1}0=\{(0,y)\}$), the properties of $\phi$ give $\Gamma\cap\pi_1^{-1}0=0$ and $\Gamma+\pi_1^{-1}0=W^2$ for $\Gamma=\phi(\Gamma_f)$. So for every $x\in W$ there is exactly one $y$ with $(x,y)\in\Gamma$, and $\Gamma$ is the graph of a $K$-linear map $\phi_\#f$. By (C1) and the properties of $\phi$, $\phi(\Gamma^\iota_f)=\Gamma^\iota_{\phi_\#f}$ and
\[
 \phi(f\cdot S)=\pi_2\bigl(\phi(\Gamma^\iota_f)\cap\pi_1^{-1}\phi(S)\bigr)=(\phi_\#f)\cdot\phi(S).
\]
The formula for $\Gamma_{fg}$ in (1) gives $\phi_\#(fg)=\phi_\#f\,\phi_\#g$, and $\Gamma_1=\binom11W'$ gives $\phi_\#1=1$.
\end{proof}

\begin{definition}\label{rp:def:torus}
Let $K=\overline\F_p$. A \emph{torus datum} on $\mathcal M$ is a triple $\mathsf N=(n^+,n^-,C)$ of points $n^\pm$ with $n^+\boxplus n^-=0$ (\emph{opposite points}) and a map $C$ from the Borel sets of $\R$ to $\mathfrak L$ (the \emph{cells}) with
\[
 C(\R)=W,\quad C(E\cap E')=C(E)\wedge C(E'),\quad C(E\cup E')=C(E)\vee C(E'),\quad \lambda(C(E))=\operatorname{law}(n^+)(E),
\]
\[
 C([a,\infty))=n^+_{\ge a},\qquad C((-\infty,-a])=n^-_{\ge a}\qquad(a\in\R).
\]
For $D\in\N$ and $i\in\Z$ the \emph{graded cells} are $C_{D,i}=C(\{a:\lfloor ap^D\rfloor=i\})$. The datum is \emph{complete} if for all $D\in\N$ and $t\in K^\times$ there is a definable $\tau^{\mathsf N}_{D,t}$ with $\tau^{\mathsf N}_{D,t}x=t^ix$ for $x\in C_{D,i}$ and all $i\in\Z$. The \emph{torus family} of a complete $\mathsf N$ is $h^{\mathsf N}_{D,t}=\tau^{\mathsf N}_{D,t^{1/p^D}}$, where $t^{1/p^D}\in K$ is the $p^D$-th root.
\end{definition}

\begin{lemma}[Torus data]\label{rp:lem:torus}
Let $\mathsf N=(n^+,n^-,C)$ be a complete torus datum on $\mathcal M$.
\begin{enumerate}
\item $\tau^{\mathsf N}_{D,t}$ is unique, $\tau^{\mathsf N}_{D,st}=\tau^{\mathsf N}_{D,s}\tau^{\mathsf N}_{D,t}$ and $\tau^{\mathsf N}_{D,1}=1$; each $\tau^{\mathsf N}_{D,t}$ is a definable automorphism, so $h^{\mathsf N}_{D,t}$ acts on $\mathcal M$ by an automorphism preserving normalized length.
\item Let $\phi:\mathcal M'\to\mathcal M$ be a morphism preserving normalized length and $\mathsf N'=(n^+,n^-,C)$ a complete torus datum on $\mathcal M'$. Then $\phi_*\mathsf N'=(\phi_*n^+,\phi_*n^-,\phi\circ C)$ is a complete torus datum on $\mathcal M$ with $\tau^{\phi_*\mathsf N'}_{D,t}=\phi_\#\tau^{\mathsf N'}_{D,t}$, and $\phi_*(h^{\mathsf N'}_{D,t}\cdot y)=h^{\phi_*\mathsf N'}_{D,t}\cdot\phi_*y$ for every point $y$ of $\mathcal M'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $C(\emptyset)=0$, since $\lambda(C(\emptyset))=0$. If $f,g$ both satisfy the definition, $\ker(f-g)\in\mathfrak L$ (Lemma~\ref{rp:lem:end}(1)) contains
\[
 \bigvee_{|i|\le m}C_{D,i}=C\bigl([-m/p^D,(m+1)/p^D)\bigr),\quad\text{of length}\quad\operatorname{law}(n^+)\bigl([-m/p^D,(m+1)/p^D)\bigr)\to1;
\] so $\lambda(\ker(f-g))=1$ and $\ker(f-g)=W$ by strict monotonicity. Since $\tau^{\mathsf N}_{D,t}C_{D,i}\subseteq C_{D,i}$, the product $\tau^{\mathsf N}_{D,s}\tau^{\mathsf N}_{D,t}$ acts by $(st)^i$ on $C_{D,i}$, and $1$ acts by $1^i$; uniqueness gives the identities. Hence $\tau^{\mathsf N}_{D,t}\tau^{\mathsf N}_{D,t^{-1}}=1=\tau^{\mathsf N}_{D,t^{-1}}\tau^{\mathsf N}_{D,t}$, and Lemma~\ref{rp:lem:end}(2) applies.

(2) By Lemma~\ref{rp:lem:inner}(6), $\phi_*n^\pm$ are points and $\phi_*n^+\boxplus\phi_*n^-=\phi_*0=0$. The map $\phi\circ C$ preserves $\wedge,\vee$, $\phi(C(\R))=W$,
\[
 \lambda(\phi C(E))=\lambda'(C(E))=\operatorname{law}(\phi_*n^+)(E),
\]
and $\phi C([a,\infty))=(\phi_*n^+)_{\ge a}$, $\phi C((-\infty,-a])=(\phi_*n^-)_{\ge a}$.

Let $\tau=\tau^{\mathsf N'}_{D,t}$ and $d_i=\binom1{t^i}:W\to W^2$. Then $\Gamma_\tau\cap\pi_1^{-1}C_{D,i}=d_iC_{D,i}$, and applying $\phi$ gives $\Gamma_{\phi_\#\tau}\cap\pi_1^{-1}\phi(C_{D,i})=d_i\phi(C_{D,i})$, i.e.\ $\phi_\#\tau$ acts by $t^i$ on the graded cells $\phi(C_{D,i})$ of $\phi_*\mathsf N'$.

So $\phi_*\mathsf N'$ is complete with $\tau^{\phi_*\mathsf N'}_{D,t}=\phi_\#\tau$ by (1), and by Lemma~\ref{rp:lem:end}(3), $(\phi_*(h\cdot y))_{\ge a}=\phi(h\cdot y_{\ge a})=(\phi_\#h)\cdot\phi(y_{\ge a})$ for $h=h^{\mathsf N'}_{D,t}$.
\end{proof}

\begin{definition}\label{rp:def:core}
Let $\mathfrak W$ be a filtered space over $K=\overline\F_p$ on which $\mathcal G$ acts by automorphisms preserving normalized length. A \emph{core} of $\mathfrak W$ is a filtered space $\mathfrak W'$ over $K$ with such an action of $\mathcal G$ and a morphism $\phi:\mathfrak W'\to\mathfrak W$ preserving normalized length such that:
\begin{enumerate}
\item[(Co1)] $\phi(g\cdot S)=g\cdot\phi(S)$ for $g\in\mathcal G$;
\item[(Co2)] for every finite $\iota$, $\phi(\mathcal D'(\iota))$ is the set of objects of $\mathcal D(\iota)$ which is the closure, for $d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$, of the family generated under $\cap$, $+$, images and preimages by matrices over $K$ by the steps $F(x)_{\ge a}$ $(x\in\mathcal P,\ a\in\R)$ of the partition-point map $F$ of $\mathfrak W$ (that of (R1); Definition~\ref{mp:def:pspace}), this closure being the family of standard subspaces of $\mathfrak W$;
\item[(Co3)] $\phi_*\eta'(Z_1)=\eta(Z_1)$ for every $Z_1$ depending on a finite set of factors, for the points $\eta'(Z_1)$, $\eta(Z_1)$ attached to the partition defined by $Z_1$ in $\mathfrak W'$ and in $\mathfrak W$.
\end{enumerate}
The standard subspaces of $\mathfrak W'$ are the objects of the $\mathcal D'(\iota)$. For a functor $(\zeta',\xi')$ on $\mathfrak W'$ put $\phi_*(\zeta',\xi')=(\phi_*\circ\zeta',\phi_*\circ\xi')$.
\end{definition}

\begin{remark}\label{rp:rem:core}
For $\mathfrak W_P$ the steps of the partition points are $F_P(x)_{\ge a}=\operatorname{red}_P(F(x)_a)$ (Definition~\ref{pp:def:FP}). A filtered space with partition points has a core (Corollary~\ref{ob:cor:core}); for $\mathfrak W_P$ see Remark~\ref{mp:rem:effect}. As every object of $\mathcal D'(\iota)$ is standard in $\mathfrak W'$, a point $y$ of $\mathfrak W'$ is measurable with respect to $Z_1$ if $g\cdot y=y$ for every $g\in\mathcal G$ with $Z_1\circ g^{-1}=Z_1$.
\end{remark}

Consider the following variants of (T2), (T3) for a functor on a filtered space:
\begin{enumerate}
\item[(T2$^\circ$)] for every jointly uniform $Z$ indexed by $A$ and every $l\in A$ there is a complete torus datum whose torus family is a torus family for $(Z,l)$;
\item[(T3$^\circ$)] (T3), with the common torus families taken to be torus families of complete torus data.
\end{enumerate}
By Lemma~\ref{rp:lem:torus}(1), (T2$^\circ$) and (T3$^\circ$) imply (T2) and (T3).

\begin{lemma}[Passage to a core]\label{rp:lem:core}
Let $(\mathfrak W',\phi)$ be a core of $\mathfrak W$, $(\zeta',\xi')$ a functor on $\mathfrak W'$ and $(\zeta,\xi)=\phi_*(\zeta',\xi')$.
\begin{enumerate}
\item If $(\zeta',\xi')$ satisfies (R2), any of its identities, (R3), (T1) or (T4), so does $(\zeta,\xi)$, with the same $\kappa$ and constants.
\item If $(\zeta',\xi')$ satisfies (T2$^\circ$) or (T3$^\circ$), so does $(\zeta,\xi)$, with the torus data $\phi_*\mathsf N$.
\item If $(\zeta',\xi')$ satisfies the closeness of (R7) with the data $(\Omega_\beta,o_\beta,\phi_\beta,\zeta_\beta)$, then $(\zeta,\xi)$ satisfies it with $(\Omega_\beta,o_\beta,\phi\circ\phi_\beta,\zeta_\beta)$; the identities and the orthogonality required of a Frobenius block datum in (R1) pass from $\zeta'$ to $\zeta$.
\item If $\zeta'$ satisfies (R1) except for the condition on the steps of $\zeta'(E,a)$, then $\zeta$ satisfies (R1), with the same $\kappa,\kappa_1,l_1$ and the Frobenius block data of (3).
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:inner}(6), $\phi_*$ is an isometry commuting with $\boxplus$, scaling and $0$, so it preserves $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$; it preserves laws (Lemma~\ref{rp:lem:monotone}), hence normality, and $c$-closeness; and $\phi_*(g\cdot y)=g\cdot\phi_*y$ for $g\in\mathcal G$ by (Co1) of Definition~\ref{rp:def:core}.

(1) Each identity of (R2) is an equation between values of $\xi',\zeta'$, sums $\boxplus$ and scalings, or $g\cdot$, or the value of $\langle\cdot,\cdot\rangle$; applying $\phi_*$ gives the same for $\xi,\zeta$. (R3) is preserved by the isometry. (T1) and (T4) are equalities between values of $\xi'$, resp.\ $\zeta'$, at two arguments; applying $\phi_*$ to both sides gives them for $\xi=\phi_*\xi'$, resp.\ $\zeta=\phi_*\zeta'$.

(2) Let $\mathsf N$ be a complete torus datum on $\mathfrak W'$ whose torus family is a torus family for $(Z,l)$. By Lemma~\ref{rp:lem:torus}(2), $\phi_*(h^{\mathsf N}_{D,t}\cdot\xi'(Z,M,a))=h^{\phi_*\mathsf N}_{D,t}\cdot\xi(Z,M,a)$, and $\phi_*$ preserves $c/p^D$-closeness; likewise $h^{\phi_*\mathsf N}_{D,t}\cdot\zeta(Z,b)=\phi_*(h^{\mathsf N}_{D,t}\cdot\zeta'(Z,b))=\zeta(Z,b)$.

So the torus family of $\phi_*\mathsf N$ is a torus family for $(Z,l)$ and $(\zeta,\xi)$. The family $V$ of (T3$^\circ$) does not depend on the space.

(3) $\phi\circ\phi_\beta$ is a morphism preserving normalized length; the points $\phi_*\phi_\beta(U_D(x)\cdot o_\beta)$ and $\xi(E,e_{\beta,0}+ze_{\beta,1},\delta_{j_\beta})$ are the images under $\phi_*$ of $c/p^D$-close points. The identities and the vanishing of inner products are preserved by $\phi_*$.

(4) The equalities, inner products, distances, normality and means in (R1) are preserved by $\phi_*$, and so is $\eta_{l}(Z_1)=l\cdot\eta(Z_1)$ by (Co3) of Definition~\ref{rp:def:core}; the truncation at level $t$ is defined by the steps, so $\phi_*(y^{(t)})=(\phi_*y)^{(t)}$. The steps $\phi(\zeta'(E,a)_{\ge x})$ of $\zeta(E,a)$ are standard.

For the Pythagoras identity let $y$ be a point of $\mathfrak W$ measurable with respect to $Z_1$ (the definition after (R1)): its steps are standard and $g\cdot y=y$ for every $g\in\mathcal G$ with $Z_1\circ g^{-1}=Z_1$. The map $\phi$ is injective and an order embedding, since $\phi(A)\le\phi(B)$ gives
\[
 \lambda(A\wedge B)=\lambda(\phi(A)\wedge\phi(B))=\lambda(A),
\]
hence $A\le B$.

So $x_{\ge a}=\phi^{-1}(y_{\ge a})$ is decreasing; for $a_k\uparrow c$ the greatest lower bound $B$ of $x_{\ge a_k}$ (Lemma~\ref{c0:lem:lambda}(6)) contains $x_{\ge c}$ and
\[
 \lambda(B)=\lim\lambda(y_{\ge a_k})=\lambda(y_{\ge c})=\lambda(x_{\ge c}),
\]
so $B=x_{\ge c}$; likewise $\bigvee_ax_{\ge a}=W'$ and $\bigwedge_ax_{\ge a}=0$.

Hence $x$ is a point with $\phi_*x=y$; its steps lie in $\mathcal D'(\{1\})$ (they exist since the steps of $y$ are standard, i.e.\ lie in $\phi(\mathcal D'(\{1\}))$), so they are standard in $\mathfrak W'$; and $\phi_*(g\cdot x)=g\cdot y=y=\phi_*x$ gives $g\cdot x=x$, as $\phi_*$ is an isometry. So $x$ is measurable with respect to $Z_1$ in $\mathfrak W'$. So the Pythagoras identity for $\zeta$ is the image of that for $\zeta'$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{rp:prop:realization}]
Let $(\mathfrak W'_P,\phi_P)$ be the core and $(\Omega_P,X_P,\varphi_P)$ the realizing model fixed after Proposition~\ref{rp:inp:realization}, with its functors $(\zeta'_P,\xi'_P)$ and $(\zeta_P,\xi_P)$ (Definition~\ref{rp:def:data}), and $\mathcal I$ as in Definition~\ref{rp:def:interp}; by Proposition~\ref{rp:prop:interp}, $\mathcal I$ exists and satisfies (I1), (I2).

By Lemma~\ref{gm:lem:congr}, $(\zeta'_P,\xi'_P)$ satisfies (T1). By Proposition~\ref{rp:prop:data}(2) and Proposition~\ref{gm:prop:move}, $(\varphi_P,\Lambda_P)$ has the move property (M); by Proposition~\ref{gm:prop:functor}, $(\zeta'_P,\xi'_P)$ satisfies the base identity (by the definition of $\zeta_{\Lambda_P}$), the pull and equivariance identities of (R2), (T2$^\circ$), (T4), and the parts of (R1) not listed in Proposition~\ref{rp:prop:data}(3), (4): $\kappa=\sigma^2>0$, normality, mean zero, the tail bound for the truncation (Lemma~\ref{gm:lem:trunc}), additivity, homogeneity, the Gram identity, the restriction and equivariance identities with $M=1$, and the invariance under $E'_\alpha=uE_\alpha+\chi E_\gamma$.

By Lemma~\ref{gm:lem:ext}, it satisfies (T3$^\circ$). With Proposition~\ref{rp:prop:data}(3), (4), $(\zeta'_P,\xi'_P)$ satisfies (R1) with $\kappa_1=\kappa_1(\gamma_{\rm int})$, $l_1=\lambda$, except for the condition on the steps of $\zeta'_P(E,a)$, and (R7), with block data satisfying (B).

By Lemma~\ref{rp:lem:core}, $(\zeta_P,\xi_P)$ satisfies (R1) with the same constants, the base, pull and equivariance identities of (R2), (R7) with the block data $(\Omega_\beta,\phi_P\circ\phi_\beta,\zeta_\beta)$, which satisfy (B) since $\Omega_\beta$, $\zeta_\beta$ and $o_\beta$ are unchanged, (T1), (T2$^\circ$), (T3$^\circ$) and (T4), hence (T2) and (T3) (Lemma~\ref{rp:lem:torus}(1)), and so (R2) and (R6) by Lemma~\ref{rp:lem:R2}; by (R2), Proposition~\ref{rp:inp:realization} and Proposition~\ref{cv:prop:R4} for $\mathcal M=\mathfrak W_P$ and $\mathfrak B=\mathfrak B_P$, it satisfies (R4) at $\kappa=\sigma^2$; (R3) holds with $l=l_1=\lambda$ by Proposition~\ref{rp:prop:R3}, and (R5) by Proposition~\ref{rp:prop:R5}.
\end{proof}

\begin{remark}\label{rp:rem:status}
The proof of the transfer for atoms (Lemma~\ref{inp:engtransfer}) uses, from outside this section: the parameters of Lemma~\ref{ea:lem:params} ($\lambda\ge Q^{60}$, $\sigma\ge\frac{57}{100}\lambda$) and the data (iii) ($D_0\ge J$); (Rep), (Cls) of Proposition~\ref{inp:engchar0}; (Q5) of Proposition~\ref{inp:qchar0}; the action (G) of $\mathcal G$ in Proposition~\ref{bt:inp:building}; Proposition~\ref{rp:inp:model}; the realization propositions (Definition~\ref{rp:def:inputs}), Lemma~\ref{mp:inp:pdig}, Propositions~\ref{mp:inp:inv}, \ref{pl:inp:test}, \ref{jx:inp:taylor}, \ref{jx:prop:real} and~\ref{cv:prop:R4}; Theorem~\ref{ob:thm:orbit}; and (RQ) of Proposition~\ref{c0:prop:model}.
\end{remark}

\section{Jet structures on filtered spaces}\label{jt:ss:jet}
\sectionopening{We construct the jet structures of Definition~\ref{cv:def:jet} and the regular bundle structures of Definitions~\ref{pl:def:bundle} and~\ref{pl:def:reg} on every filtered space over $K=\overline\F_p$ ($p$ odd), from explicitly constructed jet functionals and degrees (Theorem~\ref{jt:thm:jet}, Corollary~\ref{jt:cor:reg}). The jet structure is the space of points of a lattice of families of subspaces indexed by $\mathbb P^1(K)$ (a \emph{bundle lattice}, Definition~\ref{jt:def:blat}), equipped with jet functionals and a degree. In \S\ref{jt:sss:len} we observe that the space of points, its metric and the sum $\boxplus$ of \S\ref{rp:sss:points} are defined for every lattice with a strictly monotone modular length and limits of monotone sequences (Lemma~\ref{jt:lem:transfer}), and we prove two facts on monotone maps: a criterion for the compatibility with $\boxplus$ (Lemma~\ref{jt:lem:box}) and the convergence of products along a family of maps (Lemma~\ref{jt:lem:lim}). In \S\ref{jt:sss:blat} we derive (JS1)--(JS3) of Definition~\ref{cv:def:jet} and the regularity (B4) for every bundle lattice (Proposition~\ref{jt:prop:metric}). In \S\ref{j2:sss:sys} we define graded systems of forms and prove the drop inequality for their meets and saturated sums (Proposition~\ref{j2:prop:drop}), and in \S\ref{j2:sss:alat} we construct from them a bundle lattice $\mathfrak A(\mathcal M)$ on every filtered space over $K$ (Theorem~\ref{j2:thm:blat}). In \S\ref{j3:sss:jets} we define the jet spaces and the jet functionals of graded systems and prove their basic properties (Proposition~\ref{j3:prop:Jsys}); a four-point inequality for products of points (Lemma~\ref{j3:lem:quad}) is proved in \S\ref{jt:sss:len}. In \S\ref{j4:sss:lat} we extend the jet functionals to $\mathfrak A(\mathcal M)$ through the jets of the Frobenius descent (Lemma~\ref{j4:lem:down}, Proposition~\ref{j4:prop:lat}), and in \S\ref{j4:sss:pt} we define the jet functionals $J_s(z,\xi)$ of points of $\mathfrak A(\mathcal M)$ and prove (JS4) for $J$, (JS5), (JT1), (JT2) and (JT5)--(JT7) (Theorem~\ref{j4:thm:J}); in \S\ref{j4:sss:js6} we prove (JS6) (Proposition~\ref{j4:prop:JS6}); and in \S\ref{j5:sss:interp} we prove the existence of interpolating elements (JT4) (Theorem~\ref{j5:thm:JT4}). In \S\ref{jt:sss:input} we collect these properties (Proposition~\ref{jt:inp:jet}) and derive (JS7) and all of Definition~\ref{cv:def:jet} (Theorem~\ref{jt:thm:jet}) and a regular bundle structure (Corollary~\ref{jt:cor:reg}). We use the filtered spaces and the calculus of Definition~\ref{c0:def:filtered} and Lemma~\ref{c0:lem:lambda}, the points of \S\ref{rp:sss:points}, and the projective interpolation $\mathcal I(N,u;s)$ of Proposition~\ref{gm:prop:satproj}.}

\subsection{Length lattices}\label{jt:sss:len}
We extend the points of \S\ref{rp:sss:points} from the lattices of filtered spaces to length lattices, and prove Lemmas~\ref{jt:lem:hoeff}, \ref{jt:lem:box} and~\ref{jt:lem:lim} on products and monotone maps.

\begin{definition}\label{jt:def:len}
A \emph{length lattice} is a lattice $(\mathfrak A,\le,\vee,\wedge)$ with a greatest element $1$ and a least element $0$, with a function $\operatorname{val}:\mathfrak A\to\R$ such that:
\begin{enumerate}
\item[(LL1)] $\operatorname{val}$ is strictly monotone, $\operatorname{val}(0)=0$ and $\operatorname{val}(1)=1$;
\item[(LL2)] $\operatorname{val}(x\vee y)+\operatorname{val}(x\wedge y)=\operatorname{val}(x)+\operatorname{val}(y)$ for $x,y\in\mathfrak A$;
\item[(LL3)] every increasing sequence $(x_n)$ in $\mathfrak A$ has a least upper bound $\bigvee_nx_n$, every decreasing sequence has a greatest lower bound $\bigwedge_nx_n$, and $\operatorname{val}(\bigvee_nx_n)=\lim_n\operatorname{val}(x_n)$, $\operatorname{val}(\bigwedge_nx_n)=\lim_n\operatorname{val}(x_n)$ respectively.
\end{enumerate}
\end{definition}

By Definition~\ref{c0:def:filtered}(1) and Lemma~\ref{c0:lem:lambda}(2), (3), (6), the lattice $\mathfrak L$ of a filtered space, with $1=W$ and $\operatorname{val}=\lambda$, is a length lattice. For a length lattice we define, with $(\mathfrak A,1,0,\operatorname{val})$ in place of $(\mathfrak L,W,0,\lambda)$: filtrations as in Definition~\ref{c0:def:filtered}(2); points, laws, the origin and the scalar multiplication as in Definition~\ref{rp:def:points}; the couplings $\nu_{x,y}$ by \eqref{rp:eq:coupling}; $\operatorname{dist}$, $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$ as before Lemma~\ref{rp:lem:metric}; step-finite points and sums as before Lemma~\ref{rp:lem:sum}; and $x\boxplus y$ by Definition~\ref{rp:def:boxplus}.

The set of points is $\mathcal P(\mathfrak A)$. For a monotone map $\phi:\mathfrak A\to\mathfrak A'$ of length lattices with $\operatorname{val}'\circ\phi=\operatorname{val}$ put $(\phi_*x)_{\ge a}=\phi(x_{\ge a})$.

\begin{lemma}[Transfer]\label{jt:lem:transfer}
Let $\mathfrak A$, $\mathfrak A'$ be length lattices. Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, \ref{rp:lem:sum}, \ref{rp:lem:superadd}, \ref{rp:lem:midpoint} and~\ref{rp:lem:densecomplete}, Proposition~\ref{rp:prop:points}(1) and ($\Phi$1)--($\Phi$4), and Lemma~\ref{rp:lem:inner}(1)--(3), (5) hold for $\mathcal P(\mathfrak A)$.

Lemma~\ref{rp:lem:monotone} holds for monotone maps $\phi:\mathfrak A\to\mathfrak A'$ with $\operatorname{val}'\circ\phi=\operatorname{val}$, and for such maps
\begin{equation}\label{jt:eq:monprod}
 \langle\phi_*x,\phi_*y\rangle\ge\langle x,y\rangle,\qquad \|\phi_*x\|=\|x\|\qquad(x,y\in\mathcal P(\mathfrak A)).
\end{equation}
Lemma~\ref{rp:lem:inner}(6) holds for lattice homomorphisms $\phi:\mathfrak A\to\mathfrak A'$ with $\operatorname{val}'\circ\phi=\operatorname{val}$.
\end{lemma}

\begin{proof}
The proofs of the cited results use, of the lattice $\mathfrak L$ and of $\lambda$, only: the lattice operations, $W$ and $0$; the strict monotonicity of $\lambda$ with $\lambda(0)=0$, $\lambda(W)=1$; the modularity $\lambda(A\vee B)+\lambda(A\wedge B)=\lambda(A)+\lambda(B)$; the rules \eqref{eq:relrules} and Lemma~\ref{lem:symdist}, which are derived from monotonicity and modularity alone; and the existence of greatest lower and least upper bounds of monotone sequences with the continuity of $\lambda$ along them (Lemma~\ref{c0:lem:lambda}(6)), which enters through the two facts stated at the beginning of \S\ref{rp:sss:points}, the continuity from above in the proof of Lemma~\ref{rp:lem:coupling}, the first paragraph of the proof of Lemma~\ref{rp:lem:monotone}, and the proof of Lemma~\ref{rp:lem:densecomplete}(2).

These are (LL1)--(LL3). The inequality \eqref{jt:eq:monprod} is shown in the proof of Lemma~\ref{rp:lem:monotone}, together with $\operatorname{law}(\phi_*x)=\operatorname{law}(x)$.
\end{proof}

In particular $\mathcal P(\mathfrak A)$ is a complete metric space, every pair of points has a unique midpoint $m(x,y)$, $x\boxplus y=2\cdot m(x,y)$, and $m(x,y)=\frac12\cdot(x\boxplus y)$, as $\frac12\cdot(2\cdot m)=m$ (Definition~\ref{rp:def:points}(3)).

For Borel probability measures $\mu_1,\mu_2$ on $\R$ with finite second moments put, for $a\in\R$ and $i=1,2$,
\[
 T_i(a)=\mu_i([a,\infty))\ (a>0),\qquad T_i(a)=\mu_i((-\infty,a))\ (a\le0),\qquad h_{\mu_1,\mu_2}(a,b)=\min\bigl(T_1(a),T_2(b)\bigr).
\]

\begin{lemma}[Products as integrals]\label{jt:lem:hoeff}
Let $\mathfrak A$ be a length lattice, $x,y\in\mathcal P(\mathfrak A)$, $\mu_1=\operatorname{law}(x)$, $\mu_2=\operatorname{law}(y)$, and
\[
 G_{x,y}(a,b)=\operatorname{val}(x_{\ge a}\wedge y_{\ge b})-[b\le0]\,\mu_1([a,\infty))-[a\le0]\,\mu_2([b,\infty))+[a\le0][b\le0].
\]
Then $\langle x,y\rangle=\iint G_{x,y}(a,b)\,da\,db$, $|G_{x,y}|\le h_{\mu_1,\mu_2}$, and $\iint h_{\mu_1,\mu_2}\,da\,db\le2\|x\|\,\|y\|$.
\end{lemma}

\begin{proof}
The identity is shown in the proof of Lemma~\ref{rp:lem:monotone} (Lemma~\ref{jt:lem:transfer}). Write $\nu=\nu_{x,y}$, so $\operatorname{val}(x_{\ge a}\wedge y_{\ge b})=\nu(\{u\ge a,v\ge b\})$ by \eqref{rp:eq:coupling}. In the four quadrants,
\[
 G_{x,y}(a,b)=\begin{cases}\nu(\{u\ge a,\ v\ge b\})&a>0,\ b>0,\\ -\nu(\{u\ge a,\ v<b\})&a>0,\ b\le0,\\ -\nu(\{u<a,\ v\ge b\})&a\le0,\ b>0,\\ \nu(\{u<a,\ v<b\})&a\le0,\ b\le0,\end{cases}
\]
since the marginals of $\nu$ are $\mu_1,\mu_2$; in each case $|G_{x,y}(a,b)|\le\min(T_1(a),T_2(b))$. For the integral, $\min(T_1(a),T_2(b))=\int_0^1[w<T_1(a)][w<T_2(b)]\,dw$; with $q^+_i(w)=|\{a>0:T_i(a)>w\}|$ and $q^-_i(w)=|\{a\le0:T_i(a)>w\}|$ ($|\cdot|$ the Lebesgue measure) Tonelli's theorem gives
\[
 \iint_{\pm a>0,\ \pm' b>0}h_{\mu_1,\mu_2}\,da\,db=\int_0^1q^\pm_1(w)\,q^{\pm'}_2(w)\,dw\le\Bigl(\int_0^1q^\pm_1(w)^2\,dw\Bigr)^{1/2}\Bigl(\int_0^1q^{\pm'}_2(w)^2\,dw\Bigr)^{1/2}
\]
(with $\pm a>0$ read as $a\le0$ for the sign $-$). Again by Tonelli's theorem, as $T_i$ is nonincreasing on $(0,\infty)$ and nondecreasing on $(-\infty,0]$,
\[
 \int_0^1q^+_i(w)^2\,dw=\iint_{a,a'>0}T_i(\max(a,a'))\,da\,da'=2\int_0^\infty a\,\mu_i([a,\infty))\,da=\int u_+^2\,d\mu_i,
\]
\[
 \int_0^1q^-_i(w)^2\,dw=\iint_{a,a'\le0}T_i(\min(a,a'))\,da\,da'=2\int_{-\infty}^0|a|\,\mu_i((-\infty,a))\,da=\int u_-^2\,d\mu_i,
\]
by the layer cake formula. With $\alpha_\pm=(\int u_\pm^2\,d\mu_1)^{1/2}$, $\beta_\pm=(\int v_\pm^2\,d\mu_2)^{1/2}$, the sum over the quadrants is at most $(\alpha_++\alpha_-)(\beta_++\beta_-)\le\sqrt2\|x\|\cdot\sqrt2\|y\|$, as $\alpha_+^2+\alpha_-^2=\|x\|^2$ and $\beta_+^2+\beta_-^2=\|y\|^2$ (Lemma~\ref{rp:lem:metric}(5)).
\end{proof}

\begin{lemma}[Compatibility with sums]\label{jt:lem:box}
Let $\phi:\mathfrak A\to\mathfrak A'$ be a monotone map of length lattices with $\operatorname{val}'\circ\phi=\operatorname{val}$, and $x,y\in\mathcal P(\mathfrak A)$ with $\langle\phi_*x,\phi_*y\rangle\le\langle x,y\rangle$. Then $\langle\phi_*x,\phi_*y\rangle=\langle x,y\rangle$ and $\phi_*(x\boxplus y)=\phi_*x\boxplus\phi_*y$.
\end{lemma}

\begin{proof}
The equality is \eqref{jt:eq:monprod}. Put $\sigma=\phi_*(x\boxplus y)$ and $\tau=\phi_*x\boxplus\phi_*y$. By \eqref{jt:eq:monprod} and Lemma~\ref{rp:lem:inner}(3) (in $\mathcal P(\mathfrak A)$ and $\mathcal P(\mathfrak A')$, Lemma~\ref{jt:lem:transfer}),
\[
 \|\sigma\|^2=\|x\boxplus y\|^2=\|x\|^2+\|y\|^2+2\langle x,y\rangle,\qquad \|\tau\|^2=\|\phi_*x\|^2+\|\phi_*y\|^2+2\langle\phi_*x,\phi_*y\rangle=\|\sigma\|^2,
\]
\[
 \langle\tau,\sigma\rangle\ge\langle\phi_*x,\sigma\rangle+\langle\phi_*y,\sigma\rangle\ge\langle x,x\boxplus y\rangle+\langle y,x\boxplus y\rangle\ge\|x\|^2+\langle x,y\rangle+\langle y,x\rangle+\|y\|^2=\|\sigma\|^2 .
\]
Hence $\operatorname{dist}(\sigma,\tau)^2=\|\sigma\|^2+\|\tau\|^2-2\langle\sigma,\tau\rangle\le0$.
\end{proof}

\begin{lemma}[Limits of products]\label{jt:lem:lim}
Let $\mathfrak A$, $\mathfrak A'$ be length lattices, $T$ a set and $\phi_t:\mathfrak A\to\mathfrak A'$ $(t\in T)$ monotone maps with $\operatorname{val}'\circ\phi_t=\operatorname{val}$ such that for all $x,y\in\mathfrak A$ and $\varepsilon>0$
\[
 \bigl|\operatorname{val}'\bigl(\phi_t(x)\wedge\phi_t(y)\bigr)-\operatorname{val}(x\wedge y)\bigr|\le\varepsilon\qquad\text{for all but finitely many }t\in T .
\]
Then for $\xi,\eta\in\mathcal P(\mathfrak A)$ and $\varepsilon>0$, $|\langle\phi_{t*}\xi,\phi_{t*}\eta\rangle-\langle\xi,\eta\rangle|\le\varepsilon$ for all but finitely many $t\in T$.
\end{lemma}

\begin{proof}
Otherwise there are $\varepsilon>0$ and pairwise distinct $t_1,t_2,\dots$ in $T$ with $|\langle\phi_{t_n*}\xi,\phi_{t_n*}\eta\rangle-\langle\xi,\eta\rangle|>\varepsilon$. Put $\xi_n=\phi_{t_n*}\xi$, $\eta_n=\phi_{t_n*}\eta$.

By Lemma~\ref{rp:lem:monotone} (Lemma~\ref{jt:lem:transfer}), $\operatorname{law}(\xi_n)=\operatorname{law}(\xi)=\mu_1$ and $\operatorname{law}(\eta_n)=\operatorname{law}(\eta)=\mu_2$, so $G_{\xi_n,\eta_n}(a,b)-G_{\xi,\eta}(a,b)=\operatorname{val}'(\phi_{t_n}(\xi_{\ge a})\wedge\phi_{t_n}(\eta_{\ge b}))-\operatorname{val}(\xi_{\ge a}\wedge\eta_{\ge b})$, which tends to $0$ for every $(a,b)$ by the hypothesis, as the $t_n$ are distinct.

By Lemma~\ref{jt:lem:hoeff}, $|G_{\xi_n,\eta_n}|\le h_{\mu_1,\mu_2}$ with $h_{\mu_1,\mu_2}$ integrable, and dominated convergence gives $\langle\xi_n,\eta_n\rangle=\iint G_{\xi_n,\eta_n}\to\iint G_{\xi,\eta}=\langle\xi,\eta\rangle$, a contradiction.
\end{proof}

\begin{lemma}[Four points]\label{j3:lem:quad}
Let $\mathfrak A$ be a length lattice and $x,x',y,y'\in\mathcal P(\mathfrak A)$. Then
\[
 \langle x,y\rangle-\langle x',y\rangle-\langle x,y'\rangle+\langle x',y'\rangle\le\operatorname{dist}(x,x')\operatorname{dist}(y,y'),\qquad \langle x,y\rangle-\langle x,y'\rangle\le\|x\|\operatorname{dist}(y,y').
\]
\end{lemma}

\begin{proof}
Write $d=\operatorname{dist}$. By Lemma~\ref{jt:lem:transfer} (Proposition~\ref{rp:prop:points}(1), Lemma~\ref{rp:lem:midpoint}) every pair $(u,v)$ of points has a midpoint $m(u,v)$ satisfying \eqref{rp:eq:CN}. Fix $u,v$, $D=d(u,v)$, and define $\gamma_t$ for dyadic $t\in[0,1]$ by $\gamma_0=u$, $\gamma_1=v$, $\gamma_{(2j+1)/2^{k+1}}=m(\gamma_{j/2^k},\gamma_{(j+1)/2^k})$. We claim, for dyadic $t$ and all points $w$,
\begin{equation}\label{j3:eq:tCN}
 d(w,\gamma_t)^2\le(1-t)\,d(w,u)^2+t\,d(w,v)^2-t(1-t)D^2 .
\end{equation}
This holds for $t\in\{0,1\}$. Let $a<b$ be consecutive dyadics of level $k$ for which \eqref{j3:eq:tCN} holds, and $t=\frac12(a+b)$. With $w=u$, resp.\ $w=v$, \eqref{j3:eq:tCN} gives $d(u,\gamma_a)\le aD$ and $d(\gamma_b,v)\le(1-b)D$, so
\[
 d(\gamma_a,\gamma_b)\ge D-aD-(1-b)D=(b-a)D.
\]
By \eqref{rp:eq:CN} for $\gamma_t=m(\gamma_a,\gamma_b)$ and \eqref{j3:eq:tCN} at $a$, $b$,
\[
 d(w,\gamma_t)^2\le\tfrac12d(w,\gamma_a)^2+\tfrac12d(w,\gamma_b)^2-\tfrac14(b-a)^2D^2\le(1-t)\,d(w,u)^2+t\,d(w,v)^2-c\,D^2,
\]
with
\[
 c=\frac12(a-a^2+b-b^2)+\frac14(b-a)^2=t-t^2.
\]
Induction on $k$ gives \eqref{j3:eq:tCN}.

Now let $u=x'$, $v=y$, $t$ dyadic, $A=d(x,\gamma_t)$, $B=d(y',\gamma_t)$. By the triangle inequality and $2t(1-t)AB\le(1-t)^2A^2+t^2B^2$,
\[
 t(1-t)\,d(x,y')^2\le t(1-t)(A+B)^2\le(1-t)A^2+tB^2 .
\]
Insert \eqref{j3:eq:tCN} for $w=x$ and $w=y'$:
\[
 t(1-t)\,Q\le(1-t)^2d(x,x')^2+t^2d(y,y')^2,\qquad Q=d(x,y')^2+d(x',y)^2-d(x,y)^2-d(x',y')^2 .
\]
By continuity this holds for all $t\in[0,1]$. If $\alpha=d(x,x')$ and $\beta=d(y,y')$ are positive, $t=\alpha/(\alpha+\beta)$ gives $Q\le2\alpha\beta$; if $\alpha=0$ or $\beta=0$, then $x=x'$ or $y=y'$ and $Q=0$. By the definition of $\langle\cdot,\cdot\rangle$, the left side of the first inequality is $\frac12Q$. The second inequality is the first with $x'=0$, as $\langle0,\cdot\rangle=0$ (Lemma~\ref{rp:lem:inner}(1)).
\end{proof}

\subsection{Bundle lattices}\label{jt:sss:blat}
We define bundle lattices on a filtered space over $K$ and their fibres and constant elements, and prove (JS1)--(JS3) of Definition~\ref{cv:def:jet} and (B4) of Definition~\ref{pl:def:reg} for the space of points of a bundle lattice (Proposition~\ref{jt:prop:metric}). Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K$ with lattice $\mathfrak L$ and normalized length $\lambda$.

\begin{definition}\label{jt:def:blat}
A \emph{bundle lattice} on $\mathcal M$ is a set $\mathfrak A$ of families $x=(x(s))_{s\in\mathbb P^1(K)}$ of elements of $\mathfrak L$, partially ordered by $x\le y$ if and only if $x(s)\subseteq y(s)$ for all $s$, such that for $x,y\in\mathfrak A$ and $S,T\in\mathfrak L$:
\begin{enumerate}
\item[(BL1)] the constant family $S^\flat$, $S^\flat(s)=S$, lies in $\mathfrak A$;
\item[(BL2)] $\lambda(x(s))$ does not depend on $s$; we write $\operatorname{val}(x)$ for it;
\item[(BL3)] $x$ and $y$ have a least upper bound $x\vee y$ and a greatest lower bound $x\wedge y$ in $(\mathfrak A,\le)$;
\item[(BL4)] $\operatorname{val}(x\vee y)+\operatorname{val}(x\wedge y)=\operatorname{val}(x)+\operatorname{val}(y)$;
\item[(BL5)] every increasing sequence $(x_n)$ in $\mathfrak A$ has an upper bound $b\in\mathfrak A$ with $\operatorname{val}(b)=\lim_n\operatorname{val}(x_n)$, and every decreasing sequence has a lower bound $b\in\mathfrak A$ with $\operatorname{val}(b)=\lim_n\operatorname{val}(x_n)$;
\item[(BL6)] for every $\varepsilon>0$, $|\lambda(x(t)\cap y(t))-\operatorname{val}(x\wedge y)|\le\varepsilon$ for all but finitely many $t\in\mathbb P^1(K)$;
\item[(BL7)] $(S\cap T)^\flat=S^\flat\wedge T^\flat$ and $(S+T)^\flat=S^\flat\vee T^\flat$.
\end{enumerate}
The \emph{fibre map} at $s\in\mathbb P^1(K)$ is $\operatorname{ev}_s:\mathfrak A\to\mathfrak L$, $x\mapsto x(s)$.
\end{definition}

Since $x\wedge y\le x,y$, $(x\wedge y)(t)\subseteq x(t)\cap y(t)$; (BL6) says that this inclusion has asymptotically no defect in length.

\begin{lemma}\label{jt:lem:blat}
Let $\mathfrak A$ be a bundle lattice on $\mathcal M$.
\begin{enumerate}
\item $(\mathfrak A,\operatorname{val})$ is a length lattice with $1=W^\flat$ and $0=0^\flat$.
\item For $s\in\mathbb P^1(K)$, $\operatorname{ev}_s$ is monotone and $\lambda\circ\operatorname{ev}_s=\operatorname{val}$.
\item $S\mapsto S^\flat$ is a lattice homomorphism $\mathfrak L\to\mathfrak A$ with $\operatorname{val}(S^\flat)=\lambda(S)$ and $\operatorname{ev}_s(S^\flat)=S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(2) $x\le y\Rightarrow x(s)\subseteq y(s)$ by the definition of $\le$, and $\lambda(x(s))=\operatorname{val}(x)$ by (BL2). (3) $S^\flat\in\mathfrak A$ by (BL1), $\operatorname{ev}_s(S^\flat)=S^\flat(s)=S$, hence $\operatorname{val}(S^\flat)=\lambda(S)$ by (2); $S\mapsto S^\flat$ preserves $\wedge$ and $\vee$ by (BL7). (1) For $x\in\mathfrak A$, $0\subseteq x(s)\subseteq W$ for all $s$, so $0^\flat\le x\le W^\flat$; $\operatorname{val}(0^\flat)=\lambda(0)=0$ and $\operatorname{val}(W^\flat)=\lambda(W)=1$.

If $x\le y$ and $x\ne y$, then $x(s)\subsetneq y(s)$ for some $s$, and $\operatorname{val}(x)=\lambda(x(s))<\lambda(y(s))=\operatorname{val}(y)$ by Lemma~\ref{c0:lem:lambda}(3). With (BL3), (BL4) this gives (LL1), (LL2). For (LL3) let $(x_n)$ be increasing; $\operatorname{val}(x_n)\in[0,1]$ increases to a limit. Let $b$ be as in (BL5).

If $c\in\mathfrak A$ and $x_n\le c$ for all $n$, then $x_n\le b\wedge c\le b$, so $\operatorname{val}(x_n)\le\operatorname{val}(b\wedge c)\le\operatorname{val}(b)=\lim_n\operatorname{val}(x_n)$; hence $\operatorname{val}(b\wedge c)=\operatorname{val}(b)$, $b\wedge c=b$ by (LL1), and $b\le c$. Hence
\[
 b=\bigvee_nx_n,\qquad \operatorname{val}(b)=\lim_n\operatorname{val}(x_n).
\]

For decreasing $(x_n)$, $\operatorname{val}(x_n)$ decreases to a limit; let $b$ be the lower bound of (BL5). If $c\in\mathfrak A$ and $c\le x_n$ for all $n$, then $b\le b\vee c\le x_n$, so $\operatorname{val}(b)\le\operatorname{val}(b\vee c)\le\operatorname{val}(x_n)$ for all $n$, i.e.\ $\operatorname{val}(b\vee c)=\lim_n\operatorname{val}(x_n)=\operatorname{val}(b)$; hence $b\vee c=b$ by (LL1), and $c\le b$. Hence
\[
 b=\bigwedge_nx_n,\qquad \operatorname{val}(b)=\lim_n\operatorname{val}(x_n).
\]
\end{proof}

\begin{definition}\label{jt:def:fib}
Let $\mathfrak A$ be a bundle lattice on $\mathcal M$ and $\mathfrak B=\mathcal P(\mathfrak A)$, with $\operatorname{dist}$, the origin $0$, the scalar multiplication and $\boxplus$ of \S\ref{jt:sss:len}. For $\xi\in\mathfrak B$ and $s\in\mathbb P^1(K)$ the \emph{fibre} is $\xi(s)=\operatorname{ev}_{s*}\xi$, i.e.\ $\xi(s)_{\ge a}=\xi_{\ge a}(s)$; for $z\in\mathcal P(\mathcal M)$ the \emph{constant element} is $z^\flat\in\mathfrak B$, $(z^\flat)_{\ge a}=(z_{\ge a})^\flat$.
\end{definition}

By Lemmas~\ref{jt:lem:blat} and~\ref{jt:lem:transfer} (Lemma~\ref{rp:lem:monotone}), $\xi(s)\in\mathcal P(\mathcal M)$ and $z^\flat\in\mathfrak B$.

\begin{proposition}[Fibres and constants]\label{jt:prop:metric}
Let $\mathfrak A$ be a bundle lattice on $\mathcal M$ and $\mathfrak B=\mathcal P(\mathfrak A)$. For $\xi,\eta\in\mathfrak B$, $z,z'\in\mathcal P(\mathcal M)$, $\theta\ge0$ and $s\in\mathbb P^1(K)$:
\begin{enumerate}
\item $\operatorname{law}(\xi(s))=\operatorname{law}(\xi)$, $\|\xi(s)\|=\|\xi\|$, $(\theta\cdot\xi)(s)=\theta\cdot\xi(s)$ and $z^\flat(s)=z$; this is (JS1);
\item $\langle\xi,\eta\rangle\le\langle\xi(s),\eta(s)\rangle$ and $\operatorname{dist}(\xi(s),\eta(s))\le\operatorname{dist}(\xi,\eta)$; the first inequality is (B4);
\item if $\langle\xi(s),\eta(s)\rangle\le\langle\xi,\eta\rangle$, then $(\xi\boxplus\eta)(s)=\xi(s)\boxplus\eta(s)$; this is (JS3);
\item for every $\varepsilon>0$, $|\langle\xi(t),\eta(t)\rangle-\langle\xi,\eta\rangle|\le\varepsilon$ for all but finitely many $t\in\mathbb P^1(K)$; this is (JS2);
\item $\operatorname{dist}(z^\flat,z'^\flat)=\operatorname{dist}(z,z')$, $\langle z^\flat,z'^\flat\rangle=\langle z,z'\rangle$, $(\theta\cdot z)^\flat=\theta\cdot z^\flat$, $(z\boxplus z')^\flat=z^\flat\boxplus z'^\flat$ and $0^\flat=0$;
\item if $\xi(t)=\eta(t)$ for all $t\in\mathbb P^1(K)$, then $\xi=\eta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Lemma~\ref{rp:lem:monotone} for $\operatorname{ev}_s$ (Lemmas~\ref{jt:lem:blat}(2) and~\ref{jt:lem:transfer}) gives the law, the scaling and, by Lemma~\ref{rp:lem:metric}(5), the norm. $(z^\flat(s))_{\ge a}=\operatorname{ev}_s((z_{\ge a})^\flat)=z_{\ge a}$ by Lemma~\ref{jt:lem:blat}(3).

(2) \eqref{jt:eq:monprod} and Lemma~\ref{rp:lem:monotone} for $\operatorname{ev}_s$.

(3) Lemma~\ref{jt:lem:box} for $\phi=\operatorname{ev}_s$.

(4) Lemma~\ref{jt:lem:lim} for $T=\mathbb P^1(K)$ and $\phi_t=\operatorname{ev}_t$; its hypothesis is (BL6).

(5) Lemma~\ref{rp:lem:inner}(6) for the lattice homomorphism $S\mapsto S^\flat$ (Lemmas~\ref{jt:lem:blat}(3) and~\ref{jt:lem:transfer}); the products are preserved as the norms and distances are.

(6) For $a\in\R$ and $t\in\mathbb P^1(K)$, $\xi_{\ge a}(t)=\xi(t)_{\ge a}=\eta(t)_{\ge a}=\eta_{\ge a}(t)$; elements of $\mathfrak A$ are families, so $\xi_{\ge a}=\eta_{\ge a}$ for all $a$.
\end{proof}


\subsection{Graded systems}\label{j2:sss:sys}
We define graded systems of forms with coefficients in a filtered space over $K$, their fibres, values and degrees, and prove: every fibre has the value as length (Lemma~\ref{j2:lem:sys}); the meet and the saturated sum of two regular systems are regular and satisfy a drop inequality, so that off finite sets the fibres of the meet approximate the meets of the fibres (Proposition~\ref{j2:prop:drop}); and every system has a Frobenius descent (Lemma~\ref{j2:lem:pull}). The drop inequality enters the argument of \S\ref{j2:sss:alat}.

These are the building blocks of the bundle lattice of \S\ref{j2:sss:alat}. We use the forms $S_n$, the spaces $P_n=W\otimes_KS_n$, the multiplication by forms, the evaluations $\operatorname{ev}_s$, the forms $l_s$ and Lemma~\ref{rp:lem:linalg} of \S\ref{rp:sss:interp}. Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$ ($p$ odd) with lattice $\mathfrak L$, normalized length $\lambda$ and $\mathrm d(A,B)=\lambda(A+B)-\lambda(A\cap B)$ (\S\ref{sssec:engproof}, Lemma~\ref{lem:symdist}).

For $s\in\mathbb P^1(K)$ we fix a representative $(s_1,s_2)$ and write $h(s)=h(s_1,s_2)$ for $h\in S_d$; whether $h(s)=0$ does not depend on the representative, and $\operatorname{ev}_{(cs_1,cs_2)}=c^n\operatorname{ev}_{(s_1,s_2)}$ on $P_n$ ($c\in K^\times$). Put $\operatorname{Fr}(s)=(s_1^p:s_2^p)$; as $K$ is perfect, $\operatorname{Fr}$ is a bijection of $\mathbb P^1(K)$.

Let $\mathcal H$ be the multiplicative monoid of nonzero forms in $S=K[X,Y]$. A function $\varphi$ on $\mathbb P^1(K)$ \emph{tends to $0$ cofinitely} if for every $\varepsilon>0$, $|\varphi(s)|\le\varepsilon$ for all but finitely many $s$.

\begin{lemma}[Chains]\label{j2:lem:chain}
Let $\iota,\kappa$ be finite sets, $(U_k)$ increasing in $\mathcal D(\iota)$, $(V_k)$ increasing in $\mathcal D(\kappa)$, $C\in\mathcal D(\iota)$, $t\in K^{\kappa\times\iota}$, $U=\bigvee_kU_k$ and $V=\bigvee_kV_k$ (Lemma~\ref{c0:lem:lambda}(6)).
\begin{enumerate}
\item $U+C=\bigvee_k(U_k+C)$, $U\cap C=\bigvee_k(U_k\cap C)$ and $\lambda(U\cap C)=\lim_k\lambda(U_k\cap C)$.
\item $tU=\bigvee_ktU_k$ and $t^{-1}V=\bigvee_kt^{-1}V_k$.
\item Let $U_h\in\mathcal D(\iota)$ $(h\in\mathcal H)$ with $U_h\subseteq U_{hh'}$ for $h,h'\in\mathcal H$. Then $(U_h)_{h\in\mathcal H}$ has a least upper bound $U_{\mathcal H}$ in $\mathcal D(\iota)$ for inclusion, $\lambda(U_{\mathcal H})=\sup_h\lambda(U_h)$, and there are $h_1,h_2,\ldots\in\mathcal H$ with $h_{k+1}\in h_k\mathcal H$ and $U_{\mathcal H}=\bigvee_kU_{h_k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $U+C$ is an upper bound of the $U_k+C$, and an upper bound of all $U_k+C$ contains $U$ and $C$, hence $U+C$. By Lemma~\ref{c0:lem:lambda}(2), (6),
\[
 \lambda(U\cap C)=\lambda(U)+\lambda(C)-\lambda(U+C)=\lim_k\bigl(\lambda(U_k)+\lambda(C)-\lambda(U_k+C)\bigr)=\lim_k\lambda(U_k\cap C).
\]
Now $\bigvee_k(U_k\cap C)\subseteq U\cap C$, both have length $\lim_k\lambda(U_k\cap C)$, and Lemma~\ref{c0:lem:lambda}(3) gives equality.

(2) $\bigvee_ktU_k\subseteq tU$, and $t^{-1}(\bigvee_ktU_k)\in\mathcal D(\iota)$ contains every $U_k$, hence $U$; so $tU\subseteq\bigvee_ktU_k$. Next, $\bigvee_kt^{-1}V_k\subseteq t^{-1}V$. By Lemma~\ref{rp:lem:linalg}(1) with $A=W^\iota$, $\lambda(t^{-1}B)=\lambda(W^\iota)-\lambda(tW^\iota+B)+\lambda(B)$ for $B\in\mathcal D(\kappa)$; by (1) in $\mathcal D(\kappa)$ for the chain $(V_k)$ and $C=tW^\iota$, and Lemma~\ref{c0:lem:lambda}(6),
\[
 \lambda(t^{-1}V)=\lim_k\lambda(t^{-1}V_k)=\lambda(\bigvee_kt^{-1}V_k),
\]
and Lemma~\ref{c0:lem:lambda}(3) gives equality.

(3) $\sigma=\sup_h\lambda(U_h)\le\lambda(W^\iota)<\infty$. Choose $g_k\in\mathcal H$ with $\lambda(U_{g_k})>\sigma-1/k$ and put $h_k=g_1\cdots g_k$. Then $(U_{h_k})$ increases, $\lambda(U_{h_k})\to\sigma$, and $U_{\mathcal H}=\bigvee_kU_{h_k}$ has $\lambda(U_{\mathcal H})=\sigma$.

For $h\in\mathcal H$ the spaces $U_{hh_k}$ increase in $k$, contain $U_{h_k}$ and $U_h$, and have length $\le\sigma$; so $U'=\bigvee_kU_{hh_k}\supseteq U_{\mathcal H}$ and $\lambda(U')\le\sigma=\lambda(U_{\mathcal H})$, whence $U'=U_{\mathcal H}\supseteq U_h$. Every upper bound of $(U_h)$ contains $\bigvee_kU_{h_k}=U_{\mathcal H}$.
\end{proof}

\begin{definition}\label{j2:def:sys}
A \emph{graded system} on $\mathcal M$ is a family $\mathfrak b=(\mathfrak b_e)_{e\ge0}$ with $\mathfrak b_e\in\mathcal D(\{0,\dots,e-1\})$, i.e.\ $\mathfrak b_e\subseteq P_{e-1}$ (so $\mathfrak b_0=0$), such that for every $0\ne\ell\in S_1$ and $e\ge0$
\[
 \text{(GS)}\qquad \ell^{-1}\mathfrak b_{e+1}=\{f\in P_{e-1}:\ \ell f\in\mathfrak b_{e+1}\}=\mathfrak b_e .
\]
Graded systems are ordered by $\mathfrak b\le\mathfrak b'$ if $\mathfrak b_e\subseteq\mathfrak b'_e$ for all $e$. The \emph{fibre} at $s\in\mathbb P^1(K)$ is $\mathfrak b(s)=\bigvee_e\operatorname{ev}_s\mathfrak b_e\in\mathfrak L$ (Lemma~\ref{j2:lem:sys}(2)); the \emph{value} and the \emph{degree} are
\[
 \operatorname{val}(\mathfrak b)=\sup_{e\ge0}\bigl(\lambda(\mathfrak b_{e+1})-\lambda(\mathfrak b_e)\bigr),\qquad \deg(\mathfrak b)=\sup_{e\ge0}\bigl(e\operatorname{val}(\mathfrak b)-\lambda(\mathfrak b_e)\bigr)\in[0,\infty],
\]
and $\mathfrak b$ is \emph{regular} if $\deg(\mathfrak b)<\infty$. A family $a=(a_e)_{e\ge0}$ with $a_e\in\mathcal D(\{0,\dots,e-1\})$ is \emph{multiplicative} if $\ell a_e\subseteq a_{e+1}$ for $\ell\in S_1$ and $e\ge0$. For $S\in\mathfrak L$ the \emph{constant system} is $\mathfrak c_S=(S^{(e-1)})_{e\ge0}$, $S^{(-1)}=0$.
\end{definition}

\begin{lemma}[Values]\label{j2:lem:sys}
Let $\mathfrak b$ be a graded system, $s\in\mathbb P^1(K)$ and $e\ge0$.
\begin{enumerate}
\item For $h\in S_d$, $h\mathfrak b_e\subseteq\mathfrak b_{e+d}$; if $h\ne0$, then $h^{-1}\mathfrak b_{e+d}=\mathfrak b_e$. In particular $\mathfrak b$ is multiplicative.
\item $\operatorname{ev}_s\mathfrak b_e\subseteq\operatorname{ev}_s\mathfrak b_{e+1}$ and $\lambda(\operatorname{ev}_s\mathfrak b_{e+1})=\delta_e:=\lambda(\mathfrak b_{e+1})-\lambda(\mathfrak b_e)$. The $\delta_e$ are nondecreasing in $e$, $\delta_e\to\operatorname{val}(\mathfrak b)\le1$, $\mathfrak b(s)$ does not depend on the representative of $s$, and $\lambda(\mathfrak b(s))=\operatorname{val}(\mathfrak b)$.
\item $e\operatorname{val}(\mathfrak b)-\lambda(\mathfrak b_e)$ is nondecreasing in $e$ and $\ge0$, its limit is $\deg(\mathfrak b)$, and $\lambda(\mathfrak b_e)/e\to\operatorname{val}(\mathfrak b)$ $(e\to\infty)$.
\item $\mathfrak b\le\mathfrak b' \Longrightarrow \mathfrak b(s)\subseteq\mathfrak b'(s)$.
\item For $S\in\mathfrak L$, $\mathfrak c_S$ is a graded system with $\mathfrak c_S(s)=S$ for all $s$, $\operatorname{val}(\mathfrak c_S)=\lambda(S)$ and $\deg(\mathfrak c_S)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) (GS) gives $\ell\mathfrak b_e\subseteq\mathfrak b_{e+1}$ for $\ell\in S_1$ ($\ell=0$ is trivial). A form $h\in S_d$ is a linear combination of products of $d$ linear forms, and $\mathfrak b_{e+d}$ is a subspace; so $h\mathfrak b_e\subseteq\mathfrak b_{e+d}$.

If $h\ne0$, then $h=\ell_1\cdots\ell_d$ with $0\ne\ell_i\in S_1$ ($K$ is algebraically closed), and by (GS) and induction on $d$, $hf\in\mathfrak b_{e+d}\iff\ell_2\cdots\ell_df\in\mathfrak b_{e+d-1}\iff f\in\mathfrak b_e$.

(2) Choose $\ell\in S_1$ with $\ell(s)\ne0$; $\operatorname{ev}_s(\ell f)=\ell(s)\operatorname{ev}_sf$, so $\operatorname{ev}_s\mathfrak b_e=\operatorname{ev}_s(\ell\mathfrak b_e)\subseteq\operatorname{ev}_s\mathfrak b_{e+1}$ by (1).

The forms of degree $e$ vanishing at $s$ are $l_sS_{e-1}$, so the kernel of $\operatorname{ev}_s$ on $P_e$ is $l_sP_{e-1}$ (Lemma~\ref{rp:lem:linalg}(3)), and by (GS) for $\ell=l_s$,
\[
 \mathfrak b_{e+1}\cap\operatorname{ev}_s^{-1}(0)=l_s(l_s^{-1}\mathfrak b_{e+1})=l_s\mathfrak b_e.
\]

The multiplication by $l_s$ has a left inverse, so $\lambda(l_s\mathfrak b_e)=\lambda(\mathfrak b_e)$ (Lemma~\ref{rp:lem:linalg}(2)), and Lemma~\ref{rp:lem:linalg}(1) gives $\lambda(\operatorname{ev}_s\mathfrak b_{e+1})=\delta_e$. Hence the $\delta_e$ are nondecreasing and $\le\lambda(W)=1$, so $\delta_e\to\sup_e\delta_e=\operatorname{val}(\mathfrak b)$, and by Lemma~\ref{c0:lem:lambda}(6) $\mathfrak b(s)$ exists with $\lambda(\mathfrak b(s))=\lim_e\delta_e$.

A change of representative multiplies $\operatorname{ev}_s$ on $P_{e-1}$ by a nonzero scalar and does not change $\operatorname{ev}_s\mathfrak b_e$.

(3) As $\lambda(\mathfrak b_0)=0$, $e\operatorname{val}(\mathfrak b)-\lambda(\mathfrak b_e)=\sum_{m<e}(\operatorname{val}(\mathfrak b)-\delta_m)$ with nonnegative terms, and
\[
 \lambda(\mathfrak b_e)/e=e^{-1}\sum_{m<e}\delta_m\to\operatorname{val}(\mathfrak b).
\]

(4) $\operatorname{ev}_s\mathfrak b_e\subseteq\operatorname{ev}_s\mathfrak b'_e$ for all $e$.

(5) $S^{(e-1)}\in\mathcal D(\{0,\dots,e-1\})$ and $\lambda(S^{(e-1)})=e\lambda(S)$ (Lemma~\ref{c0:lem:lambda}(5)). As $\ell$ has scalar entries, $\ell S^{(e-1)}\subseteq S^{(e)}$; if $\ell f\in S^{(e)}$ with $f\in P_{e-1}$ and $r$ is a left inverse of the multiplication by $\ell$, then $f=r(\ell f)\in S^{(e-1)}$. So (GS) holds, $\delta_e=\lambda(S)$, $\operatorname{val}(\mathfrak c_S)=\lambda(S)$ and $e\operatorname{val}(\mathfrak c_S)-\lambda(S^{(e-1)})=0$.

Finally $\operatorname{ev}_sS^{(e-1)}\subseteq S$, with equality for $e\ge1$ as $\operatorname{ev}_s:S_{e-1}\to K$ has a right inverse (Lemma~\ref{rp:lem:linalg}(2)).
\end{proof}

\begin{lemma}[Fibre bound]\label{j2:lem:fib}
Let $e,t\ge0$, $A\in\mathcal D(\{0,\dots,e+t-1\})$, $T\subseteq\mathbb P^1(K)$ with $|T|=t$ and $q=\prod_{s\in T}l_s\in S_t$. Then $q^{-1}A\subseteq P_{e-1}$ and
\[
 \lambda(A)\le\sum_{s\in T}\lambda(\operatorname{ev}_sA)+\lambda(q^{-1}A).
\]
In particular, if $A\subseteq P_{t-1}$ and $\lambda(\operatorname{ev}_sA)\le\rho$ for all but finitely many $s\in\mathbb P^1(K)$, then $\lambda(A)\le t\rho$.
\end{lemma}

\begin{proof}
Induction on $t$; for $t=0$, $q=1$. Let $T=T'\cup\{s\}$ with $s\notin T'$, $q'=\prod_{s'\in T'}l_{s'}$ and $A'=l_s^{-1}A\subseteq P_{e+t-2}$. The kernel of $\operatorname{ev}_s$ on $P_{e+t-1}$ is $l_sP_{e+t-2}$ (Lemma~\ref{rp:lem:linalg}(3)), so $A\cap\operatorname{ev}_s^{-1}(0)=A\cap l_sP_{e+t-2}=l_s(l_s^{-1}A)=l_sA'$, with $A'\in\mathcal D(\{0,\dots,e+t-2\})$ by (C1); the multiplication by $l_s$ has a left inverse, so $\lambda(l_sA')=\lambda(A')$ (Lemma~\ref{rp:lem:linalg}(2)), and Lemma~\ref{rp:lem:linalg}(1) gives $\lambda(A)=\lambda(\operatorname{ev}_sA)+\lambda(A')$.

For $s'\in T'$, $l_s(s')\ne0$ and $\operatorname{ev}_{s'}(l_sg)=l_s(s')\operatorname{ev}_{s'}g$, so $\operatorname{ev}_{s'}A'\subseteq\operatorname{ev}_{s'}A$. By induction,
\[
 \lambda(A')\le\sum_{s'\in T'}\lambda(\operatorname{ev}_{s'}A)+\lambda(q'^{-1}A'),\qquad q'^{-1}A'=q^{-1}A.
\]
For the last assertion take $e=0$ and $t$ points $s$ with $\lambda(\operatorname{ev}_sA)\le\rho$ ($K$ is infinite); then $q^{-1}A\subseteq P_{-1}=0$.
\end{proof}

\begin{lemma}[Saturation]\label{j2:lem:sat}
Let $a$ be multiplicative. For $e\ge0$ and $h\in \mathcal H\cap S_d$ put $U^e_h=h^{-1}a_{e+d}\subseteq P_{e-1}$, and let $\hat a_e$ be the least upper bound of $(U^e_h)_{h\in\mathcal H}$ in $\mathcal D(\{0,\dots,e-1\})$ (Lemma~\ref{j2:lem:chain}(3)).
\begin{enumerate}
\item $\hat a=(\hat a_e)$ is a graded system, $a_e\subseteq\hat a_e$, and $h^{-1}a_{e+d}\subseteq\hat a_e$ for $h\in \mathcal H\cap S_d$.
\item If $\rho\in\R$ and $\lambda(\operatorname{ev}_sa_n)\le\rho$ for all $n\ge0$ and $s\in\mathbb P^1(K)$, then $\lambda(\hat a_e)\le e\rho$ for all $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $hf\in a_{e+d}$ and $h'\in \mathcal H\cap S_{d'}$, then $hh'f=h'(hf)\in a_{e+d+d'}$ by multiplicativity (as in Lemma~\ref{j2:lem:sys}(1)); so $U^e_h\subseteq U^e_{hh'}$ and Lemma~\ref{j2:lem:chain}(3) applies; $a_e=U^e_1\subseteq\hat a_e$.

(1) Let $0\ne\ell\in S_1$. If $hf\in a_{e+d}$, then $h(\ell f)=\ell(hf)\in a_{e+d+1}$, so $\ell U^e_h\subseteq U^{e+1}_h$. With $h_k$ as in Lemma~\ref{j2:lem:chain}(3) for the level $e$, Lemma~\ref{j2:lem:chain}(2) gives $\ell\hat a_e=\bigvee_k\ell U^e_{h_k}\subseteq\hat a_{e+1}$, so $\hat a_e\subseteq\ell^{-1}\hat a_{e+1}$.

Conversely, with $h'_k$ as in Lemma~\ref{j2:lem:chain}(3) for the level $e+1$, Lemma~\ref{j2:lem:chain}(2) gives $\ell^{-1}\hat a_{e+1}=\bigvee_k\ell^{-1}U^{e+1}_{h'_k}$, and $\ell^{-1}U^{e+1}_{h'}=\{f:\ h'\ell f\in a_{e+1+\deg h'}\}=U^e_{h'\ell}\subseteq\hat a_e$.

(2) If $h(s)\ne0$, then $\operatorname{ev}_s(hf)=h(s)\operatorname{ev}_sf$, so $\operatorname{ev}_sU^e_h\subseteq\operatorname{ev}_sa_{e+d}$ has length $\le\rho$. A nonzero form has finitely many zeros in $\mathbb P^1(K)$, so $\lambda(U^e_h)\le e\rho$ by Lemma~\ref{j2:lem:fib}, and $\lambda(\hat a_e)=\sup_h\lambda(U^e_h)\le e\rho$.
\end{proof}

For graded systems $\mathfrak a,\mathfrak b$ put $(\mathfrak a\wedge\mathfrak b)_e=\mathfrak a_e\cap\mathfrak b_e$, a graded system since preimages commute with intersections, and let $\mathfrak a\vee\mathfrak b=\hat a$ be the saturation of the multiplicative family $a_e=\mathfrak a_e+\mathfrak b_e$ (Lemma~\ref{j2:lem:sat}; $\ell(\mathfrak a_e+\mathfrak b_e)=\ell\mathfrak a_e+\ell\mathfrak b_e$).

\begin{proposition}[Drop inequality]\label{j2:prop:drop}
Let $\mathfrak a,\mathfrak b$ be regular graded systems, $\mathfrak c=\mathfrak a\wedge\mathfrak b$, $\mathfrak j=\mathfrak a\vee\mathfrak b$, and for $s\in\mathbb P^1(K)$
\[
 \theta(s)=\lambda\bigl(\mathfrak a(s)\cap\mathfrak b(s)\bigr)-\operatorname{val}(\mathfrak c).
\]
\begin{enumerate}
\item $\mathfrak c\le\mathfrak a,\mathfrak b\le\mathfrak j$, $\operatorname{val}(\mathfrak j)+\operatorname{val}(\mathfrak c)=\operatorname{val}(\mathfrak a)+\operatorname{val}(\mathfrak b)$, and for every $s$, $\mathfrak c(s)\subseteq\mathfrak a(s)\cap\mathfrak b(s)$, $\mathfrak a(s)+\mathfrak b(s)\subseteq\mathfrak j(s)$ and
\[
 \theta(s)=\mathrm d\bigl(\mathfrak c(s),\mathfrak a(s)\cap\mathfrak b(s)\bigr)=\mathrm d\bigl(\mathfrak j(s),\mathfrak a(s)+\mathfrak b(s)\bigr)\ge0 .
\]
\item For every finite $T\subseteq\mathbb P^1(K)$,
\[
 \deg(\mathfrak j)+\deg(\mathfrak c)+\sum_{s\in T}\theta(s)\le\deg(\mathfrak a)+\deg(\mathfrak b).
\]
In particular $\mathfrak c$ and $\mathfrak j$ are regular, and $\theta$ tends to $0$ cofinitely: $\#\{s:\theta(s)>\varepsilon\}\le(\deg(\mathfrak a)+\deg(\mathfrak b))/\varepsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For every $e$, $\mathfrak c_e=\mathfrak a_e\cap\mathfrak b_e\subseteq\mathfrak a_e,\mathfrak b_e\subseteq\mathfrak a_e+\mathfrak b_e\subseteq\mathfrak j_e$, the last inclusion by Lemma~\ref{j2:lem:sat}(1); so $\mathfrak c\le\mathfrak a,\mathfrak b\le\mathfrak j$, and the inclusions of fibres follow by Lemma~\ref{j2:lem:sys}(4).

By Lemma~\ref{j2:lem:sys}(2) all fibres of a system have its value as length; as $\mathfrak c(s)\subseteq\mathfrak a(s)\cap\mathfrak b(s)$, $\theta(s)=\mathrm d(\mathfrak c(s),\mathfrak a(s)\cap\mathfrak b(s))\ge0$. Put $\rho=\operatorname{val}(\mathfrak a)+\operatorname{val}(\mathfrak b)-\operatorname{val}(\mathfrak c)$. For all $n$ and $s$, $\operatorname{ev}_s(\mathfrak a_n+\mathfrak b_n)\subseteq\mathfrak a(s)+\mathfrak b(s)$, so by modularity
\begin{equation}\label{j2:eq:fibsum}
 \lambda\bigl(\operatorname{ev}_s(\mathfrak a_n+\mathfrak b_n)\bigr)\le\operatorname{val}(\mathfrak a)+\operatorname{val}(\mathfrak b)-\lambda\bigl(\mathfrak a(s)\cap\mathfrak b(s)\bigr)=\rho-\theta(s)\le\rho .
\end{equation}
By Lemma~\ref{j2:lem:sat}(2), $\lambda(\mathfrak j_e)\le e\rho$. By Lemma~\ref{j2:lem:sys}(3) for $\mathfrak a$, $\mathfrak b$, $\mathfrak c$,
\[
 \lambda(\mathfrak j_e)\ge\lambda(\mathfrak a_e+\mathfrak b_e)=\lambda(\mathfrak a_e)+\lambda(\mathfrak b_e)-\lambda(\mathfrak c_e)\ge e\rho-\deg(\mathfrak a)-\deg(\mathfrak b).
\]
Dividing by $e$ and Lemma~\ref{j2:lem:sys}(3) give $\operatorname{val}(\mathfrak j)=\rho$. Then $\mathrm d(\mathfrak j(s),\mathfrak a(s)+\mathfrak b(s))=\rho-\lambda(\mathfrak a(s)+\mathfrak b(s))=\theta(s)$ by modularity.

(2) Let $t=|T|$, $q=\prod_{s\in T}l_s$, $e\ge0$ and $A=\mathfrak a_{e+t}+\mathfrak b_{e+t}$. By Lemma~\ref{j2:lem:sat}(1), $q^{-1}A\subseteq\mathfrak j_e$; by Lemma~\ref{j2:lem:fib} and \eqref{j2:eq:fibsum},
\[
 \lambda(\mathfrak a_{e+t})+\lambda(\mathfrak b_{e+t})-\lambda(\mathfrak c_{e+t})=\lambda(A)\le t\rho-\sum_{s\in T}\theta(s)+\lambda(\mathfrak j_e).
\]
With $\rho=\operatorname{val}(\mathfrak j)$ and $\operatorname{val}(\mathfrak j)+\operatorname{val}(\mathfrak c)=\operatorname{val}(\mathfrak a)+\operatorname{val}(\mathfrak b)$ this is
\[
\begin{aligned}
 &\bigl(e\operatorname{val}(\mathfrak j)-\lambda(\mathfrak j_e)\bigr)+\bigl((e+t)\operatorname{val}(\mathfrak c)-\lambda(\mathfrak c_{e+t})\bigr)+\sum_{s\in T}\theta(s)\\
 &\qquad\le\sum_{\mathfrak x\in\{\mathfrak a,\mathfrak b\}}\bigl((e+t)\operatorname{val}(\mathfrak x)-\lambda(\mathfrak x_{e+t})\bigr)\le\deg(\mathfrak a)+\deg(\mathfrak b).
\end{aligned}
\]
By Lemma~\ref{j2:lem:sys}(3) the two brackets on the left are nondecreasing in $e$ with limits $\deg(\mathfrak j)$ and $\deg(\mathfrak c)$; let $e\to\infty$. The last assertion follows, as $\theta\ge0$.
\end{proof}

\emph{Frobenius descent.} For $e\ge0$ and $r\in\{0,\dots,p-1\}$ let $e_r=\#\{i\in\{0,\dots,e-1\}:\ i\equiv r\bmod p\}$, so $\sum_re_r=e$, and for $f=\sum_{i<e}c_iX^iY^{e-1-i}\in P_{e-1}$ put $\pi_rf=\sum_{j<e_r}c_{pj+r}X^jY^{e_r-1-j}\in P_{e_r-1}$. The map $\pi=(\pi_r)_r:P_{e-1}\to\bigoplus_rP_{e_r-1}$ permutes coordinates, and, with $t_r=e-1-r-p(e_r-1)\in\{0,\dots,p-1\}$ for $e_r\ge1$,
\begin{equation}\label{j2:eq:resid}
 f=\sum_{r:\,e_r\ge1}X^rY^{t_r}(\pi_rf)(X^p,Y^p),\qquad \operatorname{ev}_sf=\sum_{r:\,e_r\ge1}s_1^rs_2^{t_r}\operatorname{ev}_{\operatorname{Fr}(s)}(\pi_rf),
\end{equation}
where $\operatorname{Fr}(s)$ has the representative $(s_1^p,s_2^p)$; indeed $X^{pj+r}Y^{e-1-pj-r}=X^rY^{t_r}(X^jY^{e_r-1-j})(X^p,Y^p)$.

\begin{lemma}[Frobenius descent]\label{j2:lem:pull}
Let $\mathfrak b$ be a graded system, and $\mathfrak b^\downarrow_e=\pi^{-1}\bigl(\bigoplus_r\mathfrak b_{e_r}\bigr)=\{f\in P_{e-1}:\ \pi_rf\in\mathfrak b_{e_r}\text{ for all }r\}$. Then $\mathfrak b^\downarrow$ is a graded system, $\operatorname{val}(\mathfrak b^\downarrow)=\operatorname{val}(\mathfrak b)$, $\deg(\mathfrak b^\downarrow)=p\deg(\mathfrak b)$ (in $[0,\infty]$), and $\mathfrak b^\downarrow(s)=\mathfrak b(\operatorname{Fr}(s))$ for all $s\in\mathbb P^1(K)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{c0:lem:lambda}(5) and Lemma~\ref{rp:lem:linalg}(2) ($\pi$ is invertible), $\mathfrak b^\downarrow_e\in\mathcal D(\{0,\dots,e-1\})$ and $\lambda(\mathfrak b^\downarrow_e)=\sum_r\lambda(\mathfrak b_{e_r})$. Write $e'_r$ for the numbers attached to $e+1$; then $e'_r=e_r$ for $r\not\equiv e$, and $e'_{r_0}=e_{r_0}+1$ for $r_0\equiv e\bmod p$, where $e_{r_0}=\lfloor e/p\rfloor$.

\emph{Multiplicativity.} Let $f\in\mathfrak b^\downarrow_e$ with coefficients $c_i$. The coefficients of $Yf\in P_e$ are $c_i$ ($i<e$) and $0$ ($i=e$); so $\pi_r(Yf)=\pi_rf$ for $r\ne r_0$ and $\pi_{r_0}(Yf)=Y\pi_{r_0}f$. The coefficients of $Xf$ are $0$ ($i=0$) and $c_{i-1}$ ($1\le i\le e$); so $\pi_r(Xf)=\pi_{r-1}f$ for $r\ge1$ (and $e'_r=e_{r-1}$), and $\pi_0(Xf)=X\pi_{p-1}f$ (and $e'_0=e_{p-1}+1$).

By Lemma~\ref{j2:lem:sys}(1) for $\mathfrak b$, $Xf,Yf\in\mathfrak b^\downarrow_{e+1}$; hence $\ell\mathfrak b^\downarrow_e\subseteq\mathfrak b^\downarrow_{e+1}$ for $\ell\in S_1$.

\emph{(GS).} Let $0\ne\ell=\alpha X+\beta Y$, $f\in P_{e-1}$ with $\ell f\in\mathfrak b^\downarrow_{e+1}$. By multiplicativity, $\ell^pf=\ell^{p-1}(\ell f)\in\mathfrak b^\downarrow_{e+p}$, and $\ell^p=u(X^p,Y^p)$ with $0\ne u=\alpha^pX+\beta^pY$. The numbers attached to $e+p$ are $\#\{i<e+p:\ i\equiv r\}=e_r+1$. Write $f=\sum_{i<e}c_iX^iY^{e-1-i}$ and $c_i=0$ for $i<0$ and $i\ge e$.

Then $X^pf=\sum_{i<e+p}c_{i-p}X^iY^{e+p-1-i}$, $Y^pf=\sum_{i<e+p}c_iX^iY^{e+p-1-i}$, and $c_{p e_r+r}=0$ (as $pe_r+r\ge e$); so
\[
 \pi_r(X^pf)=\sum_{j\le e_r}c_{p(j-1)+r}X^jY^{e_r-j}=X\pi_rf,\qquad \pi_r(Y^pf)=\sum_{j\le e_r}c_{pj+r}X^jY^{e_r-j}=Y\pi_rf ;
\]
as $\pi_r$ is linear and $\ell^pf=\alpha^pX^pf+\beta^pY^pf$, hence $\pi_r(\ell^pf)=u\,\pi_rf\in\mathfrak b_{e_r+1}$, and $\pi_rf\in\mathfrak b_{e_r}$ by (GS) for $\mathfrak b$. So $\ell^{-1}\mathfrak b^\downarrow_{e+1}\subseteq\mathfrak b^\downarrow_e$; the converse is multiplicativity.

\emph{Value and degree.} $\lambda(\mathfrak b^\downarrow_{e+1})-\lambda(\mathfrak b^\downarrow_e)=\lambda(\mathfrak b_{\lfloor e/p\rfloor+1})-\lambda(\mathfrak b_{\lfloor e/p\rfloor})$, so $\operatorname{val}(\mathfrak b^\downarrow)=\operatorname{val}(\mathfrak b)$.

For $e=pm$ all $e_r=m$, so $pm\operatorname{val}(\mathfrak b^\downarrow)-\lambda(\mathfrak b^\downarrow_{pm})=p\bigl(m\operatorname{val}(\mathfrak b)-\lambda(\mathfrak b_m)\bigr)$; as both sides are nondecreasing (Lemma~\ref{j2:lem:sys}(3)), the suprema satisfy $\deg(\mathfrak b^\downarrow)=p\deg(\mathfrak b)$.

\emph{Fibres.} By \eqref{j2:eq:resid},
\[
 \operatorname{ev}_s\mathfrak b^\downarrow_e\subseteq\sum_r\operatorname{ev}_{\operatorname{Fr}(s)}\mathfrak b_{e_r}\subseteq\mathfrak b(\operatorname{Fr}(s)),
\]
so $\mathfrak b^\downarrow(s)\subseteq\mathfrak b(\operatorname{Fr}(s))$. Both have length $\operatorname{val}(\mathfrak b)$ (Lemma~\ref{j2:lem:sys}(2)); Lemma~\ref{c0:lem:lambda}(3) gives equality.
\end{proof}

\subsection{The bundle lattice of graded systems}\label{j2:sss:alat}
We construct on every filtered space $\mathcal M$ over $K$ a bundle lattice $\mathfrak A(\mathcal M)$ in the sense of Definition~\ref{jt:def:blat}: the families of subspaces that are uniform limits of fibres of regular graded systems at $\operatorname{Fr}^{-f}(s)$ (Definition~\ref{j2:def:A}). The lattice operations are obtained from the meets and saturated sums of approximating systems through the drop inequality (Proposition~\ref{j2:prop:drop}), and the uniqueness of limits comes from a rigidity: a lower bound for the length of $x(s)\cap y(s)$ off a finite set holds everywhere (Lemma~\ref{j2:lem:A1}(5)). The result is Theorem~\ref{j2:thm:blat}. Notation is that of \S\ref{j2:sss:sys}.

\begin{definition}\label{j2:def:A}
For a regular graded system $\mathfrak b$ and $f\in\N$ let $\mathfrak b^{[f]}$ be the family
\[
 \mathfrak b^{[f]}=\bigl(\mathfrak b(\operatorname{Fr}^{-f}(s))\bigr)_{s\in\mathbb P^1(K)}.
\] Let $\mathfrak A(\mathcal M)$ be the set of families $x=(x(s))_{s\in\mathbb P^1(K)}$ in $\mathfrak L$ such that for every $\varepsilon>0$ there are $f\in\N$ and a regular graded system $\mathfrak b$ with $\mathrm d\bigl(x(s),\mathfrak b^{[f]}(s)\bigr)\le\varepsilon$ for all $s\in\mathbb P^1(K)$; it is ordered by $x\le y$ if $x(s)\subseteq y(s)$ for all $s$. For $x\in\mathfrak A(\mathcal M)$ write $\operatorname{val}(x)=\lambda(x(\infty))$.
\end{definition}

\begin{lemma}[Approximation]\label{j2:lem:A1}
Let $\mathfrak A=\mathfrak A(\mathcal M)$ and $x,y\in\mathfrak A$.
\begin{enumerate}
\item For a regular $\mathfrak b$ and $f\in\N$, $\mathfrak b^{[f]}\in\mathfrak A$, $\lambda(\mathfrak b^{[f]}(s))=\operatorname{val}(\mathfrak b)$ for all $s$, and $\mathfrak b^{[f]}=(\mathfrak b^\downarrow)^{[f+1]}$ with $\mathfrak b^\downarrow$ regular.
\item $\lambda(x(s))=\operatorname{val}(x)$ for all $s$.
\item For $\varepsilon>0$ there are $f\in\N$ and regular $\mathfrak a,\mathfrak b$ with $\mathrm d(x(s),\mathfrak a^{[f]}(s))\le\varepsilon$ and $\mathrm d(y(s),\mathfrak b^{[f]}(s))\le\varepsilon$ for all $s$.
\item If $g$ is a family in $\mathfrak L$ and for every $\varepsilon>0$ there is $c\in\mathfrak A$ with $\mathrm d(g(s),c(s))\le\varepsilon$ for all $s$, then $g\in\mathfrak A$.
\item If $c\in\R$ and $c\le\lambda(x(s)\cap y(s))$ for all but finitely many $s$, then $c\le\lambda(x(s)\cap y(s))$ for all $s$.
\item If $\operatorname{rel}(x(s),y(s))$ tends to $0$ cofinitely, then $x\le y$. If $\varepsilon\ge0$ and $\mathrm d(x(s),y(s))\le\varepsilon$ for all but finitely many $s$, then $\mathrm d(x(s),y(s))\le\varepsilon$ for all $s$.
\item If $g$ is a family in $\mathfrak L$ and for every $\varepsilon>0$ there is $c\in\mathfrak A$ with $\mathrm d(c(s),g(s))\le\varepsilon$ for all but finitely many $s$, then there is $b\in\mathfrak A$ such that $\mathrm d(b(s),g(s))$ tends to $0$ cofinitely.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first assertion holds with arbitrary $\varepsilon$ and the same $f$ and $\mathfrak b$. The second is Lemma~\ref{j2:lem:sys}(2); the third is Lemma~\ref{j2:lem:pull}:
\[
 \mathfrak b^\downarrow(\operatorname{Fr}^{-f-1}(s))=\mathfrak b(\operatorname{Fr}^{-f}(s)),\qquad \deg(\mathfrak b^\downarrow)=p\deg(\mathfrak b)<\infty .
\]

(2) Given $\varepsilon>0$, choose $f,\mathfrak b$ for $x$; by Lemma~\ref{lem:symdist}(1) and (1), $|\lambda(x(s))-\operatorname{val}(\mathfrak b)|\le\varepsilon$ for all $s$, so $|\lambda(x(s))-\lambda(x(s'))|\le2\varepsilon$.

(3) Choose $(f,\mathfrak a)$ for $x$ and $(g,\mathfrak b)$ for $y$; if $f<g$, replace $\mathfrak a$ by its $(g-f)$-fold descent and use (1).

(4) Given $\varepsilon$, choose $c$ for $\varepsilon/2$ and $(f,\mathfrak b)$ for $c$ and $\varepsilon/2$, and use the triangle inequality (Lemma~\ref{lem:symdist}(1)).

(5) Let $\varepsilon>0$ and $f,\mathfrak a,\mathfrak b$ as in (3) for $\varepsilon/4$; put $s'=\operatorname{Fr}^{-f}(s)$ and $\mathfrak c=\mathfrak a\wedge\mathfrak b$. By Lemma~\ref{lem:symdist}, $|\lambda(x(s)\cap y(s))-\lambda(\mathfrak a(s')\cap\mathfrak b(s'))|\le\varepsilon/2$ for all $s$.

By Proposition~\ref{j2:prop:drop}(2), $\lambda(\mathfrak a(s')\cap\mathfrak b(s'))\le\operatorname{val}(\mathfrak c)+\varepsilon/2$ for all but finitely many $s$, as $\operatorname{Fr}^{-f}$ is bijective.

As $\mathbb P^1(K)$ is infinite, some $s_0$ satisfies this and $c\le\lambda(x(s_0)\cap y(s_0))$; so $c\le\operatorname{val}(\mathfrak c)+\varepsilon$. By Proposition~\ref{j2:prop:drop}(1), $\operatorname{val}(\mathfrak c)\le\lambda(\mathfrak a(s')\cap\mathfrak b(s'))\le\lambda(x(s)\cap y(s))+\varepsilon/2$ for every $s$. Hence $c-2\varepsilon\le\lambda(x(s)\cap y(s))$ for all $s$; let $\varepsilon\to0$.

(6) By (2) and Lemma~\ref{c0:lem:lambda}(2),
\[
 \begin{gathered}
 \operatorname{rel}(x(s),y(s))=\operatorname{val}(x)-\lambda(x(s)\cap y(s)),\\
 \mathrm d(x(s),y(s))=\operatorname{val}(x)+\operatorname{val}(y)-2\lambda(x(s)\cap y(s)).
 \end{gathered}
\]
If $\operatorname{rel}(x(s),y(s))\to0$ cofinitely, then for every $\varepsilon>0$, (5) with $c=\operatorname{val}(x)-\varepsilon$ gives $\operatorname{rel}(x(s),y(s))\le\varepsilon$ for all $s$; so $\operatorname{rel}(x(s),y(s))=0$ and $x(s)\subseteq y(s)$ by (C2). The second assertion is (5) with $c=(\operatorname{val}(x)+\operatorname{val}(y)-\varepsilon)/2$.

(7) Choose $c_n\in\mathfrak A$ with $\mathrm d(c_n(s),g(s))\le\varepsilon_n=1/(n+1)$ for $s$ outside a finite set $F_n$. For $s\notin F_m\cup F_n$, $\mathrm d(c_m(s),c_n(s))\le\varepsilon_m+\varepsilon_n$; by (6) this holds for all $s$. So for every $s$, $(c_n(s))$ is a Cauchy sequence in $(\mathfrak L,\mathrm d)$, which is complete (first paragraph of the proof of Lemma~\ref{rp:lem:densecomplete}(2)); let $b(s)$ be its limit.

As $|\mathrm d(A,B)-\mathrm d(A',B)|\le\mathrm d(A,A')$, $\mathrm d(b(s),c_n(s))\le\varepsilon_n$ for all $n$ and $s$, so $b\in\mathfrak A$ by (4), and $\mathrm d(b(s),g(s))\le2\varepsilon_n$ for $s\notin F_n$.
\end{proof}

\begin{theorem}[The bundle lattice]\label{j2:thm:blat}
Let $\mathcal M$ be a filtered space over $K$. Then $\mathfrak A(\mathcal M)$ is a bundle lattice on $\mathcal M$ (Definition~\ref{jt:def:blat}), with $\operatorname{val}$ of Definition~\ref{j2:def:A} and $S^\flat=\mathfrak c_S^{[0]}$. Moreover, for $x,y,m,j\in\mathfrak A(\mathcal M)$:
\begin{enumerate}
\item $m=x\wedge y$ if and only if $\mathrm d(m(s),x(s)\cap y(s))$ tends to $0$ cofinitely, and $j=x\vee y$ if and only if $\mathrm d(j(s),x(s)+y(s))$ tends to $0$ cofinitely;
\item for regular $\mathfrak a,\mathfrak b$ and $f\in\N$, $\mathfrak a^{[f]}\wedge\mathfrak b^{[f]}=(\mathfrak a\wedge\mathfrak b)^{[f]}$ and $\mathfrak a^{[f]}\vee\mathfrak b^{[f]}=(\mathfrak a\vee\mathfrak b)^{[f]}$;
\item if $\mathfrak b$ is regular, then $\operatorname{val}(\mathfrak b^{[f]})=\operatorname{val}(\mathfrak b)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $\mathfrak A=\mathfrak A(\mathcal M)$. (3) is Lemma~\ref{j2:lem:A1}(1).

\emph{The criteria.} Let $m\in\mathfrak A$ with $\mathrm d(m(s),x(s)\cap y(s))\to0$ cofinitely. Since $\operatorname{rel}(m(s),x(s))\le\operatorname{rel}(m(s),x(s)\cap y(s))\le\mathrm d(m(s),x(s)\cap y(s))$ by \eqref{eq:relrules}, Lemma~\ref{j2:lem:A1}(6) gives $m\le x$, and likewise $m\le y$.

If $w\in\mathfrak A$ and $w\le x,y$, then $w(s)\subseteq x(s)\cap y(s)$ and $\operatorname{rel}(w(s),m(s))\le\operatorname{rel}(x(s)\cap y(s),m(s))\le\mathrm d(m(s),x(s)\cap y(s))$, so $w\le m$.

Hence $m$ is the greatest lower bound of $x,y$ in $\mathfrak A$. Let $j\in\mathfrak A$ with $\mathrm d(j(s),x(s)+y(s))\to0$ cofinitely. As $\operatorname{rel}(X,Y)=\lambda(X+Y)-\lambda(Y)$ is monotone in $X$,
\[
 \operatorname{rel}(x(s),j(s))\le\operatorname{rel}(x(s)+y(s),j(s))\le\mathrm d(j(s),x(s)+y(s)),
\]
and the same with $y(s)$ in place of $x(s)$; Lemma~\ref{j2:lem:A1}(6) gives $x\le j$ and $y\le j$. If $w\in\mathfrak A$ and $x,y\le w$, then $x(s)+y(s)\subseteq w(s)$, and by \eqref{eq:relrules} $\operatorname{rel}(j(s),w(s))\le\operatorname{rel}(j(s),x(s)+y(s))\le\mathrm d(j(s),x(s)+y(s))$, so $j\le w$ by Lemma~\ref{j2:lem:A1}(6). Hence $j$ is the least upper bound of $x,y$ in $\mathfrak A$.

\emph{Existence (BL3).} Let $\varepsilon>0$, and $f,\mathfrak a,\mathfrak b$ as in Lemma~\ref{j2:lem:A1}(3) for $\varepsilon/3$; put $s'=\operatorname{Fr}^{-f}(s)$. By Proposition~\ref{j2:prop:drop}, $\mathfrak a\wedge\mathfrak b$ and $\mathfrak a\vee\mathfrak b$ are regular, and for all but finitely many $s$
\[
 \mathrm d\bigl((\mathfrak a\wedge\mathfrak b)(s'),\mathfrak a(s')\cap\mathfrak b(s')\bigr)\le\varepsilon/3,\qquad \mathrm d\bigl((\mathfrak a\vee\mathfrak b)(s'),\mathfrak a(s')+\mathfrak b(s')\bigr)\le\varepsilon/3 .
\]
By Lemma~\ref{lem:symdist}(2), $\mathrm d(\mathfrak a(s')\cap\mathfrak b(s'),x(s)\cap y(s))\le2\varepsilon/3$ and $\mathrm d(\mathfrak a(s')+\mathfrak b(s'),x(s)+y(s))\le2\varepsilon/3$ for all $s$. So $c=(\mathfrak a\wedge\mathfrak b)^{[f]}\in\mathfrak A$ satisfies $\mathrm d(c(s),x(s)\cap y(s))\le\varepsilon$ for all but finitely many $s$, and similarly for $(\mathfrak a\vee\mathfrak b)^{[f]}$ and $x(s)+y(s)$.

Lemma~\ref{j2:lem:A1}(7) gives $m,j\in\mathfrak A$ as in the criteria; so $x\wedge y$ and $x\vee y$ exist. The converse directions of (1): if $m=x\wedge y$, then $m$ coincides with the element just constructed, by uniqueness of greatest lower bounds; likewise for $j$.

\emph{(BL4), (BL6).} By (1) and Lemma~\ref{lem:symdist}(1), $|\lambda(x(s)\cap y(s))-\operatorname{val}(x\wedge y)|\le\mathrm d((x\wedge y)(s),x(s)\cap y(s))$ tends to $0$ cofinitely, which is (BL6); likewise $\lambda(x(s)+y(s))\to\operatorname{val}(x\vee y)$ cofinitely. Since $\lambda(x(s)\cap y(s))+\lambda(x(s)+y(s))=\operatorname{val}(x)+\operatorname{val}(y)$ for every $s$ (Lemma~\ref{j2:lem:A1}(2)) and $\mathbb P^1(K)$ is infinite, (BL4) follows.

\emph{(BL2), (BL5).} (BL2) is Lemma~\ref{j2:lem:A1}(2). Let $(x_n)$ be increasing in $\mathfrak A$, $v=\lim_n\operatorname{val}(x_n)$, and $g(s)=\bigvee_nx_n(s)$ (Lemma~\ref{c0:lem:lambda}(6)), so $\lambda(g(s))=v$ and $x_n(s)\subseteq g(s)$. Then $\mathrm d(g(s),x_n(s))=v-\operatorname{val}(x_n)$ for all $s$, so $g\in\mathfrak A$ by Lemma~\ref{j2:lem:A1}(4); $g$ is an upper bound with $\operatorname{val}(g)=v$. For decreasing sequences use $\bigwedge_nx_n(s)$.

\emph{(BL1), (BL7).} By Lemma~\ref{j2:lem:sys}(5), $\mathfrak c_S$ is regular and $\mathfrak c_S^{[0]}(s)=S$; so $S^\flat=\mathfrak c_S^{[0]}\in\mathfrak A$. As $S^\flat(s)\cap T^\flat(s)=(S\cap T)^\flat(s)$ and $S^\flat(s)+T^\flat(s)=(S+T)^\flat(s)$, (1) gives (BL7).

(2) By Proposition~\ref{j2:prop:drop}(1), with $s'=\operatorname{Fr}^{-f}(s)$, $\mathrm d((\mathfrak a\wedge\mathfrak b)(s'),\mathfrak a(s')\cap\mathfrak b(s'))=\theta(s')$ and $\mathrm d((\mathfrak a\vee\mathfrak b)(s'),\mathfrak a(s')+\mathfrak b(s'))=\theta(s')$, which tend to $0$ cofinitely (Proposition~\ref{j2:prop:drop}(2)); apply (1).
\end{proof}

By Lemma~\ref{jt:lem:blat}, $\mathfrak A(\mathcal M)$ is a length lattice with greatest element $W^\flat$ and least element $0^\flat$, and Proposition~\ref{jt:prop:metric} applies to $\mathcal P(\mathfrak A(\mathcal M))$.

\begin{proposition}[Transport]\label{j2:prop:ops}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak A=\mathfrak A(\mathcal M)$ and $\mathfrak B=\mathcal P(\mathfrak A)$; $\mathrm{GL}_2(K)$ acts on $\mathbb P^1(K)$ by M\"obius transformations $s\mapsto\gamma\cdot s$.
\begin{enumerate}
\item For $\gamma\in\mathrm{GL}_2(K)$ and $x\in\mathfrak A$, $x\cdot\gamma=(x(\gamma\cdot s))_s\in\mathfrak A$, and $x\mapsto x\cdot\gamma$ is a lattice automorphism of $\mathfrak A$ preserving $\operatorname{val}$.
\item For $x\in\mathfrak A$, $x^{\operatorname{Fr}}=(x(\operatorname{Fr}(s)))_s\in\mathfrak A$, and $x\mapsto x^{\operatorname{Fr}}$ is a lattice automorphism of $\mathfrak A$ preserving $\operatorname{val}$.
\item For a morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length (Definition~\ref{c0:def:filtered}(3)) and $x\in\mathfrak A$, $\varphi_\natural x=(\varphi(x(s)))_s\in\mathfrak A(\mathcal M')$, and $\varphi_\natural$ is a lattice homomorphism $\mathfrak A\to\mathfrak A(\mathcal M')$ with $\operatorname{val}(\varphi_\natural x)=\operatorname{val}(x)$.
\item The induced maps on points, $(\xi\cdot\gamma)_{\ge a}=\xi_{\ge a}\cdot\gamma$, $(\xi^{\operatorname{Fr}})_{\ge a}=(\xi_{\ge a})^{\operatorname{Fr}}$ and $(\varphi_\natural\xi)_{\ge a}=\varphi_\natural(\xi_{\ge a})$, are isometries fixing $0$, so they preserve $\langle\cdot,\cdot\rangle$, and for $\xi\in\mathfrak B$ and $t\in\mathbb P^1(K)$
\[
 (\xi\cdot\gamma)(t)=\xi(\gamma\cdot t),\qquad \xi^{\operatorname{Fr}}(t)=\xi(\operatorname{Fr}(t)),\qquad (\varphi_\natural\xi)(t)=\varphi_*(\xi(t)),
\]
where $(\varphi_*y)_{\ge a}=\varphi(y_{\ge a})$. Each of the three maps is the only map with its identity for the fibres.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $f\in P_{e-1}$ put $(f\circ\gamma)(X,Y)=f(\gamma_{11}X+\gamma_{12}Y,\gamma_{21}X+\gamma_{22}Y)$; then $\operatorname{ev}_s(f\circ\gamma)=\operatorname{ev}_{\gamma s}f$, where $\gamma s=(\gamma_{11}s_1+\gamma_{12}s_2,\gamma_{21}s_1+\gamma_{22}s_2)$ represents $\gamma\cdot s$.

The map $f\mapsto f\circ\gamma$ is an invertible matrix on $P_{e-1}$, $(\ell g)\circ\gamma=(\ell\circ\gamma)(g\circ\gamma)$, and $\ell\mapsto\ell\circ\gamma$ is a bijection of $S_1\smallsetminus0$.

For a graded system $\mathfrak b$ put $(\gamma^*\mathfrak b)_e=\{f\circ\gamma:\ f\in\mathfrak b_e\}$. Then $\ell(f\circ\gamma)\in(\gamma^*\mathfrak b)_{e+1}\iff(\ell\circ\gamma^{-1})f\in\mathfrak b_{e+1}\iff f\in\mathfrak b_e$, so $\gamma^*\mathfrak b$ satisfies (GS); $\lambda((\gamma^*\mathfrak b)_e)=\lambda(\mathfrak b_e)$ (Lemma~\ref{rp:lem:linalg}(2)), so $\gamma^*\mathfrak b$ has the value and degree of $\mathfrak b$; and $(\gamma^*\mathfrak b)(s)=\mathfrak b(\gamma\cdot s)$.

Let $\gamma_f$ be the matrix with entries $\gamma_{ij}^{p^{-f}}$; as $u\mapsto u^{p^{-f}}$ is a field automorphism, $\operatorname{Fr}^{-f}(\gamma\cdot s)=\gamma_f\cdot\operatorname{Fr}^{-f}(s)$, so $\mathfrak b^{[f]}(\gamma\cdot s)=(\gamma_f^*\mathfrak b)^{[f]}(s)$. If $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon$ for all $s$, then $\mathrm d((x\cdot\gamma)(s),(\gamma_f^*\mathfrak b)^{[f]}(s))\le\varepsilon$ for all $s$; so $x\cdot\gamma\in\mathfrak A$.

As $(x\cdot\gamma)\cdot\gamma'=x\cdot(\gamma\gamma')$, $x\mapsto x\cdot\gamma$ is an order automorphism with inverse $x\mapsto x\cdot\gamma^{-1}$, hence a lattice automorphism, and $\operatorname{val}(x\cdot\gamma)=\operatorname{val}(x)$ by (BL2).

(2) By Lemma~\ref{j2:lem:pull},
\[
 \mathfrak b^{[f]}(\operatorname{Fr}(s))=\mathfrak b(\operatorname{Fr}(\operatorname{Fr}^{-f}(s)))=(\mathfrak b^\downarrow)^{[f]}(s)
\]
with $\mathfrak b^\downarrow$ regular, and $\mathfrak b^{[f]}(\operatorname{Fr}^{-1}(s))=\mathfrak b^{[f+1]}(s)$. As in (1), $x^{\operatorname{Fr}}\in\mathfrak A$ and $(x(\operatorname{Fr}^{-1}(s)))_s\in\mathfrak A$; the two maps are mutually inverse order automorphisms of $\mathfrak A$, and they preserve $\operatorname{val}$ by (BL2).

(3) $\varphi$ preserves $+$, $\cap$ and $\lambda$, and commutes with matrices and their preimages; hence $\mathrm d(\varphi A,\varphi B)=\mathrm d(A,B)$, and $\varphi(\bigvee_kA_k)=\bigvee_k\varphi(A_k)$ for increasing $(A_k)$, as both sides have the same length and one contains the other (proof of Lemma~\ref{c0:lem:induced}).

For a graded system $\mathfrak b$ on $\mathcal M$, $\varphi\mathfrak b=(\varphi(\mathfrak b_e))_e$ satisfies (GS), as $\varphi(\ell^{-1}\mathfrak b_{e+1})=\ell^{-1}\varphi(\mathfrak b_{e+1})$; it has the lengths, hence the value and degree, of $\mathfrak b$; and
\[
 (\varphi\mathfrak b)(s)=\bigvee_e\operatorname{ev}_s\varphi(\mathfrak b_e)=\varphi(\mathfrak b(s)).
\]

Hence
\[
 \begin{gathered}
 \mathrm d(\varphi(x(s)),(\varphi\mathfrak b)^{[f]}(s))=\mathrm d(x(s),\mathfrak b^{[f]}(s)),\\
 \varphi_\natural x\in\mathfrak A(\mathcal M').
 \end{gathered}
\]
The map $\varphi_\natural$ is monotone with $\operatorname{val}(\varphi_\natural x)=\operatorname{val}(x)$. As $\mathrm d(\varphi((x\wedge y)(s)),\varphi(x(s))\cap\varphi(y(s)))=\mathrm d((x\wedge y)(s),x(s)\cap y(s))$ tends to $0$ cofinitely, Theorem~\ref{j2:thm:blat}(1) gives $\varphi_\natural(x\wedge y)=\varphi_\natural x\wedge\varphi_\natural y$; likewise for $\vee$.

(4) By (1)--(3) and Lemma~\ref{jt:lem:transfer} (Lemmas~\ref{rp:lem:monotone} and~\ref{rp:lem:inner}(6)), the three maps send points to points and are isometries fixing $0$; products are defined from $\operatorname{dist}$ and $\|\cdot\|$.

For the fibres, $((\xi\cdot\gamma)(t))_{\ge a}=(\xi_{\ge a}\cdot\gamma)(t)=\xi_{\ge a}(\gamma\cdot t)=(\xi(\gamma\cdot t))_{\ge a}$, $((\xi^{\operatorname{Fr}})(t))_{\ge a}=(\xi_{\ge a})^{\operatorname{Fr}}(t)=\xi_{\ge a}(\operatorname{Fr}(t))=(\xi(\operatorname{Fr}(t)))_{\ge a}$ and
\[
 ((\varphi_\natural\xi)(t))_{\ge a}=(\varphi_\natural\xi_{\ge a})(t)=\varphi(\xi_{\ge a}(t))=(\varphi_*(\xi(t)))_{\ge a}.
\]
Uniqueness is Proposition~\ref{jt:prop:metric}(6).
\end{proof}

\begin{definition}\label{j2:def:deg}
For $x\in\mathfrak A(\mathcal M)$ and $\varepsilon>0$ let $I_x(\varepsilon)$ be the infimum of $p^{-f}\deg(\mathfrak b)$ over the pairs $(f,\mathfrak b)$ of $f\in\N$ and a regular graded system $\mathfrak b$ with $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon$ for all $s$; it is finite and nonincreasing in $\varepsilon$.

The \emph{degree} of $x$ is $\deg(x)=\sup_{\varepsilon>0}I_x(\varepsilon)\in[0,\infty]$. For $x,y\in\mathfrak A(\mathcal M)$ put $\mathrm d_{\mathfrak A}(x,y)=\operatorname{val}(x\vee y)-\operatorname{val}(x\wedge y)$. For $\xi\in\mathcal P(\mathfrak A(\mathcal M))$ the \emph{degree} is $H(\xi)=\int_\R\deg(\xi_{\ge a})\,da\in[0,\infty]$ (the integrand is Borel measurable by Proposition~\ref{j2:prop:H}(1)).
\end{definition}

\begin{proposition}[Degrees]\label{j2:prop:H}
Let $\mathfrak A=\mathfrak A(\mathcal M)$, $\mathfrak B=\mathcal P(\mathfrak A)$, $x,y,x_i\in\mathfrak A$, $\xi,\xi_k\in\mathfrak B$, $z\in\mathcal P(\mathcal M)$, $\theta\ge0$ and $\gamma\in\mathrm{GL}_2(K)$, with the maps of Proposition~\ref{j2:prop:ops}.
\begin{enumerate}
\item $\mathrm d(x(s),y(s))\le\mathrm d_{\mathfrak A}(x,y)$ for all $s$. If $\mathrm d_{\mathfrak A}(x_i,y)\to0$, then $\deg(y)\le\liminf_i\deg(x_i)$. The function $a\mapsto\deg(\xi_{\ge a})$ is Borel measurable.
\item $\deg(S^\flat)=0$ for $S\in\mathfrak L$, $\deg(x\cdot\gamma)=\deg(x)$ and $\deg(x^{\operatorname{Fr}})=p\deg(x)$.
\item $H(\theta\cdot\xi)=\theta H(\xi)$ (with $0\cdot\infty=0$), $H(z^\flat)=0$, $H(\xi\cdot\gamma)=H(\xi)$ and $H(\xi^{\operatorname{Fr}})=p\,H(\xi)$.
\item If $\xi_k\to\xi$ in $\mathfrak B$, then $H(\xi)\le\liminf_kH(\xi_k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As $(x\wedge y)(s)\subseteq x(s)\cap y(s)$ and $x(s)+y(s)\subseteq(x\vee y)(s)$, (BL2) gives
\[
 \mathrm d(x(s),y(s))\le\operatorname{val}(x\vee y)-\operatorname{val}(x\wedge y).
\]
Let $c>\liminf_i\deg(x_i)$ and $\varepsilon>0$. Choose $i$ with $\mathrm d_{\mathfrak A}(x_i,y)\le\varepsilon/2$ and $\deg(x_i)<c$; then $I_{x_i}(\varepsilon/2)<c$, so there is a pair $(f,\mathfrak b)$ within $\varepsilon/2$ of $x_i$ with $p^{-f}\deg(\mathfrak b)<c$; by the first assertion and the triangle inequality it is within $\varepsilon$ of $y$, so $I_y(\varepsilon)<c$.

Hence $\deg(y)\le c$. Let $g(a)=\deg(\xi_{\ge a})$ and $v(a)=\operatorname{val}(\xi_{\ge a})$; $v$ is nonincreasing, so its set $D$ of discontinuities is countable. For comparable $x'\le y'$ in $\mathfrak A$, $\mathrm d_{\mathfrak A}(x',y')=\operatorname{val}(y')-\operatorname{val}(x')$; so if $a\notin D$ and $a_n\to a$, then $\mathrm d_{\mathfrak A}(\xi_{\ge a_n},\xi_{\ge a})=|v(a_n)-v(a)|\to0$ and $g(a)\le\liminf_ng(a_n)$.

Thus $\{g>c\}\smallsetminus D$ is relatively open in $\R\smallsetminus D$, and $\{g>c\}$ is a Borel set.

(2) The pair $(0,\mathfrak c_S)$ has $\mathfrak c_S^{[0]}=S^\flat$ and degree $0$ (Lemma~\ref{j2:lem:sys}(5)). By the proof of Proposition~\ref{j2:prop:ops}(1), $(f,\mathfrak b)\mapsto(f,\gamma_f^*\mathfrak b)$ maps the pairs within $\varepsilon$ of $x$ to pairs within $\varepsilon$ of $x\cdot\gamma$ with the same degree; so $I_{x\cdot\gamma}\le I_x$, and equality follows with $\gamma^{-1}$.

By the proof of Proposition~\ref{j2:prop:ops}(2) and Lemma~\ref{j2:lem:pull}, $(f,\mathfrak b)\mapsto(f,\mathfrak b^\downarrow)$ maps pairs within $\varepsilon$ of $x$ to pairs within $\varepsilon$ of $x^{\operatorname{Fr}}$, with $p^{-f}\deg(\mathfrak b^\downarrow)=p\cdot p^{-f}\deg(\mathfrak b)$, and $(f,\mathfrak b')\mapsto(f+1,\mathfrak b')$ maps pairs within $\varepsilon$ of $x^{\operatorname{Fr}}$ to pairs within $\varepsilon$ of $x$, with $p^{-f-1}\deg(\mathfrak b')=p^{-1}\cdot p^{-f}\deg(\mathfrak b')$. So $I_{x^{\operatorname{Fr}}}=pI_x$.

(3) For $\theta>0$, $(\theta\cdot\xi)_{\ge a}=\xi_{\ge a/\theta}$ (Definition~\ref{rp:def:points}(3)); substitute $a=\theta b$. The steps of $0\cdot\xi=0$ are $W^\flat$ and $0^\flat$, and the steps of $z^\flat$ are $(z_{\ge a})^\flat$; their degrees vanish by (2). The last two identities follow from (2), as $(\xi\cdot\gamma)_{\ge a}=\xi_{\ge a}\cdot\gamma$ and $(\xi^{\operatorname{Fr}})_{\ge a}=(\xi_{\ge a})^{\operatorname{Fr}}$.

(4) Pass to a subsequence with
\[
 H(\xi_k)\to\liminf_kH(\xi_k),\qquad \operatorname{dist}(\xi_k,\xi)\le2^{-k}.
\] By Lemma~\ref{rp:lem:metric}(4) in $\mathcal P(\mathfrak A)$ (Lemma~\ref{jt:lem:transfer}) and monotone convergence,
\[
 \int_\R\sum_k\mathrm d_{\mathfrak A}(\xi_{k,\ge a},\xi_{\ge a})\,da\le1,
\]
so $\mathrm d_{\mathfrak A}(\xi_{k,\ge a},\xi_{\ge a})\to0$ for almost every $a$, and then $\deg(\xi_{\ge a})\le\liminf_k\deg(\xi_{k,\ge a})$ by (1). Fatou's lemma gives the assertion.
\end{proof}

\subsection{Jets of graded systems}\label{j3:sss:jets}
We define the jet spaces of a graded system at a point of $\mathbb P^1(K)$ (the spaces of truncated Taylor expansions of its forms, Definition~\ref{j3:def:jet}), compute their lengths and their behaviour under truncation and shift (Lemmas~\ref{j3:lem:jet} and~\ref{j3:lem:phi}), and define the jet functional $J^{\mathfrak b}_s(z)$ of a graded system as the limit of normalized lengths of intersections of jet spaces with the shifted steps of a point (Definition~\ref{j3:def:Jsys}). The systems constructed here will be used in \S\ref{j4:sss:lat}.

Proposition~\ref{j3:prop:Jsys} proves that the limit exists, that it is attained by an exact formula for bounded points, the Lipschitz bound in $z$, the upper bound by the fibre (the system form of (JT1)), the value on constant systems (the system form of (JS4)), and the transport under $\mathrm{GL}_2(K)$ and morphisms; through products of points built from jets (Lemma~\ref{j3:lem:prod}) and the four-point inequality (Lemma~\ref{j3:lem:quad}), Proposition~\ref{j3:prop:Lip} gives the Lipschitz bounds in $z$ and in $\mathfrak b$ with the factors $\sqrt{\operatorname{val}(\mathfrak b)}$ and $\|z\|$.

Notation is that of \S\ref{j2:sss:sys}; $[q]=\{0,\dots,q-1\}$, and for $A_0,\dots,A_{q-1}\in\mathfrak L$ we write $\prod_{i<q}A_i\in\mathcal D([q])$ for their direct sum (Lemma~\ref{c0:lem:lambda}(5)). A family $(A_i)$ in $\mathfrak L$ is \emph{increasing} if $A_i\subseteq A_{i+1}$ for all $i$.

\begin{definition}\label{j3:def:jet}
Let $s\in\mathbb P^1(K)$. A \emph{chart} at $s$ is a pair $(\ell,m)$ of linear forms with $\ell(s)=0\ne m(s)$. As $\ell,m$ is a basis of $S_1$, every $f\in P_n$ ($n\ge0$) is uniquely $f=\sum_{i=0}^n\tau_i(f)\,\ell^im^{n-i}$ with $\tau_i(f)\in W$; put $\tau_i(f)=0$ for $i>n$ and $\tau_{<q}(f)=(\tau_i(f))_{i<q}\in W^{[q]}$, so $\tau_{<q}:P_n\to W^{[q]}$ is a matrix over $K$. For a graded system $\mathfrak b$ and $q\ge1$ the \emph{jet space} of order $q$ at $s$ is
\[
 J_q=J_q(\mathfrak b,s)=\bigvee_{e\ge1}\tau_{<q}(\mathfrak b_e)\in\mathcal D([q]),
\]
and for an increasing family $A=(A_i)_{i<q}$ in $\mathfrak L$ put $\varphi_q(A)=\varphi_q(\mathfrak b,s;A)=\lambda\bigl(J_q\cap\prod_{i<q}A_i\bigr)$. For $k\le q$ let $E_k=\{v\in W^{[q]}:v_i=0\ (i<k)\}$, $\iota_k:W^{[q-k]}\to W^{[q]}$, $v\mapsto(0,\dots,0,v)$, $\pi:W^{[q+n]}\to W^{[q]}$ the projection to the first $q$ coordinates and $\pi_k:W^{[q]}\to W$ the $k$-th coordinate.
\end{definition}

By the uniqueness of the expansion, for $f\in P_n$ and $i\ge0$
\begin{equation}\label{j3:eq:tau}
\begin{gathered}
 \tau_i(mf)=\tau_i(f),\qquad \tau_i(\ell f)=\tau_{i-1}(f)\ (\tau_{-1}=0),\\
 \operatorname{ev}_sf=m(s)^n\tau_0(f),\qquad \tau_{<k}(f)=0\iff f\in\ell^kP_{n-k}
\end{gathered}
\end{equation}
($P_{n-k}=0$ for $k>n$). Since $m\mathfrak b_e\subseteq\mathfrak b_{e+1}$ (Lemma~\ref{j2:lem:sys}(1)), $\tau_{<q}(\mathfrak b_e)\subseteq\tau_{<q}(\mathfrak b_{e+1})$; so $J_q$ is the least upper bound of an increasing sequence (Lemma~\ref{c0:lem:lambda}(6)), and by Lemma~\ref{j2:lem:chain}(1), $\varphi_q(A)=\lim_e\lambda(\tau_{<q}(\mathfrak b_e)\cap\prod_iA_i)$.

\begin{lemma}[Jet spaces]\label{j3:lem:jet}
Let $\mathfrak b,\mathfrak b'$ be graded systems, $s\in\mathbb P^1(K)$ with a chart, and $q,n\ge1$.
\begin{enumerate}
\item $\mathfrak b\le\mathfrak b' \Longrightarrow J_q(\mathfrak b,s)\subseteq J_q(\mathfrak b',s)$. Moreover $\pi J_{q+n}=J_q$, $J_{q+n}\cap\pi^{-1}0=\iota_qJ_n$, $J_q\cap E_k=\iota_kJ_{q-k}$ $(1\le k<q)$ and $\pi_0J_q=\mathfrak b(s)$.
\item $\lambda(J_q)=q\operatorname{val}(\mathfrak b)$.
\item For $S\in\mathfrak L$, $J_q(\mathfrak c_S,s)=S^{[q]}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $\mathfrak b\le\mathfrak b'$, then $\tau_{<q}(\mathfrak b_e)\subseteq\tau_{<q}(\mathfrak b'_e)\subseteq J_q(\mathfrak b',s)$ for all $e$, so the least upper bound $J_q(\mathfrak b,s)$ is contained in $J_q(\mathfrak b',s)$. As $\pi\tau_{<q+n}=\tau_{<q}$, Lemma~\ref{j2:lem:chain}(2) gives $\pi J_{q+n}=J_q$. By Lemma~\ref{j2:lem:chain}(1),
\[
 J_{q+n}\cap\pi^{-1}0=\bigvee_e(\tau_{<q+n}(\mathfrak b_e)\cap\pi^{-1}0).
\]

If $f\in\mathfrak b_e$ and $\tau_{<q}(f)=0$, then $f=\ell^qg$ with $g\in P_{e-1-q}$ by \eqref{j3:eq:tau}, $g\in\mathfrak b_{e-q}$ by Lemma~\ref{j2:lem:sys}(1), and $\tau_{<q+n}(f)=\iota_q\tau_{<n}(g)$ by \eqref{j3:eq:tau}; conversely $\ell^q\mathfrak b_{e-q}\subseteq\mathfrak b_e$. So $\tau_{<q+n}(\mathfrak b_e)\cap\pi^{-1}0=\iota_q\tau_{<n}(\mathfrak b_{e-q})$ ($=0$ for $e\le q$), and Lemma~\ref{j2:lem:chain}(2) for $\iota_q$ gives $\iota_qJ_n$.

The identity for $E_k$ is the same with $(k,q-k)$ in place of $(q,n)$. By \eqref{j3:eq:tau}, $\pi_0\tau_{<q}(\mathfrak b_e)=\operatorname{ev}_s\mathfrak b_e$, and Lemma~\ref{j2:lem:chain}(2) gives $\pi_0J_q=\bigvee_e\operatorname{ev}_s\mathfrak b_e=\mathfrak b(s)$.

(2) For $e>q$, the multiplication by $\ell^q$ has a left inverse, so by Lemma~\ref{rp:lem:linalg}(1), (2), \eqref{j3:eq:tau} and Lemma~\ref{j2:lem:sys}(1), (2),
\[
 \lambda(\tau_{<q}(\mathfrak b_e))=\lambda(\mathfrak b_e)-\lambda(\mathfrak b_e\cap\ell^qP_{e-1-q})=\lambda(\mathfrak b_e)-\lambda(\ell^q\mathfrak b_{e-q})=\sum_{k=e-q}^{e-1}\delta_k\ \longrightarrow\ q\operatorname{val}(\mathfrak b)\quad(e\to\infty),
\]
and $\lambda(J_q)=\lim_e\lambda(\tau_{<q}(\mathfrak b_e))$ by Lemma~\ref{c0:lem:lambda}(6).

(3) $(\mathfrak c_S)_e=S^{(e-1)}$. For $e\ge q$, $\tau_{<q}:P_{e-1}\to W^{[q]}$ has a right inverse, so $\tau_{<q}(S^{(e-1)})=S^{[q]}$ by Lemma~\ref{rp:lem:linalg}(2); for $e<q$, $\tau_{<q}(S^{(e-1)})\subseteq S^{[q]}$.
\end{proof}

\begin{lemma}[Intersections with products]\label{j3:lem:phi}
Let $\mathfrak b$ be a graded system, $s\in\mathbb P^1(K)$, $q,n\ge1$, and $A=(A_i)$, $B=(B_i)$ increasing families in $\mathfrak L$.
\begin{enumerate}
\item $\varphi_q(\mathfrak b,s;A)$ does not depend on the chart, and it is monotone in $A$ and in $\mathfrak b$.
\item If $A_i=W$ for $q\le i<q+n$, then
\[
 \varphi_{q+n}((A_i)_{i<q+n})=\varphi_q((A_i)_{i<q})+n\operatorname{val}(\mathfrak b).
\]
\item $A_0=0 \Longrightarrow \varphi_{q+1}((A_i)_{i\le q})=\varphi_q((A_{i+1})_{i<q})$.
\item $\varphi_q(A)\le\sum_{i<q}\lambda(A_i\cap\mathfrak b(s))$, with equality if $\mathfrak b=\mathfrak c_S$ $(S\in\mathfrak L)$.
\item $|\varphi_q(A)-\varphi_q(B)|\le\sum_{i<q}\mathrm d(A_i,B_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $(\ell',m')$ be a second chart and $\tau'$ its expansion. Then $\ell=\alpha\ell'$ and $m=\beta m'+\gamma\ell'$ with $\alpha,\beta\in K^\times$, $\gamma\in K$, and for $f\in P_n$
\[
 f=\sum_i\tau_i(f)\,\alpha^i\ell'^i(\beta m'+\gamma\ell')^{n-i}\quad\Longrightarrow\quad \tau'_k(f)=\sum_{i\le k}\alpha^i\tbinom{n-i}{k-i}\gamma^{k-i}\beta^{n-k}\tau_i(f)\quad(k\le n).
\]
So $\tau'_{<q}=T_n\tau_{<q}$ on $P_n$, with $T_n\in K^{[q]\times[q]}$ lower triangular with nonzero diagonal (put $(T_n)_{kk}=1$ for $k>n$, where $\tau_k=\tau'_k=0$). A lower triangular $T$ with nonzero diagonal maps $\prod_iA_i$ into itself for increasing $A$, as $(Tv)_k=\sum_{i\le k}T_{ki}v_i\in A_k$; $T^{-1}$ is of the same kind, so $T\prod_iA_i=\prod_iA_i$.

Hence $\lambda(\tau'_{<q}(\mathfrak b_e)\cap\prod A_i)=\lambda(T_{e-1}(\tau_{<q}(\mathfrak b_e)\cap\prod A_i))=\lambda(\tau_{<q}(\mathfrak b_e)\cap\prod A_i)$ (Lemma~\ref{rp:lem:linalg}(2)), and the limits in $e$ agree. Monotonicity follows from Lemma~\ref{j3:lem:jet}(1).

(2) Put $X=\prod_{i<q}A_i$ and $J=J_{q+n}$, so $\prod_{i<q+n}A_i=\pi^{-1}X$. By Lemma~\ref{rp:lem:linalg}(1) and Lemma~\ref{c0:lem:lambda}(2),
\[
 \lambda(J\cap\pi^{-1}X)=\lambda(J)-\lambda(\pi J+X)+\lambda(X)=\bigl(\lambda(J)-\lambda(\pi J)\bigr)+\lambda(\pi J\cap X)=\lambda(J\cap\pi^{-1}0)+\lambda(\pi J\cap X).
\]
By Lemma~\ref{j3:lem:jet}(1), (2),
\[
 \pi J=J_q,\qquad \lambda(J\cap\pi^{-1}0)=\lambda(\iota_qJ_n)=n\operatorname{val}(\mathfrak b).
\]

(3) $\prod_{i\le q}A_i=\iota_1Y$ with $Y=\prod_{i<q}A_{i+1}$, and $J_{q+1}\cap E_1=\iota_1J_q$ by Lemma~\ref{j3:lem:jet}(1) (for $q+1$ and $k=1$). As $\iota_1$ is injective, $J_{q+1}\cap\iota_1Y=\iota_1(J_q\cap Y)$, which has the length of $J_q\cap Y$.

(4) Let $J=J_q$ and $X=\prod_iA_i$. For $k<q$, the kernel of $\pi_k$ on $J\cap X\cap E_k$ is $J\cap X\cap E_{k+1}$ and $\pi_k(J\cap X\cap E_k)\subseteq A_k\cap\pi_k(J\cap E_k)=A_k\cap\pi_0J_{q-k}=A_k\cap\mathfrak b(s)$ by Lemma~\ref{j3:lem:jet}(1).

By Lemma~\ref{rp:lem:linalg}(1), $\lambda(J\cap X\cap E_k)-\lambda(J\cap X\cap E_{k+1})\le\lambda(A_k\cap\mathfrak b(s))$; sum over $k$ ($E_0=W^{[q]}$, $E_q=0$). For $\mathfrak b=\mathfrak c_S$, $J\cap X=\prod_i(A_i\cap S)$ by Lemma~\ref{j3:lem:jet}(3), and $\mathfrak c_S(s)=S$.

(5) $\prod A_i+\prod B_i=\prod(A_i+B_i)$ and $\prod A_i\cap\prod B_i=\prod(A_i\cap B_i)$, so $\mathrm d(\prod A_i,\prod B_i)=\sum_i\mathrm d(A_i,B_i)$ (Lemma~\ref{c0:lem:lambda}(5)). For $V\subseteq U$ in $\mathcal D([q])$, $\lambda(J\cap U)-\lambda(J\cap V)=\operatorname{rel}(J\cap U,V)=\lambda(J\cap U+V)-\lambda(V)\le\lambda(U)-\lambda(V)$ (Lemma~\ref{c0:lem:lambda}(2)).

With $U=X+Y$, $V=X\cap Y$: $\lambda(J\cap X)-\lambda(J\cap Y)\le\lambda(J\cap U)-\lambda(J\cap V)\le\mathrm d(X,Y)$; exchange $X,Y$.
\end{proof}

\begin{definition}\label{j3:def:Jsys}
Let $\mathfrak b$ be a graded system, $s\in\mathbb P^1(K)$, $z,z'\in\mathcal P(\mathcal M)$ and $q\ge1$. Put
\[
 F_q(z,a)=\varphi_q\bigl(\mathfrak b,s;(z_{\ge a-i})_{i<q}\bigr),\qquad \Phi_q(z)=\int_\R\bigl(F_q(z,a)-F_q(0,a)\bigr)\,da,\qquad J^{\mathfrak b}_s(z)=\lim_{q\to\infty}\frac{\Phi_q(z)}q,
\]
the \emph{jet functional} of $\mathfrak b$ at $s$ (it exists by Proposition~\ref{j3:prop:Jsys}); here $(z_{\ge a-i})_i$ is increasing. Put $\delta(z,z')=\int_\R\mathrm d(z_{\ge b},z'_{\ge b})\,db$, and for $S\in\mathfrak L$
\[
 \langle z,\mathbf 1_S\rangle=\int_\R\bigl(\lambda(z_{\ge a}\cap S)-[a\le0]\,\lambda(S)\bigr)\,da .
\]
The point $z$ is \emph{$R$-bounded} ($R\in\N$, $R\ge1$) if $z_{\ge a}=W$ for $a\le-R$ and $z_{\ge a}=0$ for $a>R$.
\end{definition}

The number $\langle z,\mathbf 1_S\rangle$ is the product of $z$ with the point $\mathbf 1_S$ with steps $W$ ($a\le0$), $S$ ($0<a\le1$), $0$ ($a>1$): by \eqref{rp:eq:coupling}, $\nu_{z,\mathbf 1_S}(\{u\ge a,\ v=1\})=\lambda(z_{\ge a}\cap S)$ and $v\in\{0,1\}$ $\nu_{z,\mathbf 1_S}$-almost surely, so Lemma~\ref{rp:lem:metric}(5) and the layer cake formula give $\int uv\,d\nu_{z,\mathbf 1_S}=\langle z,\mathbf 1_S\rangle$. By Lemma~\ref{lem:symdist}, $|\lambda(z_{\ge b}\cap S)-\lambda(z'_{\ge b}\cap S)|\le\mathrm d(z_{\ge b},z'_{\ge b})$, so
\begin{equation}\label{j3:eq:ind}
 |\langle z,\mathbf 1_S\rangle-\langle z',\mathbf 1_S\rangle|\le\delta(z,z')\le\operatorname{dist}(z,z'),
\end{equation}
the second inequality by Lemma~\ref{rp:lem:metric}(4).

\begin{proposition}[Jet functionals of graded systems]\label{j3:prop:Jsys}
Let $\mathfrak b$ be a graded system, $s\in\mathbb P^1(K)$, $v=\operatorname{val}(\mathfrak b)$, $S=\mathfrak b(s)$, $z,z'\in\mathcal P(\mathcal M)$ and $q\ge1$.
\begin{enumerate}
\item $a\mapsto F_q(z,a)$ is nonincreasing, $|F_q(z,a)-F_q(z',a)|\le\sum_{i<q}\mathrm d(z_{\ge a-i},z'_{\ge a-i})$, $\Phi_q(z)$ is defined, does not depend on the chart, and $|\Phi_q(z)-\Phi_q(z')|\le q\,\delta(z,z')$.
\item If $z$ is $R$-bounded and $q\ge2R$, then $\Phi_{q+1}(z)=\Phi_q(z)+c_R(z)$ with $c_R(z)=\int_{R-1}^R\bigl(F_{2R}(z,a)-Rv\bigr)\,da$.
\item The limit $J^{\mathfrak b}_s(z)$ exists; $J^{\mathfrak b}_s(z)=c_R(z)$ if $z$ is $R$-bounded; $|J^{\mathfrak b}_s(z)-J^{\mathfrak b}_s(z')|\le\delta(z,z')\le\operatorname{dist}(z,z')$; and $J^{\mathfrak b}_s(0)=0$.
\item $J^{\mathfrak b}_s(z)\le\langle z,\mathbf 1_S\rangle$, with equality if $\mathfrak b=\mathfrak c_S$.
\item For $\gamma\in\mathrm{GL}_2(K)$ and $\gamma^*\mathfrak b$ as in the proof of Proposition~\ref{j2:prop:ops}(1), $J^{\gamma^*\mathfrak b}_s=J^{\mathfrak b}_{\gamma\cdot s}$. For a morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length and $\varphi\mathfrak b$ as in the proof of Proposition~\ref{j2:prop:ops}(3), $J^{\varphi\mathfrak b}_s(\varphi_*z)=J^{\mathfrak b}_s(z)$, where $(\varphi_*z)_{\ge a}=\varphi(z_{\ge a})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The monotonicity holds as $\varphi_q$ is monotone in $A$ (Lemma~\ref{j3:lem:phi}(1)) and $z_{\ge b}$ is nonincreasing in $b$; so $F_q(z,\cdot)$ is Borel measurable. The bound is Lemma~\ref{j3:lem:phi}(5). Hence $|F_q(z,a)-F_q(0,a)|\le\sum_{i<q}\mathrm d(z_{\ge a-i},0_{\ge a-i})$, whose integral is $q\,\delta(z,0)\le q\|z\|<\infty$; so $\Phi_q(z)$ is defined, and
\[
 |\Phi_q(z)-\Phi_q(z')|\le\int\sum_{i<q}\mathrm d(z_{\ge a-i},z'_{\ge a-i})\,da=q\,\delta(z,z').
\]
Chart independence is Lemma~\ref{j3:lem:phi}(1).

(2) Put $D_q(a)=F_q(z,a)-F_q(0,a)$; $0$ is $R$-bounded. If $a\le R$, then $a-q\le-R$ and $a-q\le0$, so $z_{\ge a-q}=0_{\ge a-q}=W$, and Lemma~\ref{j3:lem:phi}(2) (with $n=1$) gives $D_{q+1}(a)=D_q(a)$. If $a>R$, then $z_{\ge a}=0_{\ge a}=0$, and Lemma~\ref{j3:lem:phi}(3) gives $F_{q+1}(z,a)=F_q(z,a-1)$, $F_{q+1}(0,a)=F_q(0,a-1)$, so $D_{q+1}(a)=D_q(a-1)$. Hence, $D_q$ being integrable,
\[
 \Phi_{q+1}(z)=\int_{-\infty}^RD_q(a)\,da+\int_R^\infty D_q(a-1)\,da=\Phi_q(z)+\int_{R-1}^RD_q(a)\,da .
\]
For $a\in(R-1,R]$ and $2R\le i<q$, $a-i\le-R$, so $z_{\ge a-i}=0_{\ge a-i}=W$ and $D_q(a)=D_{2R}(a)$ by Lemma~\ref{j3:lem:phi}(2). Moreover $0_{\ge a-i}=0$ for $i<R$ (as $a-i>0$) and $=W$ for $R\le i<2R$, so by Lemma~\ref{j3:lem:phi}(3) ($R$ times) and Lemma~\ref{j3:lem:jet}(2),
\[
 F_{2R}(0,a)=\varphi_R((W)_{i<R})=\lambda(J_R)=Rv.
\]

(3) If $z$ is $R$-bounded, (2) gives $\Phi_q(z)=\Phi_{2R}(z)+(q-2R)c_R(z)$ for $q\ge2R$, so $\Phi_q(z)/q\to c_R(z)$. For general $z$ and $R\ge1$ let $z^{(R)}$ have the steps $W$ ($a\le-R$), $z_{\ge a}$ ($-R<a\le R$), $0$ ($a>R$); it is an $R$-bounded point, and
\[
 \delta(z,z^{(R)})=\int_{-\infty}^{-R}\bigl(1-\lambda(z_{\ge b})\bigr)\,db+\int_R^\infty\lambda(z_{\ge b})\,db\ \longrightarrow\ 0\quad(R\to\infty),
\]
since $\int_{-\infty}^0(1-\lambda(z_{\ge b}))\,db=\int u_-\,d\operatorname{law}(z)$ and $\int_0^\infty\lambda(z_{\ge b})\,db=\int u_+\,d\operatorname{law}(z)$ are finite. By (1), $|\Phi_q(z)/q-\Phi_q(z^{(R)})/q|\le\delta(z,z^{(R)})$ for all $q$, so $\limsup_q\Phi_q(z)/q-\liminf_q\Phi_q(z)/q\le2\delta(z,z^{(R)})\to0$, and the limit exists. The Lipschitz bound follows from (1) and \eqref{j3:eq:ind}, and $\Phi_q(0)=0$.

(4) Let $z$ be $R$-bounded. By Lemma~\ref{j3:lem:phi}(4),
\[
 F_{2R}(z,a)\le\sum_{i<2R}\lambda(z_{\ge a-i}\cap S),
\]
and $\lambda(S)=v$ (Lemma~\ref{j2:lem:sys}(2)); with $b=a-i$,
\[
 c_R(z)\le\int_{-R}^R\lambda(z_{\ge b}\cap S)\,db-Rv=\int_0^R\lambda(z_{\ge b}\cap S)\,db-\int_{-R}^0\bigl(v-\lambda(z_{\ge b}\cap S)\bigr)\,db=\langle z,\mathbf 1_S\rangle,
\]
as $z_{\ge b}=W$ for $b\le-R$ and $z_{\ge b}=0$ for $b>R$; for $\mathfrak b=\mathfrak c_S$ equality holds throughout. For general $z$ apply this to $z^{(R)}$ and let $R\to\infty$, using (3) and \eqref{j3:eq:ind}.

(5) Let $(\ell,m)$ be a chart at $\gamma\cdot s$; then $(\ell\circ\gamma,m\circ\gamma)$ is a chart at $s$, and $f=\sum_i\tau_i(f)\ell^im^{n-i}$ implies $f\circ\gamma=\sum_i\tau_i(f)(\ell\circ\gamma)^i(m\circ\gamma)^{n-i}$. So the jet spaces of $\gamma^*\mathfrak b$ at $s$ in the second chart equal those of $\mathfrak b$ at $\gamma\cdot s$ in the first, and $F_q$, $\Phi_q$, $J$ agree by (1).

For $\varphi$: $\varphi$ commutes with matrices and with least upper bounds of increasing sequences, and preserves $\cap$ and $\lambda$ (proof of Proposition~\ref{j2:prop:ops}(3)); as $\prod_iA_i$ is an intersection of preimages under coordinate projections, $\varphi(\prod_iA_i)=\prod_i\varphi(A_i)$.

Hence $J_q(\varphi\mathfrak b,s)=\varphi(J_q(\mathfrak b,s))$, $\varphi_q(\varphi\mathfrak b,s;(\varphi A_i)_i)=\lambda(\varphi(J_q\cap\prod_iA_i))=\varphi_q(\mathfrak b,s;A)$, and, as $\varphi_*0=0$, $F_q$, $\Phi_q$ and $J$ agree.
\end{proof}

For $q\ge1$ let $\mathfrak L_q=\mathcal D([q])$ with $\operatorname{val}_q=\lambda/q$; by Lemma~\ref{c0:lem:lambda}(2), (3), (5), (6) it is a length lattice (Definition~\ref{jt:def:len}) with $1=W^{[q]}$, and \S\ref{jt:sss:len} applies to $\mathcal P(\mathfrak L_q)$. For $z\in\mathcal P(\mathcal M)$ and $U\in\mathfrak L_q$ let $Z_q(z)$ and $\mathbf 1_U$ have the steps
\[
 Z_q(z)_{\ge a}=\prod_{i<q}z_{\ge a-i},\qquad (\mathbf 1_U)_{\ge a}=W^{[q]}\ (a\le0),\quad U\ (0<a\le1),\quad 0\ (a>1).
\]

\begin{lemma}[Products of jets]\label{j3:lem:prod}
Let $z,z'\in\mathcal P(\mathcal M)$, $q\ge1$, $U,U'\in\mathfrak L_q$, $\mathfrak b$ a graded system, $s\in\mathbb P^1(K)$ and $J_q=J_q(\mathfrak b,s)$. Then $Z_q(z),\mathbf 1_U\in\mathcal P(\mathfrak L_q)$ and
\begin{enumerate}
\item $\operatorname{dist}(Z_q(z),Z_q(z'))=\operatorname{dist}(z,z')$, $\|\mathbf 1_U\|^2=\operatorname{val}_q(U)$ and $\operatorname{dist}(\mathbf 1_U,\mathbf 1_{U'})^2=\operatorname{val}_q(U)+\operatorname{val}_q(U')-2\operatorname{val}_q(U\cap U')$;
\item $\Phi_q(z)=q\bigl(\langle Z_q(z),\mathbf 1_{J_q}\rangle-\langle Z_q(0),\mathbf 1_{J_q}\rangle\bigr)$ and $\|\mathbf 1_{J_q}\|^2=\operatorname{val}(\mathfrak b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The steps of $Z_q(z)$ are nonincreasing in $a$. Products commute with greatest lower bounds and least upper bounds of monotone sequences: for decreasing $(A_{i,k})_k$, $\prod_i\bigwedge_kA_{i,k}$ is a lower bound of the $\prod_iA_{i,k}$, hence contained in their greatest lower bound, and both have the length $\sum_i\lim_k\lambda(A_{i,k})$ (Lemma~\ref{c0:lem:lambda}(5), (6)), so they are equal by Lemma~\ref{c0:lem:lambda}(3); for increasing $(A_{i,k})_k$, $\prod_i\bigvee_kA_{i,k}$ is an upper bound of the $\prod_iA_{i,k}$, hence contains their least upper bound, and both have the length $\sum_i\lim_k\lambda(A_{i,k})$, so they are equal.

So $Z_q(z)$ is a filtration of $\mathfrak L_q$, with $\operatorname{val}_q(Z_q(z)_{\ge a})=\frac1q\sum_{i<q}\lambda(z_{\ge a-i})$; its law is the mean of the images of $\operatorname{law}(z)$ under $u\mapsto u+i$ ($i<q$), which has a finite second moment.

The steps of $\mathbf 1_U$ are $W^{[q]}\supseteq U\supseteq0$, nonincreasing in $a$ and constant on $(-\infty,0]$, $(0,1]$, $(1,\infty)$; so for every $c$ the steps at $a\in(c-\varepsilon,c)$ equal the step at $c$ for small $\varepsilon>0$, while the steps at $a<c$ contain it, whence the step at $c$ is the greatest lower bound of the steps at $a<c$; the join of all steps is $W^{[q]}$ and their meet is $0$.

Thus $\mathbf 1_U$ is a filtration, with law $\operatorname{val}_q(U)\delta_1+(1-\operatorname{val}_q(U))\delta_0$ of finite second moment, hence a point. (1) For $a,b\in\R$, $\operatorname{val}_q(Z_q(z)_{\ge a}\cap Z_q(z')_{\ge b})=\frac1q\sum_{i<q}\nu_{z,z'}([a-i,\infty)\times[b-i,\infty))$, so by the uniqueness in Lemma~\ref{rp:lem:coupling} (Lemma~\ref{jt:lem:transfer}) $\nu_{Z_q(z),Z_q(z')}$ is the mean of the images of $\nu_{z,z'}$ under $(u,v)\mapsto(u+i,v+i)$, and
\[
 \operatorname{dist}(Z_q(z),Z_q(z'))^2=\frac1q\sum_{i<q}\int(u-v)^2\,d\nu_{z,z'}.
\]

The law of $\mathbf 1_U$ is $\operatorname{val}_q(U)\delta_1+(1-\operatorname{val}_q(U))\delta_0$, and
\[
 \nu_{\mathbf 1_U,\mathbf 1_{U'}}(\{u=v=1\})=\operatorname{val}_q(U\cap U'),
\]
so $\operatorname{dist}(\mathbf 1_U,\mathbf 1_{U'})^2=\nu(\{u\ne v\})$ is as stated. (2) As in the remark after Definition~\ref{j3:def:Jsys}, $\langle Y,\mathbf 1_U\rangle=\frac1q\int_\R(\lambda(Y_{\ge a}\cap U)-[a\le0]\lambda(U))\,da$ for $Y\in\mathcal P(\mathfrak L_q)$; with $Y=Z_q(z)$, $Y=Z_q(0)$ and $U=J_q$ the difference is $\frac1q\int(F_q(z,a)-F_q(0,a))\,da$.

Finally $\operatorname{val}_q(J_q)=\operatorname{val}(\mathfrak b)$ by Lemma~\ref{j3:lem:jet}(2).
\end{proof}

\begin{proposition}[Lipschitz bounds]\label{j3:prop:Lip}
Let $\mathfrak b,\mathfrak b'$ be graded systems, $s\in\mathbb P^1(K)$ and $z,z'\in\mathcal P(\mathcal M)$. Then
\[
 J^{\mathfrak b}_s(z)-J^{\mathfrak b}_s(z')\le\operatorname{dist}(z,z')\sqrt{\operatorname{val}(\mathfrak b)},\qquad J^{\mathfrak b}_s(z)-J^{\mathfrak b'}_s(z)\le\|z\|\sqrt{\operatorname{val}(\mathfrak b)+\operatorname{val}(\mathfrak b')-2\operatorname{val}(\mathfrak b\wedge\mathfrak b')} .
\]
\end{proposition}

\begin{proof}
Let $q\ge1$, $J=J_q(\mathfrak b,s)$, $J'=J_q(\mathfrak b',s)$ (same chart). By Lemma~\ref{j3:lem:prod}(2) and Lemma~\ref{j3:lem:quad} (second inequality, in $\mathcal P(\mathfrak L_q)$), then Lemma~\ref{j3:lem:prod}(1),
\[
 \frac{\Phi_q(z)-\Phi_q(z')}q=\langle\mathbf 1_J,Z_q(z)\rangle-\langle\mathbf 1_J,Z_q(z')\rangle\le\|\mathbf 1_J\|\operatorname{dist}(Z_q(z),Z_q(z'))=\sqrt{\operatorname{val}(\mathfrak b)}\operatorname{dist}(z,z').
\]
For the second bound, Lemma~\ref{j3:lem:quad} (first inequality) for $Z_q(z),Z_q(0),\mathbf 1_J,\mathbf 1_{J'}$ gives
\[
 \frac{\Phi^{\mathfrak b}_q(z)-\Phi^{\mathfrak b'}_q(z)}q\le\operatorname{dist}(Z_q(z),Z_q(0))\operatorname{dist}(\mathbf 1_J,\mathbf 1_{J'})=\|z\|\operatorname{dist}(\mathbf 1_J,\mathbf 1_{J'}),
\]
where $\Phi^{\mathfrak b}_q$, $\Phi^{\mathfrak b'}_q$ are formed with $\mathfrak b$, $\mathfrak b'$. By Lemma~\ref{j3:lem:jet}(1), (2), $J_q(\mathfrak b\wedge\mathfrak b',s)\subseteq J\cap J'$, so $\operatorname{val}_q(J\cap J')\ge\operatorname{val}(\mathfrak b\wedge\mathfrak b')$, and Lemma~\ref{j3:lem:prod}(1) gives
\[
 \operatorname{dist}(\mathbf 1_J,\mathbf 1_{J'})^2\le\operatorname{val}(\mathfrak b)+\operatorname{val}(\mathfrak b')-2\operatorname{val}(\mathfrak b\wedge\mathfrak b').
\]
Let $q\to\infty$ (Proposition~\ref{j3:prop:Jsys}(3)).
\end{proof}


\subsection{Jet functionals on the bundle lattice}\label{j4:sss:lat}
We extend the jet functionals $J^{\mathfrak b}_s$ of Definition~\ref{j3:def:Jsys} to the bundle lattice $\mathfrak A(\mathcal M)$ of Theorem~\ref{j2:thm:blat}. The extension rests on two facts: the jet spaces of the Frobenius descent $\mathfrak b^\downarrow$ of Lemma~\ref{j2:lem:pull} are interleavings of $p$ copies of the jet spaces of $\mathfrak b$, so that $J^{\mathfrak b^\downarrow}_s(p\cdot z)=pJ^{\mathfrak b}_{\operatorname{Fr}(s)}(z)$ (Lemma~\ref{j4:lem:down}); and the jet spaces depend only on the family $\mathfrak b^{[f]}$ (Lemma~\ref{j4:lem:same}).

The functional on $\mathfrak A(\mathcal M)$ is then defined on the families $\mathfrak b^{[f]}$ and extended by the Lipschitz bound of Proposition~\ref{j3:prop:Lip} (Proposition~\ref{j4:prop:lat}). Notation is that of \S\S\ref{j2:sss:alat} and~\ref{j3:sss:jets}; $\mathfrak A=\mathfrak A(\mathcal M)$, $\mathrm d_{\mathfrak A}$ is as in Definition~\ref{j2:def:deg}, and for $n\in\N$
\[
 \mathfrak A_n=\{\mathfrak b^{[n]}:\ \mathfrak b\text{ a regular graded system}\}\subseteq\mathfrak A,\qquad \mathfrak A_{\mathrm{rep}}=\textstyle\bigcup_n\mathfrak A_n .
\]
By Lemma~\ref{j2:lem:A1}(1), $\mathfrak A_n\subseteq\mathfrak A_{n+1}$; by Theorem~\ref{j2:thm:blat}(2) and Lemma~\ref{j2:lem:sys}(5), $\mathfrak A_n$ is a sublattice of $\mathfrak A$ containing $S^\flat=\mathfrak c_S^{[n]}$ for $S\in\mathfrak L$. For $g\in P_{k-1}$ write $g^{(p)}=g(X^p,Y^p)\in P_{pk-1}$.

\begin{lemma}[Jets of the Frobenius descent]\label{j4:lem:down}
Let $\mathfrak b$ be a graded system, $s\in\mathbb P^1(K)$, $t=\operatorname{Fr}(s)$, $q\ge1$, and $(\ell,m)$ a chart at $s$. Let $\ell',m'\in S_1$ with $\ell^p=\ell'(X^p,Y^p)$ and $m^p=m'(X^p,Y^p)$, and let $\sigma:(W^{[q]})^{[p]}\to W^{[pq]}$ be the permutation of coordinates $\sigma((v_j)_{j<p})_{pi+j}=(v_j)_i$ $(i<q,\ j<p)$. Then $(\ell',m')$ is a chart at $t$, and with the expansions $\tau$ for $(\ell,m)$ and $\tau'$ for $(\ell',m')$:
\begin{enumerate}
\item $J_{pq}(\mathfrak b^\downarrow,s)=\sigma\bigl(J_q(\mathfrak b,t)^{[p]}\bigr)$;
\item $\varphi_{pq}(\mathfrak b^\downarrow,s;A)=\sum_{j<p}\varphi_q\bigl(\mathfrak b,t;(A_{pi+j})_{i<q}\bigr)$ for every increasing family $A=(A_k)_{k<pq}$ in $\mathfrak L$;
\item $\Phi_{pq}(p\cdot z)=p^2\Phi_q(z)$ for $z\in\mathcal P(\mathcal M)$, where $\Phi_{pq}$ is formed with $(\mathfrak b^\downarrow,s)$ and $\Phi_q$ with $(\mathfrak b,t)$; hence $J^{\mathfrak b^\downarrow}_s(p\cdot z)=p\,J^{\mathfrak b}_{\operatorname{Fr}(s)}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\ell=\alpha X+\beta Y$, then $\ell^p=\alpha^pX^p+\beta^pY^p$, so $\ell'=\alpha^pX+\beta^pY$ and $\ell'(s_1^p,s_2^p)=\ell(s)^p=0$; likewise $m'(s_1^p,s_2^p)=m(s)^p\ne0$. So $(\ell',m')$ is a chart at $t$.

(1) Let $k\ge1$ and $e=pk$. Then $e_r=k$ and $t_r=p-1-r$ for all $r$, so by \eqref{j2:eq:resid} $\mathfrak b^\downarrow_{pk}=\{\sum_{r<p}X^rY^{p-1-r}g_r^{(p)}:\ g_r\in\mathfrak b_k\}$. The forms $h_j=\ell^jm^{p-1-j}$ $(j<p)$ are a basis of $S_{p-1}$; write $X^rY^{p-1-r}=\sum_jc_{rj}h_j$ with an invertible matrix $(c_{rj})$ over $K$.

As $\sum_rX^rY^{p-1-r}g_r^{(p)}=\sum_jh_j\bigl(\sum_rc_{rj}g_r\bigr)^{(p)}$ and $(g_r)_r\mapsto(\sum_rc_{rj}g_r)_j$ is a bijection of $\mathfrak b_k^{[p]}$,
\[
 \mathfrak b^\downarrow_{pk}=\Bigl\{\sum_{j<p}h_jg_j^{(p)}:\ g_j\in\mathfrak b_k\Bigr\}.
\]
For $g\in P_{k-1}$, $g=\sum_{i<k}\tau'_i(g)\ell'^im'^{k-1-i}$ gives $g^{(p)}=\sum_i\tau'_i(g)\ell^{pi}m^{p(k-1-i)}$, so
\[
 \sum_{j<p}h_jg_j^{(p)}=\sum_{i<k}\sum_{j<p}\tau'_i(g_j)\,\ell^{pi+j}m^{pk-1-(pi+j)} .
\]
As $pi+j$ runs once through $\{0,\dots,pk-1\}$, the uniqueness of the expansion gives $\tau_{pi+j}(\sum_jh_jg_j^{(p)})=\tau'_i(g_j)$ for all $i\ge0$, $j<p$. Hence
\[
 \tau_{<pq}(\mathfrak b^\downarrow_{pk})=\sigma(\tau'_{<q}(\mathfrak b_k)^{[p]}).
\]
The spaces $\tau_{<pq}(\mathfrak b^\downarrow_e)$ increase with $e$, so $J_{pq}(\mathfrak b^\downarrow,s)$ is the least upper bound of the subsequence $e=pk$; by Lemma~\ref{j2:lem:chain}(2) for the matrix $\sigma$ and since products commute with least upper bounds of increasing sequences (proof of Lemma~\ref{j3:lem:prod}),
\[
 J_{pq}(\mathfrak b^\downarrow,s)=\sigma((\bigvee_k\tau'_{<q}(\mathfrak b_k))^{[p]})=\sigma(J_q(\mathfrak b,t)^{[p]}).
\]

(2) $\sigma^{-1}(\prod_{k<pq}A_k)=\prod_{j<p}\prod_{i<q}A_{pi+j}$. With $J=J_q(\mathfrak b,t)$, (1), Lemma~\ref{rp:lem:linalg}(2) and Lemma~\ref{c0:lem:lambda}(5),
\[
 \lambda\Bigl(J_{pq}(\mathfrak b^\downarrow,s)\cap\prod_kA_k\Bigr)=\lambda\Bigl(\sigma\Bigl(\prod_{j<p}\bigl(J\cap\prod_{i<q}A_{pi+j}\bigr)\Bigr)\Bigr)=\sum_{j<p}\lambda\Bigl(J\cap\prod_{i<q}A_{pi+j}\Bigr).
\]
The families $(A_{pi+j})_{i<q}$ are increasing; Lemma~\ref{j3:lem:phi}(1) removes the dependence on the charts.

(3) $(p\cdot z)_{\ge c}=z_{\ge c/p}$ and $p\cdot0=0$. By (2), with $F_{pq}$ for $(\mathfrak b^\downarrow,s)$ and $F_q$ for $(\mathfrak b,t)$,
\[
 F_{pq}(p\cdot z,a)=\sum_{j<p}\varphi_q\bigl(\mathfrak b,t;(z_{\ge(a-j)/p-i})_{i<q}\bigr)=\sum_{j<p}F_q\bigl(z,(a-j)/p\bigr),
\]
and the same for $z=0$. Integrating in $a$ (substitute $a=pc+j$) gives
\[
 \Phi_{pq}(p\cdot z)=\sum_{j<p}p\,\Phi_q(z)=p^2\Phi_q(z).
\]
By Proposition~\ref{j3:prop:Jsys}(3),
\[
 J^{\mathfrak b^\downarrow}_s(p\cdot z)=\lim_q\Phi_{pq}(p\cdot z)/(pq)=p\lim_q\Phi_q(z)/q=pJ^{\mathfrak b}_t(z).
\]
\end{proof}

\begin{lemma}[Dependence on the family]\label{j4:lem:same}
Let $\mathfrak a,\mathfrak b$ be regular graded systems and $f\in\N$ with $\mathfrak a^{[f]}\le\mathfrak b^{[f]}$; let $t\in\mathbb P^1(K)$ and $q\ge1$.
\begin{enumerate}
\item $\operatorname{val}(\mathfrak a\wedge\mathfrak b)=\operatorname{val}(\mathfrak a)$ and $J_q(\mathfrak a,t)\subseteq J_q(\mathfrak b,t)$. \[
 \mathfrak a^{[f]}=\mathfrak b^{[f]} \Longrightarrow J_q(\mathfrak a,t)=J_q(\mathfrak b,t),\quad J^{\mathfrak a}_t=J^{\mathfrak b}_t.
\]
\item If $w\in\mathcal P(\mathcal M)$ is $R$-bounded, then $|J^{\mathfrak b}_t(w)-J^{\mathfrak a}_t(w)|\le R\bigl(\operatorname{val}(\mathfrak b)-\operatorname{val}(\mathfrak a)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Theorem~\ref{j2:thm:blat}(2), (3),
\[
 (\mathfrak a\wedge\mathfrak b)^{[f]}=\mathfrak a^{[f]}\wedge\mathfrak b^{[f]}=\mathfrak a^{[f]},\qquad \operatorname{val}(\mathfrak a\wedge\mathfrak b)=\operatorname{val}(\mathfrak a).
\]
By Lemma~\ref{j3:lem:jet}(1), (2), $J_q(\mathfrak a\wedge\mathfrak b,t)\subseteq J_q(\mathfrak a,t)$ with equal lengths $q\operatorname{val}(\mathfrak a)$, so they are equal (Lemma~\ref{c0:lem:lambda}(3)), and $J_q(\mathfrak a\wedge\mathfrak b,t)\subseteq J_q(\mathfrak b,t)$.

If $\mathfrak a^{[f]}=\mathfrak b^{[f]}$, exchange $\mathfrak a,\mathfrak b$; then $\varphi_q$, $F_q$, $\Phi_q$ and the jet functionals of $\mathfrak a$ and $\mathfrak b$ at $t$ coincide, as they depend on the system only through $J_q$.

(2) Let
\[
 J=J_q(\mathfrak a,t)\subseteq J'=J_q(\mathfrak b,t),\qquad X\in\mathcal D([q]).
\]
As $J\cap X\subseteq J'\cap X$ and $J'\cap X\cap J=J\cap X$, Lemma~\ref{c0:lem:lambda}(2) gives $0\le\lambda(J'\cap X)-\lambda(J\cap X)=\operatorname{rel}(J'\cap X,J)=\lambda(J'\cap X+J)-\lambda(J)\le\lambda(J')-\lambda(J)$, and $\lambda(J')-\lambda(J)=q\Delta$ by Lemma~\ref{j3:lem:jet}(2), with $\Delta=\operatorname{val}(\mathfrak b)-\operatorname{val}(\mathfrak a)$.

So $0\le F^{\mathfrak b}_{2R}(w,a)-F^{\mathfrak a}_{2R}(w,a)\le2R\Delta$ for the functions $F_{2R}$ of $\mathfrak a$, $\mathfrak b$ at $t$, and by Proposition~\ref{j3:prop:Jsys}(3), (2),
\[
 J^{\mathfrak b}_t(w)-J^{\mathfrak a}_t(w)=\int_{R-1}^R\bigl(F^{\mathfrak b}_{2R}(w,a)-F^{\mathfrak a}_{2R}(w,a)\bigr)\,da-R\Delta\in[-R\Delta,R\Delta].\qedhere
\]
\end{proof}

\begin{lemma}[The metric of $\mathfrak A$]\label{j4:lem:dA}
Let $x,y,w,x',y'\in\mathfrak A$.
\begin{enumerate}
\item $\mathrm d_{\mathfrak A}(x,y)=\operatorname{val}(x)+\operatorname{val}(y)-2\operatorname{val}(x\wedge y)$; $\mathrm d(x(s),y(s))\le\mathrm d_{\mathfrak A}(x,y)$ for all $s$; and for every $\varepsilon>0$, $\mathrm d(x(s),y(s))\ge\mathrm d_{\mathfrak A}(x,y)-\varepsilon$ for all but finitely many $s$.
\item $\mathrm d_{\mathfrak A}$ is a metric on $\mathfrak A$; $\mathrm d_{\mathfrak A}(x\wedge x',y\wedge y')$ and $\mathrm d_{\mathfrak A}(x\vee x',y\vee y')$ are at most $\mathrm d_{\mathfrak A}(x,y)+\mathrm d_{\mathfrak A}(x',y')$; and $\mathrm d_{\mathfrak A}(x,y)=\operatorname{val}(y)-\operatorname{val}(x)$ if $x\le y$.
\item For every $\varepsilon>0$ there is $y\in\mathfrak A_{\mathrm{rep}}$ with $\mathrm d_{\mathfrak A}(x,y)\le\varepsilon$.
\item The maps $x\mapsto x\cdot\gamma$, $x\mapsto x^{\operatorname{Fr}}$ and $\varphi_\natural$ of Proposition~\ref{j2:prop:ops} preserve $\mathrm d_{\mathfrak A}$ and map $\mathfrak A_{\mathrm{rep}}$ into $\mathfrak A_{\mathrm{rep}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The identity is (BL4); the inequality is Proposition~\ref{j2:prop:H}(1). By Lemma~\ref{j2:lem:A1}(2) and modularity, $\mathrm d(x(s),y(s))=\operatorname{val}(x)+\operatorname{val}(y)-2\lambda(x(s)\cap y(s))$, and by (BL6) $\lambda(x(s)\cap y(s))\le\operatorname{val}(x\wedge y)+\varepsilon/2$ for all but finitely many $s$.

(2) By (1) and Lemma~\ref{lem:symdist}(1), for $s$ outside a finite set, $\mathrm d_{\mathfrak A}(x,y)-\varepsilon\le\mathrm d(x(s),y(s))\le\mathrm d(x(s),w(s))+\mathrm d(w(s),y(s))\le\mathrm d_{\mathfrak A}(x,w)+\mathrm d_{\mathfrak A}(w,y)$. If $\mathrm d_{\mathfrak A}(x,y)=0$, then $x(s)=y(s)$ for all $s$ by (1).

By Theorem~\ref{j2:thm:blat}(1), $\mathrm d((x\wedge x')(s),x(s)\cap x'(s))\le\varepsilon$ and $\mathrm d((y\wedge y')(s),y(s)\cap y'(s))\le\varepsilon$ for all but finitely many $s$; for such $s$, by (1) and Lemma~\ref{lem:symdist}(2),
\[
 \mathrm d_{\mathfrak A}(x\wedge x',y\wedge y')-\varepsilon\le\mathrm d\bigl((x\wedge x')(s),(y\wedge y')(s)\bigr)\le2\varepsilon+\mathrm d_{\mathfrak A}(x,y)+\mathrm d_{\mathfrak A}(x',y').
\]
The same argument with $+$ in place of $\cap$ applies to the joins. $x\le y \Longrightarrow x\wedge y=x,\quad x\vee y=y$.

(3) By Definition~\ref{j2:def:A} there are $f$, $\mathfrak b$ with $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon/2$ for all $s$; apply (1) with $\varepsilon/2$.

(4) The maps are lattice homomorphisms preserving $\operatorname{val}$ (Proposition~\ref{j2:prop:ops}(1)--(3)). By the proofs of Proposition~\ref{j2:prop:ops}(1)--(3), $\mathfrak b^{[f]}\cdot\gamma=(\gamma_f^*\mathfrak b)^{[f]}$, $(\mathfrak b^{[f]})^{\operatorname{Fr}}=(\mathfrak b^\downarrow)^{[f]}$ and $\varphi_\natural(\mathfrak b^{[f]})=(\varphi\mathfrak b)^{[f]}$, with regular systems $\gamma_f^*\mathfrak b$, $\mathfrak b^\downarrow$, $\varphi\mathfrak b$.
\end{proof}

\begin{proposition}[Jet functionals on $\mathfrak A$]\label{j4:prop:lat}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak A=\mathfrak A(\mathcal M)$, $s\in\mathbb P^1(K)$ and $z\in\mathcal P(\mathcal M)$.
\begin{enumerate}
\item If $\mathfrak b^{[f]}=\mathfrak b'^{[f']}$ for regular $\mathfrak b,\mathfrak b'$ and $f,f'\in\N$, then $p^{-f}J^{\mathfrak b}_{\operatorname{Fr}^{-f}(s)}(p^f\cdot z)=p^{-f'}J^{\mathfrak b'}_{\operatorname{Fr}^{-f'}(s)}(p^{f'}\cdot z)$.
\item There is a unique function $x\mapsto J_s(z,x)$ on $\mathfrak A$, continuous for $\mathrm d_{\mathfrak A}$, with
\[
 J_s(z,\mathfrak b^{[f]})=p^{-f}J^{\mathfrak b}_{\operatorname{Fr}^{-f}(s)}(p^f\cdot z)\qquad(f\in\N,\ \mathfrak b\text{ regular}),
\]
and $J_s(z,x)-J_s(z,y)\le\|z\|\sqrt{\mathrm d_{\mathfrak A}(x,y)}$ for $x,y\in\mathfrak A$.
\item If $z$ is $R$-bounded, then $|J_s(z,x)-J_s(z,y)|\le R\,\mathrm d_{\mathfrak A}(x,y)$ and $|J_s(z,x)|\le R\operatorname{val}(x)$ for $x,y\in\mathfrak A$.
\item $J_s(z,x)\le\langle z,\mathbf 1_{x(s)}\rangle$, $J_s(z,S^\flat)=\langle z,\mathbf 1_S\rangle$ for $S\in\mathfrak L$, $J_s(z,0^\flat)=0$ and $J_s(0,x)=0$.
\item For $\gamma\in\mathrm{GL}_2(K)$ and a morphism $\varphi:\mathcal M\to\mathcal M'$ preserving normalized length, with the maps of Proposition~\ref{j2:prop:ops},
\[
 J_s(z,x\cdot\gamma)=J_{\gamma\cdot s}(z,x),\qquad J_s(p\cdot z,x^{\operatorname{Fr}})=p\,J_{\operatorname{Fr}(s)}(z,x),\qquad J_s(\varphi_*z,\varphi_\natural x)=J_s(z,x),
\]
where $J$ on the right of the last identity is that of $\mathcal M$ and on the left that of $\mathcal M'$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $f\le f'$, $k=f'-f$, and $\mathfrak b''$ the $k$-fold descent of $\mathfrak b$; it is regular and $\mathfrak b''^{[f']}=\mathfrak b^{[f]}$ (Lemma~\ref{j2:lem:A1}(1)). By Lemma~\ref{j4:lem:down}(3), applied $k$ times at the points $\operatorname{Fr}^{-f'+i}(s)$ $(i<k)$, and $p^i\cdot(p^{i'}\cdot z)=p^{i+i'}\cdot z$,
\[
 J^{\mathfrak b''}_{\operatorname{Fr}^{-f'}(s)}(p^{f'}\cdot z)=p^kJ^{\mathfrak b}_{\operatorname{Fr}^{-f}(s)}(p^f\cdot z),
\]
and $J^{\mathfrak b''}=J^{\mathfrak b'}$ by Lemma~\ref{j4:lem:same}(1), as $\mathfrak b''^{[f']}=\mathfrak b'^{[f']}$.

(2) By (1), $J_s(z,\cdot)$ is well defined on $\mathfrak A_{\mathrm{rep}}$. Let $x,y\in\mathfrak A_{\mathrm{rep}}$; by Lemma~\ref{j2:lem:A1}(1) $x=\mathfrak a^{[f]}$, $y=\mathfrak b^{[f]}$ with the same $f$. Put $t=\operatorname{Fr}^{-f}(s)$.

By Theorem~\ref{j2:thm:blat}(2), (3), $\operatorname{val}(\mathfrak a\wedge\mathfrak b)=\operatorname{val}(x\wedge y)$, so $\operatorname{val}(\mathfrak a)+\operatorname{val}(\mathfrak b)-2\operatorname{val}(\mathfrak a\wedge\mathfrak b)=\mathrm d_{\mathfrak A}(x,y)$ (Lemma~\ref{j4:lem:dA}(1)).

By Proposition~\ref{j3:prop:Lip} and $\|p^f\cdot z\|=p^f\|z\|$ (Lemma~\ref{rp:lem:inner}(1)),
\[
 J_s(z,x)-J_s(z,y)=p^{-f}\bigl(J^{\mathfrak a}_t(p^f\cdot z)-J^{\mathfrak b}_t(p^f\cdot z)\bigr)\le\|z\|\sqrt{\mathrm d_{\mathfrak A}(x,y)} .
\]
By Lemma~\ref{j4:lem:dA}(2), (3), $\mathfrak A_{\mathrm{rep}}$ is dense in the metric space $(\mathfrak A,\mathrm d_{\mathfrak A})$. For $x\in\mathfrak A$ and $x_k\in\mathfrak A_{\mathrm{rep}}$ with $\mathrm d_{\mathfrak A}(x_k,x)\to0$, $(J_s(z,x_k))_k$ is a Cauchy sequence by the bound; its limit does not depend on the sequence, it extends $J_s(z,\cdot)$, the bound passes to the limit, and the extension is continuous. Uniqueness follows from density.

(3) Let $x\le y$ in $\mathfrak A_{\mathrm{rep}}$, $x=\mathfrak a^{[f]}$, $y=\mathfrak b^{[f]}$. The point $p^f\cdot z$ is $p^fR$-bounded, so Lemma~\ref{j4:lem:same}(2) gives
\[
 |J_s(z,y)-J_s(z,x)|\le R(\operatorname{val}(y)-\operatorname{val}(x))=R\,\mathrm d_{\mathfrak A}(x,y).
\]
For arbitrary $x,y\in\mathfrak A_{\mathrm{rep}}$ compare both with $x\wedge y\in\mathfrak A_{\mathrm{rep}}$: $|J_s(z,x)-J_s(z,y)|\le R(\operatorname{val}(x)+\operatorname{val}(y)-2\operatorname{val}(x\wedge y))=R\,\mathrm d_{\mathfrak A}(x,y)$.

By continuity this holds on $\mathfrak A$. With $y=0^\flat$ and $J_s(z,0^\flat)=0$ (by (4), whose proof does not use (3)), $|J_s(z,x)|\le R\operatorname{val}(x)$.

(4) For $S\in\mathfrak L$ and $\vartheta>0$, $\langle\vartheta\cdot z,\mathbf 1_S\rangle=\vartheta\langle z,\mathbf 1_S\rangle$ (substitute $a=\vartheta a'$ in Definition~\ref{j3:def:Jsys}). For $x=\mathfrak b^{[f]}$, $x(s)=\mathfrak b(t)$ with $t=\operatorname{Fr}^{-f}(s)$, and Proposition~\ref{j3:prop:Jsys}(4) gives $J_s(z,x)\le p^{-f}\langle p^f\cdot z,\mathbf 1_{x(s)}\rangle=\langle z,\mathbf 1_{x(s)}\rangle$.

By the remark after Definition~\ref{j3:def:Jsys}, $\langle z,\mathbf 1_S\rangle$ is the product of $z$ with the point $\mathbf 1_S$ of Lemma~\ref{j3:lem:prod} for $q=1$; by Lemma~\ref{j3:lem:quad} and Lemma~\ref{j3:lem:prod}(1), $|\langle z,\mathbf 1_S\rangle-\langle z,\mathbf 1_T\rangle|\le\|z\|\sqrt{\mathrm d(S,T)}$. As $\mathrm d(x_k(s),x(s))\le\mathrm d_{\mathfrak A}(x_k,x)$, the inequality passes to the limit in (2).

Next, $S^\flat=\mathfrak c_S^{[0]}$ and $J^{\mathfrak c_S}_s(z)=\langle z,\mathbf 1_S\rangle$ by Proposition~\ref{j3:prop:Jsys}(4); for $S=0$ this is $0$. Finally $J^{\mathfrak b}_t(0)=0$ (Proposition~\ref{j3:prop:Jsys}(3)) and $p^f\cdot0=0$, so $J_s(0,\cdot)$ vanishes on $\mathfrak A_{\mathrm{rep}}$, hence on $\mathfrak A$.

(5) Let $x=\mathfrak b^{[f]}$ and $t=\operatorname{Fr}^{-f}(s)$. With $\gamma_f$ as in the proof of Proposition~\ref{j2:prop:ops}(1), $x\cdot\gamma=(\gamma_f^*\mathfrak b)^{[f]}$ and $\gamma_f\cdot t=\operatorname{Fr}^{-f}(\gamma\cdot s)$, so by Proposition~\ref{j3:prop:Jsys}(5)
\[
 J_s(z,x\cdot\gamma)=p^{-f}J^{\gamma_f^*\mathfrak b}_t(p^f\cdot z)=p^{-f}J^{\mathfrak b}_{\operatorname{Fr}^{-f}(\gamma\cdot s)}(p^f\cdot z)=J_{\gamma\cdot s}(z,x).
\]
Next $x^{\operatorname{Fr}}=(\mathfrak b^\downarrow)^{[f]}$ and $\operatorname{Fr}(t)=\operatorname{Fr}^{-f}(\operatorname{Fr}(s))$, so by Lemma~\ref{j4:lem:down}(3) for $p^f\cdot z$
\[
 J_s(p\cdot z,x^{\operatorname{Fr}})=p^{-f}J^{\mathfrak b^\downarrow}_t\bigl(p\cdot(p^f\cdot z)\bigr)=p^{1-f}J^{\mathfrak b}_{\operatorname{Fr}(t)}(p^f\cdot z)=p\,J_{\operatorname{Fr}(s)}(z,x).
\]
Finally $\varphi_\natural x=(\varphi\mathfrak b)^{[f]}$ and $p^f\cdot\varphi_*z=\varphi_*(p^f\cdot z)$, so Proposition~\ref{j3:prop:Jsys}(5) gives
\[
 J_s(\varphi_*z,\varphi_\natural x)=p^{-f}J^{\varphi\mathfrak b}_t(\varphi_*(p^f\cdot z))=J_s(z,x).
\]
So the three identities hold on $\mathfrak A_{\mathrm{rep}}$; both sides are continuous in $x$ by (2) and Lemma~\ref{j4:lem:dA}(4), and (2) gives them on $\mathfrak A$.
\end{proof}


\subsection{Jet functionals of points}\label{j4:sss:pt}
We define the jet functionals $J_s(z,\xi)$ for points $\xi$ of $\mathfrak A(\mathcal M)$ by integrating the functionals of Proposition~\ref{j4:prop:lat} over the steps of $\xi$, first for bounded $z$ and then by a limit (Definition~\ref{j4:def:Jpt}), and prove (JS4) for $J$, (JS5), (JT1), (JT2) and (JT5)--(JT7) of \S\ref{jt:sss:input} (Theorem~\ref{j4:thm:J}).

The products of points with indicator points are integrals over steps (Lemma~\ref{j4:lem:layer}); for step-finite points with steps in $\mathfrak A_n$ the jet functional is a limit of products of the points $Z_q$ of Lemma~\ref{j3:lem:prod} with jet points (Lemma~\ref{j4:lem:jetpt}), and these points are dense (Lemma~\ref{j4:lem:dense}).

Notation is that of \S\ref{j4:sss:lat}; $\mathfrak B=\mathcal P(\mathfrak A)$. For a length lattice $\mathfrak C$ and $U\in\mathfrak C$ let $\mathbf 1_U\in\mathcal P(\mathfrak C)$ have the steps $1$ $(a\le0)$, $U$ $(0<a\le1)$, $0$ $(a>1)$, as in Lemma~\ref{j3:lem:prod}; a point $\xi$ of $\mathfrak C$ is \emph{$R$-bounded} ($R\in\N$, $R\ge1$) if $\xi_{\ge a}=1$ for $a\le-R$ and $\xi_{\ge a}=0$ for $a>R$, as in Definition~\ref{j3:def:Jsys}. For $z\in\mathcal P(\mathcal M)$ and $R\ge1$ let $z^{(R)}$ be the $R$-bounded point of the proof of Proposition~\ref{j3:prop:Jsys}(3).

\begin{lemma}[Products over steps]\label{j4:lem:layer}
Let $\mathfrak C$ be a length lattice, $Y,\Xi\in\mathcal P(\mathfrak C)$ and $U\in\mathfrak C$. Then $\langle Y,\mathbf 1_U\rangle=\int_\R\bigl(\operatorname{val}(Y_{\ge a}\wedge U)-[a\le0]\operatorname{val}(U)\bigr)\,da$, the function $b\mapsto\langle Y,\mathbf 1_{\Xi_{\ge b}}\rangle$ is integrable on $(0,\infty)$, $b\mapsto\langle Y,\mathbf 1_{\Xi_{\ge b}}\rangle-\langle Y,\mathbf 1_1\rangle$ is integrable on $(-\infty,0]$, and
\[
 \langle Y,\Xi\rangle=\int_0^\infty\langle Y,\mathbf 1_{\Xi_{\ge b}}\rangle\,db+\int_{-\infty}^0\bigl(\langle Y,\mathbf 1_{\Xi_{\ge b}}\rangle-\langle Y,\mathbf 1_1\rangle\bigr)\,db .
\]
\end{lemma}

\begin{proof}
Let $\mu=\operatorname{law}(Y)$. By Lemma~\ref{jt:lem:hoeff}, $\langle Y,\Xi\rangle=\iint G_{Y,\Xi}(a,b)\,da\,db$ with $G_{Y,\Xi}$ integrable on $\R^2$. As $\operatorname{law}(\Xi)([b,\infty))=\operatorname{val}(\Xi_{\ge b})$ and $\operatorname{val}(Y_{\ge a}\wedge1)=\mu([a,\infty))$,
\[
 G_{Y,\Xi}(a,b)=g_{\Xi_{\ge b}}(a)-[b\le0]\,g_1(a),\qquad g_U(a)=\operatorname{val}(Y_{\ge a}\wedge U)-[a\le0]\operatorname{val}(U).
\]
For every $U$, $|g_U(a)|\le\mu([a,\infty))$ for $a>0$ and $|g_U(a)|=\operatorname{val}(U)-\operatorname{val}(Y_{\ge a}\wedge U)\le1-\mu([a,\infty))$ for $a\le0$, so $g_U$ is integrable, as $\mu$ has a finite first moment. For $\Xi=\mathbf 1_U$, $G_{Y,\mathbf 1_U}(a,b)$ is $0$ for $b\le0$ and for $b>1$, and $g_U(a)$ for $0<b\le1$; so $\langle Y,\mathbf 1_U\rangle=\int g_U$.

For general $\Xi$, Fubini's theorem gives $\langle Y,\Xi\rangle=\int\bigl(\int G_{Y,\Xi}(a,b)\,da\bigr)db$ with an integrable inner integral, which is $\langle Y,\mathbf 1_{\Xi_{\ge b}}\rangle-[b\le0]\langle Y,\mathbf 1_1\rangle$.
\end{proof}

\begin{definition}\label{j4:def:Jpt}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$, $s\in\mathbb P^1(K)$, $\xi\in\mathfrak B$ and $J_s(z,x)$ $(x\in\mathfrak A)$ as in Proposition~\ref{j4:prop:lat}.
\begin{enumerate}
\item If $z\in\mathcal P(\mathcal M)$ is $R$-bounded, put
\[
 J_s(z,\xi)=\int_0^\infty J_s(z,\xi_{\ge a})\,da+\int_{-\infty}^0\bigl(J_s(z,\xi_{\ge a})-J_s(z,W^\flat)\bigr)\,da .
\]
\item For $z\in\mathcal P(\mathcal M)$ put $J_s(z,\xi)=\lim_{R\to\infty}J_s(z^{(R)},\xi)$.
\end{enumerate}
The numbers $J_s(z,\xi)$ are the \emph{jet functionals} of $\mathfrak B$. By Theorem~\ref{j4:thm:J}(1) the integrals in (1) converge absolutely, the limit in (2) exists, and (2) agrees with (1) for bounded $z$.
\end{definition}

For $n\in\N$, $q\ge1$, $s\in\mathbb P^1(K)$ and $t=\operatorname{Fr}^{-n}(s)$ let $j_q:\mathfrak A_n\to\mathfrak L_q$, $j_q(\mathfrak b^{[n]})=J_q(\mathfrak b,t)$; it is well defined by Lemma~\ref{j4:lem:same}(1). A point $\xi\in\mathfrak B$ is \emph{of level $n$} if it is step-finite, bounded, and all its steps lie in $\mathfrak A_n$; then $\Xi_q(\xi)$ denotes the family with steps $j_q(\xi_{\ge a})$. For $w\in\mathcal P(\mathcal M)$ let $D_q(w)$ have the steps $(w_{\ge a})^{[q]}$.

\begin{lemma}[Jet points]\label{j4:lem:jetpt}
Let $n\in\N$, $q\ge1$, $s$, $t$, $j_q$ as above, $\xi,\eta\in\mathfrak B$ of level $n$, and $w,w'\in\mathcal P(\mathcal M)$.
\begin{enumerate}
\item $j_q$ is monotone, $\operatorname{val}_q(j_q(x))=\operatorname{val}(x)$, $j_q(x\wedge y)\subseteq j_q(x)\cap j_q(y)$ and $j_q(S^\flat)=S^{[q]}$ $(S\in\mathfrak L)$.
\item $\Xi_q(\xi)$ is a step-finite bounded point of $\mathfrak L_q$ with $\operatorname{law}(\Xi_q(\xi))=\operatorname{law}(\xi)$; $\|\Xi_q(\xi)\|=\|\xi\|$, $\langle\Xi_q(\xi),\Xi_q(\eta)\rangle\ge\langle\xi,\eta\rangle$ and $\operatorname{dist}(\Xi_q(\xi),\Xi_q(\eta))\le\operatorname{dist}(\xi,\eta)$.
\item $D_q(w)\in\mathcal P(\mathfrak L_q)$ and $\langle D_q(w),\Xi_q(\xi)\rangle\ge\langle w^\flat,\xi\rangle$. If $w,w'$ are step-finite, then $Z_q(w+w')=Z_q(w)+D_q(w')$.
\item If $z\in\mathcal P(\mathcal M)$ is bounded, then
\[
 J_s(z,\xi)=p^{-n}\lim_{q\to\infty}\Bigl(\bigl\langle Z_q(p^n\cdot z),\Xi_q(\xi)\bigr\rangle-\bigl\langle Z_q(0),\Xi_q(\xi)\bigr\rangle\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Monotonicity and the third assertion are Lemma~\ref{j4:lem:same}(1) (for $x\wedge y\le x,y$ in the sublattice $\mathfrak A_n$); $\operatorname{val}_q(J_q(\mathfrak b,t))=\operatorname{val}(\mathfrak b)=\operatorname{val}(\mathfrak b^{[n]})$ by Lemma~\ref{j3:lem:jet}(2) and Theorem~\ref{j2:thm:blat}(3); and $S^\flat=\mathfrak c_S^{[n]}$, $J_q(\mathfrak c_S,t)=S^{[q]}$ by Lemma~\ref{j3:lem:jet}(3).

(2) The steps $j_q(\xi_{\ge a})$ are nonincreasing in $a$, constant where $\xi_{\ge a}$ is constant, equal to $j_q(W^\flat)=W^{[q]}$ and $j_q(0^\flat)=0$ where $\xi_{\ge a}=W^\flat$, $0^\flat$; so $\Xi_q(\xi)$ is a step-finite bounded filtration, with the law of $\xi$ by (1); it is a point, and $\|\Xi_q(\xi)\|=\|\xi\|$ by Lemma~\ref{rp:lem:metric}(5).

In Lemma~\ref{jt:lem:hoeff} the marginals of the two pairs agree, and $G_{\Xi_q(\xi),\Xi_q(\eta)}(a,b)-G_{\xi,\eta}(a,b)=\operatorname{val}_q(j_q(\xi_{\ge a})\cap j_q(\eta_{\ge b}))-\operatorname{val}(\xi_{\ge a}\wedge\eta_{\ge b})\ge0$ by (1); integrating gives the inequality of products, and the inequality of distances follows from the definition of $\langle\cdot,\cdot\rangle$.

(3) $S\mapsto S^{[q]}$ is a lattice homomorphism $\mathfrak L\to\mathfrak L_q$ with $\operatorname{val}_q(S^{[q]})=\lambda(S)$ (Lemma~\ref{c0:lem:lambda}(5)), so $D_q(w)$ is a point with the law of $w$ (Lemma~\ref{jt:lem:transfer}, Lemma~\ref{rp:lem:monotone}). For $\xi_{\ge b}=\mathfrak b^{[n]}$ and $S=w_{\ge a}$: $S^\flat\wedge\xi_{\ge b}=(\mathfrak c_S\wedge\mathfrak b)^{[n]}$ (Theorem~\ref{j2:thm:blat}(2)), so by (1) and Lemma~\ref{j3:lem:jet}(1)
\[
 \operatorname{val}\bigl(S^\flat\wedge\xi_{\ge b}\bigr)=\operatorname{val}_q\bigl(J_q(\mathfrak c_S\wedge\mathfrak b,t)\bigr)\le\operatorname{val}_q\bigl(S^{[q]}\cap J_q(\mathfrak b,t)\bigr);
\]
as $\operatorname{law}(w^\flat)=\operatorname{law}(w)=\operatorname{law}(D_q(w))$, Lemma~\ref{jt:lem:hoeff} gives the inequality as in (2). For step-finite $w,w'$ and $c\in\R$, with finite joins,
\[
 (Z_q(w)+D_q(w'))_{\ge c}=\bigvee_a\prod_{i<q}\bigl(w_{\ge a-i}\cap w'_{\ge c-a}\bigr)\subseteq\prod_{i<q}\bigvee_aw_{\ge a-i}\cap w'_{\ge c-a}=Z_q(w+w')_{\ge c}.
\]
By the uniqueness in Lemma~\ref{rp:lem:coupling} (Lemma~\ref{jt:lem:transfer}), $\nu_{Z_q(w),D_q(w')}$ is the mean of the images of $\nu_{w,w'}$ under $(u,v)\mapsto(u+i,v)$ $(i<q)$, as
\[
 \operatorname{val}_q(\prod_iw_{\ge a-i}\cap(w'_{\ge b})^{[q]})=\frac1q\sum_i\nu_{w,w'}([a-i,\infty)\times[b,\infty)).
\]
By Lemma~\ref{rp:lem:sum}(3) both sides have the law $\frac1q\sum_{i<q}$ of the images of $\nu_{w,w'}$ under $(u,v)\mapsto u+v+i$ (for $Z_q(w+w')$ see the proof of Lemma~\ref{j3:lem:prod}); so the steps have equal lengths and coincide.

(4) Let $z$ be $R$-bounded, $\xi$ $R'$-bounded, $y=p^n\cdot z$ and $Q_q(U)=\langle Z_q(y),\mathbf 1_U\rangle-\langle Z_q(0),\mathbf 1_U\rangle$ for $U\in\mathfrak L_q$. For $x=\mathfrak b^{[n]}\in\mathfrak A_n$, Lemma~\ref{j3:lem:prod}(2) and Proposition~\ref{j3:prop:Jsys}(3) give $Q_q(j_q(x))=\Phi_q(y)/q\to J^{\mathfrak b}_t(y)=p^nJ_s(z,x)$ $(q\to\infty)$, the functionals formed with $(\mathfrak b,t)$; in particular $Q_q(W^{[q]})\to p^nJ_s(z,W^\flat)$.

By Lemma~\ref{j4:lem:layer} in $\mathcal P(\mathfrak L_q)$ for $Y=Z_q(y)$ and $Y=Z_q(0)$, $\Xi=\Xi_q(\xi)$, and as $\mathbf 1_0=0$,
\[
 \langle Z_q(y),\Xi_q(\xi)\rangle-\langle Z_q(0),\Xi_q(\xi)\rangle=\int_0^{R'}Q_q(j_q(\xi_{\ge a}))\,da+\int_{-R'}^0\bigl(Q_q(j_q(\xi_{\ge a}))-Q_q(W^{[q]})\bigr)\,da .
\]
The integrands take finitely many values on finitely many intervals; let $q\to\infty$ and use $J_s(z,0^\flat)=0$ (Proposition~\ref{j4:prop:lat}(4)) and Definition~\ref{j4:def:Jpt}(1).
\end{proof}

\begin{lemma}[Density]\label{j4:lem:dense}
For $\xi,\eta\in\mathfrak B$ and $\varepsilon>0$ there are $n\in\N$ and points $\xi',\eta'$ of level $n$ with $\operatorname{dist}(\xi,\xi')\le\varepsilon$ and $\operatorname{dist}(\eta,\eta')\le\varepsilon$.
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{rp:lem:densecomplete}(1) (Lemma~\ref{jt:lem:transfer}) there is a step-finite bounded $w$ with $\operatorname{dist}(\xi,w)\le\varepsilon/2$. Let $W^\flat=X_0\supsetneq X_1\supsetneq\dots\supsetneq X_m\supsetneq0^\flat$ be its steps, $w_{\ge a}=X_i$ for $\beta_{i-1}<a\le\beta_i$ and $w_{\ge a}=0^\flat$ for $a>\beta_m$, and $\kappa>0$.

By Lemma~\ref{j4:lem:dA}(3) and $\mathfrak A_f\subseteq\mathfrak A_n$ $(f\le n)$ there are $n$ and $c_i\in\mathfrak A_n$ with $\mathrm d_{\mathfrak A}(c_i,X_i)\le\kappa$ $(1\le i\le m)$. Put $Y_0=W^\flat$ and $Y_i=c_1\wedge\dots\wedge c_i\in\mathfrak A_n$; as $X_i=X_1\wedge\dots\wedge X_i$, Lemma~\ref{j4:lem:dA}(2) gives $\mathrm d_{\mathfrak A}(Y_i,X_i)\le i\kappa$.

Let $w'$ have the steps $Y_i$ on $(\beta_{i-1},\beta_i]$ and $0^\flat$ on $(\beta_m,\infty)$; it is a point of level $n$. If $m=0$, then $w'=w$; let $m\ge1$. By Lemma~\ref{rp:lem:sum}(2) (Lemma~\ref{jt:lem:transfer}), $\nu=\nu_{w,w'}$ is carried by $\{\beta_0,\dots,\beta_m\}^2$; if $u\ne v$ there, $[u\ge\beta_i]\ne[v\ge\beta_i]$ for some $i\ge1$, so by Lemma~\ref{rp:lem:metric}(1)
\[
 \frac{\operatorname{dist}(w,w')^2}{(\beta_m-\beta_0)^2}\le\sum_{i=1}^m\nu\bigl(\{[u\ge\beta_i]\ne[v\ge\beta_i]\}\bigr)=\sum_{i=1}^m\mathrm d_{\mathfrak A}(X_i,Y_i)\le m^2\kappa .
\]
Choose $\kappa$ with this bound $\le\varepsilon^2/4$. Do the same for $\eta$, and pass to the larger $n$ ($\mathfrak A_n\subseteq\mathfrak A_{n+1}$).
\end{proof}

\begin{theorem}[Jet functionals of points]\label{j4:thm:J}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ and $J$ as in Definition~\ref{j4:def:Jpt}. Let $\xi,\eta\in\mathfrak B$, $y,z,z'\in\mathcal P(\mathcal M)$, $\vartheta\ge0$ and $s\in\mathbb P^1(K)$.
\begin{enumerate}
\item If $z$ is $R$-bounded, the integrals in Definition~\ref{j4:def:Jpt}(1) converge absolutely and $|J_s(z,\xi)-J_s(z,\eta)|\le R\operatorname{dist}(\xi,\eta)$. The limit in Definition~\ref{j4:def:Jpt}(2) exists, equals $J_s(z,\xi)$ of (1) if $z$ is bounded, and equals $\lim_kJ_s(z_k,\xi)$ for every sequence of bounded points $z_k\to z$.
\item (JS4) $J_s(y,\vartheta\cdot\xi)=\vartheta J_s(y,\xi)$ and $J_s(y,z^\flat)=\langle y,z\rangle$; moreover $J_s(0,\xi)=J_s(z,0)=0$.
\item (JS5) $J_s(z\boxplus z',\xi)\ge J_s(z,\xi)+\langle z'^\flat,\xi\rangle$ and $J_s(z,\xi)-J_s(z',\xi)\le\operatorname{dist}(z,z')\|\xi\|$.
\item (JT1) $J_s(z,\xi)\le\langle z,\xi(s)\rangle$.
\item (JT2) $J_s(z,\xi)-J_s(z,\eta)\le\|z\|\operatorname{dist}(\xi,\eta)$ and $\bigl(J_s(z,\xi)-J_s(z',\xi)\bigr)-\bigl(J_s(z,\eta)-J_s(z',\eta)\bigr)\le\operatorname{dist}(z,z')\operatorname{dist}(\xi,\eta)$.
\item (JT5)--(JT7) For $\gamma\in\mathrm{GL}_2(K)$ and a morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length, with the maps of Proposition~\ref{j2:prop:ops}, $J_s(z,\xi\cdot\gamma)=J_{\gamma\cdot s}(z,\xi)$, $J_s(p\cdot z,\xi^{\operatorname{Fr}})=p\,J_{\operatorname{Fr}(s)}(z,\xi)$ and $J_s(\varphi_*z,\varphi_\natural\xi)=J_s(z,\xi)$, where $(\varphi_*y)_{\ge a}=\varphi(y_{\ge a})$ and $J$ on the left of the last identity is that of $\mathcal M'$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: bounded $z$.} Let $z$ be $R$-bounded, $\mu=\operatorname{law}(\xi)$, $v(a)=\operatorname{val}(\xi_{\ge a})=\mu([a,\infty))$ and $g(a)=J_s(z,\xi_{\ge a})$. For $a<a'$, $\xi_{\ge a'}\le\xi_{\ge a}$, so $|g(a)-g(a')|\le R(v(a)-v(a'))$ by Proposition~\ref{j4:prop:lat}(3) and Lemma~\ref{j4:lem:dA}(2); hence $g$ is continuous off the countable set of discontinuities of $v$, and Borel measurable.

By Proposition~\ref{j4:prop:lat}(3), $|g(a)|\le Rv(a)$ and $|g(a)-g_W|\le R(1-v(a))$ with $g_W=J_s(z,W^\flat)$; as $\int_0^\infty v+\int_{-\infty}^0(1-v)=\int|u|\,d\mu<\infty$, the integrals converge absolutely. Subtracting the two instances of Definition~\ref{j4:def:Jpt}(1), the terms $J_s(z,W^\flat)$ cancel, and Proposition~\ref{j4:prop:lat}(3), then Lemma~\ref{rp:lem:metric}(4) in $\mathfrak B$ (Lemma~\ref{jt:lem:transfer}), give
\[
 |J_s(z,\xi)-J_s(z,\eta)|\le\int_\R\bigl|J_s(z,\xi_{\ge a})-J_s(z,\eta_{\ge a})\bigr|\,da\le R\int_\R\mathrm d_{\mathfrak A}(\xi_{\ge a},\eta_{\ge a})\,da\le R\operatorname{dist}(\xi,\eta).
\]

For $\vartheta>0$, $(\vartheta\cdot\xi)_{\ge a}=\xi_{\ge a/\vartheta}$; substitute $a=\vartheta a'$. The steps of $0\in\mathfrak B$ are $W^\flat$ $(a\le0)$ and $0^\flat$ $(a>0)$, so $J_s(z,0)=0$ by Proposition~\ref{j4:prop:lat}(4); this is the case $\vartheta=0$. The origin of $\mathcal P(\mathcal M)$ is $1$-bounded and $J_s(0,x)=0$ for $x\in\mathfrak A$, so $J_s(0,\xi)=0$.

By Proposition~\ref{j4:prop:lat}(4), $J_s(z,(y_{\ge a})^\flat)=\langle z,\mathbf 1_{y_{\ge a}}\rangle$, $J_s(z,W^\flat)=\langle z,\mathbf 1_W\rangle$ and $J_s(z,\xi_{\ge a})\le\langle z,\mathbf 1_{\xi_{\ge a}(s)}\rangle$; since $(y^\flat)_{\ge a}=(y_{\ge a})^\flat$ and $\xi(s)_{\ge a}=\xi_{\ge a}(s)$, Lemma~\ref{j4:lem:layer} in $\mathcal P(\mathcal M)$ for $(Y,\Xi)=(z,y)$ and $(z,\xi(s))$ gives $J_s(z,y^\flat)=\langle z,y\rangle$ and $J_s(z,\xi)\le\langle z,\xi(s)\rangle$.

For (JT5)--(JT7): $(\xi\cdot\gamma)_{\ge a}=\xi_{\ge a}\cdot\gamma$, $(\xi^{\operatorname{Fr}})_{\ge a}=(\xi_{\ge a})^{\operatorname{Fr}}$, $(\varphi_\natural\xi)_{\ge a}=\varphi_\natural(\xi_{\ge a})$; $W^\flat\cdot\gamma=(W^\flat)^{\operatorname{Fr}}=W^\flat$ and $\varphi_\natural W^\flat=W'^\flat$ (as $\lambda'(\varphi W)=1$); $p\cdot z$ is $pR$-bounded and $\varphi_*z$ is $R$-bounded. Integrate the identities of Proposition~\ref{j4:prop:lat}(5).

\emph{Step 2: (JT2) and (JS5) for bounded $z,z'$.} Let $z,z'$ be bounded and $\xi,\eta$ of level $n$. Put
\[
 w=p^n\cdot z,\qquad w'=p^n\cdot z',\qquad X=\Xi_q(\xi),\qquad Y=\Xi_q(\eta).
\]
By Lemma~\ref{j4:lem:jetpt}(4) and Lemma~\ref{j3:lem:quad} in $\mathcal P(\mathfrak L_q)$, then Lemma~\ref{j3:lem:prod}(1), Lemma~\ref{j4:lem:jetpt}(2) and ($\Phi$1) of Proposition~\ref{rp:prop:points}(2) (Lemma~\ref{jt:lem:transfer}),
\begin{align*}
 J_s(z,\xi)-J_s(z,\eta)&=p^{-n}\lim_q\bigl(\langle Z_q(w),X\rangle-\langle Z_q(0),X\rangle\\
 &\qquad-\langle Z_q(w),Y\rangle+\langle Z_q(0),Y\rangle\bigr)\\
 &\le p^{-n}\|w\|\operatorname{dist}(\xi,\eta)=\|z\|\operatorname{dist}(\xi,\eta),\\
 J_s(z,\xi)-J_s(z',\xi)-J_s(z,\eta)+J_s(z',\eta)&\le p^{-n}\limsup_q\operatorname{dist}(Z_q(w),Z_q(w'))\\
 &\qquad\cdot\operatorname{dist}(X,Y)\le\operatorname{dist}(z,z')\operatorname{dist}(\xi,\eta).
\end{align*}
By Step 1 both sides are continuous in $(\xi,\eta)$, so Lemma~\ref{j4:lem:dense} gives (JT2) for all $\xi,\eta\in\mathfrak B$. The origin $0\in\mathfrak B$ is of every level, and $J_s(\cdot,0)=0$; so $\eta=0$ gives
\[
 J_s(z,\xi)-J_s(z',\xi)\le\operatorname{dist}(z,z')\|\xi\|.
\]

Let now $z,z'$ be step-finite and $R$-bounded, and $\xi$ of level $n$. Then $z\boxplus z'=z+z'$ (Proposition~\ref{rp:prop:points}(1)) is step-finite and $2R$-bounded: $(z+z')_{\ge c}\supseteq z_{\ge-R}\cap z'_{\ge c+R}=W$ for $c\le-2R$, and $z_{\ge a}\cap z'_{\ge c-a}=0$ for all $a$ if $c>2R$. Moreover $p^n\cdot(z+z')=w+w'$ from the steps.

By Lemma~\ref{j4:lem:jetpt}(3),
\[
 Z_q(w+w')=Z_q(w)+D_q(w')=Z_q(w)\boxplus D_q(w'),
\]
so by Lemma~\ref{rp:lem:inner}(3) in $\mathcal P(\mathfrak L_q)$ and Lemma~\ref{j4:lem:jetpt}(3),
\[
 \langle Z_q(w+w'),X\rangle\ge\langle Z_q(w),X\rangle+\langle D_q(w'),X\rangle\ge\langle Z_q(w),X\rangle+\langle w'^\flat,\xi\rangle .
\]
By Lemma~\ref{j4:lem:jetpt}(4) and $w'^\flat=p^n\cdot z'^\flat$ (Proposition~\ref{jt:prop:metric}(5)), $J_s(z\boxplus z',\xi)\ge J_s(z,\xi)+p^{-n}\langle w'^\flat,\xi\rangle=J_s(z,\xi)+\langle z'^\flat,\xi\rangle$.

\emph{Step 3: general $z$.} By the proof of Proposition~\ref{j3:prop:Jsys}(3), $z^{(R)}_{\ge a}=z_{\ge h(a)}$ with $h(a)=-\infty$, $a$, $\infty$ for $a\le-R$, $-R<a\le R$, $a>R$; as in the proof of Lemma~\ref{rp:lem:densecomplete}(1), $\nu_{z,z^{(R)}}$ is the image of $\operatorname{law}(z)$ under $u\mapsto(u,\max(-R,\min(R,u)))$, so
\[
 \operatorname{dist}(z,z^{(R)})^2\le\int_{|u|\ge R}u^2\,d\operatorname{law}(z)\to0.
\]

For bounded $z_k\to z$, Step 2 gives $|J_s(z_k,\xi)-J_s(z_l,\xi)|\le\operatorname{dist}(z_k,z_l)\|\xi\|$; so $(J_s(z_k,\xi))_k$ converges, and the limits for two such sequences agree (interlace them). This proves (1), as $z^{(R)}=z$ for large $R$ if $z$ is bounded.

The inequalities of Step 2 and the assertions of Step 1 pass to the limit along $z^{(R)}$: $\langle\cdot,\cdot\rangle$ and $\|\cdot\|$ are continuous; $(p\cdot z)^{(pR)}=p\cdot z^{(R)}$ and $\varphi_*(z^{(R)})=(\varphi_*z)^{(R)}$, as $\varphi(W)=W'$ and $\varphi(0)=0$. This gives (2), (4), (5), (6) and the second inequality of (3).

For the first inequality of (3), by Step 2, (5) and the second inequality of (3),
\[
 |J_s(u,\zeta)-J_s(u',\zeta')|\le\operatorname{dist}(u,u')\|\zeta\|+\|u'\|\operatorname{dist}(\zeta,\zeta')\qquad(u,u'\in\mathcal P(\mathcal M),\ \zeta,\zeta'\in\mathfrak B),
\]
so $J_s$ is jointly continuous. Choose step-finite bounded $z_k\to z$, $z'_k\to z'$ (proof of Lemma~\ref{rp:lem:densecomplete}(1)) and points $\xi_k\to\xi$ of level $n_k$ (Lemma~\ref{j4:lem:dense}). By Step 2, $J_s(z_k\boxplus z'_k,\xi_k)\ge J_s(z_k,\xi_k)+\langle z_k'^\flat,\xi_k\rangle$; as $z_k\boxplus z'_k\to z\boxplus z'$ by ($\Phi$2) of Proposition~\ref{rp:prop:points}(2) (Lemma~\ref{jt:lem:transfer}) and $z\mapsto z^\flat$ is an isometry (Proposition~\ref{jt:prop:metric}(5)), let $k\to\infty$.
\end{proof}


\subsection{Superadditivity of the energy}\label{j4:sss:js6}
We prove (JS6) for the jet functionals of Definition~\ref{j4:def:Jpt} and the degree of Definition~\ref{j2:def:deg} (Proposition~\ref{j4:prop:JS6}). For bounded points $z_v$ at finitely many nodes, the energy $\sum_vJ^{\mathfrak b}_v(z_v)-\deg(\mathfrak b)$ of a regular graded system is an integral of limits of $\lambda(\mathfrak b_e\cap D_e)-c_e\operatorname{val}(\mathfrak b)$ for subspaces $D_e$ not depending on $\mathfrak b$, hence supermodular (Lemma~\ref{j4:lem:multi}); by approximation the energy of elements of $\mathfrak A$ of finite degree is supermodular (Lemmas~\ref{j4:lem:degsub} and~\ref{j4:lem:super}); a supermodular function integrates to a superadditive function of step-finite points (Lemma~\ref{j4:lem:choquet}); and points of finite degree are approximated by step-finite points without increase of the degree (Lemma~\ref{j4:lem:approxH}). Notation is that of \S\S\ref{j4:sss:lat} and~\ref{j4:sss:pt}; $N\subseteq\mathbb P^1(K)$ is finite and $r=|N|$.

Let $\mathfrak A^{\mathrm f}=\{x\in\mathfrak A:\deg(x)<\infty\}$.

\begin{lemma}[Energy formulas]\label{j4:lem:energy}
Let $N\subseteq\mathbb P^1(K)$ be finite, $r=|N|$.
\begin{enumerate}
\item Let $R\ge1$, $w=(w_v)_{v\in N}$ with $R$-bounded $w_v\in\mathcal P(\mathcal M)$, and for a regular graded system $\mathfrak b$ put $S_w(\mathfrak b)=\sum_{v\in N}J^{\mathfrak b}_v(w_v)-\deg(\mathfrak b)$. Let $q=2R$, $(\ell_v,m_v)$ charts at $v\in N$ with expansions $\tau^v$, and for $a\in(R-1,R]$, $e\ge1$
\[
\begin{gathered} X_v(a)=\prod_{i<q}(w_v)_{\ge a-i},\\  T_e:P_{e-1}\to\bigl(W^{[q]}\bigr)^N,\ f\mapsto(\tau^v_{<q}(f))_v,\qquad D_e(a)=T_e^{-1}\Bigl(\prod_{v\in N}X_v(a)\Bigr),\end{gathered}
\]
and $g_e(\mathfrak b,a)=\lambda(\mathfrak b_e\cap D_e(a))-(e-rR)\operatorname{val}(\mathfrak b)$. Then $D_e(a)\in\mathcal D(\{0,\dots,e-1\})$, and for every regular $\mathfrak b$ the limit $\lim_{e\to\infty}g_e(\mathfrak b,a)$ exists $(R-1<a\le R)$ and
\begin{equation}\label{j4:eq:Sint}
 S_w(\mathfrak b)=\int_{R-1}^R\Bigl(\sum_vF^v_q(w_v,a)-rR\operatorname{val}(\mathfrak b)\Bigr)da-\deg(\mathfrak b)=\int_{R-1}^R\lim_{e\to\infty}g_e(\mathfrak b,a)\,da .
\end{equation}
\item Let $z=(z_v)_{v\in N}$ with bounded $z_v\in\mathcal P(\mathcal M)$, $E(x)=\sum_{v\in N}J_v(z_v,x)-\deg(x)$ for $x\in\mathfrak A^{\mathrm f}$, and $E_f(\mathfrak b)=\sum_vJ_v(z_v,\mathfrak b^{[f]})-p^{-f}\deg(\mathfrak b)$ for $f\in\N$ and regular $\mathfrak b$.

Then the nodes $\operatorname{Fr}^{-f}(v)$ $(v\in N)$ are distinct, the points $w_{\operatorname{Fr}^{-f}(v)}=p^f\cdot z_v$ are bounded, and $E_f(\mathfrak b)=p^{-f}S_w(\mathfrak b)$ with $S_w$ of (1) for these nodes and points.
\item Let $z$, $E$ be as in (2) and $\xi\in\mathfrak B$ step-finite and bounded with steps in $\mathfrak A^{\mathrm f}$. Then $H(\xi)<\infty$ and
\[
 E_N(z;\xi)=\int_\R\bigl(E(\xi_{\ge a})-[a\le0]E(W^\flat)\bigr)\,da,
\]
with $E_N$ as in (JS6) of Definition~\ref{cv:def:jet}; the integrand vanishes outside a bounded interval.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (C1), $D_e(a)\in\mathcal D(\{0,\dots,e-1\})$, as $T_e$ is given by a matrix over $K$. Let $\mathfrak b$ be regular, $\Delta_e=e\operatorname{val}(\mathfrak b)-\lambda(\mathfrak b_e)$, so $\Delta_e\uparrow\deg(\mathfrak b)$ (Lemma~\ref{j2:lem:sys}(3)). Let $e\ge rq$.

By \eqref{j3:eq:tau}, $\tau^v_{<q}(f)=0$ for all $v$ if and only if $f\in hP_{e-1-rq}$ with $h=\prod_v\ell_v^q$ (the $\ell_v$ are pairwise non-proportional); so by Lemma~\ref{j2:lem:sys}(1), $\mathfrak b_e\cap T_e^{-1}(0)=h\,\mathfrak b_{e-rq}$, of length $\lambda(\mathfrak b_{e-rq})$. By Lemma~\ref{rp:lem:linalg}(1),
\[
 \lambda\bigl(\mathfrak b_e\cap D_e(a)\bigr)=\lambda(\mathfrak b_{e-rq})+\lambda\Bigl(U_e\cap\prod_vX_v(a)\Bigr),\qquad U_e=T_e(\mathfrak b_e)\subseteq V_e=\prod_v\tau^v_{<q}(\mathfrak b_e).
\]
By the proof of Lemma~\ref{j3:lem:jet}(2), $\lambda(V_e)=r(\lambda(\mathfrak b_e)-\lambda(\mathfrak b_{e-q}))=r(q\operatorname{val}(\mathfrak b)-\Delta_e+\Delta_{e-q})$, while $\lambda(U_e)=\lambda(\mathfrak b_e)-\lambda(\mathfrak b_{e-rq})=rq\operatorname{val}(\mathfrak b)-\Delta_e+\Delta_{e-rq}$; so $\lambda(V_e)-\lambda(U_e)\to0$.

For $X=\prod_vX_v(a)$, as $U_e\subseteq V_e$, Lemma~\ref{c0:lem:lambda}(2) gives $0\le\lambda(V_e\cap X)-\lambda(U_e\cap X)=\operatorname{rel}(V_e\cap X,U_e)=\lambda(V_e\cap X+U_e)-\lambda(U_e)\le\lambda(V_e)-\lambda(U_e)$, and
\[
 \lambda(V_e\cap X)=\sum_v\lambda(\tau^v_{<q}(\mathfrak b_e)\cap X_v(a))\to\sum_vF^v_q(w_v,a),
\]
where $F^v_q$ is formed with $(\mathfrak b,v)$ (the remark after \eqref{j3:eq:tau}). Hence
\[
 \lim_{e\to\infty}\bigl(\lambda(\mathfrak b_e\cap D_e(a))-\lambda(\mathfrak b_{e-rq})\bigr)=\sum_{v\in N}F^v_q(w_v,a)\qquad(R-1<a\le R),
\]
with
\[
 0\le\lambda(\mathfrak b_e\cap D_e(a))-\lambda(\mathfrak b_{e-rq})\le\lambda(U_e)\le rq.
\]
By Proposition~\ref{j3:prop:Jsys}(3), (2), bounded convergence and $\lambda(\mathfrak b_{e-rq})=(e-rq)\operatorname{val}(\mathfrak b)-\Delta_{e-rq}$,
we obtain \eqref{j4:eq:Sint}.

(2) $\operatorname{Fr}$ is a bijection of $\mathbb P^1(K)$, so the nodes are distinct; $(p^f\cdot z_v)_{\ge a}=(z_v)_{\ge p^{-f}a}$, so $p^f\cdot z_v$ is bounded. By Proposition~\ref{j4:prop:lat}(2), $J_v(z_v,\mathfrak b^{[f]})=p^{-f}J^{\mathfrak b}_{\operatorname{Fr}^{-f}(v)}(p^f\cdot z_v)$; summing over $v$ and subtracting $p^{-f}\deg(\mathfrak b)$ gives $E_f(\mathfrak b)=p^{-f}S_w(\mathfrak b)$.

(3) Let $k$ be such that $\xi_{\ge a}=W^\flat$ for $a\le-k$ and $\xi_{\ge a}=0^\flat$ for $a>k$. As $\xi$ has finitely many steps, all in $\mathfrak A^{\mathrm f}$, and $\deg(W^\flat)=\deg(0^\flat)=0$ (Proposition~\ref{j2:prop:H}(2)), $H(\xi)=\int_{-k}^k\deg(\xi_{\ge a})\,da<\infty$ (Definition~\ref{j2:def:deg}).

By Proposition~\ref{j4:prop:lat}(4), $E(0^\flat)=0$; so $E(\xi_{\ge a})-[a\le0]E(W^\flat)=0$ for $a\le-k$ and for $a>k$. By Definition~\ref{j4:def:Jpt}(1) and Definition~\ref{j2:def:deg}, all integrals below being over $[-k,k]$ of bounded functions,
\[
\begin{aligned}
 E_N(z;\xi)&=\sum_v\int_\R\bigl(J_v(z_v,\xi_{\ge a})-[a\le0]J_v(z_v,W^\flat)\bigr)da-\int_\R\bigl(\deg(\xi_{\ge a})-[a\le0]\deg(W^\flat)\bigr)da\\
 &=\int_\R\bigl(E(\xi_{\ge a})-[a\le0]E(W^\flat)\bigr)da.
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Several nodes]\label{j4:lem:multi}
Let $R\ge1$, $w=(w_v)_{v\in N}$ with $R$-bounded $w_v\in\mathcal P(\mathcal M)$, and $S_w$ as in Lemma~\ref{j4:lem:energy}(1). Then $S_w(\mathfrak a)+S_w(\mathfrak b)\le S_w(\mathfrak a\vee\mathfrak b)+S_w(\mathfrak a\wedge\mathfrak b)$ for regular $\mathfrak a,\mathfrak b$.
\end{lemma}

\begin{proof}
Let $D_e(a)$, $g_e$ be as in Lemma~\ref{j4:lem:energy}(1). Let $\mathfrak a,\mathfrak b$ be regular; $\mathfrak a\vee\mathfrak b$, $\mathfrak a\wedge\mathfrak b$ are regular and $\operatorname{val}(\mathfrak a\vee\mathfrak b)+\operatorname{val}(\mathfrak a\wedge\mathfrak b)=\operatorname{val}(\mathfrak a)+\operatorname{val}(\mathfrak b)$ (Proposition~\ref{j2:prop:drop}).

With $D=D_e(a)$, $(\mathfrak a_e\cap D)+(\mathfrak b_e\cap D)\subseteq(\mathfrak a\vee\mathfrak b)_e\cap D$ (Lemma~\ref{j2:lem:sat}(1)) and $(\mathfrak a_e\cap D)\cap(\mathfrak b_e\cap D)=(\mathfrak a\wedge\mathfrak b)_e\cap D$, so modularity gives
\[
 g_e(\mathfrak a,a)+g_e(\mathfrak b,a)\le g_e(\mathfrak a\vee\mathfrak b,a)+g_e(\mathfrak a\wedge\mathfrak b,a).
\]
Let $e\to\infty$ and integrate.
\end{proof}

\begin{lemma}[Degrees of meets and joins]\label{j4:lem:degsub}
Let $x,y\in\mathfrak A$.
\begin{enumerate}
\item For regular $\mathfrak b$ and $f\in\N$, $\deg(\mathfrak b^{[f]})\le p^{-f}\deg(\mathfrak b)$.
\item If $\deg(x)<\infty$ and $\varepsilon>0$, there are $f\in\N$ and a regular $\mathfrak b$ with $\mathrm d_{\mathfrak A}(x,\mathfrak b^{[f]})\le\varepsilon$ and $p^{-f}\deg(\mathfrak b)\le\deg(x)+\varepsilon$; $f$ may be replaced by any $f'\ge f$.
\item $\deg(x\vee y)+\deg(x\wedge y)\le\deg(x)+\deg(y)$; in particular $\mathfrak A^{\mathrm f}$ is a sublattice of $\mathfrak A$ containing $S^\flat$ $(S\in\mathfrak L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The pair $(f,\mathfrak b)$ is within every $\varepsilon$ of $\mathfrak b^{[f]}$, so $I_{\mathfrak b^{[f]}}(\varepsilon)\le p^{-f}\deg(\mathfrak b)$ (Definition~\ref{j2:def:deg}).

(2) As $I_x(\varepsilon/2)\le\deg(x)$, there is a pair $(f,\mathfrak b)$ with $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon/2$ for all $s$ and $p^{-f}\deg(\mathfrak b)\le\deg(x)+\varepsilon$; $\mathrm d_{\mathfrak A}(x,\mathfrak b^{[f]})\le\varepsilon$ by Lemma~\ref{j4:lem:dA}(1). By Lemma~\ref{j2:lem:pull}, $(f+1,\mathfrak b^\downarrow)$ has the same family and $p^{-f-1}\deg(\mathfrak b^\downarrow)=p^{-f}\deg(\mathfrak b)$.

(3) Let $\deg(x),\deg(y)<\infty$. By (2) there are $f_k$ and regular $\mathfrak a_k,\mathfrak b_k$ with $x_k=\mathfrak a_k^{[f_k]}\to x$, $y_k=\mathfrak b_k^{[f_k]}\to y$ in $\mathrm d_{\mathfrak A}$ and $p^{-f_k}\deg(\mathfrak a_k)\le\deg(x)+\frac1k$, $p^{-f_k}\deg(\mathfrak b_k)\le\deg(y)+\frac1k$.

By Lemma~\ref{j4:lem:dA}(2), $x_k\vee y_k\to x\vee y$ and $x_k\wedge y_k\to x\wedge y$; by Theorem~\ref{j2:thm:blat}(2), $x_k\vee y_k=(\mathfrak a_k\vee\mathfrak b_k)^{[f_k]}$ and $x_k\wedge y_k=(\mathfrak a_k\wedge\mathfrak b_k)^{[f_k]}$.

By Proposition~\ref{j2:prop:H}(1), (1) and Proposition~\ref{j2:prop:drop}(2) (with $T=\emptyset$),
\begin{align*}
 \deg(x\vee y)+\deg(x\wedge y)&\le\liminf_kp^{-f_k}\bigl(\deg(\mathfrak a_k\vee\mathfrak b_k)+\deg(\mathfrak a_k\wedge\mathfrak b_k)\bigr)\\
 &\le\liminf_kp^{-f_k}\bigl(\deg(\mathfrak a_k)+\deg(\mathfrak b_k)\bigr)\le\deg(x)+\deg(y).
\end{align*}
Finally $\deg(S^\flat)=0$ (Proposition~\ref{j2:prop:H}(2)).
\end{proof}

\begin{lemma}[Supermodularity]\label{j4:lem:super}
Let $z=(z_v)_{v\in N}$ with bounded $z_v\in\mathcal P(\mathcal M)$, and $E$ as in Lemma~\ref{j4:lem:energy}(2), with $J_v(z_v,x)$ of Proposition~\ref{j4:prop:lat}. Then $E(0^\flat)=0$ and $E(x)+E(y)\le E(x\vee y)+E(x\wedge y)$ for $x,y\in\mathfrak A^{\mathrm f}$.
\end{lemma}

\begin{proof}
$E(0^\flat)=0$ by Proposition~\ref{j4:prop:lat}(4) and Proposition~\ref{j2:prop:H}(2). For $f\in\N$ and regular $\mathfrak b$, $E_f(\mathfrak b)=p^{-f}S_w(\mathfrak b)$ with $E_f$, $S_w$ as in Lemma~\ref{j4:lem:energy}(2); so $E_f$ is supermodular by Lemma~\ref{j4:lem:multi}. Let $x,y\in\mathfrak A^{\mathrm f}$, and $f_k,\mathfrak a_k,\mathfrak b_k,x_k,y_k$ as in the proof of Lemma~\ref{j4:lem:degsub}(3).

The functions $J_v(z_v,\cdot)$ are continuous on $(\mathfrak A,\mathrm d_{\mathfrak A})$ (Proposition~\ref{j4:prop:lat}(2)), so $c_k=\sum_v\bigl(J_v(z_v,x_k\vee y_k)+J_v(z_v,x_k\wedge y_k)\bigr)$ converges to $\sum_v(J_v(z_v,x\vee y)+J_v(z_v,x\wedge y))$. With the first inequality in the proof of Lemma~\ref{j4:lem:degsub}(3),
\[
\begin{aligned}
 E(x\vee y)+E(x\wedge y)&\ge\limsup_k\bigl(E_{f_k}(\mathfrak a_k\vee\mathfrak b_k)+E_{f_k}(\mathfrak a_k\wedge\mathfrak b_k)\bigr)\\
 &\ge\limsup_k\bigl(E_{f_k}(\mathfrak a_k)+E_{f_k}(\mathfrak b_k)\bigr)\ge E(x)+E(y),
\end{aligned}
\]
the last step by the continuity of $J_v(z_v,\cdot)$ and $p^{-f_k}\deg(\mathfrak a_k)\le\deg(x)+\frac1k$, $p^{-f_k}\deg(\mathfrak b_k)\le\deg(y)+\frac1k$.
\end{proof}

\begin{lemma}[Integrals of supermodular functions]\label{j4:lem:choquet}
Let $\mathfrak C$ be a length lattice, $\mathfrak P\subseteq\mathfrak C$ a sublattice containing $0$ and $1$, and $E:\mathfrak P\to\R$ with $E(0)=0$ and $E(x)+E(y)\le E(x\vee y)+E(x\wedge y)$. For a step-finite point $x$ of $\mathfrak C$ with steps in $\mathfrak P$ put $I_E(x)=\int_\R\bigl(E(x_{\ge a})-[a\le0]E(1)\bigr)\,da$. If $x,y$ are such points, then $x+y$ is a step-finite point with steps in $\mathfrak P$ and $I_E(x)+I_E(y)\le I_E(x+y)$.
\end{lemma}

\begin{proof}
The integrand of $I_E(x)$ vanishes outside a bounded interval. Use the notation before Lemma~\ref{rp:lem:sum} (Lemma~\ref{jt:lem:transfer}): the grid $\Gamma$, $F(D)$ for upper sets $D\subseteq\Gamma$, and $f_1,f_2,f=f_1+f_2$. $F(D)\in\mathfrak P$, $F(\emptyset)=0$, $F(\Gamma)=1$, $F(D\cup D')=F(D)\vee F(D')$, and $F(D\cap D')=F(D)\wedge F(D')$ (Lemma~\ref{rp:lem:sum}(1)); so $\epsilon(D)=E(F(D))$ satisfies $\epsilon(\emptyset)=0$ and $\epsilon(D)+\epsilon(D')\le\epsilon(D\cup D')+\epsilon(D\cap D')$.

For nondecreasing $g:\Gamma\to\R$ put $C(g)=\int_\R(\epsilon(\{g\ge c\})-[c\le0]\epsilon(\Gamma))\,dc$. By \eqref{rp:eq:levels} and Lemma~\ref{rp:lem:sum}(3), $(x+y)_{\ge c}=F(\{f\ge c\})\in\mathfrak P$ and
\[
 I_E(x)=C(f_1),\qquad I_E(y)=C(f_2),\qquad I_E(x+y)=C(f_1+f_2).
\]
Let $\Gamma=\{p_1,\dots,p_M\}$ be listed so that every $S_k=\{p_1,\dots,p_k\}$ is an upper set, and put $\Sigma(g;p)=\sum_{k=1}^Mg(p_k)\bigl(\epsilon(S_k)-\epsilon(S_{k-1})\bigr)$. If $g(p_1)\ge\dots\ge g(p_M)$, then $S_k=\{g\ge g(p_k)\}$ whenever $g(p_k)>g(p_{k+1})$, and summation by parts, $\Sigma(g;p)=g(p_M)\epsilon(\Gamma)+\sum_{k<M}(g(p_k)-g(p_{k+1}))\epsilon(S_k)$, gives $\Sigma(g;p)=C(g)$; such a listing exists (order by decreasing $g$, and among equal values put larger elements of $\Gamma$ first).

If $g(p_k)<g(p_{k+1})$, then $p_k\not>p_{k+1}$, so $B=S_{k-1}\cup\{p_{k+1}\}$ is an upper set; exchanging $p_k,p_{k+1}$ changes $\Sigma$ by
\[
 -\bigl(g(p_{k+1})-g(p_k)\bigr)\bigl(\epsilon(S_{k+1})+\epsilon(S_{k-1})-\epsilon(S_k)-\epsilon(B)\bigr)\le0,
\]
as $S_k\cup B=S_{k+1}$ and $S_k\cap B=S_{k-1}$. Finitely many such exchanges sort the listing, so $\Sigma(g;p)\ge C(g)$ for every admissible listing. For a listing sorted for $f_1+f_2$,
\[
 C(f_1+f_2)=\Sigma(f_1+f_2;p)=\Sigma(f_1;p)+\Sigma(f_2;p)\ge C(f_1)+C(f_2).\qedhere
\]
\end{proof}

\begin{lemma}[Approximation with degrees]\label{j4:lem:approxH}
Let $\xi\in\mathfrak B$ with $H(\xi)<\infty$ and $\varepsilon>0$. There is a step-finite bounded $\xi'\in\mathfrak B$ with steps in $\mathfrak A^{\mathrm f}$, $\operatorname{dist}(\xi,\xi')\le\varepsilon$ and $H(\xi')\le H(\xi)$.
\end{lemma}

\begin{proof}
Let $\mu=\operatorname{law}(\xi)$, $k\ge1$, $\delta=1/k$, $g(a)=\deg(\xi_{\ge a})$ (Borel by Proposition~\ref{j2:prop:H}(1)), and for $\theta\in[0,\delta)$ let $h_\theta(a)=\theta+\delta\lceil(a-\theta)/\delta\rceil\in[a,a+\delta)$. Let $w^\theta$ have the steps $W^\flat$ $(a\le-k)$, $\xi_{\ge h_\theta(a)}$ $(-k<a\le k)$ and $0^\flat$ $(a>k)$.

With $\psi_\theta(u)=\max(-k,\min(k,\theta+\delta\lfloor(u-\theta)/\delta\rfloor))$ we have $\{\psi_\theta(u)\ge a\}=\{u\ge h_\theta(a)\}$ for $-k<a\le k$; so, as in the proof of Lemma~\ref{rp:lem:densecomplete}(1), $w^\theta$ is a step-finite bounded point, $\nu_{\xi,w^\theta}$ is the image of $\mu$ under $u\mapsto(u,\psi_\theta(u))$, and
\[
 \operatorname{dist}(\xi,w^\theta)^2\le\delta^2+4\int_{|u|\ge k}u^2\,d\mu,
\]
which is $\le\varepsilon^2$ for large $k$. As $\deg(W^\flat)=\deg(0^\flat)=0$, Tonelli's theorem and $\{h_\theta(a):0\le\theta<\delta\}=[a,a+\delta)$ (each value once) give
\[
 \int_0^\delta H(w^\theta)\,d\theta=\int_{-k}^k\int_0^\delta g(h_\theta(a))\,d\theta\,da=\int_{-k}^k\int_a^{a+\delta}g(b)\,db\,da\le\delta H(\xi).
\]
Choose $\theta$ with $H(w^\theta)\le H(\xi)$. Each step of $w^\theta$ is taken on an interval of positive length, so it has finite degree.
\end{proof}

\begin{proposition}[(JS6)]\label{j4:prop:JS6}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$, $J$ as in Definition~\ref{j4:def:Jpt} and $H$ as in Definition~\ref{j2:def:deg}. For $\xi,\eta\in\mathfrak B$ with $H(\xi),H(\eta)<\infty$, finite $N\subseteq\mathbb P^1(K)$ and $z=(z_v)_{v\in N}$ in $\mathcal P(\mathcal M)$: $H(\xi\boxplus\eta)<\infty$ and $E_N(z;\xi)+E_N(z;\eta)\le E_N(z;\xi\boxplus\eta)$, with $E_N$ as in (JS6) of Definition~\ref{cv:def:jet}.
\end{proposition}

\begin{proof}
\emph{Step-finite points, bounded $z$.} Let the $z_v$ be bounded, $E$ as in Lemma~\ref{j4:lem:super}, and $\xi,\eta$ step-finite with steps in $\mathfrak A^{\mathrm f}$. By Lemma~\ref{j4:lem:energy}(3), $E_N(z;\xi)=\int_\R(E(\xi_{\ge a})-[a\le0]E(W^\flat))\,da=I_E(\xi)$, and likewise for $\eta$.

By Proposition~\ref{rp:prop:points}(1) (Lemma~\ref{jt:lem:transfer}), $\xi\boxplus\eta=\xi+\eta$; by Lemmas~\ref{j4:lem:degsub}(3), \ref{j4:lem:super} and~\ref{j4:lem:choquet} for $\mathfrak P=\mathfrak A^{\mathrm f}$, $\xi+\eta$ is step-finite with steps in $\mathfrak A^{\mathrm f}$, so $H(\xi+\eta)<\infty$, $E_N(z;\xi+\eta)=I_E(\xi+\eta)$, and $E_N(z;\xi)+E_N(z;\eta)\le E_N(z;\xi\boxplus\eta)$.

\emph{General points, bounded $z$.} Let $\xi_k\to\xi$, $\eta_k\to\eta$ be as in Lemma~\ref{j4:lem:approxH}, with $H(\xi_k)\le H(\xi)$, $H(\eta_k)\le H(\eta)$. Put $\Sigma(\zeta)=\sum_{v\in N}J_v(z_v,\zeta)$; it is continuous on $\mathfrak B$ by (JT2) (Theorem~\ref{j4:thm:J}(5)), and $\xi_k\boxplus\eta_k\to\xi\boxplus\eta$ by ($\Phi$2) of Proposition~\ref{rp:prop:points}(2) (Lemma~\ref{jt:lem:transfer}). By Proposition~\ref{j2:prop:H}(4) and the first step,
\begin{align*}
 H(\xi\boxplus\eta)&\le\liminf_kH(\xi_k\boxplus\eta_k)\le\liminf_k\bigl(\Sigma(\xi_k\boxplus\eta_k)-\Sigma(\xi_k)-\Sigma(\eta_k)+H(\xi_k)+H(\eta_k)\bigr)\\
 &\le\Sigma(\xi\boxplus\eta)-\Sigma(\xi)-\Sigma(\eta)+H(\xi)+H(\eta),
\end{align*}
which is finite and is the assertion.

\emph{General $z$.} $H(\xi\boxplus\eta)<\infty$ by the previous step (with $z_v=0$). By Theorem~\ref{j4:thm:J}(1), $J_v(z_v^{(R)},\zeta)\to J_v(z_v,\zeta)$ as $R\to\infty$, for $\zeta\in\{\xi,\eta,\xi\boxplus\eta\}$; the inequality passes to the limit.
\end{proof}


\subsection{Interpolating elements}\label{j5:sss:interp}
We prove (JT4) for the jet functionals of Definition~\ref{j4:def:Jpt} and the degree of Definition~\ref{j2:def:deg} (Theorem~\ref{j5:thm:JT4}). For an interpolation datum $\mathfrak d$, the modules $B_n(\mathfrak d,d)$ of \S\ref{gm:sss:sat} form regular graded systems $\mathfrak b^d(\mathfrak d)$ whose fibres are the steps of the saturated finite interpolation $I^\sharp(\mathfrak d;t)$ (Lemma~\ref{j5:lem:sys}); they are the steps of a point $X(\mathfrak d)$ of $\mathfrak A(\mathcal M)$ with fibres $I^\sharp(\mathfrak d;t)$.

The energy of a regular graded system is a limit of lengths of its intersections with the modules $A_{e-1}(\mathfrak d)$ (Lemma~\ref{j5:lem:energy}(1)); the filtration of these intersections by the order of vanishing at a point $t\notin N$ bounds the energy by a product with $I^\sharp(\mathfrak d;t)$, with equality for the systems $\mathfrak b^d(\mathfrak d)$ (Lemma~\ref{j5:lem:energy}(2), (3)).

Integration over steps and approximation show that $X(\mathfrak d)$ interpolates the data of $\mathfrak d$ (Definition~\ref{j5:def:int}, Proposition~\ref{j5:prop:fin}); a Frobenius transport, a Lipschitz bound and a closure property of interpolating elements (Lemma~\ref{j5:lem:int}) pass to the limit defining $\mathcal I(N,u;t)$.

Notation is that of \S\S\ref{j4:sss:pt} and~\ref{j4:sss:js6}, of \S\ref{gm:sss:sat} for interpolation data $\mathfrak d=(N,z,r)$ with $N\subseteq\mathbb P^1(K)$ (the forms $l_v,m_v$ and coordinates $c^v_j$, the modules $A_n=A_n(\mathfrak d)$ and $B_n(d)=B_n(\mathfrak d,d)$, the form $\pi_N\in S_{2\rho}$, the spaces $F_d(\mathfrak d;t)$ and $\rho=|N|r$), and of Proposition~\ref{gm:prop:satproj}; $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$.

For finite $N\subseteq\mathbb P^1(K)$, $z=(z_v)_{v\in N}$ in $\mathcal P(\mathcal M)$, $\xi\in\mathfrak B$ with $H(\xi)<\infty$ and a regular graded system $\mathfrak b$ put
\[
 E_N(z;\xi)=\sum_{v\in N}J_v(z_v,\xi)-H(\xi),\qquad S_z(\mathfrak b)=\sum_{v\in N}J^{\mathfrak b}_v(z_v)-\deg(\mathfrak b),
\]
as in (JS6) and Lemma~\ref{j4:lem:multi}. For $x\in\mathfrak A$, $\mathbf 1_x\in\mathfrak B$ is the indicator point of \S\ref{j4:sss:pt}; by Definition~\ref{jt:def:fib}, $\mathbf 1_x(t)=\mathbf 1_{x(t)}$. We use three consequences of earlier results. For $\theta\ge0$, by Theorem~\ref{j4:thm:J}(2) and Proposition~\ref{j2:prop:H}(3),
\begin{equation}\label{j5:eq:hom}
 E_N(z;\theta\cdot\xi)=\theta\,E_N(z;\xi).
\end{equation}
For $y,y'\in\mathcal P(\mathcal M)$ and $\xi,\xi'\in\mathfrak B$, by Theorem~\ref{j4:thm:J}(3), (5) (each applied in both orders),
\begin{equation}\label{j5:eq:joint}
 |J_s(y,\xi)-J_s(y',\xi')|\le\operatorname{dist}(y,y')\|\xi\|+\|y'\|\operatorname{dist}(\xi,\xi') .
\end{equation}
For $x,y\in\mathfrak A$, the computation in the proof of Lemma~\ref{j3:lem:prod}(1), which uses only (LL1)--(LL3) (Lemma~\ref{jt:lem:transfer}), and Lemma~\ref{j4:lem:dA}(1) give $\operatorname{dist}(\mathbf 1_x,\mathbf 1_y)^2=\operatorname{val}(x)+\operatorname{val}(y)-2\operatorname{val}(x\wedge y)=\mathrm d_{\mathfrak A}(x,y)$; with Lemma~\ref{j3:lem:quad} (second inequality, both orders), for $\xi\in\mathfrak B$,
\begin{equation}\label{j5:eq:ind}
 |\langle\xi,\mathbf 1_x\rangle-\langle\xi,\mathbf 1_y\rangle|\le\|\xi\|\sqrt{\mathrm d_{\mathfrak A}(x,y)},\qquad |\langle\xi,\eta\rangle-\langle\xi,\eta'\rangle|\le\|\xi\|\operatorname{dist}(\eta,\eta')\quad(\eta,\eta'\in\mathfrak B).
\end{equation}

\begin{definition}\label{j5:def:int}
Let $N\subseteq\mathbb P^1(K)$ be finite and $z=(z_v)_{v\in N}$ in $\mathcal P(\mathcal M)$. An element $h\in\mathfrak B$ \emph{interpolates} $(N,z)$ if $H(h)<\infty$, $E_N(z;\zeta)\le\langle h,\zeta\rangle$ for every $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$, and $E_N(z;h)=\|h\|^2$.
\end{definition}

\begin{lemma}[Interpolating elements]\label{j5:lem:int}
Let $N\subseteq\mathbb P^1(K)$ be finite, and $z=(z_v)_{v\in N}$, $z'=(z'_v)_{v\in N}$, $z_k=(z_{k,v})_{v\in N}$ $(k\in\N)$ tuples in $\mathcal P(\mathcal M)$.
\begin{enumerate}
\item If $h$ interpolates $(N,z)$ and $h'$ interpolates $(N,z')$, then
\[
 \operatorname{dist}(h,h')\le\sum_{v\in N}\operatorname{dist}(z_v,z'_v).
\]
In particular at most one element interpolates $(N,z)$.
\item If $h_k$ interpolates $(N,z_k)$, $z_{k,v}\to z_v$ for every $v\in N$, and $h_k\to g$ in $\mathfrak B$, then $g$ interpolates $(N,z)$.
\item Let $N\subseteq\mathbb P^1(\F_p)$, $D\in\N$, and $\Phi$ the $D$-fold iterate of the map $\xi\mapsto\xi^{\operatorname{Fr}}$ of Proposition~\ref{j2:prop:ops}(4). If $h'$ interpolates $(N,(p^D\cdot z_v)_v)$, then $h=p^{-D}\cdot\Phi^{-1}(h')$ interpolates $(N,z)$, and $h(t)=p^{-D}\cdot h'(\operatorname{Fr}^{-D}(t))$ for $t\in\mathbb P^1(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $\delta=\operatorname{dist}(h,h')$. By Definition~\ref{j5:def:int}, $E_N(z;h')\le\langle h,h'\rangle$, $E_N(z';h)\le\langle h',h\rangle$, $E_N(z;h)=\|h\|^2$ and $E_N(z';h')=\|h'\|^2$. The degrees cancel, so by Lemmas~\ref{rp:lem:metric}(5) and~\ref{rp:lem:inner}(1) in $\mathfrak B$ (Lemma~\ref{jt:lem:transfer}) and (JT2) (Theorem~\ref{j4:thm:J}(5)),
\begin{align*}
 \delta^2=\|h\|^2+\|h'\|^2-2\langle h,h'\rangle&\le\sum_{v\in N}\Bigl(\bigl(J_v(z_v,h)-J_v(z'_v,h)\bigr)-\bigl(J_v(z_v,h')-J_v(z'_v,h')\bigr)\Bigr)\\
 &\le\delta\sum_{v\in N}\operatorname{dist}(z_v,z'_v).
\end{align*}
Hence $\delta\le\sum_v\operatorname{dist}(z_v,z'_v)$. For $z=z'$ this gives $h=h'$.

(2) Put $\Sigma(y;\xi)=\sum_{v\in N}J_v(y_v,\xi)$. By \eqref{j5:eq:joint}, $\Sigma(z_k;\xi_k)\to\Sigma(z;\xi)$ whenever $\xi_k\to\xi$ in $\mathfrak B$. Let $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$; by \eqref{j5:eq:ind},
\[
 E_N(z;\zeta)=\lim_kE_N(z_k;\zeta)\le\lim_k\langle h_k,\zeta\rangle=\langle g,\zeta\rangle .
\]
By Definition~\ref{j5:def:int}, $H(h_k)=\Sigma(z_k;h_k)-\|h_k\|^2\to\Sigma(z;g)-\|g\|^2$, so $H(g)\le\Sigma(z;g)-\|g\|^2<\infty$ by Proposition~\ref{j2:prop:H}(4), i.e.\ $E_N(z;g)\ge\|g\|^2$; the inequality just proved for $\zeta=g$ gives $E_N(z;g)\le\|g\|^2$.

(3) By Proposition~\ref{j2:prop:ops}(2), (4), $\Phi$ is a bijection of $\mathfrak B$ (its inverse is induced by the inverse lattice automorphism), it preserves $\langle\cdot,\cdot\rangle$, $(\Phi\xi)(t)=\xi(\operatorname{Fr}^D(t))$, and $\Phi(\theta\cdot\xi)=\theta\cdot\Phi(\xi)$ ($\theta\ge0$), as $(\theta\cdot\xi)_{\ge a}=\xi_{\ge a/\theta}$ for $\theta>0$ and $\Phi(0)=0$.

By (JT6) (Theorem~\ref{j4:thm:J}(6)) and Proposition~\ref{j2:prop:H}(3), applied $D$ times, $J_s(p^D\cdot y,\Phi\xi)=p^DJ_{\operatorname{Fr}^D(s)}(y,\xi)$ and $H(\Phi\xi)=p^DH(\xi)$. As $\operatorname{Fr}$ fixes $\mathbb P^1(\F_p)\supseteq N$, $E_N(p^D\cdot z;\Phi\xi)=p^DE_N(z;\xi)$ if $H(\xi)<\infty$. Now $h'=p^D\cdot\Phi(h)$ and $H(h)=p^{-2D}H(h')<\infty$.

For $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$ put $\zeta'=p^D\cdot\Phi(\zeta)$; then $H(\zeta')<\infty$, and by \eqref{j5:eq:hom} and Lemma~\ref{rp:lem:inner}(1),
\[
 p^{2D}E_N(z;\zeta)=E_N(p^D\cdot z;\zeta')\le\langle h',\zeta'\rangle=p^{2D}\langle\Phi h,\Phi\zeta\rangle=p^{2D}\langle h,\zeta\rangle .
\]
For $\zeta=h$, $\zeta'=h'$ and $E_N(p^D\cdot z;h')=\|h'\|^2=p^{2D}\|h\|^2$ give $E_N(z;h)=\|h\|^2$. The fibres follow from Proposition~\ref{jt:prop:metric}(1).
\end{proof}

\begin{lemma}[Systems of the saturated interpolation]\label{j5:lem:sys}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$. For $d\in\Z$ let $\mathfrak b^d=\mathfrak b^d(\mathfrak d)$ be the family with $\mathfrak b^d_0=0$ and $\mathfrak b^d_e=B_{e-1}(\mathfrak d,d)$ $(e\ge1)$. Let $t\in\mathbb P^1(K)\smallsetminus N$ and $v_d=\lambda(F_d(\mathfrak d;t))$.
\begin{enumerate}
\item $\mathfrak b^d$ is a graded system, $\mathfrak b^d(s)=F_d(\mathfrak d;s)$ for $s\in\mathbb P^1(K)$, $\operatorname{val}(\mathfrak b^d)=v_d$, and $\mathfrak b^d\le\mathfrak b^{d+1}$; $\mathfrak b^d_e=0$ for $d<0$, and $\mathfrak b^d=\mathfrak c_W$ for $d\ge2\rho$.
\item $F_d(\mathfrak d;t)=\operatorname{ev}_tA_d$ for $d\in\Z$, and $F_d(\mathfrak d;t)=W$ for $d\ge2\rho$.
\item Let $0\le d\le2\rho$ and $n\ge0$. If $n\le d$, then $A_n\subseteq B_n(d)$; if $n\ge d$ and $h\in S_{n-d}$, then $hA_d\subseteq B_n(d)\cap A_n$.
\item $\deg(\mathfrak b^d)\le d\,v_d\le2\rho$ for $0\le d\le2\rho$, and $\deg(\mathfrak b^d)=0$ otherwise; so every $\mathfrak b^d$ is regular.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (C1) of Definition~\ref{c0:def:lencat}, $B_{e-1}(d)\in\mathcal D(\{0,\dots,e-1\})$ (paragraph before Definition~\ref{gm:def:model}). Let $0\ne\ell\in S_1$. For $e\ge1$, Lemma~\ref{gm:lem:satur}(2) gives $B_e(d)\cap\ell P_{e-1}=\ell B_{e-1}(d)$, so $\ell^{-1}\mathfrak b^d_{e+1}=\mathfrak b^d_e$, as the multiplication by $\ell$ is injective (Lemma~\ref{rp:lem:linalg}(2)); for $e=0$, $\ell^{-1}\mathfrak b^d_1\subseteq P_{-1}=0$.

So (GS) holds. By definition $\mathfrak b^d(s)=\bigvee_n\operatorname{ev}_sB_n(d)=F_d(\mathfrak d;s)$, and $\operatorname{val}(\mathfrak b^d)=\lambda(\mathfrak b^d(t))=v_d$ by Lemma~\ref{j2:lem:sys}(2). For $e\ge1$, by \S\ref{gm:sss:sat} and \eqref{gm:eq:piN},
\[
\begin{aligned}
 &\mathfrak b^d_e=B_{e-1}(d)\subseteq B_{e-1}(d+1)=\mathfrak b^{d+1}_e,\qquad \mathfrak b^d_e=B_{e-1}(d)=0\ \ (d<0),\\
 &\mathfrak b^d_e=B_{e-1}(d)=P_{e-1}=W^{(e-1)}\ \ (d\ge2\rho),
\end{aligned}
\]
and $\mathfrak b^d_0=0=W^{(-1)}$; so $\mathfrak b^d\le\mathfrak b^{d+1}$, $\mathfrak b^d_e=0$ for $d<0$, and $\mathfrak b^d=\mathfrak c_W$ for $d\ge2\rho$.

(2) By \eqref{gm:eq:satoff}, $F_{\rho-\lceil a\rceil}(\mathfrak d;t)=I^\sharp(\mathfrak d;t)_{\ge a}=I(\mathfrak d;t)_{\ge a}=\operatorname{ev}_tA_{\rho-\lceil a\rceil}$ for $a\in\R$. For $d\ge2\rho$, $F_d(\mathfrak d;t)=\mathfrak c_W(t)=W$ by (1) and Lemma~\ref{j2:lem:sys}(5).

(3) As $d\le2\rho$, $d_0=\min(d,2\rho)=d$ in the definition of $B_n(d)$ (\S\ref{gm:sss:model}). Let $n\le d$ and $f\in A_n$. As $\pi_N$ is a product of $2\rho$ linear forms, $\pi_N=\pi'\pi''$ with $\pi'\in S_{d-n}$, $\pi''\in S_{n+2\rho-d}$; $\pi'f\in A_d$ by Lemma~\ref{rp:lem:finint}(1), so $\pi_Nf=\pi''(\pi'f)\in S_{n+2\rho-d}A_d$, i.e.\ $f\in B_n(d)$. Let $n\ge d$, $h\in S_{n-d}$ and $g\in A_d$.

Then $hg\in A_n$ by Lemma~\ref{rp:lem:finint}(1), and $\pi_N(hg)=(\pi_Nh)g$ with $\pi_Nh\in S_{n+2\rho-d}$, so $hg\in B_n(d)$.

(4) For $d<0$ all lengths vanish, and $\deg(\mathfrak c_W)=0$ (Lemma~\ref{j2:lem:sys}(5)). Let $0\le d\le2\rho$ and $\delta_m=\lambda(\mathfrak b^d_{m+1})-\lambda(\mathfrak b^d_m)=\lambda(\operatorname{ev}_tB_m(d))\le v_d$ (Lemma~\ref{j2:lem:sys}(2)). For $m\ge d$ choose $h\in S_{m-d}$ with $h(t)\ne0$; by (2), (3), $\operatorname{ev}_tB_m(d)\supseteq\operatorname{ev}_t(hA_d)=h(t)\operatorname{ev}_tA_d=F_d(\mathfrak d;t)$, so $\delta_m=v_d$. By Lemma~\ref{j2:lem:sys}(3),
\[
 \deg(\mathfrak b^d)=\sum_{m\ge0}(v_d-\delta_m)=\sum_{m<d}(v_d-\delta_m)\le d\,v_d\le2\rho.
\]
\end{proof}

For a point $y$ of $\mathcal M$ which is $\rho$-integral (\S\ref{rp:sss:interp}) and $S\in\mathfrak L$, Definition~\ref{j3:def:Jsys} gives, as $y_{\ge a}=y_{\ge\lceil a\rceil}$, $y_{\ge a}=W$ for $a\le-\rho$ and $y_{\ge a}=0$ for $a>\rho$,
\begin{equation}\label{j5:eq:intprod}
 \langle y,\mathbf 1_S\rangle=\sum_{b=-\rho+1}^{\rho}\lambda(y_{\ge b}\cap S)-\rho\lambda(S).
\end{equation}

\begin{lemma}[Energies of systems]\label{j5:lem:energy}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$ and $r\ge1$, $\mathfrak b$ a regular graded system, $t\in\mathbb P^1(K)\smallsetminus N$, and $v_d$, $\mathfrak b^d$ as in Lemma~\ref{j5:lem:sys}.
\begin{enumerate}
\item $S_z(\mathfrak b)=\lim_{e\to\infty}\bigl(\lambda(\mathfrak b_e\cap A_{e-1})-(e-\rho)\operatorname{val}(\mathfrak b)\bigr)$.
\item $S_z(\mathfrak b)\le\bigl\langle I^\sharp(\mathfrak d;t),\mathbf 1_{\mathfrak b(t)}\bigr\rangle$.
\item For $0\le d\le2\rho$, $S_z(\mathfrak b^d)=\bigl\langle I^\sharp(\mathfrak d;t),\mathbf 1_{\mathfrak b^d(t)}\bigr\rangle=\sum_{d'<d}v_{d'}+(\rho-d)v_d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The points $z_v$ are $r$-bounded. Apply Lemma~\ref{j4:lem:energy}(1) with $R=r$, $w=z$ and the charts $(l_v,m_v)$ at $v\in N$, for which $\tau^v_j=c^v_j$. For $a\in(r-1,r]$ and $i\ge0$, $z_{v,\ge a-i}=z_{v,\ge r-i}$, which is $W$ for $i\ge2r$, and $\tau^v_i=0$ on $P_{e-1}$ for $i\ge e$; so $D_e(a)=\{f\in P_{e-1}:\ c^v_j(f)\in z_{v,\ge r-j}\ (v\in N,\ j\le e-1)\}=A_{e-1}$ for all $a\in(r-1,r]$.

By Lemma~\ref{j4:lem:energy}(1), $\lim_eg_e(\mathfrak b,a)$ exists and $S_z(\mathfrak b)=\int_{r-1}^r\lim_eg_e(\mathfrak b,a)\,da$, with $g_e(\mathfrak b,a)=\lambda(\mathfrak b_e\cap A_{e-1})-(e-|N|r)\operatorname{val}(\mathfrak b)$ independent of $a$.

(2) Put $V_0=0$ and $V_k=\mathfrak b_k\cap A_{k-1}\subseteq P_{k-1}$ $(k\ge1)$. For $k\ge2$, the kernel of $\operatorname{ev}_t$ on $P_{k-1}$ is $l_tP_{k-2}$ (Lemma~\ref{rp:lem:linalg}(3)); $\mathfrak b_k\cap l_tP_{k-2}=l_t\mathfrak b_{k-1}$ by (GS), and $A_{k-1}\cap l_tP_{k-2}=l_tA_{k-2}$ by Lemma~\ref{rp:lem:finint}(1) (valid for $N\subseteq\mathbb P^1(K)$, \S\ref{gm:sss:sat}).

As the multiplication by $l_t$ is injective, $V_k\cap\operatorname{ev}_t^{-1}(0)=l_tV_{k-1}$, of length $\lambda(V_{k-1})$ (Lemma~\ref{rp:lem:linalg}(2)); $\operatorname{ev}_t$ is injective on $P_0$. By Lemma~\ref{rp:lem:linalg}(1),
\begin{equation}\label{j5:eq:filt}
 \lambda(V_e)=\sum_{k=1}^e\lambda(\operatorname{ev}_tV_k)\qquad(e\ge0).
\end{equation}
By Lemma~\ref{j5:lem:sys}(2), $\operatorname{ev}_tV_k\subseteq\operatorname{ev}_t\mathfrak b_k\cap\operatorname{ev}_tA_{k-1}\subseteq\mathfrak b(t)\cap F_{k-1}(\mathfrak d;t)$, and $F_{k-1}(\mathfrak d;t)=W$ for $k>2\rho$; as $\lambda(\mathfrak b(t))=\operatorname{val}(\mathfrak b)$ (Lemma~\ref{j2:lem:sys}(2)), for $e\ge2\rho$
\[
 \lambda(V_e)-(e-\rho)\operatorname{val}(\mathfrak b)\le\sum_{d=0}^{2\rho-1}\lambda\bigl(\mathfrak b(t)\cap F_d(\mathfrak d;t)\bigr)-\rho\operatorname{val}(\mathfrak b)=\bigl\langle I^\sharp(\mathfrak d;t),\mathbf 1_{\mathfrak b(t)}\bigr\rangle,
\]
the identity by \eqref{j5:eq:intprod}, as $I^\sharp(\mathfrak d;t)$ is $\rho$-integral with $I^\sharp(\mathfrak d;t)_{\ge b}=F_{\rho-b}(\mathfrak d;t)$ (\S\ref{gm:sss:model}). Now let $e\to\infty$ and use (1).

(3) Let $\mathfrak b=\mathfrak b^d$ and $F_{d'}=F_{d'}(\mathfrak d;t)$; then $\mathfrak b(t)=F_d$, $F_{d'}\subseteq F_d$ for $d'\le d$ and $F_d\subseteq F_{d'}$ for $d'\ge d$ (Lemma~\ref{j5:lem:sys}(1)). By \eqref{j5:eq:intprod},
\[
 \bigl\langle I^\sharp(\mathfrak d;t),\mathbf 1_{F_d}\bigr\rangle=\sum_{d'<d}v_{d'}+(2\rho-d)v_d-\rho v_d=\sum_{d'<d}v_{d'}+(\rho-d)v_d .
\]
By Lemma~\ref{j5:lem:sys}(2), (3): if $k-1\le d$, then $V_k=A_{k-1}$ and $\operatorname{ev}_tV_k=F_{k-1}$; if $k-1\ge d$ and $h\in S_{k-1-d}$ with $h(t)\ne0$, then $hA_d\subseteq V_k$ and $\operatorname{ev}_tV_k\supseteq F_d$. By \eqref{j5:eq:filt}, for $e\ge d$,
\[
 \lambda(V_e)-(e-\rho)v_d\ge\sum_{d'<d}v_{d'}+(e-d)v_d-(e-\rho)v_d=\sum_{d'<d}v_{d'}+(\rho-d)v_d .
\]
With (1) and (2) this gives the assertion.
\end{proof}

\begin{proposition}[Finite interpolation]\label{j5:prop:fin}
Let $N\subseteq\mathbb P^1(\F_p)$ be finite and $\mathfrak d=(N,z,r)$ an interpolation datum with $r\ge1$. Let $X=X(\mathfrak d)$ be the family with steps $X_{\ge a}=(\mathfrak b^{\rho-\lceil a\rceil})^{[0]}$ $(a\in\R)$, with $\mathfrak b^d=\mathfrak b^d(\mathfrak d)$ of Lemma~\ref{j5:lem:sys}.

Then $X$ is a step-finite $\rho$-bounded point of $\mathfrak A(\mathcal M)$ with steps in $\mathfrak A_0$, $X(t)=I^\sharp(\mathfrak d;t)$ for $t\in\mathbb P^1(K)$, $H(X)\le4\rho^2$, and $X$ interpolates $(N,z)$.
\end{proposition}

\begin{proof}
\emph{The point.} By Lemma~\ref{j5:lem:sys}(1), (4) the $\mathfrak b^d$ are regular and increasing in $d$, so $(\mathfrak b^d)^{[0]}\in\mathfrak A_0$ increases with $d$ (Lemma~\ref{j2:lem:sys}(4)); $X_{\ge a}$ depends only on $\lceil a\rceil$, $X_{\ge a}=\mathfrak c_W^{[0]}=W^\flat$ for $a\le-\rho$ and $X_{\ge a}=0^\flat$ for $a>\rho$.

So $X$ is a step-finite $\rho$-bounded point of $\mathfrak A$, and $X(t)_{\ge a}=\mathfrak b^{\rho-\lceil a\rceil}(t)=F_{\rho-\lceil a\rceil}(\mathfrak d;t)=I^\sharp(\mathfrak d;t)_{\ge a}$. By Lemma~\ref{j4:lem:degsub}(1) and Lemma~\ref{j5:lem:sys}(4), $\deg(X_{\ge a})\le\deg(\mathfrak b^{\rho-\lceil a\rceil})$, so the steps lie in $\mathfrak A^{\mathrm f}$ and $H(X)\le\sum_{d=0}^{2\rho-1}\deg(\mathfrak b^d)\le4\rho^2$.

\emph{Step 1: elements of $\mathfrak A$.} The $z_v$ are bounded; let $E(x)=\sum_{v\in N}J_v(z_v,x)-\deg(x)$ for $x\in\mathfrak A^{\mathrm f}$, as in Lemma~\ref{j4:lem:super}. We show $E(x)\le\langle X,\mathbf 1_x\rangle$, with equality for every step $x$ of $X$. First let $x=\mathfrak b^{[f]}$ with $\mathfrak b$ regular and $f\in\N$, and $E_f(\mathfrak b)=\sum_vJ_v(z_v,\mathfrak b^{[f]})-p^{-f}\deg(\mathfrak b)$.

The datum $\mathfrak d_f=(N,p^f\cdot z,p^fr)$ is an interpolation datum ($p^f\cdot z_v$ is $p^fr$-integral), and $\operatorname{Fr}^{-f}(v)=v$ for $v\in N$; so $E_f(\mathfrak b)=p^{-f}S_{p^f\cdot z}(\mathfrak b)$ by Proposition~\ref{j4:prop:lat}(2). Let $t\notin N$ and $t'=\operatorname{Fr}^{-f}(t)\notin N$.

By Lemma~\ref{j5:lem:energy}(2) for $\mathfrak d_f$ at $t'$, Lemma~\ref{gm:lem:satcalc}(5) ($I^\sharp(\mathfrak d_f;t')=p^f\cdot I^\sharp(\mathfrak d;t)$), $x(t)=\mathfrak b(t')$ and Lemma~\ref{rp:lem:inner}(1),
\[
 E_f(\mathfrak b)\le p^{-f}\bigl\langle I^\sharp(\mathfrak d_f;t'),\mathbf 1_{\mathfrak b(t')}\bigr\rangle=\bigl\langle I^\sharp(\mathfrak d;t),\mathbf 1_{x(t)}\bigr\rangle=\langle X(t),\mathbf 1_x(t)\rangle .
\]
By Proposition~\ref{jt:prop:metric}(4), for every $\varepsilon>0$ the right side is $\le\langle X,\mathbf 1_x\rangle+\varepsilon$ for some $t\notin N$; so $E_f(\mathfrak b)\le\langle X,\mathbf 1_x\rangle$. Next let $x\in\mathfrak A^{\mathrm f}$. By Lemma~\ref{j4:lem:degsub}(2) there are $f_k\in\N$ and regular $\mathfrak b_k$ with $x_k=\mathfrak b_k^{[f_k]}$, $\mathrm d_{\mathfrak A}(x,x_k)\le\frac1k$ and $p^{-f_k}\deg(\mathfrak b_k)\le\deg(x)+\frac1k$. Then
\[
 E(x)\le E_{f_k}(\mathfrak b_k)+\sum_v\bigl(J_v(z_v,x)-J_v(z_v,x_k)\bigr)+\tfrac1k\le\langle X,\mathbf 1_{x_k}\rangle+\sum_v\bigl(J_v(z_v,x)-J_v(z_v,x_k)\bigr)+\tfrac1k ;
\]
as $k\to\infty$, the sum tends to $0$ (Proposition~\ref{j4:prop:lat}(2)) and $\langle X,\mathbf 1_{x_k}\rangle\to\langle X,\mathbf 1_x\rangle$ by \eqref{j5:eq:ind}. So $E(x)\le\langle X,\mathbf 1_x\rangle$. For the steps of $X$: $E(0^\flat)=0=\langle X,\mathbf 1_{0^\flat}\rangle$ (Lemma~\ref{j4:lem:super}, $\mathbf 1_{0^\flat}=0$); and for $x=(\mathfrak b^d)^{[0]}$ with $0\le d\le2\rho$ (these include $W^\flat=(\mathfrak b^{2\rho})^{[0]}$), Proposition~\ref{j4:prop:lat}(2), Lemma~\ref{j4:lem:degsub}(1), Lemma~\ref{j5:lem:energy}(3) and Proposition~\ref{jt:prop:metric}(2) give, for $t\notin N$,
\[
 E(x)\ge S_z(\mathfrak b^d)=\bigl\langle I^\sharp(\mathfrak d;t),\mathbf 1_{\mathfrak b^d(t)}\bigr\rangle=\langle X(t),\mathbf 1_x(t)\rangle\ge\langle X,\mathbf 1_x\rangle .
\]

\emph{Step 2: step-finite points.} Let $\zeta\in\mathfrak B$ be step-finite with steps in $\mathfrak A^{\mathrm f}$. As $\zeta$ is decreasing with finitely many values, $\bigvee_a\zeta_{\ge a}=W^\flat$ and $\bigwedge_a\zeta_{\ge a}=0^\flat$ are attained: $\zeta_{\ge a}=W^\flat$ for $a\le-k$ and $\zeta_{\ge a}=0^\flat$ for $a>k$, for some $k$; so $\zeta$ is bounded, and, the $z_v$ being bounded, Lemma~\ref{j4:lem:energy}(3) gives, as in the proof of Proposition~\ref{j4:prop:JS6}, $E_N(z;\zeta)=\int_\R\bigl(E(\zeta_{\ge a})-[a\le0]E(W^\flat)\bigr)\,da$, and by Lemma~\ref{j4:lem:layer} for $(Y,\Xi)=(X,\zeta)$, $\langle X,\zeta\rangle=\int_\R\bigl(\langle X,\mathbf 1_{\zeta_{\ge a}}\rangle-[a\le0]\langle X,\mathbf 1_{W^\flat}\rangle\bigr)\,da$.

By Step 1, $E(W^\flat)=\langle X,\mathbf 1_{W^\flat}\rangle$ and $E(\zeta_{\ge a})\le\langle X,\mathbf 1_{\zeta_{\ge a}}\rangle$ for all $a$; so $E_N(z;\zeta)\le\langle X,\zeta\rangle$, with equality for $\zeta=X$, i.e.\ $E_N(z;X)=\|X\|^2$.

\emph{Step 3: points of finite degree.} Let $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$, and $\zeta_k$ as in Lemma~\ref{j4:lem:approxH} with $\operatorname{dist}(\zeta,\zeta_k)\le\frac1k$ and $H(\zeta_k)\le H(\zeta)$. By Step 2, (JT2) and \eqref{j5:eq:ind},
\[
 E_N(z;\zeta)\le E_N(z;\zeta_k)+\sum_v\bigl(J_v(z_v,\zeta)-J_v(z_v,\zeta_k)\bigr)\le\langle X,\zeta_k\rangle+\tfrac1k\sum_v\|z_v\|\ \longrightarrow\ \langle X,\zeta\rangle .
\]
With $H(X)<\infty$ and Step 2, $X$ interpolates $(N,z)$.
\end{proof}

\begin{theorem}[Interpolating elements]\label{j5:thm:JT4}
Let $N\subseteq\mathbb P^1(\F_p)$ be finite and $u=(u_v)_{v\in N}$ in $\mathcal P(\mathcal M)$. For $D\ge1$ let $\mathfrak d_D=(N,(p^D\cdot u_v^{[D]})_v,Dp^D)$, with $u_v^{[D]}$ as in Definition~\ref{rp:def:interp}, $\Phi_D$ the $D$-fold iterate of $\xi\mapsto\xi^{\operatorname{Fr}}$, and $\mathfrak J_D=p^{-D}\cdot\Phi_D^{-1}(X(\mathfrak d_D))\in\mathfrak B$. Then:
\begin{enumerate}
\item $\mathfrak J_D$ interpolates $(N,(u_v^{[D]})_v)$, and $\mathfrak J_D(t)=\mathcal J^t_{D,Dp^D}((u_v^{[D]})_v)$ for $t\in\mathbb P^1(K)$;
\item $\mathfrak J(N,u)=\lim_{D\to\infty}\mathfrak J_D$ exists in $\mathfrak B$, it is the unique element interpolating $(N,u)$, and $\mathfrak J(N,u)(t)=\mathcal I(N,u;t)$ for $t\in\mathbb P^1(K)$.
\end{enumerate}
In particular (JT4) holds for the jet functionals of Definition~\ref{j4:def:Jpt} and the degree of Definition~\ref{j2:def:deg}.
\end{theorem}

\begin{proof}
(1) $p^D\cdot u_v^{[D]}=\varrho_{Dp^D}(p^D\cdot u_v)$ is $Dp^D$-integral, so $\mathfrak d_D$ is an interpolation datum with $Dp^D\ge1$. By Proposition~\ref{j5:prop:fin}, $X(\mathfrak d_D)$ interpolates $(N,(p^D\cdot u_v^{[D]})_v)$ and has the fibres $I^\sharp(\mathfrak d_D;t)$.

By Lemma~\ref{j5:lem:int}(3), $\mathfrak J_D$ interpolates $(N,(u_v^{[D]})_v)$, and $\mathfrak J_D(t)=p^{-D}\cdot I^\sharp(\mathfrak d_D;\operatorname{Fr}^{-D}(t))=\mathcal J^t_{D,Dp^D}((u_v^{[D]})_v)$.

(2) By (1), Lemma~\ref{j5:lem:int}(1) and \eqref{rp:eq:roundf}, $\operatorname{dist}(\mathfrak J_D,\mathfrak J_{D'})\le\sum_v\bigl(\operatorname{dist}(u_v^{[D]},u_v)+\operatorname{dist}(u_v,u_v^{[D']})\bigr)\to0$ as $D,D'\to\infty$; $\mathfrak B$ is complete (Lemma~\ref{rp:lem:densecomplete}(2), Lemma~\ref{jt:lem:transfer}), so the limit $\mathfrak J(N,u)$ exists.

By Lemma~\ref{j5:lem:int}(2) it interpolates $(N,u)$, and it is unique by Lemma~\ref{j5:lem:int}(1). By Proposition~\ref{jt:prop:metric}(2), $\operatorname{dist}(\mathfrak J_D(t),\mathfrak J(N,u)(t))\le\operatorname{dist}(\mathfrak J_D,\mathfrak J(N,u))\to0$, and $\mathfrak J_D(t)=\mathcal J^t((u_v^{[D]})_v)\to\mathcal I(N,u;t)$ by Proposition~\ref{gm:prop:satproj}(2). By Definition~\ref{j5:def:int}, the properties of $\mathfrak J(N,u)$ are those of (JT4).
\end{proof}


\subsection{Jet functionals and the existence of jet structures}\label{jt:sss:input}
We collect the properties (JT1)--(JT7) of the jet functionals of Definition~\ref{j4:def:Jpt} and the degree of Definition~\ref{j2:def:deg} on the bundle lattice $\mathfrak A(\mathcal M)$ of Theorem~\ref{j2:thm:blat}, for every filtered space $\mathcal M$ over $K$ (Theorem~\ref{j4:thm:J}, Proposition~\ref{j2:prop:H}(4) for (JT3), and Proposition~\ref{jt:inp:jet} for (JT4), from Theorem~\ref{j5:thm:JT4}), and derive from them and Proposition~\ref{j4:prop:JS6} that the space of points is a jet structure in the sense of Definition~\ref{cv:def:jet} (Theorem~\ref{jt:thm:jet}) and carries a regular bundle structure (Corollary~\ref{jt:cor:reg}); from Theorem~\ref{j4:thm:J} alone we derive a bound for differences of jet functionals (Lemma~\ref{jt:lem:deficit}).

Notation ($K=\overline\F_p$, $p$ odd, the M\"obius action $s\mapsto\gamma\cdot s$) is that of \S\ref{jt:ss:jet} and Proposition~\ref{j2:prop:ops}, and $\operatorname{Fr}(x)=x^p$ acts on $\mathbb P^1(K)$ as in \S\ref{rp:sss:interp}. For a filtered space $\mathcal M$ over $K$, a bundle lattice $\mathfrak A$ on $\mathcal M$, $\mathfrak B=\mathcal P(\mathfrak A)$, numbers $J_s(z,\xi)$, $H(\xi)$ as in Definition~\ref{cv:def:jet}, a finite set $N\subseteq\mathbb P^1(K)$ and $z=(z_v)_{v\in N}$ in $\mathcal P(\mathcal M)$, put $E_N(z;\xi)=\sum_{v\in N}J_v(z_v,\xi)-H(\xi)$ if $H(\xi)<\infty$, as in (JS6).

\begin{proposition}[Jet structures]\label{jt:inp:jet}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak A=\mathfrak A(\mathcal M)$ the bundle lattice of Theorem~\ref{j2:thm:blat}, and $\mathfrak B=\mathcal P(\mathfrak A)$ with the fibres and constant elements of Definition~\ref{jt:def:fib}, the jet functionals $J_s(z,\xi)$ of Definition~\ref{j4:def:Jpt} and the degree $H$ of Definition~\ref{j2:def:deg}. Then:
\begin{enumerate}
\item[(JT4)] for every finite $N\subseteq\mathbb P^1(\F_p)$ and $u=(u_v)_{v\in N}$ in $\mathcal P(\mathcal M)$ there is $\mathfrak J(N,u)\in\mathfrak B$ with $H(\mathfrak J(N,u))<\infty$, $\mathfrak J(N,u)(t)=\mathcal I(N,u;t)$ for all $t\in\mathbb P^1(K)$, $E_N(u;\mathfrak J(N,u))=\|\mathfrak J(N,u)\|^2$, and $E_N(u;\zeta)\le\langle\mathfrak J(N,u),\zeta\rangle$ for every $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem~\ref{j5:thm:JT4}(2), $\mathfrak J(N,u)\in\mathfrak B$ interpolates $(N,u)$ and $\mathfrak J(N,u)(t)=\mathcal I(N,u;t)$ for $t\in\mathbb P^1(K)$; by Definition~\ref{j5:def:int} (with $N\subseteq\mathbb P^1(\F_p)\subseteq\mathbb P^1(K)$), interpolation means $H(\mathfrak J(N,u))<\infty$, $E_N(u;\zeta)\le\langle\mathfrak J(N,u),\zeta\rangle$ for $H(\zeta)<\infty$, and $E_N(u;\mathfrak J(N,u))=\|\mathfrak J(N,u)\|^2$.
\end{proof}

The other properties of $J$ and $H$ are proved: (JS6) is Proposition~\ref{j4:prop:JS6}, and by Theorem~\ref{j4:thm:J} the jet functionals satisfy the identities $J_s(y,\vartheta\cdot\xi)=\vartheta J_s(y,\xi)$ and $J_s(y,z^\flat)=\langle y,z\rangle$ of (JS4), (JS5) of Definition~\ref{cv:def:jet}, and, for $\xi,\eta\in\mathfrak B$, $z,z'\in\mathcal P(\mathcal M)$ and $s\in\mathbb P^1(K)$:
\begin{enumerate}
\item[(JT1)] $J_s(z,\xi)\le\langle z,\xi(s)\rangle$;
\item[(JT2)] $J_s(z,\xi)-J_s(z,\eta)\le\|z\|\operatorname{dist}(\xi,\eta)$ and $\bigl(J_s(z,\xi)-J_s(z',\xi)\bigr)-\bigl(J_s(z,\eta)-J_s(z',\eta)\bigr)\le\operatorname{dist}(z,z')\operatorname{dist}(\xi,\eta)$;
\item[(JT5)] for $\gamma\in\mathrm{GL}_2(K)$ and the map $\xi\mapsto\xi\cdot\gamma$ of Proposition~\ref{j2:prop:ops}, $J_s(z,\xi\cdot\gamma)=J_{\gamma\cdot s}(z,\xi)$;
\item[(JT6)] for the map $\xi\mapsto\xi^{\operatorname{Fr}}$ of Proposition~\ref{j2:prop:ops}, $J_s(p\cdot z,\xi^{\operatorname{Fr}})=p\,J_{\operatorname{Fr}(s)}(z,\xi)$;
\item[(JT7)] for every morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length and the map $\varphi_\natural:\mathfrak B\to\mathcal P(\mathfrak A(\mathcal M'))$ of Proposition~\ref{j2:prop:ops}, $J_s(\varphi_*z,\varphi_\natural\xi)=J_s(z,\xi)$, where $(\varphi_*y)_{\ge a}=\varphi(y_{\ge a})$ and $J$ on the left is that of $\mathcal M'$.
\end{enumerate}
The degree satisfies the remaining identities of (JS4), the lower semicontinuity (JT3): $H(\xi)\le\liminf_kH(\xi_k)$ if $\xi_k\to\xi$, and $H(\xi\cdot\gamma)=H(\xi)$, $H(\xi^{\operatorname{Fr}})=p\,H(\xi)$, by Proposition~\ref{j2:prop:H}. By Proposition~\ref{j2:prop:ops}(4), the maps in (JT5)--(JT7) satisfy $(\xi\cdot\gamma)(t)=\xi(\gamma\cdot t)$, $\xi^{\operatorname{Fr}}(t)=\xi(\operatorname{Fr}(t))$ and $(\varphi_\natural\xi)(t)=\varphi_*(\xi(t))$, preserve products, and are determined by these identities.

\begin{theorem}[Jet structures]\label{jt:thm:jet}
Let $\mathcal M$ be a filtered space over $K$ and $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$. With $\operatorname{dist}$, $0$, $\boxplus$ and the scalar multiplication of \S\ref{jt:sss:len}, the constant elements and fibres of Definition~\ref{jt:def:fib}, the jet functionals $J$ of Definition~\ref{j4:def:Jpt} and the degree $H$ of Definition~\ref{j2:def:deg}, $\mathfrak B$ is a jet structure on $\mathcal M$ (Definition~\ref{cv:def:jet}).

Moreover, for $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$, finite $N\subseteq\mathbb P^1(\F_p)$, $u=(u_v)_{v\in N}$ in $\mathcal P(\mathcal M)$ and every $t\in\mathbb P^1(K)$ (in $N$ or not),
\begin{equation}\label{jt:eq:JS7}
 E_N(u;\zeta)\le\langle\mathfrak J(N,u),\zeta\rangle\le\bigl\langle\mathcal I(N,u;t),\zeta(t)\bigr\rangle .
\end{equation}
\end{theorem}

\begin{proof}
$\mathfrak B$ is a metric space with the element $0$ (Lemma~\ref{jt:lem:transfer}, Lemma~\ref{rp:lem:metric}(3)), and $\langle\cdot,\cdot\rangle$, $\|\cdot\|$ are those of Definition~\ref{cv:def:jet}. (JS1)--(JS3) are Proposition~\ref{jt:prop:metric}(1), (4), (3); (JS4) is Proposition~\ref{j2:prop:H}(3) and Theorem~\ref{j4:thm:J}(2), (JS5) is Theorem~\ref{j4:thm:J}(3), and (JS6) is Proposition~\ref{j4:prop:JS6}.

For \eqref{jt:eq:JS7}: the first inequality is (JT4) (Proposition~\ref{jt:inp:jet}); by Proposition~\ref{jt:prop:metric}(2) and (JT4), $\langle\mathfrak J(N,u),\zeta\rangle\le\langle\mathfrak J(N,u)(t),\zeta(t)\rangle=\langle\mathcal I(N,u;t),\zeta(t)\rangle$. For $t\notin N$ this is (JS7).
\end{proof}

\begin{corollary}[Regular bundle structures]\label{jt:cor:reg}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$, $N_3=\{0,1,\infty\}$, $\operatorname{mid}(\xi,\xi')=\frac12\cdot(\xi\boxplus\xi')$ and $\mathfrak J(u)=\mathfrak J(N_3,u)$ for triples $u=(u_v)_{v\in N_3}$. Then $(\mathfrak B,\operatorname{dist},0,\operatorname{mid},(\xi\mapsto\xi(s))_s,\mathfrak J)$ is a regular bundle structure on $\mathcal M$ (Definitions~\ref{pl:def:bundle} and~\ref{pl:def:reg}).
\end{corollary}

\begin{proof}
$\operatorname{mid}(\xi,\xi')=m(\xi,\xi')$ is the midpoint in $\mathfrak B$ (Lemma~\ref{jt:lem:transfer} and the remark after it), and \eqref{rp:eq:CN} at the origin $z=0$ of $\mathfrak B$ is (B1). (B2) and (B4) are Proposition~\ref{jt:prop:metric}(1), (2), and (B3) is (JT4) for $N=N_3\subseteq\mathbb P^1(\F_p)$. For (B5), by Lemma~\ref{rp:lem:inner}(1), (3) in $\mathfrak B$,
\[
 \langle\xi'',\operatorname{mid}(\xi,\xi')\rangle=\tfrac12\langle\xi'',\xi\boxplus\xi'\rangle\ge\tfrac12\langle\xi'',\xi\rangle+\tfrac12\langle\xi'',\xi'\rangle.\qedhere
\]
\end{proof}

\begin{lemma}[Deficit of a difference of jet functionals]\label{jt:lem:deficit}
Let $\mathcal M$ be a filtered space over $K$, $\xi,\eta\in\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$, $z,z'\in\mathcal P(\mathcal M)$, $s\in\mathbb P^1(K)$, $d=\operatorname{dist}(z,z')$ and $D(\zeta)=J_s(z',\zeta)-J_s(z,\zeta)$, with the jet functionals of Definition~\ref{j4:def:Jpt} for $\zeta\in\mathfrak B$. Then
\begin{enumerate}
\item $\delta:=d^2+\|\xi\|^2-2D(\xi)\ge0$ and $\langle\xi,\eta\rangle-\sqrt\delta\,\|\eta\|\le D(\eta)$;
\item if $d\,\|\xi\|\le D(\xi)$, then $d\,\langle\xi,\eta\rangle\le\|\xi\|\,D(\eta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $t\ge0$, (JS4) gives $D(t\cdot\eta)=tD(\eta)$, and (JT2) (Theorem~\ref{j4:thm:J}(2), (5)) for the pair $(z',z)$ and $(\xi,t\cdot\eta)$, Lemma~\ref{rp:lem:inner}(1) and $2ab\le a^2+b^2$ give
\[
 2D(\xi)-2tD(\eta)\le2d\operatorname{dist}(\xi,t\cdot\eta)\le d^2+\|\xi\|^2-2t\langle\xi,\eta\rangle+t^2\|\eta\|^2 .
\]
For $t=0$ this is $\delta\ge0$. Put $g=\langle\xi,\eta\rangle-D(\eta)$; then $2tg\le\delta+t^2\|\eta\|^2$ for all $t\ge0$. If $g\le0$ the assertion holds. If $g>0$, then $\|\eta\|>0$ (let $t\to\infty$), and $t=g/\|\eta\|^2$ gives $g^2\le\delta\|\eta\|^2$, i.e.\ $g\le\sqrt\delta\,\|\eta\|$.

(2) If $\|\xi\|=0$, then $\xi=0$ and $\langle\xi,\eta\rangle=0$. Otherwise put $a=d/\|\xi\|$ and apply (1) to $a\cdot\xi$: by (JS4), $D(a\cdot\xi)=aD(\xi)\ge ad\|\xi\|=d^2$, so $0\le d^2+a^2\|\xi\|^2-2D(a\cdot\xi)\le0$, and (1) gives $a\langle\xi,\eta\rangle\le D(\eta)$. Multiply by $\|\xi\|$.
\end{proof}

In \cite{AAC}, the jet structure $\mathfrak B_P$ of Proposition~\ref{rp:inp:realization} is the jet structure of Theorem~\ref{jt:thm:jet} on $\mathfrak W_P$, and the regular bundle structure in (D-int) of Proposition~\ref{pl:inp:int} is that of Corollary~\ref{jt:cor:reg} on $\mathfrak W'_P$.

\begin{remark}
In \cite{AAC}, the bundle lattice is $\mathfrak A(\mathcal M)$ of Theorem~\ref{j2:thm:blat}, with graded systems and their degrees as in Definition~\ref{j2:def:sys} (compare the modules $B_n(\mathfrak d,d)$ of \S\S\ref{gm:sss:model}, \ref{gm:sss:sat}). The degree $H$ is that of Definition~\ref{j2:def:deg}.

The jet functional of a graded system is $J^{\mathfrak b}_s$ of Definition~\ref{j3:def:Jsys} (compare Lemma~\ref{ia:lem:count}), the functional on $\mathfrak A$ is that of Proposition~\ref{j4:prop:lat}, and the jet functionals of points are those of Definition~\ref{j4:def:Jpt}.

The element $\mathfrak J(N,u)$ is the limit of $p^{-D}$ times the point of the systems of the finite interpolation of the rounded points $p^D\cdot u^{[D]}$, as in Theorem~\ref{j5:thm:JT4}, and (JT4) is proved there in the same order: first for the systems of the finite interpolations (Proposition~\ref{j5:prop:fin}), then by Frobenius transport and passage to the limit (Lemma~\ref{j5:lem:int}).
\end{remark}

\section{Comparison for standard realizations}\label{ss:compare}
We prove Lemma~\ref{ec:inp:comparecore} of \S\ref{ec:sss:testscale}, the comparison of a standard realization with the lengths $\ell_N$ of Definition~\ref{def:lengthp}, from (R1)--(R7), whose Frobenius block data have Gaussian models as blocks (Lemma~\ref{cm:inp:glift}), using the interpolation properties (J1)--(J3) and the degeneration property (Dg) (Theorems~\ref{gm:thm:J12}, \ref{gm:thm:J3}, \ref{gm:thm:degen}). The argument has six parts:
\begin{itemize}
\item a transport estimate in lattices with a modular valuation, which carries closeness of atoms to closeness of expressions (\S\ref{cm:sss:lattice}; it refines Lemma~\ref{lem:symdist}), and the linear algebra of normalized dimensions (\S\ref{cm:sss:dimmod});
\item Artin--Hasse exponentials, characters of truncated Witt vectors and a duality for polynomials of bounded weight (\S\ref{cm:sss:witt});
\item Gaussian measures on $(\R^2)^{\mathcal B_0}$ and the construction of Gaussian parameters at scale $\sigma$ (\S\ref{cm:sss:gauss});
\item lattice points in simplices (\S\ref{cm:sss:simplex});
\item comparison data and the counting comparison (\S\ref{cm:sss:data});
\item the model of a standard realization (\S\ref{cm:sss:model}), the approximate Witt action from the operators of the blocks (Proposition~\ref{cm:prop:frob}, \S\ref{cm:sss:frobproof}), the construction of its graded lift from an approximate Witt action (Proposition~\ref{cm:prop:glift}, \S\ref{cm:sss:gliftproof}), polynomial operators on the graded lift (Proposition~\ref{cm:prop:poly}, \S\ref{cm:sss:polyproof}) and its restriction to a good box (Proposition~\ref{cm:inp:model}, \S\ref{cm:sss:box});
\item the numerical inequalities \eqref{ec:eq:corenum} and the assembly (\S\ref{cm:sss:numerics}, \S\ref{cm:sss:proof}).
\end{itemize}
The structure of the probability space $\Omega$ defined before Lemma~\ref{inp:coordsizes} (beyond the joint uniformity of the random coordinates) and the entropy bounds of (R1), (R3) are not used; (R1) and (R7) enter through the block data of Lemma~\ref{cm:inp:glift} of \S\ref{cm:sss:model} (Remark~\ref{cm:rem:model}). The realizations enter otherwise only through (R2) and Lemma~\ref{ec:lem:realindep}, in Lemma~\ref{cm:lem:len}.

\emph{Notation.} Fix a test system $\mathcal T$ with $\iota\ne\emptyset$ and $1\le n_l\le n$. Let $\mathcal B_0=\{\beta=(l,h):l\in\iota,\ 0\le h<n_l\}$ be the set of basic coordinates and $b=|\mathcal B_0|\ge1$. For a prime $p$ (fixed from \S\ref{cm:sss:simplex} on) and $\beta=(l,h)$ put
\begin{equation}\label{cm:eq:jw}
 j_\beta=n_l-1-h,\qquad w_\beta=p^{j_\beta}=\operatorname{wt}(X_{l,h})^{-1},\qquad \Pi_w=\prod_{\beta\in\mathcal B_0}w_\beta ,
\end{equation}
so that $0\le j_\beta$, $j_\beta+1\le n$, $w_\beta\ge1$. The \emph{reflection} $\beta^\natural=(l,j_\beta)=(l,n_l-1-h)$ is an involution of $\mathcal B_0$, and for $s:\mathcal B_0\to\R$ put $s^\natural=s\circ\natural$. The realization weights of \S\ref{sssec:engine} put the covector $(\beta^\natural,\varepsilon)$ at the Witt index $j_\beta$ (the second component of $\beta^\natural$), while $w_\beta=p^{j_\beta}$ is the inverse weight of $X_\beta=X_{l,h}$; the block of $\beta$ below is therefore built on the covectors $(\beta^\natural,0),(\beta^\natural,1)$.

Points of $(\R^2)^{\mathcal B_0}$ are written $\omega=(\omega_\beta)_\beta$ with $\omega_\beta=(\omega_\beta^{(1)},\omega_\beta^{(2)})$. Lebesgue measure on $\R^{\mathcal B_0}$ and on $(\R^2)^{\mathcal B_0}$ is denoted $\operatorname{vol}$. For $N>0$, $\mathcal P_N$ and $D=\dim\mathcal P_N$ are as in \S\ref{sssec:tests}; the monomials $\prod_\beta X_\beta^{a_\beta}$ of weight $<N$ form a basis of $\mathcal P_N$, and by \eqref{cm:eq:jw}
\begin{equation}\label{cm:eq:Dcount}
 D=\#\Bigl\{a\in\N^{\mathcal B_0}:\ \sum_\beta\frac{a_\beta}{w_\beta}<N\Bigr\}.
\end{equation}

\subsection{Lattices with a modular valuation}\label{cm:sss:lattice}
We prove the transport estimate (Lemma~\ref{cm:lem:transport}). Let $L$ be a lattice and $\lambda:L\to\R$ monotone and modular, $\lambda(u\vee u')+\lambda(u\wedge u')=\lambda(u)+\lambda(u')$. As in \S\ref{ssec:engine} (before Lemma~\ref{lem:symdist}) put
\[
 \operatorname{rel}(u,u')=\lambda(u)-\lambda(u\wedge u'),\qquad \mathrm d(u,u')=\lambda(u\vee u')-\lambda(u\wedge u')=\operatorname{rel}(u,u')+\operatorname{rel}(u',u).
\]
The rules \eqref{eq:relrules} and Lemma~\ref{lem:symdist} hold, since their proofs use only modularity and monotonicity of $\lambda$. If $u'\le u$ then $\mathrm d(u,u')=\lambda(u)-\lambda(u')$.

\begin{lemma}\label{cm:lem:reldiff}
For $u,u',v,v'\in L$: $|\operatorname{rel}(u,v)-\operatorname{rel}(u',v')|\le\mathrm d(u,u')+\mathrm d(v,v')$.
\end{lemma}

\begin{proof}
By the triangle inequality of \eqref{eq:relrules}, applied twice, and $\operatorname{rel}\le\mathrm d$,
\[
 \operatorname{rel}(u,v)\le\operatorname{rel}(u,u')+\operatorname{rel}(u',v')+\operatorname{rel}(v',v)\le\operatorname{rel}(u',v')+\mathrm d(u,u')+\mathrm d(v,v').
\]
Exchange $(u,v)$ and $(u',v')$.
\end{proof}

An expression $\mathsf x$ over a set $\alpha$ is built from atoms $a\in\alpha$ by $\vee,\wedge$; $|\mathsf x|$ is its number of atoms with multiplicity, and for $s:\alpha\to L$, $\mathsf x(s)\in L$ is its evaluation. If a property $Q$ of atoms holds for every atom occurring in $\mathsf x$ we say that $\mathsf x$ \emph{satisfies $Q$}.

\begin{definition}\label{cm:def:restr}
Let $(L,\lambda)$, $(L',\lambda')$ be lattices with monotone modular functions, $O\le M$ in $L$, $c\in\R$ and $e\ge0$. A map $f:L\to L'$ is an \emph{$(O,M,c,e)$-restriction} if
\begin{enumerate}
\item[(T1)] $f(u\wedge u')=f(u)\wedge f(u')$ for all $u$ and all $u'\ge O$;
\item[(T2)] $|\lambda'(f(u))-(\lambda(u)-c)|\le e$ for all $u$ with $O\le u\le M$.
\end{enumerate}
\end{definition}

By (T1), $f$ is monotone on $\{u:u\ge O\}$ in the following sense: if $O\le u'$ and $u\le u'$, then $f(u)=f(u\wedge u')=f(u)\wedge f(u')\le f(u')$.

\begin{lemma}\label{cm:lem:joinerr}
Let $f$ be an $(O,M,c,e)$-restriction and $O\le u,u'\le M$. Then $\mathrm d\bigl(f(u\vee u'),f(u)\vee f(u')\bigr)\le4e$.
\end{lemma}

\begin{proof}
Since $O\le u\vee u'$, the remark after Definition~\ref{cm:def:restr} gives $f(u),f(u')\le f(u\vee u')$, hence $f(u)\vee f(u')\le f(u\vee u')$ and
\[
 \mathrm d\bigl(f(u\vee u'),f(u)\vee f(u')\bigr)=\lambda'(f(u\vee u'))-\lambda'(f(u)\vee f(u')).
\]
By modularity of $\lambda'$ and (T1) (with $u'\ge O$), $\lambda'(f(u)\vee f(u'))=\lambda'(f(u))+\lambda'(f(u'))-\lambda'(f(u\wedge u'))$. The four elements $u\vee u',u,u',u\wedge u'$ lie in $[O,M]$, so (T2) gives
\[
 \lambda'(f(u\vee u'))-\lambda'(f(u)\vee f(u'))\le\bigl(\lambda(u\vee u')-\lambda(u)-\lambda(u')+\lambda(u\wedge u')\bigr)+4e=4e,
\]
by modularity of $\lambda$.
\end{proof}

\begin{lemma}[Transport]\label{cm:lem:transport}
Let $f$ be an $(O,M,c,e)$-restriction, $\alpha$ a set, $s:\alpha\to L$ and $t:\alpha\to L'$. Let $\mathsf x,\mathsf y$ be expressions over $\alpha$ satisfying
\begin{equation}\label{cm:eq:atomclose}
 O\le s_a\le M,\qquad \mathrm d\bigl(f(s_a),t_a\bigr)\le e .
\end{equation}
Then $O\le\mathsf x(s)\le M$, $\mathrm d\bigl(f(\mathsf x(s)),\mathsf x(t)\bigr)\le(5|\mathsf x|-4)e$, and
\[
 \bigl|\operatorname{rel}(\mathsf x(s),\mathsf y(s))-\operatorname{rel}'(\mathsf x(t),\mathsf y(t))\bigr|\le5\bigl(|\mathsf x|+|\mathsf y|\bigr)e,
\]
where $\operatorname{rel}'$ is formed with $\lambda'$.
\end{lemma}

\begin{proof}
\emph{First two assertions.} Induction on $\mathsf x$. For an atom, $5|\mathsf x|-4=1$ and the claim is \eqref{cm:eq:atomclose}. Let
\[
 \mathsf x=\mathsf x_1\vee\mathsf x_2,\qquad u_i=\mathsf x_i(s),\qquad v_i=\mathsf x_i(t).
\]
Then $O\le u_1\le u_1\vee u_2\le M$. By Lemma~\ref{lem:symdist}, Lemma~\ref{cm:lem:joinerr} and the induction hypothesis,
\[
\begin{aligned}
 \mathrm d(f(u_1\vee u_2),v_1\vee v_2)&\le\mathrm d(f(u_1\vee u_2),f(u_1)\vee f(u_2))+\mathrm d(f(u_1),v_1)+\mathrm d(f(u_2),v_2)\\
 &\le\bigl(4+5|\mathsf x_1|-4+5|\mathsf x_2|-4\bigr)e .
\end{aligned}
\]
The right side is $(5|\mathsf x|-4)e$. Let $\mathsf x=\mathsf x_1\wedge\mathsf x_2$. Then $O\le u_1\wedge u_2\le u_1\le M$, and $f(u_1\wedge u_2)=f(u_1)\wedge f(u_2)$ by (T1), since $u_2\ge O$. By Lemma~\ref{lem:symdist},
\[
 \mathrm d(f(u_1)\wedge f(u_2),v_1\wedge v_2)\le(5|\mathsf x_1|-4+5|\mathsf x_2|-4)e\le(5|\mathsf x|-4)e .
\]
\emph{Third assertion.} Put $u=\mathsf x(s)$, $u'=\mathsf y(s)$. Then $u,u\wedge u'\in[O,M]$ and $f(u\wedge u')=f(u)\wedge f(u')$, so (T2), applied to $u$ and $u\wedge u'$, gives $|\operatorname{rel}(u,u')-\operatorname{rel}'(f(u),f(u'))|\le2e$. By Lemma~\ref{cm:lem:reldiff} and the first part,
\[
 |\operatorname{rel}'(f(u),f(u'))-\operatorname{rel}'(\mathsf x(t),\mathsf y(t))|\le\bigl(5|\mathsf x|-4+5|\mathsf y|-4\bigr)e .
\]
Adding, the difference is at most $(5|\mathsf x|+5|\mathsf y|-6)e\le5(|\mathsf x|+|\mathsf y|)e$; here $e\ge0$.
\end{proof}

\subsection{Dimension modules}\label{cm:sss:dimmod}
We record the linear algebra of normalized dimensions used below (Definition~\ref{cm:def:dimmod}, Lemma~\ref{cm:lem:dimmod}). It applies to the lattice of subspaces carrying a realization in \S\ref{sssec:engine} and to its graded lifts in \S\ref{cm:sss:model}.

\begin{definition}\label{cm:def:dimmod}
Let $K$ be a field. A \emph{dimension module} over $K$ is a $K$-vector space $\mathcal N$ with a $K$-subalgebra $\mathcal E\subset\operatorname{End}_K(\mathcal N)$ containing $K$, and, for every finite set $\iota$, a family $\operatorname{Sub}(\mathcal N^\iota)$ of subspaces of $\mathcal N^\iota$ containing $0$ and $\mathcal N^\iota$ and closed under $+$ and $\cap$, with a function $\lambda:\operatorname{Sub}(\mathcal N^\iota)\to[0,\infty)$, such that:
\begin{enumerate}
\item[(D1)] $\lambda$ is strictly monotone and modular, and $\lambda(0)=0$;
\item[(D2)] $U^\iota\in\operatorname{Sub}(\mathcal N^\iota)$ and $\lambda(U^\iota)=|\iota|\,\lambda(U)$ for $U\in\operatorname{Sub}(\mathcal N)$;
\item[(D3)] for every $\kappa\times\iota$ matrix $F$ over $\mathcal E$, viewed as a map $\mathcal N^\iota\to \mathcal N^\kappa$, $F(U)\in\operatorname{Sub}(\mathcal N^\kappa)$ and $F^{-1}(W)\in\operatorname{Sub}(\mathcal N^\iota)$ for $U\in\operatorname{Sub}(\mathcal N^\iota)$, $W\in\operatorname{Sub}(\mathcal N^\kappa)$, and
\[
 \lambda(F(U))+\lambda(U\cap\ker F)=\lambda(U).
\]
\end{enumerate}
A \emph{grading} of $\mathcal N$ by $\N^{\mathcal B_0}$ is a family of subspaces $\mathcal N_d\in\operatorname{Sub}(\mathcal N)$ $(d\in\N^{\mathcal B_0})$, only finitely many nonzero, with $\mathcal N=\bigoplus_d\mathcal N_d$, such that for every $Q\subset\N^{\mathcal B_0}$ the projection $p_Q$ of $\mathcal N$ onto $\mathcal N_Q=\bigoplus_{d\in Q}\mathcal N_d$ along $\mathcal N_{\N^{\mathcal B_0}\setminus Q}$ lies in $\mathcal E$.

For $w\in\N^{\mathcal B_0}$ put $\mathcal F_w=\{f\in\mathcal E:\ f(\mathcal N_d)\subset \mathcal N_{d+w}\ \text{for all }d\}$. A subspace $Z$ is \emph{graded} if $Z=\bigoplus_d(Z\cap \mathcal N_d)$.
\end{definition}

\begin{lemma}\label{cm:lem:dimmod}
Let $\mathcal N$ be a dimension module, $F$ a matrix over $\mathcal E$, $U,U'\in\operatorname{Sub}(\mathcal N^\iota)$ and $W\in\operatorname{Sub}(\mathcal N^\kappa)$.
\begin{enumerate}
\item $\lambda(F(U)+W)-\lambda(W)=\lambda(U)-\lambda(U\cap F^{-1}(W))$.
\item $U'\subset\ker F \Longrightarrow \lambda(U+U')\ge\lambda(F(U))+\lambda(U')$.
\item If $F$ is a square matrix over $K$ with $\det F\ne0$, then $\lambda(F(U))=\lambda(U)$.
\item Let $\mathcal N$ be graded, $Q\cap Q'=\emptyset$ and $Z\in\operatorname{Sub}(\mathcal N)$ graded. Then
\[
 \begin{gathered}
 \mathcal N_Q\cap \mathcal N_{Q'}=0,\qquad Z\cap \mathcal N_{Q\cup Q'}=(Z\cap \mathcal N_Q)\oplus(Z\cap \mathcal N_{Q'}),\\
 \lambda(Z\cap \mathcal N_{Q\cup Q'})=\lambda(Z\cap \mathcal N_Q)+\lambda(Z\cap \mathcal N_{Q'}).
 \end{gathered}
\]
In particular $\lambda(\mathcal N_Q)=\sum_{d\in Q}\lambda(\mathcal N_d)$.
\item If $f\in\mathcal F_w$ for some $w$, then $\ker f$ is graded.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (D1),
\[
 \lambda(F(U)+W)-\lambda(W)=\lambda(F(U))-\lambda(F(U)\cap W),\qquad F(U)\cap W=F(U\cap F^{-1}W).
\]
By (D3) applied to $U$ and to $U\cap F^{-1}W$, and since $\ker F\subset F^{-1}W$,
\[
 \lambda(F(U))-\lambda(F(U\cap F^{-1}W))=\bigl[\lambda(U)-\lambda(U\cap\ker F)\bigr]-\bigl[\lambda(U\cap F^{-1}W)-\lambda(U\cap\ker F)\bigr].
\]
(2) By (D3) applied to $U+U'$,
\[
 \lambda(U+U')=\lambda(F(U+U'))+\lambda((U+U')\cap\ker F)\ge\lambda(F(U))+\lambda(U'),
\]
as $F(U+U')=F(U)$ and $U'\subset(U+U')\cap\ker F$.
(3) $\ker F=0$ and (D3).
(4) The first two assertions hold since $\mathcal N=\bigoplus_d\mathcal N_d$ and $Z=\bigoplus_d(Z\cap \mathcal N_d)$; the third follows by (D1) from $\lambda(A+B)=\lambda(A)+\lambda(B)$ for $A\cap B=0$. Induction on $|Q|$ gives the last one ($Q$ may be replaced by the finite set of $d\in Q$ with $\mathcal N_d\ne0$).
(5) If $x=\sum_dx_d$ with $x_d\in \mathcal N_d$ and $f(x)=0$, then $f(x_d)\in \mathcal N_{d+w}$ for all $d$, and these subspaces are independent, so $f(x_d)=0$ for all $d$.
\end{proof}

\begin{lemma}\label{cm:lem:fsdim}
Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K$ (Definition~\ref{c0:def:filtered}), $\lambda=\operatorname{rel}(\cdot,0)$, and $\mathcal E$ the set of definable maps $W\to W$ (Definition~\ref{rp:def:end}).
\begin{enumerate}
\item $(W,\mathcal E)$ with the families $\mathcal D(\iota)$ and $\lambda$ is a dimension module; we call it the dimension module of $\mathcal M$.
\item If $A,B\in\mathcal D(\{1\})$, $A\cap B=0$ and $A+B=W$, the projection of $W$ onto $A$ along $B$ lies in $\mathcal E$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use: for $A\in\mathcal D(\iota)$ and a matrix $u$ over $K$, by (C5) of Definition~\ref{c0:def:lencat} with $B'=0$ and Lemma~\ref{c0:lem:lambda}(1),
\begin{equation}\label{cm:eq:lambdau}
 \lambda(uA)=\operatorname{rel}(A,u^{-1}0)=\lambda(A)-\lambda(A\cap u^{-1}0).
\end{equation}
(1) $\mathcal E$ is a $K$-subalgebra: $fg$ and $f-g$ are definable (Lemma~\ref{rp:lem:end}(1)), and $t\cdot1$ ($t\in K$) has the graph $\binom1tW\in\mathcal D(\{1,2\})$ by (C1) of Definition~\ref{c0:def:lencat}. The families $\mathcal D(\iota)$ contain $0$, $W^\iota$ and are closed under $+$, $\cap$ by (C1). (D1) is Lemma~\ref{c0:lem:lambda}(1)--(3) and $\lambda(0)=0$ by (C2); (D2) is Lemma~\ref{c0:lem:lambda}(5) and induction on $|\iota|$.

For (D3) let $F=(F_{ki})$ be a $\kappa\times\iota$ matrix over $\mathcal E$. With the coordinate matrices $q_{ki}:W^{\iota\sqcup(\kappa\times\iota)}\to W^{\{1,2\}}$, $(x,z)\mapsto(x_i,z_{ki})$, and $t(x,z)=(x,(\sum_iz_{ki})_k)$,
\[
 \Gamma_F=\{(x,Fx)\}=t\Bigl(\bigcap_{k,i}q_{ki}^{-1}\Gamma_{F_{ki}}\Bigr)\in\mathcal D(\iota\sqcup\kappa)
\]
by (C1) of Definition~\ref{c0:def:lencat}. With the projections $\pi_1,\pi_2$ of $W^{\iota\sqcup\kappa}$, $F(U)=\pi_2(\Gamma_F\cap\pi_1^{-1}U)$ and $F^{-1}(W')=\pi_1(\Gamma_F\cap\pi_2^{-1}W')$ lie in the families. Let $A=\Gamma_F\cap\pi_1^{-1}U$. Then $\pi_1A=U$, $A\cap\pi_1^{-1}0=0$, $\pi_2A=F(U)$ and $\pi_1(A\cap\pi_2^{-1}0)=U\cap\ker F$, with $\pi_1$ injective on $A$. By \eqref{cm:eq:lambdau},
\[
 \lambda(U)=\lambda(A),\qquad \lambda(F(U))=\lambda(A)-\lambda(A\cap\pi_2^{-1}0)=\lambda(U)-\lambda(U\cap\ker F).
\]
(2) The graph of the projection is $\{(a+b,a)\}=t'(A\oplus B)$ with $t'=\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$, which lies in $\mathcal D(\{1,2\})$ by Lemma~\ref{c0:lem:lambda}(5) and (C1).
\end{proof}

\subsection{Artin--Hasse exponentials and characters of Witt vectors}\label{cm:sss:witt}
We prove the algebraic statements behind the polynomial operators of \S\ref{cm:sss:model}: the multiplicativity of truncated Artin--Hasse exponentials (Lemma~\ref{cm:lem:AH}), the structure of characters of truncated Witt vectors (Proposition~\ref{cm:prop:charclass}) and a duality between polynomials of bounded weight and their Witt translates (Lemma~\ref{cm:lem:duality}). Nothing here depends on realizations.

\emph{Witt vectors.} For a commutative ring $S$, $W(S)$ is the ring of $p$-typical Witt vectors $\xi=(\xi_0,\xi_1,\dots)$, with ghost components $\mathrm w_q(\xi)=\sum_{k\le q}p^k\xi_k^{p^{q-k}}$, and $W_m(S)$ the ring of vectors of length $m$. We use the following standard facts \cite[Ch.~II, \S6]{SerreLF}.
\begin{enumerate}
\item[(W1)] $(\xi+\eta)_k=\xi_k+\eta_k+R_k(\xi_{<k},\eta_{<k})$ with $R_k\in\Z[\xi_{<k},\eta_{<k}]$, and $(\xi+\eta)_k$ is isobaric of weight $p^k$ when $\xi_i,\eta_i$ have weight $p^i$; the same holds for $-\xi$. $\mathrm w_q$ is additive.
\item[(W2)] If $pS=0$, then $F(\xi)=(\xi_k^p)_k$ is a ring endomorphism of $W(S)$ and $W_m(S)$, $p\xi=V(F\xi)=(0,\xi_0^p,\xi_1^p,\dots)$, and $p^m\xi=0$ in $W_m(S)$. If $S$ is a perfect field, $F$ is bijective.
\end{enumerate}
For a ring $A$ with $pA=0$, a finite set $B$ and $m:B\to\Z_{\ge1}$, let $A[X]=A[X_{\beta,k}:\beta\in B,\ k<m_\beta]$ with $\operatorname{wt}(X_{\beta,k})=p^ke_\beta\in\N^B$, and $\operatorname{wt}(I)=\sum_{\beta,k}I_{\beta,k}p^ke_\beta$ for exponents $I$. For an $A$-algebra $S$ and $x\in\prod_\beta W_{m_\beta}(S)$, $Q(x)\in S$ is the value of $Q\in A[X]$ at the Witt coordinates of $x$, and $Q(X^{p^i})$ is $Q$ with every $X_{\beta,k}$ replaced by $X_{\beta,k}^{p^i}$.

\emph{Artin--Hasse exponentials.} Let $\mathrm{AH}(u)=\exp\bigl(\sum_{k\ge0}u^{p^k}/p^k\bigr)\in\Q[[u]]$. By Dwork's lemma \cite[Ch.~IV, \S2]{Koblitz}, $\mathrm{AH}(u)\in\Z_{(p)}[[u]]$; let $c_i\in\F_p$ be the reduction of its coefficient of $u^i$. Then $c_i=1/i!$ for $i<p$. For a ring $S$ with $pS=0$, $m\ge0$, $\xi\in W(S)$ and $\nu\in S$ with $\nu^{p^m}=0$ put
\[
 E_m(\xi,\nu)=\prod_{k<m}\ \sum_{i<p^m}c_i\,\bigl(\xi_k\nu^{p^k}\bigr)^i .
\]

\begin{lemma}\label{cm:lem:AH}
Let $pS=0$, $\nu\in S$, $\nu^{p^m}=0$ and $\xi,\eta\in W(S)$.
\begin{enumerate}
\item $E_m(\xi+\eta,\nu)=E_m(\xi,\nu)E_m(\eta,\nu)$ and $E_m(0,\nu)=1$; $E_m(\xi,\nu)$ depends only on $\xi_0,\dots,\xi_{m-1}$.
\item $m'\le m,\quad \nu^{p^{m'}}=0 \Longrightarrow E_m(\xi,\nu)=E_{m'}(\xi,\nu)$.
\item $E_m(\xi,\nu)^{p^m}=1$ and
\[
 E_m(-\xi,\nu)=E_m(\xi,\nu)^{-1}=E_m(\xi,\nu)^{p^m-1}.
\]
\item $E_m(\xi,\nu)-1\in\nu S$, and $\varphi(E_m(\xi,\nu))=E_m(W(\varphi)\xi,\varphi(\nu))$ for every ring homomorphism $\varphi:S\to S'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $R=\Z_{(p)}[\xi_k,\eta_k:k\ge0]$ and, in $R[[t]]$, $\mathcal E(\xi,t)=\prod_{k\ge0}\mathrm{AH}(\xi_kt^{p^k})$; the product converges $t$-adically. In $(R\otimes\Q)[[t]]$,
\[
 \log\mathcal E(\xi,t)=\sum_{k\ge0}\sum_{r\ge0}\frac{\xi_k^{p^r}t^{p^{k+r}}}{p^r}=\sum_{q\ge0}\frac{t^{p^q}}{p^q}\sum_{k\le q}p^k\xi_k^{p^{q-k}}=\sum_{q\ge0}\frac{\mathrm w_q(\xi)}{p^q}t^{p^q},
\]
so $\mathcal E(\xi+\eta,t)=\mathcal E(\xi,t)\mathcal E(\eta,t)$ by (W1); both sides lie in $R[[t]]$. Apply the ring homomorphism $R[[t]]\to R[t]/(t^{p^m})\to S$ which reduces $\Z_{(p)}\to\F_p$, sends $\xi_k,\eta_k$ to the coordinates of the given vectors and $t\mapsto\nu$; the second map is defined since $\nu^{p^m}=0$. The factor $k$ of $\mathcal E(\xi,t)$ maps to $\sum_ic_i(\xi_k\nu^{p^k})^i$; the terms with $i\ge p^m$, and all factors with $k\ge m$, contain $\nu^{p^m}$.

This gives the identity. Since $\mathrm{AH}(0)=1$, $c_0=1$, so every factor of $E_m(0,\nu)$ is $c_0=1$; and only $\xi_0,\dots,\xi_{m-1}$ occur in $E_m(\xi,\nu)$.
(2) In $E_m$, the factors $k\ge m'$ are $1$ and the terms $i\ge p^{m'}$ vanish.
(3) By (1), $E_m(\xi,\nu)^{p^m}=E_m(p^m\xi,\nu)$, and $p^m\xi$ has $\xi$-coordinates $0$ below $m$ by (W2); and
\[
 E_m(-\xi,\nu)E_m(\xi,\nu)=E_m(0,\nu)=1.
\]
(4) $c_0=1$, every other term contains $\nu$; the second assertion holds since the $c_i$ lie in the prime field.
\end{proof}

\emph{Characters.} A \emph{character} is $T\in A[X]$ with $T(0)=1$ and
\[
 T(x+x')=T(x)\,T(x')\qquad\text{for every $A$-algebra $S$ and } x,x'\in\textstyle\prod_\beta W_{m_\beta}(S).
\]
Taking $S=A[X,X']$ and the generic vectors, this is one identity in $A[X,X']$. For a character $T=\sum_IT_IX^I$ and $w\in\N^B$ let $\mathcal G_T(w)\subset A$ be the additive group generated by the $T_I$ with $\operatorname{wt}(I)=w$.

\begin{lemma}\label{cm:lem:charbasic}
Let $T$ be a character.
\begin{enumerate}
\item $1\in\mathcal G_T(0)$ and $\mathcal G_T(w)\mathcal G_T(w')\subset\mathcal G_T(w+w')$. The polynomials $Q\in A[X]$ with $Q_I\in\mathcal G_T(\operatorname{wt}I)$ for all $I$ form a subring $\mathcal P_T$.
\item $\nu_\beta=T_{e_{\beta,0}}$ satisfies $\nu_\beta^{p^{m_\beta}}=0$, and $T_{e_{\beta,k}}=\nu_\beta^{p^k}$ for $k<m_\beta$.
\item If $\nu\in A$ and $\nu^{p^{m_\beta}}=0$, then $E_{m_\beta}(F^iX_\beta,\nu)=E_{m_\beta}(X_\beta,\nu)(X^{p^i})$ is a character for every $i\ge0$; products of characters are characters.
\item If $T_{e_{\beta,k}}=0$ for all $\beta,k$, then $T=T'(X^p)$ for a character $T'$ with $T'_I=T_{pI}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $T_0=1$. Comparing the coefficients of $X^IX'^{I'}$ in $T(X+X')=T(X)T(X')$ gives $T_IT_{I'}=\sum_Js_{I,I',J}T_J$ with integers $s_{I,I',J}$, which vanish unless $\operatorname{wt}J=\operatorname{wt}I+\operatorname{wt}I'$ by (W1). The second assertion follows since $\operatorname{wt}$ is additive.

(2) Let $S=A[t]$ and $x\in\prod W_{m_\gamma}(S)$ with $x_{\beta,0}=t$ and all other coordinates $0$. Write $T(x)=1+\sum_{r\ge1}a_rt^r$, $a_1=\nu_\beta$. By (W2), $p^kx$ has the single nonzero coordinate $x_{\beta,k}=t^{p^k}$, so for $k<m_\beta$
\[
 1+T_{e_{\beta,k}}t^{p^k}+\sum_{r\ge2}(\ast)\,t^{rp^k}=T(p^kx)=T(x)^{p^k}=1+\sum_{r\ge1}a_r^{p^k}t^{rp^k},
\]
using $pS=0$; hence $T_{e_{\beta,k}}=\nu_\beta^{p^k}$. For $k=m_\beta$, $p^{m_\beta}x=0$ gives $1=T(x)^{p^{m_\beta}}$ and the coefficient of $t^{p^{m_\beta}}$ gives $\nu_\beta^{p^{m_\beta}}=0$.

(3) $F$ is additive (W2), so $E_{m_\beta}(F^i(x+x')_\beta,\nu)=E_{m_\beta}(F^ix_\beta,\nu)E_{m_\beta}(F^ix'_\beta,\nu)$ by Lemma~\ref{cm:lem:AH}(1); the value at $0$ is $1$. The identity of polynomials holds since $(F^iX_\beta)_k=X_{\beta,k}^{p^i}$.

(4) Differentiate $T(X+X')=T(X)T(X')$ with respect to $X'_{\beta,k}$ and put $X'=0$. By (W1), $\partial(X+X')_{\beta,k'}/\partial X'_{\beta,k}$ at $X'=0$ is $0$ for $k'<k$ and $1$ for $k'=k$, and the right side gives $T(X)T_{e_{\beta,k}}=0$. Thus
\[
 \sum_{k'\ge k}\frac{\partial T}{\partial X_{\beta,k'}}\cdot\frac{\partial(X+X')_{\beta,k'}}{\partial X'_{\beta,k}}\Big|_{X'=0}=0\qquad(k<m_\beta),
\]
a unitriangular system; descending induction on $k$ gives $\partial T/\partial X_{\beta,k}=0$ for all $\beta,k$. Since $pA=0$ and integers prime to $p$ are units in $A$, every $I$ with $T_I\ne0$ has all entries divisible by $p$, so $T=T'(X^p)$ with $T'_I=T_{pI}$. $T'(0)=1$. Let $u,u'\in\prod W_{m_\beta}(S)$ and $S'=S[a_v,a'_v]/(a_v^p-u_v,\ a'^p_v-u'_v)$, a free $S$-module, so $S\subset S'$. With $a=(a_v)$, $a'=(a'_v)$ we have $Fa=u$, $Fa'=u'$ by (W2) and
\[
 T'(u+u')=T'(F(a+a'))=T(a+a')=T(a)T(a')=T'(u)T'(u').\qedhere
\]
\end{proof}

\begin{proposition}\label{cm:prop:charclass}
Let $T$ be a character and $M\ge0$ with $\mathcal G_T(w)=0$ whenever $w_\beta\ge p^M$ for some $\beta$. Then there are unique $n_{\beta,i}\in A$ $(\beta\in B,\ 0\le i<M)$ with $n_{\beta,i}^{p^{m_\beta}}=0$ and
\begin{equation}\label{cm:eq:charprod}
 T=\prod_{\beta\in B}\prod_{i<M}E_{m_\beta}(F^iX_\beta,n_{\beta,i}).
\end{equation}
Moreover $n_{\beta,i}\in\mathcal G_T(p^ie_\beta)$. If $\varphi:A\to A'$ is a ring homomorphism, $pA'=0$, then the family for $\varphi(T)$ (with the same $M$) is $\varphi(n_{\beta,i})$.
\end{proposition}

\begin{proof}
\emph{Uniqueness.} By Lemma~\ref{cm:lem:AH}(4), the factors of \eqref{cm:eq:charprod} have constant term $1$; the factors with $i\ge1$ lie in $A[X^p]$, and in $E_{m_\beta}(X_\beta,n)$ the coefficient of $X_{\beta,0}$ is $c_1n=n$, while no factor of index $\beta'\ne\beta$ contains $X_{\beta,0}$. Hence the coefficient of $X_{\beta,0}$ in \eqref{cm:eq:charprod} is $n_{\beta,0}$.

Given two families with the same product, $n_{\beta,0}=n'_{\beta,0}$; cancelling the factors $i=0$ (units, Lemma~\ref{cm:lem:AH}(3)) and using that $Q\mapsto Q(X^p)$ is injective, the families $(n_{\beta,i+1})_{i<M-1}$ and $(n'_{\beta,i+1})_{i<M-1}$ give the same product, and induction on $M$ applies.

\emph{Existence.} Induction on $M$. If $M=0$, then $T_I=0$ for $I\ne0$ and $T=1$. Let $M\ge1$, $\nu_\beta=T_{e_{\beta,0}}\in\mathcal G_T(e_\beta)$ and $G=\prod_\beta E_{m_\beta}(X_\beta,\nu_\beta)$, $H=\prod_\beta E_{m_\beta}(X_\beta,\nu_\beta)^{p^{m_\beta}-1}$. By Lemma~\ref{cm:lem:charbasic}(2),(3), $G$ and $H$ are characters, $GH=1$ by Lemma~\ref{cm:lem:AH}(3), and the coefficient of $X_{\beta,k}$ in $G$ is $\nu_\beta^{p^k}=T_{e_{\beta,k}}$.

Each factor $\sum_rc_r\nu_\beta^{rp^k}X_{\beta,k}^r$ of $E_{m_\beta}(X_\beta,\nu_\beta)$ lies in $\mathcal P_T$, as $\nu_\beta^{rp^k}\in\mathcal G_T(rp^ke_\beta)$; so $G,H\in\mathcal P_T$ and $TH\in\mathcal P_T$ by Lemma~\ref{cm:lem:charbasic}(1). Since the constant terms are $1$, the coefficient of $X_{\beta,k}$ in $TH$ is $T_{e_{\beta,k}}-\nu_\beta^{p^k}=0$. By Lemma~\ref{cm:lem:charbasic}(4), $TH=T'(X^p)$ for a character $T'$ with
\[
 T'_I=(TH)_{pI}\in\mathcal G_T(p\operatorname{wt}I),\qquad\text{so}\qquad \mathcal G_{T'}(w)\subset\mathcal G_T(pw).
\]
Hence $\mathcal G_{T'}(w)=0$ if $w_\beta\ge p^{M-1}$ for some $\beta$, and by induction $T'=\prod_\beta\prod_{i<M-1}E_{m_\beta}(F^iX_\beta,n'_{\beta,i})$ with
\[
 n'_{\beta,i}\in\mathcal G_{T'}(p^ie_\beta)\subset\mathcal G_T(p^{i+1}e_\beta).
\]
By Lemma~\ref{cm:lem:charbasic}(3),
\[
 T=T'(X^p)\,G=\prod_\beta\Bigl(E_{m_\beta}(X_\beta,\nu_\beta)\prod_{1\le i<M}E_{m_\beta}(F^iX_\beta,n'_{\beta,i-1})\Bigr),
\]
which is \eqref{cm:eq:charprod} with $n_{\beta,0}=\nu_\beta$, $n_{\beta,i}=n'_{\beta,i-1}$; nilpotency holds by Lemma~\ref{cm:lem:charbasic}(2).

\emph{Base change.} $\varphi(T)$ is a character, $\mathcal G_{\varphi(T)}(w)=\varphi(\mathcal G_T(w))$, and $\varphi$ applied to \eqref{cm:eq:charprod} gives a factorization of $\varphi(T)$ by Lemma~\ref{cm:lem:AH}(4); uniqueness applies.
\end{proof}

\emph{Duality.} Let $\iota$, $n_l$ and $K$ (a field of characteristic $p$) be as in \S\ref{sssec:tests}, so that $K[X]=K[X_{l,h}:l\in\iota,\ h<n_l]$ with $\operatorname{wt}(X_{l,h})=p^{h+1-n_l}$. For an exponent $a$ put $\operatorname{wt}_l(a)=\sum_ha_{l,h}p^{h+1-n_l}$, $\operatorname{wt}(a)=\sum_l\operatorname{wt}_l(a)$, $\operatorname{wt}_\omega(a)=\sum_l\omega_l\operatorname{wt}_l(a)$ and $\operatorname{wt}_S=\operatorname{wt}_{1_S}$ for $S\subset\iota$, where $1_S$ is the indicator of $S$.

Let $0<N\le p$, $\mathcal A=\{a:\operatorname{wt}(a)<N\}$, $I_N\subset K[X]$ the span of the $X^a$ with $\operatorname{wt}(a)\ge N$ (an ideal), and $\mathcal P_N$ the span of the $X^a$, $a\in\mathcal A$. For a $K$-algebra $S$ and $y\in W(S)^\iota$ put
\begin{equation}\label{cm:eq:ey}
 e(y)=\prod_{l\in\iota}\prod_{h<n_l}\ \prod_{k<n_l}\ \sum_{i<p^{n_l}}c_i\bigl(y_{l,k}^{p^h}X_{l,h}^{p^k}\bigr)^i\ \in S[X].
\end{equation}
Since $\operatorname{wt}(X_{l,h}^{p^{n_l-h}})=p\ge N$, $X_{l,h}^{p^{n_l}}\in I_N$, and modulo $I_N\otimes S$
\[
 e(y)\equiv\prod_{l,h}E_{n_l}\bigl(F^hy_l,X_{l,h}\bigr),\qquad e(y)e(y')\equiv e(y+y')
\]
by Lemma~\ref{cm:lem:AH}(1) applied in $S[X]/(I_N\otimes S)$. For $P\in\mathcal P_N$ and $y\in W(K)^\iota$ let $\tau_yP=P(y+\mathbf X)\in\mathcal P_N$ be the Witt translate of \S\ref{sssec:tests}; $\tau_y$ is bijective on $\mathcal P_N$ (proof of Lemma~\ref{cm:lem:wittcount}).

\begin{lemma}[Duality]\label{cm:lem:duality}
There is a surjective linear map $\pi_N:K[X]\to\mathcal P_N^*$ with kernel $I_N$ such that:
\begin{enumerate}
\item[(Du1)] for every set $\Sigma\subset\R^\iota$,
\[
 \pi_N\bigl(\operatorname{span}\{X^a:(\operatorname{wt}_l(a))_l\in\Sigma\}\bigr)=\text{the annihilator of }\operatorname{span}\{X^b\in\mathcal P_N:(\operatorname{wt}_l(b))_l\notin\Sigma\};
\]
\item[(Du2)] $\pi_N(e(y)\varphi)=\pi_N(\varphi)\circ\tau_y$ for $y\in W(K)^\iota$ and $\varphi\in K[X]$.
\end{enumerate}
Consequently the $\pi_N(X^a)$, $a\in\mathcal A$, form a basis of $\mathcal P_N^*$, and for $y\in W(K)^\iota$, $\emptyset\ne S\subset\iota$, $c\in\R$, $\omega:\iota\to\R_{\ge0}$ and $\gamma\in\R$:
\begin{enumerate}
\item[(Du3)] $\pi_N\bigl(e(y)\cdot\operatorname{span}\{X^a:\operatorname{wt}_S(a)\le c\}\bigr)$ is the annihilator of\\ $\{P\in\mathcal P_N:\ \text{the order of $P$ on $S$ at $y$ is }>c\}$;
\item[(Du4)] $\pi_N\bigl(\operatorname{span}\{X^a:\operatorname{wt}_\omega(a)\ge\gamma N\}\bigr)=\Lambda_N(\mathrm C(\omega,\gamma))$ (Definition~\ref{def:lengthp}).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The polynomials $Q_a$.} Let $Z=(Z_{l,h})$ be the generic point, $Z_l\in W(K[Z])$ with coordinates $Z_{l,h}$ $(h<n_l)$ and $0$ above, and identify $K[Z]$ with $K[X]$ by $Z_{l,h}\mapsto X_{l,h}$. Write $e(Z)=\sum_aQ_a(Z)X^a$. Expanding \eqref{cm:eq:ey}, $Q_a$ is the sum over all decompositions $a_{l,h}=\sum_{k<n_l}r_{l,h,k}p^k$, $0\le r_{l,h,k}<p^{n_l}$, of
\[
 \prod_{l,h,k}c_{r_{l,h,k}}\,Z_{l,k}^{\,p^hr_{l,h,k}} .
\]
Since $\operatorname{wt}(Z_{l,k}^{p^hr})=p^{h+k+1-n_l}r=\operatorname{wt}(X_{l,h}^{p^kr})$, every monomial of $Q_a$ has the $l$-weights of $a$. Let $a\in\mathcal A$. Then $a_{l,h}p^{h+1-n_l}<N\le p$, so $a_{l,h}<p^{n_l-h}$, and $a_{l,h}=\sum_{k<n_l-h}d_{l,h,k}p^k$ with digits $0\le d_{l,h,k}<p$. Put
\[
 b(a)_{l,k}=\sum_{h<n_l-k}d_{l,h,k}\,p^h .
\]
Since $b_{l,k}<p^{n_l-k}$ for every monomial $Z^b\in\mathcal P_N$, base-$p$ digits show that $a\mapsto b(a)$ is a bijection from $\mathcal A$ onto the exponents of the monomials of $\mathcal P_N$, preserving $l$-weights. The decomposition $r=d$ contributes $\kappa_aZ^{b(a)}$ with
\[
 \kappa_a=\prod c_{d_{l,h,k}}=\prod1/d_{l,h,k}!\ne0.
\]

For any other decomposition $r$ of $a$, let $k_0$ be the least $k$ with $r_{l,h,k}\ne d_{l,h,k}$ for some $(l,h)$. For such $(l,h)$, $\sum_{k\le k_0}r_{l,h,k}p^k\equiv\sum_{k\le k_0}d_{l,h,k}p^k\pmod{p^{k_0+1}}$ gives $r_{l,h,k_0}\equiv d_{l,h,k_0}\pmod p$, hence $r_{l,h,k_0}>d_{l,h,k_0}$.

So its monomial $Z^{b'}$ has $b'_{l,k}=b(a)_{l,k}$ for $k<k_0$, $b'_{l,k_0}\ge b(a)_{l,k_0}$ for all $l$, with strict inequality for some $l$. Order the exponents lexicographically by $(b_{l,0})_l,(b_{l,1})_l,\dots$. Then
\[
 Q_a\in\kappa_aZ^{b(a)}+\operatorname{span}\{Z^{b'}\in\mathcal P_N:\ b'>b(a),\ (\operatorname{wt}_l b')_l=(\operatorname{wt}_l a)_l\}\qquad(a\in\mathcal A),
\]
so $(Q_a)_{a\in\mathcal A}$ is a basis of $\mathcal P_N$, and for each $u\in\R^\iota$ the $Q_a$ with $(\operatorname{wt}_la)_l=u$ form a basis of the span of the monomials of $\mathcal P_N$ with $l$-weights $u$.

\emph{Definition of $\pi_N$.} Let $(Q_a^*)_{a\in\mathcal A}$ be the dual basis, and $\pi_N(X^a)=Q_a^*$ for $a\in\mathcal A$, $\pi_N(X^a)=0$ otherwise. Write $\langle\varphi,P\rangle=\pi_N(\varphi)(P)$ and extend it $S$-bilinearly to $S[X]\times(\mathcal P_N\otimes S)$. Surjectivity, the kernel and (Du1) follow from the two basis properties of the $Q_a$.

For a $K$-algebra $S$ and $z\in W(S)^\iota$, $e(z)=\sum_aQ_a(z)X^a$, and $P=\sum_{a\in\mathcal A}\langle X^a,P\rangle Q_a$ gives
\begin{equation}\label{cm:eq:evalpair}
 \langle e(z),P\rangle=\sum_{a\in\mathcal A}Q_a(z)\langle X^a,P\rangle=P(z)\qquad(P\in\mathcal P_N).
\end{equation}

\emph{(Du2).} Let $y\in W(K)^\iota$ and $P\in\mathcal P_N$. In $K[Z][X]$, $e(y)e(Z)-e(y+Z)\in I_N\otimes K[Z]$, and $I_N$ is an ideal, so by \eqref{cm:eq:evalpair} with $z=y+Z$ and $z=Z$
\[
 \sum_{a\in\mathcal A}Q_a(Z)\,\langle e(y)X^a,P\rangle=\langle e(y)e(Z),P\rangle=P(y+Z)=(\tau_yP)(Z)=\sum_{a\in\mathcal A}Q_a(Z)\,\langle X^a,\tau_yP\rangle .
\]
The $Q_a$ are linearly independent, so $\langle e(y)X^a,P\rangle=\langle X^a,\tau_yP\rangle$ for $a\in\mathcal A$; for $a\notin\mathcal A$ both sides vanish, as $e(y)X^a\in I_N$. Linearity gives (Du2).

\emph{(Du3), (Du4).} Let $G_{>c}=\operatorname{span}\{X^b\in\mathcal P_N:\operatorname{wt}_S(b)>c\}$. By (Du1) with $\Sigma=\{u:\sum_{l\in S}u_l\le c\}$ and by (Du2),
\[
 \pi_N\bigl(e(y)\cdot\operatorname{span}\{X^a:\operatorname{wt}_S(a)\le c\}\bigr)=\{\psi\circ\tau_y:\ \psi|_{G_{>c}}=0\}=\text{the annihilator of }\tau_y^{-1}(G_{>c}),
\]
and $\tau_y^{-1}(G_{>c})$ is the set of $P$ whose order on $S$ at $y$ is $>c$. (Du4) is (Du1) with $\Sigma=\{u:\sum_l\omega_lu_l\ge\gamma N\}$ and Definition~\ref{def:lengthp}.
\end{proof}

\subsection{Gaussian measures and parameters}\label{cm:sss:gauss}
We construct the Gaussian parameters at scale $\sigma$ (Lemma~\ref{cm:lem:params}). The comparison in \S\ref{cm:sss:model} uses this measure. For $\kappa>0$ let $\gamma_{j,\kappa}$ be the centred Gaussian measure on $(\R^2)^{\mathcal B_0}$ under which the $2b$ coordinates $\omega_\beta^{(1)},\omega_\beta^{(2)}$ are independent and $\omega_\beta^{(i)}$ has variance $(j_\beta+1)\kappa$. Its density is
\begin{equation}\label{cm:eq:density}
 \phi_{j,\kappa}(\omega)=\prod_{\beta}\frac1{2\pi(j_\beta+1)\kappa}\exp\Bigl(-\frac{(\omega_\beta^{(1)})^2+(\omega_\beta^{(2)})^2}{2(j_\beta+1)\kappa}\Bigr).
\end{equation}
For $A\in\R$ let $\mathbf a_A\in(\R^2)^{\mathcal B_0}$ be the point with $\omega_\beta=(A,0)$ for all $\beta$. By \eqref{cm:eq:density}, for $\sigma>0$,
\begin{equation}\label{cm:eq:densscale}
 \phi_{j,\sigma^2}(\mathbf a_{A\sigma})=\sigma^{-2b}\phi_{j,1}(\mathbf a_A),\qquad \phi_{j,1}(\mathbf a_A)\ge\Bigl(\frac{e^{-A^2/2}}{2\pi n}\Bigr)^b ,
\end{equation}
the inequality because $1\le j_\beta+1\le n$ gives $\frac1{2\pi(j_\beta+1)}\ge\frac1{2\pi n}$ and $e^{-A^2/(2(j_\beta+1))}\ge e^{-A^2/2}$.

\begin{lemma}\label{cm:lem:gaussdensity}
Let $\kappa>0$, $0<\varepsilon\le\frac1{100(b+1)}$, $A\ge0$, $N\ge0$ with $AN=\varepsilon\kappa$ and $N^2\le\varepsilon^2\kappa$. If $|\omega_\beta^{(1)}-A|\le4N$ and $|\omega_\beta^{(2)}|\le4N$ for all $\beta$, then
\[
 |\phi_{j,\kappa}(\omega)-\phi_{j,\kappa}(\mathbf a_A)|\le10b\varepsilon\,\phi_{j,\kappa}(\mathbf a_A).
\]
\end{lemma}

\begin{proof}
Write
\[
 v_\beta=(j_\beta+1)\kappa\ge\kappa,\qquad x=\omega_\beta^{(1)}-A,\qquad y=\omega_\beta^{(2)}.
\]
By \eqref{cm:eq:density}, $\phi_{j,\kappa}(\omega)=\phi_{j,\kappa}(\mathbf a_A)e^{\sum_\beta t_\beta}$ with
\[
 t_\beta=-\frac{(A+x)^2-A^2+y^2}{2v_\beta}=-\frac{2Ax+x^2+y^2}{2v_\beta}.
\]
Now $|2Ax|\le8AN=8\varepsilon\kappa$ and $x^2+y^2\le32N^2\le32\varepsilon^2\kappa\le\frac{32}{100}\varepsilon\kappa$, hence $|t_\beta|\le\frac{(8+0.32)\varepsilon\kappa}{2\kappa}\le5\varepsilon$. Put $t=\sum_\beta t_\beta$; then $|t|\le5b\varepsilon\le\frac1{20}$, and $|e^t-1|\le2|t|\le10b\varepsilon$ for $|t|\le1$.
\end{proof}

\begin{lemma}\label{cm:lem:gaussint}
Let $\kappa>0$, $\varrho,\eta\in\R$ and $S\subset(\R^2)^{\mathcal B_0}$ measurable with $\operatorname{vol}(S)<\infty$ and $|\phi_{j,\kappa}-\varrho|\le\eta$ on $S$. Then $|\gamma_{j,\kappa}(S)-\varrho\operatorname{vol}(S)|\le\eta\operatorname{vol}(S)$.
\end{lemma}

\begin{proof}
$\gamma_{j,\kappa}(S)-\varrho\operatorname{vol}(S)=\int_S(\phi_{j,\kappa}-\varrho)\,d\!\operatorname{vol}$, and the integrand is bounded by $\eta$ in absolute value.
\end{proof}

\begin{lemma}\label{cm:lem:gausstail}
For $\kappa,R>0$: $\gamma_{j,\kappa}\{\omega:\ \exists\beta,\ \omega_\beta^{(2)}\ge R\}\le\kappa R^{-2}\sum_\beta(j_\beta+1)$.
\end{lemma}

\begin{proof}
By Chebyshev's inequality,
\[
 \gamma_{j,\kappa}\{\omega_\beta^{(2)}\ge R\}\le\gamma_{j,\kappa}\{|\omega_\beta^{(2)}|\ge R\}\le(j_\beta+1)\kappa/R^2.
\]
Sum over $\beta$.
\end{proof}

\emph{Parameter tuples.} A parameter tuple is $P=(A,N,\Delta,R,\varepsilon,r,s)\in\R^7$. Put
\[
 \mathrm{Box}_P=\bigl\{\omega:\ A\le\omega_\beta^{(1)}+\omega_\beta^{(2)}<A+\Delta\ \ (\beta\in\mathcal B_0)\bigr\},
\]
and for $G\subset\R^{\mathcal B_0}$
\[
 G^{(2)}_P=\mathrm{Box}_P\cap\{\omega:\ (\omega_\beta^{(2)})_\beta\in G\},\qquad G^{(1)}_P=\mathrm{Box}_P\cap\{\omega:\ (A+\Delta-\omega_\beta^{(1)})_\beta\in G\}.
\]

\begin{definition}
Let $\kappa>0$. A parameter tuple $P$ is \emph{valid at $(j,\kappa)$} if
\begin{enumerate}
\item[(Par1)] $\varepsilon>0$, $100(b+1)\varepsilon\le1$, $\Delta=\varepsilon N$, $8\le\varepsilon\Delta$, $A>0$, $5N\le R$ and $r>0$;
\item[(Par2)] for every measurable $G\subset[0,4N]^{\mathcal B_0}$ and $G'\in\{G^{(1)}_P,G^{(2)}_P\}$,
\[
 \bigl|\gamma_{j,\kappa}(G')-r\operatorname{vol}(G)\bigr|\le10b\varepsilon\,r\operatorname{vol}(G);
\]
\item[(Par3)] $\gamma_{j,\kappa}\{\omega:\ \exists\beta,\ \omega_\beta^{(2)}\ge R\}\le\varepsilon^2r\Delta^b$;
\item[(Par4)] $0\le s\le\frac{A+\Delta}{j_\beta+1}-5N-15$ for all $\beta$, and $e^{-s^2/(4\kappa)}(3N)^b\le\varepsilon^2\Delta^b$.
\end{enumerate}
\end{definition}

Validity implies $\varepsilon\le1$, $b\varepsilon\le\frac1{100}$, $\Delta\ge8$ and $N=\Delta/\varepsilon>0$.

\begin{lemma}\label{cm:lem:cellvol}
Let $\Delta\ge0$ and $G\subset\R^{\mathcal B_0}$ measurable. Then
\[
 \operatorname{vol}(G^{(1)}_P)=\operatorname{vol}(G^{(2)}_P)=\Delta^b\operatorname{vol}(G).
\]
\end{lemma}

\begin{proof}
The maps $(u_1,u_2)\mapsto(u_1+u_2,u_2)$ and $(u_1,u_2)\mapsto(A+\Delta-u_1,\ u_1+u_2)$ of $\R^2$ preserve area. Apply them in each factor: $G^{(2)}_P$ becomes $[A,A+\Delta)^{\mathcal B_0}\times G$ and $G^{(1)}_P$ becomes $G\times[A,A+\Delta)^{\mathcal B_0}$, up to the order of factors.
\end{proof}

\begin{lemma}[Gaussian parameters]\label{cm:lem:params}
Let $n\ge1$, $j_\beta+1\le n$ for all $\beta$, and $0<\varepsilon$ with $100(b+1)\varepsilon\le1$. Put
\begin{gather*}
 A_*=4n\max\Bigl(5,\sqrt{(b+2)\log\tfrac1\varepsilon+b\log3}\Bigr),\qquad\nu=\frac\varepsilon{A_*},\qquad c_g=\Bigl(\frac{e^{-A_*^2/2}}{2\pi n}\Bigr)^b(\varepsilon\nu)^b,\\ c_*=c_g\Bigl(\frac\nu b\Bigr)^b,\qquad
 \rho_g=\max\Bigl(5\nu,\ \sqrt{\frac{bn}{\varepsilon^2c_g(\varepsilon\nu)^b}}\Bigr),\qquad \sigma_1=\max\Bigl(3,\ \frac8{\varepsilon^2\nu}\Bigr).
\end{gather*}
Then $A_*\ge20n\ge1$, $c_*>0$, and for every $\sigma\ge\sigma_1$ there is a parameter tuple $P$ valid at $(j,\sigma^2)$ with
\[
 A=A_*\sigma,\qquad N=\nu\sigma,\qquad R=\rho_g\sigma,\qquad \varepsilon(P)=\varepsilon,\qquad c_*\le r\operatorname{vol}(B_N),
\]
where $B_N=\{x\in\R^{\mathcal B_0}:x\ge0,\ \sum_\beta x_\beta<N\}$.
\end{lemma}

\begin{proof}
\emph{The constant $A_*$.} Put $X=(b+2)\log\frac1\varepsilon+b\log3\ge0$ and $\mathsf M=A_*/(4n)=\max(5,\sqrt X)$. Then $A_*\ge20n$ and $\mathsf M^2\ge X$, so
\begin{equation}\label{cm:eq:Astar}
 e^{-(A_*/(4n))^2}3^b=e^{-\mathsf M^2}3^b\le e^{-X}3^b=\varepsilon^{b+2}.
\end{equation}
Also $\nu\le\varepsilon\le1$, since $A_*\ge1$.

\emph{The tuple.} Let $\sigma\ge\sigma_1$ and $\kappa=\sigma^2$. Put
\[
 P=\Bigl(A_*\sigma,\ \nu\sigma,\ \varepsilon\nu\sigma,\ \rho_g\sigma,\ \varepsilon,\ \phi_{j,\kappa}(\mathbf a_{A_*\sigma})(\varepsilon\nu\sigma)^b,\ \frac{A_*\sigma}{2n}\Bigr).
\]
Write $c=\phi_{j,1}(\mathbf a_{A_*})(\varepsilon\nu)^b$. By \eqref{cm:eq:densscale},
\begin{equation}\label{cm:eq:rsigma}
 r\sigma^b=c\ge c_g>0,\qquad r\Delta^b=c(\varepsilon\nu)^b .
\end{equation}

\emph{(Par1).} $\Delta=\varepsilon N$ by definition; $\varepsilon\Delta=\varepsilon^2\nu\sigma\ge8$ by $\sigma\ge8/(\varepsilon^2\nu)$; $5N=5\nu\sigma\le\rho_g\sigma=R$; $A>0$, $r>0$.

\emph{(Par2).} Let $G\subset[0,4N]^{\mathcal B_0}$ be measurable and $\omega\in G^{(2)}_P$. Then $0\le\omega_\beta^{(2)}\le4N$ and $\omega_\beta^{(1)}\in[A-4N,A+\Delta)$; since $\Delta\le N$, $|\omega_\beta^{(1)}-A|\le4N$. If $\omega\in G^{(1)}_P$, then $\omega_\beta^{(1)}\in[A+\Delta-4N,A+\Delta]$ and
\[
 \omega_\beta^{(2)}\in[A-\omega_\beta^{(1)},A+\Delta-\omega_\beta^{(1)})\subset[-\Delta,4N],
\]
so again $|\omega_\beta^{(1)}-A|\le4N$ and $|\omega_\beta^{(2)}|\le4N$.

The hypotheses of Lemma~\ref{cm:lem:gaussdensity} hold: $AN=A_*\nu\sigma^2=\varepsilon\kappa$ and $N^2=\nu^2\sigma^2\le\varepsilon^2\kappa$. Lemmas~\ref{cm:lem:gaussdensity}, \ref{cm:lem:gaussint} with $\varrho=\phi_{j,\kappa}(\mathbf a_A)$, $\eta=10b\varepsilon\varrho$, and Lemma~\ref{cm:lem:cellvol} give, for $G'\in\{G^{(1)}_P,G^{(2)}_P\}$,
\[
 |\gamma_{j,\kappa}(G')-\varrho\Delta^b\operatorname{vol}(G)|\le10b\varepsilon\varrho\Delta^b\operatorname{vol}(G),\qquad \varrho\Delta^b=r .
\]

\emph{(Par3).} By Lemma~\ref{cm:lem:gausstail}, $\sum_\beta(j_\beta+1)\le bn$, the definition of $\rho_g$ and \eqref{cm:eq:rsigma},
\[
 \gamma_{j,\kappa}\{\exists\beta:\omega_\beta^{(2)}\ge R\}\le\frac{bn\sigma^2}{\rho_g^2\sigma^2}\le\varepsilon^2c_g(\varepsilon\nu)^b\le\varepsilon^2c(\varepsilon\nu)^b=\varepsilon^2r\Delta^b .
\]

\emph{(Par4).} Since $A_*\ge20n$, $5\sigma\le\frac{A_*\sigma}{4n}$; since $N\le\sigma$ and $\sigma\ge3$, $5N+15\le10\sigma\le\frac{A_*\sigma}{2n}$. As $j_\beta+1\le n$,
\[
 s=\frac{A_*\sigma}{2n}=\frac{A_*\sigma}n-\frac{A_*\sigma}{2n}\le\frac{A+\Delta}{j_\beta+1}-5N-15 .
\]
Moreover $s^2/(4\kappa)=(A_*/(4n))^2$, so by \eqref{cm:eq:Astar},
\[
 e^{-s^2/(4\kappa)}(3N)^b\le\varepsilon^{b+2}N^b=\varepsilon^2\Delta^b.
\]

\emph{The volume.} $B_N$ contains $[0,N/b)^{\mathcal B_0}$, so $\operatorname{vol}(B_N)\ge(N/b)^b$ and, by \eqref{cm:eq:rsigma},
\[
 r\operatorname{vol}(B_N)\ge r\sigma^b(\nu/b)^b=c(\nu/b)^b\ge c_g(\nu/b)^b=c_* .\qedhere
\]
\end{proof}

\subsection{Lattice points in simplices}\label{cm:sss:simplex}
Using the notation of \S\ref{ss:compare}, we compare numbers of lattice points in the regions
\[
 B(\tau,c,N)=\Bigl\{x\in\R^{\mathcal B_0}:\ x\ge0,\ \sum_\beta x_\beta<N,\ \sum_\beta\tau_\beta x_\beta\le c\Bigr\},\qquad B_N=B(0,0,N),
\]
with their volumes ($\tau:\mathcal B_0\to\R$, $c\in\R$, $N>0$). Note $B(0,c,N)=B_N$ for $c\ge0$.

\begin{lemma}\label{cm:lem:shift}
Let $\beta_0\in\mathcal B_0$, $t\ge0$, $N'\ge0$, $c'\le c+\tau_{\beta_0}t$ and $N'\le N+t$. Then
\[
 \operatorname{vol}B(\tau,c',N')\le\operatorname{vol}B(\tau,c,N)+tN'^{\,b-1}.
\]
\end{lemma}

\begin{proof}
Let $x\in B(\tau,c',N')$; then $0\le x_\beta<N'$ for all $\beta$. If $x_{\beta_0}\le t$, then $x$ lies in the box $\{0\le x_{\beta_0}\le t,\ 0\le x_\beta\le N'\ (\beta\ne\beta_0)\}$ of volume $tN'^{\,b-1}$. Otherwise $x'=x-te_{\beta_0}\ge0$ and
\[
 \sum_\beta x'_\beta<N'-t\le N,\qquad \sum_\beta\tau_\beta x'_\beta\le c'-\tau_{\beta_0}t\le c,
\]
so $x\in B(\tau,c,N)+te_{\beta_0}$, a translate of volume $\operatorname{vol}B(\tau,c,N)$.
\end{proof}

\begin{lemma}\label{cm:lem:simplexvol}
Let $0<N$ and $0\le s\le N$. Then
\[
 \operatorname{vol}B_{N+s}\le\Bigl(1+(2b)^b\frac sN\Bigr)\operatorname{vol}B_N,
\]
and if $0\le\tau\le1$ and $\tau_{\beta_0}\ge\frac12$ for some $\beta_0$, then for all $c$
\[
 \operatorname{vol}B(\tau,c+s,N+s)\le\operatorname{vol}B(\tau,c,N)+(2b)^b\frac sN\operatorname{vol}B_N .
\]
\end{lemma}

\begin{proof}
First, $2s(N+s)^{b-1}\le(2b)^b\frac sN\operatorname{vol}B_N$: indeed $(N+s)^{b-1}\le(2N)^{b-1}$ and $\operatorname{vol}B_N\ge(N/b)^b$, so
\[
 2s(N+s)^{b-1}\le2s(2N)^{b-1}=\frac sN(2N)^b=(2b)^b\frac sN\Bigl(\frac Nb\Bigr)^b\le(2b)^b\frac sN\operatorname{vol}B_N .
\]
Apply Lemma~\ref{cm:lem:shift} with $t=2s$, $N'=N+s$: for the first assertion with $\tau=0$, $c=c'=0$; for the second with $c'=c+s\le c+\tau_{\beta_0}\cdot2s$.
\end{proof}

\begin{lemma}\label{cm:lem:latcount}
Let $w:\mathcal B_0\to[1,\infty)$, $\Pi_w=\prod_\beta w_\beta$, and $\mathcal Z_w(\tau,c,N)=\{a\in\N^{\mathcal B_0}:(a_\beta/w_\beta)_\beta\in B(\tau,c,N)\}$. If $\tau\ge0$, then $\Pi_w\operatorname{vol}B(\tau,c,N)\le\#\mathcal Z_w(\tau,c,N)$. \[
 0\le\tau\le1 \Longrightarrow \#\mathcal Z_w(\tau,c,N)\le\Pi_w\operatorname{vol}B(\tau,c+b,N+b).
\]
\end{lemma}

\begin{proof}
For $a\in\N^{\mathcal B_0}$ let $Q_a=\prod_\beta[a_\beta/w_\beta,(a_\beta+1)/w_\beta)$; the $Q_a$ are pairwise disjoint of volume $\Pi_w^{-1}$. If $x\in B(\tau,c,N)$, let $a_\beta=\lfloor x_\beta w_\beta\rfloor$; then $x\in Q_a$ and $a_\beta/w_\beta\le x_\beta$, so $a\in\mathcal Z_w(\tau,c,N)$ when $\tau\ge0$. Hence $B(\tau,c,N)\subset\bigcup_{a\in\mathcal Z_w}Q_a$, which is the lower bound.

Conversely, if $a\in\mathcal Z_w(\tau,c,N)$ and $x\in Q_a$, then $a_\beta/w_\beta\le x_\beta<a_\beta/w_\beta+1$, so
\[
 \sum_\beta x_\beta<N+b,\qquad \sum_\beta\tau_\beta x_\beta\le\sum_\beta\tau_\beta\frac{a_\beta}{w_\beta}+b\le c+b
\]
when $0\le\tau\le1$; hence $\bigcup_{a\in\mathcal Z_w}Q_a\subset B(\tau,c+b,N+b)$.
\end{proof}

\begin{corollary}\label{cm:cor:moncount}
Let $N>0$ and $\varepsilon>0$ with $1\le\varepsilon N$ and $b\varepsilon\le1$. Then, with $D$ as in \eqref{cm:eq:Dcount},
\[
 \Pi_w\operatorname{vol}B_N\le D\le\bigl(1+b(2b)^b\varepsilon\bigr)\Pi_w\operatorname{vol}B_N .
\]
\end{corollary}

\begin{proof}
By \eqref{cm:eq:Dcount}, $D=\#\mathcal Z_w(0,0,N)$. Lemma~\ref{cm:lem:latcount} gives $\Pi_w\operatorname{vol}B_N\le D\le\Pi_w\operatorname{vol}B_{N+b}$. Since $b/N\le b\varepsilon\le1$, Lemma~\ref{cm:lem:simplexvol} with $s=b\le N$ gives $\operatorname{vol}B_{N+b}\le(1+(2b)^bb\varepsilon)\operatorname{vol}B_N$.
\end{proof}

\subsection{Comparison data and the counting comparison}\label{cm:sss:data}
Using the notation of \S\ref{sssec:tests}, we compare relative dimensions of expressions in a lattice with lengths of spaces of polynomials, given a common model lattice in which the atoms on both sides are close. Fix $N>0$, let $\Sigma_N$ be the lattice of subspaces of $\mathcal P_N^*$, with sum and intersection, and for $\Lambda,\Lambda'\in\Sigma_N$ put
\[
 \ell(\Lambda,\Lambda')=\frac{\dim(\Lambda+\Lambda')-\dim\Lambda'}{D}\in[0,1],\qquad D=\dim\mathcal P_N .
\]
By Definition~\ref{def:lengthp}, $\ell_N(\mathsf x,\mathsf x')=\ell(\Lambda_N(\mathsf x),\Lambda_N(\mathsf x'))$, and $\Lambda_N(\mathsf x)$ is the evaluation of $\mathsf x$ at the atoms $\Lambda_N(\mathsf a)$ with $\vee\mapsto+$, $\wedge\mapsto\cap$.

\begin{lemma}[Counting comparison]\label{cm:lem:countcmp}
Let $(L,\lambda)$, $(L',\lambda')$ be lattices with monotone modular functions, $O\le M$ in $L$, $m=\lambda(M)-\lambda(O)$ and $e\ge0$. Let $f:L\to L'$ be an $(O,M,\lambda(O),e)$-restriction, $g:\Sigma_N\to L'$ and $v\in\R$ with
\begin{equation}\label{cm:eq:gprops}
 g(\Lambda+\Lambda')=g(\Lambda)\vee g(\Lambda'),\qquad g(\Lambda\cap\Lambda')=g(\Lambda)\wedge g(\Lambda'),\qquad \lambda'(g(\Lambda))=v\dim\Lambda,\qquad |Dv-m|\le e .
\end{equation}
Let $\alpha$ be a set, $Z:\alpha\to L$, $\Lambda:\alpha\to\Sigma_N$, and let $\mathsf x,\mathsf y$ be expressions over $\alpha$ satisfying
\[
 O\le Z_a\le M,\qquad \mathrm d\bigl(f(Z_a),g(\Lambda_a)\bigr)\le e .
\]
Then
\[
 \bigl|\operatorname{rel}(\mathsf x(Z),\mathsf y(Z))-m\,\ell(\mathsf x(\Lambda),\mathsf y(\Lambda))\bigr|\le6\bigl(|\mathsf x|+|\mathsf y|\bigr)e .
\]
\end{lemma}

\begin{proof}
Put $t_a=g(\Lambda_a)$. Lemma~\ref{cm:lem:transport} gives
\[
 \bigl|\operatorname{rel}(\mathsf x(Z),\mathsf y(Z))-\operatorname{rel}'(\mathsf x(t),\mathsf y(t))\bigr|\le5(|\mathsf x|+|\mathsf y|)e .
\]
By the first two identities of \eqref{cm:eq:gprops},
\[
 \mathsf x(t)=g(\mathsf x(\Lambda)),\qquad \mathsf y(t)=g(\mathsf y(\Lambda)).
\]
By modularity of $\lambda'$, $\operatorname{rel}'(u,u')=\lambda'(u\vee u')-\lambda'(u')$, hence, with $\Lambda_1=\mathsf x(\Lambda)$, $\Lambda_2=\mathsf y(\Lambda)$,
\[
 \operatorname{rel}'(g(\Lambda_1),g(\Lambda_2))=\lambda'(g(\Lambda_1+\Lambda_2))-\lambda'(g(\Lambda_2))=v\bigl(\dim(\Lambda_1+\Lambda_2)-\dim\Lambda_2\bigr)=vD\,\ell(\Lambda_1,\Lambda_2).
\]
Since $0\le\ell\le1$, $|vD\ell-m\ell|\le|Dv-m|\le e$. As $|\mathsf x|\ge1$, the total error is at most $(5(|\mathsf x|+|\mathsf y|)+1)e\le6(|\mathsf x|+|\mathsf y|)e$.
\end{proof}

\begin{lemma}[Total count]\label{cm:lem:totalcount}
Let $P$ be valid at $(j,\kappa)$, $V=\operatorname{vol}B_N$, and let $m\in\R$, $v\ge0$, $C_g\ge0$ with
\[
 |m-rV|\le10b\varepsilon\,rV,\qquad |\Pi_wv-r|\le C_g\varepsilon r .
\]
Then $rV\le2m$ and $|Dv-m|\le C_3\varepsilon m$, where $D=\dim\mathcal P_N$ and $C_3=2\bigl(b(2b)^b+(1+b(2b)^b)C_g+10b\bigr)$.
\end{lemma}

\begin{proof}
By (Par1), $10b\varepsilon\le\frac1{10}$, so $rV\le m+\frac1{10}rV$ and $rV\le\frac{10}9m\le2m$. By (Par1), $\varepsilon N=\Delta\ge8$ and $b\varepsilon\le1$, so Corollary~\ref{cm:cor:moncount} applies; put $C=b(2b)^b$ and $E=\varepsilon rV\le2\varepsilon m$. Lower bound: $Dv\ge\Pi_wVv\ge V(r-C_g\varepsilon r)=rV-C_gE$, and $m\le rV+10bE$, so
\[
 m-Dv\le(C_g+10b)E .
\]
Upper bound: using $\varepsilon\le1$,
\[
 Dv\le(1+C\varepsilon)V\,\Pi_wv\le(1+C\varepsilon)(rV+C_gE)\le rV+\bigl(C+(1+C)C_g\bigr)E,
\]
and $m\ge rV-10bE$, so $Dv-m\le(C+(1+C)C_g+10b)E$. Both bounds are at most $\frac{C_3}2E\le C_3\varepsilon m$.
\end{proof}

\subsection{The model of a standard realization}\label{cm:sss:model}
We state the properties of a standard realization used in the proof: the Gaussian models of its blocks and their unipotent operators (Lemma~\ref{cm:inp:glift}). From them we derive a joint cell system (Proposition~\ref{cm:inp:gauss}), the cells of the blocks (Proposition~\ref{cm:prop:cells}), an approximate action of Witt vectors compatible with Frobenius (Proposition~\ref{cm:prop:frob}, proved in \S\ref{cm:sss:frobproof}), a graded lift of the interval $[O,M]$ (Proposition~\ref{cm:prop:glift} and Corollary~\ref{cm:cor:glift}; the graded lift is constructed in \S\ref{cm:sss:gliftproof}), polynomial operators on the graded lift (Proposition~\ref{cm:prop:poly}, proved in \S\ref{cm:sss:polyproof}), the value of $l_0$ (Lemma~\ref{cm:lem:l0}), the restriction to a good box (Proposition~\ref{cm:inp:model}, proved in \S\ref{cm:sss:box}) and a comparison datum (Corollary~\ref{cm:cor:datum}). For $s,t:\mathcal B_0\to[0,\infty)$ and $c\in\R$ let
\[
 H(s,t;c)=\Bigl\{\omega\in(\R^2)^{\mathcal B_0}:\ \sum_\beta\bigl(s_\beta\omega_\beta^{(1)}+t_\beta\omega_\beta^{(2)}\bigr)\ge c\Bigr\}.
\]
Throughout, $C_g=5(13b+1)$ and
\begin{equation}\label{cm:eq:Cb}
 C_b=10^4b^2(2b)^b .
\end{equation}

\emph{Standing data.} Let $\mathfrak s$ be a scaling datum, $\sigma>0$, and $P$ a parameter tuple valid at $(j,\sigma^2)$ with
\begin{equation}
 A=A_{\mathfrak s}\sigma,\qquad N=N_{\mathfrak s}\sigma,\qquad \varepsilon=\epsilon_{\mathfrak s}\quad(\text{so }\Delta=\epsilon_{\mathfrak s}N).
\end{equation}
Let $p\ne2$ be a prime with $R+\Delta+3\le p$, let $K=\overline{\F}_p$, and let $\mathcal R^E=(E,\mathbf 1,\xi)$ be a standard realization at the scale $\sigma$ (\S\ref{ec:sss:testscale}) whose functor $\xi$, with $\zeta$, satisfies (R1)--(R7) at the parameter $\sigma^2$. Let $\mathcal U$ be the underlying space of the filtered space carrying $\mathcal R^E$, $(\mathcal U,\mathcal E_{\mathcal U})$ its dimension module of definable maps (Lemma~\ref{cm:lem:fsdim}) and $\mathfrak L=\operatorname{Sub}(\mathcal U)$ its lattice, with its normalized dimension $\lambda$, let $M,O\in\mathfrak L$ be the realizations of $\mathsf M,\mathsf O$ of \eqref{ec:eq:lift} (atoms at the point $0$, matrix $\mathbf 1$), and put $m=\lambda(M)-\lambda(O)$.

For $Y:V\times\iota\to\W$, $v\in V$, $\emptyset\ne S\subset\iota$ and $c\in\R$ let $Y_{v,S}(c)\in\mathfrak L$ be the step of $\xi$ realized at the point $Y^{\operatorname{Fr}}_v$ of Lemma~\ref{ec:inp:compare}, with weights $(1_S,0)$ and threshold $c$; thus the lifted atom $\langle\mathrm T(v,S,\theta)\rangle$ is realized as $Y_{v,S}(b_SA-\theta N)$, $b_S=\#\{\beta=(l,h):l\in S\}$ (\S\ref{ec:sss:lift}).

Here and below, for $S\subset\iota$ we also write $1_S\in\R^{\mathcal B_0}$ for $\beta=(l,h)\mapsto[l\in S]$, as in \S\ref{ec:sss:lift}, and $\mathcal T_S=\{\beta=(l,h):l\in S\}$, so $1_S=1_{\mathcal T_S}$ and $b_S=|\mathcal T_S|$.

\emph{Block datum.} By (R7) for $j=(j_\beta)_{\beta\in\mathcal B_0}$ (note $j_\beta<n$) and the jointly uniform family $E^\natural$, $E^\natural_{(\beta,\varepsilon)}=E_{(\beta^\natural,\varepsilon)}$, fix a Frobenius block datum $(\Omega_\beta,\phi_\beta,\zeta_\beta)_{\beta\in\mathcal B_0}$, with base points $o_\beta$ and unipotent operators $U_D(x)$ $(x\in\W,\ D\in\N)$ of $\Omega_\beta$, such that the closeness of (R7) holds and the blocks satisfy (B) of (R7) (Lemma~\ref{cm:inp:glift}).

It does not depend on $Y$; the data of Proposition~\ref{cm:inp:gauss} below are chosen after it, and only the constant $c_U$ of Proposition~\ref{cm:prop:frob} depends on $Y$. For $\beta\in\mathcal B_0$ and $z\in\W$ put
\begin{equation}\label{cm:eq:ybeta}
 y_\beta(z)=\xi\bigl(E,\,e_{(\beta^\natural,0)}+z\,e_{(\beta^\natural,1)},\,\delta_{j_\beta}\bigr),\qquad Y^\beta(a)=y_\beta(p^{j_\beta})_{\ge a}\quad(a\in\R),
\end{equation}
with the matrix of (R7) indexed by the single pair $(\beta^\natural,0)$ and the unit weight $\delta_{j_\beta}$, and $y'_\beta=\xi(E,e_{(\beta^\natural,1)},\delta_{j_\beta})$. Since the second component of $\beta^\natural$ is $j_\beta$, the weight of \S\ref{sssec:engine} is
\begin{equation}\label{cm:eq:varpinat}
 \varpi(s,t)=\sum_{\beta\in\mathcal B_0}\bigl(s^\natural_\beta\,\delta^{(\beta^\natural,0)}_{j_\beta}+t^\natural_\beta\,\delta^{(\beta^\natural,1)}_{j_\beta}\bigr),
\end{equation}
$\delta^{(\alpha)}_i$ the unit weight at the covector $\alpha$ and the Witt index $i$. By (R2) (restriction to the covectors $(\beta^\natural,\varepsilon)$, additivity and homogeneity in the weights), the realized point at $Y\in\W^\iota$ with weights $(s,t)$ is $\boxplus_\beta\bigl(s^\natural_\beta\cdot y_\beta(Y_l)\boxplus t^\natural_\beta\cdot y'_\beta\bigr)$ ($\beta=(l,h)$, in a fixed order of $\mathcal B_0$; $\beta^\natural$ has the same $l$).

The index $j_\beta$ carries the variance $(j_\beta+1)\sigma^2$ of $\omega^{(1)}_\beta$ and $\omega^{(2)}_\beta$ in Proposition~\ref{cm:inp:gauss}. As $1_{\mathcal T_S}^\natural=1_{\mathcal T_S}$, in particular
\begin{equation}\label{cm:eq:Yboxsum}
 Y_{v,S}(c)=\Bigl(\mathop{\boxplus}_{\beta=(l,h)\in\mathcal T_S}y_\beta\bigl(Y^{\operatorname{Fr}}_{v,l}\bigr)\Bigr)_{\ge c}\qquad(c\in\R).
\end{equation}

\begin{lemma}[Blocks]\label{cm:inp:glift}
In the standing data, for every $\beta\in\mathcal B_0$ the block datum fixed above satisfies (B) of (R7) with $\kappa=\sigma^2$: $\zeta_\beta$ is the Gaussian datum of a Gaussian model $X_\beta$ of level $j_\beta$ and variance $\sigma^2$ on $\Omega_\beta$ with complete coordinate torus data and coordinate cell system $C^\beta$, whose group action is that of (R1), and $o_\beta=\zeta_\beta\langle e_0\rangle$; its unipotent operators $U_D(x)$ are those of \eqref{cm:eq:UD}.
\end{lemma}

\begin{proof}
This is (R7) of \S\ref{sssec:engine} for $j=(j_\beta)_{\beta\in\mathcal B_0}$ and $E^\natural$, at the variance $\kappa=\sigma^2$ of the standing data. For the realization functors $\xi_P$ of Proposition~\ref{rp:prop:realization}, such block data are constructed in Theorem~\ref{fb:thm:R7} and Corollary~\ref{fb:cor:glift} (Proposition~\ref{rp:prop:data}(4)).
\end{proof}

\emph{Operators of a block.} Let $\beta\in\mathcal B_0$, $m=j_\beta$, and $X_\beta$, $C^\beta$ as in Lemma~\ref{cm:inp:glift}. Let $\mathsf N_0$, $\gamma_w=\gamma_{0,we_1}\in\Gamma_m$ $(w\in\Z)$ and $\mathsf N_{\beta,w}$ be as in (R7), so $\gamma_we_0=e_0+we_1$ and $\gamma_wH_0(1)=H_0(1)$, and put
\[
 L_\beta(w)=\zeta_\beta\langle e_0+we_1\rangle,\qquad n^-_\beta=\zeta_\beta H_0(1).
\]
By (G4), $\mathsf N_{\beta,w}=(L_\beta(w),n^-_\beta,C_{\beta,w})$ with $C_{\beta,w}=\gamma_w\cdot C_0$, and by Lemma~\ref{rp:lem:torus}(2) it is a complete torus datum; it depends only on $w\bmod p^{m+1}$, and $\mathsf N_{\beta,0}=\mathsf N_0$. In the notation of (R1), $L_\beta(w)=\zeta_\beta(L_{m+1}(e_0+\bar we_1))$, so by (R1) with $i=m$ and (R2), $\phi_{\beta*}L_\beta(w)=\zeta(E_{\beta^\natural,0}+wE_{\beta^\natural,1},e_m)=y_\beta(w)$ (the block datum is that of $E^\natural$).

Let $\tau^w_{D,t}=\tau^{\mathsf N_{\beta,w}}_{D,t}$, and let $U_D(x)$ $(x\in\W,\ D\in\N)$ and $u_D(w,t)$ be the elementary unipotent operators of $\Omega_\beta$ of \eqref{cm:eq:UD} in (R7). By Lemma~\ref{rp:lem:torus}(1), each $U_D(x)$ is a definable automorphism of $\Omega_\beta$, and $U_D(0)=1$. Put $\delta_D(x,x')=U_D(x')^{-1}U_D(x)^{-1}U_D(x+x')$.

By Theorems~\ref{gm:thm:J12} and~\ref{gm:thm:J3}, every $\Omega_\beta$ has the interpolation properties (J1)--(J3) of Definition~\ref{gm:def:interpprops}.

\begin{lemma}\label{cm:lem:B3}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, for every $\beta\in\mathcal B_0$:
\begin{enumerate}
\item[(B3)] there is $c\in\N$ such that for all large $D$ and all $x,x'\in\W$ the points $\delta_D(x,x')\cdot o_\beta$ and $o_\beta$ are $cp^{-D}$-close.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $m=j_\beta$ and $h\in\Z$ with $2h\equiv1\pmod{p^{m+1}}$ ($p\ne2$). For $w\in\Z$ and $s\in K^\times$, $\tau^w_{D,s}=\gamma_w\tau^0_{D,s}\gamma_w^{-1}$ as actions on $\mathfrak L$ and on points, by Lemma~\ref{rp:lem:torus}(2) for the automorphism $\gamma_w$ and Lemma~\ref{rp:lem:end}(3) ($(\gamma_w)_\#f\cdot\gamma_w(S)=\gamma_w(f\cdot S)$), and $\gamma_w^{-1}=\gamma_{-w}$.

With $\tau^0_{D,-t}=\tau^0_{D,-1}\tau^0_{D,t}$ and $(\tau^0_{D,-1})^{-1}=\tau^0_{D,-1}$ (Lemma~\ref{rp:lem:torus}(1)), for $t\in K^\times$
\begin{align*}
 u_D(w,t)&=(\tau^0_{D,t})^{-1}\gamma_{w'}\tau^0_{D,-1}\gamma_{-w'}\tau^0_{D,-1}\tau^0_{D,t}=\bigl((\tau^0_{D,t})^{-1}\gamma_{w'}\tau^0_{D,t}\bigr)\bigl((\tau^0_{D,-t})^{-1}\gamma_{-w'}\tau^0_{D,-t}\bigr)\\
 &=\delta_{0,w'e_1,D}(t)\,\delta_{0,-w'e_1,D}(-t)
\end{align*}
in the notation of \S\ref{gm:sss:lines}, and both sides are $1$ for $t=0$. For $w=p^r$, $2w'\equiv p^r\equiv2hp^r\pmod{p^{m+1}}$, so $w'e_1=hp^re_1$ in $V_m$. Hence $U_D(x)$ is the operator of Lemma~\ref{gm:lem:wittword} for $X_\beta$, and $o_\beta=\zeta_\beta\langle e_0\rangle$ by (B). By (B), Theorem~\ref{gm:thm:J3} and Theorem~\ref{gm:thm:wordprops}, $X_\beta$ has the word congruence property, and Lemma~\ref{gm:lem:wittword} gives (B3).
\end{proof}

For $\beta\in\mathcal B_0$ let $\mathcal S_\beta$ be the family of Borel sets $\{\omega:\ ((\omega_{\beta'})_{\beta'\ne\beta},\,\omega_\beta^{(1)}+\omega_\beta^{(2)})\in F\}$, $F$ a Borel set of $(\R^2)^{\mathcal B_0\smallsetminus\{\beta\}}\times\R$.

\begin{proposition}[Gaussian cells]\label{cm:inp:gauss}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, there is a map $\mathcal C$ from the Borel sets of $(\R^2)^{\mathcal B_0}$ to $\mathfrak L$ with
\[
 \mathcal C(S\cup S')=\mathcal C(S)+\mathcal C(S'),\qquad \mathcal C(S\cap S')=\mathcal C(S)\cap\mathcal C(S'),\qquad \lambda(\mathcal C(S))=\gamma_{j,\sigma^2}(S),
\]
such that for $\beta\in\mathcal B_0$ and Borel sets $A\subset\R^2$
\begin{enumerate}
\item[(Ce0)] $\mathcal C\bigl(\{\omega:(\omega^{(1)}_\beta,\omega^{(2)}_\beta)\in A\}\bigr)=\phi_\beta C^\beta\bigl(\{x\in\R^{\N}:(x_0,x_1)\in A\}\bigr)$.
\end{enumerate}
\end{proposition}

Both sides of (Ce0) have length $\mathcal N(0,(j_\beta+1)\sigma^2)^{\otimes2}(A)$. We fix such a map $\mathcal C$. Propositions~\ref{cm:inp:gauss} and~\ref{cm:prop:cells} below are proved after Lemma~\ref{cm:lem:sumlaw}.

\begin{proposition}[Cells of the blocks]\label{cm:prop:cells}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $\beta\in\mathcal B_0$, $a\in\R$, $y'_\beta$ be as in the standing data and $z_\beta=y_\beta(0)\boxplus y_\beta(p^{j_\beta})$. Then:
\begin{enumerate}
\item[(Ce1)] $\mathcal C(\{\omega:\omega^{(1)}_\beta\ge a\})=y_\beta(0)_{\ge a}$ and $\mathcal C(\{\omega:\omega^{(2)}_\beta\ge a\})=(y'_\beta)_{\ge a}$;
\item[(B0)] $\mathcal C(\{\omega:-\omega^{(1)}_\beta\ge a\})=\phi_\beta\bigl((n^-_\beta)_{\ge a}\bigr)$;
\item[(S)] for $w\in\Z$ the following subspaces $T$ split along $\phi_{\beta*}\mathsf N_{\beta,w}$, that is, $T=\bigl(T\cap\phi_\beta C_{\beta,w}(G)\bigr)+\bigl(T\cap\phi_\beta C_{\beta,w}(G^c)\bigr)$ for every Borel $G\subset\R$: $\mathcal C(E)$ for $E\in\mathcal S_\beta$; $\mathcal C(\{\omega:\omega^{(2)}_\beta\ge a\})$; and $\phi_{\beta'}C_{\beta',w'}(G')$ for $\beta'\ne\beta$, $w'\in\Z$ and Borel $G'\subset\R$;
\item[(Z)] $(z_\beta)_{\ge c}=\bigl((z_\beta)_{\ge c}\cap\mathcal C(F)\bigr)+\bigl((z_\beta)_{\ge c}\cap\mathcal C(F^c)\bigr)$ for $c\in\R$ and Borel sets $F$.
\end{enumerate}
\end{proposition}

In Lemma~\ref{cm:lem:fpoints}, $\mathcal C$ is either the map of Proposition~\ref{cm:inp:gauss} with $\rho=\gamma_{j,\sigma^2}$, or any map from the Borel sets of $(\R^2)^{\mathcal B_0}$ to $\mathfrak L$ preserving finite unions and intersections with $\lambda\circ\mathcal C=\rho$ for a Borel probability measure $\rho$. For a Borel function $u$ on $(\R^2)^{\mathcal B_0}$ with $\int u^2\,d\rho<\infty$ let $\mathcal P(u)$ be the family with steps $\mathcal P(u)_{\ge a}=\mathcal C(\{u\ge a\})$ $(a\in\R)$.

\begin{lemma}[Points of functions]\label{cm:lem:fpoints}
In the standing data, let $\mathcal C$, $\rho$, $u,u'$ be as above and $\vartheta\ge0$. Then:
\begin{enumerate}
\item $\mathcal P(u)$ is a point with law $u_*\rho$, $\nu_{\mathcal P(u),\mathcal P(u')}=(u,u')_*\rho$, and $\operatorname{dist}(\mathcal P(u),\mathcal P(u'))^2=\int(u-u')^2\,d\rho$;
\item $\mathcal P(\vartheta u)=\vartheta\cdot\mathcal P(u)$ and $\mathcal P(u+u')=\mathcal P(u)\boxplus\mathcal P(u')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\gamma=\rho$. (1) $\mathcal C(\emptyset)=0$ and $\mathcal C((\R^2)^{\mathcal B_0})=\mathcal U$ by strict monotonicity, as $\lambda(\mathcal C(\emptyset))=0$ and $\lambda(\mathcal C((\R^2)^{\mathcal B_0}))=1$. The steps decrease in $a$. For $a_k\uparrow a$ strictly, $J=\bigwedge_k\mathcal C(\{u\ge a_k\})\supset\mathcal C(\{u\ge a\})$ and $\lambda(J)=\lim_k\gamma(\{u\ge a_k\})=\gamma(\{u\ge a\})$ (Lemma~\ref{c0:lem:lambda}(6)), so the two are equal.

Similarly, by Lemma~\ref{c0:lem:lambda}(6), $\lambda\bigl(\bigvee_k\mathcal C(\{u\ge-k\})\bigr)=\lim_k\gamma(\{u\ge-k\})=1=\lambda(\mathcal U)$ and
\[
 \lambda\bigl(\bigwedge_k\mathcal C(\{u\ge k\})\bigr)=\lim_k\gamma(\{u\ge k\})=0,
\]
so $\bigvee_k\mathcal C(\{u\ge-k\})=\mathcal U$ and $\bigwedge_k\mathcal C(\{u\ge k\})=0$ by strict monotonicity.

So $\mathcal P(u)$ is a filtration with $\lambda(\mathcal P(u)_{\ge a})=\gamma(\{u\ge a\})$, a point since $\int u^2\,d\gamma<\infty$. Next,
\[
 \lambda\bigl(\mathcal P(u)_{\ge a}\wedge\mathcal P(u')_{\ge b}\bigr)=\gamma(\{u\ge a,\ u'\ge b\})=(u,u')_*\gamma\bigl([a,\infty)\times[b,\infty)\bigr),
\]
so the coupling is $(u,u')_*\gamma$ by uniqueness in Lemma~\ref{rp:lem:coupling}. By Lemma~\ref{rp:lem:metric}(1),(2) and $2\int_0^\infty(r'-r)_+\,dr=(r'_+)^2$,
\[
 \operatorname{dist}(\mathcal P(u),\mathcal P(u'))^2=\int\bigl((v-v')_+^2+(v'-v)_+^2\bigr)\,d\nu_{\mathcal P(u),\mathcal P(u')}(v,v')=\int(u-u')^2\,d\gamma .
\]
(2) For $\vartheta>0$, $\mathcal P(\vartheta u)_{\ge a}=\mathcal C(\{u\ge a/\vartheta\})=(\vartheta\cdot\mathcal P(u))_{\ge a}$; for $\vartheta=0$, $\mathcal P(0)=0$. Let $d=\operatorname{dist}(\mathcal P(u),\mathcal P(u'))$, $h=\frac12(u+u')$ and $m$ the midpoint of $(\mathcal P(u),\mathcal P(u'))$. By (1),
\[
 \operatorname{dist}(\mathcal P(h),\mathcal P(u))=\operatorname{dist}(\mathcal P(h),\mathcal P(u'))=\frac d2,
\]
and \eqref{rp:eq:CN} with $z=\mathcal P(h)$ gives
\[
 \operatorname{dist}(\mathcal P(h),m)^2\le\tfrac12\cdot\tfrac{d^2}4+\tfrac12\cdot\tfrac{d^2}4-\tfrac{d^2}4=0 .
\]
So $\mathcal P(u+u')=\mathcal P(2h)=2\cdot m=\mathcal P(u)\boxplus\mathcal P(u')$ (Definition~\ref{rp:def:boxplus}).
\end{proof}

\begin{lemma}[Sums of points]\label{cm:lem:sumlaw}
Let $x,y$ be points of a filtered space and $a,b\in\R$. Then:
\begin{enumerate}
\item $\operatorname{law}(x\boxplus y)$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto u+v$;
\item $x_{\ge a}\wedge y_{\ge b}\subset(x\boxplus y)_{\ge a+b}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $k\ge1$ let $w_k(x)$, $\psi_k$, $h_k$ be as in the proof of Lemma~\ref{rp:lem:densecomplete}(1) with $\delta=1/k$, so $w_k(x)_{\ge a}=x_{\ge h_k(a)}$ and $\{\psi_k(u)\ge a\}=\{u\ge h_k(a)\}$ for $-k<a\le k$, both sides being the whole space for $a\le-k$ and $0$ for $a>k$, and $w_k(x)\to x$.

Then
\[
 \lambda(w_k(x)_{\ge a}\wedge w_k(y)_{\ge b})=\nu_{x,y}(\{\psi_k(u)\ge a,\ \psi_k(v)\ge b\}),
\]
so $\nu_{w_k(x),w_k(y)}$ is the image of $\nu_{x,y}$ under $(\psi_k,\psi_k)$ (Lemma~\ref{rp:lem:coupling}). Put $z_k=w_k(x)\boxplus w_k(y)$ and $z=x\boxplus y$; $z_k\to z$ by ($\Phi$2).

(1) By Lemma~\ref{rp:lem:sum}(3) and Proposition~\ref{rp:prop:points}(1), $\operatorname{law}(z_k)$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto\psi_k(u)+\psi_k(v)$. For a bounded $1$-Lipschitz $\varphi$, Lemma~\ref{rp:lem:metric}(4) gives $\bigl|\int\varphi\,d\operatorname{law}(z_k)-\int\varphi\,d\operatorname{law}(z)\bigr|\le\int|u-v|\,d\nu_{z_k,z}\le\operatorname{dist}(z_k,z)\to0$, while $\int\varphi(\psi_k(u)+\psi_k(v))\,d\nu_{x,y}\to\int\varphi(u+v)\,d\nu_{x,y}$ by dominated convergence.

(2) Let $S=x_{\ge a}\wedge y_{\ge b}$ and $a'<a$, $b'<b$ rational. For $k$ divisible by their denominators and $k>|a'|,|b'|$, $h_k(a')=a'$ and $h_k(b')=b'$, so by the definition of the sum of step-finite points
\[
 S\subset w_k(x)_{\ge a'}\wedge w_k(y)_{\ge b'}\subset(z_k)_{\ge c},\qquad c=a'+b' .
\]
For $t<c$, \eqref{eq:relrules} gives $\operatorname{rel}(S,z_{\ge t})\le\operatorname{rel}(S,(z_k)_{\ge t})+\operatorname{rel}((z_k)_{\ge t},z_{\ge t})\le\mathrm d((z_k)_{\ge t},z_{\ge t})$, so by Lemma~\ref{rp:lem:metric}(4),
\[
 \int_{c-1}^c\operatorname{rel}(S,z_{\ge t})\,dt\le\operatorname{dist}(z_k,z)\to0.
\]
Hence $S\subset z_{\ge t}$ for almost all, hence all, $t<c$ ((C2) of Definition~\ref{c0:def:lencat}), and so for all $t<a+b$; left continuity gives $S\subset z_{\ge a+b}$.
\end{proof}

\emph{Splitting of cells.} For $X,X',T\in\mathfrak L$ with $X\cap X'=0$ and $X+X'=\mathcal U$ we say that $T$ \emph{splits along $(X,X')$} if $T=(T\cap X)+(T\cap X')$. As the two summands meet in $0$, this holds if and only if $\lambda(T)=\lambda(T\cap X)+\lambda(T\cap X')$.

\begin{lemma}\label{cm:lem:swap}
Let $X,X',Y,Y'\in\mathfrak L$ with $X\cap X'=Y\cap Y'=0$ and $X+X'=Y+Y'=\mathcal U$. If $X$ and $X'$ split along $(Y,Y')$, then $Y$ and $Y'$ split along $(X,X')$.
\end{lemma}

\begin{proof}
$\mathcal U=X+X'=(X\cap Y)+(X'\cap Y)+(X\cap Y')+(X'\cap Y')$. The first two summands lie in $Y$, the last two in $Y'$, so by the modular law
\[
 Y=(X\cap Y)+(X'\cap Y)+Y\cap\bigl((X\cap Y')+(X'\cap Y')\bigr)=(X\cap Y)+(X'\cap Y),
\]
as $Y\cap Y'=0$; likewise for $Y'$.
\end{proof}

\begin{lemma}\label{cm:lem:sigma}
Let $\Sigma$ be a $\sigma$-algebra on a set $Q$, $\mu$ a probability measure on $\Sigma$ and $C:\Sigma\to\mathfrak L$ a map with $C(Q)=\mathcal U$, $C(A\cap A')=C(A)\cap C(A')$, $C(A\cup A')=C(A)+C(A')$ and $\lambda\circ C=\mu$. For $T\in\mathfrak L$ the sets $A\in\Sigma$ such that $T$ splits along $(C(A),C(Q\smallsetminus A))$ form a $\sigma$-algebra.
\end{lemma}

\begin{proof}
$C(\emptyset)=0$ by strict monotonicity, so $C(A)\cap C(A')=0$ for disjoint $A,A'$. Write $A^c=Q\smallsetminus A$ and $\delta(A)=\lambda(T)-\lambda(T\cap C(A))-\lambda(T\cap C(A^c))\ge0$; the family $\mathcal A=\{A:\delta(A)=0\}$ contains $Q$ and is closed under complements. Let $A,B\in\mathcal A$ and $A_1=A\cap B$, $A_2=A\cap B^c$, $A_3=A^c\cap B$, $A_4=A^c\cap B^c$.

Then $\mathcal U=\bigoplus_iC(A_i)$, since
\[
 C(A_i)\cap\sum_{i'\ne i}C(A_{i'})=C(A_i)\cap C(\bigcup_{i'\ne i}A_{i'})=0.
\]
For $t\in T\cap C(A)$ write $t=t'+t''$ with $t'\in T\cap C(B)$, $t''\in T\cap C(B^c)$; comparing the components in $\bigoplus_iC(A_i)$ gives $t'\in C(A_1)$, $t''\in C(A_2)$. So $T\cap C(A)=(T\cap C(A_1))+(T\cap C(A_2))$; the same argument with $A^c=A_3\sqcup A_4$ in place of $A=A_1\sqcup A_2$ gives $T\cap C(A^c)=(T\cap C(A_3))+(T\cap C(A_4))$, and $T$ is the sum of the four parts; hence
\[
 T=(T\cap C(A_1))+(T\cap C(A_1^c)),\qquad A_1\in\mathcal A.
\]

If $A_k\uparrow A$, then $C(A_k)\subset C(A)$, $C(A^c)\subset C(A_k^c)$, and $(T\cap C(A))+C(A_k)\subset C(A)$, $(T\cap C(A_k^c))+C(A^c)\subset C(A_k^c)$; by modularity,
\[
 \begin{aligned}
 0\le\lambda(T\cap C(A))-\lambda(T\cap C(A_k))&=\lambda\bigl((T\cap C(A))+C(A_k)\bigr)-\lambda(C(A_k))\\&\le\mu(A)-\mu(A_k)=\mu(A\smallsetminus A_k),\\
 0\le\lambda(T\cap C(A_k^c))-\lambda(T\cap C(A^c))&=\lambda\bigl((T\cap C(A_k^c))+C(A^c)\bigr)-\lambda(C(A^c))\\&\le\mu(A_k^c)-\mu(A^c)=\mu(A\smallsetminus A_k);
 \end{aligned}
\] so $|\delta(A)-\delta(A_k)|\le2\mu(A\smallsetminus A_k)\to0$ and $A\in\mathcal A$.
\end{proof}

\begin{lemma}\label{cm:lem:commcells}
Let $\mathsf N=(n^+,n^-,C)$ and $\mathsf N'=(n'^+,n'^-,C')$ be torus data on the filtered space carrying $\mathcal R^E$ (Definition~\ref{rp:def:torus}) with
\[
 \langle n^+,n'^+\rangle+\langle n^+,n'^-\rangle=0=\langle n^-,n'^+\rangle+\langle n^-,n'^-\rangle .
\]
Then $C'(G')$ splits along $(C(G),C(G^c))$ for all Borel $G,G'\subset\R$.
\end{lemma}

\begin{proof}
Fix $G'$, and let $Y=C'(G')$, $Y'=C'(G'^c)$. The set $B$ of atoms of $\operatorname{law}(n^+)$ is countable. For $b\notin B$, $C(\{b\})=0$, so
\[
 X_b=C([b,\infty))=n^+_{\ge b},\qquad X'_b=C((-\infty,b))=C((-\infty,b])=n^-_{\ge-b}.
\]
By Lemma~\ref{gm:lem:split}(2), $n^+$ and $n^-$ are split by $(n'^+,n'^-)$, so are their steps $X_b,X'_b$, and Lemma~\ref{gm:lem:cells}(1) for $\mathsf N'$ shows that $X_b,X'_b$ split along $(Y,Y')$.

By Lemma~\ref{cm:lem:swap}, $Y$ splits along $(X_b,X'_b)$ for $b\notin B$, so the integrand in \eqref{gm:eq:cellsplit} for $S=Y$ vanishes almost everywhere and $\langle\mathbb 1_Y,n^+\rangle+\langle\mathbb 1_Y,n^-\rangle=0$. Lemma~\ref{gm:lem:cells}(1) for $\mathsf N$ gives the assertion.
\end{proof}

\begin{lemma}\label{cm:lem:dlimit}
Let $A_k\in\mathfrak L$ with $\sum_k\mathrm d(A_k,A_{k+1})<\infty$. There is a unique $T\in\mathfrak L$ with $\mathrm d(A_k,T)\to0$.
\end{lemma}

\begin{proof}
Let $\varepsilon_j=\sum_{i\ge j}\mathrm d(A_i,A_{i+1})$ and $B_j=\bigwedge_{k\ge j}A_k$ (Lemma~\ref{c0:lem:lambda}(6)). Since $\operatorname{rel}(A,B\cap C)=\operatorname{rel}(A,B)+\operatorname{rel}(A\cap B,C)$ and $\operatorname{rel}$ is monotone in its first argument,
\[
 \lambda(A_j)-\lambda\Bigl(\bigwedge_{k=j}^nA_k\Bigr)=\sum_{i=j}^{n-1}\operatorname{rel}\Bigl(\bigwedge_{k=j}^iA_k,A_{i+1}\Bigr)\le\sum_{i=j}^{n-1}\operatorname{rel}(A_i,A_{i+1})\le\varepsilon_j ,
\]
so $\mathrm d(A_j,B_j)=\lambda(A_j)-\lambda(B_j)\le\varepsilon_j$. The $B_j$ increase; let $T=\bigvee_jB_j$. Then $\mathrm d(B_j,T)=\lambda(T)-\lambda(B_j)\to0$, and $\mathrm d(A_j,T)\le\varepsilon_j+\mathrm d(B_j,T)\to0$ by Lemma~\ref{lem:symdist}(1). If also $\mathrm d(A_k,T')\to0$, then $\mathrm d(T,T')=0$, i.e.\ $\lambda(T+T')=\lambda(T\cap T')$, and $T=T'$ by strict monotonicity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cm:inp:gauss}]
For $\beta\in\mathcal B_0$ let $\mu_\beta=\mathcal N(0,(j_\beta+1)\sigma^2)^{\otimes2}$ and $D_\beta(A)=\phi_\beta C^\beta(\{x:(x_0,x_1)\in A\})$ for Borel $A\subset\R^2$; $D_\beta$ preserves finite unions and intersections, $D_\beta(\R^2)=\mathcal U$ and $\lambda\circ D_\beta=\mu_\beta$.

For $l\in\{0,1\}$, $\phi_{\beta*}\mathsf N^\beta_l$, with $\mathsf N^\beta_l$ the coordinate torus datum of $X_\beta$ at $l$, is a torus datum (Lemma~\ref{rp:lem:torus}(2)) with the points $\phi_{\beta*}\zeta_\beta\langle e_l\rangle$, $\phi_{\beta*}\zeta_\beta H_l(1)$ and the cells $D_\beta(\{x_l\in G\})$.

\emph{Step 1: the blocks commute.} Let $\beta\ne\beta'$. By the orthogonality in (R1), all inner products of the points of $\phi_{\beta*}\mathsf N^\beta_l$ with those of $\phi_{\beta'*}\mathsf N^{\beta'}_{l'}$ vanish, so by Lemma~\ref{cm:lem:commcells} every cell $X=D_{\beta'}(\{x_{l'}\in G'\})$ and its complement $X'=D_{\beta'}(\{x_{l'}\notin G'\})$ split along $(D_\beta(\{x_l\in G\}),D_\beta(\{x_l\notin G\}))$.

By Lemma~\ref{cm:lem:sigma} (for $D_\beta$ and $T=X,X'$), as the sets $\{x_l\in G\}$ generate the Borel sets of $\R^2$, $X,X'$ split along $(D_\beta(A),D_\beta(A^c))$ for every Borel $A\subset\R^2$, and by Lemma~\ref{cm:lem:swap} $D_\beta(A)$ and $D_\beta(A^c)$ split along $(X,X')$. Applying Lemma~\ref{cm:lem:sigma} once more, now for $D_{\beta'}$ and $T=D_\beta(A),D_\beta(A^c)$:
\begin{equation}\label{cm:eq:blockcomm}
 D_\beta(A)=\bigl(D_\beta(A)\cap D_{\beta'}(A')\bigr)+\bigl(D_\beta(A)\cap D_{\beta'}(A'^c)\bigr)\qquad(A,A'\subset\R^2\ \text{Borel}).
\end{equation}

\emph{Step 2: rectangles.} For Borel $A\subset\R^2$ let $e^\beta_A$ be the projection of $\mathcal U$ onto $D_\beta(A)$ along $D_\beta(A^c)$. Then $e^\beta_Ae^\beta_{A'}=e^\beta_{A\cap A'}$, $e^\beta_A+e^\beta_{A'}=e^\beta_{A\cup A'}$ for disjoint $A,A'$, and $e^\beta_{\R^2}=1$, as $D_\beta$ preserves $\cap$ and $\cup$.

By \eqref{cm:eq:blockcomm}, image and kernel of $e^\beta_A$ are $e^{\beta'}_{A'}$-stable, so $e^\beta_Ae^{\beta'}_{A'}=e^{\beta'}_{A'}e^\beta_A$. Let $\mathcal A_0$ be the algebra of finite unions of rectangles $\prod_\beta A_\beta$, $A_\beta\subset\R^2$ Borel. Each $S\in\mathcal A_0$ is a disjoint union of rectangles $\prod_\beta P_\beta$ with $P_\beta$ in finite Borel partitions $\mathcal P_\beta$ of $\R^2$; put
\[
 e(S)=\sum_{\prod_\beta P_\beta\subset S}\ \prod_\beta e^\beta_{P_\beta},\qquad \mathcal C_0(S)=e(S)\,\mathcal U .
\]
We take the members of the $\mathcal P_\beta$ nonempty; then every rectangle $R=\prod_\beta P_\beta$ $(P_\beta\in\mathcal P_\beta)$ is nonempty, and, $S$ being a union of such rectangles, either $R\subset S$ or $R\cap S=\emptyset$. By the identities above, all $e^\beta_A$ commute ($e^\beta_Ae^\beta_{A'}=e^\beta_{A\cap A'}=e^\beta_{A'}e^\beta_A$), and $e^\beta_\emptyset=0$ (from $e^\beta_A+e^\beta_\emptyset=e^\beta_A$). Write $e_R=\prod_\beta e^\beta_{P_\beta}$.
\begin{itemize}
\item[(a)] \emph{Refinement.} Let $\mathcal Q_\beta$ refine $\mathcal P_\beta$ (nonempty members). By additivity, $e^\beta_{P_\beta}=\sum_{Q\in\mathcal Q_\beta,\,Q\subset P_\beta}e^\beta_Q$, and expanding the product of commuting sums,
\[
 e_R=\sum_{R'=\prod_\beta Q_\beta\subset R}e_{R'} .
\]
Every $\mathcal Q$-rectangle lies in exactly one $\mathcal P$-rectangle, so the $\mathcal Q$-rectangles contained in $S$ are those contained in the $\mathcal P$-rectangles $R\subset S$; summing over $R\subset S$, $e(S)$ is the same for $\mathcal P$ and $\mathcal Q$. Two families of partitions have the common refinement $\{P\cap P'\ne\emptyset\}$; so $e(S)$ does not depend on the partitions.
\item[(b)] For $S,S'\in\mathcal A_0$ use common partitions. For $\mathcal P$-rectangles $R\ne R'$, some $P_\beta\cap P'_\beta=\emptyset$, so
\[
 e_Re_{R'}=\prod_\beta e^\beta_{P_\beta\cap P'_\beta}=0,\qquad e_R^2=e_R.
\]
Hence
\[
\begin{aligned}
 &e(S)e(S')=\sum_{R\subset S,\ R\subset S'}e_R=e(S\cap S'),\\
 &e(S\cup S')=\sum_{R\subset S}e_R+\sum_{R\subset S'}e_R-\sum_{R\subset S\cap S'}e_R=e(S)+e(S')-e(S)e(S'),
\end{aligned}
\]
as a rectangle lies in $S\cup S'$ if and only if it lies in $S$ or in $S'$; and
\[
 e((\R^2)^{\mathcal B_0})=\sum_Re_R=\prod_\beta\sum_{P\in\mathcal P_\beta}e^\beta_P=\prod_\beta e^\beta_{\R^2}=1.
\]
In particular the $e(S)$ are commuting idempotents.
\end{itemize}
For commuting idempotents $e,e'$, $e e'\mathcal U=e\mathcal U\cap e'\mathcal U$ (if $x=ex=e'x$, then $x=ee'x$; and $ee'x=e(e'x)=e'(ex)$) and $(e+e'-ee')\mathcal U=e\mathcal U+e'\mathcal U$ ($(e+e'-ee')x=ex+e'(1-e)x$, and $f=e+e'-ee'$ satisfies $fe=e$, $fe'=e'$); and $e^\beta_A\mathcal U=D_\beta(A)\in\mathfrak L$, a lattice under $\cap$ and $+$.

So $e_R\mathcal U=\bigcap_\beta D_\beta(P_\beta)\in\mathfrak L$ and, by (b), $e(S)\mathcal U=\sum_{R\subset S}e_R\mathcal U\in\mathfrak L$. Hence $\mathcal C_0$ maps $\mathcal A_0$ to $\mathfrak L$, preserves finite unions and intersections, and $\mathcal C_0(\prod_\beta A_\beta)=\bigcap_\beta D_\beta(A_\beta)$; in particular $\mathcal C_0(\{\omega:\omega_\beta\in A\})=D_\beta(A)$.

So $\rho_0=\lambda\circ\mathcal C_0$ is finitely additive on $\mathcal A_0$ (modularity), with $\rho_0(\{\omega_\beta\in A\})=\mu_\beta(A)$.

\emph{Step 3: countable additivity and extension.} For a rectangle $\prod_\beta A_\beta$ and $\varepsilon>0$ choose compact $K_\beta\subset A_\beta$ with $\mu_\beta(A_\beta\smallsetminus K_\beta)<\varepsilon$; then
\[
 \rho_0(\prod_\beta A_\beta\smallsetminus\prod_\beta K_\beta)\le\sum_\beta\rho_0(\{\omega_\beta\in A_\beta\smallsetminus K_\beta\})<b\varepsilon.
\]

As every $S\in\mathcal A_0$ is a finite disjoint union of rectangles, $\rho_0$ is inner regular with respect to the compact class of finite unions of compact rectangles, hence countably additive on $\mathcal A_0$, and it extends to a Borel probability measure $\rho$ on $(\R^2)^{\mathcal B_0}$. For a Borel set $S$ choose $S_k\in\mathcal A_0$ with $\rho(S\triangle S_k)\to0$ and $\sum_k\rho(S_k\triangle S_{k+1})<\infty$ (for instance $\rho(S\triangle S_k)\le2^{-k}$).

Since $\mathrm d(\mathcal C_0S,\mathcal C_0S')=\rho(S\cup S')-\rho(S\cap S')=\rho(S\triangle S')$ on $\mathcal A_0$, Lemma~\ref{cm:lem:dlimit} gives $\mathcal C(S)=\lim_k\mathcal C_0(S_k)$, independent of the choice (interlace two choices; the interlaced sequence again has $\sum_k\rho(S_k\triangle S_{k+1})<\infty$).

The same applies to the sequences $S_k\cup S'_k$ and $S_k\cap S'_k$, for which $\rho((S_k\cup S'_k)\triangle(S_{k+1}\cup S'_{k+1}))\le\rho(S_k\triangle S_{k+1})+\rho(S'_k\triangle S'_{k+1})$.

By Lemma~\ref{lem:symdist}, $\mathcal C$ preserves finite unions and intersections, $\lambda\circ\mathcal C=\rho$, and $\mathcal C=\mathcal C_0$ on $\mathcal A_0$; this gives (Ce0).

\emph{Step 4: $\rho=\gamma_{j,\sigma^2}$.} Lemma~\ref{cm:lem:fpoints} applies to $\mathcal C$ and $\rho$. By (Ce0) and the definition of the coordinate cell system, $\mathcal P(\omega^{(l+1)}_\beta)=\phi_{\beta*}\zeta_\beta\langle e_l\rangle$ $(l=0,1)$, that is, $\mathcal P(\omega^{(1)}_\beta)=y_\beta(0)$ and $\mathcal P(\omega^{(2)}_\beta)=y'_\beta$ by (R1) and (R2).

By (R2) (additivity, homogeneity and restriction) and \eqref{cm:eq:varpinat}, and then by Lemma~\ref{cm:lem:fpoints}(2), with the sums in a fixed order of $\mathcal B_0$, for $s,t\in[0,\infty)^{\mathcal B_0}$
\begin{equation}\label{cm:eq:xisum}
 \xi(E,\mathbf 1,\varpi(s,t))=\mathop{\boxplus}_\beta\bigl(s^\natural_\beta\cdot y_\beta(0)\boxplus t^\natural_\beta\cdot y'_\beta\bigr)=\mathcal P\Bigl(\sum_\beta\bigl(s^\natural_\beta\omega^{(1)}_\beta+t^\natural_\beta\omega^{(2)}_\beta\bigr)\Bigr).
\end{equation}
As $\natural$ is an involution, $f=\sum_\beta(s_\beta\omega^{(1)}_\beta+t_\beta\omega^{(2)}_\beta)$ has $\mathcal P(f)=\xi(E,\mathbf 1,\varpi(s^\natural,t^\natural))$, a normal point. By the Gram identity of (R2), $\|\mathcal P(f)\|^2$ is the quadratic form in $(s,t)$ with the inner products of the points $y_\beta(0)$, $y'_\beta$ as coefficients.

These points are pairwise orthogonal, by (R1) for distinct blocks and by $\langle\phi_{\beta*}\zeta_\beta\langle e_0\rangle,\phi_{\beta*}\zeta_\beta\langle e_1\rangle\rangle=\sigma^2\ell(\langle e_0\rangle\cap\langle e_1\rangle)=0$ ((G2), Lemma~\ref{rp:lem:inner}(6)), and have $\|\cdot\|^2=(j_\beta+1)\sigma^2$ (Lemma~\ref{gm:lem:datum}(2)). So
\[
 \|\mathcal P(f)\|^2=\sum_\beta(s_\beta^2+t_\beta^2)(j_\beta+1)\sigma^2=\int f^2\,d\gamma_{j,\sigma^2}.
\]
By Lemma~\ref{cm:lem:fpoints}(1), $f_*\rho=\operatorname{law}(\mathcal P(f))=f_*\gamma_{j,\sigma^2}$. So the Laplace transforms $L_\rho(u)=\int e^{\langle u,\omega\rangle}d\rho$ and $L_\gamma$ of $\rho$ and $\gamma_{j,\sigma^2}$ are finite and equal on the open orthant $Q=(0,\infty)^{\mathcal B_0\times\{1,2\}}$. Both are holomorphic on the tube $Q+i\R^{\mathcal B_0\times\{1,2\}}$ and agree on $Q$, hence on the tube (identity theorem, one variable at a time).

For $u_0\in Q$ this says that the Fourier transforms of the finite measures $e^{\langle u_0,\cdot\rangle}\rho$ and $e^{\langle u_0,\cdot\rangle}\gamma_{j,\sigma^2}$ agree; so these measures agree, and $\rho=\gamma_{j,\sigma^2}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cm:prop:cells}]
Let $m=j_\beta$, $\kappa=\sigma^2$ and $\zeta=\zeta_\beta$. All submodules below are admissible.

\emph{Points of the coordinates.} For a Borel function $u$ with $\int u^2\,d\gamma_{j,\sigma^2}<\infty$, Lemma~\ref{cm:lem:fpoints} shows that
\[
 \mathsf N_u=\bigl(\mathcal P(u),\mathcal P(-u),\ G\mapsto\mathcal C(\{u\in G\})\bigr)
\]
is a torus datum: $\mathcal P(u)\boxplus\mathcal P(-u)=\mathcal P(0)=0$,
\[
 \lambda(\mathcal C(\{u\in G\}))=\operatorname{law}(\mathcal P(u))(G),
\]
and $\mathcal C(\{u\le-a\})=\mathcal P(-u)_{\ge a}$. By (Ce0), the definition of the coordinate cell system and $(\phi_{\beta*}y)_{\ge a}=\phi_\beta(y_{\ge a})$, for $l\in\{0,1\}$
\begin{equation}\label{cm:eq:coordpts}
 \mathcal P(\omega^{(l+1)}_\beta)=\phi_{\beta*}\zeta\langle e_l\rangle,\qquad \mathcal P(-\omega^{(l+1)}_\beta)=\phi_{\beta*}\zeta H_l(1).
\end{equation}
By (R1) with $i=m$ and by (R2), $\phi_{\beta*}\zeta\langle e_0\rangle=y_\beta(0)$ (see the operators of a block) and
\[
 \phi_{\beta*}\zeta\langle e_1\rangle=\zeta(E^\natural_{\beta,1},e_m)=\zeta(E_{\beta^\natural,1},e_m)=y'_\beta.
\]
This gives (Ce1); (B0) is \eqref{cm:eq:coordpts} for $\mathcal P(-\omega^{(1)}_\beta)$, as $n^-_\beta=\zeta H_0(1)$. By Lemma~\ref{cm:lem:fpoints}(2), Lemma~\ref{rp:lem:inner}(6), (G1), $\zeta(V_m)=0$ and Lemma~\ref{gm:lem:datum}(1), for $u_\beta=\omega^{(1)}_\beta+\omega^{(2)}_\beta$
\begin{equation}\label{cm:eq:sumpts}
 \mathcal P(u_\beta)=\phi_{\beta*}\zeta\bigl(\langle e_0\rangle+\langle e_1\rangle\bigr),\qquad \mathcal P(-u_\beta)=\phi_{\beta*}\zeta\bigl(H_0(1)\cap H_1(1)\bigr).
\end{equation}

\emph{Inner products.} Let $w\in\Z$, $F'=\langle e_0+we_1\rangle$ and $C'=H_0(1)$, so $\phi_{\beta*}\mathsf N_{\beta,w}$ has the points $n^+=\phi_{\beta*}\zeta F'$, $n^-=\phi_{\beta*}\zeta C'$. For $z$ a point of $\Omega_\beta$ put $q(z)=\langle z,\zeta F'\rangle+\langle z,\zeta C'\rangle$; then $\langle\phi_{\beta*}z,n^+\rangle+\langle\phi_{\beta*}z,n^-\rangle=q(z)$ (Lemma~\ref{rp:lem:inner}(6)). By (G2), for finitely generated $F$ and cofinite $C$,
\[
 q(\zeta F)=\kappa\bigl(\ell(F\cap F')+\ell(F\cap C')-\ell(F)\bigr),\qquad q(\zeta C)=\kappa\bigl(\ell(V_m,C+C')-\ell(F',C)\bigr).
\]
Since $F'\cap\langle e_1\rangle=0$, $F'\subset\langle e_0\rangle+\langle e_1\rangle$, $F'\cap H_0(1)=0$ and $\ell(V_m,H_0(1))=\ell(F')=m+1$,
\begin{gather*}
 q(\zeta\langle e_1\rangle)=\kappa\bigl(0+(m+1)-(m+1)\bigr)=0,\qquad q\bigl(\zeta(\langle e_0\rangle+\langle e_1\rangle)\bigr)=\kappa\bigl(2(m+1)-2(m+1)\bigr)=0,\\
 q\bigl(\zeta(H_0(1)\cap H_1(1))\bigr)=\kappa\bigl(\ell(V_m,H_0(1))-\ell(F')\bigr)=0 .
\end{gather*}
For $\beta'\ne\beta$, $l\in\{0,1\}$ and $w'\in\Z$, all inner products of $n^\pm$ with $\phi_{\beta'*}\zeta_{\beta'}\langle e_l\rangle$, $\phi_{\beta'*}\zeta_{\beta'}H_l(1)$, $\phi_{\beta'*}\zeta_{\beta'}\langle e_0+w'e_1\rangle$ vanish by the orthogonality in (R1).

\emph{(S).} The points of $\phi_{\beta*}\mathsf N_{\beta,w}$ and of $\phi_{\beta'*}\mathsf N_{\beta',w'}$ ($\beta'\ne\beta$) are pairwise orthogonal, so Lemma~\ref{cm:lem:commcells} gives the third class. For the second, $\mathcal C(\{\omega^{(2)}_\beta\ge a\})$ is a step of $\phi_{\beta*}\zeta\langle e_1\rangle$, which is split by $(n^+,n^-)$ since $q(\zeta\langle e_1\rangle)=0$ (Lemma~\ref{gm:lem:split}(2)); Lemma~\ref{gm:lem:cells}(1) applies.

For the first, let $\mathcal V_\beta$ consist of $u_\beta$ and the $\omega^{(l)}_{\beta'}$, $\beta'\ne\beta$, $l\in\{1,2\}$; they are centred normal of positive variance under $\gamma_{j,\sigma^2}$, and $\mathcal S_\beta$ is the $\sigma$-algebra they generate. For $u\in\mathcal V_\beta$, $\mathcal P(u)$ and $\mathcal P(-u)$ are split by $(n^+,n^-)$, by \eqref{cm:eq:coordpts}, \eqref{cm:eq:sumpts} and the inner products above.

So Lemma~\ref{cm:lem:commcells}, for $\mathsf N_u$ and $\phi_{\beta*}\mathsf N_{\beta,w}$, shows that $X=\phi_\beta C_{\beta,w}(G)$ and $X'=\phi_\beta C_{\beta,w}(G^c)$ split along $(\mathcal C(E),\mathcal C(E^c))$ for $E=\{u\in G''\}$, $G''\subset\R$ Borel. By Lemma~\ref{cm:lem:sigma} for $T=X$ and $T=X'$, they split along $(\mathcal C(E),\mathcal C(E^c))$ for all $E\in\mathcal S_\beta$, and Lemma~\ref{cm:lem:swap} shows that $\mathcal C(E)$ splits along $(X,X')$.

\emph{(Z).} By (G1), $z_\beta=\phi_{\beta*}\bigl(\zeta F_1\boxplus\zeta F_2\bigr)$ with
\[
 F_1=\langle e_0\rangle+\langle e_0+p^me_1\rangle=\langle e_0\rangle+\langle p^me_1\rangle,\qquad F_2=\langle e_0\rangle\cap\langle e_0+p^me_1\rangle=\langle pe_0\rangle .
\]
For $l\in\{0,1\}$, $F_i=(F_i\cap\langle e_l\rangle)+(F_i\cap H_l(1))$, so by Lemma~\ref{gm:lem:coord}(1) $\zeta F_1$ and $\zeta F_2$ are split by $(\zeta\langle e_l\rangle,\zeta H_l(1))$; by Lemma~\ref{gm:lem:split}(3),(6) and \eqref{cm:eq:coordpts}, $z_\beta$ is split by $(\mathcal P(\omega^{(l+1)}_\beta),\mathcal P(-\omega^{(l+1)}_\beta))$.

By the orthogonality in (R1) and Lemma~\ref{gm:lem:split}(2),(3), $z_\beta$ is also split by $(\mathcal P(\omega^{(l)}_{\beta'}),\mathcal P(-\omega^{(l)}_{\beta'}))$ for $\beta'\ne\beta$. So for every coordinate $u=\omega^{(l)}_{\beta'}$ the steps of $z_\beta$ are split by the points of $\mathsf N_u$, and by Lemma~\ref{gm:lem:cells}(1) $(z_\beta)_{\ge c}$ splits along $(\mathcal C(\{u\in G\}),\mathcal C(\{u\notin G\}))$.

These sets generate the Borel sets of $(\R^2)^{\mathcal B_0}$; Lemma~\ref{cm:lem:sigma} gives (Z).
\end{proof}

\begin{lemma}[Joint law]\label{cm:lem:joint}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $y$ be a point with $y_{\ge c}=(y_{\ge c}\cap\mathcal C(F))+(y_{\ge c}\cap\mathcal C(F^c))$ for all $c\in\R$ and Borel $F$. There is a Borel probability measure $\mu$ on $(\R^2)^{\mathcal B_0}\times\R$ with
\[
 \mu\bigl(F\times[c,\infty)\bigr)=\lambda\bigl(\mathcal C(F)\cap y_{\ge c}\bigr)\qquad(F\ \text{Borel},\ c\in\R),
\]
and for $u$ as in Lemma~\ref{cm:lem:fpoints} and $\vartheta>0$, $\nu_{\mathcal P(u),\vartheta\cdot y}$ is the image of $\mu$ under $(\omega,v)\mapsto(u(\omega),\vartheta v)$.
\end{lemma}

\begin{proof}
Write
\[
 \gamma=\gamma_{j,\sigma^2},\qquad m_c(F)=\lambda(\mathcal C(F)\cap y_{\ge c}).
\]
For disjoint $F,F'$, the hypothesis and the modular law give $y_{\ge c}\cap\mathcal C(F\cup F')=(y_{\ge c}\cap\mathcal C(F))+(y_{\ge c}\cap\mathcal C(F'))$, and the summands meet in $\mathcal C(F)\cap\mathcal C(F')=0$; so $m_c$ is additive, and $m_c\le\gamma$.

Hence $m_c$ is a measure, $m_c\ll\gamma$, and $m_c(F)+m_c(F^c)=\lambda(y_{\ge c})$. The function $c\mapsto m_c(F)$ is nonincreasing and left continuous (Lemma~\ref{c0:lem:lambda}(6)), with limits $0$ at $+\infty$ and, as $m_c(F)\ge\lambda(y_{\ge c})-\gamma(F^c)$, $\gamma(F)$ at $-\infty$.

Let $g_c=dm_c/d\gamma$ for rational $c$; then $0\le g_c\le1$, and after a change on a $\gamma$-null set, $c\mapsto g_c(\omega)$ is nonincreasing on $\mathbb Q$ with limits $1$ at $-\infty$ and $0$ at $+\infty$ for every $\omega$ (monotone convergence).

Let $\kappa_\omega$ be the probability measure on $\R$ with $\kappa_\omega([c,\infty))=\inf_{c'\in\mathbb Q,\,c'<c}g_{c'}(\omega)$ and $\mu(B)=\int\kappa_\omega(\{v:(\omega,v)\in B\})\,d\gamma(\omega)$. By monotone convergence and left continuity,
\[
 \mu(F\times[c,\infty))=\lim_{c'\uparrow c}m_{c'}(F)=m_c(F).
\]
Finally
\[
 \lambda\bigl(\mathcal P(u)_{\ge r}\wedge(\vartheta\cdot y)_{\ge c}\bigr)=\lambda\bigl(\mathcal C(\{u\ge r\})\cap y_{\ge c/\vartheta}\bigr)=\mu\bigl(\{u\ge r\}\times[c/\vartheta,\infty)\bigr),
\]
and uniqueness in Lemma~\ref{rp:lem:coupling} gives the last assertion.
\end{proof}

\begin{lemma}[Atoms at the point $0$]\label{cm:lem:atoms0}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, every lifted atom at the point $0$ with weights $(s,t)$ and threshold $x$ is realized in $\mathcal R^E$ as $\mathcal C\bigl(H(s^\natural,t^\natural;x\sigma)\bigr)$.

The weights of the steps $\langle\mathrm T(v,S,\theta)\rangle$ and $\langle\mathrm C(\omega,\gamma)\rangle$ satisfy $s^\natural=s$, $t^\natural=t$, and $\natural$ permutes the atoms of $\mathsf M$ and of $\mathsf O$ among themselves; so these atoms, and $\mathsf M$, $\mathsf O$, are realized as $\mathcal C(H(s,t;x\sigma))$, respectively $\bigcap_\beta$, $\bigcup_\beta$ of these.
\end{lemma}

\begin{proof}
At the point $0$ the matrix is $\mathbf 1$ (\eqref{ec:eq:Yo}), and by \eqref{cm:eq:xisum}, $\xi(E,\mathbf 1,\varpi(s,t))=\mathcal P\bigl(\sum_\beta(s^\natural_\beta\omega^{(1)}_\beta+t^\natural_\beta\omega^{(2)}_\beta)\bigr)$, whose step at $x\sigma$ is $\mathcal C(H(s^\natural,t^\natural;x\sigma))$.

The atoms of $\mathsf M$ have $(s,t)=(e_\beta,e_\beta),(0,e_\beta)$, and $e_\beta^\natural=e_{\beta^\natural}$; those of $\mathsf O$ are these and $(0,1)$, $(e_\beta,e_\beta)$; and $1_S$, $\omega(\beta)=\omega_l$, $1$ are constant on the fibres $\{(l,h)\}_h$, which $\natural$ preserves.
\end{proof}

\begin{lemma}\label{cm:lem:cellproj}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, $\mathcal C(\emptyset)=0$ and $\mathcal C((\R^2)^{\mathcal B_0})=\mathcal U$. For a Borel set $E$ let $e(E)$ be the projection of $\mathcal U$ onto $\mathcal C(E)$ along $\mathcal C(E^c)$. Then $e(E)\in\mathcal E_{\mathcal U}$ and
\[
 e\bigl((\R^2)^{\mathcal B_0}\bigr)=1,\quad e(E\cap F)=e(E)e(F),\quad e(E\cup F)=e(E)+e(F)\ (E\cap F=\emptyset),\quad e(E)(\mathcal U)=\mathcal C(E).
\]
\end{lemma}

\begin{proof}
$\lambda(\mathcal C(\emptyset))=0$ and $\lambda(\mathcal C((\R^2)^{\mathcal B_0}))=1=\lambda(\mathcal U)$, so (D1) gives the first two identities. Hence $\mathcal C(E)\cap\mathcal C(E^c)=0$ and $\mathcal C(E)+\mathcal C(E^c)=\mathcal U$, so $e(E)$ is defined, and $e(E)\in\mathcal E_{\mathcal U}$ by Lemma~\ref{cm:lem:fsdim}(2).

Let
\[
 P_1=E\cap F,\qquad P_2=E\setminus F,\qquad P_3=F\setminus E,\qquad P_4=(E\cup F)^c.
\]
For each $i$, $\mathcal C(P_i)\cap\sum_{i'\ne i}\mathcal C(P_{i'})=\mathcal C(P_i)\cap\mathcal C(\bigcup_{i'\ne i}P_{i'})=\mathcal C(\emptyset)=0$ and $\sum_i\mathcal C(P_i)=\mathcal U$, so
\[
 \mathcal U=\bigoplus_{i\le4}\mathcal C(P_i),\qquad \mathcal C(E)=\mathcal C(P_1)\oplus\mathcal C(P_2),\quad \mathcal C(E^c)=\mathcal C(P_3)\oplus\mathcal C(P_4),\quad \mathcal C(F)=\mathcal C(P_1)\oplus\mathcal C(P_3).
\]
Thus $e(E)$ and $e(F)$ are the projections onto $\mathcal C(P_1)\oplus\mathcal C(P_2)$ and $\mathcal C(P_1)\oplus\mathcal C(P_3)$ with kernels the other two summands, and $e(E)e(F)$ is the projection onto $\mathcal C(P_1)$ with kernel $\mathcal C(P_2)\oplus\mathcal C(P_3)\oplus\mathcal C(P_4)=\mathcal C(P_1^c)$, i.e.\ $e(E\cap F)$.

If $E\cap F=\emptyset$, then $P_1=\emptyset$ and $e(E)+e(F)$ is the projection onto $\mathcal C(P_2)\oplus\mathcal C(P_3)=\mathcal C(E\cup F)$ with kernel $\mathcal C(P_4)$. Finally $e((\R^2)^{\mathcal B_0})$ is the projection onto $\mathcal C((\R^2)^{\mathcal B_0})=\mathcal U$ along $\mathcal C(\emptyset)=0$, i.e.\ $1$, and $e(E)(\mathcal U)=\mathcal C(E)$ by the definition of $e(E)$.
\end{proof}

Put
\[
 S_M=\bigl\{\omega:\ \omega_\beta^{(1)}+\omega_\beta^{(2)}\ge A,\ \omega_\beta^{(2)}\ge0\ (\beta\in\mathcal B_0)\bigr\},
\]
\[
 S_O=S_M\cap\Bigl(\Bigl\{\sum_\beta\omega_\beta^{(2)}\ge N\Bigr\}\cup\bigcup_\beta\bigl\{\omega_\beta^{(1)}+\omega_\beta^{(2)}\ge A+\Delta\bigr\}\Bigr),
\]
and, with $\mathrm{Box}_P$ as in \S\ref{cm:sss:gauss},
\[
 \mathrm{Box}'_P=\mathrm{Box}_P\cap\{\omega:\ 0\le\omega_\beta^{(2)}<R\ (\beta\in\mathcal B_0)\},\qquad y(\omega)_\beta=A+\Delta-\omega_\beta^{(1)},\qquad O_-=\mathcal C(S_M\setminus\mathrm{Box}'_P).
\]

\begin{lemma}\label{cm:lem:l0}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}: $M=\mathcal C(S_M)$, $O=\mathcal C(S_O)$, $O_-\le O\le M$, $l_0=\operatorname{rel}_{\mathcal R^E}(\mathsf M,\mathsf O)=m=\gamma_{j,\sigma^2}\bigl((B_N)^{(2)}_P\bigr)$, and, with $V=\operatorname{vol}B_N$,
\[
 |m-rV|\le10b\varepsilon\,rV,\qquad m\ge\tfrac9{10}rV>0,\qquad \varepsilon^2r\Delta^b\le\tfrac1{90}\varepsilon m .
\]
\end{lemma}

\begin{proof}
By \eqref{ec:eq:lift}, the atoms of $\mathsf M$ are $\langle o',e_\beta,e_\beta,A_{\mathfrak s}\rangle$ and $\langle o',0,e_\beta,0\rangle$, and $\mathsf O=\mathsf M\wedge\bigl(\langle o',0,1,N_{\mathfrak s}\rangle\vee\bigvee_\beta\langle o',e_\beta,e_\beta,A_{\mathfrak s}+\epsilon_{\mathfrak s}N_{\mathfrak s}\rangle\bigr)$.

The thresholds times $\sigma$ are $A$, $0$, $N$ and $A+\Delta$. By Lemma~\ref{cm:lem:atoms0}, $M=\mathcal C(S_M)$ and $O=\mathcal C(S_O)$. If $\omega\in S_M\setminus\mathrm{Box}'_P$, then either $\omega_\beta^{(1)}+\omega_\beta^{(2)}\ge A+\Delta$ for some $\beta$, or $\omega_\beta^{(2)}\ge R\ge5N$ for some $\beta$; in both cases $\omega\in S_O$.

Hence $S_M\setminus\mathrm{Box}'_P\subset S_O\subset S_M$, so $O_-\le O\le M$, $\operatorname{rel}(M,O)=\lambda(M)-\lambda(O)=m$, and
\[
 m=\gamma_{j,\sigma^2}(S_M\setminus S_O),\qquad S_M\setminus S_O=\Bigl\{\omega\in\mathrm{Box}_P:\ \omega^{(2)}\ge0,\ \sum_\beta\omega_\beta^{(2)}<N\Bigr\}=(B_N)^{(2)}_P .
\]
As $B_N\subset[0,4N]^{\mathcal B_0}$, (Par2) gives $|m-rV|\le10b\varepsilon rV$, and $10b\varepsilon\le\frac1{10}$ by (Par1). Finally $V=N^b/b!$, $\Delta=\varepsilon N$ and $b!\le b^b$, so, using $b\varepsilon\le\frac1{100}$ and $rV\le\frac{10}9m$,
\[
 \varepsilon^2r\Delta^b=\varepsilon^{b+2}b!\,rV\le\varepsilon(b\varepsilon)^{b+1}rV\le\frac\varepsilon{100}rV\le\frac\varepsilon{90}m .
\]
\end{proof}

\emph{Graded lifts.} Let $D'\in\N$. For $d\in\N^{\mathcal B_0}$ put $y(d)_\beta=d_\beta/p^{D'+j_\beta}$, and for $t\in\N^{\mathcal B_0}$ let $Q_t=\{d:\ \lfloor d_\beta/p^{D'}\rfloor=t_\beta\ (\beta\in\mathcal B_0)\}$, so that
\begin{equation}\label{cm:eq:Qt}
 d\in Q_t\ \Longrightarrow\ \frac{t_\beta}{w_\beta}\le y(d)_\beta<\frac{t_\beta+1}{w_\beta}\qquad(\beta\in\mathcal B_0).
\end{equation}
Let $\mathcal B_1=\{(\beta,i):\beta\in\mathcal B_0,\ 0\le i\le j_\beta\}$, and for $I\in\N^{\mathcal B_1}$ let $w(I)\in\N^{\mathcal B_0}$, $w(I)_\beta=\sum_iI_{\beta,i}p^i$. For $x\in\W^{\mathcal B_0}$ and $I\in\N^{\mathcal B_1}$ let $x^I=\prod_{(\beta,i)}x_{\beta,i}^{I_{\beta,i}}\in K$, where $x_{\beta,i}\in K$ is the $i$-th Witt coordinate of $x_\beta$.

\begin{definition}
A \emph{graded lift of $[O,M]$ at depth $D'$} is a graded dimension module $(\mathcal N,\mathcal E,(\mathcal N_d))$ over $K$ (Definition~\ref{cm:def:dimmod}) with a map $u\mapsto\tilde u$ from $\mathfrak L$ to $\operatorname{Sub}(\mathcal N)$ and operators $T_I\in\mathcal F_{w(I)}$ $(I\in\N^{\mathcal B_1})$ such that:
\begin{enumerate}
\item[(GL1)] $u\mapsto\tilde u$ is monotone and $\tilde 1=\mathcal N$;
\item[(GL2)] $\widetilde{u\wedge u'}=\tilde u\cap\tilde u'$ for all $u$ and all $u'\ge O_-$;
\item[(GL3)] $\widetilde{(u\wedge M)\vee O_-}=\tilde u$ for all $u$;
\item[(GL4)] $\lambda(u\wedge M)-\lambda(u\wedge O_-)\le\lambda(\tilde u)\le\lambda(u\wedge M)-\lambda(u\wedge O_-)+\varepsilon^2r\Delta^b$ for all $u$;
\item[(GL5)] if $\mathcal N_d\ne0$, then $y(d)_\beta\le R+\Delta+2$ for all $\beta$;
\item[(GL6)] $\mathcal N_d\subset\mathcal C\bigl(\mathrm{Box}'_P\cap\{\omega:\ \|y(\omega)-y(d)\|_\infty\le2\}\bigr)^\sim$ for all $d$;
\item[(GL7)] $\mathcal C(E)^\sim\subset \mathcal N_{Q(E)}$ for every Borel set $E$, where $Q(E)=\{d:\ \exists\omega\in E\cap\mathrm{Box}'_P,\ \|y(\omega)-y(d)\|_\infty\le2\}$;
\item[(GL8)] $T_0=1$; $T_I=0$ unless $w(I)_\beta<p^{D'+j_\beta+1}$ for all $\beta$; and $U_x=\sum_Ix^IT_I$ satisfies $U_{x+x'}=U_xU_{x'}$ for $x,x'\in\W^{\mathcal B_0}$.
\end{enumerate}
For $Q\subset\N^{\mathcal B_0}$ we write $\mathcal T(Q)$ for the span of the $T_I$ with $w(I)\in Q$.
\end{definition}

\begin{lemma}\label{cm:lem:gliftchar}
Let $(\mathcal N,\tilde{\ },T)$ be a graded lift of $[O,M]$ at depth $D'$, and let $\mathcal T(w)=\mathcal T(\{w\})$.
\begin{enumerate}
\item $\mathcal T(w)\mathcal T(w')\subset\mathcal T(w+w')$ and the $T_I$ commute; let $\mathcal A_T=\sum_w\mathcal T(w)$, a commutative $K$-subalgebra of $\mathcal E$, and $\mathcal T(w)\subset\mathcal F_w$.
\item $\mathbf T=\sum_IT_I\Xi^I\in\mathcal A_T[\Xi_{\beta,i}:(\beta,i)\in\mathcal B_1]$ is a character for the lengths $m_\beta=j_\beta+1$ and the weights $\operatorname{wt}(\Xi_{\beta,i})=p^ie_\beta$ (\S\ref{cm:sss:witt}; so $\operatorname{wt}(I)=w(I)$), with $\mathbf T(x)=U_x$ for $x\in\W^{\mathcal B_0}$, and $\mathcal G_{\mathbf T}(w)\subset\mathcal T(w)$.
\item There are unique $n_{\beta,i}\in\mathcal A_T$ $(\beta\in\mathcal B_0,\ i\ge0)$, almost all $0$, with $n_{\beta,i}^{p^{j_\beta+1}}=0$ and
\begin{equation}\label{cm:eq:Uprod}
 U_x=\prod_{\beta\in\mathcal B_0}\prod_{i\ge0}E_{j_\beta+1}\bigl(F^ix_\beta,n_{\beta,i}\bigr)\qquad(x\in\W^{\mathcal B_0});
\end{equation}
moreover $n_{\beta,i}\in\mathcal T(p^ie_\beta)$, and $n_{\beta,i}=0$ for $i\ge D'+j_\beta+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathbf T(\Xi+\Xi')-\mathbf T(\Xi)\mathbf T(\Xi')\in\mathcal E[\Xi,\Xi']$, with the Witt addition of (W1) in each $\beta$; the coordinates $(x+x')_{\beta,i}$, $i\le j_\beta$, depend only on the coordinates $\le i$. By (GL8) it vanishes at all points of $K^{2|\mathcal B_1|}$; its coefficients lie in a finite-dimensional $K$-subspace of $\mathcal E$ and $K$ is infinite, so it is $0$.

Comparing coefficients of $\Xi^I\Xi'^{I'}$ as in Lemma~\ref{cm:lem:charbasic}(1) gives $T_IT_{I'}=\sum_Js_{I,I',J}T_J$ with $\operatorname{wt}J=w(I)+w(I')$ and $s_{I,I',J}=s_{I',I,J}$, since Witt addition is commutative. This proves (1) ($T_I\in\mathcal F_{w(I)}$ and $\mathcal F_w$ is a subspace) and (2) (with $T_0=1$).

For (3), $\mathcal G_{\mathbf T}(w)\subset\mathcal T(w)=0$ if $w_\beta\ge p^{D'+j_\beta+1}$ for some $\beta$, by (GL8). Proposition~\ref{cm:prop:charclass} with $M=D'+\max_\beta j_\beta+1$ gives \eqref{cm:eq:Uprod} for $i<M$, with $n_{\beta,i}\in\mathcal T(p^ie_\beta)$, which vanishes for $i\ge D'+j_\beta+1$; put $n_{\beta,i}=0$ for $i\ge M$. Uniqueness is that of Proposition~\ref{cm:prop:charclass}.
\end{proof}

We call $n_{\beta,i}$ the \emph{leading operators} of the graded lift, and put $\mathbb K=\ker\prod_\beta n_{\beta,D'}^{\,w_\beta\lceil N\rceil}$.

\emph{Approximate Witt actions.} For $k\in\Z^{\mathcal B_0}$ let $\mathcal Q_k=\{\omega:\ \lfloor p^{D'}\omega_\beta^{(1)}\rfloor=k_\beta\ (\beta\in\mathcal B_0)\}$ and $e_k=e(\mathcal Q_k)$, with $e$ as in Lemma~\ref{cm:lem:cellproj}.

\begin{definition}\label{cm:def:action}
Let $D',c_U\in\N$. An \emph{approximate Witt action at depth $D'$ with defect $c_U$} is a family of invertible $\Psi_x\in\mathcal E_{\mathcal U}$ with $\Psi_x^{-1}\in\mathcal E_{\mathcal U}$ $(x\in\W^{\mathcal B_0})$ such that:
\begin{enumerate}
\item[(A1)] $\Psi_0=1$;
\item[(A2)] for $k,k'\in\Z^{\mathcal B_0}$ there are $\psi^{k',k}_I,\psi'^{k',k}_I\in\mathcal E_{\mathcal U}$ $(I\in\N^{\mathcal B_1})$, almost all $0$, with $\psi^{k',k}_I=\psi'^{k',k}_I=0$ unless $w(I)_\beta=(k_\beta-k'_\beta)p^{j_\beta}$ for all $\beta$, and
\[
 e_{k'}\Psi_xe_k=\sum_Ix^I\psi^{k',k}_I,\qquad e_{k'}\Psi_x^{-1}e_k=\sum_Ix^I\psi'^{k',k}_I\qquad(x\in\W^{\mathcal B_0});
\]
\item[(A3)] $\Psi_x$ commutes with $e(E)$ for every $E=\{\omega:\ (\omega_\beta^{(1)}+\omega_\beta^{(2)})_\beta\in F\}$, $F\subset\R^{\mathcal B_0}$ Borel;
\item[(A4)] $\Psi_x\bigl(\mathcal C(\{\omega:\ \omega_\beta^{(2)}\ge a\})\bigr)=\mathcal C(\{\omega:\ \omega_\beta^{(2)}\ge a\})$ for $\beta\in\mathcal B_0$, $a\in\R$;
\item[(A5)] $\Psi_{x'}^{-1}\Psi_x^{-1}\Psi_{x+x'}\bigl(\mathcal C(\{\omega:\ \omega_\beta^{(1)}\ge a\})\bigr)\subset\mathcal C(\{\omega:\ \omega_\beta^{(1)}\ge a-c_Up^{-D'}\})$ for $x,x'\in\W^{\mathcal B_0}$, $\beta\in\mathcal B_0$, $a\in\R$.
\end{enumerate}
\end{definition}

Thus $\Psi$ need not be a homomorphism; (A5) bounds the defect $\Psi_{x'}^{-1}\Psi_x^{-1}\Psi_{x+x'}$.

\begin{proposition}[Graded lifts]\label{cm:prop:glift}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $c_U\in\N$. There is $D_1$ such that for every $D'\ge D_1$ and every approximate Witt action $\Psi$ at depth $D'$ with defect $c_U$ there is a graded lift $(\mathcal N,\tilde{\ },T)$ of $[O,M]$ at depth $D'$ with the following property.
\begin{enumerate}
\item[(GL10$'$)] Let $x\in\W^{\mathcal B_0}$, $\emptyset\ne\mathcal T\subset\mathcal B_0$ and $Z:\R\to\mathfrak L$ with $\Psi_x\bigl(\mathcal C(H(1_{\mathcal T},0;a))\bigr)\subset Z(a-c_Up^{-D'})$ for all $a\in\R$, where $1_{\mathcal T}$ is the indicator of $\mathcal T$. Then
\[
 U_x(\mathcal N_d)\subset Z(a)^\sim\qquad\text{whenever}\qquad a\le\sum_{\beta\in\mathcal T}\bigl(A+\Delta-3-y(d)_\beta\bigr).
\]
\end{enumerate}
\end{proposition}

Proposition~\ref{cm:prop:glift} is proved in \S\ref{cm:sss:gliftproof}; the graded lift constructed there is called the graded lift \emph{built from $\Psi$}.

For $\beta\in\mathcal B_0$ and $k\in\Z$ let $e^\beta_k=e(\{\omega:\lfloor p^{D'}\omega_\beta^{(1)}\rfloor=k\})$, so $e_k=\prod_\beta e^\beta_{k_\beta}$ by Lemma~\ref{cm:lem:cellproj}. For $x\in\W$ and $i\in\N^{\{0,\dots,j_\beta\}}$ put $x^i=\prod_rx_r^{i_r}$, $x_r\in K$ the Witt coordinates, and let $U_\beta(x)=\phi_{\beta\#}U_{D'}(x)$ (Lemma~\ref{rp:lem:end}(3)).

\begin{lemma}[Graded polynomiality]\label{cm:lem:blockpoly}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $D'\in\N$ and $\beta\in\mathcal B_0$. Then:
\begin{enumerate}
\item[(B1)] for $k,k'\in\Z$ there are $\psi^{\beta,\pm}_{k',k,i}\in\mathcal E_{\mathcal U}$, almost all $0$, with $\psi^{\beta,\pm}_{k',k,i}=0$ unless $\sum_ri_rp^r=(k-k')p^{j_\beta}$, and
\[
 e^\beta_{k'}\,U_\beta(x)^{\pm1}\,e^\beta_k=\sum_ix^i\,\psi^{\beta,\pm}_{k',k,i}\qquad(x\in\W).
\]
\end{enumerate}
\end{lemma}

\begin{lemma}[Commutation]\label{cm:lem:blockcomm}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $D'\in\N$, $\beta\in\mathcal B_0$ and $x,x'\in\W$. Then:
\begin{enumerate}
\item[(B2)] $U_\beta(x)^{\pm1}$ commutes with $U_{\beta'}(x')^{\pm1}$ $(\beta'\ne\beta)$ and with $e(E)$ $(E\in\mathcal S_\beta)$, and maps $\mathcal C(E)$ $(E\in\mathcal S_\beta)$ and $\mathcal C(\{\omega:\omega_\beta^{(2)}\ge a\})$ $(a\in\R)$ onto themselves.
\end{enumerate}
\end{lemma}

\begin{lemma}[Splitting of the integer steps]\label{cm:lem:Y1}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $\beta\in\mathcal B_0$. Then
\begin{enumerate}
\item[(Y1)] $Y^\beta(a)=\bigl(Y^\beta(a)\cap\mathcal C(F)\bigr)+\bigl(Y^\beta(a)\cap\mathcal C(F^c)\bigr)$ for $a\in\R$ and $F\in\mathcal S_\beta$, in particular for $F=\mathrm{Box}_P$ of \S\ref{cm:sss:gauss}.
\end{enumerate}
\end{lemma}

\begin{lemma}[Tail of the integer steps]\label{cm:lem:Y2}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $\beta\in\mathcal B_0$. Then
\begin{enumerate}
\item[(Y2)] $\lambda\bigl(\mathcal C(E)\cap Y^\beta(a')\bigr)\le e^{-s^2/(4\sigma^2)}\gamma_{j,\sigma^2}(E)$ for every $s\ge0$, every Borel $E$ and all $a,a'\in\R$ such that $a\le\omega_\beta^{(1)}$ and $\omega_\beta^{(1)}+\frac{j_\beta\omega_\beta^{(1)}+\omega_\beta^{(2)}}{j_\beta+1}+s\le a+a'$ for all $\omega\in E$.
\end{enumerate}
\end{lemma}

\begin{proposition}[Frobenius action]\label{cm:prop:frob}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $Y:V\times\iota\to\W$. There is $c_U\in\N$ such that for all large $D'$ the operators $\Psi_x=\prod_{\beta\in\mathcal B_0}U_\beta(x_\beta)$ $(x\in\W^{\mathcal B_0})$ form an approximate Witt action at depth $D'$ with defect $c_U$ such that:
\begin{enumerate}
\item[(FA0)] $\Psi_{z^\beta}\bigl(\mathcal C(H(e_\beta,0;a))\bigr)\subset Y^\beta(a-c_Up^{-D'})$ for $\beta\in\mathcal B_0$ and $a\in\R$, where $z^\beta\in\W^{\mathcal B_0}$ has $z^\beta_\beta=p^{j_\beta}$ and $z^\beta_{\beta'}=0$ $(\beta'\ne\beta)$;
\item[(FA)] for all $v\in V$, $\emptyset\ne S\subset\iota$, $a\in\R$ and $x\in\W^{\mathcal B_0}$ with $\operatorname{Fr}^{D'+j_\beta}(x_\beta)=\operatorname{Fr}^{n_l-1}(Y_{v,l})$ $(\beta=(l,h))$,
\[
 \Psi_x\bigl(\mathcal C(H(1_{\mathcal T_S},0;a))\bigr)\subset Y_{v,S}(a-c_Up^{-D'}).
\]
\end{enumerate}
\end{proposition}

Lemmas~\ref{cm:lem:blockpoly}, \ref{cm:lem:blockcomm}, \ref{cm:lem:Y1}, \ref{cm:lem:Y2} and Proposition~\ref{cm:prop:frob} are proved in \S\ref{cm:sss:frobproof}, the last from Lemmas~\ref{cm:lem:blockpoly}, \ref{cm:lem:blockcomm} and~\ref{cm:lem:B3}, (R2), (R7), (Ce1) of Proposition~\ref{cm:prop:cells}, Lemma~\ref{cm:lem:atoms0} and Lemma~\ref{cm:lem:boxorder}.

\begin{corollary}\label{cm:cor:glift}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $Y:V\times\iota\to\W$. For all large $D'$ there is a graded lift of $[O,M]$ at depth $D'$ such that:
\begin{enumerate}
\item[(GL9)] $\lambda\bigl(\mathbb K\cap\mathcal N_{\{d:\ y(d)_\beta\le\lceil N\rceil\ \forall\beta\}}\bigr)\le5b\varepsilon^2r\Delta^b$;
\item[(GL10)] for all $v\in V$, $\emptyset\ne S\subset\iota$ and $x\in\W^{\mathcal B_0}$ with $\operatorname{Fr}^{D'+j_\beta}(x_\beta)=\operatorname{Fr}^{n_l-1}(Y_{v,l})$ $(\beta=(l,h))$,
\[
 U_x(\mathcal N_d)\subset Y_{v,S}(c)^\sim\qquad\text{whenever}\qquad c\le\sum_{\beta=(l,h),\,l\in S}\bigl(A+\Delta-3-y(d)_\beta\bigr).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Let $c_U$ and $\Psi$ be given by Proposition~\ref{cm:prop:frob}, with $D'\ge D_1$ of Proposition~\ref{cm:prop:glift}, and take the graded lift built from $\Psi$. It satisfies (GL9) by Proposition~\ref{cm:prop:gl9}, proved in \S\ref{cm:sss:gliftproof}. For $v,S,x$ as in (GL10), (FA) is the hypothesis of (GL10$'$) with $\mathcal T=\{\beta=(l,h):\ l\in S\}$ and $Z=Y_{v,S}$.
\end{proof}

\emph{Polynomial operators.} Let $K[X]=K[X_\beta:\beta\in\mathcal B_0]$, $X_\beta=X_{l,h}$, as in \S\ref{cm:sss:witt}. For $a\in\N^{\mathcal B_0}$ and $\omega:\iota\to\R_{\ge0}$ put
\[
 \operatorname{wt}_\omega(a)=\sum_{\beta=(l,h)}\omega_l\frac{a_\beta}{w_\beta},\quad \operatorname{wt}(a)=\operatorname{wt}_1(a),\quad \operatorname{wt}_S=\operatorname{wt}_{1_S},\quad \operatorname{wt}_l=\operatorname{wt}_{\{l\}},\quad v(a)=\sum_\beta j_\beta\frac{a_\beta}{w_\beta},
\]
so that $\operatorname{wt}(X^a)=\operatorname{wt}(a)$ in \S\ref{sssec:tests} and these agree with \S\ref{cm:sss:witt}. Let $\mathcal A=\{a:\operatorname{wt}(a)<N\}$; $|\mathcal A|=D$. Since $N<p$, Lemma~\ref{cm:lem:duality} gives $\pi_N:K[X]\to\mathcal P_N^*$; we identify $\mathcal P_N^*$ with $K^{\mathcal A}$ by the basis $(\pi_N(X^a))_{a\in\mathcal A}$, so that $\pi_N(\varphi)=(\varphi_a)_{a\in\mathcal A}$ is the vector of coefficients and $\ker\pi_N$ is spanned by the $X^a$ with $\operatorname{wt}(a)\ge N$. For $c\in\R$ let $K[X]_{S,\le c}$ be the span of the $X^a$ with $\operatorname{wt}_S(a)\le c$, and let
\[
 \mathcal S(a)=\bigl\{s\in\N^{\mathcal B_0}:\ \operatorname{wt}_l(s)=\operatorname{wt}_l(a)\ (l\in\iota),\ v(s)>v(a)\bigr\},\qquad X^{\top}=\prod_\beta X_\beta^{w_\beta\lceil N\rceil}.
\]

\begin{proposition}[Polynomial operators]\label{cm:prop:poly}
In the standing data, let $(\mathcal N,\tilde{\ },T)$ be a graded lift of $[O,M]$ at depth $D'$ with leading operators $n_{\beta,i}$. Then there are $K$-algebra homomorphisms $\varrho,\mu:K[X]\to\mathcal A_T\subset\mathcal E$ with $\mu(X_\beta)=n_{\beta,D'}$, so that $\mathbb K=\ker\mu(X^\top)$, such that:
\begin{enumerate}
\item[(Op1)] $\mu(X^a)\in\mathcal F_{p^{D'}a}$ for all $a$;
\item[(Op2)] $\varrho(X^a)-\mu(X^a)\in\sum_{s\in\mathcal S(a)}\mathcal F_{p^{D'}s}$ for all $a$;
\end{enumerate}
and for every $y\in\W^\iota$ and $x\in\W^{\mathcal B_0}$ with $\operatorname{Fr}^{D'+j_\beta}(x_\beta)=\operatorname{Fr}^{n_l-1}(y_l)$ $(\beta=(l,h))$ there are $e\in K[X]$ and $J\in\mathcal E$ such that, for all $\emptyset\ne S\subset\iota$ and $c\in\R$:
\begin{enumerate}
\item[(Tr1)] $\pi_N\bigl(e\cdot K[X]_{S,\le c}\bigr)$ is the annihilator in $\mathcal P_N^*=K^{\mathcal A}$ of\\ $\{P\in\mathcal P_N:\ \text{the order of $P$ on $S$ at $y$ is }>c\}$;
\item[(Tr2)] $J\in\mathcal T\bigl(\{w:\ w_\beta\le2p^{D'+j_\beta}\ \forall\beta\}\bigr)$;
\item[(Tr3)] $\varrho(e)-U_xJ\in\mathcal T\bigl(\{w:\ \sum_\beta w_\beta/p^{D'+j_\beta}\ge p\}\bigr)$.
\end{enumerate}
\end{proposition}

The next proposition uses (B) of Lemma~\ref{cm:inp:glift} (Remark~\ref{cm:rem:model}(b)); it is proved in \S\ref{cm:sss:box}.

\begin{proposition}[Restriction to a good box]\label{cm:inp:model}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, for every $Y:V\times\iota\to\W$ there are a lattice $L'$ with a monotone modular function $\lambda'$, maps $f:\mathfrak L\to L'$ and $g:\Sigma_N\to L'$, and $v\ge0$, such that
\begin{enumerate}
\item[(Res1)] $f$ is an $(O,M,\lambda(O),\frac{C_b}6\varepsilon m)$-restriction;
\item[(Res2)] $g$ satisfies the first three identities of \eqref{cm:eq:gprops};
\item[(Res3)] $|\Pi_wv-r|\le C_g\varepsilon r$;
\item[(Res4)] for every test atom $\mathsf a$ over $V$ which is $\mathrm T(v',S,\theta)$ with $S\ne\emptyset$, $\theta\ge0$, or $\mathrm C(\omega,\gamma)$ with $\omega\le1$, $\max_l\omega_l\ge\frac12$, $\gamma\ge0$,
\[
 \mathrm d\bigl(f(Z_{\mathsf a}),g(\Lambda_N(\mathsf a))\bigr)\le\frac{C_b}6\varepsilon m,
\]
where $Z_{\mathsf a}\in\mathfrak L$ is the realization in $\mathcal R^E$ of the lift $\mathsf a^{\mathfrak s}$ at the points $Y^{\operatorname{Fr}}$ of Lemma~\ref{ec:inp:compare}, and $\Lambda_N(\mathsf a)=\Lambda^Y_N(\mathsf a)$ is that of Definition~\ref{def:lengthp}.
\end{enumerate}
\end{proposition}

\begin{corollary}\label{cm:cor:datum}
In the situation of Proposition~\ref{cm:inp:model}, let $L',\lambda',f,g,v$ be given by it. Then the hypotheses of Lemma~\ref{cm:lem:countcmp} hold with $L=\mathfrak L$, the given $O\le M$, and $e=\frac{C_b}6\varepsilon m$, for $\alpha$ the set of test atoms of (Res4), $Z_{\mathsf a}$ and $\Lambda_{\mathsf a}=\Lambda_N(\mathsf a)$ as in (Res4).
\end{corollary}

\begin{proof}
(Res1), (Res2) and (Res4) are the corresponding hypotheses. By Lemma~\ref{cm:lem:l0}, $|m-rV|\le10b\varepsilon rV$; with (Res3), Lemma~\ref{cm:lem:totalcount} gives $|Dv-m|\le C_3\varepsilon m$, where, since $C=b(2b)^b\ge2$, $1+C\le2C$, $C_g\le70b$ and $10b\le10C$,
\begin{equation}\label{cm:eq:C3}
 C_3=2\bigl(C+(1+C)C_g+10b\bigr)\le2(11C+140bC)\le302\,b^2(2b)^b\le\frac{C_b}6 .
\end{equation}
Finally $O\le Z_{\mathsf a}\le M$: by \eqref{ec:eq:lift}, $\mathsf a^{\mathfrak s}=(\mathsf M\wedge\langle\mathsf a\rangle)\vee\mathsf O$, so $Z_{\mathsf a}=(M\cap Z'_{\mathsf a})+O$ for the realized step $Z'_{\mathsf a}$, and $O\le M$ by Lemma~\ref{cm:lem:l0}.
\end{proof}

\begin{remark}\label{cm:rem:model}
The cell systems are obtained from (R1)--(R7) and Lemma~\ref{cm:inp:glift} as follows (Propositions~\ref{cm:inp:gauss} and~\ref{cm:prop:cells}); Propositions~\ref{cm:prop:frob}, \ref{cm:prop:glift}, \ref{cm:prop:poly} and~\ref{cm:inp:model} are proved in \S\ref{cm:sss:frobproof}, \S\ref{cm:sss:gliftproof}, \S\ref{cm:sss:polyproof} and \S\ref{cm:sss:box}.
\begin{enumerate}
\item[(a)] The joint cell system (Proposition~\ref{cm:inp:gauss}) is a product construction: the coordinate cell systems of the blocks, embedded by the $\phi_\beta$, have pairwise orthogonal points by (R1), so their cells commute (Lemma~\ref{cm:lem:commcells}); the finite products of cells form a Boolean algebra, whose length is countably additive by compactness and extends by limits in $\mathfrak L$ (Lemma~\ref{cm:lem:dlimit}); its law is identified with $\gamma_{j,\sigma^2}$ by the normality and the Gram identity of (R2).

The cells of the blocks, (Ce1), (B0), (S) and the splitting (Z) of the steps of $z_\beta=y_\beta(0)\boxplus y_\beta(p^{j_\beta})$ (Proposition~\ref{cm:prop:cells}) follow by inner product computations with (G1), (G2) and the splitting calculus of \S\ref{gm:sss:line}; with (Z), the steps of $z_\beta$ and the cells have a joint Gaussian law, which gives the tail estimate (Y2) (Lemma~\ref{cm:lem:Y2}).

The realization of the atoms at the point $0$ (Lemma~\ref{cm:lem:atoms0}) and the projections $e(E)$ (Lemma~\ref{cm:lem:cellproj}) are derived as well.
\item[(b)] Lemma~\ref{cm:inp:glift} concerns one block at a time. (B) identifies the block datum of (R1) with a Gaussian model of \S\ref{ss:gauss}, so that $U_D(x)$ is the product \eqref{cm:eq:UD} of conjugates of torus elements of the transported coordinate torus data, which share the opposite point $n^-_\beta$; it is a product of digit operators, and the approximate additivity (B3) of $x\mapsto U_D(x)\cdot o_\beta$ follows from the interpolation properties (J1)--(J3), which every filtered space over $K$ has (Theorems~\ref{gm:thm:J12} and~\ref{gm:thm:J3}), through the word properties (Theorem~\ref{gm:thm:wordprops}) and the word congruence (Theorem~\ref{gm:thm:wcong}), and the Witt congruence (Lemmas~\ref{gm:lem:witt}, \ref{gm:lem:wittword} and~\ref{cm:lem:B3}).

The two identities of the datum on the projective line $\mathbb P^1(\F_p)$ are the axiom (G6) of Definition~\ref{gm:def:model}; with the interpolation properties (J1)--(J3) they give (R), the fixation of the lines $\langle v\rangle$ with $v_a=1$ along $e_a$, and (P), (Fx) for basis words (\S\ref{gm:sss:proj}); the degeneration property (Dg), which every Gaussian model has (Theorem~\ref{gm:thm:degen}), passes from basis words to all vector words.

The clauses (B0) and (S) of Proposition~\ref{cm:prop:cells} relate the cells of these torus data to the cells $\mathcal C$. The graded polynomiality (B1) and the commutation (B2) follow (Lemmas~\ref{cm:lem:blockpoly} and~\ref{cm:lem:blockcomm}); the compatibility with Frobenius and the passage to all blocks are proved in Proposition~\ref{cm:prop:frob} from (R2) and (R7); the graded lift and (GL10) are then constructed in \S\ref{cm:sss:gliftproof}.
\item[(c)] The statements (Y1), (Y2) (Lemmas~\ref{cm:lem:Y1} and~\ref{cm:lem:Y2}) and (FA0) concern the realization at the integer points $z^\beta$. From them the kernel bound (GL9) is proved in Proposition~\ref{cm:prop:gl9}, one basic coordinate at a time.
\end{enumerate}
\end{remark}

\subsection{Proof of Proposition~\ref{cm:prop:frob}}\label{cm:sss:frobproof}
We prove Lemma~\ref{cm:lem:blockpoly}, from the triangularity of the torus elements of one block with respect to its cells, Lemmas~\ref{cm:lem:blockcomm} and~\ref{cm:lem:Y1}, from the splitting (S), Lemma~\ref{cm:lem:Y2}, from (Z) and a Gaussian computation, and Proposition~\ref{cm:prop:frob}: the operators of the blocks commute, so their product inherits (A1)--(A5) from (B1)--(B3), and (R7) moves the steps of each block; a monotonicity of $\boxplus$ (Lemma~\ref{cm:lem:boxorder}) combines the blocks.

For points $x,y$ of a filtered space write $x\preceq_cy$ if $x_{\ge a}\subset y_{\ge a-c}$ for all $a\in\R$, and for a definable automorphism $f$ let $f\cdot x$ be the point with steps $f(x_{\ge a})$ (Lemma~\ref{rp:lem:end}(2), Proposition~\ref{rp:prop:points}($\Phi$5)).

\begin{lemma}\label{cm:lem:boxorder}
Let $x,x',y,y'$ be points of a filtered space $\mathcal M$ and $c,c'\in\R$.
\begin{enumerate}
\item If $x\preceq_cy$ and $x'\preceq_{c'}y'$, then $x\boxplus x'\preceq_{c+c'}y\boxplus y'$.
\item $f\cdot(x\boxplus x')=(f\cdot x)\boxplus(f\cdot x')$ for every definable automorphism $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(2) By Lemma~\ref{rp:lem:end}(2), $S\mapsto f\cdot S$ is a lattice automorphism preserving $\lambda$, so $y\mapsto f\cdot y$ is a bijective isometry of $\mathcal P(\mathcal M)$ with inverse $y\mapsto f^{-1}\cdot y$ (Proposition~\ref{rp:prop:points}($\Phi$5)).

Hence it maps the midpoint $m(x,x')$, characterized by \eqref{rp:eq:CN}, to $m(f\cdot x,f\cdot x')$, and $f\cdot(2\cdot m)=2\cdot(f\cdot m)$ by ($\Phi$1); the claim follows from $x\boxplus x'=2\cdot m(x,x')$ (Definition~\ref{rp:def:boxplus}).

(1) For a point $y$ and $c\in\R$ let $\tau_cy$ have the steps $(\tau_cy)_{\ge a}=y_{\ge a-c}$. By uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{\tau_cx,\tau_{c'}y}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(u+c,v+c')$; so $\tau_cy$ is a point and $\operatorname{dist}(\tau_cx,\tau_cy)=\operatorname{dist}(x,y)$. Then $x\preceq_cy$ means $x\preceq_0\tau_cy$, and (1) follows from
\begin{equation}
 \text{(i) } x\preceq_0y,\ x'\preceq_0y'\ \Rightarrow\ x\boxplus x'\preceq_0y\boxplus y';\qquad \text{(ii) } \tau_cy\boxplus\tau_{c'}y'=\tau_{c+c'}(y\boxplus y').
\end{equation}
\emph{Closedness.} If $u_k\to u$, $v_k\to v$ and $u_k\preceq_0v_k$, then $u\preceq_0v$. Indeed, by the triangle inequality of \eqref{eq:relrules}, $\operatorname{rel}(A,B)\le\operatorname{rel}(A,A')+\operatorname{rel}(A',B')+\operatorname{rel}(B',B)\le\mathrm d(A,A')+\operatorname{rel}(A',B')+\mathrm d(B,B')$, so by Lemma~\ref{rp:lem:metric}(4)
\[
 \int_\R\operatorname{rel}(u_{\ge a},v_{\ge a})\,da\le\int_\R\operatorname{rel}(u_{k,\ge a},v_{k,\ge a})\,da+\operatorname{dist}(u,u_k)+\operatorname{dist}(v,v_k)\longrightarrow0 .
\]
So $u_{\ge a}\subset v_{\ge a}$ for $a$ outside a null set $N$ ((C2) of Definition~\ref{c0:def:lencat}). For $a\in\R$ and $a'<a$ pick $a''\in(a',a)\setminus N$; then $u_{\ge a}\subset u_{\ge a''}\subset v_{\ge a''}\subset v_{\ge a'}$, so $u_{\ge a}\subset\bigwedge_{a'<a}v_{\ge a'}=v_{\ge a}$.

\emph{Step-finite points.} For step-finite $x,x'$, Proposition~\ref{rp:prop:points}(1) and the definition of the sum before Lemma~\ref{rp:lem:sum} give $(x\boxplus x')_{\ge a}=\bigvee_bx_{\ge b}\wedge x'_{\ge a-b}$. This is monotone in $x,x'$, which is (i), and
\[
 \bigvee_bx_{\ge b-c}\wedge x'_{\ge a-b-c'}=(x\boxplus x')_{\ge a-c-c'},
\]
which is (ii); $\tau_c$ preserves step-finiteness.

\emph{General points.} Let $w_k(x)$ be the step-finite points of the proof of Lemma~\ref{rp:lem:densecomplete}(1), $w_k(x)_{\ge a}=x_{\ge h_k(a)}$ with $h_k$ independent of $x$; so $x\preceq_0y$ implies $w_k(x)\preceq_0w_k(y)$, and $w_k(x)\to x$. By the step-finite case and ($\Phi$2), $w_k(x)\boxplus w_k(x')\to x\boxplus x'$ and $w_k(y)\boxplus w_k(y')\to y\boxplus y'$, and closedness gives (i).

For (ii), both sides of $\tau_cw_k(y)\boxplus\tau_{c'}w_k(y')=\tau_{c+c'}(w_k(y)\boxplus w_k(y'))$ converge, by ($\Phi$2) and the isometry $\tau$, to the two sides of (ii).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cm:lem:blockpoly}]
Write $D=D'$, $m=j_\beta$, $\mathsf N_w=\mathsf N_{\beta,w}$, $C_w=C_{\beta,w}$, $\tau=\tau^0_{D,\cdot}$, $I_a=[ap^{-D},(a+1)p^{-D})$ $(a\in\Z)$, and let $\pi_a$ be the projection of $\Omega_\beta$ onto $C_0(I_a)$ along $C_0(I_a^c)$, a definable map by Lemma~\ref{cm:lem:fsdim}(2) (applied to the dimension module of $\Omega_\beta$; $C_0(I_a)\cap C_0(I_a^c)=0$ and $C_0(I_a)+C_0(I_a^c)=W$ as in Lemma~\ref{cm:lem:cellproj}).

\emph{Lower half-lines.} For $s\in\R$ put $H(s)=C_0((-\infty,s))$. For every $w$,
\[
 C_w((-\infty,-a])=(n^-_\beta)_{\ge a}=C_0((-\infty,-a]),
\]
as all $\mathsf N_w$ have the opposite point $n^-_\beta$. Hence $\lambda\circ C_w$ and $\lambda\circ C_0$ agree on these half-lines, so $\operatorname{law}(L_\beta(w))=\operatorname{law}(L_\beta(0))$, and $C_w((-\infty,s))$ and $H(s)$ both contain $J=\bigvee_kC_0((-\infty,s-\frac1k])$, with $\lambda(J)=\lim_k\lambda(C_0((-\infty,s-\frac1k]))=\lambda(H(s))=\lambda(C_w((-\infty,s)))$ (Lemma~\ref{c0:lem:lambda}(6)); so $C_w((-\infty,s))=J=H(s)$ by strict monotonicity. With $H_a=H(ap^{-D})$, for every $w$,
\begin{equation}\label{cm:eq:Ha}
 H_{a+1}=H_a\oplus C_w(I_a),\qquad \tau^w_{D,t}(H_a)=H_a,\qquad \tau^w_{D,t}x=t^ax\ \ (x\in C_w(I_a)).
\end{equation}
The first holds as $C_w$ is a lattice map with $C_w(\emptyset)=0$. For the second, $\tau^w_{D,t}$ maps $C_w(I_i)$ into itself, hence $C_w([-kp^{-D},ap^{-D}))=\sum_{-k\le i<a}C_w(I_i)$ into itself. These sets increase with $k$ and lie in $C_w((-\infty,ap^{-D}))=H_a$; their join $J'$ satisfies $J'\subset H_a$ and, as $\lambda\circ C_w=\lambda\circ C_0$ (the laws of $L_\beta(w)$, $L_\beta(0)$ agree) and by Lemma~\ref{c0:lem:lambda}(6), $\lambda(J')=\lim_k\lambda(C_0([-kp^{-D},ap^{-D})))=\lambda(H_a)$; so $J'=H_a$ by strict monotonicity, and $H_a$ is the join of these sets over $k$.

A definable automorphism preserves joins (Lemma~\ref{rp:lem:end}(2)). The third is Definition~\ref{rp:def:torus}. In particular $\tau_t$ maps $C_0(I_a)$ and $C_0(I_a^c)=H_a\vee C_0([(a+1)p^{-D},\infty))$ into themselves, so $\pi_a\tau_t=\tau_t\pi_a=t^a\pi_a$.

\emph{One factor.} Let $\rho=\tau^{w'}_{D,-1}\tau_{-1}$; then $\rho^{-1}=\tau_{-1}\tau^{w'}_{D,-1}$. By \eqref{cm:eq:Ha}, $\rho^{\pm1}(H_a)=H_a$ for all $a$. For $x\in C_0(I_a)$, $\tau_{-1}x=(-1)^ax$ and $\tau^{w'}_{D,-1}$ acts on $H_{a+1}/H_a$ by $(-1)^a$ (\eqref{cm:eq:Ha} for $w'$), so $\rho^{\pm1}x\in x+H_a$. As $\pi_a$ vanishes on $H_a\subset C_0(I_a^c)$ and is the identity on $C_0(I_a)$,
\[
 \pi_a\rho^{\pm1}\pi_a=\pi_a,\qquad \pi_a\rho^{\pm1}\pi_b=0\quad(b<a),
\]
the second because $\pi_bW\subset H_{b+1}\subset H_a$. Put $c^\pm_{a,b}(w)=\pi_a\rho^{\pm1}\pi_b$ ($\rho$ depends on $w$ through $w'$). For $u=u_D(w,t)$ and $t\ne0$, $\pi_au^{\pm1}\pi_b=\pi_a\tau_t^{-1}\rho^{\pm1}\tau_t\pi_b=t^{b-a}c^\pm_{a,b}(w)$; for $t=0$ both sides equal $\delta_{a,b}\pi_a$ if $b\ge a$, and $0$ if $b<a$. So, for all $t\in K$,
\begin{equation}\label{cm:eq:onefactor}
 \pi_au_D(w,t)^{\pm1}\pi_b=\begin{cases}t^{b-a}c^\pm_{a,b}(w)&b\ge a,\\0&b<a,\end{cases}\qquad u_D(w,t)^{\pm1}(H_a)=H_a .
\end{equation}

\emph{Products.} Let $f_1,\dots,f_q$ map every $H_a$ into itself, with $\pi_af_r\pi_b=0$ for $b<a$. Then
\[
 \pi_af_1\cdots f_q\pi_b=\sum_{a=a_0\le a_1\le\dots\le a_q=b}\ \prod_{r=1}^q\pi_{a_{r-1}}f_r\pi_{a_r}.
\]
Indeed, if $b<a$, then $f_q\pi_bW\subset H_{b+1}\subset H_a$ and the left side vanishes. If $b\ge a$, then $f_q\pi_bW\subset H_{b+1}=H_a\oplus\bigoplus_{a\le c\le b}C_0(I_c)$ by \eqref{cm:eq:Ha}; on this space $1=p_{H_a}+\sum_{a\le c\le b}\pi_c$, where $p_{H_a}$ is the projection to $H_a$, and $\pi_af_1\cdots f_{q-1}$ vanishes on $H_a$ (as $f_1,\dots,f_{q-1}$ map $H_a$ into itself and $H_a\subset C_0(I_a^c)$).

We argue by induction on $q$. For $q=1$ the right side is $\pi_af_1\pi_b$ if $b\ge a$ and the empty sum $0$ if $b<a$. For $q\ge2$ and $b\ge a$, by the above and the case $q-1$ (applied to $f_1,\dots,f_{q-1}$, which satisfy the same hypotheses),
\[
 \pi_af_1\cdots f_q\pi_b=\sum_{a\le c\le b}\bigl(\pi_af_1\cdots f_{q-1}\pi_c\bigr)\bigl(\pi_cf_q\pi_b\bigr)=\sum_{a\le c\le b}\ \sum_{a=a_0\le\dots\le a_{q-1}=c}\ \prod_{r=1}^{q-1}\pi_{a_{r-1}}f_r\pi_{a_r}\cdot\pi_cf_q\pi_b,
\]
which is the sum over the chains with $a_{q-1}=c$, $a_q=b$; for $b<a$ both sides vanish.

Apply this to $U_D(x)$, a product of the $u_D(p^r,t_r)$ with $t_r=x_r^{p^{m-r}}$, and to $U_D(x)^{-1}$, the product of the $u_D(p^r,t_r)^{-1}$ in the reverse order. By \eqref{cm:eq:onefactor}, $\pi_aU_D(x)^{\pm1}\pi_b$ is a sum over the finitely many chains from $a$ to $b$ of $\prod_rt_r^{e_r}$ times a product of the $c^\pm_{a_{r-1},a_r}(p^r)$, with $e_r\ge0$ and $\sum_re_r=b-a$; and $\prod_rt_r^{e_r}=x^i$ with $i_r=e_rp^{m-r}$, so $\sum_ri_rp^r=(b-a)p^m$. It vanishes if $b<a$.

\emph{Transport.} By (Ce0), $\phi_\beta(C_0(G))=\mathcal C(\{\omega:\omega^{(1)}_\beta\in G\})$ for Borel $G\subset\R$, as $C_0(G)=C^\beta(\{x:x_0\in G\})$; in particular for $G=I_a,I_a^c$. The graph of $\pi_a$ is $t'(C_0(I_a)\oplus C_0(I_a^c))$ with $t'$ as in Lemma~\ref{cm:lem:fsdim}(2), so $\phi_{\beta\#}\pi_a$ is the projection onto $\phi_\beta C_0(I_a)$ along $\phi_\beta C_0(I_a^c)$, i.e.\ $\phi_{\beta\#}\pi_a=e^\beta_a$.

Applying the homomorphism $\phi_{\beta\#}$ (Lemma~\ref{rp:lem:end}(3)) gives (B1) with $\psi^{\beta,\pm}_{k',k,i}$ the images of the sums of products of the $c^\pm$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cm:lem:blockcomm}]
Let $\mathsf N$ be a complete torus datum on $\mathcal U$ with cells $C$, $D\in\N$, $t\in K^\times$, $\tau=\tau^{\mathsf N}_{D,t}$, and let $T\in\mathfrak L$ split along $\mathsf N$. We claim $\tau(T)=T$. As $K=\overline\F_p$, $t$ has a finite order $r$. Let $G_q=\{a:\lfloor ap^D\rfloor\equiv q\bmod r\}$ $(0\le q<r)$. Put $R_k=\bigcup_{q\ge k}G_q$, so
\[
 R_0=\R,\qquad R_r=\emptyset,\qquad R_k\cap G_k^c=R_{k+1}.
\]
We show by induction on $k\le r$ that
\[
 T=\sum_{q<k}\bigl(T\cap C(G_q)\bigr)+\bigl(T\cap C(R_k)\bigr).
\]
For $k=0$ this is $T=T\cap\mathcal U$. For $k<r$, $T=(T\cap C(G_k))+(T\cap C(G_k^c))$ as $T$ splits along $\mathsf N$; as $T\cap C(G_k)\subset C(R_k)$, the modular law and $C(G_k^c)\cap C(R_k)=C(R_{k+1})$ give
\[
 T\cap C(R_k)=\bigl(T\cap C(G_k)\bigr)+\bigl(T\cap C(G_k^c)\cap C(R_k)\bigr)=\bigl(T\cap C(G_k)\bigr)+\bigl(T\cap C(R_{k+1})\bigr),
\]
which is the step. For $k=r$,
\[
 C(R_r)=0,\qquad T=\sum_{q<r}\bigl(T\cap C(G_q)\bigr).
\]
The kernel of $(\tau-t^q)|_{C(G_q)}$ lies in $\mathfrak L$ (Lemma~\ref{rp:lem:end}(1)) and contains $C(G_q\cap[-m p^{-D},mp^{-D}))$ for all $m$, a finite join of graded cells; as in Lemma~\ref{rp:lem:torus}(1), its length tends to $\lambda(C(G_q))$, so $\tau=t^q$ on $C(G_q)$ by strict monotonicity. Hence $\tau(T)\subset T$, and also $\tau^{-1}(T)=\tau^{\mathsf N}_{D,t^{-1}}(T)\subset T$.

By Lemma~\ref{rp:lem:torus}(2) and Lemma~\ref{rp:lem:end}(3), $U_\beta(x)^{\pm1}$ is a product of the $\tau^{\phi_{\beta*}\mathsf N_{\beta,w}}_{D',t}$, $w\in\Z$, $t\in K^\times$. So by (S) and the claim, $U_\beta(x)^{\pm1}$ maps $\mathcal C(E)$ $(E\in\mathcal S_\beta)$ and $\mathcal C(\{\omega^{(2)}_\beta\ge a\})$ onto themselves.

As $E^c\in\mathcal S_\beta$ with $E$, a map $f$ with $f\mathcal C(E)=\mathcal C(E)$ and $f\mathcal C(E^c)=\mathcal C(E^c)$ commutes with $e(E)$ (Lemma~\ref{cm:lem:cellproj}): for $v=v_1+v_2$, $v_1\in\mathcal C(E)$, $v_2\in\mathcal C(E^c)$, $e(E)fv=fv_1=fe(E)v$.

Let
\[
 \beta'\ne\beta,\qquad \tau=\tau^{\phi_{\beta*}\mathsf N_{\beta,w}}_{D',t},\qquad \tau'=\tau^{\phi_{\beta'*}\mathsf N_{\beta',w'}}_{D',t'}.
\]
By (S) and the claim, $\tau$ maps every graded cell $P'_i$ of $\phi_{\beta'*}\mathsf N_{\beta',w'}$ into itself, and $\tau'=t'^i$ on $P'_i$; so $\ker(\tau\tau'-\tau'\tau)\in\mathfrak L$ contains every $P'_i$, and, as in Lemma~\ref{rp:lem:torus}(1), it is $\mathcal U$. Hence the factors of $U_\beta(x)^{\pm1}$ and $U_{\beta'}(x')^{\pm1}$ commute.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cm:lem:Y1}]
Let
\[
 w=p^{j_\beta},\qquad Y=Y^\beta(a),\qquad Y'=\phi_\beta C_{\beta,w}((-\infty,a)).
\]
As $\phi_{\beta*}L_\beta(w)=y_\beta(w)$, $Y=\phi_\beta C_{\beta,w}([a,\infty))$, so $Y\cap Y'=0$ and $Y+Y'=\mathcal U$. As $F,F^c\in\mathcal S_\beta$, (S) gives $\mathcal C(F)\subset Y_0+Y'_0$ and $\mathcal C(F^c)\subset Y_0+Y'_0$, where $Y_0=(Y\cap\mathcal C(F))+(Y\cap\mathcal C(F^c))\subset Y$ and
\[
 Y'_0=(Y'\cap\mathcal C(F))+(Y'\cap\mathcal C(F^c))\subset Y'.
\]
Hence $Y_0+Y'_0=\mathcal C(F)+\mathcal C(F^c)=\mathcal U$, and by the modular law
\[
 Y=Y\cap(Y_0+Y'_0)=Y_0+(Y\cap Y'_0)\subset Y_0+(Y\cap Y')=Y_0\subset Y .
\]
$\mathrm{Box}_P$ is defined by conditions on the sums $\omega^{(1)}_{\beta'}+\omega^{(2)}_{\beta'}$, so it lies in $\mathcal S_\beta$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cm:lem:Y2}]
Let $m=j_\beta$, $\gamma=\gamma_{j,\sigma^2}$, $\mathcal Q=\mathcal B_0\times\{0,1\}$, $\omega_{(\beta',0)}=\omega^{(1)}_{\beta'}$, $\omega_{(\beta',1)}=\omega^{(2)}_{\beta'}$, $v_q=(j_{\beta'}+1)\sigma^2$ for $q=(\beta',i)$, and let $\delta^q_i$ be the unit weight at the index $q$ and the Witt index $i$.

\emph{Step 1: $z_\beta$ is realized.} In $V_m$, $\langle e_0\rangle+\langle e_0+p^me_1\rangle=\langle e_0\rangle\oplus L_1(e_1)$ and $\langle e_0\rangle\cap\langle e_0+p^me_1\rangle=L_m(e_0)$: if $ae_0=b(e_0+p^me_1)$, then $a=b$ and $bp^m=0$, so $b\in pR_m$. By (G1) and Lemma~\ref{gm:lem:datum}(1),
\[
 \zeta_\beta\langle e_0\rangle\boxplus\zeta_\beta\langle e_0+p^me_1\rangle=\bigl(\zeta_\beta\langle e_0\rangle\boxplus\zeta_\beta L_1(e_1)\bigr)\boxplus\zeta_\beta L_m(e_0).
\]
Apply $\phi_{\beta*}$, which commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)). By (R1),
\[
 \begin{gathered}
 \phi_{\beta*}\zeta_\beta L_{i+1}(e_0)=\zeta(E_{\beta^\natural,0},e_i),\\
 \phi_{\beta*}\zeta_\beta L_1(e_1)=\zeta(E_{\beta^\natural,1},e_0),\qquad \zeta_\beta L_0(e_0)=\zeta_\beta(0)=0.
 \end{gathered}
\]
With (R2) (base identity, restriction, additivity),
\[
 z_\beta=\xi(E,\mathbf 1,\varpi_\beta),\qquad\varpi_\beta=\delta^{(\beta^\natural,0)}_m+\delta^{(\beta^\natural,1)}_0+\delta^{(\beta^\natural,0)}_{m-1}\quad(\delta^{(\beta^\natural,0)}_{-1}=0).
\]

\emph{Step 2: the joint law.} Let $\mu$ be the measure of Lemma~\ref{cm:lem:joint} for $y=z_\beta$, which applies by (Z). For $a\in[0,\infty)^{\mathcal Q}$, $b\ge0$ and $f=\sum_qa_q\omega_q$, the computation in the proof of Lemma~\ref{cm:lem:atoms0} and (R2) give $\mathcal P(f)\boxplus b\cdot z_\beta=\xi\bigl(E,\mathbf 1,\sum_qa_q\delta^q_{j_q}+b\varpi_\beta\bigr)$ ($\delta^q_{j_q}$ the unit weight at the covector $(\beta'^\natural,i)$ and the Witt index $j_q=j_{\beta'}$ for $q=(\beta',i)$, as in \eqref{cm:eq:varpinat}), a normal point whose variance is, by the Gram identity of (R2),
\[
 Q(a,b)=\sum_qa_q^2v_q+2b\sum_qa_qc_q+b^2V,\qquad V=(4m+2)\sigma^2,
\]
with $c_{(\beta,0)}=(2m+1)\sigma^2$, $c_{(\beta,1)}=\sigma^2$ and $c_q=0$ otherwise.
By Lemmas~\ref{cm:lem:sumlaw}(1) and~\ref{cm:lem:joint} (for $b=0$ by Lemma~\ref{cm:lem:fpoints}(1)), the law of $(\omega,v)\mapsto f(\omega)+bv$ under $\mu$ is $\operatorname{law}(\mathcal P(f)\boxplus b\cdot z_\beta)=\mathcal N(0,Q(a,b))$. $Q$ is the quadratic form of the centred Gaussian measure $\Gamma$ on $\R^{\mathcal Q}\times\R$ with $\operatorname{Var}\omega_q=v_q$, $\operatorname{Cov}(\omega_q,\omega_{q'})=0$ $(q\ne q')$, $\operatorname{Cov}(\omega_q,v)=c_q$, $\operatorname{Var}v=V$, which exists as $V-\sum_qc_q^2/v_q=\frac{2m}{m+1}\sigma^2\ge0$ (Schur complement; see Step 3).

So the Laplace transforms of $\mu$ and $\Gamma$ are finite and equal on the open cone $(0,\infty)^{\mathcal Q}\times(0,\infty)$. A finite Borel measure whose Laplace transform is finite on a nonempty open set $U$ is determined by its values on $U$: the transform extends holomorphically to $U+i\R^{\mathcal Q\sqcup\{v\}}$, and its restriction to $u_0+i\R^{\mathcal Q\sqcup\{v\}}$ $(u_0\in U)$ is the Fourier transform of $e^{\langle u_0,\cdot\rangle}\mu$. Hence $\mu=\Gamma$.

\emph{Step 3: the tail.} Let $\ell(\omega)=\sum_qr_q\omega_q=\omega^{(1)}_\beta+\frac{m\omega^{(1)}_\beta+\omega^{(2)}_\beta}{m+1}$, $r_{(\beta,0)}=\frac{2m+1}{m+1}$, $r_{(\beta,1)}=\frac1{m+1}$, $r_q=0$ otherwise. Under $\Gamma$, $W=v-\ell(\omega)$ satisfies $\operatorname{Cov}(W,\omega_q)=c_q-r_qv_q=0$ for all $q$, so $W$ is independent of $\omega$, and
\[
 \operatorname{Var}W=V-\sum_qr_q^2v_q=\Bigl(4m+2-\frac{(2m+1)^2+1}{m+1}\Bigr)\sigma^2=\frac{2m}{m+1}\sigma^2\le2\sigma^2 .
\]
Let $E$, $a$, $a'$, $s$ be as in (Y2). As $a\le\omega^{(1)}_\beta$ on $E$, (Ce1) gives $\mathcal C(E)\subset y_\beta(0)_{\ge a}$, and Lemma~\ref{cm:lem:sumlaw}(2) gives
\[
 \mathcal C(E)\cap Y^\beta(a')\subset\mathcal C(E)\cap(z_\beta)_{\ge a+a'}.
\]
On $E$, $a+a'-\ell(\omega)\ge s\ge0$, and $\Gamma(W\ge s)\le e^{-s^2/(2\operatorname{Var}W)}\le e^{-s^2/(4\sigma^2)}$ (read as $[s=0]$ if $\operatorname{Var}W=0$). Hence
\[
 \lambda\bigl(\mathcal C(E)\cap Y^\beta(a')\bigr)\le\mu\bigl(E\times[a+a',\infty)\bigr)=\int_E\Gamma\bigl(W\ge a+a'-\ell(\omega)\bigr)\,d\gamma(\omega)\le e^{-s^2/(4\sigma^2)}\gamma(E). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cm:prop:frob}]
We use (B1) and (B2) in the form of Lemmas~\ref{cm:lem:blockpoly} and~\ref{cm:lem:blockcomm}. Let $Z_\beta\subset\W$ be the finite set consisting of $0$, $p^{j_\beta}$ and the $\operatorname{Fr}^{n_l-1}(Y_{v,l})$, $v\in V$, $\beta=(l,h)$. Let $c_{\beta,z}$ be the constant of (R7) for $\beta$ and $z\in Z_\beta$, $c=\max_\beta c_\beta$ with $c_\beta$ the constant of Lemma~\ref{cm:lem:B3} for $\beta$, and
\[
 c_U=\Bigl\lceil b\max\bigl(c,\ \max_{\beta,\ z\in Z_\beta}c_{\beta,z}\bigr)\Bigr\rceil .
\]
Let $D'$ be so large that (B3) and the closeness of (R7) hold at $D=D'$ for all $\beta$ and $z\in Z_\beta$.

\emph{Step 1: one block.} For $\beta\in\mathcal B_0$, $a\in\R$, $z\in Z_\beta$ and $x\in\W$ with $\operatorname{Fr}^{D'+j_\beta}(x)=z$,
\begin{equation}\label{cm:eq:oneblock}
 \mathcal C(\{\omega:\omega^{(1)}_\beta\ge a\})=\mathcal C(H(e_\beta,0;a))=y_\beta(0)_{\ge a},\qquad U_\beta(x)\bigl(y_\beta(0)_{\ge a}\bigr)\subset y_\beta(z)_{\ge a-c_Up^{-D'}/b}.
\end{equation}
The first identity is (Ce1). For the second, $o_\beta=L_\beta(0)$, so $\phi_{\beta*}o_\beta=y_\beta(0)$ (operators of a block). By Lemma~\ref{rp:lem:end}(3), $\phi_{\beta*}(U_{D'}(x)\cdot o_\beta)=U_\beta(x)\cdot y_\beta(0)$, and (R7) for $E^\natural$ and the pull identity of (R2) give $U_\beta(x)\cdot y_\beta(0)\preceq_{c_{\beta,z}p^{-D'}}y_\beta(z)$.

\emph{Step 2: other blocks.} Let $\beta'\ne\beta$ and $x\in\W$. The sets $\{\omega^{(1)}_\beta\ge a\}$, $\{\omega^{(2)}_\beta\ge a\}$ and $\{\lfloor p^{D'}\omega^{(1)}_\beta\rfloor=k\}$ lie in $\mathcal S_{\beta'}$. By (B2) for $\beta'$,
\begin{equation}\label{cm:eq:otherblock}
 U_{\beta'}(x)^{\pm1}\bigl(\mathcal C(E)\bigr)=\mathcal C(E)\qquad(E\in\mathcal S_{\beta'}).
\end{equation}

\emph{Step 3: the action.} By (B2) the factors of $\Psi_x$ commute, so $\Psi_x$ is a definable automorphism with $\Psi_x^{-1}=\prod_\beta U_\beta(x_\beta)^{-1}\in\mathcal E_{\mathcal U}$, and, as Witt addition in $\W^{\mathcal B_0}$ is coordinatewise,
\[
 \Psi_{x'}^{-1}\Psi_x^{-1}\Psi_{x+x'}=\prod_\beta\delta_\beta,\qquad \delta_\beta=U_\beta(x'_\beta)^{-1}U_\beta(x_\beta)^{-1}U_\beta(x_\beta+x'_\beta),
\]
with commuting factors. (A1): $U_\beta(0)=\phi_{\beta\#}1=1$ for every $\beta$, so $\Psi_0=1$. (A2): by Lemma~\ref{cm:lem:cellproj}, (B2) and Step 2 the idempotents $e^{\beta'}_k$, $\beta'\ne\beta$, commute with $U_\beta(x)^{\pm1}$, and all $e^{\beta'}_k$ commute.

Write $\Psi_x^{\pm1}=\prod_\beta U_\beta(x_\beta)^{\pm1}$ and $e_k=\prod_\beta e^\beta_{k_\beta}$ in a fixed order of $\mathcal B_0$; moving each $e^{\beta}_{k'_\beta}$ to the right and each $e^\beta_{k_\beta}$ to the left past the factors $U_{\beta'}(x_{\beta'})^{\pm1}$, $\beta'\ne\beta$, and the other idempotents, and expanding the product of the sums (B1) (the $x^i$ are scalars), we get
\[
 e_{k'}\Psi_x^{\pm1}e_k=\prod_\beta e^\beta_{k'_\beta}U_\beta(x_\beta)^{\pm1}e^\beta_{k_\beta}=\sum_{I\in\N^{\mathcal B_1}}x^I\prod_\beta\psi^{\beta,\pm}_{k'_\beta,k_\beta,I_\beta}
\]
by (B1) of Lemma~\ref{cm:lem:blockpoly}, where $I_\beta=(I_{\beta,i})_{i\le j_\beta}$; the coefficient vanishes unless $w(I)_\beta=(k_\beta-k'_\beta)p^{j_\beta}$ for all $\beta$. (A3): $\{\omega:(\omega^{(1)}_\beta+\omega^{(2)}_\beta)_\beta\in F\}\in\mathcal S_\beta$ for every $\beta$, and (B2) applies to each factor. (A4): by (B2) and \eqref{cm:eq:otherblock}, $\Psi_x$ maps $\mathcal C(\{\omega^{(2)}_\beta\ge a\})$ onto itself. (A5): by \eqref{cm:eq:otherblock} the $\delta_{\beta'}$, $\beta'\ne\beta$, fix $\mathcal C(\{\omega^{(1)}_\beta\ge a\})$; and $\delta_\beta=\phi_{\beta\#}\delta_{D'}(x_\beta,x'_\beta)$ maps $\mathcal C(\{\omega^{(1)}_\beta\ge a\})=\phi_\beta((o_\beta)_{\ge a})$ (Ce1) into $\phi_\beta((o_\beta)_{\ge a-cp^{-D'}})=\mathcal C(\{\omega^{(1)}_\beta\ge a-cp^{-D'}\})$ by (B3) and Lemma~\ref{rp:lem:end}(3), with $c\le c_U$.

\emph{Step 4: (FA0) and (FA).} Let $x$ be as in (FA) and
\[
 z_\beta=\operatorname{Fr}^{n_l-1}(Y_{v,l})=Y^{\operatorname{Fr}}_{v,l}\in Z_\beta.
\]
By \eqref{cm:eq:oneblock} and \eqref{cm:eq:otherblock}, for $\beta\in\mathcal T_S$,
\[
 \Psi_x\cdot y_\beta(0)=U_\beta(x_\beta)\cdot y_\beta(0)\preceq_{c_Up^{-D'}/b}y_\beta(z_\beta).
\]
By the standing data applied at the point $0$ and Lemma~\ref{cm:lem:atoms0}, $\mathcal C(H(1_{\mathcal T_S},0;a))=(\boxplus_{\beta\in\mathcal T_S}y_\beta(0))_{\ge a}$. Lemma~\ref{cm:lem:boxorder}(2), then (1) applied $|\mathcal T_S|-1\le b-1$ times, and \eqref{cm:eq:Yboxsum} give
\[
 \Psi_x\Bigl(\mathcal C(H(1_{\mathcal T_S},0;a))\Bigr)=\Bigl(\mathop{\boxplus}_{\beta\in\mathcal T_S}\Psi_x\cdot y_\beta(0)\Bigr)_{\ge a}\subset\Bigl(\mathop{\boxplus}_{\beta\in\mathcal T_S}y_\beta(z_\beta)\Bigr)_{\ge a-c_Up^{-D'}}=Y_{v,S}(a-c_Up^{-D'}).
\]
For (FA0), $\operatorname{Fr}$ fixes $p^{j_\beta}\in\Z\subset\W$, so $x=p^{j_\beta}$ satisfies $\operatorname{Fr}^{D'+j_\beta}(x)=p^{j_\beta}\in Z_\beta$; as $U_{\beta'}(0)=1$, $\Psi_{z^\beta}=U_\beta(p^{j_\beta})$, and \eqref{cm:eq:oneblock} with \eqref{cm:eq:ybeta} gives $\Psi_{z^\beta}(\mathcal C(H(e_\beta,0;a)))\subset Y^\beta(a-c_Up^{-D'})$.
\end{proof}

\subsection{Construction of graded lifts}\label{cm:sss:gliftproof}
We prove Proposition~\ref{cm:prop:glift}. First the realization is restricted to the subquotient $M/O_-$, on which an approximate Witt action becomes polynomial with a finite grading (Lemma~\ref{cm:lem:restrict}). Then the polynomial maps of bounded weight with values in this subquotient carry the translations twisted by $\Psi$; these form an exact action (Lemma~\ref{cm:lem:jets}), and their dimension is controlled by a count of exponents (Lemma~\ref{cm:lem:jetcount}).

\begin{lemma}\label{cm:lem:coef}
Let $\mathcal V'\subset\mathcal V$ be $K$-vector spaces, $n\in\N$, and $f(\xi)=\sum_{I\in\mathcal F}\xi^Iv_I$ with $\mathcal F\subset\N^n$ finite and $v_I\in\mathcal V$. Then every $v_I$ is a $K$-linear combination of values $f(\xi)$, $\xi\in K^n$. In particular, if $f(\xi)\in\mathcal V'$ for all $\xi$, then $v_I\in\mathcal V'$ for all $I$.
\end{lemma}

\begin{proof}
Let $m>\max\{I_r:I\in\mathcal F\}$ and let $t_0,\dots,t_m\in K$ be distinct ($K$ is infinite). Let $(g_{i,a})_{i,a\le m}$ be the inverse of the matrix $(t_a^i)_{a,i\le m}$. Then, for $I\in\mathcal F$,
\[
 \sum_{a\in\{0,\dots,m\}^n}\Bigl(\prod_{r\le n}g_{I_r,a_r}\Bigr)f(t_{a_1},\dots,t_{a_n})=\sum_{I'\in\mathcal F}\prod_{r\le n}\Bigl(\sum_{a_r\le m}g_{I_r,a_r}t_{a_r}^{I'_r}\Bigr)v_{I'}=v_I .\qedhere
\]
\end{proof}

Since $x\mapsto(x_{\beta,i})_{(\beta,i)\in\mathcal B_1}$ maps $\W^{\mathcal B_0}$ onto $K^{\mathcal B_1}$, Lemma~\ref{cm:lem:coef} applies to $x\mapsto\sum_Ix^Iv_I$ on $\W^{\mathcal B_0}$. By (W1), for $I\in\N^{\mathcal B_1}$ and $\xi,x\in\W^{\mathcal B_0}$,
\begin{equation}\label{cm:eq:wittexp}
 (\xi+x)^I=\sum_{w(I')+w(J)=w(I)}a^I_{I',J}\,\xi^{I'}x^J\qquad(a^I_{I',J}\in\F_p),
\end{equation}
since $(\xi+x)_{\beta,i}$ is isobaric of weight $p^i$ in the coordinates of $\xi_\beta,x_\beta$.

\begin{lemma}\label{cm:lem:proj}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $E,F$ be Borel sets. Then
\[
 \begin{gathered}
 \mathcal C(\emptyset)=0,\qquad e(\emptyset)=0,\qquad \mathcal C((\R^2)^{\mathcal B_0})=\mathcal U,\\
 e(E)e(F)=e(E\cap F)=e(F)e(E),\\
 e(E)(\mathcal C(F))=\mathcal C(E\cap F).
 \end{gathered}
\]
If $f\in\mathcal E_{\mathcal U}$ commutes with $e(E)$, then $f(\mathcal C(E))\subset\mathcal C(E)$.

If $f(\mathcal C(E))\subset\mathcal C(E)$ and $f(\mathcal C(F))\subset\mathcal C(F)$, then $f(\mathcal C(E\cap F))\subset\mathcal C(E\cap F)$ and $f(\mathcal C(E\cup F))\subset\mathcal C(E\cup F)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{cm:lem:cellproj}, $\mathcal C(\emptyset)=0$, $e(\emptyset)(\mathcal U)=\mathcal C(\emptyset)$ and $\mathcal C((\R^2)^{\mathcal B_0})=\mathcal U$; $e(E\cap F)=e(E)e(F)$ is symmetric in $E,F$; $e(E)(\mathcal C(F))=e(E)e(F)(\mathcal U)=\mathcal C(E\cap F)$. \[
 fe(E)=e(E)f \Longrightarrow f(\mathcal C(E))=e(E)f(\mathcal U)\subset\mathcal C(E).
\]
The last assertion follows from $\mathcal C(E\cap F)=\mathcal C(E)\cap\mathcal C(F)$ and $\mathcal C(E\cup F)=\mathcal C(E)+\mathcal C(F)$.
\end{proof}

\begin{lemma}\label{cm:lem:subquot}
Let $(\mathcal N,\mathcal E)$ be a dimension module and $O'\subset M'$ in $\operatorname{Sub}(\mathcal N)$. Let $\mathcal E'=\{f\in\mathcal E:\ f(M')\subset M',\ f(O')\subset O'\}$, let $\mathcal N'=M'/O'$ with the induced action $f\mapsto\bar f$ of $\mathcal E'$, and put
\[
 \operatorname{Sub}(\mathcal N'^\iota)=\bigl\{Z/O'^\iota:\ Z\in\operatorname{Sub}(\mathcal N^\iota),\ O'^\iota\subset Z\subset M'^\iota\bigr\},\qquad \lambda'(Z/O'^\iota)=\lambda(Z)-\lambda(O'^\iota).
\]
Then $(\mathcal N',\bar{\mathcal E}')$ with these families is a dimension module, and $\bar u=(u\cap M'+O')/O'$ $(u\in\operatorname{Sub}(\mathcal N))$ satisfies: $u\mapsto\bar u$ is monotone and $\bar{\mathcal N}=\mathcal N'$; $\overline{u\cap u'}=\bar u\cap\bar u'$ if $u'\supset O'$; $\overline{(u\cap M')+O'}=\bar u$; $\lambda'(\bar u)=\lambda(u\cap M')-\lambda(u\cap O')$; and $\bar f(\bar u)=\overline{f(u)}$ for $f\in\mathcal E'$ and $u\subset M'$.
\end{lemma}

\begin{proof}
(D1) and (D2) for $\mathcal N'$ follow from those for $\mathcal N$, as $(Z/O')^\iota=Z^\iota/O'^\iota$. For (D3), let $F$ be a $\kappa\times\iota$ matrix over $\mathcal E'$; then $F(M'^\iota)\subset M'^\kappa$, $F(O'^\iota)\subset O'^\kappa$, and for $O'^\iota\subset Z\subset M'^\iota$, $O'^\kappa\subset W\subset M'^\kappa$,
\[
 \bar F(Z/O'^\iota)=\frac{F(Z)+O'^\kappa}{O'^\kappa},\qquad \bar F^{-1}(W/O'^\kappa)=\frac{F^{-1}(W)\cap M'^\iota}{O'^\iota},\qquad \frac Z{O'^\iota}\cap\ker\bar F=\frac{Z\cap F^{-1}(O'^\kappa)}{O'^\iota},
\]
which lie in the families by (D1) and (D3). Lemma~\ref{cm:lem:dimmod}(1) with $W=O'^\kappa$ gives
\[
 \lambda'\bigl(\bar F(Z/O'^\iota)\bigr)=\lambda(F(Z)+O'^\kappa)-\lambda(O'^\kappa)=\lambda(Z)-\lambda(Z\cap F^{-1}(O'^\kappa))=\lambda'(Z/O'^\iota)-\lambda'\bigl(Z/O'^\iota\cap\ker\bar F\bigr).
\]
For $u'\supset O'$ the modular law gives $(u\cap M'+O')\cap(u'\cap M')=u\cap u'\cap M'+O'$ and $u'\cap M'+O'=u'\cap M'$; this is $\overline{u\cap u'}=\bar u\cap\bar u'$. By (D1), $\lambda'(\bar u)=\lambda(u\cap M'+O')-\lambda(O')=\lambda(u\cap M')-\lambda(u\cap O')$, using $(u\cap M')\cap O'=u\cap O'$. If $u\subset u''$, then $u\cap M'+O'\subset u''\cap M'+O'$, so $\bar u\subset\bar u''$; and $\bar{\mathcal N}=(M'+O')/O'=\mathcal N'$.

As $O'\subset M'$, $(u\cap M'+O')\cap M'=u\cap M'+O'$, so
\[
 \overline{(u\cap M')+O'}=(u\cap M'+O')/O'=\bar u.
\]
For $f\in\mathcal E'$ and $u\subset M'$, $f(u)\subset M'$ and $f(O')\subset O'$, so
\[
 \bar f(\bar u)=\frac{f(u+O')+O'}{O'}=\frac{f(u)+O'}{O'}=\frac{f(u)\cap M'+O'}{O'}=\overline{f(u)} .
\]
\end{proof}

In the rest of this subsection we fix the standing data with the block datum of Lemma~\ref{cm:inp:glift}, and let $\Psi$ be an approximate Witt action at depth $D'$ with defect $c_U$. Let $\mathcal U'=M/O_-$, $\mathcal E'$, $\lambda'$ and $u\mapsto\bar u$ be as in Lemma~\ref{cm:lem:subquot} with $(M',O')=(M,O_-)$ (note $O_-\le M$ by Lemma~\ref{cm:lem:l0}). Let $k^0_\beta=\lfloor p^{D'}(A+\Delta)\rfloor$, and for $h\in\N^{\mathcal B_0}$ and $\mathsf H\subset\N^{\mathcal B_0}$ put
\[
 \mathcal Q^\sharp_h=\mathcal Q_{k^0-h},\qquad \mathcal Q^\sharp_{\mathsf H}=\bigcup_{h\in\mathsf H}\mathcal Q^\sharp_h,\qquad \mathcal U'_h=\bar e(\mathcal Q^\sharp_h)(\mathcal U').
\]
For $\omega\in\mathcal Q^\sharp_h$, $h_\beta=k^0_\beta-\lfloor p^{D'}\omega^{(1)}_\beta\rfloor$, hence
\begin{equation}\label{cm:eq:cellpos}
 \bigl|p^{D'}y(\omega)_\beta-h_\beta\bigr|<1\qquad(\beta\in\mathcal B_0).
\end{equation}
On $\mathrm{Box}'_P$ we have $A-R<\omega^{(1)}_\beta<A+\Delta$, so every $\omega\in\mathrm{Box}'_P$ lies in $\mathcal Q^\sharp_h$ for exactly one $h\in\N^{\mathcal B_0}$, and $h$ lies in the finite set $\mathsf H_0=\{h:\ h_\beta\le k^0_\beta-\lfloor p^{D'}(A-R)\rfloor\}$. For $w\in\Z^{\mathcal B_0}$ let $\mathcal F'[w]$ be the set of $f\in\bar{\mathcal E}'$ with $f(\mathcal U'_h)\subset\mathcal U'_{h'}$ whenever $h'p^j=hp^j+w$, and $f(\mathcal U'_h)=0$ if there is no such $h'\in\N^{\mathcal B_0}$; here $(hp^j)_\beta=h_\beta p^{j_\beta}$. Then $\mathcal F'[w]\mathcal F'[w']\subset\mathcal F'[w+w']$.

\begin{lemma}\label{cm:lem:restrict}
In this situation:
\begin{enumerate}
\item[(Rs1)] $e(E)\in\mathcal E'$ and $\bar e(E)(\mathcal U')=\overline{\mathcal C(E)}$ for every Borel $E$; if $E\cap\mathrm{Box}'_P\subset F$, then $\overline{\mathcal C(E)}\subset\overline{\mathcal C(F)}$;
\item[(Rs2)] $(\mathcal U'_h)$ is a grading of $\mathcal U'$ with projections $p_{\mathsf H}=\bar e(\mathcal Q^\sharp_{\mathsf H})$, $\mathcal U'_h=0$ for $h\notin\mathsf H_0$, and $\mathcal U'_{\mathsf H}=\overline{\mathcal C(\mathcal Q^\sharp_{\mathsf H})}$;
\item[(Rs3)] $\Psi_x^{\pm1}\in\mathcal E'$, $\bar\Psi_x^{-1}=\overline{\Psi_x^{-1}}$, $\bar\Psi_0=1$, and $\bar\Psi_x=\sum_Ix^I\psi_I$, $\bar\Psi_x^{-1}=\sum_Ix^I\psi'_I$ with $\psi_I,\psi'_I\in\mathcal F'[w(I)]$, almost all $0$;
\item[(Rs4)] $p_{h'}\bar\Psi_{x'}^{-1}\bar\Psi_x^{-1}\bar\Psi_{x+x'}p_h=0$ if $h'_\beta>h_\beta+c_U$ for some $\beta$;
\item[(Rs5)] $\bar\Psi_x(\bar u)=\overline{\Psi_x(u)}$ for $u\le M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(Rs1) By Lemma~\ref{cm:lem:proj}, $e(E)$ preserves $M=\mathcal C(S_M)$ and $O_-=\mathcal C(S_M\setminus\mathrm{Box}'_P)$, and
\[
 \bar e(E)(\mathcal U')=(\mathcal C(E\cap S_M)+O_-)/O_-=\overline{\mathcal C(E)}.
\]
If $E\cap\mathrm{Box}'_P\subset F$, then $E\cap S_M\subset(F\cap S_M)\cup(S_M\setminus\mathrm{Box}'_P)$, so $\mathcal C(E)\cap M\subset\mathcal C(F)\cap M+O_-$.

(Rs2) By (Rs1), $e(E)\in\mathcal E'$, and $f\mapsto\bar f$ is additive and multiplicative on $\mathcal E'$ with $\bar1=1$; so Lemma~\ref{cm:lem:cellproj} gives $\bar e(E)\bar e(F)=\bar e(E\cap F)$, $\bar e(E\cup F)=\bar e(E)+\bar e(F)$ $(E\cap F=\emptyset)$ and $\bar e((\R^2)^{\mathcal B_0})=1$. By (Rs1) with $F=\emptyset$, $\bar e(E)(\mathcal U')=\overline{\mathcal C(E)}\subset\overline{\mathcal C(\emptyset)}=0$ if $E\cap\mathrm{Box}'_P=\emptyset$.

Every $\omega\in\mathrm{Box}'_P$ lies in $\mathcal Q^\sharp_h$ for exactly one $h$, and $h\in\mathsf H_0$; the $\mathcal Q^\sharp_h$ are pairwise disjoint. Hence, for $\mathsf H\subset\N^{\mathcal B_0}$, $\mathcal Q^\sharp_{\mathsf H}\smallsetminus\mathcal Q^\sharp_{\mathsf H\cap\mathsf H_0}$ and $(\mathcal Q^\sharp_{\mathsf H_0})^c$ do not meet $\mathrm{Box}'_P$, and
\[
 \bar e(\mathcal Q^\sharp_{\mathsf H})=\bar e(\mathcal Q^\sharp_{\mathsf H\cap\mathsf H_0})=\sum_{h\in\mathsf H\cap\mathsf H_0}\bar e(\mathcal Q^\sharp_h),\qquad \sum_{h\in\mathsf H_0}\bar e(\mathcal Q^\sharp_h)=\bar e(\mathcal Q^\sharp_{\mathsf H_0})=1-\bar e\bigl((\mathcal Q^\sharp_{\mathsf H_0})^c\bigr)=1,
\]
\[
 \bar e(\mathcal Q^\sharp_h)^2=\bar e(\mathcal Q^\sharp_h),\qquad \bar e(\mathcal Q^\sharp_h)\bar e(\mathcal Q^\sharp_{h'})=\bar e(\emptyset)=0\quad(h\ne h'),\qquad \mathcal U'_h=0\quad(h\notin\mathsf H_0).
\]
So the $p_h=\bar e(\mathcal Q^\sharp_h)$ $(h\in\mathsf H_0)$ are orthogonal idempotents with sum $1$; hence $\mathcal U'=\bigoplus_h\mathcal U'_h$, and $p_{\mathsf H}=\sum_{h\in\mathsf H\cap\mathsf H_0}p_h=\bar e(\mathcal Q^\sharp_{\mathsf H})\in\bar{\mathcal E}'$ is the projection onto $\mathcal U'_{\mathsf H}=\bigoplus_{h\in\mathsf H}\mathcal U'_h$ along $\mathcal U'_{\N^{\mathcal B_0}\smallsetminus\mathsf H}$.

By (Rs1),
\[
 \mathcal U'_h=\overline{\mathcal C(\mathcal Q^\sharp_h)}\in\operatorname{Sub}(\mathcal U'),\qquad \mathcal U'_{\mathsf H}=p_{\mathsf H}(\mathcal U')=\overline{\mathcal C(\mathcal Q^\sharp_{\mathsf H})}.
\]

(Rs3) $S_M$ and $S_M\setminus\mathrm{Box}'_P=S_M\cap\bigcup_\beta\bigl(\{\omega_\beta^{(1)}+\omega_\beta^{(2)}\ge A+\Delta\}\cup\{\omega_\beta^{(2)}\ge R\}\bigr)$ are finite unions of finite intersections of sets $\{\omega_\beta^{(1)}+\omega_\beta^{(2)}\ge a\}$ and $\{\omega_\beta^{(2)}\ge a\}$. By (A3), (A4) and Lemma~\ref{cm:lem:proj}, $\Psi_x$ and $\Psi_x^{-1}$ preserve $\mathcal C$ of these sets, hence $M$ and $O_-$.

With (A1), $\bar\Psi_x^{-1}=\overline{\Psi_x^{-1}}$ and $\bar\Psi_0=1$. In (A2) we may replace $\psi^{k',k}_I$ by $e_{k'}\psi^{k',k}_Ie_k$ (multiply by $e_{k'}$ and $e_k$ and compare coefficients by Lemma~\ref{cm:lem:coef}); by Lemma~\ref{cm:lem:coef} it is then a linear combination of the $e_{k'}\Psi_xe_k\in\mathcal E'$, so it lies in $\mathcal E'$.

Put $\psi_I=\sum_{h,h'\in\mathsf H_0}\overline{\psi^{k^0-h',k^0-h}_I}$. Then $\psi_I$ maps $\mathcal U'_h$ into $\mathcal U'_{h'}$ with $w(I)=(h'-h)p^j$, so $\psi_I\in\mathcal F'[w(I)]$, and by (Rs2) $\bar\Psi_x=\sum_{h,h'}p_{h'}\bar\Psi_xp_h=\sum_Ix^I\psi_I$.

The same three steps with $\Psi_x^{-1}$, $\psi'^{k',k}_I$ in place of $\Psi_x$, $\psi^{k',k}_I$ (the second identity of (A2); $e_{k'}\Psi_x^{-1}e_k\in\mathcal E'$ as $\Psi_x^{-1}$ preserves $M$ and $O_-$) give $\psi'_I=\sum_{h,h'\in\mathsf H_0}\overline{\psi'^{k^0-h',k^0-h}_I}\in\mathcal F'[w(I)]$ and $\bar\Psi_x^{-1}=\sum_Ix^I\psi'_I$.

(Rs4) Let $k=k^0-h$, $k'=k^0-h'$, so
\[
 k'_\beta+c_U<k_\beta,\qquad f=\Psi_{x'}^{-1}\Psi_x^{-1}\Psi_{x+x'}.
\]
Since $\mathcal Q_k\subset G=\{\omega_\beta^{(1)}\ge k_\beta p^{-D'}\}$ and $\mathcal Q_{k'}\cap\{\omega_\beta^{(1)}\ge(k_\beta-c_U)p^{-D'}\}=\emptyset$, (A5) and Lemma~\ref{cm:lem:proj} give $e_{k'}fe_k(\mathcal U)\subset e_{k'}f(\mathcal C(G))=0$. Hence $p_{h'}\bar fp_h=\overline{e_{k'}fe_k}=0$.

(Rs5) is Lemma~\ref{cm:lem:subquot}.
\end{proof}

For $q\in\N^{\mathcal B_0}$ let $\mathcal I(q)=\{I\in\N^{\mathcal B_1}:\ w(I)\le q\}$ (componentwise), a finite set; for $s_0\in\N$ write $\mathcal I(s_0)=\mathcal I(s_0\mathbf 1)$.

\begin{lemma}\label{cm:lem:jets}
In this situation, let $s_0\in\N$ and $q_\beta=s_0+c_Up^{j_\beta}$. There are a graded dimension module $(\mathcal N,\mathcal E_{\mathcal N},(\mathcal N_d))$, operators $T_J\in\mathcal F_{w(J)}$ $(J\in\N^{\mathcal B_1})$, almost all $0$, with $T_0=1$ and $U_{x+x'}=U_xU_{x'}$ for $U_x=\sum_Jx^JT_J$, and a map $Z\mapsto Z^\natural$ from $\operatorname{Sub}(\mathcal U')$ to $\operatorname{Sub}(\mathcal N)$, such that:
\begin{enumerate}
\item[(JL1)] $Z\mapsto Z^\natural$ is monotone, $(Z\cap Z')^\natural=Z^\natural\cap Z'^\natural$ and $\mathcal U'^\natural=\mathcal N$;
\item[(JL2)] $\lambda'(Z)\le\lambda(Z^\natural)\le\frac{|\mathcal I(q)|}{|\mathcal I(s_0)|}\lambda'(Z)$;
\item[(JL3)] $\mathcal N_d\subset\bigl(\mathcal U'_{\{h:\ hp^j\le d\le hp^j+q\}}\bigr)^\natural$, and $(\mathcal U'_{\mathsf H})^\natural\subset\mathcal N_{\{d:\ \exists h\in\mathsf H,\ hp^j\le d\le hp^j+q\}}$ for $\mathsf H\subset\N^{\mathcal B_0}$;
\item[(JL4)] $U_x(\mathcal N_d)\subset\bigl(\bar\Psi_x(\mathcal U'_{\{h:\ hp^j\le d+c_Up^j\}})\bigr)^\natural$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Twisted translations.} Let $\Theta(\xi,x)=\bar\Psi_\xi^{-1}\bar\Psi_{\xi+x}$ and $\Theta^\flat(\xi,x)=\bar\Psi_x^{-1}\Theta(\xi,x)$ $(\xi,x\in\W^{\mathcal B_0})$. Then
\begin{equation}\label{cm:eq:cocycle}
 \Theta(\xi,0)=1,\qquad \Theta(\xi,x')\,\Theta(\xi+x',x)=\Theta(\xi,x+x').
\end{equation}
By (Rs3) of Lemma~\ref{cm:lem:restrict} and \eqref{cm:eq:wittexp}, $\Theta=\sum_{I,J}\xi^Ix^J\theta_{I,J}$ and $\Theta^\flat=\sum_{I,J}\xi^Ix^J\theta^\flat_{I,J}$ with $\theta_{I,J},\theta^\flat_{I,J}\in\mathcal F'[w(I)+w(J)]$, almost all $0$. By (Rs4) and Lemma~\ref{cm:lem:coef}, $p_{h'}\theta^\flat_{I,J}p_h=0$ if $h'_\beta>h_\beta+c_U$ for some $\beta$.

If $w(I)_\beta>c_Up^{j_\beta}$, then $\theta^\flat_{I,J}p_h=p_{h'}\theta^\flat_{I,J}p_h$ with $h'p^j=hp^j+w(I)+w(J)$, so $h'_\beta>h_\beta+c_U$ and $\theta^\flat_{I,J}p_h=0$ for all $h$. Hence, as $\Theta(\xi,x)=\bar\Psi_x\Theta^\flat(\xi,x)$,
\begin{equation}\label{cm:eq:thetadeg}
 \theta^\flat_{I,J}=\theta_{I,J}=0\qquad\text{unless }w(I)\le c_Up^j .
\end{equation}

\emph{Polynomial maps.} Let $\mathcal I=\mathcal I(q)$ and $\Phi_\xi(y)=\sum_{I\in\mathcal I}\xi^Iy_I$ for $y\in\mathcal U'^{\mathcal I}$. By \eqref{cm:eq:wittexp},
\[
 \Theta(\xi,x)\Phi_{\xi+x}(y)=\sum_{I'\in\N^{\mathcal B_1}}\sum_J\xi^{I'}x^J\sum_{I\in\mathcal I}t_{J;I',I}(y_I),\qquad t_{J;I',I}=\sum_{\substack{I_1+I_2=I',\ J_1+J_2=J\\ w(I_2)+w(J_2)=w(I)}}a^I_{I_2,J_2}\theta_{I_1,J_1},
\]
and $t_{J;I',I}\in\mathcal F'[w(I')+w(J)-w(I)]$. Let $\tau_J$ be the $\mathcal I\times\mathcal I$ matrix $(t_{J;I',I})$ over $\bar{\mathcal E}'$, almost all $0$, and $\tau_x=\sum_Jx^J\tau_J$. By Lemma~\ref{cm:lem:coef} applied to the coefficients of $\xi^{I'}$, $I'\in\mathcal I$:
\begin{enumerate}
\item[($\tau$1)] if $z\in\mathcal U'^{\mathcal I}$ and $\Theta(\xi,x)\Phi_{\xi+x}(y)=\Phi_\xi(z)$ for all $\xi$, then $z=\tau_xy$.
\end{enumerate}
Let $\mathcal X=\{y\in\mathcal U'^{\mathcal I}:\ \Theta(\xi,x)\Phi_{\xi+x}(y)=\Phi_\xi(\tau_xy)\ \forall\xi,x\}$, a subspace.
\begin{enumerate}
\item[($\tau$2)] $\tau_0=1$, by \eqref{cm:eq:cocycle} and ($\tau$1).
\item[($\tau$3)] If $y\in\mathcal X$, then $\tau_xy\in\mathcal X$ and $\tau_{x'}\tau_xy=\tau_{x+x'}y$. Indeed, by \eqref{cm:eq:cocycle},
\[
 \Theta(\xi,x')\Phi_{\xi+x'}(\tau_xy)=\Theta(\xi,x')\Theta(\xi+x',x)\Phi_{\xi+x'+x}(y)=\Theta(\xi,x+x')\Phi_{\xi+x+x'}(y)=\Phi_\xi(\tau_{x+x'}y),
\]
so ($\tau$1) gives $\tau_{x'}\tau_xy=\tau_{x+x'}y$, and then the display reads $\Theta(\xi,x')\Phi_{\xi+x'}(\tau_xy)=\Phi_\xi(\tau_{x'}\tau_xy)$.
\item[($\tau$4)] $\mathcal S=\{y:\ y_I=0\ \text{for }I\notin\mathcal I(s_0)\}\subset\mathcal X$: for $y\in\mathcal S$, by \eqref{cm:eq:thetadeg} and \eqref{cm:eq:wittexp} only $\xi^{I'}$ with $w(I')\le c_Up^j+s_0=q$ occur in $\Theta(\xi,x)\Phi_{\xi+x}(y)$.
\end{enumerate}

\emph{The module.} Let $\mathbb M=\sum_J\tau_J(\mathcal S)$, a finite sum; $\mathbb M\in\operatorname{Sub}(\mathcal U'^{\mathcal I})$ by (D1) and (D3), as $\mathcal S$ is the image of a diagonal matrix with entries $0,1$. By Lemma~\ref{cm:lem:coef} for $x\mapsto\tau_xy$, $\mathbb M$ is the span of the $\tau_x(\mathcal S)$, $x\in\W^{\mathcal B_0}$.

Hence $\mathcal S\subset\mathbb M\subset\mathcal X$ by ($\tau$2)--($\tau$4), $\tau_x(\mathbb M)\subset\mathbb M$ by ($\tau$3), and $\tau_J(\mathbb M)\subset\mathbb M$ by Lemma~\ref{cm:lem:coef}. Let $\mathcal N=\mathbb M$, let $\mathcal E_{\mathcal N}$ be the algebra of restrictions to $\mathbb M$ of $\mathcal I\times\mathcal I$ matrices over $\bar{\mathcal E}'$ preserving $\mathbb M$, let $\operatorname{Sub}(\mathcal N^\iota)=\{Z\in\operatorname{Sub}(\mathcal U'^{\mathcal I\times\iota}):\ Z\subset\mathbb M^\iota\}$, and $\lambda_{\mathcal N}=\lambda'/|\mathcal I(s_0)|$; we write $\lambda$ for $\lambda_{\mathcal N}$. (D1) and (D3) follow from those of $\mathcal U'$, a matrix over $\mathcal E_{\mathcal N}$ being the restriction of a block matrix over $\bar{\mathcal E}'$.

For (D2), if $U\in\operatorname{Sub}(\mathcal U'^{\mathcal I})$ then $U^\iota=\sum_{k\in\iota}i_k(U)$ with the inclusions $i_k$ of the factors, which are injective matrices over $K$; by (D3) and (D1), $\lambda'(U^\iota)=|\iota|\lambda'(U)$.

\emph{Grading.} For $d\in\N^{\mathcal B_0}$ let $P_d$ be the diagonal matrix with entries $p_{\mathsf H_I(d)}$, $\mathsf H_I(d)=\{h:\ hp^j=d+w(I)-q\}$ $(I\in\mathcal I)$, and $P_d=0$ for $d\notin\N^{\mathcal B_0}$. Then $\sum_dP_d=1$, $P_dP_{d'}=0$ for $d\ne d'$, $P_d^2=P_d$, and, since $t_{J;I',I}$ maps $\mathcal U'_{\mathsf H_I(d)}$ into $\mathcal U'_{\mathsf H_{I'}(d+w(J))}$,
\[
 P_{d+w(J)}\tau_J=\tau_JP_d .
\]
As $P_d(\mathcal S)\subset\mathcal S$,
\[
 P_d(\tau_J\mathcal S)=\tau_J P_{d-w(J)}(\mathcal S)\subset\tau_J(\mathcal S),
\]
so $P_d(\mathbb M)\subset\mathbb M$. Thus $\mathcal N_d=P_d(\mathbb M)$ is a grading of $\mathcal N$, with finitely many nonzero $\mathcal N_d$ by (Rs2). Let $T_J=\tau_J|_{\mathbb M}\in\mathcal F_{w(J)}$. Then $T_0=\tau_0|_{\mathbb M}=1$ and $U_x=\tau_x|_{\mathbb M}$, so $U_{x+x'}=U_{x'}U_x=U_xU_{x'}$ by ($\tau$3).

\emph{The map.} Let $Z^\natural=Z^{\mathcal I}\cap\mathbb M$. (JL1): $Z\subset Z'\Rightarrow Z^{\mathcal I}\subset Z'^{\mathcal I}\Rightarrow Z^\natural\subset Z'^\natural$; $(Z\cap Z')^{\mathcal I}=Z^{\mathcal I}\cap Z'^{\mathcal I}$ coordinatewise, so $(Z\cap Z')^\natural=Z^{\mathcal I}\cap Z'^{\mathcal I}\cap\mathbb M=Z^\natural\cap Z'^\natural$; and $\mathcal U'^\natural=\mathcal U'^{\mathcal I}\cap\mathbb M=\mathbb M=\mathcal N$, as $\mathcal U'^{\mathcal I}\supset\mathbb M$. (JL2): $Z^{\mathcal I}\cap\mathcal S\subset Z^\natural\subset Z^{\mathcal I}$, and $\lambda'(Z^{\mathcal I}\cap\mathcal S)=|\mathcal I(s_0)|\lambda'(Z)$, $\lambda'(Z^{\mathcal I})=|\mathcal I|\lambda'(Z)$ by (D2) and (D3). (JL3): if $y\in\mathcal N_d$, then $y_I\in\mathcal U'_{\mathsf H_I(d)}$ and $hp^j=d+w(I)-q\in[d-q,d]$ for $h\in\mathsf H_I(d)$; if $y\in(\mathcal U'_{\mathsf H})^\natural$, then $P_dy\ne0$ only if $\mathsf H_I(d)\cap\mathsf H\ne\emptyset$ for some $I$, and $y=\sum_dP_dy$. (JL4): let $y\in\mathcal N_d$, so $\Phi_{\xi+x}(y)\in\mathcal U'_{\{h:\ hp^j\le d\}}$ for all $\xi$.

By (Rs4), $\Theta^\flat(\xi,x)$ maps this space into $\mathcal U'_{\{h:\ hp^j\le d+c_Up^j\}}$. As $y\in\mathcal X$, $\Phi_\xi(\tau_xy)=\bar\Psi_x\Theta^\flat(\xi,x)\Phi_{\xi+x}(y)$, and by Lemma~\ref{cm:lem:coef} every coordinate of $\tau_xy$ lies in $\bar\Psi_x(\mathcal U'_{\{h:\ hp^j\le d+c_Up^j\}})$.
\end{proof}

\begin{lemma}\label{cm:lem:jetcount}
For $m\in\N^{\mathcal B_0}$, $|\mathcal I(s_0\mathbf 1+m)|/|\mathcal I(s_0)|\to1$ as $s_0\to\infty$.
\end{lemma}

\begin{proof}
$\mathcal I(q)=\prod_\beta\mathcal I_\beta(q_\beta)$ with $\mathcal I_\beta(t)=\{I\in\N^{j_\beta+1}:\ \sum_iI_ip^i\le t\}$. Let $n=j_\beta$. Choosing $I_i\le t/((n+1)p^i)$ gives $|\mathcal I_\beta(t)|\ge(t/((n+1)p^n))^{n+1}$. An element of $\mathcal I_\beta(t+m_\beta)\setminus\mathcal I_\beta(t)$ has $I_1,\dots,I_n\le t+m_\beta$ and at most $m_\beta$ choices of $I_0$, so
\[
 1\le\frac{|\mathcal I_\beta(t+m_\beta)|}{|\mathcal I_\beta(t)|}\le1+\frac{m_\beta(t+m_\beta+1)^n((n+1)p^n)^{n+1}}{t^{n+1}}\xrightarrow[t\to\infty]{}1 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cm:prop:glift}]
Let $\vartheta=\varepsilon^2r\Delta^b$. By Lemma~\ref{cm:lem:jetcount} with $m=c_Up^j$, choose $s_0$ with $|\mathcal I(q)|\le(1+\vartheta)|\mathcal I(s_0)|$, $q=s_0\mathbf 1+c_Up^j$, and let $p^{D_1}\ge s_0+c_U+1$. Let $D'\ge D_1$; then $q_\beta\le p^{D'+j_\beta}$ and $c_U+1\le p^{D'}$. Let $\mathcal N,T,\natural$ be given by Lemma~\ref{cm:lem:jets} and put $\tilde u=(\bar u)^\natural$. We claim:
\begin{equation}\label{cm:eq:celldist}
 \omega\in\mathrm{Box}'_P\cap\mathcal Q^\sharp_h,\quad hp^j\le d\le hp^j+q\ \Longrightarrow\ \|y(\omega)-y(d)\|_\infty\le2 .
\end{equation}
Indeed
\[
 0\le p^{D'}y(d)_\beta-h_\beta=(d_\beta-h_\beta p^{j_\beta})p^{-j_\beta}\le q_\beta p^{-j_\beta}\le p^{D'},
\]
and \eqref{cm:eq:cellpos} gives $|y(\omega)_\beta-y(d)_\beta|<p^{-D'}+1\le2$.

(GL1)--(GL3) follow from Lemma~\ref{cm:lem:subquot} and (JL1). (GL4): by Lemma~\ref{cm:lem:subquot},
\[
 \lambda'(\bar u)=\lambda(u\wedge M)-\lambda(u\wedge O_-)\le\lambda(\mathcal U)=\gamma_{j,\sigma^2}((\R^2)^{\mathcal B_0})=1,
\]
so by (JL2) $\lambda'(\bar u)\le\lambda(\tilde u)\le(1+\vartheta)\lambda'(\bar u)\le\lambda'(\bar u)+\vartheta$.

(GL6): let $E_d=\mathrm{Box}'_P\cap\{\|y(\omega)-y(d)\|_\infty\le2\}$. By (JL3), (Rs2), \eqref{cm:eq:celldist} and (Rs1), $\mathcal N_d\subset(\mathcal U'_{\mathsf H})^\natural$ with $\mathcal U'_{\mathsf H}=\overline{\mathcal C(\mathcal Q^\sharp_{\mathsf H})}\subset\overline{\mathcal C(E_d)}$, $\mathsf H=\{h:\ hp^j\le d\le hp^j+q\}$; thus $\mathcal N_d\subset\mathcal C(E_d)^\sim$. (GL5): on $\mathrm{Box}'_P$, $y(\omega)_\beta<R+\Delta$; so if $y(d)_\beta>R+\Delta+2$, then $E_d=\emptyset$ and $\mathcal N_d\subset\mathcal C(\emptyset)^\sim=0$ (Lemma~\ref{cm:lem:proj}). (GL7): let $\mathsf H=\{h:\ \mathcal Q^\sharp_h\cap E\cap\mathrm{Box}'_P\ne\emptyset\}$.

By (Rs1) and (Rs2), $\overline{\mathcal C(E)}\subset\mathcal U'_{\mathsf H}$, so by (JL3) and \eqref{cm:eq:celldist}, $\mathcal C(E)^\sim\subset\mathcal N_{Q(E)}$. (GL8): $T_0=1$ and $U_{x+x'}=U_xU_{x'}$ by Lemma~\ref{cm:lem:jets}. By (GL5) and $R+\Delta+3\le p$, $\mathcal N_d\ne0$ implies $d_\beta<p^{D'+j_\beta+1}$; as $T_I\in\mathcal F_{w(I)}$, $T_I=0$ if $w(I)_\beta\ge p^{D'+j_\beta+1}$ for some $\beta$.

(GL10$'$): let $a\le\sum_{\beta\in\mathcal T}(A+\Delta-3-y(d)_\beta)$. Let $\omega\in\mathrm{Box}'_P\cap\mathcal Q^\sharp_h$ with $hp^j\le d+c_Up^j$. Then $h_\beta\le p^{D'}y(d)_\beta+c_U$, so by \eqref{cm:eq:cellpos}
\[
 p^{D'}y(\omega)_\beta<p^{D'}y(d)_\beta+c_U+1\le p^{D'}(y(d)_\beta+1),
\]
and
\[
 \sum_{\beta\in\mathcal T}\omega^{(1)}_\beta=\sum_{\beta\in\mathcal T}\bigl(A+\Delta-y(\omega)_\beta\bigr)>a+2|\mathcal T|\ge a+c_Up^{-D'} .
\]
Let $G=S_M\cap H(1_{\mathcal T},0;a+c_Up^{-D'})$. As $\mathrm{Box}'_P\subset S_M$, (Rs1) and (Rs2) give $\mathcal U'_{\{h:\ hp^j\le d+c_Up^j\}}\subset\overline{\mathcal C(G)}$, and $\mathcal C(G)\le M$. By (JL4), (Rs5) and the hypothesis,
\[
 U_x(\mathcal N_d)\subset\bigl(\bar\Psi_x\overline{\mathcal C(G)}\bigr)^\natural=\Bigl(\overline{\Psi_x\mathcal C(G)}\Bigr)^\natural\subset\Bigl(\overline{Z(a)}\Bigr)^\natural=Z(a)^\sim .\qedhere
\]
\end{proof}

\begin{lemma}\label{cm:lem:top}
Let $(\mathcal N,\tilde{\ },T)$ be a graded lift of $[O,M]$ at depth $D'$ with leading operators $n_{\beta,i}$, let $\beta\in\mathcal B_0$ and $g_\beta=n_{\beta,D'}^{\,w_\beta}$. There are $J_\beta\in\sum\{\mathcal T(w):\ w_\beta\le2p^{D'+j_\beta},\ w_{\beta'}=0\ (\beta'\ne\beta)\}$ and $f\in K[t]$ with $f(0)=1$ such that $U_{z^\beta}J_\beta=f(g_\beta)$.
\end{lemma}

\begin{proof}
Let $m=j_\beta+1$. By (W2), $p^{j_\beta}\cdot1=V^{j_\beta}(1)$ has the coordinates $\delta_{k,j_\beta}$, and $F$ fixes it. Hence, with $f(t)=\sum_{r<p^m}c_rt^r$ (so $f(0)=c_0=1$), $E_m(z^\beta_\beta,\nu)=f(\nu^{w_\beta})$, and \eqref{cm:eq:Uprod} gives $U_{z^\beta}=\prod_{i\ge0}f(n_{\beta,i}^{w_\beta})$. Let $J_\beta=\prod_{i<D'}E_m(-z^\beta_\beta,n_{\beta,i})$.

By Lemma~\ref{cm:lem:AH}, $E_m(-z^\beta_\beta,\nu)E_m(z^\beta_\beta,\nu)=1$ for $\nu^{p^m}=0$, so $U_{z^\beta}J_\beta=\prod_{i\ge D'}f(n_{\beta,i}^{w_\beta})$. For $i>D'$, $n_{\beta,i}^{w_\beta}\in\mathcal T(p^{i+j_\beta}e_\beta)=0$ by Lemma~\ref{cm:lem:gliftchar}(1) and (GL8), so $U_{z^\beta}J_\beta=f(g_\beta)$.

Finally, after reduction by $n_{\beta,i}^{p^m}=0$, $E_m(-z^\beta_\beta,n_{\beta,i})$ is a polynomial in $n_{\beta,i}$ of degree $<p^m$, and $n_{\beta,i}^r\in\mathcal T(rp^ie_\beta)$; since $\sum_{i<D'}(p^m-1)p^i<p^{m+D'}/(p-1)\le2p^{D'+j_\beta}$, $J_\beta$ lies in the stated sum.
\end{proof}

\begin{proposition}\label{cm:prop:gl9}
In the standing data, with the block datum of Lemma~\ref{cm:inp:glift}, let $Y$, $c_U$ and $\Psi$ be as in Proposition~\ref{cm:prop:frob} at a depth $D'\ge D_1$, and let $(\mathcal N,\tilde{\ },T)$ be the graded lift built from $\Psi$. Then (GL9) holds.
\end{proposition}

\begin{proof}
Let $\vartheta=\varepsilon^2r\Delta^b$, $\bar n=\lceil N\rceil$, $g_\beta$ as in Lemma~\ref{cm:lem:top}, and, for $\mathcal T\subset\mathcal B_0$,
\[
 G_{\mathcal T}=\prod_{\beta\in\mathcal T}g_\beta^{\bar n},\qquad \mathsf A(\mathcal T)=\{d:\ y(d)_\beta\le\bar n\ (\beta\in\mathcal T),\ y(d)_{\beta'}\le2\bar n\ (\beta'\in\mathcal B_0)\}.
\]
By definition $\mathbb K=\ker G_{\mathcal B_0}$, and $\mathsf A(\mathcal B_0)=\{d:\ y(d)_\beta\le\bar n\ \forall\beta\}$. Since $g_\beta^i\in\mathcal T(ip^{D'+j_\beta}e_\beta)\subset\mathcal F_{ip^{D'+j_\beta}e_\beta}$, $g_\beta^i$ maps $\mathcal N_d$ into $\mathcal N_{d'}$ with $y(d')=y(d)+ie_\beta$. We show by induction on $|\mathcal T|$ that
\begin{equation}\label{cm:eq:kerind}
 \lambda\bigl(\ker G_{\mathcal T}\cap\mathcal N_{\mathsf A(\mathcal T)}\bigr)\le5|\mathcal T|\vartheta ;
\end{equation}
for $\mathcal T=\mathcal B_0$ this is (GL9).

\emph{Induction step.} Let $\mathcal T''=\mathcal T\cup\{\beta\}$, $\beta\notin\mathcal T$, and $\mathcal K=\ker G_{\mathcal T''}\cap\mathcal N_{\mathsf A(\mathcal T'')}$. Then $G_{\mathcal T}(\mathcal K)\subset\ker g_\beta^{\bar n}\cap\mathcal N_{\mathsf A(\{\beta\})}$ and $\mathcal K\cap\ker G_{\mathcal T}\subset\ker G_{\mathcal T}\cap\mathcal N_{\mathsf A(\mathcal T)}$, so by (D3)
\[
 \lambda(\mathcal K)=\lambda(G_{\mathcal T}\mathcal K)+\lambda(\mathcal K\cap\ker G_{\mathcal T})\le\lambda\bigl(\ker g_\beta^{\bar n}\cap\mathcal N_{\mathsf A(\{\beta\})}\bigr)+5|\mathcal T|\vartheta .
\]
Here the two inclusions hold as follows. The $g_{\beta'}$ commute ($\mathcal A_T$ is commutative, Lemma~\ref{cm:lem:gliftchar}(1)), so
\[
 g_\beta^{\bar n}G_{\mathcal T}=G_{\mathcal T''},\qquad G_{\mathcal T}\mathcal K\subset\ker g_\beta^{\bar n}.
\]
For $d\in\mathsf A(\mathcal T'')$, $G_{\mathcal T}$ maps $\mathcal N_d$ into $\mathcal N_{d'}$ with $y(d')=y(d)+\bar n\sum_{\beta'\in\mathcal T}e_{\beta'}$, so
\[
 y(d')_\beta=y(d)_\beta\le\bar n,\qquad y(d')_{\beta'}\le\bar n+\bar n=2\bar n\ (\beta'\in\mathcal T),\qquad y(d')_{\beta'}=y(d)_{\beta'}\le2\bar n\ (\beta'\notin\mathcal T''),
\]
i.e.\ $d'\in\mathsf A(\{\beta\})$; and $\mathsf A(\mathcal T'')\subset\mathsf A(\mathcal T)$. For $\mathcal T=\emptyset$, $G_\emptyset=1$ and the left side of \eqref{cm:eq:kerind} is $\lambda(0)=0$. Hence, once \eqref{cm:eq:kerind} is proved for $\mathcal T=\{\beta\}$, the display gives $\lambda(\mathcal K)\le5\vartheta+5|\mathcal T|\vartheta=5|\mathcal T''|\vartheta$, and \eqref{cm:eq:kerind} follows for all $\mathcal T\subset\mathcal B_0$ by induction on $|\mathcal T|$. It remains to prove \eqref{cm:eq:kerind} for $\mathcal T=\{\beta\}$.

\emph{One coordinate.} Let $\mathcal K=\ker g_\beta^{\bar n}\cap\mathcal N_{\mathsf A(\{\beta\})}$, and $J_\beta,f$ as in Lemma~\ref{cm:lem:top}. As $f(0)=1$, $af+bt^{\bar n}=1$ for some $a,b\in K[t]$; thus $a(g_\beta)f(g_\beta)=1$ on $\mathcal K$, and by (D3)
\[
 \lambda(\mathcal K)=\lambda\bigl(f(g_\beta)\mathcal K\bigr).
\]
Let $E'=\mathrm{Box}'_P\cap\{\omega:\ y(\omega)_{\beta'}\le2\bar n+2\ \forall\beta'\}$ and $a_0=A+\Delta-5-\bar n$.

(i) $f(g_\beta)\mathcal K\subset\sum_{i<\bar n}g_\beta^i\mathcal K\subset\mathcal N_{\mathsf A(\emptyset)}\subset\mathcal C(E')^\sim$, by (GL6).

(ii) $f(g_\beta)\mathcal K=U_{z^\beta}J_\beta\mathcal K\subset U_{z^\beta}\bigl(\mathcal N_{\{d:\ y(d)_\beta\le\bar n+2\}}\bigr)\subset Y^\beta(a_0)^\sim$, by Lemma~\ref{cm:lem:top} and (GL10$'$) for $\mathcal T=\{\beta\}$, $Z=Y^\beta$, whose hypothesis is (FA0).

(iii) Let $Y'=(Y^\beta(a_0)\wedge M)\vee O_-$. By (GL3), (GL2) and (GL4),
\[
 \lambda\bigl(\mathcal C(E')^\sim\cap Y^\beta(a_0)^\sim\bigr)=\lambda\bigl((\mathcal C(E')\wedge Y')^\sim\bigr)\le\lambda\bigl(\mathcal C(E')\cap Y'\bigr)+\vartheta .
\]

(iv) Let $\mathrm{Box}=\mathrm{Box}_P$, $\mathrm{Box}^c$ its complement, $T_R=\{\omega:\ \exists\beta',\ \omega_{\beta'}^{(2)}\ge R\}$ and $Y=Y^\beta(a_0)$. Since $S_M\setminus\mathrm{Box}'_P\subset\mathrm{Box}^c\cup T_R$, $Y'\subset Y+\mathcal C(\mathrm{Box}^c)+\mathcal C(T_R)$. By (Y1) (Lemma~\ref{cm:lem:Y1}), the modular law and $\mathcal C(\mathrm{Box})\cap\mathcal C(\mathrm{Box}^c)=\mathcal C(\emptyset)=0$,
\[
 \mathcal C(\mathrm{Box})\cap\bigl(Y+\mathcal C(\mathrm{Box}^c)\bigr)=\mathcal C(\mathrm{Box})\cap\bigl(Y\cap\mathcal C(\mathrm{Box})+\mathcal C(\mathrm{Box}^c)\bigr)=Y\cap\mathcal C(\mathrm{Box}).
\]
For $X,W,W'\in\mathfrak L$, (D1) gives
\[
 \lambda(X\cap(W+W'))-\lambda(X\cap W)\le\lambda(W+W')-\lambda(W)\le\lambda(W').
\]
As $E'\subset\mathrm{Box}$, with (Par3),
\[
 \lambda\bigl(\mathcal C(E')\cap Y'\bigr)\le\lambda\bigl(\mathcal C(E')\cap(Y+\mathcal C(\mathrm{Box}^c))\bigr)+\gamma_{j,\sigma^2}(T_R)\le\lambda\bigl(\mathcal C(E')\cap Y\bigr)+\vartheta .
\]

(v) For $\omega\in E'$, $y=y(\omega)_\beta\in(0,2\bar n+2]$ and $0\le\omega_\beta^{(2)}<y$, so $\omega^{(1)}_\beta=A+\Delta-y\ge A+\Delta-2\bar n-2$ and, with $j=j_\beta$,
\[
 \omega_\beta^{(1)}+\frac{j\omega_\beta^{(1)}+\omega_\beta^{(2)}}{j+1}=2(A+\Delta)-2y-\frac{A+\Delta-y-\omega^{(2)}_\beta}{j+1}<2(A+\Delta)-\frac{A+\Delta}{j+1}.
\]
By (Par4) and $\bar n<N+1$, adding $s$ gives at most $2(A+\Delta)-5N-15\le(A+\Delta-2\bar n-2)+a_0$. Thus (Y2) (Lemma~\ref{cm:lem:Y2}) applies with $a=A+\Delta-2\bar n-2$, $a'=a_0$. Moreover $E'\subset G^{(1)}_P$ for $G=[0,3N]^{\mathcal B_0}$ (as $2\bar n+2\le3N$ by (Par1)), so (Par2) and (Par4) give
\[
 \lambda\bigl(\mathcal C(E')\cap Y\bigr)\le e^{-s^2/(4\sigma^2)}\gamma_{j,\sigma^2}(E')\le e^{-s^2/(4\sigma^2)}\cdot2r(3N)^b\le2\vartheta .
\]
Combining (i)--(v),
\[
 \lambda(\mathcal K)\le\lambda\bigl(\mathcal C(E')^\sim\cap Y^\beta(a_0)^\sim\bigr)\le4\vartheta\le5\vartheta.
\]
\end{proof}

\subsection{Proof of Proposition~\ref{cm:prop:poly}}\label{cm:sss:polyproof}
We construct $\varrho$, $\mu$, $e$ and $J$ from the leading operators (Lemma~\ref{cm:lem:gliftchar}) by a second application of Proposition~\ref{cm:prop:charclass}, to a character in the coordinates of the point $y$.

\emph{A universal character.} Let
\[
 \mathcal A'=\F_p\bigl[N_{\beta,q}:\ \beta\in\mathcal B_0,\ 0\le q\le j_\beta\bigr]\big/\bigl(N_{\beta,q}^{\,p^{j_\beta+1}}\bigr),
\]
graded by $\N^{\mathcal B_0}$ with $\deg N_{\beta,q}=p^qe_\beta$; let $\mathcal A'_s$ be its component of degree $s$. In $\mathcal A'[\Upsilon_{l,h}:l\in\iota,\ h<n_l]$, with the lengths $n_l$ and $\operatorname{wt}(\Upsilon_{l,h})=p^he_l\in\N^\iota$, put
\[
 \mathbf W=\prod_{\beta=(l,h)\in\mathcal B_0}\ \prod_{k\le j_\beta}E_{n_l}\bigl(F^{\,n_l-1-k}\Upsilon_l,\ N_{\beta,j_\beta-k}\bigr).
\]
Since $j_\beta+1\le n_l$, Lemma~\ref{cm:lem:charbasic}(3) shows that $\mathbf W$ is a character. The monomial $\bigl(\Upsilon_{l,h'}^{p^{n_l-1-k}}N_{\beta,j_\beta-k}^{p^{h'}}\bigr)^r$ of the factor $(\beta,k)$ has $\Upsilon$-weight $p^{n_l-1-k+h'}re_l$ and degree $s=p^{j_\beta-k+h'}re_\beta$, and $p^{n_l-1}\operatorname{wt}_l(s)=p^{n_l-1-k+h'}r$. Hence, with
\[
 \mathcal G'(u)=\bigoplus\bigl\{\mathcal A'_s:\ p^{n_l-1}\operatorname{wt}_l(s)=u_l\ (l\in\iota)\bigr\}\qquad(u\in\N^\iota),
\]
we have $1\in\mathcal G'(0)$, $\mathcal G'(u)\mathcal G'(u')\subset\mathcal G'(u+u')$ and $\mathcal G_{\mathbf W}(u)\subset\mathcal G'(u)$. By Proposition~\ref{cm:prop:charclass}, for $M'\ge\max_ln_l$ with $\mathcal G_{\mathbf W}(u)=0$ whenever $u_l\ge p^{M'}$ for some $l$, there are $\nu'_{l,i}\in\mathcal G'(p^ie_l)$ $(i<M')$, $\nu_{l,i}'^{\,p^{n_l}}=0$, with
\begin{equation}\label{cm:eq:Wprod}
 \mathbf W=\prod_{l\in\iota}\prod_{i<M'}E_{n_l}\bigl(F^i\Upsilon_l,\nu'_{l,i}\bigr).
\end{equation}

\begin{lemma}\label{cm:lem:leadnu}
Let $\beta=(l,h)\in\mathcal B_0$. Then $\nu'_{l,h}-N_{\beta,0}\in\bigoplus\bigl\{\mathcal A'_s:\ \operatorname{wt}_{l'}(s)=\operatorname{wt}_{l'}(e_\beta)\ (l'\in\iota),\ v(s)>v(e_\beta)\bigr\}$.
\end{lemma}

\begin{proof}
$\nu'_{l,h}\in\mathcal G'(p^he_l)$, so it is a sum of monomials $\prod_tN_{\beta_t,q_t}$ with $\beta_t=(l,h_t)$ and $\sum_tp^{q_t-j_{\beta_t}}=p^{h+1-n_l}=p^{-j_\beta}$. Put $r_t=j_{\beta_t}-q_t\ge0$. Then
\[
 v(s)=\sum_tj_{\beta_t}p^{-r_t}\ge\sum_tr_tp^{-r_t}.
\]
If there are at least two factors, $p^{-r_t}<p^{-j_\beta}$, so
\[
 r_t>j_\beta,\qquad v(s)>j_\beta\sum_tp^{-r_t}=v(e_\beta).
\]
If there is one factor, $r_1=j_\beta$ and $v(s)=j_{\beta_1}p^{-j_\beta}\ge v(e_\beta)$, with equality only for $N_{\beta,0}$. So $\nu'_{l,h}=\kappa N_{\beta,0}+(\text{terms as claimed})$ with $\kappa\in\F_p$.

Let $\tau:\mathcal A'\to\F_p[N]/(N^{p^{j_\beta+1}})$ send $N_{\beta,0}\mapsto N$ and the other generators to $0$. Then $\tau(\mathbf W)=E_{n_l}(F^h\Upsilon_l,N)$ (only the factor $(\beta,j_\beta)$ remains, as $E_m(\xi,0)=1$ by definition), and by the base change in Proposition~\ref{cm:prop:charclass}, $\tau(\nu'_{l,h})=N$.

The terms of degree $s\ne e_\beta$ with $\operatorname{wt}(s)=\operatorname{wt}(e_\beta)$ are not powers of $N_{\beta,0}$, so $\tau$ kills them and $\kappa=1$.
\end{proof}

\emph{Specialization.} By Lemma~\ref{cm:lem:gliftchar}(3), $N_{\beta,q}\mapsto n_{\beta,D'+q}$ defines a ring homomorphism $\sigma:\mathcal A'\to\mathcal A_T$ with
\begin{equation}\label{cm:eq:sigmadeg}
 \sigma(\mathcal A'_s)\subset\mathcal T(p^{D'}s),
\end{equation}
as $n_{\beta,D'+q}\in\mathcal T(p^{D'}p^qe_\beta)$ and $\mathcal T(w)\mathcal T(w')\subset\mathcal T(w+w')$. Put $\nu_{l,i}=\sigma(\nu'_{l,i})$ and define $\varrho,\mu:K[X]\to\mathcal A_T$ by
\[
 \varrho(X_{l,h})=\nu_{l,h},\qquad \mu(X_\beta)=\sigma(N_{\beta,0})=n_{\beta,D'} .
\]

\emph{(Op1), (Op2).} $\mu(X^a)=\prod_\beta n_{\beta,D'}^{a_\beta}\in\mathcal T(p^{D'}a)\subset\mathcal F_{p^{D'}a}$. By Lemma~\ref{cm:lem:leadnu} and \eqref{cm:eq:sigmadeg}, $\varrho(X_\beta)=\mu(X_\beta)+\delta_\beta$ with $\delta_\beta\in\sum_{s\in\mathcal S(e_\beta)}\mathcal T(p^{D'}s)$. Expanding $\varrho(X^a)=\prod_\beta(\mu(X_\beta)+\delta_\beta)^{a_\beta}$ in the commutative ring $\mathcal A_T$, every term other than $\mu(X^a)$ lies in $\mathcal T(p^{D'}s)$ with $s=\sum_te_{\beta_t}+\sum_{t'}s_{t'}$, where at least one $s_{t'}\in\mathcal S(e_{\beta_{t'}})$ occurs; then $\operatorname{wt}_l(s)=\operatorname{wt}_l(a)$ for all $l$ and $v(s)>v(a)$, as $\operatorname{wt}_l$ and $v$ are additive. So $s\in\mathcal S(a)$, which gives (Op2).

\emph{The elements $e$ and $J$.} Let $y,x$ be as in Proposition~\ref{cm:prop:poly}, $e=e(y)$ of \eqref{cm:eq:ey}, and
\[
 J=\prod_{\beta\in\mathcal B_0}\prod_{i<D'}E_{j_\beta+1}\bigl(-F^ix_\beta,n_{\beta,i}\bigr).
\]
(Tr1) is (Du3) of Lemma~\ref{cm:lem:duality}.

\emph{(Tr2).} By Lemma~\ref{cm:lem:AH}, $E_{j_\beta+1}(\xi,n_{\beta,i})$ is, after reduction by $n_{\beta,i}^{p^{j_\beta+1}}=0$, a sum of multiples of $n_{\beta,i}^{p^kr}\in\mathcal T(p^{i+k}re_\beta)$ with $p^kr<p^{j_\beta+1}$. Hence $J\in\sum\mathcal T(w)$ over $w$ supported on single coordinates in each factor, with
\[
 w_\beta\le\sum_{i<D'}\bigl(p^{i+j_\beta+1}-1\bigr)\le p^{j_\beta+1}\frac{p^{D'}-1}{p-1}\le2p^{D'+j_\beta}.
\]

\emph{(Tr3).} Apply $\sigma$ and evaluate at $y$ (Lemma~\ref{cm:lem:AH}(4)); write $W=\sigma(\mathbf W)(y)$. By \eqref{cm:eq:Wprod},
\[
 W=\prod_l\prod_{i<M'}E_{n_l}(F^iy_l,\nu_{l,i}),\qquad \varrho(e)=\prod_{l}\prod_{h<n_l}E_{n_l}(F^hy_l,\nu_{l,h}),
\]
the second since $\varrho$ is a ring homomorphism and $\varrho(X_{l,h})^{p^{n_l}}=\sigma\bigl((\nu'_{l,h})^{p^{n_l}}\bigr)=0$ ($\nu'_{l,h}$ is nilpotent of that order by Proposition~\ref{cm:prop:charclass}). Hence, by Lemma~\ref{cm:lem:AH}(3),
\[
 \varrho(e)=W\prod_l\prod_{n_l\le i<M'}E_{n_l}(-F^iy_l,\nu_{l,i}).
\]
For $i\ge n_l$, $\nu_{l,i}\in\sigma(\mathcal G'(p^ie_l))\subset\sum\mathcal T(p^{D'}s)$ over $s$ with $\operatorname{wt}(s)=p^{i+1-n_l}\ge p$, i.e.\ $w=p^{D'}s$ satisfies $\sum_\beta w_\beta/p^{D'+j_\beta}\ge p$. Let $\mathcal J$ be the right side of (Tr3); then $\mathcal A_T\mathcal J\subset\mathcal J$ and, by Lemma~\ref{cm:lem:AH}(4), $E_{n_l}(-F^iy_l,\nu_{l,i})\in1+\mathcal J$ for $i\ge n_l$.

Therefore $\varrho(e)-W\in\mathcal J$. It remains to show $W=U_xJ$. Since $K$ is perfect, $F$ is bijective on $\W$, and $F^{n_l-1}y_l=F^{D'+j_\beta}x_\beta$ gives $F^{n_l-1-k}y_l=F^{D'+j_\beta-k}x_\beta$ for $k\le j_\beta$. With Lemma~\ref{cm:lem:AH}(2) ($n_{\beta,i}^{p^{j_\beta+1}}=0$),
\[
 W=\prod_\beta\prod_{k\le j_\beta}E_{j_\beta+1}\bigl(F^{D'+j_\beta-k}x_\beta,n_{\beta,D'+j_\beta-k}\bigr)=\prod_\beta\prod_{D'\le i\le D'+j_\beta}E_{j_\beta+1}\bigl(F^ix_\beta,n_{\beta,i}\bigr),
\]
and by \eqref{cm:eq:Uprod}, $n_{\beta,i}=0$ for $i>D'+j_\beta$ and Lemma~\ref{cm:lem:AH}(3), this is $U_xJ$.
\qed

\subsection{Restriction to a good box}\label{cm:sss:box}
We prove Proposition~\ref{cm:inp:model}. Fix the standing data of \S\ref{cm:sss:model} and $Y:V\times\iota\to\W$, let $(\mathcal N,\tilde{\ },T)$ be a graded lift of $[O,M]$ at a depth $D'$ as in Corollary~\ref{cm:cor:glift}, and let $\varrho,\mu$ be as in Proposition~\ref{cm:prop:poly}. Put $\vartheta=\varepsilon^2r\Delta^b$, so $\vartheta\le\frac\varepsilon{90}m$ (Lemma~\ref{cm:lem:l0}), and $\mathrm{box}_t=\mathcal N_{Q_t}$ for $t\in\N^{\mathcal B_0}$. By (Par1),
\begin{equation}\label{cm:eq:Nlarge}
 \Delta\ge\frac8\varepsilon\ge8,\qquad N=\frac\Delta\varepsilon\ge\frac8{\varepsilon^2},\qquad b\Delta+2b\le\frac N{50},\qquad N+b(\Delta+2)\le5N\le R<p .
\end{equation}

\begin{lemma}[Localization]\label{cm:lem:loc}
\begin{enumerate}
\item $\tilde O\subset \mathcal N_{\{d:\ \sum_\beta y(d)_\beta>N-2b\}}$.
\item $\mathcal N_{\{d:\ \sum_\beta y(d)_\beta\ge N+b(\Delta+2)\}}\subset\tilde O$.
\item $\tilde u\subset\bigl((M\wedge u)\vee O\bigr)^\sim$ for all $u\in\mathfrak L$.
\item If $E\in\mathcal T\bigl(\{w:\sum_\beta w_\beta/p^{D'+j_\beta}\ge p\}\bigr)$, then $E(\mathcal N)\subset\tilde O$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{cm:lem:l0} and (GL7), $\tilde O=\mathcal C(S_O)^\sim\subset \mathcal N_{Q(S_O)}$. Let $\omega\in S_O\cap\mathrm{Box}'_P$ and $\|y(\omega)-y(d)\|_\infty\le2$. As $\omega\in\mathrm{Box}_P$, $\omega\in S_O$ forces $\sum_\beta\omega^{(2)}_\beta\ge N$, and
\[
 \omega^{(2)}_\beta<A+\Delta-\omega^{(1)}_\beta=y(\omega)_\beta\le y(d)_\beta+2.
\]
Summing, $N<\sum_\beta y(d)_\beta+2b$.

(2) Let
\[
 \sum_\beta y(d)_\beta\ge N+b(\Delta+2),\qquad E_d=\mathrm{Box}'_P\cap\{\|y(\omega)-y(d)\|_\infty\le2\}.
\]
For $\omega\in E_d$: $\omega\in S_M$, and
\[
 \omega^{(2)}_\beta\ge A-\omega^{(1)}_\beta=y(\omega)_\beta-\Delta\ge y(d)_\beta-\Delta-2,
\]
so $\sum_\beta\omega^{(2)}_\beta\ge N$ and $\omega\in S_O$. By (GL6) and (GL1), $\mathcal N_d\subset\mathcal C(E_d)^\sim\subset\mathcal C(S_O)^\sim=\tilde O$.

(3) $(u\wedge M)\vee O_-\le(M\wedge u)\vee O$ as $O_-\le O$; apply (GL3) and (GL1).

(4) $T_I(\mathcal N_d)\subset \mathcal N_{d+w(I)}$ and $y(d+w)_\beta=y(d)_\beta+w_\beta/p^{D'+j_\beta}$, so $E(\mathcal N)\subset \mathcal N_{\{d:\sum_\beta y(d)_\beta\ge p\}}$, and $p\ge N+b(\Delta+2)$ by \eqref{cm:eq:Nlarge}. Apply (2).
\end{proof}

\begin{lemma}[Operators on boxes]\label{cm:lem:opbox}
Let $t,a\in\N^{\mathcal B_0}$.
\begin{enumerate}
\item $\varrho(X^a)(\mathrm{box}_t)\subset\sum_{s\in\{a\}\cup\mathcal S(a)}\mathrm{box}_{t+s}$, and $\operatorname{wt}_l(s)=\operatorname{wt}_l(a)$ for these $s$ and all $l$.
\item If $a'\ne a$ and $v(a)\le v(a')$, then $p_{Q_{t+a}}\varrho(X^{a'})(\mathrm{box}_t)=0$; and $p_{Q_{t+a}}\varrho(X^a)=\mu(X^a)$ on $\mathrm{box}_t$.
\item If $a_\beta\le w_\beta\lceil N\rceil$ for all $\beta$, then $\mu(X^a)(\mathrm{box}_t)\subset\mathrm{box}_{t+a}$ and $\lambda\bigl(\mu(X^a)(\mathrm{box}_t)\bigr)\ge\lambda(\mathrm{box}_t)-\lambda(\mathrm{box}_t\cap\mathbb K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $d\in Q_t$ then $\lfloor(d_\beta+p^{D'}s_\beta)/p^{D'}\rfloor=t_\beta+s_\beta$, so $\mathcal F_{p^{D'}s}$ maps $\mathrm{box}_t$ into $\mathrm{box}_{t+s}$; and $Q_{t+s}\cap Q_{t+s'}=\emptyset$ for $s\ne s'$. (1) follows from (Op1), (Op2). (2) For $s\in\{a'\}\cup\mathcal S(a')$, $s\ne a$: either $s=a'\ne a$, or $v(s)>v(a')\ge v(a)$.

Hence $p_{Q_{t+a}}$ kills $\mathrm{box}_{t+s}$ by Lemma~\ref{cm:lem:dimmod}(4). For the second assertion, every $s\in\mathcal S(a)$ has $v(s)>v(a)$, so $s\ne a$ and $p_{Q_{t+a}}$ kills $\mathrm{box}_{t+s}$, while $\mu(X^a)(\mathrm{box}_t)\subset\mathrm{box}_{t+a}$ by (Op1) and $p_{Q_{t+a}}$ is the identity on $\mathrm{box}_{t+a}$. By (Op2), for $x\in\mathrm{box}_t$,
\[
 p_{Q_{t+a}}\varrho(X^a)x=p_{Q_{t+a}}\mu(X^a)x+\sum_{s\in\mathcal S(a)}p_{Q_{t+a}}f_sx=\mu(X^a)x\qquad(f_s\in\mathcal F_{p^{D'}s},\ f_sx\in\mathrm{box}_{t+s}).
\]
(3) The inclusion is (Op1). Since $X^\top=X^{\top-a}X^a$ and $\mu$ is multiplicative, $\ker\mu(X^a)\subset\mathbb K$; apply (D3).
\end{proof}

\emph{Good boxes.} A box $t\in\N^{\mathcal B_0}$ is \emph{good} if
\begin{equation}\label{cm:eq:goodbox}
 2\Delta\le\frac{t_\beta}{w_\beta}<3\Delta\ (\beta\in\mathcal B_0),\qquad \bigl|\Pi_w\lambda(\mathrm{box}_t)-r\bigr|\le C_g\varepsilon r,\qquad \Pi_w\lambda(\mathrm{box}_t\cap\mathbb K)\le C_g\varepsilon r .
\end{equation}

\begin{lemma}[Averaging]\label{cm:lem:average}
Let $T_1\ne\emptyset$, $T_2$ be finite sets, $m_\cdot,k_\cdot$ real functions on $T_1\cup T_2$ with $k\ge0$, and $V',r'>0$, $0\le\eta\le\frac13$, $0<\epsilon\le\frac1{15}$, such that
\[
 |T_1|\le(1+\eta)V',\quad |T_2|\ge(1-\eta)V',\quad \sum_{T_1}m_t\ge(1-\eta)V'r',\quad \sum_{T_2}m_t\le(1+\eta)V'r',
\]
\[
 \sum_{T_1}k_t\le\eta\epsilon V'r',
\]
and $m_t-k_t\le m_{t'}$ for $t\in T_1$, $t'\in T_2$. Then there is $t\in T_1$ with $|m_t-r'|\le5\eta r'$ and $k_t\le\eta r'$.
\end{lemma}

\begin{proof}
\emph{Step 1.} There is $t'\in T_2$ with $m_{t'}\le(1+4\eta)r'$: otherwise, as $T_2\ne\emptyset$ and $(1-\eta)(1+4\eta)-(1+\eta)=2\eta(1-2\eta)\ge0$,
\[
 \sum_{T_2}m_t>|T_2|(1+4\eta)r'\ge(1-\eta)(1+4\eta)V'r'\ge(1+\eta)V'r'.
\]
\emph{Step 2.} There is $t\in T_1$ with $\epsilon m_t-k_t\ge\epsilon(1-3\eta)r'$: otherwise, as $(1+\eta)(1-3\eta)\le1-2\eta$,
\[
 (1-2\eta)\epsilon V'r'\le\sum_{T_1}(\epsilon m_t-k_t)<|T_1|\epsilon(1-3\eta)r'\le(1-2\eta)\epsilon V'r'.
\]
\emph{Step 3.} For these $t,t'$: $m_t\le m_{t'}+k_t\le(1+4\eta)r'+k_t$, hence
\[
 k_t\le\epsilon m_t-\epsilon(1-3\eta)r'\le7\epsilon\eta r'+\epsilon k_t\ \Longrightarrow\ k_t\le\frac{7\epsilon}{1-\epsilon}\eta r'\le\eta r',
\]
and $(1-3\eta)r'\le m_t-k_t/\epsilon\le m_t\le(1+5\eta)r'$.
\end{proof}

For $a\ge0$ let $T(a)=\{t\in\N^{\mathcal B_0}:\ a\le t_\beta/w_\beta<a+\Delta\ (\beta\in\mathcal B_0)\}$ and $W(a)=\bigcup_{t\in T(a)}Q_t$.

\begin{lemma}\label{cm:lem:boxsum}
Let $2\Delta\le a$, $a+\Delta\le2N$ and $\eta=(13b+1)\varepsilon$. Then
\begin{enumerate}
\item $(1-b\varepsilon)\Pi_w\Delta^b\le|T(a)|\le(1+2b\varepsilon)\Pi_w\Delta^b$;
\item $(1-\eta)r\Delta^b\le\sum_{t\in T(a)}\lambda(\mathrm{box}_t)\le(1+\eta)r\Delta^b$;
\item $\sum_{t\in T(2\Delta)}\lambda(\mathrm{box}_t\cap\mathbb K)\le5b\varepsilon^2r\Delta^b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The number of integers in $[aw_\beta,(a+\Delta)w_\beta)$ lies in $[\Delta w_\beta-1,\Delta w_\beta+1]$. As $w_\beta\ge1$ and $1/\Delta\le\varepsilon/8$ by \eqref{cm:eq:Nlarge},
\[
 \Bigl(1-\frac b\Delta\Bigr)\Pi_w\Delta^b\le|T(a)|\le\Bigl(1+\frac1\Delta\Bigr)^b\Pi_w\Delta^b\le e^{b/\Delta}\Pi_w\Delta^b\le\Bigl(1+\frac{2b}\Delta\Bigr)\Pi_w\Delta^b .
\]
(2) By Lemma~\ref{cm:lem:dimmod}(4), $\sum_{T(a)}\lambda(\mathrm{box}_t)=\lambda(\mathcal N_{W(a)})$. By \eqref{cm:eq:Qt},
\begin{equation}\label{cm:eq:Wa}
 \{d:\ a+1\le y(d)_\beta<a+\Delta\ \forall\beta\}\subset W(a)\subset\{d:\ a\le y(d)_\beta<a+\Delta+1\ \forall\beta\}.
\end{equation}
\emph{Lower bound.} Let $G=[a+3,a+\Delta-3)^{\mathcal B_0}$ and $E=G^{(1)}_P$. For $\omega\in E$, $A\le\omega^{(1)}_\beta+\omega^{(2)}_\beta<A+\Delta$ gives $y(\omega)_\beta-\Delta\le\omega^{(2)}_\beta<y(\omega)_\beta$, so $0<\omega^{(2)}_\beta<a+\Delta\le2N<R$; thus $E\subset S_M\cap\mathrm{Box}'_P$. By (GL7) and \eqref{cm:eq:Wa}, $\mathcal C(E)^\sim\subset \mathcal N_{Q(E)}\subset \mathcal N_{W(a)}$, and by (GL4) and Proposition~\ref{cm:inp:gauss},
\[
 \lambda(\mathcal N_{W(a)})\ge\gamma_{j,\sigma^2}(E\cap S_M)-\gamma_{j,\sigma^2}(E\cap S_M\setminus\mathrm{Box}'_P)=\gamma_{j,\sigma^2}(G^{(1)}_P)\ge(1-10b\varepsilon)r(\Delta-6)^b
\]
by (Par2), $G\subset[0,4N]^{\mathcal B_0}$. Since $(\Delta-6)^b\ge(1-6b/\Delta)\Delta^b\ge(1-b\varepsilon)\Delta^b$, the lower bound holds with $11b\varepsilon\le\eta$.

\emph{Upper bound.} Let $E''=\mathrm{Box}'_P\cap\{a-2\le y(\omega)_\beta\le a+\Delta+3\ \forall\beta\}$. By \eqref{cm:eq:Wa}, (GL6) and (GL1),
\[
 \mathcal N_{W(a)}=\sum_{d\in W(a)}\mathcal N_d\subset\mathcal C(E'')^\sim.
\]
Since $E''\subset\mathrm{Box}'_P$, (GL4) and Proposition~\ref{cm:inp:gauss} give $\lambda(\mathcal C(E'')^\sim)\le\gamma_{j,\sigma^2}(E''\cap S_M)+\vartheta$. Moreover $E''\subset G''^{(1)}_P$ with
\[
 G''=[a-2,a+\Delta+3]^{\mathcal B_0}\subset[0,4N]^{\mathcal B_0},
\]
so (Par2) gives
\[
 \lambda(\mathcal N_{W(a)})\le\gamma_{j,\sigma^2}(E''\cap S_M)+\vartheta\le\gamma_{j,\sigma^2}(G''^{(1)}_P)+\vartheta\le(1+10b\varepsilon)r(\Delta+5)^b+\varepsilon^2r\Delta^b .
\]
As $(\Delta+5)^b\le e^{5b/\Delta}\Delta^b\le(1+\frac54b\varepsilon)\Delta^b$ and $b\varepsilon\le\frac1{100}$, $(1+10b\varepsilon)(1+\frac54b\varepsilon)+\varepsilon^2\le1+12b\varepsilon+\varepsilon\le1+\eta$.

(3) $\mu(X^\top)\in\mathcal F_{p^{D'}\top}$ by (Op1), so $\mathbb K$ is graded (Lemma~\ref{cm:lem:dimmod}(5)) and $\sum_{T(2\Delta)}\lambda(\mathrm{box}_t\cap\mathbb K)=\lambda(\mathbb K\cap \mathcal N_{W(2\Delta)})$ by Lemma~\ref{cm:lem:dimmod}(4). By \eqref{cm:eq:Wa}, $y(d)_\beta<3\Delta+1\le N$ on $W(2\Delta)$; apply (GL9).
\end{proof}

\begin{lemma}\label{cm:lem:goodbox}
A good box exists.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{cm:lem:average} with $T_1=T(2\Delta)$, $T_2=T(3\Delta)$, $m_t=\lambda(\mathrm{box}_t)$, $k_t=\lambda(\mathrm{box}_t\cap\mathbb K)$, $V'=\Pi_w\Delta^b$, $r'=r/\Pi_w$, $\eta=(13b+1)\varepsilon\le\frac13$ and $\epsilon=\varepsilon\le\frac1{15}$. Since $4\Delta\le2N$, Lemma~\ref{cm:lem:boxsum} gives the four bounds on $|T_i|$ and $\sum m_t$, and $\sum_{T_1}k_t\le5b\varepsilon^2r\Delta^b\le\eta\varepsilon V'r'$.

Let $t\in T_1$, $t'\in T_2$. Then $t_\beta/w_\beta<3\Delta\le t'_\beta/w_\beta$, so $a=t'-t\in\N^{\mathcal B_0}$ with $a_\beta\le t'_\beta<4\Delta w_\beta\le w_\beta\lceil N\rceil$, and Lemma~\ref{cm:lem:opbox}(3) gives $m_t-k_t\le\lambda(\mu(X^a)\mathrm{box}_t)\le m_{t'}$. Lemma~\ref{cm:lem:average} yields $t\in T(2\Delta)$ with $|\lambda(\mathrm{box}_t)-r'|\le5\eta r'$ and $\lambda(\mathrm{box}_t\cap\mathbb K)\le\eta r'$; multiply by $\Pi_w$ and note $5\eta=C_g\varepsilon$.
\end{proof}

\emph{The maps $f$ and $g$.} Fix a good box $t$ and write $m_t=\lambda(\mathrm{box}_t)$, $k_t=\lambda(\mathrm{box}_t\cap\mathbb K)$. Let $\Phi:\mathcal N^{\mathcal A}\to\mathcal N$, $\Phi(u)=\sum_{a\in\mathcal A}\varrho(X^a)u_a$, a $1\times\mathcal A$ matrix over $\mathcal E$. Let $L'=\operatorname{Sub}(\mathcal N^{\mathcal A})$ with $\lambda'=\lambda$, and
\[
 f(u)=\mathrm{box}_t^{\mathcal A}\cap\Phi^{-1}(\tilde u)\quad(u\in\mathfrak L),
\]
\[
 g(\Lambda)=\operatorname{span}\bigl\{(c_au)_{a\in\mathcal A}:\ c\in\Lambda,\ u\in\mathrm{box}_t\bigr\}\quad(\Lambda\subset K^{\mathcal A}=\mathcal P_N^*),\qquad v=m_t .
\]

\begin{lemma}\label{cm:lem:gprop}
$g(\Lambda)\in L'$, and $g$ satisfies $g(\Lambda+\Lambda')=g(\Lambda)+g(\Lambda')$, $g(\Lambda\cap\Lambda')=g(\Lambda)\cap g(\Lambda')$, $\lambda'(g(\Lambda))=v\dim\Lambda$. Moreover $|\Pi_wv-r|\le C_g\varepsilon r$.
\end{lemma}

\begin{proof}
Let $c^1,\dots,c^D$ be a basis of $K^{\mathcal A}$ and $F$ the invertible $\mathcal A\times\{1,\dots,D\}$ matrix over $K$ with columns $c^i$. For $I\subset\{1,\dots,D\}$ let $B_I=\{u\in\mathrm{box}_t^{D}:\ u_i=0\ (i\notin I)\}$. If $c^i$ $(i\in I)$ is a basis of $\Lambda$, then $g(\Lambda)=F(B_I)$. By (D2), (D3) and Lemma~\ref{cm:lem:dimmod}(3),
\[
 g(\Lambda)\in L',\qquad \lambda(g(\Lambda))=\lambda(B_I)=|I|m_t.
\]

Given $\Lambda,\Lambda'$, choose the basis so that $\Lambda\cap\Lambda'$, $\Lambda$, $\Lambda'$ are spanned by $c^i$ for $i$ in sets $I_0=I\cap I'$, $I$, $I'$. Then
\[
 g(\Lambda\cap\Lambda')=F(B_{I\cap I'})=F(B_I\cap B_{I'})=F(B_I)\cap F(B_{I'}),
\]
as $F$ is bijective. Likewise $\Lambda+\Lambda'$ is spanned by the $c^i$, $i\in I\cup I'$, and $B_{I\cup I'}=B_I+B_{I'}$ (split $u\in B_{I\cup I'}$ as $u=u'+u''$ with $u'_i=u_i$ for $i\in I$, $u''_i=u_i$ for $i\in I'\smallsetminus I$, all other coordinates $0$); so $g(\Lambda+\Lambda')=F(B_I+B_{I'})=F(B_I)+F(B_{I'})=g(\Lambda)+g(\Lambda')$ by linearity of $F$. The last assertion is \eqref{cm:eq:goodbox}.
\end{proof}

\begin{lemma}[Image]\label{cm:lem:image}
Let $n_-=\#\{a:\ \operatorname{wt}(a)<N-4b\Delta\}$. Then $\lambda\bigl(\Phi(\mathrm{box}_t^{\mathcal A})+\tilde O\bigr)\ge n_-(m_t-k_t)+\lambda(\tilde O)$.
\end{lemma}

\begin{proof}
Let $\mathcal A_-=\{a:\operatorname{wt}(a)<N-4b\Delta\}\subset\mathcal A$ and, for $\mathcal A'\subset\mathcal A_-$,
\[
 F(\mathcal A')=\sum_{a\in\mathcal A'}\varrho(X^a)(\mathrm{box}_t)\subset\Phi(\mathrm{box}_t^{\mathcal A}).
\]

\emph{Step 1: $\lambda(F(\mathcal A'))\ge|\mathcal A'|(m_t-k_t)$.} Induction on $|\mathcal A'|$. For $\mathcal A'=\emptyset$, $F(\emptyset)=0$ and both sides are $0$. Let $\mathcal A'\ne\emptyset$, and assume the claim for all proper subsets of $\mathcal A'$ (which lie in $\mathcal A_-$). Let $a_0\in\mathcal A'$ with $v(a_0)$ minimal and $B=F(\mathcal A'\setminus\{a_0\})$.

By Lemma~\ref{cm:lem:opbox}(2),
\[
 B\subset\ker p_{Q_{t+a_0}},\qquad p_{Q_{t+a_0}}\varrho(X^{a_0})(\mathrm{box}_t)=\mu(X^{a_0})(\mathrm{box}_t).
\]
As $a_{0,\beta}/w_\beta\le\operatorname{wt}(a_0)<N$, Lemmas~\ref{cm:lem:dimmod}(2) and~\ref{cm:lem:opbox}(3) give
\[
 \lambda(F(\mathcal A'))\ge\lambda\bigl(\mu(X^{a_0})\mathrm{box}_t\bigr)+\lambda(B)\ge(m_t-k_t)+(|\mathcal A'|-1)(m_t-k_t).
\]
\emph{Step 2: $F(\mathcal A_-)\cap\tilde O=0$.} Let $a\in\mathcal A_-$ and $d\in Q_{t+s}$ with $s$ as in Lemma~\ref{cm:lem:opbox}(1). By \eqref{cm:eq:Qt} and \eqref{cm:eq:goodbox},
\[
 y(d)_\beta<(t_\beta+s_\beta+1)/w_\beta<3\Delta+s_\beta/w_\beta+1,
\]
and $\sum_\beta s_\beta/w_\beta=\sum_l\operatorname{wt}_l(s)=\operatorname{wt}(a)$, so
\[
 \sum_\beta y(d)_\beta<3b\Delta+b+N-4b\Delta\le N-2b .
\]
Hence $F(\mathcal A_-)\subset \mathcal N_{\{\sum y(d)<N-2b\}}$, and $\tilde O\subset \mathcal N_{\{\sum y(d)>N-2b\}}$ by Lemma~\ref{cm:lem:loc}(1); Lemma~\ref{cm:lem:dimmod}(4) gives the claim.

By (D1), $\lambda(\Phi(\mathrm{box}_t^{\mathcal A})+\tilde O)\ge\lambda(F(\mathcal A_-)+\tilde O)=\lambda(F(\mathcal A_-))+\lambda(\tilde O)$; apply Step 1 with $\mathcal A'=\mathcal A_-$.
\end{proof}

\begin{lemma}\label{cm:lem:restr}
$f$ is an $(O,M,\lambda(O),e_2)$-restriction with $e_2=303\,b^2(2b)^b\varepsilon m$.
\end{lemma}

\begin{proof}
(T1): for $u'\ge O\ge O_-$, (GL2) gives
\[
 f(u\wedge u')=\mathrm{box}_t^{\mathcal A}\cap\Phi^{-1}(\tilde u\cap\tilde u')=f(u)\cap f(u').
\]

(T2): let $O\le Z\le M$ and $I=\Phi(\mathrm{box}_t^{\mathcal A})$. By Lemma~\ref{cm:lem:dimmod}(1) and (D2),
\[
 \lambda(f(Z))=Dm_t-\bigl(\lambda(I+\tilde Z)-\lambda(\tilde Z)\bigr).
\]
By (GL4) for $u=Z,O,1$ (note $Z\wedge M=Z$, $Z\wedge O_-=O_-$),
\[
 \lambda(u)-\lambda(O_-)\le\lambda(\tilde u)\le\lambda(u)-\lambda(O_-)+\vartheta\quad(u=Z,O),\qquad \lambda(\mathcal N)\le\lambda(M)-\lambda(O_-)+\vartheta .
\]
Using $\lambda(I+\tilde Z)\le\lambda(\mathcal N)$, and $\lambda(I+\tilde Z)\ge\lambda(I+\tilde O)\ge n_-(m_t-k_t)+\lambda(\tilde O)$ (Lemma~\ref{cm:lem:image}),
\[
 (Dm_t-m)-\vartheta\le\lambda(f(Z))-\bigl(\lambda(Z)-\lambda(O)\bigr)\le(D-n_-)m_t+n_-k_t+\vartheta .
\]
By Lemma~\ref{cm:lem:gprop}, Lemma~\ref{cm:lem:l0} and Lemma~\ref{cm:lem:totalcount}, $|Dm_t-m|\le C_3\varepsilon m$ with $C_3\le302b^2(2b)^b$ by \eqref{cm:eq:C3}. Put $s=4b\Delta\le N/2$. Lemmas~\ref{cm:lem:latcount} and~\ref{cm:lem:simplexvol} (the latter with $N-s$ in place of $N$) give, as $b/N\le b\varepsilon$ and $s/(N-s)\le8b\varepsilon$,
\[
 D\le\Pi_w\operatorname{vol}B_{N+b}\le(1+b(2b)^b\varepsilon)\Pi_wV,\qquad n_-\ge\Pi_w\operatorname{vol}B_{N-s}\ge(1-8b(2b)^b\varepsilon)\Pi_wV,
\]
and $n_-\le\Pi_w\operatorname{vol}B_{N-s+b}\le\Pi_wV$. With $\Pi_wm_t\le(1+C_g\varepsilon)r\le\frac{33}{20}r$, $\Pi_wk_t\le C_g\varepsilon r$ and $rV\le\frac{10}9m$,
\[
 (D-n_-)m_t\le9b(2b)^b\varepsilon\cdot\tfrac{33}{20}rV\le17b(2b)^b\varepsilon m,\qquad n_-k_t\le C_g\varepsilon rV\le78b\,\varepsilon m .
\]
Since $\vartheta\le\varepsilon m$ and $78b+1\le40b(2b)^b$, the right side is at most $57b(2b)^b\varepsilon m$ and the left side is at least $-(302b^2(2b)^b+1)\varepsilon m$; both are at most $e_2$ in absolute value.
\end{proof}

\begin{lemma}[Polynomials in realized lifts]\label{cm:lem:incl}
Let $Z\in\mathfrak L$ with $O\le Z$, and $\varphi\in K[X]$ with $\varrho(\varphi)(\mathrm{box}_t)\subset\tilde Z$. Then $g\bigl(K\,\pi_N(\varphi)\bigr)\subset f(Z)$.
\end{lemma}

\begin{proof}
Let $\operatorname{wt}(a)\ge N$ and $d\in Q_{t+s}$ with $s$ as in Lemma~\ref{cm:lem:opbox}(1). By \eqref{cm:eq:Qt} and \eqref{cm:eq:goodbox}, $y(d)_\beta\ge2\Delta+s_\beta/w_\beta$, so $\sum_\beta y(d)_\beta\ge2b\Delta+\operatorname{wt}(a)\ge N+b(\Delta+2)$.

By Lemma~\ref{cm:lem:loc}(2) and (GL1), $\varrho(X^a)(\mathrm{box}_t)\subset\tilde O\subset\tilde Z$. Let $c=\pi_N(\varphi)$. Then $\varphi-\sum_{a\in\mathcal A}c_aX^a$ is a combination of $X^a$ with $\operatorname{wt}(a)\ge N$, so for $u\in\mathrm{box}_t$,
\[
 \Phi\bigl((c_au)_{a\in\mathcal A}\bigr)=\varrho(\varphi)u-\varrho\Bigl(\varphi-\sum_ac_aX^a\Bigr)u\in\tilde Z .
\]
Thus $(c_au)_a\in f(Z)$; these vectors span $g(Kc)$.
\end{proof}

\begin{lemma}\label{cm:lem:wittcount}
Let $y\in\W^\iota$, $\emptyset\ne S\subset\iota$, $c\in\R$, and let $\Lambda_c\subset\mathcal P_N^*$ be the annihilator of $\{P\in\mathcal P_N:\ \text{the order of $P$ on $S$ at $y$ is }>c\}$. Then $\Lambda_c\subset\Lambda_{c'}$ for $c\le c'$, and $\dim\Lambda_c=\#\mathcal Z_w(1_S,c,N)$.
\end{lemma}

\begin{proof}
For $c\le c'$, $\{P:\ \text{order}>c'\}\subset\{P:\ \text{order}>c\}$, and annihilators reverse inclusions; so $\Lambda_c\subset\Lambda_{c'}$. By the proof of Lemma~\ref{lem:lowerbound}, $X^a(y+\mathbf X)$ is $X^a$ plus monomials of smaller weight; hence $\tau:P\mapsto P(y+\mathbf X)$ maps $\mathcal P_N$ into itself and is unitriangular in the monomial basis ordered by weight, so it is bijective on $\mathcal P_N$.

The space in question is $\tau^{-1}(G_{>c})$ with $G_{>c}$ spanned by the $X^a$, $a\in\mathcal A$, $\operatorname{wt}_S(a)>c$. Hence $\dim\Lambda_c=D-\dim G_{>c}=\#\{a\in\mathcal A:\operatorname{wt}_S(a)\le c\}=\#\mathcal Z_w(1_S,c,N)$, since $\operatorname{wt}_S(a)=\sum_\beta1_S(\beta)a_\beta/w_\beta$.
\end{proof}

\begin{lemma}[Lengths of realized steps]\label{cm:lem:len}
For $v\in V$, $\emptyset\ne S\subset\iota$ and $c\in\R$,
\[
 \lambda\bigl((M\wedge Y_{v,S}(c))\vee O\bigr)=\lambda\bigl((M\wedge\mathcal C(H(1_S,0;c)))\vee O\bigr).
\]
\end{lemma}

\begin{proof}
Let $w'=M(Y^{\operatorname{Fr}}_v,\mathbf 1)$ be the matrix of \eqref{eq:realmatrix} at the point $Y^{\operatorname{Fr}}_v$; it is nondegenerate by Step~1 of the proof of Lemma~\ref{ec:lem:realindep}, so $\mathcal R'=(E,w',\xi)$ is a realization. Let $\mathsf x=(\mathsf M\wedge\langle o',1_S,0,c/\sigma\rangle)\vee\mathsf O$, realized at the points $0$.

In $\mathcal R'$ the atom $\langle o',1_S,0,c/\sigma\rangle$ is realized with the matrix $w'$, that is, as $Y_{v,S}(c)$. The atoms of $\mathsf M$ and $\mathsf O$ have weights $(s,t)$ with $s\le t$ (\eqref{ec:eq:lift}). By \eqref{eq:realmatrix}, $w'$ arises from $\mathbf 1$ by the $b$ successive transvections $L\mapsto L+\chi_\beta e_{(\beta,0)}L_{(\beta,1)}$, $\chi_\beta=Y^{\operatorname{Fr}}_{v,l}$, each of which fixes $L_{(\beta,1)}=e_{(\beta,1)}$. For $\varpi=\varpi(s,t)$ with $s\le t$,
\[
 \varpi_{(\beta,0)}^{\ge l}=s_\beta[l\le h]\le t_\beta[l\le h]=\varpi_{(\beta,1)}^{\ge l}\qquad(l\ge0),
\]
so the invariance of (R2) with $i=0$ gives $\xi(E,w',\varpi(s,t))=\xi(E,\mathbf 1,\varpi(s,t))$. Hence $\mathsf x$ is realized in $\mathcal R'$ as $(M\wedge Y_{v,S}(c))\vee O$, and in $\mathcal R^E$ as $(M\wedge\mathcal C(H(1_S,0;c)))\vee O$ by Lemma~\ref{cm:lem:atoms0} ($1_S^\natural=1_S$). Lemma~\ref{ec:lem:realindep} gives equality of $\lambda$.
\end{proof}

\begin{lemma}[Transport of T-atoms]\label{cm:lem:Tmove}
Let $v\in V$, $\emptyset\ne S\subset\iota$, $y=Y_v$, and let $x\in\W^{\mathcal B_0}$ with $\operatorname{Fr}^{D'+j_\beta}(x_\beta)=\operatorname{Fr}^{n_l-1}(y_l)$; let $e,J$ be given by Proposition~\ref{cm:prop:poly}. For $\theta\in\R$ put $Z(\theta)=(M\wedge Y_{v,S}(b_SA-\theta))\vee O$. \[
 \operatorname{wt}_S(a)\le\theta-3b\Delta \Longrightarrow \varrho(eX^a)(\mathrm{box}_t)\subset Z(\theta)^\sim.
\]
\end{lemma}

\begin{proof}
Such $x$ exists, since $\operatorname{Fr}$ is bijective on $\W$ ($K$ is perfect). Write $\varrho(eX^a)=U_xJ\varrho(X^a)+E\varrho(X^a)$ with $E=\varrho(e)-U_xJ$. By (Tr3) and Lemma~\ref{cm:lem:loc}(4), $E(\mathcal N)\subset\tilde O\subset Z(\theta)^\sim$. Let $u\in\mathrm{box}_t$. By Lemma~\ref{cm:lem:opbox}(1) and (Tr2), $J\varrho(X^a)u\in\sum \mathcal N_{d'}$ over $d'=d+w$ with $d\in Q_{t+s}$, $s\in\{a\}\cup\mathcal S(a)$, $w_\beta\le2p^{D'+j_\beta}$.

For these, by \eqref{cm:eq:Qt} and \eqref{cm:eq:goodbox},
\[
 y(d')_\beta\le y(d)_\beta+2<3\Delta+3+s_\beta/w_\beta,
\]
and $\operatorname{wt}_S(s)=\operatorname{wt}_S(a)$, so, as $b_S(2\Delta+6)\le3b\Delta$,
\[
 \sum_{\beta=(l,h),\,l\in S}\bigl(A+\Delta-3-y(d')_\beta\bigr)>b_SA-b_S(2\Delta+6)-\operatorname{wt}_S(a)\ge b_SA-\theta .
\]
By (GL10) of Corollary~\ref{cm:cor:glift} and Lemma~\ref{cm:lem:loc}(3),
\[
 U_x(\mathcal N_{d'})\subset Y_{v,S}(b_SA-\theta)^\sim\subset Z(\theta)^\sim.
\]
\end{proof}

\begin{lemma}[C-atoms]\label{cm:lem:Catom}
Let $\mathsf a=\mathrm C(\omega,\gamma)$ with $\omega\le1$, $\max_l\omega_l\ge\frac12$ and $\gamma\ge0$. Then
\[
 \mathrm d\bigl(f(Z_{\mathsf a}),g(\Lambda_N(\mathsf a))\bigr)\le651\,b^2(2b)^b\varepsilon m .
\]
\end{lemma}

\begin{proof}
Let $\tilde\omega_\beta=\omega_l$ $(\beta=(l,h))$ and $H=H(0,\tilde\omega;\gamma N)$. By \eqref{ec:eq:lift} and Lemma~\ref{cm:lem:atoms0},
\[
 Z_{\mathsf a}=(M\wedge\mathcal C(H))\vee O=\mathcal C((S_M\cap H)\cup S_O).
\]
By (Du4) of Lemma~\ref{cm:lem:duality}, $\Lambda:=\Lambda_N(\mathsf a)$ is spanned by the basis vectors $e_a=\pi_N(X^a)$, $a\in\mathcal A$, $\operatorname{wt}_\omega(a)\ge\gamma N$.

\emph{Inclusion.} Let $\operatorname{wt}_\omega(a)\ge\gamma N$, $d\in Q_{t+s}$ with $s$ as in Lemma~\ref{cm:lem:opbox}(1), and $\omega'\in\mathrm{Box}'_P$ with $\|y(\omega')-y(d)\|_\infty\le2$. Then $\omega'^{(2)}_\beta\ge y(\omega')_\beta-\Delta\ge y(d)_\beta-\Delta-2\ge s_\beta/w_\beta$, so
\[
 \sum_\beta\tilde\omega_\beta\omega'^{(2)}_\beta\ge\operatorname{wt}_\omega(s)=\operatorname{wt}_\omega(a)\ge\gamma N,\qquad \omega'\in H.
\]

By (GL6), (GL1) and Lemma~\ref{cm:lem:loc}(3), $\mathcal N_d\subset\mathcal C(H)^\sim\subset\tilde Z_{\mathsf a}$. Hence $\varrho(X^a)\mathrm{box}_t\subset\tilde Z_{\mathsf a}$, and Lemma~\ref{cm:lem:incl} gives $g(\Lambda)\subset f(Z_{\mathsf a})$.

\emph{Estimate.} Thus $\mathrm d=\lambda(f(Z_{\mathsf a}))-m_t\dim\Lambda$. Let $G=B(\tilde\omega,\gamma N-1,N)$. The sets $(S_M\cap H)\cup S_O$ and $G^{(2)}_P$ are disjoint subsets of $S_M$, so $\lambda(Z_{\mathsf a})-\lambda(O)\le m-\gamma_{j,\sigma^2}(G^{(2)}_P)$.

Every $a\in\mathcal A$ with $\operatorname{wt}_\omega(a)<\gamma N$ lies in $\mathcal Z_w(\tilde\omega,\gamma N,N)$, so $\dim\Lambda\ge D-\#\mathcal Z_w(\tilde\omega,\gamma N,N)$. By (T2) of Lemma~\ref{cm:lem:restr} and $m-Dm_t\le C_3\varepsilon m$ (Lemma~\ref{cm:lem:totalcount}),
\begin{align*}
 \mathrm d&\le e_2+(m-Dm_t)+\#\mathcal Z_w(\tilde\omega,\gamma N,N)\,m_t-\gamma_{j,\sigma^2}(G^{(2)}_P)\\&\le e_2+C_3\varepsilon m+\#\mathcal Z_w(\tilde\omega,\gamma N,N)\,m_t-\gamma_{j,\sigma^2}(G^{(2)}_P).
\end{align*}
By Lemmas~\ref{cm:lem:latcount} and~\ref{cm:lem:simplexvol} (with $c=\gamma N-1$, $s=b+1\le N$, $(b+1)/N\le\frac b4\varepsilon$), $\#\mathcal Z_w(\tilde\omega,\gamma N,N)\le\Pi_w\bigl(\operatorname{vol}G+\frac b4(2b)^b\varepsilon V\bigr)$, and by (Par2) $\gamma_{j,\sigma^2}(G^{(2)}_P)\ge(1-10b\varepsilon)r\operatorname{vol}G$. With $\Pi_wm_t\le(1+C_g\varepsilon)r\le\frac{33}{20}r$ and $\operatorname{vol}G\le V$,
\[
 \#\mathcal Z_w\,m_t-\gamma_{j,\sigma^2}(G^{(2)}_P)\le(C_g+10b)\varepsilon rV+\tfrac{33}{80}b(2b)^b\varepsilon rV\le\bigl(89b+\tfrac12b(2b)^b\bigr)\varepsilon m\le46\,b^2(2b)^b\varepsilon m .
\]
With $e_2=303b^2(2b)^b\varepsilon m$ and $C_3\le302b^2(2b)^b$ the bound follows.
\end{proof}

\begin{lemma}[T-atoms]\label{cm:lem:Tatom}
Let $\mathsf a=\mathrm T(v,S,\theta)$ with $S\ne\emptyset$, $\theta\ge0$. Then $\mathrm d(f(Z_{\mathsf a}),g(\Lambda_N(\mathsf a)))\le361\,b^2(2b)^b\varepsilon m$.
\end{lemma}

\begin{proof}
Let $y=Y_v$ and $\Lambda_c$ as in Lemma~\ref{cm:lem:wittcount}; then $\Lambda_N(\mathsf a)=\Lambda_{\theta N}$ by Definition~\ref{def:lengthp}, and $Z_{\mathsf a}=Z(\theta N)$ in the notation of Lemma~\ref{cm:lem:Tmove}. Put $c'=\theta N-3b\Delta$.

\emph{Inclusion.} By (Tr1), $\Lambda_{c'}$ is spanned by the $\pi_N(eX^a)$ with $\operatorname{wt}_S(a)\le c'$. By Lemmas~\ref{cm:lem:Tmove} and~\ref{cm:lem:incl}, $g(\Lambda_{c'})\subset f(Z_{\mathsf a})$, and $g(\Lambda_{c'})\subset g(\Lambda_{\theta N})$ by Lemma~\ref{cm:lem:wittcount}.

\emph{Estimate.} By (D1), $\mathrm d(x,x')=\lambda(x)+\lambda(x')-2\lambda(x\wedge x')$, so by Lemma~\ref{cm:lem:gprop}
\[
 \mathrm d\le\lambda(f(Z_{\mathsf a}))+m_t\dim\Lambda_{\theta N}-2m_t\dim\Lambda_{c'} .
\]
By Lemma~\ref{cm:lem:len}, $\lambda(Z_{\mathsf a})-\lambda(O)=\gamma_{j,\sigma^2}\bigl((S_M\cap H(1_S,0;b_SA-\theta N))\setminus S_O\bigr)$. If $\omega$ lies in this set, then $\omega\in\mathrm{Box}_P$, $\omega^{(2)}\ge0$, $\sum_\beta\omega^{(2)}_\beta<N$, and from $\sum_{l\in S}\omega^{(1)}_\beta\ge b_SA-\theta N$ and $\omega^{(1)}_\beta<A+\Delta-\omega^{(2)}_\beta$ we get $\sum_{l\in S}\omega^{(2)}_\beta<\theta N+b\Delta$. Hence, by Lemma~\ref{cm:lem:restr} and (Par2),
\[
 \lambda(f(Z_{\mathsf a}))\le e_2+(1+10b\varepsilon)r\operatorname{vol}B(1_S,\theta N+b\Delta,N).
\]
By Lemmas~\ref{cm:lem:wittcount} and~\ref{cm:lem:latcount},
\[
 \Pi_w\operatorname{vol}B(1_S,c',N)\le\dim\Lambda_{c'},\qquad \dim\Lambda_{\theta N}\le\Pi_w\operatorname{vol}B(1_S,\theta N+b,N+b).
\]
By Lemma~\ref{cm:lem:simplexvol} with $s=4b\Delta\le N$, both $\operatorname{vol}B(1_S,\theta N+b\Delta,N)$ and $\operatorname{vol}B(1_S,\theta N+b,N+b)$ are at most $V_{c'}+4b(2b)^b\varepsilon V$, $V_{c'}=\operatorname{vol}B(1_S,c',N)$. With $x=\Pi_wm_t/r\in[1-C_g\varepsilon,\frac{33}{20}]$,
\[
 \mathrm d\le e_2+rV_{c'}\bigl(1+10b\varepsilon-x\bigr)+4b(2b)^b\varepsilon rV(1+10b\varepsilon+x)\le e_2+(10b+C_g)\varepsilon rV+11b(2b)^b\varepsilon rV,
\]
and $(10b+C_g)\varepsilon rV+11b(2b)^b\varepsilon rV\le(89b+13b(2b)^b)\varepsilon m\le58b^2(2b)^b\varepsilon m$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cm:inp:model}]
Let $D'$ be large, $(\mathcal N,\tilde{\ },T)$ the graded lift of Corollary~\ref{cm:cor:glift}, $\varrho,\mu$ as in Proposition~\ref{cm:prop:poly}, $t$ a good box (Lemma~\ref{cm:lem:goodbox}), and $L',\lambda',f,g,v$ as above. $L'=\operatorname{Sub}(\mathcal N^{\mathcal A})$ is a lattice and $\lambda'$ is monotone and modular by (D1). (Res1) is Lemma~\ref{cm:lem:restr}, as $303b^2(2b)^b\le\frac{C_b}6$; (Res2) and (Res3) are Lemma~\ref{cm:lem:gprop}; (Res4) is Lemmas~\ref{cm:lem:Catom} and~\ref{cm:lem:Tatom}, as $651\le\frac{10^4}6$.
\end{proof}

\subsection{Numerical inequalities}\label{cm:sss:numerics}
We fix the numbers of Lemma~\ref{ec:inp:comparecore} and prove \eqref{ec:eq:corenum}. Let $b,n,\kappa\ge1$ be integers, $C_b$ as in \eqref{cm:eq:Cb}, and
\begin{equation}\label{cm:eq:epsstar}
 \varepsilon_*=\min\Bigl(\frac1{100(b+1)},\ \frac1{\kappa(C_b\kappa+1)}\Bigr).
\end{equation}
Let $A_*,\nu,c_g,c_*,\rho_g,\sigma_1$ be the numbers of Lemma~\ref{cm:lem:params} for $\varepsilon=\varepsilon_*$, and
\[
 \sigma_2=\max\Bigl(2,\ \rho_g+\frac{\varepsilon_*^2}{A_*}+2\Bigr),\qquad \sigma_*=\max(\sigma_1,\sigma_2).
\]
These are the numbers described after \eqref{ec:eq:Abnk}.

\begin{lemma}\label{cm:lem:numerics}
$0<\varepsilon_*\le1$, $100(b+1)\varepsilon_*\le1$, $C_b\kappa\varepsilon_*\le\frac1\kappa$, and with $\mathbf A=A_{b,n}[\kappa]$ of \eqref{ec:eq:Abnk},
\[
 1\le A_*\le\mathbf A,\qquad 1\le\mathbf A\frac{\varepsilon_*}{A_*},\qquad 1\le\mathbf A\frac{c_*}2,\qquad \sigma_*\le\mathbf A .
\]
\end{lemma}

\begin{proof}
The first three assertions are immediate from \eqref{cm:eq:epsstar}: $C_b\kappa\varepsilon_*\le\frac{C_b\kappa}{\kappa(C_b\kappa+1)}\le\frac1\kappa$. Let $E,A',H,Y$ be as in \eqref{ec:eq:Abnk}, written with $C_b$:
\[
 E=100(b+1)\kappa(C_b\kappa+1),\quad A'=4n(5+(b+2)E+2b),\quad H=\bigl(3^{25+b}E^{b+2}\bigr)^{8n^2},\quad Y=7nHbE^3A'^2 .
\]
Write $\varepsilon=\varepsilon_*$. Since $1/\varepsilon=\max(1,100(b+1),\kappa(C_b\kappa+1))\le E$,
\begin{equation}\label{cm:eq:Eeps}
 E\varepsilon\ge1,\qquad E\ge1 .
\end{equation}
\emph{Step 1: $A_*$.} Put $X=(b+2)\log\frac1\varepsilon+b\log3$. By $\log x\le x-1$, $\log\frac1\varepsilon\le E$ and $\log3\le2$, so $X\le(b+2)E+2b$. Since $\sqrt X\le1+X$, $\max(5,\sqrt X)\le5+X$, and
\[
 20\le A_*\le A' .
\]
Since $\max(5,\sqrt X)^2\le25+X$ and $e<3$,
\[
 e^{A_*^2/2}=e^{8n^2\max(5,\sqrt X)^2}\le\bigl(e^{25}\varepsilon^{-(b+2)}3^b\bigr)^{8n^2}\le H,\qquad\text{so}\qquad He^{-A_*^2/2}\ge1 .
\]
\emph{Step 2: $c_*$.} Put $Z=e^{-A_*^2/2}$. By the definitions,
\[
 Y\cdot\frac Z{2\pi n}\cdot\frac{\varepsilon^2}{A_*}\cdot\frac\varepsilon{bA_*}=\frac7{2\pi}\,(HZ)\,(E\varepsilon)^3\Bigl(\frac{A'}{A_*}\Bigr)^2\ge1,
\]
by $7\ge2\pi$, Step 1 and \eqref{cm:eq:Eeps}. Raising to the power $b$: $Y^bc_*\ge1$.

\emph{Step 3: $\rho_g$.} By the definitions, $\varepsilon^2c_g(\varepsilon\nu)^b=\varepsilon^2\bigl(\frac Z{2\pi n}\bigr)^b\bigl(\frac{\varepsilon^2}{A_*}\bigr)^{2b}$, and
\[
 Y^2\frac Z{2\pi n}\Bigl(\frac{\varepsilon^2}{A_*}\Bigr)^2=\frac7{2\pi}(HZ)(E\varepsilon)^4\Bigl(\frac{A'}{A_*}\Bigr)^2\cdot7nHb^2E^2A'^2\ge1 .
\]
Hence $E^2Y^{2b}\varepsilon^2c_g(\varepsilon\nu)^b\ge(E\varepsilon)^2\ge1$, i.e. $\frac{bn}{\varepsilon^2c_g(\varepsilon\nu)^b}\le bnE^2Y^{2b}$. As $\nu\le1$ and $\sqrt x\le1+x$,
\[
 \rho_g\le\max\bigl(5,\ 1+bnE^2Y^{2b}\bigr)\le6+bnE^2Y^{2b}.
\]
\emph{Step 4: comparison with $\mathbf A$.} By \eqref{ec:eq:Abnk}, $\mathbf A=100\mathsf M+100$ with $\mathsf M=bnE^3A'Y^{2b}$. All of $b,n,E,A',H,Y$ are $\ge1$, so
\[
 A'\le\mathsf M,\qquad A'E^3\le\mathsf M,\qquad Y^b\le\mathsf M,\qquad bnE^2Y^{2b}\le\mathsf M .
\]
Therefore: $1\le A_*\le A'\le\mathbf A$; $\mathbf A\frac\varepsilon{A_*}\ge A'E\frac\varepsilon{A_*}\ge E\varepsilon\ge1$; $\mathbf A\frac{c_*}2\ge50\mathsf M c_*\ge Y^bc_*\ge1$; $\sigma_1=\max(3,8A_*/\varepsilon^3)\le\max(3,8A'E^3)\le\mathbf A$ by \eqref{cm:eq:Eeps}; and
\[
 \sigma_2\le\max(2,\rho_g+1+2)\le9+bnE^2Y^{2b}\le\mathbf A,
\]
as $\varepsilon^2/A_*\le1$.
\end{proof}

\subsection{Proof of Lemma~\ref{ec:inp:comparecore}}\label{cm:sss:proof}
We assemble Lemmas~\ref{cm:lem:params}, \ref{cm:lem:countcmp}, \ref{cm:lem:l0}, \ref{cm:lem:numerics}, Proposition~\ref{cm:inp:model} and Corollary~\ref{cm:cor:datum}.

\begin{proof}[Proof of Lemma~\ref{ec:inp:comparecore}]
Let $\mathcal T$, $b$, $\kappa$ be given, and let $\varepsilon_*,A_*,c_*,\sigma_*$ be as in \S\ref{cm:sss:numerics}; put $\mathfrak s_*=(A_*,\varepsilon_*/A_*,\varepsilon_*)$, so
\[
 A_{\mathfrak s_*}=A_*,\qquad N_{\mathfrak s_*}=\nu,\qquad \epsilon_{\mathfrak s_*}=\varepsilon_*.
\]
By Lemma~\ref{cm:lem:numerics}, \eqref{ec:eq:corenum} holds. Let $p$, $\mathcal R=\mathcal R^E$, $\sigma$ and $Y$ be as in Lemma~\ref{ec:inp:comparecore}, so $\sigma\ge\sigma_*$ and $\sigma^3\le p$.

\emph{Step 1: parameters.} Since $\sigma\ge\sigma_1$ and $100(b+1)\varepsilon_*\le1$, Lemma~\ref{cm:lem:params} gives $P$ valid at $(j,\sigma^2)$ with $A=A_*\sigma$, $N=\nu\sigma=N_{\mathfrak s_*}\sigma$, $R=\rho_g\sigma$, $\varepsilon=\varepsilon_*$ and $c_*\le rV$, $V=\operatorname{vol}B_N$.

\emph{Step 2: the prime.} Put $a=\rho_g+\varepsilon_*^2/A_*\ge0$; then $R+\Delta=\rho_g\sigma+\varepsilon_*\nu\sigma=a\sigma$. Since $\sigma\ge\sigma_2$, $2\le\sigma$ and $a\le\sigma-2$, so
\[
 R+\Delta+3\le\sigma^2-2\sigma+3\le\sigma^2\le\sigma^3\le p,
\]
and $p\ge\sigma^3\ge8$, so $p\ne2$.

\emph{Step 3: $l_0$.} The standing data of \S\ref{cm:sss:model} hold for $\mathfrak s_*$, $\sigma$, $P$, $p$, $\mathcal R^E$. By Lemma~\ref{cm:lem:l0} and Step 1,
\[
 l_0=m\ge\tfrac9{10}rV\ge\tfrac9{10}c_*\ge\tfrac{c_*}2 .
\]
\emph{Step 4: comparison.} Let $L',\lambda',f,g,v$ be given by Proposition~\ref{cm:inp:model} for $Y$, and $e=\frac{C_b}6\varepsilon_*m$. Let $\mathsf x,\mathsf x'$ be test expressions whose atoms are of bounded type at level $\kappa$, with $|\mathsf x|+|\mathsf x'|\le\kappa$; their atoms are among those of (Res4).

By \eqref{ec:eq:lift}, the realization of the lift of $\mathsf x$ at $Y^{\operatorname{Fr}}$ is $\mathsf x(Z)$, so $\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})=\operatorname{rel}(\mathsf x(Z),\mathsf x'(Z))$, and $\ell^Y_N(\mathsf x,\mathsf x')=\ell(\mathsf x(\Lambda),\mathsf x'(\Lambda))$ with $N=N_{\mathfrak s_*}\sigma$. By Corollary~\ref{cm:cor:datum} and Lemma~\ref{cm:lem:countcmp},
\[
 \bigl|\operatorname{rel}_{\mathcal R}(\mathsf x,\mathsf x';Y^{\operatorname{Fr}})-l_0\,\ell^Y_N(\mathsf x,\mathsf x')\bigr|\le6(|\mathsf x|+|\mathsf x'|)\frac{C_b}6\varepsilon_*l_0\le C_b\kappa\varepsilon_*\,l_0\le\frac{l_0}\kappa,
\]
by Lemma~\ref{cm:lem:numerics}. This is \eqref{ec:eq:corecmp}.
\end{proof}

\clearpage
\paperpart{Gaussian data and their realizations}\label{part:orbit}
\medskip\noindent The realization identities require the joint behavior of several points. We use the orbit family to describe the module points, their Frobenius action and the independence of the partition points.

\section{The orbit family of a Gaussian model}\label{ob:ss:orbit}
\sectionopening{We prove that every Gaussian model of level $m$ with complete coordinate torus data (Definition~\ref{gm:def:model}) has an orbit family (Definition~\ref{gm:def:orbit}), unique on the vectors $w$ with $w_0\in p^{m+1}\W$, and hence a line family (Theorem~\ref{gm:thm:line}) which depends only on the model (Theorem~\ref{ob:thm:orbit}). The two key inputs are the Cauchy property of the word points of \S\ref{gm:sss:lines} at rate $p^{-D}$ (Proposition~\ref{ob:prop:cauchy}) and the closeness of word points of words with congruent values (Lemma~\ref{ob:lem:valcong}). In \S\ref{ob:sss:core} we construct dense cores of filtered spaces with partition points and the weight function of the comparison theorem parameters, as required in the hypothesis (DS) of Definition~\ref{mp:def:DS}.}

\subsection{Limits, transport and periodic conjugation}\label{ob:sss:tools}
Using the notation of \S\ref{gm:sss:fcalc}, we prove four auxiliary statements: limits of sequences which are Cauchy at rate $p^{-D}$, the transport of word points by $\Gamma^\circ_m$, the conjugation of digit operators at depths $D$ and $D+e$, and the congruence of word points of words with congruent values.

Throughout, $p$ is an odd prime, $m\ge0$, and $X$ is a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$ with complete coordinate torus data and coordinate cell system $C$; $T_f=T^C_f$, $h_k$, $\tau^k_{D,t}=T_{t^{\lfloor p^Dh_k\rfloor}}$ and $V^k_c$ are as in \S\ref{gm:sss:fcalc}, and vector $\iota$-words, contents, $\omega_D(x)_\theta$, $\Delta_D(x)_\theta$, $\chi\otimes w$ and $\approx$ are as in \S\S\ref{gm:sss:fcalc}, \ref{gm:sss:words}. By Theorems~\ref{gm:thm:J12} and~\ref{gm:thm:J3}, $\Omega$ has the interpolation properties, so by Theorem~\ref{gm:thm:wordprops}
\begin{equation}\label{ob:eq:props}
 X\ \text{has (P), (Fx), (R) and the word congruence property;}
\end{equation}
in particular Lemmas~\ref{gm:lem:nf} and~\ref{gm:lem:tortrans} apply to $X$. For $x,y$ points and $b\ge0$ write $x\preceq_by$ if $x_{\ge a}\subseteq y_{\ge a-b}$ for all $a\in\R$; so $x,y$ are $b$-close if and only if $x\preceq_by$ and $y\preceq_bx$. An automorphism $U$ of $\Omega$ preserving normalized length maps $b$-close points to $b$-close points, as $(U\cdot y)_{\ge a}=U(y_{\ge a})$; $b$-closeness and $b'$-closeness give $(b+b')$-closeness.

\emph{Diagonal words.} For $t\in K$ put $t^\natural=(t^{(\theta)})_{\theta\in\N}\in K^{\N}$, $t^{(\theta)}=F^{-\theta}(t)$; then $(st)^\natural=s^\natural t^\natural$, and $t^\natural$ has no zero if $t\ne0$. For a word $\mathfrak w=((u_1,t_1),\dots,(u_k,t_k))$ (\S\ref{gm:sss:lines}) let $\mathfrak w^\natural=((u_1,t_1^\natural),\dots,(u_k,t_k^\natural))$, a vector $\N$-word. By the definitions of $\Delta_D$ and $\omega_D$,
\begin{equation}\label{ob:eq:diag}
 \omega_D(\mathfrak w^\natural)_\theta=\omega_D(\mathfrak w^{(\theta)}),\qquad\text{in particular}\qquad \omega_D(\mathfrak w^\natural)_D=\omega_D(\mathfrak w^{(D)})\qquad(D,\theta\in\N).
\end{equation}
Hence, for families indexed by $D\in\N$ and $\theta\in\iota=\N$: if $(y_{D,\theta})\approx(y'_{D,\theta})$, there are $c,D_0$ with $y_{D,D}$, $y'_{D,D}$ $cp^{-D}$-close for $D\ge D_0$; if $(y_{D,\theta})$ is fixed along $k$, there are $c,D_0$ with $y_{D,D}$ $(c,D)$-fixed along $k$ for $D\ge D_0$.

\begin{lemma}[Limits at rate $p^{-D}$]\label{ob:lem:limit}
Let $\mathcal M$ be a filtered space over $K$, $(y_D)_{D\in\N}$ points of $\mathcal M$, $c\ge0$ and $D_0\in\N$ such that $y_D,y_{D'}$ are $cp^{-D}$-close for all $D'\ge D\ge D_0$. Then there is exactly one point $y$ such that $(y_D)$ converges at rate $p^{-D}$ to $y$, and $y_D,y$ are $cp^{-D}$-close for all $D\ge D_0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:inner}(4), $\operatorname{dist}(y_D,y_{D'})\le cp^{-D}$ for $D'\ge D\ge D_0$; so $(y_D)$ is a Cauchy sequence and converges to a point $y$ by Lemma~\ref{rp:lem:densecomplete}(2). Fix $D\ge D_0$. For $D'\ge D$, $y_D$ and $y_{D'}$ are $cp^{-D}$-close; as $D'\to\infty$, $y_{D'}\to y$, and Lemma~\ref{gm:lem:close}(1) (with the constant sequence $y_D$) shows that $y_D,y$ are $cp^{-D}$-close.

Uniqueness: if $(y_D)$ converges at rate $p^{-D}$ to $y$ and to $y'$, with constants $c_1,c_2$, then $\operatorname{dist}(y,y')\le(c_1+c_2)p^{-D}$ for all large $D$ (Lemma~\ref{rp:lem:inner}(4)), so $y=y'$.
\end{proof}

\begin{lemma}[Transport of word points]\label{ob:lem:transport}
Let $g\in\Gamma^\circ_m$, $\iota$ a set and $\mathfrak w=((u_1,t_1),\dots,(u_q,t_q))$ a vector $\iota$-word, and put $g\mathfrak w=((gu_1,t_1),\dots,(gu_q,t_q))$. Then $g\mathfrak w$ is a vector $\iota$-word, $[g\mathfrak w](s)=g\bigl([\mathfrak w](s)\bigr)$ for $s\in K^\iota$, and
\[
 g\cdot\omega_D(\mathfrak w)_\theta=\omega_D(g\mathfrak w)_\theta\qquad(D\in\N,\ \theta\in\iota).
\]
\end{lemma}

\begin{proof}
As $ge_0=e_0$ and $gH_0(1)=H_0(1)$, for $v=v_0e_0+h$ with $h\in H_0(1)$,
\begin{equation}\label{ob:eq:zero}
 gv=v_0e_0+gh,\qquad gh\in H_0(1),\qquad (gv)_0=v_0 .
\end{equation}
So $(gu_r)_0=0$, and $[g\mathfrak w](s)=\sum_{r:\,t_r=s}gu_r=g[\mathfrak w](s)$. For $u\in V^\circ_m$ and $v\in V_m$, by \eqref{ob:eq:zero},
\[
 g\gamma_{0,u}(v)=gv+v_0\,gu=gv+(gv)_0\,gu=\gamma_{0,gu}(gv),\qquad\text{so}\qquad g\gamma_{0,u}=\gamma_{0,gu}g .
\]
Since $V^{e_0}_1=\langle e_0\rangle$, $V^{e_0}_0=H_0(1)$ and $V^{e_0}_c=0$ otherwise, $g(V^{e_0}_c)=V^{e_0}_c$ for all $c$, and by Lemma~\ref{gm:lem:grtori}(3) $g$ commutes with every $\tau^0_{D,t}$, hence with $(\tau^0_{D,t})^{-1}$, as maps of $\mathfrak L$. For $t\ne0$, as maps of $\mathfrak L$,
\[
 g\circ\delta_{0,u,D}(t)=(\tau^0_{D,t})^{-1}\circ g\gamma_{0,u}\circ\tau^0_{D,t}=(\tau^0_{D,t})^{-1}\circ\gamma_{0,gu}g\circ\tau^0_{D,t}=\delta_{0,gu,D}(t)\circ g,
\]
and for $t=0$ both sides are $g$. Applying this to the letters of $\mathfrak w$ in turn, $g\circ\Delta_D(\mathfrak w)_\theta=\Delta_D(g\mathfrak w)_\theta\circ g$. Apply both sides to the steps of $\zeta\langle e_0\rangle$ and use $g\cdot\zeta\langle e_0\rangle=\zeta\langle ge_0\rangle=\zeta\langle e_0\rangle$ (G4).
\end{proof}

\begin{lemma}[Periodic conjugation]\label{ob:lem:conj}
Let $D,e\in\N$, $u\in V^\circ_m$ and $t\in K$. There is a simple $p^{-D}$-periodic $\psi:\R\to K$ without zero such that $U=T_{\psi\circ h_{e_0}}$ satisfies
\begin{equation}\label{ob:eq:conj}
 \delta_{0,u,D+e}\bigl(t^{(D+e)}\bigr)=U^{-1}\circ\delta_{0,u,D}\bigl(t^{(D)}\bigr)\circ U .
\end{equation}
If $\psi:\R\to K$ is simple, $p^{-D}$-periodic and without zero, $U=T_{\psi\circ h_{e_0}}$, and $y$ is $(c,D)$-fixed along $e_0$, then $U\cdot y$ and $y$, and $U^{-1}\cdot y$ and $y$, are $cp^{-D}$-close.
\end{lemma}

\begin{proof}
If $t=0$, take $\psi=1$: both sides of \eqref{ob:eq:conj} are $1$. Let $t\ne0$ and $s=t^{(D+e)}\ne0$; then $s^{p^e}=F^e(F^{-D-e}(t))=t^{(D)}$. Put
\[
 \psi(a)=s^{\lfloor p^{D+e}a\rfloor-p^e\lfloor p^Da\rfloor}\qquad(a\in\R).
\]
As $s\in\overline\F_p^\times$ has finite order, $\psi$ is simple without zero, and $\psi(a+p^{-D})=\psi(a)$, since $\lfloor p^{D+e}(a+p^{-D})\rfloor=\lfloor p^{D+e}a\rfloor+p^e$ and $\lfloor p^D(a+p^{-D})\rfloor=\lfloor p^Da\rfloor+1$. With $h=h_{e_0}$ and $T_{ff'}=T_fT_{f'}$ (Lemma~\ref{gm:lem:fcalc}(2)),
\[
 \tau^0_{D+e,s}=T_{s^{\lfloor p^{D+e}h\rfloor}}=T_{(s^{p^e})^{\lfloor p^Dh\rfloor}}\,T_{\psi\circ h}=\tau^0_{D,t^{(D)}}\,U,
\]
hence
\[
 \delta_{0,u,D+e}(s)=(\tau^0_{D+e,s})^{-1}\gamma_{0,u}\,\tau^0_{D+e,s}=U^{-1}\bigl(\tau^0_{D,t^{(D)}}\bigr)^{-1}\gamma_{0,u}\,\tau^0_{D,t^{(D)}}\,U=U^{-1}\,\delta_{0,u,D}(t^{(D)})\,U .
\]
For the second assertion, $U^{-1}=T_{(1/\psi)\circ h}$ (Lemma~\ref{gm:lem:fcalc}(2)) with $1/\psi$ simple, $p^{-D}$-periodic and without zero. Let $V\in\{U,U^{-1}\}$ and $b=cp^{-D}$. By $(c,D)$-fixation, $V(y_{\ge a})\subseteq y_{\ge a-b}$ and $V^{-1}(y_{\ge a})\subseteq y_{\ge a-b}$ for all $a$. Hence
\[
 (V\cdot y)_{\ge a}=V(y_{\ge a})\subseteq y_{\ge a-b},\qquad y_{\ge a}=V\bigl(V^{-1}(y_{\ge a})\bigr)\subseteq V(y_{\ge a-b})=(V\cdot y)_{\ge a-b} .\qedhere
\]
\end{proof}

\begin{lemma}[Congruent values]\label{ob:lem:valcong}
\begin{enumerate}
\item Let $\iota$ be a set, $A=K^\iota$, $a\ne0$, $\chi\in I_A^{m+1}$ and $x\in\mathcal V_\iota$. Then $\omega(x+\chi\otimes e_a)\approx\omega(x)$.
\item Let $\mathfrak w,\mathfrak w'$ be words with $\operatorname{val}(\mathfrak w)\equiv\operatorname{val}(\mathfrak w')$. Then $\omega(\mathfrak w^\natural)\approx\omega(\mathfrak w'^\natural)$ on $\iota=\N$; in particular there are $c,D_0$ such that $\omega_D(\mathfrak w^{(D)})$ and $\omega_D(\mathfrak w'^{(D)})$ are $cp^{-D}$-close for all $D\ge D_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \emph{Step 1: $a=1$, $x=0$.} Write $\chi=\sum_{r\le q}k_r\mathsf e_{t_r}$ with $k_r\in\Z$, $t_r\in A$, and let $\mathfrak w_\chi=((k_1,t_1),\dots,(k_q,t_q))$, an $\iota$-word of \S\ref{gm:sss:witt} with $\chi(\mathfrak w_\chi)=\chi$. The empty $\iota$-word $\varnothing$ has $\chi(\varnothing)=0$ and $\omega_D(\varnothing)_\theta=\zeta\langle e_0\rangle$.

As $\chi(\mathfrak w_\chi)-\chi(\varnothing)=\chi\in I_A^{m+1}$, the word congruence property \eqref{ob:eq:props} gives $\omega(\mathfrak w_\chi)\approx(\zeta\langle e_0\rangle)$. As a vector $\iota$-word, $\mathfrak w_\chi$ has content $\chi\otimes e_1$ (\S\ref{gm:sss:words}); by Lemma~\ref{gm:lem:nf}(1),
\[
 \omega(\chi\otimes e_1)=\omega\bigl(\mathfrak n(\chi\otimes e_1)\bigr)\approx\omega(\mathfrak w_\chi)\approx(\zeta\langle e_0\rangle).
\]
\emph{Step 2: $x=0$.} Let $a\ne0,1$ and $g\in\Gamma_m$ with $ge_1=e_a$, $ge_a=e_1$, $ge_l=e_l$ ($l\ne1,a$); then $g\in\Gamma^\circ_m$. By Lemma~\ref{ob:lem:transport}, $[g\,\mathfrak n(\chi\otimes e_1)](s)=g(\bar\chi_se_1)=\bar\chi_se_a$, i.e.\ $[g\,\mathfrak n(\chi\otimes e_1)]=\chi\otimes e_a$, and with Lemma~\ref{gm:lem:nf}(1), Step~1 and (G4),
\[
 \omega(\chi\otimes e_a)\approx\omega\bigl(g\,\mathfrak n(\chi\otimes e_1)\bigr)=\bigl(g\cdot\omega_D(\chi\otimes e_1)_\theta\bigr)\approx\bigl(g\cdot\zeta\langle e_0\rangle\bigr)=(\zeta\langle e_0\rangle).
\]
\emph{Step 3.} By Lemma~\ref{gm:lem:nf}(2) for $\mathfrak w=\mathfrak n(x)$, Step~2, and the definition $\omega_D(x)_\theta=\Delta_D(x)_\theta\cdot\zeta\langle e_0\rangle$,
\[
 \omega(x+\chi\otimes e_a)\approx\bigl(\Delta_D(x)_\theta\cdot\omega_D(\chi\otimes e_a)_\theta\bigr)\approx\bigl(\Delta_D(x)_\theta\cdot\zeta\langle e_0\rangle\bigr)=\omega(x).
\]

(2) Let $\mathfrak w=((u_r,t_r))_{r\le k}$, $\mathfrak w'=((u'_r,t'_r))_{r\le k'}$, $A=K^{\N}$, and let $S\subset\N\smallsetminus\{0\}$ be the finite set of $a$ with $(u_r)_a\ne0$ or $(u'_r)_a\ne0$ for some $r$. For $a\in\N$ put
\[
 \chi_a(\mathfrak w)=\sum_{r\le k}(\tilde u_r)_a\,\mathsf e_{t_r^\natural}\in\Z[A],
\]
with $(\tilde u_r)_a\in\{0,\dots,p^{m+1}-1\}$ as in \S\ref{gm:sss:modules}, and likewise $\chi_a(\mathfrak w')$. Since $(\chi_a(\mathfrak w)\otimes e_a)(s)=\sum_{r:\,t_r^\natural=s}(u_r)_ae_a$ and $(u_r)_0=0$,
\begin{equation}\label{ob:eq:content}
 [\mathfrak w^\natural]=\sum_{a\in S}\chi_a(\mathfrak w)\otimes e_a,\qquad [\mathfrak w'^\natural]=\sum_{a\in S}\chi_a(\mathfrak w')\otimes e_a .
\end{equation}
$A$ is a perfect $\F_p$-algebra and $\W(A)=\W^{\N}$ with componentwise operations and Teichm\"uller map; as $\mathrm F$ is a ring automorphism of $\W$ fixing $\Z$ with $\mathrm F[t]=[t^p]$, $[t^{(d)}]=\mathrm F^{-d}[t]$, and for $d\in\N$ (the index of the factor of $\W(A)=\W^{\N}$)
\[
 \theta_A\bigl(\chi_a(\mathfrak w)\bigr)_d=\sum_{r\le k}(\tilde u_r)_a\,\mathrm F^{-d}[t_r]=\mathrm F^{-d}\bigl(\operatorname{val}(\mathfrak w)_a\bigr),
\]
where $\theta_A:\Z[A]\to\W(A)$ is the homomorphism of \S\ref{gm:sss:witt}. Hence, for $a\in S$ and $\delta_a=\chi_a(\mathfrak w)-\chi_a(\mathfrak w')$,
\[
 \theta_A(\delta_a)_d=\mathrm F^{-d}\bigl(\operatorname{val}(\mathfrak w)_a-\operatorname{val}(\mathfrak w')_a\bigr)\in\mathrm F^{-d}(p^{m+1}\W)=p^{m+1}\W\quad(d\in\N)\ \Longrightarrow\ \theta_A(\delta_a)\in p^{m+1}\W(A),
\]
and $\delta_a\in I_A^{m+1}$ by Lemma~\ref{gm:lem:witt}(1) with $n=m+1$. Let $S=\{a_1,\dots,a_q\}$ and $x_i=[\mathfrak w'^\natural]+\sum_{i'\le i}\delta_{a_{i'}}\otimes e_{a_{i'}}$; as $\chi\mapsto\chi\otimes e_a$ is additive, $x_0=[\mathfrak w'^\natural]$ and $x_q=[\mathfrak w^\natural]$ by \eqref{ob:eq:content}.

By (1), $\omega(x_i)\approx\omega(x_{i-1})$ ($1\le i\le q$), and by Lemma~\ref{gm:lem:nf}(1), $\omega(\mathfrak w^\natural)\approx\omega(x_q)$ and $\omega(\mathfrak w'^\natural)\approx\omega(x_0)$. So $\omega(\mathfrak w^\natural)\approx\omega(\mathfrak w'^\natural)$, and \eqref{ob:eq:diag} gives the last assertion.
\end{proof}

\subsection{Cauchy sequences of word points and the orbit family}\label{ob:sss:orbit}
We prove that the word points $\omega_D(\mathfrak w^{(D)})$ converge at rate $p^{-D}$ (Proposition~\ref{ob:prop:cauchy}), define the orbit family as the family of the limits, and derive (O1)--(O3) and the line family (Theorem~\ref{ob:thm:orbit}). The notation is that of \S\ref{ob:sss:tools}.

\begin{proposition}[Cauchy property of word points]\label{ob:prop:cauchy}
For every word $\mathfrak w$ there are $c\ge0$ and $D_0\in\N$ such that $\omega_D(\mathfrak w^{(D)})$ and $\omega_{D'}(\mathfrak w^{(D')})$ are $cp^{-D}$-close for all $D'\ge D\ge D_0$. Hence there is exactly one point $y(\mathfrak w)$ such that $\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to $y(\mathfrak w)$, and $\omega_D(\mathfrak w^{(D)})$, $y(\mathfrak w)$ are $cp^{-D}$-close for $D\ge D_0$.
\end{proposition}

\begin{proof}
\emph{Fixation.} By (Fx) in \eqref{ob:eq:props} for the vector $\N$-word $\mathfrak w^\natural$ and by \eqref{ob:eq:diag}, for every word $\mathfrak w$ there are $c_{\mathfrak w}\ge0$ and $D_{\mathfrak w}\in\N$ such that
\begin{equation}\label{ob:eq:fixdiag}
 \omega_D(\mathfrak w^{(D)})\ \text{is $(c_{\mathfrak w},D)$-fixed along $e_0$}\qquad(D\ge D_{\mathfrak w}).
\end{equation}
\emph{Induction on the length $k$ of $\mathfrak w$.} For $k=0$, $\omega_D(\mathfrak w^{(D)})=\zeta\langle e_0\rangle$ for all $D$; take $c=0$. Let $k\ge1$ and $\mathfrak w=(u,t)\mathfrak w'$, where $(u,t)$ is the first letter and $\mathfrak w'$ has length $k-1$. Put
\[
 y_D=\omega_D(\mathfrak w'^{(D)}),\qquad \delta_D=\delta_{0,u,D}(t^{(D)}),\qquad x_D=\omega_D(\mathfrak w^{(D)})=\delta_D\cdot y_D .
\]
By the induction hypothesis there are $C,D_1$ with $y_D,y_{D'}$ $Cp^{-D}$-close for $D'\ge D\ge D_1$. By \eqref{ob:eq:fixdiag}, $y_D$ is $(c_1,D)$-fixed and $x_D$ is $(c_2,D)$-fixed along $e_0$ for $D\ge D_2$, with $c_1=c_{\mathfrak w'}$, $c_2=c_{\mathfrak w}$ and $D_2=\max(D_{\mathfrak w'},D_{\mathfrak w})$. Let $D_0=\max(D_1,D_2)$, $D'=D+e\ge D\ge D_0$, and $U=T_{\psi\circ h_{e_0}}$ as in Lemma~\ref{ob:lem:conj} for $D,e,u,t$; so $\delta_{D+e}=U^{-1}\delta_DU$ and
\[
 x_{D+e}=U^{-1}\cdot z,\qquad z=\delta_D\cdot\bigl(U\cdot y_{D+e}\bigr).
\]
(a) By Lemma~\ref{gm:lem:fix}(5) (last assertion), $y_{D+e}$ is $(c_1+2C,D)$-fixed along $e_0$; by Lemma~\ref{ob:lem:conj}, $U\cdot y_{D+e}$ and $y_{D+e}$ are $(c_1+2C)p^{-D}$-close, hence $U\cdot y_{D+e}$ and $y_D$ are $(c_1+3C)p^{-D}$-close.

(b) Applying the automorphism $\delta_D$, $z$ and $x_D$ are $(c_1+3C)p^{-D}$-close.

(c) By Lemma~\ref{gm:lem:fix}(5) and (b), $z$ is $(c_2+2c_1+6C,D)$-fixed along $e_0$; by Lemma~\ref{ob:lem:conj}, $x_{D+e}=U^{-1}\cdot z$ and $z$ are $(c_2+2c_1+6C)p^{-D}$-close.

By (b) and (c), $x_D$ and $x_{D+e}$ are $\bigl(c_2+3(c_1+3C)\bigr)p^{-D}$-close for all $D\ge D_0$ and $e\ge0$. This completes the induction. The second assertion is Lemma~\ref{ob:lem:limit}.
\end{proof}

Let $\W^{(\N)}_m=\{w\in\W^{(\N)}:\ w_0\in p^{m+1}\W\}$. Since $(\tilde u)_0=0$ for $u\in V^\circ_m$, every word $\mathfrak w$ has $\operatorname{val}(\mathfrak w)_0=0$; so $w\equiv\operatorname{val}(\mathfrak w)$ implies $w\in\W^{(\N)}_m$. Conversely, for $w\in\W^{(\N)}_m$, Lemma~\ref{gm:lem:words}(1) applied to $w-w_0e_0$ gives a word $\mathfrak w$ with $\operatorname{val}(\mathfrak w)\equiv w-w_0e_0\equiv w$.

\begin{theorem}[Orbit family]\label{ob:thm:orbit}
Let $p$ be an odd prime, $m\ge0$ and $X$ a Gaussian model of level $m$ on $\Omega$ with complete coordinate torus data.
\begin{enumerate}
\item For every word $\mathfrak w$ there are $c,D_0$ such that $\omega_D(\mathfrak w^{(D)})$ and $\omega_{D'}(\mathfrak w^{(D')})$ are $cp^{-D}$-close for all $D'\ge D\ge D_0$, and $\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to a point $y(\mathfrak w)$.
\item If $\mathfrak w,\mathfrak w'$ are words with $\operatorname{val}(\mathfrak w)\equiv\operatorname{val}(\mathfrak w')$, then $y(\mathfrak w)=y(\mathfrak w')$. The map $\mathrm{pt}:\W^{(\N)}\to\mathcal P(\Omega)$, $\mathrm{pt}(w)=y(\mathfrak w)$ for $w\in\W^{(\N)}_m$ and any word $\mathfrak w$ with $\operatorname{val}(\mathfrak w)\equiv w$, and $\mathrm{pt}(w)=0$ for $w\notin\W^{(\N)}_m$, is an orbit family of $X$.

Every orbit family $\mathrm{pt}'$ of $X$ satisfies $\mathrm{pt}'(w)=\mathrm{pt}(w)$ for $w\in\W^{(\N)}_m$.
\item Let $\Lambda$ be the map of Theorem~\ref{gm:thm:line} for $\mathrm{pt}$. Then $(\mathrm{pt},\Lambda)$ is a line family of $X$, and every line family $(\mathrm{pt}',\Lambda')$ of $X$ satisfies $\mathrm{pt}'=\mathrm{pt}$ on $\W^{(\N)}_m$ and $\Lambda'(v,j)=\Lambda(v,j)$ for all primitive $v\in\W^{(\N)}$ with $v_0=0$ and $j\le m+1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is Proposition~\ref{ob:prop:cauchy}.

(2) \emph{Well-definedness.} Let $\operatorname{val}(\mathfrak w)\equiv\operatorname{val}(\mathfrak w')$. By (1) and Lemma~\ref{ob:lem:valcong}(2) there are $c_1,c_2,c_3$ such that, for all large $D$, $y(\mathfrak w)$ and $\omega_D(\mathfrak w^{(D)})$ are $c_1p^{-D}$-close, $\omega_D(\mathfrak w^{(D)})$ and $\omega_D(\mathfrak w'^{(D)})$ are $c_2p^{-D}$-close, and $\omega_D(\mathfrak w'^{(D)})$ and $y(\mathfrak w')$ are $c_3p^{-D}$-close.

So $\operatorname{dist}(y(\mathfrak w),y(\mathfrak w'))\le(c_1+c_2+c_3)p^{-D}$ for all large $D$ (Lemma~\ref{rp:lem:inner}(4)), and $y(\mathfrak w)=y(\mathfrak w')$. With the remark before the theorem, $\mathrm{pt}$ is well defined.

(O1) Let $\mathfrak w$ be a word and $w\equiv\operatorname{val}(\mathfrak w)$. Then $w\in\W^{(\N)}_m$, $\mathrm{pt}(w)=y(\mathfrak w)$, and $\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to $\mathrm{pt}(w)$ by (1).

(O2) Let $g\in\Gamma^\circ_m$, $w_0=0$, and $\mathfrak w=((u_r,t_r))_r$ a word with $\operatorname{val}(\mathfrak w)\equiv w$. By Lemma~\ref{ob:lem:transport} (for a one-point index set), $g\mathfrak w=((gu_r,t_r))_r$ is a word, $(g\mathfrak w)^{(D)}=g(\mathfrak w^{(D)})$ and
\[
 \omega_D\bigl((g\mathfrak w)^{(D)}\bigr)=g\cdot\omega_D(\mathfrak w^{(D)}).
\]
The map $g\star$ is $\W$-linear, and $(g\star\tilde u)_{l'}=\sum_l\tilde u_l(\widetilde{g_l})_{l'}\in\Z$ is congruent modulo $p^{m+1}$ to $\sum_lu_l(g_l)_{l'}=(gu)_{l'}$; so $g\star\tilde u\equiv\widetilde{gu}$ for $u\in V_m$, $g\star$ preserves $\equiv$, and
\[
 \operatorname{val}(g\mathfrak w)=\sum_r[t_r]\,\widetilde{gu_r}\equiv\sum_r[t_r]\,g\star\tilde u_r=g\star\operatorname{val}(\mathfrak w)\equiv g\star w .
\]
By (O1) for $g\mathfrak w$, $g\cdot\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to $\mathrm{pt}(g\star w)$; by (O1) for $\mathfrak w$ and since $g$ preserves closeness, it converges at rate $p^{-D}$ to $g\cdot\mathrm{pt}(w)$. By uniqueness of limits (Lemma~\ref{ob:lem:limit}), $g\cdot\mathrm{pt}(w)=\mathrm{pt}(g\star w)$.

(O3) Let $a\ne0$, $t\in K^\times$, $w_0=0$, $w'_a=[t]w_a$, $w'_l=w_l$ ($l\ne a$), and $\mathfrak w=((u_i,t_i))_{i\le k}$ a word with $\operatorname{val}(\mathfrak w)\equiv w$. Let $\mathfrak w^{a,t}$ be the word obtained by replacing each letter $(u_i,t_i)$ by the two letters $(u_i-(u_i)_ae_a,t_i)$, $((u_i)_ae_a,tt_i)$; it is a word, as $a\ne0$. Since $\widetilde{u-u_ae_a}=\tilde u-\tilde u_ae_a$ and $\widetilde{u_ae_a}=\tilde u_ae_a$,
\[
 \operatorname{val}(\mathfrak w^{a,t})=\sum_i\bigl([t_i]\,\tilde u_i+([t]-1)[t_i](\tilde u_i)_a\,e_a\bigr),\qquad\text{so}\qquad \operatorname{val}(\mathfrak w^{a,t})\equiv w' .
\]
Let $\iota=\N$, $\chi=\chi_a(\mathfrak w)$ as in the proof of Lemma~\ref{ob:lem:valcong}(2), $y=[\hat{\mathfrak w}^\natural]$ for $\hat{\mathfrak w}=((u_i-(u_i)_ae_a,t_i))_i$, and $r=t^\natural\in(K^\times)^{\N}$. Then $y(s)_a=0$ for all $s$, and
\[
 [\mathfrak w^\natural]=\chi\otimes e_a+y,\qquad \mathsf e_r\chi=\sum_i(\tilde u_i)_a\,\mathsf e_{(tt_i)^\natural},\qquad [(\mathfrak w^{a,t})^\natural]=(\mathsf e_r\chi)\otimes e_a+y .
\]
By Lemma~\ref{gm:lem:nf}(1), applying the automorphisms $\tau^a_{D,t^{(\theta)}}$, Lemma~\ref{gm:lem:tortrans} and Lemma~\ref{gm:lem:nf}(1) again,
\[
 \bigl(\tau^a_{D,t^{(\theta)}}\cdot\omega_D(\mathfrak w^\natural)_\theta\bigr)\approx\bigl(\tau^a_{D,t^{(\theta)}}\cdot\omega_D(\chi\otimes e_a+y)_\theta\bigr)\approx\omega\bigl((\mathsf e_r\chi)\otimes e_a+y\bigr)\approx\omega\bigl((\mathfrak w^{a,t})^\natural\bigr).
\]
By \eqref{ob:eq:diag}, there are $c_2,D_0$ with $\tau^a_{D,t^{(D)}}\cdot\omega_D(\mathfrak w^{(D)})$ and $\omega_D((\mathfrak w^{a,t})^{(D)})$ $c_2p^{-D}$-close for $D\ge D_0$. By (O1) for $\mathfrak w$ (and the automorphism $\tau^a_{D,t^{(D)}}$) and for $\mathfrak w^{a,t}$, there are $c_1,c_3$ such that, for all large $D$, $\tau^a_{D,t^{(D)}}\cdot\mathrm{pt}(w)$ and $\tau^a_{D,t^{(D)}}\cdot\omega_D(\mathfrak w^{(D)})$ are $c_1p^{-D}$-close and $\omega_D((\mathfrak w^{a,t})^{(D)})$ and $\mathrm{pt}(w')$ are $c_3p^{-D}$-close.

So $\tau^a_{D,t^{(D)}}\cdot\mathrm{pt}(w)$ and $\mathrm{pt}(w')$ are $(c_1+c_2+c_3)p^{-D}$-close for all large $D$, which is (O3).

\emph{Uniqueness.} Let $\mathrm{pt}'$ be an orbit family and $w\in\W^{(\N)}_m$, and let $\mathfrak w$ be a word with $\operatorname{val}(\mathfrak w)\equiv w$. By (O1) for $\mathrm{pt}'$ and for $\mathrm{pt}$, $\omega_D(\mathfrak w^{(D)})$ converges at rate $p^{-D}$ to $\mathrm{pt}'(w)$ and to $\mathrm{pt}(w)$; by Lemma~\ref{ob:lem:limit}, $\mathrm{pt}'(w)=\mathrm{pt}(w)$.

(3) The first assertion is Theorem~\ref{gm:thm:line} for $\mathrm{pt}$. Let $(\mathrm{pt}',\Lambda')$ be a line family. Then $\mathrm{pt}'$ is an orbit family, and $\mathrm{pt}'=\mathrm{pt}$ on $\W^{(\N)}_m$ by (2). For $v$ with $v_0=0$ and $j\le m+1$, $p^{m+1-j}v\in\W^{(\N)}_m$, so the sets $\mathcal L(v,j)$ of line points \eqref{gm:eq:linept} formed with $\mathrm{pt}'$ and with $\mathrm{pt}$ coincide.

By Theorem~\ref{gm:thm:line} for $\mathrm{pt}'$, $\Lambda'(v,j)$ is the unique element of this set for primitive $v$ with $v_0=0$ and $j\le m+1$, and so is $\Lambda(v,j)$.
\end{proof}

\subsection{Cores and the weight function of the comparison theorem parameters}\label{ob:sss:core}
We construct a dense core of a filtered space with partition points (Proposition~\ref{ob:prop:core}; Definitions~\ref{rp:def:core} and~\ref{mp:def:pspace}), and a weight function $\gamma_{\rm int}$ with $\kappa(\gamma_{\rm int},\gamma_{\rm int})=\sigma^2$ and $\gamma_{\rm int}\le\lambda$ for the parameters $\sigma,\lambda$ of Lemma~\ref{ea:lem:params} (Proposition~\ref{ob:prop:weight}).

These are the space and the parameters required in the hypothesis (DS) of Definition~\ref{mp:def:DS}. Weight functions, $U_p$, $m_p$, $\kappa$ and $\kappa_1$ are as in \S\ref{mp:sss:defs}.

\emph{The generated family.} Let $(\mathfrak W,F)$ be a filtered space with partition points (Definition~\ref{mp:def:pspace}), $\mathfrak W=(W,\mathcal D,\operatorname{rel})$, $\mathfrak L=\mathcal D(\{1\})$, and
\[
 \mathcal U=\{F(x)_{\ge a}:\ x\in\mathcal P,\ a\in\R\}\subseteq\mathfrak L .
\]
Let $\mathrm{St}(\iota)\subseteq\mathcal D(\iota)$ be the smallest family with $\mathcal U\subseteq\mathrm{St}(\{1\})$ and $0\in\mathrm{St}(\iota)$ that is closed under $\cap$, $+$, and images and preimages by matrices over $K$ (as in (RM1) of Definition~\ref{c0:def:ratmodel}), and let $\mathcal D'(\iota)$ be the closure of $\mathrm{St}(\iota)$ in $\mathcal D(\iota)$ for $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$. Then $\operatorname d$ is a pseudometric on $\mathcal D(\iota)$, and
\begin{equation}\label{ob:eq:lip}
\begin{gathered}
 \operatorname d(A\cap B,A'\cap B')\le\operatorname d(A,A')+\operatorname d(B,B'),\qquad \operatorname d(A+B,A'+B')\le\operatorname d(A,A')+\operatorname d(B,B'),\\
 \operatorname d(tA,tA')\le\operatorname d(A,A'),\qquad \operatorname d(t^{-1}C,t^{-1}C')\le\operatorname d(C,C')
\end{gathered}
\end{equation}
for $A,A',B,B'\in\mathcal D(\iota)$, $C,C'\in\mathcal D(\rho')$ and $t\in K^{\rho'\times\iota}$. Indeed, $\operatorname{rel}(X,Y)=\lambda(X+Y)-\lambda(Y)=\lambda(X)-\lambda(X\cap Y)$ is increasing in $X$ and satisfies \eqref{eq:relrules} on $\mathcal D(\iota)$ (Lemma~\ref{c0:lem:lambda}(2) and its last assertion); so $\operatorname d(A,A)=0$, $\operatorname d$ is symmetric and satisfies the triangle inequality, and
\[
 \operatorname{rel}(A\cap B,A'\cap B')\le\operatorname{rel}(A\cap B,A')+\operatorname{rel}(A\cap B,B')\le\operatorname{rel}(A,A')+\operatorname{rel}(B,B'),
\]
\[
 \operatorname{rel}(A+B,A'+B')\le\operatorname{rel}(A,A'+B')+\operatorname{rel}(B,A'+B')\le\operatorname{rel}(A,A')+\operatorname{rel}(B,B');
\]
$\operatorname{rel}(tA,tA')\le\operatorname{rel}(A,A')$ is Lemma~\ref{c0:lem:lambda}(4); and by (C3), (C5) of Definition~\ref{c0:def:lencat} and $tt^{-1}C\subseteq C$,
\[
 \operatorname{rel}(t^{-1}C,t^{-1}C')=\operatorname{rel}\bigl(t^{-1}C,t^{-1}(C\cap C')\bigr)=\operatorname{rel}\bigl(tt^{-1}C+C\cap C',C\cap C'\bigr)\le\operatorname{rel}(C,C\cap C')=\operatorname{rel}(C,C').
\]
Adding the inequalities for $(X,Y)$ and $(Y,X)$ gives \eqref{ob:eq:lip}.

\begin{proposition}[Cores]\label{ob:prop:core}
Let $(\mathfrak W,F)$ be a filtered space with partition points, and $\mathcal U$, $\mathrm{St}$, $\mathcal D'$ as above.
\begin{enumerate}
\item $\mathfrak W'=(W,\mathcal D',\operatorname{rel})$, with $\operatorname{rel}$ restricted to $\mathcal D'(\iota)\times\mathcal D'(\iota)$, is a filtered space over $K$; the inclusions $\phi_\iota:\mathcal D'(\iota)\to\mathcal D(\iota)$ form a morphism $\phi:\mathfrak W'\to\mathfrak W$ preserving normalized length; every $h\in\mathcal G$ maps $\mathcal D'(\iota)$ onto $\mathcal D'(\iota)$, so $\mathcal G$ acts on $\mathfrak W'$ by automorphisms preserving normalized length, and $\phi(h\cdot S)=h\cdot\phi(S)$.
\item A family $y=(y_a)_{a\in\R}$ in $\mathfrak L'=\mathcal D'(\{1\})$ is a point of $\mathfrak W'$ if and only if it is a point of $\mathfrak W$; $\phi_*y=y$, and $\boxplus$, $t\cdot$ $(t\ge0)$ and $\operatorname{dist}$ of $\mathfrak W'$ and of $\mathfrak W$ agree on such points.
\item With $F'(x)=F(x)$ $(x\in\mathcal P)$, $(\mathfrak W',F')$ is a dense filtered space with partition points, $\phi_*F'(x)=F(x)$, and $\phi_*\eta'(Z)=\eta(Z)$ for the partition points $\eta'$, $\eta$ of $(\mathfrak W',F')$ and $(\mathfrak W,F)$. The image $\phi(\mathcal D'(\iota))=\mathcal D'(\iota)$ is the closure of the family generated by $\mathcal U$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) \emph{(C1).} $0\in\mathrm{St}(\iota)$. Let $A,B\in\mathcal D'(\iota)$, $C\in\mathcal D'(\rho')$, $t\in K^{\rho'\times\iota}$, and $A_k,B_k\in\mathrm{St}(\iota)$, $C_k\in\mathrm{St}(\rho')$ with $\operatorname d(A_k,A),\operatorname d(B_k,B),\operatorname d(C_k,C)\to0$.

By \eqref{ob:eq:lip}, $A_k\cap B_k\to A\cap B$, $A_k+B_k\to A+B$, $tA_k\to tA$ and $t^{-1}C_k\to t^{-1}C$ for $\operatorname d$; the approximants lie in $\mathrm{St}$, so $A\cap B$, $A+B$, $tA$, $t^{-1}C$ lie in $\mathcal D'$.

\emph{(C2)--(C5), (C7)} are identities and implications between values of $\operatorname{rel}$ on objects of $\mathcal D'$, inherited from $\mathfrak W$. \emph{(C6).} Let $(A_n)$ be increasing in $\mathcal D'(\iota)$ with $\sup_n\operatorname{rel}(A_n,A_0)<\infty$, and $B\in\mathcal D(\iota)$ as in (C6) for $\mathfrak W$.

Then $\operatorname d(A_n,B)=\operatorname{rel}(B,A_n)\to0$; choosing $S_n\in\mathrm{St}(\iota)$ with $\operatorname d(S_n,A_n)\le1/n$, $\operatorname d(S_n,B)\to0$, so $B\in\mathcal D'(\iota)$. If $(A_n)$ is decreasing with $\sup_n\operatorname{rel}(A_0,A_n)<\infty$ and $B\in\mathcal D(\iota)$ is as in (C6) for $\mathfrak W$, then $\operatorname{rel}(B,A_n)=0$, so $\operatorname d(A_n,B)=\operatorname{rel}(A_n,B)\to0$, and $\operatorname d(S_n,B)\le1/n+\operatorname d(A_n,B)\to0$ gives $B\in\mathcal D'(\iota)$.

Since $F(0)=0$ has the step $0_{\ge0}=W$, $W\in\mathcal U\subseteq\mathcal D'(\{1\})$, and $\lambda(W)=1$. So $\mathfrak W'$ is a filtered space. The maps $\phi_\iota$ satisfy the identities of Definition~\ref{c0:def:filtered}(3) trivially, and preserve $\lambda$.

\emph{The action.} Let $h\in\mathcal G$. As $h$ acts on points stepwise and $F$ is equivariant,
\[
 h(F(x)_{\ge a})=(h\cdot F(x))_{\ge a}=F(hx)_{\ge a}\in\mathcal U.
\]
The family $\{A:\ h(A)\in\mathrm{St}(\iota)\}$ contains $\mathcal U$ (for $\iota=\{1\}$) and $0$, and is closed under $\cap$, $+$, images and preimages, as $h$ commutes with these operations; by minimality it contains $\mathrm{St}(\iota)$, i.e.\ $h(\mathrm{St}(\iota))\subseteq\mathrm{St}(\iota)$.

By Lemma~\ref{c0:lem:lambda}(2),
\[
 \operatorname{rel}(hA,hB)=\lambda(hA)-\lambda(hA\cap hB)=\lambda(A)-\lambda(A\cap B)=\operatorname{rel}(A,B),
\]
so $h$ is a $\operatorname d$-isometry and $h(\mathcal D'(\iota))\subseteq\mathcal D'(\iota)$. The same holds for $h^{-1}$; hence $h$ restricts to bijections of $\mathcal D'(\iota)$ commuting with the operations and preserving $\lambda$, and $\phi(h\cdot S)=h\cdot S=h\cdot\phi(S)$.

(2) Let $(a_n)$ be a decreasing sequence in $\mathfrak L'$, $b'$ its greatest lower bound in $\mathfrak L'$ and $b$ that in $\mathfrak L$ (Lemma~\ref{c0:lem:lambda}(6) in $\mathfrak W'$ and in $\mathfrak W$). Then $b'\subseteq b$ and $\lambda(b')=\lim_n\lambda(a_n)=\lambda(b)$, so $b'=b$ (Lemma~\ref{c0:lem:lambda}(3)).

If $(a_n)$ is increasing, $b'$ its least upper bound in $\mathfrak L'$ and $b$ that in $\mathfrak L$, then $b\subseteq b'$ (as $b'\in\mathfrak L$ is an upper bound) and $\lambda(b')=\lim_n\lambda(a_n)=\lambda(b)$, so $b'=b$.

For a decreasing family $y$, $\bigwedge_{x<c}y_x=\bigwedge_ny_{c-1/n}$, $\bigvee_xy_x=\bigvee_ny_{-n}$ and $\bigwedge_xy_x=\bigwedge_ny_n$. Hence the conditions of Definition~\ref{c0:def:filtered}(2) and the integrability conditions of Definition~\ref{rp:def:points}, which involve only these bounds and $\lambda$, hold in $\mathfrak W'$ if and only if they hold in $\mathfrak W$.

The map induced by $\phi$ is the identity on such families, and by Lemma~\ref{rp:lem:inner}(6), applied to the lattice homomorphism $\phi_{\{1\}}$ with $\lambda\circ\phi_{\{1\}}=\lambda$, $\phi_*(x\boxplus'y)=\phi_*x\boxplus\phi_*y$, $\phi_*(t\cdot'x)=t\cdot\phi_*x$ and $\phi_*$ is an isometry; so the operations agree.

(3) The steps of $F(x)$ lie in $\mathcal U\subseteq\mathfrak L'$, so $F'(x)$ is a point of $\mathfrak W'$ by (2). By (2) and (1), $h\cdot F'(x)=h\cdot F(x)=F(hx)=F'(hx)$, $F'(0)=0$, $F'(\xi x)=\xi\cdot F(x)=\xi\cdot F'(x)$ and $F'(x+x')=F(x)\boxplus F(x')=F'(x)\boxplus F'(x')$ for $x,x'$ depending on disjoint finite sets; these are (P1), (P2) of Definition~\ref{mp:def:pspace}, and (P3)--(P6) are identities between values of $\lambda$, $\boxplus$, $t\cdot$ and $\operatorname{dist}$ on objects of $\mathrm{St}(\iota)$ and points of $\mathfrak W'$, which agree with those of $\mathfrak W$ by (2).

So $(\mathfrak W',F')$ is a filtered space with partition points. The steps $F'(x)_{\ge a}$ form the set $\mathcal U$, and the family generated by $\mathcal U$ in $\mathfrak W'$ is $\mathrm{St}$ (the operations are those of $\mathfrak W$), whose closure is $\mathcal D'$; so $(\mathfrak W',F')$ is dense. Finally $\phi_*F'(x)=F(x)$ by (2), and
\[
 \eta'(Z)=F'([\pi_Z])=F([\pi_Z])=\eta(Z).
\]
\end{proof}

\begin{corollary}[The core]\label{ob:cor:core}
Let $(\mathfrak W,F)$ be a filtered space with partition points, and $\mathfrak W'$, $\phi$, $F'$ as in Proposition~\ref{ob:prop:core}. Then $(\mathfrak W',\phi)$ is a core of $\mathfrak W$ (Definition~\ref{rp:def:core}), and $(\mathfrak W',F')$ is a dense filtered space with partition points.
\end{corollary}

\begin{proof}
By Proposition~\ref{ob:prop:core}(1), $\mathfrak W'$ is a filtered space over $K$ on which $\mathcal G$ acts by automorphisms preserving normalized length, and $\phi$ is a morphism preserving normalized length with $\phi(g\cdot S)=g\cdot\phi(S)$: this is (Co1).

By the last assertion of Proposition~\ref{ob:prop:core}(3), $\phi(\mathcal D'(\iota))=\mathcal D'(\iota)$ is the closure for $\operatorname d$ of $\mathrm{St}(\iota)$, the family generated by $\mathcal U=\{F(x)_{\ge a}\}$ (it contains $0=0\cdot W$, $W=F(0)_{\ge0}\in\mathcal U$): this is (Co2).

By Proposition~\ref{ob:prop:core}(3), $\phi_*\eta'(Z_1)=\eta(Z_1)$: this is (Co3). Density and (P1)--(P6) for $(\mathfrak W',F')$ are Proposition~\ref{ob:prop:core}(3).
\end{proof}

Let $J$ and $t,\lambda,\sigma,L_t,\eta_0,\Lambda_{\rm int}$ be as in Lemma~\ref{ea:lem:params}. For $l\in\Lambda_{\rm int}$ put $c_l=l(1-\eta_0/4)$ and $d_l=l(1+\eta_0/2)$, and
\begin{equation}
 U_{\rm int}=\bigcup_{l\in\Lambda_{\rm int}}(c_l,d_l),\qquad \gamma_{\rm int}(\mu)=\mu\,\mathbb 1_{U_{\rm int}}(\mu)\quad(\mu\in\R).
\end{equation}

\begin{proposition}[Weight function of the comparison theorem parameters]\label{ob:prop:weight}
Let $P$ be a prime with $P\ge\lambda^3$, $p=P$. Then the intervals $(c_l,d_l)$, $l\in\Lambda_{\rm int}$, are pairwise disjoint, $\gamma_{\rm int}$ is a weight function supported in $U_p$, and
\[
\begin{gathered}
 \gamma_{\rm int}\le\max_{l\in\Lambda_{\rm int}}d_l\le\lambda,\qquad \kappa(\gamma_{\rm int},\gamma_{\rm int})=\sum_{l\in\Lambda_{\rm int}}\frac{d_l^2-c_l^2}2=\sigma^2>0,\\
 \kappa_1(\gamma_{\rm int})=\sum_{l\in\Lambda_{\rm int}}(d_l-c_l)=\frac34\eta_0\sum_{l\in\Lambda_{\rm int}}l .
\end{gathered}
\]
In particular the parameters required in (DS) (Definition~\ref{mp:def:DS}) hold for $\gamma=\gamma_{\rm int}$ and $\mathrm{lam}=\lambda$: $\gamma_{\rm int}\le\mathrm{lam}\le\lambda$ and $\kappa(\gamma_{\rm int},\gamma_{\rm int})=\sigma^2>0$.
\end{proposition}

\begin{proof}
Let $r=e^h=\frac{1+\eta_0/2}{1-\eta_0/4}>1$ and $a_k=\frac12L_tr^k$ as in the proof of Lemma~\ref{ea:lem:params}. For $l=a_k/(1-\eta_0/4)\in\Lambda_{\rm int}$ ($0\le k<N_h$), $c_l=a_k$ and $d_l=a_kr=a_{k+1}$. As $(a_k)$ is strictly increasing, the intervals $(a_k,a_{k+1})$ are pairwise disjoint and
\[
 U_{\rm int}=\bigcup_{k<N_h}(a_k,a_{k+1})\subseteq(a_0,a_{N_h}) .
\]
By the proof of Lemma~\ref{ea:lem:params}, $a_{N_h}=\frac12L_te^{N_hh}\le L_t\le\lambda$ and $a_0=\frac12L_t\ge\frac12t\ge\frac12(2Q)^{6\cdot10^6}>2$; as $\lambda\ge t\ge2$, $P\ge\lambda^3\ge4\lambda>2\lambda$. So $U_{\rm int}\subseteq(2,P/2)=U_p$, $\gamma_{\rm int}$ is measurable, vanishes outside $U_p$ and satisfies $0\le\gamma_{\rm int}\le a_{N_h}=\max_ld_l\le\lambda$. As $dm_p=\mu^{-1}d\mu$ on $[1,p)\supseteq U_{\rm int}$,
\[
 \kappa(\gamma_{\rm int},\gamma_{\rm int})=\sum_{k<N_h}\int_{a_k}^{a_{k+1}}\mu^2\,\frac{d\mu}\mu=\sum_{k<N_h}\frac{a_{k+1}^2-a_k^2}2=\sum_{l\in\Lambda_{\rm int}}\frac{d_l^2-c_l^2}2=\kappa'=\sigma^2,
\]
\[
 \kappa_1(\gamma_{\rm int})=\sum_{k<N_h}\int_{a_k}^{a_{k+1}}\mu\,\frac{d\mu}\mu=\sum_{l\in\Lambda_{\rm int}}(d_l-c_l),\qquad d_l-c_l=\tfrac34\eta_0\,l,
\]
by \eqref{ea:eq:Lint}. Finally $N_h\ge1$, since $h\le\eta_0\le10^{-2}<\log2$ (proof of Lemma~\ref{ea:lem:params}), and $a_1>a_0$; so $\sigma^2\ge\frac12(a_1^2-a_0^2)>0$.
\end{proof}

\section{Gaussian data and their module points}\label{mp:ss:datum}
\sectionopening{We define digit filtrations and Gaussian data on a filtered space with partition points, and the module points $\mathfrak z(N)$ ($N\subseteq V_m$) of a Gaussian datum (\S\ref{mp:sss:defs}); we state the hypothesis (DS) (Definition~\ref{mp:def:DS}); we compute the module points of cyclic modules (\S\ref{mp:sss:fg}); we state the identities (G1), (G2), the invariance of the joint data and the splitting properties of the module points (Proposition~\ref{mp:inp:modpts}, \S\ref{mp:sss:calc}) and prove them from four smaller statements on projections and opposites, Lemmas~\ref{mp:inp:pdig}, \ref{mp:inp:pind}, \ref{mp:inp:pci} and Proposition~\ref{mp:inp:inv} (proved in \S\S\ref{pg:sss:proj}, \ref{qt:sss:quot} and applied in \S\ref{mp:sss:proof}); from them we prove the properties (Z1)--(Z4) of Proposition~\ref{gm:prop:move} and (G5) for $g=1$ (\S\ref{mp:sss:Z}), and the realization of the module points by Gaussian models, the hypothesis (D-model) and the existence of the data on the cores (\S\ref{mp:sss:real}, Theorem~\ref{mp:thm:model}, Corollary~\ref{mp:cor:Dmodel}, Proposition~\ref{mp:inp:datum}, Remark~\ref{mp:rem:effect}). We use the modules, groups and Gaussian data of \S\ref{gm:sss:modules}, \S\ref{gm:sss:model}, the points of filtered spaces of \S\ref{rp:sss:points}, the families of partitions $\mathcal P$ of \S\ref{md:sss:fdata} (paragraph \emph{Points} before Lemma~\ref{md:lem:points}), and the probability space $\Omega_0$, the group $\mathcal G$ and the factors $f\in\N^2$ of \S\S\ref{gm:sss:functor}, \ref{gm:sss:move}.}

\subsection{Digit filtrations and Gaussian data}\label{mp:sss:defs}
Using the notation of \S\ref{md:sss:fdata}, we define filtered spaces with partition points, line-hyperplane systems and their weight families, digit filtrations, Gaussian data on a digit filtration, and the module points of a Gaussian datum.

Let $p$ be an odd prime and $K=\overline\F_p$. Partitions of $\Omega_0$ and the families $x\in\mathcal P$ are as in \S\ref{md:sss:fdata}: $x(t)$ increases from $\bot$ to $\top$, $0(t)=\bot$ ($t\le0$), $0(t)=\top$ ($t>0$), and $\pi_I$, $\pi^I$ are the partitions by $\omega|_I$ and by $\omega|_{\N^2\smallsetminus I}$. For a partition $Y\ge\pi_I$ ($I$ finite) let $[Y]\in\mathcal P$ be the family with values $\bot$ on $(-\infty,0]$, $Y$ on $(0,1]$, $\top$ on $(1,\infty)$, and for a finite set $I$ of factors let $x_I\in\mathcal P$ have the values $\bot$ on $(-\infty,-1]$, $\pi^I$ on $(-1,0]$, $\top$ on $(0,\infty)$.

\begin{definition}\label{mp:def:pspace}
A \emph{filtered space with partition points} is a pair $(\mathfrak W,F)$ of a filtered space $\mathfrak W=(W,\mathcal D,\operatorname{rel})$ over $K$ (so $\lambda(W)=1$), on which $\mathcal G$ acts by automorphisms preserving normalized length, and a map $F:\mathcal P\to\mathcal P(\mathfrak W)$ such that, for $x,x'\in\mathcal P$, $h\in\mathcal G$, $\xi>0$, $\varrho\ge0$ and finite $I,I'\subset\N^2$:
\begin{enumerate}
\item[(P1)] $h\cdot F(x)=F(hx)$ and $F(0)=0$;
\item[(P2)] $F(\xi x)=\xi\cdot F(x)$, and $F(x+x')=F(x)\boxplus F(x')$ if $x$ depends on $I$, $x'$ on $I'$ and $I\cap I'=\varnothing$ (Lemma~\ref{md:lem:points});
\item[(P3)] (joint laws) there are $p_0,q_0,r_0\in\R$ with $\lambda\bigl(F(x)_{\ge a}\cap F(x')_{\ge b}\bigr)=\Phi(p_0,q_0,r_0;a,b)$ for all $a,b\in\R$;
\item[(P4)] (chains) if $x,x'$ are comparable on $I$ and $p_0,q_0,r_0\in\R$ satisfy $p_0^2=\langle x,x\rangle_I$, $p_0q_0=\langle x,x'\rangle_I$ and $q_0^2+r_0^2=\langle x',x'\rangle_I$, then $\lambda\bigl(F(x)_{\ge a}\cap F(x')_{\ge b}\bigr)=\Phi(p_0,q_0,r_0;a,b)$ for all $a,b$;
\item[(P5)] (lifts) if $x,x'$ depend on $I$, then $F(x^{\varrho,I})=\varrho\cdot F(1_I)\boxplus F(x)$ and $\operatorname{dist}\bigl(F(x^{\varrho,I}),F(x'^{\varrho,I})\bigr)=\operatorname{dist}\bigl(F(x),F(x')\bigr)$;
\item[(P6)] (powers) for every power datum $c$ of length $m$, finite sets $\rho,\kappa$, $v\in K^{\rho\times\kappa}$, $y\in\mathcal P^{\kappa\times m}$ with $y_{ij}$ depending on $I_j$, and $a\in\R^\kappa$,
\[
 \lambda\Bigl(\sum_{i\in\kappa}v_{\cdot i}\,F\bigl(c(y_{i\cdot})\bigr)_{\ge a_i}\Bigr)=\lambda\Bigl(\sum_{i\in\kappa}v_{\cdot i}\,F\Bigl(\sum_{j<m}y_{ij}\Bigr)_{\ge a_i}\Bigr).
\]
\end{enumerate}
Here $\Phi(p_0,q_0,r_0;a,b)=\Pr\bigl(a\le p_0Z_1,\ b\le q_0Z_1+r_0Z_2\bigr)$ for independent standard Gaussian variables $Z_1,Z_2$; $x^{\varrho,I}$, $1_I$, $H_I$, $q_{x,I}$ and comparability on $I$ are as in \S\ref{md:sss:fdata}, and
\[
 \langle x,x'\rangle_I=\int_0^{\log|\Omega_I|}q_{x,I}(\eta)\,q_{x',I}(\eta)\,d\eta\qquad(x,x'\text{ depending on }I).
\]
A \emph{power datum} $c$ of length $m$ consists of pairwise disjoint finite sets $I_j\subset\N^2$, integers $q_j\ge1$ $(j<m)$, elements $g_{jk}\in\mathcal G$ and finite sets $I'_{jk}$ $(k<q_j)$ with $g_{jk}\pi_{I_j}=\pi_{I'_{jk}}$, $g_{jk}\pi^{I_j}=\pi^{I'_{jk}}$, the sets $I'_{jk}$ pairwise disjoint; for $y=(y_j)_{j<m}$ with $y_j$ depending on $I_j$ put
\[
 c(y)=\sum_{j<m}q_j^{-1/2}\Bigl(\sum_{k<q_j}g_{jk}y_j\Bigr)\in\mathcal P ,
\]
the sums being sums of families depending on disjoint sets (Lemma~\ref{md:lem:points}(2),(3)); in (Z7)(d) the same data are indexed by $1\le j\le m$, $1\le k\le q_j$. The pair $(\mathfrak W,F)$ is \emph{dense} if for every finite $\iota$ every object of $\mathcal D(\iota)$ is generated (as in Definition~\ref{rp:def:core}) by the steps $F(x)_{\ge a}$, $x\in\mathcal P$, $a\in\R$.
For a random variable $Z$ on $\Omega_0$ depending on a finite set of factors and for a finite set $I\subset\N^2$ put
\[
 \eta(Z)=F\bigl([\pi_Z]\bigr),\qquad \theta_I=F(x_I),
\]
where $\pi_Z$ is the partition of $\Omega_0$ by the value of $Z$ (the \emph{partition point} of $Z$ and the \emph{factor point} of $I$). A point $y$ is \emph{invariant} if $h\cdot y=y$ for all $h\in\mathcal G$.
\end{definition}

The condition $F(0)=0$ in (P1) follows from (P4) and $\lambda(W)=1$; we keep it for reference. Let $\phi:\mathfrak W'\to\mathfrak W$ be a morphism preserving normalized length with $\phi(h\cdot S)=h\cdot\phi(S)$ ($h\in\mathcal G$), and $F':\mathcal P\to\mathcal P(\mathfrak W')$ with $\phi_*F'(x)=F(x)$. If $(\mathfrak W,F)$ satisfies (P1)--(P6), so does $(\mathfrak W',F')$: $\phi$ commutes with sums, intersections and images and preserves $\lambda$, which gives (P3), (P4), (P6); $\phi_*$ is injective and commutes with $\boxplus$, $t\cdot$, the action and $\operatorname{dist}$ (Lemma~\ref{rp:lem:inner}(6)), which gives (P1), (P2), (P5).

This applies to the core of Proposition~\ref{ob:prop:core}, where $\phi$ is the inclusion. If $\mathfrak W_P$ carries such a map $F$, the core of Proposition~\ref{ob:prop:core} is dense, and it is a core in the sense of Definition~\ref{rp:def:core} (Corollary~\ref{ob:cor:core}).

\emph{Variables.} For a finite set $\Gamma$, a map $E:\Omega_0\to\Gamma$ is \emph{uniform} if it depends on a finite set of factors and is uniformly distributed; a family is \emph{jointly uniform} if the product map is uniform. For $q\ge2$ and $l\in\N$ let $S^{(q)}_l(\omega)$ be the image in $\Z/q\Z$ of the coordinate $\omega_{(q-2,l)}\in\{0,\dots,q-1\}$; it depends on the single factor $f^{(q)}_l=(q-2,l)$, which has $q$ elements (so $S_l=S^{(p^n)}_l$ and $f_l=f^{(p^n)}_l$ in \S\ref{gm:sss:functor}, \S\ref{gm:sss:move}). For an injection $\iota:\N\to\N$, $a\in(\Z/q\Z)^{(\N)}$ and $d\in\N$ put
\[
 S^{(q)}_{\iota,a}=\sum_la_l\,S^{(q)}_{\iota(l)},\qquad I^{(q)}_\iota(d)=\{f^{(q)}_{\iota(l)}:\ l<d\}.
\]
For $E:\Omega_0\to\Z/p^n\Z$ let $\tilde E\in\{0,\dots,p^n-1\}$ be its representative, and for $j\in\N$, $i<n$ put
\[
 E^{[j]}=\tilde E\bmod p^j\in\Z/p^j\Z,\qquad \delta_i(E)=\lfloor\tilde E/p^i\rfloor\bmod p\in\F_p .
\]
If $E$ is uniform, then $E^{[j]}$ ($j\le n$) and $\delta_i(E)$ ($i<n$) are uniform. For points $x_0,\dots,x_{d-1}$ the iterated sum is $\boxplus_{i<d}x_i=x_0\boxplus(x_1\boxplus(\cdots\boxplus(x_{d-1}\boxplus0)))$, and $\boxplus_{i<0}x_i=0$.

\emph{Weight functions.} A \emph{weight function} is a Borel measurable $\gamma:\R\to\R_{\ge0}$ bounded on $[1,p)$. Let $U_p=(2,p/2)$, $\mathbb 1_p=\mathbb 1_{U_p}$, $\mathbb 1^c_p=1-\mathbb 1_p$, and let $m_p$ be the measure $\mu^{-1}d\mu$ on $[1,p)$. A weight function $\gamma$ is \emph{supported in $U_p$} if $\gamma=0$ outside $U_p$. For weight functions $\gamma,\gamma'$ put
\[
 \kappa(\gamma,\gamma')=\int\gamma\gamma'\,dm_p,\qquad \kappa_1(\gamma)=\int\gamma\,dm_p .
\]
For an open set $U\subseteq U_p$ let $\gamma_U(\mu)=\max(\mu,0)\,\mathbb 1_U(\mu)$; it is a weight function supported in $U_p$, with $\gamma_U\le p/2$.

\emph{Line-hyperplane systems.} Let $V=\F_p^{(\N)}$ with basis $(e_l)$, $e^*_l$ the coordinate forms, and $G_p$ the group of $\F_p$-linear automorphisms $g$ of $V$ with $ge_l=e_l$ for large $l$. A linear form $\varphi$ on $V$ is \emph{finite} if $\varphi\ne0$ and $\varphi(e_l)=0$ for large $l$; then so is $\varphi\circ g^{-1}$. For $s\in\mathbb P^1(\F_p)$ put $d_\infty=e_1$, $\varphi_\infty=e^*_0$, and $d_s=e_0+se_1$, $\varphi_s=se^*_0-e^*_1$ for $s\in\F_p$. For a point $x$ let $\bar x=\int u\,d\operatorname{law}(x)$ be its mean.

\begin{definition}\label{mp:def:lh}
Let $\mathcal M$ be a filtered space over $K$ on which $G_p$ acts by automorphisms preserving normalized length (written $g\cdot y$). A \emph{line-hyperplane system} $X$ on $\mathcal M$ consists of points $X_F(d)$ ($0\ne d\in V$) and $X_H(\varphi)$ ($\varphi$ finite) such that, for $g\in G_p$ and $c\in\F_p^\times$:
\begin{enumerate}
\item[(X1)] $g\cdot X_F(d)=X_F(gd)$ and $g\cdot X_H(\varphi)=X_H(\varphi\circ g^{-1})$;
\item[(X2)] $X_F(cd)=X_F(d)$ and $X_H(c\varphi)=X_H(\varphi)$;
\item[(X3)] $\overline{X_F(e_0)}=0$, and $X_F(e_0)$, $X_H(e^*_0)$ are opposite;
\item[(X4)] $\langle X_F(e_0),X_F(e_1)\rangle=\langle X_F(e_0),X_H(e^*_1)\rangle=\langle X_H(e^*_0),X_H(e^*_1)\rangle=0$;
\item[(X5)] $X_F(e_0+e_1)\boxplus X_F(e_1)=X_F(e_0)\boxplus X_F(e_1)$ and $X_H(e^*_0+e^*_1)\boxplus X_H(e^*_1)=X_H(e^*_0)\boxplus X_H(e^*_1)$.
\end{enumerate}
For systems $X,Y$: $X\equiv Y$ if $X_F(e_0)=Y_F(e_0)$ and $X_H(e^*_0)=Y_H(e^*_0)$; $X$ is \emph{split by} $Y$ if $X_F(e_0),X_H(e^*_0),X_F(e_1),X_H(e^*_1)$ are split by $(Y_F(e_0),Y_H(e^*_0))$ (\S\ref{gm:sss:model}); $c\cdot X$ ($c\ge0$) has the points $c\cdot X_F(d)$, $c\cdot X_H(\varphi)$. The \emph{midpoints} of $X$ are $X^\circ(s)=\frac12\cdot\bigl(X_F(d_s)\boxplus X_H(\varphi_s)\bigr)$, $s\in\mathbb P^1(\F_p)$, and $X$ is \emph{extremal} if
\[
 \bigl\|\mathcal I\bigl(\mathbb P^1(\F_p),X^\circ;\infty\bigr)\bigr\|=(p-1)\,\|X^\circ(\infty)\| ,
\]
with the projective interpolation $\mathcal I$ of \S\ref{gm:sss:model} at the node $\infty\in\mathbb P^1(K)$ (it exists by Proposition~\ref{gm:prop:satproj}).
\end{definition}

\begin{definition}\label{mp:def:wf}
A \emph{weight family} on a line-hyperplane system $X$ on $\mathcal M$ consists of a finite Borel measure $m$ on $\R$ with $m(\R\smallsetminus[1,p))=0$ and a line-hyperplane system $X^\gamma$ on $\mathcal M$ for every weight function $\gamma$, such that for weight functions $\gamma,\gamma'$ and $c\ge0$:
\begin{enumerate}
\item[(W1)] $X^\gamma$ is split by $X^{\gamma'}$, $X^{\gamma+\gamma'}_F(e_0)=X^\gamma_F(e_0)\boxplus X^{\gamma'}_F(e_0)$ and $X^{\gamma+\gamma'}_H(e^*_0)=X^\gamma_H(e^*_0)\boxplus X^{\gamma'}_H(e^*_0)$;
\item[(W2)] $X^{c\gamma}\equiv c\cdot X^\gamma$;
\item[(W3)] $\langle X^\gamma_F(e_0),X^{\gamma'}_F(e_0)\rangle=\int\gamma\gamma'\,dm$;
\item[(W4)] $X^{1}\equiv X$ for the constant function $1$;
\item[(W5)] $X^\gamma$ is extremal whenever $\gamma(\mu)=\max(\mu,0)\,\mathbb 1_J(\mu)$ for a Borel set $J\subseteq\R$.
\end{enumerate}
A \emph{bundle} over a filtered space $\mathfrak W$ over $K$ is a tuple $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ of a filtered space $\mathcal M_0$ over $K$ and an action of $G_p$ as above, a line-hyperplane system $X$ on $\mathcal M_0$ with a weight family $(X^\gamma,m)$, and a morphism $\phi:\mathcal M_0\to\mathfrak W$ preserving normalized length. Its points are $B_F^\gamma(d)=\phi_*X^\gamma_F(d)$ and $B_H^\gamma(\varphi)=\phi_*X^\gamma_H(\varphi)$, and $m_B=m$.
\end{definition}

\begin{definition}\label{mp:def:digit}
Let $(\mathfrak W,F)$ be a filtered space with partition points. A \emph{digit filtration} $D$ on $\mathfrak W$ consists of points $\Gamma_\gamma(e)$ for weight functions $\gamma$ and uniform $e:\Omega_0\to\F_p$, a finite Borel measure $m_D$ on $\R$, and a bundle $B_\iota$ over $\mathfrak W$ for every injection $\iota:\N\to\N$, such that for all $\gamma,\iota$, $h\in\mathcal G$, uniform $e$, $0\ne d\in V$ and $i\in\N$:
\begin{enumerate}
\item[(D1)] $h\cdot\Gamma_\gamma(e)=\Gamma_\gamma(h\cdot e)$, where $h\cdot e=e\circ h^{-1}$;
\item[(D2)] $m_{B_\iota}=m_D$;
\item[(D3)] $(B_\iota)_F^\gamma(d)=\Gamma_\gamma\bigl(S^{(p)}_{\iota,d}\bigr)$;
\item[(D4)] $\Gamma_1(e)=\eta(e)$;
\item[(D5)] for every finite $\varphi$ with $\varphi(e_l)=0$ for $l\ge i$,
\[
 (B_\iota)_H^1(\varphi)=\eta\bigl((S^{(p)}_{\iota,d'})_{d'\in V_{<i},\ \varphi(d')=0}\bigr)\boxplus\theta_{I^{(p)}_\iota(i)},
\]
where $V_{<i}=\sum_{l<i}\F_pe_l$ and the partition point is that of the family of the variables $S^{(p)}_{\iota,d'}$.
\end{enumerate}
\end{definition}

The \emph{digit sums} of $D$ at level $n$ are, for weight functions $\gamma_i$ ($i<n$) and uniform $E:\Omega_0\to\Z/p^n\Z$,
\[
 \Delta^n_{(\gamma_i)}(E)=\mathop{\boxplus}_{i<n}\Gamma_{\gamma_i}\bigl(\delta_i(E)\bigr),\qquad \Delta^n_\gamma=\Delta^n_{(\gamma)_{i<n}},\qquad \Xi^n(E)=\mathop{\boxplus}_{i<n}\eta\bigl(E^{[i]}\bigr).
\]
For points $\Xi,x,y$ we write $x\simeq_\Xi y$ if $\inf_{t\ge0}\operatorname{dist}(x\boxplus t\cdot\Xi,\ y\boxplus t\cdot\Xi)=0$.

\begin{remark}\label{mp:rem:order}
Under (PC2), (PC3) and Proposition~\ref{ex:inp:dcone}(a), the iterated sums $\Delta^n_{(\gamma_i)}(E)$ and $\Xi^n(E)$ do not depend on the order of summation: $\Gamma_{\gamma_i}(\delta_i(E))=\Delta^n_{(\gamma_i\mathbb 1[k=i])_k}(E)$ and, by Lemma~\ref{ex:lem:digit}(2), $\eta(E^{[i]})=\Delta^n_{\mathbb 1^{<i}}(E)$ lie in the set of digit sums of $E$, which is flat by Lemma~\ref{ex:lem:digit}(3); Lemma~\ref{gm:lem:flat} applies.

In particular $\Xi^n(E)=\Delta^n_{(n-1-i)_{i<n}}(E)$, and these points agree with the corresponding points of \cite{AAC}, where the sums are taken in another order.
\end{remark}

\begin{definition}\label{mp:def:datum}
Let $p\ge7$ and $D$ a digit filtration on a filtered space with partition points $(\mathfrak W,F)$. A \emph{Gaussian datum} $S$ on $D$ consists of points $Z^j_\gamma(E)$, for weight functions $\gamma$ supported in $U_p$, $j\in\N$ and uniform $E:\Omega_0\to\Z/p^j\Z$, such that for all such $\gamma,\gamma',j,j'$:
\begin{enumerate}
\item[(S1)] $Z^0_\gamma(E)=0$;
\item[(S2)] $h\cdot Z^j_\gamma(E)=Z^j_\gamma(h\cdot E)$ for $h\in\mathcal G$, and $\langle Z^j_\gamma(E),y\rangle\le0$ for every invariant point $y$;
\item[(S3)] $Z^j_\gamma(\beta E)=Z^j_\gamma(E)$ for $\beta\in(\Z/p^j\Z)^\times$;
\item[(S4)] for $n\ge j,j'$ and $i\in\{0,1\}$ with $j\le j'+i$, and jointly uniform $(E,E')$ with values in $(\Z/p^n\Z)^2$,
\[
 Z^j_\gamma\bigl((E+p^iE')^{[j]}\bigr)\boxplus Z^{j'}_\gamma\bigl(E'^{[j']}\bigr)=Z^j_\gamma\bigl(E^{[j]}\bigr)\boxplus Z^{j'}_\gamma\bigl(E'^{[j']}\bigr);
\]
\item[(S5)] $Z^j_\gamma(E)\simeq_{\Xi^j(E)}\Delta^j_\gamma(E)$;
\item[(S6)] for $n\ge j,j'$ and uniform $E:\Omega_0\to\Z/p^n\Z$, $\langle Z^j_\gamma(E^{[j]}),Z^{j'}_{\gamma'}(E^{[j']})\rangle=\min(j,j')\,\kappa(\gamma,\gamma')$;
\item[(S7)] $\langle\eta(E),Z^j_\gamma(E)\rangle=j\,\kappa_1(\gamma)$.
\end{enumerate}
For $n\ge j$ and uniform $E:\Omega_0\to\Z/p^n\Z$ put $G^n_{\gamma,j}(E)=Z^j_\gamma(E^{[j]})$; so $G^n_{\gamma,n}=Z^n_\gamma$.
\end{definition}

The construction of \cite{AAC} gives in addition the identity $Z^j_{\mathbb 1_J}=G_j$ for the interval data $(G_j)$ of the intervals $J\subseteq U_p$ used in the one-step lift (the ladder identity of Proposition~\ref{gs:inp:gauss}). It is not used in the proofs of this section, nor in the proof of Proposition~\ref{mp:inp:modpts} and in the proofs of Lemmas~\ref{mp:inp:pdig}, \ref{mp:inp:pind}, \ref{mp:inp:pci} and Proposition~\ref{mp:inp:inv}, nor in the proofs of Propositions~\ref{mp:inp:universal} and~\ref{mp:inp:cells}; in \cite{AAC} it enters the proof of (G3) and (G6) for the module points; here (G3) is Proposition~\ref{ex:prop:G3}, and (G6) follows from the hypothesis (D-test) on the interval data (Theorem~\ref{pl:thm:G6}).

\begin{definition}\label{mp:def:modpts}
Let $S$ be a Gaussian datum on $D$, $\gamma$ a weight function supported in $U_p$, $\mathrm{lam}\ge0$ with $\gamma\le\mathrm{lam}$, $m\ge0$, $q=p^{m+1}$, and $\iota:\N\to\N$ an injection. Put $\gamma^c=\mathrm{lam}\,\mathbb 1_p-\gamma$ (a weight function supported in $U_p$) and, for uniform $E:\Omega_0\to\Z/q\Z$,
\[
 \mathrm{co}(E)=Z^{m+1}_{\gamma^c}(E)\boxplus\mathrm{lam}\cdot\Delta^{m+1}_{1-\mathbb 1_p}(E).
\]
For $g\in\Gamma_m$, $d\in\N$ and $j=(j_l)_{l<d}$ with $j_l\le m+1$ put
\[
 \mathfrak z(g,j)=\mathop{\boxplus}_{l<d}G^{m+1}_{\gamma,j_l}\bigl(S^{(q)}_{\iota,g_l}\bigr),\qquad \mathfrak c(d)=\Bigl(\mathop{\boxplus}_{l<d}\mathrm{co}\bigl(S^{(q)}_{\iota,e_l}\bigr)\Bigr)\boxplus\mathrm{lam}\cdot\theta_{I^{(q)}_\iota(d)} .
\]
The \emph{module points} $\mathfrak z(N)=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}(N)$ of the submodules $N\subseteq V_m$ are defined as follows, for a fixed choice of the data $g,j,d$ below:
\begin{enumerate}
\item if $N$ is finitely generated and $N=\sum_{l<d}L_{j_l}(g_l)$ for some $g\in\Gamma_m$, $d$ and $j_l\le m+1$, then $\mathfrak z(N)=\mathfrak z(g,j)$;
\item if $N$ is cofinite and $e_l\in N$ for all $l\ge d$, then $\mathfrak z(N)=\mathfrak z(N\cap V_m^{<d})\boxplus\mathfrak c(d)$, where $V_m^{<d}=\sum_{l<d}R_me_l$;
\item otherwise $\mathfrak z(N)=0$.
\end{enumerate}
\end{definition}

Every finitely generated $N$ has the form of (1) (Lemma~\ref{mp:lem:standard}); $S^{(q)}_{\iota,g_l}$ is uniform since $g_l$ is primitive; and the module points do not depend on the choices (Proposition~\ref{mp:inp:modpts}(a)).

\begin{definition}[Hypothesis (DS)]\label{mp:def:DS}
Let $p\ge7$. The \emph{hypothesis (DS)} for a filtered space with partition points $(\mathfrak W',F)$ and a weight function $\gamma$ with a constant $\mathrm{lam}$ is: $(\mathfrak W',F)$ is dense, $D$ is a digit filtration on $\mathfrak W'$, $S$ is a Gaussian datum on $D$, $\gamma=\gamma_U$ for an open set $U\subseteq U_p$, $\gamma\le\mathrm{lam}$ and $\kappa(\gamma,\gamma)>0$.

For the cores of the spaces $\mathfrak W_P$ and the comparison theorem parameters $(\sigma,\lambda)$ of Lemma~\ref{ea:lem:params}, (DS) is used with $\kappa(\gamma,\gamma)=\sigma^2$ and $\mathrm{lam}=\lambda$ (Proposition~\ref{mp:inp:datum} and Remark~\ref{mp:rem:effect}).
\end{definition}

\subsection{Standard forms and cyclic module points}\label{mp:sss:fg}
We prove that every finitely generated submodule of $V_m$ is $g$-standard for some $g\in\Gamma_m$ (Lemma~\ref{mp:lem:standard}), and we compute the module points of the cyclic modules $L_k(a)$, $a$ primitive (Lemma~\ref{mp:lem:cyclic}); this uses only (S1)--(S3) of Definition~\ref{mp:def:datum}. Let $q=p^{m+1}$. For $b\in V_m$, $S^{(q)}_{\iota,b}$ depends on the factors $f^{(q)}_{\iota(l)}$, $b_l\ne0$.

\begin{lemma}\label{mp:lem:standard}
\begin{enumerate}
\item Every finitely generated $N\subseteq V_m$ is $N=\sum_{l<d}L_{j_l}(g_l)$ for some $g\in\Gamma_m$, $d\in\N$ and $j_l\le m+1$; the sum is direct and $\ell(N)=\sum_{l<d}j_l$.
\item Let $a\in V_m$ be primitive, $0\le k\le m+1$, and $L_k(a)=\sum_{l<d}L_{j_l}(g_l)$ with $g\in\Gamma_m$, $j_l\le m+1$. If $k\ge1$, there is exactly one $l_0<d$ with $j_{l_0}\ne0$; moreover $j_{l_0}=k$ and $g_{l_0}-ua\in p^kV_m$ for some $u\in R_m^\times$. If $k=0$, then $j_l=0$ for all $l$.
\item If $b\in V_m$ is primitive, then $S^{(q)}_{\iota,b}$ is uniform.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $y_1,\dots,y_r$ generate $N$ and $d$ be such that all $y_i$ lie in $F=\bigoplus_{l<d}R_me_l$; let $A\in R_m^{d\times r}$ have the columns $y_i$. Every element of $R_m$ is $p^cw$ with $w\in R_m^\times$ and $0\le c\le m+1$ ($p^{m+1}=0$).

Choose an entry $A_{ab}=p^cw$ with $c$ minimal; then $p^c$ divides every entry of $A$, and multiplication of $A$ on the left and on the right by elementary matrices over $R_m$ (with the unit $w$) makes the entries $A_{ab'}$ ($b'\ne b$) and $A_{a'b}$ ($a'\ne a$) vanish: for $A_{ab'}=p^{c'}w'$ ($c'\ge c$) subtract $p^{c'-c}w'w^{-1}$ times column $b$ from column $b'$ (right multiplication by an elementary matrix), and treat $A_{a'b}$ in the same way by left multiplication.

We show by induction on $d+r$ that there are $U\in\mathrm{GL}_d(R_m)$, $V\in\mathrm{GL}_r(R_m)$ with $UAV$ diagonal with entries $p^{c_l}$ ($l<\min(d,r)$), and put $c_l=m+1$ for $r\le l<d$. If $d=0$ or $r=0$, there is nothing to show.

If $d,r\ge1$, the operations above, left and right multiplication by permutation matrices moving the entry $(a,b)$ to $(0,0)$ and left multiplication by $\operatorname{diag}(w^{-1},1,\dots,1)$ give $U_0\in\mathrm{GL}_d(R_m)$, $V_0\in\mathrm{GL}_r(R_m)$ with
\[
 U_0AV_0=\begin{pmatrix}p^c&0\\0&A'\end{pmatrix},\qquad A'\in R_m^{(d-1)\times(r-1)} ;
\]
the induction hypothesis for $A'$ ($(d-1)+(r-1)<d+r$) gives $U'\in\mathrm{GL}_{d-1}(R_m)$, $V'\in\mathrm{GL}_{r-1}(R_m)$ with $U'A'V'$ diagonal with entries $p^{c'_l}$, and $U=\operatorname{diag}(1,U')U_0$, $V=V_0\operatorname{diag}(1,V')$, $(c_0,c_1,\dots)=(c,c'_0,\dots)$ satisfy the claim. As $V$ is invertible, $N$ is the column span of $AV$, so
\[
 N=\bigoplus_{l<d}R_m\,p^{c_l}b_l,\qquad b_l=U^{-1}e_l .
\]
Let $g$ be the $R_m$-linear map with $ge_l=b_l$ ($l<d$) and $ge_l=e_l$ ($l\ge d$); it is bijective and lies in $\Gamma_m$. With $j_l=m+1-c_l$, $R_mp^{c_l}b_l=L_{j_l}(g_l)$. The $b_l$ are a basis of $F$, so the sum is direct and $|N|=\prod_l|p^{c_l}R_m|=p^{\sum_lj_l}$.

(2) Since $a$ is primitive, $ra=0$ implies $r=0$; so $L_k(a)=R_mp^{m+1-k}a\cong R_m/p^kR_m$, and $L_k(a)/pL_k(a)$ has dimension $1$ over $\F_p$ if $k\ge1$ and $0$ if $k=0$. On the other hand $\bigoplus_lL_{j_l}(g_l)\cong\bigoplus_lR_m/p^{j_l}R_m$, whose reduction modulo $p$ has dimension $\#\{l:j_l\ge1\}$. Hence $j_l=0$ for all $l$ if $k=0$, and exactly one $j_{l_0}\ne0$ if $k\ge1$; by (1), $j_{l_0}=\ell(L_k(a))=k$.

Then $R_mp^{m+1-k}g_{l_0}=R_mp^{m+1-k}a$: there are $r,r'\in R_m$ with $p^{m+1-k}g_{l_0}=rp^{m+1-k}a$ and $p^{m+1-k}a=r'p^{m+1-k}g_{l_0}$, so $p^{m+1-k}(1-rr')a=0$, hence $1-rr'\in p^kR_m\subseteq pR_m$ and $u=r$ is a unit. Now $p^{m+1-k}(g_{l_0}-ua)=0$, and $p^{m+1-k}x=0$ in $R_m$ if and only if $x\in p^kR_m$; so $g_{l_0}-ua\in p^kV_m$.

(3) Let $b_{l_1}\in R_m^\times$ and $I=\{f^{(q)}_{\iota(l)}:b_l\ne0\}$. The variables $S^{(q)}_{\iota(l)}$ are independent and uniform on $\Z/q\Z$, as they depend on distinct single factors of size $q$. Conditionally on $(S^{(q)}_{\iota(l)})_{l\ne l_1}$, $S^{(q)}_{\iota,b}=b_{l_1}S^{(q)}_{\iota(l_1)}+c$ is uniform, as $x\mapsto b_{l_1}x+c$ is a bijection of $\Z/q\Z$. So $S^{(q)}_{\iota,b}$ is uniform, and it depends on $I$.
\end{proof}

\begin{lemma}\label{mp:lem:cyclic}
Let $S$ be a Gaussian datum on $D$ and $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$ as in Definition~\ref{mp:def:modpts}. For primitive $a\in V_m$ and $k\le m+1$,
\[
 \mathfrak z\bigl(L_k(a)\bigr)=G^{m+1}_{\gamma,k}\bigl(S^{(q)}_{\iota,a}\bigr)=Z^k_\gamma\bigl((S^{(q)}_{\iota,a})^{[k]}\bigr).
\]
In particular
\[
 \mathfrak z(0)=0,\qquad \mathfrak z\langle a\rangle=Z^{m+1}_\gamma(S^{(q)}_{\iota,a}).
\]
\end{lemma}

\begin{proof}
$L_k(a)$ is finitely generated, and $\mathfrak z(L_k(a))=\mathfrak z(g,j)$ for the chosen representation $L_k(a)=\sum_{l<d}L_{j_l}(g_l)$ (it exists by Lemma~\ref{mp:lem:standard}(1)). Each $g_l$ is primitive, as $g$ is invertible, so $E_l=S^{(q)}_{\iota,g_l}$ is uniform (Lemma~\ref{mp:lem:standard}(3)), and $E_l^{[0]}$ is constant, so uniform on $\Z/p^0\Z$.

By (S1),
\[
 G^{m+1}_{\gamma,0}(E_l)=Z^0_\gamma(E_l^{[0]})=0.
\]
By Lemma~\ref{rp:lem:inner}(2), $x\boxplus0=0\boxplus x=x$, so an iterated sum in which all terms but at most one vanish equals that term, or $0$. If $k=0$, all $j_l=0$ by Lemma~\ref{mp:lem:standard}(2), and
\[
 \mathfrak z(L_0(a))=0=Z^0_\gamma((S^{(q)}_{\iota,a})^{[0]}).
\]

If $k\ge1$, Lemma~\ref{mp:lem:standard}(2) gives $l_0$ and $u$, and $\mathfrak z(L_k(a))=Z^k_\gamma(E_{l_0}^{[k]})$. Put $b=g_{l_0}-ua\in p^kV_m$. Then
\[
 E_{l_0}=uS^{(q)}_{\iota,a}+S^{(q)}_{\iota,b},\qquad S^{(q)}_{\iota,b}\in p^k\Z/q\Z.
\]
Since $E\mapsto E^{[k]}$ is the reduction homomorphism $\Z/q\Z\to\Z/p^k\Z$ ($k\le m+1$),
\[
 E_{l_0}^{[k]}=\bar u\,(S^{(q)}_{\iota,a})^{[k]},\qquad \bar u\in(\Z/p^k\Z)^\times,
\]
and (S3) gives $Z^k_\gamma(E_{l_0}^{[k]})=Z^k_\gamma((S^{(q)}_{\iota,a})^{[k]})$; the latter variable is uniform by Lemma~\ref{mp:lem:standard}(3). For $k=0$, $L_0(a)=0$; for $k=m+1$, $L_{m+1}(a)=\langle a\rangle$ and $E^{[m+1]}=E$.
\end{proof}


\subsection{The module point calculus}\label{mp:sss:calc}
We define the invariance of joint data under a group action on an index set, and we state the identities of the module points of a Gaussian datum (Proposition~\ref{mp:inp:modpts}): independence of the choices, (G1), (G2), the invariance under $\Gamma_m$, the opposite points of the coordinate points, the cofinite points $\mathfrak z H_l(1)$, the splitting of $\mathfrak z(N)$, $N\in\mathcal N_l(1)$, and the centring of the module points. The construction will be applied in \S\ref{pg:sss:proj}.

They are proved in \S\ref{mp:sss:proof} from (P1)--(P6), (D1)--(D5), (S1)--(S7), the density of $(\mathfrak W',F)$ (hypothesis (DS)) and Proposition~\ref{ex:inp:dcone}, and three statements on nearest-point projections onto the cones of measurable points (Lemmas~\ref{mp:inp:pdig}, \ref{mp:inp:pind}, \ref{mp:inp:pci}, proved in \S\S\ref{pg:sss:proj}, \ref{qt:sss:quot}), which enter the upper bound for the pairings of finitely generated module points (Proposition~\ref{mp:inp:fgub}) and hence (G1), (G2), and of a statement on the joint data of points split by two opposite pairs with a common first point (Proposition~\ref{mp:inp:inv}), which enters the invariance; Lemma~\ref{mp:inp:pdig} and Proposition~\ref{mp:inp:inv} are proved in \S\ref{qt:sss:quot}.

From the centring, with the supports of the module points (Lemma~\ref{mp:lem:supp}), we derive the orthogonality of module points with disjoint index sets (Corollary~\ref{mp:cor:orth}).

For $S'\in\mathfrak L$, a finite set $\kappa$ and $c\in K^\kappa$ let $cS'=\{(c_kx)_{k\in\kappa}:x\in S'\}\in\mathcal D(\kappa)$ (the image of $S'$ under the matrix $c\in K^{\kappa\times\{1\}}$, (C1)).

\begin{definition}\label{mp:def:inv}
Let $\mathfrak W$ be a filtered space over $K$, $T$ a set with an action $(g,\tau)\mapsto g\tau$ of a group $\Gamma$, and $(x_\tau)_{\tau\in T}$ points of $\mathfrak W$. The \emph{joint data} of $(x_\tau)$ are \emph{invariant under $\Gamma$} if for all $g\in\Gamma$, finite sets $\iota,\kappa$, $t\in K^{\kappa\times\iota}$, $\tau\in T^\iota$ and $\alpha\in\R^\iota$,
\[
 \lambda\Bigl(\sum_{i\in\iota}t_{\cdot i}\,(x_{g\tau_i})_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_{i\in\iota}t_{\cdot i}\,(x_{\tau_i})_{\ge\alpha_i}\Bigr),
\]
where $t_{\cdot i}\in K^\kappa$ is the column $i$ of $t$.
\end{definition}

If $\Gamma$ acts on $\mathfrak W$ by automorphisms preserving normalized length with $g\cdot x_\tau=x_{g\tau}$, the joint data are invariant, since such automorphisms commute with matrices and sums.

For a variable $Z$ let $\mathcal K_Z$ be the set of points of $\mathfrak W'$ measurable with respect to $Z$ (Definition~\ref{ex:def:meas}). As $\mathcal G$ acts by automorphisms preserving normalized length, each $h\in\mathcal G$ is an isometry commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)); so $\mathcal K_Z$ is a closed cone (\S\ref{id:sss:proj}), and we put $P_Z=P_{\mathcal K_Z}$ (Lemma~\ref{id:lem:proj}).

If $Z'$ is a function of $Z$, then $h\cdot Z=Z$ implies $h\cdot Z'=Z'$ ($h\cdot Y=Y\circ h^{-1}$), so $\mathcal K_{Z'}\subseteq\mathcal K_Z$; if $Z$ and $Z'$ are functions of each other, then $\mathcal K_Z=\mathcal K_{Z'}$.

\begin{lemma}[Projection of digit points]\label{mp:inp:pdig}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points, $D$ a digit filtration on $\mathfrak W'$ satisfying the conclusion of Proposition~\ref{ex:inp:dcone}(a) ($m_D=m_p$, and $\Gamma_\gamma(e)$ is centred for all weight functions $\gamma$ and uniform $e$), $j\ge0$, $L:\Omega_0\to\Z/p^{j+1}\Z$ uniform, $(\gamma_i)_{i\le j}$ weight functions and $x$ a point measurable with respect to $L$ with $x\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_{(\gamma_i)_{i\le j}}(L)$. Then
\[
 \bigl\|P_{L^{[j]}}(x)\bigr\|\le\bigl\|\Delta^j_{(\gamma_i)_{i<j}}\bigl(L^{[j]}\bigr)\bigr\| .
\]
\end{lemma}

\begin{lemma}[Projections of independent sums]\label{mp:inp:pind}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points, $Z_1$, $Z_3$ independent variables, $Z$ a function of $Z_3$, $x_1$ a centred point measurable with respect to $Z_1$ and $u$ a point measurable with respect to $Z_3$. Then $P_{(Z_1,Z)}(x_1\boxplus u)=x_1\boxplus P_Z(u)$.
\end{lemma}

\begin{lemma}[Projections and conditional independence]\label{mp:inp:pci}
Let $(\mathfrak W',F)$ be a filtered space with partition points, and $Z$, $Z'$, $E$ variables such that $E$ is a function of $Z$ and
\[
 \Pr(Z=c,\,Z'=c',\,E=e)\,\Pr(E=e)=\Pr(Z=c,\,E=e)\,\Pr(Z'=c',\,E=e)\qquad\text{for all }c,c',e .
\]
Then $P_Z(u)=P_E(u)$ for every point $u$ measurable with respect to $Z'$.
\end{lemma}

\begin{proposition}[Joint data and opposites]\label{mp:inp:inv}
Let $\mathfrak W$ be a filtered space over $K$, $a,b,b'$ points of $\mathfrak W$ such that $a,b$ and $a,b'$ are opposite, $\iota=\iota_0\sqcup\iota_1$ a finite set and $(x_i)_{i\in\iota}$ points split by $(a,b)$ and by $(a,b')$. For $c\in\{b,b'\}$ put $x^c_i=x_i$ $(i\in\iota_0)$ and $x^c_i=x_i\boxplus c$ $(i\in\iota_1)$. Then for every finite set $\kappa$, $t\in K^{\kappa\times\iota}$ and $\alpha\in\R^\iota$,
\[
 \lambda\Bigl(\sum_{i\in\iota}t_{\cdot i}\,(x^b_i)_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_{i\in\iota}t_{\cdot i}\,(x^{b'}_i)_{\ge\alpha_i}\Bigr).
\]
\end{proposition}

In \cite{AAC}, Lemma~\ref{mp:inp:pdig} is derived from the closeness modulo $\Xi^{j+1}(L)$, the axioms of the digit filtration and the splitting of digit points by partition points; Lemma~\ref{mp:inp:pind} from a distance estimate for the projections of sums of points measurable with respect to variables depending on disjoint sets of factors; Lemma~\ref{mp:inp:pci} from an element of $\mathcal G$ which fixes $E$ and moves the conditional fibres of $Z'$ to a set of factors disjoint from those of $Z$; Proposition~\ref{mp:inp:inv} from an embedding of $\mathfrak W$, attached to the point $a$, into a filtered space in which the sums of subobjects split by $(a,c)$ are computed independently of the opposite $c$ of $a$.

Lemmas~\ref{mp:inp:pind} and~\ref{mp:inp:pci} are proved in \S\ref{pg:sss:proj} below, by a construction of this kind (Lemma~\ref{pg:lem:resample}) and an averaging of renamed copies (Lemma~\ref{pg:lem:avg}). Lemma~\ref{mp:inp:pdig} and Proposition~\ref{mp:inp:inv} are proved in \S\ref{qt:sss:quot} with the gradings along an opposite pair of Lemma~\ref{ex:lem:grade} in place of such an embedding.

Within the proof of Proposition~\ref{mp:inp:modpts}, Lemmas~\ref{mp:inp:pdig}, \ref{mp:inp:pind} and~\ref{mp:inp:pci} enter only the upper bound for the pairings of finitely generated module points (Proposition~\ref{mp:inp:fgub}), hence (G1), (G2); Proposition~\ref{mp:inp:inv} enters only the invariance.

\begin{proposition}[Module point calculus]\label{mp:inp:modpts}
Assume (DS) of Definition~\ref{mp:def:DS} for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$; let $m\ge0$, $q=p^{m+1}$, $\iota:\N\to\N$ an injection and $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$. Then:
\begin{enumerate}
\item[(a)] $\mathfrak z(N)$ does not depend on the choices in Definition~\ref{mp:def:modpts}, and $\mathfrak z$ is a Gaussian datum of level $m$ and variance $\kappa(\gamma,\gamma)$ on $\mathfrak W'$ (Definition~\ref{gm:def:datum});
\item[(b)] the joint data of $(\mathfrak z(N))_{N\text{ admissible}}$ are invariant under $\Gamma_m$, acting by $N\mapsto gN$;
\item[(c)] for $l\in\N$ and $j\le m+1$ there is a point $o_{l,j}$ of $\mathfrak W'$ supported on $f^{(q)}_{\iota(l)}$ such that $G^{m+1}_{\gamma,j}(S^{(q)}_{\iota,e_l})$ and $o_{l,j}$ are opposite and $G^{m+1}_{\gamma,j'}(S^{(q)}_{\iota,e_l})$ is split by $(G^{m+1}_{\gamma,j}(S^{(q)}_{\iota,e_l}),o_{l,j})$ for every $j'\le j$;
\item[(d)] $\mathfrak z\bigl(H_l(1)\bigr)=\mathrm{co}\bigl(S^{(q)}_{\iota,e_l}\bigr)\boxplus\mathrm{lam}\cdot\theta_{\{f^{(q)}_{\iota(l)}\}}$ for $l\in\N$;
\item[(e)] for $l\in\N$ and $N\in\mathcal N_l(1)$, $\mathfrak z(N)$ is split by every pair of opposite points of $\mathfrak W'$ supported on $f^{(q)}_{\iota(l)}$;
\item[(g)] for admissible $N\subseteq V_m$, $\mathfrak z(N)$ is \emph{centred}, i.e.\ $\langle\mathfrak z(N),y\rangle\le0$ for every invariant point $y$ of $\mathfrak W'$; in fact $\langle\mathfrak z(N),y\rangle=0$.
\end{enumerate}
\end{proposition}

The proof is given in \S\ref{mp:sss:proof}. Here a point $y$ of $\mathfrak W'$ is \emph{supported on} the factor $f$ if $h\cdot y=y$ for every $h\in\mathcal G$ acting through a finite set not containing $f$ (\S\ref{gm:sss:move}), and \emph{supported on} a finite set $J$ of factors if $h\cdot y=y$ for every $h\in\mathcal G$ acting through a finite set disjoint from $J$ (\S\ref{fb:ss:blocks}, paragraph \emph{Supports and renamings}).

The supports of the module points are determined by Definition~\ref{mp:def:modpts} (Lemma~\ref{mp:lem:supp}); with them, the orthogonality of module points with disjoint index sets, which completes the list, is derived from (g) of Proposition~\ref{mp:inp:modpts} in Corollary~\ref{mp:cor:orth}; we refer to it as part (f) of the module point calculus.

\begin{lemma}[Supports of module points]\label{mp:lem:supp}
Let $S$, $\gamma$, $\mathrm{lam}$, $m$, $q$, $\iota$ be as in Definition~\ref{mp:def:modpts}, for any choice of the data there. For every $N\subseteq V_m$ there is $d'\in\N$ such that $\mathfrak z_{\gamma,\mathrm{lam},m,\iota}(N)$ is supported on $I^{(q)}_\iota(d')$.
\end{lemma}

\begin{proof}
Let $d'\in\N$, $J'=I^{(q)}_\iota(d')$, and let $h\in\mathcal G$ act through a finite set $J$ with $J\cap J'=\varnothing$; then $h^{-1}$ acts through $J$ (Lemma~\ref{md:lem:G}(1)) and does not change the coordinates $\omega_f$, $f\in J'$.

For $b\in V_m$ primitive with $b_l=0$ for $l\ge d'$, $E=S^{(q)}_{\iota,b}$ depends only on $J'$, so $h\cdot E=E$; as in the proof of Lemma~\ref{mp:lem:support}(2), (S2) and (D1) give $h\cdot G^{m+1}_{\gamma,j}(E)=h\cdot Z^j_\gamma(E^{[j]})=G^{m+1}_{\gamma,j}(E)$ ($j\le m+1$) and $h\cdot\mathrm{co}(E)=\mathrm{co}(E)$.

For $d\le d'$, $h$ maps the class $\{\omega:\omega|_{\N^2\smallsetminus I}=c\}$ of $\pi^I$, $I=I^{(q)}_\iota(d)\subseteq J'$, onto the class of $c'$ with $c'|_J=h_J(c|_J)$ and $c'=c$ outside $J\cup I$; so $h\pi^I=\pi^I$, $hx_I=x_I$ and $h\cdot\theta_I=F(hx_I)=\theta_I$ by (P1). Since $h$ commutes with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), every point obtained by $\boxplus$ and $t\cdot$ from these points is fixed by $h$.

In case (1) of Definition~\ref{mp:def:modpts}, choose $d'\ge d$ with $(g_l)_{l'}=0$ for $l<d$, $l'\ge d'$; then $\mathfrak z(N)=\mathfrak z(g,j)$ is a $\boxplus$-combination of points $G^{m+1}_{\gamma,j_l}(S^{(q)}_{\iota,g_l})$ as above.

In case (2), $\mathfrak z(N\cap V_m^{<d})=\mathfrak z(g',j')$ for data $g',j',d''$ of case (1), and $\mathfrak c(d)$ is a $\boxplus$-combination of $\mathrm{co}(S^{(q)}_{\iota,e_l})$ ($l<d$) and $\mathrm{lam}\cdot\theta_{I^{(q)}_\iota(d)}$; choose $d'\ge d$ as in case (1) for $(g',j',d'')$. In case (3), $\mathfrak z(N)=0$ is fixed by every $h$.
\end{proof}

\begin{corollary}[Orthogonality, part (f)]\label{mp:cor:orth}
Assume (DS). Let $m,m'\ge0$ and $\iota,\iota'$ injections with $\iota(\N)\cap\iota'(\N)=\varnothing$. Then
\[
 \bigl\langle\mathfrak z_{\gamma,\mathrm{lam},m,\iota}(N),\mathfrak z_{\gamma,\mathrm{lam},m',\iota'}(N')\bigr\rangle=0\qquad(N\subseteq V_m,\ N'\subseteq V_{m'}\text{ admissible}).
\]
\end{corollary}

\begin{proof}
Put $q=p^{m+1}$, $q'=p^{m'+1}$. By Proposition~\ref{mp:inp:modpts}(g), $z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}(N)$ is centred; by Lemma~\ref{mp:lem:supp}, $z$ is supported on $I=I^{(q)}_\iota(d)$ and $y=\mathfrak z_{\gamma,\mathrm{lam},m',\iota'}(N')$ on $I'=I^{(q')}_{\iota'}(d')$, for some $d,d'$. As $f^{(q)}_{\iota(l)}=(q-2,\iota(l))$,
\[
 f^{(q')}_{\iota'(l')}=(q'-2,\iota'(l')),\qquad \iota(l)\ne\iota'(l'),\qquad I\cap I'=\varnothing.
\]
Since $(\mathfrak W',F)$ is dense by (DS), Theorem~\ref{fb:thm:orth} gives $\langle z,y\rangle=0$.
\end{proof}


\subsection{Projections onto cones of measurable points}\label{pg:sss:proj}
We prove Lemmas~\ref{mp:inp:pci} and~\ref{mp:inp:pind}. We use the projections of Lemma~\ref{id:lem:proj}, the supports, renamings and cones $\mathcal C_I$ of \S\ref{id:sss:supp} (Lemma~\ref{id:lem:ren}), the group $\mathcal G$ and (H2) of Lemma~\ref{md:lem:hom}, the calculus of points of Lemma~\ref{rp:lem:inner}, Lemma~\ref{ex:lem:basic}, and, for Lemma~\ref{mp:inp:pind}, (PC3) of dense spaces (Lemma~\ref{ex:inp:indep}).

The steps are: equivariance of the projections (Lemma~\ref{pg:lem:eqv}); projections of supported points (Lemma~\ref{pg:lem:supp}); projections of points measurable with respect to variables on disjoint sets of factors (Lemma~\ref{pg:lem:split}); conditional copies of a variable (Lemma~\ref{pg:lem:resample}), which give Lemma~\ref{mp:inp:pci}; a criterion for projections and the convergence of averages of points with a common projection (Lemmas~\ref{pg:lem:crit}, \ref{pg:lem:avg}), which with Lemma~\ref{mp:inp:pci} give Lemma~\ref{mp:inp:pind}.

Let $(\mathfrak W,F)$ be a filtered space with partition points (Definition~\ref{mp:def:pspace}). Every $h\in\mathcal G$ acts on the points by an isometry $y\mapsto h\cdot y$ with $h\cdot0=0$, $h\cdot(t\cdot y)=t\cdot(h\cdot y)$, $h\cdot(y\boxplus y')=h\cdot y\boxplus h\cdot y'$ and $\langle h\cdot y,h\cdot y'\rangle=\langle y,y'\rangle$ (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:metric}(5)).

For a variable $Y$, $\mathcal K_Y$ is the closed cone of the points measurable with respect to $Y$ and $P_Y=P_{\mathcal K_Y}$ (\S\ref{mp:sss:calc}); for a finite set $I$ of factors, $\mathcal C_I$ is the closed cone of the points supported on $I$ (Lemma~\ref{id:lem:ren}(3)). If $Y$ depends on $I$, then $\mathcal K_Y\subseteq\mathcal C_I$ (step \emph{Supports} of the proof of Proposition~\ref{id:prop:pc3}).

For a closed cone $\mathcal K$, a point $v$ and $y\in\mathcal K$, Lemma~\ref{id:lem:proj}(2) and $\operatorname{dist}(v,P_{\mathcal K}v)^2=\|v\|^2+\|P_{\mathcal K}v\|^2-2\langle v,P_{\mathcal K}v\rangle=\|v\|^2-\|P_{\mathcal K}v\|^2$ give
\begin{equation}\label{pg:eq:pyth}
 \operatorname{dist}(v,y)^2=\|v\|^2+\|y\|^2-2\langle v,y\rangle\ge\|v\|^2+\|y\|^2-2\langle P_{\mathcal K}v,y\rangle=\operatorname{dist}(v,P_{\mathcal K}v)^2+\operatorname{dist}(P_{\mathcal K}v,y)^2 .
\end{equation}

\begin{lemma}[Equivariance]\label{pg:lem:eqv}
Let $h,g\in\mathcal G$, $Y$ a variable, $\mathcal K$ a closed cone, $v$ a point and $S\subset\N^2$ finite.
\begin{enumerate}
\item $h\cdot\mathcal K$ is a closed cone and $P_{h\cdot\mathcal K}(h\cdot v)=h\cdot P_{\mathcal K}(v)$.
\item $h\cdot\mathcal K_Y=\mathcal K_{h\cdot Y}$; so $P_{h\cdot Y}(h\cdot v)=h\cdot P_Y(v)$, and $P_Y(h\cdot v)=h\cdot P_Y(v)$ if $h\cdot Y=Y$.
\item If $g$ and $h$ act through disjoint finite sets, then $gh=hg$.
\item If $g$ acts through a finite set $J\subseteq S$, then $g\cdot\mathcal C_S=\mathcal C_S$ and $P_{\mathcal C_S}(g\cdot v)=g\cdot P_{\mathcal C_S}(v)$. If $g$ acts through a finite set disjoint from $S$, then $g\cdot y=y$ for $y\in\mathcal C_S$ and $P_{\mathcal C_S}(g\cdot v)=P_{\mathcal C_S}(v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $y\mapsto h\cdot y$ is a bijective isometry of the points commuting with $\boxplus$ and $t\cdot$, so $h\cdot\mathcal K$ is a closed cone, $h\cdot P_{\mathcal K}(v)\in h\cdot\mathcal K$ and $\operatorname{dist}(h\cdot v,h\cdot y)=\operatorname{dist}(v,y)$ for $y\in\mathcal K$; the uniqueness in Lemma~\ref{id:lem:proj}(1) gives the identity.

(2) If $u\in\mathcal K_Y$ and $h'\cdot(h\cdot Y)=h\cdot Y$, then $(h^{-1}h'h)\cdot Y=Y$, so $h'h\cdot u=h\cdot u$; thus $h\cdot\mathcal K_Y\subseteq\mathcal K_{h\cdot Y}$. This inclusion for $h^{-1}$ and the variable $h\cdot Y$ reads $h^{-1}\cdot\mathcal K_{h\cdot Y}\subseteq\mathcal K_Y$, i.e.\ $\mathcal K_{h\cdot Y}\subseteq h\cdot\mathcal K_Y$; so equality holds. Apply (1).

(3) Let $g$, $h$ act through $J$, $B$ with $J\cap B=\varnothing$. By Lemma~\ref{md:lem:G}(1), $(g\omega)|_J=g_J(\omega|_J)$, $(h\omega)|_B=h_B(\omega|_B)$, and $g$, $h$ do not change the other coordinates. So $gh\omega$ and $hg\omega$ both have the restrictions $g_J(\omega|_J)$ to $J$, $h_B(\omega|_B)$ to $B$, and agree with $\omega$ outside $J\cup B$.

(4) Let $y\in\mathcal C_S$ and $h$ act through a finite set $B$ with $B\cap S=\varnothing$. If $J\subseteq S$, then $B\cap J=\varnothing$, and by (3) $h\cdot(g\cdot y)=g\cdot(h\cdot y)=g\cdot y$; so $g\cdot\mathcal C_S\subseteq\mathcal C_S$, and the same for $g^{-1}$ (which acts through $J$, Lemma~\ref{md:lem:G}(1)) gives equality; apply (1).

If $J\cap S=\varnothing$, then $g\cdot y=y$ by the definition of $\mathcal C_S$; so $g\cdot\mathcal C_S=\mathcal C_S$, $P_{\mathcal C_S}(v)\in\mathcal C_S$ is fixed by $g$, and (1) gives
\[
 P_{\mathcal C_S}(g\cdot v)=g\cdot P_{\mathcal C_S}(v)=P_{\mathcal C_S}(v).
\]
\end{proof}

\begin{lemma}[Projections of supported points]\label{pg:lem:supp}
Let $v$ be a point supported on a finite set $T$ and $S$ a finite set. Then $P_{\mathcal C_S}(v)=P_{\mathcal C_{S\cap T}}(v)$.
\end{lemma}

\begin{proof}
Let $\mathcal D_0=\bigcup_J\mathcal C_J$ over the finite sets $J$ with $J\cap T\subseteq S$. As $\mathcal C_J\cup\mathcal C_{J'}\subseteq\mathcal C_{J\cup J'}$ and $(J\cup J')\cap T\subseteq S$, $\mathcal D_0$ is closed under $\boxplus$ and $\vartheta\cdot$, and its closure $\mathcal K$ is a closed cone (($\Phi$1), ($\Phi$2)).

Let $r=P_{\mathcal K}(v)$, $d=\operatorname{dist}(v,r)$, and $y_k\in\mathcal C_{J_k}$ with $J_k\cap T\subseteq S$ and $\operatorname{dist}(v,y_k)\to d$. Let $h\in\mathcal G$ act through a finite set $A$ with $A\cap S\cap T=\varnothing$.

By Lemma~\ref{id:lem:ren}(2) for the set $J_k\smallsetminus T$ and $B=J_k\cup T\cup S\cup A$, there are renamings $\tau_k$ with $\tau_k(J_k\smallsetminus T)\cap(J_k\cup T\cup S\cup A)=\varnothing$, fixing the factors outside $R_k=(J_k\smallsetminus T)\cup\tau_k(J_k\smallsetminus T)$.

Then $\pi_k=\pi_{\tau_k}$ acts through $R_k$, $R_k\cap T=\varnothing$, so $\pi_k\cdot v=v$; by Lemma~\ref{id:lem:ren}(1), $\pi_k\cdot y_k\in\mathcal C_{\tau_k(J_k)}$, where
\[
 \tau_k(J_k)=(J_k\cap T)\cup\tau_k(J_k\smallsetminus T),\qquad \tau_k(J_k)\cap T=J_k\cap T\subseteq S\cap T,\qquad \tau_k(J_k)\cap A\subseteq(S\cap T\cap A)\cup\varnothing=\varnothing .
\]
Hence
\[
 \begin{gathered}
 \pi_k\cdot y_k\in\mathcal D_0,\qquad h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k,\\
 \operatorname{dist}(v,\pi_k\cdot y_k)=\operatorname{dist}(\pi_k\cdot v,\pi_k\cdot y_k)=\operatorname{dist}(v,y_k)\to d.
 \end{gathered}
\]
By Lemma~\ref{id:lem:proj}(1), $\pi_k\cdot y_k\to r$, and $h\cdot r=r$. Hence $r\in\mathcal C_{S\cap T}\subseteq\mathcal C_S\subseteq\mathcal K$, and Lemma~\ref{id:lem:proj}(3) gives $P_{\mathcal C_S}(v)=r=P_{\mathcal C_{S\cap T}}(v)$.
\end{proof}

\begin{lemma}[Disjoint variables]\label{pg:lem:split}
Let $Z$, $Y$ be variables depending on finite sets $I$, $I_1$ with $I\cap I_1=\varnothing$, and $u$ a point measurable with respect to $(Z,Y)$. Then $P_Z(u)=P_{\mathcal C_I}(u)$.
\end{lemma}

\begin{proof}
Let $r=P_{\mathcal C_I}(u)$. As $\mathcal K_Z\subseteq\mathcal C_I$, by Lemma~\ref{id:lem:proj}(3) it suffices to show $r\in\mathcal K_Z$. Let $g\in\mathcal G$ with $g\cdot Z=Z$, acting through a finite set $J$. By Lemma~\ref{id:lem:ren}(2) there is a renaming $\sigma$ with $\sigma^2=1$, $\sigma(I_1)\cap(I_1\cup I\cup J)=\varnothing$, fixing the factors outside $I_1\cup\sigma(I_1)$; $\pi=\pi_\sigma$ acts through $I_1\cup\sigma(I_1)$, which is disjoint from $I$. Then:
\begin{enumerate}
\item[(i)] $\pi\cdot Z=Z$ ($\pi^{-1}$ does not change $\omega|_I$), and $\pi\cdot Y=Y\circ\pi^{-1}$ depends on $\sigma(I_1)$, as $(\pi^{-1}\omega)_f=\omega_{\sigma(f)}$; so $u'=\pi\cdot u$ is measurable with respect to $(Z,\pi\cdot Y)$ (Lemma~\ref{pg:lem:eqv}(2)), hence supported on $I\cup\sigma(I_1)$.
\item[(ii)] $g\cdot(\pi\cdot Y)=\pi\cdot Y$, as $g$ acts through $J$ and $J\cap\sigma(I_1)=\varnothing$; with $g\cdot Z=Z$, $g\cdot u'=u'$.
\item[(iii)] $P_{\mathcal C_I}(u')=P_{\mathcal C_I}(u)=r$ by Lemma~\ref{pg:lem:eqv}(4), as $\pi$ acts through a set disjoint from $I$.
\item[(iv)] By Lemma~\ref{pg:lem:supp} with $T=I\cup\sigma(I_1)$ and $S=I\cup J$, where $S\cap T=I\cup(J\cap\sigma(I_1))=I$: $P_{\mathcal C_{I\cup J}}(u')=P_{\mathcal C_I}(u')=r$.
\end{enumerate}
By Lemma~\ref{pg:lem:eqv}(4) for $g$ and $I\cup J$, (iv) and (ii),
\[
 g\cdot r=g\cdot P_{\mathcal C_{I\cup J}}(u')=P_{\mathcal C_{I\cup J}}(g\cdot u')=P_{\mathcal C_{I\cup J}}(u')=r.
\]
So $r\in\mathcal K_Z$.
\end{proof}

For variables $C$, $A$ and values $c$, $e$ with $\Pr(A=e)>0$ write $\Pr(C=c\mid A=e)=\Pr(C=c,A=e)/\Pr(A=e)$.

\begin{lemma}[Conditional copies]\label{pg:lem:resample}
Let $B$, $C$ be variables depending on a finite set $I$, and $A=\psi\circ B$. There are $M\ge2$ and maps $\varphi_e$ from $\{0,\dots,M-1\}$ to the values of $C$, one for each value $e$ of $A$ with $\Pr(A=e)>0$, with the following property. Let $f_0,f_1,\dots$ be distinct factors with $|\Omega_{f_i}|=M$ and $f_i\notin I$, and put $C^{(i)}(\omega)=\varphi_{A(\omega)}(\omega_{f_i})$.

Then $C^{(i)}$ depends on $I\cup\{f_i\}$; $\varphi_e^{-1}(c)\ne\varnothing$ implies $\Pr(C=c,A=e)>0$, so that, if $A=\psi'\circ C$ for a map $\psi'$, then $\varphi_e^{-1}(c)\ne\varnothing\Rightarrow e=\psi'(c)$; and for $n\ge0$, values $b$ of $B$ and $c_0,\dots,c_n$ of $C$,
\begin{equation}\label{pg:eq:copies}
 \Pr\bigl(B=b,\ C^{(i)}=c_i\ (i\le n)\bigr)=\Pr(B=b)\prod_{i\le n}\Pr\bigl(C=c_i\mid A=\psi(b)\bigr)\qquad(\Pr(B=b)>0),
\end{equation}
and the left side vanishes if $\Pr(B=b)=0$.
\end{lemma}

\begin{proof}
Write $A=\bar A(\omega|_I)$, $C=\bar C(\omega|_I)$, and for the values $e$ of $A$ with $\Pr(A=e)>0$ let $N_e=|\bar A^{-1}(e)|\ge1$. Put $M=2\prod_eN_e$ and $n_{e,c}=M\,|\bar A^{-1}(e)\cap\bar C^{-1}(c)|/N_e\in\N$; then $\sum_cn_{e,c}=M$, and $n_{e,c}/M=\Pr(C=c\mid A=e)$, as $\omega|_I$ is uniform on $\Omega_I$. Choose $\varphi_e$ with $|\varphi_e^{-1}(c)|=n_{e,c}$.

If $n_{e,c}>0$, then $\Pr(C=c,A=e)=n_{e,c}\Pr(A=e)/M>0$; if moreover $A=\psi'\circ C$, then $e=\psi'(c)$ on this event. This is the second assertion. Factors of size $M$ are the $(M-2,l)$, $l\in\N$. The coordinates $\omega|_I$, $\omega_{f_0},\dots,\omega_{f_n}$ are independent and uniform, and $\{B=b\}$ is an event in $\omega|_I$ on which $A=\psi(b)$; so for $\Pr(B=b)>0$
\[
 \Pr\bigl(B=b,\ \omega_{f_i}\in\varphi_{\psi(b)}^{-1}(c_i)\ (i\le n)\bigr)=\Pr(B=b)\prod_{i\le n}\frac{n_{\psi(b),c_i}}M ,
\]
which is \eqref{pg:eq:copies}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{mp:inp:pci}]
Let $E=\psi\circ Z$, and let $I$ be a finite set on which $Z$ and $Z'$ depend. Apply Lemma~\ref{pg:lem:resample} to $(B,C,A)=(Z,Z',E)$, with one factor $f_0$, and put $Z''=C^{(0)}$ and $Y=\omega_{f_0}$. By \eqref{pg:eq:copies}, for $\Pr(Z=c)>0$ and $e=\psi(c)$, using $\Pr(Z=c)=\Pr(Z=c,E=e)$ and the hypothesis,
\[
 \Pr(Z=c,\ Z''=c')=\frac{\Pr(Z=c,E=e)\Pr(Z'=c',E=e)}{\Pr(E=e)}=\Pr(Z=c,\ Z'=c',\ E=e),
\]
which is $\Pr(Z=c,\ Z'=c')$; both sides vanish if $\Pr(Z=c)=0$. By (H2) of Lemma~\ref{md:lem:hom} there is $g\in\mathcal G$ with $g\cdot Z=Z$ and $g\cdot Z'=Z''$; then $g\cdot E=\psi\circ(g\cdot Z)=E$. By Lemma~\ref{pg:lem:eqv}(2), $g\cdot u\in\mathcal K_{Z''}$; as $Z''$ is a function of $(E,Y)$ and $(E,Y)$ a function of $(Z,Y)$, $g\cdot u\in\mathcal K_{(E,Y)}\subseteq\mathcal K_{(Z,Y)}$ (\S\ref{mp:sss:calc}). $Z$ and $E$ depend on $I$, $Y$ on $\{f_0\}$, and $f_0\notin I$.

By Lemma~\ref{pg:lem:eqv}(2) and Lemma~\ref{pg:lem:split}, applied to $(Z,Y)$ and to $(E,Y)$,
\[
 g\cdot P_Z(u)=P_Z(g\cdot u)=P_{\mathcal C_I}(g\cdot u)=P_E(g\cdot u)=g\cdot P_E(u).
\]
Applying $g^{-1}$ gives $P_Z(u)=P_E(u)$.
\end{proof}

\begin{lemma}[A criterion]\label{pg:lem:crit}
Let $\mathcal K$ be a closed cone, $v$ a point and $w\in\mathcal K$ with $\langle v,k\rangle\le\langle w,k\rangle$ for all $k\in\mathcal K$ and $\|w\|^2\le\langle v,w\rangle$. Then $P_{\mathcal K}(v)=w$.
\end{lemma}

\begin{proof}
Let $r=P_{\mathcal K}(v)$. By Lemma~\ref{id:lem:proj}(2), the hypothesis and the Cauchy--Schwarz inequality for $\langle w,r\rangle=\int uu'\,d\nu_{w,r}$ (Lemma~\ref{rp:lem:metric}(5)),
\[
 \|r\|^2=\langle v,r\rangle\le\langle w,r\rangle\le\|w\|\,\|r\|,\qquad\text{so}\qquad \|r\|\le\|w\| .
\]
By Lemma~\ref{id:lem:proj}(2), $\langle v,w\rangle\le\langle r,w\rangle$, and
\[
 \operatorname{dist}(r,w)^2=\|r\|^2+\|w\|^2-2\langle r,w\rangle\le\|r\|^2+\|w\|^2-2\langle v,w\rangle\le\|r\|^2-\|w\|^2\le0 .\qedhere
\]
\end{proof}

For points $u_0,u_1,\dots$ define the \emph{averages} $M_1=u_0$ and $M_{n+1}=\frac n{n+1}\cdot M_n\boxplus\frac1{n+1}\cdot u_n$ $(n\ge1)$.

\begin{lemma}[Averages]\label{pg:lem:avg}
Let $p$, $u_0,u_1,\dots$ be points and $\rho\ge0$ with $\operatorname{dist}(u_n,p)\le\rho$ for all $n$, and $\mathcal K_n$ $(n\ge1)$ closed cones with $p\in\mathcal K_n$, $u_i\in\mathcal K_n$ $(i<n)$ and $P_{\mathcal K_n}(u_n)=p$. Then $\operatorname{dist}(M_N,p)^2\le\rho^2/N$ for $N\ge1$; so $M_N\to p$.
\end{lemma}

\begin{proof}
$M_n$ is formed from $u_0,\dots,u_{n-1}$ by $\boxplus$ and $t\cdot$, so $M_n\in\mathcal K_n$. Put
\[
 \begin{gathered}
 a_n=\operatorname{dist}(p,M_n)^2,\qquad b_n=\operatorname{dist}(p,u_n)^2\le\rho^2,\\
 s=\frac n{n+1},\qquad t=\frac1{n+1}.
 \end{gathered}
\]
By \eqref{pg:eq:pyth} for $\mathcal K_n$, $v=u_n$, $y=M_n$: $\operatorname{dist}(M_n,u_n)^2\ge a_n+b_n$. Lemma~\ref{id:lem:geod} with $(z,a,b)=(p,M_n,u_n)$ gives
\[
 a_{n+1}\le sa_n+tb_n-st(a_n+b_n)=\frac{n^2}{(n+1)^2}\,a_n+\frac1{(n+1)^2}\,b_n,\qquad\text{i.e.}\qquad (n+1)^2a_{n+1}\le n^2a_n+b_n .
\]
With $a_1=b_0$, induction gives $N^2a_N\le\sum_{n<N}b_n\le N\rho^2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{mp:inp:pind}]
Let
\[
 Z=\psi\circ Z_3,\qquad p=P_Z(u),\qquad \mathcal K=\mathcal K_{(Z_1,Z)},\qquad v=x_1\boxplus u,\qquad w=x_1\boxplus p.
\]
The space satisfies (PC3) (Lemma~\ref{ex:inp:indep}). We verify the hypotheses of Lemma~\ref{pg:lem:crit}.

\emph{$w\in\mathcal K$.} $x_1\in\mathcal K_{Z_1}\subseteq\mathcal K$ and $p\in\mathcal K_Z\subseteq\mathcal K$, as $Z_1$, $Z$ are functions of $(Z_1,Z)$.

\emph{$\|w\|^2=\langle v,w\rangle$.} $x_1$ is centred and measurable with respect to $Z_1$, $x_1\boxplus x_1=2\cdot x_1$ is centred (Lemma~\ref{rp:lem:inner}(2), Lemma~\ref{ex:lem:basic}(3)), and $u,p\in\mathcal K_{Z_3}$. By (PC3) for $(x,x',y,y')=(x_1,x_1,u,p)$ and $(x_1,x_1,p,p)$, and Lemma~\ref{id:lem:proj}(2),
\[
 \langle v,w\rangle=\|x_1\|^2+\langle u,p\rangle=\|x_1\|^2+\|p\|^2=\langle w,w\rangle .
\]

\emph{Copies.} Let $I$ be a finite set on which $Z_1$, $Z_3$ depend, and apply Lemma~\ref{pg:lem:resample} to $(B,C,A)=((Z_1,Z_3),Z_3,Z)$, with distinct factors $f_0,f_1,\dots\notin I$; put $Z_3^{(i)}=C^{(i)}$, $T_n=(Z_3^{(0)},\dots,Z_3^{(n)})$ and $R_n=(Z,Z_3^{(0)},\dots,Z_3^{(n-1)})$.

As $A=\psi\circ C$, Lemma~\ref{pg:lem:resample} gives $\varphi_e^{-1}(c)\ne\varnothing\Rightarrow e=\psi(c)$; so $Z_3^{(i)}=c$ implies $\psi(c)=Z$, i.e.\ $\psi\circ Z_3^{(i)}=Z$. Write $q_e(c)=\Pr(Z_3=c\mid Z=e)$. Summing \eqref{pg:eq:copies} over the values of $Z_3$, with $\Pr(Z_1=b,Z_3=c)=\Pr(Z_1=b)\Pr(Z_3=c)$,
\begin{equation}\label{pg:eq:law}
 \Pr\bigl(Z_1=b,\ T_n=(c_i)_{i\le n}\bigr)=\Pr(Z_1=b)\sum_e\Pr(Z=e)\prod_{i\le n}q_e(c_i)=\Pr(Z_1=b)\Pr\bigl(T_n=(c_i)_{i\le n}\bigr),
\end{equation}
where the last identity follows by summing the first one over $b$. So (a) $Z_1$ and $T_n$ are independent; (b) by \eqref{pg:eq:law}, summed over the values $c_k$, $k\ne i$, and $\sum_e\Pr(Z=e)q_e(c)=\Pr(Z_3=c)$, the pairs $(Z_1,Z_3^{(i)})$ and $(Z_1,Z_3)$ have the same joint law; (c) summing \eqref{pg:eq:copies} over the values $b$ of $(Z_1,Z_3)$ with $\psi(b_2)=e$,
\[
 \Pr\bigl(Z=e,\ Z_3^{(i)}=c_i\ (i\le n)\bigr)=\Pr(Z=e)\prod_{i\le n}q_e(c_i),
\]
which gives $\Pr(R_n=r,\ Z_3^{(n)}=c',\ Z=e)\Pr(Z=e)=\Pr(R_n=r,\ Z=e)\Pr(Z_3^{(n)}=c',\ Z=e)$ for all $r,c',e$ (both sides vanish unless the first entry of $r$ is $e$). By (b) and (H2) of Lemma~\ref{md:lem:hom} there are $g_n\in\mathcal G$ with $g_n\cdot Z_1=Z_1$ and $g_n\cdot Z_3=Z_3^{(n)}$; then $g_n\cdot Z=\psi\circ Z_3^{(n)}=Z$. Put $u_n=g_n\cdot u\in\mathcal K_{Z_3^{(n)}}$ (Lemma~\ref{pg:lem:eqv}(2)), and let $M_N$ be the averages of $(u_n)$.

\emph{$M_N\to p$.} Let $\mathcal K_n=\mathcal K_{R_n}$ $(n\ge1)$. It contains $p\in\mathcal K_Z$ and $u_i$ $(i<n)$, as $Z$ and $Z_3^{(i)}$ are functions of $R_n$. By (c), Lemma~\ref{mp:inp:pci} applies to $(R_n,Z_3^{(n)},Z)$, and with Lemma~\ref{pg:lem:eqv}(2) and $p\in\mathcal K_Z$,
\[
 P_{\mathcal K_n}(u_n)=P_Z(u_n)=P_Z(g_n\cdot u)=g_n\cdot P_Z(u)=g_n\cdot p=p .
\]
By \eqref{pg:eq:pyth} for $y=0$,
\[
 \operatorname{dist}(u_n,p)^2=\|u_n\|^2-\|p\|^2\le\|u\|^2.
\]
Lemma~\ref{pg:lem:avg} gives $M_N\to p$.

\emph{$\langle v,k\rangle\le\langle w,k\rangle$ for $k\in\mathcal K$.} As $g_n$ fixes $Z_1$ and $(Z_1,Z)$, $g_n\cdot x_1=x_1$ and $g_n\cdot k=k$, so $\langle x_1\boxplus u_n,k\rangle=\langle g_n\cdot v,g_n\cdot k\rangle=\langle v,k\rangle$. We show $\langle x_1\boxplus M_N,k\rangle\ge\langle v,k\rangle$ by induction on $N$; for $N=1$ it is the case $n=0$.

Let $n\ge1$, $s=\frac n{n+1}$, $t=\frac1{n+1}$. The points $s\cdot x_1$, $t\cdot x_1$ and $s\cdot x_1\boxplus t\cdot x_1=x_1$ are centred and measurable with respect to $Z_1$, and $s\cdot M_n$, $t\cdot u_n$ are measurable with respect to $T_n$ (Lemma~\ref{ex:lem:basic}(2),(3), Lemma~\ref{rp:lem:inner}(2)). By (a), (PC3) and Lemma~\ref{ex:lem:basic}(1),
\[
 x_1\boxplus M_{n+1}=(s\cdot x_1\boxplus t\cdot x_1)\boxplus(s\cdot M_n\boxplus t\cdot u_n)=s\cdot(x_1\boxplus M_n)\boxplus t\cdot(x_1\boxplus u_n),
\]
and by Lemma~\ref{rp:lem:inner}(1),(3) and the induction hypothesis,
\[
 \langle k,x_1\boxplus M_{n+1}\rangle\ge s\langle k,x_1\boxplus M_n\rangle+t\langle k,x_1\boxplus u_n\rangle\ge(s+t)\langle v,k\rangle=\langle v,k\rangle .
\]
By Lemma~\ref{rp:lem:inner}(5), $\operatorname{dist}(x_1\boxplus M_N,w)\le\operatorname{dist}(M_N,p)\to0$, and $y\mapsto\langle y,k\rangle=\frac12(\|y\|^2+\|k\|^2-\operatorname{dist}(y,k)^2)$ is continuous; so $\langle w,k\rangle\ge\langle v,k\rangle$.

Lemma~\ref{pg:lem:crit} gives $P_{\mathcal K}(v)=w$.
\end{proof}


\subsection{Asymptotic quotients along a point}\label{qt:sss:quot}
We prove Lemma~\ref{mp:inp:pdig} and Proposition~\ref{mp:inp:inv}. Both rest on maps of a filtered space which fix the points split by an opposite pair and identify, approximately or exactly, the points which agree modulo the first point of the pair. For a point $\Xi$ with an opposite $\Xi'$ we use the gradings $\operatorname{gr}$ along the cells of $(\Xi,\Xi')$ of Lemma~\ref{ex:lem:grade}: they fix the points split by $(\Xi,\Xi')$ (Lemma~\ref{qt:lem:fix}) and bring points with $x\simeq_\Xi y$ arbitrarily close (Lemma~\ref{qt:lem:asym}); with an estimate for pairings (Lemma~\ref{qt:lem:pair}) this gives an inequality for the averages of \S\ref{pg:sss:proj} (Lemma~\ref{qt:lem:key}), from which Lemma~\ref{mp:inp:pdig} follows with the copies of (H2) of Lemma~\ref{md:lem:hom} and the averages of Lemmas~\ref{pg:lem:crit}, \ref{pg:lem:avg}.

For opposite pairs $(z,w)$, $(z,w')$ with a common first point of finite support we construct an automorphism preserving normalized length which maps $w$ to $w'$ and fixes the subspaces split by both pairs (Lemma~\ref{qt:lem:shear}); rounding (Lemma~\ref{op:lem:round}) and a continuity property of steps (Lemma~\ref{qt:lem:atom}) give Proposition~\ref{mp:inp:inv}.

We use the points of \S\ref{rp:sss:points}, the cells of an opposite pair (Proposition~\ref{op:prop:cells}, Lemmas~\ref{gm:lem:cells}, \ref{op:lem:grade}, \ref{op:lem:round}), the step points $\Xi_c$ and graded points $\operatorname{gr}_*x$ (Lemmas~\ref{ex:lem:steps}, \ref{ex:lem:grade}) and the asymptotic distance $d_\Xi$, $\operatorname{dist}^\Xi_t$ of Lemma~\ref{ex:inp:quot}.

Throughout, $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $K=\overline\F_p$ with lattice $\mathfrak L$, and $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$.

\begin{lemma}[Pairings]\label{qt:lem:pair}
For points $x,y,w$ of $\mathcal M$,
\[
 \langle x,w\rangle\le\|x\|\,\|w\|,\qquad \langle x,w\rangle\le\langle y,w\rangle+\operatorname{dist}(x,y)\,\|w\| .
\]
\end{lemma}

\begin{proof}
The first inequality is the Cauchy--Schwarz inequality for $\langle x,w\rangle=\int uv\,d\nu_{x,w}$ (Lemma~\ref{rp:lem:metric}(5)). Let $D=\operatorname{dist}(x,y)$ and $s>0$. By Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(v,s\cdot w)^2=\|v\|^2+s^2\|w\|^2-2s\langle v,w\rangle$ for every point $v$, and $\operatorname{dist}(x,s\cdot w)\le\|x\|+s\|w\|$. Squaring $\operatorname{dist}(y,s\cdot w)\le D+\operatorname{dist}(x,s\cdot w)$,
\[
 \|y\|^2+s^2\|w\|^2-2s\langle y,w\rangle\le D^2+2D\bigl(\|x\|+s\|w\|\bigr)+\|x\|^2+s^2\|w\|^2-2s\langle x,w\rangle ,
\]
\[
 \langle x,w\rangle-\langle y,w\rangle\le D\|w\|+\frac{D^2+2D\|x\|+\|x\|^2-\|y\|^2}{2s}\xrightarrow[s\to\infty]{}D\|w\| .\qedhere
\]
\end{proof}

\begin{lemma}[Graded points fix split points]\label{qt:lem:fix}
Let $\Xi,\Xi'$ be opposite points of $\mathcal M$, and $\beta$, $c$, $C_j$, $U_j$, $\operatorname{gr}$ as in Lemma~\ref{ex:lem:grade}. If $S\in\mathfrak L$ is split by $(\Xi,\Xi')$, then $\operatorname{gr}(S)=S$; if a point $y$ is split by $(\Xi,\Xi')$, then $\operatorname{gr}_*y=y$.
\end{lemma}

\begin{proof}
Let $0\le j\le r$. By Lemma~\ref{op:lem:round}(2) with $f=\mathrm{id}_\R$, $(\Xi,\Xi',C)$ is a torus datum; by the last assertion of Lemma~\ref{gm:lem:cells}(1) for it, $E=[\beta_j,\infty)\cap\R$ and $F=[\beta_{j+1},\infty)\cap\R$ ($E\cap F=F$, $E\smallsetminus F=I_j$),
\[
 S\cap U_j=(S\cap U_{j+1})+(S\cap C_j).
\]
Hence $(S\cap U_j)+U_{j+1}=(S\cap C_j)+U_{j+1}$, and by the modular law and $U_{j+1}\cap C_j=C(\varnothing)=0$,
\[
 G_j(S)=\bigl((S\cap C_j)+U_{j+1}\bigr)\cap C_j=(S\cap C_j)+(U_{j+1}\cap C_j)=S\cap C_j .
\]
Downward induction on $j$, starting from $U_{r+1}=0$, gives $S\cap U_j=\sum_{l\ge j}S\cap C_l$; for $j=0$ ($U_0=W$), $S=\sum_{l\le r}S\cap C_l=\operatorname{gr}(S)$. For a split point apply this to its steps.
\end{proof}

\begin{lemma}[Asymptotic quotient]\label{qt:lem:asym}
Let $\Xi,\Xi'$ be opposite points of $\mathcal M$, $N\ge1$, and $x_n,y_n$ $(n<N)$ points with $y_n$ split by $(\Xi,\Xi')$ and $x_n\simeq_\Xi y_n$. For every $\varepsilon>0$ there is a monotone map $\phi:\mathfrak L\to\mathfrak L$ with $\lambda\circ\phi=\lambda$ such that
\[
 \phi_*y_n=y_n,\qquad \operatorname{dist}(\phi_*x_n,y_n)<\varepsilon\qquad(n<N),
\]
and for every point $u$, $\|\phi_*u\|=\|u\|$ and $\langle x_n,u\rangle\le\langle y_n,\phi_*u\rangle+\varepsilon\|u\|$ $(n<N)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ex:inp:quot}(1), $\operatorname{dist}^\Xi_t(x_n,y_n)$ is nonincreasing in $t$ with limit $0$; choose $t\ge0$ with $\operatorname{dist}^\Xi_t(x_n,y_n)<\varepsilon/3$ for all $n<N$. By Lemma~\ref{ex:lem:steps}(4) for the cells of $(\Xi,\Xi')$ there are $\beta_1<\dots<\beta_r$ and $c_0<\dots<c_r$ with $t\operatorname{dist}(\Xi,\Xi_c)<\varepsilon/3$.

Let $\phi=\operatorname{gr}$ be the map of Lemma~\ref{ex:lem:grade} for these data; by its proof, $\phi$ is monotone and $\lambda\circ\phi=\lambda$, and by Lemma~\ref{ex:lem:grade}(1) $\phi_*$ preserves laws and does not increase distances. By Lemma~\ref{qt:lem:fix}, $\phi_*y_n=y_n$.

By Lemma~\ref{ex:lem:grade}(2), $\phi_*x_n$ and $\phi_*y_n$ are split by the opposite pair $(\Xi_c,\Xi_{-c})$ (Lemma~\ref{ex:lem:steps}(2)); by Lemma~\ref{ex:inp:quot}(2) for this pair, Lemma~\ref{ex:lem:grade}(3), ($\Phi$1) and ($\Phi$2),
\[
 \begin{aligned}
 \operatorname{dist}(\phi_*x_n,y_n)&=\operatorname{dist}(\phi_*x_n\boxplus t\cdot\Xi_c,\phi_*y_n\boxplus t\cdot\Xi_c)=\operatorname{dist}\bigl(\phi_*(x_n\boxplus t\cdot\Xi_c),\phi_*(y_n\boxplus t\cdot\Xi_c)\bigr)\\
 &\le\operatorname{dist}(x_n\boxplus t\cdot\Xi_c,y_n\boxplus t\cdot\Xi_c)\le\operatorname{dist}^\Xi_t(x_n,y_n)+2t\operatorname{dist}(\Xi_c,\Xi)<\varepsilon .
 \end{aligned}
\]
Let $u$ be a point. As $\phi_*$ preserves laws, $\|\phi_*u\|=\|u\|$ and $\|\phi_*x_n\|=\|x_n\|$; as $\operatorname{dist}(\phi_*x_n,\phi_*u)\le\operatorname{dist}(x_n,u)$, Lemma~\ref{rp:lem:metric}(5) gives $\langle x_n,u\rangle\le\langle\phi_*x_n,\phi_*u\rangle$, and Lemma~\ref{qt:lem:pair} gives $\langle\phi_*x_n,\phi_*u\rangle\le\langle y_n,\phi_*u\rangle+\varepsilon\|u\|$.
\end{proof}

\begin{lemma}[Averages along an opposite pair]\label{qt:lem:key}
Let $\Xi,\Xi'$ be opposite points of $\mathcal M$, $x_n,y_n$ $(n\ge0)$ points with $y_n$ split by $(\Xi,\Xi')$ and $x_n\simeq_\Xi y_n$, $u$ a point and $\kappa\in\R$ with $\langle x_n,u\rangle\ge\kappa$ for all $n$. Let $M_N$ be the averages of $(y_n)$ (defined before Lemma~\ref{pg:lem:avg}). Then $\kappa\le\|M_N\|\,\|u\|$ for $N\ge1$.
\end{lemma}

\begin{proof}
Fix $N\ge1$ and $\varepsilon>0$, and let $\phi$ be as in Lemma~\ref{qt:lem:asym} for $(x_n,y_n)_{n<N}$; put $k=\phi_*u$. Then $\langle y_n,k\rangle\ge\kappa-\varepsilon\|u\|$ for $n<N$. We show $\langle k,M_n\rangle\ge\kappa-\varepsilon\|u\|$ for $1\le n\le N$: for $n=1$, $M_1=y_0$; for $1\le n<N$, with $s=\frac n{n+1}$, $t=\frac1{n+1}$ and Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \langle k,M_{n+1}\rangle=\langle k,s\cdot M_n\boxplus t\cdot y_n\rangle\ge s\langle k,M_n\rangle+t\langle k,y_n\rangle\ge(s+t)(\kappa-\varepsilon\|u\|).
\]
By Lemma~\ref{qt:lem:pair}, $\langle k,M_N\rangle\le\|k\|\,\|M_N\|=\|u\|\,\|M_N\|$. Hence $\kappa\le\|M_N\|\,\|u\|+\varepsilon\|u\|$ for every $\varepsilon>0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{mp:inp:pdig}]
By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, $(\mathfrak W',F)$ satisfies (PC1)--(PC3), so Lemma~\ref{ex:lem:digit} applies with the hypothesis of its part (3). Put $Z=L^{[j]}$, $e=\delta_j(L)$, $\Xi=\Xi^{j+1}(L)$,
\[
 a=\Gamma_{\gamma_j}(e),\qquad b=\Delta^j_{(\gamma_i)_{i<j}}(Z),\qquad u=P_Z(x).
\]
\emph{Digit decomposition.} For $i<j$, $\delta_i(L)=\delta_i(Z)$. Let $\gamma'=(\gamma'_i)_{i\le j}$ with $\gamma'_i=\gamma_i$ $(i<j)$, $\gamma'_j=0$, and $\gamma''$ with $\gamma''_i=0$ $(i<j)$, $\gamma''_j=\gamma_j$. As $\Gamma_0(e')=0$ (Lemma~\ref{ex:lem:digit}(1)) and $0\boxplus y=y$ (Lemma~\ref{rp:lem:inner}(2)), the iterated sums give $\Delta^{j+1}_{\gamma'}(L)=b$ and $\Delta^{j+1}_{\gamma''}(L)=a$; by Lemma~\ref{ex:lem:digit}(3),
\[
 \Delta^{j+1}_{(\gamma_i)_{i\le j}}(L)=\Delta^{j+1}_{\gamma''}(L)\boxplus\Delta^{j+1}_{\gamma'}(L)=a\boxplus b,\qquad\text{so}\qquad x\simeq_\Xi a\boxplus b .
\]
By the hypothesis on $D$ and Lemma~\ref{ex:lem:digit}(1), $a$ is centred and measurable with respect to $e$; by Lemma~\ref{ex:lem:digit}(3) for $Z$ (for $j=0$, $b=0$), $b$ is measurable with respect to $Z$. As $L^{[i]}$ $(i\le j)$ is a function of $Z$, $\Xi=\boxplus_{i\le j}\eta(L^{[i]})$ is measurable with respect to $Z$ (Lemma~\ref{ex:lem:basic}(2)).

\emph{An opposite pair.} By Proposition~\ref{ex:prop:bd}(b) for $E=L$, $n=j+1$, there is a centred point $\Xi'$, supported on a finite set $J$, such that $\Xi$ is centred, $\Xi\boxplus\Xi'=0$ and every point of $\mathcal B_L$ is split by $(\Xi,\Xi')$; in particular $b=\Delta^{j+1}_{\gamma'}(L)$ is split. Let $L$ depend on the finite set $I$ of factors.

If $h\in\mathcal G$ acts through a finite set disjoint from $I$, then $h\cdot L=L\circ h^{-1}=L$, so $h\cdot\Xi=\Xi$; thus $\Xi$ is supported on $I$.

\emph{Copies.} Choose distinct $l_0,l_1,\dots$ with $f_n=f^{(p)}_{l_n}\notin I\cup J$, and put $e^{(n)}=S^{(p)}_{l_n}$, a uniform variable with values in $\F_p$ depending on $\{f_n\}$. Since $L\mapsto(Z,e)$ is a bijection $\Z/p^{j+1}\Z\to\Z/p^j\Z\times\F_p$, $(Z,e)$ is uniform, so $Z$, $e$ are independent and uniform; $Z$ and $e^{(n)}$ are independent and uniform, as they depend on disjoint sets of factors.

So $(Z,e)$ and $(Z,e^{(n)})$ have the same joint law, and (H2) of Lemma~\ref{md:lem:hom} gives $g_n\in\mathcal G$ with $g_n\cdot Z=Z$ and $g_n\cdot e=e^{(n)}$. Put
\[
 x_n=g_n\cdot x,\qquad a_n=g_n\cdot a=\Gamma_{\gamma_j}(e^{(n)}),\qquad y_n=g_n\cdot(a\boxplus b)=a_n\boxplus b ,
\]
by (D1), Lemma~\ref{rp:lem:inner}(6) and $g_n\cdot b=b$. As $g_n$ fixes $Z$, it fixes $\Xi$, $b$ and $u\in\mathcal K_Z$, and it is an isometry commuting with $\boxplus$ and $t\cdot$; so
\[
 \operatorname{dist}^\Xi_t(x_n,y_n)=\operatorname{dist}\bigl(g_n\cdot(x\boxplus t\cdot\Xi),g_n\cdot((a\boxplus b)\boxplus t\cdot\Xi)\bigr)=\operatorname{dist}^\Xi_t(x,a\boxplus b)\xrightarrow[t\to\infty]{}0,
\]
i.e.\ $x_n\simeq_\Xi y_n$, and, by Lemma~\ref{id:lem:proj}(2), $\langle x_n,u\rangle=\langle g_n\cdot x,g_n\cdot u\rangle=\langle x,u\rangle=\|u\|^2$.

\emph{Splitting.} The point $a_n$ is measurable with respect to $e^{(n)}$ (Lemma~\ref{ex:lem:digit}(1)); every $h\in\mathcal G$ acting through a finite set not containing $f_n$ fixes $e^{(n)}$, so $a_n$ is supported on $\{f_n\}$.

As $\{f_n\}\cap(I\cup J)=\varnothing$ and $\Xi$, $\Xi'$ are centred, Theorem~\ref{fb:thm:orth} gives $\langle a_n,\Xi\rangle=\langle a_n,\Xi'\rangle=0$, so $a_n$ is split by $(\Xi,\Xi')$ (Lemma~\ref{gm:lem:split}(2)), and so is $y_n=a_n\boxplus b$ (Lemma~\ref{gm:lem:split}(3)).

\emph{Averages.} Let $R_n=(Z,e^{(0)},\dots,e^{(n-1)})$ and $\mathcal K_n=\mathcal K_{R_n}$ $(n\ge1)$. As $Z$, $e^{(i)}$ are functions of $R_n$ for $i<n$, $b\in\mathcal K_n$ and $y_i=a_i\boxplus b\in\mathcal K_n$ $(i<n)$ (Lemma~\ref{ex:lem:basic}(2)).

The variables $e^{(n)}$ and $R_n$ depend on disjoint sets of factors, so they are independent. Let $k\in\mathcal K_n$. By (PC3) for $(e^{(n)},R_n)$ and $(x,x',y,y')=(a_n,0,b,k)$ ($a_n$, $0$, $a_n\boxplus0=a_n$ are centred, Lemma~\ref{ex:lem:basic}(3), Lemma~\ref{rp:lem:inner}(2)),
\[
 \langle y_n,k\rangle=\langle a_n\boxplus b,0\boxplus k\rangle=\langle a_n,0\rangle+\langle b,k\rangle=\langle b,k\rangle ,
\]
and for $k=b$, $\langle y_n,b\rangle=\|b\|^2$. By Lemma~\ref{pg:lem:crit}, $P_{\mathcal K_n}(y_n)=b$. By ($\Phi$2),
\[
 \operatorname{dist}(y_n,b)=\operatorname{dist}(a_n\boxplus b,0\boxplus b)\le\|a_n\|=\|a\|.
\]
Lemma~\ref{pg:lem:avg} with $p=b$, $\rho=\|a\|$ shows that the averages $M_N$ of $(y_n)$ converge to $b$, so $\|M_N\|\to\|b\|$.

\emph{Conclusion.} By Lemma~\ref{qt:lem:key} with $\kappa=\|u\|^2$, $\|u\|^2\le\|M_N\|\,\|u\|$ for all $N\ge1$. If $u\ne0$, then $\|u\|\le\|M_N\|\to\|b\|$. Hence
\[
 \|P_{L^{[j]}}(x)\|=\|u\|\le\|b\|.
\]
\end{proof}

\begin{lemma}[Continuity of steps]\label{qt:lem:atom}
Let $w_k\to w$ be points of $\mathcal M$ and $\alpha\in\R$ with $\operatorname{law}(w)(\{\alpha\})=0$. Then $\operatorname d(w_{k,\ge\alpha},w_{\ge\alpha})\to0$, where $w_{k,\ge\alpha}$ is the step of $w_k$.
\end{lemma}

\begin{proof}
Let $r>0$. By the triangle inequality for $\operatorname{rel}$ \eqref{eq:relrules}, ($\Phi$3) (for $(y,y',x)=(w_k,w,\alpha)$ and $(w,w_k,\alpha+r)$), Lemma~\ref{c0:lem:lambda}(2) and ($\Phi$4),
\[
 \begin{aligned}
 \operatorname{rel}(w_{k,\ge\alpha},w_{\ge\alpha})&\le\operatorname{rel}(w_{k,\ge\alpha},w_{\ge\alpha-r})+\operatorname{rel}(w_{\ge\alpha-r},w_{\ge\alpha})\le\frac{\operatorname{dist}(w_k,w)^2}{r^2}+\operatorname{law}(w)\bigl([\alpha-r,\alpha)\bigr),\\
 \operatorname{rel}(w_{\ge\alpha},w_{k,\ge\alpha})&\le\operatorname{rel}(w_{\ge\alpha},w_{\ge\alpha+r})+\operatorname{rel}(w_{\ge\alpha+r},w_{k,\ge\alpha})\le\operatorname{law}(w)\bigl([\alpha,\alpha+r)\bigr)+\frac{\operatorname{dist}(w_k,w)^2}{r^2}.
 \end{aligned}
\]
So
\[
 \limsup_k\operatorname d(w_{k,\ge\alpha},w_{\ge\alpha})\le\operatorname{law}(w)([\alpha-r,\alpha+r)),
\]
which tends to $\operatorname{law}(w)(\{\alpha\})=0$ as $r\to0$.
\end{proof}

\begin{lemma}[Exchange of opposites]\label{qt:lem:shear}
Let $R\in\N$ and $z,w,w'$ points of $\mathcal M$ such that $z,w$ and $z,w'$ are opposite and $\operatorname{law}(z)$ is carried by $Z_R=\{-R,\dots,R\}$. There is an automorphism $\Phi$ of $\mathcal M$ preserving normalized length (Definition~\ref{c0:def:filtered}(3)) such that $\Phi_*w=w'$, $\Phi(S)=S$ for every $S\in\mathfrak L$ split by $(z,w)$ and by $(z,w')$, and $\Phi_*y=y$ for every point $y$ split by both pairs.
\end{lemma}

\begin{proof}
Let $W_m=z_{\ge m}\cap w_{\ge-m}$ and $W'_m=z_{\ge m}\cap w'_{\ge-m}$ $(m\in\Z)$. By Lemma~\ref{op:lem:grade} for both pairs,
\[
 \begin{gathered}W=\bigoplus_{m\in Z_R}W_m=\bigoplus_{m\in Z_R}W'_m,\qquad z_{\ge m}=\bigoplus_{i\ge m}W_i=\bigoplus_{i\ge m}W'_i,\\ w_{\ge-m}=\bigoplus_{i\le m}W_i,\quad w'_{\ge-m}=\bigoplus_{i\le m}W'_i ,\end{gathered}
\]
so $z_{\ge m}=W_m\oplus z_{\ge m+1}=W'_m\oplus z_{\ge m+1}$. For $v\in W_m$ let $\Phi(v)\in W'_m$ be its component in $z_{\ge m}=W'_m\oplus z_{\ge m+1}$, and extend $\Phi$ linearly to $W=\bigoplus_mW_m$. Then $\Phi(v)-v\in z_{\ge m+1}$, and the map $\Psi$ defined in the same way with the roles of $W_m$, $W'_m$ exchanged satisfies $\Psi\Phi(v)=v$ for $v\in W_m$ (the $W_m$-component of $\Phi(v)=v-(v-\Phi(v))$ in $z_{\ge m}=W_m\oplus z_{\ge m+1}$ is $v$), and likewise $\Phi\Psi=\mathrm{id}$; so $\Phi$ is a linear bijection with $\Phi(W_m)=W'_m$.

\emph{$\Phi$ is an automorphism.} Let $\tau=(1,-1)\in K^{\{1\}\times\{1,2\}}$ and $\Gamma=\sum_{m\in Z_R}(W_m\oplus W'_m)\cap\tau^{-1}(z_{\ge m+1})\in\mathcal D(\{1,2\})$ (Lemma~\ref{c0:lem:lambda}(5), (C1)); the $m$-th term is the graph of $\Phi|_{W_m}$, so $\Gamma=\{(v,\Phi v):v\in W\}$.

For a finite set $\iota$ let $p_1,p_2:W^{\iota\sqcup\iota}\to W^\iota$ be the two projections and $\Gamma^\iota=\bigcap_{k\in\iota}\pi_k^{-1}\Gamma\in\mathcal D(\iota\sqcup\iota)$, with $\pi_k(v,v')=(v_k,v'_k)$; it is the graph of the coordinatewise map $\Phi^\iota$.

For $A\in\mathcal D(\iota)$,
\[
 \Phi^\iota(A)=p_2(\Gamma^\iota\cap p_1^{-1}A)\in\mathcal D(\iota).
\]
For $B\in\mathcal D(\iota\sqcup\iota)$ with $B\subseteq\Gamma^\iota$, $B\cap\ker p_i=0$, so (C5) with $B'=0$, (C3) and Lemma~\ref{c0:lem:lambda}(1) give $\lambda(p_iB)=\operatorname{rel}(B,p_i^{-1}0)=\operatorname{rel}(B,B\cap p_i^{-1}0)=\lambda(B)$; with $p_1(\Gamma^\iota\cap p_1^{-1}A)=A$ this gives $\lambda(\Phi^\iota A)=\lambda(\Gamma^\iota\cap p_1^{-1}A)=\lambda(A)$.

As $\Phi^\iota$ is a linear bijection and $\Phi^\kappa(tv)=t\Phi^\iota(v)$ for $t\in K^{\kappa\times\iota}$, the maps $A\mapsto\Phi^\iota(A)$ preserve $0$, $W^\iota$, $+$, $\cap$, images and preimages, and they are bijective with inverse given by $\Psi$. So $\Phi$ is an automorphism preserving normalized length; by Lemma~\ref{rp:lem:inner}(6), $\Phi_*$ is an isometry commuting with $\boxplus$.

\emph{Split subspaces.} Let $S\in\mathfrak L$ be split by both pairs. By Lemma~\ref{op:lem:grade}, $S=\sum_m(S\cap W_m)=\sum_m(S\cap W'_m)$, and by the uniqueness of components $S\cap z_{\ge m}=\bigoplus_{i\ge m}(S\cap W'_i)$.

For $v\in S\cap W_m\subseteq S\cap z_{\ge m}$ write $v=\sum_{i\ge m}v'_i$ with $v'_i\in S\cap W'_i$; then $\Phi(v)=v'_m\in S$. So $\Phi(S)\subseteq S$, and $\lambda(\Phi S)=\lambda(S)$ gives $\Phi(S)=S$ (Lemma~\ref{c0:lem:lambda}(3)). For split points apply this to the steps.

\emph{$\Phi_*w=w'$.} As $\operatorname{law}(w)$ and $\operatorname{law}(w')$ are carried by $Z_R$ (Lemma~\ref{op:lem:grade}), $w_{\ge a}=w_{\ge\lceil a\rceil}$ and $w'_{\ge a}=w'_{\ge\lceil a\rceil}$ (equal lengths, Lemma~\ref{c0:lem:lambda}(3)), and
\[
 \Phi(w_{\ge a})=\bigoplus_{i\le-\lceil a\rceil}\Phi(W_i)=\bigoplus_{i\le-\lceil a\rceil}W'_i=w'_{\ge a}.
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mp:inp:inv}]
For $c\in\{b,b'\}$ and a family $\alpha\in\R^\iota$ put $S^c(\alpha)=\sum_{i\in\iota}t_{\cdot i}(x^c_i)_{\ge\alpha_i}\subseteq W^\kappa$. For $A_i,B_i\in\mathfrak L$ $(i\in\iota)$, Lemma~\ref{c0:lem:lambda}(1),(4) and the rules \eqref{eq:relrules} give
\begin{equation}\label{qt:eq:lip}
 \lambda\Bigl(\sum_it_{\cdot i}A_i\Bigr)-\lambda\Bigl(\sum_it_{\cdot i}B_i\Bigr)\le\operatorname{rel}\Bigl(\sum_it_{\cdot i}A_i,\sum_it_{\cdot i}B_i\Bigr)\le\sum_i\operatorname{rel}(t_{\cdot i}A_i,t_{\cdot i}B_i)\le\sum_i\operatorname d(A_i,B_i),
\end{equation}
and the same with $A_i$, $B_i$ exchanged.

\emph{Approximation.} Let $C^c$ be the cells of $(a,c)$ and $\gamma=\operatorname{law}(a)$. For $k\ge1$ let $f_k(u)=\max(-k^2,\min(k^2,\lfloor ku\rfloor))$, and let $z_k=\mathcal P(f_k)$, $z'_{c,k}=\mathcal P(-f_k)$ be the points of Lemma~\ref{op:lem:round}(4) for $(n,n')=(a,c)$, $\delta=1/k$, $\theta=0$, $R=k^2$.

By Lemma~\ref{op:lem:round}(4), $z_{k,\ge m}=a_{\ge m/k}$ for $-k^2<m\le k^2$, $z_{k,\ge m}=W$ $(m\le-k^2)$, $z_{k,\ge m}=0$ $(m>k^2)$ for $m\in\Z$, and $z_{k,\ge s}=z_{k,\ge\lceil s\rceil}$ as $f_k$ is integer valued; so $z_k$ does not depend on $c$.

The pairs $(z_k,z'_{b,k})$, $(z_k,z'_{b',k})$ are opposite, $\operatorname{law}(z_k)$ is carried by $Z_{k^2}$, and every subspace split by $(a,c)$ is split by $(z_k,z'_{c,k})$. Put $c_k=k^{-1}\cdot z'_{c,k}=\mathcal P(-f_k/k)$ (Lemma~\ref{op:lem:round}(1)). As $c=\mathcal P(-\mathrm{id})$ and $|f_k(u)/k-u|\le1/k$ for $|u|<k$, $|f_k(u)/k-u|\le|u|$ otherwise,
\[
 \operatorname{dist}(c_k,c)^2=\int\Bigl(\frac{f_k(u)}k-u\Bigr)^2d\gamma\le\frac1{k^2}+\int_{|u|\ge k}u^2\,d\gamma\longrightarrow0 .
\]
\emph{Exact identity for $c_k$.} Let $y_i=k\cdot x_i$; its steps are those of $x_i$, so $y_i$ is split by $(z_k,z'_{b,k})$ and $(z_k,z'_{b',k})$. Let $\Phi$ be the automorphism of Lemma~\ref{qt:lem:shear} for $(z_k,z'_{b,k},z'_{b',k})$. Then
\[
 \Phi_*y_i=y_i,\qquad \Phi_*(y_i\boxplus z'_{b,k})=y_i\boxplus z'_{b',k}.
\]
By Lemma~\ref{ex:lem:basic}(1) (whose proof uses only the metric and $\boxplus$) and ($\Phi$1), $(x_i\boxplus c_k)_{\ge\alpha}=(k^{-1}\cdot(y_i\boxplus z'_{c,k}))_{\ge\alpha}=(y_i\boxplus z'_{c,k})_{\ge k\alpha}$ and $(x_i)_{\ge\alpha}=(y_i)_{\ge k\alpha}$.

As $\Phi^\kappa(t_{\cdot i}A)=t_{\cdot i}\Phi(A)$ and $\Phi^\kappa$ preserves sums and $\lambda$, the sets $S^{c}_k(\alpha)=\sum_{i\in\iota_0}t_{\cdot i}(x_i)_{\ge\alpha_i}+\sum_{i\in\iota_1}t_{\cdot i}(x_i\boxplus c_k)_{\ge\alpha_i}$ satisfy $\Phi^\kappa(S^b_k(\alpha))=S^{b'}_k(\alpha)$ and
\[
 \lambda\bigl(S^b_k(\alpha)\bigr)=\lambda\bigl(S^{b'}_k(\alpha)\bigr)\qquad(k\ge1,\ \alpha\in\R^\iota).
\]
\emph{Limit.} Let $A\subseteq\R$ be the countable set of atoms of the laws of $x_i\boxplus b$ and $x_i\boxplus b'$, $i\in\iota_1$. Let $\alpha_i\notin A$ for $i\in\iota_1$. By ($\Phi$2), $\operatorname{dist}(x_i\boxplus c_k,x_i\boxplus c)\le\operatorname{dist}(c_k,c)\to0$, so by Lemma~\ref{qt:lem:atom} and \eqref{qt:eq:lip}, $\lambda(S^c_k(\alpha))\to\lambda(S^c(\alpha))$; hence $\lambda(S^b(\alpha))=\lambda(S^{b'}(\alpha))$.

For general $\alpha$ choose $\alpha^{(l)}\uparrow\alpha$ strictly in every coordinate with $\alpha^{(l)}_i\notin A$ $(i\in\iota_1)$. For every point $y$, $y_{\ge\alpha_i}=\bigwedge_ly_{\ge\alpha^{(l)}_i}$ and $\lambda(y_{\ge\alpha^{(l)}_i})\to\lambda(y_{\ge\alpha_i})$ (Lemma~\ref{c0:lem:lambda}(6)); by \eqref{qt:eq:lip} with $A_i=(x^c_i)_{\ge\alpha^{(l)}_i}\supseteq B_i=(x^c_i)_{\ge\alpha_i}$, $\operatorname d(A_i,B_i)=\lambda(A_i)-\lambda(B_i)\to0$ (Lemma~\ref{c0:lem:lambda}(2)) and $\lambda(S^c(\alpha^{(l)}))\to\lambda(S^c(\alpha))$. So $\lambda(S^b(\alpha))=\lambda(S^{b'}(\alpha))$ for all $\alpha$.
\end{proof}


\subsection{Proof of the module point calculus}\label{mp:sss:proof}
We prove Proposition~\ref{mp:inp:modpts}. We use the measurable and centred points, the rules (PC1)--(PC3), the families on $\Z/p^n\Z$ and the domination $\preccurlyeq$ of \S\ref{ex:sss:dom} (Definitions~\ref{ex:def:meas}, \ref{ex:def:pcalc}, \ref{ex:def:dom}, Lemmas~\ref{ex:lem:basic}, \ref{ex:lem:prob}), Lemma~\ref{ex:lem:dom}, the projections of Lemma~\ref{id:lem:proj}, Lemma~\ref{ex:lem:digit}, the flat cones $\mathcal K^\circ_E$ of Proposition~\ref{ex:prop:one}(2) (written $\mathcal K_E$ there; here $\mathcal K_E$ is the closed cone of all points measurable with respect to $E$, as in \S\ref{mp:sss:calc}, and $\mathcal K^\circ_E\subseteq\mathcal K_E$), the joint flat sets of Lemma~\ref{ex:lem:joint}, Lemma~\ref{ex:lem:mass}, Proposition~\ref{ex:inp:cone}, the factor pairs $(\eta_I,\theta_I)$ of Lemmas~\ref{ex:inp:box}, \ref{ex:lem:fpair}, the orthogonality Theorem~\ref{fb:thm:orth}, and the calculus of opposite and split points (Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}, and the identities (ii), (iii) in the proof of Lemma~\ref{ex:lem:shift}).

The steps are: shift relations with multipliers (Lemma~\ref{mp:lem:rel}); joint cones of jointly uniform families (Lemma~\ref{mp:lem:flatE}); the complement points $\mathrm{co}^{(n)}$ and a positivity (Lemmas~\ref{mp:lem:co}, \ref{mp:lem:pos}); a projection inequality (Lemma~\ref{mp:lem:proj}), which gives the independence of the choices for finitely generated modules (Proposition~\ref{mp:prop:fg}) and, with Proposition~\ref{mp:inp:fgub}, (G1), (G2) for them (Proposition~\ref{mp:prop:fgG}); a criterion for opposites of points supported on a set of factors (Lemmas~\ref{mp:lem:assocI}, \ref{mp:lem:opp}); the opposite pairs $(\mathfrak z(V^{<d}_m),\mathfrak c(d))$ (Lemma~\ref{mp:lem:cd}); and a cancellation (Lemma~\ref{mp:lem:cancel}).

For the invariance (b) we realize $g\in\Gamma_m$ on $V^{<d}_m$ by an element of $\mathcal G$ (Lemma~\ref{ec:lem:homog}) and apply Proposition~\ref{mp:inp:inv}.

Throughout, assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$; let $m\ge0$, $n=m+1$, $q=p^n$, $\iota:\N\to\N$ an injection, $\kappa=\kappa(\gamma,\gamma)$, $V^{<d}=V^{<d}_m=\sum_{l<d}R_me_l$, and for $k\in\N$
\[
 S'_k=S^{(q)}_{\iota,e_k}=S^{(q)}_{\iota(k)},\qquad f_k=f^{(q)}_{\iota(k)},\qquad I(d)=I^{(q)}_\iota(d)=\{f_k:\ k<d\}.
\]
For a finite set $K\subset\N$ put $F_K=\sum_{k\in K}R_me_k$, $S'_K=(S'_k)_{k\in K}$ and $I_K=\{f_k:k\in K\}$. The variables $S'_k$ depend on the distinct single factors $f_k$ of size $q$, so $S'_K$ is uniform on $R_m^K$ and its partition is $\pi_{I_K}$; hence $\eta(S'_K)=\eta_{I_K}$, with $\eta_I=F([\pi_I])$ and $\theta_I=F(x_I)$ as in Lemma~\ref{ex:inp:box}.

By (DS), $(\mathfrak W',F)$ is dense, so (PC1)--(PC3) hold (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}). For a weight function $\gamma'$ supported in $U_p$ and $j\le n$, $G^n_{\gamma',j}$ is a centred equivariant family on $\Z/p^n\Z$ ((S2), \eqref{ex:eq:eqv}); for $g\in\Gamma_m$ and $j=(j_l)_{l<d}$ with $j_l\le n$ put $\mathfrak z_{\gamma'}(g,j)=\boxplus_{l<d}G^n_{\gamma',j_l}(S^{(q)}_{\iota,g_l})$, so $\mathfrak z(g,j)=\mathfrak z_\gamma(g,j)$.

A point measurable with respect to a variable depending on a finite set $J$ of factors is supported on $J$: if $h$ acts through a finite set disjoint from $J$, then $h^{-1}$ does not change $\omega|_J$ (Lemma~\ref{md:lem:G}(1)), so $h$ fixes the variable. We use this without comment.

\emph{Shift relations.} For families $x,y$ on $\Z/p^n\Z$ (Definition~\ref{ex:def:dom}) and $c\in\Z/p^n\Z$ write $x\preccurlyeq_cy$ if
\[
 x(E+cE')\boxplus y(E')=x(E)\boxplus y(E')\qquad\text{for all jointly uniform }(E,E');
\]
so $x\preccurlyeq_1y$ is $x\preccurlyeq y$. For jointly uniform $(E,E')$ and $c\in\Z/p^n\Z$, $(E+cE',E')$ is a bijective image of $(E,E')$, hence jointly uniform.

\begin{lemma}[Shift relations]\label{mp:lem:rel}
Let $x,y,z$ be equivariant families on $\Z/p^n\Z$ and $c,c'\in\Z/p^n\Z$.
\begin{enumerate}
\item If $x\preccurlyeq_cy$, then $x\preccurlyeq_{c\chi}y$ for every $\chi\in\Z/p^n\Z$.
\item If $y$ is centred, $x\preccurlyeq_cy$ and $y\preccurlyeq_{c'}z$, then $x\preccurlyeq_{cc'}z$.
\item For a weight function $\gamma'$ supported in $U_p$, $i,j\le n$, $e\ge0$ with $i\le j+e$ and $\chi\in\Z/p^n\Z$: $G^n_{\gamma',i}\preccurlyeq_{p^e\chi}G^n_{\gamma',j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We show $x\preccurlyeq_{cr}y$ for $r\in\N$ by induction; every $\chi$ is the image of some $r\in\N$. For $r=0$ both sides agree. For jointly uniform $(E,E')$, $(E+crE',E')$ is jointly uniform, and $x\preccurlyeq_cy$ for it and the induction hypothesis give
\[
 x(E+c(r+1)E')\boxplus y(E')=x\bigl((E+crE')+cE'\bigr)\boxplus y(E')=x(E+crE')\boxplus y(E')=x(E)\boxplus y(E').
\]

(2) This is the proof of Lemma~\ref{ex:lem:dom}(4) with $E+E'$ replaced by $E+cc'E'$. Let $(E,E')$ be jointly uniform, $Z=E'$ and $w=z(Z)$; $E$ is independent of $Z$ (Lemma~\ref{ex:lem:prob}(2)). For an admissible triple $(A,D,Z)$ (\S\ref{ex:sss:dom}), $y(D)$ is centred and measurable with respect to $D$, $D$ is independent of $(A,Z)$, and $x(A)$, $w$ are measurable with respect to $(A,Z)$; by Lemma~\ref{ex:lem:basic}(4) and Lemma~\ref{rp:lem:inner}(2),
\begin{equation}\label{mp:eq:help}
 y(D)\boxplus(x(A)\boxplus w)=(x(A)\boxplus y(D))\boxplus w=(y(D)\boxplus w)\boxplus x(A).
\end{equation}
By Lemma~\ref{ex:lem:prob}(3), $(A+cD,D,Z)$ and $(A,D+c'Z,Z)$ are admissible, and $(A,D)$, $(D,Z)$ are jointly uniform. By \eqref{mp:eq:help} for $(A+cD,D,Z)$ and $(A,D,Z)$, and $x\preccurlyeq_cy$,
\begin{equation}\label{mp:eq:m1}
 y(D)\boxplus(x(A+cD)\boxplus w)=(x(A)\boxplus y(D))\boxplus w=y(D)\boxplus(x(A)\boxplus w);
\end{equation}
by \eqref{mp:eq:help} for $(A,D+c'Z,Z)$ and $(A,D,Z)$, and $y\preccurlyeq_{c'}z$,
\begin{equation}\label{mp:eq:m2}
 y(D+c'Z)\boxplus(x(A)\boxplus w)=(y(D)\boxplus w)\boxplus x(A)=y(D)\boxplus(x(A)\boxplus w).
\end{equation}
Choose $D$ with $(E,D,Z)$ admissible (Lemma~\ref{ex:lem:prob}(4)); then $(E+cc'Z,D,Z)$, $(E+cc'Z+cD,D,Z)$ and $(E,D+c'Z,Z)$ are admissible (Lemma~\ref{ex:lem:prob}(3)). By \eqref{mp:eq:m1} for $(E+cc'Z,D,Z)$, \eqref{mp:eq:m2} for $(E+cc'Z+cD,D,Z)$, \eqref{mp:eq:m1} for $(E,D+c'Z,Z)$ and \eqref{mp:eq:m2} for $(E,D,Z)$,
\[
\begin{aligned}
 y(D)\boxplus(x(E+cc'Z)\boxplus w)&=y(D)\boxplus(x(E+cc'Z+cD)\boxplus w)\\
 &=y(D+c'Z)\boxplus\bigl(x(E+c(D+c'Z))\boxplus w\bigr)\\
 &=y(D+c'Z)\boxplus(x(E)\boxplus w)=y(D)\boxplus(x(E)\boxplus w).
\end{aligned}
\]
$D$ is independent of $(E,Z)$, $y(D)$ is centred, and $x(E+cc'Z)\boxplus w$, $x(E)\boxplus w$ are measurable with respect to $(E,Z)$; Lemma~\ref{ex:lem:basic}(4) gives $x(E+cc'E')\boxplus z(E')=x(E)\boxplus z(E')$.

(3) Induction on $e$, for all $j$. By (S4) with $i\in\{0,1\}$ (for the uniform $E$, $E'$ of a jointly uniform pair modulo $p^n$), $G^n_{\gamma',j_1}\preccurlyeq_{p^i}G^n_{\gamma',j_2}$ whenever $j_1,j_2\le n$ and $j_1\le j_2+i$. For $e=0$, $i\le j$ and (S4) with $i=0$ and (1) give the claim. Let $e\ge0$ and $i\le j+e+1$.

If $i\le j+e$, the induction hypothesis with $p\chi$ in place of $\chi$ gives $G^n_{\gamma',i}\preccurlyeq_{p^{e+1}\chi}G^n_{\gamma',j}$. Otherwise $i=j+e+1$, so $j+1\le i\le n$; the induction hypothesis for $j+1$ gives $G^n_{\gamma',i}\preccurlyeq_{p^e}G^n_{\gamma',j+1}$, (S4) with $i=1$ gives $G^n_{\gamma',j+1}\preccurlyeq_pG^n_{\gamma',j}$, and $G^n_{\gamma',j+1}$ is centred; (2) and (1) give $G^n_{\gamma',i}\preccurlyeq_{p^{e+1}\chi}G^n_{\gamma',j}$.
\end{proof}

\begin{lemma}[Joint cones]\label{mp:lem:flatE}
Let $E=(E_k)_{k<r}$ be jointly uniform with values in $\Z/p^n\Z$, and $\mathcal L_E=\{\boxplus_{k<r}x_k:\ x_k\in\mathcal K^\circ_{E_k}\}$.
\begin{enumerate}
\item $\mathcal L_E$ is a flat set of centred points measurable with respect to $E$, containing $\mathcal K^\circ_{E_k}$ ($k<r$). Two points obtained from finitely many elements of $\mathcal L_E$ by $\boxplus$ and $t\cdot$ ($t\ge0$) with the same coefficient vectors are equal (Lemma~\ref{gm:lem:flat}).
\item For $x_k,x'_k\in\mathcal K^\circ_{E_k}$: $\langle\boxplus_kx_k,\boxplus_kx'_k\rangle=\sum_k\langle x_k,x'_k\rangle$ and $(\boxplus_kx_k)\boxplus(\boxplus_kx'_k)=\boxplus_k(x_k\boxplus x'_k)$.
\item For weight functions $\gamma',\gamma''$ supported in $U_p$ and $j_k,j'_k\le n$,
\[
 \begin{gathered}\Bigl\langle\mathop{\boxplus}_kG^n_{\gamma',j_k}(E_k),\mathop{\boxplus}_kG^n_{\gamma'',j'_k}(E_k)\Bigr\rangle=\kappa(\gamma',\gamma'')\sum_k\min(j_k,j'_k),\\ \Bigl\langle\eta(E),\mathop{\boxplus}_kG^n_{\gamma',j_k}(E_k)\Bigr\rangle=\kappa_1(\gamma')\sum_kj_k .\end{gathered}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1), (2) For $k<r$, $(E_k,(E_{k+1},\dots,E_{r-1}))$ is a coordinate image of $E$, hence jointly uniform, so $E_k$ is independent of $T_{k+1}=(E_{k+1},\dots,E_{r-1})$ (Lemma~\ref{ex:lem:prob}(2)). By Proposition~\ref{ex:prop:one}(2), $\mathcal K^\circ_{E_k}$ is a flat set of centred points measurable with respect to $E_k$. Lemma~\ref{ex:lem:joint} gives (1) and (2); the last assertion of (1) is Lemma~\ref{gm:lem:flat}.

(3) $G^n_{\gamma',j}(E_k)\in\mathcal K^\circ_{E_k}$. By (2) and (S6) for the uniform $E_k$, the first pairing is $\sum_k\min(j_k,j'_k)\,\allowbreak\kappa(\gamma',\gamma'')$. If $r=0$, $E$ is constant, so $\eta(E)=0$ by (P1) and both sides of the second pairing vanish. Let $r\ge1$.

By (PC2), applied $r-1$ times to the independent $E_k$, $T_{k+1}$, and as $(E_k,T_{k+1})$ and $T_k$ define the same partition, $\eta(E)=\boxplus_k\eta(E_k)$ with $\eta(E_k)\in\mathcal K^\circ_{E_k}$; (2) and Lemma~\ref{ex:lem:mass} give the second pairing.
\end{proof}

For $1\le j\le n$ and uniform $E:\Omega_0\to\Z/p^j\Z$ put $\gamma^c=\mathrm{lam}\,\mathbb 1_p-\gamma$ and
\[
 \mathrm{co}^{(j)}(E)=Z^j_{\gamma^c}(E)\boxplus\mathrm{lam}\cdot\Delta^j_{1-\mathbb 1_p}(E),
\]
so $\mathrm{co}=\mathrm{co}^{(n)}$ in Definition~\ref{mp:def:modpts}. As $\gamma=\gamma_U$ vanishes outside $U_p$ and $\gamma\le\mathrm{lam}$, $\gamma^c$ is a weight function supported in $U_p$, $\gamma\gamma^c=\gamma\,(\mathrm{lam}-\gamma)$ and $\kappa(\gamma,\gamma)+\kappa(\gamma,\gamma^c)=\kappa(\gamma,\mathrm{lam}\,\mathbb 1_p)=\mathrm{lam}\,\kappa_1(\gamma)$.

\begin{lemma}\label{mp:lem:co}
Let $1\le j\le n$ and $E:\Omega_0\to\Z/p^j\Z$ uniform. Then $\mathrm{co}^{(j)}(E)\in\mathcal K^\circ_E$ (at level $j$), and $Z^j_\gamma(E)\boxplus\mathrm{co}^{(j)}(E)=\mathrm{lam}\cdot\eta(E)$.
\end{lemma}

\begin{proof}
$\mathcal K^\circ_E$ is the cone of $\{G^j_{\gamma',k}(E),\eta(E),\Delta^j_{\mathbb 1^c_p}(E)\}$ (Proposition~\ref{ex:prop:one}(2) at level $j$), so it contains $\mathrm{co}^{(j)}(E)$. By Lemma~\ref{gm:lem:flat} in $\mathcal K^\circ_E$, Proposition~\ref{ex:prop:one}(3) and Lemma~\ref{ex:lem:basic}(1),
\[
 Z^j_\gamma\boxplus\bigl(Z^j_{\gamma^c}\boxplus\mathrm{lam}\cdot\Delta^j_{\mathbb 1^c_p}\bigr)=\bigl(Z^j_\gamma\boxplus Z^j_{\gamma^c}\bigr)\boxplus\mathrm{lam}\cdot\Delta^j_{\mathbb 1^c_p}=\mathrm{lam}\cdot\bigl(Z^j_{\mathbb 1_p}\boxplus\Delta^j_{\mathbb 1^c_p}\bigr)=\mathrm{lam}\cdot\eta(E),
\]
all points evaluated at $E$, as $\gamma+\gamma^c=\mathrm{lam}\,\mathbb 1_p$ and $Z^j=G^j_{\cdot,j}$.
\end{proof}

\begin{lemma}[Positivity]\label{mp:lem:pos}
Let $k\ge1$ (any level, not only $k=n$), $\gamma'$ a weight function supported in $U_p$, $j\le k$, $T$ a variable, $E=\psi\circ T$ uniform with values in $\Z/p^k\Z$, and $u$ a point measurable with respect to $T$. Then $\langle G^k_{\gamma',j}(E),u\rangle\ge0$.
\end{lemma}

\begin{proof}
Put $x=G^k_{\gamma',j}$. By Lemma~\ref{ex:lem:prob}(1),(2) there is a uniform $D':\Omega_0\to\Z/p^k\Z$ independent of $T$; $(E,D')$ is jointly uniform, and $E+D'$ is uniform and independent of $T$. By (S4) with $i=0$, $j'=j$, $x(E+D')\boxplus x(D')=x(E)\boxplus x(D')$.

A centred point $c$ measurable with respect to a variable independent of $T$ has $\langle c,u\rangle=\langle c\boxplus0,0\boxplus u\rangle=\langle c,0\rangle+\langle0,u\rangle=0$ by (PC3) and Lemma~\ref{rp:lem:inner}(2); this applies to $x(E+D')$ and $x(D')$. (PC3) for the independent $D'$, $T$ with $(0,x(D'),u,x(E))$ gives $\langle u,x(D')\boxplus x(E)\rangle=\langle u,x(E)\rangle$. By Lemma~\ref{rp:lem:inner}(3),
\[
 \langle u,x(E)\rangle=\langle u,x(E+D')\boxplus x(D')\rangle\ge\langle u,x(E+D')\rangle+\langle u,x(D')\rangle=0 .\qedhere
\]
\end{proof}

\begin{lemma}[Projection inequality]\label{mp:lem:proj}
Let $\gamma'$ be a weight function supported in $U_p$, $Z=(Z_k)_{k<r}$ jointly uniform with values in $\Z/p^n\Z$, $j_k\le n$, $y=\boxplus_{k<r}G^n_{\gamma',j_k}(Z_k)$, $i\le n$, and $c\in(\Z/p^n\Z)^r$ with $c_k\in p^{\max(i-j_k,0)}\Z/p^n\Z$ $(k<r)$ such that $A=\sum_kc_kZ_k$ is uniform. Then
\[
 \bigl\langle G^n_{\gamma',i}(A),y\bigr\rangle\ge i\,\kappa(\gamma',\gamma').
\]
\end{lemma}

\begin{proof}
Let $\mathrm{lam}'=\sup\gamma'$, finite as $\gamma'$ is bounded on $[1,p)$ and vanishes outside $U_p$. By Proposition~\ref{ex:inp:cone}(C3) for $\gamma'$ and $\mathrm{lam}'$, $G^n_{\gamma',i}\preccurlyeq\eta_{\mathrm{lam}'}$. Put $x=G^n_{\gamma',i}$; $y$ is measurable with respect to $Z$ (Lemma~\ref{mp:lem:flatE}(1)).

\emph{Step 1: $x(E+A)\boxplus y=x(E)\boxplus y$ for every uniform $E$ independent of $Z$.} First let $k<r$ and $E'$ be uniform and independent of $Z$. By Lemma~\ref{mp:lem:flatE}(1), $y=G^n_{\gamma',j_k}(Z_k)\boxplus y'_k$ with $y'_k=\boxplus_{k'\ne k}G^n_{\gamma',j_{k'}}(Z_{k'})$.

The points $x(E'+c_kZ_k)$, $x(E')$ are centred and measurable with respect to $E'+c_kZ_k$, resp.\ $E'$, which are independent of $Z$ (Lemma~\ref{ex:lem:prob}(2)), and $G^n_{\gamma',j_k}(Z_k)$, $y'_k$ are measurable with respect to $Z$; $(E',Z_k)$ is jointly uniform. By Lemma~\ref{ex:lem:basic}(4) and Lemma~\ref{mp:lem:rel}(3) with $e=\max(i-j_k,0)$,
\[
 x(E'+c_kZ_k)\boxplus y=\bigl(x(E'+c_kZ_k)\boxplus G^n_{\gamma',j_k}(Z_k)\bigr)\boxplus y'_k=\bigl(x(E')\boxplus G^n_{\gamma',j_k}(Z_k)\bigr)\boxplus y'_k=x(E')\boxplus y .
\]
Now let $A_s=\sum_{k<s}c_kZ_k$. By induction on $s\le r$, $x(E+A_s)\boxplus y=x(E)\boxplus y$: for $s=0$, $A_0=0$. For $s<r$, $A_s$ is a function of $Z$ and, conditionally on $Z=z$, $E+A_s$ is the translate of the uniform $E$ by the constant $A_s(z)$; so $E+A_s$ is uniform and independent of $Z$, and the case just shown with $(E',k)=(E+A_s,s)$ and the induction hypothesis give $x(E+A_{s+1})\boxplus y=x(E+A_s)\boxplus y=x(E)\boxplus y$. For $s=r$, $A_r=A$.

\emph{Step 2.} Let $Z$ depend on the finite set $J$ of factors; choose $l$ with $f=f^{(q)}_l\notin J$ and put $E=S^{(q)}_l$. $E$ is uniform and independent of $Z$, and $\eta(E)=\eta_{\{f\}}$, as $E$ is a bijective image of $\omega_f$.

By Lemma~\ref{ex:lem:fpair}(1), $(\eta_{\{f\}},\theta_{\{f\}})$ is an opposite pair; points measurable with respect to $E$ are supported on $\{f\}$ and split by it (Lemma~\ref{ex:inp:box}); points measurable with respect to $Z$ are supported on $J$ and split by it (Lemma~\ref{ex:lem:fpair}(3)).

Put
\[
 s=x(E+A),\qquad u=x(E),\qquad x_0=x(A).
\]
By Lemma~\ref{gm:lem:split}(3), $u\boxplus y$ and $x_0$ are split by $(\eta_{\{f\}},\theta_{\{f\}})$. $(A,E)$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), so $x\preccurlyeq\eta_{\mathrm{lam}'}$ gives $s\boxplus\mathrm{lam}'\cdot\eta_{\{f\}}=x_0\boxplus\mathrm{lam}'\cdot\eta_{\{f\}}$. By (PC3) for the independent $E$, $Z$ with $(u,0,y,x_0)$, and for the independent $E+A$, $Z$ with $(s,0,0,y)$,
\[
 \langle u\boxplus y,x_0\rangle=\langle y,x_0\rangle,\qquad \langle s,y\rangle=0 .
\]
By (ii) in the proof of Lemma~\ref{ex:lem:shift}, Lemma~\ref{rp:lem:inner}(1),(3), Step 1 and (S6) for the uniform $E+A$,
\[
\begin{aligned}
 \langle y,x_0\rangle+\mathrm{lam}'\langle u\boxplus y,\eta_{\{f\}}\rangle&=\langle u\boxplus y,x_0\boxplus\mathrm{lam}'\cdot\eta_{\{f\}}\rangle=\langle u\boxplus y,s\boxplus\mathrm{lam}'\cdot\eta_{\{f\}}\rangle\\
 &\ge\langle u\boxplus y,s\rangle+\mathrm{lam}'\langle u\boxplus y,\eta_{\{f\}}\rangle,\\
 \langle u\boxplus y,s\rangle&=\langle s\boxplus y,s\rangle\ge\|s\|^2+\langle y,s\rangle=i\,\kappa(\gamma',\gamma') .
\end{aligned}
\]
Hence $\langle x_0,y\rangle\ge i\,\kappa(\gamma',\gamma')$.
\end{proof}

\begin{proposition}[Finitely generated modules]\label{mp:prop:fg}
Let $\gamma'$ be a weight function supported in $U_p$, $\kappa'=\kappa(\gamma',\gamma')$, and $N=\sum_{l<d}L_{j_l}(g_l)$, $N'=\sum_{l<d'}L_{j'_l}(g'_l)$ with $g,g'\in\Gamma_m$ and $j_l,j'_l\le n$.
\begin{enumerate}
\item $\|\mathfrak z_{\gamma'}(g,j)\|^2=\kappa'\,\ell(N)$; if $N\subseteq N'$, then $\langle\mathfrak z_{\gamma'}(g,j),\mathfrak z_{\gamma'}(g',j')\rangle\ge\kappa'\,\ell(N)$; if $N=N'$, then $\mathfrak z_{\gamma'}(g,j)=\mathfrak z_{\gamma'}(g',j')$.
\end{enumerate}
Write $\mathfrak z_{\gamma'}(N)$ for this point (Lemma~\ref{mp:lem:standard}(1)); $\mathfrak z_\gamma(N)=\mathfrak z(N)$.
\begin{enumerate}
\item[(2)] Let $K\subset\N$ be finite and $N\subseteq F_K$. There are $g\in\Gamma_m$ with $g(F_K)=F_K$ and $g_k=e_k$ $(k\notin K)$, and $j_k\le n$ $(k\in K)$, with $N=\sum_{k\in K}L_{j_k}(g_k)$; the variables $E_k=S^{(q)}_{\iota,g_k}$ $(k\in K)$ are jointly uniform functions of $S'_K$, and $\mathfrak z_{\gamma'}(N)=\boxplus_{k\in K}G^n_{\gamma',j_k}(E_k)$ (increasing order).

In particular $\mathfrak z_{\gamma'}(N)$ is centred, measurable with respect to $S'_K$ and supported on $I_K$.
\end{enumerate}
\end{proposition}

\begin{proof}
(2) The proof of Lemma~\ref{mp:lem:standard}(1), with $\bigoplus_{l<d}R_me_l$ replaced by $F_K$ and the basis $(e_k)_{k\in K}$, gives $g$ and $(j_k)_{k\in K}$. As $g$ restricts to an automorphism of $F_K$, $(S^{(q)}_{\iota,g_k})_{k\in K}$ is the image of the uniform $S'_K$ under an invertible $R_m$-linear map, hence jointly uniform, and a function of $S'_K$.

Choose $d$ with $K\subseteq\{0,\dots,d-1\}$ and put $j_l=0$ for $l<d$, $l\notin K$; then $N=\sum_{l<d}L_{j_l}(g_l)$, and the terms with $l\notin K$ of $\mathfrak z_{\gamma'}(g,j)$ vanish by (S1), so by Lemma~\ref{rp:lem:inner}(2) $\mathfrak z_{\gamma'}(g,j)=\boxplus_{k\in K}G^n_{\gamma',j_k}(E_k)$, which equals $\mathfrak z_{\gamma'}(N)$ by (1). The last assertion is Lemma~\ref{mp:lem:flatE}(1).

(1) For $h\in\Gamma_m$ and large $d_1$, $h(V^{<d_1})=V^{<d_1}$: $h$ and $h^{-1}$ fix $e_k$ for large $k$ and map the finitely many remaining $e_k$ into some $V^{<D}$. Then $(S^{(q)}_{\iota,h_k})_{k<d_1}$ is the image of the uniform $S'_{\{0,\dots,d_1-1\}}$ under an invertible $R_m$-linear map, hence jointly uniform. Choose such $d_1\ge d$ for $g$, and extend $j$ by $j_l=0$ ($d\le l<d_1$), which does not change $\mathfrak z_{\gamma'}(g,j)$ ((S1), Lemma~\ref{rp:lem:inner}(2)).

By Lemma~\ref{mp:lem:flatE}(3) and Lemma~\ref{mp:lem:standard}(1),
\[
 \|\mathfrak z_{\gamma'}(g,j)\|^2=\kappa'\sum_lj_l=\kappa'\ell(N).
\]
Let $N\subseteq N'$. Choose $d'_1\ge d'$ with $g'(V^{<d'_1})=V^{<d'_1}$ and $g_l\in V^{<d'_1}$ for $l<d$, put $j'_k=0$ for $d'\le k<d'_1$, and $Z=(Z_k)_{k<d'_1}$, $Z_k=S^{(q)}_{\iota,g'_k}$, jointly uniform; then
\[
 y=\mathfrak z_{\gamma'}(g',j')=\boxplus_{k<d'_1}G^n_{\gamma',j'_k}(Z_k).
\]

Let $l<d$, $a=g_l$, $i=j_l$. As $a\in V^{<d'_1}=g'(V^{<d'_1})$, $a=\sum_{k<d'_1}c_kg'_k$ with $c_k\in R_m$. As $L_i(a)\subseteq N\subseteq N'=\bigoplus_{k<d'_1}R_mp^{n-j'_k}g'_k$ (Lemma~\ref{mp:lem:standard}(1)) and $(g'_k)$ is a basis, $p^{n-i}c_k\in p^{n-j'_k}R_m$ for all $k$. Write $c_k=p^tw$ with $w\in R_m^\times$, $0\le t\le n$; if $i>j'_k$, then $n-i+t\ge n-j'_k$ or $n-i+t\ge n$, so $t\ge i-j'_k$ in both cases.

Hence $c_k\in p^{\max(i-j'_k,0)}R_m$. Since $b\mapsto S^{(q)}_{\iota,b}$ is $R_m$-linear, $A=\sum_kc_kZ_k=S^{(q)}_{\iota,a}$, which is uniform (Lemma~\ref{mp:lem:standard}(3)). Lemma~\ref{mp:lem:proj} gives $\langle G^n_{\gamma',j_l}(S^{(q)}_{\iota,g_l}),y\rangle\ge j_l\kappa'$. By Lemma~\ref{rp:lem:inner}(1),(3) and induction on the iterated sum,
\[
 \langle\mathfrak z_{\gamma'}(g,j),y\rangle\ge\sum_{l<d}\langle G^n_{\gamma',j_l}(S^{(q)}_{\iota,g_l}),y\rangle\ge\kappa'\sum_lj_l=\kappa'\ell(N).
\]
If $N=N'$, then by Lemma~\ref{rp:lem:metric}(5) $\operatorname{dist}(\mathfrak z_{\gamma'}(g,j),y)^2=\kappa'\ell(N)+\kappa'\ell(N)-2\langle\mathfrak z_{\gamma'}(g,j),y\rangle\le0$.
\end{proof}

By Proposition~\ref{mp:prop:fg}(1), $\mathfrak z(N)$ in case (1) of Definition~\ref{mp:def:modpts} does not depend on the choice of $g,j$; in particular $\mathfrak z(V^{<d})=\boxplus_{l<d}Z^n_\gamma(S'_l)$, and $\mathfrak z(L_k(a))$ is given by Lemma~\ref{mp:lem:cyclic}.

\emph{Projections.} For a finite submodule $N\subseteq V_m$ put $Y_N=(S^{(q)}_{\iota,b})_{b\in N}$, a variable with values in $(\Z/q\Z)^N$. If $N\subseteq N'$, then $Y_N$ is a function of $Y_{N'}$, so $\mathcal K_{Y_N}\subseteq\mathcal K_{Y_{N'}}$. For $g\in\Gamma_m$ and $j=(j_l)_{l<d}$ with $j_l\le n$, $G^n_{\gamma',j_l}(S^{(q)}_{\iota,g_l})=Z^{j_l}_{\gamma'}((S^{(q)}_{\iota,g_l})^{[j_l]})$ is measurable with respect to $(S^{(q)}_{\iota,g_l})^{[j_l]}$ by (S2), and $(S^{(q)}_{\iota,g_l})^{[j_l]}$ is a function of $p^{n-j_l}S^{(q)}_{\iota,g_l}=S^{(q)}_{\iota,p^{n-j_l}g_l}$, as $x\mapsto p^{n-j}x$ induces an injection $\Z/p^j\Z\to\Z/p^n\Z$. Hence, for finitely generated $N$,
\begin{equation}\label{mp:eq:measN}
 \mathfrak z_{\gamma'}(N)\in\mathcal K_{Y_N}.
\end{equation}

\begin{lemma}[Projection of a digit]\label{mp:lem:dproj}
Let $E:\Omega_0\to\Z/p^n\Z$ be uniform and $j+1\le n$. Then $P_{E^{[j]}}\bigl(G^n_{\gamma,j+1}(E)\bigr)=G^n_{\gamma,j}(E)$.
\end{lemma}

\begin{proof}
Put $L=E^{[j+1]}$, uniform, $x=G^n_{\gamma,j+1}(E)=Z^{j+1}_\gamma(L)$, $y=G^n_{\gamma,j}(E)$ and $P=P_{E^{[j]}}(x)$; $L^{[j]}=E^{[j]}$. For $j=0$, $y=0$ by (S1) and $\Delta^0_\gamma=0$, and the claim reads $P=0$, which follows from the display below with $\|\Delta^0_\gamma\|=0$; Lemma~\ref{ex:lem:digit}(3) is used only for $j\ge1$.

By (S2), $x\in\mathcal K_L$ and $y\in\mathcal K_{E^{[j]}}$; by (S5), $x\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_\gamma(L)$. Lemma~\ref{mp:inp:pdig} with $\gamma_i=\gamma$, Lemma~\ref{ex:lem:digit}(3) (with Proposition~\ref{ex:inp:dcone}(a), (PC2), (PC3)) and (S6) give
\[
 \|P\|^2\le\bigl\|\Delta^j_\gamma(E^{[j]})\bigr\|^2=j\kappa=\|y\|^2 .
\]
By Lemma~\ref{id:lem:proj}(2) and (S6), $j\kappa=\langle x,y\rangle\le\langle P,y\rangle$. By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(P,y)^2=\|P\|^2+\|y\|^2-2\langle P,y\rangle\le0$.
\end{proof}

\begin{lemma}[One digit step]\label{mp:lem:step}
Let $g\in\Gamma_m$, $j=(j_k)_{k<d}$ with $j_k\le n$, $l<d$ with $j_l\le m$, $j'=(j_k+\delta_{kl})_{k<d}$ and $B=\sum_{k<d}L_{j_k}(g_k)$. Then $P_{Y_B}\bigl(\mathfrak z(g,j')\bigr)=\mathfrak z(g,j)$.
\end{lemma}

\begin{proof}
Put $E_k=S^{(q)}_{\iota,g_k}$; $(E_k)_{k<d}$ is jointly uniform (proof of Proposition~\ref{mp:prop:fg}(1)). Put
\[
 W=(E_k^{[j_k]})_{k<d},\qquad Z_1=(E_k^{[j_k]})_{k\ne l},\qquad Z=E_l^{[j_l]}.
\]
For $b=\sum_kr_kp^{n-j_k}g_k\in B$, $S^{(q)}_{\iota,b}=\sum_kr_kp^{n-j_k}E_k$ is a function of $W$; conversely $E_k^{[j_k]}$ is a function of $S^{(q)}_{\iota,p^{n-j_k}g_k}$, a coordinate of $Y_B$.

Hence $\mathcal K_{Y_B}=\mathcal K_W=\mathcal K_{(Z_1,Z)}$. $E_l$ is independent of $(E_k)_{k\ne l}$ (Lemma~\ref{ex:lem:prob}(2)), hence of $Z_1$, and $Z$ is a function of $E_l$. Let $x_1=\boxplus_{k\ne l}G^n_{\gamma,j_k}(E_k)$ (increasing order); by (S2) and Lemma~\ref{mp:lem:flatE}(1), $x_1$ is centred and measurable with respect to $Z_1$, and $\mathfrak z(g,j')=x_1\boxplus G^n_{\gamma,j_l+1}(E_l)$, $\mathfrak z(g,j)=x_1\boxplus G^n_{\gamma,j_l}(E_l)$.

By Lemma~\ref{mp:inp:pind} with $Z_3=E_l$, $u=G^n_{\gamma,j_l+1}(E_l)$, and Lemma~\ref{mp:lem:dproj},
\[
 P_{Y_B}\bigl(\mathfrak z(g,j')\bigr)=x_1\boxplus P_{E_l^{[j_l]}}\bigl(G^n_{\gamma,j_l+1}(E_l)\bigr)=x_1\boxplus G^n_{\gamma,j_l}(E_l)=\mathfrak z(g,j).\qedhere
\]
\end{proof}

\begin{lemma}[Chains]\label{mp:lem:chain}
Let $N\subseteq N'\subseteq V_m$ be finitely generated. There are submodules $N=B_0\subset B_1\subset\dots\subset B_r=N'$ such that for every $s<r$ there are $g\in\Gamma_m$, $d$, $j=(j_k)_{k<d}$ and $l<d$ as in Lemma~\ref{mp:lem:step} with $B_s=\sum_{k<d}L_{j_k}(g_k)$ and $B_{s+1}=\sum_{k<d}L_{j_k+\delta_{kl}}(g_k)$.
\end{lemma}

\begin{proof}
Induction on $\ell(N')-\ell(N)$; for $N=N'$ take $r=0$. Let $N\subsetneq N'$, and $B$ a maximal proper submodule of the finite module $N'$ with $N\subseteq B$. As $R_m$ is local with maximal ideal $pR_m$, $N'/B\cong\F_p$; let $\phi:N'\to\F_p$ be the quotient map. By Lemma~\ref{mp:lem:standard}(1), $N'=\bigoplus_{k<d}R_mh_k$ with $h_k=p^{n-j'_k}g_k$, $g\in\Gamma_m$, $j'_k\le n$.

Let $T=\{k:\phi(h_k)\ne0\}\ne\varnothing$ and $l\in T$ with $j'_l$ minimal on $T$; $j'_l\ge1$, as $h_l\ne0$. For $k\in T\smallsetminus\{l\}$ choose $c_k\in\Z$ with $\phi(h_k)=c_k\phi(h_l)$ and put $g''_k=g_k-c_kp^{j'_k-j'_l}g_l$; put $g''_k=g_k$ otherwise.

Then $g''\in\Gamma_m$ (a unipotent change of the basis vectors $g_k$, $k<d$), $p^{n-j'_k}g''_k=h_k-c_kh_l$ for $k\in T\smallsetminus\{l\}$, so $N'=\sum_kL_{j'_k}(g''_k)$, and $\phi(p^{n-j'_k}g''_k)=0$ for $k\ne l$, $\phi(ph_l)=0$. Hence, with $j_k=j'_k-\delta_{kl}$,
\[
 B'=\sum_{k<d}L_{j_k}(g''_k)\subseteq B,\qquad \ell(B')=\ell(N')-1=\ell(B)
\]
(Lemma~\ref{mp:lem:standard}(1)), so $B=B'$ and $j_l=j'_l-1\le m$. As $N\subseteq B$ and $\ell(B)-\ell(N)=\ell(N')-\ell(N)-1$, the induction hypothesis gives $N=B_0\subset\dots\subset B_{r-1}=B$ with the required data for $s<r-1$; with $B_r=N'$ and $(g'',d,j,l)$ for $s=r-1$ (so $B_{r-1}=\sum_kL_{j_k}(g''_k)$, $B_r=\sum_kL_{j_k+\delta_{kl}}(g''_k)$, $j_k\le n$, $j_l\le m$), this is the chain for $N\subseteq N'$.
\end{proof}

\begin{lemma}[Conditional independence]\label{mp:lem:ci}
Let $N,N'\subseteq V_m$ be finitely generated and $M=N\cap N'$. Then $Y_M$ is a function of $Y_N$, and for all $c,c',e$,
\[
 \Pr(Y_N=c,\,Y_{N'}=c',\,Y_M=e)\,\Pr(Y_M=e)=\Pr(Y_N=c,\,Y_M=e)\,\Pr(Y_{N'}=c',\,Y_M=e).
\]
\end{lemma}

\begin{proof}
$Y_M$ is a coordinate projection of $Y_N$. Choose $d$ with $N+N'\subseteq V^{<d}$; $X=(S'_k)_{k<d}$ is uniform on $G=R_m^d$, and $Y_A=(\langle b,X\rangle)_{b\in A}$ with $\langle b,x\rangle=\sum_kb_kx_k$ for $A\subseteq V^{<d}$. Put $A^\perp=\{x\in G:\langle b,x\rangle=0\ (b\in A)\}$, and define $\mathcal A^\perp\subseteq V^{<d}$ for submodules $\mathcal A\subseteq G$ in the same way.

By the proof of Lemma~\ref{mp:lem:standard}(1), $A=\bigoplus_kR_mp^{c_k}b_k$ for a basis $(b_k)$ of $V^{<d}$; with the dual basis $(b^*_k)$ of $G$, $A^\perp=\bigoplus_kR_mp^{n-c_k}b^*_k$. Hence
\[
 |A^\perp|=|G|/|A|,\qquad (A^\perp)^\perp=A,
\]
and the same holds for submodules $\mathcal A\subseteq G$: the proof of Lemma~\ref{mp:lem:standard}(1), applied in $G=R_m^d$, gives $\mathcal A=\bigoplus_kR_mp^{c_k}b^*_k$ for a basis $(b^*_k)$ of $G$; with the dual basis $(b_k)$ of $V^{<d}$, $\mathcal A^\perp=\bigoplus_kR_mp^{n-c_k}b_k$, as $\langle p^{c_k}b_k^*,\sum_iy_ib_i\rangle=p^{c_k}y_k=0\iff y_k\in p^{n-c_k}R_m$.

As $(\mathcal X+\mathcal Y)^\perp=\mathcal X^\perp\cap\mathcal Y^\perp$,
\[
 (N^\perp+N'^\perp)^\perp=N\cap N'=M,\qquad N^\perp+N'^\perp=M^\perp.
\]
The fibres of $Y_A$ are the cosets of $A^\perp$. Put $\mathcal A=N^\perp$, $\mathcal B=N'^\perp$. If $\{Y_N=c,Y_M=e\}$ and $\{Y_{N'}=c',Y_M=e\}$ are nonempty, they are cosets $x+\mathcal A$, $y+\mathcal B$ in the same coset of $\mathcal A+\mathcal B=M^\perp$; so $x-y=a+b$ ($a\in\mathcal A$, $b\in\mathcal B$), $(x+\mathcal A)\cap(y+\mathcal B)=x-a+\mathcal A\cap\mathcal B$, and both sides equal
\[
 \frac{|\mathcal A\cap\mathcal B|\,|\mathcal A+\mathcal B|}{|G|^2}=\frac{|\mathcal A|\,|\mathcal B|}{|G|^2}.
\]
Otherwise both sides vanish.
\end{proof}

\begin{proposition}[Upper bound for finitely generated modules]\label{mp:inp:fgub}
Let $N\subseteq N'\subseteq V_m$ be finitely generated.
\begin{enumerate}
\item $\langle\mathfrak zN',u\rangle\le\langle\mathfrak zN,u\rangle$ for $u\in\mathcal K_{Y_N}$.
\item $\langle\mathfrak zN,\mathfrak zN'\rangle=\kappa\,\ell(N)$ and $P_{Y_N}(\mathfrak zN')=\mathfrak zN$.
\item For $g,g'\in\Gamma_m$, $j=(j_l)_{l<d}$, $j'=(j'_l)_{l<d'}$ with entries $\le n$, $N_1=\sum_{l<d}L_{j_l}(g_l)$ and $N_2=\sum_{l<d'}L_{j'_l}(g'_l)$,
\[
 \bigl\langle\mathfrak z(g,j),\mathfrak z(g',j')\bigr\rangle\le\kappa\,\ell(N_1\cap N_2).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Take the chain of Lemma~\ref{mp:lem:chain}. For $s<r$, $u\in\mathcal K_{Y_N}\subseteq\mathcal K_{Y_{B_s}}$; by Lemma~\ref{id:lem:proj}(2), Lemma~\ref{mp:lem:step} and Proposition~\ref{mp:prop:fg}(1), $\langle\mathfrak zB_{s+1},u\rangle\le\langle P_{Y_{B_s}}(\mathfrak zB_{s+1}),u\rangle=\langle\mathfrak zB_s,u\rangle$. Induction on $s$.

(2) By (1) with $u=\mathfrak zN$ (\eqref{mp:eq:measN}) and Proposition~\ref{mp:prop:fg}(1), $\kappa\ell(N)\le\langle\mathfrak zN,\mathfrak zN'\rangle\le\|\mathfrak zN\|^2=\kappa\ell(N)$. Put $P=P_{Y_N}(\mathfrak zN')\in\mathcal K_{Y_N}$.

By Lemma~\ref{id:lem:proj}(2) and (1) with $u=P$, $\|P\|^2=\langle\mathfrak zN',P\rangle\le\langle\mathfrak zN,P\rangle$; by Lemma~\ref{id:lem:proj}(2) with $y=\mathfrak zN$, $\kappa\ell(N)=\langle\mathfrak zN',\mathfrak zN\rangle\le\langle P,\mathfrak zN\rangle$. By Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(P,\mathfrak zN)^2=\|P\|^2+\kappa\ell(N)-2\langle P,\mathfrak zN\rangle\le\kappa\ell(N)-\langle P,\mathfrak zN\rangle\le0 .
\]

(3) $\mathfrak z(g,j)=\mathfrak zN_1$, $\mathfrak z(g',j')=\mathfrak zN_2$ (Proposition~\ref{mp:prop:fg}(1)). Let $M=N_1\cap N_2$. The variables $Y_{N_1}$, $Y_{N_2}$, $Y_M$ satisfy the hypotheses of Lemma~\ref{mp:inp:pci} (Lemma~\ref{mp:lem:ci}), and $\mathfrak zN_2\in\mathcal K_{Y_{N_2}}$; by Lemma~\ref{mp:inp:pci} and (2) for $M\subseteq N_2$,
\[
 P_{Y_{N_1}}(\mathfrak zN_2)=P_{Y_M}(\mathfrak zN_2)=\mathfrak zM.
\]
By Lemma~\ref{id:lem:proj}(2) with $y=\mathfrak zN_1\in\mathcal K_{Y_{N_1}}$ and (2) for $M\subseteq N_1$,
\[
 \langle\mathfrak zN_2,\mathfrak zN_1\rangle\le\langle\mathfrak zM,\mathfrak zN_1\rangle=\kappa\,\ell(M).\qedhere
\]
\end{proof}

\begin{proposition}[(G1), (G2) for finitely generated modules]\label{mp:prop:fgG}
For finitely generated $N,N'\subseteq V_m$,
\[
 \langle\mathfrak zN,\mathfrak zN'\rangle=\kappa\,\ell(N\cap N'),\qquad \mathfrak zN\boxplus\mathfrak zN'=\mathfrak z(N+N')\boxplus\mathfrak z(N\cap N').
\]
\end{proposition}

\begin{proof}
For finitely generated $A\subseteq B$, $\langle\mathfrak zA,\mathfrak zB\rangle=\kappa\ell(A)$ by Proposition~\ref{mp:inp:fgub}(2). Put $s=N+N'$, $i=N\cap N'$ (finitely generated), $P=\langle\mathfrak zN,\mathfrak zN'\rangle\le\kappa\ell(i)$ (Proposition~\ref{mp:inp:fgub}(3)), $X=\mathfrak zs\boxplus\mathfrak zi$, $Y=\mathfrak zN\boxplus\mathfrak zN'$. By Lemma~\ref{rp:lem:inner}(1),(3) and Proposition~\ref{mp:prop:fg}(1),
\[
 \|X\|^2=\kappa\ell(s)+\kappa\ell(i)+2\kappa\ell(i),\qquad \|Y\|^2=\kappa\ell(N)+\kappa\ell(N')+2P,
\]
\[
 \langle X,Y\rangle\ge\langle X,\mathfrak zN\rangle+\langle X,\mathfrak zN'\rangle\ge\kappa\bigl(\ell(N)+\ell(i)\bigr)+\kappa\bigl(\ell(N')+\ell(i)\bigr).
\]
As $|s|\,|i|=|N|\,|N'|$, $\ell(s)+\ell(i)=\ell(N)+\ell(N')$, and
\[
 0\le\operatorname{dist}(X,Y)^2=\|X\|^2+\|Y\|^2-2\langle X,Y\rangle\le2\bigl(P-\kappa\ell(i)\bigr)\le0 .
\]
Hence $P=\kappa\ell(i)$ and $X=Y$.
\end{proof}

\begin{lemma}[Factor pairs and associativity]\label{mp:lem:assocI}
Let $I,J$ be disjoint finite sets of factors and $t\ge0$.
\begin{enumerate}
\item $(t\cdot\eta_I,t\cdot\theta_I)$ is an opposite pair, and every point supported on $I$, and every point supported on a finite set disjoint from $I$, is split by it.
\item For points $x,y$ supported on $I$, $x\boxplus(y\boxplus t\cdot\theta_I)=(x\boxplus y)\boxplus t\cdot\theta_I$.
\item For points $Q,P$ supported on $I$, $(Q\boxplus t\cdot\eta_J)\boxplus(t\cdot\theta_J\boxplus P)=Q\boxplus P$.
\item If $Q,S$ are opposite, centred and supported on $I$, and $R,T$ are supported on $J$, then $(Q\boxplus R)\boxplus(S\boxplus T)=R\boxplus T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $t\cdot\eta_I\boxplus t\cdot\theta_I=t\cdot(\eta_I\boxplus\theta_I)=0$ (Lemma~\ref{ex:lem:basic}(1), Lemma~\ref{ex:lem:fpair}(1)). Points of the two kinds are split by $(\eta_I,\theta_I)$ (Lemma~\ref{ex:inp:box}, Lemma~\ref{ex:lem:fpair}(3)), hence by the scaled pair ((i) in the proof of Lemma~\ref{ex:lem:shift}).

(2) Lemma~\ref{gm:lem:assoc} for the pair $(t\cdot\theta_I,t\cdot\eta_I)$, with (1).

(3) Put $a=t\cdot\eta_J$, $a'=t\cdot\theta_J$; by (1) for $J$, $Q$, $P$ are split by $(a,a')$, and so are $Q\boxplus a$, $P\boxplus Q$ (Lemma~\ref{gm:lem:split}(3)). By Lemma~\ref{gm:lem:assoc} for $(a',a)$ and for $(a,a')$, Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4),
\[
 (Q\boxplus a)\boxplus(P\boxplus a')=\bigl((Q\boxplus a)\boxplus P\bigr)\boxplus a'=\bigl((P\boxplus Q)\boxplus a\bigr)\boxplus a'=P\boxplus Q .
\]

(4) By Theorem~\ref{fb:thm:orth}, $\langle R,Q\rangle=\langle R,S\rangle=\langle T,Q\rangle=\langle T,S\rangle=0$, so $R$, $T$ are split by $(Q,S)$ (Lemma~\ref{gm:lem:split}(2)), and so are $u=R\boxplus T$ and $R\boxplus Q$ (Lemma~\ref{gm:lem:split}(3)). By Lemma~\ref{gm:lem:assoc} for the pairs $(S,Q)$, $(Q,S)$, $(S,Q)$ and Lemma~\ref{rp:lem:inner}(2),
\[
 (R\boxplus Q)\boxplus(T\boxplus S)=\bigl((R\boxplus Q)\boxplus T\bigr)\boxplus S=\bigl((T\boxplus R)\boxplus Q\bigr)\boxplus S=u\boxplus(Q\boxplus S)=u .\qedhere
\]
\end{proof}

\begin{lemma}[Opposites of supported points]\label{mp:lem:opp}
Let $I$ be a finite set of factors, $\varrho\ge0$, and $x$, $w$ points supported on $I$ with $w$ centred and $x\boxplus w=\varrho\cdot\eta_I$. Put $w'=w\boxplus\varrho\cdot\theta_I$. Then $x$ and $w'$ are opposite, $w'$ is centred and supported on $I$, and every point $u$ supported on $I$ with $\varrho\langle u,\eta_I\rangle\le\langle u,x\rangle+\langle u,w\rangle$ is split by $(x,w')$.
\end{lemma}

\begin{proof}
By Lemma~\ref{mp:lem:assocI}(2),
\[
 x\boxplus w'=(x\boxplus w)\boxplus\varrho\cdot\theta_I=\varrho\cdot\eta_I\boxplus\varrho\cdot\theta_I=0.
\]
 $w$ and $\theta_I$ are supported on $I$ (Lemma~\ref{ex:lem:fpair}(1)), hence so is $w'$ (Lemma~\ref{rp:lem:inner}(6)). Let $u$ be supported on $I$; $u$ and $w$ are split by $(\eta_I,\theta_I)$ (Lemma~\ref{ex:inp:box}), so by (ii) in the proof of Lemma~\ref{ex:lem:shift} and Lemma~\ref{gm:lem:split}(2),
\[
 \langle u,w'\rangle=\langle u,w\rangle+\varrho\langle u,\theta_I\rangle=\langle u,w\rangle-\varrho\langle u,\eta_I\rangle .
\]
An invariant point $u$ is supported on $I$ and has $\langle u,w\rangle\le0$, $\langle u,\theta_I\rangle\le0$ (Lemma~\ref{ex:lem:fpair}(1)); so $w'$ is centred. Under the inequality, $\langle u,x\rangle+\langle u,w'\rangle\ge0$; by Lemma~\ref{gm:lem:split}(2) for the opposite pair $(x,w')$ the sum is $\le0$, hence $0$, and $u$ is split.
\end{proof}

For $d\in\N$ put $n_d=\mathfrak z(V^{<d})=\boxplus_{l<d}Z^n_\gamma(S'_l)$ and $w_d=\boxplus_{l<d}\mathrm{co}(S'_l)$, so $\mathfrak c(d)=w_d\boxplus\mathrm{lam}\cdot\theta_{I(d)}$.

\begin{lemma}[The opposite pairs $(n_d,\mathfrak c(d))$]\label{mp:lem:cd}
Let $d\in\N$.
\begin{enumerate}
\item $n_d\boxplus w_d=\mathrm{lam}\cdot\eta_{I(d)}$.
\item $n_d$ and $\mathfrak c(d)$ are opposite; $n_d$, $w_d$, $\mathfrak c(d)$ are centred and supported on $I(d)$.
\item For finitely generated $N\subseteq V^{<d}$, $\mathfrak zN$ is split by $(n_d,\mathfrak c(d))$, and $\langle\mathfrak zN,n_d\rangle=-\langle\mathfrak zN,\mathfrak c(d)\rangle=\kappa\,\ell(N)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $d=0$: $n_0=w_0=0$, $\eta_\varnothing=F([\pi_\varnothing])=F(0)=0$ and $\theta_\varnothing$ is opposite to $\eta_\varnothing=0$, so $\mathfrak c(0)=0\boxplus\mathrm{lam}\cdot\theta_\varnothing=0$; all assertions hold, with $N=0$ in (3). Let $d\ge1$, $K=\{0,\dots,d-1\}$; $S'_K$ is jointly uniform.

(1) $Z^n_\gamma(S'_l),\mathrm{co}(S'_l)\in\mathcal K^\circ_{S'_l}$ (Lemma~\ref{mp:lem:co}). By Lemma~\ref{mp:lem:flatE}(2), Lemma~\ref{mp:lem:co}, Lemma~\ref{ex:lem:basic}(1) and Lemma~\ref{mp:lem:flatE}(3) (proof),
\[
 n_d\boxplus w_d=\mathop{\boxplus}_{l<d}\bigl(Z^n_\gamma(S'_l)\boxplus\mathrm{co}(S'_l)\bigr)=\mathrm{lam}\cdot\mathop{\boxplus}_{l<d}\eta(S'_l)=\mathrm{lam}\cdot\eta(S'_K)=\mathrm{lam}\cdot\eta_{I(d)} .
\]

(2) $n_d,w_d\in\mathcal L_{S'_K}$ are centred and measurable with respect to $S'_K$, hence supported on $I(d)$ (Lemma~\ref{mp:lem:flatE}(1)). Lemma~\ref{mp:lem:opp} with $(I,x,w,\varrho)=(I(d),n_d,w_d,\mathrm{lam})$ gives (2).

(3) By Proposition~\ref{mp:prop:fg}(2) with $K$, $N=\sum_{k<d}L_{j_k}(g_k)$ with $g(V^{<d})=V^{<d}$, and $E=(E_k)_{k<d}$, $E_k=S^{(q)}_{\iota,g_k}$, is jointly uniform with the partition of $S'_K$, so $\eta(E)=\eta_{I(d)}$; $\mathfrak zN=\boxplus_kG^n_{\gamma,j_k}(E_k)$ is supported on $I(d)$. As $V^{<d}=\sum_{k<d}L_n(g_k)=\sum_{l<d}L_n(e_l)$, Proposition~\ref{mp:prop:fg}(1) for $\gamma$ and for $\gamma^c$ gives
\[
 n_d=\mathop{\boxplus}_{k<d}G^n_{\gamma,n}(E_k),\qquad \mathop{\boxplus}_{l<d}Z^n_{\gamma^c}(S'_l)=\mathop{\boxplus}_{k<d}G^n_{\gamma^c,n}(E_k).
\]
By Lemma~\ref{mp:lem:flatE}(3) for $E$,
\[
 \langle\mathfrak zN,\eta_{I(d)}\rangle=\kappa_1(\gamma)\ell(N),\qquad \langle\mathfrak zN,n_d\rangle=\kappa\,\ell(N),\qquad \Bigl\langle\mathfrak zN,\mathop{\boxplus}_{l<d}Z^n_{\gamma^c}(S'_l)\Bigr\rangle=\kappa(\gamma,\gamma^c)\ell(N).
\]
By Lemma~\ref{mp:lem:flatE}(1),(2) for $S'_K$ and Lemma~\ref{ex:lem:basic}(1), $w_d=\bigl(\boxplus_lZ^n_{\gamma^c}(S'_l)\bigr)\boxplus\mathrm{lam}\cdot\delta_d$ with $\delta_d=\boxplus_l\Delta^n_{\mathbb 1^c_p}(S'_l)$, measurable with respect to $S'_K$. By Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{mp:lem:pos} ($T=S'_K$, $E_k$ functions of $S'_K$), $\langle\mathfrak zN,\delta_d\rangle\ge\sum_k\langle G^n_{\gamma,j_k}(E_k),\delta_d\rangle\ge0$, so
\[
 \langle\mathfrak zN,n_d\rangle+\langle\mathfrak zN,w_d\rangle\ge\bigl(\kappa(\gamma,\gamma)+\kappa(\gamma,\gamma^c)\bigr)\ell(N)=\mathrm{lam}\,\kappa_1(\gamma)\ell(N)=\mathrm{lam}\langle\mathfrak zN,\eta_{I(d)}\rangle .
\]
Lemma~\ref{mp:lem:opp} gives the splitting; then $\langle\mathfrak zN,n_d\rangle+\langle\mathfrak zN,\mathfrak c(d)\rangle=0$ (Lemma~\ref{gm:lem:split}(2)).
\end{proof}

\begin{lemma}[Cancellation]\label{mp:lem:cancel}
Let $l<d$, $K'=\{0,\dots,d-1\}\smallsetminus\{l\}$, $I'=I_{K'}$, $A\subseteq F_{K'}$ finitely generated, and $\mathfrak c_l(d)=\bigl(\boxplus_{k\in K'}\mathrm{co}(S'_k)\bigr)\boxplus\mathrm{lam}\cdot\theta_{I'}$ (increasing order). Then
\[
 \mathfrak z(A+R_me_l)\boxplus\mathfrak c(d)=\mathfrak z(A)\boxplus\mathfrak c_l(d).
\]
For $l=d-1$, $\mathfrak c_l(d)=\mathfrak c(d-1)$. Moreover
\[
 \mathfrak z(V^{<l})\boxplus\mathfrak c(l+1)=\mathrm{co}(S'_l)\boxplus\mathrm{lam}\cdot\theta_{\{f_l\}}.
\]
\end{lemma}

\begin{proof}
Put
\[
 \begin{gathered}
 t=\mathrm{lam},\qquad f=f_l,\qquad K=\{0,\dots,d-1\},\qquad G=Z^n_\gamma(S'_l),\\
 c_l=\mathrm{co}(S'_l),\qquad B=\boxplus_{k\in K'}\mathrm{co}(S'_k).
 \end{gathered}
\]
By Proposition~\ref{mp:prop:fg}(2) for $K'$, $A=\sum_{k\in K'}L_{j_k}(g_k)$ with $g(F_{K'})=F_{K'}$, $g_l=e_l$; with $j_l=n$, $A+R_me_l=\sum_{k\in K}L_{j_k}(g_k)$, and $(S^{(q)}_{\iota,g_k})_{k\in K}$ is jointly uniform.

By Proposition~\ref{mp:prop:fg} and Lemma~\ref{mp:lem:flatE}(1) (reordering), $\mathfrak z(A+R_me_l)=G\boxplus\mathfrak z(A)$ and $w_d=c_l\boxplus B$; by Lemma~\ref{ex:lem:fpair}(2) and Lemma~\ref{ex:lem:basic}(1), $t\cdot\theta_{I(d)}=t\cdot\theta_{\{f\}}\boxplus t\cdot\theta_{I'}$.

The variables $S'_l$ and $S'_{K'}$ are independent; $G$, $c_l$ are centred and measurable with respect to $S'_l$, $G\boxplus c_l=t\cdot\eta(S'_l)=t\cdot\eta_{\{f\}}$ is centred ((PC1), Lemmas~\ref{mp:lem:co}, \ref{ex:lem:basic}(3)), and $\mathfrak z(A)$, $B$ are measurable with respect to $S'_{K'}$.

By Lemma~\ref{mp:lem:assocI}(2) for $I(d)$, (PC3), and Lemma~\ref{mp:lem:assocI}(3) with $(I,J)=(I',\{f\})$, $Q=\mathfrak z(A)\boxplus B$, $P=t\cdot\theta_{I'}$,
\[
\begin{aligned}
 \mathfrak z(A+R_me_l)\boxplus\mathfrak c(d)&=\bigl((G\boxplus\mathfrak z(A))\boxplus(c_l\boxplus B)\bigr)\boxplus t\cdot\theta_{I(d)}=\bigl(t\cdot\eta_{\{f\}}\boxplus Q\bigr)\boxplus\bigl(t\cdot\theta_{\{f\}}\boxplus t\cdot\theta_{I'}\bigr)\\
 &=Q\boxplus t\cdot\theta_{I'}=\mathfrak z(A)\boxplus\bigl(B\boxplus t\cdot\theta_{I'}\bigr)=\mathfrak z(A)\boxplus\mathfrak c_l(d),
\end{aligned}
\]
the fourth equality by Lemma~\ref{mp:lem:assocI}(2) for $I'$. For $l=d-1$, $K'=\{0,\dots,d-2\}$ and $I'=I(d-1)$.

For the last identity put $Q=n_l\boxplus w_l$, $S=t\cdot\theta_{I(l)}$, $R=c_l$, $T=t\cdot\theta_{\{f\}}$. By Lemma~\ref{mp:lem:flatE}(1) for $S'_{\{0,\dots,l\}}$, $w_{l+1}=w_l\boxplus R$, and $t\cdot\theta_{I(l+1)}=S\boxplus T$.

By Lemma~\ref{mp:lem:assocI}(2) for $I(l)$ and Lemma~\ref{mp:lem:cd}(2), $Q\boxplus S=n_l\boxplus\mathfrak c(l)=0$; $Q$, $S$ are centred and supported on $I(l)$ (Lemma~\ref{mp:lem:flatE}(1), Lemma~\ref{ex:lem:fpair}(1), Lemma~\ref{ex:lem:basic}(3)), and $R$, $T$ are supported on $\{f\}$.

By Lemma~\ref{mp:lem:assocI}(2) for $I(l+1)$, (PC3) for the independent $S'_l$, $S'_{\{0,\dots,l-1\}}$ with $(0,R,n_l,w_l)$, and Lemma~\ref{mp:lem:assocI}(4),
\[
 n_l\boxplus\mathfrak c(l+1)=\bigl(n_l\boxplus(w_l\boxplus R)\bigr)\boxplus(S\boxplus T)=(Q\boxplus R)\boxplus(S\boxplus T)=R\boxplus T .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mp:inp:modpts}]
Let $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$.

\emph{(a), independence of the choices.} Case (1) is Proposition~\ref{mp:prop:fg}(1). In case (2), let $C$ be cofinite and $d\le d'$ with $e_k\in C$ for $k\ge d$. For $d\le k<d'$, $C_k=C\cap V^{<k}\subseteq F_{\{0,\dots,k-1\}}$ and $C\cap V^{<k+1}=C_k+R_me_k$ (for $x\in C\cap V^{<k+1}$, $x-x_ke_k\in C_k$ as $e_k\in C$); Lemma~\ref{mp:lem:cancel} with $(l,d)=(k,k+1)$ gives $\mathfrak z(C_{k+1})\boxplus\mathfrak c(k+1)=\mathfrak z(C_k)\boxplus\mathfrak c(k)$ (here $\mathfrak c_k(k+1)=\mathfrak c(k)$).

By induction on $d'-d$, $\mathfrak z(C_{d'})\boxplus\mathfrak c(d')=\mathfrak z(C_d)\boxplus\mathfrak c(d)$: for $d'=d$ there is nothing to show, and the step $d'\to d'+1$ is the identity for $k=d'$. If $d_1,d_2$ both satisfy $e_k\in C$ $(k\ge d_i)$, this applied to $(d_1,d')$ and $(d_2,d')$ with $d'=\max(d_1,d_2)$ shows that the right side of (2) of Definition~\ref{mp:def:modpts} does not depend on $d$. Hence
\begin{equation}\label{mp:eq:cof}
 \mathfrak z(C)=\mathfrak z(C\cap V^{<d})\boxplus\mathfrak c(d)\qquad\text{for every $d$ with $e_k\in C$ $(k\ge d)$.}
\end{equation}

\emph{(g) and orthogonality to invariant points.} Let $y$ be invariant; $y$ is supported on $\varnothing$. For finitely generated $N\subseteq V^{<d}$, $\mathfrak zN$, $n_d$, $\mathfrak c(d)$ are centred and supported on $I(d)$ (Proposition~\ref{mp:prop:fg}(2), Lemma~\ref{mp:lem:cd}(2)), so their pairings with $y$ vanish (Theorem~\ref{fb:thm:orth}, density by (DS)).

Hence $y$ is split by $(n_d,\mathfrak c(d))$ (Lemma~\ref{gm:lem:split}(2)), and for cofinite $C$ and $d$ as in \eqref{mp:eq:cof}, by (ii) in the proof of Lemma~\ref{ex:lem:shift} and Lemma~\ref{mp:lem:cd}(3),
\[
 \langle y,\mathfrak zC\rangle=\langle y,\mathfrak z(C\cap V^{<d})\rangle+\langle y,\mathfrak c(d)\rangle=0 .
\]
So $\langle\mathfrak zN,y\rangle=0$ for admissible $N$; in particular $\mathfrak zN$ is centred.

\emph{(a), (G1) and (G2).} $\mathfrak z(0)=0$ (Lemma~\ref{mp:lem:cyclic}) and, by \eqref{mp:eq:cof} with $d=0$ and Lemma~\ref{mp:lem:cd}(2), $\mathfrak z(V_m)=\mathfrak z(0)\boxplus\mathfrak c(0)=0$. For finitely generated $F,F'$ (G1), (G2) are Proposition~\ref{mp:prop:fgG}. Let $F$ be finitely generated and $C,C'$ cofinite; choose $d$ with $F\subseteq V^{<d}$ and $e_k\in C\cap C'$ for $k\ge d$, and put $C_d=C\cap V^{<d}$, $C'_d=C'\cap V^{<d}$, $c=\mathfrak c(d)$, $c'=n_d$.

By Lemma~\ref{mp:lem:cd}, $(c,c')$ is opposite and $\mathfrak z$ of every finitely generated submodule of $V^{<d}$ is split by it. As $T_d(1)\subseteq C\cap C'$, the modular law gives
\[
 (F+C)\cap V^{<d}=F+C_d,\quad F\cap C=F\cap C_d,\quad (C+C')\cap V^{<d}=C_d+C'_d,\quad (C\cap C')\cap V^{<d}=C_d\cap C'_d,
\]
and $e_k\in F+C$, $C+C'$, $C\cap C'$ for $k\ge d$. By \eqref{mp:eq:cof}, Lemma~\ref{gm:lem:assoc}, Lemma~\ref{rp:lem:inner}(2) and Proposition~\ref{mp:prop:fgG},
\[
\begin{aligned}
 \mathfrak zF\boxplus\mathfrak zC&=\bigl(\mathfrak zF\boxplus\mathfrak zC_d\bigr)\boxplus c=\bigl(\mathfrak z(F\cap C_d)\boxplus\mathfrak z(F+C_d)\bigr)\boxplus c\\
 &=\mathfrak z(F\cap C)\boxplus\bigl(\mathfrak z(F+C_d)\boxplus c\bigr)=\mathfrak z(F+C)\boxplus\mathfrak z(F\cap C).
\end{aligned}
\]
By (iii) in the proof of Lemma~\ref{ex:lem:shift} (with $a=b=1$) and Proposition~\ref{mp:prop:fgG},
\[
 \begin{aligned}
 \mathfrak zC\boxplus\mathfrak zC'&=\bigl(\mathfrak zC_d\boxplus\mathfrak zC'_d\bigr)\boxplus2\cdot c=\bigl(\mathfrak z(C_d+C'_d)\boxplus\mathfrak z(C_d\cap C'_d)\bigr)\boxplus2\cdot c\\
 &=\bigl(\mathfrak z(C_d+C'_d)\boxplus c\bigr)\boxplus\bigl(\mathfrak z(C_d\cap C'_d)\boxplus c\bigr)=\mathfrak z(C+C')\boxplus\mathfrak z(C\cap C').
\end{aligned}
\]
By (ii) in the proof of Lemma~\ref{ex:lem:shift}, Lemma~\ref{mp:lem:cd}(3) and Proposition~\ref{mp:prop:fgG}, with $\ell(F,C)=\ell(F)-\ell(F\cap C_d)$,
\[
 \langle\mathfrak zF,\mathfrak zC\rangle=\langle\mathfrak zF,\mathfrak zC_d\rangle+\langle\mathfrak zF,c\rangle=\kappa\ell(F\cap C_d)-\kappa\ell(F)=-\kappa\,\ell(F,C).
\]
$\mathfrak zC_d\boxplus c$ and $c$ are split by $(c,c')$ (Lemma~\ref{gm:lem:split}(3)), and $\|c\|^2=\|c'\|^2=\kappa\,\ell(V^{<d})$ (Lemma~\ref{gm:lem:split}(1), Proposition~\ref{mp:prop:fg}(1)); applying (ii) in the proof of Lemma~\ref{ex:lem:shift} three times,
\[
\begin{aligned}
 \langle\mathfrak zC,\mathfrak zC'\rangle&=\langle\mathfrak zC_d\boxplus c,\mathfrak zC'_d\rangle+\langle\mathfrak zC_d\boxplus c,c\rangle=\langle\mathfrak zC'_d,\mathfrak zC_d\rangle+\langle\mathfrak zC'_d,c\rangle+\langle c,\mathfrak zC_d\rangle+\|c\|^2\\
 &=\kappa\bigl(\ell(C_d\cap C'_d)-\ell(C'_d)-\ell(C_d)+\ell(V^{<d})\bigr)=\kappa\,\ell(V^{<d},C_d+C'_d)=\kappa\,\ell(V_m,C+C'),
\end{aligned}
\]
as $V_m=V^{<d}+(C+C')$ and $V^{<d}\cap(C+C')=C_d+C'_d$. With $\kappa>0$ by (DS), $\mathfrak z$ is a Gaussian datum of level $m$ and variance $\kappa$.

\emph{(b)} Let $g\in\Gamma_m$, $\iota'$ a finite set, $\rho'$ finite, $t\in K^{\rho'\times\iota'}$, $\alpha\in\R^{\iota'}$ and $(N_i)_{i\in\iota'}$ admissible. Let $\iota_0$, resp.\ $\iota_1$, be the set of $i$ with $N_i$ finitely generated, resp.\ cofinite.

Choose $d$ with $g(V^{<d})=V^{<d}$, $g(e_k)=e_k$ $(k\ge d)$, $N_i\subseteq V^{<d}$ $(i\in\iota_0)$ and $e_k\in N_i$ $(i\in\iota_1,\ k\ge d)$, and put $A_i=N_i\cap V^{<d}$. Then $gN_i\cap V^{<d}=g(A_i)$, $e_k\in gN_i$ $(i\in\iota_1,\ k\ge d)$, and by \eqref{mp:eq:cof}
\[
 \mathfrak z(N_i)=\mathfrak z(A_i)\boxplus\mathfrak c(d),\qquad \mathfrak z(gN_i)=\mathfrak z(gA_i)\boxplus\mathfrak c(d)\qquad(i\in\iota_1).
\]
$(S'_k)_{k<d}$ and $(S^{(q)}_{\iota,g_k})_{k<d}$ are jointly uniform (proof of Proposition~\ref{mp:prop:fg}(1)) and depend on $I(d)$; by Lemma~\ref{ec:lem:homog} there is $h\in\mathcal G$ with $h\cdot S'_k=S^{(q)}_{\iota,g_k}$ $(k<d)$, so $h\cdot S^{(q)}_{\iota,b}=\sum_kb_k\,h\cdot S'_k=S^{(q)}_{\iota,gb}$ for $b\in V^{<d}$.

Let $A\subseteq V^{<d}$ be finitely generated and $A=\sum_{k<d}L_{j_k}(g'_k)$ as in Proposition~\ref{mp:prop:fg}(2); then $gA=\sum_{k<d}L_{j_k}(gg'_k)$ with $gg'\in\Gamma_m$. By Lemma~\ref{rp:lem:inner}(6) for the automorphism $h$, (S2), $h\cdot(E^{[j]})=(h\cdot E)^{[j]}$ and Proposition~\ref{mp:prop:fg}(1),
\[
 h\cdot\mathfrak z(A)=\mathop{\boxplus}_{k<d}G^n_{\gamma,j_k}\bigl(h\cdot S^{(q)}_{\iota,g'_k}\bigr)=\mathop{\boxplus}_{k<d}G^n_{\gamma,j_k}\bigl(S^{(q)}_{\iota,gg'_k}\bigr)=\mathfrak z(gA).
\]
In particular $h\cdot n_d=\mathfrak z(gV^{<d})=n_d$. Put
\[
 x_i=\mathfrak z(gA_i),\qquad b=\mathfrak c(d),\qquad b'=h\cdot\mathfrak c(d).
\]
By Lemma~\ref{mp:lem:cd}(2),(3), $(n_d,b)$ is an opposite pair and $x_i$, $\mathfrak z(A_i)$ are split by it; by Lemma~\ref{gm:lem:split}(6) for $h$, $(n_d,b')=(h\cdot n_d,h\cdot\mathfrak c(d))$ is an opposite pair and $x_i=h\cdot\mathfrak z(A_i)$ is split by it.

So $h\cdot\mathfrak z(N_i)=x^{b'}_i$ and $\mathfrak z(gN_i)=x^b_i$ in the notation of Proposition~\ref{mp:inp:inv} (Lemma~\ref{rp:lem:inner}(6)). As $h$ preserves normalized length and commutes with steps, matrices and sums (remark after Definition~\ref{mp:def:inv}), Proposition~\ref{mp:inp:inv} for $(a,b,b')=(n_d,b,b')$ gives
\[
 \lambda\Bigl(\sum_it_{\cdot i}\,\mathfrak z(N_i)_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}\,(h\cdot\mathfrak z(N_i))_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}\,(x^{b'}_i)_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}\,\mathfrak z(gN_i)_{\ge\alpha_i}\Bigr).
\]

\emph{(c)} Let $l\in\N$, $j\le n$, $f=f_l$, $E=S'_l$. For $j=0$, $G^n_{\gamma,0}(E)=0$ by (S1), and $o_{l,0}=0$ is opposite to $0$, supported on $f$, and every point is split by $(0,0)$ (Lemma~\ref{gm:lem:split}(2)). Let $j\ge1$, $E_j=E^{[j]}$ and $U=\lfloor\tilde E/p^j\rfloor\in\Z/p^{n-j}\Z$. $(E_j,U)$ is a bijective image of $E$, so $E_j$, $U$ are uniform and independent, $\eta(E)=\eta(U)\boxplus\eta(E_j)$ by (PC2), and $\eta(E)=\eta_{\{f\}}$. Put
\[
 x=G^n_{\gamma,j}(E)=Z^j_\gamma(E_j),\qquad w=\mathrm{co}^{(j)}(E_j)\boxplus\mathrm{lam}\cdot\eta(U),\qquad o_{l,j}=w\boxplus\mathrm{lam}\cdot\theta_{\{f\}} .
\]
$x$, $\mathrm{co}^{(j)}(E_j)$ are centred and measurable with respect to $E_j$ (Lemma~\ref{mp:lem:co}), $\mathrm{lam}\cdot\eta(U)$ is centred and measurable with respect to $U$; all are supported on $\{f\}$. By (PC3) with $(0,\mathrm{lam}\cdot\eta(U),x,\mathrm{co}^{(j)}(E_j))$, Lemma~\ref{mp:lem:co} and Lemma~\ref{ex:lem:basic}(1),
\[
 x\boxplus w=\mathrm{lam}\cdot\eta(U)\boxplus\bigl(x\boxplus\mathrm{co}^{(j)}(E_j)\bigr)=\mathrm{lam}\cdot\eta(U)\boxplus\mathrm{lam}\cdot\eta(E_j)=\mathrm{lam}\cdot\eta_{\{f\}},
\]
and for invariant $y$, (PC3) with $(\mathrm{co}^{(j)}(E_j),0,\mathrm{lam}\cdot\eta(U),y)$ gives $\langle w,y\rangle=\mathrm{lam}\langle\eta(U),y\rangle\le0$ (PC1); so $w$ is centred. By Lemma~\ref{mp:lem:opp}, $x$ and $o_{l,j}$ are opposite and $o_{l,j}$ is supported on $\{f\}$. Let $j'\le j$ and $u=G^n_{\gamma,j'}(E)=Z^{j'}_\gamma(E_j^{[j']})=G^j_{\gamma,j'}(E_j)\in\mathcal K^\circ_{E_j}$, supported on $\{f\}$.

By Lemma~\ref{ex:lem:mass}, (S6), (PC3) with $(u,0,0,\mathrm{lam}\cdot\eta(U))$, Lemma~\ref{rp:lem:inner}(3), flatness of $\mathcal K^\circ_{E_j}$, (S6) at level $j$ and Lemma~\ref{mp:lem:pos} at level $j$,
\[
\begin{aligned}
 \langle u,\eta_{\{f\}}\rangle&=j'\kappa_1(\gamma),\qquad \langle u,x\rangle=j'\kappa,\\
 \langle u,w\rangle&\ge\langle u,\mathrm{co}^{(j)}(E_j)\rangle+\mathrm{lam}\langle u,\eta(U)\rangle=\langle u,Z^j_{\gamma^c}(E_j)\rangle+\mathrm{lam}\langle u,\Delta^j_{\mathbb 1^c_p}(E_j)\rangle+0\ge j'\kappa(\gamma,\gamma^c).
\end{aligned}
\]
So $\langle u,x\rangle+\langle u,w\rangle\ge j'\,\mathrm{lam}\,\kappa_1(\gamma)=\mathrm{lam}\langle u,\eta_{\{f\}}\rangle$, and $u$ is split by $(x,o_{l,j})$ by Lemma~\ref{mp:lem:opp}.

\emph{(d)} $H_l(1)$ is cofinite with $e_k\in H_l(1)$ for $k\ge l+1$ and $H_l(1)\cap V^{<l+1}=V^{<l}$. By \eqref{mp:eq:cof} with $d=l+1$ and Lemma~\ref{mp:lem:cancel},
\[
 \mathfrak zH_l(1)=\mathfrak z(V^{<l})\boxplus\mathfrak c(l+1)=\mathrm{co}(S'_l)\boxplus\mathrm{lam}\cdot\theta_{\{f_l\}}.
\]

\emph{(e)} Let $N\in\mathcal N_l(1)$ and $(o,o')$ opposite points supported on $f_l$. We show that $\mathfrak zN$ is supported on a finite set not containing $f_l$; as $\mathfrak zN$ is centred by (g), Theorem~\ref{fb:thm:orth} then gives $\langle\mathfrak zN,o\rangle=\langle\mathfrak zN,o'\rangle=0$, and $\mathfrak zN$ is split by $(o,o')$ (Lemma~\ref{gm:lem:split}(2)).

If $N$ is finitely generated, $N\subseteq H_l(1)\cap V^{<d}=F_{K'}$ for $d>l$ large and $K'=\{0,\dots,d-1\}\smallsetminus\{l\}$, and Proposition~\ref{mp:prop:fg}(2) applies. If $N$ is cofinite with $e_l\in N$, choose $d>l$ with $e_k\in N$ for $k\ge d$; then $N\cap V^{<d}=A+R_me_l$ with $A=N\cap F_{K'}$, and by \eqref{mp:eq:cof} and Lemma~\ref{mp:lem:cancel}, $\mathfrak zN=\mathfrak z(A)\boxplus\mathfrak c_l(d)$, whose summands are supported on $I_{K'}\not\ni f_l$ (Proposition~\ref{mp:prop:fg}(2), Lemma~\ref{mp:lem:flatE}(1), Lemma~\ref{ex:lem:fpair}(1)).
\end{proof}

\subsection{The properties (Z1)--(Z4)}\label{mp:sss:Z}
We prove the properties (Z1)--(Z4) of Proposition~\ref{gm:prop:move} for the module points of a Gaussian datum (Proposition~\ref{mp:prop:Z}): (Z1) and the part of (Z2) for $L_k(e_l)$ follow from Lemma~\ref{mp:lem:cyclic} and the equivariance (S2) alone; the part of (Z2) for $H_l(1)$, (Z3) and (Z4) follow from Proposition~\ref{mp:inp:modpts}(c)--(e) with Lemma~\ref{gm:lem:split}. We also prove the splitting property (G5) for $g=1$ in $\mathfrak W'$ itself, which enters the realization in \S\ref{mp:sss:real}.

\begin{lemma}\label{mp:lem:support}
Let $D$ be a digit filtration on $(\mathfrak W,F)$, $S$ a Gaussian datum on $D$, $\gamma,\mathrm{lam},m,\iota$, $q=p^{m+1}$ as in Definition~\ref{mp:def:modpts}, and $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$.
\begin{enumerate}
\item Let $h\in\mathcal G$ and $a,a'\in V_m$ be primitive with $h\cdot S^{(q)}_{\iota,a}=S^{(q)}_{\iota,a'}$. Then $h\cdot\mathfrak zL_k(a)=\mathfrak zL_k(a')$ for $k\le m+1$.
\item Let $l\in\N$ and $f=f^{(q)}_{\iota(l)}$. The points $\mathfrak zL_k(e_l)=G^{m+1}_{\gamma,k}(S^{(q)}_{\iota,e_l})$ ($k\le m+1$), $\mathrm{co}(S^{(q)}_{\iota,e_l})$ and $\theta_{\{f\}}$ are supported on $f$, and so is every point obtained from them by $\boxplus$ and $t\cdot$ ($t\ge0$).
\end{enumerate}
\end{lemma}

\begin{proof}
Elements of $\mathcal G$ act on points through automorphisms preserving normalized length, so they commute with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)); and $h\cdot(\psi\circ E)=\psi\circ(h\cdot E)$ for maps $\psi$, as $h\cdot E=E\circ h^{-1}$.

In particular $h\cdot(E^{[k]})=(h\cdot E)^{[k]}$ and $h\cdot\delta_i(E)=\delta_i(h\cdot E)$; and $h\cdot E$ is uniform if $E$ is, since $h$ is a measure preserving bijection acting through a finite set of factors (Lemma~\ref{md:lem:G}(1),(3)).

(1) By Lemma~\ref{mp:lem:cyclic} and (S2),
\[
 h\cdot\mathfrak zL_k(a)=h\cdot Z^k_\gamma\bigl((S^{(q)}_{\iota,a})^{[k]}\bigr)=Z^k_\gamma\bigl((h\cdot S^{(q)}_{\iota,a})^{[k]}\bigr)=Z^k_\gamma\bigl((S^{(q)}_{\iota,a'})^{[k]}\bigr)=\mathfrak zL_k(a').
\]

(2) Let $h$ act through a finite set $J\not\ni f$. Then $h^{-1}$ acts through $J$ (Lemma~\ref{md:lem:G}(1)) and does not change the coordinate $\omega_f$, so $h\cdot E=E$ for $E=S^{(q)}_{\iota,e_l}=S^{(q)}_{\iota(l)}$, which depends on $f$ only.

By (S2), $h\cdot Z^k_\gamma(E^{[k]})=Z^k_\gamma(E^{[k]})$ and $h\cdot Z^{m+1}_{\gamma^c}(E)=Z^{m+1}_{\gamma^c}(E)$; by (D1), $h\cdot\Gamma_{1-\mathbb 1_p}(\delta_i(E))=\Gamma_{1-\mathbb 1_p}(\delta_i(E))$; so $h$ fixes $\mathrm{co}(E)$.

For $\theta_{\{f\}}=F(x_{\{f\}})$: $h$ maps the class $\{\omega:\omega|_{\N^2\smallsetminus\{f\}}=c\}$ of $\pi^{\{f\}}$ onto the class of $c'$, where $c'|_J=h_J(c|_J)$ and $c'=c$ outside $J\cup\{f\}$ (with $h_J$ as in Lemma~\ref{md:lem:G}(1)); so $h\pi^{\{f\}}=\pi^{\{f\}}$, $hx_{\{f\}}=x_{\{f\}}$ and $h\cdot\theta_{\{f\}}=F(hx_{\{f\}})=\theta_{\{f\}}$ (Definition~\ref{mp:def:pspace}). The last assertion holds as $h$ commutes with $\boxplus$ and $t\cdot$.
\end{proof}

\begin{proposition}\label{mp:prop:Z}
Assume (DS); let $m\ge0$ and $\iota=\mathrm{id}$, let $q=p^{m+1}$ (so $S^{(q)}_{\mathrm{id},a}=S_a$ and $f^{(q)}_l=f_l$ in the notation of \S\ref{gm:sss:functor}, \S\ref{gm:sss:move} with $n=m+1$), and $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\mathrm{id}}$. Then:
\begin{enumerate}
\item[(Z1)] $h\cdot\mathfrak z\langle a\rangle=\mathfrak z\langle a'\rangle$ for $h\in\mathcal G$ and primitive $a,a'\in V_m$ with $h\cdot S_a=S_{a'}$;
\item[(Z2)] for $l\in\N$ and $k\le m+1$, $\mathfrak zH_l(1)$ and $\mathfrak zL_k(e_l)$ are supported on $f_l$;
\item[(Z3)] for $l\in\N$ and $N\in\mathcal N_l(1)$, $\mathfrak z(N)$ is split by every pair of opposite points of $\mathfrak W'$ supported on $f_l$;
\item[(Z4)] for $l\in\N$, $k\le m+1$ and points $x,y$ of $\mathfrak W'$ split by every pair of opposite points supported on $f_l$,
\[
 \bigl(x\boxplus\mathfrak zL_k(e_l)\bigr)\boxplus\mathfrak z\langle e_l\rangle=\bigl(y\boxplus\mathfrak zL_k(e_l)\bigr)\boxplus\mathfrak z\langle e_l\rangle\ \Longrightarrow\ x=y ;
\]
\end{enumerate}
Moreover, under the same assumptions, for $m$ and an arbitrary injection $\iota$, $\mathfrak z'=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$ satisfies
\begin{enumerate}
\item[(G5$'$)] for $l\in\N$ and $j\le m+1$ there is a point $o$ of $\mathfrak W'$ opposite to $\mathfrak z'L_j(e_l)$ such that $\mathfrak z'(N)$ is split by $(\mathfrak z'L_j(e_l),o)$ for $N=L_{j'}(e_l)$, $j'\le j$, and for $N\in\mathcal N_l(1)$.
\end{enumerate}
Consequently, if $X$ is a Gaussian model on $\Omega$ and $\varphi:\Omega\to\mathfrak W'$ a morphism preserving normalized length with $\varphi_*\zeta(N)=\mathfrak z(N)$ for admissible $N$, then $X$, $\varphi$ and the action of $\mathcal G$ on $\mathfrak W'$ satisfy (Z1)--(Z4) of Proposition~\ref{gm:prop:move}. (Z1), (Z2) for $L_k(e_l)$ and the formula for $\mathfrak z\langle a\rangle$ hold without Proposition~\ref{ex:inp:dcone}, for every injection $\iota$ in the form of Lemma~\ref{mp:lem:support}.
\end{proposition}

\begin{proof}
(Z1) is Lemma~\ref{mp:lem:support}(1) for $k=m+1$, as $L_{m+1}(a)=\langle a\rangle$.

(Z2) For $L_k(e_l)$ this is Lemma~\ref{mp:lem:support}(2). By Proposition~\ref{mp:inp:modpts}(d), $\mathfrak zH_l(1)=\mathrm{co}(S_{e_l})\boxplus\mathrm{lam}\cdot\theta_{\{f_l\}}$, which is supported on $f_l$ by Lemma~\ref{mp:lem:support}(2).

(Z3) is Proposition~\ref{mp:inp:modpts}(e).

(Z4) Put $n_k=\mathfrak zL_k(e_l)=G^{m+1}_{\gamma,k}(S_{e_l})$ (Lemma~\ref{mp:lem:cyclic}) and $o_k=o_{l,k}$ (Proposition~\ref{mp:inp:modpts}(c)) for $k\le m+1$; so $n_{m+1}=\mathfrak z\langle e_l\rangle$. By Lemma~\ref{mp:lem:support}(2) and Proposition~\ref{mp:inp:modpts}(c), $(n_k,o_k)$ is a pair of opposite points supported on $f_l$; hence $x,y$ are split by $(n_k,o_k)$ for every $k$, and $n_k$ is split by $(n_{m+1},o_{m+1})$.

By Lemma~\ref{gm:lem:split}(3), $u=x\boxplus n_k$ and $u'=y\boxplus n_k$ are split by $(n_{m+1},o_{m+1})$, and by Lemma~\ref{gm:lem:split}(4) and the hypothesis $u\boxplus n_{m+1}=u'\boxplus n_{m+1}$,
\[
 u=(u\boxplus n_{m+1})\boxplus o_{m+1}=(u'\boxplus n_{m+1})\boxplus o_{m+1}=u' .
\]
Applying Lemma~\ref{gm:lem:split}(4) to the pair $(n_k,o_k)$, $x=(x\boxplus n_k)\boxplus o_k=(y\boxplus n_k)\boxplus o_k=y$.

(G5$'$) Take $o=o_{l,j}$ of Proposition~\ref{mp:inp:modpts}(c) for $\iota$. By Lemma~\ref{mp:lem:cyclic}, $\mathfrak z'L_{j'}(e_l)=G^{m+1}_{\gamma,j'}(S^{(q)}_{\iota,e_l})$ for $j'\le j$, split by Proposition~\ref{mp:inp:modpts}(c). The pair $(\mathfrak z'L_j(e_l),o)$ is a pair of opposite points supported on $f^{(q)}_{\iota(l)}$ (Lemma~\ref{mp:lem:support}(2)), so $\mathfrak z'(N)$, $N\in\mathcal N_l(1)$, is split by it by Proposition~\ref{mp:inp:modpts}(e) for $\iota$.

For the consequence, (Z1)--(Z4) of Proposition~\ref{gm:prop:move} are statements on the points $\varphi_*\zeta(N)=\mathfrak z(N)$ ($N$ admissible: $\langle a\rangle$, $L_k(e_l)$ are finitely generated, $H_l(1)$ is cofinite, and the elements of $\mathcal N_l(1)$ are admissible).
\end{proof}


\subsection{Realization of the module points by a Gaussian model}\label{mp:sss:real}
We prove that a family of points of a filtered space with (G1)--(G3), (G6), the splitting property (G5$'$) of Proposition~\ref{mp:prop:Z} and invariant joint data is the image of the Gaussian datum of a Gaussian model (Proposition~\ref{mp:prop:real}), and we apply this to the module points of a Gaussian datum at every level and for every injection (Theorem~\ref{mp:thm:model}), which gives the hypothesis (D-model) used in \S\ref{fb:ss:blocks} (Definition~\ref{mp:def:Dmodel}, Corollary~\ref{mp:cor:Dmodel}).

We use two general facts on filtered spaces: the realization of points with invariant joint data on a space with a group action (Proposition~\ref{mp:inp:universal}), which we prove from a normal form of the generated objects (Lemma~\ref{mp:lem:normal}), the extension of morphisms from generators (Lemma~\ref{mp:lem:extend}) and generated subspaces (Lemma~\ref{mp:lem:gen}), and the cells of a Gaussian model (Proposition~\ref{mp:inp:cells}, proved in \S\ref{op:sss:opp}); the torus data of the cells (Lemma~\ref{mp:lem:cells}) and the transport of the projective interpolation along morphisms (Lemma~\ref{mp:lem:interp}).

Finally we state the existence of the data on the cores of the spaces $\mathfrak W_P$ (Proposition~\ref{mp:inp:datum}) and what Theorem~\ref{mp:thm:model} gives for Proposition~\ref{rp:inp:realization} (Remark~\ref{mp:rem:effect}).

\emph{Expressions.} Let $Q$ be a set. The \emph{expressions} over $Q$ and their arities (finite sets) are defined inductively: for $q\in Q$, $\langle q\rangle$ is an expression of arity $\{1\}$; for finite $\iota$, $0_\iota$ is an expression of arity $\iota$; if $e,e'$ have arity $\iota$, then $e\cap e'$ and $e+e'$ have arity $\iota$; if $e$ has arity $\iota$ and $t\in K^{\kappa\times\iota}$, then $te$ has arity $\kappa$; if $e$ has arity $\kappa$ and $t\in K^{\kappa\times\iota}$, then $t^{-1}e$ has arity $\iota$.

For a filtered space $\mathfrak W=(W,\mathcal D,\operatorname{rel})$ over $K$ and a family $u=(u_q)_{q\in Q}$ in $\mathfrak L=\mathcal D(\{1\})$, the value $e(u)\in\mathcal D(\iota)$ of an expression of arity $\iota$ is defined by $\langle q\rangle(u)=u_q$, $0_\iota(u)=0$ and the operations of (C1). The family $\mathrm{St}_u(\iota)=\{e(u):e\text{ of arity }\iota\}$ is the smallest family with $u_q\in\mathrm{St}_u(\{1\})$ and $0\in\mathrm{St}_u(\iota)$ that is closed under $\cap$, $+$, images and preimages by matrices over $K$ (it is closed under these operations, and every $e(u)$ lies in every such family, by induction on $e$). For a finite set $\rho$ and $a\in Q^\rho$ put
\[
 u_a=\sum_{i\in\rho}\varepsilon_iu_{a_i}=\{x\in W^\rho:\ x_i\in u_{a_i}\ (i\in\rho)\}\in\mathcal D(\rho),\qquad s\,u_a=\sum_{i\in\rho}s_{\cdot i}\,u_{a_i}\quad(s\in K^{\kappa\times\rho}),
\]
where $\varepsilon_i\in K^{\rho\times\{1\}}$ is the unit column of index $i$; the second identity holds since $s\varepsilon_i=s_{\cdot i}$ and images of sums are sums of images. For $s\in K^{\iota\times\rho}$, $k\in K^{\kappa\times\rho}$ let $\binom sk\in K^{(\iota\sqcup\kappa)\times\rho}$ be the matrix with the covectors of $s$ and of $k$.

\begin{lemma}[Normal form]\label{mp:lem:normal}
Let $Q$ be a set, $q_*\in Q$ and $e$ an expression of arity $\iota$ over $Q$. There are finite sets $\rho,\kappa$, $a\in Q^\rho$, $s\in K^{\iota\times\rho}$ and $k\in K^{\kappa\times\rho}$ such that for every filtered space $\mathfrak W$ over $K$ and every family $u$ in $\mathfrak L$ with $u_{q_*}=W$:
\begin{enumerate}
\item $e(u)=s\bigl(u_a\cap k^{-1}0\bigr)$;
\item $\lambda(e(u))=\lambda\bigl(\tbinom sk u_a\bigr)-\lambda\bigl(k\,u_a\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By induction on $e$; in each case the data are given, and the identity holds for every $(\mathfrak W,u)$ with $u_{q_*}=W$. Write $\mathbb 1_\iota\in K^{\iota\times\iota}$ for the identity matrix and $0$ for zero matrices.
\begin{itemize}
\item $e=\langle q\rangle$: $\rho=\kappa=\{1\}$, $a=(q)$, $s=(1)$, $k=(0)$; then $u_a\cap k^{-1}0=u_q\cap W=u_q$.
\item $e=0_\iota$: $\rho=\kappa=\{1\}$, $a=(q_*)$, $k=(1)$, $s=0$; then $u_a\cap k^{-1}0=W\cap0=0$.
\item $e=e_1+e_2$, $e_1(u)=s_1(u_{a_1}\cap k_1^{-1}0)$, $e_2(u)=s_2(u_{a_2}\cap k_2^{-1}0)$ with data on $\rho_1,\kappa_1$ and $\rho_2,\kappa_2$: $\rho=\rho_1\sqcup\rho_2$, $a=a_1\sqcup a_2$, $\kappa=\kappa_1\sqcup\kappa_2$, $s=(s_1\ s_2)$, $k=\bigl(\begin{smallmatrix}k_1&0\\0&k_2\end{smallmatrix}\bigr)$. Then $u_a\cap k^{-1}0=(u_{a_1}\cap k_1^{-1}0)\times(u_{a_2}\cap k_2^{-1}0)$, whose image under $s$ is $e_1(u)+e_2(u)$.
\item $e=e_1\cap e_2$, same notation: $\rho=\rho_1\sqcup\rho_2$, $a=a_1\sqcup a_2$, $\kappa=\kappa_1\sqcup\kappa_2\sqcup\iota$, $s=(s_1\ 0)$, $k=\Bigl(\begin{smallmatrix}k_1&0\\0&k_2\\s_1&-s_2\end{smallmatrix}\Bigr)$. Then $(y_1,y_2)\in u_a\cap k^{-1}0$ if and only if $y_l\in u_{a_l}\cap k_l^{-1}0$ ($l=1,2$) and $s_1y_1=s_2y_2$; so $s(u_a\cap k^{-1}0)=\{s_1y_1\}=e_1(u)\cap e_2(u)$.
\item $e=te_1$, $t\in K^{\kappa'\times\iota}$: the data of $e_1$ with $s$ replaced by $ts_1$, since $t(s_1B)=(ts_1)B$.
\item $e=t^{-1}e_1$, $e_1$ of arity $\kappa'$, $t\in K^{\kappa'\times\iota}$, $e_1(u)=s_1(u_{a_1}\cap k_1^{-1}0)$ with $s_1\in K^{\kappa'\times\rho_1}$, $k_1\in K^{\kappa_1\times\rho_1}$: $\rho=\iota\sqcup\rho_1$, $a=(q_*)_{i\in\iota}\sqcup a_1$, so $u_a=W^\iota\times u_{a_1}$; $\kappa=\kappa_1\sqcup\kappa'$, $k=\bigl(\begin{smallmatrix}0&k_1\\t&-s_1\end{smallmatrix}\bigr)$, $s=(\mathbb 1_\iota\ 0)$. Then $(x,y)\in u_a\cap k^{-1}0$ if and only if $y\in u_{a_1}\cap k_1^{-1}0$ and $tx=s_1y$; so $s(u_a\cap k^{-1}0)=\{x\in W^\iota:\ tx\in e_1(u)\}=t^{-1}e_1(u)$.
\end{itemize}

(2) For $B\in\mathcal D(\rho)$ and a matrix $r$ with $\rho$ columns, (C5) with $B'=0$ and Lemma~\ref{c0:lem:lambda}(1) give
\begin{equation}\label{mp:eq:rank}
 \lambda(rB)=\operatorname{rel}(rB+0,0)=\operatorname{rel}(B,r^{-1}0)=\lambda(B)-\lambda(B\cap r^{-1}0).
\end{equation}
Put $S=u_a$ and $B=S\cap k^{-1}0$. As $k^{-1}0\cap s^{-1}0=\binom sk^{-1}0$, \eqref{mp:eq:rank} for $(B,s)$, $(S,k)$ and $(S,\binom sk)$ gives
\[
 \lambda(sB)=\lambda(B)-\lambda\bigl(S\cap\tbinom sk^{-1}0\bigr)=\bigl(\lambda(S)-\lambda(kS)\bigr)-\bigl(\lambda(S)-\lambda(\tbinom skS)\bigr)=\lambda\bigl(\tbinom skS\bigr)-\lambda(kS),
\]
and $\lambda(sB)=\lambda(e(u))$ by (1).
\end{proof}

\begin{lemma}[Extension of morphisms]\label{mp:lem:extend}
Let $\mathfrak W=(W,\mathcal D,\operatorname{rel})$ and $\mathfrak W'=(W',\mathcal D',\operatorname{rel}')$ be filtered spaces over $K$, $Q$ a set, $q_*\in Q$, and $u=(u_q)$, $v=(v_q)$ families in $\mathfrak L$, $\mathfrak L'$ with $u_{q_*}=W$, $v_{q_*}=W'$. Assume that $\mathrm{St}_u(\iota)$ is dense in $\mathcal D(\iota)$ for $\operatorname d$ for every finite $\iota$.
\begin{enumerate}
\item If $\chi,\chi'$ are morphisms $\mathfrak W\to\mathfrak W'$ preserving normalized length with $\chi(u_q)=\chi'(u_q)$ for all $q\in Q$, then $\chi=\chi'$.
\item If for all finite $\rho,\kappa$, $a\in Q^\rho$ and $t\in K^{\kappa\times\rho}$
\begin{equation}\label{mp:eq:J}
 \lambda\Bigl(\sum_{i\in\rho}t_{\cdot i}\,u_{a_i}\Bigr)=\lambda'\Bigl(\sum_{i\in\rho}t_{\cdot i}\,v_{a_i}\Bigr),
\end{equation}
then there is a morphism $\chi:\mathfrak W\to\mathfrak W'$ preserving normalized length with $\chi(u_q)=v_q$ for all $q\in Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
By (C2), $\operatorname d$ is a metric on $\mathcal D(\iota)$ and on $\mathcal D'(\iota)$; by Lemma~\ref{md:lem:rules} (whose proof uses only (C1), (C2$'$), (C3)--(C5) and applies verbatim over $K$, see \eqref{ob:eq:lip}) the operations $\cap$, $+$, $t\cdot$, $t^{-1}$ are $1$-Lipschitz in each argument, and $|\operatorname{rel}(A,B)-\operatorname{rel}(A',B')|\le\operatorname d(A,A')+\operatorname d(B,B')$ by the triangle inequality of Lemma~\ref{md:lem:rules}(2) and $\operatorname{rel}\le\operatorname d$.

By Lemma~\ref{md:lem:cauchy}(2) (whose proof uses only (C1)--(C6) and applies verbatim over $K$), $(\mathcal D'(\iota),\operatorname d)$ is complete.

(1) Let $\chi$ be a morphism preserving normalized length. By Lemma~\ref{c0:lem:lambda}(2),
\[
 \operatorname{rel}'(\chi A,\chi B)=\lambda'(\chi A+\chi B)-\lambda'(\chi B)=\lambda'(\chi(A+B))-\lambda'(\chi B)=\lambda(A+B)-\lambda(B)=\operatorname{rel}(A,B),
\]
so $\chi$ is a $\operatorname d$-isometry; and $\chi(e(u))=e(\chi u)$ for every expression $e$, by induction on $e$ and the identities of Definition~\ref{c0:def:filtered}(3), where $\chi u=(\chi(u_q))_q$. Hence $\chi=\chi'$ on $\mathrm{St}_u(\iota)$, and two isometries which agree on a dense subset agree.

(2) \emph{Lengths of expressions.} Let $e$ be an expression of arity $\iota$, with the data $\rho,\kappa,a,s,k$ of Lemma~\ref{mp:lem:normal}. By Lemma~\ref{mp:lem:normal}(2) for $(\mathfrak W,u)$ and $(\mathfrak W',v)$ and by \eqref{mp:eq:J} for $t=\binom sk$ and $t=k$,
\[
 \lambda'(e(v))=\lambda'\bigl(\tbinom sk v_a\bigr)-\lambda'(k\,v_a)=\lambda\bigl(\tbinom sk u_a\bigr)-\lambda(k\,u_a)=\lambda(e(u)).
\]
For expressions $e,e'$ of arity $\iota$, Lemma~\ref{c0:lem:lambda}(2) applied to $e+e'$ and $e'$ gives
\begin{equation}\label{mp:eq:isom}
 \operatorname{rel}'(e(v),e'(v))=\lambda'((e+e')(v))-\lambda'(e'(v))=\lambda((e+e')(u))-\lambda(e'(u))=\operatorname{rel}(e(u),e'(u)).
\end{equation}

\emph{The generated family.} If $e(u)=e'(u)$, then $\operatorname d(e(v),e'(v))=0$ by \eqref{mp:eq:isom}, so $e(v)=e'(v)$. Hence $\chi_0(e(u))=e(v)$ defines maps $\chi_0:\mathrm{St}_u(\iota)\to\mathcal D'(\iota)$ which preserve $\operatorname{rel}$ by \eqref{mp:eq:isom}, satisfy $\chi_0(u_q)=v_q$, and commute with $0$, $\cap$, $+$, images and preimages, since the values of $e\cap e'$, $e+e'$, $te$, $t^{-1}e$ are formed by these operations.

With the zero matrix $0\in K^{\{1\}\times\iota}$, $W^\iota=0^{-1}0=(0^{-1}0_{\{1\}})(u)$, so $\chi_0(W^\iota)=0^{-1}0=W'^\iota$.

\emph{Extension.} Let $A\in\mathcal D(\iota)$ and $A_n\in\mathrm{St}_u(\iota)$ with $\operatorname d(A_n,A)\to0$. Then $(\chi_0A_n)$ is a Cauchy sequence, so it converges to some $\chi(A)\in\mathcal D'(\iota)$; interleaving two such sequences shows that $\chi(A)$ does not depend on $(A_n)$, and $\chi=\chi_0$ on $\mathrm{St}_u(\iota)$.

By the continuity of $\operatorname{rel}$, $\operatorname{rel}'(\chi A,\chi B)=\operatorname{rel}(A,B)$; in particular $\lambda'(\chi A)=\operatorname{rel}'(\chi A,\chi0)=\operatorname{rel}(A,0)=\lambda(A)$. If $A_n\to A$, $B_n\to B$ in $\mathrm{St}_u(\iota)$, $C_n\to C$ in $\mathrm{St}_u(\kappa)$ and $t\in K^{\kappa\times\iota}$, then by the Lipschitz bounds in $\mathfrak W$ and in $\mathfrak W'$
\[
 \chi(A\cap B)=\lim_n\chi_0(A_n\cap B_n)=\lim_n\bigl(\chi_0A_n\cap\chi_0B_n\bigr)=\chi A\cap\chi B,
\]
and likewise $\chi(A+B)=\chi A+\chi B$, $\chi(tA)=t\chi(A)$, $\chi(t^{-1}C)=t^{-1}\chi(C)$. With $\chi(0)=0$ and $\chi(W^\iota)=W'^\iota$, $\chi$ is a morphism (Definition~\ref{c0:def:filtered}(3)) preserving normalized length, and $\chi(u_q)=v_q$.
\end{proof}

\begin{lemma}[Generated subspaces]\label{mp:lem:gen}
Let $\mathfrak W=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K$, $\mathcal U\subseteq\mathfrak L$ with $W\in\mathcal U$, $\mathrm{St}(\iota)\subseteq\mathcal D(\iota)$ the smallest family with $\mathcal U\subseteq\mathrm{St}(\{1\})$ and $0\in\mathrm{St}(\iota)$ closed under $\cap$, $+$, images and preimages by matrices over $K$, and $\mathcal D_{\mathcal U}(\iota)$ the closure of $\mathrm{St}(\iota)$ in $\mathcal D(\iota)$ for $\operatorname d$.

Then $\mathfrak W_{\mathcal U}=(W,\mathcal D_{\mathcal U},\operatorname{rel})$ is a filtered space over $K$, the inclusions form a morphism $\phi:\mathfrak W_{\mathcal U}\to\mathfrak W$ preserving normalized length, a family in $\mathcal D_{\mathcal U}(\{1\})$ is a point of $\mathfrak W_{\mathcal U}$ if and only if it is a point of $\mathfrak W$, and then $\phi_*y=y$.

The family generated by $\mathcal U$ in $\mathfrak W_{\mathcal U}$ is $\mathrm{St}$, which is dense in $\mathcal D_{\mathcal U}(\iota)$.
\end{lemma}

\begin{proof}
This is the proof of Proposition~\ref{ob:prop:core}(1) (paragraphs (C1)--(C7)) and (2), with $\mathcal U$ in place of the set of steps of the partition points; those paragraphs use of that set only that it contains $W$. The operations of $\mathfrak W_{\mathcal U}$ are those of $\mathfrak W$, which gives the last assertion.
\end{proof}

\begin{proposition}[Universal space]\label{mp:inp:universal}
Let $\mathfrak W$ be a filtered space over $K$, $\Gamma$ a group acting on a set $T$, $(x_\tau)_{\tau\in T}$ points of $\mathfrak W$ whose joint data are invariant under $\Gamma$ (Definition~\ref{mp:def:inv}), and $o\in T$ with $x_{go}=0$ for all $g\in\Gamma$.

Then there are a filtered space $\mathfrak W_0$ over $K$, a morphism $\varphi:\mathfrak W_0\to\mathfrak W$ preserving normalized length, an action of $\Gamma$ on $\mathfrak W_0$ by automorphisms preserving normalized length and points $x^0_\tau$ of $\mathfrak W_0$ with
\[
 \varphi_*x^0_\tau=x_\tau,\qquad g\cdot x^0_\tau=x^0_{g\tau}\qquad(g\in\Gamma,\ \tau\in T).
\]
\end{proposition}

\begin{proof}
\emph{The space.} Let $\mathcal U=\{(x_\tau)_{\ge\alpha}:\tau\in T,\ \alpha\in\R\}$. As $x_o=x_{1o}=0$, $W=0_{\ge0}=(x_o)_{\ge0}\in\mathcal U$ (Definition~\ref{rp:def:points}(3)). Let $\mathfrak W_0=\mathfrak W_{\mathcal U}$ and $\varphi=\phi$ be as in Lemma~\ref{mp:lem:gen}. The steps of $x_\tau$ lie in $\mathcal U\subseteq\mathcal D_{\mathcal U}(\{1\})$, so by Lemma~\ref{mp:lem:gen} $x^0_\tau=x_\tau$ is a point of $\mathfrak W_0$ with $\varphi_*x^0_\tau=x_\tau$.

\emph{The action.} Put $Q=T\times\R$, $q_*=(o,0)$ and $u_{(\tau,\alpha)}=(x^0_\tau)_{\ge\alpha}$; then $\mathrm{St}_u=\mathrm{St}$ is dense in $\mathcal D_{\mathcal U}(\iota)$ for every $\iota$ (Lemma~\ref{mp:lem:gen}), and $u_{q_*}=W$. Let $g\in\Gamma$ and $v^g_{(\tau,\alpha)}=(x^0_{g\tau})_{\ge\alpha}$; then $v^g_{q_*}=(x_{go})_{\ge0}=W$.

The lengths and the sums in $\mathfrak W_0$ are those of $\mathfrak W$, so for $a=((\tau_i,\alpha_i))_{i\in\rho}\in Q^\rho$ and $t\in K^{\kappa\times\rho}$ the invariance of the joint data (Definition~\ref{mp:def:inv}) reads
\[
 \lambda\Bigl(\sum_{i\in\rho}t_{\cdot i}\,v^g_{a_i}\Bigr)=\lambda\Bigl(\sum_{i\in\rho}t_{\cdot i}\,(x_{g\tau_i})_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_{i\in\rho}t_{\cdot i}\,(x_{\tau_i})_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_{i\in\rho}t_{\cdot i}\,u_{a_i}\Bigr),
\]
which is \eqref{mp:eq:J} for $(\mathfrak W_0,u)$ and $(\mathfrak W_0,v^g)$. Lemma~\ref{mp:lem:extend}(2) gives a morphism $\psi_g:\mathfrak W_0\to\mathfrak W_0$ preserving normalized length with
\[
 \psi_g\bigl((x^0_\tau)_{\ge\alpha}\bigr)=(x^0_{g\tau})_{\ge\alpha}\qquad(\tau\in T,\ \alpha\in\R).
\]
The identity and, for $g,h\in\Gamma$, the composite $\psi_g\circ\psi_h$ are morphisms preserving normalized length, and on the family $u$ they agree with $\psi_1$ and $\psi_{gh}$ respectively, since $1\tau=\tau$ and $g(h\tau)=(gh)\tau$. By Lemma~\ref{mp:lem:extend}(1), $\psi_1=\mathrm{id}$ and $\psi_g\circ\psi_h=\psi_{gh}$.

Hence $\psi_g\circ\psi_{g^{-1}}=\psi_{g^{-1}}\circ\psi_g=\mathrm{id}$, each $\psi_g$ is an automorphism preserving normalized length, and $g\mapsto\psi_g$ is an action of $\Gamma$ on $\mathfrak W_0$. On points, $(g\cdot x^0_\tau)_{\ge\alpha}=\psi_g((x^0_\tau)_{\ge\alpha})=(x^0_{g\tau})_{\ge\alpha}$ for all $\alpha$, i.e.\ $g\cdot x^0_\tau=x^0_{g\tau}$.
\end{proof}

\begin{proposition}[Cells of a Gaussian model]\label{mp:inp:cells}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on a filtered space $\Omega$ over $K$ (Definition~\ref{gm:def:model}), with Gaussian datum $\zeta$. There are a probability measure $\nu$ on the Borel sets $\mathcal B$ of $\R^{\N}$ and a cell system $C$ over $(\R^{\N},\mathcal B,\nu)$ (\S\ref{gm:sss:fcalc}) with
\[
 C(\{x:x_l\ge c\})=\zeta\langle e_l\rangle_{\ge c},\qquad C(\{x:-x_l\ge c\})=\zeta H_l(1)_{\ge c}\qquad(l\in\N,\ c\in\R).
\]
\end{proposition}

\begin{proof}
This is Proposition~\ref{op:prop:model} (\S\ref{op:sss:opp}), with $\nu=\mu_m=\mathcal N(0,(m+1)\kappa)^{\otimes\N}$; by Lemma~\ref{gm:lem:coordlaw}, whose hypothesis holds by (G3) for $g=1$, $\mu_m$ is the only possible measure. The proof in \S\ref{op:sss:opp} uses only (G1)--(G3) of the model and general facts on filtered spaces and cell systems, not the results of the present subsection.
\end{proof}

\begin{lemma}\label{mp:lem:cells}
Let $X$, $\zeta$, $\nu$ and $C$ be as in Proposition~\ref{mp:inp:cells}, and $a\in\N$. Then $\mathsf N_a=\bigl(\zeta\langle e_a\rangle,\zeta H_a(1),E\mapsto C(\{x:x_a\in E\})\bigr)$ is a complete torus datum (Definition~\ref{rp:def:torus}), and $\nu(\{x:x_a\in E\})=\operatorname{law}(\zeta\langle e_a\rangle)(E)$ for Borel $E\subseteq\R$.
\end{lemma}

\begin{proof}
Put $n^+=\zeta\langle e_a\rangle$, $n^-=\zeta H_a(1)$ and $C_a(E)=C(\{x:x_a\in E\})$. As $\langle e_a\rangle\oplus H_a(1)=V_m$, $n^+$ and $n^-$ are opposite (Lemma~\ref{gm:lem:datum}(1)). $C_a(\R)=C(\R^{\N})=W$, and $C_a$ commutes with $\cap$, $\cup$, since $E\mapsto\{x:x_a\in E\}$ does. $C_a([c,\infty))=n^+_{\ge c}$ and $C_a((-\infty,-c])=C(\{x:-x_a\ge c\})=n^-_{\ge c}$.

The finite measures $E\mapsto\lambda(C_a(E))=\nu(\{x:x_a\in E\})$ and $\operatorname{law}(n^+)$ both have total mass $1$ and agree on the half-lines $[c,\infty)$, since $\lambda(n^+_{\ge c})=\operatorname{law}(n^+)([c,\infty))$; the half-lines form a $\cap$-stable generator of the Borel sets, so the measures agree. Hence $\mathsf N_a$ is a torus datum, complete by Lemma~\ref{gm:lem:fcalc}(3).
\end{proof}

\begin{lemma}\label{mp:lem:interp}
Let $\varphi:\Omega\to\mathfrak W$ be a morphism of filtered spaces over $K$ preserving normalized length.
\begin{enumerate}
\item $\varphi_*$ is an injective isometry of $\mathcal P(\Omega)$ into $\mathcal P(\mathfrak W)$ commuting with $\boxplus$, $t\cdot$ and $0$, and $\langle\varphi_*x,\varphi_*y\rangle=\langle x,y\rangle$, $\operatorname{law}(\varphi_*x)=\operatorname{law}(x)$.
\item For an interpolation datum $\mathfrak d=(N,z,r)$ with $N\subseteq\mathbb P^1(K)$ and $s\in\mathbb P^1(K)$, $\varphi_*I^\sharp(\mathfrak d;s)=I^\sharp(\varphi_*\mathfrak d;s)$, where $\varphi_*\mathfrak d=(N,(\varphi_*z_v)_v,r)$.
\item Let $N\subseteq\mathbb P^1(\F_p)$, $u=(u_v)_{v\in N}$ points of $\Omega$ and $s\in\mathbb P^1(K)$. If $\mathcal I(N,\varphi_*u;s)$ exists, then $\mathcal I(N,u;s)$ exists and $\varphi_*\mathcal I(N,u;s)=\mathcal I(N,\varphi_*u;s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{rp:lem:inner}(6) and Lemma~\ref{rp:lem:monotone}; an isometry is injective, and $\langle\cdot,\cdot\rangle$ is defined by $\operatorname{dist}$ and $\|\cdot\|=\operatorname{dist}(\cdot,0)$.

(2) By Definition~\ref{c0:def:filtered}(3), $\varphi$ commutes with $+$, $\cap$, images $tA$ and preimages $t^{-1}B$ under matrices $t$ over $K$, and fixes $0$ and $W^\iota$; by the proof of Lemma~\ref{rp:lem:monotone}, $\varphi$ commutes with joins of increasing sequences. If $z$ is $r$-integral, so is $\varphi_*z$, since $\varphi(W)=W$, $\varphi(0)=0$.

For $S'\in\mathfrak L$, $S'^{(k)}=\bigcap_{i\le k}\mathrm{pr}_i^{-1}S'$ with the coordinate projections $\mathrm{pr}_i:P_k\to W$, so $\varphi(S'^{(k)})=\varphi(S')^{(k)}$. Multiplication by a form and $\operatorname{ev}_s$ are matrices (\S\ref{rp:sss:interp}). Hence, in the notation of \S\ref{gm:sss:model},
\[
 \varphi\bigl(C^r_v(z)_n\bigr)=\sum_{j\le n}l_v^j\bigl(\varphi(z_{\ge r-j})\bigr)^{(n-j)}=C^r_v(\varphi_*z)_n,\qquad \varphi\bigl(A_n(\mathfrak d)\bigr)=A_n(\varphi_*\mathfrak d),
\]
$\varphi(S_kA)=S_k\varphi(A)$, and $\varphi(B_n(\mathfrak d,d))=B_n(\varphi_*\mathfrak d,d)$, as $B_n(\mathfrak d,d)$ is the preimage of $S_{n+2\rho-d_0}A_{d_0}(\mathfrak d)$ under multiplication by $\pi_N$ (or $0$). Applying $\operatorname{ev}_s$ and the join over $n$ (an increasing sequence) gives $\varphi(I^\sharp(\mathfrak d;s)_{\ge a})=I^\sharp(\varphi_*\mathfrak d;s)_{\ge a}$ for all $a$.

(3) The points $p^D\cdot y$, $\varrho_r(y)$ and $y^{[D]}$ are defined from the steps of $y$ by reindexing and by the steps $W$, $0$ (Definition~\ref{rp:def:interp}), so they commute with $\varphi_*$. By (2), $\varphi_*y_D=y'_D$ for
\[
 y_D=p^{-D}\cdot I^\sharp\bigl(N,(p^D\cdot u_v^{[D]})_v,Dp^D;\operatorname{Fr}^{-D}(s)\bigr)
\]
and the analogous $y'_D$ formed with $\varphi_*u$. By hypothesis $(y'_D)$ converges, so it is a Cauchy sequence; by (1), so is $(y_D)$, which converges to a point $y$ of $\Omega$ by Lemma~\ref{rp:lem:densecomplete}(2). By (1), $\varphi_*y=\lim_D\varphi_*y_D=\mathcal I(N,\varphi_*u;s)$.
\end{proof}

\begin{proposition}\label{mp:prop:real}
Let $\mathfrak W$ be a filtered space over $K$, $m\ge0$, $\kappa>0$, and $\zeta$ a map from the submodules of $V_m$ to $\mathcal P(\mathfrak W)$ such that: $\zeta$ is a Gaussian datum of level $m$ and variance $\kappa$; (G3) and (G6) of Definition~\ref{gm:def:model} hold for $\zeta$ and every $g\in\Gamma_m$; the joint data of $(\zeta(N))_{N\text{ admissible}}$ are invariant under $\Gamma_m$; and (G5$'$) of Proposition~\ref{mp:prop:Z} holds for $\zeta$ (in place of $\mathfrak z$).

Then there are a filtered space $\Omega$ over $K$, a Gaussian model $X$ of level $m$ and variance $\kappa$ on $\Omega$ and a morphism $\varphi:\Omega\to\mathfrak W$ preserving normalized length with $\varphi_*\zeta_X(N)=\zeta(N)$ for every admissible $N$, where $\zeta_X$ is the Gaussian datum of $X$.
\end{proposition}

\begin{proof}
\emph{Admissible modules.} Let $N,N'$ be admissible. If $N$ is finitely generated, so is every submodule of $N$ ($R_m$ is noetherian), in particular $N\cap N'$; sums of finitely generated modules are finitely generated; a module containing a cofinite module is cofinite; and the intersection of two cofinite modules is cofinite. So $N+N'$ and $N\cap N'$ are admissible. For $g\in\Gamma_m$, $gN$ is admissible (\S\ref{gm:sss:modules}), and $g0=0$.

\emph{The space.} Apply Proposition~\ref{mp:inp:universal} to $T$ the set of admissible submodules, $\Gamma=\Gamma_m$ acting by $N\mapsto gN$, $x_N=\zeta(N)$ and $o=0$ ($\zeta(g0)=\zeta(0)=0$ by (G1)). We get $\Omega=\mathfrak W_0$, $\varphi$, an action of $\Gamma_m$ on $\Omega$ by automorphisms preserving normalized length, and points $x^0_N$ with $\varphi_*x^0_N=\zeta(N)$ and $g\cdot x^0_N=x^0_{gN}$.

Put $\zeta_X(N)=x^0_N$ for admissible $N$ and $\zeta_X(N)=0$ otherwise. By Lemma~\ref{mp:lem:interp}(1), $\varphi_*$ is an injective isometry commuting with $\boxplus$, $t\cdot$, $0$, preserving $\langle\cdot,\cdot\rangle$ and laws; we use this without comment.

\emph{(G1), (G2).} $\varphi_*\zeta_X(0)=\zeta(0)=0=\varphi_*0$ and, as $V_m$ is cofinite, hence admissible, $\varphi_*\zeta_X(V_m)=\zeta(V_m)=0=\varphi_*0$ by (G1) for $\zeta$; so $\zeta_X(0)=\zeta_X(V_m)=0$ by injectivity. For admissible $N,N'$,
\[
 \varphi_*\bigl(\zeta_XN\boxplus\zeta_XN'\bigr)=\zeta N\boxplus\zeta N'=\zeta(N+N')\boxplus\zeta(N\cap N')=\varphi_*\bigl(\zeta_X(N+N')\boxplus\zeta_X(N\cap N')\bigr),
\]
so (G1) holds for $\zeta_X$; (G2) holds since $\langle\zeta_XN,\zeta_XN'\rangle=\langle\zeta N,\zeta N'\rangle$.

\emph{(G3).} Let $g\in\Gamma_m$. A point of the cone $\mathcal K^X_g$ of $\{\zeta_XN:N\ g\text{-standard}\}$ is given by an expression in finitely many such points, $0$, $\boxplus$ and $t\cdot$; $\varphi_*$ maps it to the same expression in the points $\zeta N$, which lies in the cone $\mathcal K_g$ of $\zeta$. So $\varphi_*\mathcal K^X_g\subseteq\mathcal K_g$. $\mathcal K^X_g$ contains $0$ and is closed under $\boxplus$ and $t\cdot$, and for $x,y,z\in\mathcal K^X_g$,
\[
 \langle z,x\boxplus y\rangle=\langle\varphi_*z,\varphi_*x\boxplus\varphi_*y\rangle=\langle\varphi_*z,\varphi_*x\rangle+\langle\varphi_*z,\varphi_*y\rangle=\langle z,x\rangle+\langle z,y\rangle ,
\]
by the flatness of $\mathcal K_g$; every $x\in\mathcal K^X_g$ is normal, as $\operatorname{law}(x)=\operatorname{law}(\varphi_*x)$.

\emph{(G4).} $g\cdot\zeta_X(N)=x^0_{gN}=\zeta_X(gN)$ for admissible $N$.

\emph{(G5).} Let $g\in\Gamma_m$, $l\in\N$, $j\le m+1$. Let $\psi=\varphi\circ g^{-1}$ (the automorphism of $\Omega$ by which $g^{-1}$ acts, followed by $\varphi$); it is a morphism $\Omega\to\mathfrak W$ preserving normalized length, and $\psi_*\zeta_X(N)=\varphi_*x^0_{g^{-1}N}=\zeta(g^{-1}N)$ for admissible $N$. Since $g^{-1}g_l=e_l$, $g^{-1}L_{j'}(g_l)=L_{j'}(e_l)$.

If $N\in\mathcal N_l(g)$, then $g^{-1}N\in\mathcal N_l(1)$: if $N$ is finitely generated with $N\subseteq H_l(g)$, then $g^{-1}N\subseteq g^{-1}H_l(g)=H_l(1)$; if $N$ is cofinite with $g_l\in N$, then $e_l\in g^{-1}N$, and $g^{-1}N$ is cofinite, since $g^{-1}e_k=e_k$ for large $k$. Let $o$ be the point of (G5$'$) for $\zeta$, $l$ and $j$, and $\Omega'=\mathfrak W$.

Then $o$ is opposite to $\psi_*\zeta_XL_j(g_l)=\zeta L_j(e_l)$, and $\psi_*\zeta_X(N)=\zeta(g^{-1}N)$ is split by $(\zeta L_j(e_l),o)$ for $N=L_{j'}(g_l)$, $j'\le j$, and for $N\in\mathcal N_l(g)$.

\emph{(G6).} Let $g\in\Gamma_m$ and $s\in\mathbb P^1(K)$. The modules $\langle g_0\rangle$, $\langle g_1\rangle$, $\langle g_0+g_1\rangle$, $M_g(s')$ ($s'\in R_m$) and $R_mg_0+R_mg_1$ are finitely generated. By (G6) for $\zeta$ and Lemma~\ref{mp:lem:interp}(3), the limits $\mathcal I(\zeta_X\langle g_0\rangle,\zeta_XM_g(1),\zeta_X\langle g_1\rangle;s)$ and $\mathcal I(\zeta_XM_g(0),\zeta_X\langle g_0+g_1\rangle,\zeta_X\langle g_1\rangle;s)$ exist, and $\varphi_*$ maps them to the corresponding limits for $\zeta$, which are equal; as $\varphi_*$ is injective, they are equal.

For $s\in\{0,\dots,p-1\}$, by Lemma~\ref{mp:lem:interp}(3), (G6) for $\zeta$ and the commutation of $\varphi_*$ with $\boxplus$,
\[
 \varphi_*\mathcal I\bigl(\zeta_X\langle g_0\rangle,\zeta_XM_g(1),\zeta_X\langle g_1\rangle;\bar s\bigr)=\zeta(R_mg_0+R_mg_1)\boxplus\zeta M_g(s)=\varphi_*\bigl(\zeta_X(R_mg_0+R_mg_1)\boxplus\zeta_XM_g(s)\bigr),
\]
and injectivity of $\varphi_*$ gives (G6) for $\zeta_X$ at $\bar s$. Hence $X=(\Gamma_m\text{-action},\zeta_X)$ is a Gaussian model of level $m$ and variance $\kappa$ on $\Omega$.
\end{proof}

\begin{theorem}\label{mp:thm:model}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$. Let $m\ge0$, $\iota:\N\to\N$ an injection and $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$, and assume that (D-test) at level $m$ for $(\mathfrak W',F)$, $D$, $S$, $U$ holds (Definition~\ref{pl:def:test}; $\gamma=\gamma_U$ as in (DS)).

Then there are a filtered space $\Omega$ over $K$, a Gaussian model $X$ of level $m$ and variance $\kappa(\gamma,\gamma)$ on $\Omega$ with complete coordinate torus data (its coordinate cell system is the $C$ of Proposition~\ref{mp:inp:cells}, Lemma~\ref{gm:lem:coordlaw}), and a morphism $\varphi:\Omega\to\mathfrak W'$ preserving normalized length with $\varphi_*\zeta_X(N)=\mathfrak z(N)$ for admissible $N$.

If $\iota=\mathrm{id}$, then $X$, $\varphi$ and the action of $\mathcal G$ on $\mathfrak W'$ satisfy (Z1)--(Z4) of Proposition~\ref{gm:prop:move}.
\end{theorem}

\begin{proof}
By Proposition~\ref{mp:inp:modpts}(a), (b), $\mathfrak z$ is a Gaussian datum of level $m$ and variance $\kappa(\gamma,\gamma)>0$ with invariant joint data; (PC1)--(PC3) hold under (DS) (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}), so by Proposition~\ref{ex:prop:G3} it satisfies (G3) for every $g\in\Gamma_m$; by Theorem~\ref{pl:thm:G6}, it satisfies (G6) for every $g\in\Gamma_m$; by Proposition~\ref{mp:prop:Z}, it satisfies (G5$'$).

Proposition~\ref{mp:prop:real} gives $\Omega$, $X$ and $\varphi$; Proposition~\ref{mp:inp:cells}, Lemma~\ref{mp:lem:cells} and Lemma~\ref{gm:lem:coordlaw} (applicable by (G3) for $g=1$) give the coordinate cell system $C$ and the complete coordinate torus data $\mathsf N_a$; for $\iota=\mathrm{id}$, Proposition~\ref{mp:prop:Z} gives (Z1)--(Z4).
\end{proof}

The models at all levels and all injections are collected in the following hypothesis, used in \S\ref{fb:ss:blocks}; we fix $n\ge1$, $q_o=p^{o+1}$ and $\mathfrak z_{o,\iota}=\mathfrak z_{\gamma,\mathrm{lam},o,\iota}$ for $o<n$, under (DS), and put $\kappa=\kappa(\gamma,\gamma)$.

\begin{definition}[Hypothesis (D-model)]\label{mp:def:Dmodel}
The hypothesis \emph{(D-model)} is: for every level $o<n$ and every injection $\iota:\N\to\N$ there are a filtered space $\Omega^{o,\iota}$ over $K$, a Gaussian model $X^{o,\iota}$ of level $o$ and variance $\kappa$ on $\Omega^{o,\iota}$ with complete coordinate torus data (Definition~\ref{gm:def:model}) and a morphism $\varphi^{o,\iota}:\Omega^{o,\iota}\to\mathfrak W'$ preserving normalized length such that
\begin{enumerate}
\item[(a)] $\varphi^{o,\iota}_*\zeta_{X^{o,\iota}}(N)=\mathfrak z_{o,\iota}(N)$ for every admissible $N\subseteq V_o$, $\zeta_{X^{o,\iota}}$ the Gaussian datum of $X^{o,\iota}$;
\item[(b)] $X^{o,\mathrm{id}}$, $\varphi^{o,\mathrm{id}}$ and the action of $\mathcal G$ on $\mathfrak W'$ satisfy (Z1)--(Z4) of Proposition~\ref{gm:prop:move}, with $n$ replaced by $o+1$ (standard coordinates $S_l=S^{(q_o)}_l$, factors $f_l=f^{(q_o)}_l$);
\item[(c)] $\langle\mathfrak z_{o,\iota}(N),\mathfrak z_{o',\iota'}(N')\rangle=0$ for $o,o'<n$, admissible $N\subseteq V_o$, $N'\subseteq V_{o'}$ and injections $\iota,\iota'$ with $\iota(\N)\cap\iota'(\N)=\varnothing$;
\item[(d)] for $o\le o'<n$, an injection $\iota$, primitive $a\in V_o$, $k\le o+1$, $g\in\mathcal G$ and uniform $Y:\Omega_0\to\Z/p^{o'+1}\Z$,
\[
 g\cdot\mathfrak z_{o,\iota}L_k(a)=G^{o+1}_{\gamma,k}\bigl(g\cdot S^{(q_o)}_{\iota,a}\bigr),\qquad G^{o+1}_{\gamma,k}\bigl(Y^{[o+1]}\bigr)=G^{o'+1}_{\gamma,k}(Y).
\]
\end{enumerate}
\end{definition}

\begin{corollary}\label{mp:cor:Dmodel}
Assume (DS) and (D-test) at every level $o<n$ (Definition~\ref{pl:def:test}). Then (D-model) holds. Part (d) holds under (DS) alone.
\end{corollary}

\begin{proof}
(a) and (b): Theorem~\ref{mp:thm:model} for $m=o$ and $\iota$, whose (G6) is given by Corollary~\ref{pl:cor:G6} (with Lemma~\ref{gm:lem:coordlaw} for the coordinate torus data). (c): Corollary~\ref{mp:cor:orth}. (d): by Lemma~\ref{mp:lem:cyclic}, (S2) and $g\cdot(E^{[k]})=(g\cdot E)^{[k]}$ (proof of Lemma~\ref{mp:lem:support}), $g\cdot\mathfrak z_{o,\iota}L_k(a)=Z^k_\gamma\bigl((g\cdot S^{(q_o)}_{\iota,a})^{[k]}\bigr)=G^{o+1}_{\gamma,k}(g\cdot S^{(q_o)}_{\iota,a})$; and $(Y^{[o+1]})^{[k]}=Y^{[k]}$ for $k\le o+1$, since $Y\mapsto Y^{[k]}$ is the reduction modulo $p^k$.
\end{proof}

\begin{remark}
For every injection $\iota$ and $o<n$, part (a) of (D-model), with complete coordinate torus data, follows from Theorem~\ref{mp:thm:model} under (DS) and (D-test) at level $o$; there (G3) holds for every injection by Proposition~\ref{ex:prop:G3}, and (G6) holds for every injection by Theorem~\ref{pl:thm:G6} and Corollary~\ref{pl:cor:G6}.

The hypothesis (D-test) concerns the interval data of the one-step lift; it is a separate hypothesis, not part of Proposition~\ref{mp:inp:datum}; for the data at the primes it follows from Proposition~\ref{pl:inp:int} (Proposition~\ref{pl:inp:test}).
\end{remark}

\begin{proposition}[Gaussian data on the cores]\label{mp:inp:datum}
For $(P,\tau)\in\mathcal S$ with $p=P\ge7$, there is a map $F_P:\mathcal P\to\mathcal P(\mathfrak W_P)$ such that $(\mathfrak W_P,F_P)$, with the action of $\mathcal G$ of (RQ) in Proposition~\ref{c0:prop:model} (\S\ref{rp:sss:axioms}), is a filtered space with partition points (Definition~\ref{mp:def:pspace}), and on the core $(\mathfrak W'_P,F'_P)$ of Proposition~\ref{ob:prop:core} there are a digit filtration $D_P$ and a Gaussian datum $S_P$ on $D_P$.
\end{proposition}

\begin{proof}
This is Proposition~\ref{dg:prop:datum} (\S\ref{gs:sss:datum}): the partition points are those of Proposition~\ref{dg:inp:pspace}, the digit filtration is constructed in Proposition~\ref{dg:prop:digit} from Proposition~\ref{wf:inp:exist}, and the Gaussian datum is that of Proposition~\ref{gs:inp:gauss}.
\end{proof}

\begin{remark}\label{mp:rem:effect}
Let $(P,\tau)\in\mathcal S$ with $p=P\ge7$. By Corollary~\ref{ob:cor:core}, $(\mathfrak W'_P,\phi_P)$ is a core of $\mathfrak W_P$ in the sense of Definition~\ref{rp:def:core} and $(\mathfrak W'_P,F'_P)$ is a dense filtered space with partition points.

As $P\ge\lambda^3$ (Lemma~\ref{ea:lem:params}), Proposition~\ref{ob:prop:weight} gives (DS) for $D_P$, $S_P$, $\gamma=\gamma_{\rm int}$ and $\mathrm{lam}=\lambda$, with $\kappa(\gamma,\gamma)=\sigma^2$: $U_{\rm int}$ is open, $\gamma_{\rm int}(\mu)=\mu>0$ on $U_{\rm int}$ and $\gamma_{\rm int}$ is supported in $U_p$, so $U_{\rm int}\subseteq U_p$ and $\gamma_{\rm int}=\gamma_{U_{\rm int}}$.

This is used in Proposition~\ref{rp:prop:data} for the realizing models of Definition~\ref{rp:def:data}.
\end{remark}


\subsection{Opposite pairs and their cells}\label{op:sss:opp}
We prove that every pair of opposite points carries cells, i.e.\ is part of a torus datum in the sense of Definition~\ref{rp:def:torus} (Proposition~\ref{op:prop:cells}); this is the statement used, among others, in Lemma~\ref{ex:lem:normal} and in Lemma~\ref{pl:lem:transl}. We then describe the cells of an opposite pair of integral points by a finite direct sum decomposition (Lemma~\ref{op:lem:grade}) and show that every opposite pair can be rounded to an opposite pair of integral points preserving splitting (Lemma~\ref{op:lem:round}).

Finally we extend the construction to countable families of opposite pairs which split each other, through finite-dimensional cell systems (Lemma~\ref{op:lem:family}), and obtain the coordinate cell system of every Gaussian model, with the product measure $\mu_m$ (Proposition~\ref{op:prop:model}); this proves Proposition~\ref{mp:inp:cells}.

Both constructions rest on an extension principle for cells from an algebra of sets (Lemma~\ref{op:lem:extend}). We use the points, laws, couplings and $\boxplus$ of \S\ref{rp:sss:points} (Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric} and~\ref{cm:lem:sumlaw}), the splitting of subspaces and points by an opposite pair (\S\ref{gm:sss:model}, Lemma~\ref{gm:lem:split}), the cells of a torus datum (Lemma~\ref{gm:lem:cells}), the calculus of Lemma~\ref{c0:lem:lambda}, the distance $\mathrm d$ of Lemma~\ref{lem:symdist} and the splitting of commuting cells (Lemmas~\ref{cm:lem:swap}, \ref{cm:lem:commcells}), cell systems and the law of a coordinate cell system (\S\ref{gm:sss:fcalc}, Lemma~\ref{gm:lem:coordlaw}), the completeness statement Lemma~\ref{cm:lem:dlimit} (whose proof uses only Lemma~\ref{c0:lem:lambda}(2), (3), (6) and Lemma~\ref{lem:symdist}(1), so it holds in the lattice of every filtered space).

Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K=\overline\F_p$ with lattice $\mathfrak L$ (the construction of Proposition~\ref{op:prop:cells} uses no property of $K$). For $A\in\mathfrak L$ and an increasing sequence $(B_k)$ in $\mathfrak L$ with least upper bound $B$,
\begin{equation}\label{op:eq:meetcont}
 A\wedge B=\bigvee_k(A\wedge B_k).
\end{equation}
Indeed, $A\vee B$ is the least upper bound of the increasing sequence $(A\vee B_k)$, so by Lemma~\ref{c0:lem:lambda}(2),(6), $\lambda(A\wedge B)=\lambda(A)+\lambda(B)-\lambda(A\vee B)=\lim_k\bigl(\lambda(A)+\lambda(B_k)-\lambda(A\vee B_k)\bigr)=\lim_k\lambda(A\wedge B_k)=\lambda(\bigvee_k(A\wedge B_k))$, and $\bigvee_k(A\wedge B_k)\le A\wedge B$; strict monotonicity gives \eqref{op:eq:meetcont}.

If $W=X_1\oplus\dots\oplus X_N$ is an internal direct sum of subspaces $X_j\in\mathfrak L$ and $I,I'\subseteq\{1,\dots,N\}$, then, by uniqueness of components,
\begin{equation}\label{op:eq:dsum}
 \begin{gathered}
 \Bigl(\sum_{j\in I}X_j\Bigr)\cap\Bigl(\sum_{j\in I'}X_j\Bigr)=\sum_{j\in I\cap I'}X_j,\qquad \Bigl(\sum_{j\in I}X_j\Bigr)+\Bigl(\sum_{j\in I'}X_j\Bigr)=\sum_{j\in I\cup I'}X_j,\\
 \lambda\Bigl(\sum_{j\in I}X_j\Bigr)=\sum_{j\in I}\lambda(X_j),
 \end{gathered}
\end{equation}
the last by Lemma~\ref{c0:lem:lambda}(2), as $X_j\cap\sum_{j'\in I,\,j'\ne j}X_{j'}=0$.

\emph{The coupling of an opposite pair.} Let $n,n'$ be opposite points of $\mathcal M$ and $\gamma=\operatorname{law}(n)$. By Lemma~\ref{cm:lem:sumlaw}(1), $\delta_0=\operatorname{law}(n\boxplus n')$ is the image of $\nu_{n,n'}$ under $(u,v)\mapsto u+v$, so $\nu_{n,n'}$ is carried by $\{u+v=0\}$; its first marginal is $\gamma$ (Lemma~\ref{rp:lem:coupling}). Hence $\nu_{n,n'}$ is the image of $\gamma$ under $u\mapsto(u,-u)$, and for $a,b\in\R$
\begin{equation}\label{op:eq:coupling}
 \lambda\bigl(n_{\ge a}\wedge n'_{\ge b}\bigr)=\gamma\bigl([a,-b]\bigr),\qquad \lambda(n'_{\ge b})=\gamma\bigl((-\infty,-b]\bigr),
\end{equation}
with $[a,-b]=\varnothing$ for $a>-b$. In particular $\operatorname{law}(n')$ is the image of $\gamma$ under $u\mapsto-u$.

\emph{Rays.} An \emph{upper ray} is a set $\varnothing$, $[t,\infty)$, $(t,\infty)$ or $\R$ ($t\in\R$); a \emph{lower ray} is $\varnothing$, $(-\infty,t]$, $(-\infty,t)$ or $\R$. A nonempty upper ray is $U=\bigcup_k[s_k,\infty)$ with $(s_k)$ nonincreasing: $s_k=t$ for $[t,\infty)$, $s_k=t+\frac1k$ for $(t,\infty)$, $s_k=-k$ for $\R$. A nonempty lower ray is $L=\bigcup_k(-\infty,t_k]$ with $(t_k)$ nondecreasing: $t_k=t$, $t-\frac1k$, $k$ respectively. Put $C(\varnothing)=0$ and
\begin{equation}\label{op:eq:rays}
 C(U)=\bigvee_kn_{\ge s_k},\qquad C(L)=\bigvee_kn'_{\ge-t_k}
\end{equation}
(least upper bounds of increasing sequences, Lemma~\ref{c0:lem:lambda}(6)). So $C([t,\infty))=n_{\ge t}$, $C((-\infty,t])=n'_{\ge-t}$, and $C(\R)=W$ for both descriptions of $\R$, as $n,n'$ are filtrations.

\begin{lemma}[Rays]\label{op:lem:rays}
Let $n,n'$ be opposite points of $\mathcal M$, $\gamma=\operatorname{law}(n)$, $U,U'$ upper rays and $L,L'$ lower rays.
\begin{enumerate}
\item $\lambda(C(U))=\gamma(U)$ and $\lambda(C(L))=\gamma(L)$; $U\subseteq U'\Rightarrow C(U)\subseteq C(U')$ and $L\subseteq L'\Rightarrow C(L)\subseteq C(L')$.
\item $\lambda(C(U)\wedge C(L))=\gamma(U\cap L)$ and $\lambda(C(U)\vee C(L))=\gamma(U\cup L)$.
\item If $U\cap L=\varnothing$, then $C(U)\cap C(L)=0$; if $U\cup L=\R$, then $C(U)+C(L)=W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $U\ne\varnothing$, by Lemma~\ref{c0:lem:lambda}(6) and \eqref{op:eq:coupling}, $\lambda(C(U))=\lim_k\gamma([s_k,\infty))=\gamma(U)$, and
\[
 \lambda(C(L))=\lim_k\gamma((-\infty,t_k])=\gamma(L).
\]
Let $\varnothing\ne U\subseteq U'=\bigcup_j[s'_j,\infty)$. For every $k$, $s_k\in U'$, so $s_k\ge s'_j$ for some $j$ and $n_{\ge s_k}\subseteq n_{\ge s'_j}\subseteq C(U')$; hence $C(U)\subseteq C(U')$.

Let $\varnothing\ne L\subseteq L'=\bigcup_j(-\infty,t'_j]$. For every $k$, $t_k\in L'$, so $t_k\le t'_j$ for some $j$, i.e.\ $-t_k\ge-t'_j$, and $n'_{\ge-t_k}\subseteq n'_{\ge-t'_j}\subseteq C(L')$; hence $C(L)\subseteq C(L')$. If $U=\varnothing$ or $L=\varnothing$, then $C(U)=0$, resp.\ $C(L)=0$, and the inclusions are trivial.

(2) If $U$ or $L$ is empty, the first identity reads $0=0$. Otherwise, by \eqref{op:eq:meetcont} applied twice, Lemma~\ref{c0:lem:lambda}(6) and \eqref{op:eq:coupling},
\[
 \lambda\bigl(C(U)\wedge C(L)\bigr)=\lambda\Bigl(\bigvee_k\bigvee_j\bigl(n_{\ge s_k}\wedge n'_{\ge-t_j}\bigr)\Bigr)=\lim_k\lim_j\gamma\bigl([s_k,t_j]\bigr)=\lim_k\gamma\bigl([s_k,\infty)\cap L\bigr)=\gamma(U\cap L),
\]
as $[s_k,t_j]\uparrow[s_k,\infty)\cap L$ in $j$ and $[s_k,\infty)\cap L\uparrow U\cap L$ in $k$. The second identity follows by modularity and (1).

(3) By (2), $\lambda(C(U)\cap C(L))=0$, respectively $\lambda(C(U)+C(L))=1=\lambda(W)$; strict monotonicity of $\lambda$ gives the assertions.
\end{proof}

\emph{Cut partitions.} A \emph{cut} is a finite set $T=\{t_1<\dots<t_r\}\subseteq\R$ ($r\ge0$). Its \emph{partition} $\pi_T$ consists of the $N=2r+1$ intervals
\[
 J_1=(-\infty,t_1),\ J_2=\{t_1\},\ J_3=(t_1,t_2),\ \dots,\ J_{2r}=\{t_r\},\ J_{2r+1}=(t_r,\infty)
\]
($J_1=\R$ if $r=0$). Put $U_i=J_i\cup\dots\cup J_N$ and $L_i=J_1\cup\dots\cup J_i$; these are an upper and a lower ray, $J_i=U_i\cap L_i$, $U_1=L_N=\R$, and $U_{N+1}=\varnothing$. For an interval $J\ne\varnothing$ (a convex subset of $\R$) let $U_J=\bigcup_{x\in J}[x,\infty)$ and $L_J=\bigcup_{x\in J}(-\infty,x]$; these are the smallest upper and lower ray containing $J$, and $J=U_J\cap L_J$. Put
\begin{equation}\label{op:eq:intervals}
 C(J)=C(U_J)\wedge C(L_J),
\end{equation}
which agrees with \eqref{op:eq:rays} on rays, as $L_U=\R$ for an upper ray $U\ne\varnothing$ and $U_L=\R$ for a lower ray $L\ne\varnothing$. For the cells of $\pi_T$, $U_{J_i}=U_i$ and $L_{J_i}=L_i$, so $C(J_i)=C(U_i)\wedge C(L_i)$.

\begin{lemma}[Cut partitions]\label{op:lem:part}
Let $n,n'$ be opposite points of $\mathcal M$, $\gamma=\operatorname{law}(n)$, and $T$ a cut with partition $\pi_T=\{J_1,\dots,J_N\}$.
\begin{enumerate}
\item $W=C(J_1)\oplus\dots\oplus C(J_N)$, $C(U_i)=\bigoplus_{j\ge i}C(J_j)$ and $C(L_i)=\bigoplus_{j\le i}C(J_j)$ for $1\le i\le N$, and $\lambda(C(J_i))=\gamma(J_i)$.
\item If $J$ is an interval which is the union of the cells $J_k,\dots,J_l$ ($k\le l$), then $C(J)=C(J_k)\oplus\dots\oplus C(J_l)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $1\le i<N$, $L_i\cap U_{i+1}=\varnothing$ and $L_i\cup U_{i+1}=\R$, so $W=C(L_i)\oplus C(U_{i+1})$ by Lemma~\ref{op:lem:rays}(3). As $C(U_{i+1})\subseteq C(U_i)$ (Lemma~\ref{op:lem:rays}(1)), the modular law gives
\[
 C(U_i)=C(U_i)\cap\bigl(C(L_i)+C(U_{i+1})\bigr)=C(J_i)+C(U_{i+1}),\qquad C(J_i)\cap C(U_{i+1})\subseteq C(L_i)\cap C(U_{i+1})=0 ,
\]
and $C(U_N)=C(U_N)\cap W=C(J_N)$ as $L_N=\R$. Descending induction on $i$ gives $C(U_i)=\bigoplus_{j\ge i}C(J_j)$, and $i=1$ gives the decomposition of $W$. Let $S_i=\sum_{j\le i}C(J_j)$. Then $S_i\subseteq C(L_i)$, as $C(J_j)\subseteq C(L_j)\subseteq C(L_i)$, and $W=S_i\oplus C(U_{i+1})=C(L_i)\oplus C(U_{i+1})$; by the modular law,
\[
 C(L_i)=C(L_i)\cap(S_i+C(U_{i+1}))=S_i+(C(L_i)\cap C(U_{i+1}))=S_i.
\]

Finally $\lambda(C(J_i))=\lambda(C(U_i))-\lambda(C(U_{i+1}))=\gamma(U_i)-\gamma(U_{i+1})=\gamma(J_i)$ by \eqref{op:eq:dsum} and Lemma~\ref{op:lem:rays}(1).

(2) $U_J=U_k$ and $L_J=L_l$, so by (1) and \eqref{op:eq:dsum},
\[
 C(J)=\bigl(\bigoplus_{j\ge k}C(J_j)\bigr)\cap\bigl(\bigoplus_{j\le l}C(J_j)\bigr)=\bigoplus_{k\le j\le l}C(J_j).
\]
\end{proof}

\begin{lemma}[Extension of cells]\label{op:lem:extend}
Let $(Q,\Sigma,\mu)$ be a probability space, $\mathcal A\subseteq\Sigma$ an algebra of sets generating $\Sigma$, and $C_0:\mathcal A\to\mathfrak L$ a map with $C_0(Q)=W$, $C_0(A\cap A')=C_0(A)\cap C_0(A')$, $C_0(A\cup A')=C_0(A)+C_0(A')$ and $\lambda\circ C_0=\mu$ on $\mathcal A$.

Then there is a unique cell system $C$ over $(Q,\Sigma,\mu)$ (\S\ref{gm:sss:fcalc}) with $C=C_0$ on $\mathcal A$. If $C'$ is a cell system over $(Q,\Sigma,\mu')$, $\mu'$ a probability measure, with $C'=C_0$ on $\mathcal A$, then $\mu'=\mu$ and $C'=C$.
\end{lemma}

\begin{proof}
For $A,B\in\mathcal A$,
\begin{equation}\label{op:eq:dist}
 \mathrm d\bigl(C_0(A),C_0(B)\bigr)=\lambda(C_0(A\cup B))-\lambda(C_0(A\cap B))=\mu(A\triangle B),
\end{equation}
and the same identity holds for every cell system and its measure.

\emph{Approximation.} Let $\mathcal A^\sharp$ be the class of $E\in\Sigma$ such that for every $\varepsilon>0$ there is $A\in\mathcal A$ with $\mu(E\triangle A)<\varepsilon$. Then $\mathcal A\subseteq\mathcal A^\sharp$, and $\mathcal A^\sharp$ is closed under complements, as $E^c\triangle A^c=E\triangle A$.

Let $E=\bigcup_{k\ge1}E_k$ with $E_k\in\mathcal A^\sharp$ and $\varepsilon>0$; choose $N$ with $\mu(E\smallsetminus\bigcup_{k\le N}E_k)<\varepsilon/2$ and $A_k\in\mathcal A$ with $\mu(E_k\triangle A_k)<2^{-k-1}\varepsilon$ $(1\le k\le N)$, so $\sum_{k=1}^N2^{-k-1}\varepsilon<\varepsilon/2$. For $A=\bigcup_{1\le k\le N}A_k\in\mathcal A$,
\[
 E\triangle A\subseteq\Bigl(E\smallsetminus\bigcup_{k\le N}E_k\Bigr)\cup\bigcup_{1\le k\le N}(E_k\triangle A_k),\qquad \mu(E\triangle A)<\varepsilon .
\]
So $\mathcal A^\sharp$ is a $\sigma$-algebra containing $\mathcal A$, hence $\mathcal A^\sharp=\Sigma$.

\emph{Extension.} Let $E\in\Sigma$ and $A_k\in\mathcal A$ with $\mu(E\triangle A_k)\le2^{-k}$. By \eqref{op:eq:dist}, $\mathrm d(C_0(A_k),C_0(A_{k+1}))=\mu(A_k\triangle A_{k+1})\le3\cdot2^{-k-1}$, and Lemma~\ref{cm:lem:dlimit} gives $C(E)\in\mathfrak L$ with $\mathrm d(C_0(A_k),C(E))\to0$.

If $A'_k\in\mathcal A$ and $\mu(E\triangle A'_k)\to0$, then $\mathrm d(C_0(A'_k),C_0(A_k))=\mu(A'_k\triangle A_k)\to0$ by \eqref{op:eq:dist}, so $\mathrm d(C_0(A'_k),C(E))\to0$ by Lemma~\ref{lem:symdist}(1).

Since $\mathrm d(X,Y)=0$ implies $\lambda(X\vee Y)=\lambda(X\wedge Y)$, hence $X=Y$, limits are unique; so $C(E)$ does not depend on the choice of $(A_k)$, and for $E\in\mathcal A$ the constant sequence gives $C(E)=C_0(E)$. Let $E,F\in\Sigma$ with sequences $(A_k)$, $(B_k)$.

Since $(E\cap F)\triangle(A_k\cap B_k)$ and $(E\cup F)\triangle(A_k\cup B_k)$ lie in $(E\triangle A_k)\cup(F\triangle B_k)$, the sequences $(A_k\cap B_k)$ and $(A_k\cup B_k)$ approximate $E\cap F$ and $E\cup F$. By Lemma~\ref{lem:symdist}(2),
\[
 \begin{aligned}
 \mathrm d\bigl(C_0(A_k\cap B_k),C(E)\wedge C(F)\bigr)&=\mathrm d\bigl(C_0(A_k)\wedge C_0(B_k),C(E)\wedge C(F)\bigr)\\
 &\le\mathrm d(C_0(A_k),C(E))+\mathrm d(C_0(B_k),C(F)),
 \end{aligned}
\]
and the right side tends to $0$, so $C(E\cap F)=C(E)\wedge C(F)$. By the other half of Lemma~\ref{lem:symdist}(2), $\mathrm d\bigl(C_0(A_k\cup B_k),C(E)\vee C(F)\bigr)=\mathrm d\bigl(C_0(A_k)\vee C_0(B_k),C(E)\vee C(F)\bigr)\le\mathrm d(C_0(A_k),C(E))+\mathrm d(C_0(B_k),C(F))\to0$, so $C(E\cup F)=C(E)\vee C(F)$. By Lemma~\ref{lem:symdist}(1),
\[
 \lambda(C(E))=\lim_k\mu(A_k)=\mu(E),\qquad C(Q)=C_0(Q)=W.
\]
So $C$ is a cell system over $(Q,\Sigma,\mu)$.

\emph{Uniqueness.} Let $C'$, $\mu'$ be as stated. Then $\mu'=\lambda\circ C'=\mu$ on the $\cap$-stable generator $\mathcal A$ of $\Sigma$, so $\mu'=\mu$. For $E\in\Sigma$ and $A_k$ as above, \eqref{op:eq:dist} for $C'$ gives $\mathrm d(C_0(A_k),C'(E))=\mu(A_k\triangle E)\to0$, so $C'(E)=C(E)$.
\end{proof}

\begin{proposition}[Cells of an opposite pair]\label{op:prop:cells}
Let $n^+,n^-$ be opposite points of a filtered space $\mathcal M$ over $K$. There is a unique map $C$ from the Borel sets of $\R$ to $\mathfrak L$ such that $(n^+,n^-,C)$ is a torus datum (Definition~\ref{rp:def:torus}). For $t\in\R$,
\[
 C(\{t\})=n^+_{\ge t}\wedge n^-_{\ge-t},\qquad C((t,\infty))=\bigvee_kn^+_{\ge t+1/k},\qquad C((-\infty,t))=\bigvee_kn^-_{\ge-t+1/k}.
\]
\end{proposition}

\begin{proof}
Let $n=n^+$, $n'=n^-$, $\gamma=\operatorname{law}(n)$, and $C$ on intervals as in \eqref{op:eq:intervals}. Let $\mathcal A$ be the algebra of finite unions of intervals; it generates the Borel sets. Every $E\in\mathcal A$ is a union of cells of $\pi_T$ for some cut $T$ (the endpoints of the intervals forming $E$); put
\[
 C(E)=\sum_{J\in\pi_T,\ J\subseteq E}C(J).
\]
\emph{Independence of $T$.} If $T\subseteq T'$, every cell $J$ of $\pi_T$ is the union of consecutive cells of $\pi_{T'}$, and $C(J)$ is their direct sum by Lemma~\ref{op:lem:part}(2) for $T'$; so $T$ and $T'$ give the same $C(E)$. For two cuts compare both with their union. For an interval $E$ this agrees with \eqref{op:eq:intervals}, by Lemma~\ref{op:lem:part}(2).

\emph{The algebra.} For $E,F\in\mathcal A$ choose a common cut $T$. By Lemma~\ref{op:lem:part}(1) and \eqref{op:eq:dsum},
\[
 C(E\cap F)=C(E)\cap C(F),\qquad C(E\cup F)=C(E)+C(F),\qquad \lambda(C(E))=\sum_{J\in\pi_T,\ J\subseteq E}\gamma(J)=\gamma(E),
\]
and $C(\R)=W$. By Lemma~\ref{op:lem:extend} for $(\R,\mathcal B(\R),\gamma)$, $C$ extends uniquely to a cell system over $(\R,\mathcal B(\R),\gamma)$, again denoted $C$.

So $C(\R)=W$, $C$ preserves $\cap$ and $\cup$, $\lambda\circ C=\operatorname{law}(n^+)$, and by \eqref{op:eq:rays}, $C([a,\infty))=n^+_{\ge a}$ and $C((-\infty,-a])=n^-_{\ge a}$: $(n^+,n^-,C)$ is a torus datum. The formulas for $C(\{t\})$, $C((t,\infty))$, $C((-\infty,t))$ are \eqref{op:eq:intervals} and \eqref{op:eq:rays}. Uniqueness is Lemma~\ref{gm:lem:cells}(3).
\end{proof}

\begin{lemma}[Integral opposite pairs]\label{op:lem:grade}
Let $R\in\N$ and $z,z'$ opposite points of $\mathcal M$ such that $\operatorname{law}(z)$ is carried by $Z_R=\{-R,\dots,R\}$. For $m\in\Z$ put $W_m=z_{\ge m}\cap z'_{\ge-m}$. Then $\operatorname{law}(z')$ is carried by $Z_R$, $W_m=0$ for $m\notin Z_R$, and
\[
 W=\bigoplus_{m=-R}^RW_m,\qquad z_{\ge m}=\bigoplus_{i\in Z_R,\ i\ge m}W_i,\qquad z'_{\ge-m}=\bigoplus_{i\in Z_R,\ i\le m}W_i\qquad(m\in\Z).
\]
A subspace $S\in\mathfrak L$ is split by $(z,z')$ if and only if $S=\sum_{m=-R}^R(S\cap W_m)$. If $C$ is the map of Proposition~\ref{op:prop:cells} for $(z,z')$, then $C(E)=\bigoplus_{m\in E\cap Z_R}W_m$ for every Borel $E$.
\end{lemma}

\begin{proof}
Let $\gamma=\operatorname{law}(z)$. By \eqref{op:eq:coupling}, $\operatorname{law}(z')$ is the image of $\gamma$ under $u\mapsto-u$, hence carried by $-Z_R=Z_R$. By Proposition~\ref{op:prop:cells}, $C(\{m\})=z_{\ge m}\wedge z'_{\ge-m}=W_m$ for $m\in\Z$; for $m\notin Z_R$, $\lambda(W_m)=\gamma(\{m\})=0$, so $W_m=0$. As $\lambda(C(\R\smallsetminus Z_R))=\gamma(\R\smallsetminus Z_R)=0$, $C(\R\smallsetminus Z_R)=0$.

For a Borel set $E$,
\[
 C(E)=C(E\cap Z_R)+C(E\smallsetminus Z_R)=\sum_{m\in E\cap Z_R}C(\{m\}),
\]
and the sum is direct, as $C(\{m\})\cap C(F)=C(\varnothing)=0$ for finite $F\not\ni m$. The cases $E=\R$, $[m,\infty)$, $(-\infty,m]$ give the three decompositions.

Let $S$ be split by $(z,z')$. Applying the last assertion of Lemma~\ref{gm:lem:cells}(1) successively to $F=\{-R\},\{-R+1\},\dots,\{R\}$, starting from $S=S\cap C(\R)$,
\[
 S=\sum_{m=-R}^R\bigl(S\cap C(\{m\})\bigr)+\bigl(S\cap C(\R\smallsetminus Z_R)\bigr)=\sum_{m=-R}^R(S\cap W_m).
\]
Conversely, let $S=\sum_m(S\cap W_m)$ and $E$ Borel. Then $S\cap W_m\subseteq S\cap C(E)$ for $m\in E$ and $S\cap W_m\subseteq S\cap C(\R\smallsetminus E)$ for $m\notin E$, so $S=(S\cap C(E))+(S\cap C(\R\smallsetminus E))$, and $S$ is split by Lemma~\ref{gm:lem:cells}(1).
\end{proof}

For opposite points $n,n'$ with cells $C$ (Proposition~\ref{op:prop:cells}), $\gamma=\operatorname{law}(n)$, and a Borel function $f:\R\to\R$ with $\int f^2\,d\gamma<\infty$, let $\mathcal P(f)$ be the family with steps $\mathcal P(f)_{\ge a}=C(\{f\ge a\})$ ($a\in\R$).

\begin{lemma}[Functions of an opposite pair; rounding]\label{op:lem:round}
Let $n,n'$ be opposite points of $\mathcal M$, $C$, $\gamma$ as above, and $f,g$ Borel functions with $\int f^2\,d\gamma,\int g^2\,d\gamma<\infty$.
\begin{enumerate}
\item $\mathcal P(f)$ is a point with law $f_*\gamma$, $\nu_{\mathcal P(f),\mathcal P(g)}=(f,g)_*\gamma$, $\operatorname{dist}(\mathcal P(f),\mathcal P(g))^2=\int(f-g)^2\,d\gamma$, $\mathcal P(\vartheta f)=\vartheta\cdot\mathcal P(f)$ for $\vartheta>0$, $\mathcal P(u)=n$ and $\mathcal P(-u)=n'$ for $u=\mathrm{id}_\R$.
\item $\mathcal P(f)$ and $\mathcal P(-f)$ are opposite, and $(\mathcal P(f),\mathcal P(-f),C\circ f^{-1})$ is a torus datum, where $(C\circ f^{-1})(G)=C(f^{-1}(G))$.
\item Every $S\in\mathfrak L$ and every point split by $(n,n')$ is split by $(\mathcal P(f),\mathcal P(-f))$.
\item Let
\[
 \delta>0,\qquad \theta\in\R,\qquad R\in\N,\qquad f(u)=\max\bigl(-R,\min(R,\lfloor u/\delta+\theta\rfloor)\bigr).
\]
Then $z=\mathcal P(f)$, $z'=\mathcal P(-f)$ are opposite points with laws carried by $\{-R,\dots,R\}$, every $S\in\mathfrak L$ split by $(n,n')$ is split by $(z,z')$, and for $-R<m\le R$
\[
 z_{\ge m}=n_{\ge\delta(m-\theta)},\qquad z'_{\ge1-m}=\bigvee_kn'_{\ge-\delta(m-\theta)+1/k}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
If $E_k\downarrow E$ are Borel, then $C(E)\subseteq\bigwedge_kC(E_k)$ and both have length $\gamma(E)$ (Lemma~\ref{c0:lem:lambda}(6)), so $C(E)=\bigwedge_kC(E_k)$ (Lemma~\ref{c0:lem:lambda}(3)). If $E_k\uparrow E$ are Borel, then $\bigvee_kC(E_k)\subseteq C(E)$ and both have length $\lim_k\gamma(E_k)=\gamma(E)$ (Lemma~\ref{c0:lem:lambda}(6)), so $C(E)=\bigvee_kC(E_k)$.

(1) The steps decrease; for $a_k\uparrow a$ strictly, $\{f\ge a_k\}\downarrow\{f\ge a\}$, so $\mathcal P(f)_{\ge a}=\bigwedge_k\mathcal P(f)_{\ge a_k}$; $\{f\ge-k\}\uparrow\R$ and $\{f\ge k\}\downarrow\varnothing$ give $\bigvee_a\mathcal P(f)_{\ge a}=W$ and $\bigwedge_a\mathcal P(f)_{\ge a}=0$. So $\mathcal P(f)$ is a filtration with $\lambda(\mathcal P(f)_{\ge a})=\gamma(\{f\ge a\})$, a point as $\int f^2\,d\gamma<\infty$.

Next,
\[
 \lambda(\mathcal P(f)_{\ge a}\wedge\mathcal P(g)_{\ge b})=\gamma(\{f\ge a,\ g\ge b\}),
\]
so the coupling is $(f,g)_*\gamma$ by uniqueness in Lemma~\ref{rp:lem:coupling}, and the distance is $\bigl(\int(u-v)^2\,d\nu_{\mathcal P(f),\mathcal P(g)}\bigr)^{1/2}$. For $\vartheta>0$,
\[
 \begin{gathered}
 \mathcal P(\vartheta f)_{\ge a}=C(\{\vartheta f\ge a\})=C(\{f\ge a/\vartheta\})=\mathcal P(f)_{\ge a/\vartheta}=(\vartheta\cdot\mathcal P(f))_{\ge a},\\
 \mathcal P(u)_{\ge a}=C([a,\infty))=n_{\ge a},\\
 \mathcal P(-u)_{\ge a}=C((-\infty,-a])=n'_{\ge a}.
 \end{gathered}
\]

(2) By (1) and Lemma~\ref{cm:lem:sumlaw}(1), $x=\mathcal P(f)\boxplus\mathcal P(-f)$ has law the image of $(f,-f)_*\gamma$ under $(v,w)\mapsto v+w$, i.e.\ $\delta_0$. So $\lambda(x_{\ge a})=1$ for $a\le0$ and $=0$ for $a>0$, and $x=0$ by strict monotonicity.

The map $C_f=C\circ f^{-1}$ preserves $\cap$, $\cup$ and $\R$, $\lambda\circ C_f=f_*\gamma=\operatorname{law}(\mathcal P(f))$, $C_f([a,\infty))=C(\{f\ge a\})=\mathcal P(f)_{\ge a}$ and
\[
 C_f((-\infty,-a])=C(\{-f\ge a\})=\mathcal P(-f)_{\ge a}.
\]

(3) Let $S$ be split by $(n,n')$ and $G$ Borel. By Lemma~\ref{gm:lem:cells}(1) for $(n,n',C)$ and $E=f^{-1}(G)$, $S=(S\cap C_f(G))+(S\cap C_f(\R\smallsetminus G))$; by Lemma~\ref{gm:lem:cells}(1) for the torus datum $(\mathcal P(f),\mathcal P(-f),C_f)$ of (2), $S$ is split by $(\mathcal P(f),\mathcal P(-f))$. For points apply this to the steps.

(4) $f$ is bounded and takes values in $\{-R,\dots,R\}$, so (1)--(3) apply. For $-R<m\le R$, $\{f\ge m\}=\{\lfloor u/\delta+\theta\rfloor\ge m\}=[\delta(m-\theta),\infty)$ and $\{-f\ge1-m\}=\{f\le m-1\}=\{\lfloor u/\delta+\theta\rfloor\le m-1\}=(-\infty,\delta(m-\theta))$; Proposition~\ref{op:prop:cells} gives the two formulas.
\end{proof}

By Lemma~\ref{op:lem:round}(4) and Lemma~\ref{op:lem:grade}, a subspace split by an opposite pair $(n,n')$ is graded by the spaces $W_m$ of the rounded pair $(z,z')$, for all $\delta,\theta,R$.

\begin{lemma}[Commuting cells]\label{op:lem:commsplit}
Let $\mathsf N=(n^+,n^-,C)$ and $\mathsf N'=(n'^+,n'^-,C')$ be torus data on a filtered space $\mathcal M$ over $K$ (Definition~\ref{rp:def:torus}) such that $n^+$ and $n^-$ are split by $(n'^+,n'^-)$. Then for all Borel $G,G'\subseteq\R$, with $G^c=\R\smallsetminus G$,
\[
 C'(G')=\bigl(C'(G')\cap C(G)\bigr)+\bigl(C'(G')\cap C(G^c)\bigr),\qquad C(G)=\bigl(C(G)\cap C'(G')\bigr)+\bigl(C(G)\cap C'(G'^c)\bigr).
\]
\end{lemma}

\begin{proof}
\emph{Exchange.} Let $X,X',Y,Y'\in\mathfrak L$ with $X\cap X'=Y\cap Y'=0$, $X+X'=Y+Y'=W$, and $X=(X\cap Y)+(X\cap Y')$, $X'=(X'\cap Y)+(X'\cap Y')$. Then $W=(X\cap Y)+(X'\cap Y)+(X\cap Y')+(X'\cap Y')$; the first two summands lie in $Y$, the last two in $Y'$, and the modular law with $Y\cap Y'=0$ gives
\begin{equation}\label{op:eq:exch}
 Y=(X\cap Y)+(X'\cap Y)+Y\cap\bigl((X\cap Y')+(X'\cap Y')\bigr)=(Y\cap X)+(Y\cap X'),
\end{equation}
and, as the hypotheses are symmetric in $(Y,Y')$, \eqref{op:eq:exch} with $Y$ and $Y'$ interchanged gives $Y'=(Y'\cap X)+(Y'\cap X')$.

\emph{First identity.} Fix $G'$, and put $Y=C'(G')$, $Y'=C'(G'^c)$; $Y\cap Y'=0$, $Y+Y'=W$ (Lemma~\ref{gm:lem:fcalc}(1)). The set $B$ of atoms of $\operatorname{law}(n^+)$ is countable. For $b\notin B$, $\lambda(C(\{b\}))=0$, so $C(\{b\})=0$ (Lemma~\ref{c0:lem:lambda}(3)), and
\[
 X_b=C([b,\infty))=n^+_{\ge b},\qquad X'_b=C((-\infty,b))=C((-\infty,b])=n^-_{\ge-b}.
\]
As steps of points split by $(n'^+,n'^-)$, $X_b,X'_b$ are split by $(n'^+,n'^-)$, so by Lemma~\ref{gm:lem:cells}(1) for $\mathsf N'$ they satisfy the hypothesis of \eqref{op:eq:exch}; hence $Y=(Y\cap X_b)+(Y\cap X'_b)$ for $b\notin B$, i.e.\ the integrand of \eqref{gm:eq:cellsplit} for $\mathsf N$ and $S=Y$ vanishes for $b\notin B$.

By \eqref{gm:eq:cellsplit}, $\langle\mathbb 1_Y,n^+\rangle+\langle\mathbb 1_Y,n^-\rangle=0$: $Y$ is split by $(n^+,n^-)$, and Lemma~\ref{gm:lem:cells}(1) for $\mathsf N$ gives the first identity.

\emph{Second identity.} By the first identity for $G'$ and $G'^c$, $C'(G')$ and $C'(G'^c)$ satisfy the hypothesis of \eqref{op:eq:exch} for $(X,X')=(C'(G'),C'(G'^c))$ and $(Y,Y')=(C(G),C(G^c))$; \eqref{op:eq:exch} gives the second identity.
\end{proof}

\emph{Families of opposite pairs.} Let $I$ be a countable set and $(n_l,n'_l)_{l\in I}$ opposite points of $\mathcal M$; let $C_l$ be the cells of $(n_l,n'_l)$ (Proposition~\ref{op:prop:cells}) and $\gamma_l=\operatorname{law}(n_l)$. Assume that for $l\ne k$ and Borel $G,G'\subseteq\R$
\begin{equation}\label{op:eq:split}
 C_k(G')=\bigl(C_k(G')\cap C_l(G)\bigr)+\bigl(C_k(G')\cap C_l(\R\smallsetminus G)\bigr).
\end{equation}
By Lemma~\ref{op:lem:commsplit} and Lemma~\ref{gm:lem:split}(2), \eqref{op:eq:split} holds if for $l\ne k$
\begin{equation}\label{op:eq:comm}
 \langle n_l,n_k\rangle+\langle n_l,n'_k\rangle=0=\langle n'_l,n_k\rangle+\langle n'_l,n'_k\rangle ,
\end{equation}
i.e.\ if $n_l,n'_l$ are split by $(n_k,n'_k)$. For a finite set $S\subseteq I$ let $\mathcal B_S$ be the Borel sets of $\R^S$, $x_l:\R^S\to\R$ the coordinates, and $\mathcal A_S$ the algebra of finite unions of boxes $\prod_{l\in S}A_l$, $A_l\subseteq\R$ intervals; it generates $\mathcal B_S$.

\begin{lemma}[Cells of a finite family]\label{op:lem:family}
In this situation, let $S\subseteq I$ be finite. There are a probability measure $\nu_S$ on $\mathcal B_S$ and a cell system $C_S$ over $(\R^S,\mathcal B_S,\nu_S)$ with
\[
 C_S\Bigl(\prod_{l\in S}A_l\Bigr)=\bigwedge_{l\in S}C_l(A_l)\qquad(A_l\subseteq\R\ \text{intervals});
\]
in particular $C_S(\{x_l\ge c\})=(n_l)_{\ge c}$, $C_S(\{-x_l\ge c\})=(n'_l)_{\ge c}$ and $\nu_S\circ x_l^{-1}=\gamma_l$ ($l\in S$, $c\in\R$).
\end{lemma}

\begin{proof}
\emph{Split subspaces.} Let $\mathcal T$ be the set of $T\in\mathfrak L$ with $T=(T\cap C_l(G))+(T\cap C_l(\R\smallsetminus G))$ for all $l\in S$ and Borel $G$. Then $W\in\mathcal T$; $C_k(G')\in\mathcal T$ for $k\in S$, by \eqref{op:eq:split} for $l\ne k$ and by $C_k(G')=C_k(G'\cap G)+C_k(G'\smallsetminus G)$ for $l=k$. $\mathcal T$ is closed under $+$, as $(T\cap C_l(G))+(T'\cap C_l(G))\subseteq(T+T')\cap C_l(G)$.

It is closed under $\cap$: let $T,T'\in\mathcal T$, $X=C_l(G)$, $X'=C_l(\R\smallsetminus G)$, so $W=X\oplus X'$; for $s\in T\cap T'$ the components of $s$ in $X\oplus X'$ lie in $T$ (as $T\in\mathcal T$) and in $T'$, hence $T\cap T'=(T\cap T'\cap X)+(T\cap T'\cap X')$.

Consequently, for $T\in\mathcal T$, $l\in S$, Borel $E,G$: $T\cap C_l(E)\in\mathcal T$, so $T\cap C_l(E)=(T\cap C_l(E\cap G))+(T\cap C_l(E\smallsetminus G))$; for a finite Borel partition $\mathcal P$ of $\R$ (into nonempty sets), induction on $|\mathcal P|$ gives
\begin{equation}\label{op:eq:onecoord}
 T=\bigoplus_{G\in\mathcal P}\bigl(T\cap C_l(G)\bigr).
\end{equation}
Indeed, for $|\mathcal P|=1$, $\mathcal P=\{\R\}$ and $T\cap C_l(\R)=T$. For $|\mathcal P|\ge2$ choose $G_0\ne G_1$ in $\mathcal P$ and let $\mathcal P'=(\mathcal P\smallsetminus\{G_0,G_1\})\cup\{G_0\cup G_1\}$, a Borel partition with $|\mathcal P'|=|\mathcal P|-1$. The induction hypothesis for $\mathcal P'$ and the identity above with $E=G_0\cup G_1$, $G=G_0$ give
\[
 T=\sum_{G\in\mathcal P'}\bigl(T\cap C_l(G)\bigr)=\sum_{G\in\mathcal P\smallsetminus\{G_0,G_1\}}\bigl(T\cap C_l(G)\bigr)+\bigl(T\cap C_l(G_0)\bigr)+\bigl(T\cap C_l(G_1)\bigr).
\]
The sum is direct: for $G\in\mathcal P$, $\sum_{G'\in\mathcal P\smallsetminus\{G\}}C_l(G')=C_l(\R\smallsetminus G)$ and $C_l(G)\cap C_l(\R\smallsetminus G)=C_l(\varnothing)=0$.

\emph{Grids.} For each $l\in S$ let $\mathcal P_l$ be a finite Borel partition of $\R$. For a grid box $B=\prod_lG_l$ ($G_l\in\mathcal P_l$) put $X_B=\bigwedge_{l\in S}C_l(G_l)$. Applying \eqref{op:eq:onecoord} successively for the elements $l_1,\dots,l_r$ of $S$ (the partial meets $T\cap C_{l_1}(G_{l_1})\cap\dots\cap C_{l_j}(G_{l_j})$ lie in $\mathcal T$) gives, for $T\in\mathcal T$,
\begin{equation}\label{op:eq:grid}
 T=\bigoplus_B(T\cap X_B),\qquad\text{in particular}\qquad W=\bigoplus_BX_B .
\end{equation}
If $E_l$ is a union of elements of $\mathcal P_l$ ($l\in S$), then $T=\bigwedge_lC_l(E_l)\in\mathcal T$, and $T\cap X_B=X_B$ if $B\subseteq\prod_lE_l$, while $T\cap X_B\subseteq C_l(E_l)\cap C_l(G_l)=0$ if $G_l\cap E_l=\varnothing$ for some $l$; so by \eqref{op:eq:grid}
\begin{equation}\label{op:eq:box}
 \bigwedge_{l\in S}C_l(E_l)=\bigoplus_{B\subseteq\prod_lE_l}X_B .
\end{equation}

\emph{The algebra.} Every $E\in\mathcal A_S$ is a union of grid boxes for the cut partitions $\mathcal P_l=\pi_{T_l}$, $T_l$ the endpoints of the $l$-th factors of the boxes forming $E$; put $C_S(E)=\sum_{B\subseteq E}X_B$. If each $\mathcal P_l$ is refined to $\mathcal P'_l$, then each $X_B$ is the direct sum of the $X_{B'}$, $B'\subseteq B$ a box of the finer grid, by \eqref{op:eq:box}; so $C_S(E)$ does not depend on the grid.

For $E,F\in\mathcal A_S$ on a common grid, \eqref{op:eq:grid} and \eqref{op:eq:dsum} give $C_S(E\cap F)=C_S(E)\cap C_S(F)$, $C_S(E\cup F)=C_S(E)+C_S(F)$, $C_S(\R^S)=W$, and $\nu_0=\lambda\circ C_S$ is finitely additive on $\mathcal A_S$. By \eqref{op:eq:box}, $C_S(\prod_lA_l)=\bigwedge_lC_l(A_l)$; in particular $\nu_0(\{x_l\in A\})=\lambda(C_l(A))=\gamma_l(A)$ for every finite union $A$ of intervals.

\emph{$\sigma$-additivity.} Let $E\in\mathcal A_S$ and $\varepsilon>0$. Write $E$ as a disjoint union of boxes $\prod_lA_{jl}$, $j\le J$. Every interval is an increasing union of compact intervals, so there are compact intervals $I_{jl}\subseteq A_{jl}$ with $\gamma_l(A_{jl}\smallsetminus I_{jl})<\varepsilon/(J|S|+1)$.

Then $K_c=\bigcup_j\prod_lI_{jl}\in\mathcal A_S$ is compact, $K_c\subseteq E$, and since $\prod_lA_{jl}\smallsetminus\prod_lI_{jl}\subseteq\bigcup_l\{x_l\in A_{jl}\smallsetminus I_{jl}\}$, finite additivity gives $\nu_0(E\smallsetminus K_c)<\varepsilon$.

Now let $E_k\in\mathcal A_S$ decrease to $\varnothing$, and choose such compact $K_{c,k}\subseteq E_k$ with $\nu_0(E_k\smallsetminus K_{c,k})<2^{-k}\varepsilon$. As $\bigcap_kK_{c,k}=\varnothing$, compactness gives $N$ with $\bigcap_{k\le N}K_{c,k}=\varnothing$; so
\[
 E_N\subseteq\bigcup_{k\le N}(E_k\smallsetminus K_{c,k}),\qquad \nu_0(E_N)<\varepsilon.
\]

Hence $\nu_0(E_k)\to0$, $\nu_0$ is countably additive on $\mathcal A_S$, and it extends to a probability measure $\nu_S$ on $\mathcal B_S$ \cite[Theorem~3.1 (3rd ed.)]{Billingsley}.

\emph{Extension.} Lemma~\ref{op:lem:extend} for $(\R^S,\mathcal B_S,\nu_S)$ and $C_0=C_S|_{\mathcal A_S}$ gives the cell system $C_S$. Finally $\{x_l\ge c\}$ and $\{-x_l\ge c\}$ are boxes with factors $[c,\infty)$, resp.\ $(-\infty,-c]$, at $l$ and $\R$ elsewhere, and $\nu_S\circ x_l^{-1}$ and $\gamma_l$ agree on intervals.
\end{proof}

\begin{proposition}[Cells of a Gaussian model]\label{op:prop:model}
Let $X$ be a Gaussian model of level $m$ and variance $\kappa$ on a filtered space $\Omega$ over $K$ (Definition~\ref{gm:def:model}), with Gaussian datum $\zeta$, and $\mu_m=\mathcal N(0,(m+1)\kappa)^{\otimes\N}$ on the Borel sets $\mathcal B$ of $\R^{\N}$. There is a cell system $C$ over $(\R^{\N},\mathcal B,\mu_m)$ with
\[
 C(\{x:x_l\ge c\})=\zeta\langle e_l\rangle_{\ge c},\qquad C(\{x:-x_l\ge c\})=\zeta H_l(1)_{\ge c}\qquad(l\in\N,\ c\in\R).
\]
\end{proposition}

\begin{proof}
Put
\[
 n_l=\zeta\langle e_l\rangle,\qquad n'_l=\zeta H_l(1),\qquad \sigma^2=(m+1)\kappa,\qquad \gamma=\mathcal N(0,\sigma^2).
\]
As $\langle e_l\rangle\oplus H_l(1)=V_m$, $n_l,n'_l$ are opposite (Lemma~\ref{gm:lem:datum}(1)). For $l\ne k$, $\langle e_l\rangle\cap\langle e_k\rangle=0$, $e_l\in H_k(1)$, $e_k\in H_l(1)$ and $H_l(1)+H_k(1)=V_m$, so by (G2), with $\langle e_l\rangle$ finitely generated and $H_k(1)$ cofinite,
\[
 \langle n_l,n_k\rangle=\kappa\,\ell(0)=0,\qquad \langle n_l,n'_k\rangle=-\kappa\,\ell(\langle e_l\rangle,H_k(1))=0,\qquad \langle n'_l,n'_k\rangle=\kappa\,\ell(V_m,V_m)=0,
\]
and $\langle n'_l,n_k\rangle=\langle n_k,n'_l\rangle=-\kappa\,\ell(\langle e_k\rangle,H_l(1))=0$ as $e_k\in H_l(1)$; so \eqref{op:eq:comm}, hence \eqref{op:eq:split}, holds with $I=\N$. Let $\nu_S$, $C_S$ be as in Lemma~\ref{op:lem:family} for finite $S\subset\N$.

\emph{Finite-dimensional laws.} $C_S$ is a cell system over $(\R^S,\mathcal B_S,\nu_S)$ with $C_S(\{x_l\ge c\})=\zeta\langle e_l\rangle_{\ge c}$ and $C_S(\{-x_l\ge c\})=\zeta H_l(1)_{\ge c}$ for $l\in S$, and every point of the cone $\mathcal K_1$ of $\{\zeta N:\ N\ 1\text{-standard}\}$ is normal by (G3) for $g=1$. As $L_0(a)=0$ and $L_{m+1}(a)=\langle a\rangle$,
\[
 \langle e_l\rangle=\textstyle\sum_{k<l}L_0(e_k)+L_{m+1}(e_l),\qquad H_l(1)=\textstyle\sum_{k<l}L_{m+1}(e_k)+L_0(e_l)+T_{l+1}(1)
\]
are $1$-standard, so $n_l,n'_l\in\mathcal K_1$ are normal, and $\|n_l\|^2=\kappa\,\ell(\langle e_l\rangle)=\sigma^2$ (Lemma~\ref{gm:lem:datum}(2)). In the notation $\mathcal P=\mathcal P_{C_S}$ of \S\ref{gm:sss:fcalc} (points of functions): $\nu_S\circ x_l^{-1}=\gamma_l=\operatorname{law}(n_l)=\gamma$ by Lemma~\ref{op:lem:family}, so $\int x_l^2\,d\nu_S=\sigma^2$; $\mathcal P(x_l)=n_l$ and $\mathcal P(-x_l)=n'_l$, as the steps agree; and for $l\ne k$ in $S$, by the distance formula for $\mathcal P$, Lemma~\ref{rp:lem:metric}(5) and (G2), $\int x_lx_k\,d\nu_S=\langle n_l,n_k\rangle=0$.

For $s\in\R^S$ put $u_s=\sum_ls_lx_l$ and $y_l=n_l$ $(s_l\ge0)$, $y_l=n'_l$ $(s_l<0)$; then $\int u_s^2\,d\nu_S=\sigma^2|s|^2$ and, by $\mathcal P(\vartheta u)=\vartheta\cdot\mathcal P(u)$ $(\vartheta\ge0)$, $\mathcal P(u+u')=\mathcal P(u)\boxplus\mathcal P(u')$,
\[
 \mathcal P(u_s)=\mathop{\boxplus}_{l\in S}|s_l|\cdot y_l\in\mathcal K_1 .
\]
So $(u_s)_*\nu_S=\operatorname{law}\mathcal P(u_s)=\mathcal N(0,\sigma^2|s|^2)$, i.e.\ $\int e^{i\langle s,y\rangle}\,d\nu_S(y)=e^{-\sigma^2|s|^2/2}=\int e^{i\langle s,y\rangle}\,d\gamma^{\otimes S}(y)$ for all $s\in\R^S$, and $\nu_S=\gamma^{\otimes S}$ by the uniqueness theorem for Fourier transforms of finite Borel measures on $\R^S$.

\emph{Consistency.} Let $S\subseteq S'$ be finite and $\mathrm{pr}:\R^{S'}\to\R^S$ the restriction. Then $E\mapsto C_{S'}(\mathrm{pr}^{-1}E)$ is a cell system over $(\R^S,\mathcal B_S,\gamma^{\otimes S})$ which agrees with $C_S$ on boxes, as
\[
 C_{S'}(\prod_{l\in S}A_l\times\R^{S'\smallsetminus S})=\bigwedge_{l\in S}C_l(A_l)\wedge W,
\]
hence on $\mathcal A_S$. By the uniqueness in Lemma~\ref{op:lem:extend}, $C_{S'}\circ\mathrm{pr}^{-1}=C_S$.

\emph{The cylinder algebra.} For finite $S\subset\N$ let $\pi_S:\R^{\N}\to\R^S$ be the restriction. The cylinder sets $\pi_S^{-1}(E)$ ($S$ finite, $E\in\mathcal B_S$) form an algebra $\mathcal C$ generating $\mathcal B$ (proof of Lemma~\ref{gm:lem:coordlaw}). Put $C_0(\pi_S^{-1}E)=C_S(E)$.

If $\pi_S^{-1}E=\pi_{S'}^{-1}E'$, then with $S''=S\cup S'$ the two sets $E\times\R^{S''\smallsetminus S}$ and $E'\times\R^{S''\smallsetminus S'}$ coincide, so $C_S(E)=C_{S''}(E\times\R^{S''\smallsetminus S})=C_{S'}(E')$ by consistency; thus $C_0$ is well defined.

Computing on a common $S$, $C_0$ preserves $\cap$, $\cup$, $C_0(\R^{\N})=W$, and
\[
 \lambda(C_0(\pi_S^{-1}E))=\gamma^{\otimes S}(E)=\mu_m(\pi_S^{-1}E).
\]
Lemma~\ref{op:lem:extend} for $(\R^{\N},\mathcal B,\mu_m)$ gives a cell system $C$ extending $C_0$, and $C(\{x_l\ge c\})=C_{\{l\}}([c,\infty))=\zeta\langle e_l\rangle_{\ge c}$,
\[
 C(\{-x_l\ge c\})=C_{\{l\}}((-\infty,-c])=\zeta H_l(1)_{\ge c}.
\]
\end{proof}

By Proposition~\ref{op:prop:model}, the assertion of Proposition~\ref{mp:inp:cells} holds with $\nu=\mu_m$; by Lemma~\ref{gm:lem:coordlaw}, $\mu_m$ is the only possible measure.


\section{The Frobenius property and the block data}\label{fb:ss:blocks}
\sectionopening{We derive the Frobenius property (R7) of \S\ref{sssec:engine}, the identities and the orthogonality required of a Frobenius block datum in (R1), and clause (B) of (R7), from the Gaussian data of \S\ref{mp:ss:datum} and Gaussian models realizing their module points at all levels $o<n$ (hypothesis (D-model) of Definition~\ref{mp:def:Dmodel}). In \S\ref{fb:sss:setting} we recall (D-model) and define the functors $\xi^{(o)}$ of the line families at the levels $o<n$ (Definition~\ref{gm:def:functor}, Theorem~\ref{ob:thm:orbit}); they satisfy (R2) and (R6) (Lemma~\ref{fb:lem:functor}). In \S\ref{fb:sss:orth} we prove that centred points and points supported on disjoint sets of factors are orthogonal (Theorem~\ref{fb:thm:orth}), from the independence of partition steps and an estimate for averages of renamed copies (Lemmas~\ref{fb:inp:indep} and~\ref{fb:inp:avg}, proved in \S\ref{id:ss:indep}). In \S\ref{fb:sss:factor} we prove that points supported on a finite set $I$ of factors are split by the opposite pair $(\eta_I,\theta_I)$ of the partition point of the coordinates on $I$ and the factor point of $I$ (Proposition~\ref{fb:prop:factor}), and derive a splitting criterion (Lemma~\ref{fb:lem:crit}). In \S\ref{fb:sss:levels} we prove the level comparison $\xi^{(o)}(Z^{[o+1]},w,\delta_o)=\xi^{(n-1)}(Z,w,\delta_o)$ for matrices $w$ with one covector (Theorem~\ref{fb:thm:levels}), first for congruences to integer vectors (Lemma~\ref{fb:lem:integer}), then for the vectors $e_a+p^c[t]e_b$ (Proposition~\ref{fb:prop:pair}, from the comparison of the transported coordinate torus data of the two levels, Lemmas~\ref{fb:lem:torcmp}, \ref{fb:lem:Nprime}, \ref{fb:lem:Nn}, Theorem~\ref{fb:thm:orth} and the splitting of Proposition~\ref{fb:inp:pair}), and then in general by an averaging argument. In \S\ref{fb:sss:blocks} we construct the block data and prove (R7) with (B) (Theorem~\ref{fb:thm:R7}), using the orbit families of the models at the levels $o<n$ and the transported coordinate tori of the standard pair (Lemma~\ref{fb:lem:onerow}, Proposition~\ref{fb:prop:std}), which rest on the formula for $\mathfrak z H_l(1)$ of Proposition~\ref{mp:inp:modpts}(d).}

\subsection{The models at all levels and their functors}\label{fb:sss:setting}
We state the hypothesis (D-model), define the functors $(\zeta^{(o)},\xi^{(o)})$, $o<n$, and collect their properties from \S\ref{gm:sss:functor}, \S\ref{gm:sss:move} and Lemma~\ref{rp:lem:R2}; we also compute the values of $\zeta^{(o)}$ at unit weights (Lemma~\ref{fb:lem:functor}).

Let $p\ge7$, $n\ge1$, and assume (DS) of Definition~\ref{mp:def:DS} for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$; put $\kappa=\kappa(\gamma,\gamma)$. For $o<n$ let $q_o=p^{o+1}$ and $\mathfrak z_{o,\iota}=\mathfrak z_{\gamma,\mathrm{lam},o,\iota}$ (Definition~\ref{mp:def:modpts}). Images of injections $\iota:\N\to\N$ are written $\iota(\N)$.

\begin{remark}[Hypothesis (D-model)]
Throughout, \emph{(D-model)} is the hypothesis of Definition~\ref{mp:def:Dmodel}: models $X^{o,\iota}$ of level $o$ and variance $\kappa$ with complete coordinate torus data on filtered spaces $\Omega^{o,\iota}$ and morphisms $\varphi^{o,\iota}:\Omega^{o,\iota}\to\mathfrak W'$ preserving normalized length, for $o<n$ and all injections $\iota$, with (a) $\varphi^{o,\iota}_*\zeta_{X^{o,\iota}}(N)=\mathfrak z_{o,\iota}(N)$ for admissible $N\subseteq V_o$, (b) (Z1)--(Z4) of Proposition~\ref{gm:prop:move} for $\iota=\mathrm{id}$ at the level $o+1$ (standard coordinates $S^{(q_o)}_l$, factors $f^{(q_o)}_l$), (c) the orthogonality of the module points of injections with disjoint images, and (d) the level relations, which are Lemma~\ref{fb:lem:levelrel} below.

It holds under the hypotheses of Corollary~\ref{mp:cor:Dmodel}; (d) holds under (DS) alone, and (c) also follows under (DS) (with Proposition~\ref{ex:inp:dcone}, which applies as $p\ge7$ and $(\mathfrak W',F)$ is dense) from Corollary~\ref{fb:cor:Dc} below and Proposition~\ref{mp:inp:modpts}(g), which says that every admissible module point $\mathfrak z_{o,\iota}(N)$ is centred, i.e.\ $\langle\mathfrak z_{o,\iota}(N),y\rangle\le0$ for every invariant point $y$ (Definition~\ref{ex:def:meas}).
\end{remark}

\begin{lemma}[Level relations]\label{fb:lem:levelrel}
Let $o<n$, $q=q_o$, $\iota$ an injection, $a\in V_o$ primitive, $k\le o+1$ and $g\in\mathcal G$.
\begin{enumerate}
\item $g\cdot\mathfrak z_{o,\iota}L_k(a)=Z^k_\gamma\bigl((g\cdot S^{(q)}_{\iota,a})^{[k]}\bigr)=G^{o+1}_{\gamma,k}\bigl(g\cdot S^{(q)}_{\iota,a}\bigr)$.
\item For $o\le o'<n$ and a uniform $Y:\Omega_0\to\Z/p^{o'+1}\Z$, $G^{o+1}_{\gamma,k}(Y^{[o+1]})=G^{o'+1}_{\gamma,k}(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{mp:lem:cyclic}, (S2) and $g\cdot(E^{[k]})=(g\cdot E)^{[k]}$ (proof of Lemma~\ref{mp:lem:support}),
\[
 g\cdot\mathfrak z_{o,\iota}L_k(a)=g\cdot Z^k_\gamma((S^{(q)}_{\iota,a})^{[k]})=Z^k_\gamma((g\cdot S^{(q)}_{\iota,a})^{[k]}).
\]
 (2) $(Y^{[o+1]})^{[k]}=Y^{[k]}$ for $k\le o+1$, as $Y\mapsto Y^{[k]}$ is the reduction modulo $p^k$; apply Definition~\ref{mp:def:datum}.
\end{proof}

\emph{Functors at the level $o$.} Assume (D-model) and let $o<n$. By Theorem~\ref{ob:thm:orbit}, $X^{o,\iota}$ has an orbit family $\mathrm{pt}^{o,\iota}$ and a line family $(\mathrm{pt}^{o,\iota},\Lambda^{o,\iota})$, unique on their arguments. Let $(\zeta^{(o)},\xi^{(o)})$ be the functor of $(\varphi^{o,\mathrm{id}},\Lambda^{o,\mathrm{id}})$ on $\mathfrak W'$ (Definition~\ref{gm:def:functor} with $n$ replaced by $o+1$, standard coordinates $S^{(q_o)}_l$, and a fixed choice of coordinate maps); it is defined on jointly uniform families of $\Z/q_o\Z$-valued variables.

For a family $Z$ of $\Z/p^n\Z$-valued variables put $Z^{[o+1]}=(Z_k^{[o+1]})_k$; if $Z$ is jointly uniform, so is $Z^{[o+1]}$. For matrices with one covector we write $\delta_j$ for the unit weight at the index $j$, and $e_a$ for the vector with entry $1$ at $a$.

\begin{lemma}\label{fb:lem:functor}
Assume (D-model) and let $o<n$.
\begin{enumerate}
\item $(\varphi^{o,\mathrm{id}},\Lambda^{o,\mathrm{id}})$ has the move property (M), and $(\zeta^{(o)},\xi^{(o)})$ satisfies (T1), the base, pull and equivariance identities, (T2$^\circ$), (T3$^\circ$), (T4), and the properties of $\zeta$ in Proposition~\ref{gm:prop:functor}(4), all at the level $o+1$ and the parameter $\kappa$.
\item $(\zeta^{(o)},\xi^{(o)})$ satisfies all identities of (R2) and (R6) at $\kappa$, with $n$ replaced by $o+1$.
\item For a uniform $E:\Omega_0\to\Z/q_o\Z$ (a family indexed by one element) and $j\le o$,
\[
 \zeta^{(o)}(E,\delta_j)=Z^{j+1}_\gamma(E^{[j+1]})=G^{o+1}_{\gamma,j+1}(E).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $X^{o,\mathrm{id}}$ has complete coordinate torus data and (Z1)--(Z4) hold by (D-model)(b); Proposition~\ref{gm:prop:move} gives (M). So the hypotheses of Proposition~\ref{gm:prop:functor} hold at the level $o+1$: $X^{o,\mathrm{id}}$ has variance $\kappa$ and complete coordinate torus data, $\mathcal G$ acts on $\mathfrak W'$ by automorphisms preserving normalized length (Definition~\ref{mp:def:pspace}), and $(\varphi^{o,\mathrm{id}},\Lambda^{o,\mathrm{id}})$ has (M).

Hence: (T1) is Lemma~\ref{gm:lem:congr}; the base identity $\xi^{(o)}(E,1,a)=\zeta^{(o)}(E,a)$ is the definition of $\zeta^{(o)}=\zeta_{\Lambda^{o,\mathrm{id}}}$; equivariance and pull are Proposition~\ref{gm:prop:functor}(2),(3); the properties of $\zeta^{(o)}$ are Proposition~\ref{gm:prop:functor}(4); (T4) is Proposition~\ref{gm:prop:functor}(5); (T2$^\circ$) is Proposition~\ref{gm:prop:functor}(6); and (T3$^\circ$) is Lemma~\ref{gm:lem:ext}, whose hypotheses are those of Proposition~\ref{gm:prop:move}, verified above.

(2) By Lemma~\ref{rp:lem:torus}(1), (T2$^\circ$) and (T3$^\circ$) give (T2) and (T3). The hypotheses of Lemma~\ref{rp:lem:R2} are the base, pull and equivariance identities, (T1)--(T4), and the additivity, homogeneity, Gram identity, normality and restriction identity of $\zeta$ in (R1); they hold by (1). Lemma~\ref{rp:lem:R2} gives (R2) and (R6).

(3) Let $E$ be indexed by $\{\beta\}$, $l=\iota_{\{\beta\}}(\beta)$ and $g_E$ the coordinate map, $g_E\cdot S^{(q_o)}_l=E$. By $\zeta^{(o)}(E,a)=\xi^{(o)}(E,1,a)$ and Definition~\ref{gm:def:functor} with $M=1$, $\widehat{M_\beta}=e_l$, and by (L2) of the line family ($e_l=g_0$ for the permutation $g$ exchanging $e_0$ and $e_l$), $\zeta^{(o)}(E,\delta_j)=g_E\cdot\varphi^{o,\mathrm{id}}_*\Lambda^{o,\mathrm{id}}(e_l,j+1)=g_E\cdot\varphi^{o,\mathrm{id}}_*\zeta_{X^{o,\mathrm{id}}}L_{j+1}(e_l)$: all other terms of the iterated sum have weight $0$, and $0\cdot y=0$ (Definition~\ref{rp:def:points}), $x\boxplus0=0\boxplus x=x$ (Lemma~\ref{rp:lem:inner}(2)).

By (D-model)(a) and Lemma~\ref{fb:lem:levelrel}(1) with $\iota=\mathrm{id}$, $a=e_l$, this is $Z^{j+1}_\gamma((g_E\cdot S^{(q_o)}_l)^{[j+1]})=Z^{j+1}_\gamma(E^{[j+1]})$.
\end{proof}

\subsection{Points supported on disjoint sets of factors}\label{fb:sss:orth}
We prove that a centred point and a point supported on disjoint finite sets of factors are orthogonal (Theorem~\ref{fb:thm:orth}). The proof uses the functional $\Upsilon_z$ of Lemma~\ref{rp:lem:superadd} on the subobjects of all powers (Lemma~\ref{fb:lem:ups}), the approximation of the steps of supported points by subobjects generated away from a given set (Lemma~\ref{fb:lem:approx}), and an averaging over renamed copies (Lemma~\ref{fb:lem:vanish}); it rests on Lemmas~\ref{fb:inp:indep} and~\ref{fb:inp:avg}.

Let $(\mathfrak W',F)$ be a filtered space with partition points (Definition~\ref{mp:def:pspace}), with lattices $\mathcal D(\iota)$ and normalized length $\lambda$.

\emph{Supports and renamings.} Let $I\subset\N^2$ be a finite set of factors. A point $y$, resp.\ a subobject $S\in\mathcal D(\iota)$, is \emph{supported on $I$} if $h\cdot y=y$, resp.\ $h\cdot S=S$, for every $h\in\mathcal G$ acting through a finite set disjoint from $I$ (\S\ref{gm:sss:move}); for $I=\{f\}$ this is the support of \S\ref{gm:sss:move}.

A point $x$ is \emph{centred} if $\langle x,y\rangle\le0$ for every invariant point $y$ (Definition~\ref{ex:def:meas}). A \emph{renaming} is a permutation $\sigma$ of $\N^2$ moving finitely many factors with $\sigma(\{a\}\times\N)=\{a\}\times\N$ for all $a$; then $\pi_\sigma(\omega)_{\sigma(f)}=\omega_f$ defines $\pi_\sigma\in\mathcal G$ acting through $\{f:\sigma(f)\ne f\}$, as in \S\ref{gm:sss:move}, and $\pi_\sigma\pi_I=\pi_{\sigma(I)}$, $\pi_\sigma\pi^I=\pi^{\sigma(I)}$ for the image partitions.

If $h$ acts through $J$, then $\pi_\sigma^{-1}h\pi_\sigma$ acts through $\sigma^{-1}(J)$; hence $\pi_\sigma\cdot y$ is supported on $\sigma(I)$ if $y$ is supported on $I$, and $x\in\mathcal P$ depending on $I$ gives $\pi_\sigma x$ depending on $\sigma(I)$.

\emph{Generated subobjects.} For a finite set $I$ let $\mathcal U_I$ be the set of steps $F(x)_{\ge a}$, $a\in\R$, of the partition points of the $x\in\mathcal P$ depending on a finite set disjoint from $I$; let $\mathrm{St}_I(\iota)\subseteq\mathcal D(\iota)$ be the smallest families with $\mathcal U_I\subseteq\mathrm{St}_I(\{1\})$, $0\in\mathrm{St}_I(\iota)$, closed under $\cap$, $+$, images and preimages by matrices over $K$; and let $\mathcal D_I(\iota)$ be the set of $T\in\mathcal D(\iota)$ with $\inf\{\mathrm d(T,T_0):T_0\in\mathrm{St}_I(\iota)\}=0$.

If $(\mathfrak W',F)$ is dense, then $\mathcal D_\varnothing(\iota)=\mathcal D(\iota)$; $W^\iota=t^{-1}0\in\mathrm{St}_I(\iota)$ for the zero matrix $t$.

\begin{lemma}\label{fb:lem:dep}
\begin{enumerate}
\item If $x\in\mathcal P$ depends on $I$ and $h\in\mathcal G$ acts through $J$ with $I\cap J=\varnothing$, then $hx=x$; hence $F(x)$ is supported on $I$.
\item Every $S\in\mathrm{St}_I(\iota)$ is supported on some finite $I'$ with $I\cap I'=\varnothing$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $h(\omega)=(e(\omega_J),\omega_{\N^2\smallsetminus J})$. Then $h$ preserves $\omega_I$, and maps the class $\{\omega_{\N^2\smallsetminus I}=c\}$ of $\pi^I$ onto the class $\{\omega_{\N^2\smallsetminus I}=c'\}$, $c'$ the image of $c$ under $e$ on the coordinates $J$. For $t>0$ the classes of $x(t)\ge\pi_I$ are unions of fibres of $\omega_I$, so $h(x(t))=x(t)$.

For $t\le0$ the classes of $x(t)=(x(t)\vee\pi_I)\wedge\pi^I$ are the sets $C\cap\{\omega_{\N^2\smallsetminus I}=c\}$, $C$ a class of $x(t)\vee\pi_I\ge\pi_I$, and $h$ permutes them. So $hx=x$ and $h\cdot F(x)=F(hx)=F(x)$ (Definition~\ref{mp:def:pspace}).

(2) By (1), each $U\in\mathcal U_I$ is supported on a finite set disjoint from $I$, and $0$ on $\varnothing$. Elements of $\mathcal G$ commute with $\cap$, $+$, images and preimages (Definition~\ref{c0:def:filtered}(3)), so $S\ast S'$ is supported on $I_1\cup I_2$ if $S$, $S'$ are supported on $I_1$, $I_2$. Induction over the generation.
\end{proof}

For a point $z$ put $r_z(b)=\lambda(z_{\ge b})$ for $b>0$ and $r_z(b)=1-\lambda(z_{\ge b})$ for $b\le0$, so that $\int_\R r_z=\int|u|\,d\operatorname{law}(z)\le\|z\|$, and let $\bar z=\int u\,d\operatorname{law}(z)$. For $X\in\mathfrak L$ let $X^\iota=\bigoplus_{i\in\iota}X\in\mathcal D(\iota)$ (Lemma~\ref{c0:lem:lambda}(5)), and for $S\in\mathcal D(\iota)$
\[
 \Upsilon_z(S)=\int_\R\bigl(\lambda(S\cap(z_{\ge b})^\iota)-[b\le0]\,\lambda(S)\bigr)\,db ;
\]
for $\iota=\{1\}$ this is $\Upsilon_z$ of Lemma~\ref{rp:lem:superadd}.

\begin{lemma}\label{fb:lem:ups}
Let $z,z'$ be points, $\iota,\kappa$ finite, $t\in K^{\kappa\times\iota}$, $A,B\in\mathcal D(\iota)$, $B'\in\mathcal D(\kappa)$ and $g\in\mathcal G$.
\begin{enumerate}
\item $|\Upsilon_z(A)|\le|\iota|\,\|z\|$, $\Upsilon_z(0)=0$, $\Upsilon_z(W^\iota)=|\iota|\,\bar z$, $\Upsilon_0(A)=0$ and $\Upsilon_{g\cdot z}(g\cdot A)=\Upsilon_z(A)$.
\item $\Upsilon_z(A)+\Upsilon_z(B)\le\Upsilon_z(A+B)+\Upsilon_z(A\cap B)$.
\item $\Upsilon_z(A)\le\Upsilon_z(A\cap t^{-1}0)+\Upsilon_z(tA)$.
\item $\Upsilon_z(W^\iota)+\Upsilon_z(B'\cap tW^\iota)\le\Upsilon_z(t^{-1}B')+\Upsilon_z(tW^\iota)$.
\item $|\Upsilon_z(A)-\Upsilon_z(B)|\le\int_\R\min\bigl(2\,\mathrm d(A,B),|\iota|\,r_z(b)\bigr)\,db$.
\item $\Upsilon_z(A)+\Upsilon_{z'}(A)\le\Upsilon_{z\boxplus z'}(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $X_b=z_{\ge b}$ and $f_A(b)$ for the integrand. For $C\in\mathcal D(\iota)$, (C5) with $B'=0$ and Lemma~\ref{c0:lem:lambda}(1) give
\begin{equation}\label{fb:eq:rank}
 \lambda(C)=\lambda(tC)+\lambda(C\cap t^{-1}0),
\end{equation}
and $tX^\iota\subseteq X^\kappa$, as $t$ has entries in $K$.

(1) $\lambda(X^\iota)=|\iota|\lambda(X)$, so $0\le f_A(b)\le|\iota|\lambda(X_b)$ for $b>0$ and $0\le-f_A(b)=\operatorname{rel}(A,X_b^\iota)\le\operatorname{rel}(W^\iota,X_b^\iota)=|\iota|(1-\lambda(X_b))$ for $b\le0$ (Lemma~\ref{c0:lem:lambda}(2)); so $|f_A|\le|\iota|r_z$. For $A=W^\iota$,
\[
 f_A(b)=|\iota|(\lambda(X_b)-[b\le0]),\qquad \int_\R(\lambda(X_b)-[b\le0])\,db=\bar z.
\]

For $z=0$,
\[
 f_A(b)=[b\le0](\lambda(A)-\lambda(A))=0.
\]
The action of $g$ is an automorphism preserving $\lambda$ and commuting with preimages and $\cap$, so
\[
 g(X^\iota)=(gX)^\iota,\qquad \lambda(gA\cap(gX_b)^\iota)=\lambda(A\cap X_b^\iota).
\]

(2) As in Lemma~\ref{rp:lem:superadd}(1), by modularity in $\mathcal D(\iota)$.

(3) By \eqref{fb:eq:rank} for $C=A\cap X_b^\iota$ and $C=A$,
\[
 \lambda(A\cap X_b^\iota)=\lambda(t(A\cap X_b^\iota))+\lambda(A\cap t^{-1}0\cap X_b^\iota)\le\lambda(tA\cap X_b^\kappa)+\lambda(A\cap t^{-1}0\cap X_b^\iota),
\]
and $\lambda(A)=\lambda(tA)+\lambda(A\cap t^{-1}0)$.
So $f_A\le f_{A\cap t^{-1}0}+f_{tA}$; integrate.

(4) Put $P=tX_b^\iota\subseteq Q=tW^\iota\cap X_b^\kappa$. Since $t(t^{-1}B'\cap X_b^\iota)=B'\cap P$, \eqref{fb:eq:rank} gives
\[
 \lambda(t^{-1}B'\cap X_b^\iota)=\lambda(B'\cap P)+\lambda(t^{-1}0\cap X_b^\iota),\qquad \lambda(X_b^\iota)=\lambda(P)+\lambda(t^{-1}0\cap X_b^\iota),
\]
and, by \eqref{fb:eq:rank} for $C=t^{-1}B'$ and $C=W^\iota$, with $t(t^{-1}B')=B'\cap tW^\iota$ and $t^{-1}0\subseteq t^{-1}B'$, $\lambda(t^{-1}B')=\lambda(B'\cap tW^\iota)+\lambda(t^{-1}0)$, $\lambda(W^\iota)=\lambda(tW^\iota)+\lambda(t^{-1}0)$. By modularity, $P+(B'\cap Q)\subseteq Q$ and $P\cap B'\cap Q=P\cap B'$,
\[
 \lambda(P)+\lambda(B'\cap Q)-\lambda(B'\cap P)=\lambda\bigl(P+(B'\cap Q)\bigr)\le\lambda(Q).
\]
As $B'\cap tW^\iota\cap X_b^\kappa=B'\cap Q$ and $tW^\iota\cap X_b^\kappa=Q$, the four identities give
\[
\begin{aligned}
 &f_{W^\iota}(b)+f_{B'\cap tW^\iota}(b)-f_{t^{-1}B'}(b)-f_{tW^\iota}(b)\\
 &\quad=\lambda(X_b^\iota)+\lambda(B'\cap Q)-\lambda(t^{-1}B'\cap X_b^\iota)-\lambda(Q)\\&\qquad-[b\le0]\bigl(\lambda(W^\iota)+\lambda(B'\cap tW^\iota)-\lambda(t^{-1}B')-\lambda(tW^\iota)\bigr)\\
 &\quad=\lambda(P)+\lambda(B'\cap Q)-\lambda(B'\cap P)-\lambda(Q)\le0 .
\end{aligned}
\]
Integrate.

(5) By Lemma~\ref{lem:symdist}, whose proof uses only the modularity and monotonicity of $\lambda$ and so applies in $\mathcal D(\iota)$ (Lemma~\ref{c0:lem:lambda}), $|\lambda(A\cap Y)-\lambda(B\cap Y)|\le\mathrm d(A,B)$, so $|f_A-f_B|\le2\,\mathrm d(A,B)$; and $|f_A-f_B|\le|\iota|r_z$ by the bounds in (1), as $f_A,f_B$ have the same sign.

(6) Let $\mathfrak W'^\iota=(W^\iota,\mathcal D^\iota,\operatorname{rel}/|\iota|)$ with $\mathcal D^\iota(\kappa)=\mathcal D(\iota\times\kappa)$, a matrix $s\in K^{\kappa'\times\kappa}$ acting on $W^{\iota\times\kappa}$ as $1_\iota\otimes s$. The axioms (C1)--(C7) pass from $\mathfrak W'$, and $\lambda(W^\iota)=|\iota|$ (Lemma~\ref{c0:lem:lambda}(5)); so $\mathfrak W'^\iota$ is a filtered space with lattice $\mathcal D(\iota)$ and normalized length $\lambda/|\iota|$.

The map $\phi:X\mapsto X^\iota$ is a lattice homomorphism $\mathfrak L\to\mathcal D(\iota)$ with $\lambda(\phi X)/|\iota|=\lambda(X)$, so $\phi_*(z\boxplus z')=\phi_*z\boxplus\phi_*z'$ by Lemma~\ref{rp:lem:inner}(6). Let $\mathbb 1_A$ be the point of $\mathfrak W'^\iota$ with steps $W^\iota$, $A$, $0$ on $(-\infty,0]$, $(0,1]$, $(1,\infty)$.

Lemma~\ref{rp:lem:superadd}(2) in $\mathfrak W'^\iota$ gives $\langle y,\mathbb 1_A\rangle=\Upsilon^{\mathfrak W'^\iota}_y(A)$, and $\Upsilon^{\mathfrak W'^\iota}_{\phi_*y}(A)=\Upsilon_y(A)/|\iota|$. Hence $\Upsilon_y(A)=|\iota|\,\langle\phi_*y,\mathbb 1_A\rangle$ for every point $y$ of $\mathfrak W'$, and (6) is Lemma~\ref{rp:lem:inner}(1),(3) for $\mathbb 1_A$, $\phi_*z$, $\phi_*z'$.
\end{proof}

\begin{lemma}[Approximation]\label{fb:lem:approx}
Let $(\mathfrak W',F)$ be dense, $y$ a point supported on $I$ and $I'$ a finite set with $I\cap I'=\varnothing$. Then $y_{\ge a}\in\mathcal D_{I'}(\{1\})$ for every $a\in\R$.
\end{lemma}

\begin{proof}
Let $T=y_{\ge a}$ and $\varepsilon>0$. By density there is $T_0\in\mathrm{St}_\varnothing(\{1\})$ with $\mathrm d(T,T_0)<\varepsilon$, generated by finitely many steps $F(x_k)_{\ge a_k}$, $x_k$ depending on $J_k$; let $J=\bigcup_kJ_k$. Every size of factors occurs for infinitely many factors, so there is a renaming $\sigma$ which exchanges $J\cap I'$ with a set $J''$ disjoint from $I\cup I'\cup J$ and fixes all other factors.

Then $\pi_\sigma$ acts through $(J\cap I')\cup J''$, which is disjoint from $I$, so $\pi_\sigma\cdot y=y$ and $\pi_\sigma T=T$. As $\pi_\sigma\in\mathcal G$, $S\mapsto\pi_\sigma\cdot S$ is an automorphism of the filtered space $\mathfrak W'$ preserving normalized length and commuting with images by matrices over $K$ (Lemma~\ref{rp:lem:end}(1),(2)); hence it commutes with $\cap$, $+$, images and preimages by matrices, and, by induction on the construction of $T_0$, the subobject $\pi_\sigma T_0$ is obtained by the same operations from the steps $\pi_\sigma F(x_k)_{\ge a_k}=F(\pi_\sigma x_k)_{\ge a_k}$, and $\pi_\sigma x_k$ depends on $\sigma(J_k)\subseteq(J\smallsetminus I')\cup J''$, which is disjoint from $I'$.

Hence
\[
 \pi_\sigma T_0\in\mathrm{St}_{I'}(\{1\}),\qquad \mathrm d(T,\pi_\sigma T_0)=\mathrm d(\pi_\sigma T,\pi_\sigma T_0)=\mathrm d(T,T_0)<\varepsilon.
\]
\end{proof}

\begin{lemma}[Independence of partition steps]\label{fb:inp:indep}
Let $x'\in\mathcal P$ depend on a finite set $I$, $b\in\R$, $U=F(x')_{\ge b}$ and $S\in\mathcal D_I(\{1\})$. Then $\lambda(S\cap U)=\lambda(S)\,\lambda(U)$.
\end{lemma}

\begin{lemma}[Averages of renamed copies]\label{fb:inp:avg}
Let $x$ be a centred point of $\mathfrak W'$ supported on a finite set $I$, and for $i\in\N$ let $\sigma_i$ be a renaming with $\sigma_i^2=1$, $\sigma_i(I)=J_i$, fixing the factors outside $I\cup J_i$, where $J_i\cap I=\varnothing$ and $J_i\cap J_{i'}=\varnothing$ for $i\ne i'$. Put $A_0=0$ and $A_{i+1}=A_i\boxplus\pi_{\sigma_i}\cdot x$. Then $\|A_N\|\le\sqrt N\,\|x\|$ for every $N$.
\end{lemma}

Lemma~\ref{fb:inp:indep} is the case $\iota=\{1\}$ of Proposition~\ref{id:prop:indep}, and Lemma~\ref{fb:inp:avg} is Proposition~\ref{id:prop:avg}(2) (\S\ref{id:ss:indep}); their proofs there use neither Lemma~\ref{fb:lem:vanish} nor the results after it.

\begin{lemma}[Vanishing]\label{fb:lem:vanish}
Let $(\mathfrak W',F)$ be dense and $z$ a centred point supported on $I$. Then $\bar z=0$ and $\Upsilon_z(S)=0$ for all finite $\iota$ and $S\in\mathcal D_I(\iota)$.
\end{lemma}

\begin{proof}
\emph{Mean.} For $s\in\R$ the point $c_s$ with steps $W$ on $(-\infty,s]$ and $0$ on $(s,\infty)$ is invariant, and $\nu_{z,c_s}=\operatorname{law}(z)\otimes\delta_s$ by \eqref{rp:eq:coupling}; so $\langle z,c_s\rangle=s\bar z\le0$ for $s=\pm1$, and $\bar z=0$.

\emph{Upper bound.} Let $S\in\mathrm{St}_I(\iota)$. By Lemma~\ref{fb:lem:dep}(2), $S$ is supported on a finite $I'$ with $I\cap I'=\varnothing$. Choose $\sigma_i$ as in Lemma~\ref{fb:inp:avg} with the $J_i$ also disjoint from $I'$. Then $\pi_{\sigma_i}$ acts through $I\cup J_i$, so $\pi_{\sigma_i}S=S$ and $\Upsilon_{\pi_{\sigma_i}\cdot z}(S)=\Upsilon_z(S)$ by Lemma~\ref{fb:lem:ups}(1). By Lemma~\ref{fb:lem:ups}(6), (1) and Lemma~\ref{fb:inp:avg},
\[
 N\,\Upsilon_z(S)=\sum_{i<N}\Upsilon_{\pi_{\sigma_i}\cdot z}(S)\le\Upsilon_{A_N}(S)\le|\iota|\,\|A_N\|\le|\iota|\sqrt N\,\|z\| .
\]
Letting $N\to\infty$, $\Upsilon_z(S)\le0$.

\emph{Generators.} Let $U=F(x')_{\ge b}\in\mathcal U_I$, $x'$ depending on $I''$ with $I\cap I''=\varnothing$. By Lemma~\ref{fb:lem:approx}, $z_{\ge a}\in\mathcal D_{I''}(\{1\})$, and by Lemma~\ref{fb:inp:indep}, $\lambda(z_{\ge a}\cap U)=\lambda(z_{\ge a})\lambda(U)$ for all $a$. So $\Upsilon_z(U)=\lambda(U)\bar z=0$.

\emph{Induction.} Let $\mathcal Z(\iota)$ be the set of $S\in\mathrm{St}_I(\iota)$ with $\Upsilon_z(S)=0$. It contains $\mathcal U_I$, $0$ and $W^\iota$ (Lemma~\ref{fb:lem:ups}(1)). Let $A,B\in\mathcal Z(\iota)$, $B'\in\mathcal Z(\kappa)$ and $t\in K^{\kappa\times\iota}$; all subobjects below lie in $\mathrm{St}_I$, so $\Upsilon_z\le0$ on them.

By Lemma~\ref{fb:lem:ups}(2), $0\le\Upsilon_z(A+B)+\Upsilon_z(A\cap B)\le0$, so $A+B,A\cap B\in\mathcal Z(\iota)$. By Lemma~\ref{fb:lem:ups}(3), $0\le\Upsilon_z(A\cap t^{-1}0)+\Upsilon_z(tA)$, so $tA\in\mathcal Z(\kappa)$; in particular $tW^\iota\in\mathcal Z(\kappa)$, hence $B'\cap tW^\iota\in\mathcal Z(\kappa)$, and Lemma~\ref{fb:lem:ups}(4) gives $0\le\Upsilon_z(t^{-1}B')\le0$. By minimality of $\mathrm{St}_I$, $\mathcal Z=\mathrm{St}_I$.

\emph{Closure.} For $S\in\mathcal D_I(\iota)$ and $S_k\in\mathrm{St}_I(\iota)$ with $\mathrm d(S,S_k)\to0$, Lemma~\ref{fb:lem:ups}(5) and dominated convergence give $\Upsilon_z(S)=\lim_k\Upsilon_z(S_k)=0$.
\end{proof}

\begin{theorem}[Orthogonality]\label{fb:thm:orth}
Let $(\mathfrak W',F)$ be dense, $z$ a centred point supported on $I$ and $y$ a point supported on $I'$, with $I\cap I'=\varnothing$. Then $\langle z,y\rangle=0$. In particular, if $n,n'$ are opposite points, $n$ and $n'$ are centred and supported on $I$, and $m,m'$ are opposite points supported on $I'$, then $n$ and $n'$ are split by $(m,m')$.
\end{theorem}

\begin{proof}
By Lemma~\ref{rp:lem:superadd}(2), $\langle z,y\rangle=\int_\R\bigl(\Upsilon_z(y_{\ge a})-[a\le0]\,\Upsilon_z(W)\bigr)\,da$. By Lemma~\ref{fb:lem:approx}, $y_{\ge a}\in\mathcal D_I(\{1\})$, and by Lemma~\ref{fb:lem:vanish}, $\Upsilon_z(y_{\ge a})=0$ and $\Upsilon_z(W)=\bar z=0$. The last assertion follows from $\langle n,m\rangle+\langle n,m'\rangle=0=\langle n',m\rangle+\langle n',m'\rangle$ and Lemma~\ref{gm:lem:split}(2).
\end{proof}

\begin{corollary}\label{fb:cor:Dc}
Assume (DS). Let $o,o'<n$, $\iota,\iota'$ injections with $\iota(\N)\cap\iota'(\N)=\varnothing$, and $N\subseteq V_o$, $N'\subseteq V_{o'}$ admissible. Then $\mathfrak z_{o,\iota}(N)$ is supported on $I^{(q_o)}_\iota(d)$ for some $d$, and if $\mathfrak z_{o,\iota}(N)$ is centred, then $\langle\mathfrak z_{o,\iota}(N),\mathfrak z_{o',\iota'}(N')\rangle=0$.

Hence, with Proposition~\ref{mp:inp:modpts}(g) (which uses Proposition~\ref{ex:inp:dcone}; $p\ge7$, $(\mathfrak W',F)$ dense), (c) of (D-model) holds under (DS).
\end{corollary}

\begin{proof}
Elements of $\mathcal G$ commute with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), so a point obtained by $\boxplus$ and $t\cdot$ from points supported on $I_1$ and $I_2$ is supported on $I_1\cup I_2$. Let $E$ be uniform and depend on $J$, and let $h$ act through a set disjoint from $J$; then $h\cdot E=E$, and by (S2) and (D1) the points $Z^j_{\gamma'}(E^{[j]})$, $\Gamma_{\gamma'}(\delta_i(E))$, hence $G^{o+1}_{\gamma,j}(E)$ and $\mathrm{co}(E)$, are supported on $J$.

The variable $S^{(q_o)}_{\iota,a}$ depends on $\{f^{(q_o)}_{\iota(l)}:a_l\ne0\}$, and $\theta_I=F(x_I)$ is supported on $I$ by Lemma~\ref{fb:lem:dep}(1), as $x_I$ depends on $I$. By Definition~\ref{mp:def:modpts}, $\mathfrak z_{o,\iota}(N)$ is supported on $I^{(q_o)}_\iota(d)$ for large $d$, and likewise $\mathfrak z_{o',\iota'}(N')$ on $I^{(q_{o'})}_{\iota'}(d')$. These sets are disjoint, as $f^{(q)}_l=(q-2,l)$ and $\iota(l)\ne\iota'(l')$. Apply Theorem~\ref{fb:thm:orth}.
\end{proof}
\subsection{Factor pairs}\label{fb:sss:factor}
We prove that the partition point $\eta_I$ of the coordinates on a finite set $I$ of factors and the factor point $\theta_I$ of Definition~\ref{mp:def:pspace} are opposite (Lemma~\ref{fb:lem:fpair}), and that every point supported on $I$ is split by $(\eta_I,\theta_I)$ (Proposition~\ref{fb:prop:factor}); the proof uses the automorphisms of the cells of an opposite pair (Proposition~\ref{op:prop:cells}, Lemma~\ref{gm:lem:fcalc}) and the projections onto closed cones (Lemma~\ref{id:lem:proj}).

We then derive a splitting criterion for pairs whose sum is $\varrho\cdot\eta_I$ (Lemma~\ref{fb:lem:crit}) and a positivity property of self-dominating families (Lemma~\ref{fb:lem:pos}, Definition~\ref{ex:def:dom}), which are used for Proposition~\ref{fb:inp:pair}. Let $(\mathfrak W',F)$ be a filtered space with partition points.

For a finite set $I$ of factors let $Z_I=\omega|_I$, a variable depending on $I$, so that $\pi_{Z_I}=\pi_I$ and $[\pi_I]=1_I$ (\S\ref{md:sss:fdata}), and put
\[
 \eta_I=\eta(Z_I)=F(1_I),\qquad \theta_I=F(x_I).
\]
If a variable $V$ is a bijective function of $Z_I$, then $\pi_V=\pi_I$ and $\eta(V)=\eta_I$.

\begin{lemma}[Factor pairs]\label{fb:lem:fpair}
Let $I,J$ be finite sets of factors with $I\cap J=\varnothing$.
\begin{enumerate}
\item $\eta_I\boxplus\theta_I=0$, and $\eta_I$, $\theta_I$ are centred and supported on $I$.
\item $\eta_{I\cup J}=\eta_I\boxplus\eta_J$ and $\theta_{I\cup J}=\theta_I\boxplus\theta_J$.
\item If $x,x'\in\mathcal P$ are comparable on $I$, then $\langle F(x),F(x')\rangle=\langle x,x'\rangle_I$.
\item If $x\in\mathcal P$ depends on $I$ and $x'\in\mathcal P$ depends on a finite set $I'$ with $I\cap I'=\varnothing$, then $F(x+x')$, $F(x)$ and $F(x')$ are split by $(\eta_I,\theta_I)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For partitions, $\pi^I\vee\pi_I=\top$ (two points are joined through $(\omega|_I,\omega'|_{\N^2\smallsetminus I})$), and $\pi^I\vee\pi^J=\pi^{I\cup J}$ (a chain of changes of the coordinates in $I$ or in $J$ joins exactly the points which agree outside $I\cup J$). Hence $x_I$ depends on $I$: $x_I(t)=\top\ge\pi_I$ for $t>0$, and $(\bot\vee\pi_I)\wedge\pi^I=\bot$, $(\pi^I\vee\pi_I)\wedge\pi^I=\pi^I$.

(1) For $t\le0$, $x_I(t-1)=\bot$ and $(\bot\vee\pi_I)\wedge\pi^I=\bot$; for $t>0$, $x_I(t-1)\in\{\pi^I,\top\}$ and $x_I(t-1)\vee\pi_I=\top$. So $x_I^{1,I}=0$, and (P5) with $\varrho=1$, $x=x_I$, and (P1) give $0=F(x_I^{1,I})=1\cdot F(1_I)\boxplus F(x_I)=\eta_I\boxplus\theta_I$. $1_I$ depends on $I$ (Step~2 of the proof of Lemma~\ref{ex:lem:entropy}), and Lemma~\ref{id:lem:Fcent} gives the rest.

(2) $1_I+1_J$ equals $\bot$, $\pi_I\wedge\pi_J=\pi_{I\cup J}$, $\top$ on $(-\infty,0]$, $(0,1]$, $(1,\infty)$, and $x_I+x_J$ equals $\bot$, $\pi^I\vee\pi^J=\pi^{I\cup J}$, $\top$ on $(-\infty,-1]$, $(-1,0]$, $(0,\infty)$; so $1_I+1_J=1_{I\cup J}$, $x_I+x_J=x_{I\cup J}$, and (P2) applies.

(3) Put $h=\langle x,x\rangle_I$, $h'=\langle x',x'\rangle_I$, $k=\langle x,x'\rangle_I$; $k^2\le hh'$ (Cauchy--Schwarz). Let $p_0=\sqrt h$, and $q_0=k/\sqrt h$, $r_0=\sqrt{h'-k^2/h}$ if $h>0$, $q_0=0$, $r_0=\sqrt{h'}$ if $h=0$ (then $k=0$). By (P4) and uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{F(x),F(x')}$ is the law of $(p_0G_1,q_0G_1+r_0G_2)$, $G_1,G_2$ independent standard Gaussian, and $\langle F(x),F(x')\rangle=p_0q_0=k$ (Lemma~\ref{rp:lem:metric}(5)).

(4) Let $x$ depend on $I$. For all $t,t'$, $x(t)\vee\pi_I\ge\pi_I$ and $1_I(t')\vee\pi_I,\ x_I(t')\vee\pi_I\in\{\pi_I,\top\}$; so $x$ is comparable on $I$ with $1_I$ and with $x_I$. With $H_I(\pi_I)=\log|\Omega_I|$ and $H_I(\top)=0$ (Step~1 of the proof of Lemma~\ref{ex:lem:entropy}), for $0<\eta\le\log|\Omega_I|$,
\[
 \{t:\eta\le H_I(1_I(t)\vee\pi_I)\}=(-\infty,1],\qquad \{t:\eta\le H_I(x_I(t)\vee\pi_I)\}=(-\infty,-1],
\]
so $q_{1_I,I}=1$ and $q_{x_I,I}=-1$ on $(0,\log|\Omega_I|]$. By (3),
\[
 \langle F(x),\eta_I\rangle+\langle F(x),\theta_I\rangle=\int_0^{\log|\Omega_I|}q_{x,I}(\eta)\,(1-1)\,d\eta=0 ,
\]
and $F(x)$ is split by Lemma~\ref{gm:lem:split}(2). By Lemma~\ref{id:lem:disj}, $\langle F(x'),\eta_I\rangle=\langle F(x'),\theta_I\rangle=0$, so $F(x')$ is split. By (P2), $F(x+x')=F(x)\boxplus F(x')$, which is split by Lemma~\ref{gm:lem:split}(3).
\end{proof}

\begin{lemma}[Opposite pairs]\label{fb:lem:assoc}
Let $(n,n')$ and $(m,m')$ be pairs of opposite points of a filtered space over $K$.
\begin{enumerate}
\item If $a,z$ are split by $(n,n')$, then $\langle z,a\boxplus n\rangle=\langle z,a\rangle+\langle z,n\rangle$ and $\langle z,a\boxplus n'\rangle=\langle z,a\rangle+\langle z,n'\rangle$.
\item If $x,x'$ are split by $(n,n')$, then $\|(x\boxplus x')\boxplus n\|=\|x\boxplus(x'\boxplus n)\|$; hence $x\boxplus x'=n'$ if and only if $x\boxplus(x'\boxplus n)=0$.
\item If $m,m'$ are split by $(n,n')$, then $m\boxplus n$ and $m'\boxplus n'$ are opposite, and every point split by $(n,n')$ and by $(m,m')$ is split by $(m\boxplus n,m'\boxplus n')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{gm:lem:split}(4), $a=(a\boxplus n)\boxplus n'$; by Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{gm:lem:split}(2),
\[
 \langle z,a\rangle\ge\langle z,a\boxplus n\rangle+\langle z,n'\rangle\ge\langle z,a\rangle+\langle z,n\rangle+\langle z,n'\rangle=\langle z,a\rangle ,
\]
so both inequalities are equalities. The pair $(n',n)$ is opposite and splits the same points (Lemma~\ref{rp:lem:inner}(2), Lemma~\ref{gm:lem:split}(2)); this gives the second identity.

(2) By Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{gm:lem:split}(3) and (1), both squared norms equal
\[
 \|x\|^2+\|x'\|^2+\|n\|^2+2\langle x,x'\rangle+2\langle x,n\rangle+2\langle x',n\rangle .
\]
\[
 x\boxplus x'=n' \Longrightarrow (x\boxplus x')\boxplus n=0,\quad \|x\boxplus(x'\boxplus n)\|=0.
\]
Conversely, if $\|(x\boxplus x')\boxplus n\|=0$, then $x\boxplus x'=((x\boxplus x')\boxplus n)\boxplus n'=n'$ by Lemma~\ref{gm:lem:split}(3),(4).

(3) By Lemma~\ref{gm:lem:split}(3), $m\boxplus n$ is split by $(n,n')$. By (1) and Lemma~\ref{gm:lem:split}(3),
\[
 \langle m\boxplus n,m'\boxplus n'\rangle=\langle m\boxplus n,m'\rangle+\langle m\boxplus n,n'\rangle=\langle m',m\rangle+\langle m',n\rangle+\langle n',m\rangle+\langle n',n\rangle .
\]
With Lemma~\ref{rp:lem:inner}(3) and $\langle m,n\rangle+\langle m,n'\rangle=0=\langle m',n\rangle+\langle m',n'\rangle$ (Lemma~\ref{gm:lem:split}(2)),
\[
 \|(m\boxplus n)\boxplus(m'\boxplus n')\|^2=\|m\boxplus m'\|^2+\|n\boxplus n'\|^2+2\bigl(\langle m,n\rangle+\langle m,n'\rangle+\langle m',n\rangle+\langle m',n'\rangle\bigr)=0 .
\]
For $z$ split by both pairs, by (1) $\langle z,m\boxplus n\rangle+\langle z,m'\boxplus n'\rangle=\langle z,m\rangle+\langle z,m'\rangle+\langle z,n\rangle+\langle z,n'\rangle=0$; apply Lemma~\ref{gm:lem:split}(2).
\end{proof}

For opposite points $n,n'$ with cells $C$ (Proposition~\ref{op:prop:cells}), $\alpha\in K\smallsetminus\{0,1\}$ and a Borel set $E\subseteq\R$ let $f_E=T^C_{\psi_E}$ with $\psi_E=\alpha\mathbb 1_E+\mathbb 1_{\R\smallsetminus E}$, a definable automorphism (Lemma~\ref{gm:lem:fcalc}(2)); by Lemma~\ref{rp:lem:end}(1),(2) and Lemma~\ref{rp:lem:inner}(6), it acts on every $\mathcal D(\iota)$ by $S\mapsto f_E\cdot S$, preserving $+$, $\cap$, $\lambda$ and $t(\cdot)$, and on points as an isometry fixing $0$ and commuting with $\boxplus$ and $t\cdot$, so preserving $\langle\cdot,\cdot\rangle$ (Lemma~\ref{rp:lem:metric}(5)).

\begin{lemma}[Automorphisms of the cells]\label{fb:lem:fix}
In this situation:
\begin{enumerate}
\item $S\in\mathfrak L$ is split by $(n,n')$ if and only if $f_E\cdot S=S$ for every Borel $E$; a point $z$ is split if and only if $f_E\cdot z=z$ for every $E$.
\item For finite $\iota,\kappa$ and $t\in K^{\kappa\times\iota}$, $f_E\cdot(t^{-1}S')=t^{-1}(f_E\cdot S')$ for $S'\in\mathcal D(\kappa)$. Hence the objects $S$ with $f_E\cdot S=S$ for all $E$ form families closed under $\cap$, $+$, images and preimages by matrices over $K$, containing $0$.
\item Let $\mathcal K$ be a closed cone of points with $f_E\cdot\mathcal K=\mathcal K$ for all $E$, and $v$ a point split by $(n,n')$. Then $P_{\mathcal K}(v)$ is split by $(n,n')$. This applies to the set $\mathcal K$ of the points split by an opposite pair $(m,m')$ with $m,m'$ split by $(n,n')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $f_E$ acts by $\alpha$ on $C(E)$ and by $1$ on $C(E^c)$, $E^c=\R\smallsetminus E$. If $S=(S\cap C(E))+(S\cap C(E^c))$, then $f_E\cdot S\subseteq S$, and equality holds as $\lambda(f_E\cdot S)=\lambda(S)$ and $\lambda$ is strictly monotone.

Conversely, let $f_E\cdot S=S$ and $s\in S$, $s=s_1+s_2$ with $s_1\in C(E)$, $s_2\in C(E^c)$ (Lemma~\ref{gm:lem:fcalc}(1)); then $f_Es-s=(\alpha-1)s_1\in S$, so $s_1,s_2\in S$. Lemma~\ref{gm:lem:cells}(1) gives the first assertion; the second follows, as $(f_E\cdot z)_{\ge a}=f_E\cdot z_{\ge a}$.

(2) $f_E$ acts on $W^\iota$ and $W^\kappa$ coordinatewise by a bijection commuting with $t$; so $u\in t^{-1}S'$ if and only if $t(f_Eu)=f_E(tu)\in f_E\cdot S'$. The other operations are preserved by Lemma~\ref{rp:lem:end}(1), and $\cap$ as $f_E$ is bijective.

(3) As $f_E\cdot P_{\mathcal K}(v)\in\mathcal K$ and $\operatorname{dist}(f_E\cdot v,f_E\cdot P_{\mathcal K}(v))=\operatorname{dist}(v,\mathcal K)=\operatorname{dist}(f_E\cdot v,\mathcal K)$, uniqueness in Lemma~\ref{id:lem:proj}(1) gives $P_{\mathcal K}(f_E\cdot v)=f_E\cdot P_{\mathcal K}(v)$. By (1), $f_E\cdot v=v$, so $f_E\cdot P_{\mathcal K}(v)=P_{\mathcal K}(v)$ for all $E$, and (1) applies.

For the last assertion, $\mathcal K$ is a closed cone by Lemma~\ref{gm:lem:split}(3), and by (1) $f_E\cdot m=m$, $f_E\cdot m'=m'$; as $f_E$ preserves $\langle\cdot,\cdot\rangle$, $\langle f_E\cdot z,m\rangle+\langle f_E\cdot z,m'\rangle=\langle z,m\rangle+\langle z,m'\rangle$, so $f_E\cdot\mathcal K\subseteq\mathcal K$ by Lemma~\ref{gm:lem:split}(2); the same holds for $f_E^{-1}=T^C_{1/\psi_E}$, which has the same form with $\alpha^{-1}\in K\smallsetminus\{0,1\}$, so $f_E\cdot\mathcal K=\mathcal K$.
\end{proof}

For a finite set $J$ of factors let $\mathrm{Gen}_J(\iota)\subseteq\mathcal D(\iota)$ be the smallest families containing $0$ and the steps $F(x)_{\ge a}$ ($x\in\mathcal P$ depending on $J$, $a\in\R$) in $\mathrm{Gen}_J(\{1\})$, closed under $\cap$, $+$, images and preimages by matrices over $K$. As $\mathrm{Gen}_J\subseteq\mathrm{Gen}_{J'}$ for $J\subseteq J'$ (Lemma~\ref{md:lem:points}(1)), $\bigcup_J\mathrm{Gen}_J$ has these closure properties and contains the generators of $\mathrm{St}_\varnothing$ (\S\ref{fb:sss:orth}); so every element of $\mathrm{St}_\varnothing(\iota)$ lies in some $\mathrm{Gen}_J(\iota)$.

\begin{proposition}[Splitting by factor pairs]\label{fb:prop:factor}
Let $(\mathfrak W',F)$ be dense, $I$ a finite set of factors and $y$ a point supported on $I$. Then $y$ is split by $(\eta_I,\theta_I)$.
\end{proposition}

\begin{proof}
\emph{Step 1: approximation.} Let $\varepsilon>0$. By Lemma~\ref{rp:lem:densecomplete}(1) and its proof there are $k\ge1$ and the step-finite point $w=R_ky$ with $\operatorname{dist}(y,w)\le\varepsilon/2$, $w_{\ge a}=W$ ($a\le-k$), $w_{\ge a}=S_j=y_{\ge b_j}$ for $b_{j-1}<a\le b_j$, $b_j=-k+j/k$ ($1\le j\le r=2k^2$), and $w_{\ge a}=0$ ($a>k$).

By density, $\mathcal D_\varnothing(\{1\})=\mathcal D(\{1\})$; choose $T_j\in\mathrm{St}_\varnothing(\{1\})$ with $\mathrm d(S_j,T_j)\le\delta$ and put $T'_j=T_1\cap\dots\cap T_j$. As $S_j=S_1\cap\dots\cap S_j$, Lemma~\ref{lem:symdist}(2) gives $\mathrm d(S_j,T'_j)\le j\delta\le r\delta$. Let $z$ be the step-finite point with the steps $W$, $T'_j$, $0$ on the same intervals.

For a level $b=b_j$, \eqref{rp:eq:coupling} and $|\lambda(A)-\lambda(A\wedge B)|\le\mathrm d(A,A\wedge B)\le\mathrm d(A,B)$ (Lemma~\ref{lem:symdist}) give $\nu_{w,z}(\{u\ge b>v\})+\nu_{w,z}(\{v\ge b>u\})\le2\,\mathrm d(S_j,T'_j)$. Both laws are carried by $\{b_0,\dots,b_r\}\subseteq[-k,k]$, and if $u<v$ (resp.\ $v<u$), then $b=v$ (resp.\ $b=u$) is a level $b_j$, $j\ge1$, with $v\ge b>u$ (resp.\ $u\ge b>v$); so
\[
 \operatorname{dist}(w,z)^2=\int(u-v)^2\,d\nu_{w,z}\le4k^2\cdot\sum_{j\le r}2\,\mathrm d(S_j,T'_j)\le8k^2r^2\delta ,
\]
and $\operatorname{dist}(y,z)\le\varepsilon$ for $\delta=\varepsilon^2/(32k^2r^2)$. All $T'_j$, $W=t^{-1}0$ ($t=0$) and $0$ lie in $\mathrm{Gen}_J(\{1\})$ for one finite $J$.

\emph{Step 2: the pairs.} Put $D=J\smallsetminus I$, so $I\cap D=\varnothing$ and $J\subseteq I\cup D$. Let $(n,n')=(\theta_D,\eta_D)$ and $(m,m')=(\eta_{I\cup D},\theta_{I\cup D})$, opposite pairs by Lemma~\ref{fb:lem:fpair}(1).

By Lemma~\ref{fb:lem:fpair}(2),(4) (for $1_D$, $x_D$ depending on $D$ and $1_I$, $x_I$ depending on $I$), $m=F(1_D+1_I)$ and $m'=F(x_D+x_I)$ are split by $(n,n')$, and so are $\eta_I=F(1_I)$, $\theta_I=F(x_I)$. By Lemma~\ref{fb:lem:fpair}(2) and Lemma~\ref{gm:lem:split}(4) for the pairs $(\eta_D,\theta_D)$ and $(\theta_D,\eta_D)$,
\[
 m\boxplus n=(\eta_I\boxplus\eta_D)\boxplus\theta_D=\eta_I,\qquad m'\boxplus n'=(\theta_I\boxplus\theta_D)\boxplus\eta_D=\theta_I .
\]

\emph{Step 3: $z$ is split by $(m,m')$.} The generators of $\mathrm{Gen}_J$ are steps of $F(x)$, $x$ depending on $J$, hence on $I\cup D$; $F(x)$ is split by $(m,m')$ (Lemma~\ref{fb:lem:fpair}(4) with $x'=0$, which depends on $\varnothing$). By Lemma~\ref{fb:lem:fix}(1),(2) for the cells of $(m,m')$, every element of $\mathrm{Gen}_J(\{1\})$ is split by $(m,m')$; so $z\in\mathcal K$, the closed cone of the points split by $(m,m')$.

\emph{Step 4: $y$ is split by $(n,n')$.} By Lemma~\ref{fb:lem:approx}, $y_{\ge a}\in\mathcal D_D(\{1\})$. The generators of $\mathrm{St}_D$ are steps of $F(x')$, $x'$ depending on a set disjoint from $D$, split by $(n,n')$ (Lemma~\ref{fb:lem:fpair}(4) with $x=0$); by Lemma~\ref{fb:lem:fix}(1),(2), every element of $\mathrm{St}_D(\{1\})$ is split.

The function $q(S)=\langle\mathbb 1_S,n\rangle+\langle\mathbb 1_S,n'\rangle=\Upsilon_n(S)+\Upsilon_{n'}(S)$ (\eqref{gm:eq:ind}) is continuous for $\mathrm d$ by Lemma~\ref{fb:lem:ups}(5) and dominated convergence; it vanishes on $\mathrm{St}_D(\{1\})$, hence on $\mathcal D_D(\{1\})$. So $y$ is split by $(n,n')$.

\emph{Step 5.} By Lemma~\ref{fb:lem:fix}(3) for $(n,n')$, $\mathcal K$ and $v=y$, the point $u=P_{\mathcal K}(y)$ is split by $(n,n')$ and by $(m,m')$, hence by $(m\boxplus n,m'\boxplus n')=(\eta_I,\theta_I)$ (Lemma~\ref{fb:lem:assoc}(3)). As $z\in\mathcal K$, $\operatorname{dist}(y,u)\le\operatorname{dist}(y,z)\le\varepsilon$. So $y$ lies in the closure of the set of points split by $(\eta_I,\theta_I)$, which is closed (Lemma~\ref{gm:lem:split}(3)).
\end{proof}

\begin{lemma}[Splitting criterion]\label{fb:lem:crit}
Let $(\mathfrak W',F)$ be dense, $I$ a finite set of factors, $\varrho\ge0$, and $x,x'$ points supported on $I$ with $x\boxplus x'=\varrho\cdot\eta_I$. Then $x$ and $x'\boxplus\varrho\cdot\theta_I$ are opposite, and every point $u$ supported on $I$ with $\varrho\langle u,\eta_I\rangle\le\langle u,x\rangle+\langle u,x'\rangle$ is split by $(x,x'\boxplus\varrho\cdot\theta_I)$.
\end{lemma}

\begin{proof}
Put $n=\varrho\cdot\theta_I$, $n'=\varrho\cdot\eta_I$. By Lemma~\ref{fb:lem:fpair}(1) and Lemma~\ref{ex:lem:basic}(1), $n\boxplus n'=\varrho\cdot0=0$. By Proposition~\ref{fb:prop:factor}, Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{rp:lem:inner}(1), $x,x',u$ are split by $(n,n')$. By Lemma~\ref{fb:lem:assoc}(2), $x\boxplus(x'\boxplus n)=0$. By Lemma~\ref{fb:lem:assoc}(1) and Lemma~\ref{gm:lem:split}(2),
\[
 \langle u,x\rangle+\langle u,x'\boxplus n\rangle=\langle u,x\rangle+\langle u,x'\rangle+\langle u,n\rangle=\langle u,x\rangle+\langle u,x'\rangle-\varrho\langle u,\eta_I\rangle\ge0 ;
\]
the left side is $\le0$ by Lemma~\ref{gm:lem:split}(2), so it vanishes and $u$ is split.
\end{proof}

\begin{lemma}[Positivity]\label{fb:lem:pos}
Let $(\mathfrak W',F)$ satisfy (PC3), $\Gamma$ a finite abelian group, $x$ a centred equivariant family on $\Gamma$ with $x\preccurlyeq x$, $E:\Omega_0\to\Gamma$ uniform and $u$ a point measurable with respect to a variable $T$. Then $\langle x(E),u\rangle\ge0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ex:lem:prob}(1),(2) there is a uniform $D:\Omega_0\to\Gamma$ independent of $(E,T)$; then $(E,D)$ is jointly uniform and $E+D$ is uniform and independent of $(E,T)$. So $x(E+D)\boxplus x(D)=x(E)\boxplus x(D)$.

A centred point $c$ measurable with respect to a variable independent of $T$ has $\langle c,u\rangle=\langle c\boxplus0,0\boxplus u\rangle=\langle c,0\rangle+\langle0,u\rangle=0$ by (PC3) and Lemma~\ref{rp:lem:inner}(2); this applies to $x(E+D)$ and $x(D)$. By Lemma~\ref{rp:lem:inner}(3),
\[
 \langle u,x(E)\boxplus x(D)\rangle=\langle u,x(E+D)\boxplus x(D)\rangle\ge\langle u,x(E+D)\rangle+\langle u,x(D)\rangle=0 .
\]
(PC3) for the independent $D$ and $(E,T)$ with $(x(D),0,x(E),u)$ gives $\langle x(D)\boxplus x(E),0\boxplus u\rangle=\langle x(E),u\rangle$.
\end{proof}


\subsection{Comparison of two levels}\label{fb:sss:levels}
We prove that the values of $\xi^{(o)}$ and $\xi^{(n-1)}$ at matrices with one covector and the weight $\delta_o$ agree (Theorem~\ref{fb:thm:levels}). The steps are: congruences below the weight (Lemma~\ref{fb:lem:below}); integer vectors (Lemma~\ref{fb:lem:integer}); the vectors $e_a+p^c[t]e_b$, from a comparison of torus data of the two levels (Lemmas~\ref{fb:lem:torcmp}, \ref{fb:lem:Nprime}, \ref{fb:lem:Nn}, Propositions~\ref{fb:inp:pair} and~\ref{fb:prop:pair}); and the general case by an averaging over $N$ fresh variables, as in Step~5 of the proof of Lemma~\ref{rp:lem:R2}. Assume (D-model) throughout, and let $\xi=\xi^{(n-1)}$, $\zeta=\zeta^{(n-1)}$.

\begin{lemma}[Congruences below the weight]\label{fb:lem:below}
Let $o<n$, $Y$ jointly uniform modulo $q_o$ indexed by $A$, $w,w'\in\W^{1\times A}$ nondegenerate, $i\ge1$ and $j<\min(i,o+1)$. \[
 w\equiv w'\bmod p^i \Longrightarrow \xi^{(o)}(Y,w,\delta_j)=\xi^{(o)}(Y,w',\delta_j).
\]
\end{lemma}

\begin{proof}
As $\bar w\ne0$, there is $a\in A$ with $w_a\in\W^\times$; then $w'_a\in w_a+p\W$ is a unit, and $u=w_aw_a'^{-1}\in1+p^i\W$. By \eqref{eq:Runit} for $\xi^{(o)}$ (Lemma~\ref{fb:lem:functor}(2)), $\xi^{(o)}(Y,w',\delta_j)=\xi^{(o)}(Y,uw',\delta_j)$, and
\[
 (uw')_a=w_a,\qquad uw'-w=(u-1)w'+(w'-w)\in p^i\W^{1\times A} .
\]
So $uw'=w+\sum_{b\ne a}p^ix_be_b$ with $x_b\in\W$, and it suffices to show $\xi^{(o)}(Y,v+p^ixe_b,\delta_j)=\xi^{(o)}(Y,v,\delta_j)$ for $b\ne a$, $x\in\W$ and $v\in\W^{1\times A}$ with $v_a=w_a$; apply it to the partial sums. Let $M\in\W^{\{0,1\}\times A}$ have the covectors $M_0=v$, $M_1=e_b$; $\bar M$ has rank $2$, as $\bar v_a\ne0=(\bar e_b)_a$.

Let $\alpha$ be the weight $\delta_j$ on the covector $0$ and $0$ on the covector $1$. Since $\alpha_0^{\ge l+i}=[j\ge l+i]=0=\alpha_1^{\ge l}$ for $l\ge0$, the shear identity of (R2) gives
\[
 \xi^{(o)}(Y,M+p^ixe_0M_1,\alpha)=\xi^{(o)}(Y,M,\alpha).
\]
The restriction identity of (R2) to the covector $0$ gives the claim, as the covector $0$ of $M+p^ixe_0M_1$ is $v+p^ixe_b$.
\end{proof}

\begin{lemma}[Integer vectors]\label{fb:lem:integer}
Let $o<n$, $Z$ jointly uniform modulo $p^n$ indexed by $A$, $r\in\Z^A$ with $rZ=\sum_kr_kZ_k$ uniform, and $w\in\W^{1\times A}$ with $w\equiv r\bmod p^{o+1}$. Then $w$ is nondegenerate and
\[
 \xi^{(o)}\bigl(Z^{[o+1]},w,\delta_o\bigr)=\xi\bigl(Z,w,\delta_o\bigr)=Z^{o+1}_\gamma\bigl((rZ)^{[o+1]}\bigr).
\]
\end{lemma}

\begin{proof}
As $rZ$ is uniform, $r\not\equiv0\bmod p$, so $\bar w=\bar r\ne0$. \emph{Level $o$.} By (T1) at the level $o+1$, the pull identity for $L=r\in\Z^{1\times A}$ (with $rZ^{[o+1]}=(rZ)^{[o+1]}$ uniform), the base identity and Lemma~\ref{fb:lem:functor}(3),
\[
\begin{aligned}
 \xi^{(o)}(Z^{[o+1]},w,\delta_o)&=\xi^{(o)}(Z^{[o+1]},r,\delta_o)=\xi^{(o)}\bigl((rZ)^{[o+1]},1,\delta_o\bigr)\\
 &=\zeta^{(o)}\bigl((rZ)^{[o+1]},\delta_o\bigr)=Z^{o+1}_\gamma\bigl((rZ)^{[o+1]}\bigr).
\end{aligned}
\]
\emph{Level $n-1$.} By Lemma~\ref{fb:lem:below} with $i=o+1$, $j=o$, then pull, base and Lemma~\ref{fb:lem:functor}(3) for $o=n-1$,
\[
 \xi(Z,w,\delta_o)=\xi(Z,r,\delta_o)=\zeta(rZ,\delta_o)=Z^{o+1}_\gamma\bigl((rZ)^{[o+1]}\bigr).\qedhere
\]
\end{proof}

For a jointly uniform pair $V=(V_0,V_1)$ modulo $p^n$ and $c\in\N$ put $y_c(V)=Z^{o+1}_\gamma\bigl((V_0+p^cV_1)^{[o+1]}\bigr)$; by Lemma~\ref{fb:lem:integer}, $y_c(V)=\xi(V,e_0+p^ce_1,\delta_o)=\xi^{(o)}(V^{[o+1]},e_0+p^ce_1,\delta_o)$. Torus families are those of Definition~\ref{rp:def:torus}, $h^{\mathsf N}_{D,t}=\tau^{\mathsf N}_{D,t^{1/p^D}}$.

\emph{Fixation along a torus datum.} The cells of a torus datum $\mathsf N=(n^+,n^-,C)$ form a cell system over $(\R,\operatorname{law}(n^+))$ (\S\ref{gm:sss:fcalc}). A point $y$ is \emph{$(c,D)$-fixed along $\mathsf N$} if $T^C_\varphi$ moves $y$ into $y$ within $cp^{-D}$ for every simple $p^{-D}$-periodic $\varphi:\R\to K$ (as in \S\ref{gm:sss:fcalc}).

\begin{lemma}[Fixation on a cell system]\label{fb:lem:gfix}
Let $C$ be a cell system over a probability space $(Q,\Sigma,\mu)$ on a filtered space $\mathcal M$ over $K$ (\S\ref{gm:sss:fcalc}), $D\in\N$, $c,c'\ge0$, $y$ a point and $h,h':Q\to\R$ measurable. Call $y$ \emph{$(c,D)$-fixed along $h$} if $T^C_{\varphi\circ h}$ moves $y$ into $y$ within $cp^{-D}$ for every simple $p^{-D}$-periodic $\varphi:\R\to K$.
\begin{enumerate}
\item If $y_{\ge a}=(y_{\ge a}\cap C(h^{-1}G))+(y_{\ge a}\cap C(h^{-1}(\R\smallsetminus G)))$ for all $a\in\R$ and Borel $G$, then $y$ is $(0,D)$-fixed along $h$.
\item If $y$ is $(c,D)$-fixed along $h$ and $(c',D)$-fixed along $h'$, then $T^C_{\psi(h,h')}$ moves $y$ into $y$ within $(c+c')p^{-D}$ for every simple $\psi:\R^2\to K$ which is $p^{-D}$-periodic in each variable, and $y$ is $(c+c',D)$-fixed along $h+h'$. If $y$ is $(c,D)$-fixed along $h$, it is $(c,D)$-fixed along $-h$.
\item Under the first hypothesis of (2), for $t\in K^\times$ and $f(a)=t^{\lfloor p^Da\rfloor}$, the points $T^C_{f\circ(h+h')}\cdot y$ and $T^C_{f\circ h}T^C_{f\circ h'}\cdot y$ are $(c+c')p^{-D}$-close.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $T_g=T^C_g$ (Lemma~\ref{gm:lem:fcalc}(2)); for $S\in\mathfrak L$, $T_gS\in\mathfrak L$ and $T_g$ preserves inclusions (Lemma~\ref{rp:lem:end}(1)).

(1) Let $S=y_{\ge a}$, $\varphi$ simple with values $c_1,\dots,c_r$, and $A_i=h^{-1}\varphi^{-1}(c_i)$; then $W=\bigoplus_iC(A_i)$ and $C(Q\smallsetminus A_i)=\bigoplus_{i'\ne i}C(A_{i'})$ (Lemma~\ref{gm:lem:fcalc}(1)). For $s\in S$ the hypothesis for $G=\varphi^{-1}(c_i)$ gives $s=s'+s''$ with $s'\in S\cap C(A_i)$, $s''\in S\cap C(Q\smallsetminus A_i)$, so the component of $s$ in $C(A_i)$ is $s'\in S$.

Hence $S=\bigoplus_i(S\cap C(A_i))$, and $T_{\varphi\circ h}$ acts on $S\cap C(A_i)$ by $c_i$; so $T_{\varphi\circ h}S\subseteq S$.

(2) Put $\delta=(c+c')p^{-D}$ and let $\mathcal F$ be the set of simple $g:Q\to K$ such that $T_g$ moves $y$ into $y$ within $\delta$. As $T_{g+g'}S\subseteq T_gS+T_{g'}S$ and $T_{ag}S\subseteq T_gS$ ($a\in K$), $\mathcal F$ is a $K$-linear space, and $1\in\mathcal F$.

For simple $p^{-D}$-periodic $\alpha,\beta$, $T_{(\alpha\circ h)(\beta\circ h')}=T_{\alpha\circ h}T_{\beta\circ h'}$ maps $y_{\ge a}$ into $T_{\alpha\circ h}(y_{\ge a-c'p^{-D}})\subseteq y_{\ge a-\delta}$; so $(\alpha\circ h)(\beta\circ h')\in\mathcal F$.

Let $\rho(a)=p^Da-\lfloor p^Da\rfloor$, $\Pi=(\rho\circ h,\rho\circ h'):Q\to[0,1)^2$, and $\mathcal H$ the set of Borel $G\subseteq[0,1)^2$ with $\mathbb 1_{\Pi^{-1}G}\in\mathcal F$. For Borel $A,B\subseteq[0,1)$, $\mathbb 1_{\Pi^{-1}(A\times B)}=(\mathbb 1_A\circ\rho\circ h)(\mathbb 1_B\circ\rho\circ h')$ with $p^{-D}$-periodic factors; so $\mathcal H$ contains the rectangles, hence the algebra of their finite disjoint unions, and it is closed under complements.

Let $G_k\uparrow G$ with $G_k\in\mathcal H$, $E_k=\Pi^{-1}G_k$, $E=\Pi^{-1}G$, $S=y_{\ge a}$, $B=y_{\ge a-\delta}$. For $s\in S$, $T_{\mathbb 1_E}s=T_{\mathbb 1_{E_k}}s+T_{\mathbb 1_{E\smallsetminus E_k}}s$, so
\[
 T_{\mathbb 1_E}S\subseteq B+C(E\smallsetminus E_k),\qquad \lambda\bigl(B+C(E\smallsetminus E_k)\bigr)\le\lambda(B)+\mu(E\smallsetminus E_k)\to\lambda(B)\qquad(k\to\infty).
\]
The greatest lower bound $B_\infty\supseteq B$ of the decreasing $B+C(E\smallsetminus E_k)$ has $\lambda(B_\infty)=\lambda(B)$ (Lemma~\ref{c0:lem:lambda}(6)), so $B_\infty=B$ (Lemma~\ref{c0:lem:lambda}(3)) and $T_{\mathbb 1_E}S\subseteq B$; thus $G\in\mathcal H$, and with complements $\mathcal H$ is closed under decreasing limits.

By the monotone class theorem $\mathcal H$ contains the Borel sets of $[0,1)^2$. Finally $\psi(a,b)=\Psi(\rho(a),\rho(b))$ with $\Psi(\alpha,\beta)=\psi(p^{-D}\alpha,p^{-D}\beta)$ simple, and
\[
 \psi(h,h')=\sum_ee\,\mathbb 1_{\Pi^{-1}\Psi^{-1}(e)}\in\mathcal F.
\]
For simple $p^{-D}$-periodic $\varphi$: $\varphi\circ(h+h')=\psi(h,h')$ with $\psi(a,b)=\varphi(a+b)$, and $\varphi\circ(-h)=\check\varphi\circ h$ with $\check\varphi(a)=\varphi(-a)$, again simple and $p^{-D}$-periodic.

(3) Let $\psi(a,b)=t^{\lfloor p^D(a+b)\rfloor-\lfloor p^Da\rfloor-\lfloor p^Db\rfloor}$; the exponent lies in $\{0,1\}$, so $\psi$, $1/\psi$ are simple and $p^{-D}$-periodic in each variable, and $T_{f\circ(h+h')}=T_{f\circ h}T_{f\circ h'}T_{\psi(h,h')}$ (Lemma~\ref{gm:lem:fcalc}(2)). By (2) for $\psi$ and $1/\psi$, with $T_{1/\psi(h,h')}=T_{\psi(h,h')}^{-1}$,
\[
 T_{\psi(h,h')}(y_{\ge a})\subseteq y_{\ge a-\delta},\qquad y_{\ge a}=T_{\psi(h,h')}\bigl(T_{\psi(h,h')}^{-1}y_{\ge a}\bigr)\subseteq T_{\psi(h,h')}(y_{\ge a-\delta}),
\]
so $T_{\psi(h,h')}\cdot y$ and $y$ are $\delta$-close, and so are their images under the definable automorphism $T_{f\circ h}T_{f\circ h'}$.
\end{proof}

\begin{lemma}[Comparison of two tori]\label{fb:lem:torcmp}
Let $\mathsf N_i=(n_i^+,n_i^-,C_i)$, $i=1,2$, be torus data on a filtered space $\mathcal M$ over $K$ such that $n_1^\pm$ are split by $(n_2^+,n_2^-)$. Let $y$ be a point split by $(n_1^+\boxplus n_2^+,\,n_1^-\boxplus n_2^-)$ and $(c,D)$-fixed along $\mathsf N_1$. Then $\tau^{\mathsf N_1}_{D,t^{-1}}\cdot y$ and $\tau^{\mathsf N_2}_{D,t}\cdot y$ are $2cp^{-D}$-close for every $t\in K^\times$.
\end{lemma}

\begin{proof}
\emph{A joint cell system.} By Lemma~\ref{op:lem:commsplit} for $(\mathsf N,\mathsf N')=(\mathsf N_1,\mathsf N_2)$, for all Borel $G,G'$, $C_2(G')$ splits along $(C_1(G),C_1(\R\smallsetminus G))$ and $C_1(G)$ along $(C_2(G'),C_2(\R\smallsetminus G'))$; this is \eqref{op:eq:split} for $I=\{1,2\}$ and the opposite pairs $(n_i^+,n_i^-)$, whose cells are $C_i$ (Lemma~\ref{gm:lem:cells}(3)).

Lemma~\ref{op:lem:family} for $S=\{1,2\}$ gives a probability measure $\nu$ and a cell system $C$ over $(\R^2,\mathcal B(\R^2),\nu)$ with $C(\{x_i\ge a\})=(n_i^+)_{\ge a}$ and $C(\{-x_i\ge a\})=(n_i^-)_{\ge a}$, $x_1,x_2$ the coordinates; $\int x_i^2\,d\nu<\infty$, as $\nu\circ x_i^{-1}=\operatorname{law}(n_i^+)$.

In the notation of \S\ref{gm:sss:fcalc} (points of functions), $\mathsf N^C_{x_i}=(\mathcal P(x_i),\mathcal P(-x_i),C\circ x_i^{-1})$ is a torus datum with the points $n_i^\pm$, so its cells are $C_i$ (Lemma~\ref{gm:lem:cells}(3)): $C_i(G)=C(x_i^{-1}G)$.

Hence $T^{C_i}_\varphi=T^C_{\varphi\circ x_i}$ for simple $\varphi$, $\tau^{\mathsf N_i}_{D,t}=T^C_{f\circ x_i}$ with $f(a)=t^{\lfloor ap^D\rfloor}$ (Lemma~\ref{gm:lem:fcalc}(3)), and $y$ is $(c,D)$-fixed along $x_1$ in the sense of Lemma~\ref{fb:lem:gfix}.

For $u=x_1+x_2$, $\mathsf N^C_u$ is a torus datum with the points $\mathcal P(\pm u)=\mathcal P(\pm x_1)\boxplus\mathcal P(\pm x_2)=n_1^\pm\boxplus n_2^\pm$ and the cells $C\circ u^{-1}$, and $\tau^{\mathsf N^C_u}_{D,t}=T^C_{f\circ u}$.

\emph{Fixation.} As $y$ is split by $(\mathcal P(u),\mathcal P(-u))$, Lemma~\ref{gm:lem:cells}(1) for $\mathsf N^C_u$ gives the hypothesis of Lemma~\ref{fb:lem:gfix}(1) for $h=u$: $y$ is $(0,D)$-fixed along $u$, and $T^C_{f\circ u}\cdot y=y$ by Lemma~\ref{gm:lem:cells}(2). By Lemma~\ref{fb:lem:gfix}(2), $y$ is $(c,D)$-fixed along $-x_1$, hence $(c,D)$-fixed along $x_2=u+(-x_1)$. By Lemma~\ref{fb:lem:gfix}(3) for $(h,h')=(x_1,x_2)$, $h+h'=u$,
\[
 y=T^C_{f\circ u}\cdot y\ \text{ and }\ T^C_{f\circ x_1}T^C_{f\circ x_2}\cdot y=\tau^{\mathsf N_1}_{D,t}\tau^{\mathsf N_2}_{D,t}\cdot y\ \text{ are $2cp^{-D}$-close.}
\]
Apply the automorphism $(\tau^{\mathsf N_1}_{D,t})^{-1}=\tau^{\mathsf N_1}_{D,t^{-1}}$ (Lemma~\ref{rp:lem:torus}(1)).
\end{proof}

\begin{lemma}[Cells of a torus datum]\label{fb:lem:cellfix}
Let $\mathsf N=(n^+,n^-,C)$ be a torus datum on a filtered space $\mathcal M$ over $K$, and $g$ an automorphism of $\mathcal M$ preserving normalized length with $g\cdot n^+=n^+$, $g\cdot n^-=n^-$. Then $g(C(E))=C(E)$ for every Borel $E\subseteq\R$; $g$ commutes with the torus family of $\mathsf N$ on points and with every $T^C_\varphi$ on $\mathfrak L$; and $g\cdot y$ is $(c,D)$-fixed along $\mathsf N$ if $y$ is.
\end{lemma}

\begin{proof}
The map $E\mapsto g(C(E))$ has the properties of Definition~\ref{rp:def:torus} for the points $g\cdot n^\pm=n^\pm$, as $g$ preserves $\cap$, $+$, $\lambda$ and $(g\cdot n^\pm)_{\ge a}=g(n^\pm_{\ge a})$; by Lemma~\ref{gm:lem:cells}(3), $g(C(E))=C(E)$ for all Borel $E$.

For Borel $A$, $gP_Ag^{-1}$ is the projection onto $g(C(A))=C(A)$ along $g(C(\R\smallsetminus A))=C(\R\smallsetminus A)$, so $gP_Ag^{-1}=P_A$ and $gT^C_\varphi g^{-1}=T^C_\varphi$ (Lemma~\ref{gm:lem:fcalc}(1), (2)); on points this applies to $h^{\mathsf N}_{D,t}=T^C_f$, $f(a)=s^{\lfloor ap^D\rfloor}$, $s=t^{1/p^D}$ (Lemma~\ref{gm:lem:fcalc}(3)), as $(T\cdot y)_{\ge a}=T(y_{\ge a})$ for definable automorphisms $T$.

If $T^C_\varphi(y_{\ge a})\subseteq y_{\ge a-cp^{-D}}$ for all $a$, then
\[
 T^C_\varphi(g(y_{\ge a}))=g(T^C_\varphi(y_{\ge a}))\subseteq g(y_{\ge a-cp^{-D}}).
\]
\end{proof}

For $o<n$ and an injection $\iota$ let $\mathsf N_0$ be the coordinate torus datum at $0$ of $X^{o,\iota}$ and $\mathsf T_0=\varphi^{o,\iota}_*\mathsf N_0$, a complete torus datum on $\mathfrak W'$ (Lemma~\ref{rp:lem:torus}(2)) with the points $n'^+=\mathfrak z_{o,\iota}\langle e_0\rangle$, $n'^-=\mathfrak z_{o,\iota}H_0(1)$ (by (a) of (D-model)); put $f_0=f^{(q_o)}_{\iota(0)}$.

\begin{lemma}[The torus datum of the level $o$]\label{fb:lem:Nprime}
Assume (D-model), and let $o<n$ and $\iota$ an injection. Let $Y:\Omega_0\to\Z/q_o\Z$ be uniform and depend on a finite set $J$ of factors with $f_0\notin J$, and $V'=(S^{(q_o)}_{\iota(0)},Y)$.
\begin{enumerate}
\item $n'^+$ and $n'^-$ are supported on $\{f_0\}$, and $n'^+=Z^{o+1}_\gamma(S^{(q_o)}_{\iota(0)})$ is centred.
\item The torus family of $\mathsf T_0$ is a torus family for $(V',0)$ and $(\zeta^{(o)},\xi^{(o)})$.
\item For $c\in\N$ there are $c',D_0$ such that $Z^{o+1}_\gamma\bigl(S^{(q_o)}_{\iota(0)}+p^cY\bigr)$ is $(c',D)$-fixed along $\mathsf T_0$ for $D\ge D_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{fb:lem:levelrel}(1) with $g=1$, $n'^+=Z^{o+1}_\gamma(S^{(q_o)}_{\iota,e_0})$, which is centred by (S2); by Proposition~\ref{mp:inp:modpts}(d), $n'^-=\mathrm{co}(S^{(q_o)}_{\iota,e_0})\boxplus\mathrm{lam}\cdot\theta_{\{f_0\}}$; both are supported on $\{f_0\}$ by Lemma~\ref{mp:lem:support}(2).

\emph{A translation.} The variable $S^{(q_o)}_{\iota(1)}$ depends on $\{f'\}$, $f'=f^{(q_o)}_{\iota(1)}\ne f_0$. By Lemma~\ref{ec:lem:homog} there is $g\in\mathcal G$ acting through $\{f'\}\cup J$ with $g\cdot S^{(q_o)}_{\iota(1)}=Y$; as $f_0\notin\{f'\}\cup J$, $g\cdot S^{(q_o)}_{\iota(0)}=S^{(q_o)}_{\iota(0)}$, so $g\cdot V_\iota=V'$ for $V_\iota=(S^{(q_o)}_{\iota(0)},S^{(q_o)}_{\iota(1)})$, and $g\cdot n'^\pm=n'^\pm$ by (1).

By Lemma~\ref{fb:lem:cellfix}, $g$ commutes with the torus family $(h_{D,t})$ of $\mathsf T_0$.

(2) By Lemma~\ref{fb:lem:onerow} for $y'=0$, $(h_{D,t})$ is a torus family for $(V_\iota,0)$. By the equivariance identities (Lemma~\ref{fb:lem:functor}(1)),
\[
 h_{D,t}\cdot\xi^{(o)}(V',M,a)=g\cdot\bigl(h_{D,t}\cdot\xi^{(o)}(V_\iota,M,a)\bigr),\qquad g\cdot\xi^{(o)}\bigl(V_\iota,MD_0(t),a\bigr)=\xi^{(o)}\bigl(V',MD_0(t),a\bigr),
\]
and $h_{D,t}\cdot\zeta^{(o)}(V',b)=g\cdot(h_{D,t}\cdot\zeta^{(o)}(V_\iota,b))=\zeta^{(o)}(V',b)$; $g$ preserves $c/p^D$-closeness.

(3) Let $v=e_0+p^ce_1$, primitive, with $L_{o+1}(v)=\langle v\rangle$. By Lemma~\ref{fb:lem:levelrel}(1) and (a) of (D-model),
\[
 Z^{o+1}_\gamma\bigl(S^{(q_o)}_{\iota(0)}+p^cY\bigr)=g\cdot Z^{o+1}_\gamma\bigl(S^{(q_o)}_{\iota,v}\bigr)=g\cdot\mathfrak z_{o,\iota}\langle v\rangle=g\cdot\varphi^{o,\iota}_*\zeta\langle v\rangle ,
\]
$\zeta$ the Gaussian datum of $X^{o,\iota}$. By Theorems~\ref{gm:thm:J12} and~\ref{gm:thm:J3}, $\Omega^{o,\iota}$ has the interpolation properties, and by Proposition~\ref{gm:prop:lines}(4), $\zeta\langle v\rangle$ is fixed along $e_0$: there are $c',D_0$ such that $T^C_{\psi\circ h_0}$ moves $\zeta\langle v\rangle$ into itself within $c'p^{-D}$ for $D\ge D_0$ and simple $p^{-D}$-periodic $\psi$, $C$ the coordinate cell system.

The cells of $\mathsf N_0$ are $E\mapsto C(\{x_0\in E\})$, so $T^{\mathsf N_0}_\psi=T^C_{\psi\circ h_0}$, and by Lemma~\ref{gm:lem:fcalc}(4) and Lemma~\ref{rp:lem:end}(3), $T^{\varphi^{o,\iota}\circ C}_{\psi\circ h_0}\bigl(\varphi^{o,\iota}(S)\bigr)=\varphi^{o,\iota}\bigl(T^C_{\psi\circ h_0}S\bigr)$ for $S\in\mathfrak L$.

Hence $\varphi^{o,\iota}_*\zeta\langle v\rangle$ is $(c',D)$-fixed along $\mathsf T_0$, and so is its image under $g$ (Lemma~\ref{fb:lem:cellfix}).
\end{proof}

For an injection $\iota$ let $\mathsf N_1$ be the coordinate torus datum at $1$ of $X^{n-1,\iota}$ and $\mathsf T'_1=\varphi^{n-1,\iota}_*\mathsf N_1$, with the points $n^+=\mathfrak z_{n-1,\iota}\langle e_1\rangle$, $n^-=\mathfrak z_{n-1,\iota}H_1(1)$; put $f_1=f^{(p^n)}_{\iota(1)}$.

\begin{lemma}[The torus datum of the level $n-1$]\label{fb:lem:Nn}
Assume (D-model), and let $\iota$ be an injection. Let $V_0:\Omega_0\to\Z/p^n\Z$ be uniform and depend on a finite set $J_0$ of factors with $f_1\notin J_0$, and $V=(V_0,S^{(p^n)}_{\iota(1)})$.
\begin{enumerate}
\item $n^+$ and $n^-$ are supported on $\{f_1\}$.
\item The torus family of $\mathsf T'_1$ is a torus family for $(V,1)$ and $(\zeta,\xi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{fb:lem:levelrel}(1) with $o=n-1$ ($q_{n-1}=p^n$), $g=1$ and $a=e_1$, $n^+=Z^n_\gamma(S^{(p^n)}_{\iota,e_1})$; by Proposition~\ref{mp:inp:modpts}(d) with $m=n-1$ and $l=1$, $n^-=\mathrm{co}(S^{(p^n)}_{\iota,e_1})\boxplus\mathrm{lam}\cdot\theta_{\{f_1\}}$; both are supported on $\{f_1\}$ by Lemma~\ref{mp:lem:support}(2) with $l=1$. (2) Write $S_l=S^{(p^n)}_l$, and let $a,b,\sigma,\pi$ be as in the proof of Lemma~\ref{fb:lem:onerow} for the level $n-1$; $\pi$ is a coordinate map for $V_\iota=(S_{\iota(0)},S_{\iota(1)})$.

By Lemma~\ref{fb:lem:functor}(1) ((T2$^\circ$) of Proposition~\ref{gm:prop:functor}(6)), the torus family of $(\pi\circ\varphi^{n-1,\mathrm{id}})_*\mathsf N_b$, $\mathsf N_b$ the coordinate torus datum of $X^{n-1,\mathrm{id}}$ at $b$, is a torus family for $(V_\iota,1)$.

Its points are $\pi\cdot\mathfrak z_{n-1,\mathrm{id}}\langle e_b\rangle=Z^n_\gamma(S_{\iota(1)})=n^+$ and
\[
 \pi\cdot\mathfrak z_{n-1,\mathrm{id}}H_b(1)=\mathrm{co}(S_{\iota(1)})\boxplus\mathrm{lam}\cdot\theta_{\{f_1\}}=n^-,
\]
by the computation in the proof of Lemma~\ref{fb:lem:onerow} with $y'=0$ and $b$ in place of $a$.

By Lemma~\ref{gm:lem:cells}(3) and Lemma~\ref{rp:lem:torus}(1), this torus family is that of $\mathsf T'_1$. By Lemma~\ref{ec:lem:homog} there is $g\in\mathcal G$ acting through $\{f^{(p^n)}_{\iota(0)}\}\cup J_0$ with $g\cdot S_{\iota(0)}=V_0$; as $f_1$ is not in this set, $g\cdot V_\iota=V$ and $g\cdot n^\pm=n^\pm$, and $g$ commutes with the torus family of $\mathsf T'_1$ (Lemma~\ref{fb:lem:cellfix}).

Let $(h_{D,t})$ be this torus family, $M$ nondegenerate with columns $\{0,1\}$, $\alpha$ and $\beta$ weights. By the equivariance identities (Lemma~\ref{fb:lem:functor}(1)) and $g\cdot V_\iota=V$,
\[
 h_{D,t}\cdot\xi(V,M,\alpha)=g\cdot\bigl(h_{D,t}\cdot\xi(V_\iota,M,\alpha)\bigr),\qquad g\cdot\xi\bigl(V_\iota,MD_1(t),\alpha\bigr)=\xi\bigl(V,MD_1(t),\alpha\bigr),
\]
and $h_{D,t}\cdot\zeta(V,\beta)=g\cdot(h_{D,t}\cdot\zeta(V_\iota,\beta))=g\cdot\zeta(V_\iota,\beta)=\zeta(V,\beta)$. As $(h_{D,t})$ is a torus family for $(V_\iota,1)$ and $g$ preserves $c/p^D$-closeness, $h_{D,t}\cdot\xi(V,M,\alpha)$ and $\xi(V,MD_1(t),\alpha)$ are $c/p^D$-close for $D\ge D_0$; so $(h_{D,t})$ is a torus family for $(V,1)$.
\end{proof}

\begin{proposition}[Splitting at two levels]\label{fb:inp:pair}
Assume (DS); let $\iota$ be an injection, $o<n-1$ and $c\le o$. Then
\[
 Z^{o+1}_\gamma\bigl(S^{(q_o)}_{\iota(0)}+p^c\,(S^{(p^n)}_{\iota(1)})^{[o+1]}\bigr)\quad\text{is split by}\quad\bigl(\mathfrak z_{o,\iota}\langle e_0\rangle\boxplus\mathfrak z_{n-1,\iota}\langle e_1\rangle,\ \mathfrak z_{o,\iota}H_0(1)\boxplus\mathfrak z_{n-1,\iota}H_1(1)\bigr).
\]
\end{proposition}

\begin{proof}
By (DS), $(\mathfrak W',F)$ is dense, so (PC1)--(PC3) hold (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}). Write $V=S^{(q_o)}_{\iota(0)}$, $E=S^{(p^n)}_{\iota(1)}$, $f_0=f^{(q_o)}_{\iota(0)}$, $f_1=f^{(p^n)}_{\iota(1)}$, $I_0=\{f_0\}$, $I_1=\{f_1\}$, $B=I_0\cup I_1$; $f_0\ne f_1$ as $\iota(0)\ne\iota(1)$. $V$ and $E$ are bijective functions of $Z_{I_0}$, $Z_{I_1}$, so they are uniform and independent, $(V,E)$ is jointly uniform, $\eta(V)=\eta_{I_0}$, $\eta(E)=\eta_{I_1}$ and $\eta((V,E))=\eta_B$.

Let $\mathrm{co}$ be formed at the level $q_o$ for $V$ and at the level $p^n$ for $E$ (Definition~\ref{mp:def:modpts}), $\gamma^c=\mathrm{lam}\,\mathbb 1_p-\gamma$, $P_i=\mathrm{lam}\cdot\eta_{I_i}$ and $T_i=\mathrm{lam}\cdot\theta_{I_i}$. By Lemma~\ref{mp:lem:cyclic} and Proposition~\ref{mp:inp:modpts}(d),
\[
 n'^+:=\mathfrak z_{o,\iota}\langle e_0\rangle=Z^{o+1}_\gamma(V),\qquad n'^-:=\mathfrak z_{o,\iota}H_0(1)=\mathrm{co}(V)\boxplus T_0,
\]
\[
 n^+:=\mathfrak z_{n-1,\iota}\langle e_1\rangle=Z^n_\gamma(E),\qquad n^-:=\mathfrak z_{n-1,\iota}H_1(1)=\mathrm{co}(E)\boxplus T_1 .
\]
Put
\[
 \begin{gathered}
 A=n'^+\boxplus n^+,\qquad X=\mathrm{co}(V)\boxplus\mathrm{co}(E),\qquad \hat Y=V+p^cE^{[o+1]},\\
 y=Z^{o+1}_\gamma(\hat Y).
 \end{gathered}
\]

\emph{Step 1: supports, centring, opposite pairs.} By Lemma~\ref{mp:lem:support}(2) and Lemma~\ref{fb:lem:fpair}(1), $n'^\pm$, $\mathrm{co}(V)$, $T_0$, $P_0$ are supported on $I_0$ and $n^\pm$, $\mathrm{co}(E)$, $T_1$, $P_1$ on $I_1$; $n'^+,n^+$ are centred by (S2), and $n'^-,n^-$ by Proposition~\ref{mp:inp:modpts}(g).

As $\mathfrak z_{o,\iota}$ and $\mathfrak z_{n-1,\iota}$ are Gaussian data (Proposition~\ref{mp:inp:modpts}(a)) and $\langle e_l\rangle\oplus H_l(1)=V_m$, Lemma~\ref{gm:lem:datum}(1) shows that $n'^+,n'^-$ and $n^+,n^-$ are opposite.

By Lemma~\ref{fb:lem:fpair}(1) and Lemma~\ref{ex:lem:basic}(1),(3), $(T_i,P_i)$ is an opposite pair of centred points, and by Proposition~\ref{fb:prop:factor} (with Lemma~\ref{gm:lem:split}(2), Lemma~\ref{rp:lem:inner}(1)) every point supported on $I_i$ is split by it.

By Lemma~\ref{gm:lem:split}(4),
\[
 \mathrm{co}(V)=(\mathrm{co}(V)\boxplus T_0)\boxplus P_0=n'^-\boxplus P_0,
\]
and for an invariant point $q$ (supported on $I_0$), Lemma~\ref{fb:lem:assoc}(1) gives $\langle q,\mathrm{co}(V)\rangle=\langle q,n'^-\rangle+\langle q,P_0\rangle\le0$. So $\mathrm{co}(V)$ is centred, and likewise $\mathrm{co}(E)$.

\emph{Step 2: $Z^{o+1}_\gamma(V)\boxplus\mathrm{co}(V)=P_0$ and $Z^n_\gamma(E)\boxplus\mathrm{co}(E)=P_1$.} As $n'^+\boxplus(\mathrm{co}(V)\boxplus T_0)=n'^+\boxplus n'^-=0$, Lemma~\ref{fb:lem:assoc}(2) for the pair $(T_0,P_0)$ gives $n'^+\boxplus\mathrm{co}(V)=P_0$; likewise for $E$.

\emph{Step 3: $A\boxplus X=\mathrm{lam}\cdot\eta_B$ and $n'^-\boxplus n^-=X\boxplus\mathrm{lam}\cdot\theta_B$.} The points $n'^+$, $\mathrm{co}(V)$ are measurable with respect to $V$ ((S2), (D1)) and centred, with centred sum $P_0$ (PC1); $n^+$, $\mathrm{co}(E)$ are measurable with respect to $E$. By (PC3), Step~2, Lemma~\ref{ex:lem:basic}(1), (PC2) and Lemma~\ref{fb:lem:fpair}(2),
\[
 A\boxplus X=\bigl(n'^+\boxplus\mathrm{co}(V)\bigr)\boxplus\bigl(n^+\boxplus\mathrm{co}(E)\bigr)=\mathrm{lam}\cdot\bigl(\eta(V)\boxplus\eta(E)\bigr)=\mathrm{lam}\cdot\eta((V,E))=\mathrm{lam}\cdot\eta_B .
\]
The points $\mathrm{co}(V)$, $T_0$, $n'^-$ are centred and supported on $I_0$, and $\mathrm{co}(E)$, $T_1$, $n^-$ are supported on $I_1$; by Corollary~\ref{id:cor:orth} all pairings between the two groups vanish. Lemma~\ref{id:lem:rect} and Lemma~\ref{fb:lem:fpair}(2) give
\[
 n'^-\boxplus n^-=\bigl(\mathrm{co}(V)\boxplus T_0\bigr)\boxplus\bigl(\mathrm{co}(E)\boxplus T_1\bigr)=X\boxplus(T_0\boxplus T_1)=X\boxplus\mathrm{lam}\cdot\theta_B .
\]

\emph{Step 4: reduction.} Points obtained by $\boxplus$ from points supported on $I_0$ or $I_1$ are supported on $B$ (proof of Corollary~\ref{fb:cor:Dc}); so $A$ and $X$ are supported on $B$, and so is $y$ by (S2), as $\hat Y$ depends on $B$. By Step~3 and Lemma~\ref{fb:lem:crit} for $I=B$, $\varrho=\mathrm{lam}$, $(x,x')=(A,X)$, it suffices to show
\begin{equation}\label{fb:eq:pairineq}
 \mathrm{lam}\,\langle y,\eta_B\rangle\le\langle y,A\rangle+\langle y,X\rangle .
\end{equation}

\emph{Step 5: a lift and the shift.} Choose $l\notin\{\iota(0),\iota(1)\}$ and let $U=S^{(p^{n-o-1})}_l$; its factor differs from $f_0,f_1$, so $V,U,E$ are independent and uniform. Let $W'=\tilde V+q_o\tilde U\bmod p^n$ ($\tilde V,\tilde U$ the representatives in $\{0,\dots,q_o-1\}$, $\{0,\dots,p^{n-o-1}-1\}$): it is a bijective function of $(V,U)$, so $(W',E)$ is jointly uniform modulo $p^n$, and $W'^{[o+1]}=V$.

Let $Y=W'+p^cE$; as $(\cdot)^{[o+1]}$ is the reduction homomorphism, $Y^{[o+1]}=\hat Y$ and $y=G^n_{\gamma,o+1}(Y)$; $(Y,E)$ is a bijective function of $(W',E)$, so $Y$ is uniform. Let $\gamma'\in\{\gamma,\gamma^c\}$ (supported in $U_p$).

For jointly uniform $(A_1,B_1)$ modulo $p^n$, (S4) with $i=0$, $j=o+1$, $j'=n$ gives $G^n_{\gamma',o+1}(A_1+B_1)\boxplus G^n_{\gamma',n}(B_1)=G^n_{\gamma',o+1}(A_1)\boxplus G^n_{\gamma',n}(B_1)$; applied to the jointly uniform pairs $(W'+kE,E)$, $k=0,\dots,p^c-1$, this gives by induction
\begin{equation}\label{fb:eq:pairshift}
 G^n_{\gamma',o+1}(Y)\boxplus Z^n_{\gamma'}(E)=G^n_{\gamma',o+1}(W')\boxplus Z^n_{\gamma'}(E)=Z^{o+1}_{\gamma'}(V)\boxplus Z^n_{\gamma'}(E).
\end{equation}

\emph{Step 6: decomposition of $X$.} By Definition~\ref{mp:def:modpts}, $\mathrm{co}(V)=Z^{o+1}_{\gamma^c}(V)\boxplus\mathrm{lam}\cdot\Delta^{o+1}_{\mathbb 1^c_p}(V)$ and $\mathrm{co}(E)=Z^n_{\gamma^c}(E)\boxplus\mathrm{lam}\cdot\Delta^n_{\mathbb 1^c_p}(E)$.

The points $Z^{o+1}_{\gamma^c}(V)$ (S2) and $\mathrm{lam}\cdot\Delta^{o+1}_{\mathbb 1^c_p}(V)$ (Lemma~\ref{ex:lem:digit}(3), which uses Proposition~\ref{ex:inp:dcone}(a), and Lemma~\ref{ex:lem:basic}(3)) are centred and measurable with respect to $V$, their sum $\mathrm{co}(V)$ is centred (Step~1), and the two summands of $\mathrm{co}(E)$ are measurable with respect to $E$. By (PC3) and \eqref{fb:eq:pairshift} for $\gamma'=\gamma^c$ and $\gamma'=\gamma$,
\[
 X=\bigl(G^n_{\gamma^c,o+1}(Y)\boxplus Z^n_{\gamma^c}(E)\bigr)\boxplus u,\qquad u=\mathrm{lam}\cdot\Delta^{o+1}_{\mathbb 1^c_p}(V)\boxplus\mathrm{lam}\cdot\Delta^n_{\mathbb 1^c_p}(E),\qquad A=G^n_{\gamma,o+1}(Y)\boxplus Z^n_\gamma(E).
\]

\emph{Step 7: the inequality.} By Lemma~\ref{rp:lem:inner}(3),
\[
 \langle y,A\rangle+\langle y,X\rangle\ge\langle y,G^n_{\gamma,o+1}(Y)\rangle+\langle y,G^n_{\gamma^c,o+1}(Y)\rangle+\langle y,Z^n_\gamma(E)\rangle+\langle y,Z^n_{\gamma^c}(E)\rangle+\langle y,u\rangle .
\]
By (S6) for the uniform $Y$, the first two terms are $(o+1)\kappa(\gamma,\gamma)$ and $(o+1)\kappa(\gamma,\gamma^c)$. The family $x=G^n_{\gamma,o+1}$ on $\Z/p^n\Z$ is centred and equivariant (\S\ref{ex:sss:cone}), and $x\preccurlyeq x$ by (S4) with $i=0$, $j=j'=o+1$; the points $Z^n_\gamma(E)$, $Z^n_{\gamma^c}(E)$ and $u$ are measurable with respect to $(V,E)$ (Lemma~\ref{ex:lem:basic}(2)).

By Lemma~\ref{fb:lem:pos} with $\Gamma=\Z/p^n\Z$, the uniform variable $Y$ in place of $E$, and $T=(V,E)$, the last three terms are $\ge0$. As $\gamma=\gamma_U$ vanishes outside $U_p$, $\gamma+\gamma^c=\mathrm{lam}\,\mathbb 1_p$ on the support of $\gamma$, and
\[
 \langle y,A\rangle+\langle y,X\rangle\ge(o+1)\int\gamma\,(\gamma+\gamma^c)\,dm_p=(o+1)\,\mathrm{lam}\,\kappa_1(\gamma).
\]
On the other hand, $(V,E)\mapsto(\hat Y,E)$ is a bijection, so $\eta_B=\eta((\hat Y,E))$, $(\hat Y,E)$ is jointly uniform and $\hat Y$, $E$ are independent. By (PC2), $\eta_B=\eta(E)\boxplus\eta(\hat Y)$; (PC3) with $(\eta(E),0,\eta(\hat Y),y)$ ($\eta(E)$ centred by (PC1), $y$ measurable with respect to $\hat Y$ by (S2)) and (S7) for the uniform $\hat Y$ modulo $q_o$ give
\[
 \langle y,\eta_B\rangle=\langle\eta(E)\boxplus\eta(\hat Y),0\boxplus y\rangle=\langle\eta(\hat Y),Z^{o+1}_\gamma(\hat Y)\rangle=(o+1)\,\kappa_1(\gamma).
\]
This is \eqref{fb:eq:pairineq}.
\end{proof}

\begin{proposition}\label{fb:prop:pair}
Assume (D-model). Let $o<n$, $Z$ jointly uniform modulo $p^n$ indexed by $A$, $a\ne b$ in $A$, $c\in\N$, $t\in K$ and $w=e_a+p^c[t]e_b\in\W^{1\times A}$. Then $\xi^{(o)}(Z^{[o+1]},w,\delta_o)=\xi(Z,w,\delta_o)$.
\end{proposition}

\begin{proof}
For $o=n-1$ both sides coincide. Let $o<n-1$. If $t=0$ or $c\ge o+1$, then $w\equiv e_a\bmod p^{o+1}$ and Lemma~\ref{fb:lem:integer} applies with $r=e_a$. Let $t\ne0$ and $c\le o$.

\emph{Reduction to $V$.} Let $L\in\Z^{\{0,1\}\times A}$ have the covectors $e_a$, $e_b$; $LZ=(Z_a,Z_b)$ is jointly uniform and $w=(e_0+p^c[t]e_1)L$. By the pull identity at both levels ($LZ^{[o+1]}=(LZ)^{[o+1]}$) it suffices to treat $(Z_a,Z_b)$ and $w_0=e_0+p^c[t]e_1$.

Let $\iota=\mathrm{id}$, $f_0=f^{(q_o)}_0$, $f_1=f^{(p^n)}_1$, $V_1=S^{(p^n)}_1$, and $V_0=\tilde S^{(q_o)}_0+q_o\tilde S^{(p^{n-o-1})}_2\bmod p^n$ with representatives in $\{0,\dots,q_o-1\}$, $\{0,\dots,p^{n-o-1}-1\}$; the factors $f_0=(q_o-2,0)$ and $f^{(p^{n-o-1})}_2=(p^{n-o-1}-2,2)$ are distinct, so $(\tilde S^{(q_o)}_0,\tilde S^{(p^{n-o-1})}_2)$ is uniform on $\{0,\dots,q_o-1\}\times\{0,\dots,p^{n-o-1}-1\}$, which $(u,v)\mapsto u+q_ov$ maps bijectively onto $\{0,\dots,p^n-1\}$; hence $V_0$ is uniform, depends on $J_0=\{f_0,f^{(p^{n-o-1})}_2\}\not\ni f_1$, $V=(V_0,V_1)$ is jointly uniform and $V_0^{[o+1]}=S^{(q_o)}_0$.

By Lemma~\ref{ec:lem:homog} there is $g\in\mathcal G$ with $(Z_a,Z_b)=g\cdot V$; then $(Z_a,Z_b)^{[o+1]}=g\cdot V^{[o+1]}$, and by the equivariance at both levels it suffices to show $\xi^{(o)}(V',w_0,\delta_o)=\xi(V,w_0,\delta_o)$ for $V'=V^{[o+1]}$.

\emph{Torus data.} Let $\mathsf N'=\mathsf T_0=(n'^+,n'^-,C')$ and $\mathsf N=\mathsf T'_1=(n^+,n^-,C)$ for $\iota=\mathrm{id}$, $Y=V_1^{[o+1]}$, which depends on $\{f_1\}\not\ni f_0$, and
\[
 y=y_c(V)=Z^{o+1}_\gamma(S^{(q_o)}_0+p^cY).
\]
By Lemma~\ref{fb:lem:Nn}(2) and Lemma~\ref{fb:lem:Nprime}(2) for $V'=V^{[o+1]}=(S^{(q_o)}_0,Y)$, the torus families of $\mathsf N$ and $\mathsf N'$ are torus families for $(V,1)$ and $(V',0)$. Since $(e_0+p^ce_1)D_1(t)=w_0$ and $(e_0+p^ce_1)D_0(t^{-1})=[t^{-1}]e_0+p^ce_1$, the torus families give $C_1,C_2$ and $D_1$ with
\[
 h^{\mathsf N}_{D,t}\cdot y\ \text{ and }\ \xi(V,w_0,\delta_o),\qquad h^{\mathsf N'}_{D,t^{-1}}\cdot y\ \text{ and }\ \xi^{(o)}\bigl(V',[t^{-1}]e_0+p^ce_1,\delta_o\bigr)=\xi^{(o)}(V',w_0,\delta_o)
\]
$C_1/p^D$-close, resp.\ $C_2/p^D$-close, for $D\ge D_1$; the equality is \eqref{eq:Runit} for the unit $[t]$, as $[t][t^{-1}]=1$. By Lemma~\ref{fb:lem:Nprime}(1) and Proposition~\ref{mp:inp:modpts}(g), $n'^\pm$ are centred and supported on $\{f_0\}$; by Lemma~\ref{fb:lem:Nn}(1) and Theorem~\ref{fb:thm:orth}, $n'^\pm$ are split by $(n^+,n^-)$.

By this, Proposition~\ref{fb:inp:pair} (which says that $y$ is split by $(n'^+\boxplus n^+,n'^-\boxplus n^-)$), Lemma~\ref{fb:lem:Nprime}(3) and Lemma~\ref{fb:lem:torcmp} for $\mathsf N_1=\mathsf N'$, $\mathsf N_2=\mathsf N$ and $t^{1/p^D}$ in place of $t$ (note $(t^{-1})^{1/p^D}=(t^{1/p^D})^{-1}$), $h^{\mathsf N'}_{D,t^{-1}}\cdot y$ and $h^{\mathsf N}_{D,t}\cdot y$ are $C_0/p^D$-close for all large $D$, with $C_0=2c'$.

Hence $\xi(V,w_0,\delta_o)$ and $\xi^{(o)}(V',w_0,\delta_o)$ are $(C_0+C_1+C_2)/p^D$-close for all large $D$, so their distance is at most $(C_0+C_1+C_2)/p^D$ for all large $D$ (Lemma~\ref{rp:lem:inner}(4)) and vanishes.
\end{proof}

\begin{theorem}[Levels]\label{fb:thm:levels}
Assume (D-model). Let $o<n$, $Z$ jointly uniform modulo $p^n$ indexed by $A$ and $w\in\W^{1\times A}$ nondegenerate. Then
\[
 \xi^{(o)}\bigl(Z^{[o+1]},w,\delta_o\bigr)=\xi^{(n-1)}\bigl(Z,w,\delta_o\bigr).
\]
\end{theorem}

\begin{proof}
Write $\xi'=\xi^{(o)}$, $Y'=Y^{[o+1]}$ for families $Y$ modulo $p^n$, and let $\mathsf P(Y,v)$ be the assertion $\xi'(Y',v,\delta_o)=\xi(Y,v,\delta_o)$.

\emph{Step 1: normalization.} Choose $a\in A$ with $w_a\in\W^\times$ and put $w^0=w_a^{-1}w$, so $w^0_a=1$. By \eqref{eq:Runit} at both levels, $\mathsf P(Z,w)\Leftrightarrow\mathsf P(Z,w^0)$. Write $w^0_l\equiv\sum_{c<n}p^c[t_{l,c}]\bmod p^n$ ($l\ne a$, $t_{l,c}\in K$). Let $J=(A\smallsetminus\{a\})\times\{0,\dots,n-1\}$, $k(l,c)=l$, $s_{(l,c)}=p^c[t_{l,c}]$ and
\[
 w^1=e_a+\sum_{\jmath\in J}s_\jmath\,e_{k(\jmath)}\equiv w^0\bmod p^n .
\]
By (T1) at both levels (a congruence modulo $p^n$ is one modulo $p^{o+1}$), $\mathsf P(Z,w^0)\Leftrightarrow\mathsf P(Z,w^1)$.

\emph{Step 2: fresh variables.} Let $N\ge1$, $B=\{1,\dots,N\}\times J$, and $V=(V_\beta)_{\beta\in B}$ with $V_\beta=S^{(p^n)}_{F(\beta)}$ for an injection $F$ such that no factor $f^{(p^n)}_{F(\beta)}$ lies in the finite set of factors on which $Z$ depends. Then $Y=(Z,V)$, indexed by $A\sqcup B$, is jointly uniform. On the covectors $R=\{\ast\}\sqcup B$ let $M\in\W^{R\times(A\sqcup B)}$ have the covectors
\[
 M_\ast=(w^1,0),\qquad M_{(i,\jmath)}=s_\jmath\,e_{k(\jmath)}+e_{(i,\jmath)}\qquad((i,\jmath)\in B).
\]
$M$ is nondegenerate: the column $(i,\jmath)$ of $\bar M$ has its only nonzero entry in the covector $(i,\jmath)$, and the column $a$ has its only nonzero entry $1$ in the covector $\ast$, as $k(\jmath)\ne a$. Let $\delta^{(\alpha)}_o$ be the unit weight at $(\alpha,o)$, $b_\ast=\delta^{(\ast)}_o$ and
\[
 b=b_\ast+\frac1N\sum_{\beta\in B}\delta^{(\beta)}_o=\frac1N\sum_{i=1}^Nb_i,\qquad b_i=\delta^{(\ast)}_o+\sum_{\jmath\in J}\delta^{(i,\jmath)}_o .
\]

\emph{Step 3: distance.} Let $P\in\Z^{A\times(A\sqcup B)}$ be the projection, $PY=Z$; then $w^1P=M_\ast$. By the pull and restriction identities, $x:=\xi(Z,w^1,\delta_o)=\xi(Y,M_\ast,\delta_o)=\xi(Y,M,b_\ast)$, and by additivity $\xi(Y,M,b)=x\boxplus u$ with $u=\xi(Y,M,b-b_\ast)$. By the Gram identity, as $G_\kappa$ vanishes between distinct covectors,
\[
 \|u\|^2=\sum_{\beta\in B}\frac1{N^2}\,(o+1)\kappa=\frac{(o+1)\kappa\,|J|}N .
\]
By ($\Phi$2) of Proposition~\ref{rp:prop:points} and $x\boxplus0=x$, $\operatorname{dist}(x,\xi(Y,M,b))\le\|u\|$. At the level $o$, $PY'=(PY)'=Z'$, and the pull, restriction and additivity identities and the Gram identity at $\kappa$ of $\xi'$ (Lemma~\ref{fb:lem:functor}(1),(2)) give in the same order
\[
\begin{aligned}
 &x':=\xi'(Z',w^1,\delta_o)=\xi'(Y',M,b_\ast),\\
 &\xi'(Y',M,b)=x'\boxplus u',\quad u'=\xi'(Y',M,b-b_\ast),\qquad \|u'\|^2=\frac{(o+1)\kappa\,|J|}N ,
\end{aligned}
\]
and ($\Phi$2) gives
\[
 \operatorname{dist}(x',\xi'(Y',M,b))\le\|u'\|=\|u\|.
\]

\emph{Step 4: the averaged point.} We show $\xi(Y,M,b)=\xi'(Y',M,b)$. By additivity and homogeneity at both levels, $\xi(Y,M,b)=\frac1N\cdot\bigl(\xi(Y,M,b_1)\boxplus(\xi(Y,M,b_2)\boxplus\cdots)\bigr)$, and the same expression for $\xi'$; so it suffices to show $\xi(Y,M,b_i)=\xi'(Y',M,b_i)$ for each $i$. By the restriction identity we may replace $M$ by its restriction $M^i$ to the covectors $R_i=\{\ast\}\sqcup(\{i\}\times J)$.

The weights $b_i$ on the covectors $\ast$ and $(i,\jmath)$ are equal, so the shear identity with $\chi=-1$, applied for each $\jmath\in J$, replaces $M^i_\ast$ by
\[
 r_i=M^i_\ast-\sum_{\jmath\in J}M^i_{(i,\jmath)}=e_a-\sum_{\jmath\in J}e_{(i,\jmath)}\in\Z^{A\sqcup B}
\]
and leaves the other covectors; call the result $M^{i,-}$. It is nondegenerate, as the shears are invertible. By additivity in the weights and the restriction identity, $\xi(Y,M^{i,-},b_i)$ is the iterated sum, in a fixed order of $R_i$, of $\xi(Y,r_i,\delta_o)$ and $\xi(Y,e_{(i,\jmath)}+s_\jmath e_{k(\jmath)},\delta_o)$ ($\jmath\in J$), and the same holds for $\xi'$ and $Y'$.

Now $r_iY=Z_a-\sum_\jmath V_{(i,\jmath)}$ is uniform, as $Y$ is jointly uniform and $r_i$ has the entry $1$ at $a$; so $\mathsf P(Y,r_i)$ holds by Lemma~\ref{fb:lem:integer}. For $\jmath=(l,c)$, $e_{(i,\jmath)}+p^c[t_{l,c}]e_l$ is of the form of Proposition~\ref{fb:prop:pair}, which gives $\mathsf P(Y,e_{(i,\jmath)}+s_\jmath e_{k(\jmath)})$. Hence $\xi(Y,M,b_i)=\xi'(Y',M,b_i)$.

\emph{Step 5.} By Steps 3 and 4, $\operatorname{dist}(x,x')\le2\bigl((o+1)\kappa|J|/N\bigr)^{1/2}$ for every $N\ge1$; so $x=x'$, which is $\mathsf P(Z,w^1)$, and Step~1 gives $\mathsf P(Z,w)$.
\end{proof}

\subsection{Block data and the Frobenius property}\label{fb:sss:blocks}
We construct, for $j:\sigma\to\N$ with $j<n$ and jointly uniform $E$ on $\sigma\times\{0,1\}$, a Frobenius block datum from the models $X^{j_\beta,\iota_\beta}$ of separated injections $\iota_\beta$ (Lemma~\ref{fb:lem:blocks}), and we prove (R7) for it, together with (B) of (R7) (Theorem~\ref{fb:thm:R7}). The operators $U_D(x)$ are words in digit operators (proof of Lemma~\ref{cm:lem:B3}), so $U_D(x)\cdot o_\beta$ converges to an orbit point by Theorem~\ref{ob:thm:orbit}; the elementary operators $u_D(w,t)$ act on the values $R_\iota(y)$ of the standard pair as the translations $y\mapsto y+[t]w$ up to $c/p^D$ (Lemma~\ref{fb:lem:onerow}, Proposition~\ref{fb:prop:std}), and the level comparison of Theorem~\ref{fb:thm:levels} identifies the limit. Assume (D-model).

\begin{lemma}\label{fb:lem:blocks}
Let $j:\sigma\to\N$ with $j<n$ and $E$ jointly uniform modulo $p^n$ indexed by $\sigma\times\{0,1\}$; put $q_\beta=p^{j_\beta+1}$. Let $\iota_\beta$ ($\beta\in\sigma$) be injections $\N\to\N$ with pairwise disjoint images. Then there is $g\in\mathcal G$ with
\[
 g\cdot S^{(q_\beta)}_{\iota_\beta(\varepsilon)}=E^{[j_\beta+1]}_{\beta,\varepsilon}\qquad(\beta\in\sigma,\ \varepsilon\in\{0,1\}),
\]
and with $\Omega_\beta=\Omega^{j_\beta,\iota_\beta}$, $\phi_\beta=g\circ\varphi^{j_\beta,\iota_\beta}$, $\zeta_\beta=\zeta_{X^{j_\beta,\iota_\beta}}$ and $o_\beta=\zeta_\beta\langle e_0\rangle$:
\begin{enumerate}
\item $\phi_\beta$ is a morphism preserving normalized length, and $\zeta_\beta$ is equivariant for the action of $\Gamma_{j_\beta}$ on $\Omega_\beta$ ((G4));
\item $\langle\phi_{\beta*}\zeta_\beta(N),\phi_{\beta'*}\zeta_{\beta'}(N')\rangle=0$ for $\beta\ne\beta'$ and admissible $N,N'$;
\item for $i\le j_\beta$ and $y\in\Z/p^n\Z$ with image $\bar y$ in $R_{j_\beta}$, with $\zeta=\zeta^{(n-1)}$,
\[
 \phi_{\beta*}\zeta_\beta\bigl(L_{i+1}(e_0+\bar ye_1)\bigr)=\zeta\bigl(E_{\beta,0}+yE_{\beta,1},\delta_i\bigr),\qquad \phi_{\beta*}\zeta_\beta\bigl(L_{i+1}(e_1)\bigr)=\zeta\bigl(E_{\beta,1},\delta_i\bigr);
\]
\item (B) of (R7) at variance $\kappa$ (for $\kappa=\sigma^2$, Remark~\ref{mp:rem:effect}): $\zeta_\beta$ is the Gaussian datum of the Gaussian model $X^{j_\beta,\iota_\beta}$ of level $j_\beta$ and variance $\kappa$ on $\Omega_\beta$ with complete coordinate torus data, whose group action is that of (1), and $o_\beta=\zeta_\beta\langle e_0\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
The variables $S^{(q_\beta)}_{\iota_\beta(\varepsilon)}$ depend on the single factors $(q_\beta-2,\iota_\beta(\varepsilon))$, which are pairwise distinct, as the $\iota_\beta(\varepsilon)$ are; so they are independent and the family is uniform on $\Gamma=\prod_{\beta,\varepsilon}\Z/q_\beta\Z$.

The family $(E^{[j_\beta+1]}_{\beta,\varepsilon})$ is the image of the uniform variable $E$ under a surjective homomorphism $(\Z/p^n\Z)^{\sigma\times\{0,1\}}\to\Gamma$, hence uniform on $\Gamma$. Lemma~\ref{ec:lem:homog} gives $g$.

(1) $g$ acts on $\mathfrak W'$ by an automorphism preserving normalized length (Definition~\ref{mp:def:pspace}); compose with $\varphi^{j_\beta,\iota_\beta}$. Equivariance is (G4) of $X^{j_\beta,\iota_\beta}$.

(2) By (D-model)(a), $\phi_{\beta*}\zeta_\beta(N)=g\cdot\mathfrak z_{j_\beta,\iota_\beta}(N)$. The action of $g$ is an isometry fixing $0$, so it preserves $\langle\cdot,\cdot\rangle$, and (D-model)(c) applies, as $\iota_\beta(\N)\cap\iota_{\beta'}(\N)=\varnothing$.

(3) Let $m=j_\beta$, $q=q_\beta$ and $a\in\{e_0+\bar ye_1,e_1\}$, a primitive vector of $V_m$. By (D-model)(a) and Lemma~\ref{fb:lem:levelrel}(1),
\[
 \phi_{\beta*}\zeta_\beta(L_{i+1}(a))=g\cdot\mathfrak z_{m,\iota_\beta}L_{i+1}(a)=Z^{i+1}_\gamma\bigl((g\cdot S^{(q)}_{\iota_\beta,a})^{[i+1]}\bigr).
\]
For $a=e_0+\bar ye_1$, $g\cdot S^{(q)}_{\iota_\beta,a}=E^{[m+1]}_{\beta,0}+\bar yE^{[m+1]}_{\beta,1}=(E_{\beta,0}+yE_{\beta,1})^{[m+1]}$, whose reduction modulo $p^{i+1}$ is $(E_{\beta,0}+yE_{\beta,1})^{[i+1]}$ ($i+1\le m+1$); for $a=e_1$, $S^{(q)}_{\iota_\beta,e_1}=S^{(q)}_{\iota_\beta(1)}$, so $g\cdot S^{(q)}_{\iota_\beta,e_1}=E^{[m+1]}_{\beta,1}$, whose reduction modulo $p^{i+1}$ is $E^{[i+1]}_{\beta,1}$.

The variables $E_{\beta,0}+yE_{\beta,1}$ and $E_{\beta,1}$ are uniform, and Lemma~\ref{fb:lem:functor}(3) for $o=n-1$ gives the right sides.

(4) is (D-model) and the definitions.
\end{proof}

\emph{The standard pair.} For $o<n$ and an injection $\iota$ let $V_\iota=(S^{(q_o)}_{\iota(0)},S^{(q_o)}_{\iota(1)})$, a jointly uniform pair modulo $q_o$, and for $y\in\W$ put
\[
 R_\iota(y)=\xi^{(o)}\bigl(V_\iota,\,e_0+y\,e_1,\,\delta_o\bigr),
\]
with the matrix of the one covector $(1,y)$ on the index set $\{0,1\}$; by (T1), $R_\iota(y)$ depends only on $y\bmod p^{o+1}$. In $X^{o,\iota}$ let $\mathsf N_0$ be the coordinate torus datum at $0$ and, for $y'\in\Z$, $\mathsf N^{(y'e_1)}=(\gamma_{0,y'e_1})_*\mathsf N_0$ (\S\ref{gm:sss:move}); its points are $\zeta\langle e_0+y'e_1\rangle$ and $\zeta H_0(1)$. Put $\mathsf T_{y'}=\varphi^{o,\iota}_*\mathsf N^{(y'e_1)}$, a complete torus datum on $\mathfrak W'$ (Lemma~\ref{rp:lem:torus}(2)).

\begin{lemma}\label{fb:lem:stdint}
Let $o<n$, $\iota$ an injection, $k\in\Z$ and $z\in\W$ with $z\equiv k\bmod p^{o+1}$. Then
\[
 \varphi^{o,\iota}_*\,\mathrm{pt}^{o,\iota}(z\,e_1)=\varphi^{o,\iota}_*\zeta\langle e_0+\bar ke_1\rangle=R_\iota(z)=Z^{o+1}_\gamma\bigl(S^{(q_o)}_{\iota(0)}+kS^{(q_o)}_{\iota(1)}\bigr).
\]
\end{lemma}

\begin{proof}
Let $u=\bar ke_1\in V_o$ and $\mathfrak w$ the word with the one letter $(u,1)$; $\operatorname{val}(\mathfrak w)=\tilde u\equiv ze_1$ and $\mathfrak w^{(D)}=\mathfrak w$. By Lemma~\ref{rp:lem:torus}(1), $\tau^0_{D,1}=1$, so $\omega_D(\mathfrak w)=\gamma_{0,u}\cdot\zeta\langle e_0\rangle=\zeta\langle e_0+u\rangle$ by (G4), for every $D$.

By (O1), $\mathrm{pt}^{o,\iota}(ze_1)=\zeta\langle e_0+u\rangle$, and by (D-model)(a) and Lemma~\ref{mp:lem:cyclic}, $\varphi^{o,\iota}_*\zeta\langle e_0+u\rangle=Z^{o+1}_\gamma(S^{(q_o)}_{\iota(0)}+kS^{(q_o)}_{\iota(1)})$. For $R_\iota(z)$ let $r=(1,k)\in\Z^{1\times\{0,1\}}$; $rV_\iota=S^{(q_o)}_{\iota(0)}+kS^{(q_o)}_{\iota(1)}$ is uniform modulo $q_o=p^{o+1}$. By (T1) at the level $o+1$, the pull identity for $L=r$, the base identity and Lemma~\ref{fb:lem:functor}(3),
\[
 R_\iota(z)=\xi^{(o)}(V_\iota,r,\delta_o)=\xi^{(o)}(rV_\iota,1,\delta_o)=\zeta^{(o)}(rV_\iota,\delta_o)=Z^{o+1}_\gamma\bigl(S^{(q_o)}_{\iota(0)}+kS^{(q_o)}_{\iota(1)}\bigr).
\]
\end{proof}

\begin{lemma}[Transported coordinate tori]\label{fb:lem:onerow}
Let $o<n$, $\iota$ an injection and $y'\in\Z$. Then the torus family of $\mathsf T_{y'}$ is a torus family for $(Y,0)$ and $(\zeta^{(o)},\xi^{(o)})$, where $Y=(S^{(q_o)}_{\iota(0)}+y'S^{(q_o)}_{\iota(1)},S^{(q_o)}_{\iota(1)})$. Consequently, for $y\in\W$ and $s\in K^\times$ there are $c,D_0$ such that
\[
 h^{\mathsf T_{y'}}_{D,s}\cdot R_\iota(y)\ \text{ and }\ R_\iota\bigl(y'+[s^{-1}](y-y')\bigr)\ \text{ are $c/p^D$-close for }D\ge D_0 .
\]
\end{lemma}

\begin{proof}
Write $q=q_o$, $S_l=S^{(q)}_l$, $\varphi=\varphi^{o,\mathrm{id}}$, $\Lambda=\Lambda^{o,\mathrm{id}}$, $\zeta=\zeta_{X^{o,\mathrm{id}}}$, and let $a=\iota_{\{0,1\}}(0)$, $b=\iota_{\{0,1\}}(1)$ (\S\ref{gm:sss:functor}); $a,b\ne0$. Let $\sigma$ be a permutation of $\N$ moving finitely many elements with $\sigma(a)=\iota(0)$, $\sigma(b)=\iota(1)$, and $\pi=\pi_\sigma$ (\S\ref{gm:sss:move}, \emph{Renamings}); $\pi$ is a coordinate map for $V_\iota$.

Let $L\in\Z^{2\times2}$ have the covectors $(1,y')$, $(0,1)$, so $Y=LV_\iota$, and let $g\in\Gamma_o$ with $ge_a=e_a+y'e_b$ and $ge_l=e_l$ ($l\ne a$); then $g_0=e_0$, $gH_0(1)=H_0(1)$ and $gH_a(1)=H_a(1)$, as $g$ does not change the coordinates $0$ and $a$. So $g\in\Gamma^\circ_o$.

\emph{Values at $Y$.} Let $M$ be nondegenerate with columns $\{0,1\}$ and $\alpha$ a weight. For every covector, $\widehat{(ML)_\varrho}\equiv g\star\widehat{M_\varrho}$, both primitive with vanishing coordinate $0$. By the pull identity, Proposition~\ref{gm:prop:functor}(1) for $\pi$, (L1) and (L3),
\[
 \xi^{(o)}(Y,M,\alpha)=\xi^{(o)}(V_\iota,ML,\alpha)=\pi\cdot\mathop{\boxplus}_{\varrho,j}\alpha_{\varrho,j}\cdot\varphi_*\bigl(g\cdot\Lambda(\widehat{M_\varrho},j+1)\bigr)=\psi_*\Bigl(\mathop{\boxplus}_{\varrho,j}\alpha_{\varrho,j}\cdot\Lambda(\widehat{M_\varrho},j+1)\Bigr),
\]
where $\psi=\pi\circ\varphi\circ g:\Omega^{o,\mathrm{id}}\to\mathfrak W'$ preserves normalized length. Let $\mathsf N_a$ be the coordinate torus datum of $X^{o,\mathrm{id}}$ at $a$. By Lemma~\ref{rp:lem:torus}(2), $\psi_*(\tau^a_{D,t}\cdot u)=\tau^{\psi_*\mathsf N_a}_{D,t}\cdot\psi_*u$.

As $\widehat{(MD_0(t))_\varrho}$ arises from $\widehat{M_\varrho}$ by multiplying the coordinate $a$ by $[t]$, (L4) and the computation in the proof of Proposition~\ref{gm:prop:functor}(6) show that $h^{\psi_*\mathsf N_a}_{D,t}\cdot\xi^{(o)}(Y,M,\alpha)$ and $\xi^{(o)}(Y,MD_0(t),\alpha)$ are $c/p^D$-close for large $D$.

For $M=1$, $\widehat{1_0}=e_a$, $\widehat{1_1}=e_b$, $\Lambda(e_l,j+1)=\zeta L_{j+1}(e_l)$ by (L2), and $\tau^a_{D,t}$ fixes $\zeta L_{j+1}(e_a)$, $\zeta L_{j+1}(e_b)$ (Lemma~\ref{gm:lem:coord}(1)); so the torus family of $\psi_*\mathsf N_a$ fixes $\zeta^{(o)}(Y,\beta')=\xi^{(o)}(Y,1,\beta')$. Hence it is a torus family for $(Y,0)$.

\emph{Points.} By (G4), (D-model)(a), Lemma~\ref{fb:lem:levelrel}(1) and $\pi\cdot S_a=S_{\iota(0)}$, $\pi\cdot S_b=S_{\iota(1)}$,
\[
 \psi_*\zeta\langle e_a\rangle=\pi\cdot\mathfrak z_{o,\mathrm{id}}\langle e_a+y'e_b\rangle=Z^{o+1}_\gamma\bigl(S_{\iota(0)}+y'S_{\iota(1)}\bigr)=\mathfrak z_{o,\iota}\langle e_0+y'e_1\rangle=\varphi^{o,\iota}_*\zeta_{X^{o,\iota}}\langle e_0+y'e_1\rangle .
\]
By (G4), $gH_a(1)=H_a(1)$ and Proposition~\ref{mp:inp:modpts}(d) for $\mathrm{id}$,
\[
 \psi_*\zeta H_a(1)=\pi\cdot\mathfrak z_{o,\mathrm{id}}H_a(1)=\pi\cdot\bigl(\mathrm{co}(S_a)\boxplus\mathrm{lam}\cdot\theta_{\{f_a\}}\bigr).
\]
By (S2) and (D1), $\pi\cdot\mathrm{co}(E)=\mathrm{co}(\pi\cdot E)$ (proof of Lemma~\ref{mp:lem:support}(2)).

The bijection $\pi$ maps the classes of $\pi^{\{f_a\}}$ onto those of $\pi^{\{f_{\iota(0)}\}}$, as it carries the coordinate $\omega_{f_l}$ to the place $f_{\sigma(l)}$ and fixes the other coordinates; so $\pi x_{\{f_a\}}=x_{\{f_{\iota(0)}\}}$ and $\pi\cdot\theta_{\{f_a\}}=\theta_{\{f_{\iota(0)}\}}$ (Definition~\ref{mp:def:pspace}). With Proposition~\ref{mp:inp:modpts}(d) for $\iota$ and $\gamma_{0,y'e_1}H_0(1)=H_0(1)$,
\[
 \psi_*\zeta H_a(1)=\mathrm{co}(S_{\iota(0)})\boxplus\mathrm{lam}\cdot\theta_{\{f_{\iota(0)}\}}=\mathfrak z_{o,\iota}H_0(1)=\varphi^{o,\iota}_*\zeta_{X^{o,\iota}}H_0(1) .
\]
So $\psi_*\mathsf N_a$ and $\mathsf T_{y'}$ have the same points, hence the same cells (Lemma~\ref{gm:lem:cells}(3)), the same operators and the same torus family (Lemma~\ref{rp:lem:torus}(1)).

\emph{The consequence.} $(1,y)=(1,y-y')L$, so $R_\iota(y)=\xi^{(o)}(Y,e_0+(y-y')e_1,\delta_o)$ by the pull identity. The torus family moves it, up to $c/p^D$, to $\xi^{(o)}(Y,[s]e_0+(y-y')e_1,\delta_o)=\xi^{(o)}(Y,e_0+[s^{-1}](y-y')e_1,\delta_o)$ (\eqref{eq:Runit} for the unit $[s]$), which is $R_\iota(y'+[s^{-1}](y-y'))$ by the pull identity.
\end{proof}

\begin{proposition}[The standard pair]\label{fb:prop:std}
Let $o<n$ and $\iota$ an injection. Let $z\in\W$, $x_D=\operatorname{Fr}^{-D-o}(z)$ and $U_D$ the operators of \eqref{cm:eq:UD} formed in $X^{o,\iota}$ ($m=o$). There are $c,D_0$ such that $\varphi^{o,\iota}_*\bigl(U_D(x_D)\cdot\zeta_{X^{o,\iota}}\langle e_0\rangle\bigr)$ and $R_\iota(z)$ are $c/p^D$-close for $D\ge D_0$. Moreover
\[
 \varphi^{o,\iota}_*\,\mathrm{pt}^{o,\iota}(z\,e_1)=R_\iota(z),
\]
and, for $h\in\Z$ with $2h\equiv1\bmod p^{o+1}$ and the word $\mathfrak w_z$ with the letters $(hp^re_1,z_r^{p^{-r}})$, $(-hp^re_1,-z_r^{p^{-r}})$, $r=0,\dots,o$, in this order, $\operatorname{val}(\mathfrak w_z)\equiv ze_1\bmod p^{o+1}$ and $U_D(x_D)\cdot\zeta_{X^{o,\iota}}\langle e_0\rangle=\omega_D(\mathfrak w_z^{(D)})$ for all $D$.
\end{proposition}

\begin{proof}
Write $\varphi=\varphi^{o,\iota}$ and $y_D\approx y$ if there are $c,D_0$ with $y_D$, $y$ $c/p^D$-close for $D\ge D_0$; automorphisms preserving normalized length preserve this relation, and it is transitive (\S\ref{gm:sss:fcalc}). For $s\in K$ let $s^{(D)}=s^{p^{-D}}$. By Lemma~\ref{rp:lem:torus},
\[
 \begin{gathered}
 \varphi_*(\tau^{\mathsf N^{(y'e_1)}}_{D,s^{(D)}}\cdot u)=h^{\mathsf T_{y'}}_{D,s}\cdot\varphi_*u,\\
 (\tau_{D,t})^{-1}=\tau_{D,t^{-1}},\qquad (s^{-1})^{(D)}=(s^{(D)})^{-1},\\
 (-1)^{(D)}=-1.
 \end{gathered}
\]

\emph{Elementary operators.} Let $w\in\Z$, $w'\in\Z$ with $2w'\equiv w\bmod p^{o+1}$, $s\in K^\times$, $y\in\W$, and $u_D(w,t)$ as in \eqref{cm:eq:UD}. Then $\varphi_*(u_D(w,s^{(D)})\cdot v)=(h^{\mathsf T_0}_{D,s^{-1}}h^{\mathsf T_{w'}}_{D,-1}h^{\mathsf T_0}_{D,-1}h^{\mathsf T_0}_{D,s})\cdot\varphi_*v$ for points $v$, and by Lemma~\ref{fb:lem:onerow} for $y'=0$, $0$, $w'$, $0$ in turn, with $[-1]=-1$ ($p$ odd),
\[
 R_\iota(y)\mapsto R_\iota([s^{-1}]y)\mapsto R_\iota(-[s^{-1}]y)\mapsto R_\iota(2w'+[s^{-1}]y)\mapsto R_\iota(y+2w'[s])=R_\iota(y+[s]w),
\]
each arrow up to $\approx$, and the last equality by (T1). So $\varphi_*(u_D(w,s^{(D)})\cdot v_D)\approx R_\iota(y+[s]w)$ whenever $\varphi_*v_D\approx R_\iota(y)$; for $s=0$, $u_D(w,0)=1$.

\emph{The word.} Let $h\in\Z$ with $2h\equiv1\bmod p^{o+1}$. Let $w\in\Z$ and $t\in K^\times$. By Lemma~\ref{rp:lem:torus}(2) for the automorphism $\gamma_w$ and Lemma~\ref{rp:lem:end}(3), $\tau^w_{D,s}=\gamma_w\tau^0_{D,s}\gamma_w^{-1}$ on $\mathfrak L$ and on points, and $\gamma_w^{-1}=\gamma_{-w}$; by Lemma~\ref{rp:lem:torus}(1), $\tau^0_{D,-t}=\tau^0_{D,-1}\tau^0_{D,t}$ and $(\tau^0_{D,-1})^{-1}=\tau^0_{D,-1}$. So, by \eqref{cm:eq:UD} and in the notation of \S\ref{gm:sss:lines},
\[
 u_D(w,t)=\bigl((\tau^0_{D,t})^{-1}\gamma_{w'}\tau^0_{D,t}\bigr)\bigl((\tau^0_{D,-t})^{-1}\gamma_{-w'}\tau^0_{D,-t}\bigr)=\delta_{0,w'e_1,D}(t)\,\delta_{0,-w'e_1,D}(-t),
\]
and both sides are $1$ for $t=0$. For $w=p^r$, $2w'\equiv p^r\equiv2hp^r\pmod{p^{o+1}}$, so $w'e_1=hp^re_1$ in $V_o$, and
\[
 U_D(x)=\prod_{r=0}^o\delta_{0,hp^re_1,D}\bigl(x_r^{p^{o-r}}\bigr)\,\delta_{0,-hp^re_1,D}\bigl(-x_r^{p^{o-r}}\bigr).
\]
Let $\mathfrak w_z$ be the word with the letters $(hp^re_1,z_r^{p^{-r}})$, $(-hp^re_1,-z_r^{p^{-r}})$, $r=0,\dots,o$, in this order. As $(x_D)_r^{p^{o-r}}=(z_r^{p^{-r}})^{p^{-D}}$ and $t\mapsto t^{p^{-D}}$ is additive, $U_D(x_D)\cdot\zeta\langle e_0\rangle=\omega_D(\mathfrak w_z^{(D)})$ (\S\ref{gm:sss:lines}). By $[-t]=-[t]$ ($p$ odd), $2h\equiv1$ and $z=\sum_rp^r[z_r^{p^{-r}}]$ (\S\ref{gm:sss:witt}),
\[
 \operatorname{val}(\mathfrak w_z)\equiv\sum_{r=0}^o2h\,p^r\bigl[z_r^{p^{-r}}\bigr]e_1\equiv z\,e_1\pmod{p^{o+1}} .
\]

\emph{Products.} Let $s_r=z_r^{p^{-r}}$; then $(x_D)_r^{p^{o-r}}=s_r^{(D)}$ and $U_D(x_D)=\prod_{r=0}^ou_D(p^r,s_r^{(D)})$, the product with $r$ increasing from left to right. By Lemma~\ref{fb:lem:stdint}, $\varphi_*\zeta\langle e_0\rangle=R_\iota(0)$. Applying the factors $r=o,o-1,\dots,0$ in turn, the elementary step gives
\[
 \varphi_*\bigl(U_D(x_D)\cdot\zeta\langle e_0\rangle\bigr)\approx R_\iota\Bigl(\sum_{r=0}^op^r[s_r]\Bigr)=R_\iota(z),
\]
as $z\equiv\sum_{r\le o}p^r[z_r^{p^{-r}}]\bmod p^{o+1}$ (\S\ref{gm:sss:witt}). For the identity, $U_D(x_D)\cdot\zeta\langle e_0\rangle=\omega_D(\mathfrak w_z^{(D)})$ with $\operatorname{val}(\mathfrak w_z)\equiv ze_1$ (the word above); by (O1) it converges at rate $p^{-D}$ to $\mathrm{pt}^{o,\iota}(ze_1)$, so $\varphi_*\mathrm{pt}^{o,\iota}(ze_1)$ and $R_\iota(z)$ are $c'/p^D$-close for all large $D$, hence equal (Lemma~\ref{rp:lem:inner}(4)).
\end{proof}

\begin{theorem}[Frobenius property]\label{fb:thm:R7}
Assume (D-model). Let $j:\sigma\to\N$ with $j<n$, $E$ jointly uniform modulo $p^n$ indexed by $\sigma\times\{0,1\}$, $\iota_\beta$ injections with pairwise disjoint images, and $(\Omega_\beta,\phi_\beta,\zeta_\beta)$, $o_\beta$ as in Lemma~\ref{fb:lem:blocks}.

Then $(\Omega_\beta,\phi_\beta,\zeta_\beta)_{\beta\in\sigma}$ is a Frobenius block datum for $(\zeta^{(n-1)},\xi^{(n-1)})$ in the sense of (R1), it satisfies (B) of (R7), and the closeness of (R7) holds: for all $\beta\in\sigma$ and $z\in\W$ there is $c\in\R$ such that for all large $D$ and all $x\in\W$ with $\operatorname{Fr}^{D+j_\beta}(x)=z$, the points $\phi_{\beta*}(U_D(x)\cdot o_\beta)$ and $\xi^{(n-1)}(E,e_{\beta,0}+z\,e_{\beta,1},\delta_{j_\beta})$ are $c/p^D$-close, with $U_D(x)$ of \eqref{cm:eq:UD} formed in $X^{j_\beta,\iota_\beta}$.
\end{theorem}

\begin{proof}
The block datum properties and (B) are Lemma~\ref{fb:lem:blocks}. Fix $\beta$ and $z$; let $m=j_\beta$, $X=X^{m,\iota_\beta}$, $\varphi=\varphi^{m,\iota_\beta}$, $\mathrm{pt}=\mathrm{pt}^{m,\iota_\beta}$ and $h\in\Z$ with $2h\equiv1\bmod p^{m+1}$. Since $\operatorname{Fr}$ is bijective on $\W$, the only $x$ with $\operatorname{Fr}^{D+m}(x)=z$ is $x_D=\operatorname{Fr}^{-D-m}(z)$, with components $(x_D)_r=z_r^{p^{-D-m}}$.

\emph{Step 1: a word.} By Proposition~\ref{fb:prop:std} for $o=m$ and $\iota=\iota_\beta$, with $o_\beta=\zeta_{X}\langle e_0\rangle$, $U_D(x_D)\cdot o_\beta=\omega_D(\mathfrak w_z^{(D)})$ for the word $\mathfrak w_z$ defined there, and $\operatorname{val}(\mathfrak w_z)\equiv ze_1\bmod p^{m+1}$. By Theorem~\ref{ob:thm:orbit} and (O1) there are $c,D_0$ (depending on $\beta$, $z$) such that $U_D(x_D)\cdot o_\beta$ and $\mathrm{pt}(ze_1)$ are $c/p^D$-close for $D\ge D_0$.

As $\phi_\beta$ preserves inclusions of steps, $\phi_{\beta*}(U_D(x_D)\cdot o_\beta)$ and $\phi_{\beta*}\mathrm{pt}(ze_1)=g\cdot\varphi_*\mathrm{pt}(ze_1)$ are $c/p^D$-close.

\emph{Step 2: the limit.} Let $L\in\Z^{\{0,1\}\times(\sigma\times\{0,1\})}$ have the covectors $e_{\beta,0}$, $e_{\beta,1}$, so $(e_0+ze_1)L=e_{\beta,0}+ze_{\beta,1}$ and $LE^{[m+1]}=(E^{[m+1]}_{\beta,0},E^{[m+1]}_{\beta,1})=g\cdot(S^{(q_\beta)}_{\iota_\beta(0)},S^{(q_\beta)}_{\iota_\beta(1)})$. By Proposition~\ref{fb:prop:std}, the equivariance and pull identities for $\xi^{(m)}$, and Theorem~\ref{fb:thm:levels} for $o=m$,
\begin{align*}
 g\cdot\varphi_*\mathrm{pt}(ze_1)&=g\cdot\xi^{(m)}\bigl((S^{(q_\beta)}_{\iota_\beta(0)},S^{(q_\beta)}_{\iota_\beta(1)}),e_0+ze_1,\delta_m\bigr)=\xi^{(m)}\bigl(LE^{[m+1]},e_0+ze_1,\delta_m\bigr)\\
 &=\xi^{(m)}\bigl(E^{[m+1]},e_{\beta,0}+ze_{\beta,1},\delta_m\bigr)=\xi^{(n-1)}\bigl(E,e_{\beta,0}+ze_{\beta,1},\delta_m\bigr).
\end{align*}
With Step~1 this is the closeness of (R7), with $c$ chosen after $z$ and before $D$.
\end{proof}

\begin{corollary}\label{fb:cor:glift}
Assume (D-model) and the hypotheses of Theorem~\ref{fb:thm:R7} other than those on $j$, $E$ and $(\iota_\beta)$, and let $(P,\tau)\in\mathcal S$, $p=P$, with a core $(\mathfrak W'_P,\phi_P)$ of $\mathfrak W_P$ as in Remark~\ref{mp:rem:effect} and $X_P=X^{n-1,\mathrm{id}}$, $\varphi_P=\varphi^{n-1,\mathrm{id}}$.

Then the functor $(\zeta'_P,\xi'_P)=(\zeta^{(n-1)},\xi^{(n-1)})$ of the realizing model $(\Omega_P,X_P,\varphi_P)$ (Definition~\ref{rp:def:data}) has Frobenius block data in the sense of (R1) and satisfies (R7), and $(\zeta_P,\xi_P)=\phi_{P*}(\zeta'_P,\xi'_P)$ satisfies (R7) with block data $(\Omega_\beta,\phi_P\circ\phi_\beta,\zeta_\beta)$ satisfying (B) of (R7).
\end{corollary}

\begin{proof}
Let $j$, $E$ be as in (R1), indexed by $\sigma=\mathcal B_0$. If $\sigma=\varnothing$ there is nothing to prove. Otherwise let $r:\sigma\to\{0,\dots,|\sigma|-1\}$ be a bijection and $\iota_\beta(k)=k|\sigma|+r(\beta)$ $(\beta\in\sigma,\ k\in\N)$. Each $\iota_\beta$ is injective, and $\iota_\beta(k)=\iota_{\beta'}(k')$ implies $r(\beta)=r(\beta')$ (residues modulo $|\sigma|$), i.e.\ $\beta=\beta'$; so the images are pairwise disjoint.

Theorem~\ref{fb:thm:R7} for $j$, $E$, $(\iota_\beta)_\beta$ gives a Frobenius block datum $(\Omega_\beta,\phi_\beta,\zeta_\beta)_{\beta\in\sigma}$ for $(\zeta'_P,\xi'_P)$ in the sense of (R1), with (B) and the closeness of (R7); this is (R7) for $(\zeta'_P,\xi'_P)$.

By Lemma~\ref{rp:lem:core}(3) for the core $(\mathfrak W'_P,\phi_P)$, $(\Omega_\beta,\phi_P\circ\phi_\beta,\zeta_\beta)_\beta$ satisfies the identities and the orthogonality of a Frobenius block datum for $\zeta_P$ and the closeness of (R7) for $(\zeta_P,\xi_P)$, with the same $o_\beta$. (B) concerns only $\Omega_\beta$, $\zeta_\beta$ and $o_\beta$, which are unchanged. Hence $(\zeta_P,\xi_P)$ satisfies (R7) with these block data.
\end{proof}

\section{Independence for partition points}\label{id:ss:indep}
\sectionopening{We prove the three independence statements about filtered spaces with partition points (Definition~\ref{mp:def:pspace}) which are used in \S\ref{fb:sss:orth} and \S\ref{ex:sss:dom}: the estimate for sums of renamed copies of a centred point (Proposition~\ref{id:prop:avg}, which gives Lemma~\ref{fb:inp:avg}), the independence of a step of a partition point from the subobjects generated away from its factors (Proposition~\ref{id:prop:indep}, which gives Lemma~\ref{fb:inp:indep}), and the rule (PC3) of Definition~\ref{ex:def:pcalc} for dense spaces (Proposition~\ref{id:prop:pc3}, which gives Lemma~\ref{ex:inp:indep}). In \S\ref{id:sss:proj} we construct nearest-point projections onto closed cones of points, using the calculus of points of \S\ref{rp:sss:points} and Lemma~\ref{rp:lem:inner}. In \S\ref{id:sss:supp} we show that the projection of a centred point onto the points supported on a disjoint set of factors vanishes (Proposition~\ref{id:prop:sign}); the estimate for sums follows. In \S\ref{id:sss:steps} we compute the norms of partition points and prove the independence of their steps, from the joint laws (P3), the chains (P4) and the additivity (P2) of Definition~\ref{mp:def:pspace}. In \S\ref{id:sss:flat} we prove a rectangle lemma for points with vanishing cross pairings, from the flatness of triangles with equality in \eqref{rp:eq:CN}, and derive (PC3) with the orthogonality of centred points and points supported on disjoint sets of factors in dense spaces (Corollary~\ref{id:cor:orth}). We use the probability space $\Omega_0$, the group $\mathcal G$ and the factors $f\in\N^2$ of \S\ref{mp:sss:defs}; the factor $f=(a,l)$ has $|\Omega_f|=a+2$, so every size of factors occurs for infinitely many factors.}

\subsection{Projections onto closed cones}\label{id:sss:proj}
We prove the existence and the variational characterization of nearest-point projections onto closed cones of points (Lemma~\ref{id:lem:proj}). Let $\mathcal M$ be a filtered space over a field, with points $\mathcal P(\mathcal M)$, $\operatorname{dist}$, $\|\cdot\|$, $\langle\cdot,\cdot\rangle$, $\boxplus$ and the scalar multiplication of \S\ref{rp:sss:points}.

A \emph{closed cone} is a nonempty closed set $\mathcal K\subseteq\mathcal P(\mathcal M)$ with $\vartheta\cdot y\in\mathcal K$ and $y\boxplus y'\in\mathcal K$ for $y,y'\in\mathcal K$ and $\vartheta\ge0$; then $0=0\cdot y\in\mathcal K$. Recall $\operatorname{dist}(a,b)^2=\|a\|^2+\|b\|^2-2\langle a,b\rangle$ (Lemma~\ref{rp:lem:metric}(5)).

\begin{lemma}[Geodesics]\label{id:lem:geod}
For points $a,b,z$ and $0\le t\le1$ put $\gamma_t=(1-t)\cdot a\boxplus t\cdot b$. Then
\[
 \operatorname{dist}(z,\gamma_t)^2\le(1-t)\operatorname{dist}(z,a)^2+t\operatorname{dist}(z,b)^2-t(1-t)\operatorname{dist}(a,b)^2 .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \|\gamma_t\|^2=(1-t)^2\|a\|^2+t^2\|b\|^2+2t(1-t)\langle a,b\rangle,\qquad \langle z,\gamma_t\rangle\ge(1-t)\langle z,a\rangle+t\langle z,b\rangle .
\]
Hence $\operatorname{dist}(z,\gamma_t)^2=\|z\|^2+\|\gamma_t\|^2-2\langle z,\gamma_t\rangle$ is at most
\[
 \|z\|^2+(1-t)^2\|a\|^2+t^2\|b\|^2+2t(1-t)\langle a,b\rangle-2(1-t)\langle z,a\rangle-2t\langle z,b\rangle ,
\]
which equals the right side, as $(1-t)-t(1-t)=(1-t)^2$ and $t-t(1-t)=t^2$.
\end{proof}

\begin{lemma}[Projections]\label{id:lem:proj}
Let $\mathcal K$ be a closed cone, $v$ a point and $d=\inf_{y\in\mathcal K}\operatorname{dist}(v,y)$.
\begin{enumerate}
\item There is a unique $p=P_{\mathcal K}(v)\in\mathcal K$ with $\operatorname{dist}(v,p)=d$, and $y_k\to p$ for every sequence $(y_k)$ in $\mathcal K$ with $\operatorname{dist}(v,y_k)\to d$.
\item $\langle v,p\rangle=\|p\|^2$, and $\langle v,y\rangle\le\langle p,y\rangle$ for every $y\in\mathcal K$.
\item If $\mathcal K'\subseteq\mathcal K$ is a closed cone with $P_{\mathcal K}(v)\in\mathcal K'$, then $P_{\mathcal K'}(v)=P_{\mathcal K}(v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $y,y'\in\mathcal K$ the point $m=\frac12\cdot y\boxplus\frac12\cdot y'$ lies in $\mathcal K$, and Lemma~\ref{id:lem:geod} with $t=\frac12$ gives
\[
 d^2\le\operatorname{dist}(v,m)^2\le\tfrac12\operatorname{dist}(v,y)^2+\tfrac12\operatorname{dist}(v,y')^2-\tfrac14\operatorname{dist}(y,y')^2,
\]
so $\operatorname{dist}(y,y')^2\le2(\operatorname{dist}(v,y)^2-d^2)+2(\operatorname{dist}(v,y')^2-d^2)$. Hence every sequence $(y_k)$ in $\mathcal K$ with $\operatorname{dist}(v,y_k)\to d$ is a Cauchy sequence; by Lemma~\ref{rp:lem:densecomplete}(2) and as $\mathcal K$ is closed, it converges to some $p\in\mathcal K$ with $\operatorname{dist}(v,p)=d$. Two such sequences, taken alternately, form a third one; so all have the same limit. Constant sequences give uniqueness.

(2) Let $y\in\mathcal K$ and $0<t\le1$. Then $\gamma_t=(1-t)\cdot p\boxplus t\cdot y\in\mathcal K$, and Lemma~\ref{id:lem:geod} gives
\[
 d^2\le(1-t)d^2+t\operatorname{dist}(v,y)^2-t(1-t)\operatorname{dist}(p,y)^2.
\]
Dividing by $t$ and letting $t\to0$,
\[
 \operatorname{dist}(v,p)^2+\operatorname{dist}(p,y)^2\le\operatorname{dist}(v,y)^2,\qquad\text{i.e.}\qquad \langle v,y\rangle-\langle p,y\rangle\le\langle v,p\rangle-\|p\|^2 .
\]
For $y=0$ this gives $\|p\|^2\le\langle v,p\rangle$; for $y=2\cdot p$, with $\langle v,2\cdot p\rangle=2\langle v,p\rangle$ and $\langle p,2\cdot p\rangle=2\|p\|^2$, it gives $\langle v,p\rangle\le\|p\|^2$. So $\langle v,p\rangle=\|p\|^2$, and then $\langle v,y\rangle\le\langle p,y\rangle$.

(3) $\operatorname{dist}(v,P_{\mathcal K}v)=d\le\inf_{y\in\mathcal K'}\operatorname{dist}(v,y)\le\operatorname{dist}(v,P_{\mathcal K}v)$; apply the uniqueness in (1) to $\mathcal K'$.
\end{proof}

\subsection{Points supported on disjoint sets of factors}\label{id:sss:supp}
We prove that a centred point has nonpositive pairing with every point supported on a disjoint finite set of factors (Proposition~\ref{id:prop:sign}), and deduce the estimate for sums of copies (Proposition~\ref{id:prop:avg}). Let $\mathfrak W$ be a filtered space over $K$ on which $\mathcal G$ acts by automorphisms preserving normalized length; by Lemma~\ref{rp:lem:inner}(6), each $h\in\mathcal G$ acts on $\mathcal P(\mathfrak W)$ by an isometry with $h\cdot0=0$, $h\cdot(\vartheta\cdot y)=\vartheta\cdot(h\cdot y)$ and $h\cdot(y\boxplus y')=h\cdot y\boxplus h\cdot y'$, so $\langle h\cdot y,h\cdot y'\rangle=\langle y,y'\rangle$.

\emph{Supports and renamings.} Supported points and subobjects, centred points, renamings $\sigma$ and the elements $\pi_\sigma\in\mathcal G$ are as in \S\ref{fb:sss:orth}; the points supported on $\varnothing$ are the invariant points, as every $h\in\mathcal G$ acts through some finite set. For finite $I$ let $\mathcal C_I$ be the set of points supported on $I$.

\begin{lemma}\label{id:lem:ren}
Let $\sigma$ be a renaming and $I,B\subset\N^2$ finite.
\begin{enumerate}
\item If $h\in\mathcal G$ acts through $B$, then $\pi_\sigma^{-1}h\pi_\sigma$ acts through $\sigma^{-1}(B)$. Hence $\pi_\sigma\cdot\mathcal C_I=\mathcal C_{\sigma(I)}$, and $\pi_\sigma x$ depends on $\sigma(I)$ if $x\in\mathcal P$ depends on $I$.
\item There is a renaming $\tau$ with $\tau^2=1$, $\tau(I)\cap(I\cup B)=\varnothing$, fixing the factors outside $I\cup\tau(I)$.
\item $\mathcal C_I$ is a closed cone, $\mathcal C_I\subseteq\mathcal C_{I'}$ for $I\subseteq I'$, and $g\cdot x$ is centred if $x$ is centred and $g\in\mathcal G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\omega'=\pi_\sigma\omega$, so $\omega'_{\sigma(f)}=\omega_f$. Then $(\pi_\sigma^{-1}h\pi_\sigma\omega)_f=(h\omega')_{\sigma(f)}$, which is $\omega'_{\sigma(f)}=\omega_f$ for $f\notin\sigma^{-1}(B)$ and depends only on $\omega'|_B$, i.e.\ on $\omega|_{\sigma^{-1}(B)}$, for $f\in\sigma^{-1}(B)$.

If $y\in\mathcal C_I$ and $h$ acts through a set $B$ disjoint from $\sigma(I)$, then $\pi_\sigma^{-1}h\pi_\sigma$ acts through $\sigma^{-1}(B)$, which is disjoint from $I$, so $h\pi_\sigma\cdot y=\pi_\sigma\cdot y$; thus $\pi_\sigma\cdot\mathcal C_I\subseteq\mathcal C_{\sigma(I)}$, and $\pi_\sigma^{-1}=\pi_{\sigma^{-1}}$ gives equality.

The image partitions satisfy $\pi_\sigma\pi_I=\pi_{\sigma(I)}$ and $\pi_\sigma\pi^I=\pi^{\sigma(I)}$, so the last assertion is Lemma~\ref{md:lem:points}(4).

(2) For each $f=(a,l)\in I$ choose $f'=(a,l')\notin I\cup B$, pairwise distinct (each $\{a\}\times\N$ is infinite), and let $\tau$ exchange $f$ and $f'$.

(3) The maps $y\mapsto h\cdot y$ are continuous and commute with $\boxplus$ and $\vartheta\cdot$, and fix $0$. The inclusion is clear. If $y$ is invariant, $\langle g\cdot x,y\rangle=\langle g\cdot x,g\cdot y\rangle=\langle x,y\rangle\le0$.
\end{proof}

\begin{proposition}[Centred against supported points]\label{id:prop:sign}
Let $v$ be a centred point supported on a finite set $T$ and $S$ a finite set with $S\cap T=\varnothing$. Then $P_{\mathcal C_S}(v)=0$, and $\langle v,y\rangle\le0$ for every point $y$ supported on $S$.
\end{proposition}

\begin{proof}
Let $\mathcal D_0=\bigcup_J\mathcal C_J$ over the finite sets $J$ with $J\cap T=\varnothing$. Since $\mathcal C_J\cup\mathcal C_{J'}\subseteq\mathcal C_{J\cup J'}$, $\mathcal D_0$ is closed under $\boxplus$ and $\vartheta\cdot$, and by ($\Phi$1), ($\Phi$2) its closure $\mathcal K$ is a closed cone.

Let $r=P_{\mathcal K}(v)$, $d=\operatorname{dist}(v,\mathcal K)$, and choose $y_k\in\mathcal D_0$ with $\operatorname{dist}(v,y_k)\to d$, say $y_k\in\mathcal C_{J_k}$, $J_k\cap T=\varnothing$.

\emph{$r$ is invariant.} Let $h\in\mathcal G$ act through a finite set $A$. By Lemma~\ref{id:lem:ren}(2) there are renamings $\tau_k$ with $\tau_k^2=1$, $\tau_k(J_k)\cap(J_k\cup T\cup A)=\varnothing$, fixing the factors outside $J_k\cup\tau_k(J_k)$. Put $\pi_k=\pi_{\tau_k}$. It acts through $J_k\cup\tau_k(J_k)$, which is disjoint from $T$, so $\pi_k\cdot v=v$.

By Lemma~\ref{id:lem:ren}(1), $\pi_k\cdot y_k\in\mathcal C_{\tau_k(J_k)}\subseteq\mathcal D_0$, and $h\cdot(\pi_k\cdot y_k)=\pi_k\cdot y_k$ as $A\cap\tau_k(J_k)=\varnothing$. Moreover
\[
 \operatorname{dist}(v,\pi_k\cdot y_k)=\operatorname{dist}(\pi_k\cdot v,\pi_k\cdot y_k)=\operatorname{dist}(v,y_k)\to d .
\]
By Lemma~\ref{id:lem:proj}(1), $\pi_k\cdot y_k\to r$; as $h$ acts continuously, $h\cdot r=\lim_kh\cdot(\pi_k\cdot y_k)=r$.

\emph{Conclusion.} So $r\in\mathcal C_\varnothing\subseteq\mathcal C_S\subseteq\mathcal K$, and Lemma~\ref{id:lem:proj}(3) gives $P_{\mathcal C_S}(v)=r$. By Lemma~\ref{id:lem:proj}(2), $\|r\|^2=\langle v,r\rangle\le0$, as $v$ is centred and $r$ is invariant; so $r=0$, and $\langle v,y\rangle\le\langle0,y\rangle=0$ for $y\in\mathcal C_S$.
\end{proof}

\begin{proposition}[Sums of copies]\label{id:prop:avg}
\begin{enumerate}
\item Let $x_0,\dots,x_{N-1}$ be centred points, $x_i$ supported on $J_i$, with pairwise disjoint finite sets $J_i$. Put $A_0=0$ and $A_{i+1}=A_i\boxplus x_i$. Then $\|A_N\|^2\le\sum_{i<N}\|x_i\|^2$.
\item Let $x$ be a centred point supported on a finite set $I$, and for $i\in\N$ let $\sigma_i$ be a renaming with $\sigma_i^2=1$, $\sigma_i(I)=J_i$, fixing the factors outside $I\cup J_i$, where $J_i\cap I=\varnothing$ and $J_i\cap J_{i'}=\varnothing$ for $i\ne i'$. Put $A_0=0$ and $A_{i+1}=A_i\boxplus\pi_{\sigma_i}\cdot x$. Then $\|A_N\|\le\sqrt N\,\|x\|$ for every $N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\mathcal C_J$ is closed under $\boxplus$ and contains $0$, $A_i$ is supported on $J_0\cup\dots\cup J_{i-1}$, which is disjoint from $J_i$. By Proposition~\ref{id:prop:sign}, $\langle A_i,x_i\rangle\le0$, and by Lemma~\ref{rp:lem:inner}(3),
\[
 \|A_{i+1}\|^2=\|A_i\|^2+\|x_i\|^2+2\langle A_i,x_i\rangle\le\|A_i\|^2+\|x_i\|^2 .
\]
Induction on $i$.

(2) By Lemma~\ref{id:lem:ren}(1),(3), $x_i=\pi_{\sigma_i}\cdot x$ is centred and supported on $\sigma_i(I)=J_i$, and $\|x_i\|=\|x\|$. Apply (1).
\end{proof}

\subsection{Independence of partition steps}\label{id:sss:steps}
We prove that a step of a partition point is independent of the subobjects generated by the steps of partition points depending on disjoint sets of factors (Proposition~\ref{id:prop:indep}). The steps are: the norm formula and the orthogonality of partition points depending on disjoint sets (Lemmas~\ref{id:lem:qadd}, \ref{id:lem:disj}); centredness of partition points (Lemma~\ref{id:lem:Fcent}); a vanishing criterion for the functional $\Upsilon_z$ (Lemma~\ref{id:lem:zero}); additivity of the pairings with the indicator of a step (Lemma~\ref{id:lem:add}); and centredness of the centred indicator of a step (Lemma~\ref{id:lem:zU}). We apply the orthogonality relation in \S\ref{id:sss:flat}.

In dense spaces this gives the orthogonality of centred points and points supported on disjoint sets of factors (Corollary~\ref{id:cor:orth}, the statement of Theorem~\ref{fb:thm:orth}). Let $(\mathfrak W,F)$ be a filtered space with partition points (Definition~\ref{mp:def:pspace}). We use the families $\mathcal U_I$, $\mathrm{St}_I(\iota)$, $\mathcal D_I(\iota)$, the subobjects $X^\iota$, the numbers $\bar z$ and the functional $\Upsilon_z$ on $\mathcal D(\iota)$ of \S\ref{fb:sss:orth}, with Lemmas~\ref{fb:lem:dep} and~\ref{fb:lem:ups}; these definitions and the proofs of these two lemmas do not use the density, Lemmas~\ref{fb:inp:indep}, \ref{fb:inp:avg} or this section.

For dense spaces we also use Lemma~\ref{fb:lem:approx}, whose proof uses only the density, (P1), Lemma~\ref{rp:lem:end}(1),(2) and the renamings of \S\ref{fb:sss:orth}. For $A\in\mathfrak L$ let $\mathbb 1_A$ be the point with steps $W$, $A$, $0$ on $(-\infty,0]$, $(0,1]$, $(1,\infty)$. For a point $v$ and $c\in\R$ let $v+c$ be the point with steps $(v+c)_{\ge a}=v_{\ge a-c}$; by uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{v+c,w}$ is the image of $\nu_{v,w}$ under $(u,u')\mapsto(u+c,u')$, so
\begin{equation}\label{id:eq:shift}
 \langle v+c,w\rangle=\langle v,w\rangle+c\,\bar w\qquad(v,w\ \text{points},\ c\in\R).
\end{equation}
For $A\in\mathfrak L$ put $z_A=\mathbb 1_A+(-\lambda(A))$. If $y$ is a point and the steps of a point $y'$ are steps $y_{\ge\phi(a)}$ of $y$ for a nondecreasing $\phi$, then the same uniqueness identifies $\nu_{y',w}$; in particular, for points $V,w$ and $a\in\R$, $\nu_{\mathbb 1_{V_{\ge a}},w}$ is the image of $\nu_{V,w}$ under $(u,u')\mapsto([u\ge a],u')$, and
\begin{equation}\label{id:eq:ind}
 \langle\mathbb 1_{V_{\ge a}},w\rangle=\int[u\ge a]\,u'\,d\nu_{V,w}(u,u'),\quad \langle\mathbb 1_A,\mathbb 1_B\rangle=\lambda(A\cap B),\quad \langle z_A,z_B\rangle=\lambda(A\cap B)-\lambda(A)\lambda(B),
\end{equation}
the last two by \eqref{rp:eq:coupling} and \eqref{id:eq:shift}, as $\bar{\mathbb 1}_B=\lambda(B)$ and $\bar z_B=0$.

\begin{lemma}[Norms of partition points]\label{id:lem:qadd}
Let $x\in\mathcal P$ depend on $I$.
\begin{enumerate}
\item $x$ is comparable with itself on $I$, $\operatorname{law}F(x)$ is the centred Gaussian measure of variance $\langle x,x\rangle_I$, and $\|F(x)\|^2=\langle x,x\rangle_I$, $\overline{F(x)}=0$.
\item If $x'\in\mathcal P$ depends on $I'$ and $I\cap I'=\varnothing$, then $\langle x+x',x+x'\rangle_{I\cup I'}=\langle x,x\rangle_I+\langle x',x'\rangle_{I'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $x$ is increasing, the partitions $x(t)\vee\pi_I$ form a chain, so $x$ is comparable with itself on $I$. (P4) with $x'=x$, $p_0=q_0=\langle x,x\rangle_I^{1/2}$, $r_0=0$ and $a=b$ gives $\lambda(F(x)_{\ge a})=\Pr(a\le p_0Z_1)$ for all $a$; Lemma~\ref{rp:lem:metric}(5) gives the norm.

(2) The partitions $Y\ge\pi_I$ are the partitions $[q]$ of $\Omega_0$ by $q(\omega|_I)$, $q$ a function on $\Omega_I$ (proof of Lemma~\ref{md:lem:points}). Write $x(t)\vee\pi_I=[q_t]$, $x'(t)\vee\pi_{I'}=[q'_t]$, and $[q_t,q'_t]$ for the partition by $(q_t(\omega|_I),q'_t(\omega|_{I'}))$.

\emph{Claim: $(x+x')(t)\vee\pi_{I\cup I'}=[q_t,q'_t]$ for all $t$.} For $t>0$,
\[
 (x+x')(t)=[q_t]\wedge[q'_t]=[q_t,q'_t]\ge\pi_{I\cup I'}.
\]
Let $t\le0$. Since $\pi^I\le\pi_{I'}\le[q'_t]$ ($I\cap I'=\varnothing$), $x(t)=[q_t]\wedge\pi^I\le[q_t,q'_t]$; likewise $x'(t)\le[q_t,q'_t]$, and $\pi_{I\cup I'}\le[q_t,q'_t]$. Conversely, let $q_t(\omega|_I)=q_t(\omega'|_I)$ and $q'_t(\omega|_{I'})=q'_t(\omega'|_{I'})$.

Let $\omega^1$ agree with $\omega'$ on $I$ and with $\omega$ elsewhere, and $\omega^2$ agree with $\omega'$ on $I\cup I'$ and with $\omega$ elsewhere. Then $\omega,\omega^1$ lie in one class of $x(t)=[q_t]\wedge\pi^I$, $\omega^1,\omega^2$ in one class of $x'(t)=[q'_t]\wedge\pi^{I'}$, and $\omega^2,\omega'$ in one class of $\pi_{I\cup I'}$. This proves the claim.

\emph{Entropies.} Put $h(t)=H_I(x(t)\vee\pi_I)$, $h'(t)=H_{I'}(x'(t)\vee\pi_{I'})$, $h''(t)=H_{I\cup I'}((x+x')(t)\vee\pi_{I\cup I'})$, $L=\log|\Omega_I|$, $L'=\log|\Omega_{I'}|$. On $\Omega_{I\cup I'}=\Omega_I\times\Omega_{I'}$ the uniform measure is $\mu_I\otimes\mu_{I'}$ and the class of $(b,b')$ in $[q_t,q'_t]$ is the product of the classes of $b$ in $[q_t]$ and of $b'$ in $[q'_t]$; by the claim, $h''=h+h'$, and $\log|\Omega_{I\cup I'}|=L+L'$.

If $Y\le Y'$, then $H_I(Y)\ge H_I(Y')$ (the class of $b$ in $Y$ lies in its class in $Y'$); so $h,h'$ are nonincreasing. Choose $t_0\le0\le t_1$ with $x(t_0)=x'(t_0)=\bot$ and $x(t_1)=x'(t_1)=\top$; then $h=L$ on $(-\infty,t_0]$ (as $H_I(\pi_I)=L$) and $h=0$ on $[t_1,\infty)$, likewise for $h'$, and $(x+x')(t_0)=\bot$, $(x+x')(t_1)=\top$.

\emph{The integral.} Let $0<\eta\le L$ and $q(\eta)=q_{x,I}(\eta)=\sup\{t:\eta\le h(t)\}\in[t_0,t_1]$. As $h$ is nonincreasing, $[\eta\le h(t)]=[t\le q(\eta)]$ for $t\ne q(\eta)$, so
\[
 q(\eta)=\int_\R s_t(\eta)\,dt,\qquad s_t(\eta)=[\eta\le h(t)]-[t\le0],
\]
and $s_t(\eta)=0$ for $t\notin[t_0,t_1]$. By Fubini's theorem (bounded integrands on bounded sets),
\[
 \langle x,x\rangle_I=\int_0^Lq(\eta)^2\,d\eta=\int_{t_0}^{t_1}\!\!\int_{t_0}^{t_1}\Psi_{h,L}(t,s)\,ds\,dt,
\]
\[
 \Psi_{h,L}(t,s)=\int_0^Ls_t(\eta)s_s(\eta)\,d\eta=\min(h(t),h(s))-[s\le0]h(t)-[t\le0]h(s)+[t\le0][s\le0]L .
\]
The same holds for $(x',h',L')$ and for $(x+x',h+h',L+L')$, with the same $t_0,t_1$. Since $h,h'$ are nonincreasing, $\min(h(t)+h'(t),h(s)+h'(s))=\min(h(t),h(s))+\min(h'(t),h'(s))$ (all three minima are attained at $\max(t,s)$), so $\Psi_{h+h',L+L'}=\Psi_{h,L}+\Psi_{h',L'}$. Integrate.
\end{proof}

\begin{lemma}[Disjoint partition points]\label{id:lem:disj}
Let $x\in\mathcal P$ depend on $I$ and $x'\in\mathcal P$ on $I'$, with $I\cap I'=\varnothing$. Then $\langle F(x),F(x')\rangle=0$ and $\lambda(F(x)_{\ge a}\cap F(x')_{\ge b})=\lambda(F(x)_{\ge a})\,\lambda(F(x')_{\ge b})$ for all $a,b\in\R$.
\end{lemma}

\begin{proof}
$x+x'$ depends on $I\cup I'$ (Lemma~\ref{md:lem:points}(3)). By (P2), Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{id:lem:qadd},
\[
 \langle x,x\rangle_I+\langle x',x'\rangle_{I'}=\|F(x)\boxplus F(x')\|^2=\langle x,x\rangle_I+\langle x',x'\rangle_{I'}+2\langle F(x),F(x')\rangle ,
\]
so $\langle F(x),F(x')\rangle=0$. Let $p_0,q_0,r_0$ be as in (P3). By uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{F(x),F(x')}$ is the law of $(p_0Z_1,q_0Z_1+r_0Z_2)$, so $p_0q_0=\langle F(x),F(x')\rangle=0$ (Lemma~\ref{rp:lem:metric}(5)).

If $q_0=0$, then $\Phi(p_0,q_0,r_0;a,b)=\Pr(a\le p_0Z_1)\Pr(b\le r_0Z_2)$; if $p_0=0$, then $\Phi(p_0,q_0,r_0;a,b)=[a\le0]\Pr(b\le q_0Z_1+r_0Z_2)$. In both cases the factors are the marginals $\lambda(F(x)_{\ge a})$, $\lambda(F(x')_{\ge b})$ of $\nu_{F(x),F(x')}$.
\end{proof}

\begin{lemma}[Partition points are centred]\label{id:lem:Fcent}
Let $x\in\mathcal P$ depend on $I$. Then $F(x)$ is centred and supported on $I$.
\end{lemma}

\begin{proof}
$F(x)$ is supported on $I$ by Lemma~\ref{fb:lem:dep}(1). Put $\tau_0=1$, $I_0=I$, and by Lemma~\ref{id:lem:ren}(2) choose renamings $\tau_k$ $(k\ge1)$ with $\tau_k(I)=I_k$ disjoint from $I_0\cup\dots\cup I_{k-1}$. By Lemma~\ref{id:lem:ren}(1), $x_k=\pi_{\tau_k}x$ depends on $I_k$; let $y_N=x_0+\dots+x_{N-1}$, which depends on $I_0\cup\dots\cup I_{N-1}$ (Lemma~\ref{md:lem:points}(3)). By (P2), $F(y_{N+1})=F(y_N)\boxplus F(x_N)$; by Lemma~\ref{id:lem:qadd}, (P1) and ($\Phi$5),
\[
 \|F(y_N)\|^2=\langle y_N,y_N\rangle_{I_0\cup\dots\cup I_{N-1}}=\sum_{k<N}\langle x_k,x_k\rangle_{I_k}=\sum_{k<N}\|\pi_{\tau_k}\cdot F(x)\|^2=N\|F(x)\|^2 .
\]
Let $y$ be invariant. Then $\langle F(x_k),y\rangle=\langle\pi_{\tau_k}\cdot F(x),\pi_{\tau_k}\cdot y\rangle=\langle F(x),y\rangle$, and by Lemma~\ref{rp:lem:inner}(3), induction and the Cauchy--Schwarz inequality for $\langle u,w\rangle=\int uu'\,d\nu_{u,w}$,
\[
 N\langle F(x),y\rangle\le\langle F(y_N),y\rangle\le\|F(y_N)\|\,\|y\|=\sqrt N\,\|F(x)\|\,\|y\| .
\]
Letting $N\to\infty$, $\langle F(x),y\rangle\le0$.
\end{proof}

\begin{lemma}[Vanishing criterion]\label{id:lem:zero}
Let $I$ be finite and $z$ a centred point supported on $I$ with $\Upsilon_z(U)=0$ for every $U\in\mathcal U_I$. Then $\bar z=0$, and $\Upsilon_z(S)=0$ for every finite $\iota$ and $S\in\mathcal D_I(\iota)$.
\end{lemma}

\begin{proof}
\emph{Mean.} For $s\in\R$ the point $c_s$ with steps $W$ on $(-\infty,s]$ and $0$ on $(s,\infty)$ is invariant, and $\nu_{z,c_s}=\operatorname{law}(z)\otimes\delta_s$; so $s\bar z=\langle z,c_s\rangle\le0$ for $s=\pm1$, and $\bar z=0$.

\emph{Upper bound.} Let $S\in\mathrm{St}_I(\iota)$. By Lemma~\ref{fb:lem:dep}(2), $S$ is supported on a finite $I'$ with $I\cap I'=\varnothing$. By Lemma~\ref{id:lem:ren}(2) there are renamings $\sigma_i$ $(i\in\N)$ as in Proposition~\ref{id:prop:avg}(2) with the $J_i$ also disjoint from $I'$.

Then $\pi_{\sigma_i}$ acts through $I\cup J_i$, so $\pi_{\sigma_i}S=S$ and $\Upsilon_{\pi_{\sigma_i}\cdot z}(S)=\Upsilon_z(S)$ (Lemma~\ref{fb:lem:ups}(1)). By Lemma~\ref{fb:lem:ups}(6), (1) and Proposition~\ref{id:prop:avg}(2),
\[
 N\,\Upsilon_z(S)=\sum_{i<N}\Upsilon_{\pi_{\sigma_i}\cdot z}(S)\le\Upsilon_{A_N}(S)\le|\iota|\,\|A_N\|\le|\iota|\sqrt N\,\|z\| ,
\]
and $\Upsilon_z(S)\le0$.

\emph{Induction.} Let $\mathcal Z(\iota)$ be the set of $S\in\mathrm{St}_I(\iota)$ with $\Upsilon_z(S)=0$. It contains $\mathcal U_I$, $0$ and $W^\iota$ (Lemma~\ref{fb:lem:ups}(1), $\bar z=0$). Let $A,B\in\mathcal Z(\iota)$, $B'\in\mathcal Z(\kappa)$ and $t\in K^{\kappa\times\iota}$; $\Upsilon_z\le0$ on the subobjects below, which lie in $\mathrm{St}_I$.

By Lemma~\ref{fb:lem:ups}(2), $0\le\Upsilon_z(A+B)+\Upsilon_z(A\cap B)\le0$, so $A+B,A\cap B\in\mathcal Z(\iota)$. By Lemma~\ref{fb:lem:ups}(3), $0\le\Upsilon_z(A\cap t^{-1}0)+\Upsilon_z(tA)$, so $tA\in\mathcal Z(\kappa)$; in particular $tW^\iota\in\mathcal Z(\kappa)$, hence $B'\cap tW^\iota\in\mathcal Z(\kappa)$, and Lemma~\ref{fb:lem:ups}(4) gives $0\le\Upsilon_z(t^{-1}B')\le0$. By minimality, $\mathcal Z=\mathrm{St}_I$.

\emph{Closure.} For $S\in\mathcal D_I(\iota)$ and $S_k\in\mathrm{St}_I(\iota)$ with $\mathrm d(S,S_k)\to0$, Lemma~\ref{fb:lem:ups}(5) and dominated convergence give $\Upsilon_z(S)=\lim_k\Upsilon_z(S_k)=0$.
\end{proof}

\begin{lemma}[Indicators of steps]\label{id:lem:add}
Let $x\in\mathcal P$ depend on $I$ and $V=F(x)$.
\begin{enumerate}
\item $\Upsilon_V(S)=0$ for every finite $\iota$ and $S\in\mathcal D_I(\iota)$, and $\langle V,w\rangle=0$ for every point $w$ whose steps lie in $\mathcal D_I(\{1\})$.
\item Let $y,w$ be step-finite points whose steps lie in $\mathrm{St}_I(\{1\})$. Then $y\boxplus w$ is step-finite with steps in $\mathrm{St}_I(\{1\})$, $\overline{y\boxplus w}=\bar y+\bar w$, and $\langle\mathbb 1_{V_{\ge a}},y\boxplus w\rangle=\langle\mathbb 1_{V_{\ge a}},y\rangle+\langle\mathbb 1_{V_{\ge a}},w\rangle$ for every $a\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $V$ is centred and supported on $I$ (Lemma~\ref{id:lem:Fcent}), and $\bar V=0$ (Lemma~\ref{id:lem:qadd}(1)). For $U=F(x'')_{\ge c}\in\mathcal U_I$, $x''$ depending on a set disjoint from $I$, Lemma~\ref{id:lem:disj} gives
\[
 \Upsilon_V(U)=\int_\R\bigl(\lambda(V_{\ge a}\cap U)-[a\le0]\lambda(U)\bigr)\,da=\lambda(U)\int_\R\bigl(\lambda(V_{\ge a})-[a\le0]\bigr)\,da=\lambda(U)\,\bar V=0 .
\]
Lemma~\ref{id:lem:zero} gives the first assertion, and Lemma~\ref{rp:lem:superadd}(2) the second: $\langle V,w\rangle=\int_\R(\Upsilon_V(w_{\ge a})-[a\le0]\Upsilon_V(W))\,da=0$.

(2) By Proposition~\ref{rp:prop:points}(1) and Lemma~\ref{rp:lem:sum}, $y\boxplus w=y+w$ is step-finite, its steps are finite joins of meets of steps of $y$ and $w$, and $\operatorname{law}(y+w)$ is the image of $\nu_{y,w}$ under $(u,u')\mapsto u+u'$, so $\overline{y\boxplus w}=\bar y+\bar w$. For a point $u$ put $f_u(a)=\langle\mathbb 1_{V_{\ge a}},u\rangle-[a\le0]\bar u=\int([v\ge a]-[a\le0])\,u'\,d\nu_{V,u}(v,u')$ by \eqref{id:eq:ind}.

As $\int_\R|[v\ge a]-[a\le0]|\,da=|v|$ and $\int|vu'|\,d\nu_{V,u}<\infty$, Fubini's theorem gives $f_u\in L^1(\R)$ and $\int_\R f_u=\int vu'\,d\nu_{V,u}=\langle V,u\rangle$. By Lemma~\ref{rp:lem:inner}(3) and $\overline{y\boxplus w}=\bar y+\bar w$,
\[
 e(a)=f_{y\boxplus w}(a)-f_y(a)-f_w(a)=\langle\mathbb 1_{V_{\ge a}},y\boxplus w\rangle-\langle\mathbb 1_{V_{\ge a}},y\rangle-\langle\mathbb 1_{V_{\ge a}},w\rangle\ge0 ,
\]
and $\int_\R e=\langle V,y\boxplus w\rangle-\langle V,y\rangle-\langle V,w\rangle=0$ by (1), as the steps of $y$, $w$, $y\boxplus w$ lie in $\mathrm{St}_I(\{1\})\subseteq\mathcal D_I(\{1\})$. So $e=0$ almost everywhere. By \eqref{id:eq:ind} and dominated convergence, $a\mapsto\langle\mathbb 1_{V_{\ge a}},u\rangle$ is left continuous for every point $u$; so $e$ is left continuous and $e=0$ everywhere.
\end{proof}

\begin{lemma}[Centred indicators]\label{id:lem:zU}
Let $x\in\mathcal P$ depend on $I$, $b\in\R$ and $U=F(x)_{\ge b}$. Then $z_U$ is centred and supported on $I$, and
\[
 \Upsilon_{z_U}(S)=\lambda(S\cap U^\iota)-\lambda(U)\lambda(S)\qquad(\iota\ \text{finite},\ S\in\mathcal D(\iota)).
\]
\end{lemma}

\begin{proof}
\emph{The formula.} The steps of $z_U$ are $W$ on $(-\infty,-\lambda(U)]$, $U$ on $(-\lambda(U),1-\lambda(U)]$ and $0$ on $(1-\lambda(U),\infty)$. The integrand of $\Upsilon_{z_U}(S)$ is $0$ for $a\le-\lambda(U)$, $\lambda(S\cap U^\iota)-\lambda(S)$ for $-\lambda(U)<a\le0$, $\lambda(S\cap U^\iota)$ for $0<a\le1-\lambda(U)$ and $0$ for $a>1-\lambda(U)$; so
\[
 \Upsilon_{z_U}(S)=\lambda(U)(\lambda(S\cap U^\iota)-\lambda(S))+(1-\lambda(U))\lambda(S\cap U^\iota).
\]

\emph{Support.} If $h$ acts through a set disjoint from $I$, then $hx=x$ (Lemma~\ref{fb:lem:dep}(1)), so $hU=U$ by (P1) and ($\Phi$5), and $h\cdot z_U=z_U$.

\emph{Copies.} Choose $\tau_k$, $I_k$ as in the proof of Lemma~\ref{id:lem:Fcent}, and put $x_k=\pi_{\tau_k}x$, $U_k=F(x_k)_{\ge b}=\pi_{\tau_k}U$, $z_k=\pi_{\tau_k}\cdot z_U=z_{U_k}$, $A_0=0$ and $A_{n+1}=A_n\boxplus z_n$.

\emph{Claim: for $n\le N$, $A_n$ is step-finite with steps in $\mathrm{St}_{I_N}(\{1\})$, and $\langle z_N,A_n\rangle=0$.} For $n=0$ this is clear. Let $n<N$. As $x_n$ depends on $I_n$ and $I_n\cap I_N=\varnothing$, $U_n\in\mathcal U_{I_N}$, so the steps $W,U_n,0$ of $z_n$ lie in $\mathrm{St}_{I_N}(\{1\})$.

By Lemma~\ref{id:lem:add}(2) for $V=F(x_N)$, $a=b$, $y=A_n$, $w=z_n$, the point $A_{n+1}$ is step-finite with steps in $\mathrm{St}_{I_N}(\{1\})$ and, with $z_N=\mathbb 1_{U_N}+(-\lambda(U_N))$, \eqref{id:eq:shift}, $\bar A_{n+1}=\bar A_n+\bar z_n$, \eqref{id:eq:ind} and Lemma~\ref{id:lem:disj},
\[
 \langle z_N,A_{n+1}\rangle=\langle z_N,A_n\rangle+\langle z_N,z_n\rangle=0+\lambda(U_N\cap U_n)-\lambda(U_N)\lambda(U_n)=0 .
\]

\emph{Centredness.} By the claim with $N=n$ and Lemma~\ref{rp:lem:inner}(3), $\|A_{n+1}\|^2=\|A_n\|^2+\|z_n\|^2$, and $\|z_n\|=\|z_U\|$; so $\|A_N\|^2=N\|z_U\|^2$. Let $y$ be invariant. Then $\langle z_k,y\rangle=\langle\pi_{\tau_k}\cdot z_U,\pi_{\tau_k}\cdot y\rangle=\langle z_U,y\rangle$, and as in the proof of Lemma~\ref{id:lem:Fcent} (Lemma~\ref{rp:lem:inner}(3) and induction on $N$, then the Cauchy--Schwarz inequality),
\[
 N\langle z_U,y\rangle=\sum_{k<N}\langle z_k,y\rangle\le\langle A_N,y\rangle\le\|A_N\|\,\|y\|=\sqrt N\,\|z_U\|\,\|y\| ;
\]
letting $N\to\infty$, $\langle z_U,y\rangle\le0$.
\end{proof}

\begin{proposition}[Independence of partition steps]\label{id:prop:indep}
Let $(\mathfrak W,F)$ be a filtered space with partition points, $x\in\mathcal P$ depending on a finite set $I$, $b\in\R$ and $U=F(x)_{\ge b}$. Then $\lambda(S\cap U^\iota)=\lambda(S)\,\lambda(U)$ for every finite $\iota$ and $S\in\mathcal D_I(\iota)$. In particular, Lemma~\ref{fb:inp:indep} holds.
\end{proposition}

\begin{proof}
By Lemma~\ref{id:lem:zU}, $z_U$ is centred and supported on $I$. For $U''=F(x'')_{\ge c}\in\mathcal U_I$, $x''$ depending on a set disjoint from $I$, Lemmas~\ref{id:lem:zU} and~\ref{id:lem:disj} give $\Upsilon_{z_U}(U'')=\lambda(U''\cap U)-\lambda(U)\lambda(U'')=0$.

By Lemma~\ref{id:lem:zero}, $\Upsilon_{z_U}(S)=0$ for $S\in\mathcal D_I(\iota)$, and Lemma~\ref{id:lem:zU} gives the assertion. Lemma~\ref{fb:inp:indep} is the case $\iota=\{1\}$, $U^{\{1\}}=U$, for $(\mathfrak W',F)$.
\end{proof}

\begin{corollary}[Orthogonality]\label{id:cor:orth}
Let $(\mathfrak W,F)$ be a dense filtered space with partition points, $z$ a centred point supported on a finite set $I$ and $y$ a point supported on a finite set $I'$ with $I\cap I'=\varnothing$. Then $\Upsilon_z(S)=0$ for every finite $\iota$ and $S\in\mathcal D_I(\iota)$, and $\langle z,y\rangle=0$.
\end{corollary}

\begin{proof}
The step \emph{Mean} of the proof of Lemma~\ref{id:lem:zero} gives $\bar z=0$. Let $U=F(x'')_{\ge c}\in\mathcal U_I$, $x''$ depending on $I''$ with $I\cap I''=\varnothing$. By Lemma~\ref{fb:lem:approx}, $z_{\ge a}\in\mathcal D_{I''}(\{1\})$, and by Proposition~\ref{id:prop:indep}, $\lambda(z_{\ge a}\cap U)=\lambda(z_{\ge a})\lambda(U)$ for all $a$; so $\Upsilon_z(U)=\lambda(U)\bar z=0$.

Lemma~\ref{id:lem:zero} gives the first assertion. By Lemma~\ref{fb:lem:approx}, $y_{\ge a}\in\mathcal D_I(\{1\})$ for all $a$, and Lemma~\ref{rp:lem:superadd}(2) gives $\langle z,y\rangle=\int_\R(\Upsilon_z(y_{\ge a})-[a\le0]\Upsilon_z(W))\,da=0$.
\end{proof}

\subsection{Flat triangles and independent measurable points}\label{id:sss:flat}
We prove a rectangle lemma for points with vanishing cross pairings (Lemma~\ref{id:lem:rect}) and derive (PC3) of Definition~\ref{ex:def:pcalc} for dense filtered spaces with partition points (Proposition~\ref{id:prop:pc3}). Let $\mathcal M$ be a filtered space over a field and write $m(a,b)$ for the midpoint of $(a,b)$ (Definition~\ref{rp:def:boxplus}), so that $a\boxplus b=2\cdot m(a,b)$ and $\langle z,m(a,b)\rangle=\frac12\langle z,a\boxplus b\rangle$. For points $z,a,b$ put
\[
 E_z(a,b)=\tfrac12\operatorname{dist}(z,a)^2+\tfrac12\operatorname{dist}(z,b)^2-\tfrac14\operatorname{dist}(a,b)^2-\operatorname{dist}(z,m(a,b))^2\ge0
\]
(\eqref{rp:eq:CN}). Expanding the distances by Lemma~\ref{rp:lem:metric}(5), with $\|a\boxplus b\|^2=\|a\|^2+\|b\|^2+2\langle a,b\rangle$ (Lemma~\ref{rp:lem:inner}(3)),
\begin{equation}\label{id:eq:Edef}
 E_z(a,b)=\langle z,a\boxplus b\rangle-\langle z,a\rangle-\langle z,b\rangle .
\end{equation}

\begin{lemma}[Flat triangles]\label{id:lem:flat}
Let $a,b,u,u',x,y,z$ be points.
\begin{enumerate}
\item $\operatorname{dist}(a,m(a,b))=\operatorname{dist}(b,m(a,b))=\frac12\operatorname{dist}(a,b)$, and a point $p$ with $\operatorname{dist}(a,p)\le\frac12\operatorname{dist}(a,b)$ and $\operatorname{dist}(p,b)\le\frac12\operatorname{dist}(a,b)$ equals $m(a,b)$.
\item $E_y(z,u)=0 \Longrightarrow E_y(z,m(z,u))=0$.
\item $E_z(x,y)=0 \Longrightarrow E_y(z,x)=0$.
\item If $\langle z,u\boxplus u'\rangle=\langle z,u\rangle+\langle z,u'\rangle$, then $\operatorname{dist}(u\boxplus z,u'\boxplus z)=\operatorname{dist}(u,u')$ and $m(u\boxplus z,u'\boxplus z)=m(u,u')\boxplus z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $D=\operatorname{dist}(a,b)$ and $m=m(a,b)$. \eqref{rp:eq:CN} at $z=a$ and $z=b$ gives $\operatorname{dist}(a,m),\operatorname{dist}(b,m)\le\frac12D$, and the triangle inequality gives equality. For $p$ as stated, \eqref{rp:eq:CN} at $z=p$ gives
\[
 \operatorname{dist}(p,m)^2\le\frac18D^2+\frac18D^2-\frac14D^2=0.
\]

(2) Let
\[
 \alpha=\operatorname{dist}(z,u),\qquad a=m(z,u),\qquad a_1=m(z,a),\qquad a_3=m(a,u).
\]
By (1), $\operatorname{dist}(z,a_1)=\operatorname{dist}(a_1,a)=\operatorname{dist}(a,a_3)=\operatorname{dist}(a_3,u)=\frac14\alpha$; so $\operatorname{dist}(a_1,a_3)\le\frac12\alpha$, and $\alpha\le\operatorname{dist}(z,a_1)+\operatorname{dist}(a_1,a_3)+\operatorname{dist}(a_3,u)$ gives $\operatorname{dist}(a_1,a_3)=\frac12\alpha$; by (1), $a=m(a_1,a_3)$. With $\operatorname{dist}(z,a)=\operatorname{dist}(a,u)=\frac12\alpha$, the definition of $E_y$ gives the identity
\[
 \tfrac12E_y(z,u)=E_y(a_1,a_3)+\tfrac12E_y(z,a)+\tfrac12E_y(a,u) ,
\]
both sides being $\frac14\operatorname{dist}(y,z)^2+\frac14\operatorname{dist}(y,u)^2-\frac12\operatorname{dist}(y,a)^2-\frac18\alpha^2$. All terms are nonnegative.

(3) Let $\alpha=\operatorname{dist}(z,x)$, $\beta=\operatorname{dist}(z,y)$, $\delta=\operatorname{dist}(x,y)$, $p=m(x,y)$, $a=m(z,x)$, $D=\operatorname{dist}(a,y)^2$, and $T=\frac12\beta^2+\frac12\delta^2-\frac14\alpha^2$; we show $D\ge T$, i.e.\ $E_y(z,x)\le0$. Let $q=\frac23\cdot a\boxplus\frac13\cdot y$. By (1),
\[
 \operatorname{dist}(z,a)=\operatorname{dist}(x,a)=\frac12\alpha,
\]
and Lemma~\ref{id:lem:geod} with $t=\frac13$ at the points $z$, $x$, $y$ gives
\[
 \operatorname{dist}(z,q)^2\le\tfrac16\alpha^2+\tfrac13\beta^2-\tfrac29D,\qquad \operatorname{dist}(x,q)^2\le\tfrac16\alpha^2+\tfrac13\delta^2-\tfrac29D,\qquad \operatorname{dist}(y,q)^2\le\tfrac49D .
\]
By \eqref{rp:eq:CN} at $q$ for $p$, $B:=\operatorname{dist}(q,p)$ satisfies $B^2\le\frac12\operatorname{dist}(q,x)^2+\frac12\operatorname{dist}(q,y)^2-\frac14\delta^2\le\frac1{12}\alpha^2-\frac1{12}\delta^2+\frac19D$. By hypothesis $\operatorname{dist}(z,p)^2=\frac12\alpha^2+\frac12\beta^2-\frac14\delta^2$. With $A:=\operatorname{dist}(z,q)$ and the triangle inequality,
\[
 \operatorname{dist}(z,p)^2\le(A+B)^2=\tfrac32A^2+3B^2-\tfrac12(A-2B)^2\le\tfrac12\alpha^2+\tfrac12\beta^2-\tfrac14\delta^2-\tfrac12(A-2B)^2,
\]
and the right side is $\operatorname{dist}(z,p)^2-\frac12(A-2B)^2$.
Hence $A=2B$, $\operatorname{dist}(z,p)\le3B$ and $\operatorname{dist}(z,p)^2\le9B^2\le\frac34\alpha^2-\frac34\delta^2+D$, i.e.\ $D\ge\frac12\alpha^2+\frac12\beta^2-\frac14\delta^2-\frac34\alpha^2+\frac34\delta^2=T$. As $E_y(z,x)=T-D\ge0$, $E_y(z,x)=0$.

(4) Let
\[
 \begin{gathered}
 \alpha=\operatorname{dist}(z,u),\qquad \beta=\operatorname{dist}(z,u'),\qquad \delta=\operatorname{dist}(u,u'),\\
 a=m(z,u),\qquad b=m(z,u').
 \end{gathered}
\]
By \eqref{id:eq:Edef}, $E_z(u,u')=0$. By (3), $E_{u'}(z,u)=0$, i.e.\ $\operatorname{dist}(u',a)^2=\frac12\beta^2+\frac12\delta^2-\frac14\alpha^2$. By (2), $E_{u'}(z,a)=0$, and by (3), $E_a(u',z)=0$:
\[
 \operatorname{dist}(a,b)^2=\tfrac12\operatorname{dist}(a,u')^2+\tfrac12\operatorname{dist}(a,z)^2-\tfrac14\beta^2=\tfrac14\beta^2+\tfrac14\delta^2-\tfrac18\alpha^2+\tfrac18\alpha^2-\tfrac14\beta^2=\tfrac14\delta^2 .
\]
As $u\boxplus z=2\cdot m(u,z)=2\cdot a$ and $u'\boxplus z=2\cdot b$ (midpoints are symmetric), ($\Phi$1) gives
\[
 \operatorname{dist}(u\boxplus z,u'\boxplus z)=2\operatorname{dist}(a,b)=\delta.
\]
By ($\Phi$2) and (1),
\[
 \operatorname{dist}(u\boxplus z,m(u,u')\boxplus z)\le\operatorname{dist}(u,m(u,u'))=\frac12\delta,
\]
and likewise for $u'$; by (1), $m(u,u')\boxplus z=m(u\boxplus z,u'\boxplus z)$.
\end{proof}

\begin{lemma}[Rectangles]\label{id:lem:rect}
Let $x,x',y,y'$ be points with $\langle c,w\rangle=0$ for all $c\in\{x,x',x\boxplus x'\}$ and $w\in\{y,y',y\boxplus y'\}$. Then
\[
 \operatorname{dist}(x\boxplus y,x'\boxplus y')^2=\operatorname{dist}(x,x')^2+\operatorname{dist}(y,y')^2,\qquad \langle x\boxplus y,x'\boxplus y'\rangle=\langle x,x'\rangle+\langle y,y'\rangle,
\]
\[
 (x\boxplus y)\boxplus(x'\boxplus y')=(x\boxplus x')\boxplus(y\boxplus y') .
\]
\end{lemma}

\begin{proof}
\emph{Norms.} By Lemma~\ref{rp:lem:inner}(3), $\|c\boxplus w\|^2=\|c\|^2+\|w\|^2$ for $c,w$ as in the hypothesis.

\emph{Upper bounds.} By Lemma~\ref{rp:lem:inner}(1),(3) and the hypothesis, $\langle x\boxplus y,x'\boxplus y'\rangle\ge\langle x,x'\rangle+\langle y,x'\rangle+\langle x,y'\rangle+\langle y,y'\rangle=\langle x,x'\rangle+\langle y,y'\rangle$, so with the norms
\begin{equation}\label{id:eq:up}
 \operatorname{dist}(x\boxplus y,x'\boxplus y')^2\le\operatorname{dist}(x,x')^2+\operatorname{dist}(y,y')^2,\qquad \operatorname{dist}(x'\boxplus y,x\boxplus y')^2\le\operatorname{dist}(x,x')^2+\operatorname{dist}(y,y')^2,
\end{equation}
the second being the first with $x$ and $x'$ exchanged (the hypothesis is symmetric in $x,x'$):
\[
 \operatorname{dist}(x'\boxplus y,x\boxplus y')^2=\|x'\|^2+\|y\|^2+\|x\|^2+\|y'\|^2-2\langle x'\boxplus y,x\boxplus y'\rangle\le\operatorname{dist}(x,x')^2+\operatorname{dist}(y,y')^2 ,
\]
as $\langle x'\boxplus y,x\boxplus y'\rangle\ge\langle x',x\rangle+\langle y,x\rangle+\langle x',y'\rangle+\langle y,y'\rangle=\langle x,x'\rangle+\langle y,y'\rangle$.

\emph{A quadrilateral.} Let $\mu=m(x,x')=\frac12\cdot(x\boxplus x')$, so $\langle\mu,w\rangle=0$ for $w\in\{y,y',y\boxplus y'\}$. By Lemma~\ref{id:lem:flat}(4), applied to $(u,u',z)=(x,x',y)$, $(x,x',y')$, $(y,y',x)$, $(y,y',x')$ and $(y,y',\mu)$ (the hypothesis of (4) holds as all pairings involved vanish), and by commutativity of $\boxplus$, the points $a=x\boxplus y$, $b=x'\boxplus y$, $c=x'\boxplus y'$, $d=x\boxplus y'$ satisfy, with $\beta=\operatorname{dist}(y,y')$,
\[
 \operatorname{dist}(a,b)=\operatorname{dist}(x,x'),\qquad m(a,b)=\mu\boxplus y,\qquad m(d,c)=\mu\boxplus y',
\]
\[
 \operatorname{dist}(a,d)=\operatorname{dist}(b,c)=\operatorname{dist}(m(a,b),m(d,c))=\beta .
\]
By Lemma~\ref{rp:lem:midpoint}(3),
\[
 \operatorname{dist}(m(a,b),m(a,c))\le\frac12\operatorname{dist}(b,c)=\frac12\beta,\qquad \operatorname{dist}(m(a,c),m(d,c))\le\frac12\operatorname{dist}(a,d)=\frac12\beta;
\]
as $\operatorname{dist}(m(a,b),m(d,c))=\beta$, Lemma~\ref{id:lem:flat}(1) gives $m(a,c)=m(m(a,b),m(d,c))=:o$, and, by Lemma~\ref{rp:lem:midpoint}(3) for the pairs $(b,a),(b,d)$ and $(d,b),(d,c)$,
\[
 \operatorname{dist}(m(a,b),m(b,d))\le\tfrac12\operatorname{dist}(a,d)=\tfrac12\beta,\qquad \operatorname{dist}(m(b,d),m(d,c))\le\tfrac12\operatorname{dist}(b,c)=\tfrac12\beta,
\]
so Lemma~\ref{id:lem:flat}(1) gives
\[
 m(b,d)=m(m(a,b),m(d,c))=o.
\]
By \eqref{rp:eq:CN} for the midpoint $m(a,b)$ of $(a,b)$ at $z=o$, with $\operatorname{dist}(o,a)=\frac12\operatorname{dist}(a,c)$, $\operatorname{dist}(o,b)=\frac12\operatorname{dist}(b,d)$ and $\operatorname{dist}(o,m(a,b))=\frac12\beta$ (Lemma~\ref{id:lem:flat}(1)),
\[
 \tfrac14\beta^2=\operatorname{dist}(o,m(a,b))^2\le\tfrac18\operatorname{dist}(a,c)^2+\tfrac18\operatorname{dist}(b,d)^2-\tfrac14\operatorname{dist}(x,x')^2 .
\]
With \eqref{id:eq:up}, $2\operatorname{dist}(x,x')^2+2\beta^2\le\operatorname{dist}(a,c)^2+\operatorname{dist}(b,d)^2\le2\operatorname{dist}(x,x')^2+2\beta^2$, so equality holds in the first inequality of \eqref{id:eq:up}. This is the first identity; with the norms it gives the second.

\emph{The sum.} Let $s=x\boxplus y$, $s'=x'\boxplus y'$, $R=(x\boxplus x')\boxplus(y\boxplus y')$. By the norms and the second identity,
\[
 \|R\|^2=\|x\boxplus x'\|^2+\|y\boxplus y'\|^2=\|x\|^2+\|x'\|^2+\|y\|^2+\|y'\|^2+2\langle x,x'\rangle+2\langle y,y'\rangle=\|s\boxplus s'\|^2 .
\]
By Lemma~\ref{rp:lem:inner}(3), \eqref{id:eq:Edef} with $E\ge0$, and the hypothesis,
\[
 \langle R,x\rangle\ge\langle x\boxplus x',x\rangle+\langle y\boxplus y',x\rangle=\langle x\boxplus x',x\rangle\ge\|x\|^2+\langle x,x'\rangle,
\]
where $\langle x\boxplus x',x\rangle=\langle x,x\boxplus x'\rangle\ge\langle x,x\rangle+\langle x,x'\rangle$; in the same way, with $\langle y\boxplus y',x'\rangle=0$, resp.\ $\langle x\boxplus x',w\rangle=0$ for $w\in\{y,y'\}$,
\[
 \langle R,x'\rangle\ge\langle x\boxplus x',x'\rangle\ge\|x'\|^2+\langle x,x'\rangle,\qquad \langle R,w\rangle\ge\langle y\boxplus y',w\rangle\ge\|w\|^2+\langle y,y'\rangle\quad(w\in\{y,y'\}).
\]
Hence $\langle R,s\boxplus s'\rangle\ge\langle R,x\rangle+\langle R,y\rangle+\langle R,x'\rangle+\langle R,y'\rangle\ge\|R\|^2$, and
\[
 \operatorname{dist}(R,s\boxplus s')^2=\|R\|^2+\|s\boxplus s'\|^2-2\langle R,s\boxplus s'\rangle\le0 .\qedhere
\]
\end{proof}

\begin{proposition}[Independent measurable points]\label{id:prop:pc3}
Every dense filtered space with partition points $(\mathfrak W,F)$ satisfies (PC3) of Definition~\ref{ex:def:pcalc}. In particular, Lemma~\ref{ex:inp:indep} holds.
\end{proposition}

\begin{proof}
Let $Z,Z'$ be independent variables, $x,x'$ measurable with respect to $Z$, $y,y'$ measurable with respect to $Z'$ (Definition~\ref{ex:def:meas}), and $x,x',x\boxplus x'$ centred.

\emph{Reduction.} $Z$ and $Z'$ depend on a common finite set $I$. By (H1) of Lemma~\ref{md:lem:hom} with $U=U'=I$ and $\Omega'=\varnothing$ there are $g\in\mathcal G$ and $\sigma:I\to I'$ with $I\cap I'=\varnothing$ such that $Z''=g\cdot Z'=Z'\circ\sigma^*$; $Z''$ depends on $I'$ and has the law of $Z'$ (Lemma~\ref{md:lem:G}(3)).

As $Z$ and $Z''$ depend on disjoint sets of factors and $Z,Z'$ are independent, $(Z,Z'')$ and $(Z,Z')$ have the same joint law; by (H2) there is $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$ and $\gamma\cdot Z'=Z''$. If $u$ is measurable with respect to a variable $Y$, then $\gamma\cdot u$ is measurable with respect to $\gamma\cdot Y$: if $h\cdot(\gamma\cdot Y)=\gamma\cdot Y$, then $(\gamma^{-1}h\gamma)\cdot Y=Y$, so $h\gamma\cdot u=\gamma\cdot u$.

The action of $\gamma$ preserves $\boxplus$, $\operatorname{dist}$, $\langle\cdot,\cdot\rangle$ and centredness (Lemma~\ref{id:lem:ren}(3)). The three identities of (PC3) for $(\gamma\cdot x,\gamma\cdot x',\gamma\cdot y,\gamma\cdot y')$ imply those for $(x,x',y,y')$, by applying $\gamma^{-1}$. Replacing $(Z',x,x',y,y')$ by $(Z'',\gamma\cdot x,\gamma\cdot x',\gamma\cdot y,\gamma\cdot y')$, we may assume that $Z'$ depends on $I'$.

\emph{Supports.} If $h\in\mathcal G$ acts through a finite set disjoint from $I$, then $h^{-1}$ does not change $\omega|_I$, so $h\cdot Z=Z\circ h^{-1}=Z$ and $h\cdot u=u$ for $u$ measurable with respect to $Z$. So $x$, $x'$, $x\boxplus x'$ are centred points supported on $I$, and likewise $y$, $y'$, $y\boxplus y'$ are supported on $I'$ (Lemma~\ref{id:lem:ren}(3)).

\emph{Conclusion.} By Corollary~\ref{id:cor:orth}, $\langle c,w\rangle=0$ for $c\in\{x,x',x\boxplus x'\}$ and $w\in\{y,y',y\boxplus y'\}$. Lemma~\ref{id:lem:rect} gives the three identities of (PC3).
\end{proof}

\subsection{The projective-line identities for module points}\label{pl:ss:proj}
We prove the projective-line identities (G6) of Definition~\ref{gm:def:model} for the module points $\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$ of a Gaussian datum (Definition~\ref{mp:def:modpts}), at every level $m$, for every injection $\iota$ and every $g\in\Gamma_m$ (Theorem~\ref{pl:thm:G6}, Corollary~\ref{pl:cor:G6}).

The hypotheses are (DS) of Definition~\ref{mp:def:DS}, Proposition~\ref{ex:inp:dcone} (with Lemma~\ref{mp:inp:pdig}, through part (a) of Proposition~\ref{mp:inp:modpts} and Proposition~\ref{mp:inp:fgub}), the cells of an opposite pair (Proposition~\ref{op:prop:cells}), and a test inequality (D-test) of the datum $S$ for two jointly uniform coordinates (Definition~\ref{pl:def:test}), formulated with a bundle structure on $\mathfrak W'$ (Definition~\ref{pl:def:bundle}).

We compute the module points entering (G6) and the norm of the right side of (G6) (Lemma~\ref{pl:lem:values}); we prove a translation of node points by an opposite pair splitting them (Lemma~\ref{pl:lem:transl}) and from it a norm bound for the projective interpolation of the two triples of (G6) of every Gaussian datum (Proposition~\ref{pl:prop:norm}); the identities then follow from the parallelogram inequality (B1) of the bundle structure (Definition~\ref{pl:def:bundle}) and Lemma~\ref{pl:lem:eq}.

Finally we derive (D-test) from three relations at the weights $\mathrm{lo}\cdot\mathbb 1_I$ of single intervals $I$, the hypothesis (D-int) (Definition~\ref{pl:def:int}, Proposition~\ref{pl:prop:test}), by an approximation of $\gamma_U$ by sums of such weights (Lemma~\ref{pl:lem:approx}) and the calculus of the right sides of (G6) in the weight (Lemma~\ref{pl:lem:wcalc}); (D-int) for the data at the primes is Proposition~\ref{pl:inp:int} (proved in \S\ref{gv:sss:int}, with Proposition~\ref{gv:inp:line} proved in \S\ref{gy:sss:lax}), which gives (D-test) for these data (Proposition~\ref{pl:inp:test}), and we explain why (D-int) is not derived here from (S1)--(S7) (Remark~\ref{pl:rem:test}).

We use the projective interpolation $\mathcal I$ at all $s\in\mathbb P^1(K)$ (Proposition~\ref{gm:prop:satproj}), the calculus of points (Lemmas~\ref{rp:lem:metric}(5), \ref{rp:lem:inner}), the modules of \S\ref{gm:sss:modules} and the notation of \S\ref{mp:sss:defs}.

Throughout, $p\ge7$, and $(\mathfrak W',F)$, $D$, $S$, $\gamma=\gamma_U$ and $\mathrm{lam}$ satisfy (DS); $\kappa=\kappa(\gamma,\gamma)>0$. Let $m\ge0$, $q=p^{m+1}$, so $R_m=\Z/q\Z$, and $N_3=\{0,1,\infty\}\subseteq\mathbb P^1(\F_p)$. For uniform $E:\Omega_0\to\Z/q\Z$ put
\[
 x(E)=G^{m+1}_{\gamma,m+1}(E)=Z^{m+1}_\gamma(E),\qquad y(E)=G^{m+1}_{\gamma,m}(E)=Z^m_\gamma\bigl(E^{[m]}\bigr).
\]
If $(X,Y)$ is jointly uniform with values in $R_m^2$ and $c\in\Z$, then $X+cY$ is uniform: $(a,b)\mapsto a+cb$ is a surjective homomorphism $R_m^2\to R_m$, all of whose fibres have $q$ elements, and $X+cY$ depends on the factors of $(X,Y)$; in particular $X$, $Y$ are uniform.

\begin{definition}\label{pl:def:triples}
For jointly uniform $(X,Y):\Omega_0\to R_m^2$ and $s\in\{0,1,\dots,p-1\}$ let $u^A=u^A(X,Y)$ and $u^B=u^B(X,Y)$ be the triples of points of $\mathfrak W'$ indexed by $N_3$ (in the order $u_0,u_1,u_\infty$)
\[
 u^A=\bigl(x(X),\ x(X+Y)\boxplus y(Y),\ x(Y)\bigr),\qquad u^B=\bigl(x(X)\boxplus y(Y),\ x(X+Y),\ x(Y)\bigr),
\]
and put
\[
 w_s=w_s(X,Y)=\bigl(x(X)\boxplus x(Y)\bigr)\boxplus\bigl(x(X+sY)\boxplus y(Y)\bigr).
\]
\end{definition}

\begin{definition}\label{pl:def:bundle}
Let $\mathcal M$ be a filtered space over $K$. A \emph{bundle structure} on $\mathcal M$ consists of a metric space $(\mathfrak B,\operatorname{dist})$ with a distinguished element $0$, a map $\operatorname{mid}:\mathfrak B\times\mathfrak B\to\mathfrak B$, maps $\mathfrak B\to\mathcal P(\mathcal M)$, $\xi\mapsto\xi(s)$, for $s\in\mathbb P^1(K)$ (the \emph{fibres}), and an element $\mathfrak J(u)\in\mathfrak B$ for every triple $u=(u_v)_{v\in N_3}$ of points of $\mathcal M$, such that, with $\|\xi\|=\operatorname{dist}(\xi,0)$, for $\xi,\xi'\in\mathfrak B$, triples $u$ and $s\in\mathbb P^1(K)$:
\begin{enumerate}
\item[(B1)] $\|\operatorname{mid}(\xi,\xi')\|^2\le\frac12\|\xi\|^2+\frac12\|\xi'\|^2-\frac14\operatorname{dist}(\xi,\xi')^2$;
\item[(B2)] $\|\xi(s)\|=\|\xi\|$;
\item[(B3)] $\mathfrak J(u)(s)=\mathcal I(N_3,u;s)$.
\end{enumerate}
\end{definition}

By (B2), (B3) and Proposition~\ref{gm:prop:satproj}, $\|\mathcal I(N_3,u;s)\|=\|\mathfrak J(u)\|$ does not depend on $s\in\mathbb P^1(K)$. On $\mathfrak B$ and on $\mathcal P(\mathcal M)$ we use $\langle\xi,\xi'\rangle=\frac12(\|\xi\|^2+\|\xi'\|^2-\operatorname{dist}(\xi,\xi')^2)$; on $\mathcal P(\mathcal M)$ this is the product of Lemma~\ref{rp:lem:metric}(5).

\begin{definition}[Hypothesis (D-test)]\label{pl:def:test}
The hypothesis \emph{(D-test) at level $m$} for $(\mathfrak W',F)$, $D$, $S$ and $U$ is: there is a bundle structure on $\mathfrak W'$ such that for every jointly uniform $(X,Y):\Omega_0\to R_m^2$, every $s\in\{0,1,\dots,p-1\}$ and every
\[
 \xi\in\bigl\{\mathfrak J(u^A),\ \mathfrak J(u^B),\ \operatorname{mid}\bigl(\mathfrak J(u^A),\mathfrak J(u^B)\bigr)\bigr\}\qquad(u^A=u^A(X,Y),\ u^B=u^B(X,Y)),
\]
\[
 (8m+5)\,\kappa(\gamma_U,\gamma_U)\le\bigl\langle\xi(\bar s),\,w_s(X,Y)\bigr\rangle ,
\]
where $\bar s\in\F_p\subset\mathbb P^1(K)$ is the residue of $s$.
\end{definition}

\begin{lemma}\label{pl:lem:eq}
Let $(\mathfrak X,\operatorname{dist})$ be a metric space with a distinguished element $0$, $\|u\|=\operatorname{dist}(u,0)$, $\langle u,w\rangle=\frac12(\|u\|^2+\|w\|^2-\operatorname{dist}(u,w)^2)$, and $r\in\R$. If $u,w\in\mathfrak X$ satisfy $\|u\|^2\le r$, $\|w\|^2\le r$ and $r\le\langle u,w\rangle$, then $u=w$.
\end{lemma}

\begin{proof}
$\operatorname{dist}(u,w)^2=\|u\|^2+\|w\|^2-2\langle u,w\rangle\le r+r-2r=0$.
\end{proof}

\begin{lemma}\label{pl:lem:values}
Assume (DS); let $\iota$ be an injection, $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$, $g\in\Gamma_m$, $X=S^{(q)}_{\iota,g_0}$ and $Y=S^{(q)}_{\iota,g_1}$.
\begin{enumerate}
\item $(X,Y)$ is jointly uniform.
\item For $s\in R_m$,
\[
 \mathfrak z\langle g_0+sg_1\rangle=x(X+sY),\qquad \mathfrak zM_g(s)=x(X+sY)\boxplus y(Y),\qquad \mathfrak z(R_mg_0+R_mg_1)=x(X)\boxplus x(Y),
\]
and $\mathfrak z\langle g_1\rangle=x(Y)$. Hence $(\mathfrak z\langle g_0\rangle,\mathfrak zM_g(1),\mathfrak z\langle g_1\rangle)=u^A(X,Y)$, $(\mathfrak zM_g(0),\mathfrak z\langle g_0+g_1\rangle,\mathfrak z\langle g_1\rangle)=u^B(X,Y)$, and $\mathfrak z(R_mg_0+R_mg_1)\boxplus\mathfrak zM_g(s)=w_s(X,Y)$ for $s\in\{0,\dots,p-1\}$.
\item $\|\mathfrak z(R_mg_0+R_mg_1)\boxplus\mathfrak zM_g(s)\|^2=(8m+5)\kappa$ for $s\in R_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $d_0\ge2$ with $g_l=e_l$ for $l\ge d_0$, and $d\ge d_0$ with $g_l\in\bigoplus_{k<d}R_me_k$ for $l<d_0$. Then $g$ maps $F_d=\bigoplus_{k<d}R_me_k$ injectively into itself; as $F_d$ is finite, $g|_{F_d}$ is bijective, and the matrix $\mathsf G=(g_{kl})_{k,l<d}$, $g_l=\sum_kg_{kl}e_k$, lies in $\mathrm{GL}_d(R_m)$.

The variables $T_k=S^{(q)}_{\iota(k)}$ ($k<d$) depend on distinct single factors with $q$ elements, so $T=(T_k)_{k<d}$ is uniform on $R_m^d$. As $S^{(q)}_{\iota,g_l}=\sum_kg_{kl}T_k$, the family $(S^{(q)}_{\iota,g_l})_{l<d}=\mathsf G^{\mathsf T}T$ is the image of $T$ under a bijection of $R_m^d$, hence uniform, and its projection $(X,Y)$ to the coordinates $l=0,1$ is uniform on $R_m^2$; it depends on the factors $f^{(q)}_{\iota(k)}$, $k<d$.

(2) Let $\sigma=\gamma_{0,se_1}$ (so $\sigma e_0=e_0+se_1$, $\sigma e_l=e_l$ for $l\ge1$) and $g'=g\sigma\in\Gamma_m$; then $g'_0=g_0+sg_1$ and $g'_l=g_l$ for $l\ge1$. As $a\mapsto S^{(q)}_{\iota,a}$ is $R_m$-linear, $S^{(q)}_{\iota,g'_0}=X+sY$ and $S^{(q)}_{\iota,g'_1}=Y$.

The vector $g'_0$ is primitive, so Lemma~\ref{mp:lem:cyclic} gives
\[
 \mathfrak z\langle g_0+sg_1\rangle=Z^{m+1}_\gamma(X+sY)=x(X+sY),
\]
and likewise $\mathfrak z\langle g_1\rangle=x(Y)$. Since $L_{m+1}(a)=R_ma$ and $L_m(a)=R_mpa$,
\[
 M_g(s)=L_{m+1}(g'_0)+L_m(g'_1),\qquad R_mg_0+R_mg_1=L_{m+1}(g_0)+L_{m+1}(g_1).
\]
By Definition~\ref{mp:def:modpts}(1) with $d=2$, the independence of the choices (Proposition~\ref{mp:inp:modpts}(a)) and Lemma~\ref{rp:lem:inner}(2),
\[
 \mathfrak zM_g(s)=G^{m+1}_{\gamma,m+1}(X+sY)\boxplus\bigl(G^{m+1}_{\gamma,m}(Y)\boxplus0\bigr)=x(X+sY)\boxplus y(Y),
\]
and, with $g$ in place of $g'$ and the indices $j=(m+1,m+1)$, by the same three results,
\[
 \mathfrak z(R_mg_0+R_mg_1)=G^{m+1}_{\gamma,m+1}(X)\boxplus\bigl(G^{m+1}_{\gamma,m+1}(Y)\boxplus0\bigr)=x(X)\boxplus x(Y).
\]
The case $s=0$ gives $\mathfrak zM_g(0)=x(X)\boxplus y(Y)$ and $\mathfrak z\langle g_0\rangle=x(X)$; the case $s=1$ gives $\mathfrak zM_g(1)$ and $\mathfrak z\langle g_0+g_1\rangle$. Comparison with Definition~\ref{pl:def:triples} gives the last assertion.

(3) Put $F=R_mg_0+R_mg_1$ and $M=M_g(s)\subseteq F$. By Lemma~\ref{mp:lem:standard}(1) and the two representations in (2),
\[
 \ell(F)=2(m+1),\qquad \ell(M)=(m+1)+m=2m+1,\qquad F\cap M=M.
\]
By Proposition~\ref{mp:inp:modpts}(a) (whose proof uses Lemma~\ref{mp:inp:pdig}), $\mathfrak z$ is a Gaussian datum of level $m$ and variance $\kappa$; Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{gm:lem:datum}(2) and (G2) give
\[
 \|\mathfrak zF\boxplus\mathfrak zM\|^2=\kappa\ell(F)+\kappa\ell(M)+2\kappa\ell(F\cap M)=\bigl(2m+2+2m+1+2(2m+1)\bigr)\kappa=(8m+5)\kappa .
\]
\end{proof}

\emph{The norm bound.} The bound $\|\mathfrak J(u^A)\|^2\le(8m+5)\kappa$ used below holds for the two triples of (G6) of every Gaussian datum (Proposition~\ref{pl:prop:norm}). It rests on a translation of a node point by one point of an opposite pair which splits all node points (Lemma~\ref{pl:lem:transl}); this generalizes Theorem~\ref{gm:thm:J12}, where a torus datum is given, and we derive it from Theorem~\ref{gm:thm:J12} and Proposition~\ref{op:prop:cells} (cells of an opposite pair).

We also use (I1)--(I3) for the node set $N_3$, which contains $\infty$ (Lemma~\ref{pl:lem:offnode}), and the independence of $\|\mathcal I(N,u;s)\|$ of $s$ (Lemma~\ref{pl:lem:normconst}).

\begin{lemma}\label{pl:lem:offnode}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$ a node set and $s\in\mathbb P^1(K)\smallsetminus N$. Then (I1)--(I3) of Proposition~\ref{rp:prop:interp} hold for $\mathcal I(N,u;s)$.
\end{lemma}

\begin{proof}
By the paragraph \emph{Nodes in $\mathbb P^1(K)$} of \S\ref{gm:sss:sat}, Lemmas~\ref{rp:lem:finint}, \ref{rp:lem:nodes}(1)--(3) and~\ref{rp:lem:Lip} hold for node sets in $\mathbb P^1(K)$, and Lemma~\ref{rp:lem:nodes}(4) for node sets in $\mathbb P^1(\F_p)$. Call $w=(w_v)_{v\in N}$ admissible at $(D,r)$ if every $p^D\cdot w_v$ is $r$-integral, and put $\mathcal J_{D,r}(w)=p^{-D}\cdot I(N,p^D\cdot w,r;\operatorname{Fr}^{-D}(s))$, with $\operatorname{Fr}^{-D}(s)\notin N$.

By Lemma~\ref{rp:lem:nodes}(1), $\mathcal J_{D,r}=\mathcal J_{D,r'}$ for $r'\ge r$, and by Lemma~\ref{rp:lem:nodes}(4) with $\mathfrak q=p^e$,
\[
 \mathcal J_{D+e,p^er}(w)=p^{-D-e}\cdot\bigl(p^e\cdot I(N,p^D\cdot w,r;\operatorname{Fr}^{-D}(s))\bigr)=\mathcal J_{D,r}(w);
\]
so $\mathcal J(w)=\mathcal J_{D,r}(w)$ does not depend on $(D,r)$, and by Lemma~\ref{rp:lem:Lip} and ($\Phi$1), for $w,w'$ admissible at a common $(D,r)$,
\[
 \operatorname{dist}(\mathcal J(w),\mathcal J(w'))\le\sum_v\operatorname{dist}(w_v,w'_v).
\]
By \eqref{gm:eq:satoff}, $\mathcal I(N,u;s)=\lim_D\mathcal J(u^{[D]})$, the limit existing by Proposition~\ref{gm:prop:satproj}(2); by \eqref{rp:eq:roundf}, $u_v^{[D]}\to u_v$.

(I2) Pass to the limit in the last display for $(w,w')=(u^{[D]},u'^{[D]})$, both admissible at $(D,Dp^D)$.

(I1) $0^{[D]}=0$; by Lemma~\ref{rp:lem:nodes}(2),(3), with $w_i=u_{v_i}^{[D]}$ and $(x+y)$ the sum of step-finite points,
\[
 \mathcal J(u^{[D]})=p^{-D}\cdot(p^D\cdot w_0+p^D\cdot w_1)=w_0+w_1=w_0\boxplus w_1,
\]
as $(\vartheta\cdot x+\vartheta\cdot y)_{\ge c}=(\vartheta\cdot(x+y))_{\ge c}$ and by Proposition~\ref{rp:prop:points}(1); ($\Phi$2) gives the limit $u_{v_0}\boxplus u_{v_1}$.

(I3) By Lemma~\ref{rp:lem:finint}(4) and Lemma~\ref{rp:lem:inner}(1), $\langle\mathcal J(u^{[D]}),y\rangle\ge\sum_v\langle u_v^{[D]},y\rangle$; let $D\to\infty$, by continuity of $\langle\cdot,y\rangle$.
\end{proof}

\begin{lemma}\label{pl:lem:normconst}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$ and $u=(u_v)_{v\in N}$ points. Then $\|\mathcal I(N,u;s)\|$ does not depend on $s\in\mathbb P^1(K)$.
\end{lemma}

\begin{proof}
Fix $s_0\in\mathbb P^1(K)\smallsetminus N$. For an interpolation datum $\mathfrak d$ with node set $N$ and every $t\in\mathbb P^1(K)$, $\operatorname{law}(I^\sharp(\mathfrak d;t))=\operatorname{law}(I(\mathfrak d;s_0))$ (Lemma~\ref{gm:lem:satfib}(1)); as $\|x\|^2=\int u^2\,d\operatorname{law}(x)$ (Lemma~\ref{rp:lem:metric}(5)) and $\|\vartheta\cdot x\|=\vartheta\|x\|$ (Lemma~\ref{rp:lem:inner}(1)),
\[
 \bigl\|p^{-D}\cdot I^\sharp\bigl(N,p^D\cdot u^{[D]},Dp^D;\operatorname{Fr}^{-D}(s)\bigr)\bigr\|=p^{-D}\bigl\|I\bigl(N,p^D\cdot u^{[D]},Dp^D;s_0\bigr)\bigr\|
\]
for all $s$ and $D$. The left side tends to $\|\mathcal I(N,u;s)\|$ as $D\to\infty$ (Proposition~\ref{gm:prop:satproj}(2); $\|\cdot\|$ is $1$-Lipschitz), and the right side does not depend on $s$.
\end{proof}

\begin{lemma}\label{pl:lem:transl}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$, $s\in\mathbb P^1(K)$, $(n,n')$ a pair of opposite points, $z=(z_v)_{v\in N}$ points split by $(n,n')$ and $q\in\N^N$. Then $\mathcal I(N,z;s)$ is split by $(n,n')$ and
\[
 \mathcal I\bigl(N,(z_v\boxplus q_v\cdot n)_v;s\bigr)=\mathcal I(N,z;s)\boxplus\Bigl(\sum_vq_v\Bigr)\cdot n .
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{op:prop:cells} there is $C$ such that $(n,n',C)$ is a torus datum. Theorem~\ref{gm:thm:J12} for $(n^+,n^-,C)=(n,n',C)$ gives both assertions.
\end{proof}

\begin{proposition}[Norm bound]\label{pl:prop:norm}
Let $\mathcal M$ be a filtered space over $K$, $\zeta$ a Gaussian datum of level $m$ and variance $\kappa'>0$ on $\mathcal M$ (Definition~\ref{gm:def:datum}), $g\in\Gamma_m$ and $s\in\mathbb P^1(K)$. Then
\[
 \bigl\|\mathcal I\bigl(\zeta\langle g_0\rangle,\zeta M_g(1),\zeta\langle g_1\rangle;s\bigr)\bigr\|^2\le(8m+5)\kappa',\qquad \bigl\|\mathcal I\bigl(\zeta M_g(0),\zeta\langle g_0+g_1\rangle,\zeta\langle g_1\rangle;s\bigr)\bigr\|^2\le(8m+5)\kappa' .
\]
\end{proposition}

\begin{proof}
Put $F=R_mg_0+R_mg_1$, $T=T_2(g)=\sum_{k\ge2}R_mg_k$, $H=H_0(g)=\sum_{k\ne0}R_mg_k$, and
\[
 n=\zeta F,\qquad n'=\zeta T,\qquad c''=\zeta H .
\]
As $(g_k)$ is a basis of $V_m$: $F$ is finitely generated, $T$ and $H$ are cofinite ($g_k=e_k$ for large $k$), $F\oplus T=V_m$, $F+H=V_m$, $F\cap H=R_mg_1$, and $V_m=R_ma\oplus H$ for $a\in\{g_0,g_0+g_1\}$ (if $v=\sum_kr_kg_k$, then $v=r_0a+v'$ with $v'\in H$, and $ra\in H$ forces $r=0$). By Lemma~\ref{gm:lem:datum}(1), $(n,n')$ is opposite, and $\zeta\langle a\rangle$, $c''$ are opposite for $a\in\{g_0,g_0+g_1\}$. By (G1) and Lemma~\ref{rp:lem:inner}(2),
\[
 c''\boxplus n=\zeta(H+F)\boxplus\zeta(H\cap F)=\zeta(V_m)\boxplus\zeta\langle g_1\rangle=\zeta\langle g_1\rangle .
\]

\emph{Splitting.} By Lemma~\ref{gm:lem:split}(2), a point $x$ is split by $(n,n')$ if and only if $\langle x,n\rangle+\langle x,n'\rangle=0$. Let $N\subseteq F$ be finitely generated. Then $N\cap T\subseteq F\cap T=0$, so by (G2)
\[
 \langle\zeta N,n\rangle+\langle\zeta N,n'\rangle=\kappa'\ell(N\cap F)-\kappa'\ell(N,T)=\kappa'\ell(N)-\kappa'\log_p[N:0]=0 .
\]
For $H$, using $[F:F\cap H]=[F:R_mg_1]=p^{m+1}$, $T+H=H$ and $[V_m:H]=|R_mg_0|=p^{m+1}$,
\[
 \langle c'',n\rangle+\langle c'',n'\rangle=-\kappa'\ell(F,H)+\kappa'\ell(V_m,T+H)=-(m+1)\kappa'+(m+1)\kappa'=0 .
\]
So $\zeta\langle g_0\rangle$, $\zeta\langle g_0+g_1\rangle$, $\zeta M_g(0)$, $\zeta M_g(1)$ (submodules of $F$) and $c''$ are split by $(n,n')$.

\emph{The first triple.} By Lemma~\ref{pl:lem:normconst} it suffices to take $s\notin N_3$. Put $a=\zeta\langle g_0\rangle$, $b=\zeta M_g(1)$, $I''=\mathcal I(a,b,c'';s)$. By Lemma~\ref{pl:lem:transl} (with $q_0=q_1=0$, $q_\infty=1$, and $x\boxplus0\cdot n=x$), $I''$ is split by $(n,n')$ and $\mathcal I(a,b,\zeta\langle g_1\rangle;s)=\mathcal I(a,b,c''\boxplus n;s)=I''\boxplus n$.

By Lemma~\ref{pl:lem:offnode}, (I1) for the enumeration $(v_0,v_1,v_2)=(0,\infty,1)$ of $N_3$ gives $\mathcal I(a,0,c'';s)=a\boxplus c''=0$, so (I2) gives
\[
 \|I''\|=\operatorname{dist}\bigl(\mathcal I(a,b,c'';s),\mathcal I(a,0,c'';s)\bigr)\le\operatorname{dist}(b,0)=\|b\| .
\]
By (I3) with $y=n'$, and since $a,b,c'',I''$ are split by $(n,n')$,
\[
 -\langle I'',n\rangle=\langle I'',n'\rangle\ge\langle a,n'\rangle+\langle b,n'\rangle+\langle c'',n'\rangle=-\langle a,n\rangle-\langle b,n\rangle-\langle c'',n\rangle .
\]
As $a,c''$ are opposite, $\langle n,a\rangle+\langle n,c''\rangle\le0$ (Lemma~\ref{gm:lem:split}(2) for the pair $(a,c'')$ and the point $n$); hence $\langle I'',n\rangle\le\langle b,n\rangle$. By Lemma~\ref{rp:lem:inner}(3),
\[
 \bigl\|\mathcal I(a,b,\zeta\langle g_1\rangle;s)\bigr\|^2=\|I''\|^2+\|n\|^2+2\langle I'',n\rangle\le\|b\|^2+\|n\|^2+2\langle b,n\rangle=\|\zeta M_g(1)\boxplus\zeta F\|^2 .
\]
With $M=M_g(1)\subseteq F$, $\ell(F)=2m+2$, $\ell(M)=2m+1$ (Lemma~\ref{mp:lem:standard}(1) and the representations in the proof of Lemma~\ref{pl:lem:values}(2)), Lemma~\ref{gm:lem:datum}(2) and (G2) give $\|\zeta M\boxplus\zeta F\|^2=\kappa'(2m+1)+\kappa'(2m+2)+2\kappa'(2m+1)=(8m+5)\kappa'$.

\emph{The second triple.} By Lemma~\ref{pl:lem:normconst} it suffices to take $s\notin N_3$. Put $a'=\zeta\langle g_0+g_1\rangle$, $b'=\zeta M_g(0)$ and $I'=\mathcal I(b',a',c'';s)$. The points $b',a',c''$ are split by $(n,n')$. By Lemma~\ref{pl:lem:transl} (with $q_0=q_1=0$, $q_\infty=1$), $I'$ is split by $(n,n')$ and $\mathcal I(b',a',\zeta\langle g_1\rangle;s)=\mathcal I(b',a',c''\boxplus n;s)=I'\boxplus n$.

By Lemma~\ref{pl:lem:offnode}, (I1) for the enumeration $(v_0,v_1,v_2)=(1,\infty,0)$ of $N_3$ gives $\mathcal I(0,a',c'';s)=a'\boxplus c''=0$, as $a',c''$ are opposite; so (I2) gives
\[
 \|I'\|=\operatorname{dist}\bigl(\mathcal I(b',a',c'';s),\mathcal I(0,a',c'';s)\bigr)\le\operatorname{dist}(b',0)=\|b'\| .
\]
By (I3) with $y=n'$, and since $b',a',c'',I'$ are split by $(n,n')$,
\[
 -\langle I',n\rangle=\langle I',n'\rangle\ge\langle b',n'\rangle+\langle a',n'\rangle+\langle c'',n'\rangle=-\langle b',n\rangle-\langle a',n\rangle-\langle c'',n\rangle .
\]
As $a',c''$ are opposite, $\langle n,a'\rangle+\langle n,c''\rangle\le0$ (Lemma~\ref{gm:lem:split}(2) for the pair $(a',c'')$ and the point $n$); hence $\langle I',n\rangle\le\langle b',n\rangle$. By Lemma~\ref{rp:lem:inner}(3),
\[
 \bigl\|\mathcal I(b',a',\zeta\langle g_1\rangle;s)\bigr\|^2=\|I'\|^2+\|n\|^2+2\langle I',n\rangle\le\|b'\|^2+\|n\|^2+2\langle b',n\rangle=\|\zeta M_g(0)\boxplus\zeta F\|^2 .
\]
With $M'=M_g(0)=L_{m+1}(g_0)+L_m(g_1)\subseteq F$, $\ell(M')=2m+1$ (as for $M_g(1)$, with $s=0$) and $F\cap M'=M'$, Lemma~\ref{gm:lem:datum}(2) and (G2) give $\|\zeta M'\boxplus\zeta F\|^2=\kappa'(2m+1)+\kappa'(2m+2)+2\kappa'(2m+1)=(8m+5)\kappa'$.
\end{proof}

\begin{theorem}\label{pl:thm:G6}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma=\gamma_U$, $\mathrm{lam}$. Let $m\ge0$ and $\iota:\N\to\N$ an injection, and assume (D-test) at level $m$ for $(\mathfrak W',F)$, $D$, $S$, $U$. Then $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$ satisfies (G6) of Definition~\ref{gm:def:model} for every $g\in\Gamma_m$: for every $s\in\mathbb P^1(K)$ the limits $\mathcal I(\mathfrak z\langle g_0\rangle,\mathfrak zM_g(1),\mathfrak z\langle g_1\rangle;s)$ and $\mathcal I(\mathfrak zM_g(0),\mathfrak z\langle g_0+g_1\rangle,\mathfrak z\langle g_1\rangle;s)$ exist and are equal, and for $s\in\{0,1,\dots,p-1\}$
\[
 \mathcal I\bigl(\mathfrak z\langle g_0\rangle,\mathfrak zM_g(1),\mathfrak z\langle g_1\rangle;\bar s\bigr)=\mathfrak z(R_mg_0+R_mg_1)\boxplus\mathfrak zM_g(s).
\]
\end{theorem}

\begin{proof}
Let
\[
 g\in\Gamma_m,\qquad X=S^{(q)}_{\iota,g_0},\qquad Y=S^{(q)}_{\iota,g_1},\qquad r=(8m+5)\kappa.
\]
By Lemma~\ref{pl:lem:values}(1), $(X,Y)$ is jointly uniform; let $u^A=u^A(X,Y)$, $u^B=u^B(X,Y)$ and $w_s=w_s(X,Y)$. By Lemma~\ref{pl:lem:values}(2), $u^A$ and $u^B$ are the triples of (G6), and $w_s=\mathfrak z(R_mg_0+R_mg_1)\boxplus\mathfrak zM_g(s)$ for $s\in\{0,\dots,p-1\}$; by Lemma~\ref{pl:lem:values}(3), $\|w_s\|^2=r$. The limits exist for all $s\in\mathbb P^1(K)$ by Proposition~\ref{gm:prop:satproj}(2).

Fix a bundle structure on $\mathfrak W'$ as in (D-test) at level $m$, and put $\xi^A=\mathfrak J(u^A)$, $\xi^B=\mathfrak J(u^B)$ and $\xi^\circ=\operatorname{mid}(\xi^A,\xi^B)$. By Lemma~\ref{pl:lem:values}(2), Proposition~\ref{mp:inp:modpts}(a) with Lemma~\ref{mp:inp:pdig} (so $\mathfrak z$ is a Gaussian datum of level $m$ and variance $\kappa>0$) and Proposition~\ref{pl:prop:norm} for $\zeta=\mathfrak z$, and by (B2), (B3) at any $t\in\mathbb P^1(K)$,
\[
 \|\xi^A\|^2=\bigl\|\mathcal I(N_3,u^A;t)\bigr\|^2\le r,\qquad \|\xi^B\|^2=\bigl\|\mathcal I(N_3,u^B;t)\bigr\|^2\le r .
\]

\emph{The fibres at $\F_p$.} Let $s\in\{0,\dots,p-1\}$. By (B2), $\|\xi^A(\bar s)\|^2=\|\xi^A\|^2\le r$; by (D-test) for $\xi=\xi^A$, $r\le\langle\xi^A(\bar s),w_s\rangle$; and $\|w_s\|^2=r$. Lemma~\ref{pl:lem:eq} in $\mathcal P(\mathfrak W')$ and (B3) give
\[
 \mathcal I\bigl(\mathfrak z\langle g_0\rangle,\mathfrak zM_g(1),\mathfrak z\langle g_1\rangle;\bar s\bigr)=\xi^A(\bar s)=w_s=\mathfrak z(R_mg_0+R_mg_1)\boxplus\mathfrak zM_g(s).
\]

\emph{The two triples.} By (B1),
\[
 \|\xi^\circ\|^2\le\frac12(r+r)-\frac14\operatorname{dist}(\xi^A,\xi^B)^2\le r,
\]
so $\|\xi^\circ(0)\|^2\le r$ by (B2). By (D-test) for $\xi=\xi^\circ$ and $s=0$, $r\le\langle\xi^\circ(0),w_0\rangle$, and $\|w_0\|^2=r$; Lemma~\ref{pl:lem:eq} gives $\xi^\circ(0)=w_0$. Hence, by (B2) and (B1),
\[
 r=\|w_0\|^2=\|\xi^\circ(0)\|^2=\|\xi^\circ\|^2\le\tfrac12\bigl(\|\xi^A\|^2+\|\xi^B\|^2\bigr)-\tfrac14\operatorname{dist}(\xi^A,\xi^B)^2\le r-\tfrac14\operatorname{dist}(\xi^A,\xi^B)^2 ,
\]
so $\operatorname{dist}(\xi^A,\xi^B)=0$ and $\xi^A=\xi^B$. By (B3), for every $s\in\mathbb P^1(K)$,
\[
 \mathcal I\bigl(\mathfrak z\langle g_0\rangle,\mathfrak zM_g(1),\mathfrak z\langle g_1\rangle;s\bigr)=\xi^A(s)=\xi^B(s)=\mathcal I\bigl(\mathfrak zM_g(0),\mathfrak z\langle g_0+g_1\rangle,\mathfrak z\langle g_1\rangle;s\bigr).
\]
\end{proof}

The proof uses (D-test) only for $\xi=\mathfrak J(u^A)$ (all $s$) and $\xi=\operatorname{mid}(\mathfrak J(u^A),\mathfrak J(u^B))$ ($s=0$), and only for the pairs $(X,Y)=(S^{(q)}_{\iota,g_0},S^{(q)}_{\iota,g_1})$. It uses (DS) only through Proposition~\ref{mp:inp:modpts}(a), $\kappa>0$ and the definition of the module points; the density of $(\mathfrak W',F)$ and the bound $\gamma\le\mathrm{lam}$ enter only through Proposition~\ref{mp:inp:modpts}(a) and Proposition~\ref{mp:inp:fgub}.

\begin{corollary}\label{pl:cor:G6}
Let $n\ge1$. Assume (DS) and (D-test) at every level $o<n$ for $(\mathfrak W',F)$, $D$, $S$, $U$. Then for every $o<n$, every injection $\iota$ and every $g\in\Gamma_o$, $\mathfrak z_{o,\iota}=\mathfrak z_{\gamma,\mathrm{lam},o,\iota}$ satisfies (G6). This is the form in which (G6) for the points $\mathfrak z_{o,\iota}$ enters the proof of Corollary~\ref{mp:cor:Dmodel}, whose hypotheses are (DS) and (D-test) at the levels $o<n$.
\end{corollary}

\begin{proof}
Theorem~\ref{pl:thm:G6} for $m=o$ and $\iota$.
\end{proof}

\begin{remark}\label{pl:rem:bundle}
In \cite{AAC} every filtered space $\mathcal M$ over $K$ carries a bundle structure: $\mathfrak B$ is the space of points of the lattice of families $(T_s)_{s\in\mathbb P^1(K)}$ of subspaces of $W$ which are approximated, uniformly in $s$, by the evaluations at $\operatorname{Fr}^{-D}(s)$ of graded systems of modules over $K[X,Y]$ (of the kind of the modules $B_n(\mathfrak d,d)$ of \S\ref{gm:sss:sat}), with the length defined as the limit of the suitably normalized lengths of these systems; the fibre at $s$ is evaluation at $s$, which preserves length (compare Lemma~\ref{gm:lem:satur}(3)), and this gives (B2); (B1) is the midpoint inequality \eqref{rp:eq:CN} at $z=0$ in that space of points; and $\mathfrak J(u)$ is the limit of the families of the finite interpolations of $p^D\cdot u^{[D]}$, scaled by $p^{-D}$, whose fibres converge to $\mathcal I(N_3,u;s)$ at every $s$, which gives (B3).

With this structure the equality $\mathfrak J(u^A)=\mathfrak J(u^B)$ shown in the proof of Theorem~\ref{pl:thm:G6} is the form in which (G6) is stated in \cite{AAC}. The construction is stated as Proposition~\ref{jt:inp:jet}; (B1)--(B5) follow from it by Corollary~\ref{jt:cor:reg}; Theorem~\ref{pl:thm:G6} uses only (B1)--(B3).
\end{remark}

\emph{The test inequality from interval weights.} In the rest of this subsection, we derive (D-test) from relations at the weights of single intervals. Besides (DS) we use Proposition~\ref{ex:inp:dcone}, so that the joint cones of Lemma~\ref{mp:lem:flatE} and the shift relations of Lemma~\ref{mp:lem:rel} are available. For a weight function $\gamma'$ supported in $U_p$ and uniform $E:\Omega_0\to\Z/q\Z$ put
\[
 x_{\gamma'}(E)=G^{m+1}_{\gamma',m+1}(E),\qquad y_{\gamma'}(E)=G^{m+1}_{\gamma',m}(E),
\]
and let $u^A_{\gamma'}(X,Y)$, $u^B_{\gamma'}(X,Y)$ and $w_{s,\gamma'}(X,Y)$ be defined as in Definition~\ref{pl:def:triples} with $x_{\gamma'},y_{\gamma'}$ in place of $x,y$; so $x=x_{\gamma_U}$, $u^A=u^A_{\gamma_U}$, $u^B=u^B_{\gamma_U}$ and $w_s=w_{s,\gamma_U}$.

A pair $(\eta,l)$ of reals is an \emph{interval pair} if $0<\eta<\frac14$, $2\le l$ and $2l\le p$. For an interval pair let $I_{\eta,l}=(\mathrm{lo}_{\eta,l},\mathrm{hi}_{\eta,l})$ and $h(\eta)$ be as in \eqref{iv:eq:width}, with $\mathrm{lo}_{\eta,l}=l(1-\frac\eta4)$, $\mathrm{hi}_{\eta,l}=l(1+\frac\eta2)$ and $h(\eta)=\log(\mathrm{hi}_{\eta,l}/\mathrm{lo}_{\eta,l})$, and put
\[
 \gamma^\flat_{\eta,l}=\mathrm{lo}_{\eta,l}\cdot\mathbb 1_{I_{\eta,l}} .
\]
If $I_{\eta,l}\subseteq U_p$, then $\gamma^\flat_{\eta,l}$ is a weight function supported in $U_p$ and
\begin{equation}\label{pl:eq:kflat}
 \kappa\bigl(\gamma^\flat_{\eta,l},\gamma^\flat_{\eta,l}\bigr)=\mathrm{lo}_{\eta,l}^2\int_{\mathrm{lo}_{\eta,l}}^{\mathrm{hi}_{\eta,l}}\frac{d\mu}\mu=\mathrm{lo}_{\eta,l}^2\,h(\eta).
\end{equation}
If $I_{\eta,l}\subseteq U$, then $\gamma^\flat_{\eta,l}\le\gamma_U$, as $\gamma_U(\mu)=\mu>\mathrm{lo}_{\eta,l}$ on $I_{\eta,l}$.

\begin{definition}\label{pl:def:reg}
A bundle structure on a filtered space $\mathcal M$ over $K$ (Definition~\ref{pl:def:bundle}) is \emph{regular} if for $\xi,\xi',\xi''\in\mathfrak B$ and $s\in\mathbb P^1(K)$:
\begin{enumerate}
\item[(B4)] $\langle\xi,\xi'\rangle\le\langle\xi(s),\xi'(s)\rangle$;
\item[(B5)] $\frac12\langle\xi'',\xi\rangle+\frac12\langle\xi'',\xi'\rangle\le\langle\xi'',\operatorname{mid}(\xi,\xi')\rangle$.
\end{enumerate}
\end{definition}

\begin{definition}[Hypothesis (D-int)]\label{pl:def:int}
The hypothesis \emph{(D-int) at level $m$} for $(\mathfrak W',F)$, $D$, $S$ and $U$ is: there is a regular bundle structure on $\mathfrak W'$ such that for every jointly uniform $(X,Y):\Omega_0\to R_m^2$ and every interval pair $(\eta,l)$ with $I_{\eta,l}\subseteq U$, with $\gamma^\flat=\gamma^\flat_{\eta,l}$, $u^A_\flat=u^A_{\gamma^\flat}(X,Y)$, $u^B_\flat=u^B_{\gamma^\flat}(X,Y)$, $u^A=u^A(X,Y)$ and $u^B=u^B(X,Y)$:
\begin{enumerate}
\item[(IM)] $\|\mathfrak J(u^A_\flat)\|^2\le\langle\mathfrak J(u^A_\flat),\mathfrak J(u^A)\rangle$ and $\|\mathfrak J(u^B_\flat)\|^2\le\langle\mathfrak J(u^B_\flat),\mathfrak J(u^B)\rangle$;
\item[(IE)] $\mathfrak J(u^A_\flat)=\mathfrak J(u^B_\flat)$;
\item[(IF)] $\operatorname{dist}\bigl(\mathcal I(N_3,u^A_\flat;\bar s),\,w_{s,\gamma^\flat}(X,Y)\bigr)^2\le2(\eta l)^2h(\eta)$ for $s\in\{0,1,\dots,p-1\}$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{pl:lem:wcalc}
Let $(X,Y):\Omega_0\to R_m^2$ be jointly uniform, $s\in\{0,1,\dots,p-1\}$, and write $w_{\gamma'}=w_{s,\gamma'}(X,Y)$ for weight functions $\gamma'$ supported in $U_p$. For such $\gamma',\gamma'',\gamma_1,\dots,\gamma_r$ and every point $v$ of $\mathfrak W'$:
\begin{enumerate}
\item $\langle w_{\gamma'},w_{\gamma''}\rangle=(8m+5)\kappa(\gamma',\gamma'')$ and $\operatorname{dist}(w_{\gamma'},w_{\gamma''})^2=(8m+5)\int(\gamma'-\gamma'')^2\,dm_p$;
\item $w_{\gamma'+\gamma''}=w_{\gamma'}\boxplus w_{\gamma''}$;
\item $\sum_{i=1}^r\langle v,w_{\gamma_i}\rangle\le\langle v,w_{\gamma_1+\dots+\gamma_r}\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $A=X+sY$. The pair $(A,Y)$ is a bijective image of $(X,Y)$, hence jointly uniform, and $A$, $Y$ are uniform. Lemma~\ref{mp:lem:rel}(3) with $n=m+1$, $i=j=n$, $e=0$ and $\chi=s$, for the pair $(X,Y)$, gives $x_{\gamma'}(A)\boxplus x_{\gamma'}(Y)=x_{\gamma'}(X)\boxplus x_{\gamma'}(Y)$.

The points $x_{\gamma'}(A)$ and $x_{\gamma'}(Y),y_{\gamma'}(Y)$ lie in the cones $\mathcal K^\circ_A$ and $\mathcal K^\circ_Y$ of Proposition~\ref{ex:prop:one}(2) (written $\mathcal K_A$, $\mathcal K_Y$ there), which are flat.

By Lemma~\ref{mp:lem:flatE}(2) for the family $(A,Y)$ and Lemma~\ref{rp:lem:inner}(2),
\[
 w_{\gamma'}=\bigl(x_{\gamma'}(A)\boxplus x_{\gamma'}(Y)\bigr)\boxplus\bigl(x_{\gamma'}(A)\boxplus y_{\gamma'}(Y)\bigr)=a_{\gamma'}\boxplus b_{\gamma'},
\]
with $a_{\gamma'}=2\cdot x_{\gamma'}(A)\in\mathcal K^\circ_A$ and $b_{\gamma'}=x_{\gamma'}(Y)\boxplus y_{\gamma'}(Y)\in\mathcal K^\circ_Y$.
By Lemma~\ref{mp:lem:flatE}(2), the flatness of $\mathcal K^\circ_Y$, Lemma~\ref{rp:lem:inner}(1) and (S6) for the uniform $A$, $Y$ (recall $G^{m+1}_{\gamma',j}(E)=Z^j_{\gamma'}(E^{[j]})$), with $\kappa'=\kappa(\gamma',\gamma'')$,
\[
\begin{aligned}
 \langle w_{\gamma'},w_{\gamma''}\rangle&=\langle a_{\gamma'},a_{\gamma''}\rangle+\langle b_{\gamma'},b_{\gamma''}\rangle\\
 &=4\langle x_{\gamma'}(A),x_{\gamma''}(A)\rangle+\langle x_{\gamma'}(Y),x_{\gamma''}(Y)\rangle+\langle x_{\gamma'}(Y),y_{\gamma''}(Y)\rangle\\
 &\qquad+\langle y_{\gamma'}(Y),x_{\gamma''}(Y)\rangle+\langle y_{\gamma'}(Y),y_{\gamma''}(Y)\rangle\\
 &=\bigl(4(m+1)+(m+1)+m+m+m\bigr)\kappa'=(8m+5)\kappa(\gamma',\gamma'').
\end{aligned}
\]
As $\gamma',\gamma''$ are bounded on $[1,p)$ and $m_p$ is finite,
\[
\begin{aligned}
 \operatorname{dist}(w_{\gamma'},w_{\gamma''})^2&=\|w_{\gamma'}\|^2+\|w_{\gamma''}\|^2-2\langle w_{\gamma'},w_{\gamma''}\rangle\\
 &=(8m+5)\bigl(\kappa(\gamma',\gamma')+\kappa(\gamma'',\gamma'')-2\kappa(\gamma',\gamma'')\bigr)=(8m+5)\int(\gamma'-\gamma'')^2\,dm_p .
\end{aligned}
\]

(2) $\gamma'+\gamma''$ is a weight function supported in $U_p$. Let
\[
 \begin{gathered}
 a=w_{\gamma'},\qquad b=w_{\gamma''},\qquad w=w_{\gamma'+\gamma''},\\
 r=(8m+5)\kappa(\gamma'+\gamma'',\gamma'+\gamma'').
 \end{gathered}
\]
By (1), Lemma~\ref{rp:lem:inner}(3) and the bilinearity of $\kappa$,
\[
\begin{aligned}
 \|a\boxplus b\|^2&=\|a\|^2+\|b\|^2+2\langle a,b\rangle=r=\|w\|^2,\\
 \langle w,a\boxplus b\rangle&\ge\langle w,a\rangle+\langle w,b\rangle=(8m+5)\bigl(\kappa(\gamma'+\gamma'',\gamma')+\kappa(\gamma'+\gamma'',\gamma'')\bigr)=r .
\end{aligned}
\]
Lemma~\ref{pl:lem:eq} in $\mathcal P(\mathfrak W')$ gives $w=a\boxplus b$.

(3) Induction on $r$. For $r=0$ the sum $\gamma_1+\dots+\gamma_r$ is the weight $\gamma'=0$; then $\|w_{\gamma'}\|^2=0$ by (1), so $w_{\gamma'}=0$ and $\langle v,w_{\gamma'}\rangle=0$ (Lemma~\ref{rp:lem:metric}(5)). For $r\ge1$, by (2) and Lemma~\ref{rp:lem:inner}(3), with $\gamma_{<r}=\gamma_1+\dots+\gamma_{r-1}$,
\[
 \langle v,w_{\gamma_{<r}+\gamma_r}\rangle=\langle v,w_{\gamma_{<r}}\boxplus w_{\gamma_r}\rangle\ge\langle v,w_{\gamma_{<r}}\rangle+\langle v,w_{\gamma_r}\rangle\ge\sum_{i=1}^r\langle v,w_{\gamma_i}\rangle .
\]
\end{proof}

\begin{lemma}[Approximation by interval weights]\label{pl:lem:approx}
Let $U\subseteq U_p$ be open and $\varepsilon>0$. There are $\eta\in(0,\varepsilon)$ and a finite set $\Lambda\subset\R$ such that $(\eta,l)$ is an interval pair with $I_{\eta,l}\subseteq U$ for every $l\in\Lambda$, the intervals $I_{\eta,l}$ $(l\in\Lambda)$ are pairwise disjoint, and, with $\gamma_\Lambda=\sum_{l\in\Lambda}\gamma^\flat_{\eta,l}$,
\[
 \int\bigl(\gamma_U-\gamma_\Lambda\bigr)^2\,dm_p<\varepsilon .
\]
\end{lemma}

\begin{proof}
Let $\lambda$ be Lebesgue measure. $U$ is the disjoint union of its components, countably many open intervals $J_i=(\alpha_i,\beta_i)\subseteq(2,\frac p2)$ $(i\in\mathcal T\subseteq\N)$, with $\sum_i\lambda(J_i)=\lambda(U)\le\frac p2$. Choose a finite $N\subseteq\mathcal T$ with $\sum_{i\notin N}\lambda(J_i)<\varepsilon/p$, and $\eta$ with
\[
 0<\eta<\min\Bigl(\varepsilon,\ \frac14,\ \frac{\varepsilon}{p^2(|N|+\log p+1)}\Bigr).
\]
Put $\rho=\frac{1+\eta/2}{1-\eta/4}$, so $\rho-1=\frac{3\eta/4}{1-\eta/4}\le\eta$, and for $k\in\N$ put $a_k=2\rho^k$ and $l_k=a_k/(1-\frac\eta4)$. Then $\mathrm{lo}_{\eta,l_k}=a_k$, $\mathrm{hi}_{\eta,l_k}=a_k\rho=a_{k+1}$, so $I_{\eta,l_k}=(a_k,a_{k+1})$.

Let $\Lambda=\{l_k:\ (a_k,a_{k+1})\subseteq U\}$; it is finite, as $a_k\to\infty$ and $U$ is bounded. For $l_k\in\Lambda$: $l_k>a_k\ge2$, and $l_k<l_k(1+\frac\eta2)=a_{k+1}\le\frac p2$; so $(\eta,l_k)$ is an interval pair. The intervals $(a_k,a_{k+1})$ are pairwise disjoint.

Put $f=\gamma_U-\gamma_\Lambda$; it vanishes outside $U$. Let $\delta=\frac p2\eta$. \[
 \mu\in(a_k,a_{k+1})\cap(2,\frac p2) \Longrightarrow a_k<\frac p2,\quad a_{k+1}-a_k=a_k(\rho-1)<\delta.
\]
On $(a_k,a_{k+1})$ with $l_k\in\Lambda$, $0<f(\mu)=\mu-a_k<\delta$. Let $B$ be the set of $\mu\in U$ lying in no $(a_k,a_{k+1})$ with $l_k\in\Lambda$; there $f(\mu)=\mu$.

Every $\mu>2$ which is not some $a_k$ lies in some $(a_k,a_{k+1})$, and the points $a_k$ form a null set. Let
\[
 \mu\in B\cap J_i,\qquad i\in N,\qquad \mu\notin\{a_k\},\qquad \mu\in(a_k,a_{k+1})\not\subseteq U.
\]
As $(a_k,a_{k+1})\not\subseteq J_i$, either $a_k<\alpha_i$, and then $\mu<a_{k+1}<a_k+\delta<\alpha_i+\delta$, or $a_{k+1}>\beta_i$, and then $\mu>a_k>a_{k+1}-\delta>\beta_i-\delta$. Hence
\[
 \lambda(B)\le\sum_{i\notin N}\lambda(J_i)+\sum_{i\in N}2\delta<\frac\varepsilon p+|N|p\eta .
\]
As $m_p=\mu^{-1}d\mu$ on $[1,p)$, $m_p(U)\le\log p$ and $\mu\le\frac p2$ on $U$,
\[
 \int f^2\,dm_p\le\delta^2m_p(U)+\int_B\mu\,d\mu\le\frac{p^2\eta^2}4\log p+\frac p2\Bigl(\frac\varepsilon p+|N|p\eta\Bigr)\le\frac\varepsilon2+p^2\eta\,\frac{\log p+|N|}2<\frac\varepsilon2+\frac\varepsilon2 .
\]
\end{proof}

\begin{lemma}\label{pl:lem:intnum}
Let $(\eta,l)$ be an interval pair, $\kappa^\flat=\mathrm{lo}_{\eta,l}^2h(\eta)$, $\delta=(2(\eta l)^2h(\eta))^{1/2}$, and $0<t\le1$ with $\eta\le t^2$. Then $\kappa^\flat\ge\frac\eta2>0$, $\delta^2\le8t\kappa^\flat$ and $\delta\le4t\kappa^\flat$.
\end{lemma}

\begin{proof}
For $0\le x\le1$, $\log(1+x)\ge x-\frac{x^2}2$ and $-\log(1-x)\ge x$; so $h(\eta)\ge\frac\eta2-\frac{\eta^2}8+\frac\eta4\ge\frac\eta2$. As $\eta<\frac14$ and $l\ge2$: $\mathrm{lo}_{\eta,l}\ge\frac{15}{16}l\ge\frac l2$ and $\mathrm{lo}_{\eta,l}\ge1$. Hence $\kappa^\flat\ge h(\eta)\ge\frac\eta2$ and
\[
 \delta^2=2\eta^2l^2h(\eta)\le8\eta^2\mathrm{lo}_{\eta,l}^2h(\eta)=8\eta^2\kappa^\flat .
\]
As $\eta\le t^2\le t\le1$, $\eta^2\le t$, so $\delta^2\le8t\kappa^\flat$; and $\eta^2\le t^2\eta\le2t^2\kappa^\flat$, so $\delta^2\le16t^2(\kappa^\flat)^2$.
\end{proof}

\begin{lemma}\label{pl:lem:interval}
Fix a regular bundle structure on $\mathfrak W'$. Let $(X,Y):\Omega_0\to R_m^2$ be jointly uniform, $s\in\{0,1,\dots,p-1\}$, $(\eta,l)$ an interval pair with $I_{\eta,l}\subseteq U_p$, $\gamma^\flat=\gamma^\flat_{\eta,l}$, $u^A_\flat=u^A_{\gamma^\flat}(X,Y)$, and $\xi\in\mathfrak B$ with $\|\mathfrak J(u^A_\flat)\|^2\le\langle\mathfrak J(u^A_\flat),\xi\rangle$. Assume (IF) of Definition~\ref{pl:def:int} for $(X,Y)$, $(\eta,l)$ and $s$.

Then for $0<t\le1$ with $\eta\le t^2$, with $\kappa^\flat=\kappa(\gamma^\flat,\gamma^\flat)$,
\[
 \bigl(8m+5-(12\|\xi\|+8)t\bigr)\kappa^\flat\le\bigl\langle\xi(\bar s),\,w_{s,\gamma^\flat}(X,Y)\bigr\rangle .
\]
\end{lemma}

\begin{proof}
Put
\[
 \begin{gathered}
 \tau=\mathfrak J(u^A_\flat)(\bar s),\qquad v=\xi(\bar s),\qquad y=w_{s,\gamma^\flat}(X,Y),\\
 \delta=(2(\eta l)^2h(\eta))^{1/2}.
 \end{gathered}
\]
By (B3), $\tau=\mathcal I(N_3,u^A_\flat;\bar s)$, so $\operatorname{dist}(\tau,y)\le\delta$ by (IF). By (B2), $\|\tau\|=\|\mathfrak J(u^A_\flat)\|$ and $\|v\|=\|\xi\|$; by (B4),
\[
 \|\tau\|^2\le\langle\mathfrak J(u^A_\flat),\xi\rangle\le\langle\tau,v\rangle\le\|\tau\|\,\|v\|
\]
(Lemma~\ref{ia:lem:metric}(1)), so $\|\tau\|\le\|v\|$. By Lemma~\ref{ia:lem:metric}(5) and $\|y\|\le\|\tau\|+\delta$,
\[
 \langle v,y\rangle\ge\langle v,\tau\rangle-\|v\|\delta\ge\|\tau\|^2-\|v\|\delta\ge\|y\|^2-2\|\tau\|\delta-\delta^2-\|v\|\delta\ge\|y\|^2-3\|v\|\delta-\delta^2 .
\]
By Lemma~\ref{pl:lem:wcalc}(1), $\|y\|^2=(8m+5)\kappa^\flat$; by \eqref{pl:eq:kflat} and Lemma~\ref{pl:lem:intnum}, $\delta\le4t\kappa^\flat$ and $\delta^2\le8t\kappa^\flat$. Hence $\langle v,y\rangle\ge(8m+5)\kappa^\flat-12\|\xi\|t\kappa^\flat-8t\kappa^\flat$.
\end{proof}

\begin{proposition}\label{pl:prop:test}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma=\gamma_U$, $\mathrm{lam}$, and (D-int) at level $m$ for $(\mathfrak W',F)$, $D$, $S$, $U$. Then (D-test) holds at level $m$ for $(\mathfrak W',F)$, $D$, $S$, $U$, with the bundle structure of (D-int).
\end{proposition}

\begin{proof}
Fix a regular bundle structure as in (D-int), a jointly uniform $(X,Y):\Omega_0\to R_m^2$ and $s\in\{0,1,\dots,p-1\}$; write $u^A_\flat(\eta,l)=u^A_{\gamma^\flat_{\eta,l}}(X,Y)$, and similarly $u^B_\flat(\eta,l)$.

\emph{Step 1.} For $\xi\in\{\mathfrak J(u^A),\mathfrak J(u^B),\operatorname{mid}(\mathfrak J(u^A),\mathfrak J(u^B))\}$ and every interval pair $(\eta,l)$ with $I_{\eta,l}\subseteq U$,
\begin{equation}\label{pl:eq:itest}
 \|\mathfrak J(u^A_\flat(\eta,l))\|^2\le\langle\mathfrak J(u^A_\flat(\eta,l)),\xi\rangle .
\end{equation}
For $\xi=\mathfrak J(u^A)$ this is (IM). For $\xi=\mathfrak J(u^B)$ it follows from (IM) for $u^B$ and (IE). For the midpoint, (B5) and the two previous cases give $\langle\mathfrak J(u^A_\flat),\operatorname{mid}(\mathfrak J(u^A),\mathfrak J(u^B))\rangle\ge\frac12\|\mathfrak J(u^A_\flat)\|^2+\frac12\|\mathfrak J(u^A_\flat)\|^2$.

\emph{Step 2.} Let $\xi\in\mathfrak B$ satisfy \eqref{pl:eq:itest} for every interval pair with $I_{\eta,l}\subseteq U$. Put
\[
 \begin{gathered}
 v=\xi(\bar s),\qquad w=w_s(X,Y)=w_{s,\gamma_U}(X,Y),\qquad C=12\|\xi\|+8,\\
 C'=8m+5+C.
 \end{gathered}
\]
Let $0<t\le1$, and take $\eta$, $\Lambda$ as in Lemma~\ref{pl:lem:approx} for $\varepsilon=t^2$; put $w'=w_{s,\gamma_\Lambda}(X,Y)$ and $\kappa_l=\kappa(\gamma^\flat_{\eta,l},\gamma^\flat_{\eta,l})$ $(l\in\Lambda)$.

As the intervals $I_{\eta,l}$ $(l\in\Lambda)$ are disjoint and contained in $U$, $\gamma_\Lambda$ is a weight function supported in $U_p$, and $\kappa(\gamma_\Lambda,\gamma_\Lambda)=\sum_{l\in\Lambda}\kappa_l$. By Lemma~\ref{pl:lem:wcalc}(1) and Lemma~\ref{pl:lem:approx},
\[
 \operatorname{dist}(w',w)^2=(8m+5)\int(\gamma_\Lambda-\gamma_U)^2\,dm_p<(8m+5)t^2,\qquad\text{so}\quad\operatorname{dist}(w',w)\le(8m+5)t\le C't .
\]
For $l\in\Lambda$, $(\eta,l)$ is an interval pair with $I_{\eta,l}\subseteq U$ and $\eta<t^2$; by \eqref{pl:eq:itest}, (IF) and Lemma~\ref{pl:lem:interval}, $(8m+5-Ct)\kappa_l\le\langle v,w_{s,\gamma^\flat_{\eta,l}}(X,Y)\rangle$. Summing over $\Lambda$ and using Lemma~\ref{pl:lem:wcalc}(3) and (1),
\[
 \Bigl(1-\frac{Ct}{8m+5}\Bigr)\|w'\|^2=(8m+5-Ct)\sum_{l\in\Lambda}\kappa_l\le\sum_{l\in\Lambda}\langle v,w_{s,\gamma^\flat_{\eta,l}}(X,Y)\rangle\le\langle v,w'\rangle ;
\]
as $\frac{Ct}{8m+5}\le C't$, $(1-C't)\|w'\|^2\le\langle v,w'\rangle$.

\emph{Step 3.} For $t=t_k=\frac1{k+1}$ let $w'_k$ be the point $w'$ of Step~2. Then $\operatorname{dist}(w'_k,w)\le C't_k\to0$, so $\|w'_k\|\to\|w\|$, and $\langle v,w'_k\rangle\to\langle v,w\rangle$ by Lemma~\ref{ia:lem:metric}(5). Letting $k\to\infty$ in $(1-C't_k)\|w'_k\|^2\le\langle v,w'_k\rangle$ and using Lemma~\ref{pl:lem:wcalc}(1),
\[
 (8m+5)\kappa(\gamma_U,\gamma_U)=\|w\|^2\le\langle v,w\rangle=\bigl\langle\xi(\bar s),w_s(X,Y)\bigr\rangle .
\]
By Step~1 this applies to the three elements $\xi$ of Definition~\ref{pl:def:test}.
\end{proof}

\begin{proposition}[Interval relations for the data at $P$]\label{pl:inp:int}
Let $(P,\tau)\in\mathcal S$ with $p=P\ge7$, let $(\mathfrak W'_P,F'_P)$ and $D_P$ be the data of Proposition~\ref{mp:inp:datum}, and $U=U_{\rm int}$. Then the Gaussian datum $S_P$ on $D_P$ of Proposition~\ref{mp:inp:datum} can be chosen such that (D-int) (Definition~\ref{pl:def:int}) holds at every level $m\ge0$ for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$ and $U$.
\end{proposition}
\begin{proof}This is Proposition~\ref{gv:prop:int}, with $S_P$ as in Proposition~\ref{dg:prop:datum} and the regular bundle structure of Corollary~\ref{jt:cor:reg}.\end{proof}
We fix such a choice of $S_P$ at every $(P,\tau)\in\mathcal S$; below, $S_P$ denotes it. (In \cite{AAC}, a Gaussian datum with (D-int) is constructed for $p\ge7$; the other properties of $S_P$ used in this section and in \S\S\ref{mp:ss:datum}--\ref{ex:ss:flat} hold for every Gaussian datum on $D_P$.)

\begin{proposition}[The test inequality for the data at $P$]\label{pl:inp:test}
Let $(P,\tau)\in\mathcal S$ with $p=P\ge7$, and let $(\mathfrak W'_P,F'_P)$, $D_P$ be the data of Proposition~\ref{mp:inp:datum}, $S_P$ the Gaussian datum fixed after Proposition~\ref{pl:inp:int}, and $U=U_{\rm int}$. Then (D-test) holds at every level $m\ge0$ for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$ and $U$.
\end{proposition}

\begin{proof}
As in Remark~\ref{mp:rem:effect} (Propositions~\ref{ob:prop:core} and~\ref{ob:prop:weight}), (DS) holds for $D_P$, $S_P$, $\gamma=\gamma_{\rm int}=\gamma_{U_{\rm int}}$ and $\mathrm{lam}=\lambda$. Proposition~\ref{pl:prop:test} at each level $m\ge0$, with Proposition~\ref{pl:inp:int}, gives the assertion.
\end{proof}

\begin{remark}\label{pl:rem:test}
We do not derive (D-int) from the conditions (S1)--(S7) of Definition~\ref{mp:def:datum}: these relate the points $Z^j_\gamma(E)$ to each other through the shift relation (S4), to the digit sums through (S5), and to partition points and Gram numbers through (S6), (S7), but none of them involves the interpolation $\mathcal I$ or the bundle structure.

In \cite{AAC} the three parts of (D-int) have the following sources. Regularity: (B4) holds since the fibre maps of the bundle space of Remark~\ref{pl:rem:bundle} do not decrease the product, and (B5) since $\operatorname{mid}(\xi,\xi')=\frac12\cdot(\xi\boxplus\xi')$ in that space of points, with the calculus of Lemma~\ref{rp:lem:inner}(1),(3) there. (IM) holds for every Gaussian datum and all weight functions $\gamma'\le\gamma''$ supported in $U_p$ in place of $\gamma^\flat\le\gamma_U$: the triples of $\gamma''$ are the sums of the triples of $\gamma'$ and of $\gamma''-\gamma'$, which split them, and the inequality is derived from the construction of $\mathfrak J$. (IE) and (IF) are derived from a ladder on $D$ with width $\eta$ and parameter $l$ (Definition~\ref{iv:def:ladder}; such ladders exist for every interval pair, Remark~\ref{sa:rem:ladder}) and from the identity $Z^j_{\mathbb 1_{I_{\eta,l}}}=L_j$ $(j\in\N)$ of the construction of $S$ for $I_{\eta,l}\subseteq U_p$ (the identity omitted from Definition~\ref{mp:def:datum}, see the remark after it); by this identity and the homogeneity $Z^j_{c\gamma'}=c\cdot Z^j_{\gamma'}$ $(c\ge0)$ of the points of $S$, $x_{\gamma^\flat}=\mathrm{lo}_{\eta,l}\cdot L_{m+1}$ and $y_{\gamma^\flat}=\mathrm{lo}_{\eta,l}\cdot L_m^\uparrow$, and the step relation (L7) of the ladder gives (IE) and (IF) for these points. (IM) is proved for every Gaussian datum in Proposition~\ref{gv:prop:IM}; (IE) and (IF) are derived in Proposition~\ref{gv:prop:int} from the ladder identity and the relation for lines of ladder points (Propositions~\ref{gx:prop:std}, \ref{gw:prop:line} and~\ref{gv:inp:line}).
\end{remark}

\section{Flat cones and the realization identities of a Gaussian datum}\label{ex:ss:flat}
\sectionopening{We prove, for the functor built from the module points of a Gaussian datum (\S\ref{mp:ss:datum}), the parts of (R1) listed in Proposition~\ref{rp:prop:data}(3), with $\kappa_1=\kappa_1(\gamma)$ and $l_1=\mathrm{lam}$ (Proposition~\ref{ex:prop:R1}); with Proposition~\ref{ob:prop:weight} this gives Lemma~\ref{sg:inp:calc} (Corollary~\ref{ex:cor:calc}). We also prove the flatness and normality (G3) of Definition~\ref{gm:def:model} for the module points (Proposition~\ref{ex:prop:G3}), which enters the proof of Theorem~\ref{mp:thm:model}. In \S\ref{ex:sss:dom} we introduce points measurable with respect to a variable, a calculus of partition points (Definition~\ref{ex:def:pcalc}), which every filtered space with partition points has up to the independence rule (PC3) (Proposition~\ref{ex:inp:pcalc}), and a domination relation between families of points, and prove its rules (Lemma~\ref{ex:lem:dom}); in \S\ref{ex:sss:cone} we prove the flatness, normality and domination properties of the points of a Gaussian datum (Proposition~\ref{ex:inp:cone}); in \S\ref{ex:sss:R1} we prove the realization identities; in \S\ref{ex:sss:G3} we prove (G3). We use the points, $\boxplus$, $\langle\cdot,\cdot\rangle$ and the calculus of Lemma~\ref{rp:lem:inner} (\S\ref{rp:sss:points}), the flat sets, opposite and split points of \S\S\ref{gm:sss:model}, \ref{gm:sss:line}, \ref{gm:sss:functor} (Lemmas~\ref{gm:lem:datum}, \ref{gm:lem:split}, \ref{gm:lem:flat}), and the notation of \S\ref{mp:sss:defs}. We also use the families of partitions of \S\ref{md:sss:fdata} and the homogeneity of $(\Omega_0,\mathcal G)$ (Lemma~\ref{md:lem:hom}). We use the cells of opposite pairs (Proposition~\ref{op:prop:cells}), the independence rule (PC3) of dense spaces (Proposition~\ref{id:prop:pc3}), the orthogonality of Corollary~\ref{id:cor:orth} and the splitting of supported points by factor pairs (Lemma~\ref{fb:lem:fpair}, Proposition~\ref{fb:prop:factor}). Proposition~\ref{ex:inp:dcone} follows from the jet structures of Proposition~\ref{jt:inp:jet} (Propositions~\ref{dc:inp:gen}, \ref{dc:inp:rep}, \ref{dc:prop:a} and \S\ref{st:sss:stein}); the replication of digits (Proposition~\ref{dc:inp:rep}) is proved in \S\ref{gr:sss:rep}; the generation of weight families (Proposition~\ref{dc:inp:gen}) is proved in \S\ref{gn:sss:gen} from the interpolation formula at constant weights (Proposition~\ref{gn:inp:interp}), and the latter in \S\ref{gi:sss:interp} from Proposition~\ref{jt:inp:jet}, through the jets of systems dominated by an extremal system (Proposition~\ref{gi:inp:jet}).}

\subsection{Measurable points and domination}\label{ex:sss:dom}
We define measurable and centred points, a calculus of partition points and the domination of families of points, and we prove the normality of shifts along an opposite pair from its cells (Lemmas~\ref{ex:lem:jlaw}, \ref{ex:lem:normal}, Proposition~\ref{op:prop:cells}), the norm and distance formulas of partition points (Lemma~\ref{ex:lem:entropy}), the rules (PC1), (PC2), (PC4) of the calculus from (P1), (P2), (P4) of Definition~\ref{mp:def:pspace}, and (PC3) for dense spaces (Lemma~\ref{ex:inp:indep}, Proposition~\ref{ex:inp:pcalc}), and the rules of domination (Lemma~\ref{ex:lem:dom}), using the probability space $\Omega_0$ and the group $\mathcal G$ of \S\ref{mp:sss:defs}.

Let $(\mathfrak W,F)$ be a filtered space with partition points (Definition~\ref{mp:def:pspace}). \emph{Variables} are maps $Z:\Omega_0\to\Delta$ to finite sets depending on a finite set of factors; $h\cdot Z=Z\circ h^{-1}$ for $h\in\mathcal G$; $(Z,Z')$ is the pair, and $H(Z)=-\sum_c\Pr(Z=c)\log\Pr(Z=c)$. A point $y$ of $\mathfrak W$ is \emph{invariant} if $h\cdot y=y$ for all $h\in\mathcal G$.

\begin{definition}\label{ex:def:meas}
Let $Z$ be a variable. A point $y$ of $\mathfrak W$ is \emph{measurable with respect to $Z$} if $h\cdot y=y$ for every $h\in\mathcal G$ with $h\cdot Z=Z$. A point $x$ is \emph{centred} if $\langle x,y\rangle\le0$ for every invariant point $y$. For $\varrho\ge0$ put $\eta_\varrho(Z)=\varrho\cdot\eta(Z)$.
\end{definition}

On a core (Definition~\ref{rp:def:core}) this is the measurability of (R1). By (S2) of Definition~\ref{mp:def:datum}, the points $Z^j_\gamma(E)$ of a Gaussian datum are centred.

By Proposition~\ref{op:prop:cells}, every pair $(n^+,n^-)$ of opposite points of a filtered space over $K$ carries a map $C$ such that $(n^+,n^-,C)$ is a torus datum (Definition~\ref{rp:def:torus}).

\begin{lemma}[Joint law along cells]\label{ex:lem:jlaw}
Let $(n^+,n^-,C)$ be a torus datum on a filtered space $\mathcal M$ over $K$ (Definition~\ref{rp:def:torus}), $\gamma=\operatorname{law}(n^+)$, and $y$ a point with $y_{\ge r}=(y_{\ge r}\cap C(F))+(y_{\ge r}\cap C(\R\smallsetminus F))$ for all $r\in\R$ and Borel $F\subseteq\R$. Then there is a Borel probability measure $\mu$ on $\R^2$ with
\[
 \mu\bigl(F\times[r,\infty)\bigr)=\lambda\bigl(C(F)\cap y_{\ge r}\bigr)\qquad(F\ \text{Borel},\ r\in\R).
\]
\end{lemma}

\begin{proof}
Put $F^c=\R\smallsetminus F$ and $m_r(F)=\lambda(C(F)\cap y_{\ge r})$. By Definition~\ref{rp:def:torus}, $C(\R)=W$, $C(F)\subseteq C(F')$ for $F\subseteq F'$, and $C(\varnothing)=0$ ($\lambda(C(\varnothing))=\gamma(\varnothing)=0$ and Lemma~\ref{c0:lem:lambda}(3)). Let $F\cap F'=\varnothing$. As $y_{\ge r}\cap C(F)\subseteq C(F\cup F')$ and $C(F^c)\cap C(F\cup F')=C(F')$, the hypothesis and the modular law give
\[
 y_{\ge r}\cap C(F\cup F')=\bigl(y_{\ge r}\cap C(F)\bigr)+\bigl(y_{\ge r}\cap C(F')\bigr),\qquad \bigl(y_{\ge r}\cap C(F)\bigr)\cap\bigl(y_{\ge r}\cap C(F')\bigr)\subseteq C(\varnothing)=0,
\]
so $m_r(F\cup F')=m_r(F)+m_r(F')$ by Lemma~\ref{c0:lem:lambda}(2). With $0\le m_r\le\gamma$ ($m_r(F)\le\lambda(C(F))=\gamma(F)$), for $F=\bigsqcup_kF_k$: $0\le m_r(F)-\sum_{k\le N}m_r(F_k)=m_r(\bigsqcup_{k>N}F_k)\le\gamma(\bigsqcup_{k>N}F_k)\to0$. So $m_r$ is a Borel measure, $m_r\ll\gamma$, $m_r(\R)=\lambda(y_{\ge r})$ and $m_r(F)\ge\lambda(y_{\ge r})-\gamma(F^c)$.

The map $r\mapsto m_r(F)$ is nonincreasing; it is left continuous, as $C(F)\cap y_{\ge r}=\bigwedge_{r'<r}(C(F)\cap y_{\ge r'})$ (Definition~\ref{c0:def:filtered}) and Lemma~\ref{c0:lem:lambda}(6); and, as $\lambda(y_{\ge r})\to1$ $(r\to-\infty)$ and $\to0$ $(r\to\infty)$,
\[
 m_r(F)\to\gamma(F)\ (r\to-\infty),\qquad m_r(F)\to0\ (r\to\infty).
\]
For $r\in\mathbb Q$ let $g_r=dm_r/d\gamma$; then $0\le g_r\le1$ and, after a change on a $\gamma$-null set, $r\mapsto g_r(v)$ is nonincreasing on $\mathbb Q$ with limits $1$ at $-\infty$ and $0$ at $+\infty$ for every $v\in\R$ (monotone convergence and the last display).

Let $\kappa_v$ be the Borel probability measure on $\R$ with $\kappa_v([r,\infty))=\inf_{r'\in\mathbb Q,\,r'<r}g_{r'}(v)$ (a nonincreasing left continuous function of $r$ with limits $1$, $0$), and $\mu(B)=\int\kappa_v(\{u:(v,u)\in B\})\,d\gamma(v)$. By monotone convergence and left continuity,
\[
 \mu\bigl(F\times[r,\infty)\bigr)=\lim_{r'\uparrow r,\,r'\in\mathbb Q}\int_Fg_{r'}\,d\gamma=\lim_{r'\uparrow r,\,r'\in\mathbb Q}m_{r'}(F)=m_r(F).\qedhere
\]
\end{proof}

\begin{lemma}[Normality along an opposite pair]\label{ex:lem:normal}
Let $V,V'$ be opposite points of a filtered space $\mathcal M$ over $K$ and $z$ a point split by $(V,V')$ such that $a\cdot z\boxplus b\cdot V$ is normal for all $a,b\ge0$. Then $z\boxplus c\cdot V'$ is normal for all $c\ge0$.
\end{lemma}

\begin{proof}
Let $(V,V',C)$ be a torus datum (Proposition~\ref{op:prop:cells}) and $\gamma=\operatorname{law}(V)$. By Lemma~\ref{gm:lem:cells}(1), $z_{\ge r}=(z_{\ge r}\cap C(F))+(z_{\ge r}\cap C(\R\smallsetminus F))$ for all $r\in\R$ and Borel $F$. Lemma~\ref{ex:lem:jlaw} for $(V,V',C)$ and $y=z$ gives a Borel probability measure $\mu$ on $\R^2$ with
\[
 \mu\bigl(F\times[r,\infty)\bigr)=\lambda\bigl(C(F)\cap z_{\ge r}\bigr)\qquad(F\ \text{Borel},\ r\in\R).
\]
For $a,b>0$, $c>0$ and $r,s\in\R$, by $C([s,\infty))=V_{\ge s}$, $C((-\infty,-s])=V'_{\ge s}$ and ($\Phi$1),
\[
 \lambda\bigl((a\cdot z)_{\ge r}\wedge(b\cdot V)_{\ge s}\bigr)=\mu\bigl(\{(v,u):\ bv\ge s,\ au\ge r\}\bigr),
\]
\[
 \lambda\bigl(z_{\ge r}\wedge(c\cdot V')_{\ge s}\bigr)=\mu\bigl(\{(v,u):\ -cv\ge s,\ u\ge r\}\bigr),
\]
so by uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{a\cdot z,b\cdot V}$ and $\nu_{z,c\cdot V'}$ are the images of $\mu$ under $(v,u)\mapsto(au,bv)$ and $(v,u)\mapsto(u,-cv)$. By Lemma~\ref{cm:lem:sumlaw}(1),
\[
 \operatorname{law}(a\cdot z\boxplus b\cdot V)=\mu\circ(au+bv)^{-1},\qquad \operatorname{law}(z\boxplus c\cdot V')=\mu\circ(u-cv)^{-1}.
\]
Put $Q(\alpha,\beta)=\alpha^2\|z\|^2+2\alpha\beta\langle z,V\rangle+\beta^2\|V\|^2$. By hypothesis and Lemma~\ref{rp:lem:inner}(1),(3), $\mu\circ(\alpha u+\beta v)^{-1}=\mathcal N(0,Q(\alpha,\beta))$ for $\alpha,\beta>0$.

The marginals of $\mu$ are $\operatorname{law}(z)$ and $\gamma$, which have finite second moments $\|z\|^2$, $\|V\|^2$; so $\int(\alpha u+\beta v)^2\,d\mu$ is a quadratic form in $(\alpha,\beta)\in\R^2$ which equals $Q$ on $(0,\infty)^2$, hence everywhere, and $Q$ is positive semidefinite. Let $\Gamma$ be the centred Gaussian measure on $\R^2$ with quadratic form $Q$. For $(\alpha,\beta)\in(0,\infty)^2$,
\[
 \int e^{\alpha u+\beta v}\,d\mu=e^{Q(\alpha,\beta)/2}=\int e^{\alpha u+\beta v}\,d\Gamma<\infty .
\]
A finite Borel measure on $\R^2$ whose Laplace transform is finite on a nonempty open set $U$ is determined by its values on $U$: the transform extends holomorphically to $U+i\R^2$, and its restriction to $u_0+i\R^2$ ($u_0\in U$) is the Fourier transform of $e^{\langle u_0,\cdot\rangle}\mu$.

Hence $\mu=\Gamma$, and $\operatorname{law}(z\boxplus c\cdot V')=\Gamma\circ(u-cv)^{-1}$ is a centred Gaussian; its variance is $\int w^2\,d\operatorname{law}(z\boxplus c\cdot V')=\|z\boxplus c\cdot V'\|^2$. For $c=0$ the assertion is the hypothesis with $(a,b)=(1,0)$.
\end{proof}

\begin{definition}\label{ex:def:pcalc}
A filtered space with partition points $(\mathfrak W,F)$ has a \emph{calculus of partition points} if for all variables $Z,Z'$:
\begin{enumerate}
\item[(PC1)] $\eta(Z)$ is centred;
\item[(PC2)] if $Z,Z'$ are independent, then $\eta((Z,Z'))=\eta(Z)\boxplus\eta(Z')$;
\item[(PC3)] if $Z,Z'$ are independent, $x,x'$ are measurable with respect to $Z$, $y,y'$ are measurable with respect to $Z'$, and $x$, $x'$, $x\boxplus x'$ are centred, then
\[
 \operatorname{dist}(x\boxplus y,x'\boxplus y')^2=\operatorname{dist}(x,x')^2+\operatorname{dist}(y,y')^2,\qquad \langle x\boxplus y,x'\boxplus y'\rangle=\langle x,x'\rangle+\langle y,y'\rangle,
\]
\[
 (x\boxplus y)\boxplus(x'\boxplus y')=(x\boxplus x')\boxplus(y\boxplus y');
\]
\item[(PC4)] $\operatorname{dist}(\eta(Z),\eta(Z'))\le\sqrt{H((Z,Z'))-H(Z')}+\sqrt{H((Z,Z'))-H(Z)}$.
\end{enumerate}
\end{definition}

In the rest of this subsection, $H_J$, $q_{x,J}$, $\langle\cdot,\cdot\rangle_J$ and comparability on $J$ are those of \S\ref{md:sss:fdata} and Definition~\ref{mp:def:pspace}, with $\Omega=\Omega_0$. A variable $Z$ \emph{depends on} a finite set $J$ of factors if $Z(\omega)$ is a function of $\omega|_J$; then so is every function of $Z$, and $Z$ depends on every finite $J'\supseteq J$.

Variables $Z,Z'$ are \emph{independent} if $\Pr(Z=c,\ Z'=c')=\Pr(Z=c)\Pr(Z'=c')$ for all $c,c'$; variables depending on pairwise disjoint sets of factors are jointly independent, as $\Omega_0$ carries the product measure.

\begin{lemma}[Partition points]\label{ex:lem:entropy}
Let $(\mathfrak W,F)$ be a filtered space with partition points and $Z,Z'$ variables.
\begin{enumerate}
\item If $Z'=\psi\circ Z$ for a map $\psi$, then
\[
 \|\eta(Z)\|^2=H(Z),\qquad \langle\eta(Z),\eta(Z')\rangle=H(Z'),\qquad \operatorname{dist}(\eta(Z),\eta(Z'))^2=H(Z)-H(Z').
\]
\item If $Z$ depends on $I$, $Z'$ depends on $I'$ and $I\cap I'=\varnothing$, then $\eta((Z,Z'))=\eta(Z)\boxplus\eta(Z')$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: entropies.} Let $J$ be finite. If a variable $V$ depends on $J$, then $V(\omega)=\bar V(\omega|_J)$, $\omega|_J$ is uniform on $\Omega_J$, and for $a\in\Omega_J$, $\mu_J\{b\in\Omega_J:\bar V(b)=\bar V(a)\}=\Pr(V=\bar V(a))$; hence
\begin{equation}\label{ex:eq:HJ}
 H_J(\pi_V)=\sum_c\Pr(V=c)\bigl(-\log\Pr(V=c)\bigr)=H(V).
\end{equation}
For partitions $Y\le Y'$ the class of $a$ in $Y$ lies in its class in $Y'$, so $H_J(Y)\ge H_J(Y')$; $H_J(\top)=0$; the classes of $\pi_J$ meet $\Omega_J$ in single points, so $H_J(\pi_J)=\log|\Omega_J|$ and $0\le H_J(Y)\le\log|\Omega_J|$ for every $Y$.

\emph{Step 2: the families $[Y]$.} Let $Y\ge\pi_J$. The family $[Y]$ ($\bot$ on $(-\infty,0]$, $Y$ on $(0,1]$, $\top$ on $(1,\infty)$) is increasing, has at most three values, is constant on intervals $(t-\epsilon,t]$, and satisfies $\pi_J\le[Y](t)$ for $t>0$ and $(\bot\vee\pi_J)\wedge\pi^J=\pi_J\wedge\pi^J=\bot$; so $[Y]$ depends on $J$.

The values of $[Y](t)\vee\pi_J$ are $\pi_J$ ($t\le0$), $Y$ ($0<t\le1$) and $\top$ ($t>1$). By Step~1, for $0<\eta\le\log|\Omega_J|$ the set $\{t:\eta\le H_J([Y](t)\vee\pi_J)\}$ is $(-\infty,1]$ if $\eta\le H_J(Y)$ and $(-\infty,0]$ otherwise; so
\[
 q_{[Y],J}=\mathbf 1_{(0,H_J(Y)]}\quad\text{on }(0,\log|\Omega_J|],\qquad \langle[Y],[Y']\rangle_J=\min\bigl(H_J(Y),H_J(Y')\bigr)\quad(Y,Y'\ge\pi_J).
\]
If $\pi_J\le Y\le Y'$, any two of $\pi_J,Y,Y',\top$ are comparable, so $[Y],[Y']$ are comparable on $J$.

(1) Let $Z$ depend on $J$; then so does $Z'$. Put $Y=\pi_Z$, $Y'=\pi_{Z'}$; as $Z'=\psi\circ Z$, $\pi_J\le Y\le Y'$. By \eqref{ex:eq:HJ}, $h=H_J(Y)=H(Z)$ and $h'=H_J(Y')=H(Z')$, and $h'\le h$ by Step~1. Put $p_0=\sqrt h$, and $q_0=h'/\sqrt h$, $r_0=\sqrt{h'-h'^2/h}$ if $h>0$, $q_0=r_0=0$ if $h=0$ (then $h'=0$). By Step~2,
\[
 p_0^2=h=\langle[Y],[Y]\rangle_J,\qquad p_0q_0=h'=\langle[Y],[Y']\rangle_J,\qquad q_0^2+r_0^2=h'=\langle[Y'],[Y']\rangle_J ,
\]
and (P4) gives $\lambda(\eta(Z)_{\ge a}\cap\eta(Z')_{\ge b})=\Pr(a\le p_0G_1,\ b\le q_0G_1+r_0G_2)$ for all $a,b$, with $G_1,G_2$ independent standard Gaussian variables. By uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{\eta(Z),\eta(Z')}$ is the law of $(p_0G_1,q_0G_1+r_0G_2)$, and by Lemma~\ref{rp:lem:metric}(5)
\[
 \|\eta(Z)\|^2=p_0^2=h,\qquad \langle\eta(Z),\eta(Z')\rangle=p_0q_0=h',\qquad \|\eta(Z')\|^2=q_0^2+r_0^2=h',
\]
so $\operatorname{dist}(\eta(Z),\eta(Z'))^2=h+h'-2h'=h-h'$.

(2) By Step~2, $[\pi_Z]$ depends on $I$ and $[\pi_{Z'}]$ on $I'$. By the definition of $+$ in \S\ref{md:sss:fdata}, $([\pi_Z]+[\pi_{Z'}])(t)$ is $\bot\vee\bot=\bot$ for $t\le0$, $\pi_Z\wedge\pi_{Z'}=\pi_{(Z,Z')}$ for $0<t\le1$ and $\top$ for $t>1$; so $[\pi_Z]+[\pi_{Z'}]=[\pi_{(Z,Z')}]$, and (P2) gives
\[
 \eta((Z,Z'))=F([\pi_Z])\boxplus F([\pi_{Z'}])=\eta(Z)\boxplus\eta(Z').
\]
\end{proof}

\begin{lemma}[Independent measurable points]\label{ex:inp:indep}
Every dense filtered space with partition points (Definition~\ref{mp:def:pspace}) satisfies (PC3).
\end{lemma}

\begin{proof}
This is Proposition~\ref{id:prop:pc3}.
\end{proof}

For $(P,\tau)\in\mathcal S$ with $p=P\ge7$, the reduced partition points $F_P$ of Proposition~\ref{dg:inp:pspace} (the part of Proposition~\ref{mp:inp:datum} used here; the Gaussian datum is not used) and Proposition~\ref{ob:prop:core} make the core $(\mathfrak W'_P,F'_P)$ a dense filtered space with partition points (Remark~\ref{mp:rem:effect}).

\begin{proposition}[Calculus of partition points]\label{ex:inp:pcalc}
\begin{enumerate}
\item Every filtered space with partition points satisfies (PC1), (PC2) and (PC4).
\item For $(P,\tau)\in\mathcal S$ with $p=P\ge7$, the core $(\mathfrak W'_P,F'_P)$ of Remark~\ref{mp:rem:effect}, which carries the partition points for which (DS) is required in Definition~\ref{mp:def:DS}, has a calculus of partition points.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $(\mathfrak W,F)$ be a filtered space with partition points. Each $h\in\mathcal G$ acts on points by an isometry fixing $0$ and commuting with $\boxplus$ (proof of Lemma~\ref{ex:lem:basic}(2)), so $\langle h\cdot u,h\cdot v\rangle=\langle u,v\rangle$ by Lemma~\ref{rp:lem:metric}(5); and $h\cdot\eta(V)=\eta(h\cdot V)$ (Lemma~\ref{ex:lem:basic}(2)).

(PC2) Let $Z,Z'$ be independent, both depending on the finite set $I$. By (H1) of Lemma~\ref{md:lem:hom} with $U=U'=I$ and $\Omega'=\varnothing$ there are $g\in\mathcal G$ and $\sigma:I\to I_0$ with $I_0\cap I=\varnothing$ such that $Z''=g\cdot Z'=Z'\circ\sigma^*$; $Z''$ depends on $I_0$, and it has the law of $Z'$ (Lemma~\ref{md:lem:G}(3)). As $Z$ and $Z''$ depend on disjoint sets of factors,
\[
 \Pr(Z=c,\ Z''=c')=\Pr(Z=c)\Pr(Z'=c')=\Pr(Z=c,\ Z'=c')\qquad\text{for all }c,c'.
\]
By (H2) of Lemma~\ref{md:lem:hom} there is $\gamma\in\mathcal G$ with $\gamma\cdot Z=Z$ and $\gamma\cdot Z'=Z''$, so $\gamma\cdot(Z,Z')=(Z,Z'')$. By Lemma~\ref{ex:lem:entropy}(2),
\[
 \gamma\cdot\eta((Z,Z'))=\eta((Z,Z''))=\eta(Z)\boxplus\eta(Z'')=\gamma\cdot\eta(Z)\boxplus\gamma\cdot\eta(Z')=\gamma\cdot\bigl(\eta(Z)\boxplus\eta(Z')\bigr),
\]
and applying $\gamma^{-1}$ gives $\eta((Z,Z'))=\eta(Z)\boxplus\eta(Z')$.

(PC4) Let $V=(Z,Z')$; $Z$ and $Z'$ are functions of $V$. By Lemma~\ref{ex:lem:entropy}(1), $\operatorname{dist}(\eta(V),\eta(Z))^2=H(V)-H(Z)$ and $\operatorname{dist}(\eta(V),\eta(Z'))^2=H(V)-H(Z')$, and the triangle inequality gives (PC4).

(PC1) Let $Z$ depend on the finite set $I$ and let $y$ be invariant. By (H1) of Lemma~\ref{md:lem:hom} with $U=I$, $U'=I_1\cup\dots\cup I_{k-1}$ and $\Omega'=\varnothing$, inductively in $k\ge1$, there are $g_k\in\mathcal G$ and finite sets $I_k$, pairwise disjoint, such that $Z_k=g_k\cdot Z$ depends on $I_k$; $Z_k$ has the law of $Z$.

The $Z_k$ are jointly independent, so $V_N=(Z_1,\dots,Z_N)$ has $H(V_N)=N\,H(Z)$. As $V_N$ is a bijective image of $(Z_N,V_{N-1})$ and $V_{N-1}$ depends on $I_1\cup\dots\cup I_{N-1}$, Lemma~\ref{ex:lem:entropy}(2) and Lemma~\ref{rp:lem:inner}(3) give, for $N\ge2$,
\[
 \eta(V_N)=\eta(Z_N)\boxplus\eta(V_{N-1}),\qquad \langle y,\eta(V_N)\rangle\ge\langle y,\eta(Z_N)\rangle+\langle y,\eta(V_{N-1})\rangle .
\]
As $\langle y,\eta(Z_k)\rangle=\langle g_k\cdot y,g_k\cdot\eta(Z)\rangle=\langle y,\eta(Z)\rangle$, induction on $N$ gives $\langle y,\eta(V_N)\rangle\ge N\langle y,\eta(Z)\rangle$: for $N=1$, $\eta(V_1)=\eta(Z_1)$ by Lemma~\ref{ex:lem:entropy}(1) ($V_1=(Z_1)$ and $Z_1$ are functions of each other) and $\langle y,\eta(Z_1)\rangle=\langle y,\eta(Z)\rangle$; for $N\ge2$ the display and the case $N-1$ give $\langle y,\eta(V_N)\rangle\ge\langle y,\eta(Z)\rangle+(N-1)\langle y,\eta(Z)\rangle$.

By Lemma~\ref{rp:lem:metric}(5), the Cauchy--Schwarz inequality and Lemma~\ref{ex:lem:entropy}(1) ($\psi=\mathrm{id}$),
\[
 N\langle\eta(Z),y\rangle\le\langle y,\eta(V_N)\rangle=\int uv\,d\nu_{y,\eta(V_N)}\le\|y\|\,\|\eta(V_N)\|=\|y\|\sqrt{N\,H(Z)} .
\]
Hence $\langle\eta(Z),y\rangle\le\|y\|\sqrt{H(Z)/N}$ for all $N\ge1$, and $\langle\eta(Z),y\rangle\le0$.

(2) By Proposition~\ref{dg:inp:pspace}, Proposition~\ref{ob:prop:core} and Remark~\ref{mp:rem:effect}, as in the paragraph after Lemma~\ref{ex:inp:indep}, $(\mathfrak W'_P,F'_P)$ is a dense filtered space with partition points. (PC1), (PC2), (PC4) hold by (1), and (PC3) by Lemma~\ref{ex:inp:indep}.
\end{proof}

\begin{lemma}\label{ex:lem:basic}
Let $(\mathfrak W,F)$ be a filtered space with partition points, $Z,T$ variables, $x,y$ points and $t\ge0$.
\begin{enumerate}
\item $t\cdot(x\boxplus y)=t\cdot x\boxplus t\cdot y$.
\item The points measurable with respect to $Z$ form a set containing $0$ and closed under $\boxplus$ and $t\cdot$; if $Z=\psi\circ T$ for a map $\psi$, every point measurable with respect to $Z$ is measurable with respect to $T$; $h\cdot\eta(Z)=\eta(h\cdot Z)$ for $h\in\mathcal G$, so $\eta_\varrho(Z)$ is measurable with respect to $Z$.
\item $0$ is centred, and $t\cdot x$ is centred if $x$ is.
\item Assume (PC3), and let $Z,Z'$ be independent, $c$ centred and measurable with respect to $Z$, and $u,u'$ measurable with respect to $Z'$. Then
\[
 c\boxplus(u\boxplus u')=(c\boxplus u)\boxplus u',\qquad \operatorname{dist}(c\boxplus u,c\boxplus u')=\operatorname{dist}(u,u').
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $t=0$ both sides vanish. For $t>0$, $(t\cdot(s\cdot y))_{\ge a}=y_{\ge a/(ts)}$, so $t\cdot(s\cdot y)=(ts)\cdot y$, and $\operatorname{dist}(t\cdot y,t\cdot y')=t\operatorname{dist}(y,y')$ by ($\Phi$1); $y\mapsto t\cdot y$ is a bijection of the points with inverse $y\mapsto t^{-1}\cdot y$.

Multiplying \eqref{rp:eq:CN} for the midpoint $m=m(x,y)$ by $t^2$ and substituting $z=t\cdot z'$ shows that $t\cdot m$ satisfies \eqref{rp:eq:CN} for $(t\cdot x,t\cdot y)$; by Lemma~\ref{rp:lem:midpoint}(2), $t\cdot m(x,y)=m(t\cdot x,t\cdot y)$, and
\[
 t\cdot(x\boxplus y)=t\cdot(2\cdot m)=2\cdot(t\cdot m)=t\cdot x\boxplus t\cdot y.
\]

(2) $h$ acts by an automorphism preserving normalized length, so $h\cdot0=0$ and $h$ commutes with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)). $h\cdot T=T \Longrightarrow h\cdot Z=\psi\circ T\circ h^{-1}=Z$. The partition $\pi_{h\cdot Z}$ has the classes $h(C)$, $C$ a class of $\pi_Z$, so $[\pi_{h\cdot Z}]=h[\pi_Z]$ and $h\cdot\eta(Z)=F(h[\pi_Z])=\eta(h\cdot Z)$ by Definition~\ref{mp:def:pspace}.

(3) $\langle0,y\rangle=0$ and $\langle t\cdot x,y\rangle=t\langle x,y\rangle$ (Lemma~\ref{rp:lem:inner}(1)).

(4) Apply (PC3) with $(x,x',y,y')=(c,0,u,u')$: $0$ is centred and measurable, $c\boxplus0=c$ (Lemma~\ref{rp:lem:inner}(2)), so $(c\boxplus u)\boxplus(0\boxplus u')=(c\boxplus0)\boxplus(u\boxplus u')$, which is the first identity. Apply (PC3) with $(x,x',y,y')=(c,c,u,u')$: $c\boxplus c=2\cdot c$ is centred by (3), and $\operatorname{dist}(c\boxplus u,c\boxplus u')^2=0+\operatorname{dist}(u,u')^2$.
\end{proof}

For a finite abelian group $\Gamma$, a variable $E:\Omega_0\to\Gamma$ is uniform if it is uniformly distributed. A triple $(A,D,Z)$ of variables with $A,D$ uniform in $\Gamma$ is \emph{admissible} if $A$ is independent of $(D,Z)$ and $D$ is independent of $Z$.

\begin{lemma}\label{ex:lem:prob}
Let $\Gamma$ be a finite abelian group and $Z:\Omega_0\to\Delta$ a variable.
\begin{enumerate}
\item There is a uniform $D:\Omega_0\to\Gamma$ independent of $Z$.
\item If $E:\Omega_0\to\Gamma$ is uniform and independent of $Z$, and $\kappa:\Delta\to\Gamma$, then $E+\kappa(Z)$ is uniform and independent of $Z$. Uniform $E:\Omega_0\to\Gamma$ and $E':\Omega_0\to\Gamma'$ are jointly uniform if and only if they are independent.
\item Let $(A,D,Z)$ be admissible. Then $A,D,Z$ are independent, $D$ is independent of $(A,Z)$, $(A,D)$ is jointly uniform, and $(A+\kappa(D,Z),D,Z)$ and $(A,D+\kappa'(Z),Z)$ are admissible for maps $\kappa:\Gamma\times\Delta\to\Gamma$, $\kappa':\Delta\to\Gamma$.
\item If $A:\Omega_0\to\Gamma$ is uniform and independent of $Z$, there is $D$ with $(A,D,Z)$ admissible.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $Z$ depend on the finite set $I$ of factors and $q=|\Gamma|$. If $q=1$, $D$ is constant. If $q\ge2$, the factors $f^{(q)}_l=(q-2,l)$, $l\in\N$, have $q$ elements, and the coordinates of distinct factors are independent and uniform (\S\ref{mp:sss:defs}, proof of Lemma~\ref{mp:lem:standard}(3)); take $l$ with $f^{(q)}_l\notin I$ and $D=\beta(\omega_{f^{(q)}_l})$ for a bijection $\beta$ onto $\Gamma$.

(2) $E+\kappa(Z)$ depends on finitely many factors, and
\[
 \Pr(E+\kappa(Z)=e,\ Z=z)=\Pr(E=e-\kappa(z))\Pr(Z=z)=|\Gamma|^{-1}\Pr(Z=z).
\]
For uniform $E,E'$, $\Pr(E=e,E'=e')=(|\Gamma||\Gamma'|)^{-1}=\Pr(E=e)\Pr(E'=e')$ for all $e,e'$ in either case.

(3) $\Pr(A=a,D=d,Z=z)=\Pr(A=a)\Pr(D=d,Z=z)=\Pr(A=a)\Pr(D=d)\Pr(Z=z)$; this gives the first three assertions, with (2). By (2) applied to $(D,Z)$, $A+\kappa(D,Z)$ is uniform and independent of $(D,Z)$. By (2), $D+\kappa'(Z)$ is uniform and independent of $Z$, and $A$ is independent of $(D+\kappa'(Z),Z)$, a function of $(D,Z)$.

(4) By (1) there is a uniform $D$ independent of $(A,Z)$; then
\[
 \Pr(A=a,D=d,Z=z)=\Pr(D=d)\Pr(A=a)\Pr(Z=z).
\]
\end{proof}

\begin{definition}\label{ex:def:dom}
Let $\Gamma$ be a finite abelian group. A \emph{family} $x$ on $\Gamma$ assigns a point $x(E)$ of $\mathfrak W$ to every uniform $E:\Omega_0\to\Gamma$; it is \emph{equivariant} if $h\cdot x(E)=x(h\cdot E)$ for $h\in\mathcal G$, and \emph{centred} if every $x(E)$ is centred. For families $x,y$ on $\Gamma$, $x$ is \emph{dominated} by $y$, written $x\preccurlyeq y$, if
\[
 x(E+E')\boxplus y(E')=x(E)\boxplus y(E')\qquad\text{for all jointly uniform }(E,E').
\]
For $\varrho\ge0$, $\eta_\varrho$ is the family $E\mapsto\eta_\varrho(E)=\varrho\cdot\eta(E)$ of Definition~\ref{ex:def:meas}; it is equivariant by Lemma~\ref{ex:lem:basic}(2) and Lemma~\ref{rp:lem:inner}(6), and centred under (PC1).
\end{definition}

For an equivariant family $x$ and a variable $T$ with $\psi\circ T$ uniform, $x(\psi\circ T)$ is measurable with respect to $T$: if $h\cdot T=T$, then $h\cdot(\psi\circ T)=\psi\circ T$ and $h\cdot x(\psi\circ T)=x(\psi\circ T)$. We use this and Lemma~\ref{ex:lem:basic}(2) without comment.

\begin{lemma}[Domination]\label{ex:lem:dom}
Let $\Gamma$ be a finite abelian group, $x,y,z$ equivariant families on $\Gamma$ and $\varrho\ge0$.
\begin{enumerate}
\item If $x\preccurlyeq y$ and $t\ge0$, then $t\cdot x\preccurlyeq t\cdot y$.
\end{enumerate}
Assume moreover (PC1)--(PC3) for $(\mathfrak W,F)$.
\begin{enumerate}
\item[(2)] If $x\preccurlyeq\eta_\varrho$, $E:\Omega_0\to\Gamma$ is uniform and independent of a variable $Z:\Omega_0\to\Delta$, and $\kappa:\Delta\to\Gamma$, then
\[
 x(E+\kappa(Z))\boxplus\eta_\varrho(Z)=x(E)\boxplus\eta_\varrho(Z).
\]
\item[(3)] Assume (PC4). If $x\preccurlyeq\eta_\varrho$, then $\operatorname{dist}(x(E),x(E'))\le4\varrho\sqrt{H(E-E')}$ for all uniform $E,E':\Omega_0\to\Gamma$.
\item[(4)] If $y$ is centred, $x\preccurlyeq y$ and $y\preccurlyeq z$, then $x\preccurlyeq z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{ex:lem:basic}(1), $t\cdot x(E+E')\boxplus t\cdot y(E')=t\cdot(x(E+E')\boxplus y(E'))=t\cdot(x(E)\boxplus y(E'))=t\cdot x(E)\boxplus t\cdot y(E')$.

\emph{Step A.} Let $D:\Omega_0\to\Gamma$ be uniform and independent of a variable $T$, $Z=\psi\circ T$, and $a$ measurable with respect to $T$. Then
\begin{equation}\label{ex:eq:A}
 a\boxplus\eta_\varrho((D,Z))=(a\boxplus\eta_\varrho(D))\boxplus\eta_\varrho(Z)=\eta_\varrho(D)\boxplus\bigl(a\boxplus\eta_\varrho(Z)\bigr).
\end{equation}
Indeed $D$ is independent of $Z$, so $\eta_\varrho((D,Z))=\eta_\varrho(D)\boxplus\eta_\varrho(Z)$ by (PC2) and Lemma~\ref{ex:lem:basic}(1). The point $c=\eta_\varrho(D)$ is centred (PC1) and measurable with respect to $D$, and $a,\eta_\varrho(Z)$ are measurable with respect to $T$; by Lemma~\ref{ex:lem:basic}(4) and Lemma~\ref{rp:lem:inner}(2),
\[
 a\boxplus(c\boxplus\eta_\varrho(Z))=(c\boxplus\eta_\varrho(Z))\boxplus a=c\boxplus(\eta_\varrho(Z)\boxplus a)=c\boxplus(a\boxplus\eta_\varrho(Z))=(c\boxplus a)\boxplus\eta_\varrho(Z).
\]

\emph{Step B.} If $x\preccurlyeq\eta_\varrho$ and $(A,D,Z)$ is admissible, then $x(A+D)\boxplus\eta_\varrho((D,Z))=x(A)\boxplus\eta_\varrho((D,Z))$. Indeed, by Lemma~\ref{ex:lem:prob}(3), $D$ is independent of $(A,Z)$, $(A+D,D,Z)$ is admissible, so $D$ is independent of $(A+D,Z)$, and $(A,D)$ is jointly uniform. By \eqref{ex:eq:A} with $T=(A,Z)$, $a=x(A)$, and with $T=(A+D,Z)$, $a=x(A+D)$, and by $x(A+D)\boxplus\eta_\varrho(D)=x(A)\boxplus\eta_\varrho(D)$,
\[
 x(A+D)\boxplus\eta_\varrho((D,Z))=(x(A+D)\boxplus\eta_\varrho(D))\boxplus\eta_\varrho(Z)=(x(A)\boxplus\eta_\varrho(D))\boxplus\eta_\varrho(Z)=x(A)\boxplus\eta_\varrho((D,Z)).
\]

(2) By Lemma~\ref{ex:lem:prob}(4), choose $D$ with $(E,D,Z)$ admissible; by Lemma~\ref{ex:lem:prob}(3), $(E+\kappa(Z),D-\kappa(Z),Z)$ is admissible. The pairs $(D-\kappa(Z),Z)$ and $(D,Z)$ define the same partition, so
\[
 \eta((D-\kappa(Z),Z))=\eta((D,Z)),\qquad E+\kappa(Z)+D-\kappa(Z)=E+D.
\]
Step B for both triples gives
\[
 x(E+\kappa(Z))\boxplus\eta_\varrho((D,Z))=x(E+D)\boxplus\eta_\varrho((D,Z))=x(E)\boxplus\eta_\varrho((D,Z)).
\]
$D$ is independent of $T=(E,Z)$, and $x(E+\kappa(Z))$, $x(E)$ are measurable with respect to $T$. By \eqref{ex:eq:A}, $\eta_\varrho(D)\boxplus(u\boxplus\eta_\varrho(Z))=\eta_\varrho(D)\boxplus(u'\boxplus\eta_\varrho(Z))$ for $u=x(E+\kappa(Z))$, $u'=x(E)$, and Lemma~\ref{ex:lem:basic}(4) gives $\operatorname{dist}(u\boxplus\eta_\varrho(Z),u'\boxplus\eta_\varrho(Z))=0$.

(3) Put $V=E-E'$. By Lemma~\ref{ex:lem:prob}(1),(2), there is a uniform $D$ independent of $(E,E')$, and $D'=D+V$ is uniform and independent of $(E,E')$; so $(E,D)$ and $(E',D')$ are jointly uniform, and $E'+D'=E+D$. With $c=\eta_\varrho(D)$, $c'=\eta_\varrho(D')$,
\[
 x(E+D)\boxplus c=x(E)\boxplus c,\qquad x(E+D)\boxplus c'=x(E')\boxplus c' .
\]
As $D,D'$ are uniform in $\Gamma$, $H(D')=H(D)=\log|\Gamma|$, and $(D',D)$ is a function of $(D,V)$, so
\[
 H((D',D))\le H((D,V))\le H(D)+H(V).
\]
By (PC4) and ($\Phi$1), $\operatorname{dist}(c,c')\le2\varrho\sqrt{H(V)}$. $D$ is independent of $(E,E')$ and $c$ is centred, so by Lemma~\ref{ex:lem:basic}(4), Lemma~\ref{rp:lem:inner}(2) and ($\Phi$2),
\[
\begin{aligned}
 \operatorname{dist}(x(E),x(E'))&=\operatorname{dist}(x(E+D)\boxplus c,x(E')\boxplus c)\\
 &\le\operatorname{dist}(x(E+D)\boxplus c,x(E+D)\boxplus c')+0\\
 &\quad+\operatorname{dist}(x(E')\boxplus c',x(E')\boxplus c)\le2\operatorname{dist}(c,c').
\end{aligned}
\]

(4) Let $(E,E')$ be jointly uniform, so $E$ is independent of $Z:=E'$ (Lemma~\ref{ex:lem:prob}(2)), and put $w=z(Z)$, measurable with respect to $Z$. Let $(A,D,Z)$ be admissible. As $y(D)$ is centred and measurable with respect to $D$, and $D$ is independent of $(A,Z)$, Lemma~\ref{ex:lem:basic}(4) gives
\begin{equation}\label{ex:eq:help}
 y(D)\boxplus(x(A)\boxplus w)=(x(A)\boxplus y(D))\boxplus w=(y(D)\boxplus w)\boxplus x(A).
\end{equation}
By \eqref{ex:eq:help} for $(A+D,D,Z)$ and for $(A,D,Z)$, and $x\preccurlyeq y$ on the jointly uniform pair $(A,D)$,
\begin{equation}\label{ex:eq:m1}
 y(D)\boxplus(x(A+D)\boxplus w)=(x(A+D)\boxplus y(D))\boxplus w=(x(A)\boxplus y(D))\boxplus w=y(D)\boxplus(x(A)\boxplus w).
\end{equation}
By \eqref{ex:eq:help} for $(A,D+Z,Z)$ and for $(A,D,Z)$, and $y\preccurlyeq z$ on the jointly uniform pair $(D,Z)$,
\begin{equation}\label{ex:eq:m2}
 y(D+Z)\boxplus(x(A)\boxplus w)=(y(D+Z)\boxplus w)\boxplus x(A)=(y(D)\boxplus w)\boxplus x(A)=y(D)\boxplus(x(A)\boxplus w).
\end{equation}
Choose $D$ with $(E,D,Z)$ admissible (Lemma~\ref{ex:lem:prob}(4)); then $(E+Z,D,Z)$, $(E+Z+D,D,Z)$ and $(E,D+Z,Z)$ are admissible (Lemma~\ref{ex:lem:prob}(3)). Applying \eqref{ex:eq:m1} to $(E+Z,D,Z)$, \eqref{ex:eq:m2} to $(E+Z+D,D,Z)$, \eqref{ex:eq:m1} to $(E,D+Z,Z)$ and \eqref{ex:eq:m2} to $(E,D,Z)$,
\[
\begin{aligned}
 y(D)\boxplus(x(E+Z)\boxplus w)&=y(D)\boxplus(x(E+Z+D)\boxplus w)=y(D+Z)\boxplus(x(E+(D+Z))\boxplus w)\\
 &=y(D+Z)\boxplus(x(E)\boxplus w)=y(D)\boxplus(x(E)\boxplus w).
\end{aligned}
\]
$D$ is independent of $(E,Z)$, and $x(E+Z)\boxplus w$, $x(E)\boxplus w$ are measurable with respect to $(E,Z)$; Lemma~\ref{ex:lem:basic}(4) gives $x(E+E')\boxplus z(E')=x(E)\boxplus z(E')$.
\end{proof}

\subsection{Cones of a Gaussian datum}\label{ex:sss:cone}
We prove the flatness, normality and domination properties (C1)--(C3) of the points of a Gaussian datum (Proposition~\ref{ex:inp:cone}) from the closeness (S5) of Definition~\ref{mp:def:datum} and a calculus of digit sums, stated as Proposition~\ref{ex:inp:dcone}, which is reduced to Proposition~\ref{jt:inp:jet} on jet functionals and to the replication of digits, Proposition~\ref{dc:inp:rep} (Lemmas~\ref{dc:lem:mass}, \ref{dc:lem:rot}, Proposition~\ref{dc:prop:a}, \S\ref{st:sss:stein}), the splitting of supported points by factor pairs (Proposition~\ref{fb:prop:factor}, restated as Lemma~\ref{ex:inp:box}), and an asymptotic distance along a point.

The steps are: step points and graded points of an opposite pair (Lemmas~\ref{ex:lem:steps}, \ref{ex:lem:grade}), which give the asymptotic distance $d_\Xi$ and the invariance of laws along $\simeq_\Xi$ (Lemma~\ref{ex:inp:quot}), and the comparison of pairings along $\simeq_\Xi$ (Lemma~\ref{ex:lem:quot}); a comparison lemma for cones of pairs of points (Lemma~\ref{ex:lem:cone}); a rule for domination (Lemma~\ref{ex:lem:gen}); joint flat sets of independent coordinates (Lemma~\ref{ex:lem:joint}); the calculus of digit sums (Lemma~\ref{ex:lem:digit}); factor pairs, sums of opposite pairs, opposites of partition points and the transfer of $\simeq$ along an opposite pair (Lemmas~\ref{ex:lem:fpair}--\ref{ex:lem:xi}), which give an opposite of $\Xi^n(E)$ splitting the digit sums and the passage of $\simeq$ between levels (Proposition~\ref{ex:prop:bd}); the normality of sums of points close to digit sums of independent variables (Proposition~\ref{ex:prop:jnorm}); the pairing with partition points (Lemma~\ref{ex:lem:mass}); and the cone of one coordinate (Proposition~\ref{ex:prop:one}).

We use the points, families and domination of \S\ref{ex:sss:dom}, the digit filtrations, digit sums $\Delta^n_{(\gamma_i)}$, $\Xi^n$ and the relation $\simeq_\Xi$ of \S\ref{mp:sss:defs}, the supports of \S\ref{fb:sss:orth} and \S\ref{id:sss:supp} (Lemma~\ref{id:lem:ren}), the centredness of partition points (Lemma~\ref{id:lem:Fcent}), the associativity of Lemma~\ref{gm:lem:assoc}, (H2) of Lemma~\ref{md:lem:hom}, the orthogonality of Corollary~\ref{id:cor:orth}, the cells of opposite pairs (Proposition~\ref{op:prop:cells}), the sums of step-finite points (Lemma~\ref{rp:lem:sum}), the monotone maps of Lemma~\ref{rp:lem:monotone} and the flat triangles of Lemma~\ref{id:lem:flat}.

Let $D$ be a digit filtration on $(\mathfrak W',F)$, $S$ a Gaussian datum on $D$, $\gamma$ a weight function supported in $U_p$ and $n\ge1$. For a finite set $\Sigma$, a jointly uniform family $E=(E_\alpha)_{\alpha\in\Sigma}$ of variables with values in $\Z/p^n\Z$ and weights $a\in\R_{\ge0}^{\Sigma\times\{0,\dots,n-1\}}$ put
\[
 \zeta_S(E,a)=\mathop{\boxplus}_{\alpha\in\Sigma}\ \mathop{\boxplus}_{j<n}\ a_{\alpha,j}\cdot G^n_{\gamma,j+1}(E_\alpha),
\]
the iterated sums taken in the order of Definition~\ref{gm:def:functor}; for one coordinate ($|\Sigma|=1$) we write $\zeta_S(E,a)$ with $E:\Omega_0\to\Z/p^n\Z$ and $a\in\R_{\ge0}^n$, and $a^{\ge0}=\sum_ja_j$, $c_\kappa(a)=\kappa\sum_j(j+1)a_j$ as in \S\ref{sssec:engine}. As $h\cdot(E^{[j]})=(h\cdot E)^{[j]}$, (S2) gives $h\cdot G^n_{\gamma,j}(E)=G^n_{\gamma,j}(h\cdot E)$, and by Lemma~\ref{rp:lem:inner}(6)
\begin{equation}\label{ex:eq:eqv}
 h\cdot\zeta_S(E,a)=\zeta_S(h\cdot E,a)\qquad(h\in\mathcal G).
\end{equation}
So $\zeta_S(\cdot,a)$ and $G^n_{\gamma,j}$ are equivariant families on $\Z/p^n\Z$, and $G^n_{\gamma,j}$ is centred by (S2).

For points $\Xi,x,y$ put $d_\Xi(x,y)=\inf_{t\ge0}\operatorname{dist}(x\boxplus t\cdot\Xi,\ y\boxplus t\cdot\Xi)$, so that $x\simeq_\Xi y$ if and only if $d_\Xi(x,y)=0$. For uniform $E:\Omega_0\to\Z/p^n\Z$ let $\mathcal B_E$ be the set of the digit sums $\Delta^n_{(\gamma_i)}(E)$, $(\gamma_i)_{i<n}$ weight functions. For a weight function $\gamma'$ and $j\le n$ let $\gamma'^{<j}$ be the vector with entries $\gamma'$ ($i<j$) and $0$ ($j\le i<n$), and $\mathbb 1^c_p=1-\mathbb 1_p$ (\S\ref{mp:sss:defs}); constant vectors $(\gamma')_{i<n}$ are written $\gamma'$, so $\Delta^n_{\gamma'}=\Delta^n_{(\gamma')_{i<n}}$ as in \S\ref{mp:sss:defs}.

\begin{proposition}[Digit cones]\label{ex:inp:dcone}
Let $p\ge7$, $(\mathfrak W',F)$ a dense filtered space with partition points, $D$ a digit filtration on $\mathfrak W'$ and $n\ge1$.
\begin{enumerate}
\item[(a)] $m_D=m_p$, and $\Gamma_\gamma(e)$ is centred for every weight function $\gamma$ and uniform $e:\Omega_0\to\F_p$.
\item[(e)] For a finite set $\sigma$, jointly uniform $e=(e_\beta)_{\beta\in\sigma}$ with values in $\F_p$ and weight functions $\gamma_\beta$ $(\beta\in\sigma)$, the iterated sum $\boxplus_{\beta\in\sigma}\Gamma_{\gamma_\beta}(e_\beta)$, in the order of some enumeration of $\sigma$ (depending only on $\sigma$), is normal.
\end{enumerate}
\end{proposition}

Proposition~\ref{ex:inp:dcone} rests on Propositions~\ref{dc:inp:gen} and~\ref{dc:inp:rep} below, two statements on digit filtrations; its proof is given after Proposition~\ref{st:prop:e}. Proposition~\ref{dc:inp:gen} is proved in \S\ref{gn:sss:gen} from the interpolation formula for weight families at constant weights (Proposition~\ref{gn:inp:interp}), which is proved in \S\ref{gi:sss:interp} from Proposition~\ref{jt:inp:jet}.

Proposition~\ref{dc:inp:rep} is proved in \S\ref{gr:sss:rep} from Proposition~\ref{jt:inp:jet}. Proposition~\ref{jt:inp:jet} concerns every filtered space over $K$; so Proposition~\ref{ex:inp:dcone} holds for every $(\mathfrak W',F)$ and $D$ as above. Clause (a) is Proposition~\ref{dc:prop:a} below; clause (e), the normality of sums of digit points of independent digits, is Proposition~\ref{st:prop:e} in \S\ref{st:sss:stein}, whose proof uses Proposition~\ref{dc:inp:rep} with $q_\alpha=p^{2N}$ ($N\to\infty$), for which $r_{\sqrt{q_\alpha}}$ is the identity on $[1,p)$, and the identity $\int s f(s)\,d\mu=v\int f'\,d\mu$ characterizing the centred Gaussian law $\mu$ of variance $v$.

The normality of sums of points close to digit sums along $\Xi^n$ is derived from (e) in Proposition~\ref{ex:prop:jnorm} below. The comparison of pairings along $\simeq_\Xi$ is Lemma~\ref{ex:lem:quot} below; an opposite of $\Xi^n(E)$ splitting the digit sums and the passage of $\simeq$ from $\Xi^j(E^{[j]})$ to $\Xi^n(E)$, are proved in Proposition~\ref{ex:prop:bd} below, from Lemma~\ref{ex:inp:box}.

\emph{Clause (a).} For $c>0$ let $r_c:\R\to\R$, $r_c(u)=cu\,p^{-\lfloor\log_p(cu)\rfloor}$ for $u>0$ and $r_c(u)=u$ for $u\le0$. For $u>0$,
\begin{equation}\label{dc:eq:rot}
 r_c(u)\in[1,p),\qquad \log r_c(u)\equiv\log u+\log c\pmod{\log p}.
\end{equation}
$r_c$ is linear on each interval $\{p^k\le cu<p^{k+1}\}$ ($k\in\Z$), hence Borel, and for a weight function $\gamma$, $\gamma\circ r_c$ is a weight function, bounded on $[1,p)$ by $\sup_{[1,p)}\gamma$. By Lemma~\ref{dc:lem:mass}(1),(2) below, $\Gamma_{\gamma\circ r_c}(e)$ does not depend on the values of $r_c$ on $(-\infty,0]$.

\begin{proposition}[Generation of weight families]\label{dc:inp:gen}
Let $B$ be a bundle over a filtered space $\mathfrak W$ over $K$ (Definition~\ref{mp:def:wf}) and $y$ a point of $\mathfrak W$ with $\langle y,B^1_F(d)\rangle\ge0$ for all $0\ne d\in V$ and $\langle y,B^1_H(\varphi)\rangle\ge0$ for all finite $\varphi$. Then $\langle y,B^\gamma_F(d)\rangle\ge0$ and $\langle y,B^\gamma_H(\varphi)\rangle\ge0$ for every weight function $\gamma$, $0\ne d\in V$ and finite $\varphi$.
\end{proposition}

\begin{proposition}[Replication]\label{dc:inp:rep}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points, $D$ a digit filtration on $\mathfrak W'$, $\Sigma$ a finite set, $q:\Sigma\to\N_{\ge1}$, and $E=(E_\alpha)_{\alpha\in\Sigma}$, $E'=(E'_{\alpha,l})_{\alpha\in\Sigma,\,l<q_\alpha}$ jointly uniform families with values in $\F_p$.

There are a filtered space $\mathcal M_0$ over $K$, with lattice $\mathfrak L_0$ and normalized length $\lambda_0$, morphisms $\phi,\psi:\mathcal M_0\to\mathfrak W'$ with $\lambda\circ\phi=\lambda\circ\psi=\lambda_0$ on $\mathfrak L_0$, and points $x_{\alpha,\gamma}$, $x'_{\alpha,\gamma}$ of $\mathcal M_0$ ($\alpha\in\Sigma$, $\gamma$ a weight function) such that $x_{\alpha,\gamma},x'_{\alpha,\gamma}$ are opposite, $x_{\beta,\gamma'}$ and $x'_{\beta,\gamma'}$ are split by $(x_{\alpha,\gamma},x'_{\alpha,\gamma})$ for all $\alpha,\beta\in\Sigma$ and weight functions $\gamma,\gamma'$ (\S\ref{gm:sss:model}), and
\[
 \phi_*x_{\alpha,\gamma}=\Gamma_\gamma(E_\alpha),\qquad \psi_*x_{\alpha,\gamma}=q_\alpha^{-1/2}\cdot\mathop{\boxplus}_{l<q_\alpha}\Gamma_{\gamma\circ r_{\sqrt{q_\alpha}}}(E'_{\alpha,l}).
\]
\end{proposition}

Proposition~\ref{dc:inp:gen} is the case of the half-spaces $\{x:\ \langle y,x\rangle\ge0\}$ of a generation property of weight families (Proposition~\ref{gn:prop:FH}): a closed set of points closed under $t\cdot$ $(t\ge0)$, $\boxplus$ and the projective interpolations $\mathcal I(\mathbb P^1(\F_p),\cdot\,;s)$, $s\in\mathbb P^1(\F_p)$, which contains the points of $X^1$, contains the points of every $X^\gamma$.

Proposition~\ref{dc:inp:rep} is proved in \S\ref{gr:sss:rep} from two embeddings, preserving normalized length, of the points of weight $1$ of $B_{\mathrm{id}}$ on disjoint sets of coordinates into $\mathfrak W'$ (Lemma~\ref{gr:lem:emb}), from bundles whose points are normalized sums of points of $B_{\mathrm{id}}$ on disjoint sets of coordinates (Proposition~\ref{gr:prop:comp}), and from the generation of weight families for pairs of bundles (Proposition~\ref{gr:prop:pairgen}); the opposite points $x'_{\alpha,\gamma}$ are used in \S\ref{st:sss:stein} to represent finitely many digit points jointly by real random variables (Lemma~\ref{st:lem:jrep}).

The first step of that derivation is a general statement on two families of points with the same joint data (Lemma~\ref{gj:lem:couple}); it rests on the generated subspaces and the extension of morphisms of Lemmas~\ref{mp:lem:gen} and~\ref{mp:lem:extend}, and on Lemma~\ref{mp:lem:interp}.

\begin{lemma}[Two embeddings]\label{gj:lem:couple}
Let $\mathfrak W=(W,\mathcal D,\operatorname{rel})$, $\mathfrak W'=(W',\mathcal D',\operatorname{rel}')$ be filtered spaces over $K$ with normalized lengths $\lambda,\lambda'$, and $R\subseteq\mathcal P(\mathfrak W)\times\mathcal P(\mathfrak W')$ with $(0,0)\in R$ such that for all finite $\rho,\kappa$, $(y_i,y'_i)\in R$ and $a_i\in\R$ $(i\in\rho)$ and $t\in K^{\kappa\times\rho}$
\begin{equation}\label{gj:eq:joint}
 \lambda\Bigl(\sum_{i\in\rho}t_{\cdot i}\,(y_i)_{\ge a_i}\Bigr)=\lambda'\Bigl(\sum_{i\in\rho}t_{\cdot i}\,(y'_i)_{\ge a_i}\Bigr).
\end{equation}
\begin{enumerate}
\item There are a filtered space $\mathcal M_0$ over $K$ and morphisms $\phi:\mathcal M_0\to\mathfrak W$, $\psi:\mathcal M_0\to\mathfrak W'$ preserving normalized length such that for every $(y,y')\in R$ there is a point $x$ of $\mathcal M_0$ with $\phi_*x=y$ and $\psi_*x=y'$.
\item For such $\mathcal M_0,\phi,\psi$, the set $\mathcal K=\{(\phi_*x,\psi_*x):x\in\mathcal P(\mathcal M_0)\}$ is closed in $\mathcal P(\mathfrak W)\times\mathcal P(\mathfrak W')$, contains $(0,0)$, and contains $(t\cdot y\boxplus t'\cdot z,\ t\cdot y'\boxplus t'\cdot z')$ for $(y,y'),(z,z')\in\mathcal K$, $t,t'\ge0$, and $(\mathcal I(N,u;s),\mathcal I(N,u';s))$ for $N\subseteq\mathbb P^1(\F_p)$, $s\in\mathbb P^1(K)$ and $(u_v,u'_v)\in\mathcal K$ $(v\in N)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal U=\{y_{\ge a}:(y,y')\in R,\ a\in\R\}$; $W=0_{\ge0}\in\mathcal U$ (Definition~\ref{rp:def:points}(3)). Let $\mathcal M_0=\mathfrak W_{\mathcal U}$ and $\phi$ the inclusion morphism of Lemma~\ref{mp:lem:gen}. For $(y,y')\in R$ the steps of $y$ lie in $\mathcal U$, so $y$ is a point of $\mathcal M_0$ and $\phi_*y=y$ (Lemma~\ref{mp:lem:gen}).

Put $Q=R\times\R$, $q_*=((0,0),0)$, $u_{((y,y'),a)}=y_{\ge a}$ and $v_{((y,y'),a)}=y'_{\ge a}$; then $u_{q_*}=W$, $v_{q_*}=W'$, the family generated by $u$ in $\mathcal M_0$ is dense in every $\mathcal D_{\mathcal U}(\iota)$ (Lemma~\ref{mp:lem:gen}), and, the lengths of $\mathcal M_0$ being those of $\mathfrak W$, \eqref{mp:eq:J} for $(\mathcal M_0,u)$ and $(\mathfrak W',v)$ is \eqref{gj:eq:joint}.

Lemma~\ref{mp:lem:extend}(2) gives a morphism $\psi:\mathcal M_0\to\mathfrak W'$ preserving normalized length with $\psi(y_{\ge a})=y'_{\ge a}$; so $(\psi_*y)_{\ge a}=y'_{\ge a}$ for all $a$, i.e.\ $\psi_*y=y'$. Take $x=y$.

(2) By Lemma~\ref{mp:lem:interp}(1), $\phi_*,\psi_*$ are isometries commuting with $0$, $t\cdot$ and $\boxplus$, which gives the second and third assertions. For $(u_v,u'_v)=(\phi_*x_v,\psi_*x_v)$, $\mathcal I(N,\phi_*x;s)$ and $\mathcal I(N,\psi_*x;s)$ exist (Proposition~\ref{gm:prop:satproj}(2)), and Lemma~\ref{mp:lem:interp}(3) gives $(\mathcal I(N,u;s),\mathcal I(N,u';s))=(\phi_*z,\psi_*z)$ with $z=\mathcal I(N,x;s)$.

If $(\phi_*x_k,\psi_*x_k)\to(y,y')$, then $(x_k)$ is a Cauchy sequence ($\phi_*$ is an isometry), so $x_k\to x$ in $\mathcal P(\mathcal M_0)$ (Lemma~\ref{rp:lem:densecomplete}(2)), and $(y,y')=(\phi_*x,\psi_*x)$ by continuity.
\end{proof}


\begin{lemma}[Mass of $m_D$]\label{dc:lem:mass}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points (so (PC2), (PC3) hold, Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}) and $D$ a digit filtration on $\mathfrak W'$.
\begin{enumerate}
\item $m_D(\R\smallsetminus[1,p))=0$ and $m_D(\R)=\log p$.
\item $\operatorname{dist}(\Gamma_\gamma(e),\Gamma_{\gamma'}(e))^2=\int(\gamma-\gamma')^2\,dm_D$ for weight functions $\gamma,\gamma'$ and uniform $e:\Omega_0\to\F_p$.
\item $\langle\Gamma_\gamma(e),\Gamma_\gamma(e')\rangle=0$ for every weight function $\gamma$ and jointly uniform $(e,e')$ with values in $\F_p^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B_{\mathrm{id}}=(\mathcal M_0,X,(X^\gamma,m),\phi)$. (1) By (D2), $m_D=m$, and $m(\R\smallsetminus[1,p))=0$ by Definition~\ref{mp:def:wf}. By Lemma~\ref{ex:lem:digit}(1), (D4) and Lemma~\ref{ex:lem:entropy}(1),
\[
 m_D(\R)=\int1\cdot1\,dm_D=\|\Gamma_1(e)\|^2=\|\eta(e)\|^2=H(e)=\log p .
\]
(2) By $\operatorname{dist}(x,y)^2=\|x\|^2+\|y\|^2-2\langle x,y\rangle$ and Lemma~\ref{ex:lem:digit}(1), $\operatorname{dist}(\Gamma_\gamma(e),\Gamma_{\gamma'}(e))^2=\int(\gamma^2+\gamma'^2-2\gamma\gamma')\,dm_D$.

(3) $S^{(p)}_{\mathrm{id},e_l}=S^{(p)}_l$. By (D3), $\Gamma_\gamma(S^{(p)}_l)=\phi_*X^\gamma_F(e_l)$ $(l=0,1)$; $X^\gamma$ is a line-hyperplane system, so (X4) and Lemma~\ref{rp:lem:inner}(6) give $\langle\Gamma_\gamma(S^{(p)}_0),\Gamma_\gamma(S^{(p)}_1)\rangle=\langle X^\gamma_F(e_0),X^\gamma_F(e_1)\rangle=0$.

The variables $S^{(p)}_0,S^{(p)}_1$ are uniform and depend on distinct single factors, so $(S^{(p)}_0,S^{(p)}_1)$ is jointly uniform and has the joint law of $(e,e')$; (H2) of Lemma~\ref{md:lem:hom} gives $h\in\mathcal G$ with $h\cdot S^{(p)}_0=e$, $h\cdot S^{(p)}_1=e'$, and by (D1) and the invariance of $\langle\cdot,\cdot\rangle$ under $h$, $\langle\Gamma_\gamma(e),\Gamma_\gamma(e')\rangle=0$.
\end{proof}

\begin{lemma}[Rotation invariant measures]\label{dc:lem:rot}
Let $c>0$ with $\log c/\log p\notin\Q$, and $m$ a finite Borel measure on $\R$ with $m(\R\smallsetminus[1,p))=0$, $m(\R)=\log p$ and $m(r_c^{-1}(A))=m(A)$ for all Borel $A$. Then $m=m_p$.
\end{lemma}

\begin{proof}
Put $L=\log p$, $\vartheta=\log c$. Let $f:\R\to\mathbb C$ be bounded, Borel and $L$-periodic. The function $u\mapsto f(\log u)$ on $(0,\infty)$, extended by $0$, is bounded and Borel. As $m(\R\smallsetminus(0,\infty))=0$, the invariance of $m$ (in the form $\int g\circ r_c\,dm=\int g\,dm$ for bounded Borel $g$), \eqref{dc:eq:rot} and the periodicity of $f$ give
\[
 \int f(\log u+\vartheta)\,dm(u)=\int f(\log r_c(u))\,dm(u)=\int f(\log u)\,dm(u).
\]
For $f_k(v)=e^{2\pi ikv/L}$ ($k\in\Z$) this gives $(e^{2\pi ik\vartheta/L}-1)\int f_k(\log u)\,dm(u)=0$, and $k\vartheta/L\notin\Z$ for $k\ne0$; so
\[
 \int f_k(\log u)\,dm(u)=[k=0]\,m(\R)=[k=0]\,L=\int_0^Lf_k(v)\,dv\qquad(k\in\Z).
\]
Let $\nu_1$ be the image of the restriction of $m$ to $[1,p)$ and $\nu_2$ the image of $\mathbb 1_{[0,L)}(v)\,dv$ in $\mathbb T=\R/L\Z$ under $u\mapsto\log u\bmod L$, resp.\ $v\mapsto v\bmod L$. By linearity $\int g\,d\nu_1=\int g\,d\nu_2$ for every trigonometric polynomial $g$, hence for every continuous $g$ on $\mathbb T$ (uniform approximation by Fej\'er means), hence for $g_n=(1-n\operatorname{dist}(\cdot,C))_+\downarrow\mathbb 1_C$ ($C\subseteq\mathbb T$ closed) by dominated convergence.

Finite Borel measures on $\mathbb T$ which agree on the closed sets, a $\pi$-system generating the Borel sets and containing $\mathbb T$, agree, so $\nu_1=\nu_2$. As $\log$ maps $[1,p)$ bijectively onto $[0,L)$, for Borel $A\subseteq\R$,
\[
 m(A)=m(A\cap[1,p))=\nu_1\bigl(\log(A\cap[1,p))\bmod L\bigr)=\int_{\log(A\cap[1,p))}dv=\int_{A\cap[1,p)}\frac{du}{u}=m_p(A).\qedhere
\]
\end{proof}

\begin{proposition}[Clause (a)]\label{dc:prop:a}
Let $p\ge7$, $(\mathfrak W',F)$ a dense filtered space with partition points and $D$ a digit filtration on $\mathfrak W'$.
\begin{enumerate}
\item $m_D=m_p$.
\item $\langle\Gamma_\gamma(e),y\rangle=0$ for every weight function $\gamma$, uniform $e:\Omega_0\to\F_p$ and invariant point $y$; in particular $\Gamma_\gamma(e)$ is centred.
\end{enumerate}
So clause (a) of Proposition~\ref{ex:inp:dcone} holds; (1) uses Proposition~\ref{dc:inp:rep}, (2) uses Proposition~\ref{dc:inp:gen}.
\end{proposition}

\begin{proof}
(1) Let $\gamma$ be a weight function, $c=\sqrt2$ and $\gamma'=\gamma\circ r_c$. Apply Proposition~\ref{dc:inp:rep} with $\Sigma=\{0\}$, $q_0=2$, $E_0=S^{(p)}_0$, $(E'_{0,0},E'_{0,1})=(S^{(p)}_0,S^{(p)}_1)$, and let $x=x_{0,\gamma}$. By Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{rp:lem:inner}(1)--(3),(6) and Lemma~\ref{dc:lem:mass}(3),
\[
\begin{aligned}
 \int\gamma^2\,dm_D&=\|\Gamma_\gamma(S^{(p)}_0)\|^2=\|\phi_*x\|^2=\|x\|^2=\|\psi_*x\|^2=\tfrac12\bigl\|\Gamma_{\gamma'}(S^{(p)}_0)\boxplus\Gamma_{\gamma'}(S^{(p)}_1)\bigr\|^2\\
 &=\tfrac12\Bigl(2\int\gamma'^2\,dm_D+2\bigl\langle\Gamma_{\gamma'}(S^{(p)}_0),\Gamma_{\gamma'}(S^{(p)}_1)\bigr\rangle\Bigr)=\int(\gamma\circ r_c)^2\,dm_D .
\end{aligned}
\]
For Borel $A$ and $\gamma=\mathbb 1_A$ this reads $m_D(A)=m_D(r_c^{-1}(A))$. If $\log\sqrt2/\log p=a/b$ with $a,b\in\N_{\ge1}$, then $2^b=p^{2a}$, which is impossible for odd $p$; so $\log c/\log p\notin\Q$. Lemma~\ref{dc:lem:mass}(1) and Lemma~\ref{dc:lem:rot} give $m_D=m_p$.

(2) Let $y$ be invariant, i.e.\ supported on $\varnothing$, and $B=B_{\mathrm{id}}$. Let $0\ne d\in V$. The variable $S=S^{(p)}_{\mathrm{id},d}$ is uniform and depends on a finite set $J$ of factors, and by (D3), (D4),
\[
 B^1_F(d)=\Gamma_1(S)=\eta(S)=F([\pi_S]),
\]
where $[\pi_S]$ depends on $J$ (Step~2 of the proof of Lemma~\ref{ex:lem:entropy}).

By Lemma~\ref{id:lem:Fcent}, $\eta(S)$ is centred and supported on $J$, and Corollary~\ref{id:cor:orth} ($J\cap\varnothing=\varnothing$) gives $\langle y,B^1_F(d)\rangle=0$. Let $\varphi$ be finite and $i$ with $\varphi(e_l)=0$ for $l\ge i$. By (D5), $B^1_H(\varphi)=\eta(T)\boxplus\theta_I$ with $I=I^{(p)}_{\mathrm{id}}(i)$ and $T$ the family of the $S^{(p)}_{\mathrm{id},d}$ ($d\in V_{<i}$, $\varphi(d)=0$), which depends on $I$.

So $\eta(T)=F([\pi_T])$ with $[\pi_T]$ depending on $I$ (Step~2 of the proof of Lemma~\ref{ex:lem:entropy}); by Lemma~\ref{id:lem:Fcent}, $\eta(T)$ is centred and supported on $I$, and Corollary~\ref{id:cor:orth} ($I\cap\varnothing=\varnothing$) gives $\langle y,\eta(T)\rangle=0$. Also $\theta_I$ is centred and supported on $I$ (Lemma~\ref{fb:lem:fpair}(1)), so $\langle y,\theta_I\rangle=0$ by Corollary~\ref{id:cor:orth}.

By Lemma~\ref{rp:lem:inner}(3), $\langle y,B^1_H(\varphi)\rangle\ge\langle y,\eta(T)\rangle+\langle y,\theta_I\rangle=0$. Proposition~\ref{dc:inp:gen} gives
\[
 \langle y,B^\gamma_F(e_0)\rangle\ge0,\qquad \langle y,B^\gamma_H(e^*_0)\rangle\ge0 .
\]
By (X3) for $X^\gamma$ and Lemma~\ref{gm:lem:split}(6), $B^\gamma_F(e_0)$ and $B^\gamma_H(e^*_0)$ are opposite, so $\langle y,B^\gamma_F(e_0)\rangle+\langle y,B^\gamma_H(e^*_0)\rangle\le0$ by Lemma~\ref{gm:lem:split}(2); hence $\langle y,\Gamma_\gamma(S^{(p)}_0)\rangle=\langle y,B^\gamma_F(e_0)\rangle=0$ by (D3).

For uniform $e$, (H2) of Lemma~\ref{md:lem:hom} gives $h\in\mathcal G$ with $h\cdot S^{(p)}_0=e$; by (D1), $h\cdot y=y$ and the invariance of $\langle\cdot,\cdot\rangle$ under $h$, $\langle\Gamma_\gamma(e),y\rangle=\langle h\cdot\Gamma_\gamma(S^{(p)}_0),h\cdot y\rangle=0$.
\end{proof}


\emph{Step points of an opposite pair.} Let $\Xi,\Xi'$ be opposite points of a filtered space $\mathcal M$ over $K$, $\gamma=\operatorname{law}(\Xi)$ and $C$ the cells of $(\Xi,\Xi')$ (Proposition~\ref{op:prop:cells}): $C(\R)=W$, $C(E\cap E')=C(E)\cap C(E')$, $C(E\cup E')=C(E)+C(E')$, $\lambda\circ C=\gamma$ and $C([a,\infty))=\Xi_{\ge a}$ for Borel $E,E'$ and $a\in\R$.

Let $\beta_1<\dots<\beta_r$ be reals ($r\ge1$), $\beta_0=-\infty$, $\beta_{r+1}=\infty$, $I_j=[\beta_j,\beta_{j+1})\cap\R$, $C_j=C(I_j)$ and $U_j=C([\beta_j,\infty)\cap\R)$ ($0\le j\le r+1$), so $U_0=W$ and $U_{r+1}=0$. As the $I_j$ are disjoint with union $\R$, $W=C_0\oplus\dots\oplus C_r$ is an internal direct sum, \eqref{op:eq:dsum} applies to it, and $U_j=\sum_{l\ge j}C_l=C_j\oplus U_{j+1}$. For $c\in\R^{r+1}$ let $\phi_c=\sum_{j\le r}c_j\mathbb 1_{I_j}$ and $\Xi_c$ the filtration with steps
\[
 (\Xi_c)_{\ge a}=C(\{\phi_c\ge a\})=\sum_{j:\,c_j\ge a}C_j\qquad(a\in\R).
\]

\begin{lemma}[Step points]\label{ex:lem:steps}
In this situation, let $c,c'\in\R^{r+1}$ and $t\ge0$.
\begin{enumerate}
\item $\Xi_c$ is a step-finite point, $\nu_{\Xi_c,\Xi_{c'}}$ is the image of $\gamma$ under $v\mapsto(\phi_c(v),\phi_{c'}(v))$, and $\nu_{\Xi,\Xi_c}$ is the image of $\gamma$ under $v\mapsto(v,\phi_c(v))$; so $\operatorname{dist}(\Xi,\Xi_c)^2=\int(v-\phi_c(v))^2\,d\gamma$.
\item $\Xi_c\boxplus\Xi_{c'}=\Xi_{c+c'}$, $t\cdot\Xi_c=\Xi_{tc}$, and $\Xi_c$, $\Xi_{-c}$ are opposite.
\item If $S=\sum_{j\le r}S_j$ with $S_j\in\mathfrak L$, $S_j\subseteq C_j$, then $\langle\mathbb 1_S,\Xi_c\rangle=\sum_jc_j\lambda(S_j)$; so $S$ is split by $(\Xi_c,\Xi_{-c})$.
\item For every $\varepsilon>0$ there are $\beta_1<\dots<\beta_r$ and $c_0<c_1<\dots<c_r$ with $\operatorname{dist}(\Xi,\Xi_c)<\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The set $\{\phi_c\ge a\}$ is the union of the $I_j$ with $c_j\ge a$; it is nonincreasing and left continuous in $a$, equal to $\R$ for $a\le\min_jc_j$ and to $\varnothing$ for $a>\max_jc_j$. So $\Xi_c$ is a filtration with finitely many steps. As $C$ preserves $\cap$ and $\lambda\circ C=\gamma$,
\[
 \lambda\bigl((\Xi_c)_{\ge a}\wedge(\Xi_{c'})_{\ge b}\bigr)=\gamma(\{\phi_c\ge a,\ \phi_{c'}\ge b\}),\qquad \lambda\bigl(\Xi_{\ge a}\wedge(\Xi_c)_{\ge b}\bigr)=\gamma(\{v\ge a,\ \phi_c(v)\ge b\}),
\]
and the uniqueness in Lemma~\ref{rp:lem:coupling} gives the couplings once $\Xi_c$ is a point; its law $(\phi_c)_*\gamma$ (case $c'=c$) has finite support, so it is. The distance formula is the definition of $\operatorname{dist}$.

(2) By Proposition~\ref{rp:prop:points}(1), $\Xi_c\boxplus\Xi_{c'}=\Xi_c+\Xi_{c'}$, and
\[
 (\Xi_c+\Xi_{c'})_{\ge s}=\bigvee_aC(\{\phi_c\ge a\})\cap C(\{\phi_{c'}\ge s-a\})=\bigvee_aC(\{\phi_c\ge a,\ \phi_{c'}\ge s-a\})=C(\{\phi_c+\phi_{c'}\ge s\}),
\]
since each set $\{\phi_c\ge a,\ \phi_{c'}\ge s-a\}$ lies in $\{\phi_c+\phi_{c'}\ge s\}$, which is the union of the $I_j$ with $c_j+c'_j\ge s$, and $I_j\subseteq\{\phi_c\ge c_j,\ \phi_{c'}\ge s-c_j\}$. For $t>0$, $(t\cdot\Xi_c)_{\ge a}=C(\{\phi_c\ge a/t\})=C(\{\phi_{tc}\ge a\})$; for $t=0$, $0\cdot\Xi_c=0=\Xi_0$, as $\Xi_0$ has the steps $W$ $(a\le0)$ and $0$ $(a>0)$. Hence $\Xi_c\boxplus\Xi_{-c}=\Xi_0=0$.

(3) By the uniqueness of components in $W=\bigoplus_jC_j$, $S\cap\sum_{j\in J}C_j=\sum_{j\in J}S_j$ for $J\subseteq\{0,\dots,r\}$, and $\lambda(\sum_{j\in J}S_j)=\sum_{j\in J}\lambda(S_j)$, as the $S_j\subseteq C_j$ are independent (as in \eqref{op:eq:dsum}). By \eqref{gm:eq:ind} and $\int_\R([c_j\ge b]-[b\le0])\,db=c_j$,
\[
 \langle\mathbb 1_S,\Xi_c\rangle=\int_\R\Bigl(\sum_{j:\,c_j\ge b}\lambda(S_j)-[b\le0]\sum_j\lambda(S_j)\Bigr)\,db=\sum_jc_j\lambda(S_j).
\]
Hence $\langle\mathbb 1_S,\Xi_c\rangle+\langle\mathbb 1_S,\Xi_{-c}\rangle=0$, and $\Xi_c,\Xi_{-c}$ are opposite by (2).

(4) Let $A>0$, $r\ge2$, $\delta=2A/(r-1)$, $\beta_j=-A+(j-1)\delta$ $(1\le j\le r)$, $c_j=\beta_j$ $(j\ge1)$ and $c_0=\beta_1-\delta$. For $v\in I_j$, $1\le j<r$, $0\le v-\phi_c(v)<\delta$; for $v\in I_r$, $0\le v-\phi_c(v)=v-A\le|v|$; for $v\in I_0$, $v-\phi_c(v)=v+A+\delta<\delta$ and $v-\phi_c(v)>v\ge-|v|$. So
\[
 |v-\phi_c(v)|\le\delta+[|v|\ge A]\,|v|,
\]
and by (1)
\[
 \operatorname{dist}(\Xi,\Xi_c)^2\le2\delta^2+2\int_{|v|\ge A}v^2\,d\gamma .
\]
As $\int v^2\,d\gamma=\|\Xi\|^2<\infty$, the right side is $<\varepsilon^2$ for $A$ large and then $r$ large.
\end{proof}

\begin{lemma}[Graded points]\label{ex:lem:grade}
In this situation, let $c_0\le c_1\le\dots\le c_r$. For $S\in\mathfrak L$ put $G_j(S)=\bigl((S\cap U_j)+U_{j+1}\bigr)\cap C_j$ and $\operatorname{gr}(S)=\sum_{j\le r}G_j(S)$, and for a point $x$ let $\operatorname{gr}_*x$ have the steps $\operatorname{gr}(x_{\ge a})$. For points $x,y$ and $t\ge0$:
\begin{enumerate}
\item $\operatorname{gr}_*x$ is a point, $\operatorname{law}(\operatorname{gr}_*x)=\operatorname{law}(x)$ and $\operatorname{dist}(\operatorname{gr}_*x,\operatorname{gr}_*y)\le\operatorname{dist}(x,y)$;
\item $\operatorname{gr}_*x$ is split by $(\Xi_c,\Xi_{-c})$;
\item $\operatorname{gr}_*(x\boxplus t\cdot\Xi_c)=\operatorname{gr}_*x\boxplus t\cdot\Xi_c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $G_j$ and $\operatorname{gr}$ are monotone. Put $A_j=(S\cap U_j)+U_{j+1}$. As $U_{j+1}+C_j=U_j\supseteq S\cap U_j$, $A_j+C_j=U_j$; as $(S\cap U_j)\cap U_{j+1}=S\cap U_{j+1}$ and $C_j\cap U_{j+1}=0$, modularity gives
\[
 \begin{aligned}
 \lambda(G_j(S))&=\lambda(A_j)+\lambda(C_j)-\lambda(U_j)=\lambda(S\cap U_j)+\lambda(U_{j+1})-\lambda(S\cap U_{j+1})+\lambda(C_j)-\lambda(U_j)\\
 &=\lambda(S\cap U_j)-\lambda(S\cap U_{j+1}).
 \end{aligned}
\]
Since $G_j(S)\subseteq C_j$, the $G_j(S)$ are independent, and as in \eqref{op:eq:dsum} $\lambda(\operatorname{gr}(S))=\sum_{j\le r}\bigl(\lambda(S\cap U_j)-\lambda(S\cap U_{j+1})\bigr)=\lambda(S\cap W)-\lambda(S\cap0)=\lambda(S)$. Lemma~\ref{rp:lem:monotone} for $\phi=\operatorname{gr}$ gives (1), and $\operatorname{gr}_*(\vartheta\cdot x)=\vartheta\cdot\operatorname{gr}_*x$.

(2) Each step $\operatorname{gr}(x_{\ge a})=\sum_jG_j(x_{\ge a})$ with $G_j(x_{\ge a})\subseteq C_j$; apply Lemma~\ref{ex:lem:steps}(3).

(3) As $c$ is nondecreasing, $\{\phi_{tc}\ge b\}=[\beta_{j(b)},\infty)\cap\R$ with $j(b)=\min\{j:tc_j\ge b\}$ ($j(b)=r+1$ if there is no such $j$), so $(t\cdot\Xi_c)_{\ge b}=U_{j(b)}$ for $t>0$ (Lemma~\ref{ex:lem:steps}(2)). Let $t>0$, $z$ a step-finite point and $s\in\R$.

For $a\in\R$, $j(s-a)\le j$ if and only if $a\ge s-tc_j$; so every term $z_{\ge a}\cap U_{j(s-a)}$ of $(z+t\cdot\Xi_c)_{\ge s}$ with $j(s-a)\le r$ lies in $z_{\ge s-tc_j}\cap U_j$ for $j=j(s-a)$, and the term for $a=s-tc_j$ contains $z_{\ge s-tc_j}\cap U_j$. Hence
\begin{equation}\label{ex:eq:gradesum}
 (z+t\cdot\Xi_c)_{\ge s}=\sum_{j\le r}z_{\ge s-tc_j}\cap U_j .
\end{equation}
For $z=x$ step-finite put $X_j=x_{\ge s-tc_j}$, so $X_0\subseteq X_1\subseteq\dots\subseteq X_r$, and $T=\sum_jX_j\cap U_j$. For $l\le r$, the modular law ($\sum_{j\ge l}X_j\cap U_j\subseteq U_l$) and $\sum_{j<l}X_j\cap U_j\subseteq X_l$ give
\[
 X_l\cap U_l\subseteq T\cap U_l=\Bigl(\bigl(\textstyle\sum_{j<l}X_j\cap U_j\bigr)\cap U_l\Bigr)+\textstyle\sum_{j\ge l}X_j\cap U_j\subseteq(X_l\cap U_l)+U_{l+1},
\]
so $(T\cap U_l)+U_{l+1}=(X_l\cap U_l)+U_{l+1}$ and $G_l(T)=G_l(X_l)$. By \eqref{ex:eq:gradesum},
\[
 \operatorname{gr}((x+t\cdot\Xi_c)_{\ge s})=\sum_lG_l(x_{\ge s-tc_l}).
\]
The point $\operatorname{gr}_*x$ is step-finite, and by the uniqueness of components $(\operatorname{gr}_*x)_{\ge a}\cap U_j=\sum_{l\ge j}G_l(x_{\ge a})$; by \eqref{ex:eq:gradesum} for $z=\operatorname{gr}_*x$ and as $x_{\ge s-tc_j}\subseteq x_{\ge s-tc_l}$ for $j\le l$,
\[
 (\operatorname{gr}_*x+t\cdot\Xi_c)_{\ge s}=\sum_{j\le r}\ \sum_{l\ge j}G_l(x_{\ge s-tc_j})=\sum_{l\le r}G_l(x_{\ge s-tc_l}) .
\]
So $\operatorname{gr}_*(x+t\cdot\Xi_c)=\operatorname{gr}_*x+t\cdot\Xi_c$, which is (3) for step-finite $x$ by Proposition~\ref{rp:prop:points}(1); for $t=0$, (3) is $x\boxplus0=x$ (Lemma~\ref{rp:lem:inner}(2)). For a point $x$ take step-finite $x_k\to x$ (Lemma~\ref{rp:lem:densecomplete}(1)); both sides of (3) are continuous in $x$ by (1) and ($\Phi$2).
\end{proof}

For a point $\Xi$, points $x,y$ and $t\ge0$ put $\operatorname{dist}^\Xi_t(x,y)=\operatorname{dist}(x\boxplus t\cdot\Xi,\ y\boxplus t\cdot\Xi)$, so $d_\Xi(x,y)=\inf_{t\ge0}\operatorname{dist}^\Xi_t(x,y)$.

\begin{lemma}[Asymptotic distance]\label{ex:inp:quot}
Let $\Xi$ be a point of a filtered space $\mathcal M$ over $K$, $x,y,z$ points and $s,t,c\ge0$.
\begin{enumerate}
\item $(x\boxplus s\cdot\Xi)\boxplus t\cdot\Xi=x\boxplus(s+t)\cdot\Xi$. Hence $\operatorname{dist}^\Xi_t(x,y)$ is nonincreasing in $t$, $d_\Xi(x,y)=\lim_{t\to\infty}\operatorname{dist}^\Xi_t(x,y)\le\operatorname{dist}(x,y)$, $d_\Xi(x,y)=d_\Xi(y,x)$, $d_\Xi(x,z)\le d_\Xi(x,y)+d_\Xi(y,z)$ and $d_\Xi(c\cdot x,c\cdot y)=c\,d_\Xi(x,y)$.
\item If $\Xi'$ is opposite to $\Xi$ and $x,y$ are split by $(\Xi,\Xi')$, then $\operatorname{dist}^\Xi_t(x,y)=\operatorname{dist}(x,y)$; so $d_\Xi(x,y)=\operatorname{dist}(x,y)$.
\item If $\Xi$ has an opposite point and $x\simeq_\Xi y$, then $\operatorname{law}(x)=\operatorname{law}(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let first $x,\Xi$ be step-finite and $s,t>0$, with the grid $\Gamma$, $F$, $f_1$, $f_2$ of the pair $(x,\Xi)$ (before Lemma~\ref{rp:lem:sum}). The steps of $s\cdot\Xi$ are those of $\Xi$, at the values $s\gamma_j$; so the pair $(x,s\cdot\Xi)$ has the same grid and $F$, with $f_1$ and $sf_2$. By Lemma~\ref{rp:lem:sum}(3) and \eqref{rp:eq:levels},
\[
 (x+s\cdot\Xi)_{\ge a}=F(\{f_1+sf_2\ge a\}),\qquad (t\cdot\Xi)_{\ge b}=F(\{tf_2\ge b\}).
\]
By Lemma~\ref{rp:lem:sum}(1) and $\bigvee_aF(D_a)=F(\bigcup_aD_a)$,
\[
 \begin{aligned}
 \bigl((x+s\cdot\Xi)+t\cdot\Xi\bigr)_{\ge c'}&=\bigvee_aF\bigl(\{f_1+sf_2\ge a\}\cap\{tf_2\ge c'-a\}\bigr)\\
 &=F(\{f_1+(s+t)f_2\ge c'\})=\bigl(x+(s+t)\cdot\Xi\bigr)_{\ge c'},
 \end{aligned}
\]
as $q\in\Gamma$ lies in one of the sets of the union if and only if $f_1(q)+(s+t)f_2(q)\ge c'$ (take $a=f_1(q)+sf_2(q)$). As $x+s\cdot\Xi$ is step-finite, Proposition~\ref{rp:prop:points}(1) gives the identity; for $s=0$ or $t=0$ it is $u\boxplus0=u$ and $0\cdot\Xi=0$.

For points $x,\Xi$ take step-finite $x_k\to x$, $\Xi_k\to\Xi$ (Lemma~\ref{rp:lem:densecomplete}(1)); by ($\Phi$1), ($\Phi$2), $\operatorname{dist}((x_k\boxplus s\cdot\Xi_k)\boxplus t\cdot\Xi_k,(x\boxplus s\cdot\Xi)\boxplus t\cdot\Xi)\le\operatorname{dist}(x_k,x)+(s+t)\operatorname{dist}(\Xi_k,\Xi)$, and likewise for the right side.

By the identity and ($\Phi$2), $\operatorname{dist}^\Xi_{s+t}(x,y)=\operatorname{dist}((x\boxplus s\cdot\Xi)\boxplus t\cdot\Xi,(y\boxplus s\cdot\Xi)\boxplus t\cdot\Xi)\le\operatorname{dist}^\Xi_s(x,y)$, and $\operatorname{dist}^\Xi_0=\operatorname{dist}$. So the infimum is the limit, and symmetry and the triangle inequality pass from $\operatorname{dist}^\Xi_t$ to the limit.

For $c>0$, $c\cdot(x\boxplus s\cdot\Xi)=c\cdot x\boxplus(cs)\cdot\Xi$ (Lemma~\ref{ex:lem:basic}(1), whose proof uses only the metric and $\boxplus$), so $\operatorname{dist}^\Xi_{cs}(c\cdot x,c\cdot y)=c\operatorname{dist}^\Xi_s(x,y)$ by ($\Phi$1); let $s\to\infty$. For $c=0$ both sides vanish.

(2) By Lemma~\ref{ex:lem:basic}(1), $t\cdot\Xi\boxplus t\cdot\Xi'=t\cdot0=0$, and $\langle w,t\cdot\Xi\rangle+\langle w,t\cdot\Xi'\rangle=t(\langle w,\Xi\rangle+\langle w,\Xi'\rangle)$ for every point $w$ (Lemma~\ref{rp:lem:inner}(1)); so the points split by $(\Xi,\Xi')$, among them $x$, $y$ and $t\cdot\Xi$, are split by $(t\cdot\Xi,t\cdot\Xi')$ (Lemma~\ref{gm:lem:split}(2),(3)), and so are $x\boxplus t\cdot\Xi$, $y\boxplus t\cdot\Xi$. By Lemma~\ref{gm:lem:split}(4) and ($\Phi$2),
\[
 \operatorname{dist}(x,y)=\operatorname{dist}\bigl((x\boxplus t\cdot\Xi)\boxplus t\cdot\Xi',(y\boxplus t\cdot\Xi)\boxplus t\cdot\Xi'\bigr)\le\operatorname{dist}^\Xi_t(x,y)\le\operatorname{dist}(x,y).
\]

(3) Let $\Xi'$ be opposite to $\Xi$ and $\varepsilon>0$. Choose $t\ge0$ with $\operatorname{dist}^\Xi_t(x,y)<\varepsilon$, and then, by Lemma~\ref{ex:lem:steps}(4), $\beta_1<\dots<\beta_r$ and $c_0<\dots<c_r$ with $t\operatorname{dist}(\Xi,\Xi_c)<\varepsilon$. By ($\Phi$2) and ($\Phi$1), $\operatorname{dist}(w\boxplus t\cdot\Xi_c,w\boxplus t\cdot\Xi)\le t\operatorname{dist}(\Xi_c,\Xi)$ for every point $w$.

By Lemma~\ref{ex:lem:grade}(2), (2) for the opposite pair $(\Xi_c,\Xi_{-c})$ (Lemma~\ref{ex:lem:steps}(2)), Lemma~\ref{ex:lem:grade}(3) and (1),
\[
 \begin{aligned}
 \operatorname{dist}(\operatorname{gr}_*x,\operatorname{gr}_*y)&=\operatorname{dist}(\operatorname{gr}_*x\boxplus t\cdot\Xi_c,\operatorname{gr}_*y\boxplus t\cdot\Xi_c)=\operatorname{dist}\bigl(\operatorname{gr}_*(x\boxplus t\cdot\Xi_c),\operatorname{gr}_*(y\boxplus t\cdot\Xi_c)\bigr)\\
 &\le\operatorname{dist}(x\boxplus t\cdot\Xi_c,y\boxplus t\cdot\Xi_c)\le\operatorname{dist}^\Xi_t(x,y)+2t\operatorname{dist}(\Xi_c,\Xi)<3\varepsilon .
 \end{aligned}
\]
For a bounded function $\varphi$ on $\R$ with Lipschitz constant $L$, Lemma~\ref{ex:lem:grade}(1), the marginals of $\nu_{\operatorname{gr}_*x,\operatorname{gr}_*y}$ (Lemma~\ref{rp:lem:coupling}) and Lemma~\ref{rp:lem:metric}(4) give
\[
 \Bigl|\int\varphi\,d\operatorname{law}(x)-\int\varphi\,d\operatorname{law}(y)\Bigr|\le L\int|u-v|\,d\nu_{\operatorname{gr}_*x,\operatorname{gr}_*y}\le L\operatorname{dist}(\operatorname{gr}_*x,\operatorname{gr}_*y)<3L\varepsilon .
\]
As $\varepsilon$ is arbitrary, $\int\varphi\,d\operatorname{law}(x)=\int\varphi\,d\operatorname{law}(y)$ for all such $\varphi$. Applied to $\varphi_k(u)=\min(1,\max(0,k(u-a)+1))$, which decrease to $\mathbb 1_{[a,\infty)}$, this gives $\operatorname{law}(x)([a,\infty))=\operatorname{law}(y)([a,\infty))$ for all $a$ (monotone convergence), hence $\operatorname{law}(x)=\operatorname{law}(y)$.
\end{proof}

\subsection{Comparison and quotients of cones}\label{nf:heading381}
We compare the cones by passing to their quotients. We use the notation of \S\ref{ex:sss:cone}.

\begin{lemma}[Comparison along $\simeq_\Xi$]\label{ex:lem:quot}
Let $\Xi,\Xi'$ be opposite points of a filtered space $\mathcal M$ over $K$, $x,x'$ points and $y,y',u$ points split by $(\Xi,\Xi')$, with $x\simeq_\Xi y$ and $x'\simeq_\Xi y'$. Then $\operatorname{law}(x)=\operatorname{law}(y)$, $\langle x,u\rangle\le\langle y,u\rangle$ and $\langle x,x'\rangle\le\langle y,y'\rangle$; if moreover $\langle y,y'\rangle\le\langle x,x'\rangle$, then $x\boxplus x'\simeq_\Xi y\boxplus y'$.
\end{lemma}

\begin{proof}
Write $d=d_\Xi$. By Lemma~\ref{ex:inp:quot}(3), $\operatorname{law}(x)=\operatorname{law}(y)$ and $\operatorname{law}(x')=\operatorname{law}(y')$, so $\|x\|=\|y\|$ and $\|x'\|=\|y'\|$ (Lemma~\ref{rp:lem:metric}(5)). By Lemma~\ref{ex:inp:quot}(1),(2),
\begin{equation}\label{ex:eq:dcomp}
\begin{aligned}
 \operatorname{dist}(y,u)&=d(y,u)\le d(y,x)+d(x,u)=d(x,u)\le\operatorname{dist}(x,u),\\
 \operatorname{dist}(y,y')&=d(y,y')\le d(y,x)+d(x,x')+d(x',y')=d(x,x')\le\operatorname{dist}(x,x').
\end{aligned}
\end{equation}
As $\langle a,b\rangle=\frac12(\|a\|^2+\|b\|^2-\operatorname{dist}(a,b)^2)$, this gives $\langle x,u\rangle\le\langle y,u\rangle$ and $\langle x,x'\rangle\le\langle y,y'\rangle$.

\emph{Sums.} Let $\langle y,y'\rangle\le\langle x,x'\rangle$. Then $\langle x,x'\rangle=\langle y,y'\rangle$, so $\operatorname{dist}(x,x')=\operatorname{dist}(y,y')=:D$, and $d(x,x')=D$ by \eqref{ex:eq:dcomp}. Let $m=m(x,x')$ and $n=m(y,y')$. By Lemma~\ref{id:lem:flat}(1) and Lemma~\ref{ex:inp:quot}(1),
\[
 d(m,x),\ d(m,x')\le\tfrac D2,\qquad d(n,x)\le d(n,y)+d(y,x)\le\tfrac D2,\qquad d(n,x')\le d(n,y')+d(y',x')\le\tfrac D2 .
\]
For $t\ge0$ let $\mu_t$ be the midpoint of $(m\boxplus t\cdot\Xi,n\boxplus t\cdot\Xi)$. By \eqref{rp:eq:CN} at $z=x\boxplus t\cdot\Xi$ and at $z=x'\boxplus t\cdot\Xi$, added, and by $a^2+b^2\ge\frac12(a+b)^2$ and the triangle inequality $\operatorname{dist}(x\boxplus t\cdot\Xi,\mu_t)+\operatorname{dist}(x'\boxplus t\cdot\Xi,\mu_t)\ge\operatorname{dist}^\Xi_t(x,x')\ge d(x,x')=D$,
\[
 \tfrac12D^2\le\tfrac12\bigl(\operatorname{dist}^\Xi_t(x,m)^2+\operatorname{dist}^\Xi_t(x,n)^2+\operatorname{dist}^\Xi_t(x',m)^2+\operatorname{dist}^\Xi_t(x',n)^2\bigr)-\tfrac12\operatorname{dist}^\Xi_t(m,n)^2 .
\]
Letting $t\to\infty$ (Lemma~\ref{ex:inp:quot}(1)),
\[
 \frac12d(m,n)^2\le\frac12\cdot4\cdot\frac{D^2}4-\frac12D^2=0.
\]
As $x\boxplus x'=2\cdot m$ and $y\boxplus y'=2\cdot n$ (Definition~\ref{rp:def:boxplus}), Lemma~\ref{ex:inp:quot}(1) gives
\[
 d(x\boxplus x',y\boxplus y')=2\,d(m,n)=0.
\]
\end{proof}

\begin{lemma}[Cones of pairs]\label{ex:lem:cone}
Let $\Xi,\Xi'$ be opposite points of a filtered space $\mathcal M$ over $K$, $\mathcal B$ a flat set of points split by $(\Xi,\Xi')$, and $\mathcal R$ a set of pairs of points such that $y\in\mathcal B$, $x\simeq_\Xi y$ and $\langle y,y'\rangle\le\langle x,x'\rangle$ for all $(x,y),(x',y')\in\mathcal R$.

Let $\operatorname{Sp}(\mathcal R)$ be the smallest set of pairs containing $\mathcal R$ and $(0,0)$ and closed under $(x,y)\mapsto(t\cdot x,t\cdot y)$ $(t\ge0)$ and $\bigl((x,y),(x',y')\bigr)\mapsto(x\boxplus x',y\boxplus y')$. Then for $(x,y),(x',y')\in\operatorname{Sp}(\mathcal R)$:
\begin{enumerate}
\item $y\in\mathcal B$, $x\simeq_\Xi y$ and $\langle x,x'\rangle=\langle y,y'\rangle$;
\item if $y=y'$, then $x=x'$;
\item the cone $\mathcal K$ of $\{x:\ (x,y)\in\mathcal R\}$ equals $\{x:\ (x,y)\in\operatorname{Sp}(\mathcal R)\text{ for some }y\}$, and it is flat.
\end{enumerate}
\end{lemma}

\begin{proof}
All assertions about $\operatorname{Sp}(\mathcal R)$ are proved by induction on the construction of its elements (generators, $(0,0)$, $t\cdot$, $\boxplus$).

\emph{Step 1: $y\in\mathcal B$.} $\mathcal B$ contains $0$ and is closed under $\boxplus$ and $t\cdot$.

\emph{Step 2.} Let $v\in\mathcal B$ and $u$ a point with $\langle v,b\rangle\le\langle u,a\rangle$ for all $(a,b)\in\mathcal R$. Then $\langle v,y\rangle\le\langle u,x\rangle$ for all $(x,y)\in\operatorname{Sp}(\mathcal R)$: for $(0,0)$ both sides vanish; $\langle v,t\cdot y\rangle=t\langle v,y\rangle\le t\langle u,x\rangle=\langle u,t\cdot x\rangle$ (Lemma~\ref{rp:lem:inner}(1)); and by flatness of $\mathcal B$ (Step~1) and Lemma~\ref{rp:lem:inner}(3),
\[
 \langle v,y\boxplus y'\rangle=\langle v,y\rangle+\langle v,y'\rangle\le\langle u,x\rangle+\langle u,x'\rangle\le\langle u,x\boxplus x'\rangle .
\]

\emph{Step 3: $\langle y,y'\rangle\le\langle x,x'\rangle$ on $\operatorname{Sp}(\mathcal R)$.} For $(a,b)\in\mathcal R$, Step~2 with $(u,v)=(a,b)$ (hypothesis on $\mathcal R$) gives $\langle b,y\rangle\le\langle a,x\rangle$ for $(x,y)\in\operatorname{Sp}(\mathcal R)$. For fixed $(x,y)\in\operatorname{Sp}(\mathcal R)$ this is the hypothesis of Step~2 for $(u,v)=(x,y)$, which gives $\langle y,y'\rangle\le\langle x,x'\rangle$ for $(x',y')\in\operatorname{Sp}(\mathcal R)$.

\emph{Step 4: $x\simeq_\Xi y$.} For generators this is the hypothesis, and $d_\Xi(0,0)=0$. For $t>0$, $t\cdot(x\boxplus s\cdot\Xi)=t\cdot x\boxplus(ts)\cdot\Xi$ (Lemma~\ref{ex:lem:basic}(1), whose proof uses only the metric and $\boxplus$, and so holds in every filtered space) and $\operatorname{dist}(t\cdot u,t\cdot u')=t\operatorname{dist}(u,u')$, so $d_\Xi(t\cdot x,t\cdot y)=t\,d_\Xi(x,y)$; for $t=0$, $0\cdot x=0=0\cdot y$.

For $\boxplus$: by Steps~1 and~3 and the induction hypothesis, Lemma~\ref{ex:lem:quot} applies to $x,x',y,y'$ and gives $x\boxplus x'\simeq_\Xi y\boxplus y'$.

(1) By Steps~1 and~4, Lemma~\ref{ex:lem:quot} gives $\langle x,x'\rangle\le\langle y,y'\rangle$; Step~3 gives the converse.

(2) By (1) for the pairs $(x,y),(x',y)$, Lemma~\ref{rp:lem:metric}(5) gives
\[
 \operatorname{dist}(x,x')^2=\|x\|^2+\|x'\|^2-2\langle x,x'\rangle=\|y\|^2+\|y\|^2-2\|y\|^2=0 .
\]

(3) Let $\mathcal K'=\{x:\ (x,y)\in\operatorname{Sp}(\mathcal R)\text{ for some }y\}$. By induction on the construction of the elements of $\operatorname{Sp}(\mathcal R)$, $x\in\mathcal K$ for $(x,y)\in\operatorname{Sp}(\mathcal R)$: for $(x,y)\in\mathcal R$ by definition, $0\in\mathcal K$, and $t\cdot x$, $x\boxplus x'\in\mathcal K$ if $x,x'\in\mathcal K$.

Conversely, $\mathcal K'$ contains $\{x:(x,y)\in\mathcal R\}$ and $0$ (from $(0,0)$), and it is closed under $t\cdot$ and $\boxplus$, as $(t\cdot x,t\cdot y)$ and $(x\boxplus x',y\boxplus y')$ lie in $\operatorname{Sp}(\mathcal R)$ with $(x,y),(x',y')$; by induction on the number of operations $\boxplus$, $t\cdot$ that produce an element of the cone, $\mathcal K\subseteq\mathcal K'$.

So $\mathcal K=\mathcal K'$. $\mathcal K$ contains $0$ and is closed under $\boxplus$ and $t\cdot$. For $(x,y),(x',y'),(z,w)\in\operatorname{Sp}(\mathcal R)$, by (1) and Step~1,
\[
 \langle z,x\boxplus x'\rangle=\langle w,y\boxplus y'\rangle=\langle w,y\rangle+\langle w,y'\rangle=\langle z,x\rangle+\langle z,x'\rangle .\qedhere
\]
\end{proof}

\begin{lemma}[Sums of dominating families]\label{ex:lem:gen}
Assume (PC3). Let $\Gamma$ be a finite abelian group, $x$ a centred equivariant family and $y,y',z$ equivariant families on $\Gamma$ with $z(E)=y(E)\boxplus y'(E)$ for all uniform $E:\Omega_0\to\Gamma$. If $x\preccurlyeq y$, then $x\preccurlyeq z$.
\end{lemma}

\begin{proof}
Let $(E,E')$ be jointly uniform. By Lemma~\ref{ex:lem:prob}(2), $E$ and $E+E'$ are uniform and independent of $E'$. The points $x(E+E')$, $x(E)$ are centred and measurable with respect to $E+E'$, resp.\ $E$, and $y(E')$, $y'(E')$ are measurable with respect to $E'$. By Lemma~\ref{ex:lem:basic}(4), applied twice, and $x\preccurlyeq y$,
\[
 x(E+E')\boxplus z(E')=\bigl(x(E+E')\boxplus y(E')\bigr)\boxplus y'(E')=\bigl(x(E)\boxplus y(E')\bigr)\boxplus y'(E')=x(E)\boxplus z(E').\qedhere
\]
\end{proof}

\begin{lemma}[Joint flat sets]\label{ex:lem:joint}
Assume (PC3). Let $Z_1,\dots,Z_r$ be variables such that $Z_k$ is independent of $T_{k+1}=(Z_{k+1},\dots,Z_r)$ for $k<r$, and $\mathcal K_k$ a flat set of centred points measurable with respect to $Z_k$ $(k\le r)$. Then
\[
 \mathcal L=\Bigl\{\mathop{\boxplus}_{k\le r}x_k:\ x_k\in\mathcal K_k\Bigr\}
\]
is a flat set of centred points measurable with respect to $(Z_1,\dots,Z_r)$, it contains $\mathcal K_1,\dots,\mathcal K_r$, and for $x_k,x'_k\in\mathcal K_k$
\[
 \Bigl(\mathop{\boxplus}_{k\le r}x_k\Bigr)\boxplus\Bigl(\mathop{\boxplus}_{k\le r}x'_k\Bigr)=\mathop{\boxplus}_{k\le r}(x_k\boxplus x'_k),\qquad \Bigl\langle\mathop{\boxplus}_{k\le r}x_k,\mathop{\boxplus}_{k\le r}x'_k\Bigr\rangle=\sum_{k\le r}\langle x_k,x'_k\rangle .
\]
\end{lemma}

\begin{proof}
Let $\mathcal L_k$ be the set of iterated sums $\boxplus_{k\le l\le r}x_l$ ($x_l\in\mathcal K_l$), and $\mathcal L_{r+1}=\{0\}$; so $\mathcal L=\mathcal L_1$. We show by downward induction on $k$ that $\mathcal L_k$ is a flat set of centred points measurable with respect to $T_k$, containing $\mathcal K_k$ and $\mathcal L_{k+1}$, with
\begin{equation}\label{ex:eq:joint}
 (x\boxplus w)\boxplus(x'\boxplus w')=(x\boxplus x')\boxplus(w\boxplus w'),\qquad \langle x\boxplus w,x'\boxplus w'\rangle=\langle x,x'\rangle+\langle w,w'\rangle
\end{equation}
for $x,x'\in\mathcal K_k$, $w,w'\in\mathcal L_{k+1}$. For $k=r+1$ there is nothing to prove ($0$ is centred). Let $k\le r$. The variables $Z_k$ and $T_{k+1}$ are independent (for $k=r$, $T_{r+1}$ is constant), $x,x',x\boxplus x'\in\mathcal K_k$ are centred and measurable with respect to $Z_k$, and $w,w'$ are measurable with respect to $T_{k+1}$; (PC3) gives \eqref{ex:eq:joint}.

An invariant point $q$ is measurable with respect to every variable; (PC3) with $(x,0,w,q)$ and Lemma~\ref{rp:lem:inner}(2) give $\langle x\boxplus w,q\rangle=\langle x\boxplus w,0\boxplus q\rangle=\langle x,0\rangle+\langle w,q\rangle\le0$, as $w$ is centred; so the points of $\mathcal L_k$ are centred.

They are measurable with respect to $T_k$ by Lemma~\ref{ex:lem:basic}(2), as $Z_k$ and $T_{k+1}$ are functions of $T_k$. $\mathcal L_k$ contains $0=0\boxplus0$, $x=x\boxplus0$ and $w=0\boxplus w$; it is closed under $t\cdot$ by Lemma~\ref{ex:lem:basic}(1) and under $\boxplus$ by \eqref{ex:eq:joint}.

For $z\in\mathcal K_k$, $v\in\mathcal L_{k+1}$, by \eqref{ex:eq:joint} and flatness of $\mathcal K_k$, $\mathcal L_{k+1}$,
\[
 \langle z\boxplus v,(x\boxplus w)\boxplus(x'\boxplus w')\rangle=\langle z,x\boxplus x'\rangle+\langle v,w\boxplus w'\rangle=\langle z\boxplus v,x\boxplus w\rangle+\langle z\boxplus v,x'\boxplus w'\rangle .
\]
The two displayed formulas follow from \eqref{ex:eq:joint} by downward induction on $k$, applied to $A_k=\boxplus_{k\le l\le r}x_l=x_k\boxplus A_{k+1}$ and $A'_k=x'_k\boxplus A'_{k+1}$ ($A_{r+1}=A'_{r+1}=0$, where $0\boxplus0=0$ and $\langle0,0\rangle=0$): as $A_{k+1},A'_{k+1}\in\mathcal L_{k+1}$ and $x_l\boxplus x'_l\in\mathcal K_l$,
\[
\begin{aligned}
 &A_k\boxplus A'_k=(x_k\boxplus x'_k)\boxplus(A_{k+1}\boxplus A'_{k+1})=\mathop{\boxplus}_{k\le l\le r}(x_l\boxplus x'_l),\\
 &\langle A_k,A'_k\rangle=\langle x_k,x'_k\rangle+\langle A_{k+1},A'_{k+1}\rangle=\sum_{k\le l\le r}\langle x_l,x'_l\rangle,
\end{aligned}
\]
the second equalities by the induction hypothesis; $k=1$ gives the formulas.
\end{proof}

\begin{lemma}[Digit sums]\label{ex:lem:digit}
Let $(\mathfrak W',F)$ be a filtered space with partition points satisfying (PC2), (PC3), $D$ a digit filtration on $\mathfrak W'$, $n\ge1$ and $E:\Omega_0\to\Z/p^n\Z$ uniform.
\begin{enumerate}
\item For uniform $e:\Omega_0\to\F_p$, weight functions $\gamma,\gamma'$ and $c\ge0$: $\Gamma_{\gamma+\gamma'}(e)=\Gamma_\gamma(e)\boxplus\Gamma_{\gamma'}(e)$, $\Gamma_{c\gamma}(e)=c\cdot\Gamma_\gamma(e)$, in particular $\Gamma_0(e)=0$, and $\langle\Gamma_\gamma(e),\Gamma_{\gamma'}(e)\rangle=\int\gamma\gamma'\,dm_D$; $\Gamma_\gamma(e)$ is measurable with respect to $e$.
\item $\Delta^j_{\gamma'}(E^{[j]})=\Delta^n_{\gamma'^{<j}}(E)$ for weight functions $\gamma'$ and $j\le n$, and $\Delta^n_1(E)=\eta(E)$.
\item Assume that $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone}(a) ($m_D=m_p$, and $\Gamma_\gamma(e)$ centred for weight functions $\gamma$ and uniform $e$). For weight functions $\gamma_i,\gamma'_i$ $(i<n)$ and $c\ge0$, the point $\Delta^n_{(\gamma_i)}(E)$ is centred and measurable with respect to $E$, and
\[
 \Delta^n_{(\gamma_i+\gamma'_i)}(E)=\Delta^n_{(\gamma_i)}(E)\boxplus\Delta^n_{(\gamma'_i)}(E),\qquad \Delta^n_{(c\gamma_i)}(E)=c\cdot\Delta^n_{(\gamma_i)}(E),
\]
\[
 \bigl\langle\Delta^n_{(\gamma_i)}(E),\Delta^n_{(\gamma'_i)}(E)\bigr\rangle=\sum_{i<n}\kappa(\gamma_i,\gamma'_i).
\]
In particular, $\mathcal B_E$ is a flat set of centred points.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $B_{\mathrm{id}}=(\mathcal M_0,X,(X^\gamma,m),\phi)$. By (D3) with $\iota=\mathrm{id}$, $d=e_0$, $\Gamma_\gamma(S^{(p)}_0)=\phi_*X^\gamma_F(e_0)$. By (W1), (W2), (W3), (D2) and Lemma~\ref{rp:lem:inner}(6) ($\phi_*$ is an isometry fixing $0$ and commuting with $\boxplus$, $t\cdot$, so it preserves $\langle\cdot,\cdot\rangle$),
\[
 \Gamma_{\gamma+\gamma'}(S^{(p)}_0)=\Gamma_\gamma(S^{(p)}_0)\boxplus\Gamma_{\gamma'}(S^{(p)}_0),\quad \Gamma_{c\gamma}(S^{(p)}_0)=c\cdot\Gamma_\gamma(S^{(p)}_0),\quad \langle\Gamma_\gamma(S^{(p)}_0),\Gamma_{\gamma'}(S^{(p)}_0)\rangle=\int\gamma\gamma'\,dm_D .
\]
The variables $e$ and $S^{(p)}_0$ depend on finite sets and are uniform on $\F_p$, so by (H2) of Lemma~\ref{md:lem:hom} there is $h\in\mathcal G$ with $h\cdot S^{(p)}_0=e$. By (D1), $\Gamma_{\gamma}(e)=h\cdot\Gamma_\gamma(S^{(p)}_0)$ for all $\gamma$, and $h$ is an isometry fixing $0$ and commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)); this gives the three identities for $e$. For $c=0$, $\Gamma_0(e)=0\cdot\Gamma_\gamma(e)=0$. If $h\cdot e=e$, then $h\cdot\Gamma_\gamma(e)=\Gamma_\gamma(e)$ by (D1).

(2) For $i<j$ write $\tilde E=Qp^j+R$ with $0\le R<p^j$; then $R$ is the representative of $E^{[j]}$ and $\lfloor\tilde E/p^i\rfloor=Qp^{j-i}+\lfloor R/p^i\rfloor$, so $\delta_i(E^{[j]})=\delta_i(E)$. Hence the terms of the iterated sum $\Delta^n_{\gamma'^{<j}}(E)$ are $\Gamma_{\gamma'}(\delta_i(E^{[j]}))$ for $i<j$ and $\Gamma_0(\delta_i(E))=0$ for $j\le i<n$ (by (1)); by $0\boxplus0=0$ and $x\boxplus0=x$ (Lemma~\ref{rp:lem:inner}(2)),
\[
 \Delta^n_{\gamma'^{<j}}(E)=\boxplus_{i<j}\Gamma_{\gamma'}(\delta_i(E^{[j]}))=\Delta^j_{\gamma'}(E^{[j]}).
\]

Put $V_i=\delta_i(E)$ and $T_i=(V_i,\dots,V_{n-1})$ $(i<n)$. The base $p$ expansion of $\tilde E\in\{0,\dots,p^n-1\}$ shows that $T_0$ is a bijective image of $E$; so $T_0$ is uniform on $\F_p^n$, $\pi_{T_0}=\pi_E$, and for $i<n-1$ the uniform variables $V_i$ and $T_{i+1}$ are jointly uniform, hence independent (Lemma~\ref{ex:lem:prob}(2)).

As $T_i$ and $(V_i,T_{i+1})$ define the same partition, (PC2) gives $\eta(T_i)=\eta(V_i)\boxplus\eta(T_{i+1})$ for $i<n-1$, and $\eta(T_{n-1})=\eta(V_{n-1})\boxplus0$. By downward induction and (D4),
\[
 \eta(E)=\eta(T_0)=\mathop{\boxplus}_{i<n}\eta(V_i)=\mathop{\boxplus}_{i<n}\Gamma_1(V_i)=\Delta^n_1(E).
\]

(3) With $V_i$, $T_i$ as in (2), $V_i$ is independent of $T_{i+1}$. Let $\mathcal K_i=\{\Gamma_\gamma(V_i):\ \gamma\text{ a weight function}\}$. By (1) and Proposition~\ref{ex:inp:dcone}(a), $\mathcal K_i$ consists of centred points measurable with respect to $V_i$, contains $0=\Gamma_0(V_i)$, is closed under $\boxplus$ and $t\cdot$, and is flat, as $\langle\Gamma_{\gamma''}(V_i),\Gamma_{\gamma+\gamma'}(V_i)\rangle=\int\gamma''(\gamma+\gamma')\,dm_D$ is additive in $(\gamma,\gamma')$.

Lemma~\ref{ex:lem:joint} for $Z_{k}=V_{k-1}$ $(1\le k\le n)$ shows that $\Delta^n_{(\gamma_i)}(E)=\boxplus_{i<n}\Gamma_{\gamma_i}(V_i)$ is centred and measurable with respect to $T_0$, hence with respect to $E$, and that
\[
 \Delta^n_{(\gamma_i)}(E)\boxplus\Delta^n_{(\gamma'_i)}(E)=\mathop{\boxplus}_{i<n}\bigl(\Gamma_{\gamma_i}(V_i)\boxplus\Gamma_{\gamma'_i}(V_i)\bigr)=\Delta^n_{(\gamma_i+\gamma'_i)}(E),
\]
\[
 \bigl\langle\Delta^n_{(\gamma_i)}(E),\Delta^n_{(\gamma'_i)}(E)\bigr\rangle=\sum_{i<n}\int\gamma_i\gamma'_i\,dm_D ,
\]
and the last sum is $\sum_{i<n}\kappa(\gamma_i,\gamma'_i)$ as $m_D=m_p$. By Lemma~\ref{ex:lem:basic}(1),
\[
 c\cdot\boxplus_{i<n}\Gamma_{\gamma_i}(V_i)=\boxplus_{i<n}c\cdot\Gamma_{\gamma_i}(V_i)=\Delta^n_{(c\gamma_i)}(E).
\]
Hence $\Delta^n_{(0)}(E)=0\in\mathcal B_E$, $\mathcal B_E$ is closed under $\boxplus$ and $t\cdot$, and for $z=\Delta^n_{(\gamma''_i)}(E)$
\[
 \bigl\langle z,\Delta^n_{(\gamma_i)}(E)\boxplus\Delta^n_{(\gamma'_i)}(E)\bigr\rangle=\sum_{i<n}\kappa(\gamma''_i,\gamma_i+\gamma'_i)=\langle z,\Delta^n_{(\gamma_i)}(E)\rangle+\langle z,\Delta^n_{(\gamma'_i)}(E)\rangle .\qedhere
\]
\end{proof}

\emph{Factor pairs.} For a finite set $I\subset\N^2$ let $\omega_I:\Omega_0\to\Omega_I$, $\omega\mapsto\omega|_I$; it depends on $I$ and $\pi_{\omega_I}=\pi_I$. Put
\[
 \eta_I=\eta(\omega_I)=F([\pi_I]),\qquad \theta_I=F(x_I)
\]
(Definition~\ref{mp:def:pspace}). Points supported on a finite set are as in \S\ref{id:sss:supp}. If $g\in\mathcal G$ acts through $U$ and $y$ is supported on $I$, then $g\cdot y$ is supported on $I\cup U$: an $h\in\mathcal G$ acting through a finite set disjoint from $I\cup U$ commutes with $g$, as $g$ and $h$ change disjoint sets of coordinates, so $h\cdot(g\cdot y)=g\cdot(h\cdot y)=g\cdot y$.

A point measurable with respect to a variable depending on $I$ is supported on $I$ (step \emph{Supports} of the proof of Proposition~\ref{id:prop:pc3}).

\begin{lemma}[Splitting by factor pairs]\label{ex:inp:box}
Let $(\mathfrak W,F)$ be a dense filtered space with partition points and $I\subset\N^2$ a finite set. Every point of $\mathfrak W$ supported on $I$ is split by $(\eta_I,\theta_I)$.
\end{lemma}

\begin{proof}
This is Proposition~\ref{fb:prop:factor}: there $\eta_I=\eta(Z_I)=F(1_I)$ and $\theta_I=F(x_I)$ with $Z_I=\omega|_I=\omega_I$ and $1_I=[\pi_I]$, density is that of \S\ref{mp:sss:defs} (after Definition~\ref{mp:def:pspace}), and the supports of \S\ref{fb:sss:orth} and \S\ref{id:sss:supp} are defined by the same condition.
\end{proof}

\begin{lemma}[Factor pairs]\label{ex:lem:fpair}
Let $(\mathfrak W,F)$ be a filtered space with partition points and $I,A,B\subset\N^2$ finite sets with $A\cap B=\varnothing$.
\begin{enumerate}
\item $\eta_I\boxplus\theta_I=0$, and $\eta_I$, $\theta_I$ are centred and supported on $I$.
\item $\eta_{A\cup B}=\eta_A\boxplus\eta_B$ and $\theta_{A\cup B}=\theta_A\boxplus\theta_B$.
\item If $(\mathfrak W,F)$ is dense, every point supported on a finite set $I'$ with $I\cap I'=\varnothing$ is split by $(\eta_I,\theta_I)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1), (2) This is Lemma~\ref{fb:lem:fpair}(1),(2), with $Z_I=\omega_I$ and $1_I=[\pi_I]$.

(3) By (1) and Corollary~\ref{id:cor:orth}, $\langle\eta_I,y\rangle=\langle\theta_I,y\rangle=0$ for $y$ supported on $I'$; by (1) and Lemma~\ref{gm:lem:split}(2), $y$ is split by $(\eta_I,\theta_I)$.
\end{proof}

\begin{lemma}[Sums of opposite pairs]\label{ex:lem:pairs}
Let $\mathcal M$ be a filtered space over $K$ and $(n_i,n'_i)_{i<r}$ opposite points such that $n_l$ and $n'_l$ are split by $(n_i,n'_i)$ for all $i,l<r$. Put $S=\boxplus_{i<r}n_i$ and $S'=\boxplus_{i<r}n'_i$.
\begin{enumerate}
\item $S\boxplus S'=0$, and every point split by $(n_i,n'_i)$ for all $i<r$ is split by $(S,S')$.
\item If a point $q$ is split by $(n_i,n'_i)$ and $\langle q,n_i\rangle\le0$, $\langle q,n'_i\rangle\le0$ for all $i<r$, then $\langle q,S\rangle=\langle q,S'\rangle=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Two pairs.} Let $(m,m')$, $(n,n')$ be opposite pairs such that $m,m'$ are split by $(n,n')$ and $n,n'$ are split by $(m,m')$. By Lemma~\ref{gm:lem:split}(3), $Q=m'\boxplus n'$ is split by $(m,m')$. By Lemma~\ref{gm:lem:assoc} for the pair $(m,m')$ with $(u,P)=(Q,n)$, and for the pair $(n,n')$ with $(u,P)=(m',n')$, and by Lemma~\ref{rp:lem:inner}(2),
\[
 (m\boxplus n)\boxplus(m'\boxplus n')=Q\boxplus(n\boxplus m)=(Q\boxplus n)\boxplus m,\qquad Q\boxplus n=(m'\boxplus n')\boxplus n=m'\boxplus(n'\boxplus n)=m',
\]
so $(m\boxplus n)\boxplus(m'\boxplus n')=m'\boxplus m=0$. If $z$ is split by $(m,m')$ and by $(n,n')$, then by Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{gm:lem:split}(2) for the three pairs,
\[
 0=\bigl(\langle z,m\rangle+\langle z,m'\rangle\bigr)+\bigl(\langle z,n\rangle+\langle z,n'\rangle\bigr)\le\langle z,m\boxplus n\rangle+\langle z,m'\boxplus n'\rangle\le0,
\]
so $z$ is split by $(m\boxplus n,m'\boxplus n')$.

(1) Induction on $r$. For $r=0$, $S=S'=0$, $0\boxplus0=0$, and every point $z$ has $\langle z,0\rangle+\langle z,0\rangle=0$. Let $r\ge1$ and $S_1=\boxplus_{1\le i<r}n_i$, $S'_1=\boxplus_{1\le i<r}n'_i$, so $S=n_0\boxplus S_1$, $S'=n'_0\boxplus S'_1$. By induction, $S_1\boxplus S'_1=0$ and every point split by $(n_i,n'_i)$ for $1\le i<r$, in particular $n_0$ and $n'_0$, is split by $(S_1,S'_1)$.

By Lemma~\ref{gm:lem:split}(3), $S_1$ and $S'_1$ are split by $(n_0,n'_0)$. The case of two pairs with $(m,m')=(n_0,n'_0)$, $(n,n')=(S_1,S'_1)$ gives (1).

(2) By (1) and Lemma~\ref{gm:lem:split}(2), $\langle q,S\rangle+\langle q,S'\rangle=0$, and $\langle q,n_i\rangle+\langle q,n'_i\rangle=0$ with both terms $\le0$, so $\langle q,n_i\rangle=\langle q,n'_i\rangle=0$. By Lemma~\ref{rp:lem:inner}(3) and induction on the iterated sums, $\langle q,S\rangle\ge\sum_i\langle q,n_i\rangle=0$ and $\langle q,S'\rangle\ge0$. Hence both vanish.
\end{proof}

\begin{lemma}[Opposites of partition points]\label{ex:lem:boxY}
Let $(\mathfrak W,F)$ be a dense filtered space with partition points, $\Gamma$ a finite set and $Y:\Omega_0\to\Gamma$ uniform. There is a centred point $N$ supported on a finite set such that $\eta(Y)\boxplus N=0$ and every point measurable with respect to $Y$ is split by $(\eta(Y),N)$.
\end{lemma}

\begin{proof}
Let $q=|\Gamma|$. If $q=1$, $Y$ is constant, $[\pi_Y]=[\top]=0$ and $\eta(Y)=F(0)=0$ (P1); $N=0$ is centred and supported on $\varnothing$, $0\boxplus0=0$, and every point $z$ is split by $(0,0)$, as $\langle z,0\rangle+\langle z,0\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). Let $q\ge2$, $I=\{f^{(q)}_0\}$ and $\beta:\Z/q\Z\to\Gamma$ a bijection.

The variable $\beta\circ S^{(q)}_0$ depends on $I$ and is uniform on $\Gamma$ (proof of Lemma~\ref{ex:lem:prob}(1)), and it is a bijective image of $\omega_I$. By (H2) of Lemma~\ref{md:lem:hom} there is $g\in\mathcal G$ with $g\cdot Y=\beta\circ S^{(q)}_0$; so $\pi_{g\cdot Y}=\pi_I$ and, by Lemma~\ref{ex:lem:basic}(2), $g\cdot\eta(Y)=\eta(g\cdot Y)=\eta_I$.

Let $x$ be measurable with respect to $Y$. Then $g\cdot x$ is measurable with respect to $g\cdot Y$ (step \emph{Reduction} of the proof of Proposition~\ref{id:prop:pc3}), hence supported on $I$, and split by $(\eta_I,\theta_I)$ by Lemma~\ref{ex:inp:box}. Put $N=g^{-1}\cdot\theta_I$.

By Lemma~\ref{gm:lem:split}(6) for the automorphism $g^{-1}$, $x$ is split by $(g^{-1}\cdot\eta_I,g^{-1}\cdot\theta_I)=(\eta(Y),N)$; by Lemma~\ref{rp:lem:inner}(6) and Lemma~\ref{ex:lem:fpair}(1), $\eta(Y)\boxplus N=g^{-1}\cdot(\eta_I\boxplus\theta_I)=0$.

By Lemma~\ref{id:lem:ren}(3) and the paragraph before Lemma~\ref{ex:inp:box}, $N$ is centred and supported on $I\cup U$, where $g^{-1}$ acts through $U$.
\end{proof}

\begin{lemma}[Transfer along an opposite pair]\label{ex:lem:transfer}
Let $V,V'$ be opposite points of a filtered space $\mathcal M$ over $K$ and $\Xi,x,x'$ points split by $(V,V')$ with $x\simeq_\Xi x'$. Then $x\simeq_{\Xi\boxplus V}x'$.
\end{lemma}

\begin{proof}
Let $t\ge0$. By Lemma~\ref{ex:lem:basic}(1), whose proof uses only the metric and $\boxplus$, $t\cdot V\boxplus t\cdot V'=t\cdot0=0$ and $t\cdot(\Xi\boxplus V)=t\cdot\Xi\boxplus t\cdot V$. A point $z$ split by $(V,V')$ satisfies $\langle z,t\cdot V\rangle+\langle z,t\cdot V'\rangle=t\bigl(\langle z,V\rangle+\langle z,V'\rangle\bigr)=0$ (Lemma~\ref{rp:lem:inner}(1)), so it is split by $(t\cdot V,t\cdot V')$ (Lemma~\ref{gm:lem:split}(2)); this applies to $x$, $x'$ and, by Lemma~\ref{gm:lem:split}(3), to $t\cdot\Xi$. By Lemma~\ref{gm:lem:assoc} for the pair $(t\cdot V,t\cdot V')$ and ($\Phi$2),
\[
 \operatorname{dist}\bigl(x\boxplus t\cdot(\Xi\boxplus V),x'\boxplus t\cdot(\Xi\boxplus V)\bigr)=\operatorname{dist}\bigl((x\boxplus t\cdot\Xi)\boxplus t\cdot V,(x'\boxplus t\cdot\Xi)\boxplus t\cdot V\bigr)\le\operatorname{dist}(x\boxplus t\cdot\Xi,x'\boxplus t\cdot\Xi).
\]
Taking the infimum over $t\ge0$, $d_{\Xi\boxplus V}(x,x')\le d_\Xi(x,x')=0$.
\end{proof}

\begin{lemma}[Weights of $\Xi^N$]\label{ex:lem:xi}
Let $(\mathfrak W,F)$ be a filtered space with partition points satisfying (PC1)--(PC3), $N\ge1$, $E:\Omega_0\to\Z/p^N\Z$ uniform and $V_k=\delta_k(E)$ $(k<N)$. For $c\in\R_{\ge0}^N$ put $Q_E(c)=\boxplus_{k<N}c_k\cdot\eta(V_k)$, and let $\mathbb 1^{<i}\in\R^N$ have the entries $[k<i]$.
\begin{enumerate}
\item The points $Q_E(c)$ form a flat set of centred points measurable with respect to $E$, and $Q_E(c)\boxplus Q_E(c')=Q_E(c+c')$.
\item $\eta(E^{[i]})=Q_E(\mathbb 1^{<i})$ for $i\le N$, and $\Xi^N(E)=Q_E\bigl((N-1-k)_{k<N}\bigr)$.
\item $N=n+1 \Longrightarrow \Xi^{n+1}(E)=\Xi^n(E^{[n]})\boxplus\eta(E^{[n]})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal K_k=\{c\cdot\eta(V_k):\ c\ge0\}$. By (PC1) and Lemma~\ref{ex:lem:basic}(2),(3), its points are centred and measurable with respect to $V_k$; it contains $0=0\cdot\eta(V_k)$, is closed under $t\cdot$ and under $\boxplus$ (Lemma~\ref{rp:lem:inner}(2)), and it is flat, as $\langle a\cdot\eta(V_k),b\cdot\eta(V_k)\boxplus c\cdot\eta(V_k)\rangle=a(b+c)\|\eta(V_k)\|^2$ (Lemma~\ref{rp:lem:inner}(1),(2)).

By the proof of Lemma~\ref{ex:lem:digit}(2), $V_k$ is independent of $T_{k+1}=(V_{k+1},\dots,V_{N-1})$, and $T_0$ is a bijective image of $E$. Lemma~\ref{ex:lem:joint} for $Z_k=V_{k-1}$ $(1\le k\le N)$ and Lemma~\ref{ex:lem:basic}(2) give (1).

(2) For $1\le i\le N$, $E^{[i]}$ is uniform and $\delta_k(E^{[i]})=\delta_k(E)$ for $k<i$ (proof of Lemma~\ref{ex:lem:digit}(2)); the identity $\eta(E')=\boxplus_{k<i}\eta(\delta_k(E'))$ for uniform $E':\Omega_0\to\Z/p^i\Z$, derived in the proof of Lemma~\ref{ex:lem:digit}(2) from (PC2) before the use of (D4), gives $\eta(E^{[i]})=\boxplus_{k<i}\eta(V_k)$.

For $i=0$, $E^{[0]}$ is constant and $\eta(E^{[0]})=F(0)=0$. As $0\cdot\eta(V_k)=0$, $x\boxplus0=x$ and $0\boxplus0=0$ (Lemma~\ref{rp:lem:inner}(2)), $\boxplus_{k<i}\eta(V_k)=Q_E(\mathbb 1^{<i})$. By (1) and induction on the iterated sum,
\[
 \Xi^N(E)=\mathop{\boxplus}_{i<N}Q_E(\mathbb 1^{<i})=Q_E\Bigl(\sum_{i<N}\mathbb 1^{<i}\Bigr),\qquad \sum_{i<N}[k<i]=N-1-k .
\]

(3) As $(E^{[n]})^{[i]}=E^{[i]}$ for $i\le n$, (2) and (1) give $\Xi^n(E^{[n]})=\boxplus_{i<n}\eta(E^{[i]})=Q_E(\sum_{i<n}\mathbb 1^{<i})$ and
\[
 \Xi^n(E^{[n]})\boxplus\eta(E^{[n]})=Q_E\Bigl(\sum_{i<n}\mathbb 1^{<i}+\mathbb 1^{<n}\Bigr)=Q_E\Bigl(\sum_{i<n+1}\mathbb 1^{<i}\Bigr)=\Xi^{n+1}(E).\qedhere
\]
\end{proof}

\begin{remark}[Order of summation]\label{ex:rem:order}
Under (PC1)--(PC3), the iterated sum $\Xi^N(E)=\boxplus_{i<N}\eta(E^{[i]})$ does not depend on the order of its terms: by Lemma~\ref{ex:lem:xi}(1),(2) the terms $\eta(E^{[i]})=Q_E(\mathbb 1^{<i})$ lie in the flat set of the $Q_E(c)$, and Lemma~\ref{gm:lem:flat} applies (same coefficient vectors).

If moreover $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone}(a), the same holds for $\Delta^n_{(\gamma_i)}(E)=\boxplus_{i<n}\Gamma_{\gamma_i}(\delta_i(E))$, whose terms $\Delta^n_{(\gamma_ie_i)}$ (entries $\gamma_i$ at $i$ and $0$ elsewhere) lie in the flat set $\mathcal B_E$ (Lemma~\ref{ex:lem:digit}(1),(3), Lemma~\ref{rp:lem:inner}(2)).

So the points $\Xi^N(E)$, $\Delta^n_{(\gamma_i)}(E)$ may be formed in any order of summation.
\end{remark}

\begin{proposition}[Opposites and levels of digit sums]\label{ex:prop:bd}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points, $D$ a digit filtration on $\mathfrak W'$ and $n\ge1$.
\begin{enumerate}
\item[(b)] For uniform $E:\Omega_0\to\Z/p^n\Z$ there is a centred point $\Xi'$ supported on a finite set such that $\Xi^n(E)$ is centred, $\Xi^n(E)\boxplus\Xi'=0$, and every point of $\mathcal B_E$ is split by $(\Xi^n(E),\Xi')$.
\item[(d)] For $j\le n$, uniform $E:\Omega_0\to\Z/p^n\Z$ and points $x,x'$ measurable with respect to $E^{[j]}$ with $x\simeq_{\Xi^j(E^{[j]})}x'$, we have $x\simeq_{\Xi^n(E)}x'$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, $(\mathfrak W',F)$ satisfies (PC1)--(PC3).

(b) Let $V_k=\delta_k(E)$ $(k<n)$; by the proof of Lemma~\ref{ex:lem:digit}(2), $(V_k)_{k<n}$ is uniform on $\F_p^n$. Let $f_k=f^{(p)}_k$, $S_k=S^{(p)}_k$ and $A_i=\{f_k:\ k<i\}$ $(i\le n)$. The family $(S_k)_{k<n}$ depends on $A_n$ and is uniform on $\F_p^n$ (proof of Lemma~\ref{ex:lem:prob}(1)), so by (H2) of Lemma~\ref{md:lem:hom} there is $g\in\mathcal G$ with $g\cdot V_k=S_k$ $(k<n)$.

Since $\tilde E\bmod p^i=\sum_{k<i}\tilde V_kp^k$ for the representatives $\tilde V_k\in\{0,\dots,p-1\}$, $E^{[i]}$ and $(V_k)_{k<i}$ are bijective images of each other; so $g\cdot E^{[i]}$ is a bijective image of $(S_k)_{k<i}$, hence of $\omega_{A_i}$, and by Lemma~\ref{ex:lem:basic}(2)
\[
 g\cdot\eta(E^{[i]})=\eta(g\cdot E^{[i]})=\eta_{A_i}\qquad(i<n).
\]
Put $n_i=\eta_{A_i}$, $n'_i=\theta_{A_i}$ $(i<n)$; they are opposite by Lemma~\ref{ex:lem:fpair}(1). Let $i,l<n$. If $l\le i$, then $n_l,n'_l$ are supported on $A_l\subseteq A_i$ (Lemma~\ref{ex:lem:fpair}(1), Lemma~\ref{id:lem:ren}(3)), hence split by $(n_i,n'_i)$ by Lemma~\ref{ex:inp:box}.

If $l>i$, let $B=A_l\smallsetminus A_i$; by Lemma~\ref{ex:lem:fpair}(2), $n_l=n_i\boxplus\eta_B$ and $n'_l=n'_i\boxplus\theta_B$, where $n_i,n'_i$ are split by $(n_i,n'_i)$ and $\eta_B,\theta_B$, supported on $B$, by Lemma~\ref{ex:lem:fpair}(3); so $n_l,n'_l$ are split by Lemma~\ref{gm:lem:split}(3).

An invariant point $q$ is supported on $\varnothing$, hence split by every $(n_i,n'_i)$ (Lemma~\ref{ex:lem:fpair}(3)), and $\langle q,n_i\rangle,\langle q,n'_i\rangle\le0$ as $n_i,n'_i$ are centred. Let $S=\boxplus_{i<n}n_i$ and $S'=\boxplus_{i<n}n'_i$. By Lemma~\ref{ex:lem:pairs}, $S\boxplus S'=0$ and $\langle q,S\rangle=\langle q,S'\rangle=0$ for invariant $q$; so $S,S'$ are centred.

By Lemma~\ref{rp:lem:inner}(6), $S=\boxplus_{i<n}g\cdot\eta(E^{[i]})=g\cdot\Xi^n(E)$. Put $\Xi'=g^{-1}\cdot S'$. Then $\Xi^n(E)\boxplus\Xi'=g^{-1}\cdot(S\boxplus S')=0$; $\Xi^n(E)=g^{-1}\cdot S$ and $\Xi'$ are centred (Lemma~\ref{id:lem:ren}(3)); $S'$ is supported on $A_n$, as the $\theta_{A_i}$ are and $\mathcal G$ commutes with $\boxplus$, so $\Xi'$ is supported on $A_n\cup U$, where $g^{-1}$ acts through $U$.

Let $y=\Delta^n_{(\gamma_k)}(E)\in\mathcal B_E$. By (D1) and Lemma~\ref{rp:lem:inner}(6), $g\cdot y=\boxplus_{k<n}\Gamma_{\gamma_k}(S_k)$, and $\Gamma_{\gamma_k}(S_k)$ is measurable with respect to $S_k$ (Lemma~\ref{ex:lem:digit}(1)), hence supported on $\{f_k\}$. For $i<n$, $\Gamma_{\gamma_k}(S_k)$ is split by $(n_i,n'_i)$: by Lemma~\ref{ex:inp:box} if $k<i$ ($\{f_k\}\subseteq A_i$), by Lemma~\ref{ex:lem:fpair}(3) if $k\ge i$ ($f_k\notin A_i$).

By Lemma~\ref{gm:lem:split}(3), $g\cdot y$ is split by every $(n_i,n'_i)$, hence by $(S,S')$ (Lemma~\ref{ex:lem:pairs}(1)), and by Lemma~\ref{gm:lem:split}(6) for $g^{-1}$, $y$ is split by $(\Xi^n(E),\Xi')$.

(d) Fix $j$. We show the assertion for every $n\ge j$ ($n\ge0$) and every uniform $E:\Omega_0\to\Z/p^n\Z$, by induction on $n$. For $n=j$, $E^{[j]}=E$. Let $n\ge j$, $E:\Omega_0\to\Z/p^{n+1}\Z$ uniform, $Y=E^{[n]}$, and $x,x'$ as stated. As $j\le n$, $Y^{[j]}=E^{[j]}$, so the induction hypothesis for the uniform $Y$ gives $x\simeq_{\Xi^n(Y)}x'$.

The points $x,x'$ are measurable with respect to $Y$, as $E^{[j]}$ is a function of $Y$, and so is $\Xi^n(Y)$, as each $\eta(Y^{[i]})$ is (Lemma~\ref{ex:lem:basic}(2)). Let $N$ be as in Lemma~\ref{ex:lem:boxY} for $Y$. Then $\eta(Y),N$ are opposite and $x,x',\Xi^n(Y)$ are split by $(\eta(Y),N)$; by Lemma~\ref{ex:lem:transfer} and Lemma~\ref{ex:lem:xi}(3),
\[
 x\simeq_{\Xi^n(Y)\boxplus\eta(Y)}x',\qquad \Xi^n(Y)\boxplus\eta(Y)=\Xi^{n+1}(E).\qedhere
\]
\end{proof}

\begin{proposition}[Joint normality]\label{ex:prop:jnorm}
Let $p\ge7$, $(\mathfrak W',F)$ a dense filtered space with partition points, $D$ a digit filtration on $\mathfrak W'$, $n\ge1$, $\Sigma$ a finite set, $E=(E_\alpha)_{\alpha\in\Sigma}$ jointly uniform with values in $\Z/p^n\Z$, $\delta_{\alpha,i}$ $(\alpha\in\Sigma,\ i<n)$ weight functions and $x_\alpha$ points measurable with respect to $E_\alpha$ with $x_\alpha\simeq_{\Xi^n(E_\alpha)}\Delta^n_{(\delta_{\alpha,i})_{i<n}}(E_\alpha)$.

Then the iterated sum $\boxplus_{\alpha\in\Sigma}x_\alpha$, in any order of $\Sigma$, is normal.
\end{proposition}

\begin{proof}
By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, (PC1)--(PC3) hold. Enumerate $\Sigma=\{\alpha_1,\dots,\alpha_r\}$ in the given order and put $E_k=E_{\alpha_k}$, $x_k=x_{\alpha_k}$, $\Delta_k=\Delta^n_{(\delta_{\alpha_k,i})_i}(E_k)$, $\Xi_k=\Xi^n(E_k)$, $T_k=(E_k,\dots,E_r)$, $X=\boxplus_kx_k$, $Y=\boxplus_k\Delta_k$ and $\Xi_J=\boxplus_k\Xi_k$.

As in the proof of Proposition~\ref{ex:inp:cone}(C1), $E_k$ and $T_{k+1}$ are independent; $\Xi_k$ is measurable with respect to $E_k$ (Lemma~\ref{ex:lem:basic}(2)).

\emph{Step 1: centred shifts.} Let $k\le r$, $t\ge0$, and $\Xi'_k$ as in Proposition~\ref{ex:prop:bd}(b) for $E_k$. By Lemma~\ref{ex:lem:xi}(2), (D4) and Lemma~\ref{ex:lem:digit}(1), $\Xi_k=\boxplus_{i<n}(n-1-i)\cdot\Gamma_1(\delta_i(E_k))=\Delta^n_{((n-1-i)1)_i}(E_k)\in\mathcal B_{E_k}$; so $\Delta_k\boxplus t\cdot\Xi_k\in\mathcal B_{E_k}$ is centred and split by $(\Xi_k,\Xi'_k)$ (Lemma~\ref{ex:lem:digit}(3), whose hypothesis holds by Proposition~\ref{dc:prop:a} as $p\ge7$ and $(\mathfrak W',F)$ is dense; Proposition~\ref{ex:prop:bd}(b)).

An invariant point $q$ is split by $(\Xi_k,\Xi'_k)$, as in the proof of Proposition~\ref{ex:prop:one}(2). By Lemma~\ref{ex:inp:quot}(1),
\[
 d_{\Xi_k}(x_k\boxplus t\cdot\Xi_k,\Delta_k\boxplus t\cdot\Xi_k)=\lim_{s\to\infty}\operatorname{dist}^{\Xi_k}_{t+s}(x_k,\Delta_k)=0.
\]
Lemma~\ref{ex:lem:quot} for $(x,y,x',y',u)=(x_k\boxplus t\cdot\Xi_k,\Delta_k\boxplus t\cdot\Xi_k,0,0,q)$ gives $\langle x_k\boxplus t\cdot\Xi_k,q\rangle\le\langle\Delta_k\boxplus t\cdot\Xi_k,q\rangle\le0$. So $x_k\boxplus t\cdot\Xi_k$ (in particular $x_k$, for $t=0$) is centred, and it is measurable with respect to $E_k$.

\emph{Step 2: $X\simeq_{\Xi_J}Y$.} Let $a_k,b_k$ be points measurable with respect to $E_k$ with $a_k$, $b_k$, $a_k\boxplus b_k$ centred. Then
\begin{equation}\label{ex:eq:exch}
 \Bigl(\mathop{\boxplus}_{k\le r}a_k\Bigr)\boxplus\Bigl(\mathop{\boxplus}_{k\le r}b_k\Bigr)=\mathop{\boxplus}_{k\le r}(a_k\boxplus b_k):
\end{equation}
by downward induction on $k=r+1,\dots,1$ we show it for the sums over $l\ge k$. Put $A_k=\boxplus_{l\ge k}a_l=a_k\boxplus A_{k+1}$, $B_k=b_k\boxplus B_{k+1}$, $A_{r+1}=B_{r+1}=0$; for $k=r+1$ the identity is $0\boxplus0=0$. For $k\le r$, (PC3) for the independent $E_k$, $T_{k+1}$ (for $k=r$, $T_{r+1}$ is constant) and the points $a_k,b_k$, $A_{k+1},B_{k+1}$ (measurable with respect to $T_{k+1}$, Lemma~\ref{ex:lem:basic}(2)), followed by the induction hypothesis, gives
\[
 A_k\boxplus B_k=(a_k\boxplus b_k)\boxplus(A_{k+1}\boxplus B_{k+1})=(a_k\boxplus b_k)\boxplus\mathop{\boxplus}_{l>k}(a_l\boxplus b_l)=\mathop{\boxplus}_{l\ge k}(a_l\boxplus b_l).
\] By Step~1 and Lemma~\ref{ex:lem:basic}(3), \eqref{ex:eq:exch} applies to $(a_k,b_k)=(x_k,t\cdot\Xi_k)$ and $(\Delta_k,t\cdot\Xi_k)$; as $\boxplus_kt\cdot\Xi_k=t\cdot\Xi_J$ (Lemma~\ref{ex:lem:basic}(1)), Lemma~\ref{rp:lem:inner}(5) gives
\[
 \operatorname{dist}^{\Xi_J}_t(X,Y)=\operatorname{dist}\Bigl(\mathop{\boxplus}_k(x_k\boxplus t\cdot\Xi_k),\mathop{\boxplus}_k(\Delta_k\boxplus t\cdot\Xi_k)\Bigr)\le\sum_{k\le r}\operatorname{dist}^{\Xi_k}_t(x_k,\Delta_k)\xrightarrow[t\to\infty]{}0
\]
by Lemma~\ref{ex:inp:quot}(1). So $X\simeq_{\Xi_J}Y$.

\emph{Step 3: $\Xi_J$ has an opposite point.} Put $V_{k,i}=\delta_i(E_k)$ $(k\le r,\ i<n)$; by the proof of Lemma~\ref{ex:lem:digit}(2), $(V_{k,i})_{k,i}$ is a bijective image of $E$, hence uniform on $\F_p^{r\times n}$. Choose distinct factors $f_{k,i}=f^{(p)}_{(k-1)n+i}$ and put $S_{k,i}=S^{(p)}_{(k-1)n+i}$, $A_{k,i}=\{f_{k,l}:\ l<i\}$.

As in the proof of Proposition~\ref{ex:prop:bd}(b), there is $g\in\mathcal G$ with $g\cdot V_{k,i}=S_{k,i}$ for all $k,i$, and $g\cdot\eta(E_k^{[i]})=\eta_{A_{k,i}}$ for $i<n$. For finite sets $A,B$ of factors, $\eta_B=\eta_{B\cap A}\boxplus\eta_{B\smallsetminus A}$ and $\theta_B=\theta_{B\cap A}\boxplus\theta_{B\smallsetminus A}$ (Lemma~\ref{ex:lem:fpair}(2)), where the first terms are supported on $A$ and the second on $B\smallsetminus A$ (Lemma~\ref{ex:lem:fpair}(1)); by Lemma~\ref{ex:inp:box}, Lemma~\ref{ex:lem:fpair}(3) and Lemma~\ref{gm:lem:split}(3), $\eta_B$ and $\theta_B$ are split by $(\eta_A,\theta_A)$.

So Lemma~\ref{ex:lem:pairs}(1) applies to the opposite pairs $(\eta_{A_{k,i}},\theta_{A_{k,i}})$ (Lemma~\ref{ex:lem:fpair}(1)), in lexicographic order of $(k,i)$: their iterated sums $S$, $S'$ satisfy $S\boxplus S'=0$. By Lemma~\ref{ex:lem:joint} for $Z_k=E_k$ and the flat sets $\{Q_{E_k}(c):\ c\in\R^n_{\ge0}\}$ of Lemma~\ref{ex:lem:xi}(1), the points $\eta(E_k^{[i]})=Q_{E_k}(\mathbb 1^{<i})$ lie in one flat set, and $g^{-1}\cdot S=\boxplus_{(k,i)}\eta(E_k^{[i]})$ (lexicographic order, Lemma~\ref{rp:lem:inner}(6)) has the same coefficient vector as $\Xi_J=\boxplus_k\boxplus_{i<n}\eta(E_k^{[i]})$; by Lemma~\ref{gm:lem:flat}, $g^{-1}\cdot S=\Xi_J$, and $\Xi_J\boxplus g^{-1}\cdot S'=g^{-1}\cdot(S\boxplus S')=0$.

\emph{Step 4: laws.} By Steps~2 and~3 and Lemma~\ref{ex:inp:quot}(3), $\operatorname{law}(X)=\operatorname{law}(Y)$, so $\|X\|=\|Y\|$. Let $\mathcal K_{k,i}=\{\Gamma_\gamma(V_{k,i}):\ \gamma\text{ a weight function}\}$, flat sets of centred points measurable with respect to $V_{k,i}$ (proof of Lemma~\ref{ex:lem:digit}(3), Proposition~\ref{ex:inp:dcone}(a)).

The variables $V_{k,i}$, in any order, are jointly uniform, so each is independent of the family of the later ones (Lemma~\ref{ex:lem:prob}(2)), and Lemma~\ref{ex:lem:joint} gives a flat set containing all $\mathcal K_{k,i}$.

The point $Y=\boxplus_k\boxplus_{i<n}\Gamma_{\delta_{\alpha_k,i}}(V_{k,i})$ and the iterated sum of the $\Gamma_{\delta_{\alpha_k,i}}(V_{k,i})$ in the order of Proposition~\ref{ex:inp:dcone}(e) for $\sigma=\{1,\dots,r\}\times\{0,\dots,n-1\}$ and $e=(V_{k,i})$ have the same coefficient vector, so they are equal (Lemma~\ref{gm:lem:flat}), and $Y$ is normal by Proposition~\ref{ex:inp:dcone}(e).

Hence $\operatorname{law}(X)=\operatorname{law}(Y)$ is the centred Gaussian measure of variance $\|Y\|^2=\|X\|^2$: $X$ is normal.
\end{proof}

\begin{lemma}\label{ex:lem:mass}
Assume (PC1)--(PC3) for $(\mathfrak W',F)$. For every weight function $\gamma'$ supported in $U_p$, $j\le n$ and uniform $E:\Omega_0\to\Z/p^n\Z$, $\langle\eta(E),G^n_{\gamma',j}(E)\rangle=j\,\kappa_1(\gamma')$.
\end{lemma}

\begin{proof}
Let $U=\lfloor\tilde E/p^j\rfloor\in\Z/p^{n-j}\Z$. The pair $(E^{[j]},U)$ is a bijective image of $E$, so it is uniform, $E^{[j]}$ and $U$ are independent (Lemma~\ref{ex:lem:prob}(2)), and $\eta(E)=\eta((U,E^{[j]}))=\eta(U)\boxplus\eta(E^{[j]})$ by (PC2).

The point $x=G^n_{\gamma',j}(E)=Z^j_{\gamma'}(E^{[j]})$ is measurable with respect to $E^{[j]}$ by (S2). By (PC3) with $(x,x',y,y')=(\eta(U),0,\eta(E^{[j]}),x)$ ((PC1), Lemma~\ref{ex:lem:basic}(2),(3)) and (S7) for $\gamma'$ and the uniform $E^{[j]}$,
\[
 \langle\eta(E),x\rangle=\langle\eta(U)\boxplus\eta(E^{[j]}),0\boxplus x\rangle=\langle\eta(U),0\rangle+\langle\eta(E^{[j]}),Z^j_{\gamma'}(E^{[j]})\rangle=j\,\kappa_1(\gamma').\qedhere
\]
\end{proof}

\begin{proposition}[The cone of one coordinate]\label{ex:prop:one}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$, that $(\mathfrak W',F)$ satisfies (PC1)--(PC3). Let $n\ge1$, $E:\Omega_0\to\Z/p^n\Z$ uniform, $\Xi=\Xi^n(E)$, $\Xi'$ as in Proposition~\ref{ex:prop:bd}(b), and $\mathcal R_E$ the set of the pairs
\[
 \bigl(G^n_{\gamma',j}(E),\ \Delta^n_{\gamma'^{<j}}(E)\bigr),\qquad \bigl(\eta(E),\eta(E)\bigr),\qquad \bigl(\Delta^n_{\mathbb 1^c_p}(E),\Delta^n_{\mathbb 1^c_p}(E)\bigr),
\]
$\gamma'$ a weight function supported in $U_p$ and $j\le n$.
\begin{enumerate}
\item $\Xi,\Xi'$, $\mathcal B=\mathcal B_E$ and $\mathcal R=\mathcal R_E$ satisfy the hypotheses of Lemma~\ref{ex:lem:cone}.
\item The cone $\mathcal K_E$ of $\{G^n_{\gamma',j}(E),\ \eta(E),\ \Delta^n_{\mathbb 1^c_p}(E):\ \gamma'\text{ supported in }U_p,\ j\le n\}$ is a flat set of centred points measurable with respect to $E$, and for every $x\in\mathcal K_E$ there are weight functions $\delta_i$ with $x\simeq_\Xi\Delta^n_{(\delta_i)}(E)$.
\item For weight functions $\gamma',\gamma''$ supported in $U_p$, $c\ge0$ and $j\le n$,
\[
\begin{gathered} G^n_{\gamma'+\gamma'',j}(E)=G^n_{\gamma',j}(E)\boxplus G^n_{\gamma'',j}(E),\\  G^n_{c\gamma',j}(E)=c\cdot G^n_{\gamma',j}(E),\qquad G^n_{\mathbb 1_p,n}(E)\boxplus\Delta^n_{\mathbb 1^c_p}(E)=\eta(E).\end{gathered}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The hypothesis of Lemma~\ref{ex:lem:digit}(3) holds by Proposition~\ref{dc:prop:a}, as $p\ge7$ and $(\mathfrak W',F)$ is dense under (DS); it is used below without further mention. By Proposition~\ref{ex:prop:bd}(b) and Lemma~\ref{ex:lem:digit}(3), $\Xi,\Xi'$ are opposite and $\mathcal B_E$ is a flat set of points split by $(\Xi,\Xi')$. The second coordinates of the pairs lie in $\mathcal B_E$, as $\eta(E)=\Delta^n_1(E)$ (Lemma~\ref{ex:lem:digit}(2)).

\emph{Closeness.} For the last two pairs, $x=y$. Let $\gamma'$ be supported in $U_p$ and $j\le n$. By (S5) for the uniform $E^{[j]}$ and Lemma~\ref{ex:lem:digit}(2),
\[
 G^n_{\gamma',j}(E)=Z^j_{\gamma'}(E^{[j]})\simeq_{\Xi^j(E^{[j]})}\Delta^j_{\gamma'}(E^{[j]})=\Delta^n_{\gamma'^{<j}}(E).
\]
Both points are measurable with respect to $E^{[j]}$, by (S2) and by Lemma~\ref{ex:lem:digit}(3) at level $j$ (for $j=0$ both points are $0$, by (S1) and the empty iterated sum). By Proposition~\ref{ex:prop:bd}(d), $G^n_{\gamma',j}(E)\simeq_\Xi\Delta^n_{\gamma'^{<j}}(E)$.

\emph{Pairings.} Let $\gamma',\gamma''$ be supported in $U_p$ and $j,j'\le n$. By Lemma~\ref{ex:lem:digit}(3) and (S6),
\[
 \bigl\langle\Delta^n_{\gamma'^{<j}}(E),\Delta^n_{\gamma''^{<j'}}(E)\bigr\rangle=\sum_{i<\min(j,j')}\kappa(\gamma',\gamma'')=\min(j,j')\,\kappa(\gamma',\gamma'')=\bigl\langle G^n_{\gamma',j}(E),G^n_{\gamma'',j'}(E)\bigr\rangle .
\]
By Lemma~\ref{ex:lem:digit}(2),(3), $\kappa(\gamma',1)=\kappa_1(\gamma')$ and Lemma~\ref{ex:lem:mass},
\[
 \bigl\langle\Delta^n_{\gamma'^{<j}}(E),\eta(E)\bigr\rangle=\bigl\langle\Delta^n_{\gamma'^{<j}}(E),\Delta^n_1(E)\bigr\rangle=j\,\kappa_1(\gamma')=\bigl\langle G^n_{\gamma',j}(E),\eta(E)\bigr\rangle .
\]
As $\gamma'(1-\mathbb 1_p)=0$, Lemma~\ref{ex:lem:digit}(3) gives $\langle\Delta^n_{\gamma'^{<j}}(E),\Delta^n_{\mathbb 1^c_p}(E)\rangle=j\,\kappa(\gamma',\mathbb 1^c_p)=0$. We show $\langle G^n_{\gamma',j}(E),u\rangle\ge0$ for $u=\Delta^n_{\mathbb 1^c_p}(E)$. Put $x=G^n_{\gamma',j}$; it is a centred equivariant family on $\Z/p^n\Z$.

By Lemma~\ref{ex:lem:prob}(1),(2) there is a uniform $D'$ independent of $E$, $(E,D')$ is jointly uniform, and $E+D'$ is uniform and independent of $E$. By (S4) with $i=0$, $j'=j$, $x(E+D')\boxplus x(D')=x(E)\boxplus x(D')$.

A centred point $c$ measurable with respect to a variable independent of $E$ satisfies $\langle c,u\rangle=\langle c\boxplus0,0\boxplus u\rangle=\langle c,0\rangle+\langle0,u\rangle=0$ by (PC3) and Lemma~\ref{rp:lem:inner}(2); so $\langle x(E+D'),u\rangle=\langle x(D'),u\rangle=0$, and by Lemma~\ref{rp:lem:inner}(3)
\[
 \langle u,x(E)\boxplus x(D')\rangle=\langle u,x(E+D')\boxplus x(D')\rangle\ge\langle u,x(E+D')\rangle+\langle u,x(D')\rangle=0 .
\]
(PC3) for the independent $D',E$ with $(0,x(D'),u,x(E))$ and Lemma~\ref{rp:lem:inner}(2) give $\langle u,x(E)\boxplus x(D')\rangle=\langle0\boxplus u,x(D')\boxplus x(E)\rangle=\langle0,x(D')\rangle+\langle u,x(E)\rangle=\langle u,x(E)\rangle$. Hence $\langle u,x(E)\rangle\ge0=\langle\Delta^n_{\gamma'^{<j}}(E),u\rangle$. The remaining pairs of $\mathcal R_E$ have $x=y$. So $\langle y,y'\rangle\le\langle x,x'\rangle$ for $(x,y),(x',y')\in\mathcal R_E$.

(2) By (1) and Lemma~\ref{ex:lem:cone}(1),(3), $\mathcal K_E$ is flat, and every $x\in\mathcal K_E$ has $x\simeq_\Xi y$ for some $y\in\mathcal B_E$. Its generators are measurable with respect to $E$ ((S2), Lemma~\ref{ex:lem:basic}(2), Lemma~\ref{ex:lem:digit}(3)), hence so are its points (Lemma~\ref{ex:lem:basic}(2)). Let $q$ be invariant, so $q$ is supported on $\varnothing$.

Let $E$ depend on the finite set $J$; if $h$ acts through a finite set disjoint from $J$, then $h\cdot E=E$, so $h\cdot\eta(E^{[i]})=\eta(E^{[i]})$ and $h\cdot\Xi=\Xi$ (Lemma~\ref{ex:lem:basic}(2), Lemma~\ref{rp:lem:inner}(6)); thus $\Xi$ is supported on $J$. As $\Xi$, $\Xi'$ are centred and supported on finite sets, Corollary~\ref{id:cor:orth} gives $\langle q,\Xi\rangle=\langle q,\Xi'\rangle=0$, so $q$ is split by $(\Xi,\Xi')$ (Lemma~\ref{gm:lem:split}(2)).

For $x\in\mathcal K_E$ and $y\in\mathcal B_E$ with $x\simeq_\Xi y$, Lemma~\ref{ex:lem:quot} (with $(x',y')=(0,0)$ and $u=q$) and Lemma~\ref{ex:lem:digit}(3) give $\langle x,q\rangle\le\langle y,q\rangle\le0$.

(3) The pairs $\bigl(G^n_{\gamma'+\gamma'',j}(E),\Delta^n_{(\gamma'+\gamma'')^{<j}}(E)\bigr)$ and $\bigl(G^n_{\gamma',j}(E)\boxplus G^n_{\gamma'',j}(E),\Delta^n_{\gamma'^{<j}}(E)\boxplus\Delta^n_{\gamma''^{<j}}(E)\bigr)$ lie in $\operatorname{Sp}(\mathcal R_E)$, and their second coordinates are equal by Lemma~\ref{ex:lem:digit}(3); Lemma~\ref{ex:lem:cone}(2) gives the first identity.

For the second, $c\gamma'$ is supported in $U_p$, so $\bigl(G^n_{c\gamma',j}(E),\Delta^n_{(c\gamma')^{<j}}(E)\bigr)\in\mathcal R_E$, and $\bigl(c\cdot G^n_{\gamma',j}(E),c\cdot\Delta^n_{\gamma'^{<j}}(E)\bigr)\in\operatorname{Sp}(\mathcal R_E)$; as the entries of $(c\gamma')^{<j}$ are $c$ times those of $\gamma'^{<j}$, Lemma~\ref{ex:lem:digit}(3) gives
\[
 \Delta^n_{(c\gamma')^{<j}}(E)=c\cdot\Delta^n_{\gamma'^{<j}}(E),
\]
and Lemma~\ref{ex:lem:cone}(2) gives $G^n_{c\gamma',j}(E)=c\cdot G^n_{\gamma',j}(E)$. For the third, $(\eta(E),\eta(E))\in\mathcal R_E$; $\mathbb 1_p$ is supported in $U_p$ and $\mathbb 1_p^{<n}=(\mathbb 1_p)_{i<n}$, so
\[
\begin{aligned}
 &\bigl(G^n_{\mathbb 1_p,n}(E),\Delta^n_{\mathbb 1_p}(E)\bigr),\ \bigl(\Delta^n_{\mathbb 1^c_p}(E),\Delta^n_{\mathbb 1^c_p}(E)\bigr)\in\mathcal R_E,\\
 &\bigl(G^n_{\mathbb 1_p,n}(E)\boxplus\Delta^n_{\mathbb 1^c_p}(E),\ \Delta^n_{\mathbb 1_p}(E)\boxplus\Delta^n_{\mathbb 1^c_p}(E)\bigr)\in\operatorname{Sp}(\mathcal R_E),
\end{aligned}
\]
and $\Delta^n_{\mathbb 1_p}(E)\boxplus\Delta^n_{\mathbb 1^c_p}(E)=\Delta^n_{\mathbb 1_p+\mathbb 1^c_p}(E)=\Delta^n_1(E)=\eta(E)$ by Lemma~\ref{ex:lem:digit}(3),(2); Lemma~\ref{ex:lem:cone}(2) gives $G^n_{\mathbb 1_p,n}(E)\boxplus\Delta^n_{\mathbb 1^c_p}(E)=\eta(E)$.
\end{proof}

\begin{proposition}[Datum cones]\label{ex:inp:cone}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$, that $(\mathfrak W',F)$ satisfies (PC1)--(PC3); let $n\ge1$. For every finite $\Sigma$ and jointly uniform $E=(E_\alpha)_{\alpha\in\Sigma}$ with values in $\Z/p^n\Z$:
\begin{enumerate}
\item[(C1)] there is a flat set $\mathcal L$ of points containing $G^n_{\gamma,j}(E_\alpha)$ and $\eta(E_\alpha)$ for all $\alpha\in\Sigma$, $j\le n$, all of whose points are centred and measurable with respect to $E$;
\item[(C2)] $\zeta_S(E,a)$ is normal for every weight $a\ge0$;
\item[(C3)] for every weight function $\gamma'$ supported in $U_p$ and every $\mathrm{lam}'\ge\sup\gamma'$, $G^n_{\gamma',j}\preccurlyeq\eta_{\mathrm{lam}'}$ for $j\le n$, as families on $\Z/p^n\Z$; in particular $G^n_{\gamma,j}\preccurlyeq\eta_{\mathrm{lam}}$.
\end{enumerate}
\end{proposition}

By Proposition~\ref{ex:inp:pcalc}, (PC1), (PC2), (PC4) hold for every filtered space with partition points, and (PC3) holds as $(\mathfrak W',F)$ is dense (Lemma~\ref{ex:inp:indep}); so the hypothesis on (PC1)--(PC3) is automatic under (DS). We keep it for reference.

\begin{proof}
(C1) Enumerate $\Sigma=\{\alpha_1,\dots,\alpha_r\}$ and put $Z_k=E_{\alpha_k}$, $\mathcal K_k=\mathcal K_{E_{\alpha_k}}$ (Proposition~\ref{ex:prop:one}(2)). The variables $Z_k$ and $T_{k+1}=(Z_{k+1},\dots,Z_r)$ are jointly uniform, as images of $E$ under a coordinate projection, hence independent (Lemma~\ref{ex:lem:prob}(2)).

Lemma~\ref{ex:lem:joint} gives a flat set $\mathcal L\supseteq\bigcup_k\mathcal K_k$ of centred points measurable with respect to $(Z_1,\dots,Z_r)$, a bijective image of $E$; and $G^n_{\gamma,j}(E_\alpha),\eta(E_\alpha)\in\mathcal K_{E_\alpha}$.

(C2) With $\mathcal L$ as in (C1), the points $a_{\alpha,j}\cdot G^n_{\gamma,j+1}(E_\alpha)$ lie in $\mathcal L$; by Lemma~\ref{gm:lem:flat}, $\zeta_S(E,a)=\boxplus_{k\le r}x_k$ with $x_k=\zeta_S(E_{\alpha_k},a_{\alpha_k})\in\mathcal K_{E_{\alpha_k}}$ (same coefficient vectors).

By Proposition~\ref{ex:prop:one}(2), $x_k$ is measurable with respect to $E_{\alpha_k}$ and $x_k\simeq_{\Xi^n(E_{\alpha_k})}\Delta^n_{(\delta_{k,i})}(E_{\alpha_k})$ for weight functions $\delta_{k,i}$. By Proposition~\ref{ex:prop:jnorm}, $\zeta_S(E,a)=\boxplus_{k\le r}x_k$ is normal.

(C3) Let $\gamma'$, $\mathrm{lam}'$ be as in (C3), $j\le n$ and $(E,E')$ jointly uniform. By (S4) for $\gamma'$ with $i=0$ and $j'=n$, $G^n_{\gamma',j}(E+E')\boxplus G^n_{\gamma',n}(E')=G^n_{\gamma',j}(E)\boxplus G^n_{\gamma',n}(E')$, i.e.\ $G^n_{\gamma',j}\preccurlyeq G^n_{\gamma',n}$.

As $\gamma'$ vanishes outside $U_p$ and $0\le\gamma'\le\mathrm{lam}'$ (so $\mathrm{lam}'\ge0$), $\gamma'^c=\mathrm{lam}'\,\mathbb 1_p-\gamma'$ is a weight function supported in $U_p$, and by Proposition~\ref{ex:prop:one}(3), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{ex:lem:basic}(1), for uniform $E$
\[
\begin{aligned}
 G^n_{\mathrm{lam}'\mathbb 1_p,n}(E)&=G^n_{\gamma',n}(E)\boxplus G^n_{\gamma'^c,n}(E),\\
 G^n_{\mathrm{lam}'\mathbb 1_p,n}(E)\boxplus\mathrm{lam}'\cdot\Delta^n_{\mathbb 1^c_p}(E)&=\mathrm{lam}'\cdot\bigl(G^n_{\mathbb 1_p,n}(E)\boxplus\Delta^n_{\mathbb 1^c_p}(E)\bigr)=\mathrm{lam}'\cdot\eta(E).
\end{aligned}
\]
The families $G^n_{\gamma'',j}$ ($\gamma''$ supported in $U_p$) are centred and equivariant ((S2), \eqref{ex:eq:eqv}), $\mathrm{lam}'\cdot\Delta^n_{\mathbb 1^c_p}$ is equivariant by (D1), as $\delta_i(h\cdot E)=h\cdot\delta_i(E)$, and $\eta_{\mathrm{lam}'}$ is equivariant (Definition~\ref{ex:def:dom}).

Lemma~\ref{ex:lem:gen} with $(x,y,y',z)=(G^n_{\gamma',j},G^n_{\gamma',n},G^n_{\gamma'^c,n},G^n_{\mathrm{lam}'\mathbb 1_p,n})$ gives $G^n_{\gamma',j}\preccurlyeq G^n_{\mathrm{lam}'\mathbb 1_p,n}$, and then with $(x,y,y',z)=(G^n_{\gamma',j},G^n_{\mathrm{lam}'\mathbb 1_p,n},\mathrm{lam}'\cdot\Delta^n_{\mathbb 1^c_p},\eta_{\mathrm{lam}'})$ it gives $G^n_{\gamma',j}\preccurlyeq\eta_{\mathrm{lam}'}$.
\end{proof}

\section{Realization and generation of weights}\label{nf:heading382}
\sectionopening{In this section, we prove the realization identities and study the generation of the corresponding weight families. We begin in \S\ref{ex:sss:R1} with the realization identities.}

\subsection{The realization identities}\label{ex:sss:R1}
We identify the functor of the line family of the Gaussian model of Theorem~\ref{mp:thm:model} with an explicit sum of points of the Gaussian datum (Lemma~\ref{ex:lem:ident}), and prove for it the parts of (R1) listed in Proposition~\ref{rp:prop:data}(3) (Proposition~\ref{ex:prop:R1}) from (S2), (S4), (S7) of Definition~\ref{mp:def:datum}, Lemma~\ref{ex:lem:dom}, Lemma~\ref{ex:lem:mass} and Proposition~\ref{ex:inp:cone}; Corollary~\ref{ex:cor:calc} is Lemma~\ref{sg:inp:calc}.

\begin{lemma}\label{ex:lem:ident}
Let $n=m+1$, $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\mathrm{id}}$, $X$ a Gaussian model of level $m$ on $\Omega$, $\varphi:\Omega\to\mathfrak W'$ a morphism preserving normalized length with $\varphi_*\zeta_X(N)=\mathfrak z(N)$ for admissible $N$, $(\mathrm{pt},\Lambda)$ a line family of $X$, and $\zeta_\Lambda$ the functor of $(\varphi,\Lambda)$ (Definition~\ref{gm:def:functor}, $\zeta_\Lambda(E,a)=\xi_\Lambda(E,1,a)$). Then $\zeta_\Lambda(E,a)=\zeta_S(E,a)$ for jointly uniform $E$ and weights $a$.
\end{lemma}

\begin{proof}
Let $E$ be indexed by $\Sigma$, $\iota=\iota_\Sigma$ and $g_E$ the coordinate map. For $M=1$, $\widehat{M_\beta}=\tilde e_{\iota(\beta)}$ with $e_{\iota(\beta)}=g_0$ for the permutation $g$ exchanging $e_0,e_{\iota(\beta)}$, and $\iota(\beta)\ne0$; by (L2), $\Lambda(\widehat{M_\beta},j+1)=\zeta_XL_{j+1}(e_{\iota(\beta)})$.

By Lemma~\ref{mp:lem:cyclic} ($q=p^n$, $S^{(q)}_{\mathrm{id},e_l}=S_l$),
\[
 \varphi_*\zeta_XL_{j+1}(e_l)=\mathfrak zL_{j+1}(e_l)=G^n_{\gamma,j+1}(S_l).
\]
By \eqref{ex:eq:eqv} and $g_E\cdot S_{\iota(\beta)}=E_\beta$,
\[
 \zeta_\Lambda(E,a)=g_E\cdot\mathop{\boxplus}_{\beta,j}a_{\beta,j}\cdot G^n_{\gamma,j+1}(S_{\iota(\beta)})=\mathop{\boxplus}_{\beta,j}a_{\beta,j}\cdot G^n_{\gamma,j+1}(E_\beta)=\zeta_S(E,a).\qedhere
\]
\end{proof}

\begin{lemma}\label{ex:lem:top}
Assume the hypotheses of Proposition~\ref{ex:inp:cone}. For one coordinate, $a\in\R_{\ge0}^n$ and $t\ge a^{\ge0}$, $\zeta_S(\cdot,a)\preccurlyeq t\cdot G^n_{\gamma,n}$ as families on $\Z/p^n\Z$.
\end{lemma}

\begin{proof}
Let $(E,E')$ be jointly uniform, $s=a^{\ge0}$, $u_j=G^n_{\gamma,j+1}(E+E')$, $u'_j=G^n_{\gamma,j+1}(E)$ ($j<n$) and $v=G^n_{\gamma,n}(E')$. By (S4) with $i=0$, $j'=n$,
\[
 u_j\boxplus v=u'_j\boxplus v\qquad(j<n).
\]
$(E+E',E')$ is a bijective image of $(E,E')$, hence jointly uniform; let $\mathcal L$, $\mathcal L'$ be the flat sets of Proposition~\ref{ex:inp:cone}(C1) for $(E+E',E')$ and $(E,E')$. The points $\zeta_S(E+E',a)\boxplus t\cdot v$ and $\bigl(\boxplus_{j<n}a_j\cdot(u_j\boxplus v)\bigr)\boxplus(t-s)\cdot v$ are obtained from $u_0,\dots,u_{n-1},v\in\mathcal L$ with the same coefficient vector $(a,t)$; by Lemma~\ref{gm:lem:flat} they are equal.

In the same way $\zeta_S(E,a)\boxplus t\cdot v$ and $\bigl(\boxplus_{j<n}a_j\cdot(u'_j\boxplus v)\bigr)\boxplus(t-s)\cdot v$ are obtained from $u'_0,\dots,u'_{n-1},v\in\mathcal L'$ with the coefficient vector $(a,t)$, so they are equal. Hence
\[
 \zeta_S(E+E',a)\boxplus t\cdot v=\Bigl(\mathop{\boxplus}_{j<n}a_j\cdot(u_j\boxplus v)\Bigr)\boxplus(t-s)\cdot v=\Bigl(\mathop{\boxplus}_{j<n}a_j\cdot(u'_j\boxplus v)\Bigr)\boxplus(t-s)\cdot v=\zeta_S(E,a)\boxplus t\cdot v.\qedhere
\]
\end{proof}

\begin{proposition}[Realization identities]\label{ex:prop:R1}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$, that $(\mathfrak W',F)$ has a calculus of partition points; let $n\ge1$, $\kappa_1=\kappa_1(\gamma)$ and $l_1=\mathrm{lam}$. Let $Z_1:\Omega_0\to\Delta$ be a variable.
\begin{enumerate}
\item For jointly uniform $E$ and weights $a,a'$, $t\ge0$: $\zeta_S(E,a+a')=\zeta_S(E,a)\boxplus\zeta_S(E,a')$, $\zeta_S(E,ta)=t\cdot\zeta_S(E,a)$, and $\zeta_S(E,a)$ is centred and measurable with respect to $E$.
\item For one coordinate, $\zeta_S(\cdot,a)\preccurlyeq\eta_{l_1a^{\ge0}}$, and for uniform $E,E':\Omega_0\to\Z/p^n\Z$,
\[
 \operatorname{dist}\bigl(\zeta_S(E,a),\zeta_S(E',a)\bigr)\le4\,l_1\,a^{\ge0}\sqrt{H(E-E')} .
\]
\item For uniform $E:\Omega_0\to\Z/p^n\Z$ independent of $Z_1$, $\langle\zeta_S(E,a),\eta((E,Z_1))\rangle=c_{\kappa_1}(a)$.
\item For $E$ as in (3), if moreover $a^{\ge0}\le1$ and $f:\Delta\to\Z/p^n\Z$, then $\zeta_S(E+f(Z_1),a)\boxplus\eta_{l_1}(Z_1)=\zeta_S(E,a)\boxplus\eta_{l_1}(Z_1)$.
\item For jointly uniform $E$ independent of $Z_1$, weights $a,a'$ and points $y,y'$ measurable with respect to $Z_1$,
\[
 \operatorname{dist}\bigl(\zeta_S(E,a)\boxplus y,\zeta_S(E,a')\boxplus y'\bigr)^2=\operatorname{dist}\bigl(\zeta_S(E,a),\zeta_S(E,a')\bigr)^2+\operatorname{dist}(y,y')^2 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\mathcal L$ be the flat set of Proposition~\ref{ex:inp:cone}(C1) for $E$. The points $\zeta_S(E,a+a')$, $\zeta_S(E,a)\boxplus\zeta_S(E,a')$, resp.\ $\zeta_S(E,ta)$, $t\cdot\zeta_S(E,a)$, are obtained from the points $G^n_{\gamma,j+1}(E_\alpha)\in\mathcal L$ with equal coefficient vectors; Lemma~\ref{gm:lem:flat} gives the identities, and $\zeta_S(E,a)\in\mathcal L$.

(2) By Lemma~\ref{ex:lem:top} with $t=a^{\ge0}$, Proposition~\ref{ex:inp:cone}(C3) and Lemma~\ref{ex:lem:dom}(1),~(4) with the centred equivariant family $y=a^{\ge0}\cdot G^n_{\gamma,n}$,
\[
 \zeta_S(\cdot,a)\preccurlyeq a^{\ge0}\cdot G^n_{\gamma,n}\preccurlyeq a^{\ge0}\cdot\eta_{\mathrm{lam}}=\eta_{l_1a^{\ge0}} .
\]
Lemma~\ref{ex:lem:dom}(3) with $\varrho=l_1a^{\ge0}$ gives the bound.

(3) By (PC2), $\eta((E,Z_1))=\eta(E)\boxplus\eta(Z_1)$. Let $\mathcal L$ be the flat set of Proposition~\ref{ex:inp:cone}(C1) for $E$; $x=\zeta_S(E,a)$, $x'=\eta(E)$ and $x\boxplus x'$ lie in $\mathcal L$, so they are centred and measurable with respect to $E$. By (PC3) with $(y,y')=(0,\eta(Z_1))$, then by flatness ($\langle w,u\rangle=\sum_ic(u)_i\langle w,x_i\rangle$ for $w\in\mathcal L$, proof of Lemma~\ref{gm:lem:flat}) and Lemma~\ref{ex:lem:mass},
\[
 \langle\zeta_S(E,a),\eta((E,Z_1))\rangle=\langle x\boxplus0,x'\boxplus\eta(Z_1)\rangle=\langle x,\eta(E)\rangle=\sum_{j<n}a_j\langle\eta(E),G^n_{\gamma,j+1}(E)\rangle=\kappa_1\sum_{j<n}(j+1)a_j .
\]

(4) By Lemma~\ref{ex:lem:top} with $t=1\ge a^{\ge0}$, Proposition~\ref{ex:inp:cone}(C3) and Lemma~\ref{ex:lem:dom}(4) with $y=G^n_{\gamma,n}$, $\zeta_S(\cdot,a)\preccurlyeq G^n_{\gamma,n}\preccurlyeq\eta_{l_1}$; apply Lemma~\ref{ex:lem:dom}(2) with $\kappa=f$.

(5) By (1), $x=\zeta_S(E,a)$, $x'=\zeta_S(E,a')$ and $x\boxplus x'=\zeta_S(E,a+a')$ are centred and measurable with respect to $E$; apply (PC3).
\end{proof}

\begin{remark}
Proposition~\ref{ex:prop:R1}(2)--(5) are the entropy bound, the identity $\langle\zeta(E,a),\allowbreak\eta_1(E,Z_1)\rangle=c_{\kappa_1}(a)$, the identity for $\zeta(E+f(Z_1),a)\boxplus\eta_{l_1}(Z_1)$ and the Pythagoras identity of (R1), for $\zeta=\zeta_S$, with $\kappa_1=\kappa_1(\gamma)$ and $l_1=\mathrm{lam}$; on a core, measurability is the one of Definition~\ref{ex:def:meas} (Definition~\ref{rp:def:core}), and the condition on the steps of $\zeta(E,a)$ is not required (Lemma~\ref{rp:lem:core}(4)).

Additivity, homogeneity, mean zero, normality and the tail bound are part of Proposition~\ref{gm:prop:functor}(4); by (1) and Proposition~\ref{ex:inp:cone}(C2) they also hold without the move property.
\end{remark}

\begin{corollary}[Lipschitz constant]\label{ex:cor:calc}
Let the data at $(P,\tau)\in\mathcal S$ be realizing models (Definition~\ref{rp:def:data}). By the realization propositions (Definition~\ref{rp:def:inputs}), for $(P,\tau)\in\mathcal S$ the functor $\xi_P$ satisfies (R3) with $l=\lambda$: for jointly uniform $E,E'$ modulo $P^n$ indexed by a finite set $A$, nondegenerate $M$ with columns $A$ and every weight $a\ge0$,
\[
 \operatorname{dist}\bigl(\xi_P(E,M,a),\xi_P(E',M,a)\bigr)\le4\lambda n\,|a|_1\sum_{\alpha\in A}\sqrt{H(E_\alpha-E'_\alpha)} .
\]
\end{corollary}

\begin{proof}
$P\ge J^{10}\ge\lambda^3$ for $P\in\mathcal P\subseteq\mathcal P_J$ (Lemmas~\ref{lem:bertrand} and~\ref{ea:lem:params}), so Proposition~\ref{ob:prop:weight} gives (DS) for $\gamma_{\rm int}$, $\mathrm{lam}=\lambda$, with $\kappa(\gamma_{\rm int},\gamma_{\rm int})=\sigma^2$.

By Lemma~\ref{ex:lem:ident}, $\zeta'_P=\zeta_{\Lambda_P}=\zeta_S$, and by Propositions~\ref{ex:inp:pcalc}(2) and~\ref{ex:prop:R1}, $\zeta'_P$ satisfies the entropy bound and the two identities of (R1) with $\kappa_1=\kappa_1(\gamma_{\rm int})$ and $l_1=\lambda$.

So $l_1=\lambda$ (Proposition~\ref{rp:prop:data}(3)), and by Lemma~\ref{rp:lem:core}(4) and Proposition~\ref{rp:prop:realization}, (R3) holds for $\xi_P$ with $l=l_1=\lambda$.
\end{proof}


\subsection{Flatness and normality of the cones of module points}\label{ex:sss:G3}
We prove (G3) of Definition~\ref{gm:def:model} for the module points $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$ of Definition~\ref{mp:def:modpts} (Proposition~\ref{ex:prop:G3}), from Proposition~\ref{mp:inp:modpts}(a) (with Lemma~\ref{mp:inp:pdig}), Proposition~\ref{ex:inp:cone}(C1), (C2) and Proposition~\ref{op:prop:cells} (through Lemma~\ref{ex:lem:normal}), by a shift lemma for flat sets (Lemma~\ref{ex:lem:shift}). Let $q=p^{m+1}$ and $V^{<d}=V_m^{<d}=\sum_{l<d}R_me_l$.

\begin{lemma}[Shift of a flat set]\label{ex:lem:shift}
Let $\mathcal K$ be a flat set of points and $(n,n')$ opposite points such that every $x\in\mathcal K$ is split by $(n,n')$. Then $\mathcal K^+=\{x\boxplus b\cdot n:\ x\in\mathcal K,\ b\ge0\}$ is flat.
\end{lemma}

\begin{proof}
\emph{(i)} For $t\ge0$, $t\cdot n\boxplus t\cdot n'=t\cdot(n\boxplus n')=0$ (Lemma~\ref{ex:lem:basic}(1)), and a point split by $(n,n')$ is split by $(t\cdot n,t\cdot n')$, as $\langle\mathbb 1_S,t\cdot n\rangle+\langle\mathbb 1_S,t\cdot n'\rangle=t(\langle\mathbb 1_S,n\rangle+\langle\mathbb 1_S,n'\rangle)=0$ for every step $S$ of such a point (Lemma~\ref{rp:lem:inner}(1)).

\emph{(ii)} For $z,w$ split by $(n,n')$ and $t\ge0$, $\langle z,w\boxplus t\cdot n\rangle=\langle z,w\rangle+t\langle z,n\rangle$. Indeed $\ge$ is Lemma~\ref{rp:lem:inner}(1),(3). By Lemma~\ref{gm:lem:split}(3), $w\boxplus t\cdot n$ is split by $(n,n')$, hence by $(t\cdot n,t\cdot n')$ by (i), and Lemma~\ref{gm:lem:split}(4) gives $(w\boxplus t\cdot n)\boxplus t\cdot n'=w$.

By Lemma~\ref{rp:lem:inner}(3) and $\langle z,n'\rangle=-\langle z,n\rangle$ (Lemma~\ref{gm:lem:split}(2)),
\[
 \langle z,w\rangle\ge\langle z,w\boxplus t\cdot n\rangle+t\langle z,n'\rangle=\langle z,w\boxplus t\cdot n\rangle-t\langle z,n\rangle .
\]

\emph{(iii)} For $x,y$ split by $(n,n')$ and $a,b\ge0$, $u=(x\boxplus a\cdot n)\boxplus(y\boxplus b\cdot n)$ equals $v=(x\boxplus y)\boxplus(a+b)\cdot n$. Put $x'=x\boxplus a\cdot n$, $y'=y\boxplus b\cdot n$, $\nu=\|n\|^2$ and $s=\langle x,n\rangle+\langle y,n\rangle$; all of $x,y,x',y',n,x\boxplus y$ are split (Lemma~\ref{gm:lem:split}(3)). By Lemma~\ref{rp:lem:inner}(1),(3), (ii) and Lemma~\ref{gm:lem:split}(3),
\[
 \|x'\|^2=\|x\|^2+a^2\nu+2a\langle x,n\rangle,\qquad \langle x',y'\rangle=\langle x',y\rangle+b\langle x',n\rangle=\langle x,y\rangle+a\langle y,n\rangle+b\langle x,n\rangle+ab\nu,
\]
so, with $Q=\|x\|^2+\|y\|^2+2\langle x,y\rangle+(a+b)^2\nu+2(a+b)s$,
\[
 \|u\|^2=\|x'\|^2+\|y'\|^2+2\langle x',y'\rangle=Q,\qquad \|v\|^2=\|x\boxplus y\|^2+(a+b)^2\nu+2(a+b)\langle n,x\boxplus y\rangle=Q .
\]
By Lemma~\ref{rp:lem:inner}(3), (ii) and Lemma~\ref{gm:lem:split}(3),
\[
\begin{aligned}
 \langle u,v\rangle&\ge\langle u,x\rangle+\langle u,y\rangle+(a+b)\langle u,n\rangle,\qquad \langle u,n\rangle=\langle n,x'\rangle+\langle n,y'\rangle=s+(a+b)\nu,\\
 \langle u,x\rangle&\ge\langle x,x'\rangle+\langle x,y'\rangle=\|x\|^2+\langle x,y\rangle+(a+b)\langle x,n\rangle,\qquad \langle u,y\rangle\ge\|y\|^2+\langle x,y\rangle+(a+b)\langle y,n\rangle,
\end{aligned}
\]
so $\langle u,v\rangle\ge Q$ and $\operatorname{dist}(u,v)^2=\|u\|^2+\|v\|^2-2\langle u,v\rangle\le0$.

\emph{(iv)} $0=0\boxplus0\cdot n\in\mathcal K^+$; $t\cdot(x\boxplus b\cdot n)=t\cdot x\boxplus(tb)\cdot n$ (Lemma~\ref{ex:lem:basic}(1)); and $(x\boxplus a\cdot n)\boxplus(y\boxplus b\cdot n)=(x\boxplus y)\boxplus(a+b)\cdot n$ by (iii).

For $\tilde x=x\boxplus a\cdot n$, $\tilde y=y\boxplus b\cdot n$, $\tilde z=z\boxplus c\cdot n$ with $x,y,z\in\mathcal K$, by (ii), the flatness of $\mathcal K$ and Lemma~\ref{gm:lem:split}(3), for $w\in\mathcal K$, $\langle\tilde z,w\rangle=\langle z,w\rangle+c\langle n,w\rangle$, and
\[
\begin{aligned}
 \langle\tilde z,\tilde x\boxplus\tilde y\rangle&=\langle\tilde z,x\boxplus y\rangle+(a+b)\langle\tilde z,n\rangle=\langle z,x\rangle+\langle z,y\rangle+c\langle n,x\rangle+c\langle n,y\rangle+(a+b)\langle\tilde z,n\rangle\\
 &=\bigl(\langle\tilde z,x\rangle+a\langle\tilde z,n\rangle\bigr)+\bigl(\langle\tilde z,y\rangle+b\langle\tilde z,n\rangle\bigr)=\langle\tilde z,\tilde x\rangle+\langle\tilde z,\tilde y\rangle.
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}\label{ex:lem:large}
Let $g\in\Gamma_m$. There is $d_0$ such that for $d\ge d_0$: $g_l\in V^{<d}$ for $l<d$, $(g_l)_{l<d}$ is a basis of $V^{<d}$, $T_d(g)=T_d(1)$, and $(S^{(q)}_{\iota,g_l})_{l<d}$ is jointly uniform.
\end{lemma}

\begin{proof}
Choose $d_0$ with $g_l=e_l$ for $l\ge d_0$ and $g_l\in V^{<d_0}$ for $l<d_0$, and let $d\ge d_0$. Then $g(V^{<d})\subseteq V^{<d}$; as $g$ is injective and $V^{<d}$ is finite, $g$ restricts to a bijection of $V^{<d}$, so $(g_l)_{l<d}$ is a basis. $T_d(g)=\sum_{k\ge d}R_me_k=T_d(1)$.

The family $(S^{(q)}_{\iota(k)})_{k<d}$ is uniform on $R_m^d$ (distinct single factors of size $q$), and $(S^{(q)}_{\iota,g_l})_{l<d}$ is its image under the invertible $R_m$-linear map with matrix $((g_l)_k)_{l,k<d}$.
\end{proof}

\begin{proposition}[Flat cones of module points]\label{ex:prop:G3}
Assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma$, $\mathrm{lam}$, that $(\mathfrak W',F)$ satisfies (PC1)--(PC3). Let $\iota:\N\to\N$ be an injection and $\mathfrak z=\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$. For every $g\in\Gamma_m$, the cone $\mathcal K_g$ of $\{\mathfrak zN:\ N\ g\text{-standard}\}$ is flat, and every point of $\mathcal K_g$ is normal; that is, $\mathfrak z$ satisfies (G3).
\end{proposition}

\begin{proof}
Let $d\ge d_0$ (Lemma~\ref{ex:lem:large}), $E_l=S^{(q)}_{\iota,g_l}$ ($l<d$), $\mathcal Z_d$ the cone of $\{G^{m+1}_{\gamma,j}(E_l):\ l<d,\ j\le m+1\}$, $n_d=\mathfrak c(d)$, $n'_d=\mathfrak z(V^{<d})$ and $\mathcal Y_d=\{z\boxplus b\cdot n_d:\ z\in\mathcal Z_d,\ b\ge0\}$.

By Proposition~\ref{mp:inp:modpts}(a) and Lemma~\ref{mp:inp:pdig}, $\mathfrak z$ is a Gaussian datum of variance $\kappa=\kappa(\gamma,\gamma)$ and does not depend on the choices in Definition~\ref{mp:def:modpts}; we use this without comment.

\emph{$\mathcal Z_d$ is flat, and its points are normal.} $\mathcal Z_d$ is contained in the flat set $\mathcal L$ of Proposition~\ref{ex:inp:cone}(C1) for the jointly uniform family $(E_l)_{l<d}$; a subset of a flat set which contains $0$ and is closed under $\boxplus$ and $t\cdot$ is flat.

By Lemma~\ref{gm:lem:flat}, every $z\in\mathcal Z_d$ equals $\zeta_S((E_l)_{l<d},a)$, $a_{l,j-1}$ the coefficient of $G^{m+1}_{\gamma,j}(E_l)$ ($j\ge1$; $G^{m+1}_{\gamma,0}=0$ by (S1)), which is normal by Proposition~\ref{ex:inp:cone}(C2).

\emph{$(n_d,n'_d)$ is opposite, and $\mathcal Z_d$ is split by it.} $T_d(1)$ is cofinite with $e_l\in T_d(1)$ for $l\ge d$ and $T_d(1)\cap V^{<d}=0$, so by Definition~\ref{mp:def:modpts}(2), Lemma~\ref{mp:lem:cyclic} and Lemma~\ref{rp:lem:inner}(2), $\mathfrak zT_d(1)=\mathfrak z(0)\boxplus\mathfrak c(d)=n_d$. As $V^{<d}\oplus T_d(1)=V_m$, $n'_d$ and $n_d$ are opposite (Lemma~\ref{gm:lem:datum}(1)).

For $l<d$ and $j\le m+1$, $G^{m+1}_{\gamma,j}(E_l)=\mathfrak zL_j(g_l)$ (Lemma~\ref{mp:lem:cyclic}, $g_l$ primitive), with $F=L_j(g_l)\subseteq V^{<d}$ finitely generated and $F\cap T_d(1)=0$; by (G2),
\[
 \langle\mathfrak zF,n'_d\rangle+\langle\mathfrak zF,n_d\rangle=\kappa\,\ell(F\cap V^{<d})-\kappa\,\ell(F,T_d(1))=\kappa\,\ell(F)-\kappa\,\ell(F)=0,
\]
so $\mathfrak zF$ is split by $(n_d,n'_d)$ (Lemma~\ref{gm:lem:split}(2)), and so is every point of $\mathcal Z_d$ (Lemma~\ref{gm:lem:split}(3)).

\emph{$\mathcal Y_d$ is flat and its points are normal.} Flatness is Lemma~\ref{ex:lem:shift}. Let $z\in\mathcal Z_d$. Since $V^{<d}=\sum_{l<d}L_{m+1}(g_l)$, $n'_d=\mathfrak z(g,(m+1)_{l<d})\in\mathcal Z_d$, so $a\cdot z\boxplus c\cdot n'_d\in\mathcal Z_d$ is normal for all $a,c\ge0$; by Lemma~\ref{ex:lem:normal} for $(V,V')=(n'_d,n_d)$, $z\boxplus b\cdot n_d$ is normal for $b\ge0$.

\emph{$\mathfrak zN\in\mathcal Y_d$ for $g$-standard $N$ and large $d$.} Let $N=\sum_{l<d_1}L_{j_l}(g_l)$ or $N=\sum_{l<d_1}L_{j_l}(g_l)+T_{d_1}(g)$, and $d\ge\max(d_0,d_1)$. Put $j_l=0$ for $d_1\le l<d$ in the first case and $j_l=m+1$ in the second; as $T_{d_1}(g)=\sum_{d_1\le l<d}L_{m+1}(g_l)+T_d(1)$, in both cases $F=\sum_{l<d}L_{j_l}(g_l)\subseteq V^{<d}$ and $\mathfrak zF=\mathfrak z(g,j)\in\mathcal Z_d$ by Definition~\ref{mp:def:modpts}(1).

In the first case $\mathfrak zN=\mathfrak zF=\mathfrak zF\boxplus0\cdot n_d$. In the second, $N=F+T_d(1)$, $N\cap V^{<d}=F$ (modular law, $V^{<d}\cap T_d(1)=0$) and $e_l\in N$ for $l\ge d$, so $\mathfrak zN=\mathfrak zF\boxplus n_d$ by Definition~\ref{mp:def:modpts}(2).

\emph{Conclusion.} A point $x\in\mathcal K_g$ is obtained from finitely many $\mathfrak zN_i$ ($N_i$ $g$-standard) by $\boxplus$ and $t\cdot$; for $d$ large all $\mathfrak zN_i$ lie in $\mathcal Y_d$, which is closed under $\boxplus$ and $t\cdot$, so $x\in\mathcal Y_d$ and $x$ is normal.

For $x,y,z\in\mathcal K_g$ choose $d$ with $x,y,z\in\mathcal Y_d$; flatness of $\mathcal Y_d$ gives $\langle z,x\boxplus y\rangle=\langle z,x\rangle+\langle z,y\rangle$. $\mathcal K_g$ contains $0$ and is closed under $\boxplus$ and $t\cdot$ by definition.
\end{proof}

By Proposition~\ref{ex:prop:G3}, (G3) holds for every $\mathfrak z_{\gamma,\mathrm{lam},m,\iota}$ under (DS) (this is its use in the proof of Theorem~\ref{mp:thm:model}) ((PC1)--(PC3) hold under (DS), Proposition~\ref{ex:inp:pcalc}, Lemma~\ref{ex:inp:indep}).


\subsection{Normality of sums of digit points}\label{st:sss:stein}
We prove clause (e) of Proposition~\ref{ex:inp:dcone} from Proposition~\ref{jt:inp:jet} (Proposition~\ref{st:prop:e}), and complete the proof of Proposition~\ref{ex:inp:dcone}. We represent finitely many digit points jointly by real random variables through the cells of the opposite pairs of Proposition~\ref{dc:inp:rep} (Lemma~\ref{st:lem:jrep}); we prove a shear identity and the vanishing and positivity of pairings of digit points with measurable points (Lemma~\ref{st:lem:pos}), the independence of a partition point and an independent measurable point (Lemma~\ref{st:lem:prod}), the vanishing of first conditional moments (Lemma~\ref{st:lem:first}) and the constancy of second conditional moments (Proposition~\ref{st:prop:second}, Corollary~\ref{st:cor:second}); with replication at $q=p^{2N}$ they give the identity $\int sf(s)\,d\mu=v\int f'\,d\mu$ for the law $\mu$ of a sum of digit points, which characterizes the centred Gaussian law of variance $v$.

We use the cell systems of finite families of opposite pairs (Lemma~\ref{op:lem:family}) and the points of functions of \S\ref{gm:sss:fcalc}, the splitting calculus of Lemma~\ref{gm:lem:split}, the couplings and the calculus of points of \S\ref{rp:sss:points} (Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, \ref{rp:lem:inner}), the rules (PC1)--(PC4) (Proposition~\ref{ex:inp:pcalc}, Lemma~\ref{ex:inp:indep}), Lemmas~\ref{ex:lem:basic}, \ref{ex:lem:prob}, \ref{ex:lem:entropy}, \ref{ex:lem:digit}(1), \ref{dc:lem:mass}, \ref{dc:lem:rot}, Proposition~\ref{dc:prop:a}, the independence of partition steps (Proposition~\ref{id:prop:indep}, Lemma~\ref{fb:lem:approx}) and (H2) of Lemma~\ref{md:lem:hom}.

No result of \S\S\ref{ex:sss:cone}--\ref{ex:sss:G3} after Proposition~\ref{dc:prop:a} is used, except Lemma~\ref{ex:lem:digit}(1), whose proof uses only (D1)--(D3), (W1)--(W3), (H2) and Lemma~\ref{rp:lem:inner}.

Throughout, $p\ge7$, $(\mathfrak W',F)$ is a dense filtered space with partition points and $D$ a digit filtration on $\mathfrak W'$; by Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, $(\mathfrak W',F)$ satisfies (PC1)--(PC4), so Lemma~\ref{ex:lem:digit}(1) applies. A family $E=(E_\alpha)_{\alpha\in\sigma}$ of variables ($\sigma$ finite) is also regarded as the variable $\omega\mapsto(E_\alpha(\omega))_\alpha$.

Elements $h\in\mathcal G$ act on points stepwise, $(h\cdot y)_{\ge a}=h(y_{\ge a})$, by lattice automorphisms preserving $\lambda$; so $h\cdot\mathbb 1_S=\mathbb 1_{h(S)}$ and $\nu_{h\cdot x,h\cdot y}=\nu_{x,y}$ (Lemma~\ref{rp:lem:coupling}). For uniform $e,e':\Omega_0\to\F_p$, (H2) gives $h\in\mathcal G$ with $h\cdot e=e'$, and $h\cdot\Gamma_\gamma(e)=\Gamma_\gamma(e')$ by (D1); hence $\mu_\gamma=\operatorname{law}(\Gamma_\gamma(e))$ does not depend on $e$, and by Lemma~\ref{ex:lem:digit}(1) and Lemma~\ref{rp:lem:metric}(5)
\begin{equation}\label{st:eq:v}
 v(\gamma):=\int u^2\,d\mu_\gamma(u)=\|\Gamma_\gamma(e)\|^2=\int\gamma^2\,dm_D .
\end{equation}
If $\gamma,\gamma'$ are weight functions with $\gamma=\gamma'$ on $[1,p)$, then $\Gamma_\gamma(e)=\Gamma_{\gamma'}(e)$ by Lemma~\ref{dc:lem:mass}(1),(2). For $c=p^N$ ($N\in\N$) and $u\in[1,p)$, $\lfloor\log_p(p^Nu)\rfloor=N$ and $r_{p^N}(u)=u$; hence
\begin{equation}\label{st:eq:rc}
 \Gamma_{\gamma\circ r_{p^N}}(e)=\Gamma_\gamma(e)\qquad(N\in\N).
\end{equation}
A jointly uniform family $(E_k)_{k\in J}$ with values in $\F_p$ exists for every finite $J$: choose $E_k$ uniform and independent of $(E_l)_{l<k}$ inductively (Lemma~\ref{ex:lem:prob}(1)); then $\Pr(E_l=c_l\ (l\le k))=p^{-1}\Pr(E_l=c_l\ (l<k))$.

\begin{lemma}[Joint representation]\label{st:lem:jrep}
Let $E=(E_\alpha)_{\alpha\in\sigma}$ be jointly uniform with values in $\F_p$, $J$ a finite set, $\alpha:J\to\sigma$ a map and $\gamma_j$ $(j\in J)$ weight functions. There are a Borel probability measure $\nu$ on $\R^J$ and a cell system $C$ over $(\R^J,\mathcal B,\nu)$, $\mathcal B$ the Borel sets, such that, with the coordinates $X_j$ $(j\in J)$ and the points $\mathcal P_C(u)$ of \S\ref{gm:sss:fcalc} for Borel $u$ with $\int u^2\,d\nu<\infty$:
\begin{enumerate}
\item $\mathcal P_C(X_j)=\Gamma_{\gamma_j}(E_{\alpha(j)})$, and $\nu\circ X_j^{-1}=\mu_{\gamma_j}$;
\item $\nu_{\mathcal P_C(u),\mathcal P_C(u')}$ is the image of $\nu$ under $(u,u')$; so
\[
\begin{gathered}
 \langle\mathcal P_C(u),\mathcal P_C(u')\rangle=\int uu'\,d\nu,\qquad \operatorname{dist}(\mathcal P_C(u),\mathcal P_C(u'))^2=\int(u-u')^2\,d\nu,\\
 \int u^2\mathbb 1[u'\ge a]\,d\nu=\int w^2\mathbb 1[w'\ge a]\,d\nu_{\mathcal P_C(u),\mathcal P_C(u')}(w,w');
\end{gathered}
\]
\item $\mathcal P_C(\sum_jc_jX_j)=\boxplus_jc_j\cdot\Gamma_{\gamma_j}(E_{\alpha(j)})$ for $c\in\R_{\ge0}^J$, the iterated sum in any order; $\mathcal P_C(\mathbb 1_A)=\mathbb 1_{C(A)}$ for $A\in\mathcal B$, and $\mathcal P_C(1)=\mathbb 1_W$;
\item for $c,d\in\R_{\ge0}^J$, $g=\sum_jc_jX_j$, $g'=\sum_jd_jX_j$ and $a,b\in\R$, the points $\mathcal P_C(g)$, $\mathbb 1_{C(\{g\ge a\}\cap\{g'\ge b\})}$ and $\mathbb 1_{C(\{g\ge a\}\cup\{g'\ge b\})}$ are measurable with respect to $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply Proposition~\ref{dc:inp:rep} with $q\equiv1$ and $E'_{\alpha,0}=E_\alpha$, and put $n_j=\phi_*x_{\alpha(j),\gamma_j}$, $n'_j=\phi_*x'_{\alpha(j),\gamma_j}$. By Lemma~\ref{gm:lem:split}(6), $n_j,n'_j$ are opposite and $n_k,n'_k$ are split by $(n_j,n'_j)$ for all $j,k\in J$; by Lemma~\ref{gm:lem:split}(2) this is \eqref{op:eq:comm} for the family $(n_j,n'_j)_{j\in J}$.

Lemma~\ref{op:lem:family} with $I=S=J$ gives $\nu=\nu_J$ and $C=C_J$ with $C(\{X_j\ge c\})=(n_j)_{\ge c}=\Gamma_{\gamma_j}(E_{\alpha(j)})_{\ge c}$ and $\nu\circ X_j^{-1}=\operatorname{law}(n_j)$.

(1) $\mathcal P_C(X_j)$ has the steps $C(\{X_j\ge c\})$; and $\operatorname{law}(n_j)=\mu_{\gamma_j}$ has a finite second moment, so $X_j\in L^2(\nu)$.

(2) $\lambda(\mathcal P_C(u)_{\ge a}\wedge\mathcal P_C(u')_{\ge b})=\lambda(C(\{u\ge a\}\cap\{u'\ge b\}))=\nu(\{u\ge a,\ u'\ge b\})$; apply the uniqueness in Lemma~\ref{rp:lem:coupling} and Lemma~\ref{rp:lem:metric}(5).

(3) $\mathcal P_C(u+u')=\mathcal P_C(u)\boxplus\mathcal P_C(u')$ and $\mathcal P_C(\vartheta u)=\vartheta\cdot\mathcal P_C(u)$ ($\vartheta\ge0$) (\S\ref{gm:sss:fcalc}); $\mathcal P_C(0)=0$, as $C(\R^J)=W$ and $C(\varnothing)=0$ (Lemma~\ref{gm:lem:fcalc}(1)). Induction on the number of terms and (1) give the first assertion. $\{\mathbb 1_A\ge a\}$ is $\R^J$, $A$, $\varnothing$ for $a\le0$, $0<a\le1$, $a>1$.

(4) Let $h\in\mathcal G$ with $h\cdot E=E$. Each $\Gamma_{\gamma_j}(E_{\alpha(j)})$ is measurable with respect to $E_{\alpha(j)}$ (Lemma~\ref{ex:lem:digit}(1)), hence with respect to $E$, and so are $\mathcal P_C(g)$, $\mathcal P_C(g')$ by (3) and Lemma~\ref{ex:lem:basic}(2).

So $h$ fixes $\mathcal P_C(g)_{\ge a}=C(\{g\ge a\})$ and $C(\{g'\ge b\})$, hence their meet $C(\{g\ge a\}\cap\{g'\ge b\})$ and their sum $C(\{g\ge a\}\cup\{g'\ge b\})$, and $h\cdot\mathbb 1_S=\mathbb 1_{h(S)}$.
\end{proof}

\begin{lemma}[Pairings of digit points]\label{st:lem:pos}
Let $\gamma$ be a weight function and $e:\Omega_0\to\F_p$ uniform.
\begin{enumerate}
\item If $e':\Omega_0\to\F_p$ is uniform and independent of $e$, then $\Gamma_\gamma(e)\boxplus\Gamma_\gamma(e')=\Gamma_\gamma(e+e')\boxplus\Gamma_\gamma(e')$.
\item If $e$ is independent of a variable $Z$ and $u$ is measurable with respect to $Z$, then $\langle\Gamma_\gamma(e),u\rangle=0$.
\item If $u$ is measurable with respect to some variable $Z$, then $\langle\Gamma_\gamma(e),u\rangle\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $B_{\mathrm{id}}=(\mathcal M_0,X,(X^\gamma,m),\phi)$. As $S^{(p)}_{\mathrm{id},e_0+e_1}=S^{(p)}_0+S^{(p)}_1$, (D3), (X5) for $X^\gamma$ and Lemma~\ref{rp:lem:inner}(6) give
\[
 \Gamma_\gamma(S^{(p)}_0+S^{(p)}_1)\boxplus\Gamma_\gamma(S^{(p)}_1)=\phi_*\bigl(X^\gamma_F(e_0+e_1)\boxplus X^\gamma_F(e_1)\bigr)=\phi_*\bigl(X^\gamma_F(e_0)\boxplus X^\gamma_F(e_1)\bigr)=\Gamma_\gamma(S^{(p)}_0)\boxplus\Gamma_\gamma(S^{(p)}_1).
\]
$(S^{(p)}_0,S^{(p)}_1)$ and $(e,e')$ are jointly uniform (Lemma~\ref{ex:lem:prob}(2)); (H2) gives $h\in\mathcal G$ with $h\cdot S^{(p)}_0=e$, $h\cdot S^{(p)}_1=e'$, so $h\cdot(S^{(p)}_0+S^{(p)}_1)=e+e'$. Apply $h$ and (D1).

(2) The point $x=\Gamma_\gamma(e)$ is centred, by Proposition~\ref{dc:prop:a}(2), and measurable with respect to $e$, by Lemma~\ref{ex:lem:digit}(1); $0$ is centred and measurable with respect to every variable (Lemma~\ref{ex:lem:basic}(2), (3)). Then (PC3) for the independent variables $e,Z$ and the points $(x,0,0,u)$, with $x\boxplus0=x$ and $0\boxplus u=u$ (Lemma~\ref{rp:lem:inner}(2)), gives $\langle x,u\rangle=\langle x,0\rangle+\langle0,u\rangle=0$.

(3) By Lemma~\ref{ex:lem:prob}(1) there is a uniform $e'$ independent of $\tilde Z=(e,Z)$; by Lemma~\ref{ex:lem:prob}(2), $e+e'$ is uniform and independent of $\tilde Z$. The points $u$ and $\Gamma_\gamma(e)$ are measurable with respect to $\tilde Z$ (Lemma~\ref{ex:lem:basic}(2), Lemma~\ref{ex:lem:digit}(1)). (PC3) for the variables $e',\tilde Z$ and the points $(\Gamma_\gamma(e'),0,\Gamma_\gamma(e),u)$ gives $\langle\Gamma_\gamma(e')\boxplus\Gamma_\gamma(e),u\rangle=\langle\Gamma_\gamma(e),u\rangle$.

By Lemma~\ref{rp:lem:inner}(2),(3), (1) and (2) for $(e+e',\tilde Z)$ and $(e',\tilde Z)$,
\[
 \langle\Gamma_\gamma(e),u\rangle=\langle u,\Gamma_\gamma(e+e')\boxplus\Gamma_\gamma(e')\rangle\ge\langle u,\Gamma_\gamma(e+e')\rangle+\langle u,\Gamma_\gamma(e')\rangle=0.\qedhere
\]
\end{proof}

\begin{lemma}[Independent partition points]\label{st:lem:prod}
Let $Z,T$ be independent variables and $y$ a point measurable with respect to $T$. Then $\lambda(\eta(Z)_{\ge a}\cap y_{\ge b})=\lambda(\eta(Z)_{\ge a})\,\lambda(y_{\ge b})$ for all $a,b\in\R$, so $\nu_{\eta(Z),y}=\operatorname{law}(\eta(Z))\otimes\operatorname{law}(y)$.
\end{lemma}

\begin{proof}
Let $I$ be a finite set on which $Z$ and $T$ depend. As in the step \emph{Reduction} of the proof of Proposition~\ref{id:prop:pc3}, there are $\gamma\in\mathcal G$ and a finite set $I'$ with $I\cap I'=\varnothing$ such that $\gamma\cdot Z=Z$ and $\gamma\cdot T$ depends on $I'$, and $\gamma\cdot y$ is measurable with respect to $\gamma\cdot T$, hence supported on $I'$ (step \emph{Supports} there).

By Lemma~\ref{ex:lem:basic}(2), $\gamma\cdot\eta(Z)=\eta(Z)$. The family $[\pi_Z]$ depends on $I$ (Step~2 of the proof of Lemma~\ref{ex:lem:entropy}). By Lemma~\ref{fb:lem:approx}, $(\gamma\cdot y)_{\ge b}\in\mathcal D_I(\{1\})$, and Proposition~\ref{id:prop:indep} with $x=[\pi_Z]$, $U=\eta(Z)_{\ge a}$ gives
\[
 \lambda(\eta(Z)_{\ge a}\cap y_{\ge b})=\lambda\bigl(\gamma(\eta(Z)_{\ge a}\cap y_{\ge b})\bigr)=\lambda\bigl(U\cap(\gamma\cdot y)_{\ge b}\bigr)=\lambda(U)\,\lambda((\gamma\cdot y)_{\ge b})=\lambda(U)\,\lambda(y_{\ge b}).
\]
The quadrant values of $\operatorname{law}(\eta(Z))\otimes\operatorname{law}(y)$ are the same; apply the uniqueness in Lemma~\ref{rp:lem:coupling}.
\end{proof}

\begin{lemma}[First conditional moments]\label{st:lem:first}
In Lemma~\ref{st:lem:jrep}, let $j_0\in J$, $X=X_{j_0}$, and $g=\sum_jc_jX_j$, $g'=\sum_jd_jX_j$ with $c,d\in\R^J_{\ge0}$ and $\int Xg\,d\nu=\int Xg'\,d\nu=0$. Then $\int XF(g,g')\,d\nu=0$ for every Borel $F:\R^2\to\R$ with $XF(g,g')\in L^1(\nu)$.
\end{lemma}

\begin{proof}
Let $x=\mathcal P_C(X)=\Gamma_{\gamma_{j_0}}(E_{\alpha(j_0)})$. By Lemma~\ref{st:lem:jrep}(2),(3), $\int\mathbb 1_AX\,d\nu=\langle x,\mathbb 1_{C(A)}\rangle$ for $A\in\mathcal B$. If $\mathbb 1_{C(A)}$ is measurable with respect to $E$, this is $\ge0$ by Lemma~\ref{st:lem:pos}(3). For $A=\R^J$, $\mathbb 1_W$ is invariant, so $\int X\,d\nu=\langle x,\mathbb 1_W\rangle=0$ by Proposition~\ref{dc:prop:a}(2).

\emph{One variable.} Put $\varphi(a)=\int_{\{g\ge a\}}X\,d\nu\ge0$ (Lemma~\ref{st:lem:jrep}(4) with $g'=g$). For $t\in\R$,
\[
 t=\int_0^\infty\mathbb 1[t\ge a]\,da-\int_{-\infty}^0(1-\mathbb 1[t\ge a])\,da.
\]
As $|X||g|\in L^1(\nu)$, Fubini's theorem and $\int X\,d\nu=0$ give
\[
 0=\int Xg\,d\nu=\int_0^\infty\varphi(a)\,da-\int_{-\infty}^0\Bigl(\int X\,d\nu-\varphi(a)\Bigr)da=\int_\R\varphi(a)\,da .
\]
If $a_k\uparrow a$, then $\mathbb 1[g\ge a_k]\to\mathbb 1[g\ge a]$ pointwise, with $|X\mathbb 1[g\ge a_k]|\le|X|$; so $\varphi$ is left continuous. A nonnegative left continuous function with integral $0$ vanishes identically: if $\varphi(a)>0$, then $\varphi>0$ on some $(a-\delta,a]$. So $\varphi\equiv0$, and likewise $\int_{\{g'\ge b\}}X\,d\nu=0$ for all $b$.

\emph{Quadrants.} For $A=\{g\ge a\}$, $B=\{g'\ge b\}$, $\mathbb 1_{A\cap B}+\mathbb 1_{A\cup B}=\mathbb 1_A+\mathbb 1_B$, so
\[
 \int_{A\cap B}X\,d\nu+\int_{A\cup B}X\,d\nu=0,
\]
and both terms are $\ge0$ by Lemma~\ref{st:lem:jrep}(4); hence $\int_{A\cap B}X\,d\nu=0$. Let $\rho_\pm$ be the images of the finite measures $X^\pm\,d\nu$ ($X\in L^2(\nu)\subseteq L^1(\nu)$) under $(g,g')$. They agree on the quadrants $[a,\infty)\times[b,\infty)$, which form a $\pi$-system generating the Borel sets of $\R^2$, and, by monotone convergence as $a,b\to-\infty$, on $\R^2$.

By \cite[Theorem~3.3 (3rd ed.)]{Billingsley} (applied to $\rho_\pm/\rho_\pm(\R^2)$ if $\rho_\pm(\R^2)>0$), $\rho_+=\rho_-$. As $\int|F|\,d(\rho_++\rho_-)=\int|XF(g,g')|\,d\nu<\infty$,
\[
 \int XF(g,g')\,d\nu=\int F\,d\rho_+-\int F\,d\rho_-=0.
\]
\end{proof}

\begin{proposition}[Second conditional moments]\label{st:prop:second}
Let $\sigma$ be finite, $e:\Omega_0\to\F_p$ and $E=(E_\alpha)_{\alpha\in\sigma}$ such that the family $(e,(E_\alpha)_{\alpha\in\sigma})$ is jointly uniform with values in $\F_p$, $\beta_\alpha$ $(\alpha\in\sigma)$ weight functions and $y=\boxplus_{\alpha\in\sigma}\Gamma_{\beta_\alpha}(E_\alpha)$, the iterated sum in a fixed order. Then for every weight function $\gamma$ and $a\in\R$
\[
 Q(\gamma):=\int w^2\,\mathbb 1[w'\ge a]\,d\nu_{\Gamma_\gamma(e),y}(w,w')=\lambda(y_{\ge a})\int\gamma^2\,dm_D .
\]
\end{proposition}

\begin{proof}
Fix $a$. \emph{Step 1: invariance.} $Q(\gamma)$ does not change if $(e,E)$ is replaced by another jointly uniform family $(\tilde e,\tilde E)$ indexed by $\{*\}\sqcup\sigma$: the two have the same joint law, (H2) gives $h\in\mathcal G$ with $h\cdot e=\tilde e$, $h\cdot E_\alpha=\tilde E_\alpha$, and by (D1) and Lemma~\ref{rp:lem:inner}(6), $h\cdot\Gamma_\gamma(e)=\Gamma_\gamma(\tilde e)$ and $h\cdot y=\boxplus_\alpha\Gamma_{\beta_\alpha}(\tilde E_\alpha)$, while $\nu_{h\cdot x,h\cdot y}=\nu_{x,y}$.

\emph{Step 2: representation.} Let $\gamma_1,\gamma_2$ be weight functions. Lemma~\ref{st:lem:jrep} for the family $(e,E)$, $J=\{1,2\}\sqcup\sigma$, $\alpha(1)=\alpha(2)=*$, $\alpha(\alpha')=\alpha'$, and the weight functions $\gamma_1,\gamma_2,(\beta_{\alpha'})$ gives $\nu$, $C$; let $Y=\sum_{\alpha'\in\sigma}X_{\alpha'}$.

By Lemma~\ref{st:lem:jrep}(1)--(3), $\mathcal P_C(Y)=y$, $\mathcal P_C(X_i)=\Gamma_{\gamma_i}(e)$ and $Q(\gamma_i)=\int X_i^2\mathbb 1[Y\ge a]\,d\nu$ $(i=1,2)$. Hence, with \eqref{st:eq:v}, Minkowski's inequality and Lemma~\ref{dc:lem:mass}(2):
\begin{enumerate}
\item[(a)] $0\le Q(\gamma_1)\le\int X_1^2\,d\nu=v(\gamma_1)$;
\item[(b)] $|Q(\gamma_1)^{1/2}-Q(\gamma_2)^{1/2}|\le\|(X_1-X_2)\mathbb 1[Y\ge a]\|_{L^2(\nu)}\le\operatorname{dist}(\Gamma_{\gamma_1}(e),\Gamma_{\gamma_2}(e))=\|\gamma_1-\gamma_2\|_{L^2(m_D)}$;
\item[(c)] $Q(c\gamma_1)=c^2Q(\gamma_1)$ for $c\ge0$, as $\Gamma_{c\gamma_1}(e)=c\cdot\Gamma_{\gamma_1}(e)=\mathcal P_C(cX_1)$ (Lemma~\ref{ex:lem:digit}(1));
\item[(d)] $Q(\gamma_1+\gamma_2)=Q(\gamma_1)+Q(\gamma_2)$ if $\gamma_1\gamma_2=0$.
\end{enumerate}
For (d): $\Gamma_{\gamma_1+\gamma_2}(e)=\Gamma_{\gamma_1}(e)\boxplus\Gamma_{\gamma_2}(e)=\mathcal P_C(X_1+X_2)$, so
\[
 Q(\gamma_1+\gamma_2)=Q(\gamma_1)+Q(\gamma_2)+2\int X_1X_2\mathbb 1[Y\ge a]\,d\nu.
\]
Here $\int X_1X_2\,d\nu=\langle\Gamma_{\gamma_1}(e),\Gamma_{\gamma_2}(e)\rangle=\int\gamma_1\gamma_2\,dm_D=0$ (Lemma~\ref{ex:lem:digit}(1)), and $\int X_1Y\,d\nu=\langle\Gamma_{\gamma_1}(e),y\rangle=0$ by Lemma~\ref{st:lem:pos}(2), as $y$ is measurable with respect to $E$ (Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{ex:lem:basic}(2)) and $e$ is independent of $E$ (Lemma~\ref{ex:lem:prob}(2)).

Lemma~\ref{st:lem:first} with $(j_0,g,g')=(1,X_2,Y)$ and $F(s,t)=s\,\mathbb 1[t\ge a]$ ($|X_1X_2|\in L^1(\nu)$) gives $\int X_1X_2\mathbb 1[Y\ge a]\,d\nu=0$.

\emph{Step 3: rotation.} Let $\gamma'=\gamma\circ r_{\sqrt2}$, a weight function. Apply Proposition~\ref{dc:inp:rep} to the index set $\{*\}\sqcup\sigma$, $q_*=2$, $q_{\alpha'}=1$, the family $(e,E)$ and a jointly uniform family $E'=(E'_{*,0},E'_{*,1},(E'_{\alpha',0})_{\alpha'\in\sigma})$; let $w=\boxplus_{\alpha'}x_{\alpha',\beta_{\alpha'}}$ (in the order of $y$).

By Lemma~\ref{rp:lem:inner}(2),(6), \eqref{st:eq:rc} for $N=0$ ($r_1=r_{p^0}$) and $\boxplus_{l<1}z_l=z_0\boxplus0=z_0$,
\[
\begin{aligned}
 &\phi_*x_{*,\gamma}=\Gamma_\gamma(e),\qquad \phi_*w=y,\\
 &\psi_*x_{*,\gamma}=z:=2^{-1/2}\cdot\bigl(\Gamma_{\gamma'}(E'_{*,0})\boxplus\Gamma_{\gamma'}(E'_{*,1})\bigr),\qquad \psi_*w=y':=\mathop{\boxplus}_{\alpha'}\Gamma_{\beta_{\alpha'}}(E'_{\alpha',0}).
\end{aligned}
\]
As $\phi_*,\psi_*$ preserve couplings (Lemma~\ref{rp:lem:coupling}),
\[
 Q(\gamma)=\int w^2\mathbb 1[w'\ge a]\,d\nu_{z,y'}.
\]
Lemma~\ref{st:lem:jrep} for $E'$, $J=\{0,1\}\sqcup\sigma$, the coordinates $X'_l$ of $\Gamma_{\gamma'}(E'_{*,l})$ ($l=0,1$) and $X'_{\alpha'}$ of $\Gamma_{\beta_{\alpha'}}(E'_{\alpha',0})$, gives $\nu'$, $C'$ with $z=\mathcal P_{C'}(2^{-1/2}(X'_0+X'_1))$, $y'=\mathcal P_{C'}(Y')$, $Y'=\sum_{\alpha'}X'_{\alpha'}$; so
\[
 Q(\gamma)=\tfrac12\int(X'_0+X'_1)^2\mathbb 1[Y'\ge a]\,d\nu'=\tfrac12(Q_0+Q_1)+\int X'_0X'_1\mathbb 1[Y'\ge a]\,d\nu',
\]
with $Q_l=\int X'^2_l\mathbb 1[Y'\ge a]\,d\nu'$.
By Lemma~\ref{st:lem:jrep}(2),
\[
 Q_l=\int w^2\mathbb 1[w'\ge a]\,d\nu_{\Gamma_{\gamma'}(E'_{*,l}),y'},
\]
which is $Q(\gamma')$ by Step~1 for the jointly uniform family $(E'_{*,l},(E'_{\alpha',0})_{\alpha'})$. The variable $E'_{*,0}$ is independent of $T'=(E'_{*,1},(E'_{\alpha',0})_{\alpha'})$ (Lemma~\ref{ex:lem:prob}(2)), and $\Gamma_{\gamma'}(E'_{*,1})$, $y'$ are measurable with respect to $T'$; by Lemma~\ref{st:lem:pos}(2),
\[
 \int X'_0X'_1\,d\nu'=\int X'_0Y'\,d\nu'=0,
\]
and Lemma~\ref{st:lem:first} with $(j_0,g,g')=(0,X'_1,Y')$, $F(s,t)=s\,\mathbb 1[t\ge a]$ kills the last term. So $Q(\gamma)=Q(\gamma\circ r_{\sqrt2})$.

\emph{Step 4: the measure.} Put $\rho(A)=Q(\mathbb 1_A)$ for Borel $A\subseteq\R$. By (c), $\rho(\varnothing)=0$; by (d), $\rho$ is finitely additive; by (a) and \eqref{st:eq:v}, $0\le\rho(A)\le m_D(A)$. For disjoint Borel $A_k$ with union $A$, $0\le\rho(A)-\sum_{k\le K}\rho(A_k)=\rho(\bigcup_{k>K}A_k)\le m_D(\bigcup_{k>K}A_k)\to0$; so $\rho$ is a finite Borel measure, and $\rho(\R\smallsetminus[1,p))=0$ by Lemma~\ref{dc:lem:mass}(1).

By Step~3,
\[
 \rho(r_{\sqrt2}^{-1}(A))=Q(\mathbb 1_A\circ r_{\sqrt2})=\rho(A).
\]
By (D4), $\Gamma_1(e)=\eta(e)$; as $e$ is independent of $E$ and $y$ is measurable with respect to $E$, Lemma~\ref{st:lem:prod}, Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{ex:lem:entropy}(1) give
\[
 \rho(\R)=Q(1)=\int w^2\,d\operatorname{law}(\eta(e))(w)\cdot\operatorname{law}(y)([a,\infty))=\|\eta(e)\|^2\lambda(y_{\ge a})=\lambda(y_{\ge a})\log p .
\]
$\lambda(y_{\ge a})=0 \Longrightarrow \rho=0$. Otherwise Lemma~\ref{dc:lem:rot} with $c=\sqrt2$ ($\log\sqrt2/\log p\notin\Q$, proof of Proposition~\ref{dc:prop:a}(1)) applies to $\rho/\lambda(y_{\ge a})$, and $\rho=\lambda(y_{\ge a})\,m_p=\lambda(y_{\ge a})\,m_D$ by Proposition~\ref{dc:prop:a}(1). So $\rho=\lambda(y_{\ge a})\,m_D$ in both cases.

\emph{Step 5: all weight functions.} For $\gamma=\sum_{i\le k}c_i\mathbb 1_{A_i}$ with disjoint Borel $A_i$ and $c_i\ge0$, (c), (d) and Step~4 give $Q(\gamma)=\sum_ic_i^2\rho(A_i)=\lambda(y_{\ge a})\int\gamma^2\,dm_D$. Let $\gamma$ be a weight function and $\gamma_k=2^{-k}\lfloor2^k\gamma\rfloor\,\mathbb 1_{[1,p)}$, of this form, with $|\gamma_k-\gamma|\le2^{-k}$ on $[1,p)$; so $\|\gamma_k-\gamma\|^2_{L^2(m_D)}\le4^{-k}\log p$ (Lemma~\ref{dc:lem:mass}(1)). By (b), $Q(\gamma_k)\to Q(\gamma)$, and $\int\gamma_k^2\,dm_D\to\int\gamma^2\,dm_D$.
\end{proof}

\begin{corollary}\label{st:cor:second}
In Lemma~\ref{st:lem:jrep}, let $j_0\in J$ and $g=\sum_jc_jX_j$ with $c\in\R^J_{\ge0}$ and $c_j=0$ whenever $\alpha(j)=\alpha(j_0)$. Then $\int X_{j_0}^2F(g)\,d\nu=v(\gamma_{j_0})\int F(g)\,d\nu$ for every bounded Borel $F:\R\to\R$.
\end{corollary}

\begin{proof}
Let $e=E_{\alpha(j_0)}$, $\sigma'=\sigma\smallsetminus\{\alpha(j_0)\}$ and $g_{\alpha'}=\sum_{j:\alpha(j)=\alpha'}c_jX_j$ ($\alpha'\in\sigma'$), so $g=\sum_{\alpha'}g_{\alpha'}$. By Lemma~\ref{st:lem:jrep}(3) and Lemma~\ref{ex:lem:digit}(1), $\mathcal P_C(g_{\alpha'})=\Gamma_{\beta_{\alpha'}}(E_{\alpha'})$ with $\beta_{\alpha'}=\sum_{\alpha(j)=\alpha'}c_j\gamma_j$, and
\[
 y=\mathcal P_C(g)=\boxplus_{\alpha'\in\sigma'}\Gamma_{\beta_{\alpha'}}(E_{\alpha'}).
\]
By Lemma~\ref{st:lem:jrep}(2) and Proposition~\ref{st:prop:second} for $(e,(E_{\alpha'})_{\alpha'\in\sigma'})$,
\[
 \int X_{j_0}^2\mathbb 1[g\ge a]\,d\nu=\lambda(y_{\ge a})\,v(\gamma_{j_0})=\nu(\{g\ge a\})\,v(\gamma_{j_0})\qquad(a\in\R),
\]
as $\lambda(y_{\ge a})=\lambda(C(\{g\ge a\}))$. The images of the finite measures $X_{j_0}^2\,d\nu$ and $v(\gamma_{j_0})\,d\nu$ under $g$ agree on the rays $[a,\infty)$ and, as $a\to-\infty$, on $\R$; so they are equal (\cite[Theorem~3.3 (3rd ed.)]{Billingsley}).
\end{proof}

\begin{proposition}[Normality of sums of digit points]\label{st:prop:e}
Let $\sigma$ be finite, $e=(e_\beta)_{\beta\in\sigma}$ jointly uniform with values in $\F_p$, $\gamma_\beta$ $(\beta\in\sigma)$ weight functions and $Y=\boxplus_{\beta\in\sigma}\Gamma_{\gamma_\beta}(e_\beta)$, the iterated sum in the order of any enumeration of $\sigma$. Then $\operatorname{law}(Y)=\mathcal N(0,v)$ with $v=\sum_\beta\int\gamma_\beta^2\,dm_D=\|Y\|^2$ ($\mathcal N(0,0)=\delta_0$); so $Y$ is normal.
\end{proposition}

\begin{proof}
Let $\mu=\operatorname{law}(Y)$ and $v_\beta=v(\gamma_\beta)$.

\emph{Step 1: replication.} Let $N\in\N$, $q=p^{2N}$, and $E'=(E'_{\beta,l})_{\beta\in\sigma,\,l<q}$ jointly uniform. Apply Proposition~\ref{dc:inp:rep} with $q_\beta=q$, $E=e$ and $E'$, and let $w=\boxplus_\beta x_{\beta,\gamma_\beta}$ in the order of $Y$. By Lemma~\ref{rp:lem:inner}(6), $\phi_*w=Y$, and by \eqref{st:eq:rc} ($\sqrt q=p^N$),
\[
 \psi_*w=\mathop{\boxplus}_\beta\, p^{-N}\cdot\mathop{\boxplus}_{l<q}\Gamma_{\gamma_\beta}(E'_{\beta,l}).
\]
$\phi_*,\psi_*$ preserve laws (Lemma~\ref{rp:lem:coupling}), so $\mu=\operatorname{law}(\psi_*w)$. Lemma~\ref{st:lem:jrep} for $E'$, $J=\sigma\times\{0,\dots,q-1\}$, $\alpha(\beta,l)=(\beta,l)$ and the weight functions $\gamma_{(\beta,l)}=\gamma_\beta$ gives $\nu$, $C$; by Lemma~\ref{st:lem:jrep}(3), $\psi_*w=\mathcal P_C(S)$ with $S=p^{-N}\sum_{j\in J}X_j$, and by Lemma~\ref{st:lem:jrep}(2), $\mu=\nu\circ S^{-1}$.

\emph{Step 2: Stein's identity.} Let $f\in C^1(\R)$ be real with $|f'|\le B$ and $|f'(s)-f'(t)|\le L|s-t|$, and $\omega(r)=\min(2B,Lr)$. For $j=(\beta,l)\in J$ put $\xi_j=p^{-N}X_j$ and $S_j=S-\xi_j$. By $f(S)-f(S_j)-\xi_jf'(S_j)=\int_0^1\xi_j\bigl(f'(S_j+t\xi_j)-f'(S_j)\bigr)dt$,
\[
 |f(S)-f(S_j)-\xi_jf'(S_j)|\le|\xi_j|\,\omega(|\xi_j|),\qquad |f'(S_j)-f'(S)|\le\omega(|\xi_j|).
\]
The point $\mathcal P_C(S_j)$ is measurable with respect to $E'_{-j}=(E'_k)_{k\ne j}$ (Lemma~\ref{st:lem:jrep}(3), Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{ex:lem:basic}(2)), and $E'_j$ is independent of $E'_{-j}$ (Lemma~\ref{ex:lem:prob}(2)); so $\int X_jS_j\,d\nu=0$ by Lemma~\ref{st:lem:pos}(2). Lemma~\ref{st:lem:first} with $g=g'=S_j$, $F(s,t)=f(s)$ (as $|f(s)|\le|f(0)|+B|s|$, $X_jf(S_j)\in L^1(\nu)$), and Corollary~\ref{st:cor:second} with $F=f'$ give
\[
 \int\xi_jf(S_j)\,d\nu=0,\qquad \int\xi_j^2f'(S_j)\,d\nu=p^{-2N}v_\beta\int f'(S_j)\,d\nu .
\]
As $\sum_{j\in J}p^{-2N}v_{\beta(j)}=qp^{-2N}\sum_\beta v_\beta=v$ and $X_{(\beta,l)}$ has law $\mu_{\gamma_\beta}$ (Lemma~\ref{st:lem:jrep}(1)),
\[
\begin{aligned}
 \Bigl|\int Sf(S)\,d\nu-v\int f'(S)\,d\nu\Bigr|&=\Bigl|\sum_{j}\int\xi_j\bigl(f(S)-f(S_j)-\xi_jf'(S_j)\bigr)d\nu\\
 &\qquad+\sum_jp^{-2N}v_{\beta(j)}\int\bigl(f'(S_j)-f'(S)\bigr)d\nu\Bigr|\\
 &\le\sum_j\int\bigl(\xi_j^2+p^{-2N}v_{\beta(j)}\bigr)\,\omega(|\xi_j|)\,d\nu\\
 &=\sum_\beta\int\bigl(u^2+v_\beta\bigr)\,\omega(p^{-N}|u|)\,d\mu_{\gamma_\beta}(u)=:\varepsilon_N .
\end{aligned}
\]
The left side equals $|\int sf(s)\,d\mu-v\int f'\,d\mu|$, which does not depend on $N$. The integrands of $\varepsilon_N$ are bounded by $2B(u^2+v_\beta)\in L^1(\mu_{\gamma_\beta})$ and tend to $0$ pointwise; by dominated convergence $\varepsilon_N\to0$, and
\begin{equation}\label{st:eq:stein}
 \int sf(s)\,d\mu(s)=v\int f'(s)\,d\mu(s).
\end{equation}

\emph{Step 3: the law.} For $t\in\R$, \eqref{st:eq:stein} for $f(s)=\cos(ts)$ and $f(s)=\sin(ts)$ ($B=|t|$, $L=t^2$) gives, for $\chi(t)=\int e^{its}\,d\mu(s)$,
\[
 \int se^{its}\,d\mu=v\int\bigl(-t\sin(ts)+it\cos(ts)\bigr)\,d\mu=ivt\,\chi(t).
\]
As $\int|s|\,d\mu<\infty$ and $|e^{i(t+\delta)s}-e^{its}|\le|\delta||s|$, dominated convergence gives
\[
 \chi'(t)=i\int se^{its}\,d\mu=-vt\,\chi(t).
\]
So $(e^{vt^2/2}\chi(t))'=0$, $\chi(0)=1$ and $\chi(t)=e^{-vt^2/2}$, the characteristic function of $\mathcal N(0,v)$; by \cite[Theorem~26.2 (3rd ed.)]{Billingsley}, $\mu=\mathcal N(0,v)$. Finally $\|Y\|^2=\int s^2\,d\mu=v$ (Lemma~\ref{rp:lem:metric}(5)).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ex:inp:dcone}]
(a) is Proposition~\ref{dc:prop:a}. (e) is Proposition~\ref{st:prop:e}, for every enumeration of $\sigma$.
\end{proof}


\subsection{Generation of weight families}\label{gn:sss:gen}
We prove Proposition~\ref{dc:inp:gen} from the interpolation formula for weight families at constant weights, Proposition~\ref{gn:inp:interp}, which is proved in \S\ref{gi:sss:interp}. We prove the superadditivity of the projective interpolation at every point of $\mathbb P^1(K)$, nodes included (Lemma~\ref{gn:lem:I3}); a joint representation of the points of a weight family at $e_0,e_1,e^*_0,e^*_1$ by a cell system (Lemma~\ref{gn:lem:rep}), which gives the calculus of sums of midpoints at two nodes (Lemma~\ref{gn:lem:two}); a generation lemma for pairs of weight functions (Lemma~\ref{gn:lem:dens}); the generation of all midpoints of a weight family from those of $X$ (Proposition~\ref{gn:prop:gen}); and the recovery of the points at $e_0$, $e^*_0$ from translated midpoints (Lemma~\ref{gn:lem:avg}, Proposition~\ref{gn:prop:FH}).

We use the line-hyperplane systems, midpoints and weight families of Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}, the identities of Lemmas~\ref{wf:lem:trans}, \ref{wf:lem:basic}, the rounded weights of Definition~\ref{sp:def:energy} and Lemma~\ref{sp:lem:round}, opposite and split points (Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}), the cells of a finite family of opposite pairs (Lemma~\ref{op:lem:family}) and the points $\mathcal P_C(u)$ of a cell system (\S\ref{gm:sss:fcalc}), the finite and saturated interpolations (Lemma~\ref{rp:lem:finint}, \S\ref{gm:sss:model}, Lemmas~\ref{gm:lem:satur}, \ref{gm:lem:satfib}), the projective interpolation at all points (Proposition~\ref{gm:prop:satproj}, Lemma~\ref{mp:lem:interp}) and the calculus of points (Lemmas~\ref{rp:lem:superadd}, \ref{rp:lem:inner}, \ref{rp:lem:linalg}).

Throughout, $G_p$-spaces are as in \S\ref{sp:ss:split}, $\lambda_p=\frac{p+1}2$, and for $l>0$ we write $l$ also for the constant weight function and put $g_l=l^++l^-$ (Definition~\ref{sp:def:energy}(3)); by Lemma~\ref{sp:lem:round}(3), $g_l=|\lambda_pl-r_l|$. For a cell system $C$ over $(Q,\Sigma,\nu)$ and $u,u'\in L^2(\nu)$, \S\ref{gm:sss:fcalc} gives
\begin{equation}\label{gn:eq:PC}
 \mathcal P_C(u)\boxplus\mathcal P_C(u')=\mathcal P_C(u+u'),\quad \vartheta\cdot\mathcal P_C(u)=\mathcal P_C(\vartheta u)\ (\vartheta\ge0),\quad \langle\mathcal P_C(u),\mathcal P_C(u')\rangle=\int uu'\,d\nu ,
\end{equation}
the last from $\|\mathcal P_C(u)\|^2=\int u^2\,d\nu$, $\operatorname{dist}(\mathcal P_C(u),\mathcal P_C(u'))^2=\int(u-u')^2\,d\nu$ and $\operatorname{dist}(x,y)^2=\|x\|^2+\|y\|^2-2\langle x,y\rangle$.

\begin{lemma}[Superadditivity at all points]\label{gn:lem:I3}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$, $u=(u_v)_{v\in N}$ points and $s\in\mathbb P^1(K)$. Then $\sum_{v\in N}\langle u_v,y\rangle\le\langle\mathcal I(N,u;s),y\rangle$ for every point $y$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, $\rho=|N|r$, $s\in\mathbb P^1(K)$, $S'\in\mathfrak L$ and $B_n(d)=B_n(\mathfrak d,d)$. We show $\Upsilon_{I^\sharp(\mathfrak d;s)}(S')\ge\sum_v\Upsilon_{z_v}(S')$. For $t\in\mathbb P^1(K)$, $d\in\Z$ and $n\ge0$ put $M_n=B_n(d)\cap S'^{(n)}$ and $e_{n,d}(t)=\lambda(\operatorname{ev}_tM_n)$.

As $\operatorname{ev}_t^{-1}(0)=l_tP_{n-1}$ (proof of Lemma~\ref{rp:lem:finint}(1)), Lemma~\ref{gm:lem:satur}(2) with $\ell=l_t$ and $l_tg\in S'^{(n)}\Leftrightarrow g\in S'^{(n-1)}$ (Lemma~\ref{rp:lem:linalg}(2), $l_t$ having a left inverse) give $M_n\cap\operatorname{ev}_t^{-1}(0)=l_tM_{n-1}$; by Lemma~\ref{rp:lem:linalg}(1),(2),
\begin{equation}
 e_{n,d}(t)=\lambda(M_n)-\lambda(M_{n-1})\qquad(M_{-1}=0),
\end{equation}
so $e_{n,d}(t)$ does not depend on $t$. For $0\le j\le2\rho$, $\pi_N\in S_{2\rho}$ gives $A_j(\mathfrak d)\subseteq B_j(j)$. As $\operatorname{ev}_t$ maps $S'^{(j)}$ into $S'$ (Lemma~\ref{rp:lem:linalg}(2)) and $\operatorname{ev}_tB_j(j)\subseteq I^\sharp(\mathfrak d;t)_{\ge\rho-j}$, for $s_0\notin N$ and $0\le j\le2\rho$
\[
 \lambda\bigl(\operatorname{ev}_{s_0}(A_j(\mathfrak d)\cap S'^{(j)})\bigr)\le e_{j,j}(s_0)=e_{j,j}(s)=\lambda\bigl(\operatorname{ev}_s(B_j(j)\cap S'^{(j)})\bigr)\le\lambda\bigl(I^\sharp(\mathfrak d;s)_{\ge\rho-j}\wedge S'\bigr);
\]
for $j>2\rho$ the outer inequality holds as $I^\sharp(\mathfrak d;s)_{\ge\rho-j}=W$ ($I^\sharp(\mathfrak d;s)$ is $\rho$-integral). Fix $s_0\in\mathbb P^1(K)\smallsetminus N$ and $n\ge2\rho$. By Lemma~\ref{rp:lem:finint}(2),(3) at $s_0$ (the proof of (3) uses only that the $l_v$, $v\in N$, are pairwise non-proportional, so it applies to $N\subseteq\mathbb P^1(K)$) and \eqref{rp:eq:Phiint} for $I^\sharp(\mathfrak d;s)$,
\[
\begin{aligned}
 (n+1-\rho)\lambda(S')+\sum_v\Upsilon_{z_v}(S')&=\sum_{j=0}^n\lambda\bigl(\operatorname{ev}_{s_0}(A_j(\mathfrak d)\cap S'^{(j)})\bigr)\le\sum_{a=\rho-n}^{\rho}\lambda\bigl(I^\sharp(\mathfrak d;s)_{\ge a}\wedge S'\bigr)\\
 &=(n+1-\rho)\lambda(S')+\Upsilon_{I^\sharp(\mathfrak d;s)}(S').
\end{aligned}
\]

\emph{Step 2.} By Lemma~\ref{gm:lem:satfib}(1), $\Upsilon_{I^\sharp(\mathfrak d;s)}(W)=\sum_v\bar z_v=\sum_v\Upsilon_{z_v}(W)$; Lemma~\ref{rp:lem:superadd}(2) and Step~1 give
\[
 \langle I^\sharp(\mathfrak d;s),y\rangle-\sum_v\langle z_v,y\rangle=\int_\R\Bigl(\Upsilon_{I^\sharp(\mathfrak d;s)}(y_{\ge a})-\sum_v\Upsilon_{z_v}(y_{\ge a})\Bigr)\,da\ge0 .
\]

\emph{Step 3.} For $D\ge0$ the points $p^D\cdot u_v^{[D]}$ are $Dp^D$-integral, and $\mathcal I(N,u;s)=\lim_DJ_D$ with $J_D=p^{-D}\cdot I^\sharp(N,(p^D\cdot u_v^{[D]})_v,Dp^D;\operatorname{Fr}^{-D}(s))$ (Proposition~\ref{gm:prop:satproj}(2)). By Step~2 and Lemma~\ref{rp:lem:inner}(1),
\[
 \langle J_D,y\rangle=p^{-D}\bigl\langle I^\sharp(\ldots),y\bigr\rangle\ge p^{-D}\sum_v\langle p^D\cdot u_v^{[D]},y\rangle=\sum_v\langle u_v^{[D]},y\rangle .
\]
As $u_v^{[D]}\to u_v$ and $\langle\cdot,y\rangle$ is continuous (proof of Proposition~\ref{rp:prop:interp}), $D\to\infty$ gives the assertion.
\end{proof}

\begin{lemma}[Joint representation]\label{gn:lem:rep}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$ and $\Gamma_0$ a finite set of weight functions. There are a Borel probability measure $\nu$ on $\R^{J}$, $J=\Gamma_0\times\{0,1\}$, and a cell system $C$ over $(\R^J,\mathcal B,\nu)$ such that, with the coordinates $a_\gamma=x_{(\gamma,0)}$, $b_\gamma=x_{(\gamma,1)}$ and $z_\gamma=\frac12(a_\gamma+b_\gamma)$, for $\gamma,\delta\in\Gamma_0$:
\begin{enumerate}
\item $X^\gamma_F(e_0)=\mathcal P_C(a_\gamma)$, $X^\gamma_H(e^*_0)=\mathcal P_C(-a_\gamma)$, $X^\gamma_H(e^*_1)=\mathcal P_C(b_\gamma)$, $X^\gamma_F(e_1)=\mathcal P_C(-b_\gamma)$;
\item $X^{\gamma\circ}(0)=\mathcal P_C(z_\gamma)$ and $X^{\gamma\circ}(\infty)=\mathcal P_C(-z_\gamma)$, where $X^{\gamma\circ}=(X^\gamma)^\circ$;
\item $\int a_\gamma a_\delta\,d\nu=\int b_\gamma b_\delta\,d\nu=\int\gamma\delta\,dm$, $\int a_\gamma b_\delta\,d\nu=0$, hence $\int z_\gamma z_\delta\,d\nu=\frac12\int\gamma\delta\,dm$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\sigma\in G_p$ exchange $e_0,e_1$ and fix $e_l$ ($l\ge2$); then $e^*_0\circ\sigma^{-1}=e^*_1$, $e^*_1\circ\sigma^{-1}=e^*_0$, and by (X1) $\sigma$ exchanges $Y_F(e_0),Y_F(e_1)$ and $Y_H(e^*_0),Y_H(e^*_1)$ for every line-hyperplane system $Y$. $\sigma$ is an automorphism preserving normalized length, so $\sigma\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$, fixing $0$ (Lemma~\ref{rp:lem:inner}(6)) and preserving opposite and split points (Lemma~\ref{gm:lem:split}(6)).

Put
\[
 \begin{gathered}
 n_{(\gamma,0)}=X^\gamma_F(e_0),\qquad n'_{(\gamma,0)}=X^\gamma_H(e^*_0),\\
 n_{(\gamma,1)}=X^\gamma_H(e^*_1),\qquad n'_{(\gamma,1)}=X^\gamma_F(e_1).
 \end{gathered}
\]
These pairs are opposite by (X3) for $X^\gamma$ and its image under $\sigma$. By (W1) (also for $\gamma'=\gamma$), the four points $n_{(\gamma,i)},n'_{(\gamma,i)}$ ($i=0,1$) are split by $(n_{(\delta,0)},n'_{(\delta,0)})$ for all $\gamma,\delta\in\Gamma_0$; $\sigma$ permutes these four points and maps $(n_{(\delta,0)},n'_{(\delta,0)})$ to $(n'_{(\delta,1)},n_{(\delta,1)})$, so they are split by $(n_{(\delta,1)},n'_{(\delta,1)})$ too.

So \eqref{op:eq:comm} holds, and Lemma~\ref{op:lem:family} with $I=S=J$ gives $\nu$ and $C$ with $C(\{x_j\ge c\})=(n_j)_{\ge c}$, $C(\{-x_j\ge c\})=(n'_j)_{\ge c}$, i.e.\ $\mathcal P_C(x_j)=n_j$, $\mathcal P_C(-x_j)=n'_j$, and $x_j\in L^2(\nu)$, as $\nu\circ x_j^{-1}=\operatorname{law}(n_j)$. This is (1).

(2) $d_0=e_0$, $\varphi_0=-e^*_1$, $d_\infty=e_1$, $\varphi_\infty=e^*_0$, and $X^\gamma_H(-e^*_1)=X^\gamma_H(e^*_1)$ by (X2). By (1) and \eqref{gn:eq:PC},
\[
 \begin{gathered}
 X^{\gamma\circ}(0)=\frac12\cdot(\mathcal P_C(a_\gamma)\boxplus\mathcal P_C(b_\gamma))=\mathcal P_C(z_\gamma),\\
 X^{\gamma\circ}(\infty)=\frac12\cdot(\mathcal P_C(-b_\gamma)\boxplus\mathcal P_C(-a_\gamma))=\mathcal P_C(-z_\gamma).
 \end{gathered}
\]

(3) By \eqref{gn:eq:PC}, (W3) and the invariance of $\langle\cdot,\cdot\rangle$ under $\sigma$ (Lemma~\ref{rp:lem:metric}(5)),
\begin{gather*}
 \int a_\gamma a_\delta\,d\nu=\langle X^\gamma_F(e_0),X^\delta_F(e_0)\rangle=\int\gamma\delta\,dm,\qquad
 \int b_\gamma b_\delta\,d\nu=\langle X^\gamma_H(e^*_0),X^\delta_H(e^*_0)\rangle=\int a_\gamma a_\delta\,d\nu,\\
 \int a_\gamma b_\delta\,d\nu=\langle X^\gamma_F(e_0),X^\delta_H(e^*_1)\rangle=\langle X^\gamma_F(e_1),X^\delta_H(e^*_0)\rangle=\int a_\delta b_\gamma\,d\nu .
\end{gather*}
These values are pairings of points, independent of the representation. For $\gamma=\delta$, (X4) for $X^\gamma$ gives $\int a_\gamma b_\gamma\,d\nu=0$. For $\gamma\ne\delta$ use the representation for $\Gamma_0\cup\{\gamma+\delta\}$: by (W1), Lemma~\ref{wf:lem:basic}(2) and \eqref{gn:eq:PC}, $\mathcal P_C(a_{\gamma+\delta})=\mathcal P_C(a_\gamma+a_\delta)$ and $\mathcal P_C(b_{\gamma+\delta})=\mathcal P_C(b_\gamma+b_\delta)$, so $a_{\gamma+\delta}=a_\gamma+a_\delta$ and $b_{\gamma+\delta}=b_\gamma+b_\delta$ $\nu$-a.e.; (X4) for $X^{\gamma+\delta}$ gives
\[
 0=\int(a_\gamma+a_\delta)(b_\gamma+b_\delta)\,d\nu=\int a_\gamma b_\delta\,d\nu+\int a_\delta b_\gamma\,d\nu=2\int a_\gamma b_\delta\,d\nu .
\]
Finally
\[
 \int z_\gamma z_\delta\,d\nu=\frac14\bigl(\int a_\gamma a_\delta+\int b_\gamma b_\delta\bigr)d\nu=\frac12\int\gamma\delta\,dm.
\]
\end{proof}

For $s\ne t$ in $\mathbb P^1(\F_p)$ and weight functions $\gamma,\gamma'$ put $P_{s,t}(\gamma,\gamma')=X^{\gamma\circ}(s)\boxplus X^{\gamma'\circ}(t)$.

\begin{lemma}[Two nodes]\label{gn:lem:two}
In the situation of Lemma~\ref{gn:lem:rep}, let $s,t,u\in\mathbb P^1(\F_p)$ be distinct, $\gamma,\gamma',\delta,\delta'$ weight functions and $c\ge0$.
\begin{enumerate}
\item $X^{\gamma\circ}(s)\boxplus X^{\gamma\circ}(t)=0$, $\langle X^{\gamma\circ}(s),X^{\delta\circ}(s)\rangle=\frac12\int\gamma\delta\,dm$ and $\langle X^{\gamma\circ}(s),X^{\delta\circ}(t)\rangle=-\frac12\int\gamma\delta\,dm$.
\item $\operatorname{dist}\bigl(P_{s,t}(\gamma,\gamma'),P_{s,t}(\delta,\delta')\bigr)^2=\frac12\int\bigl((\gamma-\gamma')-(\delta-\delta')\bigr)^2dm$.
\item $P_{s,t}(\gamma+\delta,\gamma'+\delta')=P_{s,t}(\gamma,\gamma')\boxplus P_{s,t}(\delta,\delta')$, $P_{s,t}(c\gamma,c\gamma')=c\cdot P_{s,t}(\gamma,\gamma')$, $P_{s,t}(\gamma',\gamma)=P_{t,s}(\gamma,\gamma')$, $P_{s,t}(\gamma,0)=X^{\gamma\circ}(s)$ and $X^{c\gamma\circ}(s)=c\cdot X^{\gamma\circ}(s)$.
\item $P_{s,t}(\gamma,\gamma')\boxplus P_{s,u}(\gamma,\gamma')=2\cdot X^{(\gamma-\gamma')_+\circ}(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The nodes $0,\infty$.} Let $\Gamma_0$ contain the weight functions occurring and take $\nu,C,z$ as in Lemma~\ref{gn:lem:rep}. For $w=\sum_\eta c_\eta z_\eta$, $w'=\sum_\eta c'_\eta z_\eta$ ($c,c'\in\R^{\Gamma_0}$), Lemma~\ref{gn:lem:rep}(3) gives
\begin{equation}\label{gn:eq:iso}
 \int ww'\,d\nu=\frac12\int\Bigl(\sum_\eta c_\eta\eta\Bigr)\Bigl(\sum_\eta c'_\eta\eta\Bigr)dm,\qquad \int(w-w')^2\,d\nu=\frac12\int\Bigl(\sum_\eta(c_\eta-c'_\eta)\eta\Bigr)^2dm .
\end{equation}
By Lemma~\ref{gn:lem:rep}(2) and \eqref{gn:eq:PC}, $X^{\gamma\circ}(0)\boxplus X^{\gamma\circ}(\infty)=\mathcal P_C(0)=0$, $P_{0,\infty}(\gamma,\gamma')=\mathcal P_C(z_\gamma-z_{\gamma'})$, and \eqref{gn:eq:iso} gives the pairings in (1) and (2).

In (3), the two sides of the first two identities and of the last are points $\mathcal P_C(w)$, $\mathcal P_C(w')$ of the above form with $\sum_\eta(c_\eta-c'_\eta)\eta=0$, e.g.\ $w=z_{\gamma+\delta}-z_{\gamma'+\delta'}$, $w'=z_\gamma-z_{\gamma'}+z_\delta-z_{\delta'}$; so they agree by \eqref{gn:eq:iso}.

The third identity is the commutativity of $\boxplus$, and $X^{0\circ}(t)=0$ by Lemma~\ref{wf:lem:basic}(1).

\emph{Transport.} For $s\ne t$ let $g\in G_p$ with $ge_0=d_s$, $ge_1=d_t$, $ge_l=e_l$ ($l\ge2$); $d_s,d_t$ are linearly independent. The forms $\varphi_s,\varphi_t$ vanish on $V_{\ge2}$, $\varphi_t(d_t)=\varphi_s(d_s)=0$, and $\varphi_t(d_s)\ne0\ne\varphi_s(d_t)$ (otherwise a nonzero form vanishes on $\F_pd_s+\F_pd_t+V_{\ge2}=V$).

Comparing values on $d_s,d_t,e_l$, $e^*_0\circ g^{-1}=\varphi_t(d_s)^{-1}\varphi_t$ and $e^*_1\circ g^{-1}=\varphi_s(d_t)^{-1}\varphi_s$. By (X1), (X2) and Lemma~\ref{rp:lem:inner}(6), for every line-hyperplane system $Y$ on $\mathcal M$,
\[
 g\cdot Y^\circ(0)=\tfrac12\cdot\bigl(Y_F(d_s)\boxplus Y_H(\varphi_s)\bigr)=Y^\circ(s),\qquad g\cdot Y^\circ(\infty)=\tfrac12\cdot\bigl(Y_F(d_t)\boxplus Y_H(\varphi_t)\bigr)=Y^\circ(t).
\]
So $g\cdot P_{0,\infty}(\gamma,\gamma')=P_{s,t}(\gamma,\gamma')$, and $g\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$, fixing $0$ and preserving $\langle\cdot,\cdot\rangle$; (1)--(3) follow from the case $(0,\infty)$.

(4) Let $\delta=(\gamma-\gamma')_+$, $\delta'=(\gamma'-\gamma)_+$; then $\delta-\delta'=\gamma-\gamma'$ and $\delta\delta'=0$. By (2),
\[
 P_{s,t}(\gamma,\gamma')=P_{s,t}(\delta,\delta'),\qquad P_{s,u}(\gamma,\gamma')=P_{s,u}(\delta,\delta').
\]
Put
\[
 a=X^{\delta\circ}(s),\qquad b=X^{\delta'\circ}(t),\qquad c=X^{\delta'\circ}(u).
\]
By (1), $b\boxplus c=0$ and $\langle a,b\rangle=\langle a,c\rangle=-\frac12\int\delta\delta'\,dm=0$, so $a$ is split by $(b,c)$ (Lemma~\ref{gm:lem:split}(2)), and so are $a\boxplus b$ and $2\cdot a$ (Lemma~\ref{gm:lem:split}(3)).

By Lemma~\ref{gm:lem:assoc} for the pair $(c,b)$ with $(u,P)=(a\boxplus b,a)$ and for the pair $(b,c)$ with $(u,P)=(a,a)$, Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4),
\[
 (a\boxplus b)\boxplus(a\boxplus c)=\bigl((a\boxplus b)\boxplus a\bigr)\boxplus c=\bigl((a\boxplus a)\boxplus b\bigr)\boxplus c=(2\cdot a\boxplus b)\boxplus c=2\cdot a .\qedhere
\]
\end{proof}

\begin{lemma}[Generation of pairs of weight functions]\label{gn:lem:dens}
Let $m$ be a finite Borel measure on $\R$ with $m(\R\smallsetminus[1,p))=0$ and $\mathcal R$ a relation between weight functions such that, for weight functions $\gamma,\gamma',\delta,\delta'$ and $c\ge0$:
\begin{enumerate}
\item[(R1)] if $\gamma+\delta'=\delta+\gamma'$ and $\mathcal R(\gamma,\gamma')$, then $\mathcal R(\delta,\delta')$;
\item[(R2)] $\mathcal R(\gamma,\gamma')$ and $\mathcal R(\delta,\delta')$ imply $\mathcal R(\gamma+\delta,\gamma'+\delta')$, $\mathcal R(c\gamma,c\gamma')$, $\mathcal R(\gamma',\gamma)$ and $\mathcal R((\gamma-\gamma')_+,0)$;
\item[(R3)] if for every $\varepsilon>0$ there are $\delta,\delta'$ with $\mathcal R(\delta,\delta')$ and $\int((\gamma-\gamma')-(\delta-\delta'))^2\,dm<\varepsilon$, then $\mathcal R(\gamma,\gamma')$;
\item[(R4)] $\mathcal R(1,0)$, and $\mathcal R(g_l,0)$ for every $l>0$.
\end{enumerate}
Then $\mathcal R(\gamma,\gamma')$ for all weight functions $\gamma,\gamma'$.
\end{lemma}

\begin{proof}
Let $\mathfrak F$ be the set of measurable $f:\R\to\R$, bounded on $[1,p)$, with $\mathcal R(f_+,f_-)$. If $\gamma-\gamma'=f$, then $\gamma+f_-=f_++\gamma'$; by (R1), $\mathcal R(\gamma,\gamma')$ if and only if $f\in\mathfrak F$.

\emph{(a) Lattice and closure.} By (R2) and (R1), $\mathfrak F$ is closed under $+$, multiplication by real numbers and $f\mapsto f_+$ (as $\mathcal R((f_+-f_-)_+,0)=\mathcal R(f_+,0)$); hence under $\max(f,f')=f+(f'-f)_+$ and $\min(f,f')=-\max(-f,-f')$.

By (R3), if $f$ is measurable and bounded on $[1,p)$ and $\int(f-f_n)^2\,dm\to0$ for some $f_n\in\mathfrak F$, then $f\in\mathfrak F$; in particular $\mathfrak F$ is closed under change on $m$-null sets. By (R4), $1,g_l\in\mathfrak F$.

\emph{(b) Level sets.} For $f\in\mathfrak F$ and $c\in\R$, $h_n=\min(n(f-c\cdot1)_+,1)\in\mathfrak F$, $0\le h_n\le1$ and $h_n\to\mathbb 1_{\{f>c\}}$ pointwise; as $m$ is finite, dominated convergence and (a) give $\mathbb 1_{\{f>c\}}\in\mathfrak F$.

\emph{(c) A $\sigma$-algebra.} Let $\mathcal A$ be the set of Borel $A\subseteq\R$ with $\mathbb 1_A\in\mathfrak F$. By (a), $\R\in\mathcal A$, and $\mathcal A$ is closed under complements ($1-\mathbb 1_A$) and finite intersections ($\min$); for $A_n\uparrow A$ with $A_n\in\mathcal A$, $\int(\mathbb 1_A-\mathbb 1_{A_n})^2\,dm=m(A\smallsetminus A_n)\to0$, so $A\in\mathcal A$. So $\mathcal A$ is a $\sigma$-algebra, and $A\in\mathcal A$ if and only if $A\cap[1,p)\in\mathcal A$.

\emph{(d) Intervals.} Let $\mu\in[1,p)$. By Lemma~\ref{sp:lem:round}(1) with $t=l\in[1,p)$: $r_l(\mu)=\mu$ if $\mu\ge l$ and $r_l(\mu)=p\mu$ if $\mu<l$; so $g_1(\mu)=|\lambda_p-\mu|$. Let $l\in(\lambda_p,p)$; then $\lambda_pl>\lambda_p^2\ge p$. Put $w=g_l+g_1-\lambda_p(l-1)\cdot1\in\mathfrak F$. On $[1,p)$:
\[
 w(\mu)=\begin{cases}(\lambda_pl-\mu)+(\mu-\lambda_p)-\lambda_p(l-1)=0,&l\le\mu<p,\\ (p\mu-\lambda_pl)+(\mu-\lambda_p)-\lambda_p(l-1)=(p+1)(\mu-l)<0,&\lambda_p\le\mu<l,\\ (p-1)\mu-2\lambda_pl+2\lambda_p<2\lambda_p(\lambda_p-l)<0,&\mu<\lambda_p,\ p\mu\ge\lambda_pl,\\ 2\lambda_p-(p+1)\mu=(p+1)(1-\mu),&\mu<\lambda_p,\ p\mu<\lambda_pl,\end{cases}
\]
using $p\mu\ge p\lambda_p>\lambda_pl$ in the second case; and $\mu=1$ falls in the last case. So $\{-w>0\}\cap[1,p)=(1,l)$, and $(1,l)\in\mathcal A$ by (b), (c). Also $\{g_1>\frac{p-1}2-\frac1n\}\cap[1,p)\downarrow\{1\}$, so $\{1\}\in\mathcal A$ and $[1,l)\in\mathcal A$; then $\{l\}=\bigcap_n[1,l+\frac1n)\smallsetminus[1,l)\in\mathcal A$ and $(l,p)\in\mathcal A$.

With $c=l-\lambda_p$,
\[
 \{g_1>c\}\cap[1,p)=[1,p+1-l)\cup(l,p),
\]
so $[1,p+1-l)\in\mathcal A$. Hence $[1,x)\in\mathcal A$ for $x\in(1,\lambda_p)\cup(\lambda_p,p)$, and by increasing unions for $x=\lambda_p,p$. These sets generate the Borel sets of $[1,p)$, so every Borel set lies in $\mathcal A$ by (c).

\emph{(e) Conclusion.} Let $f$ be measurable with $|f|\le M$ on $[1,p)$. For $n\ge1$,
\[
 f_n=\sum_{|k|\le nM+1}\frac kn\,\mathbb 1_{\{k/n\le f<(k+1)/n\}}\in\mathfrak F
\]
by (a), (d), and $|f-f_n|\le\frac1n$ on $[1,p)$; so $f\in\mathfrak F$ by (a). For weight functions $\gamma,\gamma'$, $f=\gamma-\gamma'\in\mathfrak F$, i.e.\ $\mathcal R(\gamma,\gamma')$.
\end{proof}

\begin{proposition}[Interpolation formula at constant weights]\label{gn:inp:interp}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$ and $l>0$. Then for every $s\in\mathbb P^1(\F_p)$
\[
 \mathcal I\bigl(\mathbb P^1(\F_p),X^{l\circ};s\bigr)=X^{2g_l\circ}(s),\qquad g_l=l^++l^- .
\]
\end{proposition}

The interpolation exists by Proposition~\ref{gm:prop:satproj}(2). Proposition~\ref{gn:inp:interp} is proved in \S\ref{gi:sss:interp}: with $(p+1)l+2l^+=2r_l+2l^-$ (Lemma~\ref{sp:lem:round}(3)), the system $X^{r_l}$ is extremal (Lemma~\ref{gi:lem:round}), and the interpolating element of the midpoints of $X^l$ in the jet structure of Theorem~\ref{jt:thm:jet} is the sum of two jets of $X^{2l^-}$ and $X^{2l^+}$ relative to the extremal systems $X^{r_l}$ and $X^{r_l/p}$ (Proposition~\ref{gi:inp:jet}).

By Lemma~\ref{gn:lem:two}(3) and Lemma~\ref{wf:lem:basic}(1), $X^{l\circ}(v)=l\cdot X^{1\circ}(v)=l\cdot X^\circ(v)$ and $X^{2g_l\circ}(s)=2\cdot X^{g_l\circ}(s)$, so Proposition~\ref{gn:inp:interp} reads
\begin{equation}\label{gn:eq:star}
 \mathcal I\bigl(\mathbb P^1(\F_p),l\cdot X^\circ;s\bigr)=2\cdot X^{g_l\circ}(s)\qquad(l>0,\ s\in\mathbb P^1(\F_p)).
\end{equation}

A set $\mathcal K$ of points of $\mathcal M$ is \emph{interpolation closed} if it is closed, closed under $t\cdot$ ($t\ge0$) and $\boxplus$, and $\mathcal I(\mathbb P^1(\F_p),u;s)\in\mathcal K$ whenever $u_v\in\mathcal K$ for all $v\in\mathbb P^1(\F_p)$ and $s\in\mathbb P^1(\F_p)$.

\begin{proposition}[Generation of midpoints]\label{gn:prop:gen}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$ and $\mathcal K$ an interpolation closed set of points with $X^\circ(s)\in\mathcal K$ for all $s\in\mathbb P^1(\F_p)$. Then $X^{\gamma\circ}(s)\in\mathcal K$ for every weight function $\gamma$ and $s\in\mathbb P^1(\F_p)$.
\end{proposition}

\begin{proof}
Let $\mathcal R(\gamma,\gamma')$ mean $P_{s,t}(\gamma,\gamma')\in\mathcal K$ for all $s\ne t$. We check (R1)--(R4) of Lemma~\ref{gn:lem:dens}, with the measure $m$ of the family. (R1): by Lemma~\ref{gn:lem:two}(2), $P_{s,t}(\gamma,\gamma')=P_{s,t}(\delta,\delta')$. (R2): the first three by Lemma~\ref{gn:lem:two}(3) and the closure of $\mathcal K$; for the fourth let $\delta=(\gamma-\gamma')_+$, $s\ne t$, and $u\notin\{s,t\}$ ($|\mathbb P^1(\F_p)|=p+1\ge3$); by Lemma~\ref{gn:lem:two}(3),(4),
\[
 P_{s,t}(\delta,0)=X^{\delta\circ}(s)=\frac12\cdot\bigl(P_{s,t}(\gamma,\gamma')\boxplus P_{s,u}(\gamma,\gamma')\bigr)\in\mathcal K.
\]
 (R3): by Lemma~\ref{gn:lem:two}(2), $\operatorname{dist}(P_{s,t}(\gamma,\gamma'),P_{s,t}(\delta,\delta'))^2<\varepsilon/2$, and $\mathcal K$ is closed. (R4): $P_{s,t}(1,0)=X^{1\circ}(s)=X^\circ(s)\in\mathcal K$ by Lemma~\ref{gn:lem:two}(3) and Lemma~\ref{wf:lem:basic}(1); and $l\cdot X^\circ(v)\in\mathcal K$ for all $v$, so by \eqref{gn:eq:star} (Proposition~\ref{gn:inp:interp}) $P_{s,t}(g_l,0)=X^{g_l\circ}(s)=\frac12\cdot\mathcal I(\mathbb P^1(\F_p),l\cdot X^\circ;s)\in\mathcal K$.

Lemma~\ref{gn:lem:dens} gives $\mathcal R(\gamma,0)$, so $X^{\gamma\circ}(s)=P_{s,t}(\gamma,0)\in\mathcal K$.
\end{proof}

\begin{lemma}[Translated midpoints]\label{gn:lem:avg}
Let $Y=X^\gamma$ be a system of a weight family as above, $v=\|Y_F(e_0)\|^2$, and for $m\ge2$ let $\tau_m\in G_p$ exchange $e_1,e_m$ and fix the other $e_l$. For $k\ge1$ and distinct $m_1,\dots,m_k\ge2$, the iterated sums $y_k=\boxplus_{i\le k}\frac1k\cdot(\tau_{m_i}\cdot Y^\circ(0))$ and $y'_k=\boxplus_{i\le k}\frac1k\cdot(\tau_{m_i}\cdot Y^\circ(\infty))$ satisfy
\[
 \operatorname{dist}\bigl(y_k,\tfrac12\cdot Y_F(e_0)\bigr)^2=\operatorname{dist}\bigl(y'_k,\tfrac12\cdot Y_H(e^*_0)\bigr)^2=\frac v{4k}.
\]
\end{lemma}

\begin{proof}
By (X1), (X2),
\[
 \begin{gathered}
 \tau_m\cdot Y^\circ(0)=\frac12\cdot(Y_F(e_0)\boxplus Y_H(e^*_m)),\\
 \tau_m\cdot Y^\circ(\infty)=\frac12\cdot(Y_F(e_m)\boxplus Y_H(e^*_0)).
 \end{gathered}
\]
Let $J=\{0,m_1,\dots,m_k\}$. For $a\ne b$ in $J$ let $\pi\in G_p$ permute the basis with $\pi e_0=e_a$, $\pi e_1=e_b$; then $e^*_0\circ\pi^{-1}=e^*_a$, $e^*_1\circ\pi^{-1}=e^*_b$.

Applying $\pi$ to (X3), (X4) and to (W1) for $\gamma'=\gamma$ (Lemma~\ref{gm:lem:split}(6), Lemma~\ref{rp:lem:metric}(5)): $(Y_F(e_a),Y_H(e^*_a))$ are opposite, $Y_F(e_b),Y_H(e^*_b)$ are split by them, and $\langle Y_F(e_a),Y_F(e_b)\rangle=0$, $\|Y_F(e_a)\|^2=v$. Lemma~\ref{op:lem:family} gives a cell system $C$ over $(\R^J,\mathcal B,\nu)$ with $\mathcal P_C(x_a)=Y_F(e_a)$, $\mathcal P_C(-x_a)=Y_H(e^*_a)$, and by \eqref{gn:eq:PC} $\int x_ax_b\,d\nu=v[a=b]$.

So $\tau_{m}\cdot Y^\circ(0)=\mathcal P_C(\frac12(x_0-x_m))$, $\tau_m\cdot Y^\circ(\infty)=\mathcal P_C(\frac12(x_m-x_0))$, and by \eqref{gn:eq:PC}
\[
 \operatorname{dist}\bigl(y_k,\tfrac12\cdot Y_F(e_0)\bigr)^2=\int\Bigl(\frac1{2k}\sum_{i\le k}x_{m_i}\Bigr)^2d\nu=\frac v{4k};
\]
likewise for $y'_k$ and $\frac12\cdot Y_H(e^*_0)=\mathcal P_C(-\frac12x_0)$.
\end{proof}

\begin{proposition}[Generation of weight families]\label{gn:prop:FH}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$ and $\mathcal K$ an interpolation closed set of points with $X_F(d)\in\mathcal K$ and $X_H(\varphi)\in\mathcal K$ for all $0\ne d\in V$ and finite $\varphi$. Then $X^\gamma_F(d),X^\gamma_H(\varphi)\in\mathcal K$ for every weight function $\gamma$, $0\ne d\in V$ and finite $\varphi$.
\end{proposition}

\begin{proof}
For $h\in G_p$ let $\mathcal K_h=\{x:\ h\cdot x\in\mathcal K\}$. As $h\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)) and with $\mathcal I(\mathbb P^1(\F_p),\cdot\,;s)$ (Lemma~\ref{mp:lem:interp}(3) for $h$), $\mathcal K_h$ is interpolation closed.

By (X1), $h\cdot X_F(d)=X_F(hd)\in\mathcal K$ and $h\cdot X_H(\varphi)=X_H(\varphi\circ h^{-1})\in\mathcal K$, so $X^\circ(v)=\frac12\cdot(X_F(d_v)\boxplus X_H(\varphi_v))\in\mathcal K_h$ for all $v$; by Proposition~\ref{gn:prop:gen}, $X^{\gamma\circ}(v)\in\mathcal K_h$ for all $h,\gamma,v$.

Let $0\ne d\in V$ and $h\in G_p$ with $he_0=d$ (Lemma~\ref{wf:lem:trans}(1)). For $m\ge2$, $h\cdot(\tau_m\cdot X^{\gamma\circ}(0))=(h\tau_m)\cdot X^{\gamma\circ}(0)\in\mathcal K$; so the points $y_k$ of Lemma~\ref{gn:lem:avg} for $Y=X^\gamma$ and $m_i=i+1$ lie in $\mathcal K_h$, and $y_k\to\frac12\cdot X^\gamma_F(e_0)$.

Hence $X^\gamma_F(e_0)=2\cdot(\frac12\cdot X^\gamma_F(e_0))\in\mathcal K_h$, i.e.\ $X^\gamma_F(d)=h\cdot X^\gamma_F(e_0)\in\mathcal K$. For finite $\varphi$ take $h$ with $e^*_0\circ h^{-1}=\varphi$ (Lemma~\ref{wf:lem:trans}(1)) and the points $y'_k$: $X^\gamma_H(\varphi)=h\cdot X^\gamma_H(e^*_0)\in\mathcal K$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dc:inp:gen}]
Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ and $\mathcal K=\{x\in\mathcal P(\mathcal M_0):\ \langle y,\phi_*x\rangle\ge0\}$. By Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{rp:lem:inner}(1),(3) and the continuity of $\langle y,\cdot\rangle$, $\mathcal K$ is closed and closed under $t\cdot$ and $\boxplus$. For $u_v\in\mathcal K$ ($v\in\mathbb P^1(\F_p)$) and $s\in\mathbb P^1(\F_p)$, Lemma~\ref{mp:lem:interp}(3) and Lemma~\ref{gn:lem:I3} in $\mathfrak W$ give
\[
 \bigl\langle y,\phi_*\mathcal I(\mathbb P^1(\F_p),u;s)\bigr\rangle=\bigl\langle\mathcal I(\mathbb P^1(\F_p),\phi_*u;s),y\bigr\rangle\ge\sum_v\langle\phi_*u_v,y\rangle\ge0 .
\]
So $\mathcal K$ is interpolation closed. By Lemma~\ref{wf:lem:basic}(1), $\phi_*X_F(d)=B^1_F(d)$ and $\phi_*X_H(\varphi)=B^1_H(\varphi)$, so the hypothesis says $X_F(d),X_H(\varphi)\in\mathcal K$. Proposition~\ref{gn:prop:FH} gives $X^\gamma_F(d),X^\gamma_H(\varphi)\in\mathcal K$, i.e.\ $\langle y,B^\gamma_F(d)\rangle\ge0$ and $\langle y,B^\gamma_H(\varphi)\rangle\ge0$.
\end{proof}


\subsection{The interpolation formula at constant weights}\label{gi:sss:interp}
We prove Proposition~\ref{gn:inp:interp} of \S\ref{gn:sss:gen} from the jet structures of Theorem~\ref{jt:thm:jet} (Proposition~\ref{jt:inp:jet}). We prove an inequality for jet functionals at two nodes (Lemma~\ref{gi:lem:two}); the norm bound and the jets of families of pairwise opposite points of equal norm (Lemma~\ref{gi:lem:star}); the invariance of extremality under multiplication of the weight by powers of $p$ (Lemma~\ref{gi:lem:scale}) and under orthogonal sums of balanced families of points and of weights (Lemmas~\ref{gr:lem:osum}, \ref{gi:lem:sum}); the extremality of $X^{r_l}$ for constant $l>0$ (Lemma~\ref{gi:lem:round}); the vanishing of the energy of $\frac2{p+1}\cdot L$ for extremal $L$ (Lemma~\ref{gi:lem:energy}); the interpolating element of three nodes carrying an opposite pair and a point split by it (Lemma~\ref{gj:lem:const}); the calculus of comparison points, elements of $\mathfrak B$ whose jet functionals at three nodes are extremal (Definition~\ref{gj:def:frame}, Lemma~\ref{gj:lem:frame}); splitting and three-midpoint identities in a weight family (Lemma~\ref{gj:lem:mid}); the existence of jets of systems dominated by an extremal system (Proposition~\ref{gi:inp:jet}); and then Proposition~\ref{gn:inp:interp}, by comparing the interpolating element of the midpoints of $X^l$ with the sum of two jets.

We use Definition~\ref{cv:def:jet}, Theorem~\ref{jt:thm:jet} and \eqref{jt:eq:JS7}, Proposition~\ref{jt:prop:metric}, Lemmas~\ref{jt:lem:transfer} and~\ref{jt:lem:deficit}, the projective interpolation (Propositions~\ref{rp:prop:interp}, \ref{gm:prop:satproj}, Lemmas~\ref{gm:lem:satcalc}, \ref{pl:lem:offnode}, \ref{pl:lem:normconst}, \ref{pl:lem:transl}), opposite and split points (Lemma~\ref{gm:lem:split}), the calculus of points (Lemmas~\ref{rp:lem:metric}, \ref{rp:lem:inner}), extremality and weight families (Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}), the rounded weights (Definition~\ref{sp:def:energy}(3), Lemma~\ref{sp:lem:round}) and the two-node calculus of Lemma~\ref{gn:lem:two}.

Throughout, $K=\overline\F_p$ with $p$ odd, $\mathsf P=\mathbb P^1(\F_p)\subseteq\mathbb P^1(K)$, so $|\mathsf P|=p+1\ge4$, and for a filtered space $\mathcal M$ over $K$ we use the jet structure $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ of Theorem~\ref{jt:thm:jet}, with $J_s$, $H$, $E_N$ and the elements $\mathfrak J(N,u)$ of (JT4) of Proposition~\ref{jt:inp:jet}.

By Lemma~\ref{jt:lem:transfer}, Lemma~\ref{rp:lem:inner}(1)--(3) holds in $\mathfrak B$, and $\vartheta\cdot(\vartheta'\cdot\xi)=(\vartheta\vartheta')\cdot\xi$ in $\mathfrak B$ and in $\mathcal P(\mathcal M)$ (Definition~\ref{rp:def:points}(3)). For $x,y$ both in $\mathfrak B$ or both in $\mathcal P(\mathcal M)$,
\begin{equation}\label{gi:eq:CS}
 \langle x,y\rangle\le\|x\|\,\|y\| :
\end{equation}
for $t>0$, $0\le\operatorname{dist}(x,t\cdot y)^2=\|x\|^2-2t\langle x,y\rangle+t^2\|y\|^2$ by Lemma~\ref{rp:lem:inner}(1); take $t=\|x\|/\|y\|$ if $\|x\|\|y\|>0$, let $t\to\infty$ if $\|x\|=0<\|y\|$, and use $y=0$, $\langle x,0\rangle=0$ if $\|y\|=0$. For $N\subseteq\mathsf P$, points $u=(u_v)_{v\in N}$ and $t\in\mathbb P^1(K)$, (JT4) and (JS1) give
\begin{equation}\label{gi:eq:Jnorm}
 \mathfrak J(N,u)(t)=\mathcal I(N,u;t),\qquad \|\mathfrak J(N,u)\|=\|\mathcal I(N,u;t)\|,\qquad \|\mathfrak J(N,u)\|^2=E_N(u;\mathfrak J(N,u)) .
\end{equation}

\begin{lemma}[Two nodes]\label{gi:lem:two}
Let $\mathcal M$ be a filtered space over $K$, $a\ne b$ in $\mathsf P$, $x,y$ opposite points and $\xi\in\mathfrak B$ with $H(\xi)<\infty$. Then $J_a(x,\xi)+J_b(y,\xi)\le H(\xi)$.
\end{lemma}

\begin{proof}
Let
\[
 N=\{a,b\},\qquad u_a=x,\qquad u_b=y,\qquad t\in\mathbb P^1(K)\smallsetminus N.
\]
By Lemma~\ref{pl:lem:offnode}, (I1) holds for $\mathcal I(N,u;t)$, so $\mathcal I(N,u;t)=x\boxplus y=0$. By \eqref{jt:eq:JS7} and Lemma~\ref{rp:lem:inner}(1) ($\langle z,0\cdot z\rangle=0$),
\[
 J_a(x,\xi)+J_b(y,\xi)-H(\xi)=E_N(u;\xi)\le\langle0,\xi(t)\rangle=0 .\qedhere
\]
\end{proof}

\begin{lemma}[Families of opposite points]\label{gi:lem:star}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathsf P$ with $k=|N|\ge3$, $n\ge0$ and $z=(z_v)_{v\in N}$ points with $\|z_v\|=n$ and $z_a,z_b$ opposite for $a\ne b$.
\begin{enumerate}
\item $\|\mathcal I(N,z;t)\|\le(k-2)\,n$ for every $t\in\mathbb P^1(K)$.
\item If $\|\mathcal I(N,z;t)\|=(k-2)n$ for some $t$, then $w=(k-2)^{-1}\cdot\mathfrak J(N,z)$ satisfies
\[
 \mathfrak J(N,z)=(k-2)\cdot w,\quad H(w)=2n^2,\quad\|w\|=n,\quad J_v(z_v,w)=n^2\ \text{and}\ w(v)=z_v\quad(v\in N).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $a\ne b$ in $N$, $u_a=z_a$, $u_b=z_b$, $u_v=0$ for $v\in N\smallsetminus\{a,b\}$, and $t'\in\mathbb P^1(K)\smallsetminus N$. By Lemma~\ref{pl:lem:offnode}, (I1) and (I2) hold at $t'$: $\mathcal I(N,u;t')=z_a\boxplus z_b=0$ and
\[
 \|\mathcal I(N,z;t')\|=\operatorname{dist}\bigl(\mathcal I(N,z;t'),\mathcal I(N,u;t')\bigr)\le\sum_{v\ne a,b}\operatorname{dist}(z_v,0)=(k-2)n .
\]
By Lemma~\ref{pl:lem:normconst}, $\|\mathcal I(N,z;t)\|=\|\mathcal I(N,z;t')\|$.

(2) Put
\[
 \mathfrak J=\mathfrak J(N,z),\qquad \rho=(k-2)n,\qquad h=H(\mathfrak J)<\infty,\qquad x_v=J_v(z_v,\mathfrak J).
\]
By \eqref{gi:eq:Jnorm}, $\|\mathfrak J\|=\rho$ and $\sum_vx_v-h=\rho^2$. By (JT1), \eqref{gi:eq:CS} and (JS1), $x_v\le\langle z_v,\mathfrak J(v)\rangle\le n\rho$; by Lemma~\ref{gi:lem:two}, $x_a+x_b\le h$ for $a\ne b$. Summing the last inequality over the $\binom k2$ pairs, $(k-1)\sum_vx_v\le\binom k2h$, i.e.\ $\sum_vx_v\le\frac k2h$. Hence
\[
 \rho^2=\sum_vx_v-h\le\frac{k-2}2\,h,\qquad h=\sum_vx_v-\rho^2\le kn\rho-\rho^2=2(k-2)n^2 ,
\]
and the first inequality gives $h\ge\frac{2\rho^2}{k-2}=2(k-2)n^2$. So $h=2(k-2)n^2$, $\sum_vx_v=\rho^2+h=kn\rho$, and with $x_v\le n\rho$ we get $x_v=n\rho=(k-2)n^2$ for all $v$. By (JS4) and Lemma~\ref{rp:lem:inner}(1) for $\theta=(k-2)^{-1}$: $H(w)=\theta h=2n^2$, $J_v(z_v,w)=\theta x_v=n^2$, $\|w\|=\theta\rho=n$; and $(k-2)\cdot w=\mathfrak J$.

By (JT1) and (JS1), $\langle z_v,w(v)\rangle\ge J_v(z_v,w)=n^2$ and $\|w(v)\|=n$, so $\operatorname{dist}(z_v,w(v))^2=n^2+n^2-2\langle z_v,w(v)\rangle\le0$.
\end{proof}

For the rest of this subsection, $(X^\gamma,m)$ is a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$. For weight functions $\gamma,\delta$ put
\[
 x_\gamma(s)=X^{\gamma\circ}(s)\quad(s\in\mathsf P),\qquad \langle\gamma,\delta\rangle_m=\int\gamma\delta\,dm .
\]
By Lemma~\ref{gn:lem:two}(1)--(3) (with $\gamma'=\delta'=0$ in (2) and (3), $P_{s,t}(\gamma,0)=x_\gamma(s)$), for $s\ne t$ in $\mathsf P$, weight functions $\gamma,\delta$ and $c\ge0$:
\begin{gather}
 x_\gamma(s)\boxplus x_\gamma(t)=0,\qquad \langle x_\gamma(s),x_\delta(s)\rangle=\tfrac12\langle\gamma,\delta\rangle_m,\qquad \langle x_\gamma(s),x_\delta(t)\rangle=-\tfrac12\langle\gamma,\delta\rangle_m,\label{gi:eq:F1}\\
 \operatorname{dist}\bigl(x_\gamma(s),x_\delta(s)\bigr)^2=\tfrac12\int(\gamma-\delta)^2\,dm,\qquad x_\gamma(s)\boxplus x_\delta(s)=x_{\gamma+\delta}(s),\qquad x_{c\gamma}(s)=c\cdot x_\gamma(s).\label{gi:eq:F2}
\end{gather}
In particular $\|x_\gamma(s)\|^2=\frac12\langle\gamma,\gamma\rangle_m$, the family $(x_\gamma(v))_{v\in\mathsf P}$ satisfies the hypotheses of Lemma~\ref{gi:lem:star} with $n=\|x_\gamma(\infty)\|$, and $x_\gamma=x_\delta$ if $\gamma=\delta$ on $[1,p)$ (as $m(\R\smallsetminus[1,p))=0$). By Definition~\ref{mp:def:lh}, $X^\gamma$ is extremal if and only if
\begin{equation}\label{gi:eq:ext}
 \bigl\|\mathcal I(\mathsf P,x_\gamma;\infty)\bigr\|=(p-1)\,\|x_\gamma(\infty)\| ;
\end{equation}
so extremality of $X^\gamma$ depends only on $\gamma|_{[1,p)}$, and by Lemma~\ref{gi:lem:star}(1) the left side of \eqref{gi:eq:ext} is always $\le$ the right side. For $\xi\in\mathfrak B$ with $H(\xi)<\infty$ we write $E(x_\gamma;\xi)=E_{\mathsf P}((x_\gamma(v))_{v\in\mathsf P};\xi)$.

\begin{lemma}[Scaling]\label{gi:lem:scale}
Let $\gamma$ be a weight function and $k\in\Z$. Then $X^{p^k\gamma}$ is extremal if and only if $X^\gamma$ is.
\end{lemma}

\begin{proof}
For $i\in\Z$, $p^i\gamma$ is a weight function. If the case $k=1$ holds for all weight functions, then, applied to $p^i\gamma$,
\[
 X^{p^{i+1}\gamma}\text{ extremal}\iff X^{p^i\gamma}\text{ extremal}\qquad(i\in\Z),
\]
and chaining these equivalences for $i=0,\dots,k-1$ $(k\ge1)$, resp.\ $i=k,\dots,-1$ $(k<0)$, gives the assertion; the case $k=0$ is trivial. So it suffices to take $k=1$. First let $N\subseteq\mathsf P$ and $u=(u_v)_{v\in N}$ be points of a filtered space over $K$; we show $\mathcal I(N,p\cdot u;\infty)=p\cdot\mathcal I(N,u;\infty)$.

In the notation of the proof of Proposition~\ref{gm:prop:satproj}, $u^{[D]}$ is admissible at $(D,Dp^D)$, and by that proof also at $(D+1,pDp^D)$, i.e.\ $p^D\cdot(p\cdot u^{[D]})=p^{D+1}\cdot u^{[D]}$ is $pDp^D$-integral; so $p\cdot u^{[D]}$ is admissible at $(D,pDp^D)$. As $\operatorname{Fr}(\infty)=\infty$, Lemma~\ref{gm:lem:satcalc}(5) with $\mathfrak q=p$ gives
\[
 \begin{aligned}
 \mathcal J^\infty(p\cdot u^{[D]})&=p^{-D}\cdot I^\sharp\bigl(N,p\cdot(p^D\cdot u^{[D]}),p\,Dp^D;\infty\bigr)\\
 &=p^{-D}\cdot\bigl(p\cdot I^\sharp(N,p^D\cdot u^{[D]},Dp^D;\infty)\bigr)=p\cdot\mathcal J^\infty(u^{[D]}).
 \end{aligned}
\]
As $D\to\infty$, $p\cdot u^{[D]}_v\to p\cdot u_v$ (Lemma~\ref{rp:lem:inner}(5)), so the left side tends to $\mathcal I(N,p\cdot u;\infty)$ by Proposition~\ref{gm:prop:satproj}(2), and the right side tends to $p\cdot\mathcal I(N,u;\infty)$.

By \eqref{gi:eq:F2}, $x_{p\gamma}(v)=p\cdot x_\gamma(v)$, so $\|\mathcal I(\mathsf P,x_{p\gamma};\infty)\|=p\,\|\mathcal I(\mathsf P,x_\gamma;\infty)\|$ and $\|x_{p\gamma}(\infty)\|=p\,\|x_\gamma(\infty)\|$ (Lemma~\ref{rp:lem:inner}(1)). Both sides of \eqref{gi:eq:ext} are multiplied by $p$.
\end{proof}

For a filtered space $\mathcal M$ over $K$, a family $x=(x(v))_{v\in\mathsf P}$ of points and $\xi\in\mathfrak B$ with $H(\xi)<\infty$ we write $E(x;\xi)=E_{\mathsf P}(x;\xi)$, and we call $x$ \emph{balanced} if $x(s),x(t)$ are opposite for $s\ne t$ and $\|x(v)\|=n_x$ does not depend on $v$, and \emph{extremal} if moreover $\|\mathcal I(\mathsf P,x;\infty)\|=(p-1)\,n_x$. By \eqref{gi:eq:F1} and \eqref{gi:eq:ext}, $x_\gamma$ is balanced, and it is extremal if and only if $X^\gamma$ is.

\begin{lemma}[Orthogonal sums of families]\label{gr:lem:osum}
Let $\mathcal M$ be a filtered space over $K$ and $x,y,z$ balanced families of points of $\mathcal M$ with
\[
 z(v)=x(v)\boxplus y(v),\qquad \langle x(u),y(v)\rangle=0,\qquad n_z^2=n_x^2+n_y^2\qquad(u,v\in\mathsf P).
\]
If $x$ and $y$ are extremal, then $z$ is extremal.
\end{lemma}

\begin{proof}
By Lemma~\ref{gi:lem:star}(2) for $N=\mathsf P$ ($k=p+1$) there are $w,w'\in\mathfrak B$ with $\mathfrak J(\mathsf P,x)=(p-1)\cdot w$, $\|w\|=n_x$, $J_v(x(v),w)=n_x^2$, $H(w)=2n_x^2$, $w(v)=x(v)$, and likewise $w'$ for $y$. Let $\zeta=w\boxplus w'$.

\emph{Norm of $\zeta$.} By Proposition~\ref{jt:prop:metric}(2) and Lemma~\ref{rp:lem:inner}(3),
\[
 \langle w,w'\rangle\le\langle x(\infty),y(\infty)\rangle=0,\qquad \|\zeta\|^2\le n_x^2+n_y^2=n_z^2 .
\]

\emph{Constant elements.} Let $v\in\mathsf P$ and $b=y(v)$. By (JS4), $H(b^\flat)=0$ and $E(x;b^\flat)=\sum_u\langle x(u),b\rangle=0$; by (JT4) and Lemma~\ref{rp:lem:inner}(1), $0\le\langle\mathfrak J(\mathsf P,x),b^\flat\rangle=(p-1)\langle w,b^\flat\rangle$, so $\langle y(v)^\flat,w\rangle\ge0$.

Exchanging the roles of $x,w$ and $y,w'$: for $b'=x(v)$, $H(b'^\flat)=0$, $E(y;b'^\flat)=\sum_u\langle y(u),b'\rangle=0$ and $0\le\langle\mathfrak J(\mathsf P,y),b'^\flat\rangle=(p-1)\langle w',b'^\flat\rangle$, so $\langle x(v)^\flat,w'\rangle\ge0$.

\emph{Energy of $\zeta$.} By (JS5) and the previous step,
\[
 E(z;w)=\sum_vJ_v\bigl(x(v)\boxplus y(v),w\bigr)-H(w)\ge\sum_v\bigl(n_x^2+\langle y(v)^\flat,w\rangle\bigr)-2n_x^2\ge(p-1)n_x^2 ,
\]
and, with $z(v)=y(v)\boxplus x(v)$ (Lemma~\ref{rp:lem:inner}(2)), $J_v(y(v),w')=n_y^2$ and $H(w')=2n_y^2$,
\[
 E(z;w')=\sum_vJ_v\bigl(y(v)\boxplus x(v),w'\bigr)-H(w')\ge\sum_v\bigl(n_y^2+\langle x(v)^\flat,w'\rangle\bigr)-2n_y^2\ge(p-1)n_y^2 .
\]
By (JS6), $H(\zeta)<\infty$ and $E(z;\zeta)\ge(p-1)n_z^2$.

\emph{Conclusion.} Let $\mathfrak J'=\mathfrak J(\mathsf P,z)$. By (JT4) and \eqref{gi:eq:CS}, $(p-1)n_z^2\le E(z;\zeta)\le\langle\mathfrak J',\zeta\rangle\le\|\mathfrak J'\|\,n_z$. If $n_z>0$, then $\|\mathcal I(\mathsf P,z;\infty)\|=\|\mathfrak J'\|\ge(p-1)n_z$ by \eqref{gi:eq:Jnorm}; if $n_z=0$ this is trivial. With Lemma~\ref{gi:lem:star}(1), $z$ is extremal.
\end{proof}

\begin{lemma}[Orthogonal sums]\label{gi:lem:sum}
Let $\alpha,\beta$ be weight functions with $\alpha\beta=0$ on $[1,p)$ such that $X^\alpha$ and $X^\beta$ are extremal. Then $X^{\alpha+\beta}$ is extremal.
\end{lemma}

\begin{proof}
As $\langle\alpha,\beta\rangle_m=0$, \eqref{gi:eq:F1} and \eqref{gi:eq:F2} give $x_{\alpha+\beta}(v)=x_\alpha(v)\boxplus x_\beta(v)$, $\langle x_\alpha(u),x_\beta(v)\rangle=\pm\frac12\langle\alpha,\beta\rangle_m=0$ and $n_{x_{\alpha+\beta}}^2=\frac12\langle\alpha+\beta,\alpha+\beta\rangle_m=n_{x_\alpha}^2+n_{x_\beta}^2$. Lemma~\ref{gr:lem:osum} applies.
\end{proof}

\begin{lemma}[Rounded constant weights]\label{gi:lem:round}
For every $l>0$, $X^{r_l}$ is extremal, and on $[1,p)$
\[
 l\le r_l\le pl,\qquad (p+1)l+2l^+=2r_l+2l^-,\qquad l^+l^-=0,\qquad 2l^\pm\le(p+2)\,r_l .
\]
\end{lemma}

\begin{proof}
The relations are Lemma~\ref{sp:lem:round}(2), (3) for $\gamma=l$. Let $k\in\Z$ with $l_0=p^{-k}l\in[1,p)$, and for $J\subseteq\R$ let $\gamma_J(\mu)=\max(\mu,0)\mathbb 1_J(\mu)$. Let $\mu\in[1,p)$. By Lemma~\ref{sp:lem:round}(1), $r_l(\mu)=\mu p^{n}$ with the unique $n\in\Z$ such that $l\le\mu p^n<pl$, i.e.\ $l_0\le\mu p^{n-k}<pl_0$.

If $\mu\ge l_0$, then $\mu\in[l_0,pl_0)$, so $n=k$; if $\mu<l_0$, then $p\mu\in[p,pl_0)\subseteq[l_0,pl_0)$, so $n=k+1$. With $A=[l_0,\infty)$ and $B=(-\infty,l_0)$,
\[
 r_l=p^k\bigl(\gamma_A+p\,\gamma_B\bigr)\quad\text{on }[1,p).
\]
$X^{\gamma_A}$ and $X^{\gamma_B}$ are extremal by (W5); $X^{p\gamma_B}$ by Lemma~\ref{gi:lem:scale}; $X^{\gamma_A+p\gamma_B}$ by Lemma~\ref{gi:lem:sum}, as $\gamma_A\gamma_B=0$; $X^{p^k(\gamma_A+p\gamma_B)}$ by Lemma~\ref{gi:lem:scale}; and $X^{r_l}$, as extremality depends only on the weight on $[1,p)$.
\end{proof}

\begin{lemma}[Vanishing energy]\label{gi:lem:energy}
Let $\lambda$ be a weight function with $X^\lambda$ extremal and $\theta=\frac2{p+1}$. Then $\mathcal I(\mathsf P,x_{\theta\lambda};\infty)=0$, and for every weight function $\gamma$
\[
 \bigl\|\mathcal I(\mathsf P,x_\gamma;\infty)\bigr\|^2\le\frac12\int\bigl((p+1)\gamma-2\lambda\bigr)^2\,dm .
\]
\end{lemma}

\begin{proof}
Let $n=\|x_\lambda(\infty)\|$. By \eqref{gi:eq:F2}, $\|x_{\theta\lambda}(v)\|=\theta n$ for $v\in\mathsf P$, so if $n=0$, Lemma~\ref{gi:lem:star}(1) gives the first assertion. Let $n>0$, and let $w$ be as in Lemma~\ref{gi:lem:star}(2) for $z=x_\lambda$, $N=\mathsf P$; so
\[
 \mathfrak J(\mathsf P,x_\lambda)=(p-1)\cdot w,\qquad \|w\|=n,\qquad J_v(x_\lambda(v),w)=n^2.
\]

Let $\eta\in\mathfrak B$ with $H(\eta)<\infty$ and $v\in\mathsf P$. By \eqref{gi:eq:F2}, $d=\operatorname{dist}(x_{\theta\lambda}(v),x_\lambda(v))=(1-\theta)n$ ($\theta<1$). By (JT1), \eqref{gi:eq:CS} and (JS1), $J_v(x_{\theta\lambda}(v),w)\le\theta n\cdot n$, so $D(\zeta)=J_v(x_\lambda(v),\zeta)-J_v(x_{\theta\lambda}(v),\zeta)$ satisfies $D(w)\ge(1-\theta)n^2=d\,\|w\|$.

Lemma~\ref{jt:lem:deficit}(2) gives $d\langle w,\eta\rangle\le\|w\|D(\eta)$, i.e.\ $(1-\theta)\langle w,\eta\rangle\le D(\eta)$. Summing over the $p+1$ nodes and using (JT4) for $x_\lambda$ and Lemma~\ref{rp:lem:inner}(1),
\[
 E(x_{\theta\lambda};\eta)\le E(x_\lambda;\eta)-(p+1)(1-\theta)\langle w,\eta\rangle\le(p-1)\langle w,\eta\rangle-(p-1)\langle w,\eta\rangle=0 ,
\]
as $(p+1)(1-\theta)=p-1$. For $\eta=\mathfrak J(\mathsf P,x_{\theta\lambda})$, \eqref{gi:eq:Jnorm} gives $\|\mathcal I(\mathsf P,x_{\theta\lambda};\infty)\|^2=E(x_{\theta\lambda};\eta)\le0$.

For the inequality, Proposition~\ref{gm:prop:satproj}(3) and \eqref{gi:eq:F2} give
\[
 \bigl\|\mathcal I(\mathsf P,x_\gamma;\infty)\bigr\|\le\bigl\|\mathcal I(\mathsf P,x_{\theta\lambda};\infty)\bigr\|+\sum_{v\in\mathsf P}\operatorname{dist}\bigl(x_\gamma(v),x_{\theta\lambda}(v)\bigr)=(p+1)\Bigl(\frac12\int(\gamma-\theta\lambda)^2\,dm\Bigr)^{1/2},
\]
and $(p+1)(\gamma-\theta\lambda)=(p+1)\gamma-2\lambda$.
\end{proof}

For a filtered space $\mathcal M$ over $K$, $\xi\in\mathfrak B$, $s\in\mathbb P^1(K)$ and a point $z$, (JT1), (JS1) and Lemma~\ref{rp:lem:inner}(1) give $2J_s(z,\xi)\le2\langle z,\xi(s)\rangle=\|z\|^2+\|\xi\|^2-\operatorname{dist}(z,\xi(s))^2$; and (JT2) with $z=0$ gives $J_s(0,\xi)\le J_s(0,\eta)$ for all $\xi,\eta$, so $J_s(0,\xi)=J_s(0,0^\flat)=\langle0,0\rangle=0$ by (JS4) and $0^\flat=0$ (Proposition~\ref{jt:prop:metric}(5)). Hence
\begin{gather}
 2J_s(z,\xi)\le\|z\|^2+\|\xi\|^2,\qquad J_s(0,\xi)=0,\label{gj:eq:full}\\
 \|z\|^2+\|\xi\|^2\le2J_s(z,\xi)\ \Longrightarrow\ \xi(s)=z,\quad \|\xi\|=\|z\|,\quad J_s(z,\xi)=\|z\|^2 .\notag
\end{gather}

\begin{lemma}[Constant interpolating elements]\label{gj:lem:const}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathsf P$, $u=(u_v)_{v\in N}$ points and $z$ a point with $\mathcal I(N,u;t)=z$ for all $t\in\mathbb P^1(K)\smallsetminus N$. Then $\mathfrak J(N,u)=z^\flat$, and $E_N(u;\xi)\le\langle\xi,z^\flat\rangle$ for every $\xi\in\mathfrak B$ with $H(\xi)<\infty$. This applies to:
\begin{enumerate}
\item $N=\{a,b\}$ with $a\ne b$, $u=(x,y)$ and $z=x\boxplus y$;
\item $N=\{a,b,c\}$ with $a,b,c$ distinct, $u=(n,n',z)$, where $n,n'$ are opposite and $z$ is split by $(n,n')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\mathfrak J=\mathfrak J(N,u)$. By (JT4) and (JS1), $\mathfrak J(t)=z=z^\flat(t)$ for $t\notin N$. Let $\varepsilon>0$. By Proposition~\ref{jt:prop:metric}(4) and as $\mathbb P^1(K)$ is infinite, there is $t\notin N$ with $|\langle\mathfrak J(t),z^\flat(t)\rangle-\langle\mathfrak J,z^\flat\rangle|\le\varepsilon$, i.e.\ $|\|z\|^2-\langle\mathfrak J,z^\flat\rangle|\le\varepsilon$; so $\langle\mathfrak J,z^\flat\rangle=\|z\|^2$.

By (JS1) and Proposition~\ref{jt:prop:metric}(5) (with $z'=0$, $0^\flat=0$),
\[
 \|\mathfrak J\|=\|\mathfrak J(t)\|=\|z\|=\|z^\flat\|.
\]
Hence
\[
 \operatorname{dist}(\mathfrak J,z^\flat)^2=\|z\|^2+\|z\|^2-2\|z\|^2=0.
\]
The inequality is (JT4).

(1) For $t\notin N$, (I1) (Lemma~\ref{pl:lem:offnode}, with $v_0=a$, $v_1=b$) gives $\mathcal I(N,u;t)=x\boxplus y$.

(2) By Lemma~\ref{gm:lem:split}(3), $0$, $n'$ and $z$ are split by $(n,n')$. As $0\boxplus1\cdot n=n$, $n'\boxplus0\cdot n=n'$ and $z\boxplus0\cdot n=z$ (Definition~\ref{rp:def:points}(3), Lemma~\ref{rp:lem:inner}(2)), for $t\notin N$ Lemma~\ref{pl:lem:transl} (for the tuple $(0,n',z)$ at $(a,b,c)$ and $q=(1,0,0)$) and (I1) (Lemma~\ref{pl:lem:offnode}, with $(v_0,v_1,v_2)=(b,c,a)$) give
\[
 \mathcal I(N,u;t)=\mathcal I\bigl(N,(0,n',z);t\bigr)\boxplus n=(n'\boxplus z)\boxplus n=(z\boxplus n')\boxplus n=z ,
\]
the last by Lemma~\ref{gm:lem:split}(4) for the opposite pair $(n',n)$, by which $z$ is split (the condition of Lemma~\ref{gm:lem:split}(2) is symmetric in $n,n'$).
\end{proof}

\begin{definition}\label{gj:def:frame}
Let $\mathcal M$ be a filtered space over $K$, $a,b,c\in\mathsf P$ distinct, $n,n'$ opposite points and $y$ a point. An element $\xi\in\mathfrak B$ is a \emph{comparison point} for $(a,b,c;n,n',y)$ if
\[
 H(\xi)<\infty,\qquad H(\xi)\le J_a(n,\xi)+J_b(n',\xi),\qquad \|y\|^2+\|\xi\|^2\le2J_c(y,\xi) .
\]
\end{definition}

\begin{lemma}[Comparison points]\label{gj:lem:frame}
Let $\xi$ be a comparison point for $(a,b,c;n,n',y)$ and $z$ a point split by $(n,n')$. Then:
\begin{enumerate}
\item $\xi(c)=y$, $\|\xi\|=\|y\|$ and $J_c(y,\xi)=\|y\|^2$;
\item $\langle\xi,z^\flat\rangle=\langle y,z\rangle$;
\item $J_a(z,\xi)=J_a(n,\xi)+\langle y,z\boxplus n'\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is \eqref{gj:eq:full}. Put $r=\|y\|=\|\xi\|$.

(2) By Proposition~\ref{jt:prop:metric}(2), (JS1) and (1), $\langle\xi,z^\flat\rangle\le\langle\xi(c),z^\flat(c)\rangle=\langle y,z\rangle$. Conversely let $\varepsilon>0$. The point $\varepsilon\cdot z$ is split by $(n,n')$ (Lemma~\ref{gm:lem:split}(3)); Lemma~\ref{gj:lem:const}(2), Proposition~\ref{jt:prop:metric}(5) and Lemma~\ref{rp:lem:inner}(1) in $\mathfrak B$ give
\[
 J_a(n,\xi)+J_b(n',\xi)+J_c(\varepsilon\cdot z,\xi)-H(\xi)\le\langle\xi,(\varepsilon\cdot z)^\flat\rangle=\varepsilon\langle\xi,z^\flat\rangle ,
\]
so $J_c(\varepsilon\cdot z,\xi)\le\varepsilon\langle\xi,z^\flat\rangle$ by the second condition of Definition~\ref{gj:def:frame}. By (JS5), (1), $2rd\le r^2+d^2$ and Lemma~\ref{rp:lem:inner}(1), with $d=\operatorname{dist}(y,\varepsilon\cdot z)$,
\[
 r^2=J_c(y,\xi)\le J_c(\varepsilon\cdot z,\xi)+d\,r\le\varepsilon\langle\xi,z^\flat\rangle+r^2+\tfrac12\varepsilon^2\|z\|^2-\varepsilon\langle y,z\rangle ,
\]
i.e.\ $\langle y,z\rangle\le\langle\xi,z^\flat\rangle+\frac12\varepsilon\|z\|^2$. Let $\varepsilon\to0$.

(3) Put $k=z\boxplus n'$; it is split by $(n,n')$ (Lemma~\ref{gm:lem:split}(3)), and $n\boxplus k=(z\boxplus n')\boxplus n=z$ (Lemma~\ref{rp:lem:inner}(2), Lemma~\ref{gm:lem:split}(4) for $(n',n)$). By (JS5) and (2),
\[
 J_a(z,\xi)=J_a(n\boxplus k,\xi)\ge J_a(n,\xi)+\langle k^\flat,\xi\rangle=J_a(n,\xi)+\langle y,k\rangle .
\]
By Lemma~\ref{gj:lem:const}(1) for $(z,n')$ at $(a,b)$, (2) and Definition~\ref{gj:def:frame},
\[
 J_a(z,\xi)\le\langle\xi,k^\flat\rangle+H(\xi)-J_b(n',\xi)\le\langle y,k\rangle+J_a(n,\xi) .\qedhere
\]
\end{proof}

\begin{lemma}[Midpoints]\label{gj:lem:mid}
Let $s,t,u\in\mathsf P$ be distinct and $\gamma,\delta,\lambda,\zeta,\upsilon$ weight functions.
\begin{enumerate}
\item $x_\gamma(s)$ is split by the opposite pair $(x_\delta(s),x_\delta(t))$.
\item If $\delta\le\gamma$ on $[1,p)$ and $\rho=(\gamma-\delta)\mathbb 1_{[1,p)}$, then $x_\gamma(s)\boxplus x_\delta(t)=x_\rho(s)$.
\item If $\zeta\le\lambda$ on $[1,p)$ or $\lambda\le\zeta$ on $[1,p)$, then $\langle x_\upsilon(u),x_\zeta(s)\boxplus x_\lambda(t)\rangle=-\frac12\bigl|\langle\lambda-\zeta,\upsilon\rangle_m\bigr|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{gi:eq:F1}, $x_\delta(s)\boxplus x_\delta(t)=0$ and $\langle x_\gamma(s),x_\delta(s)\rangle+\langle x_\gamma(s),x_\delta(t)\rangle=\frac12\langle\gamma,\delta\rangle_m-\frac12\langle\gamma,\delta\rangle_m=0$; apply Lemma~\ref{gm:lem:split}(2).

(2) $\rho$ is a weight function and $\delta+\rho=\gamma$ on $[1,p)$, so by \eqref{gi:eq:F2} and Lemma~\ref{rp:lem:inner}(2), $x_\gamma(s)=x_\rho(s)\boxplus x_\delta(s)$. By (1) and Lemma~\ref{gm:lem:split}(4), $(x_\rho(s)\boxplus x_\delta(s))\boxplus x_\delta(t)=x_\rho(s)$.

(3) Let $\rho=|\lambda-\zeta|\mathbb 1_{[1,p)}$. If $\lambda\le\zeta$, (2) for $(\gamma,\delta)=(\zeta,\lambda)$ gives $x_\zeta(s)\boxplus x_\lambda(t)=x_\rho(s)$; if $\zeta\le\lambda$, (2) for $(\gamma,\delta)=(\lambda,\zeta)$ at $(t,s)$ and Lemma~\ref{rp:lem:inner}(2) give $x_\zeta(s)\boxplus x_\lambda(t)=x_\rho(t)$.

In both cases \eqref{gi:eq:F1} ($u\ne s,t$) gives the value $-\frac12\langle\rho,\upsilon\rangle_m$, and $\langle\rho,\upsilon\rangle_m=|\langle\lambda-\zeta,\upsilon\rangle_m|$ as $\upsilon\ge0$, $\lambda-\zeta$ has constant sign on $[1,p)$ and $m(\R\smallsetminus[1,p))=0$.
\end{proof}

\begin{proposition}[Jets of dominated systems]\label{gi:inp:jet}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$, and let $\lambda,\upsilon,\zeta$ be weight functions and $c\ge0$ such that $X^\lambda$ is extremal, $\upsilon\le c\lambda$ on $[1,p)$, and $\zeta\le\lambda$ on $[1,p)$ or $\lambda\le\zeta$ on $[1,p)$. Then there is $\xi\in\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ with $H(\xi)<\infty$,
\[
 \|\xi\|^2=\tfrac12\langle\upsilon,\upsilon\rangle_m,\qquad \xi(s)=X^{\upsilon\circ}(s)\ (s\in\mathsf P),\qquad E(x_\zeta;\xi)=\frac{p-1}2\langle\lambda,\upsilon\rangle_m-\frac{p+1}2\bigl|\langle\lambda-\zeta,\upsilon\rangle_m\bigr| .
\]
Moreover $H(\xi)=\langle\lambda,\upsilon\rangle_m$ and $J_s(x_\lambda(s),\xi)=\frac12\langle\lambda,\upsilon\rangle_m$ for $s\in\mathsf P$.
\end{proposition}

\begin{proof}
\emph{Reduction to $\upsilon\le\lambda$.} Let $\vartheta=c+1$ and $\upsilon'=\vartheta^{-1}\upsilon$, a weight function with $\upsilon'\le\lambda$ on $[1,p)$. If $\xi'$ has the asserted properties for $\upsilon'$, then $\xi=\vartheta\cdot\xi'$ has them for $\upsilon$: by (JS4), $H(\xi)=\vartheta H(\xi')$, $J_s(z,\xi)=\vartheta J_s(z,\xi')$ and $E(x_\zeta;\xi)=\vartheta E(x_\zeta;\xi')$; by Lemma~\ref{rp:lem:inner}(1) in $\mathfrak B$, $\|\xi\|^2=\vartheta^2\|\xi'\|^2$; by (JS1) and \eqref{gi:eq:F2}, $\xi(s)=\vartheta\cdot x_{\upsilon'}(s)=x_\upsilon(s)$; and the asserted values of $H$, $J_s(x_\lambda(s),\cdot)$ and $E(x_\zeta;\cdot)$ are linear in $\upsilon$, that of $\|\xi\|^2$ quadratic.

So assume $\upsilon\le\lambda$ on $[1,p)$, and let $\beta=(\lambda-\upsilon)\mathbb 1_{[1,p)}$. Then $\beta$ is a weight function, $\upsilon+\beta=\lambda$ on $[1,p)$, and by \eqref{gi:eq:F1}, for $s\ne t$ in $\mathsf P$,
\begin{gather}
 \langle x_\lambda(s),x_\beta(s)\rangle=\tfrac12\langle\lambda,\beta\rangle_m,\qquad\langle x_\lambda(s),x_\beta(t)\rangle=-\tfrac12\langle\lambda,\beta\rangle_m,\qquad\langle x_\upsilon(s),x_\beta(t)\rangle=-\tfrac12\langle\upsilon,\beta\rangle_m,\label{gj:eq:pair}\\
 \langle\lambda,\lambda\rangle_m=\langle\lambda,\upsilon\rangle_m+\langle\lambda,\beta\rangle_m,\qquad \langle\lambda,\upsilon\rangle_m=\langle\upsilon,\upsilon\rangle_m+\langle\upsilon,\beta\rangle_m .\label{gj:eq:lin}
\end{gather}

\emph{The element $w$.} By \eqref{gi:eq:ext} and Lemma~\ref{gi:lem:star}(2) for $z=x_\lambda$, $N=\mathsf P$, $k=p+1$, there is $w\in\mathfrak B$ with
\[
 H(w)=\langle\lambda,\lambda\rangle_m,\qquad\|w\|^2=\tfrac12\langle\lambda,\lambda\rangle_m,\qquad J_v(x_\lambda(v),w)=\tfrac12\langle\lambda,\lambda\rangle_m,\qquad w(v)=x_\lambda(v)\quad(v\in\mathsf P).
\]
For distinct $a,b,c\in\mathsf P$, $w$ is a comparison point for $(a,b,c;x_\lambda(a),x_\lambda(b),x_\lambda(c))$: $H(w)=J_a(x_\lambda(a),w)+J_b(x_\lambda(b),w)$ and $\|x_\lambda(c)\|^2+\|w\|^2=\langle\lambda,\lambda\rangle_m=2J_c(x_\lambda(c),w)$ (\eqref{gi:eq:F1}; $x_\lambda(a),x_\lambda(b)$ are opposite). For $e\in\mathsf P$ put
\[
 \eta_e=w\boxplus x_\beta(e)^\flat\in\mathfrak B ;
\]
$H(\eta_e)<\infty$ by (JS4) and (JS6).

\emph{Pairings of $w$.} Let $e\in\mathsf P$ and $t,u\in\mathsf P$ with $e,t,u$ distinct. By Lemma~\ref{gj:lem:mid}(1), $x_\beta(e)$ is split by $(x_\lambda(e),x_\lambda(t))$; Lemma~\ref{gj:lem:frame}(2) for the comparison point $w$ for $(e,t,u;x_\lambda(e),x_\lambda(t),x_\lambda(u))$ and \eqref{gj:eq:pair} give $\langle w,x_\beta(e)^\flat\rangle=\langle x_\lambda(u),x_\beta(e)\rangle=-\frac12\langle\lambda,\beta\rangle_m$.

By Lemma~\ref{rp:lem:inner}(3) in $\mathfrak B$, Proposition~\ref{jt:prop:metric}(5), \eqref{gi:eq:F2} and \eqref{gj:eq:lin},
\begin{gather}
 \|\eta_e\|^2=\|w\|^2+\|x_\beta(e)\|^2+2\langle w,x_\beta(e)^\flat\rangle=\tfrac12\langle\lambda,\lambda\rangle_m+\tfrac12\langle\beta,\beta\rangle_m-\langle\lambda,\beta\rangle_m=\tfrac12\langle\upsilon,\upsilon\rangle_m,\label{gj:eq:norm}\\
 \langle w,\eta_e\rangle\ge\|w\|^2+\langle w,x_\beta(e)^\flat\rangle=\tfrac12\langle\lambda,\lambda\rangle_m-\tfrac12\langle\lambda,\beta\rangle_m=\tfrac12\langle\lambda,\upsilon\rangle_m ,\label{gj:eq:weta}
\end{gather}
the first as $\lambda-\beta=\upsilon$ on $[1,p)$.

\emph{Comparison points $\eta_e$.} Let $s,e,c\in\mathsf P$ be distinct; we show that $\eta_e$ is a comparison point for $(s,e,c;x_\lambda(s),x_\lambda(e),x_\upsilon(c))$. Let
\[
 N=\{s,e,c\},\qquad u=(x_\lambda(s),x_\lambda(e),x_\upsilon(c)).
\]
By (JS4) and \eqref{gj:eq:pair}, $E_N(u;x_\beta(e)^\flat)=\langle x_\lambda(s),x_\beta(e)\rangle+\langle x_\lambda(e),x_\beta(e)\rangle+\langle x_\upsilon(c),x_\beta(e)\rangle=-\frac12\langle\upsilon,\beta\rangle_m$, and by the values of $w$, $E_N(u;w)=J_c(x_\upsilon(c),w)$.

By Lemma~\ref{gj:lem:mid}(1), $x_\upsilon(c)$ is split by $(x_\beta(c),x_\beta(e))$, so by \eqref{gi:eq:F2}, Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4), $x_\lambda(c)\boxplus x_\beta(e)=(x_\upsilon(c)\boxplus x_\beta(c))\boxplus x_\beta(e)=x_\upsilon(c)$; (JS5) and the pairing of $w$ give
\[
 J_c(x_\upsilon(c),w)\ge J_c(x_\lambda(c),w)+\langle x_\beta(e)^\flat,w\rangle=\tfrac12\langle\lambda,\lambda\rangle_m-\tfrac12\langle\lambda,\beta\rangle_m=\tfrac12\langle\lambda,\upsilon\rangle_m .
\]
Put
\[
 A=J_s(x_\lambda(s),\eta_e)+J_e(x_\lambda(e),\eta_e)-H(\eta_e),\qquad C=J_c(x_\upsilon(c),\eta_e).
\]
By (JS6) and \eqref{gj:eq:lin},
\[
 A+C=E_N(u;\eta_e)\ge E_N(u;w)+E_N(u;x_\beta(e)^\flat)\ge\tfrac12\langle\lambda,\upsilon\rangle_m-\tfrac12\langle\upsilon,\beta\rangle_m=\tfrac12\langle\upsilon,\upsilon\rangle_m .
\]
By Lemma~\ref{gi:lem:two}, $A\le0$; by \eqref{gj:eq:full}, \eqref{gi:eq:F2} and \eqref{gj:eq:norm}, $2C\le\|x_\upsilon(c)\|^2+\|\eta_e\|^2=\langle\upsilon,\upsilon\rangle_m$. Hence $A\ge\frac12\langle\upsilon,\upsilon\rangle_m-C\ge0$, so $A=0$, and $2C\ge\langle\upsilon,\upsilon\rangle_m=\|x_\upsilon(c)\|^2+\|\eta_e\|^2$.

\emph{Independence of $e$.} Let $e\ne e'$ in $\mathsf P$ and $c\in\mathsf P\smallsetminus\{e,e'\}$. By Lemma~\ref{gj:lem:mid}(1), $x_\beta(e)$ is split by $(x_\lambda(e),x_\lambda(e'))$, and $\eta_{e'}$ is a comparison point for $(e,e',c;x_\lambda(e),x_\lambda(e'),x_\upsilon(c))$; Lemma~\ref{gj:lem:frame}(2) and \eqref{gj:eq:pair} give $\langle\eta_{e'},x_\beta(e)^\flat\rangle=\langle x_\upsilon(c),x_\beta(e)\rangle=-\frac12\langle\upsilon,\beta\rangle_m$. By Lemma~\ref{rp:lem:inner}(3), \eqref{gj:eq:weta} for $e'$ and \eqref{gj:eq:lin},
\[
 \langle\eta_{e'},\eta_e\rangle\ge\langle\eta_{e'},w\rangle+\langle\eta_{e'},x_\beta(e)^\flat\rangle\ge\tfrac12\langle\lambda,\upsilon\rangle_m-\tfrac12\langle\upsilon,\beta\rangle_m=\tfrac12\langle\upsilon,\upsilon\rangle_m ,
\]
so $\operatorname{dist}(\eta_e,\eta_{e'})^2\le\frac12\langle\upsilon,\upsilon\rangle_m+\frac12\langle\upsilon,\upsilon\rangle_m-\langle\upsilon,\upsilon\rangle_m=0$ by \eqref{gj:eq:norm}. Let $\xi=\eta_e$ ($e\in\mathsf P$); then $H(\xi)<\infty$, $\|\xi\|^2=\frac12\langle\upsilon,\upsilon\rangle_m$, and $\xi$ is a comparison point for $(a,b,c;x_\lambda(a),x_\lambda(b),x_\upsilon(c))$ for all distinct $a,b,c\in\mathsf P$.

\emph{Values of $\xi$.} Let $s\in\mathsf P$ and $a,b\in\mathsf P$ with $a,b,s$ distinct. Lemma~\ref{gj:lem:frame}(1) for the comparison point $\xi$ for $(a,b,s;x_\lambda(a),x_\lambda(b),x_\upsilon(s))$ gives $\xi(s)=x_\upsilon(s)$ and $J_s(x_\upsilon(s),\xi)=\|x_\upsilon(s)\|^2=\frac12\langle\upsilon,\upsilon\rangle_m$.

By (JT1) and \eqref{gi:eq:F1}, $J_s(x_\lambda(s),\xi)\le\langle x_\lambda(s),x_\upsilon(s)\rangle=\frac12\langle\lambda,\upsilon\rangle_m$. Conversely, apply Lemma~\ref{jt:lem:deficit}(1) to $(w,\xi)$ and $(z,z')=(0,x_\lambda(s))$: by \eqref{gj:eq:full}, $D(\zeta)=J_s(x_\lambda(s),\zeta)$, $d^2=\|x_\lambda(s)\|^2=\frac12\langle\lambda,\lambda\rangle_m$, and $\delta=d^2+\|w\|^2-2D(w)=0$; so, with \eqref{gj:eq:weta}, $J_s(x_\lambda(s),\xi)\ge\langle w,\xi\rangle\ge\frac12\langle\lambda,\upsilon\rangle_m$.

Finally, for $a\ne b$ in $\mathsf P$, Definition~\ref{gj:def:frame} and Lemma~\ref{gi:lem:two} give
\[
 H(\xi)\le J_a(x_\lambda(a),\xi)+J_b(x_\lambda(b),\xi)=\langle\lambda,\upsilon\rangle_m\le H(\xi) .
\]

\emph{The energy.} Let $s\in\mathsf P$, $t,u\in\mathsf P$ with $s,t,u$ distinct. By Lemma~\ref{gj:lem:mid}(1), $x_\zeta(s)$ is split by $(x_\lambda(s),x_\lambda(t))$. Lemma~\ref{gj:lem:frame}(3) for the comparison point $\xi$ for $(s,t,u;x_\lambda(s),x_\lambda(t),x_\upsilon(u))$ and Lemma~\ref{gj:lem:mid}(3) give
\[
 J_s(x_\zeta(s),\xi)=J_s(x_\lambda(s),\xi)+\bigl\langle x_\upsilon(u),x_\zeta(s)\boxplus x_\lambda(t)\bigr\rangle=\tfrac12\langle\lambda,\upsilon\rangle_m-\tfrac12\bigl|\langle\lambda-\zeta,\upsilon\rangle_m\bigr| .
\]
Summing over the $p+1$ nodes and subtracting $H(\xi)=\langle\lambda,\upsilon\rangle_m$,
\[
 E(x_\zeta;\xi)=\frac{p+1}2\langle\lambda,\upsilon\rangle_m-\frac{p+1}2\bigl|\langle\lambda-\zeta,\upsilon\rangle_m\bigr|-\langle\lambda,\upsilon\rangle_m=\frac{p-1}2\langle\lambda,\upsilon\rangle_m-\frac{p+1}2\bigl|\langle\lambda-\zeta,\upsilon\rangle_m\bigr| .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gn:inp:interp}]
Put $\lambda=r_l$, $\tau=2l^-$ and $\tau'=2l^+$. By Lemma~\ref{gi:lem:round}, on $[1,p)$: $\tau\tau'=0$, $\tau-\tau'=(p+1)l-2\lambda$, $\tau+\tau'=2g_l$, $\tau,\tau'\le(p+2)\lambda$, $l\le\lambda$ and $\lambda/p\le l$; hence
\begin{equation}\label{gi:eq:tt}
 \langle\tau,\tau'\rangle_m=0,\qquad \langle(p+1)l-2\lambda,\tau\rangle_m=\langle\tau,\tau\rangle_m,\qquad \langle2\lambda-(p+1)l,\tau'\rangle_m=\langle\tau',\tau'\rangle_m .
\end{equation}

\emph{Two jets.} $X^\lambda$ is extremal (Lemma~\ref{gi:lem:round}), and so is $X^{\lambda/p}$ (Lemma~\ref{gi:lem:scale}). Proposition~\ref{gi:inp:jet} for $(\lambda,\upsilon,\zeta,c)=(\lambda,\tau,l,p+2)$, where $l\le\lambda$ and $\langle\lambda-l,\tau\rangle_m\ge0$, gives $\xi$ with $H(\xi)<\infty$, $\|\xi\|^2=\frac12\langle\tau,\tau\rangle_m=:a$, $\xi(s)=x_\tau(s)$ and, by \eqref{gi:eq:tt},
\[
 E(x_l;\xi)=\frac{p-1}2\langle\lambda,\tau\rangle_m-\frac{p+1}2\langle\lambda-l,\tau\rangle_m=\frac12\langle(p+1)l-2\lambda,\tau\rangle_m=a .
\]
Proposition~\ref{gi:inp:jet} for $(\lambda/p,\tau',l,p(p+2))$, where $\lambda/p\le l$ and $\langle l-\lambda/p,\tau'\rangle_m\ge0$, gives $\xi'$ with $H(\xi')<\infty$, $\|\xi'\|^2=\frac12\langle\tau',\tau'\rangle_m=:b$, $\xi'(s)=x_{\tau'}(s)$ and
\[
 E(x_l;\xi')=\frac{p-1}{2p}\langle\lambda,\tau'\rangle_m-\frac{p+1}2\Bigl\langle l-\frac\lambda p,\tau'\Bigr\rangle_m=\langle\lambda,\tau'\rangle_m-\frac{p+1}2\langle l,\tau'\rangle_m=\frac12\langle2\lambda-(p+1)l,\tau'\rangle_m=b .
\]

\emph{Energy bound.} By Lemma~\ref{gi:lem:energy} for $\gamma=l$ and $\tau\tau'=0$ on $[1,p)$,
\[
 \bigl\|\mathcal I(\mathsf P,x_l;\infty)\bigr\|^2\le\frac12\int(\tau-\tau')^2\,dm=a+b .
\]

\emph{Comparison.} Let $\zeta=\xi\boxplus\xi'$ and $\mathfrak J=\mathfrak J(\mathsf P,x_l)$. By Proposition~\ref{jt:prop:metric}(2), \eqref{gi:eq:F1} and \eqref{gi:eq:tt}, $\langle\xi,\xi'\rangle\le\langle x_\tau(\infty),x_{\tau'}(\infty)\rangle=0$, so $\|\zeta\|^2=a+b+2\langle\xi,\xi'\rangle\le a+b$ (Lemma~\ref{rp:lem:inner}(3)). By (JS6), $H(\zeta)<\infty$ and $E(x_l;\zeta)\ge a+b$. By \eqref{gi:eq:Jnorm}, the energy bound and (JT4),
\[
 \operatorname{dist}(\mathfrak J,\zeta)^2=\|\mathfrak J\|^2+\|\zeta\|^2-2\langle\mathfrak J,\zeta\rangle\le(a+b)+(a+b)-2E(x_l;\zeta)\le0 ,
\]
so $\zeta=\mathfrak J$. Then, by \eqref{gi:eq:Jnorm} and (JS6), $a+b+2\langle\xi,\xi'\rangle=\|\zeta\|^2=E(x_l;\zeta)\ge a+b$, so $\langle\xi,\xi'\rangle\ge0=\frac12\langle\tau,\tau'\rangle_m=\langle\xi(s),\xi'(s)\rangle$ for $s\in\mathsf P$ (\eqref{gi:eq:F1}). By Proposition~\ref{jt:prop:metric}(3) (JS3), \eqref{gi:eq:Jnorm} and \eqref{gi:eq:F2}, for $s\in\mathsf P$
\[
 \mathcal I(\mathsf P,x_l;s)=\mathfrak J(s)=\xi(s)\boxplus\xi'(s)=x_\tau(s)\boxplus x_{\tau'}(s)=x_{\tau+\tau'}(s)=x_{2g_l}(s) ,
\]
the last as $\tau+\tau'=2g_l$ on $[1,p)$. As $x_l(v)=X^{l\circ}(v)$, this is the assertion.
\end{proof}

\subsection{Replication of digits}\label{gr:sss:rep}
We prove Proposition~\ref{dc:inp:rep}. We prove the cells of a weight family at finitely many coordinates (Lemma~\ref{gr:lem:cells}); the existence of comparison bundles, whose points are normalized sums of points of a given bundle on pairwise disjoint sets of coordinates (Proposition~\ref{gr:prop:comp}); the generation of weight families for pairs of bundles (Proposition~\ref{gr:prop:pairgen}); for a digit filtration, the transport of the points of weight $1$ of $B_{\mathrm{id}}$ by permutations of factors and their representation by partition data (Lemma~\ref{gr:lem:one}); and two embeddings which carry these points on disjoint sets of coordinates to their normalized sums (Lemma~\ref{gr:lem:emb}), from (P6) and Lemma~\ref{gj:lem:couple}.

We use Definitions~\ref{mp:def:pspace}, \ref{mp:def:lh}, \ref{mp:def:wf}, \ref{mp:def:digit}, Lemmas~\ref{wf:lem:trans}, \ref{wf:lem:basic}, the cells of a finite family of opposite pairs (Lemma~\ref{op:lem:family}) and the points $\mathcal P_C(u)$ with \eqref{gn:eq:PC}, Lemmas~\ref{gn:lem:rep}, \ref{gn:lem:two}, \ref{gn:lem:dens}, \ref{gn:lem:avg}, \eqref{gn:eq:star}, Lemmas~\ref{gi:lem:scale}, \ref{gr:lem:osum}, \ref{gi:lem:sum}, the projective interpolation (Proposition~\ref{gm:prop:satproj}, Lemma~\ref{mp:lem:interp}), opposite and split points (Lemma~\ref{gm:lem:split}), the calculus of points (Lemmas~\ref{rp:lem:inner}, \ref{rp:lem:metric}, \ref{ex:lem:basic}(1),(2), \ref{ex:lem:entropy}), the families of partitions and the group $\mathcal G$ (Definition~\ref{md:def:G}, Lemma~\ref{md:lem:points}, (H2) of Lemma~\ref{md:lem:hom}), the factor pairs of Lemma~\ref{fb:lem:fpair} and the functions $r_c$ of \eqref{dc:eq:rot}. Lemma~\ref{ex:lem:basic}(1) is used in every filtered space; its proof uses only the metric and $\boxplus$.

\emph{Coordinates.} For an injection $u:\N\to\N$ let $\hat u,\check u:V\to V$ be the linear maps with
\[
 \hat ue_n=e_{u(n)},\qquad \check ue_{u(n)}=e_n,\qquad \check ue_k=0\ \ (k\notin u(\N)) .
\]
Then $\check u\hat u=\mathrm{id}_V$, and $\varphi\check u\in\Phi_p$ for $\varphi\in\Phi_p$: $\varphi\check u(e_{u(n)})=\varphi(e_n)$, and if $\varphi(e_n)=0$ for $n\ge i$, then $\varphi\check u(e_k)=0$ for $k>\max u(\{0,\dots,i-1\})$. A permutation $\sigma$ of $\N$ is \emph{finite} if $\sigma(n)=n$ for all but finitely many $n$; then $P_\sigma\in G_p$, $P_\sigma e_n=e_{\sigma(n)}$, and $P_\sigma\varphi=\varphi\circ P_\sigma^{-1}$.

For injections $u,u'$ and $i\in\N$, a \emph{transfer from $u$ to $u'$ below $i$} is a finite permutation $\sigma$ with $\sigma(u(m))=u'(m)$ for $m<i$. It exists: $u(m)\mapsto u'(m)$ $(m<i)$ is a bijection between finite sets $A,A'$ with $|A|=|A'|$; extend it by a bijection $A'\smallsetminus A\to A\smallsetminus A'$ and by the identity outside $A\cup A'$. For such $\sigma$,
\begin{equation}\label{gr:eq:transfer}
 P_\sigma\hat ud=\hat u'd\quad(d\in V_{<i}),\qquad P_\sigma(\varphi\check u)=\varphi\check u'\quad(\varphi\in\Phi_p,\ \varphi(e_l)=0\text{ for }l\ge i):
\end{equation}
the first on $e_m$, $m<i$; for the second, $(\varphi\check u)(P_\sigma^{-1}e_n)=(\varphi\check u)(e_{\sigma^{-1}(n)})$ is $\varphi(e_m)$ if $\sigma^{-1}(n)=u(m)$ with $m<i$, i.e.\ $n=u'(m)$ with $m<i$, and $0$ otherwise (as $\varphi(e_m)=0$ for $m\ge i$ and $\check ue_k=0$ for $k\notin u(\N)$); by the definition of $\check u'$, $(\varphi\check u')(e_n)$ is $\varphi(e_m)$ if $n=u'(m)$ with $m<i$, and $0$ otherwise, for the same reasons.

\begin{lemma}[Cells at finitely many coordinates]\label{gr:lem:cells}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$, $A\subseteq\N$ finite and $\Gamma_0$ a finite set of weight functions. There are a probability measure $\nu$ on $\R^J$, $J=\Gamma_0\times A$, and a cell system $C$ over $(\R^J,\mathcal B,\nu)$ such that, with the coordinates $x_{\gamma,a}$,
\begin{gather*}
 X^\gamma_F(e_a)=\mathcal P_C(x_{\gamma,a}),\qquad X^\gamma_H(e^*_a)=\mathcal P_C(-x_{\gamma,a}),\\
 \int x_{\gamma,a}x_{\delta,b}\,d\nu=[a=b]\int\gamma\delta\,dm,\qquad \int x_{\gamma,a}\,d\nu=0
\end{gather*}
for $\gamma,\delta\in\Gamma_0$ and $a,b\in A$. Moreover, for $\nu$-square integrable $u,v$, the points $\mathcal P_C(v),\mathcal P_C(-v)$ are opposite and $\mathcal P_C(u)$ is split by $(\mathcal P_C(v),\mathcal P_C(-v))$.
\end{lemma}

\begin{proof}
Let $a\ne b$ in $\N$ and $\pi$ a finite permutation with $\pi(0)=a$, $\pi(1)=b$; then $P_\pi e^*_0=e^*_a$, $P_\pi e^*_1=e^*_b$, and by (X1) $P_\pi$ carries the points of every line-hyperplane system at $e_0,e_1,e^*_0,e^*_1$ to its points at $e_a,e_b,e^*_a,e^*_b$. $P_\pi\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$, fixing $0$, preserving $\langle\cdot,\cdot\rangle$, laws, opposite and split points (Lemmas~\ref{rp:lem:inner}(6), \ref{rp:lem:metric}(5), \ref{mp:lem:interp}(1), \ref{gm:lem:split}(6)).

Applied to (X3) for $X^\gamma$ and to (W1) (also for $\gamma'=\gamma$): $(X^\gamma_F(e_a),X^\gamma_H(e^*_a))$ is opposite, its law has mean $0$, and $X^\delta_F(e_c),X^\delta_H(e^*_c)$ are split by it for $c\in\{a,b\}$ and all $\gamma,\delta$.

So \eqref{op:eq:comm} holds for the pairs $n_{(\gamma,a)}=X^\gamma_F(e_a)$, $n'_{(\gamma,a)}=X^\gamma_H(e^*_a)$, $(\gamma,a)\in J$, and Lemma~\ref{op:lem:family} gives $\nu$, $C$ with $\mathcal P_C(x_j)=n_j$, $\mathcal P_C(-x_j)=n'_j$ and $\nu\circ x_j^{-1}=\operatorname{law}(n_j)$; so $\int x_j\,d\nu=0$.

By \eqref{gn:eq:PC}, $\int x_{\gamma,a}x_{\delta,b}\,d\nu=\langle X^\gamma_F(e_a),X^\delta_F(e_b)\rangle$. For $a=b$ this is $\int\gamma\delta\,dm$ (Lemma~\ref{wf:lem:basic}(3)). For $a\ne b$ it equals $\langle X^\gamma_F(e_0),X^\delta_F(e_1)\rangle$ (transport by $P_\pi$), which is $-\int a_\gamma b_\delta\,d\nu'=0$ in the notation of Lemma~\ref{gn:lem:rep}(1), (3) for $\{\gamma,\delta\}$.

Finally $\mathcal P_C(v)\boxplus\mathcal P_C(-v)=\mathcal P_C(0)=0$ and $\langle\mathcal P_C(u),\mathcal P_C(v)\rangle+\langle\mathcal P_C(u),\mathcal P_C(-v)\rangle=0$ by \eqref{gn:eq:PC}; Lemma~\ref{gm:lem:split}(2) gives the splitting.
\end{proof}

\begin{proposition}[Comparison bundles]\label{gr:prop:comp}
Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ be a bundle over a filtered space $\mathfrak W$ over $K$, $q\ge1$, $t_0,\dots,t_{q-1}:\N\to\N$ injections with pairwise disjoint images and $c>0$. There is a bundle $B'$ over $\mathfrak W$ with $m_{B'}=q\,c^{-2}\,(r_c)_*m$ and, for every weight function $\gamma$, $0\ne d\in V$ and $\varphi\in\Phi_p$,
\[
 B'^\gamma_F(d)=c^{-1}\cdot\mathop{\boxplus}_{l<q}B^{\gamma\circ r_c}_F(\hat t_ld),\qquad B'^\gamma_H(\varphi)=c^{-1}\cdot\mathop{\boxplus}_{l<q}B^{\gamma\circ r_c}_H(\varphi\check t_l).
\]
For $q=1$ and $c=1$: $B'^\gamma_F(d)=B^\gamma_F(\hat t_0d)$, $B'^\gamma_H(\varphi)=B^\gamma_H(\varphi\check t_0)$ and $m_{B'}=m$.
\end{proposition}

\begin{proof}
\emph{Step 1: the diagonal action.} Let $T=\bigcup_lt_l(\N)$. As the $t_l$ are injective with disjoint images, $V=\bigoplus_{l<q}\hat t_lV\oplus\bigoplus_{k\notin T}\F_pe_k$. For $g\in G_p$ let $\tilde g$ be the linear map with $\tilde g\hat t_lv=\hat t_lgv$ ($l<q$, $v\in V$) and $\tilde ge_k=e_k$ ($k\notin T$).

Then $\widetilde{gh}=\tilde g\tilde h$ and $\tilde1=1$, so $\tilde g$ is invertible, and $\tilde ge_k=e_k$ unless $k=t_l(n)$ with $ge_n\ne e_n$; so $g\mapsto\tilde g$ is a homomorphism $G_p\to G_p$, and $\mathcal M_0$ with $g$ acting as $\tilde g$ is a $G_p$-space $\widetilde{\mathcal M}_0$. On the basis, $\check t_l\tilde g=g\check t_l$; hence
\begin{equation}\label{gr:eq:diag}
 \tilde g\hat t_l=\hat t_lg,\qquad \tilde g(\varphi\check t_l)=(g\varphi)\check t_l\qquad(g\in G_p,\ \varphi\in\Phi_p,\ l<q).
\end{equation}

\emph{Step 2: the systems.} For a weight function $\gamma$ let $\gamma_c=c^{-1}(\gamma\circ r_c)$; as $r_c$ maps $(0,\infty)$ into $[1,p)$, $\gamma_c$ is a weight function, and $(\gamma+\gamma')_c=\gamma_c+\gamma'_c$, $(a\gamma)_c=a\gamma_c$ ($a\ge0$). For $0\ne d\in V$ and $\varphi\in\Phi_p$ put
\[
 Z^\gamma_F(d)=\mathop{\boxplus}_{l<q}X^{\gamma_c}_F(\hat t_ld),\qquad Z^\gamma_H(\varphi)=\mathop{\boxplus}_{l<q}X^{\gamma_c}_H(\varphi\check t_l).
\]
By (X1) for $X^{\gamma_c}$ at $\tilde g$, \eqref{gr:eq:diag} and Lemma~\ref{rp:lem:inner}(6), $\tilde g\cdot Z^\gamma_F(d)=Z^\gamma_F(gd)$ and $\tilde g\cdot Z^\gamma_H(\varphi)=Z^\gamma_H(g\varphi)$: this is (X1) for $Z^\gamma$ on $\widetilde{\mathcal M}_0$. (X2) holds as $\hat t_l$, $\check t_l$ are linear.

\emph{Step 3: cells.} Let $\Gamma$ be a finite set of weight functions, $A=\{t_l(i):l<q,\ i\in\{0,1\}\}$, and $\nu$, $C$, $x_{\delta,a}$ as in Lemma~\ref{gr:lem:cells} for $\Gamma_0=\{\gamma_c:\gamma\in\Gamma\}$. For $\gamma\in\Gamma$ put $\alpha_\gamma=\sum_lx_{\gamma_c,t_l(0)}$ and $\beta_\gamma=\sum_lx_{\gamma_c,t_l(1)}$. As $\hat t_le_i=e_{t_l(i)}$ and $e^*_i\check t_l=e^*_{t_l(i)}$, \eqref{gn:eq:PC} and $\mathcal P_C(0)=0$ give
\begin{equation}\label{gr:eq:Zcell}
 Z^\gamma_F(e_0)=\mathcal P_C(\alpha_\gamma),\quad Z^\gamma_H(e^*_0)=\mathcal P_C(-\alpha_\gamma),\quad Z^\gamma_F(e_1)=\mathcal P_C(\beta_\gamma),\quad Z^\gamma_H(e^*_1)=\mathcal P_C(-\beta_\gamma),
\end{equation}
and with $m'=q\,c^{-2}(r_c)_*m$ and $\int(\gamma\circ r_c)(\delta\circ r_c)\,dm=\int\gamma\delta\,d(r_c)_*m$ (the integrands are bounded on $[1,p)$, which carries $m$ and $(r_c)_*m$),
\begin{equation}\label{gr:eq:Zgram}
 \int\alpha_\gamma\alpha_\delta\,d\nu=\int\beta_\gamma\beta_\delta\,d\nu=q\int\gamma_c\delta_c\,dm=\int\gamma\delta\,dm',\qquad\int\alpha_\gamma\beta_\delta\,d\nu=0,\qquad\int\alpha_\gamma\,d\nu=0 .
\end{equation}
Also $m'$ is finite and
\[
 m'(\R\smallsetminus[1,p))=q\,c^{-2}m(r_c^{-1}(\R\smallsetminus[1,p)))\le q\,c^{-2}m((-\infty,0])=0.
\]

\emph{Step 4: line-hyperplane systems.} (X3): by \eqref{gr:eq:Zcell}, $\operatorname{law}(Z^\gamma_F(e_0))=(\alpha_\gamma)_*\nu$ has mean $0$, and
\[
 Z^\gamma_F(e_0)\boxplus Z^\gamma_H(e^*_0)=\mathcal P_C(0)=0.
\]
 (X4): the three pairings are $\pm\int\alpha_\gamma\beta_\gamma\,d\nu=0$. (X5): let $\tau,\tau'\in G_p$ with $\tau e_0=e_0+e_1$, $\tau'e_1=e_1-e_0$, fixing the other $e_k$; then $\tau'e^*_0=e^*_0+e^*_1$ and $\tau'e^*_1=e^*_1$.

For a family $Y$ with (X1), $\tau\cdot Y_F(e_0)=Y_F(e_0+e_1)$, $\tau\cdot Y_F(e_1)=Y_F(e_1)$, $\tau'\cdot Y_H(e^*_0)=Y_H(e^*_0+e^*_1)$, $\tau'\cdot Y_H(e^*_1)=Y_H(e^*_1)$, so (X5) for $Y$ is equivalent to
\[
 \tau\cdot\bigl(Y_F(e_0)\boxplus Y_F(e_1)\bigr)=Y_F(e_0)\boxplus Y_F(e_1),\qquad \tau'\cdot\bigl(Y_H(e^*_0)\boxplus Y_H(e^*_1)\bigr)=Y_H(e^*_0)\boxplus Y_H(e^*_1).
\]
Let $l<q$, $a=t_l(0)$, $b=t_l(1)$, $\pi$ a finite permutation with $\pi(0)=a$, $\pi(1)=b$, and
\[
 Q_l=X^{\gamma_c}_F(e_a)\boxplus X^{\gamma_c}_F(e_b)=P_\pi\cdot(X^{\gamma_c}_F(e_0)\boxplus X^{\gamma_c}_F(e_1)).
\]
By \eqref{gr:eq:diag}, $\tilde\tau$ and $P_\pi\tau P_\pi^{-1}$ agree on $e_a,e_b$, so by (X1) and (X5) for $X^{\gamma_c}$,
\[
 \tilde\tau\cdot Q_l=P_\pi\cdot\tau\cdot(X^{\gamma_c}_F(e_0)\boxplus X^{\gamma_c}_F(e_1))=Q_l.
\]

By \eqref{gr:eq:Zcell}, Lemma~\ref{gr:lem:cells} and \eqref{gn:eq:PC},
\[
 Z^\gamma_F(e_0)\boxplus Z^\gamma_F(e_1)=\mathcal P_C\bigl(\sum_l(x_{\gamma_c,t_l(0)}+x_{\gamma_c,t_l(1)})\bigr)=\boxplus_lQ_l,
\]
which is fixed by $\tilde\tau$. For the hyperplanes let $Q'_l=X^{\gamma_c}_H(e^*_a)\boxplus X^{\gamma_c}_H(e^*_b)=P_\pi\cdot\bigl(X^{\gamma_c}_H(e^*_0)\boxplus X^{\gamma_c}_H(e^*_1)\bigr)$, by (X1) and $P_\pi e^*_0=e^*_a$, $P_\pi e^*_1=e^*_b$. As $e^*_i\check t_l=e^*_{t_l(i)}$, \eqref{gr:eq:diag} gives
\[
 \tilde\tau'e^*_a=(\tau'e^*_0)\check t_l=e^*_a+e^*_b=P_\pi\tau'P_\pi^{-1}e^*_a,\qquad \tilde\tau'e^*_b=(\tau'e^*_1)\check t_l=e^*_b=P_\pi\tau'P_\pi^{-1}e^*_b ,
\]
so by (X1), Lemma~\ref{rp:lem:inner}(6) and (X5) for $X^{\gamma_c}$,
\[
 \tilde\tau'\cdot Q'_l=P_\pi\cdot\tau'\cdot\bigl(X^{\gamma_c}_H(e^*_0)\boxplus X^{\gamma_c}_H(e^*_1)\bigr)=Q'_l.
\]
By \eqref{gr:eq:Zcell}, Lemma~\ref{gr:lem:cells} and \eqref{gn:eq:PC}, $Z^\gamma_H(e^*_0)\boxplus Z^\gamma_H(e^*_1)=\mathcal P_C\bigl(-\sum_l(x_{\gamma_c,t_l(0)}+x_{\gamma_c,t_l(1)})\bigr)=\boxplus_lQ'_l$, which is fixed by $\tilde\tau'$. So $Z^\gamma$ is a line-hyperplane system on $\widetilde{\mathcal M}_0$.

\emph{Step 5: (W1)--(W4).} Let $\gamma,\gamma'$ be weight functions and $\Gamma=\{\gamma,\gamma'\}$ in Step~3. By \eqref{gr:eq:Zcell} and Lemma~\ref{gr:lem:cells}, $Z^\gamma$ is split by $Z^{\gamma'}$. By Lemma~\ref{wf:lem:basic}(2), $X^{(\gamma+\gamma')_c}_F(e_a)=\mathcal P_C(x_{\gamma_c,a}+x_{\gamma'_c,a})$, so $Z^{\gamma+\gamma'}_F(e_0)=\mathcal P_C(\alpha_\gamma+\alpha_{\gamma'})=Z^\gamma_F(e_0)\boxplus Z^{\gamma'}_F(e_0)$; by Lemma~\ref{wf:lem:basic}(2) for $\varphi=e^*_a$, Lemma~\ref{gr:lem:cells} and \eqref{gn:eq:PC}, $X^{(\gamma+\gamma')_c}_H(e^*_a)=X^{\gamma_c}_H(e^*_a)\boxplus X^{\gamma'_c}_H(e^*_a)=\mathcal P_C(-x_{\gamma_c,a})\boxplus\mathcal P_C(-x_{\gamma'_c,a})=\mathcal P_C(-x_{\gamma_c,a}-x_{\gamma'_c,a})$ and $Z^{\gamma+\gamma'}_H(e^*_0)=\mathcal P_C(-\alpha_\gamma-\alpha_{\gamma'})=Z^\gamma_H(e^*_0)\boxplus Z^{\gamma'}_H(e^*_0)$ by \eqref{gr:eq:Zcell} and \eqref{gn:eq:PC}: this is (W1).

By Lemma~\ref{wf:lem:basic}(1) and Lemma~\ref{ex:lem:basic}(1), $Z^{a\gamma}_F(e_0)=\boxplus_la\cdot X^{\gamma_c}_F(e_{t_l(0)})=a\cdot Z^\gamma_F(e_0)$ and $Z^{a\gamma}_H(e^*_0)=\boxplus_la\cdot X^{\gamma_c}_H(e^*_{t_l(0)})=a\cdot Z^\gamma_H(e^*_0)$: (W2). (W3) is \eqref{gr:eq:Zgram}. Put $X'=Z^1$; then (W4) holds.

\emph{Step 6: midpoints.} Fix $\gamma$, put $Y=X^{\gamma_c}$ and, for $v\in\mathsf P$, $l<q$ and $\Lambda\subseteq\{0,\dots,q-1\}$,
\[
 x_l(v)=\tfrac12\cdot\bigl(Y_F(\hat t_ld_v)\boxplus Y_H(\varphi_v\check t_l)\bigr),\qquad z_\Lambda(v)=\mathop{\boxplus}_{l\in\Lambda}x_l(v)
\]
(increasing order). We show, for $s\ne t$, $u,v\in\mathsf P$ and disjoint $\Lambda,\Lambda'$,
\begin{equation}\label{gr:eq:mid}
 z_\Lambda(s)\boxplus z_\Lambda(t)=0,\quad \|z_\Lambda(v)\|^2=\tfrac12|\Lambda|\int\gamma_c^2\,dm,\quad \langle z_\Lambda(u),z_{\Lambda'}(v)\rangle=0,\quad Z^{\gamma\circ}(v)=z_{\{0,\dots,q-1\}}(v).
\end{equation}
Take Step~3 with $\Gamma=\{\gamma\}$ and $\xi_l=\frac12(x_{\gamma_c,t_l(0)}-x_{\gamma_c,t_l(1)})$; then
\[
 \int\xi_l\xi_{l'}\,d\nu=\frac12[l=l']\int\gamma_c^2\,dm.
\]
As $d_0=e_0$, $\varphi_0=-e^*_1$, $d_\infty=e_1$, $\varphi_\infty=e^*_0$, (X2) and \eqref{gn:eq:PC} give $x_l(0)=\mathcal P_C(\xi_l)$, $x_l(\infty)=\mathcal P_C(-\xi_l)$, $z_\Lambda(0)=\mathcal P_C(\sum_\Lambda\xi_l)$, $z_\Lambda(\infty)=\mathcal P_C(-\sum_\Lambda\xi_l)$, and by \eqref{gr:eq:Zcell} $Z^{\gamma\circ}(0)=\mathcal P_C(\frac12(\alpha_\gamma-\beta_\gamma))$, $Z^{\gamma\circ}(\infty)=\mathcal P_C(\frac12(\beta_\gamma-\alpha_\gamma))$.

So \eqref{gr:eq:mid} holds for $(s,t)=(0,\infty)$ and $u,v\in\{0,\infty\}$. For $s\ne t$ let $g\in G_p$ with $ge_0=d_s$, $ge_1=d_t$, $ge_k=e_k$ ($k\ge2$); as in the proof of Lemma~\ref{gn:lem:two}, $ge^*_0$ and $ge^*_1$ are nonzero multiples of $\varphi_t$ and $\varphi_s$.

By \eqref{gr:eq:diag}, (X1) and (X2) for $Y$ at $\tilde g$, $\tilde g\cdot x_l(0)=x_l(s)$ and $\tilde g\cdot x_l(\infty)=x_l(t)$, so $\tilde g\cdot z_\Lambda(0)=z_\Lambda(s)$, $\tilde g\cdot z_\Lambda(\infty)=z_\Lambda(t)$; by Step~2, $\tilde g\cdot Z^{\gamma\circ}(0)=Z^{\gamma\circ}(s)$.

As $\tilde g\cdot$ is an isometry fixing $0$, commuting with $\boxplus$, $t\cdot$ and preserving $\langle\cdot,\cdot\rangle$, \eqref{gr:eq:mid} follows: for $u\ne v$ take $(s,t)=(u,v)$, and for $u=v$ take $s=u$ and any $t\ne u$.

\emph{Step 7: (W5).} Let $\gamma(\mu)=\max(\mu,0)\mathbb 1_J(\mu)$ be a weight function. For $\mu\in[1,p)$, $c\mu\in[c,cp)$, so $k(\mu)=\lfloor\log_p(c\mu)\rfloor\in\{k_0,k_0+1\}$ with $k_0=\lfloor\log_pc\rfloor$, and
\[
 \gamma_c(\mu)=c^{-1}r_c(\mu)\mathbb 1_J(r_c(\mu))=\mu p^{-k(\mu)}\mathbb 1_J(r_c(\mu)).
\]
With the Borel sets $J_i=\{\mu\in[1,p):k(\mu)=k_0+i,\ r_c(\mu)\in J\cap(0,\infty)\}$ ($J\cap(0,\infty)=\{\gamma>0\}$) and $\gamma_{J_i}(\mu)=\max(\mu,0)\mathbb 1_{J_i}(\mu)$,
\[
 \gamma_c=p^{-k_0}\gamma_{J_0}+p^{-k_0-1}\gamma_{J_1}\ \ \text{on }[1,p),\qquad\gamma_{J_0}\gamma_{J_1}=0 .
\]
By (W5), Lemmas~\ref{gi:lem:scale} and~\ref{gi:lem:sum}, and as extremality depends only on the weight on $[1,p)$, $Y=X^{\gamma_c}$ is extremal. For $l<q$ let $\pi_l$ be a finite permutation with $\pi_l(i)=t_l(i)$ ($i=0,1$).

As $d_v\in\F_pe_0+\F_pe_1$ and $\varphi_v(e_k)=0$ for $k\ge2$, \eqref{gr:eq:transfer} gives $\hat t_ld_v=P_{\pi_l}d_v$ and $\varphi_v\check t_l=P_{\pi_l}\varphi_v$, so $x_l(v)=P_{\pi_l}\cdot Y^\circ(v)$ by (X1); by Lemma~\ref{mp:lem:interp}(3) for $P_{\pi_l}$ (the interpolations exist by Proposition~\ref{gm:prop:satproj}(2)), $\mathcal I(\mathsf P,x_l;\infty)=P_{\pi_l}\cdot\mathcal I(\mathsf P,Y^\circ;\infty)$.

So each family $x_l$ is extremal in the sense of \S\ref{gi:sss:interp} (it is balanced by \eqref{gr:eq:mid} for $\Lambda=\{l\}$). Let $\Lambda_k=\{k,\dots,q-1\}$. By downward induction on $k$, $z_{\Lambda_k}$ is extremal: $z_{\Lambda_{q-1}}=x_{q-1}$; for $k<q-1$, $z_{\Lambda_k}(v)=x_k(v)\boxplus z_{\Lambda_{k+1}}(v)$, and by \eqref{gr:eq:mid} the families $x_k$, $z_{\Lambda_{k+1}}$, $z_{\Lambda_k}$ are balanced, $\langle x_k(u),z_{\Lambda_{k+1}}(v)\rangle=0$ and $n_{z_{\Lambda_k}}^2=n_{x_k}^2+n_{z_{\Lambda_{k+1}}}^2$; Lemma~\ref{gr:lem:osum} applies. For $k=0$, $z_{\Lambda_0}=Z^{\gamma\circ}$, so $Z^\gamma$ is extremal.

\emph{Step 8: the bundle.} By Steps~4--7, $(Z^\gamma,m')$ is a weight family on $X'=Z^1$, and $B'=(\widetilde{\mathcal M}_0,X',(Z^\gamma,m'),\phi)$ is a bundle over $\mathfrak W$. By Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{wf:lem:basic}(1) for $\gamma_c=c^{-1}(\gamma\circ r_c)$ and Lemma~\ref{ex:lem:basic}(1),
\[
 B'^\gamma_F(d)=\phi_*Z^\gamma_F(d)=\mathop{\boxplus}_{l<q}c^{-1}\cdot B^{\gamma\circ r_c}_F(\hat t_ld)=c^{-1}\cdot\mathop{\boxplus}_{l<q}B^{\gamma\circ r_c}_F(\hat t_ld),
\]
and in the same way $B'^\gamma_H(\varphi)=\phi_*Z^\gamma_H(\varphi)=c^{-1}\cdot\boxplus_{l<q}B^{\gamma\circ r_c}_H(\varphi\check t_l)$. For $q=1$, $c=1$: $r_1(\mu)=\mu$ on $[1,p)$, so $\int(\gamma\circ r_1-\gamma)^2\,dm=0$; by Lemma~\ref{gr:lem:cells} for $\Gamma_0=\{\gamma,\gamma\circ r_1\}$, $A=\{0\}$, and \eqref{gn:eq:PC}, $X^{\gamma\circ r_1}\equiv X^\gamma$, so all their points coincide (Lemma~\ref{wf:lem:trans}(2)); with $1\cdot y=y$, $y\boxplus0=y$ and $(r_1)_*m=m$ this gives the last assertion.
\end{proof}

For filtered spaces $\mathcal M,\mathcal M'$ over $K$, a set $\mathcal K\subseteq\mathcal P(\mathcal M)\times\mathcal P(\mathcal M')$ is \emph{pair interpolation closed} if it is closed, contains $(t\cdot y\boxplus t'\cdot z,\ t\cdot y'\boxplus t'\cdot z')$ for $(y,y'),(z,z')\in\mathcal K$ and $t,t'\ge0$, and contains $(\mathcal I(\mathsf P,u;s),\mathcal I(\mathsf P,u';s))$ whenever $(u_v,u'_v)\in\mathcal K$ for all $v\in\mathsf P$ and $s\in\mathsf P$ (the interpolations exist by Proposition~\ref{gm:prop:satproj}(2)).

\begin{proposition}[Paired generation]\label{gr:prop:pairgen}
Let $B$, $B'$ be bundles over filtered spaces $\mathfrak W$, $\mathfrak W'$ over $K$ and $\mathcal K\subseteq\mathcal P(\mathfrak W)\times\mathcal P(\mathfrak W')$ pair interpolation closed with $(B^1_F(d),B'^1_F(d))\in\mathcal K$ and $(B^1_H(\varphi),B'^1_H(\varphi))\in\mathcal K$ for all $0\ne d\in V$ and $\varphi\in\Phi_p$.

Then $(B^\gamma_F(d),B'^\gamma_F(d))\in\mathcal K$ and $(B^\gamma_H(\varphi),B'^\gamma_H(\varphi))\in\mathcal K$ for every weight function $\gamma$, $0\ne d\in V$ and $\varphi\in\Phi_p$.
\end{proposition}

\begin{proof}
Let $B=(\mathcal M,X,(X^\gamma,m),\phi)$, $B'=(\mathcal M',X',(X'^\gamma,m'),\phi')$, and let $P_{s,t}$, $P'_{s,t}$ be the points defined before Lemma~\ref{gn:lem:two} for the two families.

\emph{Step 1.} $\mathcal K_0=\{(x,x'):\ (\phi_*x,\phi'_*x')\in\mathcal K\}$ is pair interpolation closed, as $\phi_*$, $\phi'_*$ are isometries commuting with $\boxplus$, $t\cdot$ and $\mathcal I(\mathsf P,\cdot\,;s)$ (Lemma~\ref{mp:lem:interp}(1), (3)). For $h\in G_p$, $\mathcal K_h=\{(x,x'):\ (h\cdot x,h\cdot x')\in\mathcal K_0\}$ is pair interpolation closed for the same reason (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{mp:lem:interp}(3) for $h$).

By Lemma~\ref{wf:lem:basic}(1) the hypothesis gives $(X_F(d),X'_F(d)),(X_H(\varphi),X'_H(\varphi))\in\mathcal K_0$, and by (X1) these pairs lie in every $\mathcal K_h$; hence $(X^\circ(v),X'^\circ(v))\in\mathcal K_h$ for $v\in\mathsf P$.

\emph{Step 2.} Let $\mathcal K_1$ be pair interpolation closed with $(X^\circ(v),X'^\circ(v))\in\mathcal K_1$ for all $v\in\mathsf P$. Let $\mathcal R(\gamma,\gamma')$ mean $(P_{s,t}(\gamma,\gamma'),P'_{s,t}(\gamma,\gamma'))\in\mathcal K_1$ for all $s\ne t$ in $\mathsf P$.

We check (R1)--(R4) of Lemma~\ref{gn:lem:dens} for the finite measure $m+m'$, which vanishes outside $[1,p)$. (R1): by Lemma~\ref{gn:lem:two}(2) for both families, $P_{s,t}(\gamma,\gamma')=P_{s,t}(\delta,\delta')$ and $P'_{s,t}(\gamma,\gamma')=P'_{s,t}(\delta,\delta')$. (R2): the first three by Lemma~\ref{gn:lem:two}(3) for both families; for the fourth let $\delta=(\gamma-\gamma')_+$, $s\ne t$ and $u\notin\{s,t\}$; by Lemma~\ref{gn:lem:two}(3), (4),
\[
 \bigl(P_{s,t}(\delta,0),P'_{s,t}(\delta,0)\bigr)=\Bigl(\tfrac12\cdot\bigl(P_{s,t}(\gamma,\gamma')\boxplus P_{s,u}(\gamma,\gamma')\bigr),\ \tfrac12\cdot\bigl(P'_{s,t}(\gamma,\gamma')\boxplus P'_{s,u}(\gamma,\gamma')\bigr)\Bigr)\in\mathcal K_1 .
\]
(R3): if $\int((\gamma-\gamma')-(\delta-\delta'))^2\,d(m+m')<\varepsilon$, both distances of Lemma~\ref{gn:lem:two}(2) are $<(\varepsilon/2)^{1/2}$, and $\mathcal K_1$ is closed. (R4): $(P_{s,t}(1,0),P'_{s,t}(1,0))=(X^\circ(s),X'^\circ(s))$ (Lemma~\ref{gn:lem:two}(3), Lemma~\ref{wf:lem:basic}(1)); for $l>0$, $(l\cdot X^\circ(v),l\cdot X'^\circ(v))\in\mathcal K_1$ for all $v$, so by \eqref{gn:eq:star} for both families
\[
 \bigl(P_{s,t}(g_l,0),P'_{s,t}(g_l,0)\bigr)=\bigl(\tfrac12\cdot\mathcal I(\mathsf P,l\cdot X^\circ;s),\ \tfrac12\cdot\mathcal I(\mathsf P,l\cdot X'^\circ;s)\bigr)\in\mathcal K_1 .
\]
Lemma~\ref{gn:lem:dens} gives $\mathcal R(\gamma,0)$, i.e.\ $(X^{\gamma\circ}(s),X'^{\gamma\circ}(s))\in\mathcal K_1$ for all $\gamma$ and $s$.

\emph{Step 3.} By Steps~1 and~2, $(X^{\gamma\circ}(v),X'^{\gamma\circ}(v))\in\mathcal K_h$ for all $h\in G_p$, $\gamma$ and $v$. Let $0\ne d\in V$, $h\in G_p$ with $he_0=d$ (Lemma~\ref{wf:lem:trans}(1)) and $\tau_m$ as in Lemma~\ref{gn:lem:avg}. As $(X^{\gamma\circ}(0),X'^{\gamma\circ}(0))\in\mathcal K_{h\tau_m}$, the pair $(\tau_m\cdot X^{\gamma\circ}(0),\tau_m\cdot X'^{\gamma\circ}(0))$ lies in $\mathcal K_h$ ($m\ge2$).

So the pairs formed by the points $y_k$ of Lemma~\ref{gn:lem:avg} for $Y=X^\gamma$ and for $Y=X'^\gamma$, with $m_i=i+1$, lie in $\mathcal K_h$, and they converge to $(\frac12\cdot X^\gamma_F(e_0),\frac12\cdot X'^\gamma_F(e_0))$.

Hence $(X^\gamma_F(e_0),X'^\gamma_F(e_0))\in\mathcal K_h$, i.e.\ $(X^\gamma_F(d),X'^\gamma_F(d))\in\mathcal K_0$ by (X1), i.e.\ $(B^\gamma_F(d),B'^\gamma_F(d))\in\mathcal K$. For $\varphi\in\Phi_p$ take $h$ with $he^*_0=\varphi$ and the points $y'_k$ of Lemma~\ref{gn:lem:avg}.
\end{proof}

For the rest of this subsection let $(\mathfrak W,F)$ be a filtered space with partition points, $D$ a digit filtration on $\mathfrak W$ and $B=B_{\mathrm{id}}$ its bundle for the identity of $\N$. Write $S_n=S^{(p)}_n$, $f_n=f^{(p)}_n$, $S_d=S^{(p)}_{\mathrm{id},d}=\sum_nd_nS_n$ ($d\in V$) and $I(i)=\{f_n:n<i\}$. For a finite permutation $\sigma$ of $\N$ let $g_\sigma:\Omega_0\to\Omega_0$ be given by $(g_\sigma\omega)_{f_{\sigma(n)}}=\omega_{f_n}$ ($n\in\N$) and $(g_\sigma\omega)_j=\omega_j$ for the other factors $j$ (all $f_n$ have $p$ elements), and for a set $I$ of factors $f_n$ put $\sigma I=\{f_{\sigma(n)}:f_n\in I\}$.

\begin{lemma}[Points of weight one]\label{gr:lem:one}
\begin{enumerate}
\item $g_\sigma\in\mathcal G$, $g_\sigma\cdot S_d=S_{P_\sigma d}$ $(d\in V)$, and $g_\sigma\pi_I=\pi_{\sigma I}$, $g_\sigma\pi^I=\pi^{\sigma I}$ for finite sets $I$ of factors $f_n$.
\item $g_\sigma\cdot B^\gamma_F(d)=B^\gamma_F(P_\sigma d)$ and $g_\sigma\cdot B^1_H(\varphi)=B^1_H(P_\sigma\varphi)$ for every weight function $\gamma$, $0\ne d\in V$ and $\varphi\in\Phi_p$.
\item Let $i\in\N$, $0\ne d\in V_{<i}$ and $\varphi\in\Phi_p$ with $\varphi(e_l)=0$ for $l\ge i$. There are $x,x'\in\mathcal P$ depending on $I(i)$ with $B^1_F(d)=F(x)$ and $B^1_H(\varphi)=F(x')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $g_\sigma$ is a bijection of $\Omega_0$ acting through the finite set $\{f_n:\sigma(n)\ne n\}$, so $g_\sigma\in\mathcal G$ (Definition~\ref{md:def:G}). As $(g_\sigma^{-1}\omega)_{f_n}=\omega_{f_{\sigma(n)}}$,
\[
 g_\sigma\cdot S_n=S_n\circ g_\sigma^{-1}=S_{\sigma(n)},\qquad g_\sigma\cdot S_d=S_{P_\sigma d}.
\]
$g_\sigma$ carries the coordinates in $I$ to those in $\sigma I$ and the coordinates outside $I$ to those outside $\sigma I$; so it maps the classes of $\pi_I$, resp.\ $\pi^I$, onto those of $\pi_{\sigma I}$, resp.\ $\pi^{\sigma I}$.

(2) By (D1), (D3) for $\iota=\mathrm{id}$ and (1),
\[
 g_\sigma\cdot B^\gamma_F(d)=\Gamma_\gamma(g_\sigma\cdot S_d)=\Gamma_\gamma(S_{P_\sigma d})=B^\gamma_F(P_\sigma d).
\]
For $\varphi$ choose $i$ with $\sigma(n)=n$ for $n\ge i$ and $\varphi(e_l)=0$ for $l\ge i$. Then $P_\sigma V_{<i}=V_{<i}$, $\sigma I(i)=I(i)$ and $(P_\sigma\varphi)(e_l)=\varphi(e_l)=0$ for $l\ge i$.

By (D5), $B^1_H(\varphi)=\eta(T)\boxplus\theta_{I(i)}$ with $T=(S_d)_{d\in V_{<i},\,\varphi(d)=0}$. By Lemma~\ref{ex:lem:basic}(2) and (1), $g_\sigma\cdot\eta(T)=\eta((S_{P_\sigma d})_{d\in V_{<i},\,\varphi(d)=0})$, the partition point of the family $T'=(S_{d'})_{d'\in V_{<i},\,(P_\sigma\varphi)(d')=0}$ reindexed by $d'=P_\sigma d$; a reindexing does not change the partition by the values, so $g_\sigma\cdot\eta(T)=\eta(T')$.

By (P1) and (1),
\[
 g_\sigma\cdot\theta_{I(i)}=F(g_\sigma x_{I(i)})=\theta_{I(i)},
\]
as $g_\sigma$ fixes $\bot$, $\top$ and $\pi^{I(i)}$. As $g_\sigma\cdot$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)), $g_\sigma\cdot B^1_H(\varphi)=\eta(T')\boxplus\theta_{I(i)}=B^1_H(P_\sigma\varphi)$ by (D5).

(3) Let $I=I(i)$. By (D3), (D4),
\[
 B^1_F(d)=\Gamma_1(S_d)=\eta(S_d)=F([\pi_{S_d}]),
\]
and $[\pi_{S_d}]$ depends on $I$, as $S_d$ does (Step~2 of the proof of Lemma~\ref{ex:lem:entropy}). By (D5), $B^1_H(\varphi)=\eta(T)\boxplus\theta_I$ with $T$ as in (2), depending on $I$; so $Y=\pi_T\ge\pi_I$. Let $z\in\mathcal P$ be $\bot$ on $(-\infty,-1]$, $Y\wedge\pi^I$ on $(-1,0]$ and $\top$ on $(0,\infty)$.

As $(Y\wedge\pi^I)\vee\pi_I=Y$ and $\pi_I\wedge\pi^I=\bot$ (proof of Lemma~\ref{md:lem:points}), $z$ depends on $I$, and in the notation of \S\ref{md:sss:fdata}
\[
 z^{1,I}(t)=\begin{cases}(\bot\vee\pi_I)\wedge\pi^I=\bot,&t\le0,\\ (Y\wedge\pi^I)\vee\pi_I=Y,&0<t\le1,\\ \top,&t>1,\end{cases}\qquad\text{i.e.}\quad z^{1,I}=[Y] .
\]
By (P5) with $\varrho=1$,
\[
 \eta(T)=F([Y])=F(1_I)\boxplus F(z)=\eta_I\boxplus F(z).
\]
By Lemma~\ref{fb:lem:fpair}(1), (4) (with $x=z$ and $x'=0$, which depends on $\varnothing$), $(\eta_I,\theta_I)$ is opposite and $F(z)$ is split by it; by Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4),
\[
 B^1_H(\varphi)=(F(z)\boxplus\eta_I)\boxplus\theta_I=F(z).
\]
Take $x=[\pi_{S_d}]$ and $x'=z$.
\end{proof}

For an injection $u:\N\to\N$, $0\ne d\in V$ and $\varphi\in\Phi_p$ put $y_d(u)=B^1_F(\hat ud)$ and $y_\varphi(u)=B^1_H(\varphi\check u)$, and let $\mathcal Y$ be the set of the maps $y_d$ and $y_\varphi$.

\begin{lemma}[Two embeddings of the points of weight one]\label{gr:lem:emb}
Let $\Sigma$ be a finite set, $q:\Sigma\to\N_{\ge1}$, and $s_\alpha$ $(\alpha\in\Sigma)$, $t_{\alpha,l}$ $(\alpha\in\Sigma,\ l<q_\alpha)$ injections $\N\to\N$ such that the images of the $s_\alpha$ are pairwise disjoint and the images of the $t_{\alpha,l}$ are pairwise disjoint.

There are a filtered space $\mathcal M_0$ over $K$ and morphisms $\phi,\psi:\mathcal M_0\to\mathfrak W$ preserving normalized length such that for all $\alpha\in\Sigma$ and $y\in\mathcal Y$ there is a point $x$ of $\mathcal M_0$ with
\[
 \phi_*x=y(s_\alpha),\qquad \psi_*x=q_\alpha^{-1/2}\cdot\mathop{\boxplus}_{l<q_\alpha}y(t_{\alpha,l}).
\]
\end{lemma}

\begin{proof}
Let $\mathcal R$ consist of $(0,0)$ and the pairs $(y(s_\alpha),q_\alpha^{-1/2}\cdot\boxplus_{l<q_\alpha}y(t_{\alpha,l}))$, $\alpha\in\Sigma$, $y\in\mathcal Y$. We check \eqref{gj:eq:joint} for $\mathfrak W'=\mathfrak W$.

Let $\rho,\kappa$ be finite, $(z_k,z'_k)\in\mathcal R$, $a_k\in\R$ $(k\in\rho)$ and $v\in K^{\kappa\times\rho}$; let $\rho_1\subseteq\rho$ be the set of $k$ with $(z_k,z'_k)=(y^{(k)}(s_{\alpha_k}),q_{\alpha_k}^{-1/2}\cdot\boxplus_ly^{(k)}(t_{\alpha_k,l}))$, $y^{(k)}\in\mathcal Y$, and $(z_k,z'_k)=(0,0)$ for $k\notin\rho_1$.

Choose $i$ such that $d\in V_{<i}$ and $\varphi(e_l)=0$ ($l\ge i$) for the vectors $d$ and forms $\varphi$ of the maps $y^{(k)}$. Put $I_\alpha=\{f_{s_\alpha(m)}:m<i\}$ and $I'_{\alpha,l}=\{f_{t_{\alpha,l}(m)}:m<i\}$, and choose transfers $\varrho_\alpha$ from $\mathrm{id}$ to $s_\alpha$ and $\varsigma_{\alpha,l}$ from $s_\alpha$ to $t_{\alpha,l}$ below $i$; then $\varrho_\alpha I(i)=I_\alpha$ and $\varsigma_{\alpha,l}I_\alpha=I'_{\alpha,l}$.

The sets $I_\alpha$ are pairwise disjoint, the sets $I'_{\alpha,l}$ are pairwise disjoint, and by Lemma~\ref{gr:lem:one}(1) $g_{\alpha,l}=g_{\varsigma_{\alpha,l}}$ satisfies $g_{\alpha,l}\pi_{I_\alpha}=\pi_{I'_{\alpha,l}}$, $g_{\alpha,l}\pi^{I_\alpha}=\pi^{I'_{\alpha,l}}$. So, for an enumeration of $\Sigma$, $\mathbf c=(I_\alpha,q_\alpha,g_{\alpha,l},I'_{\alpha,l})$ is a power datum (Definition~\ref{mp:def:pspace}).

Let $k\in\rho_1$, $y=y^{(k)}$, $\alpha=\alpha_k$. By \eqref{gr:eq:transfer} and Lemma~\ref{gr:lem:one}(2),
\[
 y(s_\alpha)=g_{\varrho_\alpha}\cdot y(\mathrm{id}),\qquad y(t_{\alpha,l})=g_{\alpha,l}\cdot y(s_\alpha).
\]
By Lemma~\ref{gr:lem:one}(3), $y(\mathrm{id})=F(x^\circ)$ with $x^\circ$ depending on $I(i)$; by Lemma~\ref{md:lem:points}(4) and Lemma~\ref{gr:lem:one}(1), $x_k=g_{\varrho_\alpha}x^\circ$ depends on $I_\alpha$ and $g_{\alpha,l}x_k$ on $I'_{\alpha,l}$, and by (P1), $y(s_\alpha)=F(x_k)$ and $y(t_{\alpha,l})=F(g_{\alpha,l}x_k)$.

By (P2) (the partial sums $\sum_{l\ge j}g_{\alpha,l}x_k$ depend on $\bigcup_{l\ge j}I'_{\alpha,l}$, Lemma~\ref{md:lem:points}(3)) and $F(0)=0$,
\[
 z'_k=q_\alpha^{-1/2}\cdot\mathop{\boxplus}_{l<q_\alpha}F(g_{\alpha,l}x_k)=F\Bigl(q_\alpha^{-1/2}\sum_{l<q_\alpha}g_{\alpha,l}x_k\Bigr)=F(\mathbf c(w_k)),\qquad z_k=F(x_k)=F\Bigl(\sum_\beta w_{k,\beta}\Bigr),
\]
with $w_{k,\beta}=x_k$ for $\beta=\alpha$ and $w_{k,\beta}=0$ otherwise ($0$ depends on $I_\beta$, $0+x=x$, $g0=0$, $\xi0=0$). For $k\notin\rho_1$ let $w_k=0$; then $z_k=z'_k=0=F(0)=F(\mathbf c(0))$. (P6) for $\mathbf c$, the matrix $v$, $w=(w_{k,\beta})$ and $a$ gives \eqref{gj:eq:joint}. Lemma~\ref{gj:lem:couple}(1) gives $\mathcal M_0$, $\phi$, $\psi$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dc:inp:rep}]
Let $j:\Sigma\to\N$ be injective, $j':\{(\alpha,l):\alpha\in\Sigma,\ l<q_\alpha\}\to\N$ injective, $s_\alpha(n)=2^{j(\alpha)}(2n+1)$ and $t_{\alpha,l}(n)=2^{j'(\alpha,l)}(2n+1)$; these injections satisfy the hypotheses of Lemma~\ref{gr:lem:emb} for $(\mathfrak W',F)$ and $D$. Let $\mathcal M_0,\phi,\psi$ be as there and $\mathcal K=\{(\phi_*x,\psi_*x):x\in\mathcal P(\mathcal M_0)\}$; by Lemma~\ref{gj:lem:couple}(2), $\mathcal K$ is pair interpolation closed.

Fix $\alpha$ and put $c=\sqrt{q_\alpha}$. Let $B^{(\alpha)}$ be the bundle of Proposition~\ref{gr:prop:comp} for $B$, $q=1$, $t_0=s_\alpha$, $c=1$, and $C^{(\alpha)}$ the bundle of Proposition~\ref{gr:prop:comp} for $B$, $q_\alpha$, $(t_{\alpha,l})_{l<q_\alpha}$ and $c$. As $1\circ r_c=1$, for $0\ne d\in V$ and $\varphi\in\Phi_p$,
\begin{gather*}
 \bigl(B^{(\alpha)1}_F(d),C^{(\alpha)1}_F(d)\bigr)=\Bigl(y_d(s_\alpha),q_\alpha^{-1/2}\cdot\mathop{\boxplus}_ly_d(t_{\alpha,l})\Bigr),\\
 \bigl(B^{(\alpha)1}_H(\varphi),C^{(\alpha)1}_H(\varphi)\bigr)=\Bigl(y_\varphi(s_\alpha),q_\alpha^{-1/2}\cdot\mathop{\boxplus}_ly_\varphi(t_{\alpha,l})\Bigr),
\end{gather*}
which lie in $\mathcal K$ by Lemma~\ref{gr:lem:emb}. Let $\gamma$ be a weight function, $a=s_\alpha(0)$ and $b_l=t_{\alpha,l}(0)$. By Proposition~\ref{gr:prop:pairgen},
\[
 \begin{gathered}
 (B^{(\alpha)\gamma}_F(e_0),C^{(\alpha)\gamma}_F(e_0))\in\mathcal K,\\
 (B^{(\alpha)\gamma}_H(e^*_0),C^{(\alpha)\gamma}_H(e^*_0))\in\mathcal K.
 \end{gathered}
\]
As $\hat s_\alpha e_0=e_a$, $e^*_0\check s_\alpha=e^*_a$, $\hat t_{\alpha,l}e_0=e_{b_l}$, and by (D3), $B^{(\alpha)\gamma}_F(e_0)=B^\gamma_F(e_a)=\Gamma_\gamma(S_a)$ and $C^{(\alpha)\gamma}_F(e_0)=q_\alpha^{-1/2}\cdot\boxplus_l\Gamma_{\gamma\circ r_c}(S_{b_l})$. So there are points $x^\circ_{\alpha,\gamma}$, $x''_{\alpha,\gamma}$ of $\mathcal M_0$ with
\begin{equation}\label{gr:eq:std}
 \phi_*x^\circ_{\alpha,\gamma}=\Gamma_\gamma(S_{s_\alpha(0)}),\qquad \psi_*x^\circ_{\alpha,\gamma}=q_\alpha^{-1/2}\cdot\mathop{\boxplus}_{l<q_\alpha}\Gamma_{\gamma\circ r_c}(S_{t_{\alpha,l}(0)}),\qquad \phi_*x''_{\alpha,\gamma}=B^\gamma_H(e^*_{s_\alpha(0)}).
\end{equation}

\emph{Opposite and split points.} Let $B=(\mathcal M,X,(X^\gamma,m),\phi_B)$, $\alpha,\beta\in\Sigma$, $\gamma,\gamma'$ weight functions, $a=s_\alpha(0)$, $b=s_\beta(0)$. By Lemma~\ref{gr:lem:cells} for $A=\{a,b\}$ and $\Gamma_0=\{\gamma,\gamma'\}$, $(X^\gamma_F(e_a),X^\gamma_H(e^*_a))$ is opposite and $X^{\gamma'}_F(e_b)$, $X^{\gamma'}_H(e^*_b)$ are split by it; by Lemma~\ref{gm:lem:split}(6) the same holds for their images under $\phi_{B*}$, i.e.\ for $\phi_*x^\circ_{\alpha,\gamma},\phi_*x''_{\alpha,\gamma}$ and $\phi_*x^\circ_{\beta,\gamma'},\phi_*x''_{\beta,\gamma'}$.

As $\phi_*$ is injective and commutes with $\boxplus$, $\phi_*(x^\circ_{\alpha,\gamma}\boxplus x''_{\alpha,\gamma})=0=\phi_*0$ gives $x^\circ_{\alpha,\gamma}\boxplus x''_{\alpha,\gamma}=0$, and Lemma~\ref{gm:lem:split}(6) for $\phi$ shows that $x^\circ_{\beta,\gamma'}$, $x''_{\beta,\gamma'}$ are split by $(x^\circ_{\alpha,\gamma},x''_{\alpha,\gamma})$.

\emph{Arbitrary digits.} The variables $S_{s_\alpha(0)}$ ($\alpha\in\Sigma$) depend on distinct single factors, so $(S_{s_\alpha(0)})_\alpha$ is jointly uniform and has the joint law of $E$; likewise $(S_{t_{\alpha,l}(0)})_{\alpha,l}$ and $E'$. By (H2) of Lemma~\ref{md:lem:hom} there are $h,h'\in\mathcal G$ with $h\cdot S_{s_\alpha(0)}=E_\alpha$ and $h'\cdot S_{t_{\alpha,l}(0)}=E'_{\alpha,l}$.

As $h,h'$ act on $\mathfrak W'$ by automorphisms preserving normalized length, $h\circ\phi$ and $h'\circ\psi$ are morphisms preserving normalized length, with $(h\circ\phi)_*x=h\cdot\phi_*x$, $(h'\circ\psi)_*x=h'\cdot\psi_*x$.

By \eqref{gr:eq:std}, (D1) and Lemma~\ref{rp:lem:inner}(6), the space $\mathcal M_0$, the morphisms $h\circ\phi$, $h'\circ\psi$ and the points $x_{\alpha,\gamma}=x^\circ_{\alpha,\gamma}$, $x'_{\alpha,\gamma}=x''_{\alpha,\gamma}$ have the asserted properties.
\end{proof}


\clearpage
\paperpart{Line systems and weight families}\label{part:weights}
\medskip\noindent We study the weights attached to a line and a hyperplane. The order on systems allows us to pass from weight families on chains to families compatible with the prescribed morphisms.

\section{Energies of line-hyperplane systems and equivariant morphisms}\label{sp:ss:split}
\sectionopening{We define the energy of a line-hyperplane system, the energy condition between two systems and the rounded weight of a weight function (Definition~\ref{sp:def:energy}), we prove the elementary properties of the rounded weight (Lemma~\ref{sp:lem:round}), and we prove that equivariant morphisms preserving normalized length carry line-hyperplane systems, splittings, energies, the energy condition, weight families and bundles to the same kind of objects (Lemma~\ref{sp:lem:push}). These notions are used in the proof of the existence of weight families (Proposition~\ref{wf:inp:exist}, proved in \S\ref{td:ss:exist}). We use the line-hyperplane systems, their midpoints, extremality and weight families (Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}), the projective interpolation at all points (Proposition~\ref{gm:prop:satproj}) and its transport along morphisms (Lemma~\ref{mp:lem:interp}), opposite and split points (\S\ref{gm:sss:model}) and the calculus of points (Lemmas~\ref{rp:lem:metric}, \ref{rp:lem:inner}). Throughout, $K=\overline\F_p$, and a \emph{$G_p$-space} is a filtered space $\mathcal M$ over $K$ with an action of $G_p$ by automorphisms preserving normalized length, acting on points by $(g\cdot y)_{\ge a}=g(y_{\ge a})$.}

\begin{definition}\label{sp:def:energy}
Let $X$, $P$ be line-hyperplane systems on a $G_p$-space $\mathcal M$, and $\gamma$ a weight function.
\begin{enumerate}
\item The \emph{energy} of $X$ is $S(X)=\bigl\|\mathcal I\bigl(\mathbb P^1(\F_p),X^\circ;\infty\bigr)\bigr\|$; so $X$ is extremal if and only if $S(X)=(p-1)\|X^\circ(\infty)\|$.
\item $(X,P)$ satisfies the \emph{energy condition} if $X$ is split by $P$, $P$ is extremal and
\[
 S(X)=\operatorname{dist}\bigl((p+1)\cdot X^\circ(\infty),\,2\cdot P^\circ(\infty)\bigr).
\]
\item Put $\lambda_p=\frac{p+1}2$. The \emph{rounded weight} of $\gamma$ is $r_\gamma:\R\to\R_{\ge0}$, $r_\gamma(\mu)=\mu\,p^{\lceil\log_p(\gamma(\mu)/\mu)\rceil}$ if $\mu>0$ and $\gamma(\mu)>0$, and $r_\gamma(\mu)=0$ otherwise. Put $\gamma^+=(r_\gamma-\lambda_p\gamma)_+$, $\gamma^-=(\lambda_p\gamma-r_\gamma)_+$ and, for a finite Borel measure $m$ on $\R$ with $m(\R\smallsetminus[1,p))=0$,
\[
 \mathcal E_m(\gamma)=\int2\bigl(\lambda_p\gamma-r_\gamma\bigr)^2\,dm .
\]
\end{enumerate}
\end{definition}

\begin{lemma}\label{sp:lem:round}
Let $\gamma$ be a weight function and $\mu\in[1,p)$.
\begin{enumerate}
\item For $t>0$ there is exactly one $n\in\Z$ with $t\le\mu p^n<pt$, namely $n=\lceil\log_p(t/\mu)\rceil$.
\item $r_\gamma$, $\gamma^+$, $\gamma^-$ are weight functions; $\gamma(\mu)\le r_\gamma(\mu)\le p\gamma(\mu)$, with $r_\gamma(\mu)<p\gamma(\mu)$ if $\gamma(\mu)>0$; and $r_\gamma(\mu)\in\{0\}\cup\mu p^{\Z}$.
\item $\gamma^+\gamma^-=0$, $\gamma^--\gamma^+=\lambda_p\gamma-r_\gamma$, $(\gamma^++\gamma^-)^2=(\lambda_p\gamma-r_\gamma)^2$, $(p+1)\gamma+2\gamma^+=2r_\gamma+2\gamma^-$, and $2\gamma^\pm\le(p+2)\,r_\gamma$ at $\mu$.
\item For $m$ as in Definition~\ref{sp:def:energy}(3), $\mathcal E_m(\gamma)=2\int(\gamma^++\gamma^-)^2\,dm<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $n\in\Z$, $t\le\mu p^n<pt$ is equivalent to $n-1<\log_p(t/\mu)\le n$, which holds for exactly one $n$, the ceiling of $\log_p(t/\mu)$.

(2) The set $\{\mu>0:\gamma(\mu)>0\}$ is Borel, and on it $\mu\mapsto\lceil\log_p(\gamma(\mu)/\mu)\rceil$ is a Borel function with values in $\Z$; so $r_\gamma$ is measurable, and $r_\gamma\ge0$. $\gamma(\mu)=0 \Longrightarrow r_\gamma(\mu)=0$. If $\gamma(\mu)>0$, (1) with $t=\gamma(\mu)$ gives $\gamma(\mu)\le r_\gamma(\mu)=\mu p^n<p\gamma(\mu)$.

So $r_\gamma\le p\gamma$ on $[1,p)$, and $r_\gamma$ is bounded on $[1,p)$; it is a weight function, and so are $\gamma^\pm$, being measurable, nonnegative and bounded on $[1,p)$ by $\lambda_p\gamma+r_\gamma$.

(3) For real $a$, $a_+a_-=0$, $a_+-a_-=a$ and $(a_++a_-)^2=a^2$; apply this to $a=\lambda_p\gamma(\mu)-r_\gamma(\mu)$, for which $a_+=\gamma^-(\mu)$, $a_-=\gamma^+(\mu)$. Then
\[
 (p+1)\gamma+2\gamma^+-2r_\gamma-2\gamma^-=2(\lambda_p\gamma-r_\gamma)-2(\gamma^--\gamma^+)=0.
\]
Finally $2\gamma^+\le2r_\gamma\le(p+2)r_\gamma$, and $2\gamma^-\le(p+1)\gamma\le(p+2)r_\gamma$ by (2).

(4) By (3) the integrands agree on $[1,p)$, whose complement is $m$-null; the integrand is bounded on $[1,p)$ by (2) and $m$ is finite.
\end{proof}

\begin{lemma}\label{sp:lem:push}
Let $\mathcal M$, $\mathcal M'$ be $G_p$-spaces and $\psi:\mathcal M\to\mathcal M'$ a morphism of filtered spaces preserving normalized length with $\psi(gA)=g\,\psi(A)$ for all $g\in G_p$, finite $\iota$ and $A\in\mathcal D(\iota)$. For a line-hyperplane system $X$ on $\mathcal M$ let $\psi_*X$ have the points $\psi_*X_F(d)$, $\psi_*X_H(\varphi)$.
\begin{enumerate}
\item $\psi_*(g\cdot y)=g\cdot\psi_*y$ for points $y$ and $g\in G_p$; $\psi_*X$ is a line-hyperplane system on $\mathcal M'$; $(\psi_*X)^\circ(s)=\psi_*X^\circ(s)$ for $s\in\mathbb P^1(\F_p)$; and $\psi_*X\equiv\psi_*Y$ if and only if $X\equiv Y$.
\item Points $x,x'$ are opposite if and only if $\psi_*x,\psi_*x'$ are; for opposite $x,x'$ a point $z$ is split by $(x,x')$ if and only if $\psi_*z$ is split by $(\psi_*x,\psi_*x')$. In particular $X$ is split by $Y$ if and only if $\psi_*X$ is split by $\psi_*Y$.
\item $S(\psi_*X)=S(X)$; $\psi_*X$ is extremal if and only if $X$ is; and $(\psi_*X,\psi_*P)$ satisfies the energy condition if and only if $(X,P)$ does.
\item If $(X^\gamma,m)$ is a weight family on $X$, then $(\psi_*X^\gamma,m)$ is a weight family on $\psi_*X$.
\item If $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ is a bundle over a filtered space $\mathfrak W$ and $\chi:\mathfrak W\to\mathfrak W'$ is a morphism of filtered spaces preserving normalized length, then $\chi_*B=(\mathcal M_0,X,(X^\gamma,m),\chi\circ\phi)$ is a bundle over $\mathfrak W'$ with $(\chi_*B)^\gamma_F(d)=\chi_*B^\gamma_F(d)$, $(\chi_*B)^\gamma_H(\varphi)=\chi_*B^\gamma_H(\varphi)$ and $m_{\chi_*B}=m_B$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{mp:lem:interp}(1), $\psi_*$ is an injective isometry commuting with $\boxplus$, $t\cdot$ and $0$, preserving $\langle\cdot,\cdot\rangle$ and laws; we use this without comment.

(1) $(\psi_*(g\cdot y))_{\ge a}=\psi(g(y_{\ge a}))=g(\psi(y_{\ge a}))=(g\cdot\psi_*y)_{\ge a}$. Hence (X1) for $X$ gives (X1) for $\psi_*X$. The identities (X2), (X4), (X5) are equalities of points or of pairings, preserved by $\psi_*$; in (X3), $\psi_*X_F(e_0)$ has the law of $X_F(e_0)$, hence mean $0$, and
\[
 \psi_*X_F(e_0)\boxplus\psi_*X_H(e_0^*)=\psi_*0=0.
\]
The midpoints: $\psi_*\bigl(\tfrac12\cdot(x\boxplus y)\bigr)=\tfrac12\cdot(\psi_*x\boxplus\psi_*y)$. The last assertion follows from the injectivity of $\psi_*$.

(2) By Lemma~\ref{gm:lem:split}(6), $\psi_*$ maps opposite pairs to opposite pairs, and for opposite $x,x'$, $\psi_*z$ is split by $(\psi_*x,\psi_*x')$ if and only if $z$ is split by $(x,x')$. Conversely, if $\psi_*x\boxplus\psi_*x'=\psi_*(x\boxplus x')=0$, then $x\boxplus x'=0$ by injectivity. The last assertion is the case of the four points $X_F(e_0),X_H(e_0^*),X_F(e_1),X_H(e_1^*)$ and the pair $(Y_F(e_0),Y_H(e_0^*))$.

(3) By (1) and Proposition~\ref{gm:prop:satproj}(2), $\mathcal I(\mathbb P^1(\F_p),\psi_*X^\circ;\infty)$ exists, so by Lemma~\ref{mp:lem:interp}(3) it equals $\psi_*\mathcal I(\mathbb P^1(\F_p),X^\circ;\infty)$, which has the same norm. Also $\|(\psi_*X)^\circ(\infty)\|=\|X^\circ(\infty)\|$ and
\[
 \operatorname{dist}\bigl((p+1)\cdot(\psi_*X)^\circ(\infty),2\cdot(\psi_*P)^\circ(\infty)\bigr)=\operatorname{dist}\bigl((p+1)\cdot X^\circ(\infty),2\cdot P^\circ(\infty)\bigr).
\]
With (2) this gives the assertions.

(4) $m$ is unchanged. (W1): $\psi_*X^\gamma$ is split by $\psi_*X^{\gamma'}$ by (2), and $\psi_*$ commutes with $\boxplus$. (W2): $\psi_*X^{c\gamma}\equiv\psi_*(c\cdot X^\gamma)=c\cdot\psi_*X^\gamma$. (W3): pairings are preserved. (W4): by (1). (W5): by (3).

(5) $\chi\circ\phi$ is a morphism preserving normalized length, and $(\chi\circ\phi)_*=\chi_*\circ\phi_*$ on points.
\end{proof}


\section{Existence of weight families}\label{wf:ss:exist}
\sectionopening{We state the existence of a weight family on every line-hyperplane system (Definitions~\ref{mp:def:lh} and~\ref{mp:def:wf}) as Proposition~\ref{wf:inp:exist}, and we derive from it the existence of bundles with prescribed points of weight $1$ (Corollary~\ref{wf:cor:bundle}). We first prove that $G_p$ acts transitively on the nonzero vectors and on the finite forms, so that equivalent systems coincide (Lemma~\ref{wf:lem:trans}), and we extend (W2), (W4) and the additivity in (W1) from $e_0$, $e_0^*$ to all vectors and finite forms, and (W3) to all vectors (Lemma~\ref{wf:lem:basic}). We use the calculus of points (Lemma~\ref{rp:lem:inner}), the morphisms preserving normalized length (Definition~\ref{c0:def:filtered}(3), Lemma~\ref{mp:lem:interp}(1)), the invariance of joint data and the universal space (Definition~\ref{mp:def:inv}, Proposition~\ref{mp:inp:universal}), and the notation $V$, $e_l$, $e_l^*$, $G_p$, finite forms, weight functions of \S\ref{mp:sss:defs}. Throughout, $K=\overline\F_p$, and $G_p$-spaces are as in \S\ref{sp:ss:split}: filtered spaces over $K$ with an action of $G_p$ by automorphisms preserving normalized length, acting on points by $(g\cdot y)_{\ge a}=g(y_{\ge a})$.}

\subsection{Equivalent systems and the identities at all vectors}\label{wf:sss:basic}
Using the notation of \S\ref{rp:sss:R3R5}, we prove that a family of points with the equivariance (X1) is determined by its points at $e_0$ and $e_0^*$, and we derive the identities (W1)--(W4) of a weight family at every vector and every finite form.

Let $\Phi_p$ be the set of finite linear forms on $V$. For $n\in\N$ put $V_{<n}=\sum_{l<n}\F_pe_l$ and $V_{\ge n}=\sum_{l\ge n}\F_pe_l$, so $V=V_{<n}\oplus V_{\ge n}$. For $g\in G_p$ and $\varphi\in\Phi_p$ we write $g\varphi=\varphi\circ g^{-1}$; then $g\varphi\in\Phi_p$, $(gh)\varphi=g(h\varphi)$, and $\varphi\mapsto g\varphi$ is a bijection of $\Phi_p$, as is $d\mapsto gd$ of $V\smallsetminus\{0\}$.

\begin{lemma}\label{wf:lem:trans}
\begin{enumerate}
\item For every $0\ne d\in V$ there is $g\in G_p$ with $ge_0=d$, and for every $\varphi\in\Phi_p$ there is $g\in G_p$ with $ge_0^*=\varphi$.
\item Let $\mathcal M$ be a $G_p$-space, $X$ a line-hyperplane system on $\mathcal M$, and $Y_F(d)$ ($0\ne d\in V$), $Y_H(\varphi)$ ($\varphi\in\Phi_p$) points of $\mathcal M$ with $g\cdot Y_F(d)=Y_F(gd)$ and $g\cdot Y_H(\varphi)=Y_H(g\varphi)$ for $g\in G_p$.

If $Y_F(e_0)=X_F(e_0)$ and $Y_H(e_0^*)=X_H(e_0^*)$, then $Y_F(d)=X_F(d)$ and $Y_H(\varphi)=X_H(\varphi)$ for all $d\ne0$ and $\varphi\in\Phi_p$. In particular, if $X\equiv Y$ for line-hyperplane systems $X,Y$, then all their points coincide.
\item For a line-hyperplane system $X$ and $c\ge0$, the points $c\cdot X_F(d)$, $c\cdot X_H(\varphi)$ satisfy the equivariance in (2); hence, if $X'\equiv c\cdot X$ for a line-hyperplane system $X'$, then $X'_F(d)=c\cdot X_F(d)$ and $X'_H(\varphi)=c\cdot X_H(\varphi)$ for all $d\ne0$, $\varphi\in\Phi_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $0\ne d\in V$ and choose $n\ge1$ with $d\in V_{<n}$. Complete $d$ to a basis $(f_0=d,f_1,\dots,f_{n-1})$ of $V_{<n}$ and let $g$ be the linear map with $ge_i=f_i$ ($i<n$) and $ge_l=e_l$ ($l\ge n$). It maps a basis of $V$ to a basis, so $g\in G_p$, and $ge_0=d$. Let $\varphi\in\Phi_p$ and choose $n\ge1$ with $\varphi(e_l)=0$ for $l\ge n$.

Then $\varphi|_{V_{\ge n}}=0$, and $\varphi\ne0$ gives $\varphi|_{V_{<n}}\ne0$. Choose $f_0\in V_{<n}$ with $\varphi(f_0)=1$ and a basis $(f_1,\dots,f_{n-1})$ of $\ker\varphi\cap V_{<n}$; then $(f_0,\dots,f_{n-1})$ is a basis of $V_{<n}$. Let $h\in G_p$ be given by $he_i=f_i$ ($i<n$), $he_l=e_l$ ($l\ge n$). Then $(\varphi\circ h)(e_i)=\delta_{i0}$ for all $i\in\N$, i.e.\ $\varphi\circ h=e_0^*$, and $g=h$ satisfies $ge_0^*=e_0^*\circ h^{-1}=\varphi$.

(2) Let $d\ne0$ and $g$ as in (1) with $ge_0=d$. By (X1) for $X$ and the hypothesis on $Y$,
\[
 Y_F(d)=g\cdot Y_F(e_0)=g\cdot X_F(e_0)=X_F(ge_0)=X_F(d) .
\]
Likewise $Y_H(\varphi)=g\cdot Y_H(e_0^*)=g\cdot X_H(e_0^*)=X_H(\varphi)$ for $g$ with $ge_0^*=\varphi$. If $X\equiv Y$, then $Y$ satisfies the hypothesis by (X1) for $Y$.

(3) Each $g\in G_p$ is a lattice automorphism of $\mathfrak L$ with $\lambda\circ g=\lambda$, so $g\cdot(c\cdot y)=c\cdot(g\cdot y)$ for points $y$ (Lemma~\ref{rp:lem:inner}(6)); with (X1) for $X$, $g\cdot(c\cdot X_F(d))=c\cdot X_F(gd)$ and $g\cdot(c\cdot X_H(\varphi))=c\cdot X_H(g\varphi)$. Apply (2) to $X'$ and $Y=c\cdot X$.
\end{proof}

\begin{lemma}\label{wf:lem:basic}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$. For weight functions $\gamma,\gamma'$, $c\ge0$, $0\ne d\in V$ and $\varphi\in\Phi_p$:
\begin{enumerate}
\item $X^{c\gamma}_F(d)=c\cdot X^\gamma_F(d)$, $X^{c\gamma}_H(\varphi)=c\cdot X^\gamma_H(\varphi)$, and $X^1_F(d)=X_F(d)$, $X^1_H(\varphi)=X_H(\varphi)$; for the zero function, $X^0_F(d)=X^0_H(\varphi)=0$;
\item $X^{\gamma+\gamma'}_F(d)=X^\gamma_F(d)\boxplus X^{\gamma'}_F(d)$ and $X^{\gamma+\gamma'}_H(\varphi)=X^\gamma_H(\varphi)\boxplus X^{\gamma'}_H(\varphi)$;
\item $\gamma\gamma'$ is $m$-integrable, and
\begin{gather*}
 \bigl\langle X^\gamma_F(d),X^{\gamma'}_F(d)\bigr\rangle=\int\gamma\gamma'\,dm,\qquad \bigl\|X^\gamma_F(d)\bigr\|^2=\int\gamma^2\,dm,\\
 \operatorname{dist}\bigl(X^\gamma_F(d),X^{\gamma'}_F(d)\bigr)^2=\int(\gamma-\gamma')^2\,dm ;
\end{gather*}
in particular $m(\R)=\|X_F(e_0)\|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (W2) and Lemma~\ref{wf:lem:trans}(3) for the system $X^\gamma$, and by (W4) and Lemma~\ref{wf:lem:trans}(2). The zero function is $0\cdot\gamma$ for every $\gamma$, and $0\cdot y=0$.

(2) Choose $g\in G_p$ with $ge_0=d$ (Lemma~\ref{wf:lem:trans}(1)). By (X1) for $X^{\gamma+\gamma'}$, $X^\gamma$, $X^{\gamma'}$, (W1), and $g\cdot(x\boxplus y)=g\cdot x\boxplus g\cdot y$ (Lemma~\ref{rp:lem:inner}(6)),
\[
 X^{\gamma+\gamma'}_F(d)=g\cdot\bigl(X^\gamma_F(e_0)\boxplus X^{\gamma'}_F(e_0)\bigr)=X^\gamma_F(d)\boxplus X^{\gamma'}_F(d) .
\]
The same argument with $g$ such that $ge_0^*=\varphi$ gives the identity for $X_H$.

(3) As $\gamma,\gamma'$ are bounded on $[1,p)$ and $m$ is finite with $m(\R\smallsetminus[1,p))=0$, $\gamma\gamma'$ is $m$-integrable. With $g$ as in (2), $g$ is an isometry of $\mathcal P(\mathcal M)$ fixing $0$ (Lemma~\ref{rp:lem:inner}(6)), so it preserves $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$ (Lemma~\ref{rp:lem:metric}(5)); hence, by (X1) and (W3),
\[
 \bigl\langle X^\gamma_F(d),X^{\gamma'}_F(d)\bigr\rangle=\bigl\langle X^\gamma_F(e_0),X^{\gamma'}_F(e_0)\bigr\rangle=\int\gamma\gamma'\,dm .
\]
The second identity is the case $\gamma'=\gamma$, and the third follows from $\operatorname{dist}(x,y)^2=\|x\|^2+\|y\|^2-2\langle x,y\rangle$. For $\gamma=1$, (1) gives
\[
 \|X_F(e_0)\|^2=\|X^1_F(e_0)\|^2=m(\R).
\]
\end{proof}

\subsection{Weight families and bundles}\label{wf:sss:exist}
Using the notation of \S\ref{mp:sss:calc}, we state the existence of weight families and derive the existence of a bundle with prescribed points of weight $1$ from it.

\begin{proposition}[Existence of weight families]\label{wf:inp:exist}
Let $\mathcal M$ be a $G_p$-space. Every line-hyperplane system on $\mathcal M$ has a weight family.
\end{proposition}
\begin{proof}Proved in \S\ref{td:ss:exist}.\end{proof}

\begin{corollary}\label{wf:cor:bundle}
Let $\mathfrak W$ be a filtered space over $K$, and let $F(d)$ ($d\in V$) and $H(\varphi)$ ($\varphi\in\Phi_p$) be points of $\mathfrak W$ such that
\begin{enumerate}
\item[(a)] $F(0)=0$, and the joint data of the family $(x_\tau)_{\tau\in T}$, $T=V\sqcup\Phi_p$, $x_d=F(d)$, $x_\varphi=H(\varphi)$, are invariant under $G_p$ acting on $T$ by $d\mapsto gd$, $\varphi\mapsto g\varphi$ (Definition~\ref{mp:def:inv});
\item[(b)] $F$, $H$ satisfy (X2)--(X5) of Definition~\ref{mp:def:lh} with $F$, $H$ in place of $X_F$, $X_H$.
\end{enumerate}
Then there is a bundle $B$ over $\mathfrak W$ (Definition~\ref{mp:def:wf}) with $B^1_F(d)=F(d)$ for $0\ne d\in V$ and $B^1_H(\varphi)=H(\varphi)$ for $\varphi\in\Phi_p$. Conversely, for every bundle $B$ over $\mathfrak W$, the points $F(d)=B^1_F(d)$ ($d\ne0$), $F(0)=0$, $H(\varphi)=B^1_H(\varphi)$ satisfy (a) and (b).
\end{corollary}

\begin{proof}
\emph{Existence.} The rules $d\mapsto gd$, $\varphi\mapsto g\varphi$ define an action of $G_p$ on $T$, and $o=0\in V$ satisfies $go=0$, $x_{go}=F(0)=0$ for all $g$. By (a) and Proposition~\ref{mp:inp:universal} there are a filtered space $\mathfrak W_0$ over $K$, a morphism $\phi:\mathfrak W_0\to\mathfrak W$ preserving normalized length, an action of $G_p$ on $\mathfrak W_0$ by automorphisms preserving normalized length (so $\mathfrak W_0$ is a $G_p$-space), and points $x^0_\tau$ of $\mathfrak W_0$ with
\[
 \phi_*x^0_\tau=x_\tau,\qquad g\cdot x^0_\tau=x^0_{g\tau}\qquad(g\in G_p,\ \tau\in T).
\]
Put $X_F(d)=x^0_d$ ($d\ne0$) and $X_H(\varphi)=x^0_\varphi$. By Lemma~\ref{mp:lem:interp}(1), $\phi_*$ is injective, commutes with $\boxplus$, $t\cdot$ and $0$, preserves $\langle\cdot,\cdot\rangle$ and laws. We check (X1)--(X5) for $X$. (X1) is the equivariance of $x^0$, since $gd\ne0$ for $d\ne0$. (X2): for $c\in\F_p^\times$, $\phi_*X_F(cd)=F(cd)=F(d)=\phi_*X_F(d)$, so $X_F(cd)=X_F(d)$; likewise $X_H(c\varphi)=X_H(\varphi)$. (X3): $\operatorname{law}(X_F(e_0))=\operatorname{law}(F(e_0))$ has mean $0$, and
\[
 \phi_*\bigl(X_F(e_0)\boxplus X_H(e_0^*)\bigr)=F(e_0)\boxplus H(e_0^*)=0=\phi_*0,
\]
so $X_F(e_0)\boxplus X_H(e_0^*)=0$. (X4): the three pairings of $X$ equal those of $F$, $H$, which vanish. (X5): $\phi_*$ maps both sides of each identity of (X5) for $X$ to the corresponding sides for $F$, $H$, which are equal; injectivity gives (X5) for $X$. So $X$ is a line-hyperplane system on $\mathfrak W_0$.

By Proposition~\ref{wf:inp:exist}, $X$ has a weight family $(X^\gamma,m)$, and $B=(\mathfrak W_0,X,(X^\gamma,m),\phi)$ is a bundle over $\mathfrak W$. By Lemma~\ref{wf:lem:basic}(1), $X^1_F(d)=X_F(d)$ and $X^1_H(\varphi)=X_H(\varphi)$; hence
\[
 B^1_F(d)=\phi_*x^0_d=F(d),\qquad B^1_H(\varphi)=\phi_*x^0_\varphi=H(\varphi).
\]

\emph{Converse.} Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$. By Lemma~\ref{wf:lem:basic}(1),
\[
 F(d)=\phi_*X_F(d),\qquad H(\varphi)=\phi_*X_H(\varphi).
\]
Since $\phi_*$ commutes with $\boxplus$, $t\cdot$, $0$ and preserves $\langle\cdot,\cdot\rangle$ and laws, (X2)--(X5) for $X$ give (b). For (a) put $y_d=X_F(d)$ ($d\ne0$), $y_0=0$ and $y_\varphi=X_H(\varphi)$; then $g\cdot y_\tau=y_{g\tau}$ by (X1) and $g\cdot0=0$, and $x_\tau=\phi_*y_\tau$.

For $g\in G_p$, finite $\iota,\kappa$, $t\in K^{\kappa\times\iota}$, $\tau\in T^\iota$ and $\alpha\in\R^\iota$, the maps $\phi$ and $g$ commute with sums and with images under matrices (Definition~\ref{c0:def:filtered}(3)), so
\[
 \lambda\Bigl(\sum_it_{\cdot i}(x_{g\tau_i})_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\phi\Bigl(g\Bigl(\sum_it_{\cdot i}(y_{\tau_i})_{\ge\alpha_i}\Bigr)\Bigr)\Bigr)=\lambda_0\Bigl(\sum_it_{\cdot i}(y_{\tau_i})_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}(x_{\tau_i})_{\ge\alpha_i}\Bigr),
\]
where $\lambda_0$ is the normalized length of $\mathcal M_0$, preserved by $g$ and by $\phi$.
\end{proof}


\section{Transvection jets of the realization functors}\label{jx:ss:real}
\sectionopening{We prove the existence of transvection jets for the realization functors (Proposition~\ref{rp:inp:realization}, Definition~\ref{cv:def:cert}(1)), with the jet structure of Theorem~\ref{jt:thm:jet}. The proof has three parts. Outside the nodes, the jet functional of an interpolating element with three nodes at its own fibre equals its squared norm (Proposition~\ref{jx:inp:taylor}, \S\ref{jy:sss:taylor}). For the identity matrix, a transvection jet is the image of the interpolating element $\mathfrak J(N_3,u)$ of a Gaussian model of the Frobenius block datum of (R7) (\S\ref{jx:sss:line}, \S\ref{jx:sss:one}). For a general nondegenerate matrix, transvection jets are limits of images of these jets under the transport maps of (R6) (\S\ref{jx:sss:general}). The result is Proposition~\ref{jx:prop:real} in \S\ref{jx:sss:real}.}

Throughout, $K=\overline\F_p$ with $p$ odd, $N_3=\{0,1,\infty\}\subseteq\mathbb P^1(\F_p)$, and for a filtered space $\mathcal M$ over $K$ we write $\mathfrak B(\mathcal M)=\mathcal P(\mathfrak A(\mathcal M))$ for the jet structure of Theorem~\ref{jt:thm:jet}, with the fibres $\xi(s)$, the jet functionals $J_s$, the degree $H$, the interpolating elements $\mathfrak J(N,u)$ of Theorem~\ref{j5:thm:JT4} and the maps $\xi\mapsto\xi\cdot\gamma$, $\varphi_\natural$ of Proposition~\ref{j2:prop:ops}.

By Lemma~\ref{jt:lem:transfer}, Lemma~\ref{rp:lem:metric} and Lemma~\ref{rp:lem:inner}(1)--(3), (5) hold in $\mathfrak B(\mathcal M)$, and $\mathfrak B(\mathcal M)$ is complete (Lemma~\ref{rp:lem:densecomplete}(2)).

\subsection{Two transport lemmas}\label{jx:sss:transport}
We prove that the projective interpolation with the nodes $N_3$ is equivariant under the exchange $s\mapsto1/s$ of $0$ and $\infty$ (Lemma~\ref{jx:lem:inv}; compare Lemma~\ref{gm:lem:interpcalc}(2) for $s\mapsto1-s$), and that the degree does not increase under the maps $\varphi_\natural$ (Lemma~\ref{jx:lem:push}). For $s\in\mathbb P^1(K)$ put $s^\ast=1/s$, with $0^\ast=\infty$ and $\infty^\ast=0$.

\begin{lemma}[Exchange of $0$ and $\infty$]\label{jx:lem:inv}
Let $a,b,c$ be points of a filtered space $\mathcal M$ over $K$ and $s\in\mathbb P^1(K)$. If $\mathcal I(a,b,c;s^\ast)$ exists, then $\mathcal I(c,b,a;s)$ exists and $\mathcal I(c,b,a;s)=\mathcal I(a,b,c;s^\ast)$.
\end{lemma}

\begin{proof}
Let $\sigma(f)(X,Y)=f(Y,X)$ on $S_n$; it permutes the monomials, $\sigma^2=1$, it acts coefficientwise on $P_n$, $\sigma(S'^{(n)})=S'^{(n)}$ for $S'\in\mathfrak L$, and $\sigma(hf)=\sigma(h)\sigma(f)$. For $v=(v_1:v_2)$, $l_v=v_2X-v_1Y$, so
\[
 \sigma(l_v)=v_2Y-v_1X=-l_{v^\ast},\qquad \operatorname{ev}_{(s_1,s_2)}\sigma(f)=f(s_2,s_1)=\operatorname{ev}_{(s_2,s_1)}f .
\]
Let $\mathfrak d=(N_3,z,r)$ be an interpolation datum and $\mathfrak d^\ast=(N_3,z^\ast,r)$ with $z^\ast_{v^\ast}=z_v$, i.e.\ $z^\ast_0=z_\infty$, $z^\ast_1=z_1$, $z^\ast_\infty=z_0$. Then
\[
 \sigma C^r_v(z_v)_n=\sum_{j\le n}(-l_{v^\ast})^j(z_{v,\ge r-j})^{(n-j)}=C^r_{v^\ast}(z_v)_n,\qquad \sigma A_n(\mathfrak d)=A_n(\mathfrak d^\ast),
\]
$\sigma(\pi_{N_3})=\prod_v(-l_{v^\ast})^{2r}=\pi_{N_3}$, and $\sigma(S_kA)=S_k\sigma(A)$ as $\sigma(X^iY^{k-i})=X^{k-i}Y^i$. Hence $\sigma B_n(\mathfrak d,d)=B_n(\mathfrak d^\ast,d)$ for all $n,d$, and
\[
 \operatorname{ev}_sB_n(\mathfrak d^\ast,d)=\operatorname{ev}_s\sigma B_n(\mathfrak d,d)=\operatorname{ev}_{s^\ast}B_n(\mathfrak d,d)\ \Longrightarrow\ I^\sharp(\mathfrak d^\ast;s)=I^\sharp(\mathfrak d;s^\ast)\qquad(s\in\mathbb P^1(K)),
\]
since a change of the representative of $s$ multiplies $\operatorname{ev}_s$ on $P_n$ by a nonzero scalar. As $\operatorname{Fr}^{-D}(s^\ast)=\operatorname{Fr}^{-D}(s)^\ast$, the sequences defining $\mathcal I(c,b,a;s)$ and $\mathcal I(a,b,c;s^\ast)$ in \S\ref{gm:sss:model} coincide term by term.
\end{proof}

\begin{lemma}[Degrees under morphisms]\label{jx:lem:push}
Let $\varphi:\mathcal M\to\mathcal M'$ be a morphism of filtered spaces over $K$ preserving normalized length. Then $H(\varphi_\natural\xi)\le H(\xi)$ for $\xi\in\mathfrak B(\mathcal M)$.
\end{lemma}

\begin{proof}
Let $x\in\mathfrak A(\mathcal M)$, $\varepsilon>0$, and $(f,\mathfrak b)$ a pair as in Definition~\ref{j2:def:deg} with $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon$ for all $s$. By the proof of Proposition~\ref{j2:prop:ops}(3), $(f,\varphi\mathfrak b)$ is such a pair for $\varphi_\natural x$, with $\mathrm d(\varphi(x(s)),(\varphi\mathfrak b)^{[f]}(s))=\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon$ and $\deg(\varphi\mathfrak b)=\deg(\mathfrak b)$.

Hence
\[
 I_{\varphi_\natural x}(\varepsilon)\le I_x(\varepsilon),\qquad \deg(\varphi_\natural x)\le\deg(x).
\]
As $(\varphi_\natural\xi)_{\ge a}=\varphi_\natural(\xi_{\ge a})$ (Proposition~\ref{j2:prop:ops}(4)),
\[
 H(\varphi_\natural\xi)=\int_\R\deg\bigl(\varphi_\natural(\xi_{\ge a})\bigr)\,da\le\int_\R\deg(\xi_{\ge a})\,da=H(\xi).\qedhere
\]
\end{proof}

\subsection{Jets of interpolating elements outside the nodes}\label{jy:sss:taylor}
We prove that for at most three nodes the jet functional of an interpolating element $\mathfrak J$ at a point $t$ outside the nodes, evaluated at the fibre $\mathfrak J(t)$, equals $\|\mathfrak J\|^2$ (Proposition~\ref{jx:inp:taylor}). The Taylor coefficients at $t$ of the forms in the modules $A_n(\mathfrak d)$ of a finite interpolation lie in the steps of the saturated interpolation at $t$ (Lemma~\ref{jy:lem:taylor}; compare Lemma~\ref{ia:lem:taylor}(1)).

Hence the jet spaces at $t$ of the systems $\mathfrak b^d(\mathfrak d)$ of Lemma~\ref{j5:lem:sys} meet the products of these steps in the largest possible length, and the bound of Proposition~\ref{j3:prop:Jsys}(4) is an identity (Lemma~\ref{jy:lem:steps}); integration over the steps gives the identity for the points $X(\mathfrak d)$ of Proposition~\ref{j5:prop:fin} (Lemma~\ref{jy:lem:fin}), and the Frobenius transport and the limit of Theorem~\ref{j5:thm:JT4} give it for $\mathfrak J(N,u)$.

Notation is that of \S\S\ref{gm:sss:sat}, \ref{j3:sss:jets} and~\ref{j5:sss:interp}: for an interpolation datum $\mathfrak d=(N,z,r)$ with $N\subseteq\mathbb P^1(K)$ we use the bases $(l_v,m_v)$ and the coordinates $c^v_j$ at $v\in N$, $\rho=|N|r$, $A_n=A_n(\mathfrak d)$, $B_n(d)=B_n(\mathfrak d,d)$, $\mathfrak b^d=\mathfrak b^d(\mathfrak d)$ and $v_d=\operatorname{val}(\mathfrak b^d)$, and for fixed $t\in\mathbb P^1(K)\smallsetminus N$ we write $F_d=F_d(\mathfrak d;t)$. By Lemma~\ref{j5:lem:sys}(1), (2) and Lemma~\ref{j2:lem:sys}(4), for $d,d'\in\Z$,
\begin{equation}\label{jy:eq:F}
 F_d=\operatorname{ev}_tA_d,\qquad F_d\subseteq F_{d+1},\qquad F_d=0\ (d<0),\qquad F_d\cap F_{d'}=F_{\min(d,d')},\qquad \lambda(F_d)=v_d .
\end{equation}

\begin{lemma}[Taylor coefficients outside the nodes]\label{jy:lem:taylor}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$ and $1\le|N|\le3$, $w_0\in N$, $t\in\mathbb P^1(K)\smallsetminus N$, and $\tau_i$ the coordinates of the chart $(\ell,m)=(l_t,l_{w_0})$ at $t$ (Definition~\ref{j3:def:jet}). Then
\[
 \tau_i(f)\in F_{n+i}\qquad(n\ge0,\ f\in A_n,\ i\ge0).
\]
\end{lemma}

\begin{proof}
As $t\ne w_0$, $l_{w_0}(t)\ne0$, so $(\ell,m)$ is a chart at $t$. Fix $u_0\in K^2\smallsetminus0$ representing $w_0$, and define $K$-linear maps $D_i:S_n\to S_{n-i}$ by
\[
 h(X+Tu_{0,1},\,Y+Tu_{0,2})=\sum_{i=0}^nT^iD_ih\qquad\text{in }K[X,Y,T]\qquad(h\in S_n),
\]
acting on $P_n$ coefficientwise ($D_i=0$ for $i>n$). The substitution is a ring homomorphism mapping a linear form $L$ to $L+L(u_0)T$. Hence, for a basis $(L,M)$ of $S_1$, $\beta=L(u_0)$, $\gamma=M(u_0)$ and $f=\sum_kc_k(f)L^kM^{n-k}\in P_n$ ($c_k(f)\in W$, $c_k(f)=0$ for $k>n$), the coordinates of $D_if$ in the basis $L^jM^{n-i-j}$ are, with $0^0=1$,
\begin{equation}\label{jy:eq:Di}
 c_j(D_if)=\sum_{a=0}^i\tbinom{j+a}a\tbinom{n-j-a}{i-a}\beta^a\gamma^{i-a}c_{j+a}(f).
\end{equation}
Let $f\in A_n$ and $0\le i\le n$; for $i>n$, $\tau_i(f)=0$.

\emph{At $t$.} For $(L,M)=(\ell,m)$, $\gamma=l_{w_0}(u_0)=0$ and $\alpha:=\beta=l_t(u_0)\ne0$, as $w_0\ne t$. By \eqref{j3:eq:tau} and \eqref{jy:eq:Di},
\[
 \operatorname{ev}_tD_if=m(t)^{n-i}\tau_0(D_if)=\alpha^im(t)^{n-i}\tau_i(f).
\]

\emph{At $w_0$.} For $(L,M)=(l_{w_0},m_{w_0})$, $\beta=0$, so $c^{w_0}_j(D_if)=\binom{n-j}i\gamma^ic^{w_0}_j(f)\in z_{w_0,\ge r-j}$, i.e.\ $D_if\in C^r_{w_0}(z_{w_0})_{n-i}$.

\emph{At $w\in N\smallsetminus\{w_0\}$.} For $(L,M)=(l_w,m_w)$, \eqref{jy:eq:Di} and $z_{w,\ge r-j-a}\subseteq z_{w,\ge r-j-i}$ $(a\le i)$ give $c^w_j(D_if)\in z_{w,\ge r-j-i}$. By \eqref{rp:eq:taylor} for $h=l_w^i$, $c^w_j(l_w^iD_if)=c^w_{j-i}(D_if)\in z_{w,\ge r-j}$ ($c^w_{j-i}=0$ for $j<i$), i.e.\ $l_w^iD_if\in C^r_w(z_w)_n$.

Put
\[
 \pi_0=\prod_{w\in N\smallsetminus\{w_0\}}l_w\in S_{|N|-1},\qquad g=\pi_0^iD_if\in P_{n+(|N|-2)i}.
\]
By Lemma~\ref{rp:lem:units} (in the form of \S\ref{gm:sss:sat}), $g\in C^r_v(z_v)_{n+(|N|-2)i}$ for every $v\in N$, i.e.\ $g\in A_{n+(|N|-2)i}$; and $\pi_0(t)\ne0$ as $t\notin N$. By \eqref{jy:eq:F} and $(|N|-2)i\le i$,
\[
 \tau_i(f)=\bigl(\alpha^im(t)^{n-i}\pi_0(t)^i\bigr)^{-1}\operatorname{ev}_tg\in\operatorname{ev}_tA_{n+(|N|-2)i}=F_{n+(|N|-2)i}\subseteq F_{n+i}.\qedhere
\]
\end{proof}

\begin{lemma}[Jet functionals of the systems at the fibre]\label{jy:lem:steps}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, $1\le|N|\le3$ and $r\ge1$, $t\in\mathbb P^1(K)\smallsetminus N$, $Y=I^\sharp(\mathfrak d;t)$ and $0\le d\le2\rho$. Then
\[
 J^{\mathfrak b^d}_t(Y)=\bigl\langle Y,\mathbf 1_{F_d}\bigr\rangle .
\]
\end{lemma}

\begin{proof}
Fix $w_0\in N$ and the chart $(\ell,m)=(l_t,l_{w_0})$ of Lemma~\ref{jy:lem:taylor}; by Lemma~\ref{j3:lem:phi}(1) and Proposition~\ref{j3:prop:Jsys}(1) we may compute $J^{\mathfrak b^d}_t$ with it. Put $q=2\rho$. The point $Y$ is $\rho$-integral with $Y_{\ge c}=F_{\rho-c}$ $(c\in\Z)$ (\S\ref{gm:sss:sat}, Lemma~\ref{gm:lem:satfib}(1)); so it is $\rho$-bounded, $\rho\ge1$, and $Y_{\ge a-i}=F_i$ for $a\in(\rho-1,\rho]$ and $i\in\Z$. By Proposition~\ref{j3:prop:Jsys}(2), (3), \eqref{j5:eq:intprod} and \eqref{jy:eq:F},
\begin{equation}\label{jy:eq:cR}
 J^{\mathfrak b^d}_t(Y)=\varphi_q\bigl(\mathfrak b^d,t;(F_i)_{i<q}\bigr)-\rho v_d,\qquad \bigl\langle Y,\mathbf 1_{F_d}\bigr\rangle=\sum_{k<q}\lambda(F_k\cap F_d)-\rho v_d .
\end{equation}
Let $J_q=J_q(\mathfrak b^d,t)$, $V=J_q\cap\prod_{i<q}F_i$ and $V_k=V\cap E_k$ $(k\le q)$, so $V_0=V$ and $V_q=0$. The kernel of $\pi_k$ on $V_k$ is $V_{k+1}$, so by Lemma~\ref{rp:lem:linalg}(1)
\[
 \varphi_q\bigl(\mathfrak b^d,t;(F_i)_{i<q}\bigr)=\lambda(V)=\sum_{k<q}\bigl(\lambda(V_k)-\lambda(V_{k+1})\bigr)=\sum_{k<q}\lambda(\pi_kV_k).
\]
We show $F_k\cap F_d\subseteq\pi_kV_k$ for $k<q$. Let $k'=\min(k,d)$, so $F_k\cap F_d=F_{k'}=\operatorname{ev}_tA_{k'}$ by \eqref{jy:eq:F}, and let $y\in F_{k'}$. As $cA_{k'}=A_{k'}$ $(c\in K^\times)$ and $\operatorname{ev}_t=m(t)^{k'}\tau_0$ on $P_{k'}$ \eqref{j3:eq:tau}, there is $g\in A_{k'}$ with $\tau_0(g)=y$. Put $n=k+d$ and $f=\ell^k\,m^{d-k'}g\in P_n$.

By Lemma~\ref{rp:lem:finint}(1) (for $N\subseteq\mathbb P^1(K)$, \S\ref{gm:sss:sat}), $m^{d-k'}g\in A_d$; as $\ell^k\in S_{n-d}$, Lemma~\ref{j5:lem:sys}(3) gives $f\in B_n(d)=\mathfrak b^d_{n+1}$, so $\tau_{<q}(f)\in J_q$. By \eqref{j3:eq:tau}, $\tau_j(f)=0$ $(j<k)$ and $\tau_{k+i}(f)=\tau_i(g)$ $(i\ge0)$; so $\tau_k(f)=y$, and by Lemma~\ref{jy:lem:taylor} and \eqref{jy:eq:F}, $\tau_{k+i}(f)\in F_{k'+i}\subseteq F_{k+i}$. Hence $\tau_{<q}(f)\in V_k$ and $\pi_k\tau_{<q}(f)=y$.

Therefore $\lambda(\pi_kV_k)\ge\lambda(F_k\cap F_d)$ for $k<q$, and by \eqref{jy:eq:cR}, $J^{\mathfrak b^d}_t(Y)\ge\langle Y,\mathbf 1_{F_d}\rangle$. The reverse inequality is Proposition~\ref{j3:prop:Jsys}(4), as $\mathfrak b^d(t)=F_d$ (Lemma~\ref{j5:lem:sys}(1)).
\end{proof}

\begin{lemma}[Finite interpolation at its fibres]\label{jy:lem:fin}
Let $N\subseteq\mathbb P^1(\F_p)$ with $1\le|N|\le3$, $\mathfrak d=(N,z,r)$ an interpolation datum with $r\ge1$, $X=X(\mathfrak d)$ the point of Proposition~\ref{j5:prop:fin}, and $t\in\mathbb P^1(K)\smallsetminus N$. Then $J_t(X(t),X)=\|X\|^2$.
\end{lemma}

\begin{proof}
Put $Y=X(t)=I^\sharp(\mathfrak d;t)$ (Proposition~\ref{j5:prop:fin}), a $\rho$-bounded point. Let $a\in\R$, $d=\rho-\lceil a\rceil$ and $x=X_{\ge a}=(\mathfrak b^d)^{[0]}$; then $x(t)=\mathfrak b^d(t)=F_d=Y_{\ge a}$. We claim
\[
 J_t(Y,x)=\bigl\langle Y,\mathbf 1_{Y_{\ge a}}\bigr\rangle .
\]
If $a>\rho$, then $x=0^\flat$ and $Y_{\ge a}=0$ (proof of Proposition~\ref{j5:prop:fin}), and both sides vanish by Proposition~\ref{j4:prop:lat}(4). If $a\le-\rho$, then $x=W^\flat$ and $Y_{\ge a}=W$, and Proposition~\ref{j4:prop:lat}(4) applies.

If $-\rho<a\le\rho$, then $0\le d<2\rho$, $\mathfrak b^d$ is regular (Lemma~\ref{j5:lem:sys}(4)), and Proposition~\ref{j4:prop:lat}(2) with $f=0$ and Lemma~\ref{jy:lem:steps} give $J_t(Y,x)=J^{\mathfrak b^d}_t(Y)=\langle Y,\mathbf 1_{F_d}\rangle$.

By Definition~\ref{j4:def:Jpt}(1), the claim, and Lemma~\ref{j4:lem:layer} in $\mathcal P(\mathcal M)$ for $(Y,\Xi)=(Y,Y)$, with $\mathbf 1_1=\mathbf 1_W$ and the remark after Definition~\ref{j3:def:Jsys},
\[
 J_t(Y,X)=\int_0^\infty\bigl\langle Y,\mathbf 1_{Y_{\ge a}}\bigr\rangle\,da+\int_{-\infty}^0\Bigl(\bigl\langle Y,\mathbf 1_{Y_{\ge a}}\bigr\rangle-\langle Y,\mathbf 1_W\rangle\Bigr)\,da=\langle Y,Y\rangle=\|Y\|^2 ,
\]
and $\|Y\|=\|X\|$ by Proposition~\ref{jt:prop:metric}(1).
\end{proof}

\begin{proposition}[Jet identity outside the nodes]\label{jx:inp:taylor}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$ with $1\le|N|\le3$, $u=(u_v)_{v\in N}$ points of $\mathcal M$ and $\mathfrak J=\mathfrak J(N,u)\in\mathfrak B(\mathcal M)$. Then $J_t(\mathfrak J(t),\mathfrak J)=\|\mathfrak J\|^2$ for $t\in\mathbb P^1(K)\smallsetminus N$.
\end{proposition}

\begin{proof}
Let $D\ge1$, and let $\mathfrak d_D$, $\Phi_D$ and $\mathfrak J_D=p^{-D}\cdot\Phi_D^{-1}(X_D)$, $X_D=X(\mathfrak d_D)$, be as in Theorem~\ref{j5:thm:JT4}; $\mathfrak d_D$ has the nodes $N$ and $r=Dp^D\ge1$. Put $t'=\operatorname{Fr}^{-D}(t)$; $t'\notin N$, as $\operatorname{Fr}$ fixes $N$.

By the proof of Lemma~\ref{j5:lem:int}(3), $\Phi_D$ commutes with $\vartheta\cdot{}$ $(\vartheta\ge0)$, preserves $\langle\cdot,\cdot\rangle$, and $J_s(p^D\cdot y,\Phi_D\xi)=p^DJ_{\operatorname{Fr}^D(s)}(y,\xi)$; by Lemma~\ref{j5:lem:int}(3), $\mathfrak J_D(t)=p^{-D}\cdot X_D(t')$.

So $X_D=p^D\cdot\Phi_D(\mathfrak J_D)$ and $X_D(t')=p^D\cdot\mathfrak J_D(t)$, and by (JS4) (Theorem~\ref{j4:thm:J}(2)), Lemma~\ref{jy:lem:fin} for $\mathfrak d_D$ at $t'$ and Lemma~\ref{rp:lem:inner}(1),
\[
 p^{2D}J_t\bigl(\mathfrak J_D(t),\mathfrak J_D\bigr)=p^DJ_{t'}\bigl(p^D\cdot\mathfrak J_D(t),\Phi_D\mathfrak J_D\bigr)=J_{t'}\bigl(X_D(t'),X_D\bigr)=\|X_D\|^2=p^{2D}\|\mathfrak J_D\|^2 .
\]
By Theorem~\ref{j5:thm:JT4}(2), $\mathfrak J_D\to\mathfrak J$. By Proposition~\ref{jt:prop:metric}(1), (2), $\|\mathfrak J(t)\|=\|\mathfrak J\|$ and $\operatorname{dist}(\mathfrak J_D(t),\mathfrak J(t))\le\operatorname{dist}(\mathfrak J_D,\mathfrak J)$; so by \eqref{j5:eq:joint}
\[
 \bigl|J_t(\mathfrak J_D(t),\mathfrak J_D)-J_t(\mathfrak J(t),\mathfrak J)\bigr|\le\bigl(\|\mathfrak J_D\|+\|\mathfrak J\|\bigr)\operatorname{dist}(\mathfrak J_D,\mathfrak J)\longrightarrow0 .
\]
Hence
\[
 J_t(\mathfrak J(t),\mathfrak J)=\lim_D\|\mathfrak J_D\|^2=\|\mathfrak J\|^2.
\]
For $N=N_3$, every $t\in K\smallsetminus\{0,1\}$ lies outside $N_3$.
\end{proof}


\subsection{The line jet of a Gaussian model}\label{jx:sss:line}
We fix a Gaussian model $X$ of level $m$ and variance $\kappa$ (Definition~\ref{gm:def:model}) on a filtered space $\Omega$ over $K$ with complete coordinate torus data (\S\ref{gm:sss:model}, Definition~\ref{rp:def:torus}), with Gaussian datum $\zeta$, and we compute the fibres of the interpolating element of the triple $(\zeta\langle e_0\rangle,\zeta Q(1),\zeta H_0(1))$ at $0$, $1$, $\infty$ and, up to $O(p^{-D})$, at $t\in K^\times$ (Lemma~\ref{jx:lem:line}); then we bound its degree and prove the jet inequality at every $t\in K$, using Proposition~\ref{jx:inp:taylor} (Lemma~\ref{jx:lem:linejet}).

By Theorems~\ref{gm:thm:J12} and~\ref{gm:thm:J3}, $\Omega$ has the interpolation properties, so Proposition~\ref{gm:prop:level0} and its proof apply to $X$ with $a=0$, $b=1$, and $X$ has the word congruence property (Theorem~\ref{gm:thm:wordprops}). Put $S=\{0,1\}$, $U=\zeta V_S$, $o=\zeta\langle e_0\rangle$, and
\[
 Q(q)=\langle e_0+qe_1\rangle+\langle pe_1\rangle,\qquad Q^\ast(q)=\langle e_1+qe_0\rangle+\langle pe_0\rangle\qquad(q\in R_m),\qquad y=\zeta Q(1),
\]
\[
 u=(u_0,u_1,u_\infty)=\bigl(o,\,y,\,\zeta H_0(1)\bigr),\qquad \Theta(s)=\mathcal I(N_3,u;s),\qquad \mathfrak J=\mathfrak J(N_3,u)\in\mathfrak B(\Omega).
\]
Let $h\in\Z$ with $2h\equiv1\pmod{p^{m+1}}$, $g_\circ=\gamma_{0,e_1}d_1(-1)\in\Gamma_m$ (so $g_\circ e_0=e_0+e_1$, $g_\circ e_1=-e_1$), $\tau^0_{D,t}$ the operators of the coordinate torus datum $\mathsf N_0$, and $U_D(x)$ the operators of \eqref{cm:eq:UD} for $X$ (level $m$). By the proof of Lemma~\ref{cm:lem:B3},
\begin{equation}\label{jx:eq:UD}
 U_D(x)=\prod_{r=0}^m\delta_{0,hp^re_1,D}\bigl(x_r^{p^{m-r}}\bigr)\,\delta_{0,-hp^re_1,D}\bigl(-x_r^{p^{m-r}}\bigr),\qquad U_D([s])=\delta_{0,he_1,D}\bigl(s^{p^m}\bigr)\,\delta_{0,-he_1,D}\bigl(-s^{p^m}\bigr),
\end{equation}
the second identity as $[s]_0=s$, $[s]_r=0$ for $r\ge1$, and $\delta_{\cdot}(0)=1$.

\begin{lemma}[Fibres of the line jet]\label{jx:lem:line}
In the setting above:
\begin{enumerate}
\item $\mathfrak J(s)=\Theta(s)$ for $s\in\mathbb P^1(K)$, and
\[
 \Theta(0)=\zeta Q(0)=o\boxplus\zeta\langle pe_1\rangle,\qquad \Theta(1)=y,\qquad \Theta(\infty)=\zeta Q^\ast(0)=\zeta\langle e_1\rangle\boxplus\zeta\langle pe_0\rangle ;
\]
\item $g_\circ\cdot\Theta(s)=\Theta(1-s)$ for $s\in K$, and $g_\circ\cdot\Theta(\infty)=\Theta(\infty)$;
\item there are $C\ge0$ and $D_0\in\N$ such that for all $D\ge D_0$ and $t\in K^\times$
\[
 \operatorname{dist}\Bigl(\Theta(t),\ U_D\bigl([t^{p^{-D-m}}]\bigr)\cdot o\boxplus\zeta\langle pe_1\rangle\Bigr)\le Cp^{-D}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first assertion is Theorem~\ref{j5:thm:JT4}(2). Let $\Pi(s)=\mathcal I(o,y,\zeta\langle e_1\rangle;s)$ and $\Pi^\ast(s)=\mathcal I(\zeta\langle e_1\rangle,y,o;s)$. By Step~1 of the proof of Proposition~\ref{gm:prop:level0}, $\Theta(s)$ is split by $(U,\zeta H_S)$ and $\Pi(s)=\Theta(s)\boxplus U$ for all $s$; by Step~2, $\Theta(1)=y$.

As $Q(0),Q^\ast(0)\subseteq V_S$, the points $\zeta Q(0)$, $\zeta Q^\ast(0)$ are split by $(U,\zeta H_S)$ (Lemma~\ref{gm:lem:fixcalc}(3)). The second identity of (G6) at $s=0$ for $g=1$ and for the element $g'\in\Gamma_m$ exchanging $e_0$ and $e_1$ ($M_g(q)=Q(q)$ for $g=1$, $M_{g'}(q)=Q^\ast(q)$, $M_{g'}(1)=Q(1)$ as $pe_1=p(e_0+e_1)-pe_0$) gives
\[
 \Pi(0)=U\boxplus\zeta Q(0),\qquad \Pi^\ast(0)=U\boxplus\zeta Q^\ast(0).
\]
By Lemma~\ref{jx:lem:inv}, $\Pi(\infty)=\Pi^\ast(0)$. Hence $\Theta(0)\boxplus U=\zeta Q(0)\boxplus U$ and $\Theta(\infty)\boxplus U=\zeta Q^\ast(0)\boxplus U$, and Lemma~\ref{gm:lem:split}(4) for the points $\Theta(0)$, $\zeta Q(0)$, $\Theta(\infty)$, $\zeta Q^\ast(0)$, all split by $(U,\zeta H_S)$, gives, as in Step~2 of the proof of Proposition~\ref{gm:prop:level0},
\[
 \Theta(0)=(\Theta(0)\boxplus U)\boxplus\zeta H_S=(\zeta Q(0)\boxplus U)\boxplus\zeta H_S=\zeta Q(0),\qquad \Theta(\infty)=(\zeta Q^\ast(0)\boxplus U)\boxplus\zeta H_S=\zeta Q^\ast(0).
\] As $\langle e_0\rangle\cap\langle pe_1\rangle=0=\langle e_1\rangle\cap\langle pe_0\rangle$, Lemma~\ref{gm:lem:datum}(1) gives the decompositions.

(2) The first identity is \eqref{gm:eq:invol}. By (G4), $g_\circ\cdot\zeta\langle e_1\rangle=\zeta\langle e_1\rangle$ and $g_\circ\cdot\zeta\langle pe_0\rangle=\zeta\langle p(e_0+e_1)\rangle$; as $g_\circ$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)), $\langle e_1\rangle\cap\langle p(e_0+e_1)\rangle=0$ and $\langle e_1\rangle+\langle p(e_0+e_1)\rangle=Q^\ast(0)$, Lemma~\ref{gm:lem:datum}(1) and (1) give
\[
 g_\circ\cdot\Theta(\infty)=\zeta\langle e_1\rangle\boxplus\zeta\langle p(e_0+e_1)\rangle=\zeta Q^\ast(0)=\Theta(\infty).
\]

(3) \emph{Word congruence.} Let $\iota=K^\times$, $A=K^\iota$, $\mathrm{id}\in A$ the element $\theta\mapsto\theta$, and let $\mathfrak w=((h,\mathrm{id}),(-h,-\mathrm{id}))$ and $\mathfrak w'=((1,\mathrm{id}))$ be $\iota$-words (\S\ref{gm:sss:witt}). As $[-\mathrm{id}]=-[\mathrm{id}]$ and $2h-1\in p^{m+1}\Z$,
\[
 \theta\bigl(\chi(\mathfrak w)-\chi(\mathfrak w')\bigr)=h[\mathrm{id}]-h[-\mathrm{id}]-[\mathrm{id}]=(2h-1)[\mathrm{id}]\in p^{m+1}\W(A),
\]
so $\chi(\mathfrak w)-\chi(\mathfrak w')\in I_A^{m+1}$ by Lemma~\ref{gm:lem:witt}(1). By the word congruence property there are $c_1,D_0$ such that $\omega_D(\mathfrak w)_\theta$ and $\omega_D(\mathfrak w')_\theta$ are $c_1p^{-D}$-close for $D\ge D_0$ and $\theta\in K^\times$. By \eqref{jx:eq:UD}, Lemma~\ref{gm:lem:digit}(3) (with $F=\langle e_0\rangle$, $\gamma_{0,e_1}\langle e_0\rangle=\langle e_0+e_1\rangle$),
\[
 \omega_D(\mathfrak w)_\theta=U_D\bigl([\theta^{p^{-m}}]\bigr)\cdot o,\qquad \omega_D(\mathfrak w')_\theta=\delta_{0,e_1,D}(\theta)\cdot o=(\tau^0_{D,\theta})^{-1}\cdot\zeta\langle e_0+e_1\rangle .
\]
\emph{Torus.} $\tau^0_{D,\theta}$ fixes $\zeta\langle pe_1\rangle$ (Lemma~\ref{gm:lem:coord}(1), $\langle pe_1\rangle\subseteq H_0(1)$) and commutes with $\boxplus$ (Lemma~\ref{cm:lem:boxorder}(2)); with $\langle e_0+e_1\rangle\cap\langle pe_1\rangle=0$ and Lemma~\ref{gm:lem:datum}(1),
\[
 \omega_D(\mathfrak w')_\theta\boxplus\zeta\langle pe_1\rangle=(\tau^0_{D,\theta})^{-1}\cdot\bigl(\zeta\langle e_0+e_1\rangle\boxplus\zeta\langle pe_1\rangle\bigr)=(\tau^0_{D,\theta})^{-1}\cdot y .
\]
\emph{Conclusion.} Let $t\in K^\times$, $D\ge D_0$ and $\theta=t^{p^{-D}}$, so $\theta^{p^D}=t$ and $\theta^{p^{-m}}=t^{p^{-D-m}}$. By \eqref{gm:eq:torint}, Lemma~\ref{rp:lem:inner}(4),(5) and the two displays,
\[
 \operatorname{dist}\bigl(\Theta(t),(\tau^0_{D,\theta})^{-1}\cdot y\bigr)\le3p^{-D},\qquad \operatorname{dist}\Bigl((\tau^0_{D,\theta})^{-1}\cdot y,\ U_D\bigl([t^{p^{-D-m}}]\bigr)\cdot o\boxplus\zeta\langle pe_1\rangle\Bigr)\le c_1p^{-D}.
\]
Take $C=3+c_1$.
\end{proof}

\begin{lemma}[The line jet]\label{jx:lem:linejet}
In the setting above:
\begin{enumerate}
\item $\|\mathfrak J\|^2=(2m+1)\kappa$, $\langle u_0,\Theta(0)\rangle+\langle u_\infty,\Theta(\infty)\rangle=\kappa$ and $H(\mathfrak J)\le\kappa$;
\item let $a\ne b$ in $K\smallsetminus\{0,1\}$ with $\langle\Theta(a),\Theta(b)\rangle\le\|\mathfrak J\|^2-\kappa$. Then $H(\mathfrak J)=\kappa$ and $\|\mathfrak J\|^2\le J_t(\mathfrak J(t),\mathfrak J)$ for every $t\in K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $Q(1)=\langle e_0+e_1\rangle\oplus\langle pe_1\rangle$ has $p^{2m+1}$ elements; by (JS1), Lemma~\ref{jx:lem:line}(1) and Lemma~\ref{gm:lem:datum}(2), $\|\mathfrak J\|^2=\|y\|^2=(2m+1)\kappa$. By (G2) with $\langle e_0\rangle\subseteq Q(0)$, and with $Q^\ast(0)\cap H_0(1)=\langle e_1\rangle$, $[Q^\ast(0):\langle e_1\rangle]=|\langle pe_0\rangle|=p^m$,
\[
 \langle u_0,\Theta(0)\rangle=\kappa\,\ell(\langle e_0\rangle)=(m+1)\kappa,\qquad \langle u_\infty,\Theta(\infty)\rangle=-\kappa\,\ell\bigl(Q^\ast(0),H_0(1)\bigr)=-m\kappa .
\]
By (JT4) (Proposition~\ref{jt:inp:jet}), $H(\mathfrak J)<\infty$ and $E_{N_3}(u;\mathfrak J)=\|\mathfrak J\|^2$; by (JT1), (JS1) and $\mathfrak J(1)=y=u_1$,
\[
 J_1(u_1,\mathfrak J)\le\|y\|^2=\|\mathfrak J\|^2.
\]
Hence
\begin{equation}\label{jx:eq:Hup}
 H(\mathfrak J)=J_0(u_0,\mathfrak J)+J_1(u_1,\mathfrak J)+J_\infty(u_\infty,\mathfrak J)-\|\mathfrak J\|^2\le\langle u_0,\Theta(0)\rangle+\langle u_\infty,\Theta(\infty)\rangle=\kappa .
\end{equation}

(2) \emph{Outside $\{0,1,\infty\}$.} For $t\in K\smallsetminus\{0,1\}$ the inequality is Proposition~\ref{jx:inp:taylor}.

\emph{The degree.} Let $x=\Theta(a)$, $x'=\Theta(b)$, $w=x\boxplus x'$. Let $g\in\mathrm{GL}_2(K)$, $g\cdot s=(bs+a)/(s+1)$, so $g\cdot0=a$, $g\cdot\infty=b$, and $\mathfrak J'=\mathfrak J\cdot g$. By (JT5), Proposition~\ref{j2:prop:H}(3) and Lemma~\ref{gj:lem:const}(1) for $\{0,\infty\}$,
\[
 J_a(x,\mathfrak J)+J_b(x',\mathfrak J)-H(\mathfrak J)=J_0(x,\mathfrak J')+J_\infty(x',\mathfrak J')-H(\mathfrak J')\le\langle\mathfrak J',w^\flat\rangle=\langle\mathfrak J,w^\flat\rangle,
\]
the last identity since $\xi\mapsto\xi\cdot g$ is an isometry fixing $0$ and $w^\flat\cdot g=w^\flat$ (Proposition~\ref{j2:prop:ops}(4), (JS1) and Proposition~\ref{jt:prop:metric}(6)). By (JS5) with \eqref{gj:eq:full}, (JT1) at $a$ and at $b$, Lemma~\ref{rp:lem:inner}(2),(3) and (JS1),
\[
 2\langle w^\flat,\mathfrak J\rangle\le J_a(w,\mathfrak J)+J_b(w,\mathfrak J)\le\langle w,x\rangle+\langle w,x'\rangle\le\|w\|^2=2\|\mathfrak J\|^2+2\langle x,x'\rangle .
\]
With $J_a(x,\mathfrak J),J_b(x',\mathfrak J)\ge\|\mathfrak J\|^2$ (Proposition~\ref{jx:inp:taylor}),
\[
 2\|\mathfrak J\|^2-H(\mathfrak J)\le\|\mathfrak J\|^2+\langle x,x'\rangle\ \Longrightarrow\ H(\mathfrak J)\ge\|\mathfrak J\|^2-\langle\Theta(a),\Theta(b)\rangle\ge\kappa ,
\]
and $H(\mathfrak J)=\kappa$ by (1).

\emph{At $1$.} By the identity in \eqref{jx:eq:Hup}, (JT1) at $0$ and $\infty$, and (1),
\[
 J_1(\mathfrak J(1),\mathfrak J)=\|\mathfrak J\|^2+H(\mathfrak J)-J_0(u_0,\mathfrak J)-J_\infty(u_\infty,\mathfrak J)\ge\|\mathfrak J\|^2+\kappa-\kappa .
\]

\emph{At $0$.} Let $g_1\in\mathrm{GL}_2(K)$, $g_1\cdot s=1-s$. By Proposition~\ref{j2:prop:ops}(4) and Lemma~\ref{jx:lem:line}(2), $(\mathfrak J\cdot g_1)(s)=\Theta(1-s)=g_\circ\cdot\Theta(s)=((g_\circ)_\natural\mathfrak J)(s)$ for $s\in K$, and both fibres at $\infty$ equal $\Theta(\infty)$; so $\mathfrak J\cdot g_1=(g_\circ)_\natural\mathfrak J$ (Proposition~\ref{jt:prop:metric}(6)). By (JT7) for the automorphism $g_\circ$, $g_\circ\cdot\Theta(0)=\Theta(1)$ and (JT5),
\[
 J_0(\mathfrak J(0),\mathfrak J)=J_0\bigl(g_\circ\cdot\Theta(0),(g_\circ)_\natural\mathfrak J\bigr)=J_0(\Theta(1),\mathfrak J\cdot g_1)=J_1(\mathfrak J(1),\mathfrak J)\ge\|\mathfrak J\|^2.\qedhere
\]
\end{proof}

\subsection{Transvection jets for the identity matrix}\label{jx:sss:one}
We construct transvection jets for the identity matrix from the Frobenius block data of (R7) (Proposition~\ref{jx:prop:one}). Let $\mathfrak W$ be a filtered space over $K$, $\mathcal F=\mathcal P(\mathfrak W)$, $\kappa>0$, and $(\zeta,\xi)$ a functor on $\mathfrak W$ (\S\ref{rp:sss:axioms}) satisfying (R2) at $\kappa$ and (R7) with block data satisfying (B) of (R7) and the identities and orthogonality required of a Frobenius block datum in (R1).

We use the notation of \S\ref{cv:sss:R4}: $T^{\alpha\gamma}_xM$, $e^{\alpha\gamma}_j$, $G_\kappa$; transvection jets are taken in $\mathfrak B(\mathfrak W)$.

Let $Z$ be jointly uniform indexed by $A$, $\alpha\ne\gamma$ in $A$, $j<n$ and $e=e^{\alpha\gamma}_j$. Let $M_2\in\W^{\{0,1\}\times A}$ have the covectors $e_\alpha$, $e_\gamma$, and $\varpi=\varpi^{(j)}$ as in (R5). Let $E=(Z_\alpha,Z_\gamma)$, indexed by $\{\ast\}\times\{0,1\}$; it is jointly uniform, and $E=LZ$ for the integer matrix $L$ with the covectors $e_\alpha$, $e_\gamma$.

By (R1) and (R7) for $\sigma=\{\ast\}$, $j_\ast=j$ and $E$, there are a Gaussian model $X$ of level $j$ and variance $\kappa$ on a filtered space $\Omega$ with complete coordinate torus data and Gaussian datum $\zeta_\ast$, $o=\zeta_\ast\langle e_0\rangle$, and a morphism $\phi:\Omega\to\mathfrak W$ preserving normalized length such that
\begin{equation}\label{jx:eq:block}
\begin{gathered}
 \phi_*\zeta_\ast\bigl(L_j(e_1)\bigr)=\zeta(Z_\gamma,\delta_{j-1})\quad(j\ge1),\\
 \forall z\in\W\ \exists c_z\ge0:\quad \operatorname{dist}\bigl(\phi_*(U_D(x)\cdot o),\xi(E,e_0+ze_1,\delta_j)\bigr)\le c_zp^{-D}
\end{gathered}
\end{equation}
for all large $D$ and all $x\in\W$ with $\operatorname{Fr}^{D+j}(x)=z$ (Lemma~\ref{rp:lem:inner}(4)). Here $L_j(e_1)=\langle pe_1\rangle$ in $V_j$, and $\langle pe_1\rangle=0$ if $j=0$. We apply \S\ref{jx:sss:line} to $X$ ($m=j$), with $\Theta$, $\mathfrak J$.

\begin{lemma}[Realized line]\label{jx:lem:real}
In this setting, for $x\in\W$ and $t\in K$:
\begin{enumerate}
\item $\xi(Z,T^{\alpha\gamma}_x1,e)=\xi(Z,T_xM_2,\varpi)=\xi(E,e_0+xe_1,\delta_j)\boxplus\phi_*\zeta_\ast\langle pe_1\rangle$;
\item $\xi(Z,T^{\alpha\gamma}_x1,e)=\xi(Z,T^{\alpha\gamma}_{[t]}1,e)$ if $x_0=t$;
\item $\phi_*\Theta(t)=\xi(Z,T^{\alpha\gamma}_{[t]}1,e)$;
\item $\langle\Theta(a),\Theta(b)\rangle=\|\mathfrak J\|^2-\kappa$ for $a\ne b$ in $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first identity is the restriction identity of (R2) along $\iota:\{0,1\}\to A$, $0\mapsto\alpha$, $1\mapsto\gamma$, as $(T^{\alpha\gamma}_x1)\circ\iota=T_xM_2$ and $e\circ\iota=\varpi$. By additivity, $\varpi=\delta_{(0,j)}+[j\ge1]\delta_{(1,j-1)}$.

The restriction identity to the covector $0$, $e_\alpha+xe_\gamma=(1,x)L$ and the pull identity give $\xi(Z,T_xM_2,\delta_{(0,j)})=\xi(Z,(1,x)L,\delta_j)=\xi(E,e_0+xe_1,\delta_j)$; for $j\ge1$, the restriction identity to the covector $1$, the pull identity for the covector $e_\gamma$, the base identity and \eqref{jx:eq:block} give
\[
 \xi(Z,T_xM_2,\delta_{(1,j-1)})=\xi(Z_\gamma,1,\delta_{j-1})=\zeta(Z_\gamma,\delta_{j-1})=\phi_*\zeta_\ast\langle pe_1\rangle .
\]
For $j=0$, $\phi_*\zeta_\ast\langle pe_1\rangle=\phi_*\zeta_\ast(0)=0$ and $y\boxplus0=y$ (Lemma~\ref{rp:lem:inner}(2)).

(2) $x-[t]\in p\W$, so $T^{\alpha\gamma}_x1=M'+p\chi\,e_\alpha M'_\gamma$ with $M'=T^{\alpha\gamma}_{[t]}1$, $\chi\in\W$. By Lemma~\ref{cv:lem:weights}(2), $e_\alpha^{\ge l+1}=e_\gamma^{\ge l}$, and the shear identity of (R2) with $i=1$ applies.

(3) For $t=0$: $U_D(0)=1$ and $\operatorname{Fr}^{D+j}(0)=0$, so \eqref{jx:eq:block} with $z=x=0$ gives $\phi_*o=\xi(E,e_0,\delta_j)$; by Lemma~\ref{jx:lem:line}(1), Lemma~\ref{rp:lem:inner}(6) and (1),
\[
 \phi_*\Theta(0)=\phi_*o\boxplus\phi_*\zeta_\ast\langle pe_1\rangle=\xi(Z,1,e).
\]
For $t\ne0$ and large $D$ let $x_D=[t^{p^{-D-j}}]$; then $\operatorname{Fr}^{D+j}(x_D)=[t]$. By Lemma~\ref{jx:lem:line}(3), Lemma~\ref{rp:lem:inner}(5),(6), \eqref{jx:eq:block} with $z=[t]$ and (1),
\begin{align*}
 \operatorname{dist}\bigl(\phi_*\Theta(t),\xi(Z,T^{\alpha\gamma}_{[t]}1,e)\bigr)&\le\operatorname{dist}\bigl(\Theta(t),U_D(x_D)\cdot o\boxplus\zeta_\ast\langle pe_1\rangle\bigr)\\
 &\quad+\operatorname{dist}\bigl(\phi_*(U_D(x_D)\cdot o),\xi(E,e_0+[t]e_1,\delta_j)\bigr)\le(C+c_{[t]})p^{-D}.
\end{align*}
Let $D\to\infty$.

(4) By (3) and Lemma~\ref{rp:lem:inner}(6), $\langle\Theta(a),\Theta(b)\rangle=\langle y_a,y_b\rangle$ with $y_s=\xi(Z,T_{[s]}M_2,\varpi)$ (by (1)). As $[a]-[b]\in\W^\times$, Lemma~\ref{rp:lem:tworow} gives $y_a\boxplus y_b=\tilde y$ with $\langle y_a,\tilde y\rangle=2\|y_a\|^2-\kappa$ and $\|\tilde y\|^2+4\|y_a\|^2-4\langle y_a,\tilde y\rangle=2\kappa$, so $\|\tilde y\|^2=4\|y_a\|^2-2\kappa$, $\|y_b\|=\|y_a\|$ (Lemma~\ref{rp:lem:tworow}(2) at $s=[b]$) and, by Lemma~\ref{rp:lem:inner}(3),
\[
 2\langle y_a,y_b\rangle=\|\tilde y\|^2-\|y_a\|^2-\|y_b\|^2=2\|y_a\|^2-2\kappa .
\]
Finally $\|y_a\|=\|\Theta(a)\|=\|\mathfrak J\|$ by (JS1).
\end{proof}

\begin{proposition}[Transvection jets for the identity matrix]\label{jx:prop:one}
Let $(\zeta,\xi)$ be as above. For $Z$ jointly uniform indexed by $A$, $\alpha\ne\gamma$ in $A$ and $j<n$, let $X$, $\Omega$, $\phi$ be given by (R1), (R7) for $E=(Z_\alpha,Z_\gamma)$ as in \eqref{jx:eq:block}, and $\mathfrak J$ the line jet of \S\ref{jx:sss:line} for $X$ ($m=j$). Then for every finite $F\subseteq K$, $\phi_\natural\mathfrak J$ is a transvection jet for $(Z,1,\alpha,\gamma,j,F)$ with $B_{\phi_\natural\mathfrak J}=\varnothing$.
\end{proposition}

\begin{proof}
Let $\eta=\phi_\natural\mathfrak J$ and $e=e^{\alpha\gamma}_j$. By Lemma~\ref{jx:lem:push}, Lemma~\ref{jx:lem:linejet}(1) and Lemma~\ref{cv:lem:weights}(1),
\[
 H(\eta)\le H(\mathfrak J)\le\kappa=c_\kappa(e_\alpha)-c_\kappa(e_\gamma).
\]
Let $t\in K$ and $x\in\W$ with $x_0=t$. By Proposition~\ref{j2:prop:ops}(4) and Lemma~\ref{jx:lem:real}(3),(2),
\[
 \eta(t)=\phi_*\Theta(t)=\xi(Z,T^{\alpha\gamma}_x1,e).
\]
By Lemma~\ref{jx:lem:real}(4), the hypothesis of Lemma~\ref{jx:lem:linejet}(2) holds for any $a\ne b$ in $K\smallsetminus\{0,1\}$. By (JT7), Lemma~\ref{jx:lem:linejet}(2), Proposition~\ref{j2:prop:ops}(4) and (JS1),
\[
 J_t(\eta(t),\eta)=J_t(\Theta(t),\mathfrak J)\ge\|\mathfrak J\|^2=\|\eta\|^2=\|\eta(0)\|^2=\|\xi(Z,1,e)\|^2,
\]
as $T^{\alpha\gamma}_{[0]}1=1$.
\end{proof}

\subsection{Transvection jets for general matrices}\label{jx:sss:general}
We pass from the identity matrix to every nondegenerate matrix by the transport (R6) and a limit in $\mathfrak B(\mathfrak W)$ (Proposition~\ref{jx:prop:general}). The limit exists by a midpoint estimate deduced from (JS6), (JT1) and the jet inequalities at a growing set of points. We use the resulting formula in \S\ref{jx:sss:real}.

\begin{proposition}[Transvection jets for general matrices]\label{jx:prop:general}
Let $\mathfrak W$ be a filtered space over $K$, $\kappa>0$, and $(\zeta,\xi)$ a functor on $\mathfrak W$ satisfying (R2) and (R6) at $\kappa$ such that transvection jets in $\mathfrak B(\mathfrak W)$ exist for all $(E,1,\alpha,\gamma,j,F)$, $E$ jointly uniform. Then $\xi$ has transvection jets in $\mathfrak B(\mathfrak W)$ at $\kappa$, and they can be chosen with $B_\eta=\varnothing$.
\end{proposition}

\begin{proof}
Let $Z$ be jointly uniform indexed by $A$, $w\in\W^{\sigma\times A}$ nondegenerate, $\alpha\ne\gamma$ in $\sigma$, $j<n$, $e=e^{\alpha\gamma}_j$, and $F\subseteq K$ finite. For $t\in K$ put $z(t)=\xi(Z,T^{\alpha\gamma}_{[t]}w,e)$. As in Lemma~\ref{jx:lem:real}(2), $\xi(Z,T^{\alpha\gamma}_xw,e)=z(t)$ for $x_0=t$. By the Gram identity and Lemma~\ref{cv:lem:weights}(1), for every jointly uniform $Z'$ and nondegenerate $M'$,
\begin{equation}\label{jx:eq:r}
 \|\xi(Z',M',e)\|^2=eGe=(2j+1)\kappa=:r^2>0 .
\end{equation}
\emph{Approximations.} Enumerate $K=\{q_0,q_1,\dots\}$ and let $T_k=\{q_0,\dots,q_k\}$, $\varepsilon_k=2^{-k}$. Apply (R6) to $Z$, $w$ and the matrices $L_t=T^{\alpha\gamma}_{[t]}1\in\W^{\sigma\times\sigma}$ ($t\in T_k$) with the weight $e$; note $L_tw=T^{\alpha\gamma}_{[t]}w$. This gives $E_k$ and a morphism $\psi_k$ of $\mathfrak W$ preserving normalized length with
\[
 \operatorname{dist}\bigl(\psi_{k*}\xi(E_k,L_t,e),z(t)\bigr)\le\varepsilon_k\qquad(t\in T_k)
\]
(Lemma~\ref{rp:lem:inner}(4)). Let $\eta^0_k$ be a transvection jet for $(E_k,1,\alpha,\gamma,j,T_k)$ and $\eta_k=\psi_{k\natural}\eta^0_k$. By Lemma~\ref{jx:lem:push}, Proposition~\ref{j2:prop:ops}(4), (JT7) and \eqref{jx:eq:r}: $H(\eta_k)\le\kappa$, $\|\eta_k\|=r$, and for $t\in T_k$, as $t\notin B_{\eta^0_k}$, $\eta_k(t)=\psi_{k*}\xi(E_k,L_t,e)$ and
\[
 J_t(\eta_k(t),\eta_k)=J_t(\eta^0_k(t),\eta^0_k)\ge r^2.
\]
By (JS5),
\begin{equation}\label{jx:eq:node}
 \operatorname{dist}(\eta_k(t),z(t))\le\varepsilon_k,\qquad J_t(z(t),\eta_k)\ge J_t(\eta_k(t),\eta_k)-\varepsilon_kr\ge r^2-\varepsilon_kr\qquad(t\in T_k).
\end{equation}
\emph{Cauchy property.} Let $k\le l$ and $n_k=|T_k|=k+1$. As $T_k\subseteq T_l$ and $\varepsilon_l\le\varepsilon_k$, \eqref{jx:eq:node} holds for $\eta_k$ and $\eta_l$ at $t\in T_k$, so $E_{T_k}(z;\eta_i)\ge n_k(r^2-\varepsilon_kr)-\kappa$ for $i=k,l$. By (JS6), (JT1), the Cauchy--Schwarz inequality \eqref{gi:eq:CS}, (JS1), \eqref{jx:eq:r} and $H\ge0$,
\[
 2n_k(r^2-\varepsilon_kr)-2\kappa\le E_{T_k}(z;\eta_k\boxplus\eta_l)\le\sum_{t\in T_k}\bigl\langle z(t),(\eta_k\boxplus\eta_l)(t)\bigr\rangle\le n_kr\,\|\eta_k\boxplus\eta_l\|,
\]
i.e.\ $\|\eta_k\boxplus\eta_l\|\ge2r-\delta_k$ with $\delta_k=2\varepsilon_k+2\kappa/(n_kr)$. By Lemma~\ref{rp:lem:inner}(3) in $\mathfrak B(\mathfrak W)$ and $\|\eta_k\|=\|\eta_l\|=r$,
\[
 \operatorname{dist}(\eta_k,\eta_l)^2=2\|\eta_k\|^2+2\|\eta_l\|^2-\|\eta_k\boxplus\eta_l\|^2\le4r^2-\max(2r-\delta_k,0)^2\le4r\delta_k\longrightarrow0 .
\]
\emph{The limit.} Let $\eta=\lim_k\eta_k$ in $\mathfrak B(\mathfrak W)$. By (JT3),
\[
 H(\eta)\le\liminf_kH(\eta_k)\le\kappa=c_\kappa(e_\alpha)-c_\kappa(e_\gamma).
\]
Let $t\in K$; then $t\in T_k$ for large $k$, and by Proposition~\ref{jt:prop:metric}(2) and \eqref{jx:eq:node},
\[
 \operatorname{dist}(\eta(t),z(t))\le\operatorname{dist}(\eta,\eta_k)+\varepsilon_k\longrightarrow0,
\]
so $\eta(t)=z(t)=\xi(Z,T^{\alpha\gamma}_xw,e)$ for all $x$ with $x_0=t$. By \eqref{j5:eq:joint}, \eqref{jx:eq:node} and \eqref{jx:eq:r},
\[
 J_t(\eta(t),\eta)=J_t(z(t),\eta)\ge J_t(z(t),\eta_k)-r\operatorname{dist}(\eta_k,\eta)\ge r^2-\varepsilon_kr-r\operatorname{dist}(\eta_k,\eta)\longrightarrow r^2=\|\xi(Z,w,e)\|^2 .
\]
So $\eta$ is a transvection jet for $(Z,w,\alpha,\gamma,j,F)$ with $B_\eta=\varnothing$.
\end{proof}

\subsection{The realization functors}\label{jx:sss:real}
We prove Proposition~\ref{rp:inp:realization} (Proposition~\ref{jx:prop:real}).

\begin{proposition}[Transvection jets of the realization functors]\label{jx:prop:real}
For every $(P,\tau)\in\mathcal S$ there are a realizing model $(\Omega_P,X_P,\varphi_P)$ at $(P,\tau)$ (Definition~\ref{rp:def:data}) and a jet structure $\mathfrak B_P$ on $\mathfrak W_P$ (Definition~\ref{cv:def:jet}) such that the functor $\xi_P=\phi_{P*}\xi'_P$ has transvection jets in $\mathfrak B_P$ at $\kappa=\sigma^2$ (Definition~\ref{cv:def:cert}(1)).
\end{proposition}

\begin{proof}
Let $(P,\tau)\in\mathcal S$. By Proposition~\ref{rp:prop:data}(1) (which uses the realization propositions of Definition~\ref{rp:def:inputs}, i.e.\ Propositions~\ref{mp:inp:datum} and~\ref{pl:inp:int} at $(P,\tau)$) there is a realizing model $(\Omega_P,X_P,\varphi_P)$; let $\mathfrak B_P=\mathfrak B(\mathfrak W_P)$, a jet structure on $\mathfrak W_P$ by Theorem~\ref{jt:thm:jet}.

The proof of Proposition~\ref{rp:prop:realization} up to the appeal to Proposition~\ref{rp:inp:realization} uses only Proposition~\ref{rp:prop:data}(2)--(4) for the realizing model, so it applies to $(\Omega_P,X_P,\varphi_P)$: $(\zeta_P,\xi_P)$ satisfies (R1) with $\kappa=\sigma^2>0$, (R2) and (R6), and (R7) with the block data $(\Omega_\beta,\phi_P\circ\phi_\beta,\zeta_\beta)$, which satisfy (B) of (R7) and the identities and orthogonality of a Frobenius block datum (Lemma~\ref{rp:lem:core}(3)).

By Proposition~\ref{jx:prop:one}, transvection jets in $\mathfrak B_P$ exist for all $(E,1,\alpha,\gamma,j,F)$, and Proposition~\ref{jx:prop:general} gives them for all $(Z,M,\alpha,\gamma,j,F)$.
\end{proof}

\section{The line identity for projective lines of points}\label{li:ss:line}
\sectionopening{We prove the line identity (Theorem~\ref{li:thm:line}): on a projective line of points $L$, the projective interpolation of the tuple $(\omega_v\cdot L(v)\boxplus y_v)_{v\in C}$, with points $y_v$ split by the three pairs $(L(0),L(1))$, $(L(0),L(\infty))$, $(L(1),L(\infty))$, is $\delta_C(\omega)\cdot L(\beta_{C,\omega}(s))\boxplus\mathcal I(C,y;s)$, with the total weight $\delta_C(\omega)$ and the barycentre map $\beta_{C,\omega}$ of Definition~\ref{li:def:weight}. The proof reduces the identity, through an approximation calculus (Lemma~\ref{li:lem:calc}), to the identity for lines with atomless laws (Proposition~\ref{li:inp:atomless}, proved from a doubling step in a doubled space, Proposition~\ref{lj:inp:double}, by a limit of towers of filtered spaces; the identity (PL2) for the doubled line comes from the jet structure of Theorem~\ref{jt:thm:jet}) and, for those, to the lines of exact models with an action of $\operatorname{SL}_2(K)$ (Proposition~\ref{li:inp:model}, from their construction, Proposition~\ref{lk:inp:construct}, proved in \S\ref{lo:sss:construct} with the presentation of $\operatorname{SL}_2(K)$, Proposition~\ref{lo:inp:pres}, and the line property of exact models, Proposition~\ref{lk:inp:exact}, which we prove from an identity for even integral weights on bounded exact models, Proposition~\ref{ll:inp:int}, and a reduction to bounded exact models through quotients, Proposition~\ref{ll:inp:quot}); the total weight and the barycentre map are limits of an extremal problem for pairs of polynomials (Proposition~\ref{li:inp:weight}), proved by a comparison of two coprime pairs (Lemma~\ref{lj:lem:pair}) and expansion by Frobenius (Lemma~\ref{lj:lem:scale}), and we prove their homogeneity (Lemma~\ref{li:lem:hom}). We use the points of \S\ref{rp:sss:points}, the calculus of points (Proposition~\ref{rp:prop:points}, Lemma~\ref{rp:lem:inner}), opposite and split points (\S\ref{gm:sss:model}, Lemma~\ref{gm:lem:split}), the projective interpolation $\mathcal I(N,u;s)$ for $N\subseteq\mathbb P^1(\F_p)$ and $s\in\mathbb P^1(K)$ (Proposition~\ref{gm:prop:satproj}), and the morphisms preserving normalized length (Lemma~\ref{mp:lem:interp}). Throughout, $p$ is a prime, $K=\overline\F_p$, and $\mathbb P^1(\F_p)\subseteq\mathbb P^1(K)$; from \S\ref{li:sss:line} on, $p$ is odd, as the projective interpolation of Proposition~\ref{gm:prop:satproj} and the jet structure of Theorem~\ref{jt:thm:jet} are constructed for odd $p$.}

\subsection{Total weight and barycentre map}\label{li:sss:weight}
We define the extremal problem for coprime pairs of polynomials, prove that its normalized maxima converge and that the maps of optimal pairs are eventually constant (Proposition~\ref{li:inp:weight}), define the total weight $\delta_N(\omega)$ and the barycentre map $\beta_{N,\omega}$, and prove their homogeneity under $\omega\mapsto p\,\omega$ (Lemma~\ref{li:lem:hom}). The homogeneity relation enters the calculation in \S\ref{li:sss:line}.

Let $N\subseteq\mathbb P^1(\F_p)$ be finite. For $f,g\in\F_p[X]$ put $D(f,g)=\max(\deg f,\deg g)$ (with $\deg0=0$) and, for $v\in\mathbb P^1(\F_p)$,
\[
 h_v(f,g)=\begin{cases}g-vf,&v\in\F_p,\\ f,&v=\infty,\end{cases}\qquad
 m_v(f,g)=\begin{cases}\operatorname{ord}_{X=v}h_v(f,g),&v\in\F_p,\\ D(f,g)-\deg f,&v=\infty,\end{cases}
\]
for $h_v(f,g)\ne0$. For integers $a=(a_v)_{v\in N}\in\N^N$ put
\[
 t^a_v(f,g)=\begin{cases}a_v,&h_v(f,g)=0,\\ \min\bigl(a_v,\,2m_v(f,g)-a_v\bigr),&h_v(f,g)\ne0,\end{cases}\qquad
 \sigma_a(f,g)=\sum_{v\in N}t^a_v(f,g)-2D(f,g)\in\Z .
\]
A pair $(f,g)$ is \emph{coprime} if $uf+u'g=1$ for some $u,u'\in\F_p[X]$; it is \emph{optimal for $a$} if it is coprime and $\sigma_a(f',g')\le\sigma_a(f,g)$ for every coprime pair $(f',g')$. The \emph{map} of a coprime pair is $\beta_{f,g}:\mathbb P^1(\F_p)\to\mathbb P^1(\F_p)$,
\[
 \beta_{f,g}(c)=[f(c):g(c)]\quad(c\in\F_p),\qquad \beta_{f,g}(\infty)=[f_D:g_D],\qquad D=D(f,g),
\]
where $f_D,g_D$ are the coefficients of $X^D$ and $[x:y]=\infty$ if $x=0$, $[x:y]=y/x$ if $x\ne0$. For $\omega:N\to[0,\infty)$ and $e\in\N$ let $a^{(e)}(\omega)\in\N^N$,
\begin{equation}\label{li:eq:ae}
 a^{(e)}(\omega)_v=2\bigl\lfloor p^e\omega_v/2\bigr\rfloor\qquad(v\in N).
\end{equation}

\begin{lemma}[Optimal pairs]\label{li:lem:opt}
Let $a\in\N^N$. Then $\sigma_a(f,g)\le\sum_{v\in N}a_v$ for all $f,g$, and there is an optimal pair for $a$. In particular $\sigma^*_a:=\max\{\sigma_a(f,g):(f,g)\text{ coprime}\}$ exists.
\end{lemma}

\begin{proof}
$t^a_v(f,g)\le a_v$ in both cases, and $D(f,g)\ge0$; so $\sigma_a(f,g)\le\sum_va_v$. The pair $(1,0)$ is coprime ($1\cdot1+0\cdot0=1$). So $\{\sigma_a(f,g):(f,g)\text{ coprime}\}$ is a nonempty set of integers bounded above, and it has a largest element, attained by an optimal pair.
\end{proof}

For $f,g\in\F_p[X]$, $c\in\F_p^\times$ and $q=p^j$ ($j\in\N$) we use: $(cf,cg)$ has the same $h_v$ up to the factor $c$, the same $D$, $m_v$, $t^a_v$, $\sigma_a$ and $\beta$; and, as $F\mapsto F^q$ is a ring endomorphism of $\F_p[X]$ with $v^q=v$ for $v\in\F_p$,
\begin{equation}\label{lj:eq:frob}
 \begin{gathered}
 h_v(f^q,g^q)=h_v(f,g)^q,\qquad \deg(f^q)=q\deg f,\\
 D(f^q,g^q)=q\,D(f,g),\qquad (f^q)_{qD}=(f_D)^q=f_D .
 \end{gathered}
\end{equation}

\begin{lemma}[Expansion and comparison]\label{lj:lem:frob}
Let $a,a'\in\N^N$, $f,g\in\F_p[X]$, and $q=p^j$ with $j\in\N$.
\begin{enumerate}
\item If $(f,g)$ is coprime, so is $(f^q,g^q)$, and $\beta_{f^q,g^q}=\beta_{f,g}$.
\item $\sigma_{qa}(f^q,g^q)=q\,\sigma_a(f,g)$.
\item $|\sigma_a(f,g)-\sigma_{a'}(f,g)|\le\sum_{v\in N}|a_v-a'_v|$ and $|\sigma^*_a-\sigma^*_{a'}|\le\sum_{v\in N}|a_v-a'_v|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $uf+u'g=1\Rightarrow u^qf^q+u'^qg^q=1$. For $c\in\F_p$, $f^q(c)=f(c)^q=f(c)$ and $g^q(c)=g(c)$; at $\infty$, \eqref{lj:eq:frob} gives $[(f^q)_{qD}:(g^q)_{qD}]=[f_D:g_D]$.

(2) By \eqref{lj:eq:frob}, $h_v(f^q,g^q)=0\iff h_v(f,g)=0$, and otherwise $m_v(f^q,g^q)=q\,m_v(f,g)$ (for $v=\infty$: $qD-q\deg f$). Hence $t^{qa}_v(f^q,g^q)=q\,t^a_v(f,g)$ in both cases, and
\[
 \sigma_{qa}(f^q,g^q)=q\sum_vt^a_v(f,g)-2qD(f,g)=q\,\sigma_a(f,g).
\]

(3) For fixed $m$, $x\mapsto x$ and $x\mapsto\min(x,2m-x)$ are $1$-Lipschitz on $\R$, so $|t^a_v(f,g)-t^{a'}_v(f,g)|\le|a_v-a'_v|$, and the first bound follows by summing over $v\in N$. With $(f,g)$ optimal for $a$ (Lemma~\ref{li:lem:opt}), $\sigma^*_a=\sigma_a(f,g)\le\sigma_{a'}(f,g)+\sum_v|a_v-a'_v|\le\sigma^*_{a'}+\sum_v|a_v-a'_v|$; exchange $a,a'$.
\end{proof}

\begin{lemma}[Two coprime pairs]\label{lj:lem:pair}
Let $a\in\N^N$ and let $(f,g)$, $(f',g')$ be coprime. Then either $(f',g')=(cf,cg)$ for some $c\in\F_p^\times$, and then $\sigma_a(f',g')=\sigma_a(f,g)$ and $\beta_{f',g'}=\beta_{f,g}$; or
\[
 \sigma_a(f,g)+\sigma_a(f',g')\le0 .
\]
\end{lemma}

\begin{proof}
Put $\Delta=fg'-gf'$. If $\Delta=0$: from $f\mid gf'$ and $\gcd(f,g)=1$, $f\mid f'$, and symmetrically $f'\mid f$; if $f\ne0$ then $f'=cf$ with $c\in\F_p^\times$ and $f(g'-cg)=0$ gives $g'=cg$; if $f=0$ then $f'=0$ and $g,g'\in\F_p^\times$ by coprimality, so $g'=cg$. The equalities of $\sigma_a$ and $\beta$ were noted above.

Let $\Delta\ne0$, $D=D(f,g)$, $D'=D(f',g')$, and write $m_v=m_v(f,g)$, $m'_v=m_v(f',g')$, with $m_v=\infty$ if $h_v(f,g)=0$ (and likewise $m'_v$). Put $\mu_v=\min(m_v,m'_v)$ for $v\in\mathbb P^1(\F_p)$. Since
\[
 \Delta=f\,h_v(f',g')-f'\,h_v(f,g)\quad(v\in\F_p),
\]
$h_v(f,g)=h_v(f',g')=0$ would give $\Delta=0$; so $\mu_v<\infty$, and $(X-v)^{\mu_v}\mid\Delta$. At $\infty$: $h_\infty=f$, $h_\infty'=f'$ are not both $0$ (else $\Delta=0$), $\deg(fg')\le\deg f+D'=D+D'-m_\infty$ if $f\ne0$, $\deg(gf')\le D+D'-m'_\infty$ if $f'\ne0$, so $\deg\Delta\le D+D'-\mu_\infty$. As the $(X-v)$, $v\in\F_p$, are pairwise coprime and $\mu_\infty\ge0$,
\begin{equation}\label{lj:eq:mu}
 \sum_{v\in N}\mu_v\le\sum_{v\in N\cap\F_p}\mu_v+\mu_\infty\le\deg\Delta+\mu_\infty\le D+D' .
\end{equation}
For $v\in N$ with, say, $m_v\le m'_v$ (so $m_v=\mu_v<\infty$): $t^a_v(f,g)\le2m_v-a_v$ and $t^a_v(f',g')\le a_v$, hence
\[
 t^a_v(f,g)+t^a_v(f',g')\le2\mu_v ,
\]
and symmetrically if $m'_v\le m_v$. Summing and using \eqref{lj:eq:mu},
\[
 \sigma_a(f,g)+\sigma_a(f',g')\le2\sum_{v\in N}\mu_v-2(D+D')\le0 .\qedhere
\]
\end{proof}

\begin{lemma}[Nonnegativity]\label{lj:lem:nonneg}
Let $a\in\N^N$ with $a_v=2n_v$ even for all $v\in N$. Then $\sigma^*_a\ge0$.
\end{lemma}

\begin{proof}
Put $S=\sum_{v\in N}n_v$, $n_\infty=0$ if $\infty\notin N$, and let $U$ be the $\F_p$-space of pairs $(f,g)$ with $\deg f,\deg g\le S$ such that
\[
 (X-v)^{2n_v}\mid g-vf\quad(v\in N\cap\F_p),\qquad \text{the coefficients of }X^k\text{ in }f\text{ vanish for }k>S-2n_\infty .
\]
These are at most $\sum_{v\in N\cap\F_p}2n_v+2n_\infty=2S$ linear conditions on $2S+2$ coefficients, so there is $(f,g)\in U\setminus\{0\}$. Let $c=\gcd(f,g)$, $(f,g)=(cf_0,cg_0)$; then $(f_0,g_0)$ is coprime (B\'ezout in $\F_p[X]$), and, with $D_1=D(f,g)\le S$ and $D_0=D(f_0,g_0)$,
\[
 D_0=D_1-\deg c .
\]
Put $k_v=\operatorname{ord}_{X=v}c$ for $v\in\F_p$ and $k_\infty=S-D_1\ge0$. Then $\sum_{v\in N\cap\F_p}k_v\le\deg c$, so $\sum_{v\in N}k_v\le\deg c+S-D_1=S-D_0$. For $v\in N\cap\F_p$ with $h_v(f_0,g_0)\ne0$, $g-vf=c\,h_v(f_0,g_0)$ gives $m_v(f_0,g_0)\ge2n_v-k_v$.

For $v=\infty\in N$ with $f_0\ne0$,
\[
 m_\infty(f_0,g_0)=D_0-\deg f_0=D_1-\deg f\ge D_1-S+2n_\infty=2n_\infty-k_\infty.
\]
As $\min(2n_v,2m-2n_v)$ is nondecreasing in $m$, and $\min(2n_v,2n_v-2k_v)=2n_v-2k_v$, in all cases $t^a_v(f_0,g_0)\ge2n_v-2k_v$. Hence
\[
 \sigma^*_a\ge\sigma_a(f_0,g_0)\ge\sum_{v\in N}(2n_v-2k_v)-2D_0\ge2S-2(S-D_0)-2D_0=0 .\qedhere
\]
\end{proof}

\begin{lemma}[Scaling of the maximum]\label{lj:lem:scale}
Let $a\in\N^N$ with all $a_v$ even, $q=p^j$, $j\in\N$, and $(f,g)$ optimal for $a$. Then $(f^q,g^q)$ is optimal for $qa$ and $\sigma^*_{qa}=q\,\sigma^*_a$. If $(F,G)$ is optimal for some $b\in\N^N$ with all $b_v$ even and $(f',g')$ is coprime with $\sigma_b(f',g')>0$, then $\beta_{F,G}=\beta_{f',g'}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lj:lem:frob}(1),(2), $(f^q,g^q)$ is coprime and $\sigma_{qa}(f^q,g^q)=q\sigma^*_a\ge0$ (Lemma~\ref{lj:lem:nonneg}). Let $(f',g')$ be coprime. By Lemma~\ref{lj:lem:pair} for $qa$, either $\sigma_{qa}(f',g')=q\sigma^*_a$ or $\sigma_{qa}(f',g')\le-q\sigma^*_a\le q\sigma^*_a$. So $(f^q,g^q)$ is optimal for $qa$, and $\sigma^*_{qa}=q\sigma^*_a$.

For the last assertion, $\sigma_b(F,G)=\sigma^*_b\ge0$ by Lemma~\ref{lj:lem:nonneg}, so $\sigma_b(F,G)+\sigma_b(f',g')>0$, and Lemma~\ref{lj:lem:pair} gives
\[
 (f',g')=(cF,cG),\qquad \beta_{f',g'}=\beta_{F,G}.
\]
\end{proof}

\begin{proposition}[Total weight and barycentre]\label{li:inp:weight}
Let $N\subseteq\mathbb P^1(\F_p)$ be finite and $\omega:N\to[0,\infty)$; write $\sigma^*_e=\sigma^*_{a^{(e)}(\omega)}$.
\begin{enumerate}
\item There is $\delta\ge0$ with $\sigma^*_e/p^e\to\delta$ as $e\to\infty$.
\item If $\delta>0$, there is a map $\beta:\mathbb P^1(\F_p)\to\mathbb P^1(\F_p)$ such that for every sequence $(f_e,g_e)_{e\in\N}$ with $(f_e,g_e)$ optimal for $a^{(e)}(\omega)$ for every $e$, $\beta_{f_e,g_e}=\beta$ for all sufficiently large $e$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $a^{(e)}=a^{(e)}(\omega)$; all its entries are even by \eqref{li:eq:ae}, and $p^e\omega_v-2<a^{(e)}_v\le p^e\omega_v$, i.e.
\begin{equation}\label{lj:eq:round}
 \omega_v-2p^{-e}<a^{(e)}_v/p^e\le\omega_v\qquad(v\in N,\ e\in\N).
\end{equation}

(1) Let $e,j\in\N$. By Lemma~\ref{lj:lem:scale}, $p^j\sigma^*_e=\sigma^*_{p^ja^{(e)}}$, and by Lemma~\ref{lj:lem:frob}(3) and \eqref{lj:eq:round},
\[
 \Bigl|\frac{\sigma^*_{e+j}}{p^{e+j}}-\frac{\sigma^*_e}{p^e}\Bigr|=\frac{|\sigma^*_{a^{(e+j)}}-\sigma^*_{p^ja^{(e)}}|}{p^{e+j}}\le\sum_{v\in N}\Bigl|\frac{a^{(e+j)}_v}{p^{e+j}}-\frac{a^{(e)}_v}{p^e}\Bigr|\le\frac{2|N|}{p^e}.
\]
So $(\sigma^*_e/p^e)_e$ is a Cauchy sequence; let $\delta$ be its limit. By Lemma~\ref{lj:lem:nonneg}, $\sigma^*_e\ge0$, so $\delta\ge0$.

(2) Let $\delta>0$. By \eqref{lj:eq:round}, $\sum_{v\in N}|\omega_v-a^{(e)}_v/p^e|\le2|N|p^{-e}\to0$, while $\sigma^*_e/p^e\to\delta>0$; fix $e$ with
\[
 \eta:=\frac{\sigma^*_e}{p^e}-\sum_{v\in N}\Bigl|\omega_v-\frac{a^{(e)}_v}{p^e}\Bigr|>0,
\]
and $(f,g)$ optimal for $a^{(e)}$ (Lemma~\ref{li:lem:opt}); put $\beta=\beta_{f,g}$. For $j\in\N$ and $q=p^j$, Lemma~\ref{lj:lem:frob}(2),(3) give
\[
 \frac{\sigma_{a^{(e+j)}}(f^q,g^q)}{p^{e+j}}\ge\frac{\sigma_{qa^{(e)}}(f^q,g^q)}{p^{e+j}}-\sum_{v\in N}\Bigl|\frac{a^{(e+j)}_v}{p^{e+j}}-\frac{a^{(e)}_v}{p^e}\Bigr|=\frac{\sigma^*_e}{p^e}-\sum_{v\in N}\Bigl|\frac{a^{(e+j)}_v}{p^{e+j}}-\frac{a^{(e)}_v}{p^e}\Bigr| .
\]
As $j\to\infty$, $a^{(e+j)}_v/p^{e+j}\to\omega_v$ by \eqref{lj:eq:round}, so the right side tends to $\eta>0$; fix $j_0$ with $\sigma_{a^{(e+j)}}(f^{p^j},g^{p^j})>0$ for $j\ge j_0$. Let $(f_m,g_m)_m$ be optimal for $a^{(m)}$ for every $m$, and $m=e+j$ with $j\ge j_0$. The pair $(f^{p^j},g^{p^j})$ is coprime (Lemma~\ref{lj:lem:frob}(1)) with positive $\sigma_{a^{(m)}}$, so Lemma~\ref{lj:lem:scale} (with $b=a^{(m)}$) and Lemma~\ref{lj:lem:frob}(1) give
\[
 \beta_{f_m,g_m}=\beta_{f^{p^j},g^{p^j}}=\beta_{f,g}=\beta\qquad(m\ge e+j_0).\qedhere
\]
\end{proof}

\begin{definition}\label{li:def:weight}
Let $N\subseteq\mathbb P^1(\F_p)$ be finite and $\omega:N\to[0,\infty)$. The \emph{total weight} $\delta_N(\omega)$ is the limit $\delta$ of Proposition~\ref{li:inp:weight}(1). The \emph{barycentre map} $\beta_{N,\omega}:\mathbb P^1(\F_p)\to\mathbb P^1(\F_p)$ is the map $\beta$ of Proposition~\ref{li:inp:weight}(2) if $\delta_N(\omega)>0$, and the identity if $\delta_N(\omega)=0$.
\end{definition}

For $\delta_N(\omega)>0$, $\beta_{N,\omega}$ is well defined: by Lemma~\ref{li:lem:opt} a sequence of pairs $(f_e,g_e)$ optimal for $a^{(e)}(\omega)$ exists, and two maps $\beta,\beta'$ as in Proposition~\ref{li:inp:weight}(2) both equal $\beta_{f_e,g_e}$ for large $e$.

\begin{lemma}[Homogeneity]\label{li:lem:hom}
Let $N\subseteq\mathbb P^1(\F_p)$ be finite, $\omega:N\to[0,\infty)$ and $j\in\N$. Then
\[
 \delta_N(p^j\omega)=p^j\delta_N(\omega),\qquad \delta_N(\omega)>0\ \Longrightarrow\ \beta_{N,p^j\omega}=\beta_{N,\omega}.
\]
\end{lemma}

\begin{proof}
It suffices to take $j=1$ and to induct, as $\delta_N(p^j\omega)>0$ if $\delta_N(\omega)>0$. By \eqref{li:eq:ae}, for $v\in N$ and $e\in\N$,
\[
 a^{(e)}(p\,\omega)_v=2\bigl\lfloor p^e\cdot p\,\omega_v/2\bigr\rfloor=2\bigl\lfloor p^{e+1}\omega_v/2\bigr\rfloor=a^{(e+1)}(\omega)_v .
\]
Hence $\sigma^*_{a^{(e)}(p\omega)}=\sigma^*_{a^{(e+1)}(\omega)}$ and, by Proposition~\ref{li:inp:weight}(1) for $\omega$,
\[
 \frac{\sigma^*_{a^{(e)}(p\omega)}}{p^e}=p\cdot\frac{\sigma^*_{a^{(e+1)}(\omega)}}{p^{e+1}}\xrightarrow[e\to\infty]{}p\,\delta_N(\omega);
\]
by uniqueness of limits, $\delta_N(p\,\omega)=p\,\delta_N(\omega)$. Let $\delta_N(\omega)>0$, and let $(f_e,g_e)$ be optimal for $a^{(e)}(\omega)$ for every $e$ (Lemma~\ref{li:lem:opt}). Then $(f_{e+1},g_{e+1})$ is optimal for $a^{(e)}(p\,\omega)$ for every $e$. As $\delta_N(p\,\omega)>0$, Proposition~\ref{li:inp:weight}(2) and Definition~\ref{li:def:weight} give $e_0$ with
\[
 \beta_{f_e,g_e}=\beta_{N,\omega}\quad\text{and}\quad\beta_{f_{e+1},g_{e+1}}=\beta_{N,p\omega}\qquad(e\ge e_0).
\]
So $\beta_{N,p\omega}=\beta_{f_{e_0+1},g_{e_0+1}}=\beta_{N,\omega}$.
\end{proof}


\subsection{Projective lines of points and the line identity}\label{li:sss:line}
We define projective lines of points and the line property with error $\varepsilon$, prove the approximation calculus of the line property (Lemma~\ref{li:lem:calc}), and describe the two approximation statements used for the line identity; exact models and the approximation by exact lines, quotients of exact models, even integral weights on bounded exact models, the construction of exact models, the doubling step, and the atomless approximation and the line identity follow in \S\S\ref{lk:sss:model}, \ref{lm:sss:quot}, \ref{ln:sss:int}, \ref{lo:sss:construct}, \ref{lk:sss:double} and~\ref{lk:sss:atom}.

Let $\mathcal M$ be a filtered space over $K$ (so $\lambda(W)=1$), with points $\mathcal P(\mathcal M)$. For a finite $C\subseteq\mathbb P^1(\F_p)$, points $u=(u_v)_{v\in C}$ and $s\in\mathbb P^1(K)$, $\mathcal I(C,u;s)$ exists and
\begin{equation}\label{li:eq:I2}
 \operatorname{dist}\bigl(\mathcal I(C,u;s),\mathcal I(C,u';s)\bigr)\le\sum_{v\in C}\operatorname{dist}(u_v,u'_v)
\end{equation}
by Proposition~\ref{gm:prop:satproj}(2),(3). For $\vartheta,\vartheta'\ge0$ and a point $x$, $\vartheta\cdot(\vartheta'\cdot x)=(\vartheta\vartheta')\cdot x$ by ($\Phi$1) (for $\vartheta\vartheta'=0$ both sides are $0$, as $\|0\cdot x\|=0$ by Lemma~\ref{rp:lem:inner}(1)).

\begin{definition}\label{li:def:line}
Let $L:\mathbb P^1(\F_p)\to\mathcal P(\mathcal M)$.
\begin{enumerate}
\item $L$ is a \emph{projective line of points} if
 \begin{enumerate}
 \item[(PL1)] $L(s)\boxplus L(s')=0$ for $s\ne s'$ in $\mathbb P^1(\F_p)$, i.e.\ $L(s),L(s')$ are opposite;
 \item[(PL2)] $\mathcal I\bigl(\{0,1,\infty\},(L(0),L(1),L(\infty));s\bigr)=L(s)$ for $s\in\mathbb P^1(\F_p)$.
 \end{enumerate}
\item For a projective line of points $L$, $Y_L$ is the set of points $y$ which are split by $(L(0),L(1))$, by $(L(0),L(\infty))$ and by $(L(1),L(\infty))$.
\item $L$ is \emph{atomless} if $\operatorname{law}(L(s))(\{a\})=0$ for all $s\in\mathbb P^1(\F_p)$ and $a\in\R$.
\item For $Y\subseteq\mathcal P(\mathcal M)$ and $\varepsilon\ge0$, $L$ has the \emph{line property on $Y$ with error $\varepsilon$}, $(\mathrm F_\varepsilon)$, if for every finite $C\subseteq\mathbb P^1(\F_p)$, all $y=(y_v)_{v\in C}$ with $y_v\in Y$, all $\omega:C\to[0,\infty)$ and all $s\in\mathbb P^1(\F_p)$
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(C,(\omega_v\cdot L(v)\boxplus y_v)_{v\in C};s\bigr),\ \delta_C(\omega)\cdot L(\beta_{C,\omega}(s))\boxplus\mathcal I(C,y;s)\Bigr)\le\Bigl(\sum_{v\in C}\omega_v+\delta_C(\omega)\Bigr)\varepsilon .
\]
It has the \emph{line property on $Y$}, $(\mathrm F)$, if it has $(\mathrm F_0)$, i.e.\ the two points are equal.
\end{enumerate}
\end{definition}

By (PL1) the three pairs in (2) are pairs of opposite points, so (2) uses the notion of split points of \S\ref{gm:sss:model}; by Lemma~\ref{gm:lem:split}(2), $y\in Y_L$ if and only if $\langle y,L(s)\rangle+\langle y,L(s')\rangle=0$ for the three pairs $\{s,s'\}\subseteq\{0,1,\infty\}$.

\begin{lemma}[Calculus of the line property]\label{li:lem:calc}
Let $L,L':\mathbb P^1(\F_p)\to\mathcal P(\mathcal M)$, $Y'\subseteq Y\subseteq\mathcal P(\mathcal M)$ and $\varepsilon\ge0$.
\begin{enumerate}
\item If $L$ has $(\mathrm F_\varepsilon)$ on $Y$ for every $\varepsilon>0$, then $L$ has $(\mathrm F)$ on $Y$.
\item If $L$ has $(\mathrm F_\varepsilon)$ on $Y$, then it has $(\mathrm F_\varepsilon)$ on $Y'$.
\item If $L'$ has $(\mathrm F)$ on $Y$ and $\operatorname{dist}(L'(s),L(s))\le\varepsilon$ for all $s\in\mathbb P^1(\F_p)$, then $L$ has $(\mathrm F_\varepsilon)$ on $Y$.
\item If $L$ has $(\mathrm F)$ on $Y$ and $j\in\N$, then $p^{-j}\cdot L:s\mapsto p^{-j}\cdot L(s)$ has $(\mathrm F)$ on $Y$.
\item Let $\psi:\mathcal M\to\mathcal M'$ be a morphism of filtered spaces over $K$ preserving normalized length. If $\psi_*\circ L$ has $(\mathrm F_\varepsilon)$ on $\psi_*Y=\{\psi_*y:y\in Y\}$, then $L$ has $(\mathrm F_\varepsilon)$ on $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $C$, $y$ with $y_v\in Y$, $\omega$ and $s$ as in Definition~\ref{li:def:line}(4); write $\delta=\delta_C(\omega)$, $\beta=\beta_{C,\omega}$, $\Sigma=\sum_{v\in C}\omega_v$, $J=\mathcal I(C,y;s)$, and
\[
 d(L)=\operatorname{dist}\Bigl(\mathcal I\bigl(C,(\omega_v\cdot L(v)\boxplus y_v)_v;s\bigr),\ \delta\cdot L(\beta(s))\boxplus J\Bigr).
\]

(1) $d(L)\le(\Sigma+\delta)\varepsilon$ for every $\varepsilon>0$, so $d(L)=0$.

(2) The tuples $y$ with $y_v\in Y'$ are among those with $y_v\in Y$.

(3) By ($\Phi$2) and ($\Phi$1) ($\operatorname{dist}(\vartheta\cdot x,\vartheta\cdot x')=\vartheta\operatorname{dist}(x,x')$),
\begin{align*}
 &\operatorname{dist}\bigl(\omega_v\cdot L'(v)\boxplus y_v,\ \omega_v\cdot L(v)\boxplus y_v\bigr)\le\omega_v\operatorname{dist}(L'(v),L(v))\le\omega_v\varepsilon,\\
 &\operatorname{dist}\bigl(\delta\cdot L'(\beta(s))\boxplus J,\ \delta\cdot L(\beta(s))\boxplus J\bigr)\le\delta\varepsilon .
\end{align*}
By \eqref{li:eq:I2}, the first bound and $(\mathrm F)$ for $L'$,
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(C,(\omega_v\cdot L(v)\boxplus y_v)_v;s\bigr),\ \delta\cdot L'(\beta(s))\boxplus J\Bigr)\le\Sigma\varepsilon ,
\]
and the triangle inequality with the second bound gives $d(L)\le(\Sigma+\delta)\varepsilon$.

(4) Put $\omega'=p^{-j}\omega$. Then $\omega_v\cdot(p^{-j}\cdot L(v))=\omega'_v\cdot L(v)$, and $(\mathrm F)$ for $L$ at $\omega'$ gives
\[
 \mathcal I\bigl(C,(\omega_v\cdot(p^{-j}\cdot L(v))\boxplus y_v)_v;s\bigr)=\delta_C(\omega')\cdot L(\beta_{C,\omega'}(s))\boxplus J .
\]
By Lemma~\ref{li:lem:hom} for $\omega'$ and $j$, $\delta=p^j\delta_C(\omega')$, and $\beta=\beta_{C,\omega'}$ if $\delta_C(\omega')>0$. \[
 \delta_C(\omega')=0 \Longrightarrow \delta=0,\quad \delta_C(\omega')\cdot L(\beta_{C,\omega'}(s))=0=\delta\cdot(p^{-j}\cdot L(\beta(s))).
\]
Otherwise
\[
 \delta_C(\omega')\cdot L(\beta_{C,\omega'}(s))=(p^{-j}\delta)\cdot L(\beta(s))=\delta\cdot\bigl(p^{-j}\cdot L(\beta(s))\bigr).
\]
In both cases the right side above is $\delta\cdot(p^{-j}\cdot L)(\beta(s))\boxplus J$, which is $(\mathrm F)$ for $p^{-j}\cdot L$.

(5) By Lemma~\ref{mp:lem:interp}(1), $\psi_*$ is an isometry commuting with $\boxplus$ and $\vartheta\cdot$. The interpolations $\mathcal I(C,\psi_*u;s)$ exist for all tuples $u$ (Proposition~\ref{gm:prop:satproj}(2)), so Lemma~\ref{mp:lem:interp}(3) gives $\psi_*\mathcal I(C,u;s)=\mathcal I(C,\psi_*u;s)$. Hence
\[
 d(L)=\operatorname{dist}\Bigl(\mathcal I\bigl(C,(\omega_v\cdot\psi_*L(v)\boxplus\psi_*y_v)_v;s\bigr),\ \delta\cdot\psi_*L(\beta(s))\boxplus\mathcal I(C,\psi_*y;s)\Bigr)\le(\Sigma+\delta)\varepsilon,
\]
by $(\mathrm F_\varepsilon)$ for $\psi_*\circ L$ at the tuple $(\psi_*y_v)_v$ with $\psi_*y_v\in\psi_*Y$.
\end{proof}

Two approximation statements are used in the proof of Theorem~\ref{li:thm:line}. The first (Proposition~\ref{li:inp:model}, \S\ref{lk:sss:model}) approximates an atomless projective line of points, at the scale $p^{-j}$, by a family with the exact line property; we prove it from two properties of exact models with an action of $\operatorname{SL}_2(K)$ (Propositions~\ref{lk:inp:construct} and~\ref{lk:inp:exact}, the former proved with Proposition~\ref{lo:inp:pres}, the latter from Propositions~\ref{ll:inp:int} and~\ref{ll:inp:quot}).

The second (Proposition~\ref{li:inp:atomless}) approximates an arbitrary projective line of points, after a morphism preserving normalized length, by an atomless one. We prove it from a doubling step (Proposition~\ref{lj:inp:double}, \S\ref{lk:sss:double}) and a limit of towers of filtered spaces (Lemma~\ref{lj:lem:tower}, \S\ref{lk:sss:atom}).

\subsection{Exact models and approximation by exact lines}\label{lk:sss:model}
We define exact models of $\mathcal M$ (graded definable maps with an action of $\operatorname{SL}_2(K)$) and their lines, state their construction (Proposition~\ref{lk:inp:construct}, proved in \S\ref{lo:sss:construct} with Proposition~\ref{lo:inp:pres}), prove the line property of their lines (Proposition~\ref{lk:inp:exact}) from an identity for even integral weights on bounded exact models (Proposition~\ref{ll:inp:int}, proved in \S\ref{ln:sss:int}, and Lemma~\ref{ll:lem:bdd}) and a reduction to bounded exact models (Proposition~\ref{ll:inp:quot}, proved in \S\ref{lm:sss:quot}), compute the total weight and the barycentre map of $T=\{0,1,\infty\}$ with weights $1$ (Lemma~\ref{lk:lem:three}), and prove the approximation of an atomless projective line of points by exact lines (Proposition~\ref{li:inp:model}).

Definable maps and their action on $\mathfrak L$ are those of Definition~\ref{rp:def:end}. For a definable automorphism $g$ and a point $y$, $g\cdot y$ is the point with $(g\cdot y)_{\ge a}=g\cdot y_{\ge a}$; it is a point, $g\cdot0=0$, and $y\mapsto g\cdot y$ is an isometry commuting with $\boxplus$ and $\vartheta\cdot$, by Lemmas~\ref{rp:lem:end}(2) and~\ref{rp:lem:inner}(6). In $\operatorname{SL}_2(K)$ put
\[
 \bar u(\alpha)=\begin{pmatrix}1&0\\ \alpha&1\end{pmatrix},\quad \bar v(\beta)=\begin{pmatrix}1&\beta\\ 0&1\end{pmatrix},\quad \bar d(t)=\begin{pmatrix}t^{-1}&0\\ 0&t\end{pmatrix},\quad g_s=\bar u(s)\ (s\in K),\quad g_\infty=\begin{pmatrix}0&-1\\ 1&0\end{pmatrix}.
\]

\begin{definition}\label{lk:def:model}
An \emph{exact model} $S$ of $\mathcal M$ consists of definable maps $\pi_i$ ($i\in\Z$), $U_l,V_l$ ($l\in\N$), $u(\alpha),v(\beta)$ ($\alpha,\beta\in K$) of $W$ and a homomorphism $\rho$ from $\operatorname{SL}_2(K)$ to the group of definable automorphisms of $W$ such that the following hold for $i,j\in\Z$, $l\in\N$, $\alpha,\beta\in K$ and $t\in K^\times$.
\begin{enumerate}
\item[(M1)] $\pi_i\pi_i=\pi_i$ and $\pi_i\pi_j=0$ for $i\ne j$. For $i\in\Z$ the sets $\{\pi_l\cdot W:l\ge i\}$ and $\{\pi_l\cdot W:l<i\}$ have least upper bounds $P_i$ and $Q_i$ in $\mathfrak L$, and $a\mapsto P_{\lceil a-1/2\rceil}$ ($a\in\R$) is the family of steps of a point $x_S$.
\item[(M2)] $U_0=V_0=1$, and
\begin{gather*}
 \pi_iU_l=U_l\pi_{i+l},\qquad \pi_{i+l}V_l=V_l\pi_i,\qquad u(\alpha+\beta)=u(\alpha)u(\beta),\qquad v(\alpha+\beta)=v(\alpha)v(\beta),\\
 \pi_i\,u(\alpha)\,\pi_{i+l}=\alpha^lU_l\pi_{i+l},\qquad \pi_{i+l}\,v(\beta)\,\pi_i=\beta^lV_l\pi_i,\\ \pi_i\,u(\alpha)\,\pi_j=0\ \ (j<i),\qquad \pi_j\,v(\beta)\,\pi_i=0\ \ (j<i),\qquad
 u(1)\cdot P_i=v(1)\cdot Q_{-i}.
\end{gather*}
\item[(M3)] $\rho(\bar u(\alpha))=u(\alpha)$, $\rho(\bar v(\beta))=v(\beta)$, and $\rho(\bar d(t))\pi_i=t^{-2i-1}\pi_i$ for all $i$.
\end{enumerate}
An element $A\in\mathfrak L$ is \emph{admissible} for $S$ if $\pi_i\cdot A\subseteq A$, $U_l\cdot A\subseteq A$ and $V_l\cdot A\subseteq A$ for all $i\in\Z$, $l\in\N$; $Y_S$ is the set of points all of whose steps are admissible for $S$. The \emph{line} of $S$ is $\Lambda_S:\mathbb P^1(K)\to\mathcal P(\mathcal M)$, $\Lambda_S(s)=\rho(g_s)\cdot x_S$.
\end{definition}

The origin $0$ lies in $Y_S$, as its steps are $W$ and $0$ and $f\cdot W\subseteq W$, $f\cdot0=0$ for every definable $f$.

\begin{proposition}[Construction of exact models]\label{lk:inp:construct}
Let $L$ be an atomless projective line of points of $\mathcal M$ and $j\in\N$. There is an exact model $S$ of $\mathcal M$ with $Y_L\subseteq Y_S$ and
\begin{equation}\label{lk:eq:modelsteps}
 \Lambda_S(s)_{\ge a}=L(s)_{\ge\lceil a-1/2\rceil p^{-j}}\qquad(s\in\{0,1,\infty\},\ a\in\R).
\end{equation}
\end{proposition}

The proof is given in \S\ref{lo:sss:construct}; it uses the presentation of $\operatorname{SL}_2(K)$ (Proposition~\ref{lo:inp:pres}).

An exact model $S$ is \emph{bounded} if there is $m\in\N$ with $\pi_i=0$ for $i<-m$ and for $i\ge m$. The line property of exact models (Proposition~\ref{lk:inp:exact}) is reduced to an identity for even integral weights on bounded exact models (Proposition~\ref{ll:inp:int}, Lemma~\ref{ll:lem:bdd}) and to the passage from bounded to general exact models (Proposition~\ref{ll:inp:quot}). For $a\in\N^C$ with even entries and $(f,g)$ optimal for $a$, $\sigma_a(f,g)=\sigma^*_a\ge0$ by Lemma~\ref{lj:lem:nonneg}.

\begin{proposition}[Even integral weights on bounded exact models]\label{ll:inp:int}
Let $\mathcal M$ be any filtered space over $K$, $S$ a bounded exact model of $\mathcal M$, $C\subseteq\mathbb P^1(\F_p)$ finite, $n\in\N^C$, $a=(2n_v)_{v\in C}$, $(f,g)$ optimal for $a$, and $z=(z_v)_{v\in C}$ points with $z_v\in Y_S$ and $z_v$ $r_v$-integral for some $r_v\in\N$ $(v\in C)$. Then for $s\in\mathbb P^1(\F_p)$
\[
 \mathcal I\bigl(C,(a_v\cdot\Lambda_S(v)\boxplus z_v)_{v\in C};s\bigr)=\sigma_a(f,g)\cdot\Lambda_S\bigl(\beta_{f,g}(s)\bigr)\boxplus\mathcal I(C,z;s).
\]
\end{proposition}

The proof is given in \S\ref{ln:sss:int}.

The passage to general exact models uses the quotients of $\mathcal M$ by admissible elements $O\in\mathfrak L$ containing $P_k$ and $Q_{-k}$ with $\lambda(O)\to0$; on such a quotient (with normalized length) $S$ induces a bounded exact model whose line is the image of $\Lambda_S$, and the identity $(\mathrm F)$ passes to the limit $\lambda(O)\to0$ (\S\ref{lm:sss:quot}).

\begin{proposition}[Reduction to bounded exact models]\label{ll:inp:quot}
Assume that for every filtered space $\mathcal M'$ over $K$ and every bounded exact model $S'$ of $\mathcal M'$, $\Lambda_{S'}|_{\mathbb P^1(\F_p)}$ has $(\mathrm F)$ on $Y_{S'}$. Then for every exact model $S$ of $\mathcal M$, $\Lambda_S|_{\mathbb P^1(\F_p)}$ has $(\mathrm F)$ on $Y_S$.
\end{proposition}

The proof is given in \S\ref{lm:sss:quot}; it uses neither Proposition~\ref{ll:inp:int} nor Proposition~\ref{lk:inp:exact}.

\begin{lemma}[Bounded exact models]\label{ll:lem:bdd}
Let $S$ be a bounded exact model of $\mathcal M$. Then $\Lambda=\Lambda_S|_{\mathbb P^1(\F_p)}$ has $(\mathrm F)$ on $Y_S$.
\end{lemma}

\begin{proof}
Fix $C$, $y=(y_v)_{v\in C}$ with $y_v\in Y_S$, $\omega:C\to[0,\infty)$ and $s\in\mathbb P^1(\F_p)$; write $\delta=\delta_C(\omega)$, $\beta=\beta_{C,\omega}$, $X=\|x_S\|$. As $y\mapsto g\cdot y$ is an isometry with $g\cdot0=0$, $\|\Lambda(v)\|=X$ for all $v$.

\emph{Scaling.} For $\vartheta\ge0$ and points $x,x'$, $\vartheta\cdot(x\boxplus x')=\vartheta\cdot x\boxplus\vartheta\cdot x'$: for step-finite $x,x'$ and $\vartheta>0$,
\[
 (\vartheta\cdot(x+x'))_{\ge c}=\bigvee_t x_{\ge t}\wedge x'_{\ge c/\vartheta-t}=\bigvee_t(\vartheta\cdot x)_{\ge\vartheta t}\wedge(\vartheta\cdot x')_{\ge c-\vartheta t}=(\vartheta\cdot x+\vartheta\cdot x')_{\ge c},
\]
so the identity holds by Proposition~\ref{rp:prop:points}(1); in general it follows by density of step-finite points (Lemma~\ref{rp:lem:densecomplete}) and ($\Phi$1), ($\Phi$2) (for $\vartheta=0$ both sides are $0$). By Lemma~\ref{lk:lem:scale} (first assertion, $\operatorname{Fr}(s)=s$) and induction, $\mathcal I(C,p^e\cdot u;s)=p^e\cdot\mathcal I(C,u;s)$ for every tuple of points $u$ and $e\in\N$.

\emph{The integral comparison.} Let $e\in\N$, $a=a^{(e)}(\omega)$ (\eqref{li:eq:ae}; $a_v=2\lfloor p^e\omega_v/2\rfloor$), $(f_e,g_e)$ optimal for $a$ (Lemma~\ref{li:lem:opt}), $\sigma_e=\sigma_a(f_e,g_e)=\sigma^*_e\ge0$ and $\beta_e=\beta_{f_e,g_e}$.

By \eqref{rp:eq:roundf}, $\operatorname{dist}(p^e\cdot y_v,\varrho_R(p^e\cdot y_v))^2\le1+\int_{|u|>R}u^2\,d\operatorname{law}(p^e\cdot y_v)\le4$ for $R\in\N$ large; fix such $R$ for all $v\in C$ and put $z_v=\varrho_R(p^e\cdot y_v)$.

Then $z_v$ is $R$-integral, and its steps are $W$, $0$ or $(p^e\cdot y_v)_{\ge b}=y_{v,\ge bp^{-e}}$, which are admissible ($y_v\in Y_S$; $W,0$ are admissible); so $z_v\in Y_S$. Proposition~\ref{ll:inp:int} gives
\begin{equation}\label{ll:eq:int}
 \mathcal I\bigl(C,(a_v\cdot\Lambda(v)\boxplus z_v)_v;s\bigr)=\sigma_e\cdot\Lambda(\beta_e(s))\boxplus\mathcal I(C,z;s).
\end{equation}
By \eqref{lj:eq:round}, $0\le p^e\omega_v-a_v<2$. By the scaling rules, ($\Phi$2) and Lemma~\ref{rp:lem:inner}(1),
\[
 \operatorname{dist}\bigl(p^e\cdot(\omega_v\cdot\Lambda(v)\boxplus y_v),\ a_v\cdot\Lambda(v)\boxplus z_v\bigr)\le|p^e\omega_v-a_v|\,X+\operatorname{dist}(p^e\cdot y_v,z_v)\le2X+2 .
\]
Put $J=\mathcal I(C,(\omega_v\cdot\Lambda(v)\boxplus y_v)_v;s)$ and $J_0=\mathcal I(C,y;s)$. By the scaling rules, \eqref{li:eq:I2} and \eqref{ll:eq:int},
\begin{align*}
 \operatorname{dist}\bigl(p^e\cdot J,\ \sigma_e\cdot\Lambda(\beta_e(s))\boxplus\mathcal I(C,z;s)\bigr)&\le|C|(2X+2),\\
 \operatorname{dist}\bigl(\mathcal I(C,z;s),\ p^e\cdot J_0\bigr)=\operatorname{dist}\bigl(\mathcal I(C,z;s),\ \mathcal I(C,p^e\cdot y;s)\bigr)&\le2|C| .
\end{align*}
By ($\Phi$2), the triangle inequality, ($\Phi$1) with $\vartheta=p^{-e}$ and the scaling rules,
\begin{equation}\label{ll:eq:level}
 \operatorname{dist}\bigl(J,\ (\sigma_e/p^e)\cdot\Lambda(\beta_e(s))\boxplus J_0\bigr)\le p^{-e}|C|(2X+4)\qquad(e\in\N).
\end{equation}

\emph{The limit $e\to\infty$.} By Proposition~\ref{li:inp:weight}(1) and Definition~\ref{li:def:weight}, $\sigma_e/p^e\to\delta$. If $\delta>0$, then $\beta_e=\beta$ for large $e$ (Proposition~\ref{li:inp:weight}(2), Definition~\ref{li:def:weight}), and by Lemma~\ref{rp:lem:inner}(1)
\[
 \operatorname{dist}\bigl((\sigma_e/p^e)\cdot\Lambda(\beta_e(s)),\ \delta\cdot\Lambda(\beta(s))\bigr)=|\sigma_e/p^e-\delta|\,X\longrightarrow0 .
\]
\[
 \delta=0 \Longrightarrow \delta\cdot\Lambda(\beta(s))=0,\quad \operatorname{dist}((\sigma_e/p^e)\cdot\Lambda(\beta_e(s)),0)=(\sigma_e/p^e)X\to0.
\]
In both cases ($\Phi$2) and \eqref{ll:eq:level} give, as $e\to\infty$,
\[
 \operatorname{dist}\bigl(J,\ \delta\cdot\Lambda(\beta(s))\boxplus J_0\bigr)\le\lim_{e\to\infty}\Bigl(p^{-e}|C|(2X+4)+\operatorname{dist}\bigl((\sigma_e/p^e)\cdot\Lambda(\beta_e(s)),\ \delta\cdot\Lambda(\beta(s))\bigr)\Bigr)=0,
\]
which is $(\mathrm F)$ at $(C,y,\omega,s)$.
\end{proof}

\begin{proposition}[Line property of exact models]\label{lk:inp:exact}
Let $S$ be an exact model of $\mathcal M$. Then $\Lambda_S|_{\mathbb P^1(\F_p)}$ has $(\mathrm F)$ on $Y_S$.
\end{proposition}

\begin{proof}
By Lemma~\ref{ll:lem:bdd}, applied to every filtered space $\mathcal M'$ over $K$ (Proposition~\ref{ll:inp:int} holds for all of them), the hypothesis of Proposition~\ref{ll:inp:quot} holds; Proposition~\ref{ll:inp:quot} gives the assertion.
\end{proof}

\begin{lemma}[Three points with weights $1$]\label{lk:lem:three}
Let $p$ be odd, $T=\{0,1,\infty\}$ and $\mathbb 1=(1,1,1)$ on $T$. Then $\delta_T(\mathbb 1)=1$ and $\beta_{T,\mathbb 1}$ is the identity of $\mathbb P^1(\F_p)$.
\end{lemma}

\begin{proof}
Let $e\ge3$, $q=p^e$ (so $q\ge27$) and $a=q-1$. As $p$ is odd, \eqref{li:eq:ae} gives $a^{(e)}(\mathbb 1)=(a,a,a)$. Let $(f,g)$ be coprime. If $h_v(f,g)=0$ for some $v\in T$, then $f,g$ are constants, not both $0$ (coprimality), so $D(f,g)=0$, $h_{v'}(f,g)\in\F_p^\times$ and $m_{v'}(f,g)=0$ for $v'\ne v$ and $\sigma_a(f,g)=a-2a=-a$. Otherwise $m_v:=m_v(f,g)\le D:=D(f,g)$ for $v\in T$ (as $\deg h_v\le D$), $t^a_v\le\min(a,2m_v-a)$, and
\begin{equation}\label{lk:eq:three}
 \sigma_a(f,g)\le\min\bigl(3a-2D,\ 2(m_0+m_1+m_\infty)-3a-2D\bigr)\le\min(3a-2D,\ 4D-3a)\le a .
\end{equation}
The pair $(1,X^q)$ is coprime, with $h_0=X^q$, $h_1=X^q-1=(X-1)^q$, $h_\infty=1$, $D=q$, $m_v=q$ and $t^a_v=\min(a,2q-a)=a$ for $v\in T$; so $\sigma_a(1,X^q)=3a-2q=a-2$. Hence
\[
 a-2\le\sigma^*_a\le a,\qquad \delta_T(\mathbb 1)=\lim_e\sigma^*_a/p^e=1.
\]

Let $(f,g)$ be optimal for $a$. Then $\sigma_a(f,g)\ge a-2>-a$, so $h_v(f,g)\ne0$ for $v\in T$, and by \eqref{lk:eq:three}: $3a-2D\ge a-2$ and $4D-3a\ge a-2$, i.e.\ $a\le D\le a+1=q$ ($D\in\Z$); and $2(m_0+m_1+m_\infty)\ge4a-2+2D\ge 6D-6$, so $m_v\ge D-3\ge a-3=q-4$ for each $v\in T$, using $m_{v'}\le D$. Put $k=q-4$.

Then $\deg f=D-m_\infty\le3$, $g=X^kG$ and $g-f=(X-1)^kR$ with $\deg G,\deg R\le D-k\le4$. Multiplying $f=X^kG-(X-1)^kR$ by $X^4(X-1)^4$ and using $X^q=X^4X^k$, $(X-1)^q=X^q-1$,
\[
 X^4(X-1)^4f=X^q\bigl((X-1)^4G-X^4R\bigr)+X^4R .
\]
The left side and $X^4R$ have degree $\le12<q$, so $(X-1)^4G=X^4R$. As $X^4$ and $(X-1)^4$ are coprime and $\deg G\le4$, $G=cX^4$ and $R=c(X-1)^4$ with $c\in\F_p$; then $g=cX^q$, $g-f=c(X^q-1)$, $f=c$, and $c\ne0$ by coprimality.

So $(f,g)=(c,cX^q)$ for $e\ge3$, and $\beta_{f,g}(c')=[c:c\,c'^q]=c'$ for $c'\in\F_p$, $\beta_{f,g}(\infty)=[0:c]=\infty$. By Proposition~\ref{li:inp:weight}(2) and Definition~\ref{li:def:weight} ($\delta_T(\mathbb 1)=1>0$), $\beta_{T,\mathbb 1}$ is the identity.
\end{proof}

\begin{proposition}[Approximation by exact lines]\label{li:inp:model}
Let $p$ be odd. Let $L$ be an atomless projective line of points of $\mathcal M$ and $j\in\N$. There is $\Lambda:\mathbb P^1(\F_p)\to\mathcal P(\mathcal M)$ which has $(\mathrm F)$ on $Y_L$ and satisfies
\[
 \operatorname{dist}\bigl(p^{-j}\cdot\Lambda(s),L(s)\bigr)\le\tfrac32\,p^{-j}\qquad(s\in\mathbb P^1(\F_p)).
\]
\end{proposition}

\begin{proof}
Let $S$ be as in Proposition~\ref{lk:inp:construct} and $\Lambda=\Lambda_S|_{\mathbb P^1(\F_p)}$. By Proposition~\ref{lk:inp:exact} and Lemma~\ref{li:lem:calc}(2) ($Y_L\subseteq Y_S$), $\Lambda$ has $(\mathrm F)$ on $Y_L$. Put $c=\frac12p^{-j}$ and $b(a)=\lceil ap^j-\frac12\rceil p^{-j}$, so that $a-c\le b(a)<a+c$.

\emph{The points $0,1,\infty$.} Let $v\in T=\{0,1,\infty\}$. By Definition~\ref{rp:def:points} and \eqref{lk:eq:modelsteps},
\[
 (p^{-j}\cdot\Lambda(v))_{\ge a}=\Lambda(v)_{\ge ap^j}=L(v)_{\ge b(a)}.
\]
As $b(a)\ge a-c$ and $b(a-c)<a$, and the steps decrease,
\[
 (p^{-j}\cdot\Lambda(v))_{\ge a}=L(v)_{\ge b(a)}\subseteq L(v)_{\ge a-c},\qquad L(v)_{\ge a}\subseteq L(v)_{\ge b(a-c)}=(p^{-j}\cdot\Lambda(v))_{\ge a-c}.
\]
So $p^{-j}\cdot\Lambda(v)$ and $L(v)$ are $c$-close, and $\operatorname{dist}(p^{-j}\cdot\Lambda(v),L(v))\le c$ by Lemma~\ref{rp:lem:inner}(4).

\emph{All points.} Let $s\in\mathbb P^1(\F_p)$. $(\mathrm F)$ for $\Lambda$ on $Y_S$ with $C=T$, $\omega=\mathbb 1$ and $y=(0,0,0)$, Lemma~\ref{lk:lem:three}, Lemma~\ref{wl:lem:zero} and Lemma~\ref{rp:lem:inner}(2) give
\[
 \mathcal I\bigl(T,(\Lambda(v))_{v\in T};s\bigr)=1\cdot\Lambda(s)\boxplus\mathcal I(T,0;s)=\Lambda(s).
\]
By Lemma~\ref{lk:lem:scale}, $p^{-j}\cdot\Lambda(s)=\mathcal I(T,(p^{-j}\cdot\Lambda(v))_{v\in T};s)$; by (PL2) for $L$, $L(s)=\mathcal I(T,(L(v))_{v\in T};s)$. By \eqref{li:eq:I2} and the first part,
\[
 \operatorname{dist}\bigl(p^{-j}\cdot\Lambda(s),L(s)\bigr)\le\sum_{v\in T}\operatorname{dist}\bigl(p^{-j}\cdot\Lambda(v),L(v)\bigr)\le3c=\tfrac32\,p^{-j}.\qedhere
\]
\end{proof}


\subsection{Quotients of exact models}\label{lm:sss:quot}
We prove the reduction to bounded exact models (Proposition~\ref{ll:inp:quot}). For an exact model $S$ of $\mathcal M$ (Definition~\ref{lk:def:model}) and $k\ge1$ we construct an admissible element $O_k\in\mathfrak L$, stable under $\rho(\operatorname{SL}_2(K))$, containing $P_k$ and $Q_{-k}$, with $\lambda(O_k)\to0$ (Lemma~\ref{lm:lem:quotmodel}); on the quotient $\mathcal M_{O_k}$ (a filtered space over $K$, Lemma~\ref{lm:lem:interval}, built as the interval spaces of Proposition~\ref{rq:prop:interval}) $S$ induces a bounded exact model whose line is the image of $\Lambda_S$.

The image of points in a quotient is almost an isometry (Lemma~\ref{lm:lem:qpts}) and almost commutes with $\boxplus$ and with the projective interpolation (Lemmas~\ref{lm:lem:qpts}(3) and~\ref{lm:lem:qint}); the identity $(\mathrm F)$ passes to the limit $\lambda(O_k)\to0$. We use the metric of Lemma~\ref{rp:lem:metric}, midpoints (Lemma~\ref{rp:lem:midpoint}, Definition~\ref{rp:def:boxplus}), definable maps (Definition~\ref{rp:def:end}, Lemma~\ref{rp:lem:end}), the saturated finite interpolation $I^\sharp$ of \S\ref{gm:sss:model} and the projective interpolation (Lemma~\ref{gm:lem:satfib}, Proposition~\ref{gm:prop:satproj}).

We keep the notation of \S\ref{lk:sss:model}; $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $K$ with lattice $\mathfrak L$, and $p$ is odd.

\emph{Quotients.} For $O\in\mathfrak L$ and finite $\iota$ write $O^\iota\subseteq W^\iota$ for the product, and for $T\subseteq W^\iota$ a $K$-subspace with $O^\iota\subseteq T$ write $T/O^\iota\subseteq(W/O)^\iota=W^\iota/O^\iota$.

\begin{lemma}[Quotient spaces]\label{lm:lem:interval}
Let $O\in\mathfrak L$ with $\varepsilon=\lambda(O)<1$. Put $W_O=W/O$,
\[
 \mathcal D_O(\iota)=\{T/O^\iota:\ T\in\mathcal D(\iota),\ O^\iota\subseteq T\},\qquad \operatorname{rel}_O(S/O^\iota,T/O^\iota)=\frac{\operatorname{rel}(S,T)}{1-\varepsilon},
\]
and $\operatorname{rd}(T)=(T+O^\iota)/O^\iota$ for $T\in\mathcal D(\iota)$. Then $\mathcal M_O=(W_O,\mathcal D_O,\operatorname{rel}_O)$ is a filtered space over $K$, with lattice $\mathfrak L_O$ and normalized length $\lambda_O$, and for finite $\iota,\kappa$, $S,T\in\mathcal D(\iota)$, $T'\in\mathcal D(\kappa)$, $t\in K^{\kappa\times\iota}$, $A,B\in\mathfrak L$:
\begin{enumerate}
\item $\operatorname{rd}$ is monotone, $\operatorname{rd}(0)=0$, $\operatorname{rd}(W^\iota)=W_O^\iota$, $\operatorname{rd}(S+T)=\operatorname{rd}S+\operatorname{rd}T$, $\operatorname{rd}(tS)=t\operatorname{rd}(S)$, $\operatorname{rd}(A^{(n)})=\operatorname{rd}(A)^{(n)}$, and
\[
 \operatorname{rd}(S\cap T)\subseteq\operatorname{rd}S\cap\operatorname{rd}T,\qquad \operatorname{rd}(t^{-1}T')\subseteq t^{-1}\operatorname{rd}(T').
\]
\item If $A$ is the least upper bound of a family $(A_j)$ in $\mathcal D(\iota)$, then $\operatorname{rd}(A)$ is the least upper bound of $(\operatorname{rd}A_j)$ in $\mathcal D_O(\iota)$.
\item $(1-\varepsilon)\operatorname{rel}_O(\operatorname{rd}A,\operatorname{rd}B)=\operatorname{rel}(A,B+O)$ and
\begin{equation}\label{lm:eq:rel}
 0\le\operatorname{rel}(A,B)-(1-\varepsilon)\operatorname{rel}_O(\operatorname{rd}A,\operatorname{rd}B)\le\min\bigl(\varepsilon,\operatorname{rel}(A,B)\bigr).
\end{equation}
\item $\lambda_O(\operatorname{rd}A)=(\lambda(A+O)-\varepsilon)/(1-\varepsilon)$, and $(\lambda(A)-\varepsilon)/(1-\varepsilon)\le\lambda_O(\operatorname{rd}A)\le\lambda(A)/(1-\varepsilon)$; in particular $|\lambda_O(\operatorname{rd}A)-\lambda(A)|\le\varepsilon/(1-\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We verify (C1)--(C7) of Definition~\ref{c0:def:lencat} for $\mathcal M'_O=(W_O,\mathcal D_O,\operatorname{rel}'_O)$, $\operatorname{rel}'_O=(1-\varepsilon)\operatorname{rel}_O$; this is the argument of Proposition~\ref{rq:prop:interval} for the interval $[O,W]$, written over $K$. Let $\mathcal I(\iota)=\{T\in\mathcal D(\iota):O^\iota\subseteq T\}$.

As $O^\iota=\bigcap_{i\in\iota}e_i^{-1}O$ for the coordinate covectors $e_i\in K^{\{1\}\times\iota}$, (C1) gives $O^\iota\in\mathcal I(\iota)$. The map $T\mapsto T/O^\iota$ is a bijection $\mathcal I(\iota)\to\mathcal D_O(\iota)$ with
\[
 \begin{gathered}
 S\subseteq T\iff S/O^\iota\subseteq T/O^\iota,\\
 (S+T)/O^\iota=S/O^\iota+T/O^\iota,\qquad (S\cap T)/O^\iota=S/O^\iota\cap T/O^\iota\qquad(S,T\in\mathcal I(\iota)).
 \end{gathered}
\]
For $t\in K^{\kappa\times\iota}$, $(tx)_k=\sum_it_{ki}x_i\in O$ for $x\in O^\iota$, so $tO^\iota\subseteq O^\kappa$, $t$ induces $t:W_O^\iota\to W_O^\kappa$, and for $T\in\mathcal I(\iota)$, $T'\in\mathcal I(\kappa)$
\[
 t(T/O^\iota)=(tT+O^\kappa)/O^\kappa,\quad t^{-1}(T'/O^\kappa)=t^{-1}T'/O^\iota,\quad tT+O^\kappa\in\mathcal I(\kappa),\quad t^{-1}T'\in\mathcal I(\iota)
\]
by (C1) and $t^{-1}T'\supseteq t^{-1}O^\kappa\supseteq O^\iota$.
\begin{itemize}
\item[(C1)] $0=O^\iota/O^\iota$; closure under $+$, $\cap$, $t$, $t^{-1}$ by the two displays and (C1) for $\mathcal D$.
\item[(C2)--(C4)] For $S,T,U\in\mathcal I(\iota)$: $\operatorname{rel}'_O(S/O^\iota,T/O^\iota)=\operatorname{rel}(S,T)=0\iff S\subseteq T$; $\operatorname{rel}(S,S\cap T)=\operatorname{rel}(S,T)$; and $U\subseteq T\subseteq S\Rightarrow\operatorname{rel}(S,U)=\operatorname{rel}(S,T)+\operatorname{rel}(T,U)$.
\item[(C5)] For $S\in\mathcal I(\iota)$, $T'\in\mathcal I(\kappa)$, by $O^\kappa\subseteq T'$ and (C5) for $\mathcal D$: $\operatorname{rel}(tS+O^\kappa+T',T')=\operatorname{rel}(tS+T',T')=\operatorname{rel}(S,t^{-1}T')$.
\item[(C6)] Let $(S_n)$ in $\mathcal I(\iota)$ be increasing with $\sup_n\operatorname{rel}(S_n,S_0)<\infty$. (C6) for $\mathcal D$ gives $G\in\mathcal D(\iota)$ with $S_n\subseteq G$ (by (C2)) and $\operatorname{rel}(G,S_n)\to0$; $G\supseteq S_0\supseteq O^\iota$, so $G\in\mathcal I(\iota)$.

If $(S_n)$ is decreasing with $\sup_n\operatorname{rel}(S_0,S_n)<\infty$, (C6) gives $G\subseteq S_n$ with $\operatorname{rel}(S_n,G)\to0$; then $G'=G+O^\iota\in\mathcal I(\iota)$, $G\subseteq G'\subseteq S_n$, and by (C4) $\operatorname{rel}(S_n,G')=\operatorname{rel}(S_n,G)-\operatorname{rel}(G',G)\le\operatorname{rel}(S_n,G)\to0$.
\item[(C7)] $\operatorname{rel}'_O(W_O,0)=\operatorname{rel}(W,O)=\lambda(W)-\lambda(W\cap O)=1-\varepsilon<\infty$ (Lemma~\ref{c0:lem:lambda}(2)).
\end{itemize}
So $\mathcal M'_O$ is a length category over $K$ with normalized length $1-\varepsilon>0$ at $W_O$. Dividing $\operatorname{rel}'_O$ by $1-\varepsilon$ preserves (C1)--(C7), and $\lambda_O(W_O)=1$; so $\mathcal M_O$ is a filtered space over $K$ (Definition~\ref{c0:def:filtered}(1)), with lattice $\mathfrak L_O=\mathcal D_O(\{1\})$.

(1) $S+O^\iota\in\mathcal D(\iota)$ by (C1), and $S+O^\iota\supseteq O^\iota$, so $\operatorname{rd}(S)\in\mathcal D_O(\iota)$. $S\subseteq T\Rightarrow S+O^\iota\subseteq T+O^\iota$, $\operatorname{rd}(0)=O^\iota/O^\iota=0$, $\operatorname{rd}(W^\iota)=W^\iota/O^\iota=W_O^\iota$, and $(S+T)+O^\iota=(S+O^\iota)+(T+O^\iota)$ with the first display gives $\operatorname{rd}(S+T)=\operatorname{rd}S+\operatorname{rd}T$.

As $tO^\iota\subseteq O^\kappa$, $tS+O^\kappa=t(S+O^\iota)+O^\kappa$, which is $\operatorname{rd}(tS)=t\operatorname{rd}(S)$. In the monomial coordinates $A^{(n)}=A^{\{0,\dots,n\}}$, and $A^{\{0,\dots,n\}}+O^{\{0,\dots,n\}}=(A+O)^{\{0,\dots,n\}}$. The inclusions follow from monotonicity and $t^{-1}T'+O^\iota\subseteq t^{-1}(T'+O^\kappa)$.

(2) $A+O^\iota$ contains every $A_j+O^\iota$. If $T\in\mathcal D(\iota)$ contains $O^\iota$ and every $A_j+O^\iota$, then $T\supseteq A$, so $T\supseteq A+O^\iota$. As $T\mapsto T/O^\iota$ is an order isomorphism from $\{T\in\mathcal D(\iota):O^\iota\subseteq T\}$ onto $\mathcal D_O(\iota)$, the assertion follows.

(3) By the definition of $\operatorname{rel}_O$ and Lemma~\ref{c0:lem:lambda}(2), applied twice,
\[
 (1-\varepsilon)\operatorname{rel}_O(\operatorname{rd}A,\operatorname{rd}B)=\operatorname{rel}(A+O,B+O)=\lambda(A+B+O)-\lambda(B+O)=\operatorname{rel}(A,B+O).
\]
By \eqref{eq:relrules}, $\operatorname{rel}(A,B+O)\le\operatorname{rel}(A,B)$, and $\operatorname{rel}(A,B+O)\ge0$. By Lemma~\ref{c0:lem:lambda}(2),
\[
 \begin{aligned}
 \operatorname{rel}(A,B)-\operatorname{rel}(A,B+O)&=\bigl(\lambda(B+O)-\lambda(B)\bigr)-\bigl(\lambda(A+B+O)-\lambda(A+B)\bigr)\\
 &\le\lambda(B+O)-\lambda(B)=\operatorname{rel}(O,B)\le\varepsilon .
 \end{aligned}
\]

(4) By (3) with $B=0$,
\[
 (1-\varepsilon)\lambda_O(\operatorname{rd}A)=\operatorname{rel}(A,O)=\lambda(A+O)-\varepsilon,
\]
and $\lambda(A)\le\lambda(A+O)\le\lambda(A)+\varepsilon$. Hence $\lambda_O(\operatorname{rd}A)-\lambda(A)$ lies between $-\varepsilon(1-\lambda(A))/(1-\varepsilon)$ and $\varepsilon\lambda(A)/(1-\varepsilon)$.
\end{proof}

For a family $y=(y_{\ge a})_{a\in\R}$ in $\mathfrak L$ put $(q_Oy)_{\ge a}=\operatorname{rd}(y_{\ge a})$. We write $\operatorname{dist}_O$ for the distance of $\mathcal M_O$, and $\boxplus$, $\vartheta\cdot$, $\mathcal I$, $I^\sharp$ also for the operations of $\mathcal M_O$.

\begin{lemma}[Ordered points]\label{lm:lem:order}
Let $w,w'$ be points of a filtered space with $w_{\ge a}\subseteq w'_{\ge a}$ for all $a$, and $R>0$ with $\operatorname{law}(w)$, $\operatorname{law}(w')$ carried by $[-R,R]$. Then $\operatorname{dist}(w,w')^2\le2R\,(\bar w'-\bar w)$, where $\bar x=\int u\,d\operatorname{law}(x)$.
\end{lemma}

\begin{proof}
Let $\nu=\nu_{w,w'}$. By Lemma~\ref{rp:lem:metric}(1) and (C2), $\nu(\{u\ge a>v\})=\operatorname{rel}(w_{\ge a},w'_{\ge a})=0$ for all $a$; the union over rational $a$ gives $\nu(\{u>v\})=0$. On $\{u\le v\}\cap[-R,R]^2$, $(v-u)^2\le2R(v-u)$. Hence $\operatorname{dist}(w,w')^2=\int(v-u)^2\,d\nu\le2R\int(v-u)\,d\nu=2R(\bar w'-\bar w)$ (Lemma~\ref{rp:lem:coupling}, marginals).
\end{proof}

\begin{lemma}[Points of quotients]\label{lm:lem:qpts}
Let $O\in\mathfrak L$ with $\varepsilon=\lambda(O)<1$, $q=q_O$, and $x,y$ points of $\mathcal M$.
\begin{enumerate}
\item $qx$ is a point of $\mathcal M_O$; $q0=0$, $q(\vartheta\cdot x)=\vartheta\cdot qx$ ($\vartheta\ge0$), $q\varrho_r(x)=\varrho_r(qx)$ and $q(x^{[D]})=(qx)^{[D]}$ ($r,D\in\N$). If $x$ is $r$-integral, then $qx$ is $r$-integral and $|\overline{qx}-\bar x|\le2r\varepsilon/(1-\varepsilon)$.
\item With $\eta_{x,y}(\varepsilon)=2\int_0^\infty\int_\R\bigl(\min(\varepsilon,\operatorname{rel}(x_{\ge a},y_{\ge a-r}))+\min(\varepsilon,\operatorname{rel}(y_{\ge a},x_{\ge a-r}))\bigr)\,da\,dr$,
\begin{equation}\label{lm:eq:qdist}
 (1-\varepsilon)\operatorname{dist}_O(qx,qy)^2\le\operatorname{dist}(x,y)^2\le(1-\varepsilon)\operatorname{dist}_O(qx,qy)^2+\eta_{x,y}(\varepsilon),
\end{equation}
and $\eta_{x,y}(\varepsilon)$ is nondecreasing in $\varepsilon$ with $\eta_{x,y}(\varepsilon)\to0$ as $\varepsilon\to0$.
\item $\operatorname{dist}_O\bigl(q(x\boxplus y),qx\boxplus qy\bigr)^2\le\eta_{x,y}(\varepsilon)/(1-\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $qx$ is decreasing, as $\operatorname{rd}$ is monotone. Let $c\in\R$ and $a_k\uparrow c$ strictly; then $x_{\ge c}=\bigwedge_kx_{\ge a_k}$. The greatest lower bound $G=\bigwedge_k(x_{\ge a_k}+O)$ in $\mathfrak L$ contains $O$ and $x_{\ge c}+O$, and it is the greatest lower bound in $\{T\in\mathfrak L:O\subseteq T\}$. By Lemma~\ref{c0:lem:lambda}(2),(6) and $\bigwedge_k(x_{\ge a_k}\wedge O)=x_{\ge c}\wedge O$ (\S\ref{rp:sss:points}),
\[
 \lambda(G)=\lim_k\bigl(\lambda(x_{\ge a_k})+\varepsilon-\lambda(x_{\ge a_k}\wedge O)\bigr)=\lambda(x_{\ge c})+\varepsilon-\lambda(x_{\ge c}\wedge O)=\lambda(x_{\ge c}+O),
\]
so $G=x_{\ge c}+O$ (Lemma~\ref{c0:lem:lambda}(3)), i.e.\ $(qx)_{\ge c}=\bigwedge_k(qx)_{\ge a_k}$ in $\mathfrak L_O$. For $a_k\uparrow\infty$, $\bigwedge_kx_{\ge a_k}=0$ and $\bigwedge_k(x_{\ge a_k}\wedge O)=0$, so for $G'=\bigwedge_k(x_{\ge a_k}+O)\supseteq O$ Lemma~\ref{c0:lem:lambda}(2),(6) give
\[
 \lambda(G')=\lim_k\bigl(\lambda(x_{\ge a_k})+\varepsilon-\lambda(x_{\ge a_k}\wedge O)\bigr)=0+\varepsilon-0=\lambda(O),
\]
hence $G'=O$ (Lemma~\ref{c0:lem:lambda}(3)) and $\bigwedge_k(qx)_{\ge a_k}=0$ in $\mathfrak L_O$; and $\bigvee_a(qx)_{\ge a}=\operatorname{rd}(W)=W_O$ by Lemma~\ref{lm:lem:interval}(2). So $qx$ is a filtration. By Lemma~\ref{lm:lem:interval}(4), $\lambda_O((qx)_{\ge a})\le\lambda(x_{\ge a})/(1-\varepsilon)$ and $1-\lambda_O((qx)_{\ge a})=(1-\lambda(x_{\ge a}+O))/(1-\varepsilon)\le(1-\lambda(x_{\ge a}))/(1-\varepsilon)$; so the integrals of Definition~\ref{rp:def:points}(1) for $qx$ are at most $(1-\varepsilon)^{-1}$ times those for $x$, and $qx$ is a point.

The points $0$, $\vartheta\cdot x$, $\varrho_r(x)$, $x^{[D]}$ are obtained from the steps of $x$ by reindexing and by the steps $W$, $0$ (Definitions~\ref{rp:def:points} and~\ref{rp:def:interp}), and $\operatorname{rd}(W)=W_O$, $\operatorname{rd}(0)=0$; this gives the identities and the $r$-integrality.

By \eqref{rp:eq:Phiint} with $S'=W$, $\bar x=\sum_{b=-r+1}^r\lambda(x_{\ge b})-r$ and $\overline{qx}=\sum_{b=-r+1}^r\lambda_O(\operatorname{rd}x_{\ge b})-r$; Lemma~\ref{lm:lem:interval}(4) bounds each of the $2r$ differences by $\varepsilon/(1-\varepsilon)$.

(2) By Lemma~\ref{rp:lem:metric}(2) in $\mathcal M$ and in $\mathcal M_O$, and Tonelli's theorem,
\[
 \operatorname{dist}(x,y)^2-(1-\varepsilon)\operatorname{dist}_O(qx,qy)^2=2\int_0^\infty\int_\R\bigl(\Delta(x_{\ge a},y_{\ge a-r})+\Delta(y_{\ge a},x_{\ge a-r})\bigr)\,da\,dr,
\]
with $\Delta(A,B)=\operatorname{rel}(A,B)-(1-\varepsilon)\operatorname{rel}_O(\operatorname{rd}A,\operatorname{rd}B)\in[0,\min(\varepsilon,\operatorname{rel}(A,B))]$ by \eqref{lm:eq:rel}. This gives \eqref{lm:eq:qdist}. The integrand of $\eta_{x,y}(\varepsilon)$ is nondecreasing in $\varepsilon$, tends to $0$ pointwise as $\varepsilon\to0$, and is bounded by $\operatorname{rel}(x_{\ge a},y_{\ge a-r})+\operatorname{rel}(y_{\ge a},x_{\ge a-r})$, whose double integral is $\frac12\operatorname{dist}(x,y)^2<\infty$ (Lemma~\ref{rp:lem:metric}(2)); dominated convergence gives $\eta_{x,y}(\varepsilon)\to0$.

(3) Let $m$ be the midpoint of $(x,y)$ in $\mathcal M$ and $m_O$ that of $(qx,qy)$ in $\mathcal M_O$ (Proposition~\ref{rp:prop:points}(1)). By \eqref{rp:eq:CN} at $z=x$ and $z=y$, $\operatorname{dist}(x,m),\operatorname{dist}(y,m)\le\frac12\operatorname{dist}(x,y)$, so both equal $\frac12\operatorname{dist}(x,y)$ by the triangle inequality. By \eqref{rp:eq:CN} for $m_O$ at $z=qm$ and \eqref{lm:eq:qdist},
\[
 (1-\varepsilon)\operatorname{dist}_O(qm,m_O)^2\le\tfrac12\operatorname{dist}(m,x)^2+\tfrac12\operatorname{dist}(m,y)^2-\tfrac14\bigl(\operatorname{dist}(x,y)^2-\eta_{x,y}(\varepsilon)\bigr)=\tfrac14\eta_{x,y}(\varepsilon).
\]
As $x\boxplus y=2\cdot m$, $qx\boxplus qy=2\cdot m_O$ and $q(2\cdot m)=2\cdot qm$, ($\Phi$1) gives
\[
 \operatorname{dist}_O(q(x\boxplus y),qx\boxplus qy)=2\operatorname{dist}_O(qm,m_O).
\]
\end{proof}

\begin{lemma}[Interpolation in quotients]\label{lm:lem:qint}
Let $O\in\mathfrak L$ with $\varepsilon=\lambda(O)<1$ and $q=q_O$.
\begin{enumerate}
\item Let $\mathfrak d=(C,z,r)$ be an interpolation datum with $C\subseteq\mathbb P^1(K)$, $\rho=|C|r$, $q\mathfrak d=(C,(qz_v)_{v\in C},r)$ and $s\in\mathbb P^1(K)$. Then $\operatorname{rd}\bigl(I^\sharp(\mathfrak d;s)_{\ge a}\bigr)\subseteq I^\sharp(q\mathfrak d;s)_{\ge a}$ for all $a$, and
\[
 \operatorname{dist}_O\bigl(q\,I^\sharp(\mathfrak d;s),I^\sharp(q\mathfrak d;s)\bigr)^2\le8\rho^2\varepsilon/(1-\varepsilon).
\]
\item Let $C\subseteq\mathbb P^1(\F_p)$, $u=(u_v)_{v\in C}$ points of $\mathcal M$, $s\in\mathbb P^1(K)$ and $D\in\N$. Then
\[
 \operatorname{dist}_O\bigl(q\,\mathcal I(C,u;s),\mathcal I(C,qu;s)\bigr)\le\frac2{(1-\varepsilon)^{1/2}}\sum_{v\in C}\operatorname{dist}(u_v,u_v^{[D]})+|C|D\Bigl(\frac{8\varepsilon}{1-\varepsilon}\Bigr)^{1/2}.
\]
In particular $\operatorname{dist}_O(q\,\mathcal I(C,u;s),\mathcal I(C,qu;s))\to0$ as $\varepsilon\to0$, for fixed $C,u,s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $q\mathfrak d$ is an interpolation datum of $\mathcal M_O$ (Lemma~\ref{lm:lem:qpts}(1)), with the same $\rho$ and $\pi_C$. We apply Lemma~\ref{lm:lem:interval}(1),(2) to the definitions of \S\ref{gm:sss:model}. As $C^r_v(z_v)_n=\sum_jl_v^j(z_{v,\ge r-j})^{(n-j)}$ is built by sums, images and $(\cdot)^{(k)}$, $\operatorname{rd}(C^r_v(z_v)_n)=C^r_v(qz_v)_n$.

Hence
\[
 \begin{gathered}
 \operatorname{rd}(A_n(\mathfrak d))\subseteq A_n(q\mathfrak d),\\
 \operatorname{rd}(S_kA_e(\mathfrak d))=S_k\operatorname{rd}(A_e(\mathfrak d))\subseteq S_kA_e(q\mathfrak d).
 \end{gathered}
\]
For $d\ge0$, $B_n(\mathfrak d,d)$ is the preimage of $S_{n+2\rho-d_0}A_{d_0}(\mathfrak d)$ under the multiplication by $\pi_C$, a matrix; so $\operatorname{rd}(B_n(\mathfrak d,d))\subseteq B_n(q\mathfrak d,d)$, and this is trivial for $d<0$.

Finally $\operatorname{rd}(\operatorname{ev}_sB)=\operatorname{ev}_s\operatorname{rd}(B)$, and $\operatorname{rd}$ maps the join over $n$ to the join of the images (Lemma~\ref{lm:lem:interval}(2)). This gives the inclusion of steps.

By Lemma~\ref{gm:lem:satfib}(1) in $\mathcal M$ and in $\mathcal M_O$, $I^\sharp(\mathfrak d;s)$ and $I^\sharp(q\mathfrak d;s)$ are $\rho$-integral with means $\sum_v\bar z_v$ and $\sum_v\overline{qz_v}$; $q\,I^\sharp(\mathfrak d;s)$ is $\rho$-integral. By Lemma~\ref{lm:lem:qpts}(1) (with $r$ for $z_v$ and $\rho$ for $I^\sharp(\mathfrak d;s)$),
\[
 \overline{I^\sharp(q\mathfrak d;s)}-\overline{q\,I^\sharp(\mathfrak d;s)}\le\sum_{v\in C}\bigl(\overline{qz_v}-\bar z_v\bigr)+\bigl(\overline{I^\sharp(\mathfrak d;s)}-\overline{q\,I^\sharp(\mathfrak d;s)}\bigr)\le\frac{2|C|r\varepsilon+2\rho\varepsilon}{1-\varepsilon}=\frac{4\rho\varepsilon}{1-\varepsilon}.
\]
The laws of $\rho$-integral points are carried by $[-\rho,\rho]$; Lemma~\ref{lm:lem:order} with $R=\rho$ gives the bound.

(2) Let $w=u^{[D]}$; it is admissible at $(D,Dp^D)$ (proof of Proposition~\ref{gm:prop:satproj}(2)), and $qw=(qu)^{[D]}$ is admissible at $(D,Dp^D)$ in $\mathcal M_O$ (Lemma~\ref{lm:lem:qpts}(1)). By Proposition~\ref{gm:prop:satproj}(2) for the constant sequence $w$, $\mathcal I(C,w;s)=\mathcal J^s(w)$, and likewise in $\mathcal M_O$.

With $t=\operatorname{Fr}^{-D}(s)$, $\mathfrak d=(C,p^D\cdot w,Dp^D)$, $\rho_D=|C|Dp^D$ and $q(p^D\cdot w_v)=p^D\cdot qw_v$, (1) and ($\Phi$1) give
\[
 \operatorname{dist}_O\bigl(q\mathcal J^s(w),\mathcal J^s(qw)\bigr)=p^{-D}\operatorname{dist}_O\bigl(q\,I^\sharp(\mathfrak d;t),I^\sharp(q\mathfrak d;t)\bigr)\le|C|D\bigl(8\varepsilon/(1-\varepsilon)\bigr)^{1/2}.
\]
By Proposition~\ref{gm:prop:satproj}(3) and \eqref{lm:eq:qdist}, $\operatorname{dist}_O(q\mathcal I(C,u;s),q\mathcal J^s(w))\le(1-\varepsilon)^{-1/2}\sum_v\operatorname{dist}(u_v,w_v)$ and $\operatorname{dist}_O(\mathcal J^s(qw),\mathcal I(C,qu;s))\le\sum_v\operatorname{dist}_O(qw_v,qu_v)\le(1-\varepsilon)^{-1/2}\sum_v\operatorname{dist}(w_v,u_v)$.

The triangle inequality gives the bound. For the limit, given $\tau>0$ choose $D$ with $\sum_v\operatorname{dist}(u_v,u_v^{[D]})\le\tau$ (\eqref{rp:eq:roundf}); then the bound is at most $2\sqrt2\,\tau+|C|D(16\varepsilon)^{1/2}$ for $\varepsilon\le\frac12$.
\end{proof}

\emph{Definable maps.} For a definable map $f$ of $W$ and $T\in\mathfrak L$ put $f^{-1}\cdot T=\{x\in W:fx\in T\}$.

\begin{lemma}[Definable maps and quotients]\label{lm:lem:defq}
Let $f,g$ be definable maps of $W$, $c\in K$, $S\in\mathcal D(\iota)$ and $T\in\mathfrak L$.
\begin{enumerate}
\item $f+g$ and $cf$ are definable; $\lambda(f\cdot S)\le\lambda(S)$, $(f+g)\cdot S\subseteq f\cdot S+g\cdot S$, $(cf)\cdot S\subseteq f\cdot S$ and $(fg)\cdot S=f\cdot(g\cdot S)$.
\item $f^{-1}\cdot T\in\mathfrak L$, and $f\cdot A\subseteq T\iff A\subseteq f^{-1}\cdot T$ for $A\in\mathfrak L$. Hence, if $A$ is the least upper bound of a family $(A_j)$ in $\mathfrak L$, then $f\cdot A$ is the least upper bound of $(f\cdot A_j)$.
\item Let $O\in\mathfrak L$ with $\lambda(O)<1$ and $f\cdot O\subseteq O$. Then $\bar f:W_O\to W_O$, $x+O\mapsto fx+O$, is a definable map of $\mathcal M_O$, and $\bar f\cdot\operatorname{rd}(T)=\operatorname{rd}(f\cdot T)$. If also $g\cdot O\subseteq O$, then $\overline{f+g}=\bar f+\bar g$, $\overline{cf}=c\bar f$, $\overline{fg}=\bar f\bar g$, and $\bar1=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The zero map is definable ($\Gamma_0=W\times0\in\mathcal D(\{1,2\})$ by (C1)); so $f+g=f-(0-g)$ is definable by Lemma~\ref{rp:lem:end}(1), and
\[
 \Gamma_{cf}=\operatorname{diag}(1,c)\Gamma_f\in\mathcal D(\{1,2\}).
\]
Let $A=\Gamma^\iota_f\cap\pi_1^{-1}S$ as in the proof of Lemma~\ref{rp:lem:end}(2); $\pi_1A=S$ and $A\cap\pi_1^{-1}0=0$, so $\lambda(A)=\lambda(S)$ by Lemma~\ref{rp:lem:linalg}(1), and $\lambda(f\cdot S)=\lambda(\pi_2A)\le\lambda(A)$ by Lemma~\ref{c0:lem:lambda}(4). The inclusions and the identity hold elementwise.

(2) $f^{-1}\cdot T=\pi_1(\Gamma_f\cap\pi_2^{-1}T)\in\mathfrak L$ by (C1), and the equivalence is the definition. If $A$ is the least upper bound of $(A_j)$, then $f\cdot A\supseteq f\cdot A_j$; and if $T\supseteq f\cdot A_j$ for all $j$, then $A_j\subseteq f^{-1}\cdot T$ for all $j$, so $A\subseteq f^{-1}\cdot T$ and $f\cdot A\subseteq T$.

(3) $\bar f$ is well defined as $fO\subseteq O$. For $x,y\in W$, $(x,y)\in\Gamma_f+O^{\{1,2\}}$ if and only if $y-fx\in O+fO=O$; so the graph of $\bar f$ is $\operatorname{rd}(\Gamma_f)\in\mathcal D_O(\{1,2\})$. Next $\bar f\cdot\operatorname{rd}(T)=(f\cdot T+f\cdot O+O)/O=\operatorname{rd}(f\cdot T)$. The identities hold elementwise.
\end{proof}

\begin{lemma}[Calculus of exact models]\label{lm:lem:grade}
Let $S$ be an exact model of $\mathcal M$ and $e_n=\sum_{|k|\le n}\pi_k$ ($n\in\N$).
\begin{enumerate}
\item $e_n$ is a definable idempotent, and $\lambda((1-e_n)\cdot W)=1-\lambda(e_n\cdot W)\to0$ as $n\to\infty$.
\item Let $f,g$ be definable, $i,j\in\Z$ and $F\subseteq\Z$ finite with $\pi_if\pi_k=0$ or $\pi_kg\pi_j=0$ for every $k\notin F$. Then $\pi_ifg\pi_j=\sum_{k\in F}\pi_if\pi_kg\pi_j$.
\item For $k,m\in\N$ and $j\in\Z$: $U_kU_m\pi_j=\binom{k+m}{k}U_{k+m}\pi_j$ and $V_kV_m\pi_j=\binom{k+m}{k}V_{k+m}\pi_j$.
\item If $T\in\mathfrak L$ is admissible for $S$, then $u(\alpha)\cdot T\subseteq T$ and $v(\beta)\cdot T\subseteq T$ for $\alpha,\beta\in K$, and $\rho(g)\cdot T=T$ for $g\in\operatorname{SL}_2(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $e_n$ is definable by Lemma~\ref{lm:lem:defq}(1), and $e_ne_n=e_n$ by (M1). By (M1) and Definition~\ref{c0:def:filtered}(2), $W=\bigvee_ax_{S,\ge a}$ is the least upper bound of the $P_i$; an upper bound of all $\pi_k\cdot W$ is an upper bound of all $P_i$, so $W$ is the least upper bound of the $\pi_k\cdot W$, hence of the increasing sequence $e_n\cdot W=\sum_{|k|\le n}\pi_k\cdot W$ ($\pi_kx=e_n\pi_kx$ for $|k|\le n$).

By Lemma~\ref{c0:lem:lambda}(6), $\lambda(e_n\cdot W)\to1$. Since $x=e_nx+(1-e_n)x$ and $e_n\cdot W\cap(1-e_n)\cdot W=0$, modularity gives $\lambda(e_n\cdot W)+\lambda((1-e_n)\cdot W)=1$.

(2) Let $n\ge|i|,|j|$ with $F\subseteq[-n,n]$, and $\Delta=\pi_ifg\pi_j-\sum_{k\in F}\pi_if\pi_kg\pi_j$. As $\pi_ife_ng\pi_j=\sum_{|k|\le n}\pi_if\pi_kg\pi_j$ and the terms with $k\notin F$ vanish, $\Delta=\pi_if(1-e_n)g\pi_j$. By Lemma~\ref{lm:lem:defq}(1), $\lambda(\Delta\cdot W)\le\lambda((1-e_n)\cdot W)$, which tends to $0$ by (1). Hence $\lambda(\Delta\cdot W)=0$, $\Delta\cdot W=0$ and $\Delta=0$.

(3) Let $l=k+m$ and $i=j-l$. By (M2), $\pi_iu(\alpha)\pi_{k'}=0$ for $k'<i$ and $\pi_{k'}u(1)\pi_j=0$ for $k'>j$; (2) with $F=\{i,\dots,j\}$, (M2) and $\pi_{i+m'}U_{l-m'}=U_{l-m'}\pi_j$ give, for $\alpha\in K$,
\[
 \begin{aligned}
 (\alpha+1)^lU_l\pi_j&=\pi_iu(\alpha)u(1)\pi_j=\sum_{m'=0}^l\pi_iu(\alpha)\pi_{i+m'}u(1)\pi_j\\
 &=\sum_{m'=0}^l\alpha^{m'}U_{m'}\pi_{i+m'}U_{l-m'}\pi_j=\sum_{m'=0}^l\alpha^{m'}U_{m'}U_{l-m'}\pi_j .
 \end{aligned}
\]
Both sides are polynomials of degree $\le l$ in $\alpha$ with coefficients in the $K$-vector space of linear maps of $W$, equal at the infinitely many $\alpha\in K$; by the Vandermonde determinant their coefficients agree: $U_{m'}U_{l-m'}\pi_j=\binom l{m'}U_l\pi_j$. Take $m'=k$. For $V$: by (M2), $\pi_{j+l}v(\alpha)\pi_{k'}=0$ for $k'>j+l$ and $\pi_{k'}v(1)\pi_j=0$ for $k'<j$; (2) with $F=\{j,\dots,j+l\}$, (M2) and $\pi_{j+b}V_b=V_b\pi_j$ give
\[
 (\alpha+1)^lV_l\pi_j=\pi_{j+l}v(\alpha)v(1)\pi_j=\sum_{b=0}^l\alpha^{l-b}V_{l-b}\pi_{j+b}V_b\pi_j=\sum_{b=0}^l\alpha^{l-b}V_{l-b}V_b\pi_j ;
\]
comparing the coefficients of $\alpha^k$ gives $V_kV_m\pi_j=\binom lkV_l\pi_j$.

(4) Let $n\in\N$, $e=e_n$ and $R=(1-e)u(\alpha)+eu(\alpha)(1-e)$, so $u(\alpha)=eu(\alpha)e+R$. By (M2), $eu(\alpha)e=\sum_{|i|,|j|\le n}\pi_iu(\alpha)\pi_j$ with $\pi_iu(\alpha)\pi_j=0$ for $j<i$ and $=\alpha^{j-i}U_{j-i}\pi_j$ for $j\ge i$; as $T$ is admissible, Lemma~\ref{lm:lem:defq}(1) gives $(eu(\alpha)e)\cdot T\subseteq T$. Further $R\cdot T\subseteq R\cdot W\subseteq(1-e)\cdot W+(eu(\alpha))\cdot((1-e)\cdot W)$, so $\lambda(R\cdot W)\le2\lambda((1-e)\cdot W)$, and
\[
 u(\alpha)\cdot T\subseteq T+R\cdot W,\qquad \lambda(T+u(\alpha)\cdot T)-\lambda(T)\le2\lambda((1-e_n)\cdot W)\longrightarrow0\quad(n\to\infty).
\]
So $T+u(\alpha)\cdot T=T$ (Lemma~\ref{c0:lem:lambda}(3)). The same argument with $\pi_jv(\beta)\pi_i=0$ for $j<i$ and $\pi_{i+l}v(\beta)\pi_i=\beta^lV_l\pi_i$ gives $v(\beta)\cdot T\subseteq T$. Let $g=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)\in\operatorname{SL}_2(K)$. If $c\ne0$, then $g=\bar v((a-1)/c)\,\bar u(c)\,\bar v((d-1)/c)$, as $ad-bc=1$; if $c=0$, then $a\ne0$ and $g=\bar u(-1)g'$ with $g'=\bar u(1)g$ of lower left entry $a$.

By (M3), $\rho(g)$ is a product of maps $u(\alpha)$, $v(\beta)$, so $\rho(g)\cdot T\subseteq T$; likewise $\rho(g^{-1})\cdot T\subseteq T$, and
\[
 T=\rho(g)\cdot(\rho(g^{-1})\cdot T)\subseteq\rho(g)\cdot T.
\]
\end{proof}

\begin{lemma}[Quotient models]\label{lm:lem:quotmodel}
Let $S$ be an exact model of $\mathcal M$ and $k\ge1$. Let $O_k$ be the least upper bound in $\mathfrak L$ of $(\pi_i\cdot(u(1)\cdot P_k))_{i\in\Z}$ (it exists by Lemma~\ref{c0:lem:lambda}(6), applied to the finite partial joins).
\begin{enumerate}
\item $O_k$ is the least upper bound of $\{(U_m\pi_l)\cdot W:l\ge k,\ m\in\N\}$ and of $\{(V_m\pi_l)\cdot W:l<-k,\ m\in\N\}$; $P_k+Q_{-k}\subseteq O_k$; $O_k$ is admissible for $S$; and $\rho(g)\cdot O_k=O_k$ for $g\in\operatorname{SL}_2(K)$.
\item $\lambda(O_k)\le(2k+2)\lambda(P_k)\le(2k+2)\|x_S\|^2/(k+\frac12)^2$; in particular $\lambda(O_k)\to0$ as $k\to\infty$.
\item If $\lambda(O_k)<1$, there is a bounded exact model $S_k$ of $\mathcal M_{O_k}$ with $\Lambda_{S_k}(s)=q_{O_k}\Lambda_S(s)$ for $s\in\mathbb P^1(K)$ and $q_{O_k}y\in Y_{S_k}$ for $y\in Y_S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (M1), $P_k$ is the least upper bound of $(\pi_l\cdot W)_{l\ge k}$. By Lemma~\ref{lm:lem:defq}(1),(2) for $\pi_iu(1)$, $\pi_i\cdot(u(1)\cdot P_k)$ is the least upper bound of $((\pi_iu(1)\pi_l)\cdot W)_{l\ge k}$, and by (M2), $\pi_iu(1)\pi_l=U_{l-i}\pi_l$ for $l\ge i$ and $=0$ for $l<i$. So $O_k$ is the least upper bound of the $(U_m\pi_l)\cdot W$, $l\ge k$, $m\in\N$.

By the last identity of (M2), $u(1)\cdot P_k=v(1)\cdot Q_{-k}$, $Q_{-k}$ is the least upper bound of $(\pi_l\cdot W)_{l<-k}$, and $\pi_iv(1)\pi_l=V_{i-l}\pi_l$ for $i\ge l$, $=0$ for $i<l$; this gives the second description. With $m=0$ ($U_0=V_0=1$), $\pi_l\cdot W\subseteq O_k$ for $l\ge k$ and for $l<-k$, so $P_k+Q_{-k}\subseteq O_k$.

Admissibility: by Lemma~\ref{lm:lem:defq}(2), $\pi_j\cdot O_k$, $U_j\cdot O_k$ and $V_j\cdot O_k$ are least upper bounds of the images of the generating families. By (M2), $\pi_jU_m\pi_l=U_m\pi_{j+m}\pi_l\in\{0,U_m\pi_l\}$; by Lemma~\ref{lm:lem:grade}(3), $U_jU_m\pi_l=\binom{j+m}jU_{j+m}\pi_l$ and $V_jV_m\pi_l=\binom{j+m}jV_{j+m}\pi_l$.

With Lemma~\ref{lm:lem:defq}(1), the images of the first family under $\pi_j$ and $U_j$ and those of the second family under $V_j$ lie in $O_k$; so $\pi_j\cdot O_k,U_j\cdot O_k,V_j\cdot O_k\subseteq O_k$. Lemma~\ref{lm:lem:grade}(4) gives $\rho(g)\cdot O_k=O_k$.

(2) For $i\ge k$, $\pi_i\cdot(u(1)\cdot P_k)\subseteq\pi_i\cdot W\subseteq P_k$, and for $i<-k$ it lies in $Q_{-k}$. So
\[
 O_k\subseteq P_k+Q_{-k}+\sum_{-k\le i<k}\pi_i\cdot(u(1)\cdot P_k).
\]
As $u(1)=\rho(\bar u(1))$ and $v(1)=\rho(\bar v(1))$ are definable automorphisms, Lemma~\ref{rp:lem:end}(2) gives $\lambda(u(1)\cdot P_k)=\lambda(P_k)$ and $\lambda(Q_{-k})=\lambda(v(1)\cdot Q_{-k})=\lambda(u(1)\cdot P_k)=\lambda(P_k)$; by Lemma~\ref{lm:lem:defq}(1), $\lambda(\pi_i\cdot(u(1)\cdot P_k))\le\lambda(P_k)$. Subadditivity of $\lambda$ gives $\lambda(O_k)\le(2+2k)\lambda(P_k)$. As $x_{S,\ge k+1/2}=P_k$, Lemma~\ref{rp:lem:metric}(5) gives
\[
 \lambda(P_k)=\operatorname{law}(x_S)([k+\frac12,\infty))\le\|x_S\|^2/(k+\frac12)^2.
\]

(3) Let $O=O_k$, $q=q_O$. By (1) and Lemma~\ref{lm:lem:grade}(4), the maps $\pi_i,U_l,V_l,u(\alpha),v(\beta),\rho(g)$ stabilize $O$. Let $S_k$ consist of $\bar\pi_i,\bar U_l,\bar V_l,\overline{u(\alpha)},\overline{v(\beta)}$ and $\rho_k(g)=\overline{\rho(g)}$ (Lemma~\ref{lm:lem:defq}(3)).

By Lemma~\ref{lm:lem:defq}(3), $\rho_k$ is a homomorphism, $\rho_k(g)$ is a definable automorphism with inverse $\rho_k(g^{-1})$, and the identities in (M1)--(M3) other than the conditions on least upper bounds hold for $S_k$.

By Lemma~\ref{lm:lem:defq}(3), $\bar\pi_l\cdot W_O=\operatorname{rd}(\pi_l\cdot W)$, so by Lemma~\ref{lm:lem:interval}(2) the least upper bounds of (M1) for $S_k$ are $\operatorname{rd}(P_i)$, $\operatorname{rd}(Q_i)$; the point $x_{S_k}$ has the steps $\operatorname{rd}(P_{\lceil a-1/2\rceil})$, i.e.\ $x_{S_k}=qx_S$, a point by Lemma~\ref{lm:lem:qpts}(1); and $\overline{u(1)}\cdot\operatorname{rd}(P_i)=\operatorname{rd}(u(1)\cdot P_i)=\operatorname{rd}(v(1)\cdot Q_{-i})=\overline{v(1)}\cdot\operatorname{rd}(Q_{-i})$.

So $S_k$ is an exact model of $\mathcal M_O$. For $i\ge k$ and for $i<-k$, $\pi_i\cdot W\subseteq P_k+Q_{-k}\subseteq O$ by (1), so $\bar\pi_i=0$, and $S_k$ is bounded (with $m=k$). By Lemma~\ref{lm:lem:defq}(3),
\[
 \Lambda_{S_k}(s)_{\ge a}=\overline{\rho(g_s)}\cdot\operatorname{rd}(x_{S,\ge a})=\operatorname{rd}(\rho(g_s)\cdot x_{S,\ge a})=(q\Lambda_S(s))_{\ge a}.
\]

If $T\in\mathfrak L$ is admissible for $S$, then
\[
 \bar\pi_i\cdot\operatorname{rd}(T)=\operatorname{rd}(\pi_i\cdot T)\subseteq\operatorname{rd}(T),
\]
and likewise for $\bar U_l,\bar V_l$; so $qy\in Y_{S_k}$ for $y\in Y_S$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ll:inp:quot}]
Let $S$ be an exact model of $\mathcal M$, $\Lambda=\Lambda_S$, and fix $C$, $y=(y_v)_{v\in C}$ with $y_v\in Y_S$, $\omega:C\to[0,\infty)$ and $s\in\mathbb P^1(\F_p)$; write $\delta=\delta_C(\omega)$, $\beta=\beta_{C,\omega}$ and
\[
 X=\delta\cdot\Lambda(\beta(s)),\qquad z_v=\omega_v\cdot\Lambda(v)\boxplus y_v,\qquad J=\mathcal I(C,z;s),\qquad J_0=\mathcal I(C,y;s).
\]
By Lemma~\ref{lm:lem:quotmodel}(2) there is $k_0$ with $\varepsilon_k=\lambda(O_k)\le\frac12$ for $k\ge k_0$. For such $k$ let $q=q_{O_k}$, $\operatorname{dist}_k=\operatorname{dist}_{O_k}$, and $S_k$ as in Lemma~\ref{lm:lem:quotmodel}(3). Then $\mathcal M_{O_k}$ is a filtered space over $K$ (Lemma~\ref{lm:lem:interval}), $S_k$ is a bounded exact model of it, $\Lambda_{S_k}=q\circ\Lambda$ and $qy_v\in Y_{S_k}$. By the hypothesis for $S_k$ and Lemma~\ref{lm:lem:qpts}(1),
\begin{equation}\label{lm:eq:hyp}
 \mathcal I\bigl(C,(\omega_v\cdot q\Lambda(v)\boxplus qy_v)_{v\in C};s\bigr)=\delta\cdot q\Lambda(\beta(s))\boxplus\mathcal I(C,qy;s)=qX\boxplus\mathcal I(C,qy;s).
\end{equation}
As $q(\omega_v\cdot\Lambda(v))=\omega_v\cdot q\Lambda(v)$, \eqref{li:eq:I2} and ($\Phi$2) in $\mathcal M_{O_k}$, \eqref{lm:eq:hyp} and the triangle inequality give
\[
\begin{aligned}
 \operatorname{dist}_k\bigl(qJ,q(X\boxplus J_0)\bigr)\le\theta_k:={}&\operatorname{dist}_k\bigl(qJ,\mathcal I(C,qz;s)\bigr)+\sum_{v\in C}\operatorname{dist}_k\bigl(qz_v,q(\omega_v\cdot\Lambda(v))\boxplus qy_v\bigr)\\
 &+\operatorname{dist}_k\bigl(\mathcal I(C,qy;s),qJ_0\bigr)+\operatorname{dist}_k\bigl(qX\boxplus qJ_0,q(X\boxplus J_0)\bigr).
\end{aligned}
\]
By Lemma~\ref{lm:lem:qint}(2) (first and third terms) and Lemma~\ref{lm:lem:qpts}(3) (the other terms), $\theta_k\to0$ as $k\to\infty$, since $\varepsilon_k\to0$ and the bounds depend on $O_k$ only through $\varepsilon_k$. By \eqref{lm:eq:qdist},
\[
 \operatorname{dist}(J,X\boxplus J_0)^2\le(1-\varepsilon_k)\theta_k^2+\eta_{J,X\boxplus J_0}(\varepsilon_k)\longrightarrow0\qquad(k\to\infty).
\]
Hence $J=X\boxplus J_0$, which is $(\mathrm F)$ for $\Lambda_S|_{\mathbb P^1(\F_p)}$ at $(C,y,\omega,s)$.
\end{proof}

\begin{remark}\label{lm:rem:norm}
Replacing $\operatorname{rel}$ by $c\operatorname{rel}$ ($c>0$) leaves the steps of points, the scalar multiplication and the lattice operations defining $I^\sharp$ unchanged and multiplies the coupling measures by $c$, hence the distance by $c^{1/2}$.

The midpoint inequality \eqref{rp:eq:CN} is homogeneous of degree $2$ in the distance, and $\mathcal I$ is a limit of points defined by lattice operations; so $\boxplus$, $\mathcal I$ and the identity $(\mathrm F)$ do not change.
\end{remark}


\subsection{Even integral weights on bounded exact models}\label{ln:sss:int}
We prove the identity for even integral weights on bounded exact models (Proposition~\ref{ll:inp:int}). The action $\rho$ of a bounded exact model extends to $\operatorname{SL}_2$ of every field containing $K$ (Lemma~\ref{ln:lem:alg}). For the nodes $C$ and the weights $a=2n$ we construct two pairs of forms $\mathbf b,\mathbf b'$ with $\det(\mathbf b,\mathbf b')=\prod_{v\in C}l_v^{2n_v}$ (Lemma~\ref{ln:lem:split}); they determine $\sigma^*_a$ and the optimal pairs (Lemma~\ref{ln:lem:score}), and the matrix $B$ with columns $\mathbf b/\psi,\mathbf b'/\psi$, $\psi=\prod_vl_v^{n_v}$, carries, through $\rho$, the interpolation modules of $z$ band by band into those of $(a_v\cdot\Lambda_S(v)\boxplus z_v)_v$ (Lemma~\ref{ln:lem:transfer}).

A factorization of $B$ at $s$ and the saturation of the modules (Lemma~\ref{ln:lem:sat}) give an inclusion of steps, and the equality of the means gives the identity (Lemma~\ref{lm:lem:order}). We use the exact models of Definition~\ref{lk:def:model}, Lemmas~\ref{lm:lem:defq} and~\ref{lm:lem:grade}, the saturated finite interpolation $I^\sharp$ of \S\S\ref{gm:sss:model} and~\ref{gm:sss:sat} (Lemmas~\ref{gm:lem:satur}, \ref{gm:lem:satfib}, Proposition~\ref{gm:prop:satproj}), sums of step-finite points (Lemma~\ref{rp:lem:sum}, Proposition~\ref{rp:prop:points}) and the optimal pairs of \S\ref{li:sss:weight}.

We keep the notation of \S\ref{lk:sss:model}; as $P_i$ denotes the steps of $x_S$, we write $W^{(n)}=W\otimes_KS_n$ for the space $P_n$ of \S\ref{rp:sss:interp}, and $E^{(n)}=E\otimes_KS_n$ for a subspace $E\subseteq W$; as $\rho$ denotes the action, the integer $\rho=|N|r$ of \S\ref{gm:sss:model} is written $R$. For a set $A$ of forms with coefficients in $W$ of degree $d$ let $S_\bullet A=\bigcup_{k\ge0}S_kA$.

Throughout, $S$ is a bounded exact model of $\mathcal M$ and $m\ge1$ is an integer with $\pi_i=0$ for $i<-m$ and $i\ge m$ (the condition persists when $m$ grows). Put $E_i=\pi_i\cdot W\in\mathfrak L$, $e_1=(1,0)$, $e_2=(0,1)$, and for $t\in\mathbb P^1(K)$ let $\epsilon_t=g_te_1$, $\epsilon'_t=g_te_2$; so $\epsilon_t=(1,t)$ for $t\in K$, $\epsilon_\infty=(0,1)$, and $\det(\epsilon_t,\epsilon'_t)=1$.

\begin{lemma}[Bounded exact models]\label{ln:lem:basic}
\begin{enumerate}
\item $\sum_{i=-m}^{m-1}\pi_i=1$, $W=\bigoplus_iE_i$, $U_l\cdot E_i\subseteq E_{i-l}$, $V_l\cdot E_i\subseteq E_{i+l}$, $U_l=V_l=0$ for $l\ge2m$, and for $\alpha,\beta\in K$, $t\in K^\times$
\[
 u(\alpha)=\sum_{l<2m}\alpha^lU_l,\qquad v(\beta)=\sum_{l<2m}\beta^lV_l,\qquad \rho(\bar d(t))=\sum_{i=-m}^{m-1}t^{-2i-1}\pi_i .
\]
\item If $T\in\mathfrak L$ is admissible, then $\pi_i\cdot T=E_i\cap T$, $T=\sum_i(E_i\cap T)$ and $\rho(g)\cdot T=T$ for $g\in\operatorname{SL}_2(K)$.
\item $P_j=\sum_{i\ge j}E_i$, and $\rho(g)\cdot P_j=P_j$ for every upper triangular $g\in\operatorname{SL}_2(K)$.
\item $\operatorname{law}(x_S)=\sum_i\lambda(E_i)\,\delta_{i+1/2}$, $\lambda(E_i)=\lambda(E_{-i-1})$, and $\bar x_S=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $n\ge m$, $e_n=\sum_{|k|\le n}\pi_k=\sum_{i=-m}^{m-1}\pi_i$ does not depend on $n$; by Lemma~\ref{lm:lem:grade}(1), $\lambda((1-e_n)\cdot W)=0$, so $(1-e_n)\cdot W=0$ and $e_n=1$. With (M1), $x=\sum_i\pi_ix$ and $\pi_i\pi_j=0$ ($i\ne j$) give $W=\bigoplus_iE_i$.

By (M2), $U_l\pi_j=\pi_{j-l}U_l$ and $V_l\pi_j=\pi_{j+l}V_l$; so $U_l\cdot E_j\subseteq E_{j-l}$, $V_l\cdot E_j\subseteq E_{j+l}$, and $U_l=\sum_jU_l\pi_j=0$, $V_l=0$ for $l\ge2m$. By (M2), $\pi_iu(\alpha)\pi_j=0$ for $j<i$ and $\pi_iu(\alpha)\pi_{i+l}=\alpha^lU_l\pi_{i+l}$, so
\[
 u(\alpha)=\sum_{i,j}\pi_iu(\alpha)\pi_j=\sum_{l\ge0}\alpha^lU_l\sum_i\pi_{i+l}=\sum_l\alpha^lU_l ;
\]
likewise $v(\beta)=\sum_l\beta^lV_l$ from $\pi_jv(\beta)\pi_i=0$ ($j<i$) and $\pi_{i+l}v(\beta)\pi_i=\beta^lV_l\pi_i$. By (M3),
\[
 \rho(\bar d(t))=\sum_i\rho(\bar d(t))\pi_i=\sum_it^{-2i-1}\pi_i.
\]

(2) $\pi_i\cdot T\subseteq T\cap E_i$, and $x\in T\cap E_i$ gives $x=\pi_ix\in\pi_i\cdot T$; for $x\in T$, $x=\sum_i\pi_ix$. The last assertion is Lemma~\ref{lm:lem:grade}(4).

(3) $P_j$ is the least upper bound of the finitely many $\pi_l\cdot W$, $l\ge j$, i.e.\ their sum. An upper triangular $g$ is $\bar d(t)\bar v(\beta)$ with $t^{-1}=g_{11}$, $\beta=g_{12}/g_{11}$; by (1) and (M3), $\rho(g)=\rho(\bar d(t))v(\beta)$ maps $E_i$ into $\sum_{i'\ge i}E_{i'}$, so $\rho(g)\cdot P_j\subseteq P_j$, and the same for $g^{-1}$ gives equality.

(4) By (3) and modularity,
\[
 \lambda(P_j)=\sum_{i\ge j}\lambda(E_i),\qquad \lambda(Q_j)=\sum_{i<j}\lambda(E_i).
\]
As $x_{S,\ge a}=P_{\lceil a-1/2\rceil}$, $\lambda(x_{S,\ge a})=\sum_{i\ge a-1/2}\lambda(E_i)$, which is the law. By (M2), $u(1)\cdot P_i=v(1)\cdot Q_{-i}$ with the definable automorphisms $u(1)=\rho(\bar u(1))$, $v(1)=\rho(\bar v(1))$, so $\lambda(P_i)=\lambda(Q_{-i})$ by Lemma~\ref{rp:lem:end}(2), and
\[
 \lambda(E_i)=\lambda(P_i)-\lambda(P_{i+1})=\lambda(Q_{-i})-\lambda(Q_{-i-1})=\lambda(E_{-i-1}).
\]
Hence $\bar x_S=\sum_i(i+\frac12)\lambda(E_i)=0$, pairing $i$ with $-i-1$.
\end{proof}

\begin{lemma}[Twisted sums]\label{ln:lem:twist}
Let $y$ be a step-finite point all of whose steps are admissible, $n\in\N$ and $G\in\operatorname{SL}_2(K)$.
\begin{enumerate}
\item The point $y'=2n\cdot(\rho(G)\cdot x_S)\boxplus y$ has the steps
\[
 y'_{\ge c}=\rho(G)\cdot\sum_{i=-m}^{m-1}\bigl(E_i\cap y_{\ge c-n(2i+1)}\bigr)\qquad(c\in\R),
\]
and $\bar y'=\bar y$. If $y$ is $r$-integral, then $y'$ is $(r+n(2m-1))$-integral.
\item If $Ge_1\in K^\times\epsilon_t$ with $t\in\mathbb P^1(K)$, then $\rho(G)\cdot x_S=\Lambda_S(t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(2) $g_t^{-1}G$ has first column in $K^\times e_1$, so it is upper triangular, and $\rho(g_t^{-1}G)\cdot x_S=x_S$ by Lemma~\ref{ln:lem:basic}(3). Hence $\rho(G)\cdot x_S=\rho(g_t)\cdot x_S=\Lambda_S(t)$.

(1) By Lemma~\ref{ln:lem:basic}(2), $\rho(G)\cdot y_{\ge c}=y_{\ge c}$; if $n=0$, then $y'=0\boxplus y=y$ (Lemma~\ref{rp:lem:inner}(2)) and the formula holds. Let $n\ge1$ and $w=2n\cdot(\rho(G)\cdot x_S)$, so $w_{\ge t}=\rho(G)\cdot P_{j(t)}$ with $j(t)=\lceil t/2n-\frac12\rceil$. As $w,y$ are step-finite, $y'=w+y$ (Proposition~\ref{rp:prop:points}(1)) and $y'_{\ge c}=\bigvee_tw_{\ge t}\wedge y_{\ge c-t}$, a sum with finitely many distinct terms.

As $\rho(G)\cdot$ is a lattice automorphism fixing the steps of $y$ (Lemma~\ref{rp:lem:end}(2)) and $P_j\cap T=\sum_{i\ge j}(E_i\cap T)$ for admissible $T$ (Lemma~\ref{ln:lem:basic}(2),(3)),
\[
 w_{\ge t}\wedge y_{\ge c-t}=\rho(G)\cdot\sum_{i\ge j(t)}\bigl(E_i\cap y_{\ge c-t}\bigr).
\]
For $i\ge j(t)$, $t\le n(2j(t)+1)\le n(2i+1)$, so $y_{\ge c-t}\subseteq y_{\ge c-n(2i+1)}$; and $t=n(2i+1)$ gives $j(t)=i$. This proves the formula. By Lemma~\ref{rp:lem:sum}(3), $\bar y'=\bar w+\bar y$, and $\bar w=2n\,\bar x_S=0$ by ($\Phi$5) and Lemma~\ref{ln:lem:basic}(4).

The numbers $n(2i+1)$, $-m\le i<m$, are integers in $[-n(2m-1),n(2m-1)]$; so if $y$ is $r$-integral, $y'_{\ge c}=y'_{\ge\lceil c\rceil}$, $y'_{\ge c}=\rho(G)\cdot\sum_iE_i=W$ for $c\le-r-n(2m-1)$ and $y'_{\ge c}=0$ for $c>r+n(2m-1)$.
\end{proof}

\emph{Extension of scalars.} For a field $\mathbb K\supseteq K$ put $W_{\mathbb K}=W\otimes_K\mathbb K$. A $K$-linear map $\varphi$ of $W$ acts on $W_{\mathbb K}$ as $\varphi\otimes1$, still written $\varphi$. For a subring $O\subseteq\mathbb K$ containing $K$ and a $K$-subspace $T\subseteq W$ let $T_O=T\otimes_KO\subseteq W_{\mathbb K}$.

Let $\mathcal A$ be the set of maps $\rho(k)U_l\pi_iV_{l'}$ ($k\in\operatorname{SL}_2(K)$, $l,l'\in\N$, $i\in\Z$); each $\varphi\in\mathcal A$ is definable and $\varphi\cdot T\subseteq T$ for every admissible $T$ (Definition~\ref{lk:def:model}, Lemma~\ref{ln:lem:basic}(2)). For $h\in\operatorname{SL}_2(\mathbb K)$ with $h_{11}\ne0$ put
\[
 \rho^\circ(h)=\sum_{l,l'=0}^{2m-1}\ \sum_{i=-m}^{m-1}h_{21}^{\,l}\,h_{11}^{\,2i+1-l-l'}\,h_{12}^{\,l'}\,U_l\pi_iV_{l'}\qquad(0^0=1).
\]
As $\det h=1$, $h=\bar u(h_{21}/h_{11})\,\bar d(h_{11}^{-1})\,\bar v(h_{12}/h_{11})$; so for $\mathbb K=K$, (M3) and Lemma~\ref{ln:lem:basic}(1) give $\rho^\circ(h)=u(h_{21}/h_{11})\rho(\bar d(h_{11}^{-1}))v(h_{12}/h_{11})=\rho(h)$. For finitely many nonzero $w_1,\dots,w_q\in\mathbb K^2$ there is $x\in K^2$ with $x_1w_{\nu,1}+x_2w_{\nu,2}\ne0$ for all $\nu$: the $x\in K^2$ violating one condition form a $K$-subspace not containing both $e_1,e_2$, and $K^2$ is not a finite union of lines, $K$ being infinite. Then some $k\in\operatorname{SL}_2(K)$ has first covector $x$, and $(kg)_{11}=x_1g_{11}+x_2g_{21}$.

\begin{lemma}[Extension of the action]\label{ln:lem:alg}
Let $\mathbb K\supseteq K$ be a field. There is a homomorphism $\rho_{\mathbb K}$ from $\operatorname{SL}_2(\mathbb K)$ to the group of $\mathbb K$-linear automorphisms of $W_{\mathbb K}$ such that:
\begin{enumerate}
\item $\rho_{\mathbb K}(g)=\rho(g)$ for $g\in\operatorname{SL}_2(K)$ and $\rho_{\mathbb K}(h)=\rho^\circ(h)$ if $h_{11}\ne0$; in particular $\rho_{\mathbb K}(\bar d(t))=\sum_it^{-2i-1}\pi_i$ and $\rho_{\mathbb K}(\bar v(\beta))=\sum_l\beta^lV_l$ for $t\in\mathbb K^\times$, $\beta\in\mathbb K$.
\item For $g\in\operatorname{SL}_2(\mathbb K)$ and $k\in\operatorname{SL}_2(K)$ with $(kg)_{11}\ne0$, $\rho_{\mathbb K}(g)=\rho(k^{-1})\rho^\circ(kg)=\sum_\tau c_\tau\varphi_\tau$ (a finite sum), with $\varphi_\tau\in\mathcal A$ and $c_\tau$ polynomials with coefficients in $K$ in the entries of $g$ and $(kg)_{11}^{-1}$. If the entries of $g$ lie in a subfield $\mathbb K_0\supseteq K$, then $c_\tau\in\mathbb K_0$.
\item Let $O\subseteq\mathbb K$ be a local subring containing $K$ with a $K$-algebra homomorphism $\operatorname{ev}:O\to K$ whose kernel is the maximal ideal, and $g\in\operatorname{SL}_2(O)$. Then $k$ in (2) can be chosen with $(kg)_{11}\in O^\times$; then $c_\tau\in O$ and $\sum_\tau\operatorname{ev}(c_\tau)\varphi_\tau=\rho(\operatorname{ev}(g))$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1.} Let $h,h'\in\operatorname{SL}_2(\mathbb K)$ with $h_{11},h'_{11},(hh')_{11}\ne0$; we show $\rho^\circ(hh')=\rho^\circ(h)\rho^\circ(h')$. Let $\xi=(\alpha,\beta,\gamma,\alpha',\beta',\gamma')$ be indeterminates, $h(\xi)=\left(\begin{smallmatrix}\alpha&\beta\\ \gamma&(1+\beta\gamma)/\alpha\end{smallmatrix}\right)$, $h'(\xi)$ likewise with primed letters, and $\Delta=\alpha\alpha'(\alpha\alpha'+\beta\gamma')\in K[\xi]$; the entries of $h(\xi)$, $h'(\xi)$, $h(\xi)h'(\xi)$ lie in $K[\xi][\Delta^{-1}]$, and $(h(\xi)h'(\xi))_{11}=\alpha\alpha'+\beta\gamma'$.

Fix $w\in W$. By the definition of $\rho^\circ$ there are finitely many linearly independent $w_\nu\in W$ and $e_\nu\in K[\xi][\Delta^{-1}]$ such that for every field $\mathbb K'\supseteq K$ and every $x\in\mathbb K'^6$ with $\Delta(x)\ne0$
\[
 \rho^\circ\bigl(h(x)h'(x)\bigr)w-\rho^\circ(h(x))\rho^\circ(h'(x))w=\sum_\nu e_\nu(x)w_\nu .
\]
For $x\in K^6$ with $\Delta(x)\ne0$ the left side is $\rho(h(x)h'(x))w-\rho(h(x))\rho(h'(x))w=0$. Choose $N$ with $\Delta^Ne_\nu\in K[\xi]$; then $\Delta^{N+1}e_\nu$ vanishes on $K^6$, so $\Delta^{N+1}e_\nu=0$ ($K$ is infinite) and $e_\nu=0$. Every $h$ with $h_{11}\ne0$ is $h(x)$ for its entries; this proves Step~1.

\emph{Step 2.} Let $k\in\operatorname{SL}_2(K)$ and $h\in\operatorname{SL}_2(\mathbb K)$, $h_{11}\ne0$. If $(kh)_{11}\ne0$, then $\rho^\circ(kh)=\rho(k)\rho^\circ(h)$; if $(hk)_{11}\ne0$, then $\rho^\circ(hk)=\rho^\circ(h)\rho(k)$. If $k_{11}\ne0$, this is Step~1 with $\rho^\circ(k)=\rho(k)$.

If $k_{11}=0$, then $k_{12},k_{21}\ne0$; with $k_1=k\bar u(-1)$, $(k_1)_{11}=-k_{12}\ne0$ and $(\bar u(1)h)_{11}=h_{11}$, Step~1 twice gives $\rho^\circ(kh)=\rho(k_1)\rho^\circ(\bar u(1)h)=\rho(k_1)\rho(\bar u(1))\rho^\circ(h)=\rho(k)\rho^\circ(h)$; with $k_2=\bar v(-1)k$, $(k_2)_{11}=-k_{21}\ne0$ and $(h\bar v(1))_{11}=h_{11}$,
\[
 \rho^\circ(hk)=\rho^\circ(h\bar v(1))\rho(k_2)=\rho^\circ(h)\rho(k).
\]

\emph{Step 3.} For $g\in\operatorname{SL}_2(\mathbb K)$ choose $k\in\operatorname{SL}_2(K)$ with $(kg)_{11}\ne0$ (as $ge_1\ne0$) and put $\rho_{\mathbb K}(g)=\rho(k^{-1})\rho^\circ(kg)$. If $k'$ is another choice, Step~2 with $h=kg$ gives $\rho^\circ(k'g)=\rho(k'k^{-1})\rho^\circ(kg)$, so $\rho_{\mathbb K}(g)$ does not depend on $k$.

Taking $k=1$, $\rho_{\mathbb K}(h)=\rho^\circ(h)$ if $h_{11}\ne0$; for $g\in\operatorname{SL}_2(K)$, $\rho_{\mathbb K}(g)=\rho(k^{-1})\rho(kg)=\rho(g)$. By definition $\rho_{\mathbb K}(kg)=\rho(k)\rho_{\mathbb K}(g)$ for $k\in\operatorname{SL}_2(K)$. Also $\rho_{\mathbb K}(gk)=\rho_{\mathbb K}(g)\rho(k)$: choose $k_1$ with $(k_1g)_{11}\ne0\ne(k_1gk)_{11}$; then $\rho_{\mathbb K}(gk)=\rho(k_1^{-1})\rho^\circ(k_1gk)=\rho(k_1^{-1})\rho^\circ(k_1g)\rho(k)$ by Step~2.

\emph{Step 4.} Let $g,g'\in\operatorname{SL}_2(\mathbb K)$. Choose $k\in\operatorname{SL}_2(K)$ with $(kg)_{11}\ne0\ne(kgg')_{11}$, then a column $y\in K^2$ with $(kg)_{11}y_1+(kg)_{12}y_2\ne0$ and $z_0\in K^2$ with $\det(y,z_0)=1$.

With $w=g'e_1\ne0$, $\det(z_0+cy,w)=\det(z_0,w)+c\det(y,w)$ vanishes for at most one $c\in K$ ($y,z_0$ is a basis of $\mathbb K^2$); fix $c$ with $\det(z,w)\ne0$, $z=z_0+cy$, and let $k'=(y,z)\in\operatorname{SL}_2(K)$. Then $(kgk')_{11}\ne0$, and
\[
 (k'^{-1}g')_{11}=z_2w_1-z_1w_2=-\det(z,w)\ne0.
\]
By Steps~1 and~3,
\[
 \rho_{\mathbb K}(gg')=\rho(k^{-1})\rho^\circ\bigl((kgk')(k'^{-1}g')\bigr)=\rho(k^{-1})\rho_{\mathbb K}(kgk')\rho_{\mathbb K}(k'^{-1}g')=\rho_{\mathbb K}(g)\rho_{\mathbb K}(g').
\]
So $\rho_{\mathbb K}$ is a homomorphism with values in automorphisms, and (1) follows from Step~3 and Lemma~\ref{ln:lem:basic}(1) ($\bar d(t)$, $\bar v(\beta)$ have $(1,1)$-entries $t^{-1}$, $1$).

(2) is the definition, with $\varphi_\tau=\rho(k^{-1})U_l\pi_iV_{l'}$. (3) As $\det\operatorname{ev}(g)=1$, $\operatorname{ev}(g_{11})\ne0$ or $\operatorname{ev}(g_{21})\ne0$; take $k=1$ or $k=g_\infty^{-1}$, so that $(kg)_{11}=g_{11}$ or $g_{21}$ is a unit. Then
\[
 c_\tau\in O,\qquad \sum_\tau\operatorname{ev}(c_\tau)\varphi_\tau=\rho(k^{-1})\rho^\circ(k\operatorname{ev}(g))=\rho(\operatorname{ev}(g)).
\]
\end{proof}

\emph{Rational functions.} Let $\mathbb K=K(X,Y)$. For $e\in\Z$ let $\mathbb K_e\subseteq\mathbb K$ be the set of quotients $P/Q$ of forms with $\deg P-\deg Q=e$, together with $0$; $\mathbb K_0$ is a subfield, $\mathbb K_e\mathbb K_{e'}\subseteq\mathbb K_{e+e'}$ and $S_e\subseteq\mathbb K_e$. For $v\in\mathbb P^1(K)$, with $l_v,m_v$ as in \S\ref{gm:sss:sat} ($m_v(v)\ne0$), let $O_v\subseteq\mathbb K_0$ be the ring of quotients $P/Q$ of forms of equal degree with $Q(v)\ne0$, $\operatorname{ev}_v(P/Q)=P(v)/Q(v)$, and $u_v=l_v/m_v$.

Then $\mathbb K_0=K(u_v)$ ($u_v=X/Y-v$, resp.\ $-Y/X$ for $v=\infty$), $O_v$ is the localization of $K[u_v]$ at $u_vK[u_v]$, $\operatorname{ev}_v$ is its residue map, $O_v^\times=O_v\smallsetminus u_vO_v$, and $K[u_v]/u_v^NK[u_v]\to O_v/u_v^NO_v$ is bijective for $N\ge0$. An element $\phi\in W\otimes_K\mathbb K_e$ is \emph{regular at $v$} if $\phi/m_v^e\in W_{O_v}$; then, for a representative $(v_1,v_2)$ of $v$, $\phi(v_1,v_2)=m_v(v_1,v_2)^e\,\operatorname{ev}_v(\phi/m_v^e)$ (with $\operatorname{ev}_v$ acting on the second factor of $W_{O_v}$), which is the value for $\phi\in W^{(e)}$. For an $r$-integral point $z$ and $v\in\mathbb P^1(K)$ put
\[
 \mathcal Z_v(z,r)=\sum_{k=0}^{2r}u_v^k\,(z_{\ge r-k})_{O_v}\subseteq W_{O_v},
\]
an $O_v$-submodule containing $u_v^{2r}W_{O_v}$ ($z_{\ge-r}=W$).

\begin{lemma}[Local conditions]\label{ln:lem:local}
Let $e\in\Z$ and $v\in\mathbb P^1(K)$.
\begin{enumerate}
\item If $\phi\in W\otimes_K\mathbb K_e$ is regular at every point of $\mathbb P^1(K)$, then $\phi\in W^{(e)}$, and $\phi=0$ if $e<0$.
\item Let $z$ be $r$-integral, $e\ge0$ and $f\in W^{(e)}$. Then $f\in C^r_v(z)_e$ if and only if $f/m_v^e\in\mathcal Z_v(z,r)$.
\item If $\varphi_\tau$ ($\tau$ in a finite set) are $K$-linear maps of $W$ with $\varphi_\tau\cdot z_{\ge b}\subseteq z_{\ge b}$ for all $b$, and $c_\tau\in O_v$, then $\sum_\tau c_\tau\varphi_\tau$ maps $\mathcal Z_v(z,r)$ into itself.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\phi=\sum_\nu w_\nu\otimes\phi_\nu$ with linearly independent $w_\nu\in W$ and $\phi_\nu\in\mathbb K_e$; extending $(w_\nu)$ to a basis of $W$, $\phi/m_v^e\in W_{O_v}$ if and only if all $\phi_\nu/m_v^e\in O_v$. Let $\phi_\nu=P/Q\ne0$ with coprime forms $P,Q$.

If $Q\notin K$, then $Q$ has a linear factor $l_w$ ($K$ is algebraically closed) and $P(w)\ne0$, so $\phi_\nu/m_w^e=(P/m_w^{\deg P})(Q/m_w^{\deg Q})^{-1}$ with $P/m_w^{\deg P}\in O_w^\times$ and $Q/m_w^{\deg Q}\in u_wO_w$, which is not in $O_w$. Hence $Q\in K^\times$ and $\phi_\nu$ is a form of degree $e\ge0$.

(2) The forms $l_v^jm_v^{e-j}$ ($0\le j\le e$) are a basis of $S_e$; write $f=\sum_jc_jl_v^jm_v^{e-j}$, $c_j\in W$. As in \S\ref{gm:sss:model} (for $v=\infty$, with $m_\infty=X$, as in \S\ref{gm:sss:sat}), $f\in C^r_v(z)_e=\sum_jl_v^j(z_{\ge r-j})^{(e-j)}$ if and only if $c_j\in z_{\ge r-j}$ for all $j$ (automatic for $j\ge2r$), and $f/m_v^e=\sum_ju_v^jc_j$.

This gives ``only if''. Conversely let $\sum_ju_v^jc_j=\sum_{k\le2r}u_v^k\psi_k$ with $\psi_k\in(z_{\ge r-k})_{O_v}$. Modulo $u_v^{2r}$, by the bijection $K[u_v]/u_v^{2r}\to O_v/u_v^{2r}O_v$, $\psi_k\equiv\sum_{k'<2r}u_v^{k'}\psi_{kk'}$ with $\psi_{kk'}\in z_{\ge r-k}$; comparing coefficients in $W\otimes_KK[u_v]/u_v^{2r}$, $c_j=\sum_{k+k'=j}\psi_{kk'}\in z_{\ge r-j}$ for $j<2r$, as $z$ is decreasing.

(3) For $w\in z_{\ge r-k}$ and $o,c\in O_v$,
\[
 (c\varphi_\tau)(w\otimes o)=\varphi_\tau w\otimes co\in(z_{\ge r-k})_{O_v}.
\]
\end{proof}

\begin{lemma}[Saturated modules]\label{ln:lem:sat}
Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, $R=|N|r$, and $d,n\ge0$.
\begin{enumerate}
\item $S_kA_e(\mathfrak d)\subseteq S_{k-e'+e}A_{e'}(\mathfrak d)$ for $0\le e\le e'\le e+k$, and $B_n(\mathfrak d,d)=\{f\in W^{(n)}:\ Pf\in S_\bullet A_d(\mathfrak d)$ for some nonzero form $P\}$.
\item Let $\varphi$ be a definable map with $\varphi\cdot z_{v,\ge b}\subseteq z_{v,\ge b}$ for all $v\in N$, $b\in\R$. Then $\varphi\cdot A_n(\mathfrak d)\subseteq A_n(\mathfrak d)$, $\varphi\cdot B_n(\mathfrak d,d)\subseteq B_n(\mathfrak d,d)$ and $\varphi\cdot I^\sharp(\mathfrak d;s)_{\ge a}\subseteq I^\sharp(\mathfrak d;s)_{\ge a}$ for $s\in\mathbb P^1(K)$, $a\in\R$. In particular, if $z_v\in Y_S$ for all $v\in N$, the steps of $I^\sharp(\mathfrak d;s)$ are admissible.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $S_kA_e$ is the sum of the sets $\mu A_e$ over monomials $\mu$ of degree $k$; write $\mu=\mu'\mu''$ with $\deg\mu''=e'-e$, and use $\mu''A_e\subseteq A_{e'}$ (\S\ref{gm:sss:model}). Let $f\in B_n(\mathfrak d,d)$ and $d_0=\min(d,2R)$: $\pi_Nf\in S_\bullet A_{d_0}$, and $Y^{d-d_0}\pi_Nf\in S_\bullet A_d$ by the first assertion.

Conversely let $Pf\in S_kA_d$ with $P\ne0$ a form. If $d\ge2R$, then $f\in W^{(n)}=B_n(\mathfrak d,d)$ by \eqref{gm:eq:piN}. If $d<2R$, then $\pi_NPf\in S_{k+2R}A_d$ with $k+2R=(n+\deg P)+2R-d$, so $Pf\in B_{n+\deg P}(\mathfrak d,d)$ and $f\in B_n(\mathfrak d,d)$ by Lemma~\ref{gm:lem:satur}(2).

(2) $\varphi$ acts coefficientwise and commutes with matrices over $K$ (Lemma~\ref{rp:lem:end}(1)); so $\varphi\cdot(l_v^jT^{(n-j)})=l_v^j(\varphi\cdot T)^{(n-j)}$, $\varphi\cdot A_n\subseteq A_n$, $\varphi\cdot(hA)=h(\varphi\cdot A)$ for forms $h$, $\varphi\cdot B_n(\mathfrak d,d)\subseteq B_n(\mathfrak d,d)$ and $\varphi\cdot\operatorname{ev}_sB=\operatorname{ev}_s(\varphi\cdot B)$.

By Lemma~\ref{lm:lem:defq}(2), $\varphi\cdot\bigvee_nT_n$ is the least upper bound of the $\varphi\cdot T_n\subseteq T_n$. The last assertion applies this to $\pi_i,U_l,V_l$.
\end{proof}

\emph{Pairs of forms.} For $t\in\mathbb P^1(\F_p)$ and a pair $\mathbf x=(x_1,x_2)$ of forms put $\Delta_t(\mathbf x)=\det(\epsilon_t,\mathbf x)$, so $\Delta_t(\mathbf x)=x_2-tx_1$ for $t\in\F_p$ and $\Delta_\infty(\mathbf x)=-x_1$. As $\mathbf x=\det(\mathbf x,\epsilon'_t)\epsilon_t+\Delta_t(\mathbf x)\epsilon'_t$,
\begin{equation}\label{ln:eq:cramer}
 \det(\mathbf x,\mathbf y)=\det(\mathbf x,\epsilon'_t)\,\Delta_t(\mathbf y)-\Delta_t(\mathbf x)\,\det(\mathbf y,\epsilon'_t).
\end{equation}
A pair $\mathbf q$ of forms over $\F_p$ is \emph{primitive} if $q_1,q_2$ have no common factor of positive degree in $\F_p[X,Y]$. Let $C\subseteq\mathbb P^1(\F_p)$ be finite, $n\in\N^C$, $|n|=\sum_{v\in C}n_v$, $\psi=\prod_{v\in C}l_v^{n_v}\in\F_p[X,Y]_{|n|}$, and for $k\in\N$ let $\mathcal M_k$ be the $\F_p$-space of pairs $\mathbf x$ of forms of degree $k$ over $\F_p$ with $l_v^{2n_v}\mid\Delta_v(\mathbf x)$ for $v\in C$. By \eqref{ln:eq:cramer}, $l_v^{2n_v}\mid\det(\mathbf x,\mathbf y)$ for $\mathbf x,\mathbf y\in\bigcup_k\mathcal M_k$ and $v\in C$.

\begin{lemma}[Splitting]\label{ln:lem:split}
There are integers $0\le D\le|n|\le D'$ with $D+D'=2|n|$, pairs $\mathbf b\in\mathcal M_D$, $\mathbf b'\in\mathcal M_{D'}$ with $\det(\mathbf b,\mathbf b')=\psi^2$, and a primitive pair $\mathbf q$ with $\mathbf b=g_0\mathbf q$, where $g_0=\prod_{v\in C}l_v^{k_v}$, $k_v\in\N$, and $\operatorname{ord}_{l_v}\Delta_v(\mathbf b)=2n_v$ whenever $k_v\ge1$.
\end{lemma}

\begin{proof}
$\mathcal M_k$ is the kernel of the $\F_p$-linear map $\mathbf x\mapsto(\Delta_v(\mathbf x)\bmod l_v^{2n_v})_{v\in C}$ into a space of dimension $\le2|n|$, so $\dim\mathcal M_k\ge2(k+1)-2|n|$. Let $D$ be the least $k$ with $\mathcal M_k\ne0$; $D\le|n|$. Fix $0\ne\mathbf b\in\mathcal M_D$ and let $\pi$ be an irreducible common factor of $b_1,b_2$.

If $\pi\ne l_v$ (up to $\F_p^\times$) for all $v\in C$, then $\mathbf b/\pi\in\mathcal M_{D-\deg\pi}$; if $\pi=l_v$ and $\operatorname{ord}_{l_v}\Delta_v(\mathbf b)\ge2n_v+1$, then $\mathbf b/l_v\in\mathcal M_{D-1}$. Both contradict the minimality of $D$; this gives $\mathbf b=g_0\mathbf q$ as stated.

Let $D'=2|n|-D\ge D$. If $\mathbf x\in\mathcal M_{D'}$ and $\det(\mathbf b,\mathbf x)=0$, then $\det(\mathbf q,\mathbf x)=0$, so $\mathbf x=t\mathbf q$ with a form $t$ (as $\mathbf q$ is primitive). For $k_v\ge1$, $\operatorname{ord}_{l_v}\Delta_v(\mathbf q)=2n_v-k_v$ and $\operatorname{ord}_{l_v}(t\Delta_v(\mathbf q))\ge2n_v$, so $l_v^{k_v}\mid t$; hence $g_0\mid t$ and $\mathbf x\in S_{D'-D}\mathbf b$.

As $\dim\mathcal M_{D'}\ge2(D'+1)-2|n|=D'-D+2>D'-D+1$, there is $\mathbf x\in\mathcal M_{D'}$ with $\det(\mathbf b,\mathbf x)\ne0$. It has degree $D+D'=2|n|$ and is divisible by $\prod_vl_v^{2n_v}=\psi^2$ (the $l_v$ are pairwise non-proportional); so $\det(\mathbf b,\mathbf x)=c\psi^2$ with $c\in\F_p^\times$, and $\mathbf b'=c^{-1}\mathbf x$.
\end{proof}

\begin{lemma}[Optimal pairs and the splitting]\label{ln:lem:score}
In the setting of Lemma~\ref{ln:lem:split}, let $a=(2n_v)_{v\in C}$ and $h=|n|-D\ge0$. For a coprime pair $(f,g)$ with $e=D(f,g)$ put $\hat{\mathbf q}(f,g)=(Y^ef(X/Y),Y^eg(X/Y))$.
\begin{enumerate}
\item $\hat{\mathbf q}=\hat{\mathbf q}(f,g)$ is primitive of degree $e$; $h_v(f,g)=0$ if and only if $\Delta_v(\hat{\mathbf q})=0$, and otherwise $m_v(f,g)=\operatorname{ord}_{l_v}\Delta_v(\hat{\mathbf q})$; and for $s\in\mathbb P^1(\F_p)$ with a representative $(s_1,s_2)\in\F_p^2$, $\beta_{f,g}(s)=t$ if and only if $\hat{\mathbf q}(s_1,s_2)\in\F_p^\times\epsilon_t$.

The pair $(f_{\mathbf q},g_{\mathbf q})=(q_1(X,1),q_2(X,1))$ is coprime with $\hat{\mathbf q}(f_{\mathbf q},g_{\mathbf q})=\mathbf q$.
\item If $\det(\hat{\mathbf q}(f,g),\mathbf b)\ne0$, then $\sigma_a(f,g)\le-2h$; otherwise $(f,g)=(cf_{\mathbf q},cg_{\mathbf q})$ with $c\in\F_p^\times$.
\item $\sigma_a(f_{\mathbf q},g_{\mathbf q})=2h=\sigma^*_a$. If $(f,g)$ is optimal for $a$, then either $(f,g)=(cf_{\mathbf q},cg_{\mathbf q})$ with $c\in\F_p^\times$, or $h=0$ and $\sigma_a(f,g)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) One of $f,g$ has degree $e$, so $Y$ does not divide both components of $\hat{\mathbf q}$; an irreducible common factor $\pi\ne Y$ would give the common factor $\pi(X,1)$ of positive degree of $f,g$. For $c\in\F_p$, $\Delta_c(\hat{\mathbf q})=Y^e(g-cf)(X/Y)$, and if $g-cf=(X-c)^kP_1$ with $P_1(c)\ne0$, then $\Delta_c(\hat{\mathbf q})=(X-cY)^kY^{e-k}P_1(X/Y)$ with $Y^{e-k}P_1(X/Y)$ not vanishing at $(c,1)$; and $\Delta_\infty(\hat{\mathbf q})=-Y^ef(X/Y)$ has $Y$-order $e-\deg f$ for $f\ne0$.

The values $\hat{\mathbf q}(c,1)=(f(c),g(c))$, $\hat{\mathbf q}(1,0)=(f_e,g_e)$ and the definition $[x:y]=t\iff(x,y)\in\F_p^\times\epsilon_t$ give the assertion on $\beta_{f,g}$. For a primitive $\mathbf q$ of degree $e'$, $Y$ does not divide both $q_i$, so $D(f_{\mathbf q},g_{\mathbf q})=e'$ and homogenizing returns $\mathbf q$; a common irreducible factor $\pi_0$ of $f_{\mathbf q},g_{\mathbf q}$ would give the common factor $Y^{\deg\pi_0}\pi_0(X/Y)$ of $q_1,q_2$; $\F_p[X]$ being a principal ideal domain, the pair is coprime.

(2) Put $\hat{\mathbf q}=\hat{\mathbf q}(f,g)$ and $m_v=\operatorname{ord}_{l_v}\Delta_v(\hat{\mathbf q})$ ($m_v=\infty$ if $\Delta_v(\hat{\mathbf q})=0$). By \eqref{ln:eq:cramer}, $l_v^{\min(m_v,2n_v)}$ divides $\det(\hat{\mathbf q},\mathbf b)$, a nonzero form of degree $e+D$; so $\sum_{v\in C}\min(m_v,2n_v)\le e+D$. In each case of the definition, $t^a_v(f,g)\le2\min(m_v,2n_v)-2n_v$. Hence
\[
 \sigma_a(f,g)\le2(e+D)-2|n|-2e=-2h .
\]
If $\det(\hat{\mathbf q},\mathbf b)=0$, then $\det(\hat{\mathbf q},\mathbf q)=0$, and as both pairs are primitive, $\hat{\mathbf q}=c\mathbf q$ with $c\in\F_p^\times$; dehomogenizing gives $(f,g)=(cf_{\mathbf q},cg_{\mathbf q})$.

(3) Let $e_{\mathbf q}=\deg\mathbf q=D-\deg g_0$. For $v\in C$, $\operatorname{ord}_{l_v}\Delta_v(\mathbf q)=\operatorname{ord}_{l_v}\Delta_v(\mathbf b)-k_v\ge2n_v-k_v$, and $\min(2n_v,2m-2n_v)$ is nondecreasing in $m$; so $t^a_v(f_{\mathbf q},g_{\mathbf q})\ge2n_v-2k_v$, and with $\sum_vk_v=\deg g_0$,
\[
 \sigma_a(f_{\mathbf q},g_{\mathbf q})\ge2|n|-2\deg g_0-2e_{\mathbf q}=2|n|-2D=2h .
\]
As $g_0\det(\mathbf q,\mathbf b')=\psi^2\ne0$ and $\mathbf b'\in\mathcal M_{D'}$, the argument of (2) with $(\mathbf b',D')$ gives
\[
 \sigma_a(f_{\mathbf q},g_{\mathbf q})\le2(e_{\mathbf q}+D')-2|n|-2e_{\mathbf q}=2h.
\]
By (2), every coprime pair has $\sigma_a=2h$ (a multiple of $(f_{\mathbf q},g_{\mathbf q})$) or $\sigma_a\le-2h\le2h$; so $\sigma^*_a=2h$. If $(f,g)$ is optimal and not such a multiple, then $2h=\sigma_a(f,g)\le-2h$, so $h=0=\sigma_a(f,g)$.
\end{proof}

\begin{lemma}[Transfer of interpolation modules]\label{ln:lem:transfer}
In the setting of Lemma~\ref{ln:lem:split}, let $h=|n|-D$, $a=(2n_v)_v$, $r\in\N$, $z=(z_v)_{v\in C}$ $r$-integral points with $z_v\in Y_S$, $M=(2m-1)\max_vn_v$ ($M=0$ if $C=\varnothing$), $r'=r+M$, $z'_v=a_v\cdot\Lambda_S(v)\boxplus z_v$, $\psi_M=\prod_{v\in C}l_v^M$, $B\in\operatorname{SL}_2(\mathbb K)$ the matrix with columns $\mathbf b/\psi$, $\mathbf b'/\psi$, and $\mathfrak T=\psi_M\,\rho_{\mathbb K}(B)$ on $W_{\mathbb K}$.

Then each $z'_v$ is $r'$-integral, and for $e\in\N$, $-m\le j<m$ and $g\in A_e(C,z,r)\cap E_j^{(e)}$,
\[
 \mathfrak Tg\in A_{e'}(C,z',r'),\qquad e'=e+|C|M-h(2j+1)\qquad(A_{e'}=0\text{ for }e'<0).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{ln:lem:twist}(1) with $G=g_v$, $z'_v$ is $r'$-integral and
\begin{equation}\label{ln:eq:zprime}
 z'_{v,\ge c}=\rho(g_v)\cdot\sum_i\bigl(E_i\cap z_{v,\ge c-n_v(2i+1)}\bigr).
\end{equation}
For a linear form $\mu$ let $B_\mu$ have the columns $\mathbf b\mu^h/\psi$, $\mathbf b'\mu^{-h}/\psi$; its entries lie in $\mathbb K_0$ ($D+h=D'-h=|n|$), $\det B_\mu=1$, and $B=B_\mu\bar d(\mu^h)$. By Lemma~\ref{ln:lem:alg}(1),(2), $\rho_{\mathbb K}(B)g=\mu^{-h(2j+1)}\rho_{\mathbb K}(B_\mu)g$ with $\rho_{\mathbb K}(B_\mu)$ a sum $\sum c_\tau\varphi_\tau$, $c_\tau\in\mathbb K_0$; so $\mathfrak Tg\in W\otimes_K\mathbb K_{e'}$.

\emph{Points $w\notin C$.} Take $\mu=m_w$. As $\psi/m_w^{|n|}\in O_w^\times$, $B_{m_w}\in\operatorname{SL}_2(O_w)$, and by Lemma~\ref{ln:lem:alg}(3)
\[
 \mathfrak Tg/m_w^{e'}=\bigl(\psi_M/m_w^{|C|M}\bigr)\,\rho_{\mathbb K}(B_{m_w})\bigl(g/m_w^e\bigr)\in W_{O_w}.
\]

\emph{Points $v\in C$.} Write $m=m_v$, $u=u_v$, $n=n_v$, and $C_v=\bar d(u^n)^{-1}g_v^{-1}B_m$. As $g_v^{-1}\mathbf x=(\det(\mathbf x,\epsilon'_v),\Delta_v(\mathbf x))$,
\[
 C_v=\begin{pmatrix}u^n\det(\mathbf b,\epsilon'_v)m^h/\psi&u^n\det(\mathbf b',\epsilon'_v)m^{-h}/\psi\\ u^{-n}\Delta_v(\mathbf b)m^h/\psi&u^{-n}\Delta_v(\mathbf b')m^{-h}/\psi\end{pmatrix}.
\]
Here $\psi/m^{|n|}\in u^nO_v^\times$ ($l_{v'}/m\in O_v^\times$ for $v'\ne v$), $\det(\mathbf b,\epsilon'_v)/m^D,\det(\mathbf b',\epsilon'_v)/m^{D'}\in O_v$, and $\Delta_v(\mathbf b)/m^D,\Delta_v(\mathbf b')/m^{D'}\in u^{2n}O_v$; so
\[
 C_v\in\operatorname{SL}_2(O_v),\qquad B=g_v\bar d(u^n)C_v\bar d(m^h).
\]
By Lemma~\ref{ln:lem:alg},
\[
 \mathfrak Tg/m^{e'}=\bigl(\psi_M/m^{|C|M}\bigr)\,\rho(g_v)\,\rho_{\mathbb K}(\bar d(u^n))\,\psi_1,\qquad \psi_1=\rho_{\mathbb K}(C_v)\bigl(g/m^e\bigr).
\]
By Lemma~\ref{ln:lem:local}(2), $g/m^e\in\mathcal Z_v(z_v,r)$; by Lemma~\ref{ln:lem:alg}(3) and Lemma~\ref{ln:lem:local}(3) (the maps in $\mathcal A$ preserve the admissible steps of $z_v$), $\psi_1\in\mathcal Z_v(z_v,r)$, and $\pi_i\psi_1\in\sum_ku^k(E_i\cap z_{v,\ge r-k})_{O_v}$ (Lemma~\ref{ln:lem:basic}(2)). As $\psi_M/m^{|C|M}\in u^MO_v^\times$ and $\rho_{\mathbb K}(\bar d(u^n))=\sum_iu^{-n(2i+1)}\pi_i$,
\[
 \bigl(\psi_M/m^{|C|M}\bigr)\rho_{\mathbb K}(\bar d(u^n))\psi_1\in\sum_i\sum_{k=0}^{2r}u^{k'}\bigl(E_i\cap z_{v,\ge r'-k'-n(2i+1)}\bigr)_{O_v},\qquad k'=k+M-n(2i+1)\ge k,
\]
since $n(2i+1)\le n(2m-1)\le M$ and $r-k=r'-k'-n(2i+1)$. By \eqref{ln:eq:zprime}, $\rho(g_v)\cdot(E_i\cap z_{v,\ge r'-k'-n(2i+1)})\subseteq z'_{v,\ge r'-k'}$; so $\mathfrak Tg/m^{e'}\in\mathcal Z_v(z'_v,r')$ (terms with $k'>2r'$ lie in $u^{2r'}W_{O_v}$).

By Lemma~\ref{ln:lem:local}(1), $\mathfrak Tg\in W^{(e')}$, and $\mathfrak Tg=0$ if $e'<0$; by Lemma~\ref{ln:lem:local}(2), $\mathfrak Tg\in C^{r'}_v(z'_v)_{e'}$ for all $v\in C$, i.e.\ $\mathfrak Tg\in A_{e'}(C,z',r')$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ll:inp:int}]
Let $r=\max_vr_v$; every $z_v$ is $r$-integral. Let $D,D',\mathbf b,\mathbf b',\mathbf q,g_0,h$ be as in Lemmas~\ref{ln:lem:split} and~\ref{ln:lem:score}, and $M,r',z',\psi_M,B,\mathfrak T$ as in Lemma~\ref{ln:lem:transfer}; $R=|C|r$, $R'=|C|r'$. Fix $s\in\mathbb P^1(\F_p)$ with a representative $(s_1,s_2)\in\F_p^2$, and write $I=I^\sharp(C,z,r;s)$, $I'=I^\sharp(C,z',r';s)$.

\emph{Step 1.} As $z$ and $z'$ are $r$- resp.\ $r'$-integral, they are admissible at $(0,r)$ resp.\ $(0,r')$, and Proposition~\ref{gm:prop:satproj}(1),(2) with constant sequences gives $\mathcal I(C,z;s)=I$ and $\mathcal I(C,z';s)=I'$.

\emph{Step 2: a factorization at $s$.} Let $\mu=m_s$, $e_{\mathbf q}=\deg\mathbf q$, $\varphi_s=g_0\mu^{h+e_{\mathbf q}}/\psi\in\mathbb K_0^\times$ and $\tilde{\mathbf q}=\mathbf q/\mu^{e_{\mathbf q}}\in O_s^2$. As $\mathbf q$ is primitive over $\F_p$ and $l_s$ has coefficients in $\F_p$, $\mathbf q(s_1,s_2)\ne0$, so $\operatorname{ev}_s(\tilde{\mathbf q})\ne0$.

Choose $q_0\in K^2$ with $\det(\operatorname{ev}_s\tilde{\mathbf q},q_0)=1$; then $\vartheta=\det(\tilde{\mathbf q},q_0)\in O_s^\times$ and $G=(\tilde{\mathbf q},\vartheta^{-1}q_0)\in\operatorname{SL}_2(O_s)$. Let $t=\beta_{f_{\mathbf q},g_{\mathbf q}}(s)$.

The first column of $G(s)=\operatorname{ev}_s(G)\in\operatorname{SL}_2(K)$ lies in $K^\times\mathbf q(s_1,s_2)=K^\times\epsilon_t$ (Lemma~\ref{ln:lem:score}(1)), so $\rho(G(s))\cdot x_S=\Lambda_S(t)$ by Lemma~\ref{ln:lem:twist}(2).

With $B_\mu$ as in the proof of Lemma~\ref{ln:lem:transfer} ($B=B_\mu\bar d(\mu^h)$), the first column of $B_\mu$ is $\mathbf b\mu^h/\psi=\varphi_s\tilde{\mathbf q}$, so $J=G^{-1}B_\mu\in\operatorname{SL}_2(\mathbb K_0)$ has first column $\varphi_se_1$, i.e.\ $J=\bar d(\varphi_s^{-1})\bar v(\zeta)$ with $\zeta=J_{12}/\varphi_s$, and
\[
 B=G\,\bar d(\varphi_s^{-1})\,\bar v(\zeta)\,\bar d(\mu^h).
\]

\emph{Step 3: for $-m\le i<m$ and $b\in\Z$, $\rho(G(s))\cdot(E_i\cap I_{\ge b})\subseteq I'_{\ge b+h(2i+1)}$.} Let $d=R-b$. If $d<0$, $I_{\ge b}=0$. Let $d\ge0$. By Lemma~\ref{ln:lem:sat}(2) and Lemma~\ref{ln:lem:basic}(2), $E_i\cap I_{\ge b}=\pi_i\cdot I_{\ge b}$, which by Lemma~\ref{lm:lem:defq}(2) is the least upper bound of the $\operatorname{ev}_s(\pi_i\cdot B_n(C,z,r;d))$, and $\pi_i\cdot B_n\subseteq B_n\cap E_i^{(n)}$.

By Lemma~\ref{lm:lem:defq}(2) for $\rho(G(s))$, it suffices to show $\rho(G(s))\hat f(s_1,s_2)\in I'_{\ge b+h(2i+1)}$ for $\hat f\in B_n(C,z,r;d)\cap E_i^{(n)}$. By Lemma~\ref{ln:lem:sat}(1) there are a nonzero form $P$, forms $h_\nu$ and $g_\nu\in A_d(C,z,r)$ with $P\hat f=\sum_\nu h_\nu g_\nu$; applying $\pi_i$ (Lemma~\ref{ln:lem:sat}(2)) we may assume $g_\nu\in E_i^{(d)}$. Put
\[
 \phi=\rho_{\mathbb K}\bigl(\bar d(\varphi_s^{-1})\bar v(\zeta)\bar d(\mu^h)\bigr)^{-1}\hat f=\sum_{j=i}^{m-1}c_j\,\mu^{h(2j+1)}\,V_{j-i}\hat f,\qquad c_j=\varphi_s^{-2i-1}(-\zeta)^{j-i}\in\mathbb K_0,
\]
by Lemma~\ref{ln:lem:alg}(1) and Lemma~\ref{ln:lem:basic}(1); then $\rho_{\mathbb K}(B)\phi=\rho_{\mathbb K}(G)\hat f$. Each $c_j\mu^{h(2j+1)}$ ($i\le j<m$; the exponent may be negative) is a quotient of forms; choose a nonzero form $P_1$ (a product of denominators) with $P_1c_j\mu^{h(2j+1)}\in S$ for all $j$.

Then $PP_1\phi=\sum_{j,\nu}\bigl(P_1c_j\mu^{h(2j+1)}\bigr)h_\nu V_{j-i}g_\nu$, a sum of products of forms with the $V_{j-i}g_\nu$, with $V_{j-i}g_\nu\in A_d(C,z,r)\cap E_j^{(d)}$ (Lemmas~\ref{ln:lem:sat}(2), \ref{ln:lem:basic}(1)).

Put $d'=d+|C|M-h(2i+1)$. By Lemma~\ref{ln:lem:transfer}, $\mathfrak TV_{j-i}g_\nu\in A_{d'-2h(j-i)}(C,z',r')$, and as $\mathfrak T$ is $\mathbb K$-linear,
\begin{equation}\label{ln:eq:main}
 PP_1\psi_M\,\rho_{\mathbb K}(G)\hat f=\mathfrak T(PP_1\phi)\in\sum_{j=i}^{m-1}S_\bullet A_{d'-2h(j-i)}(C,z',r').
\end{equation}
If $d'<0$, the right side is $0$, so $\rho_{\mathbb K}(G)\hat f=0$ and $\hat f=0$. Let $d'\ge0$. By Lemma~\ref{ln:lem:alg}(3), $\rho_{\mathbb K}(G)=\sum_\tau c'_\tau\varphi_\tau$ with $c'_\tau\in O_s$; choose a form $P_2$ with $P_2(s_1,s_2)\ne0$ and $P_2c'_\tau\in S$ for all $\tau$, and put $f'=P_2\rho_{\mathbb K}(G)\hat f\in W^{(n+\deg P_2)}$.

By \eqref{ln:eq:main} and Lemma~\ref{ln:lem:sat}(1) (first assertion, $2h(j-i)\le4hm$), $Y^{4hm}PP_1\psi_Mf'\in S_\bullet A_{d'}(C,z',r')$, so $f'\in B_{n+\deg P_2}(C,z',r';d')$ by Lemma~\ref{ln:lem:sat}(1), and
\[
 f'(s_1,s_2)\in I'_{\ge R'-d'}=I'_{\ge b+h(2i+1)} .
\]
Finally $f'/\mu^{n+\deg P_2}=(P_2/\mu^{\deg P_2})\rho_{\mathbb K}(G)(\hat f/\mu^n)$, and Lemma~\ref{ln:lem:alg}(3) gives
\[
 f'(s_1,s_2)=P_2(s_1,s_2)\,\rho(G(s))\hat f(s_1,s_2),\qquad P_2(s_1,s_2)\ne0 .
\]

\emph{Step 4: $I'=2h\cdot\Lambda_S(t)\boxplus I$.} The point $I$ is $R$-integral with admissible steps (Lemma~\ref{ln:lem:sat}(2)). By Lemma~\ref{ln:lem:twist}(1) with $G=G(s)$, $y''=2h\cdot\Lambda_S(t)\boxplus I$ has the steps $y''_{\ge c}=\rho(G(s))\cdot\sum_i(E_i\cap I_{\ge c-h(2i+1)})$, which lie in $I'_{\ge c}$ by Step~3 with $b=\lceil c-h(2i+1)\rceil$. By Lemma~\ref{ln:lem:twist}(1), Lemma~\ref{gm:lem:satfib}(1) and Lemma~\ref{ln:lem:twist}(1) for $z'_v$,
\[
 \bar y''=\bar I=\sum_{v\in C}\bar z_v=\sum_{v\in C}\bar z'_v=\bar I' .
\]
Both laws are carried by a bounded interval, so Lemma~\ref{lm:lem:order} gives $\operatorname{dist}(y'',I')=0$.

\emph{Step 5.} Let $(f,g)$ be optimal for $a$. By Lemma~\ref{ln:lem:score}(3), either $(f,g)=(cf_{\mathbf q},cg_{\mathbf q})$, so that $\sigma_a(f,g)=2h$ and $\beta_{f,g}(s)=t$ (\S\ref{li:sss:weight}), and Steps~1 and~4 give the assertion; or $h=0=\sigma_a(f,g)$, and Step~4 gives $I'=0\boxplus I=I=\sigma_a(f,g)\cdot\Lambda_S(\beta_{f,g}(s))\boxplus I$ (Lemma~\ref{rp:lem:inner}(2)).
\end{proof}


\subsection{Construction of exact models}\label{lo:sss:construct}
We prove Proposition~\ref{lk:inp:construct}. The opposite pair $(L(0),L(\infty))$ gives a grading by the cells of Proposition~\ref{op:prop:cells} (Lemma~\ref{lo:lem:grade}); the steps of $L(1)$ satisfy binomial conditions by Proposition~\ref{gm:prop:torfix} (Lemma~\ref{lo:lem:binom}); a flag with these conditions defines lowering operators with the addition law (Lemma~\ref{lo:lem:unip}), and the reversed grading gives the raising operators; the relations of the resulting maps (Lemma~\ref{lo:lem:rel}) and the presentation of $\operatorname{SL}_2(K)$ (Proposition~\ref{lo:inp:pres}, proved by the Bruhat decomposition, Lemmas~\ref{lq:lem:cons} and~\ref{lq:lem:bruhat}) give $\rho$.

We use the calculus of a grading (Lemma~\ref{lo:lem:glue}), definable maps (Definition~\ref{rp:def:end}, Lemmas~\ref{rp:lem:end}, \ref{lm:lem:defq}), cell systems and their functional calculus $T^C_f$ (\S\ref{gm:sss:fcalc}, Lemma~\ref{gm:lem:fcalc}), torus data (Definition~\ref{rp:def:torus}) and their cells (Lemma~\ref{gm:lem:cells}).

We keep the notation of \S\ref{lk:sss:model}; $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $K$ with lattice $\mathfrak L$. Binomial coefficients $\binom xn$ ($x\in\Z$, $n\in\N$) are read in $\F_p\subseteq K$; we use Pascal's rule, the Chu--Vandermonde identity $\binom{x+x'}n=\sum_{a+b=n}\binom xa\binom{x'}b$ ($x,x'\in\Z$; the coefficients of $X^n$ in $(1+X)^{x+x'}=(1+X)^x(1+X)^{x'}$ in $\Z[[X]]$) and $\binom xn=(-1)^n\binom{n-x-1}n$.

For $\alpha\in K^\times$ and $c:\Z\to\Z$ the function $a\mapsto\alpha^{c(i)}$ on $[i\delta,(i+1)\delta)$ is simple, as $\alpha$ has finite order; so is $a\mapsto\binom{c(i)}n$ for $c(i)=\pm i+b$, by Lemma~\ref{gm:lem:lucas}(1).

\begin{lemma}[Grading of an opposite pair]\label{lo:lem:grade}
Let $(n,n',C)$ be a torus datum on $\mathcal M$ (Definition~\ref{rp:def:torus}; for every opposite pair $(n,n')$ the map $C$ exists by Proposition~\ref{op:prop:cells} and is unique by Lemma~\ref{gm:lem:cells}(3)) with $\operatorname{law}(n)$ atomless, $\delta>0$, $A_i=[i\delta,(i+1)\delta)$ and $\pi_i=T^C_{\mathbb 1_{A_i}}$ ($i\in\Z$).
\begin{enumerate}
\item $C(\{t\})=0$, $C([t,\infty))=n_{\ge t}$ and $C((-\infty,t))=C((-\infty,t])=n'_{\ge-t}$ for $t\in\R$; $\operatorname{law}(n')$ is the image of $\operatorname{law}(n)$ under $u\mapsto-u$.
\item The maps $\pi_i$ satisfy (M1) of Definition~\ref{lk:def:model}, with $P_i=n_{\ge i\delta}$, $Q_i=n'_{\ge-i\delta}$, and the point $x_S$ of (M1) has the steps $(x_S)_{\ge a}=n_{\ge\lceil a-1/2\rceil\delta}$.
\item For a simple $f$ with $f=f_i$ on $A_i$, $T^C_f\pi_i=\pi_iT^C_f=f_i\pi_i$. For $c\in\Z$ and $\Pi_c=T^C_{\mathbb 1_{[c\delta,\infty)}}$: $\Pi_c\pi_r=\pi_r\Pi_c=[r\ge c]\,\pi_r$, $\Pi_c\cdot W=P_c$, $(1-\Pi_c)\cdot W=Q_c$, and $\pi_r\cdot Q_c=0$ for $r\ge c$.
\item If $T\in\mathfrak L$ is split by $(n,n')$, then $\pi_i\cdot T\subseteq T$ and $T=(T\cap P_c)+(T\cap Q_c)$ for $i,c\in\Z$.
\item $\tilde C(E)=C(-E)$ defines a torus datum $(n',n,\tilde C)$, $\operatorname{law}(n')$ is atomless, and $T^{\tilde C}_{\mathbb 1_{A_s}}=\pi_{-s-1}$ for $s\in\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\lambda(C(\{t\}))=\operatorname{law}(n)(\{t\})=0$, so
\[
 C(\{t\})=0,\qquad C(E\cup\{t\})=C(E)+C(\{t\})=C(E).
\]
The other identities are Definition~\ref{rp:def:torus}, and
\[
 \operatorname{law}(n')([a,\infty))=\lambda(C((-\infty,-a]))=\operatorname{law}(n)((-\infty,-a]).
\]

(2) By Lemma~\ref{gm:lem:fcalc}(1),(2), $\pi_i$ is a definable idempotent with $\pi_i\cdot W=C(A_i)$, and $\pi_i\pi_j=T^C_{\mathbb 1_{A_i\cap A_j}}=0$ for $i\ne j$. Let $E=[i\delta,\infty)$ and $E_k=[i\delta,(i+k)\delta)$. Then
\[
 \begin{gathered}
 C(E_k)=\sum_{l=i}^{i+k-1}\pi_l\cdot W\subseteq C(E),\\
 \lambda(C(E))-\lambda(C(E_k))=\operatorname{law}(n)(E\smallsetminus E_k)\to0.
 \end{gathered}
\]

If $Z\in\mathfrak L$ contains every $\pi_l\cdot W$, $l\ge i$, then $\lambda(C(E))-\lambda(C(E)\cap Z)\le\lambda(C(E))-\lambda(C(E_k))\to0$, so $C(E)\subseteq Z$ (Lemma~\ref{c0:lem:lambda}(1),(3)). Hence $P_i=C(E)=n_{\ge i\delta}$.

With $E'=(-\infty,i\delta)$ and $E'_k=[(i-k)\delta,i\delta)$, $C(E'_k)=\sum_{l=i-k}^{i-1}\pi_l\cdot W\subseteq C(E')$ and $\lambda(C(E'))-\lambda(C(E'_k))=\operatorname{law}(n)(E'\smallsetminus E'_k)\to0$; if $Z\in\mathfrak L$ contains every $\pi_l\cdot W$, $l<i$, then $\lambda(C(E'))-\lambda(C(E')\cap Z)\le\lambda(C(E'))-\lambda(C(E'_k))\to0$, so $C(E')\subseteq Z$.

Hence $Q_i=C(E')=n'_{\ge-i\delta}$ by (1). The family $a\mapsto n_{\ge\lceil a-1/2\rceil\delta}$ is decreasing, constant on each $(k-\frac12,k+\frac12]$ (hence $x_{\ge a}=\bigwedge_{a'<a}x_{\ge a'}$), and $\bigvee_ax_{\ge a}=W$, $\bigwedge_ax_{\ge a}=0$ as $n$ is a filtration.

As $m\ge\lceil a-\frac12\rceil\iff m+\frac12\ge a$ for $m\in\Z$, $\lambda(x_{\ge a})=\operatorname{law}(n)(\{u:\lfloor u/\delta\rfloor+\frac12\ge a\})$; so $\operatorname{law}(x)$ is the image of $\operatorname{law}(n)$ under $u\mapsto\lfloor u/\delta\rfloor+\frac12$, which has a finite second moment, and $x$ is a point.

(3) The first assertions are Lemma~\ref{gm:lem:fcalc}(2) ($T_fT_g=T_{fg}$, $T_{\mathbb 1_A}=P_A$). $\Pi_c$ is the projection onto $C([c\delta,\infty))=P_c$ along $C((-\infty,c\delta))=Q_c$, and $\pi_r\cdot Q_c\subseteq C(A_r)\cap C((-\infty,c\delta))=C(\varnothing)=0$ for $r\ge c$ (Lemma~\ref{gm:lem:fcalc}(2)).

(4) By Lemma~\ref{gm:lem:cells}(1), $T=(T\cap C(A))+(T\cap C(\R\smallsetminus A))$ for every Borel $A$; so $T^C_{\mathbb 1_A}\cdot T=T\cap C(A)\subseteq T$. Take $A=A_i$ and $A=[c\delta,\infty)$.

(5) $\tilde C$ preserves $\cap$, $\cup$ and $\R$; $\tilde C([a,\infty))=C((-\infty,-a])=n'_{\ge a}$, $\tilde C((-\infty,-a])=n_{\ge a}$, and $\lambda(\tilde C(E))=\operatorname{law}(n)(-E)=\operatorname{law}(n')(E)$ by (1). The set $-A_s$ and $A_{-s-1}$ differ by two points, so $\tilde C(A_s)=C(A_{-s-1})$ and $\tilde C(\R\smallsetminus A_s)=C(\R\smallsetminus A_{-s-1})$ by (1); the projections agree.
\end{proof}

\begin{lemma}[Calculus of a grading]\label{lo:lem:glue}
Let $(\pi_i)_{i\in\Z}$ be definable maps satisfying (M1) of Definition~\ref{lk:def:model}, and $e_m=\sum_{|k|\le m}\pi_k$.
\begin{enumerate}
\item $e_m$ is a definable idempotent, $\lambda((1-e_m)\cdot W)\to0$, and Lemma~\ref{lm:lem:grade}(2) holds.
\item If $g$ is definable and $\pi_ig=0$ for all $i$, or $g\pi_i=0$ for all $i$, then $g=0$.
\item For definable $h_k$ ($k\in\Z$) there is a unique definable $h$ with $h\pi_k=h_k\pi_k$ for all $k$.
\item If $T\in\mathfrak L$, $\pi_i\cdot T\subseteq T$ for all $i$, $g$ is definable and $g\pi_k\cdot T\subseteq T$ for all $k$, then $g\cdot T\subseteq T$.
\item For $c:\Z\to K$ let $T_c$ be the definable map with $T_c\pi_i=c(i)\pi_i$ ((3)). Then $\pi_iT_c=c(i)\pi_i$, $T_cT_{c'}=T_{cc'}$, $T_1=1$, and $T_c\cdot A\subseteq A$ for $A=\pi_i\cdot W$, $P_i$, $Q_i$. For $c\in\Z$ and $\Pi=T_{c''}$, $c''(i)=[i\ge c]$: $\Pi\cdot W=P_c$, $(1-\Pi)\cdot W=Q_c$, $\pi_r\cdot Q_c=0$ for $r\ge c$ and $\pi_r\cdot P_c=0$ for $r<c$; $\pi_c\cdot W=P_c\cap Q_{c+1}$ and $(1-\pi_c)\cdot W=P_{c+1}+Q_c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The proofs of Lemma~\ref{lm:lem:grade}(1),(2) use only (M1).

(2) If $\pi_ig=0$ for all $i$, then $g=(1-e_m)g$, so $\lambda(g\cdot W)\le\lambda((1-e_m)\cdot W)$ for all $m$; if $g\pi_i=0$ for all $i$, then $g=g(1-e_m)$ and $\lambda(g\cdot W)\le\lambda((1-e_m)\cdot W)$ (Lemma~\ref{lm:lem:defq}(1)). In both cases $\lambda(g\cdot W)=0$ by (1), so $g\cdot W=0$.

(3) Uniqueness is (2). Put $H_m=\sum_{|k|\le m}h_k\pi_k$ and $\Gamma_m=\Gamma_{H_m}\cap\pi_1^{-1}(e_m\cdot W)\in\mathcal D(\{1,2\})$, the graph of $H_m$ on $e_m\cdot W$. As $\pi_{\pm(m+1)}e_m=0$, $H_{m+1}=H_m$ on $e_m\cdot W$, so $\Gamma_m\subseteq\Gamma_{m+1}$. Since $\pi_1\Gamma_m=e_m\cdot W$ and $\Gamma_m\cap\pi_1^{-1}0=0$, Lemma~\ref{rp:lem:linalg}(1) gives $\lambda(\Gamma_m)=\lambda(e_m\cdot W)\to1$.

Let $\Gamma=\bigvee_m\Gamma_m$ (Lemma~\ref{c0:lem:lambda}(6)); $\lambda(\Gamma)=1$. As $\pi_1\Gamma\in\mathfrak L$ contains every $e_m\cdot W$, it contains their least upper bound $W$ (proof of Lemma~\ref{lm:lem:grade}(1)); by Lemma~\ref{rp:lem:linalg}(1),
\[
 \lambda(\Gamma\cap\pi_1^{-1}0)=\lambda(\Gamma)-\lambda(\pi_1\Gamma)=0,
\]
so $\Gamma\cap\pi_1^{-1}0=0$.

Hence $\Gamma$ is the graph of a linear map $h$, which is definable, and $(x,h_kx)=(x,H_mx)\in\Gamma_m\subseteq\Gamma$ for $x\in\pi_k\cdot W$, $m\ge|k|$.

(4) $g e_m\cdot T\subseteq\sum_{|k|\le m}g\pi_k\cdot T\subseteq T$ and $g\cdot T\subseteq ge_m\cdot T+g(1-e_m)\cdot W$; so $\lambda(T+g\cdot T)-\lambda(T)\le\lambda((1-e_m)\cdot W)\to0$, and $g\cdot T\subseteq T$ (Lemma~\ref{c0:lem:lambda}(3)).

(5) $\pi_iT_c\pi_k=c(k)\pi_i\pi_k=c(i)\pi_i\pi_k$ for all $k$ gives $\pi_iT_c=c(i)\pi_i$ by (2); $T_cT_{c'}$ and $T_{cc'}$ agree on each $\pi_k$. $T_c\pi_l\cdot W\subseteq\pi_l\cdot W$, so $T_c\cdot P_i\subseteq P_i$ and $T_c\cdot Q_i\subseteq Q_i$ by Lemma~\ref{lm:lem:defq}(2). $\Pi$ and $1-\Pi$ are idempotents with $\Pi\pi_l=[l\ge c]\pi_l$.

As $W$ is the least upper bound of the $e_m\cdot W$ (proof of Lemma~\ref{lm:lem:grade}(1)), Lemma~\ref{lm:lem:defq}(2) gives $\Pi\cdot W=\bigvee_m\Pi e_m\cdot W\subseteq P_c$ and $(1-\Pi)\cdot W\subseteq Q_c$; conversely $(1-\Pi)\pi_l\cdot W=0$ for $l\ge c$ gives $(1-\Pi)\cdot P_c=0$, i.e.\ $P_c\subseteq\Pi\cdot W$, and $\Pi\pi_l\cdot W=0$ for $l<c$ gives $\Pi\cdot Q_c=0$, i.e.\ $Q_c\subseteq(1-\Pi)\cdot W$.

The annihilations follow from $\pi_r\pi_l=0$ ($r\ne l$) and Lemma~\ref{lm:lem:defq}(2). With $\Pi'=T_{c'''}$, $c'''(i)=[i\ge c+1]$: $\pi_c=\Pi(1-\Pi')$ and $1-\pi_c=\Pi'+(1-\Pi)$; so $x\in P_c\cap Q_{c+1}=\Pi\cdot W\cap(1-\Pi')\cdot W$ satisfies $x=\Pi x=(1-\Pi')x$, hence $x=\Pi(1-\Pi')x=\pi_cx\in\pi_c\cdot W$; conversely $\pi_c\cdot W\subseteq P_c\cap Q_{c+1}$, as $P_c$ and $Q_{c+1}$ are upper bounds of $\pi_c\cdot W$ ($c\ge c$, $c<c+1$). Further
\[
 (1-\pi_c)\cdot W\subseteq\Pi'\cdot W+(1-\Pi)\cdot W=P_{c+1}+Q_c\subseteq\ker\pi_c=(1-\pi_c)\cdot W,
\]
the second inclusion by $\pi_c\cdot P_{c+1}=0$ ($c<c+1$) and $\pi_c\cdot Q_c=0$ ($c\ge c$), the annihilations above.
\end{proof}

For the rest of this subsection, $L$ is an atomless projective line of points of $\mathcal M$, $j\in\N$, $\delta=p^{-j}$, $C$ is the map of Proposition~\ref{op:prop:cells} for the opposite pair $(L(0),L(\infty))$, $\pi_i$, $P_i=L(0)_{\ge i\delta}$, $Q_i=L(\infty)_{\ge-i\delta}$ are as in Lemma~\ref{lo:lem:grade}, and $F_c=L(1)_{\ge c\delta}$ ($c\in\Z$). For $b\in\N$ let $B_b$, $B'_b$, $B''_b$ be the maps $T^C_f$ with $f=\binom{-i-1}b$, $\binom{-i}b$, $\binom{i+1}b$ on $A_i$.

\begin{lemma}[Binomial conditions]\label{lo:lem:binom}
For $b\in\N$ and $c\in\Z$: $B_b\cdot F_c\subseteq F_{c-b}$, $B'_b\cdot F_c\subseteq F_{c-b}$ and $B''_b\cdot F_c\subseteq F_{c-b}$.
\end{lemma}

\begin{proof}
$(L(0),L(\infty),C)$ is a torus datum, complete by Lemma~\ref{gm:lem:fcalc}(3), with atomless $\operatorname{law}(L(0))$, and $\mathcal I(L(0),L(1),L(\infty);1)=L(1)$ by (PL2). The function $g^j_b$ of Proposition~\ref{gm:prop:torfix} equals $\binom{-i-1}b$ on $A_i$, so $B_b=\beta^j_b$, and Proposition~\ref{gm:prop:torfix} with $a=c\delta$ gives $B_b\cdot F_c\subseteq F_{c-b}$.

By Pascal's rule $\binom{-i}b=\binom{-i-1}b+\binom{-i-1}{b-1}$, and by the two binomial identities above, with $x=-i-1$, $x'=b-1$,
\[
 \binom{i+1}b=(-1)^b\binom{b-i-2}b=(-1)^b\sum_{m=0}^b\binom{b-1}{b-m}\binom{-i-1}m .
\]
Hence $B'_b=B_b+B_{b-1}$ ($B_{-1}=0$) and $B''_b=(-1)^b\sum_{m\le b}\binom{b-1}{b-m}B_m$ (Lemma~\ref{gm:lem:fcalc}(2)). As $(f+g)\cdot S\subseteq f\cdot S+g\cdot S$, $(cf)\cdot S\subseteq f\cdot S$ (Lemma~\ref{lm:lem:defq}(1)) and $F_{c-m}\subseteq F_{c-b}$ for $m\le b$, the other two inclusions follow.
\end{proof}

\begin{lemma}[Lowering operators]\label{lo:lem:unip}
Let $(n,n',C)$, $\delta$, $\pi_i$, $P_i$, $Q_i$ be as in Lemma~\ref{lo:lem:grade}. Let $y$ be a point opposite to $n'$ with $\operatorname{law}(y)$ atomless, $F_c=y_{\ge c\delta}$, and assume $D_b\cdot F_c\subseteq F_{c-b}$ ($b\in\N$, $c\in\Z$) for $D_b=T^C_f$, $f=\binom{-i}b$ on $A_i$. There are definable maps $U_l$ ($l\in\N$) and $u(\alpha)$ ($\alpha\in K$) such that for $i,j\in\Z$, $l\in\N$, $\alpha,\beta\in K$, $c\in\Z$:
\begin{enumerate}
\item $U_0=1$, $\pi_iU_l=U_l\pi_{i+l}$, $\pi_iu(\alpha)\pi_{i+l}=\alpha^lU_l\pi_{i+l}$, $\pi_iu(\alpha)\pi_j=0$ for $j<i$, and $u(\alpha+\beta)=u(\alpha)u(\beta)$;
\item $u(1)\cdot P_c=F_c$ and $u(\alpha)\cdot Q_c=Q_c$;
\item if $T\in\mathfrak L$ is split by $(n,n')$ and by $(y,n')$, then $U_l\cdot T\subseteq T$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The flags.} Let $C'$ be the map of Proposition~\ref{op:prop:cells} for $(y,n')$. By Lemma~\ref{lo:lem:grade}(1) for $(y,n')$ and for $(n,n')$, $F_c=C'([c\delta,\infty))$, $Q_c=n'_{\ge-c\delta}=C'((-\infty,c\delta))$, and $\operatorname{law}(y)=\operatorname{law}(n)$. Hence
\[
 F_c\cap Q_c=0,\qquad F_c+Q_c=W,\qquad \lambda(F_c)=\lambda(P_c).
\]

Let $\Phi_c=T^{C'}_{\mathbb 1_{[c\delta,\infty)}}$, the projection onto $F_c$ along $Q_c$, and $J_c=\Phi_c\pi_c$. As $(\Phi_c-1)\cdot W\subseteq Q_c$, $(J_c-\pi_c)\cdot W\subseteq Q_c$; by Lemma~\ref{lo:lem:grade}(3)
\begin{equation}\label{lo:eq:J}
 J_c\cdot W\subseteq F_c,\qquad \pi_rJ_c=0\ (r>c),\qquad \pi_cJ_c=\pi_c,\qquad J_c\cdot W\subseteq\pi_c\cdot W+Q_c\subseteq Q_{c+1}.
\end{equation}
\emph{Uniqueness.} If $H$ is definable, $H\cdot W\subseteq F_c$ and $\pi_rH=0$ for $r\ge c$, then $H=0$: by Lemma~\ref{lo:lem:grade}(3), $\pi_r\Pi_cH=[r\ge c]\pi_rH=0$ for all $r$, so $\Pi_cH=0$ (Lemma~\ref{lo:lem:glue}(2)), $H\cdot W=(1-\Pi_c)H\cdot W\subseteq Q_c$, and $H\cdot W\subseteq F_c\cap Q_c=0$.

\emph{Definition.} By Lemma~\ref{lo:lem:glue}(3) there are definable $U_l$ and $u(1)$ with $U_l\pi_k=\pi_{k-l}J_k$ and $u(1)\pi_k=J_k$ ($k\in\Z$). By Lemma~\ref{lo:lem:glue}(2): $U_0=1$, as $(U_0-1)\pi_k=\pi_kJ_k-\pi_k=0$; $\pi_iU_l=U_l\pi_{i+l}$, as both sides vanish on $\pi_k$ for $k\ne i+l$ and equal $\pi_iJ_{i+l}$ on $\pi_{i+l}$.

Also $\pi_iu(1)\pi_{i+l}=\pi_iJ_{i+l}=U_l\pi_{i+l}$ and $\pi_iu(1)\pi_j=\pi_iJ_j=0$ for $j<i$. For $\alpha\in K^\times$ let $S_\alpha=T^C_f$, $f=\alpha^{-i}$ on $A_i$, a definable automorphism with $S_\alpha^{-1}=S_{\alpha^{-1}}$ and $\pi_iS_\alpha=S_\alpha\pi_i=\alpha^{-i}\pi_i$ (Lemmas~\ref{gm:lem:fcalc}(2), \ref{lo:lem:grade}(3)); put $u(\alpha)=S_\alpha u(1)S_\alpha^{-1}$ (for $\alpha=1$ this is $u(1)$) and $u(0)=1$.

Then $\pi_iu(\alpha)\pi_{i+l}=\alpha^{-i}\alpha^{i+l}\pi_iu(1)\pi_{i+l}=\alpha^lU_l\pi_{i+l}$ and $\pi_iu(\alpha)\pi_j=0$ for $j<i$; for $\alpha=0$ both hold with $0^0=1$, as $\pi_i\pi_{i+l}=[l=0]\pi_i$.

\emph{The binomial identity.} Let $i\in\Z$, $n,m\in\N$ and $G=\sum_{b=0}^n\binom i{n-b}D_bJ_i$. By Chu--Vandermonde,
\[
 \pi_rG=\sum_b\binom i{n-b}\binom{-r}b\pi_rJ_i=\binom{i-r}n\pi_rJ_i,
\]
and $G\cdot W\subseteq\sum_bD_b\cdot F_i\subseteq F_{i-n}$ by \eqref{lo:eq:J} and the hypothesis. Let $H=G-J_{i-n}U_n\pi_i$; $H\cdot W\subseteq F_{i-n}$.

For $r>i$, $\pi_rJ_i=0$; for $i-n<r\le i$, $\binom{i-r}n=0$; for $r>i-n$, $\pi_rJ_{i-n}=0$; and
\[
 \pi_{i-n}G=\pi_{i-n}J_i=U_n\pi_i=\pi_{i-n}J_{i-n}U_n\pi_i.
\]
So $\pi_rH=0$ for $r\ge i-n$, and $H=0$ by uniqueness. Applying $\pi_{i-n-m}$, and using $\pi_{i-n-m}J_{i-n}=U_m\pi_{i-n}$, $\pi_{i-n}U_n\pi_i=U_n\pi_i$:
\[
 \binom{n+m}nU_{n+m}\pi_i=\pi_{i-n-m}G=U_mU_n\pi_i .
\]
By Lemma~\ref{lo:lem:glue}(2), $U_mU_n=\binom{m+n}nU_{m+n}$.

\emph{The addition law.} Let $\alpha,\beta\in K$ and $i\le k$. Lemma~\ref{lm:lem:grade}(2) with $F=\{i,\dots,k\}$ (Lemma~\ref{lo:lem:glue}(1)), $U_{j-i}\pi_jU_{k-j}=U_{j-i}U_{k-j}\pi_k$ and the binomial identity give
\[
 \pi_iu(\alpha)u(\beta)\pi_k=\sum_{j=i}^k\alpha^{j-i}\beta^{k-j}U_{j-i}U_{k-j}\pi_k=\sum_{j=i}^k\binom{k-i}{j-i}\alpha^{j-i}\beta^{k-j}U_{k-i}\pi_k=\pi_iu(\alpha+\beta)\pi_k,
\]
and for $k<i$ both sides vanish. Lemma~\ref{lo:lem:glue}(2), applied to $(u(\alpha)u(\beta)-u(\alpha+\beta))\pi_k$ and then to $u(\alpha)u(\beta)-u(\alpha+\beta)$, gives $u(\alpha+\beta)=u(\alpha)u(\beta)$. In particular $u(\alpha)$ is a definable automorphism with inverse $u(-\alpha)$.

(2) For $k\ge c$, $u(1)\cdot(\pi_k\cdot W)=J_k\cdot W\subseteq F_k\subseteq F_c$; by Lemma~\ref{lm:lem:defq}(2), $u(1)\cdot P_c\subseteq F_c$, and $\lambda(u(1)\cdot P_c)=\lambda(P_c)=\lambda(F_c)$ (Lemma~\ref{rp:lem:end}(2)), so $u(1)\cdot P_c=F_c$ (Lemma~\ref{c0:lem:lambda}(3)).

For $k<c$, $u(1)\cdot(\pi_k\cdot W)=J_k\cdot W\subseteq Q_{k+1}\subseteq Q_c$ by \eqref{lo:eq:J}; as $Q_c$ is the least upper bound of $\{\pi_k\cdot W:k<c\}$ in $\mathfrak L$ (Lemma~\ref{lo:lem:grade}(2), (M1)), Lemma~\ref{lm:lem:defq}(2) gives $u(1)\cdot Q_c\subseteq Q_c$.

As $u(1)$ is a definable automorphism ((1)), $\lambda(u(1)\cdot Q_c)=\lambda(Q_c)$ (Lemma~\ref{rp:lem:end}(2)), so $u(1)\cdot Q_c=Q_c$ (Lemma~\ref{c0:lem:lambda}(3)). As $S_\alpha\cdot Q_c=Q_c$ ($S_\alpha$ preserves $C(A)$ for every $A$, Lemma~\ref{gm:lem:fcalc}(2), and is a definable automorphism), $u(\alpha)\cdot Q_c=Q_c$.

(3) By Lemma~\ref{lo:lem:grade}(4) for $(n,n')$, $\pi_i\cdot T\subseteq T$; by Lemma~\ref{gm:lem:cells}(1) for $(y,n',C')$, $T=(T\cap F_c)+(T\cap Q_c)$, so $\Phi_c\cdot T=T\cap F_c$. Hence $U_l\pi_k\cdot T=\pi_{k-l}\Phi_c\pi_k\cdot T\subseteq T$ ($c=k$), and $U_l\cdot T\subseteq T$ by Lemma~\ref{lo:lem:glue}(4).
\end{proof}

We apply Lemma~\ref{lo:lem:unip} twice. First to $(L(0),L(\infty),C)$ and $y=L(1)$: $D_b=B'_b$, and the hypothesis is Lemma~\ref{lo:lem:binom}; this gives $U_l$, $u(\alpha)$. Second to the torus datum $(L(\infty),L(0),\tilde C)$ of Lemma~\ref{lo:lem:grade}(5) and $y=L(1)$: its maps $\tilde\pi_s=\pi_{-s-1}$ have $\tilde P_c=Q_{-c}$, $\tilde Q_c=P_{-c}$, and $D_b=T^{\tilde C}_f$ with $f=\binom{-s}b$ on $A_s$ is $B''_b$ (both act on $\pi_i\cdot W$ by $\binom{-s}b=\binom{i+1}b$, $i=-s-1$; Lemma~\ref{lo:lem:glue}(2)); the hypothesis is Lemma~\ref{lo:lem:binom}.

Write $V_l$, $v(\beta)$ for the maps $U_l$, $u(\beta)$ obtained. With $i=-s-l-1$ the identities of Lemma~\ref{lo:lem:unip}(1),(2) for $\tilde\pi$ read
\begin{equation}\label{lo:eq:V}
\begin{gathered}
 V_0=1,\quad \pi_{i+l}V_l=V_l\pi_i,\quad \pi_{i+l}v(\beta)\pi_i=\beta^lV_l\pi_i,\quad \pi_jv(\beta)\pi_i=0\ (j<i),\\
 v(\alpha+\beta)=v(\alpha)v(\beta),\qquad v(1)\cdot Q_{-c}=F_c,\qquad v(\beta)\cdot P_c=P_c .
\end{gathered}
\end{equation}
Hence $\pi_i,U_l,V_l,u(\alpha),v(\beta)$ satisfy (M1) (Lemma~\ref{lo:lem:grade}(2)) and (M2) ($u(1)\cdot P_c=F_c=v(1)\cdot Q_{-c}$).

\begin{proposition}[Presentation of $\operatorname{SL}_2(K)$]\label{lo:inp:pres}
Let $G$ be a group and $x,y:K\to G$ homomorphisms from the additive group of $K$. For $t\in K^\times$ put $n(t)=x(t)\,y(-t^{-1})\,x(t)$ and $h(t)=n(t)n(1)^{-1}$. Assume, for $t,s\in K^\times$ and $a,b\in K$,
\begin{equation}\label{lq:eq:R}
 \begin{gathered}
 \text{(R1)}\ \ n(t)x(a)n(t)^{-1}=y(-a/t^2),\qquad \text{(R2)}\ \ n(t)y(b)n(t)^{-1}=x(-t^2b),\\
 \text{(R3)}\ \ h(s)h(t)=h(st).
 \end{gathered}
\end{equation}
Then there is a homomorphism $\rho:\operatorname{SL}_2(K)\to G$ with $\rho(\bar u(a))=x(a)$ and $\rho(\bar v(b))=y(b)$ for $a,b\in K$; moreover $\rho(\bar d(t))=h(t)$ for $t\in K^\times$.
\end{proposition}

We prove Proposition~\ref{lo:inp:pres} after two lemmas; they and the proof use only the field structure of $K$. For $t\in K^\times$ put $\bar n(t)=\bar u(t)\bar v(-t^{-1})\bar u(t)$. With the unit vectors $e_1,e_2$ of $K^2$, $E_{21}e_1=e_2$, $E_{21}e_2=0$, $E_{12}=E_{21}^{\mathsf T}$, we have $\bar u(a)=1+aE_{21}$, $\bar v(b)=1+bE_{12}$ and
\begin{equation}\label{lq:eq:nbar}
 \bar n(t)=\begin{pmatrix}0&-t^{-1}\\ t&0\end{pmatrix},\qquad \bar n(t)\bar n(1)^{-1}=\begin{pmatrix}0&-t^{-1}\\ t&0\end{pmatrix}\begin{pmatrix}0&1\\ -1&0\end{pmatrix}=\bar d(t),\qquad \bar n(1)=g_\infty .
\end{equation}
As $\bar n(t)e_1=te_2$ and $\bar n(t)e_2=-t^{-1}e_1$: $\bar n(t)E_{21}\bar n(t)^{-1}=-t^{-2}E_{12}$ and $\bar n(t)E_{12}\bar n(t)^{-1}=-t^2E_{21}$. Hence $\operatorname{SL}_2(K)$ with $x=\bar u$, $y=\bar v$ satisfies (R1)--(R3), with $n=\bar n$ and $h=\bar d$, a homomorphism $K^\times\to\operatorname{SL}_2(K)$.

\begin{lemma}[Consequences of (R1)--(R3)]\label{lq:lem:cons}
Let $G,x,y,n,h$ be as in Proposition~\ref{lo:inp:pres}. For $t,s\in K^\times$ and $a\in K$:
\begin{enumerate}
\item $x(0)=y(0)=1$, $n(t)^{-1}=n(-t)$, $h(1)=1$ and $h(s)^{-1}=h(s^{-1})$;
\item $n(t)=y(-t^{-1})x(t)y(-t^{-1})$ and $n(t)n(s)n(t)^{-1}=n(t^2s^{-1})$;
\item $h(t)x(a)h(t)^{-1}=x(t^2a)$, hence $x(a)h(t)=h(t)x(t^{-2}a)$;
\item $n(t)h(s)n(t)^{-1}=h(s)^{-1}$, hence $h(s)n(1)=n(1)h(s^{-1})$;
\item $n(1)^2=h(-1)$;
\item $y(a)=x(a^{-1})\,n(1)\,h(-a)\,x(a^{-1})$ if $a\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $x,y$ are homomorphisms, so $x(0)=y(0)=1$ and
\[
 n(t)n(-t)=x(t)y(-t^{-1})x(t)x(-t)y(t^{-1})x(-t)=1 .
\]
$h(1)=1$ by definition, and (R3) gives $h(s)h(s^{-1})=h(1)=1$.

(2) Conjugating the three factors of $n(t)=x(t)y(-t^{-1})x(t)$ by $n(t)$, (R1) with $a=t$ and (R2) with $b=-t^{-1}$ give $n(t)=y(-t^{-1})x(t)y(-t^{-1})$. Conjugating the factors of $n(s)$ by $n(t)$, (R1), (R2) and this identity at $t'=t^2s^{-1}$ give
\[
 n(t)n(s)n(t)^{-1}=y(-st^{-2})\,x(t^2s^{-1})\,y(-st^{-2})=n(t^2s^{-1}).
\]

(3) By (1), $h(t)=n(t)n(-1)$; (R1) at $-1$ and (R2) at $t$ give $h(t)x(a)h(t)^{-1}=n(t)y(-a)n(t)^{-1}=x(t^2a)$. With $t^{-2}a$ in place of $a$ this gives $x(a)h(t)=h(t)x(t^{-2}a)$.

(4) By (2), the definition of $h$ and (R3),
\[
\begin{aligned}
 n(t)h(s)n(t)^{-1}&=n(t)n(s)n(t)^{-1}\bigl(n(t)n(1)n(t)^{-1}\bigr)^{-1}=n(t^2s^{-1})n(t^2)^{-1}\\
 &=h(t^2s^{-1})h(t^2)^{-1}=h(s^{-1}).
\end{aligned}
\]
For the second assertion take $t=-1$, so that $n(t)^{-1}=n(1)$ by (1).

(5) By (1),
\[
 h(-1)=n(-1)n(1)^{-1}=n(1)^{-2},
\]
and $h(-1)^2=h(1)=1$ by (R3); so $n(1)^2=h(-1)^{-1}=h(-1)$.

(6) The definition of $n(t)$ gives $y(-t^{-1})=x(-t)n(t)x(-t)$; at $t=-a^{-1}$, with $n(-a^{-1})=h(-a^{-1})n(1)=n(1)h(-a)$ by (4),
$y(a)=x(a^{-1})n(-a^{-1})x(a^{-1})=x(a^{-1})n(1)h(-a)x(a^{-1})$.
\end{proof}

\begin{lemma}[Bruhat decomposition]\label{lq:lem:bruhat}
Every $g\in\operatorname{SL}_2(K)$ is of exactly one of the forms $\bar d(t)\bar u(a)$ ($t\in K^\times$, $a\in K$) and $\bar u(a)\,\bar n(1)\,\bar d(t)\,\bar u(b)$ ($a,b\in K$, $t\in K^\times$), and the parameters $(t,a)$, resp.\ $(a,t,b)$, are determined by $g$.
\end{lemma}

\begin{proof}
By \eqref{lq:eq:nbar},
\[
 \bar d(t)\bar u(a)=\begin{pmatrix}t^{-1}&0\\ ta&t\end{pmatrix},\qquad \bar u(a)\bar n(1)\bar d(t)\bar u(b)=\begin{pmatrix}-tb&-t\\ t^{-1}-tab&-ta\end{pmatrix}.
\]
Let $g=\left(\begin{smallmatrix}g_{11}&g_{12}\\ g_{21}&g_{22}\end{smallmatrix}\right)$, $g_{11}g_{22}-g_{12}g_{21}=1$. The upper right entries are $0$ and $-t\ne0$, so the forms exclude each other. If $g_{12}=0$, then $g_{11}g_{22}=1$, and $g=\bar d(t)\bar u(a)$ if and only if $t=g_{22}$, $a=g_{21}/g_{22}$. If $g_{12}\ne0$, then $g=\bar u(a)\bar n(1)\bar d(t)\bar u(b)$ if and only if $t=-g_{12}$, $b=g_{11}/g_{12}$, $a=g_{22}/g_{12}$, as then $t^{-1}-tab=(g_{11}g_{22}-1)/g_{12}=g_{21}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lo:inp:pres}]
\emph{Definition of $\rho$.} By Lemma~\ref{lq:lem:bruhat} there is a unique map $\rho:\operatorname{SL}_2(K)\to G$ with
\[
 \rho\bigl(\bar d(t)\bar u(a)\bigr)=h(t)x(a),\qquad \rho\bigl(\bar u(a)\bar n(1)\bar d(t)\bar u(b)\bigr)=x(a)\,n(1)\,h(t)\,x(b).
\]
By Lemma~\ref{lq:lem:cons}(1),
\[
 \begin{gathered}
 \rho(1)=h(1)x(0)=1,\qquad \rho(\bar u(c))=x(c),\\
 \rho(\bar d(c))=h(c),\\
 \rho(\bar n(1))=\rho(\bar u(0)\bar n(1)\bar d(1)\bar u(0))=n(1).
 \end{gathered}
\]

\emph{Seven identities.} Let $c\in K$, $c'\in K^\times$, $a,b\in K$, $t\in K^\times$. By (R3) and Lemma~\ref{lq:lem:cons}, in $G$:
\begin{align*}
 &\text{(i)}\ \ x(c)\cdot h(t)x(a)=h(t)\,x(t^{-2}c+a),\\
 &\text{(ii)}\ \ x(c)\cdot x(a)n(1)h(t)x(b)=x(c+a)\,n(1)h(t)x(b),\\
 &\text{(iii)}\ \ h(c')\cdot h(t)x(a)=h(c't)\,x(a),\\
 &\text{(iv)}\ \ h(c')\cdot x(a)n(1)h(t)x(b)=x(c'^2a)\,n(1)\,h(c'^{-1}t)\,x(b),\\
 &\text{(v)}\ \ n(1)\cdot h(t)x(a)=x(0)\,n(1)h(t)x(a),\\
 &\text{(vi)}\ \ n(1)\cdot x(0)n(1)h(t)x(b)=h(-t)\,x(b),
\end{align*}
\[
 \text{(vii)}\ \ n(1)\cdot x(a)n(1)h(t)x(b)=x(-a^{-1})\,n(1)\,h(-at)\,x(b-a^{-1}t^{-2})\qquad(a\ne0).
\]
Here (i) is (3); (ii) holds as $x$ is a homomorphism; (iii) is (R3); (iv) follows from $h(c')x(a)=x(c'^2a)h(c')$ (3), $h(c')n(1)=n(1)h(c'^{-1})$ (4) and (R3); (v) from $x(0)=1$; (vi) from (5) and (R3). For (vii): (R1) at $t=1$ gives $n(1)x(a)=y(-a)n(1)$, so by (5), (R3), (6) and (3),
\[
\begin{aligned}
 n(1)x(a)n(1)h(t)x(b)&=y(-a)h(-t)x(b)=x(-a^{-1})n(1)h(a)\,x(-a^{-1})h(-t)\,x(b)\\
 &=x(-a^{-1})n(1)h(a)h(-t)\,x(-a^{-1}t^{-2})x(b),
\end{aligned}
\]
and $h(a)h(-t)=h(-at)$ by (R3). By the computation after Proposition~\ref{lo:inp:pres}, $(\operatorname{SL}_2(K),\bar u,\bar v)$ satisfies the hypotheses of the proposition with $n=\bar n$ and $h=\bar d$; so (i)--(vii) hold in $\operatorname{SL}_2(K)$ with $x,n,h$ replaced by $\bar u,\bar n,\bar d$.

\emph{Multiplicativity on generators.} Let $\mathcal S=\{\bar u(c):c\in K\}\cup\{\bar d(c'):c'\in K^\times\}\cup\{\bar n(1)\}$. We show $\rho(\sigma g)=\rho(\sigma)\rho(g)$ for $\sigma\in\mathcal S$ and $g\in\operatorname{SL}_2(K)$. Write $g$ in the form of Lemma~\ref{lq:lem:bruhat} and choose the identity among (i)--(vii) for $\sigma$ and the form of $g$ (for $\sigma=\bar n(1)$ and $g=\bar u(a)\bar n(1)\bar d(t)\bar u(b)$: (vi) if $a=0$, (vii) if $a\ne0$).

In $\operatorname{SL}_2(K)$ its right side is a form of Lemma~\ref{lq:lem:bruhat} for $\sigma g$, as $c'^{-1}t,-t,-at\in K^\times$; so $\rho(\sigma g)$ is its right side in $G$, which equals its left side in $G$, i.e.\ $\rho(\sigma)\rho(g)$.

\emph{Homomorphism.} By Lemma~\ref{lq:lem:bruhat} every $g\in\operatorname{SL}_2(K)$ is a product $\sigma_1\cdots\sigma_k$ of elements of $\mathcal S$. By induction on $k$, $\rho(\sigma_1\cdots\sigma_kg')=\rho(\sigma_1)\cdots\rho(\sigma_k)\rho(g')$ for all $g'$; with $g'=1$ this is $\rho(g)=\rho(\sigma_1)\cdots\rho(\sigma_k)$, and hence $\rho(gg')=\rho(g)\rho(g')$.

\emph{Values.} $\rho(\bar u(a))=x(a)$ and $\rho(\bar d(t))=h(t)$ were shown above, and $\rho(\bar v(0))=1=y(0)$. For $b\ne0$, Lemma~\ref{lq:lem:cons}(6) in $\operatorname{SL}_2(K)$ gives the form $\bar v(b)=\bar u(b^{-1})\bar n(1)\bar d(-b)\bar u(b^{-1})$, so $\rho(\bar v(b))=x(b^{-1})n(1)h(-b)x(b^{-1})=y(b)$ by Lemma~\ref{lq:lem:cons}(6) in $G$.
\end{proof}

\begin{lemma}[Relations]\label{lo:lem:rel}
Let $\pi_i,U_l,V_l,u(\alpha),v(\beta)$ be definable maps of $W$ satisfying (M1) and (M2) of Definition~\ref{lk:def:model}, and for $t\in K^\times$ let $n(t)=u(t)v(-t^{-1})u(t)$ and $D(t)=T_c$ with $c(i)=t^{-2i-1}$ (Lemma~\ref{lo:lem:glue}(5)). Then for $t,s\in K^\times$, $a,b\in K$:
\[
 n(t)u(a)n(t)^{-1}=v(-a/t^2),\qquad n(t)v(b)n(t)^{-1}=u(-t^2b),
\]
\[
 n(t)n(1)^{-1}=D(t),\qquad D(s)D(t)=D(st).
\]
\end{lemma}

\begin{proof}
For families $\mathcal A=(A_i)_i$ in $\mathfrak L$ and a definable automorphism $g$ write $g\cdot\mathcal A=(g\cdot A_i)_i$; let $\mathcal P=(P_i)_i$ and $\tilde{\mathcal Q}=(Q_{-i})_i$. We use Lemma~\ref{lo:lem:glue} throughout.

\emph{Step 1: triangularity.} By (M2), $\pi_iu(0)\pi_k=[i=k]\pi_i$ for all $i,k$, so $u(0)=1$ (Lemma~\ref{lo:lem:glue}(2)); likewise $v(0)=1$. Hence $u(\alpha)u(-\alpha)=v(\beta)v(-\beta)=1$, so $u(\alpha),v(\beta)$ are definable automorphisms. Let $c\in\Z$ and $\Pi$ as in Lemma~\ref{lo:lem:glue}(5).

For $k<c$, $\pi_r\Pi u(\alpha)\pi_k=[r\ge c]\pi_ru(\alpha)\pi_k=0$ for all $r$ by (M2), so $\Pi u(\alpha)\pi_k=0$ and $u(\alpha)\pi_k\cdot W\subseteq(1-\Pi)\cdot W=Q_c$; hence $u(\alpha)\cdot Q_c\subseteq Q_c$ (Lemma~\ref{lm:lem:defq}(2)), and with $u(-\alpha)$, $u(\alpha)\cdot Q_c=Q_c$.

For $k\ge c$, $\pi_r(1-\Pi)v(\beta)\pi_k=[r<c]\pi_rv(\beta)\pi_k=0$ for all $r$ by (M2) ($r<c\le k$), so $(1-\Pi)v(\beta)\pi_k=0$ and $v(\beta)\pi_k\cdot W\subseteq\Pi\cdot W=P_c$; hence $v(\beta)\cdot P_c\subseteq P_c$ (Lemma~\ref{lm:lem:defq}(2)), and with $v(-\beta)$, $v(\beta)\cdot P_c=P_c$. Every $T_c$ without zero preserves $P_i$ and $Q_i$ (with its inverse $T_{1/c}$).

\emph{Step 2: torus.} For $t\in K^\times$ let $S_t=T_c$, $c(i)=t^{i}$. Comparing $\pi_i(\cdot)\pi_{i+l}$ and using Lemma~\ref{lo:lem:glue}(2), $S_t^{-1}u(\alpha)S_t=u(t\alpha)$ and $S_t^{-1}v(\beta)S_t=v(t^{-1}\beta)$. As $S_t$ preserves $P_c$ and $Q_c$ (Step 1), (M2) gives, for $s\in K^\times$,
\begin{equation}\label{lo:eq:join}
 u(s)\cdot\mathcal P=S_s^{-1}u(1)\cdot\mathcal P=S_s^{-1}v(1)\cdot\tilde{\mathcal Q}=v(s^{-1})\cdot\tilde{\mathcal Q}.
\end{equation}

\emph{Step 3: the Weyl elements.} By Step 1 and \eqref{lo:eq:join}: $n(t)\cdot\mathcal P=u(t)v(-t^{-1})v(t^{-1})\cdot\tilde{\mathcal Q}=\tilde{\mathcal Q}$, and
\[
 n(t)\cdot\tilde{\mathcal Q}=u(t)v(-t^{-1})\cdot\tilde{\mathcal Q}=u(t)u(-t)\cdot\mathcal P=\mathcal P.
\]
Let $g$ be a definable automorphism with $g\cdot\mathcal P=\tilde{\mathcal Q}$ and $g\cdot\tilde{\mathcal Q}=\mathcal P$.

Then $g\pi_bg^{-1}=\pi_{-b-1}$: by Lemma~\ref{lo:lem:glue}(5), the idempotent $g\pi_bg^{-1}$ has image $Q_{-b}\cap P_{-b-1}=\pi_{-b-1}\cdot W$ and kernel $Q_{-b-1}+P_{-b}=(1-\pi_{-b-1})\cdot W$ ($g$ preserves $+$ and $\cap$, Lemma~\ref{rp:lem:end}(2)); an idempotent is determined by its image and kernel. Hence $\pi_ig=g\pi_{-i-1}$, $g^{-1}\pi_i=\pi_{-i-1}g^{-1}$, and $g\,T_c\,g^{-1}=T_{c'}$ with $c'(i)=c(-i-1)$ (compare on each $\pi_i$).

\emph{Step 4: rigidity.} Let $\mathcal V$ be the set of definable $X$ with $\pi_iX\pi_k=0$ for $i<k$ and $\pi_iX\pi_i=\pi_i$ ($i,k\in\Z$). It contains $v(\beta)$ ((M2), $V_0=1$). It is closed under products: for $X,Y\in\mathcal V$ and $i\le k$, Lemma~\ref{lm:lem:grade}(2) (Lemma~\ref{lo:lem:glue}(1)) with $F=\{r:k\le r\le i\}$ applies, as $\pi_iX\pi_r=0$ for $r>i$ and $\pi_rY\pi_k=0$ for $r<k$; so $\pi_iXY\pi_k=0$ for $i<k$ ($F=\varnothing$) and $\pi_iXY\pi_i=\pi_iX\pi_iY\pi_i=\pi_i$.

It contains $n(t)u(\alpha)n(t)^{-1}$ ($t\in K^\times$, $\alpha\in K$): by Step 3, $\pi_in(t)=n(t)\pi_{-i-1}$ and $n(t)^{-1}\pi_k=\pi_{-k-1}n(t)^{-1}$, so $\pi_in(t)u(\alpha)n(t)^{-1}\pi_k=n(t)\,\pi_{-i-1}u(\alpha)\pi_{-k-1}\,n(t)^{-1}$, which is $0$ for $i<k$ ((M2), as $-k-1<-i-1$) and $n(t)\pi_{-i-1}n(t)^{-1}=\pi_i$ for $i=k$.

If $X\in\mathcal V$ and $X\cdot Q_c\subseteq Q_c$ for all $c\in\Z$, then $X=1$: for $i>k$, $X\pi_k\cdot W\subseteq X\cdot Q_{k+1}\subseteq Q_{k+1}$ and $\pi_i\cdot Q_{k+1}=0$ (Lemma~\ref{lo:lem:glue}(5)), so $\pi_iX\pi_k=0$; hence $\pi_i(X-1)\pi_k=0$ for all $i,k$, so $(X-1)\pi_k=0$ for all $k$ and $X-1=0$ (Lemma~\ref{lo:lem:glue}(2), twice).

\emph{Step 5: the first two relations.} Let $t\in K^\times$, $a\in K$, $n=n(t)$. We claim $nu(a)\cdot\mathcal P=v(-a/t^2)\cdot\tilde{\mathcal Q}$. For $a=0$ this is Step 3. Let $a\ne0$; $nu(a)=u(t)v(-t^{-1})u(t+a)$. If $t+a=0$, then by Step 1 and \eqref{lo:eq:join}, $nu(a)\cdot\mathcal P=u(t)\cdot\mathcal P=v(t^{-1})\cdot\tilde{\mathcal Q}$ and $-a/t^2=t^{-1}$. If $t+a\ne0$, then by \eqref{lo:eq:join} twice, with $\sigma=-t^{-1}+(t+a)^{-1}=-a/(t(t+a))\ne0$,
\[
 nu(a)\cdot\mathcal P=u(t)v(\sigma)\cdot\tilde{\mathcal Q}=u(t)u(\sigma^{-1})\cdot\mathcal P=u(t+\sigma^{-1})\cdot\mathcal P=u(-t^2/a)\cdot\mathcal P=v(-a/t^2)\cdot\tilde{\mathcal Q}.
\]
Let $X=v(a/t^2)\,nu(a)n^{-1}\in\mathcal V$ (Step 4). By Step 3 and the claim, $X\cdot\tilde{\mathcal Q}=v(a/t^2)nu(a)\cdot\mathcal P=\tilde{\mathcal Q}$; so $X=1$ by Step 4, i.e.\ $nu(a)n^{-1}=v(-a/t^2)$. By the addition laws, $n(-t)=n(t)^{-1}$; the first relation for $-t$ and $-t^2b$ gives $n(t)^{-1}u(-t^2b)n(t)=v(b)$, which is the second.

\emph{Step 6: the torus relation.} By Step 2, $n(t)=S_t^{-1}n(1)S_t$, and by Step 3, $n(1)S_tn(1)^{-1}=T_{c'}$ with $c'(i)=t^{-i-1}$. Hence $n(t)n(1)^{-1}=S_t^{-1}T_{c'}=T_c$ with $c(i)=t^{-i}t^{-i-1}=t^{-2i-1}$, i.e.\ $D(t)$, and $D(s)D(t)=D(st)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lk:inp:construct}]
Let $\pi_i,U_l,V_l,u(\alpha),v(\beta)$ be as above; they satisfy (M1) and (M2). By Lemma~\ref{lo:lem:rel}, Proposition~\ref{lo:inp:pres} applies to the group $G$ of definable automorphisms of $W$ and $x=u$, $y=v$ (homomorphisms by (M2)); let $\rho$ be the homomorphism obtained.

Then $\rho(\bar u(\alpha))=u(\alpha)$, $\rho(\bar v(\beta))=v(\beta)$ and
\[
 \rho(\bar d(t))=n(t)n(1)^{-1}=D(t),
\]
so $\rho(\bar d(t))\pi_i=t^{-2i-1}\pi_i$: (M3) holds, and $S=(\pi_i,U_l,V_l,u,v,\rho)$ is an exact model of $\mathcal M$.

\emph{The steps.} By Lemma~\ref{lo:lem:grade}(2),
\[
 \Lambda_S(0)_{\ge a}=x_{S,\ge a}=P_{\lceil a-1/2\rceil}=L(0)_{\ge\lceil a-1/2\rceil\delta}.
\]
By Lemma~\ref{lo:lem:unip}(2),
\[
 \Lambda_S(1)_{\ge a}=u(1)\cdot P_{\lceil a-1/2\rceil}=F_{\lceil a-1/2\rceil}=L(1)_{\ge\lceil a-1/2\rceil\delta}.
\]
As $g_\infty=\bar u(1)\bar v(-1)\bar u(1)$, by Lemma~\ref{lo:lem:unip}(2) and \eqref{lo:eq:V}, for $c\in\Z$
\[
 \rho(g_\infty)\cdot P_c=u(1)v(-1)\cdot F_c=u(1)v(-1)v(1)\cdot Q_{-c}=u(1)\cdot Q_{-c}=Q_{-c}=L(\infty)_{\ge c\delta},
\]
so $\Lambda_S(\infty)_{\ge a}=L(\infty)_{\ge\lceil a-1/2\rceil\delta}$. This is \eqref{lk:eq:modelsteps}.

\emph{$Y_L\subseteq Y_S$.} Let $T$ be a step of a point of $Y_L$; $T$ is split by the three pairs among $L(0),L(1),L(\infty)$. By Lemma~\ref{lo:lem:grade}(4), $\pi_i\cdot T\subseteq T$. By Lemma~\ref{lo:lem:unip}(3) for the first application (pairs $(L(0),L(\infty))$, $(L(1),L(\infty))$), $U_l\cdot T\subseteq T$; for the second (pairs $(L(\infty),L(0))$, $(L(1),L(0))$; splitting by a pair does not depend on its order), $V_l\cdot T\subseteq T$. So $T$ is admissible for $S$.
\end{proof}


\subsection{The doubling step}\label{lk:sss:double}
We prove the doubling step (Proposition~\ref{lj:inp:double}): a projective line of points $L$ of $\mathcal M$ is moved, inside the doubled space $\widetilde{\mathcal M}$ of $\mathcal M$ (Lemma~\ref{lk:lem:double}), by the distance $c/2$ to a projective line of points whose laws are those of $L$ convolved with $\rho_c$. We use translations of points (Lemma~\ref{lk:lem:transl}), points of $\widetilde{\mathcal M}$ graded by a basis of $K^2$ (Lemma~\ref{lk:lem:pairs}), the standard line of $\widetilde{\mathcal M}$ (Lemma~\ref{lk:lem:std}), the behaviour of the projective interpolation under multiplication by $p$ (Lemma~\ref{lk:lem:scale}), and, for the identity (PL2), the jet structure of Theorem~\ref{jt:thm:jet} (Lemma~\ref{lk:lem:sum}).

We keep the notation of \S\ref{li:sss:line}; as in \S\S\ref{gm:sss:sat} and~\ref{jt:sss:input}, $p$ is odd. For a point $x$, $\bar x=\int u\,d\operatorname{law}(x)$ is its mean; for $c>0$ let $\rho_c=\frac12(\delta_{c/2}+\delta_{-c/2})$, a probability measure on $\R$, and let $\ast$ be the convolution of Borel probability measures on $\R$.

\begin{proposition}[Doubling step]\label{lj:inp:double}
Let $L$ be a projective line of points of $\mathcal M$, $i\in\N$ and $c=p^{-i}$. There are a filtered space $\mathcal M'$ over $K$, a morphism $\varphi:\mathcal M\to\mathcal M'$ preserving normalized length and a projective line of points $L'$ of $\mathcal M'$ such that for all $s\in\mathbb P^1(\F_p)$ and $y\in Y_L$
\[
 \operatorname{dist}\bigl(L'(s),\varphi_*L(s)\bigr)\le c/2,\qquad \operatorname{law}(L'(s))=\operatorname{law}(L(s))\ast\rho_c,\qquad \varphi_*y\in Y_{L'} .
\]
\end{proposition}

The proof is given after Lemma~\ref{lk:lem:sum}.

\emph{Translations.} For a point $x$ and $b\in\R$ let $x[b]$ be the family with $x[b]_{\ge a}=x_{\ge a-b}$ $(a\in\R)$; for $b\in\Z$ this is $x[b]$ of \S\ref{gm:sss:sat}. Put $\tau_b=0[b]$, so $(\tau_b)_{\ge a}=W$ for $a\le b$ and $=0$ for $a>b$. Then $x[b][b']_{\ge a}=x[b]_{\ge a-b'}=x_{\ge a-b'-b}=x[b+b']_{\ge a}$, so $x[b][b']=x[b+b']$.

\begin{lemma}[Translations]\label{lk:lem:transl}
Let $x,y$ be points of a filtered space $\mathcal M$ over $K$, $b,b'\in\R$ and $\vartheta>0$.
\begin{enumerate}
\item $x[b]$ is a point, $\nu_{x[b],y[b']}$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto(u+b,v+b')$, and $\operatorname{law}(x[b])=\operatorname{law}(x)\ast\delta_b$. Hence
\[
 \operatorname{dist}(x[b],y[b])=\operatorname{dist}(x,y),\qquad \operatorname{dist}(x[b],x)=|b|,\qquad \langle x[b],y\rangle=\langle x,y\rangle+b\,\bar y,\qquad \langle x,\tau_b\rangle=b\,\bar x .
\]
\item $x[b]\boxplus y[b']=(x\boxplus y)[b+b']$, $x\boxplus\tau_b=x[b]$, $\tau_b\boxplus\tau_{b'}=\tau_{b+b'}$, $\vartheta\cdot(x[b])=(\vartheta\cdot x)[\vartheta b]$ and $\vartheta\cdot\tau_b=\tau_{\vartheta b}$.
\item Let $N\subseteq\mathbb P^1(\F_p)$ be finite, $u=(u_v)_{v\in N}$ points and $s\in\mathbb P^1(K)$. Then $\mathcal I\bigl(N,(u_v[b])_v;s\bigr)=\mathcal I(N,u;s)[|N|b]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $x[b]$ is a filtration, as its steps are those of $x$ reindexed by $a\mapsto a-b$. For $a,a'\in\R$, by \eqref{rp:eq:coupling},
\[
 \lambda\bigl(x[b]_{\ge a}\wedge y[b']_{\ge a'}\bigr)=\lambda\bigl(x_{\ge a-b}\wedge y_{\ge a'-b'}\bigr)=\nu_{x,y}\bigl(\{u+b\ge a,\ v+b'\ge a'\}\bigr).
\]
With $y=x$, $b'=b$ and $a'\to-\infty$ this gives $\operatorname{law}(x[b])=\operatorname{law}(x)\ast\delta_b$, which has a finite second moment; so $x[b]$ is a point (\S\ref{rp:sss:points}), and the uniqueness in Lemma~\ref{rp:lem:coupling} gives the coupling. By Lemma~\ref{rp:lem:metric}(5) and the marginals,
\[
 \operatorname{dist}(x[b],y[b])^2=\int(u-v)^2\,d\nu_{x,y},\qquad \langle x[b],y\rangle=\int(u+b)v\,d\nu_{x,y}=\langle x,y\rangle+b\,\bar y ;
\]
$\nu_{x,x}$ lives on the diagonal, so $\operatorname{dist}(x[b],x)^2=\int b^2\,d\nu_{x,x}=b^2$; and $\langle x,\tau_b\rangle=\langle0,x\rangle+b\,\bar x=b\,\bar x$, as $\nu_{0,x}=\delta_0\otimes\operatorname{law}(x)$.

(2) Let $x,y$ be step-finite. Then $x[b],y[b']$ are step-finite, and by the definition of the sum (\S\ref{rp:sss:points}), with $a''=a-b$,
\[
 (x[b]+y[b'])_{\ge c'}=\bigvee_{a\in\R}x_{\ge a-b}\wedge y_{\ge c'-a-b'}=\bigvee_{a''\in\R}x_{\ge a''}\wedge y_{\ge(c'-b-b')-a''}=\bigl((x+y)[b+b']\bigr)_{\ge c'} .
\]
By Proposition~\ref{rp:prop:points}(1), $x[b]\boxplus y[b']=(x\boxplus y)[b+b']$. For general $x,y$ take step-finite $x_k\to x$, $y_k\to y$ (Lemma~\ref{rp:lem:densecomplete}(1)); by (1) and ($\Phi$2) both sides of the identity for $(x_k,y_k)$ converge to those for $(x,y)$. With $y=0$, $b=0$ and $x\boxplus0=x$ (Lemma~\ref{rp:lem:inner}(2)) we get $x\boxplus\tau_{b'}=x[b']$, and with $x=y=0$, $\tau_b\boxplus\tau_{b'}=\tau_{b+b'}$. Finally
\[
 (\vartheta\cdot x[b])_{\ge a}=x_{\ge a/\vartheta-b}=((\vartheta\cdot x)[\vartheta b])_{\ge a},\qquad \vartheta\cdot0=0.
\]

(3) By (2), $\tau_1\boxplus\tau_{-1}=\tau_0=0$, so $(\tau_1,\tau_{-1})$ and $(\tau_{-1},\tau_1)$ are pairs of opposite points. For $S\in\mathfrak L$, (1) gives $\langle\mathbb 1_S,\tau_1\rangle+\langle\mathbb 1_S,\tau_{-1}\rangle=\bar{\mathbb 1}_S-\bar{\mathbb 1}_S=0$; so every $S\in\mathfrak L$, and hence every point, is split by both pairs (\S\ref{gm:sss:model}). Let $b\ge0$.

By (2), $u_v[b]=u_v\boxplus b\cdot\tau_1$, and Lemma~\ref{wl:lem:transl} for $(n,n')=(\tau_1,\tau_{-1})$ and $c=b$ gives
\[
 \mathcal I\bigl(N,(u_v[b])_v;s\bigr)=\mathcal I(N,u;s)\boxplus(|N|b)\cdot\tau_1=\mathcal I(N,u;s)[|N|b].
\]
For $b<0$ use $(n,n')=(\tau_{-1},\tau_1)$ and $c=-b$, as $(-b)\cdot\tau_{-1}=\tau_b$.
\end{proof}

\emph{The doubled space.} Put $\widetilde W=W\times W$ and identify $\widetilde W^\iota=W^{\iota\times\{1,2\}}$; a matrix $t\in K^{\kappa\times\iota}$ acts on $\widetilde W^\iota$ coordinatewise, i.e.\ as the matrix $t\otimes1\in K^{(\kappa\times\{1,2\})\times(\iota\times\{1,2\})}$. Let
\[
 \widetilde{\mathcal D}(\iota)=\mathcal D(\iota\times\{1,2\}),\qquad \widetilde{\operatorname{rel}}=\tfrac12\operatorname{rel},\qquad \widetilde{\mathcal M}=(\widetilde W,\widetilde{\mathcal D},\widetilde{\operatorname{rel}}),\qquad \varphi(A)=A\times A\quad(A\in\mathcal D(\iota)).
\]
For $w\in W^\iota$ and $e=(e_1,e_2)\in K^2$ put $w\otimes e=(e_1w,e_2w)\in\widetilde W^\iota$, and $A\otimes e=\{w\otimes e:w\in A\}$ for $A\subseteq W^\iota$. For a basis $(e,e')$ of $K^2$ and $A,A'\in\mathcal D(\iota)$ put $\Phi_{e,e'}(A,A')=A\otimes e+A'\otimes e'$.

\begin{lemma}[The doubled space]\label{lk:lem:double}
\begin{enumerate}
\item $\widetilde{\mathcal M}$ is a filtered space over $K$, with normalized length $\widetilde\lambda=\frac12\lambda$, and $\varphi:\mathcal M\to\widetilde{\mathcal M}$ is a morphism preserving normalized length.
\item Let $(e,e')$ be a basis of $K^2$ and $A,A',B,B'\in\mathcal D(\iota)$. Then $\Phi_{e,e'}(A,A')\in\widetilde{\mathcal D}(\iota)$,
\begin{gather*}
 \Phi_{e,e'}(A,A')\cap\Phi_{e,e'}(B,B')=\Phi_{e,e'}(A\cap B,A'\cap B'),\\
 \Phi_{e,e'}(A,A')+\Phi_{e,e'}(B,B')=\Phi_{e,e'}(A+B,A'+B'),
\end{gather*}
$\Phi_{e,e'}(A,A')\subseteq\Phi_{e,e'}(B,B')$ if and only if $A\subseteq B$ and $A'\subseteq B'$, $\widetilde\lambda(\Phi_{e,e'}(A,A'))=\frac12(\lambda(A)+\lambda(A'))$, $\Phi_{e,e'}(A,A)=\varphi(A)$, $\Phi_{e,e'}(A,A')=\Phi_{e',e}(A',A)=\Phi_{\gamma e,\gamma'e'}(A,A')$ for $\gamma,\gamma'\in K^\times$, $\Phi_{e,e'}(W^\iota,W^\iota)=\widetilde W^\iota$ and $\Phi_{e,e'}(0,0)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $t\otimes1$ is a matrix over $K$, (C1) for $\widetilde{\mathcal D}$ is (C1) for $\mathcal D$; (C2)--(C6) for $\widetilde{\operatorname{rel}}$ are (C2)--(C6) for $\operatorname{rel}$ on $\mathcal D(\iota\times\{1,2\})$; and by Lemma~\ref{c0:lem:lambda}(5),
\[
 \widetilde{\operatorname{rel}}(\widetilde W,0)=\frac12\lambda(W\oplus W)=\frac12(\lambda(W)+\lambda(W))=1.
\]

So $\widetilde{\mathcal M}$ is a length category over $K$ with $\widetilde\lambda(\widetilde W)=1$. By Lemma~\ref{c0:lem:lambda}(5),
\[
 \varphi(A)=A\oplus A\in\widetilde{\mathcal D}(\iota),\qquad \widetilde\lambda(\varphi A)=\frac12\cdot2\lambda(A)=\lambda(A).
\]
As $\varphi$ acts coordinatewise, it commutes with $0$, $W^\iota$, $+$, $\cap$, $\varphi(tA)=(t\otimes1)\varphi(A)$ and $\varphi(t^{-1}B)=(t\otimes1)^{-1}\varphi(B)$.

(2) Let $g\in K^{2\times2}$ be the invertible matrix with columns $e,e'$, and $G=1_\iota\otimes g$, the matrix over $K$ with $G(w,w')=w\otimes e+w'\otimes e'$ on $W^\iota\times W^\iota=W^{\iota\times\{1,2\}}$; so $\Phi_{e,e'}(A,A')=G(A\oplus A')\in\widetilde{\mathcal D}(\iota)$ by (C1) and Lemma~\ref{c0:lem:lambda}(5). By Lemma~\ref{c0:lem:lambda}(4) for $G$ and $G^{-1}$, $\lambda(GX)=\lambda(X)$, so
\[
 \widetilde\lambda(\Phi_{e,e'}(A,A'))=\frac12\lambda(A\oplus A')=\frac12(\lambda(A)+\lambda(A')).
\]

As $G$ is bijective and $(A\oplus A')\cap(B\oplus B')=(A\cap B)\oplus(A'\cap B')$, $(A\oplus A')+(B\oplus B')=(A+B)\oplus(A'+B')$, the identities for $\cap$, $+$ and the criterion for inclusion follow. Since $(e,e')$ is a basis, $A\otimes e+A\otimes e'=\{(w_1,w_2):w_1,w_2\in A\}=\varphi(A)$.

Further $\Phi_{e,e'}(A,A')=A\otimes e+A'\otimes e'=\Phi_{e',e}(A',A)$; for $\gamma,\gamma'\in K^\times$, $A\otimes\gamma e=\{(\gamma w)\otimes e:w\in A\}=A\otimes e$ as $\gamma A=A$, so $\Phi_{\gamma e,\gamma'e'}(A,A')=\Phi_{e,e'}(A,A')$; $\Phi_{e,e'}(W^\iota,W^\iota)=\varphi(W^\iota)=W^\iota\times W^\iota=\widetilde W^\iota$; and $\Phi_{e,e'}(0,0)=0\otimes e+0\otimes e'=0$.
\end{proof}

For a basis $(e,e')$ of $K^2$ and points $x_1,x_2$ of $\mathcal M$ let $[x_1,x_2]_{e,e'}$ be the family in $\widetilde{\mathfrak L}=\widetilde{\mathcal D}(\{1\})$ with steps $\Phi_{e,e'}(x_{1,\ge a},x_{2,\ge a})$.

\begin{lemma}[Graded pairs]\label{lk:lem:pairs}
Let $(e,e')$ be a basis of $K^2$, $x_1,x_2,y_1,y_2,x$ points of $\mathcal M$, $\vartheta\ge0$, and write $[x_1,x_2]=[x_1,x_2]_{e,e'}$.
\begin{enumerate}
\item $[x_1,x_2]$ is a point of $\widetilde{\mathcal M}$, $\operatorname{law}([x_1,x_2])=\frac12(\operatorname{law}(x_1)+\operatorname{law}(x_2))$ and $\nu_{[x_1,x_2],[y_1,y_2]}=\frac12(\nu_{x_1,y_1}+\nu_{x_2,y_2})$. Hence
\begin{gather*}
 \operatorname{dist}([x_1,x_2],[y_1,y_2])^2=\tfrac12\bigl(\operatorname{dist}(x_1,y_1)^2+\operatorname{dist}(x_2,y_2)^2\bigr),\\
 \langle[x_1,x_2],[y_1,y_2]\rangle=\tfrac12\bigl(\langle x_1,y_1\rangle+\langle x_2,y_2\rangle\bigr).
\end{gather*}
\item $[x_1,x_2]\boxplus[y_1,y_2]=[x_1\boxplus y_1,x_2\boxplus y_2]$, $\vartheta\cdot[x_1,x_2]=[\vartheta\cdot x_1,\vartheta\cdot x_2]$, $[x_1,x_2]_{e,e'}=[x_2,x_1]_{e',e}$, $[0,0]=0$ and $\varphi_*x=[x,x]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\Phi=\Phi_{e,e'}$. Let $(A_k)$, $(A'_k)$ be decreasing in $\mathfrak L$ with greatest lower bounds $A$, $A'$, and $G$ the greatest lower bound of $(\Phi(A_k,A'_k))$ in $\widetilde{\mathfrak L}$. Then $\Phi(A,A')\subseteq G$, and by Lemma~\ref{c0:lem:lambda}(6) and Lemma~\ref{lk:lem:double}(2)
\[
 \widetilde\lambda(G)=\lim_k\tfrac12\bigl(\lambda(A_k)+\lambda(A'_k)\bigr)=\tfrac12\bigl(\lambda(A)+\lambda(A')\bigr)=\widetilde\lambda(\Phi(A,A')),
\]
so $G=\Phi(A,A')$ by Lemma~\ref{c0:lem:lambda}(3); likewise for least upper bounds of increasing sequences. Hence, by the two facts at the beginning of \S\ref{rp:sss:points}, $[x_1,x_2]$ is decreasing and left continuous, $\bigvee_a[x_1,x_2]_{\ge a}=\Phi(W,W)=\widetilde W$ and $\bigwedge_a[x_1,x_2]_{\ge a}=\Phi(0,0)=0$: it is a filtration. By Lemma~\ref{lk:lem:double}(2),
\begin{gather*}
 \widetilde\lambda\bigl([x_1,x_2]_{\ge a}\bigr)=\tfrac12\bigl(\lambda(x_{1,\ge a})+\lambda(x_{2,\ge a})\bigr),\\ \widetilde\lambda\bigl([x_1,x_2]_{\ge a}\wedge[y_1,y_2]_{\ge b}\bigr)=\tfrac12\bigl(\lambda(x_{1,\ge a}\wedge y_{1,\ge b})+\lambda(x_{2,\ge a}\wedge y_{2,\ge b})\bigr)
\end{gather*}
for $a,b\in\R$. The first identity gives the law, which has a finite second moment; so $[x_1,x_2]$ is a point, and the uniqueness in Lemma~\ref{rp:lem:coupling} gives the coupling. Integrate $(u-v)^2$ and $uv$ (Lemma~\ref{rp:lem:metric}(5)).

(2) For $\vartheta>0$, $(\vartheta\cdot[x_1,x_2])_{\ge a}=[x_1,x_2]_{\ge a/\vartheta}=\Phi(x_{1,\ge a/\vartheta},x_{2,\ge a/\vartheta})=\Phi((\vartheta\cdot x_1)_{\ge a},(\vartheta\cdot x_2)_{\ge a})=[\vartheta\cdot x_1,\vartheta\cdot x_2]_{\ge a}$, and $0\cdot[x_1,x_2]=0=[0,0]$ as $\Phi(W,W)=\widetilde W$, $\Phi(0,0)=0$.

The exchange and $\varphi_*x=[x,x]$ are Lemma~\ref{lk:lem:double}(2). Let $x_i,y_i$ be step-finite. Then $[x_1,x_2]$, $[y_1,y_2]$ are step-finite, and the join defining $([x_1,x_2]+[y_1,y_2])_{\ge c}$ has finitely many distinct terms; by Lemma~\ref{lk:lem:double}(2),
\[
 \bigvee_a\Phi(x_{1,\ge a},x_{2,\ge a})\wedge\Phi(y_{1,\ge c-a},y_{2,\ge c-a})=\Phi\Bigl(\bigvee_ax_{1,\ge a}\wedge y_{1,\ge c-a},\ \bigvee_ax_{2,\ge a}\wedge y_{2,\ge c-a}\Bigr),
\]
i.e.\ $[x_1,x_2]+[y_1,y_2]=[x_1+y_1,x_2+y_2]$, and Proposition~\ref{rp:prop:points}(1) gives the identity for $\boxplus$. For general points take step-finite approximations (Lemma~\ref{rp:lem:densecomplete}(1)); by (1) and ($\Phi$2) both sides are continuous.
\end{proof}

\emph{The standard line.} For $s=(s_1:s_2)\in\mathbb P^1(K)$ let $\ell_s=K\,(s_2,s_1)\subseteq K^2$, so $\ell_s\ne\ell_{s'}$ for $s\ne s'$, and
\[
 \Gamma_s=W\otimes(s_2,s_1)\in\widetilde{\mathfrak L},\qquad n_s=\mathbb 1_{\Gamma_s}[-\tfrac12],
\]
with $\mathbb 1_S$ as in \S\ref{gm:sss:model}; so $n_s$ has the steps $\widetilde W$ ($a\le-\frac12$), $\Gamma_s$ ($-\frac12<a\le\frac12$), $0$ ($a>\frac12$). For $e\in\ell_s\smallsetminus0$, $\Gamma_s=W\otimes e$.

\begin{lemma}[The standard line]\label{lk:lem:std}
Let $s,s'\in\mathbb P^1(K)$, $e\in\ell_s\smallsetminus0$, $(e,e')$ a basis of $K^2$, $c>0$ and $x$ a point of $\mathcal M$.
\begin{enumerate}
\item $c\cdot n_s=[\tau_{c/2},\tau_{-c/2}]_{e,e'}$ and $\varphi_*x\boxplus c\cdot n_s=[x[c/2],x[-c/2]]_{e,e'}$.
\item $s\ne s' \Longrightarrow c\cdot n_s\boxplus c\cdot n_{s'}=0$.
\item Let $T=\{0,1,\infty\}$. Then $\mathcal I\bigl(T,(\mathbb 1_{\Gamma_v})_{v\in T};t\bigr)=\mathbb 1_{\Gamma_t}[1]$ for every $t\in\mathbb P^1(K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $(c\cdot n_s)_{\ge a}=n_{s,\ge a/c}$ is $\widetilde W=\Phi(W,W)$ for $a\le-c/2$, $\Gamma_s=W\otimes e=\Phi(W,0)$ for $-c/2<a\le c/2$, and $0=\Phi(0,0)$ for $a>c/2$; these are the steps of $[\tau_{c/2},\tau_{-c/2}]_{e,e'}$. By Lemma~\ref{lk:lem:pairs}(2) and Lemma~\ref{lk:lem:transl}(2),
\[
 \varphi_*x\boxplus c\cdot n_s=[x\boxplus\tau_{c/2},x\boxplus\tau_{-c/2}]=[x[c/2],x[-c/2]].
\]

(2) Choose $e'\in\ell_{s'}\smallsetminus0$; $(e,e')$ is a basis. By (1) and Lemma~\ref{lk:lem:pairs}(2),
\[
 c\cdot n_{s'}=[\tau_{c/2},\tau_{-c/2}]_{e',e}=[\tau_{-c/2},\tau_{c/2}]_{e,e'},
\]
and by Lemma~\ref{lk:lem:transl}(2)
\[
 c\cdot n_s\boxplus c\cdot n_{s'}=[\tau_{c/2}\boxplus\tau_{-c/2},\tau_{-c/2}\boxplus\tau_{c/2}]_{e,e'}=[\tau_0,\tau_0]_{e,e'}=[0,0]_{e,e'}=0 .
\]

(3) The points $u_v=\mathbb 1_{\Gamma_v}$ are $1$-integral, so the tuple $u$ is admissible at $(0,1)$ in the sense of \S\ref{gm:sss:sat}, and Proposition~\ref{gm:prop:satproj}(1),(2) (with the constant sequence $w^{(k)}=u$) give $\mathcal I(T,u;t)=\mathcal J^t_{0,1}(u)=I^\sharp(\mathfrak d;t)$ for $\mathfrak d=(T,u,1)$, $\rho=3$.

We use the representatives $0=(0:1)$, $1=(1:1)$, $\infty=(1:0)$, and write $f\in P_n=\widetilde W\otimes S_n$ as $f=\sum_kf_kX^kY^{n-k}$, $f_k\in\widetilde W$. Put $e_1=(1,0)$, $e_2=(0,1)$, so
\[
 \Gamma_0=W\otimes e_1,\qquad \Gamma_\infty=W\otimes e_2,\qquad \Gamma_1=W\otimes(1,1).
\]

\emph{The modules $A_n$.} For $v\in T$, $C^1_v(u_v)_n=\Gamma_v^{(n)}+l_v\widetilde W^{(n-1)}$ (\S\ref{gm:sss:model}, as $u_{v,\ge1}=\Gamma_v$ and $u_{v,\ge1-j}=\widetilde W$ for $j\ge1$). Since $\operatorname{ev}_v$ is a matrix and $\operatorname{ev}_v^{-1}(0)=l_vP_{n-1}$ (Lemma~\ref{rp:lem:linalg}(3)), this is $\{f\in P_n:\operatorname{ev}_vf\in\Gamma_v\}$: if $\operatorname{ev}_vf=\gamma\in\Gamma_v$ and $h\in S_n$ with $h(v)=1$, then $\gamma h\in\Gamma_v^{(n)}$ and $f-\gamma h\in l_vP_{n-1}$. Hence
\[
 A_n(\mathfrak d)=\{f\in P_n:\ f(0,1)\in\Gamma_0,\ f(1,1)\in\Gamma_1,\ f(1,0)\in\Gamma_\infty\}.
\]
For $n=0$, $A_0(\mathfrak d)\subseteq\Gamma_0\cap\Gamma_\infty=\Phi_{e_1,e_2}(W,0)\cap\Phi_{e_1,e_2}(0,W)=0$ (Lemma~\ref{lk:lem:double}(2)). For $n=1$ and $f=f_1X+f_0Y$: $f_0=f(0,1)=w\otimes e_1$, $f_1=f(1,0)=w'\otimes e_2$ with $w,w'\in W$, and $f(1,1)=(w,w')\in W\otimes(1,1)$ if and only if $w=w'$. So $A_1(\mathfrak d)=\{f_w:w\in W\}$ with $f_w=(w\otimes e_2)X+(w\otimes e_1)Y$, and, for $t=(t_1:t_2)$,
\begin{equation}\label{lk:eq:A1}
 \operatorname{ev}_tf_w=w\otimes(t_2,t_1),\qquad \operatorname{ev}_tA_1(\mathfrak d)=\Gamma_t .
\end{equation}

\emph{Off the nodes.} Let $t_0\in\mathbb P^1(K)\smallsetminus T$. By Lemma~\ref{rp:lem:finint}(2),(3) with $S'=\widetilde W$ (valid for node sets in $\mathbb P^1(K)$, \S\ref{gm:sss:sat}) and $\Upsilon_{u_v}(\widetilde W)=\bar u_v=\widetilde\lambda(\Gamma_v)=\frac12$,
\[
 \sum_{j=0}^5\widetilde\lambda\bigl(\operatorname{ev}_{t_0}A_j(\mathfrak d)\bigr)=\widetilde\lambda(A_5(\mathfrak d))=(5+1-3)+\tfrac32=\tfrac92 .
\]
The terms are $0$ ($j=0$), $\frac12$ ($j=1$, by \eqref{lk:eq:A1} and Lemma~\ref{lk:lem:double}(2)) and at most $1$; so $\widetilde\lambda(\operatorname{ev}_{t_0}A_j(\mathfrak d))=1$ for $2\le j\le5$, and, as $\operatorname{ev}_{t_0}A_j(\mathfrak d)$ increases with $j$ (proof of Lemma~\ref{rp:lem:finint}(4)), $\operatorname{ev}_{t_0}A_j(\mathfrak d)=\widetilde W$ for $j\ge2$. As $I(\mathfrak d;t_0)_{\ge a}=\operatorname{ev}_{t_0}A_{3-\lceil a\rceil}(\mathfrak d)$,
\[
 \widetilde\lambda\bigl(I(\mathfrak d;t_0)_{\ge a}\bigr)=1\ (a\le1),\qquad =\tfrac12\ (1<a\le2),\qquad =0\ (a>2).
\]

\emph{All points.} Let $t\in\mathbb P^1(K)$. By Lemma~\ref{gm:lem:satfib}(1), the steps of $I^\sharp(\mathfrak d;t)$ have the lengths above. For $1<a\le2$, $d=3-\lceil a\rceil=1$, $d_0=1$, and $A_1(\mathfrak d)\subseteq B_1(\mathfrak d,1)$, as $\pi_Tf\in S_6A_1(\mathfrak d)$ for $f\in A_1(\mathfrak d)$ ($\pi_T\in S_6$); so $\Gamma_t=\operatorname{ev}_tA_1(\mathfrak d)\subseteq I^\sharp(\mathfrak d;t)_{\ge a}$, and both have length $\frac12$.

By Lemma~\ref{c0:lem:lambda}(3), $I^\sharp(\mathfrak d;t)_{\ge a}=\Gamma_t$ for $1<a\le2$, $=\widetilde W$ for $a\le1$ and $=0$ for $a>2$; these are the steps of $\mathbb 1_{\Gamma_t}[1]$.
\end{proof}

\begin{lemma}[Multiplication by $p$]\label{lk:lem:scale}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$ finite, $u=(u_v)_{v\in N}$ points and $s\in\mathbb P^1(K)$. Then $\mathcal I(N,p\cdot u;s)=p\cdot\mathcal I(N,u;\operatorname{Fr}(s))$. Hence $\mathcal I(N,p^{-i}\cdot u;s)=p^{-i}\cdot\mathcal I(N,u;s)$ for $i\in\N$ and $s\in\mathbb P^1(\F_p)$.
\end{lemma}

\begin{proof}
We use the notation of Proposition~\ref{gm:prop:satproj}. The tuple $u^{[D]}$ is admissible at $(D,Dp^D)$, hence at $(D+1,pDp^D)$; so $p^D\cdot(p\cdot u^{[D]})=p^{D+1}\cdot u^{[D]}$ is $pDp^D$-integral, and $p\cdot u^{[D]}$ is admissible at $(D,pDp^D)$. By Lemma~\ref{gm:lem:satcalc}(5) with $\mathfrak q=p$,
\begin{align*}
 \mathcal J^s(p\cdot u^{[D]})&=p^{-D}\cdot I^\sharp\bigl(N,p\cdot(p^D\cdot u^{[D]}),pDp^D;\operatorname{Fr}^{-D}(s)\bigr)\\&=p^{-D}\cdot\bigl(p\cdot I^\sharp\bigl(N,p^D\cdot u^{[D]},Dp^D;\operatorname{Fr}^{-D}(\operatorname{Fr}(s))\bigr)\bigr)=p\cdot\mathcal J^{\operatorname{Fr}(s)}(u^{[D]}).
\end{align*}
As $D\to\infty$, $p\cdot u^{[D]}_v\to p\cdot u_v$ by \eqref{rp:eq:roundf} and ($\Phi$1); by Proposition~\ref{gm:prop:satproj}(2) and ($\Phi$1) the left side tends to $\mathcal I(N,p\cdot u;s)$ and the right side to $p\cdot\mathcal I(N,u;\operatorname{Fr}(s))$.

For $s\in\mathbb P^1(\F_p)$, $\operatorname{Fr}(s)=s$; with $u'=p^{-i}\cdot u$, $p^k\cdot u'=p^{k-i}\cdot u$ (\S\ref{li:sss:line}), and induction on $k$ gives $\mathcal I(N,p^k\cdot u';s)=p^k\cdot\mathcal I(N,u';s)$: $k=0$ is trivial, and the first assertion for the points $p^k\cdot u'$, with $\operatorname{Fr}(s)=s$, $p\cdot(p^k\cdot y)=p^{k+1}\cdot y$ ($\Phi$1) and the induction hypothesis, gives
\[
 \mathcal I(N,p^{k+1}\cdot u';s)=\mathcal I\bigl(N,p\cdot(p^k\cdot u');s\bigr)=p\cdot\mathcal I(N,p^k\cdot u';s)=p^{k+1}\cdot\mathcal I(N,u';s);
\] for $k=i$, $\mathcal I(N,u;s)=p^i\cdot\mathcal I(N,u';s)$.
\end{proof}

\begin{lemma}[Sums of lines]\label{lk:lem:sum}
Let $\mathcal M$ be a filtered space over $K$ and $x,y:\mathbb P^1(\F_p)\to\mathcal P(\mathcal M)$ projective lines of points with $\langle x(s),y(s')\rangle=0$ for all $s,s'\in\mathbb P^1(\F_p)$. Put $z(s)=x(s)\boxplus y(s)$, and assume that $z(s),z(s')$ are opposite for $s\ne s'$. Then $z$ is a projective line of points.
\end{lemma}

\begin{proof}
(PL1) is the hypothesis. Let $T=\{0,1,\infty\}$ and $\mathfrak B$ the jet structure of Theorem~\ref{jt:thm:jet}. By (PL1) and Lemma~\ref{gm:lem:split}(1), $\|x(s)\|=n_x$ and $\|y(s)\|=n_y$ do not depend on $s$, and by Lemma~\ref{rp:lem:inner}(3), $\|z(s)\|^2=n_x^2+n_y^2=:n_z^2$. Let $w_x=\mathfrak J(T,x|_T)$, $w_y=\mathfrak J(T,y|_T)$ be as in (JT4) of Proposition~\ref{jt:inp:jet}.

By (JT4) and (PL2), $w_x(s)=\mathcal I(T,x|_T;s)=x(s)$ for $s\in\mathbb P^1(\F_p)$, so $\|w_x\|=n_x$ by (JS1), and $E_T(x;w_x)=\|w_x\|^2=n_x^2$; likewise for $y$.

\emph{Constant elements.} Let $v\in\mathbb P^1(\F_p)$ and $b=y(v)$. By (JS4), $H(b^\flat)=0$ and $E_T(x;b^\flat)=\sum_{u\in T}\langle x(u),b\rangle=0$, so by (JT4), $0\le\langle w_x,b^\flat\rangle$. In the same way $\langle w_y,x(v)^\flat\rangle\ge0$.

\emph{Energy of $\zeta=w_x\boxplus w_y$.} By (JS5) and the previous step,
\begin{align*}
 E_T(z;w_x)&=\sum_{v\in T}J_v\bigl(x(v)\boxplus y(v),w_x\bigr)-H(w_x)\\&\ge\sum_{v\in T}\bigl(J_v(x(v),w_x)+\langle y(v)^\flat,w_x\rangle\bigr)-H(w_x)\ge E_T(x;w_x)=n_x^2,
\end{align*}
and in the same way, with $z(v)=y(v)\boxplus x(v)$ (Lemma~\ref{rp:lem:inner}(2)), $E_T(z;w_y)\ge n_y^2$. By (JS6), $H(\zeta)<\infty$ and $E_T(z;\zeta)\ge n_z^2$.

\emph{Norm of $\zeta$.} By Lemma~\ref{rp:lem:inner}(3) in $\mathfrak B$ (Lemma~\ref{jt:lem:transfer}) and Proposition~\ref{jt:prop:metric}(2), for $s\in\mathbb P^1(\F_p)$,
\[
 \|\zeta\|^2=n_x^2+n_y^2+2\langle w_x,w_y\rangle,\qquad \langle w_x,w_y\rangle\le\langle w_x(s),w_y(s)\rangle=\langle x(s),y(s)\rangle=0,
\]
so $\|\zeta\|\le n_z$.

\emph{Conclusion.} Let $\mathfrak J=\mathfrak J(T,z|_T)$. By (JT4), $n_z^2\le E_T(z;\zeta)\le\langle\mathfrak J,\zeta\rangle$. The points $z(v)$, $v\in T$, are pairwise opposite of norm $n_z$, so by \eqref{gi:eq:Jnorm} and Lemma~\ref{gi:lem:star}(1) with $k=3$, $\|\mathfrak J\|=\|\mathcal I(T,z|_T;0)\|\le n_z$. Hence
\[
 \operatorname{dist}(\mathfrak J,\zeta)^2=\|\mathfrak J\|^2+\|\zeta\|^2-2\langle\mathfrak J,\zeta\rangle\le n_z^2+n_z^2-2n_z^2=0,
\]
so $\mathfrak J=\zeta$, and $\|\zeta\|^2=\langle\mathfrak J,\zeta\rangle\ge n_z^2$ gives $\langle w_x,w_y\rangle\ge0=\langle w_x(s),w_y(s)\rangle$ for $s\in\mathbb P^1(\F_p)$. By (JS3) and (JT4), for $s\in\mathbb P^1(\F_p)$,
\[
 \mathcal I(T,z|_T;s)=\mathfrak J(s)=(w_x\boxplus w_y)(s)=w_x(s)\boxplus w_y(s)=x(s)\boxplus y(s)=z(s),
\]
which is (PL2).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lj:inp:double}]
Let $\mathcal M'=\widetilde{\mathcal M}$ and $\varphi$ be as in Lemma~\ref{lk:lem:double}(1), and for $s\in\mathbb P^1(\F_p)$
\[
 x(s)=\varphi_*L(s),\qquad y(s)=c\cdot n_s,\qquad L'(s)=x(s)\boxplus y(s).
\]
For $s\in\mathbb P^1(\F_p)$ fix $e_s\in\ell_s\smallsetminus0$. By Lemma~\ref{lk:lem:std}(1), for every basis $(e_s,e')$ of $K^2$,
\begin{equation}\label{lk:eq:Lprime}
 L'(s)=\bigl[L(s)[c/2],\,L(s)[-c/2]\bigr]_{e_s,e'} .
\end{equation}

\emph{Distance and law.} By \eqref{lk:eq:Lprime}, $x(s)=[L(s),L(s)]_{e_s,e'}$ (Lemma~\ref{lk:lem:pairs}(2)), Lemma~\ref{lk:lem:pairs}(1) and Lemma~\ref{lk:lem:transl}(1),
\[
 \operatorname{dist}(L'(s),\varphi_*L(s))^2=\tfrac12\bigl(\operatorname{dist}(L(s)[c/2],L(s))^2+\operatorname{dist}(L(s)[-c/2],L(s))^2\bigr)=\tfrac{c^2}4,
\]
\[
 \operatorname{law}(L'(s))=\tfrac12\bigl(\operatorname{law}(L(s))\ast\delta_{c/2}+\operatorname{law}(L(s))\ast\delta_{-c/2}\bigr)=\operatorname{law}(L(s))\ast\rho_c .
\]

\emph{(PL1).} Let $s\ne s'$; then $(e_s,e_{s'})$ is a basis. By \eqref{lk:eq:Lprime} for $s$ and for $s'$ (with the exchange of Lemma~\ref{lk:lem:pairs}(2)), Lemma~\ref{lk:lem:pairs}(2) and Lemma~\ref{lk:lem:transl}(2), with $L(s)\boxplus L(s')=0$,
\[
 L'(s)\boxplus L'(s')=\bigl[L(s)[\tfrac c2]\boxplus L(s')[-\tfrac c2],\ L(s)[-\tfrac c2]\boxplus L(s')[\tfrac c2]\bigr]_{e_s,e_{s'}}=[0,0]_{e_s,e_{s'}}=0 .
\]

\emph{(PL2).} $x$ is a projective line of points: by Lemma~\ref{mp:lem:interp}(1), $x(s)\boxplus x(s')=\varphi_*(L(s)\boxplus L(s'))=0$ for $s\ne s'$, and by Lemma~\ref{mp:lem:interp}(3) and (PL2) for $L$, $\mathcal I(T,x|_T;s)=\varphi_*\mathcal I(T,L|_T;s)=x(s)$. $y$ is a projective line of points: (PL1) is Lemma~\ref{lk:lem:std}(2); by Lemma~\ref{lk:lem:transl}(3) with $b=-\frac12$, Lemma~\ref{lk:lem:std}(3) and Lemma~\ref{lk:lem:scale}, for $s\in\mathbb P^1(\F_p)$
\[
 \mathcal I\bigl(T,(c\cdot n_v)_{v\in T};s\bigr)=c\cdot\mathcal I\bigl(T,(\mathbb 1_{\Gamma_v}[-\tfrac12])_{v\in T};s\bigr)=c\cdot\bigl(\mathbb 1_{\Gamma_s}[1][-\tfrac32]\bigr)=c\cdot n_s .
\]
For $s,s'\in\mathbb P^1(\F_p)$ and a basis $(e_{s'},e')$, $x(s)=[L(s),L(s)]_{e_{s'},e'}$ and $y(s')=[\tau_{c/2},\tau_{-c/2}]_{e_{s'},e'}$ (Lemmas~\ref{lk:lem:pairs}(2), \ref{lk:lem:std}(1)); by Lemmas~\ref{lk:lem:pairs}(1) and~\ref{lk:lem:transl}(1)
\[
 \langle x(s),y(s')\rangle=\tfrac12\bigl(\langle L(s),\tau_{c/2}\rangle+\langle L(s),\tau_{-c/2}\rangle\bigr)=\tfrac12\Bigl(\tfrac c2\,\overline{L(s)}-\tfrac c2\,\overline{L(s)}\Bigr)=0 .
\]
By (PL1) for $L'$ and Lemma~\ref{lk:lem:sum}, $L'$ is a projective line of points.

\emph{Split points.} Let $q\in Y_L$ and $\{s,s'\}\subseteq\{0,1,\infty\}$, $s\ne s'$. By \eqref{lk:eq:Lprime}, $\varphi_*q=[q,q]_{e_s,e'}$ and Lemmas~\ref{lk:lem:pairs}(1), \ref{lk:lem:transl}(1),
\[
 \langle\varphi_*q,L'(s)\rangle=\tfrac12\Bigl(\langle q,L(s)\rangle+\tfrac c2\,\bar q+\langle q,L(s)\rangle-\tfrac c2\,\bar q\Bigr)=\langle q,L(s)\rangle ,
\]
and likewise for $s'$. By Lemma~\ref{gm:lem:split}(2) for the opposite pair $(L(s),L(s'))$, $\langle\varphi_*q,L'(s)\rangle+\langle\varphi_*q,L'(s')\rangle=\langle q,L(s)\rangle+\langle q,L(s')\rangle=0$, and by Lemma~\ref{gm:lem:split}(2) for the opposite pair $(L'(s),L'(s'))$, $\varphi_*q$ is split by it. So $\varphi_*q\in Y_{L'}$.
\end{proof}


\subsection{Atomless approximation and the line identity}\label{lk:sss:atom}
We prove the atomless approximation (Proposition~\ref{li:inp:atomless}) by iterating the doubling step (Proposition~\ref{lj:inp:double}) and passing to the limit of the resulting tower of filtered spaces (Lemma~\ref{lj:lem:tower}), and we prove the line identity (Theorem~\ref{li:thm:line}) from it, from Proposition~\ref{li:inp:model} and from the calculus of Lemma~\ref{li:lem:calc}. We keep the notation of \S\S\ref{li:sss:line} and~\ref{lk:sss:double}.

\begin{lemma}[Limits of towers]\label{lj:lem:tower}
Let $\mathcal M_k$ $(k\in\N)$ be filtered spaces over $K$ and $\varphi_k:\mathcal M_k\to\mathcal M_{k+1}$ morphisms preserving normalized length. There are a filtered space $\mathcal N$ over $K$ and morphisms $\psi_k:\mathcal M_k\to\mathcal N$ preserving normalized length with $\psi_{k+1}\circ\varphi_k=\psi_k$ for all $k$.
\end{lemma}

\begin{proof}
Write $\mathcal M_k=(W_k,\mathcal D_k,\operatorname{rel}_k)$ with normalized length $\lambda_k$, and $\varphi_{l,k}=\varphi_{l-1}\circ\dots\circ\varphi_k$ for $k\le l$ ($\varphi_{k,k}=\mathrm{id}$); these are morphisms preserving normalized length, and by Lemma~\ref{c0:lem:lambda}(2) they preserve $\operatorname{rel}(A,B)=\lambda(A+B)-\lambda(B)$.

They reflect inclusion: $\varphi_{l,k}A\subseteq\varphi_{l,k}B\Rightarrow\varphi_{l,k}(A\cap B)=\varphi_{l,k}A\Rightarrow\lambda_k(A\cap B)=\lambda_k(A)\Rightarrow A\subseteq B$ by Lemma~\ref{c0:lem:lambda}(3).

Let $V=\prod_{l\in\N}W_l$, $Z=\bigoplus_{l\in\N}W_l\subseteq V$, $W'=V/Z$, and $q:V^\iota=\prod_lW_l^\iota\to W'^\iota$ the quotient map. For $A\in\mathcal D_k(\iota)$ put
\[
 P_k(A)=\{a=(a_l)_l\in V^\iota:\ a_l\in\varphi_{l,k}A\ \text{for } l\ge k\},\qquad \chi_k(A)=q(P_k(A)).
\]
\emph{(i)} $\chi_{k+1}(\varphi_kA)=\chi_k(A)$: $P_{k+1}(\varphi_kA)=P_k(A)+\{a:a_l=0\ (l\ne k)\}$, and $q$ vanishes on the second summand.

\emph{(ii)} $\chi_k(A)\subseteq\chi_k(B)\iff A\subseteq B$. If $A\not\subseteq B$, choose $a_l\in\varphi_{l,k}A\smallsetminus\varphi_{l,k}B$ for $l\ge k$ (reflection of inclusion) and $a_l=0$ for $l<k$. If $q(a)=q(b)$ with $b\in P_k(B)$, then $a_l=b_l\in\varphi_{l,k}B$ for large $l$, a contradiction.

\emph{(iii)} $\chi_k$ commutes with $0$, $W^\iota$, $+$, $\cap$, $t\cdot$ and $t^{-1}$ for matrices $t$ over $K$. Since $\varphi_{l,k}$ commutes with these operations, $P_k(0)\subseteq Z^\iota$, $P_k(W_k^\iota)=V^\iota$, $P_k(A+B)=P_k(A)+P_k(B)$, $P_k(A\cap B)=P_k(A)\cap P_k(B)$, $tP_k(A)\subseteq P_k(tA)\subseteq tP_k(A)+Z^\kappa$ and $P_k(t^{-1}B')=t^{-1}P_k(B')$.

Moreover $q(P\cap P')=q(P)\cap q(P')$ and $q(t^{-1}P')=t^{-1}q(P')$ for these sets: if $q(a)=q(b)$ (resp.\ $q(ta)=q(b)$) with $a\in P$, $b\in P'$, then the vector $c$ with $c_l=a_l$ for the $l$ with $a_l=b_l$ (resp.\ $ta_l=b_l$) and $c_l=0$ otherwise lies in $P\cap P'$ (resp.\ $t^{-1}P'$), as all conditions are coordinatewise and $0$ satisfies them, and $q(c)=q(a)$.

Let $\mathcal D'(\iota)=\bigcup_k\chi_k(\mathcal D_k(\iota))$, an increasing union by (i), and $\operatorname{rel}'(\chi_kA,\chi_kB)=\operatorname{rel}_k(A,B)$; by (i), (ii) and the invariance of $\operatorname{rel}$ under $\varphi_{l,k}$ this is well defined, as finitely many elements of $\mathcal D'$ lie in a common $\chi_k(\mathcal D_k)$.

By (ii), (iii), $(W',\mathcal D',\operatorname{rel}')$ satisfies (C1)--(C5) and (C7) of Definition~\ref{c0:def:lencat} because $\mathcal M_k$ does, and $\operatorname{rel}'(W',0)=\lambda_k(W_k)=1$. Let $\mathcal N$ and $\phi:\mathcal D'\to\mathcal D_{\mathcal N}$ be as in Proposition~\ref{md:inp:compl}, and $\psi_k=\phi\circ\chi_k$.

Then $\psi_k$ commutes with the operations of Definition~\ref{c0:def:filtered}(3), $\lambda_{\mathcal N}(\psi_kA)=\operatorname{rel}_{\mathcal N}(\phi\chi_kA,\phi\chi_k0)=\operatorname{rel}_k(A,0)=\lambda_k(A)$, in particular $\lambda_{\mathcal N}(W_{\mathcal N})=1$, and $\psi_{k+1}\circ\varphi_k=\psi_k$ by (i).
\end{proof}

\begin{proposition}[Atomless approximation]\label{li:inp:atomless}
Let $L$ be a projective line of points of $\mathcal M$ and $\varepsilon>0$. There are a filtered space $\mathcal M'$ over $K$, a morphism $\psi:\mathcal M\to\mathcal M'$ preserving normalized length and an atomless projective line of points $L'$ of $\mathcal M'$ such that
\[
 \operatorname{dist}\bigl(L'(s),\psi_*L(s)\bigr)\le\varepsilon\quad(s\in\mathbb P^1(\F_p)),\qquad \psi_*y\in Y_{L'}\quad(y\in Y_L).
\]
\end{proposition}

\begin{proof}
Fix $i_0\in\N$ with $p^{-i_0}\le\varepsilon$ and put $c_k=p^{-i_0-k}$. Let $\mathcal M_0=\mathcal M$, $L_0=L$, and, given $(\mathcal M_k,L_k)$, let $\mathcal M_{k+1}$, $\varphi_k$, $L_{k+1}$ be as in Proposition~\ref{lj:inp:double} for $(\mathcal M_k,L_k)$ and $c=c_k$.

Let $\mathcal N$, $\psi_k$ be as in Lemma~\ref{lj:lem:tower}; put $\mathcal M'=\mathcal N$, $\psi=\psi_0$ and $x_k(s)=\psi_{k*}L_k(s)$ for $s\in\mathbb P^1(\F_p)$. By Lemma~\ref{mp:lem:interp}(1) and $\psi_{k+1}\circ\varphi_k=\psi_k$,
\[
 \operatorname{dist}\bigl(x_{k+1}(s),x_k(s)\bigr)=\operatorname{dist}\bigl(L_{k+1}(s),\varphi_{k*}L_k(s)\bigr)\le\frac{c_k}2 ,
\]
so $(x_k(s))_k$ is a Cauchy sequence; by Lemma~\ref{rp:lem:densecomplete}(2) it has a limit $L'(s)\in\mathcal P(\mathcal N)$, and
\begin{equation}\label{lj:eq:tail}
 \operatorname{dist}\bigl(L'(s),x_k(s)\bigr)\le\sum_{l\ge k}\frac{c_l}2=\frac{c_k}{2(1-p^{-1})}\le c_k\qquad(k\in\N).
\end{equation}
For $k=0$: $\operatorname{dist}(L'(s),\psi_*L(s))\le c_0\le\varepsilon$.

\emph{Projective line.} By Lemma~\ref{mp:lem:interp}(1),(3) and Proposition~\ref{gm:prop:satproj}(2), each $x_k$ is a projective line of points of $\mathcal N$. For $s\ne s'$, $x_k(s)\boxplus x_k(s')=0$, and ($\Phi$2) gives $L'(s)\boxplus L'(s')=0$. By \eqref{li:eq:I2},
\[
 \operatorname{dist}\Bigl(\mathcal I\bigl(\{0,1,\infty\},(L'(0),L'(1),L'(\infty));s\bigr),x_k(s)\Bigr)\le\sum_{v\in\{0,1,\infty\}}\operatorname{dist}(L'(v),x_k(v))\to0,
\]
so the interpolation equals $L'(s)$. Thus $L'$ satisfies (PL1), (PL2).

\emph{Split points.} Let $y\in Y_L$ and $z=\psi_*y$. By Proposition~\ref{lj:inp:double} and induction, $y_k:=(\varphi_{k-1}\circ\dots\circ\varphi_0)_*y\in Y_{L_k}$, and $\psi_{k*}y_k=z$. By Lemma~\ref{gm:lem:split}(6),(2), for each of the three pairs $\{s,s'\}\subseteq\{0,1,\infty\}$, $\langle z,x_k(s)\rangle+\langle z,x_k(s')\rangle=0$.

As $\langle\cdot,\cdot\rangle=\frac12(\|\cdot\|^2+\|\cdot\|^2-\operatorname{dist}^2)$ is continuous, $\langle z,L'(s)\rangle+\langle z,L'(s')\rangle=0$; as $L'(s),L'(s')$ are opposite, Lemma~\ref{gm:lem:split}(2) shows that $z$ is split by $(L'(s),L'(s'))$. So $z\in Y_{L'}$.

\emph{Atomless.} Let $\nu_k=\rho_{c_0}\ast\dots\ast\rho_{c_{k-1}}$, the law of $\sum_{l<k}\epsilon_lc_l/2$ with independent uniform signs $\epsilon_l\in\{\pm1\}$. By Proposition~\ref{lj:inp:double} and Lemma~\ref{mp:lem:interp}(1), $\operatorname{law}(x_k(s))=\operatorname{law}(L(s))\ast\nu_k$. Two distinct sign vectors, first different at $l_0<k$, give sums at distance
\[
 \Bigl|\sum_{l<k}(\epsilon_l-\epsilon'_l)\frac{c_l}2\Bigr|\ge c_{l_0}-\sum_{l_0<l<k}c_l\ge c_{l_0}\Bigl(1-\sum_{1\le r<k-l_0}2^{-r}\Bigr)=c_{l_0}2^{1-k+l_0}\ge c_{k-1},
\]
as $c_{l+1}=c_l/p\le c_l/2$. So $\nu_k$ has $2^k$ atoms of mass $2^{-k}$ at mutual distances $\ge c_{k-1}$, and $\nu_k(J)\le2^{-k}$ for every interval $J$ of length $<c_{k-1}$. For $m\ge k$, $\nu_m=\nu_k\ast\nu'$ with a probability measure $\nu'$, so also $\nu_m(J)\le2^{-k}$, and
\[
 \operatorname{law}(x_m(s))(J)=\int\nu_m(J-u)\,d\operatorname{law}(L(s))(u)\le2^{-k}.
\]
Let $a\in\R$, $k\ge1$, $\eta=c_{k-1}/3$ and $m\ge k$. With the coupling $\nu=\nu_{L'(s),x_m(s)}$ of Lemma~\ref{rp:lem:coupling}, $\{u=a\}\subseteq\{|v-a|\le\eta\}\cup\{|u-v|>\eta\}$ and Chebyshev's inequality give
\[
 \operatorname{law}(L'(s))(\{a\})\le\operatorname{law}(x_m(s))([a-\eta,a+\eta])+\frac{\operatorname{dist}(L'(s),x_m(s))^2}{\eta^2}\le2^{-k}+\frac{c_m^2}{\eta^2}.
\]
Letting $m\to\infty$ and then $k\to\infty$, $\operatorname{law}(L'(s))(\{a\})=0$.
\end{proof}

\begin{theorem}[Line identity]\label{li:thm:line}
Let $L$ be a projective line of points of $\mathcal M$, $C\subseteq\mathbb P^1(\F_p)$ finite, $y=(y_v)_{v\in C}$ with $y_v\in Y_L$, $\omega:C\to[0,\infty)$ and $s\in\mathbb P^1(\F_p)$. Then
\[
 \mathcal I\bigl(C,(\omega_v\cdot L(v)\boxplus y_v)_{v\in C};s\bigr)=\delta_C(\omega)\cdot L\bigl(\beta_{C,\omega}(s)\bigr)\boxplus\mathcal I(C,y;s).
\]
\end{theorem}

\begin{proof}
The assertion is $(\mathrm F)$ for $L$ on $Y_L$.

\emph{Step 1: atomless lines.} Let $L$ be atomless, and $\varepsilon>0$. Choose $j\in\N$ with $\frac32p^{-j}\le\varepsilon$, and $\Lambda$ as in Proposition~\ref{li:inp:model}. By Lemma~\ref{li:lem:calc}(4), $p^{-j}\cdot\Lambda$ has $(\mathrm F)$ on $Y_L$; as $\operatorname{dist}(p^{-j}\cdot\Lambda(s),L(s))\le\varepsilon$ for all $s$, Lemma~\ref{li:lem:calc}(3) gives $(\mathrm F_\varepsilon)$ for $L$ on $Y_L$. By Lemma~\ref{li:lem:calc}(1), $L$ has $(\mathrm F)$ on $Y_L$.

\emph{Step 2: general lines.} Let $\varepsilon>0$, and $\mathcal M'$, $\psi$, $L'$ as in Proposition~\ref{li:inp:atomless}. By Step 1 for $\mathcal M'$ and $L'$, $L'$ has $(\mathrm F)$ on $Y_{L'}$, hence on $\psi_*Y_L\subseteq Y_{L'}$ (Lemma~\ref{li:lem:calc}(2)).

As $\operatorname{dist}(L'(s),\psi_*L(s))\le\varepsilon$, Lemma~\ref{li:lem:calc}(3) gives $(\mathrm F_\varepsilon)$ for $\psi_*\circ L$ on $\psi_*Y_L$, and Lemma~\ref{li:lem:calc}(5) gives $(\mathrm F_\varepsilon)$ for $L$ on $Y_L$. By Lemma~\ref{li:lem:calc}(1), $L$ has $(\mathrm F)$ on $Y_L$.
\end{proof}


\section{Reduced partition points at a prime}\label{pp:ss:pp}
\sectionopening{We define the reduced partition points $F_P$ of the filtered space $\mathfrak W_P$ (Definition~\ref{pp:def:FP}) by reducing the steps of the map $F$ of the functional data (Definition~\ref{md:def:fdata}) along $\operatorname{red}_P$ of (RQ) in Proposition~\ref{c0:prop:model}; we prove the parts of (P1), (P2) of Definition~\ref{mp:def:pspace} that hold for every monotone reduction (Lemma~\ref{pp:lem:FP}); and we prove Proposition~\ref{zl:inp:red} of \S\ref{zc:sss:zero} from (IP1). We use the points of filtered spaces and Lemma~\ref{rp:lem:monotone} of \S\ref{rp:sss:points}, the morphisms of Definition~\ref{c0:def:filtered}(3), the families $\mathcal P$, $[Y]$, $x_I$ of \S\ref{mp:sss:defs}, and the rational model and its reductions of Definition~\ref{c0:def:char0data} and Proposition~\ref{c0:prop:model}.}

\subsection{Reduced partition points}\label{pp:sss:pp}
We define $F_P$, prove its elementary properties, and prove Proposition~\ref{zl:inp:red}.

Let $P$ be a prime, $\mathfrak W_P=\overline{\mathcal M}_P$ the filtered space over $\overline\F_P$ of (RQ), with lattice $\mathfrak L_P=\overline{\mathcal D}_P(\{1\})$ and normalized length $\overline\lambda_P$, and $\operatorname{red}_P:\mathcal D_\Q(\{1\})\to\mathfrak L_P$ the reduction. By (RM3) and (RQ), $\operatorname{red}_P$ is monotone, $\overline\lambda_P\circ\operatorname{red}_P=\lambda_\Q$ and $\operatorname{red}_P(h_{\{1\}}S)=h_{P,\{1\}}\operatorname{red}_P(S)$ for $h\in\mathcal G$.

Let $F$ be the map of the functional data from which the rational model is built (Definition~\ref{c0:def:char0data}); by (Z7)(c) of Definition~\ref{md:def:fdata}, $F(x)=(F(x)_b)_{b\in\R}$ is a point of $\mathcal M_\Q$ for every $x\in\mathcal P$, with steps $F(x)_{\ge b}=F(x)_b$.

\begin{definition}[Reduced partition points]\label{pp:def:FP}
For $x\in\mathcal P$ let $F_P(x)=(\operatorname{red}_P)_*F(x)$, i.e.
\[
 F_P(x)_{\ge b}=\operatorname{red}_P\bigl(F(x)_b\bigr)\qquad(b\in\R).
\]
\end{definition}

\begin{lemma}\label{pp:lem:FP}
Let $P$ be a prime, $x\in\mathcal P$, $\xi>0$ and $h\in\mathcal G$.
\begin{enumerate}
\item $F_P(x)$ is a point of $\mathfrak W_P$ with $\operatorname{law}(F_P(x))=\operatorname{law}(F(x))$; so $F_P:\mathcal P\to\mathcal P(\mathfrak W_P)$.
\item $F_P(0)=0$ and $F_P(\xi x)=\xi\cdot F_P(x)$.
\item $h\cdot F_P(x)=F_P(hx)$, for the action of $\mathcal G$ on $\mathfrak W_P$ of (RQ).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Lemma~\ref{rp:lem:monotone} for $\phi=\operatorname{red}_P$, which is monotone with $\overline\lambda_P\circ\operatorname{red}_P=\lambda_\Q$.

(2) By (Z1), $F(0)$ is the origin $0$ of $\mathcal M_\Q$, and $F(\xi x)_b=F(x)_{b/\xi}=(\xi\cdot F(x))_{\ge b}$, i.e.\ $F(\xi x)=\xi\cdot F(x)$. By Lemma~\ref{rp:lem:monotone},
\[
 (\operatorname{red}_P)_*0=0,\qquad (\operatorname{red}_P)_*(\xi\cdot y)=\xi\cdot(\operatorname{red}_P)_*y.
\]

(3) The group $\mathcal G$ acts on points of $\mathfrak W_P$ stepwise by $h_{P,\{1\}}$ (Definition~\ref{c0:def:char0data}), and $h_{\{1\}}F(x)_b=F(hx)_b$ (Lemma~\ref{md:lem:actQ}; the rational model of Definition~\ref{c0:def:char0data} has the same $\mathcal M_\Q$ and action, proof of Proposition~\ref{c0:prop:model}). Hence, for $b\in\R$,
\[
 \bigl(h\cdot F_P(x)\bigr)_{\ge b}=h_{P,\{1\}}\operatorname{red}_P\bigl(F(x)_b\bigr)=\operatorname{red}_P\bigl(h_{\{1\}}F(x)_b\bigr)=\operatorname{red}_P\bigl(F(hx)_b\bigr)=F_P(hx)_{\ge b}.\qedhere
\]
\end{proof}

The clause (IP1) of Proposition~\ref{iv:inp:prime} contains the identity
\begin{equation}\label{pp:eq:IP1}
 \varphi_{P,l*}F'_{P,l}(x)=F_P(x)\qquad(P\in\mathcal P_J,\ l\in\Lambda,\ x\in\mathcal P),
\end{equation}
$F_P$ the reduced partition points of Definition~\ref{pp:def:FP}.

\begin{proof}[Proof of Proposition~\ref{zl:inp:red}]
Let
\[
 P\in\mathcal P_J,\qquad l\in\Lambda,\qquad \varphi_P=\varphi_{P,l},\qquad F'_P=F'_{P,l}.
\]
For $x\in\mathcal P$ and $b\in\R$, by the definition of $\varphi_{P*}$ (Definition~\ref{c0:def:filtered}(3)), \eqref{pp:eq:IP1} and Definition~\ref{pp:def:FP},
\[
 \varphi_P\bigl(F'_P(x)_{\ge b}\bigr)=\bigl(\varphi_{P*}F'_P(x)\bigr)_{\ge b}=F_P(x)_{\ge b}=\operatorname{red}_P\bigl(F(x)_b\bigr).
\]
(1) Let $Z$ depend on a finite set $I$. Then $\pi_Z\ge\pi_I$, $[\pi_Z]\in\mathcal P$, $\mathfrak p(Z)=F'_P([\pi_Z])$ and $\mathfrak p_\Q(Z)_{\ge b}=F([\pi_Z])_b$; take $x=[\pi_Z]$. (2) $x_I\in\mathcal P$ and $\theta_I=F'_P(x_I)$; take $x=x_I$.
\end{proof}


\section{Points of a bundle on a projective line}\label{wl:ss:line}
We prove the interpolation formula for the points of weight $\omega\gamma_J$ of a bundle on the line $\mathbb P^1(\F_p)$ (Theorem~\ref{wl:thm:line}) and the norm formula for these weights (Corollary~\ref{wl:cor:norm}); and we extend both formulas to all weight functions (Proposition~\ref{wl:inp:field}). We prove the identities of a line-hyperplane system at pairs of vectors and forms (Lemma~\ref{wl:lem:pairs}), the midpoint identities and splittings of a weight family (Lemma~\ref{wl:lem:mid}), a calculus of points split by an opposite pair (Lemmas~\ref{wl:lem:adm}, \ref{wl:lem:rearr}, \ref{wl:lem:transl}, \ref{wl:lem:zero}), the bound $\delta_N(\omega)\le|N|\omega$ (Lemma~\ref{wl:lem:delta}), and the fact that the midpoints of an extremal system form a projective line of points (Lemma~\ref{wl:lem:three}).

We use line-hyperplane systems, weight families and bundles (Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}, Lemma~\ref{wf:lem:basic}), the joint representation and the two-node calculus (Lemmas~\ref{gn:lem:rep}, \ref{gn:lem:two}), the families of opposite points and the jets of \S\ref{gi:sss:interp} (Lemma~\ref{gi:lem:star}, \eqref{gi:eq:CS}, \eqref{gi:eq:Jnorm}, \eqref{gi:eq:F1}), the jet structure (Theorem~\ref{jt:thm:jet}), opposite and split points (Lemmas~\ref{gm:lem:split}, \ref{gm:lem:assoc}), the translation formula (Lemma~\ref{pl:lem:transl}), the projective interpolation (Proposition~\ref{gm:prop:satproj}, Lemmas~\ref{pl:lem:offnode}, \ref{pl:lem:normconst}, \ref{mp:lem:interp}), the calculus of points (Proposition~\ref{rp:prop:points}, Lemma~\ref{rp:lem:inner}), and the line identity with the total weight and the barycentre map (Theorem~\ref{li:thm:line}, Definition~\ref{li:def:weight}).

Throughout, $p$ is an odd prime, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)$, and $d_s$, $\varphi_s$ ($s\in\mathsf P$) are as in \S\ref{mp:sss:defs}. For a finite $N\subseteq\mathsf P$ and $\omega\ge0$ we write $\delta_N(\omega)$ and $\beta_{N,\omega}$ for the total weight and the barycentre map of the constant function $\omega$ on $N$. For $\vartheta,\vartheta'\ge0$ and points $x,y$,
\begin{equation}\label{wl:eq:scal}
 \vartheta\cdot(\vartheta'\cdot x)=(\vartheta\vartheta')\cdot x,\qquad \vartheta\cdot(x\boxplus y)=\vartheta\cdot x\boxplus\vartheta\cdot y
\end{equation}
(the first by ($\Phi$1) of Proposition~\ref{rp:prop:points}, the second by Lemma~\ref{ex:lem:basic}(1), whose proof uses only the metric and $\boxplus$).

\subsection{Identities of a weight family at pairs of nodes}\label{wl:sss:pairs}
Using the notation of \S\ref{gn:sss:gen}, we prove that the sums $X_F(d_s)\boxplus X_F(d_t)$ and $X_H(\varphi_s)\boxplus X_H(\varphi_t)$ do not depend on the pair $s\ne t$, and we derive the midpoint identities and the splittings of a weight family.

For a line-hyperplane system $Y$ on a $G_p$-space $\mathcal M$ put
\[
 V_Y=Y_F(e_0)\boxplus Y_F(e_1),\qquad V'_Y=Y_H(e^*_0)\boxplus Y_H(e^*_1).
\]
For distinct $s,t\in\mathsf P$ let $g_{s,t}\in G_p$ be defined by $g_{s,t}e_0=d_s$, $g_{s,t}e_1=d_t$, $g_{s,t}e_l=e_l$ ($l\ge2$). By the paragraph \emph{Transport} of the proof of Lemma~\ref{gn:lem:two}, $e^*_0\circ g_{s,t}^{-1}\in\F_p^\times\varphi_t$ and $e^*_1\circ g_{s,t}^{-1}\in\F_p^\times\varphi_s$; with (X1), (X2), for every line-hyperplane system $Y$ on $\mathcal M$,
\begin{equation}\label{wl:eq:g}
 g_{s,t}\cdot Y_F(e_0)=Y_F(d_s),\quad g_{s,t}\cdot Y_F(e_1)=Y_F(d_t),\quad g_{s,t}\cdot Y_H(e^*_0)=Y_H(\varphi_t),\quad g_{s,t}\cdot Y_H(e^*_1)=Y_H(\varphi_s),
\end{equation}
and $g_{s,t}\cdot Y^\circ(0)=Y^\circ(s)$, $g_{s,t}\cdot Y^\circ(\infty)=Y^\circ(t)$. Each $g\in G_p$ acts on points by an isometry commuting with $\boxplus$ and $t\cdot$, fixing $0$ (Lemma~\ref{rp:lem:inner}(6)), preserving $\langle\cdot,\cdot\rangle$ (Lemma~\ref{rp:lem:metric}(5)) and opposite and split points (Lemma~\ref{gm:lem:split}(6)).

\begin{lemma}[Pairs of nodes]\label{wl:lem:pairs}
Let $Y$ be a line-hyperplane system on a $G_p$-space $\mathcal M$. For distinct $s,t\in\mathsf P$,
\[
 Y_F(d_s)\boxplus Y_F(d_t)=V_Y,\qquad Y_H(\varphi_s)\boxplus Y_H(\varphi_t)=V'_Y .
\]
\end{lemma}

\begin{proof}
\emph{Transported (X5).} Let $d,d'\in\F_pe_0+\F_pe_1$ be linearly independent, and $h\in G_p$ with $he_0=d$, $he_1=d'$, $he_l=e_l$ ($l\ge2$). Applying $h\cdot$ to the first identity of (X5) and using (X1),
\begin{equation}\label{wl:eq:X5F}
 Y_F(d+d')\boxplus Y_F(d')=Y_F(d)\boxplus Y_F(d') .
\end{equation}
Let $\psi,\psi'$ be linearly independent finite forms vanishing on $V_{\ge2}$. The map $x\mapsto(\psi(x),\psi'(x))$ is bijective from $\F_pe_0+\F_pe_1$ onto $\F_p^2$; let $h\in G_p$ with $h e_l=e_l$ ($l\ge2$) and $(\psi,\psi')\circ h=(e^*_0,e^*_1)$ on $\F_pe_0+\F_pe_1$. Then $e^*_0\circ h^{-1}=\psi$, $e^*_1\circ h^{-1}=\psi'$ (both sides vanish on $V_{\ge2}$), and $h\cdot$ applied to the second identity of (X5) gives
\begin{equation}\label{wl:eq:X5H}
 Y_H(\psi+\psi')\boxplus Y_H(\psi')=Y_H(\psi)\boxplus Y_H(\psi') .
\end{equation}

\emph{Vectors.} Put $W(s,t)=Y_F(d_s)\boxplus Y_F(d_t)=W(t,s)$, so $V_Y=W(0,\infty)$. For $u\in\F_p$ and $c\in\F_p^\times$, \eqref{wl:eq:X5F} with $(d,d')=(d_u,ce_1)$, $d_u+ce_1=d_{u+c}$, and (X2) give $W(u+c,\infty)=W(u,\infty)$; hence $W(u,\infty)=V_Y$ for all $u\in\F_p$. For distinct $u,v\in\F_p$ let $c=(u-v)^{-1}$; then
\[
 e_1+cd_v=c\,e_0+(1+cv)e_1=c\,d_u,
\]
and \eqref{wl:eq:X5F} with $(d,d')=(e_1,cd_v)$ and (X2) give $W(u,v)=W(\infty,v)=V_Y$.

\emph{Forms.} Put $W'(s,t)=Y_H(\varphi_s)\boxplus Y_H(\varphi_t)$; as $\varphi_\infty=e^*_0$, $\varphi_0=-e^*_1$, (X2) gives $V'_Y=W'(\infty,0)$. For $u\in\F_p$, $c\in\F_p^\times$: $\varphi_u+ce^*_0=\varphi_{u+c}$, and \eqref{wl:eq:X5H} with $(\psi,\psi')=(\varphi_u,c\varphi_\infty)$ gives $W'(u+c,\infty)=W'(u,\infty)$, so $W'(u,\infty)=V'_Y$.

For distinct $u,v\in\F_p$ and $c=(u-v)^{-1}$: $e^*_0+c\varphi_v=(1+cv)e^*_0-ce^*_1=c\,\varphi_u$, and \eqref{wl:eq:X5H} with $(\psi,\psi')=(\varphi_\infty,c\varphi_v)$ gives $W'(u,v)=W'(\infty,v)=V'_Y$. The pairs used are linearly independent, and all forms vanish on $V_{\ge2}$.
\end{proof}

For a weight family $(X^\gamma,m)$ on $X$ and a weight function $\gamma$ write $x_\gamma(s)=X^{\gamma\circ}(s)$ ($s\in\mathsf P$), $V^\gamma=V_{X^\gamma}$ and $V'^\gamma=V'_{X^\gamma}$.

\begin{lemma}[Midpoints]\label{wl:lem:mid}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$, $\gamma,\gamma'$ weight functions and $s\in\mathsf P$.
\begin{enumerate}
\item $V^\gamma,V'^\gamma$ are opposite, and $x_\gamma(s)\boxplus\frac12\cdot V^\gamma=X^\gamma_F(d_s)$, $x_\gamma(s)\boxplus\frac12\cdot V'^\gamma=X^\gamma_H(\varphi_s)$.
\item $X^{\gamma'}_F(d_s)$, $X^{\gamma'}_H(\varphi_s)$ and $x_{\gamma'}(s)$ are split by $(V^\gamma,V'^\gamma)$.
\item $\|V^\gamma\|^2=2\int\gamma^2\,dm$ and $\langle X^{\gamma'}_F(d_s),V^\gamma\rangle=\int\gamma\gamma'\,dm$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The node $0$.} Take $\nu$, $C$, $a_\eta,b_\eta,z_\eta$ as in Lemma~\ref{gn:lem:rep} for $\Gamma_0=\{\gamma,\gamma'\}$. By Lemma~\ref{gn:lem:rep}(1),(2) and \eqref{gn:eq:PC}, with $\mathcal P=\mathcal P_C$,
\[
 V^\gamma=\mathcal P(a_\gamma)\boxplus\mathcal P(-b_\gamma)=\mathcal P(a_\gamma-b_\gamma),\qquad V'^\gamma=\mathcal P(-a_\gamma)\boxplus\mathcal P(b_\gamma)=\mathcal P(b_\gamma-a_\gamma),
\]
$V^\gamma\boxplus V'^\gamma=\mathcal P(0)=0$ ($\|\mathcal P(0)\|^2=0$), and, as $d_0=e_0$ and $X^\gamma_H(\varphi_0)=X^\gamma_H(e^*_1)$ by (X2),
\[
 x_\gamma(0)\boxplus\tfrac12\cdot V^\gamma=\mathcal P\bigl(\tfrac{a_\gamma+b_\gamma}2+\tfrac{a_\gamma-b_\gamma}2\bigr)=\mathcal P(a_\gamma)=X^\gamma_F(d_0),\qquad x_\gamma(0)\boxplus\tfrac12\cdot V'^\gamma=\mathcal P(b_\gamma)=X^\gamma_H(\varphi_0).
\]
For $w\in L^2(\nu)$, \eqref{gn:eq:PC} gives $\langle\mathcal P(w),V^\gamma\rangle+\langle\mathcal P(w),V'^\gamma\rangle=\int w(a_\gamma-b_\gamma)\,d\nu+\int w(b_\gamma-a_\gamma)\,d\nu=0$, so $\mathcal P(w)$ is split by $(V^\gamma,V'^\gamma)$ (Lemma~\ref{gm:lem:split}(2)); this applies to $X^{\gamma'}_F(d_0)=\mathcal P(a_{\gamma'})$, $X^{\gamma'}_H(\varphi_0)=\mathcal P(b_{\gamma'})$, $x_{\gamma'}(0)=\mathcal P(z_{\gamma'})$. By Lemma~\ref{gn:lem:rep}(3),
\[
 \|V^\gamma\|^2=\int(a_\gamma-b_\gamma)^2\,d\nu=2\int\gamma^2\,dm,\qquad \langle X^{\gamma'}_F(d_0),V^\gamma\rangle=\int a_{\gamma'}(a_\gamma-b_\gamma)\,d\nu=\int\gamma\gamma'\,dm .
\]

\emph{Transport.} Let $t\in\mathsf P\smallsetminus\{s\}$ and $g=g_{s,t}$. By \eqref{wl:eq:g} and Lemma~\ref{wl:lem:pairs} for $X^\gamma$, $g\cdot V^\gamma=X^\gamma_F(d_s)\boxplus X^\gamma_F(d_t)=V^\gamma$ and $g\cdot V'^\gamma=X^\gamma_H(\varphi_t)\boxplus X^\gamma_H(\varphi_s)=V'^\gamma$; and $g\cdot X^{\eta}_F(d_0)=X^\eta_F(d_s)$, $g\cdot X^\eta_H(\varphi_0)=X^\eta_H(\varphi_s)$ (by (X2), $X^\eta_H(\varphi_0)=X^\eta_H(e^*_1)$), $g\cdot x_\eta(0)=x_\eta(s)$ for $\eta\in\{\gamma,\gamma'\}$. Applying $g\cdot$ to the identities at $0$ gives (1)--(3) at $s$.
\end{proof}

\subsection{Points split by an opposite pair}\label{wl:sss:calc}
We collect the calculus of points split by an opposite pair used in the proofs of Theorem~\ref{wl:thm:line} and Corollary~\ref{wl:cor:norm}. Let $\mathcal M$ be a filtered space over $K$.

\begin{lemma}\label{wl:lem:adm}
Let $(n,n')$ be opposite points and $y$ a point with $\langle y,n\rangle\ge0$ and $\langle y,n'\rangle\ge0$. Then $y$ is split by $(n,n')$.
\end{lemma}

\begin{proof}
By Lemma~\ref{gm:lem:split}(2), $0\le\langle y,n\rangle+\langle y,n'\rangle\le0$; equality holds, and $y$ is split.
\end{proof}

\begin{lemma}[Rearrangement]\label{wl:lem:rearr}
Let $(n,n')$ be opposite points, $x,y$ points split by $(n,n')$ and $b,c\ge0$. Then
\[
 (x\boxplus c\cdot n)\boxplus y=(x\boxplus y)\boxplus c\cdot n,\qquad (x\boxplus b\cdot n)\boxplus c\cdot n=x\boxplus(b+c)\cdot n .
\]
\end{lemma}

\begin{proof}
By \eqref{wl:eq:scal}, $c\cdot n\boxplus c\cdot n'=c\cdot0=0$, so $(c\cdot n,c\cdot n')$ is opposite; by Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{gm:lem:split}(1),(2), for every point $z$ split by $(n,n')$,
\[
 \langle z,c\cdot n\rangle+\langle z,c\cdot n'\rangle=c\bigl(\langle z,n\rangle+\langle z,n'\rangle\bigr)=0,\qquad \langle b\cdot n,c\cdot n\rangle+\langle b\cdot n,c\cdot n'\rangle=bc\bigl(\|n\|^2-\|n\|^2\bigr)=0,
\]
so $x$, $y$ and $b\cdot n$ are split by $(c\cdot n,c\cdot n')$. Lemma~\ref{gm:lem:assoc} for the pair $(c\cdot n,c\cdot n')$ with $(u,P)=(y,x)$ and commutativity (Lemma~\ref{rp:lem:inner}(2)) give $(x\boxplus c\cdot n)\boxplus y=y\boxplus(x\boxplus c\cdot n)=(y\boxplus x)\boxplus c\cdot n$. With $(u,P)=(x,b\cdot n)$ and $b\cdot n\boxplus c\cdot n=(b+c)\cdot n$ (Lemma~\ref{rp:lem:inner}(2)) it gives the second identity.
\end{proof}

\begin{lemma}[Real translations]\label{wl:lem:transl}
Let $N\subseteq\mathsf P$, $s\in\mathbb P^1(K)$, $(n,n')$ opposite points, $z=(z_v)_{v\in N}$ points split by $(n,n')$ and $c\ge0$. Then $\mathcal I(N,z;s)$ is split by $(n,n')$ and
\[
 \mathcal I\bigl(N,(z_v\boxplus c\cdot n)_v;s\bigr)=\mathcal I(N,z;s)\boxplus\bigl(|N|c\bigr)\cdot n .
\]
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{pl:lem:transl}. Let $c=q/k$ with $q,k\in\N$, $k\ge1$. As in the proof of Lemma~\ref{wl:lem:rearr}, $(k^{-1}\cdot n,k^{-1}\cdot n')$ is opposite and every $z_v$ is split by it; by \eqref{wl:eq:scal}, $q\cdot(k^{-1}\cdot n)=c\cdot n$. Lemma~\ref{pl:lem:transl} with $q_v=q$ gives the identity.

For general $c$ choose rationals $c_k\ge0$ with $c_k\to c$. By ($\Phi$2) and Lemma~\ref{rp:lem:inner}(1), $\operatorname{dist}(z_v\boxplus c_k\cdot n,z_v\boxplus c\cdot n)\le|c_k-c|\,\|n\|$ and $\operatorname{dist}(y\boxplus(|N|c_k)\cdot n,y\boxplus(|N|c)\cdot n)\le|N||c_k-c|\,\|n\|$; with Proposition~\ref{gm:prop:satproj}(3), both sides of the identity for $c_k$ converge to the two sides for $c$.
\end{proof}

\begin{lemma}\label{wl:lem:zero}
For finite $N\subseteq\mathsf P$ and $s\in\mathbb P^1(K)$, $\mathcal I(N,0;s)=0$, where $0$ is the family with all entries $0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{pl:lem:normconst}, $\|\mathcal I(N,0;s)\|$ does not depend on $s$, and a point of norm $0$ is $0$ ($\|x\|=\operatorname{dist}(x,0)$, Lemma~\ref{rp:lem:metric}(3),(5)); so it suffices to take $s\notin N'$ for a set $N'\supseteq N$ with $N'\subseteq\mathsf P$, $|N'|\ge2$. Such $N'$ and $s$ exist: $N'=\mathsf P$, $|\mathsf P|=p+1\ge2$, and $\mathbb P^1(K)\smallsetminus\mathsf P\ne\varnothing$ as $K$ is infinite.

The point $0$ has the steps $W$ and $0$, so its rounded points of Definition~\ref{rp:def:interp} are $0$, and the $D$-th term of the sequence defining $\mathcal I(N,0;s)$ is $p^{-D}\cdot I(N,0,Dp^D;\operatorname{Fr}^{-D}(s))$.

As $\operatorname{Fr}$ fixes $N'$, $\operatorname{Fr}^{-D}(s)\notin N'$, and Lemma~\ref{rp:lem:nodes}(2) (for node sets in $\mathbb P^1(\F_p)$, \S\ref{gm:sss:sat}) identifies this term with the $D$-th term for $(N',0)$. Hence $\mathcal I(N,0;s)=\mathcal I(N',0;s)$, which is $0\boxplus0=0$ by (I1) (Lemma~\ref{pl:lem:offnode}).
\end{proof}

\begin{lemma}\label{wl:lem:delta}
Let $N\subseteq\mathsf P$ be finite and $\omega:N\to[0,\infty)$. Then $0\le\delta_N(\omega)\le\sum_{v\in N}\omega_v$; in particular $\delta_N(\omega)\le|N|\omega$ for constant $\omega\ge0$, and $\delta_N(0)=0$.
\end{lemma}

\begin{proof}
By \eqref{li:eq:ae}, $a^{(e)}(\omega)_v\le p^e\omega_v$; Lemma~\ref{li:lem:opt} gives $\sigma^*_e\le\sum_va^{(e)}(\omega)_v\le p^e\sum_v\omega_v$. Divide by $p^e$ and let $e\to\infty$ (Proposition~\ref{li:inp:weight}(1)); $\delta_N(\omega)\ge0$ by the same Proposition.
\end{proof}

\subsection{Midpoints of extremal systems and the interpolation formula}\label{wl:sss:formula}
Using the notation of \S\ref{li:sss:line}, we prove that the midpoints of an extremal system form a projective line of points, and we prove the interpolation formula and the norm formula for the points of weight $\omega\gamma_J$ of a bundle.

\begin{lemma}[Three nodes]\label{wl:lem:three}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$ and $\gamma$ a weight function with $X^\gamma$ extremal. Then for every $T\subseteq\mathsf P$ with $|T|=3$ and every $s\in\mathsf P$,
\[
 \mathcal I\bigl(T,(x_\gamma(v))_{v\in T};s\bigr)=x_\gamma(s).
\]
In particular $x_\gamma:\mathsf P\to\mathcal P(\mathcal M)$ is a projective line of points (Definition~\ref{li:def:line}).
\end{lemma}

\begin{proof}
Put $x=x_\gamma$ and $n=\|x(\infty)\|$. By \eqref{gi:eq:F1}, $x(a),x(b)$ are opposite for $a\ne b$ and $\|x(v)\|=n$ for all $v$, and $\|\mathcal I(\mathsf P,x;\infty)\|=(p-1)n$ by \eqref{gi:eq:ext}. Lemma~\ref{gi:lem:star}(2) with $N=\mathsf P$, $k=p+1$, gives $w\in\mathfrak B$ with $H(w)=2n^2<\infty$, $\|w\|=n$, $J_v(x(v),w)=n^2$ and $w(v)=x(v)$ for $v\in\mathsf P$. Let $\mathfrak J=\mathfrak J(T,x|_T)$.

By \eqref{jt:eq:JS7}, \eqref{gi:eq:CS}, \eqref{gi:eq:Jnorm} and Lemma~\ref{gi:lem:star}(1) with $k=3$,
\[
 n^2=3n^2-2n^2=E_T(x;w)\le\langle\mathfrak J,w\rangle\le\|\mathfrak J\|\,\|w\|=\|\mathcal I(T,x;s)\|\,n\le n^2 .
\]
Hence $\langle\mathfrak J,w\rangle=n^2$; and $\|\mathfrak J\|=\|\mathcal I(T,x;s)\|\le n$ by \eqref{gi:eq:Jnorm} and Lemma~\ref{gi:lem:star}(1). So
\[
 \operatorname{dist}(\mathfrak J,w)^2=\|\mathfrak J\|^2+\|w\|^2-2\langle\mathfrak J,w\rangle\le n^2+n^2-2n^2=0 .
\]
So $\mathfrak J=w$, and by \eqref{gi:eq:Jnorm} and (JS1), $\mathcal I(T,x|_T;s)=\mathfrak J(s)=w(s)=x(s)$. (PL1) is \eqref{gi:eq:F1}, and (PL2) is the case $T=\{0,1,\infty\}$.
\end{proof}

Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ be a bundle over a filtered space $\mathfrak W$ over $K$. For a weight function $\gamma$ and $s\in\mathsf P$ put
\[
 B^{\gamma\circ}(s)=\tfrac12\cdot\bigl(B^\gamma_F(d_s)\boxplus B^\gamma_H(\varphi_s)\bigr)=\phi_*x_\gamma(s),\qquad V^\gamma_B=\phi_*V^\gamma=B^\gamma_F(e_0)\boxplus B^\gamma_F(e_1),\qquad V'^\gamma_B=\phi_*V'^\gamma,
\]
(Lemma~\ref{mp:lem:interp}(1)), and let $\mathcal Y^\gamma_B$ be the set of points $y$ of $\mathfrak W$ with $\langle y,B^\gamma_F(d_s)\rangle\ge0$ and $\langle y,B^\gamma_H(\varphi_s)\rangle\ge0$ for all $s\in\mathsf P$. For $J\subseteq\R$ let $\gamma_J(\mu)=\max(\mu,0)\,\mathbb 1_J(\mu)$.

\begin{theorem}[Interpolation formula]\label{wl:thm:line}
Let $B$ be a bundle over $\mathfrak W$, $J\subseteq\R$ with $\gamma=\gamma_J$ a weight function, $\omega\ge0$, $N\subseteq\mathsf P$ finite, $y=(y_v)_{v\in N}$ with $y_v\in\mathcal Y^\gamma_B$, and $s\in\mathsf P$. Then, with $\delta=\delta_N(\omega)$ and $c=\frac12\bigl(|N|\omega-\delta\bigr)\ge0$,
\[
 \mathcal I\bigl(N,(\omega\cdot B^\gamma_F(d_v)\boxplus y_v)_{v\in N};s\bigr)=\bigl(c\cdot V^\gamma_B\boxplus\delta\cdot B^\gamma_F(d_{\beta_{N,\omega}(s)})\bigr)\boxplus\mathcal I(N,y;s).
\]
\end{theorem}

\begin{proof}
Write $F_v=B^\gamma_F(d_v)$, $x(v)=B^{\gamma\circ}(v)$, $V=V^\gamma_B$, $V'=V'^\gamma_B$, $I_y=\mathcal I(N,y;s)$ and $\beta=\beta_{N,\omega}(s)$; $c\ge0$ by Lemma~\ref{wl:lem:delta}. All interpolations exist (Proposition~\ref{gm:prop:satproj}(2)).

\emph{Step 1: the line and the splittings.} $X^\gamma$ is extremal by (W5). By Lemma~\ref{wl:lem:three}, $x_\gamma$ is a projective line of points of $\mathcal M_0$; as $\phi_*$ commutes with $\boxplus$, $0$ and the projective interpolation (Lemma~\ref{mp:lem:interp}(1),(3)), $x=\phi_*\circ x_\gamma$ is a projective line of points of $\mathfrak W$.

By Lemma~\ref{wl:lem:mid}(1),(2) and Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{gm:lem:split}(6): $(V,V')$ is opposite, $x(v)\boxplus\frac12\cdot V=F_v$, and $F_v$, $x(v)$ are split by $(V,V')$. Let $y'\in\mathcal Y^\gamma_B$.

By Lemma~\ref{wl:lem:pairs} for $X^\gamma$, $V=F_0\boxplus F_\infty$ and $V'=B^\gamma_H(\varphi_0)\boxplus B^\gamma_H(\varphi_\infty)$, so Lemma~\ref{rp:lem:inner}(3) gives $\langle y',V\rangle\ge\langle y',F_0\rangle+\langle y',F_\infty\rangle\ge0$ and $\langle y',V'\rangle\ge\langle y',B^\gamma_H(\varphi_0)\rangle+\langle y',B^\gamma_H(\varphi_\infty)\rangle\ge0$; as $x(v)=\frac12\cdot(F_v\boxplus B^\gamma_H(\varphi_v))$, Lemma~\ref{rp:lem:inner}(1),(3) give $\langle y',x(v)\rangle\ge\frac12(\langle y',F_v\rangle+\langle y',B^\gamma_H(\varphi_v)\rangle)\ge0$ for all $v\in\mathsf P$.

By Lemma~\ref{wl:lem:adm}, $y'$ is split by $(V,V')$ and by $(x(a),x(b))$ for $a\ne b$; so $y'\in Y_x$ (Definition~\ref{li:def:line}(2)). By Lemma~\ref{gm:lem:split}(3), $u_v:=\omega\cdot x(v)\boxplus y_v$ is split by $(V,V')$, and so is $I_y$ (Lemma~\ref{wl:lem:transl}).

\emph{Step 2: separation of $V$.} By \eqref{wl:eq:scal}, $\omega\cdot F_v=\omega\cdot x(v)\boxplus\frac\omega2\cdot V$, and by Lemma~\ref{wl:lem:rearr} (first identity, $x=\omega\cdot x(v)$, $y=y_v$), $\omega\cdot F_v\boxplus y_v=u_v\boxplus\frac\omega2\cdot V$. By Lemma~\ref{wl:lem:transl},
\[
 \mathcal I\bigl(N,(\omega\cdot F_v\boxplus y_v)_v;s\bigr)=\mathcal I(N,u;s)\boxplus\tfrac{|N|\omega}2\cdot V .
\]

\emph{Step 3: the line identity.} Theorem~\ref{li:thm:line} for the line $x$, $C=N$, the points $y_v\in Y_x$ and the constant weights $\omega$ gives $\mathcal I(N,u;s)=\delta\cdot x(\beta)\boxplus I_y$.

\emph{Step 4: recombination.} The points $z=\delta\cdot x(\beta)$, $\delta\cdot F_\beta$ and $I_y$ are split by $(V,V')$, $\frac{|N|\omega}2=\frac\delta2+c$, and $z\boxplus\frac\delta2\cdot V=\delta\cdot F_\beta$ by \eqref{wl:eq:scal}. By Lemma~\ref{wl:lem:rearr} (second identity, then first identity twice) and commutativity,
\[
\begin{aligned}
 (z\boxplus I_y)\boxplus\tfrac{|N|\omega}2\cdot V&=\bigl((z\boxplus I_y)\boxplus\tfrac\delta2\cdot V\bigr)\boxplus c\cdot V=\bigl((z\boxplus\tfrac\delta2\cdot V)\boxplus I_y\bigr)\boxplus c\cdot V\\
 &=\bigl(\delta\cdot F_\beta\boxplus I_y\bigr)\boxplus c\cdot V=\bigl(\delta\cdot F_\beta\boxplus c\cdot V\bigr)\boxplus I_y=\bigl(c\cdot V\boxplus\delta\cdot F_\beta\bigr)\boxplus I_y .
\end{aligned}
\]
With Steps 2 and 3 this is the assertion.
\end{proof}

For finite $N\subseteq\mathsf P$ put $Q_N(\mu,\tau)=\frac12\bigl(|N|^2\tau^2+\mu^2\delta_N(\tau/\mu)^2\bigr)$ for $\mu>0$, $\tau\ge0$, and $Q_N(\mu,\tau)=0$ for $\mu\le0$. For linearly independent $d,d'\in V$ put $d_v(d,d')=d+vd'$ ($v\in\F_p$) and $d_\infty(d,d')=d'$; so $d_v(e_0,e_1)=d_v$.

\begin{corollary}[Norm formula for one set]\label{wl:cor:norm}
Let $B$ be a bundle over $\mathfrak W$, $J\subseteq\R$ with $\gamma_J$ a weight function, $\omega\ge0$, $\gamma=\omega\gamma_J$, $N\subseteq\mathsf P$ finite, $d,d'\in V$ linearly independent and $s\in\mathbb P^1(K)$. Then
\[
 \bigl\|\mathcal I\bigl(N,(B^\gamma_F(d_v(d,d')))_{v\in N};s\bigr)\bigr\|^2=\int Q_N\bigl(\mu,\gamma(\mu)\bigr)\,dm_B(\mu)=\tfrac12\bigl(|N|^2\omega^2+\delta_N(\omega)^2\bigr)\int\gamma_J^2\,dm_B .
\]
\end{corollary}

\begin{proof}
\emph{Reduction to $(d,d')=(e_0,e_1)$ and $s\in\mathsf P$.} Let $h\in G_p$ with $he_0=d$, $he_1=d'$ (it exists, as $d,d'$ are independent and lie in $V_{<n}$ for some $n$). By (X1),
\[
 B^\gamma_F(d_v(d,d'))=\phi_*\bigl(h\cdot X^\gamma_F(d_v)\bigr)=(\phi\circ h)_*X^\gamma_F(d_v).
\]
Lemma~\ref{mp:lem:interp}(1),(3) for the morphisms $\phi\circ h$ and $\phi$, which preserve normalized length, give
\[
 \bigl\|\mathcal I\bigl(N,(B^\gamma_F(d_v(d,d')))_v;s\bigr)\bigr\|=\bigl\|\mathcal I\bigl(N,(X^\gamma_F(d_v))_v;s\bigr)\bigr\|=\bigl\|\mathcal I\bigl(N,(B^\gamma_F(d_v))_v;s\bigr)\bigr\| .
\] By Lemma~\ref{pl:lem:normconst} we may take $s\in\mathsf P$.

\emph{Computation.} By Lemma~\ref{wf:lem:basic}(1), $B^\gamma_F(d_v)=\omega\cdot B^{\gamma_J}_F(d_v)$. Theorem~\ref{wl:thm:line} with $y_v=0\in\mathcal Y^{\gamma_J}_B$ and Lemma~\ref{wl:lem:zero} give, with $\delta=\delta_N(\omega)$, $c=\frac12(|N|\omega-\delta)$, $V=V^{\gamma_J}_B$, $F=B^{\gamma_J}_F(d_{\beta_{N,\omega}(s)})$ and $G=\int\gamma_J^2\,dm_B$,
\[
 \|\mathcal I(\ldots)\|^2=\|c\cdot V\boxplus\delta\cdot F\|^2=c^2\|V\|^2+\delta^2\|F\|^2+2c\delta\langle V,F\rangle=(2c^2+\delta^2+2c\delta)\,G
\]
by Lemma~\ref{rp:lem:inner}(1),(3), Lemma~\ref{wl:lem:mid}(3), Lemma~\ref{wf:lem:basic}(3) and Lemma~\ref{mp:lem:interp}(1). Here
\[
 2c^2+2c\delta+\delta^2=\tfrac12(|N|\omega-\delta)^2+(|N|\omega-\delta)\delta+\delta^2=\tfrac12\bigl(|N|^2\omega^2+\delta^2\bigr).
\]
As $m_B$ is carried by $[1,p)$, where $\mu>0$: for $\mu\in J$, $\gamma(\mu)/\mu=\omega$ and $Q_N(\mu,\gamma(\mu))=\frac12(|N|^2\omega^2+\delta^2)\gamma_J(\mu)^2$; for $\mu\notin J$, $\gamma(\mu)=0$ and $Q_N(\mu,0)=0$ by Lemma~\ref{wl:lem:delta}.
\end{proof}

\subsection{General weight functions}\label{wl:sss:general}
We prove the interpolation formula and the norm formula for general weight functions (Proposition~\ref{wl:inp:field}); for the weights $\omega\gamma_J$ they are Theorem~\ref{wl:thm:line} and Corollary~\ref{wl:cor:norm}. We prove that the total weight and the barycentre weights are Lipschitz in $\omega$ (Lemma~\ref{wm:lem:lip}), the pairings of the points of a weight family at the nodes (Lemma~\ref{wm:lem:gram}), that $B$-split points are orthogonal to all points of $B$ (Lemma~\ref{wm:lem:bsplit}), a cell representation of the field points of $B$ (Lemma~\ref{wm:lem:field}), and the interpolation formula for step weights (Lemma~\ref{wm:lem:step}).

Besides the results of \S\ref{wl:sss:pairs}--\S\ref{wl:sss:formula} we use the extremal problem of \S\ref{li:sss:weight} (Lemmas~\ref{li:lem:opt}, \ref{lj:lem:frob}, \ref{lj:lem:pair}, \eqref{lj:eq:round}), the cells of a finite family of opposite pairs (Lemma~\ref{op:lem:family}) with the points $\mathcal P_C(u)$ and \eqref{gn:eq:PC}, the joint representation (Lemma~\ref{gn:lem:rep}) and its use in the proof of Lemma~\ref{gn:lem:avg}, the generation of weight families (Proposition~\ref{dc:inp:gen}), the associativity of Lemma~\ref{gm:lem:assoc}, and the continuity of the projective interpolation (Proposition~\ref{gm:prop:satproj}(3)).

For finite $N\subseteq\mathsf P$, $s,t\in\mathsf P$ and $\omega\ge0$ put $c_N(\omega)=\frac12(|N|\omega-\delta_N(\omega))$ and $b_{N,s,t}(\omega)=\delta_N(\omega)$ if $\beta_{N,\omega}(s)=t$, $b_{N,s,t}(\omega)=0$ otherwise. For a weight function $\gamma$ let
\[
 \gamma_{N}^{0}(\mu)=\mu\,c_N\bigl(\gamma(\mu)/\mu\bigr),\qquad \gamma_{N,s}^{t}(\mu)=\mu\,b_{N,s,t}\bigl(\gamma(\mu)/\mu\bigr)\quad(\mu>0),
\]
and $\gamma^0_N(\mu)=\gamma^t_{N,s}(\mu)=0$ for $\mu\le0$. A point $y$ of $\mathfrak W$ is \emph{$B$-split} if it is split by $(B^1_F(d),B^1_H(\varphi))$ for all $0\ne d\in V$ and finite $\varphi$ with $\varphi(d)\ne0$; these pairs are opposite by Lemma~\ref{wm:lem:bsplit}(1) below. Put $\tau(t)=\infty$ for $t\in\F_p$ and $\tau(\infty)=0$; so $\tau(t)\ne t$.

\begin{lemma}[Lipschitz bounds]\label{wm:lem:lip}
Let $N\subseteq\mathsf P$ be finite, $s,t\in\mathsf P$ and $\omega,\omega'\ge0$.
\begin{enumerate}
\item $|\delta_N(\omega)-\delta_N(\omega')|\le|N|\,|\omega-\omega'|$.
\item If $\delta_N(\omega)>0$, $\delta_N(\omega')>0$ and $\beta_{N,\omega}\ne\beta_{N,\omega'}$, then $\delta_N(\omega)+\delta_N(\omega')\le|N|\,|\omega-\omega'|$.
\item $c_N$ and $b_{N,s,t}$ are nonnegative, vanish at $0$, and are $|N|$-Lipschitz on $[0,\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a=a^{(e)}(\omega)$, $a'=a^{(e)}(\omega')$. By \eqref{lj:eq:round}, $a_v/p^e,a'_v/p^e$ lie in $(\omega-2p^{-e},\omega]$ and $(\omega'-2p^{-e},\omega']$, so
\begin{equation}\label{wm:eq:round}
 \sum_{v\in N}|a_v-a'_v|\le|N|\bigl(p^e|\omega-\omega'|+2\bigr).
\end{equation}
(1) By Lemma~\ref{lj:lem:frob}(3) and \eqref{wm:eq:round}, $|\sigma^*_a-\sigma^*_{a'}|/p^e\le|N|(|\omega-\omega'|+2p^{-e})$; let $e\to\infty$ (Proposition~\ref{li:inp:weight}(1), Definition~\ref{li:def:weight}).

(2) Let $(f_e,g_e)$, $(f'_e,g'_e)$ be optimal for $a^{(e)}(\omega)$, $a^{(e)}(\omega')$ (Lemma~\ref{li:lem:opt}). By Proposition~\ref{li:inp:weight}(2) and Definition~\ref{li:def:weight} there is $e_0$ with $\beta_{f_e,g_e}=\beta_{N,\omega}\ne\beta_{N,\omega'}=\beta_{f'_e,g'_e}$ for $e\ge e_0$. So $(f'_e,g'_e)$ is not a multiple of $(f_e,g_e)$, and Lemma~\ref{lj:lem:pair} for $a$, then Lemma~\ref{lj:lem:frob}(3) and \eqref{wm:eq:round}, give for $e\ge e_0$
\[
 0\ge\sigma_a(f_e,g_e)+\sigma_a(f'_e,g'_e)\ge\sigma^*_a+\sigma_{a'}(f'_e,g'_e)-\sum_v|a_v-a'_v|\ge\sigma^*_a+\sigma^*_{a'}-|N|\bigl(p^e|\omega-\omega'|+2\bigr).
\]
Divide by $p^e$ and let $e\to\infty$.

(3) $c_N\ge0$ and $\delta_N(0)=0$ by Lemma~\ref{wl:lem:delta}; so $c_N(0)=b_{N,s,t}(0)=0$, and $b_{N,s,t}\ge0$. By (1), $|c_N(\omega)-c_N(\omega')|\le\frac12(|N|+|N|)|\omega-\omega'|$. Let
\[
 b=b_{N,s,t}(\omega),\qquad b'=b_{N,s,t}(\omega').
\]
If $\beta_{N,\omega}(s)=t=\beta_{N,\omega'}(s)$, then $|b-b'|=|\delta_N(\omega)-\delta_N(\omega')|$; if neither equals $t$, then $b=b'=0$.

Let $\beta_{N,\omega}(s)=t\ne\beta_{N,\omega'}(s)$ (the other case is symmetric); then $|b-b'|=\delta_N(\omega)$. If $\delta_N(\omega)=0$ there is nothing to prove; if $\delta_N(\omega')=0$, $\delta_N(\omega)=|\delta_N(\omega)-\delta_N(\omega')|$; otherwise $\beta_{N,\omega}\ne\beta_{N,\omega'}$ and $\delta_N(\omega)\le\delta_N(\omega)+\delta_N(\omega')$. In all cases (1), (2) give $|b-b'|\le|N|\,|\omega-\omega'|$.
\end{proof}

\begin{lemma}[Pairings at the nodes]\label{wm:lem:gram}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$, $\gamma,\gamma'$ weight functions, $\kappa=\int\gamma\gamma'\,dm$ and $s,t\in\mathsf P$.
\begin{enumerate}
\item With $[\cdot]$ the indicator of a condition,
\begin{gather*}
 \langle X^\gamma_F(d_s),X^{\gamma'}_F(d_t)\rangle=\langle X^\gamma_H(\varphi_s),X^{\gamma'}_H(\varphi_t)\rangle=[s=t]\,\kappa,\qquad \langle X^\gamma_F(d_s),X^{\gamma'}_H(\varphi_t)\rangle=-[s\ne t]\,\kappa,\\
 \langle V^\gamma,X^{\gamma'}_F(d_t)\rangle=-\langle V^\gamma,X^{\gamma'}_H(\varphi_t)\rangle=-\langle V'^\gamma,X^{\gamma'}_F(d_t)\rangle=\langle V'^\gamma,X^{\gamma'}_H(\varphi_t)\rangle=\kappa,\\
 \langle V^\gamma,V^{\gamma'}\rangle=-\langle V^\gamma,V'^{\gamma'}\rangle=\langle V'^\gamma,V'^{\gamma'}\rangle=2\kappa .
\end{gather*}
\item For $s\ne t$, $(X^\gamma_F(d_s),X^\gamma_H(\varphi_t))$ is opposite.
\end{enumerate}
For a bundle $B$ the same holds for the points $B^\gamma_F(d_s)$, $B^\gamma_H(\varphi_t)$, $V^\gamma_B$, $V'^\gamma_B$ and $m=m_B$.
\end{lemma}

\begin{proof}
Take $\nu$, $C$, $a_\eta,b_\eta$ as in Lemma~\ref{gn:lem:rep} for $\Gamma_0=\{\gamma,\gamma'\}$ and write $\mathcal P=\mathcal P_C$. As $d_0=e_0$, $d_\infty=e_1$, $\varphi_0=-e^*_1$, $\varphi_\infty=e^*_0$, Lemma~\ref{gn:lem:rep}(1), (X2) and the proof of Lemma~\ref{wl:lem:mid} give, for $\eta\in\Gamma_0$,
\[
 X^\eta_F(d_0)=\mathcal P(a_\eta),\ X^\eta_F(d_\infty)=\mathcal P(-b_\eta),\ X^\eta_H(\varphi_0)=\mathcal P(b_\eta),\ X^\eta_H(\varphi_\infty)=\mathcal P(-a_\eta),\,\quad V^\eta=\mathcal P(a_\eta-b_\eta),
\]
and $V'^\eta=\mathcal P(b_\eta-a_\eta)$. By \eqref{gn:eq:PC} and Lemma~\ref{gn:lem:rep}(3), $\int a_\gamma a_{\gamma'}\,d\nu=\int b_\gamma b_{\gamma'}\,d\nu=\kappa$ and $\int a_\gamma b_{\gamma'}\,d\nu=\int b_\gamma a_{\gamma'}\,d\nu=0$; this gives (1) for $s,t\in\{0,\infty\}$, e.g.\ $\langle X^\gamma_F(d_0),X^{\gamma'}_H(\varphi_\infty)\rangle=-\int a_\gamma a_{\gamma'}\,d\nu=-\kappa$ and $\langle V^\gamma,X^{\gamma'}_H(\varphi_0)\rangle=\int(a_\gamma-b_\gamma)b_{\gamma'}\,d\nu=-\kappa$.

For $s\ne t$ let $g=g_{s,t}$; by \eqref{wl:eq:g} and (X2), $g$ maps the points at $d_0,d_\infty,\varphi_0,\varphi_\infty$ to those at $d_s,d_t,\varphi_s,\varphi_t$, and it fixes $V^\eta$, $V'^\eta$ (proof of Lemma~\ref{wl:lem:mid}); for $s=t$ use $g_{s,u}$ with $u\ne s$.

As $g\cdot$ preserves $\langle\cdot,\cdot\rangle$, (1) follows. (2) $g_{s,t}\cdot X^\gamma_F(e_0)=X^\gamma_F(d_s)$ and $g_{s,t}\cdot X^\gamma_H(e^*_0)=X^\gamma_H(\varphi_t)$ by \eqref{wl:eq:g}; apply (X3) and Lemma~\ref{gm:lem:split}(6). For $B$ apply $\phi_*$ (Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{gm:lem:split}(6)).
\end{proof}

\begin{lemma}[$B$-split points]\label{wm:lem:bsplit}
Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ be a bundle over $\mathfrak W$ and $\gamma$ a weight function.
\begin{enumerate}
\item For $0\ne d\in V$ and finite $\varphi$ with $\varphi(d)\ne0$, $(B^\gamma_F(d),B^\gamma_H(\varphi))$ is opposite.
\item If $y$ is $B$-split, then $\langle y,B^\gamma_F(d)\rangle=\langle y,B^\gamma_H(\varphi)\rangle=0$ for all $0\ne d\in V$ and finite $\varphi$; in particular $y\in\mathcal Y^\gamma_B$.
\item $0$ is $B$-split; if $y_v$ ($v\in N$, $N\subseteq\mathsf P$) are $B$-split and $s\in\mathbb P^1(K)$, then $\mathcal I(N,y;s)$ is $B$-split.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $n$ with $d\in V_{<n}$ and $\varphi(e_l)=0$ for $l\ge n$, and a basis $f_1,\dots,f_{n-1}$ of $\ker\varphi\cap V_{<n}$; with $f_0=d\notin\ker\varphi$ it is a basis of $V_{<n}$. Let $h\in G_p$, $he_i=f_i$ ($i<n$), $he_l=e_l$ ($l\ge n$).

Then $\varphi\circ h=\varphi(d)\,e^*_0$, so by (X1), (X2), $h\cdot X^\gamma_F(e_0)=X^\gamma_F(d)$ and
\[
 h\cdot X^\gamma_H(e^*_0)=X^\gamma_H(\varphi(d)^{-1}\varphi)=X^\gamma_H(\varphi).
\]
Apply (X3), Lemma~\ref{gm:lem:split}(6) for $h$ and for $\phi$.

(2) Put $f(d)=\langle y,B^1_F(d)\rangle$, $g(\varphi)=\langle y,B^1_H(\varphi)\rangle$. By (1) and Lemma~\ref{gm:lem:split}(2),
\begin{equation}\label{wm:eq:fg}
 f(d)+g(\varphi)=0\qquad(\varphi(d)\ne0).
\end{equation}
For $0\ne d,d'\in V$ there is a finite $\varphi$ with $\varphi(d)\ne0\ne\varphi(d')$: $\varphi=e^*_l$ if $d_l\ne0\ne d'_l$ for some $l$; otherwise $\varphi=e^*_l+e^*_{l'}$ with $d_l\ne0$, $d'_{l'}\ne0$ (then $d_{l'}=d'_l=0$). By \eqref{wm:eq:fg}, $f(d)=-g(\varphi)=f(d')$; so $f\equiv c$, and $g\equiv-c$, as every nonzero finite $\varphi$ has some $e_l$ with $\varphi(e_l)\ne0$.

Let $n\ge1$ and $v=m(\R)$. As in the proof of Lemma~\ref{gn:lem:avg} for $Y=X$ and $J=\{0,\dots,n-1\}$ (with Lemma~\ref{wf:lem:basic}(1),(3)) there is a cell system $C$ over $(\R^J,\mathcal B,\nu)$ with $\mathcal P_C(x_a)=X_F(e_a)$, $\mathcal P_C(-x_a)=X_H(e^*_a)$ and $\int x_ax_b\,d\nu=v[a=b]$. By \eqref{gn:eq:PC}, Lemma~\ref{mp:lem:interp}(1) and $B^1_F=\phi_*X_F$, $B^1_H=\phi_*X_H$ (Lemma~\ref{wf:lem:basic}(1)),
\[
 Z_n=\mathop{\boxplus}_{a<n}B^1_F(e_a)=\phi_*\mathcal P_C\Bigl(\sum_ax_a\Bigr),\ Z'_n=\mathop{\boxplus}_{a<n}B^1_H(e^*_a)=\phi_*\mathcal P_C\Bigl(-\sum_ax_a\Bigr),\ \|Z_n\|^2=\|Z'_n\|^2=nv .
\]
For points $y,z$ and $\vartheta>0$, $0\le\operatorname{dist}(\vartheta\cdot z,y)^2=\vartheta^2\|z\|^2+\|y\|^2-2\vartheta\langle z,y\rangle$ (Lemma~\ref{rp:lem:inner}(1)). With $\vartheta=n^{-1/2}$ and Lemma~\ref{rp:lem:inner}(3) (iterated),
\[
 nc=\sum_{a<n}\langle y,B^1_F(e_a)\rangle\le\langle y,Z_n\rangle\le\tfrac12\sqrt n\,\bigl(v+\|y\|^2\bigr),\qquad -nc\le\langle y,Z'_n\rangle\le\tfrac12\sqrt n\,\bigl(v+\|y\|^2\bigr).
\]
Let $n\to\infty$: $c=0$. So $\langle y,B^1_F(d)\rangle=\langle y,B^1_H(\varphi)\rangle=0$, and Proposition~\ref{dc:inp:gen} gives $\langle y,B^\gamma_F(d)\rangle\ge0$, $\langle y,B^\gamma_H(\varphi)\rangle\ge0$ for all $d,\varphi$. For $\varphi(d)\ne0$, (1) and Lemma~\ref{gm:lem:split}(2) give $\langle y,B^\gamma_F(d)\rangle+\langle y,B^\gamma_H(\varphi)\rangle\le0$; so both vanish. Every $d\ne0$ and every nonzero finite $\varphi$ occur in such a pair.

(3) By Lemma~\ref{gm:lem:split}(3) and Lemma~\ref{pl:lem:transl}.
\end{proof}

A \emph{field datum} for a map $\sigma:\R\to\mathsf P$ is a pair $(a,b)$ of a weight function $a$ and weight functions $b=(b_t)_{t\in\mathsf P}$ with $\sigma(\mu)=t$ whenever $b_t(\mu)\ne0$. Its \emph{field points} are
\[
 \Phi_B(a,b)=V^a_B\boxplus\mathop{\boxplus}_{t\in\mathsf P}B^{b_t}_F(d_t),\qquad \Phi'_B(a,b)=V'^a_B\boxplus\mathop{\boxplus}_{t\in\mathsf P}B^{b_t}_H(\varphi_{\tau(t)}),
\]
the iterated sums over $\mathsf P$ in a fixed order. For field data $(a^i,b^i)$ ($i\in I$, $I$ finite) and $\lambda\in\R^I$ put $a^\lambda=\sum_i\lambda_ia^i$, $b^\lambda_t=\sum_i\lambda_ib^i_t$ and
\[
 G(\lambda)=\int\Bigl(2(a^\lambda)^2+2a^\lambda\sum_{t\in\mathsf P}b^\lambda_t+\sum_{t\in\mathsf P}(b^\lambda_t)^2\Bigr)dm_B ;
\]
the integrand is bounded on $[1,p)$, which carries the finite measure $m_B$.

\begin{lemma}[Field points]\label{wm:lem:field}
Let $B$ be a bundle over $\mathfrak W$, $\sigma:\R\to\mathsf P$, and $(a^i,b^i)$ ($i\in I$, $I$ finite) field data for $\sigma$; write $\Phi_i=\Phi_B(a^i,b^i)$, $\Phi'_i=\Phi'_B(a^i,b^i)$.
\begin{enumerate}
\item There are a probability measure $\nu$, a cell system $C$ over $(\R^L,\mathcal B,\nu)$ for a finite set $L$, and $w_i\in L^2(\nu)$ with $\Phi_i=\mathcal P_C(w_i)$, $\Phi'_i=\mathcal P_C(-w_i)$ and $\int(\sum_i\lambda_iw_i)^2\,d\nu=G(\lambda)$ for $\lambda\in\R^I$.
\item $\Phi_i\boxplus\Phi'_i=0$, $\Phi_j$ is split by $(\Phi_i,\Phi'_i)$ ($i,j\in I$), and $\|\Phi_i\|^2=G(e_i)$.
\item If $i,j,k\in I$, $a^k=a^i+a^j$ and $b^k_t=b^i_t+b^j_t$ ($t\in\mathsf P$) $m_B$-almost everywhere, then $\Phi_k=\Phi_i\boxplus\Phi_j$.
\item Every point $z$ of $\mathfrak W$ with $\langle z,B^\gamma_F(d)\rangle\ge0$ and $\langle z,B^\gamma_H(\varphi)\rangle\ge0$ for all weight functions $\gamma$, $0\ne d\in V$ and finite $\varphi$ is split by $(\Phi_i,\Phi'_i)$; this applies to $B$-split $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let
\[
 \begin{gathered}
 L=I\times(\{*\}\sqcup\mathsf P),\\
 (n_{(i,*)},n'_{(i,*)})=(V^{a^i}_B,V'^{a^i}_B),\\
 (n_{(i,t)},n'_{(i,t)})=(B^{b^i_t}_F(d_t),B^{b^i_t}_H(\varphi_{\tau(t)})).
 \end{gathered}
\]
These pairs are opposite (Lemma~\ref{wl:lem:mid}(1), Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{gm:lem:split}(6); Lemma~\ref{wm:lem:gram}(2)). We check \eqref{op:eq:comm} by Lemma~\ref{wm:lem:gram}(1) for $B$, with $\kappa$ the integral of the product of the two weight functions involved.

For $l=(i,*)$, $k=(j,*)$ the two sums in \eqref{op:eq:comm} are $2\kappa-2\kappa$ and $-2\kappa+2\kappa$; for $\{l,k\}=\{(i,*),(j,u)\}$ they are $\kappa-\kappa$ and $-\kappa+\kappa$. For $l=(i,t)$, $k=(j,u)$ they are
\[
 \bigl([t=u]-[t\ne\tau(u)]\bigr)\kappa,\qquad \bigl([\tau(t)=\tau(u)]-[\tau(t)\ne u]\bigr)\kappa ,
\]
which vanish for $t=u$ as $\tau(u)\ne u$, and for $t\ne u$ as then $b^i_tb^j_u=0$ everywhere ($\sigma$), so $\kappa=0$. Lemma~\ref{op:lem:family} with $S=L$ gives $\nu$ and $C$ with $\mathcal P_C(x_l)=n_l$, $\mathcal P_C(-x_l)=n'_l$ and $x_l\in L^2(\nu)$ (as $\nu\circ x_l^{-1}=\operatorname{law}(n_l)$).

Put $w_i=x_{(i,*)}+\sum_tx_{(i,t)}$; by \eqref{gn:eq:PC}, $\Phi_i=\mathcal P_C(w_i)$ and $\Phi'_i=\mathcal P_C(-w_i)$. By \eqref{gn:eq:PC} and Lemma~\ref{wm:lem:gram}(1), $\int x_lx_k\,d\nu=\langle n_l,n_k\rangle$ with
\[
 \langle n_{(i,*)},n_{(j,*)}\rangle=2\!\int a^ia^j\,dm_B,\quad \langle n_{(i,*)},n_{(j,t)}\rangle=\int a^ib^j_t\,dm_B,\quad \langle n_{(i,t)},n_{(j,u)}\rangle=[t=u]\int b^i_tb^j_t\,dm_B ,
\]
so $\int w_iw_j\,d\nu=\int\bigl(2a^ia^j+\sum_t(a^ib^j_t+b^i_ta^j+b^i_tb^j_t)\bigr)dm_B$; multiply by $\lambda_i\lambda_j$ and sum.

(2) By \eqref{gn:eq:PC}, $\mathcal P_C(w_i)\boxplus\mathcal P_C(-w_i)=\mathcal P_C(0)=0$, $\langle\Phi_j,\Phi_i\rangle+\langle\Phi_j,\Phi'_i\rangle=\int w_j(w_i-w_i)\,d\nu=0$ (then Lemma~\ref{gm:lem:split}(2)), and $\|\Phi_i\|^2=\int w_i^2\,d\nu=G(e_i)$.

(3) For $\lambda=e_k-e_i-e_j$ (with multiplicities if indices coincide), $a^\lambda=0$ and $b^\lambda_t=0$ $m_B$-a.e., so $\int(w_k-w_i-w_j)^2\,d\nu=G(\lambda)=0$, and by \eqref{gn:eq:PC} $\Phi_k=\mathcal P_C(w_i+w_j)=\Phi_i\boxplus\Phi_j$.

(4) By Lemma~\ref{rp:lem:inner}(3) (iterated) and $V^a_B=B^a_F(e_0)\boxplus B^a_F(e_1)$, $V'^a_B=B^a_H(e^*_0)\boxplus B^a_H(e^*_1)$, $\langle z,\Phi_i\rangle$ and $\langle z,\Phi'_i\rangle$ are at least sums of pairings of $z$ with points $B^\gamma_F(d)$, $B^\gamma_H(\varphi)$, hence $\ge0$; Lemma~\ref{wl:lem:adm} applies. $B$-split points satisfy the hypothesis by Lemma~\ref{wm:lem:bsplit}(2).
\end{proof}

For a weight function $\gamma$, $N\subseteq\mathsf P$ finite and $s\in\mathsf P$, $(\gamma^0_N,(\gamma^t_{N,s})_t)$ is a field datum for $\sigma(\mu)=\beta_{N,\gamma(\mu)/\mu}(s)$ ($\mu>0$), $\sigma(\mu)=s$ ($\mu\le0$), once $\gamma^0_N,\gamma^t_{N,s}$ are weight functions (Proposition~\ref{wl:inp:field}(1)): $b_{N,s,t}(\omega)\ne0$ implies $\beta_{N,\omega}(s)=t$. We write $\Phi_B(\gamma;N,s)=\Phi_B(\gamma^0_N,(\gamma^t_{N,s})_t)$, and consider the identity
\begin{equation}\label{wm:eq:field}
 \mathcal I\bigl(N,(B^\gamma_F(d_v)\boxplus y_v)_{v\in N};s\bigr)=\Phi_B(\gamma;N,s)\boxplus\mathcal I(N,y;s).
\end{equation}

\begin{lemma}[Step weights]\label{wm:lem:step}
Let $B$ be a bundle over $\mathfrak W$, $N\subseteq\mathsf P$ finite, $s\in\mathsf P$, $y_v$ ($v\in N$) $B$-split, $n\in\N$, $J_k\subseteq(0,\infty)$ ($k<n$) pairwise disjoint Borel sets, $\omega_k\ge0$ and $\gamma=\sum_{k<n}\omega_k\gamma_{J_k}$. Then \eqref{wm:eq:field} holds.
\end{lemma}

\begin{proof}
For $m\le n$ let $\gamma_m=\sum_{k<m}\omega_k\gamma_{J_k}$, and let $\sigma(\mu)=\beta_{N,\omega_k}(s)$ for $\mu\in J_k$, $\sigma(\mu)=s$ for $\mu\notin\bigcup_kJ_k$. For $\mu\in J_k$, $\gamma_m(\mu)/\mu=\omega_k[k<m]$; with $c_N(0)=b_{N,s,t}(0)=0$ (Lemma~\ref{wm:lem:lip}(3)),
\[
 (\gamma_m)^0_N=\sum_{k<m}c_N(\omega_k)\gamma_{J_k},\qquad (\gamma_m)^t_{N,s}=\sum_{k<m}b_{N,s,t}(\omega_k)\gamma_{J_k},
\]
weight functions forming a field datum for $\sigma$, as is $\psi_m=(c_N(\omega_m)\gamma_{J_m},(b_{N,s,t}(\omega_m)\gamma_{J_m})_t)$ for $m<n$; the datum of $\gamma_{m+1}$ is the sum of $\psi_m$ and the datum of $\gamma_m$.

Put $\Phi_m=\Phi_B(\gamma_m;N,s)$, $\Psi_m=\Phi_B(\psi_m)$, $\Psi'_m=\Phi'_B(\psi_m)$, $I_y=\mathcal I(N,y;s)$. We prove \eqref{wm:eq:field} for $\gamma_m$ by induction on $m$. For $m=0$: $B^0_F(d)=0$ (Lemma~\ref{wf:lem:basic}(1)), $V^0_B=0\boxplus0=0$, so $\Phi_0=0$ and both sides equal $I_y$.

Let $m<n$, $J=J_m$, $\omega=\omega_m$, $\beta=\beta_{N,\omega}(s)$, $\delta=\delta_N(\omega)$, $c=c_N(\omega)$; $\gamma_m\gamma_J=0$ everywhere.

\emph{(a)} For $v\in N$ put $F=B^{\omega\gamma_J}_F(d_v)$, $F'=B^{\omega\gamma_J}_H(\varphi_{\tau(v)})$ (opposite, Lemma~\ref{wm:lem:gram}(2)), $P=B^{\gamma_m}_F(d_v)$. By Lemma~\ref{wm:lem:gram}(1), $\langle P,F\rangle+\langle P,F'\rangle=\kappa-\kappa=0$, and by Lemma~\ref{wm:lem:bsplit}(2), $\langle y_v,F\rangle=\langle y_v,F'\rangle=0$; so $P$, $y_v$ are split by $(F,F')$ (Lemma~\ref{gm:lem:split}(2)).

By Lemma~\ref{wf:lem:basic}(1),(2), Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{gm:lem:assoc} and commutativity,
\[
 B^{\gamma_{m+1}}_F(d_v)\boxplus y_v=y_v\boxplus(P\boxplus F)=(y_v\boxplus P)\boxplus F=\omega\cdot B^{\gamma_J}_F(d_v)\boxplus y'_v,\qquad y'_v:=B^{\gamma_m}_F(d_v)\boxplus y_v .
\]

\emph{(b)} $y'_v\in\mathcal Y^{\gamma_J}_B$: by Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{wm:lem:gram}(1) with $\int\gamma_m\gamma_J\,dm_B=0$, and Lemma~\ref{wm:lem:bsplit}(2), for $u\in\mathsf P$
\[
 \begin{aligned}
 \langle y'_v,B^{\gamma_J}_F(d_u)\rangle&\ge\langle B^{\gamma_m}_F(d_v),B^{\gamma_J}_F(d_u)\rangle+\langle y_v,B^{\gamma_J}_F(d_u)\rangle=[v=u]\cdot0+0=0,\\
 \langle y'_v,B^{\gamma_J}_H(\varphi_u)\rangle&\ge\langle B^{\gamma_m}_F(d_v),B^{\gamma_J}_H(\varphi_u)\rangle+\langle y_v,B^{\gamma_J}_H(\varphi_u)\rangle=-[v\ne u]\cdot0+0=0 .
\end{aligned}
\]

\emph{(c)} $\Psi_m=c\cdot V^{\gamma_J}_B\boxplus\delta\cdot B^{\gamma_J}_F(d_\beta)$: by Lemma~\ref{wf:lem:basic}(1), Lemma~\ref{mp:lem:interp}(1) and \eqref{wl:eq:scal}, $V^{c\gamma_J}_B=c\cdot V^{\gamma_J}_B$ and $B^{b_{N,s,t}(\omega)\gamma_J}_F(d_t)$ is $\delta\cdot B^{\gamma_J}_F(d_\beta)$ for $t=\beta$ and $0\cdot B^{\gamma_J}_F(d_t)=0$ for $t\ne\beta$; and $x\boxplus0=x$.

\emph{(d)} By (a), Theorem~\ref{wl:thm:line} for $(\gamma_J,\omega,y')$ (with (b)), (c), and the induction hypothesis,
\[
 \mathcal I\bigl(N,(B^{\gamma_{m+1}}_F(d_v)\boxplus y_v)_v;s\bigr)=\Psi_m\boxplus\mathcal I(N,y';s)=\Psi_m\boxplus(\Phi_m\boxplus I_y).
\]
By Lemma~\ref{wm:lem:field}(2),(4) for the data $\psi_m$ and of $\gamma_m$, $\Phi_m$ and $I_y$ (which is $B$-split by Lemma~\ref{wm:lem:bsplit}(3)) are split by $(\Psi_m,\Psi'_m)$, and $\Psi_m\boxplus\Psi'_m=0$. Lemma~\ref{gm:lem:assoc} with $(n,n',u,P)=(\Psi_m,\Psi'_m,I_y,\Phi_m)$, commutativity, and Lemma~\ref{wm:lem:field}(3) give
\[
 \Psi_m\boxplus(\Phi_m\boxplus I_y)=(I_y\boxplus\Phi_m)\boxplus\Psi_m=I_y\boxplus(\Phi_m\boxplus\Psi_m)=(\Psi_m\boxplus\Phi_m)\boxplus I_y=\Phi_{m+1}\boxplus I_y .\qedhere
\]
\end{proof}

\begin{proposition}[Formulas for general weight functions]\label{wl:inp:field}
Let $B$ be a bundle over $\mathfrak W$, $N\subseteq\mathsf P$ finite and $s\in\mathsf P$.
\begin{enumerate}
\item For every weight function $\gamma$ and $t\in\mathsf P$, $\gamma^0_N$ and $\gamma^t_{N,s}$ are weight functions, and $\mu\mapsto Q_N(\mu,\gamma(\mu))$ is $m$-integrable for every finite Borel measure $m$ with $m(\R\smallsetminus[1,p))=0$.
\item For every weight function $\gamma$ and all $B$-split points $y_v$ ($v\in N$),
\[
 \mathcal I\bigl(N,(B^\gamma_F(d_v)\boxplus y_v)_{v\in N};s\bigr)=\Bigl(V^{\gamma^0_N}_B\boxplus\mathop{\boxplus}_{t\in\mathsf P}B^{\gamma^t_{N,s}}_F(d_t)\Bigr)\boxplus\mathcal I(N,y;s),
\]
the iterated sum over $\mathsf P$ being taken in a fixed order.
\item For every weight function $\gamma$, linearly independent $d,d'\in V$ and $s'\in\mathsf P$,
\[
 \bigl\|\mathcal I\bigl(N,(B^\gamma_F(d_v(d,d')))_{v\in N};s'\bigr)\bigr\|^2=\int Q_N\bigl(\mu,\gamma(\mu)\bigr)\,dm_B(\mu).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As $c_N$, $b_{N,s,t}$, $\delta_N$ are continuous (Lemma~\ref{wm:lem:lip}(1),(3)) and $\gamma$ is measurable, $\gamma^0_N$, $\gamma^t_{N,s}$ and $\mu\mapsto Q_N(\mu,\gamma(\mu))$ are measurable. For $\mu>0$, Lemma~\ref{wm:lem:lip}(1),(3) and Lemma~\ref{wl:lem:delta} give
\[
 \begin{gathered}0\le\gamma^0_N(\mu),\ \gamma^t_{N,s}(\mu)\le|N|\gamma(\mu),\\ 0\le Q_N(\mu,\gamma(\mu))=\tfrac12\bigl(|N|^2\gamma(\mu)^2+\mu^2\delta_N(\gamma(\mu)/\mu)^2\bigr)\le|N|^2\gamma(\mu)^2,\end{gathered}
\]
bounded on $[1,p)$, which carries $m$; for $\mu\le0$ all vanish.

(2) Let
\[
 R=m_B(\R)^{1/2},\qquad M=\sup_{[1,p)}\gamma,\qquad \varepsilon>0.
\]
For $\mu>0$ let $\kappa(\mu)=\lfloor\gamma(\mu)/(\varepsilon\mu)\rfloor$, a measurable function; let $n=\lfloor M/\varepsilon\rfloor+1$, $J_k=\{\mu>0:\kappa(\mu)=k\}$ ($k<n$), pairwise disjoint Borel sets, and $\gamma_\varepsilon=\sum_{k<n}k\varepsilon\,\gamma_{J_k}$. For $\mu\in[1,p)$, $\kappa(\mu)\le M/\varepsilon<n$, so $\gamma_\varepsilon(\mu)=\kappa(\mu)\varepsilon\mu$ and
\[
 0\le\gamma(\mu)-\gamma_\varepsilon(\mu)<\varepsilon\mu<\varepsilon p .
\]
By Lemma~\ref{wm:lem:lip}(3), for $\mu\in[1,p)$, $|\gamma^0_N(\mu)-(\gamma_\varepsilon)^0_N(\mu)|=\mu|c_N(\gamma(\mu)/\mu)-c_N(\gamma_\varepsilon(\mu)/\mu)|\le|N|\,|\gamma(\mu)-\gamma_\varepsilon(\mu)|\le|N|\varepsilon p$, and in the same way $|\gamma^t_{N,s}(\mu)-(\gamma_\varepsilon)^t_{N,s}(\mu)|=\mu|b_{N,s,t}(\gamma(\mu)/\mu)-b_{N,s,t}(\gamma_\varepsilon(\mu)/\mu)|\le|N|\,|\gamma(\mu)-\gamma_\varepsilon(\mu)|\le|N|\varepsilon p$ $(t\in\mathsf P)$.

By Lemma~\ref{wf:lem:basic}(3) and Lemma~\ref{mp:lem:interp}(1), $\operatorname{dist}(B^\eta_F(d),B^{\eta'}_F(d))\le\sup_{[1,p)}|\eta-\eta'|\,R$ for weight functions $\eta,\eta'$. With Proposition~\ref{gm:prop:satproj}(3), ($\Phi$2), Lemma~\ref{rp:lem:inner}(5) and $V^\eta_B=B^\eta_F(e_0)\boxplus B^\eta_F(e_1)$,
\begin{gather*}
 \operatorname{dist}\bigl(\mathcal I(N,(B^\gamma_F(d_v)\boxplus y_v)_v;s),\mathcal I(N,(B^{\gamma_\varepsilon}_F(d_v)\boxplus y_v)_v;s)\bigr)\le\sum_{v\in N}\operatorname{dist}\bigl(B^\gamma_F(d_v),B^{\gamma_\varepsilon}_F(d_v)\bigr)\le|N|\varepsilon pR,\\
 \operatorname{dist}\bigl(\Phi_B(\gamma;N,s)\boxplus I_y,\Phi_B(\gamma_\varepsilon;N,s)\boxplus I_y\bigr)\le\operatorname{dist}\bigl(\Phi_B(\gamma;N,s),\Phi_B(\gamma_\varepsilon;N,s)\bigr)\le(2+p+1)|N|\varepsilon pR,
\end{gather*}
where $I_y=\mathcal I(N,y;s)$. By Lemma~\ref{wm:lem:step}, \eqref{wm:eq:field} holds for $\gamma_\varepsilon$; so the two sides of \eqref{wm:eq:field} for $\gamma$ have distance at most $(p+4)|N|\varepsilon pR$. Let $\varepsilon\to0$; \eqref{wm:eq:field} is the assertion.

(3) As in the first paragraph of the proof of Corollary~\ref{wl:cor:norm}, we may take $(d,d')=(e_0,e_1)$. The point $0$ is $B$-split (Lemma~\ref{wm:lem:bsplit}(3)) and $\mathcal I(N,0;s')=0$ (Lemma~\ref{wl:lem:zero}); by (2) with $y=0$ and Lemma~\ref{wm:lem:field}(2) for the single field datum of (1),
\[
 \begin{gathered}\bigl\|\mathcal I\bigl(N,(B^\gamma_F(d_v))_v;s'\bigr)\bigr\|^2=\|\Phi_B(\gamma;N,s')\|^2=\int\Bigl(2a^2+2a\sum_tb_t+\sum_tb_t^2\Bigr)dm_B,\\ a=\gamma^0_N,\ b_t=\gamma^t_{N,s'} .\end{gathered}
\]
Let
\[
 \mu\in[1,p),\qquad \omega=\gamma(\mu)/\mu,\qquad \delta=\delta_N(\omega),\qquad c=c_N(\omega).
\]
$b_{N,s',t}(\omega)=\delta\,[t=\beta_{N,\omega}(s')]$ $(t\in\mathsf P)$; so $\sum_tb_t(\mu)=\mu\delta$, $\sum_tb_t(\mu)^2=\mu^2\delta^2$, $a(\mu)=\mu c$, and, as in the proof of Corollary~\ref{wl:cor:norm}, $2c+\delta=|N|\omega$ (definition of $c_N$), so the integrand equals
\[
 \mu^2\bigl(2c^2+2c\delta+\delta^2\bigr)=\tfrac12\mu^2\bigl((2c+\delta)^2+\delta^2\bigr)=\tfrac12\mu^2\bigl(|N|^2\omega^2+\delta^2\bigr)=Q_N\bigl(\mu,\gamma(\mu)\bigr).
\]
As $m_B$ is carried by $[1,p)$, this is the assertion.
\end{proof}

\section{The existence of weight families: reduction to four steps}\label{td:ss:exist}
\sectionopening{We reduce the existence of weight families stated in \S\ref{wf:sss:exist} (Proposition~\ref{wf:inp:exist}) to four statements: the extension of a system by a weak equivariant map to a system lying in a closed family of pairwise split systems (Proposition~\ref{td:inp:ext}, proved in \S\ref{tm:sss:ext} from Propositions~\ref{tm:inp:finite} and~\ref{tm:inp:wlimit}), the passage from such a family to a chain (Proposition~\ref{td:inp:dchain}, proved in \S\ref{te:sss:order}, \S\ref{tf:sss:crit} and \S\ref{td:sss:proof} from the midpoint inequalities of \S\ref{tg:sss:ineq} and the improvement of the order in \S\ref{tg:sss:improve}--\S\ref{tj:sss:step}), the passage from a chain to a weight family (Proposition~\ref{td:inp:chain}, proved in \S\ref{tk:sss:chain}), and the descent of a weight family along a weak equivariant map to a chain on an extension by a morphism (Proposition~\ref{td:inp:desc}, proved in \S\ref{tm:sss:desc} from Proposition~\ref{tm:inp:step} and Propositions~\ref{tm:inp:transfer}, \ref{tm:inp:target}). We define weak equivariant maps, the order $\preceq$ of systems and chains (\S\ref{td:sss:defs}), we prove that weight families descend along injective equivariant morphisms (Lemma~\ref{td:lem:pull}, \S\ref{td:sss:pull}), from the generation of weight families (Proposition~\ref{gn:prop:FH}), and we prove the calculus of the order $\preceq$ needed for chains (\S\ref{te:sss:order}, \S\ref{tf:sss:crit}). We use the line-hyperplane systems and weight families of Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}, the energies and the energy condition of Definition~\ref{sp:def:energy}, the transport along morphisms of Lemma~\ref{sp:lem:push}, the points of \S\ref{rp:sss:points}, the opposite and split points of \S\ref{gm:sss:model}, and Lemmas~\ref{mp:lem:interp}, \ref{rp:lem:inner}, \ref{wf:lem:trans}. Throughout, $K=\overline\F_p$ and $G_p$-spaces are as in \S\ref{sp:ss:split}; ``system'' means line-hyperplane system.}

\subsection{Weak equivariant maps and chains}\label{td:sss:defs}
Using the notation of \S\ref{c0:sss:length}, we define weak equivariant maps between $G_p$-spaces and the systems they carry, the order $\preceq$ of systems and the chains of a system.

For a filtered space $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over $K$, finite $\iota,\kappa$, $A\in\mathcal D(\iota)$ and $A'\in\mathcal D(\kappa)$, put $A\times A'=\mathrm{pr}_\iota^{-1}A\cap\mathrm{pr}_\kappa^{-1}A'\in\mathcal D(\iota\sqcup\kappa)$, with the coordinate projections $\mathrm{pr}_\iota:W^{\iota\sqcup\kappa}\to W^\iota$, $\mathrm{pr}_\kappa:W^{\iota\sqcup\kappa}\to W^\kappa$ (Definition~\ref{c0:def:lencat}, (C1)).

\begin{definition}\label{td:def:weak}
Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ and $\mathcal M'=(W',\mathcal D',\operatorname{rel}')$ be $G_p$-spaces, with normalized lengths $\lambda,\lambda'$.
\begin{enumerate}
\item A \emph{weak equivariant map} $d:\mathcal M\rightsquigarrow\mathcal M'$ is a family of maps $d=d_\iota:\mathcal D(\iota)\to\mathcal D'(\iota)$ ($\iota$ finite) such that for finite $\iota,\kappa$, $A,B\in\mathcal D(\iota)$, $A'\in\mathcal D(\kappa)$, $B'\in\mathcal D(\kappa)$, $t\in K^{\kappa\times\iota}$ and $g\in G_p$:
\begin{enumerate}
\item[(V1)] $A\subseteq B\Rightarrow d(A)\subseteq d(B)$, $\lambda'(d(A))=\lambda(A)$ and $d(W^\iota)=W'^\iota$;
\item[(V2)] $t\,d(A)\subseteq d(tA)$ and $d(t^{-1}B')\subseteq t^{-1}d(B')$;
\item[(V3)] $d(A\times A')=d(A)\times d(A')$;
\item[(V4)] $d(gA)=g\,d(A)$.
\end{enumerate}
\item For a weak equivariant map $d$ and a point $x$ of $\mathcal M$, $d_*x$ is the family $(d_*x)_{\ge a}=d(x_{\ge a})$ ($a\in\R$) in the lattice of $\mathcal M'$.
\item Let $X$ be a system on $\mathcal M$ and $X'$ a system on $\mathcal M'$. The map $d$ \emph{carries} $X$ to $X'$ if
\[
 X'_F(e_0)=d_*X_F(e_0),\qquad X'_H(e^*_0)=d_*X_H(e^*_0).
\]
\end{enumerate}
\end{definition}

A morphism $\psi:\mathcal M\to\mathcal M'$ of filtered spaces preserving normalized length with $\psi(gA)=g\,\psi(A)$ for all $g$, finite $\iota$ and $A\in\mathcal D(\iota)$ is a weak equivariant map: it preserves $\cap$, hence inclusions, and images and preimages under matrices (Definition~\ref{c0:def:filtered}(3)), so (V1), (V2), (V4) hold, and (V3) holds since $\psi$ commutes with preimages under $\mathrm{pr}_\iota$, $\mathrm{pr}_\kappa$ and with $\cap$.

For such $\psi$, $\psi_*$ is the map on points of Lemma~\ref{sp:lem:push}, and $\psi$ carries $X$ to $\psi_*X$. In this section an \emph{equivariant morphism} $\psi:\mathcal M\to\mathcal M'$ of $G_p$-spaces is always such a morphism: a morphism of filtered spaces preserving normalized length with $\psi(gA)=g\,\psi(A)$; in particular the morphisms of an extension (Definition~\ref{tm:def:square}(3)) preserve normalized length.

\begin{lemma}\label{td:lem:weak}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map and $x$ a point of $\mathcal M$. Then $d(0)=0$, $d_*x$ is a point of $\mathcal M'$, $\operatorname{law}(d_*x)=\operatorname{law}(x)$ and $\|d_*x\|=\|x\|$.
\end{lemma}

\begin{proof}
By (V1), $\lambda'(d(0))=\lambda(0)=0=\lambda'(0)$ and $0\subseteq d(0)$, so $d(0)=0$ by Lemma~\ref{c0:lem:lambda}(3). The proof of Lemma~\ref{c0:lem:induced} uses of $\varphi$ only that it is monotone, preserves normalized length and fixes $0$ and $W$; by (V1) and $d(0)=0$ it applies to $d$, so $d_*x$ is a filtration with $\lambda'((d_*x)_{\ge a})=\lambda(x_{\ge a})$ for all $a$.

Hence $\operatorname{law}(d_*x)([a,\infty))=\lambda'((d_*x)_{\ge a})=\lambda(x_{\ge a})=\operatorname{law}(x)([a,\infty))$ for all $a$ (law as in Definition~\ref{rp:def:points}; it exists for every filtration by the paragraph after that definition); so the laws coincide, and $d_*x$ is a point, since its law has a finite second moment (layer cake formula, same paragraph); and $\|d_*x\|^2=\int u^2\,d\operatorname{law}(x)=\|x\|^2$ by Lemma~\ref{rp:lem:metric}(5).
\end{proof}

\begin{lemma}\label{td:lem:scale}
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $c\ge0$. Then $c\cdot X$ is a system, $(c\cdot X)^\circ(s)=c\cdot X^\circ(s)$ for $s\in\mathbb P^1(\F_p)$, and $c\cdot(c'\cdot X)=(cc')\cdot X$ for $c'\ge0$.
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{ex:lem:basic}(1), which uses only Definition~\ref{rp:def:points}, ($\Phi$1) and the midpoints of Proposition~\ref{rp:prop:points}(1), $c\cdot(x\boxplus y)=c\cdot x\boxplus c\cdot y$ and $c\cdot(c'\cdot y)=(cc')\cdot y$ for points $x,y$. (X1): $g\cdot(c\cdot y)=c\cdot(g\cdot y)$ (Lemma~\ref{rp:lem:inner}(6)). (X2) is clear. (X3): $\operatorname{law}(c\cdot y)$ is the image of $\operatorname{law}(y)$ under $u\mapsto cu$ (\S\ref{rp:sss:points}), so
\[
 \overline{c\cdot X_F(e_0)}=c\,\overline{X_F(e_0)}=0,\qquad c\cdot X_F(e_0)\boxplus c\cdot X_H(e^*_0)=c\cdot0=0.
\]
(X4): $\langle c\cdot x,c\cdot y\rangle=c^2\langle x,y\rangle$ (Lemma~\ref{rp:lem:inner}(1)). (X5): apply $c\cdot$ to (X5) for $X$. The midpoints: $c\cdot(\frac12\cdot(x\boxplus y))=\frac12\cdot(c\cdot x\boxplus c\cdot y)$.
\end{proof}

\begin{definition}\label{td:def:chain}
Let $X,Y,Z,U$ be systems on a $G_p$-space $\mathcal M$.
\begin{enumerate}
\item $Y$ and $U$ \emph{sum to} $Z$ if $Y$ is split by $U$ and
\[
 Z_F(e_0)=Y_F(e_0)\boxplus U_F(e_0),\qquad Z_H(e^*_0)=Y_H(e^*_0)\boxplus U_H(e^*_0).
\]
We write $Y\preceq Z$ if there is a system $U$ such that $Y$ and $U$ sum to $Z$.
\item A \emph{chain} for $X$ is a dense set $\Lambda\subseteq[0,\infty)$ with a system $P(l)$ on $\mathcal M$ for every $l\in\Lambda$ such that for $l,l'\in\Lambda$:
\begin{enumerate}
\item[(Ch1)] $(l\cdot X,P(l))$ satisfies the energy condition (Definition~\ref{sp:def:energy}(2));
\item[(Ch2)] $X$ is split by $P(l)$, and $P(l)$ is split by $P(l')$;
\item[(Ch3)] if $0<l<l'<pl$, then $P(l)\preceq P(l')$ and $P(l')\preceq p\cdot P(l)$.
\end{enumerate}
\item A \emph{closed family} for $X$ is a set $\mathcal F$ of systems on $\mathcal M$ with $X\in\mathcal F$ such that for $Y,Z\in\mathcal F$:
\begin{enumerate}
\item[(F1)] $Y$ is split by $Z$;
\item[(F2)] for rational $s,t\ge0$ there is $U\in\mathcal F$ such that $s\cdot Y$ and $t\cdot Z$ sum to $U$;
\item[(F3)] there is $P\in\mathcal F$ such that $(Y,P)$ satisfies the energy condition.
\end{enumerate}
\end{enumerate}
\end{definition}

By Lemma~\ref{td:lem:scale}, $l\cdot X$ and $p\cdot P(l)$ are systems, so (Ch1) and (Ch3) are meaningful. By Lemma~\ref{wf:lem:trans}(2), the systems $Z$ in (1) and $U$ in (F2) are determined by their points at $e_0$ and $e^*_0$.

\subsection{Descent of weight families along morphisms}\label{td:sss:pull}
Using the notation of \S\ref{sp:ss:split}, we prove that a weight family on the image of a system under an equivariant morphism preserving normalized length comes from a weight family on the system.

\begin{lemma}\label{td:lem:pull}
Let $\mathcal M$, $\mathcal T$ be $G_p$-spaces, $i:\mathcal M\to\mathcal T$ a morphism of filtered spaces preserving normalized length with $i(gA)=g\,i(A)$ for $g\in G_p$, finite $\iota$ and $A\in\mathcal D(\iota)$, and $X$ a system on $\mathcal M$. If $i_*X$ has a weight family $(Y^\gamma,m)$, then $X$ has a weight family $(Z^\gamma,m)$ with $i_*Z^\gamma=Y^\gamma$ for every weight function $\gamma$.
\end{lemma}

\begin{proof}
By Lemma~\ref{sp:lem:push}(1), $i_*X$ is a system on $\mathcal T$. By Lemma~\ref{mp:lem:interp}(1), $i_*$ is an injective isometry commuting with $\boxplus$, $t\cdot$ and $0$, preserving $\langle\cdot,\cdot\rangle$ and laws; we use this without comment. Let $\mathcal K=\{i_*x:\ x\in\mathcal P(\mathcal M)\}$.

\emph{$\mathcal K$ is interpolation closed}, in the sense of \S\ref{gn:sss:gen} (before Proposition~\ref{gn:prop:gen}). $\mathcal P(\mathcal M)$ is complete (Lemma~\ref{rp:lem:densecomplete}(2)), so its isometric image $\mathcal K$ is complete, hence closed in $\mathcal P(\mathcal T)$. It is closed under $t\cdot$ and $\boxplus$.

Let $u_v=i_*w_v\in\mathcal K$ ($v\in\mathbb P^1(\F_p)$) and $s\in\mathbb P^1(\F_p)$. By Proposition~\ref{gm:prop:satproj}(2), $\mathcal I(\mathbb P^1(\F_p),u;s)$ exists; by Lemma~\ref{mp:lem:interp}(3), $\mathcal I(\mathbb P^1(\F_p),w;s)$ exists and
\[
 \mathcal I(\mathbb P^1(\F_p),u;s)=i_*\mathcal I(\mathbb P^1(\F_p),w;s)\in\mathcal K .
\]

\emph{The points.} $(i_*X)_F(d)=i_*X_F(d)\in\mathcal K$ and $(i_*X)_H(\varphi)=i_*X_H(\varphi)\in\mathcal K$ for $0\ne d\in V$ and finite $\varphi$. Proposition~\ref{gn:prop:FH}, applied to $(Y^\gamma,m)$ on $i_*X$, gives $Y^\gamma_F(d),Y^\gamma_H(\varphi)\in\mathcal K$. By injectivity there are unique points $Z^\gamma_F(d)$, $Z^\gamma_H(\varphi)$ of $\mathcal M$ with
\[
 i_*Z^\gamma_F(d)=Y^\gamma_F(d),\qquad i_*Z^\gamma_H(\varphi)=Y^\gamma_H(\varphi).
\]

\emph{$Z^\gamma$ is a system.} (X1): by Lemma~\ref{sp:lem:push}(1) and (X1) for $Y^\gamma$,
\[
 i_*\bigl(g\cdot Z^\gamma_F(d)\bigr)=g\cdot Y^\gamma_F(d)=Y^\gamma_F(gd)=i_*Z^\gamma_F(gd),
\]
so $g\cdot Z^\gamma_F(d)=Z^\gamma_F(gd)$; likewise $g\cdot Z^\gamma_H(\varphi)=Z^\gamma_H(\varphi\circ g^{-1})$. (X2): $i_*Z^\gamma_F(cd)=Y^\gamma_F(cd)=Y^\gamma_F(d)=i_*Z^\gamma_F(d)$, and likewise for $Z^\gamma_H$. (X3): $\operatorname{law}(Z^\gamma_F(e_0))=\operatorname{law}(Y^\gamma_F(e_0))$ has mean $0$, and
\[
 i_*(Z^\gamma_F(e_0)\boxplus Z^\gamma_H(e^*_0))=Y^\gamma_F(e_0)\boxplus Y^\gamma_H(e^*_0)=0=i_*0.
\]
 (X4): the three pairings equal those of $Y^\gamma$, which vanish. (X5): $i_*$ maps the two sides of each identity of (X5) for $Z^\gamma$ to the two sides of the identity for $Y^\gamma$; injectivity gives (X5). Hence $Z^\gamma$ is a system on $\mathcal M$ and $i_*Z^\gamma=Y^\gamma$.

\emph{$(Z^\gamma,m)$ is a weight family on $X$.} $m$ is finite with $m(\R\smallsetminus[1,p))=0$. (W1): by Lemma~\ref{sp:lem:push}(2), $Z^\gamma$ is split by $Z^{\gamma'}$ since $Y^\gamma$ is split by $Y^{\gamma'}$; and $i_*Z^{\gamma+\gamma'}_F(e_0)=Y^\gamma_F(e_0)\boxplus Y^{\gamma'}_F(e_0)=i_*(Z^\gamma_F(e_0)\boxplus Z^{\gamma'}_F(e_0))$, likewise at $e^*_0$. (W2): $i_*Z^{c\gamma}_F(e_0)=c\cdot Y^\gamma_F(e_0)=i_*(c\cdot Z^\gamma_F(e_0))$, likewise at $e^*_0$. (W3): $\langle Z^\gamma_F(e_0),Z^{\gamma'}_F(e_0)\rangle=\langle Y^\gamma_F(e_0),Y^{\gamma'}_F(e_0)\rangle=\int\gamma\gamma'\,dm$. (W4): $i_*Z^1_F(e_0)=(i_*X)_F(e_0)=i_*X_F(e_0)$ and $i_*Z^1_H(e^*_0)=i_*X_H(e^*_0)$. (W5): if $\gamma=\max(\mu,0)\mathbb 1_J$, then $Y^\gamma=i_*Z^\gamma$ is extremal, so $Z^\gamma$ is extremal by Lemma~\ref{sp:lem:push}(3).
\end{proof}

\subsection{The order of systems}\label{te:sss:order}
We prove the elementary properties of splitting, sums and the order $\preceq$ of Definition~\ref{td:def:chain}(1) (Lemmas~\ref{te:lem:split}, \ref{te:lem:order}), we prove that the pairings of the points of split systems at $e_0$, $e_1$ vanish (Lemma~\ref{tf:lem:cross}) and that sums of split systems exist (Proposition~\ref{te:inp:box}), we state two comparison statements for the energy condition of Definition~\ref{sp:def:energy}(2) (Proposition~\ref{te:inp:cmp}, proved in \S\ref{tf:sss:crit}, and Proposition~\ref{te:inp:improve}, proved in \S\ref{tg:sss:improve}), and we compare the systems of the energy condition at two levels (Lemma~\ref{te:lem:levels}).

We use Lemma~\ref{gm:lem:split} (opposite points), Lemma~\ref{gm:lem:assoc} (associativity), Lemmas~\ref{rp:lem:metric}, \ref{rp:lem:inner} and~\ref{td:lem:scale}.

For a system $X$ on a $G_p$-space $\mathcal M$ we write
\[
 x_0=X_F(e_0),\quad x'_0=X_H(e^*_0),\quad x_1=X_F(e_1),\quad x'_1=X_H(e^*_1),
\]
and likewise $y_i,y'_i$ for $Y$, $u_i,u'_i$ for $U$, and so on. A point is split by $(n,n')$ if and only if it is split by $(n',n)$ (\S\ref{gm:sss:model}). Let $\sigma\in G_p$ be given by $\sigma e_0=e_1$, $\sigma e_1=e_0$, $\sigma e_l=e_l$ ($l\ge2$). Then $e^*_0\circ\sigma^{-1}=e^*_1$ and $e^*_1\circ\sigma^{-1}=e^*_0$, and (X1) gives
\begin{equation}\label{te:eq:swap}
 \sigma\cdot x_0=x_1,\qquad\sigma\cdot x'_0=x'_1,\qquad\sigma\cdot x_1=x_0,\qquad\sigma\cdot x'_1=x'_0 .
\end{equation}
The action of an element $g\in G_p$ is an automorphism of $\mathcal M$ preserving normalized length; so $g\cdot$ is an isometry of the points commuting with $\boxplus$ and $t\cdot$ and fixing $0$ (Lemma~\ref{rp:lem:inner}(6)), it preserves $\|\cdot\|$ and $\langle\cdot,\cdot\rangle$ (Lemma~\ref{rp:lem:metric}(5)), and it preserves opposite pairs and splitting (Lemma~\ref{gm:lem:split}(6)). By (X3), $(x_0,x'_0)$ is opposite, and by \eqref{te:eq:swap} so is $(x_1,x'_1)$.

\begin{lemma}\label{te:lem:split}
Let $X,Y$ be systems on a $G_p$-space $\mathcal M$ and $s,t\ge0$.
\begin{enumerate}
\item $\langle x_1,x'_0\rangle=0$, the points $x_1,x'_1$ are split by $(x_0,x'_0)$, and $X$ is split by $X$.
\item If $(n,n')$, $(m,m')$ are opposite pairs and $m,m'$ are split by $(n,n')$, then $n,n'$ are split by $(m,m')$.
\item If $X$ is split by $Y$, then $Y$ is split by $X$, and $x_1,x'_1$ are split by $(y_1,y'_1)$.
\item If $X$ is split by $Y$, then $s\cdot X$ is split by $t\cdot Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{te:eq:swap} and (X4), $\langle x_1,x'_0\rangle=\langle\sigma\cdot x_0,\sigma\cdot x'_1\rangle=\langle x_0,x'_1\rangle=0$. The points $x_0,x'_0$ are split by $(x_0,x'_0)$ (Lemma~\ref{gm:lem:split}(3)). By (X4), the first assertion and Lemma~\ref{rp:lem:inner}(1),
\[
 \langle x_1,x_0\rangle+\langle x_1,x'_0\rangle=0,\qquad\langle x'_1,x_0\rangle+\langle x'_1,x'_0\rangle=0,
\]
so $x_1,x'_1$ are split by $(x_0,x'_0)$ (Lemma~\ref{gm:lem:split}(2)).

(2) By Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{rp:lem:inner}(1),
\[
 0=\bigl(\langle m,n\rangle+\langle m,n'\rangle\bigr)+\bigl(\langle m',n\rangle+\langle m',n'\rangle\bigr)=\bigl(\langle n,m\rangle+\langle n,m'\rangle\bigr)+\bigl(\langle n',m\rangle+\langle n',m'\rangle\bigr),
\]
and both brackets on the right are $\le0$ (Lemma~\ref{gm:lem:split}(2)); so both vanish, and $n,n'$ are split by $(m,m')$.

(3) By (2) for $(n,n')=(y_0,y'_0)$, $(m,m')=(x_0,x'_0)$, the points $y_0,y'_0$ are split by $(x_0,x'_0)$. Applying $\sigma$ to the splitting of $x_1,x'_1$ and of $x_0,x'_0$ by $(y_0,y'_0)$ gives, by \eqref{te:eq:swap}, that $x_0,x'_0$ and $x_1,x'_1$ are split by $(y_1,y'_1)$; by (2) for $(n,n')=(y_1,y'_1)$, $(m,m')=(x_0,x'_0)$, the points $y_1,y'_1$ are split by $(x_0,x'_0)$.

(4) Let $z$ be split by an opposite pair $(n,n')$. Then $s\cdot z$ is split by $(n,n')$ (Lemma~\ref{gm:lem:split}(3)); $t\cdot n\boxplus t\cdot n'=t\cdot(n\boxplus n')=0$ (proof of Lemma~\ref{td:lem:scale}); and $\langle s\cdot z,t\cdot n\rangle+\langle s\cdot z,t\cdot n'\rangle=t\bigl(\langle s\cdot z,n\rangle+\langle s\cdot z,n'\rangle\bigr)=0$ (Lemma~\ref{rp:lem:inner}(1)), so $s\cdot z$ is split by $(t\cdot n,t\cdot n')$ (Lemma~\ref{gm:lem:split}(2)). Apply this to $z=x_0,x'_0,x_1,x'_1$ and $(n,n')=(y_0,y'_0)$.
\end{proof}

\begin{lemma}\label{tf:lem:bil}
Let $(n,n')$ and $(m,m')$ be opposite pairs of points of a filtered space, and $z,x,y$ points.
\begin{enumerate}
\item If $z,x$ are split by $(m,m')$, then $\langle z,x\boxplus m\rangle=\langle z,x\rangle+\langle z,m\rangle$.
\item Assume that $n$ is split by $(m,m')$ and that $x,y$ are split by $(n,n')$ and by $(m,m')$. Then
\[
 \langle n\boxplus m,x\boxplus y\rangle=\langle n,x\rangle+\langle n,y\rangle+\langle m,x\rangle+\langle m,y\rangle,\qquad (n\boxplus m)\boxplus(x\boxplus y)=(n\boxplus x)\boxplus(m\boxplus y).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{gm:lem:split}(4), $(x\boxplus m)\boxplus m'=x$; by Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{gm:lem:split}(2) for $z$,
\[
 \langle z,x\rangle\ge\langle z,x\boxplus m\rangle+\langle z,m'\rangle=\langle z,x\boxplus m\rangle-\langle z,m\rangle,\qquad\langle z,x\boxplus m\rangle\ge\langle z,x\rangle+\langle z,m\rangle .
\]

(2) By Lemma~\ref{gm:lem:split}(3), $x\boxplus y$ is split by $(m,m')$. By (1) for $(z,x)=(x\boxplus y,n)$, Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{gm:lem:split}(3) for the pairs $(n,n')$ and $(m,m')$,
\[
 \langle n\boxplus m,x\boxplus y\rangle=\langle x\boxplus y,n\rangle+\langle x\boxplus y,m\rangle=\langle n,x\rangle+\langle n,y\rangle+\langle m,x\rangle+\langle m,y\rangle .
\]
For the second identity, Lemma~\ref{gm:lem:split}(3) gives that $x\boxplus n$ and $x\boxplus y$ are split by $(m,m')$. By Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:assoc} for the pair $(m,m')$ (with $(u,P)=(x\boxplus n,y)$ and $(u,P)=(x\boxplus y,n)$) and for the pair $(n,n')$ (with $(u,P)=(y,x)$),
\[
 (n\boxplus x)\boxplus(m\boxplus y)=(x\boxplus n)\boxplus(y\boxplus m)=\bigl((x\boxplus n)\boxplus y\bigr)\boxplus m=\bigl(y\boxplus(x\boxplus n)\bigr)\boxplus m=\bigl((x\boxplus y)\boxplus n\bigr)\boxplus m
\]
\[
 =(x\boxplus y)\boxplus(n\boxplus m)=(n\boxplus m)\boxplus(x\boxplus y). \qedhere
\]
\end{proof}

For a system $X$ and $l\in\N$ put $x_l=X_F(e_l)$ and $x'_l=X_H(e^*_l)$, in accordance with the notation $x_0,x'_0,x_1,x'_1$ above. For a permutation $\pi$ of $\N$ fixing all but finitely many elements, let $g_\pi\in G_p$ be given by $g_\pi e_l=e_{\pi(l)}$; then $e^*_l\circ g_\pi^{-1}=e^*_{\pi(l)}$, and (X1) gives
\begin{equation}\label{tf:eq:perm}
 g_\pi\cdot x_l=x_{\pi(l)},\qquad g_\pi\cdot x'_l=x'_{\pi(l)}\qquad(l\in\N).
\end{equation}

\begin{lemma}\label{tf:lem:cross}
Let $X,Y$ be systems on a $G_p$-space $\mathcal M$.
\begin{enumerate}
\item For $k\ne l$ in $\N$: $x_k,x'_k$ are opposite, $\|x_k\|=\|x'_k\|=\|x_0\|$, the points $x_l,x'_l$ are split by $(x_k,x'_k)$, and $\langle x_k,x_l\rangle=\langle x'_k,x'_l\rangle=0$.
\item For $n\ge1$ the points $T_n=\boxplus_{1\le l\le n}x_l=x_1\boxplus(x_2\boxplus(\cdots\boxplus(x_n\boxplus0)))$ and $T'_n=\boxplus_{1\le l\le n}x'_l$ satisfy $\|T_n\|^2=\|T'_n\|^2=n\|x_0\|^2$.
\item For $\xi\in\{y_0,y'_0\}$: $\langle x_1,\xi\rangle\le0$ and $\langle x'_1,\xi\rangle\le0$.
\item If $X$ is split by $Y$, then
\[
 \langle x_1,y_0\rangle=\langle x_1,y'_0\rangle=\langle x'_1,y_0\rangle=\langle x'_1,y'_0\rangle=0,\qquad\langle x_0,y_1\rangle=\langle x_0,y'_1\rangle=\langle x'_0,y_1\rangle=\langle x'_0,y'_1\rangle=0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\pi$ be a permutation of $\N$ with $\pi(0)=k$, $\pi(1)=l$, fixing all but finitely many elements. By (X3), Lemma~\ref{te:lem:split}(1) and (X4), $(x_0,x'_0)$ is opposite, $x_1,x'_1$ are split by $(x_0,x'_0)$, and $\langle x_0,x_1\rangle=\langle x'_0,x'_1\rangle=0$.

Apply $g_\pi$, which preserves $\boxplus$, $0$, $\|\cdot\|$, $\langle\cdot,\cdot\rangle$ and splitting (\S\ref{te:sss:order}), and use \eqref{tf:eq:perm}. Finally $\|x'_k\|=\|x_k\|=\|g_\pi\cdot x_0\|=\|x_0\|$ by Lemma~\ref{gm:lem:split}(1).

(2) Put $T_{n,n+1}=0$ and $T_{n,j}=x_j\boxplus T_{n,j+1}$ for $1\le j\le n$, so $T_n=T_{n,1}$. We show by descending induction on $j$ that for $k<j$ the point $T_{n,j}$ is split by $(x_k,x'_k)$ with $\langle x_k,T_{n,j}\rangle=0$, and that $\|T_{n,j}\|^2=(n+1-j)\|x_0\|^2$. For $j=n+1$ this holds by Lemma~\ref{gm:lem:split}(3).

Let $j\le n$ and $k<j$. By (1) and the induction hypothesis, $x_j$ and $T_{n,j+1}$ are split by $(x_k,x'_k)$; by Lemma~\ref{gm:lem:split}(3) and (1), $T_{n,j}$ is split by $(x_k,x'_k)$ and $\langle x_k,T_{n,j}\rangle=\langle x_k,x_j\rangle+\langle x_k,T_{n,j+1}\rangle=0$. By Lemma~\ref{rp:lem:inner}(3), (1) and the induction hypothesis for $k=j$,
\[
 \|T_{n,j}\|^2=\|x_j\|^2+\|T_{n,j+1}\|^2+2\langle x_j,T_{n,j+1}\rangle=\|x_0\|^2+(n-j)\|x_0\|^2 .
\]
The same argument with $x'_l$ in place of $x_l$ (Lemma~\ref{gm:lem:split}(3) for $n'$ in the pair $(x_k,x'_k)$, and $\langle x'_k,x'_l\rangle=0$, $\|x'_l\|=\|x_0\|$) gives $\|T'_n\|^2=n\|x_0\|^2$.

(3) For $l\ge1$ let $\pi_l$ be the transposition of $1$ and $l$ (the identity if $l=1$). Then $\pi_l(0)=0$, so $g_{\pi_l}\cdot\xi=\xi$ by \eqref{tf:eq:perm} for $Y$, and $g_{\pi_l}\cdot x_1=x_l$, $g_{\pi_l}\cdot x'_1=x'_l$; hence $\langle x_l,\xi\rangle=\langle x_1,\xi\rangle$ and $\langle x'_l,\xi\rangle=\langle x'_1,\xi\rangle$. For points $u,v$, Lemma~\ref{rp:lem:metric}(3),(5) gives $\operatorname{dist}(u,v)\ge|\|u\|-\|v\||$, hence
\[
 \langle u,v\rangle=\tfrac12\bigl(\|u\|^2+\|v\|^2-\operatorname{dist}(u,v)^2\bigr)\le\|u\|\,\|v\| .
\]
By Lemma~\ref{rp:lem:inner}(1),(3) and induction on the number of terms, and by (2), for $n\ge1$
\[
 n\langle x_1,\xi\rangle=\sum_{l=1}^n\langle\xi,x_l\rangle\le\langle\xi,T_n\rangle\le\|\xi\|\,\|T_n\|=\sqrt n\,\|\xi\|\,\|x_0\| .
\]
So $\langle x_1,\xi\rangle\le n^{-1/2}\|\xi\|\|x_0\|$ for all $n\ge1$, and $\langle x_1,\xi\rangle\le0$. The same argument with $x'_l$, $T'_n$ gives $\langle x'_1,\xi\rangle\le0$.

(4) As $x_1$ and $x'_1$ are split by $(y_0,y'_0)$, Lemma~\ref{gm:lem:split}(2) gives $\langle x_1,y_0\rangle+\langle x_1,y'_0\rangle=0$ and $\langle x'_1,y_0\rangle+\langle x'_1,y'_0\rangle=0$; by (3) all four terms vanish.

By \eqref{te:eq:swap} for $X$ and $Y$, $\langle x_0,y_1\rangle=\langle\sigma\cdot x_1,\sigma\cdot y_0\rangle=\langle x_1,y_0\rangle=0$, and likewise $\langle x_0,y'_1\rangle=\langle x_1,y'_0\rangle$, $\langle x'_0,y_1\rangle=\langle x'_1,y_0\rangle$, $\langle x'_0,y'_1\rangle=\langle x'_1,y'_0\rangle$.
\end{proof}

\begin{proposition}[Sums of split systems]\label{te:inp:box}
Let $X,Y$ be systems on a $G_p$-space $\mathcal M$ such that $X$ is split by $Y$. There is a system $B$ on $\mathcal M$ with
\[
 B_F(d)=X_F(d)\boxplus Y_F(d),\qquad B_H(\varphi)=X_H(\varphi)\boxplus Y_H(\varphi)\qquad(0\ne d\in V,\ \varphi\text{ finite}).
\]
\end{proposition}

\begin{proof}
Define $B$ by these points; we verify (X1)--(X5). By Lemma~\ref{te:lem:split}(1),(3), $X$ is split by $X$ and by $Y$, and $Y$ is split by $X$ and by $Y$; so each of $x_0,x'_0,x_1,x'_1,y_0,y'_0,y_1,y'_1$ is split by $(x_0,x'_0)$ and by $(y_0,y'_0)$, and $(x_0,x'_0)$, $(y_0,y'_0)$ are opposite (X3).

(X1), (X2): $g\cdot(u\boxplus v)=g\cdot u\boxplus g\cdot v$ (\S\ref{te:sss:order}), and (X1), (X2) for $X$ and $Y$.

(X3): $\overline{x_0\boxplus y_0}=\bar x_0+\bar y_0=0$ (proof of Lemma~\ref{gm:lem:split}(2)). By Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:assoc} for the pair $(y'_0,y_0)$ with $(u,P)=(x_0\boxplus y_0,x'_0)$ and for the pair $(y_0,y'_0)$ with $(u,P)=(x'_0,x_0)$ (all four points are split by $(y_0,y'_0)$, Lemma~\ref{gm:lem:split}(3)),
\[
 (x_0\boxplus y_0)\boxplus(x'_0\boxplus y'_0)=\bigl(x'_0\boxplus(x_0\boxplus y_0)\bigr)\boxplus y'_0=\bigl((x'_0\boxplus x_0)\boxplus y_0\bigr)\boxplus y'_0=(0\boxplus y_0)\boxplus y'_0=y_0\boxplus y'_0=0 .
\]
So $B_F(e_0)$, $B_H(e^*_0)$ are opposite.

(X4): Lemma~\ref{tf:lem:bil}(2) applies to the pairs $(n,n')=(x_0,x'_0)$, $(m,m')=(y_0,y'_0)$ and to $(n,n')=(x'_0,x_0)$, $(m,m')=(y'_0,y_0)$, with $x\in\{x_1,x'_1\}$, $y\in\{y_1,y'_1\}$. With (X4) for $X$ and $Y$, Lemma~\ref{tf:lem:cross}(4) and Lemma~\ref{rp:lem:inner}(1),
\[
 \langle x_0\boxplus y_0,x_1\boxplus y_1\rangle=\langle x_0,x_1\rangle+\langle x_0,y_1\rangle+\langle y_0,x_1\rangle+\langle y_0,y_1\rangle=0,
\]
\[
 \langle x_0\boxplus y_0,x'_1\boxplus y'_1\rangle=\langle x_0,x'_1\rangle+\langle x_0,y'_1\rangle+\langle y_0,x'_1\rangle+\langle y_0,y'_1\rangle=0,
\]
\[
 \langle x'_0\boxplus y'_0,x'_1\boxplus y'_1\rangle=\langle x'_0,x'_1\rangle+\langle x'_0,y'_1\rangle+\langle y'_0,x'_1\rangle+\langle y'_0,y'_1\rangle=0 .
\]

(X5): Let $\tau,\rho\in G_p$ be given by $\tau e_0=e_0+e_1$, $\rho e_0=e_0$, $\rho e_1=e_1-e_0$, and $\tau e_l=e_l$ ($l\ge1$), $\rho e_l=e_l$ ($l\ge2$). Then
\[
 e^*_0\circ\tau^{-1}=e^*_0,\qquad e^*_0\circ\rho^{-1}=e^*_0+e^*_1,\qquad e^*_1\circ\rho^{-1}=e^*_1,
\]
so by (X1) $\tau\cdot u_0=U_F(e_0+e_1)$, $\tau\cdot u_1=u_1$, $\rho\cdot u'_0=U_H(e^*_0+e^*_1)$, $\rho\cdot u'_1=u'_1$ for $U\in\{X,Y\}$. Lemma~\ref{tf:lem:bil}(2) for the pairs $(x_0,x'_0)$, $(y_0,y'_0)$ and $(x,y)=(x_1,y_1)$, and for the pairs $(x'_0,x_0)$, $(y'_0,y_0)$ and $(x,y)=(x'_1,y'_1)$ gives
\[
 (x_0\boxplus y_0)\boxplus(x_1\boxplus y_1)=(x_0\boxplus x_1)\boxplus(y_0\boxplus y_1),\qquad(x'_0\boxplus y'_0)\boxplus(x'_1\boxplus y'_1)=(x'_0\boxplus x'_1)\boxplus(y'_0\boxplus y'_1).
\]
Apply $\tau$ to the first and $\rho$ to the second identity; by (X5) for $X$ and $Y$,
\[
 \begin{aligned}
 B_F(e_0+e_1)\boxplus B_F(e_1)&=\bigl(X_F(e_0+e_1)\boxplus x_1\bigr)\boxplus\bigl(Y_F(e_0+e_1)\boxplus y_1\bigr)\\
 &=(x_0\boxplus x_1)\boxplus(y_0\boxplus y_1)=B_F(e_0)\boxplus B_F(e_1),\\
 B_H(e^*_0+e^*_1)\boxplus B_H(e^*_1)&=\bigl(X_H(e^*_0+e^*_1)\boxplus x'_1\bigr)\boxplus\bigl(Y_H(e^*_0+e^*_1)\boxplus y'_1\bigr)\\
 &=(x'_0\boxplus x'_1)\boxplus(y'_0\boxplus y'_1)=B_H(e^*_0)\boxplus B_H(e^*_1).
 \end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}\label{te:lem:order}
Let $X,Y,Z,U,W$ be systems on a $G_p$-space $\mathcal M$ and $s,t\ge0$.
\begin{enumerate}
\item If $Y$ and $U$ sum to $Z$, then $U$ and $Y$ sum to $Z$, $s\cdot Y$ and $s\cdot U$ sum to $s\cdot Z$, and for $i=0,1$
\[
 z_i=y_i\boxplus u_i,\qquad z'_i=y'_i\boxplus u'_i,\qquad u_i=z_i\boxplus y'_i,\qquad u'_i=z'_i\boxplus y_i .
\]
\item $s\cdot X$ and $t\cdot X$ sum to $(s+t)\cdot X$. If $s\le t$, then $s\cdot X\preceq t\cdot X$. If $Y\preceq Z$, then $s\cdot Y\preceq s\cdot Z$.
\item Let $Y$ and $U$ sum to $Z$. If $Y,U$ are split by $W$, then $Z$ is split by $W$. If $Y,Z$ are split by $W$, then $U$ is split by $W$.
\item If $X\preceq Y$, $Y\preceq Z$ and $X$ is split by $Z$, then $X\preceq Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $U$ is split by $Y$ (Lemma~\ref{te:lem:split}(3)) and $\boxplus$ is commutative (Lemma~\ref{rp:lem:inner}(2)), so $U$ and $Y$ sum to $Z$. By Lemma~\ref{te:lem:split}(4), $s\cdot Y$ is split by $s\cdot U$, and $s\cdot(y_0\boxplus u_0)=s\cdot y_0\boxplus s\cdot u_0$, $s\cdot(y'_0\boxplus u'_0)=s\cdot y'_0\boxplus s\cdot u'_0$ (proof of Lemma~\ref{td:lem:scale}). For $i=0$ the first two identities are the definition; by \eqref{te:eq:swap},
\[
 z_1=\sigma\cdot z_0=\sigma\cdot y_0\boxplus\sigma\cdot u_0=y_1\boxplus u_1,\qquad z'_1=\sigma\cdot z'_0=y'_1\boxplus u'_1 .
\]
By Lemma~\ref{te:lem:split}(3), $u_i,u'_i$ are split by $(y_i,y'_i)$, so by Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4) for the pairs $(y_i,y'_i)$ and $(y'_i,y_i)$,
\[
 z_i\boxplus y'_i=(u_i\boxplus y_i)\boxplus y'_i=u_i,\qquad z'_i\boxplus y_i=(u'_i\boxplus y'_i)\boxplus y_i=u'_i .
\]

(2) $X$ is split by $X$ (Lemma~\ref{te:lem:split}(1)), so $s\cdot X$ is split by $t\cdot X$ (Lemma~\ref{te:lem:split}(4)); $s\cdot x_0\boxplus t\cdot x_0=(s+t)\cdot x_0$ and $s\cdot x'_0\boxplus t\cdot x'_0=(s+t)\cdot x'_0$ (Lemma~\ref{rp:lem:inner}(2)), and $(s+t)\cdot X$ is a system (Lemma~\ref{td:lem:scale}). For $s\le t$, $s\cdot X$ and $(t-s)\cdot X$ sum to $t\cdot X$. If $Y$ and $U$ sum to $Z$, then $s\cdot Y$ and $s\cdot U$ sum to $s\cdot Z$ by (1).

(3) By (1), $z_i=y_i\boxplus u_i$, $z'_i=y'_i\boxplus u'_i$, $u_i=z_i\boxplus y'_i$ and $u'_i=z'_i\boxplus y_i$ ($i=0,1$). In the first case $y_i,y'_i,u_i,u'_i$ are split by $(w_0,w'_0)$, in the second $y_i,y'_i,z_i,z'_i$ are; Lemma~\ref{gm:lem:split}(3) gives the assertions.

(4) Let $X$ and $U$ sum to $Y$, and $Y$ and $V$ sum to $Z$. By Lemma~\ref{te:lem:split}(1),(3), $X$ and $U$ are split by $X$, so $Y$ is split by $X$ by (3); $Z$ is split by $X$ (Lemma~\ref{te:lem:split}(3)); by (3) for $(Y,V,Z)$ and $W=X$, $V$ is split by $X$, hence $X$ is split by $V$. By (3) for $(X,U,Y)$ and $W=V$ ($X$ and $Y$ are split by $V$), $U$ is split by $V$.

By Proposition~\ref{te:inp:box} there is a system $B$ with $b_0=u_0\boxplus v_0$, $b'_0=u'_0\boxplus v'_0$ and the analogous points at all $d$ and $\varphi$; so $U$ and $V$ sum to $B$. As $U,V$ are split by $X$, $B$ is split by $X$ by (3), and $X$ is split by $B$ (Lemma~\ref{te:lem:split}(3)). Finally $x_0,u_0,x'_0,u'_0$ are split by $(v_0,v'_0)$, and Lemma~\ref{gm:lem:assoc} for the pairs $(v_0,v'_0)$ and $(v'_0,v_0)$ gives
\[
 z_0=(x_0\boxplus u_0)\boxplus v_0=x_0\boxplus(u_0\boxplus v_0)=x_0\boxplus b_0,\qquad z'_0=(x'_0\boxplus u'_0)\boxplus v'_0=x'_0\boxplus b'_0 .
\]
So $X$ and $B$ sum to $Z$, and $X\preceq Z$.
\end{proof}

\begin{proposition}[Comparison for the energy condition]\label{te:inp:cmp}
Let $Y,P$ be systems on a $G_p$-space $\mathcal M$ such that $(Y,P)$ satisfies the energy condition. Then $Y\preceq P$ and $P\preceq p\cdot Y$.
\end{proposition}

Proposition~\ref{te:inp:cmp} is proved in \S\ref{tf:sss:crit} from a criterion for $\preceq$ (Proposition~\ref{tf:prop:crit}) and two inequalities for midpoints (Proposition~\ref{tf:inp:ineq}, proved in \S\ref{tg:sss:ineq}); the proof uses, of the results of \S\ref{te:sss:order}, only Lemmas~\ref{tf:lem:bil}, \ref{tf:lem:cross}, \ref{te:lem:split}, \ref{te:lem:order}(2) and the identity~\eqref{te:eq:swap}.

\begin{proposition}[Improvement of the order]\label{te:inp:improve}
Let $P,R$ be extremal systems on a $G_p$-space $\mathcal M$ such that $P$ is split by $R$ and for all rational $s,t\ge0$ there are systems $Y,Q$ on $\mathcal M$ such that $s\cdot P$ and $t\cdot R$ sum to $Y$, $(Y,Q)$ satisfies the energy condition, and $P$ and $R$ are split by $Q$. If $\theta\ge0$, $p\theta>1$ and $\theta\cdot P\preceq R$, then $P\preceq R$.
\end{proposition}

Proposition~\ref{te:inp:improve} is proved in \S\ref{tg:sss:improve} from the closedness of the set of $\tau\ge0$ with $\tau\cdot P\preceq R$ (Lemma~\ref{tg:lem:closed}) and one step of improvement (Proposition~\ref{tg:inp:step}, proved in \S\ref{tj:sss:step}).

\begin{lemma}\label{te:lem:levels}
Let $X,P,P'$ be systems on a $G_p$-space $\mathcal M$ and $l,l'\ge0$ such that $(l\cdot X,P)$ and $(l'\cdot X,P')$ satisfy the energy condition and $P$ is split by $P'$.
\begin{enumerate}
\item If $c,c'\ge0$ and $c\,p\,l=c'\,l'$, then $c\cdot P\preceq c'\cdot P'$.
\item Assume $0<l<l'<pl$ and that for all rational $s,t\ge0$ there are systems $Y,Q$ on $\mathcal M$ such that $s\cdot P$ and $t\cdot P'$ sum to $Y$, $(Y,Q)$ satisfies the energy condition, and $P$ and $P'$ are split by $Q$. Then $P\preceq P'$ and $P'\preceq p\cdot P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Proposition~\ref{te:inp:cmp}, $P\preceq p\cdot(l\cdot X)$ and $l'\cdot X\preceq P'$. By Lemma~\ref{te:lem:order}(2) and Lemma~\ref{td:lem:scale},
\[
 c\cdot P\preceq c\cdot(p\cdot(l\cdot X))=(cpl)\cdot X=(c'l')\cdot X=c'\cdot(l'\cdot X)\preceq c'\cdot P' .
\]
As $c\cdot P$ is split by $c'\cdot P'$ (Lemma~\ref{te:lem:split}(4)), Lemma~\ref{te:lem:order}(4) gives $c\cdot P\preceq c'\cdot P'$.

(2) $P$ and $P'$ are extremal (Definition~\ref{sp:def:energy}(2)). Put $\theta=l'/(pl)$; then $p\theta=l'/l>1$ and $\theta pl=1\cdot l'$, so (1) gives $\theta\cdot P\preceq1\cdot P'=P'$ (Definition~\ref{rp:def:points}(3)). Proposition~\ref{te:inp:improve} for $(P,R)=(P,P')$ gives $P\preceq P'$.

For the second relation let $R=p\cdot P$. By the first paragraph of the proof of Lemma~\ref{gi:lem:scale}, $\mathcal I(\mathbb P^1(\F_p),p\cdot u;\infty)=p\cdot\mathcal I(\mathbb P^1(\F_p),u;\infty)$ for points $u=(u_v)$; with $R^\circ(s)=p\cdot P^\circ(s)$ (Lemma~\ref{td:lem:scale}) and Lemma~\ref{rp:lem:inner}(1),
\[
 \bigl\|\mathcal I\bigl(\mathbb P^1(\F_p),R^\circ;\infty\bigr)\bigr\|-(p-1)\|R^\circ(\infty)\|=p\Bigl(\bigl\|\mathcal I\bigl(\mathbb P^1(\F_p),P^\circ;\infty\bigr)\bigr\|-(p-1)\|P^\circ(\infty)\|\Bigr)=0,
\]
so $R$ is extremal. $P'$ is split by $R$ (Lemma~\ref{te:lem:split}(3),(4)). Let $s,t\ge0$ be rational. The hypothesis for the rational pair $(tp,s)$ gives $Y,Q$ such that $(tp)\cdot P$ and $s\cdot P'$ sum to $Y$, $(Y,Q)$ satisfies the energy condition and $P,P'$ are split by $Q$; by Lemma~\ref{te:lem:order}(1) and $t\cdot R=(tp)\cdot P$ (Lemma~\ref{td:lem:scale}), $s\cdot P'$ and $t\cdot R$ sum to $Y$, and $R$ is split by $Q$ (Lemma~\ref{te:lem:split}(4)).

Put $\theta'=l/l'$; then $p\theta'=pl/l'>1$. By (1) with $(l',P')$ and $(l,P)$ exchanged ($P'$ is split by $P$, Lemma~\ref{te:lem:split}(3)) and $(c,c')=(\theta',p)$, where $\theta'pl'=pl$, we get $\theta'\cdot P'\preceq p\cdot P=R$. Proposition~\ref{te:inp:improve} for $(P',R)$ gives $P'\preceq p\cdot P$.
\end{proof}


\subsection{A criterion for the order}\label{tf:sss:crit}
We prove that a system $X$ satisfies $X\preceq Z$ for a system $Z$ split by $X$ as soon as one pairing of midpoints is bounded (Proposition~\ref{tf:prop:crit}), and we reduce the comparison statement for the energy condition (Proposition~\ref{te:inp:cmp}) to two inequalities for the midpoints (Proposition~\ref{tf:inp:ineq}, proved in \S\ref{tg:sss:ineq}).

We use the midpoints $X^\circ(s)$ of Definition~\ref{mp:def:lh}, the points $V_Y,V'_Y$, the elements $g_{s,t}\in G_p$ and \eqref{wl:eq:g} of \S\ref{wl:sss:pairs}, Lemma~\ref{wl:lem:pairs}, Lemmas~\ref{tf:lem:bil}, \ref{tf:lem:cross}, \ref{te:lem:split}, \ref{te:lem:order}, and \eqref{wl:eq:scal}. Throughout, $\mathsf P=\mathbb P^1(\F_p)$, $d_s,\varphi_s$ ($s\in\mathsf P$) are as in \S\ref{mp:sss:defs}, so that
\[
 Y^\circ(0)=\tfrac12\cdot(y_0\boxplus y'_1),\qquad Y^\circ(\infty)=\tfrac12\cdot(y_1\boxplus y'_0)
\]
for a system $Y$ by (X2) ($d_0=e_0$, $\varphi_0=-e^*_1$, $d_\infty=e_1$, $\varphi_\infty=e^*_0$). By \eqref{wl:eq:g}, Lemma~\ref{wl:lem:pairs} and (X1), for $s\ne t$ in $\mathsf P$ and every system $Y$,
\begin{equation}\label{tf:eq:gst}
 g_{s,t}\cdot Y^\circ(0)=Y^\circ(s),\quad g_{s,t}\cdot Y^\circ(\infty)=Y^\circ(t),\quad g_{s,t}\cdot V_Y=V_Y,\quad g_{s,t}\cdot V'_Y=V'_Y .
\end{equation}
By the definition of $\sigma$ before \eqref{te:eq:swap}, $\sigma d_0=d_\infty$, $\sigma d_\infty=d_0$, $\sigma d_1=d_1$ and $\varphi_v\circ\sigma^{-1}\in\F_p^\times\varphi_{v'}$ for $(v,v')=(0,\infty),(\infty,0),(1,1)$; so by (X1), (X2)
\begin{equation}\label{tf:eq:sigma}
 \sigma\cdot Y^\circ(0)=Y^\circ(\infty),\qquad\sigma\cdot Y^\circ(\infty)=Y^\circ(0),\qquad\sigma\cdot Y^\circ(1)=Y^\circ(1).
\end{equation}
For a system $X$ let $\mathcal S(X)$ be the set of points split by $(x_0,x'_0)$ and by $(x_1,x'_1)$. Applying $\sigma$ (\eqref{te:eq:swap}) to the definition of splitting: if $Z$ is split by $X$, then $z_0,z'_0,z_1,z'_1\in\mathcal S(X)$. By Lemma~\ref{te:lem:split}(1), $x_0,x'_0,x_1,x'_1\in\mathcal S(X)$.

\begin{lemma}\label{tf:lem:frame}
Let $u,v\in V$ and finite forms $\varphi,\psi$ with $\varphi(u)=\psi(v)=1$ and $\varphi(v)=\psi(u)=0$. There is $g\in G_p$ with $ge_0=u$, $ge_1=v$, $e^*_0\circ g^{-1}=\varphi$ and $e^*_1\circ g^{-1}=\psi$.
\end{lemma}

\begin{proof}
Choose $n\ge2$ with $u,v\in V_{<n}$ and $\varphi(e_l)=\psi(e_l)=0$ for $l\ge n$. The map $V_{<n}\to\F_p^2$, $w\mapsto(\varphi(w),\psi(w))$, is onto (it maps $u,v$ to the standard basis), so its kernel has dimension $n-2$; let $f_2,\dots,f_{n-1}$ be a basis of it and $f_0=u$, $f_1=v$. Then $(f_0,\dots,f_{n-1})$ is a basis of $V_{<n}$. Let $ge_i=f_i$ ($i<n$) and $ge_l=e_l$ ($l\ge n$).

Then $g\in G_p$, $\varphi(ge_i)=\delta_{i0}$ and $\psi(ge_i)=\delta_{i1}$ for all $i\in\N$, i.e.\ $\varphi\circ g=e^*_0$ and $\psi\circ g=e^*_1$.
\end{proof}

\begin{lemma}\label{tf:lem:mid}
Let $X,Z$ be systems on a $G_p$-space $\mathcal M$ with $Z$ split by $X$, $c=\langle z_0,x_0\rangle$, and $s\ne t$ in $\mathsf P$.
\begin{enumerate}
\item $\langle x'_0,z'_0\rangle=c$ and $\langle x_0,z'_0\rangle=\langle x'_0,z_0\rangle=-c$.
\item $X^\circ(s),X^\circ(t)$ are opposite, and $\langle Z^\circ(s),X^\circ(s)\rangle=\frac c2$, $\langle Z^\circ(s),X^\circ(t)\rangle=-\frac c2$. The points $Z^\circ(s)$ and $X^\circ(s)$ are split by $(X^\circ(t),X^\circ(s))$.
\item $V_X,V'_X$ are opposite; every point of $\mathcal S(X)$, the points $V_Z,V'_Z$, and $Z^\circ(s)$, $X^\circ(s)$ are split by $(V_X,V'_X)$.
\item $Y^\circ(s)\boxplus\frac12\cdot V_Y=Y_F(d_s)$ and $Y^\circ(s)\boxplus\frac12\cdot V'_Y=Y_H(\varphi_s)$ for $Y\in\{X,Z\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{te:lem:split}(3), $X$ is split by $Z$, so the statements hold also with $X,Z$ exchanged, and $\mathcal S(X)$, $\mathcal S(Z)$ contain $x_i,x'_i,z_i,z'_i$ ($i=0,1$). The pairs $(x_0,x'_0)$, $(x_1,x'_1)$ are opposite (X3), \eqref{te:eq:swap}.

(1) By Lemma~\ref{gm:lem:split}(2) for $z_0,z'_0$ split by $(x_0,x'_0)$ and for $x_0$ split by $(z_0,z'_0)$,
\[
 \langle z_0,x_0\rangle+\langle z_0,x'_0\rangle=0,\qquad\langle z'_0,x_0\rangle+\langle z'_0,x'_0\rangle=0,\qquad\langle x_0,z_0\rangle+\langle x_0,z'_0\rangle=0 .
\]

(2) Base case $(s,t)=(0,\infty)$. Lemma~\ref{tf:lem:bil}(2) (second identity) for the pairs $(x_0,x'_0)$, $(x'_1,x_1)$ and $(x,y)=(x'_0,x_1)$ gives $(x_0\boxplus x'_1)\boxplus(x'_0\boxplus x_1)=(x_0\boxplus x'_0)\boxplus(x'_1\boxplus x_1)=0$; with \eqref{wl:eq:scal}, $X^\circ(0)\boxplus X^\circ(\infty)=\frac12\cdot0=0$.

Lemma~\ref{tf:lem:bil}(2) (first identity) for the pairs $(x_0,x'_0)$, $(x'_1,x_1)$, resp.\ $(x_1,x'_1)$, $(x'_0,x_0)$, and $(x,y)=(z_0,z'_1)$, Lemma~\ref{tf:lem:cross}(4) for $(X,Z)$, \eqref{te:eq:swap} and (1) give
\[
 \langle x_0\boxplus x'_1,z_0\boxplus z'_1\rangle=\langle x_0,z_0\rangle+\langle x_0,z'_1\rangle+\langle x'_1,z_0\rangle+\langle x'_1,z'_1\rangle=c+0+0+\langle x'_0,z'_0\rangle=2c,
\]
\[
 \langle x_1\boxplus x'_0,z_0\boxplus z'_1\rangle=\langle x_1,z_0\rangle+\langle x_1,z'_1\rangle+\langle x'_0,z_0\rangle+\langle x'_0,z'_1\rangle=0+\langle x_0,z'_0\rangle-c+0=-2c .
\]
By Lemma~\ref{rp:lem:inner}(1), $\langle Z^\circ(0),X^\circ(0)\rangle=\frac c2$ and $\langle Z^\circ(0),X^\circ(\infty)\rangle=-\frac c2$. General $s\ne t$: apply $g_{s,t}$ and \eqref{tf:eq:gst}; for the pairing at $(s,s)$ use $g_{s,t}$ with any $t\ne s$.

For $Z=X$ (admissible, $X$ is split by $X$), $\langle X^\circ(s),X^\circ(s)\rangle+\langle X^\circ(s),X^\circ(t)\rangle=0$; and $\langle Z^\circ(s),X^\circ(t)\rangle+\langle Z^\circ(s),X^\circ(s)\rangle=0$. Lemma~\ref{gm:lem:split}(2) gives the splittings.

(3) Lemma~\ref{tf:lem:bil}(2) for the pairs $(x_0,x'_0)$, $(x_1,x'_1)$ and $(x,y)=(x'_0,x'_1)$ gives
\[
 V_X\boxplus V'_X=(x_0\boxplus x'_0)\boxplus(x_1\boxplus x'_1)=0.
\]
Let $w\in\mathcal S(X)$. Lemma~\ref{tf:lem:bil}(1) for the pair $(x_1,x'_1)$ with $(z,x)=(w,x_0)$ and for the pair $(x'_1,x_1)$ with $(z,x)=(w,x'_0)$ gives
\[
 \langle w,V_X\rangle+\langle w,V'_X\rangle=\bigl(\langle w,x_0\rangle+\langle w,x'_0\rangle\bigr)+\bigl(\langle w,x_1\rangle+\langle w,x'_1\rangle\bigr)=0,
\]
so $w$ is split by $(V_X,V'_X)$. As $z_i,z'_i,x_i,x'_i\in\mathcal S(X)$, Lemma~\ref{gm:lem:split}(3) and \eqref{wl:eq:scal} give the assertion for $V_Z=z_0\boxplus z_1$, $V'_Z=z'_0\boxplus z'_1$, $Z^\circ(0)=\frac12\cdot(z_0\boxplus z'_1)$ and $X^\circ(0)$; for $Z^\circ(s)$, $X^\circ(s)$ apply $g_{s,t}$, which fixes $V_X,V'_X$ (\eqref{tf:eq:gst}) and preserves splitting.

(4) Lemma~\ref{tf:lem:bil}(2) for the pairs $(y_0,y'_0)$, $(y'_1,y_1)$ and $(x,y)=(y_0,y_1)$, resp.\ $(x,y)=(y'_0,y'_1)$, Lemma~\ref{rp:lem:inner}(2) and \eqref{wl:eq:scal} give
\[
 Y^\circ(0)\boxplus\tfrac12\cdot V_Y=\tfrac12\cdot\bigl((y_0\boxplus y_0)\boxplus(y'_1\boxplus y_1)\bigr)=\tfrac12\cdot(2\cdot y_0)=y_0,\]
\[
 Y^\circ(0)\boxplus\tfrac12\cdot V'_Y=\tfrac12\cdot\bigl((y_0\boxplus y'_0)\boxplus(y'_1\boxplus y'_1)\bigr)=y'_1 .
\]
As $y_0=Y_F(d_0)$, $y'_1=Y_H(\varphi_0)$, applying $g_{s,t}$ (\eqref{wl:eq:g}, \eqref{tf:eq:gst}) gives (4) at $s$.
\end{proof}

\begin{lemma}\label{tf:lem:flat}
Let $X,Z$ be as in Lemma~\ref{tf:lem:mid}, $a=\|x_0\|^2$, and $s,t,u\in\mathsf P$ distinct with
\[
 -\bigl\langle X^\circ(u),Z^\circ(s)\boxplus X^\circ(t)\bigr\rangle\le\tfrac12(c-a).
\]
Then
\[
 \begin{gathered}
 Z^\circ(s)\boxplus X^\circ(t)=Z^\circ(s)\boxplus X^\circ(u),\\
 Z_F(d_s)\boxplus X_H(\varphi_t)=Z_F(d_s)\boxplus X_H(\varphi_u),\\
 Z_H(\varphi_s)\boxplus X_F(d_t)=Z_H(\varphi_s)\boxplus X_F(d_u).
 \end{gathered}
\]
\end{lemma}

\begin{proof}
Put $A_v=Z^\circ(s)\boxplus X^\circ(v)$ for $v\ne s$. By Lemma~\ref{tf:lem:mid}(2) for $X,Z$ and for $X,X$, Lemma~\ref{tf:lem:bil}(1) applies to the pair $(X^\circ(t),X^\circ(s))$ with $(z,x)=(X^\circ(s),Z^\circ(s))$:
\[
 \langle A_t,X^\circ(s)\rangle=\langle X^\circ(s),Z^\circ(s)\rangle+\langle X^\circ(s),X^\circ(t)\rangle=\tfrac c2-\tfrac a2\ge-\langle A_t,X^\circ(u)\rangle .
\]
By Lemma~\ref{gm:lem:split}(2) for the opposite pair $(X^\circ(s),X^\circ(u))$, $A_t$ is split by it. So is $A_u$, by Lemma~\ref{tf:lem:mid}(2) and Lemma~\ref{gm:lem:split}(3). By Lemma~\ref{gm:lem:split}(4) for the pairs $(X^\circ(v),X^\circ(s))$, $A_v\boxplus X^\circ(s)=Z^\circ(s)$ ($v=t,u$), and for the pair $(X^\circ(s),X^\circ(u))$,
\[
 A_t=\bigl(A_t\boxplus X^\circ(s)\bigr)\boxplus X^\circ(u)=\bigl(A_u\boxplus X^\circ(s)\bigr)\boxplus X^\circ(u)=A_u .
\]
For $v\ne s$, Lemma~\ref{tf:lem:mid}(4), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{tf:lem:bil}(2) for the opposite pairs $(\frac12\cdot V_Z,\frac12\cdot V'_Z)$, $(\frac12\cdot V'_X,\frac12\cdot V_X)$ and $(x,y)=(Z^\circ(s),X^\circ(v))$, resp.\ for $(\frac12\cdot V'_Z,\frac12\cdot V_Z)$, $(\frac12\cdot V_X,\frac12\cdot V'_X)$, give
\[
 Z_F(d_s)\boxplus X_H(\varphi_v)=\bigl(\tfrac12\cdot V_Z\boxplus\tfrac12\cdot V'_X\bigr)\boxplus A_v,\qquad Z_H(\varphi_s)\boxplus X_F(d_v)=\bigl(\tfrac12\cdot V'_Z\boxplus\tfrac12\cdot V_X\bigr)\boxplus A_v .
\]
The hypotheses of Lemma~\ref{tf:lem:bil}(2) hold by Lemma~\ref{tf:lem:mid}(2),(3) for $(X,Z)$, $(Z,X)$, $(X,X)$, $(Z,Z)$, as splitting by $(\frac12\cdot n,\frac12\cdot n')$ is splitting by $(n,n')$ (Lemma~\ref{rp:lem:inner}(1), \eqref{wl:eq:scal}). With $A_t=A_u$ this gives the last two identities.
\end{proof}

\begin{proposition}\label{tf:prop:crit}
Let $X,Z$ be systems on a $G_p$-space $\mathcal M$ such that $X$ is split by $Z$ and
\[
 -\bigl\langle X^\circ(1),Z^\circ(0)\boxplus X^\circ(\infty)\bigr\rangle\le\tfrac12\bigl(\langle z_0,x_0\rangle-\|x_0\|^2\bigr).
\]
Then $X\preceq Z$.
\end{proposition}

\begin{proof}
$Z$ is split by $X$ (Lemma~\ref{te:lem:split}(3)); let $c,a$ be as in Lemma~\ref{tf:lem:flat}. Applying $\sigma$ to the hypothesis (\eqref{tf:eq:sigma}) gives it also for $(s,t,u)=(\infty,0,1)$. Lemma~\ref{tf:lem:flat} for $(0,\infty,1)$ and $(\infty,0,1)$ gives, as $d_0=e_0$, $\varphi_\infty=e^*_0$, $\varphi_1=e^*_0-e^*_1$, $d_1=e_0+e_1$,
\begin{equation}\label{tf:eq:flat}
 z_0\boxplus X_H(e^*_0)=z_0\boxplus X_H(e^*_0-e^*_1),\qquad z'_0\boxplus X_F(e_0)=z'_0\boxplus X_F(e_0+e_1).
\end{equation}

\emph{Well-definedness.} Let $0\ne d\in V$ and $\varphi,\varphi'$ finite with $\varphi(d),\varphi'(d)\ne0$. We claim $Z_F(d)\boxplus X_H(\varphi)=Z_F(d)\boxplus X_H(\varphi')$. By (X2) we may assume $\varphi(d)=\varphi'(d)=1$ and $\varphi\ne\varphi'$. Put $\psi=\varphi-\varphi'$; $\varphi,\psi$ are linearly independent ($(\varphi,\psi)(d)=(1,0)$), so there is $v\in V$ with $\varphi(v)=0$, $\psi(v)=1$.

Lemma~\ref{tf:lem:frame} gives $g$ with $ge_0=d$, $e^*_0\circ g^{-1}=\varphi$, $(e^*_0-e^*_1)\circ g^{-1}=\varphi'$; apply $g$ to the first identity of \eqref{tf:eq:flat} and use (X1). Likewise, let $\varphi$ be finite and $d,d'\in V$ with $\varphi(d),\varphi(d')\ne0$; we claim $Z_H(\varphi)\boxplus X_F(d)=Z_H(\varphi)\boxplus X_F(d')$.

By (X2) we may assume $\varphi(d)=\varphi(d')=1$, $d\ne d'$. There is a finite $\psi$ with $\psi(d)=0$, $\psi(d'-d)=1$ ($d,d'-d$ are linearly independent); Lemma~\ref{tf:lem:frame} for $(u,v)=(d,d'-d)$ gives $g$ with $ge_0=d$, $g(e_0+e_1)=d'$, $e^*_0\circ g^{-1}=\varphi$; apply $g$ to the second identity of \eqref{tf:eq:flat}.

\emph{The system $U$.} Every $d\ne0$ has a finite $\varphi$ with $\varphi(d)\ne0$ (a coordinate form), and every finite $\varphi$ a $d$ with $\varphi(d)\ne0$. Put
\[
 U_F(d)=Z_F(d)\boxplus X_H(\varphi)\quad(\varphi(d)\ne0),\qquad U_H(\varphi)=Z_H(\varphi)\boxplus X_F(d)\quad(\varphi(d)\ne0);
\]
so $u_i=z_i\boxplus x'_i$, $u'_i=z'_i\boxplus x_i$ ($i=0,1$). (X1): $(\varphi\circ g^{-1})(gd)=\varphi(d)$, so $g\cdot U_F(d)=Z_F(gd)\boxplus X_H(\varphi\circ g^{-1})=U_F(gd)$, likewise for $U_H$. (X2): $\varphi(cd)\ne0$ and (X2) for $Z$, $X$. (X3): $\bar u_0=\bar z_0+\bar x'_0=0$, as $\bar x_0+\bar x'_0=\overline{x_0\boxplus x'_0}=0$ (proof of Lemma~\ref{gm:lem:split}(2)); Lemma~\ref{tf:lem:bil}(2) for the pairs $(x'_0,x_0)$, $(z_0,z'_0)$ and $(x,y)=(x_0,z'_0)$ gives
\[
 u_0\boxplus u'_0=(x'_0\boxplus z_0)\boxplus(x_0\boxplus z'_0)=(x'_0\boxplus x_0)\boxplus(z_0\boxplus z'_0)=0.
\]
(X4): Lemma~\ref{tf:lem:bil}(2) for the pairs $(x'_0,x_0)$, $(z_0,z'_0)$, resp.\ $(x_0,x'_0)$, $(z'_0,z_0)$, with (X4) for $X,Z$, Lemma~\ref{te:lem:split}(1) and Lemma~\ref{tf:lem:cross}(4) for $(X,Z)$ and $(Z,X)$:
\[
 \langle u_0,u_1\rangle=\langle x'_0,x'_1\rangle+\langle x'_0,z_1\rangle+\langle z_0,x'_1\rangle+\langle z_0,z_1\rangle=0,\]
\[
 \langle u_0,u'_1\rangle=\langle x'_0,x_1\rangle+\langle x'_0,z'_1\rangle+\langle z_0,x_1\rangle+\langle z_0,z'_1\rangle=0,
\]
\[
 \langle u'_0,u'_1\rangle=\langle x_0,x_1\rangle+\langle x_0,z'_1\rangle+\langle z'_0,x_1\rangle+\langle z'_0,z'_1\rangle=0 .
\]
(X5): Lemma~\ref{tf:lem:bil}(2) for the pairs $(z_0,z'_0)$, $(x'_0,x_0)$ and $(x,y)=(z_1,x'_1)$, and for the pairs $(z'_1,z_1)$, $(x_1,x'_1)$ and $(x,y)=(z'_0,x_0)$ (the points lie in $\mathcal S(X)\cap\mathcal S(Z)$) gives
\[
 (z_0\boxplus x'_0)\boxplus(z_1\boxplus x'_1)=(z_0\boxplus z_1)\boxplus(x'_0\boxplus x'_1),\qquad(z'_1\boxplus x_1)\boxplus(z'_0\boxplus x_0)=(z'_1\boxplus z'_0)\boxplus(x_1\boxplus x_0).
\]
For $s\ne t$ in $\mathsf P$ apply $g_{s,t}$ (\eqref{wl:eq:g}); as $\varphi_t(d_s)\ne0$, Lemma~\ref{wl:lem:pairs} gives
\[
 U_F(d_s)\boxplus U_F(d_t)=V_Z\boxplus V'_X,\qquad U_H(\varphi_s)\boxplus U_H(\varphi_t)=V'_Z\boxplus V_X .
\]
With $(s,t)=(1,\infty)$ and $(0,\infty)$, resp.\ $(-1,0)$ and $(\infty,0)$, and (X2) ($\varphi_{-1}=-(e^*_0+e^*_1)$), this is (X5) for $U$.

\emph{$X$ and $U$ sum to $Z$.} By Lemma~\ref{gm:lem:split}(3), $u_i=z_i\boxplus x'_i$ and $u'_i=z'_i\boxplus x_i$ are split by $(x_0,x'_0)$; so $U$ is split by $X$, and $X$ by $U$ (Lemma~\ref{te:lem:split}(3)). By Lemma~\ref{gm:lem:split}(4) for the pairs $(x'_0,x_0)$, $(x_0,x'_0)$ and Lemma~\ref{rp:lem:inner}(2), $x_0\boxplus u_0=(z_0\boxplus x'_0)\boxplus x_0=z_0$ and $x'_0\boxplus u'_0=z'_0$. So $X\preceq Z$.
\end{proof}

\begin{proposition}[Midpoint inequalities for the energy condition]\label{tf:inp:ineq}
Let $X,P$ be systems on a $G_p$-space $\mathcal M$ such that $(X,P)$ satisfies the energy condition, and $L=p^{-1}\cdot P$. Then
\[
\begin{gathered}
 -\bigl\langle X^\circ(1),P^\circ(0)\boxplus X^\circ(\infty)\bigr\rangle\le\tfrac12\bigl(\langle p_0,x_0\rangle-\|x_0\|^2\bigr),\\
 -\bigl\langle L^\circ(1),X^\circ(0)\boxplus L^\circ(\infty)\bigr\rangle\le\tfrac12\bigl(\langle x_0,l_0\rangle-\|l_0\|^2\bigr).
\end{gathered}
\]
\end{proposition}

Proposition~\ref{tf:inp:ineq} is proved in \S\ref{tg:sss:ineq}, from the jet structure of Theorem~\ref{jt:thm:jet}; its proof does not use Proposition~\ref{te:inp:cmp}.

\begin{proof}[Proof of Proposition~\ref{te:inp:cmp}]
By Definition~\ref{sp:def:energy}(2), $Y$ is split by $P$. The first inequality of Proposition~\ref{tf:inp:ineq} for $(X,P)=(Y,P)$ and Proposition~\ref{tf:prop:crit} for $(X,Z)=(Y,P)$ give $Y\preceq P$. Let $L=p^{-1}\cdot P$; by Lemma~\ref{td:lem:scale} and Definition~\ref{rp:def:points}(3), $L$ is a system and $p\cdot L=P$. $P$ is split by $Y$ (Lemma~\ref{te:lem:split}(3)), so $L$ is split by $1\cdot Y=Y$ (Lemma~\ref{te:lem:split}(4)).

The second inequality of Proposition~\ref{tf:inp:ineq} for $(X,P)=(Y,P)$ and Proposition~\ref{tf:prop:crit} for $(X,Z)=(L,Y)$ give $L\preceq Y$, and Lemma~\ref{te:lem:order}(2) gives $P=p\cdot L\preceq p\cdot Y$.
\end{proof}


\subsection{Midpoint inequalities for the energy condition}\label{tg:sss:ineq}
We prove Proposition~\ref{tf:inp:ineq}. We prove that the jet functionals are concave in the point along the segments of \eqref{l4:eq:defs} (Lemma~\ref{tg:lem:concave}); we construct, from two families of points at constant distance whose first family has vanishing interpolating element, an element of $\mathfrak B$ whose jet functionals have constant increments, and we compute the interpolating elements along the segments between the two families (Lemma~\ref{tg:lem:slope}); we collect inequalities for the element of Lemma~\ref{gi:lem:star}(2) (Lemma~\ref{tg:lem:star}); we bound its pairing with the element of Lemma~\ref{tg:lem:slope} (Lemma~\ref{tg:lem:prod}); and we derive two midpoint inequalities (Proposition~\ref{tg:prop:mid}).

We use the jet structure $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ of Theorem~\ref{jt:thm:jet} with (JS1)--(JS7) of Definition~\ref{cv:def:jet}, (JT1), (JT2) and (JT4) of \S\ref{jt:sss:input}, Lemma~\ref{jt:lem:deficit}, the notation and Lemmas~\ref{gi:lem:star}, \ref{gj:lem:const} of \S\ref{gi:sss:interp}, Theorem~\ref{j4:thm:J}, Lemmas~\ref{j4:lem:jetpt}, \ref{j4:lem:dense}, \ref{j3:lem:prod}, \ref{j3:lem:quad} with \eqref{j3:eq:tCN}, Lemmas~\ref{l4:lem:plane}, \ref{l4:lem:cn}, Lemma~\ref{rp:lem:inner} (in $\mathcal P(\mathcal M)$ and, by Lemma~\ref{jt:lem:transfer}, in $\mathfrak B$ and in $\mathcal P(\mathfrak L_q)$), Proposition~\ref{gm:prop:satproj}(3) and Lemma~\ref{tf:lem:mid}.

Throughout, $K=\overline\F_p$ with $p$ odd, $\mathsf P=\mathbb P^1(\F_p)$, $k=|\mathsf P|=p+1\ge4$, and for a filtered space $\mathcal M$ over $K$, families $u=(u_v)_{v\in\mathsf P}$ of points and $\xi\in\mathfrak B$ with $H(\xi)<\infty$ we write $E(u;\xi)=E_{\mathsf P}(u;\xi)$ and $\mathfrak J(u)=\mathfrak J(\mathsf P,u)$.

For families $u,u'$ and $\theta\in[0,1]$, $c\ge0$ put $[u,u']_\theta=([u_v,u'_v]_\theta)_{v\in\mathsf P}$ and $c\cdot u=(c\cdot u_v)_{v\in\mathsf P}$. By (JS4), for $c\ge0$ and $H(\xi)<\infty$,
\begin{equation}\label{tg:eq:hom}
 H(c\cdot\xi)=c\,H(\xi)<\infty,\qquad E(u;c\cdot\xi)=c\,E(u;\xi),
\end{equation}
and by (JT4), $H(\mathfrak J(u))<\infty$, $E(u;\mathfrak J(u))=\|\mathfrak J(u)\|^2$ and $E(u;\xi)\le\langle\mathfrak J(u),\xi\rangle$.

\begin{lemma}[Concavity in the point]\label{tg:lem:concave}
Let $\mathcal M$ be a filtered space over $K$, $\xi\in\mathfrak B$, $s\in\mathbb P^1(K)$, $a,b$ points of $\mathcal M$ and $\theta\in[0,1]$. Then
\[
 J_s\bigl([a,b]_\theta,\xi\bigr)\ge(1-\theta)\,J_s(a,\xi)+\theta\,J_s(b,\xi).
\]
\end{lemma}

\begin{proof}
\emph{Step 1: a length lattice.} Let $\mathfrak C$ be a length lattice, $A,B\in\mathcal P(\mathfrak C)$, $D=\operatorname{dist}(A,B)$, $\theta\in[0,1]$ dyadic, and $\gamma_\theta$ the point of the proof of Lemma~\ref{j3:lem:quad} for $(u,v)=(A,B)$, so that \eqref{j3:eq:tCN} holds for every point $w$.

(a) If $C\in\mathcal P(\mathfrak C)$, $\operatorname{dist}(C,A)\le\theta D$ and $\operatorname{dist}(C,B)\le(1-\theta)D$, then $C=\gamma_\theta$: \eqref{j3:eq:tCN} for $w=C$ gives
\[
 \operatorname{dist}(C,\gamma_\theta)^2\le(1-\theta)\theta^2D^2+\theta(1-\theta)^2D^2-\theta(1-\theta)D^2=\theta(1-\theta)D^2\bigl(\theta+(1-\theta)-1\bigr)=0 .
\]

(b) For $Y\in\mathcal P(\mathfrak C)$, $\langle Y,\gamma_\theta\rangle\ge(1-\theta)\langle Y,A\rangle+\theta\langle Y,B\rangle$: for $T>0$ and a point $x$, $\operatorname{dist}(T\cdot Y,x)^2=T^2\|Y\|^2-2T\langle Y,x\rangle+\|x\|^2$ (Lemma~\ref{rp:lem:inner}(1)), so \eqref{j3:eq:tCN} for $w=T\cdot Y$ gives
\[
 2T\bigl(\langle Y,\gamma_\theta\rangle-(1-\theta)\langle Y,A\rangle-\theta\langle Y,B\rangle\bigr)\ge\|\gamma_\theta\|^2-(1-\theta)\|A\|^2-\theta\|B\|^2+\theta(1-\theta)D^2 ;
\]
divide by $2T$ and let $T\to\infty$.

\emph{Step 2: $a,b$ step-finite and bounded, $\xi$ of level $n$, $\theta$ dyadic.} In the notation of the proof of Lemma~\ref{l4:lem:plane} for $(a,b)$, by \eqref{l4:eq:yphi}, $c=[a,b]_\theta=y^{(1-\theta)f_1+\theta f_2}$ has the steps $F(\{(1-\theta)f_1+\theta f_2\ge e\})$, which are $F(\Gamma)=W$ for $e\le\min$ and $F(\varnothing)=0$ for $e>\max$ of $(1-\theta)f_1+\theta f_2$ on the finite grid $\Gamma$; so $c$ is bounded.

By Lemma~\ref{l4:lem:plane}(1), $p^n\cdot c=[p^n\cdot a,p^n\cdot b]_\theta$, and by Lemma~\ref{l4:lem:cn}, with $D'=\operatorname{dist}(p^n\cdot a,p^n\cdot b)$,
\[
 \operatorname{dist}(p^n\cdot c,p^n\cdot a)=\theta D',\qquad\operatorname{dist}(p^n\cdot c,p^n\cdot b)=(1-\theta)D' .
\]
Let $q\ge1$. By Lemma~\ref{j3:lem:prod}(1), $Z_q$ preserves distances, so $A=Z_q(p^n\cdot a)$, $B=Z_q(p^n\cdot b)$, $C=Z_q(p^n\cdot c)$ in the length lattice $\mathfrak L_q$ satisfy Step 1(a) with $D=D'$; hence $C=\gamma_\theta$, and Step 1(b) for $Y=\Xi_q(\xi)$ gives
\[
 \langle C,Y\rangle-\langle Z_q(0),Y\rangle\ge(1-\theta)\bigl(\langle A,Y\rangle-\langle Z_q(0),Y\rangle\bigr)+\theta\bigl(\langle B,Y\rangle-\langle Z_q(0),Y\rangle\bigr).
\]
Multiply by $p^{-n}$, let $q\to\infty$ and apply Lemma~\ref{j4:lem:jetpt}(4) to the bounded points $c,a,b$.

\emph{Step 3: general $\xi$.} By (JT2) for $(\xi,\eta)$ and $(\eta,\xi)$, $|J_s(z,\xi)-J_s(z,\eta)|\le\|z\|\operatorname{dist}(\xi,\eta)$. By Lemma~\ref{j4:lem:dense} there are points $\xi_j$ of level $n_j$ with $\xi_j\to\xi$; apply Step 2 to $\xi_j$ and let $j\to\infty$.

\emph{Step 4: general $a,b,\theta$.} By the proof of Lemma~\ref{rp:lem:densecomplete}(1) there are step-finite bounded $a_j\to a$, $b_j\to b$. By Lemma~\ref{rp:lem:inner}(5),(2), $\operatorname{dist}([a_j,b_j]_\theta,[a,b]_\theta)\le(1-\theta)\operatorname{dist}(a_j,a)+\theta\operatorname{dist}(b_j,b)\to0$, and by (JS5) for $(z,z')$ and $(z',z)$, $|J_s(z,\xi)-J_s(z',\xi)|\le\operatorname{dist}(z,z')\|\xi\|$.

So the inequality holds for all points $a,b$ and dyadic $\theta$. For $\theta\in[0,1]$ take dyadic $\theta_j\to\theta$; by Lemma~\ref{l4:lem:cn}, $\operatorname{dist}([a,b]_{\theta_j},[a,b]_\theta)=|\theta_j-\theta|\operatorname{dist}(a,b)\to0$.
\end{proof}

\begin{lemma}[Elements with constant increments]\label{tg:lem:slope}
Let $\mathcal M$ be a filtered space over $K$, $z=(z_v)_{v\in\mathsf P}$, $x=(x_v)_{v\in\mathsf P}$ families of points and $d\ge0$ with
\[
 \mathfrak J(z)=0,\qquad\operatorname{dist}(z_v,x_v)=d\quad(v\in\mathsf P),\qquad\|\mathfrak J(x)\|=kd,
\]
and put $\varphi=k^{-1}\cdot\mathfrak J(x)$. Then:
\begin{enumerate}
\item $H(\varphi)<\infty$, $\|\varphi\|=d$, $E(z;\varphi)=0$ and $J_v(x_v,\varphi)-J_v(z_v,\varphi)=d^2$ for $v\in\mathsf P$;
\item $\langle\varphi,\eta\rangle\le J_v(x_v,\eta)-J_v(z_v,\eta)$ for $v\in\mathsf P$ and $\eta\in\mathfrak B$;
\item $\mathfrak J([z,x]_\theta)=(k\theta)\cdot\varphi$ for $\theta\in[0,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (JT4) and \eqref{tg:eq:hom}, $H(\varphi)<\infty$, $\|\varphi\|=k^{-1}\|\mathfrak J(x)\|=d$ (Lemma~\ref{rp:lem:inner}(1)), $E(x;\varphi)=k^{-1}\|\mathfrak J(x)\|^2=kd^2$ and $E(z;\varphi)\le\langle\mathfrak J(z),\varphi\rangle=\langle0,\varphi\rangle=0$. By (JS5),
\[
 J_v(x_v,\varphi)-J_v(z_v,\varphi)\le\operatorname{dist}(x_v,z_v)\|\varphi\|=d^2.
\]
Hence
\[
 kd^2=E(x;\varphi)\le E(x;\varphi)-E(z;\varphi)=\sum_{v\in\mathsf P}\bigl(J_v(x_v,\varphi)-J_v(z_v,\varphi)\bigr)\le kd^2 ,
\]
so all inequalities are equalities.

(2) Lemma~\ref{jt:lem:deficit}(1) for $(z,z')=(z_v,x_v)$ and $\xi=\varphi$: by (1), $\delta=d^2+d^2-2d^2=0$.

(3) Put
\[
 u=[z,x]_\theta,\qquad \zeta=(k\theta)\cdot\varphi,\qquad \mathfrak J'=\mathfrak J(u).
\]
By Lemma~\ref{l4:lem:cn}, $\operatorname{dist}(z_v,u_v)=\theta d$. By \eqref{gi:eq:Jnorm} and Proposition~\ref{gm:prop:satproj}(3),
\[
 \|\mathfrak J'\|=\|\mathcal I(\mathsf P,u;\infty)\|\le\|\mathcal I(\mathsf P,z;\infty)\|+\sum_{v\in\mathsf P}\operatorname{dist}(u_v,z_v)=\|\mathfrak J(z)\|+k\theta d=k\theta d .
\]
By Lemma~\ref{tg:lem:concave} and (1), $J_v(u_v,\varphi)-J_v(z_v,\varphi)\ge\theta\bigl(J_v(x_v,\varphi)-J_v(z_v,\varphi)\bigr)=\theta d^2$; summing over $v$, $E(u;\varphi)\ge E(z;\varphi)+k\theta d^2=k\theta d^2$. By (JT4) and \eqref{tg:eq:hom}, $\langle\mathfrak J',\zeta\rangle\ge E(u;\zeta)=k\theta\,E(u;\varphi)\ge(k\theta d)^2$, and $\|\zeta\|=k\theta d$. Hence
\[
 \operatorname{dist}(\mathfrak J',\zeta)^2=\|\mathfrak J'\|^2+\|\zeta\|^2-2\langle\mathfrak J',\zeta\rangle\le2(k\theta d)^2-2(k\theta d)^2=0 .\qedhere
\]
\end{proof}

For the rest of this subsection, $y=(y_v)_{v\in\mathsf P}$ is a family of points of a filtered space $\mathcal M$ over $K$ and $m\ge0$ with
\begin{equation}\label{tg:eq:yfam}
 \|y_v\|=m,\quad y_a\boxplus y_b=0\ (a\ne b),\quad\|\mathcal I(\mathsf P,y;\infty)\|=(k-2)m,\quad w=(k-2)^{-1}\cdot\mathfrak J(y) ;
\end{equation}
by Lemma~\ref{gi:lem:star}(2), $H(w)=2m^2$, $\|w\|=m$, $J_v(y_v,w)=m^2$ and $w(v)=y_v$ for $v\in\mathsf P$.

\begin{lemma}\label{tg:lem:star}
Let $y,m,w$ be as in \eqref{tg:eq:yfam}, $v\in\mathsf P$, $z$ a point and $\eta\in\mathfrak B$.
\begin{enumerate}
\item $m^2-m\operatorname{dist}(y_v,z)\le J_v(z,w)$.
\item If $0\le\theta\le1$, then $\theta\langle w,\eta\rangle\le J_v(\theta\cdot y_v,\eta)$.
\item If $a\ne b$ in $\mathsf P$, $u,u'$ are points, $H(\eta)<\infty$ and $c\in\mathbb P^1(K)$, then $J_a(u,\eta)+J_b(u',\eta)-H(\eta)\le\langle\eta(c),u\boxplus u'\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (JS5),
\[
 m^2-J_v(z,w)=J_v(y_v,w)-J_v(z,w)\le\operatorname{dist}(y_v,z)\|w\|.
\]

(2) By Lemma~\ref{rp:lem:inner}(1) and $1\cdot y_v=y_v$, $\operatorname{dist}(y_v,\theta\cdot y_v)=(1-\theta)m$, so (1) gives $J_v(\theta\cdot y_v,w)\ge\theta m^2$. Put $\xi=\theta\cdot w$; by (JS4), $J_v(\theta\cdot y_v,\xi)\ge\theta^2m^2$, and $J_v(0,\cdot)=0$ (Theorem~\ref{j4:thm:J}(2)).

Lemma~\ref{jt:lem:deficit}(1) for $(z,z')=(0,\theta\cdot y_v)$ gives
\[
 0\le\delta=\theta^2m^2+\theta^2m^2-2J_v(\theta\cdot y_v,\xi)\le0,
\]
so $\delta=0$ and $\theta\langle w,\eta\rangle=\langle\xi,\eta\rangle\le J_v(\theta\cdot y_v,\eta)$.

(3) By Lemma~\ref{gj:lem:const}(1) for $N=\{a,b\}$, Proposition~\ref{jt:prop:metric}(2) and (JS1),
\[
 J_a(u,\eta)+J_b(u',\eta)-H(\eta)\le\bigl\langle\eta,(u\boxplus u')^\flat\bigr\rangle\le\bigl\langle\eta(c),(u\boxplus u')^\flat(c)\bigr\rangle=\langle\eta(c),u\boxplus u'\rangle .\qedhere
\]
\end{proof}

\begin{lemma}\label{tg:lem:prod}
Let $y,m,w$ be as in \eqref{tg:eq:yfam}, $\beta\ge0$ with $k|1-\beta|=k-2$, $x=(x_v)_{v\in\mathsf P}$ a family of points and $f,t\in\R$ with $\|x_v\|^2=f$ and $\langle y_v,x_v\rangle=t$ for $v\in\mathsf P$. Assume that $z=\beta\cdot y$, $x$ and $d\ge0$ satisfy the hypotheses of Lemma~\ref{tg:lem:slope}, and let $\varphi$ be as there. Then
\[
 d^2=\beta^2m^2+f-2\beta t,\qquad(1-\beta)\,(t-\beta m^2)\le|1-\beta|\,\langle w,\varphi\rangle .
\]
\end{lemma}

\begin{proof}
The first identity is $d^2=\|\beta\cdot y_v\|^2+\|x_v\|^2-2\langle\beta\cdot y_v,x_v\rangle$ (Lemma~\ref{rp:lem:inner}(1)). Put $\alpha=|1-\beta|$, $r=\operatorname{dist}(y_v,x_v)^2=m^2+f-2t$; then $k-k\alpha=2$ and $\operatorname{dist}(y_v,\beta\cdot y_v)=\alpha m$ (Lemma~\ref{rp:lem:inner}(1)). Let
\[
 0<\theta\le1,\qquad u=[\beta\cdot y,x]_\theta,\qquad e_v=\operatorname{dist}(y_v,u_v).
\]
By Lemma~\ref{l4:lem:cn} for $w=y_v$ and $D_{y_v}\ge0$,
\[
 e_v^2\le(1-\theta)\alpha^2m^2+\theta r-\theta(1-\theta)d^2 .
\]
By Lemma~\ref{tg:lem:star}(1) and $2\alpha me_v\le e_v^2+\alpha^2m^2$,
\[
 2\alpha J_v(u_v,w)\ge2\alpha m^2-e_v^2-\alpha^2m^2\ge2\alpha m^2-2\alpha^2m^2+\theta\bigl(\alpha^2m^2+d^2-r-\theta d^2\bigr).
\]
Summing over $v$ and using
\[
 k(2\alpha m^2-2\alpha^2m^2)=2\alpha m^2(k-k\alpha)=4\alpha m^2,
\]
then (JT4), Lemma~\ref{tg:lem:slope}(3), $H(w)=2m^2$ and Lemma~\ref{rp:lem:inner}(1),
\[
 4\alpha m^2+k\theta\bigl(\alpha^2m^2+d^2-r-\theta d^2\bigr)\le2\alpha\bigl(E(u;w)+2m^2\bigr)\le2\alpha\langle(k\theta)\cdot\varphi,w\rangle+4\alpha m^2=2\alpha k\theta\langle w,\varphi\rangle+4\alpha m^2 .
\]
Divide by $k\theta>0$ and let $\theta\to0$: $\alpha^2m^2+d^2-r\le2\alpha\langle w,\varphi\rangle$. By the first identity,
\[
 \alpha^2m^2+d^2-r=(1-\beta)^2m^2+\beta^2m^2-m^2+2t-2\beta t=2(1-\beta)(t-\beta m^2).\qedhere
\]
\end{proof}

\begin{proposition}\label{tg:prop:mid}
Let $y,m,w$ be as in \eqref{tg:eq:yfam}, $\beta\ge0$, and let $x,f,t,z=\beta\cdot y,d,\varphi$ be as in Lemma~\ref{tg:lem:prod}. Let $a\ne b$ and $c$ be in $\mathsf P$.
\begin{enumerate}
\item If $k\beta=2$, then $f-t\le\langle x_c,y_a\boxplus x_b\rangle$.
\item If $k\beta=2k-2$, then $m^2-t\le\langle y_c,x_a\boxplus y_b\rangle$.
\end{enumerate}
\end{proposition}

\begin{proof}
In both cases $k|1-\beta|=k-2$, so Lemma~\ref{tg:lem:prod} applies.

(1) Here $\beta=2/k<1$, and Lemma~\ref{tg:lem:prod} gives $t-\beta m^2\le\langle w,\varphi\rangle$. By Lemma~\ref{tg:lem:star}(2) for $\eta=w$,
\begin{equation}\label{tg:eq:i}
 J_v(\beta\cdot y_v,w)\ge\beta m^2\qquad(v\in\mathsf P).
\end{equation}
By Lemma~\ref{tg:lem:slope}(2) for $v=a$, $\eta=w$, (JT1), $w(a)=y_a$ and \eqref{tg:eq:i}, $\langle\varphi,w\rangle\le\langle x_a,y_a\rangle-\beta m^2$. Hence $\langle w,\varphi\rangle=t-\beta m^2$. Put $\Phi=\varphi\boxplus\beta\cdot w$; $H(\Phi)<\infty$ by (JS6) and \eqref{tg:eq:hom}. By Lemma~\ref{rp:lem:inner}(1), (3) in $\mathfrak B$ and the first identity of Lemma~\ref{tg:lem:prod},
\[
\begin{aligned}
 &\|\Phi\|^2=d^2+\beta^2m^2+2\beta(t-\beta m^2)=f,\qquad\langle w,\Phi\rangle\ge\langle w,\varphi\rangle+\beta\|w\|^2=t,\\
 &\langle\varphi,\Phi\rangle\ge\|\varphi\|^2+\beta\langle\varphi,w\rangle=f-\beta t .
\end{aligned}
\]
Let $v\in\mathsf P$. By (JT1), \eqref{gi:eq:CS} and (JS1), $J_v(x_v,\Phi)\le\langle x_v,\Phi(v)\rangle\le\|x_v\|\,\|\Phi\|=f$. By Lemma~\ref{tg:lem:slope}(2) for $\eta=\Phi$ and Lemma~\ref{tg:lem:star}(2),
\[
 J_v(x_v,\Phi)\ge\langle\varphi,\Phi\rangle+J_v(\beta\cdot y_v,\Phi)\ge f-\beta t+\beta\langle w,\Phi\rangle\ge f .
\]
So $J_v(x_v,\Phi)=f$, and $J_v(\beta\cdot y_v,\Phi)\le J_v(x_v,\Phi)-\langle\varphi,\Phi\rangle\le\beta t$. By (JS6), Lemma~\ref{tg:lem:slope}(1), \eqref{tg:eq:hom}, \eqref{tg:eq:i}, $H(w)=2m^2$ and $k\beta=2$,
\[
 E(\beta\cdot y;\Phi)\ge E(\beta\cdot y;\varphi)+\beta E(\beta\cdot y;w)\ge0+\beta(k\beta m^2-2m^2)=0,
\]
so $H(\Phi)\le\sum_vJ_v(\beta\cdot y_v,\Phi)\le k\beta t=2t$. By (JT1) at $c$, $\operatorname{dist}(x_c,\Phi(c))^2=\|x_c\|^2+\|\Phi\|^2-2\langle x_c,\Phi(c)\rangle\le2f-2J_c(x_c,\Phi)=0$, so $\Phi(c)=x_c$. Lemma~\ref{tg:lem:star}(3) for $(u,u')=(y_a,x_b)$, $\eta=\Phi$, and Lemma~\ref{tg:lem:star}(2) for $\theta=1$ give
\[
 \langle x_c,y_a\boxplus x_b\rangle\ge J_a(y_a,\Phi)+J_b(x_b,\Phi)-H(\Phi)\ge\langle w,\Phi\rangle+f-2t\ge f-t .
\]

(2) Here $\beta=2-2/k>1$, and Lemma~\ref{tg:lem:prod} gives $(\beta-1)(\beta m^2-t)\le(\beta-1)\langle w,\varphi\rangle$, so $\beta m^2-t\le\langle w,\varphi\rangle$. By Lemma~\ref{tg:lem:star}(1) for $z=\beta\cdot y_a$ ($\operatorname{dist}(y_a,\beta\cdot y_a)=(\beta-1)m$), $J_a(\beta\cdot y_a,w)\ge(2-\beta)m^2$, and by Lemma~\ref{tg:lem:slope}(2) for $\eta=w$,
\[
 J_a(x_a,w)\ge\langle\varphi,w\rangle+J_a(\beta\cdot y_a,w)\ge\beta m^2-t+(2-\beta)m^2=2m^2-t .
\]
Lemma~\ref{tg:lem:star}(3) for $(u,u')=(x_a,y_b)$, $\eta=w$, with $w(c)=y_c$, $J_b(y_b,w)=m^2$, $H(w)=2m^2$, gives
\[
 \langle y_c,x_a\boxplus y_b\rangle\ge J_a(x_a,w)+m^2-2m^2\ge m^2-t .\qedhere
\]
\end{proof}

\begin{lemma}\label{tg:lem:energy}
Let $P$ be an extremal system on a $G_p$-space $\mathcal M$ and $m^2=\frac12\|p_0\|^2$. Then $y=P^\circ$ and $m$ satisfy \eqref{tg:eq:yfam}, and $\mathfrak J(\frac2{p+1}\cdot P^\circ)=0$.
\end{lemma}

\begin{proof}
$P$ is split by $P$ (Lemma~\ref{te:lem:split}(1)), so Lemma~\ref{tf:lem:mid}(2) for $(X,Z)=(P,P)$ gives $P^\circ(a)\boxplus P^\circ(b)=0$ for $a\ne b$ and $\|P^\circ(v)\|^2=\frac12\|p_0\|^2$; extremality is $\|\mathcal I(\mathsf P,P^\circ;\infty)\|=(p-1)m=(k-2)m$ (Definition~\ref{mp:def:lh}). Let $\beta=\frac2{p+1}$, $y=P^\circ$ and $w$ as in \eqref{tg:eq:yfam}.

By the proof of Lemma~\ref{td:lem:scale}, $\beta\cdot y_a\boxplus\beta\cdot y_b=\beta\cdot0=0$ for $a\ne b$, and $\|\beta\cdot y_v\|=\beta m$. If $m=0$, Lemma~\ref{gi:lem:star}(1) for $\beta\cdot y$ and \eqref{gi:eq:Jnorm} give $\|\mathfrak J(\beta\cdot y)\|\le(k-2)\beta m=0$. Let $m>0$, $v\in\mathsf P$, $\eta\in\mathfrak B$ with $H(\eta)<\infty$, and $D(\zeta)=J_v(y_v,\zeta)-J_v(\beta\cdot y_v,\zeta)$.

Then $\operatorname{dist}(\beta\cdot y_v,y_v)=(1-\beta)m$ and, by (JT1), \eqref{gi:eq:CS} and (JS1), $J_v(\beta\cdot y_v,w)\le\beta m^2$, so
\[
 D(w)\ge(1-\beta)m^2=(1-\beta)m\|w\|.
\]
Lemma~\ref{jt:lem:deficit}(2) gives $(1-\beta)m\langle w,\eta\rangle\le mD(\eta)$. Summing over $v$, with (JT4), $\mathfrak J(y)=(k-2)\cdot w$ and $k(1-\beta)=k-2$,
\[
 E(\beta\cdot y;\eta)\le E(y;\eta)-k(1-\beta)\langle w,\eta\rangle\le(k-2)\langle w,\eta\rangle-(k-2)\langle w,\eta\rangle=0 .
\]
For $\eta=\mathfrak J(\beta\cdot y)$, (JT4) gives $\|\mathfrak J(\beta\cdot y)\|^2=E(\beta\cdot y;\eta)\le0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tf:inp:ineq}]
Put $\beta=\frac2{p+1}=\frac2k$, $m^2=\frac12\|p_0\|^2$, $f=\frac12\|x_0\|^2$ and $t=\frac12\langle x_0,p_0\rangle$. By Definition~\ref{sp:def:energy}(2), $X$ is split by $P$ and $P$ is extremal. Lemma~\ref{tf:lem:mid}(2) for the pairs $(X,X)$ (Lemma~\ref{te:lem:split}(1)) and $(P,X)$ (in the roles of $(X,Z)$ there) gives, for $v\in\mathsf P$,
\[
 \|X^\circ(v)\|^2=f,\qquad\langle P^\circ(v),X^\circ(v)\rangle=t .
\]
Let $z=\beta\cdot P^\circ$ and $x=X^\circ$. By Lemma~\ref{tg:lem:energy}, $\mathfrak J(z)=0$, and $y=P^\circ$ satisfies \eqref{tg:eq:yfam}. By Lemma~\ref{rp:lem:inner}(1), $\operatorname{dist}(z_v,x_v)^2=\beta^2m^2+f-2\beta t=:d^2$ for all $v$.

For $c>0$ and points $u,u'$, Lemma~\ref{rp:lem:inner}(5) for $c$ and for $c^{-1}$, with $c^{-1}\cdot(c\cdot u)=u$, gives $\operatorname{dist}(c\cdot u,c\cdot u')=c\operatorname{dist}(u,u')$; with $2\cdot P^\circ(\infty)=k\cdot z_\infty$, \eqref{gi:eq:Jnorm} and Definition~\ref{sp:def:energy}(2),
\[
 \|\mathfrak J(x)\|=S(X)=\operatorname{dist}\bigl(k\cdot X^\circ(\infty),k\cdot z_\infty\bigr)=kd .
\]
So $z,x,d$ satisfy the hypotheses of Lemma~\ref{tg:lem:slope}; let $\varphi$ be as there.

\emph{First inequality.} Proposition~\ref{tg:prop:mid}(1) for $y=P^\circ$, $k\beta=2$ and $(a,b,c)=(0,\infty,1)$ gives $f-t\le\langle X^\circ(1),P^\circ(0)\boxplus X^\circ(\infty)\rangle$, i.e.\ the first inequality.

\emph{Second inequality.} By Lemma~\ref{td:lem:scale} and Definition~\ref{rp:def:points}(3), $L$ is a system, $p\cdot L=P$ and $P^\circ=p\cdot L^\circ$; so $z=\beta'\cdot L^\circ$ with $\beta'=\frac{2p}{p+1}$, $k\beta'=2k-2$.

By the first paragraph of the proof of Lemma~\ref{gi:lem:scale}, $\|\mathcal I(\mathsf P,P^\circ;\infty)\|=p\|\mathcal I(\mathsf P,L^\circ;\infty)\|$, and $\|P^\circ(\infty)\|=p\|L^\circ(\infty)\|$; so $L$ is extremal, and by Lemma~\ref{tg:lem:energy} $L^\circ$ and $m'$, $m'^2=\frac12\|l_0\|^2$, satisfy \eqref{tg:eq:yfam}. $P$ is split by $X$ (Lemma~\ref{te:lem:split}(3)), so $L$ is split by $X$ (Lemma~\ref{te:lem:split}(4)), and Lemma~\ref{tf:lem:mid}(2) for $(X,L)$ gives $\langle L^\circ(v),X^\circ(v)\rangle=\frac12\langle l_0,x_0\rangle=:t'$.

Proposition~\ref{tg:prop:mid}(2) for $y=L^\circ$, $m'$, $\beta'$, $t'$, the same $x,z,d,\varphi$ and $(a,b,c)=(0,\infty,1)$ gives $m'^2-t'\le\langle L^\circ(1),X^\circ(0)\boxplus L^\circ(\infty)\rangle$, i.e.\ the second inequality.
\end{proof}


\subsection{Improvement of the order: reduction to one step}\label{tg:sss:improve}
We prove that the set of $\tau\ge0$ with $\tau\cdot P\preceq R$ is closed (Lemma~\ref{tg:lem:closed}), and we prove Proposition~\ref{te:inp:improve} from it and from a statement which increases $\tau$ in this set (Proposition~\ref{tg:inp:step}, proved in \S\ref{tj:sss:step}). We use Definition~\ref{td:def:chain}(1), Lemmas~\ref{te:lem:split}, \ref{te:lem:order}, \ref{td:lem:scale}, \ref{wf:lem:trans}(1), Lemma~\ref{gm:lem:split}(2), Lemma~\ref{rp:lem:inner}, and ($\Phi$1), ($\Phi$2) of Proposition~\ref{rp:prop:points}.

For a point $x$, $|\bar x-\bar y|\le\operatorname{dist}(x,y)$ (proof of Lemma~\ref{gm:lem:split}(2)); with ($\Phi$1), ($\Phi$2) and Lemma~\ref{rp:lem:inner}(1),(6), the maps $x\mapsto\bar x$, $(x,y)\mapsto x\boxplus y$, $(x,y)\mapsto\langle x,y\rangle$, $x\mapsto g\cdot x$ ($g\in G_p$) and $(\tau,x)\mapsto\tau\cdot x$ ($\tau\ge0$) are continuous, as $\operatorname{dist}(\tau\cdot x,\tau'\cdot x')\le|\tau-\tau'|\,\|x\|+\tau'\operatorname{dist}(x,x')$.

\begin{lemma}\label{tg:lem:closed}
Let $P,R$ be systems on a $G_p$-space $\mathcal M$ with $P$ split by $R$, and $\tau_n\ge0$ with $\tau_n\to\tau$ and $\tau_n\cdot P\preceq R$ for all $n$. Then $\tau\cdot P\preceq R$.
\end{lemma}

\begin{proof}
Let $U^{(n)}$ be systems such that $\tau_n\cdot P$ and $U^{(n)}$ sum to $R$. By Lemma~\ref{te:lem:order}(1),
\[
 U^{(n)}_F(e_0)=r_0\boxplus\tau_n\cdot p'_0\ \longrightarrow\ a:=r_0\boxplus\tau\cdot p'_0,\qquad U^{(n)}_H(e^*_0)=r'_0\boxplus\tau_n\cdot p_0\ \longrightarrow\ a':=r'_0\boxplus\tau\cdot p_0 .
\]
Let $0\ne d\in V$ and $\varphi$ finite. By Lemma~\ref{wf:lem:trans}(1) there are $g,h\in G_p$ with $ge_0=d$ and $e^*_0\circ h^{-1}=\varphi$; by (X1), $U^{(n)}_F(d)=g\cdot U^{(n)}_F(e_0)\to g\cdot a$ and $U^{(n)}_H(\varphi)=h\cdot U^{(n)}_H(e^*_0)\to h\cdot a'$. Put
\[
 U_F(d)=\lim_nU^{(n)}_F(d),\qquad U_H(\varphi)=\lim_nU^{(n)}_H(\varphi).
\]

Each of (X1)--(X5) for $U^{(n)}$ is an identity between continuous functions of finitely many points of $U^{(n)}$ (for (X1) applied to $g\in G_p$ on both sides), so it passes to the limit: $U$ is a system with $u_0=a$, $u'_0=a'$.

By Lemma~\ref{gm:lem:split}(2), $\tau_n\cdot P$ split by $U^{(n)}$ means $\langle\tau_n\cdot x,u^{(n)}_0\rangle+\langle\tau_n\cdot x,u'^{(n)}_0\rangle=0$ for $x\in\{p_0,p'_0,p_1,p'_1\}$, and $u^{(n)}_0\boxplus u'^{(n)}_0=0$; letting $n\to\infty$, $u_0\boxplus u'_0=0$ and $\tau\cdot P$ is split by $U$.

Finally
\[
 r_0=\tau_n\cdot p_0\boxplus u^{(n)}_0\to\tau\cdot p_0\boxplus u_0,\qquad r'_0=\tau_n\cdot p'_0\boxplus u'^{(n)}_0\to\tau\cdot p'_0\boxplus u'_0.
\]
So $\tau\cdot P$ and $U$ sum to $R$.
\end{proof}

\begin{proposition}[One step of improvement]\label{tg:inp:step}
Let $P,R$ be extremal systems on a $G_p$-space $\mathcal M$ such that $P$ is split by $R$ and for all rational $s,t\ge0$ there are systems $Y,Q$ on $\mathcal M$ such that $s\cdot P$ and $t\cdot R$ sum to $Y$, $(Y,Q)$ satisfies the energy condition, and $P$ and $R$ are split by $Q$. If $1<p\theta$, $\theta<1$ and $\theta\cdot P\preceq R$, then there is $\theta'>\theta$ with $\theta'\cdot P\preceq R$.
\end{proposition}

Proposition~\ref{tg:inp:step} is proved in \S\ref{tj:sss:step}, from the calculus of the defect of three systems (\S\ref{tj:sss:defect}) and the jets of systems dominated by an extremal system (\S\ref{tj:sss:jet}).

\begin{proof}[Proof of Proposition~\ref{te:inp:improve}]
For $0\le\tau\le\tau'$ with $\tau'\cdot P\preceq R$: $\tau\cdot P\preceq\tau'\cdot P$ (Lemma~\ref{te:lem:order}(2)) and $\tau\cdot P$ is split by $R$ (Lemma~\ref{te:lem:split}(4)), so $\tau\cdot P\preceq R$ by Lemma~\ref{te:lem:order}(4). Let $A=\{\tau\in[0,1]:\tau\cdot P\preceq R\}$; then $\min(\theta,1)\in A$, and $\sigma=\sup A\in A$ by Lemma~\ref{tg:lem:closed} for a sequence in $A$ converging to $\sigma$.

If $\sigma=1$, then $P=1\cdot P\preceq R$ (Definition~\ref{rp:def:points}(3)). Otherwise $\theta\le\sigma<1$, so $p\sigma\ge p\theta>1$, and Proposition~\ref{tg:inp:step} for $\sigma$ gives $\theta'>\sigma$ with $\theta'\cdot P\preceq R$; then $\min(\theta',1)\in A$ and $\min(\theta',1)>\sigma$, a contradiction.
\end{proof}


\subsection{The defect of three systems}\label{tj:sss:defect}
We define a pairing $[A,B]$ and a defect $\mathcal N(A,B;Y)$ of systems, we prove that midpoints of sums are sums of midpoints (Lemma~\ref{tj:lem:sum}), we prove the calculus of the defect (Lemmas~\ref{tj:lem:three}, \ref{tj:lem:N}), and we derive the addition and the cancellation of a common summand in $\preceq$ and a second criterion for $\preceq$ (Proposition~\ref{tj:prop:order}). We compute the defect for the systems of \S\ref{tj:sss:jet}.

We use Definition~\ref{td:def:chain}(1), Lemmas~\ref{td:lem:scale}, \ref{te:lem:split}, \ref{tf:lem:bil}, \ref{te:lem:order}, \ref{tf:lem:mid}, Propositions~\ref{te:inp:box}, \ref{tf:prop:crit}, \eqref{wl:eq:g}, \eqref{wl:eq:scal}, and Lemmas~\ref{gm:lem:split}, \ref{rp:lem:inner}. Throughout, $\mathcal M$ is a $G_p$-space, ``system'' means line-hyperplane system on $\mathcal M$, $\mathsf P=\mathbb P^1(\F_p)$, and $d_s,\varphi_s$ ($s\in\mathsf P$) are as in \S\ref{mp:sss:defs}. For systems $A,B,Y$ put
\begin{equation}\label{tj:eq:N}
 [A,B]=\langle A_F(e_0),B_F(e_0)\rangle,\qquad \mathcal N(A,B;Y)=-\bigl\langle Y^\circ(1),A^\circ(0)\boxplus B^\circ(\infty)\bigr\rangle .
\end{equation}
By Lemma~\ref{rp:lem:inner}(1), $[A,B]=[B,A]$ and $[a\cdot A,b\cdot B]=ab\,[A,B]$ for $a,b\ge0$. If $Z$ is split by $X$, then Lemma~\ref{tf:lem:mid}(2) for $(X,Z)$, and for $(X,X)$ (Lemma~\ref{te:lem:split}(1)), gives for $s\ne t$ in $\mathsf P$
\begin{equation}\label{tj:eq:mid}
 \begin{gathered}
 \langle Z^\circ(s),X^\circ(s)\rangle=\tfrac12[Z,X],\quad\langle Z^\circ(s),X^\circ(t)\rangle=-\tfrac12[Z,X],\\
 \|X^\circ(s)\|^2=\tfrac12[X,X],\quad X^\circ(s)\boxplus X^\circ(t)=0,
 \end{gathered}
\end{equation}
$X^\circ(s),X^\circ(t)$ are opposite, and $Z^\circ(s)$ is split by $(X^\circ(s),X^\circ(t))$ (splitting by a pair is symmetric in the pair, \S\ref{gm:sss:model}).

\begin{lemma}\label{tj:lem:three}
\begin{enumerate}
\item For distinct $s,t,u\in\mathsf P$ there is $g\in G_p$ with $g\cdot Y^\circ(0)=Y^\circ(s)$, $g\cdot Y^\circ(\infty)=Y^\circ(t)$ and $g\cdot Y^\circ(1)=Y^\circ(u)$ for every system $Y$.
\item For systems $X,Y$ and $s\in\mathsf P$, $\operatorname{dist}(X^\circ(s),Y^\circ(s))=\operatorname{dist}(X^\circ(\infty),Y^\circ(\infty))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $U=\F_pe_0+\F_pe_1$ and $V_{\ge2}=\sum_{l\ge2}\F_pe_l$. The vectors $d_v$ ($v\in\mathsf P$) are pairwise linearly independent, so $d_u=a\,d_s+b\,d_t$ with $a,b\in\F_p^\times$. Let $ge_0=a\,d_s$, $ge_1=b\,d_t$ and $ge_l=e_l$ ($l\ge2$); then $g\in G_p$ and
\[
 gd_0=a\,d_s,\qquad gd_\infty=b\,d_t,\qquad gd_1=d_u .
\]
Let $(v,v')\in\{(0,s),(\infty,t),(1,u)\}$. The form $\varphi_v\circ g^{-1}$ is finite and vanishes on $V_{\ge2}$ and on $gd_v\in\F_p^\times d_{v'}$. A form vanishing on $V_{\ge2}$ is determined by its restriction to $U$, and those vanishing at $d_{v'}$ form the line $\F_p\varphi_{v'}$; so $\varphi_v\circ g^{-1}\in\F_p^\times\varphi_{v'}$.

By (X1), (X2), $g\cdot Y_F(d_v)=Y_F(d_{v'})$ and $g\cdot Y_H(\varphi_v)=Y_H(\varphi_{v'})$; as $g\cdot$ commutes with $\boxplus$ and $\frac12\cdot$ (\S\ref{wl:sss:pairs}), $g\cdot Y^\circ(v)=Y^\circ(v')$.

(2) For $t\ne s$, $g_{s,t}\cdot X^\circ(0)=X^\circ(s)$ and $g_{s,t}\cdot Y^\circ(0)=Y^\circ(s)$ (\S\ref{wl:sss:pairs}), and $g_{s,t}\cdot$ is an isometry; so $\operatorname{dist}(X^\circ(s),Y^\circ(s))=\operatorname{dist}(X^\circ(0),Y^\circ(0))$ for all $s$.
\end{proof}

\begin{lemma}\label{tj:lem:sum}
Let $Y,U,Z,W,X$ be systems and $c>0$.
\begin{enumerate}
\item If $Y$ and $U$ sum to $Z$, then $Z^\circ(s)=Y^\circ(s)\boxplus U^\circ(s)$ for $s\in\mathsf P$.
\item If $Y$ and $U$ sum to $Z$ and $Y,U$ are split by $W$, then $Z$ is split by $W$ and $[Z,W]=[Y,W]+[U,W]$.
\item If $X$ is split by $W$, then $[X,W]\ge0$.
\item If $X\preceq c\cdot W$, then $X$ is split by $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{te:lem:order}(1), $z_0=y_0\boxplus u_0$ and $z'_1=y'_1\boxplus u'_1$. By Lemma~\ref{te:lem:split}(1),(3), $y_0$ is split by $(u_0,u'_0)$, and $y'_1,u'_1$ are split by $(y_0,y'_0)$ and by $(u_0,u'_0)$. Lemma~\ref{tf:lem:bil}(2) for the pairs $(y_0,y'_0)$, $(u_0,u'_0)$ and $(x,y)=(y'_1,u'_1)$, and \eqref{wl:eq:scal} give
\[
 Z^\circ(0)=\tfrac12\cdot\bigl((y_0\boxplus u_0)\boxplus(y'_1\boxplus u'_1)\bigr)=\tfrac12\cdot\bigl((y_0\boxplus y'_1)\boxplus(u_0\boxplus u'_1)\bigr)=Y^\circ(0)\boxplus U^\circ(0).
\]
For $s\in\mathsf P$ apply $g_{s,t}$ ($t\ne s$), which commutes with $\boxplus$ and maps the midpoint at $0$ of every system to its midpoint at $s$ (\S\ref{wl:sss:pairs}).

(2) Lemma~\ref{te:lem:order}(3) gives the splitting. By Lemma~\ref{te:lem:split}(3), $w_0$ and $y_0$ are split by $(u_0,u'_0)$, so Lemma~\ref{tf:lem:bil}(1) and Lemma~\ref{rp:lem:inner}(1) give $[Z,W]=\langle w_0,y_0\boxplus u_0\rangle=\langle w_0,y_0\rangle+\langle w_0,u_0\rangle$.

(3) By \eqref{tj:eq:mid} for $(X,W)$ in the roles of $(Z,X)$, and Lemma~\ref{gm:lem:split}(2) for the opposite pair $(W^\circ(0),W^\circ(\infty))$ and the point $X^\circ(1)$,
\[
 -[X,W]=\langle X^\circ(1),W^\circ(0)\rangle+\langle X^\circ(1),W^\circ(\infty)\rangle\le0 .
\]

(4) $X$ is split by $c\cdot W$ (Definition~\ref{td:def:chain}(1)); by Lemma~\ref{te:lem:split}(4) for $(s,t)=(1,c^{-1})$, Lemma~\ref{td:lem:scale} and Definition~\ref{rp:def:points}(3), $X=1\cdot X$ is split by $c^{-1}\cdot(c\cdot W)=W$.
\end{proof}

\begin{lemma}\label{tj:lem:N}
Let $A,B,C,A',B',Y,Z,L$ be systems, $a,b,s,t\ge0$.
\begin{enumerate}
\item For distinct $u,v,w\in\mathsf P$, $\mathcal N(A,B;Y)=-\langle Y^\circ(w),A^\circ(u)\boxplus B^\circ(v)\rangle$.
\item $\mathcal N(A,B;Y)=\mathcal N(B,A;Y)$ and $\mathcal N(a\cdot A,a\cdot B;b\cdot Y)=ab\,\mathcal N(A,B;Y)$.
\item If $A$ and $C$ sum to $A'$, and $B$ and $C$ sum to $B'$, then $\mathcal N(A',B';Y)=\mathcal N(A,B;Y)$.
\item If $B$ and $Z$ sum to $A$, and $Z$ is split by $Y$, then $\mathcal N(A,B;Y)=\frac12[Z,Y]$.
\item If $A\preceq B$ and $A,B$ are split by $Y$, then $\mathcal N(B,A;Y)=\frac12([B,Y]-[A,Y])$.
\item If $L$ is split by $Y$, then $\mathcal N(s\cdot L,t\cdot L;Y)=\frac12|s-t|\,[L,Y]$; in particular $\mathcal N(L,L;L)=0$.
\item Let $A_1,A_2$ sum to $A$ and $B_1,B_2$ sum to $B$, and let $A_i$ be split by $B_j$ ($i,j\in\{1,2\}$). Then $\mathcal N(A,B;Y)\le\mathcal N(A_1,B_1;Y)+\mathcal N(A_2,B_2;Y)$.
\item If $A$ is split by $B$ and by $C$, and $B$ is split by $C$, then $\mathcal N(A,C;Y)\le\mathcal N(A,B;Y)+\mathcal N(B,C;Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Apply the element $g$ of Lemma~\ref{tj:lem:three}(1) for $(s,t,u)=(u,v,w)$; $g\cdot$ commutes with $\boxplus$ and preserves $\langle\cdot,\cdot\rangle$.

(2) The first identity is (1) for $(u,v,w)=(\infty,0,1)$ with Lemma~\ref{rp:lem:inner}(2). The second follows from $(c\cdot X)^\circ=c\cdot X^\circ$ (Lemma~\ref{td:lem:scale}), \eqref{wl:eq:scal} and Lemma~\ref{rp:lem:inner}(1).

(3) Put $n=C^\circ(0)$, $n'=C^\circ(\infty)$; they are opposite, and $A^\circ(0)$, $B^\circ(\infty)$ are split by $(n,n')$, by \eqref{tj:eq:mid} ($A$ and $B$ are split by $C$). Lemma~\ref{tf:lem:bil}(2) for the pairs $(n,n')$, $(n',n)$ and $(x,y)=(A^\circ(0),B^\circ(\infty))$ ($n$ is split by $(n',n)$, Lemma~\ref{gm:lem:split}(3)), Lemma~\ref{tj:lem:sum}(1) and Lemma~\ref{rp:lem:inner}(2) give
\[
 A'^\circ(0)\boxplus B'^\circ(\infty)=\bigl(n\boxplus A^\circ(0)\bigr)\boxplus\bigl(n'\boxplus B^\circ(\infty)\bigr)=(n\boxplus n')\boxplus\bigl(A^\circ(0)\boxplus B^\circ(\infty)\bigr)=A^\circ(0)\boxplus B^\circ(\infty).
\]

(4) $Z$ is split by $B$ (Lemma~\ref{te:lem:split}(3)), so $Z^\circ(0)$ is split by $(B^\circ(0),B^\circ(\infty))$ by \eqref{tj:eq:mid}. Lemma~\ref{tj:lem:sum}(1), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4) give $A^\circ(0)\boxplus B^\circ(\infty)=(Z^\circ(0)\boxplus B^\circ(0))\boxplus B^\circ(\infty)=Z^\circ(0)$, and \eqref{tj:eq:mid} for $(Y,Z)$ in the roles of $(X,Z)$ gives $\mathcal N(A,B;Y)=-\langle Z^\circ(0),Y^\circ(1)\rangle=\frac12[Z,Y]$.

(5) Let $A$ and $D$ sum to $B$. By Lemma~\ref{te:lem:order}(3), $D$ is split by $Y$. By (4) for $(B,A,D)$ in the roles of $(A,B,Z)$ and Lemma~\ref{tj:lem:sum}(2), $\mathcal N(B,A;Y)=\frac12[D,Y]=\frac12([B,Y]-[A,Y])$.

(6) By (2) we may assume $t\le s$. By Lemma~\ref{te:lem:order}(2), $t\cdot L\preceq s\cdot L$, and $s\cdot L$, $t\cdot L$ are split by $Y$ (Lemma~\ref{te:lem:split}(3),(4)); (5) gives $\mathcal N(s\cdot L,t\cdot L;Y)=\frac12(s-t)[L,Y]$.

(7) Put
\[
 a_i=A_i^\circ(0),\qquad a'_i=A_i^\circ(\infty),\qquad b_i=B_i^\circ(\infty),\qquad b'_i=B_i^\circ(0).
\]
The pairs $(a_2,a'_2)$, $(b_2,b'_2)$ are opposite; by \eqref{tj:eq:mid} (with Lemma~\ref{te:lem:split}(3)), $a_2$ is split by $(b_2,b'_2)$, $a_1$ and $b_1$ are split by $(a_2,a'_2)$ and by $(b_2,b'_2)$. Lemma~\ref{tf:lem:bil}(2) for these pairs and $(x,y)=(a_1,b_1)$, Lemma~\ref{tj:lem:sum}(1) and Lemma~\ref{rp:lem:inner}(2),(3) give
\[
 A^\circ(0)\boxplus B^\circ(\infty)=(a_2\boxplus a_1)\boxplus(b_2\boxplus b_1)=(a_2\boxplus b_2)\boxplus(a_1\boxplus b_1),
\]
\[
 \bigl\langle Y^\circ(1),A^\circ(0)\boxplus B^\circ(\infty)\bigr\rangle\ge\langle Y^\circ(1),a_1\boxplus b_1\rangle+\langle Y^\circ(1),a_2\boxplus b_2\rangle .
\]

(8) By Proposition~\ref{te:inp:box} and Lemma~\ref{te:lem:split}(3) there are systems $S,T$ such that $A$ and $B$ sum to $S$, and $C$ and $B$ sum to $T$. By (3) with the common summand $B$, $\mathcal N(S,T;Y)=\mathcal N(A,C;Y)$. By Lemma~\ref{te:lem:order}(1), $B$ and $C$ sum to $T$; (7) for $(A_1,A_2,B_1,B_2)=(A,B,B,C)$ ($B$ is split by $B$, Lemma~\ref{te:lem:split}(1)) gives $\mathcal N(S,T;Y)\le\mathcal N(A,B;Y)+\mathcal N(B,C;Y)$.
\end{proof}

\begin{proposition}\label{tj:prop:order}
Let $A,B,C,A',B',L$ be systems.
\begin{enumerate}
\item If $A$ and $C$ sum to $A'$, $B$ and $C$ sum to $B'$, and $A\preceq B$, then $A'\preceq B'$.
\item If $A$ and $C$ sum to $A'$, $B$ and $C$ sum to $B'$, $A$ is split by $B$ and $A'\preceq B'$, then $A\preceq B$.
\item If $A\preceq L$, $A$ is split by $B$, $B$ is split by $L$ and $\mathcal N(B,A;L)\le\frac12([B,L]-[A,L])$, then $A\preceq B$.
\end{enumerate}
\end{proposition}

\begin{proof}
In (1) and (2), $A,B,C$ are pairwise split (Definition~\ref{td:def:chain}(1), Lemma~\ref{te:lem:split}(1),(3)), so by Lemma~\ref{tj:lem:sum}(2) each of $A,B,C$ is split by $A'$ and by $B'$, and $A'$ is split by $B'$; and for $W\in\{A,A'\}$
\begin{equation}\label{tj:eq:add}
 [B',W]-[A',W]=\bigl([B,W]+[C,W]\bigr)-\bigl([A,W]+[C,W]\bigr)=[B,W]-[A,W].
\end{equation}

(1) By Lemma~\ref{tj:lem:N}(3), (5) and \eqref{tj:eq:add} for $W=A'$, $\mathcal N(B',A';A')=\mathcal N(B,A;A')=\frac12([B',A']-[A',A'])$; Proposition~\ref{tf:prop:crit} for $(X,Z)=(A',B')$ (in the notation \eqref{tj:eq:N} its hypothesis is $\mathcal N(Z,X;X)\le\frac12([Z,X]-[X,X])$) gives $A'\preceq B'$.

(2) By Lemma~\ref{tj:lem:N}(3), (5) and \eqref{tj:eq:add} for $W=A$, $\mathcal N(B,A;A)=\mathcal N(B',A';A)=\frac12([B',A]-[A',A])=\frac12([B,A]-[A,A])$; Proposition~\ref{tf:prop:crit} for $(X,Z)=(A,B)$ gives $A\preceq B$.

(3) Let $A$ and $D$ sum to $L$. By Lemma~\ref{te:lem:order}(3) ($A$ and $L$ are split by $B$), $D$ is split by $B$; and $A,D$ are split by $L$ (Lemma~\ref{te:lem:split}(1),(3), Lemma~\ref{tj:lem:sum}(2)). By Proposition~\ref{te:inp:box} and Lemma~\ref{te:lem:split}(3) there is a system $E$ such that $B$ and $D$ sum to $E$; $E$ is split by $L$ (Lemma~\ref{tj:lem:sum}(2)). By Lemma~\ref{tj:lem:N}(3) and Lemma~\ref{tj:lem:sum}(2),
\[
 \begin{aligned}
 \mathcal N(E,L;L)=\mathcal N(B,A;L)&\le\tfrac12([B,L]-[A,L])\\
 &=\tfrac12\bigl(([B,L]+[D,L])-([A,L]+[D,L])\bigr)=\tfrac12([E,L]-[L,L]).
 \end{aligned}
\]
Proposition~\ref{tf:prop:crit} for $(X,Z)=(L,E)$ gives $L\preceq E$, and (2) for $C=D$, $(A',B')=(L,E)$ gives $A\preceq B$.
\end{proof}


\subsection{Jets of systems dominated by an extremal system}\label{tj:sss:jet}
We compute the jet functionals of the midpoints of a system split by an extremal system $L$ on two kinds of elements of $\mathfrak B$: comparison points attached to $L$ and a second system $G$ (Lemma~\ref{tj:lem:frameE}), which exist for the element $(p-1)^{-1}\cdot\mathfrak J(L^\circ)$ and whenever $G\preceq c\cdot L$ (Proposition~\ref{tj:prop:jet}); and we derive a lower bound for the defect (Lemma~\ref{tj:lem:cone}) and two bounds for energies (Lemma~\ref{tj:lem:S}). We apply this calculation in \S\ref{tj:sss:step}.

This is the analogue for systems of Proposition~\ref{gi:inp:jet}, and the proof follows that of Proposition~\ref{gi:inp:jet}. We use the notation of \S\ref{tg:sss:ineq} ($\mathfrak B$, $J_s$, $H$, $E(u;\xi)=E_{\mathsf P}(u;\xi)$, $\mathfrak J(u)=\mathfrak J(\mathsf P,u)$, (JS1)--(JS7), (JT1), (JT2), (JT4), the points $x^\flat\in\mathfrak B$ and Proposition~\ref{jt:prop:metric}), comparison points (Definition~\ref{gj:def:frame}, Lemma~\ref{gj:lem:frame}), Lemmas~\ref{gi:lem:two}, \ref{jt:lem:deficit}, \eqref{gj:eq:full}, \eqref{gi:eq:Jnorm}, Lemma~\ref{gi:lem:star}(2) in the form stated after \eqref{tg:eq:yfam}, Lemma~\ref{tg:lem:energy}, Proposition~\ref{gm:prop:satproj}(3), the energies of Definition~\ref{sp:def:energy}, and \S\ref{tj:sss:defect}. Throughout, $p$ is odd and $\mathcal M$ is a $G_p$-space; $k=|\mathsf P|=p+1\ge4$.

\begin{lemma}\label{tj:lem:frameE}
Let $L,G,Z$ be systems with $Z$ split by $L$, and $\xi\in\mathfrak B$ with $H(\xi)=[L,G]$ such that for all distinct $a,b,c\in\mathsf P$, $\xi$ is a comparison point for $(a,b,c;L^\circ(a),L^\circ(b),G^\circ(c))$ and $J_a(L^\circ(a),\xi)=\frac12[L,G]$. Then
\[
 E(Z^\circ;\xi)=\tfrac{p-1}2[L,G]-(p+1)\,\mathcal N(Z,L;G).
\]
\end{lemma}

\begin{proof}
Let $s\in\mathsf P$ and $t,u\in\mathsf P$ with $s,t,u$ distinct. By \eqref{tj:eq:mid}, $L^\circ(s),L^\circ(t)$ are opposite and $Z^\circ(s)$ is split by $(L^\circ(s),L^\circ(t))$. Lemma~\ref{gj:lem:frame}(3) for the comparison point $\xi$ for $(s,t,u;L^\circ(s),L^\circ(t),G^\circ(u))$ and Lemma~\ref{tj:lem:N}(1) give
\[
 J_s(Z^\circ(s),\xi)=J_s(L^\circ(s),\xi)+\bigl\langle G^\circ(u),Z^\circ(s)\boxplus L^\circ(t)\bigr\rangle=\tfrac12[L,G]-\mathcal N(Z,L;G).
\]
Sum over the $p+1$ nodes and subtract $H(\xi)=[L,G]$.
\end{proof}

\begin{proposition}\label{tj:prop:jet}
Let $L$ be an extremal system and $w=(p-1)^{-1}\cdot\mathfrak J(L^\circ)$.
\begin{enumerate}
\item $H(w)=[L,L]$, $\|w\|^2=\frac12[L,L]$, $w(s)=L^\circ(s)$ ($s\in\mathsf P$), and $E(Z^\circ;w)=\frac{p-1}2[L,L]-(p+1)\mathcal N(Z,L;L)$ for every system $Z$ split by $L$.
\item Let $G$ be a system and $c>0$ with $G\preceq c\cdot L$. There is $\xi\in\mathfrak B$ with $H(\xi)<\infty$, $\|\xi\|^2=\frac12[G,G]$, $\xi(s)=G^\circ(s)$ ($s\in\mathsf P$), and
\[
 E(Z^\circ;\xi)=\tfrac{p-1}2[L,G]-(p+1)\,\mathcal N(Z,L;G)\qquad\text{for every system $Z$ split by $L$.}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $m^2=\frac12[L,L]$. By Lemma~\ref{tg:lem:energy} and the statement after \eqref{tg:eq:yfam} (with $k-2=p-1$), $H(w)=2m^2$, $\|w\|=m$, $J_v(L^\circ(v),w)=m^2$ and $w(v)=L^\circ(v)$ for $v\in\mathsf P$. For distinct $a,b,c\in\mathsf P$, $L^\circ(a),L^\circ(b)$ are opposite (\eqref{tj:eq:mid}), $H(w)=J_a(L^\circ(a),w)+J_b(L^\circ(b),w)$ and $\|L^\circ(c)\|^2+\|w\|^2=2m^2=2J_c(L^\circ(c),w)$; so $w$ is a comparison point for $(a,b,c;L^\circ(a),L^\circ(b),L^\circ(c))$, and Lemma~\ref{tj:lem:frameE} for $G=L$ gives the energy.

(2) \emph{Reduction to $G\preceq L$.} Let $\vartheta=c+1$. By Lemma~\ref{tj:lem:sum}(4), $G$ is split by $L$, hence by $\vartheta\cdot L$ (Lemma~\ref{te:lem:split}(4)); as $c\cdot L\preceq\vartheta\cdot L$ (Lemma~\ref{te:lem:order}(2)), Lemma~\ref{te:lem:order}(4) gives $G\preceq\vartheta\cdot L$, and Lemma~\ref{te:lem:order}(2) and Lemma~\ref{td:lem:scale} give $G'=\vartheta^{-1}\cdot G\preceq L$.

If $\xi'$ has the asserted properties for $G'$, then $\xi=\vartheta\cdot\xi'$ has them for $G=\vartheta\cdot G'$: by (JS4), $H(\xi)=\vartheta H(\xi')$ and $E(Z^\circ;\xi)=\vartheta E(Z^\circ;\xi')$; $\|\xi\|^2=\vartheta^2\|\xi'\|^2=\frac12\vartheta^2[G',G']=\frac12[G,G]$ (Lemma~\ref{rp:lem:inner}(1) in $\mathfrak B$); $\xi(s)=\vartheta\cdot G'^\circ(s)=G^\circ(s)$ by (JS1) and Lemma~\ref{td:lem:scale}; and $\vartheta[L,G']=[L,G]$, $\vartheta\,\mathcal N(Z,L;G')=\mathcal N(Z,L;G)$ (Lemma~\ref{tj:lem:N}(2)). So assume $G\preceq L$, and let $B$ be a system such that $G$ and $B$ sum to $L$.

\emph{Pairings.} By Definition~\ref{td:def:chain}(1), Lemma~\ref{te:lem:split}(1),(3) and Lemma~\ref{tj:lem:sum}(2), any two of $G,B,L$ are split by each other. By \eqref{tj:eq:mid} and Lemma~\ref{tj:lem:sum}(2), for $s\ne t$ in $\mathsf P$,
\begin{gather}
 \langle L^\circ(s),B^\circ(s)\rangle=\tfrac12[L,B],\qquad\langle L^\circ(s),B^\circ(t)\rangle=-\tfrac12[L,B],\qquad\langle G^\circ(s),B^\circ(t)\rangle=-\tfrac12[G,B],\label{tj:eq:pair}\\
 [L,L]=[L,G]+[L,B],\qquad[L,G]=[G,G]+[G,B],\qquad[L,B]=[G,B]+[B,B].\label{tj:eq:lin}
\end{gather}
For $c\ne e$ in $\mathsf P$, $G^\circ(c)$ is split by $(B^\circ(c),B^\circ(e))$ (\eqref{tj:eq:mid}), so Lemma~\ref{tj:lem:sum}(1), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4) give
\begin{equation}\label{tj:eq:LB}
 L^\circ(c)\boxplus B^\circ(e)=\bigl(G^\circ(c)\boxplus B^\circ(c)\bigr)\boxplus B^\circ(e)=G^\circ(c).
\end{equation}

\emph{The elements $\eta_e$.} Let $w$ be as in (1); it is a comparison point for $(a,b,c;L^\circ(a),L^\circ(b),L^\circ(c))$ for all distinct $a,b,c$. For $e\in\mathsf P$ put $\eta_e=w\boxplus B^\circ(e)^\flat\in\mathfrak B$; $H(\eta_e)<\infty$ by (JS4) and (JS6).

Let $e,t,u\in\mathsf P$ be distinct. $B^\circ(e)$ is split by $(L^\circ(e),L^\circ(t))$ (\eqref{tj:eq:mid}), so Lemma~\ref{gj:lem:frame}(2) for the comparison point $w$ for $(e,t,u;L^\circ(e),L^\circ(t),L^\circ(u))$ and \eqref{tj:eq:pair} give $\langle w,B^\circ(e)^\flat\rangle=\langle L^\circ(u),B^\circ(e)\rangle=-\frac12[L,B]$.

By Lemma~\ref{rp:lem:inner}(3) in $\mathfrak B$, Proposition~\ref{jt:prop:metric}(5), \eqref{tj:eq:mid} and \eqref{tj:eq:lin},
\begin{gather}
 \|\eta_e\|^2=\|w\|^2+\|B^\circ(e)\|^2+2\langle w,B^\circ(e)^\flat\rangle=\tfrac12[L,L]+\tfrac12[B,B]-[L,B]=\tfrac12[G,G],\label{tj:eq:norm}\\
 \langle w,\eta_e\rangle\ge\|w\|^2+\langle w,B^\circ(e)^\flat\rangle=\tfrac12[L,L]-\tfrac12[L,B]=\tfrac12[L,G].\label{tj:eq:weta}
\end{gather}

\emph{Comparison points $\eta_e$.} Let $s,e,c\in\mathsf P$ be distinct, $N=\{s,e,c\}$ and $u=(L^\circ(s),L^\circ(e),G^\circ(c))$. By (JS4) and \eqref{tj:eq:pair}, $E_N(u;B^\circ(e)^\flat)=-\frac12[L,B]+\frac12[L,B]-\frac12[G,B]=-\frac12[G,B]$, and by the values of $w$, $E_N(u;w)=J_c(G^\circ(c),w)$. By \eqref{tj:eq:LB}, (JS5) and the pairing of $w$,
\[
 J_c(G^\circ(c),w)=J_c\bigl(L^\circ(c)\boxplus B^\circ(e),w\bigr)\ge J_c(L^\circ(c),w)+\langle B^\circ(e)^\flat,w\rangle=\tfrac12[L,L]-\tfrac12[L,B]=\tfrac12[L,G].
\]
Put
\[
 A=J_s(L^\circ(s),\eta_e)+J_e(L^\circ(e),\eta_e)-H(\eta_e),\qquad C=J_c(G^\circ(c),\eta_e).
\]
By (JS6) and \eqref{tj:eq:lin},
\[
 A+C=E_N(u;\eta_e)\ge E_N(u;w)+E_N(u;B^\circ(e)^\flat)\ge\tfrac12[L,G]-\tfrac12[G,B]=\tfrac12[G,G].
\]
By Lemma~\ref{gi:lem:two}, $A\le0$; by \eqref{gj:eq:full}, \eqref{tj:eq:mid} and \eqref{tj:eq:norm},
\[
 2C\le\|G^\circ(c)\|^2+\|\eta_e\|^2=[G,G].
\]
Hence $A=0$ and $2C=\|G^\circ(c)\|^2+\|\eta_e\|^2$: $\eta_e$ is a comparison point for $(s,e,c;L^\circ(s),L^\circ(e),G^\circ(c))$.

\emph{Independence of $e$.} Let $e\ne e'$ in $\mathsf P$ and $c\in\mathsf P\smallsetminus\{e,e'\}$. $B^\circ(e)$ is split by $(L^\circ(e),L^\circ(e'))$, and Lemma~\ref{gj:lem:frame}(2) for the comparison point $\eta_{e'}$ for $(e,e',c;L^\circ(e),L^\circ(e'),G^\circ(c))$ and \eqref{tj:eq:pair} give $\langle\eta_{e'},B^\circ(e)^\flat\rangle=\langle G^\circ(c),B^\circ(e)\rangle=-\frac12[G,B]$.

By Lemma~\ref{rp:lem:inner}(3), \eqref{tj:eq:weta} for $e'$ and \eqref{tj:eq:lin}, $\langle\eta_{e'},\eta_e\rangle\ge\langle\eta_{e'},w\rangle+\langle\eta_{e'},B^\circ(e)^\flat\rangle\ge\frac12[L,G]-\frac12[G,B]=\frac12[G,G]$, so $\operatorname{dist}(\eta_e,\eta_{e'})^2\le0$ by \eqref{tj:eq:norm}. Let $\xi=\eta_e$ ($e\in\mathsf P$).

Then $H(\xi)<\infty$, $\|\xi\|^2=\frac12[G,G]$, and $\xi$ is a comparison point for $(a,b,c;L^\circ(a),L^\circ(b),G^\circ(c))$ for all distinct $a,b,c\in\mathsf P$.

\emph{Values of $\xi$.} Let $s\in\mathsf P$. Lemma~\ref{gj:lem:frame}(1) gives $\xi(s)=G^\circ(s)$. By (JT1) and \eqref{tj:eq:mid}, $J_s(L^\circ(s),\xi)\le\langle L^\circ(s),G^\circ(s)\rangle=\frac12[L,G]$. Lemma~\ref{jt:lem:deficit}(1) for $(w,\xi)$ and $(z,z')=(0,L^\circ(s))$, with $D(\zeta)=J_s(L^\circ(s),\zeta)$ (\eqref{gj:eq:full}) and
\[
 \delta=\frac12[L,L]+\|w\|^2-2J_s(L^\circ(s),w)=0,
\]
and \eqref{tj:eq:weta} give $J_s(L^\circ(s),\xi)\ge\langle w,\xi\rangle\ge\frac12[L,G]$.

For $a\ne b$ in $\mathsf P$, Definition~\ref{gj:def:frame} and Lemma~\ref{gi:lem:two} give $H(\xi)\le J_a(L^\circ(a),\xi)+J_b(L^\circ(b),\xi)=[L,G]\le H(\xi)$. Lemma~\ref{tj:lem:frameE} gives the energy.
\end{proof}

\begin{lemma}\label{tj:lem:cone}
Let $P,R$ be extremal systems with $P$ split by $R$, $\beta=\frac2{p+1}$, and $G$ a system with $G\preceq c\cdot R$ for some $c>0$. Then
\[
 \tfrac{p-1}2[R,G]\le(p+1)\,\mathcal N(\beta\cdot P,R;G).
\]
\end{lemma}

\begin{proof}
Let $\xi$ be as in Proposition~\ref{tj:prop:jet}(2) for $L=R$. The system $\beta\cdot P$ is split by $R$ (Lemma~\ref{te:lem:split}(4)) and $(\beta\cdot P)^\circ=\beta\cdot P^\circ$ (Lemma~\ref{td:lem:scale}). By (JT4) and Lemma~\ref{tg:lem:energy}, $E(\beta\cdot P^\circ;\xi)\le\langle\mathfrak J(\beta\cdot P^\circ),\xi\rangle=0$, and Proposition~\ref{tj:prop:jet}(2) for $Z=\beta\cdot P$ gives the claim.
\end{proof}

\begin{lemma}\label{tj:lem:S}
Let $X$ be a system.
\begin{enumerate}
\item If $L$ is an extremal system, then $S(X)\le\operatorname{dist}\bigl((p+1)\cdot X^\circ(\infty),2\cdot L^\circ(\infty)\bigr)$.
\item If $R$ is an extremal system and $X$ is split by $R$, then
\[
 S(X)^2\le S(R)^2-2(p^2-1)\,\mathcal N(X,R;R)+(p+1)^2\operatorname{dist}\bigl(X^\circ(\infty),R^\circ(\infty)\bigr)^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\beta=\frac2{p+1}$. By Lemma~\ref{tg:lem:energy} and \eqref{gi:eq:Jnorm}, $\mathcal I(\mathsf P,\beta\cdot L^\circ;\infty)=\mathfrak J(\beta\cdot L^\circ)(\infty)=0$. By \eqref{gi:eq:Jnorm} and Proposition~\ref{gm:prop:satproj}(3) (as in the proof of Lemma~\ref{tg:lem:slope}(3)), Lemma~\ref{tj:lem:three}(2) for the systems $X$ and $\beta\cdot L$ ($(\beta\cdot L)^\circ=\beta\cdot L^\circ$, Lemma~\ref{td:lem:scale}), and $(p+1)\operatorname{dist}(x,y)=\operatorname{dist}((p+1)\cdot x,(p+1)\cdot y)$ (proof of Proposition~\ref{tf:inp:ineq}) with \eqref{wl:eq:scal},
\[
 \begin{aligned}
 S(X)=\|\mathcal I(\mathsf P,X^\circ;\infty)\|&\le\sum_{v\in\mathsf P}\operatorname{dist}\bigl(X^\circ(v),\beta\cdot L^\circ(v)\bigr)\\
 &=(p+1)\operatorname{dist}\bigl(X^\circ(\infty),\beta\cdot L^\circ(\infty)\bigr)=\operatorname{dist}\bigl((p+1)\cdot X^\circ(\infty),2\cdot L^\circ(\infty)\bigr).
 \end{aligned}
\]

(2) Let $w$ be as in Proposition~\ref{tj:prop:jet}(1) for $L=R$, $h=\mathfrak J(R^\circ)=(p-1)\cdot w$, $h'=\mathfrak J(X^\circ)$, $d=\operatorname{dist}(h,h')$ and $D=\sum_{v\in\mathsf P}\operatorname{dist}(X^\circ(v),R^\circ(v))=(p+1)\operatorname{dist}(X^\circ(\infty),R^\circ(\infty))$ (Lemma~\ref{tj:lem:three}(2)).

By \eqref{gi:eq:Jnorm} and Definition~\ref{sp:def:energy}(1), $\|h\|=S(R)$ and $\|h'\|=S(X)$, and by (JT4), $E(R^\circ;h)=\|h\|^2$, $E(X^\circ;h')=\|h'\|^2$ and $E(R^\circ;h')\le\langle h,h'\rangle$.

The second inequality of (JT2) at each $v\in\mathsf P$ for $(z,z')=(X^\circ(v),R^\circ(v))$ and $(\xi,\eta)=(h',h)$, summed over $v$ (the terms $H(h')$, $H(h)$ cancel), gives
\[
 \|h'\|^2-\langle h,h'\rangle-E(X^\circ;h)+\|h\|^2\le\bigl(E(X^\circ;h')-E(R^\circ;h')\bigr)-\bigl(E(X^\circ;h)-E(R^\circ;h)\bigr)\le Dd .
\]
With $d^2=\|h\|^2+\|h'\|^2-2\langle h,h'\rangle$ (Lemma~\ref{rp:lem:inner}(1) in $\mathfrak B$),
\[
 \|h'\|^2-\|h\|^2-2\bigl(E(X^\circ;h)-E(R^\circ;h)\bigr)=\|h'\|^2+\|h\|^2-2E(X^\circ;h)\le2Dd-d^2\le D^2 .
\]
By (JS4), Proposition~\ref{tj:prop:jet}(1) for $Z=X$ and $Z=R$, and $\mathcal N(R,R;R)=0$ (Lemma~\ref{tj:lem:N}(6)), $E(X^\circ;h)-E(R^\circ;h)=(p-1)\bigl(E(X^\circ;w)-E(R^\circ;w)\bigr)=-(p^2-1)\mathcal N(X,R;R)$.
\end{proof}


\subsection{One step of improvement}\label{tj:sss:step}
We prove Proposition~\ref{tg:inp:step}. We define a comparison condition $(\mathrm C_{\theta,\sigma})$ for the pairings of $P$ and $R$ with the systems dominated by multiples of $R$ and prove it from the lower bound of the defect (Lemma~\ref{tj:lem:sat}); we derive from it a comparison of the pairings of the systems of the energy condition (Lemma~\ref{tj:lem:pair}), and from this and the energy bounds of Lemma~\ref{tj:lem:S} the relation $\theta\cdot P\preceq\sigma\cdot R$ by the second criterion (Lemma~\ref{tj:lem:limit}).

We use \S\ref{tj:sss:defect}, \S\ref{tj:sss:jet}, Definition~\ref{td:def:chain}(1), Lemmas~\ref{td:lem:scale}, \ref{te:lem:split}, \ref{te:lem:order}, Proposition~\ref{te:inp:cmp}, and Definition~\ref{sp:def:energy}. Throughout, $p$ is odd and $\mathcal M$ is a $G_p$-space.

\begin{definition}\label{tj:def:C}
Let $P,R$ be systems and $\theta,\sigma\ge0$. The pair $(P,R)$ satisfies $(\mathrm C_{\theta,\sigma})$ if $\theta[P,G]\le\sigma[R,G]$ for every $c>0$ and every system $G$ with $G\preceq c\cdot R$ and $P$ split by $G$.
\end{definition}

\begin{lemma}\label{tj:lem:sat}
Let $P,R$ be extremal systems with $P$ split by $R$, and $\theta,\sigma\ge0$ with $\theta\cdot P\preceq R$, $\theta\le\sigma$ and $2\le\sigma+p\theta$. Then $(P,R)$ satisfies $(\mathrm C_{\theta,\sigma})$, and $(\mathrm C_{\tau,\sigma})$ for $0\le\tau\le\theta$.
\end{lemma}

\begin{proof}
Let $c>0$ and $G$ a system with $G\preceq c\cdot R$ and $P$ split by $G$; put $\beta=\frac2{p+1}$ and $r=[R,G]$. By Lemma~\ref{tj:lem:sum}(4),(3), $G$ is split by $R$, $r\ge0$ and $[P,G]\ge0$. By Lemma~\ref{te:lem:split}(1),(3),(4), any two of $(\theta\beta)\cdot P$, $\beta\cdot R$, $\theta\cdot R$ are split by each other, and $\theta\cdot P$, $R$ are split by $G$. Lemma~\ref{tj:lem:N}(8), (2) (with Lemma~\ref{td:lem:scale}), (5) (for $\theta\cdot P\preceq R$) and (6) give
\[
 \theta\,\mathcal N(\beta\cdot P,R;G)=\mathcal N\bigl((\theta\beta)\cdot P,\theta\cdot R;G\bigr)\le\mathcal N\bigl((\theta\beta)\cdot P,\beta\cdot R;G\bigr)+\mathcal N(\beta\cdot R,\theta\cdot R;G),
\]
\[
 \mathcal N\bigl((\theta\beta)\cdot P,\beta\cdot R;G\bigr)=\beta\,\mathcal N(R,\theta\cdot P;G)=\tfrac\beta2\bigl(r-\theta[P,G]\bigr),\qquad\mathcal N(\beta\cdot R,\theta\cdot R;G)=\tfrac12|\beta-\theta|\,r .
\]
With Lemma~\ref{tj:lem:cone}, multiplied by $\theta$, and $(p+1)\beta=2$,
\[
 \tfrac{p-1}2\theta r\le(p+1)\theta\,\mathcal N(\beta\cdot P,R;G)\le r-\theta[P,G]+\tfrac12\bigl|2-(p+1)\theta\bigr|\,r .
\]
Now $2-(p+1)\theta\le2\sigma-2+(p-1)\theta$ as $2\le\sigma+p\theta$, and $(p+1)\theta-2\le2\sigma-2+(p-1)\theta$ as $\theta\le\sigma$; with $r\ge0$,
\[
 \theta[P,G]\le r+\tfrac12\bigl(2\sigma-2+(p-1)\theta\bigr)r-\tfrac{p-1}2\theta r=\sigma r .
\]
For $0\le\tau\le\theta$, $\tau[P,G]\le\theta[P,G]\le\sigma[R,G]$ as $[P,G]\ge0$.
\end{proof}

\begin{lemma}\label{tj:lem:pair}
Let $P,R$ be systems with $P$ split by $R$, and $\theta,\sigma,\varepsilon,t\ge0$ with $\varepsilon+t>0$, $\theta\cdot P\preceq R$, and $(P,R)$ satisfying $(\mathrm C_{\theta,\sigma})$. Let $Y,Q$ be systems such that $(\varepsilon\theta)\cdot P$ and $t\cdot R$ sum to $Y$, $(Y,Q)$ satisfies the energy condition, and $P$ and $R$ are split by $Q$. Then
\[
 \theta\bigl([Q,P]-[Y,P]\bigr)\le\sigma\bigl([Q,R]-[Y,R]\bigr).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{te:lem:split}(1),(3),(4) and Lemma~\ref{tj:lem:sum}(2), $Y$ is split by $P$ and by $R$, and $Q$ is split by $P$ and by $R$. By Proposition~\ref{te:inp:cmp}, $Y\preceq Q$ and $Q\preceq p\cdot Y$; let $G$ be a system such that $Y$ and $G$ sum to $Q$.

By Lemma~\ref{te:lem:order}(3), $G$ is split by $P$ and by $R$; by Lemma~\ref{te:lem:order}(1), $G\preceq Q$; and $G$ is split by $Y$, hence by $p\cdot Y$ (Lemma~\ref{te:lem:split}(3),(4)), so $G\preceq p\cdot Y$ (Lemma~\ref{te:lem:order}(4)).

By Lemma~\ref{te:lem:order}(2) and Lemma~\ref{td:lem:scale}, $(\varepsilon\theta)\cdot P\preceq\varepsilon\cdot R$, and $\varepsilon\cdot R$ and $t\cdot R$ sum to $(\varepsilon+t)\cdot R$; Proposition~\ref{tj:prop:order}(1) with the common summand $t\cdot R$ gives $Y\preceq(\varepsilon+t)\cdot R$, so $p\cdot Y\preceq c\cdot R$ with $c=p(\varepsilon+t)>0$ (Lemma~\ref{te:lem:order}(2)).

As $G$ is split by $c\cdot R$ (Lemma~\ref{te:lem:split}(4)), Lemma~\ref{te:lem:order}(4) gives $G\preceq c\cdot R$. $P$ is split by $G$ (Lemma~\ref{te:lem:split}(3)), so $(\mathrm C_{\theta,\sigma})$ gives $\theta[P,G]\le\sigma[R,G]$. By Lemma~\ref{tj:lem:sum}(2) for $(Y,G,Q)$ and $W\in\{P,R\}$, $[Q,P]-[Y,P]=[G,P]$ and $[Q,R]-[Y,R]=[G,R]$.
\end{proof}

\begin{lemma}\label{tj:lem:limit}
Let $P,R$ be systems such that $R$ is extremal, $P$ is split by $R$, and for all rational $s,t\ge0$ there are systems $Y,Q$ such that $s\cdot P$ and $t\cdot R$ sum to $Y$, $(Y,Q)$ satisfies the energy condition, and $P$ and $R$ are split by $Q$. Let $\theta,\sigma\ge0$ be rational with $\theta\cdot P\preceq R$ and $(P,R)$ satisfying $(\mathrm C_{\theta,\sigma})$. Then $\theta\cdot P\preceq\sigma\cdot R$.
\end{lemma}

\begin{proof}
Put $\mathcal N=\mathcal N(\theta\cdot P,\sigma\cdot R;R)$ and $\Delta=\sigma^2[R,R]-2\sigma\theta[P,R]+\theta^2[P,P]$. Let $\varepsilon>0$ be rational with $\varepsilon\sigma\le1$ and $t=1-\varepsilon\sigma$. We show
\begin{equation}\label{tj:eq:eps}
 2(p-1)\,\mathcal N\le(p-1)\bigl(\sigma[R,R]-\theta[P,R]\bigr)+2\varepsilon\Delta .
\end{equation}
Let $Y,Q$ be the systems of the hypothesis for $(s,t)=(\varepsilon\theta,t)$. As in the proof of Lemma~\ref{tj:lem:pair}, $Y$ is split by $P$ and $R$; $Y$ is split by $Q$ (Definition~\ref{sp:def:energy}(2)) and $R$ is split by $Q$; by Lemma~\ref{tj:lem:sum}(2), for every system $Z$ such that $P,R$ are split by $Z$,
\begin{equation}\label{tj:eq:Ylin}
 [Y,Z]=\varepsilon\theta[P,Z]+t[R,Z].
\end{equation}
\emph{The defect.} By Lemma~\ref{te:lem:order}(2), $(\varepsilon\sigma)\cdot R$ and $t\cdot R$ sum to $R$; Lemma~\ref{tj:lem:N}(3) with the common summand $t\cdot R$, and (2), give $\mathcal N(Y,R;R)=\mathcal N((\varepsilon\theta)\cdot P,(\varepsilon\sigma)\cdot R;R)=\varepsilon\,\mathcal N$.

\emph{Energies.} For systems $X,Z$ with $X$ split by $Z$ and $a,b\ge0$, Lemma~\ref{rp:lem:inner}(1) and \eqref{tj:eq:mid} give $\operatorname{dist}(a\cdot X^\circ(\infty),b\cdot Z^\circ(\infty))^2=\frac12(a^2[X,X]-2ab[X,Z]+b^2[Z,Z])$.

By Definition~\ref{sp:def:energy}(2), $Q$ is extremal and $S(Y)=\operatorname{dist}((p+1)\cdot Y^\circ(\infty),2\cdot Q^\circ(\infty))$; by Lemma~\ref{tj:lem:S}(1) for $(X,L)=(R,Q)$, $S(R)\le\operatorname{dist}((p+1)\cdot R^\circ(\infty),2\cdot Q^\circ(\infty))$. Lemma~\ref{tj:lem:S}(2) for $X=Y$ and the defect give
\[
 \begin{aligned}
 &\tfrac12\bigl((p+1)^2[Y,Y]-4(p+1)[Y,Q]+4[Q,Q]\bigr)\\
 &\quad\le\tfrac12\bigl((p+1)^2[R,R]-4(p+1)[R,Q]+4[Q,Q]\bigr)\\
 &\qquad-2(p^2-1)\varepsilon\mathcal N+\tfrac12(p+1)^2\bigl([Y,Y]-2[Y,R]+[R,R]\bigr),
 \end{aligned}
\]
i.e., after division by $p+1$,
\begin{equation}\label{tj:eq:star}
 2(p-1)\varepsilon\,\mathcal N\le(p+1)\bigl([R,R]-[Y,R]\bigr)+2\bigl([Y,Q]-[R,Q]\bigr).
\end{equation}
\emph{Pairings.} By \eqref{tj:eq:Ylin} for $Z=R$, $Z=Q$ and $Z=P$, and $t=1-\varepsilon\sigma$,
\[
 [R,R]-[Y,R]=\varepsilon\bigl(\sigma[R,R]-\theta[P,R]\bigr),\qquad[Y,Q]-[R,Q]=\varepsilon\bigl(\theta[P,Q]-\sigma[R,Q]\bigr),
\]
\[
 \theta[Y,P]-\sigma[Y,R]=-\bigl(\sigma[R,R]-\theta[P,R]\bigr)+\varepsilon\Delta .
\]
Lemma~\ref{tj:lem:pair} ($\varepsilon+t>0$ as $\varepsilon>0$) gives $\theta[P,Q]-\sigma[R,Q]\le\theta[Y,P]-\sigma[Y,R]$. Inserting into \eqref{tj:eq:star},
\[
 2(p-1)\varepsilon\,\mathcal N\le(p+1)\varepsilon\bigl(\sigma[R,R]-\theta[P,R]\bigr)-2\varepsilon\bigl(\sigma[R,R]-\theta[P,R]\bigr)+2\varepsilon^2\Delta ,
\]
and division by $\varepsilon$ gives \eqref{tj:eq:eps}.

\emph{Conclusion.} \eqref{tj:eq:eps} for $\varepsilon=1/n$, $n\ge\max(1,\sigma)$ an integer, and $n\to\infty$ give $\mathcal N\le\frac12(\sigma[R,R]-\theta[P,R])$ ($p>1$). By Lemma~\ref{tj:lem:N}(2), $\mathcal N(\sigma\cdot R,\theta\cdot P;R)=\mathcal N\le\frac12([\sigma\cdot R,R]-[\theta\cdot P,R])$.

By Lemma~\ref{te:lem:split}(1),(4), $\theta\cdot P$ is split by $\sigma\cdot R$ and $\sigma\cdot R$ is split by $R$; Proposition~\ref{tj:prop:order}(3) for $(A,B,L)=(\theta\cdot P,\sigma\cdot R,R)$ gives $\theta\cdot P\preceq\sigma\cdot R$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tg:inp:step}]
As $p\theta>1$, $\theta>0$ and $2-p\theta<1$; as $\theta<1$, $\sigma\theta<\theta$ for $\sigma<1$. Choose rational $\sigma$ and $\tau$ with
\[
 \max(\theta,2-p\theta)<\sigma<1,\qquad\sigma\theta<\tau<\theta .
\]
Then $\theta\le\sigma$ and $2<\sigma+p\theta$, so by Lemma~\ref{tj:lem:sat}, $(P,R)$ satisfies $(\mathrm C_{\tau,\sigma})$. By Lemma~\ref{te:lem:order}(2), $\tau\cdot P\preceq\theta\cdot P$, and $\tau\cdot P$ is split by $R$ (Lemma~\ref{te:lem:split}(4)); Lemma~\ref{te:lem:order}(4) gives $\tau\cdot P\preceq R$.

Lemma~\ref{tj:lem:limit} for $(\tau,\sigma)$ gives $\tau\cdot P\preceq\sigma\cdot R$, and Lemma~\ref{te:lem:order}(2) and Lemma~\ref{td:lem:scale} give $(\tau/\sigma)\cdot P\preceq\sigma^{-1}\cdot(\sigma\cdot R)=R$. Put $\theta'=\tau/\sigma$; then $\theta'>\theta$.
\end{proof}


\section{Chains and the extension of weight families}\label{nf:heading426}
\sectionopening{In this section, we give the four steps in the construction of a weight family and explain how to extend it along a chain. We begin in \S\ref{td:sss:proof} with the four steps and the existence of weight families.}

\subsection{The four steps and the existence of weight families}\label{td:sss:proof}
We state the four steps of the existence proof (Propositions~\ref{td:inp:ext}, \ref{td:inp:dchain}, \ref{td:inp:chain}, \ref{td:inp:desc}), we prove Proposition~\ref{td:inp:dchain} from Lemma~\ref{te:lem:levels}, and we derive the existence of weight families from the four steps and Lemma~\ref{td:lem:pull}.

\begin{proposition}[Extension to a closed family]\label{td:inp:ext}
Let $\mathcal M$ be a $G_p$-space and $X$ a system on $\mathcal M$. There are a $G_p$-space $\mathcal M'$, a weak equivariant map $d:\mathcal M\rightsquigarrow\mathcal M'$, a system $X'$ on $\mathcal M'$ such that $d$ carries $X$ to $X'$, and a closed family $\mathcal F$ for $X'$ (Definition~\ref{td:def:chain}(3)).
\end{proposition}

Proposition~\ref{td:inp:ext} is proved in \S\ref{tm:sss:ext} from Propositions~\ref{tm:inp:finite}, \ref{tm:inp:carry} and~\ref{tm:inp:wlimit}: $\mathcal M'$ is the limit of a countable iteration of weak equivariant maps; at each stage one adjoins, for one of countably many requests (a rational combination of two systems already present, as in (F2), or an extremal system $P$ as in (F3)), a system satisfying it, and $\mathcal F$ is the set of systems obtained.

\begin{proposition}[Chains from closed families]\label{td:inp:dchain}
Let $X$ be a system on a $G_p$-space $\mathcal M$ with a closed family $\mathcal F$. Then $X$ has a chain.
\end{proposition}

\begin{proof}
We construct a chain with $\Lambda=\Q_{\ge0}$, which is dense in $[0,\infty)$. Let $l\in\Lambda$. By (F2) for $Y=Z=X$ and $(s,t)=(l,0)$ there is $U\in\mathcal F$ such that $l\cdot X$ and $0\cdot X$ sum to $U$; by Definition~\ref{rp:def:points}(3) and Lemma~\ref{rp:lem:inner}(2),
\[
 u_0=l\cdot x_0\boxplus0\cdot x_0=l\cdot x_0,\qquad u'_0=l\cdot x'_0,
\]
so $U\equiv l\cdot X$, and $U=l\cdot X$ by Lemma~\ref{wf:lem:trans}(2) and Lemma~\ref{td:lem:scale}. By (F3) there is $P(l)\in\mathcal F$ such that $(l\cdot X,P(l))$ satisfies the energy condition; this is (Ch1). For $l\notin\Lambda$ put $P(l)=X$. (Ch2) is (F1) for $X,P(l),P(l')\in\mathcal F$.

(Ch3). Let $l,l'\in\Lambda$ with $0<l<l'<pl$. By (F1), $P(l)$ is split by $P(l')$. Let $s,t\ge0$ be rational. By (F2) there is $Y\in\mathcal F$ such that $s\cdot P(l)$ and $t\cdot P(l')$ sum to $Y$; by (F3) there is $Q\in\mathcal F$ such that $(Y,Q)$ satisfies the energy condition; and $P(l)$, $P(l')$ are split by $Q$ by (F1). Lemma~\ref{te:lem:levels}(2) for $(X,P,P')=(X,P(l),P(l'))$ gives $P(l)\preceq P(l')$ and $P(l')\preceq p\cdot P(l)$.
\end{proof}

Proposition~\ref{td:inp:dchain} is proved from Proposition~\ref{tf:inp:ineq} (\S\ref{tg:sss:ineq}) and Proposition~\ref{te:inp:improve} (\S\ref{tg:sss:improve}), which rests on Proposition~\ref{tg:inp:step} (\S\ref{tg:sss:improve}, \S\ref{tj:sss:step}).

\begin{proposition}[Weight families from chains]\label{td:inp:chain}
Let $X$ be a system on a $G_p$-space $\mathcal M$. If $X$ has a chain, then $X$ has a weight family.
\end{proposition}

Proposition~\ref{td:inp:chain} is proved in \S\ref{tk:sss:chain}: for $a\in\Lambda\cap(1,p)$, the systems $P(l)$, $a<l<pa$, extended by $P(a)$ below $a$ and by $p\cdot P(a)$ above $pa$, give an increasing family of systems; the right limits of its normalized increments $(p-1)^{-1}\cdot V_s$ over $P(a)$ (Lemmas~\ref{tk:lem:inc}(2), \ref{tk:lem:reg}) form an increasing family from which an integral $f\mapsto J(f)$ (Lemma~\ref{tk:lem:J}) on nonnegative square integrable functions, the measure $m$ and the systems $X^\gamma=J(f_\gamma)$ are constructed.

\begin{proposition}[Descent to a chain]\label{td:inp:desc}
Let $\mathcal M$, $\mathcal M'$ be $G_p$-spaces, $d:\mathcal M\rightsquigarrow\mathcal M'$ a weak equivariant map, $X$ a system on $\mathcal M$ and $X'$ a system on $\mathcal M'$ such that $d$ carries $X$ to $X'$ and $X'$ has a weight family.

There are a $G_p$-space $\mathcal T$ and a morphism $i:\mathcal M\to\mathcal T$ of filtered spaces preserving normalized length with $i(gA)=g\,i(A)$ for $g\in G_p$, finite $\iota$ and $A\in\mathcal D(\iota)$, such that the system $i_*X$ on $\mathcal T$ (Lemma~\ref{sp:lem:push}(1)) has a chain.
\end{proposition}

Proposition~\ref{td:inp:desc} is proved in \S\ref{tm:sss:desc} from Propositions~\ref{tm:inp:limit}, \ref{tm:inp:step}, \ref{tp:prop:lower} (through Lemma~\ref{tp:lem:step}), \ref{tm:inp:transfer} and~\ref{tm:inp:target}: $\Lambda$ is a countable dense set of levels $l$ at which the rounded weight $r_l$ is $m$-almost everywhere different from $l$; $\mathcal T$, $i$ and the systems $P(l)$ are obtained by a countable iteration of lifting steps and a limit, and (Ch3) follows from the energy condition between the targets $X'^{r_l}$, $X'^{r_{l'}}$, transferred to $P(l)$, $P(l')$.

\begin{proof}[Proof of Proposition~\ref{wf:inp:exist}]
Let $X$ be a system on $\mathcal M$. By Proposition~\ref{td:inp:ext} there are $\mathcal M'$, $d:\mathcal M\rightsquigarrow\mathcal M'$, $X'$ carried from $X$ by $d$, and a closed family $\mathcal F$ for $X'$. By Proposition~\ref{td:inp:dchain}, $X'$ has a chain, and by Proposition~\ref{td:inp:chain}, $X'$ has a weight family.

By Proposition~\ref{td:inp:desc} there are $\mathcal T$ and an equivariant morphism $i:\mathcal M\to\mathcal T$ preserving normalized length such that $i_*X$ has a chain. By Proposition~\ref{td:inp:chain} for $i_*X$ on $\mathcal T$, $i_*X$ has a weight family. By Lemma~\ref{td:lem:pull}, $X$ has a weight family.
\end{proof}

\subsection{Weight families from chains}\label{tk:sss:chain}
We prove Proposition~\ref{td:inp:chain}. We prove that limits of systems exist and preserve splitting and the order $\preceq$ (Lemma~\ref{tk:lem:lim}); that extremality is preserved by the factor $p^{\pm1}$, by orthogonal sums and by orthogonal summands (Lemma~\ref{tk:lem:ext}); that the increments of a chain between the levels $a$ and $pa$ have orthogonal differences (Lemma~\ref{tk:lem:inc}) and admit right limits (Lemma~\ref{tk:lem:reg}); we construct from an increasing family of systems an integral $f\mapsto J(f)$ on nonnegative square integrable functions (Lemma~\ref{tk:lem:J}); and we prove a bound for the defect of three systems (Lemma~\ref{tk:lem:err}) and the identity $X=J(x^{-1})$ (Lemma~\ref{tk:lem:unit}).

We use Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}, \ref{sp:def:energy}, \ref{td:def:chain}, Lemmas~\ref{wf:lem:trans}, \ref{td:lem:scale}, \ref{te:lem:split}, \ref{te:lem:order}, \ref{tf:lem:mid}, \ref{tj:lem:sum}, \ref{tj:lem:N}, Propositions~\ref{te:inp:box}, \ref{te:inp:cmp}, \ref{tf:prop:crit}, \ref{tj:prop:order}(2), \ref{tj:prop:jet}(2), Lemma~\ref{tj:lem:S}(1), the notation \eqref{tj:eq:N}, \eqref{tj:eq:mid}, the jet structure $\mathfrak B$ and $E(u;\xi)=E_{\mathsf P}(u;\xi)$ of \S\ref{tg:sss:ineq}, Lemmas~\ref{gi:lem:star}(1), \ref{gr:lem:osum} with the notation before it, the first paragraph of the proof of Lemma~\ref{gi:lem:scale}, \eqref{gi:eq:CS}, \eqref{gi:eq:Jnorm}, (JT4) of Proposition~\ref{jt:inp:jet}, Lemmas~\ref{gm:lem:split}, \ref{rp:lem:inner}, \ref{rp:lem:densecomplete}(2), ($\Phi$1), ($\Phi$2), ($\Phi$5) of Proposition~\ref{rp:prop:points}, and the continuity of $x\mapsto\bar x$, $\boxplus$, $\langle\cdot,\cdot\rangle$, $x\mapsto g\cdot x$ and $(\tau,x)\mapsto\tau\cdot x$ (\S\ref{tg:sss:improve}).

Throughout, $p$ is odd, $\mathcal M$ is a $G_p$-space, ``system'' means line-hyperplane system on $\mathcal M$, $\mathsf P=\mathbb P^1(\F_p)$, $[A,B]=\langle A_F(e_0),B_F(e_0)\rangle$ and $\mathcal N(A,B;Y)$ are as in \eqref{tj:eq:N}, and $O$ is the system with all points $0$; $O=0\cdot Y$ for every system $Y$ (Definition~\ref{rp:def:points}(3), Lemma~\ref{td:lem:scale}).

\begin{lemma}\label{tk:lem:lim}
Let $X,Y,Z,U,U'$ and $A^{(k)},B^{(k)}$ ($k\in\N$) be systems.
\begin{enumerate}
\item If $X$ is split by $Y$, then $\langle x'_0,y'_0\rangle=[X,Y]$ and
\[
 \operatorname{dist}(x'_0,y'_0)^2=\operatorname{dist}(x_0,y_0)^2=[X,X]+[Y,Y]-2[X,Y].
\]
If moreover $[X,X]=[X,Y]=[Y,Y]$, then $X=Y$. If $Y$ and $U$ sum to $Z$ and $Y$ and $U'$ sum to $Z$, then $U=U'$.
\item If $a^{(k)}_0\to a$ and $a'^{(k)}_0\to a'$, there is a system $A$ with $A_F(d)=\lim_kA^{(k)}_F(d)$ and $A_H(\varphi)=\lim_kA^{(k)}_H(\varphi)$ for all $0\ne d\in V$ and finite $\varphi$, and $a_0=a$, $a'_0=a'$; we write $A=\lim_kA^{(k)}$. If the $A^{(k)}$ are pairwise split and $(a^{(k)}_0)$ is a Cauchy sequence, then $\lim_kA^{(k)}$ exists.
\item Let $A=\lim_kA^{(k)}$ and $B=\lim_kB^{(k)}$. If $A^{(k)}$ is split by $B^{(k)}$ for all $k$, then $A$ is split by $B$ and $[A,B]=\lim_k[A^{(k)},B^{(k)}]$. If $A^{(k)}\preceq B^{(k)}$ for all $k$, then $A\preceq B$.
\item If $X\preceq Y$, then $[X,X]\le[X,Y]\le[Y,Y]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{te:lem:split}(3), $Y$ is split by $X$; Lemma~\ref{tf:lem:mid}(1) for $(X,Z)=(X,Y)$ gives $\langle x'_0,y'_0\rangle=\langle y_0,x_0\rangle=[X,Y]$. By (X3) and Lemma~\ref{gm:lem:split}(1), $\|x'_0\|=\|x_0\|$ and $\|y'_0\|=\|y_0\|$, so
\[
 \operatorname{dist}(x'_0,y'_0)^2=\|x'_0\|^2+\|y'_0\|^2-2\langle x'_0,y'_0\rangle=[X,X]+[Y,Y]-2[X,Y]=\operatorname{dist}(x_0,y_0)^2 .
\]
If $[X,X]=[X,Y]=[Y,Y]$, then $x_0=y_0$ and $x'_0=y'_0$, i.e.\ $X\equiv Y$, and $X=Y$ by Lemma~\ref{wf:lem:trans}(2). In the last assertion Lemma~\ref{te:lem:order}(1) gives $u_0=z_0\boxplus y'_0=u''_0$ and $u'_0=z'_0\boxplus y_0=u'''_0$ for the points $u''_0=U'_F(e_0)$, $u'''_0=U'_H(e^*_0)$; so $U\equiv U'$ and $U=U'$.

(2) Let $0\ne d\in V$, $\varphi$ finite, and $g,h\in G_p$ with $ge_0=d$, $e^*_0\circ h^{-1}=\varphi$ (Lemma~\ref{wf:lem:trans}(1)). By (X1) and ($\Phi$5), $A^{(k)}_F(d)=g\cdot a^{(k)}_0\to g\cdot a$ and $A^{(k)}_H(\varphi)=h\cdot a'^{(k)}_0\to h\cdot a'$. Each of (X1)--(X5) for $A^{(k)}$ is an identity between continuous functions of finitely many points of $A^{(k)}$, so it holds for the limits, and $A$ is a system.

If the $A^{(k)}$ are pairwise split and $(a^{(k)}_0)$ is Cauchy, then $(a'^{(k)}_0)$ is Cauchy by (1), and both converge by Lemma~\ref{rp:lem:densecomplete}(2).

(3) By Lemma~\ref{gm:lem:split}(2), ``$A^{(k)}$ is split by $B^{(k)}$'' means $b^{(k)}_0\boxplus b'^{(k)}_0=0$ and $\langle z,b^{(k)}_0\rangle+\langle z,b'^{(k)}_0\rangle=0$ for $z\in\{a^{(k)}_0,a'^{(k)}_0,a^{(k)}_1,a'^{(k)}_1\}$; by (2) and continuity these identities pass to the limit, and $[A^{(k)},B^{(k)}]\to[A,B]$.

Let $U^{(k)}$ be systems such that $A^{(k)}$ and $U^{(k)}$ sum to $B^{(k)}$. By Lemma~\ref{te:lem:order}(1), $u^{(k)}_0=b^{(k)}_0\boxplus a'^{(k)}_0\to b_0\boxplus a'_0$ and $u'^{(k)}_0=b'^{(k)}_0\boxplus a^{(k)}_0\to b'_0\boxplus a_0$; by (2), $U=\lim_kU^{(k)}$ exists, by the first part $A$ is split by $U$, and $b_0=\lim_k(a^{(k)}_0\boxplus u^{(k)}_0)=a_0\boxplus u_0$, $b'_0=a'_0\boxplus u'_0$ by ($\Phi$2). So $A$ and $U$ sum to $B$.

(4) Let $X$ and $U$ sum to $Y$. By Definition~\ref{td:def:chain}(1) and Lemma~\ref{te:lem:split}(1),(3), $X$, $U$ are split by $X$ and by $U$; by Lemma~\ref{te:lem:order}(3), $Y$ is split by $X$ and by $U$, so $X$, $U$ are split by $Y$ (Lemma~\ref{te:lem:split}(3)); by Lemma~\ref{tj:lem:sum}(2),(3), $[Y,X]=[X,X]+[U,X]\ge[X,X]$ and $[Y,Y]=[X,Y]+[U,Y]\ge[X,Y]$.
\end{proof}

\begin{lemma}\label{tk:lem:ext}
Let $A,B,C,Y$ be systems.
\begin{enumerate}
\item $Y$ is extremal if and only if $p\cdot Y$ is, if and only if $p^{-1}\cdot Y$ is.
\item If $A$ and $B$ are extremal, $A$ is split by $B$, $[A,B]=0$ and $A$ and $B$ sum to $C$, then $C$ is extremal.
\item If $C$ is extremal, $A\preceq C$ and $[A,C]=[A,A]$, then $A$ is extremal.
\item If $A$ and $C$ are extremal and $A$ is split by $C$, then $(p+1)[A,C]\le p[A,A]+[C,C]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every system $Z$, $Z$ is split by $Z$ (Lemma~\ref{te:lem:split}(1)), so by \eqref{tj:eq:mid} the family $Z^\circ=(Z^\circ(v))_{v\in\mathsf P}$ is balanced with $n_{Z^\circ}^2=\|Z^\circ(\infty)\|^2=\frac12[Z,Z]$ (notation before Lemma~\ref{gr:lem:osum}), and it is extremal if and only if $Z$ is (Definitions~\ref{mp:def:lh}, \ref{sp:def:energy}(1)). By Lemma~\ref{gi:lem:star}(1) for $N=\mathsf P$, $k=p+1$, and by \eqref{gi:eq:Jnorm},
\begin{equation}\label{tk:eq:Sle}
 S(Z)=\|\mathfrak J(\mathsf P,Z^\circ)\|\le(p-1)\|Z^\circ(\infty)\| .
\end{equation}

(1) By the first paragraph of the proof of Lemma~\ref{gi:lem:scale}, $\mathcal I(\mathsf P,p\cdot u;\infty)=p\cdot\mathcal I(\mathsf P,u;\infty)$ for families $u$ of points; with $(p\cdot Y)^\circ=p\cdot Y^\circ$ (Lemma~\ref{td:lem:scale}) and Lemma~\ref{rp:lem:inner}(1),
\[
 S(p\cdot Y)-(p-1)\|(p\cdot Y)^\circ(\infty)\|=p\bigl(S(Y)-(p-1)\|Y^\circ(\infty)\|\bigr).
\]
The last equivalence follows for $p^{-1}\cdot Y$ in place of $Y$, as $p\cdot(p^{-1}\cdot Y)=Y$ (Lemma~\ref{td:lem:scale}).

(2) By Lemma~\ref{te:lem:split}(1),(3), Lemma~\ref{te:lem:order}(3) and Lemma~\ref{tj:lem:sum}(2), $A,B,C$ are split by each other, $[C,A]=[A,A]+[B,A]=[A,A]$, $[C,B]=[B,B]$ and
\[
 [C,C]=[A,C]+[B,C]=[A,A]+[B,B].
\]
By Lemma~\ref{tj:lem:sum}(1) and \eqref{tj:eq:mid} for $(Z,X)=(A,B)$, for $u,v\in\mathsf P$
\[
 C^\circ(v)=A^\circ(v)\boxplus B^\circ(v),\qquad\langle A^\circ(u),B^\circ(v)\rangle=\pm\tfrac12[A,B]=0,\qquad n_{C^\circ}^2=\tfrac12[C,C]=n_{A^\circ}^2+n_{B^\circ}^2 .
\]
Lemma~\ref{gr:lem:osum} for $(x,y,z)=(A^\circ,B^\circ,C^\circ)$ shows that $C^\circ$, hence $C$, is extremal.

(3) By Definition~\ref{td:def:chain}(1) and Lemma~\ref{te:lem:split}(1),(3), $A$ and $C$ are split by $A$ and by $C$. Proposition~\ref{tj:prop:jet}(2) for $(L,G,c)=(C,A,1)$ gives $\xi\in\mathfrak B$ with $H(\xi)<\infty$, $\|\xi\|^2=\frac12[A,A]$ and, for $Z=A$, with Lemma~\ref{tj:lem:N}(2),(5),
\[
 E(A^\circ;\xi)=\tfrac{p-1}2[C,A]-(p+1)\,\mathcal N(C,A;A)=\tfrac{p-1}2[A,A]-\tfrac{p+1}2\bigl([C,A]-[A,A]\bigr)=\tfrac{p-1}2[A,A] .
\]
By (JT4), \eqref{gi:eq:CS} and \eqref{gi:eq:Jnorm}, with $m=\|A^\circ(\infty)\|=\|\xi\|$,
\[
 (p-1)m^2=E(A^\circ;\xi)\le\langle\mathfrak J(\mathsf P,A^\circ),\xi\rangle\le S(A)\,m .
\]
If $m>0$, then $S(A)\ge(p-1)m$; if $m=0$, then $S(A)\ge0=(p-1)m$, as $S(A)$ is the norm of a point (Definition~\ref{sp:def:energy}(1)). With \eqref{tk:eq:Sle}, $A$ is extremal.

(4) By Lemma~\ref{rp:lem:metric}(5) ($\operatorname{dist}(u,v)^2=\|u\|^2+\|v\|^2-2\langle u,v\rangle$), Lemma~\ref{rp:lem:inner}(1) and \eqref{tj:eq:mid}, for systems $Z$ split by $W$ and $\alpha,\beta\ge0$,
\begin{equation}\label{tk:eq:dist}
 \operatorname{dist}\bigl(\alpha\cdot Z^\circ(\infty),\beta\cdot W^\circ(\infty)\bigr)^2=\tfrac12\bigl(\alpha^2[Z,Z]-2\alpha\beta[Z,W]+\beta^2[W,W]\bigr).
\end{equation}
By Lemma~\ref{tj:lem:S}(1) for $(X,L)=(A,C)$, the extremality of $A$ and \eqref{tk:eq:dist},
\[
 \tfrac12(p-1)^2[A,A]=S(A)^2\le\tfrac12\bigl((p+1)^2[A,A]-4(p+1)[A,C]+4[C,C]\bigr).
\]
As $(p+1)^2-(p-1)^2=4p$, this is $(p+1)[A,C]\le p[A,A]+[C,C]$.
\end{proof}

For the rest of this subsection, $X$ is a system with a chain $(\Lambda,P)$ (Definition~\ref{td:def:chain}(2)), $a\in\Lambda$ with $1<a<p$ (it exists as $\Lambda$ is dense), $b=pa$, $P_0=P(a)$, $\Lambda'=\Lambda\cap(a,b)$, and
\[
 Q_s=P(s)\quad(s\in\Lambda'),\qquad Q_b=p\cdot P_0,\qquad\Lambda'_b=\Lambda'\cup\{b\}.
\]
Let $\mathcal W_0$ be the set of systems $W$ such that $P_0$ and $Q_s$ ($s\in\Lambda'_b$) are split by $W$.

\begin{lemma}\label{tk:lem:inc}
\begin{enumerate}
\item $P_0$ and $Q_s$ ($s\in\Lambda'_b$) are extremal; any two of $X,P_0,Q_s,Q_t$ ($s,t\in\Lambda'_b$) are split by each other; $X,P_0\in\mathcal W_0$; $a\cdot X\preceq P_0\preceq b\cdot X$; $s\cdot X\preceq Q_s\preceq(ps)\cdot X$ for $s\in\Lambda'$; and $P_0\preceq Q_s\preceq Q_t\preceq p\cdot P_0$ for $s\le t$ in $\Lambda'_b$.
\item For $s\in\Lambda'_b$ let $V_s$ be the system such that $P_0$ and $V_s$ sum to $Q_s$, and $E_s=(p-1)^{-1}\cdot V_s$. Then $V_b=(p-1)\cdot P_0$, $E_b=P_0$, and for $s\le t$ in $\Lambda'_b$: $E_s$ is split by every $W\in\mathcal W_0$ and by $E_t$, $E_t\in\mathcal W_0$, $E_s\preceq E_t$, and
\[
 [E_s,E_t]=[E_s,E_s] .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (Ch1) and Definition~\ref{sp:def:energy}(2), $P_0$ and $Q_s$ ($s\in\Lambda'$) are extremal, and so is $Q_b$ by Lemma~\ref{tk:lem:ext}(1). The splittings follow from (Ch2) and Lemma~\ref{te:lem:split}(3),(4); hence $X,P_0\in\mathcal W_0$. Proposition~\ref{te:inp:cmp} for $(l\cdot X,P(l))$ ($l\in\{a\}\cup\Lambda'$) and Lemma~\ref{td:lem:scale} give $l\cdot X\preceq P(l)\preceq(pl)\cdot X$.

For $s\in\Lambda'$, $a<s<pa$, and (Ch3) for $(l,l')=(a,s)$ gives $P_0\preceq Q_s\preceq p\cdot P_0$. For $s<t$ in $\Lambda'$, $s<t<b=pa<ps$, and (Ch3) for $(l,l')=(s,t)$ gives $Q_s\preceq Q_t$. Finally $P_0\preceq p\cdot P_0$ and $Y\preceq Y$ for every system $Y$ (Lemma~\ref{te:lem:order}(2)).

(2) $P_0$ and $(p-1)\cdot P_0$ sum to $p\cdot P_0$ (Lemma~\ref{te:lem:order}(2)), so $V_b=(p-1)\cdot P_0$ by Lemma~\ref{tk:lem:lim}(1), and $E_b=P_0$ (Lemma~\ref{td:lem:scale}). Let $W\in\mathcal W_0$. As $P_0$ and $Q_s$ are split by $W$, so is $V_s$ (Lemma~\ref{te:lem:order}(3)), and so is $E_s$ (Lemma~\ref{te:lem:split}(4)).

By (1), $P_0,Q_u\in\mathcal W_0$ ($u\in\Lambda'_b$), so $V_t$ is split by $P_0$ and $Q_u$, and $P_0,Q_u$ are split by $V_t$ (Lemma~\ref{te:lem:split}(3)); hence $V_t\in\mathcal W_0$, and $E_t\in\mathcal W_0$ (Lemma~\ref{te:lem:split}(4)). In particular $E_s$ is split by $E_t$ and $V_s$ by $V_t$.

\emph{Order.} By Lemma~\ref{te:lem:order}(1), $V_s$ and $P_0$ sum to $Q_s$, and $V_t$ and $P_0$ sum to $Q_t$. Proposition~\ref{tj:prop:order}(2) for $(A,B,C,A',B')=(V_s,V_t,P_0,Q_s,Q_t)$ and $Q_s\preceq Q_t$ give $V_s\preceq V_t$, and $E_s\preceq E_t$ by Lemma~\ref{te:lem:order}(2).

\emph{Pairings.} Let $R=Q_s$. By (1) and the previous paragraph, $V_s$, $P_0$, $R$, $Q_t$, $p\cdot P_0$ are split by $V_s$ and by each other, and by Lemma~\ref{tj:lem:sum}(2)
\[
 [R,P_0]=[P_0,P_0]+[V_s,P_0],\qquad[R,R]=[P_0,R]+[V_s,R]=[P_0,P_0]+2[V_s,P_0]+[V_s,V_s].
\]
Lemma~\ref{tk:lem:ext}(4) for $(A,C)=(P_0,R)$ gives $(p+1)[P_0,R]\le p[P_0,P_0]+[R,R]$, i.e.
\begin{equation}\label{tk:eq:ext}
 (p-1)[V_s,P_0]\le[V_s,V_s].
\end{equation}
By (1) there are systems $U,U'$ such that $R$ and $U$ sum to $Q_t$, and $Q_t$ and $U'$ sum to $p\cdot P_0$. By Lemma~\ref{te:lem:order}(3), $U$ and $U'$ are split by $V_s$. Lemma~\ref{tj:lem:sum}(2),(3) and $[V_s,p\cdot P_0]=p[V_s,P_0]$ give
\[
 p[V_s,P_0]=[V_s,Q_t]+[V_s,U']=[V_s,R]+[V_s,U]+[V_s,U']=[V_s,P_0]+[V_s,V_s]+[V_s,U]+[V_s,U'],
\]
so by \eqref{tk:eq:ext} and Lemma~\ref{tj:lem:sum}(3),
\[
 0\le[V_s,U]+[V_s,U']=(p-1)[V_s,P_0]-[V_s,V_s]\le0.
\]
Hence $[V_s,U]=0$ and, by Lemma~\ref{tj:lem:sum}(2) for $P_0$ and $V_t$ summing to $Q_t$,
\[
 [V_s,P_0]+[V_s,V_t]=[V_s,Q_t]=[V_s,R]=[V_s,P_0]+[V_s,V_s].
\]
Multiplication by $(p-1)^{-2}$ gives $[E_s,E_t]=[E_s,E_s]$.
\end{proof}

\begin{lemma}\label{tk:lem:reg}
Let $E_s$ ($s\in\Lambda'_b$) be as in Lemma~\ref{tk:lem:inc}(2) and $G(s)=[E_s,E_s]$.
\begin{enumerate}
\item Let $a\le t<b$. For every sequence $s_k\in\Lambda'$ strictly decreasing to $t$, $\lim_kE_{s_k}$ exists and does not depend on the sequence. Put $\hat E_t=\lim_kE_{s_k}$ for $a\le t<b$, $\hat E_t=O$ for $t<a$ and $\hat E_t=P_0$ for $t\ge b$, and $F(t)=[\hat E_t,\hat E_t]$ ($t\in\R$).
\item For $s\le t$ in $\R$ and $W\in\mathcal W_0$: $\hat E_t$ is split by $W$ and by $\hat E_s$; $\hat E_s\preceq\hat E_t$; and $[\hat E_s,\hat E_t]=F(s)$. The function $F$ is nondecreasing and right continuous, $F=0$ on $(-\infty,a)$ and $F=[P_0,P_0]$ on $[b,\infty)$.
\item For $0\le t\le b$ let $\hat Q_t$ be the system such that $P_0$ and $(p-1)\cdot\hat E_t$ sum to $\hat Q_t$ (Proposition~\ref{te:inp:box}, Lemma~\ref{wf:lem:trans}(2)). Then $t\cdot X\preceq\hat Q_t$, and $\hat Q_t\preceq(pt)\cdot X$ if $t\ge a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $s\le s'$ in $\Lambda'_b$, Lemma~\ref{tk:lem:lim}(1) and Lemma~\ref{tk:lem:inc}(2) give $\operatorname{dist}(E_{s,F}(e_0),E_{s',F}(e_0))^2=G(s')-G(s)\ge0$, where $E_{s,F}(e_0)$ is the point of $E_s$ at $e_0$. So $G$ is nondecreasing on $\Lambda'_b$ and bounded by $G(b)=[P_0,P_0]$; $G(s_k)$ converges, the points of $E_{s_k}$ at $e_0$ form a Cauchy sequence, and $\lim_kE_{s_k}$ exists by Lemma~\ref{tk:lem:lim}(2).

For two such sequences, the union of their terms, ordered decreasingly, is a sequence in $\Lambda'$ strictly decreasing to $t$ which contains both as subsequences; so the limits coincide. We record: if $a\le t<b$, $s_k$ is as above and $s\in\Lambda'_b$, then by Lemma~\ref{tk:lem:lim}(3) and Lemma~\ref{tk:lem:inc}(2), for $k$ large,
\begin{equation}\label{tk:eq:rec}
 s>t:\ \hat E_t\preceq E_s,\ [\hat E_t,E_s]=\lim_kG(s_k)=F(t);\qquad s<t:\ E_s\preceq\hat E_t,\ [E_s,\hat E_t]=G(s).
\end{equation}

(2) \emph{Splitting.} By Lemma~\ref{tk:lem:inc}(2) and Lemma~\ref{tk:lem:lim}(3), $\hat E_t$ ($a\le t<b$) is split by every $W\in\mathcal W_0$ and by every $E_u$, $u\in\Lambda'_b$; taking limits once more, $\hat E_t$ is split by $\hat E_s$ ($a\le s<b$). $P_0\in\mathcal W_0$, and $O=0\cdot P_0$ is split by every system by which $P_0$ is split (Lemma~\ref{te:lem:split}(4)); with Lemma~\ref{te:lem:split}(3) this gives all splittings.

\emph{Order.} Let $s\le t$. If $s=t$, $\hat E_s\preceq\hat E_t$ (Lemma~\ref{te:lem:order}(2)). If $s<a$, then $O=0\cdot\hat E_t$ and $1\cdot\hat E_t$ sum to $\hat E_t$ (Lemma~\ref{te:lem:order}(2)). If $a\le s<b\le t$, then $\hat E_s\preceq E_b=P_0=\hat E_t$ by \eqref{tk:eq:rec}.

If $a\le s<t<b$, choose $r\in\Lambda'\cap(s,t)$; by \eqref{tk:eq:rec}, $\hat E_s\preceq E_r\preceq\hat E_t$, and Lemma~\ref{te:lem:order}(4) gives $\hat E_s\preceq\hat E_t$. $b\le s \Longrightarrow \hat E_s=\hat E_t$.

\emph{Pairings.} Let $s\le t$. If $s<a$, both sides of $[\hat E_s,\hat E_t]=F(s)$ vanish, and if $s\ge b$, both equal $[P_0,P_0]$. Let $a\le s<b$ and $s_k\in\Lambda'$ strictly decreasing to $s$. If $t\ge b$, \eqref{tk:eq:rec} for $E_b=P_0$ gives $[\hat E_s,\hat E_t]=F(s)$. If $s<t<b$, then $s_k<t$ for large $k$, and Lemma~\ref{tk:lem:lim}(3) and \eqref{tk:eq:rec} give $[\hat E_s,\hat E_t]=\lim_k[E_{s_k},\hat E_t]=\lim_kG(s_k)=F(s)$.

\emph{The function $F$.} By the order and Lemma~\ref{tk:lem:lim}(4), $F$ is nondecreasing; $F=[O,O]=0$ on $(-\infty,a)$ and $F=[P_0,P_0]$ on $[b,\infty)$. Right continuity holds on $(-\infty,a)\cup[b,\infty)$, where $F$ is locally constant to the right. Let $a\le t<b$, $s_k$ as in (1) and $\varepsilon>0$; choose $k$ with $G(s_k)\le F(t)+\varepsilon$. For $t<u<s_k$, \eqref{tk:eq:rec} at $u$ and Lemma~\ref{tk:lem:lim}(4) give $F(t)\le F(u)\le G(s_k)\le F(t)+\varepsilon$.

(3) If $0\le t<a$, then $(p-1)\cdot\hat E_t=O$, so $\hat Q_t=P_0$ (Lemma~\ref{te:lem:order}(2)), and $t\cdot X\preceq a\cdot X\preceq P_0$ gives $t\cdot X\preceq\hat Q_t$ (Lemma~\ref{te:lem:order}(2),(4); $t\cdot X$ is split by $P_0$, Lemma~\ref{te:lem:split}(4)).

If $t=b$, then $\hat Q_b=p\cdot P_0$ (Lemma~\ref{te:lem:order}(2)), and Lemma~\ref{tk:lem:inc}(1) and Lemma~\ref{te:lem:order}(2) give $b\cdot X=p\cdot(a\cdot X)\preceq p\cdot P_0\preceq p\cdot(b\cdot X)=(pb)\cdot X$.

Let $a\le t<b$ and $s_k\in\Lambda'$ strictly decreasing to $t$. As $(p-1)\cdot E_{s_k}=V_{s_k}$, $P_0$ and $(p-1)\cdot E_{s_k}$ sum to $Q_{s_k}$; by ($\Phi$1), ($\Phi$2) the points of $Q_{s_k}$ at $e_0$, $e^*_0$ converge to those of $\hat Q_t$, so $\hat Q_t=\lim_kQ_{s_k}$ (Lemma~\ref{tk:lem:lim}(2), Lemma~\ref{wf:lem:trans}(2)).

By Lemma~\ref{rp:lem:inner}(1), $s_k\cdot X\to t\cdot X$ and $(ps_k)\cdot X\to(pt)\cdot X$ in the sense of Lemma~\ref{tk:lem:lim}(2). Lemma~\ref{tk:lem:inc}(1) and Lemma~\ref{tk:lem:lim}(3) give $t\cdot X\preceq\hat Q_t\preceq(pt)\cdot X$.
\end{proof}

\begin{lemma}\label{tk:lem:J}
Let $\nu$ be a finite Borel measure on $\R$ and $b\in\R$ with $\nu((b,\infty))=0$, and let $(E_t)_{t\in\R}$ be systems such that for $s\le t$: $E_s$ is split by $E_t$, $E_s\preceq E_t$ and $[E_s,E_t]=\nu((-\infty,s])$. Let $\mathcal W$ be the set of systems $W$ such that every $E_t$ is split by $W$, and $L^2_+(\nu)$ the set of $\nu$-almost everywhere classes of nonnegative Borel functions $f$ with $\int f^2\,d\nu<\infty$.

There is a map $J$ from $L^2_+(\nu)$ to systems such that for $f,g\in L^2_+(\nu)$, $c\ge0$ and $W\in\mathcal W$:
\begin{enumerate}
\item[(J1)] $J(\mathbb 1_{(-\infty,t]})=E_t$ for $t\in\R$;
\item[(J2)] $J(f)\in\mathcal W$, $J(f)$ is split by $W$ and by $J(g)$, and $[J(f),J(g)]=\int fg\,d\nu$;
\item[(J3)] $J(f)$ and $J(g)$ sum to $J(f+g)$; $J(cf)=c\cdot J(f)$; and $J(f)\preceq J(g)$ if $f\le g$ $\nu$-almost everywhere.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\langle f,g\rangle_\nu=\int fg\,d\nu$ on $L^2(\nu)$ and $e_t=\mathbb 1_{(-\infty,t]}$, so $\langle e_s,e_t\rangle_\nu=\nu((-\infty,\min(s,t)])=[E_s,E_t]$ for all $s,t$ (with $[E_s,E_t]=[E_t,E_s]$). Let $\mathcal C$ be the set of pairs $(A,f)$ of a system $A$ and $f\in L^2(\nu)$ such that
\begin{enumerate}
\item[(C1)] $A$ is split by every $W\in\mathcal W$;
\item[(C2)] $[A,W]=\langle f,w\rangle_\nu$ for every $W\in\mathcal W$ and $w\in L^2(\nu)$ with $[E_t,W]=\langle e_t,w\rangle_\nu$ for all $t\in\R$.
\end{enumerate}

\emph{Generators and pairings.} By Lemma~\ref{te:lem:split}(3), $E_t\in\mathcal W$, and $(E_t,e_t)\in\mathcal C$. Let $(A,f),(A',f')\in\mathcal C$. By (C1) for $A'$ and $W=E_t$, and Lemma~\ref{te:lem:split}(3), $A'\in\mathcal W$; by (C2) for $(A',f')$ with $(W,w)=(E_t,e_t)$, $[E_t,A']=\langle e_t,f'\rangle_\nu$ for all $t$; so (C1), (C2) for $(A,f)$ with $(W,w)=(A',f')$ give
\begin{equation}\label{tk:eq:CC}
 A\ \text{is split by}\ A',\qquad[A,A']=\langle f,f'\rangle_\nu .
\end{equation}
If moreover $f=f'$, then $[A,A]=[A,A']=[A',A']$, and $A=A'$ by Lemma~\ref{tk:lem:lim}(1).

\emph{Closure.} Let $(A,f),(B,g)\in\mathcal C$, $c\ge0$, $W\in\mathcal W$, and $w$ as in (C2). (i) By \eqref{tk:eq:CC} and Proposition~\ref{te:inp:box} there is a system $C$ such that $A$ and $B$ sum to $C$; by Lemma~\ref{tj:lem:sum}(2), $C$ is split by $W$ and $[C,W]=\langle f+g,w\rangle_\nu$; so $(C,f+g)\in\mathcal C$. (ii) If $A$ and $D$ sum to $B$, then $D$ is split by $W$ (Lemma~\ref{te:lem:order}(3)) and $[D,W]=[B,W]-[A,W]=\langle g-f,w\rangle_\nu$ (Lemma~\ref{tj:lem:sum}(2)); so $(D,g-f)\in\mathcal C$. (iii) $c\cdot A$ is split by $W$ (Lemma~\ref{te:lem:split}(4)) and $[c\cdot A,W]=c[A,W]$; so $(c\cdot A,cf)\in\mathcal C$. (iv) Let $(A^{(k)},f_k)\in\mathcal C$ with $f_k\to f$ in $L^2(\nu)$.

By \eqref{tk:eq:CC} and Lemma~\ref{tk:lem:lim}(1), the $A^{(k)}$ are pairwise split and the distance of their points at $e_0$ is $\|f_k-f_l\|_{L^2(\nu)}$; by Lemma~\ref{tk:lem:lim}(2),(3), $A=\lim_kA^{(k)}$ exists, is split by every $W\in\mathcal W$, and $[A,W]=\lim_k\langle f_k,w\rangle_\nu=\langle f,w\rangle_\nu$. So $(A,f)\in\mathcal C$.

\emph{Density.} Let $\mathcal F=\{f:\ (A,f)\in\mathcal C\text{ for some }A\}$; by (i), (iii), (iv) it is a closed set closed under sums and multiplication by $c\ge0$, and $0\in\mathcal F$. For $s<t$ in $\R$, $E_s\preceq E_t$ and (ii) give $\mathbb 1_{(s,t]}=e_t-e_s\in\mathcal F$; also $e_t\in\mathcal F$, and, $\nu$-almost everywhere, $\mathbb 1_{(s,\infty)}=e_b-e_s$ if $s<b$, $\mathbb 1_{(s,\infty)}=0$ if $s\ge b$, and $\mathbb 1_\R=e_b$.

Let $\mathcal A_0$ be the algebra of finite disjoint unions of intervals $(s,t]$, $-\infty\le s<t\le\infty$ (with $(s,\infty]=(s,\infty)$); then $\mathbb 1_V\in\mathcal F$ for $V\in\mathcal A_0$. Let $\mathcal G$ be the set of Borel sets $U$ such that for every $\varepsilon>0$ there is $V\in\mathcal A_0$ with $\nu(U\triangle V)<\varepsilon$.

Then $\mathcal A_0\subseteq\mathcal G$; $\mathcal G$ is closed under complements, as $U^c\triangle V^c=U\triangle V$; and under countable unions: for $U=\bigcup_nU_n$ with $U_n\in\mathcal G$ choose $N$ with $\nu(U\smallsetminus\bigcup_{n\le N}U_n)<\varepsilon/2$ ($\nu$ is finite) and $V_n\in\mathcal A_0$ with $\nu(U_n\triangle V_n)<2^{-n-2}\varepsilon$; then $V=\bigcup_{n\le N}V_n\in\mathcal A_0$ and $\nu(U\triangle V)<\varepsilon$.

So $\mathcal G$ is a $\sigma$-algebra containing the intervals, hence all Borel sets. As $\|\mathbb 1_U-\mathbb 1_V\|_{L^2(\nu)}^2=\nu(U\triangle V)$ and $\mathcal F$ is closed, $\mathbb 1_U\in\mathcal F$ for every Borel $U$, and so are the nonnegative simple Borel functions.

For a nonnegative Borel $f$ with $\int f^2\,d\nu<\infty$ choose nonnegative simple Borel $\varphi_n\uparrow f$; by dominated convergence (with the bound $(f-\varphi_n)^2\le f^2$), $\varphi_n\to f$ in $L^2(\nu)$, so $f\in\mathcal F$. Hence $L^2_+(\nu)\subseteq\mathcal F$.

\emph{The map $J$.} For $f\in L^2_+(\nu)$ let $J(f)$ be the system with $(J(f),f)\in\mathcal C$; it is unique by the first step. (J1) holds as $(E_t,e_t)\in\mathcal C$, and (J2) by (C1) and \eqref{tk:eq:CC} (with $J(f)\in\mathcal W$ shown there). By (i) and uniqueness, $J(f)$ and $J(g)$ sum to $J(f+g)$; by (iii), $J(cf)=c\cdot J(f)$; if $f\le g$ almost everywhere, $g-f\in L^2_+(\nu)$, and $J(f)$, $J(g-f)$ sum to $J(g)$.
\end{proof}

\begin{lemma}\label{tk:lem:err}
Let $A,B,C,Y,Y_1,Y_2$ be systems.
\begin{enumerate}
\item If any two of $A,B,C,Y$ are split by each other, $C\preceq A$ and $C\preceq B$, then
\[
 \mathcal N(A,B;Y)-\tfrac12\bigl([A,Y]-[B,Y]\bigr)\le[B,Y]-[C,Y].
\]
\item If $Y_1$ and $Y_2$ sum to $Y$, then $\mathcal N(A,B;Y)\le\mathcal N(A,B;Y_1)+\mathcal N(A,B;Y_2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $C$ and $U$ sum to $A$, and $C$ and $U'$ sum to $B$. By Lemma~\ref{te:lem:order}(3) and Lemma~\ref{te:lem:split}(3), $U'$ is split by $A$, $C$, $Y$, then $U$ is split by $U'$, $C$, $Y$, and $U'$ by $Y$; by Lemma~\ref{te:lem:split}(1),(4), $O=0\cdot U$ is split by $U'$, and $U$ by $O$; $O$ and $U$ sum to $U$, and $O$ and $U'$ sum to $U'$ (Lemma~\ref{te:lem:order}(1),(2)).

By Lemma~\ref{tj:lem:N}(3) (common summand $C$), (8) for $(A,B,C)=(U,O,U')$, (2) and (4), and by Lemma~\ref{tj:lem:sum}(2),
\[
 \begin{aligned}
 \mathcal N(A,B;Y)=\mathcal N(U,U';Y)&\le\mathcal N(U,O;Y)+\mathcal N(U',O;Y)\\
 &=\tfrac12[U,Y]+\tfrac12[U',Y]=\tfrac12\bigl([A,Y]+[B,Y]\bigr)-[C,Y].
 \end{aligned}
\]

(2) By Lemma~\ref{tj:lem:sum}(1), $Y^\circ(1)=Y_1^\circ(1)\boxplus Y_2^\circ(1)$, and by Lemma~\ref{rp:lem:inner}(1),(3) for $z=A^\circ(0)\boxplus B^\circ(\infty)$, $\langle Y^\circ(1),z\rangle\ge\langle Y_1^\circ(1),z\rangle+\langle Y_2^\circ(1),z\rangle$.
\end{proof}

For the rest of this subsection, $\hat E_t$, $F$, $\hat Q_t$ are as in Lemma~\ref{tk:lem:reg}. By Lemma~\ref{tk:lem:reg}(2) and \cite[Theorem~12.4 (3rd ed.)]{Billingsley} there is a finite Borel measure $\nu$ on $\R$ with $\nu((-\infty,t])=F(t)$ ($t\in\R$); then
\begin{equation}\label{tk:eq:nu}
 \nu(\R)=[P_0,P_0],\qquad\nu\bigl((-\infty,a)\bigr)=\lim_nF(a-\tfrac1n)=0,\qquad\nu\bigl((b,\infty)\bigr)=0 .
\end{equation}
Lemma~\ref{tk:lem:reg}(2) shows that $\nu$, $b$ and $(\hat E_t)_{t\in\R}$ satisfy the hypotheses of Lemma~\ref{tk:lem:J}; let $J$ and $\mathcal W$ be as there. Every $W\in\mathcal W_0$ lies in $\mathcal W$ (Lemma~\ref{tk:lem:reg}(2)); in particular $X,P_0\in\mathcal W$ (Lemma~\ref{tk:lem:inc}(1)). For $t\in\R$ put $q_t=1+(p-1)\mathbb 1_{(-\infty,t]}$, and let $r(x)=x^{-1}\mathbb 1_{[a,b]}(x)$.

\begin{lemma}\label{tk:lem:unit}
$J(1)=P_0$, $J(q_t)=\hat Q_t$ for $0\le t\le b$, and $X=J(r)$.
\end{lemma}

\begin{proof}
By \eqref{tk:eq:nu}, $1=\mathbb 1_{(-\infty,b]}$ $\nu$-almost everywhere, so $J(1)=\hat E_b=P_0$ by (J1). By (J1), (J3), $J(1)$ and $J((p-1)\mathbb 1_{(-\infty,t]})=(p-1)\cdot\hat E_t$ sum to $J(q_t)$, so $J(q_t)=\hat Q_t$ (Lemma~\ref{tk:lem:lim}(1)). Put $B=J(r)$ ($0\le r\le a^{-1}$, so $r\in L^2_+(\nu)$). By (J2) and Lemma~\ref{te:lem:split}(3), any two of $X$, $P_0$ and the systems $J(f)$ ($f\in L^2_+(\nu)$) are split by each other.

\emph{$B\preceq X$.} Let $a\le t\le b$ and $C_t=(pt)^{-1}\cdot\hat Q_t=J(q_t/(pt))$ ((J3)). By Lemma~\ref{tk:lem:reg}(3) and Lemma~\ref{te:lem:order}(2), $C_t\preceq(pt)^{-1}\cdot((pt)\cdot X)=X$. For $x\in[a,b]$, $q_t(x)/(pt)=t^{-1}\le x^{-1}$ if $x\le t$, and $q_t(x)/(pt)=(pt)^{-1}\le x^{-1}$ if $x>t$, as $x\le b=pa\le pt$; with \eqref{tk:eq:nu} and (J3), $C_t\preceq B$.

Let $0<\delta$ and $\psi$ a bounded nonnegative Borel function vanishing outside $(t-\delta,t]\cap[a,b]$, and $Y=J(\psi)$. Put
\[
 \Phi(Y)=\mathcal N(X,B;Y)-\tfrac12\bigl([X,Y]-[B,Y]\bigr).
\]
Lemma~\ref{tk:lem:err}(1) for $(A,B,C)=(X,B,C_t)$ and (J2) give, as $x^{-1}-t^{-1}=(t-x)/(xt)\le\delta a^{-2}$ for $x\in(t-\delta,t]\cap[a,b]$,
\begin{equation}\label{tk:eq:Phi}
 \Phi(J(\psi))\le[B,Y]-[C_t,Y]=\int\Bigl(r-\frac{q_t}{pt}\Bigr)\psi\,d\nu=\int\bigl(x^{-1}-t^{-1}\bigr)\psi(x)\,d\nu(x)\le\frac\delta{a^2}\int\psi\,d\nu .
\end{equation}
Let $0<\delta<a/2$, $n\ge1$ minimal with $b-n\delta<a$, $t_j=b-j\delta$ and $I_j=(t_{j+1},t_j]$ ($0\le j<n$). Then $a\le t_j\le b$ for $j<n$, the $I_j$ are disjoint, and $\bigcup_jI_j=(t_n,b]\supseteq[a,b]$. Let $\psi_j=r\mathbb 1_{I_j}$ and $S_m=J(\sum_{j<m}\psi_j)$; $S_0=J(0)=O$ and $S_n=B$ by \eqref{tk:eq:nu}.

By (J3), $S_m$ and $J(\psi_m)$ sum to $S_{m+1}$; by Lemma~\ref{tk:lem:err}(2) and Lemma~\ref{tj:lem:sum}(2), $\Phi(S_{m+1})\le\Phi(S_m)+\Phi(J(\psi_m))$; and $\Phi(O)=0$ (Lemma~\ref{rp:lem:inner}(1)). By \eqref{tk:eq:Phi} for $(t,\psi)=(t_j,\psi_j)$,
\[
 \mathcal N(X,B;B)-\tfrac12\bigl([X,B]-[B,B]\bigr)=\Phi(B)\le\sum_{j<n}\frac\delta{a^2}\int\psi_j\,d\nu=\frac\delta{a^2}\int r\,d\nu .
\]
Letting $\delta\to0$, $\mathcal N(X,B;B)\le\frac12([X,B]-[B,B])$, i.e.\ $-\langle B^\circ(1),X^\circ(0)\boxplus B^\circ(\infty)\rangle\le\frac12(\langle x_0,b_0\rangle-\|b_0\|^2)$. Proposition~\ref{tf:prop:crit} for $(X,Z)=(B,X)$ gives $B\preceq X$.

\emph{$X=B$.} Let $B$ and $D$ sum to $X$. By Lemma~\ref{te:lem:order}(3) and Lemma~\ref{te:lem:split}(3), $D$ is split by $X$, $B$, $P_0$ and every $J(f)$, and these are split by $D$. Let $0<\delta<a/2$ and $t_j,I_j$ ($j<n$) as above, and $u=t_{j+1}$; then $a/2<a-\delta\le u<b$.

By Lemma~\ref{tk:lem:reg}(3), $u\cdot X\preceq\hat Q_u$; let $u\cdot X$ and $W'$ sum to $\hat Q_u$, and $Y=J(\mathbb 1_{I_j})$. $W'$ is split by $Y$ (Lemma~\ref{te:lem:order}(3)), so by Lemma~\ref{tj:lem:sum}(2),(3), (J2), $q_u=1$ on $I_j$ and $[X,Y]=[B,Y]+[D,Y]$,
\[
 \nu(I_j)=[\hat Q_u,Y]=u[X,Y]+[W',Y]\ge u\int_{I_j}x^{-1}\,d\nu(x)+u[D,Y] .
\]
As $1-u/x=(x-u)/x\le\delta/a$ for $x\in I_j\cap[a,b]$, and $u>a/2$,
\[
 [D,Y]\le\frac\delta{au}\nu(I_j)\le\frac{2\delta}{a^2}\nu(I_j).
\]
Summing over $j<n$ with Lemma~\ref{tj:lem:sum}(2) and $\sum_j\mathbb 1_{I_j}=1$ $\nu$-almost everywhere, $[D,P_0]=[D,J(1)]\le2\delta a^{-2}\nu(\R)$; letting $\delta\to0$ and using $[D,P_0]\ge0$ (Lemma~\ref{tj:lem:sum}(3)), $[D,P_0]=0$.

Let $a\cdot X$ and $W''$ sum to $P_0$ (Lemma~\ref{tk:lem:inc}(1)); $W''$ is split by $D$. By Lemma~\ref{tj:lem:sum}(2),(3),
\[
 0=[D,P_0]=a[D,X]+[D,W'']\ge a\bigl([D,B]+[D,D]\bigr)\ge a[D,D]\ge0 .
\]
So $\|d_0\|^2=[D,D]=0$, and $\|d'_0\|=\|d_0\|=0$ (Lemma~\ref{gm:lem:split}(1)); hence $D\equiv O$, and $x_0=b_0\boxplus0=b_0$, $x'_0=b'_0$ (Lemma~\ref{rp:lem:inner}(2)). By Lemma~\ref{wf:lem:trans}(2), $X=B$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{td:inp:chain}]
Let $\rho(x)=x$ for $x<p$ and $\rho(x)=x/p$ for $x\ge p$. As $1<a<p$ and $b=pa$, $\rho([a,b])\subseteq[1,p)$: $\rho(x)\in[a,p)$ for $a\le x<p$ and $\rho(x)\in[1,a]$ for $p\le x\le b$. Let $m$ be the Borel measure $m(U)=\int\mathbb 1_U(\rho(x))\,x^{-2}\mathbb 1_{[a,b]}(x)\,d\nu(x)$.

Then $m(\R)\le a^{-2}\nu(\R)<\infty$, $m(\R\smallsetminus[1,p))=0$, and $\int h\,dm=\int h(\rho(x))\,x^{-2}\mathbb 1_{[a,b]}(x)\,d\nu(x)$ for bounded Borel $h\ge0$ on $[1,p)$ (indicators, simple functions, monotone convergence). For a weight function $\gamma$ put
\[
 f_\gamma(x)=\gamma(\rho(x))\,x^{-1}\,\mathbb 1_{[a,b]}(x),\qquad X^\gamma=J(f_\gamma);
\]
$0\le f_\gamma\le a^{-1}\sup_{[1,p)}\gamma$, so
\[
 f_\gamma\in L^2_+(\nu),\qquad f_{\gamma+\gamma'}=f_\gamma+f_{\gamma'},\qquad f_{c\gamma}=cf_\gamma.
\]

(W1) By (J3), $X^\gamma$ and $X^{\gamma'}$ sum to $X^{\gamma+\gamma'}$. (W2) $X^{c\gamma}=c\cdot X^\gamma$ by (J3). (W3) By (J2), $\langle X^\gamma_F(e_0),X^{\gamma'}_F(e_0)\rangle=\int f_\gamma f_{\gamma'}\,d\nu=\int\gamma\gamma'\,dm$. (W4) $f_1=r$, so $X^1=X$ by Lemma~\ref{tk:lem:unit}.

(W5) Let $\gamma(\mu)=\max(\mu,0)\mathbb 1_{J_0}(\mu)$ be a weight function ($J_0\subseteq\R$); then $J_0\cap(0,\infty)=\{\mu>0:\gamma(\mu)>0\}$ is Borel. As $\rho(x)/x=1$ for $x<p$ and $=p^{-1}$ for $x\ge p$,
\[
 f_\gamma=\mathbb 1_{U_1}+p^{-1}\mathbb 1_{U_2},\qquad U_1=\{x\in[a,p):\rho(x)\in J_0\},\quad U_2=\{x\in[p,b]:\rho(x)\in J_0\},
\]
with disjoint Borel sets $U_1,U_2$. For a Borel set $U$, $J(\mathbb 1_U)\preceq J(1)=P_0$ and $[J(\mathbb 1_U),P_0]=\nu(U)=[J(\mathbb 1_U),J(\mathbb 1_U)]$ by (J2), (J3) and Lemma~\ref{tk:lem:unit}; $P_0$ is extremal, so $J(\mathbb 1_U)$ is extremal by Lemma~\ref{tk:lem:ext}(3).

Hence $J(\mathbb 1_{U_1})$ and $J(p^{-1}\mathbb 1_{U_2})=p^{-1}\cdot J(\mathbb 1_{U_2})$ are extremal (Lemma~\ref{tk:lem:ext}(1)); they are split by each other,
\[
 [J(\mathbb 1_{U_1}),J(p^{-1}\mathbb 1_{U_2})]=p^{-1}\nu(U_1\cap U_2)=0,
\]
and they sum to $X^\gamma$ (J2), (J3). By Lemma~\ref{tk:lem:ext}(2), $X^\gamma$ is extremal. So $(X^\gamma,m)$ is a weight family on $X$.
\end{proof}


\subsection{Descent to a chain: reduction to one lifting step}\label{tm:sss:desc}
We prove Proposition~\ref{td:inp:desc} from four statements: the existence of a limit of a sequence of extensions of weak equivariant maps (Proposition~\ref{tm:inp:limit}), one lifting step at a regular level (Proposition~\ref{tm:inp:step}), the lower bound for the energy of a constant multiple of the system (Proposition~\ref{tp:prop:lower}, proved from Proposition~\ref{tp:inp:test}, a consequence of the plane tests relative to a weak map (Proposition~\ref{tx:inp:wtest}), and Propositions~\ref{tp:inp:tail}, \ref{tp:inp:cap}; the energy condition of the step is derived in Lemma~\ref{tp:lem:step}), the transfer of the energy condition from the target of a weak equivariant map to extremal lifts (Proposition~\ref{tm:inp:transfer}, proved from the transport of \S\ref{tm:sss:ext}, Proposition~\ref{tm:inp:carry}), and the energy condition between the rounded weights of two constant levels in a weight family (Proposition~\ref{tm:inp:target}); the equality case of Proposition~\ref{tp:prop:lower} at regular levels is Proposition~\ref{tx:prop:image} of \S\ref{tx:sss:edge}.

We define squares, their lifts, extensions and regular levels (Definition~\ref{tm:def:square}), we prove that lifts, bounded lifts and the order $\preceq$ are transported along extensions (Lemma~\ref{tm:lem:push}) and that the regular levels contain a countable dense set (Lemma~\ref{tm:lem:regular}), and we construct the systems of the chain by a countable iteration of lifting steps (Lemma~\ref{tm:lem:iter}).

We use Definitions~\ref{td:def:weak}, \ref{td:def:chain}, \ref{mp:def:lh}, \ref{mp:def:wf}, \ref{sp:def:energy}, Lemmas~\ref{sp:lem:push}, \ref{mp:lem:interp}(1), \ref{td:lem:scale}, \ref{te:lem:split}, Proposition~\ref{te:inp:cmp}, for Proposition~\ref{tm:inp:target} Lemmas~\ref{sp:lem:round}, \ref{gi:lem:round} and the identities \eqref{gi:eq:F1}, \eqref{gi:eq:F2}, for Proposition~\ref{tm:inp:limit} the ultraproducts of Lemma~\ref{lx:lem:ultra}(1),(2), and for Proposition~\ref{tm:inp:transfer} and Lemma~\ref{tp:lem:step} Proposition~\ref{tm:inp:carry} with \eqref{tn:eq:mono}, \eqref{tn:eq:Sup}, \eqref{tp:eq:dist} of \S\ref{tm:sss:ext} (whose proofs do not use the present subsubsection), Lemmas~\ref{te:lem:split}(4), \ref{gi:lem:round}, \ref{gi:lem:energy} and \eqref{gi:eq:F2}.

As in \S\ref{td:sss:defs}, an \emph{equivariant morphism} $i:\mathcal M\to\mathcal T$ of $G_p$-spaces is a morphism of filtered spaces preserving normalized length with $i(gA)=g\,i(A)$ for $g\in G_p$, finite $\iota$ and $A\in\mathcal D(\iota)$. By Lemma~\ref{mp:lem:interp}(1), $i_*$ is an injective isometry of points commuting with $\boxplus$, $t\cdot$ and $0$; the composite $j\circ i$ of equivariant morphisms is an equivariant morphism and $(j\circ i)_*=j_*\circ i_*$ (proof of Lemma~\ref{sp:lem:push}(5)).

For $l>0$, $r_l$ is the rounded weight of the constant weight function $l$ (Definition~\ref{sp:def:energy}(3)); it is a weight function (Lemma~\ref{sp:lem:round}(2)).

\begin{definition}\label{tm:def:square}
\begin{enumerate}
\item A \emph{square} $\sigma=(d,X,X',(X'^\gamma,m))$ consists of a weak equivariant map $d:\mathcal M\rightsquigarrow\mathcal M'$ of $G_p$-spaces, a system $X$ on $\mathcal M$ and a system $X'$ on $\mathcal M'$ such that $d$ carries $X$ to $X'$, and a weight family $(X'^\gamma,m)$ on $X'$; $m$ is the \emph{measure} of $\sigma$.
\item Let $\sigma$ be a square and $\gamma$ a weight function. A \emph{lift} of $\gamma$ in $\sigma$ is a system $Y$ on $\mathcal M$ such that $X$ is split by $Y$ and $d$ carries $Y$ to $X'^\gamma$. A system $G$ on $\mathcal M$ is a \emph{bounded lift} in $\sigma$ if it is a lift of some weight function and $G\preceq C\cdot X$ for some real $C\ge0$.
\item An \emph{extension} $E=(i,i',d_E)$ of a square $\sigma$ as in (1) consists of $G_p$-spaces $\mathcal T,\mathcal T'$, equivariant morphisms $i:\mathcal M\to\mathcal T$, $i':\mathcal M'\to\mathcal T'$ preserving normalized length and a weak equivariant map $d_E:\mathcal T\rightsquigarrow\mathcal T'$ such that
\[
 (d_E)_*(i_*x)=i'_*(d_*x)\qquad\text{for every point $x$ of $\mathcal M$.}
\]
The \emph{push} of $\sigma$ along $E$ is $\sigma_E=(d_E,i_*X,i'_*X',(i'_*X'^\gamma,m))$. If $E'=(j,j',d_{E'})$ is an extension of $\sigma_E$, then $E'\circ E=(j\circ i,j'\circ i',d_{E'})$.
\item Let $m$ be a finite Borel measure on $\R$ with $m(\R\smallsetminus[1,p))=0$. A real $l$ is \emph{regular} for $m$ if $l>0$ and $m(\{\mu\in\R:\ r_l(\mu)=l\})=0$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{tm:lem:push}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$ and $E=(i,i',d_E)$ an extension of $\sigma$.
\begin{enumerate}
\item $\sigma_E$ is a square with measure $m$. If $E'$ is an extension of $\sigma_E$, then $E'\circ E$ is an extension of $\sigma$ and $\sigma_{E'\circ E}=(\sigma_E)_{E'}$.
\item If $Y$ and $U$ sum to $Z$ (systems on $\mathcal M$), then $i_*Y$ and $i_*U$ sum to $i_*Z$. In particular $Y\preceq Z$ implies $i_*Y\preceq i_*Z$; and $i_*(c\cdot Y)=c\cdot i_*Y$ for $c\ge0$.
\item If $Y$ is a lift of $\gamma$ in $\sigma$, then $i_*Y$ is a lift of $\gamma$ in $\sigma_E$. If $G$ is a bounded lift of $\gamma$ in $\sigma$, i.e.\ a lift of $\gamma$ with $G\preceq C\cdot X$ for some $C\ge0$, then $i_*G$ is a bounded lift of $\gamma$ in $\sigma_E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{sp:lem:push}(1),(4), $i_*X$, $i'_*X'$ are systems and $(i'_*X'^\gamma,m)$ is a weight family on $i'_*X'$. By the identity in Definition~\ref{tm:def:square}(3) and since $d$ carries $X$ to $X'$,
\[
 (d_E)_*\bigl((i_*X)_F(e_0)\bigr)=i'_*\bigl(d_*X_F(e_0)\bigr)=i'_*X'_F(e_0)=(i'_*X')_F(e_0),
\]
and likewise at $e^*_0$; so $d_E$ carries $i_*X$ to $i'_*X'$. Let $E'=(j,j',d_{E'})$. Then $j\circ i$, $j'\circ i'$ are equivariant morphisms, and for points $x$ of $\mathcal M$
\[
 (d_{E'})_*\bigl((j\circ i)_*x\bigr)=(d_{E'})_*\bigl(j_*(i_*x)\bigr)=j'_*\bigl((d_E)_*(i_*x)\bigr)=j'_*\bigl(i'_*(d_*x)\bigr)=(j'\circ i')_*(d_*x).
\]
Both $\sigma_{E'\circ E}$ and $(\sigma_E)_{E'}$ are $(d_{E'},j_*i_*X,j'_*i'_*X',(j'_*i'_*X'^\gamma,m))$.

(2) By Lemma~\ref{sp:lem:push}(1),(2), $i_*Y$, $i_*U$, $i_*Z$ are systems and $i_*Y$ is split by $i_*U$; and $i_*Z_F(e_0)=i_*(Y_F(e_0)\boxplus U_F(e_0))=i_*Y_F(e_0)\boxplus i_*U_F(e_0)$, likewise at $e^*_0$. The points of $i_*(c\cdot Y)$ are $i_*(c\cdot y)=c\cdot i_*y$.

(3) $X$ is split by $Y$, so $i_*X$ is split by $i_*Y$ (Lemma~\ref{sp:lem:push}(2)); and
\[
 (d_E)_*\bigl((i_*Y)_F(e_0)\bigr)=i'_*\bigl(d_*Y_F(e_0)\bigr)=i'_*X'^\gamma_F(e_0),
\]
likewise at $e^*_0$, so $d_E$ carries $i_*Y$ to $i'_*X'^\gamma$. If moreover $G\preceq C\cdot X$, then $i_*G\preceq i_*(C\cdot X)=C\cdot i_*X$ by (2).
\end{proof}

\begin{lemma}\label{tm:lem:regular}
Let $m$ be a finite Borel measure on $\R$ with $m(\R\smallsetminus[1,p))=0$.
\begin{enumerate}
\item For $l>0$, $\{\mu\in\R:\ r_l(\mu)=l\}=\{lp^{-n}:\ n\in\Z\}$, and $l$ is regular for $m$ if and only if $m(\{lp^{-n_l}\})=0$, where $n_l\in\Z$ is the integer with $1\le lp^{-n_l}<p$.
\item The set of reals $l>0$ which are not regular for $m$ is countable.
\item There is a countable set $\Lambda$ of reals regular for $m$ which is dense in $[0,\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $\mu\le0$, then $r_l(\mu)=0\ne l$. Let $\mu>0$ and $n=\lceil\log_p(l/\mu)\rceil$; then $n-1<\log_p(l/\mu)\le n$, i.e.\ $l\le\mu p^n<pl$, and $r_l(\mu)=\mu p^n$. $r_l(\mu)=l \Longrightarrow \mu=lp^{-n}$. Conversely, if $\mu=lp^{-k}$ with $k\in\Z$, then $\mu p^k=l$ satisfies $l\le\mu p^k<pl$, which determines $k$, so $k=n$ and $r_l(\mu)=l$. Exactly one $n\in\Z$ satisfies $1\le lp^{-n}<p$, namely $n_l=\lfloor\log_p l\rfloor$; as $m(\R\smallsetminus[1,p))=0$,
\[
 m\bigl(\{\mu:\ r_l(\mu)=l\}\bigr)=m\bigl(\{lp^{-n}:\ n\in\Z\}\cap[1,p)\bigr)=m(\{lp^{-n_l}\}).
\]

(2) Let $A=\{x\in\R:\ m(\{x\})>0\}$. For $k\ge1$ there are at most $k\,m(\R)$ points $x$ with $m(\{x\})\ge1/k$, so $A$ is countable. If $l>0$ is not regular, then $lp^{-n_l}\in A$ by (1), so $l\in\bigcup_{n\in\Z}p^nA$, a countable set.

(3) For rationals $0\le a<b$ the interval $(a,b)$ is uncountable, so by (2) it contains a regular $l_{a,b}$. Let $\Lambda=\{l_{a,b}\}$; it is countable, and every nonempty open subset of $[0,\infty)$ contains an interval $(a,b)$ with rationals $0\le a<b$, hence a point of $\Lambda$.
\end{proof}

\emph{Ultraproducts along the stages.} For the proofs of Propositions~\ref{tm:inp:limit} and~\ref{tm:inp:wlimit} fix an ultrafilter $\mathcal U$ on $\N$ containing every cofinite set (it exists by Zorn's lemma, as the cofinite sets have the finite intersection property), and put $s_n=\{i\in\N:\ i\ge n\}\in\mathcal U$; then $\bigcap_ns_n=\varnothing$.

For $G_p$-spaces $\mathcal M_i$ ($i\in\N$) let $\mathcal N$ and $\psi$ be as in Lemma~\ref{lx:lem:ultra}(1). For $g\in G_p$, Lemma~\ref{lx:lem:ultra}(2) with $\phi_i$ the action of $g$ on $\mathcal M_i$ gives an automorphism $g_{\mathcal N}$ of $\mathcal N$ preserving normalized length, with $(gg')_{\mathcal N}=g_{\mathcal N}g'_{\mathcal N}$ and $1_{\mathcal N}=\mathrm{id}$; so $\mathcal N$ is a $G_p$-space, with $g\,\psi((A_i)_i)=\psi((gA_i)_i)$.

Since $\psi$ commutes with $\cap$, with preimages under the coordinate projections and with images and preimages by matrices, $\psi(A)\times\psi(A')=\psi((A_i\times A'_i)_i)$, and $\psi(C)\subseteq\psi(D)$ whenever $C_i\subseteq D_i$ for all $i$ (then $\psi(C)=\psi(C\cap D)=\psi(C)\cap\psi(D)$). We use without comment that $\psi(A)=\psi(B)$ if $A_i=B_i$ for $i$ in a set in $\mathcal U$ (Lemma~\ref{lx:lem:ultra}(1)), and that for a weak equivariant map $d:\mathcal M\rightsquigarrow\mathcal M'$ and $A,B\in\mathcal D(\iota)$, as $d(A\cap B)\subseteq d(A)\cap d(B)$ and by (V1) and Lemma~\ref{c0:lem:lambda}(2),
\begin{equation}\label{tn:eq:rel}
 \operatorname{rel}'(dA,dB)=\lambda'(dA)-\lambda'(dA\cap dB)\le\lambda(A)-\lambda(A\cap B)=\operatorname{rel}(A,B).
\end{equation}

\begin{proposition}[Limits of extensions]\label{tm:inp:limit}
For $n\in\N$ let $d_n:\mathcal M_n\rightsquigarrow\mathcal M'_n$ be weak equivariant maps of $G_p$-spaces, and $i_n:\mathcal M_n\to\mathcal M_{n+1}$, $i'_n:\mathcal M'_n\to\mathcal M'_{n+1}$ equivariant morphisms with $(d_{n+1})_*(i_{n*}x)=i'_{n*}(d_{n*}x)$ for all points $x$ of $\mathcal M_n$.

There are a weak equivariant map $d_\infty:\mathcal M_\infty\rightsquigarrow\mathcal M'_\infty$ of $G_p$-spaces and equivariant morphisms $j_n:\mathcal M_n\to\mathcal M_\infty$, $j'_n:\mathcal M'_n\to\mathcal M'_\infty$ ($n\in\N$) such that $(d_\infty)_*(j_{n*}x)=j'_{n*}(d_{n*}x)$ for all points $x$ of $\mathcal M_n$, and
\[
 j_{n+1}(i_n(A))=j_n(A),\qquad j'_{n+1}(i'_n(A'))=j'_n(A')\qquad(n\in\N,\ \iota\text{ finite},\ A\in\mathcal D_n(\iota),\ A'\in\mathcal D'_n(\iota)).
\]
\end{proposition}

\begin{proof}
Let $(\mathcal M_\infty,\psi)$ and $(\mathcal M'_\infty,\psi')$ be the ultraproducts of $(\mathcal M_i)$ and $(\mathcal M'_i)$ along $\mathcal U$ as above. For $n\le i$ let $i_{n,i}=i_{i-1}\circ\cdots\circ i_n$ ($i_{n,n}=\mathrm{id}$), and likewise $i'_{n,i}$; they are equivariant morphisms.

\emph{The morphisms $j_n$.} For $A\in\mathcal D_n(\iota)$ put $j_n(A)=\psi((A_i)_i)$ with $A_i=i_{n,i}(A)$ for $i\ge n$ and $A_i=W_i^\iota$ for $i<n$. As $i_{n,i}$ is a morphism preserving normalized length and $s_n\in\mathcal U$, the identities $j_n(0)=0$, $j_n(W^\iota)=W^\iota$, $j_n(A+B)=j_nA+j_nB$, $j_n(A\cap B)=j_nA\cap j_nB$, $j_n(tA)=t\,j_n(A)$, $j_n(t^{-1}B')=t^{-1}j_n(B')$ hold coordinatewise on $s_n$, hence after $\psi$; and $\lambda_\infty(j_nA)=\lim_{\mathcal U}\lambda_i(i_{n,i}A)=\lambda_n(A)$, $j_n(gA)=g\,j_n(A)$.

So $j_n$ is an equivariant morphism. As $i_{n+1,i}\circ i_n=i_{n,i}$ for $i\ge n+1$, $j_{n+1}(i_nA)=j_n(A)$. The same construction gives $j'_n$.

\emph{The map $d_\infty$.} For $A=(A_i)\in\prod_i\mathcal D_i(\iota)$ put $d_\infty(\psi(A))=\psi'((d_iA_i)_i)$. This is well defined: if $\psi(A)=\psi(B)$, then by Lemma~\ref{lx:lem:ultra}(1) and \eqref{tn:eq:rel},
\[
 \operatorname{rel}'_\infty\bigl(\psi'((d_iA_i)),\psi'((d_iB_i))\bigr)=\lim_{\mathcal U}\operatorname{rel}'_i(d_iA_i,d_iB_i)\le\lim_{\mathcal U}\operatorname{rel}_i(A_i,B_i)=\operatorname{rel}_\infty(\psi A,\psi B)=0,
\]
likewise with $A,B$ exchanged, and (C2) gives equality. (V1): if $\psi A\subseteq\psi B$, then $\psi A=\psi(A\cap B)$ and $d_i(A_i\cap B_i)\subseteq d_iB_i$, so $d_\infty\psi A\subseteq d_\infty\psi B$; $\lambda'_\infty(d_\infty\psi A)=\lim_{\mathcal U}\lambda'_i(d_iA_i)=\lim_{\mathcal U}\lambda_i(A_i)=\lambda_\infty(\psi A)$; $d_\infty(W^\iota)=W^\iota$. (V2): $t\,d_\infty(\psi A)=\psi'((td_iA_i))\subseteq\psi'((d_i(tA_i)))=d_\infty(t\,\psi A)$, and likewise for preimages. (V3): $d_\infty(\psi A\times\psi A')=\psi'((d_i(A_i\times A'_i)))=d_\infty\psi A\times d_\infty\psi A'$. (V4): $d_\infty(g\,\psi A)=\psi'((d_igA_i))=\psi'((g\,d_iA_i))=g\,d_\infty\psi A$. So $d_\infty$ is a weak equivariant map.

\emph{Compatibility.} For $S\in\mathfrak L_n$, $S$ is a step of the point $\mathbb 1_S$ (\S\ref{gm:sss:model}), so the hypothesis gives $d_{n+1}(i_nS)=i'_n(d_nS)$, and by induction $d_i(i_{n,i}S)=i'_{n,i}(d_nS)$ for $i\ge n$. Hence for a point $x$ of $\mathcal M_n$ and $a\in\R$, the steps $d_\infty(j_n(x_{\ge a}))=\psi'((d_ii_{n,i}x_{\ge a})_i)$ and $j'_n(d_n(x_{\ge a}))=\psi'((i'_{n,i}d_nx_{\ge a})_i)$ agree on $s_n$; so $(d_\infty)_*(j_{n*}x)=j'_{n*}(d_{n*}x)$.
\end{proof}

\emph{Energies of constant lifts.} We prove the lower bound $S(l\cdot X)^2\ge\mathcal E_m(l)$ (Proposition~\ref{tp:prop:lower}) from three statements: a plane family (Definition~\ref{tq:def:plane}) for $l\cdot X$ after an extension of the square (Proposition~\ref{tp:inp:test}, from Proposition~\ref{tx:inp:wtest}), the vanishing of the pairings of the weight family at the index $2$ with points split by the pairs of $X'$ whose form vanishes on $e_0,e_1$ (Proposition~\ref{tp:inp:tail}), and a bound for the projective interpolation of a family obtained by moving one point to the nodes (Proposition~\ref{tp:inp:cap}).

We use the shift $\varsigma,\varsigma'$, $g^\varsigma$, $\mathcal M^\varsigma$, $X^\varsigma$ and Lemma~\ref{tq:lem:shift} of \S\ref{tq:sss:finite}, the quantity $\mathcal M(Y)$ of \eqref{tq:eq:M} and Lemma~\ref{tq:lem:M}(2), the elements $g_{s,t}$ and \eqref{wl:eq:g} of \S\ref{wl:sss:pairs}, and Lemmas~\ref{tf:lem:frame}, \ref{tf:lem:bil}(1), \ref{tf:lem:cross}(4), \ref{gm:lem:split}, \ref{rp:lem:inner}, \ref{tn:lem:pair}(2), \ref{tn:lem:opp}, \ref{tn:lem:S}(2), \eqref{tn:eq:mono}, \eqref{tn:eq:equi}, \eqref{tm:eq:scal}. Put $k=p+1$, $\langle\gamma,\delta\rangle_m=\int\gamma\delta\,dm$ for weight functions $\gamma,\delta$, and for $s\in\mathsf P$
\[
 h_s=g_{s,\infty}\ (s\in\F_p),\qquad h_\infty=g_{\infty,0};
\]
by \eqref{wl:eq:g}, $h_se_0=d_s$, $h_s\cdot Y_F(e_1)=Y_F(d'_s)$ and $h_s\cdot Y_H(e^*_1)=Y_H(\varphi_s)$ for every system $Y$, where $d'_s=e_1$ ($s\in\F_p$), $d'_\infty=e_0$. For opposite $n,n'$ and $c>0$, the pair $(c\cdot n,c\cdot n')$ is opposite ($c\cdot n\boxplus c\cdot n'=c\cdot0=0$ by \eqref{wl:eq:scal}), and by Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{rp:lem:inner}(1) a point is split by $(c\cdot n,c\cdot n')$ if and only if it is split by $(n,n')$.

\begin{lemma}\label{tp:lem:wshift}
Let $(X^\gamma,m)$ be a weight family on a system $X$ on a $G_p$-space $\mathcal M$. Then $((X^\gamma)^\varsigma,m)$ is a weight family on the system $X^\varsigma$ on $\mathcal M^\varsigma$, and $(X^\gamma)^\varsigma_F(e_i)=X^\gamma_F(e_{i+1})$, $(X^\gamma)^\varsigma_H(e^*_i)=X^\gamma_H(e^*_{i+1})$ ($i\in\N$).
\end{lemma}

\begin{proof}
By Lemma~\ref{tq:lem:shift}(1),(2), $\mathcal M^\varsigma$ is a $G_p$-space and the $(X^\gamma)^\varsigma$ are systems on it. As $\varsigma e_i=e_{i+1}$ and $e^*_i\circ\varsigma'=e^*_{i+1}$, the last assertion is the definition of $X^\varsigma$. Let $h$ be as in \eqref{tq:eq:h}; by (X1), $h\cdot X^\gamma_F(e_i)=X^\gamma_F(e_{i+1})$ and $h\cdot X^\gamma_H(e^*_i)=X^\gamma_H(e^*_{i+1})$ for $i=0,1$.

So the points of $(X^\gamma)^\varsigma$ at $e_0,e_1,e^*_0,e^*_1$ are the images under $h$ of those of $X^\gamma$. As $h$ acts by an isometry commuting with $\boxplus$ and $t\cdot$ and preserving pairings, opposite pairs and splitting (\S\ref{te:sss:order}), (W1)--(W4) for $X^\gamma$ give (W1)--(W4) for $(X^\gamma)^\varsigma$.

By Lemma~\ref{tq:lem:shift}(3), $S((X^\gamma)^\varsigma)=S(X^\gamma)$ and $\|(X^\gamma)^{\varsigma\circ}(\infty)\|=\|h\cdot X^{\gamma\circ}(\infty)\|=\|X^{\gamma\circ}(\infty)\|$; so $(X^\gamma)^\varsigma$ is extremal if and only if $X^\gamma$ is (Definition~\ref{sp:def:energy}(1)), and (W5) follows.
\end{proof}

\emph{The dual system.} Let $\beta(u,v)=\sum_lu_lv_l$ for $u=\sum_lu_le_l$, $v=\sum_lv_le_l$ in $V$; $\beta$ is symmetric and nondegenerate. For $v\in V$ put $v^\flat=\beta(v,\cdot)=\sum_lv_le^*_l$, and for a finite $\varphi$ put $\varphi^\sharp=\sum_l\varphi(e_l)e_l$. Then $v\mapsto v^\flat$ is a bijection of $V\smallsetminus0$ onto the set of finite forms with inverse $\varphi\mapsto\varphi^\sharp$, and $(cv)^\flat=cv^\flat$, $(c\varphi)^\sharp=c\varphi^\sharp$ ($c\in\F_p^\times$). For $g\in G_p$ let $\tau(g):V\to V$ be the linear map with
\begin{equation}\label{ty:eq:tau}
 \beta(\tau(g)u,v)=\beta(u,g^{-1}v)\qquad(u,v\in V),\qquad\text{i.e.}\qquad \tau(g)e_l=\sum_k\beta(e_l,g^{-1}e_k)\,e_k .
\end{equation}
If $g^{-1}e_k=e_k$ for $k\ge n$, the sum has the terms $k<n$ and $k=l$ only, and for $l\ge n$ larger than every index occurring in $g^{-1}e_k$ ($k<n$) it is $e_l$; so $\tau(g)\in G_p$ once we know it is bijective. By \eqref{ty:eq:tau}, $\beta(\tau(g)\tau(h)u,v)=\beta(u,h^{-1}g^{-1}v)=\beta(\tau(gh)u,v)$ and $\tau(1)=1$; so $\tau:G_p\to G_p$ is a homomorphism. By \eqref{ty:eq:tau} and the symmetry of $\beta$,
\begin{equation}\label{ty:eq:flat}
 (gd)^\flat=d^\flat\circ\tau(g)^{-1},\qquad \tau(g)\varphi^\sharp=(\varphi\circ g^{-1})^\sharp\qquad(g\in G_p,\ 0\ne d\in V,\ \varphi\text{ finite});
\end{equation}
indeed $\beta(gd,w)=\beta(d,\tau(g)^{-1}w)$ is \eqref{ty:eq:tau} for $u=\tau(g)^{-1}w$, $v=gd$, and $(\tau(g)\varphi^\sharp)^\flat=\varphi\circ g^{-1}$ is \eqref{ty:eq:tau} for $u=\varphi^\sharp$. For a $G_p$-space $\mathcal M$ let $\mathcal M^\tau$ be the same filtered space with the action $g\star A=\tau(g)A$; it is a $G_p$-space. For a system $X$ on $\mathcal M$ the \emph{dual system} $X^\vee$ has the points
\[
 X^\vee_F(d)=X_H(d^\flat)\quad(0\ne d\in V),\qquad X^\vee_H(\varphi)=X_F(\varphi^\sharp)\quad(\varphi\text{ finite}).
\]

\begin{lemma}\label{ty:lem:dual}
Let $X$ be a system on a $G_p$-space $\mathcal M$.
\begin{enumerate}
\item $X^\vee$ is a system on $\mathcal M^\tau$, with $X^\vee_F(e_l)=x'_l$, $X^\vee_H(e^*_l)=x_l$ ($l\in\N$), $V_{X^\vee}=V'_X$ and $V'_{X^\vee}=V_X$.
\item If $i:\mathcal M\to\mathcal T$ is an equivariant morphism, then $i$ is an equivariant morphism $\mathcal M^\tau\to\mathcal T^\tau$ and $i_*(X^\vee)=(i_*X)^\vee$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $e_l^\flat=e^*_l$ and $(e^*_l)^\sharp=e_l$ give the points at $e_l,e^*_l$, and $V_{X^\vee}=x'_0\boxplus x'_1=V'_X$, $V'_{X^\vee}=x_0\boxplus x_1=V_X$. (X1): by (X1) for $X$ and \eqref{ty:eq:flat},
\[
 g\star X^\vee_F(d)=X_H\bigl(d^\flat\circ\tau(g)^{-1}\bigr)=X_H\bigl((gd)^\flat\bigr)=X^\vee_F(gd),\qquad g\star X^\vee_H(\varphi)=X_F\bigl(\tau(g)\varphi^\sharp\bigr)=X^\vee_H(\varphi\circ g^{-1}).
\]
(X2) is (X2) for $X$. (X3): $x'_0,x_0$ are opposite as $x_0\boxplus x'_0=0$ and $\boxplus$ is commutative (Lemma~\ref{rp:lem:inner}(2)); means are additive under $\boxplus$ (proof of Lemma~\ref{gm:lem:split}(2)), so $\overline{x'_0}=\bar0-\overline{x_0}=0$. (X4): $\langle x'_0,x'_1\rangle=\langle x_0,x_1\rangle=0$ by (X4) for $X$; with $\pi=g_{(0\,1)}$ (the element of \eqref{tf:eq:perm} for the transposition of $0,1$), (X1) gives $\pi\cdot x_1=x_0$, $\pi\cdot x'_0=x'_1$, and as $\pi$ preserves pairings (Lemma~\ref{mp:lem:interp}(1)), $\langle x'_0,x_1\rangle=\langle x'_1,x_0\rangle=0$. (X5): $(e_0+e_1)^\flat=e^*_0+e^*_1$ and $(e^*_0+e^*_1)^\sharp=e_0+e_1$, so (X5) for $X^\vee$ is (X5) for $X$ with the two identities exchanged.

(2) $\mathcal M^\tau$, $\mathcal T^\tau$ have the filtered spaces and normalized lengths of $\mathcal M$, $\mathcal T$; $i(\tau(g)A)=\tau(g)\,i(A)$, and the points of $i_*(X^\vee)$ and $(i_*X)^\vee$ are both $i_*X_H(d^\flat)$, $i_*X_F(\varphi^\sharp)$.
\end{proof}

\emph{Tests relative to a weak map.} For a point $z$ of $\mathcal M'$ and a system $X'$ on $\mathcal M'$, the pair $(V_{X'},V'_{X'})$ is opposite (Lemma~\ref{tf:lem:mid}(3) for $Z=X=X'$, Lemma~\ref{te:lem:split}(1)), so the splitting of $z$ by it is defined.

\begin{proposition}[Plane tests relative to a weak map]\label{tx:inp:wtest}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces, $X$ a system on $\mathcal M$ and $X'$ a system on $\mathcal M'$ such that $d$ carries $X$ to $X'$, and $z$ a point of $\mathcal M'$ split by $(V_{X'},V'_{X'})$.

There are $G_p$-spaces $\mathcal T,\mathcal T'$, equivariant morphisms $i:\mathcal M\to\mathcal T$, $i':\mathcal M'\to\mathcal T'$, a weak equivariant map $d_E:\mathcal T\rightsquigarrow\mathcal T'$ with $(d_E)_*(i_*x)=i'_*(d_*x)$ for all points $x$ of $\mathcal M$, a plane family $U$ for the system $Y=i_*X$ on $\mathcal T$ and a plane family $U^\vee$ for the dual system $Y^\vee$ on $\mathcal T^\tau$ (Definition~\ref{tq:def:plane}) such that, with $k=p+1$, $u_0=U(e_0)$ and the transposition $\pi=g_{(0\,1)}$ of \eqref{tf:eq:perm}:
\begin{enumerate}
\item[(T1)] for every point $L$ of $\mathcal M$ such that $i_*L$ is split by $(y_0,y'_0)$,
\[
 \sum_{s\in\mathsf P}\langle Y_F(d_s),i_*L\rangle\le\langle u_0,i_*L\rangle ;
\]
\item[(T2)] for every system $A$ on $\mathcal M$ such that $i_*A_F(e_0)$ is split by $(y_0,y'_0)$, with $D=i_*A_F(e_0)\boxplus y'_0$,
\[
 \mathcal M(i_*A)\le\mathcal M(Y)+2k\langle u_0,D\rangle+2k^2\|D\|^2 ;
\]
\item[(T3)] with $\sigma_U=u_0\boxplus\lambda_p\cdot V'_Y$ and $\sigma_{U^\vee}=U^\vee(e_0)\boxplus\lambda_p\cdot V_Y$,
\[
 \bigl\langle(d_E)_*(\pi\cdot\sigma_{U^\vee}),\,i'_*z\bigr\rangle\le\bigl\langle(d_E)_*\sigma_U,\,i'_*z\bigr\rangle .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Proved in \S\ref{aq:sss:approx}.
\end{proof}

In \cite[\S58.9]{abcQ} (over $\Q$), (T1)--(T3) are the inequalities (610), (611) and (609) there (with the factor $k^2$ in place of $2k^2$ in (611)); approximate plane families with errors $\varepsilon\to0$ are built as in \S\S58.4--58.8 there, and the extension is the ultrapower of the source and the target with the coordinatewise weak map. In (T3), $\pi$ acts on $\mathcal T$ (not on $\mathcal T^\tau$); by Lemma~\ref{ty:lem:dual}(1), $V'_{Y^\vee}=V_Y$, so $\sigma_{U^\vee}$ is the point $\sigma_U$ formed for the dual system.

\begin{proposition}[Plane family after an extension]\label{tp:inp:test}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$ and $l>0$. There are an extension $E=(i,i',d_E)$ of $\sigma$, with $i:\mathcal M\to\mathcal T$, and a plane family $U$ for the system $l\cdot i_*X$ on $\mathcal T$ (Definition~\ref{tq:def:plane}).
\end{proposition}

\begin{proof}
By \eqref{tm:eq:scal}, $d$ carries $l\cdot X$ to $l\cdot X'$, and $0$ is split by $(V_{l\cdot X'},V'_{l\cdot X'})$ (Lemma~\ref{gm:lem:split}(3)). Proposition~\ref{tx:inp:wtest} for $(d,l\cdot X,l\cdot X',0)$ gives $\mathcal T,\mathcal T',i,i',d_E$ and a plane family $U$ for $i_*(l\cdot X)=l\cdot i_*X$ (Lemma~\ref{tm:lem:push}(2)); $E=(i,i',d_E)$ is an extension of $\sigma$ (Definition~\ref{tm:def:square}(3)).
\end{proof}

\begin{proposition}[Pairings at the index two]\label{tp:inp:tail}
Let $(X^\gamma,m)$ be a weight family on a system $X$ on a $G_p$-space $\mathcal M$, and $u$ a point split by $\bigl(X_F(\varsigma v),X_H(\psi\circ\varsigma')\bigr)$ for all $0\ne v\in V$ and all finite $\psi$ with $\psi(e_0)=0\ne\psi(v)$. Then $\langle u,X^\delta_F(e_2)\rangle=\langle u,X^\delta_H(e^*_2)\rangle=0$ for every weight function $\delta$.
\end{proposition}

Proposition~\ref{tp:inp:tail} is proved in \S\ref{tw:sss:tail}.

\begin{proposition}[Bound on an interval of weights]\label{tp:inp:cap}
Let $(X^\gamma,m)$ be a weight family on a system $X$ on a $G_p$-space $\mathcal M$, and $z_0$ a point with $\langle z_0,X^\delta_F(e_1)\rangle=\langle z_0,X^\delta_H(e^*_1)\rangle=0$ for every weight function $\delta$. Put $w_s=h_s\cdot z_0$ ($s\in\mathsf P$). Then for every weight function $\gamma$, with $c=r_\gamma$,
\[
 pk\bigl(\langle z_0,X^\gamma_F(e_0)\rangle-\langle\gamma,c\rangle_m\bigr)\le\tfrac12\Bigl(k\sum_{s\in\mathsf P}\|w_s\|^2-\bigl\|\mathcal I(\mathsf P,w;\infty)\bigr\|^2\Bigr)-p\langle c,c\rangle_m .
\]
\end{proposition}

Proposition~\ref{tp:inp:cap} is proved in \S\ref{tw:sss:cap}.

\begin{proposition}[Energies of constant lifts]\label{tp:prop:lower}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square and $l>0$. Then $S(l\cdot X)^2\ge\mathcal E_m(l)$, where $l$ also denotes the constant weight function $l$.
\end{proposition}

\begin{proof}
\emph{Reduction.} Let $E=(i,i',d_E)$ and $U$ be as in Proposition~\ref{tp:inp:test}. By Lemma~\ref{tm:lem:push}(1),(2), $\sigma_E$ is a square with measure $m$ and $l\cdot i_*X=i_*(l\cdot X)$; by Lemma~\ref{sp:lem:push}(3), $S(l\cdot i_*X)=S(l\cdot X)$. Replacing $\sigma$ by $\sigma_E$, we may assume that $U$ is a plane family for $Y=l\cdot X$ on $\mathcal M$. Put
\begin{gather*}
 t=\tfrac pk,\quad a=\|y_0\|^2,\quad u_0=U(e_0),\quad \hat u=u_0\boxplus t\cdot y'_0,\quad z_0=d_*\hat u,\\
 n=X'^l_F(e_0),\quad n'=X'^l_H(e^*_0),\quad c=r_l .
\end{gather*}

\emph{Step 0: the target points.} By \eqref{tm:eq:scal}, (W2) and (W4), $d$ carries $Y$ to $X'^l\equiv l\cdot X'$ (as in the proof of Lemma~\ref{tp:lem:step}). By Lemma~\ref{tf:lem:frame}, every $0\ne w\in V$ is $ge_0$ and every finite $\varphi$ is $c'\,e^*_0\circ g^{-1}$ ($c'\in\F_p^\times$) for some $g\in G_p$; with (X1), (X2) and \eqref{tn:eq:equi},
\begin{equation}\label{tp:eq:all}
 d_*Y_F(w)=X'^l_F(w)=l\cdot X'_F(w),\qquad d_*Y_H(\varphi)=X'^l_H(\varphi)=l\cdot X'_H(\varphi).
\end{equation}
By \eqref{tn:eq:mono} and (W3), $a=\|n\|^2=\langle l,l\rangle_m$.

\emph{Step 1: the norm of $\hat u$.} By (U5) and Lemma~\ref{gm:lem:split}(2), $u_0$ is split by $(y_0,y'_0)$ and by $(y_2,y'_2)$ (opposite by (X3), (X1)), and $\langle u_0,y'_0\rangle=-\langle u_0,y_0\rangle$; by Lemma~\ref{gm:lem:split}(1), $\|y'_0\|^2=a$. By (U2), Lemma~\ref{rp:lem:inner}(1),(3) and \eqref{tn:eq:mono},
\begin{equation}\label{tp:eq:E1}
 k^2\|z_0\|^2=k^2\|\hat u\|^2=k^2\mathcal M(Y)+p^2a-2pk\langle u_0,y_0\rangle .
\end{equation}

\emph{Step 2: the moved family.} Let $s\in\mathsf P$. The map $(h_s^\varsigma)^{-1}=(h_s^{-1})^\varsigma$ fixes $e_0$ and maps $\varsigma V$ onto itself, so $e^*_0\circ(h_s^\varsigma)^{-1}=e^*_0$ and $h_s^\varsigma\cdot y'_0=y'_0$ by (X1); by (U1), $U(d_s)=U(h_se_0)=h_s^\varsigma\cdot u_0$. Hence $U(d_s)\boxplus t\cdot y'_0=h_s^\varsigma\cdot\hat u$, and with $w_s=h_s^\varsigma\cdot z_0=d_*(h_s^\varsigma\cdot\hat u)$ (\eqref{tn:eq:equi}), (U4) and Lemma~\ref{tn:lem:S}(2) give
\begin{equation}\label{tp:eq:E2}
 (p^2+p+1)\bigl(\mathcal M(Y)-pa\bigr)\le\bigl\|\mathcal I(\mathsf P,w;\infty)\bigr\|^2,\qquad \|w_s\|=\|z_0\| .
\end{equation}

\emph{Step 3: pairings at the index two.} Let $0\ne v\in V$ and $\psi$ finite with $\psi(e_0)=0\ne\psi(v)$; by (X2) we may assume $\psi(v)=1$. As $\psi(e_0)=0$, the vectors $e_0,v$ are independent; choose a finite $\varphi$ with $\varphi(e_0)=1$, $\varphi(v)=0$. Lemma~\ref{tf:lem:frame} gives $g\in G_p$ with $ge_0=e_0$, $ge_1=v$, $e^*_1\circ g^{-1}=\psi$.

Then $g^\varsigma e_2=\varsigma v$, and, as $\varsigma'(g^\varsigma)^{-1}=g^{-1}\varsigma'$ (proof of Lemma~\ref{tq:lem:shift}(2)),
\[
 e^*_2\circ(g^\varsigma)^{-1}=e^*_1\circ\varsigma'\circ(g^\varsigma)^{-1}=\psi\circ\varsigma'.
\]
By (U1), $g^\varsigma\cdot u_0=U(ge_0)=u_0$; applying $g^\varsigma$ to the splitting of $u_0$ by $(y_2,y'_2)$ and using (X1), $u_0$ is split by $(Y_F(\varsigma v),Y_H(\psi\circ\varsigma'))$.

By Lemma~\ref{tn:lem:opp} and \eqref{tp:eq:all}, $d_*u_0$ is split by $l\cdot(X'_F(\varsigma v),X'_H(\psi\circ\varsigma'))$, hence by $(X'_F(\varsigma v),X'_H(\psi\circ\varsigma'))$. Proposition~\ref{tp:inp:tail} for $(X'^\gamma,m)$ and $u=d_*u_0$ gives
\begin{equation}\label{tp:eq:E3}
 \langle d_*u_0,X'^\delta_F(e_2)\rangle=\langle d_*u_0,X'^\delta_H(e^*_2)\rangle=0\qquad\text{for every weight function }\delta .
\end{equation}

\emph{Step 4: removing the translation.} By Lemma~\ref{tn:lem:opp} for the opposite pairs $(y_0,y'_0)$, $(n,n')$ (\eqref{tp:eq:all}), $d_*u_0$ is split by $(n,n')$ and $\langle d_*u_0,n'\rangle=\langle u_0,y'_0\rangle$; with \eqref{tm:eq:scal}, Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{tn:lem:pair}(2), $z_0=d_*u_0\boxplus t\cdot n'$. Let $q$ be a point split by $(n,n')$ with $\langle q,n'\rangle=0$.

By Lemma~\ref{tf:lem:bil}(1) for the opposite pair $(t\cdot n',t\cdot n)$, by which $q$ and $d_*u_0$ are split,
\begin{equation}\label{tp:eq:E4}
 \langle q,z_0\rangle=\langle q,d_*u_0\rangle+t\langle q,n'\rangle=\langle q,d_*u_0\rangle .
\end{equation}
Let $\delta$ be a weight function. By (W1), $X'^\delta$ is split by $X'^l$, so $X'^\delta_F(e_1)$, $X'^\delta_H(e^*_1)$ are split by $(n,n')$, and their pairings with $n'$ vanish (Lemma~\ref{tf:lem:cross}(4)). Let $\tau\in G_p$ exchange $e_1,e_2$ and fix the other $e_i$; then $\tau\cdot n=n$, $\tau\cdot n'=n'$, $\tau\cdot X'^\delta_F(e_1)=X'^\delta_F(e_2)$ and $\tau\cdot X'^\delta_H(e^*_1)=X'^\delta_H(e^*_2)$ by (X1). So \eqref{tp:eq:E4} applies to
\[
 q\in\bigl\{X'^\delta_F(e_1),\ X'^\delta_F(e_2),\ X'^\delta_H(e^*_2)\bigr\}.
\]
 With \eqref{tp:eq:E3}, \eqref{tp:eq:all}, \eqref{tn:eq:mono} and (U3),
\begin{gather}
 \langle z_0,X'^\delta_F(e_2)\rangle=\langle z_0,X'^\delta_H(e^*_2)\rangle=0,\label{tp:eq:E5}\\
 \langle z_0,X'^l_F(e_1)\rangle=\langle d_*u_0,d_*y_1\rangle\ge\langle u_0,y_1\rangle=ka-\langle u_0,y_0\rangle .\label{tp:eq:E6}
\end{gather}

\emph{Step 5: the interval bound.} By Lemma~\ref{tp:lem:wshift}, $((X'^\gamma)^\varsigma,m)$ is a weight family on $X'^\varsigma$ on $\mathcal M'^\varsigma$, with $(X'^\delta)^\varsigma_F(e_1)=X'^\delta_F(e_2)$, $(X'^\delta)^\varsigma_H(e^*_1)=X'^\delta_H(e^*_2)$ and $(X'^l)^\varsigma_F(e_0)=X'^l_F(e_1)$.

In $\mathcal M'^\varsigma$, $h_s$ acts by $h_s^\varsigma$, so the family of Proposition~\ref{tp:inp:cap} for $z_0$ is $(w_s)_s$. By \eqref{tp:eq:E5}, Proposition~\ref{tp:inp:cap} applies with $\gamma=l$:
\[
 pk\bigl(\langle z_0,X'^l_F(e_1)\rangle-\langle l,c\rangle_m\bigr)\le\tfrac12\Bigl(k^2\|z_0\|^2-\bigl\|\mathcal I(\mathsf P,w;\infty)\bigr\|^2\Bigr)-p\langle c,c\rangle_m ,
\]
using $\sum_s\|w_s\|^2=k\|z_0\|^2$ (\eqref{tp:eq:E2}). By \eqref{tp:eq:E1}, \eqref{tp:eq:E2} and $k^2-(p^2+p+1)=p$, $p^2+p(p^2+p+1)=pk^2$, the right side is at most
\[
 \tfrac12\bigl(p\,\mathcal M(Y)+pk^2a-2pk\langle u_0,y_0\rangle\bigr)-p\langle c,c\rangle_m ,
\]
and by \eqref{tp:eq:E6} the left side is at least $pk(ka-\langle u_0,y_0\rangle-\langle l,c\rangle_m)$. Dividing by $p$, the terms $k\langle u_0,y_0\rangle$ cancel:
\[
 \mathcal M(Y)\ge k^2a-2k\langle l,c\rangle_m+2\langle c,c\rangle_m .
\]
By Lemma~\ref{tq:lem:M}(2), $\mathcal M(Y)=\frac{k^2}2a+S(Y)^2$. With $a=\langle l,l\rangle_m$ and $\lambda_p=\frac k2$,
\[
 S(Y)^2\ge\int\Bigl(\tfrac{k^2}2l^2-2klc+2c^2\Bigr)dm=\int2\bigl(\lambda_pl-r_l\bigr)^2\,dm=\mathcal E_m(l).\qedhere
\]
\end{proof}

\begin{proposition}[One lifting step]\label{tm:inp:step}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$. For every $l$ regular for $m$ there are an extension $E=(i,i',d_E)$ of $\sigma$, with $i:\mathcal M\to\mathcal T$, and a system $P$ on $\mathcal T$ such that $P$ is a lift of $r_l$ in $\sigma_E$, $P$ is extremal, and $i_*G$ is split by $P$ for every bounded lift $G$ in $\sigma$.
\end{proposition}

Proposition~\ref{tm:inp:step} is proved in \S\ref{ub:sss:step} (Proposition~\ref{ub:prop:step}), following \cite[\S\S 59.5--60.2]{abcQ} (over $\Q$): the system $P$ is assembled from a line family and a dual line family realized in one extension, by a grading with a prescribed opposite. The energy condition for $(l\cdot i_*X,P)$ follows from Proposition~\ref{tm:inp:step} and Proposition~\ref{tp:prop:lower} (Lemma~\ref{tp:lem:step}).

The ingredients are: the equality of energies $S(l\cdot X)^2=\mathcal E_m(l)$ and the pairings at the index one \cite[(619), (620)]{abcQ} (Proposition~\ref{tx:prop:image}); the lower bound for lifts and the splitting of the plane family at bounded lifts (Propositions~\ref{ty:prop:lift}, \ref{ty:prop:bsplit}); the images of the centers \cite[(621), (622)]{abcQ} (Propositions~\ref{tz:prop:center}, \ref{tz:prop:image}); the grading relative to an opposite pair \cite[Lemma~60.1]{abcQ} and the family $Q$ of \cite[\S60.1, (624)]{abcQ} (Propositions~\ref{ua:prop:rgrade}, \ref{ua:prop:pair}); and, in \S\ref{ub:sss:step}, the line family $Q$ with the equality \cite[\S57.1, (586)]{abcQ}, the splitting of both centers at bounded lifts, the insertion of a spare coordinate and the matching of $Q$ with the dual family \cite[\S60.2]{abcQ}.

The positivity \cite[\S60.2, (625)]{abcQ} is Proposition~\ref{ub:inp:pos}, proved in \S\ref{ub:sss:step} from the plane test (T1) of Proposition~\ref{tx:inp:wtest} (Lemmas~\ref{uc:lem:zero}, \ref{uc:lem:shift}, \ref{uc:lem:test}).

\begin{lemma}\label{tp:lem:step}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $l$ regular for $m$, and $E=(i,i',d_E)$, $P$ as in Proposition~\ref{tm:inp:step}. Then $S(l\cdot i_*X)^2=\mathcal E_m(l)$, and $(l\cdot i_*X,P)$ satisfies the energy condition.
\end{lemma}

\begin{proof}
By Lemma~\ref{tm:lem:push}(1), $\sigma_E=(d_E,X_E,X'_E,(X'^\gamma_E,m))$ with $X_E=i_*X$, $X'_E=i'_*X'$, $X'^\gamma_E=i'_*X'^\gamma$ is a square. Put $Y=l\cdot X_E$ and $x_\gamma(s)=X'^{\gamma\circ}_E(s)$ for weight functions $\gamma$ and $s\in\mathsf P=\mathbb P^1(\F_p)$.

\emph{$d_E$ carries $Y$ to $X'^l_E$ and $P$ to $X'^{r_l}_E$.} By \eqref{tm:eq:scal}, $d_E$ carries $Y$ to $l\cdot X'_E$. By (W2) and (W4), $X'^l_E\equiv l\cdot X'^1_E$ and $X'^1_E\equiv X'_E$, so $X'^l_E\equiv l\cdot X'_E$, i.e.\ the two systems have the same points at $e_0$ and $e^*_0$; so $d_E$ carries $Y$ to $X'^l_E$. The second assertion is Definition~\ref{tm:def:square}(2) for the lift $P$.

\emph{The distance.} As $P$ is a lift, $X_E$ is split by $P$, and so is $Y$ (Lemma~\ref{te:lem:split}(4) with $s=l$, $t=1$; $1\cdot P=P$ by Definition~\ref{rp:def:points}(3)). By Proposition~\ref{tm:inp:carry}(1), $X'^l_E$ is split by $X'^{r_l}_E$ and $\langle X'^l_{E,F}(e_0),X'^{r_l}_{E,F}(e_0)\rangle=\langle Y_F(e_0),P_F(e_0)\rangle$; by \eqref{tn:eq:mono} the norms of the points at $e_0$ agree.

By \eqref{tp:eq:dist} for $(Y,P)$ and for $(X'^l_E,X'^{r_l}_E)$, and by \eqref{gi:eq:F2} for the weight family $(X'^\gamma_E,m)$ on $X'_E$ (Lemma~\ref{sp:lem:push}(4)), with $(p+1)l-2r_l=2(\lambda_pl-r_l)$,
\begin{align*}
 \operatorname{dist}\bigl((p+1)\cdot Y^\circ(\infty),2\cdot P^\circ(\infty)\bigr)^2&=\operatorname{dist}\bigl((p+1)\cdot x_l(\infty),2\cdot x_{r_l}(\infty)\bigr)^2=\operatorname{dist}\bigl(x_{(p+1)l}(\infty),x_{2r_l}(\infty)\bigr)^2\\
 &=\tfrac12\int\bigl((p+1)l-2r_l\bigr)^2\,dm=\mathcal E_m(l).
\end{align*}

\emph{The energy.} By Lemma~\ref{tm:lem:push}(2), $Y=i_*(l\cdot X)$, so $S(Y)=S(l\cdot X)$ by Lemma~\ref{sp:lem:push}(3), and $S(Y)^2\ge\mathcal E_m(l)$ by Proposition~\ref{tp:prop:lower}. By Proposition~\ref{tm:inp:carry}(4) for $d_E$, which carries $Y$ to $X'^l_E$, $S(Y)\le S(X'^l_E)=\|\mathcal I(\mathsf P,x_l;\infty)\|$. By Lemma~\ref{gi:lem:round}, $X'^{r_l}_E$ is extremal, and Lemma~\ref{gi:lem:energy} for $\lambda=r_l$ gives
\[
 \mathcal E_m(l)\le S(Y)^2\le\bigl\|\mathcal I(\mathsf P,x_l;\infty)\bigr\|^2\le\tfrac12\int\bigl((p+1)l-2r_l\bigr)^2\,dm=\mathcal E_m(l).
\]
So $S(Y)^2=\mathcal E_m(l)$, and $S(Y)$ is the distance above. As $Y$ is split by $P$ and $P$ is extremal, $(Y,P)$ satisfies the energy condition (Definition~\ref{sp:def:energy}(2)).
\end{proof}

\begin{proposition}[Transfer of the energy condition]\label{tm:inp:transfer}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $\gamma,\delta$ weight functions, $Y$ a lift of $\gamma$ and $P$ a lift of $\delta$ in $\sigma$, such that $Y$ is split by $P$, $Y$ and $P$ are extremal and $(X'^\gamma,X'^\delta)$ satisfies the energy condition. Then $S(Y)=S(X'^\gamma)$ and $(Y,P)$ satisfies the energy condition.
\end{proposition}

\begin{proof}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$. By Definition~\ref{tm:def:square}(2), $d$ carries $Y$ to $X'^\gamma$ and $P$ to $X'^\delta$. The proof of Proposition~\ref{tm:inp:carry} (\S\ref{tm:sss:ext}) does not use the present subsubsection.

\emph{The distance.} By Proposition~\ref{tm:inp:carry}(1), $X'^\gamma$ is split by $X'^\delta$ and $\langle X'^\gamma_F(e_0),X'^\delta_F(e_0)\rangle=\langle Y_F(e_0),P_F(e_0)\rangle$; by \eqref{tn:eq:mono}, $\|X'^\gamma_F(e_0)\|=\|d_*Y_F(e_0)\|=\|Y_F(e_0)\|$ and $\|X'^\delta_F(e_0)\|=\|P_F(e_0)\|$. The identity \eqref{tp:eq:dist} for $(V,L)=(Y,P)$ and for $(V,L)=(X'^\gamma,X'^\delta)$ and the energy condition for $(X'^\gamma,X'^\delta)$ give
\[
 \operatorname{dist}\bigl((p+1)\cdot Y^\circ(\infty),2\cdot P^\circ(\infty)\bigr)=\operatorname{dist}\bigl((p+1)\cdot X'^{\gamma\circ}(\infty),2\cdot X'^{\delta\circ}(\infty)\bigr)=S(X'^\gamma).
\]

\emph{The energies.} By Proposition~\ref{tm:inp:carry}(4), as $d$ carries $Y$ to $X'^\gamma$, $X'^{\gamma\circ}(\infty)=d_*Y^\circ(\infty)$ and $S(Y)\le S(X'^\gamma)$. By \eqref{tn:eq:mono}, $\|X'^{\gamma\circ}(\infty)\|=\|Y^\circ(\infty)\|$. By \eqref{tn:eq:Sup} for $V=X'^\gamma$ and the extremality of $Y$ (Definition~\ref{sp:def:energy}(1)),
\[
 S(Y)\le S(X'^\gamma)\le(p-1)\|X'^{\gamma\circ}(\infty)\|=(p-1)\|Y^\circ(\infty)\|=S(Y).
\]
So $S(Y)=S(X'^\gamma)$, which is the distance above. As $Y$ is split by $P$ and $P$ is extremal, $(Y,P)$ satisfies the energy condition (Definition~\ref{sp:def:energy}(2)).
\end{proof}

In \cite[\S\S 59.4, 60.3]{abcQ} (over $\Q$) the transfer is stated without the extremality of $Y$; it then rests on the equality of energies $S(Y)^2=\mathcal E_m(\gamma)=S(X'^\gamma)^2$ for every lift $Y$ of $\gamma$. In the proof of Proposition~\ref{td:inp:desc} below, $Y$ is extremal, and the inequality $S(Y)\le S(X'^\gamma)$ suffices.

\begin{proposition}[Energy condition between rounded levels]\label{tm:inp:target}
Let $(X^\gamma,m)$ be a weight family on a system $X$ on a $G_p$-space $\mathcal M$, and let $l,l'$ be reals with $0<l<l'<pl$. Then $(X^{r_l},X^{r_{l'}})$ satisfies the energy condition.
\end{proposition}

\begin{proof}
We use the notation $x_\gamma(s)=X^{\gamma\circ}(s)$ and the identities \eqref{gi:eq:F1}, \eqref{gi:eq:F2} of \S\ref{gi:sss:interp} ($p$ is odd, \S\ref{mp:sss:defs}). By (W1), $X^{r_l}$ is split by $X^{r_{l'}}$, and by Lemma~\ref{gi:lem:round}, $X^{r_l}$ and $X^{r_{l'}}$ are extremal. Let $\mu\in[1,p)$. By Lemma~\ref{sp:lem:round}(1),(2), $r_l(\mu)=\mu p^n$ with $l\le\mu p^n<pl$.

If $r_l(\mu)\ge l'$, then $l'\le r_l(\mu)<pl<pl'$, so $r_{l'}(\mu)=r_l(\mu)$; if $r_l(\mu)<l'$, then $l'<pl\le pr_l(\mu)<pl'$, so $r_{l'}(\mu)=pr_l(\mu)$. In both cases
\[
 \bigl((p+1)r_l(\mu)-2r_{l'}(\mu)\bigr)^2=(p-1)^2r_l(\mu)^2 .
\]
By \eqref{gi:eq:F2} ($c\cdot x_\gamma(\infty)=x_{c\gamma}(\infty)$ and the distance at one node), as $m(\R\smallsetminus[1,p))=0$,
\[
 \operatorname{dist}\bigl((p+1)\cdot x_{r_l}(\infty),2\cdot x_{r_{l'}}(\infty)\bigr)^2=\tfrac12\int\bigl((p+1)r_l-2r_{l'}\bigr)^2\,dm=\tfrac{(p-1)^2}2\int r_l^2\,dm=(p-1)^2\|x_{r_l}(\infty)\|^2 .
\]
As $X^{r_l}$ is extremal, $S(X^{r_l})=(p-1)\|x_{r_l}(\infty)\|$ (Definition~\ref{sp:def:energy}(1)), which is the distance above.
\end{proof}

\begin{lemma}\label{tm:lem:iter}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$, and $(l_n)_{n\in\N}$ reals regular for $m$. There are an extension $E=(i,i',d_E)$ of $\sigma$, with $i:\mathcal M\to\mathcal T$, and systems $P_n$ ($n\in\N$) on $\mathcal T$ such that for all $k,n\in\N$:
\begin{enumerate}
\item $P_n$ is a lift of $r_{l_n}$ in $\sigma_E$, and $(l_n\cdot i_*X,P_n)$ satisfies the energy condition;
\item $P_k$ is split by $P_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The stages.} Put $\sigma_0=\sigma$. Let $n\ge0$ and let $\sigma_n=(d_n,X_n,X'_n,(X'^\gamma_n,m))$ be a square with measure $m$, $d_n:\mathcal M_n\rightsquigarrow\mathcal M'_n$. As $l_n$ is regular for $m$, Proposition~\ref{tm:inp:step} and Lemma~\ref{tp:lem:step} give an extension $E_n=(i_n,i'_n,d_{n+1})$ of $\sigma_n$ and a system $Q_n$ on the source $\mathcal M_{n+1}$ of $d_{n+1}$ such that, with $\sigma_{n+1}=(\sigma_n)_{E_n}=(d_{n+1},X_{n+1},X'_{n+1},(X'^\gamma_{n+1},m))$ (Lemma~\ref{tm:lem:push}(1)),
\begin{enumerate}
\item[(a)] $Q_n$ is a lift of $r_{l_n}$ in $\sigma_{n+1}$ and $(l_n\cdot X_{n+1},Q_n)$ satisfies the energy condition;
\item[(b)] $i_{n*}G$ is split by $Q_n$ for every bounded lift $G$ in $\sigma_n$.
\end{enumerate}
For $k\le n$ let $i_{k,n}=i_{n-1}\circ\cdots\circ i_k:\mathcal M_k\to\mathcal M_n$ ($i_{n,n}$ the identity), and $E_{k,n}=E_{n-1}\circ\cdots\circ E_k$ for $k<n$; by Lemma~\ref{tm:lem:push}(1) and induction, $\sigma_n=(\sigma_k)_{E_{k,n}}$, so $\sigma_n$ has the system $X_n=i_{k,n*}X_k$.

\emph{Earlier lifts are bounded.} Let $k\in\N$. We claim that $i_{k+1,n*}Q_k$ is a bounded lift in $\sigma_n$ for $n\ge k+1$. For $n=k+1$: $Q_k$ is a lift by (a), and by (a), Proposition~\ref{te:inp:cmp} and Lemma~\ref{td:lem:scale},
\[
 Q_k\preceq p\cdot(l_k\cdot X_{k+1})=(pl_k)\cdot X_{k+1}.
\]
If the claim holds for $n$, then it holds for $n+1$ by Lemma~\ref{tm:lem:push}(3) applied to $E_n$, as $i_{n*}i_{k+1,n*}Q_k=i_{k+1,n+1*}Q_k$. By (b) for $G=i_{k+1,n*}Q_k$,
\begin{equation}\label{tm:eq:split}
 i_{k+1,n+1*}Q_k\ \text{is split by}\ Q_n\qquad(k<n).
\end{equation}

\emph{The limit.} Proposition~\ref{tm:inp:limit} for $(d_n,i_n,i'_n)_{n\in\N}$ gives $d_\infty:\mathcal M_\infty\rightsquigarrow\mathcal M'_\infty$ and $j_n$, $j'_n$. Then $L_n=(j_n,j'_n,d_\infty)$ is an extension of $\sigma_n$, and $j_{n+1}\circ i_n=j_n$, $j'_{n+1}\circ i'_n=j'_n$ give $L_{n+1}\circ E_n=L_n$; by induction $j_n\circ i_{k,n}=j_k$ for $k\le n$. By Lemma~\ref{tm:lem:push}(1),
\[
 (\sigma_{n+1})_{L_{n+1}}=(\sigma_n)_{L_{n+1}\circ E_n}=(\sigma_n)_{L_n},
\]
so $(\sigma_n)_{L_n}=\sigma_{L_0}$ for all $n$. Put $E=L_0$, $i=j_0$, $\mathcal T=\mathcal M_\infty$ and $P_n=j_{n+1*}Q_n$; then $i_*X=j_{n*}X_n$ for every $n$.

(1) By (a) and Lemma~\ref{tm:lem:push}(3) for $L_{n+1}$, $P_n$ is a lift of $r_{l_n}$ in $(\sigma_{n+1})_{L_{n+1}}=\sigma_E$. By Lemma~\ref{tm:lem:push}(2),
\[
 j_{n+1*}(l_n\cdot X_{n+1})=l_n\cdot j_{n+1*}X_{n+1}=l_n\cdot i_*X,
\]
so $(l_n\cdot i_*X,P_n)$ satisfies the energy condition by (a) and Lemma~\ref{sp:lem:push}(3).

(2) Let $k<n$. By \eqref{tm:eq:split} and Lemma~\ref{sp:lem:push}(2) for $j_{n+1}$, using $j_{n+1}\circ i_{k+1,n+1}=j_{k+1}$, the system $j_{k+1*}Q_k=P_k$ is split by $j_{n+1*}Q_n=P_n$. By Lemma~\ref{te:lem:split}(3), $P_n$ is split by $P_k$; and $P_n$ is split by $P_n$ by Lemma~\ref{te:lem:split}(1).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{td:inp:desc}]
Let $(X'^\gamma,m)$ be a weight family on $X'$; then $\sigma=(d,X,X',(X'^\gamma,m))$ is a square. Let $\Lambda$ be as in Lemma~\ref{tm:lem:regular}(3); it is infinite, being dense in $[0,\infty)$, and we enumerate it as $\Lambda=\{l_n:\ n\in\N\}$ with $l_n\ne l_k$ for $n\ne k$.

Lemma~\ref{tm:lem:iter} gives an extension $E=(i,i',d_E)$ of $\sigma$ with $i:\mathcal M\to\mathcal T$ and systems $P_n$ on $\mathcal T$. Put $P(l_n)=P_n$. We verify that $(\Lambda,P)$ is a chain for $i_*X$.

(Ch1) is Lemma~\ref{tm:lem:iter}(1). (Ch2): $i_*X$ is split by $P(l_n)$ since $P_n$ is a lift in $\sigma_E$ (Definition~\ref{tm:def:square}(2)), and $P(l_k)$ is split by $P(l_n)$ by Lemma~\ref{tm:lem:iter}(2).

(Ch3) Let $l=l_k$, $l'=l_n$ with $0<l<l'<pl$. By Lemma~\ref{tm:lem:push}(1), $\sigma_E=(d_E,i_*X,\allowbreak i'_*X',\allowbreak(i'_*X'^\gamma,m))$ is a square, so $(i'_*X'^\gamma,m)$ is a weight family on the system $i'_*X'$, and by Proposition~\ref{tm:inp:target}, $(i'_*X'^{r_l},i'_*X'^{r_{l'}})$ satisfies the energy condition.

By Lemma~\ref{tm:lem:iter}, $P_k$ is a lift of $r_l$ and $P_n$ a lift of $r_{l'}$ in $\sigma_E$, $P_k$ is split by $P_n$, and $P_k$, $P_n$ are extremal, as $(l\cdot i_*X,P_k)$ and $(l'\cdot i_*X,P_n)$ satisfy the energy condition (Definition~\ref{sp:def:energy}(2)). By Proposition~\ref{tm:inp:transfer}, $(P_k,P_n)$ satisfies the energy condition, and by Proposition~\ref{te:inp:cmp}, $P(l)\preceq P(l')$ and $P(l')\preceq p\cdot P(l)$.
\end{proof}

\subsection{Extension to a closed family: reduction to one extremal partner}\label{tm:sss:ext}
We prove Proposition~\ref{td:inp:ext} from three statements: the existence, after a weak equivariant map, of an extremal partner for one member of a finite family of pairwise split systems (Proposition~\ref{tm:inp:finite}, proved from Proposition~\ref{tq:inp:plane}, through Proposition~\ref{ap:inp:pair}, and Proposition~\ref{tq:inp:complete}), the transport of splitting, sums and the energy condition along weak equivariant maps (Proposition~\ref{tm:inp:carry}), and the existence of a limit of a sequence of weak equivariant maps carrying systems (Proposition~\ref{tm:inp:wlimit}).

We prove Proposition~\ref{tm:inp:carry} from the equality case of the monotonicity of pairings under weak equivariant maps (Lemmas~\ref{tn:lem:pair}, \ref{tn:lem:opp}) and from the monotonicity of the projective interpolation (Lemma~\ref{tn:lem:S}), we prove Proposition~\ref{tm:inp:wlimit} by an ultraproduct of the stages and the transport of systems along weak equivariant maps (Lemma~\ref{tn:lem:image}), we construct the stages of the iteration (Lemma~\ref{tm:lem:stages}) and derive Proposition~\ref{td:inp:ext}.

We use Definitions~\ref{td:def:weak}, \ref{td:def:chain}, \ref{rp:def:points}(3), \ref{sp:def:energy}, Lemmas~\ref{td:lem:weak}, \ref{td:lem:scale}, \ref{te:lem:split}, \ref{te:lem:order}(3), \ref{wf:lem:trans}(2), Proposition~\ref{te:inp:box}, and for Proposition~\ref{tm:inp:carry} the couplings and sums of \S\ref{rp:sss:points} (Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, \ref{rp:lem:monotone}, \ref{rp:lem:sum}, \ref{rp:lem:densecomplete}, Proposition~\ref{rp:prop:points}), the finite and projective interpolations (Lemmas~\ref{rp:lem:finint}, \ref{gm:lem:satfib}, Proposition~\ref{gm:prop:satproj}), Lemmas~\ref{gm:lem:split}, \ref{tf:lem:mid}, \ref{gi:lem:star}(1), \ref{tj:lem:S}(1), and for Proposition~\ref{tm:inp:wlimit} the ultraproducts and ultralimits of Lemmas~\ref{lx:lem:ultra}, \ref{lx:lem:upt} as set up before Proposition~\ref{tm:inp:limit}.

The identity of a $G_p$-space is an equivariant morphism, hence a weak equivariant map (\S\ref{td:sss:defs}), and it carries every system to itself. For a weak equivariant map $d:\mathcal M\rightsquigarrow\mathcal M'$, a point $y$ of $\mathcal M$ and $c\ge0$,
\begin{equation}\label{tm:eq:scal}
 d_*(c\cdot y)=c\cdot d_*y :
\end{equation}
for $c>0$, $(d_*(c\cdot y))_{\ge a}=d(y_{\ge a/c})=(c\cdot d_*y)_{\ge a}$ (Definition~\ref{rp:def:points}(3)); for $c=0$, $d_*0$ has the steps $d(W)=W$ ($a\le0$) and $d(0)=0$ ($a>0$) by (V1) and Lemma~\ref{td:lem:weak}, so $d_*0=0$. By \eqref{tm:eq:scal} and Lemma~\ref{td:lem:scale}, if $d$ carries $Y$ to $Y'$, then $d$ carries $c\cdot Y$ to $c\cdot Y'$.

\begin{proposition}[One extremal partner]\label{tm:inp:finite}
Let $\mathcal M$ be a $G_p$-space, $I$ a finite set, $(G_k)_{k\in I}$ systems on $\mathcal M$ such that $G_k$ is split by $G_{k'}$ for all $k,k'\in I$, and $k_0\in I$. There are a $G_p$-space $\mathcal M'$, a weak equivariant map $d:\mathcal M\rightsquigarrow\mathcal M'$ and systems $G'_k$ ($k\in I$) and $P$ on $\mathcal M'$ such that $d$ carries $G_k$ to $G'_k$ and $G'_k$ is split by $P$ for every $k\in I$, and $(G'_{k_0},P)$ satisfies the energy condition.
\end{proposition}

\begin{proof}
Proved in \S\ref{tq:sss:finite}.
\end{proof}

For the proof of Proposition~\ref{tm:inp:carry} we compare pairings, sums and projective interpolations before and after a weak equivariant map. Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces. On the lattices $\mathfrak L=\mathcal D(\{1\})$, $\mathfrak L'=\mathcal D'(\{1\})$, $d$ is monotone with $\lambda'\circ d=\lambda$ by (V1); so by Lemma~\ref{rp:lem:monotone}, Lemma~\ref{td:lem:weak} and Lemma~\ref{rp:lem:metric}(5), for points $x,y$ of $\mathcal M$,
\begin{equation}\label{tn:eq:mono}
 \|d_*x\|=\|x\|,\qquad \operatorname{dist}(d_*x,d_*y)\le\operatorname{dist}(x,y),\qquad \langle d_*x,d_*y\rangle\ge\langle x,y\rangle .
\end{equation}
For $g\in G_p$ and a point $y$, $(d_*(g\cdot y))_{\ge a}=d(g(y_{\ge a}))=g(d(y_{\ge a}))$ by (V4), so
\begin{equation}\label{tn:eq:equi}
 d_*(g\cdot y)=g\cdot d_*y .
\end{equation}

\begin{lemma}\label{tn:lem:pair}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map and $x,y$ points of $\mathcal M$ with $\langle d_*x,d_*y\rangle=\langle x,y\rangle$.
\begin{enumerate}
\item $d(x_{\ge a}\wedge y_{\ge b})=d(x_{\ge a})\wedge d(y_{\ge b})$ for $a,b\in\R$, and $\nu_{d_*x,d_*y}=\nu_{x,y}$.
\item $d_*(x\boxplus y)=d_*x\boxplus d_*y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put
\[
 \begin{gathered}
 Q_{a,b}=[a,\infty)\times[b,\infty),\qquad \nu=\nu_{x,y},\qquad \nu'=\nu_{d_*x,d_*y},\\
 g(a,b)=\nu'(Q_{a,b})-\nu(Q_{a,b}).
 \end{gathered}
\]
Since $d(x_{\ge a}\wedge y_{\ge b})\subseteq d(x_{\ge a})\wedge d(y_{\ge b})$ by (V1),
\[
 g(a,b)=\lambda'\bigl(d(x_{\ge a})\wedge d(y_{\ge b})\bigr)-\lambda'\bigl(d(x_{\ge a}\wedge y_{\ge b})\bigr)\ge0 .
\]
By the Fubini identity in the proof of Lemma~\ref{rp:lem:monotone}, applied to $\nu$ and to $\nu'$, whose marginals coincide (Lemma~\ref{td:lem:weak}), and Lemma~\ref{rp:lem:metric}(5),
\[
 0=\langle d_*x,d_*y\rangle-\langle x,y\rangle=\iint_{\R^2}g(a,b)\,da\,db ,
\]
with an integrable integrand; so $g=0$ almost everywhere. Let $a,b\in\R$ and choose $(a_k,b_k)\in(a-\frac1k,a)\times(b-\frac1k,b)$ with $g(a_k,b_k)=0$. Then $\mathbb 1_{Q_{a_k,b_k}}\to\mathbb 1_{Q_{a,b}}$ pointwise on $\R^2$ (if $u<a$, then $u<a_k$ for large $k$; likewise for $v<b$), and dominated convergence for $\nu$ and $\nu'$ gives $g(a,b)=0$.

So the two sets above have the same normalized length, and they coincide by Lemma~\ref{c0:lem:lambda}(3). Then $\nu'(Q_{a,b})=\nu(Q_{a,b})$ for all $a,b$, and $\nu'=\nu$ by uniqueness in Lemma~\ref{rp:lem:coupling}.

(2) For $k\ge1$ and a point $w$ let $R_kw$ be the step-finite point of the proof of Lemma~\ref{rp:lem:densecomplete}(1): $(R_kw)_{\ge a}=w_{\ge h_k(a)}$ with $h_k(a)=-\infty$, $\frac1k\lceil ka\rceil$, $+\infty$ for $a\le-k$, $-k<a\le k$, $a>k$, and $w_{\ge-\infty}=W$, $w_{\ge+\infty}=0$; then $\operatorname{dist}(R_kw,w)\to0$.

As $d(W)=W$ and $d(0)=0$ (V1, Lemma~\ref{td:lem:weak}), $d_*(R_kw)=R_k(d_*w)$. Put $u=R_kx$, $v=R_ky$. Every step of $u$ ($v$) is a step of $x$ ($y$), or $W$, or $0$; by (1) and $d(W\wedge B)=d(B)=W\wedge d(B)$, $d(0\wedge B)=0$,
\begin{equation}\label{tn:eq:steps}
 d(u_{\ge a}\wedge v_{\ge b})=d(u_{\ge a})\wedge d(v_{\ge b})\qquad(a,b\in\R),
\end{equation}
so $\lambda'((d_*u)_{\ge a}\wedge(d_*v)_{\ge b})=\lambda(u_{\ge a}\wedge v_{\ge b})$ and $\nu_{d_*u,d_*v}=\nu_{u,v}$ (Lemma~\ref{rp:lem:coupling}). The join $(u+v)_{\ge c}=\bigvee_au_{\ge a}\wedge v_{\ge c-a}$ has finitely many distinct terms; by (V1) and \eqref{tn:eq:steps},
\[
 d\bigl((u+v)_{\ge c}\bigr)\supseteq\bigvee_ad(u_{\ge a})\wedge d(v_{\ge c-a})=(d_*u+d_*v)_{\ge c}.
\]
By Lemma~\ref{rp:lem:sum}(3), $\lambda'((d_*u+d_*v)_{\ge c})=\nu_{d_*u,d_*v}(\{s+t\ge c\})=\nu_{u,v}(\{s+t\ge c\})=\lambda((u+v)_{\ge c})=\lambda'(d((u+v)_{\ge c}))$, so the two sides coincide (Lemma~\ref{c0:lem:lambda}(3)), and $d_*(u+v)=d_*u+d_*v$. By Proposition~\ref{rp:prop:points}(1) ($d_*u$, $d_*v$ are step-finite),
\[
 d_*(R_kx\boxplus R_ky)=R_kd_*x\boxplus R_kd_*y .
\]
As $k\to\infty$, the left side tends to $d_*(x\boxplus y)$ by ($\Phi$2) and \eqref{tn:eq:mono}, and the right side to $d_*x\boxplus d_*y$ by ($\Phi$2).
\end{proof}

\begin{lemma}\label{tn:lem:opp}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map, $(n,n')$ an opposite pair of points of $\mathcal M$ such that $(d_*n,d_*n')$ is opposite, and $z$ a point split by $(n,n')$. Then $\langle d_*z,d_*n\rangle=\langle z,n\rangle$, $\langle d_*z,d_*n'\rangle=\langle z,n'\rangle$, and $d_*z$ is split by $(d_*n,d_*n')$.
\end{lemma}

\begin{proof}
By Lemma~\ref{gm:lem:split}(2) for both pairs and \eqref{tn:eq:mono},
\[
 0=\langle z,n\rangle+\langle z,n'\rangle\le\langle d_*z,d_*n\rangle+\langle d_*z,d_*n'\rangle\le0,\qquad\langle d_*z,d_*n\rangle\ge\langle z,n\rangle,\quad\langle d_*z,d_*n'\rangle\ge\langle z,n'\rangle .
\]
So both inequalities are equalities, and $d_*z$ is split by $(d_*n,d_*n')$ by Lemma~\ref{gm:lem:split}(2).
\end{proof}

\begin{lemma}\label{tn:lem:S}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map.
\begin{enumerate}
\item Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, $\rho=|N|r$, and $s\in\mathbb P^1(K)\smallsetminus N$. Then
\[
 \|I(\mathfrak d;s)\|^2=2\sum_{n=0}^{2\rho-2}\lambda\bigl(A_n(\mathfrak d)\bigr)-(2\rho-1)\Bigl(\rho+\sum_{v\in N}\bar z_v\Bigr)+\rho^2,
\]
$d_*\mathfrak d=(N,(d_*z_v)_v,r)$ is an interpolation datum, and $\|I(\mathfrak d;s)\|\le\|I(d_*\mathfrak d;s)\|$.
\item For $N\subseteq\mathbb P^1(\F_p)$, points $u=(u_v)_{v\in N}$ of $\mathcal M$ and $s\in\mathbb P^1(K)$, $\|\mathcal I(N,u;s)\|\le\|\mathcal I(N,d_*u;s)\|$, where $d_*u=(d_*u_v)_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $I=I(\mathfrak d;s)$, $a_n=\lambda(A_n(\mathfrak d))$ ($a_{-1}=0$), and $\ell_b=\lambda(I_{\ge b})$. By Lemma~\ref{rp:lem:finint}(4) (which holds for $N\subseteq\mathbb P^1(K)$, \S\ref{gm:sss:sat}), $I$ is $\rho$-integral, so $\operatorname{law}(I)$ lives on $\Z\cap[-\rho,\rho]$ and $\ell_b=\operatorname{law}(I)([b,\infty))$ by ($\Phi$4).

For integers $-\rho\le u\le\rho$, $u^2=\rho^2+\sum_{b=-\rho+1}^{\rho}(2b-1)[u\ge b]$ (both sides are $\rho^2$ at $u=-\rho$ and increase by $2u+1$ from $u$ to $u+1$). Integrating, by Lemma~\ref{rp:lem:metric}(5),
\[
 \|I\|^2=\rho^2+\sum_{b=-\rho+1}^{\rho}(2b-1)\,\ell_b .
\]
If $\rho=0$, then $\|I\|^2=0$ by the last identity, and $N=\varnothing$ or $r=0$; in the latter case every $z_v$ is $0$-integral and $\bar z_v=\Upsilon_{z_v}(W)=0$ by \eqref{rp:eq:Phiint}; so $\sum_{v\in N}\bar z_v=0$ and both sides of the assertion vanish. Let $\rho\ge1$. By Lemma~\ref{rp:lem:finint}(2) with $S'=W$, $\ell_b=\lambda(\operatorname{ev}_sA_{\rho-b}(\mathfrak d))=a_{\rho-b}-a_{\rho-b-1}$; with $n=\rho-b$,
\[
 \sum_{b=-\rho+1}^{\rho}(2b-1)\ell_b=\sum_{n=0}^{2\rho-1}(2\rho-2n-1)(a_n-a_{n-1})=-(2\rho-1)a_{2\rho-1}+2\sum_{n=0}^{2\rho-2}a_n ,
\]
and $a_{2\rho-1}=\rho+\sum_v\Upsilon_{z_v}(W)=\rho+\sum_v\bar z_v$ by Lemma~\ref{rp:lem:finint}(3) with $S'=W$ and \eqref{rp:eq:Phiint}. This is the formula.

The points $d_*z_v$ are $r$-integral, since their steps are $d(z_{v,\ge a})=d(z_{v,\ge\lceil a\rceil})$, $d(W)=W$ and $d(0)=0$; and $\overline{d_*z_v}=\bar z_v$, as the laws agree (Lemma~\ref{td:lem:weak}). Let $n\ge0$, $\iota=\{0,\dots,n\}$, $\kappa=N\times\iota$, $t\in K^{\kappa\times\iota}$ the matrix $f\mapsto(c^v_j(f))_{(v,j)\in\kappa}$ on $P_n=W^\iota$, and for points $y=(y_v)_{v\in N}$ let $Z(y)=\bigcap_{(v,j)\in\kappa}\mathrm{pr}_{(v,j)}^{-1}y_{v,\ge r-j}\in\mathcal D(\kappa)$, the product of the $y_{v,\ge r-j}$. Then $A_n(N,y,r)=t^{-1}Z(y)$. By (V3) and induction on $|\kappa|$, $d(Z(z))=Z(d_*z)$, and by (V2),
\[
 d\bigl(A_n(\mathfrak d)\bigr)=d\bigl(t^{-1}Z(z)\bigr)\subseteq t^{-1}d\bigl(Z(z)\bigr)=A_n(d_*\mathfrak d).
\]
By (V1),
\[
 \lambda(A_n(\mathfrak d))=\lambda'(d(A_n(\mathfrak d)))\le\lambda'(A_n(d_*\mathfrak d)).
\]
The formula for $\mathfrak d$ and $d_*\mathfrak d$ (same $N$, $\rho$ and $\sum_v\bar z_v$) gives $\|I(\mathfrak d;s)\|^2\le\|I(d_*\mathfrak d;s)\|^2$.

(2) Fix $s_0\in\mathbb P^1(K)\smallsetminus N$ ($K$ is infinite). By the proof of Proposition~\ref{gm:prop:satproj}(2), $\mathcal I(N,u;s)=\lim_D\mathcal J^s_{D,Dp^D}(u^{[D]})$, with $\mathcal J^s_{D,Dp^D}(u^{[D]})=p^{-D}\cdot I^\sharp(N,p^D\cdot u^{[D]},Dp^D;\operatorname{Fr}^{-D}(s))$ and $p^D\cdot u_v^{[D]}=\varrho_{Dp^D}(p^D\cdot u_v)$ (Definition~\ref{rp:def:interp}, ($\Phi$1)).

By Lemma~\ref{gm:lem:satfib}(1), $I^\sharp(\mathfrak e;s')$ has the law of $I(\mathfrak e;s_0)$ for every interpolation datum $\mathfrak e$ with node set $N$ and every $s'$, so the two have the same norm (Lemma~\ref{rp:lem:metric}(5)). With Lemma~\ref{rp:lem:inner}(1) and the continuity of $\|\cdot\|$,
\[
 \|\mathcal I(N,u;s)\|=\lim_Dp^{-D}\bigl\|I\bigl(N,(\varrho_{Dp^D}(p^D\cdot u_v))_v,Dp^D;s_0\bigr)\bigr\| ,
\]
and likewise for $d_*u$. The steps of $\varrho_r(y)$ are $W$, $y_{\ge\lceil a\rceil}$ and $0$, so $d_*\varrho_r(y)=\varrho_r(d_*y)$; with \eqref{tm:eq:scal}, $\varrho_{Dp^D}(p^D\cdot d_*u_v)=d_*\varrho_{Dp^D}(p^D\cdot u_v)$. By (1) each term for $u$ is at most the corresponding term for $d_*u$.
\end{proof}

\begin{proposition}[Transport along weak equivariant maps]\label{tm:inp:carry}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces, and let $d$ carry systems $X,Y$ on $\mathcal M$ to systems $X',Y'$ on $\mathcal M'$.
\begin{enumerate}
\item If $X$ is split by $Y$, then $X'$ is split by $Y'$ and $\langle X'_F(e_0),Y'_F(e_0)\rangle=\langle X_F(e_0),Y_F(e_0)\rangle$.
\item If $X$ and $Y$ sum to a system $Z$ on $\mathcal M$ and $X'$ and $Y'$ sum to a system $Z'$ on $\mathcal M'$, then $d$ carries $Z$ to $Z'$.
\item If $(X,Y)$ satisfies the energy condition, then $(X',Y')$ satisfies the energy condition.
\item $X'^\circ(s)=d_*X^\circ(s)$ for $s\in\mathbb P^1(\F_p)$, and $S(X)\le S(X')$. This uses only that $d$ carries $X$ to $X'$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use the notation $x_i,x'_i,y_i,y'_i$ of \S\ref{te:sss:order} and $\sigma$ of \eqref{te:eq:swap}. By Definition~\ref{td:def:weak}(3), (X1) for $X'$, \eqref{te:eq:swap} and \eqref{tn:eq:equi},
\begin{equation}\label{tn:eq:four}
 X'_F(e_0)=d_*x_0,\quad X'_H(e^*_0)=d_*x'_0,\quad X'_F(e_1)=\sigma\cdot d_*x_0=d_*x_1,\quad X'_H(e^*_1)=d_*x'_1,
\end{equation}
and likewise for $Y'$. By (X3) for $X'$ and $Y'$, $(d_*x_0,d_*x'_0)$ and $(d_*y_0,d_*y'_0)$ are opposite.

(1) The points $x_0,x'_0,x_1,x'_1$ are split by $(y_0,y'_0)$. By Lemma~\ref{tn:lem:opp} and \eqref{tn:eq:four}, the points of $X'$ at $e_0,e^*_0,e_1,e^*_1$ are split by $(d_*y_0,d_*y'_0)$, so $X'$ is split by $Y'$, and
\begin{equation}\label{tn:eq:pairs}
 \langle d_*x_0,d_*y_0\rangle=\langle x_0,y_0\rangle,\qquad\langle d_*x'_0,d_*y'_0\rangle=\langle x'_0,y'_0\rangle .
\end{equation}

(2) By Definition~\ref{td:def:chain}(1), $X$ is split by $Y$, $z_0=x_0\boxplus y_0$, $z'_0=x'_0\boxplus y'_0$, and $Z'_F(e_0)=d_*x_0\boxplus d_*y_0$, $Z'_H(e^*_0)=d_*x'_0\boxplus d_*y'_0$. By \eqref{tn:eq:pairs} and Lemma~\ref{tn:lem:pair}(2),
\[
 d_*z_0=Z'_F(e_0),\qquad d_*z'_0=Z'_H(e^*_0).
\]

(4) and (3). \emph{Midpoints.} We claim $X'^\circ(s)=d_*X^\circ(s)$ and $Y'^\circ(s)=d_*Y^\circ(s)$ for $s\in\mathsf P=\mathbb P^1(\F_p)$. As $x_1$ is split by $(x_0,x'_0)$ (Lemma~\ref{te:lem:split}(1)), Lemma~\ref{tn:lem:opp} gives $\langle d_*x_1,d_*x'_0\rangle=\langle x_1,x'_0\rangle$; by Lemma~\ref{tn:lem:pair}(2), \eqref{tm:eq:scal} and \eqref{tn:eq:four},
\[
 d_*X^\circ(\infty)=d_*\bigl(\tfrac12\cdot(x_1\boxplus x'_0)\bigr)=\tfrac12\cdot(d_*x_1\boxplus d_*x'_0)=X'^\circ(\infty).
\]
For $s\in\F_p$ let $g_s\in G_p$ with $g_se_0=e_1$, $g_se_1=e_0+se_1=d_s$, $g_se_l=e_l$ ($l\ge2$); then $\varphi_s\circ g_s=-e^*_0$, so $e^*_0\circ g_s^{-1}=-\varphi_s$, and by (X1), (X2) and Lemma~\ref{rp:lem:inner}(6), $g_s\cdot X^\circ(\infty)=\frac12\cdot(X_F(d_s)\boxplus X_H(\varphi_s))=X^\circ(s)$, likewise for $X'$. By \eqref{tn:eq:equi},
\[
 X'^\circ(s)=g_s\cdot d_*X^\circ(\infty)=d_*X^\circ(s).
\]
The same argument applies to $Y$.

\emph{Energies.} By the claim and Lemma~\ref{tn:lem:S}(2) for $N=\mathsf P$ and $s=\infty$, $S(X)\le S(X')$ and $S(Y)\le S(Y')$ (Definition~\ref{sp:def:energy}(1)). The midpoint claim and $S(X)\le S(X')$ use only that $d$ carries $X$ to $X'$; this proves (4).

For every system $V$, Lemma~\ref{tf:lem:mid}(2) for $(X,Z)=(V,V)$ (Lemma~\ref{te:lem:split}(1)) shows that $V^\circ(s),V^\circ(t)$ are opposite for $s\ne t$ and $\|V^\circ(s)\|^2=\frac12\|V_F(e_0)\|^2$ for all $s$; so Lemma~\ref{gi:lem:star}(1) ($|\mathsf P|=p+1\ge4$, $p$ odd, \S\ref{mp:sss:defs}) gives
\begin{equation}\label{tn:eq:Sup}
 S(V)\le(p-1)\|V^\circ(\infty)\| .
\end{equation}
\emph{$Y'$ is extremal.} By the claim and \eqref{tn:eq:mono}, $\|Y'^\circ(\infty)\|=\|Y^\circ(\infty)\|$; as $Y$ is extremal,
\[
 (p-1)\|Y'^\circ(\infty)\|=(p-1)\|Y^\circ(\infty)\|=S(Y)\le S(Y')\le(p-1)\|Y'^\circ(\infty)\|
\]
by \eqref{tn:eq:Sup}; so $Y'$ is extremal. \emph{The distance.} For systems $V,L$ with $V$ split by $L$, Lemma~\ref{tf:lem:mid}(2) for $(X,Z)=(L,V)$ and for $(V,V)$, $(L,L)$, and Lemma~\ref{rp:lem:inner}(1) give
\begin{equation}\label{tp:eq:dist}
 \operatorname{dist}\bigl((p+1)\cdot V^\circ(\infty),2\cdot L^\circ(\infty)\bigr)^2=\tfrac{(p+1)^2}2\|V_F(e_0)\|^2+2\|L_F(e_0)\|^2-2(p+1)\langle V_F(e_0),L_F(e_0)\rangle .
\end{equation}
Apply this to $(X,Y)$ and, by (1), to $(X',Y')$; by \eqref{tn:eq:four}, \eqref{tn:eq:mono} and \eqref{tn:eq:pairs} the right sides agree. Hence, by Lemma~\ref{tj:lem:S}(1) for $Y'$ and the energy condition for $(X,Y)$,
\[
 S(X')\le\operatorname{dist}\bigl((p+1)\cdot X'^\circ(\infty),2\cdot Y'^\circ(\infty)\bigr)=\operatorname{dist}\bigl((p+1)\cdot X^\circ(\infty),2\cdot Y^\circ(\infty)\bigr)=S(X)\le S(X').
\]
So equality holds throughout, and with (1) and the extremality of $Y'$, $(X',Y')$ satisfies the energy condition.
\end{proof}

\begin{lemma}\label{tn:lem:image}
\begin{enumerate}
\item If $d:\mathcal M\rightsquigarrow\mathcal M'$ and $d':\mathcal M'\rightsquigarrow\mathcal M''$ are weak equivariant maps, then $d'\circ d=(d'_\iota\circ d_\iota)_\iota$ is a weak equivariant map and $(d'\circ d)_*=d'_*\circ d_*$ on points.
\item Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map and $X$ a system on $\mathcal M$ such that $d_*X_F(e_0)$, $d_*X_H(e^*_0)$ are opposite. Then the points $d_*X_F(v)$ ($0\ne v\in V$), $d_*X_H(\varphi)$ ($\varphi$ finite) form a system $d_*X$ on $\mathcal M'$, and $d$ carries $X$ to $d_*X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\lambda''$ and $W''$ for the normalized length and the space of $\mathcal M''$. (V1): $A\subseteq B\Rightarrow dA\subseteq dB\Rightarrow d'(dA)\subseteq d'(dB)$, $\lambda''(d'(dA))=\lambda'(dA)=\lambda(A)$ and $d'(d(W^\iota))=d'(W'^\iota)=W''^\iota$. (V3): $d'(d(A\times A'))=d'(dA\times dA')=d'(dA)\times d'(dA')$. (V4): $d'(d(gA))=d'(g\,dA)=g\,d'(dA)$. (V2): by (V2) for $d'$ and $d$, then (V1) for $d'$, $t\,d'(dA)\subseteq d'(t\,dA)\subseteq d'(d(tA))$ and
\[
 d'(d(t^{-1}B))\subseteq d'(t^{-1}dB)\subseteq t^{-1}d'(dB).
\]
The steps of $(d'\circ d)_*x$ and $d'_*(d_*x)$ are both $d'(d(x_{\ge a}))$.

(2) We use the notation $x_i$, $x'_i$ of \S\ref{te:sss:order}; $d_*X_F(v)$ and $d_*X_H(\varphi)$ are points (Lemma~\ref{td:lem:weak}). (X1) follows from \eqref{tn:eq:equi}, (X2) is clear, and (X3) holds as $\operatorname{law}(d_*x_0)=\operatorname{law}(x_0)$ (Lemma~\ref{td:lem:weak}) and by hypothesis. (X4): $x_1,x'_1$ are split by $(x_0,x'_0)$ (Lemma~\ref{te:lem:split}(1)), so by Lemma~\ref{tn:lem:opp} and (X4) for $X$,
\[
 \langle d_*x_1,d_*x_0\rangle=\langle d_*x_1,d_*x'_0\rangle=\langle d_*x'_1,d_*x'_0\rangle=0,
\]
and by \eqref{te:eq:swap}, \eqref{tn:eq:equi} and the isometry $\sigma\cdot$, $\langle d_*x_0,d_*x'_1\rangle=\langle\sigma\cdot d_*x_1,\sigma\cdot d_*x'_0\rangle=\langle d_*x_1,d_*x'_0\rangle=0$. (X5): let $h,k\in G_p$ with $he_0=e_0+e_1$, $ke_1=e_0+e_1$, and $he_l=e_l$ ($l\ge1$), $ke_l=e_l$ ($l\ne1$). Then $e^*_0\circ k=e^*_0+e^*_1$ and $e^*_1\circ k=e^*_1$, so by (X1)
\[
 X_F(e_0+e_1)=h\cdot x_0,\quad X_F(e_1)=h\cdot x_1,\qquad X_H(e^*_0+e^*_1)=k^{-1}\cdot x'_0,\quad X_H(e^*_1)=k^{-1}\cdot x'_1 .
\]
By \eqref{tn:eq:equi}, the invariance of $\langle\cdot,\cdot\rangle$ under $G_p$ and the equalities just proved, $d_*$ preserves the pairing of each of the pairs $(x_0,x_1)$, $(h\cdot x_0,h\cdot x_1)$, $(x'_0,x'_1)$, $(k^{-1}\cdot x'_0,k^{-1}\cdot x'_1)$, all of which vanish. Lemma~\ref{tn:lem:pair}(2) applied to these pairs carries (X5) for $X$ to (X5) for $d_*X$. That $d$ carries $X$ to $d_*X$ is Definition~\ref{td:def:weak}(3).
\end{proof}

\begin{proposition}[Limits along weak equivariant maps]\label{tm:inp:wlimit}
For $n\in\N$ let $\mathcal M_n$ be $G_p$-spaces, $d_n:\mathcal M_n\rightsquigarrow\mathcal M_{n+1}$ weak equivariant maps and $G^n_k$ ($k\le n$) systems on $\mathcal M_n$ such that $G^n_k$ is split by $G^n_{k'}$ for $k,k'\le n$, and $d_n$ carries $G^n_k$ to $G^{n+1}_k$ for $k\le n$.

There are a $G_p$-space $\Omega$, weak equivariant maps $l_n:\mathcal M_n\rightsquigarrow\Omega$ ($n\in\N$) and systems $Y_k$ ($k\in\N$) on $\Omega$ such that $l_n$ carries $G^n_k$ to $Y_k$ for all $k\le n$.
\end{proposition}

\begin{proof}
Let $(\Omega,\psi)$ be the ultraproduct of $(\mathcal M_i)$ along $\mathcal U$ (before Proposition~\ref{tm:inp:limit}). For $n\le i$ let $d_{n,i}=d_{i-1}\circ\cdots\circ d_n:\mathcal M_n\rightsquigarrow\mathcal M_i$ ($d_{n,n}$ the identity), a weak equivariant map by Lemma~\ref{tn:lem:image}(1). By induction on $i$ and Lemma~\ref{tn:lem:image}(1), $d_{k,i}$ carries $G^k_k$ to $G^i_k$ for $k\le i$.

\emph{The maps $l_n$.} For $A\in\mathcal D_n(\iota)$ put $l_n(A)=\psi((A_i)_i)$ with $A_i=d_{n,i}(A)$ for $i\ge n$ and $A_i=W_i^\iota$ for $i<n$. Every relation of Definition~\ref{td:def:weak}(1) holds coordinatewise for these families (for $i<n$ trivially, as $tW^\iota\subseteq W^\kappa$ and $W^\iota\times W^\kappa=W^{\iota\sqcup\kappa}$), so by the properties of $\psi$ listed before Proposition~\ref{tm:inp:limit}, $l_n$ is monotone, $l_n(W^\iota)=W^\iota$,
\[
 \lambda_\Omega(l_nA)=\lim_{\mathcal U}\lambda_i(d_{n,i}A)=\lambda_n(A),
\]
and (V2)--(V4) hold: $l_n$ is a weak equivariant map. For $k\le n$, $d_{n,i}\circ d_{k,n}=d_{k,i}$ for $i\ge n$, so $l_n\circ d_{k,n}=l_k$, and
\begin{equation}\label{tn:eq:lcomp}
 l_{n*}(d_{k,n*}y)=l_{k*}y\qquad(\text{points }y\text{ of }\mathcal M_k).
\end{equation}

\emph{Pairings.} Let $y,w$ be points of $\mathcal M_n$ and $z_i=d_{n,i*}y$, $w_i=d_{n,i*}w$ ($i\ge n$). Their laws are those of $y$, $w$ (Lemma~\ref{td:lem:weak}), so both families are square integrable along $\mathcal U$. With $z_{i,\ge b}=W_i$ for $i<n$, the definition of $l_n$ and Definition~\ref{td:def:weak}(2) give $\psi((z_{i,\ge b})_i)=\psi((d_{n,i}(y_{\ge b}))_i)=l_n(y_{\ge b})$.

As $l_n$ is monotone and preserves normalized length (V1), $l_{n*}y$ is a point by Lemma~\ref{rp:lem:monotone}; in particular its steps are left continuous, so
\[
 \Bigl(\lim_{\mathcal U}z_i\Bigr)_{\ge a}=\bigwedge_{m\ge1}l_n\bigl(y_{\ge a-1/m}\bigr)=\bigwedge_{m\ge1}(l_{n*}y)_{\ge a-1/m}=(l_{n*}y)_{\ge a}\qquad(a\in\R),
\]
i.e.\ $\lim_{\mathcal U}z_i=l_{n*}y$. The same computation with $w$ in place of $y$ gives $\lim_{\mathcal U}w_i=l_{n*}w$. By Lemma~\ref{lx:lem:upt}(1), $\operatorname{dist}(l_{n*}y,l_{n*}w)=\lim_{\mathcal U}\operatorname{dist}(z_i,w_i)$; with $\|l_{n*}y\|=\|z_i\|=\|y\|$ and Lemma~\ref{rp:lem:metric}(5),
\begin{equation}\label{tn:eq:ulim}
 \langle l_{n*}y,l_{n*}w\rangle=\lim_{\mathcal U}\langle d_{n,i*}y,d_{n,i*}w\rangle .
\end{equation}

\emph{The systems.} Let $k\in\N$, $g=G^k_{k,F}(e_0)$, $g'=G^k_{k,H}(e^*_0)$. For $i\ge k$, $d_{k,i*}g=G^i_{k,F}(e_0)$ and $d_{k,i*}g'=G^i_{k,H}(e^*_0)$ are opposite (X3), so $\langle d_{k,i*}g,d_{k,i*}g'\rangle=-\|g\|^2$ and $\|g'\|=\|g\|$ (Lemma~\ref{gm:lem:split}(1), Lemma~\ref{td:lem:weak}). By \eqref{tn:eq:ulim} and Lemma~\ref{rp:lem:inner}(3),
\[
 \|l_{k*}g\boxplus l_{k*}g'\|^2=\|g\|^2+\|g'\|^2-2\|g\|^2=0,
\]
so $l_{k*}g$, $l_{k*}g'$ are opposite. By Lemma~\ref{tn:lem:image}(2), $Y_k=l_{k*}G^k_k$ is a system on $\Omega$ and $l_k$ carries $G^k_k$ to $Y_k$. For $k\le n$, by \eqref{tn:eq:lcomp},
\[
 l_{n*}G^n_{k,F}(e_0)=l_{n*}d_{k,n*}g=l_{k*}g=Y_{k,F}(e_0),
\]
and likewise at $e^*_0$; so $l_n$ carries $G^n_k$ to $Y_k$.
\end{proof}

\emph{Requests.} Let $\mathsf R$ be the set of tuples $(1,i,j,s,t)$ ($i,j\in\N$, $s,t\in\Q_{\ge0}$) and $(2,i)$ ($i\in\N$); it is countable and nonempty. Let $f:\N\to\mathsf R$ be surjective and $\tau(2^a(2b+1)-1)=f(a)$ ($a,b\in\N$); this defines $\tau:\N\to\mathsf R$, as every $n\in\N$ has a unique form $n+1=2^a(2b+1)$. For $\rho\in\mathsf R$ and $n_0\in\N$ choose $a$ with $f(a)=\rho$; then $n=2^a(2n_0+1)-1\ge n_0$ and $\tau(n)=\rho$. So
\begin{equation}\label{tm:eq:tau}
 \text{for all }\rho\in\mathsf R,\ n_0\in\N\text{ there is }n\ge n_0\text{ with }\tau(n)=\rho .
\end{equation}

\begin{lemma}\label{tm:lem:stages}
Let $X$ be a system on a $G_p$-space $\mathcal M$. There are $G_p$-spaces $\mathcal M_n$, weak equivariant maps $d_n:\mathcal M_n\rightsquigarrow\mathcal M_{n+1}$ and systems $G^n_k$ ($k\le n$) on $\mathcal M_n$, $n\in\N$, with $\mathcal M_0=\mathcal M$ and $G^0_0=X$, such that for $n\in\N$:
\begin{enumerate}
\item[(S1)] $G^n_k$ is split by $G^n_{k'}$ for $k,k'\le n$;
\item[(S2)] $d_n$ carries $G^n_k$ to $G^{n+1}_k$ for $k\le n$;
\item[(S3)] if $\tau(n)=(1,i,j,s,t)$ with $i,j\le n$, then $s\cdot G^{n+1}_i$ and $t\cdot G^{n+1}_j$ sum to $G^{n+1}_{n+1}$; if $\tau(n)=(2,i)$ with $i\le n$, then $(G^{n+1}_i,G^{n+1}_{n+1})$ satisfies the energy condition.
\end{enumerate}
\end{lemma}

\begin{proof}
$X$ is split by $X$ (Lemma~\ref{te:lem:split}(1)), so (S1) holds for $n=0$. Let $\mathcal M_n$ and $G^n_k$ ($k\le n$) satisfy (S1); we construct $d_n$, $\mathcal M_{n+1}$ and $G^{n+1}_k$ ($k\le n+1$) with (S2), (S3) and (S1) for $n+1$.

\emph{Case $\tau(n)=(1,i,j,s,t)$ with $i,j\le n$.} Let $\mathcal M_{n+1}=\mathcal M_n$, $d_n$ the identity and $G^{n+1}_k=G^n_k$ ($k\le n$). By (S1) and Lemma~\ref{te:lem:split}(4), $s\cdot G^n_i$ is split by $t\cdot G^n_j$; by Proposition~\ref{te:inp:box} and Lemma~\ref{td:lem:scale} there is a system $W$ such that $s\cdot G^n_i$ and $t\cdot G^n_j$ sum to $W$; put $G^{n+1}_{n+1}=W$.

For $k\le n$, $s\cdot G^n_i$ and $t\cdot G^n_j$ are split by $G^n_k$ (Lemma~\ref{te:lem:split}(4)), so $W$ is split by $G^n_k$ (Lemma~\ref{te:lem:order}(3)) and $G^n_k$ is split by $W$ (Lemma~\ref{te:lem:split}(3)); and $W$ is split by $W$ (Lemma~\ref{te:lem:split}(1)).

\emph{Case $\tau(n)=(2,i)$ with $i\le n$.} Proposition~\ref{tm:inp:finite} for $I=\{0,\dots,n\}$, $(G^n_k)_{k\le n}$ and $k_0=i$ gives $\mathcal M_{n+1}=\mathcal M'$, $d_n=d$, $G^{n+1}_k=G'_k$ ($k\le n$) and $G^{n+1}_{n+1}=P$. (S1) for $n+1$: $G'_k$ is split by $G'_{k'}$ by (S1) and Proposition~\ref{tm:inp:carry}(1); $G'_k$ is split by $P$; $P$ is split by $G'_k$ (Lemma~\ref{te:lem:split}(3)) and by $P$ (Lemma~\ref{te:lem:split}(1)).

\emph{Otherwise.} Let $\mathcal M_{n+1}=\mathcal M_n$, $d_n$ the identity, $G^{n+1}_k=G^n_k$ ($k\le n$) and $G^{n+1}_{n+1}=G^n_0$; (S1) for $n+1$ follows from (S1) for $n$.

In each case (S2) and (S3) hold by construction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{td:inp:ext}]
Let $\mathcal M_n$, $d_n$, $G^n_k$ be as in Lemma~\ref{tm:lem:stages}. By (S1), (S2), Proposition~\ref{tm:inp:wlimit} gives $\Omega$, $l_n:\mathcal M_n\rightsquigarrow\Omega$ and $Y_k$ such that $l_n$ carries $G^n_k$ to $Y_k$ ($k\le n$). Put $\mathcal M'=\Omega$, $d=l_0:\mathcal M\rightsquigarrow\mathcal M'$, $X'=Y_0$ and $\mathcal F=\{Y_k:\ k\in\N\}$. As $G^0_0=X$, $d$ carries $X$ to $X'$, and $X'\in\mathcal F$. Let $i,j\in\N$.

(F1) For $n\ge\max(i,j)$, $l_n$ carries $G^n_i$, $G^n_j$ to $Y_i$, $Y_j$ and $G^n_i$ is split by $G^n_j$ (S1); so $Y_i$ is split by $Y_j$ by Proposition~\ref{tm:inp:carry}(1).

(F2) Let $s,t\ge0$ be rational. By \eqref{tm:eq:tau} there is $n\ge\max(i,j)$ with $\tau(n)=(1,i,j,s,t)$; by (S3), $s\cdot G^{n+1}_i$ and $t\cdot G^{n+1}_j$ sum to $G^{n+1}_{n+1}$. By \eqref{tm:eq:scal}, $l_{n+1}$ carries $s\cdot G^{n+1}_i$, $t\cdot G^{n+1}_j$ to $s\cdot Y_i$, $t\cdot Y_j$; as $s\cdot G^{n+1}_i$ is split by $t\cdot G^{n+1}_j$ (Definition~\ref{td:def:chain}(1)), $s\cdot Y_i$ is split by $t\cdot Y_j$ (Proposition~\ref{tm:inp:carry}(1)), and by Proposition~\ref{te:inp:box} there is a system $Z'$ such that $s\cdot Y_i$ and $t\cdot Y_j$ sum to $Z'$.

By Proposition~\ref{tm:inp:carry}(2), $l_{n+1}$ carries $G^{n+1}_{n+1}$ to $Z'$; it also carries $G^{n+1}_{n+1}$ to $Y_{n+1}$, so $Z'_F(e_0)=(l_{n+1})_*G^{n+1}_{n+1,F}(e_0)=Y_{n+1,F}(e_0)$, likewise at $e^*_0$, and $Z'=Y_{n+1}$ by Lemma~\ref{wf:lem:trans}(2). Hence $U=Y_{n+1}\in\mathcal F$.

(F3) By \eqref{tm:eq:tau} there is $n\ge i$ with $\tau(n)=(2,i)$; by (S3), $(G^{n+1}_i,G^{n+1}_{n+1})$ satisfies the energy condition, and $l_{n+1}$ carries these systems to $Y_i$, $Y_{n+1}$. By Proposition~\ref{tm:inp:carry}(3), $(Y_i,Y_{n+1})$ satisfies the energy condition, and $P=Y_{n+1}\in\mathcal F$.
\end{proof}


\subsection{Pairings at the index two}\label{tw:sss:tail}
We prove Proposition~\ref{tp:inp:tail} of \S\ref{tm:sss:desc}. The half-space of points with nonnegative pairing with $u$ is interpolation closed; the hypothesis on $u$ puts the midpoints of $X$, moved to a plane spanned by $e_2$ and a coordinate vector $e_m$, $m\ge3$, into this half-space; the generation of midpoints (Proposition~\ref{gn:prop:gen}) and the translated midpoints (Lemma~\ref{gn:lem:avg}) give $\langle u,X^\delta_F(e_2)\rangle\ge0$ and $\langle u,X^\delta_H(e^*_2)\rangle\ge0$, and opposition gives the reverse inequality.

We use the shift $\varsigma,\varsigma'$ of \S\ref{tq:sss:finite}, the elements $g_{s,t}$ and \eqref{wl:eq:g} of \S\ref{wl:sss:pairs}, the elements $g_\pi$ of \eqref{tf:eq:perm}, Lemmas~\ref{gn:lem:I3}, \ref{gm:lem:split}, \ref{rp:lem:inner}, \ref{mp:lem:interp}, \ref{wf:lem:basic}, \ref{tf:lem:cross}(1), and \eqref{gi:eq:F1}.

\begin{proof}[Proof of Proposition~\ref{tp:inp:tail}]
\emph{Step 1: half-spaces.} Put $\mathcal K=\{x\in\mathcal P(\mathcal M):\langle u,x\rangle\ge0\}$ and $\mathcal K_h=\{x:h\cdot x\in\mathcal K\}$ for $h\in G_p$. By Lemma~\ref{rp:lem:inner}(1),(3) and the continuity of $\langle u,\cdot\rangle$ (proof of Proposition~\ref{rp:prop:interp}), $\mathcal K$ is closed and closed under $t\cdot$ ($t\ge0$) and $\boxplus$; by Lemma~\ref{gn:lem:I3}, for $u_v\in\mathcal K$ ($v\in\mathsf P$) and $s\in\mathsf P$,
\[
 \bigl\langle u,\mathcal I(\mathsf P,(u_v)_v;s)\bigr\rangle\ge\sum_{v\in\mathsf P}\langle u_v,u\rangle\ge0 .
\]
So $\mathcal K$ is interpolation closed (\S\ref{gn:sss:gen}), and so is $\mathcal K_h$, as $h\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$ and $\mathcal I(\mathsf P,\cdot\,;s)$ (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{mp:lem:interp}(3)).

\emph{Step 2: the midpoints of $X$.} Let $m\ge3$ and let $h=g_\pi$ for a permutation $\pi$ of $\N$, fixing all but finitely many elements, with $\pi(0)=2$, $\pi(1)=m$. We show $X^\circ(s)\in\mathcal K_h$ for all $s\in\mathsf P$. For $s\in\mathsf P$ put $F_s=X_F(hd_s)$ and $H_s=X_H(\varphi_s\circ h^{-1})$; by (X1), Lemma~\ref{rp:lem:inner}(6) and the definition of midpoints,
\begin{equation}\label{tw:eq:hmid}
 h\cdot X^\circ(s)=\tfrac12\cdot\bigl(F_s\boxplus H_s\bigr).
\end{equation}
Let $s\ne t$ in $\mathsf P$. Then $\varphi_t(d_s)\ne0$ (paragraph \emph{Transport} of the proof of Lemma~\ref{gn:lem:two}). Put $v=\varsigma'hd_s$ and $\psi=\varphi_t\circ h^{-1}\circ\varsigma$. As $hd_s\in\F_pe_2+\F_pe_m\subseteq\varsigma V$ and $\varsigma\varsigma'$ is the identity on $\varsigma V$, $\varsigma v=hd_s$.

The form $\varphi_t\circ h^{-1}$ vanishes at $e_l$ for $l\notin\{2,m\}$ (as $h^{-1}e_l=e_{\pi^{-1}(l)}$ with $\pi^{-1}(l)\notin\{0,1\}$, and $\varphi_t$ vanishes on $V_{\ge2}$), in particular at $e_0$ and $e_1$; since $\varsigma\varsigma'e_0=0$ and $\varsigma\varsigma'e_{l+1}=e_{l+1}$, $\psi\circ\varsigma'=\varphi_t\circ h^{-1}$. Hence $\psi$ is finite, $\psi(e_0)=\varphi_t(h^{-1}e_1)=0$, $\psi(v)=\varphi_t(d_s)\ne0$ (so $v\ne0$), and
\[
 \bigl(X_F(\varsigma v),X_H(\psi\circ\varsigma')\bigr)=(F_s,H_t).
\]
This pair is opposite: with $g=hg_{t,s}$, \eqref{wl:eq:g}, (X1) and (X2) give $(F_s,H_t)=g\cdot(X_F(e_1),X_H(e^*_1))$, and $(X_F(e_1),X_H(e^*_1))$ is opposite (Lemma~\ref{tf:lem:cross}(1)). By hypothesis $u$ is split by $(F_s,H_t)$, so $\langle u,F_s\rangle+\langle u,H_t\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). Put $a_s=\langle u,h\cdot X^\circ(s)\rangle$. By \eqref{tw:eq:hmid} and Lemma~\ref{rp:lem:inner}(1),(3),
\[
 2(a_s+a_t)\ge\bigl(\langle u,F_s\rangle+\langle u,H_t\rangle\bigr)+\bigl(\langle u,F_t\rangle+\langle u,H_s\rangle\bigr)=0 .
\]
By \eqref{gi:eq:F1} for $\gamma=1$ and Lemma~\ref{wf:lem:basic}(1), $X^\circ(s)\boxplus X^\circ(t)=0$, so $h\cdot X^\circ(s)\boxplus h\cdot X^\circ(t)=0$ and $a_s+a_t\le\langle u,0\rangle=0$ (Lemma~\ref{rp:lem:inner}(3)). Hence $a_s+a_t=0$ for all $s\ne t$. For distinct $s,t,r\in\mathsf P$ ($|\mathsf P|\ge3$),
\[
 2a_s=(a_s+a_t)+(a_s+a_r)-(a_t+a_r)=0.
\]
So $a_s=0$ and $X^\circ(s)\in\mathcal K_h$ for all $s$.

\emph{Step 3: generation.} By Step~2 and Proposition~\ref{gn:prop:gen} for $\mathcal K_h$, $X^{\delta\circ}(s)\in\mathcal K_h$ for every weight function $\delta$, $s\in\mathsf P$ and $h$ as in Step~2.

\emph{Step 4: the points at the index two.} Let $\delta$ be a weight function, $Y=X^\delta$, and $\sigma=g_{\pi_0}$ with $\pi_0$ the permutation exchanging $0,2$ and $1,3$. For $m\ge4$ let $\tau_m$ be as in Lemma~\ref{gn:lem:avg}; then $\sigma\tau_m=g_\pi$ with $\pi(0)=2$, $\pi(1)=m$, so $\sigma\tau_m\cdot Y^\circ(0)\in\mathcal K$ and $\sigma\tau_m\cdot Y^\circ(\infty)\in\mathcal K$ by Step~3.

Let $y_k,y'_k$ be the points of Lemma~\ref{gn:lem:avg} for $m_i=i+3$ ($1\le i\le k$). As $\sigma\cdot$ commutes with $\boxplus$ and $t\cdot$, and $\mathcal K$ is closed under both and contains $0$,
\[
 \sigma\cdot y_k=\boxplus_{i\le k}\tfrac1k\cdot\bigl(\sigma\tau_{m_i}\cdot Y^\circ(0)\bigr)\in\mathcal K,\qquad\sigma\cdot y'_k\in\mathcal K .
\]
By Lemma~\ref{gn:lem:avg}, $\sigma\cdot y_k\to\frac12\cdot\sigma\cdot Y_F(e_0)=\frac12\cdot Y_F(e_2)$ and $\sigma\cdot y'_k\to\frac12\cdot Y_H(e^*_2)$ (\eqref{tf:eq:perm}). As $\mathcal K$ is closed, Lemma~\ref{rp:lem:inner}(1) gives
\[
 \langle u,X^\delta_F(e_2)\rangle\ge0,\qquad\langle u,X^\delta_H(e^*_2)\rangle\ge0 .
\]

\emph{Step 5: conclusion.} By Lemma~\ref{tf:lem:cross}(1) for $X^\delta$, $X^\delta_F(e_2)$ and $X^\delta_H(e^*_2)$ are opposite, so $\langle u,X^\delta_F(e_2)\rangle+\langle u,X^\delta_H(e^*_2)\rangle\le0$ (Lemma~\ref{gm:lem:split}(2)). With Step~4 both pairings vanish.
\end{proof}


\subsection{A bound on an interval of weights}\label{tw:sss:cap}
We prove Proposition~\ref{tp:inp:cap} of \S\ref{tm:sss:desc}. We prove that $X^\psi$ is extremal when $\psi$ takes its values in $\{0\}\cup\mu p^{\Z}$ at $\mu$ (Lemma~\ref{tw:lem:ext}) and that the energy of $\frac2{p+1}\cdot u$ vanishes for every extremal balanced family $u$ (Lemma~\ref{tw:lem:zero}). We then consider all comparison maps out of $\mathcal M$ which keep a set $\Pi$ of opposite pairs of the weight family opposite; we prove the identities of the plane points $V^\psi$ of \S\ref{wl:sss:pairs} relative to $\Pi$ (Lemma~\ref{tw:lem:Pi}), the bound at the endpoint weights and the closure of the class under gradings (Lemma~\ref{tw:lem:class}), the subadditivity of the bounded quantity (Lemma~\ref{tw:lem:sub}), and we conclude by an averaging over the endpoint weights.

We use the comparison maps of Definition~\ref{fr:def:comp}, the gradings of Proposition~\ref{tt:prop:grade}, the plane points and Lemmas~\ref{wl:lem:pairs}, \ref{wl:lem:mid} of \S\ref{wl:sss:pairs}, the joint representation (Lemma~\ref{gn:lem:rep}, \eqref{gn:eq:PC}), the notation $x_\gamma(s)$, \eqref{gi:eq:F1}, \eqref{gi:eq:F2}, \eqref{gi:eq:ext}, \eqref{gi:eq:CS}, \eqref{gi:eq:Jnorm} and Lemmas~\ref{gi:lem:star}, \ref{gi:lem:scale}, \ref{gi:lem:sum}, \ref{gi:lem:energy} of \S\ref{gi:sss:interp}, balanced families (before Lemma~\ref{gr:lem:osum}), Lemmas~\ref{tf:lem:bil}(1), \ref{tf:lem:cross}(1), \ref{gm:lem:split}, \ref{rp:lem:inner}, \ref{wf:lem:basic}, \ref{sp:lem:round}, Proposition~\ref{gm:prop:satproj}, and \eqref{tm:eq:scal}, \eqref{tn:eq:mono}, Lemmas~\ref{tn:lem:pair}, \ref{tn:lem:opp}, \ref{tn:lem:S}(2) of \S\ref{tm:sss:ext}.

\emph{Comparison maps.} A comparison map $\pi:\mathcal M\to\mathcal N$ of filtered spaces over $K$ satisfies (V1)--(V3) of Definition~\ref{td:def:weak}. The proofs of Lemma~\ref{td:lem:weak}, \eqref{tm:eq:scal}, \eqref{tn:eq:mono}, Lemmas~\ref{tn:lem:pair}, \ref{tn:lem:opp} and~\ref{tn:lem:S} use only (V1)--(V3); so these statements hold for $\pi$ and $\pi_*$.

The identity is a comparison map, and for comparison maps $\pi:\mathcal M\to\mathcal N$, $c:\mathcal N\to\mathcal N_1$ the composite $c\circ\pi=(c_\iota\circ\pi_\iota)_\iota$ is a comparison map with $(c\circ\pi)_*=c_*\circ\pi_*$ (proof of Lemma~\ref{tn:lem:image}(1)). A $G_p$-space is regarded as a filtered space over $K$.

\begin{lemma}\label{tw:lem:ext}
Let $(X^\gamma,m)$ be a weight family on a system $X$ and $\psi$ a weight function with $\psi(\mu)\in\{0\}\cup\mu p^{\Z}$ for $\mu\in[1,p)$. Then $X^\psi$ is extremal.
\end{lemma}

\begin{proof}
Let $\psi\le R$ on $[1,p)$. For $n\in\Z$ let $J_n=\{\mu\in[1,p):\psi(\mu)=\mu p^n\}$, a Borel set, empty for $p^n>R$; the $J_n$ are pairwise disjoint (as $\mu p^n\ne\mu p^{n'}$ for $n\ne n'$) and $\psi=\sum_np^n\gamma_{J_n}$ on $[1,p)$, with $\gamma_J(\mu)=\max(\mu,0)\mathbb 1_J(\mu)$.

By (W5) and Lemma~\ref{gi:lem:scale}, $X^{p^n\gamma_{J_n}}$ is extremal; as the $J_n$ are pairwise disjoint, $p^n\gamma_{J_n}\cdot\sum_{n'<n}p^{n'}\gamma_{J_{n'}}=0$ on $[1,p)$, so by Lemma~\ref{gi:lem:sum} (whose hypothesis $\alpha\beta=0$ on $[1,p)$ is this disjointness) and induction, so is $X^{\psi_N}$ for $\psi_N=\sum_{-N\le n}p^n\gamma_{J_n}$ ($N\in\N$; a finite sum, $\psi_N=0=\gamma_\varnothing$ if it is empty).

On $[1,p)$, $0\le\psi-\psi_N\le\psi$ and $\psi-\psi_N\to0$ pointwise; as $m$ is finite and $m(\R\smallsetminus[1,p))=0$, $\int(\psi-\psi_N)^2\,dm\to0$. By \eqref{gi:eq:F2}, $\operatorname{dist}(x_{\psi_N}(v),x_\psi(v))\to0$ for all $v\in\mathsf P$; by Proposition~\ref{gm:prop:satproj}(3), $\|\mathcal I(\mathsf P,x_{\psi_N};\infty)\|\to\|\mathcal I(\mathsf P,x_\psi;\infty)\|$, and $\|x_{\psi_N}(\infty)\|\to\|x_\psi(\infty)\|$. So \eqref{gi:eq:ext} for $\psi_N$ gives \eqref{gi:eq:ext} for $\psi$.
\end{proof}

\begin{lemma}\label{tw:lem:zero}
Let $\mathcal N$ be a filtered space over $K$, $u=(u_v)_{v\in\mathsf P}$ an extremal balanced family of points of $\mathcal N$ and $\theta=\frac2{p+1}$. Then $\mathcal I(\mathsf P,\theta\cdot u;\infty)=0$, where $\theta\cdot u=(\theta\cdot u_v)_v$.
\end{lemma}

\begin{proof}
This is the proof of the first assertion of Lemma~\ref{gi:lem:energy}, which uses of $x_\lambda$ only that it is balanced and extremal. Let $n=n_u$. If $n=0$, Lemma~\ref{gi:lem:star}(1) applies. Let $n>0$ and $w$ as in Lemma~\ref{gi:lem:star}(2) for $z=u$, $N=\mathsf P$: $\mathfrak J(\mathsf P,u)=(p-1)\cdot w$, $\|w\|=n$, $J_v(u_v,w)=n^2$.

Let $v\in\mathsf P$ and $\eta\in\mathfrak B$ with $H(\eta)<\infty$. By Lemma~\ref{rp:lem:inner}(1), $\operatorname{dist}(\theta\cdot u_v,u_v)=(1-\theta)n$; by (JT1), \eqref{gi:eq:CS} and (JS1), $J_v(\theta\cdot u_v,w)\le\theta n^2$.

So $D(\zeta)=J_v(u_v,\zeta)-J_v(\theta\cdot u_v,\zeta)$ satisfies $D(w)\ge(1-\theta)n^2=\operatorname{dist}(\theta\cdot u_v,u_v)\|w\|$, and Lemma~\ref{jt:lem:deficit}(2) gives $(1-\theta)\langle w,\eta\rangle\le D(\eta)$. Summing over $v\in\mathsf P$ and using (JT4) for $u$, with $(p+1)(1-\theta)=p-1$,
\[
 E(\theta\cdot u;\eta)\le E(u;\eta)-(p-1)\langle w,\eta\rangle\le\langle\mathfrak J(\mathsf P,u),\eta\rangle-(p-1)\langle w,\eta\rangle=0 .
\]
For $\eta=\mathfrak J(\mathsf P,\theta\cdot u)$, \eqref{gi:eq:Jnorm} gives $\|\mathcal I(\mathsf P,\theta\cdot u;\infty)\|^2\le0$.
\end{proof}

For the rest of this subsection, $(X^\gamma,m)$, $z_0$, $w_s=h_s\cdot z_0$ are as in Proposition~\ref{tp:inp:cap}, $\gamma$ is a fixed weight function and $c=r_\gamma$; $k=p+1$, $\langle\alpha,\beta\rangle_m=\int\alpha\beta\,dm$, $F^\delta(d)=X^\delta_F(d)$, $H^\delta(\varphi)=X^\delta_H(\varphi)$, $x_\delta(s)=X^{\delta\circ}(s)$, $V^\delta$, $V'^\delta$ are as in \S\ref{wl:sss:pairs}, and $d'_s=e_1$ ($s\in\F_p$), $d'_\infty=e_0$, so that by \eqref{wl:eq:g}
\begin{equation}\label{tw:eq:hs}
 h_se_0=d_s,\qquad h_s\cdot F^\delta(e_0)=F^\delta(d_s),\qquad h_s\cdot F^\delta(e_1)=F^\delta(d'_s),\qquad h_s\cdot H^\delta(e^*_1)=H^\delta(\varphi_s).
\end{equation}
Let $\Pi$ be the set of the pairs, for all weight functions $\delta$ and $s\ne t$ in $\mathsf P$,
\[
 \bigl(x_\delta(s),x_\delta(t)\bigr),\qquad\bigl(V^\delta,V'^\delta\bigr),\qquad\bigl(F^\delta(d'_s),H^\delta(\varphi_s)\bigr),
\]
and let $\mathcal A$ be the class of comparison maps $\pi:\mathcal M\to\mathcal N$ into filtered spaces $\mathcal N$ over $K$ such that $(\pi_*n,\pi_*n')$ is opposite for every $(n,n')\in\Pi$. For $\pi\in\mathcal A$ and weight functions $\psi$ put
\[
 L_\pi(\psi)=\sum_{s\in\mathsf P}\langle\pi_*w_s,\pi_*V^\psi\rangle-k\langle\psi,c\rangle_m,\qquad B=\tfrac12\Bigl(k\sum_{s\in\mathsf P}\|w_s\|^2-\bigl\|\mathcal I(\mathsf P,w;\infty)\bigr\|^2\Bigr)-p\langle c,c\rangle_m .
\]

\begin{lemma}\label{tw:lem:Pi}
Let $\psi,\psi_0,\psi_1,\delta$ be weight functions, $t\ge0$ and $s\in\mathsf P$.
\begin{enumerate}
\item Every pair in $\Pi$ is opposite; the identity of $\mathcal M$ lies in $\mathcal A$.
\item $V^\psi$ is split by every pair in $\Pi$.
\item $F^\psi(d_s)$, $F^\psi(d'_s)$ and $w_s$ are split by $(F^\delta(d'_s),H^\delta(\varphi_s))$, and $\langle w_s,F^\delta(d'_s)\rangle=\langle w_s,H^\delta(\varphi_s)\rangle=0$.
\item $V^\psi=F^\psi(d_s)\boxplus F^\psi(d'_s)$ and $2\cdot x_\psi(s)=F^\psi(d_s)\boxplus H^\psi(\varphi_s)$.
\item $V^{\psi_0+\psi_1}=V^{\psi_0}\boxplus V^{\psi_1}$, $V^{t\psi}=t\cdot V^\psi$, and $V^\psi=V^{\psi'}$ if $\psi=\psi'$ on $[1,p)$.
\item $\langle w_s,V^\psi\rangle=\langle z_0,F^\psi(e_0)\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $\nu$, $C$, $a_\eta,b_\eta,z_\eta$ as in Lemma~\ref{gn:lem:rep} for a finite set $\Gamma_0$ containing the weight functions in question, and write $\mathcal P=\mathcal P_C$. By Lemma~\ref{gn:lem:rep}(1),(2), \eqref{gn:eq:PC} and the proof of Lemma~\ref{wl:lem:mid},
\begin{gather*}
 F^\eta(e_0)=\mathcal P(a_\eta),\quad F^\eta(e_1)=\mathcal P(-b_\eta),\quad H^\eta(e^*_1)=\mathcal P(b_\eta),\\
 x_\eta(0)=\mathcal P(z_\eta),\quad x_\eta(\infty)=\mathcal P(-z_\eta),\quad V^\eta=\mathcal P(a_\eta-b_\eta).
\end{gather*}
For $f,g\in L^2(\nu)$, $\mathcal P(g)\boxplus\mathcal P(-g)=\mathcal P(0)=0$ and $\langle\mathcal P(f),\mathcal P(g)\rangle+\langle\mathcal P(f),\mathcal P(-g)\rangle=0$ by \eqref{gn:eq:PC}; so by Lemma~\ref{gm:lem:split}(2)
\begin{equation}\label{tw:eq:cell}
 \mathcal P(f)\ \text{is split by the opposite pair}\ (\mathcal P(g),\mathcal P(-g)).
\end{equation}
For $s\ne t$, $g_{s,t}\cdot V^\eta=V^\eta$ and $g_{s,t}\cdot V'^\eta=V'^\eta$ (proof of Lemma~\ref{wl:lem:mid}); in particular $h_s\cdot V^\eta=V^\eta$, as $h_s=g_{s,\infty}$ ($s\in\F_p$), $h_\infty=g_{\infty,0}$.

(1) $(x_\delta(s),x_\delta(t))$ is opposite by \eqref{gi:eq:F1}, $(V^\delta,V'^\delta)$ by Lemma~\ref{wl:lem:mid}(1), and $(F^\delta(d'_s),H^\delta(\varphi_s))=h_s\cdot(F^\delta(e_1),H^\delta(e^*_1))$ by \eqref{tw:eq:hs} and Lemma~\ref{tf:lem:cross}(1). The identity is a comparison map, and $\mathrm{id}_*$ is the identity.

(2) By \eqref{tw:eq:cell}, $V^\psi=\mathcal P(a_\psi-b_\psi)$ is split by $(x_\delta(0),x_\delta(\infty))$ and by $(F^\delta(e_1),H^\delta(e^*_1))$. Applying $g_{s,t}$ (with $g_{s,t}\cdot x_\delta(0)=x_\delta(s)$, $g_{s,t}\cdot x_\delta(\infty)=x_\delta(t)$, \S\ref{wl:sss:pairs}) and $h_s$, which fix $V^\psi$ and preserve splitting, $V^\psi$ is split by $(x_\delta(s),x_\delta(t))$ and by $(F^\delta(d'_s),H^\delta(\varphi_s))$.

By Lemma~\ref{wl:lem:mid}(2), $F^\psi(d_0)$, $F^\psi(d_\infty)$ are split by $(V^\delta,V'^\delta)$, hence so is $V^\psi=F^\psi(d_0)\boxplus F^\psi(d_\infty)$ (Lemma~\ref{gm:lem:split}(3)).

(3) By \eqref{tw:eq:cell}, $F^\psi(e_0)$, $F^\psi(e_1)$ are split by $(F^\delta(e_1),H^\delta(e^*_1))$; apply $h_s$ and \eqref{tw:eq:hs}. As $h_s\cdot$ preserves pairings, $\langle w_s,F^\delta(d'_s)\rangle=\langle z_0,F^\delta(e_1)\rangle=0$ and $\langle w_s,H^\delta(\varphi_s)\rangle=\langle z_0,H^\delta(e^*_1)\rangle=0$ by hypothesis, and $w_s$ is split by Lemma~\ref{gm:lem:split}(2).

(4) As $d'_s=d_\infty$ for $s\in\F_p$ and $d'_\infty=d_0$, the first identity is Lemma~\ref{wl:lem:pairs} (and commutativity of $\boxplus$). The second is the definition of $x_\psi(s)$ and $2\cdot(\frac12\cdot y)=y$ \eqref{wl:eq:scal}.

(5) Let $\Gamma_0\ni\psi_0,\psi_1,\psi_0+\psi_1$. By Lemma~\ref{wf:lem:basic}(2) and \eqref{gn:eq:PC}, $\mathcal P(a_{\psi_0+\psi_1})=\mathcal P(a_{\psi_0}+a_{\psi_1})$ and $\mathcal P(b_{\psi_0+\psi_1})=\mathcal P(b_{\psi_0}+b_{\psi_1})$, so $a_{\psi_0+\psi_1}=a_{\psi_0}+a_{\psi_1}$ and $b_{\psi_0+\psi_1}=b_{\psi_0}+b_{\psi_1}$ $\nu$-almost everywhere (the distances are the $L^2(\nu)$ distances); hence
\[
 V^{\psi_0+\psi_1}=\mathcal P(a_{\psi_0}-b_{\psi_0})\boxplus\mathcal P(a_{\psi_1}-b_{\psi_1})=V^{\psi_0}\boxplus V^{\psi_1}.
\]

By Lemma~\ref{wf:lem:basic}(1) and \eqref{wl:eq:scal},
\[
 V^{t\psi}=t\cdot F^\psi(e_0)\boxplus t\cdot F^\psi(e_1)=t\cdot V^\psi.
\]
If $\psi=\psi'$ on $[1,p)$, Lemma~\ref{wf:lem:basic}(3) gives $F^\psi(d)=F^{\psi'}(d)$ for all $d$, so $V^\psi=V^{\psi'}$.

(6) By (3), (4) and Lemma~\ref{tf:lem:bil}(1) for the opposite pair $(F^\psi(d'_s),H^\psi(\varphi_s))$, $\langle w_s,V^\psi\rangle=\langle w_s,F^\psi(d_s)\rangle+\langle w_s,F^\psi(d'_s)\rangle=\langle w_s,F^\psi(d_s)\rangle$, and by \eqref{tw:eq:hs} $\langle w_s,F^\psi(d_s)\rangle=\langle h_s\cdot z_0,h_s\cdot F^\psi(e_0)\rangle=\langle z_0,F^\psi(e_0)\rangle$.
\end{proof}

\begin{lemma}\label{tw:lem:class}
Let $\pi:\mathcal M\to\mathcal N$ be in $\mathcal A$, $s\in\mathsf P$ and $\psi,\psi_0,\psi_1$ weight functions.
\begin{enumerate}
\item $\langle\pi_*w_s,\pi_*V^\psi\rangle=2\langle\pi_*w_s,\pi_*x_\psi(s)\rangle$, and $\pi_*V^{\psi_0+\psi_1}=\pi_*V^{\psi_0}\boxplus\pi_*V^{\psi_1}$.
\item If $X^\psi$ is extremal, then $\sum_s\langle\pi_*w_s,\pi_*V^\psi\rangle\le\frac12\bigl(k\sum_s\|w_s\|^2-\|\mathcal I(\mathsf P,w;\infty)\|^2\bigr)+\langle\psi,\psi\rangle_m$.
\item There is $\tau:\mathcal M\to\mathcal N_1$ in $\mathcal A$ such that for all $s\in\mathsf P$ and weight functions $\psi,\psi_0$
\[
 \langle\tau_*w_s,\tau_*V^\psi\rangle\ge\langle\pi_*w_s,\pi_*V^\psi\rangle,\qquad\langle\tau_*w_s,\tau_*V^{\psi_0+\psi_1}\rangle=\langle\tau_*w_s,\tau_*V^{\psi_0}\rangle+\langle\pi_*w_s,\pi_*V^{\psi_1}\rangle .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $n=\pi_*F^\psi(d'_s)$, $n'=\pi_*H^\psi(\varphi_s)$, opposite as $\pi\in\mathcal A$. By Lemma~\ref{tw:lem:Pi}(3) and Lemma~\ref{tn:lem:opp}, $\pi_*w_s$ and $\pi_*F^\psi(d_s)$ are split by $(n,n')$, $\langle\pi_*w_s,n\rangle=\langle\pi_*w_s,n'\rangle=0$, and $\pi_*$ preserves the pairings of $F^\psi(d_s)$ with $F^\psi(d'_s)$ and with $H^\psi(\varphi_s)$. By Lemma~\ref{tw:lem:Pi}(4), Lemma~\ref{tn:lem:pair}(2) and \eqref{tm:eq:scal},
\[
 \pi_*V^\psi=\pi_*F^\psi(d_s)\boxplus n,\qquad2\cdot\pi_*x_\psi(s)=\pi_*F^\psi(d_s)\boxplus n'.
\]
Lemma~\ref{tf:lem:bil}(1) for the pairs $(n,n')$ and $(n',n)$ gives $\langle\pi_*w_s,\pi_*V^\psi\rangle=\langle\pi_*w_s,\pi_*F^\psi(d_s)\rangle=\langle\pi_*w_s,2\cdot\pi_*x_\psi(s)\rangle$; use Lemma~\ref{rp:lem:inner}(1).

For the second identity, $V^{\psi_0}$ is split by $(V^{\psi_1},V'^{\psi_1})\in\Pi$ (Lemma~\ref{tw:lem:Pi}(2)), so $\pi_*$ preserves $\langle V^{\psi_0},V^{\psi_1}\rangle$ (Lemma~\ref{tn:lem:opp}); Lemma~\ref{tw:lem:Pi}(5) and Lemma~\ref{tn:lem:pair}(2) give the identity.

(2) Put
\[
 u_v=\pi_*x_\psi(v),\qquad n_0=\|x_\psi(\infty)\|,\qquad \theta=\frac2k.
\]
By \eqref{gi:eq:F1}, \eqref{gi:eq:F2} and \eqref{tn:eq:mono}, $\|u_v\|=n_0$ with $n_0^2=\frac12\langle\psi,\psi\rangle_m$, and $(u_v,u_{v'})$ is opposite for $v\ne v'$ as $\pi\in\mathcal A$. By Lemma~\ref{tn:lem:S}(2), \eqref{gi:eq:ext} and Lemma~\ref{gi:lem:star}(1),
\[
 (p-1)n_0=\|\mathcal I(\mathsf P,x_\psi;\infty)\|\le\|\mathcal I(\mathsf P,u;\infty)\|\le(p-1)n_0 ;
\]
so $u$ is an extremal balanced family, and $\mathcal I(\mathsf P,\theta\cdot u;\infty)=0$ by Lemma~\ref{tw:lem:zero}. By Lemma~\ref{tn:lem:S}(2), Proposition~\ref{gm:prop:satproj}(3) and the Cauchy--Schwarz inequality in $\R^{\mathsf P}$,
\[
 \|\mathcal I(\mathsf P,w;\infty)\|^2\le\|\mathcal I(\mathsf P,\pi_*w;\infty)\|^2\le\Bigl(\sum_s\operatorname{dist}(\pi_*w_s,\theta\cdot u_s)\Bigr)^2\le k\sum_s\operatorname{dist}(\pi_*w_s,\theta\cdot u_s)^2 .
\]
By Lemma~\ref{rp:lem:inner}(1), \eqref{tn:eq:mono} and (1), $\operatorname{dist}(\pi_*w_s,\theta\cdot u_s)^2=\|w_s\|^2+\theta^2n_0^2-\theta\langle\pi_*w_s,\pi_*V^\psi\rangle$. As $k\theta=2$ and $k^2\theta^2n_0^2=2\langle\psi,\psi\rangle_m$,
\[
 \|\mathcal I(\mathsf P,w;\infty)\|^2\le k\sum_s\|w_s\|^2+2\langle\psi,\psi\rangle_m-2\sum_s\langle\pi_*w_s,\pi_*V^\psi\rangle .
\]

(3) Let $b=\pi_*V^{\psi_1}$ and $b''=\pi_*V'^{\psi_1}$; $(b,b'')$ is opposite. Proposition~\ref{tt:prop:grade} for $\mathcal N$, the trivial group and $b$ gives a filtered space $\mathcal N_1$ over $K$, a comparison map $c:\mathcal N\to\mathcal N_1$ and a point $b'$ with (Gr1)--(Gr5): $(c_*b,b')$ is opposite, $c_*x$ is split by $(c_*b,b')$ and $\langle c_*x,c_*b\rangle=\langle x,b\rangle$ for all points $x$ of $\mathcal N$, and $c_*(x\boxplus y)=c_*x\boxplus c_*y$ if $\langle b,x\boxplus y\rangle\le\langle b,x\rangle+\langle b,y\rangle$. Put $\tau=c\circ\pi$, a comparison map with $\tau_*=c_*\pi_*$.

\emph{$\tau\in\mathcal A$.} Let $(n,n')\in\Pi$. By Lemma~\ref{tw:lem:Pi}(2) and Lemma~\ref{tn:lem:opp}, $b$ is split by the opposite pair $(\pi_*n,\pi_*n')$, so $\langle b,\pi_*n\boxplus\pi_*n'\rangle=\langle b,0\rangle=0=\langle b,\pi_*n\rangle+\langle b,\pi_*n'\rangle$ (Lemma~\ref{gm:lem:split}(2)). By (Gr5) and \eqref{tm:eq:scal} for $c$, $\tau_*n\boxplus\tau_*n'=c_*0=0$.

\emph{The inequality} is \eqref{tn:eq:mono} for $c$.

\emph{The identity.} By (1), $\pi_*V^{\psi_0+\psi_1}=\pi_*V^{\psi_0}\boxplus b$. The points $\pi_*V^{\psi_0}$ and $b$ are split by $(b,b'')$ (Lemma~\ref{tw:lem:Pi}(2), Lemma~\ref{tn:lem:opp}, Lemma~\ref{gm:lem:split}(3)); so $\langle b,\pi_*V^{\psi_0}\boxplus b\rangle=\langle b,\pi_*V^{\psi_0}\rangle+\langle b,b\rangle$ (Lemma~\ref{gm:lem:split}(3)), and (Gr5) gives $\tau_*V^{\psi_0+\psi_1}=\tau_*V^{\psi_0}\boxplus c_*b$. By (Gr1), (Gr2) and Lemma~\ref{tf:lem:bil}(1) for the pair $(c_*b,b')$, then (Gr3),
\[
 \langle\tau_*w_s,\tau_*V^{\psi_0+\psi_1}\rangle=\langle\tau_*w_s,\tau_*V^{\psi_0}\rangle+\langle c_*\pi_*w_s,c_*b\rangle=\langle\tau_*w_s,\tau_*V^{\psi_0}\rangle+\langle\pi_*w_s,\pi_*V^{\psi_1}\rangle .\qedhere
\]
\end{proof}

\begin{lemma}\label{tw:lem:sub}
Let $\psi,\psi_0,\psi_1$ be weight functions, $t\ge0$ and $\pi\in\mathcal A$.
\begin{enumerate}
\item $L_\pi(t\psi)=tL_\pi(\psi)$, and $L_\pi(\psi)=L_\pi(\psi')$ if $\psi=\psi'$ on $[1,p)$.
\item If $C\in\R$ and $L_{\pi'}(\psi_0)\le C$ for all $\pi'\in\mathcal A$, then $L_\pi(\psi_0+\psi_1)\le C+L_\pi(\psi_1)$.
\item If $\psi(\mu)\in\{c(\mu),pc(\mu)\}$ for all $\mu\in[1,p)$, then $L_\pi(\psi)\le B$.
\item If $\psi\le pc$ on $[1,p)$, then $L_\pi(\psi)\le D$, where $D=\sqrt2\,p\,\langle c,c\rangle_m^{1/2}\sum_s\|w_s\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{tw:lem:Pi}(5), \eqref{tm:eq:scal} and Lemma~\ref{rp:lem:inner}(1); and $\langle\psi,c\rangle_m=\langle\psi',c\rangle_m$ as $m(\R\smallsetminus[1,p))=0$.

(2) Let $\tau$ be as in Lemma~\ref{tw:lem:class}(3) for $(\pi,\psi_1)$. Summing over $s$,
\[
 L_\pi(\psi_0+\psi_1)\le\sum_s\langle\tau_*w_s,\tau_*V^{\psi_0+\psi_1}\rangle-k\langle\psi_0+\psi_1,c\rangle_m=L_\tau(\psi_0)+L_\pi(\psi_1)\le C+L_\pi(\psi_1).
\]

(3) $\psi$ takes values in $\{0\}\cup\mu p^{\Z}$ at $\mu\in[1,p)$ (Lemma~\ref{sp:lem:round}(2)), so $X^\psi$ is extremal (Lemma~\ref{tw:lem:ext}). On $[1,p)$, $(\psi-c)(\psi-pc)=0$, i.e.\ $\psi^2-k\psi c=-pc^2$. Lemma~\ref{tw:lem:class}(2) gives $L_\pi(\psi)\le\frac12(k\sum_s\|w_s\|^2-\|\mathcal I(\mathsf P,w;\infty)\|^2)+\langle\psi,\psi\rangle_m-k\langle\psi,c\rangle_m=B$.

(4) By \eqref{gi:eq:CS}, \eqref{tn:eq:mono} and Lemma~\ref{wl:lem:mid}(3), $\langle\pi_*w_s,\pi_*V^\psi\rangle\le\|w_s\|\,\|V^\psi\|=\|w_s\|(2\langle\psi,\psi\rangle_m)^{1/2}\le\sqrt2\,p\,\langle c,c\rangle_m^{1/2}\|w_s\|$, and $\langle\psi,c\rangle_m\ge0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tp:inp:cap}]
\emph{Induction.} We show for $n\in\N$: if $(n+1)c\le\psi\le(n+1)pc$ on $[1,p)$, then $L_\pi(\psi)\le nB+D$ for all $\pi\in\mathcal A$. For $n=0$ this is Lemma~\ref{tw:lem:sub}(4). Let $n\ge0$ and $(n+2)c\le\psi\le(n+2)pc$ on $[1,p)$. Put $A=\{\mu\in\R:\psi(\mu)\ge(n+1)c(\mu)+pc(\mu)\}$, $\chi=pc\,\mathbb 1_A+c\,\mathbb 1_{\R\smallsetminus A}$ and $\psi_0=(\psi-\chi)_+$, weight functions.

On $[1,p)\cap A$, $(n+1)c\le\psi-pc\le(n+1)pc$; on $[1,p)\smallsetminus A$, $\psi-c\ge(n+1)c$ and $\psi-c<nc+pc\le(n+1)pc$. So $\psi_0=\psi-\chi$ satisfies $(n+1)c\le\psi_0\le(n+1)pc$ on $[1,p)$, and $\psi=\psi_0+\chi$ on $[1,p)$. By the induction hypothesis, Lemma~\ref{tw:lem:sub}(1),(2),(3),
\[
 L_\pi(\psi)=L_\pi(\psi_0+\chi)\le nB+D+L_\pi(\chi)\le(n+1)B+D\qquad(\pi\in\mathcal A).
\]

\emph{Conclusion.} By Lemma~\ref{sp:lem:round}(2), $c\le p\gamma\le pc$ on $[1,p)$, so $(n+1)c\le(n+1)p\gamma\le(n+1)pc$. By Lemma~\ref{tw:lem:Pi}(1) and the induction for $\pi=\mathrm{id}$, with Lemma~\ref{tw:lem:sub}(1),
\[
 (n+1)L_{\mathrm{id}}(p\gamma)=L_{\mathrm{id}}((n+1)p\gamma)\le nB+D\qquad(n\in\N),
\]
so $L_{\mathrm{id}}(p\gamma)\le\lim_n(nB+D)/(n+1)=B$. By Lemmas~\ref{tw:lem:sub}(1) and~\ref{tw:lem:Pi}(6),
\[
\begin{aligned}
 L_{\mathrm{id}}(p\gamma)
 &=p\Bigl(\sum_s\langle z_0,X^\gamma_F(e_0)\rangle-k\langle\gamma,c\rangle_m\Bigr)\\
 &=pk\bigl(\langle z_0,X^\gamma_F(e_0)\rangle-\langle\gamma,c\rangle_m\bigr).
\end{aligned}
\]
This proves the assertion.
\end{proof}


\section{Interior weights and the lifting step}\label{nf:heading433}
\sectionopening{In this section, we analyze equality at an interior weight and use the resulting identities to estimate the energies of lifts. We begin in \S\ref{tx:sss:edge} with equality at an interior weight.}

\subsection{Equality at an interior weight}\label{tx:sss:edge}
We prove that equality in the bound of Proposition~\ref{tp:inp:cap} at a regular constant level forces the bounded quantity of \S\ref{tw:sss:cap} to vanish on all weight functions (Proposition~\ref{tx:prop:edge}), and we derive, in the setting of Proposition~\ref{tp:prop:lower} at a regular level, the equality of energies and the pairings of the image of the plane family with the weight family at the index one (Proposition~\ref{tx:prop:image}).

We use the class $\mathcal A$, the quantities $L_\pi$, $B$, $D$, Lemmas~\ref{tw:lem:Pi}, \ref{tw:lem:class}, \ref{tw:lem:sub} and the induction in the proof of Proposition~\ref{tp:inp:cap} (\S\ref{tw:sss:cap}), the regular levels of Definition~\ref{tm:def:square}(4), Lemmas~\ref{sp:lem:round}, \ref{rp:lem:inner}, \ref{rp:lem:metric}(5), \ref{wl:lem:mid}(3), \ref{tf:lem:frame}, \ref{tq:lem:M}(2), \ref{tp:lem:wshift}, \eqref{gi:eq:CS}, \eqref{tn:eq:mono}, and the notation and Steps~0--5 of the proof of Proposition~\ref{tp:prop:lower}.

For Lemma~\ref{tx:lem:L} and Proposition~\ref{tx:prop:edge}, $(X^\gamma,m)$, $z_0$ and $w_s=h_s\cdot z_0$ are as in Proposition~\ref{tp:inp:cap}, $\gamma$ is a fixed weight function, $c=r_\gamma$, and $\mathcal A$, $L_\pi$, $B$, $D$ are as in \S\ref{tw:sss:cap}. Put $\|\rho\|_m=\langle\rho,\rho\rangle_m^{1/2}$ for weight functions $\rho$ and
\[
 D_1=\sqrt2\sum_{s\in\mathsf P}\|w_s\|+k\,\|c\|_m .
\]

\begin{lemma}\label{tx:lem:L}
Let $\pi\in\mathcal A$ and $\psi,\psi_0,\psi_1,\rho$ weight functions.
\begin{enumerate}
\item $L_\pi(\psi_0+\psi_1)\ge L_\pi(\psi_0)+L_\pi(\psi_1)$ and $L_\pi(\psi)\ge L_{\mathrm{id}}(\psi)$.
\item $|L_\pi(\rho)|\le D_1\|\rho\|_m$.
\item If $c\le\psi\le pc$ on $[1,p)$, then $L_\pi(\psi)\le B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{tw:lem:class}(1), $\pi_*V^{\psi_0+\psi_1}=\pi_*V^{\psi_0}\boxplus\pi_*V^{\psi_1}$, and by Lemma~\ref{rp:lem:inner}(3)
\[
 \langle\pi_*w_s,\pi_*V^{\psi_0+\psi_1}\rangle\ge\langle\pi_*w_s,\pi_*V^{\psi_0}\rangle+\langle\pi_*w_s,\pi_*V^{\psi_1}\rangle\qquad(s\in\mathsf P);
\]
sum over $s$ and use $\langle\psi_0+\psi_1,c\rangle_m=\langle\psi_0,c\rangle_m+\langle\psi_1,c\rangle_m$. The second inequality is \eqref{tn:eq:mono} for $\pi$ (\S\ref{tw:sss:cap}), $\langle\pi_*w_s,\pi_*V^\psi\rangle\ge\langle w_s,V^\psi\rangle$, summed over $s$.

(2) For points $x,y$, $\operatorname{dist}(x,0)=\|x\|$ (Lemma~\ref{rp:lem:metric}(5)), so $\operatorname{dist}(x,y)\le\|x\|+\|y\|$ and, by Lemma~\ref{rp:lem:metric}(5) and \eqref{gi:eq:CS},
\[
 -\|x\|\,\|y\|\le\tfrac12\bigl(\|x\|^2+\|y\|^2-\operatorname{dist}(x,y)^2\bigr)=\langle x,y\rangle\le\|x\|\,\|y\| .
\]
By \eqref{tn:eq:mono} and Lemma~\ref{wl:lem:mid}(3), $\|\pi_*w_s\|=\|w_s\|$ and $\|\pi_*V^\rho\|=\|V^\rho\|=\sqrt2\,\|\rho\|_m$; and $|\langle\rho,c\rangle_m|\le\|\rho\|_m\|c\|_m$. Hence
\[
 |L_\pi(\rho)|\le\sqrt2\,\|\rho\|_m\sum_s\|w_s\|+k\|\rho\|_m\|c\|_m=D_1\|\rho\|_m.
\]

(3) Let $n\in\N$. On $[1,p)$, $(n+1)c\le(n+1)\psi\le(n+1)pc$, so the induction in the proof of Proposition~\ref{tp:inp:cap} and Lemma~\ref{tw:lem:sub}(1) give
\[
 (n+1)L_\pi(\psi)=L_\pi\bigl((n+1)\psi\bigr)\le nB+D .
\]
Divide by $n+1$ and let $n\to\infty$.
\end{proof}

\begin{proposition}[Equality at an interior weight]\label{tx:prop:edge}
Let $(X^\gamma,m)$, $z_0$ and $w_s$ be as in Proposition~\ref{tp:inp:cap}, let $l$ be regular for $m$, and let $\mathcal A$, $L_\pi$, $B$ be as in \S\ref{tw:sss:cap} for the constant weight function $\gamma=l$, so $c=r_l$. If
\begin{equation}\label{tx:eq:hyp}
 pk\bigl(\langle z_0,X^l_F(e_0)\rangle-\langle l,c\rangle_m\bigr)\ge B ,
\end{equation}
then $B=0$ and $L_\pi(b)=0$ for every $\pi\in\mathcal A$ and every weight function $b$. In particular
\begin{equation}\label{tx:eq:edge}
 \langle z_0,X^b_F(e_0)\rangle=\langle b,c\rangle_m\qquad\text{for every weight function }b .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Interiority.} By Lemma~\ref{sp:lem:round}(1),(2), $l\le c<pl$ on $[1,p)$; so on $[1,p)$
\begin{equation}\label{tx:eq:int}
 c<pl\le pc,\qquad\{\mu\in[1,p):\ pl=pc(\mu)\}=\{\mu\in[1,p):\ r_l(\mu)=l\},
\end{equation}
and the last set is $m$-null as $l$ is regular for $m$ (Definition~\ref{tm:def:square}(4)).

\emph{The value at $pl$.} By Lemma~\ref{tw:lem:sub}(1) and Lemma~\ref{tw:lem:Pi}(6), with $|\mathsf P|=k$,
\[
 L_{\mathrm{id}}(pl)=p\Bigl(\sum_{s\in\mathsf P}\langle z_0,X^l_F(e_0)\rangle-k\langle l,c\rangle_m\Bigr)=pk\bigl(\langle z_0,X^l_F(e_0)\rangle-\langle l,c\rangle_m\bigr).
\]
Let $\pi\in\mathcal A$. By Lemma~\ref{tx:lem:L}(1), \eqref{tx:eq:hyp}, and Lemma~\ref{tx:lem:L}(3) with \eqref{tx:eq:int},
\begin{equation}\label{tx:eq:B}
 B\le L_{\mathrm{id}}(pl)\le L_\pi(pl)\le B,\qquad\text{so}\qquad L_\pi(pl)=B\quad(\pi\in\mathcal A).
\end{equation}

\emph{Perturbations.} Let $b$ be a weight function and $\beta=\sup_{[1,p)}b$. If $\beta=0$, then $b=0$ on $[1,p)$ and $L_\pi(b)=L_\pi(0)=0$ by Lemma~\ref{tw:lem:sub}(1). Let $\beta>0$. For $0<t\le l/\beta$ put
\[
 A_t=\{\mu\in[1,p):\ p(c(\mu)-l)<t\,b(\mu)\},\qquad A'_t=\{\mu\in[1,p):\ pl-c(\mu)<t\,b(\mu)\}.
\]
They decrease as $t$ decreases. As $b\le\beta$ on $[1,p)$, $\bigcap_{t>0}A_t\subseteq\{\mu\in[1,p):\ c(\mu)=l\}$, an $m$-null set by \eqref{tx:eq:int}, and $\bigcap_{t>0}A'_t=\varnothing$ since $c<pl$ on $[1,p)$. As $m$ is finite,
\begin{equation}\label{tx:eq:null}
 \varepsilon(t)=\beta\,m(A_t)^{1/2}\to0,\qquad\varepsilon'(t)=\beta\,m(A'_t)^{1/2}\to0\qquad(t\downarrow0).
\end{equation}
Define the weight functions
\[
 \varphi_t=\min(pl+tb,pc),\quad\rho_t=(pl+tb-pc)_+,\quad q_t=(pl-tb)_+,\quad\varphi'_t=\max(q_t,c),\quad\rho'_t=(c-q_t)_+ .
\]
On $[1,p)$, by \eqref{tx:eq:int} and $pl-tb\ge(p-1)l>0$,
\begin{gather*}
 \varphi_t+\rho_t=pl+tb,\qquad q_t+tb=pl,\qquad q_t+\rho'_t=\varphi'_t,\\
 c\le pl\le\varphi_t\le pc,\qquad c\le\varphi'_t\le pl\le pc,\qquad 0\le\rho_t\le tb\,\mathbb 1_{A_t},\qquad 0\le\rho'_t\le tb\,\mathbb 1_{A'_t},
\end{gather*}
so $\|\rho_t\|_m\le t\varepsilon(t)$ and $\|\rho'_t\|_m\le t\varepsilon'(t)$. Let $\pi\in\mathcal A$.

\emph{Upper bound.} By \eqref{tx:eq:B}, Lemma~\ref{tx:lem:L}(1), Lemma~\ref{tw:lem:sub}(1),(2) with $C=B$ (admissible by Lemma~\ref{tx:lem:L}(3) for $\varphi_t$), and Lemma~\ref{tx:lem:L}(2),
\[
 B+tL_\pi(b)=L_\pi(pl)+L_\pi(tb)\le L_\pi(pl+tb)=L_\pi(\varphi_t+\rho_t)\le B+L_\pi(\rho_t)\le B+D_1t\varepsilon(t).
\]

\emph{Lower bound.} For every $\pi'\in\mathcal A$, by Lemma~\ref{tx:lem:L}(3) for $\varphi'_t$, (1) and (2),
\[
 B\ge L_{\pi'}(\varphi'_t)=L_{\pi'}(q_t+\rho'_t)\ge L_{\pi'}(q_t)+L_{\pi'}(\rho'_t)\ge L_{\pi'}(q_t)-D_1t\varepsilon'(t).
\]
So Lemma~\ref{tw:lem:sub}(2) applies to $\psi_0=q_t$, $\psi_1=tb$ with $C=B+D_1t\varepsilon'(t)$; with \eqref{tx:eq:B} and Lemma~\ref{tw:lem:sub}(1),
\[
 B=L_\pi(pl)=L_\pi(q_t+tb)\le B+D_1t\varepsilon'(t)+tL_\pi(b).
\]

\emph{Conclusion.} Dividing by $t>0$, $-D_1\varepsilon'(t)\le L_\pi(b)\le D_1\varepsilon(t)$, and \eqref{tx:eq:null} gives $L_\pi(b)=0$. For $b=pl$, \eqref{tx:eq:B} gives $B=L_\pi(pl)=0$. For $\pi=\mathrm{id}$, Lemma~\ref{tw:lem:Pi}(6) gives
\[
 0=L_{\mathrm{id}}(b)=k\bigl(\langle z_0,X^b_F(e_0)\rangle-\langle b,c\rangle_m\bigr),
\]
which is \eqref{tx:eq:edge}.
\end{proof}

\begin{proposition}[Equality of energies at a regular level]\label{tx:prop:image}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $l$ regular for $m$, $c=r_l$, and $E=(i,i',d_E)$, $U$ as in Proposition~\ref{tp:inp:test}. Let $\sigma_E=(d_E,X_E,X'_E,(X'^\gamma_E,m))$ (Lemma~\ref{tm:lem:push}(1)), $Y=l\cdot X_E$, $y_j=Y_F(e_j)$, $y'_0=Y_H(e^*_0)$, $a=\|y_0\|^2$, $u_0=U(e_0)$, $z_0=(d_E)_*\bigl(u_0\boxplus\frac pk\cdot y'_0\bigr)$ and $w_s=h_s^\varsigma\cdot z_0$ ($s\in\mathsf P$). Then:
\begin{enumerate}
\item $S(Y)^2=S(l\cdot X)^2=\mathcal E_m(l)$;
\item $\langle(d_E)_*u_0,X'^b_{E,F}(e_1)\rangle=\langle z_0,X'^b_{E,F}(e_1)\rangle=\langle b,c\rangle_m$ for every weight function $b$; in particular $\langle(d_E)_*u_0,X'^c_{E,F}(e_1)\rangle=\|X'^c_{E,F}(e_1)\|^2=\langle c,c\rangle_m$;
\item $\langle u_0,y_1\rangle=\langle(d_E)_*u_0,(d_E)_*y_1\rangle=\langle l,c\rangle_m$ and $\langle u_0,y_0\rangle=ka-\langle l,c\rangle_m$;
\item $\|X'^c_{E,F}(e_1)\|^2=\lambda_p^2a+\frac12S(Y)^2-k\bigl(\langle u_0,y_0\rangle-\lambda_pa\bigr)$;
\item $\|\mathcal I(\mathsf P,w;\infty)\|^2=(p^2+p+1)\bigl(\mathcal M(Y)-pa\bigr)$ and $k^2\|z_0\|^2-\|\mathcal I(\mathsf P,w;\infty)\|^2=2p\langle c,c\rangle_m$.
\end{enumerate}
\end{proposition}

\begin{proof}
As in the reduction of the proof of Proposition~\ref{tp:prop:lower}, $S(Y)=S(l\cdot X)$, and replacing $\sigma$ by $\sigma_E$ we may assume $\mathcal T=\mathcal M$, $i=\mathrm{id}$, $i'=\mathrm{id}$, $d_E=d$, and that $U$ is a plane family for $Y=l\cdot X$ on $\mathcal M$; we use the notation and Steps~0--5 of that proof, with $\gamma=l$ there, so $a=\langle l,l\rangle_m$ (Step~0).

\emph{Upper bound.} By Step~0, $d$ carries $Y$ to $X'^l$. By Proposition~\ref{tm:inp:carry}(4), $S(Y)\le S(X'^l)=\|\mathcal I(\mathsf P,x_l;\infty)\|$ with $x_l(s)=X'^{l\circ}(s)$; by Lemma~\ref{gi:lem:round}, $X'^{c}$ is extremal, and Lemma~\ref{gi:lem:energy} for $\lambda=c$ gives, as in the proof of Lemma~\ref{tp:lem:step},
\begin{equation}\label{tx:eq:up}
 S(Y)^2\le\bigl\|\mathcal I(\mathsf P,x_l;\infty)\bigr\|^2\le\tfrac12\int\bigl((p+1)l-2c\bigr)^2\,dm=\mathcal E_m(l).
\end{equation}

\emph{The chain.} Let $B$ be the quantity of \S\ref{tw:sss:cap} for the weight family $((X'^\gamma)^\varsigma,m)$ on $X'^\varsigma$ (Lemma~\ref{tp:lem:wshift}), the point $z_0$ and $\gamma=l$; as $h_s$ acts on $\mathcal M'^\varsigma$ by $h_s^\varsigma$ and $\sum_s\|w_s\|^2=k\|z_0\|^2$ (Step~2), $B=\frac12\bigl(k^2\|z_0\|^2-\|\mathcal I(\mathsf P,w;\infty)\|^2\bigr)-p\langle c,c\rangle_m$. Step~5 consists of the inequalities
\begin{equation}\label{tx:eq:chain}
 \begin{split}
 pk\bigl(ka-\langle u_0,y_0\rangle-\langle l,c\rangle_m\bigr)&\le pk\bigl(\langle z_0,X'^l_F(e_1)\rangle-\langle l,c\rangle_m\bigr)\le B\\
 &\le\tfrac12\bigl(p\,\mathcal M(Y)+pk^2a-2pk\langle u_0,y_0\rangle\bigr)-p\langle c,c\rangle_m ,
 \end{split}
\end{equation}
by \eqref{tp:eq:E6}, Proposition~\ref{tp:inp:cap}, and \eqref{tp:eq:E1}, \eqref{tp:eq:E2}, where in the last step \eqref{tp:eq:E1} is an identity and \eqref{tp:eq:E2} the only inequality. By Lemma~\ref{tq:lem:M}(2), $\mathcal M(Y)=\frac{k^2}2a+S(Y)^2$, and $\mathcal E_m(l)=\int2(\lambda_pl-c)^2\,dm=\frac{k^2}2a-2k\langle l,c\rangle_m+2\langle c,c\rangle_m$; so the right end minus the left end of \eqref{tx:eq:chain} is
\[
 \tfrac p2\bigl(\mathcal M(Y)-k^2a+2k\langle l,c\rangle_m-2\langle c,c\rangle_m\bigr)=\tfrac p2\bigl(S(Y)^2-\mathcal E_m(l)\bigr)\le0
\]
by \eqref{tx:eq:up}. Hence every inequality in \eqref{tx:eq:chain} is an equality, and $S(Y)^2=\mathcal E_m(l)$. This is (1).

(2) By Lemma~\ref{tp:lem:wshift}, $(X'^l)^\varsigma_F(e_0)=X'^l_F(e_1)$; so the second equality in \eqref{tx:eq:chain} is \eqref{tx:eq:hyp} for the shifted family, the point $z_0$ (which satisfies the hypothesis of Proposition~\ref{tp:inp:cap} for that family by \eqref{tp:eq:E5}, Step~5) and the regular level $l$. Proposition~\ref{tx:prop:edge} gives $B=0$ and $\langle z_0,X'^b_F(e_1)\rangle=\langle b,c\rangle_m$ for every weight function $b$.

In Step~4, \eqref{tp:eq:E4} applies to $q=X'^b_F(e_1)$; so $\langle d_*u_0,X'^b_F(e_1)\rangle=\langle z_0,X'^b_F(e_1)\rangle=\langle b,c\rangle_m$. By Lemma~\ref{tf:lem:frame} there is $g\in G_p$ with $ge_0=e_1$; by (X1), the invariance of norms under $G_p$ and (W3), $\|X'^c_F(e_1)\|^2=\|g\cdot X'^c_F(e_0)\|^2=\|X'^c_F(e_0)\|^2=\langle c,c\rangle_m$.

(3) By the first equality in \eqref{tx:eq:chain} and (2) for $b=l$, $ka-\langle u_0,y_0\rangle=\langle z_0,X'^l_F(e_1)\rangle=\langle l,c\rangle_m$. By (U3), $\langle u_0,y_1\rangle=ka-\langle u_0,y_0\rangle=\langle l,c\rangle_m$; and by \eqref{tp:eq:E6}, $\langle l,c\rangle_m=\langle z_0,X'^l_F(e_1)\rangle=\langle d_*u_0,d_*y_1\rangle\ge\langle u_0,y_1\rangle=\langle l,c\rangle_m$.

(4) By (1), (3), $\lambda_p=\frac k2$ and $a=\langle l,l\rangle_m$,
\[
 \lambda_p^2a+\tfrac12S(Y)^2-k\bigl(\langle u_0,y_0\rangle-\lambda_pa\bigr)=\tfrac{k^2}4a+\Bigl(\tfrac{k^2}4a-k\langle l,c\rangle_m+\langle c,c\rangle_m\Bigr)-k^2a+k\langle l,c\rangle_m+\tfrac{k^2}2a=\langle c,c\rangle_m ,
\]
which is $\|X'^c_F(e_1)\|^2$ by (2).

(5) The third inequality in \eqref{tx:eq:chain} is an equality, and \eqref{tp:eq:E1} is an identity; so \eqref{tp:eq:E2} is an equality. The second assertion is $B=0$.
\end{proof}


\subsection{Energies of lifts and splitting at bounded lifts}\label{ty:sss:bsplit}
We prove from the plane tests relative to a weak map (Proposition~\ref{tx:inp:wtest}) the lower bound $S(Y)^2\ge\mathcal E_m(\gamma)$ for every lift $Y$ of a weight function $\gamma$ (Proposition~\ref{ty:prop:lift}), which extends Proposition~\ref{tp:prop:lower}, and the splitting of the plane family of $l\cdot X$ at the pairs of bounded lifts for regular $l$ (Proposition~\ref{ty:prop:bsplit}); the latter is the step of \cite[\S59.5]{abcQ} (over $\Q$) on bounded lifts and enters the remaining part of Proposition~\ref{tm:inp:step}.

We use the notation of \S\ref{tm:sss:desc} (squares, lifts, bounded lifts, regular levels, $k=p+1$, $\lambda_p=\frac k2$, $\langle\cdot,\cdot\rangle_m$), the shift $\varsigma,\varsigma'$ and $g^\varsigma$ of \S\ref{tq:sss:finite}, Definition~\ref{tq:def:plane}, the quantity $\mathcal M(\cdot)$ of \eqref{tq:eq:M} with Lemma~\ref{tq:lem:M}(2), Definitions~\ref{mp:def:lh}, \ref{mp:def:wf}, \ref{sp:def:energy}, \ref{td:def:chain}(1), Lemmas~\ref{tf:lem:frame}, \ref{te:lem:split}, \ref{te:lem:order}, \ref{gm:lem:split}, \ref{rp:lem:inner}, \ref{mp:lem:interp}(1), \ref{sp:lem:push}, \ref{tm:lem:push}, \ref{tm:lem:regular}, \ref{tn:lem:pair}(2), \ref{tn:lem:opp}, Proposition~\ref{te:inp:box}, \eqref{tn:eq:mono}, \eqref{tn:eq:equi}, \eqref{tm:eq:scal}, and the proofs of Proposition~\ref{tp:prop:lower} and Lemma~\ref{tp:lem:step}.

For $\mu>0$ and $x>0$, $r_x(\mu)$ is the rounded weight of the constant $x$ at $\mu$; so $r_\gamma(\mu)=r_{\gamma(\mu)}(\mu)$ whenever $\gamma(\mu)>0$ (Definition~\ref{sp:def:energy}(3)), and $r_x(\mu)$ is the unique $\mu p^n$ ($n\in\Z$) with $x\le\mu p^n<px$ (proof of Lemma~\ref{tm:lem:regular}(1)). Points are split by an opposite pair $(n,n')$ if and only if their pairings with $n$ and $n'$ add to $0$ (Lemma~\ref{gm:lem:split}(2)); as $G_p$ acts by isometries preserving pairings, $\boxplus$ and $t\cdot$ (Lemma~\ref{mp:lem:interp}(1)), $g\cdot z$ is split by $(g\cdot n,g\cdot n')$ if $z$ is split by $(n,n')$.

\begin{lemma}\label{ty:lem:two}
Let $U$ be a plane family for a system $Y$ on a $G_p$-space $\mathcal T$, $u_0=U(e_0)$, and $W$ a system on $\mathcal T$ such that $Y$ is split by $W$ and
\begin{equation}\label{ty:eq:T1}
 \sum_{s\in\mathsf P}\langle Y_F(d_s),q\rangle\le\langle u_0,q\rangle\qquad(q\in\{w_2,w'_2\}).
\end{equation}
Then $u_0$ is split by $(w_2,w'_2)$ and by $\bigl(W_F(\varsigma v),W_H(\psi\circ\varsigma')\bigr)$ for every $0\ne v\in V$ and every finite $\psi$ with $\psi(e_0)=0\ne\psi(v)$.
\end{lemma}

\begin{proof}
\emph{The pencil of $Y$ is split by $(w_2,w'_2)$.} Let $0\ne v\in\F_pe_1+\F_pe_2$. Choose $g\in G_p$ with $ge_0=e_0$, $ge_1=v$, $g(\F_pe_1+\F_pe_2)=\F_pe_1+\F_pe_2$ and $ge_l=e_l$ ($l\ge3$). Then $g^{-1}$ preserves the coefficient of $e_0$, so $e^*_0\circ g^{-1}=e^*_0$, and by (X1) $g\cdot y_1=Y_F(v)$, $g\cdot w_0=w_0$, $g\cdot w'_0=w'_0$.

As $Y$ is split by $W$, $y_1$ is split by $(w_0,w'_0)$, hence $Y_F(v)$ is. Let $h\in G_p$ exchange $e_0,e_2$ and fix the other $e_l$. Then
\[
 h\cdot w_0=w_2,\qquad h\cdot w'_0=W_H(e^*_0\circ h^{-1})=w'_2,\qquad h\cdot Y_F(v)=Y_F(hv).
\]
As $d_s=h(e_2+se_1)$ ($s\in\F_p$) and $d_\infty=h(e_1)$, every $Y_F(d_s)$ is split by $(w_2,w'_2)$, an opposite pair by (X3) and (X1).

\emph{Index two.} By the first step and Lemma~\ref{gm:lem:split}(2), the left sides of \eqref{ty:eq:T1} for $q=w_2$ and $q=w'_2$ add to $0$. So
\[
 0\le\langle u_0,w_2\rangle+\langle u_0,w'_2\rangle\le0,
\]
and $u_0$ is split by $(w_2,w'_2)$.

\emph{Transport.} Let $v,\psi$ be as stated; by (X2) we may assume $\psi(v)=1$. As in Step~3 of the proof of Proposition~\ref{tp:prop:lower}, Lemma~\ref{tf:lem:frame} gives $g\in G_p$ with $ge_0=e_0$, $ge_1=v$, $e^*_1\circ g^{-1}=\psi$, and then $g^\varsigma e_2=\varsigma v$, $e^*_2\circ(g^\varsigma)^{-1}=\psi\circ\varsigma'$.

By (U1), $g^\varsigma\cdot u_0=U(ge_0)=u_0$, and by (X1), $g^\varsigma\cdot w_2=W_F(\varsigma v)$, $g^\varsigma\cdot w'_2=W_H(\psi\circ\varsigma')$. Apply $g^\varsigma$ to the splitting of $u_0$ by $(w_2,w'_2)$.
\end{proof}

\begin{proposition}[Energies of lifts]\label{ty:prop:lift}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $\gamma$ a weight function and $Y$ a lift of $\gamma$ in $\sigma$. Then $S(Y)^2\ge\mathcal E_m(\gamma)$.
\end{proposition}

\begin{proof}
\emph{Reduction.} $d$ carries $Y$ to $X'^\gamma$ (Definition~\ref{tm:def:square}(2)). Proposition~\ref{tx:inp:wtest} for $(d,Y,X'^\gamma,0)$ ($0$ is split by every opposite pair, Lemma~\ref{gm:lem:split}(3)) gives $E=(i,i',d_E)$, an extension of $\sigma$ (Definition~\ref{tm:def:square}(3)), and a plane family $U$ for $i_*Y$ with (T1).

By Lemma~\ref{tm:lem:push}(1),(3), $i_*Y$ is a lift of $\gamma$ in the square $\sigma_E$, and $S(i_*Y)=S(Y)$ by Lemma~\ref{sp:lem:push}(3). We show $S(i_*Y)^2\ge\mathcal E_m(\gamma)$; we write $\mathcal M,X,X',d,Y$ for $\mathcal T,i_*X,i'_*X',d_E,i_*Y$ and keep (T1) for the points $i_*L$, $L\in\{x_2,x'_2\}$ of the original space.

\emph{Splitting of $u_0$ at the pairs of $X$.} As $X$ is split by $Y$, $Y$ is split by $X$ (Lemma~\ref{te:lem:split}(3)), and $x_1,x'_1$ are split by $(y_0,y'_0)$. The element of $G_p$ exchanging $e_1,e_2$ fixes $e_0$ and $e^*_0$; by (X1), $x_2,x'_2$ are split by $(y_0,y'_0)$, before and after $i_*$ (Lemma~\ref{sp:lem:push}(2)).

So (T1) gives \eqref{ty:eq:T1} for $W=X$, and Lemma~\ref{ty:lem:two} shows that $u_0$ is split by $(X_F(\varsigma v),X_H(\psi\circ\varsigma'))$ for all $v,\psi$ as there.

\emph{The chain of Proposition~\ref{tp:prop:lower}.} We run Steps~0--5 of the proof of Proposition~\ref{tp:prop:lower} with $(l\cdot X,X'^l,l)$ replaced by $(Y,X'^\gamma,\gamma)$, $n=X'^\gamma_F(e_0)$, $n'=X'^\gamma_H(e^*_0)$, $c=r_\gamma$, and with Step~3 replaced as follows.

Step~0: by (X1), (X2) and \eqref{tn:eq:equi}, $d_*Y_F(w)=X'^\gamma_F(w)$ and $d_*Y_H(\varphi)=X'^\gamma_H(\varphi)$ for all $w\ne0$ and finite $\varphi$, and $a=\|y_0\|^2=\|n\|^2=\langle\gamma,\gamma\rangle_m$ by \eqref{tn:eq:mono} and (W3).

Steps~1 and~2 use only (U1), (U2), (U4), (U5) and Lemma~\ref{tn:lem:S}(2). Step~3: as $d$ carries $X$ to $X'$, \eqref{tn:eq:equi} and (X1) give $d_*X_F(\varsigma v)=X'_F(\varsigma v)$, $d_*X_H(\psi\circ\varsigma')=X'_H(\psi\circ\varsigma')$, both pairs opposite by (X3), (X1); by the preceding step and Lemma~\ref{tn:lem:opp}, $d_*u_0$ is split by $(X'_F(\varsigma v),X'_H(\psi\circ\varsigma'))$, and Proposition~\ref{tp:inp:tail} gives \eqref{tp:eq:E3}.

Step~4 uses (W1) for $X'^\delta$ and $X'^\gamma$, \eqref{tm:eq:scal}, Lemmas~\ref{tn:lem:opp}, \ref{tn:lem:pair}(2), \ref{tf:lem:bil}(1), \ref{tf:lem:cross}(4) and (U3), and gives \eqref{tp:eq:E5} and $\langle z_0,X'^\gamma_F(e_1)\rangle\ge ka-\langle u_0,y_0\rangle$.

Step~5 is Proposition~\ref{tp:inp:cap} for the shifted weight family and $\gamma$, with $c=r_\gamma$. The computation at the end of that proof, with $\langle\gamma,\gamma\rangle_m=a$ and Lemma~\ref{tq:lem:M}(2), gives
\[
 S(Y)^2\ge\int\Bigl(\tfrac{k^2}2\gamma^2-2k\gamma c+2c^2\Bigr)dm=\int2(\lambda_p\gamma-r_\gamma)^2\,dm=\mathcal E_m(\gamma).\qedhere
\]
\end{proof}

For a regular $l$ (Definition~\ref{tm:def:square}(4)), a weight function $\gamma$, $\Gamma=\sup_{[1,p)}\gamma<\infty$ and $|t|\Gamma\le\frac l2$ put
\begin{equation}\label{ty:eq:F}
 f_\mu(x)=\tfrac{k^2}2x^2+2\bigl(\lambda_px-r_x(\mu)\bigr)^2,\qquad F(t)=\int f_\mu\bigl(l+t\gamma(\mu)\bigr)\,dm(\mu),\qquad I=\int\bigl(kl-r_l\bigr)\gamma\,dm .
\end{equation}

\begin{lemma}\label{ty:lem:deriv}
In this setting, $\lim_{t\downarrow0}t^{-1}(F(t)-F(0))=2kI$ and $\lim_{t\downarrow0}t^{-1}(F(-t)-F(0))=-2kI$.
\end{lemma}

\begin{proof}
Let $\mu\in[1,p)$ and $J=[\frac l2,\frac{3l}2]$. If $x\in J$ and $x\le\mu p^j<px$, then $\mu p^j\le px\le\frac{3pl}2$, so $r_x(\mu)\le px$ and
\[
 |f'_\mu(x)|\le k^2x+4\lambda_p\bigl|\lambda_px-r_x(\mu)\bigr|\le\tfrac{3l}2\bigl(k^2+2k(\lambda_p+p)\bigr)=:C
\]
wherever $x\mapsto r_x(\mu)$ is locally constant. It jumps only at $x_0=\mu p^j$: $r_{x_0}(\mu)=x_0$ and $r_x(\mu)=px_0$ for $x>x_0$ close to $x_0$; as $(\lambda_p-1)^2=(\lambda_p-p)^2=\frac{(p-1)^2}4$, $f_\mu$ is continuous at $x_0$. There are finitely many $x_0\in J$, so $f_\mu$ is continuous and piecewise $C^1$ on $J$ with $|f'_\mu|\le C$, hence
\[
 \bigl|f_\mu(l+t\gamma(\mu))-f_\mu(l)\bigr|\le C|t|\gamma(\mu)\le C|t|\Gamma\qquad(|t|\Gamma\le\tfrac l2).
\]
By Lemma~\ref{tm:lem:regular}(1) and the regularity of $l$, $m$-almost every $\mu\in[1,p)$ satisfies $r_l(\mu)\ne l$, i.e.\ $l<r_l(\mu)<pl$; for such $\mu$ and $|x-l|<p^{-1}\min(r_l(\mu)-l,\,pl-r_l(\mu))$ we have $x\le r_l(\mu)<px$, so $r_x(\mu)=r_l(\mu)$ and $f_\mu$ is differentiable at $l$ with
\[
 f'_\mu(l)=k^2l+4\lambda_p\bigl(\lambda_pl-r_l(\mu)\bigr)=2k\bigl(kl-r_l(\mu)\bigr).
\]
As $m$ is finite with $m(\R\smallsetminus[1,p))=0$, dominated convergence gives
\[
 t^{-1}(F(\pm t)-F(0))\to\pm\int f'_\mu(l)\gamma(\mu)\,dm=\pm2kI.
\]
\end{proof}

\begin{proposition}[Splitting at bounded lifts]\label{ty:prop:bsplit}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$, $l$ regular for $m$, $z$ a point of $\mathcal M'$ split by $(V_{l\cdot X'},V'_{l\cdot X'})$, and let $\mathcal T,\mathcal T',i,i',d_E$, $U$, $U^\vee$ be as in Proposition~\ref{tx:inp:wtest} for $(d,l\cdot X,l\cdot X',z)$, with $Y=l\cdot i_*X$ and $u_0=U(e_0)$.

Let $G$ be a bounded lift in $\sigma$, a lift of the weight function $\gamma$. Then $u_0$ is split by $(i_*g_0,i_*g'_0)$, by $(i_*g_2,i_*g'_2)$ and by $\bigl(i_*G_F(\varsigma v),i_*G_H(\psi\circ\varsigma')\bigr)$ for all $0\ne v\in V$ and finite $\psi$ with $\psi(e_0)=0\ne\psi(v)$, and
\[
 \langle u_0,i_*g_0\rangle=\int\bigl(kl-r_l\bigr)\gamma\,dm .
\]
\end{proposition}

\begin{proof}
By \eqref{tm:eq:scal}, $d$ carries $l\cdot X$ to $l\cdot X'$, and $i_*(l\cdot X)=Y$ (Lemma~\ref{tm:lem:push}(2)); $E=(i,i',d_E)$ is an extension of $\sigma$. Let $C\ge0$ with $G\preceq C\cdot X$, and $\Gamma=\sup_{[1,p)}\gamma$. Let $t>0$ be arbitrary with $t\Gamma\le\frac l2$ and $tC\le l$ (Steps below hold for every such $t$), and put $\delta=\min(\gamma,\frac l{2t})$, a weight function equal to $\gamma$ on $[1,p)$.

\emph{Step 1: $X'^\delta\equiv X'^\gamma$.} By (W1), $X'^\delta$ and $X'^{\gamma-\delta}$ sum to $X'^\gamma$, and $\|X'^{\gamma-\delta}_F(e_0)\|^2=\int(\gamma-\delta)^2dm=0$ by (W3); so $X'^{\gamma-\delta}_F(e_0)=0$, and its opposite $X'^{\gamma-\delta}_H(e^*_0)=0\boxplus X'^{\gamma-\delta}_H(e^*_0)=0$ (Lemma~\ref{rp:lem:inner}(2)).

Hence
\[
 X'^\gamma_F(e_0)=X'^\delta_F(e_0)\boxplus0=X'^\delta_F(e_0),
\]
and likewise at $e^*_0$. With (W2) and \eqref{tm:eq:scal}, $d$ carries $t\cdot G$ to $X'^{t\delta}\equiv t\cdot X'^\gamma$.

\emph{Step 2: two lifts.} As $X$ is split by $G$ (Definition~\ref{tm:def:square}(2)), $G$ is split by $X$, and $l\cdot X$ is split by $t\cdot G$ and $t\cdot G$ by $l\cdot X$ (Lemma~\ref{te:lem:split}(3),(4)). Proposition~\ref{te:inp:box} gives a system $B_+$ such that $l\cdot X$ and $t\cdot G$ sum to $B_+$.

By Lemma~\ref{te:lem:order}(2), $t\cdot G\preceq tC\cdot X\preceq l\cdot X$, and by Lemma~\ref{te:lem:order}(4) there is a system $B_-$ such that $t\cdot G$ and $B_-$ sum to $l\cdot X$. By Lemma~\ref{te:lem:order}(1),
\[
 b^+_0=lx_0\boxplus tg_0,\quad b'^+_0=lx'_0\boxplus tg'_0,\qquad b^-_0=lx_0\boxplus tg'_0,\quad b'^-_0=lx'_0\boxplus tg_0
\]
(we write $lx_0=l\cdot x_0$, $tg_0=t\cdot g_0$). By Lemma~\ref{te:lem:order}(3) and Lemma~\ref{te:lem:split}(3), $X$ is split by $B_\pm$. The points $q\in\{tg_0,tg'_0\}$ are split by $(lx_0,lx'_0)$, whose image $(X'^l_F(e_0),X'^l_H(e^*_0))$ under $d_*$ is opposite ((X3), (W2), (W4), \eqref{tm:eq:scal}); by Lemma~\ref{tn:lem:opp}, $\langle d_*q,d_*(lx_0)\rangle=\langle q,lx_0\rangle$ and $\langle d_*q,d_*(lx'_0)\rangle=\langle q,lx'_0\rangle$, and by Lemma~\ref{tn:lem:pair}(2), $d_*$ is additive on the four sums above.

By Step~1, (W1) for $(l,t\delta)$ and, for $B_-$, Lemma~\ref{te:lem:order}(1) for the systems $X'^{t\delta}$, $X'^{l-t\delta}$ summing to $X'^l$ (by (W1), $l-t\delta\ge\frac l2$),
\[
 d_*b^\pm_0=X'^l_F(e_0)\boxplus X'^{t\delta}_{F/H}=X'^{l\pm t\delta}_F(e_0),\qquad d_*b'^\pm_0=X'^{l\pm t\delta}_H(e^*_0),
\]
where $X'^{t\delta}_{F/H}$ is $X'^{t\delta}_F(e_0)$ for $+$ and $X'^{t\delta}_H(e^*_0)$ for $-$. So $B_\pm$ is a lift of $l\pm t\delta$ in $\sigma$.

\emph{Step 3: lower bounds.} By Proposition~\ref{ty:prop:lift}, $S(B_\pm)^2\ge\mathcal E_m(l\pm t\delta)$, and $\|b^\pm_0\|^2=\langle l\pm t\delta,l\pm t\delta\rangle_m$ by \eqref{tn:eq:mono} and (W3). As $\delta=\gamma$ on $[1,p)$ and $r_{l\pm t\delta}(\mu)=r_{l\pm t\gamma(\mu)}(\mu)$ there, Lemma~\ref{tq:lem:M}(2) and Lemma~\ref{sp:lem:push}(3) give
\[
 \mathcal M(i_*B_\pm)=\mathcal M(B_\pm)=\tfrac{k^2}2\|b^\pm_0\|^2+S(B_\pm)^2\ge F(\pm t).
\]

\emph{Step 4: the upper bound at $t=0$.} By the step \emph{The energy} of the proof of Lemma~\ref{tp:lem:step} (which uses only that $d$ carries $l\cdot X$ to $X'^l$, Proposition~\ref{tm:inp:carry}(4), Lemma~\ref{gi:lem:round} and Lemma~\ref{gi:lem:energy}), $S(l\cdot X)^2\le\mathcal E_m(l)$; with $\|y_0\|^2=\langle l,l\rangle_m$ and Lemmas~\ref{tq:lem:M}(2), \ref{sp:lem:push}(3), $\mathcal M(Y)\le F(0)$.

\emph{Step 5: the test (T2).} The points $i_*b^\pm_0$ are split by $(y_0,y'_0)$, as $B_\pm$ is split by $X$ (Lemma~\ref{te:lem:split}(4), Lemma~\ref{sp:lem:push}(2)). With $q_+=g_0$, $q_-=g'_0$, Lemmas~\ref{mp:lem:interp}(1), \ref{rp:lem:inner}(2) and \ref{gm:lem:split}(4) for the point $t\cdot i_*q_\pm$, split by $(y_0,y'_0)$,
\[
 D_\pm=i_*b^\pm_0\boxplus y'_0=\bigl(t\cdot i_*q_\pm\boxplus y_0\bigr)\boxplus y'_0=t\cdot i_*q_\pm .
\]
By (T2) for $A=B_\pm$, Steps~3,~4 and \eqref{tn:eq:mono},
\[
 F(\pm t)-F(0)\le2kt\,\langle u_0,i_*q_\pm\rangle+2k^2t^2\|q_\pm\|^2 .
\]
Divide by $2kt$ and let $t\downarrow0$; by Lemma~\ref{ty:lem:deriv}, $I\le\langle u_0,i_*g_0\rangle$ and $-I\le\langle u_0,i_*g'_0\rangle$. As $(i_*g_0,i_*g'_0)$ is opposite ((X3), Lemma~\ref{sp:lem:push}(2)), Lemma~\ref{gm:lem:split}(2) gives
\[
 0=I-I\le\langle u_0,i_*g_0\rangle+\langle u_0,i_*g'_0\rangle\le0 ,
\]
so both inequalities are equalities: $\langle u_0,i_*g_0\rangle=I$ and $u_0$ is split by $(i_*g_0,i_*g'_0)$.

\emph{Step 6: index two.} $X$ is split by $G$, so $Y$ is split by $i_*G$ (Lemma~\ref{te:lem:split}(4), Lemma~\ref{sp:lem:push}(2)). As $G$ is split by $X$, $g_1,g'_1$ are split by $(x_0,x'_0)$; applying the element exchanging $e_1,e_2$, so are $g_2,g'_2$, and $i_*g_2,i_*g'_2$ are split by $(y_0,y'_0)$. So (T1) for $L\in\{g_2,g'_2\}$ is \eqref{ty:eq:T1} for $W=i_*G$, and Lemma~\ref{ty:lem:two} gives the remaining splittings.
\end{proof}

In \cite[\S59.5]{abcQ} (over $\Q$) the splitting at the index one pair of $G$ is derived in addition, from the splitting at the plane pair of $G$; it is not needed in the present subsubsection. Proposition~\ref{ty:prop:lift} is the lower half of the equality of energies of lifts \cite[(619)]{abcQ}.


\subsection{The image of the center of a plane family}\label{tz:sss:image}
We prove that the dual of a square is a square (Lemma~\ref{tz:lem:wdual}), that the image of the center of a plane family of $l\cdot X$ is split by the pairs of the weight family at all positive indices (Lemma~\ref{tz:lem:tail}), we identify the image of the first point of a plane family at a regular level (Proposition~\ref{tz:prop:center}), and, from the plane tests relative to a weak map (Proposition~\ref{tx:inp:wtest}) with a target point formed from signed weights, we identify the images of the center and of its translate (Proposition~\ref{tz:prop:image}).

These are the steps of \cite[\S59.5]{abcQ} (over $\Q$) preceding the grading of \cite[\S60.1]{abcQ}; they enter the remaining part of Proposition~\ref{tm:inp:step}. We use the notation of \S\ref{tm:sss:desc} and \S\ref{ty:sss:bsplit} (squares, extensions, regular levels, $k=p+1$, $\lambda=\lambda_p=\frac k2$, $\langle\cdot,\cdot\rangle_m$, $r_l$), the shift $\varsigma,\varsigma'$ and $g^\varsigma$ of \S\ref{tq:sss:finite}, the dual system and $\tau$ as before Lemma~\ref{ty:lem:dual}, Definition~\ref{tq:def:plane}, the setting and Lemma~\ref{ap:lem:ident} of \S\ref{ap:ss:plane} with $u_U$, $\sigma_U$ of \eqref{ap:eq:usig} and \eqref{ap:eq:pis}, Lemmas~\ref{tq:lem:shift}, \ref{tq:lem:M}(2), \ref{tr:lem:center}, \ref{tu:lem:center}(4), \ref{tv:lem:half}, \ref{tp:lem:wshift}, \ref{tf:lem:frame}, \ref{tf:lem:bil}(1), \ref{tf:lem:cross}(1),(4), \ref{tf:lem:mid}(1),(3), \ref{te:lem:split}(3), \ref{gm:lem:split}, \ref{gm:lem:assoc}, \ref{rp:lem:inner}, \ref{rp:lem:metric}(5), \ref{mp:lem:interp}(1),(3), \ref{tm:lem:push}, \ref{tn:lem:pair}(2), \ref{tn:lem:opp}, Propositions~\ref{tp:inp:tail}, \ref{tx:prop:image}, \eqref{tf:eq:perm}, \eqref{tn:eq:mono}, \eqref{tn:eq:equi}, \eqref{tm:eq:scal}, and Step~0 of the proof of Proposition~\ref{tp:prop:lower}.

The proof of Proposition~\ref{tx:prop:image} uses of $E$ and $U$ only that $E$ is an extension of the square and $U$ a plane family for $l\cdot i_*X$; we apply it in this generality. For a weight family $(X'^\gamma,m)$ on a system $X'$ we write
\[
 F^\alpha_j=X'^\alpha_F(e_j),\qquad H^\alpha_j=X'^\alpha_H(e^*_j)\qquad(\alpha\text{ a weight function},\ j\in\N).
\]
By (W1), (X3), the definition of splitting (\S\ref{mp:sss:defs}), Lemma~\ref{te:lem:split}(3), Lemma~\ref{tf:lem:cross}(1),(4), Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{tf:lem:mid}(1), for weight functions $\alpha,\beta$ and $i\ne j$ in $\{0,1\}$:
\begin{equation}\label{tz:eq:calc}
 \begin{gathered}
 (F^\beta_i,H^\beta_i)\ \text{is opposite, and}\ F^\alpha_0,H^\alpha_0,F^\alpha_1,H^\alpha_1\ \text{are split by it};\\
 \langle F^\alpha_i,F^\beta_i\rangle=\langle H^\alpha_i,H^\beta_i\rangle=\langle\alpha,\beta\rangle_m,\quad\langle F^\alpha_i,H^\beta_i\rangle=-\langle\alpha,\beta\rangle_m,\\
 \langle F^\alpha_i,F^\beta_j\rangle=\langle F^\alpha_i,H^\beta_j\rangle=\langle H^\alpha_i,H^\beta_j\rangle=0 .
 \end{gathered}
\end{equation}
Indeed, at $i=0$ this is (W1), (W3) and Lemma~\ref{tf:lem:mid}(1) for $Z=X'^\alpha$ split by $X'^\beta$; the pairings at distinct indices vanish by Lemma~\ref{tf:lem:cross}(4), and then $F^\alpha_i,H^\alpha_i$ are split by $(F^\beta_j,H^\beta_j)$ by Lemma~\ref{gm:lem:split}(2); the case $i=1$ follows by applying the element $\sigma$ of \eqref{te:eq:swap}, which fixes $\langle\cdot,\cdot\rangle$ and maps $F^\alpha_0,H^\alpha_0$ to $F^\alpha_1,H^\alpha_1$ (Lemma~\ref{te:lem:split}(3) for the splitting at $i=j=1$).

By Step~0 of the proof of Proposition~\ref{tp:prop:lower}, if $d$ carries $X$ to $X'$ and $l>0$, then $d_*(l\cdot X)_F(w)=l\cdot X'_F(w)=X'^l_F(w)$ and $d_*(l\cdot X)_H(\varphi)=X'^l_H(\varphi)$ for all $0\ne w\in V$ and finite $\varphi$.

\emph{Dual squares.} Let $J\in G_p$ be given by $Je_0=e_1$, $Je_1=-e_0$, $Je_l=e_l$ ($l\ge2$). Then $J^{-1}e_0=-e_1$, $J^{-1}e_1=e_0$, and with $d_s,\varphi_s$ as in \S\ref{mp:sss:defs} and $\flat,\sharp$ as before Lemma~\ref{ty:lem:dual},
\begin{equation}\label{tz:eq:J}
 d_s^\flat=\varphi_s\circ J^{-1},\qquad\varphi_s^\sharp=-Jd_s\qquad(s\in\mathsf P):
\end{equation}
for $s\in\F_p$, $d_s^\flat=e^*_0+se^*_1$, and $\varphi_s\circ J^{-1}$ takes the values $\varphi_s(-e_1)=1$, $\varphi_s(e_0)=s$, $0$ at $e_0,e_1,e_l$ ($l\ge2$); $\varphi_s^\sharp=se_0-e_1=-(e_1-se_0)=-Jd_s$; and $d_\infty^\flat=e^*_1=e^*_0\circ J^{-1}$, $\varphi_\infty^\sharp=e_0=-Je_1$. For a square $\sigma=(d,X,X',(X'^\gamma,m))$ with $d:\mathcal M\rightsquigarrow\mathcal M'$ put $\sigma^\vee=(d,X^\vee,X'^\vee,((X'^\gamma)^\vee,m))$, with $d$ regarded as a map $\mathcal M^\tau\rightsquigarrow\mathcal M'^\tau$.

\begin{lemma}\label{tz:lem:wdual}
\begin{enumerate}
\item For every system $X$ on a $G_p$-space, $X^{\vee\circ}(s)=J\cdot X^\circ(s)$ ($s\in\mathsf P$); hence $S(X^\vee)=S(X)$, $\|X^{\vee\circ}(\infty)\|=\|X^\circ(\infty)\|$, and $X^\vee$ is extremal if and only if $X$ is.
\item If $(X^\gamma,m)$ is a weight family on $X$, then $((X^\gamma)^\vee,m)$ is a weight family on $X^\vee$.
\item If $\sigma$ is a square, then $\sigma^\vee$ is a square with the same measure. If $E=(i,i',d_E)$ is an extension of $\sigma$, then $E$ is an extension of $\sigma^\vee$ and $(\sigma^\vee)_E=(\sigma_E)^\vee$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Here $J$ acts by the action of the given $G_p$-space. By \eqref{tz:eq:J}, (X1), (X2) and Lemma~\ref{rp:lem:inner}(2),(6),
\[
 X^{\vee\circ}(s)=\tfrac12\cdot\bigl(X_H(\varphi_s\circ J^{-1})\boxplus X_F(-Jd_s)\bigr)=\tfrac12\cdot\bigl(J\cdot X_H(\varphi_s)\boxplus J\cdot X_F(d_s)\bigr)=J\cdot X^\circ(s).
\]
As the energy depends only on the filtered space and the points, Lemma~\ref{mp:lem:interp}(3),(1) give $S(X^\vee)=\|J\cdot\mathcal I(\mathsf P,X^\circ;\infty)\|=S(X)$, and $\|J\cdot X^\circ(\infty)\|=\|X^\circ(\infty)\|$; apply Definition~\ref{sp:def:energy}(1).

(2) By Lemma~\ref{ty:lem:dual}(1), the $(X^\gamma)^\vee$ are systems on $\mathcal M^\tau$ with $(X^\gamma)^\vee_F(e_j)=X^\gamma_H(e^*_j)$ and $(X^\gamma)^\vee_H(e^*_j)=X^\gamma_F(e_j)$. (W1): a point is split by $(n,n')$ if and only if by $(n',n)$, so $(X^\gamma)^\vee$ is split by $(X^{\gamma'})^\vee$; the two identities of (W1) are exchanged. (W2), (W4): by Lemma~\ref{ty:lem:dual}(1) and (W2), (W4) for $(X^\gamma,m)$,
\[
\begin{aligned}
 &(X^{c\gamma})^\vee_F(e_0)=X^{c\gamma}_H(e^*_0)=c\cdot X^\gamma_H(e^*_0)=c\cdot(X^\gamma)^\vee_F(e_0),\\
 &(X^{c\gamma})^\vee_H(e^*_0)=X^{c\gamma}_F(e_0)=c\cdot X^\gamma_F(e_0)=c\cdot(X^\gamma)^\vee_H(e^*_0),
\end{aligned}
\]
\[
 (X^1)^\vee_F(e_0)=X^1_H(e^*_0)=X_H(e^*_0)=X^\vee_F(e_0),\qquad(X^1)^\vee_H(e^*_0)=X^1_F(e_0)=X_F(e_0)=X^\vee_H(e^*_0),
\]
i.e.\ $(X^{c\gamma})^\vee\equiv c\cdot(X^\gamma)^\vee$ and $(X^1)^\vee\equiv X^\vee$. (W3) is $\langle H^\gamma_0,H^{\gamma'}_0\rangle=\langle\gamma,\gamma'\rangle_m$ \eqref{tz:eq:calc}. (W5) follows from (1).

(3) $d$ satisfies (V1)--(V3), which do not involve the action, and (V4) for $\tau$: $d(\tau(g)A)=\tau(g)\,d(A)$. As $d$ carries $X$ to $X'$, $d_*X^\vee_F(e_0)=d_*x'_0=X'^\vee_F(e_0)$ and likewise at $e^*_0$; with (2), $\sigma^\vee$ is a square.

By Lemma~\ref{ty:lem:dual}(2), $i,i'$ are equivariant morphisms $\mathcal M^\tau\to\mathcal T^\tau$, $\mathcal M'^\tau\to\mathcal T'^\tau$, $d_E$ is a weak equivariant map $\mathcal T^\tau\rightsquigarrow\mathcal T'^\tau$ by the first remark, the identity on points is unchanged, and $i_*(X^\vee)=(i_*X)^\vee$, $i'_*((X'^\gamma)^\vee)=(i'_*X'^\gamma)^\vee$.
\end{proof}

\begin{lemma}\label{tz:lem:tail}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $l>0$, and $U$ a plane family for $Y=l\cdot X$ with center $b=b_U$. Then $g^\varsigma\cdot d_*b=d_*b$ for $g\in G_p$, and for every weight function $\delta$ and $j\ge1$, $d_*b$ is split by $(F^\delta_j,H^\delta_j)$ and
\[
 \langle d_*b,F^\delta_j\rangle=\langle d_*b,H^\delta_j\rangle=0 .
\]
\end{lemma}

\begin{proof}
\emph{Invariance.} By Lemma~\ref{tr:lem:center}, $g^\varsigma\cdot b=g\star b=b$, and by \eqref{tn:eq:equi}, $g^\varsigma\cdot d_*b=d_*(g^\varsigma\cdot b)=d_*b$.

\emph{Splitting at shifted pairs.} Let $0\ne w\in V$ and $\varphi$ finite with $\varphi(w)=1$. Choose $n$ with $w\in V_{<n}$ and $\varphi(e_l)=0$ ($l\ge n$); Lemma~\ref{tf:lem:frame} for $(w,e_n,\varphi,e^*_n)$ gives $g\in G_p$ with $ge_0=w$, $e^*_0\circ g^{-1}=\varphi$. As $g^\varsigma\varsigma=\varsigma g$, $e^*_1=e^*_0\circ\varsigma'$ and $\varsigma'(g^\varsigma)^{-1}=g^{-1}\varsigma'$ (proof of Lemma~\ref{tq:lem:shift}(2)), (X1) gives
\[
 g^\varsigma\cdot y_1=Y_F(\varsigma w),\qquad g^\varsigma\cdot y'_1=Y_H(\varphi\circ\varsigma').
\]
By Lemma~\ref{ap:lem:ident}(1), $b$ is split by $(y_1,y'_1)$; applying $g^\varsigma$, which fixes $b$, $b$ is split by the opposite pair $(Y_F(\varsigma w),Y_H(\varphi\circ\varsigma'))$. By Step~0 of the proof of Proposition~\ref{tp:prop:lower} and (X1) for $X'$, its image under $d_*$ is $(l\cdot X'_F(\varsigma w),l\cdot X'_H(\varphi\circ\varsigma'))=g^\varsigma\cdot\bigl(l\cdot X'_F(e_1),l\cdot X'_H(e^*_1)\bigr)$, an opposite pair ((X3), \eqref{te:eq:swap}).

By Lemma~\ref{tn:lem:opp} and the remark before Lemma~\ref{tp:lem:wshift}, by (X2) for $\varphi$,
\begin{equation}\label{tz:eq:shsplit}
 d_*b\ \text{is split by}\ \bigl(X'_F(\varsigma w),X'_H(\varphi\circ\varsigma')\bigr)\qquad(0\ne w\in V,\ \varphi\ \text{finite},\ \varphi(w)\ne0).
\end{equation}

\emph{Index three.} By Lemma~\ref{tp:lem:wshift}, $((X'^\gamma)^\varsigma,m)$ is a weight family on $X'^\varsigma$ on $\mathcal M'^\varsigma$. Let $0\ne v\in V$ and $\psi$ finite with $\psi(e_0)=0\ne\psi(v)$. Then $(X'^\varsigma_F(\varsigma v),X'^\varsigma_H(\psi\circ\varsigma'))=(X'_F(\varsigma w),X'_H(\varphi\circ\varsigma'))$ for $w=\varsigma v$, $\varphi=\psi\circ\varsigma'$, and $\varphi(w)=\psi(v)\ne0$; so $d_*b$ is split by it by \eqref{tz:eq:shsplit}.

Proposition~\ref{tp:inp:tail} for the shifted weight family and $u=d_*b$ gives, with Lemma~\ref{tp:lem:wshift},
\[
 \langle d_*b,F^\delta_3\rangle=\langle d_*b,(X'^\delta)^\varsigma_F(e_2)\rangle=0,\qquad\langle d_*b,H^\delta_3\rangle=0 .
\]

\emph{All positive indices.} Let $j\ge1$, $\pi$ the transposition of $2$ and $j-1$ (the identity if $j=3$) and $\rho=\pi^\varsigma$, the transposition of $3$ and $j$. By \eqref{ap:eq:pis}, $g_\rho=(g_\pi)^\varsigma$ fixes $d_*b$, and $g_\rho\cdot F^\delta_3=F^\delta_j$, $g_\rho\cdot H^\delta_3=H^\delta_j$ by \eqref{tf:eq:perm}.

As $g_\rho$ preserves pairings, $\langle d_*b,F^\delta_j\rangle=\langle d_*b,H^\delta_j\rangle=0$. The pair $(F^\delta_j,H^\delta_j)$ is opposite (Lemma~\ref{tf:lem:cross}(1)), and the pairings add to $0$; so $d_*b$ is split by it (Lemma~\ref{gm:lem:split}(2)).
\end{proof}

\begin{proposition}\label{tz:prop:center}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $l$ regular for $m$, $c=r_l$, $E=(i,i',d_E)$ an extension of $\sigma$ and $U$ a plane family for $Y=l\cdot i_*X$. Write $\sigma_E=(d_E,X_E,X'_E,(X'^\gamma_E,m))$, $F^\alpha_j,H^\alpha_j$ for the points of $(X'^\gamma_E,m)$, $u_0=U(e_0)$, $b=b_U$, $u=u_U$, and $P=F^c_1$. Then
\begin{enumerate}
\item $(d_E)_*u_0=(d_E)_*b\boxplus P$ and $\langle(d_E)_*b,P\rangle=0$;
\item $\|u\|^2=\frac12S(Y)^2=\frac12\mathcal E_m(l)$ and $\langle(d_E)_*u_0,(d_E)_*b\rangle=\langle u_0,b\rangle=\|b\|^2$;
\item $(d_E)_*\sigma_U=(d_E)_*u_0\boxplus\lambda\cdot\bigl(H^l_0\boxplus H^l_1\bigr)$, $(d_E)_*u=(d_E)_*b\boxplus\lambda\cdot H^l_0$ and $(d_E)_*b=(d_E)_*u\boxplus\lambda\cdot F^l_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{tm:lem:push}(1), $\sigma_E$ is a square; we write $d=d_E$, $\mathcal M=\mathcal T$, $X=X_E$, $X'=X'_E$. Put $a=\|y_0\|^2=\langle l,l\rangle_m$ (Step~0 of the proof of Proposition~\ref{tp:prop:lower}), $\kappa=\langle u_0,y_0\rangle-\lambda a$, $S=S(Y)$, and $T=d_*b\boxplus P$. By Step~0 of the proof of Proposition~\ref{tp:prop:lower}, $d_*y_j=F^l_j$ and $d_*y'_j=H^l_j$.

(1), (2) By Lemma~\ref{tz:lem:tail} for $\sigma_E$, $\langle d_*b,P\rangle=0$. By Lemma~\ref{rp:lem:inner}(3), \eqref{tn:eq:mono}, Lemma~\ref{ap:lem:ident}(3), Proposition~\ref{tx:prop:image}(4) and $2\lambda^2=\frac{k^2}2$,
\[
 \|T\|^2=\|b\|^2+\|P\|^2=\bigl(\lambda^2a+k\kappa+\|u\|^2\bigr)+\bigl(\lambda^2a+\tfrac12S^2-k\kappa\bigr)=\tfrac{k^2}2a+\tfrac12S^2+\|u\|^2 .
\]
By Lemma~\ref{tv:lem:half}, $\|u\|^2\ge\frac12S^2$; with (U2) and Lemma~\ref{tq:lem:M}(2),
\[
 \|T\|^2\ge\frac{k^2}2a+S^2=\mathcal M(Y)=\|u_0\|^2=\|d_*u_0\|^2.
\]
By Lemma~\ref{rp:lem:inner}(3), \eqref{tn:eq:mono}, Lemma~\ref{tu:lem:center}(4) (setting of \S\ref{ap:ss:plane}) and Proposition~\ref{tx:prop:image}(2),
\[
 \langle d_*u_0,T\rangle\ge\langle d_*u_0,d_*b\rangle+\langle d_*u_0,P\rangle\ge\langle u_0,b\rangle+\|P\|^2=\|b\|^2+\|P\|^2=\|T\|^2 .
\]
By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(d_*u_0,T)^2=\|d_*u_0\|^2+\|T\|^2-2\langle d_*u_0,T\rangle\le\|d_*u_0\|^2-\|T\|^2\le0$. So $d_*u_0=T$, all inequalities are equalities, $\|u\|^2=\frac12S^2$ and $\langle d_*u_0,d_*b\rangle=\langle u_0,b\rangle$; $S^2=\mathcal E_m(l)$ by Proposition~\ref{tx:prop:image}(1).

(3) By Lemma~\ref{ap:lem:ident}(1), $u_0\in\mathcal S(Y)$; as $Y$ is split by $Y$ (Lemma~\ref{te:lem:split}(1)), Lemma~\ref{tf:lem:mid}(3) for $X=Z=Y$ shows that $(V_Y,V'_Y)$ is opposite and $u_0$ is split by it. By (X4), $\langle y'_0,y'_1\rangle=0=\langle H^l_0,H^l_1\rangle$ \eqref{tz:eq:calc}, so $d_*V'_Y=H^l_0\boxplus H^l_1$ by Lemma~\ref{tn:lem:pair}(2), likewise $d_*V_Y=F^l_0\boxplus F^l_1$, and this pair is opposite (Lemma~\ref{tf:lem:mid}(3) for $X'^l$).

By Lemma~\ref{tn:lem:opp}, $\langle d_*u_0,d_*V'_Y\rangle=\langle u_0,V'_Y\rangle$; with \eqref{tm:eq:scal} and Lemma~\ref{tn:lem:pair}(2), $d_*\sigma_U=d_*u_0\boxplus\lambda\cdot d_*V'_Y$. By Lemma~\ref{ap:lem:ident}(1),(3), $b$ and $u$ are split by $(y_0,y'_0)$ and $b=u\boxplus\lambda\cdot y_0$; Lemma~\ref{tn:lem:opp} for the opposite pair $(y_0,y'_0)$, whose image $(F^l_0,H^l_0)$ is opposite, gives $\langle d_*b,d_*(\lambda\cdot y'_0)\rangle=\langle b,\lambda\cdot y'_0\rangle$ and $\langle d_*u,d_*(\lambda\cdot y_0)\rangle=\langle u,\lambda\cdot y_0\rangle$, and Lemma~\ref{tn:lem:pair}(2) with \eqref{tm:eq:scal} gives the last two identities.
\end{proof}

\emph{Signed weights.} For a square $\sigma$ as above, $l>0$ and $c=r_l$, put $a=\lambda l-c$ and $a_\pm=\max(\pm a,0)$. As $r_l$ is a weight function with $0\le r_l<pl$ (Lemma~\ref{sp:lem:round}(1),(2)), $a_+,a_-$ and $R=\lambda l-a_-$ are weight functions, with $a_+a_-=0$, $R\ge\lambda l-(p-\lambda)l=l$ and $a_++R=a+\lambda l=kl-c$. Put
\begin{equation}\label{tz:eq:D}
 A=F^{a_+}_0,\quad A'=H^{a_+}_0,\quad B=F^{a_-}_0,\quad B'=H^{a_-}_0,\qquad z_a=A\boxplus B' .
\end{equation}

\begin{proposition}[The image of the center]\label{tz:prop:image}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$, $l$ regular for $m$, $c=r_l$, and $z_a$ as in \eqref{tz:eq:D}.
\begin{enumerate}
\item $z_a$ is split by $(V_{l\cdot X'},V'_{l\cdot X'})$, and $\|z_a\|^2=\langle a,a\rangle_m=\frac12\mathcal E_m(l)$.
\item Let $\mathcal T,\mathcal T',i,i',d_E,U,U^\vee$ be as in Proposition~\ref{tx:inp:wtest} for $(d,l\cdot X,l\cdot X',z_a)$, $b=b_U$, $u=u_U$. Then $E=(i,i',d_E)$ is an extension of $\sigma$ and
\[
 (d_E)_*u=i'_*z_a,\qquad(d_E)_*b=i'_*X'^{kl-c}_F(e_0).
\]
\item There are an extension $E=(i,i',d_E)$ of $\sigma$ and a plane family $V$ for $(l\cdot i_*X)^\vee$ on $\mathcal T^\tau$ with $(d_E)_*b_V=i'_*X'^{kl-c}_H(e^*_0)$. Here $E$ and $V$ can be taken as follows: with $z^\vee_a$ the point \eqref{tz:eq:D} of the square $\sigma^\vee$ (Lemma~\ref{tz:lem:wdual}(3)) and $d$ regarded as a map $\mathcal M^\tau\rightsquigarrow\mathcal M'^\tau$, the data $\mathcal T^\tau,\mathcal T'^\tau,i,i',d_E,V$ are the data $\mathcal T,\mathcal T',i,i',d_E,U$ of Proposition~\ref{tx:inp:wtest} for $(d,l\cdot X^\vee,l\cdot X'^\vee,z^\vee_a)$.

In particular Proposition~\ref{ty:prop:bsplit} applies to $\sigma^\vee$, $z^\vee_a$, $i$, $i'$, $d_E$ and $V$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By \eqref{tz:eq:calc} for $\beta=l$, $A$ and $B'$ are split by $(F^l_0,H^l_0)$ and $(F^l_1,H^l_1)$, and so is $z_a$ (Lemma~\ref{gm:lem:split}(3)); as $F^l_j=l\cdot X'_F(e_j)$, $H^l_j=l\cdot X'_H(e^*_j)$ ($j=0,1$; Step~0 of the proof of Proposition~\ref{tp:prop:lower}), $z_a\in\mathcal S(l\cdot X')$, and Lemma~\ref{tf:lem:mid}(3) for $X=Z=l\cdot X'$ gives the splitting.

By Lemma~\ref{rp:lem:inner}(3), \eqref{tz:eq:calc} and $a_+a_-=0$, $\|z_a\|^2=\langle a_+,a_+\rangle_m+\langle a_-,a_-\rangle_m-2\langle a_+,a_-\rangle_m=\langle a,a\rangle_m$, and $\mathcal E_m(l)=\int2(\lambda l-r_l)^2\,dm=2\langle a,a\rangle_m$.

(2) By \eqref{tm:eq:scal}, $d$ carries $l\cdot X$ to $l\cdot X'$, so Proposition~\ref{tx:inp:wtest} applies, and $E$ is an extension of $\sigma$ (Definition~\ref{tm:def:square}(3)); $Y=l\cdot i_*X$ by Lemma~\ref{tm:lem:push}(2). As $i'_*$ commutes with $\boxplus$ (Lemma~\ref{mp:lem:interp}(1)), $i'_*z_a$ is the point \eqref{tz:eq:D} for the weight family $(i'_*X'^\gamma,m)$.

Replacing $\sigma$ by $\sigma_E$ (Lemma~\ref{tm:lem:push}(1)), we write $d,\mathcal M,X,X',z_a$ for $d_E,\mathcal T,i_*X,i'_*X',i'_*z_a$; then $U$ is a plane family for $Y=l\cdot X$, $U^\vee$ one for $Y^\vee$, and (T3) reads $\langle d_*(\pi\cdot\sigma_{U^\vee}),z_a\rangle\le\langle d_*\sigma_U,z_a\rangle$. Put
\[
 z=z_a,\qquad u_0=U(e_0),\qquad P=F^c_1,\qquad n_j=F^l_j,\qquad n'_j=H^l_j.
\]

\emph{Splittings.} By \eqref{tz:eq:calc} and Lemma~\ref{gm:lem:split}(3), the points $z$, $P$, $n'_0$, $n'_1$ are split by each of the opposite pairs $(n_0,n'_0)$, $(n_1,n'_1)$, $(P,H^c_1)$ (for $z$ through its summands $A,B'$), and so is $d_*b$: for $(n_1,n'_1)=(F^l_1,H^l_1)$ and $(P,H^c_1)$ by Lemma~\ref{tz:lem:tail} ($j=1$, $\delta=l,c$); for $(n_0,n'_0)$ by Lemma~\ref{tn:lem:opp}, as $b$ is split by the opposite pair $(y_0,y'_0)$ (Lemma~\ref{ap:lem:ident}(1)) and $(d_*y_0,d_*y'_0)=(n_0,n'_0)$ is opposite (Step~0 of the proof of Proposition~\ref{tp:prop:lower}, \eqref{tz:eq:calc}).

By Lemma~\ref{tu:lem:rules}(1) the same holds with the pairs scaled by $\lambda$. By Lemma~\ref{gm:lem:split}(3) and \eqref{tz:eq:calc}, for $q\in\{n'_1,P\}$ (members of the pairs $(n'_1,n_1)$, $(P,H^c_1)$ by which $A,B'$ are split),
\begin{equation}\label{tz:eq:zero}
 \langle z,q\rangle=\langle q,A\rangle+\langle q,B'\rangle=0 .
\end{equation}

\emph{Upper side.} By Proposition~\ref{tz:prop:center}(1),(3) and $\lambda\cdot(n'_0\boxplus n'_1)=\lambda\cdot n'_0\boxplus\lambda\cdot n'_1$ (proof of Lemma~\ref{td:lem:scale}), and by Lemma~\ref{gm:lem:assoc} for the pair $(\lambda\cdot n'_1,\lambda\cdot n_1)$,
\[
 d_*\sigma_U=(d_*b\boxplus P)\boxplus(\lambda\cdot n'_0\boxplus\lambda\cdot n'_1)=\bigl((d_*b\boxplus P)\boxplus\lambda\cdot n'_0\bigr)\boxplus\lambda\cdot n'_1 .
\]
Lemma~\ref{tf:lem:bil}(1), applied successively for the pairs $(\lambda\cdot n'_1,\lambda\cdot n_1)$, $(\lambda\cdot n'_0,\lambda\cdot n_0)$, $(P,H^c_1)$ (all points involved are split by the respective pair), Lemma~\ref{rp:lem:inner}(1) and \eqref{tz:eq:zero} give
\[
 \langle z,d_*\sigma_U\rangle=\langle z,d_*b\rangle+\langle z,P\rangle+\lambda\langle z,n'_0\rangle+\lambda\langle z,n'_1\rangle=\langle z,d_*b\rangle+\lambda\langle z,n'_0\rangle ,
\]
and by Proposition~\ref{tz:prop:center}(3) and Lemma~\ref{tf:lem:bil}(1) for $(\lambda\cdot n'_0,\lambda\cdot n_0)$, the right side is $\langle z,d_*u\rangle$.

\emph{Lower side.} By Lemma~\ref{tz:lem:wdual}(3), $\sigma^\vee$ is a square and $E$ an extension of it; in the present notation $(d,X^\vee,X'^\vee,((X'^\gamma)^\vee,m))$ is a square, $l$ is regular for $m$, $Y^\vee=l\cdot X^\vee$, and $U^\vee$ is a plane family for it on $\mathcal M^\tau$, with $V'_{Y^\vee}=V_Y$ (Lemma~\ref{ty:lem:dual}(1)).

The points $F^\alpha_j,H^\alpha_j$ of the dual weight family are $H^\alpha_j,F^\alpha_j$. Proposition~\ref{tz:prop:center}(1),(3) and Lemma~\ref{tz:lem:tail} for the dual square give, with $b^\vee=b_{U^\vee}$,
\[
 d_*\sigma_{U^\vee}=\bigl(d_*b^\vee\boxplus H^c_1\bigr)\boxplus\lambda\cdot(n_0\boxplus n_1),\qquad\langle d_*b^\vee,F^\alpha_1\rangle=\langle d_*b^\vee,H^\alpha_1\rangle=0\quad(\alpha\ \text{a weight function}).
\]
Let $\pi=g_{(0\,1)}$, acting on $\mathcal M$ and $\mathcal M'$ by the original actions; it commutes with $\boxplus$ and $t\cdot$, preserves pairings, $\pi^2=1$, $d_*(\pi\cdot x)=\pi\cdot d_*x$ \eqref{tn:eq:equi}, and by \eqref{tf:eq:perm} it exchanges $F^\alpha_0,F^\alpha_1$ and $H^\alpha_0,H^\alpha_1$. Hence
\[
 d_*(\pi\cdot\sigma_{U^\vee})=\bigl(\pi\cdot d_*b^\vee\boxplus H^c_0\bigr)\boxplus\lambda\cdot(n_1\boxplus n_0),\qquad\pi\cdot z=F^{a_+}_1\boxplus H^{a_-}_1 .
\]
By Lemma~\ref{rp:lem:inner}(1),(3) (superadditivity, three times),
\[
 \langle z,d_*(\pi\cdot\sigma_{U^\vee})\rangle\ge\langle\pi\cdot z,d_*b^\vee\rangle+\langle z,H^c_0\rangle+\lambda\langle z,n_1\rangle+\lambda\langle z,n_0\rangle .
\]
By superadditivity and the dual pairings, $\langle\pi\cdot z,d_*b^\vee\rangle\ge\langle F^{a_+}_1,d_*b^\vee\rangle+\langle H^{a_-}_1,d_*b^\vee\rangle=0$. By Lemma~\ref{gm:lem:split}(3) for the pairs $(n_1,n'_1)$, $(H^c_0,F^c_0)$, $(n_0,n'_0)$, by which $A,B'$ are split, and \eqref{tz:eq:calc},
\begin{gather*}
 \langle z,n_1\rangle=0,\qquad\langle z,H^c_0\rangle=-\langle c,a_+\rangle_m+\langle c,a_-\rangle_m=-\langle c,a\rangle_m,\\
 \langle z,n_0\rangle=\langle l,a_+\rangle_m-\langle l,a_-\rangle_m=\langle l,a\rangle_m .
\end{gather*}
So $\langle z,d_*(\pi\cdot\sigma_{U^\vee})\rangle\ge\langle\lambda l-c,a\rangle_m=\langle a,a\rangle_m=\|z\|^2$ by (1).

\emph{Conclusion.} By (T3) and the two sides, $\|z\|^2\le\langle z,d_*u\rangle$. By \eqref{tn:eq:mono}, Proposition~\ref{tz:prop:center}(2) and (1), $\|d_*u\|^2=\|u\|^2=\frac12\mathcal E_m(l)=\|z\|^2$; by Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(d_*u,z)^2=\|d_*u\|^2+\|z\|^2-2\langle z,d_*u\rangle\le0$, so $d_*u=z$.

By Proposition~\ref{tz:prop:center}(3), $d_*b=(A\boxplus B')\boxplus\lambda\cdot n_0$, and $\lambda\cdot n_0=F^{\lambda l}_0=B\boxplus F^R_0$ by (W2), (W1) ($\lambda l=a_-+R$). The points $A$, $F^R_0$ are split by $(B,B')$ \eqref{tz:eq:calc}; by Lemma~\ref{rp:lem:inner}(2), Lemma~\ref{gm:lem:assoc} for the pairs $(B,B')$ and $(B',B)$, and Lemma~\ref{gm:lem:split}(4),
\[
 (A\boxplus B')\boxplus(F^R_0\boxplus B)=\bigl((A\boxplus B')\boxplus F^R_0\bigr)\boxplus B=\bigl((F^R_0\boxplus A)\boxplus B'\bigr)\boxplus B=F^R_0\boxplus A=F^{kl-c}_0 ,
\]
the last step by (W1) and $a_++R=kl-c$.

(3) By Lemma~\ref{tz:lem:wdual}(3), $\sigma^\vee=(d,X^\vee,X'^\vee,((X'^\gamma)^\vee,m))$ is a square with measure $m$. Apply (2) to $\sigma^\vee$: it gives an extension $E$ of $\sigma^\vee$, i.e.\ equivariant morphisms $i:\mathcal M^\tau\to\mathcal T_1$, $i':\mathcal M'^\tau\to\mathcal T'_1$ and $d_E$, and a plane family $V$ for $l\cdot i_*(X^\vee)$ with
\[
 (d_E)_*b_V=i'_*(X'^{kl-c})^\vee_F(e_0)=i'_*X'^{kl-c}_H(e^*_0).
\]

By \eqref{ty:eq:tau} and the symmetry of $\beta$,
\[
 \beta(\tau(\tau(g))u,v)=\beta(u,\tau(g^{-1})v)=\beta(v,gu)=\beta(gu,v),
\]
so $\tau\circ\tau=\mathrm{id}$; with $\mathcal T=\mathcal T_1^\tau$, $\mathcal T'=\mathcal T'^\tau_1$ we have $\mathcal T^\tau=\mathcal T_1$, $\mathcal M=(\mathcal M^\tau)^\tau$, and $E$ is an extension of $\sigma$ by Lemma~\ref{ty:lem:dual}(2), and $l\cdot i_*(X^\vee)=(l\cdot i_*X)^\vee$.

By the statement of (2) for $\sigma^\vee$, $\mathcal T_1,\mathcal T'_1,i,i',d_E,V$ are as in Proposition~\ref{tx:inp:wtest} for $(d,l\cdot X^\vee,l\cdot X'^\vee,z^\vee_a)$; as $\sigma^\vee$ is a square, $l$ is regular for $m$ and $z^\vee_a$ is split by $(V_{l\cdot X'^\vee},V'_{l\cdot X'^\vee})$ by (1) for $\sigma^\vee$, the hypotheses of Proposition~\ref{ty:prop:bsplit} hold.
\end{proof}

By Proposition~\ref{tz:prop:image}(2),(3), $(d_E)_*b_U=X'^{kl-c}_{E,F}(e_0)$ and, in the setting of Proposition~\ref{tz:prop:image}(3), $(d_E)_*b_V=X'^{kl-c}_{E,H}(e^*_0)$: the images of the two centers form the opposite pair of the weight family at the weight $kl-c$; these are the identities \cite[(622)]{abcQ} and the identity $db'=D_0(-a-\lambda l)$ of \cite[\S60.1]{abcQ} for the respective plane families.

The construction of \cite[\S\S60.1, 60.2]{abcQ} realizes both plane families in one extension, grades relative to the resulting opposite pair of centers, and matches the line and the dual line; it is carried out in \S\ref{ub:sss:step}.


\subsection{Grading relative to an opposite pair}\label{ua:sss:rgrade}
We construct, for a weak equivariant map $d$ and two fixed points $b,b'$ whose images are opposite, a weak equivariant map $C$ into an ultrapower which moves every point into a point split by $(b,b')$, fixes the points already split by $(b,b')$ and commutes with $d$ on the points whose pairing with $b$ is preserved and whose images are split by $(d_*b,d_*b')$ (Proposition~\ref{ua:prop:rgrade}); this is \cite[Lemma~60.1]{abcQ} (over $\Q$), and in contrast with Proposition~\ref{tt:prop:grade} the graded pieces are placed inside the given space, in the bands cut out by $b'$.

We then realize the plane family of $l\cdot X$ and a plane family of the dual system in one extension and form the family $Q$ of \cite[\S60.1, (624)]{abcQ} (Proposition~\ref{ua:prop:pair}). We use the steps of opposite pairs (Lemma~\ref{ua:lem:opp}), functions of a point (Lemma~\ref{ua:lem:fun}) and the bands of a finite set of cuts (Lemma~\ref{ua:lem:band}).

We use Definitions~\ref{td:def:weak}, \ref{fr:def:comp}, \ref{tm:def:square}, \ref{tq:def:plane}, the points $\mathbb 1_S$ and splitting of \S\ref{gm:sss:model}, the setting and the points $V^\Gamma=f_\Gamma(V)$ of \S\ref{lx:sss:grade} with \eqref{lx:eq:VG}, Lemmas~\ref{c0:lem:lambda}, \ref{rp:lem:coupling}, \ref{rp:lem:metric}(5), \ref{rp:lem:inner}, \ref{cm:lem:sumlaw}(1), \ref{gm:lem:split}, \ref{mp:lem:interp}, \ref{td:lem:weak}, \ref{lx:lem:ultra}, \ref{lx:lem:upt}, \ref{tt:lem:upair}, \ref{tn:lem:pair}, \ref{tm:lem:push}, \ref{tq:lem:shift}(1), \ref{tr:lem:center}, \ref{ty:lem:dual}, \eqref{tn:eq:mono}, \eqref{tn:eq:equi}, \eqref{tz:eq:calc}, Propositions~\ref{tz:prop:center}, \ref{tz:prop:image} and the proof of Proposition~\ref{tm:inp:limit}.

A filtered space is $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over $K$ with lattice $\mathfrak L=\mathcal D(\{1\})$; the elements of $\mathcal D(\iota)$ are $K$-subspaces of $W^\iota$, and for subspaces $A\subseteq C$ and $B$ we use the modular law $C\cap(A+B)=A+(C\cap B)$. For $P\in\mathfrak L$, $P^\iota\in\mathcal D(\iota)$ is its $\iota$-th power (\S\ref{lx:sss:grade}); $(P+P')^\iota=P^\iota+P'^\iota$, $(P\cap P')^\iota=P^\iota\cap P'^\iota$, $tP^\iota\subseteq P^\kappa$ for $t\in K^{\kappa\times\iota}$. For a point $n$ let $A_n=\{a\in\R:\operatorname{law}(n)(\{a\})>0\}$, a countable set.

\begin{lemma}[Opposite pairs]\label{ua:lem:opp}
Let $(n,n')$ be an opposite pair of points of a filtered space $\mathcal M$.
\begin{enumerate}
\item $\nu_{n,n'}$ is the image of $\operatorname{law}(n)$ under $u\mapsto(u,-u)$, and $\operatorname{law}(n')$ is the image of $\operatorname{law}(n)$ under $u\mapsto-u$; in particular $A_{n'}=-A_n$.
\item For $a\in\R\smallsetminus A_n$: $n_{\ge a}\cap n'_{\ge-a}=0$ and $n_{\ge a}+n'_{\ge-a}=W$.
\item If $a\in\R\smallsetminus A_n$ and $S\in\mathfrak L$ is split by $(n,n')$, then $S=(S\cap n_{\ge a})+(S\cap n'_{\ge-a})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{cm:lem:sumlaw}(1), $\delta_0=\operatorname{law}(0)=\operatorname{law}(n\boxplus n')$ is the image of $\nu_{n,n'}$ under $(u,v)\mapsto u+v$; so $\nu_{n,n'}(\{u+v\ne0\})=0$, and $\nu_{n,n'}$, whose first marginal is $\operatorname{law}(n)$ (Lemma~\ref{rp:lem:coupling}), is the stated image. Its second marginal is $\operatorname{law}(n')$.

(2) By (1), \eqref{rp:eq:coupling} and $\lambda(W)=1$,
\[
 \lambda(n_{\ge a}\cap n'_{\ge-a})=\operatorname{law}(n)(\{a\})=0,\qquad\lambda(n_{\ge a})+\lambda(n'_{\ge-a})=\operatorname{law}(n)([a,\infty))+\operatorname{law}(n)((-\infty,a])=1 .
\]
By Lemma~\ref{c0:lem:lambda}(2),(3), $n_{\ge a}\cap n'_{\ge-a}=0$ and $\lambda(n_{\ge a}+n'_{\ge-a})=1$, so $n_{\ge a}+n'_{\ge-a}=W$.

(3) The steps of $\mathbb 1_S$ are $W$, $S$, $0$; so $\nu_{\mathbb 1_S,n}$ lives on $\{0,1\}\times\R$ with
\[
 \nu_{\mathbb 1_S,n}(\{1\}\times[c,\infty))=\lambda(S\cap n_{\ge c}).
\]
Let $\rho,\rho'$ be the measures on $\R$ of mass $\lambda(S)$ with $\rho([c,\infty))=\lambda(S\cap n_{\ge c})$, $\rho'([c,\infty))=\lambda(S\cap n'_{\ge c})$, and $\sigma$ the image of $\rho'$ under $v\mapsto-v$. By Lemma~\ref{rp:lem:metric}(5), $\langle\mathbb 1_S,n\rangle=\int v\,d\rho$ and $\langle\mathbb 1_S,n'\rangle=-\int v\,d\sigma$. Put
\[
 h(a)=\rho([a,\infty))+\sigma((-\infty,a])-\lambda(S)=\lambda(S\cap n_{\ge a})+\lambda(S\cap n'_{\ge-a})-\lambda(S).
\]
As $\sigma([a,\infty))=\lambda(S)-\sigma((-\infty,a])$ for $a$ outside the countable set of atoms of $\sigma$, and $\int v\,d\mu=\int_0^\infty\mu([a,\infty))\,da-\int_{-\infty}^0(\mu(\R)-\mu([a,\infty)))\,da$ for $\mu=\rho,\sigma$,
\[
 0=\langle\mathbb 1_S,n\rangle+\langle\mathbb 1_S,n'\rangle=\int_\R\bigl(\rho([a,\infty))-\sigma([a,\infty))\bigr)\,da=\int_\R h(a)\,da .
\]
For $a\notin A_n$, by modularity and (2),
\[
 h(a)=\lambda\bigl((S\cap n_{\ge a})+(S\cap n'_{\ge-a})\bigr)-\lambda(S)+\lambda(S\cap n_{\ge a}\cap n'_{\ge-a})\le0.
\]
Hence $h=0$ almost everywhere. Let $a\in\R$ and $a_j\downarrow a$ with $h(a_j)=0$; as $\rho([a_j,\infty))\to\rho((a,\infty))$ and $\sigma((-\infty,a_j])\to\sigma((-\infty,a])$, $\rho((a,\infty))+\sigma((-\infty,a])=\lambda(S)$, so $h(a)\ge0$.

For $a\notin A_n$ therefore $h(a)=0$, i.e.\ $\lambda((S\cap n_{\ge a})+(S\cap n'_{\ge-a}))=\lambda(S)$, and Lemma~\ref{c0:lem:lambda}(3) gives (3).
\end{proof}

\begin{lemma}[Functions of a point]\label{ua:lem:fun}
Let $v,w$ be points of a filtered space and $h:\R\to\R$ nondecreasing such that for every $s\in\R$ there is $\theta(s)\in[-\infty,\infty]$ with $\{h\ge s\}=[\theta(s),\infty)\cap\R$ and $w_{\ge s}=v_{\ge\theta(s)}$ ($v_{\ge-\infty}=W$, $v_{\ge\infty}=0$). Then for every point $y$, $\nu_{y,w}$ is the image of $\nu_{y,v}$ under $(u,t)\mapsto(u,h(t))$, and
\[
 \operatorname{dist}(v,w)^2=\int(t-h(t))^2\,d\operatorname{law}(v),\qquad\bigl|\langle y,w\rangle-\langle y,v\rangle\bigr|\le\|y\|\operatorname{dist}(v,w).
\]
\end{lemma}

\begin{proof}
By \eqref{rp:eq:coupling}, $\lambda(y_{\ge a}\cap w_{\ge s})=\lambda(y_{\ge a}\cap v_{\ge\theta(s)})=\nu_{y,v}(\{u\ge a,\ h(t)\ge s\})$ (also for $\theta(s)=\pm\infty$); uniqueness in Lemma~\ref{rp:lem:coupling} gives the first assertion. For $y=v$, $\nu_{v,v}$ is the image of $\operatorname{law}(v)$ under $t\mapsto(t,t)$, so $\nu_{v,w}$ is the image of $\operatorname{law}(v)$ under $t\mapsto(t,h(t))$, and Lemma~\ref{rp:lem:metric}(5) gives
\[
 \operatorname{dist}(v,w)^2=\int(t^2+h(t)^2-2th(t))\,d\operatorname{law}(v).
\]

Finally $\langle y,w\rangle-\langle y,v\rangle=\int u(h(t)-t)\,d\nu_{y,v}$, and the Cauchy--Schwarz inequality with the marginals $\operatorname{law}(y)$, $\operatorname{law}(v)$ gives the bound.
\end{proof}

\emph{Bands.} Let $(b,b')$ be an opposite pair of points of a filtered space $\mathcal N$ and $\Gamma=\{a_1<\dots<a_r\}\subseteq\R\smallsetminus A_b$, $r\ge1$, with $a_0=-\infty$, $a_{r+1}=\infty$, $U_k$, $c_k$, $f_\Gamma$ and $j(s)=\min\{k\le r:c_k\ge s\}$ as in \S\ref{lx:sss:grade} for $V=b$, and
\begin{gather*}
 U'_0=0,\quad U'_k=b'_{\ge-a_k}\ (1\le k\le r),\quad U'_{r+1}=W,\qquad E_k=U_k\cap U'_{k+1}\ (0\le k\le r),\\ m_k=\operatorname{law}(b)([a_k,a_{k+1})).
\end{gather*}
For finite $\iota$ and $S\in\mathcal D(\iota)$ put
\[
 P_k(S)=\bigl((S\cap U^\iota_k)+U^\iota_{k+1}\bigr)\cap E^\iota_k,\qquad C_\Gamma(S)=\sum_{k=0}^rP_k(S),
\]
let $\beta_\Gamma=f_\Gamma(b)$ (steps $\beta_{\Gamma,\ge s}=U_{j(s)}$, \S\ref{lx:sss:grade}) and let $\beta'_\Gamma$ have the steps $\beta'_{\Gamma,\ge s}=\sum_{k:\,c_k\le-s}E_k$.

\begin{lemma}[Bands]\label{ua:lem:band}
In this setting:
\begin{enumerate}
\item $W^\iota$ is the internal direct sum of $E^\iota_0,\dots,E^\iota_r$, with $U^\iota_k=\bigoplus_{j\ge k}E^\iota_j$, $U'^\iota_k=\bigoplus_{j<k}E^\iota_j$ and $\lambda(E_k)=m_k$. In particular, for subspaces $Q_k\subseteq E^\iota_k$ and $I\subseteq\{0,\dots,r\}$, $(\bigoplus_kQ_k)\cap\bigoplus_{k\in I}E^\iota_k=\bigoplus_{k\in I}Q_k$ and $\lambda(\bigoplus_kQ_k)=\sum_k\lambda(Q_k)$.
\item $C_\Gamma$ is a comparison map $\mathcal N\to\mathcal N$; $C_\Gamma(S)=\bigoplus_kP_k(S)$, $\lambda(P_k(S))=\lambda(S\cap U^\iota_k)-\lambda(S\cap U^\iota_{k+1})$ and $C_\Gamma(S)\cap U^\iota_k=\bigoplus_{j\ge k}P_j(S)$. If $\phi$ is an automorphism of $\mathcal N$ preserving normalized length with $\phi_*b=b$, $\phi_*b'=b'$, then $C_\Gamma(\phi S)=\phi\,C_\Gamma(S)$.
\item If $S\in\mathfrak L$ is split by $(b,b')$, then $C_\Gamma(S)=S$.
\item $\beta'_\Gamma$ is a step-finite point, $\beta_\Gamma\boxplus\beta'_\Gamma=0$, and for every point $x$ of $\mathcal N$, $C_{\Gamma*}x$ is split by $(\beta_\Gamma,\beta'_\Gamma)$ and $\langle C_{\Gamma*}x,\beta_\Gamma\rangle=\langle x,\beta_\Gamma\rangle$.
\item $\operatorname{dist}(b',\beta'_\Gamma)=\operatorname{dist}(b,\beta_\Gamma)$, and for every point $y$, $|\langle y,b\rangle-\langle y,\beta_\Gamma\rangle|\le\|y\|\operatorname{dist}(b,\beta_\Gamma)$ and $|\langle y,b'\rangle-\langle y,\beta'_\Gamma\rangle|\le\|y\|\operatorname{dist}(b,\beta_\Gamma)$.
\item Let $d:\mathcal N\rightsquigarrow\mathcal N'$ be a weak equivariant map of $G_p$-spaces with $(d_*b,d_*b')$ opposite, and $C'_\Gamma$ the map formed as above for $(\mathcal N',d_*b,d_*b')$ (note $A_{d_*b}=A_b$ by Lemma~\ref{td:lem:weak}). If $x$ is a point of $\mathcal N$ with $\langle d_*x,d_*b\rangle=\langle x,b\rangle$, then $d(C_\Gamma(x_{\ge a}))=C'_\Gamma(d(x_{\ge a}))$ for all $a\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{ua:lem:opp}(2) ($a_k\notin A_b$), $U_k\cap U'_k=0$ and $U_k+U'_k=W$ for $1\le k\le r$, and for $k=0,r+1$ since $U_0=U'_{r+1}=W$ and $U'_0=U_{r+1}=0$. As $U_{k+1}\subseteq U_k$ and $U'_k\subseteq U'_{k+1}$, the modular law gives
\[
 U_k=U_k\cap(U_{k+1}+U'_{k+1})=U_{k+1}+E_k,\qquad U'_{k+1}=U'_{k+1}\cap(U_k+U'_k)=U'_k+E_k,
\]
with $U_{k+1}\cap E_k\subseteq U_{k+1}\cap U'_{k+1}=0$ and $U'_k\cap E_k\subseteq U'_k\cap U_k=0$. By induction, $U_k=\bigoplus_{j\ge k}E_j$, $U'_k=\bigoplus_{j<k}E_j$ and $W=U_0=\bigoplus_jE_j$; taking $\iota$-th powers gives the same for $E^\iota_j$. By modularity, $\lambda(E_k)=\lambda(U_k)-\lambda(U_{k+1})=m_k$.

The last assertions are linear algebra in the direct sum (an element of $\bigoplus_kQ_k$ lies in $\bigoplus_{k\in I}E^\iota_k$ if and only if its components outside $I$ vanish) and modularity of $\lambda$ with induction on the number of summands.

(2) Put $T_k=(S\cap U^\iota_k)+U^\iota_{k+1}$. As $U^\iota_{k+1}\subseteq T_k\subseteq U^\iota_k=U^\iota_{k+1}\oplus E^\iota_k$, the modular law gives $T_k=U^\iota_{k+1}\oplus P_k(S)$, so by modularity and $(S\cap U^\iota_k)\cap U^\iota_{k+1}=S\cap U^\iota_{k+1}$,
\[
 \lambda(P_k(S))=\lambda(T_k)-\lambda(U^\iota_{k+1})=\lambda(S\cap U^\iota_k)-\lambda(S\cap U^\iota_{k+1}).
\]
As $P_k(S)\subseteq E^\iota_k$, (1) gives
\[
 \begin{gathered}
 C_\Gamma(S)=\bigoplus_kP_k(S),\qquad C_\Gamma(S)\cap U^\iota_k=\bigoplus_{j\ge k}P_j(S),\\
 \lambda(C_\Gamma(S))=\sum_k\lambda(P_k(S))=\lambda(S\cap W^\iota)-\lambda(S\cap0)=\lambda(S).
 \end{gathered}
\]
$C_\Gamma$ is monotone, and $C_\Gamma(W^\iota)=\bigoplus_kE^\iota_k=W^\iota$. As all operations are computed coordinatewise on powers, $P_k(A\times B)=P_k(A)\times P_k(B)$ and $C_\Gamma(A\times B)=C_\Gamma(A)\times C_\Gamma(B)$.

For $t\in K^{\kappa\times\iota}$, $t((A\cap U^\iota_k)+U^\iota_{k+1})\subseteq(tA\cap U^\kappa_k)+U^\kappa_{k+1}$ and $tE^\iota_k\subseteq E^\kappa_k$, so $tP_k(A)\subseteq P_k(tA)$ and $t\,C_\Gamma(A)\subseteq C_\Gamma(tA)$; with $B\in\mathcal D(\kappa)$, $t\,C_\Gamma(t^{-1}B)\subseteq C_\Gamma(tt^{-1}B)\subseteq C_\Gamma(B)$, i.e.\ $C_\Gamma(t^{-1}B)\subseteq t^{-1}C_\Gamma(B)$.

So $C_\Gamma$ is a comparison map. If $\phi_*b=b$ and $\phi_*b'=b'$, then $\phi$ fixes the steps of $b,b'$, hence $U_k$, $U'_k$, $E_k$ and their powers (proof of Lemma~\ref{lx:lem:gr}(3)), and commutes with $\cap$ and $+$; so $C_\Gamma(\phi S)=\phi\,C_\Gamma(S)$.

(3) Let $0\le k\le r$. By Lemma~\ref{ua:lem:opp}(3) for $a=a_{k+1}$ if $k<r$ (if $k=r$, since $U_{r+1}=0$ and $U'_{r+1}=W$), $S=(S\cap U_{k+1})+(S\cap U'_{k+1})$; by the modular law, $S\cap U_k=(S\cap U_{k+1})+(S\cap E_k)$. Hence $T_k=(S\cap E_k)+U_{k+1}$ and, by the modular law and $U_{k+1}\cap E_k=0$, $P_k(S)=S\cap E_k\subseteq S$. So $C_\Gamma(S)\subseteq S$, and $\lambda(C_\Gamma(S))=\lambda(S)$ gives equality (Lemma~\ref{c0:lem:lambda}(3)).

(4) As $c$ is increasing, $\beta_{\Gamma,\ge s}=\bigoplus_{k:\,c_k\ge s}E_k$ by (1), and $s\mapsto\beta'_{\Gamma,\ge s}=\bigoplus_{k:\,c_k\le-s}E_k$ is decreasing, left continuous, equal to $W$ for $s\le-c_r$ and to $0$ for $s>-c_0$, with finitely many values; so $\beta'_\Gamma$ is a step-finite point.

By (1), $\lambda(\beta_{\Gamma,\ge s}\cap\beta'_{\Gamma,\ge t})=\sum_{k:\,s\le c_k\le-t}m_k$, so $\nu_{\beta_\Gamma,\beta'_\Gamma}=\sum_km_k\delta_{(c_k,-c_k)}$ (Lemma~\ref{rp:lem:coupling}) and $\operatorname{law}(\beta_\Gamma\boxplus\beta'_\Gamma)=\delta_0$ (Lemma~\ref{cm:lem:sumlaw}(1)); the steps of $\beta_\Gamma\boxplus\beta'_\Gamma$ then have normalized length $[s\le0]$, so they are $W$ ($s\le0$) and $0$ ($s>0$) by Lemma~\ref{c0:lem:lambda}(3), i.e.\ $\beta_\Gamma\boxplus\beta'_\Gamma=0$.

Let
\[
 S\in\mathfrak L,\qquad R=C_\Gamma(S)=\bigoplus_kP_k,\qquad P_k=P_k(S).
\]
By (1), $R\cap\beta_{\Gamma,\ge s}=\bigoplus_{c_k\ge s}P_k$ and $R\cap\beta'_{\Gamma,\ge s}=\bigoplus_{c_k\le-s}P_k$; as in the proof of Lemma~\ref{ua:lem:opp}(3), Lemma~\ref{rp:lem:metric}(5) gives
\[
 \langle\mathbb 1_R,\beta_\Gamma\rangle+\langle\mathbb 1_R,\beta'_\Gamma\rangle=\sum_kc_k\lambda(P_k)-\sum_kc_k\lambda(P_k)=0,
\]
so $R$ is split by $(\beta_\Gamma,\beta'_\Gamma)$. The steps of the point $C_{\Gamma*}x$ (Definition~\ref{fr:def:comp}) are $C_\Gamma(x_{\ge a})$; so it is split. By (2), $\lambda(C_\Gamma(x_{\ge a})\cap U_{j(s)})=\lambda(x_{\ge a}\cap U_{j(s)})$, i.e.\ $\nu_{C_{\Gamma*}x,\beta_\Gamma}=\nu_{x,\beta_\Gamma}$, and Lemma~\ref{rp:lem:metric}(5) gives the last identity.

(5) $\beta_\Gamma$ satisfies the hypothesis of Lemma~\ref{ua:lem:fun} for $(v,w)=(b,\beta_\Gamma)$, $h=f_\Gamma$, $\theta(s)=a_{j(s)}$. For $\beta'_\Gamma$ let $i(s)=\max\{k:c_k\le-s\}$ ($-1$ if there is none), $\kappa(t)=\min\{k\le r:t\ge-a_{k+1}\}$ and $g(t)=-c_{\kappa(t)}$; $g$ is nondecreasing, $\{g\ge s\}=\{\kappa(t)\le i(s)\}=[-a_{i(s)+1},\infty)\cap\R$ ($-a_0=\infty$), and by (1),
\[
 \beta'_{\Gamma,\ge s}=U'_{i(s)+1}=b'_{\ge-a_{i(s)+1}}.
\]

So Lemma~\ref{ua:lem:fun} applies to $(b',\beta'_\Gamma,g)$. For $u\notin\Gamma$ with $a_k<u<a_{k+1}$ we have $\kappa(-u)=k$, so $-u-g(-u)=-(u-c_k)=-(u-f_\Gamma(u))$; as $\operatorname{law}(b)(\Gamma)=0$, Lemma~\ref{ua:lem:opp}(1) and \eqref{lx:eq:VG} give
\[
 \operatorname{dist}(b',\beta'_\Gamma)^2=\int(t-g(t))^2\,d\operatorname{law}(b')=\int(u-f_\Gamma(u))^2\,d\operatorname{law}(b)=\operatorname{dist}(b,\beta_\Gamma)^2 .
\]
The two bounds are Lemma~\ref{ua:lem:fun}.

(6) Let $S=x_{\ge a}$ and write $U^d_k,U'^d_k,E^d_k,P^d_k$ for the objects formed for $(d_*b,d_*b')$; by definition of $d_*$, $U^d_k=d(U_k)$ and $U'^d_k=d(U'_k)$. By (V1), $d(E_k)\subseteq U^d_k\cap U'^d_{k+1}=E^d_k$, and $\lambda(d(E_k))=m_k=\lambda(E^d_k)$ by (1) for both pairs and $\operatorname{law}(d_*b)=\operatorname{law}(b)$; so $d(E_k)=E^d_k$.

By Lemma~\ref{tn:lem:pair}(1) for $(x,b)$, $d(S\cap U_k)=d(S)\cap U^d_k$ for all $k$. Put
\[
 J_k=(S\cap U_k)+U_{k+1},\qquad J^d_k=(dS\cap U^d_k)+U^d_{k+1}.
\]
By (V1), $d(J_k)\supseteq J^d_k$, and by modularity
\[
\begin{aligned}
 \lambda(J^d_k)&=\lambda(dS\cap U^d_k)+\lambda(U^d_{k+1})-\lambda(dS\cap U^d_{k+1})\\
 &=\lambda(S\cap U_k)+\lambda(U_{k+1})-\lambda(S\cap U_{k+1})=\lambda(J_k)=\lambda(d(J_k));
\end{aligned}
\]
so $d(J_k)=J^d_k$. Then
\[
 d(P_k(S))\subseteq d(J_k)\cap d(E_k)=P^d_k(dS),
\]
and by (2) for both pairs $\lambda(P_k(S))=\lambda(J_k)-\lambda(U_{k+1})=\lambda(J^d_k)-\lambda(U^d_{k+1})=\lambda(P^d_k(dS))$; so $d(P_k(S))=P^d_k(dS)$. Hence
\[
 d(C_\Gamma S)\supseteq\sum_kd(P_k(S))=C'_\Gamma(dS),
\]
and both have normalized length $\lambda(S)$; so they are equal.
\end{proof}

\emph{Fine sets of cuts avoiding the atoms.} For a point $b$ and $n\in\N$ let $\mathfrak G_n(b)$ be the set of finite $\Gamma\subseteq\R\smallsetminus A_b$ with $\min\Gamma\le-2^n$, $\max\Gamma\ge2^n$ and consecutive elements differing by at most $2^{-n}$. As $A_b$ is countable, $\mathfrak G_n(b)\ne\varnothing$; $\mathfrak G_{n+1}(b)\subseteq\mathfrak G_n(b)$ and $\bigcap_n\mathfrak G_n(b)=\varnothing$.

For $\Gamma\in\mathfrak G_n(b)$ and $v\in\R$: if $a_1\le v\le a_r$, then $0\le v-f_\Gamma(v)\le2^{-n}$; if $v>a_r\ge2^n$, then $0\le v-f_\Gamma(v)\le v$; if $v<a_1\le-2^n$, then $f_\Gamma(v)=c_0=a_1-1<0$ and $|v|>2^n\ge1$, so $|v-f_\Gamma(v)|\le1\le|v|$ for $v\ge a_1-1$ and $|v-f_\Gamma(v)|=a_1-1-v\le-v=|v|$ for $v<a_1-1$ (as in the proof of Lemma~\ref{lx:lem:fine}). Hence $(v-f_\Gamma(v))^2\le4^{-n}+v^2\mathbb 1_{\{|v|\ge2^n\}}$ for all $v$, and by \eqref{lx:eq:VG},
\begin{equation}\label{ua:eq:fine}
 \operatorname{dist}(b,\beta_\Gamma)^2\le\varepsilon_n(b)^2:=4^{-n}+\int_{|v|\ge2^n}v^2\,d\operatorname{law}(b)\xrightarrow[n\to\infty]{}0\qquad(\Gamma\in\mathfrak G_n(b)).
\end{equation}

\begin{proposition}[Grading relative to an opposite pair]\label{ua:prop:rgrade}
Let $d:\mathcal N\rightsquigarrow\mathcal N'$ be a weak equivariant map of $G_p$-spaces and $b,b'$ points of $\mathcal N$ with $g\cdot b=b$, $g\cdot b'=b'$ $(g\in G_p)$ such that $(d_*b,d_*b')$ is opposite. Then $(b,b')$ is opposite, and there are $G_p$-spaces $\mathcal N_{\mathcal U},\mathcal N'_{\mathcal U}$, morphisms $j:\mathcal N\to\mathcal N_{\mathcal U}$, $j':\mathcal N'\to\mathcal N'_{\mathcal U}$ of filtered spaces preserving normalized length, a weak equivariant map $d_{\mathcal U}:\mathcal N_{\mathcal U}\rightsquigarrow\mathcal N'_{\mathcal U}$ and a weak equivariant map $C:\mathcal N\rightsquigarrow\mathcal N_{\mathcal U}$ with the following properties.
\begin{enumerate}
\item[(R0)] Every automorphism $\phi$ of $\mathcal N$ (resp.\ $\mathcal N'$) preserving normalized length induces an automorphism $\phi_{\mathcal U}$ of $\mathcal N_{\mathcal U}$ (resp.\ $\mathcal N'_{\mathcal U}$) preserving normalized length with $\phi_{\mathcal U}\circ j=j\circ\phi$ (resp.\ $\phi_{\mathcal U}\circ j'=j'\circ\phi$), $(\phi\phi')_{\mathcal U}=\phi_{\mathcal U}\phi'_{\mathcal U}$, and the action of $g\in G_p$ on $\mathcal N_{\mathcal U}$, $\mathcal N'_{\mathcal U}$ is $g_{\mathcal U}$. Moreover $(d_{\mathcal U})_*(j_*x)=j'_*(d_*x)$ for all points $x$ of $\mathcal N$.
\end{enumerate}
For every point $x$ of $\mathcal N$:
\begin{enumerate}
\item[(R1)] $C_*x$ is split by $(j_*b,j_*b')$ and $\langle C_*x,j_*b\rangle=\langle x,b\rangle$;
\item[(R2)] if $x$ is split by $(b,b')$, then $C_*x=j_*x$;
\item[(R3)] if $\langle d_*x,d_*b\rangle=\langle x,b\rangle$ and $d_*x$ is split by $(d_*b,d_*b')$, then $(d_{\mathcal U})_*(C_*x)=j'_*(d_*x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Opposition.} By \eqref{tn:eq:mono} and Lemma~\ref{gm:lem:split}(1) for $(d_*b,d_*b')$, $\|b\|=\|d_*b\|=\|d_*b'\|=\|b'\|$ and $\langle b,b'\rangle\le\langle d_*b,d_*b'\rangle=-\|b\|^2$. By Lemma~\ref{rp:lem:inner}(3), $\|b\boxplus b'\|^2=\|b\|^2+\|b'\|^2+2\langle b,b'\rangle\le0$, so $b\boxplus b'=0$.

\emph{Construction.} Put $\mathfrak G_n=\mathfrak G_n(b)$; as the $\mathfrak G_n$ are nonempty and decreasing, there is an ultrafilter $\mathcal U$ on $\mathfrak G_0$ containing every $\mathfrak G_n$, and $\bigcap_n\mathfrak G_n=\varnothing$.

Let $(\mathcal N_{\mathcal U},\psi)$ and $(\mathcal N'_{\mathcal U},\psi')$ be as in Lemma~\ref{lx:lem:ultra}(1) for the constant families $\mathcal M_\Gamma=\mathcal N$, resp.\ $\mathcal N'$ ($\Gamma\in\mathfrak G_0$), $\mathcal U$ and $s_n=\mathfrak G_n$, and $\phi_{\mathcal U}$ as in Lemma~\ref{lx:lem:ultra}(2) with $\phi_\Gamma=\phi$; as in the paragraph \emph{Ultraproducts along the stages} of \S\ref{tm:sss:desc}, $g\mapsto g_{\mathcal U}$ makes $\mathcal N_{\mathcal U}$, $\mathcal N'_{\mathcal U}$ $G_p$-spaces.

Put $j(A)=\psi((A)_\Gamma)$, $j'(A')=\psi'((A')_\Gamma)$, $C(A)=\psi((C_\Gamma A)_\Gamma)$ and $d_{\mathcal U}(\psi(A_\Gamma)_\Gamma)=\psi'((dA_\Gamma)_\Gamma)$, with $C_\Gamma$ of Lemma~\ref{ua:lem:band} for $(\mathcal N,b,b')$.

As $\psi$ commutes with $0$, $W^\iota$, $+$, $\cap$ and matrices and $\lambda_{\mathcal U}(jA)=\lambda(A)$, $j$ is a morphism of filtered spaces preserving normalized length, and $\phi_{\mathcal U}(jA)=\psi((\phi A)_\Gamma)=j(\phi A)$; likewise for $j'$.

The step \emph{The map $d_\infty$} of the proof of Proposition~\ref{tm:inp:limit}, with $\N$ replaced by $\mathfrak G_0$ and $d_i=d$, shows that $d_{\mathcal U}$ is a well defined weak equivariant map, and $d_{\mathcal U}(j(x_{\ge a}))=\psi'((dx_{\ge a})_\Gamma)=j'(d(x_{\ge a}))$ gives $(d_{\mathcal U})_*j_*x=j'_*d_*x$.

By Lemma~\ref{ua:lem:band}(2) and Lemma~\ref{lx:lem:ultra}(3), $C$ is a comparison map, and $C(gA)=\psi((gC_\Gamma A)_\Gamma)=g_{\mathcal U}C(A)$ as $g$ fixes $b,b'$; so $C$ is a weak equivariant map. For every point $x$ the families $(C_{\Gamma*}x)_\Gamma$ and $(x)_\Gamma$ have constant laws (Lemma~\ref{rp:lem:monotone}), hence are square integrable along $\mathcal U$, and by Lemma~\ref{lx:lem:upt}(3) they have ultralimits $C_*x$ and $j_*x$.

(R1) Let $x$ be a point, $n\in\N$ and $\Gamma\in\mathfrak G_n$; write $\beta=\beta_\Gamma$, $\beta'=\beta'_\Gamma$, $\varepsilon=\varepsilon_n(b)$, $y=C_{\Gamma*}x$; $\|y\|=\|x\|$ (Lemma~\ref{rp:lem:monotone}). By Lemma~\ref{ua:lem:band}(4), Lemma~\ref{gm:lem:split}(2) for the opposite pair $(\beta,\beta')$, Lemma~\ref{ua:lem:band}(5) and \eqref{ua:eq:fine},
\begin{gather*}
 \bigl|\langle y,b\rangle-\langle x,b\rangle\bigr|\le\bigl|\langle y,b\rangle-\langle y,\beta\rangle\bigr|+\bigl|\langle x,\beta\rangle-\langle x,b\rangle\bigr|\le2\varepsilon\|x\|,\\ \bigl|\langle y,b'\rangle+\langle x,b\rangle\bigr|\le\bigl|\langle y,b'\rangle-\langle y,\beta'\rangle\bigr|+\bigl|\langle x,b\rangle-\langle x,\beta\rangle\bigr|\le2\varepsilon\|x\|,
\end{gather*}
using $\langle y,\beta'\rangle=-\langle y,\beta\rangle=-\langle x,\beta\rangle$. As $\varepsilon_n(b)\to0$ and $\mathfrak G_n\in\mathcal U$, Lemma~\ref{tt:lem:upair} gives $\langle C_*x,j_*b\rangle=\lim_{\mathcal U}\langle y,b\rangle=\langle x,b\rangle$ and $\langle C_*x,j_*b'\rangle=-\langle x,b\rangle$. The points $j_*b,j_*b'$ are opposite (Lemma~\ref{mp:lem:interp}(1)), and Lemma~\ref{gm:lem:split}(2) gives the splitting.

(R2) If $x$ is split by $(b,b')$, then every step $x_{\ge a}$ is split, and $C_\Gamma(x_{\ge a})=x_{\ge a}$ for every $\Gamma\in\mathfrak G_0$ by Lemma~\ref{ua:lem:band}(3); so $C(x_{\ge a})=j(x_{\ge a})$ and $C_*x=j_*x$.

(R3) By Lemma~\ref{ua:lem:band}(6) and then Lemma~\ref{ua:lem:band}(3) in $\mathcal N'$ for the pair $(d_*b,d_*b')$ (with $\Gamma\subseteq\R\smallsetminus A_{d_*b}$), for every $\Gamma\in\mathfrak G_0$ and $a\in\R$,
\[
 d(C_\Gamma(x_{\ge a}))=C'_\Gamma(d(x_{\ge a}))=d(x_{\ge a}),
\]
as the steps of $d_*x$ are split. Hence $d_{\mathcal U}(C(x_{\ge a}))=\psi'((d(x_{\ge a}))_\Gamma)=j'(d(x_{\ge a}))$, i.e.\ $(d_{\mathcal U})_*C_*x=j'_*d_*x$.
\end{proof}

\emph{The line and the dual line in one extension.} With $\tau$ of \eqref{ty:eq:tau}, by \eqref{ar:eq:tausig},
\begin{equation}\label{ua:eq:taushift}
 \tau(g^\varsigma)=\tau(g)^\varsigma\qquad(g\in G_p),
\end{equation}
and $\tau$ is a bijection of $G_p$ ($\tau\circ\tau=\mathrm{id}$).

\begin{lemma}\label{ua:lem:pushU}
Let $i:\mathcal N\to\mathcal T$ be an equivariant morphism of $G_p$-spaces preserving normalized length, $Y$ a system on $\mathcal N$ and $U$ a plane family for $Y$ with center $b_U$. Then $i_*U=(i_*U(d))_d$ is a plane family for $i_*Y$ with center $i_*b_U$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{ar:lem:push} (for $j=i$) transfers (U1) and each of (A2)--(A5) separately and gives $b_{i_*U}=i_*b_U$. With $\varepsilon=0$ and $k=p+1$, (A2)--(A5) of Definition~\ref{aq:def:approx} are (U2)--(U5).
\end{proof}

\begin{proposition}[The opposite of the center]\label{ua:prop:pair}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square, $l$ regular for $m$, $c=r_l$ and $\kappa=kl-c$ ($k=p+1$). There are an extension $E=(i,i',d_E)$ of $\sigma$, with $i:\mathcal M\to\mathcal T$, $i':\mathcal M'\to\mathcal T'$, a plane family $U$ for $Y=l\cdot i_*X$ with center $b$, and a point $b'$ of $\mathcal T$, such that, with $F^\alpha_j,H^\alpha_j$ the points of the weight family $(i'_*X'^\gamma,m)$ of $\sigma_E$ and $u_0=U(e_0)$:
\begin{enumerate}
\item $g^\varsigma\cdot b=b$ and $g^\varsigma\cdot b'=b'$ for $g\in G_p$; $(d_E)_*b=F^\kappa_0$ and $(d_E)_*b'=H^\kappa_0$; $(b,b')$ is opposite;
\item $(d_E)_*u_0=F^\kappa_0\boxplus F^c_1$ is split by $(F^\kappa_0,H^\kappa_0)$, and $\langle(d_E)_*u_0,(d_E)_*b\rangle=\langle u_0,b\rangle=\|b\|^2$;
\item let $\mathcal T_{\mathcal U},\mathcal T'_{\mathcal U},j,j',d_{\mathcal U},C$ be as in Proposition~\ref{ua:prop:rgrade} for $d_E:\mathcal T^\varsigma\rightsquigarrow\mathcal T'^\varsigma$ and $(b,b')$, and put
\[
 Q(w)=C_*U(w)\boxplus j_*b'\qquad(0\ne w\in V).
\]
Then $Q(cw)=Q(w)$ and $Q(gw)=(g^\varsigma)_{\mathcal U}\cdot Q(w)$ for $c\in\F_p^\times$, $g\in G_p$, and
\[
 (d_{\mathcal U})_*Q(w)=j'_*\bigl(i'_*X'^c_F(\varsigma w)\bigr);\qquad\text{in particular}\qquad(d_{\mathcal U})_*Q(e_0)=j'_*F^c_1 .
\]
Moreover $C_*x=j_*x$ for every point $x$ of $\mathcal T$ split by $(b,b')$, and the hypotheses of Proposition~\ref{ua:prop:rgrade} hold for $d_E:\mathcal T^\varsigma\rightsquigarrow\mathcal T'^\varsigma$ and $(b,b')$;
\item $E$, $U$ and $b'$ can be taken of the following form: $E=E_2\circ E_1$, where $E_1=(i_1,i'_1,d_1)$ with $i_1:\mathcal M\to\mathcal T_1$ and a plane family $V_1$ for $(l\cdot i_{1*}X)^\vee$ on $\mathcal T_1^\tau$ are as in Proposition~\ref{tz:prop:image}(3) for $\sigma$ (including its last two sentences), $E_2=(i_2,i'_2,d_2)$ with $i_2:\mathcal T_1\to\mathcal T$ and $U$ are as in Proposition~\ref{tz:prop:image}(2) for the square $\sigma_1=\sigma_{E_1}$, i.e.\ $\mathcal T,\mathcal T',i_2,i'_2,d_2,U$ are as in Proposition~\ref{tx:inp:wtest} for $(d_1,l\cdot i_{1*}X,l\cdot i'_{1*}X',z_a)$ with $z_a$ the point \eqref{tz:eq:D} of $\sigma_1$, and $b'=i_{2*}b_{V_1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Two extensions.} By Proposition~\ref{tz:prop:image}(3), with $E$ and $V$ taken as in its last two sentences, there are an extension $E_1=(i_1,i'_1,d_1)$ of $\sigma$, $i_1:\mathcal M\to\mathcal T_1$, and a plane family $V_1$ for $(l\cdot i_{1*}X)^\vee$ on $\mathcal T_1^\tau$ with $(d_1)_*b_{V_1}=i'_{1*}X'^\kappa_H(e^*_0)$.

By Lemma~\ref{tm:lem:push}(1), $\sigma_1=\sigma_{E_1}$ is a square with measure $m$; Proposition~\ref{tz:prop:image}(2) for $\sigma_1$ gives an extension $E_2=(i_2,i'_2,d_2)$ of $\sigma_1$, $i_2:\mathcal T_1\to\mathcal T$, and a plane family $U$ for $l\cdot i_{2*}i_{1*}X$ with $(d_2)_*b_U=i'_{2*}i'_{1*}X'^\kappa_F(e_0)$.

Then $E=E_2\circ E_1=(i,i',d_E)$ with $i=i_2\circ i_1$, $i'=i'_2\circ i'_1$, $d_E=d_2$ is an extension of $\sigma$ with $\sigma_E=(\sigma_1)_{E_2}$ (Lemma~\ref{tm:lem:push}(1)), and $Y=l\cdot i_*X$; put $b=b_U$, so $(d_E)_*b=F^\kappa_0$.

By Lemma~\ref{ty:lem:dual}(2), $i_2:\mathcal T_1^\tau\to\mathcal T^\tau$ is an equivariant morphism and $i_{2*}((l\cdot i_{1*}X)^\vee)=(l\cdot i_*X)^\vee$ (Lemma~\ref{tm:lem:push}(2)); by Lemma~\ref{ua:lem:pushU}, $i_{2*}V_1$ is a plane family for $Y^\vee$ with center $b':=i_{2*}b_{V_1}$, and by Definition~\ref{tm:def:square}(3) for $E_2$,
\[
 (d_E)_*b'=(d_2)_*(i_{2*}b_{V_1})=i'_{2*}\bigl((d_1)_*b_{V_1}\bigr)=i'_*X'^\kappa_H(e^*_0)=H^\kappa_0 .
\]

(1) By Lemma~\ref{tr:lem:center}, $b$ is fixed by the action $\star$ of $\mathcal T^\varsigma$, i.e.\ $g^\varsigma\cdot b=b$; and $b'$ is fixed by the action of $(\mathcal T^\tau)^\varsigma$, i.e.\ $\tau(g^\varsigma)\cdot b'=\tau(g)^\varsigma\cdot b'=b'$ for all $g$ by \eqref{ua:eq:taushift}; as $\tau$ is a bijection of $G_p$, $g^\varsigma\cdot b'=b'$ for all $g$.

The pair $(F^\kappa_0,H^\kappa_0)$ is opposite \eqref{tz:eq:calc}, so $(b,b')$ is opposite by Proposition~\ref{ua:prop:rgrade}.

(2) By Proposition~\ref{tz:prop:center}(1),(2) for $\sigma_E$ and $U$, $(d_E)_*u_0=F^\kappa_0\boxplus F^c_1$ and $\langle(d_E)_*u_0,(d_E)_*b\rangle=\langle u_0,b\rangle=\|b\|^2$. By \eqref{tz:eq:calc}, $F^\kappa_0$ and $F^c_1$ are split by $(F^\kappa_0,H^\kappa_0)$, and so is their sum (Lemma~\ref{gm:lem:split}(3)).

(3) $\mathcal T^\varsigma$, $\mathcal T'^\varsigma$ are $G_p$-spaces (Lemma~\ref{tq:lem:shift}(1)), $d_E$ is a weak equivariant map between them ((V4) holds for every element of $G_p$, in particular for $g^\varsigma$), $b,b'$ are fixed by their actions by (1), and $(d_E)_*b,(d_E)_*b'$ are opposite; so Proposition~\ref{ua:prop:rgrade} applies; the action of $g$ on $\mathcal T_{\mathcal U}$ is $(g^\varsigma)_{\mathcal U}$ by (R0).

Write $d=d_E$. The last assertion is (R2). By (U1), $U(cw)=U(w)$, so $Q(cw)=Q(w)$; and $U(gw)=g^\varsigma\cdot U(w)$, so, as $C$ is a weak equivariant map \eqref{tn:eq:equi}, $j_*b'$ is fixed by $(g^\varsigma)_{\mathcal U}$ ((R0) and (1)) and $(g^\varsigma)_{\mathcal U}$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)),
\[
 Q(gw)=(g^\varsigma)_{\mathcal U}\cdot C_*U(w)\boxplus(g^\varsigma)_{\mathcal U}\cdot j_*b'=(g^\varsigma)_{\mathcal U}\cdot Q(w).
\]
\emph{The point $Q(e_0)$.} By (2), (R3) applies to $x=u_0$: $(d_{\mathcal U})_*C_*u_0=j'_*d_*u_0$. By (R1) and (2), $\langle C_*u_0,j_*b'\rangle=-\langle C_*u_0,j_*b\rangle=-\langle u_0,b\rangle=-\|b\|^2$. By (R0), Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{gm:lem:split}(3) for the split points $F^\kappa_0,F^c_1$ and \eqref{tz:eq:calc},
\[
 \bigl\langle(d_{\mathcal U})_*C_*u_0,(d_{\mathcal U})_*j_*b'\bigr\rangle=\langle d_*u_0,H^\kappa_0\rangle=\langle F^\kappa_0,H^\kappa_0\rangle+\langle F^c_1,H^\kappa_0\rangle=-\langle\kappa,\kappa\rangle_m=-\|d_*b\|^2=-\|b\|^2 .
\]
So the pairing of $C_*u_0$ and $j_*b'$ is preserved by $d_{\mathcal U}$, and Lemma~\ref{tn:lem:pair}(2), (R0), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4) for the point $F^c_1$ split by $(F^\kappa_0,H^\kappa_0)$ give
\[
 (d_{\mathcal U})_*Q(e_0)=j'_*d_*u_0\boxplus j'_*H^\kappa_0=j'_*\bigl((F^c_1\boxplus F^\kappa_0)\boxplus H^\kappa_0\bigr)=j'_*F^c_1 .
\]
\emph{General $w$.} Let $0\ne w\in V$ and $g\in G_p$ with $ge_0=w$ (as in the proof of Lemma~\ref{tr:lem:center}). By \eqref{tn:eq:equi} for $d_{\mathcal U}$ (with the actions of (R0)), $g^\varsigma e_1=\varsigma ge_0=\varsigma w$ and (X1) for $i'_*X'^c$,
\[
 (d_{\mathcal U})_*Q(w)=(g^\varsigma)_{\mathcal U}\cdot j'_*\bigl(i'_*X'^c_F(e_1)\bigr)=j'_*\bigl(g^\varsigma\cdot i'_*X'^c_F(e_1)\bigr)=j'_*\bigl(i'_*X'^c_F(\varsigma w)\bigr).
\]
(4) This is the construction in the paragraph \emph{Two extensions}, with $U$ given by the statement of Proposition~\ref{tz:prop:image}(2) for $\sigma_1$.
\end{proof}

By Proposition~\ref{ua:prop:pair}, the family $Q$ is defined on the shifted space, carried by $d_{\mathcal U}$ onto the line of the system $i'_*X'^c$ at the indices $\ge1$, and $C$ acts as $j$ on the points split by $(b,b')$. In \S\ref{ub:sss:step} we show that $Q$ is a line family attaining the equality of \cite[\S57.1, (586)]{abcQ} with vanishing cross pairing, that the pairs of bounded lifts split $b$ and $b'$, and, after the insertion of a spare coordinate, we match $Q$ with the family obtained from the dual problem.


\subsection{The lifting step}\label{ub:sss:step}
We prove Proposition~\ref{tm:inp:step} (Proposition~\ref{ub:prop:step}) following \cite[\S\S60.1, 60.2]{abcQ} (over $\Q$). We show that the map $C$ of Proposition~\ref{ua:prop:rgrade} is a grading in the sense of Definition~\ref{tr:def:grade}(1) (Lemma~\ref{ub:lem:coup}, Proposition~\ref{ub:prop:grade}); we prove that bounded lifts dualize (Lemma~\ref{ub:lem:lifts}; they push to bounded lifts by Lemma~\ref{tm:lem:push}(3)), that the first point of a plane family is split by the index one pair of a bounded lift (Lemma~\ref{ub:lem:one}) and that centers are split by the pairs at the indices $\ge1$ (Lemma~\ref{ub:lem:tailc}); we insert a spare coordinate by cyclic permutations (Lemma~\ref{ub:lem:cyc}) and obtain a line family realizing the system $X'^{r_l}$ on vectors in an extension (Proposition~\ref{ub:prop:ext}); we prove, from the plane test (T1) and the cyclic permutations, that the indicators of the subspaces in $\mathcal A(X)$ pair nonnegatively with its point at $e_0$ (Lemmas~\ref{uc:lem:zero}, \ref{uc:lem:shift}, \ref{uc:lem:test}, Proposition~\ref{ub:inp:pos}); finally we match it with the line family of the dual square (Lemma~\ref{ub:lem:layer}, Proposition~\ref{ub:prop:step}).

We use the notation of \S\S\ref{tm:sss:desc}, \ref{ty:sss:bsplit}, \ref{tz:sss:image}, \ref{ua:sss:rgrade}, Definitions~\ref{mp:def:lh}, \ref{td:def:chain}(1), \ref{tm:def:square}, \ref{tq:def:plane}, \ref{tr:def:grade}, the graded spaces $\operatorname{gr}_\Gamma$, $R_\Gamma$ of Definition~\ref{lx:def:gr} with Lemma~\ref{lx:lem:gr}(1), Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}(5), \ref{rp:lem:inner}, \ref{gm:lem:split}, \ref{sp:lem:push}, \ref{mp:lem:interp}(1), \ref{td:lem:weak}, \ref{te:lem:split}, \ref{te:lem:order}, \ref{tf:lem:frame}, \ref{tf:lem:cross}, \ref{tf:lem:mid}, \ref{tn:lem:opp}, \ref{tq:lem:shift}, \ref{tq:lem:M}, \ref{tu:lem:center}, \ref{ty:lem:dual}, \ref{tz:lem:wdual}, \ref{tm:lem:push}, \ref{as:lem:conj}, \ref{lx:lem:ultra}, \ref{lx:lem:upt}, \ref{tt:lem:upair}, Proposition~\ref{lx:prop:one}(2), Lemma~\ref{ex:inp:quot}(1), Propositions~\ref{tx:inp:wtest}, \ref{tr:inp:line}, \ref{tu:prop:line}, \ref{ty:prop:bsplit}, \ref{tz:prop:center}, \ref{tz:prop:image}, \eqref{tf:eq:perm}, \eqref{ap:eq:pis}, \eqref{tz:eq:calc}, \eqref{ty:eq:flat}, \eqref{tn:eq:mono}, \eqref{tn:eq:equi}, \eqref{ua:eq:fine}.

A weak equivariant map preserves laws, hence norms and means (Lemma~\ref{td:lem:weak}); an equivariant morphism preserving normalized length preserves laws, pairings, $\boxplus$, $t\cdot$ and splitting (Lemma~\ref{mp:lem:interp}(1), Lemma~\ref{sp:lem:push}).

\begin{lemma}\label{ub:lem:coup}
In the setting of Lemma~\ref{ua:lem:band}, for $S,S'\in\mathfrak L$ and points $x,y$ of $\mathcal N$,
\begin{gather*}
 \lambda\bigl(C_\Gamma(S)\cap C_\Gamma(S')\bigr)=\lambda_{\operatorname{gr}}\bigl(R_\Gamma(S)\cap R_\Gamma(S')\bigr),\\
 \nu_{C_{\Gamma*}x,C_{\Gamma*}y}=\nu_{R_{\Gamma*}x,R_{\Gamma*}y},\qquad\operatorname{dist}(C_{\Gamma*}x,C_{\Gamma*}y)=\operatorname{dist}(R_{\Gamma*}x,R_{\Gamma*}y),
\end{gather*}
where $\operatorname{gr}_\Gamma\mathcal N$ and $R_\Gamma$ are formed for $(\mathcal M,V)=(\mathcal N,b)$.
\end{lemma}

\begin{proof}
Write
\[
 \begin{gathered}
 P_k=P_k(S),\qquad P'_k=P_k(S'),\qquad T_k=(S\cap U_k)+U_{k+1},\\
 T'_k=(S'\cap U_k)+U_{k+1}.
 \end{gathered}
\]
By Lemma~\ref{ua:lem:band}(2) and its proof, $C_\Gamma(S)=\bigoplus_kP_k$, $C_\Gamma(S')=\bigoplus_kP'_k$ with $P_k,P'_k\subseteq E_k$, and $T_k=U_{k+1}\oplus P_k$, $T'_k=U_{k+1}\oplus P'_k$. As every vector of $W=\bigoplus_kE_k$ (Lemma~\ref{ua:lem:band}(1)) has unique components,
\[
 C_\Gamma(S)\cap C_\Gamma(S')=\bigoplus_k(P_k\cap P'_k),\qquad T_k\cap T'_k=U_{k+1}\oplus(P_k\cap P'_k)\quad(\text{inside }U_k=U_{k+1}\oplus E_k).
\]
By Lemma~\ref{ua:lem:band}(1), modularity and $U_{k+1}\cap E_k=0$,
\[
 \lambda(C_\Gamma(S)\cap C_\Gamma(S'))=\sum_k\lambda(P_k\cap P'_k)=\sum_k(\lambda(T_k\cap T'_k)-\lambda(U_{k+1})),
\]
which is $\lambda_{\operatorname{gr}}(R_\Gamma(S)\cap R_\Gamma(S'))$ by Lemma~\ref{lx:lem:gr}(1). The steps of $C_{\Gamma*}x$ and $R_{\Gamma*}x$ are $C_\Gamma(x_{\ge a})$ and $R_\Gamma(x_{\ge a})$; by \eqref{rp:eq:coupling} the two couplings agree on the sets $[a,\infty)\times[a',\infty)$, hence are equal (Lemma~\ref{rp:lem:coupling}), and Lemma~\ref{rp:lem:metric}(5) gives the distances.
\end{proof}

\begin{proposition}\label{ub:prop:grade}
Let $d,b,b'$ and $\mathcal N_{\mathcal U},j,C$ be as in Proposition~\ref{ua:prop:rgrade}. Then $(\mathcal N_{\mathcal U},C,j_*b')$ is a grading of $\mathcal N$ at $b$ (Definition~\ref{tr:def:grade}(1)).
\end{proposition}

\begin{proof}
$\mathcal N_{\mathcal U}$ is a $G_p$-space, $C$ a weak equivariant map, and $g_{\mathcal U}\cdot j_*b'=j_*(g\cdot b')=j_*b'$ by (R0). As $b\boxplus b'=0$, $b$ is split by $(b,b')$ (Lemma~\ref{gm:lem:split}(3)), so $C_*b=j_*b$ by (R2); $j_*b,j_*b'$ are opposite (Lemma~\ref{gm:lem:split}(6)). This is (Gr1); (Gr2), (Gr3) are (R1). (Gr4): let $x,y$ be points of $\mathcal N$.

By the construction in the proof of Proposition~\ref{ua:prop:rgrade} and Lemma~\ref{lx:lem:upt}(1), $\operatorname{dist}(C_*x,C_*y)=L:=\lim_{\mathcal U}\operatorname{dist}(C_{\Gamma*}x,C_{\Gamma*}y)$. For $\Gamma\in\mathfrak G_n(b)$ we have $b^\Gamma=f_\Gamma(b)=\beta_\Gamma$ and $\operatorname{dist}(b,\beta_\Gamma)\le\varepsilon_n(b)$ by \eqref{ua:eq:fine}; by Lemma~\ref{ub:lem:coup} and Proposition~\ref{lx:prop:one}(2) for $(\mathcal N,b)$, for $t\ge0$,
\[
 d_b(x,y)\le\operatorname{dist}(C_{\Gamma*}x,C_{\Gamma*}y)=\operatorname{dist}(R_{\Gamma*}x,R_{\Gamma*}y)\le\operatorname{dist}^b_t(x,y)+2t\varepsilon_n(b)\qquad(\Gamma\in\mathfrak G_n(b)).
\]
As $\mathfrak G_n(b)\in\mathcal U$, $d_b(x,y)\le L\le\operatorname{dist}^b_t(x,y)+2t\varepsilon_n(b)$ for all $n$ and $t$. Letting $n\to\infty$ ($\varepsilon_n(b)\to0$) and then $t\to\infty$ (Lemma~\ref{ex:inp:quot}(1)) gives $L=d_b(x,y)$.
\end{proof}

\begin{lemma}\label{ub:lem:lifts}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square.
\begin{enumerate}
\item $X$ is a bounded lift in $\sigma$, a lift of the constant function $1$.
\item If $G$ is a bounded lift of $\gamma$ in $\sigma$, then $G^\vee$ is a bounded lift of $\gamma$ in $\sigma^\vee$ (a square by Lemma~\ref{tz:lem:wdual}(3)).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $X$ is split by $X$ (Lemma~\ref{te:lem:split}(1)), $d$ carries $X$ to $X'$ and $X'^1\equiv X'$ (W4), and $X=1\cdot X\preceq1\cdot X$ (Lemma~\ref{te:lem:order}(2)).
(2) By Lemma~\ref{ty:lem:dual}(1), the four points of $X^\vee$ at $e_0,e^*_0,e_1,e^*_1$ are $x'_0,x_0,x'_1,x_1$ and the zeroth pair of $G^\vee$ is $(g'_0,g_0)$; as splitting by $(n,n')$ and by $(n',n)$ agree, $X^\vee$ is split by $G^\vee$. $d$ carries $G^\vee$ to $(X'^\gamma)^\vee$, the points at $e_0,e^*_0$ being exchanged. If $G$ and $U$ sum to $C\cdot X$, then $G^\vee$ and $U^\vee$ sum to $C\cdot X^\vee=(C\cdot X)^\vee$ by the same exchange.
\end{proof}

\begin{lemma}[Index one]\label{ub:lem:one}
In the setting of Proposition~\ref{ty:prop:bsplit}, $u_0$ is split by $(i_*g_1,i_*g'_1)$.
\end{lemma}

\begin{proof}
Let $V_G=g_0\boxplus g_1$ and $V'_G=g'_0\boxplus g'_1$, opposite by Lemma~\ref{tf:lem:mid}(3) for $(X,Z)=(G,G)$. As $X$ is split by $G$, $G$ is split by $X$ (Lemma~\ref{te:lem:split}(3)), so $g_0,g'_0,g_1,g'_1$ are split by $(x_0,x'_0)$, and so are $V_G,V'_G$ (Lemma~\ref{gm:lem:split}(3)); as in Step~6 of the proof of Proposition~\ref{ty:prop:bsplit}, $i_*V_G$ and $i_*V'_G$ are split by $(y_0,y'_0)$: by Lemma~\ref{sp:lem:push}(2) they are split by the opposite pair $(i_*x_0,i_*x'_0)$, and $(y_0,y'_0)=(l\cdot i_*x_0,l\cdot i_*x'_0)$ with $l>0$ (Lemma~\ref{sp:lem:push}(1), Lemma~\ref{td:lem:scale}); as $\langle z,l\cdot n\rangle=l\langle z,n\rangle$ (Lemma~\ref{rp:lem:inner}(1)), the criterion of Lemma~\ref{gm:lem:split}(2) for $(n,n')$ and for the opposite pair $(l\cdot n,l\cdot n')$ ($l\cdot n\boxplus l\cdot n'=l\cdot(n\boxplus n')=0$, Lemma~\ref{td:lem:scale}) reads $\langle z,n\rangle+\langle z,n'\rangle=0$ in both cases.

By Lemma~\ref{tf:lem:mid}(3),(4) for $(X,Z)=(G,X)$, $X^\circ(s)$ and $V_X$ are split by $(V_G,V'_G)$, hence so is $X_F(d_s)=X^\circ(s)\boxplus\frac12\cdot V_X$, and so is $Y_F(d_s)=l\cdot i_*X_F(d_s)$ by $(i_*V_G,i_*V'_G)$ (Lemma~\ref{gm:lem:split}(3), Lemma~\ref{sp:lem:push}(2)). By (T1) of Proposition~\ref{tx:inp:wtest} for $L=V_G$ and $L=V'_G$ and Lemma~\ref{gm:lem:split}(2),
\[
 0=\sum_{s\in\mathsf P}\bigl(\langle Y_F(d_s),i_*V_G\rangle+\langle Y_F(d_s),i_*V'_G\rangle\bigr)\le\langle u_0,i_*V_G\rangle+\langle u_0,i_*V'_G\rangle\le0 ,
\]
so $u_0$ is split by $(i_*V_G,i_*V'_G)$. As $g_1$ is split by $(g_0,g'_0)$ and $g'_1$ by $(g'_0,g_0)$ (Lemma~\ref{te:lem:split}(1)), Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{rp:lem:inner}(2) give $g_1=V_G\boxplus g'_0$ and $g'_1=V'_G\boxplus g_0$. By superadditivity (Lemma~\ref{rp:lem:inner}(3)) and the splitting of $u_0$ by $(i_*g_0,i_*g'_0)$ (Proposition~\ref{ty:prop:bsplit}),
\[
 \langle u_0,i_*g_1\rangle+\langle u_0,i_*g'_1\rangle\ge\bigl(\langle u_0,i_*V_G\rangle+\langle u_0,i_*V'_G\rangle\bigr)+\bigl(\langle u_0,i_*g'_0\rangle+\langle u_0,i_*g_0\rangle\bigr)=0 .
\]
The pair $(i_*g_1,i_*g'_1)$ is opposite (Lemma~\ref{tf:lem:cross}(1)); Lemma~\ref{gm:lem:split}(2) gives the splitting.
\end{proof}

\begin{lemma}[Centers at the tail pairs]\label{ub:lem:tailc}
Let $U$ be a plane family for a system on a $G_p$-space $\mathcal N$ with center $b_U$, $u_0=U(e_0)$, and $Z$ a system on $\mathcal N$ such that $u_0$ is split by $(z_i,z'_i)$ for every $i\ge2$. Then $b_U$ is split by $(z_j,z'_j)$ for every $j\ge1$.
\end{lemma}

\begin{proof}
By (U1), $U$ is an equivariant family for the $G_p$-space $\mathcal N^\varsigma$, and $b_U$ is the limit of Lemma~\ref{tu:lem:center}(1) for $x_i=U(e_i)$, $H=G_p$ acting by $g\mapsto g^\varsigma$ and $h_{ij}=g_\tau$ (proof of Proposition~\ref{tu:prop:line}).

For $i,i'\ge2$ the transposition $\rho$ of $i-1,i'-1$ fixes $0$, so $(g_\rho)^\varsigma\cdot u_0=U(g_\rho e_0)=u_0$, and $(g_\rho)^\varsigma=g_{(i\,i')}$ by \eqref{ap:eq:pis}; by \eqref{tf:eq:perm}, $t:=\langle u_0,z_i\rangle=\langle u_0,z_2\rangle$ for all $i\ge2$, and $\langle u_0,z'_i\rangle=-t$ (Lemma~\ref{gm:lem:split}(2)).

Let $j\ge1$, $n\ge j+1$, $\pi$ the transposition of $0,n$ and $\pi'=\pi^\varsigma$, the transposition of $1,n+1$. By \eqref{ap:eq:pis}, $U(e_n)=g_{\pi'}\cdot u_0$, and as $g_{\pi'}$ is an involution preserving pairings, \eqref{tf:eq:perm} gives
\[
 \langle U(e_n),z_j\rangle=\langle u_0,z_{\pi'(j)}\rangle=t,\qquad\langle U(e_n),z'_j\rangle=\langle u_0,z'_{\pi'(j)}\rangle=-t,
\]
since $\pi'(j)\ge2$. By Lemma~\ref{tu:lem:center}(5), $\langle b_U,z_j\rangle\ge t$ and $\langle b_U,z'_j\rangle\ge-t$. The pair $(z_j,z'_j)$ is opposite (Lemma~\ref{tf:lem:cross}(1)), so the sum of the two pairings is $\le0$ (Lemma~\ref{gm:lem:split}(2)); it is therefore $0$, and $b_U$ is split by $(z_j,z'_j)$.
\end{proof}

\emph{Cyclic permutations.} For $n\ge1$ let $\zeta_n=c_n\in G_p$ be the element defined before Lemma~\ref{as:lem:conj}: $\zeta_ne_i=e_{i+1}$ $(i<n)$, $\zeta_ne_n=e_0$, $\zeta_ne_l=e_l$ $(l>n)$; so $\zeta_nv=\varsigma v$ for $v\in V_{<n}$. For $g\in G_p$ let $N=N(g)$ be the integer $m$ of Lemma~\ref{as:lem:conj}. For $n\ge N$ and a finite $\varphi$ with $\varphi(e_l)=0$ $(l\ge n)$,
\begin{equation}\label{ub:eq:cyc}
 \zeta_ng\zeta_n^{-1}=g^\varsigma,\qquad\varphi\circ\zeta_n^{-1}=\varphi\circ\varsigma' :
\end{equation}
the first identity is Lemma~\ref{as:lem:conj}; for the second, $\varphi(\zeta_n^{-1}e_0)=\varphi(e_n)=0$, $\varphi(\zeta_n^{-1}e_{i+1})=\varphi(e_i)$ $(i<n)$ and $\varphi(\zeta_n^{-1}e_l)=\varphi(e_l)=0=\varphi(e_{l-1})$ $(l>n)$.

\begin{lemma}[A spare coordinate]\label{ub:lem:cyc}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces. There are $G_p$-spaces $\mathcal N,\mathcal N'$, a weak equivariant map $d_{\mathcal V}:\mathcal N\rightsquigarrow\mathcal N'$, equivariant morphisms $\epsilon:\mathcal M\to\mathcal N$, $\epsilon':\mathcal M'\to\mathcal N'$ and equivariant morphisms $\theta:\mathcal M\to\mathcal N^\varsigma$, $\theta':\mathcal M'\to\mathcal N'^\varsigma$, all preserving normalized length, such that $d_{\mathcal V}$ is also a weak equivariant map $\mathcal N^\varsigma\rightsquigarrow\mathcal N'^\varsigma$ and
\[
 (d_{\mathcal V})_*\epsilon_*x=\epsilon'_*d_*x,\qquad(d_{\mathcal V})_*\theta_*x=\theta'_*d_*x,\qquad\theta_*Z=(\epsilon_*Z)^\varsigma,\qquad\theta'_*Z'=(\epsilon'_*Z')^\varsigma
\]
for all points $x$ of $\mathcal M$ and systems $Z$ on $\mathcal M$, $Z'$ on $\mathcal M'$.
\end{lemma}

\begin{proof}
Let $\mathcal V$ be an ultrafilter on $\N$ containing the sets $s_k=\{n\ge k\}$, and $(\mathcal N,\psi)$, $(\mathcal N',\psi')$ as in Lemma~\ref{lx:lem:ultra}(1) for the constant families $\mathcal M_n=\mathcal M$, resp.\ $\mathcal M'$. By Lemma~\ref{lx:lem:ultra}(2) with $\phi_n=g$, $g\mapsto g_{\mathcal V}$ makes $\mathcal N,\mathcal N'$ $G_p$-spaces.

Put $\epsilon(A)=\psi((A)_n)$, $\theta(A)=\psi((\zeta_nA)_n)$, likewise $\epsilon',\theta'$, and $d_{\mathcal V}(\psi((A_n)_n))=\psi'((dA_n)_n)$. As $\psi$ commutes with $0$, $W^\iota$, $+$, $\cap$ and matrices, and each $\zeta_n$ is an automorphism preserving normalized length, $\epsilon,\theta$ are morphisms preserving normalized length (as for $j$ in the proof of Proposition~\ref{ua:prop:rgrade}); $\epsilon(gA)=g_{\mathcal V}\epsilon(A)$.

The step \emph{The map $d_\infty$} of the proof of Proposition~\ref{tm:inp:limit} with $d_n=d$ shows that $d_{\mathcal V}$ is a well defined weak equivariant map; (V4) for the elements $g^\varsigma$ shows that it is weak equivariant $\mathcal N^\varsigma\rightsquigarrow\mathcal N'^\varsigma$. By \eqref{ub:eq:cyc} and Lemma~\ref{lx:lem:ultra}(1) ($\zeta_ngA=g^\varsigma\zeta_nA$ for $n\in s_N\in\mathcal V$),
\[
 \theta(gA)=\psi((g^\varsigma\zeta_nA)_n)=(g^\varsigma)_{\mathcal V}\,\theta(A),
\]
so $\theta$ is equivariant into $\mathcal N^\varsigma$ (as $i'$ in the proof of Lemma~\ref{as:lem:shift}). By (V4) for $d$, $d_{\mathcal V}(\theta A)=\psi'((\zeta_ndA)_n)=\theta'(dA)$ and $d_{\mathcal V}(\epsilon A)=\epsilon'(dA)$; applied to the steps of $x$ this gives the first two identities. Let $0\ne v\in V$ and $\varphi$ finite, and $n_0$ with $v\in V_{<n_0}$, $\varphi(e_l)=0$ $(l\ge n_0)$.

By (X1) and \eqref{ub:eq:cyc}, for $n\ge n_0$, $\zeta_n\cdot Z_F(v)=Z_F(\varsigma v)$ and $\zeta_n\cdot Z_H(\varphi)=Z_H(\varphi\circ\varsigma')$; taking steps and applying $\psi$,
\[
 \theta_*Z_F(v)=\epsilon_*Z_F(\varsigma v)=(\epsilon_*Z)^\varsigma_F(v),\qquad\theta_*Z_H(\varphi)=\epsilon_*Z_H(\varphi\circ\varsigma')=(\epsilon_*Z)^\varsigma_H(\varphi).
\]
Likewise for $\theta'$.
\end{proof}

For an equivariant morphism $\iota:\mathcal N\to\mathcal T$ and a system $Z$ on $\mathcal N$, $\iota$ is also an equivariant morphism $\mathcal N^\varsigma\to\mathcal T^\varsigma$ and $\iota_*(Z^\varsigma)=(\iota_*Z)^\varsigma$, as both have the points $\iota_*Z_F(\varsigma v)$, $\iota_*Z_H(\varphi\circ\varsigma')$.

\begin{proposition}[The line in an extension]\label{ub:prop:ext}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$, $l$ regular for $m$ and $c=r_l$. There are an extension $E=(i,i',d_E)$ of $\sigma$, with $i:\mathcal M\to\mathcal T$, and a line family $Q$ on $\mathcal T$ such that:
\begin{enumerate}
\item $(d_E)_*Q(w)=i'_*X'^c_F(w)$ for $0\ne w\in V$; in particular $\|Q(w)\|^2=\langle c,c\rangle_m$;
\item $\langle Q(e_0),Q(e_1)\rangle=0$ and $(p^2+1)\|Q(e_0)\|^2=\bigl\|\mathcal I\bigl(\mathsf P,(Q(d_s))_{s\in\mathsf P};\infty\bigr)\bigr\|^2$;
\item for every bounded lift $G$ in $\sigma$, $Q(e_0)$ and $Q(e_1)$ are split by $\bigl((i_*G)_F(e_0),(i_*G)_H(e^*_0)\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The spare coordinate.} Let $\mathcal N,\mathcal N',d_{\mathcal V},\epsilon,\epsilon',\theta,\theta'$ be as in Lemma~\ref{ub:lem:cyc}. Then $E_\epsilon=(\epsilon,\epsilon',d_{\mathcal V})$ is an extension of $\sigma$; let $\sigma_0=\sigma_{E_\epsilon}=(d_{\mathcal V},X_0,X'_0,(X'^\gamma_0,m))$, a square with measure $m$ (Lemma~\ref{tm:lem:push}(1)).

\emph{The construction for $\sigma_0$.} Proposition~\ref{ua:prop:pair} for $\sigma_0$ gives an extension $E_0=(\iota,\iota',\delta)$ of $\sigma_0$, $\iota:\mathcal N\to\mathcal T_0$, a plane family $U$ for $Y=l\cdot\iota_*X_0$ with center $b$, the point $b'$, and $\mathcal T_{0\mathcal U},\mathcal T'_{0\mathcal U},j,j',d_{\mathcal U},C$ and $Q$ as in its part (3); write $F^\alpha_k,H^\alpha_k$ for the points of $(\iota'_*X'^\gamma_0,m)$ and $u_0=U(e_0)$.

We take these data of the form of Proposition~\ref{ua:prop:pair}(4): $E_0=E_2\circ E_1$ and $b'=i_{2*}b_{V_1}$, where $E_1=(i_1,i'_1,d_1)$ and $V_1$ are as in Proposition~\ref{tz:prop:image}(3) for $\sigma_0$, so that $V_1$ is as in Proposition~\ref{tx:inp:wtest} for $(d_{\mathcal V},l\cdot X_0^\vee,l\cdot X'^\vee_0,z^\vee_a)$ and Proposition~\ref{ty:prop:bsplit} applies to $\sigma_0^\vee$ and $V_1$, and $E_2=(i_2,i'_2,d_2)$, $U$ are as in Proposition~\ref{tx:inp:wtest} for $(d_1,l\cdot X_1,l\cdot X'_1,z_a)$, with $X_1=i_{1*}X_0$, $X'_1=i'_{1*}X'_0$ and $z_a$ the point \eqref{tz:eq:D} of $\sigma_1=(\sigma_0)_{E_1}$; so Proposition~\ref{ty:prop:bsplit} applies to $\sigma_1$ and $U$.

\emph{The extension.} Let $\mathcal T$ be $\mathcal T_{0\mathcal U}$ with the action $g\mapsto(g^\varsigma)_{\mathcal U}$, a $G_p$-space by (R0), and likewise $\mathcal T'$. Put
\[
 i=j\circ\iota\circ\theta,\qquad i'=j'\circ\iota'\circ\theta',\qquad d_E=d_{\mathcal U}.
\]
By Lemma~\ref{ub:lem:cyc}, the remark after it and (R0), $i,i'$ are equivariant morphisms preserving normalized length and $d_E$ is weak equivariant. For a point $x$ of $\mathcal M$, by (R0), $E_0$ being an extension of $\sigma_0$ and Lemma~\ref{ub:lem:cyc},
\[
 (d_E)_*i_*x=j'_*\delta_*\iota_*\theta_*x=j'_*\iota'_*(d_{\mathcal V})_*\theta_*x=j'_*\iota'_*\theta'_*d_*x=i'_*d_*x .
\]
So $E=(i,i',d_E)$ is an extension of $\sigma$; for every system $Z$ on $\mathcal M$, $i_*Z=j_*((\iota_*\epsilon_*Z)^\varsigma)$, and $i'_*X'^c_F(w)=j'_*F^c(\varsigma w)$ with $F^c(v)=\iota'_*X'^c_{0,F}(v)$. By (L1) below, $Q$ is equivariant for $\mathcal T$; by Proposition~\ref{ua:prop:pair}(3),
\[
 (d_E)_*Q(w)=j'_*(\iota'_*X'^c_{0,F}(\varsigma w))=i'_*X'^c_F(w).
\]
As $d_E$ preserves norms, $\|Q(w)\|^2=\|F^c_1\|^2=\langle c,c\rangle_m$ by (X1) and \eqref{tz:eq:calc}. This is (1).

\emph{The line family.} By Proposition~\ref{ub:prop:grade} for $\delta:\mathcal T_0^\varsigma\rightsquigarrow\mathcal T_0'^\varsigma$ and $(b,b')$ (its hypotheses hold by Proposition~\ref{ua:prop:pair}(3)), $(\mathcal T,C,j_*b')$ is a grading of $\mathcal T_0^\varsigma$ at $b=b_U$. By Proposition~\ref{tz:prop:center}(2) for $\sigma_0$, $E_0$ and $U$,
\[
 \|b\boxplus\lambda_p\cdot y'_0\|^2=\|u_U\|^2=\frac12S(Y)^2.
\]

So Propositions~\ref{tr:inp:line} and~\ref{tu:prop:line} apply to $\mathcal T_0$, $Y$, $U$ and this grading, with the family $Q(w)=C_*U(w)\boxplus j_*b'$: $Q$ is a line family on $\mathcal T$, and Proposition~\ref{tr:inp:line} gives $\langle Q(e_0),Q(e_1)\rangle=0$ and $\|\mathcal I(\mathsf P,(Q(d_s))_s;\infty)\|^2=(p^2+1)\|Q(e_0)\|^2$. This is (2).

\emph{Bounded lifts.} Let $G$ be a bounded lift of $\gamma$ in $\sigma$. By Lemma~\ref{tm:lem:push}(3), $G_c=\epsilon_*G$ is a bounded lift in $\sigma_0$, $G_1=i_{1*}G_c$ one in $\sigma_1$, and $G_0=\iota_*G_c=i_{2*}G_1$ one of $\gamma$ in $(\sigma_0)_{E_0}$; write $g_k,g'_k$ for its points at $e_k,e^*_k$.

By Proposition~\ref{ty:prop:bsplit} and Lemma~\ref{ub:lem:one} for $\sigma_1$, $U$ and $G_1$, $u_0$ is split by $(g_k,g'_k)$ for $k=0,1,2$ and for $k\ge2$ by $(g_k,g'_k)=(G_{0,F}(\varsigma e_{k-1}),G_{0,H}(e^*_{k-1}\circ\varsigma'))$, the pair of Proposition~\ref{ty:prop:bsplit} with $v=e_{k-1}$, $\psi=e^*_{k-1}$ ($\psi(e_0)=0\ne\psi(v)$; $\varsigma e_{k-1}=e_k$, $e^*_{k-1}\circ\varsigma'=e^*_k$).

By Lemma~\ref{ub:lem:lifts}(2), $G_c^\vee$ is a bounded lift in $\sigma_0^\vee$; by Proposition~\ref{ty:prop:bsplit} for $\sigma_0^\vee$, $V_1$ and $G_c^\vee$, and Lemma~\ref{ty:lem:dual}, $V_1(e_0)$ is split by $((i_{1*}G_c)^\vee_F(e_k),(i_{1*}G_c)^\vee_H(e^*_k))$ for $k\ge2$.

Lemma~\ref{ub:lem:tailc} for $(U,G_0)$ and for $(V_1,(i_{1*}G_c)^\vee)$, and Lemma~\ref{sp:lem:push}(2) for $i_2$, show that for every $k\ge1$ both $b$ and $b'=i_{2*}b_{V_1}$ are split by $(g_k,g'_k)$ (splitting by $(n,n')$ and by $(n',n)$ agree).

As $G_0$ is a lift of $\gamma$, $\delta_*g_k=F^\gamma_k$ and $\delta_*g'_k=H^\gamma_k$ by \eqref{tn:eq:equi} and (X1). For $k\ge2$ the element $h=g_{(1\,k)}$ fixes $e_0$, $e^*_0$, maps $e_1$ to $e_k$ and satisfies $e^*_1\circ h=e^*_k$ \eqref{tf:eq:perm}; by (X1) for the systems $\iota'_*X'^\gamma_0$, $\iota'_*X'^\kappa_0$, $h\cdot F^\gamma_1=F^\gamma_k$, $h\cdot H^\gamma_1=H^\gamma_k$, $h\cdot F^\kappa_0=F^\kappa_0$, $h\cdot H^\kappa_0=H^\kappa_0$, and the action of $h$ preserves pairings and opposition.

So the case $k=1$ of \eqref{tz:eq:calc} ($i=1$, $j=0$) gives, for every $k\ge1$, that $(F^\gamma_k,H^\gamma_k)$ is opposite and, by Lemma~\ref{tn:lem:opp} and Proposition~\ref{ua:prop:pair}(1), with $\kappa=(p+1)l-c$ there,
\begin{gather*}
 \langle g_k,b\rangle=\langle F^\gamma_k,F^\kappa_0\rangle=0,\qquad\langle g'_k,b\rangle=\langle H^\gamma_k,F^\kappa_0\rangle=0,\\
 \langle g_k,b'\rangle=\langle F^\gamma_k,H^\kappa_0\rangle=0,\qquad\langle g'_k,b'\rangle=\langle H^\gamma_k,H^\kappa_0\rangle=0 .
\end{gather*}
As $(b,b')$ is opposite, $g_k$ and $g'_k$ are split by $(b,b')$ (Lemma~\ref{gm:lem:split}(2)), and $C_*g_k=j_*g_k$, $C_*g'_k=j_*g'_k$ for $k\ge1$ by (R2). The splittings of $u_0$ at $k=0,1,2$ show that $G_0$ is balanced for $U$ (Definition~\ref{tq:def:plane}(2)).

Proposition~\ref{tu:prop:line} gives a system $G'$ on $\mathcal T$ such that $C$ carries $G_0^\varsigma$ to $G'$ and $Q(e_0),Q(e_1)$ are split by $(G'_F(e_0),G'_H(e^*_0))=(C_*g_1,C_*g'_1)=(j_*g_1,j_*g'_1)$ (Lemma~\ref{tq:lem:shift}(2)).

Finally $i_*G=j_*((\iota_*\epsilon_*G)^\varsigma)=j_*(G_0^\varsigma)$ has the zeroth pair $(j_*g_1,j_*g'_1)$. This is (3).
\end{proof}

For a system $Z$ on a $G_p$-space $\mathcal M$ let $\mathcal A(Z)$ be the set of $S\in\mathfrak L$ such that $S$ (that is, $\mathbb 1_S$) is split by $(Z_F(v),Z_H(\varphi))$ for all $0\ne v\in V$ and finite $\varphi$ with $e^*_1(v)=0\ne\varphi(v)$. These pairs are opposite: by (X2) we may assume $\varphi(v)=1$, and Lemma~\ref{tf:lem:frame} for $(v,e_1-\varphi(e_1)v,\varphi,e^*_1)$ gives $h\in G_p$ with $he_0=v$, $\varphi\circ h=e^*_0$ and $e^*_1\circ h=e^*_1$, so that $(Z_F(v),Z_H(\varphi))=h\cdot(z_0,z'_0)$ by (X1).

\begin{proposition}[Positivity at the spare coordinate]\label{ub:inp:pos}
Let $\sigma=(d,X,X',(X'^\gamma,m))$ be a square with $d:\mathcal M\rightsquigarrow\mathcal M'$ and $l$ regular for $m$. The extension $E=(i,i',d_E)$ and the line family $Q$ of Proposition~\ref{ub:prop:ext} can be chosen such that, in addition,
\[
 \bigl\langle\mathbb 1_{i(S)},Q(e_0)\bigr\rangle\ge0\qquad\text{for every }S\in\mathcal A(X).
\]
\end{proposition}

We prove Proposition~\ref{ub:inp:pos} (\cite[\S60.2, (625)]{abcQ} over $\Q$) for the extension and the line family constructed in the proof of Proposition~\ref{ub:prop:ext}, in three steps: the indicators of $\mathcal A(X)$ pair to zero with the points of $X$ entering the definition of $\mathcal A(X)$ (Lemma~\ref{uc:lem:zero}); after the insertion of the spare coordinate, the same holds for the shifted index $2$ (Lemma~\ref{uc:lem:shift}); and the test (T1) of Proposition~\ref{tx:inp:wtest} then gives nonnegative pairings with the points of the plane family off the index $1$ and with its center (Lemma~\ref{uc:lem:test}).

Put $K_j=\ker e^*_j\subseteq V$. A finite form vanishing on $K_j$ is a multiple of $e^*_j$. For nonzero $v,v'\in V$ there is a finite $\varphi$ with $\varphi(v)\ne0\ne\varphi(v')$: with $v,v'\in V_{<N}$, the forms on $V_{<N}$ vanishing at $v$, resp.\ $v'$, are two proper subspaces of the dual of $V_{<N}$, whose union is not the whole dual; extend such a form by $\varphi(e_l)=0$ $(l\ge N)$.

\begin{lemma}[The test before the spare coordinate]\label{uc:lem:zero}
Let $Z$ be a system on a $G_p$-space $\mathcal M$ and $S\in\mathcal A(Z)$. Then
\[
 \langle\mathbb 1_S,Z_F(v)\rangle=0\quad(0\ne v\in K_1),\qquad\langle\mathbb 1_S,Z_H(\varphi)\rangle=0\quad(\varphi\text{ finite},\ \varphi\notin\F_pe^*_1).
\]
\end{lemma}

\begin{proof}
Let $0\ne v,v'\in K_1$ and $\varphi$ finite with $\varphi(v)\ne0\ne\varphi(v')$. As $S\in\mathcal A(Z)$,
\[
 \langle\mathbb 1_S,Z_F(v)\rangle=-\langle\mathbb 1_S,Z_H(\varphi)\rangle=\langle\mathbb 1_S,Z_F(v')\rangle .
\]
So $r:=\langle\mathbb 1_S,Z_F(v)\rangle$ does not depend on $0\ne v\in K_1$, and $\langle\mathbb 1_S,Z_H(\varphi)\rangle=-r$ for every finite $\varphi\notin\F_pe^*_1$ (such $\varphi$ is nonzero at some $v\in K_1$). For $i\ge2$, $e_i\in K_1$ and $e^*_i\notin\F_pe^*_1$, so $\langle\mathbb 1_S,z_i\rangle=r$ and $\langle\mathbb 1_S,z'_i\rangle=-r$.

Let $a=\|z_0\|^2$, $T_n=(\cdots(z_2\boxplus z_3)\boxplus\cdots)\boxplus z_{n+1}$ and $T'_n$ the same sum of $z'_2,\dots,z'_{n+1}$. We show $\|T_n\|^2=\|T'_n\|^2=na$ by induction on $n$; $T_1=z_2$, $T'_1=z'_2$ and $\|z'_2\|=\|z_2\|=\|z_0\|$ (Lemma~\ref{tf:lem:cross}(1)). Let $n\ge1$ and $k=n+2$.

By Lemma~\ref{tf:lem:cross}(1), $z_i,z'_i$ $(2\le i\le n+1)$ are split by the opposite pair $(z_k,z'_k)$ and $\langle z_k,z_i\rangle=\langle z'_k,z'_i\rangle=0$, $\|z_k\|=\|z'_k\|=\|z_0\|$; by Lemma~\ref{gm:lem:split}(3) and induction on the number of terms, $T_n,T'_n$ are split by $(z_k,z'_k)$ and $\langle z_k,T_n\rangle=\sum_{i=2}^{n+1}\langle z_k,z_i\rangle=0$, $\langle z'_k,T'_n\rangle=\sum_{i=2}^{n+1}\langle z'_k,z'_i\rangle=0$. Lemma~\ref{rp:lem:inner}(3),(1) give
\[
 \|T_{n+1}\|^2=\|T_n\|^2+\|z_k\|^2+2\langle z_k,T_n\rangle=(n+1)a,\qquad\|T'_{n+1}\|^2=\|T'_n\|^2+\|z'_k\|^2+2\langle z'_k,T'_n\rangle=(n+1)a .
\] By Lemma~\ref{rp:lem:inner}(3), \eqref{s7:eq:CS} and $\|\mathbb 1_S\|^2=\lambda(S)\le1$,
\[
 nr=\sum_{i=2}^{n+1}\langle\mathbb 1_S,z_i\rangle\le\langle\mathbb 1_S,T_n\rangle\le\sqrt{na},\qquad -nr=\sum_{i=2}^{n+1}\langle\mathbb 1_S,z'_i\rangle\le\langle\mathbb 1_S,T'_n\rangle\le\sqrt{na}.
\]
So $|r|\le\sqrt{a/n}$ for all $n\ge1$, and $r=0$.
\end{proof}

\begin{lemma}[The test after the spare coordinate]\label{uc:lem:shift}
Let $\mathcal N$, $\epsilon$, $\theta$ be as constructed in the proof of Lemma~\ref{ub:lem:cyc} for a weak equivariant map $d:\mathcal M\rightsquigarrow\mathcal M'$, $Z$ a system on $\mathcal M$, $Z_0=\epsilon_*Z$, $S\in\mathcal A(Z)$ and $L_0=\theta_*\mathbb 1_S=\mathbb 1_{\theta(S)}$. Then
\[
 \langle L_0,Z_{0,F}(w)\rangle=0\quad(0\ne w\in K_2),\qquad\langle L_0,Z_{0,H}(\chi)\rangle=0\quad(\chi\text{ finite},\ \chi\notin\F_pe^*_2).
\]
\end{lemma}

\begin{proof}
Let $\mathcal V$, $\psi$, $\zeta_n$ be as in the proof of Lemma~\ref{ub:lem:cyc}. Each $\zeta_n$ acts on $\mathcal M$ by an automorphism preserving normalized length, a comparison map, and $\theta(A)=\psi((\zeta_nA)_n)$, $\epsilon(A)=\psi((A)_n)$.

The families $(\zeta_n\cdot\mathbb 1_S)_n$ and $(y)_n$, for a point $y$ of $\mathcal M$, have constant laws, hence are square integrable along $\mathcal V$; by Lemma~\ref{lx:lem:upt}(3) their ultralimits are $\theta_*\mathbb 1_S$ and $\epsilon_*y$, and by Lemma~\ref{tt:lem:upair}, as the action preserves pairings,
\begin{equation}\label{uc:eq:lim}
 \langle L_0,\epsilon_*y\rangle=\lim_{\mathcal V}\langle\zeta_n\cdot\mathbb 1_S,y\rangle=\lim_{\mathcal V}\langle\mathbb 1_S,\zeta_n^{-1}\cdot y\rangle .
\end{equation}
Let $n\ge2$. As $\zeta_n^{-1}e_0=e_n$, $\zeta_n^{-1}e_{i+1}=e_i$ $(i<n)$ and $\zeta_n^{-1}e_l=e_l$ $(l>n)$,
\[
 e^*_1\circ\zeta_n^{-1}=e^*_2,\qquad\zeta_n(K_1)=K_2 .
\]
For $0\ne w\in K_2$, $\zeta_n^{-1}\cdot Z_F(w)=Z_F(\zeta_n^{-1}w)$ by (X1), with $0\ne\zeta_n^{-1}w\in K_1$. For finite $\chi\notin\F_pe^*_2$, $\zeta_n^{-1}\cdot Z_H(\chi)=Z_H(\chi\circ\zeta_n)$ by (X1); $\chi\circ\zeta_n$ is finite and, as $\chi$ is nonzero on $K_2=\zeta_n(K_1)$, nonzero on $K_1$, so $\chi\circ\zeta_n\notin\F_pe^*_1$.

Lemma~\ref{uc:lem:zero} gives $\langle\mathbb 1_S,\zeta_n^{-1}\cdot Z_F(w)\rangle=\langle\mathbb 1_S,\zeta_n^{-1}\cdot Z_H(\chi)\rangle=0$ for all $n\ge2$. As $\{n\ge2\}\in\mathcal V$, \eqref{uc:eq:lim} for $y=Z_F(w)$, $y=Z_H(\chi)$ gives the assertion.
\end{proof}

\begin{lemma}[Nonnegative pairings with a plane family]\label{uc:lem:test}
Let $d,X,X',z$ and $\mathcal T,i,U$ be as in Proposition~\ref{tx:inp:wtest}, $Y=i_*X$, $u_0=U(e_0)$, and $L$ a point of $\mathcal M$ with
\[
 \langle L,X_F(w)\rangle=0\quad(0\ne w\in K_2),\qquad\langle L,x'_0\rangle=0 .
\]
Then $\langle U(e_n),i_*L\rangle\ge0$ for every $n\ne1$, and $\langle b_U,i_*L\rangle\ge0$.
\end{lemma}

\begin{proof}
Let $n\ne1$, $g=g_{(0\,n)}$ ($g=1$ if $n=0$) and $h=g^\varsigma$. Then $g^2=1$, so $h^2=1$; $he_0=e_0$, $he_1=\varsigma ge_0=e_{n+1}$, and $h(\varsigma V)\subseteq\varsigma V\subseteq K_0$, so $e^*_0\circ h=e^*_0$. Hence
\[
 hd_s=e_0+se_{n+1}\ (s\in\F_p),\qquad hd_\infty=e_{n+1},\qquad he_0=e_0,
\]
all in $K_2$ as $n+1\ne2$. Put $L'=h\cdot L$. By (X1) and as the action preserves pairings,
\[
\begin{gathered}
 \langle L',X_F(d_s)\rangle=\langle L,X_F(hd_s)\rangle=0\ (s\in\mathsf P),\qquad\langle L',x_0\rangle=\langle L,x_0\rangle=0,\\
 \langle L',x'_0\rangle=\langle L,X_H(e^*_0\circ h)\rangle=0 .
\end{gathered}
\]
As $i$ is an equivariant morphism, $i_*$ preserves pairings and $i_*L'=h\cdot i_*L$; so $\langle i_*L',y_0\rangle+\langle i_*L',y'_0\rangle=0$, and $i_*L'$ is split by the opposite pair $(y_0,y'_0)$ (Lemma~\ref{gm:lem:split}(2)). By (T1) and (U1),
\[
 0=\sum_{s\in\mathsf P}\langle Y_F(d_s),i_*L'\rangle\le\langle u_0,h\cdot i_*L\rangle=\langle h\cdot u_0,i_*L\rangle=\langle g\star u_0,i_*L\rangle=\langle U(e_n),i_*L\rangle .
\]
By (U1), Lemma~\ref{tu:lem:center}(1) applies to the points $U(e_n)$ of $\mathcal T^\varsigma$ (setting of \S\ref{ap:ss:plane}); Lemma~\ref{tu:lem:center}(5) for $\xi=i_*L$ and $t=0$ gives $\langle b_U,i_*L\rangle\ge0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ub:inp:pos}]
Let $E$, $Q$ and the notation be as in the proof of Proposition~\ref{ub:prop:ext}, with $\mathcal N,\epsilon,\theta$ constructed as in the proof of Lemma~\ref{ub:lem:cyc}; so $i=j\circ\iota\circ\theta$ with $\iota=i_2\circ i_1$, $Q(e_0)=C_*u_0\boxplus j_*b'$ and $b'=i_{2*}b_{V_1}$ (Proposition~\ref{ua:prop:pair}(3),(4)).

Let $S\in\mathcal A(X)$, $L_0=\mathbb 1_{\theta(S)}$ and $L=\iota_*L_0=\mathbb 1_{\iota(\theta(S))}$, a point of $\mathcal T_0$; then $\mathbb 1_{i(S)}=j_*L$. Morphisms preserving normalized length preserve pairings (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:metric}(5)), and $\langle x,t\cdot y\rangle=t\langle x,y\rangle$ (Lemma~\ref{rp:lem:inner}(1)).

\emph{The center $b$.} By Proposition~\ref{ua:prop:pair}(4), $U$ is as in Proposition~\ref{tx:inp:wtest} for $(d_1,l\cdot X_1,l\cdot X'_1,z_a)$, with $X_1=i_{1*}X_0$, $X_0=\epsilon_*X$, the morphism $i_2$ and $Y=l\cdot\iota_*X_0$. By Lemma~\ref{uc:lem:shift} for $Z=X$ (with $e^*_0\notin\F_pe^*_2$),
\[
 \langle i_{1*}L_0,l\cdot X_{1,F}(w)\rangle=l\langle L_0,X_{0,F}(w)\rangle=0\quad(0\ne w\in K_2),\qquad\langle i_{1*}L_0,l\cdot x'_{1,0}\rangle=l\langle L_0,X_{0,H}(e^*_0)\rangle=0 .
\]
Lemma~\ref{uc:lem:test} for $i_{1*}L_0$ gives $\langle u_0,L\rangle\ge0$ $(n=0)$ and $\langle b,L\rangle\ge0$.

\emph{The center $b'$.} By Proposition~\ref{ua:prop:pair}(4) and Proposition~\ref{tz:prop:image}(3), $V_1$ is as in Proposition~\ref{tx:inp:wtest} for $\sigma_0^\vee$ and the system $l\cdot X_0^\vee$ on $\mathcal N^\tau$, with the morphism $i_1$. By Lemma~\ref{ty:lem:dual}(1),
\[
 X^\vee_{0,F}(w)=X_{0,H}(w^\flat),\qquad (X_0^\vee)'_0=x_{0,0}=X_{0,F}(e_0).
\]
For $0\ne w\in K_2$, $w\notin\F_pe_2$, so $w^\flat\notin\F_pe^*_2$; by Lemma~\ref{uc:lem:shift},
\[
 \langle L_0,l\cdot X^\vee_{0,F}(w)\rangle=l\langle L_0,X_{0,H}(w^\flat)\rangle=0\quad(0\ne w\in K_2),\qquad\langle L_0,l\cdot x_{0,0}\rangle=0 .
\]
Lemma~\ref{uc:lem:test} for $L_0$ gives $\langle b_{V_1},i_{1*}L_0\rangle\ge0$, and so $\langle b',L\rangle=\langle i_{2*}b_{V_1},i_{2*}i_{1*}L_0\rangle\ge0$.

\emph{Conclusion.} The pair $(b,b')$ is opposite (Proposition~\ref{ua:prop:pair}(1)). By Lemma~\ref{gm:lem:split}(2), $0\le\langle L,b\rangle+\langle L,b'\rangle\le0$; so $\langle L,b\rangle=\langle L,b'\rangle=0$ and $L$ is split by $(b,b')$. By (R2), $C_*L=j_*L$. By Lemma~\ref{rp:lem:inner}(3), \eqref{tn:eq:mono} for $C$ and the preceding steps,
\[
 \langle\mathbb 1_{i(S)},Q(e_0)\rangle\ge\langle j_*L,C_*u_0\rangle+\langle j_*L,j_*b'\rangle=\langle C_*L,C_*u_0\rangle+\langle L,b'\rangle\ge\langle L,u_0\rangle\ge0 .\qedhere
\]
\end{proof}

The extension and the line family of Proposition~\ref{ub:inp:pos} are those of Proposition~\ref{ub:prop:ext}, so they satisfy the equalities of Proposition~\ref{ub:prop:ext}(2); these equalities hold for every family $Q(w)=c_*U(w)\boxplus b'$ as in Proposition~\ref{tr:inp:line}. Of the equality for $\|\mathcal I(\mathsf P,(Q(d_s))_s;\infty)\|^2$, the proof of Proposition~\ref{ub:prop:step} below uses only the inequality $(p^2+1)\|Q(e_0)\|^2\le\|\mathcal I(\mathsf P,(Q(d_s))_s;\infty)\|^2$, through Lemma~\ref{tq:lem:M}(3).

\begin{lemma}\label{ub:lem:layer}
Let $x,z$ be points of a filtered space with $\bar z=0$. Then $\langle x,z\rangle=\int_\R\langle\mathbb 1_{x_{\ge a}},z\rangle\,da$.
\end{lemma}

\begin{proof}
For $S=x_{\ge a}$, $\mathbb 1_S$ has the steps $W,S,0$, and by \eqref{rp:eq:coupling} $\nu_{\mathbb 1_S,z}(\{1\}\times[b,\infty))=\lambda(x_{\ge a}\cap z_{\ge b})=\nu_{x,z}([a,\infty)\times[b,\infty))$; by Lemma~\ref{rp:lem:metric}(5), $\langle\mathbb 1_{x_{\ge a}},z\rangle=\int v\,\mathbb 1_{\{u\ge a\}}\,d\nu_{x,z}(u,v)$. As $\int|uv|\,d\nu_{x,z}\le\|x\|\|z\|$ and $\int v\,d\nu_{x,z}=\bar z=0$, Fubini's theorem gives
\[
 \int_\R\langle\mathbb 1_{x_{\ge a}},z\rangle\,da=\int v\Bigl(\int_0^\infty\mathbb 1_{\{u\ge a\}}\,da-\int_{-\infty}^0\mathbb 1_{\{u<a\}}\,da\Bigr)d\nu_{x,z}=\int v\bigl(u^+-u^-\bigr)\,d\nu_{x,z}=\langle x,z\rangle .\qedhere
\]
\end{proof}

\begin{proposition}\label{ub:prop:step}
Then the assertion of Proposition~\ref{tm:inp:step} holds.
\end{proposition}

\begin{proof}
Let $\sigma$, $l$ be as there and $c=r_l$.

\emph{The dual line.} By Lemma~\ref{tz:lem:wdual}(3), $\sigma^\vee$ is a square with measure $m$. Proposition~\ref{ub:prop:ext} for $\sigma^\vee$ gives an extension $E_1=(i_1,i'_1,d_1)$ of $\sigma^\vee$, $i_1:\mathcal M^\tau\to\mathcal T_1$, and a line family $R$ on $\mathcal T_1$.

As $\tau\circ\tau=\mathrm{id}$ (proof of Proposition~\ref{tz:prop:image}(3)), $E_1$ is an extension of $\sigma$ with $i_1:\mathcal M\to\mathcal T_1^\tau$ (Lemma~\ref{ty:lem:dual}(2)); put $\sigma_1=\sigma_{E_1}$, so $(\sigma^\vee)_{E_1}=\sigma_1^\vee$ (Lemma~\ref{tz:lem:wdual}(3)).

For finite $\varphi$ put $H_1(\varphi)=R(\varphi^\sharp)$, a point of $\mathcal T_1^\tau$. By (L1) for $R$ and \eqref{ty:eq:flat}, $g\cdot H_1(\varphi)=\tau(g)\cdot R(\varphi^\sharp)=R((\varphi\circ g^{-1})^\sharp)=H_1(\varphi\circ g^{-1})$ for the action of $\mathcal T_1^\tau$, and $H_1(c\varphi)=H_1(\varphi)$. As $(e^*_l)^\sharp=e_l$ and $(e^*_0+e^*_1)^\sharp=e_0+e_1$, (L2), (L3) for $R$ give
\[
 \langle H_1(e^*_0),H_1(e^*_1)\rangle=0,\qquad H_1(e^*_0+e^*_1)\boxplus H_1(e^*_1)=H_1(e^*_0)\boxplus H_1(e^*_1).
\]
By Proposition~\ref{ub:prop:ext}(1) for $\sigma^\vee$ and $(\varphi^\sharp)^\flat=\varphi$ \eqref{ty:eq:flat},
\[
 (d_1)_*H_1(\varphi)=(i'_{1*}X'^c)^\vee_F(\varphi^\sharp)=i'_{1*}X'^c_H(\varphi).
\]
Let $G$ be a bounded lift in $\sigma$. By Lemma~\ref{ub:lem:lifts}(2) and Proposition~\ref{ub:prop:ext}(3) for $\sigma^\vee$ and $G^\vee$, with Lemma~\ref{ty:lem:dual}, $H_1(e^*_0)=R(e_0)$ and $H_1(e^*_1)=R(e_1)$ are split by $(i_{1*}g'_0,i_{1*}g_0)$, hence by $(i_{1*}g_0,i_{1*}g'_0)$.

\emph{The line.} Proposition~\ref{ub:prop:ext} for $\sigma_1$, with the choice of Proposition~\ref{ub:inp:pos}, gives an extension $E_2=(i_2,i'_2,d_2)$ of $\sigma_1$, $i_2:\mathcal T_1^\tau\to\mathcal T$, and a line family $Q$ on $\mathcal T$. Put $E=E_2\circ E_1=(i,i',d_E)$, an extension of $\sigma$ with $\sigma_E=(\sigma_1)_{E_2}$ (Lemma~\ref{tm:lem:push}(1)), $X_E=i_*X$, $F^\alpha_k,H^\alpha_k$ the points of $(i'_*X'^\gamma,m)$, and
\[
 P_F(w)=Q(w)\quad(0\ne w\in V),\qquad P_H(\varphi)=i_{2*}H_1(\varphi)\quad(\varphi\text{ finite}).
\]
As $i_2$ is an equivariant morphism preserving normalized length, the identities of the preceding paragraph hold for $P_H$, with
\[
 (d_E)_*P_H(\varphi)=i'_{2*}(d_1)_*H_1(\varphi)=H^c(\varphi),
\]
where $H^c(\varphi)=i'_*X'^c_H(\varphi)$, and $P_H(e^*_0),P_H(e^*_1)$ are split by $(i_*g_0,i_*g'_0)$ for every bounded lift $G$ in $\sigma$. By Proposition~\ref{ub:prop:ext}(1), $(d_E)_*P_F(w)=i'_*X'^c_F(w)$.

\emph{Positivity.} Let $S=H_1(e^*_1)_{\ge a}$ and $0\ne v\in V$, $\varphi$ finite with $e^*_1(v)=0\ne\varphi(v)$, and $h$ as in the definition of $\mathcal A(Z)$ before Proposition~\ref{ub:inp:pos}. As $e^*_1\circ h=e^*_1$,
\[
 h\cdot H_1(e^*_1)=H_1(e^*_1\circ h^{-1})=H_1(e^*_1).
\]
By Lemma~\ref{ub:lem:lifts}(1), the preceding paragraph for $G=X$ gives that $H_1(e^*_1)$ is split by $(x_{1,0},x'_{1,0})$, the zeroth pair of $X_1=i_{1*}X$; applying $h$, it is split by $(X_{1,F}(v),X_{1,H}(\varphi))$, and so are its steps.

So $S\in\mathcal A(X_1)$. The steps of $P_H(e^*_1)$ are the $i_2(S)$, and $\overline{Q(e_0)}=0$ by (L2); by Lemma~\ref{ub:lem:layer} and Proposition~\ref{ub:inp:pos} for $\sigma_1$,
\[
 \langle P_H(e^*_1),Q(e_0)\rangle=\int_\R\bigl\langle\mathbb 1_{i_2(H_1(e^*_1)_{\ge a})},Q(e_0)\bigr\rangle\,da\ge0 .
\]

\emph{$P$ is a system.} (X1), (X2): (L1) and the equivariance of $P_H$. (X3): $\overline{P_F(e_0)}=0$ by (L2). By \eqref{tn:eq:mono}, \eqref{tz:eq:calc} and as $d_E$ preserves norms, $\|P_F(e_0)\|^2=\|P_H(e^*_0)\|^2=\langle c,c\rangle_m$ and $\langle P_F(e_0),P_H(e^*_0)\rangle\le\langle F^c_0,H^c_0\rangle=-\langle c,c\rangle_m$; by Lemma~\ref{rp:lem:inner}(3), $\|P_F(e_0)\boxplus P_H(e^*_0)\|^2\le0$, so they are opposite. (X4): $\langle P_F(e_0),P_F(e_1)\rangle=0$ by (L2), $\langle P_H(e^*_0),P_H(e^*_1)\rangle=0$ by the dual line, and
\[
 0\le\langle P_F(e_0),P_H(e^*_1)\rangle\le\langle F^c_0,H^c_1\rangle=0
\]
by the positivity, \eqref{tn:eq:mono} and \eqref{tz:eq:calc}. (X5): (L3) and the shear identity of $P_H$.

\emph{Conclusion.} $d_E$ carries $P$ to $i'_*X'^c$. Let $G$ be a bounded lift in $\sigma$. By Proposition~\ref{ub:prop:ext}(3) for $\sigma_1$ and $G_1=i_{1*}G$ (Lemma~\ref{tm:lem:push}(3)) and the splitting of $P_H(e^*_0),P_H(e^*_1)$, the four points of $P$ at $e_0,e_1,e^*_0,e^*_1$ are split by $(i_*g_0,i_*g'_0)$: $P$ is split by $i_*G$, hence $i_*G$ is split by $P$ (Lemma~\ref{te:lem:split}(3)).

For $G=X$ (Lemma~\ref{ub:lem:lifts}(1)), $X_E$ is split by $P$; so $P$ is a lift of $c=r_l$ in $\sigma_E$. By Proposition~\ref{ub:prop:ext}(2) and \eqref{tq:eq:M}, $\mathcal M(P)=\|\mathcal I(\mathsf P,(Q(d_s))_s;\infty)\|^2=(p^2+1)\|P_F(e_0)\|^2$, and $P$ is extremal by Lemma~\ref{tq:lem:M}(3).
\end{proof}


\clearpage
\paperpart{Plane families and weighted evaluation}\label{part:plane}
\medskip\noindent The extension step for a weight family reduces to the choice of an extremal partner. We compare two evaluations of a plane family and derive the lower bound needed for the plane inequality.

\section{Extremal partners and plane families}\label{nf:heading439}
\sectionopening{In this section, we first fix one extremal partner. The gradings at invariant points then give the estimates at the center. We begin in \S\ref{tq:sss:finite} with one extremal partner: reduction to plane families.}

\subsection{One extremal partner: reduction to plane families}\label{tq:sss:finite}
We prove the statement of Proposition~\ref{tm:inp:finite} from two statements: the existence, after a weak equivariant map into a shifted $G_p$-space, of a plane family for the image of the distinguished system whose center is small (Proposition~\ref{tq:inp:plane}), and the completion of such a plane family to an extremal system after a second weak equivariant map (Proposition~\ref{tq:inp:complete}, proved from the existence of gradings at fixed points, Proposition~\ref{tr:inp:grade}, the line family at the center, Proposition~\ref{tu:prop:line}, which rests on the norm comparison at the center, Proposition~\ref{tr:inp:line}, and the completion of a line family, Proposition~\ref{tr:inp:dual}).

We define the shift of $G_p$-spaces and systems and prove that it preserves energies (Lemma~\ref{tq:lem:shift}), we define plane families and their centers (Definition~\ref{tq:def:plane}), we prove a criterion for the energy condition by one distance (Lemma~\ref{tq:lem:crit}), the energy identity $\mathcal M(X)=\frac{(p+1)^2}2\|x_0\|^2+S(X)^2$ with the resulting criterion for extremality (Lemma~\ref{tq:lem:M}), the invariance of centers (Lemma~\ref{tr:lem:center}), the convergence of the means of symmetric sequences to the minimizer of $y\mapsto\limsup_i\operatorname{dist}(y,x_i)^2$ for a sequence $(x_i)$, with the variance inequality and the pairing identities of centers (Lemma~\ref{tu:lem:center}), a calculus at opposite pairs (Lemma~\ref{tu:lem:rules}), the successive sums of the lines at a center and the tail inequality (Lemma~\ref{tu:lem:tail}), the bound for the projective interpolation of points with equal norms and equal pairings with its equality case (Lemma~\ref{tv:lem:eqpair}), opposite pairs at a grading and the pairings of the center with balanced systems (Lemmas~\ref{tv:lem:gpair}, \ref{tv:lem:bal}), the norm comparison at the center (Proposition~\ref{tr:inp:line}) and the lower bound $\frac12S(Y)^2\le\|b_U\boxplus\lambda_p\cdot y'_0\|^2$ for every plane family (Lemma~\ref{tv:lem:half}); we construct gradings at fixed points as ultraproducts of the graded spaces of \S\ref{lx:sss:grade} (Lemmas~\ref{tt:lem:gpts}, \ref{tt:lem:upair}, \ref{tt:lem:box}, Propositions~\ref{tt:prop:grade}, \ref{tr:inp:grade}), and we complete line families closed at infinity to systems by successive sums over subspaces and gradings along them (Lemmas~\ref{tt:lem:T}, \ref{tt:lem:hyp}, Proposition~\ref{tr:inp:dual}).

We use Definitions~\ref{mp:def:lh}, \ref{sp:def:energy}, \ref{td:def:weak}, the jet structures of Theorem~\ref{jt:thm:jet} and Proposition~\ref{jt:inp:jet} with \eqref{gi:eq:CS}, \eqref{gi:eq:Jnorm}, Lemmas~\ref{pl:lem:offnode}, \ref{tf:lem:cross}, \ref{tn:lem:opp}, \ref{tn:lem:pair}(2), \eqref{s7:eq:CS}, Lemmas~\ref{mp:lem:interp}, \ref{rp:lem:metric}(5), \ref{rp:lem:inner}, \ref{gm:lem:split}, \ref{gn:lem:I3}, \ref{wl:lem:transl}, \ref{te:lem:split}, \ref{tf:lem:frame}, \ref{tf:lem:mid}, \ref{tj:lem:S}(1), \ref{tn:lem:image}(1),(2), \ref{tn:lem:S}(2), \eqref{tn:eq:mono}, \eqref{tn:eq:Sup}, \eqref{tm:eq:scal}, the projective interpolation of Proposition~\ref{gm:prop:satproj}, and the monotonicity of energies along weak equivariant maps, Proposition~\ref{tm:inp:carry}(4).

Throughout, $p$ is odd and $K=\overline\F_p$ (\S\ref{mp:sss:defs}), $\mathsf P=\mathbb P^1(\F_p)$, $k=p+1$, $\lambda_p=\frac{p+1}2$ (Definition~\ref{sp:def:energy}(3)), and for a system $X$ we write $x_i=X_F(e_i)$, $x'_i=X_H(e^*_i)$ ($i\in\N$) and similarly $y_i,y'_i,z_i,z'_i,\dots$ for systems $Y,Z,\dots$. For a system $X$ on a $G_p$-space put
\begin{equation}\label{tq:eq:M}
 \mathcal M(X)=\bigl\|\mathcal I\bigl(\mathsf P,(X_F(d_s))_{s\in\mathsf P};\infty\bigr)\bigr\|^2 ,
\end{equation}
which is defined by Proposition~\ref{gm:prop:satproj}(2).

\emph{The shift.} Let $\varsigma,\varsigma':V\to V$ be the linear maps with $\varsigma e_l=e_{l+1}$, $\varsigma'e_{l+1}=e_l$ ($l\in\N$) and $\varsigma'e_0=0$; so $\varsigma'\varsigma=1$. For $g\in G_p$ let $g^\varsigma:V\to V$ be the linear map with
\[
 g^\varsigma e_0=e_0,\qquad g^\varsigma(\varsigma v)=\varsigma(gv)\quad(v\in V).
\]
For a $G_p$-space $\mathcal M$ let $\mathcal M^\varsigma$ be the same filtered space with the action $g\star A=g^\varsigma A$. For a system $X$ on $\mathcal M$ let $X^\varsigma$ consist of the points
\[
 X^\varsigma_F(d)=X_F(\varsigma d)\quad(0\ne d\in V),\qquad X^\varsigma_H(\varphi)=X_H(\varphi\circ\varsigma')\quad(\varphi\text{ finite}).
\]

\begin{lemma}\label{tq:lem:shift}
Let $\mathcal M$ be a $G_p$-space and $X$ a system on $\mathcal M$.
\begin{enumerate}
\item $g\mapsto g^\varsigma$ is a homomorphism $G_p\to G_p$, and $\mathcal M^\varsigma$ is a $G_p$-space.
\item $X^\varsigma$ is a system on $\mathcal M^\varsigma$ with $X^\varsigma_F(e_0)=x_1$ and $X^\varsigma_H(e^*_0)=x'_1$.
\item There is $h\in G_p$ with $(X^\varsigma)^\circ(s)=h\cdot X^\circ(s)$ for all $s\in\mathsf P$ and every system $X$; in particular $S(X^\varsigma)=S(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\varsigma$ is injective with image $\sum_{l\ge1}\F_pe_l$ and $V=\F_pe_0\oplus\varsigma V$, so $g^\varsigma$ is well defined and linear; $(gg')^\varsigma=g^\varsigma g'^\varsigma$ on $e_0$ and on $\varsigma V$, and $1^\varsigma=1$, so $g^\varsigma$ is bijective with inverse $(g^{-1})^\varsigma$.

If $ge_l=e_l$ for $l\ge n$, then $g^\varsigma e_{l+1}=\varsigma ge_l=e_{l+1}$ for $l\ge n$. So $g^\varsigma\in G_p$, and $g\star A=g^\varsigma A$ is an action of $G_p$ by automorphisms preserving normalized length.

(2) For finite $\varphi$, $\varphi\circ\varsigma'$ is finite: it is nonzero as $\varsigma'$ is onto, and $(\varphi\circ\varsigma')(e_{l+1})=\varphi(e_l)$. We check (X1)--(X5) of Definition~\ref{mp:def:lh} for the action $\star$. (X1): $g^\varsigma\varsigma=\varsigma g$ gives
\[
 g\star X^\varsigma_F(d)=X_F(g^\varsigma\varsigma d)=X_F(\varsigma gd)=X^\varsigma_F(gd).
\]

Further $\varsigma'(g^\varsigma)^{-1}=g^{-1}\varsigma'$: both vanish at $e_0$ (as $(g^\varsigma)^{-1}e_0=e_0$), and
\[
 \varsigma'(g^{-1})^\varsigma\varsigma v=\varsigma'\varsigma g^{-1}v=g^{-1}v=g^{-1}\varsigma'\varsigma v.
\]
Hence, by (X1) for $X$,
\[
 g\star X^\varsigma_H(\varphi)=X_H\bigl(\varphi\circ\varsigma'\circ(g^\varsigma)^{-1}\bigr)=X_H(\varphi\circ g^{-1}\circ\varsigma')=X^\varsigma_H(\varphi\circ g^{-1}).
\]
(X2) is (X2) for $X$. By Lemma~\ref{tf:lem:frame} with $(u,v,\varphi,\psi)=(e_1,e_2,e^*_1,e^*_2)$ there is $h\in G_p$ with
\begin{equation}\label{tq:eq:h}
 he_0=e_1,\quad he_1=e_2,\quad e^*_0\circ h^{-1}=e^*_1,\quad e^*_1\circ h^{-1}=e^*_2 .
\end{equation}
Since $e^*_0\circ\varsigma'=e^*_1$ and $e^*_1\circ\varsigma'=e^*_2$, (X1) for $X$ gives
\[
 X^\varsigma_F(e_0)=x_1=h\cdot x_0,\quad X^\varsigma_F(e_1)=h\cdot x_1,\quad X^\varsigma_F(e_0+e_1)=h\cdot X_F(e_0+e_1),
\]
\[
 X^\varsigma_H(e^*_0)=x'_1=h\cdot x'_0,\quad X^\varsigma_H(e^*_1)=h\cdot x'_1,\quad X^\varsigma_H(e^*_0+e^*_1)=h\cdot X_H(e^*_0+e^*_1).
\]
The action of $h$ is an automorphism of the filtered space $\mathcal M$ preserving normalized length; by Lemma~\ref{mp:lem:interp}(1), $y\mapsto h\cdot y$ preserves laws (hence means), pairings, $\boxplus$ and $0$. So (X3)--(X5) for $X^\varsigma$ follow from (X3)--(X5) for $X$; opposite points are those with $y\boxplus y'=0$ (\S\ref{gm:sss:model}).

(3) Let $h$ be as in \eqref{tq:eq:h}. For $s\in\F_p$, $\varsigma d_s=e_1+se_2=hd_s$ and $\varphi_s\circ\varsigma'=se^*_1-e^*_2=\varphi_s\circ h^{-1}$; also $\varsigma d_\infty=e_2=hd_\infty$ and $\varphi_\infty\circ\varsigma'=e^*_1=\varphi_\infty\circ h^{-1}$. By (X1) and Lemma~\ref{mp:lem:interp}(1),
\[
 (X^\varsigma)^\circ(s)=\tfrac12\cdot\bigl(X_F(hd_s)\boxplus X_H(\varphi_s\circ h^{-1})\bigr)=\tfrac12\cdot\bigl(h\cdot X_F(d_s)\boxplus h\cdot X_H(\varphi_s)\bigr)=h\cdot X^\circ(s)\qquad(s\in\mathsf P).
\]
Since the energy depends only on the filtered space and the points, Lemma~\ref{mp:lem:interp}(3),(1) and Proposition~\ref{gm:prop:satproj}(2) give $S(X^\varsigma)=\|\mathcal I(\mathsf P,h\cdot X^\circ;\infty)\|=\|h\cdot\mathcal I(\mathsf P,X^\circ;\infty)\|=S(X)$.
\end{proof}

\begin{definition}\label{tq:def:plane}
Let $Y$ be a system on a $G_p$-space $\mathcal N$.
\begin{enumerate}
\item A \emph{plane family} for $Y$ is a family $U=(U(d))_{0\ne d\in V}$ of points of $\mathcal N$ such that, for $g\in G_p$, $c\in\F_p^\times$ and $0\ne d\in V$:
\begin{enumerate}
\item[(U1)] $g\star U(d)=g^\varsigma\cdot U(d)=U(gd)$ and $U(cd)=U(d)$, where $\star$ is the action of $\mathcal N^\varsigma$;
\item[(U2)] $\|U(e_0)\|^2=\mathcal M(Y)$ and $\overline{U(e_0)}=0$;
\item[(U3)] $\langle U(e_0),y_0\rangle+\langle U(e_0),y_1\rangle=(p+1)\|y_0\|^2$;
\item[(U4)] $(p^2+p+1)\bigl(\mathcal M(Y)-p\|y_0\|^2\bigr)\le\bigl\|\mathcal I\bigl(\mathsf P,\bigl(U(d_s)\boxplus\tfrac p{p+1}\cdot y'_0\bigr)_{s\in\mathsf P};\infty\bigr)\bigr\|^2$;
\item[(U5)] $Y$ is balanced for $U$ in the sense of (2).
\end{enumerate}
\item A system $Z$ on $\mathcal N$ is \emph{balanced} for a family $U$ as in (1) if $\langle U(e_0),z_i\rangle+\langle U(e_0),z'_i\rangle\ge0$ for $i=0,1,2$.
\item For a family $U$ as in (1) put $s_0=0$, $s_{n+1}=s_n\boxplus U(e_n)$ and $c_n=(n+1)^{-1}\cdot s_{n+1}$ ($n\in\N$). If $(c_n)$ converges, its limit $b_U$ is the \emph{center} of $U$.
\end{enumerate}
\end{definition}

For opposite $z_i,z'_i$ and every point $w$, $\langle w,z_i\rangle+\langle w,z'_i\rangle\le0$ (Lemma~\ref{gm:lem:split}(2)); so the condition of (2) is the equality case for $w=U(e_0)$ and $i=0,1,2$. By (U1), $U$ is a family of points of the shifted space $\mathcal N^\varsigma$ (Lemma~\ref{tq:lem:shift}(1)), equivariant for its action; the system $Y$ lives on $\mathcal N$. In \cite[\S\S 56.4, 57.2]{abcQ} (over $\Q$), plane families are the families $U(d)$ of \S57.2 there, and the center is the point $b$ of \S56.4 there.

\begin{lemma}\label{tq:lem:crit}
Let $X,P$ be systems on a $G_p$-space such that $X$ is split by $P$, $P$ is extremal and
\[
 2\operatorname{dist}\bigl(p_0,\lambda_p\cdot x_0\bigr)^2\le S(X)^2 .
\]
Then $(X,P)$ satisfies the energy condition, and $\operatorname{dist}\bigl((p+1)\cdot X^\circ(\infty),2\cdot P^\circ(\infty)\bigr)^2=2\operatorname{dist}(p_0,\lambda_p\cdot x_0)^2$.
\end{lemma}

\begin{proof}
Put $c=\langle p_0,x_0\rangle$. By Lemma~\ref{te:lem:split}(3), $P$ is split by $X$, so Lemma~\ref{tf:lem:mid}(2) for $(X,Z)=(X,P)$ gives $\langle P^\circ(\infty),X^\circ(\infty)\rangle=\frac c2$; for $(X,Z)=(X,X)$ and $(P,P)$ (Lemma~\ref{te:lem:split}(1)) it gives
\[
 \|X^\circ(\infty)\|^2=\frac12\|x_0\|^2,\qquad \|P^\circ(\infty)\|^2=\frac12\|p_0\|^2.
\]
By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(a,b)^2=\|a\|^2+\|b\|^2-2\langle a,b\rangle$, and by Lemma~\ref{rp:lem:inner}(1),
\begin{align*}
 \operatorname{dist}\bigl(k\cdot X^\circ(\infty),2\cdot P^\circ(\infty)\bigr)^2&=\tfrac{k^2}2\|x_0\|^2+2\|p_0\|^2-2kc=\tfrac12\bigl(k^2\|x_0\|^2+4\|p_0\|^2-4kc\bigr),\\
 \operatorname{dist}(p_0,\lambda_p\cdot x_0)^2&=\|p_0\|^2+\tfrac{k^2}4\|x_0\|^2-kc=\tfrac14\bigl(k^2\|x_0\|^2+4\|p_0\|^2-4kc\bigr).
\end{align*}
This is the identity. With the hypothesis and Lemma~\ref{tj:lem:S}(1) for $L=P$,
\[
 S(X)^2\le\operatorname{dist}\bigl(k\cdot X^\circ(\infty),2\cdot P^\circ(\infty)\bigr)^2=2\operatorname{dist}(p_0,\lambda_p\cdot x_0)^2\le S(X)^2 ,
\]
so $S(X)=\operatorname{dist}(k\cdot X^\circ(\infty),2\cdot P^\circ(\infty))$, and $(X,P)$ satisfies Definition~\ref{sp:def:energy}(2).
\end{proof}

\begin{lemma}\label{tq:lem:M}
\begin{enumerate}
\item Let $N\subseteq\mathsf P$, $s\in\mathbb P^1(K)$, $(n,n')$ a pair of opposite points and $z=(z_v)_{v\in N}$ points split by $(n,n')$. Then $\langle\mathcal I(N,z;s),n\rangle=\sum_{v\in N}\langle z_v,n\rangle$.
\item For every system $X$ on a $G_p$-space, $\mathcal M(X)=\frac{k^2}2\|x_0\|^2+S(X)^2$.
\item If $X$ is a system with $(p^2+1)\|x_0\|^2\le\mathcal M(X)$, then $X$ is extremal.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $I=\mathcal I(N,z;s)$. By Lemma~\ref{gn:lem:I3} for $y=n$ and $y=n'$, and by Lemma~\ref{gm:lem:split}(2) for the points $z_v$ and $I$,
\[
 \sum_v\langle z_v,n\rangle\le\langle I,n\rangle,\qquad\sum_v\langle z_v,n'\rangle\le\langle I,n'\rangle,\qquad 0=\sum_v\bigl(\langle z_v,n\rangle+\langle z_v,n'\rangle\bigr)\le\langle I,n\rangle+\langle I,n'\rangle\le0 .
\]
So both inequalities on the left are equalities.

(2) Put $a=\|x_0\|^2$, $V=V_X=x_0\boxplus x_1$, $V'=V'_X$ and $I=\mathcal I(\mathsf P,X^\circ;\infty)$, so $\|I\|=S(X)$. By \eqref{te:eq:swap}, \eqref{wl:eq:g} and the invariance of norms under $G_p$, $\|x_1\|^2=\|X_F(d_s)\|^2=a$ ($s\in\mathsf P$); by Lemma~\ref{rp:lem:inner}(3) and (X4), $\|V\|^2=2a$.

As $X$ is split by $X$ (Lemma~\ref{te:lem:split}(1)), Lemma~\ref{tf:lem:mid} for $Z=X$ gives: $\|X^\circ(s)\|^2=\frac a2$ by (2); $(V,V')$ is opposite and $X^\circ(s)$ is split by it by (3); $X_F(d_s)=X^\circ(s)\boxplus\frac12\cdot V$ by (4). By Lemma~\ref{rp:lem:inner}(1),(3),
\[
 a=\|X_F(d_s)\|^2=\tfrac a2+\tfrac14\cdot2a+\langle X^\circ(s),V\rangle,\qquad\text{so}\qquad\langle X^\circ(s),V\rangle=0\quad(s\in\mathsf P).
\]
By Lemma~\ref{wl:lem:transl} for $N=\mathsf P$ ($|\mathsf P|=k$) and $c=\frac12$, $I$ is split by $(V,V')$ and $\mathcal I(\mathsf P,(X_F(d_s))_s;\infty)=I\boxplus\frac k2\cdot V$. By (1), $\langle I,V\rangle=\sum_s\langle X^\circ(s),V\rangle=0$. With Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \mathcal M(X)=\bigl\|I\boxplus\tfrac k2\cdot V\bigr\|^2=\|I\|^2+\tfrac{k^2}4\|V\|^2+k\langle I,V\rangle=S(X)^2+\tfrac{k^2}2a .
\]

(3) By (2) and $\|X^\circ(\infty)\|^2=\frac a2$,
\[
 S(X)^2=\mathcal M(X)-\tfrac{(p+1)^2}2a\ge\Bigl(p^2+1-\tfrac{(p+1)^2}2\Bigr)a=\tfrac{(p-1)^2}2a=(p-1)^2\|X^\circ(\infty)\|^2 .
\]
With \eqref{tn:eq:Sup}, $S(X)=(p-1)\|X^\circ(\infty)\|$, that is, $X$ is extremal (Definition~\ref{sp:def:energy}(1)).
\end{proof}

\begin{lemma}\label{tr:lem:center}
Let $U$ be a plane family for a system $Y$ on a $G_p$-space $\mathcal N$ whose center $b_U$ exists. Then $\|U(d)\|=\|U(e_0)\|$ for $0\ne d\in V$, and $g\star b_U=b_U$ for all $g\in G_p$.
\end{lemma}

\begin{proof}
The action $\star$ of $\mathcal N^\varsigma$ is by automorphisms preserving normalized length (Lemma~\ref{tq:lem:shift}(1)); so each $g\star$ is an isometry of the points commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)). For $0\ne d\in V$ choose $n$ with $d\in V_{<n}$, a basis $d,f_1,\dots,f_{n-1}$ of $V_{<n}$, and $h\in G_p$ with $he_0=d$, $he_i=f_i$ ($0<i<n$), $he_l=e_l$ ($l\ge n$); by (U1), $U(d)=h\star U(e_0)$, so $\|U(d)\|=\|U(e_0)\|=:u$.

Let $g\in G_p$ and $m$ with $ge_l=e_l$ for $l\ge m$. By (U1), $g\star s_{n+1}$ is obtained from the points $U(ge_j)$ ($j\le n$) by the same successive sums as $s_{n+1}$ from the $U(e_j)$; by Lemma~\ref{rp:lem:inner}(5) and $U(ge_j)=U(e_j)$ for $j\ge m$,
\[
 \operatorname{dist}(g\star s_{n+1},s_{n+1})\le\sum_{j<m}\operatorname{dist}\bigl(U(ge_j),U(e_j)\bigr)\le2mu\qquad(n\ge m).
\]
By ($\Phi$1), $\operatorname{dist}(g\star c_n,c_n)\le\frac{2mu}{n+1}\to0$. As $g\star$ is continuous, $g\star b_U=\lim_ng\star c_n=\lim_nc_n=b_U$.
\end{proof}

\begin{proposition}[Plane family with a small center]\label{tq:inp:plane}
Let $\mathcal M$ be a $G_p$-space, $I$ a finite set, $(G_k)_{k\in I}$ systems on $\mathcal M$ such that $G_k$ is split by $G_{k'}$ for all $k,k'\in I$, and $k_0\in I$. There are a $G_p$-space $\mathcal N$, a weak equivariant map $\delta:\mathcal M\rightsquigarrow\mathcal N^\varsigma$, systems $Y_k$ ($k\in I$) on $\mathcal N$ and a plane family $U$ for $Y_{k_0}$ such that $\delta$ carries $G_k$ to $Y_k^\varsigma$ and $Y_k$ is balanced for $U$ for every $k\in I$, the center $b_U$ exists, and, with $y'_{0}=(Y_{k_0})_H(e^*_0)$,
\[
 \bigl\|b_U\boxplus\lambda_p\cdot y'_0\bigr\|^2\le\tfrac12\,S(Y_{k_0})^2 .
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{ap:ss:plane}.
\end{proof}

In \cite[\S\S 56.4, 57.2--58.8]{abcQ} (over $\Q$), approximate plane families are obtained from weighted evaluation and incidence estimates (\S58 there), an exact one is extracted in an ultrapower, and the bound $\|b_U\boxplus\lambda_p\cdot y'_0\|^2\le\frac12S^2$ is the inequality $\|u\|^2\le E/2$ of \S57.2 there; the shift $\varsigma$ is the passage to the tail coordinates $e_1,e_2,\dots$ in \S57.2 there.

\emph{Gradings and line families.} For a point $b$ of a $G_p$-space and points $x,y$ put $d_b(x,y)=\lim_{t\to\infty}\operatorname{dist}(x\boxplus t\cdot b,y\boxplus t\cdot b)$ (Lemma~\ref{ex:inp:quot}(1)). For $n\ge1$ let $g_{(0\,n)}\in G_p$ be the element $g_\pi$ of \eqref{tf:eq:perm} for the transposition $\pi$ of $0$ and $n$.

\begin{definition}\label{tr:def:grade}
Let $\mathcal N$ be a $G_p$-space.
\begin{enumerate}
\item Let $b$ be a point of $\mathcal N$ with $g\cdot b=b$ for all $g\in G_p$. A \emph{grading of $\mathcal N$ at $b$} is a triple $(\mathcal N_1,c,b')$ of a $G_p$-space $\mathcal N_1$, a weak equivariant map $c:\mathcal N\rightsquigarrow\mathcal N_1$ and a point $b'$ of $\mathcal N_1$ with $g\cdot b'=b'$ for all $g\in G_p$, such that for all points $x,y$ of $\mathcal N$:
\begin{enumerate}
\item[(Gr1)] $c_*b$ and $b'$ are opposite;
\item[(Gr2)] $c_*x$ is split by $(c_*b,b')$;
\item[(Gr3)] $\langle c_*x,c_*b\rangle=\langle x,b\rangle$;
\item[(Gr4)] $\operatorname{dist}(c_*x,c_*y)=d_b(x,y)$.
\end{enumerate}
\item A \emph{line family} on $\mathcal N$ is a family $Q=(Q(d))_{0\ne d\in V}$ of points of $\mathcal N$ such that, for $g\in G_p$, $c\in\F_p^\times$ and $0\ne d\in V$:
\begin{enumerate}
\item[(L1)] $g\cdot Q(d)=Q(gd)$ and $Q(cd)=Q(d)$;
\item[(L2)] $\overline{Q(e_0)}=0$ and $\langle Q(e_0),Q(e_1)\rangle=0$;
\item[(L3)] $Q(e_0+e_1)\boxplus Q(e_1)=Q(e_0)\boxplus Q(e_1)$.
\end{enumerate}
It is \emph{closed at infinity} if $\langle Q(e_0),\xi\rangle\le0$ for every point $\xi$ of $\mathcal N$ such that $g_{(0\,n)}\cdot\xi=\xi$ for all sufficiently large $n$.
\end{enumerate}
\end{definition}

For a system $Y$ and a plane family $U$ for $Y$ with center $b_U$, $b_U$ is fixed by the action $\star$ of $\mathcal N^\varsigma$ (Lemma~\ref{tr:lem:center}), so gradings of $\mathcal N^\varsigma$ at $b_U$ are defined. A line family consists of the points at the vectors of a system without the points at the forms: by (X1)--(X5) and Lemma~\ref{te:lem:split}(1), $(X_F(d))_d$ is a line family for every system $X$.

\emph{Gradings by ultraproducts.} We construct gradings at fixed points from the graded spaces $\operatorname{gr}_\Gamma$ of \S\ref{lx:sss:grade} along the point $b$ and an ultrafilter on finite sets of cuts, with the ultraproducts and ultralimits of Lemmas~\ref{lx:lem:ultra}, \ref{lx:lem:upt}. In the setting of \S\ref{lx:sss:grade} (with $(\mathcal M,V)=(\mathcal N,b)$), for a point $y$ of $\operatorname{gr}_\Gamma\mathcal N$ and $k\le r$ let $\mu^k_y$ be the first marginal of $\nu^k_{y,y}$ of \eqref{lx:eq:comp}, so that
\begin{equation}\label{tt:eq:mu}
 \mu^k_y([a,\infty))=\lambda(y^k_{\ge a})-\lambda(U_{k+1}),\qquad \sum_{k\le r}\mu^k_y=\operatorname{law}(y),\qquad \bar y_k=\int u\,d\mu^k_y ,
\end{equation}
and, with $m_k=\lambda(U_k)-\lambda(U_{k+1})$, put $\Xi_\Gamma=T_{-c}0$ and $\Xi'_\Gamma=T_c0$.

\begin{lemma}\label{tt:lem:gpts}
In the setting of \S\ref{lx:sss:grade}, let $y$ be a point of $\operatorname{gr}_\Gamma\mathcal M$, $c'\in\R^{r+1}$ and $x$ a point of $\mathcal M$.
\begin{enumerate}
\item $\nu_{y,T_{c'}0}=\sum_{k\le r}\mu^k_y\otimes\delta_{-c'_k}$; hence $\langle y,T_{c'}0\rangle=-\sum_kc'_k\bar y_k$ and $\|T_{c'}0\|^2=\sum_km_kc'^2_k$.
\item $\langle y,\Xi_\Gamma\rangle+\langle y,\Xi'_\Gamma\rangle=0$, $\|\Xi_\Gamma\|=\|\Xi'_\Gamma\|$, $\langle\Xi_\Gamma,\Xi'_\Gamma\rangle=-\|\Xi'_\Gamma\|^2$, and $\operatorname{law}(\Xi'_\Gamma)$ is the image of $\operatorname{law}(\Xi_\Gamma)$ under $u\mapsto-u$.
\item $\operatorname{dist}(R_{\Gamma*}V,\Xi_\Gamma)=\operatorname{dist}(V,V^\Gamma)$ and $\bigl|\langle R_{\Gamma*}x,\Xi_\Gamma\rangle-\langle x,V\rangle\bigr|\le\|x\|\operatorname{dist}(V,V^\Gamma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The zero point of $\operatorname{gr}_\Gamma\mathcal M$ has the steps $(U_k)_k$ ($s\le0$) and $(U_{k+1})_k$ ($s>0$); so $(T_{c'}0)^k_{\ge b}$ is $U_k$ if $b\le-c'_k$ and $U_{k+1}$ otherwise. By Lemma~\ref{lx:lem:gr}(1) and \eqref{tt:eq:mu},
\[
 \lambda_{\operatorname{gr}}\bigl(y_{\ge a}\cap(T_{c'}0)_{\ge b}\bigr)=\sum_{k\le r}\bigl[b\le-c'_k\bigr]\bigl(\lambda(y^k_{\ge a})-\lambda(U_{k+1})\bigr)=\sum_{k\le r}\bigl(\mu^k_y\otimes\delta_{-c'_k}\bigr)\bigl([a,\infty)\times[b,\infty)\bigr).
\]
The right side is a probability measure (as $\sum_k\mu^k_y=\operatorname{law}(y)$); uniqueness in Lemma~\ref{rp:lem:coupling} gives the coupling. By Lemma~\ref{rp:lem:metric}(5), $\langle y,T_{c'}0\rangle=\sum_k\int u(-c'_k)\,d\mu^k_y$, and the second marginal is $\operatorname{law}(T_{c'}0)=\sum_km_k\delta_{-c'_k}$ ($\mu^k_y(\R)=m_k$).

(2) By (1) for $c'=\mp c$, $\langle y,\Xi_\Gamma\rangle+\langle y,\Xi'_\Gamma\rangle=\sum_kc_k\bar y_k-\sum_kc_k\bar y_k=0$, $\operatorname{law}(\Xi_\Gamma)=\sum_km_k\delta_{c_k}$ and $\operatorname{law}(\Xi'_\Gamma)=\sum_km_k\delta_{-c_k}$. For $y=\Xi_\Gamma$, $\mu^k_y([a,\infty))=m_k[a\le c_k]$, so $\mu^k_y=m_k\delta_{c_k}$ and $\langle\Xi_\Gamma,\Xi'_\Gamma\rangle=-\sum_km_kc_k^2=-\|\Xi'_\Gamma\|^2$.

(3) By Lemma~\ref{lx:lem:shift}(1),(2) and \eqref{lx:eq:VG} ($\nu_{V,V}$ lives on the diagonal),
\[
 \operatorname{dist}(R_*V,T_{-c}0)=\operatorname{dist}(T_cR_*V,0)=\|T_cR_*V\|=\Bigl(\int(v-f_\Gamma(v))^2\,d\operatorname{law}(V)\Bigr)^{1/2}=\operatorname{dist}(V,V^\Gamma).
\]
By Lemma~\ref{lx:lem:shift}(2), $\mu^k_{R_*x}$ is the image of $\nu_{x,V}|_{\R\times I_k}$ under $(u,v)\mapsto u$; as $f_\Gamma=c_k$ on $I_k$, (1) and Lemma~\ref{rp:lem:metric}(5) give
\[
 \langle R_*x,\Xi_\Gamma\rangle=\sum_kc_k\int_{\R\times I_k}u\,d\nu_{x,V}=\int uf_\Gamma(v)\,d\nu_{x,V},\qquad\langle x,V\rangle=\int uv\,d\nu_{x,V}.
\]
The marginals of $\nu_{x,V}$ are $\operatorname{law}(x)$, $\operatorname{law}(V)$; the Cauchy--Schwarz inequality and \eqref{lx:eq:VG} give $\bigl|\int u(f_\Gamma(v)-v)\,d\nu_{x,V}\bigr|\le\|x\|\operatorname{dist}(V,V^\Gamma)$.
\end{proof}

\begin{lemma}\label{tt:lem:upair}
In the situation of Lemma~\ref{lx:lem:ultra}, let $(z_i)$, $(w_i)$ be square integrable along $\mathcal U$ with ultralimits $Z$, $Z'$. Then $\|Z\|=\lim_{\mathcal U}\|z_i\|$ and $\langle Z,Z'\rangle=\lim_{\mathcal U}\langle z_i,w_i\rangle$.
\end{lemma}

\begin{proof}
The family of zero points $0_i$ is square integrable along $\mathcal U$, and as $\psi$ commutes with $0$ and $W^\iota$ (Lemma~\ref{lx:lem:ultra}(1)), its ultralimit has the steps $W_{\mathcal N}$ ($a\le0$) and $0$ ($a>0$): it is $0$. Lemma~\ref{lx:lem:upt}(1) gives $\|Z\|=\lim_{\mathcal U}\|z_i\|$, $\|Z'\|=\lim_{\mathcal U}\|w_i\|$, $\operatorname{dist}(Z,Z')=\lim_{\mathcal U}\operatorname{dist}(z_i,w_i)$ (all finite), and Lemma~\ref{rp:lem:metric}(5) gives the pairing.
\end{proof}

\begin{lemma}\label{tt:lem:box}
\begin{enumerate}
\item Let $\varphi:\mathcal M_1\to\mathcal M_2$ be a lax map (Definition~\ref{ly:def:lax}), $x,y$ points of $\mathcal M_1$ and $x',y'$ points of $\mathcal M_2$ with $\varphi(x_{\ge a})\subseteq x'_{\ge a}$ and $\varphi(y_{\ge a})\subseteq y'_{\ge a}$ for all $a$. Then $\varphi((x\boxplus y)_{\ge a})\subseteq(x'\boxplus y')_{\ge a}$ for all $a$.
\item For points $x,y$ of a filtered space $\mathcal M$, $\overline{x\boxplus y}=\bar x+\bar y$; for $S\in\mathfrak L$ with $\lambda(S)>0$, $(x|S)\boxplus(y|S)\preceq(x\boxplus y)|S$ (the left side computed in $\mathcal M_S$) and $\Upsilon_{x\boxplus y}(S)\ge\Upsilon_x(S)+\Upsilon_y(S)$, with equality if and only if $(x|S)\boxplus(y|S)=(x\boxplus y)|S$.
\item In the setting of \S\ref{lx:sss:grade}, let $x,y$ be points of $\mathcal M$ with $\langle V,x\boxplus y\rangle\le\langle V,x\rangle+\langle V,y\rangle$. Then $R_{\Gamma*}(x\boxplus y)=R_{\Gamma*}x\boxplus R_{\Gamma*}y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $k\ge1$ and a point $w$ let $R_kw$ be the step-finite point of the proof of Lemma~\ref{tn:lem:pair}(2), $(R_kw)_{\ge a}=w_{\ge h_k(a)}$ ($w_{\ge-\infty}=W$, $w_{\ge\infty}=0$). As $\varphi(0)=0$ and $\varphi$ is monotone, $\varphi((R_kx)_{\ge a})\subseteq(R_kx')_{\ge a}$, and likewise for $y$.

For step-finite $u,v,u',v'$ with $\varphi(u_{\ge a})\subseteq u'_{\ge a}$, $\varphi(v_{\ge a})\subseteq v'_{\ge a}$, the join $(u+v)_{\ge s}=\sum_au_{\ge a}\cap v_{\ge s-a}$ has finitely many distinct terms, and by the rules after Definition~\ref{ly:def:lax}
\[
 \varphi\bigl((u+v)_{\ge s}\bigr)\subseteq\sum_a\varphi(u_{\ge a})\cap\varphi(v_{\ge s-a})\subseteq\sum_au'_{\ge a}\cap v'_{\ge s-a}=(u'+v')_{\ge s}.
\]
By Proposition~\ref{rp:prop:points}(1), ($\Phi$2) and $R_kw\to w$, $R_kx\boxplus R_ky\to x\boxplus y$ and $R_kx'\boxplus R_ky'\to x'\boxplus y'$; apply Lemma~\ref{ly:lem:lax}(1).

(2) By Lemma~\ref{cm:lem:sumlaw}(1), $\operatorname{law}(x\boxplus y)$ is the image of $\nu_{x,y}$ under $(u,v)\mapsto u+v$, so $\overline{x\boxplus y}=\bar x+\bar y$. The inclusion $\mathcal M_S\to\mathcal M$ is a lax map (proof of Lemma~\ref{ly:lem:restr}), so by (1) $((x|S)\boxplus(y|S))_{\ge a}\subseteq(x\boxplus y)_{\ge a}\cap S$.

By \eqref{ly:eq:mean} and the additivity of means in $\mathcal M_S$, $\lambda(S)\,\overline{(x|S)\boxplus(y|S)}=\Upsilon_x(S)+\Upsilon_y(S)$ and $\lambda(S)\,\overline{(x\boxplus y)|S}=\Upsilon_{x\boxplus y}(S)$; apply \eqref{ly:eq:order}.

(3) The proof of Lemma~\ref{ly:lem:steps}, with $\mathcal I$ replaced by $x\boxplus y$, $\sum_v\Upsilon_{z_v}$ by $\Upsilon_x+\Upsilon_y$, Lemma~\ref{ly:lem:restr} by (2) and Proposition~\ref{gm:prop:satproj}(3) by (2), gives $(x\boxplus y)|U_k=(x|U_k)\boxplus(y|U_k)$ whenever $\lambda(U_k)>0$.

Let $k\le r$ with $\lambda(U_k)>0$ and $\rho_k:\mathcal M_{U_k}\to\operatorname{gr}_\Gamma\mathcal M$ the lax map of the proof of Proposition~\ref{ly:prop:one}; $\rho_k(x_{\ge b}\cap U_k)\subseteq R(x_{\ge b})$ and $\rho_k(y_{\ge b}\cap U_k)\subseteq R(y_{\ge b})$.

By (1), $\rho_k((x\boxplus y)_{\ge a}\cap U_k)\subseteq(R_*x\boxplus R_*y)_{\ge a}$, whose $k$-th component therefore contains $((x\boxplus y)_{\ge a}\cap U_k)+U_{k+1}$, the $k$-th component of $R((x\boxplus y)_{\ge a})$; for $\lambda(U_k)=0$ the $k$-th components agree. So $R_*(x\boxplus y)\preceq R_*x\boxplus R_*y$.

As $R_*$ preserves laws (Lemma~\ref{rp:lem:monotone}, Lemma~\ref{lx:lem:gr}(2)), (2) gives $\overline{R_*(x\boxplus y)}=\bar x+\bar y=\overline{R_*x\boxplus R_*y}$, and \eqref{ly:eq:order} gives equality.
\end{proof}

\subsection{Gradings along invariant points}\label{nf:heading441}
We describe the gradings along invariant points that enter the estimate at the center. We use the notation of \S\ref{tq:sss:finite}.

\begin{proposition}[Gradings along an invariant point]\label{tt:prop:grade}
Let $\mathcal N$ be a filtered space over $K$, $H$ a group acting on $\mathcal N$ by automorphisms preserving normalized length, and $b$ a point of $\mathcal N$ with $h\cdot b=b$ for all $h\in H$. There are a filtered space $\mathcal N_1$ over $K$ with an action of $H$ by automorphisms preserving normalized length, a comparison map $c:\mathcal N\to\mathcal N_1$ with $c(hS)=h\,c(S)$ ($h\in H$) and a point $b'$ of $\mathcal N_1$ with $h\cdot b'=b'$ ($h\in H$), such that (Gr1)--(Gr4) of Definition~\ref{tr:def:grade}(1) hold and
\begin{enumerate}
\item[(Gr5)] $c_*(x\boxplus y)=c_*x\boxplus c_*y$ for all points $x,y$ of $\mathcal N$ with $\langle b,x\boxplus y\rangle\le\langle b,x\rangle+\langle b,y\rangle$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Construction.} Let $\mathfrak F$ be the set of finite nonempty subsets of $\R$ and $\mathfrak F_n$ as before Lemma~\ref{lx:lem:fine}. Each $\mathfrak F_n$ contains $\Gamma_0(n)$ and $\mathfrak F_{n+1}\subseteq\mathfrak F_n$; so there is an ultrafilter $\mathcal U$ on $\mathfrak F$ containing every $\mathfrak F_n$.

An element of $\bigcap_n\mathfrak F_n$ would contain $\bigcup_n\Gamma_0(n)$, which is infinite; so $\bigcap_n\mathfrak F_n=\varnothing$. For $\Gamma\in\mathfrak F$ let $\operatorname{gr}_\Gamma\mathcal N$, $R_\Gamma$, $c^\Gamma=c$, $f_\Gamma$, $\Xi_\Gamma$, $\Xi'_\Gamma$ be as in \S\ref{lx:sss:grade} and before Lemma~\ref{tt:lem:gpts} for $(\mathcal M,V)=(\mathcal N,b)$, and let $(\mathcal N_1,\psi)$ be as in Lemma~\ref{lx:lem:ultra}(1) for $(\operatorname{gr}_\Gamma\mathcal N)_{\Gamma\in\mathfrak F}$, $\mathcal U$ and $s_n=\mathfrak F_n$. Put
\[
 c(S)=\psi\bigl((R_\Gamma S)_\Gamma\bigr)\quad(S\in\mathcal D(\iota)),\qquad s(\varepsilon)=\{\Gamma:\operatorname{dist}(b,b^\Gamma)\le\varepsilon\}\quad(\varepsilon>0).
\]
By Lemma~\ref{lx:lem:fine}, $s(\varepsilon)\supseteq\mathfrak F_n$ for some $n$, so $s(\varepsilon)\in\mathcal U$.

\emph{The action.} Let $g\in H$. As $g\cdot b=b$, $g(U_k)=g(b_{\ge a_k})=U_k$ for every $\Gamma$ and $k$; by Lemma~\ref{lx:lem:gr}(3), $g_{\operatorname{gr}}$ is an automorphism of $\operatorname{gr}_\Gamma\mathcal N$ preserving normalized length with $R_\Gamma\circ g=g_{\operatorname{gr}}\circ R_\Gamma$, and $(gh)_{\operatorname{gr}}=g_{\operatorname{gr}}h_{\operatorname{gr}}$, $1_{\operatorname{gr}}=\mathrm{id}$ (componentwise).

By Lemma~\ref{lx:lem:ultra}(2), $g\mapsto(g_{\operatorname{gr}})_{\mathcal N_1}$ is an action of $H$ on $\mathcal N_1$ by automorphisms preserving normalized length. By Lemma~\ref{lx:lem:ultra}(3) and Lemma~\ref{lx:lem:gr}(2), $c$ is a comparison map, i.e.\ satisfies (V1)--(V3) of Definition~\ref{td:def:weak}, and
\[
 g\,c(S)=\psi((g_{\operatorname{gr}}R_\Gamma S)_\Gamma)=\psi((R_\Gamma gS)_\Gamma)=c(gS).
\]
The proofs of Lemma~\ref{td:lem:weak}, \eqref{tn:eq:mono} and Lemma~\ref{tn:lem:pair} use only (V1); so they apply to $c$.

\emph{The point $b'$.} By Lemma~\ref{lx:lem:upt}(3), for every point $x$ of $\mathcal N$ the family $(R_{\Gamma*}x)_\Gamma$ is square integrable along $\mathcal U$ with ultralimit $c_*x$. By Lemma~\ref{tt:lem:gpts}(3), $\operatorname{dist}(R_{\Gamma*}b,\Xi_\Gamma)\le\varepsilon$ for $\Gamma\in s(\varepsilon)$; by Lemma~\ref{lx:lem:upt}(2), $(\Xi_\Gamma)$ is square integrable along $\mathcal U$ with ultralimit $c_*b$.

By Lemma~\ref{tt:lem:gpts}(2),
\[
 \int_{|u|>A}u^2\,d\operatorname{law}(\Xi'_\Gamma)=\int_{|u|>A}u^2\,d\operatorname{law}(\Xi_\Gamma),
\]
so $(\Xi'_\Gamma)$ is square integrable along $\mathcal U$; put $b'=\lim_{\mathcal U}\Xi'_\Gamma$. For $g\in H$, $g_{\operatorname{gr}*}\Xi'_\Gamma=T_cg_{\operatorname{gr}*}0=T_c0=\Xi'_\Gamma$ by Lemma~\ref{lx:lem:shift}(3) and Lemma~\ref{rp:lem:inner}(6); by Lemma~\ref{lx:lem:upt}(4), $g\cdot b'=\lim_{\mathcal U}g_{\operatorname{gr}*}\Xi'_\Gamma=b'$.

\emph{(Gr1).} By Lemma~\ref{tt:lem:upair} and Lemma~\ref{tt:lem:gpts}(2),
\[
 \|c_*b\|=\lim_{\mathcal U}\|\Xi_\Gamma\|=\lim_{\mathcal U}\|\Xi'_\Gamma\|=\|b'\|,\qquad\langle c_*b,b'\rangle=\lim_{\mathcal U}\langle\Xi_\Gamma,\Xi'_\Gamma\rangle=-\|b'\|^2 .
\]
By Lemma~\ref{rp:lem:inner}(3),
\[
 \|c_*b\boxplus b'\|^2=\|b'\|^2+\|b'\|^2-2\|b'\|^2=0,
\]
so $c_*b\boxplus b'=0$: $c_*b$ and $b'$ are opposite.

\emph{(Gr2).} Let $x$ be a point of $\mathcal N$. By Lemma~\ref{tt:lem:upair} and Lemma~\ref{tt:lem:gpts}(2) for $y=R_{\Gamma*}x$,
\[
 \langle c_*x,c_*b\rangle+\langle c_*x,b'\rangle=\lim_{\mathcal U}\bigl(\langle R_{\Gamma*}x,\Xi_\Gamma\rangle+\langle R_{\Gamma*}x,\Xi'_\Gamma\rangle\bigr)=0 ,
\]
and $c_*x$ is split by $(c_*b,b')$ by (Gr1) and Lemma~\ref{gm:lem:split}(2).

\emph{(Gr3).} By Lemma~\ref{tt:lem:upair} and Lemma~\ref{tt:lem:gpts}(3), $|\langle R_{\Gamma*}x,\Xi_\Gamma\rangle-\langle x,b\rangle|\le\varepsilon\|x\|$ for $\Gamma\in s(\varepsilon)$, so $\langle c_*x,c_*b\rangle=\lim_{\mathcal U}\langle R_{\Gamma*}x,\Xi_\Gamma\rangle=\langle x,b\rangle$.

\emph{(Gr4).} Let $x,y$ be points of $\mathcal N$ and $L=\lim_{\mathcal U}\operatorname{dist}(R_{\Gamma*}x,R_{\Gamma*}y)$, a limit of numbers in $[0,\operatorname{dist}(x,y)]$ (Lemma~\ref{rp:lem:monotone}); by Lemma~\ref{lx:lem:upt}(1), $\operatorname{dist}(c_*x,c_*y)=L$. Let $\varepsilon>0$ and $t\ge0$. By Proposition~\ref{lx:prop:one}(2) for $(\mathcal N,b)$, for $\Gamma\in s(\varepsilon)$,
\[
 d_b(x,y)\le\operatorname{dist}(R_{\Gamma*}x,R_{\Gamma*}y)\le\operatorname{dist}^b_t(x,y)+2t\varepsilon ,
\]
so $d_b(x,y)\le L\le\operatorname{dist}^b_t(x,y)+2t\varepsilon$. Let $\varepsilon\to0$ and then $t\to\infty$ (Lemma~\ref{ex:inp:quot}(1)): $L=d_b(x,y)$.

\emph{(Gr5).} Let $\langle b,x\boxplus y\rangle\le\langle b,x\rangle+\langle b,y\rangle$. By Lemma~\ref{tt:lem:box}(3), $R_{\Gamma*}(x\boxplus y)=R_{\Gamma*}x\boxplus R_{\Gamma*}y$ for every $\Gamma$; as $R_{\Gamma*}$ preserves norms, Lemma~\ref{rp:lem:inner}(3) gives $\langle R_{\Gamma*}x,R_{\Gamma*}y\rangle=\langle x,y\rangle$. By Lemma~\ref{tt:lem:upair}, $\langle c_*x,c_*y\rangle=\langle x,y\rangle$, and Lemma~\ref{tn:lem:pair}(2) for $c$ gives (Gr5).
\end{proof}

\begin{proposition}[Gradings at fixed points]\label{tr:inp:grade}
Let $\mathcal N$ be a $G_p$-space and $b$ a point of $\mathcal N$ with $g\cdot b=b$ for all $g\in G_p$. Then $\mathcal N$ has a grading at $b$.
\end{proposition}

\begin{proof}
Proposition~\ref{tt:prop:grade} for $H=G_p$ (acting on $\mathcal N$ by automorphisms preserving normalized length, as $\mathcal N$ is a $G_p$-space) gives $(\mathcal N_1,c,b')$; write $\mathcal N_1=(W_1,\mathcal D_1,\operatorname{rel}_1)$ with normalized length $\lambda_1$, and $\lambda$ for that of $\mathcal N=(W,\mathcal D,\operatorname{rel})$. $\mathcal N_1$ is a filtered space over $K$ with an action of $G_p$ by automorphisms preserving normalized length, i.e.\ a $G_p$-space. $c$ is a comparison map (Definition~\ref{fr:def:comp}): its maps $c_\iota$ are monotone with $\lambda_1(c(A))=\lambda(A)$ and $c(W^\iota)=W_1^\iota$ $(A\in\mathcal D(\iota))$, which is (V1); $t\,c(A)\subseteq c(tA)$ and $c(t^{-1}B')\subseteq t^{-1}c(B')$ $(t\in K^{\kappa\times\iota},\ B'\in\mathcal D(\kappa))$, which is (V2); $c(A\times A')=c(A)\times c(A')$, which is (V3); and $c(gA)=g\,c(A)$ $(g\in G_p)$ is (V4).

So $c:\mathcal N\rightsquigarrow\mathcal N_1$ is a weak equivariant map (Definition~\ref{td:def:weak}(1)), $g\cdot b'=b'$ $(g\in G_p)$, and (Gr1)--(Gr4) hold; this is a grading of $\mathcal N$ at $b$ (Definition~\ref{tr:def:grade}(1)).
\end{proof}

\emph{Centers of symmetric sequences.} We show that the center of Definition~\ref{tq:def:plane}(3), defined by the means $c_n$, is the minimizer of $y\mapsto\limsup_i\operatorname{dist}(y,x_i)^2$, and we derive the variance inequality and the pairing identities of centers. For points $y,z,q$ of a filtered space and $\alpha,\beta\ge0$ with $\alpha+\beta=1$, Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{rp:lem:inner}(1),(3) give $\|\alpha\cdot y\boxplus\beta\cdot z\|^2=\alpha^2\|y\|^2+\beta^2\|z\|^2+2\alpha\beta\langle y,z\rangle$ and $\langle q,\alpha\cdot y\boxplus\beta\cdot z\rangle\ge\alpha\langle q,y\rangle+\beta\langle q,z\rangle$; with $\alpha-\alpha\beta=\alpha^2$ and $\beta-\alpha\beta=\beta^2$,
\begin{equation}\label{tu:eq:conv}
 \operatorname{dist}(\alpha\cdot y\boxplus\beta\cdot z,q)^2\le\alpha\operatorname{dist}(y,q)^2+\beta\operatorname{dist}(z,q)^2-\alpha\beta\operatorname{dist}(y,z)^2 .
\end{equation}

\begin{lemma}\label{tu:lem:center}
Let $\mathcal M$ be a filtered space over $K$, $H$ a group acting on $\mathcal M$ by automorphisms preserving normalized length, and $(x_i)_{i\in\N}$ points of $\mathcal M$ such that for $i\ne j$ there is $h_{ij}\in H$ with $h_{ij}\cdot x_l=x_{\tau(l)}$ ($l\in\N$), $\tau$ the transposition of $i$ and $j$. Put $s_0=0$, $s_{n+1}=s_n\boxplus x_n$, $c_n=(n+1)^{-1}\cdot s_{n+1}$, $u=\|x_0\|$ and $F(y)=\limsup_i\operatorname{dist}(y,x_i)^2$ for points $y$.
\begin{enumerate}
\item $(c_n)$ converges. Its limit $b$ satisfies $\operatorname{dist}(b,x_i)=R$ for all $i$, with $R\ge0$ independent of $i$, and $\operatorname{dist}(c_n,b)^2\le R^2/(n+1)$.
\item $F(y)\ge R^2+\operatorname{dist}(y,b)^2$ for every point $y$.
\item $f(b)=b$ for every isometry $f$ of the points of $\mathcal M$ with $f(x_i)=x_i$ for all sufficiently large $i$; in particular $h_{ij}\cdot b=b$.
\item $\|x_i\|=u$ and $\langle x_i,b\rangle=\|b\|^2$ for all $i$, and $R^2=u^2-\|b\|^2$.
\item If $\xi$ is a point and $t\in\R$ with $t\le\langle x_i,\xi\rangle$ for all sufficiently large $i$, then $t\le\langle b,\xi\rangle$.
\item For $r\ge0$ the points $x'_i=r\cdot b\boxplus x_i$ satisfy the hypotheses with the same $h_{ij}$, and the limit of their means is $(r+1)\cdot b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each $h\in H$ acts on points by an isometry commuting with $\boxplus$ and $t\cdot$ and fixing $0$ (Lemma~\ref{rp:lem:inner}(6)); so it preserves norms and pairings, and $\|x_i\|=\|h_{0i}\cdot x_0\|=u$. For every $i$, $|\operatorname{dist}(y,x_i)-\operatorname{dist}(y',x_i)|\le\operatorname{dist}(y,y')$ and $\operatorname{dist}(y,x_i)\le\|y\|+u$; hence $F$ is finite and $\sqrt F=\limsup_i\operatorname{dist}(\cdot,x_i)$ is $1$-Lipschitz. By \eqref{tu:eq:conv} for $q=x_i$ and $\limsup(a_i+b_i)\le\limsup a_i+\limsup b_i$,
\begin{equation}\label{tu:eq:Fconv}
 F(\alpha\cdot y\boxplus\beta\cdot z)\le\alpha F(y)+\beta F(z)-\alpha\beta\operatorname{dist}(y,z)^2\qquad(\alpha,\beta\ge0,\ \alpha+\beta=1).
\end{equation}

\emph{The minimizer.} Let $m=\inf F$ and $F(y_k)\to m$. By \eqref{tu:eq:Fconv} with $\alpha=\beta=\frac12$, $m\le\frac12F(y_k)+\frac12F(y_l)-\frac14\operatorname{dist}(y_k,y_l)^2$, so $\operatorname{dist}(y_k,y_l)^2\le2F(y_k)+2F(y_l)-4m\to0$. By Lemma~\ref{rp:lem:densecomplete}(2), $y_k\to b_*$, and $F(b_*)=m$ by continuity.

For a point $y$ and $0<\beta<1$, \eqref{tu:eq:Fconv} gives $m\le F((1-\beta)\cdot b_*\boxplus\beta\cdot y)\le(1-\beta)m+\beta F(y)-\beta(1-\beta)\operatorname{dist}(b_*,y)^2$; dividing by $\beta$ and letting $\beta\to0$,
\begin{equation}\label{tu:eq:var}
 F(y)\ge F(b_*)+\operatorname{dist}(b_*,y)^2 .
\end{equation}
If $f$ is an isometry with $f(x_i)=x_i$ for $i\ge i_0$, then
\[
 F(f(b_*))=\limsup_i\operatorname{dist}(f(b_*),f(x_i))^2=F(b_*),
\]
and \eqref{tu:eq:var} gives $f(b_*)=b_*$. As $\tau(l)=l$ for $l>\max(i,j)$, $h_{ij}\cdot b_*=b_*$; so $\operatorname{dist}(b_*,x_i)=\operatorname{dist}(h_{0i}\cdot b_*,h_{0i}\cdot x_0)=\operatorname{dist}(b_*,x_0)=:R$ for $i\ge1$, and $F(b_*)=R^2$.

\emph{Convergence of the means.} Let $n\in\N$. For $j,l>n$, $h_{jl}$ fixes $x_0,\dots,x_n$, hence $s_{n+1}$ and $c_n$; for $j>n+1$, $h_{n+1,j}\cdot x_{n+1}=x_j$, so $\operatorname{dist}(c_n,x_j)=\operatorname{dist}(c_n,x_{n+1})$ for $j>n$, and \eqref{tu:eq:var} gives
\[
 \operatorname{dist}(c_n,x_{n+1})^2=F(c_n)\ge R^2+\operatorname{dist}(b_*,c_n)^2.
\]
As $t\cdot(x\boxplus y)=t\cdot x\boxplus t\cdot y$ and $t\cdot(t'\cdot y)=(tt')\cdot y$ (proof of Lemma~\ref{td:lem:scale}), and $s_{n+1}=(n+1)\cdot c_n$,
\[
 c_{n+1}=(n+2)^{-1}\cdot\bigl((n+1)\cdot c_n\boxplus x_{n+1}\bigr)=\alpha\cdot c_n\boxplus\beta\cdot x_{n+1},\qquad\alpha=\tfrac{n+1}{n+2},\ \beta=\tfrac1{n+2}.
\]
Put $D_n=\operatorname{dist}(c_n,b_*)^2$. By \eqref{tu:eq:conv} for $q=b_*$,
\[
 D_{n+1}\le\alpha D_n+\beta R^2-\alpha\beta\bigl(R^2+D_n\bigr)=\alpha^2D_n+\beta^2R^2 .
\]
As $D_0=\operatorname{dist}(x_0,b_*)^2=R^2$, induction gives $D_n\le\frac{R^2}{n+1}$: $D_{n+1}\le\frac{(n+1)^2}{(n+2)^2}\cdot\frac{R^2}{n+1}+\frac{R^2}{(n+2)^2}=\frac{R^2}{n+2}$. So $c_n\to b_*=b$, and (1), (2), (3) are proved.

(4) Put $\kappa=\langle x_0,b\rangle$; by (3), $\langle x_i,b\rangle=\langle h_{0i}\cdot x_0,h_{0i}\cdot b\rangle=\kappa$. For $t\ge0$, $\operatorname{dist}(t\cdot b,x_i)^2=t^2\|b\|^2+u^2-2t\kappa$ for all $i$, $\operatorname{dist}(t\cdot b,b)^2=(t-1)^2\|b\|^2$ and $R^2=\|b\|^2+u^2-2\kappa$ (Lemma~\ref{rp:lem:inner}(1)). By (2) for $y=t\cdot b$,
\[
 t^2\|b\|^2+u^2-2t\kappa\ge\|b\|^2+u^2-2\kappa+(t-1)^2\|b\|^2,\qquad\text{i.e.}\qquad 2(1-t)\bigl(\kappa-\|b\|^2\bigr)\ge0 .
\]
For $t=0$ and $t=2$ this gives $\kappa=\|b\|^2$, and then $R^2=u^2-\|b\|^2$.

(5) Let $t\le\langle x_i,\xi\rangle$ for $i\ge i_0$. By Lemma~\ref{rp:lem:inner}(1),(3) and $\langle\xi,0\rangle=0$, $\langle c_n,\xi\rangle=(n+1)^{-1}\langle s_{n+1},\xi\rangle\ge(n+1)^{-1}\sum_{i\le n}\langle x_i,\xi\rangle$, and $|\langle x_i,\xi\rangle|\le u\|\xi\|$: here $\|x_i\|=\|h_{0i}\cdot x_0\|=u$, the upper bound is \eqref{s7:eq:CS}, and $\langle x_i,\xi\rangle\ge\frac12(\|x_i\|^2+\|\xi\|^2-(\|x_i\|+\|\xi\|)^2)=-u\|\xi\|$ by Lemma~\ref{rp:lem:metric}(5) and $\operatorname{dist}(x_i,\xi)\le\|x_i\|+\|\xi\|$.

So $\liminf_n\langle c_n,\xi\rangle\ge t$, and $\langle b,\xi\rangle=\lim_n\langle c_n,\xi\rangle\ge t$ by continuity of $\langle\cdot,\xi\rangle$.

(6) By (3), $h_{ij}\cdot(r\cdot b\boxplus x_l)=r\cdot b\boxplus x_{\tau(l)}$. Let $b''$, $R''$ be the limit and the radius of (1) for $(x'_i)$, and $F''$ the function $F$ for $(x'_i)$. As $(r+1)\cdot b=r\cdot b\boxplus b$ (Lemma~\ref{rp:lem:inner}(2)), ($\Phi$2) gives $\operatorname{dist}((r+1)\cdot b,x'_i)\le\operatorname{dist}(b,x_i)=R$; by (2) for $(x'_i)$, $R^2\ge F''((r+1)\cdot b)\ge R''^2$. Let $y=(r+1)^{-1}\cdot b''$. By ($\Phi$1), $(r+1)\cdot x_i=r\cdot x_i\boxplus x_i$ and ($\Phi$2),
\[
 (r+1)\operatorname{dist}(y,x_i)=\operatorname{dist}\bigl(b'',(r+1)\cdot x_i\bigr)\le\operatorname{dist}(b'',x'_i)+\operatorname{dist}\bigl(r\cdot b\boxplus x_i,r\cdot x_i\boxplus x_i\bigr)\le R''+rR\le(r+1)R .
\]
So $F(y)\le R^2$, and (2) gives $\operatorname{dist}(y,b)=0$, i.e.\ $b''=(r+1)\cdot b$.
\end{proof}

In particular, the center $b_U$ of every family $U$ satisfying (U1) exists: Lemma~\ref{tu:lem:center}(1) applies to $x_i=U(e_i)$ in $\mathcal N^\varsigma$ with $H=G_p$ acting by $\star$ and $h_{ij}=g_\tau$ (\eqref{tf:eq:perm}; by (U1), $g_\tau\star U(e_l)=U(e_{\tau(l)})$). So the existence of $b_U$ in Proposition~\ref{tq:inp:plane} and in the statements below is automatic.

\emph{Calculus at an opposite pair.} For a point $\Xi$ and points $x,y$, $\operatorname{dist}(x\boxplus t\cdot\Xi,y\boxplus t\cdot\Xi)$ is nonincreasing in $t\ge0$ with limit $d_\Xi(x,y)$ (Lemma~\ref{ex:inp:quot}(1)).

\begin{lemma}\label{tu:lem:rules}
Let $(n,n')$ be opposite points of a filtered space $\mathcal M$ over $K$ and $a,t\ge0$.
\begin{enumerate}
\item $a\cdot n$, $a\cdot n'$ are opposite, and every point split by $(n,n')$ is split by $(a\cdot n,a\cdot n')$ and by $(n',n)$.
\item If $z,w$ are split by $(n,n')$, then $\langle z,w\boxplus a\cdot n\rangle=\langle z,w\rangle+a\langle z,n\rangle$.
\item If $x$ is split by $(n,n')$, then $(x\boxplus a\cdot n)\boxplus(a+t)\cdot n'=x\boxplus t\cdot n'$.
\item If $x,y$ are split by $(n,n')$, then $(x\boxplus a\cdot n)\boxplus(y\boxplus a\cdot n)=(x\boxplus y)\boxplus(2a)\cdot n$.
\item If $d:\mathcal M\rightsquigarrow\mathcal M'$ is a weak equivariant map of $G_p$-spaces and $Y,Z$ are points of $\mathcal M$, then $\operatorname{dist}\bigl(d_*(Y\boxplus Z),d_*Y\boxplus d_*Z\bigr)^2\le\operatorname{dist}(Y,Z)^2-\operatorname{dist}(d_*Y,d_*Z)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $a\cdot n\boxplus a\cdot n'=a\cdot(n\boxplus n')=a\cdot0=0$ (proof of Lemma~\ref{td:lem:scale}), and for $z$ split by $(n,n')$, $\langle z,a\cdot n\rangle+\langle z,a\cdot n'\rangle=a(\langle z,n\rangle+\langle z,n'\rangle)=0$; apply Lemma~\ref{gm:lem:split}(2). The condition is symmetric in $(n,n')$, and $n'\boxplus n=n\boxplus n'$ (Lemma~\ref{rp:lem:inner}(2)).

(2) By Lemma~\ref{rp:lem:inner}(1),(3), $\langle z,w\boxplus a\cdot n\rangle\ge\langle z,w\rangle+a\langle z,n\rangle$. By (1) and Lemma~\ref{gm:lem:split}(4) for $(a\cdot n,a\cdot n')$, $(w\boxplus a\cdot n)\boxplus a\cdot n'=w$; so, as $z$ is split,
\[
 \langle z,w\rangle\ge\langle z,w\boxplus a\cdot n\rangle+a\langle z,n'\rangle=\langle z,w\boxplus a\cdot n\rangle-a\langle z,n\rangle .
\]

(3) By (1) and Lemma~\ref{gm:lem:split}(4), $(x\boxplus a\cdot n)\boxplus a\cdot n'=x$; by Lemma~\ref{ex:inp:quot}(1) for $\Xi=n'$,
\[
 (x\boxplus a\cdot n)\boxplus(a+t)\cdot n'=((x\boxplus a\cdot n)\boxplus a\cdot n')\boxplus t\cdot n'=x\boxplus t\cdot n'.
\]

(4) Let $N=\{0,1\}\subseteq\mathsf P$. By (I1) at $\infty\notin N$ (Lemma~\ref{pl:lem:offnode}), $\mathcal I(N,(v_0,v_1);\infty)=v_0\boxplus v_1$ for all points $v_0,v_1$. Lemma~\ref{wl:lem:transl} for $z=(x,y)$, $s=\infty$ and $c=a$ gives the identity.

(5) Let $m=m(Y,Z)$, $m'=m(d_*Y,d_*Z)$ and $\delta=\operatorname{dist}(Y,Z)$; then $\operatorname{dist}(m,Y)=\operatorname{dist}(m,Z)=\frac12\delta$ (proof of Lemma~\ref{s7:lem:trans}), so $\operatorname{dist}(d_*m,d_*Y),\operatorname{dist}(d_*m,d_*Z)\le\frac12\delta$ by \eqref{tn:eq:mono}. By \eqref{rp:eq:CN} for $m'$ at $z=d_*m$,
\[
 \operatorname{dist}(d_*m,m')^2\le\tfrac18\delta^2+\tfrac18\delta^2-\tfrac14\operatorname{dist}(d_*Y,d_*Z)^2 .
\]
As $d_*(Y\boxplus Z)=d_*(2\cdot m)=2\cdot d_*m$ by \eqref{tm:eq:scal} and $d_*Y\boxplus d_*Z=2\cdot m'$, ($\Phi$1) gives the assertion.
\end{proof}

\begin{lemma}[Lines at a center]\label{tu:lem:tail}
Let $\mathcal N$ be a $G_p$-space and $U=(U(d))_{0\ne d\in V}$ points of $\mathcal N$ with $g\cdot U(d)=U(gd)$ and $U(cd)=U(d)$ ($g\in G_p$, $c\in\F_p^\times$). Put $x_i=U(e_i)$, let $b$ be the limit of Lemma~\ref{tu:lem:center}(1) for $H=G_p$ and $h_{ij}=g_\tau$, $u=\|x_0\|$ and $R^2=u^2-\|b\|^2$. Then $g\cdot b=b$ for $g\in G_p$. Let $(\mathcal N_1,c,b')$ be a grading of $\mathcal N$ at $b$, $\beta=c_*b$ and $q(d)=c_*U(d)\boxplus b'$ ($0\ne d\in V$).
\begin{enumerate}
\item $g\cdot q(d)=q(gd)$ and $q(cd)=q(d)$ for $g\in G_p$, $c\in\F_p^\times$; $q(d)$ is split by $(\beta,b')$, $\langle q(d),b'\rangle=\langle q(d),\beta\rangle=0$, $\|q(d)\|^2=R^2$ and $\overline{q(d)}=\bar x_0-\bar b$.
\item Let $J\subseteq\N$ be finite, $j\in\N\smallsetminus J$, and $S$ a successive sum $(\cdots(0\boxplus q(e_{i_1}))\boxplus\cdots)\boxplus q(e_{i_n})$ over an enumeration $i_1,\dots,i_n$ of $J$. Then $\langle S,q(e_j)\rangle\le0$ and $\|S\|^2\le nR^2$.
\item If $\xi$ is a point of $\mathcal N_1$ with $g_{(0\,n)}\cdot\xi=\xi$ for all sufficiently large $n$, then $\langle q(e_0),\xi\rangle\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $g\in G_p$ let $m$ with $ge_l=e_l$ ($l\ge m$); then $g\cdot x_l=x_l$ for $l\ge m$, and $g\cdot b=b$ by Lemma~\ref{tu:lem:center}(3). As in the proof of Lemma~\ref{tr:lem:center}, for $0\ne d\in V$ there is $g\in G_p$ with $U(d)=g\cdot x_0$; so $\|U(d)\|=u$ and $\langle U(d),b\rangle=\langle x_0,b\rangle=\|b\|^2$ (Lemma~\ref{tu:lem:center}(4)).

By (Gr1) and Lemma~\ref{gm:lem:split}(1), $\|b'\|=\|\beta\|=\|b\|$ (Lemma~\ref{td:lem:weak}). For a point $y$ of $\mathcal N$ and $r\ge0$, (Gr3) and \eqref{tm:eq:scal} give $\langle c_*y,c_*(r\cdot b)\rangle=\langle y,r\cdot b\rangle$, so by Lemma~\ref{tn:lem:pair}(2)
\begin{equation}\label{tu:eq:cshift}
 c_*(y\boxplus r\cdot b)=c_*y\boxplus r\cdot\beta ,
\end{equation}
and by (Gr2), (Gr3) and Lemma~\ref{gm:lem:split}(2), $\langle c_*y,b'\rangle=-\langle c_*y,\beta\rangle=-\langle y,b\rangle$.

(1) By \eqref{tn:eq:equi}, $g\cdot b'=b'$ and Lemma~\ref{rp:lem:inner}(6), $g\cdot q(d)=c_*(g\cdot U(d))\boxplus b'=q(gd)$; $q(cd)=q(d)$ is clear. By (Gr2) and Lemma~\ref{gm:lem:split}(3), $q(d)$ is split by $(\beta,b')$. By Lemma~\ref{tu:lem:rules}(1),(2) for the pair $(b',\beta)$, $z=b'$, $w=c_*U(d)$, $a=1$,
\[
 \langle b',q(d)\rangle=\langle b',c_*U(d)\rangle+\|b'\|^2=-\langle U(d),b\rangle+\|b\|^2=0 ,
\]
and $\langle q(d),\beta\rangle=-\langle q(d),b'\rangle=0$. By Lemma~\ref{rp:lem:inner}(3), $\|q(d)\|^2=u^2+\|b\|^2-2\langle U(d),b\rangle=R^2$. Means are additive under $\boxplus$ and preserved by $c_*$ and by the action (proof of Lemma~\ref{gm:lem:split}(2), Lemma~\ref{td:lem:weak}, ($\Phi$5)); as $\beta\boxplus b'=0$, $\bar b'=-\bar\beta=-\bar b$, and $\overline{q(d)}=\bar x_0-\bar b$.

(2) Let $H_J=\{g\in G_p:ge_i=e_i\ (i\in J)\}$ and $\mathcal K=\{y:g\cdot y=y\text{ for all }g\in H_J\}$. By Lemma~\ref{rp:lem:inner}(6), $\mathcal K$ is closed under $\boxplus$ and $t\cdot$ ($t\ge0$); it contains $b$ and $x_i$ for $i\in J$ ($g\cdot U(e_i)=U(ge_i)$). For $i,i'\notin J$, the element $g_\tau$ for the transposition $\tau$ of $i,i'$ lies in $H_J$.

\emph{Step 1: $\langle c_*y,c_*x_j\rangle\le\langle y,b\rangle$ for $y\in\mathcal K$.} Let $r\ge0$, $\xi_r=r\cdot b\boxplus y\in\mathcal K$ and $x'_i=r\cdot b\boxplus x_i$. For $i\notin J$, $g_\tau$ ($\tau=(i\,j)$) fixes $\xi_r$ and $b$ and maps $x'_j$ to $x'_i$; so $\langle x'_i,\xi_r\rangle=\kappa_r:=\langle x'_j,\xi_r\rangle$ for all $i\notin J$.

By Lemma~\ref{tu:lem:center}(6) and (5) for $(x'_i)$, and Lemma~\ref{s7:lem:trans} for $x=r\cdot b$ (for $r>0$; for $r=0$, $\kappa_0\le\langle b,y\rangle$ by Lemma~\ref{tu:lem:center}(5) with $\xi=y$),
\[
 \kappa_r\le\bigl\langle(r+1)\cdot b,r\cdot b\boxplus y\bigr\rangle=(r+1)\bigl(r\|b\|^2+\langle b,y\rangle\bigr).
\]
By Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{tu:lem:center}(4), $\|x'_j\|^2=r^2\|b\|^2+u^2+2r\|b\|^2$ and $\|\xi_r\|^2=r^2\|b\|^2+\|y\|^2+2r\langle b,y\rangle$; hence
\[
 \operatorname{dist}(x_j\boxplus r\cdot b,y\boxplus r\cdot b)^2=\|x'_j\|^2+\|\xi_r\|^2-2\kappa_r\ge u^2+\|y\|^2-2\langle b,y\rangle .
\]
Letting $r\to\infty$, (Gr4) gives $\operatorname{dist}(c_*x_j,c_*y)^2=d_b(x_j,y)^2\ge u^2+\|y\|^2-2\langle b,y\rangle$; as $\|c_*x_j\|=u$ and $\|c_*y\|=\|y\|$, $\langle c_*y,c_*x_j\rangle\le\langle y,b\rangle$.

\emph{Step 2: $\langle c_*y\boxplus t\cdot b',q(e_j)\rangle\le0$ for $y\in\mathcal K$, $t\ge0$.} By Lemma~\ref{tu:lem:rules}(1),(2) for the pair $(b',\beta)$ and the split points $q(e_j)$, $c_*y$, then (1), and again Lemma~\ref{tu:lem:rules}(2) for $z=c_*y$, $w=c_*x_j$,
\[
 \langle q(e_j),c_*y\boxplus t\cdot b'\rangle=\langle q(e_j),c_*y\rangle=\langle c_*y,c_*x_j\rangle+\langle c_*y,b'\rangle=\langle c_*y,c_*x_j\rangle-\langle y,b\rangle\le0
\]
by Step 1.

\emph{Step 3: the closure.} Let $\mathcal A$ be the closure of $\mathcal A_0=\{c_*y\boxplus t\cdot b':y\in\mathcal K,\ t\ge0\}$. Let $v_1=c_*y\boxplus s\cdot b'$, $v_2=c_*z\boxplus t\cdot b'$ with $y,z\in\mathcal K$; as $v_1\boxplus v_2=v_2\boxplus v_1$ (Lemma~\ref{rp:lem:inner}(2)), exchanging $(y,s)$ and $(z,t)$ we may assume $s\le t$.

Put $y_1=y\boxplus(t-s)\cdot b\in\mathcal K$; by \eqref{tu:eq:cshift} and Lemma~\ref{tu:lem:rules}(3) for $(\beta,b')$,
\[
 v_1=(c_*y\boxplus(t-s)\cdot\beta)\boxplus t\cdot b'=c_*y_1\boxplus t\cdot b'.
\]
For $r\ge0$ let $Y=y_1\boxplus r\cdot b$, $Z=z\boxplus r\cdot b$; then $Y\boxplus Z\in\mathcal K$, and
\[
 w_r=c_*(Y\boxplus Z)\boxplus(2r+2t)\cdot b'\in\mathcal A_0.
\]

The points $c_*y_1$, $c_*z$, $c_*y_1\boxplus c_*z$ are split by $(\beta,b')$ ((Gr2), Lemma~\ref{gm:lem:split}(3)). By \eqref{tu:eq:cshift}, Lemma~\ref{tu:lem:rules}(4) for $(\beta,b')$, then (3), then (4) for $(b',\beta)$,
\[
 (c_*Y\boxplus c_*Z)\boxplus(2r+2t)\cdot b'=\bigl((c_*y_1\boxplus c_*z)\boxplus(2r)\cdot\beta\bigr)\boxplus(2r+2t)\cdot b'=(c_*y_1\boxplus c_*z)\boxplus(2t)\cdot b'=v_1\boxplus v_2 .
\]
By ($\Phi$2) and Lemma~\ref{tu:lem:rules}(5), $\operatorname{dist}(w_r,v_1\boxplus v_2)^2\le\operatorname{dist}(Y,Z)^2-\operatorname{dist}(c_*Y,c_*Z)^2$. By \eqref{tu:eq:cshift} and Lemma~\ref{ex:inp:quot}(2), $\operatorname{dist}(c_*Y,c_*Z)=\operatorname{dist}(c_*y_1,c_*z)=d_b(y_1,z)$ ((Gr4)), and $\operatorname{dist}(Y,Z)=\operatorname{dist}(y_1\boxplus r\cdot b,z\boxplus r\cdot b)\to d_b(y_1,z)$.

So $w_r\to v_1\boxplus v_2$, and $v_1\boxplus v_2\in\mathcal A$. By continuity of $\boxplus$ (($\Phi$2)), $\mathcal A$ is closed under $\boxplus$.

\emph{Conclusion of (2).} $0=c_*0\boxplus0\in\mathcal A_0$ and $q(e_i)=c_*x_i\boxplus1\cdot b'\in\mathcal A_0$ for $i\in J$; so $S\in\mathcal A$. By Step 2 and continuity of $\langle\cdot,q(e_j)\rangle$, $\langle S,q(e_j)\rangle\le0$. Applying this to the partial sums $S_k$ over $i_1,\dots,i_k$ and $j=i_{k+1}$, Lemma~\ref{rp:lem:inner}(3) and (1) give $\|S_{k+1}\|^2=\|S_k\|^2+R^2+2\langle S_k,q(e_{i_{k+1}})\rangle\le\|S_k\|^2+R^2$; so $\|S\|^2\le nR^2$.

(3) Let $g_{(0\,n)}\cdot\xi=\xi$ for $n\ge n_0\ge1$. For $k\ge1$ let $S_k$ be the successive sum of $q(e_{n_0}),\dots,q(e_{n_0+k-1})$. For $n\ge n_0$, $q(e_n)=g_{(0\,n)}\cdot q(e_0)$ by (1), so $\langle q(e_n),\xi\rangle=\langle q(e_0),\xi\rangle$. By Lemma~\ref{rp:lem:inner}(3), \eqref{s7:eq:CS} and (2),
\[
 k\langle q(e_0),\xi\rangle\le\langle S_k,\xi\rangle\le\|S_k\|\,\|\xi\|\le\sqrt k\,R\,\|\xi\| .
\]
Divide by $k$ and let $k\to\infty$.
\end{proof}

\emph{Equal norms and equal pairings.} We bound the projective interpolation of $p+1$ points with equal norms and equal pairings, with a shear in the equality case, by the jet functionals of \S\ref{gi:sss:interp}; for pairwise opposite points this is Lemma~\ref{gi:lem:star}(1).

\begin{lemma}[Equal norms and equal pairings]\label{tv:lem:eqpair}
Let $\mathcal M$ be a filtered space over $K$, $m,t\in\R$ and $z=(z_v)_{v\in\mathsf P}$ points of $\mathcal M$ with $\|z_v\|^2=m$ ($v\in\mathsf P$) and $\langle z_a,z_b\rangle=t$ ($a\ne b$ in $\mathsf P$). Put $\rho=\|\mathcal I(\mathsf P,z;\infty)\|$ and $B_z=(p^2+1)m+2pt$. Then $\rho^2\le B_z$. If $\rho^2=B_z$, then $z_a\boxplus z_b=z_a\boxplus z_s$ for all pairwise distinct $a,b,s\in\mathsf P$.
\end{lemma}

\begin{proof}
We use the jet structure $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ of Theorem~\ref{jt:thm:jet}, as in \S\ref{gi:sss:interp}. Put $\mathfrak J=\mathfrak J(\mathsf P,z)$ (Proposition~\ref{jt:inp:jet}), $h=H(\mathfrak J)<\infty$, $x_v=J_v(z_v,\mathfrak J)$ ($v\in\mathsf P$) and $l=p-1=|\mathsf P|-2\ge2$.

By \eqref{gi:eq:Jnorm} and (JS1), $\|\mathfrak J(s)\|=\|\mathfrak J\|=\rho$ for $s\in\mathbb P^1(K)$, and $\sum_{v\in\mathsf P}x_v-h=\rho^2$. Fix $a\ne b$ in $\mathsf P$, let $\mathsf P'=\mathsf P\smallsetminus\{a,b\}$ (so $|\mathsf P'|=l$), and put
\[
 U=z_a\boxplus z_b,\qquad V_s=z_a\boxplus z_s,\qquad N_s=\|U\boxplus l\cdot z_s\|\qquad(s\in\mathsf P').
\]

\emph{Averaging.} Fix $s\in\mathsf P'$. Lemma~\ref{pl:lem:offnode} gives (I1), hence
\[
 \mathcal I(\{a,b\},(z_a,z_b);s)=U.
\]
Applying \eqref{jt:eq:JS7} with $N=\{a,b\}$ gives
\[
 x_a+x_b-h=E_{\{a,b\}}((z_a,z_b);\mathfrak J)\le\langle U,\mathfrak J(s)\rangle.
\]
By (JT1), $x_s\le\langle z_s,\mathfrak J(s)\rangle$. With Lemma~\ref{rp:lem:inner}(1),(3) and \eqref{gi:eq:CS},
\[
 x_a+x_b-h+l\,x_s\le\langle U,\mathfrak J(s)\rangle+\langle l\cdot z_s,\mathfrak J(s)\rangle\le\langle U\boxplus l\cdot z_s,\mathfrak J(s)\rangle\le N_s\,\rho .
\]
The sum of the left sides over $s\in\mathsf P'$ is $l(x_a+x_b-h)+l\sum_{s\in\mathsf P'}x_s=l\rho^2$; so
\begin{equation}\label{tv:eq:avg}
 l\rho^2\le\rho\sum_{s\in\mathsf P'}N_s .
\end{equation}

\emph{The terms $N_s$.} Let $s\in\mathsf P'$. By Lemma~\ref{rp:lem:inner}(3), $\|U\|^2=\|V_s\|^2=2m+2t$, $\langle U,z_a\rangle\ge\|z_a\|^2+\langle z_b,z_a\rangle=m+t$ and $\langle U,V_s\rangle\ge\langle U,z_a\rangle+\langle U,z_s\rangle\ge m+t+\langle U,z_s\rangle$. By Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{rp:lem:inner}(1),(3), with $p^2+1-2-l^2=2l$ and $2p-2=2l$,
\begin{align*}
 \operatorname{dist}(U,V_s)^2&=\|U\|^2+\|V_s\|^2-2\langle U,V_s\rangle\le2\bigl(m+t-\langle U,z_s\rangle\bigr),\\
 N_s^2&=2m+2t+l^2m+2l\langle U,z_s\rangle=B_z-2l\bigl(m+t-\langle U,z_s\rangle\bigr).
\end{align*}
Hence $N_s^2+l\operatorname{dist}(U,V_s)^2\le B_z$.

\emph{Conclusion.} By \eqref{tv:eq:avg}, $\sum_{s\in\mathsf P'}2(\rho^2-\rho N_s)\le0$. As $2(\rho^2-\rho N_s)=\rho^2-N_s^2+(N_s-\rho)^2$,
\[
 0\ge\sum_{s\in\mathsf P'}\bigl(\rho^2-N_s^2+(N_s-\rho)^2\bigr)\ge l\rho^2-lB_z+l\sum_{s\in\mathsf P'}\operatorname{dist}(U,V_s)^2+\sum_{s\in\mathsf P'}(N_s-\rho)^2 .
\]
So
\[
 \rho^2+\sum_{s\in\mathsf P'}\operatorname{dist}(U,V_s)^2\le B_z.
\]
If $\rho^2=B_z$, then $U=V_s$ for every $s\in\mathsf P'$.
\end{proof}

\emph{Gradings and balanced systems.} We show that a grading at a point $b$ preserves every opposite pair splitting $b$, and that the center of a plane family is split by the pairs of every balanced system, with vanishing pairings at the positive indices.

\begin{lemma}[Opposite pairs at a grading]\label{tv:lem:gpair}
Let $\mathcal N$ be a $G_p$-space, $b$ a point of $\mathcal N$ with $g\cdot b=b$ ($g\in G_p$), $(\mathcal N_1,c,b')$ a grading of $\mathcal N$ at $b$, $\beta=c_*b$, and $(n,n')$ an opposite pair of points of $\mathcal N$ such that $b$ is split by $(n,n')$. Then $(c_*n,c_*n')$ is opposite, $\beta$ and $b'$ are split by $(c_*n,c_*n')$, and $\langle b',c_*n\rangle=-\langle b,n\rangle$.

For every point $z$ split by $(n,n')$, $c_*z$ is split by $(c_*n,c_*n')$, $\langle c_*z,c_*n\rangle=\langle z,n\rangle$ and $\langle c_*z,c_*n'\rangle=\langle z,n'\rangle$.
\end{lemma}

\begin{proof}
Put $\mu=\|n\|$, $B=\|b\|^2$ and $\nu=\langle b,n\rangle$. By Lemma~\ref{gm:lem:split}(1),(2), $\|n'\|=\mu$, $\langle n,n'\rangle=-\mu^2$ and $\langle b,n'\rangle=-\nu$. Let $r\ge0$, $x=n\boxplus r\cdot b$ and $x'=n'\boxplus r\cdot b$. By Lemma~\ref{gm:lem:split}(3), $r\cdot b$, $x$ and $x'$ are split by $(n,n')$, and $\langle n',x\rangle=\langle n',n\rangle+\langle n',r\cdot b\rangle=-\mu^2-r\nu$.

By Lemma~\ref{tu:lem:rules}(2) for the pair $(n,n')$ with $z=w=r\cdot b$, $a=1$, and for the pair $(n',n)$ with $z=x$, $w=r\cdot b$, $a=1$, and by Lemma~\ref{rp:lem:inner}(1),(2),
\[
 \langle x,r\cdot b\rangle=\langle r\cdot b,r\cdot b\boxplus n\rangle=r^2B+r\nu,\qquad\langle x,x'\rangle=\langle x,r\cdot b\boxplus n'\rangle=\langle x,r\cdot b\rangle+\langle x,n'\rangle=r^2B-\mu^2 .
\]
By Lemma~\ref{rp:lem:inner}(1),(3), $\|x\|^2=\mu^2+r^2B+2r\nu$ and $\|x'\|^2=\mu^2+r^2B-2r\nu$; by Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(n\boxplus r\cdot b,n'\boxplus r\cdot b)^2=\|x\|^2+\|x'\|^2-2\langle x,x'\rangle=4\mu^2\qquad(r\ge0).
\]
So $d_b(n,n')=2\mu$, and $\operatorname{dist}(c_*n,c_*n')=2\mu$ by (Gr4). As $\|c_*n\|=\|c_*n'\|=\mu$ \eqref{tn:eq:mono}, $\langle c_*n,c_*n'\rangle=-\mu^2$ and $\|c_*n\boxplus c_*n'\|^2=0$ (Lemma~\ref{rp:lem:inner}(3)): $(c_*n,c_*n')$ is opposite. The assertions on $z$ are Lemma~\ref{tn:lem:opp}.

By (Gr1), (Gr2), $(\beta,b')$ is opposite and $c_*n$, $c_*n'$ are split by it; Lemma~\ref{te:lem:split}(2) shows that $\beta$, $b'$ are split by $(c_*n,c_*n')$. Finally, by Lemma~\ref{gm:lem:split}(2) and (Gr3), $\langle b',c_*n\rangle=-\langle\beta,c_*n\rangle=-\langle b,n\rangle$.
\end{proof}

\begin{lemma}[Balanced systems at the center]\label{tv:lem:bal}
Let $U$ be a plane family for a system $Y$ on a $G_p$-space $\mathcal N$, $b=b_U$ its center, and $Z$ a system on $\mathcal N$ balanced for $U$.
\begin{enumerate}
\item For $i,j\in\N$, $U(e_i)$ is split by $(z_j,z'_j)$. For $0\ne d\in V$, $U(d)$ is split by $(z_0,z'_0)$ and $\langle U(d),z_0\rangle=\langle U(e_0),z_0\rangle$.
\item For $j\in\N$, $b$ is split by $(z_j,z'_j)$; $\langle b,z_0\rangle=\langle U(e_0),z_0\rangle$, and $\langle b,z_j\rangle=\langle b,z'_j\rangle=0$ for $j\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a permutation $\pi$ of $\N$ fixing all but finitely many elements let $\pi^\varsigma$ be the permutation with $\pi^\varsigma(0)=0$ and $\pi^\varsigma(l+1)=\pi(l)+1$; then $(g_\pi)^\varsigma=g_{\pi^\varsigma}$ (both fix $e_0$ and map $e_{l+1}=\varsigma e_l$ to $\varsigma e_{\pi(l)}=e_{\pi(l)+1}$), and every such permutation fixing $0$ is of the form $\pi^\varsigma$.

For $h\in G_p$, $h^\varsigma e_0=e_0$, and $h^\varsigma$, $(h^\varsigma)^{-1}=(h^{-1})^\varsigma$ map $\varsigma V$ into $\varsigma V$, on which $e^*_0$ vanishes; so $e^*_0\circ(h^\varsigma)^{-1}=e^*_0$, and (X1) gives
\begin{equation}\label{tv:eq:fix}
 h^\varsigma\cdot z_0=z_0,\qquad h^\varsigma\cdot z'_0=z'_0\qquad(h\in G_p).
\end{equation}
Each $g\in G_p$ acts on points by an isometry preserving $\boxplus$, $0$ and pairings (Lemma~\ref{rp:lem:inner}(6)); so it maps opposite pairs to opposite pairs, and points split by a pair to points split by the image pair (Lemma~\ref{gm:lem:split}(2)).

(1) By Definition~\ref{tq:def:plane}(2) and Lemma~\ref{gm:lem:split}(2), $U(e_0)$ is split by $(z_j,z'_j)$ for $j=0,1,2$. Let $j\ge3$ and $\tau$ the transposition of $2$ and $j$; then $\tau=\pi^\varsigma$ for the transposition $\pi$ of $1$ and $j-1$, and $g_\pi e_0=e_0$, so $g_\tau\cdot U(e_0)=g_\pi\star U(e_0)=U(e_0)$ by (U1).

By \eqref{tf:eq:perm} for $Z$, $U(e_0)$ is split by $(g_\tau\cdot z_2,g_\tau\cdot z'_2)=(z_j,z'_j)$. Let $i\ge1$ and $\pi$ the transposition of $0$ and $i$. By (U1),
\[
 U(e_i)=g_\pi\star U(e_0)=g_{\pi^\varsigma}\cdot U(e_0),
\]
and $g_{\pi^\varsigma}$ permutes the pairs $(z_j,z'_j)$ \eqref{tf:eq:perm}; so $U(e_i)$ is split by every $(z_j,z'_j)$.

For $0\ne d\in V$ take $h\in G_p$ with $he_0=d$ (proof of Lemma~\ref{tr:lem:center}); then $U(d)=h^\varsigma\cdot U(e_0)$ by (U1), and by \eqref{tv:eq:fix}, $U(d)$ is split by $(z_0,z'_0)$ and $\langle U(d),z_0\rangle=\langle h^\varsigma\cdot U(e_0),h^\varsigma\cdot z_0\rangle=\langle U(e_0),z_0\rangle$.

(2) Let $j\in\N$. The points split by $(z_j,z'_j)$ form a closed set closed under $\boxplus$ and $t\cdot$ ($t\ge0$) (Lemma~\ref{gm:lem:split}(3)); by (1) it contains the points $s_{n+1}$, $c_n$ of Definition~\ref{tq:def:plane}(3), hence $b=\lim_nc_n$. By Lemma~\ref{gm:lem:split}(3), Lemma~\ref{rp:lem:inner}(1) and (1), $\langle c_n,z_0\rangle=(n+1)^{-1}\sum_{i\le n}\langle U(e_i),z_0\rangle=\langle U(e_0),z_0\rangle$; so $\langle b,z_0\rangle=\langle U(e_0),z_0\rangle$.

By Lemma~\ref{tr:lem:center}, $g^\varsigma\cdot b=g\star b=b$ for $g\in G_p$. For $l\ge1$ let $\tau_l$ be the transposition of $1$ and $l$ (the identity if $l=1$); as $\tau_l(0)=0$, $g_{\tau_l}\cdot b=b$, and $g_{\tau_l}\cdot z_1=z_l$, $g_{\tau_l}\cdot z'_1=z'_l$ \eqref{tf:eq:perm}. So $\langle b,z_l\rangle=\langle b,z_1\rangle$ and $\langle b,z'_l\rangle=\langle b,z'_1\rangle$ for $l\ge1$.

With $T_n$ of Lemma~\ref{tf:lem:cross}(2) for $Z$, Lemma~\ref{rp:lem:inner}(1),(3) (by induction on the number of terms) and \eqref{s7:eq:CS},
\[
 n\langle b,z_1\rangle=\sum_{l=1}^n\langle b,z_l\rangle\le\langle b,T_n\rangle\le\|b\|\,\|T_n\|=\sqrt n\,\|b\|\,\|z_0\|\qquad(n\ge1),
\]
so $\langle b,z_1\rangle\le0$; with $T'_n$ in place of $T_n$, $\langle b,z'_1\rangle\le0$. As $b$ is split by $(z_1,z'_1)$, $\langle b,z_1\rangle+\langle b,z'_1\rangle=0$ (Lemma~\ref{gm:lem:split}(2)); so both vanish, and $\langle b,z_l\rangle=\langle b,z'_l\rangle=0$ for $l\ge1$.
\end{proof}

\begin{proposition}[Norm comparison at the center]\label{tr:inp:line}
Let $\mathcal N$ be a $G_p$-space, $Y$ a system on $\mathcal N$, $U$ a plane family for $Y$ with $\|b_U\boxplus\lambda_p\cdot y'_0\|^2\le\frac12S(Y)^2$, and $(\mathcal N_1,c,b')$ a grading of $\mathcal N^\varsigma$ at $b_U$. Put $Q(d)=c_*U(d)\boxplus b'$ ($0\ne d\in V$). Then $\langle Q(e_0),Q(e_1)\rangle=0$, $Q(e_0+e_1)\boxplus Q(e_1)=Q(e_0)\boxplus Q(e_1)$,
\[
 (p^2+1)\|Q(e_0)\|^2=\bigl\|\mathcal I\bigl(\mathsf P,(Q(d_s))_{s\in\mathsf P};\infty\bigr)\bigr\|^2,\qquad\operatorname{dist}\bigl(Q(e_0),\lambda_p\cdot c_*y_1\bigr)^2=\tfrac12S(Y)^2 ,
\]
and for every system $G$ on $\mathcal N$ balanced for $U$ there is a system $G'$ on $\mathcal N_1$ such that $c$ carries $G^\varsigma$ to $G'$ and $Q(e_0)$, $Q(e_1)$ are split by $(G'_F(e_0),G'_H(e^*_0))$.
\end{proposition}

\begin{proof}
Put $b=b_U$, $\beta=c_*b$, $k=p+1$, $\lambda=\lambda_p=\frac k2$, $t=\frac pk$, and
\[
 m=\|y_0\|^2,\quad M=\mathcal M(Y),\quad E=S(Y)^2,\quad B=\|b\|^2,\quad\gamma=\langle U(e_0),y_0\rangle,\quad v=\|b\boxplus\lambda\cdot y'_0\|^2,
\]
\[
 N_0=\|Q(e_0)\|^2,\quad r=\langle Q(e_0),Q(e_1)\rangle,\quad I=\mathcal I\bigl(\mathsf P,(Q(d_s))_{s\in\mathsf P};\infty\bigr),\quad\eta=c_*y_0,\quad\eta'=c_*y'_0 .
\]
By (U1), $U$ is an equivariant family of points of the $G_p$-space $\mathcal N^\varsigma$ (Lemma~\ref{tq:lem:shift}(1)), so Lemma~\ref{tu:lem:tail} applies to $\mathcal N^\varsigma$ and $U$, with limit $b$ (Definition~\ref{tq:def:plane}(3)) and $q=Q$. By (U5), Lemma~\ref{tv:lem:bal} applies to $Z=Y$.

As $b$ is split by $(y_0,y'_0)$ and by $(y_1,y'_1)$ (Lemma~\ref{tv:lem:bal}(2)), Lemma~\ref{tv:lem:gpair} applies to the grading $(\mathcal N_1,c,b')$ of $\mathcal N^\varsigma$ at $b$ and to these two pairs.

\emph{Upper bound.} By Lemma~\ref{tu:lem:tail}(1) and (U2), for $0\ne d\in V$, $Q(d)$ is split by $(\beta,b')$, $\langle Q(d),\beta\rangle=0$ and $\|Q(d)\|^2=\|U(e_0)\|^2-B=M-B$; so $N_0=M-B$. Let $s\ne s'$ in $\mathsf P$. As $d_s,d_{s'}$ is a basis of $\F_pe_0+\F_pe_1$, the linear map $g$ with $ge_0=d_s$, $ge_1=d_{s'}$, $ge_l=e_l$ ($l\ge2$) lies in $G_p$, and Lemma~\ref{tu:lem:tail}(1) gives $\langle Q(d_s),Q(d_{s'})\rangle=\langle g\cdot Q(e_0),g\cdot Q(e_1)\rangle=r$.

For $n\ge2$, $g_{(0\,n)}e_1=e_1$, so $g_{(0\,n)}\cdot Q(e_1)=Q(e_1)$, and Lemma~\ref{tu:lem:tail}(3) for $\xi=Q(e_1)$ gives $r\le0$. Lemma~\ref{tv:lem:eqpair} for $z=(Q(d_s))_{s\in\mathsf P}$, with $m=N_0$ and $t=r$ there, gives
\begin{equation}\label{tv:eq:up}
 \|I\|^2\le(p^2+1)N_0+2pr\le(p^2+1)N_0 .
\end{equation}

\emph{The center.} By Lemma~\ref{tv:lem:bal}(2) and Lemma~\ref{gm:lem:split}(2), $\langle b,y_0\rangle=\gamma$, $\langle b,y'_0\rangle=-\gamma$ and $\langle b,y_1\rangle=0$. By Lemma~\ref{rp:lem:inner}(1),(3), Lemma~\ref{gm:lem:split}(1) and $2\lambda=k$, and by Lemma~\ref{tq:lem:M}(2),
\begin{equation}\label{tv:eq:vM}
 v=B+\lambda^2m-k\gamma,\qquad M=2\lambda^2m+E .
\end{equation}

\emph{Lower bound.} Let $s\in\mathsf P$. By Lemma~\ref{tv:lem:bal}(1) and Lemma~\ref{gm:lem:split}(2), $U(d_s)$ is split by $(y_0,y'_0)$ and $\langle U(d_s),y'_0\rangle=-\langle U(d_s),y_0\rangle=-\gamma$. By Lemma~\ref{tv:lem:gpair}, $c_*U(d_s)$ is split by $(\eta,\eta')$ and $\langle c_*U(d_s),\eta'\rangle=-\gamma$; with \eqref{tm:eq:scal} and Lemma~\ref{rp:lem:inner}(1), $\langle c_*U(d_s),c_*(t\cdot y'_0)\rangle=\langle U(d_s),t\cdot y'_0\rangle$, and Lemma~\ref{tn:lem:pair}(2) gives $c_*(U(d_s)\boxplus t\cdot y'_0)=c_*U(d_s)\boxplus t\cdot\eta'$.

By (Gr2), $c_*U(d_s)$ is split by $(\beta,b')$, so by Lemma~\ref{tu:lem:rules}(1) and Lemma~\ref{gm:lem:split}(4) for the pair $(b',\beta)$, $c_*U(d_s)=Q(d_s)\boxplus\beta$. The pairs $(\eta',\eta)$ and $(\beta,b')$ are opposite (Lemma~\ref{tv:lem:gpair}, (Gr1)), and the points $c_*U(d_s)$, $Q(d_s)=c_*U(d_s)\boxplus b'$ are split by them (Lemma~\ref{tu:lem:rules}(1); $b'$ is split by $(\eta,\eta')$ by Lemma~\ref{tv:lem:gpair}, and split points are closed under $\boxplus$ by Lemma~\ref{gm:lem:split}(3)); by Lemma~\ref{wl:lem:transl} ($|\mathsf P|=k$, $kt=p$),
\[
 \mathcal I\bigl(\mathsf P,(c_*U(d_s)\boxplus t\cdot\eta')_s;\infty\bigr)=J\boxplus p\cdot\eta',\qquad J=\mathcal I\bigl(\mathsf P,(c_*U(d_s))_s;\infty\bigr)=I\boxplus k\cdot\beta .
\]
By Lemma~\ref{tq:lem:M}(1) for these pairs, $\langle J,\eta'\rangle=\sum_s\langle c_*U(d_s),\eta'\rangle=-k\gamma$ and $\langle I,\beta\rangle=\sum_s\langle Q(d_s),\beta\rangle=0$. As $\|\eta'\|^2=m$ and $\|\beta\|^2=B$ (\eqref{tn:eq:mono}, Lemma~\ref{gm:lem:split}(1)), Lemma~\ref{rp:lem:inner}(1),(3) gives $\|J\boxplus p\cdot\eta'\|^2=\|I\|^2+k^2B+2k\langle I,\beta\rangle+p^2m+2p\langle J,\eta'\rangle=\|I\|^2+k^2B+p^2m-2pk\gamma$. By (U4) and Lemma~\ref{tn:lem:S}(2) for $c$,
\[
 (p^2+p+1)(M-pm)\le\bigl\|\mathcal I\bigl(\mathsf P,(U(d_s)\boxplus t\cdot y'_0)_s;\infty\bigr)\bigr\|^2\le\|J\boxplus p\cdot\eta'\|^2=\|I\|^2+k^2B+p^2m-2pk\gamma .
\]
As $(p^2+p+1)p+p^2=pk^2$, $N_0=M-B$, $k^2=4\lambda^2$ and by \eqref{tv:eq:vM},
\[
 \begin{aligned}(p^2+p+1)(M-pm)-k^2B-p^2m+2pk\gamma&=(p^2+1)N_0+p\bigl(M-2B+2k\gamma-k^2m\bigr)\\&=(p^2+1)N_0+p(E-2v).\end{aligned}
\]
Hence
\begin{equation}\label{tv:eq:low}
 (p^2+1)N_0+p(E-2v)\le\|I\|^2 .
\end{equation}

\emph{Equality.} By hypothesis $2v\le E$. By \eqref{tv:eq:low} and \eqref{tv:eq:up},
\[
 0\le p(E-2v)\le\|I\|^2-(p^2+1)N_0\le2pr\le0 .
\]
So $r=0$, $2v=E$ and $\|I\|^2=(p^2+1)N_0=(p^2+1)\|Q(e_0)\|^2$; these are the first and the third assertion. This is the equality case of Lemma~\ref{tv:lem:eqpair} (with $t=r=0$); for $(a,b,s)=(\infty,0,1)$, $d_\infty=e_1$, $d_0=e_0$, $d_1=e_0+e_1$, it gives $Q(e_1)\boxplus Q(e_0)=Q(e_1)\boxplus Q(e_0+e_1)$, which is the identity $Q(e_0+e_1)\boxplus Q(e_1)=Q(e_0)\boxplus Q(e_1)$ (Lemma~\ref{rp:lem:inner}(2)).

\emph{The distance.} By Lemma~\ref{tv:lem:bal}(1), $U(e_0)$ is split by $(y_1,y'_1)$. By Lemma~\ref{tv:lem:gpair} for this pair, $c_*U(e_0)$ and $b'$ are split by $(c_*y_1,c_*y'_1)$, $\langle c_*U(e_0),c_*y_1\rangle=\langle U(e_0),y_1\rangle$ and $\langle b',c_*y_1\rangle=-\langle b,y_1\rangle=0$. By Lemma~\ref{gm:lem:split}(3) and (U3), $\langle Q(e_0),c_*y_1\rangle=\langle U(e_0),y_1\rangle=km-\gamma$.

By \eqref{tn:eq:mono} and Lemma~\ref{tf:lem:cross}(1), $\|c_*y_1\|^2=m$. By Lemma~\ref{rp:lem:metric}(5), Lemma~\ref{rp:lem:inner}(1), $2\lambda k=4\lambda^2$, \eqref{tv:eq:vM} and $2v=E$,
\[
 \operatorname{dist}\bigl(Q(e_0),\lambda\cdot c_*y_1\bigr)^2=N_0+\lambda^2m-2\lambda(km-\gamma)=(M-B)-3\lambda^2m+k\gamma=E-v=\tfrac12E .
\]

\emph{Old systems.} Let $G$ be a system on $\mathcal N$ balanced for $U$, $a_j=G_F(e_j)$ and $a'_j=G_H(e^*_j)$ ($j\in\N$). By Lemma~\ref{tv:lem:bal} for $Z=G$, $b$, $U(e_0)$ and $U(e_1)$ are split by $(a_1,a'_1)$. By Lemma~\ref{tv:lem:gpair}, $(c_*a_1,c_*a'_1)$ is opposite, and $b'$, $c_*U(e_0)$, $c_*U(e_1)$ are split by it; by Lemma~\ref{gm:lem:split}(3), so are $Q(e_0)$ and $Q(e_1)$.

By Lemma~\ref{tq:lem:shift}(2), $G^\varsigma$ is a system on $\mathcal N^\varsigma$ with $G^\varsigma_F(e_0)=a_1$ and $G^\varsigma_H(e^*_0)=a'_1$; by Lemma~\ref{tn:lem:image}(2) for $c$, $G'=c_*G^\varsigma$ is a system on $\mathcal N_1$, $c$ carries $G^\varsigma$ to $G'$, and $(G'_F(e_0),G'_H(e^*_0))=(c_*a_1,c_*a'_1)$.
\end{proof}

In \cite[\S\S57.1, 57.2]{abcQ} (over $\Q$), the bound of Lemma~\ref{tv:lem:eqpair} is the bound for interpolations of points with equal norms and equal pairings, and the two inequalities \eqref{tv:eq:low}, \eqref{tv:eq:up} are the two norm comparisons at the center. The inequality $2\|b_U\boxplus\lambda_p\cdot y'_0\|^2\ge S(Y)^2$ follows from \eqref{tv:eq:low}, \eqref{tv:eq:up} for every grading at $b_U$; the gradings exist by Proposition~\ref{tr:inp:grade}.

\subsection{Estimates at the center}\label{nf:heading442}
We derive the lower estimate at the center from the preceding gradings. We use the notation of \S\ref{tq:sss:finite}.

\begin{lemma}[Lower bound at the center]\label{tv:lem:half}
Let $\mathcal N$ be a $G_p$-space, $Y$ a system on $\mathcal N$ and $U$ a plane family for $Y$. Then $\frac12S(Y)^2\le\|b_U\boxplus\lambda_p\cdot y'_0\|^2$.
\end{lemma}

\begin{proof}
By Lemma~\ref{tr:lem:center}, $g\star b_U=b_U$ for $g\in G_p$, and $\mathcal N^\varsigma$ is a $G_p$-space (Lemma~\ref{tq:lem:shift}(1)); Proposition~\ref{tr:inp:grade} gives a grading $(\mathcal N_1,c,b')$ of $\mathcal N^\varsigma$ at $b_U$. Put $Q(d)=c_*U(d)\boxplus b'$.

The paragraphs \emph{Upper bound}, \emph{The center} and \emph{Lower bound} of the proof of Proposition~\ref{tr:inp:line} do not use the hypothesis $\|b_U\boxplus\lambda_p\cdot y'_0\|^2\le\frac12S(Y)^2$; in their notation they give \eqref{tv:eq:low} and \eqref{tv:eq:up}, so $p(E-2v)\le\|I\|^2-(p^2+1)N_0\le2pr\le0$, i.e.\ $E\le2v$.
\end{proof}

\begin{proposition}[The line family at the center]\label{tu:prop:line}
Let $\mathcal N$, $Y$, $U$, $(\mathcal N_1,c,b')$ and $Q$ be as in Proposition~\ref{tr:inp:line}. Then $Q$ is a line family on $\mathcal N_1$, closed at infinity, with
\[
 (p^2+1)\|Q(e_0)\|^2\le\bigl\|\mathcal I\bigl(\mathsf P,(Q(d_s))_{s\in\mathsf P};\infty\bigr)\bigr\|^2,\qquad\operatorname{dist}\bigl(Q(e_0),\lambda_p\cdot c_*y_1\bigr)^2=\tfrac12S(Y)^2 ,
\]
and for every system $G$ on $\mathcal N$ balanced for $U$ there is a system $G'$ on $\mathcal N_1$ such that $c$ carries $G^\varsigma$ to $G'$ and $Q(e_0)$, $Q(e_1)$ are split by $(G'_F(e_0),G'_H(e^*_0))$.
\end{proposition}

\begin{proof}
By (U1), Lemma~\ref{tu:lem:tail} applies to the $G_p$-space $\mathcal N^\varsigma$ (Lemma~\ref{tq:lem:shift}(1)) and the family $U$; its limit $b$ is the center $b_U$ of Definition~\ref{tq:def:plane}(3), and $q=Q$. (L1) is Lemma~\ref{tu:lem:tail}(1). (L2): by Lemma~\ref{tu:lem:tail}(1), $\overline{Q(e_0)}=\overline{U(e_0)}-\bar b_U$, and $\overline{U(e_0)}=0$ by (U2).

Means are additive, $\overline{t\cdot y}=t\bar y$, and $|\bar x-\bar y|\le\operatorname{dist}(x,y)$ (proof of Lemma~\ref{gm:lem:split}(2)); as $\overline{U(e_i)}=\overline{U(e_0)}=0$, the means $c_n$ of Definition~\ref{tq:def:plane}(3) have mean $0$, and so has $b_U=\lim c_n$.

So $\overline{Q(e_0)}=0$. $\langle Q(e_0),Q(e_1)\rangle=0$ by Proposition~\ref{tr:inp:line}. (L3) and the remaining assertions are Proposition~\ref{tr:inp:line}, and $Q$ is closed at infinity by Lemma~\ref{tu:lem:tail}(3).
\end{proof}

\emph{Successive sums of a line family.} Let $Q$ be a line family on a $G_p$-space $\mathcal N_1$, closed at infinity, and $m=\|Q(e_0)\|^2$. For linearly independent $d_1,\dots,d_k\in V$ put $S_Q()=0$ and $S_Q(d_1,\dots,d_{j+1})=S_Q(d_1,\dots,d_j)\boxplus Q(d_{j+1})$. For $n\ge1$ let $E_n=\langle e_0,\dots,e_{n-1}\rangle$.

\begin{lemma}\label{tt:lem:T}
In this situation:
\begin{enumerate}
\item $\|Q(d)\|^2=m$ for $0\ne d\in V$; $\langle Q(u),Q(v)\rangle=0$ for independent $u,v$, and $=m$ for dependent $u,v\ne0$.
\item $S_Q(d_1,\dots,d_k)$ depends only on $U=\langle d_1,\dots,d_k\rangle$; write $T(U)$. Then $T(0)=0$, $T(\langle d\rangle)=Q(d)$, $T(U\oplus\langle d\rangle)=T(U)\boxplus Q(d)$ for $d\notin U$, $g\cdot T(U)=T(gU)$ ($g\in G_p$), and $\|T(U)\|^2=m\dim U$.
\item For finite-dimensional subspaces $U,W,C$ with $C\subseteq U$ and $0\ne d\in V$: $\langle Q(d),T(U)\rangle=0$ if $d\notin U$, $\langle Q(d),T(U)\rangle\ge0$, $\langle T(U),T(C)\rangle=m\dim C$ and $\langle T(U),T(W)\rangle\ge m\dim(U\cap W)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For independent $u_1,\dots,u_k$ there is $g\in G_p$ with $ge_{i-1}=u_i$ ($i\le k$) (complete to a basis of some $E_N$ and put $ge_l=e_l$, $l\ge N$). Each $g\cdot$ is an isometry commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), so by (L1) $g\cdot S_Q(d_1,\dots,d_k)=S_Q(gd_1,\dots,gd_k)$. We use the superadditivity $\langle z,x_1\boxplus\dots\rangle\ge\sum_i\langle z,x_i\rangle$ of iterated sums (Lemma~\ref{rp:lem:inner}(3), $\langle z,0\rangle=0$).

(1) By transitivity of $G_p$ on nonzero vectors and on independent pairs, (L1) and (L2). For $v=cu$, $Q(v)=Q(u)$.

(2), (3) Let $d,d_1,\dots,d_k$ be independent and $g\in G_p$ with $gd=e_0$, $gd_i=e_i$ ($1\le i\le k$). Then $\langle Q(d),S_Q(d_1,\dots,d_k)\rangle=\langle Q(e_0),\xi\rangle$ with $\xi=S_Q(e_1,\dots,e_k)$; for $n>k$, $g_{(0\,n)}e_i=e_i$ ($1\le i\le k$), so $g_{(0\,n)}\cdot\xi=\xi$, and $\langle Q(e_0),\xi\rangle\le0$ as $Q$ is closed at infinity. By superadditivity and (1), $\langle Q(d),S_Q(d_1,\dots,d_k)\rangle\ge0$. Hence
\begin{equation}\label{tt:eq:perp}
 \langle Q(d),S_Q(d_1,\dots,d_k)\rangle=0,\qquad \|S_Q(d_1,\dots,d_{k+1})\|^2=\|S_Q(d_1,\dots,d_k)\|^2+m ,
\end{equation}
the second by Lemma~\ref{rp:lem:inner}(3); so $\|S_Q(d_1,\dots,d_k)\|^2=mk$. Let $s=(d_1,\dots,d_k)$, $s'=(d'_1,\dots,d'_k)$ be bases of $U$. If each $d'_j$ is a nonzero multiple of some $d_{\pi(j)}$ for a permutation $\pi$, then by superadditivity in both arguments and (1), $\langle S_Q(s),S_Q(s')\rangle\ge\sum_{i,j}\langle Q(d_i),Q(d'_j)\rangle=mk$, so
\[
 \operatorname{dist}(S_Q(s),S_Q(s'))^2\le mk+mk-2mk=0.
\]
If $s'=(d_1+cd_2,d_2,\dots,d_k)$ with $c\in\F_p^\times$, take $g\in G_p$ with $ge_0=d_1$, $ge_1=cd_2$; by (L3), (L1) and $0\boxplus x=x$,
\[
 Q(d_1+cd_2)\boxplus Q(d_2)=g\cdot\bigl(Q(e_0+e_1)\boxplus Q(e_1)\bigr)=g\cdot\bigl(Q(e_0)\boxplus Q(e_1)\bigr)=Q(d_1)\boxplus Q(d_2),
\]
and the later sums coincide, so $S_Q(s')=S_Q(s)$. Every basis of $U$ arises from $s$ by finitely many such steps (Gaussian elimination: permutations, scalings, and additions of a multiple of one basis vector to another, the pair moved to the first two places by a permutation). This proves the first assertion of (2). For the others let $(d_1,\dots,d_k)$ be a basis of $U$.

Then $T(0)=S_Q()=0$ and $T(\langle d\rangle)=0\boxplus Q(d)=Q(d)$; for $d\notin U$, $(d_1,\dots,d_k,d)$ is a basis of $U\oplus\langle d\rangle$, so $T(U\oplus\langle d\rangle)=S_Q(d_1,\dots,d_k)\boxplus Q(d)=T(U)\boxplus Q(d)$; $(gd_1,\dots,gd_k)$ is a basis of $gU$, so $g\cdot T(U)=g\cdot S_Q(d_1,\dots,d_k)=S_Q(gd_1,\dots,gd_k)=T(gU)$; and $\|T(U)\|^2=\|S_Q(d_1,\dots,d_k)\|^2=mk=m\dim U$ by \eqref{tt:eq:perp}.

In (3), the first assertion is \eqref{tt:eq:perp}, the second superadditivity and (1). Let $(c_1,\dots,c_j)$ be a basis of $C$ completed to a basis $(c_1,\dots,c_j,u_{j+1},\dots,u_k)$ of $U$; so
\[
 T(U)=(\cdots(T(C)\boxplus Q(u_{j+1}))\cdots)\boxplus Q(u_k).
\]
By superadditivity and (1), $\langle T(U),T(C)\rangle\ge\sum_{i\le j}\langle T(U),Q(c_i)\rangle\ge jm$, and
\[
 mk=\langle T(U),T(U)\rangle\ge\langle T(U),T(C)\rangle+\sum_{i>j}\langle T(U),Q(u_i)\rangle\ge\langle T(U),T(C)\rangle+(k-j)m .
\]
For $W$, write $T(W)$ as successive sum starting with a basis of $U\cap W$: $\langle T(U),T(W)\rangle\ge\langle T(U),T(U\cap W)\rangle+\sum_i\langle T(U),Q(w_i)\rangle\ge m\dim(U\cap W)$.
\end{proof}

\begin{lemma}\label{tt:lem:hyp}
In this situation let $n\ge2$, $H_n=\{g\in G_p:gE_n=E_n\}$, $V_n=T(E_n)$, and let $(\mathcal N_2,c,Z^-)$ be given by Proposition~\ref{tt:prop:grade} for $(\mathcal N_1,H_n,V_n)$ ($h\cdot V_n=T(hE_n)=V_n$ for $h\in H_n$). Put $Z=c_*V_n$, $L(d)=c_*Q(d)$ $(0\ne d\in E_n)$ and $D(U)=c_*T(U)\boxplus Z^-$ $(U\subseteq E_n)$.
\begin{enumerate}
\item $\|D(U)\|^2=m(n-\dim U)$ and $\langle D(U),D(W)\rangle\ge m(n-\dim U-\dim W+\dim(U\cap W))$.
\item If $U$ is a hyperplane of $E_n$ and $d\in E_n\smallsetminus U$, then $L(d)$, $D(U)$ are opposite; $\operatorname{law}(D(U))$ is the image of $\operatorname{law}(Q(e_0))$ under $u\mapsto-u$.
\item $\langle L(u),L(v)\rangle=0$ for independent $u,v\in E_n$, and $\langle L(u),D(U)\rangle=0$ for a hyperplane $U$ and $0\ne u\in U$.
\item For distinct hyperplanes $U,W$ of $E_n$, $\langle D(U),D(W)\rangle=0$ and $D(U)\boxplus D(W)=D(U\cap W)$.
\item $h\cdot L(d)=L(hd)$ and $h\cdot D(U)=D(hU)$ for $h\in H_n$.
\item Let $a,a'$ be opposite points of $\mathcal N_1$ such that $Q(e_i)$ is split by $(a,a')$ for all $i\in\N$. Then $c_*a$, $c_*a'$ are opposite, and $L(e_i)$ ($i<n$) and $D(U)$ for $U$ spanned by some of $e_0,\dots,e_{n-1}$ are split by $(c_*a,c_*a')$.
\end{enumerate}
\end{lemma}

\begin{proof}
By (Gr1), (Gr2), Lemma~\ref{gm:lem:split}(1),(2) and (Gr3), with Lemma~\ref{tt:lem:T}(2),(3), for $U\subseteq E_n$ and $0\ne d\in E_n$,
\begin{equation}\label{tt:eq:grZ}
 \begin{gathered}\|Z^-\|^2=\|Z\|^2=mn,\qquad\langle L(d),Z^-\rangle=-\langle Q(d),V_n\rangle=-m,\\ \langle c_*T(U),Z^-\rangle=-\langle c_*T(U),Z\rangle=-\langle T(U),V_n\rangle=-m\dim U ,\end{gathered}
\end{equation}
and by \eqref{tn:eq:mono} for $c$, $\langle c_*x,c_*y\rangle\ge\langle x,y\rangle$ for points $x,y$ of $\mathcal N_1$.

(1) By Lemma~\ref{rp:lem:inner}(3), $\|D(U)\|^2=m\dim U+mn-2m\dim U$. By superadditivity in both arguments, \eqref{tt:eq:grZ} and Lemma~\ref{tt:lem:T}(3),
\[
 \langle D(U),D(W)\rangle\ge\langle T(U),T(W)\rangle-m\dim U-m\dim W+mn\ge m\bigl(\dim(U\cap W)-\dim U-\dim W+n\bigr).
\]

(2) Put
\[
 A=c_*T(U),\qquad B=L(d),\qquad D=D(U).
\]
By Lemma~\ref{tt:lem:T}(2),(3), $V_n=T(U)\boxplus Q(d)$ and $\langle V_n,T(U)\rangle+\langle V_n,Q(d)\rangle=m(n-1)+m=\langle V_n,V_n\rangle$; by (Gr5), $Z=A\boxplus B$. By Lemma~\ref{gm:lem:split}(3) ($A$, $Z^-$ are split by $(Z,Z^-)$) and \eqref{tt:eq:grZ}, $\langle Z,D\rangle=\langle Z,A\rangle+\langle Z,Z^-\rangle=-m$, and $\langle D,A\rangle\ge\|A\|^2+\langle Z^-,A\rangle=0$. By superadditivity,
\[
 -m=\langle D,A\boxplus B\rangle\ge\langle D,A\rangle+\langle D,B\rangle\ge\langle D,B\rangle\ge-\|D\|\,\|B\|=-m ,
\]
the last by Lemma~\ref{rp:lem:metric}(5) and $\operatorname{dist}(D,B)\le\|D\|+\|B\|$, with $\|D\|^2=m$ by (1) and $\|B\|^2=m$ (Lemma~\ref{td:lem:weak}). So $\|D\boxplus B\|^2=m+m-2m=0$. By Lemma~\ref{cm:lem:sumlaw}(1), $u+v=0$ for $\nu_{D,B}$-almost all $(u,v)$; so $\operatorname{law}(D)$ is the reflection of $\operatorname{law}(B)=\operatorname{law}(Q(d))=\operatorname{law}(Q(e_0))$ (Lemma~\ref{td:lem:weak}, (L1)).

(3) Let $u\ne0$, $v$ be independent in $E_n$ and $U'$ a hyperplane of $E_n$ with $u\in U'$, $v\notin U'$; for the second assertion take $U'=U$ and $v\in E_n\smallsetminus U$. By superadditivity, \eqref{tt:eq:grZ} and Lemma~\ref{tt:lem:T}(3), $\langle L(u),D(U')\rangle\ge\langle Q(u),T(U')\rangle-m=0$, and $\langle L(u),L(v)\rangle\ge\langle Q(u),Q(v)\rangle=0$. By (2) and Lemma~\ref{gm:lem:split}(2), $\langle L(u),L(v)\rangle+\langle L(u),D(U')\rangle\le0$; so both vanish.

(4) Take $u\in W\smallsetminus U$. By (2) and Lemma~\ref{gm:lem:split}(2), $\langle D(W),L(u)\rangle+\langle D(W),D(U)\rangle\le0$, and $\langle D(W),L(u)\rangle=0$ by (3); with (1), $\langle D(U),D(W)\rangle=0$. Then $\|D(U)\boxplus D(W)\|^2=2m=\|D(U\cap W)\|^2$ by (1), and by (1) for the pairs $(U,U\cap W)$, $(W,U\cap W)$,
\[
 \langle D(U)\boxplus D(W),D(U\cap W)\rangle\ge\langle D(U),D(U\cap W)\rangle+\langle D(W),D(U\cap W)\rangle\ge2m ;
\]
so $\operatorname{dist}(D(U)\boxplus D(W),D(U\cap W))^2\le0$.

(5) By $c(hS)=h\,c(S)$, $h\cdot c_*x=c_*(h\cdot x)$; with Lemma~\ref{tt:lem:T}(2), $h\cdot Z^-=Z^-$ and Lemma~\ref{rp:lem:inner}(6).

(6) By Lemma~\ref{gm:lem:split}(3), $T(U)$ is split by $(a,a')$ for $U$ spanned by coordinate vectors; in particular $V_n$ is, and $\langle V_n,a\boxplus a'\rangle=0=\langle V_n,a\rangle+\langle V_n,a'\rangle$ by Lemma~\ref{gm:lem:split}(2). By (Gr5), $c_*a\boxplus c_*a'=c_*0=0$.

For $w$ split by $(a,a')$, \eqref{tn:eq:mono} for $c$ and Lemma~\ref{gm:lem:split}(2) give $0=\langle w,a\rangle+\langle w,a'\rangle\le\langle c_*w,c_*a\rangle+\langle c_*w,c_*a'\rangle\le0$, so $c_*w$ is split by $(c_*a,c_*a')$; this applies to $w=Q(e_i)$, $T(U)$, $V_n$.

By (Gr2) for $a$, $a'$, $\langle c_*a,Z\rangle+\langle c_*a,Z^-\rangle=0=\langle c_*a',Z\rangle+\langle c_*a',Z^-\rangle$; adding and using that $Z=c_*V_n$ is split, $\langle Z^-,c_*a\rangle+\langle Z^-,c_*a'\rangle=0$, so $Z^-$ is split by $(c_*a,c_*a')$ (Lemma~\ref{gm:lem:split}(2)). By Lemma~\ref{gm:lem:split}(3), $D(U)=c_*T(U)\boxplus Z^-$ is split.
\end{proof}

\begin{proposition}[Completion of a line family]\label{tr:inp:dual}
Let $\mathcal N_1$ be a $G_p$-space and $Q$ a line family on $\mathcal N_1$ closed at infinity. There are a $G_p$-space $\mathcal N'$, a weak equivariant map $\delta:\mathcal N_1\rightsquigarrow\mathcal N'$ and a system $P$ on $\mathcal N'$ with $P_F(v)=\delta_*Q(v)$ for $0\ne v\in V$, such that for every system $G$ on $\mathcal N_1$ for which $Q(e_0)$, $Q(e_1)$ are split by $(G_F(e_0),G_H(e^*_0))$ there is a system $G'$ on $\mathcal N'$ split by $P$ such that $\delta$ carries $G$ to $G'$.
\end{proposition}

\begin{proof}
\emph{The map.} For $n\ge2$ let $\mathcal N_2^{(n)}$, $c_n$, $Z_n$, $Z^-_n$, $L_n$, $D_n$ be as in Lemma~\ref{tt:lem:hyp}. Let $\mathcal U$ be an ultrafilter on $I=\{n\in\N:n\ge2\}$ containing all cofinite subsets, and $(\mathcal N',\psi)$ as in Lemma~\ref{lx:lem:ultra}(1) for $(\mathcal N_2^{(n)})_{n\in I}$ and $s_k=\{n\ge k\}$.

Put $\delta(S)=\psi((c_nS)_n)$, a comparison map by Lemma~\ref{lx:lem:ultra}(3). For $g\in G_p$ there is $n_g$ with $ge_l=e_l$ for $l\ge n_g$ and $gE_{n_g}=E_{n_g}$, so $g\in H_n$ for $n\in s_g=\{n\ge n_g\}$; let $g_n$ be the action of $g$ on $\mathcal N_2^{(n)}$ for $n\in s_g$ and $g_n=\mathrm{id}$ otherwise.

By Lemma~\ref{lx:lem:ultra}(2), $g\mapsto(g_n)_{\mathcal N'}$ is an action of $G_p$ by automorphisms preserving normalized length ($(gh)_n=g_nh_n$ for $n\in s_g\cap s_h$), so $\mathcal N'$ is a $G_p$-space, and $g\,\delta(S)=\psi((c_n\,gS)_n)=\delta(gS)$ by Proposition~\ref{tt:prop:grade} and Lemma~\ref{lx:lem:ultra}(1).

So $\delta$ is a weak equivariant map; by Lemma~\ref{lx:lem:upt}(3), $\delta_*x=\lim_{\mathcal U}c_{n*}x$ for points $x$ of $\mathcal N_1$.

\emph{The system.} Put $P_F(v)=\delta_*Q(v)$. For finite $\varphi$ let $n_\varphi\ge2$ with $\varphi(e_l)=0$ for $l\ge n_\varphi$; for $n\ge n_\varphi$, $U_n(\varphi)=E_n\cap\ker\varphi$ is a hyperplane of $E_n$, and by Lemma~\ref{tt:lem:hyp}(2) $\operatorname{law}(D_n(U_n(\varphi)))$ is the reflection of $\operatorname{law}(Q(e_0))$, independent of $n$; so $(D_n(U_n(\varphi)))_n$ is square integrable along $\mathcal U$, and we put $P_H(\varphi)=\lim_{\mathcal U}D_n(U_n(\varphi))$.

By Lemma~\ref{tt:lem:upair} and Lemma~\ref{tt:lem:hyp}, for finite $\varphi,\varphi'$ with distinct kernels and independent $u,v$,
\begin{equation}\label{tt:eq:Plim}
 \begin{gathered}\|P_H(\varphi)\|^2=\|P_F(u)\|^2=m,\qquad\langle P_F(u),P_F(v)\rangle=\langle P_H(\varphi),P_H(\varphi')\rangle=0,\\ \langle P_F(u),P_H(\varphi)\rangle=0\ \text{if }\varphi(u)=0,\qquad\langle P_F(u),P_H(\varphi)\rangle=-m\ \text{if }\varphi(u)\ne0,\end{gathered}
\end{equation}
since for $n$ large $u,v\in E_n$, $U_n(\varphi)\ne U_n(\varphi')$, and $u\in U_n(\varphi)$ if and only if $\varphi(u)=0$ (in the last case $\langle L_n(u),D_n\rangle=-\|L_n(u)\|^2=-m$ by Lemma~\ref{gm:lem:split}(1)).

(X1) By \eqref{tn:eq:equi} and (L1), $g\cdot P_F(v)=\delta_*Q(gv)=P_F(gv)$. For $n\in s_g$ with $n\ge n_\varphi,n_{\varphi\circ g^{-1}}$, $gU_n(\varphi)=E_n\cap\ker(\varphi\circ g^{-1})$, so $g_{n*}D_n(U_n(\varphi))=D_n(U_n(\varphi\circ g^{-1}))$ by Lemma~\ref{tt:lem:hyp}(5); by Lemma~\ref{lx:lem:upt}(4), $g\cdot P_H(\varphi)=P_H(\varphi\circ g^{-1})$. (X2) holds as $Q(cv)=Q(v)$ and $\ker(c\varphi)=\ker\varphi$. (X3) $\operatorname{law}(P_F(e_0))=\operatorname{law}(Q(e_0))$ has mean $0$ by (L2) and Lemma~\ref{td:lem:weak}, and by \eqref{tt:eq:Plim} and Lemma~\ref{rp:lem:inner}(3),
\[
 \|P_F(e_0)\boxplus P_H(e^*_0)\|^2=m+m-2m=0.
\]
 (X4) is \eqref{tt:eq:Plim} for $(e_0,e_1)$, $(e_0,e^*_1)$, $(e^*_0,e^*_1)$.

(X5) By \eqref{tt:eq:Plim} and \eqref{tn:eq:mono}, $\langle\delta_*Q(e_0+e_1),\delta_*Q(e_1)\rangle=0=\langle Q(e_0+e_1),Q(e_1)\rangle$ and likewise for $(e_0,e_1)$; by Lemma~\ref{tn:lem:pair}(2) and (L3),
\[
 P_F(e_0+e_1)\boxplus P_F(e_1)=\delta_*\bigl(Q(e_0+e_1)\boxplus Q(e_1)\bigr)=\delta_*\bigl(Q(e_0)\boxplus Q(e_1)\bigr)=P_F(e_0)\boxplus P_F(e_1).
\]
For $n\ge2$ the forms $\varphi_1=e^*_0+e^*_1$, $\varphi_2=e^*_1$, $\varphi_3=e^*_0$ have pairwise distinct kernels on $E_n$, and $U_n(\varphi_1)\cap U_n(\varphi_2)=U_n(\varphi_3)\cap U_n(\varphi_2)=:C_n$. By Lemma~\ref{tt:lem:hyp}(4), $R_n:=D_n(C_n)=D_n(U_n(\varphi_i))\boxplus D_n(U_n(\varphi_2))$ ($i=1,3$).

By Lemma~\ref{cm:lem:sumlaw}(1), $\operatorname{law}(R_n)$ is the image of a coupling of two laws equal to the reflection $\mu$ of $\operatorname{law}(Q(e_0))$ under $(u,v)\mapsto u+v$, and $(u+v)^2\mathbb 1_{\{|u+v|>2A\}}\le4u^2\mathbb 1_{\{|u|>A\}}+4v^2\mathbb 1_{\{|v|>A\}}$; so $\int_{|w|>2A}w^2\,d\operatorname{law}(R_n)\le8\int_{|u|>A}u^2\,d\mu$, $(R_n)$ is square integrable along $\mathcal U$, and we put $R=\lim_{\mathcal U}R_n$.

By Lemma~\ref{tt:lem:upair} and Lemma~\ref{tt:lem:hyp}(1),(4), $\|R\|^2=2m$ and $\langle P_H(\varphi_i),R\rangle=\lim_{\mathcal U}\langle D_n(U_n(\varphi_i)),R_n\rangle\ge m$ ($i=1,2,3$). Let $X_i=P_H(\varphi_i)\boxplus P_H(\varphi_2)$ ($i=1,3$).

By \eqref{tt:eq:Plim} and Lemma~\ref{rp:lem:inner}(3), $\|X_i\|^2=2m$ and $\langle X_i,R\rangle\ge\langle P_H(\varphi_i),R\rangle+\langle P_H(\varphi_2),R\rangle\ge2m$; so $\operatorname{dist}(X_i,R)=0$ and $X_1=R=X_3$, which is the second identity of (X5). So $P$ is a system on $\mathcal N'$.

\emph{Old systems.} Let $G$ be a system on $\mathcal N_1$ with $Q(e_0)$, $Q(e_1)$ split by $(a,a')=(G_F(e_0),G_H(e^*_0))$. For $i\ge2$ let $\pi$ be the transposition of $1$ and $i$; by (X1) and \eqref{tf:eq:perm}, $g_\pi\cdot a=a$, $g_\pi\cdot a'=a'$ and $g_\pi\cdot Q(e_1)=Q(e_i)$; as $g_\pi$ preserves pairings, $Q(e_i)$ is split by $(a,a')$ for all $i\in\N$ (Lemma~\ref{gm:lem:split}(2)).

By Lemma~\ref{tt:lem:hyp}(6), for $n\ge2$, $c_{n*}a$, $c_{n*}a'$ are opposite, and $L_n(e_i)$, $D_n(U_n(e^*_i))$ ($i=0,1$) are split by $(c_{n*}a,c_{n*}a')$. By Lemma~\ref{tt:lem:upair} and Lemma~\ref{gm:lem:split}(1), $\langle\delta_*a,\delta_*a'\rangle=\lim_{\mathcal U}\langle c_{n*}a,c_{n*}a'\rangle=-\|a\|^2$ and $\|\delta_*a\|=\|\delta_*a'\|=\|a\|$, so $\|\delta_*a\boxplus\delta_*a'\|^2=0$: $\delta_*a$, $\delta_*a'$ are opposite.

For $w\in\{P_F(e_0),P_F(e_1),P_H(e^*_0),P_H(e^*_1)\}$, the ultralimit of points $w_n$ split by $(c_{n*}a,c_{n*}a')$, Lemma~\ref{tt:lem:upair} and Lemma~\ref{gm:lem:split}(2) give $\langle w,\delta_*a\rangle+\langle w,\delta_*a'\rangle=\lim_{\mathcal U}(\langle w_n,c_{n*}a\rangle+\langle w_n,c_{n*}a'\rangle)=0$, so $w$ is split by $(\delta_*a,\delta_*a')$.

By Lemma~\ref{tn:lem:image}(2), $G'=\delta_*G$ is a system on $\mathcal N'$ and $\delta$ carries $G$ to $G'$; $P$ is split by $G'$, hence $G'$ is split by $P$ (Lemma~\ref{te:lem:split}(3)).
\end{proof}

\begin{proposition}[Completion of a plane family]\label{tq:inp:complete}
Let $\mathcal N$ be a $G_p$-space, $I$ a finite set, $Y$ and $Z_k$ ($k\in I$) systems on $\mathcal N$, and $U$ a plane family for $Y$ such that $Z_k$ is balanced for $U$ for every $k\in I$, the center $b_U$ exists and $\|b_U\boxplus\lambda_p\cdot y'_0\|^2\le\frac12S(Y)^2$.

There are a $G_p$-space $\mathcal N'$, a weak equivariant map $c:\mathcal N^\varsigma\rightsquigarrow\mathcal N'$, systems $Z'_k$ ($k\in I$) and an extremal system $P$ on $\mathcal N'$ such that $c$ carries $Z_k^\varsigma$ to $Z'_k$ and $Z'_k$ is split by $P$ for every $k\in I$, and
\[
 \operatorname{dist}\bigl(P_F(e_0),\lambda_p\cdot c_*y_1\bigr)^2\le\tfrac12\,S(Y)^2 .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{tr:lem:center}, $g\star b_U=b_U$ for all $g$, and $\mathcal N^\varsigma$ is a $G_p$-space (Lemma~\ref{tq:lem:shift}(1)). Proposition~\ref{tr:inp:grade} for $(\mathcal N^\varsigma,b_U)$ gives a grading $(\mathcal N_1,c_1,b')$, and Proposition~\ref{tu:prop:line} gives the line family $Q$ on $\mathcal N_1$, closed at infinity, and for each $k\in I$ a system $G'_k$ on $\mathcal N_1$ such that $c_1$ carries $Z_k^\varsigma$ to $G'_k$ and $Q(e_0)$, $Q(e_1)$ are split by $((G'_k)_F(e_0),(G'_k)_H(e^*_0))$.

Proposition~\ref{tr:inp:dual} for $Q$ gives $\mathcal N'$, $\delta:\mathcal N_1\rightsquigarrow\mathcal N'$, $P$, and systems $Z'_k$ on $\mathcal N'$ split by $P$ such that $\delta$ carries $G'_k$ to $Z'_k$. Put $c=\delta\circ c_1$, a weak equivariant map with $c_*=\delta_*\circ c_{1*}$ (Lemma~\ref{tn:lem:image}(1)); then
\[
 c_*(Z_k^\varsigma)_F(e_0)=\delta_*(G'_k)_F(e_0)=(Z'_k)_F(e_0),
\]
and likewise at $e^*_0$: $c$ carries $Z_k^\varsigma$ to $Z'_k$.

\emph{$P$ is extremal.} By $P_F(d_s)=\delta_*Q(d_s)$, Lemma~\ref{tn:lem:S}(2) for $\delta$, Proposition~\ref{tu:prop:line} and \eqref{tn:eq:mono},
\[
 \mathcal M(P)=\bigl\|\mathcal I\bigl(\mathsf P,(\delta_*Q(d_s))_s;\infty\bigr)\bigr\|^2\ge\bigl\|\mathcal I\bigl(\mathsf P,(Q(d_s))_s;\infty\bigr)\bigr\|^2\ge(p^2+1)\|Q(e_0)\|^2=(p^2+1)\|P_F(e_0)\|^2 ,
\]
and Lemma~\ref{tq:lem:M}(3) applies.

\emph{The distance.} By \eqref{tm:eq:scal}, $\lambda_p\cdot c_*y_1=\delta_*(\lambda_p\cdot c_{1*}y_1)$; by \eqref{tn:eq:mono} and Proposition~\ref{tu:prop:line},
\[
 \operatorname{dist}\bigl(P_F(e_0),\lambda_p\cdot c_*y_1\bigr)^2=\operatorname{dist}\bigl(\delta_*Q(e_0),\delta_*(\lambda_p\cdot c_{1*}y_1)\bigr)^2\le\operatorname{dist}\bigl(Q(e_0),\lambda_p\cdot c_{1*}y_1\bigr)^2=\tfrac12S(Y)^2 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tm:inp:finite}]
Proposition~\ref{tq:inp:plane} gives $\mathcal N$, $\delta:\mathcal M\rightsquigarrow\mathcal N^\varsigma$, $(Y_k)_{k\in I}$ and $U$; $\mathcal N^\varsigma$ is a $G_p$-space and $Y_k^\varsigma$ is a system on it by Lemma~\ref{tq:lem:shift}(1),(2).

Proposition~\ref{tq:inp:complete} for $\mathcal N$, $Y=Y_{k_0}$, $Z_k=Y_k$ and $U$ (its hypotheses are the conclusions of Proposition~\ref{tq:inp:plane}) gives $\mathcal N'$, $c:\mathcal N^\varsigma\rightsquigarrow\mathcal N'$, $(Z'_k)_{k\in I}$ and $P$. Put
\[
 \mathcal M'=\mathcal N',\qquad d=c\circ\delta,\qquad G'_k=Z'_k\quad(k\in I).
\]
By Lemma~\ref{tn:lem:image}(1), $d$ is a weak equivariant map and $d_*=c_*\circ\delta_*$, so $d$ carries $G_k$ to $G'_k$: $d_*(G_k)_F(e_0)=c_*(Y_k^\varsigma)_F(e_0)=(G'_k)_F(e_0)$, and likewise at $e^*_0$. Each $G'_k$ is split by $P$, and $P$ is extremal.

It remains to prove the energy condition for $(X,P)$, $X=G'_{k_0}$. By Lemma~\ref{tq:lem:shift}(2), $(Y_{k_0}^\varsigma)_F(e_0)=y_1$ with $y_1=(Y_{k_0})_F(e_1)$, so $x_0=c_*y_1$ as $c$ carries $Y_{k_0}^\varsigma$ to $X$. By Proposition~\ref{tm:inp:carry}(4), $S(V)\le S(V')$ whenever a weak equivariant map carries a system $V$ to a system $V'$; with Lemma~\ref{tq:lem:shift}(3),
\[
 S(Y_{k_0})=S(Y_{k_0}^\varsigma)\le S(X).
\]
Hence Proposition~\ref{tq:inp:complete} gives
\[
 2\operatorname{dist}(p_0,\lambda_p\cdot x_0)^2\le S(Y_{k_0})^2\le S(X)^2,
\]
and Lemma~\ref{tq:lem:crit} shows that $(X,P)$ satisfies the energy condition.
\end{proof}

\subsection{Plane families: identities at the center and a small center}\label{ap:ss:plane}
We prove the pairing identities of a plane family (Definition~\ref{tq:def:plane}) at its center (Lemma~\ref{ap:lem:ident}), an inequality for three points $\sigma,u,w$ with $\|u\|^2\le\langle\sigma,u\rangle$, $\|w\|^2\le\langle\sigma,w\rangle$ and $\langle u,w\rangle\le0$ (Lemma~\ref{ap:lem:cat}), and the resulting bound for the center of a plane family which is tested against a second point (Proposition~\ref{ap:prop:small}); from these and the existence of such a test point (Proposition~\ref{ap:inp:pair}, proved in \S\ref{aq:sss:approx} from Proposition~\ref{aq:inp:approx}, which is proved in \S\ref{ar:sss:inv} from Propositions~\ref{ar:inp:prep} and~\ref{ar:inp:fam}) we derive the statement of Proposition~\ref{tq:inp:plane}.

We use the shift $\varsigma$, $g^\varsigma$, $\mathcal N^\varsigma$ and Lemma~\ref{tq:lem:shift} of \S\ref{tq:sss:finite}, the quantity $\mathcal M(Y)$ of \eqref{tq:eq:M}, Lemmas~\ref{tq:lem:M}(2), \ref{tu:lem:center}, \ref{tu:lem:rules}(1)--(3), \ref{gm:lem:split}, \ref{rp:lem:inner}, \ref{rp:lem:metric}(5), \ref{te:lem:split}(1), \ref{tf:lem:cross}(1), \ref{tf:lem:mid}(3) with its proof, \ref{tv:lem:bal}, \eqref{tf:eq:perm} and \eqref{s7:eq:CS}.

\emph{Setting.} Throughout, $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)$, $k=p+1$ and $\lambda=\lambda_p=\frac k2$. Let $\mathcal N$ be a $G_p$-space, $Y$ a system on $\mathcal N$ with $y_l=Y_F(e_l)$, $y'_l=Y_H(e^*_l)$ ($l\in\N$), $V_Y=y_0\boxplus y_1$, $V'_Y=y'_0\boxplus y'_1$, and $a=\|y_0\|^2$. Let $U$ be a plane family for $Y$ (Definition~\ref{tq:def:plane}(1)) and $u_0=U(e_0)$.

By (U1), Lemma~\ref{tu:lem:center}(1) applies to the points $U(e_n)$ of $\mathcal N^\varsigma$ with $H=G_p$ acting by $\star$ and $h_{ij}=g_\tau$ ($\tau$ the transposition of $i,j$; $g_\tau\star U(e_l)=U(e_{\tau(l)})$ by \eqref{tf:eq:perm}); so the center $b=b_U$ exists, and $\langle u_0,b\rangle=\|b\|^2$ (Lemma~\ref{tu:lem:center}(4)). Put
\begin{equation}\label{ap:eq:usig}
 \kappa=\langle u_0,y_0\rangle-\lambda a,\qquad u_U=b\boxplus\lambda\cdot y'_0,\qquad \sigma_U=u_0\boxplus\lambda\cdot V'_Y .
\end{equation}
For a permutation $\pi$ of $\N$ fixing all but finitely many elements let $\pi^\varsigma(0)=0$ and $\pi^\varsigma(l+1)=\pi(l)+1$ (as in the proof of Lemma~\ref{tv:lem:bal}). Then $(g_\pi)^\varsigma e_0=e_0$ and $(g_\pi)^\varsigma e_{l+1}=\varsigma g_\pi e_l=e_{\pi(l)+1}$, that is,
\begin{equation}\label{ap:eq:pis}
 (g_\pi)^\varsigma=g_{\pi^\varsigma},\qquad g_\pi\star U(e_l)=U(e_{\pi(l)}),\qquad (g_\pi)^\varsigma\cdot y_l=y_{\pi^\varsigma(l)},\quad (g_\pi)^\varsigma\cdot y'_l=y'_{\pi^\varsigma(l)}
\end{equation}
by (U1) and \eqref{tf:eq:perm}. By Lemma~\ref{tf:lem:cross}(1) for $X=Y$, the pairs $(y_j,y'_j)$ are opposite, $\|y_j\|^2=\|y'_j\|^2=a$, and for $i\ne j$ the points $y_i,y'_i$ are split by $(y_j,y'_j)$ with $\langle y_i,y_j\rangle=\langle y'_i,y'_j\rangle=0$. Pairings are continuous: $\langle x,y\rangle=\frac12(\|x\|^2+\|y\|^2-\operatorname{dist}(x,y)^2)$ (Lemma~\ref{rp:lem:metric}(5)).

\begin{lemma}[Identities at the center]\label{ap:lem:ident}
In the setting above:
\begin{enumerate}
\item $u_0$, $U(e_n)$ ($n\in\N$) and $b$ are split by $(y_j,y'_j)$ for every $j\in\N$; $b$, $u_0$ and $\sigma_U$ lie in $\mathcal S(Y)$ (\S\ref{tf:sss:crit}).
\item $\langle b,y_0\rangle=\langle u_0,y_0\rangle=\lambda a+\kappa$, $\langle b,y'_0\rangle=-(\lambda a+\kappa)$, and $\langle u_0,y_j\rangle=\langle b,y_j\rangle=\langle b,y'_j\rangle=0$ for $j\ge2$, $\langle b,y_1\rangle=\langle b,y'_1\rangle=0$.
\item $u_U$ is split by $(y_0,y'_0)$, $b=u_U\boxplus\lambda\cdot y_0$, and $\|b\|^2=\lambda^2a+k\kappa+\|u_U\|^2$.
\item $\|\sigma_U\|^2=S(Y)^2$ and $\langle\sigma_U,u_U\rangle=\|u_U\|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The action $\cdot$ of $G_p$ on $\mathcal N$ preserves pairings, $\boxplus$, $t\cdot$ and opposite pairs, hence splitting (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{gm:lem:split}(6)).

(1) By (U5), $Y$ is balanced for $U$, and Lemma~\ref{tv:lem:bal}(1),(2) for $Z=Y$ shows that $U(e_n)$ $(n\in\N)$, in particular $u_0$, and $b$ are split by $(y_j,y'_j)$ for every $j\in\N$. In particular $b,u_0\in\mathcal S(Y)$. By Lemma~\ref{te:lem:split}(1), $y'_0,y'_1\in\mathcal S(Y)$, so $V'_Y$, $\lambda\cdot V'_Y$ and $\sigma_U$ lie in $\mathcal S(Y)$ (Lemma~\ref{gm:lem:split}(3), Lemma~\ref{tu:lem:rules}(1)).

(2) By Lemma~\ref{tv:lem:bal}(2) for $Z=Y$ and \eqref{ap:eq:usig}, $\langle b,y_0\rangle=\langle u_0,y_0\rangle=\lambda a+\kappa$ and $\langle b,y_j\rangle=\langle b,y'_j\rangle=0$ $(j\ge1)$; by (1) and Lemma~\ref{gm:lem:split}(2), $\langle b,y'_0\rangle=-\langle b,y_0\rangle$. It remains to show $\langle u_0,y_j\rangle=0$ for $j\ge2$.

Let $\beta_j=\langle u_0,y_j\rangle$. For $j\ge3$ let $\pi$ be the transposition of $1$ and $j-1$; then $\pi(0)=0$, $\pi^\varsigma$ is the transposition of $2$ and $j$, and by \eqref{ap:eq:pis} $(g_\pi)^\varsigma\cdot u_0=u_0$ and $(g_\pi)^\varsigma\cdot y_2=y_j$, $(g_\pi)^\varsigma\cdot y'_2=y'_j$. So $\beta_j=\beta_2=:\beta$, and likewise $\langle u_0,y'_j\rangle=\langle u_0,y'_2\rangle=-\beta$ by (1) and Lemma~\ref{gm:lem:split}(2).

\emph{$\beta=0$.} Let $T_n=(\cdots(y_2\boxplus y_3)\boxplus\cdots)\boxplus y_{n+1}$. By Lemma~\ref{gm:lem:split}(3) and the orthogonality relations above, $T_n$ is split by $(y_{n+2},y'_{n+2})$ and $\langle T_n,y_{n+2}\rangle=\sum_{i=2}^{n+1}\langle y_i,y_{n+2}\rangle=0$; by Lemma~\ref{rp:lem:inner}(3), $\|T_{n+1}\|^2=\|T_n\|^2+a$, so $\|T_n\|^2=na$. By Lemma~\ref{rp:lem:inner}(3) and \eqref{s7:eq:CS},
\[
 n\beta=\sum_{i=2}^{n+1}\langle u_0,y_i\rangle\le\langle u_0,T_n\rangle\le\|u_0\|\sqrt{na} ,
\]
so $\beta\le\|u_0\|\sqrt{a/n}\to0$. Let $T'_n=(\cdots(y'_2\boxplus y'_3)\boxplus\cdots)\boxplus y'_{n+1}$. For $i\ne j$, $y_i,y'_i$ are split by $(y'_j,y_j)$ (Lemma~\ref{tu:lem:rules}(1)) and $\langle y'_i,y'_j\rangle=0$, $\|y'_j\|^2=a$; so, as above, $T'_n$ is split by $(y'_{n+2},y_{n+2})$, $\langle T'_n,y'_{n+2}\rangle=\sum_{i=2}^{n+1}\langle y'_i,y'_{n+2}\rangle=0$, $\|T'_{n+1}\|^2=\|T'_n\|^2+a$ and $\|T'_n\|^2=na$. With $\langle u_0,y'_i\rangle=-\beta$ $(i\ge2)$,
\[
 -n\beta=\sum_{i=2}^{n+1}\langle u_0,y'_i\rangle\le\langle u_0,T'_n\rangle\le\|u_0\|\sqrt{na} ,
\]
so $-\beta\le\|u_0\|\sqrt{a/n}\to0$. So $\beta=0$.

(3) By (1) and Lemma~\ref{tu:lem:rules}(1), $b$ and $\lambda\cdot y'_0$ are split by $(y'_0,y_0)$, hence so is $u_U$ (Lemma~\ref{gm:lem:split}(3)). Lemma~\ref{tu:lem:rules}(3) for the pair $(y'_0,y_0)$, $x=b$, $a=\lambda$, $t=0$ gives $u_U\boxplus\lambda\cdot y_0=b\boxplus0=b$. By Lemma~\ref{rp:lem:inner}(1),(3), (2) and $k=2\lambda$,
\[
 \|u_U\|^2=\|b\|^2+\lambda^2a+2\lambda\langle b,y'_0\rangle=\|b\|^2+\lambda^2a-2\lambda(\lambda a+\kappa)=\|b\|^2-\lambda^2a-k\kappa .
\]

(4) For $w\in\mathcal S(Y)$, the proof of Lemma~\ref{tf:lem:mid}(3) gives: $w$ is split by $(V_Y,V'_Y)$, $(V_Y,V'_Y)$ is opposite, and
\begin{equation}\label{ap:eq:V}
 \langle w,V_Y\rangle=\langle w,y_0\rangle+\langle w,y_1\rangle,\qquad\langle w,V'_Y\rangle=\langle w,y'_0\rangle+\langle w,y'_1\rangle .
\end{equation}
By (U3) and (1), $\langle u_0,V'_Y\rangle=-\langle u_0,V_Y\rangle=-ka$; by Lemma~\ref{rp:lem:inner}(3) and (X4), $\|V'_Y\|^2=2a$. With (U2), Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{tq:lem:M}(2),
\[
 \|\sigma_U\|^2=\mathcal M(Y)+\lambda^2\cdot2a-2\lambda ka=\mathcal M(Y)-\tfrac{k^2}2a=S(Y)^2 .
\]
By (1), $\sigma_U$ and $b$ are split by $(y'_0,y_0)$, and $b,u_0,y'_0\in\mathcal S(Y)$ are split by $(V'_Y,V_Y)$. Lemma~\ref{tu:lem:rules}(2) for the pair $(y'_0,y_0)$, then for the pair $(V'_Y,V_Y)$ with $w=u_0$, together with \eqref{ap:eq:V}, (2), $\langle u_0,b\rangle=\|b\|^2$, (U1)--(U5), $\langle y'_0,u_0\rangle=-\langle u_0,y_0\rangle$ and $\langle y'_0,y'_1\rangle=0$ (X4), give
\begin{align*}
 \langle\sigma_U,u_U\rangle&=\langle\sigma_U,b\rangle+\lambda\langle\sigma_U,y'_0\rangle,\\
 \langle b,\sigma_U\rangle&=\langle b,u_0\rangle+\lambda\bigl(\langle b,y'_0\rangle+\langle b,y'_1\rangle\bigr)=\|b\|^2-\lambda(\lambda a+\kappa),\\
 \langle y'_0,\sigma_U\rangle&=\langle y'_0,u_0\rangle+\lambda\bigl(\|y'_0\|^2+\langle y'_0,y'_1\rangle\bigr)=-(\lambda a+\kappa)+\lambda a=-\kappa .
\end{align*}
Hence, by (3), $\langle\sigma_U,u_U\rangle=\|b\|^2-\lambda^2a-2\lambda\kappa=\|b\|^2-\lambda^2a-k\kappa=\|u_U\|^2$.
\end{proof}

\begin{lemma}\label{ap:lem:cat}
Let $\sigma,u,w$ be points of a filtered space over $K$ with
\[
 \|u\|^2\le\langle\sigma,u\rangle,\qquad\|w\|^2\le\langle\sigma,w\rangle,\qquad\langle u,w\rangle\le0 .
\]
Then $\|u\|^2+\|w\|^2\le\|\sigma\|^2$.
\end{lemma}

\begin{proof}
Put $r^2=\|u\|^2+\|w\|^2$, $r\ge0$. By Lemma~\ref{rp:lem:inner}(3), $\|u\boxplus w\|^2=r^2+2\langle u,w\rangle\le r^2$, and with \eqref{s7:eq:CS},
\[
 r^2\le\langle\sigma,u\rangle+\langle\sigma,w\rangle\le\langle\sigma,u\boxplus w\rangle\le\|\sigma\|\,\|u\boxplus w\|\le\|\sigma\|\,r .
\]
If $r>0$, divide by $r$; so $r\le\|\sigma\|$ in all cases.
\end{proof}

\begin{proposition}[A small center from a test point]\label{ap:prop:small}
In the setting above, let $w$ be a point of $\mathcal N$ with
\[
 \|w\|^2\le\langle\sigma_U,w\rangle,\qquad\langle u_U,w\rangle\le0,\qquad\tfrac12S(Y)^2\le\|w\|^2 .
\]
Then $\|b_U\boxplus\lambda_p\cdot y'_0\|^2\le\frac12S(Y)^2$.
\end{proposition}

\begin{proof}
By Lemma~\ref{ap:lem:ident}(4), $\|u_U\|^2=\langle\sigma_U,u_U\rangle$ and $\|\sigma_U\|^2=S(Y)^2$. Lemma~\ref{ap:lem:cat} for $(\sigma_U,u_U,w)$ gives
\[
 \|u_U\|^2\le\|\sigma_U\|^2-\|w\|^2\le S(Y)^2-\tfrac12S(Y)^2=\tfrac12S(Y)^2 .\qedhere
\]
\end{proof}

\begin{proposition}[Plane family with a test point]\label{ap:inp:pair}
Let $\mathcal M$ be a $G_p$-space, $I$ a finite set, $(G_k)_{k\in I}$ systems on $\mathcal M$ such that $G_k$ is split by $G_{k'}$ for all $k,k'\in I$, and $k_0\in I$. There are a $G_p$-space $\mathcal N$, a weak equivariant map $\delta:\mathcal M\rightsquigarrow\mathcal N^\varsigma$, systems $Y_k$ ($k\in I$) on $\mathcal N$, a plane family $U$ for $Y=Y_{k_0}$ and a point $w$ of $\mathcal N$ such that $\delta$ carries $G_k$ to $Y_k^\varsigma$ and $Y_k$ is balanced for $U$ for every $k\in I$, and, with $u_U,\sigma_U$ as in \eqref{ap:eq:usig},
\[
 \|w\|^2\le\langle\sigma_U,w\rangle,\qquad\langle u_U,w\rangle\le0,\qquad\tfrac12S(Y)^2\le\|w\|^2 .
\]
\end{proposition}

Proposition~\ref{ap:inp:pair} is proved in \S\ref{aq:sss:approx} from Proposition~\ref{aq:inp:approx}: families satisfying (U1)--(U5) up to an error $\varepsilon$, for $Y$ and for the dual system, pass to an exact pair in an ultrapower (Proposition~\ref{aq:prop:lim}); the point $w$ is the image under $g_{(0\,1)}$ of the point $u$ of the second family, and the lower bound $\frac12S(Y)^2\le\|w\|^2$ is Lemma~\ref{tv:lem:half} for the second family together with $S(Y^\vee)=S(Y)$ (Lemma~\ref{aq:lem:Sdual}).

\begin{proof}[Proof of Proposition~\ref{tq:inp:plane}]
Let $\mathcal N$, $\delta$, $Y_k$, $U$ and $w$ be as in Proposition~\ref{ap:inp:pair}. The center $b_U$ exists (setting above, Lemma~\ref{tu:lem:center}(1)), and Proposition~\ref{ap:prop:small} for $Y=Y_{k_0}$ gives $\|b_U\boxplus\lambda_p\cdot y'_0\|^2\le\frac12S(Y_{k_0})^2$. The remaining assertions of Proposition~\ref{tq:inp:plane} are those of Proposition~\ref{ap:inp:pair}.
\end{proof}


\subsection{Approximate plane families, ultralimits and the dual system}\label{aq:sss:approx}
We prove Proposition~\ref{ap:inp:pair} from the existence of plane families up to an error $\varepsilon$ for a system and for its dual system (Proposition~\ref{aq:inp:approx}, proved in \S\ref{ar:sss:inv} from Propositions~\ref{ar:inp:prep} and~\ref{ar:inp:fam}). We prove that ultralimits commute with $\boxplus$, with $t\cdot$ and with means (Lemma~\ref{aq:lem:ulim}), that the energy of the dual system equals the energy of the system (Lemma~\ref{aq:lem:Sdual}), and that an ultralimit of families which are plane families up to errors tending to $0$ is a plane family whose center, and the points $u_U$, $\sigma_U$ of \eqref{ap:eq:usig}, are the ultralimits of the corresponding points (Proposition~\ref{aq:prop:lim}).

We use the ultraproducts and ultralimits of Lemmas~\ref{lx:lem:ultra}, \ref{lx:lem:upt}, \ref{tt:lem:upair}, \ref{ly:lem:ultra} with the first assertions of Steps~1 and~2 of its proof, the ultraproducts of $G_p$-spaces before Proposition~\ref{tm:inp:limit} and the morphisms $j_n$ of its proof, the dual system $X^\vee$ on $\mathcal M^\tau$ and Lemma~\ref{ty:lem:dual}, Definitions~\ref{td:def:weak}, \ref{tq:def:plane}, \ref{rp:def:interp} with \eqref{rp:eq:roundf}, Lemmas~\ref{tq:lem:shift}, \ref{tr:lem:center}, \ref{tu:lem:center}, \ref{tv:lem:half}, \ref{ap:lem:ident}, \ref{mp:lem:interp}, \ref{rp:lem:inner}, \ref{rp:lem:superadd}(2), \ref{td:lem:scale}, Proposition~\ref{rp:prop:points} and \eqref{tf:eq:perm}.

Throughout, $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)$, $k=p+1$, $\lambda=\lambda_p=\frac k2$, and $\pi=g_{(0\,1)}$ is the element of \eqref{tf:eq:perm} for the transposition of $0$ and $1$. We also prove Proposition~\ref{tx:inp:wtest} from Proposition~\ref{aq:inp:wapprox} (proved in \S\ref{ie:sss:inc}) and the commutation of weak equivariant maps with ultralimits (Lemma~\ref{aq:lem:wlim}).

\emph{Clipped points.} For a point $x$ of a filtered space and $A\ge0$ let $x^{\langle A\rangle}$ be the family with the steps $W$ ($a\le-A$), $x_{\ge a}$ ($-A<a\le A$) and $0$ ($a>A$). With $c_A(u)=\min(A,\max(-A,u))$ we have $\{c_A\ge a\}=\{u\ge h(a)\}$ and $x^{\langle A\rangle}_{\ge a}=x_{\ge h(a)}$ for $h(a)=-\infty,a,+\infty$ on $a\le-A$, $-A<a\le A$, $a>A$ ($x_{\ge-\infty}=W$, $x_{\ge\infty}=0$); so, as for $\varrho_r$ after Definition~\ref{rp:def:interp}, $x^{\langle A\rangle}$ is a point and $\nu_{x,x^{\langle A\rangle}}$ is the image of $\operatorname{law}(x)$ under $u\mapsto(u,c_A(u))$. Hence, as $|u|-A\ge\frac12|u|$ for $|u|>2A$,
\begin{equation}\label{aq:eq:clip}
 \operatorname{dist}\bigl(x,x^{\langle A\rangle}\bigr)^2=\int(|u|-A)_+^2\,d\operatorname{law}(x),\qquad \int_{|u|>2A}u^2\,d\operatorname{law}(x)\le4\operatorname{dist}\bigl(x,x^{\langle A\rangle}\bigr)^2 .
\end{equation}

\begin{definition}\label{aq:def:approx}
Let $Y$ be a system on a $G_p$-space $\mathcal N$, $y_l=Y_F(e_l)$, $y'_l=Y_H(e^*_l)$, $a=\|y_0\|^2$, $I_Y=\mathcal I(\mathsf P,(Y_F(d_s))_{s\in\mathsf P};\infty)$ (so $\|I_Y\|^2=\mathcal M(Y)$), and $\varepsilon\ge0$.
\begin{enumerate}
\item An \emph{$\varepsilon$-approximate plane family} for $Y$ is a family $U=(U(d))_{0\ne d\in V}$ of points of $\mathcal N$ satisfying (U1) of Definition~\ref{tq:def:plane} and
\begin{enumerate}
\item[(A1)] $\operatorname{dist}(U(e_0),U(e_0)^{\langle A\rangle})\le\operatorname{dist}(I_Y,I_Y^{\langle A\rangle})+\varepsilon$ for all $A\ge0$;
\item[(A2)] $\bigl|\|U(e_0)\|-\|I_Y\|\bigr|\le\varepsilon$ and $\bigl|\overline{U(e_0)}\bigr|\le\varepsilon$;
\item[(A3)] $\bigl|\langle U(e_0),y_0\rangle+\langle U(e_0),y_1\rangle-ka\bigr|\le\varepsilon$;
\item[(A4)] $(p^2+p+1)\bigl(\mathcal M(Y)-pa\bigr)\le\bigl\|\mathcal I\bigl(\mathsf P,\bigl(U(d_s)\boxplus\tfrac pk\cdot y'_0\bigr)_{s\in\mathsf P};\infty\bigr)\bigr\|^2+\varepsilon$;
\item[(A5)] $Y$ is $\varepsilon$-balanced for $U$ in the sense of (2).
\end{enumerate}
\item A system $Z$ on $\mathcal N$ is \emph{$\varepsilon$-balanced} for a family $U$ satisfying (U1) if $\langle U(e_0),z_i\rangle+\langle U(e_0),z'_i\rangle\ge-\varepsilon$ for $i=0,1,2$.
\end{enumerate}
\end{definition}

For a family $U$ satisfying (U1) the center $b_U$ exists (remark after Lemma~\ref{tu:lem:center}), and we define $u_U=b_U\boxplus\lambda\cdot y'_0$ and $\sigma_U=U(e_0)\boxplus\lambda\cdot V'_Y$ as in \eqref{ap:eq:usig}. For the dual system $Y^\vee$ on $\mathcal N^\tau$ these definitions are applied to $Y^\vee$ and the shifted action of $\mathcal N^\tau$; by Lemma~\ref{ty:lem:dual}(1), $Y^\vee_H(e^*_0)=y_0$ and $V'_{Y^\vee}=V_Y$, so $u_W=b_W\boxplus\lambda\cdot y_0$ and $\sigma_W=W(e_0)\boxplus\lambda\cdot V_Y$ for a family $W$ for $Y^\vee$. A plane family for $Y$ satisfies (A2)--(A5) with $\varepsilon=0$, and a $0$-approximate plane family is a plane family.

\begin{proposition}[Approximate plane families with a test]\label{aq:inp:approx}
Let $\mathcal M$ be a $G_p$-space, $I$ a finite set, $(G_k)_{k\in I}$ systems on $\mathcal M$ such that $G_k$ is split by $G_{k'}$ for all $k,k'\in I$, and $k_0\in I$. There are a $G_p$-space $\mathcal N$, a weak equivariant map $\delta:\mathcal M\rightsquigarrow\mathcal N^\varsigma$ and systems $Y_k$ $(k\in I)$ on $\mathcal N$ such that $\delta$ carries $G_k$ to $Y_k^\varsigma$ for every $k\in I$, and such that, with $Y=Y_{k_0}$, for every $\varepsilon>0$ there are an $\varepsilon$-approximate plane family $U$ for $Y$ and an $\varepsilon$-approximate plane family $W$ for the dual system $Y^\vee$ on $\mathcal N^\tau$ with the following properties: every $Y_k$ is $\varepsilon$-balanced for $U$, and, with $\pi$ acting by the action of $\mathcal N$,
\[
 \langle\sigma_W,u_W\rangle-\varepsilon\le\langle\sigma_U,\pi\cdot u_W\rangle,\qquad \langle u_U,\pi\cdot u_W\rangle\le\varepsilon\,\|u_W\| .
\]
\end{proposition}

Proposition~\ref{aq:inp:approx} is proved in \S\ref{ar:sss:inv}: the space $\mathcal N$ is the target of the morphism $j:\mathcal N_0\to\mathcal N$ of Proposition~\ref{ar:inp:prep}, where $\mathcal N_0$ has opposites at invariant points; the families are the images under $j_*$ (Lemma~\ref{ar:lem:push}) of the families of Proposition~\ref{ar:inp:fam}, and the second inequality is the invariant test (Proposition~\ref{ar:prop:test}).

\begin{lemma}[Ultralimits and the operations]\label{aq:lem:ulim}
In the situation of Lemma~\ref{lx:lem:ultra} with $K=\overline\F_p$, let $(x_i)$, $(y_i)$ be square integrable along $\mathcal U$ with ultralimits $X$, $Y$, and $t\ge0$.
\begin{enumerate}
\item $(x_i\boxplus y_i)_i$ and $(t\cdot x_i)_i$ are square integrable along $\mathcal U$, and $\lim_{\mathcal U}(x_i\boxplus y_i)=X\boxplus Y$, $\lim_{\mathcal U}t\cdot x_i=t\cdot X$.
\item $\overline X=\lim_{\mathcal U}\overline{x_i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Ultralimits depend only on the values on a set in $\mathcal U$; by the first assertion of Step~1 of the proof of Lemma~\ref{ly:lem:ultra}, the ultralimit of a family of $m$-integral points is $m$-integral with the steps $\psi((x_{i,\ge\lceil a\rceil})_i)$.

(1) \emph{Scalars.} $\operatorname{law}(t\cdot x)$ is the image of $\operatorname{law}(x)$ under $u\mapsto tu$, so $\int_{|u|>A}u^2\,d\operatorname{law}(t\cdot x_i)=t^2\int_{|u|>A/t}u^2\,d\operatorname{law}(x_i)$ for $t>0$, and $(t\cdot x_i)$ is square integrable. For $t>0$, $\lim_{\mathcal U}t\cdot x_i=t\cdot X$ is the first assertion of Step~2 of the proof of Lemma~\ref{ly:lem:ultra}. For $t=0$ both sides are $0$ (proof of Lemma~\ref{tt:lem:upair}).

\emph{Sums of integral points.} Let $x_i,y_i$ be $r$-integral for $i\in s_0\in\mathcal U$. For $r$-integral $x,y$ and $c\in\R$, $x\boxplus y=x+y$ (Proposition~\ref{rp:prop:points}(1)); in the join defining $(x+y)_{\ge c}$, the term at $a$ is contained in the term at $\lceil a\rceil$ (as $x_{\ge a}=x_{\ge\lceil a\rceil}$ and $y_{\ge c-a}\subseteq y_{\ge c-\lceil a\rceil}$), the term at an integer $m$ is $x_{\ge m}\cap y_{\ge\lceil c\rceil-m}$, the terms at $m<-r$ are contained in the term at $-r$ ($x_{\ge-r}=W$), and the terms at $m>r$ vanish ($x_{\ge r+1}=0$). Finite joins in $\mathfrak L$ are sums, so
\begin{equation}\label{aq:eq:intsum}
 (x\boxplus y)_{\ge c}=\sum_{m=-r}^{r}x_{\ge m}\cap y_{\ge\lceil c\rceil-m}\qquad(c\in\R),
\end{equation}
and $x\boxplus y$ is $2r$-integral. As $\psi$ commutes with $+$ and $\cap$ (Lemma~\ref{lx:lem:ultra}(1)) and $X$, $Y$ are $r$-integral with the steps $\psi((x_{i,\ge m})_i)$, $\psi((y_{i,\ge m})_i)$,
\[
 \psi\bigl(((x_i\boxplus y_i)_{\ge\lceil c\rceil})_i\bigr)=\sum_{m=-r}^{r}X_{\ge m}\cap Y_{\ge\lceil c\rceil-m}=(X\boxplus Y)_{\ge c},
\]
by \eqref{aq:eq:intsum} for $x_i,y_i$ and for $X,Y$. So $\lim_{\mathcal U}(x_i\boxplus y_i)=X\boxplus Y$.

\emph{Sums of admissible points.} Let $p^D\cdot x_i$, $p^D\cdot y_i$ be $r$-integral for $i\in s_0\in\mathcal U$. As $t\cdot(x\boxplus y)=t\cdot x\boxplus t\cdot y$ and $t\cdot(t'\cdot x)=(tt')\cdot x$ (proof of Lemma~\ref{td:lem:scale}), $x_i\boxplus y_i=p^{-D}\cdot(p^D\cdot x_i\boxplus p^D\cdot y_i)$.

By the two previous paragraphs, $(x_i\boxplus y_i)$ is square integrable (its laws lie in $[-2r,2r]$) and
\[
 \lim_{\mathcal U}(x_i\boxplus y_i)=p^{-D}\cdot(p^D\cdot X\boxplus p^D\cdot Y)=X\boxplus Y.
\]

\emph{General sums.} Let $0<\varepsilon\le1$, and $A$, $s_1\in\mathcal U$ with $\int_{|u|>A}u^2\,d\operatorname{law}(z)\le\varepsilon^2$ for $z\in\{x_i,y_i\}$, $i\in s_1$; take $D\in\N$ with $D\ge A$ and $p^{-D}\le\varepsilon$.

By \eqref{rp:eq:roundf}, $\operatorname{dist}(x_i,x^{[D]}_i)\le2\varepsilon$ and $\operatorname{dist}(y_i,y^{[D]}_i)\le2\varepsilon$ for $i\in s_1$; the points $p^D\cdot x^{[D]}_i$, $p^D\cdot y^{[D]}_i$ are $Dp^D$-integral, so the laws of $x^{[D]}_i$, $y^{[D]}_i$ lie in $[-D,D]$ and those of $x^{[D]}_i\boxplus y^{[D]}_i$ in $[-2D,2D]$.

Put $X^D=\lim_{\mathcal U}x^{[D]}_i$, $Y^D=\lim_{\mathcal U}y^{[D]}_i$; by Lemma~\ref{lx:lem:upt}(1), $\operatorname{dist}(X^D,X)\le2\varepsilon$ and $\operatorname{dist}(Y^D,Y)\le2\varepsilon$. By ($\Phi$2), $\operatorname{dist}(x_i\boxplus y_i,x^{[D]}_i\boxplus y^{[D]}_i)\le4\varepsilon$ for $i\in s_1$.

For points $z,z'$ with $\operatorname{law}(z')\subseteq[-B,B]$, $u^2\le4(u-v)^2$ on $\{|u|>2B,\ |v|\le B\}$, so $\int_{|u|>2B}u^2\,d\operatorname{law}(z)\le4\operatorname{dist}(z,z')^2$; with $B=2D$,
\[
 \int_{|u|>4D}u^2\,d\operatorname{law}(x_i\boxplus y_i)\le64\varepsilon^2\qquad(i\in s_1),
\]
so $(x_i\boxplus y_i)$ is square integrable along $\mathcal U$. By Lemma~\ref{lx:lem:upt}(1), the previous paragraph and ($\Phi$2),
\[
 \operatorname{dist}\Bigl(\lim_{\mathcal U}(x_i\boxplus y_i),X\boxplus Y\Bigr)\le\lim_{\mathcal U}\operatorname{dist}\bigl(x_i\boxplus y_i,x^{[D]}_i\boxplus y^{[D]}_i\bigr)+\operatorname{dist}\bigl(X^D\boxplus Y^D,X\boxplus Y\bigr)\le4\varepsilon+4\varepsilon .
\]
Let $\varepsilon\to0$.

(2) Let $\mathbb 1_{W_i}$, $\mathbb 1_{W_{\mathcal N}}$ be the points with the steps $W$ ($a\le1$) and $0$ ($a>1$) (\S\ref{gm:sss:model}). They are $1$-integral, and as $\psi(W_i)=W_{\mathcal N}$, $\psi(0)=0$, $\lim_{\mathcal U}\mathbb 1_{W_i}=\mathbb 1_{W_{\mathcal N}}$. By Lemma~\ref{rp:lem:superadd}(2) for $w=\mathbb 1_W$, $\langle z,\mathbb 1_W\rangle=\Upsilon_z(W)=\bar z$ for every point $z$ (\S\ref{gm:sss:line}).

Lemma~\ref{tt:lem:upair} gives $\overline X=\langle X,\mathbb 1_{W_{\mathcal N}}\rangle=\lim_{\mathcal U}\langle x_i,\mathbb 1_{W_i}\rangle=\lim_{\mathcal U}\overline{x_i}$.
\end{proof}

\begin{lemma}[Energy of the dual system]\label{aq:lem:Sdual}
Let $X$ be a system on a $G_p$-space $\mathcal M$, and let $r\in G_p$ be given by $re_0=e_1$, $re_1=-e_0$, $re_l=e_l$ ($l\ge2$). Then $(X^\vee)^\circ(s)=r\cdot X^\circ(s)$ for $s\in\mathsf P$, with the action of $\mathcal M$, and $S(X^\vee)=S(X)$.
\end{lemma}

\begin{proof}
We have $r^{-1}e_0=-e_1$, $r^{-1}e_1=e_0$. For $s\in\F_p$, $\varphi_s(e_1)=-1$ and $\varphi_s(e_0)=s$ give
\[
 \varphi_s\circ r^{-1}=e^*_0+se^*_1=d_s^\flat,\qquad rd_s=e_1-se_0=-\varphi_s^\sharp ;
\]
for $s=\infty$, $\varphi_\infty\circ r^{-1}=e^*_0\circ r^{-1}=e^*_1=d_\infty^\flat$ and $rd_\infty=-e_0=-\varphi_\infty^\sharp$. By the definition of $X^\vee$, (X2) and (X1),
\[
 X^\vee_F(d_s)=X_H(d_s^\flat)=X_H(\varphi_s\circ r^{-1})=r\cdot X_H(\varphi_s),\qquad X^\vee_H(\varphi_s)=X_F(\varphi_s^\sharp)=X_F(-rd_s)=r\cdot X_F(d_s).
\]
The action of $r$ is an isometry commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), and $\boxplus$ is commutative (Lemma~\ref{rp:lem:inner}(2)); so
\[
 (X^\vee)^\circ(s)=\frac12\cdot(r\cdot X_H(\varphi_s)\boxplus r\cdot X_F(d_s))=r\cdot X^\circ(s).
\]
The energy depends only on the filtered space and the points; by Lemma~\ref{mp:lem:interp}(3),(1), as in the proof of Lemma~\ref{tq:lem:shift}(3), $S(X^\vee)=\|\mathcal I(\mathsf P,r\cdot X^\circ;\infty)\|=\|r\cdot\mathcal I(\mathsf P,X^\circ;\infty)\|=S(X)$.
\end{proof}

\emph{Ultrapowers.} Let $\mathcal N$ be a $G_p$-space, $\mathcal U$ an ultrafilter on $\N$ containing every cofinite set, and $\mathcal N_\infty$, $\psi$ the ultraproduct of the constant family $\mathcal M_n=\mathcal N$ ($n\in\N$) along $\mathcal U$, with the action of $G_p$ defined before Proposition~\ref{tm:inp:limit}: $g\,\psi((A_n)_n)=\psi((gA_n)_n)$.

Put $j(A)=\psi((A)_n)$. By the proof of Proposition~\ref{tm:inp:limit} (the morphism $j_0$ for $i_n=\mathrm{id}$), $j$ is an equivariant morphism $\mathcal N\to\mathcal N_\infty$, so $j_*$ is an isometry of points commuting with $\boxplus$, $t\cdot$ and pairings (Lemma~\ref{mp:lem:interp}(1)) and with the action (Lemma~\ref{sp:lem:push}(1)), and $j_*X$ is a system for every system $X$ on $\mathcal N$ (Lemma~\ref{sp:lem:push}(1)).

By Lemma~\ref{lx:lem:upt}(3) for $\pi_n=\mathrm{id}$, the constant family $(x)_n$ of a point $x$ of $\mathcal N$ has the ultralimit $j_*x$. For $h\in G_p$ the automorphism $h_{\mathcal N}$ of Lemma~\ref{lx:lem:ultra}(2) for $\phi_n=h$ is the action of $h$ on $\mathcal N_\infty$; so, by Lemma~\ref{lx:lem:upt}(4), $h\cdot\lim_{\mathcal U}z_n=\lim_{\mathcal U}h\cdot z_n$ for square integrable $(z_n)$.

The same holds for every homomorphism $\rho:G_p\to G_p$ and the action $g\mapsto\rho(g)$: the ultraproduct of the constant family $\mathcal N^\varsigma$ is $\mathcal N_\infty^\varsigma$ and that of $\mathcal N^\tau$ is $\mathcal N_\infty^\tau$, with the same $\psi$ and $j$, and $j(g^\varsigma A)=g^\varsigma j(A)$, $j(\tau(g)A)=\tau(g)j(A)$. In particular $j_*(X^\varsigma)=(j_*X)^\varsigma$ and $j_*(X^\vee)=(j_*X)^\vee$ (Lemma~\ref{ty:lem:dual}(2)).

\begin{proposition}[Ultralimits of approximate plane families]\label{aq:prop:lim}
In the setting of the ultrapowers above, let $Y$ be a system on $\mathcal N$, $\varepsilon_n\ge0$ with $\varepsilon_n\to0$, and $U_n$ an $\varepsilon_n$-approximate plane family for $Y$ $(n\in\N)$.
\begin{enumerate}
\item For $0\ne d\in V$ the family $(U_n(d))_n$ is square integrable along $\mathcal U$, and $U(d)=\lim_{\mathcal U}U_n(d)$ is a plane family for $j_*Y$.
\item The families $(b_{U_n})_n$, $(u_{U_n})_n$, $(\sigma_{U_n})_n$ are square integrable along $\mathcal U$, with ultralimits $b_U$, $u_U$, $\sigma_U$ (formed for $j_*Y$).
\item If $Z$ is a system on $\mathcal N$ which is $\varepsilon_n$-balanced for $U_n$ for all $n$, then $j_*Z$ is balanced for $U$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $y_l,y'_l,a,I_Y$ as in Definition~\ref{aq:def:approx}; the corresponding points of $j_*Y$ are $j_*y_l$, $j_*y'_l$, with $\|j_*y_0\|^2=a$, $V'_{j_*Y}=j_*V'_Y$, and $\mathcal M(j_*Y)=\|j_*I_Y\|^2=\mathcal M(Y)$ by Lemma~\ref{mp:lem:interp}(3),(1). Pairings of ultralimits are ultralimits of pairings (Lemma~\ref{tt:lem:upair}); with the constant families this gives $\langle\lim_{\mathcal U}z_n,j_*x\rangle=\lim_{\mathcal U}\langle z_n,x\rangle$.

(1) \emph{Square integrability.} As in the proof of Lemma~\ref{tr:lem:center}, $U_n(d)=h\star U_n(e_0)$ for some $h\in G_p$, so $\operatorname{law}(U_n(d))=\operatorname{law}(U_n(e_0))$ (($\Phi$4), ($\Phi$5)). Let $\eta>0$.

As $\operatorname{law}(I_Y)$ has a finite second moment, \eqref{aq:eq:clip} and dominated convergence give $A$ with $\operatorname{dist}(I_Y,I_Y^{\langle A\rangle})\le\frac14\sqrt\eta$; the set $s=\{n:\varepsilon_n\le\frac14\sqrt\eta\}$ is cofinite, hence in $\mathcal U$.

By \eqref{aq:eq:clip} and (A1), $\int_{|u|>2A}u^2\,d\operatorname{law}(U_n(d))\le4\cdot\frac14\eta=\eta$ for $n\in s$.

\emph{(U1).} The action $\star$ of $\mathcal N_\infty^\varsigma$ is the ultraproduct action of the actions $g^\varsigma$; so
\[
 g\star U(d)=\lim_{\mathcal U}g\star U_n(d)=\lim_{\mathcal U}U_n(gd)=U(gd),
\]
and $U(cd)=U(d)$.

\emph{(U2), (U3), (U5).} By Lemma~\ref{tt:lem:upair}, (A2) and $\varepsilon_n\to0$,
\[
 \|U(e_0)\|=\lim_{\mathcal U}\|U_n(e_0)\|=\|I_Y\|,
\]
so $\|U(e_0)\|^2=\mathcal M(j_*Y)$; by Lemma~\ref{aq:lem:ulim}(2) and (A2), $\overline{U(e_0)}=0$. By (A3), $\langle U(e_0),j_*y_0\rangle+\langle U(e_0),j_*y_1\rangle=\lim_{\mathcal U}(\langle U_n(e_0),y_0\rangle+\langle U_n(e_0),y_1\rangle)=ka$. (U5) is (3) for $Z=Y$, by (A5).

\emph{(U4).} By Lemma~\ref{aq:lem:ulim}(1) and the constant family of $y'_0$, $\lim_{\mathcal U}(U_n(d_s)\boxplus\frac pk\cdot y'_0)=U(d_s)\boxplus\frac pk\cdot j_*y'_0$ ($s\in\mathsf P$). By Lemma~\ref{ly:lem:ultra} for $N=\mathsf P$ and the node $\infty$, the projective interpolations converge, and by Lemma~\ref{tt:lem:upair} and (A4),
\[
 \Bigl\|\mathcal I\Bigl(\mathsf P,\bigl(U(d_s)\boxplus\tfrac pk\cdot j_*y'_0\bigr)_s;\infty\Bigr)\Bigr\|^2=\lim_{\mathcal U}\Bigl\|\mathcal I\Bigl(\mathsf P,\bigl(U_n(d_s)\boxplus\tfrac pk\cdot y'_0\bigr)_s;\infty\Bigr)\Bigr\|^2\ge(p^2+p+1)\bigl(\mathcal M(j_*Y)-pa\bigr).
\]

(2) Let $c_{m,n}$ and $c_m$ be the means of Definition~\ref{tq:def:plane}(3) for $U_n$ and $U$, and $b_n=b_{U_n}$. Each $c_{m,n}$ is obtained from $U_n(e_0),\dots,U_n(e_m)$ by $m+1$ sums $\boxplus$ (starting from $0$) and one multiplication by $(m+1)^{-1}$; by Lemma~\ref{aq:lem:ulim}(1) and the proof of Lemma~\ref{tt:lem:upair} ($\lim_{\mathcal U}0=0$), $(c_{m,n})_n$ is square integrable along $\mathcal U$ with ultralimit $c_m$.

By (A2), $\|U_n(e_0)\|\le\bar R:=\|I_Y\|+1$ for $n$ in the cofinite set $s_*=\{n:\varepsilon_n\le1\}$; by Lemma~\ref{tu:lem:center}(1),(4) for $U_n$ (on $\mathcal N^\varsigma$, remark after Lemma~\ref{tu:lem:center}), the radius $R_n$ satisfies $R_n^2=\|U_n(e_0)\|^2-\|b_n\|^2\le\bar R^2$ and
\begin{equation}\label{aq:eq:rate}
 \operatorname{dist}(c_{m,n},b_n)^2\le\frac{\bar R^2}{m+1}\qquad(m\in\N,\ n\in s_*).
\end{equation}
\emph{Square integrability of $(b_n)$.} Under $\nu_{z,z'}$, $u^2\mathbb 1_{\{|u|>2A\}}\le4v^2\mathbb 1_{\{|v|>A\}}+4(u-v)^2$, so $\int_{|u|>2A}u^2\,d\operatorname{law}(z)\le4\int_{|v|>A}v^2\,d\operatorname{law}(z')+4\operatorname{dist}(z,z')^2$.

Let $\eta>0$; choose $m$ with $4\bar R^2/(m+1)\le\eta/2$, then $A$ and $s\in\mathcal U$ with $\int_{|v|>A}v^2\,d\operatorname{law}(c_{m,n})\le\eta/8$ for $n\in s$. With $z=b_n$, $z'=c_{m,n}$ and \eqref{aq:eq:rate}, $\int_{|u|>2A}u^2\,d\operatorname{law}(b_n)\le\eta$ for $n\in s\cap s_*$.

\emph{The limit.} Put $b_*=\lim_{\mathcal U}b_n$. By Lemma~\ref{lx:lem:upt}(1) and \eqref{aq:eq:rate}, for every $m$,
\[
 \operatorname{dist}(b_*,c_m)=\lim_{\mathcal U}\operatorname{dist}(b_n,c_{m,n})\le\bar R/\sqrt{m+1}.
\] By (1) and the remark after Lemma~\ref{tu:lem:center}, $c_m\to b_U$; so $b_*=b_U$. By Lemma~\ref{aq:lem:ulim}(1) and the constant families of $y'_0$ and $V'_Y$, $\lim_{\mathcal U}u_{U_n}=b_U\boxplus\lambda\cdot j_*y'_0=u_U$ and $\lim_{\mathcal U}\sigma_{U_n}=U(e_0)\boxplus\lambda\cdot j_*V'_Y=\sigma_U$.

(3) For $i\le2$, $\langle U(e_0),j_*z_i\rangle+\langle U(e_0),j_*z'_i\rangle=\lim_{\mathcal U}(\langle U_n(e_0),z_i\rangle+\langle U_n(e_0),z'_i\rangle)\ge\lim_{\mathcal U}(-\varepsilon_n)=0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ap:inp:pair}]
Let $\mathcal N$, $\delta$, $Y_k$ and $Y=Y_{k_0}$ be as in Proposition~\ref{aq:inp:approx}. For $n\in\N$ let $\varepsilon_n=(n+1)^{-1}$, and let $U_n$, $W_n$ be the families of Proposition~\ref{aq:inp:approx} for $\varepsilon=\varepsilon_n$. Let $\mathcal U$, $\mathcal N_\infty$, $\psi$, $j$ be as in the ultrapowers above.

\emph{The data.} Proposition~\ref{aq:prop:lim} for $(\mathcal N,Y,(U_n))$ gives a plane family $U=\lim_{\mathcal U}U_n$ for $j_*Y$ on $\mathcal N_\infty$, and for $(\mathcal N^\tau,Y^\vee,(W_n))$ a plane family $W=\lim_{\mathcal U}W_n$ for $j_*(Y^\vee)=(j_*Y)^\vee$ on $\mathcal N_\infty^\tau$, with $u_U=\lim_{\mathcal U}u_{U_n}$, $\sigma_U=\lim_{\mathcal U}\sigma_{U_n}$, $u_W=\lim_{\mathcal U}u_{W_n}$, $\sigma_W=\lim_{\mathcal U}\sigma_{W_n}$; by Proposition~\ref{aq:prop:lim}(3), every $j_*Y_k$ is balanced for $U$.

Let $\delta'=j\circ\delta$. It is a weak equivariant map $\mathcal M\rightsquigarrow\mathcal N_\infty^\varsigma$: (V1), (V3), (V4) hold for the composite as $j$ is monotone, preserves normalized length, $W^\iota$ and products and commutes with the shifted actions, and (V2) holds as $t\,j(\delta A)=j(t\,\delta A)\subseteq j(\delta(tA))$ and
\[
 j(\delta(t^{-1}B'))\subseteq j(t^{-1}\delta B')=t^{-1}j(\delta B').
\]

As $\delta'_*x=j_*(\delta_*x)$ (steps), $\delta'$ carries $G_k$ to $j_*(Y_k^\varsigma)=(j_*Y_k)^\varsigma$. Put $w=\pi\cdot u_W$, with the action of $\mathcal N_\infty$; by the remarks on ultrapowers, $w=\lim_{\mathcal U}\pi\cdot u_{W_n}$, and $\|w\|=\|u_W\|$.

\emph{The inequalities.} By Lemma~\ref{tt:lem:upair} and Proposition~\ref{aq:inp:approx},
\[
 \langle u_U,w\rangle=\lim_{\mathcal U}\langle u_{U_n},\pi\cdot u_{W_n}\rangle\le\lim_{\mathcal U}\varepsilon_n\|u_{W_n}\|=0\cdot\|u_W\|=0 .
\]
By Lemma~\ref{ap:lem:ident}(4) for the plane family $W$ for $(j_*Y)^\vee$ on the $G_p$-space $\mathcal N_\infty^\tau$, $\langle\sigma_W,u_W\rangle=\|u_W\|^2$; hence, by Lemma~\ref{tt:lem:upair} and Proposition~\ref{aq:inp:approx},
\[
 \|w\|^2=\langle\sigma_W,u_W\rangle=\lim_{\mathcal U}\langle\sigma_{W_n},u_{W_n}\rangle\le\lim_{\mathcal U}\bigl(\langle\sigma_{U_n},\pi\cdot u_{W_n}\rangle+\varepsilon_n\bigr)=\langle\sigma_U,w\rangle .
\]
By Lemma~\ref{tv:lem:half} for $W$ and $(j_*Y)^\vee$, whose point at $e^*_0$ is $j_*y_0$ (Lemma~\ref{ty:lem:dual}(1)), and by Lemma~\ref{aq:lem:Sdual},
\[
 \tfrac12S(j_*Y)^2=\tfrac12S\bigl((j_*Y)^\vee\bigr)^2\le\|b_W\boxplus\lambda\cdot j_*y_0\|^2=\|u_W\|^2=\|w\|^2 .
\]
So $\mathcal N_\infty$, $\delta'$, the systems $j_*Y_k$, the plane family $U$ for $j_*Y_{k_0}$ and the point $w$ have the properties of Proposition~\ref{ap:inp:pair}.
\end{proof}

In \cite[\S57.4]{abcQ} (over $\Q$), the passage to the limit is carried out with the finite means of the two families and the same rate $R^2/(m+1)$, and the three inequalities are combined there into $E=2A=2B$; here the combination is Proposition~\ref{ap:prop:small}.

\emph{Tests relative to a weak map.} We derive the statement of Proposition~\ref{tx:inp:wtest} from approximate plane families with approximate tests (Proposition~\ref{aq:inp:wapprox}); the only additional fact is that weak equivariant maps commute with ultralimits (Lemma~\ref{aq:lem:wlim}).

\begin{proposition}[Approximate plane tests relative to a weak map]\label{aq:inp:wapprox}\label{ie:prop:wapprox}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces, $X$ a system on $\mathcal M$ and $X'$ a system on $\mathcal M'$ such that $d$ carries $X$ to $X'$, and $z$ a point of $\mathcal M'$ split by $(V_{X'},V'_{X'})$.

For every $\varepsilon>0$ there are an $\varepsilon$-approximate plane family $U$ for $X$ and an $\varepsilon$-approximate plane family $W$ for the dual system $X^\vee$ on $\mathcal M^\tau$ such that, with $\pi$ acting by the action of $\mathcal M$:
\begin{enumerate}
\item[(T1$_\varepsilon$)] $\sum_{s\in\mathsf P}\langle X_F(d_s),L\rangle-\varepsilon\|L\|\le\langle U(e_0),L\rangle$ for every point $L$ of $\mathcal M$ split by $(x_0,x'_0)$;
\item[(T2$_\varepsilon$)] for every system $A$ on $\mathcal M$ such that $A_F(e_0)$ is split by $(x_0,x'_0)$, with $D=A_F(e_0)\boxplus x'_0$,
\[
 \mathcal M(A)\le\mathcal M(X)+2k\langle U(e_0),D\rangle+2k^2\|D\|^2+\varepsilon\bigl(1+\|D\|\bigr)^2 ;
\]
\item[(T3$_\varepsilon$)] $\bigl\langle d_*(\pi\cdot\sigma_W),z\bigr\rangle-\varepsilon\le\langle d_*\sigma_U,z\rangle$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is given at the end of \S\ref{ie:sss:inc}, from Propositions~\ref{ie:inp:raw} and~\ref{ie:inp:match}. In \cite[\S\S 58.4--58.9]{abcQ} (over $\Q$), (T1$_\varepsilon$)--(T3$_\varepsilon$) are the inequalities (610), (611) and (609) of \S58.9 there up to errors tending to $0$ with $\varepsilon$.
\end{proof}

\begin{lemma}[Weak maps and ultralimits]\label{aq:lem:wlim}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces, $\mathcal U$ an ultrafilter on $\N$ containing every cofinite set, and let $d_\infty:\mathcal M_\infty\rightsquigarrow\mathcal M'_\infty$, $j=j_0$, $j'=j'_0$ be the maps of the proof of Proposition~\ref{tm:inp:limit} for $\mathcal M_n=\mathcal M$, $\mathcal M'_n=\mathcal M'$, $d_n=d$, $i_n=\mathrm{id}$, $i'_n=\mathrm{id}$.

If $(x_n)$ is square integrable along $\mathcal U$, then so is $(d_*x_n)$, and $(d_\infty)_*\lim_{\mathcal U}x_n=\lim_{\mathcal U}d_*x_n$.
\end{lemma}

\begin{proof}
$\operatorname{law}(d_*x_n)=\operatorname{law}(x_n)$ (Lemma~\ref{td:lem:weak}), so $(d_*x_n)$ is square integrable. Let $Z^0_b=\psi((x_{n,\ge b})_n)$ and $Z'^0_b=\psi'((d(x_{n,\ge b}))_n)$; by the definition of $d_\infty$, $d_\infty(Z^0_b)=Z'^0_b$.

For a decreasing sequence $(B_m)$ in the lattice of $\mathcal M_\infty$, (V1) gives $d_\infty(\bigwedge_mB_m)\subseteq\bigwedge_md_\infty(B_m)$, and by (V1) and Lemma~\ref{c0:lem:lambda}(6) both sides have the normalized length $\lim_m\lambda_\infty(B_m)$; by Lemma~\ref{c0:lem:lambda}(3) they are equal. Hence
\[
 \bigl((d_\infty)_*\lim_{\mathcal U}x_n\bigr)_{\ge a}=d_\infty\Bigl(\bigwedge_mZ^0_{a-1/m}\Bigr)=\bigwedge_mZ'^0_{a-1/m}=\Bigl(\lim_{\mathcal U}d_*x_n\Bigr)_{\ge a}\qquad(a\in\R).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tx:inp:wtest}]
Let $d,X,X',z$ be as in Proposition~\ref{tx:inp:wtest}, $\varepsilon_n=(n+1)^{-1}$, and $U_n$, $W_n$ the families of Proposition~\ref{aq:inp:wapprox} for $\varepsilon=\varepsilon_n$. Let $\mathcal U$, $d_\infty$, $j$, $j'$ be as in Lemma~\ref{aq:lem:wlim}, and put $\mathcal T=\mathcal M_\infty$, $\mathcal T'=\mathcal M'_\infty$, $i=j$, $i'=j'$, $d_E=d_\infty$.

By Proposition~\ref{tm:inp:limit}, $i,i'$ are equivariant morphisms, $d_E$ is a weak equivariant map, and $(d_E)_*(i_*x)=i'_*(d_*x)$ for all points $x$ of $\mathcal M$; $j$ is the morphism of the ultrapowers before Proposition~\ref{aq:prop:lim} for $\mathcal N=\mathcal M$.

By Proposition~\ref{aq:prop:lim} for $(\mathcal M,X,(U_n))$ and for $(\mathcal M^\tau,X^\vee,(W_n))$, $U=\lim_{\mathcal U}U_n$ is a plane family for $Y=i_*X$ and $W=\lim_{\mathcal U}W_n$ is a plane family for $i_*(X^\vee)=Y^\vee$ on $\mathcal T^\tau$, with $\sigma_U=\lim_{\mathcal U}\sigma_{U_n}$ and $\sigma_W=\lim_{\mathcal U}\sigma_{W_n}$; here $\sigma_W=W(e_0)\boxplus\lambda\cdot V_Y$ is the point $\sigma_{U^\vee}$ of Proposition~\ref{tx:inp:wtest} for $U^\vee=W$. Put $u_0=U(e_0)$.

Constant families have the ultralimits $i_*x$, $i'_*x'$, and pairings pass to ultralimits (Lemma~\ref{tt:lem:upair}).

(T1) Let $i_*L$ be split by $(y_0,y'_0)=(i_*x_0,i_*x'_0)$. By Lemma~\ref{gm:lem:split}(2) and as $i_*$ preserves pairings, $L$ is split by $(x_0,x'_0)$, and by (T1$_{\varepsilon_n}$)
\[
 \sum_{s\in\mathsf P}\langle Y_F(d_s),i_*L\rangle=\lim_{\mathcal U}\Bigl(\sum_s\langle X_F(d_s),L\rangle-\varepsilon_n\|L\|\Bigr)\le\lim_{\mathcal U}\langle U_n(e_0),L\rangle=\langle u_0,i_*L\rangle .
\]

(T2) Let $A$ be a system on $\mathcal M$ with $i_*A_F(e_0)$ split by $(y_0,y'_0)$; as in (T1), $A_F(e_0)$ is split by $(x_0,x'_0)$. Put $D_0=A_F(e_0)\boxplus x'_0$; then $D=i_*D_0$, $\|D\|=\|D_0\|$, $\mathcal M(i_*A)=\mathcal M(A)$ and $\mathcal M(Y)=\mathcal M(X)$ (Lemma~\ref{mp:lem:interp}(3),(1)). By (T2$_{\varepsilon_n}$),
\[
 \begin{aligned}\mathcal M(i_*A)&\le\lim_{\mathcal U}\Bigl(\mathcal M(X)+2k\langle U_n(e_0),D_0\rangle+2k^2\|D_0\|^2+\varepsilon_n(1+\|D_0\|)^2\Bigr)\\&=\mathcal M(Y)+2k\langle u_0,D\rangle+2k^2\|D\|^2 .\end{aligned}
\]

(T3) By the remarks on ultrapowers, $\pi\cdot\sigma_W=\lim_{\mathcal U}\pi\cdot\sigma_{W_n}$ for the action of $\mathcal T$. By Lemma~\ref{aq:lem:wlim}, $(d_E)_*(\pi\cdot\sigma_W)=\lim_{\mathcal U}d_*(\pi\cdot\sigma_{W_n})$ and $(d_E)_*\sigma_U=\lim_{\mathcal U}d_*\sigma_{U_n}$; with the constant family of $z$ and (T3$_{\varepsilon_n}$),
\[
 \bigl\langle(d_E)_*(\pi\cdot\sigma_W),i'_*z\bigr\rangle=\lim_{\mathcal U}\bigl\langle d_*(\pi\cdot\sigma_{W_n}),z\bigr\rangle\le\lim_{\mathcal U}\bigl(\langle d_*\sigma_{U_n},z\rangle+\varepsilon_n\bigr)=\bigl\langle(d_E)_*\sigma_U,i'_*z\bigr\rangle .\qedhere
\]
\end{proof}


\subsection{Invariant points and the invariant test}\label{ar:sss:inv}
We prove Proposition~\ref{aq:inp:approx} from two statements: the preparation of the space, after which every invariant point has an opposite point after a morphism preserving normalized length (Proposition~\ref{ar:inp:prep}), and the existence of approximate plane families which pass the invariant test, with the cut inequality (Proposition~\ref{ar:inp:fam}).

We define the two properties (Definitions~\ref{ar:def:opp}, \ref{ar:def:test}), we prove that invariant points pair nonpositively with the points of a system (Lemma~\ref{ar:lem:neg}), that pairing with an invariant point is subadditive in a prepared space (Lemma~\ref{ar:lem:opp}), that families passing the invariant test have $\langle u_U,u\rangle\le\varepsilon\|u\|$ for invariant $u$ (Proposition~\ref{ar:prop:center}), the symmetrization of points fixed by the shifted action (Lemma~\ref{ar:lem:sym}), the bound $\langle u_U,\pi\cdot u_W\rangle\le\varepsilon\|u_W\|$ (Proposition~\ref{ar:prop:test}), and the transport of approximate plane families along equivariant morphisms (Lemma~\ref{ar:lem:push}).

We use Definitions~\ref{c0:def:filtered}(3), \ref{mp:def:lh}, \ref{td:def:weak}, \ref{tq:def:plane}, \ref{fr:def:comp}, \ref{aq:def:approx} with \eqref{aq:eq:clip} and \eqref{ap:eq:usig}, the shift $\varsigma$ and Lemma~\ref{tq:lem:shift}, the dual system and \eqref{ty:eq:tau}, Lemma~\ref{ty:lem:dual}, Lemmas~\ref{mp:lem:interp}(1),(3), \ref{rp:lem:inner}, \ref{rp:lem:metric}(5), \ref{gm:lem:split}, \ref{te:lem:split}(1), \ref{tu:lem:center}, \ref{tu:lem:rules}(1), \ref{tr:lem:center} with its proof, \ref{sp:lem:push}(1), Proposition~\ref{gm:prop:satproj}(2), \eqref{tf:eq:perm} and \eqref{s7:eq:CS}.

Throughout, $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)$, $k=p+1$, $\lambda=\frac k2$, $\pi=g_{(0\,1)}$, and for a $G_p$-space a point $u$ is \emph{invariant} if $g\cdot u=u$ for all $g\in G_p$.

\begin{definition}\label{ar:def:opp}
A $G_p$-space $\mathcal N$ has \emph{opposites at invariant points} if for every invariant point $u$ of $\mathcal N$ there are a filtered space $\mathcal N'$ over $K$, a morphism $\varphi:\mathcal N\to\mathcal N'$ of filtered spaces preserving normalized length (Definition~\ref{c0:def:filtered}(3); no compatibility with the action is required) and a point $u'$ of $\mathcal N'$ such that $\varphi_*u$, $u'$ are opposite and $\varphi_*x$ is split by $(\varphi_*u,u')$ for every point $x$ of $\mathcal N$.
\end{definition}

\begin{definition}\label{ar:def:test}
Let $Y$ be a system on a $G_p$-space $\mathcal N$, $U$ a family satisfying (U1) of Definition~\ref{tq:def:plane}, and $\eta\in\R$. The family $U$ \emph{passes the invariant test for $Y$ with error $\eta$} if for every filtered space $\mathcal N'$ over $K$, every morphism $\varphi:\mathcal N\to\mathcal N'$ of filtered spaces preserving normalized length and all opposite points $n,n'$ of $\mathcal N'$ such that $\varphi_*x$ is split by $(n,n')$ for every point $x$ of $\mathcal N$,
\[
 \sum_{s\in\mathsf P}\bigl\langle\varphi_*Y_F(d_s),n\bigr\rangle-\eta\|n\|\le\bigl\langle\varphi_*U(e_0),n\bigr\rangle .
\]
\end{definition}

Both definitions quantify over morphisms preserving normalized length. A comparison map (Definition~\ref{fr:def:comp}), such as the map $c$ of Proposition~\ref{tt:prop:grade}, is not of this kind in general; so Proposition~\ref{tt:prop:grade} does not give opposites at invariant points directly; they are obtained after the minimization of Proposition~\ref{ar:inp:prep} below.

For $\varphi$ as in Definition~\ref{ar:def:opp}, $\varphi_*$ is an isometry commuting with $\boxplus$, $t\cdot$, $0$ and preserving pairings and laws (Lemma~\ref{mp:lem:interp}(1)); the same holds for the action of each $g\in G_p$.

\begin{lemma}\label{ar:lem:neg}
Let $Y$ be a system on a $G_p$-space $\mathcal N$ and $\xi$ an invariant point. Then $\langle Y_F(d),\xi\rangle\le0$ for $0\ne d\in V$ and $\langle y'_0,\xi\rangle\le0$.
\end{lemma}

\begin{proof}
Let $i\ne j$ in $\N$ and $\varrho$ a permutation of $\N$ fixing all but finitely many elements with $\varrho(0)=j$, $\varrho(1)=i$. By \eqref{tf:eq:perm}, $g_\varrho$ maps $y_0,y_1,y'_0,y'_1$ to $y_j,y_i,y'_j,y'_i$. By (X4), $\langle y_0,y_1\rangle=\langle y'_0,y'_1\rangle=0$, and by Lemma~\ref{te:lem:split}(1), $y_1,y'_1$ are split by $(y_0,y'_0)$. As $g_\varrho$ preserves pairings and $\boxplus$, Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{tu:lem:rules}(1) give
\begin{equation}\label{ar:eq:orth}
 \langle y_i,y_j\rangle=\langle y'_i,y'_j\rangle=0,\qquad y_i\ \text{split by}\ (y_j,y'_j),\qquad y'_i\ \text{split by}\ (y'_j,y_j)\qquad(i\ne j).
\end{equation}
Put $a=\|y_0\|^2$; then $\|y_i\|^2=\|y'_i\|^2=a$ (\eqref{tf:eq:perm}, Lemma~\ref{gm:lem:split}(1)). Let $(z_i)$ be $(y_i)$ or $(y'_i)$, $S_0=0$ and $S_{n+1}=S_n\boxplus z_n$. Fix $n$ and the opposite pair $(z_n,z^\dagger_n)$ ($z^\dagger_n=y'_n$, resp.\ $y_n$).

By induction on $m\le n$, $S_m$ is split by $(z_n,z^\dagger_n)$ and $\langle z_n,S_m\rangle=\sum_{i<m}\langle z_n,z_i\rangle$: for $m=0$, $S_0=0$ is split and $\langle z_n,0\rangle=0$ (Lemma~\ref{gm:lem:split}(3)); for $m<n$, $z_m$ is split by $(z_n,z^\dagger_n)$ by \eqref{ar:eq:orth} ($m\ne n$), so Lemma~\ref{gm:lem:split}(3) gives that $S_{m+1}=S_m\boxplus z_m$ is split and
\[
 \langle z_n,S_{m+1}\rangle=\langle z_n,S_m\rangle+\langle z_n,z_m\rangle=\sum_{i<m+1}\langle z_n,z_i\rangle .
\]
For $m=n$, \eqref{ar:eq:orth} gives $\langle z_n,S_n\rangle=\sum_{i<n}\langle z_n,z_i\rangle=0$; by Lemma~\ref{rp:lem:inner}(3),
\[
 \|S_{n+1}\|^2=\|S_n\|^2+\|z_n\|^2+2\langle z_n,S_n\rangle=\|S_n\|^2+a,\qquad\|S_n\|^2=na .
\]
As $\xi$ is invariant, $\langle z_i,\xi\rangle=\langle g_{(0\,i)}\cdot z_0,g_{(0\,i)}\cdot\xi\rangle=\langle z_0,\xi\rangle=:t$. By Lemma~\ref{rp:lem:inner}(3) and $\langle\xi,0\rangle=0$, $\langle\xi,S_n\rangle\ge nt$, and by \eqref{s7:eq:CS},
\[
 nt\le\langle\xi,S_n\rangle\le\sqrt{na}\,\|\xi\|,\qquad t\le\sqrt{a/n}\,\|\xi\|\quad(n\ge1).
\]
Hence $t\le0$. For $(z_i)=(y'_i)$ this is $\langle y'_0,\xi\rangle\le0$. For $0\ne d\in V$ there is $g\in G_p$ with $ge_0=d$ (proof of Lemma~\ref{tr:lem:center}); by (X1), $\langle Y_F(d),\xi\rangle=\langle g\cdot y_0,g\cdot\xi\rangle=\langle y_0,\xi\rangle\le0$.
\end{proof}

\begin{lemma}\label{ar:lem:opp}
Let $\mathcal N$ be a $G_p$-space with opposites at invariant points and $u$ an invariant point.
\begin{enumerate}
\item There are a filtered space $\mathcal N'$ over $K$, a morphism $\varphi:\mathcal N\to\mathcal N'$ preserving normalized length and opposite points $n,n'$ of $\mathcal N'$ such that $\varphi_*x$ is split by $(n,n')$ and $\langle\varphi_*x,n\rangle=-\langle x,u\rangle$ for every point $x$ of $\mathcal N$, and $\|n\|=\|u\|$.
\item $\langle x\boxplus y,u\rangle\le\langle x,u\rangle+\langle y,u\rangle$ for all points $x,y$.
\item For points $x_0,\dots,x_m$ with successive sums $S_0=0$, $S_{i+1}=S_i\boxplus x_i$: $\bigl\langle(m+1)^{-1}\cdot S_{m+1},u\bigr\rangle\le(m+1)^{-1}\sum_{i\le m}\langle x_i,u\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal N',\varphi,u'$ be as in Definition~\ref{ar:def:opp} and put $n=u'$, $n'=\varphi_*u$. As $\boxplus$ is commutative (Lemma~\ref{rp:lem:inner}(2)), $n,n'$ are opposite, and $\varphi_*x$ is split by $(n,n')$ (the condition of Lemma~\ref{gm:lem:split}(2) is symmetric). By Lemma~\ref{gm:lem:split}(2),(1) and Lemma~\ref{mp:lem:interp}(1),
\[
 \langle\varphi_*x,n\rangle=-\langle\varphi_*x,\varphi_*u\rangle=-\langle x,u\rangle,\qquad\|n\|=\|\varphi_*u\|=\|u\| .
\]
(2) With (1), $\varphi_*(x\boxplus y)=\varphi_*x\boxplus\varphi_*y$ and Lemma~\ref{rp:lem:inner}(3) for $z=n$,
\[
 -\langle x,u\rangle-\langle y,u\rangle=\langle n,\varphi_*x\rangle+\langle n,\varphi_*y\rangle\le\langle n,\varphi_*x\boxplus\varphi_*y\rangle=-\langle x\boxplus y,u\rangle .
\]
(3) By (2), $\langle S_{i+1},u\rangle\le\langle S_i,u\rangle+\langle x_i,u\rangle$ and $\langle S_0,u\rangle=0$; apply Lemma~\ref{rp:lem:inner}(1).
\end{proof}

\begin{proposition}\label{ar:prop:center}
Let $\mathcal N$ be a $G_p$-space with opposites at invariant points, $Y$ a system on $\mathcal N$, $\varepsilon\ge0$, and $U$ a family satisfying (U1) which passes the invariant test for $Y$ with error $\varepsilon$. Then $\langle U(e_0),u\rangle\le\varepsilon\|u\|$, $\langle b_U,u\rangle\le\varepsilon\|u\|$ and $\langle u_U,u\rangle\le\varepsilon\|u\|$ for every invariant point $u$, where $u_U=b_U\boxplus\lambda\cdot y'_0$.
\end{proposition}

\begin{proof}
Let $\mathcal N',\varphi,n,n'$ be as in Lemma~\ref{ar:lem:opp}(1). The invariant test for this choice and Lemma~\ref{ar:lem:opp}(1) give
\[
 -\sum_{s\in\mathsf P}\langle Y_F(d_s),u\rangle-\varepsilon\|u\|\le-\langle U(e_0),u\rangle,\qquad\text{so}\qquad\langle U(e_0),u\rangle\le\sum_{s\in\mathsf P}\langle Y_F(d_s),u\rangle+\varepsilon\|u\|\le\varepsilon\|u\|
\]
by Lemma~\ref{ar:lem:neg}. For $i\in\N$, (U1) gives $U(e_i)=g^\varsigma\cdot U(e_0)$ with $g=g_{(0\,i)}$, and $g^\varsigma\cdot u=u$; so $\langle U(e_i),u\rangle=\langle U(e_0),u\rangle\le\varepsilon\|u\|$. For the means $c_m$ of Definition~\ref{tq:def:plane}(3), Lemma~\ref{ar:lem:opp}(3) gives $\langle c_m,u\rangle\le\varepsilon\|u\|$.

The center exists (remark after Lemma~\ref{tu:lem:center}), and $x\mapsto\langle x,u\rangle=\frac12(\|x\|^2+\|u\|^2-\operatorname{dist}(x,u)^2)$ is continuous (Lemma~\ref{rp:lem:metric}(5)); so $\langle b_U,u\rangle=\lim_m\langle c_m,u\rangle\le\varepsilon\|u\|$. By Lemma~\ref{ar:lem:opp}(2), Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{ar:lem:neg},
\[
 \langle u_U,u\rangle\le\langle b_U,u\rangle+\lambda\langle y'_0,u\rangle\le\varepsilon\|u\| .\qedhere
\]
\end{proof}

\emph{Elements of $G_p$ fixing $e_0$ and $e^*_0$.} Let $h\in G_p$ with $he_0=e_0$ and $e^*_0\circ h^{-1}=e^*_0$. Then $h^{\pm1}$ preserve $\ker e^*_0=\varsigma V$, so $h'=\varsigma'h\varsigma$ satisfies $\varsigma h'=h\varsigma$ (as $\varsigma\varsigma'$ is the identity on $\varsigma V$); $h'$ is bijective with inverse $\varsigma'h^{-1}\varsigma$ and fixes $e_l$ for large $l$, so $h'\in G_p$, and
\begin{equation}\label{ar:eq:hsig}
 h=h'^\varsigma ,
\end{equation}
since both fix $e_0$ and agree on $\varsigma V$. Conversely $g^\varsigma e_0=e_0$ and $e^*_0\circ g^\varsigma=e^*_0$ for $g\in G_p$ (on $e_0$ and on $\varsigma V$). Further, for $n\ge2$, $g_{(0\,n-1)}^\varsigma=g_{(1\,n)}$: both fix $e_0$ and map $e_{l+1}=\varsigma e_l$ to $e_{(1\,n)(l+1)}=\varsigma e_{(0\,n-1)(l)}$. Finally, for $g\in G_p$,
\begin{equation}\label{ar:eq:tausig}
 \tau(g^\varsigma)=\tau(g)^\varsigma,\qquad\tau(\tau(g))=g .
\end{equation}
Indeed, write $v=v_0e_0+\varsigma v'$; as $\beta(\varsigma u',\varsigma v')=\beta(u',v')$ and $\beta(e_0,\varsigma v')=0$, and $(g^{-1})^\varsigma=(g^\varsigma)^{-1}$ fixes $e_0$ and maps $\varsigma v'$ to $\varsigma g^{-1}v'$, \eqref{ty:eq:tau} gives $\beta(\tau(g^\varsigma)e_0,v)=v_0=\beta(\tau(g)^\varsigma e_0,v)$ and $\beta(\tau(g^\varsigma)\varsigma u',v)=\beta(u',g^{-1}v')=\beta(\varsigma\tau(g)u',v)=\beta(\tau(g)^\varsigma\varsigma u',v)$; and $\beta(\tau(\tau(g))u,v)=\beta(u,\tau(g^{-1})v)=\beta(\tau(g^{-1})v,u)=\beta(v,gu)=\beta(gu,v)$.

\begin{lemma}\label{ar:lem:sym}
Let $\mathcal N$ be a $G_p$-space and $w$ a point with $g^\varsigma\cdot w=w$ for all $g\in G_p$. Put $w_n=g_{(0\,n)}\cdot w$ ($n\in\N$; $w_0=w$).
\begin{enumerate}
\item If $h\in G_p$, $m,n\in\N$, $he_m=e_n$ and $e^*_m\circ h^{-1}=e^*_n$, then $h\cdot w_m=w_n$.
\item The means of $(w_n)$ converge to a point $\bar w$ (Lemma~\ref{tu:lem:center}(1) for $H=G_p$); $\bar w$ is invariant and $\|\bar w\|\le\|w\|$.
\item If $z$ is a point with $g^\varsigma\cdot z=z$ for all $g\in G_p$, then $\langle\pi\cdot w,z\rangle\le\langle\bar w,z\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $h_0=g_{(0\,n)}^{-1}hg_{(0\,m)}$. By \eqref{tf:eq:perm},
\[
 \begin{gathered}
 h_0e_0=g_{(0\,n)}^{-1}e_n=e_0,\\
 e^*_0\circ h_0^{-1}=e^*_m\circ h^{-1}\circ g_{(0\,n)}=e^*_n\circ g_{(0\,n)}=e^*_0.
 \end{gathered}
\]
By \eqref{ar:eq:hsig}, $h_0=h'^\varsigma$ for some $h'\in G_p$, so
\[
 h_0\cdot w=w,\qquad h\cdot w_m=g_{(0\,n)}h_0\cdot w=w_n.
\]

(2) For $i\ne j$ and the transposition $\varrho$ of $i,j$, $g_\varrho e_l=e_{\varrho(l)}$ and $e^*_l\circ g_\varrho^{-1}=e^*_{\varrho(l)}$ (the text before \eqref{tf:eq:perm}); by (1), $g_\varrho\cdot w_l=w_{\varrho(l)}$ for all $l$. So Lemma~\ref{tu:lem:center} applies to $(w_n)$ with $h_{ij}=g_\varrho$. Let $g\in G_p$ and $m$ with $ge_l=e_l$ for $l\ge m$; enlarging $m$ beyond every index occurring in $g^{-1}e_i$ ($i<m$), also $e^*_l\circ g^{-1}=e^*_l$ for $l\ge m$.

By (1), $g\cdot w_l=w_l$ for $l\ge m$, and $g\cdot$ is an isometry of the points; by Lemma~\ref{tu:lem:center}(3), $g\cdot\bar w=\bar w$. By Lemma~\ref{tu:lem:center}(4),
\[
 \|\bar w\|^2=\|w_0\|^2-R^2\le\|w\|^2.
\]

(3) Let $n\ge2$ and $h=g_{(1\,n)}=g_{(0\,n-1)}^\varsigma$. Then $h\cdot z=z$, $he_1=e_n$, $e^*_1\circ h^{-1}=e^*_n$, and by (1) $w_n=h\cdot w_1$; so $\langle w_n,z\rangle=\langle h\cdot w_1,h\cdot z\rangle=\langle w_1,z\rangle$. Hence $\langle w_1,z\rangle\le\langle w_i,z\rangle$ for $i\ge1$, and Lemma~\ref{tu:lem:center}(5) gives $\langle w_1,z\rangle\le\langle\bar w,z\rangle$. As $w_1=\pi\cdot w$, this is the assertion.
\end{proof}

\begin{proposition}[The invariant test]\label{ar:prop:test}
Let $\mathcal N$ be a $G_p$-space with opposites at invariant points, $Y$ a system on $\mathcal N$, $\varepsilon\ge0$, $U$ a family satisfying (U1) which passes the invariant test for $Y$ with error $\varepsilon$, and $W$ a family satisfying (U1) for the $G_p$-space $\mathcal N^\tau$, with $u_W=b_W\boxplus\lambda\cdot y_0$. Then, with $\pi$ acting by the action of $\mathcal N$,
\[
 \langle u_U,\pi\cdot u_W\rangle\le\varepsilon\,\|u_W\| .
\]
\end{proposition}

\begin{proof}
\emph{$u_U$ and $u_W$ are fixed by the shifted action.} Let $g\in G_p$. By the proof of Lemma~\ref{tr:lem:center}, which uses only (U1), $g^\varsigma\cdot b_U=b_U$; by (X1) and $e^*_0\circ(g^\varsigma)^{-1}=e^*_0$, $g^\varsigma\cdot y'_0=y'_0$; as $g^\varsigma\cdot$ commutes with $\boxplus$ and $t\cdot$, $g^\varsigma\cdot u_U=u_U$.

The shifted action of $\mathcal N^\tau$ is $g\mapsto\tau(g^\varsigma)\cdot$, so the proof of Lemma~\ref{tr:lem:center} gives $\tau(g^\varsigma)\cdot b_W=b_W$ for all $g$; by \eqref{ar:eq:tausig}, $\tau(g^\varsigma)=\tau(g)^\varsigma$ and $\tau$ is onto, so $h^\varsigma\cdot b_W=b_W$ for all $h\in G_p$. By (X1), $h^\varsigma\cdot y_0=Y_F(h^\varsigma e_0)=y_0$; so $h^\varsigma\cdot u_W=u_W$.

\emph{The bound.} Let $\bar w$ be the point of Lemma~\ref{ar:lem:sym}(2) for $w=u_W$. By Lemma~\ref{ar:lem:sym}(3) for $z=u_U$, Proposition~\ref{ar:prop:center} for the invariant point $\bar w$, and Lemma~\ref{ar:lem:sym}(2),
\[
 \langle u_U,\pi\cdot u_W\rangle\le\langle u_U,\bar w\rangle\le\varepsilon\|\bar w\|\le\varepsilon\|u_W\| .\qedhere
\]
\end{proof}

\begin{lemma}\label{ar:lem:push}
Let $j:\mathcal N_0\to\mathcal N$ be an equivariant morphism of $G_p$-spaces preserving normalized length, $Y$ a system on $\mathcal N_0$, $\varepsilon\ge0$ and $U$ an $\varepsilon$-approximate plane family for $Y$. Then $j_*U=(j_*U(d))_{0\ne d\in V}$ is an $\varepsilon$-approximate plane family for the system $j_*Y$ on $\mathcal N$, with
\[
 b_{j_*U}=j_*b_U,\qquad u_{j_*U}=j_*u_U,\qquad\sigma_{j_*U}=j_*\sigma_U ,
\]
and $j_*Z$ is $\varepsilon$-balanced for $j_*U$ whenever a system $Z$ on $\mathcal N_0$ is $\varepsilon$-balanced for $U$. The same holds for $j:\mathcal N_0^\tau\to\mathcal N^\tau$, the system $Y^\vee$ and $\varepsilon$-approximate plane families for $Y^\vee$, with $j_*(Y^\vee)=(j_*Y)^\vee$.
\end{lemma}

\begin{proof}
$j_*Y$ is a system (Lemma~\ref{sp:lem:push}(1)). By Lemma~\ref{mp:lem:interp}(1), $j_*$ is an isometry commuting with $\boxplus$, $t\cdot$, $0$, preserving pairings and laws (hence norms and means), and $j(gA)=g\,j(A)$ gives $g\cdot j_*x=j_*(g\cdot x)$, in particular for $g^\varsigma$. (U1) for $j_*U$ follows. The steps of $x^{\langle A\rangle}$ are $W$, $x_{\ge a}$ or $0$, and $j(W)=W$, $j(0)=0$; so
\[
 j_*(x^{\langle A\rangle})=(j_*x)^{\langle A\rangle},\qquad \operatorname{dist}(j_*x,(j_*x)^{\langle A\rangle})=\operatorname{dist}(x,x^{\langle A\rangle}).
\]

By Proposition~\ref{gm:prop:satproj}(2) and Lemma~\ref{mp:lem:interp}(3), $j_*\mathcal I(\mathsf P,(z_s)_s;\infty)=\mathcal I(\mathsf P,(j_*z_s)_s;\infty)$ for points $z_s$ of $\mathcal N_0$; with $z_s=Y_F(d_s)$ this gives $I_{j_*Y}=j_*I_Y$ and $\mathcal M(j_*Y)=\mathcal M(Y)$, and with $z_s=U(d_s)\boxplus\frac pk\cdot y'_0$ it gives the right side of (A4) for $j_*U$.

So (A1)--(A5) for $j_*U$ and $j_*Y$ are (A1)--(A5) for $U$ and $Y$, and, as $(j_*Z)_F(e_i)=j_*z_i$, $(j_*Z)_H(e^*_i)=j_*z'_i$, $\langle j_*U(e_0),j_*z_i\rangle+\langle j_*U(e_0),j_*z'_i\rangle=\langle U(e_0),z_i\rangle+\langle U(e_0),z'_i\rangle\ge-\varepsilon$ $(i=0,1,2)$ gives the balance assertion. The means of $j_*U$ are $j_*c_m$; as $j_*$ is an isometry, $j_*c_m\to j_*b_U$, so $b_{j_*U}=j_*b_U$; with $V'_{j_*Y}=j_*V'_Y$ the identities for $u$ and $\sigma$ follow.

By Lemma~\ref{ty:lem:dual}(2), $j$ is an equivariant morphism $\mathcal N_0^\tau\to\mathcal N^\tau$ and $j_*(Y^\vee)=(j_*Y)^\vee$, and the same argument applies.
\end{proof}

\emph{The two remaining statements.} The first is the preparation of the space; the second provides, in a prepared space, approximate plane families which pass the invariant test, with the cut inequality. Recall that for a system $Y$ on $\mathcal N$, $u_U=b_U\boxplus\lambda\cdot y'_0$, $\sigma_U=U(e_0)\boxplus\lambda\cdot V'_Y$, and for a family $W$ for $Y^\vee$ on $\mathcal N^\tau$, $u_W=b_W\boxplus\lambda\cdot y_0$, $\sigma_W=W(e_0)\boxplus\lambda\cdot V_Y$ (after Definition~\ref{aq:def:approx}).

\begin{proposition}[Preparation]\label{ar:inp:prep}
Let $\mathcal M$ be a $G_p$-space, $I$ a finite set and $(G_k)_{k\in I}$ systems on $\mathcal M$ such that $G_k$ is split by $G_{k'}$ for all $k,k'\in I$. There are $G_p$-spaces $\mathcal N$, $\mathcal N_0$, a weak equivariant map $\delta:\mathcal M\rightsquigarrow\mathcal N^\varsigma$, an equivariant morphism $j:\mathcal N_0\to\mathcal N$ preserving normalized length and systems $Y_k$ ($k\in I$) on $\mathcal N_0$ such that $\mathcal N_0$ has opposites at invariant points, $Y_k$ is split by $Y_{k'}$ for all $k,k'\in I$, and $\delta$ carries $G_k$ to $(j_*Y_k)^\varsigma$ for every $k\in I$.
\end{proposition}

Proposition~\ref{ar:inp:prep} is proved in \S\ref{as:sss:prep}.

\begin{proposition}[Approximate plane families passing the invariant test]\label{ar:inp:fam}
Let $\mathcal N$ be a $G_p$-space, $I$ a finite set, $(Y_k)_{k\in I}$ systems on $\mathcal N$ such that $Y_k$ is split by $Y_{k'}$ for all $k,k'\in I$, $k_0\in I$, $Y=Y_{k_0}$ and $\varepsilon>0$. There are an $\varepsilon$-approximate plane family $U$ for $Y$ and an $\varepsilon$-approximate plane family $W$ for the dual system $Y^\vee$ on $\mathcal N^\tau$ (Definition~\ref{aq:def:approx}) such that $U$ passes the invariant test for $Y$ with error $\varepsilon$, every $Y_k$ is $\varepsilon$-balanced for $U$, and, with $\pi$ acting by the action of $\mathcal N$,
\[
 \langle\sigma_W,u_W\rangle-\varepsilon\le\langle\sigma_U,\pi\cdot u_W\rangle .
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{ie:sss:inc}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{aq:inp:approx}]
Let $\mathcal N$, $\mathcal N_0$, $\delta$, $j$ and $Y^0_k$ be the data of Proposition~\ref{ar:inp:prep} (written $Y^0_k$ for the systems $Y_k$ there), and put $Y_k=j_*Y^0_k$, $Y=Y_{k_0}$; then $\delta$ carries $G_k$ to $Y_k^\varsigma$. Let $\varepsilon>0$, and let $U_0$, $W_0$ be the families of Proposition~\ref{ar:inp:fam} for $(\mathcal N_0,(Y^0_k)_{k\in I},k_0,\varepsilon)$. By Proposition~\ref{ar:prop:test} for $\mathcal N_0$, $Y^0_{k_0}$, $U_0$, $W_0$,
\[
 \langle u_{U_0},\pi\cdot u_{W_0}\rangle\le\varepsilon\|u_{W_0}\| .
\]
Put $U=j_*U_0$, $W=j_*W_0$. By Lemma~\ref{ar:lem:push}, $U$ is an $\varepsilon$-approximate plane family for $Y$, $W$ one for $j_*((Y^0_{k_0})^\vee)=Y^\vee$ on $\mathcal N^\tau$, every $Y_k$ is $\varepsilon$-balanced for $U$, and $u_U=j_*u_{U_0}$, $\sigma_U=j_*\sigma_{U_0}$, $u_W=j_*u_{W_0}$, $\sigma_W=j_*\sigma_{W_0}$. As $j_*$ preserves pairings and norms and $\pi\cdot j_*x=j_*(\pi\cdot x)$,
\[
 \langle\sigma_W,u_W\rangle-\varepsilon=\langle\sigma_{W_0},u_{W_0}\rangle-\varepsilon\le\langle\sigma_{U_0},\pi\cdot u_{W_0}\rangle=\langle\sigma_U,\pi\cdot u_W\rangle,
\]
\[
 \langle u_U,\pi\cdot u_W\rangle=\langle u_{U_0},\pi\cdot u_{W_0}\rangle\le\varepsilon\|u_W\| .\qedhere
\]
\end{proof}


\subsection{Preparation of the space}\label{as:sss:prep}
We prove Proposition~\ref{ar:inp:prep}. We extend the space by an ultrapower in which the systems are carried to their shifts (Lemma~\ref{as:lem:shift}); we minimize, by Zorn's lemma and ultraproducts along chains, the normalized lengths of the sums of images of subspaces over the weak equivariant maps which keep a given family of opposite pairs opposite (Lemma~\ref{as:lem:chain}, Proposition~\ref{as:prop:min}); we pass to the subspace generated by the steps of the image systems (Lemma~\ref{as:lem:gen}), show that its invariant subspaces are split by the pairs of these systems (Lemmas~\ref{as:lem:split}, \ref{as:lem:inv}), and show that a weak map which keeps the normalized lengths of the sums of images of generators is a morphism (Lemma~\ref{as:lem:hom}); the grading at an invariant point (Proposition~\ref{tt:prop:grade}) then gives the opposite points of Definition~\ref{ar:def:opp}.

We use Definitions~\ref{c0:def:filtered}, \ref{mp:def:lh}, \ref{td:def:weak}, \ref{fr:def:comp}, \ref{ar:def:opp}, the points $\mathbb 1_S$ and splitting of \S\ref{gm:sss:model}, the shift of \S\ref{tq:sss:finite} with Lemma~\ref{tq:lem:shift}, the expressions and $\mathrm{St}_u$ before Lemma~\ref{mp:lem:extend}, Lemmas~\ref{c0:lem:lambda}, \ref{rp:lem:metric}, \ref{rp:lem:inner}, \ref{gm:lem:split}, \ref{mp:lem:extend}, \ref{mp:lem:gen}, \ref{mp:lem:interp}(1), \ref{sp:lem:push}, \ref{td:lem:weak}, \ref{tf:lem:frame}, \ref{tn:lem:image}, \ref{ua:lem:opp} with the proof of its part (3), \ref{lx:lem:ultra}, \ref{lx:lem:upt}(3), \ref{lx:lem:iter}, \ref{tt:lem:upair}, Propositions~\ref{tm:inp:carry}(1), \ref{tt:prop:grade}, \eqref{tf:eq:perm}, \eqref{tn:eq:rel}, and the paragraph \emph{Ultraproducts along the stages} before Proposition~\ref{tm:inp:limit}.

Throughout, $K=\overline\F_p$, a filtered space is $\mathcal M=(W,\mathcal D,\operatorname{rel})$ with lattice $\mathfrak L=\mathcal D(\{1\})$, the elements of $\mathcal D(\iota)$ are $K$-subspaces of $W^\iota$, $\operatorname d(A,B)=\operatorname{rel}(A,B)+\operatorname{rel}(B,A)$, and $V_{<n}=\sum_{l<n}\F_pe_l$. For a finite set $\iota$, $t\in K^{\kappa\times\iota}$ and $A=(A_i)_{i\in\iota}\in\mathfrak L^\iota$ put
\begin{equation}\label{as:eq:sum}
 \Sigma(t;A)=\sum_{i\in\iota}t_{\cdot i}A_i\in\mathcal D(\kappa),
\end{equation}
where $t_{\cdot i}\in K^{\kappa\times\{1\}}$ is the $i$-th column of $t$; by (C1), $\Sigma(t;A)\in\mathcal D(\kappa)$. A weak equivariant map is a comparison map (Definitions~\ref{td:def:weak}(1), \ref{fr:def:comp}), and for a weak equivariant map $d$ and $B,B'\in\mathcal D(\iota)$, (V1) gives $d(B)+d(B')\subseteq d(B+B')$ and $d(B\cap B')\subseteq d(B)\cap d(B')$.

For a point $x$ we write $\operatorname{law}$, $\|x\|$, $\langle x,y\rangle$ as in \S\ref{rp:sss:points}, and $0$ is the point with steps $W$ $(a\le0)$ and $0$ $(a>0)$; $\langle x,0\rangle=0$ (Lemma~\ref{rp:lem:metric}(5)).

\emph{The shift extension.} For $n\ge1$ let $c_n=g_{\pi_n}\in G_p$ for the cycle $\pi_n$ of $\N$ with $\pi_n(l)=l+1$ $(l<n)$, $\pi_n(n)=0$, $\pi_n(l)=l$ $(l>n)$, and $c_0=1$.

\begin{lemma}\label{as:lem:conj}
For $g\in G_p$ there is $m\in\N$ with $c_ngc_n^{-1}=g^\varsigma$ for all $n\ge m$.
\end{lemma}

\begin{proof}
Let $m_0$ with $ge_l=e_l$ for $l\ge m_0$, and $m\ge\max(m_0,1)$ with $ge_l\in V_{<m}$ for $l<m_0$; then $gV_{<n}\subseteq V_{<n}$ for $n\ge m$. Let $n\ge m$. On $V_{<n}$, $c_n=\varsigma$, so for $l<n$, $c_nge_l=\varsigma ge_l=g^\varsigma\varsigma e_l=g^\varsigma c_ne_l$. Further $c_nge_n=c_ne_n=e_0=g^\varsigma e_0=g^\varsigma c_ne_n$, and for $l>n$,
\[
 c_nge_l=e_l=\varsigma ge_{l-1}=g^\varsigma e_l=g^\varsigma c_ne_l,
\]
as $l-1\ge m_0$.
\end{proof}

\begin{lemma}[Shift extension]\label{as:lem:shift}
Let $\mathcal M$ be a $G_p$-space. There are a $G_p$-space $\mathcal T$, an equivariant morphism $i:\mathcal M\to\mathcal T$ preserving normalized length and a morphism $i':\mathcal M\to\mathcal T$ preserving normalized length with $i'(gA)=g^\varsigma i'(A)$ $(g\in G_p)$, such that $i'$ is an equivariant morphism $\mathcal M\to\mathcal T^\varsigma$ and, for every system $X$ on $\mathcal M$,
\[
 i'_*X_F(e_0)=(i_*X)_F(e_1),\qquad i'_*X_H(e^*_0)=(i_*X)_H(e^*_1).
\]
\end{lemma}

\begin{proof}
Let $\mathcal U$, $s_n$ and $(\mathcal T,\psi)$ be as in the paragraph \emph{Ultraproducts along the stages} before Proposition~\ref{tm:inp:limit}, for $\mathcal M_n=\mathcal M$ $(n\in\N)$; $\mathcal T$ is a $G_p$-space with $g\,\psi((A_n)_n)=\psi((gA_n)_n)$. Put
\[
 i(A)=\psi((A)_n),\qquad i'(A)=\psi((c_nA)_n).
\]
As $c_n$ is an automorphism of $\mathcal M$ preserving normalized length and $\psi$ commutes with $0$, $W^\iota$, $+$, $\cap$, images and preimages by matrices, $i$ and $i'$ commute with these operations, and $\lambda_{\mathcal T}(i'A)=\lim_{\mathcal U}\lambda(c_nA)=\lambda(A)$, likewise for $i$ (Lemma~\ref{lx:lem:ultra}(1)); so $i,i'$ are morphisms preserving normalized length, and $i(gA)=\psi((gA)_n)=g\,i(A)$.

Let $g\in G_p$ and $m$ as in Lemma~\ref{as:lem:conj}. Then $c_ngA=g^\varsigma c_nA$ for $n\ge m$, and $\{n\ge m\}\in\mathcal U$; so $i'(gA)=\psi((g^\varsigma c_nA)_n)=g^\varsigma i'(A)$, i.e.\ $i'$ is equivariant for the action $g\star B=g^\varsigma B$ of $\mathcal T^\varsigma$. Let $X$ be a system on $\mathcal M$.

As $\pi_n(0)=1$ for $n\ge1$, \eqref{tf:eq:perm} gives $c_n\cdot X_F(e_0)=X_F(e_1)$ and $c_n\cdot X_H(e^*_0)=X_H(e^*_1)$ for $n\ge1$; so for $a\in\R$ and $x=X_F(e_0)$,
\[
 i'(x_{\ge a})=\psi\bigl(((c_n\cdot x)_{\ge a})_n\bigr)=\psi\bigl((X_F(e_1)_{\ge a})_n\bigr)=i\bigl(X_F(e_1)_{\ge a}\bigr),
\]
as the families agree on $s_1\in\mathcal U$. Hence $i'_*X_F(e_0)=i_*X_F(e_1)=(i_*X)_F(e_1)$ (Lemma~\ref{sp:lem:push}(1)), and likewise at $e^*_0$.
\end{proof}

\emph{Length functions.} Let $\mathcal T$ be a $G_p$-space and $(x_k,x'_k)_{k\in I}$ a family of opposite pairs of points of $\mathcal T$. A weak equivariant map $d:\mathcal T\rightsquigarrow\mathcal N$ into a $G_p$-space $\mathcal N$ is \emph{admissible} if $(d_*x_k,d_*x'_k)$ is opposite for every $k\in I$. Let $\mathsf Q$ be the set of pairs $q=(t,A)$ with $t\in K^{\{1,\dots,m\}\times\{1,\dots,n\}}$, $A\in\mathfrak L^{\{1,\dots,n\}}$ $(m,n\ge1)$; the \emph{length function} of a weak equivariant map $d$ is
\begin{equation}\label{as:eq:ell}
 \ell_d(t,A)=\lambda_{\mathcal N}\bigl(\Sigma(t;dA)\bigr),\qquad dA=(dA_i)_i,\qquad 0\le\ell_d(t,A)\le m
\end{equation}
(Lemma~\ref{c0:lem:lambda}(1)). For two functions on $\mathsf Q$, $\ell\le\ell'$ means $\ell(q)\le\ell'(q)$ for all $q$.

\begin{lemma}\label{as:lem:comp}
Let $d:\mathcal T\rightsquigarrow\mathcal N$ be admissible and $c:\mathcal N\rightsquigarrow\mathcal N'$ a weak equivariant map such that $(c_*d_*x_k,c_*d_*x'_k)$ is opposite for every $k$. Then $c\circ d$ is admissible, and $\ell_{c\circ d}\le\ell_d$.
\end{lemma}

\begin{proof}
By Lemma~\ref{tn:lem:image}(1), $c\circ d$ is weak equivariant and $(c\circ d)_*=c_*\circ d_*$; so it is admissible. For $(t,A)\in\mathsf Q$, (V2) and (V1) for $c$ give $t_{\cdot i}\,c(dA_i)\subseteq c(t_{\cdot i}\,dA_i)$ and $\sum_ic(t_{\cdot i}dA_i)\subseteq c(\Sigma(t;dA))$; by (V1),
\[
 \ell_{c\circ d}(t,A)=\lambda_{\mathcal N'}\bigl(\Sigma(t;c\,dA)\bigr)\le\lambda_{\mathcal N'}\bigl(c(\Sigma(t;dA))\bigr)=\lambda_{\mathcal N}\bigl(\Sigma(t;dA)\bigr)=\ell_d(t,A).\qedhere
\]
\end{proof}

\begin{lemma}[Limits along chains]\label{as:lem:chain}
Let $C$ be a nonempty set, $\mathcal U_1$ an ultrafilter on $C$, and $d_r:\mathcal T\rightsquigarrow\mathcal N_r$ $(r\in C)$ admissible maps. There is an admissible map $D:\mathcal T\rightsquigarrow\Omega$ with $\ell_D(q)=\lim_{\mathcal U_1}\ell_{d_r}(q)$ for every $q\in\mathsf Q$.
\end{lemma}

\begin{proof}
Let $\mathcal U_2$ be an ultrafilter on $\N$ containing every cofinite set, $\mathcal U$ the ultrafilter on $J=C\times\N$ of Lemma~\ref{lx:lem:iter}, and $s_n=C\times\{m\ge n\}$; then $s_n\in\mathcal U$ and $\bigcap_ns_n=\varnothing$. Let $(\Omega,\psi)$ be as in Lemma~\ref{lx:lem:ultra}(1) for $\mathcal M_{(r,m)}=\mathcal N_r$.

For $g\in G_p$, Lemma~\ref{lx:lem:ultra}(2) with $\phi_{(r,m)}$ the action of $g$ on $\mathcal N_r$ gives automorphisms $g_\Omega$ preserving normalized length with $(gg')_\Omega=g_\Omega g'_\Omega$, $1_\Omega=\mathrm{id}$; so $\Omega$ is a $G_p$-space with $g\,\psi((B_j)_j)=\psi((gB_j)_j)$. Put $D(A)=\psi((d_rA)_{(r,m)})$.

By Lemma~\ref{lx:lem:ultra}(3) for the comparison maps $d_r$, $D$ is a comparison map, and $D(gA)=\psi((g\,d_rA)_{(r,m)})=g\,D(A)$; so $D$ is a weak equivariant map.

\emph{Lengths.} For $q=(t,A)$, as $\psi$ commutes with $+$ and images by matrices and $\lambda_\Omega(\psi B)=\operatorname{rel}_\Omega(\psi B,\psi0)=\lim_{\mathcal U}\lambda_{\mathcal N_r}(B_{(r,m)})$ (Lemma~\ref{lx:lem:ultra}(1), Lemma~\ref{c0:lem:lambda}(1)), and by Lemma~\ref{lx:lem:iter} for the bounded function $(r,m)\mapsto\ell_{d_r}(q)$,
\[
 \ell_D(q)=\lambda_\Omega\bigl(\psi((\Sigma(t;d_rA))_{(r,m)})\bigr)=\lim_{\mathcal U}\ell_{d_r}(q)=\lim_{\mathcal U_1}\ell_{d_r}(q).
\]

\emph{Admissibility.} Let $k\in I$. The families $(d_{r*}x_k)_{(r,m)}$, $(d_{r*}x'_k)_{(r,m)}$ have the laws of $x_k$, $x'_k$ (Lemma~\ref{td:lem:weak}), so they are square integrable along $\mathcal U$, and by Lemma~\ref{lx:lem:upt}(3) their ultralimits are $D_*x_k$, $D_*x'_k$.

As $(d_{r*}x_k,d_{r*}x'_k)$ is opposite, Lemma~\ref{gm:lem:split}(1) and Lemma~\ref{td:lem:weak} give $\|x'_k\|=\|d_{r*}x'_k\|=\|d_{r*}x_k\|=\|x_k\|$ and $\langle d_{r*}x_k,d_{r*}x'_k\rangle=-\|x_k\|^2$. By Lemma~\ref{tt:lem:upair} and Lemma~\ref{rp:lem:inner}(3),
\[
 \|D_*x_k\boxplus D_*x'_k\|^2=\|x_k\|^2+\|x'_k\|^2+2\lim_{\mathcal U}\langle d_{r*}x_k,d_{r*}x'_k\rangle=0,
\]
so $D_*x_k\boxplus D_*x'_k=0$ (Lemma~\ref{rp:lem:metric}(3)).
\end{proof}

\begin{proposition}[Minimal length function]\label{as:prop:min}
Let $\mathcal T$ be a $G_p$-space and $(x_k,x'_k)_{k\in I}$ opposite pairs of points of $\mathcal T$. There is an admissible map $d:\mathcal T\rightsquigarrow\mathcal N$ such that $\ell_{c\circ d}=\ell_d$ for every $G_p$-space $\mathcal N'$ and every weak equivariant map $c:\mathcal N\rightsquigarrow\mathcal N'$ with $(c_*d_*x_k,c_*d_*x'_k)$ opposite for all $k\in I$.
\end{proposition}

\begin{proof}
Let $\mathsf R\subseteq[0,\infty)^{\mathsf Q}$ be the set of length functions of admissible maps, partially ordered by $\le$. The identity of $\mathcal T$ is admissible, so $\mathsf R\ne\varnothing$. Let $C\subseteq\mathsf R$ be a nonempty chain.

For $r\in C$ choose an admissible $d_r$ with $\ell_{d_r}=r$ (for each $r\in C$, the pairs $(\mathcal N,d)$ with $d:\mathcal T\rightsquigarrow\mathcal N$ admissible and $\ell_d=r$ that have least rank in the cumulative hierarchy form a nonempty set, and the axiom of choice applies to the family of these sets).

The lower sets $T_r=\{r'\in C:r'\le r\}$ $(r\in C)$ are nonempty, and $T_r\cap T_{r'}=T_{\min(r,r')}$ as $C$ is a chain; so there is an ultrafilter $\mathcal U_1$ on $C$ containing every $T_r$. Let $D$ be the map of Lemma~\ref{as:lem:chain}. For $r\in C$ and $q\in\mathsf Q$, $\ell_{d_{r'}}(q)=r'(q)\le r(q)$ for $r'\in T_r\in\mathcal U_1$, so $\ell_D(q)=\lim_{\mathcal U_1}r'(q)\le r(q)$.

Hence $\ell_D\in\mathsf R$ is a lower bound of $C$. By Zorn's lemma (applied to the reversed order) $\mathsf R$ has a minimal element $\ell_d$, $d:\mathcal T\rightsquigarrow\mathcal N$ admissible. For $c$ as in the statement, Lemma~\ref{as:lem:comp} gives $\ell_{c\circ d}\in\mathsf R$ and $\ell_{c\circ d}\le\ell_d$; by minimality, $\ell_{c\circ d}=\ell_d$.
\end{proof}

\emph{Splitting of generated subspaces.} For opposite points $n,n'$ of a filtered space $\mathcal M$ and $S\in\mathfrak L$ put $q_{n,n'}(S)=\langle\mathbb 1_S,n\rangle+\langle\mathbb 1_S,n'\rangle$; $S$ is split by $(n,n')$ if and only if $q_{n,n'}(S)=0$ (\S\ref{gm:sss:model}). For $\mathcal V\subseteq\mathfrak L$ let $\mathrm{St}_{\mathcal V}(\iota)$ be the smallest family with $\mathcal V\subseteq\mathrm{St}_{\mathcal V}(\{1\})$ and $0\in\mathrm{St}_{\mathcal V}(\iota)$ which is closed under $\cap$, $+$, images and preimages by matrices over $K$ (this is $\mathrm{St}_u$ for the family $u=(V)_{V\in\mathcal V}$).

\begin{lemma}\label{as:lem:split}
Let $n,n'$ be opposite points of a filtered space $\mathcal M$.
\begin{enumerate}
\item $\operatorname{dist}(\mathbb 1_S,\mathbb 1_T)^2=\operatorname d(S,T)$ for $S,T\in\mathfrak L$, and the set of $S\in\mathfrak L$ split by $(n,n')$ is closed for $\operatorname d$.
\item If every element of $\mathcal V\subseteq\mathfrak L$ is split by $(n,n')$, then so is every element of $\mathrm{St}_{\mathcal V}(\{1\})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The steps of $\mathbb 1_S,\mathbb 1_T$ are $W$, $S$ resp.\ $T$, and $0$; so $\nu=\nu_{\mathbb 1_S,\mathbb 1_T}$ lives on $\{0,1\}^2$, where $(u-v)^2=|u-v|$, and by Lemma~\ref{rp:lem:metric}(5),(4),
\[
 \operatorname{dist}(\mathbb 1_S,\mathbb 1_T)^2=\int(u-v)^2\,d\nu=\int|u-v|\,d\nu=\int_0^1\operatorname d(S,T)\,da=\operatorname d(S,T).
\]
As $\langle y,n\rangle=\frac12(\|y\|^2+\|n\|^2-\operatorname{dist}(y,n)^2)$ is continuous in $y$, $q_{n,n'}$ is continuous for $\operatorname d$, and its zero set is closed.

(2) Let $A_n=\{a\in\R:\operatorname{law}(n)(\{a\})>0\}$, a countable set, $a\in\R\smallsetminus A_n$, $P=n_{\ge a}$, $P'=n'_{\ge-a}$. By Lemma~\ref{ua:lem:opp}(2), $W=P\oplus P'$; let $e:W\to W$ be the $K$-linear projection onto $P$ with kernel $P'$, and $e^\iota$ its coordinatewise action on $W^\iota$. Call $A\in\mathcal D(\iota)$ \emph{stable} if $e^\iota A\subseteq A$. For $S\in\mathfrak L$,
\begin{equation}\label{as:eq:stable}
 S\ \text{stable}\iff S=(S\cap P)+(S\cap P'):
\end{equation}
if $S$ is stable and $x\in S$, then $x=ex+(x-ex)$ with $ex\in S\cap P$, $x-ex\in S\cap P'$; conversely $e$ is the identity on $S\cap P$ and $0$ on $S\cap P'$. The stable families contain $0$; if $A,B$ are stable, so are $A\cap B$ and $A+B$; as a matrix $t\in K^{\kappa\times\iota}$ acts by $K$-linear combinations of coordinates, $e^\kappa t=te^\iota$, so $tA$ is stable, and for stable $B\in\mathcal D(\kappa)$ and $x\in t^{-1}B$, $t(e^\iota x)=e^\kappa(tx)\in B$, so $t^{-1}B$ is stable.

By Lemma~\ref{ua:lem:opp}(3) and \eqref{as:eq:stable}, the elements of $\mathcal V$ are stable; hence all elements of $\mathrm{St}_{\mathcal V}(\iota)$ are stable. Let $S\in\mathrm{St}_{\mathcal V}(\{1\})$ and
\[
 h(a)=\lambda(S\cap n_{\ge a})+\lambda(S\cap n'_{\ge-a})-\lambda(S).
\]
By the proof of Lemma~\ref{ua:lem:opp}(3), whose identity $\langle\mathbb 1_S,n\rangle+\langle\mathbb 1_S,n'\rangle=\int_\R h(a)\,da$ holds for every $S\in\mathfrak L$, and by modularity, $P\cap P'=0$ and \eqref{as:eq:stable}, for $a\notin A_n$
\[
 h(a)=\lambda\bigl((S\cap P)+(S\cap P')\bigr)+\lambda(S\cap P\cap P')-\lambda(S)=0 .
\]
As $A_n$ is countable, $q_{n,n'}(S)=\int_\R h(a)\,da=0$.
\end{proof}

\emph{The generated subspace.} In the following two lemmas, $\mathcal N$ is a $G_p$-space and $(Z_k)_{k\in I}$ are systems on $\mathcal N$ such that $Z_k$ is split by $Z_{k'}$ for all $k,k'\in I$. Let
\[
 \mathcal U=\{W\}\cup\bigl\{Z_{k,F}(v)_{\ge a},\ Z_{k,H}(\varphi)_{\ge a}:\ k\in I,\ 0\ne v\in V,\ \varphi\text{ finite},\ a\in\R\bigr\}\subseteq\mathfrak L,
\]
$\mathrm{St}=\mathrm{St}_{\mathcal U}$, and $\mathcal N_0=\mathcal N_{\mathcal U}=(W,\mathcal D_{\mathcal U},\operatorname{rel})$ and $j:\mathcal N_0\to\mathcal N$ the filtered space and the morphism of Lemma~\ref{mp:lem:gen}.

\begin{lemma}\label{as:lem:gen}
For $g\in G_p$ the action of $g$ on $\mathcal N$ maps $\mathcal D_{\mathcal U}(\iota)$ onto itself, and its restriction makes $\mathcal N_0$ a $G_p$-space; $j$ is an equivariant morphism preserving normalized length. The points $Y_{k,F}(v)=Z_{k,F}(v)$, $Y_{k,H}(\varphi)=Z_{k,H}(\varphi)$ of $\mathcal N_0$ form systems $Y_k$ on $\mathcal N_0$ with $j_*Y_k=Z_k$, and $Y_k$ is split by $Y_{k'}$ for all $k,k'\in I$.
\end{lemma}

\begin{proof}
By (X1), $g\,Z_{k,F}(v)_{\ge a}=Z_{k,F}(gv)_{\ge a}$ and
\[
 g\,Z_{k,H}(\varphi)_{\ge a}=Z_{k,H}(\varphi\circ g^{-1})_{\ge a},
\]
and $gW=W$; so $g\,\mathcal U=\mathcal U$. As $g$ commutes with $0$, $\cap$, $+$, images and preimages, the family $\{A\in\mathrm{St}(\iota):gA\in\mathrm{St}(\iota)\}$ contains $\mathcal U$ and $0$ and is closed under these operations; so $g\,\mathrm{St}(\iota)\subseteq\mathrm{St}(\iota)$.

As $g$ preserves $\operatorname{rel}$, it is a $\operatorname d$-isometry, so $g\,\mathcal D_{\mathcal U}(\iota)\subseteq\mathcal D_{\mathcal U}(\iota)$, and likewise for $g^{-1}$. The operations and $\operatorname{rel}$ of $\mathcal N_0$ are those of $\mathcal N$, so the restrictions are automorphisms of $\mathcal N_0$ preserving normalized length, forming an action, and $j(gA)=g\,j(A)$.

The steps of $Z_{k,F}(v)$, $Z_{k,H}(\varphi)$ lie in $\mathcal U\subseteq\mathcal D_{\mathcal U}(\{1\})$; by Lemma~\ref{mp:lem:gen} they are points of $\mathcal N_0$ with $j_*Y_{k,F}(v)=Z_{k,F}(v)$, $j_*Y_{k,H}(\varphi)=Z_{k,H}(\varphi)$.

By Lemma~\ref{mp:lem:interp}(1) and Lemma~\ref{sp:lem:push}(1), $j_*$ is injective, commutes with $g\cdot$, $\boxplus$, $t\cdot$, $0$ and preserves laws and pairings; so (X1)--(X5) for $Z_k$ give (X1)--(X5) for $Y_k$, and Lemma~\ref{sp:lem:push}(2) gives the splitting.
\end{proof}

\begin{lemma}[Invariant subspaces]\label{as:lem:inv}
Let $S\in\mathcal D_{\mathcal U}(\{1\})$ with $gS=S$ for all $g\in G_p$. Then $S$ is split by $(Z_{k,F}(e_0),Z_{k,H}(e^*_0))$ for every $k\in I$.
\end{lemma}

\begin{proof}
Fix $k$, and for $n\in\N$ put $z_n=Z_{k,F}(e_n)$, $z'_n=Z_{k,H}(e^*_n)$; by \eqref{tf:eq:perm}, $(z_n,z'_n)=g\cdot(z_0,z'_0)$ for $g=g_{(0\,n)}$, so $(z_n,z'_n)$ is opposite (X3). Recall that the action of $h\in G_p$ preserves opposite pairs and splitting, and $h\cdot\mathbb 1_B=\mathbb 1_{hB}$ (($\Phi$5) of Proposition~\ref{rp:prop:points}, $(h\cdot y)_{\ge x}=h(y_{\ge x})$, applied to the steps $W$, $B$, $0$ of $\mathbb 1_B$).

\emph{Generators.} We claim that every $U\in\mathcal U$ is split by $(z_n,z'_n)$ for all large $n$. For $U=W$, $q_{z_n,z'_n}(W)=0$ by Lemma~\ref{gm:lem:split}(2). Let $U$ be a step of $Z_{i,F}(v)$, and $n\ge1$ with $e^*_n(v)=0$ (all large $n$). Then $v\notin\F_pe_n$, so there is $l\ne n$ with $e^*_l(v)\ne0$; with $\psi=e^*_l(v)^{-1}e^*_l$, Lemma~\ref{tf:lem:frame} for $(e_n,v,e^*_n,\psi)$ gives $h\in G_p$ with $he_0=e_n$, $he_1=v$, $e^*_0\circ h^{-1}=e^*_n$.

As $Z_i$ is split by $Z_k$, $Z_{i,F}(e_1)$ is split by $(z_0,z'_0)$; applying $h$ and (X1), $Z_{i,F}(v)=h\cdot Z_{i,F}(e_1)$ is split by $(h\cdot z_0,h\cdot z'_0)=(z_n,z'_n)$, and so is its step $U$. Let $U$ be a step of $Z_{i,H}(\varphi)$, and $n\ge1$ with $\varphi(e_n)=0$ (all large $n$).

As $\varphi\ne0$ there is $l\ne n$ with $\varphi(e_l)\ne0$; with $v'=\varphi(e_l)^{-1}e_l$, Lemma~\ref{tf:lem:frame} for $(e_n,v',e^*_n,\varphi)$ gives $h$ with $he_0=e_n$, $e^*_0\circ h^{-1}=e^*_n$, $e^*_1\circ h^{-1}=\varphi$, and, as $Z_{i,H}(e^*_1)$ is split by $(z_0,z'_0)$, applying $h$ and (X1), $Z_{i,H}(\varphi)=Z_{i,H}(e^*_1\circ h^{-1})=h\cdot Z_{i,H}(e^*_1)$ is split by $(h\cdot z_0,h\cdot z'_0)=(z_n,z'_n)$, and so is its step $U$.

\emph{Approximation.} The union of the families $\mathrm{St}_{\mathcal V}(\iota)$ over the finite $\mathcal V\subseteq\mathcal U$ contains $\mathcal U$ and $0$ and is closed under the four operations (as $\mathrm{St}_{\mathcal V}\subseteq\mathrm{St}_{\mathcal V'}$ for $\mathcal V\subseteq\mathcal V'$); so it is $\mathrm{St}$.

Let $\varepsilon>0$. By Lemma~\ref{mp:lem:gen} there is $B\in\mathrm{St}(\{1\})$ with $\operatorname d(S,B)<\varepsilon$, and $B\in\mathrm{St}_{\mathcal V}(\{1\})$ for a finite $\mathcal V\subseteq\mathcal U$. By the claim there is $n\ge1$ such that all $U\in\mathcal V$ are split by $(z_n,z'_n)$, and by Lemma~\ref{as:lem:split}(2), $B$ is split by $(z_n,z'_n)$.

Let $g=g_{(0\,n)}=g^{-1}$. Then $gB$ is split by $(g\cdot z_n,g\cdot z'_n)=(z_0,z'_0)$, and as $g$ preserves $\operatorname{rel}$ and $gS=S$,
\[
 \operatorname d(S,gB)=\operatorname d(gS,gB)=\operatorname d(S,B)<\varepsilon .
\]
So $S$ lies in the closure of the set of subspaces split by $(z_0,z'_0)$, which is closed (Lemma~\ref{as:lem:split}(1)).
\end{proof}

\begin{lemma}[Morphisms from length equalities]\label{as:lem:hom}
Let $\mathcal M_0$, $\mathcal M_2$ be filtered spaces over $K$, $\mathcal V\subseteq\mathfrak L_0$ with $W_0\in\mathcal V$ such that $\mathrm{St}_{\mathcal V}(\iota)$ is dense in $\mathcal D_0(\iota)$ for $\operatorname d$ for every finite $\iota$, and $f=(f_\iota)$ a comparison map $\mathcal M_0\to\mathcal M_2$ such that for all finite $\rho,\kappa$, $A\in\mathcal V^\rho$ and $t\in K^{\kappa\times\rho}$
\begin{equation}\label{as:eq:J}
 \lambda_2\bigl(\Sigma(t;fA)\bigr)=\lambda_0\bigl(\Sigma(t;A)\bigr),\qquad fA=(f(A_i))_i .
\end{equation}
Then $f$ is a morphism of filtered spaces preserving normalized length.
\end{lemma}

\begin{proof}
Lemma~\ref{mp:lem:extend}(2) for $Q=\mathcal V$, $q_*=W_0$, $u_V=V$, $v_V=f(V)$ ($v_{W_0}=W_2$), whose hypothesis \eqref{mp:eq:J} is \eqref{as:eq:J}, gives a morphism $\chi:\mathcal M_0\to\mathcal M_2$ preserving normalized length with $\chi(V)=f(V)$ for $V\in\mathcal V$. We show $\chi(e(u))=f(e(u))$ for every expression $e$ over $\mathcal V$, by induction on $e$.

Both sides have the normalized length $\lambda_0(e(u))$, so by Lemma~\ref{c0:lem:lambda}(3) it suffices to prove one inclusion. For $\langle V\rangle$ it is the choice of $\chi$; $0\subseteq f(0)$ and $\lambda_2(f(0))=\lambda_0(0)=0$, so $f(0)=0=\chi(0)$ (Lemma~\ref{c0:lem:lambda}(3)). If $\chi(A)=f(A)$ and $\chi(B)=f(B)$, then by the remarks after \eqref{as:eq:sum} and (V2),
\[
 \chi(A+B)=fA+fB\subseteq f(A+B),\qquad f(A\cap B)\subseteq fA\cap fB=\chi(A\cap B),
\]
\[
 \chi(tA)=t\,fA\subseteq f(tA),\qquad f(t^{-1}B)\subseteq t^{-1}fB=\chi(t^{-1}B).
\]
So $\chi=f$ on $\mathrm{St}_{\mathcal V}(\iota)$. By \eqref{tn:eq:rel} (whose proof uses (V1) only) for $(A,B)$ and $(B,A)$, $\operatorname d(fA,fB)\le\operatorname d(A,B)$, and $\chi$ is a $\operatorname d$-isometry (proof of Lemma~\ref{mp:lem:extend}(1)); two continuous maps which agree on a dense set agree, so $f=\chi$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ar:inp:prep}]
\emph{Step 1: the shift.} Let $\mathcal T$, $i$, $i'$ be as in Lemma~\ref{as:lem:shift} for $\mathcal M$, and $X_k=i_*G_k$ $(k\in I)$, systems on $\mathcal T$ with $X_k$ split by $X_{k'}$ (Lemma~\ref{sp:lem:push}(1),(2)). Put $x_k=X_{k,F}(e_0)$, $x'_k=X_{k,H}(e^*_0)$, an opposite pair by (X3).

\emph{Step 2: minimization.} Let $d:\mathcal T\rightsquigarrow\mathcal N$ be the admissible map of Proposition~\ref{as:prop:min} for $(x_k,x'_k)_{k\in I}$. By Lemma~\ref{tn:lem:image}(2), $Z_k=d_*X_k$ is a system on $\mathcal N$ and $d$ carries $X_k$ to $Z_k$; by Proposition~\ref{tm:inp:carry}(1), $Z_k$ is split by $Z_{k'}$ for all $k,k'\in I$. Put
\[
 z_k=Z_{k,F}(e_0)=d_*x_k,\qquad z'_k=Z_{k,H}(e^*_0)=d_*x'_k.
\]

\emph{Step 3: the generated subspace.} Let $\mathcal U$, $\mathcal N_0$, $j$ and $Y_k$ be as in Lemma~\ref{as:lem:gen} for $(Z_k)_{k\in I}$; $\mathcal N_0$ is a $G_p$-space, $j$ an equivariant morphism preserving normalized length, $j_*Y_k=Z_k$, and, as $Z_k$ is split by $Z_{k'}$ (Step~2), $Y_k$ is split by $Y_{k'}$ for all $k,k'\in I$ (Lemma~\ref{sp:lem:push}(2)).

\emph{Step 4: the map $\delta$.} The morphism $i'$ is equivariant $\mathcal M\to\mathcal T^\varsigma$, hence a weak equivariant map (remark after Definition~\ref{td:def:weak}); $d$ satisfies (V4) for $g^\varsigma$, so it is a weak equivariant map $\mathcal T^\varsigma\rightsquigarrow\mathcal N^\varsigma$.

By Lemma~\ref{tn:lem:image}(1), $\delta=d\circ i':\mathcal M\rightsquigarrow\mathcal N^\varsigma$ is a weak equivariant map with $\delta_*=d_*\circ i'_*$. By Lemma~\ref{as:lem:shift} and Lemma~\ref{tq:lem:shift}(2),
\[
 \delta_*G_{k,F}(e_0)=d_*X_{k,F}(e_1)=Z_{k,F}(e_1)=(j_*Y_k)^\varsigma_F(e_0),\qquad\delta_*G_{k,H}(e^*_0)=d_*X_{k,H}(e^*_1)=(j_*Y_k)^\varsigma_H(e^*_0);
\]
so $\delta$ carries $G_k$ to the system $(j_*Y_k)^\varsigma$ on $\mathcal N^\varsigma$ (Definition~\ref{td:def:weak}(3)).

\emph{Step 5: opposites at invariant points.} Let $u$ be an invariant point of $\mathcal N_0$ and $b=j_*u$. The steps $u_{\ge a}\in\mathcal D_{\mathcal U}(\{1\})$ satisfy $g\,u_{\ge a}=(g\cdot u)_{\ge a}=u_{\ge a}$; by Lemma~\ref{as:lem:inv} they are split by $(z_k,z'_k)$, so $b$, whose steps are the same, is split by $(z_k,z'_k)$, and $b$ is invariant (Lemma~\ref{sp:lem:push}(1)).

Let $(\mathcal N_2,c,b')$ be as in Proposition~\ref{tt:prop:grade} for $\mathcal N$, $H=G_p$ and $b$; $c$ is a weak equivariant map (proof of Proposition~\ref{tr:inp:grade}). For $k\in I$, Lemma~\ref{gm:lem:split}(2) gives
\[
 \langle b,z_k\boxplus z'_k\rangle=\langle b,0\rangle=0=\langle b,z_k\rangle+\langle b,z'_k\rangle,
\]
so (Gr5) gives $c_*z_k\boxplus c_*z'_k=c_*(z_k\boxplus z'_k)=c_*0=0$ ($c(W)=W$, $c(0)=0$). By Proposition~\ref{as:prop:min}, $\ell_{c\circ d}=\ell_d$.

Let $f$ be the restriction of $c$ to $\mathcal D_{\mathcal U}$, i.e.\ $f=c\circ j$, a comparison map $\mathcal N_0\to\mathcal N_2$. Every $U\in\mathcal U$ is $U=d(B_U)$ for some $B_U\in\mathfrak L_{\mathcal T}$: $W=d(W)$ by (V1), and the steps of $Z_{k,F}(v)=d_*X_{k,F}(v)$, $Z_{k,H}(\varphi)=d_*X_{k,H}(\varphi)$ are the images under $d$ of the steps of $X_{k,F}(v)$, $X_{k,H}(\varphi)$.

For finite $\rho,\kappa$, $A\in\mathcal U^\rho$ and $t\in K^{\kappa\times\rho}$: if $\rho=\varnothing$ or $\kappa=\varnothing$, then $\Sigma(t;fA)=0$ and $\Sigma(t;A)=0$, and both sides of \eqref{as:eq:J} are $\lambda(0)=0$; otherwise, after numbering $\rho$ and $\kappa$, $q=(t,(B_{A_i})_i)\in\mathsf Q$ and, as the operations and $\lambda$ of $\mathcal N_0$ are those of $\mathcal N$,
\[
 \lambda_{\mathcal N_2}\bigl(\Sigma(t;fA)\bigr)=\ell_{c\circ d}(q)=\ell_d(q)=\lambda_{\mathcal N}\bigl(\Sigma(t;A)\bigr)=\lambda_{\mathcal N_0}\bigl(\Sigma(t;A)\bigr).
\]
By Lemma~\ref{mp:lem:gen}, $\mathrm{St}_{\mathcal U}(\iota)$ is dense in $\mathcal D_{\mathcal U}(\iota)$, and $W\in\mathcal U$; Lemma~\ref{as:lem:hom} shows that $\varphi=f$ is a morphism $\mathcal N_0\to\mathcal N_2$ of filtered spaces preserving normalized length. For a point $x$ of $\mathcal N_0$, $\varphi_*x=c_*(j_*x)$.

By (Gr1), $\varphi_*u=c_*b$ and $b'$ are opposite, and by (Gr2), $\varphi_*x=c_*(j_*x)$ is split by $(c_*b,b')=(\varphi_*u,b')$ for every point $x$ of $\mathcal N_0$. So $\mathcal N_0$ has opposites at invariant points (Definition~\ref{ar:def:opp}), with $\mathcal N'=\mathcal N_2$ and $u'=b'$.

The data $\mathcal N$, $\mathcal N_0$, $\delta$, $j$, $(Y_k)_{k\in I}$ have the properties asserted.
\end{proof}

In \cite[\S57.3]{abcQ} (over $\Q$) the minimization and the passage to the generated subspace are carried out in the same way; there the invariant steps are split by approximation with finite expressions moved by a transposition, as in Lemma~\ref{as:lem:inv}, and the rank equalities are converted into an embedding of the generated subspace, as in Lemma~\ref{as:lem:hom}.


\section{Weighted evaluation and matching}\label{nf:heading447}
\sectionopening{In this section, we approximate weighted evaluations and compare their values under matching. We begin in \S\ref{ie:sss:inc} with weighted evaluation and approximate plane tests.}

\subsection{Weighted evaluation and approximate plane tests}\label{ie:sss:inc}
We reduce Proposition~\ref{aq:inp:wapprox} of \S\ref{aq:sss:approx} to three narrower assertions: the existence of weighted evaluation on the bundle lattice of graded systems (Proposition~\ref{ie:inp:wev}), the existence of approximate plane families given by one weighted evaluation (Proposition~\ref{ie:inp:raw}), and the matching of the two plane evaluations (Proposition~\ref{ie:inp:match}, proved from Propositions~\ref{im:inp:band} and~\ref{im:inp:avg}); the reduction is Proposition~\ref{ie:prop:wapprox}.

We define integral gradings and the rounded gradings of an opposite pair (Definition~\ref{ie:def:grad}) and the weighted evaluation of a graded system at a point of $\mathbb P^1(K)$ (Definition~\ref{ie:def:wev}); we prove that the weighted evaluation for the zero grading is the fibre (Lemma~\ref{ie:lem:zero}), that a weighted evaluation on the bundle lattice is unique and acts on points as a contraction preserving laws and increasing pairings (Lemma~\ref{ie:lem:wpt}).

We use the graded systems, jet spaces and the bundle lattice $\mathfrak A(\mathcal M)$ of \S\S\ref{j2:sss:sys}--\ref{j3:sss:jets} (Definitions~\ref{j2:def:sys}, \ref{j2:def:A}, \ref{j3:def:jet}, Lemmas~\ref{j2:lem:A1}, \ref{j3:lem:jet}, Theorem~\ref{j2:thm:blat}), its points $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ and the interpolating elements $\mathfrak J(N,u)\in\mathfrak B$ of Theorem~\ref{j5:thm:JT4}, Lemmas~\ref{jt:lem:blat}, \ref{jt:lem:transfer}, \ref{rp:lem:monotone}, \ref{lem:symdist}, \ref{c0:lem:lambda}, the roundings $\varrho_r$ of Definition~\ref{rp:def:interp}, opposite and split points (\S\ref{gm:sss:model}), weak equivariant maps (Definition~\ref{td:def:weak}), the dual system $X^\vee$ on $\mathcal M^\tau$ (Lemma~\ref{ty:lem:dual}) and the $\varepsilon$-approximate plane families of Definition~\ref{aq:def:approx}, with $u_U$, $\sigma_U$ as there.

Throughout, $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)$, $k=p+1$, $\lambda=\frac k2$, and $\pi=g_{(0\,1)}$ is the element of \eqref{tf:eq:perm}. We then prove Proposition~\ref{ar:inp:fam} (Proposition~\ref{ie:prop:cut}) from Propositions~\ref{ie:inp:split}, \ref{ie:inp:refine} and~\ref{ie:inp:raw}.

\emph{Setting.} Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K$ with lattice $\mathfrak L$ and normalized length $\lambda_{\mathcal M}$ (written $\lambda$ when no confusion with $\lambda=\frac k2$ is possible), $\mathfrak A=\mathfrak A(\mathcal M)$ and $\mathfrak B=\mathcal P(\mathfrak A)$.

For $q\ge1$ and $s\in\mathbb P^1(K)$ with a chart $(\ell,m)$, $J_q(\mathfrak b,s)\in\mathcal D([q])$ is the jet space of a graded system $\mathfrak b$, $\pi_i:W^{[q]}\to W$ the $i$-th coordinate, and for $A_0,\dots,A_{q-1}\in\mathfrak L$, $\prod_{i<q}A_i\in\mathcal D([q])$ is their direct sum (\S\ref{j3:sss:jets}). For a point $y$ and $\theta\in\R$ let $\tau_\theta y$ be the point with $(\tau_\theta y)_{\ge a}=y_{\ge a-\theta}$; its law is the image of $\operatorname{law}(y)$ under $u\mapsto u+\theta$.

For a system $X$ on a $G_p$-space we write $x_l=X_F(e_l)$, $x'_l=X_H(e^*_l)$, so that $x_l,x'_l$ are opposite, and $\mathfrak J_X=\mathfrak J(\mathsf P,X^\circ)\in\mathfrak B$ for the interpolating element of the family $X^\circ=(X^\circ(s))_{s\in\mathsf P}$ (Theorem~\ref{j5:thm:JT4}(2)).

\begin{definition}\label{ie:def:grad}
Let $R\in\N$.
\begin{enumerate}
\item An \emph{integral grading of range $R$} is a pair $c=(z,z')$ of opposite points of $\mathcal M$ such that $z$ is $R$-integral (\S\ref{rp:sss:interp}). For $i\in\N$ put $p^i\cdot c=(p^i\cdot z,p^i\cdot z')$, an integral grading of range $p^iR$.
\item Let $n,n'$ be opposite points, $j,\rho\in\N$ and $\theta\in[0,1)$. A \emph{rounded grading} of $(n,n')$ at $(j,\theta,\rho)$ is an integral grading $c=(z,z')$ of range $\rho p^j$ with
\[
 z=\varrho_{\rho p^j}\bigl(\tau_\theta(p^j\cdot n)\bigr)
\]
such that every $S\in\mathfrak L$ split by $(n,n')$ is split by $(z,z')$. With $R=\rho p^j$ and $f(u)=\max(-R,\min(R,\lfloor p^ju+\theta\rfloor))$, Lemma~\ref{op:lem:round}(4) for $(n,n')$, $\delta=p^{-j}$ and $\theta$ shows that $(\mathcal P(f),\mathcal P(-f))$ is a rounded grading: $\mathcal P(f)_{\ge m}=n_{\ge p^{-j}(m-\theta)}=\varrho_R(\tau_\theta(p^j\cdot n))_{\ge m}$ for $-R<m\le R$.

By Lemma~\ref{ki:lem:round} it is the only rounded grading of $(n,n')$ at $(j,\theta,\rho)$; we denote it $c_{j,\theta,\rho}(n,n')$.
\end{enumerate}
\end{definition}

The law of $z=\varrho_{\rho p^j}(\tau_\theta(p^j\cdot n))$ is the image of $\operatorname{law}(n)$ under $u\mapsto\min(\rho p^j,\max(-\rho p^j,\lfloor p^ju+\theta\rfloor))$ (\S\ref{rp:sss:interp}); so $p^{-j}\cdot z$ is a rounding of $n$ to the mesh $p^{-j}$ with offset $\theta$, clipped at $\pm\rho$.

\begin{definition}\label{ie:def:wev}
Let $\mathfrak b$ be a graded system on $\mathcal M$, $t\in\mathbb P^1(K)$ with a chart, and $c=(z,z')$ an integral grading of range $R$. Put $J=J_{2R+1}(\mathfrak b,t)$ and, for $0\le j\le2R$,
\[
 Q_j=\Bigl(\pi_j\Bigl(J\cap\prod_{i\le 2R}z_{\ge R-i+[i<j]}\Bigr)+z_{\ge R-j+1}\Bigr)\cap z'_{\ge j-R}\in\mathfrak L .
\]
The \emph{weighted evaluation} of $\mathfrak b$ at $t$ for $c$ is $E_{t,c}(\mathfrak b)=\sum_{j=0}^{2R}Q_j\in\mathfrak L$.
\end{definition}

The space $Q_j$ is the image of the $j$-th Taylor coefficients of the jets whose coefficients $i<j$ lie one step higher than the grading prescribes, in the band of weight $R-j$ of $c$, taken along the higher steps of $z$. Here and below the jet spaces at $t$ are formed in a chart $(\ell_t,m_t)$ at $t$ fixed once for every $t\in\mathbb P^1(K)$. By Lemma~\ref{j3:lem:jet}(1) and Lemma~\ref{iw:lem:fin}(5), $E_{t,c}$ is monotone in $\mathfrak b$.

\begin{lemma}[Zero grading]\label{ie:lem:zero}
For $R\in\N$, the pair $(0,0)$ is an integral grading of range $R$, and $E_{t,(0,0)}(\mathfrak b)=\mathfrak b(t)$ for every graded system $\mathfrak b$ and $t\in\mathbb P^1(K)$.
\end{lemma}

\begin{proof}
The point $0$ has the steps $W$ ($a\le0$) and $0$ ($a>0$); it is $R$-integral and $0\boxplus0=0$. With $z=z'=0$, $z_{\ge b}=W$ if $b\le0$ and $z_{\ge b}=0$ if $b>0$. Let $0\le j\le2R$.

If $j<R$, then $R-j>0$, so the condition on the coordinate $j$ in $Q_j$ is $\pi_j(\cdot)\in z_{\ge R-j}=0$; hence $Q_j\subseteq(0+z_{\ge R-j+1})\cap W=0$.

If $j>R$, then $z_{\ge R-j+1}=W$ and $z'_{\ge j-R}=0$, so $Q_j=0$.

If $j=R$, then $z_{\ge R-i+[i<R]}=0$ for $i<R$ and $=W$ for $i\ge R$, $z_{\ge1}=0$ and $z'_{\ge0}=W$. With $E_R=\{v:v_i=0\ (i<R)\}$ and $\iota_R$ as in Definition~\ref{j3:def:jet}, Lemma~\ref{j3:lem:jet}(1) gives
\[
 Q_R=\pi_R(J\cap E_R)=\pi_R\,\iota_RJ_{R+1}(\mathfrak b,t)=\pi_0J_{R+1}(\mathfrak b,t)=\mathfrak b(t)
\]
for $R\ge1$; for $R=0$, $Q_0=\pi_0J_1(\mathfrak b,t)=\mathfrak b(t)$. So $E_{t,(0,0)}(\mathfrak b)=\mathfrak b(t)$.
\end{proof}

\begin{proposition}[Weighted evaluation on the bundle lattice]\label{ie:inp:wev}
Let $j\in\N$, $s\in\mathbb P^1(K)$ and $c$ an integral grading. There is a monotone map $F=F_{j,s,c}:\mathfrak A\to\mathfrak L$ with $\lambda(F(x))=\operatorname{val}(x)$ for $x\in\mathfrak A$, $F(W^\flat)=W$, and
\[
 F\bigl(\mathfrak b^{[j+i]}\bigr)=E_{\operatorname{Fr}^{-j-i}(s),\,p^i\cdot c}(\mathfrak b)\qquad(i\in\N,\ \mathfrak b\text{ a regular graded system}).
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{iw:sss:wev}.
\end{proof}

\begin{lemma}[Weighted evaluation of points]\label{ie:lem:wpt}
Let $j$, $s$, $c$ be as in Proposition~\ref{ie:inp:wev}.
\begin{enumerate}
\item A map $F$ as in Proposition~\ref{ie:inp:wev} satisfies $\mathrm d(F(x),F(y))\le\mathrm d_{\mathfrak A}(x,y)$ for $x,y\in\mathfrak A$, and it is unique.
\item Let $F$ be as in Proposition~\ref{ie:inp:wev}, and for $\xi\in\mathfrak B$ let $E_{j,s,c}(\xi)$ be the family with the steps $F(\xi_{\ge a})$ $(a\in\R)$. Then $E_{j,s,c}(\xi)$ is a point of $\mathcal M$, $\operatorname{law}(E_{j,s,c}(\xi))=\operatorname{law}(\xi)$, $E_{j,s,c}(\vartheta\cdot\xi)=\vartheta\cdot E_{j,s,c}(\xi)$ $(\vartheta\ge0)$, and for $\xi,\eta\in\mathfrak B$
\[
 \operatorname{dist}\bigl(E_{j,s,c}(\xi),E_{j,s,c}(\eta)\bigr)\le\operatorname{dist}(\xi,\eta),\qquad \langle\xi,\eta\rangle\le\bigl\langle E_{j,s,c}(\xi),E_{j,s,c}(\eta)\bigr\rangle .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $u\le v$ in $\mathfrak A$, $F(u)\subseteq F(v)$, so
\[
 \mathrm d(F(u),F(v))=\lambda(F(v))-\lambda(F(u))=\operatorname{val}(v)-\operatorname{val}(u).
\]
By the triangle inequality for $\mathrm d$ (Lemma~\ref{lem:symdist}) and (BL4),
\[
 \mathrm d(F(x),F(y))\le\mathrm d(F(x),F(x\wedge y))+\mathrm d(F(x\wedge y),F(y))=\operatorname{val}(x)+\operatorname{val}(y)-2\operatorname{val}(x\wedge y)=\mathrm d_{\mathfrak A}(x,y).
\]
Next, $\mathrm d_{\mathfrak A}(x,y)\le\sup_t\mathrm d(x(t),y(t))$: given $\eta>0$, (BL6) gives $t$ with $\lambda(x(t)\cap y(t))\le\operatorname{val}(x\wedge y)+\eta$, so by (BL2) and Lemma~\ref{c0:lem:lambda}(2), $\mathrm d_{\mathfrak A}(x,y)\le\lambda(x(t))+\lambda(y(t))-2\lambda(x(t)\cap y(t))+2\eta=\mathrm d(x(t),y(t))+2\eta$.

Let $F,F'$ be two maps as in Proposition~\ref{ie:inp:wev}, $x\in\mathfrak A$ and $\eta>0$. By Definition~\ref{j2:def:A} there are $f\in\N$ and a regular $\mathfrak b$ with $\mathrm d(x(t),\mathfrak b^{[f]}(t))\le\eta$ for all $t$; by Lemma~\ref{j2:lem:A1}(1), applied $j$ times, $\mathfrak b^{[f]}=\mathfrak b'^{[f+j]}$ for a regular $\mathfrak b'$, so we may assume $f=j+i$ with $i\in\N$.

Then $F(\mathfrak b^{[f]})=F'(\mathfrak b^{[f]})$ and $\mathrm d_{\mathfrak A}(x,\mathfrak b^{[f]})\le\eta$, so $\mathrm d(F(x),F'(x))\le2\eta$. Hence $\mathrm d(F(x),F'(x))=0$, i.e.\ $\lambda(F(x)+F'(x))=\lambda(F(x)\cap F'(x))$, and $F(x)=F'(x)$ by Lemma~\ref{c0:lem:lambda}(3).

(2) By Lemma~\ref{jt:lem:blat}(1) and Lemma~\ref{jt:lem:transfer}, Lemma~\ref{rp:lem:monotone} applies to the monotone map $F$ with $\lambda\circ F=\operatorname{val}$: $E_{j,s,c}(\xi)$ is a point with the law of $\xi$, it commutes with $\vartheta\cdot$, and $\operatorname{dist}$ does not increase.

The norm is determined by the law (Lemma~\ref{rp:lem:metric}(5)), so $\|E_{j,s,c}(\xi)\|=\|\xi\|$, and $2\langle x,y\rangle=\|x\|^2+\|y\|^2-\operatorname{dist}(x,y)^2$ gives the inequality for the pairings.
\end{proof}

By Lemma~\ref{ie:lem:wpt}(1) the point $E_{j,s,c}(\xi)$ of (2) does not depend on the choice of $F$; it is the \emph{weighted evaluation} of $\xi$ at $s$ for $(j,c)$. By Lemma~\ref{ie:lem:zero}, $E_{t,p^i\cdot(0,0)}(\mathfrak b)=\mathfrak b(t)$, so for $c=(0,0)$ the fibre map $\operatorname{ev}_s$ has the properties of Proposition~\ref{ie:inp:wev}, and $E_{j,s,(0,0)}(\xi)=\xi(s)$ for every $j$.

\emph{Raw plane families and matching.} For a system $X$ on a $G_p$-space $\mathcal M$ and $(j,\theta,\rho)$ we write
\[
 c^+_{j,\theta,\rho}(X)=c_{j,\theta,\rho}(x_0,x'_0),\qquad c^-_{j,\theta,\rho}(X)=c_{j,\theta,\rho}(x'_1,x_1),
\]
and $E^\pm_{j,\theta,\rho}(X)=E_{j,0,c^\pm_{j,\theta,\rho}(X)}(\mathfrak J_X)$, the weighted evaluations at $0\in\mathsf P$ of the interpolating element of the points $X^\circ(s)$.

\begin{proposition}[Approximate plane families from one weighted evaluation]\label{ie:inp:raw}
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $\varepsilon>0$. There are $j_0,\rho_0\in\N$ such that for all $j\ge j_0$, $\rho\ge\rho_0$ and $\theta\in[0,1)$ there are an $\varepsilon$-approximate plane family $U$ for $X$ and an $\varepsilon$-approximate plane family $W$ for $X^\vee$ on $\mathcal M^\tau$ with:
\begin{enumerate}
\item[(R0)] $\sigma_U=E^+_{j,\theta,\rho}(X)$ and $\pi\cdot\sigma_W=E^-_{j,\theta,\rho}(X)$, with $\pi$ acting by the action of $\mathcal M$;
\item[(R1)] $\sum_{s\in\mathsf P}\langle X_F(d_s),L\rangle\le\langle U(e_0),L\rangle$ for every point $L$ of $\mathcal M$ split by $(x_0,x'_0)$, and likewise for $W$ and $X^\vee$, whose points at $e_0$, $e^*_0$ are $x'_0$, $x_0$;
\item[(R2)] for every system $A$ on $\mathcal M$ such that $A_F(e_0)$ is split by $(x_0,x'_0)$, with $D=A_F(e_0)\boxplus x'_0$,
\[
 \mathcal M(A)\le\mathcal M(X)+2k\langle U(e_0),D\rangle+2k^2\|D\|^2+\varepsilon(1+\|D\|)^2 ;
\]
\item[(R3)] for every filtered space $\mathcal M'$ over $K$, every morphism $\varphi:\mathcal M\to\mathcal M'$ preserving normalized length and all opposite points $n,n'$ of $\mathcal M'$ such that $\varphi_*y$ is split by $(n,n')$ for every point $y$ of $\mathcal M$,
\[
 \sum_{s\in\mathsf P}\langle\varphi_*X_F(d_s),n\rangle\le\langle\varphi_*U(e_0),n\rangle .
\]
\item[(R4)] for every system $G$ on $\mathcal M$ such that $X$ is split by $G$, the point $\pi\cdot u_W$ (action of $\mathcal M$) is split by $(g_0,g'_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Proved in \S\ref{ir:sss:raw}.
\end{proof}

\begin{proposition}[Matching of the two plane evaluations]\label{ie:inp:match}
Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map of $G_p$-spaces, $X$ a system on $\mathcal M$ and $X'$ a system on $\mathcal M'$ such that $d$ carries $X$ to $X'$, $z$ a point of $\mathcal M'$ split by $(V_{X'},V'_{X'})$, and $\varepsilon>0$. There is $\rho_0\in\N$ such that for all $\rho\ge\rho_0$ and $j\in\N$ there are $\theta,\theta'\in[0,1)$ with
\[
 \bigl\langle d_*E^-_{j,\theta',\rho}(X),z\bigr\rangle-\varepsilon\le\bigl\langle d_*E^+_{j,\theta,\rho}(X),z\bigr\rangle .
\]
\end{proposition}

\begin{proof}This is Proposition~\ref{im:prop:match} of \S\ref{im:sss:match}.\end{proof}

\begin{proof}[Proof of Proposition~\ref{aq:inp:wapprox}]
Let $d,X,X',z$ be as in Proposition~\ref{aq:inp:wapprox} and $\varepsilon>0$. Let $j_0,\rho_1$ be given by Proposition~\ref{ie:inp:raw} for $(X,\varepsilon)$ and $\rho_2$ by Proposition~\ref{ie:inp:match} for $(d,X,X',z,\varepsilon)$. Put $\rho=\max(\rho_1,\rho_2)$ and $j=j_0$. Proposition~\ref{ie:inp:match} gives $\theta,\theta'\in[0,1)$ with
\begin{equation}\label{ie:eq:match}
 \bigl\langle d_*E^-_{j,\theta',\rho}(X),z\bigr\rangle-\varepsilon\le\bigl\langle d_*E^+_{j,\theta,\rho}(X),z\bigr\rangle .
\end{equation}
Proposition~\ref{ie:inp:raw} for $(j,\rho,\theta)$ gives an $\varepsilon$-approximate plane family $U$ for $X$ with (R0)--(R2), and for $(j,\rho,\theta')$ an $\varepsilon$-approximate plane family $W$ for $X^\vee$ with (R0); we use $U$ from the first and $W$ from the second application.

(T1$_\varepsilon$) For $L$ split by $(x_0,x'_0)$, (R1) and $\varepsilon\|L\|\ge0$ give $\sum_s\langle X_F(d_s),L\rangle-\varepsilon\|L\|\le\langle U(e_0),L\rangle$.

(T2$_\varepsilon$) is (R2).

(T3$_\varepsilon$) By (R0) for the two applications, $\sigma_U=E^+_{j,\theta,\rho}(X)$ and $\pi\cdot\sigma_W=E^-_{j,\theta',\rho}(X)$; so \eqref{ie:eq:match} reads $\langle d_*(\pi\cdot\sigma_W),z\rangle-\varepsilon\le\langle d_*\sigma_U,z\rangle$.
\end{proof}

\emph{Families with all splittings and the cut inequality.} A \emph{weak map} $D:\mathcal M\rightsquigarrow\mathcal M$ of a filtered space over $K$ is a family of maps $D_\iota:\mathcal D(\iota)\to\mathcal D(\iota)$ with (V1)--(V3) of Definition~\ref{td:def:weak}; $D_*$ is defined as there. By (V1), Lemma~\ref{rp:lem:monotone} applies to $D_{\{1\}}$: $D_*$ preserves laws and norms and does not increase $\operatorname{dist}$, so, as in the proof of Lemma~\ref{ie:lem:wpt}(2),
\begin{equation}\label{ie:eq:Dpair}
 \langle y,y'\rangle\le\langle D_*y,D_*y'\rangle\qquad(y,y'\text{ points of }\mathcal M).
\end{equation}

\begin{proposition}[Imposing the other coordinate splittings]\label{ie:inp:split}
Let $\mathcal M$ be a $G_p$-space, $I$ a finite set, $(G_k)_{k\in I}$ systems on $\mathcal M$ such that $G_k$ is split by $G_{k'}$ for all $k,k'\in I$, $k_0\in I$, $X=G_{k_0}$ and $\varepsilon>0$; write $g^k_l=G_{k,F}(e_l)$, $g'^k_l=G_{k,H}(e^*_l)$.

There is $\eta>0$ such that for every $\eta$-approximate plane family $U_0$ for $X$ with (R1) and (R3) of Proposition~\ref{ie:inp:raw} there are an $\varepsilon$-approximate plane family $U$ for $X$ with (R3) and a weak map $D:\mathcal M\rightsquigarrow\mathcal M$ such that every $G_k$ is $\varepsilon$-balanced for $U$, $\sigma_U=D_*\sigma_{U_0}$, and $D_*x=x$ for every point $x$ split by $(g^k_0,g'^k_0)$ for all $k\in I$.
\end{proposition}

\begin{proof}
Proved in \S\ref{ir:sss:raw}.
\end{proof}

\begin{proposition}[Refining weighted evaluation]\label{ie:inp:refine}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $\varepsilon>0$ and $j_0,\rho_0\in\N$. There are $\rho\ge\rho_0$, $j,j'\ge j_0$, $\theta'\in[0,1)$ and a weak map $D:\mathcal M\rightsquigarrow\mathcal M$ with $D_*x=x$ for every point $x$ split by $(x_0,x'_0)$, such that
\[
 \operatorname{dist}\bigl(E^+_{j',0,\rho}(X),\,D_*E^-_{j,\theta',\rho}(X)\bigr)\le\varepsilon .
\]
\end{proposition}

\begin{proof}This is Proposition~\ref{im:prop:refine} of \S\ref{im:sss:match}.\end{proof}

\begin{proposition}[Approximate plane families with balance and the cut inequality]\label{ie:prop:cut}
Let $\mathcal M$, $I$, $(G_k)$, $k_0$, $X=G_{k_0}$ be as in Proposition~\ref{ie:inp:split} and $\varepsilon>0$. There are an $\varepsilon$-approximate plane family $U$ for $X$ with (R3) and an $\varepsilon$-approximate plane family $W$ for $X^\vee$ on $\mathcal M^\tau$ such that every $G_k$ is $\varepsilon$-balanced for $U$ and, with $\pi$ acting by the action of $\mathcal M$,
\[
 \langle\sigma_W,u_W\rangle-\varepsilon\le\langle\sigma_U,\pi\cdot u_W\rangle .
\]
\end{proposition}

\begin{proof}
\emph{Choices.} Let $\eta$ be given by Proposition~\ref{ie:inp:split} for $\varepsilon$, and $\eta'=\min(\eta,\varepsilon)$. Since (A1)--(A5) and (R2) become weaker as the error grows, an $\eta'$-approximate plane family is $\eta$- and $\varepsilon$-approximate. Let $j_1,\rho_1$ be given by Proposition~\ref{ie:inp:raw} for $(X,\eta')$. Put $I_*=\mathcal I(\mathsf P,(X^\vee_F(d_s))_{s\in\mathsf P};\infty)$ and
\[
 B=\|I_*\|+\varepsilon+\lambda\|x_0\|>0 .
\]
Proposition~\ref{ie:inp:refine} for $(X,\varepsilon/B,j_1,\rho_1)$ gives $\rho\ge\rho_1$, $j,j'\ge j_1$, $\theta'$ and a weak map $D_1$ with
\begin{equation}\label{ie:eq:refine}
 \operatorname{dist}\bigl(E^+_{j',0,\rho}(X),D_{1*}E^-_{j,\theta',\rho}(X)\bigr)\le\varepsilon/B ,
\end{equation}
fixing every point split by $(x_0,x'_0)$. Proposition~\ref{ie:inp:raw} for $(j',\rho,0)$ gives an $\eta'$-approximate plane family $U_0$ for $X$ with (R0), (R1), (R3), and for $(j,\rho,\theta')$ an $\eta'$-approximate plane family $W$ for $X^\vee$ with (R0), (R4). By (R0),
\[
 \sigma_{U_0}=E^+_{j',0,\rho}(X),\qquad \pi\cdot\sigma_W=E^-_{j,\theta',\rho}(X).
\]

Proposition~\ref{ie:inp:split} for $U_0$ gives an $\varepsilon$-approximate plane family $U$ for $X$ with (R3) and a weak map $D$ with $\sigma_U=D_*\sigma_{U_0}$, fixing every point split by all $(g^k_0,g'^k_0)$, such that every $G_k$ is $\varepsilon$-balanced for $U$. $W$ is $\varepsilon$-approximate.

\emph{The test point.} Put $u=\pi\cdot u_W$. By (R4) for $G=G_k$ ($X$ is split by $G_k$), $u$ is split by $(g^k_0,g'^k_0)$ for every $k$, in particular by $(x_0,x'_0)=(g^{k_0}_0,g'^{k_0}_0)$; so $D_*u=u$ and $D_{1*}u=u$.

The action of $\pi$ is an isometry fixing $0$ (Lemma~\ref{rp:lem:inner}(6)), so $\|u\|=\|u_W\|$. By Definition~\ref{aq:def:approx} and the remark after it, $u_W=b_W\boxplus\lambda\cdot x_0$ (the point of $X^\vee$ at $e^*_0$ is $x_0$, Lemma~\ref{ty:lem:dual}(1)).

By Lemma~\ref{tu:lem:center}(4) for the points $W(e_n)$ (remark after Lemma~\ref{tu:lem:center}),
\[
 \|b_W\|^2=\|W(e_0)\|^2-R^2\le\|W(e_0)\|^2,
\]
and by (A2) for $W$, $\|W(e_0)\|\le\|I_*\|+\varepsilon$. By ($\Phi$2) with $0\boxplus0=0$ and $\|\lambda\cdot x_0\|=\lambda\|x_0\|$,
\[
 \|u\|=\|b_W\boxplus\lambda\cdot x_0\|\le\|b_W\|+\lambda\|x_0\|\le B .
\]

\emph{The inequality.} By Lemma~\ref{rp:lem:inner}(6), \eqref{ie:eq:Dpair} for $D_1$ and $D_{1*}u=u$, Lemma~\ref{j3:lem:quad} (second inequality, for $\mathfrak L$) with \eqref{ie:eq:refine}, \eqref{ie:eq:Dpair} for $D$ and $D_*u=u$:
\[
\begin{aligned}
 \langle\sigma_W,u_W\rangle&=\langle\pi\cdot\sigma_W,u\rangle=\bigl\langle E^-_{j,\theta',\rho}(X),u\bigr\rangle\le\bigl\langle D_{1*}E^-_{j,\theta',\rho}(X),u\bigr\rangle\\
 &\le\bigl\langle E^+_{j',0,\rho}(X),u\bigr\rangle+\|u\|\,\frac{\varepsilon}{B}\le\langle\sigma_{U_0},u\rangle+\varepsilon\le\langle D_*\sigma_{U_0},u\rangle+\varepsilon=\langle\sigma_U,\pi\cdot u_W\rangle+\varepsilon .
\end{aligned}\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ar:inp:fam}]
Apply Proposition~\ref{ie:prop:cut} to $(\mathcal N,I,(Y_k),k_0,\varepsilon)$. Condition (R3) for $U$ is the invariant test for $Y$ with error $0$ (Definition~\ref{ar:def:test}), which implies the test with error $\varepsilon$ as $\varepsilon\|n\|\ge0$; the remaining assertions are those of Proposition~\ref{ie:prop:cut}.
\end{proof}

\subsection{Weighted evaluation on the bundle lattice}\label{iw:sss:wev}
We prove the assertion of Proposition~\ref{ie:inp:wev} of \S\ref{ie:sss:inc}. An integral grading $c=(z,z')$ of range $R$ decomposes $W$ into the bands $W_m=z_{\ge m}\cap z'_{\ge-m}$ (Lemma~\ref{iw:lem:bands}, from the cells of an opposite pair, Proposition~\ref{op:prop:cells}). The finite weighted evaluations of Definition~\ref{ie:def:wev} do not depend on the chart, the order of the jet space or the range, and have the value of the system as length (Lemma~\ref{iw:lem:fin}); they are compatible with the Frobenius descent (Lemma~\ref{iw:lem:frob}, from Lemma~\ref{j4:lem:down}).

By Lemma~\ref{j4:lem:same} they define a monotone map on $\mathfrak A_{\mathrm{rep}}$ preserving length, which extends by density (Lemma~\ref{j4:lem:dA}) and completeness of $(\mathfrak L,\mathrm d)$ (proof of Lemma~\ref{rp:lem:densecomplete}(2)). We use the notation of \S\S\ref{j2:sss:alat}--\ref{j4:sss:lat} and of \S\ref{ie:sss:inc}: $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $K=\overline\F_p$ with lattice $\mathfrak L$ and normalized length $\lambda$, $\mathfrak A=\mathfrak A(\mathcal M)$, $\mathfrak A_n$ and $\mathfrak A_{\mathrm{rep}}$ are as in \S\ref{j4:sss:lat}, $[q]=\{0,\dots,q-1\}$, $\pi_k:W^{[q]}\to W$ is the $k$-th coordinate, and $(\vartheta\cdot y)_{\ge a}=y_{\ge a/\vartheta}$ for a point $y$ and $\vartheta>0$. For an integral grading $c=(z,z')$ of range $R$ and $i,j\in\N$ put
\[
 A^{(j)}_i=z_{\ge R-i+[i<j]}\in\mathfrak L,\qquad i\le i'\Longrightarrow A^{(j)}_i\subseteq A^{(j)}_{i'} ,
\]
as $R-i+[i<j]$ is nonincreasing in $i$. In Definition~\ref{ie:def:wev}, $Q_j=\bigl(\pi_j(J\cap\prod_{i\le2R}A^{(j)}_i)+z_{\ge R-j+1}\bigr)\cap z'_{\ge j-R}$ with $J=J_{2R+1}(\mathfrak b,t)$.

\begin{lemma}[Bands of an integral grading]\label{iw:lem:bands}
Let $c=(z,z')$ be an integral grading of range $R$ and $W_m=z_{\ge m}\cap z'_{\ge-m}$ $(m\in\Z)$. Then $(W_m)_{|m|\le R}$ is a decomposition of $W$ (\S\ref{gm:sss:sat}, before Lemma~\ref{gm:lem:graded}), and for $a,b\in\R$
\[
 z_{\ge a}=\sum_{\lceil a\rceil\le m\le R}W_m,\qquad z'_{\ge b}=\sum_{-R\le m\le-\lceil b\rceil}W_m,\qquad z_{\ge a}\cap z'_{\ge b}=\sum_{\lceil a\rceil\le m\le-\lceil b\rceil,\ |m|\le R}W_m
\]
(empty sums are $0$). In particular $z'$ is $R$-integral, $W_m=0$ for $|m|>R$, and for $|m|\le R$: $z_{\ge m}=z_{\ge m+1}+W_m$, $z_{\ge m+1}\cap W_m=0$ and $z_{\ge m}\cap z'_{\ge1-m}=0$.
\end{lemma}

\begin{proof}
Let $C$ be the map of Proposition~\ref{op:prop:cells} for the opposite pair $(z,z')$: $C$ preserves $\cap$ and sends $\cup$ to $+$, $\lambda(C(E))=\operatorname{law}(z)(E)$, $C([a,\infty))=z_{\ge a}$, $C((-\infty,-b])=z'_{\ge b}$ and $C(\{m\})=W_m$. As $z$ is $R$-integral, $a\mapsto\lambda(z_{\ge a})$ is constant on each $(m-1,m]$ $(m\in\Z)$, equal to $1$ for $a\le-R$ and to $0$ for $a>R$; so $\operatorname{law}(z)$ is concentrated on $Z_R=\Z\cap[-R,R]$.

For a Borel set $E$ with $E\cap Z_R=\varnothing$, $\lambda(C(E))=0$, so $C(E)=0$ by Lemma~\ref{c0:lem:lambda}(3). Hence for every Borel $E$
\[
 C(E)=C(E\cap Z_R)+C(E\smallsetminus Z_R)=\sum_{m\in E\cap Z_R}W_m .
\]
For $E=\R$: $\sum_{|m|\le R}W_m=W$. For $|m|\le R$: $W_m\cap\sum_{m'\ne m,|m'|\le R}W_{m'}=C(\{m\}\cap(Z_R\smallsetminus\{m\}))=C(\varnothing)=0$. The three identities are the cases $E=[a,\infty)$, $E=(-\infty,-b]$ and $E=[a,\infty)\cap(-\infty,-b]$, as $\Z\cap[a,\infty)=\Z\cap[\lceil a\rceil,\infty)$ and $\Z\cap(-\infty,-b]=\Z\cap(-\infty,-\lceil b\rceil]$. The last assertions are special cases.
\end{proof}

\begin{lemma}[Finite weighted evaluations]\label{iw:lem:fin}
Let $\mathfrak b,\mathfrak b'$ be graded systems, $t\in\mathbb P^1(K)$ with a chart, $c=(z,z')$ an integral grading of range $R$, $Q_j$ $(0\le j\le2R)$ as in Definition~\ref{ie:def:wev} and $W_m$ as in Lemma~\ref{iw:lem:bands}.
\begin{enumerate}
\item For every $q\ge2R+1$,
\[
 Q_j=\bigl(\pi_j(J_q(\mathfrak b,t)\cap\prod_{i<q}A^{(j)}_i)+z_{\ge R-j+1}\bigr)\cap z'_{\ge j-R}.
\]
\item $Q_j$ and $E_{t,c}(\mathfrak b)$ do not depend on the chart at $t$.
\item $Q_j\subseteq W_{R-j}$ and
\[
 \lambda(E_{t,c}(\mathfrak b))=\sum_{j=0}^{2R}\lambda(Q_j)=\operatorname{val}(\mathfrak b).
\]
\item $E_{t,c}(\mathfrak b)$ is unchanged if $c$ is regarded as an integral grading of range $R+1$ (hence of any range $R'\ge R$).
\item $J_{2R+1}(\mathfrak b,t)\subseteq J_{2R+1}(\mathfrak b',t) \Longrightarrow E_{t,c}(\mathfrak b)\subseteq E_{t,c}(\mathfrak b')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\varpi:W^{[q]}\to W^{[2R+1]}$ be the truncation and $X=\prod_{i\le2R}A^{(j)}_i$. For $i\ge2R+1>j$, $R-i+[i<j]\le-R-1$, so $A^{(j)}_i=W$ and $\prod_{i<q}A^{(j)}_i=\varpi^{-1}X$. By Lemma~\ref{j3:lem:jet}(1), $\varpi J_q=J_{2R+1}$, so $\varpi(J_q\cap\varpi^{-1}X)=J_{2R+1}\cap X$; and $\pi_j=\pi_j\varpi$ for $j\le2R$.

(2) Let $(\ell',m')$ be a second chart with expansion $\tau'$, $q=2R+1$, $X=\prod_{i<q}A^{(j)}_i$, $Z=z_{\ge R-j+1}$. By the proof of Lemma~\ref{j3:lem:phi}(1), $\tau'_{<q}=T_n\tau_{<q}$ on $P_n$ with $T_n$ lower triangular with nonzero diagonal, and $T_nX=X$, $T_n^{-1}X=X$. For $U\in\mathcal D([q])$ and such $T$: $TU\cap X=T(U\cap T^{-1}X)=T(U\cap X)$, and for $v\in U\cap X$
\[
 \pi_j(Tv)=T_{jj}v_j+\sum_{i<j}T_{ji}v_i,\qquad v_i\in A^{(j)}_i\subseteq A^{(j)}_{j-1}=z_{\ge R-j+2}\subseteq Z\quad(i<j),
\]
so $\pi_j(TU\cap X)+Z\subseteq\pi_j(U\cap X)+Z$; with $T^{-1}$ in place of $T$ and $TU$ in place of $U$ the reverse inclusion holds. Put $U_e=\tau_{<q}(\mathfrak b_e)$, $U'_e=T_{e-1}U_e=\tau'_{<q}(\mathfrak b_e)$; both increase in $e$ (\S\ref{j3:sss:jets}). By Lemma~\ref{j2:lem:chain}(1), (2) (for $\cap X$, the matrix $\pi_j$ and $+Z$),
\[
 \pi_j(J\cap X)+Z=\bigvee_{e\ge1}\bigl(\pi_j(U_e\cap X)+Z\bigr)=\bigvee_{e\ge1}\bigl(\pi_j(U'_e\cap X)+Z\bigr)=\pi_j(J'\cap X)+Z
\]
for the jet spaces $J$, $J'$ of order $q$ in the two charts. Intersect with $z'_{\ge j-R}$.

(3) Let $q=2R+1$, $J=J_q(\mathfrak b,t)$, and for $0\le j\le q$ put $V_j=J\cap\prod_{i<q}A^{(j)}_i$. As $A^{(j+1)}_i=A^{(j)}_i$ for $i\ne j$ and $A^{(j+1)}_j=z_{\ge R-j+1}=:Z_j\subseteq A^{(j)}_j$, $V_{j+1}=V_j\cap\pi_j^{-1}Z_j$ $(j<q)$. Let $Y_j=\pi_jV_j+Z_j$, so $Q_j=Y_j\cap z'_{\ge j-R}$ for $j\le2R$. By Lemma~\ref{rp:lem:linalg}(1),
\[
 \lambda(V_j)-\lambda(V_{j+1})=\lambda(Y_j)-\lambda(Z_j).
\]
Now $Z_j\subseteq Y_j\subseteq z_{\ge R-j}=Z_j+W_{R-j}$ and $Z_j\cap W_{R-j}=0$ (Lemma~\ref{iw:lem:bands}, $|R-j|\le R$), and
\[
 Y_j\cap W_{R-j}=Y_j\cap z_{\ge R-j}\cap z'_{\ge j-R}=Q_j.
\]
By the modular law and modularity of $\lambda$,
\[
 Y_j=Z_j+Q_j,\qquad \lambda(Y_j)=\lambda(Z_j)+\lambda(Q_j)\ \Longrightarrow\ \lambda(Q_j)=\lambda(V_j)-\lambda(V_{j+1}),\qquad Q_j\subseteq W_{R-j}.
\]
Put $S_k=\sum_{j<k}Q_j\subseteq\sum_{m>R-k}W_m$; then
\[
 S_k\cap Q_k\subseteq\bigl(\sum_{m\ne R-k}W_m\bigr)\cap W_{R-k}=0,
\]
so $\lambda(S_{k+1})=\lambda(S_k)+\lambda(Q_k)$, and
\[
 \lambda(E_{t,c}(\mathfrak b))=\sum_{j\le2R}\lambda(Q_j)=\lambda(V_0)-\lambda(V_q)=\varphi_q\bigl((z_{\ge R-i})_{i<q}\bigr)-\varphi_q\bigl((z_{\ge R+1-i})_{i<q}\bigr).
\]
If $R=0$: $V_0=J_1$, $V_1=J_1\cap z_{\ge1}=0$, and $\lambda(J_1)=\operatorname{val}(\mathfrak b)$ (Lemma~\ref{j3:lem:jet}(2)). If $R\ge1$: $z_{\ge-R}=W$, so Lemma~\ref{j3:lem:phi}(2) (order $2R$, $n=1$) gives $\varphi_q((z_{\ge R-i})_{i<q})=\varphi_{2R}((z_{\ge R-i})_{i<2R})+\operatorname{val}(\mathfrak b)$; and $z_{\ge R+1}=0$, so Lemma~\ref{j3:lem:phi}(3) (order $2R$) gives
\[
 \varphi_q((z_{\ge R+1-i})_{i<q})=\varphi_{2R}((z_{\ge R-i})_{i<2R}).
\]
In both cases the difference is $\operatorname{val}(\mathfrak b)$.

(4) Let $Q'_k$ $(0\le k\le2R+2)$ be formed for the range $R+1$, with $J'=J_{2R+3}(\mathfrak b,t)$ and the thresholds $R+1-i+[i<k]$. By (3) for the range $R+1$, $Q'_k\subseteq W_{R+1-k}$, and $W_{\pm(R+1)}=0$ (Lemma~\ref{iw:lem:bands}); so $Q'_0=Q'_{2R+2}=0$. Let $1\le k\le2R+1$. The threshold at $i=0$ is $R+2$, and $z_{\ge R+2}=0$; with $E_1=\{v:v_0=0\}$ and $J'\cap E_1=\iota_1J_{2R+2}(\mathfrak b,t)$ (Lemma~\ref{j3:lem:jet}(1)),
\[
 J'\cap\prod_{i<2R+3}z_{\ge R+1-i+[i<k]}=\iota_1\Bigl(J_{2R+2}(\mathfrak b,t)\cap\prod_{i<2R+2}A^{(k-1)}_i\Bigr),\qquad \pi_k\iota_1=\pi_{k-1},
\]
and $z_{\ge R+1-k+1}=z_{\ge R-(k-1)+1}$, $z'_{\ge k-R-1}=z'_{\ge(k-1)-R}$. By (1) with $q=2R+2$, $Q'_k=Q_{k-1}$. Hence $\sum_kQ'_k=\sum_jQ_j$.

(5) Each $Q_j$ is monotone in $J_{2R+1}(\mathfrak b,t)$.
\end{proof}

\begin{lemma}[Frobenius consistency]\label{iw:lem:frob}
Let $\mathfrak b$ be a graded system, $t\in\mathbb P^1(K)$, $s=\operatorname{Fr}^{-1}(t)$, $\mathfrak b^\downarrow$ the Frobenius descent of Lemma~\ref{j2:lem:pull} and $c=(z,z')$ an integral grading of range $R$. Then
\[
 E_{s,p\cdot c}(\mathfrak b^\downarrow)=E_{t,c}(\mathfrak b).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{iw:lem:fin}(2) we use a chart $(\ell,m)$ at $s$ and the chart $(\ell',m')$ at $t$ of Lemma~\ref{j4:lem:down}. Let $q=2R+1$, $J=J_q(\mathfrak b,t)$; $p\cdot c$ has range $pR$, and $pq\ge2pR+1$. Let $Q'_{j'}$ $(0\le j'\le2pR)$ be the spaces of Definition~\ref{ie:def:wev} for $(\mathfrak b^\downarrow,s,p\cdot c)$; by Lemma~\ref{iw:lem:fin}(1) we form them with $J_{pq}(\mathfrak b^\downarrow,s)=\sigma(J^{[p]})$ (Lemma~\ref{j4:lem:down}(1)).

Write $j'=pi_0+r_0$ and $k=pi+r$ with $0\le r,r_0<p$, $i<q$; then $[k<j']=[i<i_0]$ if $r=r_0$. The thresholds for $p\cdot c$ are $(p\cdot z)_{\ge pR-k+[k<j']}=z_{\ge(pR-k+[k<j'])/p}$. For $i\in\Z$ and integers $\varepsilon,\varepsilon'$ with $-p<\varepsilon\le1$ and $0\le\varepsilon'<p$, the $R$-integrality of $z$ and $z'$ (Lemma~\ref{iw:lem:bands}) and $\lceil\varepsilon/p\rceil=[\varepsilon=1]$, $\lceil\varepsilon'/p\rceil=[\varepsilon'>0]$ give
\[
 z_{\ge(p(R-i)+\varepsilon)/p}=z_{\ge R-i+[\varepsilon=1]},\qquad z'_{\ge(p(i-R)+\varepsilon')/p}=z'_{\ge i-R+[\varepsilon'>0]} .
\]
Hence, with $B_r=\prod_{i<q}(p\cdot z)_{\ge pR-(pi+r)+[pi+r<j']}$: $B_{r_0}=\prod_{i<q}z_{\ge R-i+[r_0=0][i<i_0]}$ ($\varepsilon=[i<i_0]-r_0$); $(p\cdot z)_{\ge pR-j'+1}=z_{\ge R-i_0+[r_0=0]}$ ($\varepsilon=1-r_0$); and $(p\cdot z')_{\ge j'-pR}=z'_{\ge i_0-R+[r_0>0]}$ ($\varepsilon'=r_0$). As $\sigma^{-1}(\prod_{k<pq}A_k)=\prod_{r<p}\prod_{i<q}A_{pi+r}$ (proof of Lemma~\ref{j4:lem:down}(2)) and $\pi_{j'}\sigma((v_r)_r)=\pi_{i_0}v_{r_0}$,
\[
 \pi_{j'}\Bigl(\sigma(J^{[p]})\cap\prod_{k<pq}(p\cdot z)_{\ge pR-k+[k<j']}\Bigr)=\pi_{j'}\sigma\Bigl(\prod_{r<p}(J\cap B_r)\Bigr)=\pi_{i_0}(J\cap B_{r_0}).
\]
If $r_0=0$, then $i_0\le2R$ and
\[
 Q'_{pi_0}=\bigl(\pi_{i_0}(J\cap\prod_{i<q}A^{(i_0)}_i)+z_{\ge R-i_0+1}\bigr)\cap z'_{\ge i_0-R}=Q_{i_0}.
\]
If $r_0>0$, then $\pi_{i_0}(J\cap B_{r_0})\subseteq z_{\ge R-i_0}$, so $Q'_{j'}\subseteq z_{\ge R-i_0}\cap z'_{\ge1-(R-i_0)}=0$ (Lemma~\ref{iw:lem:bands}). Every $i_0\le2R$ occurs as $j'=pi_0\le2pR$, so
\[
 E_{s,p\cdot c}(\mathfrak b^\downarrow)=\sum_{i_0\le2R}Q_{i_0}=E_{t,c}(\mathfrak b).
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ie:inp:wev}]
Let $R\in\N$ be such that $c$ is an integral grading of range $R$. For $n\ge j$ and a graded system $\mathfrak b$ put $e_n(\mathfrak b)=E_{\operatorname{Fr}^{-n}(s),p^{n-j}\cdot c}(\mathfrak b)$; here $p^{n-j}\cdot c$ has range $p^{n-j}R$, and $p\cdot(p^{n-j}\cdot c)=p^{n+1-j}\cdot c$ as $(p\cdot(p^a\cdot z))_{\ge b}=z_{\ge b/p^{a+1}}$.

\emph{Step 1: descent.} Lemma~\ref{iw:lem:frob} for $t=\operatorname{Fr}^{-n}(s)$ and $p^{n-j}\cdot c$ gives $e_{n+1}(\mathfrak b^\downarrow)=e_n(\mathfrak b)$; by induction $e_{n+k}(\mathfrak b^{\downarrow k})=e_n(\mathfrak b)$ for the $k$-fold descent $\mathfrak b^{\downarrow k}$, which is regular if $\mathfrak b$ is, with $(\mathfrak b^{\downarrow k})^{[n+k]}=\mathfrak b^{[n]}$ (Lemma~\ref{j2:lem:A1}(1)).

\emph{Step 2: a map on $\mathfrak A_{\mathrm{rep}}$.} Let $x=\mathfrak a^{[n]}\le y=\mathfrak b^{[n']}$ in $\mathfrak A_{\mathrm{rep}}$ with $\mathfrak a,\mathfrak b$ regular and $n,n'\ge j$ (every element of $\mathfrak A_{\mathrm{rep}}$ has such a form, as $\mathfrak A_n\subseteq\mathfrak A_{n+1}$). Let
\[
 N=\max(n,n'),\qquad \mathfrak a'=\mathfrak a^{\downarrow(N-n)},\qquad \mathfrak b'=\mathfrak b^{\downarrow(N-n')}.
\]

By Step~1,
\[
 e_N(\mathfrak a')=e_n(\mathfrak a),\qquad e_N(\mathfrak b')=e_{n'}(\mathfrak b),\qquad \mathfrak a'^{[N]}=x\le y=\mathfrak b'^{[N]}.
\]
By Lemma~\ref{j4:lem:same}(1), $J_q(\mathfrak a',t)\subseteq J_q(\mathfrak b',t)$ for all $t,q$, and Lemma~\ref{iw:lem:fin}(5) gives
\[
 e_n(\mathfrak a)=e_N(\mathfrak a')\subseteq e_N(\mathfrak b')=e_{n'}(\mathfrak b).
\]
For $x=y$ this holds in both directions; so $F_0(x)=e_n(\mathfrak a)$ $(x=\mathfrak a^{[n]},\ n\ge j)$ is well defined on $\mathfrak A_{\mathrm{rep}}$, and $F_0$ is monotone. By Lemma~\ref{iw:lem:fin}(3) and Lemma~\ref{j2:lem:A1}(1),
\[
 \lambda(F_0(x))=\operatorname{val}(\mathfrak a)=\operatorname{val}(x).
\]
By definition $F_0(\mathfrak b^{[j+i]})=E_{\operatorname{Fr}^{-j-i}(s),p^i\cdot c}(\mathfrak b)$.

\emph{Step 3: contraction.} $\mathfrak A_{\mathrm{rep}}$ is a sublattice of $\mathfrak A$ (\S\ref{j4:sss:lat}). For $u\le v$ in $\mathfrak A_{\mathrm{rep}}$, $\mathrm d(F_0(u),F_0(v))=\operatorname{val}(v)-\operatorname{val}(u)$. For $x,y\in\mathfrak A_{\mathrm{rep}}$, by Lemma~\ref{lem:symdist}(1) and Lemma~\ref{j4:lem:dA}(1),
\[
 \mathrm d(F_0(x),F_0(y))\le\mathrm d(F_0(x),F_0(x\wedge y))+\mathrm d(F_0(x\wedge y),F_0(y))=\operatorname{val}(x)+\operatorname{val}(y)-2\operatorname{val}(x\wedge y)=\mathrm d_{\mathfrak A}(x,y).
\]

\emph{Step 4: extension.} $(\mathfrak L,\mathrm d)$ is a complete metric space in which limits preserve inclusion (Lemma~\ref{lem:symdist}(1), (C2), and the proof of Lemma~\ref{rp:lem:densecomplete}(2), completeness of $\mathfrak L$), and $\mathfrak A_{\mathrm{rep}}$ is dense in $(\mathfrak A,\mathrm d_{\mathfrak A})$ (Lemma~\ref{j4:lem:dA}(2), (3)).

For $x\in\mathfrak A$ and $x_k\in\mathfrak A_{\mathrm{rep}}$ with $\mathrm d_{\mathfrak A}(x_k,x)\to0$, $(F_0(x_k))$ is a Cauchy sequence by Step~3; let $F(x)$ be its limit. By Step~3 it does not depend on $(x_k)$, $F=F_0$ on $\mathfrak A_{\mathrm{rep}}$, and $\mathrm d(F(x),F(y))\le\mathrm d_{\mathfrak A}(x,y)$.

As $|\lambda(A)-\lambda(B)|\le\mathrm d(A,B)$ and $|\operatorname{val}(x)-\operatorname{val}(y)|\le\mathrm d_{\mathfrak A}(x,y)$ (Lemma~\ref{j4:lem:dA}(1), $\operatorname{val}(x\wedge y)\le\min(\operatorname{val}(x),\operatorname{val}(y))$),
\[
 \lambda(F(x))=\lim_k\operatorname{val}(x_k)=\operatorname{val}(x).
\]

Let $x\le y$ in $\mathfrak A$ and $x_k\to x$, $y_k\to y$ in $\mathfrak A_{\mathrm{rep}}$. By Lemma~\ref{j4:lem:dA}(2),
\[
 \mathrm d_{\mathfrak A}(x_k\wedge y_k,x)=\mathrm d_{\mathfrak A}(x_k\wedge y_k,x\wedge y)\le\mathrm d_{\mathfrak A}(x_k,x)+\mathrm d_{\mathfrak A}(y_k,y)\to0,
\]
and $F_0(x_k\wedge y_k)\subseteq F_0(y_k)$; passing to the limit, $F(x)\subseteq F(y)$.

\emph{Step 5.} $F(W^\flat)\subseteq W$ and $\lambda(F(W^\flat))=\operatorname{val}(W^\flat)=1=\lambda(W)$ (Lemma~\ref{jt:lem:blat}(3)), so $F(W^\flat)=W$ by Lemma~\ref{c0:lem:lambda}(3). The identity on $\mathfrak b^{[j+i]}$ is Step~2.
\end{proof}

By Proposition~\ref{ie:inp:wev} and Lemma~\ref{ie:lem:wpt}(1), the map $F_{j,s,c}$ exists and is unique, and the weighted evaluations $E_{j,s,c}(\xi)$ of points $\xi\in\mathfrak B$ in Lemma~\ref{ie:lem:wpt}(2) are defined without further hypothesis. By Lemma~\ref{iw:lem:fin}(2), (4), the finite evaluations $E_{t,c}(\mathfrak b)$ of Definition~\ref{ie:def:wev} depend neither on the chart fixed at $t$ nor on the range at which $c$ is considered; in particular the statement does not depend on the choice of the charts $(\ell_t,m_t)$.


\subsection{Band gradings of approximate plane families and the other coordinate splittings}\label{ir:sss:raw}
We prove the assertion of Proposition~\ref{ie:inp:split} of \S\ref{ie:sss:inc}, and we reduce Proposition~\ref{ie:inp:raw} to the existence of approximate plane families for one system (Proposition~\ref{ir:inp:one}), proving the transport of the evaluation of the dual system (Proposition~\ref{ir:inp:transport}, from the uniqueness and naturality of rounded gradings, Lemma~\ref{ki:lem:round}, and the naturality of interpolating elements and weighted evaluations, Lemma~\ref{ki:lem:nat}) and condition (R4) (Lemma~\ref{ir:lem:R4}).

The weak map is a composition of the band gradings $C_\Gamma$ of Lemma~\ref{ua:lem:band} at fine sets of cuts for the pairs $(g^k_0,g'^k_0)$. We prove the calculus of comparison maps used below (Lemma~\ref{ir:lem:comp}), the properties of one band grading at an opposite pair (Lemma~\ref{ir:lem:band}), that one band grading at a pair fixed by the shifted action carries an approximate plane family to an approximate plane family with a controlled error and makes the deficit at its pair small (Lemma~\ref{ir:lem:onecut}), and the deficits at the indices one and two and at $(V_G,V'_G)$ for a family satisfying (R1) (Lemma~\ref{ir:lem:def}).

We use Definitions~\ref{mp:def:lh}, \ref{fr:def:comp}, \ref{tq:def:plane}, \ref{aq:def:approx} with \eqref{aq:eq:clip} and the remark after it, the shift $g\mapsto g^\varsigma$ of \S\ref{tq:sss:finite} (Lemma~\ref{tq:lem:shift}(1)), conditions (R1), (R3) of Proposition~\ref{ie:inp:raw}, Lemmas~\ref{rp:lem:monotone}, \ref{rp:lem:metric}(5), \ref{rp:lem:inner}, \ref{gm:lem:split}, \ref{td:lem:weak}, \ref{te:lem:split}, \ref{tf:lem:cross}, \ref{tf:lem:mid}, \ref{tn:lem:pair}, \ref{tn:lem:image}(1), \ref{tn:lem:S}(2), \ref{ua:lem:band}, Proposition~\ref{gm:prop:satproj}(3), \eqref{tf:eq:perm}, \eqref{tn:eq:mono} and the sets $\mathfrak G_m(b)$ with \eqref{ua:eq:fine}. Throughout, $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)$, $k=p+1$ and $\lambda_p=\frac k2$.

\emph{Deficits.} For an opposite pair $(n,n')$ of points of a filtered space and a point $y$ put
\begin{equation}\label{ir:eq:def}
 \Delta_{n,n'}(y)=-\langle y,n\rangle-\langle y,n'\rangle\ge0
\end{equation}
(Lemma~\ref{gm:lem:split}(2)); $\Delta_{n,n'}(y)=0$ if and only if $y$ is split by $(n,n')$. A system $Z$ is $\varepsilon$-balanced for a family $U$ satisfying (U1) if and only if $\Delta_{z_i,z'_i}(U(e_0))\le\varepsilon$ for $i=0,1,2$ (Definition~\ref{aq:def:approx}(2)).

\begin{lemma}[Comparison maps]\label{ir:lem:comp}
Let $D:\mathcal M\to\mathcal M'$ be a comparison map of filtered spaces over $K$ (Definition~\ref{fr:def:comp}), and $x,y$ points of $\mathcal M$.
\begin{enumerate}
\item $D(0)=0$, $\operatorname{law}(D_*x)=\operatorname{law}(x)$, $\|D_*x\|=\|x\|$, $D_*(\vartheta\cdot x)=\vartheta\cdot D_*x$ ($\vartheta\ge0$), $\operatorname{dist}(D_*x,D_*y)\le\operatorname{dist}(x,y)$ and $\langle x,y\rangle\le\langle D_*x,D_*y\rangle$.
\item If $\langle D_*x,D_*y\rangle=\langle x,y\rangle$, then $D_*(x\boxplus y)=D_*x\boxplus D_*y$.
\item $\operatorname{dist}\bigl(D_*(x\boxplus y),D_*x\boxplus D_*y\bigr)^2\le2\bigl(\langle D_*x,D_*y\rangle-\langle x,y\rangle\bigr)$.
\item For $N\subseteq\mathbb P^1(\F_p)$, points $u=(u_v)_{v\in N}$ and $s\in\mathbb P^1(K)$, $\|\mathcal I(N,u;s)\|\le\|\mathcal I(N,D_*u;s)\|$.
\item If $D':\mathcal M'\to\mathcal M''$ is a comparison map, then $D'\circ D=(D'_\iota\circ D_\iota)_\iota$ is a comparison map and $(D'\circ D)_*=D'_*\circ D_*$ on points.
\item Let $\mathcal M'=\mathcal M$ and let $(n,n')$ be an opposite pair with $D_*n=n$, $D_*n'=n'$. Then $\langle x,n\rangle\le\langle D_*x,n\rangle\le\langle x,n\rangle+\Delta_{n,n'}(x)$ and $\Delta_{n,n'}(D_*x)\le\Delta_{n,n'}(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A comparison map satisfies (V1)--(V3) of Definition~\ref{td:def:weak}; the proofs of Lemma~\ref{td:lem:weak}, \eqref{tn:eq:mono}, Lemma~\ref{tn:lem:pair}, Lemma~\ref{tn:lem:S} and Lemma~\ref{tn:lem:image}(1) use only (V1)--(V3). This gives (1) (with Lemma~\ref{rp:lem:monotone} for the scaling), (4) and (5).

(3) Put $a=D_*(x\boxplus y)$, $b=D_*x\boxplus D_*y$. By Lemma~\ref{rp:lem:inner}(3) and (1),
\[
 \|a\|^2=\|x\|^2+\|y\|^2+2\langle x,y\rangle,\qquad\|b\|^2=\|x\|^2+\|y\|^2+2\langle D_*x,D_*y\rangle .
\]
By Lemma~\ref{rp:lem:inner}(3), (1) for the pairs $(x\boxplus y,x)$, $(x\boxplus y,y)$, and Lemma~\ref{rp:lem:inner}(1),(3) again,
\[
 \langle a,b\rangle\ge\langle a,D_*x\rangle+\langle a,D_*y\rangle\ge\langle x\boxplus y,x\rangle+\langle x\boxplus y,y\rangle\ge\|x\|^2+\|y\|^2+2\langle x,y\rangle .
\]
By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(a,b)^2=\|a\|^2+\|b\|^2-2\langle a,b\rangle\le2\langle D_*x,D_*y\rangle-2\langle x,y\rangle$.

(2) If $\langle D_*x,D_*y\rangle=\langle x,y\rangle$, then (3) gives $\operatorname{dist}(a,b)=0$, so $a=b$ (Lemma~\ref{rp:lem:metric}(3)).

(6) By (1), $\langle x,n\rangle\le\langle D_*x,D_*n\rangle=\langle D_*x,n\rangle$ and $\langle x,n'\rangle\le\langle D_*x,n'\rangle$. By \eqref{ir:eq:def} for $D_*x$, $\langle D_*x,n\rangle\le-\langle D_*x,n'\rangle\le-\langle x,n'\rangle=\langle x,n\rangle+\Delta_{n,n'}(x)$. Adding the two lower bounds gives $\Delta_{n,n'}(D_*x)\le\Delta_{n,n'}(x)$.
\end{proof}

\emph{Band gradings at a pair.} Let $\mathcal M$ be a filtered space over $K$, $(b,b')$ an opposite pair of points, $m\in\N$ and $\Gamma\in\mathfrak G_m(b)$ (\S\ref{ua:sss:rgrade}; $\mathfrak G_m(b)\ne\varnothing$ and $|\Gamma|\ge2$). Let $C=C_\Gamma$ be the map of Lemma~\ref{ua:lem:band} for $(\mathcal M,b,b')$; we call it the \emph{band grading} at $(b,b')$ for $\Gamma$.

For a morphism $\psi:\mathcal M\to\mathcal M'$ preserving normalized length, $(\psi_*b,\psi_*b')$ is opposite (Lemma~\ref{gm:lem:split}(6)) and $A_{\psi_*b}=A_b$ ($\operatorname{law}(\psi_*b)=\operatorname{law}(b)$, Lemma~\ref{mp:lem:interp}(1)); so $\Gamma\subseteq\R\smallsetminus A_{\psi_*b}$, and the band grading $C^\psi=C_\Gamma$ of $(\mathcal M',\psi_*b,\psi_*b')$ is defined.

\begin{lemma}[One band grading]\label{ir:lem:band}
In this situation, for points $x$ of $\mathcal M$:
\begin{enumerate}
\item $C$ is a comparison map $\mathcal M\to\mathcal M$, and $C_*z=z$ for every point $z$ split by $(b,b')$.
\item $\Delta_{b,b'}(C_*x)\le2\varepsilon_m(b)\|x\|$.
\item If $\phi$ is an automorphism of $\mathcal M$ preserving normalized length with $\phi_*b=b$ and $\phi_*b'=b'$, then $C_*\phi_*x=\phi_*C_*x$.
\item If $\psi:\mathcal M\to\mathcal M'$ is a morphism preserving normalized length, then $\psi_*C_*x=C^\psi_*\psi_*x$.
\item If $\psi$ is as in (4) and $(n,n')$ is an opposite pair of $\mathcal M'$ such that $\psi_*y$ is split by $(n,n')$ for every point $y$ of $\mathcal M$, then $\langle\psi_*x,n\rangle\le\langle\psi_*C_*x,n\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $C$ is a comparison map by Lemma~\ref{ua:lem:band}(2). Every step of a point $z$ split by $(b,b')$ is split, so $C(z_{\ge a})=z_{\ge a}$ by Lemma~\ref{ua:lem:band}(3).

(2) Let $\beta=\beta_\Gamma$, $\beta'=\beta'_\Gamma$ and $y=C_*x$. By Lemma~\ref{ua:lem:band}(4), $\beta\boxplus\beta'=0$ and $y$ is split by $(\beta,\beta')$, so $\langle y,\beta\rangle+\langle y,\beta'\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). By Lemma~\ref{ua:lem:band}(5), \eqref{ua:eq:fine} and $\|y\|=\|x\|$ (Lemma~\ref{ir:lem:comp}(1)),
\[
 \Delta_{b,b'}(y)=-\langle y,b\rangle-\langle y,b'\rangle\le-\langle y,\beta\rangle-\langle y,\beta'\rangle+2\|y\|\operatorname{dist}(b,\beta_\Gamma)\le2\varepsilon_m(b)\|x\| .
\]

(3) $C(\phi S)=\phi\,C(S)$ for all $S$ by Lemma~\ref{ua:lem:band}(2); apply it to the steps $x_{\ge a}$.

(4) Write $U_k,U'_k,E_k,P_k$ for the objects of Lemma~\ref{ua:lem:band} formed for $(b,b')$ and $U^\psi_k,U'^\psi_k,E^\psi_k,P^\psi_k$ for those formed for $(\psi_*b,\psi_*b')$. By Definition~\ref{c0:def:filtered}(3), $\psi$ commutes with $+$, $\cap$ and preimages under the coordinate projections, and fixes $0$ and $W^\iota$; so $\psi(P^\iota)=\psi(P)^\iota$ for $P\in\mathfrak L$ (proof of Lemma~\ref{mp:lem:interp}(2)).

As $\psi(b_{\ge a})=(\psi_*b)_{\ge a}$ and $\psi(b'_{\ge a})=(\psi_*b')_{\ge a}$, we get $\psi(U^\iota_k)=(U^\psi_k)^\iota$, $\psi(U'^\iota_k)=(U'^\psi_k)^\iota$, $\psi(E^\iota_k)=(E^\psi_k)^\iota$, hence $\psi(P_k(S))=P^\psi_k(\psi S)$ and $\psi(C(S))=C^\psi(\psi S)$ for $S\in\mathcal D(\iota)$. For $S=x_{\ge a}$ this is (4).

(5) By hypothesis $\psi_*b$, $\psi_*b'$ are split by $(n,n')$; as $(\psi_*b,\psi_*b')$ is opposite, Lemma~\ref{te:lem:split}(2) shows that $n$ is split by $(\psi_*b,\psi_*b')$. By (1) for $C^\psi$, $C^\psi_*n=n$. By (4) and Lemma~\ref{ir:lem:comp}(1) for $C^\psi$,
\[
 \langle\psi_*x,n\rangle\le\langle C^\psi_*\psi_*x,C^\psi_*n\rangle=\langle\psi_*C_*x,n\rangle .\qedhere
\]
\end{proof}

\emph{Pairs fixed by the shifted action.} Let $X$ be a system on a $G_p$-space $\mathcal M$, $x_l=X_F(e_l)$, $x'_l=X_H(e^*_l)$, $a=\|x_0\|^2$, $I_X=\mathcal I(\mathsf P,(X_F(d_s))_{s\in\mathsf P};\infty)$, so $\|I_X\|^2=\mathcal M(X)$ \eqref{tq:eq:M}. For $\eta\ge0$ put
\begin{equation}\label{ir:eq:h}
 h_X(\eta)=\max\Bigl(3\eta,\ \eta+2k\sqrt{2\eta\,(p^2+p+1)}\,\|I_X\|\Bigr).
\end{equation}
For $g\in G_p$, $g^\varsigma e_0=e_0$ and $g^\varsigma(\varsigma V)=\varsigma V$, so $e^*_0\circ(g^\varsigma)^{-1}=e^*_0$; by (X1), $g^\varsigma\cdot Z_F(e_0)=Z_F(e_0)$ and $g^\varsigma\cdot Z_H(e^*_0)=Z_H(e^*_0)$ for every system $Z$ on $\mathcal M$.

\begin{lemma}[One band grading of an approximate plane family]\label{ir:lem:onecut}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $(b,b')$ an opposite pair of points of $\mathcal M$ with $g^\varsigma\cdot b=b$, $g^\varsigma\cdot b'=b'$ for all $g\in G_p$, such that $x_0,x'_0,x_1,x'_1$ are split by $(b,b')$. Let $m\in\N$, $\Gamma\in\mathfrak G_m(b)$, $C$ the band grading at $(b,b')$ for $\Gamma$, $\eta\ge0$, $U$ an $\eta$-approximate plane family for $X$, and $U^C(d)=C_*U(d)$ $(0\ne d\in V)$. Then:
\begin{enumerate}
\item $U^C$ is an $h_X(\eta)$-approximate plane family for $X$;
\item if $U$ satisfies (R3) of Proposition~\ref{ie:inp:raw}, so does $U^C$;
\item $\Delta_{b,b'}(U^C(e_0))\le2\varepsilon_m(b)\bigl(\|I_X\|+\eta\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $y=U(e_0)$. \emph{Fixed points of $C$.} Let $\sigma\in G_p$ be the transposition of $e_0,e_1$ of \eqref{te:eq:swap}. Then $\sigma^\varsigma$ fixes $e_0$, exchanges $e_1,e_2$ and fixes $e_l$ ($l\ge3$); by \eqref{tf:eq:perm}, $\sigma^\varsigma\cdot x_1=x_2$, $\sigma^\varsigma\cdot x'_1=x'_2$. The action of $\sigma^\varsigma$ fixes $b,b'$ and preserves splitting (Lemma~\ref{gm:lem:split}(6)); so $x_2,x'_2$ are split by $(b,b')$.

By Lemma~\ref{ir:lem:band}(1), $C_*$ fixes $x_i,x'_i$ ($i=0,1,2$), and $C_*(t\cdot x'_0)=t\cdot x'_0$ for $t\ge0$ (Lemma~\ref{ir:lem:comp}(1)). The pairs $(x_i,x'_i)$ are opposite (Lemma~\ref{tf:lem:cross}(1)).

\emph{The points $U(d_s)$.} For $s\in\F_p$ let $g_s\in G_p$ with $g_se_0=d_s$, $g_se_l=e_l$ ($l\ge1$), and let $g_\infty=\sigma$; so $g_se_0=d_s$ for $s\in\mathsf P$. By (U1), $U(d_s)=g_s^\varsigma\cdot y$, and $g_s^\varsigma$ fixes $x_0$, $x'_0$; as the action preserves pairings and norms,
\begin{equation}\label{ir:eq:ds}
 \Delta_{x_0,x'_0}(U(d_s))=\Delta_{x_0,x'_0}(y)\le\eta,\qquad\|U(d_s)\|=\|y\|\le\|I_X\|+\eta ,
\end{equation}
by (A5) and (A2) for $U$.

(1) \emph{(U1).} By (U1) for $U$ and Lemma~\ref{ir:lem:band}(3) for $\phi=g^\varsigma\cdot$,
\[
 g^\varsigma\cdot U^C(d)=C_*(g^\varsigma\cdot U(d))=U^C(gd),
\]
and $U^C(cd)=U^C(d)$.

\emph{(A1), (A2).} $\operatorname{law}(C_*y)=\operatorname{law}(y)$ (Lemma~\ref{ir:lem:comp}(1)); by \eqref{aq:eq:clip} the distance $\operatorname{dist}(w,w^{\langle A\rangle})$, the norm and the mean of a point $w$ depend only on $\operatorname{law}(w)$. So (A1), (A2) for $U^C$ with error $\eta\le h_X(\eta)$ are those for $U$.

\emph{(A5).} By Lemma~\ref{ir:lem:comp}(6) for the pairs $(x_i,x'_i)$, $\Delta_{x_i,x'_i}(C_*y)\le\Delta_{x_i,x'_i}(y)\le\eta$ for $i=0,1,2$.

\emph{(A3).} By Lemma~\ref{ir:lem:comp}(6) and (A5) for $U$, $\langle y,x_i\rangle\le\langle C_*y,x_i\rangle\le\langle y,x_i\rangle+\eta$ for $i=0,1$. With (A3) for $U$,
\[
 \bigl|\langle C_*y,x_0\rangle+\langle C_*y,x_1\rangle-ka\bigr|\le\bigl|\langle y,x_0\rangle+\langle y,x_1\rangle-ka\bigr|+2\eta\le3\eta .
\]

\emph{(A4).} Let $t=\frac pk\le1$, $w_s=U(d_s)\boxplus t\cdot x'_0$, $w^C_s=U^C(d_s)\boxplus t\cdot x'_0$, $T=\|\mathcal I(\mathsf P,(w_s)_s;\infty)\|$ and $T^C=\|\mathcal I(\mathsf P,(w^C_s)_s;\infty)\|$. By Lemma~\ref{ir:lem:comp}(3),(6), $C_*(t\cdot x'_0)=t\cdot x'_0$, Lemma~\ref{rp:lem:inner}(1) and \eqref{ir:eq:ds},
\[
 \operatorname{dist}\bigl(C_*w_s,w^C_s\bigr)^2\le2t\bigl(\langle C_*U(d_s),x'_0\rangle-\langle U(d_s),x'_0\rangle\bigr)\le2t\,\Delta_{x_0,x'_0}(U(d_s))\le2\eta .
\]
By Lemma~\ref{ir:lem:comp}(4), Proposition~\ref{gm:prop:satproj}(3) and the triangle inequality for $\|\cdot\|=\operatorname{dist}(\cdot,0)$,
\[
 T\le\bigl\|\mathcal I\bigl(\mathsf P,(C_*w_s)_s;\infty\bigr)\bigr\|\le T^C+\sum_{s\in\mathsf P}\operatorname{dist}\bigl(C_*w_s,w^C_s\bigr)\le T^C+u,\qquad u=k\sqrt{2\eta} .
\]
Put $L=(p^2+p+1)(\mathcal M(X)-pa)-\eta$; by (A4) for $U$, $L\le T^2$. We claim $L-2u\sqrt{L_+}\le(T^C)^2$, $L_+=\max(L,0)$. If $L\le0$ this is clear. If $L>0$ and $\sqrt L\le u$, the left side is $\le0$. \[
 \sqrt L>u \Longrightarrow T^C\ge T-u\ge\sqrt L-u>0,\quad (T^C)^2\ge L-2u\sqrt L+u^2.
\]
As $\sqrt{L_+}\le\sqrt{(p^2+p+1)\mathcal M(X)}=\sqrt{p^2+p+1}\,\|I_X\|$,
\[
 (p^2+p+1)\bigl(\mathcal M(X)-pa\bigr)\le(T^C)^2+\eta+2k\sqrt{2\eta(p^2+p+1)}\,\|I_X\|\le(T^C)^2+h_X(\eta) .
\]
So (A1)--(A5) hold for $U^C$ with error $h_X(\eta)$.

(2) Let $\varphi:\mathcal M\to\mathcal M'$ and $(n,n')$ be as in (R3). By (R3) for $U$ and Lemma~\ref{ir:lem:band}(5),
\[
 \sum_{s\in\mathsf P}\langle\varphi_*X_F(d_s),n\rangle\le\langle\varphi_*y,n\rangle\le\langle\varphi_*C_*y,n\rangle=\langle\varphi_*U^C(e_0),n\rangle .
\]

(3) By Lemma~\ref{ir:lem:band}(2) and (A2) for $U$, $\Delta_{b,b'}(C_*y)\le2\varepsilon_m(b)\|y\|\le2\varepsilon_m(b)(\|I_X\|+\eta)$.
\end{proof}

\begin{lemma}[Deficits of split systems]\label{ir:lem:def}
Let $X,G$ be systems on a $G_p$-space $\mathcal M$ such that $X$ is split by $G$ and $G$ is split by $X$, and let $H$ be a system such that $G$ and $X$ are split by $H$.
\begin{enumerate}
\item $(V_G,V'_G)$ and $(g_2,g'_2)$ are opposite pairs; $g_l,g'_l$ $(l\in\N)$, $V_G$ and $V'_G$ are split by $(h_0,h'_0)$; and $x_l,x'_l$ $(l\in\N)$ are split by $(g_0,g'_0)$.
\item For every point $w$, $\Delta_{g_1,g'_1}(w)\le\Delta_{g_0,g'_0}(w)+\Delta_{V_G,V'_G}(w)$.
\item If $U_0$ is a family satisfying (U1) and (R1) of Proposition~\ref{ie:inp:raw} for $X$, then
\[
 \Delta_{V_G,V'_G}(U_0(e_0))=\Delta_{g_2,g'_2}(U_0(e_0))=0.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $(V_G,V'_G)$ is opposite by Lemma~\ref{tf:lem:mid}(3) for $(X,Z)=(G,G)$ ($G$ is split by $G$, Lemma~\ref{te:lem:split}(1)), and $(g_2,g'_2)$ by Lemma~\ref{tf:lem:cross}(1). The points $g_l,g'_l$ ($l=0,1$) are split by $(h_0,h'_0)$, as $G$ is split by $H$.

For $l\ge2$ let $\pi$ be the transposition of $1$ and $l$; by \eqref{tf:eq:perm}, $g_\pi$ fixes $h_0,h'_0$ and maps $g_1,g'_1$ to $g_l,g'_l$, and it preserves splitting (Lemma~\ref{gm:lem:split}(6)); so $g_l,g'_l$ are split by $(h_0,h'_0)$.

By Lemma~\ref{gm:lem:split}(3), $V_G=g_0\boxplus g_1$ and $V'_G=g'_0\boxplus g'_1$ are split by $(h_0,h'_0)$. The last assertion is the case $(G,H)\to(X,G)$ of the second one.

(2) By Lemma~\ref{te:lem:split}(1), $g_1$ is split by $(g_0,g'_0)$ and $g'_1$ by $(g'_0,g_0)$. By Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4),
\[
 V_G\boxplus g'_0=(g_1\boxplus g_0)\boxplus g'_0=g_1,\qquad V'_G\boxplus g_0=(g'_1\boxplus g'_0)\boxplus g_0=g'_1 .
\]
By Lemma~\ref{rp:lem:inner}(3), $\langle w,g_1\rangle\ge\langle w,V_G\rangle+\langle w,g'_0\rangle$ and $\langle w,g'_1\rangle\ge\langle w,V'_G\rangle+\langle w,g_0\rangle$. Add and change signs.

(3) Let $(n,n')$ be an opposite pair such that $n,n'$ are split by $(x_0,x'_0)$ and $X_F(d_s)$ is split by $(n,n')$ for all $s\in\mathsf P$. By (R1) for $L=n$ and $L=n'$, and Lemma~\ref{gm:lem:split}(2),
\[
 -\Delta_{n,n'}(U_0(e_0))=\langle U_0(e_0),n\rangle+\langle U_0(e_0),n'\rangle\ge\sum_{s\in\mathsf P}\bigl(\langle X_F(d_s),n\rangle+\langle X_F(d_s),n'\rangle\bigr)=0 ,
\]
so $\Delta_{n,n'}(U_0(e_0))=0$ by \eqref{ir:eq:def}. We verify the hypotheses for the two pairs.

$(n,n')=(V_G,V'_G)$. By (1) for $(G,H)\to(G,X)$, $V_G,V'_G$ are split by $(x_0,x'_0)$. Lemma~\ref{tf:lem:mid}(3),(4) for $(X,Z)\to(G,X)$ give that $X^\circ(s)$ and $V_X$ are split by $(V_G,V'_G)$ and $X_F(d_s)=X^\circ(s)\boxplus\frac12\cdot V_X$; by Lemma~\ref{gm:lem:split}(3), $X_F(d_s)$ is split by $(V_G,V'_G)$.

$(n,n')=(g_2,g'_2)$. By (1) for $(G,H)\to(G,X)$, $g_2,g'_2$ are split by $(x_0,x'_0)$, and by the last assertion of (1), $x_l$ is split by $(g_0,g'_0)$ for all $l$. Let $\pi$ be the transposition of $0$ and $2$; $g_\pi$ maps $(g_0,g'_0)$ to $(g_2,g'_2)$, $x_2$ to $x_0$ and fixes $x_1$; so $x_0$ and $x_1=X_F(d_\infty)$ are split by $(g_2,g'_2)$.

For $s\in\F_p$ let $h\in G_p$ with $he_0=d_s$, $he_l=e_l$ ($l\ge1$). Then $he_2=e_2$ and $e^*_2\circ h^{-1}=e^*_2$, so $h\cdot g_2=g_2$, $h\cdot g'_2=g'_2$ by (X1), and $X_F(d_s)=h\cdot x_0$ is split by $(g_2,g'_2)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ie:inp:split}]
Let $\mathcal M$, $I$, $(G_k)_{k\in I}$, $k_0$, $X=G_{k_0}$ and $\varepsilon>0$ be as in Proposition~\ref{ie:inp:split}; $g^k_l=G_{k,F}(e_l)$, $g'^k_l=G_{k,H}(e^*_l)$. Write $I=\{k_1,\dots,k_r\}$ ($r\ge1$), $b_i=g^{k_i}_0$, $b'_i=g'^{k_i}_0$.

\emph{Choices.} Put $B=\|I_X\|+1$, $\eta_r=\varepsilon$ and, for $i=r,\dots,1$,
\[
 \eta_{i-1}=\min\Bigl(\frac{\eta_i}3,\ \frac{\eta_i^2}{32k^2(p^2+p+1)B^2}\Bigr).
\]
Then $h_X(\eta_{i-1})\le\eta_i$: $3\eta_{i-1}\le\eta_i$, and
\[
 2\eta_{i-1}(p^2+p+1)\le\frac{\eta_i^2}{16k^2B^2}\ \Longrightarrow\ 2k\sqrt{2\eta_{i-1}(p^2+p+1)}\,\|I_X\|\le\frac{\eta_i\|I_X\|}{2B}\le\frac{\eta_i}2 ,
\]
so $\eta_{i-1}+2k\sqrt{2\eta_{i-1}(p^2+p+1)}\,\|I_X\|\le\frac{\eta_i}3+\frac{\eta_i}2$. Also $0<\eta_0\le\dots\le\eta_r=\varepsilon$. Put $\eta=\eta_0$. By \eqref{ua:eq:fine} choose $m_i\in\N$ with $2\varepsilon_{m_i}(b_i)(\|I_X\|+\varepsilon)\le\varepsilon$ and $\Gamma_i\in\mathfrak G_{m_i}(b_i)$, and let $C_i$ be the band grading at $(b_i,b'_i)$ for $\Gamma_i$.

\emph{Hypotheses of Lemma~\ref{ir:lem:onecut}.} By the remark before Lemma~\ref{ir:lem:onecut}, $g^\varsigma$ fixes $b_i$, $b'_i$ for all $g\in G_p$; $(b_i,b'_i)$ is opposite by (X3); $x_0,x'_0,x_1,x'_1$ are split by $(b_i,b'_i)$, as $X$ is split by $G_{k_i}$.

\emph{The families.} Let $U_0$ be an $\eta$-approximate plane family for $X$ with (R1) and (R3). Put $U_i=U_{i-1}^{C_i}$ ($1\le i\le r$), $U=U_r$ and $D=C_r\circ\dots\circ C_1$. By Lemma~\ref{ir:lem:onecut}(1),(2) and induction, $U_i$ is an $\eta_i$-approximate plane family for $X$ with (R3) ($h_X(\eta_{i-1})\le\eta_i$, and (A1)--(A5) become weaker as the error grows).

So $U$ is an $\varepsilon$-approximate plane family for $X$ with (R3). By Lemma~\ref{ir:lem:comp}(5), $D$ is a comparison map $\mathcal M\to\mathcal M$, i.e.\ a weak map in the sense of \S\ref{ie:sss:inc}, and $U(d)=D_*U_0(d)$. If a point $x$ is split by $(b_i,b'_i)$ for all $i$, then $C_{i*}x=x$ for all $i$ (Lemma~\ref{ir:lem:band}(1)), so $D_*x=x$.

\emph{Fixed pairs.} Let $k\in I$, $G=G_k$, $g_l=g^k_l$, $g'_l=g'^k_l$. By Lemma~\ref{ir:lem:def}(1) for $(X,G,H)=(X,G_k,G_{k_i})$, the points $V_G$, $V'_G$, $g_l$, $g'_l$ are split by every $(b_i,b'_i)$; so $D_*$ and every $C_{i*}$ fix them. Let $y_i=U_i(e_0)$, so $y_r=U(e_0)=D_*y_0$. By Lemma~\ref{ir:lem:comp}(6) and Lemma~\ref{ir:lem:def}(3),
\begin{equation}\label{ir:eq:VG}
 \Delta_{V_G,V'_G}(y_r)\le\Delta_{V_G,V'_G}(y_0)=0,\qquad\Delta_{g_2,g'_2}(y_r)\le\Delta_{g_2,g'_2}(y_0)=0,
\end{equation}
and $\Delta_{g_0,g'_0}(y_j)\le\Delta_{g_0,g'_0}(y_{j-1})$ for all $j$.

\emph{Balance.} Let $k=k_i$. By Lemma~\ref{ir:lem:onecut}(3) and the choice of $m_i$, $\Delta_{b_i,b'_i}(y_i)\le2\varepsilon_{m_i}(b_i)(\|I_X\|+\eta_{i-1})\le\varepsilon$; so
\[
 \Delta_{g_0,g'_0}(y_r)\le\Delta_{g_0,g'_0}(y_i)\le\varepsilon.
\]
By Lemma~\ref{ir:lem:def}(2) and \eqref{ir:eq:VG}, $\Delta_{g_1,g'_1}(y_r)\le\varepsilon+0$ and $\Delta_{g_2,g'_2}(y_r)\le0$. So $G_k$ is $\varepsilon$-balanced for $U$, for every $k\in I$.

\emph{The point $\sigma_U$.} Take $k=k_0$, so $G=X$, and $y=y_0$. By \eqref{ir:eq:VG} and Lemma~\ref{ir:lem:comp}(6) for the pairs $(V_X,V'_X)$ and $(V'_X,V_X)$,
\[
 \langle y,V'_X\rangle\le\langle D_*y,V'_X\rangle\le\langle y,V'_X\rangle+\Delta_{V_X,V'_X}(y)=\langle y,V'_X\rangle .
\]
With $D_*(\lambda_p\cdot V'_X)=\lambda_p\cdot V'_X$ and Lemma~\ref{rp:lem:inner}(1), $\langle D_*y,D_*(\lambda_p\cdot V'_X)\rangle=\langle y,\lambda_p\cdot V'_X\rangle$; by Lemma~\ref{ir:lem:comp}(2) and the remark after Definition~\ref{aq:def:approx},
\[
 D_*\sigma_{U_0}=D_*\bigl(y\boxplus\lambda_p\cdot V'_X\bigr)=D_*y\boxplus\lambda_p\cdot V'_X=U(e_0)\boxplus\lambda_p\cdot V'_X=\sigma_U .
\]
Hence $U$ and $D$ have the properties required in Proposition~\ref{ie:inp:split}, for every $\eta$-approximate plane family $U_0$ for $X$ with (R1) and (R3).
\end{proof}

\emph{Raw plane families.} We now reduce Proposition~\ref{ie:inp:raw} to the existence of approximate plane families for one system with the evaluation $E^+$ as $\sigma_U$ (Proposition~\ref{ir:inp:one}) using the transport of the evaluation of the dual system by $\pi$ (Proposition~\ref{ir:inp:transport}, proved below); condition (R4) is derived from (R1) for the family of the dual system (Lemma~\ref{ir:lem:R4}).

This reduction proves Proposition~\ref{ie:inp:raw}. We use the dual system $X^\vee$ on $\mathcal M^\tau$ and \eqref{ty:eq:tau} (Lemma~\ref{ty:lem:dual}), \eqref{ap:eq:pis}, the centers of Definition~\ref{tq:def:plane}(3) with the remark after Lemma~\ref{tu:lem:center}, and the evaluations $E^\pm_{j,\theta,\rho}$ of \S\ref{ie:sss:inc} (defined by Proposition~\ref{ie:inp:wev} and Lemma~\ref{ie:lem:wpt}). Let $\pi=g_{(0\,1)}$ be the element of \eqref{tf:eq:perm} for the transposition of $0$ and $1$.

\begin{proposition}[Approximate plane families of one system]\label{ir:inp:one}
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $\varepsilon>0$. There are $j_0,\rho_0\in\N$ such that for all $j\ge j_0$, $\rho\ge\rho_0$ and $\theta\in[0,1)$ there is an $\varepsilon$-approximate plane family $U$ for $X$ with $\sigma_U=E^+_{j,\theta,\rho}(X)$ satisfying (R1), (R2) and (R3) of Proposition~\ref{ie:inp:raw}.
\end{proposition}

\begin{proof}
Proved in \S\ref{ke:sss:inc}.
\end{proof}

\emph{Transport of the evaluation of the dual system.} We prove that $\pi$ carries $E^+_{j,\theta,\rho}(X^\vee)$ to $E^-_{j,\theta,\rho}(X)$ (Proposition~\ref{ir:inp:transport}). For an automorphism $g$ of a filtered space $\mathcal M$ preserving normalized length we write $g\cdot y$ for the point with $(g\cdot y)_{\ge a}=g(y_{\ge a})$, $g\cdot(z,z')=(g\cdot z,g\cdot z')$ for a pair of points, and $g_\natural$ for the maps of Proposition~\ref{j2:prop:ops}(3),(4) on $\mathfrak A(\mathcal M)$ and $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$; for $\gamma\in\mathrm{GL}_2(K)$, $x\cdot\gamma$ and $\xi\cdot\gamma$ are as in Proposition~\ref{j2:prop:ops}(1),(4).

As $g(W)=W$ and $g(0)=0$, $g\cdot$ commutes with $\vartheta\cdot$ ($\vartheta\ge0$), $\tau_\theta$ and $\varrho_r$, all defined by re-indexing steps, and $g\cdot\mathbb 1_S=\mathbb 1_{g(S)}$ $(S\in\mathfrak L)$; by Lemma~\ref{rp:lem:inner}(6) and Lemma~\ref{rp:lem:metric}(5), $g\cdot$ is an isometry commuting with $\boxplus$ and preserving pairings.

We use Lemma~\ref{ie:lem:wpt}(1) (uniqueness of $F_{j,s,c}$), Lemma~\ref{iw:lem:fin}(2), the proofs of Propositions~\ref{j2:prop:ops}(1),(3) and~\ref{j3:prop:Jsys}(5), Proposition~\ref{j2:prop:H}(3), (JT5) and (JT7) of Theorem~\ref{j4:thm:J}(6), Definition~\ref{j5:def:int} with Theorem~\ref{j5:thm:JT4}(2), and Lemma~\ref{im:lem:gsplit}.

\begin{lemma}[Rounded gradings]\label{ki:lem:round}
Let $n,n'$ be opposite points of a filtered space $\mathcal M$, $j,\rho\in\N$ and $\theta\in[0,1)$.
\begin{enumerate}
\item If $(z,z')$ is a rounded grading of $(n,n')$ at $(j,\theta,\rho)$ (Definition~\ref{ie:def:grad}(2)), then $z,z'$ are split by $(n,n')$, and $z'$ is the only point $y$ such that $z,y$ are opposite and $y$ is split by $(n,n')$. In particular $c_{j,\theta,\rho}(n,n')$ is the only rounded grading of $(n,n')$ at $(j,\theta,\rho)$.
\item If $g$ is an automorphism of $\mathcal M$ preserving normalized length, then $c_{j,\theta,\rho}(g\cdot n,g\cdot n')=g\cdot c_{j,\theta,\rho}(n,n')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{gm:lem:split}(3), $n,n'$ are split by $(n,n')$; Lemma~\ref{im:lem:gsplit} for $(u,u')=(n,n')$ gives that $z,z'$ are split by $(n,n')$. Let $y$ be opposite to $z$ and split by $(n,n')$. Every step of $y$ is split by $(n,n')$, hence by $(z,z')$; so $y$ is split by $(z,z')$, and by Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{rp:lem:inner}(2),
\[
 y=(y\boxplus z)\boxplus z'=(z\boxplus y)\boxplus z'=0\boxplus z'=z' .
\]
A rounded grading $(z,z')$ has the prescribed first component $z=\varrho_{\rho p^j}(\tau_\theta(p^j\cdot n))$, and $z'$ is then determined; so it equals $c_{j,\theta,\rho}(n,n')$.

(2) Let
\[
 (z,z')=c_{j,\theta,\rho}(n,n'),\qquad R=\rho p^j.
\]
Then $g\cdot z=\varrho_R(\tau_\theta(p^j\cdot(g\cdot n)))$, and $g\cdot z$ is $R$-integral. By Lemma~\ref{gm:lem:split}(6), $(g\cdot n,g\cdot n')$ and $(g\cdot z,g\cdot z')$ are opposite. Let $S\in\mathfrak L$ be split by $(g\cdot n,g\cdot n')$.

As $g^{-1}\cdot$ preserves pairings and $g^{-1}\cdot\mathbb 1_S=\mathbb 1_{g^{-1}(S)}$, $g^{-1}(S)$ is split by $(n,n')$, hence by $(z,z')$, and so $S$ is split by $(g\cdot z,g\cdot z')$. Thus $g\cdot(z,z')$ is a rounded grading of $(g\cdot n,g\cdot n')$ at $(j,\theta,\rho)$, and (1) gives the assertion.
\end{proof}

\begin{lemma}[Naturality of interpolating elements and weighted evaluations]\label{ki:lem:nat}
Let $\mathcal M$ be a filtered space over $K$, $\mathfrak A=\mathfrak A(\mathcal M)$, $\mathfrak B=\mathcal P(\mathfrak A)$, $g$ an automorphism of $\mathcal M$ preserving normalized length, $\gamma\in\mathrm{GL}_2(\F_p)$, $j\in\N$, $s\in\mathbb P^1(K)$, $c=(z,z')$ an integral grading of range $R$, and $u=(u_v)_{v\in\mathsf P}$ points of $\mathcal M$. Put $g\cdot u=(g\cdot u_v)_v$ and $u\circ\gamma=(u_{\gamma\cdot v})_v$.
\begin{enumerate}
\item $g\cdot c$ is an integral grading of range $R$, and $g\cdot E_{j,s,c}(\xi)=E_{j,s,g\cdot c}(g_\natural\xi)$ for $\xi\in\mathfrak B$.
\item $E_{j,s,c}(\xi\cdot\gamma)=E_{j,\gamma\cdot s,c}(\xi)$ for $\xi\in\mathfrak B$.
\item $g_\natural\mathfrak J(\mathsf P,u)=\mathfrak J(\mathsf P,g\cdot u)$ and $\mathfrak J(\mathsf P,u)\cdot\gamma=\mathfrak J(\mathsf P,u\circ\gamma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Transport of graded systems.} For a graded system $\mathfrak b$ let $g\mathfrak b=(g(\mathfrak b_e))_e$ and $\gamma^*\mathfrak b$ be as in the proofs of Proposition~\ref{j2:prop:ops}(3),(1). By these proofs, $g\mathfrak b$ and $\gamma^*\mathfrak b$ are graded systems with the value and the degree of $\mathfrak b$, so they are regular if $\mathfrak b$ is, and $(g\mathfrak b)(t)=g(\mathfrak b(t))$, $(\gamma^*\mathfrak b)(t)=\mathfrak b(\gamma\cdot t)$; moreover $\gamma^*((\gamma^{-1})^*\mathfrak b)=\mathfrak b$.

As $\gamma$ has entries in $\F_p$, $\operatorname{Fr}^{-f}(\gamma\cdot t)=\gamma\cdot\operatorname{Fr}^{-f}(t)$, so for regular $\mathfrak b$ and $f\in\N$
\begin{equation}\label{ki:eq:bf}
 g_\natural\bigl(\mathfrak b^{[f]}\bigr)=(g\mathfrak b)^{[f]},\qquad \mathfrak b^{[f]}\cdot\gamma^{-1}=\bigl((\gamma^{-1})^*\mathfrak b\bigr)^{[f]} .
\end{equation}
Let $t\in\mathbb P^1(K)$ and $c'=(z,z')$ an integral grading of range $R'$. By the proof of Proposition~\ref{j3:prop:Jsys}(5), $J_q(g\mathfrak b,t)=g(J_q(\mathfrak b,t))$ in a fixed chart, and $g$ commutes with $+$, $\cap$, images under matrices and products $\prod_iA_i$; with $g(z_{\ge b})=(g\cdot z)_{\ge b}$, Definition~\ref{ie:def:wev} gives
\begin{equation}\label{ki:eq:fin}
 E_{t,g\cdot c'}(g\mathfrak b)=g\bigl(E_{t,c'}(\mathfrak b)\bigr).
\end{equation}
Let $(\ell,m)$ be a chart at $\gamma\cdot t$; then $(\ell\circ\gamma,m\circ\gamma)$ is a chart at $t$, and $f=\sum_i\tau_i(f)\ell^im^{n-i}$ gives $f\circ\gamma=\sum_i\tau_i(f)(\ell\circ\gamma)^i(m\circ\gamma)^{n-i}$. So the jet spaces of $\gamma^*\mathfrak b'$ at $t$ in the second chart are those of $\mathfrak b'$ at $\gamma\cdot t$ in the first, and by Lemma~\ref{iw:lem:fin}(2), for $\mathfrak b'=(\gamma^{-1})^*\mathfrak b$,
\begin{equation}\label{ki:eq:fing}
 E_{\gamma\cdot t,c'}\bigl((\gamma^{-1})^*\mathfrak b\bigr)=E_{t,c'}(\mathfrak b).
\end{equation}

(1) $g\cdot z$ is $R$-integral, and $g\cdot z,g\cdot z'$ are opposite by Lemma~\ref{gm:lem:split}(6). Let $F=F_{j,s,c}$, $F'=F_{j,s,g\cdot c}$ (Proposition~\ref{ie:inp:wev}) and $G(x)=g^{-1}(F'(g_\natural x))$ for $x\in\mathfrak A$.

Then $G$ is monotone, $\lambda(G(x))=\operatorname{val}(g_\natural x)=\operatorname{val}(x)$, $G(W^\flat)=g^{-1}(F'(W^\flat))=W$ (as $g_\natural W^\flat=W^\flat$), and for regular $\mathfrak b$ and $i\in\N$, by \eqref{ki:eq:bf}, $p^i\cdot(g\cdot c)=g\cdot(p^i\cdot c)$ and \eqref{ki:eq:fin},
\[
 G\bigl(\mathfrak b^{[j+i]}\bigr)=g^{-1}\bigl(F'\bigl((g\mathfrak b)^{[j+i]}\bigr)\bigr)=g^{-1}\bigl(E_{\operatorname{Fr}^{-j-i}(s),\,g\cdot(p^i\cdot c)}(g\mathfrak b)\bigr)=E_{\operatorname{Fr}^{-j-i}(s),\,p^i\cdot c}(\mathfrak b).
\]
By Lemma~\ref{ie:lem:wpt}(1), $G=F$, i.e.\ $g(F(x))=F'(g_\natural x)$. Applied to the steps $x=\xi_{\ge a}$, with $(g_\natural\xi)_{\ge a}=g_\natural(\xi_{\ge a})$, this is (1).

(2) Let
\[
 F=F_{j,s,c},\qquad F''=F_{j,\gamma\cdot s,c},\qquad G(x)=F''(x\cdot\gamma^{-1}).
\]
Then $G$ is monotone, $\lambda(G(x))=\operatorname{val}(x\cdot\gamma^{-1})=\operatorname{val}(x)$ (Proposition~\ref{j2:prop:ops}(1)), $G(W^\flat)=F''(W^\flat)=W$, and by \eqref{ki:eq:bf} and \eqref{ki:eq:fing} for $t=\operatorname{Fr}^{-j-i}(s)$,
\[
 G\bigl(\mathfrak b^{[j+i]}\bigr)=F''\bigl(((\gamma^{-1})^*\mathfrak b)^{[j+i]}\bigr)=E_{\gamma\cdot t,\,p^i\cdot c}\bigl((\gamma^{-1})^*\mathfrak b\bigr)=E_{t,\,p^i\cdot c}(\mathfrak b).
\]
By Lemma~\ref{ie:lem:wpt}(1), $G=F$; so $F(x\cdot\gamma)=F''(x)$ for $x\in\mathfrak A$, and (2) follows on the steps, as $(\xi\cdot\gamma)_{\ge a}=\xi_{\ge a}\cdot\gamma$.

(3) \emph{Degrees.} If $\mathrm d(x(t),\mathfrak b^{[f]}(t))\le\varepsilon$ for all $t$, then $\mathrm d(g(x(t)),(g\mathfrak b)^{[f]}(t))\le\varepsilon$ for all $t$ (proof of Proposition~\ref{j2:prop:ops}(3)), and $\deg(g\mathfrak b)=\deg(\mathfrak b)$; so $I_{g_\natural x}(\varepsilon)\le I_x(\varepsilon)$ in Definition~\ref{j2:def:deg}.

The same for $g^{-1}$, with $(g^{-1})_\natural g_\natural x=x$, gives $\deg(g_\natural x)=\deg(x)$, and on the steps $H(g_\natural\xi)=H(\xi)$ for $\xi\in\mathfrak B$; also $(g^{-1})_\natural g_\natural\xi=\xi$.

\emph{Interpolation.} Let $h=\mathfrak J(\mathsf P,u)$, which interpolates $(\mathsf P,u)$ (Theorem~\ref{j5:thm:JT4}(2)), and $h'=g_\natural h$. Then $H(h')=H(h)<\infty$. Let $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$ and $\eta=(g^{-1})_\natural\zeta$, so $\zeta=g_\natural\eta$ and $H(\eta)=H(\zeta)$. By (JT7) and as $g_\natural$ preserves pairings (Proposition~\ref{j2:prop:ops}(4)),
\[
 E_{\mathsf P}(g\cdot u;\zeta)=\sum_{v\in\mathsf P}J_v(g\cdot u_v,g_\natural\eta)-H(g_\natural\eta)=E_{\mathsf P}(u;\eta)\le\langle h,\eta\rangle=\langle h',\zeta\rangle,
\]
and the first identity of this display with $\eta=h$, $\zeta=h'$ ($H(h)<\infty$), together with Definition~\ref{j5:def:int} for $h$ and Proposition~\ref{j2:prop:ops}(4), gives $E_{\mathsf P}(g\cdot u;h')=E_{\mathsf P}(u;h)=\|h\|^2=\langle g_\natural h,g_\natural h\rangle=\|h'\|^2$. So $h'$ interpolates $(\mathsf P,g\cdot u)$ (Definition~\ref{j5:def:int}), and $h'=\mathfrak J(\mathsf P,g\cdot u)$ by the uniqueness in Theorem~\ref{j5:thm:JT4}(2).

For $\gamma$: $h''=h\cdot\gamma$ has $H(h'')=H(h)$ (Proposition~\ref{j2:prop:H}(3)); for $\zeta$ with $H(\zeta)<\infty$ put $\eta=\zeta\cdot\gamma^{-1}$. As $\gamma$ permutes $\mathsf P$, (JT5) gives
\[
 E_{\mathsf P}(u\circ\gamma;\eta\cdot\gamma)=\sum_{v\in\mathsf P}J_{\gamma\cdot v}(u_{\gamma\cdot v},\eta)-H(\eta)=E_{\mathsf P}(u;\eta),
\]
where $\eta\cdot\gamma=\zeta$ and $H(\eta)=H(\zeta)<\infty$ (Proposition~\ref{j2:prop:H}(3)). As $\xi\mapsto\xi\cdot\gamma$ preserves pairings (Proposition~\ref{j2:prop:ops}(4)),
\[
 E_{\mathsf P}(u\circ\gamma;\zeta)=E_{\mathsf P}(u;\eta)\le\langle h,\eta\rangle=\langle h\cdot\gamma,\eta\cdot\gamma\rangle=\langle h'',\zeta\rangle ,
\]
and the first identity of this display with $\eta=h$, $\zeta=h''$ gives $E_{\mathsf P}(u\circ\gamma;h'')=E_{\mathsf P}(u;h)=\|h\|^2=\langle h\cdot\gamma,h\cdot\gamma\rangle=\|h''\|^2$. So $h''$ interpolates $(\mathsf P,u\circ\gamma)$ (Definition~\ref{j5:def:int}), and $h''=\mathfrak J(\mathsf P,u\circ\gamma)$ by the uniqueness in Theorem~\ref{j5:thm:JT4}(2).
\end{proof}

\begin{proposition}[Transport of the evaluation of the dual system]\label{ir:inp:transport}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $j,\rho\in\N$ and $\theta\in[0,1)$. Then $\pi\cdot E^+_{j,\theta,\rho}(X^\vee)=E^-_{j,\theta,\rho}(X)$, where $E^+_{j,\theta,\rho}(X^\vee)$ is formed for the system $X^\vee$ on $\mathcal M^\tau$ and $\pi$ acts by the action of $\mathcal M$.
\end{proposition}

\begin{proof}
$\mathcal M^\tau$ and $\mathcal M$ are the same filtered space, so $X^\vee$, $X$ have their interpolating elements $\mathfrak J_{X^\vee}=\mathfrak J(\mathsf P,(X^\vee)^\circ)$, $\mathfrak J_X$ in the same $\mathfrak B$; $\pi=g_{(0\,1)}$ acts on $\mathcal M$ by an automorphism preserving normalized length. Let $\gamma\in\mathrm{GL}_2(\F_p)$ be the diagonal matrix with entries $-1,1$, so $\gamma\cdot s=-s$ $(s\in\F_p)$ and $\gamma\cdot\infty=\infty$.

\emph{Midpoints.} By Lemma~\ref{ty:lem:dual}(1), $(X^\vee)^\circ(s)=\frac12\cdot\bigl(X_H(d_s^\flat)\boxplus X_F(\varphi_s^\sharp)\bigr)$, with $d_s^\flat=e^*_0+se^*_1$, $\varphi_s^\sharp=se_0-e_1$ $(s\in\F_p)$ and $d_\infty^\flat=e^*_1$, $\varphi_\infty^\sharp=e_0$. With $e^*_l\circ g_{(0\,1)}^{-1}=e^*_{(0\,1)(l)}$, (X1) and (X2) for $X$, for $s\in\F_p$
\[
 \pi\cdot X_H(e^*_0+se^*_1)=X_H(se^*_0+e^*_1)=X_H(\varphi_{-s}),\qquad \pi\cdot X_F(se_0-e_1)=X_F(-e_0+se_1)=X_F(d_{-s}),
\]
and $\pi\cdot X_H(e^*_1)=X_H(e^*_0)=X_H(\varphi_\infty)$, $\pi\cdot X_F(e_0)=X_F(e_1)=X_F(d_\infty)$. As $\pi\cdot$ commutes with $\boxplus$ and $\frac12\cdot$, and $\boxplus$ is commutative,
\begin{equation}\label{ki:eq:mid}
 \pi\cdot(X^\vee)^\circ(s)=\tfrac12\cdot\bigl(X_F(d_{\gamma\cdot s})\boxplus X_H(\varphi_{\gamma\cdot s})\bigr)=X^\circ(\gamma\cdot s)\qquad(s\in\mathsf P),
\end{equation}
i.e.\ $\pi\cdot(X^\vee)^\circ=X^\circ\circ\gamma$.

\emph{Gradings.} By Lemma~\ref{ty:lem:dual}(1), $c^+_{j,\theta,\rho}(X^\vee)=c_{j,\theta,\rho}(x'_0,x_0)$, and by \eqref{tf:eq:perm}, $\pi\cdot x'_0=x'_1$, $\pi\cdot x_0=x_1$. Lemma~\ref{ki:lem:round}(2) gives
\[
 \pi\cdot c^+_{j,\theta,\rho}(X^\vee)=c_{j,\theta,\rho}(x'_1,x_1)=c^-_{j,\theta,\rho}(X).
\]

\emph{Conclusion.} With $c=c^-_{j,\theta,\rho}(X)$, Lemma~\ref{ki:lem:nat}(1), (3), \eqref{ki:eq:mid} and Lemma~\ref{ki:lem:nat}(2) with $\gamma\cdot0=0$,
\[
\begin{aligned}
 \pi\cdot E^+_{j,\theta,\rho}(X^\vee)&=E_{j,0,c}\bigl(\pi_\natural\mathfrak J(\mathsf P,(X^\vee)^\circ)\bigr)=E_{j,0,c}\bigl(\mathfrak J(\mathsf P,X^\circ\circ\gamma)\bigr)\\
 &=E_{j,0,c}(\mathfrak J_X\cdot\gamma)=E_{j,0,c}(\mathfrak J_X)=E^-_{j,\theta,\rho}(X).
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Splitting of the point $u_W$]\label{ir:lem:R4}
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $W=(W(d))_{0\ne d\in V}$ a family of points of $\mathcal M$ satisfying (U1) of Definition~\ref{tq:def:plane} for the $G_p$-space $\mathcal M^\tau$ and (R1) of Proposition~\ref{ie:inp:raw} for the system $X^\vee$ on $\mathcal M^\tau$. Let $u_W=b_W\boxplus\lambda_p\cdot x_0$ (remark after Definition~\ref{aq:def:approx}). If $G$ is a system on $\mathcal M$ and $X$ is split by $G$, then $\pi\cdot u_W$ is split by $(g_0,g'_0)$.
\end{lemma}

\begin{proof}
\emph{Permutations.} For a permutation $\rho$ of $\N$ fixing all but finitely many elements,
\[
 \beta(g_\rho e_l,e_k)=[\rho(l)=k]=\beta(e_l,g_\rho^{-1}e_k),
\]
so $\tau(g_\rho)=g_\rho$ by \eqref{ty:eq:tau}: $g_\rho$ acts on $\mathcal M^\tau$ as on $\mathcal M$. By \eqref{ap:eq:pis}, $(g_\rho)^\varsigma=g_{\rho^\varsigma}$; so (U1) for $\mathcal M^\tau$ reads
\begin{equation}\label{ir:eq:Wperm}
 g_{\rho^\varsigma}\cdot W(d)=W(g_\rho d).
\end{equation}

\emph{The dual systems.} $X^\vee$ and $G^\vee$ are systems on $\mathcal M^\tau$ with $X^\vee_F(e_l)=x'_l$, $X^\vee_H(e^*_l)=x_l$, $G^\vee_F(e_l)=g'_l$, $G^\vee_H(e^*_l)=g_l$ (Lemma~\ref{ty:lem:dual}(1)). As $X$ is split by $G$ and $G$ by $X$ (Lemma~\ref{te:lem:split}(3)), and a point is split by $(n,n')$ if and only if it is split by $(n',n)$, $X^\vee$ is split by $G^\vee$ and $G^\vee$ by $X^\vee$.

Lemma~\ref{ir:lem:def}(3) for $(\mathcal M^\tau,X^\vee,G^\vee,W)$ (with $H=X^\vee$, Lemma~\ref{te:lem:split}(1)) gives $\Delta_{g'_2,g_2}(W(e_0))=0$, i.e.\ $W(e_0)$ is split by $(g_2,g'_2)$.

\emph{Higher indices.} Let $l\ge2$ and $\rho$ the transposition of $1$ and $l-1$ (the identity if $l=2$). Then $\rho(0)=0$, $\rho^\varsigma$ is the transposition of $2$ and $l$, and by \eqref{ir:eq:Wperm}, \eqref{tf:eq:perm} and Lemma~\ref{gm:lem:split}(6), $W(e_0)=g_{\rho^\varsigma}\cdot W(e_0)$ is split by $(g_l,g'_l)$.

For $n\ge1$ let $\rho$ be the transposition of $0$ and $n$; $\rho^\varsigma$ is the transposition of $1$ and $n+1$, and $W(e_n)=g_{\rho^\varsigma}\cdot W(e_0)$ by \eqref{ir:eq:Wperm}. As the action preserves pairings and $g_{\rho^\varsigma}\cdot g_{n+1}=g_1$, $g_{\rho^\varsigma}\cdot g'_{n+1}=g'_1$,
\[
 \Delta_{g_1,g'_1}(W(e_n))=\Delta_{g_{n+1},g'_{n+1}}(W(e_0))=0\qquad(n\ge1).
\]

\emph{The center.} By Lemma~\ref{rp:lem:inner}(3),(1), $\Delta_{g_1,g'_1}(w\boxplus w')\le\Delta_{g_1,g'_1}(w)+\Delta_{g_1,g'_1}(w')$ and $\Delta_{g_1,g'_1}(t\cdot w)=t\,\Delta_{g_1,g'_1}(w)$ ($t\ge0$). For the sums $s_n$ and means $c_n$ of Definition~\ref{tq:def:plane}(3) for $W$, $\Delta_{g_1,g'_1}(s_0)=0$ and
\[
 0\le\Delta_{g_1,g'_1}(c_n)\le\frac1{n+1}\sum_{m=0}^n\Delta_{g_1,g'_1}(W(e_m))=\frac{\Delta_{g_1,g'_1}(W(e_0))}{n+1}\xrightarrow[n\to\infty]{}0 .
\]
The center $b_W=\lim_nc_n$ exists (remark after Lemma~\ref{tu:lem:center}), and pairings are continuous (Lemma~\ref{rp:lem:metric}(5)); so $\Delta_{g_1,g'_1}(b_W)=0$ and $b_W$ is split by $(g_1,g'_1)$.

\emph{The point $u_W$.} The point $x_1$ is split by $(g_0,g'_0)$; applying $\pi$, which maps $x_1$ to $x_0$ and $(g_0,g'_0)$ to $(g_1,g'_1)$ \eqref{tf:eq:perm}, $x_0$ is split by $(g_1,g'_1)$. By Lemma~\ref{gm:lem:split}(3), $u_W=b_W\boxplus\lambda_p\cdot x_0$ is split by $(g_1,g'_1)$, and applying $\pi$ again, $\pi\cdot u_W$ is split by $(g_0,g'_0)$ (Lemma~\ref{gm:lem:split}(6)).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ie:inp:raw}]
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $\varepsilon>0$. Let $(j_1,\rho_1)$ be given by Proposition~\ref{ir:inp:one} for $(\mathcal M,X,\varepsilon)$ and $(j_2,\rho_2)$ for $(\mathcal M^\tau,X^\vee,\varepsilon)$ ($\mathcal M^\tau$ is a $G_p$-space and $X^\vee$ a system on it, Lemma~\ref{ty:lem:dual}(1)); put $j_0=\max(j_1,j_2)$, $\rho_0=\max(\rho_1,\rho_2)$.

Let $j\ge j_0$, $\rho\ge\rho_0$, $\theta\in[0,1)$, and let $U$, $W$ be the families of Proposition~\ref{ir:inp:one} for $(\mathcal M,X)$ and for $(\mathcal M^\tau,X^\vee)$ at $(j,\theta,\rho)$. Then $U$ is an $\varepsilon$-approximate plane family for $X$ with (R1)--(R3), and $W$ is an $\varepsilon$-approximate plane family for $X^\vee$ with (R1) for $X^\vee$.

(R0): $\sigma_U=E^+_{j,\theta,\rho}(X)$, and by Proposition~\ref{ir:inp:transport},
\[
 \pi\cdot\sigma_W=\pi\cdot E^+_{j,\theta,\rho}(X^\vee)=E^-_{j,\theta,\rho}(X).
\]
 (R1)--(R3) hold as stated. (R4) is Lemma~\ref{ir:lem:R4} for $W$, which satisfies (U1) for $\mathcal M^\tau$ and (R1) for $X^\vee$.
\end{proof}

\subsection{Refining and matching the two plane evaluations}\label{im:sss:match}
We prove the assertions of Propositions~\ref{ie:inp:refine} and~\ref{ie:inp:match} of \S\ref{ie:sss:inc} (Propositions~\ref{im:prop:refine} and~\ref{im:prop:match}) from three assertions on weighted evaluation: splitting and locality along the bands of an integral grading (Proposition~\ref{im:inp:band}), the averaging over offsets constant on the bands of the total pair (Proposition~\ref{im:inp:avg}), both proved here, and the refinement of a weighted evaluation with band dependent offsets (Proposition~\ref{im:inp:fine}).

We define the associated grading of an integral grading and prove that it is a weak map fixing the split points (Definition~\ref{im:def:assoc}, Lemma~\ref{im:lem:assoc}); we prove that a rounded grading splits every pair splitting the rounded pair (Lemma~\ref{im:lem:gsplit}), that roundings of an opposite pair and their band decompositions are carried by weak equivariant maps (Lemma~\ref{im:lem:transport}), and that a family of points permuted on the bands has the same total pairing (Lemma~\ref{im:lem:perm}).

For Propositions~\ref{im:inp:band} and~\ref{im:inp:avg} we prove: gradings given by functions on a cell system, among them the rounded gradings of the two commuting pairs of a system (Lemmas~\ref{in:lem:fun}, \ref{in:lem:id}, \ref{in:lem:two}); a weighted evaluation below a constant split subspace stays in it and depends only on the grading restricted to it, which bounds the step distances of two evaluations (Lemmas~\ref{in:lem:fin}, \ref{in:lem:sub}); evaluations decompose along split direct sums (Lemma~\ref{in:lem:dec}) and do not change under integral translation of the grading (Lemma~\ref{in:lem:shift}); and distances are bounded by step distances after clipping (Lemma~\ref{in:lem:clip}).

We keep the setting and notation of \S\ref{ie:sss:inc}: integral and rounded gradings (Definition~\ref{ie:def:grad}), the weighted evaluation $E_{j,s,c}(\xi)$ of $\xi\in\mathfrak B$ (Proposition~\ref{ie:inp:wev}, Lemma~\ref{ie:lem:wpt}), the translates $\tau_\theta y$, the gradings $c^\pm_{j,\theta,\rho}(X)$, the evaluations $E^\pm_{j,\theta,\rho}(X)$ and the weak maps $D:\mathcal M\rightsquigarrow\mathcal M$ with (V1)--(V3) defined there.

We use the integral opposite pairs and roundings of \S\ref{op:sss:opp} (Lemmas~\ref{op:lem:grade}, \ref{op:lem:round}, \ref{op:lem:family}, Proposition~\ref{op:prop:cells}), cell systems and their points $\mathcal P_C(u)$ (\S\ref{gm:sss:fcalc}), the couplings and the metric of \S\ref{rp:sss:points} (Lemmas~\ref{rp:lem:coupling}, \ref{rp:lem:metric}, \ref{rp:lem:monotone}), opposite and split points (Lemmas~\ref{tf:lem:cross}, \ref{gm:lem:cells}, \ref{te:lem:split}), weak equivariant maps (Definition~\ref{td:def:weak}, Lemmas~\ref{td:lem:weak}, \ref{tn:lem:pair}), the systems of Definition~\ref{mp:def:lh} with $V_X=x_0\boxplus x_1$, $V'_X=x'_0\boxplus x'_1$ (Lemma~\ref{tf:lem:mid}), the interpolating elements of Theorem~\ref{j5:thm:JT4}, the bundle lattice $\mathfrak A$ and its representable part $\mathfrak A_{\mathrm{rep}}$ (\S\S\ref{jt:sss:blat}, \ref{j4:sss:lat}, Lemmas~\ref{jt:lem:blat}, \ref{j3:lem:jet}, \ref{j4:lem:same}, \ref{j4:lem:dA}), the finite evaluations of \S\ref{iw:sss:wev} (Lemmas~\ref{iw:lem:bands}, \ref{iw:lem:fin}) and Lemmas~\ref{pl:lem:transl}, \ref{j3:lem:quad}, \ref{c0:lem:lambda}, \ref{lem:symdist}.

\emph{Notation.} For an integral grading $c$ of range $R$ we write $c=(z_c,z'_c)$ and $W^c_m=(z_c)_{\ge m}\cap(z'_c)_{\ge-m}$ ($m\in\Z$), the \emph{bands} of $c$. By Lemma~\ref{op:lem:grade}, $W^c_m=0$ for $|m|>R$,
\begin{equation}\label{im:eq:bands}
 W=\bigoplus_{|m|\le R}W^c_m,\qquad (z_c)_{\ge m}=\bigoplus_{R\ge i\ge m}W^c_i,\qquad (z'_c)_{\ge-m}=\bigoplus_{-R\le i\le m}W^c_i ,
\end{equation}
and $S\in\mathfrak L$ is split by $(z_c,z'_c)$ if and only if $S=\sum_m(S\cap W^c_m)$; we then say that $S$ (or a point all of whose steps are such) is \emph{split by $c$}. If $A,B\in\mathfrak L$ are split by $c$, then so is $A\cap B$: for $v\in A\cap B$ the components $v_m\in W^c_m$ of $v$ lie in $A$ and in $B$, by the uniqueness of the components in \eqref{im:eq:bands}; hence
\begin{equation}\label{im:eq:meet}
 \lambda(A\cap B)=\sum_m\lambda\bigl((A\cap W^c_m)\cap(B\cap W^c_m)\bigr)\qquad(A,B\text{ split by }c).
\end{equation}
Let $e$ be an integral grading and $m\in\Z$. Two integral gradings $c,c'$ \emph{agree on the band $m$ of $e$} if $z_c,z'_c,z_{c'},z'_{c'}$ are split by $e$ and
\[
 (z_c)_{\ge a}\cap W^e_m=(z_{c'})_{\ge a}\cap W^e_m,\qquad (z'_c)_{\ge a}\cap W^e_m=(z'_{c'})_{\ge a}\cap W^e_m\qquad(a\in\R).
\]
For opposite points $n,n'$, $\kappa>0$ and $R\in\N$, an integral grading $e$ of range $R$ is a \emph{$\kappa$-rounding of $(n,n')$} if $z_e=\varrho_R(\kappa\cdot n)$ and every $S\in\mathfrak L$ split by $(n,n')$ is split by $e$.

\begin{definition}\label{im:def:assoc}
Let $c$ be an integral grading of range $R$ on a filtered space $\mathcal M=(W,\mathcal D,\operatorname{rel})$ over $K$. For finite $\iota$ and $m\in\Z$ let $Z^\iota_m=\bigcap_{i\in\iota}\mathrm{pr}_i^{-1}(z_c)_{\ge m}$ and $Z'^\iota_m=\bigcap_{i\in\iota}\mathrm{pr}_i^{-1}(z'_c)_{\ge m}$, with the coordinate projections $\mathrm{pr}_i:W^\iota\to W$; they lie in $\mathcal D(\iota)$ by (C1). The \emph{associated grading} of $c$ is the family $D_c=(D_{c,\iota})_\iota$,
\[
 D_{c,\iota}(S)=\sum_{m=-R}^R\Bigl(\bigl(S\cap Z^\iota_m\bigr)+Z^\iota_{m+1}\Bigr)\cap Z'^\iota_{-m}\in\mathcal D(\iota)\qquad(S\in\mathcal D(\iota)).
\]
\end{definition}

\begin{lemma}[Associated gradings]\label{im:lem:assoc}
Let $c$ be an integral grading of range $R$ on $\mathcal M$ and $D=D_c$.
\begin{enumerate}
\item $D$ is a weak map $\mathcal M\rightsquigarrow\mathcal M$, i.e.\ it has (V1)--(V3) of Definition~\ref{td:def:weak}.
\item If $S\in\mathfrak L$ is split by $c$, then $D(S)=S$; for every $S\in\mathfrak L$, $D(S)$ is split by $c$. If a point $x$ is split by $c$, then $D_*x=x$.
\item For points $x,y$, $\operatorname{dist}(D_*x,D_*y)\le\operatorname{dist}(x,y)$ and $\langle x,y\rangle\le\langle D_*x,D_*y\rangle$.
\item If $c=c_{j,\theta,\rho}(n,n')$ for opposite points $n,n'$, then $D_*x=x$ for every point $x$ split by $(n,n')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $W^\iota_m=\bigcap_i\mathrm{pr}_i^{-1}W^c_m=(W^c_m)^\iota$. Applying \eqref{im:eq:bands} in each coordinate,
\[
 W^\iota=\bigoplus_{|m|\le R}W^\iota_m,\qquad Z^\iota_m=\bigoplus_{i\ge m}W^\iota_i,\qquad Z'^\iota_{-m}=\bigoplus_{i\le m}W^\iota_i,\qquad Z^\iota_m\cap Z'^\iota_{-m}=W^\iota_m .
\]
Let $\pi_m:W^\iota\to W^\iota_m$ be the projections of the first decomposition. For $S\in\mathcal D(\iota)$ and $|m|\le R$ we claim
\begin{equation}\label{im:eq:proj}
 \bigl((S\cap Z^\iota_m)+Z^\iota_{m+1}\bigr)\cap Z'^\iota_{-m}=\pi_m(S\cap Z^\iota_m).
\end{equation}
Indeed $A=(S\cap Z^\iota_m)+Z^\iota_{m+1}\subseteq Z^\iota_m$, so $A\cap Z'^\iota_{-m}=A\cap W^\iota_m$. For $v\in S\cap Z^\iota_m$, $v-\pi_mv\in Z^\iota_{m+1}$, so $\pi_mv\in A\cap W^\iota_m$; conversely, $w=v+y\in W^\iota_m$ with $v\in S\cap Z^\iota_m$, $y\in Z^\iota_{m+1}$ gives $w=\pi_mw=\pi_mv$. Hence $D(S)=\bigoplus_m\pi_m(S\cap Z^\iota_m)$, a direct sum as $\pi_m(\cdot)\subseteq W^\iota_m$.

(1) (V1). $D$ is monotone. Since $Z^\iota_{m+1}\subseteq A\subseteq Z^\iota_m=W^\iota_m\oplus Z^\iota_{m+1}$, $A=(A\cap W^\iota_m)\oplus Z^\iota_{m+1}$; with \eqref{im:eq:proj} and the modularity of $\lambda$ (Lemma~\ref{c0:lem:lambda}(2)),
\[
 \lambda\bigl(\pi_m(S\cap Z^\iota_m)\bigr)=\lambda(A)-\lambda(Z^\iota_{m+1})=\lambda(S\cap Z^\iota_m)-\lambda(S\cap Z^\iota_{m+1}),
\]
as $(S\cap Z^\iota_m)\cap Z^\iota_{m+1}=S\cap Z^\iota_{m+1}$. Summing over $|m|\le R$, with $Z^\iota_{-R}=W^\iota$ and $Z^\iota_{R+1}=0$, and using that $\lambda$ is additive on direct sums, $\lambda(D(S))=\lambda(S)$. Finally
\[
 D(W^\iota)=\bigoplus_m\pi_m(Z^\iota_m)=\bigoplus_mW^\iota_m=W^\iota.
\]

(V2). Let $t\in K^{\kappa\times\iota}$. Since $t$ acts by linear combinations of coordinates, $t(W^\iota_m)\subseteq W^\kappa_m$ and $t(Z^\iota_m)\subseteq Z^\kappa_m$; hence $t\pi_m=\pi_mt$ and $t(S\cap Z^\iota_m)\subseteq tS\cap Z^\kappa_m$. So $tD(A)=\sum_m\pi_mt(A\cap Z^\iota_m)\subseteq\sum_m\pi_m(tA\cap Z^\kappa_m)=D(tA)$ for $A\in\mathcal D(\iota)$, and for $B'\in\mathcal D(\kappa)$
\[
 t\,D(t^{-1}B')=\sum_m\pi_m\,t\bigl(t^{-1}B'\cap Z^\iota_m\bigr)\subseteq\sum_m\pi_m\bigl(B'\cap Z^\kappa_m\bigr)=D(B'),
\]
i.e.\ $D(t^{-1}B')\subseteq t^{-1}D(B')$.

(V3). For $A\in\mathcal D(\iota)$, $A'\in\mathcal D(\kappa)$, $(A\times A')\cap Z^{\iota\sqcup\kappa}_m=(A\cap Z^\iota_m)\times(A'\cap Z^\kappa_m)$ and $\pi_m$ acts on each factor, so $\pi_m((A\times A')\cap Z^{\iota\sqcup\kappa}_m)=P_m\times P'_m$ with $P_m=\pi_m(A\cap Z^\iota_m)$, $P'_m=\pi_m(A'\cap Z^\kappa_m)$.

Then $\sum_m(P_m\times P'_m)=(\sum_mP_m)\times(\sum_mP'_m)$: the inclusion $\subseteq$ is clear, and $(v,v')$ with $v=\sum_mv_m$, $v'=\sum_mv'_m$ ($v_m\in P_m$, $v'_m\in P'_m$) is $\sum_m(v_m,v'_m)$. So $D(A\times A')=D(A)\times D(A')$.

(2) Let $\iota=\{1\}$, $W^c_m=W^{\{1\}}_m$. If $S=\sum_m(S\cap W^c_m)$, then $S\cap(z_c)_{\ge m}=\bigoplus_{i\ge m}(S\cap W^c_i)$: an element $v=\sum_iv_i$ with $v_i\in S\cap W^c_i$ lies in $(z_c)_{\ge m}$ only if $v_i=0$ for $i<m$, by \eqref{im:eq:bands}. Hence
\[
 \pi_m(S\cap(z_c)_{\ge m})=S\cap W^c_m,\qquad D(S)=\sum_m(S\cap W^c_m)=S.
\]
For every $S$, $D(S)=\bigoplus_mP_m$ with $P_m\subseteq D(S)\cap W^c_m$, so $D(S)=\sum_m(D(S)\cap W^c_m)$ is split by $c$. For a split point apply this to its steps.

(3) By (V1), $D_{\{1\}}$ is monotone on $\mathfrak L$ with $\lambda\circ D_{\{1\}}=\lambda$; this is \eqref{ie:eq:Dpair} and Lemma~\ref{rp:lem:monotone}.

(4) By Definition~\ref{ie:def:grad}(2), every step of a point split by $(n,n')$ is split by $c$; apply (2).
\end{proof}

\begin{lemma}[Rounded gradings split common pairs]\label{im:lem:gsplit}
Let $(n,n')$ and $(u,u')$ be pairs of opposite points of $\mathcal M$ such that $n,n'$ are split by $(u,u')$, and let $c$ be an integral grading such that every $S\in\mathfrak L$ split by $(n,n')$ is split by $c$ (for instance $c=c_{j,\theta,\rho}(n,n')$, or a $\kappa$-rounding of $(n,n')$). Then $z_c$ and $z'_c$ are split by $(u,u')$.
\end{lemma}

\begin{proof}
By Lemma~\ref{te:lem:split}(2) for the opposite pairs $(u,u')$ and $(n,n')$, the points $u,u'$ are split by $(n,n')$, i.e.\ all their steps are; so all steps of $u,u'$ are split by $(z_c,z'_c)$. By Lemma~\ref{te:lem:split}(2) for the opposite pairs $(z_c,z'_c)$ and $(u,u')$, the points $z_c,z'_c$ are split by $(u,u')$.
\end{proof}

\begin{lemma}[Roundings along a weak map]\label{im:lem:transport}
Let $n,n'$ be opposite points of $\mathcal M$, $\kappa>0$, $R\in\N$, $e$ a $\kappa$-rounding of range $R$ of $(n,n')$, and $f(u)=\max(-R,\min(R,\lfloor\kappa u\rfloor))$.
\begin{enumerate}
\item $z_e=\mathcal P(f)$ and $z'_e=\mathcal P(-f)$ for the cells of $(n,n')$ (\S\ref{op:sss:opp}); so $e$ is the pair of Lemma~\ref{op:lem:round}(4) for $\delta=1/\kappa$, $\theta=0$.
\item Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map such that $d_*n,d_*n'$ are opposite. Then $d_*e=(d_*z_e,d_*z'_e)$ is a $\kappa$-rounding of range $R$ of $(d_*n,d_*n')$; in particular every point of $\mathcal M'$ split by $(d_*n,d_*n')$ is split by $d_*e$.
\item In (2), if $S\in\mathfrak L$ is split by $e$, then $d(S)$ is split by $d_*e$ and $d(S\cap W^e_m)=d(S)\cap W^{d_*e}_m$ for all $m\in\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $C$ be the cells of $(n,n')$ and $(z,\tilde z')=(\mathcal P(f),\mathcal P(-f))$ the pair of Lemma~\ref{op:lem:round}(4) for $\delta=1/\kappa$, $\theta=0$. For $-R<m\le R$, $z_{\ge m}=n_{\ge m/\kappa}=(\kappa\cdot n)_{\ge m}=\varrho_R(\kappa\cdot n)_{\ge m}$; for $m\le-R$ both steps are $W$, for $m>R$ both are $0$, and both points are integral; so $z_e=z=\mathcal P_C(f)$.

As $e$ is a $\kappa$-rounding of $(n,n')$, every $S\in\mathfrak L$ split by $(n,n')$ is split by $e$; Lemma~\ref{in:lem:id} below (whose proof uses only Lemmas~\ref{gm:lem:cells}, \ref{iw:lem:bands}, \ref{c0:lem:lambda}, \ref{in:lem:fun}(1) and \eqref{op:eq:coupling}) for $C_n=C$ and $c=e$ gives $z'_e=\mathcal P_C(-f)=\tilde z'$.

(2) By (V1) and Lemma~\ref{td:lem:weak}, $d$ is monotone on $\mathfrak L$ with $\lambda'\circ d=\lambda$, $d(W)=W'$, $d(0)=0$, and by the proof of Lemma~\ref{rp:lem:monotone} it preserves joins of increasing sequences. By (1) and Lemma~\ref{op:lem:round}(4), for $-R<m\le R$,
\[
 (d_*z_e)_{\ge m}=d\bigl(n_{\ge m/\kappa}\bigr)=(d_*n)_{\ge m/\kappa},\qquad (d_*z'_e)_{\ge1-m}=\bigvee_kd\bigl(n'_{\ge-m/\kappa+1/k}\bigr)=\bigvee_k(d_*n')_{\ge-m/\kappa+1/k},
\]
and the steps at the integers $\le-R$ (resp.\ $>R$) are $W'$ (resp.\ $0$). These are the steps at the integers of the pair $(\mathcal P'(f'),\mathcal P'(-f'))$ of Lemma~\ref{op:lem:round}(4) for $(d_*n,d_*n')$, $\delta=1/\kappa$, $\theta=0$; all four points are integral, so they coincide.

By Lemma~\ref{op:lem:round}(4), $d_*e$ is an integral grading of range $R$ with $z_{d_*e}=\varrho_R(\kappa\cdot d_*n)$, and every $S'\in\mathfrak L'$ split by $(d_*n,d_*n')$ is split by $d_*e$.

(3) Put
\[
 W_m=W^e_m,\qquad W'_m=W^{d_*e}_m=d((z_e)_{\ge m})\cap d((z'_e)_{\ge-m}).
\]
By (V1), $d(S\cap W_m)\subseteq d(S)\cap W'_m$. The spaces $W'_m$ are independent by \eqref{im:eq:bands} for $d_*e$, so
\[
 \sum_m\lambda'\bigl(d(S\cap W_m)\bigr)=\lambda'\Bigl(\sum_md(S\cap W_m)\Bigr)\le\lambda'\Bigl(\sum_m\bigl(d(S)\cap W'_m\bigr)\Bigr)\le\lambda'(d(S)),
\]
and the left side is $\sum_m\lambda(S\cap W_m)=\lambda(S)=\lambda'(d(S))$ as $S$ is split by $e$. So equality holds throughout: $d(S)=\sum_m(d(S)\cap W'_m)$ is split by $d_*e$, and, comparing the terms, $\lambda'(d(S\cap W_m))=\lambda'(d(S)\cap W'_m)$, whence $d(S\cap W_m)=d(S)\cap W'_m$ by Lemma~\ref{c0:lem:lambda}(3).
\end{proof}

\begin{lemma}[Pairings of families permuted on bands]\label{im:lem:perm}
Let $e$ be an integral grading of range $R$ on $\mathcal M$, $I$ a finite set, $x_i,y_i$ $(i\in I)$ and $z$ points split by $e$, and $\sigma_m:I\to I$ $(|m|\le R)$ bijections with $(x_i)_{\ge a}\cap W^e_m=(y_{\sigma_m(i)})_{\ge a}\cap W^e_m$ for all $i$, $m$ and $a\in\R$. Then $\sum_{i\in I}\langle x_i,z\rangle=\sum_{i\in I}\langle y_i,z\rangle$.
\end{lemma}

\begin{proof}
For $a,b\in\R$, by \eqref{im:eq:meet} and the bijectivity of $\sigma_m$,
\[
 \sum_i\lambda\bigl((x_i)_{\ge a}\cap z_{\ge b}\bigr)=\sum_m\sum_i\lambda\bigl((y_{\sigma_m(i)})_{\ge a}\cap W^e_m\cap z_{\ge b}\bigr)=\sum_i\lambda\bigl((y_i)_{\ge a}\cap z_{\ge b}\bigr).
\]
By \eqref{rp:eq:coupling}, the finite measures $\sum_i\nu_{x_i,z}$ and $\sum_i\nu_{y_i,z}$ agree on the quadrants $[a,\infty)\times[b,\infty)$, a $\pi$-system generating the Borel sets of $\R^2$, and have the same mass $|I|$; so they are equal. By Lemma~\ref{rp:lem:metric}(5), $\sum_i\langle x_i,z\rangle=\int uv\,d\bigl(\sum_i\nu_{x_i,z}\bigr)=\sum_i\langle y_i,z\rangle$.
\end{proof}

\begin{lemma}[Splittings attached to a system]\label{im:lem:sys}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $V=V_X$, $V'=V'_X$.
\begin{enumerate}
\item $(V,V')$ is opposite, and $x_l,x'_l$ $(l=0,1)$, $X^\circ(s)$ $(s\in\mathsf P)$ and $\mathfrak J_X(t)$ $(t\in\mathbb P^1(K))$ are split by $(V,V')$.
\item Let $e$ be a $\kappa$-rounding of $(V,V')$. The points of (1) are split by $e$, and for $j,\rho\in\N$, $\theta\in[0,1)$ the points $z_c,z'_c$ are split by $e$ for $c=c^+_{j,\theta,\rho}(X)$ and for $c=c^-_{j,\theta,\rho}(X)$.
\item Let $d:\mathcal M\rightsquigarrow\mathcal M'$ be a weak equivariant map carrying $X$ to a system $X'$ on $\mathcal M'$. Then $d_*V=V_{X'}$ and $d_*V'=V'_{X'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $X$ is split by $X$ (Lemma~\ref{te:lem:split}(1)); Lemma~\ref{tf:lem:mid}(3) for $Z=X$ gives that $(V,V')$ is opposite and that the points of $\mathcal S(X)$, among them $x_l,x'_l$, and $X^\circ(s)$ are split by $(V,V')$. By Theorem~\ref{j5:thm:JT4}(2), $\mathfrak J_X(t)=\mathcal I(\mathsf P,X^\circ;t)$, which is split by $(V,V')$ by Lemma~\ref{pl:lem:transl}.

(2) Every step of a point split by $(V,V')$ is split by $e$. The pairs $(x_0,x'_0)$ and $(x'_1,x_1)$ are opposite ((X3), and $x_1=\pi\cdot x_0$, $x'_1=\pi\cdot x'_0$ by (X1), with Lemma~\ref{rp:lem:inner}(6)), and their points are split by $e$; Lemma~\ref{im:lem:gsplit} with $(u,u')=(z_e,z'_e)$ gives the assertion for $c^\pm_{j,\theta,\rho}(X)$.

(3) By (X1), $x_1=\pi\cdot x_0$ and $x'_1=\pi\cdot x'_0$ ($\pi e_0=e_1$, $e^*_0\circ\pi^{-1}=e^*_1$), and likewise for $X'$. By \eqref{tn:eq:equi},
\[
 d_*x_1=\pi\cdot d_*x_0=\pi\cdot X'_F(e_0)=X'_F(e_1),\qquad d_*x'_1=X'_H(e^*_1).
\]
By (X4) for $X$ and $X'$, $\langle d_*x_0,d_*x_1\rangle=\langle X'_F(e_0),X'_F(e_1)\rangle=0=\langle x_0,x_1\rangle$ and $\langle d_*x'_0,d_*x'_1\rangle=0=\langle x'_0,x'_1\rangle$. Lemma~\ref{tn:lem:pair}(2) gives
\[
 d_*V=d_*x_0\boxplus d_*x_1=V_{X'},\qquad d_*V'=V'_{X'}.
\]
\end{proof}

\emph{Weighted evaluation along split subspaces.} Fix $j\in\N$ and $s\in\mathbb P^1(K)$. For an integral grading $c$ let $F_c=F_{j,s,c}$ be the map of Proposition~\ref{ie:inp:wev}, unique by Lemma~\ref{ie:lem:wpt}(1); so $E_{j,s,c}(\xi)_{\ge a}=F_c(\xi_{\ge a})$ for $\xi\in\mathfrak B$ and $a\in\R$. We use: (a) every $x\in\mathfrak A_{\mathrm{rep}}$ is $x=\mathfrak b^{[j+i]}$ with $\mathfrak b$ regular and $i\in\N$ (as $\mathfrak A_n\subseteq\mathfrak A_{n+1}$, \S\ref{j4:sss:lat}), and then $F_c(x)=E_{\operatorname{Fr}^{-j-i}(s),p^i\cdot c}(\mathfrak b)$; (b) $\mathfrak A_{\mathrm{rep}}$ is a sublattice of $\mathfrak A$ containing $S^\flat=\mathfrak c_S^{[n]}$ for $S\in\mathfrak L$, $n\in\N$ (\S\ref{j4:sss:lat}), dense for $\mathrm d_{\mathfrak A}$ (Lemma~\ref{j4:lem:dA}(3)); (c) $\mathrm d(F_c(x),F_c(y))\le\mathrm d_{\mathfrak A}(x,y)$ (Lemma~\ref{ie:lem:wpt}(1)); (d) $\mathrm d(A,B)=\lambda(A)+\lambda(B)-2\lambda(A\cap B)$ (Lemma~\ref{c0:lem:lambda}(2)), so $\mathrm d(A,B)=0$ implies $A=B$ (Lemma~\ref{c0:lem:lambda}(3)).

Two integral gradings $c,c'$ \emph{agree on} $S\in\mathfrak L$ if $S$ is split by $c$ and by $c'$ and
\[
 (z_c)_{\ge a}\cap S=(z_{c'})_{\ge a}\cap S,\qquad (z'_c)_{\ge a}\cap S=(z'_{c'})_{\ge a}\cap S\qquad(a\in\R).
\]
If $S$ is split by $c$, then $S=\bigoplus_m(S\cap W^c_m)$ by \eqref{im:eq:bands}, and every $v\in S$ is $v=\sum_mv_m$ with unique $v_m\in S\cap W^c_m$, the \emph{$c$-components} of $v$. If $c,c'$ agree on $S$, then $S\cap W^c_m=S\cap(z_c)_{\ge m}\cap(z'_c)_{\ge-m}=S\cap W^{c'}_m$, so the $c$- and $c'$-components of $v\in S$ coincide.

For $\vartheta>0$, $\langle\mathbb 1_S,\vartheta\cdot y\rangle=\vartheta\langle\mathbb 1_S,y\rangle$ (Lemma~\ref{rp:lem:inner}(1)) and $(\vartheta\cdot y)_{\ge a}=y_{\ge a/\vartheta}$; by the definition of splitting (\S\ref{gm:sss:model}),
\begin{equation}\label{in:eq:scale}
 S\text{ split by }(z,z')\iff S\text{ split by }(\vartheta\cdot z,\vartheta\cdot z'),\qquad c,c'\text{ agree on }S\Longrightarrow p^i\cdot c,\ p^i\cdot c'\text{ agree on }S .
\end{equation}
For a cell system $C$ over $(Q,\Sigma,\nu)$ on $\mathcal M$ and a $\Sigma$-measurable $h:Q\to\Z$ with $|h|\le R$ put $c_h=(\mathcal P_C(h),\mathcal P_C(-h))$, with the points $\mathcal P_C(u)$ of \S\ref{gm:sss:fcalc}; for $r\ge0$ let $\operatorname{cl}_r(u)=\max(-r,\min(r,u))$.

\begin{lemma}[Gradings given by functions]\label{in:lem:fun}
Let $C$ be a cell system over $(Q,\Sigma,\nu)$ on $\mathcal M$ and $h,h':Q\to\Z$ $\Sigma$-measurable with $|h|,|h'|\le R$.
\begin{enumerate}
\item $c_h$ is an integral grading of range $R$, $W^{c_h}_m=C(\{h=m\})$, and every $C(E)$ $(E\in\Sigma)$ and every point $\mathcal P_C(u)$ is split by $c_h$.
\item For $k\in\Z$, $c_{h+k}=(\tau_k\mathcal P_C(h),\tau_{-k}\mathcal P_C(-h))$.
\item If $G\in\Sigma$ and $h=h'$ on $G$, then $c_h$ and $c_{h'}$ agree on $C(G)$, and $\lambda(C(G))=\nu(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\mathcal P_C(h)\boxplus\mathcal P_C(-h)=\mathcal P_C(0)=0$ (\S\ref{gm:sss:fcalc}). The steps $C(\{h\ge a\})=C(\{h\ge\lceil a\rceil\})$ are $C(Q)=W$ for $a\le-R$ and $C(\varnothing)=0$ for $a>R$; so $\mathcal P_C(h)$ is $R$-integral. $W^{c_h}_m=C(\{h\ge m\})\cap C(\{-h\ge-m\})=C(\{h=m\})$. For $E\in\Sigma$,
\[
 C(E)=\sum_{|m|\le R}C(E\cap\{h=m\})=\sum_m(C(E)\cap W^{c_h}_m),
\]
which is split by Lemma~\ref{op:lem:grade}; the steps of $\mathcal P_C(u)$ are cells.

(2) $C(\{h+k\ge a\})=\mathcal P_C(h)_{\ge a-k}=(\tau_k\mathcal P_C(h))_{\ge a}$ and
\[
 C(\{-h-k\ge a\})=(\tau_{-k}\mathcal P_C(-h))_{\ge a}.
\]

(3) $C(G)$ is split by both by (1), and $C(\{\pm h\ge a\})\cap C(G)=C(\{\pm h\ge a\}\cap G)=C(\{\pm h'\ge a\}\cap G)=C(\{\pm h'\ge a\})\cap C(G)$.
\end{proof}

\begin{lemma}[Gradings attached to a function of an opposite pair]\label{in:lem:id}
Let $n,n'$ be opposite points with cells $C_n$ (Proposition~\ref{op:prop:cells}), $f:\R\to\Z$ Borel with $|f|\le R$, and $c=(z,z')$ an integral grading of range $R$ with $z=\mathcal P_{C_n}(f)$ such that every $S\in\mathfrak L$ split by $(n,n')$ is split by $c$. Then $z'=\mathcal P_{C_n}(-f)$, i.e.\ $c=c_f$ for the cell system $C_n$.
\end{lemma}

\begin{proof}
Let
\[
 \gamma=\operatorname{law}(n),\qquad b\in\Z,\qquad S=C_n(\{f\le-b\})=\mathcal P_{C_n}(-f)_{\ge b}.
\]
Every cell $C_n(E)$ is split by $(n,n')$ (Lemma~\ref{gm:lem:cells}(1) for the torus datum $(n,n',C_n)$, as $C_n(E)\cap C_n(G)=C_n(E\cap G)$ and $C_n(E)=C_n(E\cap G)+C_n(E\smallsetminus G)$ for Borel $G\subseteq\R$); so $S=\sum_i(S\cap W^c_i)$.

For $i>-b$,
\[
 S\cap W^c_i\subseteq C_n(\{f\le-b\})\cap C_n(\{f\ge i\})=0,
\]
as $W^c_i\subseteq z_{\ge i}$. By Lemma~\ref{iw:lem:bands}, $S\subseteq\sum_{i\le-b}W^c_i=z'_{\ge b}$. By \eqref{op:eq:coupling}, $\operatorname{law}(z')$ is the image of $\operatorname{law}(z)=f_*\gamma$ under $u\mapsto-u$, so $\lambda(z'_{\ge b})=\gamma(\{f\le-b\})=\lambda(S)$ and $S=z'_{\ge b}$ (Lemma~\ref{c0:lem:lambda}(3)).

Both $z'$ (Lemma~\ref{iw:lem:bands}) and $\mathcal P_{C_n}(-f)$ (Lemma~\ref{in:lem:fun}(1)) are $R$-integral, so they are equal.
\end{proof}

\begin{lemma}[Two commuting pairs]\label{in:lem:two}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $V=V_X$, $V'=V'_X$, $j\in\N$ and $q=p^j$. There are a probability measure $\nu$ on the Borel sets of $\R^2$ and a cell system $C$ over $(\R^2,\mathcal B,\nu)$ such that, with the coordinates $a,b$ of $\R^2$:
\begin{enumerate}
\item $\mathcal P_C(a)=x_0$, $\mathcal P_C(-a)=x'_0$, $\mathcal P_C(b)=x_1$, $\mathcal P_C(-b)=x'_1$, $\mathcal P_C(a+b)=V$, $\mathcal P_C(-a-b)=V'$, $\nu\circ a^{-1}=\operatorname{law}(x_0)$ and $\nu\circ b^{-1}=\operatorname{law}(x_1)$;
\item for $\rho\in\N$ and $\theta\in[0,1)$, $c^+_{j,\theta,\rho}(X)=c_h$ with $h=\operatorname{cl}_{\rho q}(\lfloor qa+\theta\rfloor)$, and $c^-_{j,\theta,\rho}(X)=c_h$ with $h=\operatorname{cl}_{\rho q}(\lfloor-qb+\theta\rfloor)$;
\item for $\kappa>0$ and $R\in\N$, $c_g$ with $g=\operatorname{cl}_R(\lfloor\kappa(a+b)\rfloor)$ is a $\kappa$-rounding of range $R$ of $(V,V')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{te:lem:split}(1), the points $x_1,x'_1$ are split by $(x_0,x'_0)$. As the pair $(x_1,x'_1)$ is opposite (Lemma~\ref{tf:lem:cross}(1)), Lemma~\ref{te:lem:split}(2) shows that $x_0,x'_0$ are split by $(x_1,x'_1)$.

So \eqref{op:eq:comm} holds for $(n_0,n'_0)=(x_0,x'_0)$, $(n_1,n'_1)=(x_1,x'_1)$, and Lemma~\ref{op:lem:family} with $S=\{0,1\}$ gives $\nu$ and $C$ with $C(\{a\ge u\})=(x_0)_{\ge u}$, $C(\{-a\ge u\})=(x'_0)_{\ge u}$, $C(\{b\ge u\})=(x_1)_{\ge u}$, $C(\{-b\ge u\})=(x'_1)_{\ge u}$ and the two laws; so $a,b\in L^2(\nu)$.

As $V=x_0\boxplus x_1$, $V'=x'_0\boxplus x'_1$ and $\mathcal P_C(u)\boxplus\mathcal P_C(u')=\mathcal P_C(u+u')$ (\S\ref{gm:sss:fcalc}), the last two identities follow. For $u\in\{a,-b,a+b\}$, $(\mathcal P_C(u),\mathcal P_C(-u),C\circ u^{-1})$ is a torus datum (\S\ref{gm:sss:fcalc}); by Proposition~\ref{op:prop:cells} and Lemma~\ref{gm:lem:cells}(3), the cells of $(x_0,x'_0)$, $(x'_1,x_1)$, $(V,V')$ are $C\circ a^{-1}$, $C\circ(-b)^{-1}$, $C\circ(a+b)^{-1}$, and $\mathcal P_{C\circ u^{-1}}(f)=\mathcal P_C(f\circ u)$.

(2) Let $(n,n',u)=(x_0,x'_0,a)$, resp.\ $(x'_1,x_1,-b)$, $f(w)=\operatorname{cl}_{\rho q}(\lfloor qw+\theta\rfloor)$ and $z=\varrho_{\rho q}(\tau_\theta(q\cdot n))$. For $-\rho q<m\le\rho q$, $\{f\ge m\}=\{w\ge(m-\theta)/q\}$, so
\[
 z_{\ge m}=(q\cdot n)_{\ge m-\theta}=n_{\ge(m-\theta)/q}=C(\{u\ge(m-\theta)/q\})=\mathcal P_C(f\circ u)_{\ge m};
\]
both points are $\rho q$-integral (Lemma~\ref{in:lem:fun}(1)), so $z=\mathcal P_{C\circ u^{-1}}(f)$. By Definition~\ref{ie:def:grad}(2) and Lemma~\ref{in:lem:id}, $c_{j,\theta,\rho}(n,n')=c_{f\circ u}$.

(3) For $-R<m\le R$, $(z_{c_g})_{\ge m}=C(\{a+b\ge m/\kappa\})=V_{\ge m/\kappa}=\varrho_R(\kappa\cdot V)_{\ge m}$; both points are $R$-integral, so $z_{c_g}=\varrho_R(\kappa\cdot V)$. With the cells $C_V=C\circ(a+b)^{-1}$ of $(V,V')$ and $f(w)=\operatorname{cl}_R(\lfloor\kappa w\rfloor)$, $c_g=(\mathcal P_{C_V}(f),\mathcal P_{C_V}(-f))$, and Lemma~\ref{op:lem:round}(3) shows that every $S\in\mathfrak L$ split by $(V,V')$ is split by $c_g$. Lemma~\ref{in:lem:fun}(1) gives the range.
\end{proof}

\begin{lemma}[Finite evaluations inside a split subspace]\label{in:lem:fin}
Let $\mathfrak b$ be a graded system, $t\in\mathbb P^1(K)$ with a chart, $c=(z,z')$ an integral grading of range $R$, $q=2R+1$, and $S\in\mathfrak L$ split by $c$ with $J=J_q(\mathfrak b,t)\subseteq S^{[q]}$. For $0\le l\le2R$ put $r=R-l$ and
\[
 G_l=\pi_l\bigl(J\cap\prod_{i\le2R}z_{\ge R-i+[i<l]}\bigr).
\]
Then $G_l\subseteq S\cap z_{\ge r}$, and the space $Q_l$ of Definition~\ref{ie:def:wev} is
\[
 Q_l=\{v_r:\ v\in G_l\}\subseteq S\cap W^c_r ,
\]
with the $c$-components $v_r$. In particular $E_{t,c}(\mathfrak b)\subseteq S$; and if $c'$ is an integral grading of range $R$ which agrees with $c$ on $S$, then $E_{t,c'}(\mathfrak b)=E_{t,c}(\mathfrak b)$.
\end{lemma}

\begin{proof}
As $J\subseteq S^{[q]}$ and $S^{[q]}\cap\prod_iA_i=\prod_i(S\cap A_i)$,
\[
 J\cap\prod_{i\le2R}z_{\ge R-i+[i<l]}=J\cap\prod_{i\le2R}\bigl(S\cap z_{\ge R-i+[i<l]}\bigr),
\]
whose $l$-th coordinates lie in $S\cap z_{\ge r}$. Let $v\in S\cap z_{\ge r}$. As $z_{\ge r}=\bigoplus_{m\ge r}W^c_m$ (Lemma~\ref{iw:lem:bands}), the uniqueness of components gives $v_m=0$ for $m<r$; so $v-v_r\in z_{\ge r+1}$ and $v_r\in W^c_r\subseteq z'_{\ge-r}$. Hence $v_r\in(G_l+z_{\ge r+1})\cap z'_{\ge-r}=Q_l$ for $v\in G_l$. Conversely, if $w=v+y\in z'_{\ge-r}$ with $v\in G_l$, $y\in z_{\ge r+1}$, then
\[
 w-v_r=(v-v_r)+y\in z_{\ge r+1}\cap z'_{\ge-r}=0
\]
by Lemma~\ref{iw:lem:bands} (the sum over $r+1\le m\le r$ is empty). So $Q_l=\{v_r:v\in G_l\}$ and $E_{t,c}(\mathfrak b)=\sum_lQ_l\subseteq S$. If $c'$ has range $R$ and agrees with $c$ on $S$, then $S\cap(z_c)_{\ge a}=S\cap(z_{c'})_{\ge a}$ for all $a$, so the first display gives the same spaces $G_l$ for $c$ and $c'$, and the $c$- and $c'$-components coincide; hence $Q_l$ is the same for $c$ and $c'$.
\end{proof}

\begin{lemma}[Evaluation below a constant split subspace]\label{in:lem:sub}
Let $c,c'$ be integral gradings, $S\in\mathfrak L$ and $x,y\in\mathfrak A$.
\begin{enumerate}
\item If $S$ is split by $c$ and $y\le S^\flat$, then $F_c(y)\subseteq S$.
\item If $c,c'$ agree on $S$ and $y\le S^\flat$, then $F_c(y)=F_{c'}(y)$.
\item If $c,c'$ agree on $S$, then $\mathrm d(F_c(x),F_{c'}(x))\le2(1-\lambda(S))$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The case $y\in\mathfrak A_{\mathrm{rep}}$.} Write $y=\mathfrak b^{[n]}$, $n=j+i$; as $S^\flat=\mathfrak c_S^{[n]}$, Lemma~\ref{j4:lem:same}(1) and Lemma~\ref{j3:lem:jet}(3) give $J_q(\mathfrak b,t)\subseteq J_q(\mathfrak c_S,t)=S^{[q]}$ for all $t$, $q$. With $t=\operatorname{Fr}^{-n}(s)$, $F_c(y)=E_{t,p^i\cdot c}(\mathfrak b)$.

In (1), $S$ is split by $p^i\cdot c$ by \eqref{in:eq:scale}, and Lemma~\ref{in:lem:fin} gives $F_c(y)\subseteq S$. In (2), let $R,R'$ be the ranges of $c,c'$; an $r$-integral point is $r'$-integral for $r'\ge r$, so $p^i\cdot c$, $p^i\cdot c'$ are integral gradings of range $R''=p^i\max(R,R')$, which does not change the finite evaluations (Lemma~\ref{iw:lem:fin}(4)), and they agree on $S$ by \eqref{in:eq:scale}; Lemma~\ref{in:lem:fin} gives $F_c(y)=F_{c'}(y)$.

\emph{General $y\le S^\flat$.} Choose $y'_k\in\mathfrak A_{\mathrm{rep}}$ with $\mathrm d_{\mathfrak A}(y'_k,y)\to0$ and put $y_k=y'_k\wedge S^\flat\in\mathfrak A_{\mathrm{rep}}$; then $y_k\le S^\flat$ and $\mathrm d_{\mathfrak A}(y_k,y)=\mathrm d_{\mathfrak A}(y'_k\wedge S^\flat,y\wedge S^\flat)\le\mathrm d_{\mathfrak A}(y'_k,y)$ (Lemma~\ref{j4:lem:dA}(2)). Let $\delta_k=\mathrm d_{\mathfrak A}(y_k,y)\to0$. In (1), $F_c(y_k)\subseteq S$ and, by Lemma~\ref{lem:symdist} and (c),
\[
 \lambda(F_c(y)\cap S)\ge\lambda(F_c(y_k)\cap S)-\delta_k=\lambda(F_c(y_k))-\delta_k\ge\lambda(F_c(y))-2\delta_k ;
\]
so $\lambda(F_c(y)\cap S)=\lambda(F_c(y))$ and $F_c(y)\subseteq S$ (Lemma~\ref{c0:lem:lambda}(3)). In (2), $\mathrm d(F_c(y),F_{c'}(y))\le\mathrm d(F_c(y),F_c(y_k))+\mathrm d(F_{c'}(y_k),F_{c'}(y))\le2\delta_k$, and (d) applies.

(3) Put $y=x\wedge S^\flat$. For every $t$, by Lemma~\ref{jt:lem:blat}(2) and modularity,
\[
 \lambda(x(t)\cap S)=\lambda(x(t))+\lambda(S)-\lambda(x(t)+S)\ge\operatorname{val}(x)+\lambda(S)-1.
\]
As $S^\flat(t)=S$ and $\mathbb P^1(K)$ is infinite, (BL6) gives $\operatorname{val}(y)\ge\operatorname{val}(x)+\lambda(S)-1$. By (2) and monotonicity,
\[
 F_c(y)=F_{c'}(y)\subseteq F_c(x)\cap F_{c'}(x),
\]
and $\lambda(F_c(x))=\lambda(F_{c'}(x))=\operatorname{val}(x)$; by (d),
\[
 \mathrm d(F_c(x),F_{c'}(x))\le2\operatorname{val}(x)-2\operatorname{val}(y)\le2(1-\lambda(S)).\qedhere
\]
\end{proof}

\begin{lemma}[Decomposition along split subspaces]\label{in:lem:dec}
Let $c$ be an integral grading, $S_1,\dots,S_r\in\mathfrak L$ split by $c$ with $W=S_1\oplus\dots\oplus S_r$, and $x\in\mathfrak A$ with $x(t)=\sum_k(x(t)\cap S_k)$ for all $t\in\mathbb P^1(K)$. Then
\[
 F_c(x)=\bigoplus_{k=1}^rF_c(x\wedge S_k^\flat),\qquad F_c(x)\cap S_k=F_c(x\wedge S_k^\flat)\quad(k\le r).
\]
\end{lemma}

\begin{proof}
Put $P_k=F_c(x\wedge S_k^\flat)$; by monotonicity and Lemma~\ref{in:lem:sub}(1), $P_k\subseteq F_c(x)\cap S_k$. For every $t$ the sum $x(t)=\sum_k(x(t)\cap S_k)$ is direct, so $\operatorname{val}(x)=\lambda(x(t))=\sum_k\lambda(x(t)\cap S_k)$ (Lemma~\ref{c0:lem:lambda}(2)).

Given $\varepsilon>0$, by (BL6) all but finitely many $t$ satisfy $|\lambda(x(t)\cap S_k)-\operatorname{val}(x\wedge S_k^\flat)|\le\varepsilon$ for all $k$; as $\mathbb P^1(K)$ is infinite, $|\operatorname{val}(x)-\sum_k\operatorname{val}(x\wedge S_k^\flat)|\le r\varepsilon$. Hence, the $P_k\subseteq S_k$ being independent,
\[
 \lambda\Bigl(\sum_kP_k\Bigr)=\sum_k\lambda(P_k)=\sum_k\operatorname{val}(x\wedge S_k^\flat)=\operatorname{val}(x)=\lambda(F_c(x)),
\]
and $\sum_kP_k\subseteq F_c(x)$ gives $F_c(x)=\bigoplus_kP_k$ (Lemma~\ref{c0:lem:lambda}(3)). For $v\in F_c(x)\cap S_k$ write $v=\sum_lv_l$ with $v_l\in P_l\subseteq S_l$; the uniqueness of components in $W=\bigoplus_lS_l$ gives $v=v_k\in P_k$.
\end{proof}

\begin{lemma}[Integral translation]\label{in:lem:shift}
Let $c=(z,z')$ and $c'$ be integral gradings and $k\in\Z$ with $c'=(\tau_kz,\tau_{-k}z')$. Then $F_{j,s,c'}=F_{j,s,c}$; hence $E_{j,s,c'}(\xi)=E_{j,s,c}(\xi)$ for $\xi\in\mathfrak B$.
\end{lemma}

\begin{proof}
As $c=(\tau_{-k}z_{c'},\tau_kz'_{c'})$, we may assume $k\ge0$. Let $R$ be the range of $c$; $\tau_kz$ is $(R+k)$-integral, so $c'$ has range $R'=R+k$. Since $(p^i\cdot\tau_kz)_{\ge a}=z_{\ge a/p^i-k}=(\tau_{p^ik}(p^i\cdot z))_{\ge a}$, $p^i\cdot c'$ is the translate of $p^i\cdot c$ by $p^ik\ge0$.

By the uniqueness in Lemma~\ref{ie:lem:wpt}(1) it suffices to prove $E_{t,c'}(\mathfrak b)=E_{t,c}(\mathfrak b)$ for every graded system $\mathfrak b$, $t\in\mathbb P^1(K)$ and $k\ge0$: then $F_{j,s,c}$ has the properties of Proposition~\ref{ie:inp:wev} for $c'$. Let $Q'_l$ $(0\le l\le2R')$ be the spaces of Definition~\ref{ie:def:wev} for $c'$. For all $i,l$,
\[
 (\tau_kz)_{\ge R'-i+[i<l]}=z_{\ge R-i+[i<l]},\qquad(\tau_kz)_{\ge R'-l+1}=z_{\ge R-l+1},\qquad(\tau_{-k}z')_{\ge l-R'}=z'_{\ge l-R}.
\]
For $l\le2R$, $Q'_l$ is therefore the expression of Lemma~\ref{iw:lem:fin}(1) for $c$ with $q=2R'+1$, so $Q'_l=Q_l$. For $2R<l\le2R'$, Lemma~\ref{iw:lem:fin}(3) for $c'$ gives
\[
 Q'_l\subseteq W^{c'}_{R'-l}=(\tau_kz)_{\ge R'-l}\cap(\tau_{-k}z')_{\ge l-R'}=W^c_{R-l}=0,
\]
as $R-l<-R$ (Lemma~\ref{iw:lem:bands}). Hence
\[
 E_{t,c'}(\mathfrak b)=\sum_{l\le2R}Q_l=E_{t,c}(\mathfrak b).
\]
\end{proof}

\begin{lemma}[Distances from step distances]\label{in:lem:clip}
Let $x,y$ be points with $\operatorname{law}(x)=\operatorname{law}(y)=\mu$, $\eta\ge0$ with $\mathrm d(x_{\ge u},y_{\ge u})\le\eta$ for all $u\in\R$, and $A\ge0$. Then
\[
 \operatorname{dist}(x,y)\le2T_A(\mu)+2A\sqrt\eta,\qquad T_A(\mu)=\Bigl(\int(|u|-A)_+^2\,d\mu\Bigr)^{1/2}.
\]
\end{lemma}

\begin{proof}
Let $\nu=\nu_{x,y}$, with marginals $\mu$ (Lemma~\ref{rp:lem:coupling}). By Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(x,y)^2=\int u^2\,d\mu+\int v^2\,d\mu-2\int uv\,d\nu=\int(u-v)^2\,d\nu.
\]
Let $\varphi=\operatorname{cl}_A$; then $|u-\varphi(u)|=(|u|-A)_+$ and $\varphi(u)=-A+\int_{-A}^A[u\ge s]\,ds$. By Minkowski's inequality in $L^2(\nu)$,
\[
 \operatorname{dist}(x,y)\le\|u-\varphi(u)\|+\|\varphi(u)-\varphi(v)\|+\|\varphi(v)-v\|=2T_A(\mu)+\|\varphi(u)-\varphi(v)\| .
\]
As $|\varphi(u)-\varphi(v)|\le\int_{-A}^A|[u\ge s]-[v\ge s]|\,ds\le2A$, Tonelli's theorem and Lemma~\ref{rp:lem:metric}(1) give
\[
 \int(\varphi(u)-\varphi(v))^2\,d\nu\le2A\int_{-A}^A\nu\bigl(\{[u\ge s]\ne[v\ge s]\}\bigr)\,ds=2A\int_{-A}^A\mathrm d(x_{\ge s},y_{\ge s})\,ds\le4A^2\eta .\qedhere
\]
\end{proof}

\begin{proposition}[Splitting and locality of weighted evaluation]\label{im:inp:band}
Let $j\in\N$, $s\in\mathbb P^1(K)$, $\xi\in\mathfrak B$ and $c,c'$ integral gradings on $\mathcal M$.
\begin{enumerate}
\item If $(n,n')$ is a pair of opposite points, $\xi(t)$ is split by $(n,n')$ for every $t\in\mathbb P^1(K)$, and $z_c,z'_c$ are split by $(n,n')$, then $E_{j,s,c}(\xi)$ is split by $(n,n')$.
\item If $e$ is an integral grading, $\xi(t)$ is split by $e$ for every $t\in\mathbb P^1(K)$, $m\in\Z$, and $c,c'$ agree on the band $m$ of $e$, then $E_{j,s,c}(\xi)_{\ge a}\cap W^e_m=E_{j,s,c'}(\xi)_{\ge a}\cap W^e_m$ for all $a\in\R$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $a\in\R$ and $x=\xi_{\ge a}\in\mathfrak A$, so
\[
 x(t)=\xi(t)_{\ge a},\qquad E_{j,s,c}(\xi)_{\ge a}=F_c(x).
\]

(1) By Lemma~\ref{te:lem:split}(2), $n,n'$ are split by $c$, hence so are their steps. Let $C$ be the cells of $(n,n')$ and $B_0$ the countable set of atoms of $\operatorname{law}(n)$. For $b\notin B_0$, $C(\{b\})=0$, so $S_1=n_{\ge b}=C([b,\infty))$ and $S_2=n'_{\ge-b}=C((-\infty,b])=C((-\infty,b))$ satisfy $S_1\cap S_2=C(\varnothing)=0$, $S_1+S_2=C(\R)=W$, and $x(t)=(x(t)\cap S_1)+(x(t)\cap S_2)$ by Lemma~\ref{gm:lem:cells}(1).

Lemma~\ref{in:lem:dec} gives $F_c(x)=(F_c(x)\cap C([b,\infty)))+(F_c(x)\cap C(\R\smallsetminus[b,\infty)))$, i.e.\ $\delta_{F_c(x)}([b,\infty))=0$ in the notation of the proof of Lemma~\ref{gm:lem:cells}, for all $b\notin B_0$. By \eqref{gm:eq:cellsplit}, $\langle\mathbb 1_{F_c(x)},n\rangle+\langle\mathbb 1_{F_c(x)},n'\rangle=0$, i.e.\ $F_c(x)$ is split by $(n,n')$.

(2) Let $R_e$ be the range of $e$; for $|m|>R_e$, $W^e_m=0$. By Lemma~\ref{te:lem:split}(2), $z_e,z'_e$ are split by $c$ and by $c'$; so are their steps and, by the remark before \eqref{im:eq:meet}, $W^e_i=(z_e)_{\ge i}\cap(z'_e)_{\ge-i}$. Hence $c,c'$ agree on $S=W^e_m$. As $x(t)$ is split by $e$, $x(t)=\sum_i(x(t)\cap W^e_i)$ (Lemma~\ref{op:lem:grade}), and $W=\bigoplus_{|i|\le R_e}W^e_i$. Lemma~\ref{in:lem:dec} for $c$ and for $c'$ and Lemma~\ref{in:lem:sub}(2) give
\[
 F_c(x)\cap W^e_m=F_c(x\wedge S^\flat)=F_{c'}(x\wedge S^\flat)=F_{c'}(x)\cap W^e_m.\qedhere
\]
\end{proof}

For $J\ge1$, $i<J$ and $m\in\Z$ put $\tau_{im}=\frac{i-m}J-\bigl\lfloor\frac{i-m}J\bigr\rfloor\in[0,1)$ and $t_{im}=\bigl\lfloor\frac{i-m}J\bigr\rfloor$, so that $\tau_{im}+t_{im}=\frac{i-m}J$.

\begin{proposition}[Averaging over band offsets]\label{im:inp:avg}
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $\varepsilon>0$. There are $\rho_0\in\N$ and $J\ge1$ such that for all $\rho\ge\rho_0$ and $j\in\N$ there are $\kappa>0$, $R\in\N$, a $\kappa$-rounding $e$ of range $R$ of $(V_X,V'_X)$ and integral gradings $c_0,\dots,c_{J-1}$ such that $c_i$ and $c^+_{j,\tau_{im},\rho}(X)$ agree on the band $m$ of $e$ for all $i<J$, $m\in\Z$, and
\[
 \sum_{i<J}\operatorname{dist}\bigl(E_{j,0,c_i}(\mathfrak J_X),E^-_{j,i/J,\rho}(X)\bigr)\le J\varepsilon .
\]
\end{proposition}

\begin{proof}
Let $\mu=\operatorname{law}(\mathfrak J_X)$, $\gamma_l=\operatorname{law}(x_l)$ $(l=0,1)$, $T_A=T_A(\mu)$ as in Lemma~\ref{in:lem:clip}, and
\[
 \omega(\rho)=\gamma_0(\{|u|\ge\rho-1\})+\gamma_1(\{|u|\ge\rho-1\}).
\]
As $\int u^2\,d\mu<\infty$, $T_A\to0$ $(A\to\infty)$ and $\omega(\rho)\to0$ $(\rho\to\infty)$ by dominated convergence.

Choose $A\ge0$ with $T_A\le\varepsilon/8$, an integer $J\ge\max(1,64A^2/\varepsilon^2)$, and $\rho_0\ge1$ with $\omega(\rho)\le1/J$ for $\rho\ge\rho_0$. Let $\rho\ge\rho_0$, $j\in\N$, $q=p^j$, $\kappa=Jq$, $R=2\rho Jq$, and let $C,\nu,a,b$ be as in Lemma~\ref{in:lem:two} for $(X,j)$.

Put $g=\operatorname{cl}_R(\lfloor\kappa(a+b)\rfloor)$ and $e=c_g$, a $\kappa$-rounding of range $R$ of $(V_X,V'_X)$ with $W^e_m=C(\{g=m\})$ (Lemmas~\ref{in:lem:two}(3), \ref{in:lem:fun}(1)). With $\tau_{ig}$, $t_{ig}$ evaluated at $m=g(a,b)$ define the Borel functions on $\R^2$
\[
 h_i=\operatorname{cl}_{\rho q}(\lfloor qa+\tau_{ig}\rfloor),\qquad h^\sharp_i=h_i+t_{ig},\qquad f_i=\operatorname{cl}_{\rho q}(\lfloor-qb+i/J\rfloor)\qquad(i<J),
\]
integer valued with $|h_i|,|f_i|\le\rho q$, $|h^\sharp_i|\le\rho q+R+1$, and put $c_i=c_{h_i}$.

\emph{Agreement.} By Lemma~\ref{in:lem:two}(2), $c^+_{j,\tau_{im},\rho}(X)=c_{h^{(m)}}$ with $h^{(m)}=\operatorname{cl}_{\rho q}(\lfloor qa+\tau_{im}\rfloor)$, and $h^{(m)}=h_i$ on $\{g=m\}$. By Lemma~\ref{in:lem:fun}(1), (3), the points of $c_i$ and $c^+_{j,\tau_{im},\rho}(X)$ are split by $e$ and the two gradings agree on $W^e_m$; so they agree on the band $m$ of $e$.

Also $c^-_{j,i/J,\rho}(X)=c_{f_i}$ (Lemma~\ref{in:lem:two}(2)), so $E^-_{j,i/J,\rho}(X)=E_{j,0,c_{f_i}}(\mathfrak J_X)$.

\emph{Step 1: $E_{j,0,c_i}(\mathfrak J_X)=E_{j,0,c_{h^\sharp_i}}(\mathfrak J_X)$.} The fibres $\mathfrak J_X(t)$ are split by $e$ (Lemma~\ref{im:lem:sys}(2)), and the points of $c_i$, $c_{h^\sharp_i}$ are split by $e$ (Lemma~\ref{in:lem:fun}(1)); by Proposition~\ref{im:inp:band}(1) for $(n,n')=(z_e,z'_e)$, both evaluations are split by $e$, so each of their steps $T$ is $T=\bigoplus_m(T\cap W^e_m)$ (Lemma~\ref{op:lem:grade}).

Fix $m$. By Lemma~\ref{in:lem:fun}(2) and Lemma~\ref{in:lem:shift},
\[
 E_{j,0,c_{h_i+t_{im}}}(\mathfrak J_X)=E_{j,0,c_i}(\mathfrak J_X).
\]
As $h_i+t_{im}=h^\sharp_i$ on $\{g=m\}$, $c_{h_i+t_{im}}$ and $c_{h^\sharp_i}$ agree on the band $m$ of $e$ (Lemma~\ref{in:lem:fun}(1), (3)), and Proposition~\ref{im:inp:band}(2) gives, for all $a$,
\[
 E_{j,0,c_{h^\sharp_i}}(\mathfrak J_X)_{\ge a}\cap W^e_m=E_{j,0,c_{h_i+t_{im}}}(\mathfrak J_X)_{\ge a}\cap W^e_m=E_{j,0,c_i}(\mathfrak J_X)_{\ge a}\cap W^e_m .
\]
Summing over $m$ gives Step~1.

\emph{Step 2: the sets of disagreement.} Let $G_i=\{h^\sharp_i=f_i\}$ and $G'=\{|a|<\rho-1,\ |b|<\rho-1\}$. Let $(a,b)\in G'$. Then $|\kappa(a+b)|<2Jq(\rho-1)=R-2Jq$, so $g=\lfloor\kappa(a+b)\rfloor=:m$ and $r=\kappa(a+b)-m\in[0,1)$. As $|qa|,|qb|<q(\rho-1)\in\Z$ and $\tau_{im},i/J\in[0,1)$, the floors $\lfloor qa+\tau_{im}\rfloor$, $\lfloor-qb+i/J\rfloor$ lie in $[-q(\rho-1),q(\rho-1)]$, so the clippings are inactive; with $-qb=qa-(m+r)/J$ and $y_i=qa+(i-m)/J$,
\[
 h^\sharp_i=\lfloor qa+\tau_{im}\rfloor+t_{im}=\lfloor y_i\rfloor,\qquad f_i=\lfloor y_i-r/J\rfloor .
\]
\[
 (a,b)\notin G_i \Longrightarrow y_i-\lfloor y_i\rfloor<r/J<1/J.
\]
For $i<i'<J$,
\[
 y_{i'}-y_i=(i'-i)/J\in[1/J,1-1/J],
\]
so the fractional parts of $y_i,y_{i'}$ are not both in $[0,1/J)$. Hence $\sum_{i<J}\mathbb 1_{\R^2\smallsetminus G_i}\le1$ on $G'$, and $\le J$ everywhere; as $\nu(\R^2\smallsetminus G')\le\omega(\rho)$ (Lemma~\ref{in:lem:two}(1)),
\[
 \sum_{i<J}\nu(\R^2\smallsetminus G_i)\le1+J\omega(\rho)\le2 .
\]

\emph{Step 3: distances.} By Lemma~\ref{in:lem:fun}(3), $c_{h^\sharp_i}$ and $c_{f_i}$ agree on $C(G_i)$, and $\lambda(C(G_i))=\nu(G_i)$. By Lemma~\ref{in:lem:sub}(3), for all $u\in\R$ the steps at $u$ of $E_{j,0,c_{h^\sharp_i}}(\mathfrak J_X)$ and $E_{j,0,c_{f_i}}(\mathfrak J_X)$ have distance at most $\eta_i=2\nu(\R^2\smallsetminus G_i)$; both points have law $\mu$ (Lemma~\ref{ie:lem:wpt}(2)). By Step~1 and Lemma~\ref{in:lem:clip},
\[
 \operatorname{dist}\bigl(E_{j,0,c_i}(\mathfrak J_X),E^-_{j,i/J,\rho}(X)\bigr)\le2T_A+2A\sqrt{\eta_i}.
\]
By the Cauchy--Schwarz inequality and Step~2, $\sum_i\sqrt{\eta_i}\le(J\sum_i\eta_i)^{1/2}\le2\sqrt J$. Hence, as $\sqrt J\ge8A/\varepsilon$,
\[
 \sum_{i<J}\operatorname{dist}\bigl(E_{j,0,c_i}(\mathfrak J_X),E^-_{j,i/J,\rho}(X)\bigr)\le2JT_A+4A\sqrt J\le\frac{J\varepsilon}4+\frac{J\varepsilon}2\le J\varepsilon .\qedhere
\]
\end{proof}

\emph{The remaining assertion.} The following statement concerns only weighted evaluation on the bundle lattice.

\begin{proposition}[Refining an evaluation with band offsets]\label{im:inp:fine}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $\rho\in\N$ and $\varepsilon>0$. There is $j_0\in\N$ such that for every $j\ge j_0$, every integral grading $e$ such that $X^\circ(s)$ $(s\in\mathsf P)$, $x_0$ and $x'_0$ are split by $e$, every $\tau:\Z\to[0,1)$ and every integral grading $c$ such that $c$ and $c^+_{j,\tau(m),\rho}(X)$ agree on the band $m$ of $e$ for every $m\in\Z$, there is $j_1\in\N$ with
\[
 \operatorname{dist}\Bigl(E^+_{j',0,\rho}(X),\,\bigl(D_{c^+_{j',0,\rho}(X)}\bigr)_*E_{j,0,c}(\mathfrak J_X)\Bigr)\le\varepsilon\qquad(j'\ge j_1).
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{if:sss:fine}.
\end{proof}

\begin{proposition}[Refining weighted evaluation]\label{im:prop:refine}
The assertion of Proposition~\ref{ie:inp:refine} holds, with $D=D_{c^+_{j',0,\rho}(X)}$.
\end{proposition}

\begin{proof}
Let $X$, $\varepsilon$, $j_0$, $\rho_0$ be as in Proposition~\ref{ie:inp:refine}. Let $\rho_1,J$ be given by Proposition~\ref{im:inp:avg} for $(X,\varepsilon/2)$; put $\rho=\max(\rho_0,\rho_1)$. Let $j_1$ be given by Proposition~\ref{im:inp:fine} for $(X,\rho,\varepsilon/2)$; put $j=\max(j_0,j_1)$. Proposition~\ref{im:inp:avg} for $(\rho,j)$ gives $\kappa,R,e,c_0,\dots,c_{J-1}$ with
\[
 \sum_{i<J}\operatorname{dist}\bigl(E_{j,0,c_i}(\mathfrak J_X),E^-_{j,i/J,\rho}(X)\bigr)\le\tfrac{J\varepsilon}2 ,
\]
so there is $i<J$ with $\operatorname{dist}(E_{j,0,c_i}(\mathfrak J_X),E^-_{j,i/J,\rho}(X))\le\varepsilon/2$; put $\theta'=i/J\in[0,1)$. The hypotheses of Proposition~\ref{im:inp:fine} hold for $(j,e,c_i,\tau)$ with $\tau(m)=\tau_{im}\in[0,1)$: as $e$ is a $\kappa$-rounding of $(V_X,V'_X)$, Lemma~\ref{im:lem:sys}(2) shows that $X^\circ(s)$ $(s\in\mathsf P)$, $x_0$, $x'_0$ are split by $e$; by Proposition~\ref{im:inp:avg}, $c_i$ and $c^+_{j,\tau_{im},\rho}(X)$ agree on the band $m$ of $e$ for every $m\in\Z$.

As $j\ge j_1$, Proposition~\ref{im:inp:fine} gives $j_2$; put $j'=\max(j_0,j_2)$ and $D=D_{c^+_{j',0,\rho}(X)}$, so that
\[
 \operatorname{dist}\bigl(E^+_{j',0,\rho}(X),D_*E_{j,0,c_i}(\mathfrak J_X)\bigr)\le\tfrac\varepsilon2 .
\]
By Lemma~\ref{im:lem:assoc}(1),(4), $D$ is a weak map with $D_*x=x$ for every point $x$ split by $(x_0,x'_0)$, as $c^+_{j',0,\rho}(X)=c_{j',0,\rho}(x_0,x'_0)$. By the triangle inequality and Lemma~\ref{im:lem:assoc}(3),
\[
 \operatorname{dist}\bigl(E^+_{j',0,\rho}(X),D_*E^-_{j,\theta',\rho}(X)\bigr)\le\tfrac\varepsilon2+\operatorname{dist}\bigl(E_{j,0,c_i}(\mathfrak J_X),E^-_{j,\theta',\rho}(X)\bigr)\le\varepsilon ,
\]
with $\rho\ge\rho_0$ and $j,j'\ge j_0$.
\end{proof}

\begin{proposition}[Matching of the two plane evaluations]\label{im:prop:match}
The assertion of Proposition~\ref{ie:inp:match} holds, with $\theta'=\theta$.
\end{proposition}

\begin{proof}
Let $d$, $X$, $X'$, $z$, $\varepsilon$ be as in Proposition~\ref{ie:inp:match}, $V=V_X$, $V'=V'_X$ and $r=\|z\|$. By Lemma~\ref{im:lem:sys}(3), $(d_*V,d_*V')=(V_{X'},V'_{X'})$, which is opposite (Lemma~\ref{im:lem:sys}(1) for $X'$), and $z$ is split by it. Let $\rho_0,J$ be given by Proposition~\ref{im:inp:avg} for $(X,\varepsilon/(r+1))$, and let $\rho\ge\rho_0$, $j\in\N$. Proposition~\ref{im:inp:avg} gives $\kappa,R,e,c_0,\dots,c_{J-1}$. Put
\[
 E_i=E_{j,0,c_i}(\mathfrak J_X),\qquad G_i=E^+_{j,i/J,\rho}(X),\qquad H_i=E^-_{j,i/J,\rho}(X)\qquad(i<J).
\]

\emph{Splitting.} By Lemma~\ref{im:lem:sys}(1),(2), the fibres $\mathfrak J_X(t)$ and the points $z_c,z'_c$ for $c=c_i$ (by the definition of agreement) and for $c=c^\pm_{j,\theta,\rho}(X)$ are split by $e$; by Proposition~\ref{im:inp:band}(1) for $(n,n')=(z_e,z'_e)$, $E_i$, $G_i$, $H_i$ are split by $e$.

By Lemma~\ref{im:lem:transport}(2) for $(n,n')=(V,V')$, $e'=d_*e$ is a $\kappa$-rounding of $(V_{X'},V'_{X'})$; so $z$ is split by $e'$, and by Lemma~\ref{im:lem:transport}(3) the points $d_*E_i$, $d_*G_i$ are split by $e'$ and
\[
 (d_*y)_{\ge a}\cap W^{e'}_m=d\bigl(y_{\ge a}\cap W^e_m\bigr)\qquad(y\in\{E_i,G_i\},\ a\in\R,\ m\in\Z).
\]

\emph{Permutation.} For $m\in\Z$ let $\sigma_m(i)\in\{0,\dots,J-1\}$ be the residue of $i-m$ modulo $J$; $\sigma_m$ is a bijection of $\{0,\dots,J-1\}$ and $\tau_{im}=\sigma_m(i)/J$. By Proposition~\ref{im:inp:avg}, $c_i$ and $c^+_{j,\sigma_m(i)/J,\rho}(X)$ agree on the band $m$ of $e$, so by Proposition~\ref{im:inp:band}(2),
\[
 (E_i)_{\ge a}\cap W^e_m=(G_{\sigma_m(i)})_{\ge a}\cap W^e_m,
\]
and by the display above $(d_*E_i)_{\ge a}\cap W^{e'}_m=(d_*G_{\sigma_m(i)})_{\ge a}\cap W^{e'}_m$. Lemma~\ref{im:lem:perm} on $\mathcal M'$ for $e'$, $x_i=d_*E_i$, $y_i=d_*G_i$ and $z$ gives
\begin{equation}\label{im:eq:perm}
 \sum_{i<J}\langle d_*E_i,z\rangle=\sum_{i<J}\langle d_*G_i,z\rangle .
\end{equation}

\emph{Averaging.} By Lemma~\ref{j3:lem:quad} (second inequality, for $\mathfrak L'$) and \eqref{tn:eq:mono},
\[
 \langle d_*H_i,z\rangle-\langle d_*E_i,z\rangle\le r\operatorname{dist}(d_*H_i,d_*E_i)\le r\operatorname{dist}(H_i,E_i).
\]
Summing over $i<J$, with \eqref{im:eq:perm} and Proposition~\ref{im:inp:avg},
\[
 \sum_{i<J}\bigl(\langle d_*H_i,z\rangle-\varepsilon\bigr)\le\sum_{i<J}\langle d_*G_i,z\rangle+\frac{rJ\varepsilon}{r+1}-J\varepsilon\le\sum_{i<J}\langle d_*G_i,z\rangle .
\]
Hence there is $i<J$ with $\langle d_*H_i,z\rangle-\varepsilon\le\langle d_*G_i,z\rangle$, which is the assertion of Proposition~\ref{ie:inp:match} for $\theta=\theta'=i/J\in[0,1)$.
\end{proof}

By Propositions~\ref{im:prop:refine} and~\ref{im:prop:match}, Proposition~\ref{ie:inp:match} holds without further hypothesis, and so does Proposition~\ref{ie:inp:refine}, by Proposition~\ref{im:inp:fine} (\S\ref{if:sss:fine}); Proposition~\ref{im:inp:band}(2) is used only in Proposition~\ref{im:prop:match} and in the proof of Proposition~\ref{im:inp:avg}.

\section{Band offsets and interpolating elements}\label{nf:heading452}
\sectionopening{In this section, we refine the evaluation by keeping track of the offsets of the bands and then construct interpolating elements. We begin in \S\ref{if:sss:fine} with refining weighted evaluation with band offsets.}

\subsection{Refining weighted evaluation with band offsets}\label{if:sss:fine}
We prove the assertion of Proposition~\ref{im:inp:fine} of \S\ref{im:sss:match}. On a finite decomposition of $W$ we regrade subspaces by integer valued functions, through the associated gradings of Definition~\ref{im:def:assoc}, and bound the distance between the two orders of two regradings by a potential (Lemma~\ref{if:lem:reg}); a regrading by a coarser function is absorbed by a finer one, up to the length of the cells where the orders disagree (Lemma~\ref{if:lem:coarse}).

The weighted evaluation of a $k$-fold Frobenius descent for the weights $p^k\chi+\omega$ is the regrading by $\omega$ and then by $-\chi$ of one subspace attached to the jets of the system (Lemma~\ref{if:lem:succ}). The bands of $e$ and the cells of $(x_0,x'_0)$ give a common decomposition (Lemma~\ref{if:lem:cells}); on it we compare the two evaluations of the statement step by step for the regular graded systems of an approximating element (Lemma~\ref{if:lem:step}), and Lemma~\ref{in:lem:clip} gives the distance of points.

We keep the setting and notation of \S\S\ref{ie:sss:inc}, \ref{iw:sss:wev} and~\ref{im:sss:match}: the gradings $c_h$ of a cell system (Lemmas~\ref{in:lem:fun}, \ref{in:lem:id}), the maps $F_c=F_{j,0,c}$ of Proposition~\ref{ie:inp:wev} (unique by Lemma~\ref{ie:lem:wpt}(1)), the associated gradings $D_c$ (Definition~\ref{im:def:assoc}, Lemma~\ref{im:lem:assoc}, \eqref{im:eq:proj}), Lemmas~\ref{in:lem:sub}, \ref{in:lem:dec}, \ref{in:lem:clip}, the finite weighted evaluations (Definition~\ref{ie:def:wev}, Lemmas~\ref{iw:lem:bands}, \ref{iw:lem:fin}), jets and the Frobenius descent (Definition~\ref{j3:def:jet}, Lemmas~\ref{j3:lem:jet}, \ref{j3:lem:phi}, \ref{j4:lem:down}, \ref{j2:lem:pull}, \ref{j2:lem:A1}), decompositions and graded subspaces (\S\ref{gm:sss:sat}, before Lemma~\ref{gm:lem:graded}; Lemma~\ref{gm:lem:graded}), cell systems and their projections (\S\ref{gm:sss:fcalc}, Lemma~\ref{gm:lem:fcalc}, Lemma~\ref{cm:lem:fsdim}), the cells of an opposite pair (Proposition~\ref{op:prop:cells}, Lemma~\ref{gm:lem:cells}), Lemma~\ref{te:lem:split}, the interpolating elements of Theorem~\ref{j5:thm:JT4} with Lemma~\ref{j5:lem:sys} and Proposition~\ref{j5:prop:fin}, and Lemmas~\ref{rp:lem:monotone}, \ref{rp:lem:end}, \ref{c0:lem:lambda}, \ref{lem:symdist}.

Recall $\lambda(W)=1$, $\mathrm d(A,B)=\lambda(A)+\lambda(B)-2\lambda(A\cap B)$, and $\mathrm d(A,B)=\lambda(B)-\lambda(A)$ for $A\subseteq B$ (Lemma~\ref{c0:lem:lambda}(2)). For $u\in\R$ let $\{u\}=u-\lfloor u\rfloor$.

\emph{Regrading on a decomposition.} Let $\mathcal W=(W_k)_{k\in I}$ be a decomposition of $W$. For $A\subseteq I$ put $W_A=\sum_{k\in A}W_k$ and let $e_A$ be the projection onto $W_A$ along $W_{I\smallsetminus A}$; it is definable (Lemma~\ref{cm:lem:fsdim}(2)), $e_A=\sum_{k\in A}e_{\{k\}}$ and $e_Ae_{A'}=e_{A\cap A'}$.

The map $A\mapsto W_A$ is a cell system over $(I,2^I,\mu_{\mathcal W})$, $\mu_{\mathcal W}(A)=\lambda(W_A)$: $W_I=W$, $W_A+W_{A'}=W_{A\cup A'}$ and $W_A\cap W_{A'}=W_{A\cap A'}$ ($W_A$ is graded, so $W_A\cap\sum_{k\in A'}W_k=\sum_{k\in A'}(W_A\cap W_k)$; paragraph \emph{Decompositions} of \S\ref{gm:sss:sat}, before Lemma~\ref{gm:lem:graded}), and $\mu_{\mathcal W}(A)=\sum_{k\in A}\lambda(W_k)$ (Lemma~\ref{gm:lem:graded}(1) for $T=W_A$) is a probability measure, $\mu_{\mathcal W}(I)=\lambda(W)=1$.

For $f:I\to\Z$ we write $W_{f\ge n}=W_{\{f\ge n\}}$, $e_{f=n}=e_{\{f=n\}}$, and so on. By Lemma~\ref{in:lem:fun}(1), $c_f$ is an integral grading of range $\max|f|$ with $(z_{c_f})_{\ge a}=W_{f\ge a}$, $(z'_{c_f})_{\ge a}=W_{f\le-a}$ and bands $W^{c_f}_n=W_{f=n}$. Put $R_f=D_{c_f}$ on $\mathfrak L$. The projection onto $W^{c_f}_n$ along the other bands is $e_{f=n}$, so by \eqref{im:eq:proj}
\begin{equation}\label{if:eq:R}
 R_f(Z)=\bigoplus_{n\in\Z}e_{f=n}\bigl(Z\cap W_{f\ge n}\bigr)\qquad(Z\in\mathfrak L).
\end{equation}
Thus $R_f$ depends only on the spaces $W_{f=n}$ $(n\in\Z)$. A subspace $S\in\mathfrak L$ is \emph{graded} if $S=\sum_k(S\cap W_k)$; for a partition $(I_m)_{m\in M}$ of $I$, $S$ is \emph{graded for $(I_m)$} if $S=\sum_m(S\cap W_{I_m})$, i.e.\ graded for the decomposition $(W_{I_m})_m$. For $r\in\N$ and $|f|\le r$ put
\[
 P^r_f(Z)=\sum_{n=1-r}^{r}\lambda\bigl(Z\cap W_{f\ge n}\bigr)\qquad(Z\in\mathfrak L).
\]

\begin{lemma}[Regrading]\label{if:lem:reg}
Let $f,g:I\to\Z$, $r\in\N$ with $|f|\le r$, and $Y,Z\in\mathfrak L$.
\begin{enumerate}
\item $R_f$ is monotone, $\lambda(R_fZ)=\lambda(Z)$ and $\mathrm d(R_fY,R_fZ)\le\mathrm d(Y,Z)$; $R_fZ$ is graded for $(f^{-1}(n))_{n\in\Z}$; $R_fS=S$ for graded $S$.
\item $\lambda(R_gZ\cap W_A)\ge\lambda(Z\cap W_A)$ for $A\subseteq I$; hence $P^r_f(R_gZ)\ge P^r_f(Z)$. Moreover $|P^r_f(Y)-P^r_f(Z)|\le2r\,\mathrm d(Y,Z)$.
\item If $B\subseteq I$ and $f=g$ on $I\smallsetminus B$, then $\mathrm d(R_fZ,R_gZ)\le2\lambda(W_B)$.
\item $\mathrm d(R_fR_gZ,R_gR_fZ)\le2\bigl(P^r_f(R_gZ)-P^r_f(Z)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{im:lem:assoc}(1), $R_f$ is monotone and preserves $\lambda$. By Lemma~\ref{lem:symdist},
\[
 \mathrm d(R_fY,R_fZ)\le\mathrm d(R_fY,R_f(Y\cap Z))+\mathrm d(R_f(Y\cap Z),R_fZ)=\lambda(Y)+\lambda(Z)-2\lambda(Y\cap Z)=\mathrm d(Y,Z).
\]
By Lemma~\ref{im:lem:assoc}(2), $R_fZ$ is split by $c_f$, i.e.\ $R_fZ=\sum_n(R_fZ\cap W_{f=n})$. A graded $S$ satisfies $S=\sum_n(S\cap W_{f=n})$, so it is split by $c_f$ and $R_fS=S$ (Lemma~\ref{im:lem:assoc}(2)).

(2) $W_A$ is graded, so $R_g(Z\cap W_A)\subseteq R_gZ\cap R_gW_A=R_gZ\cap W_A$ by (1), and $\lambda(R_g(Z\cap W_A))=\lambda(Z\cap W_A)$. Sum over $A=\{f\ge n\}$. For $F\in\mathfrak L$, by modularity,
\begin{align*}
 \lambda(Y\cap F)-\lambda(Z\cap F)&\le\lambda(Y\cap F)-\lambda(Y\cap Z\cap F)\\
 &=\lambda\bigl((Y\cap F)+(Y\cap Z)\bigr)-\lambda(Y\cap Z)\le\lambda(Y)-\lambda(Y\cap Z)\le\mathrm d(Y,Z),
\end{align*}
and symmetrically; $P^r_f$ has $2r$ terms.

(3) Put $U=Z\cap W_{I\smallsetminus B}$. For $u\in W_{I\smallsetminus B}$, $u\in W_{f\ge n}\iff u\in W_{g\ge n}$ and $e_{f=n}u=e_{g=n}u$, as $\{f\ge n\}\smallsetminus B=\{g\ge n\}\smallsetminus B$ and $\{f=n\}\smallsetminus B=\{g=n\}\smallsetminus B$; so $R_fU=R_gU$ by \eqref{if:eq:R}. By modularity and $W=W_B\oplus W_{I\smallsetminus B}$,
\[
 \lambda(U)\ge\lambda(Z)+\lambda(W_{I\smallsetminus B})-1=\lambda(Z)-\lambda(W_B).
\]
As $R_fU\subseteq R_fZ\cap R_gZ$,
\[
 \mathrm d(R_fZ,R_gZ)\le2\lambda(Z)-2\lambda(R_fU)=2\lambda(Z)-2\lambda(U)\le2\lambda(W_B).
\]

(4) Put $A=R_fR_gZ$, $B=R_gR_fZ$ and, for $-r\le n\le r$, $S_n=Z\cap W_{f\ge n}$, $U_n=R_gS_n$, $C_n=e_{f=n}U_n$.

$C_n\subseteq A$: by (1), $U_n\subseteq R_gZ\cap R_gW_{f\ge n}=R_gZ\cap W_{f\ge n}$, so $C_n\subseteq e_{f=n}(R_gZ\cap W_{f\ge n})\subseteq A$ by \eqref{if:eq:R}.

$C_n\subseteq B$: $e_{f=n}$ commutes with $e_{g=l}$ and maps $W_{g\ge l}$ into itself, so by \eqref{if:eq:R} for $g$
\[
 e_{f=n}R_gS_n=\sum_le_{g=l}e_{f=n}(S_n\cap W_{g\ge l})\subseteq\sum_le_{g=l}(e_{f=n}S_n\cap W_{g\ge l})=R_g(e_{f=n}S_n),
\]
with $e_{f=n}S_n\in\mathfrak L$ (Lemma~\ref{rp:lem:end}(1)); and $e_{f=n}S_n\subseteq R_fZ$ by \eqref{if:eq:R}, so $C_n\subseteq R_gR_fZ=B$ by (1).

Lengths: $C_n\subseteq W_{f=n}$, so the $C_n$ are independent and $\lambda(A\cap B)\ge\sum_n\lambda(C_n)$. As $U_n\subseteq W_{f\ge n}$ and $W_{f\ge n}\cap\ker e_{f=n}=W_{f\ge n+1}$, (D3) in the proof of Lemma~\ref{cm:lem:fsdim}(1), (1) and $U_n\subseteq R_gZ$ give
\[
 \lambda(C_n)=\lambda(U_n)-\lambda(U_n\cap W_{f\ge n+1})\ge\lambda(Z\cap W_{f\ge n})-\lambda(R_gZ\cap W_{f\ge n+1}).
\]
Summing over $-r\le n\le r$, with $W_{f\ge-r}=W$ and $W_{f\ge r+1}=0$: $\lambda(A\cap B)\ge\lambda(Z)+P^r_f(Z)-P^r_f(R_gZ)$. As $\lambda(A)=\lambda(B)=\lambda(Z)$,
\[
 \mathrm d(A,B)=2\lambda(Z)-2\lambda(A\cap B)\le2(P^r_f(R_gZ)-P^r_f(Z)).
\]
\end{proof}

\begin{lemma}[Coarser regrading]\label{if:lem:coarse}
Let $(I_m)_{m\in M}$ be a partition of $I$, $U\in\mathfrak L$ graded for $(I_m)$, $f,g:I\to\Z$ and $B\subseteq I$ with
\begin{equation}\label{if:eq:order}
 f(k)\le f(l)\ \Longrightarrow\ g(k)\le g(l)\qquad(m\in M,\ k,l\in I_m\smallsetminus B).
\end{equation}
\begin{enumerate}
\item There is $g':I\to\Z$ with $g'=g$ on $I\smallsetminus B$ and $R_fR_{g'}U=R_fU$.
\item $\mathrm d(R_fR_gU,R_fU)\le2\lambda(W_B)$, and $P^r_h(R_fU)\ge P^r_h(R_gU)-4r\lambda(W_B)$ for $r\in\N$ and $h:I\to\Z$ with $|h|\le r$.
\item If $B=\varnothing$ and also $g(k)\le g(l)\Rightarrow f(k)\le f(l)$ for $k,l$ in the same $I_m$, then $R_fU=R_gU$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $m\in M$ and $n\in\Z$ let $\psi_m(n)=\max\{g(l):l\in I_m\smallsetminus B,\ f(l)\le n\}$, and $\psi_m(n)=\min g(I)$ if this set is empty; $\psi_m$ is nondecreasing. Put $g'(k)=\psi_m(f(k))$ for $k\in I_m$. For $k\in I_m\smallsetminus B$, \eqref{if:eq:order} gives $g'(k)=g(k)$.

As $U$ and $W_{f\ge n}$ are graded for $(I_m)$, so is $U\cap W_{f\ge n}$ (Lemma~\ref{gm:lem:graded}(1)); by \eqref{if:eq:R} it suffices to show $e_{f=n}y\in R_fR_{g'}U$ for $y\in U\cap W_{I_m}\cap W_{f\ge n}$.

$I_m\cap f^{-1}(n)=\varnothing \Longrightarrow e_{f=n}y=0$. Otherwise put $v=\psi_m(n)$. For $k\in I_m$ with $f(k)\ge n$, $g'(k)\ge v$, with equality if $f(k)=n$. So $y\in U\cap W_{g'\ge v}$, $e_{g'=v}y\in R_{g'}U\cap W_{f\ge n}$, and $e_{f=n}e_{g'=v}y=e_{f=n}y$, as $I_m\cap\{f=n\}\subseteq\{g'=v\}$. By \eqref{if:eq:R}, $e_{f=n}y\in R_fR_{g'}U$.

Hence $R_fU\subseteq R_fR_{g'}U$; both have length $\lambda(U)$ (Lemma~\ref{if:lem:reg}(1)), and Lemma~\ref{c0:lem:lambda}(3) gives equality.

(2) By (1) and Lemma~\ref{if:lem:reg}(1), (3),
\[
 \mathrm d(R_fR_gU,R_fU)=\mathrm d(R_fR_gU,R_fR_{g'}U)\le\mathrm d(R_gU,R_{g'}U)\le2\lambda(W_B).
\]
By Lemma~\ref{if:lem:reg}(2), (3),
\[
 P^r_h(R_fU)=P^r_h(R_fR_{g'}U)\ge P^r_h(R_{g'}U)\ge P^r_h(R_gU)-2r\,\mathrm d(R_{g'}U,R_gU)\ge P^r_h(R_gU)-4r\lambda(W_B).
\]

(3) Let $y\in U\cap W_{I_m}\cap W_{f\ge n}$ with $I_m\cap f^{-1}(n)\ne\varnothing$. By the two implications, $g$ is constant, $=v$, on $I_m\cap f^{-1}(n)$, $I_m\cap\{f\ge n\}=I_m\cap\{g\ge v\}$ and $I_m\cap\{f=n\}=I_m\cap\{g=v\}$. So $y\in U\cap W_{g\ge v}$ and $e_{f=n}y=e_{g=v}y\in R_gU$. Hence $R_fU\subseteq R_gU$, and equality follows from the lengths.
\end{proof}

\emph{Jets at $0$.} Fix a chart $(\ell_0,m_0)$ at $0\in\mathsf P$ with $\ell_0,m_0\in\F_pX+\F_pY$; it exists as $0\in\mathbb P^1(\F_p)$. All jet spaces at $0$ below are formed in this chart; by Lemma~\ref{iw:lem:fin}(2) this does not change the finite weighted evaluations. For a decomposition $\mathcal W$, $R\in\N$, $\chi:I\to\Z$ with $|\chi|\le R$ and a graded system $\mathfrak b$ put $J=J_{2R+2}(\mathfrak b,0)$ and
\[
 Y_\chi(\mathfrak b)=\Psi_\chi\Bigl(J\cap\prod_{i<2R+2}W_{\chi\ge R-i}\Bigr),\qquad \Psi_\chi(v)=\sum_{i<2R+2}e_{\chi=R-i}v_i .
\]
It depends only on the spaces $W_{\chi=n}$.

\begin{lemma}[Successive grading]\label{if:lem:succ}
Let $\mathcal W$, $R$, $\chi$, $\mathfrak b$ be as above and $Y=Y_\chi(\mathfrak b)$.
\begin{enumerate}
\item $Y\in\mathfrak L$ and $\lambda(Y)=\operatorname{val}(\mathfrak b)$.
\item Let $k\in\N$, $D=p^k$, $\omega:I\to\Z$ with $0\le\omega\le D-1$ and $\kappa=D\chi+\omega$. Then $E_{0,c_\kappa}(\mathfrak b^{\downarrow k})=R_{-\chi}R_\omega Y$, with the $k$-fold Frobenius descent $\mathfrak b^{\downarrow k}$ (Lemma~\ref{j2:lem:pull}).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $U=J\cap\prod_iW_{\chi\ge R-i}$. $\Psi_\chi$ is a matrix over the definable maps; by (D3) in the proof of Lemma~\ref{cm:lem:fsdim}(1), $Y\in\mathfrak L$ and $\lambda(Y)=\lambda(U)-\lambda(U\cap\ker\Psi_\chi)$. For $v\in U$ the terms $e_{\chi=R-i}v_i\in W_{\chi=R-i}$ lie in independent spaces, so $\Psi_\chi v=0$ iff $v_i\in W_{\chi\ge R+1-i}$ for all $i$; hence $U\cap\ker\Psi_\chi=J\cap\prod_iW_{\chi\ge R+1-i}$.

The families are increasing, $W_{\chi\ge-R-1}=W$ and $W_{\chi\ge R+1}=0$; Lemma~\ref{j3:lem:phi}(2) (order $2R+1$, $n=1$) and (3) (order $2R+1$) give $\varphi_{2R+2}((W_{\chi\ge R-i})_i)=\varphi_{2R+1}((W_{\chi\ge R-i})_{i\le2R})+\operatorname{val}(\mathfrak b)=\varphi_{2R+2}((W_{\chi\ge R+1-i})_i)+\operatorname{val}(\mathfrak b)$, so
\[
 \lambda(Y)=\varphi_{2R+2}\bigl((W_{\chi\ge R-i})_i\bigr)-\varphi_{2R+2}\bigl((W_{\chi\ge R+1-i})_i\bigr)=\operatorname{val}(\mathfrak b).
\]

(2) Put $q=2R+2$ and $R'=D(R+1)-1$. As $-DR\le\kappa\le R'$, $c_\kappa$ has range $R'$. Since $\operatorname{Fr}(0)=0$ and $\ell_0^p=\ell_0(X^p,Y^p)$, $m_0^p=m_0(X^p,Y^p)$, Lemma~\ref{j4:lem:down}(1) applies with the same chart at $s=t=0$ and every graded system. We show
\begin{equation}\label{if:eq:inter}
 J':=J_{Dq}(\mathfrak b^{\downarrow k},0)=\bigl\{v\in W^{[Dq]}:\ (v_{Di+r})_{i<q}\in J\ \text{for all }r<D\bigr\}
\end{equation}
by induction on $k$. For $k=0$, $D=1$ and $\mathfrak b^{\downarrow0}=\mathfrak b$. Let $k\ge1$ and $D'=p^{k-1}$, so $\mathfrak b^{\downarrow k}=(\mathfrak b^{\downarrow(k-1)})^\downarrow$. By Lemma~\ref{j4:lem:down}(1) for $(\mathfrak b^{\downarrow(k-1)},D'q)$ and the definition of $\sigma$ there, and by the induction hypothesis, for $v\in W^{[Dq]}$
\[
\begin{aligned}
 &v\in J'\iff(v_{pi'+r'})_{i'<D'q}\in J_{D'q}(\mathfrak b^{\downarrow(k-1)},0)\ (r'<p)\\
 &\iff(v_{p(D'i+r'')+r'})_{i<q}\in J\ (r'<p,\ r''<D').
\end{aligned}
\]
As $p(D'i+r'')+r'=Di+(pr''+r')$ and $(r'',r')\mapsto pr''+r'$ is a bijection $[D']\times[p]\to[D]$, this is \eqref{if:eq:inter}.
By Lemma~\ref{iw:lem:fin}(1) with order $Dq=2R'+2$, for $0\le l\le2R'$
\[
 Q_l=\Bigl(\pi_l\Bigl(J'\cap\prod_{i<Dq}W_{\kappa\ge R'-i+[i<l]}\Bigr)+W_{\kappa\ge R'-l+1}\Bigr)\cap W_{\kappa\le R'-l}=e_{\kappa=R'-l}\,\pi_l\Bigl(J'\cap\prod_{i<Dq}W_{\kappa\ge R'-i+[i<l]}\Bigr),
\]
since $(S+W_{\kappa\ge b+1})\cap W_{\kappa\le b}=e_{\kappa=b}S$ for $S\subseteq W_{\kappa\ge b}$ (as in \eqref{im:eq:proj}). Write $l=Di_0+r_0$ $(0\le r_0<D)$, $\acute r=D-1-r_0$, $h=R-i_0$, and the coordinates as $Di+r$. Then
\[
 R'-(Di+r)=D(R-i)+(D-1-r),\qquad [Di+r_0<l]=[i<i_0].
\]
As $0\le\omega\le D-1$, for $0\le\acute r+\epsilon\le D$
\[
 W_{\kappa\ge D(R-i)+\acute r+\epsilon}=W_{\chi>R-i}+W_{\{\chi=R-i,\ \omega\ge\acute r+\epsilon\}}=:V^\epsilon_i,\qquad W_{\kappa=R'-l}=W_{\{\chi=h,\ \omega=\acute r\}} .
\]
By \eqref{if:eq:inter} the conditions on the copies $r\ne r_0$ are independent of the copy $r_0$ and are satisfied by $0$; so
\[
 Q_l=e_{\{\chi=h,\,\omega=\acute r\}}\,\pi_{i_0}\Bigl(J\cap\prod_{i<q}V^{[i<i_0]}_i\Bigr).
\]
Let $u\in J\cap\prod_iV^{[i<i_0]}_i$. As $V^\epsilon_i\subseteq W_{\chi\ge R-i}$,
\[
 y=\Psi_\chi u\in Y,\qquad e_{\chi=R-i}y=e_{\chi=R-i}u_i\in W_{\{\chi=R-i,\ \omega\ge\acute r+[i<i_0]\}}.
\]
Hence $y\in W_{\omega\ge\acute r}$ and $e_{\omega=\acute r}y\in R_\omega Y$ by \eqref{if:eq:R}; the components $e_{\chi=R-i}e_{\omega=\acute r}y$ vanish for $i<i_0$, so $e_{\omega=\acute r}y\in W_{\chi\le h}=W_{-\chi\ge-h}$, and by \eqref{if:eq:R} for $-\chi$
\[
 e_{\{\chi=h,\,\omega=\acute r\}}u_{i_0}=e_{\chi=h}e_{\omega=\acute r}y\in R_{-\chi}R_\omega Y .
\]
So $E_{0,c_\kappa}(\mathfrak b^{\downarrow k})=\sum_lQ_l\subseteq R_{-\chi}R_\omega Y$. By Lemma~\ref{iw:lem:fin}(3), Lemma~\ref{j2:lem:pull}, (1) and Lemma~\ref{if:lem:reg}(1), both sides have length $\operatorname{val}(\mathfrak b)$; Lemma~\ref{c0:lem:lambda}(3) gives equality.
\end{proof}

\emph{Cells of $(x_0,x'_0)$ and bands of $e$.} Let $X$ be a system on a $G_p$-space $\mathcal M$, $C$ the cells of the opposite pair $(x_0,x'_0)$ (Proposition~\ref{op:prop:cells}), a cell system over $(\R,\mathcal B(\R),\gamma)$ with $\gamma=\operatorname{law}(x_0)$. For a Borel $h:\R\to\Z$ with finitely many values put $R^C_h=D_{c_h}$, with $c_h$ formed for $C$.

\begin{lemma}[Common cells]\label{if:lem:cells}
Let $e$ be an integral grading of range $R_e$ such that $x_0,x'_0$ are split by $e$, $\mathcal G$ a finite partition of $\R$ into Borel sets, $I=\{m\in\Z:|m|\le R_e\}\times\mathcal G$ and $W_{(m,G)}=W^e_m\cap C(G)$.
\begin{enumerate}
\item $\mathcal W=(W_k)_{k\in I}$ is a decomposition of $W$; for every union $E$ of members of $\mathcal G$, $C(E)=W_{\{(m,G):G\subseteq E\}}$ and $\lambda(C(E))=\gamma(E)$; $W^e_m=W_{I_m}$ with $I_m=\{m\}\times\mathcal G$.
\item Let $h:\R\to\Z$ be Borel, bounded and constant on every $G\in\mathcal G$, and $\hat h(m,G)=h(G)$. Then $c_h$ (for $C$) and $c_{\hat h}$ (for $\mathcal W$) are the same integral grading; so $R^C_h=R_{\hat h}$, and $W_{\hat h=n}=C(\{h=n\})$.
\item Let $h_m$ $(|m|\le R_e)$ be as in (2) and $\kappa(m,G)=h_m(G)$. Then $c_\kappa$ and $c_{h_m}$ agree on the band $m$ of $e$ for every $m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{te:lem:split}(2) for the opposite pairs $(x_0,x'_0)$ and $(z_e,z'_e)$, $z_e$ and $z'_e$ are split by $(x_0,x'_0)$. If $S,T\in\mathfrak L$ are split by $(x_0,x'_0)$ and $E$ is Borel, then $S\cap T$ is split: writing $v\in S\cap T$ as $s_1+s_2=t_1+t_2$ with $s_1,t_1\in C(E)$, $s_2,t_2\in C(\R\smallsetminus E)$ (Lemma~\ref{gm:lem:cells}(1)), $W=C(E)\oplus C(\R\smallsetminus E)$ (Lemma~\ref{gm:lem:fcalc}(1)) gives $s_1=t_1\in S\cap T\cap C(E)$.

So $S=W^e_m=(z_e)_{\ge m}\cap(z'_e)_{\ge-m}$ is split. For a union $E$ of members of $\mathcal G$ we show $S\cap C(E)=\sum_{G\subseteq E}W_{(m,G)}$ by induction on the number of members contained in $E$: for $E=\varnothing$, $\lambda(C(\varnothing))=\gamma(\varnothing)=0$, so $C(\varnothing)=0$ (Lemma~\ref{c0:lem:lambda}(3)); otherwise choose $G_0\subseteq E$ in $\mathcal G$, so that $E\cap G_0=G_0$ and $E\smallsetminus G_0$ is a union of fewer members, and the second assertion of Lemma~\ref{gm:lem:cells}(1) with $F=G_0$ and the induction hypothesis give
\[
 S\cap C(E)=(S\cap C(G_0))+(S\cap C(E\smallsetminus G_0))=W_{(m,G_0)}+\sum_{G\subseteq E\smallsetminus G_0}W_{(m,G)} .
\]
For $E=\R$, $C(\R)=W$ gives $W^e_m=\sum_GW_{(m,G)}$, a direct sum as $W_{(m,G)}\subseteq C(G)$. With $W=\bigoplus_mW^e_m$ (Lemma~\ref{iw:lem:bands}), $\mathcal W$ is a decomposition and $W^e_m=W_{I_m}$. Moreover $\bigoplus_mW_{(m,G)}\subseteq C(G)$ and
\[
 \sum_{m,G}\lambda(W_{(m,G)})=1=\sum_G\lambda(C(G)),
\]
so $C(G)=\bigoplus_mW_{(m,G)}$ for every $G$ (Lemma~\ref{c0:lem:lambda}(3)), and $C(E)=\bigoplus_{G\subseteq E}C(G)$. Finally $\lambda\circ C=\gamma$ (Definition~\ref{rp:def:torus}).

(2) By (1), $C(\{h\ge a\})=W_{\hat h\ge a}$ and $C(\{-h\ge a\})=W_{-\hat h\ge a}$ for all $a$; so the points of $c_h$ and $c_{\hat h}$ have the same steps.

(3) By (1), $W_{\kappa\ge a}\cap W^e_m=W_{\{m\}\times\{G:h_m(G)\ge a\}}=C(\{h_m\ge a\})\cap W^e_m$, and likewise for $-\kappa$, $-h_m$. All steps involved are sums of spaces $W_k$, hence split by $e$.
\end{proof}

\emph{Functions on the line.} Let $\rho,g\in\N$ and $R=\rho p^g$. Put, for $u\in\R$,
\[
 \chi(u)=\lfloor p^g\operatorname{cl}_\rho(u)\rfloor\in[-R,R],\qquad \phi(u)=p^g\operatorname{cl}_\rho(u)-\chi(u)\in[0,1),\qquad \omega_i=\lfloor p^i\phi\rfloor\quad(i\in\N),
\]
and for $D=p^k$ and $\theta\in[0,1)$, $\omega_{\theta,D}=\min(\lfloor D\phi+\theta\rfloor,D-1)$. For $j=g+k$,
\begin{equation}\label{if:eq:floor}
 \operatorname{cl}_{\rho p^j}\bigl(\lfloor p^ju+\theta\rfloor\bigr)=\bigl\lfloor p^j\operatorname{cl}_\rho(u)+\theta\bigr\rfloor=D\chi(u)+\lfloor D\phi(u)+\theta\rfloor :
\end{equation}
for $|u|\le\rho$ this is clear; for $u>\rho$ both sides are $\rho p^j$; for $u<-\rho$, $\lfloor p^ju+\theta\rfloor\le-\rho p^j$, and both sides are $-\rho p^j$. For a graded system $\mathfrak b$ let $Y(\mathfrak b)=Y_\chi(\mathfrak b)$, formed with the projections onto the cells $C(\{\chi=n\})$ (Lemma~\ref{gm:lem:fcalc}(1)), and
\[
 \pi_i(\mathfrak b)=P^R_{-\chi}\bigl(R^C_{\omega_i}Y(\mathfrak b)\bigr),\qquad P^R_{-\chi}(Z)=\sum_{n=1-R}^R\lambda\bigl(Z\cap C(\{-\chi\ge n\})\bigr).
\]
By Lemma~\ref{if:lem:cells}(2), on every decomposition of Lemma~\ref{if:lem:cells} on which $\chi$ and $\omega_i$ are constant on the members of $\mathcal G$, $Y(\mathfrak b)=Y_{\hat\chi}(\mathfrak b)$ and $\pi_i(\mathfrak b)=P^R_{-\hat\chi}(R_{\hat\omega_i}Y(\mathfrak b))$. We write $\chi,\omega_i,\dots$ also for $\hat\chi,\hat\omega_i,\dots$.

\begin{lemma}[Step estimate]\label{if:lem:step}
Let $X$, $C$, $\gamma$, $\rho$, $g$, $R$ be as above and $\mathfrak b$ a regular graded system.
\begin{enumerate}
\item $(\pi_i(\mathfrak b))_{i\in\N}$ is nondecreasing and bounded by $2R$.
\item Let $e$ be an integral grading of range $R_e$ such that $x_0,x'_0$ are split by $e$, and assume that every $\mathfrak b_n$ is graded for the decomposition $(W^e_m)_m$. Let $i_0,k,k'\in\N$ with $D=p^k\ge2p^{i_0}$ and $k'\ge\max(k,i_0)$, $D'=p^{k'}$, $j=g+k$, $j'=g+k'$, $y=\mathfrak b^{[g]}$, $\tau:\Z\to[0,1)$, $c$ an integral grading such that $c$ and $c^+_{j,\tau(m),\rho}(X)$ agree on the band $m$ of $e$ for every $m\in\Z$, and $c'=c^+_{j',0,\rho}(X)$. Then
\[
 \mathrm d\bigl(F_{j',0,c'}(y),D_{c'}F_{j,0,c}(y)\bigr)\le(8R+2)\gamma(B_0)+2\bigl(\pi_{k'}(\mathfrak b)-\pi_{i_0}(\mathfrak b)\bigr)+(8R+2)\sum_{|m|\le R_e}\gamma\bigl(B'_{\tau(m)}\bigr),
\]
where $B_0=\{u:\{p^{i_0}\phi(u)\}\ge1-2p^{i_0}/D\}$ and, with $t_v=(v-\theta)/D$,
\[
 B'_\theta=\bigl\{u:\ \lfloor D't_v\rfloor/D'\le\phi(u)<t_v\ \text{for some }v\in\{1,\dots,D-1\}\bigr\}\qquad(\theta\in[0,1)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Apply Lemma~\ref{if:lem:cells} to the zero grading $e=(0,0)$ (Lemma~\ref{ie:lem:zero}), which has the single band $W$, and to the partition $\mathcal G$ of $\R$ into the nonempty level sets of $(\chi,\omega_{i+1})$. As $\omega_i=\lfloor\omega_{i+1}/p\rfloor$, \eqref{if:eq:order} holds for $f=\omega_{i+1}$, $g=\omega_i$, one group and $B=\varnothing$; Lemma~\ref{if:lem:coarse}(2) with $h=-\chi$, $r=R$, $U=Y(\mathfrak b)$ gives $\pi_{i+1}(\mathfrak b)\ge\pi_i(\mathfrak b)$. Each term of $P^R_{-\chi}$ is at most $\lambda(W)=1$.

(2) \emph{Cells.} Let $T\subseteq[-\rho,\rho]$ be the finite set of $\pm\rho$, of the $u$ with $p^{j'}u\in\Z$, and of the $u$ with $p^ju+\tau(m)\in\Z$ for some $|m|\le R_e$; let $\mathcal G$ be the partition of $\R$ into the intervals $[t,t')$ between consecutive points $t<t'$ of $T$, together with $(-\infty,\min T)$ and $[\max T,\infty)$.

The functions $\lfloor p^{j'}\operatorname{cl}_\rho\rfloor$ and $\lfloor p^j\operatorname{cl}_\rho+\tau(m)\rfloor$ are constant on every $G\in\mathcal G$. As $D$ and $p^{i_0}$ divide $D'$, so are $\chi$, $\omega_{k'}=\lfloor p^{j'}\operatorname{cl}_\rho\rfloor-D'\chi$, $\omega_{i_0}=\lfloor\omega_{k'}/p^{k'-i_0}\rfloor$, $\lfloor D\phi\rfloor=\lfloor\omega_{k'}/p^{k'-k}\rfloor$, $\lfloor D\phi+\tau(m)\rfloor$ and $\omega_{\tau(m),D}$ (by \eqref{if:eq:floor}), and the indicators of $\{\phi\ge1-1/D\}$, $B_0$ and $B'_{\tau(m)}$: $u\in B_0$ iff $\lfloor D\phi\rfloor-(D/p^{i_0})\omega_{i_0}\ge D/p^{i_0}-2$, and $u\in B'_\theta$ iff $\omega_{k'}(u)=\lfloor D't_v\rfloor$ and $\lfloor D\phi(u)+\theta\rfloor\le v-1$ for some $v$.

Let $\mathcal W=(W_k)_{k\in I}$ be the decomposition of Lemma~\ref{if:lem:cells} for $e$ and $\mathcal G$. On $I$ define
\[
 \kappa(m,G)=D\chi+\lfloor D\phi+\tau(m)\rfloor,\qquad \tilde\kappa(m,G)=D\chi+\omega_{\tau(m),D},\qquad \]
\[
 \omega_\tau(m,G)=\omega_{\tau(m),D},\qquad h'=D'\chi+\omega_{k'},
\]
evaluated on $G$, and the sets $B_c=\{(m,G):G\subseteq\{\phi\ge1-1/D\}\}$, $\hat B_0=\{(m,G):G\subseteq B_0\}$, $\hat B'=\{(m,G):G\subseteq B'_{\tau(m)}\}$. By Lemma~\ref{if:lem:cells}(1),
\[
 \lambda(W_{\hat B_0})=\gamma(B_0),\qquad \lambda(W_{\hat B'})=\sum_m\lambda(W^e_m\cap C(B'_{\tau(m)}))\le\sum_m\gamma(B'_{\tau(m)}).
\]
If $\phi(u)\ge1-1/D$, then $\{p^{i_0}\phi(u)\}\ge1-p^{i_0}/D$; so $B_c\subseteq\hat B_0$.

\emph{Gradings.} Let $\theta\in[0,1)$, $q=p^j$, $h_\theta=\operatorname{cl}_{\rho q}(\lfloor qu+\theta\rfloor)$ and $z=\varrho_{\rho q}(\tau_\theta(q\cdot x_0))$. For $-\rho q<n\le\rho q$, $h_\theta(u)\ge n$ iff $u\ge(n-\theta)/q$, so $z_{\ge n}=(x_0)_{\ge(n-\theta)/q}=C(\{h_\theta\ge n\})$; both $z$ and $\mathcal P_C(h_\theta)$ are $\rho q$-integral (Lemma~\ref{in:lem:fun}(1)), so $z=\mathcal P_C(h_\theta)$, and Definition~\ref{ie:def:grad}(2) and Lemma~\ref{in:lem:id} give $c^+_{j,\theta,\rho}(X)=c_{h_\theta}$; likewise $c'=c_{h'_0}$ with $h'_0=\operatorname{cl}_{\rho p^{j'}}(\lfloor p^{j'}u\rfloor)$.

By \eqref{if:eq:floor}, $h_{\tau(m)}=\kappa$ on $I_m$ and $h'_0=h'$. By Lemma~\ref{if:lem:cells}(2), (3), $c'=c_{h'}$, $D_{c'}=R_{h'}$, and $c_\kappa$ agrees with $c^+_{j,\tau(m),\rho}(X)$, hence with $c$, on the band $m$ of $e$.

\emph{Bands.} By Lemma~\ref{gm:lem:graded}(1), (2): the spaces $\mathfrak b^{\downarrow}_n=\pi^{-1}(\bigoplus_r\mathfrak b_{n_r})$ of Lemma~\ref{j2:lem:pull}, hence all $\mathfrak b^{\downarrow k''}_n$, are graded for $(W^e_m)$; so are $\tau_{<q}(\mathfrak b_n)$ and the jet spaces $J_q(\mathfrak b,t)$, and $\mathfrak b(t)=\pi_0J_1(\mathfrak b,t)$ (Lemma~\ref{j3:lem:jet}(1)).

Hence $y(t)=\sum_m(y(t)\cap W^e_m)$ for all $t$. The spaces $W^e_m$ are split by $c_\kappa$ (Lemma~\ref{in:lem:fun}(1)) and by $c$ (Lemma~\ref{te:lem:split}(2), $z_c,z'_c$ being split by $e$, and the remark before \eqref{im:eq:meet}). Lemma~\ref{in:lem:dec} for $c$ and $c_\kappa$ and Lemma~\ref{in:lem:sub}(2) give
\[
 F_{j,0,c}(y)=\bigoplus_mF_{j,0,c}\bigl(y\wedge(W^e_m)^\flat\bigr)=\bigoplus_mF_{j,0,c_\kappa}\bigl(y\wedge(W^e_m)^\flat\bigr)=F_{j,0,c_\kappa}(y).
\]
Let
\[
 Y=Y(\mathfrak b),\qquad U=J_{2R+2}(\mathfrak b,0)\cap\prod_iW_{\chi\ge R-i}.
\]
$U$ is graded for $(I_m)$, and $e_{I_m}$ commutes with $\Psi_\chi$; so $e_{I_m}Y=\Psi_\chi(e_{I_m}U)\subseteq Y$, i.e.\ $Y$ is graded for $(I_m)$.

\emph{Carry.} $\kappa=\tilde\kappa$ off $B_c$, as $D\phi+\theta<D$ if $\phi<1-1/D$. By Lemma~\ref{in:lem:fun}(3) for $\mathcal W$, $c_\kappa$ and $c_{\tilde\kappa}$ agree on $W_{I\smallsetminus B_c}$, and Lemma~\ref{in:lem:sub}(3) gives
\[
 \mathrm d\bigl(F_{j,0,c_\kappa}(y),F_{j,0,c_{\tilde\kappa}}(y)\bigr)\le2\lambda(W_{B_c})\le2\gamma(B_0).
\]

\emph{Evaluations.} By Lemma~\ref{j2:lem:A1}(1), $y=(\mathfrak b^{\downarrow k})^{[j]}=(\mathfrak b^{\downarrow k'})^{[j']}$ with regular $\mathfrak b^{\downarrow k},\mathfrak b^{\downarrow k'}$, and $\operatorname{Fr}^{-j}(0)=0$. By Proposition~\ref{ie:inp:wev} (with $i=0$) and Lemma~\ref{if:lem:succ}(2),
\[
 F_{j,0,c_{\tilde\kappa}}(y)=E_{0,c_{\tilde\kappa}}(\mathfrak b^{\downarrow k})=R_{-\chi}Z,\quad Z=R_{\omega_\tau}Y,\qquad F_{j',0,c'}(y)=E_{0,c_{h'}}(\mathfrak b^{\downarrow k'})=R_{-\chi}R_{\omega_{k'}}Y .
\]

\emph{Orders.} (a) For $m$ and $k_1,k_2\in I_m\smallsetminus\hat B'$, $\omega_{k'}(k_1)\le\omega_{k'}(k_2)\Rightarrow\omega_\tau(k_1)\le\omega_\tau(k_2)$. Otherwise choose $u_i\in G_i$ $(k_i=(m,G_i))$, $\phi_i=\phi(u_i)$, $\theta=\tau(m)$. As $\omega_{\theta,D}$ and $\omega_{k'}$ are nondecreasing functions of $\phi$, $\phi_1>\phi_2$ and $\lfloor D'\phi_1\rfloor=\lfloor D'\phi_2\rfloor=:n$.

As $\omega_{\theta,D}(\phi_2)<\omega_{\theta,D}(\phi_1)\le D-1$, $v=\lfloor D\phi_2+\theta\rfloor+1\le D-1$ and $\phi_2<t_v\le\phi_1$; so $\lfloor D't_v\rfloor=n$ and $u_2\in B'_\theta$, a contradiction.

(b) For $m$ and $k_1,k_2\in I_m\smallsetminus\hat B_0$, $\omega_\tau(k_1)\le\omega_\tau(k_2)\Rightarrow\omega_{i_0}(k_1)\le\omega_{i_0}(k_2)$. Otherwise, as in (a), $\phi_1>\phi_2$, $\omega_{\theta,D}(\phi_1)=\omega_{\theta,D}(\phi_2)=:v$, and $\omega_{\theta,D}=v$ on $[\phi_2,\phi_1]$. The set $\{\phi\in[0,1):\omega_{\theta,D}(\phi)=v\}$ lies in an interval of length $1/D$ if $v<D-1$ and $(1+\theta)/D$ if $v=D-1$; so $\phi_1-\phi_2<2/D$.

There is $s\in\Z$ with $p^{i_0}\phi_2<s\le p^{i_0}\phi_1<p^{i_0}\phi_2+2p^{i_0}/D$; as $2p^{i_0}/D\le1$, $\{p^{i_0}\phi_2\}=p^{i_0}\phi_2-(s-1)>1-2p^{i_0}/D$ and $u_2\in B_0$, a contradiction.

(c) On each level set $\{\chi=n\}$, $h'=D'n+\omega_{k'}$ and $\omega_{k'}$ induce the same order.

\emph{Chain.} $R_{-\chi}Z$ is graded for the level sets of $\chi$ (Lemma~\ref{if:lem:reg}(1)); by (c) and Lemma~\ref{if:lem:coarse}(3), $R_{h'}R_{-\chi}Z=R_{\omega_{k'}}R_{-\chi}Z$. By Lemma~\ref{if:lem:reg}(1), (4) ($f=-\chi$, $r=R$),
\[
 \mathrm d\bigl(R_{h'}F_{j,0,c}(y),R_{\omega_{k'}}R_{-\chi}Z\bigr)\le2\gamma(B_0),\qquad \mathrm d\bigl(R_{\omega_{k'}}R_{-\chi}Z,R_{-\chi}R_{\omega_{k'}}Z\bigr)\le2\bigl(P^R_{-\chi}(R_{\omega_{k'}}Z)-P^R_{-\chi}(Z)\bigr).
\]
By (a), Lemma~\ref{if:lem:coarse}(2) ($U=Y$, groups $I_m$, $f=\omega_{k'}$, $g=\omega_\tau$, $B=\hat B'$) and Lemma~\ref{if:lem:reg}(1), (2),
\[
 \mathrm d\bigl(R_{-\chi}R_{\omega_{k'}}Z,R_{-\chi}R_{\omega_{k'}}Y\bigr)\le\mathrm d(R_{\omega_{k'}}Z,R_{\omega_{k'}}Y)\le2\lambda(W_{\hat B'}),\qquad P^R_{-\chi}(R_{\omega_{k'}}Z)\le\pi_{k'}(\mathfrak b)+4R\lambda(W_{\hat B'}).
\]
By (b) and Lemma~\ref{if:lem:coarse}(2) ($f=\omega_\tau$, $g=\omega_{i_0}$, $B=\hat B_0$, $h=-\chi$), $P^R_{-\chi}(Z)\ge\pi_{i_0}(\mathfrak b)-4R\gamma(B_0)$. With $D_{c'}=R_{h'}$ and the triangle inequality,
\[
 \mathrm d\bigl(F_{j',0,c'}(y),D_{c'}F_{j,0,c}(y)\bigr)\le2\gamma(B_0)+2\bigl(\pi_{k'}(\mathfrak b)-\pi_{i_0}(\mathfrak b)+4R\lambda(W_{\hat B'})+4R\gamma(B_0)\bigr)+2\lambda(W_{\hat B'}),
\]
which is the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{im:inp:fine}]
\emph{Approximation.} Let $\xi_g=\mathfrak J_g$ be the elements of Theorem~\ref{j5:thm:JT4} for $N=\mathsf P$ and $u=X^\circ$, with the data $\mathfrak d_g=(\mathsf P,(p^g\cdot X^\circ(v)^{[g]})_v,r_g)$, $r_g=gp^g$. By Theorem~\ref{j5:thm:JT4}(2) choose $g$ with $\operatorname{dist}(\xi_g,\mathfrak J_X)\le\varepsilon/4$; put $R=\rho p^g$ and $\mu=\operatorname{law}(\xi_g)$.

By Proposition~\ref{j5:prop:fin} and Proposition~\ref{j2:prop:ops}(2), (4), every step of $\xi_g$ is $(\xi_g)_{\ge a}=(\mathfrak b^{d})^{[g]}$ for some $d\in\Z$, with $\mathfrak b^d=\mathfrak b^d(\mathfrak d_g)$ (the step $(\mathfrak b^d)^{[0]}$ of $X(\mathfrak d_g)$ is carried by $\Phi_g^{-1}$ to $(\mathfrak b^d)^{[g]}$); by Lemma~\ref{j5:lem:sys}(1), (4), the $\mathfrak b^d$ are regular and form a finite set $\mathcal B$ ($\mathfrak b^d$ is the zero system for $d<0$ and $\mathfrak c_W$ for large $d$).

The node points $p^g\cdot X^\circ(v)^{[g]}=\varrho_{r_g}(p^g\cdot X^\circ(v))$ have as steps $W$, $0$ and steps of $X^\circ(v)$.

\emph{Choices.} Choose $A\ge0$ with $T_A(\mu)\le\varepsilon/16$ (Lemma~\ref{in:lem:clip}; $\int u^2\,d\mu<\infty$) and put $\eta=(\varepsilon/(16A+16))^2$. By Lemma~\ref{if:lem:step}(1) choose $i_0$ with $\pi_i(\mathfrak b)\le\pi_{i_0}(\mathfrak b)+\eta/6$ for all $i\in\N$ and $\mathfrak b\in\mathcal B$.

The sets $B_0=B_0(p^k)$ of Lemma~\ref{if:lem:step}(2) decrease in $k$ with empty intersection; choose $k_0\ge i_0+1$ with $(8R+2)\gamma(B_0(p^k))\le\eta/3$ for $k\ge k_0$, and put $j_0=g+k_0$. Then $p^k\ge p\cdot p^{i_0}\ge2p^{i_0}$ for $k\ge k_0$.

Let $j\ge j_0$, $k=j-g$, and $e$, $\tau$, $c$ as in the statement, $R_e$ the range of $e$. For $\theta\in[0,1)$ and $1\le v\le p^k-1$ the intervals $[\lfloor D't_v\rfloor/D',t_v)$ decrease with $D'=p^{k'}$ and have empty intersection; choose $k_1\ge\max(k,i_0)$ with $(8R+2)\sum_{|m|\le R_e}\gamma(B'_{\tau(m)})\le\eta/3$ for $k'\ge k_1$, and put $j_1=g+k_1$.

\emph{Steps.} Let $j'\ge j_1$ and $c'=c^+_{j',0,\rho}(X)$. The steps of $X^\circ(v)$ are graded for $(W^e_m)$, hence so are the node points of $\mathfrak d_g$ and all spaces $\mathfrak b^d_n=B_{n-1}(\mathfrak d_g,d)$: with $\mathfrak d_g=(\mathsf P,z,r_g)$, $\rho_g=|\mathsf P|r_g$ and $d_0=\min(d,2\rho_g)$ (\S\ref{gm:sss:model}),\[A_n(\mathfrak d_g)=\bigcap_{v,j}(c^v_j)^{-1}(z_{v,\ge r_g-j}),\qquad B_n(\mathfrak d_g,d)=\pi_{\mathsf P}^{-1}\Bigl(\sum_{i=0}^{n+2\rho_g-d_0}X^iY^{n+2\rho_g-d_0-i}A_{d_0}(\mathfrak d_g)\Bigr)\quad(d\ge0),\]and $B_n(\mathfrak d_g,d)=0$ for $d<0$; intersections, sums, images and preimages under the $K$-linear maps $c^v_j$, $\pi_{\mathsf P}\cdot$, $X^iY^{k-i}\cdot$ preserve gradedness (Lemma~\ref{gm:lem:graded}(1)). Lemma~\ref{if:lem:step}(2) gives for every $\mathfrak b\in\mathcal B$ and $y=\mathfrak b^{[g]}$
\[
 \mathrm d\bigl(F_{j',0,c'}(y),D_{c'}F_{j,0,c}(y)\bigr)\le\eta/3+2\cdot\eta/6+\eta/3=\eta .
\]
\emph{Points.} The points $P'=E_{j',0,c'}(\xi_g)$ and $P=(D_{c'})_*E_{j,0,c}(\xi_g)$ have the law $\mu$ (Lemma~\ref{ie:lem:wpt}(2), Lemma~\ref{rp:lem:monotone} with (V1)) and the steps $P'_{\ge a}=F_{j',0,c'}((\xi_g)_{\ge a})$, $P_{\ge a}=D_{c'}F_{j,0,c}((\xi_g)_{\ge a})$; so $\mathrm d(P'_{\ge a},P_{\ge a})\le\eta$ for all $a$, and by Lemma~\ref{in:lem:clip}
\[
 \operatorname{dist}(P',P)\le2T_A(\mu)+2A\sqrt\eta\le\varepsilon/8+\varepsilon/8 .
\]
By Lemma~\ref{ie:lem:wpt}(2) and Lemma~\ref{im:lem:assoc}(3), \[
 \operatorname{dist}\bigl(E_{j',0,c'}(\mathfrak J_X),P'\bigr)\le\varepsilon/4,\qquad\operatorname{dist}\bigl(P,(D_{c'})_*E_{j,0,c}(\mathfrak J_X)\bigr)\le\varepsilon/4 .
\] As $E^+_{j',0,\rho}(X)=E_{j',0,c'}(\mathfrak J_X)$, the triangle inequality gives the bound $3\varepsilon/4\le\varepsilon$.
\end{proof}


\subsection{Weighted evaluation of interpolating elements and approximate plane families of one system}\label{ke:sss:inc}
We prove Proposition~\ref{ir:inp:one} of \S\ref{ir:sss:raw} by reduction to an incidence inequality on $\mathbb P^2(\F_p)$ for interpolating elements of lines (Proposition~\ref{ke:inp:plane}, proved in \S\S\ref{kp:sss:plane}--\ref{kl:sss:lower}); the reduction passes through the incidence inequality (A4) for the plane family of an adapted grading (Proposition~\ref{ke:prop:count}) and the variation of one jet functional along a weighted evaluation (Proposition~\ref{ke:inp:diff}), which we prove.

Besides the independence of the chart (Lemma~\ref{iw:lem:fin}(2)), we prove the calculus of weighted evaluation used for it: a criterion for the equality of two maps on the bundle lattice (Lemma~\ref{ke:lem:uniq}), transport by morphisms and by M\"obius transformations over $\F_p$, the value on constant elements and the splitting of the output (Lemma~\ref{ke:lem:calc}), the transport of interpolating elements and their translation by an opposite pair (Lemmas~\ref{ke:lem:Jtr}, \ref{ke:lem:Jtransl}), and the pairing inequality and its equality case at a common splitting pair (Lemma~\ref{ke:lem:pair}).

We then define adapted gradings (Definition~\ref{ke:def:adapt}), prove that the rounded gradings are adapted (Lemma~\ref{ke:lem:round}), define the plane family of an adapted grading (Definition~\ref{ke:def:fam}) and prove (U1), (A1)--(A3), (A5), (R1), (R3) and the identity $\sigma_U=E^+_{j,\theta,\rho}(X)$ (Proposition~\ref{ke:prop:soft}), and (R2) (Lemma~\ref{ke:lem:R2}).

The variation of one jet functional (Proposition~\ref{ke:inp:diff}) is proved from a count on one finite jet space for integral points (Lemma~\ref{kf:lem:int}), an averaging over roundings (Lemma~\ref{kf:lem:avg}) and its consequence for bounded points (Lemma~\ref{kf:lem:gen}).

We keep the setting and notation of \S\S\ref{ie:sss:inc} and~\ref{ir:sss:raw}: the bundle lattice $\mathfrak A=\mathfrak A(\mathcal M)$ and $\mathfrak B=\mathcal P(\mathfrak A)$ with fibres, constant elements $y^\flat$, jet functionals $J_s(y,\xi)$, degree $H$ and the maps $\xi\mapsto\xi\cdot\gamma$, $\varphi_\natural$ (Definitions~\ref{jt:def:fib}, \ref{j4:def:Jpt}, \ref{j2:def:deg}, Proposition~\ref{j2:prop:ops}, Theorem~\ref{j4:thm:J}, Proposition~\ref{jt:prop:metric}), graded systems $\mathfrak b$, their shifts $\mathfrak b^{[f]}$, constant systems $\mathfrak c_S$ and jet spaces $J_q(\mathfrak b,t)$ (Definitions~\ref{j2:def:sys}, \ref{j2:def:A}, \ref{j3:def:jet}, Lemmas~\ref{j2:lem:sys}, \ref{j2:lem:chain}, \ref{j2:lem:A1}, \ref{j3:lem:jet}), the interpolating elements $\mathfrak J(N,u)$ with $E_N(u;\zeta)$ (Definition~\ref{j5:def:int}, Lemma~\ref{j5:lem:int}, Theorem~\ref{j5:thm:JT4}), integral and rounded gradings and weighted evaluation (Definitions~\ref{ie:def:grad}, \ref{ie:def:wev}, Proposition~\ref{ie:inp:wev}, Lemma~\ref{ie:lem:wpt}), the bands $W^c_m$ and the associated grading $D_c$ (Definition~\ref{im:def:assoc}, Lemma~\ref{im:lem:assoc}, \eqref{im:eq:bands}), the deficits $\Delta_{n,n'}$ of \eqref{ir:eq:def}, the cells and functions of an opposite pair (Proposition~\ref{op:prop:cells}, Lemmas~\ref{op:lem:grade}, \ref{op:lem:round}), the clipped points $x^{\langle A\rangle}$ with \eqref{aq:eq:clip}, the approximate plane families of Definition~\ref{aq:def:approx}, the shift $g\mapsto g^\varsigma$ (Lemma~\ref{tq:lem:shift}), and Lemmas~\ref{lem:symdist}, \ref{c0:lem:lambda}, \ref{rp:lem:metric}, \ref{rp:lem:inner}, \ref{rp:lem:monotone}, \ref{j3:lem:quad}, \ref{jt:lem:transfer}, \ref{jt:lem:blat}, \ref{mp:lem:interp}, \ref{gm:lem:split}, \ref{te:lem:split}, \ref{tf:lem:cross}, \ref{tf:lem:mid}, \ref{wl:lem:transl}, \ref{ir:lem:def}, Proposition~\ref{gm:prop:satproj} and Definition~\ref{mp:def:lh}.

Throughout, $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)\subseteq\mathbb P^1(K)$, $k=p+1$, $\lambda_p=\frac k2$, and for a system $X$ we write $x_l=X_F(e_l)$, $x'_l=X_H(e^*_l)$, $V=V_X=x_0\boxplus x_1$, $V'=V'_X=x'_0\boxplus x'_1$, $S_X=\|I_X\|$ with $I_X=\mathcal I(\mathsf P,(X_F(d_s))_{s\in\mathsf P};\infty)$, so that $S_X^2=\mathcal M(X)$.

For an integral grading $c$ we write $c=(z_c,z'_c)$ or $c=(z,z')$, and a point or a subspace is \emph{split by $c$} if it is split by $(z_c,z'_c)$.

\emph{Calculus of weighted evaluation.} For an integral grading $c=(z,z')$ of range $R$, $q=2R+1$, $0\le j\le2R$ and $V\in\mathcal D([q])$ put
\begin{equation}\label{ke:eq:Q}
 A^{(j)}=\prod_{i<q}A^{(j)}_i=\prod_{i<q}z_{\ge R-i+[i<j]},\qquad Q^c_j(V)=\Bigl(\pi_j\bigl(V\cap A^{(j)}\bigr)+z_{\ge R-j+1}\Bigr)\cap z'_{\ge j-R}\in\mathfrak L ,
\end{equation}
with $A^{(j)}_i$ as in \S\ref{iw:sss:wev}, so that $E_{t,c}(\mathfrak b)=\sum_jQ^c_j(J_q(\mathfrak b,t))$ (Definition~\ref{ie:def:wev}, Lemma~\ref{iw:lem:fin}(1)); by Lemma~\ref{iw:lem:fin}(2) this does not depend on the chart at $t$. We write $E^{(\ell,m)}_{t,c}(\mathfrak b)$ when the jet space is formed in the chart $(\ell,m)$ at $t$.

\begin{lemma}[Equality on generators]\label{ke:lem:uniq}
Let $\mathcal M'$ be a filtered space over $K$ with lattice $\mathfrak L'$ and normalized length $\lambda'$, $j\in\N$, and $G,G':\mathfrak A\to\mathfrak L'$ monotone maps with $\lambda'\circ G=\lambda'\circ G'=\operatorname{val}$ such that $G(\mathfrak b^{[j+i]})=G'(\mathfrak b^{[j+i]})$ for every regular graded system $\mathfrak b$ and $i\in\N$. Then $G=G'$, and $\mathrm d(G(x),G(y))\le\mathrm d_{\mathfrak A}(x,y)\le\sup_t\mathrm d(x(t),y(t))$ for $x,y\in\mathfrak A$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{ie:lem:wpt}(1) uses of $F,F'$ only the monotonicity, the identity $\lambda\circ F=\operatorname{val}$ and the agreement on the elements $\mathfrak b^{[j+i]}$; it applies verbatim to $G,G'$ with $\mathfrak L'$, $\lambda'$ in place of $\mathfrak L$, $\lambda$.
\end{proof}

For an integral grading $c=(z,z')$ of range $R$ on $\mathcal M$ and a morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length, $\varphi_*c=(\varphi_*z,\varphi_*z')$ is an integral grading of range $R$ on $\mathcal M'$: $\varphi(W)=W'$, $\varphi(0)=0$, and $\varphi_*z,\varphi_*z'$ are opposite (Lemma~\ref{gm:lem:split}(6)). Also $\varphi_*(p^i\cdot c)=p^i\cdot\varphi_*c$, as both have the steps $\varphi(z_{\ge a/p^i})$, $\varphi(z'_{\ge a/p^i})$.

\begin{lemma}[Calculus of weighted evaluation]\label{ke:lem:calc}
Let $j\in\N$, $s\in\mathbb P^1(K)$, $c=(z,z')$ an integral grading of range $R$ on $\mathcal M$ and $\xi\in\mathfrak B$.
\begin{enumerate}
\item For a morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length, $\varphi_*E_{j,s,c}(\xi)=E_{j,s,\varphi_*c}(\varphi_\natural\xi)$.
\item For $\gamma\in\mathrm{GL}_2(\F_p)\subseteq\mathrm{GL}_2(K)$, $E_{j,s,c}(\xi\cdot\gamma)=E_{j,\gamma\cdot s,c}(\xi)$.
\item For a point $y$ of $\mathcal M$, $E_{j,s,c}(y^\flat)=(D_c)_*y$; if $y$ is split by $c$, then $E_{j,s,c}(y^\flat)=y$.
\item $E_{j,s,c}(\xi)$ is split by $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $F=F_{j,s,c}$ be the map of Proposition~\ref{ie:inp:wev}; the steps of $E_{j,s,c}(\xi)$ are $F(\xi_{\ge a})$ (Lemma~\ref{ie:lem:wpt}(2)). Fix a regular graded system $\mathfrak b$, $i\in\N$, $f=j+i$, $t=\operatorname{Fr}^{-f}(s)$ and $c_i=p^i\cdot c$, of range $R_i=p^iR$.

(1) The map $\varphi$ commutes with $+$, $\cap$ and matrices over $K$, and $\varphi(\prod_iA_i)=\prod_i\varphi(A_i)$; for the graded system $\varphi\mathfrak b$ of the proof of Proposition~\ref{j2:prop:ops}(3), which is regular, $J_q(\varphi\mathfrak b,t)=\varphi(J_q(\mathfrak b,t))$ (proof of Proposition~\ref{j3:prop:Jsys}(5)).

Applied to \eqref{ke:eq:Q}, this gives $\varphi(E_{t,c_i}(\mathfrak b))=E_{t,\varphi_*c_i}(\varphi\mathfrak b)$. By the proof of Proposition~\ref{j2:prop:ops}(3), $(\varphi\mathfrak b)(t')=\varphi(\mathfrak b(t'))$, so $\varphi_\natural(\mathfrak b^{[f]})=(\varphi\mathfrak b)^{[f]}$. Let $F'=F_{j,s,\varphi_*c}$ on $\mathfrak A(\mathcal M')$.

Then $G=\varphi\circ F$ and $G'=F'\circ\varphi_\natural$ are monotone maps $\mathfrak A\to\mathfrak L'$ with $\lambda'\circ G=\lambda'\circ G'=\operatorname{val}$ (Proposition~\ref{j2:prop:ops}(3)), and
\[
 G(\mathfrak b^{[f]})=\varphi\bigl(E_{t,c_i}(\mathfrak b)\bigr)=E_{t,p^i\cdot\varphi_*c}(\varphi\mathfrak b)=F'\bigl((\varphi\mathfrak b)^{[f]}\bigr)=G'(\mathfrak b^{[f]}).
\]
Lemma~\ref{ke:lem:uniq} gives $G=G'$; apply it to the steps of $\xi$, using $(\varphi_\natural\xi)_{\ge a}=\varphi_\natural(\xi_{\ge a})$.

(2) The entries of $\gamma$ lie in $\F_p$, so the matrix $\gamma_f$ of the proof of Proposition~\ref{j2:prop:ops}(1) is $\gamma$, and $\mathfrak b^{[f]}\cdot\gamma=(\gamma^*\mathfrak b)^{[f]}$ with $\gamma^*\mathfrak b$ regular; also $\gamma\cdot\operatorname{Fr}^{-f}(s)=\operatorname{Fr}^{-f}(\gamma\cdot s)$. Let $(\ell,m)$ be the fixed chart at $\gamma\cdot t$.

By the proof of Proposition~\ref{j3:prop:Jsys}(5), $(\ell\circ\gamma,m\circ\gamma)$ is a chart at $t$ in which the jet spaces of $\gamma^*\mathfrak b$ at $t$ are those of $\mathfrak b$ at $\gamma\cdot t$ in the chart $(\ell,m)$; with Lemma~\ref{iw:lem:fin}(2),
\[
 F_{j,s,c}\bigl(\mathfrak b^{[f]}\cdot\gamma\bigr)=E_{t,c_i}(\gamma^*\mathfrak b)=E^{(\ell\circ\gamma,m\circ\gamma)}_{t,c_i}(\gamma^*\mathfrak b)=E_{\gamma\cdot t,c_i}(\mathfrak b)=F_{j,\gamma\cdot s,c}(\mathfrak b^{[f]}),
\]
as $\gamma\cdot t=\operatorname{Fr}^{-f}(\gamma\cdot s)$. The map $x\mapsto F_{j,s,c}(x\cdot\gamma)$ is monotone with $\lambda\circ(\cdot)=\operatorname{val}$ (Proposition~\ref{j2:prop:ops}(1)); Lemma~\ref{ke:lem:uniq} gives $F_{j,s,c}(x\cdot\gamma)=F_{j,\gamma\cdot s,c}(x)$, and we apply it to the steps $(\xi\cdot\gamma)_{\ge a}=\xi_{\ge a}\cdot\gamma$.

(3) Let $S\in\mathfrak L$. By Lemma~\ref{j2:lem:sys}(5), $\mathfrak c_S$ is regular and $\mathfrak c_S^{[j]}(t)=\mathfrak c_S(\operatorname{Fr}^{-j}(t))=S$ for all $t$, so $S^\flat=\mathfrak c_S^{[j]}$ and so
\[
 F(S^\flat)=E_{t_0,c}(\mathfrak c_S),\qquad t_0=\operatorname{Fr}^{-j}(s).
\]
By Lemma~\ref{j3:lem:jet}(3), $J_q(\mathfrak c_S,t_0)=S^{[q]}=\prod_{i<q}S$, so
\[
 S^{[q]}\cap A^{(j)}=\prod_i(S\cap A^{(j)}_i),\qquad \pi_j(S^{[q]}\cap A^{(j)})=S\cap z_{\ge R-j}.
\]
With $m=R-j$,
\[
 F(S^\flat)=\sum_{m=-R}^R\bigl((S\cap z_{\ge m})+z_{\ge m+1}\bigr)\cap z'_{\ge-m}=D_{c,\{0\}}(S)
\]
(Definition~\ref{im:def:assoc} for $\iota=\{0\}$). The steps of $y^\flat$ are $(y_{\ge a})^\flat$; so $E_{j,s,c}(y^\flat)=(D_c)_*y$, and $(D_c)_*y=y$ for $y$ split by $c$ (Lemma~\ref{im:lem:assoc}(2)).

(4) \emph{Generators.} Let $c_i=(z_i,z'_i)$. In \eqref{ke:eq:Q} for $c_i$, $\pi_j(V\cap A^{(j)})\subseteq(z_i)_{\ge R_i-j}$ and $(z_i)_{\ge R_i-j+1}\subseteq(z_i)_{\ge R_i-j}$, so $Q^{c_i}_j(V)\subseteq W^{c_i}_{R_i-j}$.

As $z,z'$ are $R$-integral, $W^{c_i}_n=z_{\ge\lceil n/p^i\rceil}\cap z'_{\ge\lceil-n/p^i\rceil}$; this is $W^c_{n/p^i}$ if $p^i\mid n$, and otherwise $\lceil n/p^i\rceil+\lceil-n/p^i\rceil=1$ and $W^{c_i}_n=z_{\ge l}\cap z'_{\ge1-l}=0$ by \eqref{im:eq:bands}, with $l=\lceil n/p^i\rceil$.

So $T=E_{t,c_i}(\mathfrak b)$ is a sum of subspaces of bands of $c$, whence $T=\sum_l(T\cap W^c_l)$ and $T$ is split by $c$ (Lemma~\ref{op:lem:grade}).

\emph{Closedness.} Let $T_n\in\mathfrak L$ be split by $c$ with $\mathrm d(T_n,T)\to0$. As the $W^c_l$ ($|l|\le R$, $2R+1$ terms) form a direct sum and $T_n=\sum_l(T_n\cap W^c_l)$, by Lemma~\ref{lem:symdist}(1), (2),
\[
 \begin{aligned}
 \lambda\Bigl(\sum_l(T\cap W^c_l)\Bigr)&=\sum_l\lambda(T\cap W^c_l)\ge\sum_l\bigl(\lambda(T_n\cap W^c_l)-\mathrm d(T_n,T)\bigr)\\
 &=\lambda(T_n)-(2R+1)\,\mathrm d(T_n,T)\ge\lambda(T)-(2R+2)\,\mathrm d(T_n,T),
 \end{aligned}
\]
so $\lambda(\sum_l(T\cap W^c_l))\ge\lambda(T)$, and $\sum_l(T\cap W^c_l)=T$ by Lemma~\ref{c0:lem:lambda}(3).

\emph{All of $\mathfrak A$.} For $x\in\mathfrak A$ and $\varepsilon>0$, Definition~\ref{j2:def:A} and Lemma~\ref{j2:lem:A1}(1) give a regular $\mathfrak b$ and $i\in\N$ with $\mathrm d(x(t),\mathfrak b^{[j+i]}(t))\le\varepsilon$ for all $t$ (proof of Lemma~\ref{ie:lem:wpt}(1)); by Lemma~\ref{ke:lem:uniq}, $\mathrm d(F(x),F(\mathfrak b^{[j+i]}))\le\varepsilon$. So $F(x)$ is split by $c$, and so are the steps of $E_{j,s,c}(\xi)$.
\end{proof}

\begin{lemma}[Transport of interpolating elements]\label{ke:lem:Jtr}
Let $N\subseteq\mathsf P$ and $u=(u_v)_{v\in N}$ points of $\mathcal M$.
\begin{enumerate}
\item For a morphism $\varphi:\mathcal M\to\mathcal M'$ of filtered spaces over $K$ preserving normalized length, $\varphi_\natural\mathfrak J(N,u)=\mathfrak J(N,\varphi_*u)$.
\item For $\gamma\in\mathrm{GL}_2(\F_p)$ with $\gamma\cdot N=N$, $\mathfrak J(N,u)\cdot\gamma=\mathfrak J(N,u\circ\gamma)$, where $(u\circ\gamma)_v=u_{\gamma\cdot v}$.
\item $\operatorname{law}(\mathfrak J(N,u))=\operatorname{law}(\mathcal I(N,u;\infty))$; in particular $\|\mathfrak J(N,u)\|=\|\mathcal I(N,u;\infty)\|$ and the mean of $\mathfrak J(N,u)$ is $\sum_v\bar u_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $t\in\mathbb P^1(K)$, by Proposition~\ref{j2:prop:ops}(4), Theorem~\ref{j5:thm:JT4}(2) and Lemma~\ref{mp:lem:interp}(3) (the interpolation for $\varphi_*u$ exists by Proposition~\ref{gm:prop:satproj}(2)),
\[
 (\varphi_\natural\mathfrak J(N,u))(t)=\varphi_*\mathcal I(N,u;t)=\mathcal I(N,\varphi_*u;t)=\mathfrak J(N,\varphi_*u)(t).
\]
Proposition~\ref{jt:prop:metric}(6) gives the equality.

(2) Put $h=\mathfrak J(N,u)\cdot\gamma$. By (JT5), $H(\zeta\cdot\gamma)=H(\zeta)$ (\S\ref{jt:sss:input}) and as $v\mapsto\gamma\cdot v$ is a bijection of $N$, for $\zeta\in\mathfrak B$ with $H(\zeta)<\infty$
\[
 E_N(u\circ\gamma;\zeta\cdot\gamma)=\sum_{v\in N}J_v(u_{\gamma\cdot v},\zeta\cdot\gamma)-H(\zeta\cdot\gamma)=\sum_{v\in N}J_{\gamma\cdot v}(u_{\gamma\cdot v},\zeta)-H(\zeta)=E_N(u;\zeta).
\]
As $\zeta\mapsto\zeta\cdot\gamma$ is a bijection of $\mathfrak B$ preserving products (Proposition~\ref{j2:prop:ops}(4)), $E_N(u\circ\gamma;\zeta\cdot\gamma)=E_N(u;\zeta)\le\langle\mathfrak J(N,u),\zeta\rangle=\langle h,\zeta\cdot\gamma\rangle$, $H(h)<\infty$ and $E_N(u\circ\gamma;h)=\|\mathfrak J(N,u)\|^2=\|h\|^2$. So $h$ interpolates $(N,u\circ\gamma)$, and $h=\mathfrak J(N,u\circ\gamma)$ by Lemma~\ref{j5:lem:int}(1) and Theorem~\ref{j5:thm:JT4}(2).

(3) Proposition~\ref{jt:prop:metric}(1) and Theorem~\ref{j5:thm:JT4}(2) at $t=\infty$, and Proposition~\ref{gm:prop:satproj}(3).
\end{proof}

\begin{lemma}[Pairings with split points]\label{ke:lem:pair}
Let $N\subseteq\mathsf P$, $u=(u_v)_{v\in N}$ points of $\mathcal M$, $\mathfrak J=\mathfrak J(N,u)$, $j\in\N$, $s\in\mathbb P^1(K)$ and $c$ an integral grading.
\begin{enumerate}
\item For every point $y$ split by $c$, $\sum_{v\in N}\langle u_v,y\rangle\le\langle\mathfrak J,y^\flat\rangle\le\langle E_{j,s,c}(\mathfrak J),y\rangle$.
\item Let $(n,n')$ be an opposite pair such that $n,n'$ are split by $c$ and every $u_v$ is split by $(n,n')$. Then
\[
 \langle E_{j,s,c}(\mathfrak J),n\rangle=\langle\mathfrak J,n^\flat\rangle=\sum_{v\in N}\langle u_v,n\rangle,\qquad \Delta_{n,n'}\bigl(E_{j,s,c}(\mathfrak J)\bigr)=0 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (JS4), $J_v(u_v,y^\flat)=\langle u_v,y\rangle$ and $H(y^\flat)=0$, so $E_N(u;y^\flat)=\sum_v\langle u_v,y\rangle$; Theorem~\ref{j5:thm:JT4}(2) gives the first inequality. By Lemma~\ref{ie:lem:wpt}(2) and Lemma~\ref{ke:lem:calc}(3), $\langle\mathfrak J,y^\flat\rangle\le\langle E_{j,s,c}(\mathfrak J),E_{j,s,c}(y^\flat)\rangle=\langle E_{j,s,c}(\mathfrak J),y\rangle$.

(2) Put $w=E_{j,s,c}(\mathfrak J)$. As $u_v$ is split by $(n,n')$, $\sum_v(\langle u_v,n\rangle+\langle u_v,n'\rangle)=0$ (Lemma~\ref{gm:lem:split}(2)). By (1) for $y=n$ and $y=n'$ and Lemma~\ref{gm:lem:split}(2) for $w$,
\[
 0\ge\langle w,n\rangle+\langle w,n'\rangle\ge\langle\mathfrak J,n^\flat\rangle+\langle\mathfrak J,n'^\flat\rangle\ge\sum_v\bigl(\langle u_v,n\rangle+\langle u_v,n'\rangle\bigr)=0 .
\]
So all inequalities are equalities; as each of the two summands satisfies the inequalities of (1), $\langle w,n\rangle=\langle\mathfrak J,n^\flat\rangle=\sum_v\langle u_v,n\rangle$, and $\Delta_{n,n'}(w)=0$.
\end{proof}

\begin{lemma}[Translation by an opposite pair]\label{ke:lem:Jtransl}
Let $N\subseteq\mathsf P$, $(n,n')$ an opposite pair, $u=(u_v)_{v\in N}$ points split by $(n,n')$, $\vartheta\ge0$, $j\in\N$, $s\in\mathbb P^1(K)$ and $c$ an integral grading such that $n,n'$ are split by $c$. Put $r=|N|\vartheta$. Then
\[
 \mathfrak J\bigl(N,(u_v\boxplus\vartheta\cdot n)_v\bigr)=\mathfrak J(N,u)\boxplus(r\cdot n)^\flat,\qquad E_{j,s,c}\Bigl(\mathfrak J\bigl(N,(u_v\boxplus\vartheta\cdot n)_v\bigr)\Bigr)\boxplus r\cdot n'=E_{j,s,c}\bigl(\mathfrak J(N,u)\bigr).
\]
\end{lemma}

\begin{proof}
Put $\mathfrak J=\mathfrak J(N,u)$ and $\Sigma=\sum_v\langle u_v,n\rangle$. Let $t\in\mathbb P^1(K)$. By Lemma~\ref{wl:lem:transl}, $\mathfrak J(t)=\mathcal I(N,u;t)$ is split by $(n,n')$, so $\langle\mathfrak J(t),n\rangle=-\langle\mathfrak J(t),n'\rangle$. By Proposition~\ref{jt:prop:metric}(2),(1) and the first inequality of Lemma~\ref{ke:lem:pair}(1), whose proof uses no splitting,
\[
 \langle\mathfrak J(t),n\rangle\ge\langle\mathfrak J,n^\flat\rangle\ge\Sigma,\qquad \langle\mathfrak J(t),n'\rangle\ge\langle\mathfrak J,n'^\flat\rangle\ge\sum_v\langle u_v,n'\rangle=-\Sigma .
\]
Hence $\langle\mathfrak J(t),n\rangle=-\langle\mathfrak J(t),n'\rangle\le\Sigma\le\langle\mathfrak J,n^\flat\rangle$, and with $(r\cdot n)^\flat(t)=r\cdot n$ (Proposition~\ref{jt:prop:metric}(1),(5)), $\langle\mathfrak J(t),(r\cdot n)^\flat(t)\rangle\le\langle\mathfrak J,(r\cdot n)^\flat\rangle$. Proposition~\ref{jt:prop:metric}(3) and Lemma~\ref{wl:lem:transl} give
\[
 \bigl(\mathfrak J\boxplus(r\cdot n)^\flat\bigr)(t)=\mathcal I(N,u;t)\boxplus r\cdot n=\mathcal I\bigl(N,(u_v\boxplus\vartheta\cdot n)_v;t\bigr),
\]
and Proposition~\ref{jt:prop:metric}(6) with Theorem~\ref{j5:thm:JT4}(2) gives the first identity. In the proof we also obtained $\langle\mathfrak J,(r\cdot n)^\flat\rangle=r\Sigma$.

Put $E=E_{j,s,c}$. As $r\cdot n$ is split by $c$ (Lemma~\ref{gm:lem:split}(3) for the opposite pair $c$), Lemma~\ref{ke:lem:calc}(3) gives $E((r\cdot n)^\flat)=r\cdot n$, and Lemma~\ref{ke:lem:pair}(2) gives $\langle E(\mathfrak J),r\cdot n\rangle=r\Sigma=\langle\mathfrak J,(r\cdot n)^\flat\rangle$.

The map $F_{j,s,c}:\mathfrak A\to\mathfrak L$ is a monotone map of length lattices with $\lambda\circ F_{j,s,c}=\operatorname{val}$ (Lemma~\ref{jt:lem:blat}(1)), so Lemma~\ref{jt:lem:box} gives $E(\mathfrak J\boxplus(r\cdot n)^\flat)=E(\mathfrak J)\boxplus r\cdot n$.

The pair $(r\cdot n,r\cdot n')$ is opposite, as $r\cdot n\boxplus r\cdot n'=r\cdot(n\boxplus n')=0$ (proof of Lemma~\ref{td:lem:scale}); by Lemma~\ref{ke:lem:pair}(2) and Lemma~\ref{rp:lem:inner}(1),
\[
 \Delta_{r\cdot n,r\cdot n'}(E(\mathfrak J))=r\,\Delta_{n,n'}(E(\mathfrak J))=0,
\]
so $E(\mathfrak J)$ is split by $(r\cdot n,r\cdot n')$ (Lemma~\ref{gm:lem:split}(2)), and Lemma~\ref{gm:lem:split}(4) gives $(E(\mathfrak J)\boxplus r\cdot n)\boxplus r\cdot n'=E(\mathfrak J)$.
\end{proof}

\emph{Adapted gradings.} For a point $x$ with $\operatorname{law}(x)$ of finite second moment, $\operatorname{dist}(x,x^{\langle A\rangle})^2=\int(|u|-A)_+^2\,d\operatorname{law}(x)$ by \eqref{aq:eq:clip}; it is nonincreasing in $A$ and tends to $0$ as $A\to\infty$ by dominated convergence. For a system $X$ and $j,\rho\in\N$ put
\begin{equation}\label{ke:eq:eta}
 \eta_{j,\rho}(X)=\operatorname{dist}\bigl(x_0,x_0^{\langle\rho\rangle}\bigr)+p^{-j},
\end{equation}
nonincreasing in $j$ and in $\rho$, with $\eta_{j,\rho}(X)\to0$ as $j,\rho\to\infty$.

\emph{Rounded gradings.} For opposite points $n,n'$, $j,\rho\in\N$ and $\theta\in[0,1)$ the grading of Definition~\ref{ie:def:grad}(2) is $c_{j,\theta,\rho}(n,n')=(\mathcal P(f),\mathcal P(-f))$, from Lemma~\ref{op:lem:round}(4) for the pair $(n,n')$ with $\delta=p^{-j}$, $\theta$, $R=\rho p^j$ and $f(u)=\max(-R,\min(R,\lfloor p^ju+\theta\rfloor))$.

It is a rounded grading of $(n,n')$ at $(j,\theta,\rho)$: both points are $R$-integral, $\mathcal P(f)_{\ge m}=n_{\ge p^{-j}(m-\theta)}=\varrho_R(\tau_\theta(p^j\cdot n))_{\ge m}$ for $-R<m\le R$, and every $S\in\mathfrak L$ split by $(n,n')$ is split by it (Lemma~\ref{op:lem:round}(4)). By Lemma~\ref{op:lem:round}(4), for $-R<m\le R$
\begin{equation}\label{ke:eq:steps}
 \mathcal P(f)_{\ge m}=n_{\ge p^{-j}(m-\theta)},\qquad \mathcal P(-f)_{\ge1-m}=\bigvee_{i\ge1}n'_{\ge-p^{-j}(m-\theta)+1/i}.
\end{equation}

\begin{definition}\label{ke:def:adapt}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $j\in\N$ and $\eta\ge0$. An integral grading $c=(z,z')$ on $\mathcal M$ is \emph{$\eta$-adapted for $X$ at level $j$} if
\begin{enumerate}
\item[(G1)] $g^\varsigma\cdot z=z$ and $g^\varsigma\cdot z'=z'$ for every $g\in G_p$ (action of $\mathcal M$);
\item[(G2)] every point split by $(x_0,x'_0)$ is split by $c$;
\item[(G3)] $\operatorname{dist}(p^{-j}\cdot z,x_0)\le\eta$ and $\operatorname{dist}(p^{-j}\cdot z',x'_0)\le\eta$.
\end{enumerate}
\end{definition}

\begin{lemma}[Rounded gradings are adapted]\label{ke:lem:round}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $j,\rho\in\N$ and $\theta\in[0,1)$. Then $c^+_{j,\theta,\rho}(X)=c_{j,\theta,\rho}(x_0,x'_0)$ is $\eta_{j,\rho}(X)$-adapted for $X$ at level $j$.
\end{lemma}

\begin{proof}
Let $c=(z,z')=(\mathcal P(f),\mathcal P(-f))$, $R=\rho p^j$, and $\gamma=\operatorname{law}(x_0)$, a probability measure ($\lambda(W)=1$).

(G1) Let $g\in G_p$ and $h=g^\varsigma$. As $he_0=e_0$, (X1) gives $h\cdot x_0=x_0$. As $h^{-1}=(g^{-1})^\varsigma$ fixes $e_0$ and maps $\varsigma V=\sum_{l\ge1}\F_pe_l$ into itself, $e^*_0\circ h^{-1}=e^*_0$ and $h\cdot x'_0=X_H(e^*_0\circ h^{-1})=x'_0$. The action of $h$ is an automorphism of the filtered space preserving normalized length; it commutes with joins of increasing sequences (proof of Lemma~\ref{mp:lem:interp}(2)).

By \eqref{ke:eq:steps}, $h(z_{\ge m})=z_{\ge m}$ and $h(z'_{\ge1-m})=z'_{\ge1-m}$ for $-R<m\le R$; as $z,z',h\cdot z,h\cdot z'$ are $R$-integral, $h\cdot z=z$ and $h\cdot z'=z'$.

(G2) is Lemma~\ref{op:lem:round}(4), applied to the steps of a point.

(G3) Let $c_\rho(u)=\min(\rho,\max(-\rho,u))$. By Lemma~\ref{op:lem:round}(1), $x_0=\mathcal P(u)$, $x'_0=\mathcal P(-u)$, $p^{-j}\cdot z=\mathcal P(p^{-j}f)$, $p^{-j}\cdot z'=\mathcal P(-p^{-j}f)$, and $x_0^{\langle\rho\rangle}=\mathcal P(c_\rho)$, as $\mathcal P(c_\rho)_{\ge a}=C(\{c_\rho\ge a\})=C(\{u\ge h(a)\})=(x_0)_{\ge h(a)}$ with $h$ as before \eqref{aq:eq:clip}.

Since $\theta\in[0,1)$, $|p^{-j}\lfloor p^ju+\theta\rfloor-u|\le p^{-j}$, and $c_\rho$ is $1$-Lipschitz with $p^{-j}f(u)=c_\rho(p^{-j}\lfloor p^ju+\theta\rfloor)$; so $|p^{-j}f-c_\rho|\le p^{-j}$ and, by Lemma~\ref{op:lem:round}(1),
\[
 \operatorname{dist}\bigl(p^{-j}\cdot z,x_0^{\langle\rho\rangle}\bigr)^2=\int\bigl(p^{-j}f-c_\rho\bigr)^2\,d\gamma\le p^{-2j}.
\]
By the triangle inequality $\operatorname{dist}(p^{-j}\cdot z,x_0)\le p^{-j}+\operatorname{dist}(x_0^{\langle\rho\rangle},x_0)=\eta_{j,\rho}(X)$; and
\[
 \operatorname{dist}(p^{-j}\cdot z',x'_0)^2=\int(-p^{-j}f+u)^2\,d\gamma=\operatorname{dist}(p^{-j}\cdot z,x_0)^2.
\]
\end{proof}

\emph{The plane family of a grading.} For $0\ne d\in V$ let $\ell_d:\mathsf P\to V\smallsetminus0$, $\ell_d(s)=e_0+s\,\varsigma d$ $(s\in\F_p)$, $\ell_d(\infty)=\varsigma d$; as $\varsigma d\in\sum_{l\ge1}\F_pe_l$ is nonzero, $\ell_d(s)\ne0$. Since $\varsigma e_0=e_1$, $\ell_{e_0}(s)=d_s$ for $s\in\mathsf P$.

\begin{definition}\label{ke:def:fam}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $j\in\N$ and $c$ an integral grading on $\mathcal M$. For $0\ne d\in V$ put $u^d=(X_F(\ell_d(s)))_{s\in\mathsf P}$ and
\[
 U_{j,c}(d)=E_{j,0,c}\bigl(\mathfrak J(\mathsf P,u^d)\bigr).
\]
We write $\mathfrak J^F_X=\mathfrak J(\mathsf P,u^{e_0})=\mathfrak J(\mathsf P,(X_F(d_s))_{s\in\mathsf P})$, so $U_{j,c}(e_0)=E_{j,0,c}(\mathfrak J^F_X)$.
\end{definition}

For $s\in\mathsf P$ let $g_s\in G_p$ be: for $s\in\F_p$, $g_se_0=e_0+se_1$ and $g_se_l=e_l$ ($l\ge1$); for $s=\infty$, $g_\infty$ exchanges $e_0,e_1$ and fixes $e_l$ ($l\ge2$). Let $\gamma_s\in\mathrm{GL}_2(\F_p)$ act on $\mathbb P^1(K)$ by $t\mapsto t+s$ ($s\in\F_p$), resp.\ $t\mapsto1/t$ ($s=\infty$). Then $\gamma_s\cdot\mathsf P=\mathsf P$, $\gamma_s\cdot0=s$, and $g_sd_t\in\F_p^\times d_{\gamma_s\cdot t}$ for $t\in\mathsf P$; so by (X1), (X2), for every system $Y$ on $\mathcal M$,
\begin{equation}\label{ke:eq:gs}
 g_s\cdot y_0=Y_F(d_s),\qquad g_s\cdot\bigl(Y_F(d_t)\bigr)_{t\in\mathsf P}=\bigl(Y_F(d_t)\bigr)_{t\in\mathsf P}\circ\gamma_s .
\end{equation}

\begin{proposition}[Plane family of an adapted grading]\label{ke:prop:soft}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $j\in\N$, $\eta\ge0$, $c$ an $\eta$-adapted grading for $X$ at level $j$, and $U=U_{j,c}$.
\begin{enumerate}
\item $U$ satisfies (U1) of Definition~\ref{tq:def:plane}.
\item $\operatorname{law}(U(e_0))=\operatorname{law}(I_X)$; so $\operatorname{dist}(U(e_0),U(e_0)^{\langle A\rangle})=\operatorname{dist}(I_X,I_X^{\langle A\rangle})$ $(A\ge0)$, $\|U(e_0)\|=S_X$ and $\overline{U(e_0)}=0$.
\item (R1) holds: $\sum_{s\in\mathsf P}\langle X_F(d_s),L\rangle\le\langle U(e_0),L\rangle$ for every point $L$ split by $(x_0,x'_0)$.
\item $\Delta_{x_0,x'_0}(U(e_0))\le2\eta S_X$, $\Delta_{x_1,x'_1}(U(e_0))\le2\eta S_X$, $\Delta_{x_2,x'_2}(U(e_0))=\Delta_{V,V'}(U(e_0))=0$; so $X$ is $2\eta S_X$-balanced for $U$.
\item $\bigl|\langle U(e_0),x_0\rangle+\langle U(e_0),x_1\rangle-k\|x_0\|^2\bigr|\le2\eta S_X$.
\item (R3) holds: for every filtered space $\mathcal M'$ over $K$, morphism $\varphi:\mathcal M\to\mathcal M'$ preserving normalized length and opposite points $n,n'$ of $\mathcal M'$ such that $\varphi_*y$ is split by $(n,n')$ for every point $y$ of $\mathcal M$, $\sum_{s\in\mathsf P}\langle\varphi_*X_F(d_s),n\rangle\le\langle\varphi_*U(e_0),n\rangle$.
\item $\sigma_U=U(e_0)\boxplus\lambda_p\cdot V'=E_{j,0,c}(\mathfrak J_X)$; in particular $\sigma_U=E^+_{j,\theta,\rho}(X)$ if $c=c^+_{j,\theta,\rho}(X)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write
\[
 E=E_{j,0,c},\qquad U_0=U(e_0),\qquad c=(z,z').
\]
By Lemma~\ref{ir:lem:def}(1) for $G=H=X$ ($X$ is split by $X$, Lemma~\ref{te:lem:split}(1)), $(V,V')$ is opposite and $V,V'$ are split by $(x_0,x'_0)$, hence by $c$ (G2). By Lemma~\ref{tf:lem:mid}(3),(4) for $Z=X$, $X^\circ(s)$ and $V$ are split by $(V,V')$ and $X_F(d_s)=X^\circ(s)\boxplus\frac12\cdot V$; by Lemma~\ref{gm:lem:split}(3), $X_F(d_s)$ is split by $(V,V')$ $(s\in\mathsf P)$.

(1) Let $g\in G_p$, $h=g^\varsigma$ and $0\ne d\in V$. As $he_0=e_0$ and $h\varsigma d=\varsigma gd$, $h\ell_d(s)=\ell_{gd}(s)$, and by (X1) $h\cdot u^d=u^{gd}$. By (G1), $h_*c=c$. Lemmas~\ref{ke:lem:calc}(1) and~\ref{ke:lem:Jtr}(1) for the automorphism $\varphi=h$ give
\[
 h\cdot U(d)=E_{j,0,h_*c}\bigl(h_\natural\mathfrak J(\mathsf P,u^d)\bigr)=E\bigl(\mathfrak J(\mathsf P,h\cdot u^d)\bigr)=U(gd).
\]
Let $r\in\F_p^\times$ and $\gamma\in\mathrm{GL}_2(\F_p)$ acting by $t\mapsto rt$; $\gamma$ fixes $0,\infty$ and $\gamma\cdot\mathsf P=\mathsf P$. As $\ell_{rd}(s)=\ell_d(rs)$ $(s\in\F_p)$ and $X_F(r\varsigma d)=X_F(\varsigma d)$ (X2), $u^{rd}=u^d\circ\gamma$. Lemmas~\ref{ke:lem:Jtr}(2) and~\ref{ke:lem:calc}(2) give $U(rd)=E(\mathfrak J(\mathsf P,u^d)\cdot\gamma)=E_{j,\gamma\cdot0,c}(\mathfrak J(\mathsf P,u^d))=U(d)$.

(2) By Lemma~\ref{ie:lem:wpt}(2) and Lemma~\ref{ke:lem:Jtr}(3),
\[
 \operatorname{law}(U_0)=\operatorname{law}(\mathfrak J^F_X)=\operatorname{law}(I_X).
\]
The distances to the clipped points and the norms depend only on the laws \eqref{aq:eq:clip}, and $\overline{U_0}=\sum_s\overline{X_F(d_s)}=0$, since $X_F(d_s)=g_s\cdot x_0$ \eqref{ke:eq:gs} has the law of $x_0$ (Lemma~\ref{mp:lem:interp}(1)) and $\bar x_0=0$ (X3).

(3) $L$ is split by $c$ (G2); apply Lemma~\ref{ke:lem:pair}(1) with $N=\mathsf P$, $u=u^{e_0}$, $y=L$.

(4) By Lemma~\ref{ke:lem:calc}(4), $\Delta_{z,z'}(U_0)=0$, and by Lemma~\ref{rp:lem:inner}(1), $\langle U_0,p^{-j}\cdot z\rangle+\langle U_0,p^{-j}\cdot z'\rangle=-p^{-j}\Delta_{z,z'}(U_0)=0$. By Lemma~\ref{j3:lem:quad} (second inequality, for the length lattice $\mathfrak L$), (G3) and (2),
\[
 \Delta_{x_0,x'_0}(U_0)=\bigl(\langle U_0,p^{-j}\cdot z\rangle-\langle U_0,x_0\rangle\bigr)+\bigl(\langle U_0,p^{-j}\cdot z'\rangle-\langle U_0,x'_0\rangle\bigr)\le2\eta\|U_0\|=2\eta S_X .
\]
By (1) and (3), $U$ satisfies (U1) and (R1); Lemma~\ref{ir:lem:def}(3) for $G=H=X$ gives $\Delta_{V,V'}(U_0)=\Delta_{x_2,x'_2}(U_0)=0$, and Lemma~\ref{ir:lem:def}(2) gives
\[
 \Delta_{x_1,x'_1}(U_0)\le\Delta_{x_0,x'_0}(U_0)+\Delta_{V,V'}(U_0)\le2\eta S_X.
\]

(5) \emph{The pairing with $V$.} By Lemma~\ref{ke:lem:pair}(2) for $(n,n')=(V,V')$, $\langle U_0,V\rangle=\sum_s\langle X_F(d_s),V\rangle$. By Lemma~\ref{tf:lem:cross}(1), $x_1$ is split by $(x_0,x'_0)$ and $x_0$ by $(x_1,x'_1)$, $\langle x_0,x_1\rangle=0$ and $\|x_1\|=\|x_0\|$; by Lemma~\ref{gm:lem:split}(1),(3) (with $x_0$ split by $(x_0,x'_0)$),
\[
 \langle x_0,V\rangle=\|x_0\|^2+\langle x_0,x_1\rangle=\|x_0\|^2,\qquad \langle x_1,V\rangle=\langle x_1,x_0\rangle+\|x_1\|^2=\|x_0\|^2 .
\]
Let $s\in\F_p^\times$ and $g\in G_p$ with $ge_0=e_0$, $ge_1=se_1$, $ge_l=e_l$ ($l\ge2$). Applying $g$ to (X5), with (X1), (X2) and Lemma~\ref{mp:lem:interp}(1), gives $X_F(d_s)\boxplus x_1=x_0\boxplus x_1=V$; this also holds for $s=0$.

As $g_sd_\infty=d_\infty$, $g_s\cdot x_1=x_1$ and $g_s\cdot V=X_F(d_s)\boxplus x_1=V$ for $s\in\F_p$, so $\langle X_F(d_s),V\rangle=\langle g_s\cdot x_0,g_s\cdot V\rangle=\langle x_0,V\rangle$. Hence, with $X_F(d_\infty)=x_1$, $\langle U_0,V\rangle=\sum_s\langle X_F(d_s),V\rangle=k\|x_0\|^2$.

\emph{The bound.} By the proof of Lemma~\ref{ir:lem:def}(2) for $G=X$, $V\boxplus x'_0=x_1$. By Lemma~\ref{rp:lem:inner}(3) for $V=x_0\boxplus x_1$ and $x_1=V\boxplus x'_0$,
\[
 \langle U_0,x_0\rangle+\langle U_0,x_1\rangle\le\langle U_0,V\rangle\le\langle U_0,x_1\rangle-\langle U_0,x'_0\rangle .
\]
So $-\Delta_{x_0,x'_0}(U_0)\le\langle U_0,x_0\rangle+\langle U_0,x_1\rangle-k\|x_0\|^2\le0$, and (4) gives the bound.

(6) The points $\varphi_*z,\varphi_*z'$ are opposite (Lemma~\ref{gm:lem:split}(6)) and split by $(n,n')$; by Lemma~\ref{te:lem:split}(2), $n,n'$ are split by $\varphi_*c$. By Lemmas~\ref{ke:lem:calc}(1) and~\ref{ke:lem:Jtr}(1), $\varphi_*U_0=E_{j,0,\varphi_*c}(\mathfrak J(\mathsf P,\varphi_*u^{e_0}))$; apply Lemma~\ref{ke:lem:pair}(1) on $\mathcal M'$ with $y=n$.

(7) $\sigma_U=U_0\boxplus\lambda_p\cdot V'$ by the definition after Definition~\ref{aq:def:approx}. The points $X^\circ(s)$ are split by $(V,V')$, $X^\circ(s)\boxplus\frac12\cdot V=X_F(d_s)$, and $V,V'$ are split by $c$; Lemma~\ref{ke:lem:Jtransl} with $N=\mathsf P$, $u=X^\circ$, $\vartheta=\frac12$, $r=\lambda_p$ gives
\[
 E(\mathfrak J^F_X)\boxplus\lambda_p\cdot V'=E(\mathfrak J(\mathsf P,X^\circ))=E(\mathfrak J_X).
\]
For $c=c^+_{j,\theta,\rho}(X)$ the right side is $E^+_{j,\theta,\rho}(X)$ by definition (\S\ref{ie:sss:inc}).
\end{proof}

\emph{Variation of one jet functional.} We prove the variation of one jet functional along a weighted evaluation (Proposition~\ref{ke:inp:diff}). We use, besides the results listed above, Lemmas~\ref{rp:lem:linalg}, \ref{rp:lem:monotone}, \ref{j3:lem:jet}, \ref{j3:lem:phi}, \ref{j4:lem:layer}, \ref{j4:lem:dA}, \ref{iw:lem:bands}, \ref{iw:lem:fin}, Propositions~\ref{j3:prop:Jsys}, \ref{j4:prop:lat}, Theorem~\ref{j4:thm:J}, the formulas \eqref{rp:eq:Phiint}, \eqref{gm:eq:ind}, \eqref{im:eq:meet}, \eqref{im:eq:proj}, and the roundings $\varrho_r$ of \S\ref{rp:sss:interp}.

For graded systems the inequality is obtained on one finite jet space by refining the filtration of $W^{[n]}$ by total weight $i+m$ (coefficient $i$, band $m$ of $c$) according to the coefficient, first for integral points (Lemma~\ref{kf:lem:int}), then for bounded points by averaging over roundings (Lemmas~\ref{kf:lem:avg} and~\ref{kf:lem:gen}); it passes to $\mathfrak A$ by density and to $\mathfrak B$ by integration over the steps.

For an integral grading $c$ of range $R$ and a graded system $\mathfrak b$ at $t$ we write $Q_j$ $(0\le j\le2R)$ for the spaces of Definition~\ref{ie:def:wev}, $J^{\mathfrak b}_t$ for the jet functional of Definition~\ref{j3:def:Jsys}, and $\varpi_m:W\to W^c_m$ for the projections of the decomposition \eqref{im:eq:bands}. By \eqref{im:eq:proj} for $\iota=\{0\}$,
\begin{equation}\label{kf:eq:D}
 \begin{gathered}
 D_{c,\{0\}}(B)=\bigoplus_{|m|\le R}\varpi_m\bigl(B\cap(z_c)_{\ge m}\bigr),\\
 \bigl(A+(z_c)_{\ge m+1}\bigr)\cap(z'_c)_{\ge-m}=\varpi_m(A)\quad\bigl(A\in\mathfrak L,\ A\subseteq(z_c)_{\ge m}\bigr).
 \end{gathered}
\end{equation}
For $|m|\le R$ and $A\subseteq(z_c)_{\ge m}$, $\varpi_m(A)=(A+(z_c)_{\ge m+1})\cap W^c_m$, and $A+(z_c)_{\ge m+1}=(z_c)_{\ge m+1}\oplus\varpi_m(A)$, as $(z_c)_{\ge m}=(z_c)_{\ge m+1}\oplus W^c_m$ (Lemma~\ref{iw:lem:bands}).

If $c=(z,z')$ is an integral grading of range $R$, it is one of range $R+1$; then $W^c_{\pm(R+1)}=0$, $E_{t,c}(\mathfrak b)$ is unchanged (Lemma~\ref{iw:lem:fin}(4)), and so is $D_c$: for $B\in\mathcal D(\iota)$ the two added terms of Definition~\ref{im:def:assoc} are $\bigl((B\cap Z^\iota_{R+1})+Z^\iota_{R+2}\bigr)\cap Z'^\iota_{-R-1}=0$ and $\bigl((B\cap Z^\iota_{-R-1})+Z^\iota_{-R}\bigr)\cap Z'^\iota_{R+1}=Z'^\iota_{R+1}=0$, as $z_{\ge R+1}=z'_{\ge R+1}=0$ and $z_{\ge-R}=W$. So we may assume $R\ge1$ below.

\begin{lemma}[Integral points]\label{kf:lem:int}
Let $\mathfrak b$ be a graded system, $t\in\mathbb P^1(K)$, $v=\operatorname{val}(\mathfrak b)$, $c=(z,z')$ an integral grading of range $R$, $T=E_{t,c}(\mathfrak b)$ and $T_m=T\cap W^c_m$.
\begin{enumerate}
\item $T_m=Q_{R-m}$ for $|m|\le R$, $T=\bigoplus_{|m|\le R}T_m$, $T$ is split by $c$, and $\sum_{|m|\le R}\lambda(T_m)=\lambda(T)=v$.
\item For every $S$-integral point $y$ $(S\in\N)$, with $x=(D_c)_*y$,
\[
 J^{\mathfrak b}_t(y)-J^{\mathfrak b}_t(z)\le\sum_{|m|\le R}\bigl(\langle x,\mathbf 1_{T_m}\rangle-m\,\lambda(T_m)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{iw:lem:fin}(3),
\[
 Q_j\subseteq W^c_{R-j},\qquad T=\sum_jQ_j,\qquad \sum_j\lambda(Q_j)=\lambda(T)=v.
\]
By \eqref{im:eq:bands} and the uniqueness of the components, $T=\bigoplus_mQ_{R-m}$ and $T\cap W^c_m=Q_{R-m}$; so $T=\sum_m(T\cap W^c_m)$ is split by $c$.

(2) An $S$-integral point is $(S+1)$-integral, and the assertion does not involve $S$. If $c$ is regarded as of range $R+1$, then $T$, $D_c$ and $x$ are unchanged (remark before the lemma), and the two added terms vanish: $T_{\pm(R+1)}\subseteq W^c_{\pm(R+1)}=0$ and $\langle x,\mathbf 1_0\rangle=0$. So we may assume $R,S\ge1$. Put
\[
 D=S+R,\qquad L=S+2R,\qquad n=L+D+R,\qquad J=J_n(\mathfrak b,t),\qquad Z_N=Z_n(z)_{\ge N}=\prod_{i<n}z_{\ge N-i}
\]
$(N\in\Z)$,
$Y=Z_n(y)_{\ge L}$, with the points $Z_n(\cdot)$ of Lemma~\ref{j3:lem:prod}; jet spaces at $t$ are formed in the chart fixed at $t$ (\S\ref{ie:sss:inc}). As $D_{c,\{0\}}$ is monotone with $\lambda\circ D_{c,\{0\}}=\lambda$ (Lemma~\ref{im:lem:assoc}(1)), $D_{c,\{0\}}(W)=W$ and $D_{c,\{0\}}(0)=0$, so $x$ is $S$-integral.

\emph{Step 1: the jet functional of an integral point.} Let $u$ be $r$-integral $(r\ge1)$ and $L'\ge r$, $n'\ge L'+r$. We claim
\begin{equation}\label{kf:eq:Jint}
 J^{\mathfrak b}_t(u)=\lambda\bigl(J_{n'}(\mathfrak b,t)\cap Z_{n'}(u)_{\ge L'}\bigr)-(n'-L')v .
\end{equation}
For $a\in(r-1,r]$ and $i\in\N$, $u_{\ge a-i}=u_{\ge r-i}$; so Proposition~\ref{j3:prop:Jsys}(3),(2) gives
\[
 J^{\mathfrak b}_t(u)=\varphi_{2r}((u_{\ge r-i})_{i<2r})-rv.
\]
As $u_{\ge L'-i}=0$ for $i<L'-r$, $L'-r$ applications of Lemma~\ref{j3:lem:phi}(3) give $\varphi_{n'}((u_{\ge L'-i})_{i<n'})=\varphi_{n'-L'+r}((u_{\ge r-i})_{i<n'-L'+r})$; as $u_{\ge r-i}=W$ for $i\ge2r$ and $n'-L'+r\ge2r$, Lemma~\ref{j3:lem:phi}(2) gives
\[
 \varphi_{n'-L'+r}((u_{\ge r-i})_i)=\varphi_{2r}((u_{\ge r-i})_{i<2r})+(n'-L'-r)v.
\]
Since $\varphi_{n'}((u_{\ge L'-i})_{i<n'})=\lambda(J_{n'}\cap Z_{n'}(u)_{\ge L'})$, this is \eqref{kf:eq:Jint}.

\emph{Step 2: the two ends.} For $i<n$,
\[
 L-i\le S\Longrightarrow L-D-i\le-R\Longrightarrow z_{\ge L-D-i}=W,\qquad L+D-i\le R\Longrightarrow L-i\le-S\Longrightarrow y_{\ge L-i}=W,
\]
and $y_{\ge L-i}=0$ if $L-i>S$, $z_{\ge L+D-i}=0$ if $L+D-i>R$. Hence $Y\subseteq Z_{L-D}$ and $Z_{L+D}\subseteq Y$. Put $F_k=\lambda(J\cap Y\cap Z_{L-D+k})$ $(0\le k\le2D)$; then $F_0=\lambda(J\cap Y)$ and $F_{2D}=\lambda(J\cap Z_{L+D})$. By \eqref{kf:eq:Jint} for $(u,r,L')=(y,S,L)$ and $(z,R,L+D)$ ($L\ge S$, $n\ge L+S$, $n=L+D+R$),
\begin{equation}\label{kf:eq:ends}
 J^{\mathfrak b}_t(y)-J^{\mathfrak b}_t(z)=\bigl(F_0-(n-L)v\bigr)-\bigl(F_{2D}-Rv\bigr)=F_0-F_{2D}-Dv .
\end{equation}

\emph{Step 3: one step of total weight.} Let $R\le N\le n-R-1$. We claim
\begin{equation}\label{kf:eq:step}
 \lambda(J\cap Y\cap Z_N)-\lambda(J\cap Y\cap Z_{N+1})\le\sum_{|m|\le R}\lambda\bigl(T_m\cap x_{\ge L-N+m}\bigr).
\end{equation}
For $0\le j\le n$ put $Z^{(j)}=\prod_{i<n}z_{\ge N-i+[i<j]}$, $U_j=J\cap Z^{(j)}$, $V_j=U_j\cap Y$ and $m_j=N-j$. Then $Z^{(0)}=Z_N$, $Z^{(n)}=Z_{N+1}$, and $V_{j+1}=V_j\cap\pi_j^{-1}(z_{\ge m_j+1})$ for $j<n$, with the coordinate $\pi_j$ of $W^{[n]}$; also $A_j:=\pi_jV_j\subseteq z_{\ge m_j}$. By Lemma~\ref{rp:lem:linalg}(1),
\[
 \lambda(V_j)-\lambda(V_{j+1})=\lambda\bigl(A_j+z_{\ge m_j+1}\bigr)-\lambda\bigl(z_{\ge m_j+1}\bigr).
\]
If $m_j>R$, then $A_j\subseteq z_{\ge m_j}=0$; if $m_j<-R$, then $z_{\ge m_j+1}=W$; in both cases the difference is $0$. Let $|m_j|\le R$ and $m=m_j$. By the remark after \eqref{kf:eq:D}, the difference is $\lambda(\varpi_m(A_j))$, and $\varpi_m(A_j)=(A_j+z_{\ge m+1})\cap z'_{\ge-m}$.

\emph{$\varpi_m(A_j)\subseteq T_m$.} Put $h=N-R\ge0$; then $j=N-m\ge h$. For $i<h$, $N-i+[i<j]\ge R+1$ and $z_{\ge R+1}=0$, so $Z^{(j)}\subseteq E_h$ (Definition~\ref{j3:def:jet}), and by Lemma~\ref{j3:lem:jet}(1) ($h<n$) and $N-(h+i)=R-i$,
\[
 U_j=\iota_h\Bigl(J_{n-h}(\mathfrak b,t)\cap\prod_{i<n-h}z_{\ge R-i+[i<j-h]}\Bigr),\qquad \pi_j\iota_h=\pi_{j-h}.
\]
Here $j-h=R-m\in[0,2R]$ and $n-h=n-N+R\ge2R+1$; Lemma~\ref{iw:lem:fin}(1) gives
\[
 (\pi_jU_j+z_{\ge m+1})\cap z'_{\ge-m}=Q_{R-m}=T_m.
\]
As $A_j\subseteq\pi_jU_j$, $\varpi_m(A_j)\subseteq T_m$.

\emph{$\varpi_m(A_j)\subseteq x_{\ge L-j}$.} As $V_j\subseteq Y$, $A_j\subseteq y_{\ge L-j}\cap z_{\ge m}$, and by \eqref{kf:eq:D},
\[
 \varpi_m(A_j)\subseteq\varpi_m(y_{\ge L-j}\cap z_{\ge m})\subseteq D_{c,\{0\}}(y_{\ge L-j})=x_{\ge L-j}.
\]

Since $L-j=L-N+m$ and $j\mapsto m_j$ is injective, summing over $j<n$ gives \eqref{kf:eq:step}.

\emph{Step 4: summation.} For $0\le k<2D$, $N=L-D+k$ satisfies $R\le N\le n-R-1$ and $L-N=D-k$. By \eqref{kf:eq:step},
\[
 F_0-F_{2D}=\sum_{k<2D}(F_k-F_{k+1})\le\sum_{|m|\le R}\ \sum_{u=m-D+1}^{m+D}\lambda(T_m\cap x_{\ge u}) .
\]
For $|m|\le R$, $m-D\le-S$ and $m+D\ge S$; as $x$ is $S$-integral, $x_{\ge u}=W$ for $u\le-S$ and $x_{\ge u}=0$ for $u>S$, so by \eqref{rp:eq:Phiint} and \eqref{gm:eq:ind}
\[
 \sum_{u=m-D+1}^{m+D}\lambda(T_m\cap x_{\ge u})=(D-S-m)\lambda(T_m)+\sum_{u=-S+1}^{S}\lambda(T_m\cap x_{\ge u})=(D-m)\lambda(T_m)+\langle x,\mathbf 1_{T_m}\rangle .
\]
With $\sum_m\lambda(T_m)=v$ by (1), $F_0-F_{2D}\le Dv+\sum_m(\langle x,\mathbf 1_{T_m}\rangle-m\lambda(T_m))$; insert into \eqref{kf:eq:ends}.
\end{proof}

For a point $x$ of $\mathcal M$, $r\in\N$ and $\theta\in[0,1)$ put $x^{\theta,r}=\varrho_{r+1}(\tau_\theta x)$, with the rounding $\varrho_{r+1}$ of \S\ref{rp:sss:interp} and the translate $\tau_\theta$ of \S\ref{ie:sss:inc}.

\begin{lemma}[Averaging over roundings]\label{kf:lem:avg}
Let $r\ge1$ and $x$ an $r$-bounded point of $\mathcal M$; write $x^\theta=x^{\theta,r}$.
\begin{enumerate}
\item $x^\theta_{\ge a}=x_{\ge\lceil a\rceil-\theta}$ for all $a\in\R$, and $x^\theta$ is $(r+1)$-integral. For a monotone $\phi:\mathfrak L\to\mathfrak L$ with $\lambda\circ\phi=\lambda$, $\phi_*x$ is $r$-bounded and $\phi_*(x^\theta)=(\phi_*x)^\theta$.
\item For $A\in\mathfrak L$, $\theta\mapsto\langle x^\theta,\mathbf 1_A\rangle$ is nondecreasing on $[0,1)$ and $\int_0^1\langle x^\theta,\mathbf 1_A\rangle\,d\theta=\langle x,\mathbf 1_A\rangle$.
\item For a graded system $\mathfrak b$ and $t\in\mathbb P^1(K)$, $\theta\mapsto J^{\mathfrak b}_t(x^\theta)$ is nondecreasing on $[0,1)$ and $\int_0^1J^{\mathfrak b}_t(x^\theta)\,d\theta=J^{\mathfrak b}_t(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $(\tau_\theta x)_{\ge b}=x_{\ge b-\theta}$, so $x^\theta_{\ge a}=W$ for $a\le-r-1$, $x_{\ge\lceil a\rceil-\theta}$ for $-r-1<a\le r+1$, and $0$ for $a>r+1$. For $a\le-r-1$, $\lceil a\rceil-\theta\le-r$ and $x_{\ge\lceil a\rceil-\theta}=W$; for $a>r+1$, $\lceil a\rceil-\theta>r$ and $x_{\ge\lceil a\rceil-\theta}=0$. This gives the formula, and $x^\theta$ is $(r+1)$-integral.

By strict monotonicity of $\lambda$, $\phi(W)=W$ and $\phi(0)=0$; so $\phi_*x$ is $r$-bounded, and $\phi(x_{\ge\lceil a\rceil-\theta})=(\phi_*x)_{\ge\lceil a\rceil-\theta}$.

(2) By \eqref{rp:eq:Phiint} and \eqref{gm:eq:ind} for the $(r+1)$-integral point $x^\theta$,
\[
 \langle x^\theta,\mathbf 1_A\rangle=\sum_{b=-r}^{r+1}\lambda(x_{\ge b-\theta}\cap A)-(r+1)\lambda(A),
\]
nondecreasing in $\theta$. As $b-\theta$ runs over $(b-1,b]$, $\int_0^1\langle x^\theta,\mathbf 1_A\rangle\,d\theta=\int_{-r-1}^{r+1}\lambda(x_{\ge a}\cap A)\,da-(r+1)\lambda(A)$. By \eqref{gm:eq:ind} and $x_{\ge a}=W$ $(a\le-r)$, $x_{\ge a}=0$ $(a>r)$, this is $\langle x,\mathbf 1_A\rangle$.

(3) Let $v=\operatorname{val}(\mathfrak b)$ and $F_{2r+2}$ as in Definition~\ref{j3:def:Jsys}. Both $x$ and $x^\theta$ are $(r+1)$-bounded. For $a\in(r,r+1]$ and $i\in\N$, $x^\theta_{\ge a-i}=x_{\ge r+1-i-\theta}$, so Proposition~\ref{j3:prop:Jsys}(3),(2) give
\[
 J^{\mathfrak b}_t(x^\theta)=F_{2r+2}(x,r+1-\theta)-(r+1)v,\qquad J^{\mathfrak b}_t(x)=\int_r^{r+1}F_{2r+2}(x,a)\,da-(r+1)v .
\]
As $F_{2r+2}(x,\cdot)$ is nonincreasing (Proposition~\ref{j3:prop:Jsys}(1)), the first is nondecreasing in $\theta$, and the substitution $a=r+1-\theta$ gives the identity.
\end{proof}

\begin{lemma}[Bounded points]\label{kf:lem:gen}
Let $\mathfrak b$ be a graded system, $t\in\mathbb P^1(K)$, $c=(z,z')$ an integral grading and $y$ a bounded point of $\mathcal M$. Then
\[
 J^{\mathfrak b}_t(y)-J^{\mathfrak b}_t(z)\le\bigl\langle(D_c)_*y\boxplus z',\ \mathbf 1_{E_{t,c}(\mathfrak b)}\bigr\rangle .
\]
\end{lemma}

\begin{proof}
Let $R\ge1$ be the range of $c$, $T$, $T_m$ as in Lemma~\ref{kf:lem:int}, $y$ $r$-bounded $(r\ge1)$, $x=(D_c)_*y$, and $\Gamma(u)=\sum_{|m|\le R}(\langle u,\mathbf 1_{T_m}\rangle-m\lambda(T_m))$ for points $u$. By Lemma~\ref{kf:lem:avg}(1) for $\phi=D_{c,\{0\}}$, $x$ is $r$-bounded and $(D_c)_*(y^{\theta,r})=x^{\theta,r}$, and $y^{\theta,r}$ is $(r+1)$-integral.

Lemma~\ref{kf:lem:int}(2) gives $J^{\mathfrak b}_t(y^{\theta,r})-J^{\mathfrak b}_t(z)\le\Gamma(x^{\theta,r})$ for $\theta\in[0,1)$; integrating over $\theta$ with Lemma~\ref{kf:lem:avg}(2),(3),
\[
 J^{\mathfrak b}_t(y)-J^{\mathfrak b}_t(z)\le\Gamma(x).
\]
By Lemma~\ref{im:lem:assoc}(2), $x$ is split by $c$, and so is $T$ (Lemma~\ref{kf:lem:int}(1)); by \eqref{im:eq:meet}, $\lambda(x_{\ge a}\cap T)=\sum_m\lambda(x_{\ge a}\cap T_m)$ for all $a$, whence $\langle x,\mathbf 1_T\rangle=\sum_m\langle x,\mathbf 1_{T_m}\rangle$ by \eqref{gm:eq:ind}. By Lemma~\ref{iw:lem:bands}, $z'$ is $R$-integral with $z'_{\ge b}=\sum_{-R\le m\le-b}W^c_m$ $(b\in\Z)$, so by \eqref{im:eq:meet} and \eqref{rp:eq:Phiint}
\[
 \langle z',\mathbf 1_T\rangle=\sum_{b=-R+1}^{R}\ \sum_{-R\le m\le-b}\lambda(T_m)-R\sum_m\lambda(T_m)=\sum_{|m|\le R}\bigl((R-m)-R\bigr)\lambda(T_m)=-\sum_mm\,\lambda(T_m).
\]
Hence $\Gamma(x)=\langle x,\mathbf 1_T\rangle+\langle z',\mathbf 1_T\rangle\le\langle x\boxplus z',\mathbf 1_T\rangle$ by Lemma~\ref{rp:lem:inner}(3).
\end{proof}

\begin{proposition}[Variation of one jet functional]\label{ke:inp:diff}
Let $j\in\N$, $s\in\mathbb P^1(K)$, $c=(z,z')$ an integral grading on a filtered space $\mathcal M$ over $K$, $\xi\in\mathfrak B$ and $y$ a point of $\mathcal M$. Then
\[
 J_s(y,\xi)-J_s\bigl(p^{-j}\cdot z,\xi\bigr)\le\bigl\langle(D_c)_*y\boxplus p^{-j}\cdot z',\ E_{j,s,c}(\xi)\bigr\rangle .
\]
\end{proposition}

\begin{proof}
Let $R$ be the range of $c$, $F=F_{j,s,c}$ (Proposition~\ref{ie:inp:wev}), $\tilde z=p^{-j}\cdot z$ and, for a point $y$, $w_y=(D_c)_*y\boxplus p^{-j}\cdot z'$ and $h_y(A)=\langle w_y,\mathbf 1_A\rangle$ $(A\in\mathfrak L)$. The point $\tilde z$ is $R$-bounded, as $z$ is $R$-integral.

\emph{Step 1: generators.} Let $y$ be bounded, $i\in\N$, $f=j+i$, $\mathfrak b$ a regular graded system, $t=\operatorname{Fr}^{-f}(s)$ and $c_i=p^i\cdot c=(p^i\cdot z,p^i\cdot z')$, of range $p^iR$. We claim
\begin{equation}\label{kf:eq:gen}
 J_s(y,\mathfrak b^{[f]})-J_s(\tilde z,\mathfrak b^{[f]})\le h_y\bigl(F(\mathfrak b^{[f]})\bigr).
\end{equation}
By the proof of Lemma~\ref{ke:lem:calc}(4), the nonzero bands of $c_i$ are $W^{c_i}_{p^im}=W^c_m$, with $(p^i\cdot z)_{\ge p^im}=z_{\ge m}$; by \eqref{kf:eq:D} for $c_i$ and for $c$, $D_{c_i,\{0\}}=D_{c,\{0\}}$. By Proposition~\ref{j4:prop:lat}(2), $p^f\cdot\tilde z=p^i\cdot z$, Lemma~\ref{kf:lem:gen} for the bounded point $p^f\cdot y$ and the grading $c_i$, and $F(\mathfrak b^{[f]})=E_{t,c_i}(\mathfrak b)=:T$,
\[
 J_s(y,\mathfrak b^{[f]})-J_s(\tilde z,\mathfrak b^{[f]})=p^{-f}\bigl(J^{\mathfrak b}_t(p^f\cdot y)-J^{\mathfrak b}_t(p^i\cdot z)\bigr)\le p^{-f}\bigl\langle(D_c)_*(p^f\cdot y)\boxplus p^i\cdot z',\mathbf 1_T\bigr\rangle .
\]
By Lemma~\ref{rp:lem:monotone}, $(D_c)_*(p^f\cdot y)=p^f\cdot(D_c)_*y$; $p^i\cdot z'=p^f\cdot(p^{-j}\cdot z')$, and $p^f\cdot u\boxplus p^f\cdot u'=p^f\cdot(u\boxplus u')$ (proof of Lemma~\ref{td:lem:scale}); so the right side is $p^{-f}\langle p^f\cdot w_y,\mathbf 1_T\rangle=h_y(T)$ by Lemma~\ref{rp:lem:inner}(1).

\emph{Step 2: elements of $\mathfrak A$.} Let $y$ be bounded. For $A,B\in\mathfrak L$, $|h_y(A)-h_y(B)|\le\|w_y\|\sqrt{\mathrm d(A,B)}$ (proof of Proposition~\ref{j4:prop:lat}(4)), and $\mathrm d(F(x),F(x'))\le\mathrm d_{\mathfrak A}(x,x')$ (Lemma~\ref{ie:lem:wpt}(1)); so $x\mapsto h_y(F(x))$ is continuous for $\mathrm d_{\mathfrak A}$, and so is $x\mapsto J_s(y,x)-J_s(\tilde z,x)$ (Proposition~\ref{j4:prop:lat}(2)).

Every element of $\mathfrak A_{\mathrm{rep}}$ is $\mathfrak b^{[f]}$ with $\mathfrak b$ regular and $f\ge j$ (as $\mathfrak A_n\subseteq\mathfrak A_{n+1}$), and $\mathfrak A_{\mathrm{rep}}$ is dense in $(\mathfrak A,\mathrm d_{\mathfrak A})$ (Lemma~\ref{j4:lem:dA}(3)). Hence \eqref{kf:eq:gen} gives
\begin{equation}\label{kf:eq:A}
 J_s(y,x)-J_s(\tilde z,x)\le h_y(F(x))\qquad(x\in\mathfrak A).
\end{equation}
For $x=W^\flat$ equality holds: $F(W^\flat)=W$, and by Proposition~\ref{j4:prop:lat}(4), \eqref{gm:eq:ind}, Lemma~\ref{rp:lem:monotone} for $D_{c,\{0\}}$, the additivity of means under $\boxplus$ and $\bar z+\bar z'=0$ (proof of Lemma~\ref{gm:lem:split}(2)),
\[
 h_y(W)=\overline{w_y}=\bar y+p^{-j}\bar z'=\bar y-\overline{\tilde z}=J_s(y,W^\flat)-J_s(\tilde z,W^\flat).
\]

\emph{Step 3: points of $\mathfrak B$, bounded $y$.} Let $g(a)=J_s(y,\xi_{\ge a})-J_s(\tilde z,\xi_{\ge a})$ and $g_W=J_s(y,W^\flat)-J_s(\tilde z,W^\flat)$. The steps of $E_{j,s,c}(\xi)$ are $F(\xi_{\ge a})$. By Definition~\ref{j4:def:Jpt}(1) and Theorem~\ref{j4:thm:J}(1) for the bounded points $y,\tilde z$, and by Lemma~\ref{j4:lem:layer} for the length lattice $\mathfrak L$, $Y=w_y$ and $\Xi=E_{j,s,c}(\xi)$, with absolutely convergent integrals,
\[
\begin{aligned}
 J_s(y,\xi)-J_s(\tilde z,\xi)&=\int_0^\infty g(a)\,da+\int_{-\infty}^0\bigl(g(a)-g_W\bigr)\,da,\\
 \bigl\langle w_y,E_{j,s,c}(\xi)\bigr\rangle&=\int_0^\infty h_y(F(\xi_{\ge a}))\,da+\int_{-\infty}^0\bigl(h_y(F(\xi_{\ge a}))-h_y(W)\bigr)\,da .
\end{aligned}
\]
By \eqref{kf:eq:A}, $g(a)\le h_y(F(\xi_{\ge a}))$, and $g_W=h_y(W)$ by Step~2; so the assertion holds for bounded $y$.

\emph{Step 4: all $y$.} Let $y^{(R')}$ $(R'\ge1)$ be the bounded points of the proof of Proposition~\ref{j3:prop:Jsys}(3); $\operatorname{dist}(y^{(R')},y)\to0$ (Step~3 of the proof of Theorem~\ref{j4:thm:J}). By (JS5) of Theorem~\ref{j4:thm:J}(3),
\[
 |J_s(y,\xi)-J_s(y^{(R')},\xi)|\le\operatorname{dist}(y,y^{(R')})\|\xi\|.
\]
By Lemma~\ref{j3:lem:quad}, $\|E_{j,s,c}(\xi)\|=\|\xi\|$ (Lemma~\ref{ie:lem:wpt}(2)), ($\Phi$2) and Lemma~\ref{im:lem:assoc}(3),
\[
 \bigl|\langle w_y,E_{j,s,c}(\xi)\rangle-\langle w_{y^{(R')}},E_{j,s,c}(\xi)\rangle\bigr|\le\|E_{j,s,c}(\xi)\|\operatorname{dist}(w_y,w_{y^{(R')}})\le\|\xi\|\operatorname{dist}(y,y^{(R')}).
\]
Apply Step~3 to $y^{(R')}$ and let $R'\to\infty$.
\end{proof}

In \cite[Lemma~58.1]{abcQ} (over $\Q$) the inequality is proved on one finite jet space by grading by total weight; Lemma~\ref{kf:lem:int} is a version of that count in which the refinement by the coefficient is made explicit, and Lemmas~\ref{kf:lem:avg}, \ref{kf:lem:gen} and Steps~2--4 above replace the passage to the limit.

\emph{The plane inequality.} The remaining assertion, proved in \S\S\ref{kp:sss:plane}--\ref{kl:sss:lower}, is an incidence inequality on $\mathbb P^2(\F_p)$ for interpolating elements of lines, from which we derive (A4) for the plane family of an adapted grading (Proposition~\ref{ke:prop:count}).

For $\eta\ge0$ and a system $X$ put
\begin{equation}\label{ke:eq:e4}
 e_4(X,\eta)=2k\eta S_X+p\bigl(2\eta\|x_0\|+\eta^2\bigr)+2(2p+1)\eta\bigl(kS_X+p\|x_0\|\bigr)+(2p+1)^2\eta^2 ,
\end{equation}
nondecreasing in $\eta$, with $e_4(X,0)=0$.

\begin{proposition}[Plane inequality]\label{ke:inp:plane}
Let $\mathcal M$ be a filtered space over $K$, $f\in\N$, $c=(z,z')$ an integral grading on $\mathcal M$, $t\in\mathbb P^1(K)$ and $y_{i,r}$ $(i\in\mathsf P,\ r\in\F_p)$ points of $\mathcal M$. Put $o=p^{-f}\cdot z$ and, for $i\in\mathsf P$ and $a,b\in\F_p$, let $L_i=(L_i(\tau))_{\tau\in\mathsf P}$ and $L_{a,b}=(L_{a,b}(\tau))_{\tau\in\mathsf P}$ be the families with
\[
 L_i(\infty)=o,\quad L_i(\tau)=y_{i,\tau},\qquad L_{a,b}(\infty)=y_{\infty,b},\quad L_{a,b}(\tau)=y_{\tau,a+\tau b}\qquad(\tau\in\F_p).
\]
Then
\[
\begin{aligned}
 &\sum_{i\in\mathsf P}\bigl\|\mathfrak J(\mathsf P,L_i)\bigr\|^2+\sum_{a,b\in\F_p}\bigl\|\mathfrak J(\mathsf P,L_{a,b})\bigr\|^2-p\Bigl(\|o\|^2+\sum_{i,r}\|y_{i,r}\|^2\Bigr)\\
 &\qquad\le\Bigl\|\mathcal I\Bigl(\mathsf P,\bigl(E_{f,\infty,c}(\mathfrak J(\mathsf P,L_i))\bigr)_{i\in\mathsf P};t\Bigr)\boxplus p\cdot\bigl(p^{-f}\cdot z'\bigr)\Bigr\|^2 .
\end{aligned}
\]
\end{proposition}

\begin{proof}
Proved in \S\ref{kp:sss:plane}.
\end{proof}

\begin{proposition}[Incidence inequality for adapted gradings]\label{ke:prop:count}
Let $X$ be a system on a $G_p$-space $\mathcal M$, $j\in\N$, $\eta\ge0$, $c$ an $\eta$-adapted grading for $X$ at level $j$, and $U=U_{j,c}$. Then
\[
 (p^2+p+1)\bigl(\mathcal M(X)-p\|x_0\|^2\bigr)\le\Bigl\|\mathcal I\Bigl(\mathsf P,\bigl(U(d_s)\boxplus\tfrac pk\cdot x'_0\bigr)_{s\in\mathsf P};\infty\Bigr)\Bigr\|^2+e_4(X,\eta).
\]
\end{proposition}

\begin{proof}
Let $c=(z,z')$, $S=S_X$, $o=p^{-j}\cdot z$, $o'=p^{-j}\cdot z'$, $\vartheta=\frac pk$, and $y_{i,r}=X_F(\varsigma d_i+re_0)$ ($i\in\mathsf P$, $r\in\F_p$; $\varsigma d_i+re_0\ne0$). Let $L_i$, $L_{a,b}$ be as in Proposition~\ref{ke:inp:plane} for $f=j$, and $L^0_i$ the family $L_i$ with $o$ replaced by $x_0$. Put
\[
 A=\Bigl\|\mathcal I\bigl(\mathsf P,(U(d_s)\boxplus\vartheta\cdot x'_0)_s;\infty\bigr)\Bigr\|,\qquad H_i=E_{j,\infty,c}\bigl(\mathfrak J(\mathsf P,L_i)\bigr).
\]

\emph{Transitivity.} For linearly independent $u,w\in V$ there is $g\in G_p$ with $ge_0=u$, $ge_1=w$: extend $u,w$ to a basis of $\sum_{l\le n}\F_pe_l$ for large $n$, map $e_0,\dots,e_n$ to it and fix $e_l$ ($l>n$). Hence $\|X_F(v)\|=\|x_0\|$ for $v\ne0$ (X1), and $\|U(d)\|=\|U(e_0)\|=S$ for $d\ne0$ by Proposition~\ref{ke:prop:soft}(1),(2).

\emph{Lines off the origin.} For $a,b\in\F_p$, $L_{a,b}(\tau)=X_F(u+\tau w)$ ($\tau\in\F_p$) and $L_{a,b}(\infty)=X_F(w)$ with $u=e_1+ae_0$, $w=e_2+be_0$. For $g$ as above, $gd_\tau=u+\tau w$ and $gd_\infty=w$, so $L_{a,b}=g\cdot u^{e_0}$ and $\|\mathfrak J(\mathsf P,L_{a,b})\|=\|g_\natural\mathfrak J^F_X\|=S$ (Lemma~\ref{ke:lem:Jtr}(1), Proposition~\ref{j2:prop:ops}(4)).

\emph{Lines through the origin.} By (X2), $L^0_i(\tau)=X_F(e_0+\tau^{-1}\varsigma d_i)=u^{d_i}(\tau^{-1})$ for $\tau\in\F_p^\times$, $L^0_i(0)=u^{d_i}(\infty)$ and $L^0_i(\infty)=u^{d_i}(0)$; so $L^0_i=u^{d_i}\circ\gamma_\infty$.

Lemmas~\ref{ke:lem:Jtr}(2) and~\ref{ke:lem:calc}(2) give $E_{j,\infty,c}(\mathfrak J(\mathsf P,L^0_i))=E_{j,0,c}(\mathfrak J(\mathsf P,u^{d_i}))=U(d_i)$ and $\|\mathfrak J(\mathsf P,L^0_i)\|=\|\mathfrak J(\mathsf P,u^{d_i})\|=\|U(d_i)\|=S$ (Lemma~\ref{ie:lem:wpt}(2)). By Lemma~\ref{j5:lem:int}(1), (G3) and Lemma~\ref{ie:lem:wpt}(2),
\[
 \operatorname{dist}\bigl(\mathfrak J(\mathsf P,L_i),\mathfrak J(\mathsf P,L^0_i)\bigr)\le\operatorname{dist}(o,x_0)\le\eta,\qquad \operatorname{dist}\bigl(H_i,U(d_i)\bigr)\le\eta .
\]
So $\|\mathfrak J(\mathsf P,L_i)\|\ge S-\eta$, whence $\|\mathfrak J(\mathsf P,L_i)\|^2\ge S^2-2\eta S$ (if $\eta\ge S$ the right side is $\le-S^2\le0$). Also $\|o\|\le\|x_0\|+\eta$.

\emph{The right side.} The pair $(o',o)$ is opposite ($o'\boxplus o=p^{-j}\cdot(z'\boxplus z)=0$, proof of Lemma~\ref{td:lem:scale}), and $H_i$ is split by $(o',o)$, as $\Delta_{o',o}(H_i)=p^{-j}\Delta_{z,z'}(H_i)=0$ (Lemmas~\ref{ke:lem:calc}(4), \ref{rp:lem:inner}(1)).

Lemma~\ref{wl:lem:transl} for $N=\mathsf P$, $s=\infty$ and the constant $\vartheta$ gives $\mathcal I(\mathsf P,(H_i\boxplus\vartheta\cdot o')_i;\infty)=\mathcal I(\mathsf P,(H_i)_i;\infty)\boxplus p\cdot o'$. By Proposition~\ref{gm:prop:satproj}(3), the triangle inequality and Lemma~\ref{rp:lem:inner}(5),
\[
\begin{aligned}
 \bigl\|\mathcal I(\mathsf P,(H_i)_i;\infty)\boxplus p\cdot o'\bigr\|&\le A+\sum_{i\in\mathsf P}\bigl(\operatorname{dist}(H_i,U(d_i))+\vartheta\operatorname{dist}(o',x'_0)\bigr)\\
 &\le A+(k+p)\eta=A+(2p+1)\eta .
\end{aligned}
\]
The element $0\in\mathfrak B$ interpolates $(\mathsf P,(0)_s)$ ($J_s(0,\cdot)=0$, $H\ge0$, $H(0)=0$, Theorem~\ref{j4:thm:J}(2), (JS4)), so $\mathcal I(\mathsf P,(0)_s;\infty)=0$ and Proposition~\ref{gm:prop:satproj}(3) with Lemma~\ref{rp:lem:inner}(5) and $\|x'_0\|=\|x_0\|$ (Lemma~\ref{gm:lem:split}(1)) give
\[
 A\le\sum_{s\in\mathsf P}\bigl\|U(d_s)\boxplus\vartheta\cdot x'_0\bigr\|\le k\bigl(S+\vartheta\|x_0\|\bigr)=kS+p\|x_0\| .
\]

\emph{Conclusion.} Proposition~\ref{ke:inp:plane} for $(f,t)=(j,\infty)$ and the bounds above give, with $\mathcal M(X)=S^2$ and $p+kp^2=p(p^2+p+1)$,
\[
\begin{aligned}
 &(p^2+p+1)\bigl(S^2-p\|x_0\|^2\bigr)-2k\eta S-p\bigl(2\eta\|x_0\|+\eta^2\bigr)\\
 &\qquad\le k(S^2-2\eta S)+p^2S^2-p(\|x_0\|+\eta)^2-kp^2\|x_0\|^2\\
 &\qquad\le\bigl(A+(2p+1)\eta\bigr)^2\le A^2+2(2p+1)\eta\bigl(kS+p\|x_0\|\bigr)+(2p+1)^2\eta^2 ,
\end{aligned}
\]
which is the assertion by \eqref{ke:eq:e4}.
\end{proof}

\begin{lemma}[The comparison (R2)]\label{ke:lem:R2}
Let $X$, $j$, $\eta$, $c$ and $U$ be as in Proposition~\ref{ke:prop:soft}, and $A$ a system on $\mathcal M$ such that $a_0=A_F(e_0)$ is split by $(x_0,x'_0)$; put $D=a_0\boxplus x'_0$. Then
\[
 \mathcal M(A)\le\mathcal M(X)+2k\langle U(e_0),D\rangle+k^2\|D\|^2+4k\eta S_X .
\]
\end{lemma}

\begin{proof}
Put $u=(X_F(d_s))_s$, $u'=(A_F(d_s))_s$, $h=\mathfrak J(\mathsf P,u)=\mathfrak J^F_X$, $h'=\mathfrak J(\mathsf P,u')$, $\delta=\operatorname{dist}(h,h')$, $\sigma=\sum_s\operatorname{dist}(u_s,u'_s)$, and $\Delta(\xi)=E_{\mathsf P}(u';\xi)-E_{\mathsf P}(u;\xi)=\sum_s\bigl(J_s(u'_s,\xi)-J_s(u_s,\xi)\bigr)$ for $H(\xi)<\infty$.

\emph{Energy comparison.} Put $a=\|h\|^2$, $b=\|h'\|^2$, $c_1=E_{\mathsf P}(u';h)$ and $c_2=E_{\mathsf P}(u;h')$. By Definition~\ref{j5:def:int}, $a=E_{\mathsf P}(u;h)$, $b=E_{\mathsf P}(u';h')$ and $c_2\le\langle h,h'\rangle$; so $\Delta(h)=c_1-a$ and $\Delta(h')=b-c_2$. By (JT2) (second inequality) for each $s$, $\Delta(h')-\Delta(h)\le\sigma\delta$, i.e.\ $c_1\ge a+b-c_2-\sigma\delta$. Hence, by Lemma~\ref{rp:lem:metric}(5),
\[
\begin{aligned}
 \|h'\|^2-\|h\|^2-2\Delta(h)&=a+b-2c_1\le2c_2-a-b+2\sigma\delta\\
 &\le2\langle h,h'\rangle-\|h\|^2-\|h'\|^2+2\sigma\delta=-\delta^2+2\sigma\delta\le\sigma^2 .
\end{aligned}
\]

\emph{The distances.} By \eqref{ke:eq:gs} and Lemma~\ref{mp:lem:interp}(1),
\[
 \operatorname{dist}(u_s,u'_s)=\operatorname{dist}(g_s\cdot x_0,g_s\cdot a_0)=\operatorname{dist}(x_0,a_0).
\]
As $a_0$ is split by $(x_0,x'_0)$, it is split by $(x'_0,x_0)$ (the pair $(x'_0,x_0)$ is opposite as $\boxplus$ is commutative, Lemma~\ref{rp:lem:inner}(2), and the defining identity $\langle\mathbb 1_S,x_0\rangle+\langle\mathbb 1_S,x'_0\rangle=0$ of \S\ref{gm:sss:model} is symmetric), and Lemma~\ref{gm:lem:split}(4) for $(n,n')=(x'_0,x_0)$ gives $D\boxplus x_0=a_0$; with $0\boxplus x_0=x_0$ and Lemma~\ref{rp:lem:inner}(5),
\[
 \operatorname{dist}(a_0,x_0)\le\operatorname{dist}(D,0)=\|D\|.
\]
So $\sigma\le k\|D\|$.

\emph{Symmetry.} Let $Y\in\{X,A\}$ and $s\in\mathsf P$. By \eqref{ke:eq:gs} and Lemma~\ref{ke:lem:Jtr}(1),(2), $(g_s)_\natural h=\mathfrak J(\mathsf P,u\circ\gamma_s)=h\cdot\gamma_s$, and by (JT5), (JT7) for the automorphism $g_s$,
\[
 J_s\bigl(Y_F(d_s),h\bigr)=J_{\gamma_s\cdot0}(g_s\cdot y_0,h)=J_0(g_s\cdot y_0,h\cdot\gamma_s)=J_0\bigl(g_s\cdot y_0,(g_s)_\natural h\bigr)=J_0(y_0,h).
\]
Hence $\Delta(h)=k\bigl(J_0(a_0,h)-J_0(x_0,h)\bigr)$.

\emph{One jet functional.} Let $c=(z,z')$. As $a_0$ is split by $c$ (G2), $(D_c)_*a_0=a_0$ (Lemma~\ref{im:lem:assoc}(2)). Proposition~\ref{ke:inp:diff} for $(j,0,c,h,a_0)$, (JS5) with $\|h\|=S_X$, Lemma~\ref{j3:lem:quad} with $\|U(e_0)\|=S_X$ and Lemma~\ref{rp:lem:inner}(5) give, with (G3),
\[
\begin{aligned}
 J_0(a_0,h)-J_0(x_0,h)&\le\bigl\langle a_0\boxplus p^{-j}\cdot z',U(e_0)\bigr\rangle+\operatorname{dist}(p^{-j}\cdot z,x_0)\,S_X\\
 &\le\langle U(e_0),D\rangle+S_X\operatorname{dist}(p^{-j}\cdot z',x'_0)+\eta S_X\le\langle U(e_0),D\rangle+2\eta S_X .
\end{aligned}
\]

\emph{Conclusion.} By Lemma~\ref{ke:lem:Jtr}(3), $\|h\|^2=\mathcal M(X)$ and $\|h'\|^2=\mathcal M(A)$. The energy comparison, the symmetry and the last bound give $\mathcal M(A)\le\mathcal M(X)+2k(\langle U(e_0),D\rangle+2\eta S_X)+k^2\|D\|^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ir:inp:one}]
Let $X$ be a system on a $G_p$-space $\mathcal M$ and $\varepsilon>0$. Choose $\eta_0>0$ with $4k\eta_0S_X\le\varepsilon$ and $e_4(X,\eta_0)\le\varepsilon$ \eqref{ke:eq:e4}, and then $j_0,\rho_0$ with $\eta_{j_0,\rho_0}(X)\le\eta_0$ \eqref{ke:eq:eta}. Let
\[
 \begin{gathered}
 j\ge j_0,\qquad \rho\ge\rho_0,\qquad \theta\in[0,1),\qquad c=c^+_{j,\theta,\rho}(X),\\
 \eta=\eta_{j,\rho}(X)\le\eta_0.
 \end{gathered}
\]

By Lemma~\ref{ke:lem:round}, $c$ is $\eta$-adapted for $X$ at level $j$; let $U=U_{j,c}$. By Proposition~\ref{ke:prop:soft}: (U1) holds; (A1) and (A2) hold with error $0$; (A3) holds with error $2\eta S_X\le\varepsilon$; $X$ is $\varepsilon$-balanced for $U$, which is (A5); (R1) and (R3) hold; and $\sigma_U=E^+_{j,\theta,\rho}(X)$.

By Proposition~\ref{ke:prop:count}, (A4) holds with error $e_4(X,\eta)\le e_4(X,\eta_0)\le\varepsilon$. So $U$ is an $\varepsilon$-approximate plane family for $X$. By Lemma~\ref{ke:lem:R2}, for $A$ and $D$ as in (R2),
\[
 \mathcal M(A)\le\mathcal M(X)+2k\langle U(e_0),D\rangle+2k^2\|D\|^2+\varepsilon(1+\|D\|)^2 ,
\]
as $k^2\|D\|^2\le2k^2\|D\|^2$ and $4k\eta S_X\le\varepsilon\le\varepsilon(1+\|D\|)^2$; this is (R2).
\end{proof}

\section{The plane inequality and its lower bound}\label{nf:heading455}
\sectionopening{In this section, we state the plane inequality and separate the upper estimate from the proof of the lower bound. We begin in \S\ref{kp:sss:plane} with the plane inequality.}

\subsection{The plane inequality}\label{kp:sss:plane}
We prove the assertion of Proposition~\ref{ke:inp:plane} of \S\ref{ke:sss:inc} from two dimension estimates for spaces of ternary forms with coefficients in a filtered space: a lower estimate from simultaneous jets at the $p^2+p+1$ points of $\mathbb P^2(\F_p)$ (Proposition~\ref{kp:inp:lower}, proved in \S\ref{kl:sss:lower}) and an upper estimate by successive coefficients along one distinguished line (Proposition~\ref{kp:inp:upper}, proved in \S\ref{kq:sss:upper}); over $\Q$ these are the two estimates of \cite[\S\S58.2--58.3]{abcQ}.

We define plane data of range $R$ and their spaces of ternary forms (Definitions~\ref{kp:def:lines}, \ref{kp:def:datum}), compute the means of the points attached to them (Lemma~\ref{kp:lem:mom}), derive the plane inequality for integral data (Proposition~\ref{kp:prop:int}), identify interpolating elements and weighted evaluations of rescaled integral data (Lemma~\ref{kp:lem:resc}), and pass to the limit along common Frobenius scales (Proposition~\ref{ke:inp:plane}).

We keep the setting and notation of \S\ref{ke:sss:inc}: $p$ is odd, $K=\overline\F_p$, $\mathsf P=\mathbb P^1(\F_p)\subseteq\mathbb P^1(K)$, $k=p+1$, and $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over $K$ with lattice $\mathfrak L$, $\mathfrak A=\mathfrak A(\mathcal M)$, $\mathfrak B=\mathcal P(\mathfrak A)$.

We use $r$-integral points, the roundings $\varrho_r$ and \eqref{rp:eq:roundf} (Definition~\ref{rp:def:interp}), the saturated finite interpolation $I^\sharp(\mathfrak d;s)$ of an interpolation datum $\mathfrak d=(N,u,r)$ with $\rho=|N|r$ and the modules $B_n(\mathfrak d,d)$ (\S\S\ref{gm:sss:model}, \ref{gm:sss:sat}, Lemma~\ref{gm:lem:satfib}), the projective interpolation $\mathcal I(N,u;s)$ and the maps $\mathcal J^s$ (Proposition~\ref{gm:prop:satproj}), the systems $\mathfrak b^d(\mathfrak d)$ and the point $X(\mathfrak d)\in\mathfrak B$ for $r\ge1$ (Lemma~\ref{j5:lem:sys}, Proposition~\ref{j5:prop:fin}), the interpolating elements $\mathfrak J(N,u)$ (Definition~\ref{j5:def:int}, Lemma~\ref{j5:lem:int}, Theorem~\ref{j5:thm:JT4}), the shifts $\mathfrak b^{[f]}$ (Definition~\ref{j2:def:A}), the map $\xi\mapsto\xi^{\operatorname{Fr}}$ (Proposition~\ref{j2:prop:ops}), integral gradings and the weighted evaluations $E_{t,c}(\mathfrak b)$, $F_{j,s,c}$, $E_{j,s,c}(\xi)$ (Definitions~\ref{ie:def:grad}, \ref{ie:def:wev}, Proposition~\ref{ie:inp:wev}, Lemmas~\ref{ie:lem:wpt}, \ref{iw:lem:fin}), and the deficits $\Delta_{n,n'}$ of \eqref{ir:eq:def}.

For a point $x$ let $\bar x=\int u\,d\operatorname{law}(x)$; then $\|x\|^2=\int u^2\,d\operatorname{law}(x)$ (Lemma~\ref{rp:lem:metric}(5)), $\overline{\theta\cdot x}=\theta\bar x$ $(\theta\ge0)$, $\overline{x\boxplus y}=\bar x+\bar y$ (proof of Lemma~\ref{gm:lem:split}(2)), so $\bar n+\bar n'=0$ for opposite points $n,n'$.

For points $x,y$ and $\theta,\theta'\ge0$, $\theta\cdot(x\boxplus y)=\theta\cdot x\boxplus\theta\cdot y$ and $\theta\cdot(\theta'\cdot x)=(\theta\theta')\cdot x$ (proof of Lemma~\ref{td:lem:scale}). Put
\[
 \nu_p=p^2+p+1=k^2-p,\qquad \mathsf a(x,c)=c-\bar x,\qquad \mathsf b(x,c)=\tfrac12\bigl(\|x\|^2-(2c-1)\bar x+c(c-1)\bigr)\qquad(c\in\R).
\]

\emph{Ternary forms.} For $n\in\N$ let $\Delta_n=\{m\in\N^3:\ m_0+m_1+m_2=n\}$, so $|\Delta_n|=\binom{n+2}2$, and write the elements of $W^{\Delta_n}$ as forms $\sum_{m\in\Delta_n}w_mX^m$, $X^m=X_0^{m_0}X_1^{m_1}X_2^{m_2}$. By Lemma~\ref{c0:lem:lambda}(5), $\lambda(W^{\Delta_n})=\binom{n+2}2$. For a triple $\boldsymbol\ell=(\ell_0,\ell_1,\ell_2)$ of linearly independent linear forms in $X_0,X_1,X_2$ over $\F_p$ let $\sigma^{(n)}_{\boldsymbol\ell}\in K^{\Delta_n\times\Delta_n}$ be the matrix of $(w_m)_m\mapsto\sum_mw_m\boldsymbol\ell^m$, $\boldsymbol\ell^m=\ell_0^{m_0}\ell_1^{m_1}\ell_2^{m_2}$, in the basis $(X^m)_m$; it is invertible. For a point $y$ and $R\in\N$ put
\begin{equation}\label{kp:eq:C}
 C_n(\boldsymbol\ell;y,R)=\sigma^{(n)}_{\boldsymbol\ell}\Bigl(\prod_{m\in\Delta_n}y_{\ge R-m_0}\Bigr)=\Bigl\{\sum_{m\in\Delta_n}w_m\boldsymbol\ell^m:\ w_m\in y_{\ge R-m_0}\Bigr\}\in\mathcal D(\Delta_n),
\end{equation}
the forms whose coefficient at $\boldsymbol\ell^m$ lies in the step $R-m_0$ of $y$, $m_0$ being the exponent of $\ell_0$.

\begin{definition}\label{kp:def:lines}
Let $\Lambda=\{\ast\}\sqcup(\mathsf P\times\F_p)$ and $\Xi=\mathsf P\sqcup\F_p^2$; so $|\Lambda|=|\Xi|=\nu_p$. The \emph{coordinate triples} $\boldsymbol\ell^\lambda$ $(\lambda\in\Lambda)$ are
\[
 \boldsymbol\ell^\ast=(X_0,X_1,X_2),\qquad \boldsymbol\ell^{(s,a)}=(aX_0+X_1+sX_2,\ X_0,\ X_2),\qquad \boldsymbol\ell^{(\infty,a)}=(aX_0+X_2,\ X_0,\ X_1)
\]
$(s,a\in\F_p)$, of determinants $1$, $-1$, $1$. The \emph{incidence map} $\kappa:\Xi\times\mathsf P\to\Lambda$ is
\[
 \kappa(j,\infty)=\ast,\quad \kappa(j,a)=(j,a),\qquad \kappa((a,b),\infty)=(\infty,b),\quad \kappa((a,b),s)=(s,a+sb)
\]
$(j\in\mathsf P;\ a,b,s\in\F_p)$.
\end{definition}

The first coordinate $\ell^\lambda_0$ runs through the $\nu_p$ lines of $\mathbb P^2(\F_p)$, and $t\mapsto\kappa(x,t)$ lists the $k$ lines through the point $x$. We use only the following count: for every $g:\Lambda\to\R$,
\begin{equation}\label{kp:eq:inc}
 \sum_{x\in\Xi}\sum_{t\in\mathsf P}g(\kappa(x,t))=k\sum_{\lambda\in\Lambda}g(\lambda).
\end{equation}
Indeed $\sum_{j\in\mathsf P}\bigl(g(\ast)+\sum_ag(j,a)\bigr)=kg(\ast)+\sum_{j,a}g(j,a)$, and, as $a\mapsto a+sb$ is a bijection of $\F_p$,
\[
 \sum_{a,b\in\F_p}\Bigl(g(\infty,b)+\sum_{s\in\F_p}g(s,a+sb)\Bigr)=p\sum_bg(\infty,b)+p\sum_{s,c\in\F_p}g(s,c)=p\sum_{j\in\mathsf P,\,a\in\F_p}g(j,a);
\]
the sum of the two lines is $k\sum_\lambda g(\lambda)$.

\begin{definition}\label{kp:def:datum}
Let $R\in\N$.
\begin{enumerate}
\item A \emph{plane datum of range $R$} is a family $y=(y_\lambda)_{\lambda\in\Lambda}$ of $R$-integral points. Put
\[
\begin{gathered}
 E_n(y)=\bigcap_{\lambda\in\Lambda}C_n(\boldsymbol\ell^\lambda;y_\lambda,R)\in\mathcal D(\Delta_n)\quad(n\in\N),\\
 \ell_x(y)=\bigl(y_{\kappa(x,t)}\bigr)_{t\in\mathsf P},\qquad Y_x=I^\sharp\bigl(\mathsf P,\ell_x(y),R;\infty\bigr)
\end{gathered}
\]
for $x\in\Xi$. By Lemma~\ref{gm:lem:satfib}(1), $Y_x$ is $kR$-integral with $\bar Y_x=\sum_{t\in\mathsf P}\bar y_{\kappa(x,t)}$.
\item A \emph{graded plane datum of range $R$} is a pair $(y,c)$ of a plane datum $y$ of range $R\ge1$ and an integral grading $c=(y_\ast,z')$ of range $R$. Put, for $j\in\mathsf P$,
\[
 H_j=E_{0,\infty,c}\bigl(X(\mathsf P,\ell_j(y),R)\bigr),\qquad T=I^\sharp\bigl(\mathsf P,(H_j)_{j\in\mathsf P},kR;\infty\bigr)\boxplus p\cdot z' .
\]
\end{enumerate}
\end{definition}

By Lemma~\ref{iw:lem:fin}(4), $E_{t,c}(\mathfrak b)$ does not change if $c$ is regarded as an integral grading of a larger range; so the maps of Proposition~\ref{ie:inp:wev} for the two ranges have the same defining property, and by Lemma~\ref{ie:lem:wpt}(1) they coincide. Hence $F_{j,s,c}$ and $E_{j,s,c}(\xi)$ depend on $c=(z,z')$ only, and $p^i\cdot c$ may be used as an integral grading of every range $R'\ge p^iR$ (an $r$-integral point is $r'$-integral for $r'\ge r$).

\begin{lemma}[Means]\label{kp:lem:mom}
Let $(y,c)$ be a graded plane datum of range $R$, and $\Sigma_y=\sum_{\lambda\in\Lambda}\bar y_\lambda$.
\begin{enumerate}
\item For $j\in\mathsf P$, $H_j$ is $kR$-integral, $\operatorname{law}(H_j)=\operatorname{law}(Y_j)$ and $\bar H_j=\bar y_\ast+\sum_{a\in\F_p}\bar y_{j,a}$.
\item $\sum_{x\in\Xi}\bar Y_x=k\,\Sigma_y$ and $\bar T=\Sigma_y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let
\[
 \mathfrak d=(\mathsf P,\ell_j(y),R),\qquad \rho=kR,\qquad X=X(\mathfrak d),\qquad F=F_{0,\infty,c}.
\]
By Lemma~\ref{ie:lem:wpt}(2) the steps of $H_j$ are $F(X_{\ge a})$, with $X_{\ge a}=(\mathfrak b^{\rho-\lceil a\rceil}(\mathfrak d))^{[0]}$ (Proposition~\ref{j5:prop:fin}). They depend only on $\lceil a\rceil$; for $a\le-\rho$, $X_{\ge a}=W^\flat$ and $F(W^\flat)=W$; for $a>\rho$, $X_{\ge a}=0^\flat$, $\lambda(F(0^\flat))=\operatorname{val}(0^\flat)=0$, so $F(0^\flat)=0$ (Lemma~\ref{c0:lem:lambda}(3)).

So $H_j$ is $\rho$-integral. By Lemma~\ref{ie:lem:wpt}(2), Proposition~\ref{jt:prop:metric}(1) and Proposition~\ref{j5:prop:fin},
\[
 \operatorname{law}(H_j)=\operatorname{law}(X)=\operatorname{law}(X(\infty))=\operatorname{law}(Y_j).
\]
The mean is Definition~\ref{kp:def:datum}(1) with $\kappa(j,\infty)=\ast$, $\kappa(j,a)=(j,a)$.

(2) By Definition~\ref{kp:def:datum}(1) and \eqref{kp:eq:inc} with $g(\lambda)=\bar y_\lambda$, $\sum_x\bar Y_x=\sum_x\sum_t\bar y_{\kappa(x,t)}=k\Sigma_y$. By (1), Lemma~\ref{gm:lem:satfib}(1), the additivity of means and $\bar z'=-\bar y_\ast$,
\[
 \bar T=\sum_{j\in\mathsf P}\bar H_j+p\bar z'=k\bar y_\ast+\sum_{j\in\mathsf P,\,a\in\F_p}\bar y_{j,a}-p\bar y_\ast=\Sigma_y .\qedhere
\]
\end{proof}

\emph{The two dimension estimates.}

\begin{proposition}[Lower estimate]\label{kp:inp:lower}
Let $y$ be a plane datum of range $R$. There is $n_0\in\N$ such that for all $n\ge n_0$
\[
 \lambda\bigl(E_n(y)\bigr)\ge\binom{n+2}2-(n+1)\sum_{\mu\in\Lambda}\mathsf a(y_\mu,R)-p\sum_{\mu\in\Lambda}\mathsf b(y_\mu,R)+\sum_{x\in\Xi}\mathsf b(Y_x,kR).
\]
\end{proposition}

\begin{proof}This is Proposition~\ref{kl:prop:lower} of \S\ref{kl:sss:lower}, with $n_0=2kR\nu_p$.\end{proof}

\begin{proposition}[Upper estimate]\label{kp:inp:upper}
Let $(y,c)$ be a graded plane datum of range $R$. There is $n_0\in\N$ such that for all $n\ge n_0$
\[
 \lambda\bigl(E_n(y)\bigr)\le\binom{n+2}2-(n+1)\,\mathsf a(T,\nu_pR)+\mathsf b(T,\nu_pR).
\]
\end{proposition}

\begin{proof}This is Proposition~\ref{kq:prop:upper} of \S\ref{kq:sss:upper}, with $n_0=2k^2R$.\end{proof}

Over $\Q$, Proposition~\ref{kp:inp:lower} is stated without proof in \cite[58.2, (597)]{abcQ}; the exactness statement \cite[58.3]{abcQ} is not needed: the lower estimate subtracts from the separate codimensions $(n+1)\mathsf a(y_\lambda,R)-\mathsf b(y_\lambda,R)$ the redundancies of the jets of order $<2kR$ at the points $x\in\Xi$, computed by the binary interpolation of the $k$ lines through $x$, once the simultaneous jet map is onto. Proposition~\ref{kp:inp:upper} is the bound \cite[(598)]{abcQ} of \cite[\S58.3]{abcQ}.

\begin{proposition}[Plane inequality for integral data]\label{kp:prop:int}
Let $(y,c)$ be a graded plane datum of range $R$. Then
\[
 \sum_{x\in\Xi}\|Y_x\|^2-p\sum_{\lambda\in\Lambda}\|y_\lambda\|^2\le\|T\|^2 .
\]
\end{proposition}

\begin{proof}
Choose $n$ larger than the two integers $n_0$ of Propositions~\ref{kp:inp:lower} and~\ref{kp:inp:upper}, and combine the two estimates for $\lambda(E_n(y))$. By Lemma~\ref{kp:lem:mom}(2),
\[
 \sum_\lambda\mathsf a(y_\lambda,R)=\nu_pR-\Sigma_y=\mathsf a(T,\nu_pR),
\]
so the terms with $n$ cancel and
\[
 -p\sum_{\lambda\in\Lambda}\mathsf b(y_\lambda,R)+\sum_{x\in\Xi}\mathsf b(Y_x,kR)\le\mathsf b(T,\nu_pR).
\]
Multiply by $2$ and insert $\sum_\lambda\bar y_\lambda=\Sigma_y$, $\sum_x\bar Y_x=k\Sigma_y$, $\bar T=\Sigma_y$ (Lemma~\ref{kp:lem:mom}(2)) and $|\Lambda|=|\Xi|=\nu_p$:
\[
\begin{aligned}
 &\sum_x\|Y_x\|^2-p\sum_\lambda\|y_\lambda\|^2+\bigl(p(2R-1)-k(2kR-1)\bigr)\Sigma_y+\nu_p\bigl(kR(kR-1)-pR(R-1)\bigr)\\
 &\qquad\le\|T\|^2-(2\nu_pR-1)\Sigma_y+\nu_pR(\nu_pR-1).
\end{aligned}
\]
By $k^2-p=\nu_p$ and $k-p=1$,
\[
 p(2R-1)-k(2kR-1)=-2(k^2-p)R+(k-p)=-(2\nu_pR-1),
\]
\[
 kR(kR-1)-pR(R-1)=R\bigl((k^2-p)R-(k-p)\bigr)=R(\nu_pR-1),
\]
so the terms with $\Sigma_y$ and the constants cancel.
\end{proof}

\emph{Rescaled integral data.} For $D\in\N$ let $\Phi_D$ be the $D$-fold iterate of $\xi\mapsto\xi^{\operatorname{Fr}}$ on $\mathfrak A$ and on $\mathfrak B$ (Proposition~\ref{j2:prop:ops}(2),(4)); $\Phi_D^{-1}(x)(s)=x(\operatorname{Fr}^{-D}(s))$ for $x\in\mathfrak A$, so $\Phi_D^{-1}(\mathfrak b^{[0]})=\mathfrak b^{[D]}$ for regular $\mathfrak b$, and $(\Phi_D^{-1}\xi)_{\ge a}=\Phi_D^{-1}(\xi_{\ge a})$, $(\theta\cdot\xi)_{\ge a}=\xi_{\ge a/\theta}$ $(\theta>0)$.

\begin{lemma}[Rescaling]\label{kp:lem:resc}
Let $r\ge1$, $u=(u_t)_{t\in\mathsf P}$ $r$-integral points, $\mathfrak d=(\mathsf P,u,r)$, $D\in\N$, and $p^{-D}\cdot u=(p^{-D}\cdot u_t)_t$.
\begin{enumerate}
\item $\mathfrak J(\mathsf P,p^{-D}\cdot u)=p^{-D}\cdot\Phi_D^{-1}(X(\mathfrak d))$ and $\|\mathfrak J(\mathsf P,p^{-D}\cdot u)\|=p^{-D}\|I^\sharp(\mathfrak d;\infty)\|$.
\item For $f,i\in\N$ with $f+i=D$ and an integral grading $c$, $E_{f,\infty,c}\bigl(\mathfrak J(\mathsf P,p^{-D}\cdot u)\bigr)=p^{-D}\cdot E_{0,\infty,p^i\cdot c}(X(\mathfrak d))$.
\item If $w=(w_t)_{t\in\mathsf P}$ are $r'$-integral points, then $\mathcal I(\mathsf P,p^{-D}\cdot w;\infty)=p^{-D}\cdot I^\sharp(\mathsf P,w,r';\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Proposition~\ref{j5:prop:fin}, $X(\mathfrak d)$ interpolates $(\mathsf P,u)$, and $u_t=p^D\cdot(p^{-D}\cdot u_t)$. By Lemma~\ref{j5:lem:int}(3), $p^{-D}\cdot\Phi_D^{-1}(X(\mathfrak d))$ interpolates $(\mathsf P,p^{-D}\cdot u)$, and by Theorem~\ref{j5:thm:JT4}(2) it is $\mathfrak J(\mathsf P,p^{-D}\cdot u)$.

As $\Phi_D^{-1}$ is an isometry fixing $0$, Lemma~\ref{rp:lem:inner}(1), Proposition~\ref{jt:prop:metric}(1) and Proposition~\ref{j5:prop:fin} give $\|\mathfrak J(\mathsf P,p^{-D}\cdot u)\|=p^{-D}\|X(\mathfrak d)\|=p^{-D}\|X(\mathfrak d)(\infty)\|=p^{-D}\|I^\sharp(\mathfrak d;\infty)\|$.

(2) Let
\[
 \begin{gathered}
 h=\mathfrak J(\mathsf P,p^{-D}\cdot u),\qquad X=X(\mathfrak d),\qquad \rho=kr,\qquad a\in\R,\\
 d=\rho-\lceil p^Da\rceil.
 \end{gathered}
\]
By (1) and Proposition~\ref{j5:prop:fin},
\[
 h_{\ge a}=\Phi_D^{-1}\bigl(X_{\ge p^Da}\bigr)=\Phi_D^{-1}\bigl((\mathfrak b^d(\mathfrak d))^{[0]}\bigr)=(\mathfrak b^d(\mathfrak d))^{[f+i]},
\]
and $\mathfrak b^d(\mathfrak d)$ is regular (Lemma~\ref{j5:lem:sys}(4)). By Proposition~\ref{ie:inp:wev} for $(f,\infty,c)$ and for $(0,\infty,p^i\cdot c)$, as $\operatorname{Fr}$ fixes $\infty$,
\[
 F_{f,\infty,c}(h_{\ge a})=E_{\infty,p^i\cdot c}(\mathfrak b^d(\mathfrak d))=F_{0,\infty,p^i\cdot c}\bigl((\mathfrak b^d(\mathfrak d))^{[0]}\bigr)=F_{0,\infty,p^i\cdot c}(X_{\ge p^Da}).
\]
By Lemma~\ref{ie:lem:wpt}(2) the left side is $E_{f,\infty,c}(h)_{\ge a}$ and the right side is $E_{0,\infty,p^i\cdot c}(X)_{\ge p^Da}=\bigl(p^{-D}\cdot E_{0,\infty,p^i\cdot c}(X)\bigr)_{\ge a}$.

(3) The tuple $p^{-D}\cdot w$ is admissible at $(D,r')$, so Proposition~\ref{gm:prop:satproj}(2) for the constant sequence $w^{(k)}=p^{-D}\cdot w$ gives $\mathcal I(\mathsf P,p^{-D}\cdot w;\infty)=\mathcal J^\infty_{D,r'}(p^{-D}\cdot w)=p^{-D}\cdot I^\sharp(\mathsf P,w,r';\operatorname{Fr}^{-D}(\infty))$, and $\operatorname{Fr}^{-D}(\infty)=\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ke:inp:plane}]
Let $\mathcal M$, $f$, $c=(z,z')$ of range $R$, $t$, $(y_{i,r})_{i\in\mathsf P,r\in\F_p}$, $o=p^{-f}\cdot z$, $L_i$, $L_{a,b}$ be as in Proposition~\ref{ke:inp:plane}, and $o'=p^{-f}\cdot z'$. Put $y_\ast=o$ and $y=(y_\lambda)_{\lambda\in\Lambda}$; then $L_i=\ell_i(y)$ and $L_{a,b}=\ell_{(a,b)}(y)$ (Definition~\ref{kp:def:lines}). For a family $u=(u_\lambda)_{\lambda\in\Lambda}$ of points with $u_\ast=o$ put
\[
 \mathrm{L}(u)=\sum_{x\in\Xi}\bigl\|\mathfrak J(\mathsf P,\ell_x(u))\bigr\|^2-p\sum_{\lambda\in\Lambda}\|u_\lambda\|^2,\qquad \mathrm{R}_s(u)=\Bigl\|\mathcal I\Bigl(\mathsf P,\bigl(E_{f,\infty,c}(\mathfrak J(\mathsf P,\ell_j(u)))\bigr)_{j\in\mathsf P};s\Bigr)\boxplus p\cdot o'\Bigr\|^2 .
\]
The assertion is $\mathrm L(y)\le\mathrm R_t(y)$.

\emph{Independence of $t$.} Let $H'_j=E_{f,\infty,c}(\mathfrak J(\mathsf P,\ell_j(y)))$. As in the proof of Proposition~\ref{ke:prop:count}, $(o',o)$ is opposite and $\Delta_{o',o}(H'_j)=p^{-f}\Delta_{z,z'}(H'_j)=0$ (Lemmas~\ref{ke:lem:calc}(4), \ref{rp:lem:inner}(1)), so $H'_j$ is split by $(o',o)$. By Lemma~\ref{wl:lem:transl} for $N=\mathsf P$, $(n,n')=(o',o)$ and the constant $\frac pk$, Theorem~\ref{j5:thm:JT4}(2) and Proposition~\ref{jt:prop:metric}(1),
\[
 \mathrm R_s(y)=\Bigl\|\mathcal I\bigl(\mathsf P,(H'_j\boxplus\tfrac pk\cdot o')_j;s\bigr)\Bigr\|^2=\Bigl\|\mathfrak J\bigl(\mathsf P,(H'_j\boxplus\tfrac pk\cdot o')_j\bigr)\Bigr\|^2\qquad(s\in\mathbb P^1(K)),
\]
so $\mathrm R_t(y)=\mathrm R_\infty(y)$. It suffices to prove $\mathrm L(y)\le\mathrm R_\infty(y)$.

\emph{Approximating data.} For $i\ge1$ put $D=f+i\ge1$, $R_i=\max(p^iR,Dp^D)\ge1$, $c_i=p^i\cdot c=(p^i\cdot z,p^i\cdot z')$, an integral grading of range $R_i$, and
\[
 w^{(i)}_\ast=p^i\cdot z,\qquad w^{(i)}_\lambda=\varrho_{R_i}(p^D\cdot y_\lambda)\quad(\lambda\ne\ast),\qquad u^{(i)}=p^{-D}\cdot w^{(i)} .
\]
Then $(w^{(i)},c_i)$ is a graded plane datum of range $R_i$, and $u^{(i)}_\ast=p^{-D}\cdot(p^i\cdot z)=o$. For $\lambda\ne\ast$, by ($\Phi$1), \eqref{rp:eq:roundf} for $p^D\cdot y_\lambda$, the scaling of laws and $p^{-D}R_i\ge D$,
\[
 \operatorname{dist}(u^{(i)}_\lambda,y_\lambda)^2=p^{-2D}\operatorname{dist}\bigl(\varrho_{R_i}(p^D\cdot y_\lambda),p^D\cdot y_\lambda\bigr)^2\le p^{-2D}+\int_{|u|>D}u^2\,d\operatorname{law}(y_\lambda)\longrightarrow0\quad(i\to\infty).
\]

\emph{The inequality at level $i$.} Let $Y_x$, $H_j$, $T$ be the points of Definition~\ref{kp:def:datum} for $(w^{(i)},c_i)$. As $\ell_x(u^{(i)})=p^{-D}\cdot\ell_x(w^{(i)})$, Lemma~\ref{kp:lem:resc}(1) for $r=R_i$ and Lemma~\ref{rp:lem:inner}(1) give
\[
 \mathrm L(u^{(i)})=p^{-2D}\Bigl(\sum_{x\in\Xi}\|Y_x\|^2-p\sum_{\lambda\in\Lambda}\|w^{(i)}_\lambda\|^2\Bigr).
\]
By Lemma~\ref{kp:lem:resc}(2) for $(f,i)$, $E_{f,\infty,c}(\mathfrak J(\mathsf P,\ell_j(u^{(i)})))=p^{-D}\cdot H_j$; the $H_j$ are $kR_i$-integral (Lemma~\ref{kp:lem:mom}(1)), so by Lemma~\ref{kp:lem:resc}(3), $p\cdot o'=p^{-D}\cdot(p\cdot(p^i\cdot z'))$ and the distributivity of $p^{-D}\cdot$ over $\boxplus$,
\[
 \mathrm R_\infty(u^{(i)})=\Bigl\|p^{-D}\cdot\Bigl(I^\sharp\bigl(\mathsf P,(H_j)_j,kR_i;\infty\bigr)\boxplus p\cdot(p^i\cdot z')\Bigr)\Bigr\|^2=p^{-2D}\|T\|^2 .
\]
By Proposition~\ref{kp:prop:int}, $\mathrm L(u^{(i)})\le\mathrm R_\infty(u^{(i)})$.

\emph{Limit.} By Lemma~\ref{j5:lem:int}(1), $\operatorname{dist}(\mathfrak J(\mathsf P,\ell_x(u)),\mathfrak J(\mathsf P,\ell_x(u')))\le\sum_{t\in\mathsf P}\operatorname{dist}(u_{\kappa(x,t)},u'_{\kappa(x,t)})$, and $|\|a\|-\|b\||\le\operatorname{dist}(a,b)$; so $\mathrm L$ is continuous in $(u_\lambda)_{\lambda\ne\ast}$.

The maps $E_{f,\infty,c}$ (Lemma~\ref{ie:lem:wpt}(2)), $(v_j)_j\mapsto\mathcal I(\mathsf P,v;\infty)$ (Proposition~\ref{gm:prop:satproj}(3)) and $v\mapsto v\boxplus p\cdot o'$ (Lemma~\ref{rp:lem:inner}(5)) are Lipschitz, so $\mathrm R_\infty$ is continuous as well. As $u^{(i)}_\lambda\to y_\lambda$ for all $\lambda$ and $u^{(i)}_\ast=y_\ast$, letting $i\to\infty$ gives $\mathrm L(y)\le\mathrm R_\infty(y)=\mathrm R_t(y)$.
\end{proof}


\subsection{The upper estimate}\label{kq:sss:upper}
We prove Proposition~\ref{kp:inp:upper} of \S\ref{kp:sss:plane} (Proposition~\ref{kq:prop:upper}); over $\Q$ this is the bound \cite[(598)]{abcQ} of \cite[\S58.3]{abcQ}. We filter $E_n(y)$ by the successive coefficients in $X_0$ (Lemma~\ref{kq:lem:incr}). The band part of the coefficient of $X_0^i$ is a binary form whose Taylor coefficients at the $k$ points of the line $X_0=0$ lie in steps of the points $H_j$ (Lemma~\ref{kq:lem:line}), and the binary forms with these conditions are counted by the steps of $T$ (Lemma~\ref{kq:lem:slice}).

For this count we prove that the lengths of the bands of a saturated interpolation do not depend on the evaluation point (Lemma~\ref{kq:lem:band}) and that the sum with $p\cdot z'$ translates the band $m$ by $-pm$ (Lemmas~\ref{kq:lem:transl}, \ref{kq:lem:T}).

We keep the notation of \S\ref{kp:sss:plane}. In addition we use the binary forms $S_e$, $P_e=W\otimes S_e$, the spaces $S'^{(e)}\subseteq P_e$ $(S'\in\mathfrak L)$, the evaluations $\operatorname{ev}_s$, Lemma~\ref{rp:lem:linalg} and the Taylor formula \eqref{rp:eq:taylor} of \S\ref{rp:sss:interp}; the forms $l_v$, $m_v$ ($m_v=Y$ for $v\in K$, $m_\infty=X$), the coordinates $c^v_r(f)$ of $f\in P_e$ in the basis $(l_v^rm_v^{e-r})_r$, the spaces $C^r_v(x)_e=\{f\in P_e:\ c^v_j(f)\in x_{\ge r-j}\ (j\le e)\}$, the modules $A_e(\mathfrak d)$ (Definition~\ref{rp:def:interp}), $B_e(\mathfrak d,d)$ (\S\ref{gm:sss:model}) and the spaces $F_d(\mathfrak d;s)$ of \S\ref{gm:sss:sat}; the systems $\mathfrak b^d(\mathfrak d)$ of Lemma~\ref{j5:lem:sys}; the jet spaces $J_q(\mathfrak b,s)$ in a chart (Definition~\ref{j3:def:jet}); the spaces $Q_j$ and $A^{(j)}_i=z_{\ge R-i+[i<j]}$ of Definition~\ref{ie:def:wev} and \S\ref{iw:sss:wev}.

Throughout, $(y,c)$ is a graded plane datum of range $R\ge1$ (Definition~\ref{kp:def:datum}(2)), $c=(z,z')$, so $z=y_\ast$, and $H_j$ $(j\in\mathsf P)$, $T$ are its points. Put
\[
\begin{gathered}
 \rho=\nu_pR,\qquad \rho_T=(k^2+p)R,\qquad \mathfrak d_v=\bigl(\mathsf P,\ell_v(y),R\bigr),\\
 \mathfrak d_H=\bigl(\mathsf P,(H_j)_{j\in\mathsf P},kR\bigr),\qquad D_s=I^\sharp(\mathfrak d_H;s)
\end{gathered}
\]
$(v\in\mathsf P,\ s\in\mathbb P^1(K))$; $\mathfrak d_H$ is an interpolation datum with $|\mathsf P|kR=k^2R$, as the $H_j$ are $kR$-integral (Lemma~\ref{kp:lem:mom}(1)), and $T=D_\infty\boxplus p\cdot z'$.

\emph{Bands.} Let $W_m=z_{\ge m}\cap z'_{\ge-m}$ $(m\in\Z)$ be the bands of $c$ (Lemma~\ref{iw:lem:bands}): $W=\bigoplus_{|m|\le R}W_m$, $W_m=0$ for $|m|>R$, and for $a,b\in\R$
\begin{equation}\label{kq:eq:bands}
 z_{\ge a}=\bigoplus_{\lceil a\rceil\le m\le R}W_m,\qquad z'_{\ge b}=\bigoplus_{-R\le m\le-\lceil b\rceil}W_m .
\end{equation}
For a finite set $\iota$ let $W^\iota_m=(W_m)^\iota\in\mathcal D(\iota)$ (C1) and $\varpi_m:W^\iota\to W^\iota_m$ the projections of $W^\iota=\bigoplus_mW^\iota_m$. A space $A\in\mathcal D(\iota)$ is \emph{split} if $A=\sum_m(A\cap W^\iota_m)$; for $\iota=\{1\}$ this is the splitting by $c$ of \eqref{im:eq:bands}, and $S'^{(e)}$, $W^{(e)}_m$ are the spaces $S'^\iota$, $W^\iota_m$ for $\iota=\{0,\dots,e\}$. We use:
\begin{enumerate}
\item[(B1)] $A$ is split if and only if $\varpi_mA\subseteq A$ for all $m$. Then $\lambda(A)=\sum_m\lambda(A\cap W^\iota_m)$ and $A\cap\sum_{m\in M}W^\iota_m=\sum_{m\in M}(A\cap W^\iota_m)$ for $M\subseteq\Z$.
\item[(B2)] $t\varpi_m=\varpi_mt$ for every matrix $t$ over $K$; hence $tA$ and $t^{-1}A'$ are split if $A$, $A'$ are, and sums and intersections of split spaces are split.
\end{enumerate}
Indeed, if $A$ is split, each $v\in A$ is $\sum_mv_m$ with $v_m\in A\cap W^\iota_m$, and $v_m=\varpi_mv$ by the uniqueness of components; conversely $v=\sum_m\varpi_mv$. The sum $\sum_m(A\cap W^\iota_m)$ is direct, so modularity (Lemma~\ref{c0:lem:lambda}(2)) gives the length, and an element of $A\cap\sum_{m\in M}W^\iota_m$ has $\varpi_mv=0$ for $m\notin M$. For (B2), $t$ forms $K$-linear combinations of coordinates and maps $W^\iota_m$ into $W^\kappa_m$; if $tv\in A'$, then $t\varpi_mv=\varpi_mtv\in A'$.

\begin{lemma}[Band lengths of a saturated interpolation]\label{kq:lem:band}
Let $\mathfrak d=(N,u,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$ such that every $u_v$ is split by $c$, and $\rho_{\mathfrak d}=|N|r$.
\begin{enumerate}
\item $A_e(\mathfrak d)$ and $B_e(\mathfrak d,d)$ are split $(e\ge0,\ d\in\Z)$.
\item For $s\in\mathbb P^1(K)$, $I^\sharp(\mathfrak d;s)$ is split by $c$, and for $a\in\R$, $m\in\Z$, with $d=\rho_{\mathfrak d}-\lceil a\rceil$ and $B_{-1}=0$,
\[
 \lambda\bigl(I^\sharp(\mathfrak d;s)_{\ge a}\cap W_m\bigr)=\sup_{e\ge0}\Bigl(\lambda\bigl(B_e(\mathfrak d,d)\cap W^{(e)}_m\bigr)-\lambda\bigl(B_{e-1}(\mathfrak d,d)\cap W^{(e-1)}_m\bigr)\Bigr),
\]
which does not depend on $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $A_e(\mathfrak d)=\bigcap_{v\in N}(c^v)^{-1}\prod_{j\le e}u_{v,\ge r-j}$, where $c^v=(c^v_j)_{j\le e}$ is a matrix over $K$ and the product of split subspaces is split. For $d\ge0$, $B_e(\mathfrak d,d)$ is the preimage under the multiplication by $\pi_N$ of $S_{j'}A_{d_0}(\mathfrak d)=\sum_iX^iY^{j'-i}A_{d_0}(\mathfrak d)$ ($j'=e+2\rho_{\mathfrak d}-d_0$); $B_e=0$ for $d<0$. Apply (B2).

(2) Write $B_e=B_e(\mathfrak d,d)$; $\operatorname{ev}_sB_e$ is split by (1), (B2). First,
\begin{equation}\label{kq:eq:evband}
 \operatorname{ev}_sB_e\cap W_m=\operatorname{ev}_s\bigl(B_e\cap W^{(e)}_m\bigr):
\end{equation}
$\operatorname{ev}_s$ maps $W^{(e)}_m$ into $W_m$; if $\operatorname{ev}_sf\in W_m$ with $f\in B_e$, then $\varpi_mf\in B_e\cap W^{(e)}_m$ by (B1) and $\operatorname{ev}_s\varpi_mf=\varpi_m\operatorname{ev}_sf=\operatorname{ev}_sf$.

By Lemma~\ref{gm:lem:satur}(2) and Lemma~\ref{rp:lem:linalg}(3), $B_e\cap\operatorname{ev}_s^{-1}(0)=B_e\cap l_sP_{e-1}=l_sB_{e-1}$; as $l_sg\in W^{(e)}_m$ if and only if $g\in W^{(e-1)}_m$ (a left inverse of the multiplication by $l_s$ is a matrix over $K$), $(B_e\cap W^{(e)}_m)\cap\operatorname{ev}_s^{-1}(0)=l_s(B_{e-1}\cap W^{(e-1)}_m)$, of length $\lambda(B_{e-1}\cap W^{(e-1)}_m)$ (Lemma~\ref{rp:lem:linalg}(2)). Lemma~\ref{rp:lem:linalg}(1) and \eqref{kq:eq:evband} give
\[
 \lambda\bigl(\operatorname{ev}_sB_e\cap W_m\bigr)=\lambda\bigl(B_e\cap W^{(e)}_m\bigr)-\lambda\bigl(B_{e-1}\cap W^{(e-1)}_m\bigr).
\]
The spaces $\operatorname{ev}_sB_e$ increase with $e$ (\S\ref{gm:sss:model}); by Lemma~\ref{j2:lem:chain}(1), $F_d(\mathfrak d;s)\cap W_m=\bigvee_e(\operatorname{ev}_sB_e\cap W_m)$ has length $\lim_e\lambda(\operatorname{ev}_sB_e\cap W_m)$, the supremum displayed; and $I^\sharp(\mathfrak d;s)_{\ge a}=F_d(\mathfrak d;s)$. By (B1) for $\operatorname{ev}_sB_e$ and Lemma~\ref{c0:lem:lambda}(6),
\[
 \sum_m\lambda\bigl(F_d(\mathfrak d;s)\cap W_m\bigr)=\lim_e\sum_m\lambda(\operatorname{ev}_sB_e\cap W_m)=\lim_e\lambda(\operatorname{ev}_sB_e)=\lambda\bigl(F_d(\mathfrak d;s)\bigr).
\]
The left side is the length of the direct sum $\sum_m(F_d(\mathfrak d;s)\cap W_m)\subseteq F_d(\mathfrak d;s)$, so the two spaces are equal (Lemma~\ref{c0:lem:lambda}(3)), i.e.\ every step of $I^\sharp(\mathfrak d;s)$ is split by $c$.
\end{proof}

\begin{lemma}[Translation on the bands]\label{kq:lem:transl}
Let $x$ be a step-finite point split by $c$ and $q\ge1$ an integer. Then for $b\in\R$
\[
 (x\boxplus q\cdot z')_{\ge b}=\bigoplus_{|m|\le R}\bigl(x_{\ge b+qm}\cap W_m\bigr).
\]
In particular $x\boxplus q\cdot z'$ is split by $c$ and $(x\boxplus q\cdot z')_{\ge b}\cap W_m=x_{\ge b+qm}\cap W_m$.
\end{lemma}

\begin{proof}
Put $u=q\cdot z'$. By \eqref{kq:eq:bands}, as $m\le-\lceil t/q\rceil\iff qm\le-t$ for $m\in\Z$,
\[
 u_{\ge t}=z'_{\ge t/q}=\bigoplus_{|m|\le R,\ qm\le-t}W_m\qquad(t\in\R).
\]
So $u$ is step-finite, and $x\boxplus u=x+u$ (Proposition~\ref{rp:prop:points}(1)) with $(x+u)_{\ge b}=\bigvee_{a\in\R}x_{\ge a}\wedge u_{\ge b-a}$, a sum of finitely many distinct subspaces. By (B1) for $x_{\ge a}$,
\[
 x_{\ge a}\cap u_{\ge b-a}=\bigoplus_{qm\le a-b}(x_{\ge a}\cap W_m).
\]
As $x_{\ge a}$ decreases in $a$, summing over $a$ gives
\[
 \bigoplus_m\sum_{a\ge b+qm}(x_{\ge a}\cap W_m)=\bigoplus_m(x_{\ge b+qm}\cap W_m).
\]
The last assertion follows from (B1).
\end{proof}

\begin{lemma}[The point $T$ on the bands]\label{kq:lem:T}
\begin{enumerate}
\item The points $H_j$ $(j\in\mathsf P)$ and $D_s$ $(s\in\mathbb P^1(K))$ are split by $c$, and $\lambda(D_{s,\ge a}\cap W_m)$ does not depend on $s$.
\item For $b\in\R$, $m\in\Z$ and $s\in\mathbb P^1(K)$,
\[
 T_{\ge b}=\bigoplus_{|m'|\le R}\bigl(D_{\infty,\ge b+pm'}\cap W_{m'}\bigr),\qquad \lambda(T_{\ge b})=\sum_m\lambda(T_{\ge b}\cap W_m),
\]
\[
 \lambda(T_{\ge b}\cap W_m)=\lambda\bigl(D_{s,\ge b+pm}\cap W_m\bigr).
\]
\item $\operatorname{law}(T)$ is carried by $\Z\cap[-\rho_T,\rho_T]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $H_j=E_{0,\infty,c}(X(\mathfrak d_j))$ is split by $c$ (Lemma~\ref{ke:lem:calc}(4)); Lemma~\ref{kq:lem:band}(2) applies to $\mathfrak d_H$.

(2) $D_\infty$ is $k^2R$-integral (Lemma~\ref{gm:lem:satfib}(1)), hence step-finite, and split by (1). Lemma~\ref{kq:lem:transl} for $x=D_\infty$, $q=p$ gives the first identity and $T_{\ge b}\cap W_m=D_{\infty,\ge b+pm}\cap W_m$; (B1) gives the second identity, and (1) the third.

(3) By (2), $T_{\ge b}$ depends only on $\lceil b\rceil$, as $D_\infty$ is $k^2R$-integral and $pm\in\Z$. If $b\le-\rho_T$, then $b+pm\le-k^2R$ for $|m|\le R$, so $T_{\ge b}=\bigoplus_mW_m=W$; if $b>\rho_T$, then $b+pm>k^2R$ and $T_{\ge b}=0$. Hence $\operatorname{law}(T)([b,\infty))=\lambda(T_{\ge b})$ is constant on each interval $(b'-1,b']$ $(b'\in\Z)$, equal to $1$ for $b\le-\rho_T$ and to $0$ for $b>\rho_T$.
\end{proof}

\emph{Coefficients along the line $X_0=0$.} Let $\iota:P_e\to W\otimes K[X_1,X_2]_e$ be the matrix $f(X,Y)\mapsto f(X_1,-X_2)$; it maps $S'^{(e)}$ onto the forms with coefficients in $S'$. For $F\in W^{\Delta_n}$ and $0\le h\le n$ let $G_h(F)\in P_{n-h}$ be defined by $F=\sum_{h=0}^nX_0^h\,\iota(G_h(F))$; so $G_h$ is a matrix over $K$. For $v\in\mathsf P$ put $L_v=\iota(l_v)$, $L'_v=\iota(m_v)$:
\[
 L_a=X_1+aX_2,\quad L'_a=-X_2\quad(a\in\F_p),\qquad L_\infty=X_2,\quad L'_\infty=X_1 .
\]
Then $(X_0,L_v,L'_v)$ is a triple of linearly independent linear forms over $\F_p$, and by Definition~\ref{kp:def:lines}, $\ell^{\kappa(v,t)}_0=L_v+tX_0$ $(t\in\F_p)$ and $\ell^{\kappa(v,\infty)}_0=X_0$. For $F\in W^{\Delta_n}$, $v\in\mathsf P$ and $h+r\le n$ put $w^v_{h,r}(F)=c^v_r(G_h(F))$; then
\begin{equation}\label{kq:eq:coef}
 F=\sum_{h+r+s=n}w^v_{h,r}(F)\,X_0^hL_v^r{L'_v}^s .
\end{equation}

\begin{lemma}[Lines through a point of the distinguished line]\label{kq:lem:line}
Let $n\in\N$, $v\in\mathsf P$ and $F\in E_n(y)$.
\begin{enumerate}
\item If $\boldsymbol\ell$, $\boldsymbol\ell'$ are triples of linearly independent linear forms over $\F_p$ with $\ell_0=\ell'_0$, then $C_n(\boldsymbol\ell;x,R)=C_n(\boldsymbol\ell';x,R)$ for every point $x$.
\item $G_h(F)\in(z_{\ge R-h})^{(n-h)}$ for $0\le h\le n$, and for $0\le s\le n$
\[
 f_s=\sum_{h+r=n-s}w^v_{h,r}(F)\,Y^h(-X)^r\in A_{n-s}(\mathfrak d_v).
\]
\item Let $0\le i\le\min(n,2R)$, and assume $G_h(F)\in(z_{\ge R-h+1})^{(n-h)}$ for $h<i$. Then for $0\le r\le n-i$
\[
 \varpi_{R-i}\bigl(w^v_{i,r}(F)\bigr)\in H_{v,\ge kR-i-r}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\ell_\alpha=\sum_\beta g_{\alpha\beta}\ell'_\beta$ with $g_{0\beta}=[\beta=0]$. Then $\boldsymbol\ell^m=\sum_{m'}g_{m,m'}\boldsymbol\ell'^{m'}$ with $g_{m,m'}\in\F_p$ and $g_{m,m'}=0$ unless $m'_0\ge m_0$. Hence for $w_m\in x_{\ge R-m_0}$ the coefficient of $\boldsymbol\ell'^{m'}$ in $\sum_mw_m\boldsymbol\ell^m$ lies in $\sum_{m_0\le m'_0}x_{\ge R-m_0}=x_{\ge R-m'_0}$.

So $C_n(\boldsymbol\ell;x,R)\subseteq C_n(\boldsymbol\ell';x,R)$; exchange $\boldsymbol\ell,\boldsymbol\ell'$.

(2) $F\in C_n(\boldsymbol\ell^\ast;z,R)$, and the coefficients of $\iota(G_h(F))$ are those of $X^m$ with $m_0=h$. Let $\psi:S_e\to K[X_0,X_1,X_2]_e$ be the matrix $X\mapsto-L_v$, $Y\mapsto X_0$; by \eqref{kq:eq:coef}, $\psi(f_s)$ is the coefficient of ${L'_v}^s$ in $F$ written in the triple $(X_0,L_v,L'_v)$. Let $t\in\F_p$.

Then $\psi(l_t)=-(L_v+tX_0)$, $\psi(m_t)=X_0$, and by (1) for $\boldsymbol\ell^{\kappa(v,t)}$ and $(L_v+tX_0,X_0,L'_v)$, $F=\sum_mw'_m(L_v+tX_0)^{m_0}X_0^{m_1}{L'_v}^{m_2}$ with $w'_m\in y_{\kappa(v,t),\ge R-m_0}$. Comparing coefficients of ${L'_v}^s$,
\[
 f_s=\sum_{m_2=s}w'_m(-1)^{m_0}l_t^{m_0}m_t^{m_1},\qquad c^t_h(f_s)=(-1)^hw'_{(h,n-s-h,s)}\in y_{\kappa(v,t),\ge R-h}.
\]
For $t=\infty$: $\psi(l_\infty)=-X_0$, $\psi(m_\infty)=-L_v$, and by (1) for $\boldsymbol\ell^\ast$ and $(X_0,L_v,L'_v)$ the coefficient of $X_0^hL_v^r{L'_v}^s$ in \eqref{kq:eq:coef} lies in $z_{\ge R-h}=y_{\kappa(v,\infty),\ge R-h}$; so
\[
 c^\infty_h(f_s)=(-1)^{n-s}w^v_{h,n-s-h}(F)\in y_{\kappa(v,\infty),\ge R-h}.
\]
As $\ell_v(y)=(y_{\kappa(v,t)})_{t\in\mathsf P}$,
\[
 f_s\in\bigcap_tC^R_t(y_{\kappa(v,t)})_{n-s}=A_{n-s}(\mathfrak d_v).
\]

(3) Let $s=n-i-r$, $d=i+r$, $f=f_s$ and $\mathfrak b=\mathfrak b^d(\mathfrak d_v)$ (Lemma~\ref{j5:lem:sys}); $\mathfrak d_v$ has $|\mathsf P|R=kR$. If $d\le2kR$, then $A_d(\mathfrak d_v)\subseteq B_d(\mathfrak d_v,d)$ (Lemma~\ref{j5:lem:sys}(3)); if $d>2kR$, $B_d(\mathfrak d_v,d)=P_d$ by \eqref{gm:eq:piN}. By (2), $f\in B_d(\mathfrak d_v,d)=\mathfrak b_{d+1}$.

Use the chart $(Y,-X)$ at $\infty=(1:0)$; then $f=\sum_{h\le d}w^v_{h,d-h}(F)\,Y^h(-X)^{d-h}$ gives $\tau_h(f)=w^v_{h,d-h}(F)$ for $h\le d$ and $\tau_h(f)=0$ for $h>d$. For $h<i$,
\[
 w^v_{h,d-h}(F)=c^v_{d-h}(G_h(F))\in z_{\ge R-h+1},
\]
as $c^v_{d-h}$ is a $K$-linear combination of the coefficients of $G_h(F)$; for $h\ge i$, $w^v_{h,d-h}(F)\in z_{\ge R-h}$ by (2). With $q=2R+1$,
\[
 \tau_{<q}(f)\in J_q(\mathfrak b,\infty)\cap\prod_{h<q}A^{(i)}_h,\qquad \pi_i\tau_{<q}(f)=w^v_{i,r}(F)=:w .
\]
As $w\in z_{\ge R-i}=W_{R-i}\oplus z_{\ge R-i+1}$ by \eqref{kq:eq:bands}, $w-\varpi_{R-i}w\in z_{\ge R-i+1}$, and $W_{R-i}\subseteq z'_{\ge i-R}$; so
\[
 \varpi_{R-i}w\in\Bigl(\pi_i\Bigl(J_q(\mathfrak b,\infty)\cap\prod_{h<q}A^{(i)}_h\Bigr)+z_{\ge R-i+1}\Bigr)\cap z'_{\ge i-R}=Q_i\subseteq E_{\infty,c}(\mathfrak b),
\]
with $Q_i$ of Definition~\ref{ie:def:wev} for $(\mathfrak b,\infty,c)$ in the chart $(Y,-X)$ (Lemma~\ref{iw:lem:fin}(2)). The system $\mathfrak b$ is regular (Lemma~\ref{j5:lem:sys}(4)); Proposition~\ref{ie:inp:wev} for $j=i=0$ and $s=\infty$, Proposition~\ref{j5:prop:fin} and Lemma~\ref{ie:lem:wpt}(2) give
\[
 E_{\infty,c}(\mathfrak b)=F_{0,\infty,c}\bigl(\mathfrak b^{[0]}\bigr)=F_{0,\infty,c}\bigl(X(\mathfrak d_v)_{\ge kR-d}\bigr)=H_{v,\ge kR-d}.\qedhere
\]
\end{proof}

For $0\le i\le2R$ and $e\ge0$ let
\[
 G^i_e=\bigl\{f\in(W_{R-i})^{(e)}:\ c^v_r(f)\in H_{v,\ge kR-i-r}\ (v\in\mathsf P,\ 0\le r\le e)\bigr\}\in\mathcal D(\{0,\dots,e\})
\]
(C1), and $G^i_{-1}=0$.

\begin{lemma}[Counting one band]\label{kq:lem:slice}
For $0\le i\le2R$ and $e\ge0$,
\[
 \lambda(G^i_e)\le\sum_{e'=0}^{e}\lambda\bigl(T_{\ge\rho-i-e'}\cap W_{R-i}\bigr).
\]
\end{lemma}

\begin{proof}
Fix $s_0\in\mathbb P^1(K)\smallsetminus\mathsf P$ ($K$ is infinite) and put $\pi=\prod_{v\in\mathsf P}l_v\in S_k$; $l_{s_0}(v)\ne0$ and $\pi(s_0)\ne0$.

\emph{Vanishing at $s_0$.} We claim $G^i_e\cap\operatorname{ev}_{s_0}^{-1}(0)=l_{s_0}G^i_{e-1}$. Let $v\in\mathsf P$ and $l_{s_0}=\sum_th_tl_v^tm_v^{1-t}$, $h_0\ne0$. If $g\in G^i_{e-1}$, then $l_{s_0}g\in(W_{R-i})^{(e)}$ and by \eqref{rp:eq:taylor} $c^v_r(l_{s_0}g)=\sum_{t\le r}h_tc^v_{r-t}(g)\in H_{v,\ge kR-i-r}$, as $H_v$ is decreasing.

Conversely, if $f\in G^i_e$ and $\operatorname{ev}_{s_0}f=0$, then $f=l_{s_0}g$ with $g\in P_{e-1}$ (Lemma~\ref{rp:lem:linalg}(3)), $g\in(W_{R-i})^{(e-1)}$ (a left inverse of the multiplication by $l_{s_0}$ is a matrix over $K$), and by induction on $r\le e-1$, $c^v_r(g)=h_0^{-1}\bigl(c^v_r(f)-\sum_{1\le t\le r}h_tc^v_{r-t}(g)\bigr)\in H_{v,\ge kR-i-r}$: for $r=0$ the sum is empty, and for $r\ge1$ the induction hypothesis gives $c^v_{r-t}(g)\in H_{v,\ge kR-i-r+t}\subseteq H_{v,\ge kR-i-r}$ $(1\le t\le r)$.

For $e=0$, $\operatorname{ev}_{s_0}$ is injective on $P_0$, so
\[
 G^i_0\cap\operatorname{ev}_{s_0}^{-1}(0)=0=l_{s_0}G^i_{-1}.
\]
We show
\begin{equation}\label{kq:eq:filt}
 \lambda(G^i_e)=\sum_{e'=0}^e\lambda\bigl(\operatorname{ev}_{s_0}G^i_{e'}\bigr)
\end{equation}
by induction on $e\ge-1$; for $e=-1$ both sides vanish. For $e\ge0$, Lemma~\ref{rp:lem:linalg}(1), the claim, and Lemma~\ref{rp:lem:linalg}(2) for the multiplication by $l_{s_0}$ (which has a left inverse over $K$) give
\[
 \lambda(G^i_e)=\lambda\bigl(\operatorname{ev}_{s_0}G^i_e\bigr)+\lambda\bigl(G^i_e\cap\operatorname{ev}_{s_0}^{-1}(0)\bigr)=\lambda\bigl(\operatorname{ev}_{s_0}G^i_e\bigr)+\lambda\bigl(l_{s_0}G^i_{e-1}\bigr)=\lambda\bigl(\operatorname{ev}_{s_0}G^i_e\bigr)+\lambda\bigl(G^i_{e-1}\bigr),
\]
and the induction hypothesis for $e-1$ gives \eqref{kq:eq:filt}.

\emph{Multiplication by $\pi^i$.} Let $f\in G^i_{e'}$ and $v\in\mathsf P$; $\pi^i=l_v^i\pi_v^i$ with $\pi_v=\prod_{v'\ne v}l_{v'}$. By \eqref{rp:eq:taylor}, $c^v_r(\pi_v^if)\in H_{v,\ge kR-i-r}$ for all $r$, and $c^v_r(\pi^if)=c^v_{r-i}(\pi_v^if)$, which is $0$ for $r<i$ and lies in $H_{v,\ge kR-r}$ for $r\ge i$.

So $\pi^if\in C^{kR}_v(H_v)_{e'+ki}$ for all $v$, i.e.\ $\pi^iG^i_{e'}\subseteq A_{e'+ki}(\mathfrak d_H)$. As $\operatorname{ev}_{s_0}(\pi^if)=\pi(s_0)^i\operatorname{ev}_{s_0}f$, Lemma~\ref{j5:lem:sys}(2) gives
\[
 \operatorname{ev}_{s_0}G^i_{e'}\subseteq\operatorname{ev}_{s_0}A_{e'+ki}(\mathfrak d_H)\cap W_{R-i}=F_{e'+ki}(\mathfrak d_H;s_0)\cap W_{R-i}=D_{s_0,\ge k^2R-ki-e'}\cap W_{R-i}.
\]
By Lemma~\ref{kq:lem:T}(2) for $b=k^2R-ki-e'-p(R-i)$ and $m=R-i$, and $k^2-p=\nu_p$, $k-p=1$,
\[
 \lambda\bigl(D_{s_0,\ge k^2R-ki-e'}\cap W_{R-i}\bigr)=\lambda\bigl(T_{\ge\nu_pR-i-e'}\cap W_{R-i}\bigr).
\]
Insert this in \eqref{kq:eq:filt}.
\end{proof}

\begin{lemma}[Successive coefficients]\label{kq:lem:incr}
Put $E_{-1}(y)=0$. For every $n\ge0$,
\[
 \lambda\bigl(E_n(y)\bigr)\le\lambda\bigl(E_{n-1}(y)\bigr)+\sum_{d=0}^n\lambda\bigl(T_{\ge\rho-d}\bigr).
\]
\end{lemma}

\begin{proof}
For $0\le i\le n+1$ let $V_i=\{F\in E_n(y):\ G_h(F)\in(z_{\ge R-h+1})^{(n-h)}\ (h<i)\}\in\mathcal D(\Delta_n)$ (C1); $V_0=E_n(y)$.

\emph{The last term.} Let $F\in V_{n+1}$. As $z_{\ge R+1}=0$, $G_0(F)=0$, so $F=X_0F'$ with $F'\in W^{\Delta_{n-1}}$ ($F=0$ if $n=0$). We claim $F'\in E_{n-1}(y)$. At $\ast$: $G_h(F')=G_{h+1}(F)\in(z_{\ge R-h})^{(n-1-h)}$ (definition of $V_{n+1}$, index $h+1\le n$).

At $\mu\ne\ast$: $\ell^\mu_1=X_0$ (Definition~\ref{kp:def:lines}); if $F'=\sum_mw'_m(\boldsymbol\ell^\mu)^m$, then $F=\sum_mw'_m(\boldsymbol\ell^\mu)^{m+(0,1,0)}$, and the uniqueness of the coefficients gives $w'_m\in y_{\mu,\ge R-m_0}$.

The multiplication by $X_0$ has a left inverse, so $\lambda(V_{n+1})\le\lambda(X_0E_{n-1}(y))=\lambda(E_{n-1}(y))$ (Lemma~\ref{rp:lem:linalg}(2)).

\emph{One coefficient.} Let $0\le i\le n$. \[
 i>2R \Longrightarrow z_{\ge R-i+1}=W,\quad V_{i+1}=V_i.
\]
Let $i\le2R$, $Z=(z_{\ge R-i+1})^{(n-i)}$ and $Y_i=G_i(V_i)+Z$. Then $V_{i+1}=V_i\cap G_i^{-1}(Z)$, and by Lemma~\ref{kq:lem:line}(2) and \eqref{kq:eq:bands},
\[
 Z\subseteq Y_i\subseteq(z_{\ge R-i})^{(n-i)}=Z\oplus W^{(n-i)}_{R-i}.
\]
By Lemma~\ref{rp:lem:linalg}(1) and the modular law,
\[
 \lambda(V_i)-\lambda(V_{i+1})=\lambda(Y_i)-\lambda(Z)=\lambda(\Pi_i),\qquad \Pi_i=Y_i\cap W^{(n-i)}_{R-i},\qquad Y_i=Z\oplus\Pi_i .
\]
An element of $\Pi_i$ is $G_i(F)+g$ with $F\in V_i$, $g\in Z$, and equals its component $\varpi_{R-i}G_i(F)$, as $\varpi_{R-i}Z=0$. For $v\in\mathsf P$ and $r\le n-i$, $c^v_r(\varpi_{R-i}G_i(F))=\varpi_{R-i}w^v_{i,r}(F)\in H_{v,\ge kR-i-r}$ by Lemma~\ref{kq:lem:line}(3). Hence $\Pi_i\subseteq G^i_{n-i}$, and by Lemma~\ref{kq:lem:slice}
\[
 \lambda(V_i)-\lambda(V_{i+1})\le\sum_{e=0}^{n-i}\lambda\bigl(T_{\ge\rho-i-e}\cap W_{R-i}\bigr).
\]

\emph{Sum.} Telescoping over $0\le i\le n$ and grouping by $d=i+e$, as $(i,e)\mapsto(i+e,R-i)$ is injective, Lemma~\ref{kq:lem:T}(2) gives
\[
\begin{aligned}
 \lambda(E_n(y))-\lambda(V_{n+1})&\le\sum_{0\le i\le\min(n,2R)}\ \sum_{e=0}^{n-i}\lambda\bigl(T_{\ge\rho-i-e}\cap W_{R-i}\bigr)\\
 &\le\sum_{d=0}^n\sum_m\lambda\bigl(T_{\ge\rho-d}\cap W_m\bigr)=\sum_{d=0}^n\lambda(T_{\ge\rho-d}).
\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}[Upper estimate]\label{kq:prop:upper}
Let $(y,c)$ be a graded plane datum of range $R$. For all $n\ge2k^2R$,
\[
 \lambda\bigl(E_n(y)\bigr)\le\binom{n+2}2-(n+1)\,\mathsf a(T,\nu_pR)+\mathsf b(T,\nu_pR).
\]
This is the assertion of Proposition~\ref{kp:inp:upper}.
\end{proposition}

\begin{proof}
Summing Lemma~\ref{kq:lem:incr} over the degrees $0,\dots,n$,
\[
 \lambda\bigl(E_n(y)\bigr)\le\sum_{n'=0}^n\sum_{d=0}^{n'}\lambda(T_{\ge\rho-d})=\sum_{d=0}^n(n+1-d)\,\lambda(T_{\ge\rho-d}).
\]
Let $\mu=\operatorname{law}(T)$; $\lambda(T_{\ge\rho-d})=\mu([\rho-d,\infty))$, so the right side is $\int g_n(\rho-u)\,d\mu(u)$ with $g_n(h)=\sum_{d=\max(h,0)}^n(n+1-d)$. By Lemma~\ref{kq:lem:T}(3), $h=\rho-u$ is an integer with $h\le\rho+\rho_T=2k^2R\le n$ for $\mu$-almost all $u$. For such $h$,
\[
 g_n(h)\le\binom{n+2}2-(n+1)h+\frac{h(h-1)}2 :
\]
if $1\le h\le n$,
\[
 g_n(h)=\sum_{t=1}^{n+1-h}t=\frac{(n+2-h)(n+1-h)}2,
\]
which is the right side; if $h\le0$, $g_n(h)=\binom{n+2}2$ and $-(n+1)h\ge0$, $h(h-1)\ge0$. Integrating, with $\mu(\R)=1$, $\int u\,d\mu=\bar T$, $\int u^2\,d\mu=\|T\|^2$ (Lemma~\ref{rp:lem:metric}(5)) and $(\rho-u)(\rho-u-1)=u^2-(2\rho-1)u+\rho(\rho-1)$,
\[
\begin{aligned}
 \lambda\bigl(E_n(y)\bigr)&\le\binom{n+2}2-(n+1)(\rho-\bar T)+\tfrac12\bigl(\|T\|^2-(2\rho-1)\bar T+\rho(\rho-1)\bigr)\\
 &=\binom{n+2}2-(n+1)\,\mathsf a(T,\rho)+\mathsf b(T,\rho).
\end{aligned}\qedhere
\]
\end{proof}


\subsection{The lower estimate}\label{kl:sss:lower}
We prove the lower estimate of Proposition~\ref{kp:inp:lower} of \S\ref{kp:sss:plane} (Proposition~\ref{kl:prop:lower}); over $\Q$ it is the estimate of \cite[\S58.2]{abcQ}. The codimension of $E_n(y)$ is at most the sum of the codimensions of the $\nu_p$ line conditions (Lemma~\ref{kl:lem:codim}(1)) minus the redundancies of their jets of order $q$ at the $\nu_p$ points of $\mathbb P^2(\F_p)$ (Lemma~\ref{kl:lem:glue}), once the simultaneous jet map is onto (Lemma~\ref{kl:lem:onto}).

At a point the jets of the $k$ line conditions through it are binary conditions at the $k$ nodes of $\mathsf P$ (Lemma~\ref{kl:lem:local}(1)), and their redundancy is computed by the saturated finite interpolation $Y_x$ (Lemmas~\ref{kl:lem:codim}(3), \ref{kl:lem:local}(2)). We keep the setting and notation of \S\ref{kp:sss:plane} (Definitions~\ref{kp:def:lines}, \ref{kp:def:datum}, \eqref{kp:eq:C}, \eqref{kp:eq:inc}) and use the binary forms $S_d$, $P_d=W\otimes_KS_d$, the coordinates $l_v,m_v$ $(v\in\mathbb P^1(K))$, the sets $C^r_v(z)_d$, $A_d(\mathfrak d)$ and $I(\mathfrak d;s)$ of \S\S\ref{rp:sss:interp}, \ref{gm:sss:model} and \ref{gm:sss:sat} ($m_\infty=X$), with the binary variables $X,Y$.

For a finite set $\iota$ and $A\in\mathcal D(\iota)$ put $\operatorname{codim}A=|\iota|-\lambda(A)$; by Lemma~\ref{c0:lem:lambda}(5) and $\lambda(W)=1$ (Definition~\ref{c0:def:filtered}), $\lambda(W^\iota)=|\iota|$, so $\operatorname{codim}A=\operatorname{rel}(W^\iota,A)\ge0$, and $\operatorname{codim}(A\oplus A')=\operatorname{codim}A+\operatorname{codim}A'$.

\emph{Jets at the points of $\mathbb P^2(\F_p)$.} Let $\mathcal F_n$ be the space of forms of degree $n$ in $X_0,X_1,X_2$ over $K$, with basis $(X^m)_{m\in\Delta_n}$; so $W^{\Delta_n}=W\otimes_K\mathcal F_n$, and a $K$-linear map from $\mathcal F_n$ is a matrix acting coefficientwise on $W^{\Delta_n}$, as in \S\ref{rp:sss:interp}.

For $q\in\N$ let $\tau_q=\{(d,i):\ 0\le i\le d<q\}$, and identify $K^{\tau_q}$ with $\bigoplus_{d<q}S_d$ and $W^{\tau_q}$ with $\bigoplus_{d<q}P_d$ through the monomials $X^iY^{d-i}$. For $x\in\Xi$ let $\varphi_x$ be the triple of linear forms in $X,Y,Z$
\[
 \varphi_\infty=(-Y,\ Z,\ X),\quad \varphi_s=(-Y,\ X-sZ,\ Z),\quad \varphi_{(a,b)}=(Z,\ X-aZ,\ -Y-bZ)\quad(s,a,b\in\F_p),
\]
the first two for $x=\infty,s\in\mathsf P$, the third for $x=(a,b)\in\F_p^2$; their determinants are $-1$, $1$, $-1$. Let $\pi_x=\varphi_x(0,0,1)\in\F_p^3$, i.e.\ $\pi_\infty=(0,1,0)$, $\pi_s=(0,-s,1)$, $\pi_{(a,b)}=(1,-a,-b)$; these are $\nu_p$ pairwise non-proportional vectors. Direct substitution in Definition~\ref{kp:def:lines} gives, for $x\in\Xi$ and $t\in\mathsf P$,
\begin{equation}\label{kl:eq:lt}
 \ell^{\kappa(x,t)}_0\circ\varphi_x=l_t(X,Y),\qquad\text{i.e.}\quad \ell^{\kappa(x,t)}_0\circ\varphi_x=X-tY\ (t\in\F_p),\quad \ell^{\kappa(x,\infty)}_0\circ\varphi_x=-Y .
\end{equation}
For instance, for $x=(a,b)$: $(a+sb)Z+(X-aZ)+s(-Y-bZ)=X-sY$ and $bZ+(-Y-bZ)=-Y$; for $x=s'\in\F_p$: $a(-Y)+(X-s'Z)+s'Z=X-aY$ and $\ell^\ast_0\circ\varphi_{s'}=-Y$; for $x=\infty$: $a(-Y)+X=X-aY$ and $-Y$.

For $F\in \mathcal F_n$ put $F^x(X,Y)=F(\varphi_x(X,Y,1))\in K[X,Y]$ and write $F^x=\sum_{d\ge0}F^x_d$ with $F^x_d\in S_d$. The \emph{jet of order $q$ at $x$} is the $K$-linear map
\[
 J^q_x:\mathcal F_n\to K^{\tau_q}=\bigoplus_{d<q}S_d,\qquad F\mapsto(F^x_d)_{d<q},
\]
a matrix $J^q_x\in K^{\tau_q\times\Delta_n}$; on $W^{\Delta_n}$ it acts by $J^q_x\bigl(\sum_iw_i\otimes g_i\bigr)=\sum_iw_i\otimes J^q_x(g_i)$ for $w_i\in W$, $g_i\in \mathcal F_n$. Let $\mathfrak J_q=K[X,Y]/(X,Y)^q$, identified with $\bigoplus_{d<q}S_d$. Since $F\mapsto F^x$ is multiplicative, $J^q_x(FG)=J^q_x(F)\,J^q_x(G)$ in $\mathfrak J_q$ for forms $F,G$ of any degrees.

\begin{lemma}[Simultaneous jets]\label{kl:lem:onto}
Let $q\ge1$ and $n\ge\nu_pq-1$. There are matrices $\Sigma_x\in K^{\Delta_n\times\tau_q}$ $(x\in\Xi)$ with $J^q_x\Sigma_{x'}=1$ for $x=x'$ and $J^q_x\Sigma_{x'}=0$ for $x\ne x'$.
\end{lemma}

\begin{proof}
It suffices to show that the $K$-linear map $J=(J^q_x)_{x\in\Xi}:\mathcal F_n\to\bigoplus_{x\in\Xi}\mathfrak J_q$ is onto: then $J$ has a $K$-linear right inverse $\Sigma$, and $\Sigma_x$, the restriction of $\Sigma$ to the summand of $x$, satisfies $J^q_x\Sigma_{x'}=\delta_{xx'}$.

(a) For $n'\ge q-1$, $J^q_x:\mathcal F_{n'}\to\mathfrak J_q$ is onto: for $g=\sum_{d<q}g_d$, the form $G(X,Y,Z)=\sum_{d<q}g_d(X,Y)Z^{n'-d}\in K[X,Y,Z]_{n'}$ and $F=G\circ\varphi_x^{-1}\in \mathcal F_{n'}$ satisfy $F^x=G(X,Y,1)=g$.

(b) For $x\ne x'$ choose a linear form $L_{x,x'}$ over $\F_p$ with $L_{x,x'}(\pi_{x'})=0\ne L_{x,x'}(\pi_x)$ ($\pi_x,\pi_{x'}$ are linearly independent). Then $L_{x,x'}^{x'}(X,Y)=L_{x,x'}(\varphi_{x'}(X,Y,0))+L_{x,x'}(\pi_{x'})$ is a form of degree $1$, so $(L_{x,x'}^q)^{x'}\in S_q$ and $J^q_{x'}(L_{x,x'}^qG)=J^q_{x'}(L^q_{x,x'})J^q_{x'}(G)=0$ for every form $G$.

Put $U_x=\prod_{x'\ne x}L_{x,x'}^q\in \mathcal F_{(\nu_p-1)q}$. Then $J^q_{x'}(U_xG)=0$ for $x'\ne x$, and $J^q_x(U_x)$ has constant term $U_x(\pi_x)\ne0$, so it is a unit of $\mathfrak J_q$.

(c) Let $x\in\Xi$ and $g\in\mathfrak J_q$. By (a) with $n'=n-(\nu_p-1)q\ge q-1$ there is $G\in \mathcal F_{n'}$ with $J^q_x(G)=J^q_x(U_x)^{-1}g$. Then $U_xG\in \mathcal F_n$, $J^q_x(U_xG)=g$ and $J^q_{x'}(U_xG)=0$ for $x'\ne x$. Hence the image of $J$ contains every summand, and $J$ is onto.
\end{proof}

\begin{lemma}[Gluing]\label{kl:lem:glue}
Let $\iota,\tau,\Lambda',\Xi',V$ be finite sets, $\kappa':\Xi'\times V\to\Lambda'$ with $\kappa'(x,\cdot)$ injective for every $x$, $E_\mu\in\mathcal D(\iota)$ $(\mu\in\Lambda')$, $B_{x,v}\in\mathcal D(\tau)$ $(x\in\Xi',v\in V)$, and $J_x\in K^{\tau\times\iota}$, $\Sigma_x\in K^{\iota\times\tau}$ with $J_x\Sigma_{x'}=\delta_{xx'}$ and $J_xE_{\kappa'(x,v)}\subseteq B_{x,v}$ for all $x,x',v$. Then
\[
 \sum_{x\in\Xi'}\Bigl(\sum_{v\in V}\operatorname{codim}B_{x,v}-\operatorname{codim}\bigcap_{v\in V}B_{x,v}\Bigr)\le\sum_{\mu\in\Lambda'}\operatorname{codim}E_\mu-\operatorname{codim}\bigcap_{\mu\in\Lambda'}E_\mu .
\]
\end{lemma}

\begin{proof}
(a) Let $(A_i)_{i\in I}$ be a finite family in $\mathcal D(\iota)$, $\delta\in K^{(\iota\times I)\times\iota}$ the diagonal, $(\delta w)_{(j,i)}=w_j$, and $A^\oplus=\bigoplus_iA_i\in\mathcal D(\iota\times I)$. Then $\bigcap_iA_i=\delta^{-1}A^\oplus$, and Lemma~\ref{rp:lem:linalg}(1) with $A=W^\iota$, $t=\delta$, $B=A^\oplus$ gives $\lambda(\bigcap_iA_i)=|\iota|-\lambda(\delta W^\iota+A^\oplus)+\sum_i\lambda(A_i)$, i.e.
\begin{equation}\label{kl:eq:red}
 \sum_{i\in I}\operatorname{codim}A_i-\operatorname{codim}\bigcap_{i\in I}A_i=\operatorname{codim}\bigl(\delta W^\iota+A^\oplus\bigr).
\end{equation}

(b) Let $D_E=\delta W^\iota+\bigoplus_\mu E_\mu\subseteq W^{\iota\times\Lambda'}$ and $D_x=\delta_\tau W^\tau+\bigoplus_vB_{x,v}\subseteq W^{\tau\times V}$, where $\delta\in K^{(\iota\times\Lambda')\times\iota}$ and $\delta_\tau\in K^{(\tau\times V)\times\tau}$ are the diagonals of (a) for $I=\Lambda'$, resp.\ for $\tau$ and $I=V$.

Define $\mathcal J\in K^{(\tau\times\Xi'\times V)\times(\iota\times\Lambda')}$ and $\mathcal S\in K^{(\iota\times\Lambda')\times(\tau\times\Xi'\times V)}$ by
\[
 (\mathcal JF)_{x,v}=J_xF_{\kappa'(x,v)},\qquad (\mathcal SG)_\mu=\sum_{(x,v):\ \kappa'(x,v)=\mu}\Sigma_xG_{x,v}.
\]
Then $(\mathcal J\mathcal SG)_{x,v}=\sum_{(x',v'):\kappa'(x',v')=\kappa'(x,v)}J_x\Sigma_{x'}G_{x',v'}=G_{x,v}$, since only $x'=x$ contributes and then $v'=v$ by injectivity; so $\mathcal J\mathcal S=1$ and $\mathcal JW^{\iota\times\Lambda'}=W^{\tau\times\Xi'\times V}$ (Lemma~\ref{rp:lem:linalg}(2)).

Moreover $\mathcal J(\delta w)=(J_xw)_{x,v}\in\bigoplus_x\delta_\tau W^\tau$ and $\mathcal J(\bigoplus_\mu E_\mu)\subseteq\bigoplus_{x,v}B_{x,v}$; so $\mathcal JD_E\subseteq\bigoplus_xD_x$. By Lemma~\ref{c0:lem:lambda}(2)--(5),
\[
 \begin{aligned}\sum_x\operatorname{codim}D_x&=\operatorname{codim}\bigoplus_xD_x\le\operatorname{codim}\mathcal JD_E\\&=\operatorname{rel}(\mathcal JW^{\iota\times\Lambda'},\mathcal JD_E)\le\operatorname{rel}(W^{\iota\times\Lambda'},D_E)=\operatorname{codim}D_E .\end{aligned}
\]
By \eqref{kl:eq:red} for $(E_\mu)_\mu$ and for $(B_{x,v})_v$, this is the assertion.
\end{proof}

\begin{lemma}[Integral points]\label{kl:lem:int}
Let $c\in\N$, $x$ a $c$-integral point and $q\in\N$ with $q\ge2c$. Then
\[
 \sum_{d=0}^{q-1}\sum_{j=0}^{d}\bigl(1-\lambda(x_{\ge c-j})\bigr)=\sum_{j=0}^{q-1}(q-j)\bigl(1-\lambda(x_{\ge c-j})\bigr)=q\,\mathsf a(x,c)-\mathsf b(x,c).
\]
\end{lemma}

\begin{proof}
The first identity counts the pairs $j\le d<q$. Put $\mu_b=\lambda(x_{\ge b})-\lambda(x_{\ge b+1})$ for $b\in\Z$. As $x_{\ge a}=x_{\ge\lceil a\rceil}$, $x_{\ge-c}=W$ and $x_{\ge c+1}=0$, Definition~\ref{rp:def:points}(2) gives $\operatorname{law}(x)=\sum_{b=-c}^{c}\mu_b\delta_b$, so $\sum_b\mu_b=1$, $\bar x=\sum_bb\mu_b$ and $\|x\|^2=\sum_bb^2\mu_b$ (Lemma~\ref{rp:lem:metric}(5)).

For $j\ge0$, $1-\lambda(x_{\ge c-j})=\sum_{b\le c-j-1}\mu_b$, and for $-c\le b\le c$, $c-1-b\le 2c-1\le q-1$. Hence
\[
 \sum_{j=0}^{q-1}(q-j)\bigl(1-\lambda(x_{\ge c-j})\bigr)=\sum_{b=-c}^c\mu_b\sum_{j=0}^{c-1-b}(q-j)=\sum_b\mu_b\Bigl(q(c-b)-\frac{(c-b)(c-b-1)}2\Bigr),
\]
and $\sum_b\mu_b(c-b)(c-b-1)=c(c-1)-(2c-1)\bar x+\|x\|^2=2\mathsf b(x,c)$, $\sum_b\mu_b(c-b)=\mathsf a(x,c)$.
\end{proof}

\begin{lemma}[Codimensions]\label{kl:lem:codim}
\begin{enumerate}
\item Let $\boldsymbol\ell$ be a triple of linearly independent linear forms over $\F_p$, $y$ an $R$-integral point and $n+1\ge2R$. Then $\operatorname{codim}C_n(\boldsymbol\ell;y,R)=(n+1)\,\mathsf a(y,R)-\mathsf b(y,R)$.
\item Let $v\in\mathbb P^1(K)$, $z$ an $r$-integral point and $d\ge0$. Then $C^r_v(z)_d=\{\sum_{j=0}^dw_jl_v^jm_v^{d-j}:\ w_j\in z_{\ge r-j}\}$ and
\[
 \lambda(C^r_v(z)_d)=\sum_{j=0}^d\lambda(z_{\ge r-j}).
\]
\item Let $\mathfrak d=(N,z,r)$ be an interpolation datum with $N\subseteq\mathbb P^1(K)$, $\rho=|N|r$, and $s\in\mathbb P^1(K)$. Then $\lambda(A_d(\mathfrak d))=\sum_{j=0}^d\lambda\bigl(I^\sharp(\mathfrak d;s)_{\ge\rho-j}\bigr)$ for $d\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\sigma^{(n)}_{\boldsymbol\ell}$ is invertible, so by Lemma~\ref{rp:lem:linalg}(2) and Lemma~\ref{c0:lem:lambda}(5), and as $|\{m\in\Delta_n:m_0=j\}|=n+1-j$,
\[
 \operatorname{codim}C_n(\boldsymbol\ell;y,R)=\sum_{m\in\Delta_n}\bigl(1-\lambda(y_{\ge R-m_0})\bigr)=\sum_{j=0}^n(n+1-j)\bigl(1-\lambda(y_{\ge R-j})\bigr),
\]
which is $(n+1)\mathsf a(y,R)-\mathsf b(y,R)$ by Lemma~\ref{kl:lem:int} with $c=R$, $q=n+1$.

(2) By definition (\S\ref{gm:sss:model}),
\[
 C^r_v(z)_d=\sum_jl_v^j(z_{\ge r-j})^{(d-j)}.
\]
Each $w_jl_v^jm_v^{d-j}$ with $w_j\in z_{\ge r-j}$ lies in $l_v^j(z_{\ge r-j})^{(d-j)}$. Conversely, for $w\in z_{\ge r-j}$ and $h=\sum_ih_il_v^im_v^{d-j-i}\in S_{d-j}$, $l_v^jwh=\sum_i(h_iw)\,l_v^{j+i}m_v^{d-j-i}$ with $h_iw\in z_{\ge r-j}\subseteq z_{\ge r-j-i}$.

So
\[
 C^r_v(z)_d=\sigma_v\bigl(\bigoplus_{j=0}^dz_{\ge r-j}\bigr),
\]
where $\sigma_v$ is the invertible matrix of the basis $(l_v^jm_v^{d-j})_j$ of $S_d$; Lemma~\ref{rp:lem:linalg}(2) and Lemma~\ref{c0:lem:lambda}(5) give the length.

(3) As $K$ is infinite, there is $s_0\in\mathbb P^1(K)\smallsetminus N$. Lemma~\ref{rp:lem:finint}(2) with $S'=W$ (it holds for $N\subseteq\mathbb P^1(K)$, \S\ref{gm:sss:sat}), Definition~\ref{rp:def:interp} and Lemma~\ref{gm:lem:satfib}(1) give
\[
 \lambda(A_d(\mathfrak d))=\sum_{j=0}^d\lambda\bigl(\operatorname{ev}_{s_0}A_j(\mathfrak d)\bigr)=\sum_{j=0}^d\lambda\bigl(I(\mathfrak d;s_0)_{\ge\rho-j}\bigr)=\sum_{j=0}^d\lambda\bigl(I^\sharp(\mathfrak d;s)_{\ge\rho-j}\bigr).\qedhere
\]
\end{proof}

\begin{lemma}[Local conditions at a point]\label{kl:lem:local}
Let $y$ be a plane datum of range $R$, $x\in\Xi$, $q\ge2kR$, and for $t\in\mathsf P$ put
\[
 B_{x,t}=\bigoplus_{d<q}C^R_t\bigl(y_{\kappa(x,t)}\bigr)_d\in\mathcal D(\tau_q).
\]
\begin{enumerate}
\item $J^q_x\,C_n\bigl(\boldsymbol\ell^{\kappa(x,t)};y_{\kappa(x,t)},R\bigr)\subseteq B_{x,t}$ for all $n\in\N$ and $t\in\mathsf P$.
\item $\sum_{t\in\mathsf P}\operatorname{codim}B_{x,t}-\operatorname{codim}\bigcap_{t\in\mathsf P}B_{x,t}=\mathsf b(Y_x,kR)-\sum_{t\in\mathsf P}\mathsf b\bigl(y_{\kappa(x,t)},R\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mu=\kappa(x,t)$, $\boldsymbol\ell=\boldsymbol\ell^\mu$ and $F=\sum_mw_m\boldsymbol\ell^m$ with $w_m\in y_{\mu,\ge R-m_0}$. By \eqref{kl:eq:lt}, $(\boldsymbol\ell^m)^x=l_t^{m_0}h_m$ with $h_m=(\ell_1^{m_1}\ell_2^{m_2})^x\in K[X,Y]$; as $l_t$ is a form of degree $1$, $(\boldsymbol\ell^m)^x_d=l_t^{m_0}(h_m)_{d-m_0}$ ($=0$ for $d<m_0$). Hence the component of degree $d<q$ of $J^q_xF$ is
\[
 \sum_mw_m\,l_t^{m_0}(h_m)_{d-m_0}\in\sum_{j\le d}l_t^j\bigl(y_{\mu,\ge R-j}\bigr)^{(d-j)}=C^R_t(y_\mu)_d .
\]

(2) Let $\mathfrak d_x=(\mathsf P,\ell_x(y),R)$, with $\rho=kR$; so $Y_x=I^\sharp(\mathfrak d_x;\infty)$ and $\bigcap_tB_{x,t}=\bigoplus_{d<q}A_d(\mathfrak d_x)$. By Lemma~\ref{kl:lem:codim}(2),(3) and Lemma~\ref{kl:lem:int} (with $q\ge2R$, resp.\ $q\ge2kR$; $Y_x$ is $kR$-integral),
\[
 \operatorname{codim}B_{x,t}=\sum_{d<q}\sum_{j\le d}\bigl(1-\lambda(y_{\kappa(x,t),\ge R-j})\bigr)=q\,\mathsf a(y_{\kappa(x,t)},R)-\mathsf b(y_{\kappa(x,t)},R),
\]
\[
 \operatorname{codim}\bigcap_tB_{x,t}=\sum_{d<q}\sum_{j\le d}\bigl(1-\lambda(Y_{x,\ge kR-j})\bigr)=q\,\mathsf a(Y_x,kR)-\mathsf b(Y_x,kR).
\]
Since $|\mathsf P|=k$ and $\bar Y_x=\sum_t\bar y_{\kappa(x,t)}$ (Definition~\ref{kp:def:datum}(1)), $\mathsf a(Y_x,kR)=\sum_t\mathsf a(y_{\kappa(x,t)},R)$, and the terms with $q$ cancel.
\end{proof}

\begin{proposition}[Lower estimate]\label{kl:prop:lower}
Let $y$ be a plane datum of range $R$. For all $n\ge2kR\nu_p$,
\[
 \lambda\bigl(E_n(y)\bigr)\ge\binom{n+2}2-(n+1)\sum_{\mu\in\Lambda}\mathsf a(y_\mu,R)-p\sum_{\mu\in\Lambda}\mathsf b(y_\mu,R)+\sum_{x\in\Xi}\mathsf b(Y_x,kR).
\]
In particular the assertion of Proposition~\ref{kp:inp:lower} holds, with $n_0=2kR\nu_p$.
\end{proposition}

\begin{proof}
Put $q=2kR$. If $R=0$, every $0$-integral point is the origin ($0_{\ge a}=W$ for $a\le0$, $=0$ for $a>0$), so $\mathsf a=\mathsf b=0$ for all $y_\mu$ and $Y_x$, $C_n(\boldsymbol\ell;0,0)=W^{\Delta_n}$, and both sides equal $\binom{n+2}2$. Let $R\ge1$, so $q\ge1$ and $n\ge\nu_pq-1$, $n+1\ge2R$.

Apply Lemma~\ref{kl:lem:glue} with $\iota=\Delta_n$, $\tau=\tau_q$, $\Lambda'=\Lambda$, $\Xi'=\Xi$, $V=\mathsf P$, $\kappa'=\kappa$ (each $\kappa(x,\cdot)$ is injective, Definition~\ref{kp:def:lines}), $E_\mu=C_n(\boldsymbol\ell^\mu;y_\mu,R)$, $J_x=J^q_x$, the matrices $\Sigma_x$ of Lemma~\ref{kl:lem:onto} and $B_{x,t}$ of Lemma~\ref{kl:lem:local}, whose part (1) gives $J_xE_{\kappa(x,t)}\subseteq B_{x,t}$.

By Lemma~\ref{kl:lem:local}(2), Lemma~\ref{kl:lem:codim}(1) and $\bigcap_\mu E_\mu=E_n(y)$,
\[
 \sum_{x\in\Xi}\Bigl(\mathsf b(Y_x,kR)-\sum_{t\in\mathsf P}\mathsf b(y_{\kappa(x,t)},R)\Bigr)\le\sum_{\mu\in\Lambda}\bigl((n+1)\mathsf a(y_\mu,R)-\mathsf b(y_\mu,R)\bigr)-\operatorname{codim}E_n(y).
\]
By \eqref{kp:eq:inc} with $g(\mu)=\mathsf b(y_\mu,R)$, $\sum_x\sum_t\mathsf b(y_{\kappa(x,t)},R)=k\sum_\mu\mathsf b(y_\mu,R)$, and $k-1=p$; hence
\[
 \operatorname{codim}E_n(y)\le(n+1)\sum_\mu\mathsf a(y_\mu,R)+p\sum_\mu\mathsf b(y_\mu,R)-\sum_x\mathsf b(Y_x,kR),
\]
and $\lambda(E_n(y))=\binom{n+2}2-\operatorname{codim}E_n(y)$.
\end{proof}


\clearpage
\paperpart{Digit filtrations, ladders and partition points}\label{part:ladder}
\medskip\noindent The digit filtrations determine the points used in a ladder. The last step combines the ladders for the different intervals at one prime, as required in Proposition~\ref{iv:inp:prime}.

\section{Digit filtrations and Gaussian data on the cores}\label{dg:ss:digit}
\sectionopening{We prove that every dense filtered space with partition points carries a digit filtration (Proposition~\ref{dg:prop:digit}) from the existence of weight families (Proposition~\ref{wf:inp:exist}), and we derive the statement of Proposition~\ref{mp:inp:datum} (Proposition~\ref{dg:prop:datum}) from it, from the partition points at the primes (Proposition~\ref{dg:inp:pspace}) and from the existence of Gaussian data with the ladder identity (Proposition~\ref{gs:inp:gauss}). In \S\ref{dg:sss:sys} we realize $G_p$ in $\mathcal G$ and construct a line-hyperplane system from partition points; in \S\ref{dg:sss:meas} we prove a generation property of weight families at one vector, which gives the measurability of the points of weight $\gamma$; in \S\ref{dg:sss:exist} we construct the digit filtration; in \S\ref{gs:sss:datum} we treat the data on the cores. We use Definitions~\ref{mp:def:pspace}, \ref{mp:def:lh}, \ref{mp:def:wf}, \ref{mp:def:digit}, \ref{mp:def:datum}, Lemmas~\ref{wf:lem:trans}, \ref{wf:lem:basic}, the comparison bundles and the paired generation of \S\ref{gr:sss:rep} (Propositions~\ref{gr:prop:comp}, \ref{gr:prop:pairgen}), the factor pairs (Lemma~\ref{fb:lem:fpair}), the partition points (Lemmas~\ref{ex:lem:entropy}, \ref{ex:lem:basic}), the orthogonality of points supported on disjoint sets (Corollary~\ref{id:cor:orth}), the group $\mathcal G$ (Definition~\ref{md:def:G}, (H2) of Lemma~\ref{md:lem:hom}) and the cores (Proposition~\ref{ob:prop:core}).}

Throughout, $p$ is an odd prime, $K=\overline\F_p$, and $V$, $e_l$, $e_l^*$, $V_{<n}$, $V_{\ge n}$, $\Phi_p$, $G_p$ and $g\varphi=\varphi\circ g^{-1}$ are as in \S\ref{wf:sss:basic}; for an injection $u:\N\to\N$, $\hat u,\check u:V\to V$ are the maps of \S\ref{gr:sss:rep} ($\hat ue_n=e_{u(n)}$, $\check ue_{u(n)}=e_n$, $\check ue_k=0$ for $k\notin u(\N)$).

Write $S_n=S^{(p)}_n$, $f_n=f^{(p)}_n=(p-2,n)$, $S_d=S^{(p)}_{\mathrm{id},d}=\sum_nd_nS_n$ $(d\in V)$, $I_n=\{f_n\}$, $I(i)=\{f_n:\ n<i\}$ and $A=\{f_n:\ n\in\N\}$. The factor $f_n$ has the $p$ values $0,\dots,p-1$, identified with $\F_p$, and $S_n(\omega)=\omega_{f_n}$. For $\omega\in\Omega_0$ let $\sigma_\omega:V\to\F_p$ be the linear form with $\sigma_\omega(e_n)=S_n(\omega)$; then
\begin{equation}\label{dg:eq:sigma}
 \sigma_\omega(d)=S_d(\omega),\qquad S^{(p)}_{\iota,d}=S_{\hat\iota d},\qquad I^{(p)}_\iota(i)=\{f_{\iota(m)}:\ m<i\}\qquad(d\in V,\ \iota:\N\to\N\text{ injective}),
\end{equation}
and $\omega|_A\mapsto\sigma_\omega$ is a bijection from $\prod_{n}\Omega_{f_n}$ onto the space $V^*$ of all linear forms on $V$.

\subsection{A line-hyperplane system of partition points}\label{dg:sss:sys}
We realize $G_p$ by elements of $\mathcal G$ acting linearly on the coordinates $S_n$ (Lemma~\ref{dg:lem:act}), define the hyperplane partitions $Y_\varphi$ (Definition~\ref{dg:def:Y}) and compute their points (Lemma~\ref{dg:lem:Y}), and prove that the partition points of the $S_d$ and the points of the $Y_\varphi$ form a line-hyperplane system (Proposition~\ref{dg:prop:sys}). This realization is used in \S\ref{dg:sss:meas}.

\begin{lemma}\label{dg:lem:act}
For $g\in G_p$ let $\hat g:\Omega_0\to\Omega_0$ be given by $(\hat g\omega)_f=\omega_f$ $(f\notin A)$ and $\sigma_{\hat g\omega}=\sigma_\omega\circ g^{-1}$.
\begin{enumerate}
\item There is $n\in\N$ with $ge_l=e_l$ $(l\ge n)$ and $gV_{<n}=V_{<n}$; for every such $n$, $\hat g$ acts through $I(n)$, and $\hat g\in\mathcal G$.
\item $\widehat{gg'}=\hat g\hat g'$, $\hat 1=\mathrm{id}$, and $\hat g\cdot S_d=S_{gd}$ for $d\in V$.
\item With $g\cdot y=\hat g\cdot y$ $(g\in G_p)$, the space $\mathfrak W$ of a filtered space with partition points $(\mathfrak W,F)$ is a $G_p$-space.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose $n_0$ with $g^{\pm1}e_l=e_l$ for $l\ge n_0$, and $n\ge n_0$ with $g^{\pm1}e_l\in V_{<n}$ for $l<n_0$; then $g^{\pm1}V_{<n}\subseteq V_{<n}$, so $gV_{<n}=V_{<n}$. For such $n$,
\[
 \sigma_{\hat g\omega}(e_l)=\sigma_\omega(e_l)\quad(l\ge n),\qquad \sigma_{\hat g\omega}(e_l)=\sigma_\omega(g^{-1}e_l)\quad(l<n),
\]
and $\sigma_\omega(g^{-1}e_l)$, $l<n$, is a function of $\sigma_\omega|_{V_{<n}}$, i.e.\ of $\omega|_{I(n)}$. So $\hat g$ changes only the coordinates in $I(n)$, as a function of $\omega|_{I(n)}$. It is bijective with inverse $\widehat{g^{-1}}$, as $\omega|_A\mapsto\sigma_\omega$ is bijective. Hence $\hat g$ acts through $I(n)$ (Definition~\ref{md:def:G}).

(2) $\sigma_{\hat g\hat g'\omega}=\sigma_\omega\circ g'^{-1}\circ g^{-1}=\sigma_\omega\circ(gg')^{-1}$. As $\sigma_{\hat g^{-1}\omega}=\sigma_\omega\circ g$, \eqref{dg:eq:sigma} gives
\[
 (\hat g\cdot S_d)(\omega)=S_d(\hat g^{-1}\omega)=\sigma_\omega(gd)=S_{gd}(\omega).
\]

(3) $\mathcal G$ acts on $\mathfrak W$ by automorphisms preserving normalized length (Definition~\ref{mp:def:pspace}), and $g\mapsto\hat g$ is a homomorphism by (2).
\end{proof}

\begin{definition}\label{dg:def:Y}
For $\varphi\in\Phi_p$ let $Y_\varphi$ be the partition of $\Omega_0$ with $\omega\sim\omega'$ if and only if
\[
 \omega_f=\omega'_f\ \ (f\notin A)\qquad\text{and}\qquad \sigma_{\omega'}-\sigma_\omega\in\F_p\varphi ,
\]
and let $z_\varphi$ be the family with the values $\bot$ on $(-\infty,-1]$, $Y_\varphi$ on $(-1,0]$ and $\top$ on $(0,\infty)$.
\end{definition}

\begin{lemma}\label{dg:lem:Y}
Let $(\mathfrak W,F)$ be a filtered space with partition points and $\varphi\in\Phi_p$.
\begin{enumerate}
\item Let $\iota:\N\to\N$ be an injection, $i\in\N$ with $\varphi(e_l)=0$ $(l\ge i)$, $I=I^{(p)}_\iota(i)$ and
\[
 T=(S^{(p)}_{\iota,d})_{d\in V_{<i},\ \varphi(d)=0}.
\]
Then $i\ge1$, $\varphi\check\iota\in\Phi_p$, $Y_{\varphi\check\iota}=\pi_T\wedge\pi^I$, $z_{\varphi\check\iota}\in\mathcal P$ depends on $I$, and
\[
 F(z_{\varphi\check\iota})=\eta(T)\boxplus\theta_I .
\]
\item $Y_{c\varphi}=Y_\varphi$ $(c\in\F_p^\times)$, $Y_{e_l^*}=\pi^{I_l}$, $z_{e_l^*}=x_{I_l}$ and $F(z_{e_l^*})=\theta_{I_l}$ $(l\in\N)$.
\item $\hat gY_\varphi=Y_{g\varphi}$ and $\hat gz_\varphi=z_{g\varphi}$ for $g\in G_p$.
\item If $h\in\mathcal G$ acts through a finite set $U$ and $\varphi(e_l)=0$ for every $l$ with $f_l\in U$, then $hY_\varphi=Y_\varphi$ and $h\cdot F(z_\varphi)=F(z_\varphi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $\varphi\ne0$ vanishes on $V_{\ge i}$, $i\ge1$ and $\varphi|_{V_{<i}}\ne0$; $\varphi\check\iota\in\Phi_p$ by \S\ref{gr:sss:rep}. Let $\omega,\omega'\in\Omega_0$ and $\delta=\sigma_{\omega'}-\sigma_\omega$. By \eqref{dg:eq:sigma},
\begin{gather*}
 \omega\sim_{\pi^I}\omega'\iff\omega_f=\omega'_f\ (f\notin A)\ \text{and}\ \delta(e_k)=0\ (k\notin\iota(\{0,\dots,i-1\})),\\
 \omega\sim_{\pi_T}\omega'\iff\delta(\hat\iota d)=0\ \ (d\in V_{<i}\cap\ker\varphi).
\end{gather*}
The linear forms on $V_{<i}$ vanishing on the hyperplane $V_{<i}\cap\ker\varphi$ are the multiples of $\varphi|_{V_{<i}}$. So the two conditions on $\delta$ hold if and only if $\delta\circ\hat\iota|_{V_{<i}}=c\,\varphi|_{V_{<i}}$ for some $c\in\F_p$ and $\delta(e_k)=0$ for $k\notin\iota(\{0,\dots,i-1\})$, i.e.\ if and only if $\delta=c\,\varphi\check\iota$, since
\[
 (\varphi\check\iota)(e_{\iota(m)})=\varphi(e_m)\ \ (m\in\N),\qquad (\varphi\check\iota)(e_k)=0\ \ (k\notin\iota(\N)),\qquad \varphi(e_m)=0\ \ (m\ge i).
\]
Hence $\pi_T\wedge\pi^I=Y_{\varphi\check\iota}$. The variable $T$ depends on $I$, so $\pi_T\ge\pi_I$. Let $z=z_{\varphi\check\iota}$, with the value $\pi_T\wedge\pi^I$ on $(-1,0]$. As $(\pi_T\wedge\pi^I)\vee\pi_I=\pi_T$ and $\pi_I\wedge\pi^I=\bot$ (proof of Lemma~\ref{md:lem:points}), $z$ depends on $I$, and in the notation of \S\ref{md:sss:fdata} $z^{1,I}$ has the values $(\bot\vee\pi_I)\wedge\pi^I=\bot$ $(t\le0)$, $(\pi_T\wedge\pi^I)\vee\pi_I=\pi_T$ $(0<t\le1)$ and $\top$ $(t>1)$, i.e.\ $z^{1,I}=[\pi_T]$.

By (P5) with $\varrho=1$, Lemma~\ref{fb:lem:fpair}(1),(4) ($(\eta_I,\theta_I)$ is opposite and $F(z)$ is split by it), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4),
\[
 \eta(T)=F\bigl(z^{1,I}\bigr)=F(1_I)\boxplus F(z)=\eta_I\boxplus F(z),\qquad \eta(T)\boxplus\theta_I=\bigl(F(z)\boxplus\eta_I\bigr)\boxplus\theta_I=F(z).
\]

(2) $\F_pc\varphi=\F_p\varphi$. For $\varphi=e_l^*$: $\delta\in\F_pe_l^*$ if and only if $\delta(e_k)=0$ for $k\ne l$; with $\omega_f=\omega'_f$ $(f\notin A)$ this says that $\omega,\omega'$ agree outside $I_l$. So $Y_{e_l^*}=\pi^{I_l}$, $z_{e_l^*}=x_{I_l}$, and $F(x_{I_l})=\theta_{I_l}$ (Definition~\ref{mp:def:pspace}).

(3) Let $\omega\sim\omega'$ in $Y_\varphi$. Then $\hat g\omega,\hat g\omega'$ agree outside $A$ and
\[
 \sigma_{\hat g\omega'}-\sigma_{\hat g\omega}=(\sigma_{\omega'}-\sigma_\omega)\circ g^{-1}\in\F_p\,g\varphi.
\]
So $\hat g$ maps every class of $Y_\varphi$ into a class of $Y_{g\varphi}$, and $\widehat{g^{-1}}=\hat g^{-1}$ maps every class of $Y_{g\varphi}$ into a class of $Y_\varphi$; hence $\hat gY_\varphi=Y_{g\varphi}$. As $\hat g\bot=\bot$ and $\hat g\top=\top$, $\hat gz_\varphi=z_{g\varphi}$.

(4) Let $\omega\sim\omega'$ in $Y_\varphi$, $\delta=\sigma_{\omega'}-\sigma_\omega=c\varphi$. Then $\omega,\omega'$ agree outside $A_\varphi=\{f_l:\ \varphi(e_l)\ne0\}$, and $A_\varphi\cap U=\varnothing$. As $h$ acts through $U$, $(h\omega)|_U=h_U(\omega|_U)=h_U(\omega'|_U)=(h\omega')|_U$ (Lemma~\ref{md:lem:G}(1)), and $h\omega=\omega$, $h\omega'=\omega'$ outside $U$. Hence $h\omega,h\omega'$ agree outside $A$, and
\[
 (\sigma_{h\omega'}-\sigma_{h\omega})(e_l)=\begin{cases}0=\delta(e_l),&f_l\in U,\\ \delta(e_l),&f_l\notin U,\end{cases}
\]
so $h\omega\sim h\omega'$. The same holds for $h^{-1}$, which acts through $U$; so $hY_\varphi=Y_\varphi$, $hz_\varphi=z_\varphi$, and $h\cdot F(z_\varphi)=F(hz_\varphi)=F(z_\varphi)$ by (P1).
\end{proof}

\begin{proposition}\label{dg:prop:sys}
Let $(\mathfrak W,F)$ be a dense filtered space with partition points, with the $G_p$-action of Lemma~\ref{dg:lem:act}(3). The points
\[
 X_F(d)=\eta(S_d)\quad(0\ne d\in V),\qquad X_H(\varphi)=F(z_\varphi)\quad(\varphi\in\Phi_p)
\]
form a line-hyperplane system $X$ on $\mathfrak W$ (Definition~\ref{mp:def:lh}), and $X_F(e_l)=\eta_{I_l}$, $X_H(e_l^*)=\theta_{I_l}$ $(l\in\N)$.
\end{proposition}

\begin{proof}
\emph{(X1).} By Lemma~\ref{ex:lem:basic}(2), Lemma~\ref{dg:lem:act}(2), (P1) and Lemma~\ref{dg:lem:Y}(3),
\[
 \hat g\cdot\eta(S_d)=\eta(\hat g\cdot S_d)=\eta(S_{gd}),\qquad \hat g\cdot F(z_\varphi)=F(\hat gz_\varphi)=F(z_{g\varphi}).
\]

\emph{(X2).} For $c\in\F_p^\times$, $S_{cd}=cS_d$ is a bijective function of $S_d$, so $\pi_{S_{cd}}=\pi_{S_d}$; and $Y_{c\varphi}=Y_\varphi$ (Lemma~\ref{dg:lem:Y}(2)).

\emph{(X3).} $S_{e_l}=S_l$ is a bijective function of $\omega|_{I_l}$, so $\pi_{S_l}=\pi_{I_l}$ and $X_F(e_l)=\eta_{I_l}$; $X_H(e_l^*)=\theta_{I_l}$ by Lemma~\ref{dg:lem:Y}(2). By Lemma~\ref{fb:lem:fpair}(1), $\eta_{I_0}\boxplus\theta_{I_0}=0$: $X_F(e_0)$, $X_H(e_0^*)$ are opposite.

By (P4) of Definition~\ref{mp:def:pspace} for $x=x'=[\pi_{S_0}]$ (so $\eta(S_0)=F(x)$; $x$ is comparable with itself on a finite set $J$ on which $S_0$ depends, and $p_0^2=\langle x,x\rangle_J$, $q_0=p_0$, $r_0=0$, by Step~2 of the proof of Lemma~\ref{ex:lem:entropy}), $\operatorname{law}(\eta(S_0))$ is the law of $p_0G_1$ for a standard Gaussian $G_1$; so $\overline{X_F(e_0)}=0$.

\emph{(X4).} By Lemma~\ref{fb:lem:fpair}(1), $\eta_{I_l}$, $\theta_{I_l}$ are centred and supported on $I_l$ $(l=0,1)$, and $I_0\cap I_1=\varnothing$. By density and Corollary~\ref{id:cor:orth},
\[
 \langle\eta_{I_0},\eta_{I_1}\rangle=\langle\eta_{I_0},\theta_{I_1}\rangle=\langle\theta_{I_0},\theta_{I_1}\rangle=0 .
\]

\emph{(X5).} Let $J=I_0\cup I_1=I(2)$. If $h\in\mathcal G$ acts through $J$, then $h\cdot\omega|_J=\omega|_J\circ h^{-1}$ is a bijective function of $\omega|_J$, so $h\cdot\eta_J=\eta(h\cdot\omega|_J)=\eta_J$ (Lemma~\ref{ex:lem:basic}(2)); and $h$ maps every class of $\pi^J$ onto a class of $\pi^J$, so $hx_J=x_J$ and $h\cdot\theta_J=F(hx_J)=\theta_J$ (P1). Let $g,g'\in G_p$ fix $e_l$ $(l\ge2)$ with
\[
 ge_0=e_0+e_1,\quad ge_1=e_1,\qquad g'e_0=e_0,\quad g'e_1=e_1-e_0 ;\qquad\text{then}\quad g'e_0^*=e_0^*+e_1^*,\quad g'e_1^*=e_1^* .
\]
As $gV_{<2}=g'V_{<2}=V_{<2}$, $\hat g$ and $\hat g'$ act through $J$ (Lemma~\ref{dg:lem:act}(1)). By Lemma~\ref{fb:lem:fpair}(2),
\[
 X_F(e_0)\boxplus X_F(e_1)=\eta_J,\qquad X_H(e_0^*)\boxplus X_H(e_1^*)=\theta_J.
\]
By (X1) and Lemma~\ref{rp:lem:inner}(6),
\begin{gather*}
 X_F(e_0+e_1)\boxplus X_F(e_1)=\hat g\cdot\bigl(X_F(e_0)\boxplus X_F(e_1)\bigr)=\hat g\cdot\eta_J=\eta_J=X_F(e_0)\boxplus X_F(e_1),\\
 X_H(e_0^*+e_1^*)\boxplus X_H(e_1^*)=\hat g'\cdot\bigl(X_H(e_0^*)\boxplus X_H(e_1^*)\bigr)=\hat g'\cdot\theta_J=\theta_J=X_H(e_0^*)\boxplus X_H(e_1^*).\qedhere
\end{gather*}
\end{proof}


\subsection{Generation at one vector and measurability}\label{dg:sss:meas}
We prove that the points $X^\gamma_F(b)$ of a weight family lie in every interpolation closed set (\S\ref{gn:sss:gen}) which contains the points of weight $1$ at the vectors $cb+d$ ($c\in\F_p$, $0\ne d\in V_{\ge i}$) and at the forms vanishing on $V_{<i}$ (Lemma~\ref{dg:lem:gen}), and deduce that the points $X^\gamma_F(b)$ of a weight family on the system of Proposition~\ref{dg:prop:sys} are measurable with respect to $S_b$ (Lemma~\ref{dg:lem:meas}).

\begin{lemma}\label{dg:lem:gen}
Let $(X^\gamma,m)$ be a weight family on a line-hyperplane system $X$ on a $G_p$-space $\mathcal M$, $i\ge1$, $0\ne b\in V_{<i}$ and $\mathcal K$ an interpolation closed set of points of $\mathcal M$ such that
\begin{enumerate}
\item[(a)] $X_F(cb+d)\in\mathcal K$ for $c\in\F_p$ and $0\ne d\in V_{\ge i}$;
\item[(b)] $X_H(\varphi)\in\mathcal K$ for $\varphi\in\Phi_p$ with $\varphi(e_l)=0$ $(l<i)$.
\end{enumerate}
Then $X^\gamma_F(b)\in\mathcal K$ for every weight function $\gamma$.
\end{lemma}

\begin{proof}
\emph{Step 1: an identity.} Let $Y=X^\gamma$, a line-hyperplane system, and $\tau\in G_p$ the transposition of $e_0,e_1$; $\tau e_0^*=e_1^*$. By (X3) and (X1),
\[
 Y_F(e_1)\boxplus Y_H(e_1^*)=\tau\cdot(Y_F(e_0)\boxplus Y_H(e_0^*))=\tau\cdot0=0.
\]
By (W1) for $\gamma'=\gamma$, $Y_F(e_1)$ is split by $(Y_F(e_0),Y_H(e_0^*))$; by Lemma~\ref{gm:lem:split}(6) for the automorphism $\tau$, $Y_F(e_0)=\tau\cdot Y_F(e_1)$ is split by $(Y_F(e_1),Y_H(e_1^*))$. By (X5) and Lemma~\ref{gm:lem:split}(4),
\begin{equation}\label{dg:eq:id01}
 \bigl(Y_F(e_0+e_1)\boxplus Y_F(e_1)\bigr)\boxplus Y_H(e_1^*)=\bigl(Y_F(e_0)\boxplus Y_F(e_1)\bigr)\boxplus Y_H(e_1^*)=Y_F(e_0).
\end{equation}
Choose a basis $(b,b_2,\dots,b_i)$ of $V_{<i}$ and let $g\in G_p$ be given by $ge_0=b$, $ge_1=e_i$, $ge_k=b_k$ $(2\le k\le i)$, $ge_k=e_k$ $(k>i)$. Then $e_i^*\circ g=e_1^*$, i.e.\ $ge_1^*=e_i^*$, and $g(e_0+e_1)=b+e_i$. Applying $g$ to \eqref{dg:eq:id01}, with (X1) and Lemma~\ref{rp:lem:inner}(6),
\begin{equation}\label{dg:eq:idb}
 X^\gamma_F(b)=\bigl(X^\gamma_F(b+e_i)\boxplus X^\gamma_F(e_i)\bigr)\boxplus X^\gamma_H(e_i^*).
\end{equation}

\emph{Step 2: the three points on the right.} Let $u(n)=i+n$ $(n\in\N)$. For $c\in\F_p$ let $g_c\in G_p$ be given by $g_ce_i=cb+e_i$ and $g_ce_k=e_k$ $(k\ne i)$; $g_c^{-1}=g_{-c}$, as $b\in V_{<i}$. Let $\mathcal K_c=\{x:\ g_c\cdot x\in\mathcal K\}$; as $g_c\cdot$ is an isometry commuting with $\boxplus$, $t\cdot$ and $\mathcal I(\mathsf P,\cdot\,;s)$ (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{mp:lem:interp}(3)), $\mathcal K_c$ is interpolation closed.

Let $B'$ be the bundle of Proposition~\ref{gr:prop:comp} for the bundle $(\mathcal M,X,(X^\gamma,m),\mathrm{id}_{\mathcal M})$ over $\mathcal M$, $q=1$, $t_0=u$ and $c=1$:
\[
 B'^\gamma_F(d)=X^\gamma_F(\hat ud),\qquad B'^\gamma_H(\varphi)=X^\gamma_H(\varphi\check u)\qquad(0\ne d\in V,\ \varphi\in\Phi_p).
\]
By Lemma~\ref{wf:lem:basic}(1),
\[
 B'^1_F(d)=X_F(\hat ud),\qquad B'^1_H(\varphi)=X_H(\varphi\check u).
\]
For $0\ne d\in V$, $g_c\hat ud=cd_0b+\hat ud$ with $0\ne\hat ud\in V_{\ge i}$; for $\varphi\in\Phi_p$ and $k<i$,
\[
 (g_c(\varphi\check u))(e_k)=\varphi(\check ug_c^{-1}e_k)=\varphi(\check ue_k)=0,
\]
as $k\notin u(\N)$. By (X1), (a) and (b),
\[
 g_c\cdot B'^1_F(d)=X_F(cd_0b+\hat ud)\in\mathcal K,\qquad g_c\cdot B'^1_H(\varphi)=X_H\bigl(g_c(\varphi\check u)\bigr)\in\mathcal K .
\]
The set $\{(x,x'):\ x\in\mathcal K_c\}$ is pair interpolation closed (\S\ref{gr:sss:rep}) and contains $(B'^1_F(d),B'^1_F(d))$ and $(B'^1_H(\varphi),B'^1_H(\varphi))$. By Proposition~\ref{gr:prop:pairgen} for the pair $(B',B')$, $B'^\gamma_F(e_0)=X^\gamma_F(e_i)$ and $B'^\gamma_H(e_0^*)=X^\gamma_H(e_0^*\check u)=X^\gamma_H(e_i^*)$ lie in $\mathcal K_c$ for every $c$. By (X1) for $X^\gamma$,
\[
 X^\gamma_F(cb+e_i)=g_c\cdot X^\gamma_F(e_i)\in\mathcal K\quad(c\in\F_p),\qquad X^\gamma_H(e_i^*)\in\mathcal K_0=\mathcal K .
\]

\emph{Step 3.} By Step~2 with $c=1$ and $c=0$, \eqref{dg:eq:idb} and the closure of $\mathcal K$ under $\boxplus$, $X^\gamma_F(b)\in\mathcal K$.
\end{proof}

\begin{lemma}\label{dg:lem:meas}
Let $(\mathfrak W,F)$ be a dense filtered space with partition points, $X$ the system of Proposition~\ref{dg:prop:sys} and $(X^\gamma,m)$ a weight family on $X$. Let $0\ne b\in V$ and $h\in\mathcal G$ with $h\cdot S_b=S_b$. Then $h\cdot X^\gamma_F(b)=X^\gamma_F(b)$ for every weight function $\gamma$.
\end{lemma}

\begin{proof}
Let $h$ act through the finite set $U$, and choose $i\ge1$ with $b\in V_{<i}$ and $f_l\notin U$ for $l\ge i$. The set $\mathcal K_h=\{x:\ h\cdot x=x\}$ is interpolation closed: $h\cdot$ is an isometry commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), and $h\cdot\mathcal I(\mathsf P,u;s)=\mathcal I(\mathsf P,h\cdot u;s)$ (Lemma~\ref{mp:lem:interp}(3)). We check (a), (b) of Lemma~\ref{dg:lem:gen}.

(a) Let $c\in\F_p$ and $0\ne d\in V_{\ge i}$. $S_d$ depends on factors $f_l$ with $l\ge i$, outside $U$, and $h^{-1}$ fixes these coordinates; so
\[
 h\cdot S_d=S_d,\qquad h\cdot S_{cb+d}=c\,(h\cdot S_b)+h\cdot S_d=S_{cb+d}.
\]
By Lemma~\ref{ex:lem:basic}(2),
\[
 h\cdot X_F(cb+d)=\eta(h\cdot S_{cb+d})=X_F(cb+d).
\]

(b) Let $\varphi\in\Phi_p$ vanish on $V_{<i}$. If $f_l\in U$, then $l<i$ and $\varphi(e_l)=0$; Lemma~\ref{dg:lem:Y}(4) gives $h\cdot X_H(\varphi)=X_H(\varphi)$.

Lemma~\ref{dg:lem:gen} gives $X^\gamma_F(b)\in\mathcal K_h$.
\end{proof}


\subsection{Existence of digit filtrations}\label{dg:sss:exist}
We construct a digit filtration from a weight family on the system of Proposition~\ref{dg:prop:sys}: the points $\Gamma_\gamma(e)$ are the translates of $X^\gamma_F(e_0)$ by $\mathcal G$, and the bundles $B_\iota$ are comparison bundles.

\begin{proposition}[Digit filtrations]\label{dg:prop:digit}
Let $(\mathfrak W,F)$ be a dense filtered space with partition points over $K=\overline\F_p$, $X$ the line-hyperplane system of Proposition~\ref{dg:prop:sys} and $(X^\gamma,m)$ a weight family on $X$ (it exists by Proposition~\ref{wf:inp:exist}, $\mathfrak W$ being a $G_p$-space by Lemma~\ref{dg:lem:act}(3)). For a uniform $e:\Omega_0\to\F_p$ and a weight function $\gamma$ choose $h_e\in\mathcal G$ with $h_e\cdot S_0=e$ and put
\[
 \Gamma_\gamma(e)=h_e\cdot X^\gamma_F(e_0),\qquad m_D=m ,
\]
and for an injection $\iota:\N\to\N$ let $B_\iota$ be the bundle of Proposition~\ref{gr:prop:comp} for $B=(\mathfrak W,X,\allowbreak(X^\gamma,m),\allowbreak\mathrm{id}_{\mathfrak W})$, $q=1$, $t_0=\iota$ and $c=1$. Then $h_e$ exists, $\Gamma_\gamma(e)$ does not depend on its choice, and $D=((\Gamma_\gamma),m_D,(B_\iota))$ is a digit filtration on $\mathfrak W$ (Definition~\ref{mp:def:digit}). Moreover $\Gamma_\gamma(S_d)=X^\gamma_F(d)$ for $0\ne d\in V$.
\end{proposition}

\begin{proof}
\emph{Definition of $\Gamma$.} $S_0$ and $e$ depend on finite sets and are uniform on $\F_p$; by (H2) of Lemma~\ref{md:lem:hom}, $h_e$ exists. If $h\cdot S_0=h'\cdot S_0=e$, then $(h^{-1}h')\cdot S_0=S_0$, and Lemma~\ref{dg:lem:meas} gives $h'\cdot X^\gamma_F(e_0)=h\cdot X^\gamma_F(e_0)$. For $0\ne d\in V$ choose $g\in G_p$ with $ge_0=d$ (Lemma~\ref{wf:lem:trans}(1)); then $\hat g\cdot S_0=S_d$ (Lemma~\ref{dg:lem:act}(2)), and (X1) for $X^\gamma$ gives
\begin{equation}\label{dg:eq:GammaS}
 \Gamma_\gamma(S_d)=\hat g\cdot X^\gamma_F(e_0)=X^\gamma_F(ge_0)=X^\gamma_F(d).
\end{equation}
\emph{The bundles.} $\mathrm{id}_{\mathfrak W}$ preserves normalized length, so $B$ is a bundle over $\mathfrak W$ with $B^\gamma_F(d)=X^\gamma_F(d)$, $B^\gamma_H(\varphi)=X^\gamma_H(\varphi)$, and by Proposition~\ref{gr:prop:comp}
\[
 (B_\iota)^\gamma_F(d)=X^\gamma_F(\hat\iota d),\qquad (B_\iota)^\gamma_H(\varphi)=X^\gamma_H(\varphi\check\iota),\qquad m_{B_\iota}=m\qquad(0\ne d\in V,\ \varphi\in\Phi_p).
\]
\emph{(D1).} For $h\in\mathcal G$, $(hh_e)\cdot S_0=h\cdot e$, so
\[
 h\cdot\Gamma_\gamma(e)=(hh_e)\cdot X^\gamma_F(e_0)=\Gamma_\gamma(h\cdot e).
\]

\emph{(D2).} $m_{B_\iota}=m=m_D$.

\emph{(D3).} By \eqref{dg:eq:sigma} and \eqref{dg:eq:GammaS}, for $0\ne d\in V$ (so $\hat\iota d\ne0$),
\[
 (B_\iota)^\gamma_F(d)=X^\gamma_F(\hat\iota d)=\Gamma_\gamma(S_{\hat\iota d})=\Gamma_\gamma(S^{(p)}_{\iota,d}).
\]

\emph{(D4).} By Lemma~\ref{wf:lem:basic}(1) and Lemma~\ref{ex:lem:basic}(2),
\[
 \Gamma_1(e)=h_e\cdot X_F(e_0)=h_e\cdot\eta(S_0)=\eta(h_e\cdot S_0)=\eta(e).
\]

\emph{(D5).} Let $\varphi\in\Phi_p$ and $i\in\N$ with $\varphi(e_l)=0$ $(l\ge i)$. By Lemma~\ref{wf:lem:basic}(1) and Lemma~\ref{dg:lem:Y}(1), with $T=(S^{(p)}_{\iota,d})_{d\in V_{<i},\ \varphi(d)=0}$,
\[
 (B_\iota)^1_H(\varphi)=X_H(\varphi\check\iota)=F(z_{\varphi\check\iota})=\eta(T)\boxplus\theta_{I^{(p)}_\iota(i)} .\qedhere
\]
\end{proof}


\subsection{Gaussian data and the data on the cores}\label{gs:sss:datum}
We state the partition points at the primes as Proposition~\ref{dg:inp:pspace} and the existence of Gaussian data with the ladder identity as Proposition~\ref{gs:inp:gauss} (proved in \S\ref{gt:ss:gauss}), and prove from them, with Proposition~\ref{dg:prop:digit}, the statement of Proposition~\ref{mp:inp:datum} (Proposition~\ref{dg:prop:datum}).

Ladders are those of Definition~\ref{iv:def:ladder}, with the prime $p$ in place of $P$; $\gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}}$ and $I_{\eta,l}$ are as in \eqref{iv:eq:width}, and $U_p=(2,p/2)$.

\begin{proposition}[Reduced partition points]\label{dg:inp:pspace}
For $(P,\tau)\in\mathcal S$ with $p=P\ge7$, the pair $(\mathfrak W_P,F_P)$, with the reduced partition points $F_P$ of Definition~\ref{pp:def:FP} and the action of $\mathcal G$ of (RQ) in Proposition~\ref{c0:prop:model}, is a filtered space with partition points (Definition~\ref{mp:def:pspace}).
\end{proposition}

\begin{proof}
Proved in \S\ref{pd:sss:pspace}.
\end{proof}

\begin{proposition}[Gaussian data with the ladder identity]\label{gs:inp:gauss}
Let $p\ge7$ be a prime, $(\mathfrak W,F)$ a dense filtered space with partition points over $\overline\F_p$ and $D$ a digit filtration on it. There is a Gaussian datum $S=(Z^j_\gamma)$ on $D$ (Definition~\ref{mp:def:datum}) such that
\[
 Z^j_{\gamma_{\eta,l}}(E)=L_j(E)
\]
for all $\eta,l$ with $0<\eta<\frac14$, $2\le l$, $2l\le p$ and $I_{\eta,l}\subseteq U_p$, every ladder $(L_i,q_i)_{i\in\N}$ on $D$ with width $\eta$ and parameter $l$, every $j\in\N$ and every uniform $E:\Omega_0\to\Z/p^j\Z$.
\end{proposition}

The identity of Proposition~\ref{gs:inp:gauss} is the identity omitted from Definition~\ref{mp:def:datum} (remark after it). In \cite{AAC}, for $\gamma$ supported in $U_p$, the points $Z^j_\gamma$ are limits of the points of data attached to step functions which approximate $\gamma$ in $L^2(m_p)$ and are sums of interval weights; at the interval weights $\gamma_{\eta,l}$ these points are the ladder points, and (S6) for $\gamma,\gamma'$ is obtained from the Gram numbers of the approximants. Proposition~\ref{gs:inp:gauss} is proved in \S\ref{gt:ss:gauss}.

\begin{proposition}[Gaussian data on the cores]\label{dg:prop:datum}
For $(P,\tau)\in\mathcal S$ with $p=P\ge7$, there is a map $F_P:\mathcal P\to\mathcal P(\mathfrak W_P)$ such that $(\mathfrak W_P,F_P)$, with the action of $\mathcal G$ of (RQ) in Proposition~\ref{c0:prop:model}, is a filtered space with partition points, and on the core $(\mathfrak W'_P,F'_P)$ of Proposition~\ref{ob:prop:core} there are a digit filtration $D_P$ and a Gaussian datum $S_P$ on $D_P$.

Moreover, $F_P$ can be taken to be the reduced partition points of Definition~\ref{pp:def:FP}, and $S_P$ such that the identity of Proposition~\ref{gs:inp:gauss} holds for $D_P$.
\end{proposition}

\begin{proof}
Let $F_P$ be the reduced partition points. By Proposition~\ref{dg:inp:pspace}, $(\mathfrak W_P,F_P)$ is a filtered space with partition points. By Proposition~\ref{ob:prop:core}(3) and Corollary~\ref{ob:cor:core}, its core $(\mathfrak W'_P,F'_P)$ is a dense filtered space with partition points over $\overline\F_P$, and $P\ge7$ is odd.

Proposition~\ref{dg:prop:digit} gives a digit filtration $D_P$ on $(\mathfrak W'_P,F'_P)$, and Proposition~\ref{gs:inp:gauss} with $p=P\ge7$ gives a Gaussian datum $S_P$ on $D_P$ with the identity there.
\end{proof}

Proposition~\ref{dg:prop:datum} is the statement of Proposition~\ref{mp:inp:datum}; the digit filtration and the Gaussian datum may be taken as in Proposition~\ref{dg:prop:digit} and Proposition~\ref{gs:inp:gauss}. The Gaussian data of Proposition~\ref{pl:inp:int} and of (IP3) of Proposition~\ref{iv:inp:prime} may be chosen among those of Proposition~\ref{gs:inp:gauss}, which carry the ladder identity used in \cite{AAC} for (D-int) (Remark~\ref{pl:rem:test}).


\section{Barycentres of points}\label{bc:ss:bar}
We define the barycentres of finitely many points of a filtered space with nonnegative weights (Definition~\ref{bc:def:bar}), as the minimisers of weighted sums of squared distances (Lemma~\ref{bc:lem:min}), and we prove their rules: the pairing identities, the variance identity, the Lipschitz bound, the stability of convex sets and the passage of lower bounds for pairings (Lemma~\ref{bc:lem:rules}), the commutation with distance preserving maps (Lemma~\ref{bc:lem:iso}), and a convergence estimate for barycentres of points with a common projection (Lemma~\ref{bc:lem:avg}).

In \S\ref{bc:sss:var} we prove the inequality $\|X\|^2+d_\Xi(X,Y)^2\le\|Y\|^2$ for the barycentres $X,Y$ of points $x_i\simeq_\Xi y_i$ with $y_i$ split by an opposite pair of $\Xi$ (Lemma~\ref{bc:lem:var}), and in \S\ref{bc:sss:member} we show that barycentres of members are members and commute with $\pi_*$ (Lemma~\ref{bc:lem:member}).

We use the points of \S\ref{rp:sss:points} with Lemmas~\ref{rp:lem:metric}, \ref{rp:lem:inner}, \ref{rp:lem:densecomplete} and ($\Phi$1), ($\Phi$2) of Proposition~\ref{rp:prop:points}, the geodesic inequality of Lemma~\ref{id:lem:geod}, the closed cones and projections of Lemma~\ref{id:lem:proj}, the quadrilateral inequality of Lemma~\ref{bt:lem:quad}, the pairing estimates of Lemma~\ref{qt:lem:pair}, opposite and split points (Lemma~\ref{gm:lem:split}) and the asymptotic distance $d_\Xi$ of Lemma~\ref{ex:inp:quot}.

Throughout, $p$ is a prime, $K=\overline\F_p$, and $\mathcal M$, $\mathcal M'$ are filtered spaces over $K$ with points $\mathcal P(\mathcal M)$, $\mathcal P(\mathcal M')$; we write $\operatorname{dist}$, $\|\cdot\|$, $\langle\cdot,\cdot\rangle$, $\boxplus$ and $\vartheta\cdot$ for the structure of \S\ref{rp:sss:points} on both, and
\[
 \gamma_t(a,b)=(1-t)\cdot a\boxplus t\cdot b\qquad(a,b\ \text{points},\ 0\le t\le1).
\]

\subsection{Barycentres and their rules}\label{bc:sss:def}
Using the notation of \S\ref{id:sss:proj}, we construct the barycentres and prove their rules. A \emph{weight vector} on a nonempty finite set $\sigma$ is a family $w=(w_i)_{i\in\sigma}$ of reals with $w_i\ge0$ and $\sum_{i\in\sigma}w_i=1$. For points $x=(x_i)_{i\in\sigma}$ put
\[
 F_{w,x}(z)=\sum_{i\in\sigma}w_i\operatorname{dist}(z,x_i)^2\qquad(z\in\mathcal P(\mathcal M)).
\]
Summing Lemma~\ref{id:lem:geod} with $(z,a,b)=(x_i,a,b)$, multiplied by $w_i$, gives for points $a,b$ and $0\le t\le1$
\begin{equation}\label{bc:eq:Fgeod}
 F_{w,x}(\gamma_t(a,b))\le(1-t)F_{w,x}(a)+tF_{w,x}(b)-t(1-t)\operatorname{dist}(a,b)^2 .
\end{equation}
Since $|\operatorname{dist}(z,x_i)-\operatorname{dist}(z',x_i)|\le\operatorname{dist}(z,z')$, $F_{w,x}$ is continuous.

\begin{definition}\label{bc:def:convex}
A set $\mathcal K\subseteq\mathcal P(\mathcal M)$ is \emph{convex} if it is nonempty and closed and $\gamma_t(a,b)\in\mathcal K$ for $a,b\in\mathcal K$ and $0\le t\le1$.
\end{definition}

$\mathcal P(\mathcal M)$ is convex. A closed cone (\S\ref{id:sss:proj}) is convex, as it contains $(1-t)\cdot a$, $t\cdot b$ and their sum.

\begin{lemma}[Minimisers]\label{bc:lem:min}
Let $\mathcal K$ be convex, $w$ a weight vector on $\sigma$ and $x=(x_i)_{i\in\sigma}$ points. There is a unique $b\in\mathcal K$ with
\begin{equation}\label{bc:eq:min}
 \operatorname{dist}(z,b)^2+F_{w,x}(b)\le F_{w,x}(z)\qquad(z\in\mathcal K).
\end{equation}
\end{lemma}

\begin{proof}
Write $F=F_{w,x}$ and $m=\inf_{\mathcal K}F\ge0$. For $a,c\in\mathcal K$, $\gamma_{1/2}(a,c)\in\mathcal K$, and \eqref{bc:eq:Fgeod} gives $m\le\frac12F(a)+\frac12F(c)-\frac14\operatorname{dist}(a,c)^2$, i.e.
\[
 \operatorname{dist}(a,c)^2\le2\bigl(F(a)-m\bigr)+2\bigl(F(c)-m\bigr).
\]
Hence a sequence $(a_k)$ in $\mathcal K$ with $F(a_k)\to m$ is a Cauchy sequence; by Lemma~\ref{rp:lem:densecomplete}(2) and as $\mathcal K$ is closed, $a_k\to b\in\mathcal K$, and $F(b)=m$ by continuity. Let $z\in\mathcal K$ and $0<t\le1$. Then $\gamma_t(b,z)\in\mathcal K$, and \eqref{bc:eq:Fgeod} gives
\[
 m\le F(\gamma_t(b,z))\le(1-t)m+tF(z)-t(1-t)\operatorname{dist}(b,z)^2 ;
\]
dividing by $t$ and letting $t\to0$, $m+\operatorname{dist}(b,z)^2\le F(z)$, which is \eqref{bc:eq:min}. If $b'\in\mathcal K$ also satisfies \eqref{bc:eq:min}, then $\operatorname{dist}(b',b)^2+F(b)\le F(b')$ and $\operatorname{dist}(b,b')^2+F(b')\le F(b)$; adding, $\operatorname{dist}(b,b')=0$.
\end{proof}

\begin{definition}[Barycentres]\label{bc:def:bar}
Let $w$ be a weight vector on $\sigma$ and $x=(x_i)_{i\in\sigma}$ points. The \emph{barycentre} $\operatorname{Bar}_w(x)$ is the point $b$ of Lemma~\ref{bc:lem:min} for $\mathcal K=\mathcal P(\mathcal M)$; so
\begin{equation}\label{bc:eq:bar}
 \operatorname{dist}(z,b)^2+\sum_{i\in\sigma}w_i\operatorname{dist}(b,x_i)^2\le\sum_{i\in\sigma}w_i\operatorname{dist}(z,x_i)^2\qquad(z\in\mathcal P(\mathcal M)),
\end{equation}
and $b$ is the only point with this property. For points $u_0,u_1,\dots$ (at least $u_0,\dots,u_N$) and $N\in\N$, the \emph{equal-weight barycentre} is $\operatorname{Bar}_N(u)=\operatorname{Bar}_w((u_i)_{i\le N})$ with $w_i=\frac1{N+1}$ $(i\le N)$.
\end{definition}

If $x_i=y$ for all $i$ with $w_i>0$, then $b=y$ satisfies \eqref{bc:eq:bar}, so $\operatorname{Bar}_w(x)=y$.

\begin{lemma}[Rules]\label{bc:lem:rules}
Let $w$ be a weight vector on $\sigma$, $x=(x_i)_{i\in\sigma}$, $y=(y_i)_{i\in\sigma}$ points, $b=\operatorname{Bar}_w(x)$ and $c=\operatorname{Bar}_w(y)$.
\begin{enumerate}
\item $\sum_iw_i\langle x_i,z\rangle\le\langle b,z\rangle$ for every point $z$, and $\sum_iw_i\langle x_i,b\rangle=\|b\|^2$.
\item $\sum_iw_i\operatorname{dist}(b,x_i)^2=\sum_iw_i\|x_i\|^2-\|b\|^2$.
\item $\operatorname{dist}(b,c)\le\sum_iw_i\operatorname{dist}(x_i,y_i)$.
\item If $\mathcal K$ is convex and $x_i\in\mathcal K$ for all $i\in\sigma$, then $b\in\mathcal K$.
\item If $z$ is a point and $\kappa\in\R$ with $\kappa\le\langle x_i,z\rangle$ for all $i$, then $\kappa\le\langle b,z\rangle$. If $v_k\to v$ are points and $\kappa\le\langle v_k,z\rangle$ for all $k$, then $\kappa\le\langle v,z\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(z,x_i)^2=\|z\|^2+\|x_i\|^2-2\langle x_i,z\rangle$. With $\sum_iw_i=1$,
\begin{equation}\label{bc:eq:expand}
 F_{w,x}(z)=\|z\|^2+\sum_iw_i\|x_i\|^2-2\sum_iw_i\langle x_i,z\rangle .
\end{equation}
(1), (2) Inserting \eqref{bc:eq:expand} for $z$ and for $b$, and $\operatorname{dist}(z,b)^2=\|z\|^2+\|b\|^2-2\langle b,z\rangle$, into \eqref{bc:eq:bar} gives
\begin{equation}\label{bc:eq:key}
 \|b\|^2+\sum_iw_i\langle x_i,z\rangle\le\sum_iw_i\langle x_i,b\rangle+\langle b,z\rangle\qquad(z\in\mathcal P(\mathcal M)).
\end{equation}
For $z=0$ ($\langle y,0\rangle=0$ by Lemma~\ref{rp:lem:inner}(1)), $\|b\|^2\le\sum_iw_i\langle x_i,b\rangle$. For $z=2\cdot b$, with $\langle x_i,2\cdot b\rangle=2\langle x_i,b\rangle$ and $\langle b,2\cdot b\rangle=2\|b\|^2$ (Lemma~\ref{rp:lem:inner}(1)), $\|b\|^2+2\sum_iw_i\langle x_i,b\rangle\le\sum_iw_i\langle x_i,b\rangle+2\|b\|^2$, i.e.\ $\sum_iw_i\langle x_i,b\rangle\le\|b\|^2$.

So $\sum_iw_i\langle x_i,b\rangle=\|b\|^2$, and \eqref{bc:eq:key} becomes the first assertion of (1). Then \eqref{bc:eq:expand} for $z=b$ gives $F_{w,x}(b)=\|b\|^2+\sum_iw_i\|x_i\|^2-2\|b\|^2$, which is (2).

(3) By \eqref{bc:eq:bar} for $x$ at $z=c$ and for $y$ at $z=b$,
\[
 \begin{gathered}\operatorname{dist}(c,b)^2+\sum_iw_i\operatorname{dist}(b,x_i)^2\le\sum_iw_i\operatorname{dist}(c,x_i)^2,\\ \operatorname{dist}(b,c)^2+\sum_iw_i\operatorname{dist}(c,y_i)^2\le\sum_iw_i\operatorname{dist}(b,y_i)^2 .\end{gathered}
\]
By Lemma~\ref{id:lem:geod}, the points $m_t=\gamma_t(c,x_i)$ satisfy the hypothesis of Lemma~\ref{bt:lem:quad}(2) for $(x,x',y,y')=(b,c,x_i,y_i)$, so
\[
 \operatorname{dist}(b,y_i)^2+\operatorname{dist}(c,x_i)^2-\operatorname{dist}(b,x_i)^2-\operatorname{dist}(c,y_i)^2\le2\operatorname{dist}(b,c)\operatorname{dist}(x_i,y_i).
\]
Adding the first two inequalities and inserting the third, multiplied by $w_i\ge0$ and summed,
\[
 2\operatorname{dist}(b,c)^2\le2\operatorname{dist}(b,c)\sum_iw_i\operatorname{dist}(x_i,y_i).
\]
If $\operatorname{dist}(b,c)>0$, divide by $2\operatorname{dist}(b,c)$; otherwise $\operatorname{dist}(b,c)=0\le\sum_iw_i\operatorname{dist}(x_i,y_i)$, as $w_i\ge0$.

(4) By Lemma~\ref{bc:lem:min} for $\mathcal K$, the single point $b$ and the weight $1$, there is $q\in\mathcal K$ with $\operatorname{dist}(z,q)^2+\operatorname{dist}(q,b)^2\le\operatorname{dist}(z,b)^2$ for $z\in\mathcal K$. For $z=x_i$, multiplied by $w_i$ and summed, $F_{w,x}(q)+\operatorname{dist}(q,b)^2\le F_{w,x}(b)$. By \eqref{bc:eq:bar} at $z=q$, $\operatorname{dist}(q,b)^2+F_{w,x}(b)\le F_{w,x}(q)$. Adding, $\operatorname{dist}(q,b)=0$, so $b=q\in\mathcal K$.

(5) By (1), $\langle b,z\rangle\ge\sum_iw_i\langle x_i,z\rangle\ge\sum_iw_i\kappa=\kappa$. The function $v\mapsto\langle v,z\rangle=\frac12(\|v\|^2+\|z\|^2-\operatorname{dist}(v,z)^2)$ is continuous.
\end{proof}

\begin{lemma}[Distance preserving maps]\label{bc:lem:iso}
Let $\mathcal K\subseteq\mathcal P(\mathcal M)$ be convex and $f:\mathcal K\to\mathcal P(\mathcal M')$ a map with $\operatorname{dist}(f(a),f(a'))=\operatorname{dist}(a,a')$ for $a,a'\in\mathcal K$.
\begin{enumerate}
\item If $a,c,q$ are points with $D=\operatorname{dist}(a,c)$, $0\le t\le1$, $\operatorname{dist}(a,q)\le tD$ and $\operatorname{dist}(q,c)\le(1-t)D$, then $q=\gamma_t(a,c)$; and $\operatorname{dist}(a,\gamma_t(a,c))\le tD$, $\operatorname{dist}(\gamma_t(a,c),c)\le(1-t)D$.
\item $f(\gamma_t(a,c))=\gamma_t(f(a),f(c))$ for $a,c\in\mathcal K$ and $0\le t\le1$, and $f(\mathcal K)$ is convex.
\item $f(\operatorname{Bar}_w(x))=\operatorname{Bar}_w\bigl((f(x_i))_{i\in\sigma}\bigr)$ for every weight vector $w$ on $\sigma$ and points $x_i\in\mathcal K$ $(i\in\sigma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Lemma~\ref{id:lem:geod} with $z=a$ and $z=c$ gives
\[
 \begin{gathered}
 \operatorname{dist}(a,\gamma_t)^2\le tD^2-t(1-t)D^2=t^2D^2,\\
 \operatorname{dist}(c,\gamma_t)^2\le(1-t)D^2-t(1-t)D^2=(1-t)^2D^2,\\
 \gamma_t=\gamma_t(a,c).
 \end{gathered}
\]
With $z=q$,
\[
 \operatorname{dist}(q,\gamma_t)^2\le(1-t)t^2D^2+t(1-t)^2D^2-t(1-t)D^2=t(1-t)D^2\bigl(t+(1-t)-1\bigr)=0 .
\]
(2) Let $a,c\in\mathcal K$, $D=\operatorname{dist}(a,c)=\operatorname{dist}(f(a),f(c))$ and $q=f(\gamma_t(a,c))$; $\gamma_t(a,c)\in\mathcal K$. By (1) in $\mathcal M$, $\operatorname{dist}(f(a),q)=\operatorname{dist}(a,\gamma_t(a,c))\le tD$ and $\operatorname{dist}(q,f(c))\le(1-t)D$; by (1) in $\mathcal M'$, $q=\gamma_t(f(a),f(c))$.

So $f(\mathcal K)$ is nonempty and contains $\gamma_t$ of any two of its points. If $f(a_k)\to y'$ with $a_k\in\mathcal K$, then $(a_k)$ is a Cauchy sequence, $a_k\to a\in\mathcal K$ (Lemma~\ref{rp:lem:densecomplete}(2), $\mathcal K$ closed), and $\operatorname{dist}(f(a_k),f(a))=\operatorname{dist}(a_k,a)\to0$; so $y'=f(a)$, and $f(\mathcal K)$ is closed.

(3) Put
\[
 b=\operatorname{Bar}_w(x),\qquad c'=\operatorname{Bar}_w((f(x_i))_i),\qquad F=F_{w,x}.
\]
By Lemma~\ref{bc:lem:rules}(4), $b\in\mathcal K$, and, by (2) and Lemma~\ref{bc:lem:rules}(4) in $\mathcal M'$, $c'=f(k)$ for some $k\in\mathcal K$. By \eqref{bc:eq:bar} in $\mathcal M'$ at $z=f(b)$ and as $f$ preserves distances on $\mathcal K$, $\operatorname{dist}(b,k)^2+F(k)\le F(b)$; by \eqref{bc:eq:bar} in $\mathcal M$ at $z=k$, $\operatorname{dist}(k,b)^2+F(b)\le F(k)$. Adding, $k=b$, so $c'=f(b)$.
\end{proof}

By Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{bc:lem:iso}(3) applies with $\mathcal K=\mathcal P(\mathcal M)$ to $f=\phi_*$ for every lattice homomorphism $\phi$ into the lattice of $\mathcal M'$ with $\lambda'\circ\phi=\lambda$; in particular barycentres commute with the action of lattice automorphisms of $\mathfrak L$ preserving $\lambda$.

\begin{lemma}[Barycentres of points with a common projection]\label{bc:lem:avg}
Let $p$, $x_0,x_1,\dots$ be points and $r\ge0$ with $\|x_i\|\le r$ for all $i$. Assume that for all $N\in\N$ and $i\le N$ there is a closed cone $\mathcal K$ with $x_j\in\mathcal K$ $(j\le N,\ j\ne i)$ and $P_{\mathcal K}(x_i)=p$. Then
\[
 \operatorname{dist}\bigl(\operatorname{Bar}_N(x),p\bigr)^2\le\frac{2r^2}{N+1}\qquad(N\in\N);
\]
so $\operatorname{Bar}_N(x)\to p$.
\end{lemma}

\begin{proof}
Fix $N$, put $\beta=\operatorname{Bar}_N(x)$ and $w_j=\frac1{N+1}$ $(j\le N)$. Let $i\le N$, and let $\mathcal K$ be as in the hypothesis. By Lemma~\ref{id:lem:proj}(2), $\langle x_i,p\rangle=\|p\|^2$ and $\langle x_i,k\rangle\le\langle p,k\rangle$ for $k\in\mathcal K$. By Lemma~\ref{qt:lem:pair}, $\|p\|^2=\langle x_i,p\rangle\le\|x_i\|\,\|p\|$, so $\|p\|\le\|x_i\|\le r$; and $\operatorname{dist}(x_i,p)^2=\|x_i\|^2-\|p\|^2\le r^2$ (Lemma~\ref{rp:lem:metric}(5)).

Let $x'$ be the family $x$ with $x_i$ replaced by $p$, and $\beta'=\operatorname{Bar}_N(x')$. As $p=P_{\mathcal K}(x_i)\in\mathcal K$, Lemma~\ref{bc:lem:rules}(4) gives $\beta'\in\mathcal K$, and Lemma~\ref{bc:lem:rules}(3) gives
\[
 \operatorname{dist}(\beta,\beta')\le\frac{\operatorname{dist}(x_i,p)}{N+1}\le\frac r{N+1}.
\]
By Lemma~\ref{qt:lem:pair} (second inequality, twice) and $\langle x_i,\beta'\rangle\le\langle p,\beta'\rangle$,
\[
 \begin{aligned}\langle x_i,\beta\rangle&\le\langle x_i,\beta'\rangle+\|x_i\|\operatorname{dist}(\beta,\beta')\le\langle p,\beta'\rangle+\frac{r^2}{N+1}\\&\le\langle p,\beta\rangle+\|p\|\operatorname{dist}(\beta',\beta)+\frac{r^2}{N+1}\le\langle p,\beta\rangle+\frac{2r^2}{N+1}.\end{aligned}
\]
Averaging over $i\le N$, Lemma~\ref{bc:lem:rules}(1) gives $\|\beta\|^2=\sum_iw_i\langle x_i,\beta\rangle\le\langle p,\beta\rangle+\frac{2r^2}{N+1}$ and $\langle\beta,p\rangle\ge\sum_iw_i\langle x_i,p\rangle=\|p\|^2$. Hence
\[
 \operatorname{dist}(\beta,p)^2=\|\beta\|^2+\|p\|^2-2\langle\beta,p\rangle\le\|p\|^2-\langle\beta,p\rangle+\frac{2r^2}{N+1}\le\frac{2r^2}{N+1}.\qedhere
\]
\end{proof}


\subsection{Barycentres along an opposite pair}\label{bc:sss:var}
We prove the inequality between the barycentres of points $x_i\simeq_\Xi y_i$ (Lemma~\ref{bc:lem:var}); its part (3) is the form of Lemma~\ref{qt:lem:key} for barycentres. We use $d_\Xi$ and $\operatorname{dist}^\Xi_t$ of Lemma~\ref{ex:inp:quot}.

\begin{lemma}[Variance along $\simeq_\Xi$]\label{bc:lem:var}
Let $\Xi,\Xi'$ be opposite points of $\mathcal M$, $N\in\N$, and $x_i,y_i$ $(i\le N)$ points with $y_i$ split by $(\Xi,\Xi')$ and $x_i\simeq_\Xi y_i$. Put $X=\operatorname{Bar}_N(x)$, $Y=\operatorname{Bar}_N(y)$.
\begin{enumerate}
\item $d_\Xi(z,Y)^2+\frac1{N+1}\sum_{i\le N}\operatorname{dist}(Y,y_i)^2\le\frac1{N+1}\sum_{i\le N}d_\Xi(z,y_i)^2$ for every point $z$.
\item $\|X\|^2+d_\Xi(X,Y)^2\le\|Y\|^2$.
\item If $u$ is a point and $\kappa\in\R$ with $\langle x_i,u\rangle\ge\kappa$ for all $i\le N$, then $\kappa\le\|Y\|\,\|u\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $w_i=\frac1{N+1}$ $(i\le N)$. By Lemma~\ref{gm:lem:split}(3), the set $\mathcal Q$ of points split by $(\Xi,\Xi')$ is a closed cone; so $Y\in\mathcal Q$ (Lemma~\ref{bc:lem:rules}(4)).

(1) Let $t\ge0$. By Lemma~\ref{ex:inp:quot}(2), $f_t(v)=v\boxplus t\cdot\Xi$ satisfies $\operatorname{dist}(f_t(v),f_t(v'))=\operatorname{dist}(v,v')$ for $v,v'\in\mathcal Q$; by Lemma~\ref{bc:lem:iso}(3), $Y\boxplus t\cdot\Xi=\operatorname{Bar}_N((y_i\boxplus t\cdot\Xi)_i)$, and \eqref{bc:eq:bar} at $z\boxplus t\cdot\Xi$ gives
\[
 \operatorname{dist}^\Xi_t(z,Y)^2+\sum_iw_i\operatorname{dist}(Y,y_i)^2=\operatorname{dist}^\Xi_t(z,Y)^2+\sum_iw_i\operatorname{dist}^\Xi_t(Y,y_i)^2\le\sum_iw_i\operatorname{dist}^\Xi_t(z,y_i)^2 .
\]
By Lemma~\ref{ex:inp:quot}(1), $\operatorname{dist}^\Xi_t\to d_\Xi$ as $t\to\infty$; this gives (1).

(2) By Lemma~\ref{ex:inp:quot}(1) and $d_\Xi(x_i,y_i)=0$,
\[
 d_\Xi(X,y_i)\le d_\Xi(X,x_i)+d_\Xi(x_i,y_i)\le\operatorname{dist}(X,x_i).
\]
By Lemma~\ref{ex:inp:quot}(3), $\operatorname{law}(x_i)=\operatorname{law}(y_i)$, so $\|x_i\|=\|y_i\|$ (Lemma~\ref{rp:lem:metric}(5)). By (1) at $z=X$ and Lemma~\ref{bc:lem:rules}(2) for $x$ and for $y$,
\[
 \begin{aligned}d_\Xi(X,Y)^2&\le\sum_iw_i\operatorname{dist}(X,x_i)^2-\sum_iw_i\operatorname{dist}(Y,y_i)^2\\&=\Bigl(\sum_iw_i\|x_i\|^2-\|X\|^2\Bigr)-\Bigl(\sum_iw_i\|y_i\|^2-\|Y\|^2\Bigr)=\|Y\|^2-\|X\|^2 .\end{aligned}
\]
(3) By Lemma~\ref{bc:lem:rules}(5), Lemma~\ref{qt:lem:pair} and (2), $\kappa\le\langle X,u\rangle\le\|X\|\,\|u\|\le\|Y\|\,\|u\|$.
\end{proof}


\subsection{Barycentres of members}\label{bc:sss:member}
We show that barycentres of $(g,\beta)$-members are $(g,\beta)$-members and that $\pi_*$ commutes with barycentres of points of $\overline{\mathcal S_g}$ (Lemma~\ref{bc:lem:member}). We work in the setting of \S\ref{lc:sss:lift}, with the digit cones $\mathcal K_d(g,\beta)$, the sets $\mathcal Q_{\iota,g}$, the explicit digit points $v_\iota(g,\beta)$ and the points $V^G_d$ of Definition~\ref{l5:def:cone}, the $\mathcal Q$-linear points of Lemma~\ref{l5:lem:lin}, the members and $\mathcal S_g$ of \S\ref{l6:sss:member}, and $m_G=j\,h(\eta)$.

\begin{lemma}[Members]\label{bc:lem:member}
Let $g\in\Gamma_j$ and $N\in\N$.
\begin{enumerate}
\item $\mathcal S_g$ contains $0$ and is closed under $\boxplus$ and $t\cdot$ $(t\ge0)$; $\overline{\mathcal S_g}$ is a closed cone.
\item If $\beta:\N\to\R$ has finite support and $u_0,\dots,u_N$ are $(g,\beta)$-members, then $\operatorname{Bar}_N(u)$ is a $(g,\beta)$-member.
\item If $u_0,\dots,u_N\in\overline{\mathcal S_g}$, then $\operatorname{Bar}_N(u)\in\overline{\mathcal S_g}$ and
\[
 \pi_*\operatorname{Bar}_N(u)=\operatorname{Bar}_N((\pi_*u_i)_{i\le N}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{l6:lem:member}(1) with $c=0$, $0=0\cdot G^\uparrow(S_{g(e_0)})$ is a $(g,0)$-member. By Lemma~\ref{l6:lem:member}(2), $\mathcal S_g$ is closed under $\boxplus$. Let $u$ be a $(g,\beta)$-member and $t\ge0$.

For all large $d$, $u\in\mathcal K_d(g,\beta)$ and $\langle V^G_d,u\rangle=m_G\sum_l\beta(l)$; by Lemma~\ref{l5:lem:closed}, $t\cdot u\in\mathcal K_d(g,t\beta)$, and $\langle V^G_d,t\cdot u\rangle=t\langle V^G_d,u\rangle=m_G\sum_lt\beta(l)$ (Lemma~\ref{rp:lem:inner}(1)); so $t\cdot u$ is a $(g,t\beta)$-member.

By ($\Phi$1) and ($\Phi$2), $\boxplus$ and $t\cdot$ are continuous, so the closure $\overline{\mathcal S_g}$ contains $0$ and is closed under them.

(2) Let
\[
 B=\operatorname{Bar}_N(u),\qquad v=v_{\iota_1}(g,\beta),\qquad \mathcal Q=\mathcal Q_{\iota_1,g}.
\]
Choose $d_0$ such that for $d\ge d_0$: $g$ is a $d$-block, $\operatorname{supp}\beta\subseteq\{0,\dots,d-1\}$, and $u_i\in\mathcal K_d(g,\beta)$, $\langle V^G_d,u_i\rangle=m_G\sum_l\beta(l)$ for $i\le N$. Let $d\ge d_0$.

(K1) Let $u_i$ be supported on the finite set $I_i$ without odd factors $f_{2l+1}$, and $I=\bigcup_{i\le N}I_i$. By Lemma~\ref{id:lem:ren}(3), $u_i\in\mathcal C_{I_i}\subseteq\mathcal C_I$ and $\mathcal C_I$ is a closed cone; by Lemma~\ref{bc:lem:rules}(4), $B\in\mathcal C_I$, and $I$ contains no $f_{2l+1}$.

(K2) By Lemma~\ref{gm:lem:split}(3) and Lemma~\ref{ex:lem:fpair}(1), the points split by $(\eta_{I_{\iota_2}(d)},\theta_{I_{\iota_2}(d)})$ form a closed cone; it contains the $u_i$, hence $B$ (Lemma~\ref{bc:lem:rules}(4)).

(K3) By Lemma~\ref{l5:lem:explicit}(1), $\mathcal Q$ is a closed cone and $u_i\in\mathcal Q$ ((K1) for $u_i$); by Lemma~\ref{l5:lem:explicit}(2), $v$ is $\mathcal Q$-linear with a functional $\phi$, so $\langle z,v\rangle=\phi(z)$ $(z\in\mathcal Q)$. For $a,a'\in\mathcal Q$, also $a\boxplus v\in\mathcal Q$, and by Lemma~\ref{l5:lem:lin}(2) (with $(z,u)=(a\boxplus v,a')$, $(a',a)$ and $(v,a)$), the symmetry of $\langle\cdot,\cdot\rangle$ and Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \begin{gathered}
 \langle a\boxplus v,a'\boxplus v\rangle=\langle a',a\rangle+\phi(a')+\phi(a\boxplus v),\qquad \phi(a\boxplus v)=\langle v,a\boxplus v\rangle=\phi(a)+\|v\|^2,\\
 \|a\boxplus v\|^2=\|a\|^2+\|v\|^2+2\phi(a);
 \end{gathered}
\]
hence $\operatorname{dist}(a\boxplus v,a'\boxplus v)^2=\|a\|^2+\|a'\|^2-2\langle a,a'\rangle=\operatorname{dist}(a,a')^2$ (Lemma~\ref{rp:lem:metric}(5)). Lemma~\ref{bc:lem:iso}(3) for $\mathcal K=\mathcal Q$ and $a\mapsto a\boxplus v$ gives $B\boxplus v=\operatorname{Bar}_N((u_i\boxplus v)_i)$. A shear $\sigma$ for $d$ acts on points by a lattice automorphism preserving $\lambda$, so, by the remark after Lemma~\ref{bc:lem:iso} and by (K3) for the $u_i$,
\[
 \sigma\cdot(B\boxplus v)=\operatorname{Bar}_N\bigl((\sigma\cdot(u_i\boxplus v))_i\bigr)=\operatorname{Bar}_N((u_i\boxplus v)_i)=B\boxplus v .
\]
So $B\in\mathcal K_d(g,\beta)$.

\emph{Pairing.} By Proposition~\ref{l5:prop:upper} and Lemma~\ref{bc:lem:rules}(1),
\[
 m_G\sum_l\beta(l)\ge\langle V^G_d,B\rangle\ge\frac1{N+1}\sum_{i\le N}\langle u_i,V^G_d\rangle=m_G\sum_l\beta(l).
\] This holds for all $d\ge d_0$, so $B$ is a $(g,\beta)$-member.

(3) By (1) and Lemma~\ref{bc:lem:rules}(4), $\operatorname{Bar}_N(u)\in\overline{\mathcal S_g}$. By \eqref{l6:eq:iso} and the end of \S\ref{l5:sss:cone}, $\operatorname{dist}(\pi_*a,\pi_*a')=\operatorname{dist}(a,a')$ for $a,a'\in\overline{\mathcal S_g}$; $\pi_*$ maps points of $\mathfrak W'$ to points of the filtered space $\mathcal N$ over $K$. Lemma~\ref{bc:lem:iso}(3) for $\mathcal K=\overline{\mathcal S_g}$ and $f=\pi_*$ gives the identity.
\end{proof}


\section{The projection of a companion lift and the subtraction at the node 6}\label{pj:ss:proj}
\sectionopening{We prove the projection statement for companion lifts used in Lemma~\ref{lc:lem:K} (Proposition~\ref{pj:prop:proj}), using the identity $m_B=m_p$ of Proposition~\ref{pj:inp:datum} (proved in \S\ref{mq:sss:datum} from Proposition~\ref{mr:inp:nodes}); the projection of digit sums along a pair, Proposition~\ref{sy:inp:digit}, the removal of carries and the barycentric form are proved in \S\ref{sk:sss:seq}; we prove the lower bound for step data (Proposition~\ref{sv:prop:datum}, \S\ref{sv:sss:datum}), the orthogonality of the step datum (Lemma~\ref{pj:lem:orth}), the centring of points close to digit sums (Lemma~\ref{pj:lem:centre}), the barycentric convergence of the averaging points (Lemma~\ref{sy:lem:bavg}) and the digit sum inequality (Proposition~\ref{pj:inp:digit}, from Proposition~\ref{sy:inp:digit} and Lemma~\ref{bc:lem:var}), and we prove the subtraction at the node $6$ (Proposition~\ref{sx:inp:sub}), with the digit relation of the interpolant at the node $6$ (Proposition~\ref{sy:inp:interp}, \S\ref{sh:sss:interp}), the digit blocks of the approximants (Proposition~\ref{sy:inp:approx}, \S\ref{se:sss:blocks}), the approximants (Proposition~\ref{sq:prop:approx}, \S\ref{sq:sss:approx}), the interpolant at the node $6$ (Proposition~\ref{su:prop:interp}, \S\ref{su:sss:interp}), the measurability of the limit (Proposition~\ref{sy:inp:meas}, \S\ref{sz:sss:meas}) and the lift extracted from the limit (Proposition~\ref{sy:inp:lift}, \S\ref{sw:sss:lift}). We work in the setting of \S\ref{lc:sss:lift} and use the members and the closures $\overline{\mathcal S_g}$ of \S\ref{l6:sss:member} with \eqref{l6:eq:iso}, the points $G'(c)$, the comparison map $\pi$ with \eqref{l4:eq:pilip} and \eqref{l2:eq:pis}, the projections $P_Z=P_{\mathcal K_Z}$ onto the measurable points (\S\ref{pg:sss:proj}; $\mathcal K_Z=\operatorname{Fix}(\mathcal G_Z)$, so $P_Z$ is the projection of Definition~\ref{sc:def:ops}(5)), the averages of Lemma~\ref{pg:lem:avg}, and the operator $\mathcal K_\vartheta$ with \eqref{pj:eq:Kchoice}.}

\subsection{Two narrower statements}\label{pj:sss:inputs}
We record the identity $m_B=m_p$ used in \S\ref{pj:sss:proof} and prove the orthogonality of the step datum and the centring along $\simeq_\Xi$. For $m\ge1$, an assignment $x$ of length $j+1$ and $c\ge0$ put
\begin{equation}\label{pj:eq:um}
 u_m(x,c)=x(S_{e_m})\boxplus c\cdot\mathfrak p(S_{e_0}+S_{e_m}),\qquad w(c,\delta)=c\cdot G'(e_0)\boxplus B^\delta_F(e_0)
\end{equation}
($\delta$ a weight function, $B$ the bundle of $\mathsf O$, $e_0\in V$ in $B^\delta_F(e_0)$). For weight functions $\beta,\beta'$ write $\beta\wedge\beta'=\min(\beta,\beta')$; for $c\ge0$, $c\wedge\beta=\min(c,\beta)$.

\begin{proposition}[Step data]\label{pj:inp:datum}
In the setting of \S\ref{lc:sss:lift}, let $B$ be the bundle of $\mathsf O$. Then $m_B=m_p$.
\end{proposition}

\begin{proof}
Proved in \S\ref{mq:sss:datum}.
\end{proof}

The proof of Proposition~\ref{pj:inp:datum} (\S\ref{mq:sss:datum}) compares, for every $c>0$, the interpolation of the points $\pi_*$ of the lines of $c\cdot\mathcal EG$ along $\mathbb P^1(\F_p)$ with that of the bundle points $B^c_F$.

\begin{proposition}[Lower bound for the step datum]\label{sv:prop:datum}
In the setting of \S\ref{lc:sss:lift}, let $B$ be the bundle of $\mathsf O$, $\varrho\ge0$, $\beta:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\beta)$, $0\le c\le\varrho$ and $m\ge1$. Then
\[
 c^2m_G+\int(c\wedge\beta)^2\,dm_B\le\bigl\langle\pi_*u_m(x,c),\ w(c,c\wedge\beta)\bigr\rangle .
\]
\end{proposition}

Proposition~\ref{sv:prop:datum} is proved in \S\ref{sv:sss:datum}.

\begin{lemma}[Orthogonality of the step datum]\label{pj:lem:orth}
In the setting of \S\ref{lc:sss:lift}, let $B$ be the bundle of $\mathsf O$. Then $\langle G'(e_0),B^\gamma_F(d)\rangle=0$ for every weight function $\gamma$ and $0\ne d\in V$.
\end{lemma}

\begin{proof}
We use the notation of the step data before Lemma~\ref{l7:lem:opp} with $h=1\in\Gamma_j$ and $k=0$: $G'=G'(e_0)=\pi_*G^\uparrow(S_{e_0})$ and $n'=n'_{1,0}$. Let $n>0$ be such that $1$ is an $n$-block, and $z\in\{G',n'\}$. By Proposition~\ref{l8:prop:w1}(2) with $(h,k)=(1,0)$ (its hypothesis is Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv})), $\langle z,B^1_F(d)\rangle\ge0$ for $0\ne d\in V$.

Let $\psi\in\Phi_p$ vanish below $n$. By (O2), $B^1_H(\psi)=\pi_*H_G(\psi)$, and by the second assertion of Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}), $H_G(\psi)$ is supported on a finite set of factors disjoint from $I^{(q_j)}_{\iota_2}(n)$; Lemma~\ref{l7:lem:opp}(4) gives $\langle z,B^1_H(\psi)\rangle=0$. Corollary~\ref{l7:cor:half} for $y=z$ and $i=n$ gives
\[
 \langle G',B^\gamma_F(d)\rangle\ge0,\qquad \langle n',B^\gamma_F(d)\rangle\ge0\qquad(0\ne d\in V).
\]
By Lemma~\ref{l7:lem:opp}(2), $(G',n')$ is an opposite pair; by Proposition~\ref{l7:prop:orth}(1), $B^\gamma_F(d)$ is split by it, so Lemma~\ref{gm:lem:split}(2) gives $\langle B^\gamma_F(d),G'\rangle+\langle B^\gamma_F(d),n'\rangle=0$. Both terms are $\ge0$, hence $\langle G',B^\gamma_F(d)\rangle=0$.
\end{proof}

\begin{lemma}[Centring along $\simeq_\Xi$]\label{pj:lem:centre}
Let $(\mathfrak W',F)$ be a dense filtered space with partition points over $\overline\F_p$, $p\ge7$, $D$ a digit filtration on it, $N\ge1$, $E:\Omega_0\to\Z/p^N\Z$ uniform and depending on a finite set, $(\gamma_i)_{i<N}$ weight functions and $y$ a point with $y\simeq_{\Xi^N(E)}\Delta^N_{(\gamma_i)}(E)$. Then $y$ is centred.
\end{lemma}

\begin{proof}
By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, (PC1)--(PC3) hold, and by Proposition~\ref{ex:inp:dcone}(a) Lemma~\ref{ex:lem:digit}(3) applies. Put $\Xi=\Xi^N(E)$ and $\Delta=\Delta^N_{(\gamma_i)}(E)$. By Proposition~\ref{ex:prop:bd}(b) there is a centred point $\Xi'$ supported on a finite set such that $\Xi$ is centred, $\Xi\boxplus\Xi'=0$ and $\Delta\in\mathcal B_E$ is split by $(\Xi,\Xi')$.

Let $E$ depend on the finite set $J$. If $h\in\mathcal G$ acts through a finite set disjoint from $J$, then $h\cdot E=E$, so $h\cdot\eta(E^{[i]})=\eta(E^{[i]})$ $(i<N)$ and $h\cdot\Xi=\Xi$ (Lemma~\ref{ex:lem:basic}(2), Lemma~\ref{rp:lem:inner}(6)); so $\Xi$ is supported on $J$. Let $q$ be invariant; it is supported on $\varnothing$.

Corollary~\ref{id:cor:orth} for the centred points $\Xi$, $\Xi'$ gives $\langle q,\Xi\rangle=\langle q,\Xi'\rangle=0$, so $q$ is split by $(\Xi,\Xi')$ (Lemma~\ref{gm:lem:split}(2)). Lemma~\ref{ex:lem:quot} for $(x,x',y,y',u)=(y,y,\Delta,\Delta,q)$ and Lemma~\ref{ex:lem:digit}(3) give
\[
 \langle y,q\rangle\le\langle\Delta,q\rangle\le0 .\qedhere
\]
\end{proof}

\subsection{Members and averages}\label{pj:sss:avg}
We show that the points $u_m(x,c)$ are members and that their averages and their barycentres (Lemma~\ref{sy:lem:bavg}) converge to $(\mathcal K_cx)(S_{e_0})$, and we prove the digit sum inequality (Proposition~\ref{pj:inp:digit}) from Proposition~\ref{sy:inp:digit}. Put $E_k=S_{e_k}$ $(k\in\N)$, except in Lemma~\ref{pj:lem:avg}, Corollary~\ref{pj:cor:avg} and Lemma~\ref{sy:lem:bavg}, which are stated for every family $E_0,E_1,\dots$ as in Lemma~\ref{pj:lem:avg} (and are applied with $E_k=S_{e_k}$). The projection in \S\ref{pj:sss:proof} uses the resulting digit data.

The $S_{e_k}$ are uniform modulo $q_j$ and depend on the distinct single factors $f_{2k}$, so every finite family $(S_{e_k})_{k\in\sigma}$ is jointly uniform and $S_{e_0},S_{e_1},\dots$ are independent.

\begin{lemma}[Members]\label{pj:lem:member}
\begin{enumerate}
\item If $u$ is a $(g,\beta)$-member and $t\ge0$, then $t\cdot u$ is a $(g,t\beta)$-member. Hence every point formed from members by $\boxplus$ and $t\cdot$ $(t\ge0)$ lies in $\mathcal S_g$.
\item Let $\varrho\ge0$, $\beta:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\beta)$, $0\le c\le\varrho$ and $m\ge1$. Then $u_m(x,c)$ is a $(1,\varrho\mathbb 1_{\{m\}}+c\mathbb 1_{\{0\}})$-member.
\item Let $m\ge1$, $0\le c\le\varrho$, $\beta'=\varrho\mathbb 1_{\{m\}}+c\mathbb 1_{\{0\}}$ and $g\in\Gamma_j$ with $g(e_0)=e_0+e_m$, $g(e_k)=e_k$ $(k\ne0)$. Then $v_{\iota_1}(g,\beta')=v_{\iota_1}(1,\beta')$, and the $(g,\beta')$-members are the $(1,\beta')$-members.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For all large $d$, $u\in\mathcal K_d(g,\beta)$ and $\langle V^G_d,u\rangle=m_G\sum_l\beta(l)$. By Lemma~\ref{l5:lem:closed}, $t\cdot u\in\mathcal K_d(g,t\beta)$, and $\langle V^G_d,t\cdot u\rangle=t\langle V^G_d,u\rangle=m_G\sum_lt\beta(l)$ (Lemma~\ref{rp:lem:inner}(1)). The second assertion follows with Lemma~\ref{l6:lem:member}(2).

(2) Let $g\in\Gamma_j$ with $g(e_0)=e_0+e_m$, $g(e_k)=e_k$ $(k\ne0)$; $g$ is invertible (inverse $e_0\mapsto e_0-e_m$). $S_a$ is additive in $a$, so $S_{g(e_0)}=E_0+E_m$, $S_{g(e_m)}=E_m$. By Lemma~\ref{l6:lem:member}(1), $x(E_m)$ is a $(g,\varrho\mathbb 1_{\{m\}})$-member. The assignment $y=c\cdot\mathfrak p$ of length $j+1$ is equivariant (Lemma~\ref{ex:lem:basic}(2)).

For $(L,L')$ jointly uniform modulo $q_j$, $(L+L',L')$ and $(L,L')$ are jointly uniform and functions of each other, so $L+L'$ and $L$ are independent of $L'$, and (PC2) gives $\mathfrak p(L+L')\boxplus\mathfrak p(L')=\mathfrak p((L+L',L'))=\mathfrak p((L,L'))=\mathfrak p(L)\boxplus\mathfrak p(L')$; multiplying by $c$ (Lemma~\ref{ex:lem:basic}(1)) gives $y\preceq c\cdot\mathfrak p$; by Lemma~\ref{l5:lem:G}(1) and Lemma~\ref{rp:lem:inner}(1), $\langle y(L),G^\uparrow(L)\rangle=c\,m_G$.

Lemma~\ref{l6:lem:member}(1) shows that $y(S_{g(e_0)})=c\cdot\mathfrak p(E_0+E_m)$ is a $(g,c\mathbb 1_{\{0\}})$-member, and by Lemma~\ref{l6:lem:member}(2), $u_m(x,c)$ is a $(g,\beta')$-member, $\beta'=\varrho\mathbb 1_{\{m\}}+c\mathbb 1_{\{0\}}$; by (3) it is a $(1,\beta')$-member.

(3) $g$ is invertible (inverse $e_0\mapsto e_0-e_m$), so $g\in\Gamma_j$. By Lemma~\ref{l6:lem:member}(3) it suffices to show $v_{\iota_1}(g,\beta')=v_{\iota_1}(1,\beta')$. Put $T_k=S_{\iota_1(k)}$ and, for $h\in\{g,1\}$, $A_h=S_{\iota_1,h(e_0)}$; so
\[
 A_g=T_0+T_m,\qquad A_1=T_0,\qquad S_{\iota_1,h(e_m)}=T_m.
\]
The pairs $(A_g,T_m)$, $(A_1,T_m)$ are jointly uniform and functions of each other, so $A_h$ is independent of $T_m$ and $\mathfrak p((A_g,T_m))=\mathfrak p((A_1,T_m))$.

As $\beta'=c(\mathbb 1_{\{0\}}+\mathbb 1_{\{m\}})+(\varrho-c)\mathbb 1_{\{m\}}$ with $c,\varrho-c\ge0$, Definition~\ref{l5:def:cone}(1), Lemma~\ref{l5:lem:explicit}(2) and (PC2) give, as in the proof of Lemma~\ref{l6:lem:shear}(1),
\[
 v_{\iota_1}(h,\beta')=c\cdot\bigl(\mathfrak p(A_h)\boxplus\mathfrak p(T_m)\bigr)\boxplus(\varrho-c)\cdot\mathfrak p(T_m)=c\cdot\mathfrak p((A_h,T_m))\boxplus(\varrho-c)\cdot\mathfrak p(T_m),
\]
which does not depend on $h\in\{g,1\}$.
\end{proof}

\begin{lemma}[Averages]\label{pj:lem:avg}
Let $(\mathfrak W',F)$ be a filtered space with partition points over $\overline\F_p$, $i\ge1$, and $E_0,E_1,\dots\in\mathfrak E^{(i)}_P$ such that every finite family $(E_k)_{k\in\sigma}$ is jointly uniform. Let $z$ assign to every jointly uniform pair $(L,L')$ in $\mathfrak E^{(i)}_P$ a point $z(L,L')$ measurable with respect to $(L,L')$ with $h\cdot z(L,L')=z(h\cdot L,h\cdot L')$ $(h\in\mathcal G)$.

Then the averages $M_N$ of $u_k=z(E_0,E_{k+1})$ $(k\in\N)$ (before Lemma~\ref{pg:lem:avg}) converge to $P_{E_0}\bigl(z(E_0,E_1)\bigr)$.
\end{lemma}

\begin{proof}
Put $Q=P_{E_0}(z(E_0,E_1))$, $\mathcal K_n=\mathcal K_{Z_n}$, $Z_n=(E_0,\dots,E_n)$ $(n\ge1)$. The variables $E_0,E_1,\dots$ are independent. For $k\in\N$, $(E_0,E_1)$ and $(E_0,E_{k+1})$ are uniform on $(\Z/p^i\Z)^2$ and depend on finite sets; by (H2) of Lemma~\ref{md:lem:hom} there is $h_k\in\mathcal G$ with $h_k\cdot E_0=E_0$, $h_k\cdot E_1=E_{k+1}$.

Then $h_k\cdot u_0=u_k$, and by Lemma~\ref{pg:lem:eqv}(2), $P_{E_0}(u_k)=h_k\cdot P_{E_0}(u_0)=h_k\cdot Q=Q$ ($Q\in\mathcal K_{E_0}$); as $h_k$ is an isometry, $\operatorname{dist}(u_k,Q)=\operatorname{dist}(u_0,Q)$. We verify the hypotheses of Lemma~\ref{pg:lem:avg} for $p=Q$ and $\rho=\operatorname{dist}(u_0,Q)$.

$Q\in\mathcal K_{E_0}\subseteq\mathcal K_n$, as $E_0$ is a function of $Z_n$. For $k<n$, $u_k$ is measurable with respect to $(E_0,E_{k+1})$, a function of $Z_n$, so $u_k\in\mathcal K_n$ (Lemma~\ref{ex:lem:basic}(2)). The point $u_n$ is measurable with respect to $Z'=(E_0,E_{n+1})$, $E_0$ is a function of $Z_n$, and by the independence of $E_0,\dots,E_{n+1}$, for all values $z=(z_0,\dots,z_n)$, $(e',f)$ and $e$,
\[
 \begin{aligned}
 \Pr(Z_n=z,\,Z'=(e',f),\,E_0=e)\Pr(E_0=e)&=[z_0=e'=e]\Pr(Z_n=z)\Pr(E_{n+1}=f)\Pr(E_0=e)\\
 &=\Pr(Z_n=z,\,E_0=e)\Pr(Z'=(e',f),\,E_0=e).
 \end{aligned}
\]
By Lemma~\ref{mp:inp:pci}, $P_{\mathcal K_n}(u_n)=P_{E_0}(u_n)=Q$. Lemma~\ref{pg:lem:avg} gives $M_N\to Q$.
\end{proof}

\begin{corollary}\label{pj:cor:avg}
In the setting of Lemma~\ref{pj:lem:avg}, let $\vartheta\ge0$ and $x$ an equivariant assignment of length $i$. Then the averages of $u_k=x(E_{k+1})\boxplus\vartheta\cdot\mathfrak p(E_0+E_{k+1})$ converge to $(\mathcal K_\vartheta x)(E_0)$.
\end{corollary}

\begin{proof}
Put $z(L,L')=x(L')\boxplus\vartheta\cdot\mathfrak p(L+L')$. As $x$ and $\mathfrak p$ are equivariant (Lemma~\ref{ex:lem:basic}(2)) and each $h\in\mathcal G$ commutes with $\boxplus$ and $\vartheta\cdot$, $h\cdot z(L,L')=z(h\cdot L,h\cdot L')$; $x(L')$ and $\vartheta\cdot\mathfrak p(L+L')$ are measurable with respect to $L'$, resp.\ $L+L'$, functions of $(L,L')$, so $z(L,L')$ is measurable with respect to $(L,L')$ (Lemma~\ref{ex:lem:basic}(2)).

For every equivariant assignment $y$ of length $i$, $\vartheta\ge0$ and $L,L'\in\mathfrak E^{(i)}_P$ with $(L,L')$ jointly uniform,
\begin{equation}\label{pj:eq:Kchoice}
 (\mathcal K_\vartheta y)(L)=P_L\bigl(y(L')\boxplus\vartheta\cdot\mathfrak p(L+L')\bigr):
\end{equation}
by (H2) of Lemma~\ref{md:lem:hom} there is $h\in\mathcal G$ with $h\cdot L=L$, $h\cdot L^\sharp=L'$; by the equivariance of $y$ and $\mathfrak p$, $h\cdot(y(L^\sharp)\boxplus\vartheta\cdot\mathfrak p(L+L^\sharp))=y(L')\boxplus\vartheta\cdot\mathfrak p(L+L')$, and Lemma~\ref{ib:lem:cat}(1) for $h\in\mathcal G_L$ and Definition~\ref{sc:def:ops}(5) give \eqref{pj:eq:Kchoice} (the argument of Step~1 of the proof of Proposition~\ref{sc:prop:upK}, display \eqref{sc:eq:Kchoice}).

By \eqref{pj:eq:Kchoice} for $y=x$, $P_{E_0}(z(E_0,E_1))=(\mathcal K_\vartheta x)(E_0)$. Lemma~\ref{pj:lem:avg} applies.
\end{proof}

\begin{lemma}[Barycentric averages]\label{sy:lem:bavg}
In the setting of Lemma~\ref{pj:lem:avg}, let $u_k=z(E_0,E_{k+1})$ $(k\in\N)$ and $Q=P_{E_0}\bigl(z(E_0,E_1)\bigr)$. Then
\[
 \operatorname{dist}\bigl(\operatorname{Bar}_N(u),Q\bigr)^2\le\frac{2\|u_0\|^2}{N+1}\qquad(N\in\N);
\]
so $\operatorname{Bar}_N(u)\to Q$. In the setting of Corollary~\ref{pj:cor:avg}, the barycentres $\operatorname{Bar}_N(u)$ of $u_k=x(E_{k+1})\boxplus\vartheta\cdot\mathfrak p(E_0+E_{k+1})$ converge to $(\mathcal K_\vartheta x)(E_0)$.
\end{lemma}

\begin{proof}
We verify the hypotheses of Lemma~\ref{bc:lem:avg} for $x_k=u_k$, $p=Q$ and $r=\|u_0\|$. By the proof of Lemma~\ref{pj:lem:avg}, $u_k=h_k\cdot u_0$ with $h_k\in\mathcal G$ and $P_{E_0}(u_k)=Q$; as $h_k$ is an isometry with $h_k\cdot0=0$, $\|u_k\|=\|u_0\|=r$. Let $N\in\N$ and $i\le N$; put $Y=\bigl(E_0,(E_{k+1})_{k\le N,\,k\ne i}\bigr)$, $Z'=(E_0,E_{i+1})$ and $\mathcal K=\mathcal K_Y$, a closed cone.

For $k\le N$, $k\ne i$, $u_k$ is measurable with respect to $(E_0,E_{k+1})$, a function of $Y$, so $u_k\in\mathcal K$ (Lemma~\ref{ex:lem:basic}(2)). $E_0$ is a function of $Y$, and by the independence of $E_0,\dots,E_{N+1}$, for all values $y=(y_0,(y_{k+1})_{k\ne i})$, $(e',f)$ and $e$,
\[
 \begin{aligned}
 \Pr(Y=y,\,Z'=(e',f),\,E_0=e)\Pr(E_0=e)&=[y_0=e'=e]\Pr(Y=y)\Pr(E_{i+1}=f)\Pr(E_0=e)\\
 &=\Pr(Y=y,\,E_0=e)\Pr(Z'=(e',f),\,E_0=e).
 \end{aligned}
\]
As $u_i$ is measurable with respect to $Z'$, Lemma~\ref{mp:inp:pci} gives $P_{\mathcal K}(u_i)=P_{E_0}(u_i)=Q$. Lemma~\ref{bc:lem:avg} gives the inequality. For the last assertion take $z(L,L')=x(L')\boxplus\vartheta\cdot\mathfrak p(L+L')$; by the proof of Corollary~\ref{pj:cor:avg}, $z$ satisfies the hypotheses of Lemma~\ref{pj:lem:avg} and $Q=(\mathcal K_\vartheta x)(E_0)$.
\end{proof}

\emph{Digit sums.} For the rest of this subsection let $(\mathfrak W',F)$ be a dense filtered space with partition points over $\overline\F_p$, $p\ge7$, $D$ a digit filtration on it, $n\in\N$, and $E_0,E_1,\dots\in\mathfrak E^{(n+1)}_P$ such that every finite family $(E_k)_{k\in\sigma}$ is jointly uniform. Let $\varrho>0$, $c\ge0$, $(\beta_i)_{i\le n}$ weight functions with $\beta_i\le\varrho$, and $x$ an equivariant assignment of length $n+1$ with $x(L)\simeq_{\Xi^{n+1}(L)}\Delta^{n+1}_{(\beta_i)}(L)$ for $L\in\mathfrak E^{(n+1)}_P$. Put
\[
 \begin{gathered}u_k=x(E_{k+1})\boxplus c\cdot\mathfrak p(E_0+E_{k+1})\quad(k\in\N),\\ Q=(\mathcal K_cx)(E_0),\qquad\Delta=\Delta^{n+1}_{(c\wedge\beta_i)}(E_0),\qquad\Xi=\Xi^{n+1}(E_0).\end{gathered}
\]

For a jointly uniform pair $(L,L')$ in $\mathfrak E^{(n+1)}_P$ the digits $\delta_i(L),\delta_i(L')$ $(i\le n)$ are jointly uniform (bijective image of $(L,L')$, proof of Lemma~\ref{ex:lem:digit}(2)), so $\delta_i(L)+\delta_i(L')$ is uniform on $\F_p$ (Lemma~\ref{ex:lem:prob}(2)), and we put
\begin{equation}\label{sk:eq:yu}
 y(L,L')=\Delta^{n+1}_{(\beta_i)}(L')\boxplus\mathop{\boxplus}_{i\le n}\Gamma_c\bigl(\delta_i(L)+\delta_i(L')\bigr),\qquad u(L,L')=x(L')\boxplus c\cdot\mathfrak p(L+L'),
\end{equation}
the inner iterated sum in increasing order of $i$. So $u_k=u(E_0,E_{k+1})$.

\begin{proposition}[Projection of digit sums along a pair]\label{sy:inp:digit}
In the setting above, $P_L\bigl(y(L,L')\bigr)=\Delta^{n+1}_{(c\wedge\beta_i)}(L)$ for every jointly uniform pair $(L,L')$ in $\mathfrak E^{(n+1)}_P$.
\end{proposition}

Proposition~\ref{sy:inp:digit} is proved in \S\ref{sk:sss:seq}, from the sign invariance and the domination of digit points (Lemma~\ref{sk:lem:gam}) and an opposite of the point $a(U')$, $U'$ the digit vector of $L'$, built from the partition point of the digit vectors $(U,U')$ of $(L,L')$ (Lemma~\ref{ex:lem:boxY}); the digit relation between $u(L,L')$ and $y(L,L')$ is Lemma~\ref{sk:lem:carry}, and the barycentric form used below is Lemma~\ref{sk:lem:seq}.

\begin{proposition}[Digit sums]\label{pj:inp:digit}
In the setting above,
\[
 \|Q\|^2+d_\Xi(Q,\Delta)^2\le\|\Delta\|^2 .
\]
\end{proposition}

\begin{proof}
Let $y_k=y(E_0,E_{k+1})$ $(k\in\N)$, $X_N=\operatorname{Bar}_N(u)$ and $Y_N=\operatorname{Bar}_N(y)$. By Lemma~\ref{sy:lem:bavg} (for the equivariant assignment $x$ and $\vartheta=c$), $X_N\to Q$, and $Y_N\to\Delta$ by Lemma~\ref{sk:lem:seq}(1). Let $N\in\N$ and $\Xi_N,\Xi'_N$ as in Lemma~\ref{sk:lem:seq}(2). Lemma~\ref{bc:lem:var}(2) for $(\Xi_N,\Xi'_N)$ and $(u_k,y_k)_{k\le N}$ gives
\[
 \|X_N\|^2+d_{\Xi_N}(X_N,Y_N)^2\le\|Y_N\|^2 .
\]
By Lemma~\ref{sk:lem:seq}(2) and Lemma~\ref{ex:inp:quot}(1),
\[
 d_\Xi(Q,\Delta)\le d_{\Xi_N}(Q,\Delta)\le\operatorname{dist}(Q,X_N)+d_{\Xi_N}(X_N,Y_N)+\operatorname{dist}(Y_N,\Delta),
\]
so $a_N=\max\bigl(d_\Xi(Q,\Delta)-\operatorname{dist}(Q,X_N)-\operatorname{dist}(Y_N,\Delta),0\bigr)\le d_{\Xi_N}(X_N,Y_N)$ and $\|X_N\|^2+a_N^2\le\|Y_N\|^2$. As $N\to\infty$, $\|X_N\|\to\|Q\|$, $\|Y_N\|\to\|\Delta\|$ and $a_N\to d_\Xi(Q,\Delta)$; this gives the assertion.
\end{proof}

\subsection{The projection of a lift}\label{pj:sss:proof}
We prove that $\mathcal K_c$ maps a lift whose weight is supported in $I_{\eta,l}$ and bounded by its coefficient to a lift with coefficient $c$ and weight $c\wedge\beta$ (Lemma~\ref{pj:lem:cut}), and deduce Proposition~\ref{pj:prop:proj}. We use the estimate for cuts in \S\ref{sw:sss:lift}.

\begin{lemma}[Projection of a lift]\label{pj:lem:cut}
In the setting of \S\ref{lc:sss:lift}, let $\varrho\ge0$, $\beta:\R\to\R_{\ge0}$ with $\beta\le\varrho$ and $\beta(\mu)=0$ for $\mu\notin I_{\eta,l}$, $x\in\operatorname{Lift}(\varrho,\beta)$, and $0<c\le\varrho$. Then $\mathcal K_cx\in\operatorname{Lift}(c,c\wedge\beta)$.
\end{lemma}

\begin{proof}
Put
\[
 \begin{gathered}
 \delta=c\wedge\beta,\qquad K=\mathcal K_cx,\qquad Q=K(E_0),\qquad w=w(c,\delta),\\
 \Xi=\Xi^{j+1}(E_0),\qquad \mathbb 1=\gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}}.
 \end{gathered}
\]
By (F1), $x$ is equivariant and $\beta$ is a weight function; so is $\delta$.

\emph{Step 1: weights.} As $\beta(1-\mathbb 1)=0$ and $\beta\mathbb 1=\beta$, the weights of (F5) for $(\varrho,\beta)$ and for $(c,\delta)$ ($\delta$ also vanishes off $I_{\eta,l}$) are
\[
 \beta_i=\varrho\mathbb 1\,[i<j]+\beta\,[i=j],\qquad \gamma_i=c\mathbb 1\,[i<j]+\delta\,[i=j]=c\wedge\beta_i\qquad(i\le j),
\]
the last identity pointwise on $\R$, as $c\le\varrho$. Moreover $\beta_i\le\varrho$. Put $\Delta=\Delta^{j+1}_{(\gamma_i)}(E_0)$.

\emph{Step 2: norms.} $I_{\eta,l}\subseteq[1,p)$ by \eqref{lc:eq:adm}, so $\kappa(\mathbb 1,\mathbb 1)=m_p(I_{\eta,l})=h(\eta)$. By Lemma~\ref{ex:lem:digit}(3) (Proposition~\ref{ex:inp:dcone}(a) holds, $p\ge7$),
\begin{equation}\label{pj:eq:D}
 \|\Delta\|^2=\sum_{i\le j}\kappa(\gamma_i,\gamma_i)=c^2j\,h(\eta)+\int\delta^2\,dm_p=c^2m_G+\int\delta^2\,dm_p .
\end{equation}
By \eqref{l4:eq:pilip} and Lemma~\ref{l2:lem:basic}(2), $\|G'(e_0)\|^2=\|G^\uparrow(E_0)\|^2=m_G$; by (W3) and as $\phi_*$ preserves pairings (proof of Lemma~\ref{ex:lem:digit}(1)), $\|B^\delta_F(e_0)\|^2=\int\delta^2\,dm_B$. With Lemma~\ref{l4:lem:plane}(2) for $(a,b)=(G'(e_0),B^\delta_F(e_0))$, $(\alpha,\beta,\alpha',\beta')=(c,1,c,1)$, and Proposition~\ref{pj:inp:datum}, Lemma~\ref{pj:lem:orth},
\begin{equation}\label{pj:eq:w}
 \|w\|^2=c^2\|G'(e_0)\|^2+\|B^\delta_F(e_0)\|^2+2c\,\langle G'(e_0),B^\delta_F(e_0)\rangle=c^2m_G+\int\delta^2\,dm_B=\|\Delta\|^2 .
\end{equation}

\emph{Step 3: upper bound.} By (F5) for $x$ and Step~1, $x(L)\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_{(\beta_i)}(L)$ for $L\in\mathfrak E^{(j+1)}_P$. Proposition~\ref{pj:inp:digit} with $n=j$ and the sequence $E_k=S_{e_k}$ ($\varrho\ge c>0$) and Step~1 give
\begin{equation}\label{pj:eq:up}
 \|Q\|^2+d_\Xi(Q,\Delta)^2\le\|\Delta\|^2 .
\end{equation}

\emph{Step 4: lower bound.} Let $u_k=u_{k+1}(x,c)$ and $M_N$ their averages; by Corollary~\ref{pj:cor:avg} for $E_k=S_{e_k}$, $M_N\to Q$. By Lemma~\ref{pj:lem:member}, $u_k\in\mathcal S_1$, $M_N\in\mathcal S_1$, and $Q\in\overline{\mathcal S_1}$. By \eqref{l6:eq:iso} and \eqref{l2:eq:pis},
\[
 \pi_*M_1=\pi_*u_0,\qquad \pi_*M_{n+1}=\frac n{n+1}\cdot\pi_*M_n\boxplus\frac1{n+1}\cdot\pi_*u_n.
\]
By Proposition~\ref{sv:prop:datum} and \eqref{pj:eq:w}, $\langle\pi_*u_k,w\rangle\ge\|w\|^2$ for all $k$; by Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \langle\pi_*M_{n+1},w\rangle\ge\tfrac n{n+1}\langle\pi_*M_n,w\rangle+\tfrac1{n+1}\langle\pi_*u_n,w\rangle\ge\|w\|^2
\]
by induction on $n$. By \eqref{l4:eq:pilip}, $\pi_*M_N\to\pi_*Q$, and $\langle\cdot,w\rangle=\frac12(\|\cdot\|^2+\|w\|^2-\operatorname{dist}(\cdot,w)^2)$ is continuous; hence $\langle\pi_*Q,w\rangle\ge\|w\|^2$.

\emph{Step 5: (F4) and (F5) at $E_0$.} By \eqref{l4:eq:pilip}, \eqref{pj:eq:up} and \eqref{pj:eq:w},
\[
 \|\pi_*Q\|=\|Q\|\le\|\Delta\|=\|w\|,
\]
and by Lemma~\ref{rp:lem:metric}(5) and Step~4,
\[
 \operatorname{dist}(\pi_*Q,w)^2=\|\pi_*Q\|^2+\|w\|^2-2\langle\pi_*Q,w\rangle\le2\|w\|^2-2\|w\|^2=0 .
\]
So
\[
 \pi_*Q=w=c\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^\delta_F(e_0),
\]
which is (F4) for $(c,\delta)$. Then
\[
 \|Q\|=\|\pi_*Q\|=\|w\|=\|\Delta\|,
\]
and \eqref{pj:eq:up} gives $d_\Xi(Q,\Delta)=0$, i.e.\ $Q\simeq_\Xi\Delta$.

\emph{Step 6: transport.} $K$ is equivariant: for $h\in\mathcal G$ and $L\in\mathfrak E^{(j+1)}_P$, $(h\cdot L,h\cdot L^\sharp)$ is jointly uniform, and by Lemma~\ref{pg:lem:eqv}(2), the equivariance of $x$, $\mathfrak p$ and \eqref{pj:eq:Kchoice},
\[
 h\cdot K(L)=P_{h\cdot L}\bigl(x(h\cdot L^\sharp)\boxplus c\cdot\mathfrak p(h\cdot L+h\cdot L^\sharp)\bigr)=K(h\cdot L).
\]
Let $L\in\mathfrak E^{(j+1)}_P$. By (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot E_0=L$. Then $\delta_i(L)=\sigma\cdot\delta_i(E_0)$ and $L^{[i]}=\sigma\cdot E_0^{[i]}$, so by (D1) and Lemma~\ref{ex:lem:basic}(2), $\sigma\cdot\Delta=\Delta^{j+1}_{(\gamma_i)}(L)$ and $\sigma\cdot\Xi=\Xi^{j+1}(L)$; $\sigma$ is an isometry commuting with $\boxplus$ and $t\cdot$, so $d_{\sigma\cdot\Xi}(\sigma\cdot y,\sigma\cdot y')=d_\Xi(y,y')$, and Step~5 gives $K(L)=\sigma\cdot Q\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_{(\gamma_i)}(L)$. This is (F5) for $(c,\delta)$.

\emph{Step 7: (F1)--(F3).} (F1): $\delta$ is a weight function, $K$ is equivariant (Step~6), and $K(L)$ is centred by (F5) and Lemma~\ref{pj:lem:centre} (with $N=j+1$). (F2): Lemma~\ref{s4:lem:Kp}. (F3): $G^\uparrow(E_0)$ is a $(1,\mathbb 1_{\{0\}})$-member (Lemma~\ref{l6:lem:member}(1)) and $Q\in\overline{\mathcal S_1}$; by \eqref{l6:eq:iso}, Step~5, Lemma~\ref{l4:lem:plane}(2) for $(a,b)=(G'(e_0),B^\delta_F(e_0))$, $(\alpha,\beta,\alpha',\beta')=(c,1,1,0)$ ($1\cdot a\boxplus0\cdot b=a$), and Lemma~\ref{pj:lem:orth},
\[
 \langle Q,G^\uparrow(E_0)\rangle=\langle w,G'(e_0)\rangle=c\|G'(e_0)\|^2+\langle G'(e_0),B^\delta_F(e_0)\rangle=c\,m_G .
\]
For $L=\sigma\cdot E_0$ as in Step~6, $K(L)=\sigma\cdot Q$ and $G^\uparrow(L)=\sigma\cdot G^\uparrow(E_0)$ (Lemma~\ref{l5:lem:G}(1)); $\sigma$ preserves pairings, so $\langle K(L),G^\uparrow(L)\rangle=c\,j\,h(\eta)$. Hence $K\in\operatorname{Lift}(c,\delta)$.
\end{proof}

\begin{proposition}[Projection of a companion lift]\label{pj:prop:proj}
In the setting of \S\ref{lc:sss:lift}, if $q\in\operatorname{Lift}(l(1+\frac\eta2),\tau_{\eta,l})$ and $\rho\ge1$, then $\mathcal K_l(\rho\cdot q)\in\operatorname{Lift}\bigl(l,\min(l,\rho\tau_{\eta,l})\bigr)$.
\end{proposition}

\begin{proof}
Put $R=l(1+\frac\eta2)$. By Lemma~\ref{l2:lem:basic}(1), $x=\rho\cdot q\in\operatorname{Lift}(\rho R,\rho\tau_{\eta,l})$. By Remark~\ref{fr:rem:step}, $\tau_{\eta,l}$ vanishes outside $I_{\eta,l}$ and $\tau_{\eta,l}\le\frac12\eta l\le R$, so $\beta=\rho\tau_{\eta,l}\le\rho R$. By \eqref{lc:eq:adm}, $0<2\le l\le R\le\rho R$.

Lemma~\ref{pj:lem:cut} with $(\varrho,\beta,c)=(\rho R,\rho\tau_{\eta,l},l)$ gives $\mathcal K_l(\rho\cdot q)\in\operatorname{Lift}(l,l\wedge\rho\tau_{\eta,l})$.
\end{proof}

\subsection{Subtraction at the node 6}\label{sx:sss:sub}
We prove the subtraction at the node $6$ used in \S\ref{sc:sss:succ} (Proposition~\ref{sx:inp:sub}) with the digit relation of the interpolant at the node $6$ (Proposition~\ref{sy:inp:interp}, proved in \S\ref{sh:sss:interp}; its other properties are Proposition~\ref{su:prop:interp}, proved in \S\ref{su:sss:interp}) and the digit blocks of its approximants (Proposition~\ref{sy:inp:approx}, proved in \S\ref{se:sss:blocks}, from which the barycentric bound, Proposition~\ref{sj:prop:approx}, is proved in \S\ref{sj:sss:bar}; their other properties are Proposition~\ref{sq:prop:approx}, proved in \S\ref{sq:sss:approx}); the measurability of the limit (Proposition~\ref{sy:inp:meas}) is proved in \S\ref{sz:sss:meas}, and the lift extracted from the limit (Proposition~\ref{sy:inp:lift}) in \S\ref{sw:sss:lift}.

We construct the limit of the barycentres of the approximants and identify it with the projection after a factor point (Lemma~\ref{sy:lem:limit}). We use the lines $\mathcal X_{x,\varrho}$ of \eqref{lc:eq:line}, the interpolation $\mathcal I$ of Proposition~\ref{rp:prop:interp}, $L_\theta$ and $\mathcal J_\theta$ of Definition~\ref{sc:def:ops}(1),(2) with $(\nu_0,\nu_1,\nu_2)=(0,2,3)$ (they use only the factor points $\theta_I$ of the space), the barycentres of Definition~\ref{bc:def:bar} with Lemmas~\ref{bc:lem:rules}, \ref{bc:lem:iso} and~\ref{bc:lem:member}, the members and \eqref{l6:eq:iso}, the asymptotic distance $d_\Xi$ (\S\ref{fr:sss:step}), and the digit sums of (F5): for $\varrho\ge0$, a weight function $\beta$ and $L\in\mathfrak E^{(j+1)}_P$,
\[
 \Delta_{\varrho,\beta}(L)=\Delta^{j+1}_{(\gamma_i)}(L),\qquad \gamma_i=\varrho\,\gamma_{\eta,l}\,[i<j]+\beta(1-\gamma_{\eta,l})\,[i=0]+\beta\,\gamma_{\eta,l}\,[i=j]\quad(i\le j).
\]

\emph{Setting.} We work in the setting of \S\ref{lc:sss:lift}. Let $\eta',l'$ satisfy \eqref{lc:eq:adm} in place of $\eta,l$, and
\[
 R'=l'\Bigl(1+\frac{\eta'}2\Bigr),\qquad\theta'=l'\Bigl(2-\frac{\eta'}2\Bigr),\qquad\tau'=\tau_{\eta',l'},\qquad 3l'-\theta'=R' .
\]
Put $T_k=S_{e_k}$ $(k\in\N)$ and let $F_k$ be the finite set of factors on which $T_k$ depends; the sets $F_k$ are pairwise disjoint (\S\ref{pj:sss:avg}). Put $F=F_0\cup F_1$, $I_i=F\cup F_{2i+2}\cup F_{2i+3}$ $(i\in\N)$ and $\Xi=\Xi^{j+1}(T_0)\boxplus\Xi^{j+1}(T_1)$. As $p\ge7$, $2$ and $4$ are units of $R_j=\Z/q_j\Z$; let $g\in\Gamma_j$ with
\begin{equation}\label{sy:eq:g}
 g(e_0)=2^{-1}(3e_1-e_0),\qquad g(e_1)=4^{-1}(e_0-e_1),\qquad g(e_k)=e_k\ (k\ge2);
\end{equation}
on $R_je_0+R_je_1$ its matrix has determinant $\frac18-\frac38=-\frac14\in R_j^\times$, so $g$ is invertible, and
\[
 g(e_0)+6g(e_1)=e_0,\qquad g(e_0)+2g(e_1)=e_1 .
\]
Put $A_a=S_{g(e_a)}$ $(a=0,1)$. As $S_c$ is additive in $c$, $T_0=A_0+6A_1$ and $T_1=A_0+2A_1$; $(A_0,A_1)$ is jointly uniform and $(T_0,T_1)$, $(A_0,A_1)$ are functions of each other. For a Borel set $S\subseteq\R$ and $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ put
\[
 u=u_{S,x}=\mathcal I\bigl(\{\bar0,\bar2,\bar3\},\mathcal X_{x,l'}(A_0,A_1;\cdot);\bar6\bigr),
\]
and for weight functions $P,Q$ and $i\in\N$
\[
 n_i=\mathfrak p\bigl((T_0+T_{2i+2},T_1+T_{2i+3})\bigr)\boxplus\theta_{I_i},\qquad z_i=u\boxplus\theta'\cdot n_i,\qquad Z_{m,N}=\operatorname{Bar}_N\bigl((z_{m+k})_{k\in\N}\bigr),
\]
\[
 \zeta=\Delta_{R',\mathbb 1_S\tau'}(T_0)\boxplus\Delta_{R',0}(T_1),\qquad Z=R'\cdot\bigl(G'(e_0)\boxplus G'(e_1)\bigr)\boxplus B^{\mathbb 1_S\tau'}_F(e_0),
\]
with $B$ the bundle of $\mathsf O$ and $e_0,e_1\in V$ in the bundle points. For a point $\Phi$ of $\mathfrak W'$ consider the conditions
\begin{enumerate}
\item[($\Phi$a)] $\Phi$ lies in the closure of the set of $(1,R'\mathbb 1_{\{0,1\}})$-members;
\item[($\Phi$b)] $\pi_*\Phi=Z$;
\item[($\Phi$c)] $\Phi$ is supported on $F$;
\item[($\Phi$d)] $\Phi\simeq_\Xi\zeta$.
\end{enumerate}

\emph{The weights at the node $6$.} Put $N_6=\{\bar0,\bar2,\bar3\}\subseteq\F_p\subseteq\mathsf P$; as $p\ge7$, the residues $\bar0,\bar2,\bar3,\bar4,\bar6$ are distinct. With $c_N$, $b_{N,s,t}$ of \S\ref{wl:sss:general} put
\begin{equation}\label{su:eq:PQ}
 P(\mu)=\mu\Bigl(c_{N_6}\bigl(\tfrac{l'}\mu\bigr)+b_{N_6,\bar6,\bar6}\bigl(\tfrac{l'}\mu\bigr)\Bigr),\qquad Q(\mu)=\mu\Bigl(c_{N_6}\bigl(\tfrac{l'}\mu\bigr)+b_{N_6,\bar6,\bar2}\bigl(\tfrac{l'}\mu\bigr)\Bigr)\qquad(\mu>0),
\end{equation}
and $P(\mu)=Q(\mu)=0$ for $\mu\le0$; so $P=\lambda^0_{N_6}+\lambda^{\bar6}_{N_6,\bar6}$ and $Q=\lambda^0_{N_6}+\lambda^{\bar2}_{N_6,\bar6}$ for the constant weight function $\lambda=l'$.

\begin{proposition}[Interpolant at the node 6]\label{su:prop:interp}
In the setting above, $P$ and $Q$ are weight functions, $P+Q=3l'$ on $(0,\infty)$, and
\[
 Q(\mu)\le\theta',\qquad \max\bigl(P(\mu)-\theta',0\bigr)=\tau'(\mu)\qquad(\mu\in[1,p)).
\]
For every Borel set $S\subseteq\R$ and $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ the point $u=u_{S,x}$ satisfies:
\begin{enumerate}
\item[(U1)] $u$ is measurable with respect to $(T_0,T_1)$;
\item[(U2)] $u$ is a $(1,3l'\mathbb 1_{\{0,1\}})$-member;
\item[(U3)] $\pi_*u=3l'\cdot\bigl(G'(e_0)\boxplus G'(e_1)\bigr)\boxplus\bigl(B^{\mathbb 1_SP}_F(e_0)\boxplus B^{\mathbb 1_SQ}_F(e_1)\bigr)$;
\item[(U5)] there is $\sigma\in\mathcal G$ with $\sigma\cdot T_0=T_0+T_2$, $\sigma\cdot T_1=T_1+T_2$, $\sigma\cdot T_2=T_2$ and $\sigma\cdot\bigl(3l'\cdot\mathfrak p(T_2)\boxplus u\bigr)=3l'\cdot\mathfrak p(T_2)\boxplus u$.
\end{enumerate}
\end{proposition}

Proposition~\ref{su:prop:interp} is proved in \S\ref{su:sss:interp}, from the total weight and the barycentre map at the three nodes $N_6$ (Lemma~\ref{su:lem:three}) and the interpolation of lines of lifts at the standard pair (\eqref{lt1:eq:X}).

\begin{proposition}[Digit relation of the interpolant at the node 6]\label{sy:inp:interp}
In the setting above, let $P,Q$ be the weight functions \eqref{su:eq:PQ}. For every Borel set $S\subseteq\R$ and $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ the point $u=u_{S,x}$ satisfies
\begin{enumerate}
\item[(U4)] $u\simeq_\Xi\Delta_{3l',\mathbb 1_SP}(T_0)\boxplus\Delta_{3l',\mathbb 1_SQ}(T_1)$.
\end{enumerate}
\end{proposition}

Proposition~\ref{sy:inp:interp} is proved in \S\ref{sh:sss:interp}, from the norm identity (U3) with $m_B=m_p$ (Proposition~\ref{pj:inp:datum}), the case of equality in the digit bound along the node set $N_6$ (Proposition~\ref{mt:prop:attain}(2)) and the removal of carries (Lemma~\ref{sj:lem:carry}(2)) for the matrix $\bigl(\begin{smallmatrix}1&6\\1&2\end{smallmatrix}\bigr)$.

\begin{proposition}[Approximants]\label{sq:prop:approx}
In the setting above, let $P,Q$ be the weight functions \eqref{su:eq:PQ}, $S\subseteq\R$ a Borel set, $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ and $u=u_{S,x}$. Then for all $i\in\N$:
\begin{enumerate}
\item $z_i$ is a $(1,R'\mathbb 1_{\{0,1\}})$-member;
\item $P_{(T_0,T_1)}z_i=L_{\theta'}(u)$;
\item $\langle\pi_*z_i,Z\rangle\ge\|Z\|^2$, and $\|Z\|=\|\zeta\|$.
\end{enumerate}
\end{proposition}

Proposition~\ref{sq:prop:approx} is proved in \S\ref{sq:sss:approx}, from the representation of $n_i$ as a moved factor point (Lemma~\ref{sq:lem:n}), the pairings of $\pi_*\theta_F$ (Lemma~\ref{sq:lem:pair}), Proposition~\ref{su:prop:interp} and $m_B=m_p$ (Proposition~\ref{pj:inp:datum}).

\begin{proposition}[Digit blocks of the approximants]\label{sy:inp:approx}
In the setting above, let $P,Q$ be the weight functions \eqref{su:eq:PQ}, $S\subseteq\R$ a Borel set, $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ and $u=u_{S,x}$, and assume that $u$ satisfies (U4) of Proposition~\ref{sy:inp:interp}. Then there is $C\ge0$ such that for all $m,N\in\N$ there are opposite points $\widehat\Xi,\widehat\Xi'$ and opposite pairs $(N_k,P_k)$ $(k\le N)$ with:
\begin{enumerate}
\item[(a)] $d_{\widehat\Xi}(v,\zeta)=d_\Xi(v,\zeta)$ for every point $v$ supported on $F$;
\item[(b)] the points $b_k=\zeta\boxplus N_k$ are split by $(\widehat\Xi,\widehat\Xi')$, and $z_{m+k}\simeq_{\widehat\Xi}b_k$ $(k\le N)$;
\item[(c)] $\zeta$ and $N_l$ are split by $(N_k,P_k)$, $\langle\zeta,N_k\rangle=0$, $\langle N_k,N_l\rangle=0$ for $k\ne l$, and $\|N_k\|^2=C$ $(k,l\le N)$.
\end{enumerate}
\end{proposition}

Proposition~\ref{sy:inp:approx} is proved in \S\ref{se:sss:blocks}: $\widehat\Xi$ is the sum of the points $\Xi^{j+1}$ of $T_0,T_1$ and of the fresh variables $T_{2i+2},T_{2i+3}$ $(m\le i\le m+N)$, with an opposite obtained by exchanging the digits with fresh single coordinates, which also splits the factor points $\theta_{I_i}$ (Lemmas~\ref{se:lem:swap}, \ref{se:lem:open}); $N_k=M\boxplus\theta'\cdot n^0_{m+k}$, where $M$ is the digit sum of $(T_0,T_1)$ with the weights $\min(\beta,\theta')$ and $n^0_i$ is $n_i$ with the carry-free sum of the digits in place of $(T_0+T_{2i+2},T_1+T_{2i+3})$, and $P_k$ is the digit sum of $(T_{2i+2},T_{2i+3})$ with the weights $(\theta'-\beta)_+$, $\beta$ the weights of (U4); $z_i\simeq_{\widehat\Xi}b_k$ follows from (U4), the removal of carries (Lemma~\ref{sj:lem:carry}) and Lemma~\ref{ex:lem:quot}, and the orthogonality from a single change of basis for the whole list.

It uses (U1) and the bounds $Q\le\theta'$, $\max(P-\theta',0)=\tau'$ on $[1,p)$ of Proposition~\ref{su:prop:interp}. The barycentric bound for the approximants (Proposition~\ref{sj:prop:approx}) follows by Lemma~\ref{bc:lem:var}(2) and the barycentres of orthogonal perturbations (Lemma~\ref{sj:lem:bar}); both are proved in \S\ref{sj:sss:bar}.

\begin{proposition}[Barycentres of the approximants]\label{sj:prop:approx}
In the setting above, let $P,Q$ be the weight functions \eqref{su:eq:PQ}, $S\subseteq\R$ a Borel set, $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ and $u=u_{S,x}$, and assume that $u$ satisfies (U4) of Proposition~\ref{sy:inp:interp}. Then there is $C\ge0$ such that for all $m,N\in\N$ there is $r_{m,N}\ge0$ with
\[
 \|Z_{m,N}\|^2+r_{m,N}^2\le\|\zeta\|^2+\frac C{N+1},\qquad d_\Xi(v,\zeta)\le\operatorname{dist}(v,Z_{m,N})+r_{m,N}+\Bigl(\frac C{N+1}\Bigr)^{1/2}
\]
for every point $v$ supported on $F$.
\end{proposition}

\begin{proposition}[Measurability of the limit]\label{sy:inp:meas}
In the setting above, let $S\subseteq\R$ be a Borel set and $\Phi$ a point satisfying ($\Phi$a)--($\Phi$d). Then $\Phi$ is measurable with respect to $(T_0,T_1)$.
\end{proposition}

Proposition~\ref{sy:inp:meas} is proved in \S\ref{sz:sss:meas}, from the moves of members (Lemma~\ref{sz:lem:move}), a regrouping of the images under $\pi_*$ (Lemma~\ref{sz:lem:flat}) and the centring of $\Phi$ (Lemma~\ref{sz:lem:cent}).

\begin{proposition}[The lift extracted from the limit]\label{sy:inp:lift}
In the setting above, let $P,Q$ be the weight functions \eqref{su:eq:PQ}, $S\subseteq\R$ a Borel set, $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$, $u=u_{S,x}$, and $\Phi$ a point satisfying ($\Phi$a)--($\Phi$d), measurable with respect to $(T_0,T_1)$, with $L_{\theta'}(u)=\Phi$. Then
\[
 \Phi=R'\cdot G^\uparrow(T_1)\boxplus P_{T_0}\Phi,
\]
and there is $q\in\operatorname{Lift}(R',\mathbb 1_S\tau')$ with $q(T_0)=P_{T_0}\Phi$.
\end{proposition}

Proposition~\ref{sy:inp:lift} is proved in \S\ref{sw:sss:lift}: the identity follows by exchanging $T_1$ with a fresh variable $T_2$ (Lemma~\ref{sw:lem:swap}) and projecting onto $(T_0,T_1)$; $q$ is the equivariant assignment with $q(T_0)=P_{T_0}\Phi$, and (F1) follows from the centring of $\Phi$, (F2) from (U5) and Lemma~\ref{s4:lem:Lshift}, (F3) and (F4) from ($\Phi$b) with Lemmas~\ref{pj:lem:orth} and~\ref{sw:lem:opp}, and (F5) by projecting ($\Phi$d) onto $T_0$ (Lemmas~\ref{sw:lem:P}, \ref{sw:lem:tcent}). It uses (U1) and (U5) of Proposition~\ref{su:prop:interp}.

\begin{lemma}[The limit of the approximants]\label{sy:lem:limit}
In the setting above, let $P,Q$ be the weight functions \eqref{su:eq:PQ}, $S\subseteq\R$ a Borel set, $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$ and $u=u_{S,x}$. There is a point $\Phi$ with $Z_{m,N}\to\Phi$ $(N\to\infty)$ for every $m\in\N$, satisfying ($\Phi$a)--($\Phi$d). If $\Phi$ is measurable with respect to $(T_0,T_1)$, then $L_{\theta'}(u)=\Phi$.
\end{lemma}

\begin{proof}
By Proposition~\ref{sy:inp:interp}, $u$ satisfies (U4); let $C$, $r_{m,N}$ be as in Proposition~\ref{sj:prop:approx}, $\varepsilon_N=(C/(N+1))^{1/2}$, and $\mathcal S=\mathcal S_1$, $\overline{\mathcal S}$ its closure.

\emph{Step 1: the images.} By Proposition~\ref{sq:prop:approx}(1) and Lemma~\ref{bc:lem:member}(2), $Z_{m,N}$ is a $(1,R'\mathbb 1_{\{0,1\}})$-member, and by Lemma~\ref{bc:lem:member}(3), $\pi_*Z_{m,N}=\operatorname{Bar}_N((\pi_*z_{m+k})_k)$. Proposition~\ref{sq:prop:approx}(3) and Lemma~\ref{bc:lem:rules}(5) give $\langle\pi_*Z_{m,N},Z\rangle\ge\|Z\|^2$. With \eqref{l4:eq:pilip}, Lemma~\ref{rp:lem:metric}(5), Proposition~\ref{sj:prop:approx} and $\|\zeta\|=\|Z\|$,
\[
 \operatorname{dist}(\pi_*Z_{m,N},Z)^2+r_{m,N}^2=\|Z_{m,N}\|^2+r_{m,N}^2+\|Z\|^2-2\langle\pi_*Z_{m,N},Z\rangle\le\|\zeta\|^2+\varepsilon_N^2-\|Z\|^2=\varepsilon_N^2 .
\]
Hence
\[
 \operatorname{dist}(\pi_*Z_{m,N},Z)\le\varepsilon_N,\qquad r_{m,N}\le\varepsilon_N.
\]

\emph{Step 2: the limit.} By \eqref{l6:eq:iso} and Lemma~\ref{rp:lem:metric}(5), $\operatorname{dist}(\pi_*a,\pi_*a')=\operatorname{dist}(a,a')$ for $a,a'\in\overline{\mathcal S}$; hence, by Step~1,
\[
 \operatorname{dist}(Z_{m,N},Z_{m',N'})=\operatorname{dist}(\pi_*Z_{m,N},\pi_*Z_{m',N'})\le\varepsilon_N+\varepsilon_{N'}\qquad(m,m',N,N'\in\N).
\]
$\varepsilon_N\to0$, so $(Z_{0,N})_N$ is a Cauchy sequence; by Lemma~\ref{rp:lem:densecomplete}(2) it converges to a point $\Phi$. Letting $N'\to\infty$ with $m'=0$ gives $\operatorname{dist}(Z_{m,N},\Phi)\le\varepsilon_N$, so $Z_{m,N}\to\Phi$ for every $m$. ($\Phi$a): $Z_{0,N}\in\mathcal S$ are $(1,R'\mathbb 1_{\{0,1\}})$-members. ($\Phi$b): by \eqref{l4:eq:pilip}, $\operatorname{dist}(\pi_*\Phi,Z)\le\operatorname{dist}(\Phi,Z_{0,N})+\operatorname{dist}(\pi_*Z_{0,N},Z)\le2\varepsilon_N\to0$.

\emph{Step 3: ($\Phi$c).} Let $h\in\mathcal G$ act through a finite set $B$ with $B\cap F=\varnothing$. The sets $F_{2i+2}\cup F_{2i+3}$ $(i\in\N)$ are pairwise disjoint, so there is $m$ with $B\cap I_i=\varnothing$ for $i\ge m$. Let $i\ge m$. By (U1), $u$ is measurable with respect to $(T_0,T_1)$, which depends on $F$, so $u$ is supported on $F$ and $h\cdot u=u$.

The point $\mathfrak p((T_0+T_{2i+2},T_1+T_{2i+3}))$ is measurable with respect to a variable depending on $I_i$ (Lemma~\ref{ex:lem:basic}(2)), hence supported on $I_i$, and $\theta_{I_i}$ is supported on $I_i$ (Lemma~\ref{ex:lem:fpair}(1)); so $h\cdot n_i=n_i$, and $h\cdot z_i=z_i$, as $h$ commutes with $\boxplus$ and $\theta'\cdot$.

By the remark after Lemma~\ref{bc:lem:iso},
\[
 h\cdot Z_{m,N}=\operatorname{Bar}_N((h\cdot z_{m+k})_k)=Z_{m,N}.
\]
As $h$ is an isometry and $Z_{m,N}\to\Phi$, $h\cdot\Phi=\Phi$.

\emph{Step 4: ($\Phi$d).} By ($\Phi$c), Proposition~\ref{sj:prop:approx} applies to $v=\Phi$ and gives, with Steps~1 and~2,
\[
 d_\Xi(\Phi,\zeta)\le\operatorname{dist}(\Phi,Z_{0,N})+r_{0,N}+\varepsilon_N\le3\varepsilon_N\to0 ,
\]
so $d_\Xi(\Phi,\zeta)=0$, i.e.\ $\Phi\simeq_\Xi\zeta$.

\emph{Step 5: the projection.} Let $\Phi$ be measurable with respect to $(T_0,T_1)$, and put $c=L_{\theta'}(u)$ and $\mathcal K=\mathcal K_{(T_0,T_1)}$. By Proposition~\ref{sq:prop:approx}(2), $c=P_{\mathcal K}z_i$ for all $i$, and Lemma~\ref{id:lem:proj}(2) gives
\[
 \langle z_i,c\rangle=\|c\|^2,\qquad\langle z_i,y\rangle\le\langle c,y\rangle\quad(y\in\mathcal K).
\]
By Lemma~\ref{bc:lem:rules}(5) for $Z_{0,N}\to\Phi$, $\langle\Phi,c\rangle\ge\|c\|^2$. As $\Phi\in\mathcal K$, $z_0\in\mathcal S$ and $\Phi\in\overline{\mathcal S}$, \eqref{l6:eq:iso}, ($\Phi$b), Proposition~\ref{sq:prop:approx}(3) and \eqref{l4:eq:pilip} give
\[
 \langle c,\Phi\rangle\ge\langle z_0,\Phi\rangle=\langle\pi_*z_0,\pi_*\Phi\rangle=\langle\pi_*z_0,Z\rangle\ge\|Z\|^2=\|\pi_*\Phi\|^2=\|\Phi\|^2 .
\]
By Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{rp:lem:inner}(1), $\operatorname{dist}(c,\Phi)^2=\|c\|^2+\|\Phi\|^2-2\langle c,\Phi\rangle\le0$; so $c=\Phi$.
\end{proof}

\begin{proposition}[Subtraction at the node 6]\label{sx:inp:sub}
In the setting of \S\ref{lc:sss:lift}, let $\eta',l'$ satisfy \eqref{lc:eq:adm} in place of $\eta,l$, $S\subseteq\R$ a Borel set, $R'=l'(1+\frac{\eta'}2)$, $\theta'=l'(2-\frac{\eta'}2)$, and $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$. There is $q\in\operatorname{Lift}(R',\mathbb 1_S\tau_{\eta',l'})$ such that for all $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$
\[
 L_{\theta'}\Bigl(\mathcal I\bigl(\{\bar0,\bar2,\bar3\},\mathcal X_{x,l'}(E_1,E_2;\cdot);\bar6\bigr)\Bigr)=\mathcal X_{q,R'}(E_1,E_2;6).
\]
\end{proposition}

\begin{proof}
We use the setting of this subsection with $g$ of \eqref{sy:eq:g}. Let $P,Q$ be the weight functions \eqref{su:eq:PQ} and $u=u_{S,x}$.

\emph{Step 1: the limit.} By Lemma~\ref{sy:lem:limit} there is $\Phi$ with ($\Phi$a)--($\Phi$d); by Proposition~\ref{sy:inp:meas}, $\Phi$ is measurable with respect to $(T_0,T_1)$, so Lemma~\ref{sy:lem:limit} gives $L_{\theta'}(u)=\Phi$. Proposition~\ref{sy:inp:lift} gives $q\in\operatorname{Lift}(R',\mathbb 1_S\tau')$ with
\begin{equation}\label{sy:eq:Phi}
 L_{\theta'}(u)=\Phi=R'\cdot G^\uparrow(T_1)\boxplus q(T_0).
\end{equation}

\emph{Step 2: the value at $(A_0,A_1)$.} Let $n\in\N$ with $4n\equiv-1\pmod{q_j}$. Then
\[
 -4(A_1+nT_0)=-4A_1+T_0=A_0+2A_1=T_1,
\]
and $-4\in R_j^\times$, so Lemma~\ref{l5:lem:G}(1) gives $G^\uparrow(T_1)=G^\uparrow(A_1+nT_0)$. The pair $(A_1,T_0)=(A_1,A_0+6A_1)$ is a bijective image of $(A_0,A_1)$, hence jointly uniform. By Lemma~\ref{l2:lem:basic}(1),(2), $R'\cdot G^\uparrow\in\operatorname{Lift}(R',0)$; by Lemma~\ref{wf:lem:basic}(1), $B^0_F(d)=0$ for $0\ne d\in V$, so the bundle hypothesis of Lemma~\ref{l6:lem:core} for $(x,x')=(R'\cdot G^\uparrow,q)$, $\varrho=\varrho'=R'$ and $m=n$ reads $0\boxplus B^{\mathbb 1_S\tau'}_F(e_1)=0\boxplus B^{\mathbb 1_S\tau'}_F(e_1)$. Lemma~\ref{l6:lem:core} with $(L,L')=(A_1,T_0)$ and Lemma~\ref{rp:lem:inner}(2) give
\[
 R'\cdot G^\uparrow(T_1)\boxplus q(T_0)=R'\cdot G^\uparrow(A_1+nT_0)\boxplus q(T_0)=R'\cdot G^\uparrow(A_1)\boxplus q(T_0)=\mathcal X_{q,R'}(A_0,A_1;6),
\]
as $A_0+6A_1=T_0$. With \eqref{sy:eq:Phi} and the definition of $u$, the assertion holds at $(E_1,E_2)=(A_0,A_1)$.

\emph{Step 3: transport.} Let $(E_1,E_2)$ be jointly uniform modulo $p^{j+1}$. The pairs $(A_0,A_1)$ and $(E_1,E_2)$ are uniform on $(\Z/p^{j+1}\Z)^2$ and depend on finite sets; by (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot A_0=E_1$, $\sigma\cdot A_1=E_2$. As $\sigma\cdot V=V\circ\sigma^{-1}$ is additive in $V$, $\sigma\cdot(A_0+vA_1)=E_1+vE_2$ $(v\in\Z)$.

The assignments $x$, $q$ and $G^\uparrow$ are equivariant ((F1), Lemma~\ref{l2:lem:basic}(2)), and $\sigma$ commutes with $\boxplus$ and $t\cdot$; hence
\[
 \sigma\cdot\mathcal X_{x,l'}(A_0,A_1;v)=\mathcal X_{x,l'}(E_1,E_2;v),\qquad \sigma\cdot\mathcal X_{q,R'}(A_0,A_1;6)=\mathcal X_{q,R'}(E_1,E_2;6).
\]
By Definition~\ref{sc:def:ops}(2), the left side of the assertion at $(E_1,E_2)$ is $\mathcal J_{\theta'}((\mathcal X_{x,l'}(E_1,E_2;\nu_v))_{v=0,1,2})$, and Lemma~\ref{s2:lem:eqv}(2) (whose proof uses (1) and the first assertion of Lemma~\ref{zs:lem:Imor}; the proof of (1) uses the factor points and factor pairs, the projections $P_V$ with \eqref{zc:eq:Peqv}, Lemma~\ref{s2:lem:indep} (with Lemma~\ref{s2:lem:forget}), the action of $\mathcal G$ by automorphisms preserving normalized length, each $g$ acting through a finite set of factors, and, through Lemma~\ref{s2:lem:indep}, (PC1), (PC2), Lemma~\ref{fb:lem:pos} and Corollary~\ref{id:cor:orth}; all of these are available for the dense filtered space with partition points $(\mathfrak W',F)$ by Definitions~\ref{md:def:G}, \ref{mp:def:pspace}, Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}) gives $\sigma\cdot\mathcal J_{\theta'}(c)=\mathcal J_{\theta'}(\sigma\cdot c)$. Applying $\sigma$ to the identity of Step~2 gives the assertion at $(E_1,E_2)$.
\end{proof}

\subsection{Measurability of the limit}\label{sz:sss:meas}
We prove Proposition~\ref{sy:inp:meas}. We show that elements of $\Gamma_j$ move members to members (Lemma~\ref{sz:lem:move}), regroup the images under $\pi_*$ of a point satisfying ($\Phi$a), ($\Phi$b) and of its moved copies (Lemma~\ref{sz:lem:flat}), and show that ($\Phi$d) makes $\Phi$ centred (Lemma~\ref{sz:lem:cent}); an element fixing $(T_0,T_1)$ then fixes $\Phi$ after adding an independent copy, which cancels.

We work in the setting of \S\ref{sx:sss:sub} with the notation of \S\ref{l5:sss:cone} and \S\ref{l6:sss:member}: $\rho_j$, $\rho^{\iota_1}$ \eqref{fr:eq:rho}, \eqref{l5:eq:rho}, the digit cones $\mathcal K_d(g,\beta)$, the members, $V^G_d$, $G'(c)$, \eqref{l6:eq:iso}, \eqref{l6:eq:N3}; $h\in\Gamma_j$ acts on points of $\mathfrak W'$ by $\rho_j(h)$.

The variable $T_k=S_{e_k}=S_{2k}$ depends on the single factor $f_{2k}$, so $F_k=\{f_{2k}\}$ and $F=\{f_0,f_2\}$. For a finite set $s\subset\N$ and $\varrho\ge0$ let $\mathcal M_g(s,\varrho)$ be the closure of the set of $(g,\varrho\mathbb 1_s)$-members. Elements of $\mathcal G$ acting through disjoint finite sets commute. By ($\Phi$2) of \S\ref{rp:sss:points} and Lemma~\ref{l6:lem:member}(2),
\begin{equation}\label{sz:eq:Mbox}
 \mathcal M_g(s,\varrho)\boxplus\mathcal M_g(s',\varrho)\subseteq\mathcal M_g(s\cup s',\varrho)\qquad(s\cap s'=\varnothing),
\end{equation}
and by the proof of Lemma~\ref{l6:lem:member}(3) (stated for one $\beta$; its proof uses $\beta$ only through $v_{\iota_1}(g,\beta)$ and $\sum_l\beta(l)$), $\mathcal M_g(s,\varrho)=\mathcal M_{g'}(s',\varrho)$ if $v_{\iota_1}(g,\varrho\mathbb 1_s)=v_{\iota_1}(g',\varrho\mathbb 1_{s'})$ and $|s|=|s'|$ (the second condition of membership involves only $\sum_l\beta(l)$; the first involves $\beta$ only through $v_{\iota_1}$ by Definition~\ref{l5:def:cone}(3)). All these sets lie in $\overline{\mathcal S_g}$, resp.\ $\overline{\mathcal S_{g'}}$.

\begin{lemma}[Moves of members]\label{sz:lem:move}
Let $g,h\in\Gamma_j$, $\beta:\N\to\R$ with finite support and $u$ a $(g,\beta)$-member. Then $h\cdot u$ is an $(hg,\beta)$-member. Hence $h\cdot\mathcal M_g(s,\varrho)\subseteq\mathcal M_{hg}(s,\varrho)$.
\end{lemma}

\begin{proof}
Let $d$ be large: $g$, $h$ and $hg$ are $d$-blocks, $\operatorname{supp}\beta\subseteq[d]$, $u\in\mathcal K_d(g,\beta)$ and $\langle V^G_d,u\rangle=m_G\sum_l\beta(l)$. Put $I_2=I_{\iota_2}(d)$, $I_1=I_{\iota_1}(d)$, $\rho=\rho_j(h)$, $\rho'=\rho^{\iota_1}(h)$; $\rho$ acts through $I_2$ and $\rho'$ through $I_1$. Let $u$ be supported on $I$ as in (K1).

(K1) If $k\in\mathcal G$ acts through a finite set disjoint from $I\cup I_2$, then $k$ commutes with $\rho$ and $k\cdot(\rho\cdot u)=\rho\cdot(k\cdot u)=\rho\cdot u$; so $\rho\cdot u$ is supported on $I\cup I_2$, which contains no $f_{2l+1}$.

(K2) $\rho$ acts through $I_2$, so by Lemma~\ref{md:lem:G}(1) there is a permutation $e$ of $\Omega_{I_2}$ with $\rho(\omega)|_{I_2}=e(\omega|_{I_2})$ and $\rho(\omega)|_{\N^2\smallsetminus I_2}=\omega|_{\N^2\smallsetminus I_2}$; the same holds for $\rho^{-1}$ with $e^{-1}$.

Hence $\rho$ maps the class $\{\omega|_{I_2}=a\}$ of $\pi_{I_2}$ onto the class $\{\omega|_{I_2}=e(a)\}$, every class of $\pi^{I_2}$ onto itself, points onto points and $\Omega$ onto $\Omega$; as $\rho^{-1}$ does the same, $\rho$ permutes the classes of each $Y\in\{\bot,\pi_{I_2},\pi^{I_2},\top\}$, i.e.\ the image partition $\rho(Y)=\{\rho(C):C\text{ a class of }Y\}$ of \S\ref{md:sss:fdata} is $\rho(Y)=Y$.

The families $1_{I_2}$ and $x_{I_2}$ take their values in this set, so $\rho1_{I_2}=1_{I_2}$ and $\rho x_{I_2}=x_{I_2}$ ($(\rho x)(t)=\rho(x(t))$), and (P1) of Definition~\ref{mp:def:pspace} gives
\[
 \rho\cdot\eta_{I_2}=\rho\cdot F(1_{I_2})=F(\rho1_{I_2})=\eta_{I_2},\qquad \rho\cdot\theta_{I_2}=F(\rho x_{I_2})=\theta_{I_2}.
\] By (K2) for $u$ and Lemma~\ref{gm:lem:split}(6) for $\rho$, $\rho\cdot u$ is split by $(\eta_{I_2},\theta_{I_2})$.

(K3) Put $H=\rho\rho'$, $v=v_{\iota_1}(g,\beta)$. As $\rho'$ acts through $I_1$, disjoint from $I$, $\rho'\cdot u=u$; $v$ is supported on $I_1$ (Lemma~\ref{l5:lem:explicit}(3)), so $\rho\cdot v=v$. By \eqref{l5:eq:rho} for $\rho^{\iota_1}(hg)=\rho'\rho^{\iota_1}(g)$, $n_{\iota_1,hg,l}=\rho'\cdot n_{\iota_1,g,l}$ and $n'_{\iota_1,hg,l}=\rho'\cdot n'_{\iota_1,g,l}$, so $v_{\iota_1}(hg,\beta)=\rho'\cdot v$. Hence
\[
 \rho\cdot u\boxplus v_{\iota_1}(hg,\beta)=H\cdot u\boxplus H\cdot v=H\cdot(u\boxplus v).
\]
Let $\sigma$ be a shear for $d$ and $\sigma'=H^{-1}\sigma H$; it acts through $I_2\cup I_1$. For $a\in\sum_{k<d}R_je_k$, $\sigma\cdot S_{\iota_2,a}=S_{\iota_2,a}+S_{\iota_1,a}$ and $\sigma\cdot S_{\iota_1,a}=S_{\iota_1,a}$ (additivity of $E\mapsto\sigma\cdot E$), and $H\cdot S_{\iota,a}=S_{\iota,ha}$ $(\iota\in\{\iota_2,\iota_1\})$ by \eqref{fr:eq:rho}, \eqref{l5:eq:rho}. So
\[
 \sigma'\cdot S_{2l}=H^{-1}\cdot\bigl(S_{\iota_2,he_l}+S_{\iota_1,he_l}\bigr)=S_{2l}+S_{2l+1},\qquad \sigma'\cdot S_{2l+1}=S_{2l+1}\qquad(l<d),
\]
and $\sigma'$ is a shear for $d$. By (K3) for $u$,
\[
 \sigma\cdot H\cdot(u\boxplus v)=H\cdot\sigma'\cdot(u\boxplus v)=H\cdot(u\boxplus v).
\]

\emph{Pairing.} $\rho^{-1}=\rho_j(h^{-1})$ and $h^{-1}$ is a $d$-block; by equivariance, \eqref{fr:eq:rho} and Lemma~\ref{l5:lem:G}(4),
\[
 \rho^{-1}\cdot V^G_d=V_{\iota_2}(h^{-1},[d])=V^G_d.
\]
So $\langle V^G_d,\rho\cdot u\rangle=\langle V^G_d,u\rangle=m_G\sum_l\beta(l)$.

This holds for all large $d$. The last assertion follows, as $\rho$ is an isometry.
\end{proof}

Fix $i\in\N$ and put $a'=2i+2$, $b'=2i+3$, $s_0=\{0,1\}$, $s_1=\{a',b'\}$, $K=s_0\cup s_1$, $F'=\{f_{2a'},f_{2b'}\}$. Let $\alpha,c,c'\in\Gamma_j$ fix $e_k$ for $k\notin K$ and
\[
 \begin{gathered}
 \alpha(e_0)=e_{a'},\quad \alpha(e_{a'})=e_0,\quad \alpha(e_1)=e_{b'},\quad \alpha(e_{b'})=e_1;\\
 c'(e_0)=e_0+e_{a'},\quad c'(e_1)=e_1+e_{b'},\quad c'(e_{a'})=e_{a'},\quad c'(e_{b'})=e_{b'};\\
 c(e_0)=e_0+e_{a'},\quad c(e_1)=e_1+e_{b'},\quad c(e_{a'})=e_0,\quad c(e_{b'})=e_1 ;
 \end{gathered}
\]
$\alpha^2=1$, $c'$ is unipotent, and $c$ has determinant $-1$ on $R_je_0+R_je_{a'}$ and on $R_je_1+R_je_{b'}$; so they lie in $\Gamma_j$. For $\gamma$ the weight function $\mathbb 1_S\tau'$ put $B(d)=B^{\mathbb 1_S\tau'}_F(d)$ $(0\ne d\in V)$ and, for $b,b'\in V_j$ of the form $h(e_0)$ $(h\in\Gamma_j)$ with $\bar b\ne0$,
\[
 Z(b,b')=R'\cdot\bigl(G'(b)\boxplus G'(b')\bigr)\boxplus B(\bar b);
\]
so $Z=Z(e_0,e_1)$. For $h\in\Gamma_j$, $h\cdot G'(b)=\pi_*(\rho_j(h)\cdot G^\uparrow(S_b))=\pi_*G^\uparrow(S_{hb})=G'(hb)$ by \eqref{l6:eq:N3}, Lemma~\ref{l2:lem:basic}(2) and \eqref{fr:eq:rho}, and $h\cdot B(\bar b)=B(\overline{hb})$ by Proposition~\ref{l7:prop:equiv}; as $h$ commutes with $\boxplus$ and $R'\cdot$,
\begin{equation}\label{sz:eq:hZ}
 h\cdot Z(b,b')=Z(hb,hb') .
\end{equation}

\begin{lemma}[Regrouping]\label{sz:lem:flat}
Let $\Phi$ satisfy ($\Phi$a) and ($\Phi$b). Then
\[
 c\cdot\Phi\boxplus\alpha\cdot\Phi=\Phi\boxplus\alpha\cdot\Phi .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: membership.} By ($\Phi$a), $\Phi\in\mathcal M_1(s_0,R')$, and by Lemma~\ref{sz:lem:move}, $c\cdot\Phi\in\mathcal M_c(s_0,R')$, $\alpha\cdot\Phi\in\mathcal M_\alpha(s_0,R')$. For $h\in\Gamma_j$ and $s\subset\N$ finite, $v_{\iota_1}(h,R'\mathbb 1_s)=R'\cdot\boxplus_{l\in s}\mathfrak p(S_{\iota_1,he_l})$ (Lemma~\ref{l5:lem:explicit}(2)); it depends only on the variables $S_{\iota_1,he_l}$ $(l\in s)$.

As $ce_l=c'e_l$ $(l\in s_0)$, $\alpha e_0=c'e_{a'}=e_{a'}$, $\alpha e_1=c'e_{b'}=e_{b'}$, the criterion after \eqref{sz:eq:Mbox} gives
\[
 \mathcal M_c(s_0,R')=\mathcal M_{c'}(s_0,R'),\qquad \mathcal M_\alpha(s_0,R')=\mathcal M_{c'}(s_1,R')=\mathcal M_1(s_1,R').
\]
For $h\in\{c',1\}$ the variables $S_{\iota_1,he_l}$ $(l\in K)$ are jointly uniform. Let $l_1,\dots,l_{|K|}$ be the elements of $K$ in the order of the iterated sum, $Y_k=S_{\iota_1,he_{l_k}}$ and $P_i=\mathfrak p((Y_k)_{k\le i})$.

For $i<|K|$, $(Y_k)_{k\le i+1}$ is jointly uniform, so $(Y_k)_{k\le i}$ and $Y_{i+1}$ are independent (Lemma~\ref{ex:lem:prob}(2)), and (PC2) gives $P_i\boxplus\mathfrak p(Y_{i+1})=\mathfrak p(((Y_k)_{k\le i},Y_{i+1}))=P_{i+1}$ (both tuples define the same partition).

By induction on $i$, $\boxplus_{k\le|K|}\mathfrak p(Y_k)=P_{|K|}$, so $v_{\iota_1}(h,R'\mathbb 1_K)=R'\cdot\mathfrak p\bigl((S_{\iota_1,he_l})_{l\in K}\bigr)$; the two families are bijective functions of each other, so they define the same partition and $v_{\iota_1}(c',R'\mathbb 1_K)=v_{\iota_1}(1,R'\mathbb 1_K)$, i.e.\ $\mathcal M_{c'}(K,R')=\mathcal M_1(K,R')$. By \eqref{sz:eq:Mbox},
\[
 c\cdot\Phi\boxplus\alpha\cdot\Phi\in\mathcal M_{c'}(K,R')=\mathcal M_1(K,R'),\qquad \Phi\boxplus\alpha\cdot\Phi\in\mathcal M_1(K,R');
\]
all four summands lie in $\overline{\mathcal S_{c'}}$, resp.\ $\overline{\mathcal S_1}$.

\emph{Step 2: images.} By \eqref{l6:eq:iso} on $\overline{\mathcal S_{c'}}$ and on $\overline{\mathcal S_1}$, \eqref{l6:eq:N3}, ($\Phi$b) and \eqref{sz:eq:hZ},
\[
 \pi_*(c\cdot\Phi\boxplus\alpha\cdot\Phi)=Z(e_0+e_{a'},e_1+e_{b'})\boxplus Z(e_{a'},e_{b'}),\qquad \pi_*(\Phi\boxplus\alpha\cdot\Phi)=Z(e_0,e_1)\boxplus Z(e_{a'},e_{b'}).
\]
By \eqref{l6:eq:iso} on $\overline{\mathcal S_1}$ it suffices to show that the right sides agree.

\emph{Step 3: regrouping.} Let $h\in\{c',1\}$, $g_k=R'\cdot G'(he_k)$ $(k\in K)$, and $\mathcal Q_h$ the set of points split by $(G'(he_k),n'_{h,k})$ for all $k\in K$. As in the proof of Proposition~\ref{l7:prop:orth}(2), $(g_k,R'\cdot n'_{h,k})$ is opposite and every point of $\mathcal Q_h$ is split by it. $\mathcal Q_h$ is closed under $\boxplus$ and $t\cdot$ (Lemma~\ref{gm:lem:split}(3)), contains $B(d)$ $(0\ne d\in V)$ (Proposition~\ref{l7:prop:orth}(1)) and $g_l$ $(l\in K)$ (Lemma~\ref{l7:lem:opp}(3) for $l\ne k$, Lemma~\ref{gm:lem:split}(3) for $l=k$).

For $x,y\in\mathcal Q_h$ and $k\in K$, Lemma~\ref{gm:lem:assoc} and commutativity (Lemma~\ref{rp:lem:inner}(2)) give
\begin{equation}\label{sz:eq:A}
 x\boxplus(y\boxplus g_k)=(x\boxplus y)\boxplus g_k=(x\boxplus g_k)\boxplus y .
\end{equation}
Let $b_0,b_1\in\mathcal Q_h$ and $\Gamma_h=((g_0\boxplus g_1)\boxplus g_{a'})\boxplus g_{b'}$. By \eqref{sz:eq:A} (all intermediate points lie in $\mathcal Q_h$),
\[
 \begin{aligned}
 &(g_0\boxplus g_1)\boxplus b_0=(b_0\boxplus g_0)\boxplus g_1,\qquad (g_{a'}\boxplus g_{b'})\boxplus b_1=(b_1\boxplus g_{a'})\boxplus g_{b'},\\
 &\bigl((b_0\boxplus g_0)\boxplus g_1\bigr)\boxplus\bigl((b_1\boxplus g_{a'})\boxplus g_{b'}\bigr)=\Bigl(\bigl(((b_0\boxplus g_0)\boxplus g_1)\boxplus b_1\bigr)\boxplus g_{a'}\Bigr)\boxplus g_{b'}\\
 &\qquad=\Bigl(\bigl(((b_0\boxplus b_1)\boxplus g_0)\boxplus g_1\bigr)\boxplus g_{a'}\Bigr)\boxplus g_{b'},\\
 &(b_0\boxplus b_1)\boxplus\Gamma_h=\Bigl(\bigl(((b_0\boxplus b_1)\boxplus g_0)\boxplus g_1\bigr)\boxplus g_{a'}\Bigr)\boxplus g_{b'} .
 \end{aligned}
\]
With $R'\cdot(x\boxplus y)=R'\cdot x\boxplus R'\cdot y$ (Lemma~\ref{ex:lem:basic}(1)), $c'e_{a'}=e_{a'}$, $c'e_{b'}=e_{b'}$, this gives
\begin{gather*}
 Z(e_0+e_{a'},e_1+e_{b'})\boxplus Z(e_{a'},e_{b'})=\bigl(B(\bar e_0+\bar e_{a'})\boxplus B(\bar e_{a'})\bigr)\boxplus\Gamma_{c'},\\ Z(e_0,e_1)\boxplus Z(e_{a'},e_{b'})=\bigl(B(\bar e_0)\boxplus B(\bar e_{a'})\bigr)\boxplus\Gamma_1 .
\end{gather*}

\emph{Step 4: the bundle terms.} By the proof of Lemma~\ref{l3:lem:bundle} with $\gamma=\gamma'=\mathbb 1_S\tau'$ (which proves the identity of that lemma for the points $X^\gamma_F(d)$ of $\mathcal M_0$ before $\phi_*$ is applied), $X(e_0+e_1)\boxplus X(e_1)=X(e_0)\boxplus X(e_1)$ for $X=X^{\mathbb 1_S\tau'}_F$ of the bundle $B$; the element of $G_p$ exchanging $e_1$ and $e_{a'}$, (X1) and $\phi_*$ give $B(\bar e_0+\bar e_{a'})\boxplus B(\bar e_{a'})=B(\bar e_0)\boxplus B(\bar e_{a'})$.

\emph{Step 5: the terms of $G^\uparrow$.} For $h\in\{c',1\}$ let $w_h=((y_0\boxplus y_1)\boxplus y_{a'})\boxplus y_{b'}$ with $y_k=R'\cdot G^\uparrow(S_{he_k})$. The family $(S_{he_k})_{k\in K}$ is jointly uniform and $(S_{c'e_k})_k=M(S_{e_k})_k$ for an invertible $M$; Lemma~\ref{l5:lem:G}(2),(3) and Lemma~\ref{ex:lem:basic}(1) give $w_{c'}=w_1$.

By Lemma~\ref{l6:lem:member}(1),(2), $y_k$ and the partial sums of $w_h$ are $(h,\cdot)$-members, so \eqref{l6:eq:iso} on $\overline{\mathcal S_h}$ and \eqref{l4:eq:pilip} give $\pi_*w_h=\Gamma_h$. Hence $\Gamma_{c'}=\Gamma_1$, and Steps~3 and~4 give the assertion.
\end{proof}

\begin{lemma}[Centring]\label{sz:lem:cent}
A point $\Phi$ satisfying ($\Phi$d) is centred.
\end{lemma}

\begin{proof}
Let $E=(T_0,T_1)$, a jointly uniform family with values in $\Z/p^{j+1}\Z$, and let $\Xi'=\Xi'_E$ be as in Lemma~\ref{sk:lem:block}(2) for $\Sigma=\{0,1\}$, $n=j+1$ and a constant variable $Z$; by Lemma~\ref{sk:lem:block}(1), $\Xi_E=\Xi^{j+1}(T_0)\boxplus\Xi^{j+1}(T_1)=\Xi$, so $\Xi\boxplus\Xi'=0$. Here $E[i]=(\delta_i(T_0),\delta_i(T_1))$ $(i\le j)$.

\emph{$\zeta$ is split by $(\Xi,\Xi')$.} By (D1), $\zeta$ is an iterated sum of points $\Gamma_\gamma(\delta_{i'}(T_k))$ $(k\in\{0,1\},\ i'\le j)$; each is measurable with respect to $\delta_{i'}(T_k)$ (Lemma~\ref{ex:lem:digit}(1)), hence with respect to $E[i']$. By Lemma~\ref{sk:lem:block}(2), $\zeta$ is split by $(\Xi,\Xi')$.

\emph{Invariant points.} An invariant point $q$ is measurable with respect to the constant $Z$, so it is split by $(\Xi,\Xi')$ (Lemma~\ref{sk:lem:block}(2)). The points $\Delta_0=\Delta_{R',\mathbb 1_S\tau'}(T_0)$, $\Delta_1=\Delta_{R',0}(T_1)$ are centred and measurable with respect to $T_0$, resp.\ $T_1$ (Lemma~\ref{ex:lem:digit}(3), Proposition~\ref{ex:inp:dcone}(a)); $T_0,T_1$ are independent and $q$ is measurable with respect to $T_1$. The second identity of (PC3) for the points $(\Delta_0,0,\Delta_1,q)$ gives
\[
 \langle\zeta,q\rangle=\langle\Delta_0\boxplus\Delta_1,0\boxplus q\rangle=\langle\Delta_0,0\rangle+\langle\Delta_1,q\rangle\le0 .
\]
Lemma~\ref{ex:lem:quot} for $(x,y,x',y',u)=(\Phi,\zeta,0,0,q)$ gives $\langle\Phi,q\rangle\le\langle\zeta,q\rangle\le0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sy:inp:meas}]
Let $\gamma\in\mathcal G$ with $\gamma\cdot T_0=T_0$, $\gamma\cdot T_1=T_1$, acting through a finite set $J$. Choose $i$ with $F'\cap J=\varnothing$ ($F'=\{f_{4i+4},f_{4i+6}\}$; the factors $f_{2l}$ are distinct) and let $\alpha,c$ be as above.

As $T_k\circ\gamma^{-1}=T_k$, $\gamma$ does not change the coordinates $\omega_{f_0},\omega_{f_2}$; so $\gamma(\omega)=(\omega_F,e(\omega_{J\cap F},\omega_{J\smallsetminus F}),\omega_{\rm rest})$ with a permutation $e(v,\cdot)$ of $\Omega_{J\smallsetminus F}$ for each $v$.

\emph{$\gamma$ fixes $\alpha\cdot\Phi$.} $\rho_j(\alpha)=\pi_\sigma$ for the renaming $\sigma$ exchanging $f_0,f_{4i+4}$ and $f_2,f_{4i+6}$: both change only the coordinates $\omega_{f_{2l}}$ and give $S_{2l}\circ\pi_\sigma=S_{2\tau(l)}$, $\tau$ the exchange of $0,a'$ and $1,b'$. By ($\Phi$c) and Lemma~\ref{id:lem:ren}(1), $\alpha\cdot\Phi$ is supported on $\sigma(F)=F'$, and $\gamma\cdot(\alpha\cdot\Phi)=\alpha\cdot\Phi$.

\emph{$\gamma$ fixes $c\cdot\Phi$.} Write $\omega=(x,y,z,w)$ with $x=\omega_F$, $y=\omega_{F'}$, $z=\omega_{J\smallsetminus F}$, identified with the values of $(S_0,S_2)$, $(S_{2a'},S_{2b'})$. By \S\ref{fr:sss:step}, $\rho_j(c)$ changes only $x,y$, by $(x,y)\mapsto(y,x-y)$ ($c^{-1}e_0=e_{a'}$, $c^{-1}e_{a'}=e_0-e_{a'}$, $c^{-1}e_1=e_{b'}$, $c^{-1}e_{b'}=e_1-e_{b'}$), and $\rho_j(c)^{-1}$ by $(x,y)\mapsto(x+y,x)$.

Hence $\gamma'=\rho_j(c)^{-1}\gamma\rho_j(c)$ maps $(x,y,z,w)$ to $(x,y,e(y',z),w)$, $y'$ the coordinates of $y$ at the factors corresponding to $J\cap F$ under $\sigma$; so $\gamma'$ acts through $F'\cup(J\smallsetminus F)$, which is disjoint from $F$. By ($\Phi$c), $\gamma'\cdot\Phi=\Phi$, i.e.\ $\gamma\cdot(c\cdot\Phi)=c\cdot\Phi$.

\emph{Cancellation.} Applying $\gamma$ to Lemma~\ref{sz:lem:flat} (which uses ($\Phi$a), ($\Phi$b)),
\[
 \gamma\cdot\Phi\boxplus\alpha\cdot\Phi=\gamma\cdot(\Phi\boxplus\alpha\cdot\Phi)=\gamma\cdot(c\cdot\Phi\boxplus\alpha\cdot\Phi)=c\cdot\Phi\boxplus\alpha\cdot\Phi=\Phi\boxplus\alpha\cdot\Phi .
\]
By Lemma~\ref{sz:lem:cent} and Lemma~\ref{id:lem:ren}(3), $z=\alpha\cdot\Phi$ is centred; it is supported on $F'$. $\Phi$ is supported on $F$, and $\gamma\cdot\Phi$ on $F\cup J$ ($\gamma$ commutes with the elements acting through sets disjoint from $J$); $\Phi\boxplus\gamma\cdot\Phi$ is supported on $F\cup J$ (Lemma~\ref{id:lem:ren}(3)), which is disjoint from $F'$.

Corollary~\ref{id:cor:orth} gives $\langle z,\Phi\rangle=\langle z,\gamma\cdot\Phi\rangle=\langle z,\Phi\boxplus\gamma\cdot\Phi\rangle=0$, and Lemma~\ref{id:lem:flat}(4) for $(u,u')=(\Phi,\gamma\cdot\Phi)$ with Lemma~\ref{rp:lem:inner}(2) gives
\[
 \operatorname{dist}(\Phi,\gamma\cdot\Phi)=\operatorname{dist}(\Phi\boxplus z,\gamma\cdot\Phi\boxplus z)=0 .
\]
So $\gamma\cdot\Phi=\Phi$ for every $\gamma$ with $\gamma\cdot(T_0,T_1)=(T_0,T_1)$.
\end{proof}


\subsection{The lift extracted from the limit}\label{sw:sss:lift}
We prove Proposition~\ref{sy:inp:lift}. We show that the images under $\pi_*$ of points supported off the factor of $T_k$ are split by $(G'(e_k),n'_{1,k})$ (Lemma~\ref{sw:lem:opp}), compute the projection of a sum with an independent centred summand (Lemma~\ref{sw:lem:P}), show that a point close to a digit sum stays centred after adding multiples of $\Xi^N(E)$ (Lemma~\ref{sw:lem:tcent}), and exchange $T_1$ with $T_2$ in a point satisfying ($\Phi$a), ($\Phi$b) (Lemma~\ref{sw:lem:swap}).

We work in the setting of \S\ref{sx:sss:sub} with the notation of \S\ref{sz:sss:meas} ($T_k=S_{e_k}$ depends on the single factor $f_{2k}$, $h\in\Gamma_j$ acts by $\rho_j(h)$, $\mathcal M_g(s,\varrho)$, \eqref{sz:eq:Mbox}, $B(d)=B^{\mathbb 1_S\tau'}_F(d)$, $Z(b,b')$, \eqref{sz:eq:hZ}), the opposite pairs $(G'(h(e_k)),n'_{h,k})$ of Lemma~\ref{l7:lem:opp} and the projections $P_Z$ of \S\ref{pg:sss:proj}; (PC1)--(PC3) hold for $(\mathfrak W',F)$ (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}). Put
\[
 G_k=G^\uparrow(T_k),\qquad w_k=R'\cdot G_k,\qquad n'_k=n'_{1,k},\qquad g_k=R'\cdot G'(e_k)=\pi_*w_k\qquad(k\in\N)
\]
(\eqref{l2:eq:pis}). $G_k$ and $w_k$ are centred and measurable with respect to $T_k$ ((F1) for $G^\uparrow$, Lemma~\ref{l2:lem:basic}(2), and Lemma~\ref{ex:lem:basic}(3)). The variables $T_k$ are uniform modulo $q_j$ and depend on distinct single factors; so every finite family of them is jointly uniform, families with disjoint sets of indices are independent, and so are their bijective images (Lemma~\ref{ex:lem:prob}(2)).

Let $\mathcal Q$ be the set of points of $\mathcal N$ split by $(G'(e_k),n'_k)$ for $k=0,1,2$. As in Step~3 of the proof of Lemma~\ref{sz:lem:flat} (with $h=1$ and $\{0,1,2\}$ in place of $K$), $\mathcal Q$ is closed under $\boxplus$ and $t\cdot$, contains $B(d)$ $(0\ne d\in V)$ and $g_0,g_1,g_2$, for $k\le2$ the pair $(g_k,R'\cdot n'_k)$ is opposite and splits every point of $\mathcal Q$, and
\begin{equation}\label{sw:eq:A}
 x\boxplus(y\boxplus g_k)=(x\boxplus y)\boxplus g_k=(x\boxplus g_k)\boxplus y\qquad(x,y\in\mathcal Q,\ k\le2).
\end{equation}
By Lemma~\ref{ex:lem:basic}(1) (whose proof uses only the metric and $\boxplus$), $Z(b,b')=(R'\cdot G'(b)\boxplus R'\cdot G'(b'))\boxplus B(\bar b)$; in particular $Z=(g_0\boxplus g_1)\boxplus B(\bar e_0)$.

\begin{lemma}[Points off the factor of $T_k$]\label{sw:lem:opp}
Let $k\in\N$ and $u$ a point of $\mathfrak W'$ supported on a finite set $I$ of factors with $f_{2k}\notin I$. Then $\pi_*u$ is split by $(G'(e_k),n'_k)$.
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{l7:lem:opp}(4) for $h=1$; we repeat it. Let
\[
 d>k,\qquad W_d=W^{1,k}_d=\boxplus_{l\in[d]\smallsetminus\{k\}}G_l.
\]
$G_l$ is centred and measurable with respect to $T_l$, hence supported on $\{f_{2l}\}$ (proof of Lemma~\ref{l5:lem:explicit}(1)); so $W_d$ is supported on $J_d=\{f_{2l}:l<d,\ l\ne k\}$ and $W_d\boxplus u$ on $J_d\cup I$ (proof of Lemma~\ref{l5:lem:closed}), and $f_{2k}\notin J_d\cup I$.

By Corollary~\ref{id:cor:orth}, $\langle G_k,y\rangle=0$ for $y\in\{W_d,u,W_d\boxplus u\}$, and Lemma~\ref{id:lem:rect} for $(x,x',y,y')=(G_k,0,W_d,u)$ with Lemma~\ref{rp:lem:inner}(2) gives $\langle G_k\boxplus W_d,u\rangle=\langle W_d,u\rangle$. $1$ is a $d$-block, so by Lemma~\ref{l7:lem:opp}(1) and Lemma~\ref{rp:lem:inner}(2), $V^G_d=W_d\boxplus G_k=G_k\boxplus W_d$. Hence
\[
 \langle V^G_d,u\rangle=\langle W_d,u\rangle,\qquad\langle G_k,u\rangle=0\qquad(d>k).
\]
By Lemma~\ref{l7:lem:low}(4), $\langle G'(e_k),\pi_*u\rangle\ge\langle G_k,u\rangle=0$; by Lemma~\ref{l7:lem:low}(3) for the sequence $(W_d)_d$, tight along $(V^G_d)_d$ (Lemma~\ref{l7:lem:opp}(1)), and $r=0$, $\langle n'_k,\pi_*u\rangle\ge0$. By Lemma~\ref{l7:lem:opp}(2) and Lemma~\ref{gm:lem:split}(2), $\langle\pi_*u,G'(e_k)\rangle+\langle\pi_*u,n'_k\rangle\le0$; so equality holds, and $\pi_*u$ is split.
\end{proof}

\begin{lemma}[Projection of an independent sum]\label{sw:lem:P}
Let $Y,Y'$ be independent variables, $a$ a centred point measurable with respect to $Y'$ and $b$ a point measurable with respect to $Y$. Then $\langle a\boxplus b,y\rangle=\langle b,y\rangle$ for $y\in\mathcal K_Y$, and $P_Y(a\boxplus b)=b$.
\end{lemma}

\begin{proof}
Let $y\in\mathcal K_Y$. The points $a$, $0$ and $a\boxplus0=a$ are centred and measurable with respect to $Y'$, and $b,y$ are measurable with respect to $Y$ (Lemma~\ref{ex:lem:basic}(2),(3), Lemma~\ref{rp:lem:inner}(2)). The second identity of (PC3) for $(a,0,b,y)$ gives $\langle a\boxplus b,y\rangle=\langle a\boxplus b,0\boxplus y\rangle=\langle a,0\rangle+\langle b,y\rangle=\langle b,y\rangle$. Put $v=a\boxplus b$. By Lemma~\ref{rp:lem:metric}(5), for $y\in\mathcal K_Y$,
\[
 \operatorname{dist}(v,y)^2=\|v\|^2+\|y\|^2-2\langle b,y\rangle=\|v\|^2-\|b\|^2+\operatorname{dist}(b,y)^2 .
\]
As $b\in\mathcal K_Y$, $b$ is the unique point of $\mathcal K_Y$ nearest to $v$, so $P_Y(v)=b$ (Lemma~\ref{id:lem:proj}(1)).
\end{proof}

\begin{lemma}[Translates of points close to digit sums]\label{sw:lem:tcent}
In the setting of Lemma~\ref{pj:lem:centre}, put $\Xi=\Xi^N(E)$ and $\Delta=\Delta^N_{(\gamma_i)}(E)$. Then $\Xi$ is centred, and $y\boxplus t\cdot\Xi$ is centred for every $t\ge0$.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{pj:lem:centre}, there is a centred point $\Xi'$ such that $\Xi$ is centred, $\Xi\boxplus\Xi'=0$, $\Delta$ and every invariant point $q$ are split by $(\Xi,\Xi')$ (Proposition~\ref{ex:prop:bd}(b), Corollary~\ref{id:cor:orth}), and $\Delta$ is centred (Lemma~\ref{ex:lem:digit}(3)). For $t=0$ the assertion is Lemma~\ref{pj:lem:centre}.

Let $t>0$ and $q$ invariant. By Lemma~\ref{gm:lem:split}(2), $\langle q,\Xi\rangle+\langle q,\Xi'\rangle=0$, and both terms are $\le0$; so $\langle q,\Xi'\rangle=0$. The pair $(t\cdot\Xi,t\cdot\Xi')$ is opposite ($t\cdot\Xi\boxplus t\cdot\Xi'=t\cdot0=0$, Lemma~\ref{ex:lem:basic}(1)), and by Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{rp:lem:inner}(1) every point split by $(\Xi,\Xi')$ is split by it.

By Lemma~\ref{gm:lem:split}(3), $\Delta_t=\Delta\boxplus t\cdot\Xi$ is split by $(\Xi,\Xi')$, hence by $(t\cdot\Xi,t\cdot\Xi')$, and Lemma~\ref{gm:lem:split}(4) gives $\Delta=\Delta_t\boxplus t\cdot\Xi'$. By Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \langle\Delta,q\rangle=\langle\Delta_t\boxplus t\cdot\Xi',q\rangle\ge\langle\Delta_t,q\rangle+t\langle\Xi',q\rangle=\langle\Delta_t,q\rangle .
\]
By Lemma~\ref{ex:inp:quot}(1), $\operatorname{dist}^\Xi_s(y\boxplus t\cdot\Xi,\Delta_t)=\operatorname{dist}^\Xi_{s+t}(y,\Delta)\to d_\Xi(y,\Delta)=0$ $(s\to\infty)$, so $y\boxplus t\cdot\Xi\simeq_\Xi\Delta_t$. Lemma~\ref{ex:lem:quot} for $(x,y,x',y',u)=(y\boxplus t\cdot\Xi,\Delta_t,0,0,q)$ and Lemma~\ref{ex:lem:digit}(3) give
\[
 \langle y\boxplus t\cdot\Xi,q\rangle\le\langle\Delta_t,q\rangle\le\langle\Delta,q\rangle\le0 .\qedhere
\]
\end{proof}

\begin{lemma}[Exchange of $T_1$ and $T_2$]\label{sw:lem:swap}
Let $\Phi$ satisfy ($\Phi$a) and ($\Phi$b), and let $\alpha\in\Gamma_j$ exchange $e_1$ and $e_2$ and fix $e_k$ $(k\ne1,2)$. Then
\[
 \Phi\boxplus w_2=\alpha\cdot\Phi\boxplus w_1 .
\]
\end{lemma}

\begin{proof}
\emph{Membership.} By ($\Phi$a), $\Phi\in\mathcal M_1(\{0,1\},R')$; by Lemma~\ref{l6:lem:member}(1), $w_k$ is a $(1,R'\mathbb 1_{\{k\}})$-member; by Lemma~\ref{sz:lem:move}, $\alpha\cdot\Phi\in\mathcal M_\alpha(\{0,1\},R')$. By Lemma~\ref{l5:lem:explicit}(2), as $\alpha e_0=e_0$ and $\alpha e_1=e_2$,
\[
 v_{\iota_1}(\alpha,R'\mathbb 1_{\{0,1\}})=R'\cdot\bigl(\mathfrak p(S_{\iota_1,e_0})\boxplus\mathfrak p(S_{\iota_1,e_2})\bigr)=v_{\iota_1}(1,R'\mathbb 1_{\{0,2\}}),
\]
so $\mathcal M_\alpha(\{0,1\},R')=\mathcal M_1(\{0,2\},R')$ by the criterion after \eqref{sz:eq:Mbox}. By \eqref{sz:eq:Mbox}, $\Phi\boxplus w_2$ and $\alpha\cdot\Phi\boxplus w_1$ lie in $\mathcal M_1(\{0,1,2\},R')$, and $\Phi,\alpha\cdot\Phi,w_1,w_2\in\overline{\mathcal S_1}$.

\emph{Images.} By \eqref{l6:eq:iso}, \eqref{l6:eq:N3}, ($\Phi$b) and \eqref{sz:eq:hZ} with $\alpha e_0=e_0$, $\alpha e_1=e_2$,
\[
 \pi_*(\Phi\boxplus w_2)=Z(e_0,e_1)\boxplus g_2,\qquad \pi_*(\alpha\cdot\Phi\boxplus w_1)=\alpha\cdot Z(e_0,e_1)\boxplus g_1=Z(e_0,e_2)\boxplus g_1 .
\]
\emph{Regrouping.} $Z(e_0,e_k)=(g_0\boxplus g_k)\boxplus B(\bar e_0)$ $(k=1,2)$, with all terms in $\mathcal Q$. By \eqref{sw:eq:A} for $(x,y,k)=(g_0\boxplus g_1,B(\bar e_0),2)$, $(g_0,g_1,2)$ and $(g_0\boxplus g_2,B(\bar e_0),1)$,
\[
 Z(e_0,e_1)\boxplus g_2=\bigl((g_0\boxplus g_1)\boxplus g_2\bigr)\boxplus B(\bar e_0)=\bigl((g_0\boxplus g_2)\boxplus g_1\bigr)\boxplus B(\bar e_0)=Z(e_0,e_2)\boxplus g_1 .
\]
By \eqref{l6:eq:iso} on $\overline{\mathcal S_1}$, $\Phi\boxplus w_2=\alpha\cdot\Phi\boxplus w_1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sy:inp:lift}]
Let $P,Q,S,x,u,\Phi$ be as in Proposition~\ref{sy:inp:lift}; by Proposition~\ref{su:prop:interp}, $u$ satisfies (U1), (U2), (U3), (U5). By Lemma~\ref{sz:lem:cent}, $\Phi$ is centred. Put $\gamma=\mathbb 1_S\tau'$, a weight function ($\tau'$ is one by Remark~\ref{fr:rem:step}, and $S$ is Borel), and $q_0=P_{T_0}\Phi\in\mathcal K_{T_0}$.

\emph{Step 1: the identity.} Let $\alpha$ be as in Lemma~\ref{sw:lem:swap}; by \eqref{fr:eq:rho}, $\alpha\cdot T_0=T_0$, $\alpha\cdot T_1=T_2$, so $\alpha\cdot\Phi\in\mathcal K_{(T_0,T_2)}$ (Lemma~\ref{pg:lem:eqv}(2)). $T_2$ is independent of $(T_0,T_1)$ and $T_1$ of $(T_0,T_2)$. By Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{sw:lem:P} for $(Y,Y',a,b)=((T_0,T_1),T_2,w_2,\Phi)$, $P_{(T_0,T_1)}(\Phi\boxplus w_2)=\Phi$.

The cones $\mathcal K_{(T_0,T_1)}$ and $\mathcal K_{(T_1,T_0)}$ agree (the stabilizers agree), and Lemma~\ref{mp:inp:pind}, with $T_1$, $(T_0,T_2)$, $T_0$, $w_1$ and $\alpha\cdot\Phi$ in place of $Z_1$, $Z_3$, $Z$, $x_1$ and $u$ there, gives $P_{(T_0,T_1)}(\alpha\cdot\Phi\boxplus w_1)=w_1\boxplus P_{T_0}(\alpha\cdot\Phi)$.

By Lemma~\ref{pg:lem:eqv}(2), $P_{T_0}(\alpha\cdot\Phi)=\alpha\cdot q_0$, and $\alpha\cdot q_0=q_0$, as $\rho_j(\alpha)\in\mathcal G_{T_0}$ and $q_0\in\mathcal K_{T_0}=\operatorname{Fix}(\mathcal G_{T_0})$. Projecting Lemma~\ref{sw:lem:swap} onto $(T_0,T_1)$ gives
\begin{equation}\label{sw:eq:split}
 \Phi=w_1\boxplus q_0=R'\cdot G^\uparrow(T_1)\boxplus P_{T_0}\Phi .
\end{equation}

\emph{Step 2: the assignment $q$.} Let $L\in\mathfrak E^{(j+1)}_P$. $L$ and $T_0$ are uniform on $R_j$ and depend on finite sets; by (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot T_0=L$; put $q(L)=\sigma\cdot q_0$. If also $\sigma'\cdot T_0=L$, then $\sigma^{-1}\sigma'\in\mathcal G_{T_0}$ fixes $q_0$; so $q(L)$ does not depend on $\sigma$, $q(T_0)=q_0$, and $q(g\cdot L)=g\sigma\cdot q_0=g\cdot q(L)$ $(g\in\mathcal G)$.

By Lemma~\ref{pg:lem:eqv}(2), $q(L)\in\sigma\cdot\mathcal K_{T_0}=\mathcal K_L$. In Steps~3--7 we verify (F1)--(F5) for $q$ with coefficient $R'$ and weight $\gamma$; transport from $T_0$ to $L=\sigma\cdot T_0$ uses that $\sigma$ preserves pairings and distances and commutes with $\boxplus$ and $t\cdot$.

\emph{Step 3: (F1).} Let $r$ be invariant; it is measurable with respect to every variable. The second identity of (PC3) for $(w_1,0,q_0,r)$ ($w_1$, $0$, $w_1\boxplus0=w_1$ centred and measurable with respect to $T_1$; $q_0,r$ measurable with respect to $T_0$), \eqref{sw:eq:split} and Lemma~\ref{rp:lem:inner}(2) give
\[
 \langle q_0,r\rangle=\langle w_1,0\rangle+\langle q_0,r\rangle=\langle w_1\boxplus q_0,0\boxplus r\rangle=\langle\Phi,r\rangle\le0 .
\]
For $L=\sigma\cdot T_0$, $\langle q(L),r\rangle=\langle\sigma\cdot q_0,\sigma\cdot r\rangle=\langle q_0,r\rangle\le0$. So $q$ is equivariant and centred, and $\gamma$ is a weight function.

\emph{Step 4: (F3).} The second identity of (PC3) for $(w_1,0,q_0,G_0)$ gives $\langle\Phi,G_0\rangle=\langle q_0,G_0\rangle$. $\Phi\in\overline{\mathcal S_1}$ by ($\Phi$a) and $G_0\in\mathcal S_1$ by Lemma~\ref{l6:lem:member}(1); by \eqref{l6:eq:iso} and ($\Phi$b), $\langle\Phi,G_0\rangle=\langle Z,G'(e_0)\rangle=\langle G'(e_0),Z\rangle$.

As $g_0,g_1,B(\bar e_0)\in\mathcal Q$, Lemma~\ref{gm:lem:split}(3) for the pair $(G'(e_0),n'_0)$ and $Z=(g_0\boxplus g_1)\boxplus B(\bar e_0)$ give
\[
 \langle G'(e_0),Z\rangle=R'\langle G'(e_0),G'(e_0)\rangle+R'\langle G'(e_0),G'(e_1)\rangle+\langle G'(e_0),B(\bar e_0)\rangle=R'm_G ,
\]
by Lemma~\ref{rp:lem:inner}(1), Lemma~\ref{l7:lem:opp}(2), $\langle G'(e_0),G'(e_1)\rangle=\langle G_0,G_1\rangle=\langle G_0\boxplus0,0\boxplus G_1\rangle=0$ (\eqref{l6:eq:iso}, (PC3) for $(G_0,0,0,G_1)$) and Lemma~\ref{pj:lem:orth}. So $\langle q_0,G_0\rangle=R'\,j\,h(\eta)$, and for $L=\sigma\cdot T_0$, $G^\uparrow(L)=\sigma\cdot G_0$ (equivariance) gives $\langle q(L),G^\uparrow(L)\rangle=R'\,j\,h(\eta)$.

\emph{Step 5: (F2).} Let $\sigma$ be as in (U5), $v=3l'\cdot\mathfrak p(T_2)\boxplus u$ and $a=R'\cdot\mathfrak p(T_2)$. By (U1), $u\in\mathcal K_{(T_0,T_1)}$; $T_2$ is uniform on $R_j$ ($|R_j|\ge2$), depends on a finite set and is independent of $(T_0,T_1)$; $0\le\theta'\le3l'$ and $3l'-\theta'=R'$.

Lemma~\ref{s4:lem:Lshift} (its proof, with Lemma~\ref{s4:inp:split}, uses of the space only that it is a dense filtered space with partition points) and the hypothesis $L_{\theta'}(u)=\Phi$ give $L_{\theta'}(v)=a\boxplus\Phi$.

By (U5) and Lemma~\ref{s2:lem:eqv}(1),
\[
 \sigma\cdot L_{\theta'}(v)=L_{\theta'}(\sigma\cdot v)=L_{\theta'}(v).
\]
As $\sigma\cdot a=a$ (Lemma~\ref{ex:lem:basic}(2)), $\sigma\cdot w_1=R'\cdot G^\uparrow(T_1+T_2)$ and $\sigma\cdot q_0=q(T_0+T_2)$ (Step~2), \eqref{sw:eq:split} gives
\begin{equation}\label{sw:eq:e}
 a\boxplus\bigl(R'\cdot G^\uparrow(T_1+T_2)\boxplus y\bigr)=a\boxplus(w_1\boxplus q_0),\qquad y=q(T_0+T_2).
\end{equation}
By (F2) for $G^\uparrow\in\operatorname{Lift}(1,0)$ (Lemma~\ref{l2:lem:basic}(2)) and Lemma~\ref{ex:lem:basic}(1), $R'\cdot G^\uparrow\preceq R'\cdot\mathfrak p$; as $(T_1,T_2)$ is jointly uniform,
\[
 R'\cdot G^\uparrow(T_1+T_2)\boxplus a=w_1\boxplus a .
\]
The variable $T_0+T_2$ is independent of $(T_1,T_2)$ (bijective image), $y$ is centred and measurable with respect to $T_0+T_2$ (Steps~2,~3), and $w_1$ is centred, measurable with respect to $T_1$ and independent of $(T_0,T_2)$, with $y,q_0,a\in\mathcal K_{(T_0,T_2)}$. By Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{ex:lem:basic}(4), applied with $c=y$ and then with $c=w_1$, the left side of \eqref{sw:eq:e} is
\[
 \bigl(y\boxplus R'\cdot G^\uparrow(T_1+T_2)\bigr)\boxplus a=y\boxplus\bigl(R'\cdot G^\uparrow(T_1+T_2)\boxplus a\bigr)=y\boxplus(w_1\boxplus a)=(w_1\boxplus y)\boxplus a=w_1\boxplus(y\boxplus a),
\]
and the right side is $(w_1\boxplus q_0)\boxplus a=w_1\boxplus(q_0\boxplus a)$. The distance identity of Lemma~\ref{ex:lem:basic}(4) for $c=w_1$ gives
\[
 q(T_0+T_2)\boxplus R'\cdot\mathfrak p(T_2)=q(T_0)\boxplus R'\cdot\mathfrak p(T_2).
\]
Let $(E,E')$ be jointly uniform modulo $p^{j+1}$. By (H2) of Lemma~\ref{md:lem:hom} there is $\sigma'\in\mathcal G$ with $\sigma'\cdot T_0=E$, $\sigma'\cdot T_2=E'$, so $\sigma'\cdot(T_0+T_2)=E+E'$; applying $\sigma'$ gives
\[
 q(E+E')\boxplus R'\cdot\mathfrak p(E')=q(E)\boxplus R'\cdot\mathfrak p(E').
\]
So $q\preceq R'\cdot\mathfrak p$.

\emph{Step 6: (F4).} By Steps~3--5 and Lemma~\ref{l6:lem:member}(1), $q_0$ is a $(1,R'\mathbb 1_{\{0\}})$-member, and $w_1$ is a $(1,R'\mathbb 1_{\{1\}})$-member. By \eqref{sw:eq:split}, \eqref{l6:eq:iso}, ($\Phi$b) and \eqref{sw:eq:A} for $(x,y,k)=(g_0,B(\bar e_0),1)$,
\[
 g_1\boxplus\pi_*q_0=\pi_*\Phi=Z=(g_0\boxplus g_1)\boxplus B(\bar e_0)=(g_0\boxplus B(\bar e_0))\boxplus g_1=g_1\boxplus\omega,\qquad\omega=g_0\boxplus B(\bar e_0)\in\mathcal Q
\]
(Lemma~\ref{rp:lem:inner}(2)).
$q_0\in\mathcal K_{T_0}$ is supported on $\{f_0\}$ (proof of Proposition~\ref{id:prop:pc3}), so $\pi_*q_0$ is split by $(G'(e_1),n'_1)$ (Lemma~\ref{sw:lem:opp}), hence by $(g_1,R'\cdot n'_1)$, and so is $\omega$. Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{rp:lem:inner}(2) give
\[
 \pi_*q_0=(\pi_*q_0\boxplus g_1)\boxplus R'\cdot n'_1=(\omega\boxplus g_1)\boxplus R'\cdot n'_1=\omega=R'\cdot\pi_*G^\uparrow(S_{e_0})\boxplus B^\gamma_F(e_0),
\]
which is (F4).

\emph{Step 7: (F5).} Let $\Xi_k=\Xi^{j+1}(T_k)$, $\Delta_0=\Delta_{R',\gamma}(T_0)$, $\Delta_1=\Delta_{R',0}(T_1)$; so $\Xi=\Xi_0\boxplus\Xi_1$, $\zeta=\Delta_0\boxplus\Delta_1$, and $\Xi_k,\Delta_k$ are centred and measurable with respect to $T_k$ (Lemma~\ref{ex:lem:basic}(2), Lemma~\ref{ex:lem:digit}(3), Lemma~\ref{sw:lem:tcent}).

By Lemma~\ref{l2:lem:basic}, $R'\cdot G^\uparrow\in\operatorname{Lift}(R',0)$, and (F5) at $T_1$ gives $w_1\simeq_{\Xi_1}\Delta_1$. Let $t\ge0$. By Lemma~\ref{sw:lem:tcent} for $(E,N)=(T_1,j+1)$ and $y\in\{w_1,\Delta_1\}$, the points $w_1\boxplus t\cdot\Xi_1$ and $\Delta_1\boxplus t\cdot\Xi_1$ are centred.

By Lemma~\ref{ex:lem:basic}(1), Lemma~\ref{rp:lem:inner}(2), \eqref{sw:eq:split} and the third identity of (PC3) for $(w_1,t\cdot\Xi_1,q_0,t\cdot\Xi_0)$ and $(\Delta_1,t\cdot\Xi_1,\Delta_0,t\cdot\Xi_0)$,
\[
 \Phi\boxplus t\cdot\Xi=(w_1\boxplus t\cdot\Xi_1)\boxplus(q_0\boxplus t\cdot\Xi_0),\qquad \zeta\boxplus t\cdot\Xi=(\Delta_1\boxplus t\cdot\Xi_1)\boxplus(\Delta_0\boxplus t\cdot\Xi_0).
\]
Lemma~\ref{sw:lem:P} for $(Y,Y')=(T_0,T_1)$ and Lemma~\ref{ib:lem:cat}(1) ($P_{T_0}$ is $1$-Lipschitz) give
\[
 d_{\Xi_0}(q_0,\Delta_0)\le\operatorname{dist}(q_0\boxplus t\cdot\Xi_0,\Delta_0\boxplus t\cdot\Xi_0)=\operatorname{dist}\bigl(P_{T_0}(\Phi\boxplus t\cdot\Xi),P_{T_0}(\zeta\boxplus t\cdot\Xi)\bigr)\le\operatorname{dist}(\Phi\boxplus t\cdot\Xi,\zeta\boxplus t\cdot\Xi).
\]
Taking the infimum over $t$ and ($\Phi$d), $d_{\Xi_0}(q_0,\Delta_0)=0$. For $L=\sigma\cdot T_0$, as in Step~6 of the proof of Lemma~\ref{pj:lem:cut}, $\sigma\cdot\Xi_0=\Xi^{j+1}(L)$, $\sigma\cdot\Delta_0=\Delta_{R',\gamma}(L)$ and $q(L)=\sigma\cdot q_0\simeq_{\Xi^{j+1}(L)}\Delta_{R',\gamma}(L)$. This is (F5) for $(R',\gamma)$, as the weights of $\Delta_{R',\gamma}$ are those of (F5).

Hence $q\in\operatorname{Lift}(R',\mathbb 1_S\tau')$, $q(T_0)=P_{T_0}\Phi$, and \eqref{sw:eq:split} is the identity.
\end{proof}


\subsection{The lower bound for step data}\label{sv:sss:datum}
We prove Proposition~\ref{sv:prop:datum}. We record the equivariance of $\Delta^\flat$ and its orthogonality to $G^\uparrow$ at one variable (Lemma~\ref{su:lem:flat}), bound the pairing of a bundle point with a sum of two bundle points in independent directions (Lemma~\ref{sv:lem:bpair}), extend the orthogonality of Lemma~\ref{pj:lem:orth} to the points $G'(e_k)$ (Lemma~\ref{sv:lem:orth}), split $u_m(x,c)$ into a member and a multiple of $\Delta^\flat$ whose images under $\pi_*$ add, and compute the image of the member.

We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l5:sss:cone}--\ref{l9:sss:calc} and \S\ref{lt:sss:pair}: $\mathsf O=(\mathfrak N,B)$, $V_d=V^G_d$, $m_G=j\,h(\eta)$, $x_0=G^\uparrow$, $x_1=\mathcal EG$, $\Delta^\flat=\Delta^\flat_{\eta,l}$, $E_k=S_{e_k}$; $h\in\Gamma_j$ acts on $\mathfrak W'$ by $\rho_j(h)$ and on $\mathcal N$ as in \S\ref{l6:sss:member}, by isometries fixing $0$ and commuting with $\boxplus$ and $t\cdot$, hence preserving $\langle\cdot,\cdot\rangle$ (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:metric}(5)). (PC1)--(PC3) hold for $(\mathfrak W',F)$ (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}). The second identity of (PC3) for $(x,x',y,y')=(x,0,0,y)$ gives
\begin{equation}\label{sv:eq:orth}
 \langle x,y\rangle=0
\end{equation}
for independent $Z,Z'$, $x$ centred and measurable with respect to $Z$, and $y$ measurable with respect to $Z'$.

\begin{lemma}[The point $\Delta^\flat$]\label{su:lem:flat}
Let $E,L\in\mathfrak E^{(j+1)}_P$ and $h'\in\mathcal G$. Then $h'\cdot\Delta^\flat(E)=\Delta^\flat(h'\cdot E)$ and $\langle x_0(L),\Delta^\flat(L)\rangle=0$.
\end{lemma}

\begin{proof}
For $i<j$, $\delta_i((h'\cdot E)^\flat)=h'\cdot\delta_i(E^\flat)$, as both sides are the same function of the value of $E$, composed with $h'^{-1}$; so (D1) and Lemma~\ref{rp:lem:inner}(6) give the first assertion. If $j=0$, then $x_0=0$ (proof of Lemma~\ref{l2:lem:basic}(2)) and the pairing is $0$ (Lemma~\ref{rp:lem:inner}(1)).

Let $j\ge1$. $\Delta^\flat(L)$ is measurable with respect to $L^\flat$, a function of $L$, hence with respect to $L$ (Lemma~\ref{ex:lem:basic}(2)). Lemma~\ref{l8:lem:aux}(1) for $x=x_0$, $u=\Delta^\flat(L)$, and Lemma~\ref{l8:lem:aux}(2) for $x=x_0\preceq\mathfrak p$, $y=x_1$ (Lemma~\ref{l5:lem:G}(1), Lemma~\ref{l8:lem:ext}(2)) give $\langle x_0(L),\Delta^\flat(L)\rangle\ge0$ and $\langle x_0(L),x_1(L)\rangle\ge m_G$. By \eqref{l8:eq:compl}, Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{l5:lem:G}(1),
\[
 m_G=\langle x_0(L),\mathfrak p(L)\rangle=\bigl\langle x_0(L),x_1(L)\boxplus\Delta^\flat(L)\bigr\rangle\ge\langle x_0(L),x_1(L)\rangle+\langle x_0(L),\Delta^\flat(L)\rangle\ge m_G ,
\]
so $\langle x_0(L),\Delta^\flat(L)\rangle=0$.
\end{proof}

\begin{lemma}[Pairing with two bundle points]\label{sv:lem:bpair}
Let $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$ be a bundle over a filtered space $\mathfrak W$ over $K$, $\delta,\beta,\gamma$ weight functions with $\delta\le\beta$ and $\delta\le\gamma$, and $d,d'\in V$ linearly independent. Then
\[
 \bigl\langle B^\delta_F(d),\ B^\beta_F(d')\boxplus B^\gamma_F(d+d')\bigr\rangle\ge\int\delta^2\,dm_B .
\]
\end{lemma}

\begin{proof}
$\beta-\delta$ and $\gamma-\delta$ are weight functions. Let $h\in G_p$ with $he_0=d'$, $he_1=d+d'$. It exists, as in the proof of Corollary~\ref{wl:cor:norm}: $d'$ and $d+d'$ lie in $V_{<n}$ for some $n$ and are linearly independent, since $ad'+b(d+d')=bd+(a+b)d'=0$ implies $b=a+b=0$ by the independence of $d,d'$.

Take $\nu$, $C$, $a_\eta,b_\eta$ as in Lemma~\ref{gn:lem:rep} for $\Gamma_0=\{\delta,\beta-\delta,\gamma-\delta\}$, and write $\mathcal P=\mathcal P_C$. By Lemma~\ref{wf:lem:basic}(2), Lemma~\ref{gn:lem:rep}(1) and \eqref{gn:eq:PC},
\[
\begin{aligned}
 Y:=X^\beta_F(e_0)\boxplus X^\gamma_F(e_1)&=\mathcal P(a_\delta+a_{\beta-\delta})\boxplus\mathcal P(-b_\delta-b_{\gamma-\delta})=\mathcal P(a_\delta-b_\delta)\boxplus\mathcal P(a_{\beta-\delta}-b_{\gamma-\delta})\\
 &=V^\delta\boxplus\bigl(X^{\beta-\delta}_F(e_0)\boxplus X^{\gamma-\delta}_F(e_1)\bigr),\qquad V^\delta=X^\delta_F(e_0)\boxplus X^\delta_F(e_1).
\end{aligned}
\]
Put $z=X^\delta_F(d_{-1})$, $d_{-1}=e_0-e_1$; $-1\in\F_p\smallsetminus\{0\}$, so $-1\notin\{0,\infty\}$, and $d_0=e_0$, $d_\infty=e_1$. Lemma~\ref{wm:lem:gram}(1) and Lemma~\ref{rp:lem:inner}(3) (twice) give
\[
 \langle z,Y\rangle\ge\langle z,V^\delta\rangle+\langle z,X^{\beta-\delta}_F(d_0)\rangle+\langle z,X^{\gamma-\delta}_F(d_\infty)\rangle=\int\delta^2\,dm+0+0 .
\]
By (X1), (X2),
\[
 \begin{gathered}
 h\cdot X^\eta_F(e_0)=X^\eta_F(d'),\qquad h\cdot X^\eta_F(e_1)=X^\eta_F(d+d'),\\
 h\cdot z=X^\delta_F(-d)=X^\delta_F(d).
 \end{gathered}
\]
As $h\cdot$ and $\phi_*$ commute with $\boxplus$ and preserve $\langle\cdot,\cdot\rangle$ (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{mp:lem:interp}(1)),
\[
 \bigl\langle B^\delta_F(d),B^\beta_F(d')\boxplus B^\gamma_F(d+d')\bigr\rangle=\bigl\langle\phi_*(h\cdot z),\phi_*(h\cdot Y)\bigr\rangle=\langle z,Y\rangle\ge\int\delta^2\,dm_B .\qedhere
\]
\end{proof}

\begin{lemma}[Orthogonality at all coordinates]\label{sv:lem:orth}
Let $k\in\N$, $\gamma$ a weight function and $0\ne d\in V$. Then $\langle G'(e_k),B^\gamma_F(d)\rangle=0$.
\end{lemma}

\begin{proof}
For $k=0$ this is Lemma~\ref{pj:lem:orth}. Let $k\ge1$ and $\tau\in\Gamma_j$ the exchange of $e_0,e_k$ (fixing $e_l$, $l\ne0,k$); $\tau^2=1$ and $\bar\tau\in G_p$ is the exchange of $e_0,e_k$ in $V$. By \eqref{fr:eq:rho}, the equivariance of $G^\uparrow$ (Lemma~\ref{l5:lem:G}(1)) and \eqref{l6:eq:N3},
\[
 G'(e_k)=\pi_*G^\uparrow(\tau\cdot E_0)=\tau\cdot G'(e_0).
\]

Let $a\in V_j$ with $\bar a=\bar\tau d$; by Proposition~\ref{l7:prop:equiv},
\[
 \tau\cdot B^\gamma_F(\bar\tau d)=B^\gamma_F(\overline{\tau(a)})=B^\gamma_F(d).
\]
Hence $\langle G'(e_k),B^\gamma_F(d)\rangle=\langle\tau\cdot G'(e_0),\tau\cdot B^\gamma_F(\bar\tau d)\rangle=\langle G'(e_0),B^\gamma_F(\bar\tau d)\rangle=0$ by Lemma~\ref{pj:lem:orth}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sv:prop:datum}]
Put
\[
 \begin{gathered}
 L=E_0+E_m,\qquad \delta=c\wedge\beta,\qquad u=u_m(x,c)=x(E_m)\boxplus c\cdot\mathfrak p(L),\\
 w=w(c,\delta)=c\cdot G'(e_0)\boxplus B^\delta_F(e_0).
 \end{gathered}
\]
By (F1), $\beta$ is a weight function, so $\delta$ is one, and $\delta\le c$, $\delta\le\beta$. Let $g\in\Gamma_j$ with $g(e_0)=e_0+e_m$, $g(e_k)=e_k$ $(k\ne0)$ (Lemma~\ref{pj:lem:member}(3)), so $L=S_{g(e_0)}=g\cdot E_0$ and $E_m=S_{g(e_m)}$ by \eqref{fr:eq:rho}.

For $d>m$ the family $(L,E_1,\dots,E_{d-1})$ is a bijective image of $(E_0,\dots,E_{d-1})$, hence jointly uniform; so $L$ is independent of $(E_k)_{1\le k<d}$, in particular of $E_m$ ($1\le m<d$). Also $(L,E_0)$ is the image of the jointly uniform pair $(E_0,E_m)$ under the bijection $(s,t)\mapsto(s+t,s)$, hence jointly uniform, and $L$ is independent of $E_0$.

\emph{Step 1: splitting.} Put
\[
 a=x(E_m)\boxplus c\cdot x_1(L),\qquad b=c\cdot\Delta^\flat(L).
\]
By \eqref{l8:eq:compl} and Lemma~\ref{ex:lem:basic}(1), $c\cdot\mathfrak p(L)=c\cdot x_1(L)\boxplus b$. The point $x(E_m)$ is centred (F1) and measurable with respect to $E_m$ (equivariance), $x_1(L)$ is measurable with respect to $L$ (Lemma~\ref{l8:lem:ext}(1)), and $\Delta^\flat(L)=\Delta^j_{1-\gamma_{\eta,l}}(L^\flat)$ is measurable with respect to $L$, as each $\Gamma_{1-\gamma_{\eta,l}}(\delta_i(L^\flat))$ is measurable with respect to $\delta_i(L^\flat)$, a function of $L$ (Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{ex:lem:basic}(2)). Lemma~\ref{ex:lem:basic}(4) for $(Z,Z')=(E_m,L)$ gives $u=a\boxplus b$.

\emph{Step 2: $\pi_*u=\pi_*a\boxplus\pi_*b$.} By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic}) and Lemma~\ref{l2:lem:basic}(1), $c\cdot x_1\in\operatorname{Lift}(c,c)$ (constant weight $c$). By Lemma~\ref{l6:lem:member}(1),(2), $x(E_m)$, $(c\cdot x_1)(L)$ are $(g,\varrho\mathbb 1_{\{m\}})$-, $(g,c\mathbb 1_{\{0\}})$-members and $a$ is a $(g,\beta')$-member, $\beta'=\varrho\mathbb 1_{\{m\}}+c\mathbb 1_{\{0\}}$; $u=u_m(x,c)$ is a $(1,\beta')$-member by Lemma~\ref{pj:lem:member}(2), hence a $(g,\beta')$-member by Lemma~\ref{pj:lem:member}(3).

Let $d>m$ be large. Then $\langle V_d,u\rangle=\langle V_d,a\rangle=m_G(\varrho+c)$. As $g$ is a $d$-block, Lemma~\ref{l5:lem:G}(4) gives $V_d=\boxplus_{k<d}x_0(S_{g(e_k)})$, the family $(S_{g(e_k)})_{k<d}$ is jointly uniform with $S_{g(e_0)}=L$, and $b$ is measurable with respect to $L$; Lemma~\ref{l5:lem:G}(2), Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{su:lem:flat} give
\[
 \langle V_d,b\rangle=\langle x_0(L),b\rangle=c\,\langle x_0(L),\Delta^\flat(L)\rangle=0 .
\]
So $\delta_{V_d}(a,b)=\langle V_d,a\boxplus b\rangle-\langle V_d,a\rangle-\langle V_d,b\rangle=0$ for all large $d$, and Proposition~\ref{l4:prop:iso}(1),(2) gives $\pi_*u=\pi_*a\boxplus\pi_*b$.

\emph{Step 3: the image of $a$.} Let $\tau\in\Gamma_j$ be the exchange of $e_0,e_m$ and $h\in\Gamma_j$ with $h(e_0)=e_0+e_m$, $h(e_1)=e_m$ ($h=g$ if $m=1$; for $m\ge2$, $h(e_m)=e_1$ and $h(e_l)=e_l$ otherwise). By \eqref{l6:eq:iso} on $\overline{\mathcal S_g}$ and Lemma~\ref{l6:lem:value} (for $x$ and $\tau$, for $c\cdot x_1$ and $g$), with $B_1=B^\beta_F(\bar e_m)$, $B_2=B^c_F(\bar e_0+\bar e_m)$,
\[
 \pi_*a=\bigl(\varrho\cdot G'(e_m)\boxplus B_1\bigr)\boxplus\bigl(c\cdot G'(e_0+e_m)\boxplus B_2\bigr)=\bigl(c\cdot G'(h(e_0))\boxplus B_2\bigr)\boxplus\bigl(\varrho\cdot G'(h(e_1))\boxplus B_1\bigr),
\]
and Proposition~\ref{l7:prop:orth}(2) gives
\[
 \pi_*a=\bigl(c\cdot G'(e_0+e_m)\boxplus\varrho\cdot G'(e_m)\bigr)\boxplus(B_2\boxplus B_1).
\]
By Lemma~\ref{l2:lem:basic}(1),(2), $c\cdot x_0\in\operatorname{Lift}(c,0)$, $\varrho\cdot x_0\in\operatorname{Lift}(\varrho,0)$, and $B^0_F=0$ (Lemma~\ref{wf:lem:basic}(1)), so the bundle hypothesis of Lemma~\ref{l6:lem:core} for $(c\cdot x_0,\varrho\cdot x_0)$ and $1\in\N$ holds; applied to the jointly uniform pair $(E_0,E_m)$ in place of the pair of that lemma, and with $E_0+E_m=S_{e_0+e_m}=L$, it gives
\[
 c\cdot x_0(L)\boxplus\varrho\cdot x_0(E_m)=c\cdot x_0(E_0)\boxplus\varrho\cdot x_0(E_m).
\]

The summands on the left are $(g,\cdot)$-members, those on the right $(1,\cdot)$-members (Lemma~\ref{l6:lem:member}(1)); by \eqref{l6:eq:iso} on $\overline{\mathcal S_g}$ and on $\overline{\mathcal S_1}$ and \eqref{l4:eq:pilip},
\[
 c\cdot G'(e_0+e_m)\boxplus\varrho\cdot G'(e_m)=\pi_*\bigl(c\cdot x_0(L)\boxplus\varrho\cdot x_0(E_m)\bigr)=c\cdot G'(e_0)\boxplus\varrho\cdot G'(e_m).
\]
With Step~2,
\begin{equation}\label{sv:eq:image}
 \pi_*u=\Bigl(\bigl(c\cdot G'(e_0)\boxplus\varrho\cdot G'(e_m)\bigr)\boxplus(B_2\boxplus B_1)\Bigr)\boxplus\pi_*b .
\end{equation}

\emph{Step 4: pairings.} By Lemma~\ref{rp:lem:inner}(1),(3), $\langle\pi_*u,w\rangle\ge c\langle G'(e_0),\pi_*u\rangle+\langle B^\delta_F(e_0),\pi_*u\rangle$, and for every point $z$ of $\mathcal N$, \eqref{sv:eq:image} gives
\[
 \langle z,\pi_*u\rangle\ge c\langle z,G'(e_0)\rangle+\varrho\langle z,G'(e_m)\rangle+\langle z,B_2\boxplus B_1\rangle+\langle z,\pi_*b\rangle .
\]
For $z=G'(e_0)$: $\langle z,G'(e_0)\rangle=m_G$ (Lemma~\ref{l7:lem:opp}(2)); by Lemma~\ref{l7:lem:low}(4) and \eqref{sv:eq:orth}, $\langle z,G'(e_m)\rangle\ge\langle x_0(E_0),x_0(E_m)\rangle=0$ and $\langle z,\pi_*b\rangle\ge c\langle x_0(E_0),\Delta^\flat(L)\rangle=0$ ($x_0(E_0)$ is centred, Lemma~\ref{l5:lem:G}(1)); by Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{pj:lem:orth}, $\langle z,B_2\boxplus B_1\rangle\ge0$. So $\langle G'(e_0),\pi_*u\rangle\ge c\,m_G$.

For $z=B^\delta_F(e_0)$: $\langle z,G'(e_0)\rangle=\langle z,G'(e_m)\rangle=0$ (Lemma~\ref{sv:lem:orth}); Lemma~\ref{sv:lem:bpair} for $(d,d')=(\bar e_0,\bar e_m)$ and $(\delta,\beta,c)$ gives $\langle z,B_2\boxplus B_1\rangle\ge\int\delta^2\,dm_B$. By Lemma~\ref{su:lem:flat}, $h'\cdot\Delta^\flat(E)=\Delta^\flat(h'\cdot E)$ for $h'\in\mathcal G$ and $E\in\mathfrak E^{(j+1)}_P$.

As $\rho_j(g)\in\mathcal G$ (\S\ref{fr:sss:step}) and $L=g\cdot E_0$, $\Delta^\flat(L)=g\cdot\Delta^\flat(E_0)$; by \eqref{l4:eq:pilip}, \eqref{l6:eq:N3} and Proposition~\ref{l7:prop:equiv} for $g^{-1}$,
\[
 \langle z,\pi_*b\rangle=c\,\bigl\langle B^\delta_F(e_0),g\cdot\pi_*\Delta^\flat(E_0)\bigr\rangle=c\,\bigl\langle B^\delta_F\bigl(\overline{g^{-1}(e_0)}\bigr),\pi_*\Delta^\flat(E_0)\bigr\rangle\ge0
\]
by Lemma~\ref{lt:lem:lower}(1). So $\langle B^\delta_F(e_0),\pi_*u\rangle\ge\int\delta^2\,dm_B$, and
\[
 \langle\pi_*u,w\rangle\ge c\cdot c\,m_G+\int\delta^2\,dm_B=c^2m_G+\int(c\wedge\beta)^2\,dm_B .\qedhere
\]
\end{proof}

\subsection{The approximants}\label{sq:sss:approx}
We prove Proposition~\ref{sq:prop:approx}. We show that the factor point $\theta_F$ is a member (Lemma~\ref{sq:lem:theta}), write $n_i$ as a moved copy of $\theta_F$ (Lemma~\ref{sq:lem:n}), and bound the pairings of $\pi_*\theta_F$ with $G'(e_0)\boxplus G'(e_1)$ and with $B^{\mathbb 1_S\tau'}_F(e_0)$ (Lemma~\ref{sq:lem:pair}).

We work in the setting of \S\ref{sx:sss:sub} with the notation of \S\S\ref{l5:sss:cone}--\ref{l6:sss:member} and \S\ref{lt:sss:pair}: $V'=G'(e_0)\boxplus G'(e_1)$, $\psi=B^{\mathbb 1_S\tau'}_F(e_0)$, $n'=\theta_{\{f_0\}}$, and $f_l=f^{(q_j)}_l$; $T_k$ depends on $F_k=\{f_{2k}\}$, so $F=\{f_0,f_2\}$. For $i\in\N$ put $a=2i+2$, $b=2i+3$, $F'=\{f_{2a},f_{2b}\}$ (so $I_i=F\cup F'$, $F\cap F'=\varnothing$), $Y=(T_0,T_1)$, $W=(T_a,T_b)$ and $Y_i=(T_0+T_a,T_1+T_b)$, and let $h_i\in\Gamma_j$ and $\tau\in\Gamma_j$ be given by
\begin{equation}\label{sq:eq:h}
 \begin{gathered}
 h_i(e_a)=e_0+e_a,\quad h_i(e_b)=e_1+e_b,\quad h_i(e_k)=e_k\ (k\ne a,b);\\ \tau(e_0)=e_1,\quad \tau(e_1)=e_0,\quad \tau(e_k)=e_k\ (k\ge2).
 \end{gathered}
\end{equation}
Then $h_i^{-1}(e_a)=e_a-e_0$, $h_i^{-1}(e_b)=e_b-e_1$, $\tau^{-1}=\tau$, and $\rho=\rho_j(h_i)$ changes only $\omega_{f_{2a}},\omega_{f_{2b}}$ through functions of $\omega|_{I_i}$, so $\rho$ acts through $I_i$; $\rho_j(\tau)$ exchanges $\omega_{f_0}$ and $\omega_{f_2}$. By \eqref{fr:eq:rho},
\begin{equation}\label{sq:eq:rhoT}
 \rho\cdot T_0=T_0,\quad \rho\cdot T_1=T_1,\quad \rho\cdot W=Y_i,\qquad \rho_j(\tau)\cdot T_0=T_1,\quad \rho_j(\tau)\cdot T_1=T_0 .
\end{equation}

\begin{lemma}[The factor point of $F$]\label{sq:lem:theta}
$\theta_F=\theta_{\{f_0\}}\boxplus\theta_{\{f_2\}}=v_{\iota_2}(1,-\mathbb 1_{\{0,1\}})$, and $\theta_F$ is a $(1,-\mathbb 1_{\{0,1\}})$-member. Likewise $\theta_{\{f_0\}}$ is a $(1,-\mathbb 1_{\{0\}})$-member, $\theta_{\{f_2\}}$ is a $(1,-\mathbb 1_{\{1\}})$-member, and $\theta_{\{f_2\}}=\rho_j(\tau)\cdot\theta_{\{f_0\}}$.
\end{lemma}

\begin{proof}
Let $s\in\{\{0,1\},\{0\},\{1\}\}$, $\beta=-\mathbb 1_s$ and $F_s=\{f_{2l}:l\in s\}$. By Definition~\ref{l5:def:cone}(1), $n'_{\iota,1,l}=\theta_{\{f_{\iota(l)}\}}$ and, with Lemma~\ref{ex:lem:fpair}(2),
\[
 v_{\iota_2}(1,\beta)=\mathop{\boxplus}_{l\in s}\theta_{\{f_{2l}\}}=\theta_{F_s},\qquad v_{\iota_1}(1,\beta)=\mathop{\boxplus}_{l\in s}\theta_{\{f_{2l+1}\}}=\theta_{F^1_s},\qquad F^1_s=\{f_{2l+1}:l\in s\}.
\]
Let $d\ge2$ and $I_2=I_{\iota_2}(d)\supseteq F_s$. (K1): $\theta_{F_s}$ is supported on $F_s$ (Lemma~\ref{ex:lem:fpair}(1)). (K2): Lemma~\ref{ex:inp:box}. (K3): put $A=F_s\cup F^1_s$; by Lemma~\ref{ex:lem:fpair}(2), $\theta_{F_s}\boxplus v_{\iota_1}(1,\beta)=\theta_A$. Let $\sigma$ be a shear for $d$ and $\sigma=t^{-1}$ as in Definition~\ref{l5:def:cone}(2).

For each $l$, $t(\omega)|_{\{f_{2l},f_{2l+1}\}}$ depends only on $\omega|_{\{f_{2l},f_{2l+1}\}}$, and $t$ fixes the other coordinates; as $A$ is a union of such pairs, $t$ and $t^{-1}$ map every class of $\pi_A$ and of $\pi^A$ onto a class of the same partition.

As in the proof of (K2) in Lemma~\ref{sz:lem:move}, $\sigma x_A=x_A$, and (P1) gives $\sigma\cdot\theta_A=F(\sigma x_A)=\theta_A$. Proposition~\ref{l5:prop:upper} gives $\langle V^G_d,\theta_{F_s}\rangle=m_G\sum_l\beta(l)$. So $\theta_{F_s}$ is a $(1,\beta)$-member.

$\rho_j(\tau)$ maps the classes of $\pi_{\{f_0\}}$, $\pi^{\{f_0\}}$ onto those of $\pi_{\{f_2\}}$, $\pi^{\{f_2\}}$; so $\rho_j(\tau)x_{\{f_0\}}=x_{\{f_2\}}$ and $\rho_j(\tau)\cdot\theta_{\{f_0\}}=\theta_{\{f_2\}}$ by (P1).
\end{proof}

\begin{lemma}[The points $n_i$]\label{sq:lem:n}
Let $i\in\N$ and $\rho=\rho_j(h_i)$. Then $\mathfrak p(W)\boxplus\theta_{I_i}=\theta_F$, $n_i=\rho\cdot\theta_F$, and $n_i$ is a $(1,-\mathbb 1_{\{0,1\}})$-member.
\end{lemma}

\begin{proof}
$W$ is a bijective function of $\Omega_{F'}$ (\S\ref{l5:sss:cone}), so $\mathfrak p(W)=\mathfrak p(\Omega_{F'})=\eta_{F'}$. By Lemma~\ref{ex:lem:fpair}(2),(3), $\theta_{I_i}=\theta_F\boxplus\theta_{F'}$ and $\theta_F$ is split by $(\eta_{F'},\theta_{F'})$, an opposite pair (Lemma~\ref{ex:lem:fpair}(1)); Lemma~\ref{gm:lem:split}(4) and Lemma~\ref{rp:lem:inner}(2) give
\[
 \mathfrak p(W)\boxplus\theta_{I_i}=(\theta_F\boxplus\theta_{F'})\boxplus\eta_{F'}=\theta_F .
\]
As $\rho$ acts through $I_i$, $\rho\cdot\theta_{I_i}=\theta_{I_i}$ \eqref{s2:eq:gK}; by Lemma~\ref{ex:lem:basic}(2) and \eqref{sq:eq:rhoT}, $\rho\cdot\mathfrak p(W)=\mathfrak p(Y_i)$. Since $\rho$ commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)),
\[
 \rho\cdot\theta_F=\rho\cdot\mathfrak p(W)\boxplus\rho\cdot\theta_{I_i}=\mathfrak p(Y_i)\boxplus\theta_{I_i}=n_i .
\]
By Lemmas~\ref{sq:lem:theta} and~\ref{sz:lem:move} ($(g,h)=(1,h_i)$), $n_i$ is an $(h_i,\beta)$-member, $\beta=-\mathbb 1_{\{0,1\}}$. By Definition~\ref{l5:def:cone}(1), $v_{\iota_1}(h_i,\beta)=\boxplus_{l\le1}\rho^{\iota_1}(h_i)\cdot\theta_{\{f_{2l+1}\}}$; $\rho^{\iota_1}(h_i)$ acts through $\{f_{2a+1},f_{2b+1}\}$, disjoint from $\{f_1\},\{f_3\}$, so it fixes $\theta_{\{f_1\}},\theta_{\{f_3\}}$ and $v_{\iota_1}(h_i,\beta)=v_{\iota_1}(1,\beta)$. Lemma~\ref{l6:lem:member}(3) gives the last assertion.
\end{proof}

\begin{lemma}[Pairings of $\pi_*\theta_F$]\label{sq:lem:pair}
\[
 \pi_*\theta_F=\pi_*n'\boxplus\rho_j(\tau)\cdot\pi_*n',\qquad \langle V',\pi_*\theta_F\rangle\ge-2m_G,\qquad \langle\psi,\pi_*\theta_F\rangle\ge-\int\mathbb 1_S\tau'\,dm_B .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{sq:lem:theta}, $n'=\theta_{\{f_0\}}$ is a $(1,-\mathbb 1_{\{0\}})$-member and $\rho_j(\tau)\cdot n'=\theta_{\{f_2\}}$ is a $(1,-\mathbb 1_{\{1\}})$-member, both in $\mathcal S_1$; \eqref{l6:eq:iso} and \eqref{l6:eq:N3} give the first identity.

Write $\tau\cdot y=\rho_j(\tau)\cdot y$ on $\mathcal N$; $\tau$ preserves pairings (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:metric}(5)) and $\tau^2=1$. By Lemma~\ref{rp:lem:inner}(3), for every point $y$ of $\mathcal N$,
\begin{equation}\label{sq:eq:split}
 \langle y,\pi_*\theta_F\rangle\ge\langle y,\pi_*n'\rangle+\langle\tau\cdot y,\pi_*n'\rangle .
\end{equation}
\emph{The point $V'$.} By \eqref{sq:eq:rhoT}, the equivariance of $G^\uparrow$ and \eqref{l6:eq:N3}, $\tau\cdot G'(e_0)=G'(e_1)$, $\tau\cdot G'(e_1)=G'(e_0)$, so $\tau\cdot V'=V'$. By the equivariance of $x_0=G^\uparrow$ and \eqref{sq:eq:rhoT}, $x_0(T_1)=\rho_j(\tau)\cdot x_0(T_0)$. \emph{This point is centred:} $x_0(T_0)$ is centred (Lemma~\ref{lt:lem:dec}(1), $T_0=E_0$), and for an invariant point $w$, as $\rho_j(\tau)$ preserves pairings (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{rp:lem:metric}(5)) and $\rho_j(\tau)^{-1}\cdot w=w$,\[\langle x_0(T_1),w\rangle=\bigl\langle\rho_j(\tau)\cdot x_0(T_0),\rho_j(\tau)\cdot w\bigr\rangle=\langle x_0(T_0),w\rangle\le0 .\]\emph{It is supported on $\{f_2\}$:} it is measurable with respect to $T_1$ ((F1) for $G^\uparrow$, Lemma~\ref{l2:lem:basic}(2), Lemma~\ref{ex:lem:basic}(3)), and $T_1$ depends on $\{f_2\}$; hence it is supported on $\{f_2\}$ (proof of Lemma~\ref{l5:lem:explicit}(1)).

As $f_0\notin\{f_2\}$, it is split by $(n,n')$, $n=\mathfrak p(T_0)=\eta_{\{f_0\}}$ (Lemma~\ref{ex:lem:fpair}(3)). $n$ is measurable with respect to $T_0$ (Lemma~\ref{ex:lem:basic}(2)), $x_0(T_1)$ with respect to $T_1$, and $T_0,T_1$ are independent (Lemma~\ref{ex:lem:prob}(2)); by Lemma~\ref{l7:lem:low}(4), Lemma~\ref{gm:lem:split}(2) and \eqref{sv:eq:orth},
\[
 \langle G'(e_1),\pi_*n'\rangle\ge\langle x_0(T_1),n'\rangle=-\langle x_0(T_1),n\rangle=0 .
\]
With Lemma~\ref{lt:lem:img}, $\langle V',\pi_*n'\rangle\ge\langle G'(e_0),\pi_*n'\rangle+\langle G'(e_1),\pi_*n'\rangle\ge-m_G$, and \eqref{sq:eq:split} gives $\langle V',\pi_*\theta_F\rangle\ge2\langle V',\pi_*n'\rangle\ge-2m_G$.

\emph{The point $\psi$.} Put $\beta=\mathbb 1_S\tau'$, a weight function, and $\psi'=B^\beta_F(e_1)=\tau\cdot\psi$ (Proposition~\ref{l7:prop:equiv}). By Lemmas~\ref{lt:lem:img} and~\ref{lt:lem:lower}(2), $\pi_*n'=(w_1\boxplus N')\boxplus\pi_*u_2$. In the notation of \S\ref{lt:sss:pair}, $\psi=z_\beta$; by Lemma~\ref{rp:lem:inner}(3) (twice), \eqref{lt:eq:bundle}, Corollary~\ref{l7:cor:half} for $y=N'$ as in the proof of Proposition~\ref{l7:prop:orth}(1) ($\langle\psi,N'\rangle\ge0$) and Lemma~\ref{lt:lem:lower}(1) for $u=u_2$, $\gamma=\beta$, $d=e_0$,\[\langle\psi,\pi_*n'\rangle\ge\langle\psi,w_1\rangle+\langle\psi,N'\rangle+\langle\psi,\pi_*u_2\rangle\ge-\int\beta\,dm_B+0+0 .\]None of these uses Proposition~\ref{mr:inp:nodes}. By Lemma~\ref{rp:lem:inner}(3),
\[
 \langle\psi',\pi_*n'\rangle\ge\langle\psi',w_1\rangle+\langle\psi',N'\rangle+\langle\psi',\pi_*u_2\rangle\ge0:
\]
$\langle\psi',w_1\rangle=\langle B^\beta_F(d_\infty),B^1_H(\varphi_\infty)\rangle=0$ by $\phi_*$ and Lemma~\ref{wm:lem:gram}(1) for $s=t=\infty$, as in \eqref{lt:eq:bundle} ($d_\infty=e_1$, $\varphi_\infty=e^*_0$, \S\ref{mp:sss:defs}); $\langle\psi',N'\rangle\ge0$ by the proof of Proposition~\ref{l7:prop:orth}(1); $\langle\psi',\pi_*u_2\rangle\ge0$ by Lemma~\ref{lt:lem:lower}(1). Then \eqref{sq:eq:split} gives the last inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sq:prop:approx}]
Let $i\in\N$, $\rho=\rho_j(h_i)$ and $\beta=\mathbb 1_S\tau'$.

(1) By Lemma~\ref{sq:lem:n} and Lemma~\ref{pj:lem:member}(1), $\theta'\cdot n_i$ is a $(1,-\theta'\mathbb 1_{\{0,1\}})$-member; by (U2) and Lemma~\ref{l6:lem:member}(2), $z_i$ is a $(1,(3l'-\theta')\mathbb 1_{\{0,1\}})=(1,R'\mathbb 1_{\{0,1\}})$-member.

(2) By \eqref{sq:eq:rhoT}, $\rho\in\mathcal G_Y$, so $\rho\cdot u=u$ by (U1), and $\rho\cdot Y=Y$. With Lemma~\ref{sq:lem:n} and Lemma~\ref{rp:lem:inner}(6), $z_i=\rho\cdot(u\boxplus\theta'\cdot\theta_F)$, and \eqref{zc:eq:Peqv} gives $P_Yz_i=\rho\cdot P_Y(u\boxplus\theta'\cdot\theta_F)$.

Here $\mathcal C_V=\mathcal K_V$ is the closed cone of points measurable with respect to a variable $V$ (\S\ref{zc:sss:zero}, Definition~\ref{ex:def:meas}). $Y$ is a bijective function of $\Omega_F$, so $\mathcal C_Y=\mathcal C_{\Omega_F}$ and $P_Y=P_{\Omega_F}$; $u\in\mathcal C_Y$ is supported on the finite set $F$, and the second assertion of Lemma~\ref{s2:lem:indep}, for $\theta=\theta'$ and $K=F$, gives $P_{\Omega_F}(u\boxplus\theta'\cdot\theta_F)=L_{\theta'}(u)$. By Lemma~\ref{s2:lem:eqv}(1), $L_{\theta'}(u)\in\mathcal C_Y$, so
\[
 \rho\cdot L_{\theta'}(u)=L_{\theta'}(u),\qquad P_Yz_i=L_{\theta'}(u).
\]

(3) \emph{Norms.} By Lemma~\ref{lt3:lem:orth}(3) for $y=\psi$, $t=R'$, and $\|\psi\|^2=\int\beta^2\,dm_B$ (Lemma~\ref{wm:lem:gram}(1) for $s=t=0$, by $\phi_*$),
\[
 \|Z\|^2=\|\psi\|^2+2R'^2m_G=2R'^2m_G+\int\beta^2\,dm_B .
\]
For $L\in\{T_0,T_1\}$ and a weight function $\beta'$, the weights $\gamma_i$ of $\Delta_{R',\beta'}(L)$ satisfy $\sum_{i\le j}\gamma_i^2=jR'^2\gamma_{\eta,l}+\beta'^2$ ($\gamma_{\eta,l}(1-\gamma_{\eta,l})=0$), so by Lemma~\ref{ex:lem:digit}(3) (with Proposition~\ref{ex:inp:dcone}(a)) and $\kappa(\gamma_{\eta,l},\gamma_{\eta,l})=h(\eta)$, $\|\Delta_{R',\beta'}(L)\|^2=R'^2m_G+\int\beta'^2\,dm_p$, and $\Delta_{R',\beta'}(L)$ is centred and measurable with respect to $L$. As $T_0,T_1$ are independent, \eqref{sv:eq:orth} and Lemma~\ref{rp:lem:inner}(3) give
\[
 \|\zeta\|^2=\|\Delta_{R',\beta}(T_0)\|^2+\|\Delta_{R',0}(T_1)\|^2=2R'^2m_G+\int\beta^2\,dm_p .
\]
By Proposition~\ref{pj:inp:datum}, $m_B=m_p$, so $\|Z\|=\|\zeta\|$.

\emph{The inequality.} By (U2), Lemma~\ref{sq:lem:n} and Lemma~\ref{pj:lem:member}(1), $u,\theta'\cdot n_i\in\mathcal S_1$; by \eqref{l6:eq:iso}, \eqref{l4:eq:pilip}, Lemma~\ref{sq:lem:n} and \eqref{l6:eq:N3}, $\pi_*z_i=\pi_*u\boxplus\theta'\cdot(\rho\cdot\pi_*\theta_F)$.

As $h_i^{-1}(e_0)=e_0$, $h_i^{-1}(e_1)=e_1$, \eqref{l6:eq:N3}, \eqref{fr:eq:rho} and Proposition~\ref{l7:prop:equiv} give $\rho^{-1}\cdot V'=V'$, $\rho^{-1}\cdot\psi=\psi$; as $\rho$ preserves pairings, $\langle y,\rho\cdot\pi_*\theta_F\rangle=\langle\rho^{-1}\cdot y,\pi_*\theta_F\rangle=\langle y,\pi_*\theta_F\rangle$ for $y\in\{V',\psi\}$.

By (U3), Lemma~\ref{rp:lem:inner}(1),(3), Lemma~\ref{lt3:lem:orth}(2),(3) and Lemma~\ref{wm:lem:gram}(1) ($\langle B^\beta_F(d_0),B^{\mathbb 1_SQ}_F(d_\infty)\rangle=0$),
\[
 \begin{aligned}
 \langle V',\pi_*u\rangle&\ge3l'\|V'\|^2+\bigl\langle V',B^{\mathbb 1_SP}_F(e_0)\boxplus B^{\mathbb 1_SQ}_F(e_1)\bigr\rangle=6l'm_G,\\
 \langle\psi,\pi_*u\rangle&\ge3l'\langle\psi,V'\rangle+\langle\psi,B^{\mathbb 1_SP}_F(e_0)\rangle+\langle\psi,B^{\mathbb 1_SQ}_F(e_1)\rangle=\int\mathbb 1_S\tau'P\,dm_B .
 \end{aligned}
\]
On $[1,p)$, which carries $m_B$ (\S\ref{mp:sss:defs}), Proposition~\ref{su:prop:interp} gives $\tau'P=\tau'^2+\theta'\tau'$ ($P=\tau'+\theta'$ where $\tau'>0$). With $Z=R'\cdot V'\boxplus\psi$, Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{sq:lem:pair},
\[
 \begin{aligned}
 \langle\pi_*z_i,Z\rangle&\ge R'\langle V',\pi_*u\rangle+\langle\psi,\pi_*u\rangle+\theta'\bigl(R'\langle V',\pi_*\theta_F\rangle+\langle\psi,\pi_*\theta_F\rangle\bigr)\\
 &\ge6R'l'm_G+\int\mathbb 1_S(\tau'^2+\theta'\tau')\,dm_B-2\theta'R'm_G-\theta'\int\mathbb 1_S\tau'\,dm_B\\
 &=2R'(3l'-\theta')m_G+\int\beta^2\,dm_B=\|Z\|^2 .
 \end{aligned}
\]
The inequality does not use Proposition~\ref{pj:inp:datum}.
\end{proof}


\subsection{The interpolant at the node 6}\label{su:sss:interp}
We prove Proposition~\ref{su:prop:interp}. We conjugate coprime pairs by the involution of $\mathbb P^1(\F_p)$ exchanging $\bar0,\bar3$ and fixing $\bar2,\bar6$ (Lemma~\ref{su:lem:conj}), bound the values $\sigma_a$ at three nodes by a Wronskian (Lemma~\ref{su:lem:score}), compute the total weight and the barycentre map at $N_6$ (Lemma~\ref{su:lem:three}) and the values of $P,Q$ (Lemma~\ref{su:lem:PQ}); (U2), (U3) then follow from \eqref{lt1:eq:X} at the standard pair by the action of the element $g$ of \eqref{sy:eq:g}, and (U5) from a translation by $\mathfrak p(T_2)$.

We use the extremal problem of \S\ref{li:sss:weight} ($D$, $h_v$, $m_v$, $t^a_v$, $\sigma_a$, $\sigma^*_a$, $\beta_{f,g}$, $a^{(e)}(\omega)$, Lemmas~\ref{li:lem:opt}, \ref{lj:lem:frob}, \ref{lj:lem:pair}, Proposition~\ref{li:inp:weight}, Definition~\ref{li:def:weight}) and the notation of \S\ref{wl:sss:general}. For $a\in\N$ we write $a$ also for the constant family $(a)_{v\in N}$, and for $\omega\ge0$ we write $\delta_N(\omega)$, $\beta_{N,\omega}$ for the constant function $\omega$ on $N$. For $c\in\overline\F_p$ and a polynomial $\varphi$, $\varphi(c)$ is its value.

\emph{The involution.} Let $\varkappa:\mathbb P^1(\F_p)\to\mathbb P^1(\F_p)$, $\varkappa([x:y])=[4x-y:12x-4y]$; it is well defined, as the matrix $\bigl(\begin{smallmatrix}4&-1\\12&-4\end{smallmatrix}\bigr)$ has determinant $-4\ne0$ in $\F_p$. Its square is $\bigl(\begin{smallmatrix}4&0\\0&4\end{smallmatrix}\bigr)$, so $\varkappa$ is an involution, and
\begin{equation}\label{su:eq:kappa}
 \begin{gathered}\varkappa(z)=\frac{12-4z}{4-z}\quad(z\in\F_p\smallsetminus\{\bar4\}),\qquad \varkappa(\bar4)=\infty,\quad\varkappa(\infty)=\bar4,\\ \varkappa(\bar0)=\bar3,\ \varkappa(\bar3)=\bar0,\ \varkappa(\bar2)=\bar2,\ \varkappa(\bar6)=\bar6 .\end{gathered}
\end{equation}
For $z\in\F_p\smallsetminus\{\bar4\}$, $\varkappa(z)=z\iff z^2-8z+12=(z-2)(z-6)=0$; with $\varkappa(\bar4)=\infty\ne\bar4$, the fixed points of $\varkappa$ are $\bar2,\bar6$. For $D\in\N$ and a polynomial $\varphi=\sum_{i\le D}\varphi_iX^i\in\F_p[X]$ put
\[
 \varphi^\sharp=\varphi^{\sharp,D}=\sum_{i\le D}\varphi_i(12-4X)^i(4-X)^{D-i} .
\]
Then $\varphi\mapsto\varphi^\sharp$ is $\F_p$-linear, $\deg\varphi^\sharp\le D$, the coefficient of $X^D$ in $\varphi^\sharp$ is $(-1)^D\sum_i\varphi_i4^i=(-1)^D\varphi(4)$, $\varphi^\sharp(4)=(-4)^D\varphi_D$, and, with $\varkappa(c)=(12-4c)/(4-c)$,
\begin{equation}\label{su:eq:sharp}
 \varphi^\sharp(c)=(4-c)^D\varphi(\varkappa(c))\qquad(c\in\overline\F_p,\ c\ne4).
\end{equation}

\begin{lemma}[Conjugation]\label{su:lem:conj}
Let $(f,g)$ be coprime, $D=D(f,g)$, $f^\sharp=f^{\sharp,D}$, $g^\sharp=g^{\sharp,D}$, and $F=4f^\sharp-g^\sharp$, $G=12f^\sharp-4g^\sharp$. Then $(F,G)$ is coprime, $D(F,G)=D$, and for $v\in\F_p\smallsetminus\{\bar4\}$: $h_v(F,G)=0$ if and only if $h_{\varkappa(v)}(f,g)=0$, and otherwise $m_v(F,G)=m_{\varkappa(v)}(f,g)$; moreover $\beta_{F,G}(v)=\varkappa\bigl(\beta_{f,g}(\varkappa(v))\bigr)$.

In particular $\sigma_a(F,G)=\sigma_a(f,g)$ for $a\in\N$ (constant on $N_6$), and $\beta_{F,G}(\bar6)=\varkappa(\beta_{f,g}(\bar6))$.
\end{lemma}

\begin{proof}
\emph{Coprimality.} Let $z\in\overline\F_p$ with $F(z)=G(z)=0$. As the matrix of $(F,G)$ in terms of $(f^\sharp,g^\sharp)$ is invertible, $f^\sharp(z)=g^\sharp(z)=0$. If $z\ne4$, \eqref{su:eq:sharp} gives $f(\varkappa(z))=g(\varkappa(z))=0$, which contradicts $uf+u'g=1$ at $\varkappa(z)$.

If $z=4$, then $(-4)^Df_D=(-4)^Dg_D=0$, which contradicts $D=D(f,g)$ (the coefficients of $X^D$ of $f,g$ are not both $0$; for $D=0$ this is $(f,g)\ne(0,0)$). So $F,G$ have no common root in $\overline\F_p$; their greatest common divisor in $\F_p[X]$ is $1$, and $(F,G)$ is coprime (B\'ezout).

\emph{Degree.} $\deg F,\deg G\le D$, and the coefficients of $X^D$ are $(-1)^D(4f(4)-g(4))$, $(-1)^D(12f(4)-4g(4))$; both vanish only if $f(4)=g(4)=0$, which coprimality excludes. So $D(F,G)=D$.

\emph{Orders.} Let $v\in\F_p\smallsetminus\{\bar4\}$ and $w=\varkappa(v)\in\F_p$. As $w(4-v)=12-4v$,
\[
 h_v(F,G)=G-vF=(12-4v)f^\sharp-(4-v)g^\sharp=-(4-v)\,\bigl(g-wf\bigr)^\sharp=-(4-v)\,h_w(f,g)^\sharp .
\]
Let $0\ne\varphi$ with $\deg\varphi\le D$, $\varphi=(X-w)^m\psi$, $\psi(w)\ne0$. With $\Psi(Y,Z)=\sum_i\psi_iY^iZ^{D-m-i}$ we have $\sum_i\varphi_iY^iZ^{D-i}=(Y-wZ)^m\Psi(Y,Z)$, and $(12-4X)-w(4-X)=-4(4-v)^{-1}(X-v)$; hence
\[
 \varphi^{\sharp,D}=\bigl(-4(4-v)^{-1}\bigr)^m(X-v)^m\,\psi^{\sharp,D-m},\qquad \psi^{\sharp,D-m}(v)=(4-v)^{D-m}\psi(w)\ne0
\]
by \eqref{su:eq:sharp}. So $\varphi^\sharp\ne0$ and $\operatorname{ord}_{X=v}\varphi^\sharp=\operatorname{ord}_{X=w}\varphi$. For $\varphi=h_w(f,g)$ this gives both assertions on $h_v(F,G)$ and $m_v(F,G)$.

\emph{Maps.} Let $v\in\F_p\smallsetminus\{\bar4\}$ and $(x,y)=(f(w),g(w))\ne(0,0)$. By \eqref{su:eq:sharp}, $(F(v),G(v))=(4-v)^D(4x-y,12x-4y)$, so $\beta_{F,G}(v)=[4x-y:12x-4y]=\varkappa([x:y])=\varkappa(\beta_{f,g}(w))$.

By \eqref{su:eq:kappa}, $\varkappa$ permutes $N_6$ and $\bar4\notin N_6$; as $t^a_v$ depends only on $a$ and on $h_v=0$ or $m_v$,
\[
 \sum_{v\in N_6}t^a_v(F,G)=\sum_{v\in N_6}t^a_{\varkappa(v)}(f,g),
\]
and $D(F,G)=D$ gives $\sigma_a(F,G)=\sigma_a(f,g)$. The last assertion is the case $v=\bar6$, $\varkappa(\bar6)=\bar6$.
\end{proof}

\begin{lemma}[Three nodes]\label{su:lem:score}
Let $N\subseteq\F_p$ with $|N|=3$, $a\in\N$ and $(f,g)$ coprime with $\sigma_a(f,g)>0$. Then either $(f,g)=(c,cX^Q)$ for some $c\in\F_p^\times$ and $Q=p^b$, $b\in\N$, or $\sigma_a(f,g)<\frac38a$. Moreover $\sigma_a(1,X^Q)=3\min(a,2Q-a)-2Q$.
\end{lemma}

\begin{proof}
For $Q=p^b$, $h_v(1,X^Q)=X^Q-v=(X-v)^Q\ne0$ $(v\in\F_p)$, so $m_v(1,X^Q)=Q$, $D(1,X^Q)=Q$, and the last formula follows.

\emph{Constant pairs.} If $D(f,g)=0$, then $f,g\in\F_p$ are not both $0$, $h_v(f,g)=g-vf$ vanishes for at most one $v$, and $t^a_v(f,g)=\min(a,-a)=-a$ otherwise; so $\sigma_a(f,g)\le a-2a\le0$. Hence $D=D(f,g)\ge1$.

\emph{Reduction to a separable pair.} Put $W(f,g)=fg'-gf'$. If $W(f,g)=0$, then $f\mid gf'$ and $\gcd(f,g)=1$ give $f\mid f'$; $f\ne0$ (else $g\in\F_p^\times$ and $D=0$), so $f'=0$, and $fg'=0$ gives $g'=0$. So only exponents divisible by $p$ occur in $f,g$, and as $c^p=c$ for $c\in\F_p$, $f=f_2^p$, $g=g_2^p$ with $(f_2,g_2)$ coprime (a common factor of $f_2,g_2$ divides $f,g$) and $D(f_2,g_2)=D/p\ge1$.

We claim: for every coprime pair $(f,g)$ with $D(f,g)\ge1$ there are $Q=p^b$ and a coprime pair $(f_1,g_1)$ with $(f,g)=(f_1^Q,g_1^Q)$, $D_1=D(f_1,g_1)\ge1$ and $W(f_1,g_1)\ne0$. Induction on $D=D(f,g)$: if $W(f,g)\ne0$, take $b=0$, $(f_1,g_1)=(f,g)$.

Otherwise, as just shown, $(f,g)=(f_2^p,g_2^p)$ with $(f_2,g_2)$ coprime and $1\le D(f_2,g_2)=D/p<D$; the claim for $(f_2,g_2)$ gives $(f_2,g_2)=(f_1^{Q'},g_1^{Q'})$, $Q'=p^{b'}$, with $(f_1,g_1)$ as required, and $(f,g)=(f_1^{pQ'},g_1^{pQ'})$, $pQ'=p^{b'+1}$.

\emph{Wronskian.} Let $v\in N$. $h_v(f_1,g_1)\ne0$ (else $g_1=vf_1$ and coprimality gives $D_1=0$); put $n_v=m_v(f_1,g_1)$. As $g_1=h_v+vf_1$ with $h_v=h_v(f_1,g_1)$, $W(f_1,g_1)=f_1h_v'-h_vf_1'$ is divisible by $(X-v)^{(n_v-1)_+}$, and these factors are pairwise coprime $(v\in N)$. The coefficient of $X^{2D_1-1}$ in $W(f_1,g_1)$ is $D_1f_{D_1}g_{D_1}-D_1g_{D_1}f_{D_1}=0$ ($f_{D_1},g_{D_1}$ the coefficients of $X^{D_1}$), so $\deg W(f_1,g_1)\le2D_1-2$, and
\[
 \sum_{v\in N}n_v\le3+\sum_{v\in N}(n_v-1)_+\le2D_1+1 .
\]
\emph{The value.} By \eqref{lj:eq:frob}, $h_v(f,g)=h_v(f_1,g_1)^Q\ne0$, $m_v(f,g)=Qn_v$ and $D=QD_1$. With $\min(a,2M-a)=M-|a-M|$,
\[
 \sigma_a(f,g)=Q\Bigl(\sum_{v\in N}n_v-2D_1\Bigr)-\sum_{v\in N}|a-Qn_v|\le Q-\sum_{v\in N}|a-Qn_v| .
\]
As $\sigma_a(f,g)>0$, $\sum_v|a-Qn_v|<Q$; if $n_v\ne n_w$ for some $v,w\in N$, then
\[
 |a-Qn_v|+|a-Qn_w|\ge Q|n_v-n_w|\ge Q.
\]
So $n_v=h$ for all $v\in N$, and $0<\sigma_a(f,g)\le Q(3h-2D_1)-3|a-Qh|$ gives $3h\ge2D_1+1$; with $3h\le2D_1+1$, $3h=2D_1+1$ and $\sigma_a(f,g)\le Q-3|a-Qh|$. As $3h=2D_1+1$ is odd, $h$ is odd.

If $h=1$, then $D_1=1$ and $g_1(v)=vf_1(v)$ $(v\in N)$: the polynomial $g_1-Xf_1$ of degree $\le2$ has three roots, so $g_1=Xf_1$, $\deg(Xf_1)\le1$ gives
\[
 f_1=c\in\F_p^\times,\qquad (f,g)=(c^Q,c^QX^Q)=(c,cX^Q).
\]
If $h\ge3$, then $|a-Qh|<\frac Q3$ gives
\[
 a>Q(h-\frac13)\ge\frac83Q,\qquad \sigma_a(f,g)\le Q<\frac38a.
\]
\end{proof}

\begin{lemma}[Total weight and barycentre map at $N_6$]\label{su:lem:three}
Let $\omega\ge0$ and $N=N_6$.
\begin{enumerate}
\item If $\frac23\le\omega\le\frac43$, then $\delta_N(\omega)=3\min(\omega,2-\omega)-2$; if $\frac23<\omega<\frac43$, then $\beta_{N,\omega}$ is the identity.
\item If $\frac2p<\omega\le\frac p2$ and $3\omega\le2$ or $3\omega\ge4$, then $\delta_N(\omega)\le\frac38\omega$.
\item $\delta_N(\omega)>0 \Longrightarrow \beta_{N,\omega}(\bar6)\in\{\bar2,\bar6\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $e\in\N$ let $q=p^e$, $a=a_e=a^{(e)}(\omega)$, constant on $N$, and $\sigma^*_e=\sigma^*_{a_e}$; by \eqref{lj:eq:round}, $q\omega-2<a\le q\omega$.

(1) $a\le\frac43q\le2q$. Put $s_e=\sigma_a(1,X^q)=3\min(a,2q-a)-2q$ (Lemma~\ref{su:lem:score}) and $s(\omega)=3\min(\omega,2-\omega)-2\ge0$; as $\min(\cdot,2-\cdot)$ is $1$-Lipschitz, $|s_e/q-s(\omega)|\le3|a/q-\omega|<6/q$. Let $(f,g)$ be optimal for $a$ (Lemma~\ref{li:lem:opt}). By Lemma~\ref{lj:lem:pair} for $(f,g)$, $(1,X^q)$, either $\sigma^*_e=s_e$ or $\sigma^*_e\le-s_e$; with $\sigma^*_e\ge s_e$, $s_e\le\sigma^*_e\le|s_e|$.

Dividing by $q$ and letting $e\to\infty$ (Proposition~\ref{li:inp:weight}(1)), $s(\omega)\le\delta_N(\omega)\le s(\omega)$. If $\frac23<\omega<\frac43$, $s(\omega)>0$, and for large $e$, $s_e>0>-s_e$, so every optimal $(f,g)$ is $(c,cX^q)$ with $c\in\F_p^\times$ and $\beta_{f,g}=\beta_{1,X^q}$; $\beta_{1,X^q}(v)=[1:v^q]=v$ $(v\in\F_p)$ and, as $D(1,X^q)=q\ge1$ and the coefficients of $X^q$ are $0$ and $1$, $\beta_{1,X^q}(\infty)=[0:1]=\infty$ (as in the proof of Lemma~\ref{lt3:lem:delta}); so $\beta_{1,X^q}$ is the identity, and Proposition~\ref{li:inp:weight}(2) gives the assertion.

(2) Let $e\ge2$. We show $\sigma^*_e\le\max(6,\frac38a)$. Let $\sigma^*_e>0$ and $(f,g)$ optimal for $a$. By Lemma~\ref{su:lem:score}, either $\sigma^*_e<\frac38a$, or $(f,g)=(c,cX^Q)$ with $Q=p^b$ and $\sigma^*_e=3\min(a,2Q-a)-2Q>0$, i.e.\ $3a-2Q>0$ and $4Q-3a>0$. In the second case $2Q<3a\le3q\omega$ and $4Q>3a>3q\omega-6$.

If $b>e$, then $2Q\ge2pq>3q\omega$ ($\omega\le\frac p2$), a contradiction. If $b<e$, then $4Q\le\frac{4q}p$, while $3q\omega-6>\frac{6q}p-6\ge\frac{4q}p$ as $q\ge p^2\ge3p$; a contradiction. So $Q=q$, $2<3\omega$, hence $3\omega\ge4$ by hypothesis, and $\sigma^*_e\le4q-3a<4q-3q\omega+6\le6$. So $\sigma^*_e\le\max(6,\frac38q\omega)$ for $e\ge2$; divide by $q$ and let $e\to\infty$.

(3) Let $\beta=\beta_{N,\omega}$. As $\sigma^*_e/q\to\delta_N(\omega)>0$, Proposition~\ref{li:inp:weight}(2) and Lemma~\ref{li:lem:opt} give $e$ with $\sigma^*_e>0$ and $(f,g)$ optimal for $a_e$ with $\beta_{f,g}=\beta$.

Let $(F,G)$ be as in Lemma~\ref{su:lem:conj}; it is coprime and $\sigma_{a_e}(F,G)=\sigma^*_e$. As $\sigma_{a_e}(f,g)+\sigma_{a_e}(F,G)=2\sigma^*_e>0$, Lemma~\ref{lj:lem:pair} gives $\beta_{F,G}=\beta_{f,g}=\beta$, and Lemma~\ref{su:lem:conj} gives $\beta(\bar6)=\varkappa(\beta(\bar6))$. The fixed points of $\varkappa$ are $\bar2,\bar6$.
\end{proof}

\begin{lemma}[Values of $P$ and $Q$]\label{su:lem:PQ}
Let $\lambda=l'$ (constant). Then $\lambda^t_{N_6,\bar6}=0$ for $t\in\mathsf P\smallsetminus\{\bar2,\bar6\}$, $P,Q$ are weight functions, $P+Q=3l'$ on $(0,\infty)$, and for $\mu\in[1,p)$
\[
 (P(\mu),Q(\mu))=\begin{cases}(3l'-\mu,\ \mu),&l'\le\mu\le\frac32l',\\ (2\mu,\ 3l'-2\mu),&\frac34l'\le\mu\le l',\end{cases}\qquad P(\mu),Q(\mu)\le\tfrac{27}{16}l'\quad\text{otherwise}.
\]
Moreover $Q(\mu)\le\theta'$ and $\max(P(\mu)-\theta',0)=\tau'(\mu)$ for $\mu\in[1,p)$.
\end{lemma}

\begin{proof}
Let $\mu>0$, $\omega=l'/\mu$ and $\delta=\delta_{N_6}(\omega)$. By \S\ref{wl:sss:general}, $c_{N_6}(\omega)=\frac12(3\omega-\delta)$ and $b_{N_6,\bar6,t}(\omega)=\delta\,[\beta_{N_6,\omega}(\bar6)=t]$ if $\delta>0$, $=0$ if $\delta=0$. By Lemma~\ref{su:lem:three}(3), $b_{N_6,\bar6,t}(\omega)=0$ for $t\notin\{\bar2,\bar6\}$ and $b_{N_6,\bar6,\bar2}(\omega)+b_{N_6,\bar6,\bar6}(\omega)=\delta$; hence the first assertion and
\[
 P(\mu)+Q(\mu)=\mu(3\omega-\delta)+\mu\delta=3l' .
\]
$P,Q$ are sums of weight functions (Proposition~\ref{wl:inp:field}(1)). Let $\mu\in[1,p)$; by \eqref{lc:eq:adm} for $(\eta',l')$, $2\le l'\le\frac p2$, so $\frac2p<\omega\le\frac p2$.

If $l'\le\mu\le\frac32l'$, then $\frac23\le\omega\le1$; Lemma~\ref{su:lem:three}(1) gives $\delta=3\omega-2$ and, for $\delta>0$, $\beta_{N_6,\omega}(\bar6)=\bar6$; so
\[
 Q(\mu)=\frac\mu2(3\omega-\delta)=\mu,\qquad P(\mu)=3l'-\mu.
\]
If $\frac34l'\le\mu\le l'$, then $1\le\omega\le\frac43$, $\delta=4-3\omega$, $Q(\mu)=\frac\mu2(6\omega-4)=3l'-2\mu$ and $P(\mu)=2\mu$.

Otherwise $3\omega<2$ or $3\omega>4$; Lemma~\ref{su:lem:three}(2) gives $\mu\delta\le\frac38l'$, so $P(\mu),Q(\mu)\le\frac\mu2(3\omega-\delta)+\mu\delta=\frac12(3l'+\mu\delta)\le\frac{27}{16}l'$.

Put $c'=l'(1-\frac{\eta'}4)$, so $\theta'=2c'$, $R'=3l'-2c'$, $R'-l'=2l'-2c'=\frac12\eta'l'$ and $\tau'(\mu)=\max(0,\min(R'-\mu,2\mu-2c'))$ (\S\ref{fr:sss:step}). As $0<\eta'<\frac14$,
\[
 \theta'>\frac{15}8l',\qquad c'>\frac{15}{16}l'>\frac34l',\qquad R'<\frac98l'<\frac32l'.
\]
If $l'\le\mu\le\frac32l'$: $Q(\mu)=\mu<\theta'$, $P(\mu)-\theta'=R'-\mu$ and
\[
 2\mu-2c'\ge2l'-2c'=R'-l'\ge R'-\mu,
\]
so $\tau'(\mu)=\max(0,R'-\mu)$.

If $\frac34l'\le\mu\le l'$: $Q(\mu)\le\frac32l'<\theta'$, $P(\mu)-\theta'=2\mu-2c'$ and
\[
 R'-\mu\ge R'-l'=2l'-2c'\ge2\mu-2c',
\]
so $\tau'(\mu)=\max(0,2\mu-2c')$. Otherwise $P(\mu),Q(\mu)\le\frac{27}{16}l'<\theta'$, and $\mu<\frac34l'<c'$ or $\mu>\frac32l'>R'$, so $\tau'(\mu)=0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{su:prop:interp}]
The assertions on $P,Q$ are Lemma~\ref{su:lem:PQ}. Let $S$, $x$, $u=u_{S,x}$ be as there, $\gamma=l'\mathbb 1_S$ (a weight function by (F1)), $N=N_6$, $d_v=e_0+ve_1$ $(v\in\F_p)$, $V'=G'(e_0)\boxplus G'(e_1)$, and $X_v=\mathcal X_{x,l'}(A_0,A_1;v)$, $X^\circ_v=\mathcal X_{x,l'}(S_{e_0},S_{e_1};v)$ $(v\in\{0,2,3\})$, so $u=\mathcal I(N,(X_v)_v;\bar6)$.

We use $A_0+2A_1=T_1$, $4A_1=T_0-T_1$ and, as $S_c$ is additive in $c$ and by \eqref{fr:eq:rho}, $A_0+vA_1=S_{g(e_0)+vg(e_1)}=g\cdot S_{e_0+ve_1}$, $A_1=g\cdot S_{e_1}$.

(U1) Let $k\in\mathcal G$ with $k\cdot T_0=T_0$, $k\cdot T_1=T_1$. As $k\cdot E=E\circ k^{-1}$ is additive in $E$, $A_1=m(T_0-T_1)$ with $m\in\N$, $4m\equiv1\pmod{q_j}$, and $A_0=T_1-2A_1$ are fixed by $k$, hence so are $A_0+vA_1$, $x(A_0+vA_1)$, $G^\uparrow(A_1)$ (equivariance, (F1), Lemma~\ref{l2:lem:basic}(2)) and $X_v$ (Lemma~\ref{rp:lem:inner}(6)); by \eqref{lt0:eq:Imove}, $k\cdot u=u$.

(U2), (U3) at the standard pair. By the equivariance of $x$, $G^\uparrow$ and Lemma~\ref{rp:lem:inner}(6), $X_v=g\cdot X^\circ_v$, and \eqref{lt0:eq:Imove} gives $u=g\cdot U$ with $U=\mathcal I(N,(X^\circ_v)_v;\bar6)$. As $\bar6\notin N$, \eqref{lt1:eq:X} in the proof of Proposition~\ref{lt1:prop:split} (for $\varrho=l'$, $k=3$, $s=6$; its hypothesis is Proposition~\ref{lo:inp:pres}) gives: $U$ is a $(1,3l'\mathbb 1_{\{0,1\}})$-member and $\pi_*U=\Upsilon\boxplus(3l')\cdot V'$ with $\Upsilon=\mathcal I(N,(B^\gamma_F(d_v))_{v};\bar6)$.

By Proposition~\ref{wl:inp:field}(2) with $y_v=0$ ($B$-split, Lemma~\ref{wm:lem:bsplit}(3)) and Lemma~\ref{wl:lem:zero},
\[
 \Upsilon=V^{\gamma^0_N}_B\boxplus\mathop{\boxplus}_{t\in\mathsf P}B^{\gamma^t_{N,\bar6}}_F(d_t).
\]
As $c_N(0)=b_{N,\bar6,t}(0)=0$, $\gamma^0_N=\mathbb 1_S\lambda^0_N$ and $\gamma^t_{N,\bar6}=\mathbb 1_S\lambda^t_{N,\bar6}$ ($\lambda=l'$); by Lemma~\ref{su:lem:PQ} and Lemma~\ref{wf:lem:basic}(1) the terms with $t\ne\bar2,\bar6$ are $0$, and with Lemma~\ref{rp:lem:inner}(2),
\[
 \Upsilon=(\Pi_6\boxplus \Pi_2)\boxplus(n_2\boxplus n_6),\qquad \Pi_t=B^{\gamma^0_N}_F(d_t),\quad n_t=B^{\gamma^t_{N,\bar6}}_F(d_t)\quad(t\in\{\bar2,\bar6\}),
\]
where $V^{\gamma^0_N}_B=\Pi_6\boxplus \Pi_2$ by Lemma~\ref{wl:lem:pairs} for the line-hyperplane system $X^{\gamma^0_N}$ and the pair $(\bar6,\bar2)$, as $\phi_*$ commutes with $\boxplus$. For $\{s,t\}=\{\bar2,\bar6\}$ let $n'_s=B^{\gamma^s_{N,\bar6}}_H(\varphi_t)$; $(n_s,n'_s)$ is opposite (Lemma~\ref{wm:lem:gram}(2)), and by Lemma~\ref{wm:lem:gram}(1) every point $B^{\psi}_F(d_r)$, $r\in\{s,t\}$, $\psi$ a weight function, has $\langle B^\psi_F(d_r),n_s\rangle+\langle B^\psi_F(d_r),n'_s\rangle=[r=s]\kappa-[r\ne t]\kappa=0$ ($\kappa=\int\psi\gamma^s_{N,\bar6}\,dm_B$), so it is split by $(n_s,n'_s)$ (Lemma~\ref{gm:lem:split}(2)).

By Lemma~\ref{gm:lem:assoc} for $(n_6,n'_6)$ with $(u,P)=(\Pi_6\boxplus \Pi_2,n_2)$ (split by Lemma~\ref{gm:lem:split}(3)), for $(n_2,n'_2)$ with $(u,P)=(\Pi_6,\Pi_2)$, and for $(n_6,n'_6)$ with $(u,P)=(\Pi_2\boxplus n_2,\Pi_6)$, with Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{wf:lem:basic}(2) with $\phi_*$,
\[
 \Upsilon=\bigl((\Pi_6\boxplus \Pi_2)\boxplus n_2\bigr)\boxplus n_6=\bigl((\Pi_2\boxplus n_2)\boxplus \Pi_6\bigr)\boxplus n_6=(\Pi_2\boxplus n_2)\boxplus(\Pi_6\boxplus n_6)=B^{\mathbb 1_SP}_F(d_6)\boxplus B^{\mathbb 1_SQ}_F(d_2),
\]
by \eqref{su:eq:PQ} and commutativity; here $\Pi_2\boxplus n_2=B^{\mathbb 1_SQ}_F(d_2)$ is split by $(n_6,n'_6)$.

(U2) By Lemma~\ref{sz:lem:move} (with $(g,h)=(1,g)$), $u=g\cdot U$ is a $(g,\beta)$-member, $\beta=3l'\mathbb 1_{\{0,1\}}$. For $\iota\in\{\iota_2,\iota_1\}$ and $h\in\{1,g\}$, Definition~\ref{l5:def:cone}(1), Lemma~\ref{l5:lem:explicit}(2) and (PC2) give $v_\iota(h,\beta)=3l'\cdot\mathfrak p\bigl((S_{\iota,h(e_0)},S_{\iota,h(e_1)})\bigr)$, and $(S_{\iota,g(e_0)},S_{\iota,g(e_1)})=(2^{-1}(3S_{\iota(1)}-S_{\iota(0)}),4^{-1}(S_{\iota(0)}-S_{\iota(1)}))$ is a bijective function of $(S_{\iota(0)},S_{\iota(1)})$, with inverse $(A,B)\mapsto(A+6B,A+2B)$ ($2,4$ are units modulo $q_j$).

Both pairs are jointly uniform, so their components are independent (Lemma~\ref{ex:lem:prob}(2)) and (PC2) applies; they define the same partition of $\Omega$, so $\mathfrak p((S_{\iota,g(e_0)},S_{\iota,g(e_1)}))=\mathfrak p((S_{\iota(0)},S_{\iota(1)}))$ and $v_\iota(g,\beta)=v_\iota(1,\beta)$, as in the proof of Lemma~\ref{l6:lem:shear}(1). Lemma~\ref{l6:lem:member}(3) shows that $u$ is a $(1,\beta)$-member.

(U3) By \eqref{l6:eq:N3},
\[
 \pi_*u=g\cdot\pi_*U=g\cdot\Upsilon\boxplus(3l')\cdot(g\cdot V').
\]
By Proposition~\ref{l7:prop:equiv} and \eqref{sy:eq:g}, $g\cdot B^\psi_F(d_6)=B^\psi_F(\overline{g(e_0)+6g(e_1)})=B^\psi_F(e_0)$ and $g\cdot B^\psi_F(d_2)=B^\psi_F(e_1)$; so $g\cdot\Upsilon=B^{\mathbb 1_SP}_F(e_0)\boxplus B^{\mathbb 1_SQ}_F(e_1)$.

By \eqref{l6:eq:N3}, $g\cdot G'(e_a)=\pi_*G^\uparrow(A_a)$; $G^\uparrow(A_a)$ is a $(g,\mathbb 1_{\{a\}})$-member (Lemma~\ref{l6:lem:member}(1)), and by \eqref{l6:eq:iso} on $\overline{\mathcal S_g}$ and on $\overline{\mathcal S_1}$ and Lemma~\ref{l5:lem:G}(3) for $Z=(S_{e_0},S_{e_1})$ and the matrix of $g$ on $R_je_0+R_je_1$,
\[
 g\cdot V'=\pi_*\bigl(G^\uparrow(A_0)\boxplus G^\uparrow(A_1)\bigr)=\pi_*\bigl(G^\uparrow(S_{e_0})\boxplus G^\uparrow(S_{e_1})\bigr)=V' .
\]
With Lemma~\ref{rp:lem:inner}(2) this is (U3).

(U5) $T_2=S_{e_2}$ is uniform on $R_j$ and depends on the single factor $f_4=f^{(q_j)}_4$ of size $q_j$, so $\mathfrak p(T_2)=\eta_{\{f_4\}}=:n$, and $(n,n')$ with $n'=\theta_{\{f_4\}}$ is opposite (Lemma~\ref{ex:lem:fpair}(1)). $(T_0,T_1,T_2)$ and $(T_0+T_2,T_1+T_2,T_2)$ are uniform on $R_j^3$ and depend on finite sets; by (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot T_0=T_0+T_2$, $\sigma\cdot T_1=T_1+T_2$, $\sigma\cdot T_2=T_2$.

Then $\sigma\cdot A_1=m(T_0-T_1)=A_1$, $\sigma\cdot(A_0+vA_1)=L_v+T_2$ with $L_v=A_0+vA_1$, and $\sigma\cdot n=n$. The variables $(L_v,A_1,T_2)$ are a bijective function of $(T_0,T_1,T_2)$, hence jointly uniform; so $(L_v,T_2)$ is jointly uniform and $Z=(L_v,T_2)$ is independent of $Z'=A_1$ (Lemma~\ref{ex:lem:prob}(2)).

Let $y=x(L_v+T_2)$ or $y=x(L_v)$, $b=l'\cdot G^\uparrow(A_1)$ and $c=l'\cdot n$. The points $y,c$ are measurable with respect to $Z$ and centred ((F1), (PC1)), and $y\boxplus c$ is centred: for invariant $w$, the second identity of (PC3) for $(L_v,T_2)$ resp.\ $(L_v+T_2,T_2)$ and $(y,0,c,w)$ gives $\langle y\boxplus c,w\rangle=\langle c,w\rangle\le0$.

The third identity of (PC3) for $(Z,Z')$ and $(y,c,b,0)$, with Lemma~\ref{rp:lem:inner}(2), gives $(y\boxplus b)\boxplus c=(y\boxplus c)\boxplus b$. By (F2) ($x\preceq l'\cdot\mathfrak p$) for $(L_v,T_2)$, $x(L_v+T_2)\boxplus c=x(L_v)\boxplus c$. Hence
\[
 \sigma\cdot(X_v\boxplus c)=\bigl(x(L_v+T_2)\boxplus b\bigr)\boxplus c=\bigl(x(L_v+T_2)\boxplus c\bigr)\boxplus b=\bigl(x(L_v)\boxplus c\bigr)\boxplus b=X_v\boxplus c .
\]
By (U1) for each node, $X_v$ is measurable with respect to $(T_0,T_1)$, which depends on $\{f_0,f_2\}\not\ni f_4$; so $X_v$ is supported on $\{f_0,f_2\}$ and split by $(n,n')$ (Lemma~\ref{ex:lem:fpair}(3)). Lemma~\ref{wl:lem:transl} with $c=l'$ and \eqref{lt0:eq:Imove} give
\[
 \sigma\cdot\bigl(u\boxplus(3l')\cdot n\bigr)=\sigma\cdot\mathcal I\bigl(N,(X_v\boxplus l'\cdot n)_v;\bar6\bigr)=\mathcal I\bigl(N,(X_v\boxplus l'\cdot n)_v;\bar6\bigr)=u\boxplus(3l')\cdot n,
\]
and Lemma~\ref{rp:lem:inner}(2) gives (U5).
\end{proof}


\subsection{Digit sums along an independent sequence}\label{sk:sss:seq}
We prove the digit relation $u(L,L')\simeq y(L,L')$ by removing the carries of $L+L'$ (Lemma~\ref{sk:lem:carry}), prove the projection identity of Proposition~\ref{sy:inp:digit} from the sign invariance and the domination of digit points (Lemma~\ref{sk:lem:gam}), and derive the barycentric statement on the points $y_k=y(E_0,E_{k+1})$ used in the proof of Proposition~\ref{pj:inp:digit} (Lemma~\ref{sk:lem:seq}).

We construct an opposite of the sum of the points $\Xi^n$ of a jointly uniform family which splits the points of one digit level and the points measurable with respect to an independent variable (Lemma~\ref{sk:lem:block}), and show that adding such a sum does not change asymptotic distances (Lemma~\ref{sk:lem:asym}). We use the factor pairs $(\eta_I,\theta_I)$ with Lemmas~\ref{ex:inp:box}, \ref{ex:lem:fpair}, \ref{ex:lem:pairs}, the points $Q_E(c)$ of Lemma~\ref{ex:lem:xi}, the flat sets of Lemma~\ref{ex:lem:joint} with Lemma~\ref{gm:lem:flat}, the opposite points of Lemma~\ref{gm:lem:split}, (H2) of Lemma~\ref{md:lem:hom}, and the asymptotic distance $d_\Xi$, $\operatorname{dist}^\Xi_t(x,y)=\operatorname{dist}(x\boxplus t\cdot\Xi,y\boxplus t\cdot\Xi)$ of Lemma~\ref{ex:inp:quot}.

Let $(\mathfrak W',F)$ be a dense filtered space with partition points over $\overline\F_p$; by Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, (PC1)--(PC3) hold. For a family $E=(E_a)_{a\in\Sigma}$ of variables with values in $\Z/p^n\Z$ put $E[i]=(\delta_i(E_a))_{a\in\Sigma}$ $(i<n)$ and $E[{<}i]=(E_a^{[i]})_{a\in\Sigma}$ $(i\le n)$.

\begin{lemma}[An opposite of a sum of points $\Xi^n$]\label{sk:lem:block}
Let $n\ge1$, $\Sigma$ a finite set, $E=(E_a)_{a\in\Sigma}$ a jointly uniform family of variables with values in $\Z/p^n\Z$, and $Z$ a variable independent of $E$, all depending on finite sets.
\begin{enumerate}
\item The iterated sums of the points $\Xi^n(E_a)$ $(a\in\Sigma)$, in any order and grouping, are equal to one point $\Xi_E$ ($\Xi_E=0$ if $\Sigma=\varnothing$), and $\Xi_E=\boxplus_{i<n}\eta(E[{<}i])$.
\item There is a point $\Xi'_E$ with $\Xi_E\boxplus\Xi'_E=0$ such that every point measurable with respect to $Z$, every point measurable with respect to $E[i]$ for some $i<n$, and every iterated sum of such points, is split by $(\Xi_E,\Xi'_E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\Sigma=\{a_1,\dots,a_r\}$. The variables $E_{a_k}$ are jointly uniform, so $E_{a_k}$ is independent of $(E_{a_l})_{l>k}$ (Lemma~\ref{ex:lem:prob}(2)); Lemma~\ref{ex:lem:joint} for $Z_k=E_{a_k}$ and the flat sets $\{Q_{E_{a_k}}(c):c\in\R^n_{\ge0}\}$ (Lemma~\ref{ex:lem:xi}(1)) gives a flat set $\mathcal L$ containing all $Q_{E_a}(c)$.

By Lemma~\ref{ex:lem:xi}(2),
\[
 \Xi^n(E_a)=Q_{E_a}((n-1-l)_{l<n}),\qquad \eta(E_a^{[i]})=Q_{E_a}(\mathbb 1^{<i}).
\]
The family $E[{<}i]$ is jointly uniform (image of $E$ under coordinatewise reduction), so each $E_a^{[i]}$ is independent of the later ones, and $E[{<}i]$, $(E_{a_1}^{[i]},(E_{a_l}^{[i]})_{l>1})$ define the same partition; induction with (PC2) gives $\eta(E[{<}i])=\boxplus_{k\le r}\eta(E_{a_k}^{[i]})$.

Every iterated sum of the $\Xi^n(E_a)$, and $\boxplus_{i<n}\eta(E[{<}i])$, is an iterated sum of points of $\mathcal L$ with the coefficient vector $(n-1-l)_{l<n}$ at each $a\in\Sigma$, as $\sum_{i<n}[l<i]=n-1-l$; by Lemma~\ref{gm:lem:flat} they are equal. For $\Sigma=\varnothing$ the sums are $0$.

(2) If $\Sigma=\varnothing$, put $\Xi'_E=0$; $0\boxplus0=0$ and every point $w$ is split by $(0,0)$, as $\langle w,0\rangle+\langle w,0\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). Let $\Sigma\ne\varnothing$ and let $Z$ depend on the finite set $J$. Put $V_{a,i}=\delta_i(E_a)$; $V=(V_{a,i})_{a\in\Sigma,i<n}$ is a bijective image of $E$ (proof of Lemma~\ref{ex:lem:digit}(2), coordinatewise), hence uniform on $\F_p^{\Sigma\times n}$ and independent of $Z$.

Choose distinct factors $f_{a,i}=f^{(p)}_{l(a,i)}\notin J$ and put $S_{a,i}=S^{(p)}_{l(a,i)}$; $S=(S_{a,i})$ is uniform on $\F_p^{\Sigma\times n}$ and independent of $Z$, as the coordinates of distinct factors are independent and uniform (proof of Lemma~\ref{ex:lem:prob}(1)). So $(Z,V)$ and $(Z,S)$ have the same joint law, and by (H2) of Lemma~\ref{md:lem:hom} there is $g\in\mathcal G$ with $g\cdot Z=Z$ and $g\cdot V_{a,i}=S_{a,i}$ for all $a,i$. Put
\[
 A_i=\{f_{a,l}:\ a\in\Sigma,\ l<i\},\qquad B_i=\{f_{a,i}:\ a\in\Sigma\}\qquad(i<n).
\]
As $\tilde E_a\bmod p^i=\sum_{l<i}\tilde V_{a,l}p^l$ for the representatives, $E[{<}i]$ is a bijective image of $(V_{a,l})_{a,l<i}$; so $g\cdot E[{<}i]$ is a bijective image of $(S_{a,l})_{a,l<i}$, hence of $\omega_{A_i}$, and by Lemma~\ref{ex:lem:basic}(2),
\[
 g\cdot\eta(E[{<}i])=\eta(g\cdot E[{<}i])=\eta_{A_i}.
\]
As in the proof of Proposition~\ref{ex:prop:bd}(b) (with $A_0\subseteq A_1\subseteq\dots$, Lemmas~\ref{ex:lem:fpair}, \ref{ex:inp:box} and~\ref{gm:lem:split}(3)), the opposite pairs $(\eta_{A_i},\theta_{A_i})$ $(i<n)$ satisfy the hypothesis of Lemma~\ref{ex:lem:pairs}; with $S^+=\boxplus_{i<n}\eta_{A_i}$ and $S^-=\boxplus_{i<n}\theta_{A_i}$, $S^+\boxplus S^-=0$, and every point split by all $(\eta_{A_i},\theta_{A_i})$ is split by $(S^+,S^-)$ (Lemma~\ref{ex:lem:pairs}(1)).

By (1) and Lemma~\ref{rp:lem:inner}(6), $g\cdot\Xi_E=\boxplus_{i<n}g\cdot\eta(E[{<}i])=S^+$. Put $\Xi'_E=g^{-1}\cdot S^-$; then $\Xi_E\boxplus\Xi'_E=g^{-1}\cdot(S^+\boxplus S^-)=0$. By Lemma~\ref{gm:lem:split}(6) for $g^{-1}$, a point $w$ is split by $(\Xi_E,\Xi'_E)$ if $g\cdot w$ is split by every $(\eta_{A_i},\theta_{A_i})$.

Let $w$ be measurable with respect to $Z$. As $g\cdot Z=Z$, $g\cdot w=w$; $w$ is supported on $J$, and $A_i\cap J=\varnothing$, so $w$ is split by $(\eta_{A_i},\theta_{A_i})$ (Lemma~\ref{ex:lem:fpair}(3)).

Let $w$ be measurable with respect to $E[i]$. Then $g\cdot w$ is measurable with respect to $g\cdot E[i]=(S_{a,i})_{a\in\Sigma}$ (step \emph{Reduction} of the proof of Proposition~\ref{id:prop:pc3}), which depends on $B_i$; so $g\cdot w$ is supported on $B_i$. For $i'<n$: if $i<i'$, then $B_i\subseteq A_{i'}$ and $g\cdot w$ is split by $(\eta_{A_{i'}},\theta_{A_{i'}})$ (Lemma~\ref{ex:inp:box}); if $i\ge i'$, then $B_i\cap A_{i'}=\varnothing$ (Lemma~\ref{ex:lem:fpair}(3)).

The last assertion follows from Lemma~\ref{gm:lem:split}(3).
\end{proof}

\begin{lemma}[Adding a split sum]\label{sk:lem:asym}
Let $(V,V')$ be opposite points and $\Xi,x,y$ points split by $(V,V')$. Then $d_{\Xi\boxplus V}(x,y)=d_\Xi(x,y)$.
\end{lemma}

\begin{proof}
Let $t\ge0$. As in the proof of Lemma~\ref{ex:lem:transfer}, $(t\cdot V,t\cdot V')$ is opposite, $x$, $y$, $t\cdot\Xi$ are split by it, and $x\boxplus t\cdot(\Xi\boxplus V)=(x\boxplus t\cdot\Xi)\boxplus t\cdot V$, $y\boxplus t\cdot(\Xi\boxplus V)=(y\boxplus t\cdot\Xi)\boxplus t\cdot V$.

By Lemma~\ref{gm:lem:split}(3),(4), $x\boxplus t\cdot\Xi$ and $y\boxplus t\cdot\Xi$ are split by $(t\cdot V,t\cdot V')$ and $\bigl((x\boxplus t\cdot\Xi)\boxplus t\cdot V\bigr)\boxplus t\cdot V'=x\boxplus t\cdot\Xi$, $\bigl((y\boxplus t\cdot\Xi)\boxplus t\cdot V\bigr)\boxplus t\cdot V'=y\boxplus t\cdot\Xi$. By ($\Phi$2),
\[
 \operatorname{dist}^\Xi_t(x,y)\le\operatorname{dist}^{\Xi\boxplus V}_t(x,y)\le\operatorname{dist}^\Xi_t(x,y).
\]
Letting $t\to\infty$ (Lemma~\ref{ex:inp:quot}(1)) gives the assertion.
\end{proof}

\emph{Vectors of digits.} For a uniform $F=(F_i)_{i\le n}:\Omega_0\to\F_p^{n+1}$ depending on a finite set and weight functions $\gamma=(\gamma_i)_{i\le n}$ put $X_\gamma(F)=\boxplus_{i\le n}\Gamma_{\gamma_i}(F_i)$ (increasing order of $i$); the components $F_i$ are jointly uniform. As in the proof of Lemma~\ref{ex:lem:digit}(3), with the $F_i$ in place of the digits (Lemma~\ref{ex:lem:joint}, Proposition~\ref{ex:inp:dcone}(a)), the points $X_\gamma(F)$ form a flat set of centred points measurable with respect to $F$, and
\begin{equation}\label{sk:eq:X}
 X_\gamma(F)\boxplus X_{\gamma'}(F)=X_{\gamma+\gamma'}(F),\qquad \langle X_\gamma(F),X_{\gamma'}(F)\rangle=\sum_{i\le n}\int\gamma_i\gamma'_i\,dm_p,\qquad X_1(F)=\eta(F),
\end{equation}
the last by (D4) and (PC2) ($F$ and $(F_0,(F_i)_{i>0})$ define the same partition, and induction). By (D1) and Lemma~\ref{rp:lem:inner}(6), $h\cdot X_\gamma(F)=X_\gamma(h\cdot F)$ $(h\in\mathcal G)$; so $X_\gamma$ is a centred equivariant family on $\F_p^{n+1}$.

\begin{lemma}[Sign and domination of digit points]\label{sk:lem:gam}
Let $\gamma$ be a weight function and $(e,e')$ jointly uniform with values in $\F_p$. Then
\[
 \Gamma_\gamma(-e)=\Gamma_\gamma(e),\qquad \Gamma_\gamma(e+e')\boxplus\Gamma_\gamma(e')=\Gamma_\gamma(e)\boxplus\Gamma_\gamma(e').
\]
Hence $X_\gamma(-F)=X_\gamma(F)$ and $X_\gamma\preccurlyeq X_\gamma$ for weight functions $\gamma=(\gamma_i)_{i\le n}$.
\end{lemma}

\begin{proof}
The second identity is Lemma~\ref{st:lem:pos}(1) ($e,e'$ are independent, Lemma~\ref{ex:lem:prob}(2)). Let $B=B_{\mathrm{id}}=(\mathcal M_0,X,(X^\gamma,m),\phi)$ and $T_d=S^{(p)}_{\mathrm{id},d}$ $(0\ne d\in V)$. By (H2) of Lemma~\ref{md:lem:hom} there is $h\in\mathcal G$ with $h\cdot e=T_{e_0}$; then $h\cdot(-e)=T_{-e_0}$. By (D1), (D3), Lemma~\ref{rp:lem:inner}(6) and (X2) for the line-hyperplane system $X^\gamma$,
\[
 h\cdot\Gamma_\gamma(-e)=\phi_*X^\gamma_F(-e_0)=\phi_*X^\gamma_F(e_0)=h\cdot\Gamma_\gamma(e).
\]
Apply $h^{-1}$. For $F$, $-F$ has the components $-F_i$. For $(F,F')$ jointly uniform with values in $\F_p^{n+1}$, the families $(F_i+F'_i,F'_i)_{i\le n}$ and $(F_i,F'_i)_{i\le n}$ consist of jointly uniform variables; Lemma~\ref{ex:lem:joint} for each of them and Lemma~\ref{gm:lem:flat} give
\[
 X_\gamma(F+F')\boxplus X_\gamma(F')=\mathop{\boxplus}_{i\le n}\bigl(\Gamma_{\gamma_i}(F_i+F'_i)\boxplus\Gamma_{\gamma_i}(F'_i)\bigr)=\mathop{\boxplus}_{i\le n}\bigl(\Gamma_{\gamma_i}(F_i)\boxplus\Gamma_{\gamma_i}(F'_i)\bigr)=X_\gamma(F)\boxplus X_\gamma(F'),
\]
the middle equality termwise by the first part.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sy:inp:digit}]
Let $(L,L')$ be jointly uniform, $U=(\delta_i(L))_{i\le n}$, $U'=(\delta_i(L'))_{i\le n}$ and $S=U+U'=(e_i)_{i\le n}$. $(U,U')$ is uniform on $(\F_p^{n+1})^2$ (bijective image of $(L,L')$), so $U$, $U'$, $S$ are uniform, $(U,U')$, $(U',S)$, $(U,S)$ are jointly uniform and have independent components (Lemma~\ref{ex:lem:prob}(2)), and $Y=(U,U')$ is a bijective image of $(S,U')$. $L$ and $U$ are bijective images of each other, so $\mathcal K_L=\mathcal K_U$ and $P_L=P_U$; and $y(L,L')=X_\beta(U')\boxplus X_c(S)$, $\Delta^{n+1}_{(c\wedge\beta_i)}(L)=X_{c\wedge\beta}(U)$. Put
\[
 \alpha_i=\varrho^{-1}(\beta_i-c)_+\in[0,1],\qquad \chi=X_{c\wedge\beta},\quad b=X_{(c-\beta)_+},\quad a=X_\alpha,\quad \bar a=X_{1-\alpha},
\]
weight functions as $\beta_i\le\varrho$. As $c\wedge\beta_i+\varrho\alpha_i=\beta_i$, $c\wedge\beta_i+(c-\beta_i)_+=c$ and $(c-\beta_i)_+\alpha_i=0$, \eqref{sk:eq:X} and Lemma~\ref{ex:lem:basic}(1) give, for uniform $F$,
\begin{equation}\label{sk:eq:split}
 X_\beta(F)=\chi(F)\boxplus\varrho\cdot a(F),\quad X_c(F)=\chi(F)\boxplus b(F),\quad a(F)\boxplus\bar a(F)=\eta(F),\quad \langle b(F),a(F)\rangle=0 .
\end{equation}
All points below are measurable with respect to $Y$. We use repeatedly: for independent $Z,Z'$, the second and third identities of (PC3), and \eqref{sv:eq:orth} ($\langle u,w\rangle=0$ for $u$ centred and measurable with respect to $Z$, $w$ measurable with respect to $Z'$).

\emph{Step 1: an opposite of $a(U')$.} Let $N_Y$ be as in Lemma~\ref{ex:lem:boxY} for $Y$, $r=\eta(U)\boxplus\bar a(U')$ and $a'=r\boxplus N_Y$. By the third identity of (PC3) and (PC2), $a(U')\boxplus r=\eta(U)\boxplus(a(U')\boxplus\bar a(U'))=\eta(U)\boxplus\eta(U')=\eta(Y)$; $a(U')$ and $r$ are split by $(\eta(Y),N_Y)$, and Lemma~\ref{gm:lem:assoc} for the pair $(N_Y,\eta(Y))$ gives $a(U')\boxplus a'=(a(U')\boxplus r)\boxplus N_Y=0$.

Let $w$ be a point measurable with respect to $Y$ (so $w$ is split by $(\eta(Y),N_Y)$, Lemma~\ref{ex:lem:boxY}, and $\langle w,N_Y\rangle=-\langle w,\eta(Y)\rangle$, Lemma~\ref{gm:lem:split}(2)) with
\begin{equation}\label{sk:eq:crit}
 \langle w,\eta(Y)\rangle\le\langle w,a(U')\rangle+\langle w,r\rangle .
\end{equation}
By Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{gm:lem:split}(2) for $(\eta(Y),N_Y)$, $\langle w,a(U')\rangle+\langle w,a'\rangle\ge\langle w,a(U')\rangle+\langle w,r\rangle-\langle w,\eta(Y)\rangle\ge0$; by Lemma~\ref{gm:lem:split}(2) for $(a(U'),a')$, $w$ is split by $(a(U'),a')$. We check \eqref{sk:eq:crit} for three points.

(i) $w$ measurable with respect to $U$: by (PC3) and \eqref{sv:eq:orth}, $\langle w,\eta(Y)\rangle=\langle w,\eta(U)\rangle=\langle w,r\rangle$ and $\langle w,a(U')\rangle=0$.

(ii) $w=\chi(U')$: by (PC3), $\langle w,\eta(Y)\rangle=\langle w,\eta(U')\rangle$ and $\langle w,r\rangle=\langle w,\bar a(U')\rangle$, and \eqref{sk:eq:X} gives $\langle w,\eta(U')\rangle=\langle w,a(U')\rangle+\langle w,\bar a(U')\rangle$.

(iii) $w=b(S)$: $\eta(Y)=\eta(S)\boxplus\eta(U')$ by (PC2), so $\langle w,\eta(Y)\rangle=\langle w,\eta(S)\rangle$ by (PC3), and $\langle w,a(U')\rangle=0$. By \eqref{sk:eq:split}, the third identity of (PC3) and Lemma~\ref{sk:lem:gam} ($\bar a\preccurlyeq\bar a$),
\[
 r=a(U)\boxplus(\bar a(U)\boxplus\bar a(U'))=a(U)\boxplus(\bar a(S)\boxplus\bar a(U')),
\]
as $S=U+U'$. By Lemma~\ref{rp:lem:inner}(3), \eqref{sv:eq:orth} and \eqref{sk:eq:X}, \eqref{sk:eq:split},
\[
 \langle w,r\rangle\ge\langle w,a(U)\rangle+\langle w,\bar a(S)\rangle+\langle w,\bar a(U')\rangle=\langle w,\bar a(S)\rangle=\langle w,\eta(S)\rangle-\langle w,a(S)\rangle=\langle w,\eta(S)\rangle .
\]

\emph{Step 2: the point.} Put $W=\chi(U')\boxplus(\chi(S)\boxplus b(S))$ and $\Phi=y(L,L')=(\chi(U')\boxplus\varrho\cdot a(U'))\boxplus(\chi(S)\boxplus b(S))$ (\eqref{sk:eq:split}). By the third identity of (PC3) for $(U',S)$, $\Phi=W\boxplus\varrho\cdot a(U')$ and $W=(\chi(U')\boxplus \chi(S))\boxplus b(S)$; by Lemma~\ref{sk:lem:gam}, $\chi(S)\boxplus \chi(U')=\chi(U)\boxplus \chi(U')$, so $W=(\chi(U)\boxplus \chi(U'))\boxplus b(S)$ is split by $(a(U'),a')$ (Step~1 (i)--(iii), Lemma~\ref{gm:lem:split}(3)).

By Lemma~\ref{ex:lem:gen} and Lemma~\ref{sk:lem:gam}, $\chi\preccurlyeq \chi\boxplus b=X_c$; for the jointly uniform pair $(-U,S)$, with $-U+S=U'$ and $\chi(-U)=\chi(U)$,
\[
 W=\chi(U')\boxplus X_c(S)=\chi(-U)\boxplus X_c(S)=\chi(U)\boxplus X_c(S).
\]

\emph{Step 3: the projection.} Let $v\in\mathcal K_U$. As $(\varrho\cdot a(U'),\varrho\cdot a')$ is opposite and splits $v$ and $W$ (Step~1 (i), proof of Lemma~\ref{ex:lem:transfer}), Lemma~\ref{l5:lem:split}, Lemma~\ref{rp:lem:inner}(1), \eqref{sv:eq:orth} and (PC3) for $(S,U)$ give
\[
 \langle v,\Phi\rangle=\langle v,W\rangle+\varrho\langle v,a(U')\rangle=\langle v,\chi(U)\boxplus X_c(S)\rangle=\langle v,\chi(U)\rangle .
\]
Let $q=P_U(\Phi)$. As $\chi(U)\in\mathcal K_U$, Lemma~\ref{id:lem:proj}(2) gives $\|q\|^2=\langle\Phi,q\rangle=\langle \chi(U),q\rangle$ and $\|\chi(U)\|^2=\langle\Phi,\chi(U)\rangle\le\langle q,\chi(U)\rangle$; so $\operatorname{dist}(q,\chi(U))^2=\|q\|^2+\|\chi(U)\|^2-2\langle q,\chi(U)\rangle\le0$ (Lemma~\ref{rp:lem:metric}(5)), and
\[
 P_L(y(L,L'))=q=\chi(U)=\Delta^{n+1}_{(c\wedge\beta_i)}(L).
\]
\end{proof}

\begin{lemma}[Removal of carries]\label{sk:lem:carry}
In the setting of Proposition~\ref{sy:inp:digit}, with $y,u$ as in \eqref{sk:eq:yu}, for every jointly uniform pair $(L,L')$ in $\mathfrak E^{(n+1)}_P$
\[
 u(L,L')\simeq_{\Xi^{n+1}(L)\boxplus\Xi^{n+1}(L')}y(L,L').
\]
\end{lemma}

\begin{proof}
Put $N=n+1$, $\Xi=\Xi^N(L)\boxplus\Xi^N(L')$, $\Delta=\Delta^N_{(\beta_i)}(L')$, and for $i\le n$
\[
 e_i=\delta_i(L)+\delta_i(L'),\qquad Z_i=\bigl(L^{[i]},L'^{[i]}\bigr),\qquad z=\Delta\boxplus c\cdot\mathfrak p(L+L').
\]
By Proposition~\ref{ex:inp:dcone}(a), Lemma~\ref{ex:lem:digit}(3) applies; (PC1)--(PC3) hold.

\emph{Step 1: domination.} Let $t\ge c$. For a jointly uniform pair $(e,e')$ with values in $\F_p$, the pairs $(e+e',e')$ and $(e,e')$ are bijective images of each other, with independent components (Lemma~\ref{ex:lem:prob}(2)); by (PC2),
\[
 \eta(e+e')\boxplus\eta(e')=\eta((e+e',e'))=\eta((e,e'))=\eta(e)\boxplus\eta(e'),
\]
and by Lemma~\ref{ex:lem:basic}(1), $\eta_c\preccurlyeq\eta_c$.

As $\eta_c$ is centred and equivariant and $\eta_t(e')=\eta_c(e')\boxplus\eta_{t-c}(e')$ (Lemma~\ref{rp:lem:inner}(2)), Lemma~\ref{ex:lem:gen} gives $\eta_c\preccurlyeq\eta_t$ as families on $\F_p$.

\emph{Step 2: carries.} Let $\tilde L,\tilde L'\in\{0,\dots,p^N-1\}$ be the representatives. The base $p$ expansion of $\tilde L+\tilde L'$ gives, for $i\le n$,
\[
 \delta_i(L+L')=e_i+\kappa_i(Z_i),\qquad \kappa_i(Z_i)=\Bigl\lfloor\frac{(\tilde L\bmod p^i)+(\tilde L'\bmod p^i)}{p^i}\Bigr\rfloor\in\{0,1\}\subseteq\F_p .
\]
The digits $(\delta_l(L),\delta_l(L'))_{l\le n}$ are jointly uniform (they form a bijective image of $(L,L')$; see the proof of Lemma~\ref{ex:lem:digit}(2)); so $(\delta_i(L),\delta_i(L'))$ is independent of $(\delta_l(L),\delta_l(L'))_{l<i}$, of which $Z_i$ is a bijective image, and $e_i$ is uniform and independent of $Z_i$ (Lemma~\ref{ex:lem:prob}(2)). Lemma~\ref{ex:lem:dom}(2) for $x=\eta_c$, $\varrho=t$ (Step~1), $(E,Z,\kappa)=(e_i,Z_i,\kappa_i)$ gives
\begin{equation}\label{sk:eq:carry}
 c\cdot\eta(\delta_i(L+L'))\boxplus t\cdot\eta(Z_i)=c\cdot\eta(e_i)\boxplus t\cdot\eta(Z_i)\qquad(i\le n,\ t\ge c).
\end{equation}

\emph{Step 3: regrouping.} The $2N$ digits of $(L+L',L')$ are jointly uniform (bijective image of $(L,L')$), and so are the $2N$ variables $e_i,\delta_i(L')$ $(i\le n)$. Lemma~\ref{ex:lem:joint}, applied to each of these two families with the flat sets $\{\Gamma_\gamma(w):\gamma\text{ a weight function}\}$ of centred points measurable with respect to a digit $w$ (proof of Lemma~\ref{ex:lem:digit}(3)), gives flat sets $\mathcal L_1\ni\Gamma_\gamma(\delta_i(L+L')),\Gamma_\gamma(\delta_i(L'))$ and $\mathcal L_2\ni\Gamma_\gamma(e_i),\Gamma_\gamma(\delta_i(L'))$; by (D4), $\eta(w)=\Gamma_1(w)$ and $c\cdot\eta(w)=\Gamma_c(w)$ (Lemma~\ref{ex:lem:digit}(1)).

The variable $Z_i$ is a bijective image of $(\delta_l(L+L'),\delta_l(L'))_{l<i}$ and of $(e_l,\delta_l(L'))_{l<i}$, families of independent uniform digits; by (PC2) and induction,
\[
 \eta(Z_i)=\mathop{\boxplus}_{l<i}\bigl(\eta(\delta_l(L+L'))\boxplus\eta(\delta_l(L'))\bigr)=\mathop{\boxplus}_{l<i}\bigl(\eta(e_l)\boxplus\eta(\delta_l(L'))\bigr).
\]
By Lemma~\ref{sk:lem:block}(1) for $E=(L,L')$, $\Xi=\boxplus_{i\le n}\eta(Z_i)$. By Lemma~\ref{ex:lem:digit}(2) and Lemma~\ref{ex:lem:basic}(1),
\[
 c\cdot\mathfrak p(L+L')=\boxplus_{i\le n}c\cdot\eta(\delta_i(L+L')).
\]
Let $t\ge c$ and
\[
 X_t=\Delta\boxplus\mathop{\boxplus}_{i\le n}\bigl(c\cdot\eta(\delta_i(L+L'))\boxplus t\cdot\eta(Z_i)\bigr)=\Delta\boxplus\mathop{\boxplus}_{i\le n}\bigl(c\cdot\eta(e_i)\boxplus t\cdot\eta(Z_i)\bigr),
\]
the equality by \eqref{sk:eq:carry}. Lemma~\ref{gm:lem:flat} in $\mathcal L_1$ for the first expression and in $\mathcal L_2$ for the second (the atoms $\Gamma_{\beta_i}(\delta_i(L'))$, $\eta(\delta_i(L+L'))$, $\eta(e_i)$, $\eta(\delta_i(L'))$, with equal coefficient vectors) gives
\[
 z\boxplus t\cdot\Xi=X_t=y(L,L')\boxplus t\cdot\Xi\qquad(t\ge c),
\]
so $d_\Xi(z,y(L,L'))=0$ (Lemma~\ref{ex:inp:quot}(1)).

\emph{Step 4: the point $x(L')$.} The variables $L'$ and $L+L'$ are jointly uniform, hence independent. For the family $(L',L+L')$, the variable $(L'^{[i]},(L+L')^{[i]})$ is a bijective image of $Z_i$, so it has the partition point $\eta(Z_i)$; by Lemma~\ref{sk:lem:block}(1), $\Xi=\Xi^N(L')\boxplus\Xi^N(L+L')$, and $t\cdot\Xi=a'\boxplus w'$ with $a'=t\cdot\Xi^N(L')$, $w'=t\cdot\Xi^N(L+L')$ (Lemma~\ref{ex:lem:basic}(1)).

Let $a\in\{x(L'),\Delta\}$ and $w=c\cdot\mathfrak p(L+L')$. The points $a$, $a'$ and $a\boxplus a'$ are centred and measurable with respect to $L'$ (Lemma~\ref{sw:lem:tcent} for $(E,N)=(L',N)$ and $y=a$, Lemma~\ref{rp:lem:inner}(1), equivariance of $x$, Lemma~\ref{ex:lem:digit}(3)), and $w,w'$ are measurable with respect to $L+L'$ (Lemma~\ref{ex:lem:basic}(2)).

The third identity of (PC3) gives $(a\boxplus w)\boxplus(a'\boxplus w')=(a\boxplus a')\boxplus(w\boxplus w')$. With $u(L,L')=x(L')\boxplus w$, $z=\Delta\boxplus w$ and ($\Phi$2),
\[
 \operatorname{dist}\bigl(u(L,L')\boxplus t\cdot\Xi,\ z\boxplus t\cdot\Xi\bigr)\le\operatorname{dist}\bigl(x(L')\boxplus a',\ \Delta\boxplus a'\bigr)=\operatorname{dist}^{\Xi^N(L')}_t\bigl(x(L'),\Delta\bigr)\xrightarrow[t\to\infty]{}0,
\]
as $x(L')\simeq_{\Xi^N(L')}\Delta$. So $d_\Xi(u(L,L'),z)=0$, and $d_\Xi(u(L,L'),y(L,L'))\le d_\Xi(u(L,L'),z)+d_\Xi(z,y(L,L'))=0$ (Lemma~\ref{ex:inp:quot}(1)).
\end{proof}

\begin{lemma}[Digit sums along an independent sequence]\label{sk:lem:seq}
In the setting of Proposition~\ref{sy:inp:digit}, let $y_k=y(E_0,E_{k+1})$ $(k\in\N)$ with $y$ as in \eqref{sk:eq:yu}. Then:
\begin{enumerate}
\item $\operatorname{Bar}_N(y)\to\Delta$ $(N\to\infty)$;
\item for every $N\in\N$ there are opposite points $\Xi_N,\Xi'_N$ such that $y_k$ is split by $(\Xi_N,\Xi'_N)$ and $u_k\simeq_{\Xi_N}y_k$ for $k\le N$, and $d_\Xi(Q,\Delta)=d_{\Xi_N}(Q,\Delta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Proposition~\ref{ex:inp:dcone}(a), Lemma~\ref{ex:lem:digit}(3) applies.

(1) Let $(L,L')$ be a jointly uniform pair in $\mathfrak E^{(n+1)}_P$. The point $\Delta^{n+1}_{(\beta_i)}(L')$ is measurable with respect to $L'$ (Lemma~\ref{ex:lem:digit}(3)) and $\Gamma_c(\delta_i(L)+\delta_i(L'))$ with respect to $\delta_i(L)+\delta_i(L')$ (Lemma~\ref{ex:lem:digit}(1)), functions of $(L,L')$; so $y(L,L')$ is measurable with respect to $(L,L')$ (Lemma~\ref{ex:lem:basic}(2)).

For $h\in\mathcal G$, $\delta_i(h\cdot L)=h\cdot\delta_i(L)$ and $h\cdot(\delta_i(L)+\delta_i(L'))=\delta_i(h\cdot L)+\delta_i(h\cdot L')$; by (D1) and Lemma~\ref{rp:lem:inner}(6), $h\cdot y(L,L')=y(h\cdot L,h\cdot L')$. The first assertion of Lemma~\ref{sy:lem:bavg} (setting of Lemma~\ref{pj:lem:avg} with $i=n+1$ and $z=y$) and Proposition~\ref{sy:inp:digit} for $(L,L')=(E_0,E_1)$ give $\operatorname{Bar}_N(y)\to P_{E_0}(y(E_0,E_1))=\Delta$.

(2) Fix $N$, let $\Sigma=\{0,\dots,N+1\}$ and $E=(E_a)_{a\in\Sigma}$, jointly uniform by hypothesis; put $\Xi_N=\Xi_E$ and $\Xi'_N=\Xi'_E$ (Lemma~\ref{sk:lem:block} with $n+1$ in place of $n$ and $Z$ constant). Subfamilies of $E$ with disjoint index sets are independent (Lemma~\ref{ex:lem:prob}(2)).

\emph{Splitting.} Let $k\le N$. By \eqref{sk:eq:yu} and Lemma~\ref{ex:lem:digit}(3), $y_k$ is an iterated sum of the points $\Gamma_{\beta_i}(\delta_i(E_{k+1}))$ and $\Gamma_c(\delta_i(E_0)+\delta_i(E_{k+1}))$ $(i\le n)$, each measurable with respect to $E[i]$ (Lemma~\ref{ex:lem:digit}(1)); by Lemma~\ref{sk:lem:block}(2), $y_k$ is split by $(\Xi_N,\Xi'_N)$.

\emph{The relation $u_k\simeq_{\Xi_N}y_k$.} Let $k\le N$, $\Sigma_k=\Sigma\smallsetminus\{0,k+1\}$, $E^k=(E_a)_{a\in\Sigma_k}$ and $Z_k=(E_0,E_{k+1})$, independent of $E^k$. By Lemma~\ref{sk:lem:block}(1), $\Xi_N=\Xi^0_k\boxplus\Xi_{E^k}$ with $\Xi^0_k=\Xi^{n+1}(E_0)\boxplus\Xi^{n+1}(E_{k+1})$.

The points $u_k$, $y_k$, $\Xi^0_k$ are measurable with respect to $Z_k$ ($x$ and $\mathfrak p$ are equivariant, Lemma~\ref{ex:lem:basic}(2)), hence split by $(\Xi_{E^k},\Xi'_{E^k})$ (Lemma~\ref{sk:lem:block}(2) for $E^k$ and $Z=Z_k$).

Lemma~\ref{sk:lem:carry} for $(L,L')=(E_0,E_{k+1})$ and Lemma~\ref{sk:lem:asym} give $d_{\Xi_N}(u_k,y_k)=d_{\Xi^0_k}(u_k,y_k)=0$.

\emph{The last identity.} Let $E^\ast=(E_a)_{1\le a\le N+1}$, independent of $E_0$. By Lemma~\ref{sk:lem:block}(1), $\Xi_N=\Xi\boxplus\Xi_{E^\ast}$. The points $Q=P_{E_0}(u_0)\in\mathcal K_{E_0}$ (Corollary~\ref{pj:cor:avg}, \eqref{pj:eq:Kchoice}), $\Delta$ and $\Xi$ are measurable with respect to $E_0$ (Lemma~\ref{ex:lem:digit}(3), Lemma~\ref{ex:lem:basic}(2)), hence split by $(\Xi_{E^\ast},\Xi'_{E^\ast})$ (Lemma~\ref{sk:lem:block}(2) for $E^\ast$ and $Z=E_0$). Lemma~\ref{sk:lem:asym} gives $d_{\Xi_N}(Q,\Delta)=d_\Xi(Q,\Delta)$.
\end{proof}


\subsection{Removal of carries under invertible changes of variables}\label{sj:sss:carry}
We show that a digit point $\Gamma_\gamma$ is dominated by $\eta_t$ for every $t\ge\sup_{[1,p)}\gamma$ (Lemma~\ref{sj:lem:dom}), and that, up to $\simeq_{\Xi_E}$, the digit sums of the variables $\sum_bg_{ab}E_b$ obtained from a jointly uniform family $E$ by an invertible matrix $g$ may be replaced by the digit sums of the variables whose digits are the carry-free combinations $\sum_b\bar g_{ab}\delta_i(E_b)$ (Lemma~\ref{sj:lem:carry}); for $g=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and the constant weight $c$ on the first variable this is the mechanism of Lemma~\ref{sk:lem:carry}.

We work in the setting of \S\ref{sk:sss:seq}, with the families and the domination $\preccurlyeq$ of Definition~\ref{ex:def:dom}, Lemmas~\ref{ex:lem:dom}, \ref{ex:lem:gen}, \ref{sk:lem:gam}, \ref{sk:lem:block}, and the points $\Xi_E$, $\Xi'_E$ of Lemma~\ref{sk:lem:block}. Let $p\ge7$ and let $D$ be a digit filtration on $\mathfrak W'$; by Proposition~\ref{ex:inp:dcone}(a), Lemma~\ref{ex:lem:digit}(3) applies.

For a finite set $\Sigma=\{a_1,\dots,a_r\}$ (a fixed enumeration) and points $x_a$ $(a\in\Sigma)$ put $\boxplus_{a\in\Sigma}x_a=\boxplus_{k<r}x_{a_{k+1}}$.

\begin{lemma}[Domination of digit points]\label{sj:lem:dom}
Let $\gamma$ be a weight function (weight functions are bounded on $[1,p)$) and $t\ge\sup_{[1,p)}\gamma$. Then $\Gamma_\gamma(e)=\Gamma_{\gamma\mathbb 1_{[1,p)}}(e)$ for uniform $e:\Omega_0\to\F_p$, and $\Gamma_\gamma\preccurlyeq\eta_t$ as families on $\F_p$.
\end{lemma}

\begin{proof}
Put $\gamma'=\gamma\mathbb 1_{[1,p)}$ and $\delta=t-\gamma'$; $\gamma',\delta$ are weight functions ($\delta\ge0$ as $\gamma'=0$ off $[1,p)$ and $\gamma'\le t$ on $[1,p)$). Let $e$ be uniform. By Lemma~\ref{ex:lem:digit}(1), $m_D=m_p$ and $m_p(\R\smallsetminus[1,p))=0$,
\[
 \langle\Gamma_\gamma(e),\Gamma_{\gamma'}(e)\rangle=\int\gamma\gamma'\,dm_p=\int\gamma^2\,dm_p=\int\gamma'^2\,dm_p ,
\]
so $\|\Gamma_\gamma(e)\|^2=\|\Gamma_{\gamma'}(e)\|^2=\langle\Gamma_\gamma(e),\Gamma_{\gamma'}(e)\rangle$ and $\operatorname{dist}(\Gamma_\gamma(e),\Gamma_{\gamma'}(e))^2=0$ (Lemma~\ref{rp:lem:metric}(5)). By Lemma~\ref{ex:lem:digit}(1) and (D4),
\[
 \Gamma_{\gamma'}(e)\boxplus\Gamma_\delta(e)=\Gamma_t(e)=t\cdot\Gamma_1(e)=t\cdot\eta(e)=\eta_t(e).
\]
$\Gamma_{\gamma'}$ is equivariant (D1) and centred (Proposition~\ref{ex:inp:dcone}(a)), $\Gamma_\delta$ and $\eta_t$ are equivariant, and $\Gamma_{\gamma'}\preccurlyeq\Gamma_{\gamma'}$ (Lemma~\ref{sk:lem:gam}). Lemma~\ref{ex:lem:gen} for $(x,y,y',z)=(\Gamma_{\gamma'},\Gamma_{\gamma'},\Gamma_\delta,\eta_t)$ gives $\Gamma_{\gamma'}\preccurlyeq\eta_t$, and $\Gamma_\gamma=\Gamma_{\gamma'}$.
\end{proof}

\emph{Carry-free combinations.} Let $N\ge1$, $\Sigma$ a finite set with $r=|\Sigma|\ge1$, $E=(E_b)_{b\in\Sigma}$ a jointly uniform family of variables with values in $\Z/p^N\Z$ depending on finite sets, and $g=(g_{ab})\in\operatorname{GL}_\Sigma(\Z/p^N\Z)$ with reduction $\bar g=(\bar g_{ab})\in\operatorname{GL}_\Sigma(\F_p)$ modulo $p$ ($\det\bar g=\det g\bmod p\ne0$). Put
\begin{equation}\label{sj:eq:L}
 L_a=\sum_{b\in\Sigma}g_{ab}E_b,\qquad \delta_i(\bar L_a)=\sum_{b\in\Sigma}\bar g_{ab}\,\delta_i(E_b)\quad(a\in\Sigma,\ i<N),
\end{equation}
where $\bar L_a:\Omega_0\to\Z/p^N\Z$ is the variable with the digits on the right (base $p$ expansion of representatives). Let $L=(L_a)_{a\in\Sigma}$, $\bar L=(\bar L_a)_{a\in\Sigma}$, and for $a\in\Sigma$ let $\gamma_a=(\gamma_{a,i})_{i<N}$ be weight functions.

\begin{lemma}[Removal of carries]\label{sj:lem:carry}
In this setting:
\begin{enumerate}
\item $L$ and $\bar L$ are jointly uniform, and $\Xi_L=\Xi_{\bar L}=\Xi_E$;
\item $\boxplus_{a\in\Sigma}\Delta^N_{\gamma_a}(L_a)\ \simeq_{\Xi_E}\ \boxplus_{a\in\Sigma}\Delta^N_{\gamma_a}(\bar L_a)$;
\item if $x_a$ $(a\in\Sigma)$ are points, $x_a$ measurable with respect to $L_a$ and $x_a\simeq_{\Xi^N(L_a)}\Delta^N_{\gamma_a}(L_a)$, then $\boxplus_{a\in\Sigma}x_a\simeq_{\Xi_E}\boxplus_{a\in\Sigma}\Delta^N_{\gamma_a}(\bar L_a)$;
\item every iterated sum of points measurable with respect to $E[i]$ for some $i<N$ (in particular $\boxplus_{a\in\Sigma}\Delta^N_{\gamma_a}(\bar L_a)$) is split by $(\Xi_E,\Xi'_E)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $V_{a,i}=\delta_i(L_a)$, $\bar V_{a,i}=\delta_i(\bar L_a)$ and $W_{b,i}=\delta_i(E_b)$ $(a,b\in\Sigma,\ i<N)$.

\emph{Step 1: uniformity and the points $\Xi$.} $E$ is uniform on $(\Z/p^N\Z)^\Sigma$ and $L=gE$ with $g$ bijective on $(\Z/p^N\Z)^\Sigma$, so $L$ is uniform, i.e.\ jointly uniform. The base $p$ expansion makes $W=(W_{b,i})_{b,i}$ a bijective image of $E$, and $(\bar V_{a,i})_{a,i}$ is the image of $W$ under the bijection $\bar g$ applied to each layer $(W_{b,i})_{b\in\Sigma}$; so $\bar L$ is a bijective image of $E$ and jointly uniform.

Likewise $(V_{a,i})_{a,i}$ is a bijective image of $L$, so the families $V=(V_{a,i})$, $\bar V=(\bar V_{a,i})$, $W$ are uniform on $\F_p^{\Sigma\times N}$. Let $i\le N$. Reduction modulo $p^i$ is a ring homomorphism and $g\bmod p^i$ is invertible, so $L[{<}i]=(L_a^{[i]})_a=(g\bmod p^i)E[{<}i]$ and $E[{<}i]$ are bijective images of each other. $E^{[i]}_b=\sum_{l<i}\tilde W_{b,l}p^l\bmod p^i$, and $\delta_l(\bar L_a^{[i]})=\bar V_{a,l}$ for $l<i$ (proof of Lemma~\ref{ex:lem:digit}(2)); so $\bar L[{<}i]$ and $E[{<}i]$ are bijective images of $(\bar V_{a,l})_{a,l<i}$ and of $(W_{b,l})_{b,l<i}$, which are bijective images of each other by $\bar g$. Bijective images define the same partition, so
\begin{equation}\label{sj:eq:eta}
 \eta(L[{<}i])=\eta(\bar L[{<}i])=\eta(E[{<}i])\qquad(i\le N),
\end{equation}
and Lemma~\ref{sk:lem:block}(1) gives $\Xi_L=\boxplus_{i<N}\eta(L[{<}i])=\Xi_E=\Xi_{\bar L}$.

\emph{Step 2: carries.} Let $a\in\Sigma$, $i<N$, $\tilde g_{ab},\tilde E_b\in\{0,\dots,p^N-1\}$ the representatives, $\tilde E_b=p^iQ_b+R_b$ with $0\le R_b<p^i$ ($R_b$ is the representative of $E_b^{[i]}$, $Q_b\equiv W_{b,i}\bmod p$) and $M=\sum_b\tilde g_{ab}\tilde E_b$. As $M\equiv\tilde L_a\bmod p^N$ and $N-i\ge1$, $\lfloor M/p^i\rfloor\equiv\lfloor\tilde L_a/p^i\rfloor\bmod p$, and
\[
 \Bigl\lfloor\frac M{p^i}\Bigr\rfloor=\sum_b\tilde g_{ab}Q_b+\Bigl\lfloor\frac{\sum_b\tilde g_{ab}R_b}{p^i}\Bigr\rfloor .
\]
Reducing modulo $p$,
\begin{equation}\label{sj:eq:kappa}
 V_{a,i}=\bar V_{a,i}+\kappa_{a,i}\bigl(E[{<}i]\bigr),\qquad \kappa_{a,i}\bigl((E^{[i]}_b)_b\bigr)=\Bigl\lfloor\frac{\sum_b\tilde g_{ab}R_b}{p^i}\Bigr\rfloor\bmod p .
\end{equation}
As $W$ is uniform on $\F_p^{\Sigma\times N}$, the layer $E[i]=(W_{b,i})_b$ is uniform on $\F_p^\Sigma$ and independent of $(W_{b,l})_{b,l<i}$, of which $E[{<}i]$ is a bijective image. $\bar V_{a,i}$ is the image of $E[i]$ under the nonzero linear form $\bar g_{a\cdot}$, hence uniform, and it is independent of $E[{<}i]$.

\emph{Step 3: proof of (2).} Let $T=\max_{a,i}\sup_{[1,p)}\gamma_{a,i}$ and $t\ge T$. By Lemma~\ref{sj:lem:dom}, $\Gamma_{\gamma_{a,i}}\preccurlyeq\eta_t$; Lemma~\ref{ex:lem:dom}(2) for $x=\Gamma_{\gamma_{a,i}}$, $(E,Z,\kappa)=(\bar V_{a,i},E[{<}i],\kappa_{a,i})$ and \eqref{sj:eq:kappa} give
\begin{equation}\label{sj:eq:term}
 \Gamma_{\gamma_{a,i}}(V_{a,i})\boxplus t\cdot\eta(E[{<}i])=\Gamma_{\gamma_{a,i}}(\bar V_{a,i})\boxplus t\cdot\eta(E[{<}i])\qquad(a\in\Sigma,\ i<N).
\end{equation}
The $rN$ variables $V_{a,l}$ are jointly uniform, so in any enumeration each is independent of the family of the later ones (Lemma~\ref{ex:lem:prob}(2)); Lemma~\ref{ex:lem:joint} with the flat sets $\{\Gamma_\gamma(V_{a,l}):\gamma\text{ a weight function}\}$ of centred points measurable with respect to $V_{a,l}$ (proof of Lemma~\ref{ex:lem:digit}(3)) gives a flat set $\mathcal L$ containing all $\Gamma_\gamma(V_{a,l})$, in particular $\eta(V_{a,l})=\Gamma_1(V_{a,l})$ (D4). $L[{<}i]$ is a bijective image of $(V_{a,l})_{a,l<i}$; by (PC2) and induction (as in the proof of Lemma~\ref{sk:lem:block}(1)) and \eqref{sj:eq:eta}, $\eta(E[{<}i])$ is an iterated sum of the points $\eta(V_{a,l})$ $(a\in\Sigma,\ l<i)$, each with coefficient $1$. Consider
\[
 A_t=\Bigl(\mathop{\boxplus}_{a\in\Sigma}\Delta^N_{\gamma_a}(L_a)\Bigr)\boxplus(rt)\cdot\Xi_E,\qquad M_t=\mathop{\boxplus}_{a\in\Sigma}\mathop{\boxplus}_{i<N}\Bigl(\Gamma_{\gamma_{a,i}}(V_{a,i})\boxplus t\cdot\eta(E[{<}i])\Bigr).
\]
With the atoms $\Gamma_{\gamma_{a,i}}(V_{a,i})$ and $\eta(V_{a,l})$ of $\mathcal L$, $\Xi_E=\boxplus_{i<N}\eta(E[{<}i])$ (Step~1) and $\sum_{i<N}[l<i]=N-1-l$, both $A_t$ and $M_t$ have the coefficient $1$ at $\Gamma_{\gamma_{a,i}}(V_{a,i})$ and the coefficient $rt(N-1-l)$ at $\eta(V_{a,l})$; so $A_t=M_t$ (Lemma~\ref{gm:lem:flat}).

The same argument for $\bar L$ (the $\bar V_{a,l}$ are jointly uniform by Step~1, and \eqref{sj:eq:eta}) gives $\bar A_t=\bar M_t$ for the points $\bar A_t,\bar M_t$ defined with $\bar L_a,\bar V_{a,i}$ in place of $L_a,V_{a,i}$. By \eqref{sj:eq:term}, the iterated sums $M_t$ and $\bar M_t$ have equal terms, so $M_t=\bar M_t$. Hence
\[
 \operatorname{dist}^{\Xi_E}_{rt}\Bigl(\mathop{\boxplus}_{a\in\Sigma}\Delta^N_{\gamma_a}(L_a),\mathop{\boxplus}_{a\in\Sigma}\Delta^N_{\gamma_a}(\bar L_a)\Bigr)=\operatorname{dist}(A_t,\bar A_t)=0\qquad(t\ge T),
\]
and (2) follows from Lemma~\ref{ex:inp:quot}(1).

\emph{Step 4: proof of (3).} Let $\Sigma=\{a_1,\dots,a_r\}$ be the enumeration, $\Xi_a=\Xi^N(L_a)$, $\Delta_a=\Delta^N_{\gamma_a}(L_a)$, and $T_k=(L_{a_l})_{l\ge k}$ $(1\le k\le r+1$, $T_{r+1}$ constant$)$; $L_{a_k}$ is independent of $T_{k+1}$ (Lemma~\ref{ex:lem:prob}(2)). Let $y_a\in\{x_a,\Delta_a\}$ and $t\ge0$.

By Lemma~\ref{pj:lem:centre} and Lemma~\ref{sw:lem:tcent} (for $L_a$ in place of $E$ and $y=y_a$; $\Delta_a\simeq_{\Xi_a}\Delta_a$), $y_a$, $t\cdot\Xi_a$ and $y_a\boxplus t\cdot\Xi_a$ are centred (Lemma~\ref{ex:lem:basic}(3)), and they are measurable with respect to $L_a$ (hypothesis, Lemma~\ref{ex:lem:basic}(2), $\Xi_a$ is an iterated sum of the $\eta(L_a^{[i]})$).

Put $U_k=\boxplus_{l\ge k}y_{a_l}$ and $S_k=\boxplus_{l\ge k}\Xi_{a_l}$ (iterated sums in increasing order of $l$), measurable with respect to $T_k$. By Lemma~\ref{ex:lem:basic}(1) and the third identity of (PC3) for $(Z,Z')=(L_{a_k},T_{k+1})$, $(x,x')=(y_{a_k},t\cdot\Xi_{a_k})$, $(y,y')=(U_{k+1},t\cdot S_{k+1})$,
\[
 U_k\boxplus t\cdot S_k=\bigl(y_{a_k}\boxplus U_{k+1}\bigr)\boxplus\bigl(t\cdot\Xi_{a_k}\boxplus t\cdot S_{k+1}\bigr)=\bigl(y_{a_k}\boxplus t\cdot\Xi_{a_k}\bigr)\boxplus\bigl(U_{k+1}\boxplus t\cdot S_{k+1}\bigr),
\]
and downward induction gives $U_1\boxplus t\cdot S_1=\boxplus_{a\in\Sigma}(y_a\boxplus t\cdot\Xi_a)$. By Lemma~\ref{sk:lem:block}(1) for $L$ and (1), $S_1=\Xi_L=\Xi_E$. By Lemma~\ref{rp:lem:inner}(5),
\[
 \operatorname{dist}^{\Xi_E}_t\Bigl(\mathop{\boxplus}_{a\in\Sigma}x_a,\mathop{\boxplus}_{a\in\Sigma}\Delta_a\Bigr)\le\sum_{a\in\Sigma}\operatorname{dist}^{\Xi_a}_t(x_a,\Delta_a)\xrightarrow[t\to\infty]{}\sum_{a\in\Sigma}d_{\Xi_a}(x_a,\Delta_a)=0
\]
(Lemma~\ref{ex:inp:quot}(1)). So $\boxplus_ax_a\simeq_{\Xi_E}\boxplus_a\Delta_a$, and (3) follows from (2) and the triangle inequality of Lemma~\ref{ex:inp:quot}(1).

\emph{Step 5: proof of (4).} By Lemma~\ref{sk:lem:block}(2) (with $n=N$ and $Z$ constant). The point $\Gamma_{\gamma_{a,i}}(\bar V_{a,i})$ is measurable with respect to $\bar V_{a,i}$ (Lemma~\ref{ex:lem:digit}(1)), a function of $E[i]$ by \eqref{sj:eq:L}, hence with respect to $E[i]$ (Lemma~\ref{ex:lem:basic}(2)); and $\Delta^N_{\gamma_a}(\bar L_a)$ is an iterated sum of these points.
\end{proof}


\subsection{Barycentres of orthogonal perturbations}\label{sj:sss:bar}
We compute the barycentre of the points $\zeta\boxplus N_k$ obtained from a point $\zeta$ by mutually orthogonal opposite pairs (Lemma~\ref{sj:lem:bar}), and prove the barycentric bound for the approximants (Proposition~\ref{sj:prop:approx}) from Proposition~\ref{sy:inp:approx}, with Lemma~\ref{bc:lem:var}(2). We use the barycentres of Definition~\ref{bc:def:bar} with Lemma~\ref{bc:lem:rules}, the opposite pairs of Lemma~\ref{gm:lem:split}, and $d_\Xi$ of Lemma~\ref{ex:inp:quot}.

\begin{lemma}[Barycentres of orthogonal perturbations]\label{sj:lem:bar}
Let $\mathcal M$ be a filtered space over $K$, $N\in\N$, $K_N=N+1$, $\zeta$ a point and $(N_k,P_k)$ $(k\le N)$ opposite pairs such that $\zeta$ and $N_l$ are split by $(N_k,P_k)$ for all $k,l\le N$, and, for some $C\ge0$,
\[
 \langle\zeta,N_k\rangle=0,\qquad\langle N_k,N_l\rangle=0\ (k\ne l),\qquad\|N_k\|^2=C\qquad(k,l\le N).
\]
Put $b_k=\zeta\boxplus N_k$ and $Y=\operatorname{Bar}_N(b)$. Then
\[
 \|Y\|^2=\|\zeta\|^2+C/K_N,\qquad \operatorname{dist}(Y,\zeta)^2=C/K_N.
\]
\end{lemma}

\begin{proof}
Let $\mathcal Q$ be the set of points split by $(N_k,P_k)$ for all $k\le N$. By Lemma~\ref{gm:lem:split}(3), $\mathcal Q$ is a closed cone; it contains $\zeta$ and the $N_l$, hence the $b_k$, and $Y\in\mathcal Q$ (Lemma~\ref{bc:lem:rules}(4), as in the proof of Lemma~\ref{bc:lem:var}).

\emph{Step 1: additivity.} Let $z,x\in\mathcal Q$, $k\le N$ and $t\ge0$. As in the proof of Lemma~\ref{ex:lem:transfer}, $(t\cdot N_k,t\cdot P_k)$ is opposite and $z,x$ are split by it; $x'=x\boxplus t\cdot N_k$ is split by it (Lemma~\ref{gm:lem:split}(3)) and $x'\boxplus t\cdot P_k=x$ (Lemma~\ref{gm:lem:split}(4)). By Lemma~\ref{rp:lem:inner}(1),(3) and Lemma~\ref{gm:lem:split}(2) ($\langle z,P_k\rangle=-\langle z,N_k\rangle$),
\[
 \langle z,x'\rangle\ge\langle z,x\rangle+t\langle z,N_k\rangle,\qquad \langle z,x\rangle=\langle z,x'\boxplus t\cdot P_k\rangle\ge\langle z,x'\rangle-t\langle z,N_k\rangle,
\]
so
\begin{equation}\label{sj:eq:add}
 \langle z,x\boxplus t\cdot N_k\rangle=\langle z,x\rangle+t\langle z,N_k\rangle\qquad(z,x\in\mathcal Q,\ k\le N,\ t\ge0).
\end{equation}

\emph{Step 2: the barycentre.} Put $c_0=\zeta$, $c_{k+1}=c_k\boxplus K_N^{-1}\cdot N_k$ $(k\le N)$ and $c=c_{N+1}$; by Lemma~\ref{gm:lem:split}(3), $c_k\in\mathcal Q$. By \eqref{sj:eq:add} and induction, for $z\in\mathcal Q$,
\begin{equation}\label{sj:eq:lin}
 \langle z,c\rangle=\langle z,\zeta\rangle+\frac1{K_N}\sum_{k\le N}\langle z,N_k\rangle=\frac1{K_N}\sum_{k\le N}\langle z,b_k\rangle .
\end{equation}
Let $F(z)=\frac1{K_N}\sum_{k\le N}\operatorname{dist}(z,b_k)^2$. By Lemma~\ref{rp:lem:metric}(5), for $z\in\mathcal Q$,
\[
 F(z)-F(c)-\operatorname{dist}(z,c)^2=2\Bigl(\langle z,c\rangle-\frac1{K_N}\sum_k\langle z,b_k\rangle\Bigr)+2\Bigl(\frac1{K_N}\sum_k\langle c,b_k\rangle-\|c\|^2\Bigr)=0,
\]
by \eqref{sj:eq:lin} for $z$ and for $c\in\mathcal Q$ (Lemma~\ref{rp:lem:inner}(1)). At $z=Y$: $F(Y)=F(c)+\operatorname{dist}(Y,c)^2$. By \eqref{bc:eq:bar} at $z=c$, $\operatorname{dist}(c,Y)^2+F(Y)\le F(c)$. Adding, $2\operatorname{dist}(c,Y)^2\le0$, so $Y=c$.

\emph{Step 3: norms.} By \eqref{sj:eq:lin} for $z=\zeta$ and $z=N_l$ (in $\mathcal Q$), with the hypotheses and Lemma~\ref{rp:lem:metric}(5) ($\langle N_l,N_l\rangle=\|N_l\|^2=C$),
\[
 \langle c,\zeta\rangle=\|\zeta\|^2+\frac1{K_N}\sum_k\langle\zeta,N_k\rangle=\|\zeta\|^2,\qquad \langle c,N_l\rangle=\langle N_l,\zeta\rangle+\frac1{K_N}\sum_k\langle N_l,N_k\rangle=\frac C{K_N},
\]
and \eqref{sj:eq:lin} for $z=c$ gives $\|c\|^2=\langle c,\zeta\rangle+\frac1{K_N}\sum_l\langle c,N_l\rangle=\|\zeta\|^2+\frac C{K_N}$. Finally $\operatorname{dist}(c,\zeta)^2=\|c\|^2+\|\zeta\|^2-2\langle c,\zeta\rangle=\frac C{K_N}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sj:prop:approx}]
Let $C$ be as in Proposition~\ref{sy:inp:approx}, $m,N\in\N$, and $\widehat\Xi,\widehat\Xi'$, $(N_k,P_k)_{k\le N}$, $b_k=\zeta\boxplus N_k$ as there; put $Y=\operatorname{Bar}_N(b)$ and $r_{m,N}=d_{\widehat\Xi}(Z_{m,N},Y)$. By Proposition~\ref{sy:inp:approx}(c) and Lemma~\ref{sj:lem:bar},
\[
 \|Y\|^2=\|\zeta\|^2+\frac C{N+1},\qquad\operatorname{dist}(Y,\zeta)=\Bigl(\frac C{N+1}\Bigr)^{1/2}.
\]
$Z_{m,N}=\operatorname{Bar}_N((z_{m+k})_{k\in\N})$ is the equal-weight barycentre of $z_m,\dots,z_{m+N}$. By Proposition~\ref{sy:inp:approx}(b), Lemma~\ref{bc:lem:var}(2) for $(\widehat\Xi,\widehat\Xi')$ and $(x_k,y_k)=(z_{m+k},b_k)$ gives $\|Z_{m,N}\|^2+r_{m,N}^2\le\|Y\|^2$, the first inequality. Let $v$ be supported on $F$. By Proposition~\ref{sy:inp:approx}(a) and Lemma~\ref{ex:inp:quot}(1) ($d_{\widehat\Xi}\le\operatorname{dist}$, triangle inequality),
\[
 d_\Xi(v,\zeta)=d_{\widehat\Xi}(v,\zeta)\le d_{\widehat\Xi}(v,Z_{m,N})+d_{\widehat\Xi}(Z_{m,N},Y)+d_{\widehat\Xi}(Y,\zeta)\le\operatorname{dist}(v,Z_{m,N})+r_{m,N}+\Bigl(\frac C{N+1}\Bigr)^{1/2}.\qedhere
\]
\end{proof}


\subsection{Digit blocks of the approximants}\label{se:sss:blocks}
We prove Proposition~\ref{sy:inp:approx}. We exchange the coordinates of a family of variables with fresh single coordinates by an involution of $\Omega_0$, which moves factor points to factor points (Lemma~\ref{se:lem:swap}), construct an opposite of $\Xi_E$ which also splits the factor points of unions of the supports (Lemma~\ref{se:lem:open}), record a cancellation of factor pairs (Lemma~\ref{se:lem:fact}), and then compare $z_i$ with the digit blocks $b_k$ and compute the pairings of the opposite pairs $(N_k,P_k)$ in a single basis.

We work in the setting of \S\ref{sx:sss:sub}, with the notation of \S\ref{sk:sss:seq} and \S\ref{sj:sss:carry} ($E[i]$, $E[{<}i]$, $\Xi_E$, the vectors of digits $X_\gamma$ with \eqref{sk:eq:X}, Lemmas~\ref{sk:lem:block}, \ref{sk:lem:asym}, \ref{sk:lem:gam}, \ref{sj:lem:dom}, \ref{sj:lem:carry}), the factor pairs $(\eta_I,\theta_I)$ with Lemmas~\ref{ex:inp:box}, \ref{ex:lem:fpair}, the families $x_I$ and (P1) of Definition~\ref{mp:def:pspace}, the group $\mathcal G$ of Definition~\ref{md:def:G}, and $d_\Xi$, $\simeq_\Xi$ with Lemmas~\ref{ex:inp:quot}, \ref{ex:lem:quot}, \ref{ex:lem:transfer}. (PC1)--(PC3) hold for $(\mathfrak W',F)$ (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}), and Lemma~\ref{ex:lem:digit}(3) applies to the digit filtration $D$ (Proposition~\ref{ex:inp:dcone}(a)).

For a finite index set $\Lambda$ in place of $\{0,\dots,n\}$, a uniform $F:\Omega_0\to\F_p^\Lambda$ depending on a finite set and weight functions $\gamma=(\gamma_\lambda)_{\lambda\in\Lambda}$, $X_\gamma(F)=\boxplus_{\lambda\in\Lambda}\Gamma_{\gamma_\lambda}(F_\lambda)$ (a fixed order of $\Lambda$), and \eqref{sk:eq:X} and Lemma~\ref{sk:lem:gam} hold with the same proofs.

We use the following consequence of Step~1 of the proof of Lemma~\ref{sj:lem:bar}, which uses only that $(V,V')$ is opposite: for opposite points $(V,V')$, points $z,x$ split by $(V,V')$ and $t\ge0$,
\begin{equation}\label{se:eq:add}
 \langle z,x\boxplus t\cdot V\rangle=\langle z,x\rangle+t\langle z,V\rangle,\qquad \langle z,V'\rangle=-\langle z,V\rangle ,
\end{equation}
the second identity by Lemma~\ref{gm:lem:split}(2). A scaled opposite pair $(t\cdot V,t\cdot V')$ is opposite and splits the points split by $(V,V')$ (proof of Lemma~\ref{ex:lem:transfer}).

\begin{lemma}[Exchange of coordinates]\label{se:lem:swap}
Let $\Lambda$ be a finite set, $I$ and $K$ disjoint finite sets of factors, and $V=(V_\lambda)_{\lambda\in\Lambda}$ variables with values in $\F_p$ depending on $I$ such that $\omega|_I\mapsto V(\omega)$ is a bijection $\Omega_I\to\F_p^\Lambda$.

There are pairwise distinct factors $f_\lambda\notin I\cup K$ with $p$ elements $(\lambda\in\Lambda)$ and $g\in\mathcal G$ acting through $I\cup A$, $A=\{f_\lambda:\lambda\in\Lambda\}$, with the following properties, where $S_\lambda=\omega_{f_\lambda}\in\{0,\dots,p-1\}=\F_p$:
\begin{enumerate}
\item $g\cdot V_\lambda=S_\lambda$ $(\lambda\in\Lambda)$, and $g\cdot y=y$ for every point $y$ supported on $K$;
\item if $I=B\sqcup B'$ and $\Lambda=\Lambda_1\sqcup\Lambda_2$ with $(V_\lambda)_{\lambda\in\Lambda_1}$ depending on $B$ and $(V_\lambda)_{\lambda\in\Lambda_2}$ on $B'$, then $g\pi_B=\pi_{A_1}$ and $g\pi^B=\pi^{A_1}$ for $A_1=\{f_\lambda:\lambda\in\Lambda_1\}$; hence $g\cdot\eta_B=\eta_{A_1}$ and $g\cdot\theta_B=\theta_{A_1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose pairwise distinct factors $f_\lambda\notin I\cup K$ with $p$ elements $(\lambda\in\Lambda)$, as in the proof of Lemma~\ref{sk:lem:block}; this is possible as $I\cup K$ is finite. Let $\psi:\Omega_I\to\Omega_A$, $\psi(\omega|_I)_{f_\lambda}=V_\lambda(\omega)$, a bijection, and define $g$ by
\[
 (g\omega)|_I=\psi^{-1}(\omega|_A),\qquad (g\omega)|_A=\psi(\omega|_I),\qquad \omega_f(g\omega)=\omega_f(\omega)\quad(f\notin I\cup A).
\]
Then $g\circ g=\mathrm{id}$, so $g\in\mathcal G$ acts through $I\cup A$ (Definition~\ref{md:def:G}) and $g^{-1}=g$.

(1) $(g\cdot V_\lambda)(\omega)=V_\lambda(g\omega)=\psi\bigl(\psi^{-1}(\omega|_A)\bigr)_{f_\lambda}=S_\lambda(\omega)$. As $(I\cup A)\cap K=\varnothing$, $g$ fixes the points supported on $K$.

(2) $\omega|_I\mapsto(V_\lambda)_{\lambda\in\Lambda_1}$ and $\omega|_I\mapsto(V_\lambda)_{\lambda\in\Lambda_2}$ factor through $\Omega_B$, $\Omega_{B'}$, so $\psi=\psi_1\times\psi_2$ with bijections $\psi_1:\Omega_B\to\Omega_{A_1}$, $\psi_2:\Omega_{B'}\to\Omega_{A_2}$, $A_2=A\smallsetminus A_1$.

The class of $\pi^B$ of $\omega$ (fixed coordinates off $B$) is mapped by $g$ onto the set of $\omega''$ with $\omega''|_I=\psi^{-1}(\omega|_A)$, $\omega''|_{A_2}=\psi_2(\omega|_{B'})$, $\omega''=\omega$ off $I\cup A$ and $\omega''|_{A_1}\in\psi_1(\Omega_B)=\Omega_{A_1}$, which is a class of $\pi^{A_1}$.

The class of $\pi_B$ of $\omega$ is mapped onto $\{\omega'':\omega''|_{A_1}=\psi_1(\omega|_B)\}$, a class of $\pi_{A_1}$, as $\omega'|_A$, $\omega'|_{B'}$ and the coordinates off $I\cup A$ are free in the class. So $gx_B=x_{A_1}$, $g[\pi_B]=[\pi_{A_1}]$, and (P1) gives
\[
 g\cdot\theta_B=F(gx_B)=\theta_{A_1},\qquad g\cdot\eta_B=F(g[\pi_B])=\eta_{A_1}.
\]
\end{proof}

\begin{lemma}[An opposite splitting factor points]\label{se:lem:open}
Let $\Sigma$ be a finite set, $G_a$ $(a\in\Sigma)$ pairwise disjoint finite sets of factors, $E=(E_a)_{a\in\Sigma}$ with $E_a:\Omega_0\to\Z/p^r\Z$ $(r\ge1)$ a bijective function of $\omega|_{G_a}$, $I=\bigcup_aG_a$, and $K$ a finite set of factors disjoint from $I$. Then $E$ is jointly uniform, and there is a point $\Xi'_E$ with $\Xi_E\boxplus\Xi'_E=0$ such that every point obtained by $\boxplus$ and $t\cdot$ $(t\ge0)$ from the following points is split by $(\Xi_E,\Xi'_E)$:
\begin{enumerate}
\item[(i)] points measurable with respect to $E[i]$ for some $i<r$;
\item[(ii)] the factor points $\theta_B$, $B=\bigcup_{a\in\Sigma'}G_a$ $(\Sigma'\subseteq\Sigma)$;
\item[(iii)] points supported on $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
$E$ is a bijective function of the uniform $\omega|_I$, hence uniform on $(\Z/p^r\Z)^\Sigma$. Let $\Lambda=\Sigma\times\{0,\dots,r-1\}$ and $V_{a,l}=\delta_l(E_a)$; by the base $p$ expansion, $\omega|_I\mapsto V$ is a bijection $\Omega_I\to\F_p^\Lambda$. Let $f_{a,l}$, $S_{a,l}$, $g$ be as in Lemma~\ref{se:lem:swap} for $(V,I,K)$, and $A_i=\{f_{a,l}:a\in\Sigma,\ l<i\}$ $(i<r)$.

The proof of Lemma~\ref{sk:lem:block}(2) (for $Z$ constant), with this $g$ in place of the element obtained there from (H2), gives $g\cdot\Xi_E=S^+=\boxplus_{i<r}\eta_{A_i}$, the point $\Xi'_E=g^{-1}\cdot S^-$, $S^-=\boxplus_{i<r}\theta_{A_i}$, with $\Xi_E\boxplus\Xi'_E=0$, the splitting of the points (i), and the criterion: a point $w$ is split by $(\Xi_E,\Xi'_E)$ if $g\cdot w$ is split by $(\eta_{A_i},\theta_{A_i})$ for every $i<r$.

(ii) By Lemma~\ref{se:lem:swap}(2) for $B$, $B'=I\smallsetminus B$, $\Lambda_1=\Sigma'\times\{0,\dots,r-1\}$, $g\cdot\theta_B=\theta_{A'}$ with $A'=\{f_{a,l}:a\in\Sigma',\ l<r\}$. Let $i<r$. By Lemma~\ref{ex:lem:fpair}(2), $\theta_{A'}=\theta_{A'\cap A_i}\boxplus\theta_{A'\smallsetminus A_i}$ ($\theta_\varnothing=F(x_\varnothing)=F(0)=0$, as $\pi^\varnothing=\bot$); the first term is supported on $A_i$ and split by $(\eta_{A_i},\theta_{A_i})$ (Lemma~\ref{ex:inp:box}), the second is supported on a set disjoint from $A_i$ and split by Lemma~\ref{ex:lem:fpair}(3); so is the sum (Lemma~\ref{gm:lem:split}(3)).

(iii) By Lemma~\ref{se:lem:swap}(1), $g\cdot w=w$ is supported on $K$, and $K\cap A_i=\varnothing$; Lemma~\ref{ex:lem:fpair}(3).

The last assertion follows from Lemma~\ref{gm:lem:split}(3).
\end{proof}

\begin{lemma}[Cancellation of factor pairs]\label{se:lem:fact}
Let $B,C$ be disjoint finite sets of factors and $a$ a point supported on $B$. Then $(a\boxplus\eta_C)\boxplus\theta_{B\cup C}=a\boxplus\theta_B$. In particular $\eta_C\boxplus\theta_{B\cup C}=\theta_B$.
\end{lemma}

\begin{proof}
The points $a$, $\theta_B$, $a\boxplus\theta_B$ are supported on $B$, hence split by $(\eta_C,\theta_C)$ (Lemma~\ref{ex:lem:fpair}(1),(3), Lemma~\ref{rp:lem:inner}(6)); $\theta_{B\cup C}=\theta_B\boxplus\theta_C$ (Lemma~\ref{ex:lem:fpair}(2)) is split by $(\eta_C,\theta_C)$ (Lemma~\ref{gm:lem:split}(3)).

Lemma~\ref{gm:lem:assoc} for the opposite pair $(\eta_C,\theta_C)$ with $(u,P)=(\theta_{B\cup C},a)$, and for the pair $(\theta_C,\eta_C)$ with $(u,P)=(a,\theta_B)$, and Lemma~\ref{gm:lem:split}(4) give
\[
 (a\boxplus\eta_C)\boxplus\theta_{B\cup C}=(\theta_{B\cup C}\boxplus a)\boxplus\eta_C=\bigl((a\boxplus\theta_B)\boxplus\theta_C\bigr)\boxplus\eta_C=a\boxplus\theta_B .
\]
For $a=0$ use $0\boxplus\eta_C=\eta_C$ (Lemma~\ref{rp:lem:inner}(2)).
\end{proof}

\emph{Notation for the proof.} Put $r=j+1$ and $\Lambda=\{0,1\}\times\{0,\dots,r-1\}$. For a jointly uniform pair $V=(V_0,V_1)$ in $\mathfrak E^{(r)}_P$ let $V^\natural=(\delta_l(V_c))_{(c,l)\in\Lambda}$, uniform on $\F_p^\Lambda$ and a bijective function of $V$, so $\eta(V^\natural)=\eta(V)$. Write $D_\gamma(V)=\Delta^r_{(\gamma_{0,l})_l}(V_0)\boxplus\Delta^r_{(\gamma_{1,l})_l}(V_1)$ for weight functions $\gamma=(\gamma_{c,l})$.

The atoms $\Gamma_{\gamma_{c,l}}(\delta_l(V_c))$ lie in one flat set (Lemma~\ref{ex:lem:joint} for the $2r$ jointly uniform digits), so by Lemma~\ref{gm:lem:flat}
\begin{equation}\label{se:eq:DX}
 D_\gamma(V)=X_\gamma(V^\natural).
\end{equation}
Let $\beta=(\beta_{c,l})$ be the weights of the digit sum of (U4), i.e.\ $\Delta_{3l',\mathbb 1_SP}(T_0)\boxplus\Delta_{3l',\mathbb 1_SQ}(T_1)=D_\beta(Y)$, $Y=(T_0,T_1)$, and put
\[
 \beta^+=(\beta-\theta')_+,\qquad\beta^\wedge=\min(\beta,\theta'),\qquad\beta^-=(\theta'-\beta)_+,\qquad C=\sum_{\lambda\in\Lambda}\int(\beta^-_\lambda)^2\,dm_p ,
\]
weight functions (entrywise). Then $\beta^++\beta^\wedge=\beta$, $\beta^\wedge+\beta^-=\theta'$ and $\beta^+\beta^\wedge=\theta'\beta^+$.

\emph{The weights $\beta^+$.} By definition of $\Delta_{\varrho,\beta}$, $\beta_{c,l}=3l'\gamma[l<j]+\varphi_c(1-\gamma)[l=0]+\varphi_c\gamma[l=j]$ with $\gamma=\gamma_{\eta,l}$, $\varphi_0=\mathbb 1_SP$, $\varphi_1=\mathbb 1_SQ$. As $\gamma$ takes the values $0,1$, $(a\gamma+b(1-\gamma)-\theta')_+=(a-\theta')_+\gamma+(b-\theta')_+(1-\gamma)$.

On $[1,p)$, $(3l'-\theta')_+=R'$, $(\mathbb 1_SP-\theta')_+=\mathbb 1_S\tau'$ and $(\mathbb 1_SQ-\theta')_+=0$ (Proposition~\ref{su:prop:interp}). Comparing with the weights of $\Delta_{R',\mathbb 1_S\tau'}$ and $\Delta_{R',0}$, $\beta^+$ agrees on $[1,p)$ with the weights of $\zeta$; by Lemma~\ref{sj:lem:dom} ($\Gamma_\gamma=\Gamma_{\gamma\mathbb 1_{[1,p)}}$) and \eqref{se:eq:DX},
\begin{equation}\label{se:eq:zeta}
 \zeta=X_{\beta^+}(Y^\natural),\qquad D_\beta(Y)=X_\beta(Y^\natural).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{sy:inp:approx}]
Fix $m,N$, let $J=\{m,\dots,m+N\}$, and for $i\in J$ let $a_i=2i+2$, $b_i=2i+3$, $W_i=(T_{a_i},T_{b_i})$, $I_i=F\cup F_{a_i}\cup F_{b_i}$, $I=\bigcup_{i\in J}I_i$, $F^*=I\smallsetminus F$. Each $T_k$ is a bijective function of $\omega|_{F_k}$ (\S\ref{l5:sss:cone}), and the $F_k$ are pairwise disjoint. Put
\[
 e=Y^\natural,\qquad w_i=W_i^\natural,\qquad x_i=e+w_i\ (\text{in }\F_p^\Lambda),\qquad \mathcal M(F)=X_{\beta^\wedge}(F),\qquad \mathcal P(F)=X_{\beta^-}(F).
\]
$(e,(w_i)_{i\in J})$ is a bijective function of $\omega|_I$, hence uniform on $(\F_p^\Lambda)^{1+|J|}$; so $e$, $x_i$, $w_i$ are pairwise independent, $(e,x_i)$, $(w_i,x_i)$, $(-w_i,x_i)$ are jointly uniform, and $(e,x_i)$, $(w_i,x_i)$ are bijective functions of $\omega|_{I_i}$, so that, by (PC2) and Lemma~\ref{ex:lem:fpair},
\begin{equation}\label{se:eq:etaI}
 \eta_{I_i}=\eta(e)\boxplus\eta(x_i)=\eta(w_i)\boxplus\eta(x_i)=\eta(Y)\boxplus\eta(W_i),\qquad\eta(w_i)=\eta(W_i)=\eta_{F_{a_i}\cup F_{b_i}} .
\end{equation}
For $k\le N$ and $i=m+k$ put
\[
 n^0_i=\eta(x_i)\boxplus\theta_{I_i},\qquad N_k=\mathcal M(e)\boxplus\theta'\cdot n^0_i,\qquad P_k=\mathcal P(w_i),\qquad b_k=\zeta\boxplus N_k .
\]
All points $X_\gamma(e)$, $X_\gamma(w_i)$, $X_\gamma(x_i)$ are centred (\eqref{sk:eq:X}) and supported on $I_i$ (measurable with respect to variables depending on $I_i$). Two facts are used repeatedly. \emph{Fact~1.} If $Z,Z'$ are independent, $c$ is centred and measurable with respect to $Z$, and $y,c'$ are measurable with respect to $Z'$, then (PC3) for $(x,x',y,y')=(0,c,y,c')$ gives
\begin{equation}\label{se:eq:F1}
 \langle y,c\boxplus c'\rangle=\langle0\boxplus y,c\boxplus c'\rangle=\langle0,c\rangle+\langle y,c'\rangle=\langle y,c'\rangle ;
\end{equation}
for $c'=0$ this is $\langle y,c\rangle=0$. \emph{Fact~2.} For $y$ supported on $I_i$, $y$ and $\eta(x_i)$ are split by $(\theta_{I_i},\eta_{I_i})$ (Lemma~\ref{ex:inp:box}), and \eqref{se:eq:add} gives
\begin{equation}\label{se:eq:n0}
 \langle y,n^0_i\rangle=\langle y,\eta(x_i)\rangle-\langle y,\eta_{I_i}\rangle .
\end{equation}

\emph{Step 1: the opposite pairs.} By Lemma~\ref{gm:lem:assoc} for $(\theta_{I_i},\eta_{I_i})$, (PC2) and \eqref{se:eq:etaI}, for $v\in\{e,w_i\}$,
\[
 \eta(v)\boxplus n^0_i=(\eta(v)\boxplus\eta(x_i))\boxplus\theta_{I_i}=\eta_{I_i}\boxplus\theta_{I_i}=0 .
\]
A point $y$ measurable with respect to $v$ is split by $(\eta(v),n^0_i)$: by \eqref{se:eq:n0}, \eqref{se:eq:F1} (for $Z=x_i$, $c=\eta(x_i)$, and $c'\in\{0,\eta(v)\}$) and \eqref{se:eq:etaI}, $\langle y,\eta(v)\rangle+\langle y,n^0_i\rangle=\langle y,\eta(v)\rangle+0-\langle y,\eta(v)\rangle=0$ (Lemma~\ref{gm:lem:split}(2)).

By Lemma~\ref{sj:lem:dom} ($\beta^\wedge\le\theta'$), the termwise argument of the proof of Lemma~\ref{sk:lem:gam} with $\Gamma_{\theta'}(F'_\lambda)=\theta'\cdot\eta(F'_\lambda)$ ((D4), Lemma~\ref{ex:lem:digit}(1)) and \eqref{sk:eq:X} gives $\mathcal M(F+F')\boxplus\theta'\cdot\eta(F')=\mathcal M(F)\boxplus\theta'\cdot\eta(F')$ for jointly uniform $(F,F')$; for $(F,F')=(-w_i,x_i)$ and with $\mathcal M(-w_i)=\mathcal M(w_i)$ (Lemma~\ref{sk:lem:gam}),
\begin{equation}\label{se:eq:shear}
 \mathcal M(e)\boxplus\theta'\cdot\eta(x_i)=\mathcal M(w_i)\boxplus\theta'\cdot\eta(x_i).
\end{equation}
The points $\mathcal M(e),\mathcal M(w_i),\eta(x_i)$ are supported on $I_i$, hence split by $(\theta'\cdot\theta_{I_i},\theta'\cdot\eta_{I_i})$. Lemma~\ref{gm:lem:assoc} for this pair, Lemma~\ref{ex:lem:basic}(1) and \eqref{se:eq:shear} give
\begin{equation}\label{se:eq:Nk}
 N_k=\bigl(\mathcal M(e)\boxplus\theta'\cdot\eta(x_i)\bigr)\boxplus\theta'\cdot\theta_{I_i}=\bigl(\mathcal M(w_i)\boxplus\theta'\cdot\eta(x_i)\bigr)\boxplus\theta'\cdot\theta_{I_i}=\mathcal M(w_i)\boxplus\theta'\cdot n^0_i .
\end{equation}
$\mathcal P(w_i)$ and $\mathcal M(w_i)$ are split by $(\theta'\cdot n^0_i,\theta'\cdot\eta(w_i))$, and $\mathcal P(w_i)\boxplus\mathcal M(w_i)=X_{\theta'}(w_i)=\theta'\cdot\eta(w_i)$ (\eqref{sk:eq:X}, Lemma~\ref{ex:lem:basic}(1)); Lemma~\ref{gm:lem:assoc} gives
\[
 P_k\boxplus N_k=\mathcal P(w_i)\boxplus\bigl(\mathcal M(w_i)\boxplus\theta'\cdot n^0_i\bigr)=\theta'\cdot\eta(w_i)\boxplus\theta'\cdot n^0_i=\theta'\cdot\bigl(\eta(w_i)\boxplus n^0_i\bigr)=0 .
\]
So $(N_k,P_k)$ is opposite, and $\|N_k\|^2=\|P_k\|^2=C$ by Lemma~\ref{gm:lem:split}(1) and \eqref{sk:eq:X}.

\emph{Step 2: the point $\zeta$.} By \eqref{se:eq:zeta}, $\zeta=X_{\beta^+}(e)$. By \eqref{se:eq:F1} for $(Z,Z')=(w_i,e)$, $\langle\zeta,P_k\rangle=0$. By Step~1, $\zeta$ and $\mathcal M(e)$ are split by $(\eta(e),n^0_i)$; by \eqref{se:eq:add} for the pair $(n^0_i,\eta(e))$ and \eqref{sk:eq:X} ($\eta(e)=X_1(e)$),
\[
 \langle\zeta,N_k\rangle=\langle\zeta,\mathcal M(e)\rangle-\theta'\langle\zeta,\eta(e)\rangle=\sum_{\lambda\in\Lambda}\int\bigl(\beta^+_\lambda\beta^\wedge_\lambda-\theta'\beta^+_\lambda\bigr)\,dm_p=0 .
\]
So $\langle\zeta,N_k\rangle+\langle\zeta,P_k\rangle=0$, and $\zeta$ is split by $(N_k,P_k)$ (Lemma~\ref{gm:lem:split}(2)).

\emph{Step 3: one basis for the list.} Put $X=e+\sum_{i\in J}w_i$. $(X,(w_i)_{i\in J})$ is a bijective function of $(e,(w_i)_i)$, hence of $\omega|_I$, and for $i\in J$, $(x_i,(w_{i'})_{i'\ne i})$ and $(X,(w_{i'})_{i'\ne i})$ are bijective functions of each other. Let $C_i=I\smallsetminus I_i=\bigcup_{i'\ne i}(F_{a_{i'}}\cup F_{b_{i'}})$. By Lemma~\ref{ex:lem:entropy}(2) and Lemma~\ref{se:lem:fact} ($a=\eta(x_i)$, $B=I_i$, $C=C_i$),
\begin{equation}\label{se:eq:basis}
 n^0_i=\eta(x_i)\boxplus\theta_{I_i}=\bigl(\eta(x_i)\boxplus\eta_{C_i}\bigr)\boxplus\theta_I=\eta\bigl((X,(w_{i'})_{i'\ne i})\bigr)\boxplus\theta_I .
\end{equation}
Let $g'$, $f_\lambda$ be as in Lemma~\ref{se:lem:swap} for $I$, $K=\varnothing$ and the $\F_p$-components of $(X,(w_i)_{i\in J})$, $A'$ the set of the new factors, $A'_i$ those of the components of $w_i$. By Lemma~\ref{se:lem:swap}, Lemma~\ref{ex:lem:basic}(2) and \eqref{se:eq:basis}, $g'\cdot w_i$ is a bijective function of $\omega|_{A'_i}$, $g'\cdot\theta_I=\theta_{A'}$, and, by Lemma~\ref{se:lem:fact} ($a=0$),
\[
 g'\cdot n^0_i=\eta_{A'\smallsetminus A'_i}\boxplus\theta_{A'}=\theta_{A'_i}.
\]
So $g'\cdot P_k=\mathcal P(g'\cdot w_i)$ and, by \eqref{se:eq:Nk}, $g'\cdot N_k=\mathcal M(g'\cdot w_i)\boxplus\theta'\cdot\theta_{A'_i}$ are supported on $A'_i$. For an invariant point $q$ (supported on $\varnothing$, hence split by $(\theta_{A'_i},\eta_{A'_i})$, Lemma~\ref{ex:inp:box}), \eqref{se:eq:add} gives $\langle q,g'\cdot N_k\rangle=\langle q,\mathcal M(g'\cdot w_i)\rangle+\theta'\langle q,\theta_{A'_i}\rangle\le0$, as both points are centred (Lemma~\ref{ex:lem:fpair}(1)); so $g'\cdot N_k$ is centred.

Let $k\ne k'$ $(k,k'\le N)$, $i=m+k$, $i'=m+k'$; $A'_i\cap A'_{i'}=\varnothing$. By Corollary~\ref{id:cor:orth} and as $g'$ preserves $\langle\cdot,\cdot\rangle$,
\[
 \langle N_k,N_{k'}\rangle=\langle g'\cdot N_k,g'\cdot N_{k'}\rangle=0,\qquad \langle N_{k'},P_k\rangle=\langle g'\cdot N_{k'},g'\cdot P_k\rangle=0,
\]
so $N_{k'}$ is split by $(N_k,P_k)$ (Lemma~\ref{gm:lem:split}(2)); $N_k$ is split by $(N_k,P_k)$ (Lemma~\ref{gm:lem:split}(3)). With Steps~1 and~2 this proves (c).

\emph{Step 4: the opposites $\widehat\Xi$, $\widehat\Xi'$, and (a).} Let $E=(T_0,T_1,(T_{a_i},T_{b_i})_{i\in J})$, $E^*=(T_{a_i},T_{b_i})_{i\in J}$, and $\widehat\Xi=\Xi_E$. By Lemma~\ref{sk:lem:block}(1), $\widehat\Xi=\Xi\boxplus\Xi_{E^*}=\Xi_{E_i}\boxplus\Xi_{E^{(i)}}$ for $E_i=(T_0,T_1,T_{a_i},T_{b_i})$ and $E^{(i)}=(T_{a_{i'}},T_{b_{i'}})_{i'\ne i}$.

Let $\widehat\Xi'=\Xi'_E$ be as in Lemma~\ref{se:lem:open} for $E$ ($G_a=F_a$, $K=\varnothing$), and $\Xi'_{E^*}$ as in Lemma~\ref{se:lem:open} for $E^*$ and $K=F$. Let $v$ be supported on $F$. The points $v$, $\zeta$ (measurable with respect to $Y$) and $\Xi=\Xi_{(T_0,T_1)}$ are supported on $F$, hence split by $(\Xi_{E^*},\Xi'_{E^*})$; Lemma~\ref{sk:lem:asym} gives
\[
 d_{\widehat\Xi}(v,\zeta)=d_{\Xi\boxplus\Xi_{E^*}}(v,\zeta)=d_\Xi(v,\zeta),
\]
which is (a).

\emph{Step 5: splitting of $b_k$.} The points $X_\gamma(e)$, $X_\gamma(w_i)$, $X_\gamma(x_i)$ are iterated sums of points $\Gamma_{\gamma_{c,l}}(\cdot)$ of digits which are functions of $E[l]$, and $I_i=\bigcup_{a\in\{0,1,a_i,b_i\}}F_a$; by Lemma~\ref{se:lem:open}(i),(ii), $\zeta$, $\mathcal M(e)$, $D_\beta(Y)$, $\eta(x_i)$, $\theta_{I_i}$, $n^0_i$, $N_k$ and $b_k$ are split by $(\widehat\Xi,\widehat\Xi')$.

\emph{Step 6: the relation $z_i\simeq_{\widehat\Xi}b_k$.} Let $k\le N$, $i=m+k$, $u'=\eta((T_0+T_{a_i},T_1+T_{b_i}))$, so $z_i=u\boxplus\theta'\cdot(u'\boxplus\theta_{I_i})$, and $D=D_\beta(Y)$.

(1) By (U4), $u\simeq_\Xi D$. The points $u$ (by (U1)), $D$ and $\Xi$ are measurable with respect to $Y$, hence split by $(\Xi_{E^*},\Xi''_{E^*})$, where $\Xi''_{E^*}$ is as in Lemma~\ref{sk:lem:block}(2) for $E^*$ and $Z=Y$; Lemma~\ref{ex:lem:transfer} gives $u\simeq_{\widehat\Xi}D$.

(2) Lemma~\ref{sj:lem:carry}(2) for the family $E_i$ (enumerated $T_0,T_1,T_{a_i},T_{b_i}$), the matrix $\bigl(\begin{smallmatrix}1&0&1&0\\0&1&0&1\\0&0&1&0\\0&0&0&1\end{smallmatrix}\bigr)$, i.e.\ $L_0=T_0+T_{a_i}$, $L_1=T_1+T_{b_i}$, $L_2=T_{a_i}$, $L_3=T_{b_i}$, and the weights $1,1,0,0$ gives, with $\Delta^r_0=0$, $\Delta^r_1=\eta$ (Lemma~\ref{ex:lem:digit}(1),(2)), (PC2) for the independent components and $\delta_l(\bar L_c)=\delta_l(T_c)+\delta_l(T_{a_i\text{ or }b_i})$,
\[
 u'=\eta(L_0)\boxplus\eta(L_1)\ \simeq_{\Xi_{E_i}}\ \eta(\bar L_0)\boxplus\eta(\bar L_1)=\eta(x_i).
\]
$u'$, $\eta(x_i)$, $\Xi_{E_i}$ are measurable with respect to $E_i$, hence split by $(\Xi_{E^{(i)}},\Xi'_{E^{(i)}})$ (Lemma~\ref{sk:lem:block}(2) for $E^{(i)}$, $Z=E_i$); Lemma~\ref{ex:lem:transfer} and Lemma~\ref{ex:inp:quot}(1) give $\theta'\cdot u'\simeq_{\widehat\Xi}\theta'\cdot\eta(x_i)$.

(3) By \eqref{se:eq:F1} ($Z=Y+W_i$, resp.\ $x_i$, independent of $Y$), $\langle u,\theta'\cdot u'\rangle=0=\langle D,\theta'\cdot\eta(x_i)\rangle$. By Step~5 and Lemma~\ref{ex:lem:quot},
\[
 x:=u\boxplus\theta'\cdot u'\ \simeq_{\widehat\Xi}\ y:=D\boxplus\theta'\cdot\eta(x_i).
\]

(4) The points $u,u',D,\eta(x_i)$ are supported on $I_i$, so by Lemma~\ref{gm:lem:split}(3) and \eqref{se:eq:add} for $(\theta_{I_i},\eta_{I_i})$,
\[
 \langle x,\theta_{I_i}\rangle=-\langle u,\eta_{I_i}\rangle-\theta'\langle u',\eta_{I_i}\rangle,\qquad \langle y,\theta_{I_i}\rangle=-\langle D,\eta_{I_i}\rangle-\theta'\langle\eta(x_i),\eta_{I_i}\rangle .
\]
$Y+W_i$ and $x_i$ are uniform on sets of $p^{2r}$ elements and functions of $\omega|_{I_i}$, so $\langle u',\eta_{I_i}\rangle=\langle\eta(x_i),\eta_{I_i}\rangle=2r\log p$ (Lemma~\ref{ex:lem:entropy}(1)). By \eqref{se:eq:etaI} and \eqref{se:eq:F1} ($Z=W_i$, $c=\eta(W_i)$), $\langle u,\eta_{I_i}\rangle=\langle u,\eta(Y)\rangle$ and $\langle D,\eta_{I_i}\rangle=\langle D,\eta(Y)\rangle$.

Let $\Xi'$ be as in Lemma~\ref{sk:lem:block}(2) for $(T_0,T_1)$; $D$ and $\eta(Y)=X_1(e)$ are iterated sums of points measurable with respect to the digit layers of $Y$, hence split by $(\Xi,\Xi')$, and Lemma~\ref{ex:lem:quot} gives $\langle u,\eta(Y)\rangle\le\langle D,\eta(Y)\rangle$.

Hence $\langle y,\theta'\cdot\theta_{I_i}\rangle\le\langle x,\theta'\cdot\theta_{I_i}\rangle$, and Lemma~\ref{ex:lem:quot} (Step~5 for $y$ and $\theta'\cdot\theta_{I_i}$) gives $x\boxplus\theta'\cdot\theta_{I_i}\simeq_{\widehat\Xi}y\boxplus\theta'\cdot\theta_{I_i}$.

(5) By Lemma~\ref{gm:lem:assoc} for $(\theta'\cdot\theta_{I_i},\theta'\cdot\eta_{I_i})$ and Lemma~\ref{ex:lem:basic}(1),
\[
 z_i=u\boxplus(\theta'\cdot u'\boxplus\theta'\cdot\theta_{I_i})=x\boxplus\theta'\cdot\theta_{I_i}.
\]
By \eqref{se:eq:zeta} and \eqref{sk:eq:X}, $D=\zeta\boxplus\mathcal M(e)$; (PC3) for $(Z,Z')=(e,x_i)$ and the points $(\zeta,\mathcal M(e),0,\theta'\cdot\eta(x_i))$ (centred, $\zeta\boxplus\mathcal M(e)=D$ centred) and Lemma~\ref{gm:lem:assoc} for $(\theta'\cdot\theta_{I_i},\theta'\cdot\eta_{I_i})$ give, with \eqref{se:eq:Nk},
\[
 y\boxplus\theta'\cdot\theta_{I_i}=\bigl(\zeta\boxplus(\mathcal M(e)\boxplus\theta'\cdot\eta(x_i))\bigr)\boxplus\theta'\cdot\theta_{I_i}=\zeta\boxplus\Bigl(\bigl(\mathcal M(e)\boxplus\theta'\cdot\eta(x_i)\bigr)\boxplus\theta'\cdot\theta_{I_i}\Bigr)=\zeta\boxplus N_k=b_k .
\]
So $z_{m+k}\simeq_{\widehat\Xi}b_k$; with Step~5 this is (b). $C$ does not depend on $m,N$.
\end{proof}


\subsection{The digit relation of the interpolant at the node 6}\label{sh:sss:interp}
We prove Proposition~\ref{sy:inp:interp}. The squared norm of $u$ equals the digit bound along the node set $N_6$ (Lemma~\ref{sh:lem:norm}); the case of equality, Proposition~\ref{mt:prop:attain}(2), gives $u\simeq Z_{N_6,\bar6}$; we write $Z_{N_6,\bar6}$ as a sum of digit sums of the carry-free variables of $(T_0,T_1)$ (Lemma~\ref{sh:lem:Z}), and Lemma~\ref{sj:lem:carry}(2) removes the carries.

We work in the setting of \S\ref{sx:sss:sub} with \eqref{su:eq:PQ}, and use the bound $M_C$ of Proposition~\ref{mt:prop:attain}, Lemma~\ref{ms:lem:layer}, the points $\Xi_E$ of Lemma~\ref{sk:lem:block} and the carry-free variables \eqref{sj:eq:L}. Let $S\subseteq\R$ be a Borel set, $x\in\operatorname{Lift}(l',l'\mathbb 1_S)$, $u=u_{S,x}$, and use the data \eqref{mt:eq:data}, \eqref{mt:eq:Z} of \S\ref{mt:sss:general} for the pair $(A_0,A_1)$ in place of $(A,B)$ and
\begin{equation}\label{sh:eq:data}
 \varrho=l',\qquad\beta=l'\mathbb 1_S,\qquad N=j+1,\qquad C=N_6,\qquad s=\bar6,\qquad h=\begin{pmatrix}1&6\\1&2\end{pmatrix}.
\end{equation}
Here $\beta$ is a weight function (F1); $(A_0,A_1)$ is jointly uniform modulo $q_j=p^{j+1}$ and a function of $(T_0,T_1)$, which depends on the finite set $F$; so \S\ref{mt:sss:general} applies, with $a_i=\delta_i(A_0)$, $b_i=\delta_i(A_1)$, $\ell_{i,t}=a_i+tb_i$ $(t\in\F_p)$. For $v\in N_6$ the representative is $\tilde v\in\{0,2,3\}$, so $X_v=\mathcal X_{x,l'}(A_0,A_1;\tilde v)$ and $u=\mathcal I(N_6,(X_v)_{v\in N_6};\bar6)$ is the point $U$ of Proposition~\ref{mt:prop:attain}. As $p\ge7$, $|N_6|=3$, $\bar6\notin N_6$, $\bar2\ne\bar6$, and $\det h=-4$ is a unit modulo $p^N$ and modulo $p$.

\begin{lemma}[Norm of the interpolant]\label{sh:lem:norm}
In this setting,
\[
\begin{gathered}
 \mathbb 1_S(\mu)\bigl(P(\mu)^2+Q(\mu)^2\bigr)=Q_{N_6}\bigl(\mu,\beta(\mu)\bigr)\quad(\mu\in\R),\\ \|u\|^2=M_{N_6}=18\,l'^2m_G+\int Q_{N_6}\bigl(\mu,\beta(\mu)\bigr)\,dm_p(\mu).
\end{gathered}
\]
\end{lemma}

\begin{proof}
\emph{Pointwise identity.} For $\mu\le0$ both sides vanish (\S\ref{wl:sss:general}, \eqref{su:eq:PQ}). Let $\mu>0$. If $\mu\notin S$, the right side is $Q_{N_6}(\mu,0)=\frac12\mu^2\delta_{N_6}(0)^2=0$ (Lemma~\ref{wl:lem:delta}). Let
\[
 \begin{gathered}
 \mu\in S,\qquad \omega=l'/\mu,\qquad \delta=\delta_{N_6}(\omega),\qquad c=c_{N_6}(\omega)=\frac12(3\omega-\delta),\\
 b_t=b_{N_6,\bar6,t}(\omega).
 \end{gathered}
\]

If $\delta=0$, then $b_{\bar6}=b_{\bar2}=0=\delta$; if $\delta>0$, Lemma~\ref{su:lem:three}(3) and $\bar2\ne\bar6$ give $\{b_{\bar6},b_{\bar2}\}=\{\delta,0\}$. In both cases, by \eqref{su:eq:PQ},
\[
\begin{aligned}
 P(\mu)^2+Q(\mu)^2&=\mu^2\bigl((c+b_{\bar6})^2+(c+b_{\bar2})^2\bigr)=\mu^2\bigl(2c^2+2c\delta+\delta^2\bigr)\\&=\tfrac12\mu^2\bigl(9\omega^2+\delta^2\bigr)=\tfrac12\bigl(9l'^2+\mu^2\delta^2\bigr)=Q_{N_6}(\mu,l').
\end{aligned}
\]
\emph{Norm.} Let $B$ be the bundle of $\mathsf O$, $V'=G'(e_0)\boxplus G'(e_1)$ and $y=B^{\mathbb 1_SP}_F(e_0)\boxplus B^{\mathbb 1_SQ}_F(e_1)$. By (U3) of Proposition~\ref{su:prop:interp} and Lemma~\ref{rp:lem:inner}(2), $\pi_*u=y\boxplus(3l')\cdot V'$. By \eqref{l4:eq:pilip} and Lemma~\ref{lt3:lem:orth}(3) with $t=3l'$,
\[
 \|u\|^2=\|\pi_*u\|^2=\|y\|^2+18\,l'^2m_G .
\]
As $e_0=d_{\bar0}$, $e_1=d_\infty$ and $\bar0\ne\infty$, Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{wm:lem:gram}(1) for $B$, Proposition~\ref{pj:inp:datum} ($m_B=m_p$) and the pointwise identity give
\[
 \|y\|^2=\int(\mathbb 1_SP)^2\,dm_B+\int(\mathbb 1_SQ)^2\,dm_B+0=\int\mathbb 1_S\bigl(P^2+Q^2\bigr)\,dm_p=\int Q_{N_6}\bigl(\mu,\beta(\mu)\bigr)\,dm_p(\mu).
\]
With $2|N_6|^2\varrho^2=18\,l'^2$ this is $\|u\|^2=M_{N_6}$.
\end{proof}

Let $\bar L_0,\bar L_1$ be the carry-free variables \eqref{sj:eq:L} for $\Sigma=\{0,1\}$, $E=(A_0,A_1)$ and $g=h$; so $\delta_i(\bar L_0)=\ell_{i,\bar6}$, $\delta_i(\bar L_1)=\ell_{i,\bar2}$ $(i<N)$, while $L_0=A_0+6A_1=T_0$ and $L_1=A_0+2A_1=T_1$. With $\alpha_i$, $\kappa_i$ of \eqref{mt:eq:data} put
\begin{equation}\label{sh:eq:wts}
 \gamma^P_i=3l'\alpha_i+\kappa_i\mathbb 1_SP,\qquad\gamma^Q_i=3l'\alpha_i+\kappa_i\mathbb 1_SQ\qquad(i<N);
\end{equation}
by the definition of $\Delta_{\varrho,\beta}$ in \S\ref{sx:sss:sub}, $\Delta_{3l',\mathbb 1_SP}(L)=\Delta^N_{\gamma^P}(L)$ and $\Delta_{3l',\mathbb 1_SQ}(L)=\Delta^N_{\gamma^Q}(L)$.

\begin{lemma}[The interpolated digit model at the node 6]\label{sh:lem:Z}
In this setting, $Z_{N_6,\bar6}=\Delta^N_{\gamma^P}(\bar L_0)\boxplus\Delta^N_{\gamma^Q}(\bar L_1)$.
\end{lemma}

\begin{proof}
\emph{The flat set.} By Lemma~\ref{sj:lem:carry}(1), $(\bar L_0,\bar L_1)$ is jointly uniform modulo $p^N$; it is a function of $(A_0,A_1)$, hence depends on a finite set. Let $\Pi(\phi,\chi)=P_0(\phi,\chi)$ be the points of Lemma~\ref{ms:lem:layer} for the pair $(\bar L_0,\bar L_1)$ and the parameter $0\in\F_p$ ($\ell'_i=\ell_{i,\bar6}$, $b'_i=\ell_{i,\bar2}$), for families $\phi=(\phi_i)_{i<N}$, $\chi=(\chi_i)_{i<N}$ of weight functions.

For a weight function $\psi$ and $i<N$ let $\psi\epsilon_i=(\psi\,[k=i])_{k<N}$. By the last assertion of Lemma~\ref{ms:lem:layer}(1) (one point) and $\Gamma_0=0$ (Lemma~\ref{ex:lem:digit}(1)),
\begin{equation}\label{sh:eq:atoms}
 \Gamma_\psi(\ell_{i,\bar6})=\Pi(\psi\epsilon_i,0),\qquad\Gamma_\psi(\ell_{i,\bar2})=\Pi(0,\psi\epsilon_i),\qquad 0=\Pi(0,0),
\end{equation}
and by Lemma~\ref{ms:lem:layer}(1), $\Pi(\phi,\chi)\boxplus\Pi(\phi',\chi')=\Pi(\phi+\phi',\chi+\chi')$ and $t\cdot\Pi(\phi,\chi)=\Pi(t\phi,t\chi)$ $(t\ge0)$. By induction on the number of terms,
every iterated sum of points $\Pi(\phi^{(k)},\chi^{(k)})$ $(k\le r)$, in any order and grouping, satisfies
\begin{equation}\label{sh:eq:sum}
 \mathop{\boxplus}_{k\le r}\Pi\bigl(\phi^{(k)},\chi^{(k)}\bigr)=\Pi\Bigl(\sum_{k\le r}\phi^{(k)},\sum_{k\le r}\chi^{(k)}\Bigr).
\end{equation}
As $\Delta^N_{\phi}(\bar L_0)=\boxplus_{i<N}\Gamma_{\phi_i}(\ell_{i,\bar6})$ and $\Delta^N_{\chi}(\bar L_1)=\boxplus_{i<N}\Gamma_{\chi_i}(\ell_{i,\bar2})$, \eqref{sh:eq:atoms} and \eqref{sh:eq:sum} give
\begin{equation}\label{sh:eq:Delta}
 \Delta^N_{\phi}(\bar L_0)\boxplus\Delta^N_{\chi}(\bar L_1)=\Pi(\phi,\chi).
\end{equation}

\emph{Layers.} Let $i<N$ and $\psi$ a weight function. By Lemma~\ref{ms:lem:layer}(1) for $(A_0,A_1)$, $(a_i,b_i)$ is jointly uniform with values in $\F_p$, and it depends on a finite set. Lemma~\ref{mt:lem:gl} for $(e,e')=(a_i,b_i)$ and $h\bmod p\in\operatorname{GL}_2(\F_p)$, and \eqref{sh:eq:atoms}, \eqref{sh:eq:sum} give
\begin{equation}\label{sh:eq:pair}
 \Gamma_\psi(a_i)\boxplus\Gamma_\psi(b_i)=\Gamma_\psi(\ell_{i,\bar6})\boxplus\Gamma_\psi(\ell_{i,\bar2})=\Pi(\psi\epsilon_i,\psi\epsilon_i).
\end{equation}

\emph{The point $V_{A_0A_1}$.} By Lemma~\ref{ms:lem:layer}(3),(1) for $(A_0,A_1)$ and the parameter $0$, $V_{A_0A_1}=T'_0\boxplus(T'_1\boxplus(\cdots\boxplus T'_{N-1}))$ with $T'_i=\Gamma_{\alpha_i}(a_i)\boxplus\Gamma_{\alpha_i}(b_i)$, an iterated sum in which each point $\Gamma_{\alpha_i}(a_i)$, $\Gamma_{\alpha_i}(b_i)$ occurs once. By \eqref{sh:eq:pair} and \eqref{sh:eq:sum},
\[
 V_{A_0A_1}=\Pi(\alpha,\alpha),\qquad (3l')\cdot V_{A_0A_1}=\Pi(3l'\alpha,3l'\alpha).
\]

\emph{The points $\Phi^{(i)}_{N_6,\bar6}$.} Let $\lambda=l'$ (constant). As $c_{N_6}$ and $b_{N_6,\bar6,t}$ vanish at $0$ (Lemma~\ref{wm:lem:lip}(3)), $\beta^0_{N_6}=\mathbb 1_S\lambda^0_{N_6}$ and $\beta^t_{N_6,\bar6}=\mathbb 1_S\lambda^t_{N_6,\bar6}$; by Lemma~\ref{su:lem:PQ}, $\lambda^t_{N_6,\bar6}=0$ for $t\notin\{\bar2,\bar6\}$, and by \eqref{su:eq:PQ},
\[
 \beta^0_{N_6}+\beta^{\bar6}_{N_6,\bar6}=\mathbb 1_SP,\qquad\beta^0_{N_6}+\beta^{\bar2}_{N_6,\bar6}=\mathbb 1_SQ ;
\]
in particular $\mathbb 1_SP$, $\mathbb 1_SQ$ are weight functions (Proposition~\ref{wl:inp:field}(1)). Let $i\in\{0,j\}$; then $(\rho_i)^0_{N_6}=\kappa_i\beta^0_{N_6}$ and $(\rho_i)^t_{N_6,\bar6}=\kappa_i\beta^t_{N_6,\bar6}$ (\S\ref{mt:sss:general}).

In \eqref{mt:eq:Z} the term $(\Gamma_{(\rho_i)^0_{N_6}}(a_i)\boxplus\Gamma_{(\rho_i)^0_{N_6}}(b_i))$ is $\Pi(\kappa_i\beta^0_{N_6}\epsilon_i,\kappa_i\beta^0_{N_6}\epsilon_i)$ by \eqref{sh:eq:pair}; the terms with $t\notin\{\bar2,\bar6\}$ are $\Gamma_0(\ell_{i,t})=0=\Pi(0,0)$; the terms with $t=\bar6,\bar2$ are $\Pi(\kappa_i\beta^{\bar6}_{N_6,\bar6}\epsilon_i,0)$ and $\Pi(0,\kappa_i\beta^{\bar2}_{N_6,\bar6}\epsilon_i)$ by \eqref{sh:eq:atoms}. By \eqref{sh:eq:sum},
\[
 \Phi^{(i)}_{N_6,\bar6}=\Pi\bigl(\kappa_i\mathbb 1_SP\,\epsilon_i,\ \kappa_i\mathbb 1_SQ\,\epsilon_i\bigr)\qquad(i\in\{0,j\}).
\]

\emph{Assembly.} $\kappa_i=0$ for $i\notin\{0,j\}$. For $j=0$, $\Phi_{N_6,\bar6}=\Phi^{(0)}_{N_6,\bar6}$; for $j\ge1$, $\Phi_{N_6,\bar6}=\Phi^{(j)}_{N_6,\bar6}\boxplus\Phi^{(0)}_{N_6,\bar6}$. In both cases \eqref{sh:eq:sum} gives $\Phi_{N_6,\bar6}=\Pi((\kappa_i\mathbb 1_SP)_i,(\kappa_i\mathbb 1_SQ)_i)$, and with $|N_6|\varrho=3l'$,
\[
 Z_{N_6,\bar6}=\Phi_{N_6,\bar6}\boxplus(3l')\cdot V_{A_0A_1}=\Pi(\gamma^P,\gamma^Q)=\Delta^N_{\gamma^P}(\bar L_0)\boxplus\Delta^N_{\gamma^Q}(\bar L_1)
\]
by \eqref{sh:eq:sum}, \eqref{sh:eq:wts} and \eqref{sh:eq:Delta}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{sy:inp:interp}]
By Lemma~\ref{sh:lem:norm}, $\|U\|^2=\|u\|^2\ge M_{N_6}$. Proposition~\ref{mt:prop:attain}(2) ($|N_6|=3$, $\bar6\notin N_6$) gives
\[
 u\simeq_{\Xi_{A_0A_1}}Z_{N_6,\bar6}.
\]
Lemma~\ref{sj:lem:carry} applies to $\Sigma=\{0,1\}$ (enumerated $0,1$), $E=(A_0,A_1)$ and $g=h\in\operatorname{GL}_2(\Z/p^N\Z)$, with $L=(T_0,T_1)$. By Lemma~\ref{sk:lem:block}(1) for $E$ and for $L$ and Lemma~\ref{sj:lem:carry}(1),
\[
 \Xi_{A_0A_1}=\Xi^N(A_0)\boxplus\Xi^N(A_1)=\Xi_E=\Xi_L=\Xi^N(T_0)\boxplus\Xi^N(T_1)=\Xi .
\]
Lemma~\ref{sj:lem:carry}(2) with $(\gamma_0,\gamma_1)=(\gamma^P,\gamma^Q)$, \eqref{sh:eq:wts} and Lemma~\ref{sh:lem:Z} give
\[
 \Delta_{3l',\mathbb 1_SP}(T_0)\boxplus\Delta_{3l',\mathbb 1_SQ}(T_1)\ \simeq_\Xi\ \Delta^N_{\gamma^P}(\bar L_0)\boxplus\Delta^N_{\gamma^Q}(\bar L_1)=Z_{N_6,\bar6}\ \simeq_\Xi\ u .
\]
The symmetry and the triangle inequality of $d_\Xi$ (Lemma~\ref{ex:inp:quot}(1)) give (U4).
\end{proof}

None of the results cited in the proofs of Lemmas~\ref{sh:lem:norm}, \ref{sh:lem:Z} and Proposition~\ref{sy:inp:interp} (among them Propositions~\ref{su:prop:interp}, \ref{pj:inp:datum}, \ref{mt:prop:attain}, \ref{wl:inp:field}, Lemmas~\ref{su:lem:three}, \ref{su:lem:PQ}, \ref{lt3:lem:orth}, \ref{ms:lem:layer}, \ref{mt:lem:gl}, \ref{sk:lem:block}, \ref{sj:lem:carry}) depends on Proposition~\ref{sy:inp:interp}.


\section{Measures of step data}\label{nf:heading483}
\sectionopening{In this section, we associate a measure to the bundle of step data and study its behavior along the digit models. We begin in \S\ref{mq:sss:datum} with the measure of the bundle of a step datum.}

\subsection{The measure of the bundle of a step datum}\label{mq:sss:datum}
We prove the identity $m_B=m_p$ of Proposition~\ref{pj:inp:datum} from the digit bound for the interpolation of the points of $\mathcal EG$ along the full pencil $\mathbb P^1(\F_p)$ (Proposition~\ref{mq:inp:pencil}), which we prove from a statement on digit points at the nodes (Proposition~\ref{mr:inp:nodes}) by a comparison of interpolations along $\simeq_\Xi$ (Lemmas~\ref{mr:lem:super}, \ref{mr:lem:mono}, \ref{mr:lem:grade}).

We prove Proposition~\ref{mr:inp:nodes} from the digit points of a pair along a line (Lemma~\ref{ms:lem:layer}), an opposite of the partition point of the lower digits (Lemma~\ref{ms:lem:opp}, from Lemma~\ref{sk:lem:block}), the comparison bundles of $D$ (Lemma~\ref{ms:lem:norm}) and the removal of carries of Lemma~\ref{sj:lem:carry} (Lemma~\ref{ms:lem:near}).

We compute the total weight $\delta_{\mathsf P}$ of constant weights on $\mathsf P=\mathbb P^1(\F_p)$ (Lemma~\ref{mq:lem:delta}; for $2/(p+1)\le\omega\le1$ this is Lemma~\ref{lt3:lem:delta}), prove that a measure of mass $\log p$ on $[1,p)$ is determined by the corresponding norms (Lemmas~\ref{mr:lem:fourier} and~\ref{mq:lem:unique}, a Fourier argument as in Lemma~\ref{dc:lem:rot}), extend the interpolation of members of Lemma~\ref{lt1:lem:memint} to all node sets $N\subseteq\mathsf P$ (Lemma~\ref{mq:lem:memint}), and compute the norm of the interpolation of the points of $c\cdot\mathcal EG$ along $\mathsf P$ in terms of $m_B$ (Proposition~\ref{mq:prop:lower}).

We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l6:sss:member}, \ref{lt1:sss:std} and~\ref{lt3:sss:mixed}: $\mathsf O=(\mathfrak N,B)$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$, $m_G=j\,h(\eta)$, $G'(a)=\pi_*G^\uparrow(S_a)$, $V'=G'(e_0)\boxplus G'(e_1)$, $d_v=e_0+ve_1$ $(v\in\F_p)$, $d_\infty=e_1$, $\mathcal Q'_0,\mathcal Q'_1$ as in \S\ref{lt1:sss:std}, the total weight $\delta_N$ (Definition~\ref{li:def:weight}), the functions $Q_N$ of \S\ref{wl:sss:formula} and the field points of \S\ref{wl:sss:general}, and the measure $m_p=\mu^{-1}d\mu$ on $[1,p)$. Put
\[
 k=p+1,\qquad\lambda=\tfrac{p+1}2,\qquad L=\log p,\qquad e(\omega)=\lceil\log_p\omega\rceil\quad(\omega>0),
\]
so $p^{e(\omega)-1}<\omega\le p^{e(\omega)}$. For $c>0$ let $x_c=c\cdot\mathcal EG$ and
\begin{equation}\label{mq:eq:X}
 X_v=x_c(S_{e_0}+vS_{e_1})\boxplus c\cdot G^\uparrow(S_{e_1})\quad(v\in\{0,\dots,p-1\}),\qquad X_\infty=x_c(S_{e_1})\boxplus c\cdot G^\uparrow(S_{e_0}),
\end{equation}
with $X_v$ at the node $\bar v\in\F_p$ and $X_\infty$ at $\infty$. By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic}) and Lemma~\ref{l2:lem:basic}(1), $x_c\in\operatorname{Lift}(c,c)$, where the second $c$ is the constant weight function $c$; so $X_v=\mathcal X_{x_c,c}(S_{e_0},S_{e_1};v)=X^\circ_v$ for $v<p$ in the notation of \eqref{lc:eq:line}.

\begin{lemma}[Total weight on the full line]\label{mq:lem:delta}
For $\omega>0$, the constant function $\omega$ on $\mathsf P$ has $\delta_{\mathsf P}(\omega)=\bigl|k\omega-2p^{e(\omega)}\bigr|$. Hence, for $c>0$ and $\mu>0$,
\[
 Q_{\mathsf P}(\mu,c)=\tfrac12k^2c^2+\tfrac12\bigl(kc-2\mu p^{e(c/\mu)}\bigr)^2 .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: $\frac1p<\omega\le1$.} If $k\omega\ge2$, Lemma~\ref{lt3:lem:delta} for $N=\mathsf P$ ($|N|=k$) gives $\delta_{\mathsf P}(\omega)=k\omega-2=|k\omega-2|$. Let $k\omega<2$. For $e\ge1$ put $q=p^e$, $q'=p^{e-1}$ and $a=a^{(e)}(\omega)$, constant on $\mathsf P$; by \eqref{lj:eq:round}, $q\omega-2<a\le q\omega$. Hence
\[
 q'-2=\tfrac qp-2<q\omega-2<a\le q\omega<\tfrac{2q}k<\tfrac{2q}p=2q' .
\]
\emph{Upper bound.} As in the proof of Lemma~\ref{lt3:lem:delta}, $(1,X^q)$ is coprime with $D(1,X^q)=q$, $m_v(1,X^q)=q$ $(v\in\mathsf P)$; as $a\le q$, $t^a_v(1,X^q)=a$ and $\sigma_a(1,X^q)=ka-2q$. Let $(f,g)$ be optimal for $a$ (Lemma~\ref{li:lem:opt}). By Lemma~\ref{lj:lem:pair} for $(f,g)$, $(1,X^q)$: either $\sigma^*_a=ka-2q$ or $\sigma^*_a\le2q-ka$. So $\sigma^*_a\le|ka-2q|$.

\emph{Lower bound.} The same computation for $(1,X^{q'})$ gives $D(1,X^{q'})=q'$, $h_v(1,X^{q'})=(X-v)^{q'}\ne0$ $(v\in\F_p)$, $h_\infty=1$, $m_v(1,X^{q'})=q'$ $(v\in\mathsf P)$, and $t^a_v(1,X^{q'})=\min(a,2q'-a)$. If $a\ge q'$, this is $2q'-a$; if $q'-2<a<q'$, it is $a>2q'-a-4$. So $t^a_v(1,X^{q'})\ge2q'-a-4$ and
\[
 \sigma^*_a\ge\sigma_a(1,X^{q'})\ge k(2q'-a-4)-2q'=2pq'-ka-4k=2q-ka-4k .
\]
Dividing by $q$ and using $|a/q-\omega|<2/q$,
\[
 2-k\omega-\frac{6k}q<\frac{\sigma^*_a}q\le|k\omega-2|+\frac{2k}q=2-k\omega+\frac{2k}q .
\]
As $e\to\infty$, Proposition~\ref{li:inp:weight}(1) and Definition~\ref{li:def:weight} give $\delta_{\mathsf P}(\omega)=2-k\omega=|k\omega-2|$.

\emph{Step 2: general $\omega>0$.} Let $e=e(\omega)$ and $\omega'=p^{-e}\omega\in(\frac1p,1]$. By Lemma~\ref{li:lem:hom}, $\delta_{\mathsf P}(\omega)=p^e\delta_{\mathsf P}(\omega')$ (for $e\ge0$ with $(\omega',e)$, for $e<0$ with $(\omega,-e)$). By Step~1,
\[
 \delta_{\mathsf P}(\omega)=p^e|k\omega'-2|=|k\omega-2p^e| .
\]
\emph{The function $Q_{\mathsf P}$.} For $\mu,c>0$, with $\omega=c/\mu$, $\mu\delta_{\mathsf P}(c/\mu)=|kc-2\mu p^{e(c/\mu)}|$, and $Q_{\mathsf P}(\mu,c)=\frac12(k^2c^2+\mu^2\delta_{\mathsf P}(c/\mu)^2)$ (\S\ref{wl:sss:general}).
\end{proof}

\begin{lemma}[Fourier coefficients on $[1,p)$]\label{mr:lem:fourier}
Let $m$ be a finite Borel measure on $\R$ with $m(\R\smallsetminus[1,p))=0$ and, with $\chi_n(x)=e^{2\pi inx/L}$,
\[
 \int \chi_n(\log\mu)\,dm(\mu)=[n=0]\,L\qquad(n\in\Z).
\]
Then $m=m_p$.
\end{lemma}

\begin{proof}
Let $\mathbb T=\R/L\Z$, $\nu_1$ the image of $m|_{[1,p)}$ under $\mu\mapsto\log\mu\bmod L$, and $\nu_2$ the image of $\mathbb 1_{[0,L)}(x)\,dx$ under $x\mapsto x\bmod L$. As $\int_0^L\chi_n(x)\,dx=[n=0]L$, the hypothesis gives $\int \chi_n\,d\nu_1=\int \chi_n\,d\nu_2$ $(n\in\Z)$; by linearity $\int g\,d\nu_1=\int g\,d\nu_2$ for every trigonometric polynomial $g$, hence for every continuous $g$ on $\mathbb T$ (uniform approximation by Fej\'er means; $\nu_1,\nu_2$ are finite).

For closed $C\subseteq\mathbb T$, $g_k=(1-k\operatorname{dist}(\cdot,C))_+$ is continuous and $g_k\downarrow\mathbb 1_C$, so $\nu_1(C)=\nu_2(C)$ by dominated convergence. The closed sets form a $\pi$-system containing $\mathbb T$ and generating the Borel sets, and $\nu_1,\nu_2$ are finite, so $\nu_1=\nu_2$. As $\log$ maps $[1,p)$ bijectively onto $[0,L)$, for Borel $A\subseteq\R$,
\[
 m(A)=m(A\cap[1,p))=\nu_1\bigl(\log(A\cap[1,p))\bmod L\bigr)=\int_{\log(A\cap[1,p))}dx=\int_{A\cap[1,p)}\frac{d\mu}{\mu}=m_p(A).\qedhere
\]
\end{proof}

\begin{lemma}[Uniqueness of the measure]\label{mq:lem:unique}
Let $m$ be a finite Borel measure on $\R$ with $m(\R\smallsetminus[1,p))=0$ and $m(\R)=L$, such that
\begin{equation}\label{mq:eq:cmp}
 \int Q_{\mathsf P}(\mu,c)\,dm(\mu)\le\int Q_{\mathsf P}(\mu,c)\,dm_p(\mu)\qquad(c>0).
\end{equation}
Then $m=m_p$.
\end{lemma}

\begin{proof}
Let $F:\R\to\R$ be the $L$-periodic function with $F(t)=(\lambda-e^t)^2$ for $0\le t<L$. As $\lambda-1=p-\lambda$, $\lim_{t\to L^-}F(t)=(\lambda-p)^2=F(0)$; so $F$ is continuous, bounded and $\ge0$. Put $F_0=\int_0^LF(t)\,dt$.

\emph{Step 1: the integrand.} Let $c>0$, $a=\log c$, $\mu\in[1,p)$, $x=\log\mu\in[0,L)$ and $e=e(c/\mu)=\lceil(a-x)/L\rceil$. Then $r:=x-a+eL\in[0,L)$, $r\equiv x-a\pmod L$, and $\mu p^e=ce^r$; by Lemma~\ref{mq:lem:delta},
\[
 Q_{\mathsf P}(\mu,c)=\tfrac12k^2c^2+\tfrac12\bigl(kc-2ce^r\bigr)^2=\tfrac12k^2c^2+2c^2F(\log\mu-a).
\]
As $m$ and $m_p$ are carried by $[1,p)$, $m(\R)=m_p(\R)=L$ and $\int_1^pF(\log\mu-a)\,\frac{d\mu}\mu=\int_0^LF(x-a)\,dx=F_0$ (periodicity), \eqref{mq:eq:cmp} divided by $2c^2$ is
\begin{equation}
 \Psi(a):=\int F(\log\mu-a)\,dm(\mu)\le F_0\qquad(a\in\R).
\end{equation}

\emph{Step 2: equality.} $\Psi$ is continuous (dominated convergence, $F$ continuous and bounded, $m$ finite) and $L$-periodic. By Tonelli's theorem ($F\ge0$ continuous) and periodicity,
\[
 \int_0^L\Psi(a)\,da=\int\Bigl(\int_0^LF(\log\mu-a)\,da\Bigr)dm(\mu)=F_0\,m(\R)=F_0L .
\]
So $\int_0^L(F_0-\Psi)=0$ with $F_0-\Psi\ge0$ continuous; hence $\Psi=F_0$ on $\R$.

\emph{Step 3: Fourier coefficients.} Let $n\in\Z$, $b=2\pi n/L$, $\chi_n(x)=e^{ibx}$ and $\hat F(n)=\int_0^LF(t)e^{-ibt}\,dt$. By Fubini's theorem ($F$ bounded, $m$ finite) and the substitution $t=\log\mu-a$ (the integrand $F(t)e^{-ibt}$ is $L$-periodic),
\begin{align*}
 F_0\int_0^Le^{iba}\,da=\int_0^Le^{iba}\Psi(a)\,da&=\int \chi_n(\log\mu)\Bigl(\int_{\log\mu-L}^{\log\mu}F(t)e^{-ibt}\,dt\Bigr)dm(\mu)\\
 &=\hat F(n)\int \chi_n(\log\mu)\,dm(\mu).
\end{align*}
For $n\ne0$ the left side is $0$, and, with $e^{(1-ib)L}=p$, $e^{(2-ib)L}=p^2$ and $2\lambda=p+1$,
\[
 \hat F(n)=\int_0^L\bigl(\lambda^2-2\lambda e^t+e^{2t}\bigr)e^{-ibt}\,dt=-\frac{2\lambda(p-1)}{1-ib}+\frac{p^2-1}{2-ib}=-\frac{p^2-1}{(1-ib)(2-ib)}\ne0 .
\]
Hence $\int \chi_n(\log\mu)\,dm(\mu)=0$ for $n\ne0$, and $\int \chi_0(\log\mu)\,dm(\mu)=m(\R)=L$. So $\int \chi_n(\log\mu)\,dm(\mu)=[n=0]\,L$ $(n\in\Z)$, and Lemma~\ref{mr:lem:fourier} gives $m=m_p$.
\end{proof}

\begin{lemma}[Interpolation of members at all node sets]\label{mq:lem:memint}
Let $g\in\Gamma_j$, $\beta:\N\to\R$ with finite support, $N\subseteq\mathsf P$ with $|N|=k'\ge1$, $s\in\mathsf P$, and $u_v$ $(v\in N)$ $(g,\beta)$-members. Then $U=\mathcal I(N,(u_v)_v;s)$ lies in $\mathcal K_d(g,k'\beta)$ for all large $d$, and $\pi_*U=\mathcal I(N,(\pi_*u_v)_v;s)$.
\end{lemma}

\begin{proof}
The interpolations below exist by Proposition~\ref{gm:prop:satproj}(2). Every $h\in\mathcal G$ acts on $\mathfrak W'$ by an automorphism preserving normalized length, so by Lemma~\ref{mp:lem:interp}(3), $h\cdot\mathcal I(N,y;s)=\mathcal I(N,(h\cdot y_v)_v;s)$ for points $y_v$. Let $d$ be large: $g$ is a $d$-block, $\operatorname{supp}\beta\subseteq[d]$, $u_v\in\mathcal K_d(g,\beta)$ and $\langle V_d,u_v\rangle=m_G\sum_l\beta(l)$ for all $v$.

(K1) Let $u_v$ be supported on $I_v$ with $f_{2l+1}\notin I_v$, and $I=\bigcup_vI_v$. If $h\in\mathcal G$ acts through a finite set disjoint from $I$, then $h\cdot u_v=u_v$, so $h\cdot U=U$: $U$ is supported on $I$.

(K2) $(\eta_{I_2(d)},\theta_{I_2(d)})$ is opposite (Lemma~\ref{ex:lem:fpair}(1)) and splits every $u_v$; by Lemma~\ref{pl:lem:transl} it splits $U$.

(K3) Put $\mathcal Q=\mathcal Q_{\iota_1,g}$ and $v_\beta=v_{\iota_1}(g,\beta)$. By (K1) and Lemma~\ref{l5:lem:explicit}(1), $u_v\in\mathcal Q$. Let $\operatorname{supp}\beta=\{l_1,\dots,l_r\}$, $(m_i,m'_i)=(n_{\iota_1,g,l_i},n'_{\iota_1,g,l_i})$ if $\beta(l_i)\ge0$ and $(m_i,m'_i)=(n'_{\iota_1,g,l_i},n_{\iota_1,g,l_i})$ otherwise, and $c_i=|\beta(l_i)|$.

Each $(m_i,m'_i)$ is opposite, $m_i,m'_i\in\mathcal Q$ (Lemma~\ref{l5:lem:explicit}(1)), every point of $\mathcal Q$ is split by it, and $c_i\cdot m_i$ is $\mathcal Q$-linear (Lemma~\ref{l5:lem:lin}(4)); by Lemma~\ref{l5:lem:explicit}(2) and Lemma~\ref{l5:lem:lin}(2),(3), for $z\in\mathcal Q$ and $t\ge0$,
\[
 z\boxplus v_{t\beta}=\bigl(\cdots\bigl(z\boxplus(tc_1)\cdot m_1\bigr)\boxplus\cdots\bigr)\boxplus(tc_r)\cdot m_r ,
\]
with partial sums in $\mathcal Q$. Lemma~\ref{wl:lem:transl} (valid for every $N\subseteq\mathsf P$ and $s\in\mathbb P^1(K)$), applied $r$ times to the pairs $(m_i,m'_i)$, gives (with $U\in\mathcal Q$ by (K1) and Lemma~\ref{l5:lem:explicit}(1), as for the $u_v$)
\[
 \mathcal I\bigl(N,(u_v\boxplus v_\beta)_v;s\bigr)=U\boxplus v_{k'\beta}.
\]
For a shear $\sigma$ for $d$, the action of $\sigma$ on interpolations and (K3) for the $u_v$ give $\sigma\cdot(U\boxplus v_{k'\beta})=\mathcal I(N,(\sigma\cdot(u_v\boxplus v_\beta))_v;s)=U\boxplus v_{k'\beta}$. So $U\in\mathcal K_d(g,k'\beta)$.

\emph{Pairing.} By Proposition~\ref{l5:prop:upper} for $k'\beta$ ($\operatorname{supp}k'\beta\subseteq[d]$),
\[
 \langle V_d,U\rangle\le m_G\sum_lk'\beta(l)=\sum_{v\in N}\langle V_d,u_v\rangle
\]
for all large $d$. This is the hypothesis of (N4) for $(N,(u_v)_v,s)$, and (N4) gives $\pi_*U=\mathcal I(N,(\pi_*u_v)_v;s)$.
\end{proof}

\begin{proposition}[Interpolation of $c\cdot\mathcal EG$ along the full line]\label{mq:prop:lower}
Let $c>0$ and $U_c=\mathcal I(\mathsf P,(X_v)_v;\infty)$ with $X_v$ as in \eqref{mq:eq:X}. Then
\[
 \|U_c\|^2=2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_B(\mu).
\]
\end{proposition}

\begin{proof}
Let $\beta=c(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}})$ and $B_v=B^c_F(d_v)$ $(v\in\mathsf P)$.

\emph{Step 1: the points $X_v$.} For $v<p$, Lemma~\ref{lt1:lem:val} for $x_c\in\operatorname{Lift}(c,c)$, $\varrho=c$, gives: $X_v$ is a $(1,\beta)$-member and $\pi_*X_v=B_{\bar v}\boxplus c\cdot V'$. Let $\tau\in\Gamma_j$ exchange $e_0,e_1$ and fix $e_l$ $(l\ge2)$; $\tau^2=1$. By \eqref{fr:eq:rho}, $S_{\tau(e_i)}=\tau\cdot S_{e_i}$, and by the equivariance of $x_c$ and $G^\uparrow$ ((F1), Lemma~\ref{l2:lem:basic}(2)),
\[
 X_\infty=x_c(S_{\tau(e_0)})\boxplus c\cdot G^\uparrow(S_{\tau(e_1)})=\tau\cdot X_0 .
\]
By Lemma~\ref{l6:lem:member}(1),(2) (with $g=\tau$), $X_\infty$ is a $(\tau,\beta)$-member. By Definition~\ref{l5:def:cone}(1), $n_{\iota_1,\tau,0}=\mathfrak p(S_{\iota_1,e_1})=n_{\iota_1,1,1}$ and $n_{\iota_1,\tau,1}=n_{\iota_1,1,0}$, so $v_{\iota_1}(\tau,\beta)=c\cdot n_{\iota_1,1,1}\boxplus c\cdot n_{\iota_1,1,0}=v_{\iota_1}(1,\beta)$ (Lemma~\ref{l5:lem:explicit}(2)); by Lemma~\ref{l6:lem:member}(3), $X_\infty$ is a $(1,\beta)$-member.

By \eqref{l6:eq:N3}, $G'(e_1)=\tau\cdot G'(e_0)$ and $G'(e_0)=\tau\cdot G'(e_1)$; by Proposition~\ref{l7:prop:equiv}, $\tau\cdot B_0=B^c_F(e_1)=B_\infty$. As $\tau$ commutes with $\boxplus$ and $t\cdot$, \eqref{l6:eq:N3} and commutativity give
\[
 \pi_*X_\infty=\tau\cdot\bigl(B_0\boxplus c\cdot V'\bigr)=B_\infty\boxplus c\cdot\bigl(G'(e_1)\boxplus G'(e_0)\bigr)=B_\infty\boxplus c\cdot V' .
\]

\emph{Step 2: $\pi_*U_c$.} By Step~1 and Lemma~\ref{mq:lem:memint} ($g=1$, $N=\mathsf P$, $s=\infty$),
\[
 \pi_*U_c=\mathcal I\bigl(\mathsf P,(B_v\boxplus c\cdot V')_v;\infty\bigr).
\]
The $B_v$ lie in $\mathcal Q'_0\cap\mathcal Q'_1$ (Lemma~\ref{lt1:lem:val}). By the first display of the proof of Lemma~\ref{lt1:lem:tr}, $B_v\boxplus c\cdot V'=(B_v\boxplus c\cdot G'(e_0))\boxplus c\cdot G'(e_1)$ with $B_v\boxplus c\cdot G'(e_0)\in\mathcal Q'_0\cap\mathcal Q'_1$; Lemma~\ref{wl:lem:transl} for the pair of $\mathcal Q'_1$, then for the pair of $\mathcal Q'_0$ (each of $(G'(e_i),n'_{1,i})$ is opposite, Lemma~\ref{l7:lem:opp}(2)), and the same display for $\Phi:=\mathcal I(\mathsf P,(B_v)_v;\infty)\in\mathcal Q'_0\cap\mathcal Q'_1$ give
\[
 \pi_*U_c=\bigl(\Phi\boxplus(kc)\cdot G'(e_0)\bigr)\boxplus(kc)\cdot G'(e_1)=\Phi\boxplus(kc)\cdot V' .
\]

\emph{Step 3: norms.} By Proposition~\ref{wl:inp:field}(2) with $y_v=0$ ($B$-split, Lemma~\ref{wm:lem:bsplit}(3)) and Lemma~\ref{wl:lem:zero},
\[
 \Phi=\Bigl(B^{\varpi^0}_F(e_0)\boxplus B^{\varpi^0}_F(e_1)\Bigr)\boxplus\mathop{\boxplus}_{t\in\mathsf P}B^{\varpi^t}_F(d_t),\qquad\varpi^0=\varpi^0_{\mathsf P},\ \varpi^t=\varpi^t_{\mathsf P,\infty},
\]
for the constant weight function $\varpi=c$; $\varpi^0$ and the $\varpi^t$ are weight functions (Proposition~\ref{wl:inp:field}(1)). So $\Phi$ is an iterated sum of points $B^\psi_F(d)$, and Lemma~\ref{lt3:lem:orth}(3) gives
\[
 \|\Phi\boxplus(kc)\cdot V'\|^2=\|\Phi\|^2+2k^2c^2m_G.
\]
By Proposition~\ref{wl:inp:field}(3) with $(d,d')=(e_0,e_1)$, $\varpi=c$, $s'=\infty$, $\|\Phi\|^2=\int Q_{\mathsf P}(\mu,c)\,dm_B(\mu)$. With $\|U_c\|=\|\pi_*U_c\|$ \eqref{l4:eq:pilip},
\[
 \|U_c\|^2=\|\Phi\boxplus(kc)\cdot V'\|^2=2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_B(\mu).\qedhere
\]
\end{proof}

The remaining step compares the norms of interpolations of points which agree along a point $\Xi$. We prove three general facts on a filtered space $\mathcal M$ over $K=\overline\F_p$ ($p$ odd): pairings with interpolations are superadditive (Lemma~\ref{mr:lem:super}), comparison maps do not decrease the norms of interpolations at any finite node set (Lemma~\ref{mr:lem:mono}), and the norm of an interpolation does not decrease if the data are replaced by $\simeq_\Xi$-equivalent points split by an opposite pair $(\Xi,\Xi')$ (Lemma~\ref{mr:lem:grade}).

We use the graded spaces $\operatorname{gr}_\Gamma\mathcal M$ along a point with their comparison maps $R_\Gamma$, the sets $\mathfrak F_n$ of cuts and the points $V^\Gamma$ of \S\ref{lx:sss:grade}, the functional $\Upsilon_z$ of Lemma~\ref{rp:lem:superadd}, the restriction $y|S$ and \eqref{ly:eq:mean} of \S\ref{ly:sss:interp}, the jet structures of Proposition~\ref{jt:inp:jet} and the transport $\pi^\natural$ of Lemma~\ref{gy:lem:lat}, and $\operatorname{dist}^\Xi_t(x,y)=\operatorname{dist}(x\boxplus t\cdot\Xi,y\boxplus t\cdot\Xi)$, $d_\Xi$ of Lemma~\ref{ex:inp:quot}.

\begin{lemma}[Superadditivity of pairings]\label{mr:lem:super}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$ finite, $z=(z_v)_{v\in N}$ points, $s\in\mathbb P^1(K)$ and $w$ a point. Then
\[
 \bigl\langle w,\mathcal I(N,z;s)\bigr\rangle\ge\sum_{v\in N}\langle w,z_v\rangle .
\]
\end{lemma}

\begin{proof}
Put $\mathcal I=\mathcal I(N,z;s)$. By \eqref{ly:eq:mean} with $S=W$ ($\lambda(W)=1$, $y|W=y$), $\Upsilon_y(W)=\bar y$ for every point $y$, and $\bar{\mathcal I}=\sum_v\bar z_v$ (Proposition~\ref{gm:prop:satproj}(3)). By Lemma~\ref{rp:lem:superadd}(2) for $\mathcal I$ and for each $z_v$ (finitely many convergent integrals),
\[
 \langle\mathcal I,w\rangle-\sum_v\langle z_v,w\rangle=\int_\R D(a)\,da,\qquad D(a)=\Upsilon_{\mathcal I}(w_{\ge a})-\sum_v\Upsilon_{z_v}(w_{\ge a}).
\]
If $\lambda(w_{\ge a})>0$, then $D(a)\ge0$ by Lemma~\ref{ly:lem:restr} for $S=w_{\ge a}$. If $\lambda(w_{\ge a})=0$, then $w_{\ge a}=0$ (Lemma~\ref{c0:lem:lambda}(3)) and $D(a)=0$ by Lemma~\ref{rp:lem:superadd}(1). So $\int_\R D(a)\,da\ge0$.
\end{proof}

\begin{lemma}[Interpolation norms under comparison maps]\label{mr:lem:mono}
Let $\pi:\mathcal M\to\mathcal M'$ be a comparison map of filtered spaces over $K$ (Definition~\ref{fr:def:comp}), $C\subseteq\mathbb P^1(\F_p)$ finite, $z=(z_v)_{v\in C}$ points of $\mathcal M$ and $t\in\mathbb P^1(K)$. Then
\[
 \|\mathcal I(C,z;t)\|\le\bigl\|\mathcal I\bigl(C,(\pi_*z_v)_v;t\bigr)\bigr\| .
\]
\end{lemma}

\begin{proof}
We are in the setting of \S\ref{gy:sss:lax}. Put $u'=(\pi_*z_v)_v$, $S=\|\mathcal I(C,z;t)\|$ and $S'=\|\mathcal I(C,u';t)\|$. Let $\mathfrak J=\mathfrak J(C,z)\in\mathfrak B$ and $\mathfrak J'=\mathfrak J(C,u')\in\mathfrak B'$ be the elements of (JT4) (Proposition~\ref{jt:inp:jet}, for $\mathcal M$ and for $\mathcal M'$; $C\subseteq\mathbb P^1(\F_p)$ is finite), and $\zeta=\pi^\natural\mathfrak J$.

By (JT4), $\mathfrak J(t)=\mathcal I(C,z;t)$ and $\mathfrak J'(t)=\mathcal I(C,u';t)$, so by (JS1) $\|\mathfrak J\|=S$, $\|\mathfrak J'\|=S'$; by Lemma~\ref{gy:lem:lat}, $\|\zeta\|=S$ and $H(\zeta)\le H(\mathfrak J)<\infty$. By (JT4) in $\mathfrak B$, Lemma~\ref{gy:lem:E} for $N=C$, and (JT4) in $\mathfrak B'$ for $\zeta$,
\[
 S^2=\|\mathfrak J\|^2=E_C(z;\mathfrak J)\le E_C(u';\zeta)\le\langle\mathfrak J',\zeta\rangle .
\]
Hence $0\le\operatorname{dist}(\zeta,\mathfrak J')^2=S^2+S'^2-2\langle\mathfrak J',\zeta\rangle\le S'^2-S^2$, and $S\le S'$.
\end{proof}

\begin{lemma}[Interpolation along $\simeq_\Xi$]\label{mr:lem:grade}
Let $\mathcal M$ be a filtered space over $K$, $(\Xi,\Xi')$ a pair of opposite points, $C\subseteq\mathbb P^1(\F_p)$ finite, $s\in\mathbb P^1(K)$, and $x_v,y_v$ $(v\in C)$ points with $x_v\simeq_\Xi y_v$ and $y_v$ split by $(\Xi,\Xi')$. Then
\[
 \|\mathcal I(C,x;s)\|\le\|\mathcal I(C,y;s)\| .
\]
\end{lemma}

\begin{proof}
Put $\mathcal I_x=\mathcal I(C,x;s)$, $\mathcal I_y=\mathcal I(C,y;s)$.

\emph{Step 1: pairing with $\Xi$.} By Lemma~\ref{pl:lem:transl}, $\mathcal I_y$ is split by $(\Xi,\Xi')$; by Lemma~\ref{gm:lem:split}(2), $\langle u,\Xi\rangle=-\langle u,\Xi'\rangle$ for $u\in\{\mathcal I_y\}\cup\{y_v:v\in C\}$. Lemma~\ref{mr:lem:super} for $w=\Xi'$ gives
\[
 \langle\Xi,\mathcal I_y\rangle=-\langle\Xi',\mathcal I_y\rangle\le-\sum_v\langle\Xi',y_v\rangle=\sum_v\langle\Xi,y_v\rangle .
\]

\emph{Step 2: grading.} Let $n\in\N$, $\Gamma\in\mathfrak F_n$ (e.g.\ $\Gamma=\Gamma_0(n)$), and $R=R_\Gamma:\mathcal M\to\operatorname{gr}_\Gamma\mathcal M$ the comparison map along $V=\Xi$ (Lemma~\ref{lx:lem:gr}(1),(2); $\operatorname{gr}_\Gamma\mathcal M$ is a filtered space over $K$ by (1)). By Step~1 and Proposition~\ref{ly:prop:one} for $z=y$, $R_*\mathcal I_y=\mathcal I(C,(R_*y_v)_v;s)$.

As $R_*$ preserves laws (Lemma~\ref{rp:lem:monotone}, Lemma~\ref{lx:lem:gr}(2)), $\|R_*u\|=\|u\|$ for every point $u$ (Lemma~\ref{rp:lem:metric}(5)). By Lemma~\ref{mr:lem:mono} for $R$, Proposition~\ref{gm:prop:satproj}(3) in $\operatorname{gr}_\Gamma\mathcal M$ and Proposition~\ref{lx:prop:one}(2), for every $t\ge0$,
\[
 \begin{aligned}
 \|\mathcal I_x\|&\le\bigl\|\mathcal I\bigl(C,(R_*x_v)_v;s\bigr)\bigr\|\le\bigl\|\mathcal I\bigl(C,(R_*y_v)_v;s\bigr)\bigr\|+\sum_v\operatorname{dist}(R_*x_v,R_*y_v)\\
 &\le\|R_*\mathcal I_y\|+\sum_v\operatorname{dist}^\Xi_t(x_v,y_v)+2|C|\,t\operatorname{dist}(\Xi,\Xi^\Gamma)\\
 &=\|\mathcal I_y\|+\sum_v\operatorname{dist}^\Xi_t(x_v,y_v)+2|C|\,t\operatorname{dist}(\Xi,\Xi^\Gamma).
 \end{aligned}
\]

\emph{Step 3: limits.} Fix $t$. By Lemma~\ref{lx:lem:fine}, $\operatorname{dist}(\Xi,\Xi^{\Gamma_0(n)})\to0$ as $n\to\infty$; so $\|\mathcal I_x\|\le\|\mathcal I_y\|+\sum_v\operatorname{dist}^\Xi_t(x_v,y_v)$ for every $t\ge0$. By Lemma~\ref{ex:inp:quot}(1), $\operatorname{dist}^\Xi_t(x_v,y_v)\to d_\Xi(x_v,y_v)=0$ as $t\to\infty$.
\end{proof}

\emph{Digit points at the nodes.} We now construct the data of Proposition~\ref{mr:inp:nodes}. Let $c>0$, $N=j+1$, $E_1=S_{e_0}$, $E_2=S_{e_1}$ (the standard pair, jointly uniform modulo $p^N$ and depending on $I_0=\{f^{(q_j)}_0,f^{(q_j)}_2\}$), $a_i=\delta_i(E_1)$, $b_i=\delta_i(E_2)$ $(i<N)$, $\gamma=\gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}}$, and
\begin{equation}\label{ms:eq:data}
\begin{gathered}
 \ell_{i,v}=a_i+vb_i\ (v\in\F_p),\qquad \ell_{i,\infty}=b_i,\qquad \alpha_i=\gamma\,[i<j],\qquad \rho_i=c(1-\gamma)[i=0]+c\gamma\,[i=j],\\
 \Xi=\Xi^N(E_1)\boxplus\Xi^N(E_2),\qquad V=\Delta^N_{(\alpha_i)}(E_1)\boxplus\Delta^N_{(\alpha_i)}(E_2),\\
 A_v=\mathop{\boxplus}_{i<N}\Gamma_{\rho_i}(\ell_{i,v}),\qquad Y_v=A_v\boxplus c\cdot V,
\end{gathered}
\end{equation}
for $v\in\mathsf P$, the iterated sum in increasing order of $i$. The $\alpha_i$, $1-\alpha_i$, $\rho_i$ are weight functions, $\rho_0=c$ if $j=0$, and, as $\gamma(1-\gamma)=0$,
\begin{equation}\label{ms:eq:weights}
 \rho_i\alpha_i=0,\qquad \rho_i+c\alpha_i=c\gamma\,[i<j]+c(1-\gamma)[i=0]+c\gamma\,[i=j]\le c\qquad(i<N);
\end{equation}
$\rho_i+c\alpha_i$ $(i<N)$ are the weights of (F5) for $\operatorname{Lift}(c,c)$, and $c\alpha_i$ those for $\operatorname{Lift}(c,0)$. By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, (PC1)--(PC3) hold for $(\mathfrak W',F)$; $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone}(a) ($p\ge7$), so Lemma~\ref{ex:lem:digit}(3) applies and $m_D=m_p$.

A family of variables is jointly uniform if it is uniform on the product of the value sets; then each member is independent of the family of the later ones (Lemma~\ref{ex:lem:prob}(2)), and so is every subfamily and every bijective image. For a constant variable $Z$, $(Z,Z)$ and $Z$ define the same partition and are independent, so (PC2) and Lemma~\ref{rp:lem:inner}(1),(2) give $\eta(Z)=\eta(Z)\boxplus\eta(Z)=2\cdot\eta(Z)$, $\|\eta(Z)\|=2\|\eta(Z)\|$ and $\eta(Z)=0$.

\begin{lemma}[Digit points of a pair along a line]\label{ms:lem:layer}
Let $(A,A')$ be jointly uniform modulo $p^N$ and depending on a finite set, $a'_i=\delta_i(A)$, $b'_i=\delta_i(A')$, $u\in\F_p$ and $\ell'_i=a'_i+ub'_i$ $(i<N)$. For weight functions $\beta=(\beta_i)_{i<N}$, $\psi=(\psi_i)_{i<N}$ put
\[
 P_u(\beta,\psi)=\Gamma_{\beta_0}(\ell'_0)\boxplus\Bigl(\Gamma_{\psi_0}(b'_0)\boxplus\Bigl(\Gamma_{\beta_1}(\ell'_1)\boxplus\bigl(\cdots\boxplus\Gamma_{\psi_{N-1}}(b'_{N-1})\bigr)\Bigr)\Bigr).
\]
\begin{enumerate}
\item The $2N$ variables $\ell'_0,b'_0,\dots,\ell'_{N-1},b'_{N-1}$ are jointly uniform. The points $P_u(\beta,\psi)$ form a flat set $\mathcal L_u$ of centred points measurable with respect to $(A,A')$, containing all $\Gamma_\beta(\ell'_i)$, $\Gamma_\psi(b'_i)$, and
\[
 P_u(\beta,\psi)\boxplus P_u(\beta',\psi')=P_u(\beta+\beta',\psi+\psi'),\qquad t\cdot P_u(\beta,\psi)=P_u(t\beta,t\psi),
\]
\[
 \bigl\langle P_u(\beta,\psi),P_u(\beta',\psi')\bigr\rangle=\sum_{i<N}\int(\beta_i\beta'_i+\psi_i\psi'_i)\,dm_p
\]
$(t\ge0)$. Every iterated sum in which each of the points $\Gamma_{\beta_i}(\ell'_i)$, $\Gamma_{\psi_i}(b'_i)$ $(i<N)$ occurs at most once, those with $\beta_i\ne0$, resp.\ $\psi_i\ne0$, exactly once, and no other point occurs, equals $P_u(\beta,\psi)$.
\item $\Gamma_\beta(we)=\Gamma_\beta(e)$ for every weight function $\beta$, uniform $e:\Omega_0\to\F_p$ depending on a finite set and $w\in\F_p^\times$.
\item $\Delta^N_{(\beta_i)}(A)\boxplus\Delta^N_{(\beta_i)}(A')=P_u(\beta,\beta)$, and $\eta((A,A'))=P_u(1,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The digits $(a'_i,b'_i)_{i<N}$ are a bijective image of $(A,A')$ (proof of Lemma~\ref{ex:lem:digit}(2), coordinatewise), hence uniform on $\F_p^{2N}$, and $(\ell'_i,b'_i)_{i<N}$ is a bijective image of them. For a uniform $e$, $\mathcal K(e)=\{\Gamma_\beta(e):\beta\text{ a weight function}\}$ is a flat set of centred points measurable with respect to $e$ (proof of Lemma~\ref{ex:lem:digit}(3)).

Lemma~\ref{ex:lem:joint} for $(Z_1,\dots,Z_{2N})=(\ell'_0,b'_0,\dots,\ell'_{N-1},b'_{N-1})$ and the sets $\mathcal K(Z_k)$ gives the flat set $\mathcal L_u$ and, with Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{ex:lem:basic}(1) and $m_D=m_p$, the three identities.

An iterated sum as in the last assertion and $P_u(\beta,\psi)$ are formed from the points $x_k\in\mathcal L_u$ of the sum defining $P_u(\beta,\psi)$; their coefficient vectors differ only at the $x_k=\Gamma_0(\cdot)=0$, for which $\langle w,x_k\rangle=0$; Lemma~\ref{gm:lem:flat} gives equality.

(2) Let
\[
 B_{\mathrm{id}}=(\mathcal M_0,X,(X^\beta,m),\phi),\qquad S_0=S^{(p)}_0=S^{(p)}_{\mathrm{id},e_0}.
\]
By (H2) of Lemma~\ref{md:lem:hom} there is $h\in\mathcal G$ with $h\cdot e=S_0$; then $h\cdot(we)=wS_0=S^{(p)}_{\mathrm{id},we_0}$. By (D1), (D3) and (X2) for the line-hyperplane system $X^\beta$,
\[
 h\cdot\Gamma_\beta(we)=\phi_*X^\beta_F(we_0)=\phi_*X^\beta_F(e_0)=h\cdot\Gamma_\beta(e),
\]
and $h$ is injective on points (Lemma~\ref{rp:lem:inner}(6)).

(3) By (1) for $u=0$, $\Delta^N_{(\beta_i)}(A)\boxplus\Delta^N_{(\beta_i)}(A')=P_0(\beta,\beta)=Q_0$, where, for $u'\in\F_p$, $Q_{u'}$ is the iterated sum $T_0\boxplus(T_1\boxplus(\cdots\boxplus T_{N-1}))$ of the points $T_i=\Gamma_{\beta_i}(a'_i+u'b'_i)\boxplus\Gamma_{\beta_i}(b'_i)$. Let $u\ne0$ and $i<N$. The variable $ub'_i$ is uniform and independent of $a'_i$, so $(a'_i,ub'_i)$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)); Lemma~\ref{sk:lem:gam} and (2) give
\[
 \Gamma_{\beta_i}(\ell'_i)\boxplus\Gamma_{\beta_i}(b'_i)=\Gamma_{\beta_i}(a'_i+ub'_i)\boxplus\Gamma_{\beta_i}(ub'_i)=\Gamma_{\beta_i}(a'_i)\boxplus\Gamma_{\beta_i}(ub'_i)=\Gamma_{\beta_i}(a'_i)\boxplus\Gamma_{\beta_i}(b'_i).
\]
So $Q_0=Q_u$, and $Q_u=P_u(\beta,\beta)$ by (1). Finally $A,A'$ are independent, so by (PC2), (D4) and Lemma~\ref{ex:lem:digit}(2),
\[
 \eta((A,A'))=\eta(A)\boxplus\eta(A')=\Delta^N_1(A)\boxplus\Delta^N_1(A')=P_u(1,1).
\]
\end{proof}

For $v\in\mathsf P$ put $(A^v,B^v,u_v)=(E_1,E_2,v)$ if $v\in\F_p$ and $(A^\infty,B^\infty,u_\infty)=(E_2,E_1,0)$; then $\ell_{i,v}=\delta_i(A^v)+u_v\delta_i(B^v)$. Let $P^v=P_{u_v}$ and $\mathcal L^v=\mathcal L_{u_v}$ be as in Lemma~\ref{ms:lem:layer} for $(A^v,B^v,u_v)$. By Lemma~\ref{ms:lem:layer}(1),(3) and commutativity of $\boxplus$ (Lemma~\ref{rp:lem:inner}(2)), for weight functions $\beta_i$ $(i<N)$,
\begin{equation}\label{ms:eq:Pv}
 A_v=P^v(\rho,0),\qquad \Delta^N_{(\beta_i)}(E_1)\boxplus\Delta^N_{(\beta_i)}(E_2)=P^v(\beta,\beta),\qquad V=P^v(\alpha,\alpha)\qquad(v\in\mathsf P).
\end{equation}

\begin{lemma}[An opposite of $\Xi$]\label{ms:lem:opp}
There is a point $\Xi'$ with $\Xi\boxplus\Xi'=0$ such that $Y_v$ is split by $(\Xi,\Xi')$ for every $v\in\mathsf P$.
\end{lemma}

\begin{proof}
Let $\Xi'=\Xi'_E$ be as in Lemma~\ref{sk:lem:block}(2) for $n=N$, the jointly uniform family $E=(E_1,E_2)$ and a constant $Z$; by Lemma~\ref{sk:lem:block}(1), $\Xi_E=\Xi$, so $\Xi\boxplus\Xi'=0$. Here $E[i]=(a_i,b_i)$. The point $\Gamma_{\rho_i}(\ell_{i,v})$ is measurable with respect to $\ell_{i,v}$, a function of $E[i]$ (Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{ex:lem:basic}(2)).

By Lemma~\ref{ex:lem:basic}(1) and Lemma~\ref{ex:lem:digit}(1), $c\cdot V$ is an iterated sum of the points $c\cdot\Gamma_{\alpha_i}(a_i)=\Gamma_{c\alpha_i}(a_i)$ and $\Gamma_{c\alpha_i}(b_i)$, measurable with respect to $E[i]$. So $Y_v$ is an iterated sum of points measurable with respect to some $E[i]$, and Lemma~\ref{sk:lem:block}(2) applies.
\end{proof}

\begin{lemma}[Norm of the interpolation of the digit points]\label{ms:lem:norm}
\[
 \bigl\|\mathcal I\bigl(\mathsf P,(Y_v)_v;\infty\bigr)\bigr\|^2=2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_p(\mu).
\]
\end{lemma}

\begin{proof}
The interpolations below exist by Proposition~\ref{gm:prop:satproj}(2).

\emph{Step 1: an opposite of $V$.} As $(E_1,E_2)$ is a bijective image of $\omega_{I_0}$, $\eta((E_1,E_2))=\eta_{I_0}$; put $\theta=\theta_{I_0}$,
\[
 \Lambda=\Delta^N_{(1-\alpha_i)}(E_1)\boxplus\Delta^N_{(1-\alpha_i)}(E_2),\qquad V^-=\Lambda\boxplus\theta .
\]
Let $v\in\mathsf P$. By \eqref{ms:eq:Pv} and Lemma~\ref{ms:lem:layer}(1),(3), $\Lambda=P^v(1-\alpha,1-\alpha)$, $V\boxplus \Lambda=P^v(1,1)=\eta_{I_0}$, and with \eqref{ms:eq:weights}
\[
 \langle A_v,V\rangle=\sum_{i<N}\int\rho_i\alpha_i\,dm_p=0,\qquad \langle A_v,\Lambda\rangle=\sum_{i<N}\int\rho_i(1-\alpha_i)\,dm_p=\sum_{i<N}\int\rho_i\,dm_p=\langle A_v,\eta_{I_0}\rangle .
\]
The points $A_v$, $V$, $\Lambda$ are measurable with respect to $(E_1,E_2)$, hence supported on $I_0$, and split by $(\eta_{I_0},\theta)$ (Lemma~\ref{ex:inp:box}), hence by the opposite pair $(\theta,\eta_{I_0})$ (Lemma~\ref{ex:lem:fpair}(1), Lemma~\ref{gm:lem:split}(2)). Lemma~\ref{gm:lem:assoc} for $(n,n',u,P)=(\theta,\eta_{I_0},V,\Lambda)$ gives
\[
 V\boxplus V^-=(V\boxplus \Lambda)\boxplus\theta=\eta_{I_0}\boxplus\theta=0 ;
\]
so $(V,V^-)$ is opposite. By Lemma~\ref{gm:lem:split}(2) for $(\eta_{I_0},\theta)$, $\langle A_v,\theta\rangle=-\langle A_v,\eta_{I_0}\rangle$, and by Lemma~\ref{rp:lem:inner}(3)
\[
 \langle A_v,V^-\rangle\ge\langle A_v,\Lambda\rangle+\langle A_v,\theta\rangle=0 .
\]
So $\langle A_v,V\rangle+\langle A_v,V^-\rangle\ge0$; by Lemma~\ref{gm:lem:split}(2), $A_v$ is split by $(V,V^-)$ and $\langle A_v,V^-\rangle=0$.

\emph{Step 2: translation.} Let $I_A=\mathcal I(\mathsf P,(A_v)_v;\infty)$. Lemma~\ref{wl:lem:transl} ($|\mathsf P|=k$) gives
\[
 \mathcal I\bigl(\mathsf P,(Y_v)_v;\infty\bigr)=I_A\boxplus(kc)\cdot V,
\]
and $I_A$ is split by $(V,V^-)$. By Lemma~\ref{mr:lem:super} and Step~1, $\langle V,I_A\rangle\ge\sum_v\langle V,A_v\rangle=0$ and $\langle V^-,I_A\rangle\ge0$; with $\langle V,I_A\rangle+\langle V^-,I_A\rangle=0$ (Lemma~\ref{gm:lem:split}(2)), $\langle I_A,V\rangle=0$.

By \eqref{ms:eq:Pv} and Lemma~\ref{ms:lem:layer}(1), $\|V\|^2=2\sum_{i<N}\int\alpha_i^2\,dm_p=2j\,m_p(I_{\eta,l})=2j\,h(\eta)=2m_G$ ($I_{\eta,l}\subseteq[1,p)$ by \eqref{lc:eq:adm}). By Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \bigl\|\mathcal I\bigl(\mathsf P,(Y_v)_v;\infty\bigr)\bigr\|^2=\|I_A\|^2+k^2c^2\|V\|^2=\|I_A\|^2+2k^2c^2m_G .
\]

\emph{Step 3: the layers.} We show $\|I_A\|^2=\int Q_{\mathsf P}(\mu,c)\,dm_p$. Write $S_n=S^{(p)}_n$, $f_n=f^{(p)}_n$; the $S_n$ are independent and uniform on $\F_p$. $\mathfrak W'$ is a filtered space over $\overline\F_p$ with $p$ odd, the setting of Theorem~\ref{li:thm:line}; so Proposition~\ref{wl:inp:field}(2),(3) apply to the bundles $B_\iota$ of $D$, with $m_{B_\iota}=m_D=m_p$ ((D2), Proposition~\ref{dc:prop:a}(1)).

Every $h\in\mathcal G$ acts by an automorphism preserving normalized length, so $h\cdot\mathcal I(\mathsf P,z;\infty)=\mathcal I(\mathsf P,(h\cdot z_v)_v;\infty)$ (Lemma~\ref{mp:lem:interp}(3)) and $\|h\cdot x\|=\|x\|$; and $h\cdot\Gamma_\beta(e)=\Gamma_\beta(h\cdot e)$ (D1), $h\cdot(e+ue')=h\cdot e+u\,h\cdot e'$.

\emph{The case $j=0$.} Then $A_v=\Gamma_c(\ell_{0,v})$. By (H2) of Lemma~\ref{md:lem:hom} there is $h\in\mathcal G$ with $h\cdot a_0=S_0$, $h\cdot b_0=S_1$; so $h\cdot A_v=\Gamma_c(S^{(p)}_{\mathrm{id},d_v})=(B_{\mathrm{id}})^c_F(d_v)$ by (D3), and Proposition~\ref{wl:inp:field}(3) for $B_{\mathrm{id}}$, $\gamma=c$, $(d,d')=(e_0,e_1)$, $N=\mathsf P$, $s'=\infty$ gives
\[
 \|I_A\|^2=\|h\cdot I_A\|^2=\int Q_{\mathsf P}(\mu,c)\,dm_p.
\]

\emph{The case $j\ge1$.} Then $\rho_i=0$ for $0<i<j$, and by Lemma~\ref{ex:lem:digit}(1) and Lemma~\ref{rp:lem:inner}(2), $A_v=\Gamma_{\rho_0}(\ell_{0,v})\boxplus\Gamma_{\rho_j}(\ell_{j,v})$. The four digits $a_0,b_0,a_j,b_j$ are jointly uniform, so (H2) gives $h\in\mathcal G$ with $h\cdot(a_0,b_0,a_j,b_j)=(S_0,S_1,S_2,S_3)$. Let $\iota(m)=m+2$ $(m\in\N)$ and $B''=B_\iota$. As $S^{(p)}_{\iota,d}=\sum_md_mS_{m+2}$, (D3) gives
\[
 h\cdot A_v=y_v\boxplus {B''}^{\rho_j}_F(d_v),\qquad y_v=(B_{\mathrm{id}})^{\rho_0}_F(d_v)=\Gamma_{\rho_0}(S^{(p)}_{\mathrm{id},d_v})\qquad(v\in\mathsf P).
\]
\emph{$y_v$ is $B''$-split.} $y_v$ is centred (Proposition~\ref{ex:inp:dcone}(a)) and measurable with respect to a variable depending on $\{f_0,f_1\}$, hence supported on $\{f_0,f_1\}$. For $0\ne d\in V$, ${B''}^1_F(d)=\Gamma_1(S^{(p)}_{\iota,d})$ is measurable with respect to a variable depending on a finite subset of $\{f_n:n\ge2\}$.

For finite $\varphi$, choose $i$ with $\varphi(e_l)=0$ $(l\ge i)$; by (D5), ${B''}^1_H(\varphi)$ is the sum of a partition point of variables depending on $I^{(p)}_\iota(i)=\{f_{m+2}:m<i\}$ and of $\theta_{I^{(p)}_\iota(i)}$, both supported on $I^{(p)}_\iota(i)$ (Lemma~\ref{ex:lem:fpair}(1)); as every $h'\in\mathcal G$ commutes with $\boxplus$, ${B''}^1_H(\varphi)$ is supported on $I^{(p)}_\iota(i)$.

Corollary~\ref{id:cor:orth} gives $\langle y_v,{B''}^1_F(d)\rangle=\langle y_v,{B''}^1_H(\varphi)\rangle=0$; for $\varphi(d)\ne0$ the pair $({B''}^1_F(d),{B''}^1_H(\varphi))$ is opposite (Lemma~\ref{wm:lem:bsplit}(1)), and $y_v$ is split by it (Lemma~\ref{gm:lem:split}(2)).

\emph{Norms.} Let $I_y=\mathcal I(\mathsf P,(y_v)_v;\infty)$ and $\Phi=\Phi_{B''}(\rho_j;\mathsf P,\infty)$, $\Phi'=\Phi'_{B''}(\rho_j;\mathsf P,\infty)$ the field points of the field datum of $\rho_j$ (Proposition~\ref{wl:inp:field}(1)). By Proposition~\ref{wl:inp:field}(2) for $y_v$, and for $0$ ($B''$-split, Lemma~\ref{wm:lem:bsplit}(3)) with Lemma~\ref{wl:lem:zero},
\[
 h\cdot I_A=\Phi\boxplus I_y,\qquad \mathcal I\bigl(\mathsf P,({B''}^{\rho_j}_F(d_v))_v;\infty\bigr)=\Phi .
\]
$I_y$ is $B''$-split (Lemma~\ref{wm:lem:bsplit}(3)), so it is split by the opposite pair $(\Phi,\Phi')$ (Lemma~\ref{wm:lem:field}(2),(4)); $\Phi$, $\Phi'$ are iterated sums of points ${B''}^\beta_F(d)$, resp.\ ${B''}^\beta_H(\varphi)$, so $\langle I_y,\Phi\rangle\ge0$ and $\langle I_y,\Phi'\rangle\ge0$ (Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{wm:lem:bsplit}(2)).

Hence $\langle I_y,\Phi\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). Proposition~\ref{wl:inp:field}(3) for $B''$ and for $B_{\mathrm{id}}$ ($(d,d')=(e_0,e_1)$, $s'=\infty$) and Lemma~\ref{rp:lem:inner}(3) give
\[
 \|I_A\|^2=\|\Phi\boxplus I_y\|^2=\|\Phi\|^2+\|I_y\|^2=\int\Bigl(Q_{\mathsf P}\bigl(\mu,\rho_j(\mu)\bigr)+Q_{\mathsf P}\bigl(\mu,\rho_0(\mu)\bigr)\Bigr)dm_p(\mu).
\]
For $\mu\in[1,p)$, $\{\rho_0(\mu),\rho_j(\mu)\}=\{0,c\}$, and $Q_{\mathsf P}(\mu,0)=\frac12\mu^2\delta_{\mathsf P}(0)^2=0$ (Lemma~\ref{wl:lem:delta}); so the integrand is $Q_{\mathsf P}(\mu,c)$ on $[1,p)$, which carries $m_p$.
\end{proof}

\begin{lemma}[Digit points close to the nodes]\label{ms:lem:near}
Let $(A,A')$ be jointly uniform modulo $p^N$ and depending on a finite set, $u\in\{0,\dots,p-1\}$, $a'_i=\delta_i(A)$, $b'_i=\delta_i(A')$, $\ell'_i=a'_i+\bar ub'_i$ $(i<N)$, $\Xi_{AA'}=\Xi^N(A)\boxplus\Xi^N(A')$ and $x_c=c\cdot\mathcal EG$. Then
\[
 x_c(A+uA')\boxplus c\cdot G^\uparrow(A')\simeq_{\Xi_{AA'}}\mathop{\boxplus}_{i<N}\Gamma_{\rho_i}(\ell'_i)\boxplus c\cdot\Bigl(\Delta^N_{(\alpha_i)}(A)\boxplus\Delta^N_{(\alpha_i)}(A')\Bigr).
\]
\end{lemma}

\begin{proof}
We apply Lemma~\ref{sj:lem:carry} with $\Sigma=\{1,2\}$ (in this order), $E=(A,A')$ and $g=\bigl(\begin{smallmatrix}1&u\\0&1\end{smallmatrix}\bigr)$. Then $L_1=A+uA'$, $L_2=A'$, $\delta_i(\bar L_1)=\ell'_i$ and $\bar L_2=A'$, and $\Xi_E=\Xi_{AA'}$ (Lemma~\ref{sk:lem:block}(1)). Let $\gamma_{1,i}=\rho_i+c\alpha_i$ and $\gamma_{2,i}=c\alpha_i$.

By Lemma~\ref{l2:lem:basic}, $x_c\in\operatorname{Lift}(c,c)$ (as in \eqref{mq:eq:X}) and $c\cdot G^\uparrow\in\operatorname{Lift}(c,0)$; by (F1) and (F5) with \eqref{ms:eq:weights}, $x_1=x_c(L_1)$ and $x_2=c\cdot G^\uparrow(L_2)$ are measurable with respect to $L_1$, resp.\ $L_2$, and $x_a\simeq_{\Xi^N(L_a)}\Delta^N_{\gamma_a}(L_a)$. Lemma~\ref{sj:lem:carry}(3) gives
\[
 x_c(A+uA')\boxplus c\cdot G^\uparrow(A')\simeq_{\Xi_{AA'}}\Delta^N_{\gamma_1}(\bar L_1)\boxplus\Delta^N_{\gamma_2}(A')=\mathop{\boxplus}_{i<N}\Gamma_{\rho_i+c\alpha_i}(\ell'_i)\boxplus\Delta^N_{(c\alpha_i)}(A').
\]
By Lemma~\ref{ms:lem:layer}(1),(3) for $(A,A',\bar u)$, the right side is $P_{\bar u}(\rho+c\alpha,c\alpha)=P_{\bar u}(\rho,0)\boxplus c\cdot P_{\bar u}(\alpha,\alpha)$, which is the right side of the assertion.
\end{proof}

\begin{proposition}[Digit model at the nodes]\label{mr:inp:nodes}
In the setting of \S\ref{lc:sss:lift}, let $c>0$ and $X_v$ $(v\in\mathsf P)$ as in \eqref{mq:eq:X}. There are opposite points $\Xi,\Xi'$ of $\mathfrak W'$ and points $Y_v$ $(v\in\mathsf P)$ of $\mathfrak W'$ such that, for every $v\in\mathsf P$, $X_v\simeq_\Xi Y_v$ and $Y_v$ is split by $(\Xi,\Xi')$, and
\[
 \bigl\|\mathcal I\bigl(\mathsf P,(Y_v)_v;\infty\bigr)\bigr\|^2=2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_p(\mu).
\]
\end{proposition}

\begin{proof}
Take $\Xi$, $Y_v$ as in \eqref{ms:eq:data} and $\Xi'$ as in Lemma~\ref{ms:lem:opp}; the splitting and the norm are Lemmas~\ref{ms:lem:opp} and~\ref{ms:lem:norm}. For $v\in\{0,\dots,p-1\}$, Lemma~\ref{ms:lem:near} for $(A,B,u)=(E_1,E_2,v)$ gives $X_v\simeq_\Xi Y_v$.

For $v=\infty$, Lemma~\ref{ms:lem:near} for $(A,B,u)=(E_2,E_1,0)$ gives $X_\infty\simeq_\Xi Y_\infty$, as $\Xi^N(E_2)\boxplus\Xi^N(E_1)=\Xi$ and $\Delta^N_{(\alpha_i)}(E_2)\boxplus\Delta^N_{(\alpha_i)}(E_1)=V$ (Lemma~\ref{rp:lem:inner}(2)).
\end{proof}

Proposition~\ref{mr:inp:nodes} is the corresponding construction of \cite[\S\S63.3--63.4]{abcQ} in our setting: the carries of $L=A+uB$ are removed digit by digit along the partition points of the lower digits, the opposite of $\Xi$ is that of a jointly uniform pair, and the norm reduces to the comparison bundles of $D$.

\begin{proposition}[Digit bound along the full line]\label{mq:inp:pencil}
In the setting of \S\ref{lc:sss:lift}, let $c>0$ and $U_c=\mathcal I(\mathsf P,(X_v)_v;\infty)$ with $X_v$ as in \eqref{mq:eq:X}. Then
\[
 \|U_c\|^2\le2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_p(\mu).
\]
\end{proposition}

\begin{proof}
Let $\Xi,\Xi',Y_v$ be as in Proposition~\ref{mr:inp:nodes}. $\mathfrak W'$ is a filtered space over $K=\overline\F_p$ and $p\ge7$ is odd \eqref{lc:eq:adm}. Lemma~\ref{mr:lem:grade} with $C=\mathsf P$, $s=\infty$, $x_v=X_v$, $y_v=Y_v$ gives
\[
 \|U_c\|\le\bigl\|\mathcal I\bigl(\mathsf P,(Y_v)_v;\infty\bigr)\bigr\| ;
\]
square and apply Proposition~\ref{mr:inp:nodes}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pj:inp:datum}]
For $c>0$, Propositions~\ref{mq:prop:lower} and~\ref{mq:inp:pencil} give
\[
 2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_B(\mu)=\|U_c\|^2\le2k^2c^2m_G+\int Q_{\mathsf P}(\mu,c)\,dm_p(\mu),
\]
i.e.\ \eqref{mq:eq:cmp} for $m=m_B$. The measure $m_B$ of the weight family of $B$ is finite with $m_B(\R\smallsetminus[1,p))=0$ (\S\ref{mp:sss:defs}), and $m_B(\R)=\|B^1_F(e_0)\|^2=\log p$ (Lemma~\ref{wf:lem:basic}(3), Proposition~\ref{l8:prop:w1}(2)). Lemma~\ref{mq:lem:unique} gives $m_B=m_p$.
\end{proof}

The proofs of Lemmas~\ref{mq:lem:delta}, \ref{mr:lem:fourier}, \ref{mq:lem:unique}, \ref{mq:lem:memint}, \ref{mr:lem:super}, \ref{mr:lem:mono}, \ref{mr:lem:grade}, \ref{ms:lem:layer}, \ref{ms:lem:opp}, \ref{ms:lem:norm}, \ref{ms:lem:near} and Proposition~\ref{mq:prop:lower} do not use Propositions~\ref{pj:inp:datum}, \ref{mr:inp:nodes} or~\ref{mq:inp:pencil}, and none of the results cited in them depends on these propositions.

\subsection{Digit models along a general node set}\label{mt:sss:general}
We extend Proposition~\ref{mr:inp:nodes} (Proposition~\ref{mt:prop:nodes}) and the digit bound of Proposition~\ref{mq:inp:pencil} (Proposition~\ref{mt:prop:attain}(1)) from the standard pair, the full line $\mathsf P$, the point $\infty$ and the lift $c\cdot\mathcal EG$ to an arbitrary jointly uniform pair, an arbitrary lift, a node set $C\subseteq\mathsf P$ and a point $s\in\mathsf P$, and we prove the case of equality in the digit bound for at most three nodes (Proposition~\ref{mt:prop:attain}(2)).

The case of equality rests on the case of equality in Lemma~\ref{mr:lem:grade} (Lemma~\ref{mt:lem:eq}), which follows from Proposition~\ref{gv:inp:line} for the comparison maps $R_\Gamma$ of \S\ref{lx:sss:grade}. The interpolated digit model is computed layer by layer with Proposition~\ref{wl:inp:field}(2) (Lemma~\ref{mt:lem:field}), and we record the invariance of sums of digit points of a jointly uniform pair under $\operatorname{GL}_2(\F_p)$ (Lemma~\ref{mt:lem:gl}).

We use the setting and notation of \S\ref{mq:sss:datum} (in particular Lemmas~\ref{mr:lem:super}, \ref{mr:lem:grade}, \ref{ms:lem:layer} and the proofs of Lemmas~\ref{ms:lem:norm}, \ref{ms:lem:near}), Lemmas~\ref{sk:lem:gam}, \ref{sk:lem:block} and~\ref{sj:lem:carry}, and the functions $\psi^0_C$, $\psi^t_{C,s}$ of a weight function $\psi$ and the field points $\Phi_B(\psi;C,s)=V^{\psi^0_C}_B\boxplus\boxplus_{t\in\mathsf P}B^{\psi^t_{C,s}}_F(d_t)$ of \S\ref{wl:sss:general}.

\begin{lemma}[Equality along $\simeq_\Xi$]\label{mt:lem:eq}
In the setting of Lemma~\ref{mr:lem:grade}, assume $1\le|C|\le3$ and $s\in\mathbb P^1(K)\smallsetminus C$. If $\|\mathcal I(C,y;s)\|\le\|\mathcal I(C,x;s)\|$, then $\mathcal I(C,x;s)\simeq_\Xi\mathcal I(C,y;s)$.
\end{lemma}

\begin{proof}
Put $\mathcal I_x=\mathcal I(C,x;s)$, $\mathcal I_y=\mathcal I(C,y;s)$ and $S=\|\mathcal I_x\|$; by Lemma~\ref{mr:lem:grade} and the hypothesis, $\|\mathcal I_y\|=S$. Let $t\ge0$, $n\in\N$, $\Gamma\in\mathfrak F_n$, $R=R_\Gamma:\mathcal M\to\operatorname{gr}_\Gamma\mathcal M$ along $V=\Xi$, and
\[
 \varepsilon=\sum_{v\in C}\operatorname{dist}(R_*x_v,R_*y_v),\qquad S'=\bigl\|\mathcal I\bigl(C,(R_*x_v)_v;s\bigr)\bigr\|.
\]
By Step~2 of the proof of Lemma~\ref{mr:lem:grade}, $R_*\mathcal I_y=\mathcal I(C,(R_*y_v)_v;s)$ and $\|R_*u\|=\|u\|$ for every point $u$. By Proposition~\ref{gm:prop:satproj}(3) in $\operatorname{gr}_\Gamma\mathcal M$,
\[
 \operatorname{dist}\bigl(\mathcal I(C,(R_*x_v)_v;s),R_*\mathcal I_y\bigr)\le\varepsilon,\qquad S'\le\|R_*\mathcal I_y\|+\varepsilon=S+\varepsilon .
\]
$\operatorname{gr}_\Gamma\mathcal M$ is a filtered space over $K$ and $R$ is a comparison map (Lemma~\ref{lx:lem:gr}(1),(2)). Proposition~\ref{gv:inp:line} for $R$, $z=x$ and $t=s$ ($1\le|C|\le3$, $s\notin C$) gives $S\le S'$ and
\[
 \operatorname{dist}\bigl(R_*\mathcal I_x,\mathcal I(C,(R_*x_v)_v;s)\bigr)\le\sqrt{2S(S'-S)}+\sqrt{(S'-S)(S'+S)}\le\sqrt{2S\varepsilon}+\sqrt{\varepsilon(2S+\varepsilon)} .
\]
With $f(e)=\sqrt{2Se}+\sqrt{e(2S+e)}+e$ $(e\ge0)$, the lower bound of Proposition~\ref{lx:prop:one}(2) and the triangle inequality give
\[
 d_\Xi(\mathcal I_x,\mathcal I_y)\le\operatorname{dist}(R_*\mathcal I_x,R_*\mathcal I_y)\le f(\varepsilon),
\]
and the upper bound of Proposition~\ref{lx:prop:one}(2) gives $\varepsilon\le D_t+2|C|\,t\operatorname{dist}(\Xi,\Xi^\Gamma)$ with $D_t=\sum_v\operatorname{dist}^\Xi_t(x_v,y_v)$. $f$ is continuous and nondecreasing on $[0,\infty)$ with $f(0)=0$.

Take $\Gamma=\Gamma_0(n)\in\mathfrak F_n$ and let $n\to\infty$: by Lemma~\ref{lx:lem:fine}, $d_\Xi(\mathcal I_x,\mathcal I_y)\le f(D_t)$ for every $t\ge0$. By Lemma~\ref{ex:inp:quot}(1), $D_t\to\sum_vd_\Xi(x_v,y_v)=0$ as $t\to\infty$. Hence $d_\Xi(\mathcal I_x,\mathcal I_y)=0$.
\end{proof}

\begin{lemma}[Sums of digit points of a pair]\label{mt:lem:gl}
Let $(e,e')$ be jointly uniform with values in $\F_p$ and depending on a finite set, $\psi$ a weight function and $g=(g_{kl})\in\operatorname{GL}_2(\F_p)$. Then
\[
 \Gamma_\psi(g_{11}e+g_{12}e')\boxplus\Gamma_\psi(g_{21}e+g_{22}e')=\Gamma_\psi(e)\boxplus\Gamma_\psi(e').
\]
\end{lemma}

\begin{proof}
Let $\mathcal S$ be the set of $g\in\operatorname{GL}_2(\F_p)$ for which the identity holds for all such $(e,e')$ and all $\psi$; write $g(e,e')=(g_{11}e+g_{12}e',g_{21}e+g_{22}e')$. If $g,g'\in\mathcal S$, then $g(e,e')$ is jointly uniform (a bijective image of $(e,e')$) and $g'g(e,e')=g'(g(e,e'))$, so $g'g\in\mathcal S$.

The swap lies in $\mathcal S$ by Lemma~\ref{rp:lem:inner}(2); $\operatorname{diag}(w,1)$ $(w\ne0)$ by Lemma~\ref{ms:lem:layer}(2); and $\bigl(\begin{smallmatrix}1&u\\0&1\end{smallmatrix}\bigr)$: for $u=0$ trivially, for $u\ne0$ the pair $(e,ue')$ is jointly uniform, and Lemma~\ref{sk:lem:gam} and Lemma~\ref{ms:lem:layer}(2) give
\[
 \Gamma_\psi(e+ue')\boxplus\Gamma_\psi(e')=\Gamma_\psi(e+ue')\boxplus\Gamma_\psi(ue')=\Gamma_\psi(e)\boxplus\Gamma_\psi(ue')=\Gamma_\psi(e)\boxplus\Gamma_\psi(e').
\]
These matrices generate $\operatorname{GL}_2(\F_p)$ (Gaussian elimination over a field; the lower unipotent matrices and $\operatorname{diag}(1,w)$ are conjugates by the swap), so $\mathcal S=\operatorname{GL}_2(\F_p)$.
\end{proof}

\emph{Data along a jointly uniform pair.} In the setting of \S\ref{lc:sss:lift}, let $N=j+1$, $\gamma=\gamma_{\eta,l}$, $\varrho\ge0$, $\beta$ a weight function, $x\in\operatorname{Lift}(\varrho,\beta)$, and $(A,B)$ jointly uniform modulo $p^N$ and depending on a finite set. Put $a_i=\delta_i(A)$, $b_i=\delta_i(B)$ $(i<N)$ and
\begin{equation}\label{mt:eq:data}
\begin{gathered}
 \ell_{i,v}=a_i+vb_i\ (v\in\F_p),\qquad\ell_{i,\infty}=b_i,\qquad\alpha_i=\gamma\,[i<j],\\
 \kappa_i=(1-\gamma)[i=0]+\gamma\,[i=j],\qquad\rho_i=\kappa_i\beta,\\
 \Xi_{AB}=\Xi^N(A)\boxplus\Xi^N(B),\qquad V_{AB}=\Delta^N_{(\alpha_i)}(A)\boxplus\Delta^N_{(\alpha_i)}(B),\\
 A_v=\mathop{\boxplus}_{i<N}\Gamma_{\rho_i}(\ell_{i,v}),\qquad Y_v=A_v\boxplus\varrho\cdot V_{AB},\\
 X_v=x(A+\tilde vB)\boxplus\varrho\cdot G^\uparrow(B)\ \ (v\in\F_p),\qquad X_\infty=x(B)\boxplus\varrho\cdot G^\uparrow(A),
\end{gathered}
\end{equation}
for $v\in\mathsf P$, where $\tilde v\in\{0,\dots,p-1\}$ is the representative of $v\in\F_p$ and the iterated sum is in increasing order of $i$. So $X_v=\mathcal X_{x,\varrho}(A,B;\tilde v)$ for $v\in\F_p$ \eqref{lc:eq:line}, and for $(A,B,\varrho,\beta,x)=(E_1,E_2,c,c,x_c)$ these are the data of \eqref{mq:eq:X} and \eqref{ms:eq:data}. The $\alpha_i$, $\kappa_i$, $\rho_i$ are weight functions, $\kappa_0=1$ if $j=0$, and, as $\gamma(1-\gamma)=0$ and $\alpha_j=0$,
\begin{equation}\label{mt:eq:weights}
 \rho_i\alpha_i=0\qquad(i<N);
\end{equation}
$\rho_i+\varrho\alpha_i$ $(i<N)$ are the weights of (F5) for $\operatorname{Lift}(\varrho,\beta)$, and $\varrho\alpha_i$ those for $\operatorname{Lift}(\varrho,0)$. For $C\subseteq\mathsf P$ with $C\ne\varnothing$, $s\in\mathsf P$ and $i<N$, the functions $(\rho_i)^0_C$, $(\rho_i)^t_{C,s}$ are weight functions (Proposition~\ref{wl:inp:field}(1)); as $\kappa_i$ takes values in $\{0,1\}$ and $c_C$, $b_{C,s,t}$ vanish at $0$, $(\rho_i)^0_C=\kappa_i\beta^0_C$ and $(\rho_i)^t_{C,s}=\kappa_i\beta^t_{C,s}$. Put
\begin{equation}\label{mt:eq:Z}
\begin{gathered}
 \Phi^{(i)}_{C,s}=\Bigl(\Gamma_{(\rho_i)^0_C}(a_i)\boxplus\Gamma_{(\rho_i)^0_C}(b_i)\Bigr)\boxplus\mathop{\boxplus}_{t\in\mathsf P}\Gamma_{(\rho_i)^t_{C,s}}(\ell_{i,t}),\\
 \Phi_{C,s}=\Phi^{(0)}_{C,s}\ (j=0),\qquad\Phi_{C,s}=\Phi^{(j)}_{C,s}\boxplus\Phi^{(0)}_{C,s}\ (j\ge1),\qquad Z_{C,s}=\Phi_{C,s}\boxplus(|C|\varrho)\cdot V_{AB},
\end{gathered}
\end{equation}
the iterated sum over $\mathsf P$ in the order of Proposition~\ref{wl:inp:field}(2). As in \S\ref{mq:sss:datum}, (PC1)--(PC3) hold for $(\mathfrak W',F)$, $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone}(a), $m_D=m_p$, and every $h\in\mathcal G$ acts on $\mathfrak W'$ by an automorphism preserving normalized length: $h$ commutes with $\boxplus$, $t\cdot$ and $\mathcal I$ (Lemma~\ref{mp:lem:interp}(1),(3)), preserves pairings and splittings (Lemma~\ref{rp:lem:inner}(6), Lemma~\ref{gm:lem:split}(6)), $h\cdot\Gamma_\psi(e)=\Gamma_\psi(h\cdot e)$ (D1), $h\cdot(e+ue')=h\cdot e+u\,h\cdot e'$ and $h\cdot\delta_i(E)=\delta_i(h\cdot E)$.

\begin{lemma}[Digit models at the nodes]\label{mt:lem:near}
In the setting above, there is a point $\Xi'_{AB}$ with $\Xi_{AB}\boxplus\Xi'_{AB}=0$ such that $Y_v$ is split by $(\Xi_{AB},\Xi'_{AB})$ and $X_v\simeq_{\Xi_{AB}}Y_v$ for every $v\in\mathsf P$.
\end{lemma}

\begin{proof}
\emph{Splitting.} Let $\Xi'_{AB}=\Xi'_E$ be as in Lemma~\ref{sk:lem:block}(2) for $n=N$, $E=(A,B)$ and a constant $Z$; by Lemma~\ref{sk:lem:block}(1), $\Xi_E=\Xi_{AB}$, so $\Xi_{AB}\boxplus\Xi'_{AB}=0$. Here $E[i]=(a_i,b_i)$. $\Gamma_{\rho_i}(\ell_{i,v})$ is measurable with respect to $\ell_{i,v}$, a function of $E[i]$ (Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{ex:lem:basic}(2)); by Lemma~\ref{ex:lem:basic}(1) and Lemma~\ref{ex:lem:digit}(1), $\varrho\cdot V_{AB}$ is an iterated sum of the points $\Gamma_{\varrho\alpha_i}(a_i)$, $\Gamma_{\varrho\alpha_i}(b_i)$, measurable with respect to $E[i]$. Lemma~\ref{sk:lem:block}(2) applies to $Y_v$.

\emph{Finite nodes.} Let $v\in\F_p$. We apply Lemma~\ref{sj:lem:carry} with $\Sigma=\{1,2\}$, $E=(A,B)$ and $g=\bigl(\begin{smallmatrix}1&\tilde v\\0&1\end{smallmatrix}\bigr)$: $L_1=A+\tilde vB$, $L_2=B$, $\delta_i(\bar L_1)=\ell_{i,v}$, $\bar L_2=B$, $\Xi_E=\Xi_{AB}$. Let $\gamma_{1,i}=\rho_i+\varrho\alpha_i$ and $\gamma_{2,i}=\varrho\alpha_i$.

By Lemma~\ref{l2:lem:basic}, $\varrho\cdot G^\uparrow\in\operatorname{Lift}(\varrho,0)$; by (F1) and (F5) for $x$ and $\varrho\cdot G^\uparrow$, $x_1=x(L_1)$ and $x_2=\varrho\cdot G^\uparrow(L_2)$ are measurable with respect to $L_1$, resp.\ $L_2$, and $x_a\simeq_{\Xi^N(L_a)}\Delta^N_{\gamma_a}(L_a)$. Lemma~\ref{sj:lem:carry}(3) gives
\[
 X_v=x_1\boxplus x_2\simeq_{\Xi_{AB}}\Delta^N_{\gamma_1}(\bar L_1)\boxplus\Delta^N_{\gamma_2}(B)=\mathop{\boxplus}_{i<N}\Gamma_{\rho_i+\varrho\alpha_i}(\ell_{i,v})\boxplus\Delta^N_{(\varrho\alpha_i)}(B).
\]
Let $P_v$ be as in Lemma~\ref{ms:lem:layer} for $(A,B,v)$. By Lemma~\ref{ms:lem:layer}(1),(3), $A_v=P_v(\rho,0)$, $V_{AB}=P_v(\alpha,\alpha)$, and the right side is $P_v(\rho+\varrho\alpha,\varrho\alpha)=P_v(\rho,0)\boxplus\varrho\cdot P_v(\alpha,\alpha)=Y_v$.

\emph{The node $\infty$.} The previous step for $(B,A)$ in place of $(A,B)$ and $v=0$ gives
\[
 X_\infty=x(B)\boxplus\varrho\cdot G^\uparrow(A)\simeq_{\Xi_{BA}}\boxplus_{i<N}\Gamma_{\rho_i}(b_i)\boxplus\varrho\cdot V_{BA}.
\]
As $\Xi_{BA}=\Xi_{AB}$, $V_{BA}=V_{AB}$ (Lemma~\ref{rp:lem:inner}(2)) and $\ell_{i,\infty}=b_i$, this is $X_\infty\simeq_{\Xi_{AB}}Y_\infty$.
\end{proof}

\begin{lemma}[The interpolated digit model]\label{mt:lem:field}
In the setting above, let $C\subseteq\mathsf P$ be nonempty and $s\in\mathsf P$. Then $\Phi^{(i)}_{C,s}=\mathcal I\bigl(C,(\Gamma_{\rho_i}(\ell_{i,v}))_{v\in C};s\bigr)$ for $i\in\{0,j\}$,
\[
 \mathcal I\bigl(C,(Y_v)_{v\in C};s\bigr)=Z_{C,s},\qquad \|Z_{C,s}\|^2=2|C|^2\varrho^2m_G+\int Q_C\bigl(\mu,\beta(\mu)\bigr)\,dm_p(\mu).
\]
\end{lemma}

\begin{proof}
The interpolations below exist by Proposition~\ref{gm:prop:satproj}(2). Put $I_A=\mathcal I(C,(A_v)_{v\in C};s)$.

\emph{Step 1: an opposite of $V_{AB}$.} Let first $(A,B)=(E_1,E_2)$ be the standard pair; as $(E_1,E_2)$ is a bijective image of $\omega_{I_0}$, $\eta((E_1,E_2))=\eta_{I_0}$; put $\theta=\theta_{I_0}$, $\Lambda=\Delta^N_{(1-\alpha_i)}(E_1)\boxplus\Delta^N_{(1-\alpha_i)}(E_2)$ and $V'=\Lambda\boxplus\theta$. Let $v\in\mathsf P$ and $P^v$ as before \eqref{ms:eq:Pv}.

By Lemma~\ref{ms:lem:layer}(1),(3) and Lemma~\ref{rp:lem:inner}(2), as for \eqref{ms:eq:Pv}, $A_v=P^v(\rho,0)$, $V_{AB}=P^v(\alpha,\alpha)$, $\Lambda=P^v(1-\alpha,1-\alpha)$ and $V_{AB}\boxplus\Lambda=P^v(1,1)=\eta_{I_0}$, and with \eqref{mt:eq:weights}
\[
 \langle A_v,V_{AB}\rangle=\sum_{i<N}\int\rho_i\alpha_i\,dm_p=0,\qquad\langle A_v,\Lambda\rangle=\sum_{i<N}\int\rho_i(1-\alpha_i)\,dm_p=\sum_{i<N}\int\rho_i\,dm_p=\langle A_v,\eta_{I_0}\rangle .
\]
The points $A_v$, $V_{AB}$, $\Lambda$ are measurable with respect to $(E_1,E_2)$, hence supported on $I_0$ and split by $(\eta_{I_0},\theta)$ (Lemma~\ref{ex:inp:box}), hence by the opposite pair $(\theta,\eta_{I_0})$ (Lemma~\ref{ex:lem:fpair}(1), Lemma~\ref{gm:lem:split}(2)). Lemma~\ref{gm:lem:assoc} for $(n,n',u,P)=(\theta,\eta_{I_0},V_{AB},\Lambda)$ gives
\[
 V_{AB}\boxplus V'=(V_{AB}\boxplus\Lambda)\boxplus\theta=\eta_{I_0}\boxplus\theta=0.
\]

By Lemma~\ref{gm:lem:split}(2) for $(\eta_{I_0},\theta)$ and Lemma~\ref{rp:lem:inner}(3), $\langle A_v,V'\rangle\ge\langle A_v,\Lambda\rangle+\langle A_v,\theta\rangle=\langle A_v,\eta_{I_0}\rangle-\langle A_v,\eta_{I_0}\rangle=0$; so $\langle A_v,V_{AB}\rangle+\langle A_v,V'\rangle\ge0$, and by Lemma~\ref{gm:lem:split}(2) $A_v$ is split by $(V_{AB},V')$ and $\langle A_v,V'\rangle=0$.

For a general pair, (H2) of Lemma~\ref{md:lem:hom} gives $h_0\in\mathcal G$ with $h_0\cdot E_1=A$, $h_0\cdot E_2=B$; $h_0$ maps $a_i,b_i,\ell_{i,v}$ for $(E_1,E_2)$ to those for $(A,B)$, hence $V_{E_1E_2}$, $A_v$ for $(E_1,E_2)$ to $V_{AB}$, $A_v$ for $(A,B)$. With $V'_{AB}=h_0\cdot V'$: $V_{AB}\boxplus V'_{AB}=0$, every $A_v$ $(v\in\mathsf P)$ is split by $(V_{AB},V'_{AB})$, and $\langle A_v,V_{AB}\rangle=\langle A_v,V'_{AB}\rangle=0$.

\emph{Step 2: translation.} Lemma~\ref{wl:lem:transl} for $(n,n')=(V_{AB},V'_{AB})$ and $c=\varrho$ gives
\[
 \mathcal I\bigl(C,(Y_v)_{v\in C};s\bigr)=I_A\boxplus(|C|\varrho)\cdot V_{AB},
\]
and $I_A$ is split by $(V_{AB},V'_{AB})$. By Lemma~\ref{mr:lem:super} and Step~1, $\langle V_{AB},I_A\rangle\ge0$ and $\langle V'_{AB},I_A\rangle\ge0$; their sum is $0$ (Lemma~\ref{gm:lem:split}(2)), so $\langle I_A,V_{AB}\rangle=0$. By Lemma~\ref{ms:lem:layer}(1),(3), $\|V_{AB}\|^2=2\sum_{i<N}\int\alpha_i^2\,dm_p=2j\,m_p(I_{\eta,l})=2m_G$ (as in Step~2 of the proof of Lemma~\ref{ms:lem:norm}). By Lemma~\ref{rp:lem:inner}(1),(3),
\[
 \bigl\|I_A\boxplus(|C|\varrho)\cdot V_{AB}\bigr\|^2=\|I_A\|^2+2|C|^2\varrho^2m_G .
\]

\emph{Step 3: the layers.} We show $I_A=\Phi_{C,s}$, the identity for $\Phi^{(i)}_{C,s}$, and $\|I_A\|^2=\int Q_C(\mu,\beta(\mu))\,dm_p$; with Step~2 this proves the lemma. Write $S_n=S^{(p)}_n$, $B_\iota$ for the bundles of $D$ ($m_{B_\iota}=m_p$), and $\iota(m)=m+2$; Proposition~\ref{wl:inp:field}(2),(3) apply to them, as in Step~3 of the proof of Lemma~\ref{ms:lem:norm}.

Let $\psi$ be a weight function and $\iota'\in\{\mathrm{id},\iota\}$, $B'=B_{\iota'}$. If $h\in\mathcal G$ and $i<N$ satisfy $h\cdot a_i=S_{\iota'(0)}$, $h\cdot b_i=S_{\iota'(1)}$, then $h\cdot\ell_{i,t}=S^{(p)}_{\iota',d_t}$ $(t\in\mathsf P)$, and by (D1), (D3), $V^\psi_{B'}=B'^\psi_F(e_0)\boxplus B'^\psi_F(e_1)$, Proposition~\ref{wl:inp:field}(2) for $y_v=0$ ($B'$-split, Lemma~\ref{wm:lem:bsplit}(3)) and Lemma~\ref{wl:lem:zero},
\begin{equation}\label{mt:eq:layer}
\begin{gathered}
 h\cdot\Gamma_\psi(\ell_{i,t})=B'^\psi_F(d_t),\qquad h\cdot\mathcal I\bigl(C,(\Gamma_\psi(\ell_{i,v}))_{v\in C};s\bigr)=\Phi_{B'}(\psi;C,s),\\
 \Phi_{B'}(\psi;C,s)=h\cdot\Bigl(\bigl(\Gamma_{\psi^0_C}(a_i)\boxplus\Gamma_{\psi^0_C}(b_i)\bigr)\boxplus\mathop{\boxplus}_{t\in\mathsf P}\Gamma_{\psi^t_{C,s}}(\ell_{i,t})\Bigr),
\end{gathered}
\end{equation}
and by Proposition~\ref{wl:inp:field}(3) for $B'$, $(d,d')=(e_0,e_1)$, $s'=s$, $\|\Phi_{B'}(\psi;C,s)\|^2=\int Q_C(\mu,\psi(\mu))\,dm_p$.

\emph{The case $j=0$.} Then $\rho_0=\beta$ and $A_v=\Gamma_\beta(\ell_{0,v})$. By (H2) there is $h\in\mathcal G$ with $h\cdot a_0=S_0$, $h\cdot b_0=S_1$; \eqref{mt:eq:layer} for $(\iota',\psi,i)=(\mathrm{id},\beta,0)$ gives
\[
 I_A=\Phi^{(0)}_{C,s}=\Phi_{C,s},\qquad \|I_A\|^2=\|h\cdot I_A\|^2=\int Q_C(\mu,\beta(\mu))\,dm_p.
\]

\emph{The case $j\ge1$.} Then $\rho_i=0$ for $0<i<j$, and $A_v=\Gamma_{\rho_0}(\ell_{0,v})\boxplus\Gamma_{\rho_j}(\ell_{j,v})$ (Lemma~\ref{ex:lem:digit}(1), Lemma~\ref{rp:lem:inner}(2)). By (H2) there is $h\in\mathcal G$ with $h\cdot(a_0,b_0,a_j,b_j)=(S_0,S_1,S_2,S_3)$. Put $B=B_\iota$, $y_v=(B_{\mathrm{id}})^{\rho_0}_F(d_v)$; by \eqref{mt:eq:layer}, $h\cdot A_v=y_v\boxplus B^{\rho_j}_F(d_v)$.

The proof that $y_v$ is $B$-split in Step~3 of the proof of Lemma~\ref{ms:lem:norm} uses only $y_v=\Gamma_{\psi}(S^{(p)}_{\mathrm{id},d_v})$ for a weight function $\psi$; so $y_v$ is $B$-split. Let $I_y=\mathcal I(C,(y_v)_{v\in C};s)$, $\Phi=\Phi_B(\rho_j;C,s)$, $\Phi'=\Phi'_B(\rho_j;C,s)$. Proposition~\ref{wl:inp:field}(2) for $B$ and the $y_v$, and \eqref{mt:eq:layer} for $(\iota',\psi,i)=(\iota,\rho_j,j)$ and $(\mathrm{id},\rho_0,0)$ give
\[
 h\cdot I_A=\Phi\boxplus I_y=h\cdot\Phi^{(j)}_{C,s}\boxplus h\cdot\Phi^{(0)}_{C,s},
\]
so $I_A=\Phi_{C,s}$, and the identities for $\Phi^{(j)}_{C,s}$, $\Phi^{(0)}_{C,s}$. $I_y$ is $B$-split (Lemma~\ref{wm:lem:bsplit}(3)), so it is split by the opposite pair $(\Phi,\Phi')$ (Lemma~\ref{wm:lem:field}(2),(4)); $\Phi$, $\Phi'$ are iterated sums of points $B^\psi_F(d)$, resp.\ $B^\psi_H(\varphi)$, so $\langle I_y,\Phi\rangle\ge0$, $\langle I_y,\Phi'\rangle\ge0$ (Lemma~\ref{rp:lem:inner}(3), Lemma~\ref{wm:lem:bsplit}(2)), and $\langle I_y,\Phi\rangle=0$ (Lemma~\ref{gm:lem:split}(2)). By Lemma~\ref{rp:lem:inner}(3) and \eqref{mt:eq:layer},
\[
 \|I_A\|^2=\|\Phi\|^2+\|I_y\|^2=\int\Bigl(Q_C\bigl(\mu,\rho_j(\mu)\bigr)+Q_C\bigl(\mu,\rho_0(\mu)\bigr)\Bigr)dm_p(\mu).
\]
For $\mu\in[1,p)$, $\{\rho_0(\mu),\rho_j(\mu)\}=\{0,\beta(\mu)\}$ and $Q_C(\mu,0)=\frac12\mu^2\delta_C(0)^2=0$ (Lemma~\ref{wl:lem:delta}); $[1,p)$ carries $m_p$.
\end{proof}

\begin{proposition}[Digit models along a node set]\label{mt:prop:nodes}
In the setting of \S\ref{lc:sss:lift}, let $\varrho\ge0$, $\beta$ a weight function, $x\in\operatorname{Lift}(\varrho,\beta)$ and $(A,B)$ jointly uniform modulo $p^{j+1}$ and depending on a finite set, with the points of \eqref{mt:eq:data} and \eqref{mt:eq:Z}. There is a point $\Xi'_{AB}$ of $\mathfrak W'$ with $\Xi_{AB}\boxplus\Xi'_{AB}=0$ such that:
\begin{enumerate}
\item $Y_v$ is split by $(\Xi_{AB},\Xi'_{AB})$ and $X_v\simeq_{\Xi_{AB}}Y_v$ for every $v\in\mathsf P$;
\item for every nonempty $C\subseteq\mathsf P$ and $s\in\mathsf P$,
\[
 \mathcal I\bigl(C,(Y_v)_{v\in C};s\bigr)=Z_{C,s},\qquad \|Z_{C,s}\|^2=2|C|^2\varrho^2m_G+\int Q_C\bigl(\mu,\beta(\mu)\bigr)\,dm_p(\mu).
\]
\end{enumerate}
For $(A,B,\varrho,\beta,x)=(E_1,E_2,c,c,x_c)$, $C=\mathsf P$ and $s=\infty$ this is Proposition~\ref{mr:inp:nodes}.
\end{proposition}

\begin{proof}
Lemmas~\ref{mt:lem:near} and~\ref{mt:lem:field}.
\end{proof}

\begin{proposition}[Digit bound along a node set and its case of equality]\label{mt:prop:attain}
In the setting of Proposition~\ref{mt:prop:nodes}, let $C\subseteq\mathsf P$ be nonempty, $s\in\mathsf P$, $U=\mathcal I(C,(X_v)_{v\in C};s)$ and
\[
 M_C=2|C|^2\varrho^2m_G+\int Q_C\bigl(\mu,\beta(\mu)\bigr)\,dm_p(\mu).
\]
\begin{enumerate}
\item $\|U\|^2\le M_C$.
\item If $1\le|C|\le3$, $s\notin C$ and $\|U\|^2\ge M_C$, then $U\simeq_{\Xi_{AB}}Z_{C,s}$.
\end{enumerate}
For $(A,B,\varrho,\beta,x)=(E_1,E_2,c,c,x_c)$, $C=\mathsf P$ and $s=\infty$, part~(1) is Proposition~\ref{mq:inp:pencil}.
\end{proposition}

\begin{proof}
$\mathfrak W'$ is a filtered space over $K=\overline\F_p$ and $p\ge7$ is odd \eqref{lc:eq:adm}. By Proposition~\ref{mt:prop:nodes}, Lemma~\ref{mr:lem:grade} applies to $(\Xi,\Xi')=(\Xi_{AB},\Xi'_{AB})$, $x_v=X_v$, $y_v=Y_v$ $(v\in C)$ and $s$, and $\|\mathcal I(C,(Y_v)_v;s)\|^2=\|Z_{C,s}\|^2=M_C$.
(1) Lemma~\ref{mr:lem:grade} gives $\|U\|\le\|\mathcal I(C,(Y_v)_v;s)\|=M_C^{1/2}$.
(2) $\|\mathcal I(C,(Y_v)_v;s)\|=M_C^{1/2}\le\|U\|$, and Lemma~\ref{mt:lem:eq} gives $U\simeq_{\Xi_{AB}}\mathcal I(C,(Y_v)_v;s)=Z_{C,s}$.
\end{proof}

The proofs of Lemmas~\ref{mt:lem:eq}, \ref{mt:lem:gl}, \ref{mt:lem:near}, \ref{mt:lem:field} and Propositions~\ref{mt:prop:nodes}, \ref{mt:prop:attain} use, besides the results of \S\ref{mq:sss:datum} before Proposition~\ref{mr:inp:nodes} and the results cited in their proofs, only Proposition~\ref{gv:inp:line}, Lemmas~\ref{sk:lem:gam}, \ref{sk:lem:block}, \ref{sj:lem:carry} and Proposition~\ref{wl:inp:field}, none of which depends on Propositions~\ref{sy:inp:interp} or~\ref{sy:inp:approx}.


\section{Existence of ladders}\label{ls:ss:ladder}
\sectionopening{We prove that ladders (Definition~\ref{iv:def:ladder}) exist on every digit filtration of a dense filtered space with partition points, at every width $\eta$ and parameter $l$ with \eqref{lc:eq:adm} (Proposition~\ref{ls:prop:ladder}); by Lemma~\ref{sa:lem:adm}(2) this gives Proposition~\ref{sa:inp:ladder} of \S\ref{sa:sss:start}. The ladder is built from $L_0=0$ (Lemma~\ref{ls:lem:base}) by iterating one step (Proposition~\ref{ls:prop:step}): a step datum at the current assignment (Proposition~\ref{ls:prop:datum}, \S\ref{ls:sss:datum}), a companion lift from Proposition~\ref{sx:inp:sub}, a lift of weight $\gamma_{\eta,l}$ obtained as a limit of the projected companion lifts of Proposition~\ref{pj:prop:proj} (Lemmas~\ref{ls:lem:dist}--\ref{ls:lem:approx}, \S\ref{ls:sss:approx}), and the properties (L1)--(L6) of this lift at the next level (Lemma~\ref{ls:lem:good}, \S\ref{ls:sss:good}), which use the pairing of lifts with partition points (Proposition~\ref{ls:inp:pair}, \S\ref{lt:sss:pair}). Besides Proposition~\ref{l9:prop:calc}, Proposition~\ref{wf:inp:exist} (through Corollary~\ref{wf:cor:bundle}) and Propositions~\ref{pj:inp:digit}, \ref{pj:prop:proj} and~\ref{pj:inp:datum} ($m_B=m_p$), we use the existence of limit structures (Proposition~\ref{ls:inp:limit}, proved in \S\S\ref{lx:sss:grade}--\ref{ly:sss:interp} from graded spaces along points and ultraproducts, with property (N4) of the constructed tuple in Proposition~\ref{lx:inp:interp}); in a limit structure the points of a step datum are constructed in \S\ref{lu:sss:points} (Proposition~\ref{ls:inp:points}), with the additivity of pairings with $V^G_d$ (Lemma~\ref{lu:inp:add}).}

\emph{Setting.} The definitions and results of \S\S\ref{iv:sss:defs}, \ref{fr:sss:step}, \ref{lc:sss:lift}, \ref{l5:sss:cone}, \ref{l6:sss:member} used here depend on $P\in\mathcal P_J$ only through the prime $p=P$ and the condition $p\ge7$; as in \S\ref{gt:ss:gauss} and in the setting of \S\ref{lc:sss:lift}, we apply them, and the results of \S\S\ref{l4:sss:comp}--\ref{l9:sss:calc} and of \S\ref{sc:sss:succ} cited below, at an arbitrary prime $p\ge7$ (Remark~\ref{lc:rem:generic}), with $\mathfrak E^{(i)}_P$ the set of uniform variables $\Omega\to\Z/p^i\Z$ depending on a finite set.

Throughout, $p\ge7$ is a prime (for instance $p=P\in\mathcal P_J$), $K=\overline\F_p$, $(\mathfrak W',F)$ is a dense filtered space with partition points over $K$, $D$ a digit filtration on it, and $\eta,l$ satisfy \eqref{lc:eq:adm}. We use the notation of \S\ref{iv:sss:defs} (assignments, $\preceq$, $x^\uparrow$, $\mathcal Ex$, $I_{\eta,l}$, $\gamma_{\eta,l}$, $h(\eta)$), of \S\ref{fr:sss:step} ($\Gamma_j$, $\rho_j$, $d$-blocks, $S_a$, $V^G_d$, $Y_G$, $H_G$, limit structures, step data, lifts, steps, $\tau_{\eta,l}$, $\mathcal K_\vartheta$), of \S\ref{lc:sss:lift} ($\operatorname{Lift}(\varrho,\gamma)$) and of \S\ref{l6:sss:member} (members, $\mathcal S_g$, \eqref{l6:eq:iso}, $G'(c)$). Put
\[
 r_-=l\bigl(1-\tfrac\eta4\bigr),\qquad r_+=l\bigl(1+\tfrac\eta2\bigr),\qquad I=I_{\eta,l}=(r_-,r_+),\qquad \gamma=\gamma_{\eta,l}=\mathbb 1_I,\qquad \tau=\tau_{\eta,l}.
\]
By \eqref{lc:eq:adm}, $r_-\ge2\cdot\frac{15}{16}>1$ and $r_+\le\frac p2\cdot\frac98<p$, so $I\subseteq[1,p)$, and with $m_p=\mu^{-1}d\mu$ on $[1,p)$,
\begin{equation}\label{ls:eq:kappa}
 \int\gamma\,dm_p=\int_{r_-}^{r_+}\frac{d\mu}\mu=\log\frac{1+\eta/2}{1-\eta/4}=h(\eta),\qquad \tau(\mu)=\begin{cases}\min\bigl(r_+-\mu,\ 2(\mu-r_-)\bigr)&(\mu\in I),\\ 0&(\mu\notin I).\end{cases}
\end{equation}
An assignment $G$ of length $j$ is \emph{good} if it satisfies (L1)--(L6) of Definition~\ref{iv:def:ladder} for $i=j$ with $L_j=G$; this is the hypothesis on $G$ in the setting of \S\ref{lc:sss:lift}.

\subsection{Step data}\label{ls:sss:datum}
We reduce the existence of a step datum at a good assignment (Definition~\ref{fr:def:datum}) to the existence of limit structures (Proposition~\ref{ls:inp:limit}), a statement on the points $Y_G$, $H_G$ (Proposition~\ref{ls:inp:points}, proved in \S\ref{lu:sss:points}) and Corollary~\ref{wf:cor:bundle}.

\begin{proposition}[Limit structures]\label{ls:inp:limit}
Let $j\in\N$ and let $V_d$ $(d\in\N)$ be points of $\mathfrak W'$ such that for every $g\in\Gamma_j$, $g\cdot V_d=V_d$ for all large $d$. Then there is a limit structure of $\mathfrak W'$ along $(V_d)_d$ (Definition~\ref{fr:def:limit}).
\end{proposition}

\begin{proposition}[Points of a step datum]\label{ls:inp:points}
Let $j\in\N$, $G$ a good assignment of length $j$, and $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$ a limit structure of $\mathfrak W'$ along $(V^G_d)_d$. Put
\[
 F(d)=\operatorname{low}\bigl((Y_G(\F_pd,d'))_{d'\in\N}\bigr)\quad(d\in V),\qquad H(\varphi)=\pi_*H_G(\varphi)\quad(\varphi\in\Phi_p).
\]
Then $F$, $H$ satisfy (a) and (b) of Corollary~\ref{wf:cor:bundle} in the filtered space $\mathcal N$.
\end{proposition}

Proposition~\ref{ls:inp:points} is proved in \S\ref{lu:sss:points}. Proposition~\ref{ls:inp:limit} is proved in \S\S\ref{lx:sss:limit}--\ref{ly:sss:interp}: the limit structure is an ultraproduct, along an iterated nonprincipal ultrafilter, of the graded spaces of $\mathfrak W'$ along the chains of steps $(V_d)_{\ge a}$ $(a\in\Gamma)$ for finite sets $\Gamma$ of cuts (\S\ref{lx:sss:grade}), with the comparison maps $S\mapsto(((S\cap U_k)+U_{k+1})/U_{k+1})_k$, the action of the stabilizers of the $V_d$, and $\operatorname{low}$ given by the graded points shifted by the negated weights of the chains (Definition~\ref{lx:def:limit}); (N1)--(N3) are proved there (Proposition~\ref{lx:prop:pre}), and (N4) in \S\ref{ly:sss:interp} (Proposition~\ref{lx:inp:interp}).

\begin{lemma}[Invariance of $V^G_d$]\label{ls:lem:inv}
Let $j\in\N$, $G$ a good assignment of length $j$ and $g\in\Gamma_j$. Then $g\cdot V^G_d=V^G_d$ for every $d$ such that $g$ is a $d$-block, hence for all large $d$.
\end{lemma}

\begin{proof}
Every $g\in\Gamma_j$ is a $d$-block for all large $d$ (\S\ref{l6:sss:member}). By (L1), $G^\uparrow$ is equivariant: $h\cdot G^\uparrow(E)=h\cdot G(E^{[j]})=G((h\cdot E)^{[j]})=G^\uparrow(h\cdot E)$. As $\rho_j(g)$ is an automorphism preserving normalized length, it commutes with $\boxplus$ (Lemma~\ref{rp:lem:inner}(6)); by \eqref{fr:eq:rho},
\[
 g\cdot V^G_d=\mathop{\boxplus}_{k<d}\rho_j(g)\cdot G^\uparrow(S_{e_k})=\mathop{\boxplus}_{k<d}G^\uparrow(S_{g(e_k)})=V_{\iota_2}(g,\{0,\dots,d-1\})=V_{\iota_2}(1,\{0,\dots,d-1\})=V^G_d
\]
by Lemma~\ref{l5:lem:G}(4). That lemma is stated in the setting of \S\ref{lc:sss:lift}, which includes a step datum; its proof uses that $G$ is good, of $(\mathfrak W',F)$ only (PC1)--(PC3), and from Lemma~\ref{l2:lem:basic}(2) only (F1), (F2) for $G^\uparrow$ and $G\preceq\mathfrak p$, whose proofs do not involve the step datum, so it applies here before a step datum is constructed.
\end{proof}

\begin{proposition}[Step data]\label{ls:prop:datum}
For every $j\in\N$ and every good assignment $G$ of length $j$ there is a step datum at $(D,\eta,l,G)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{ls:lem:inv}, Proposition~\ref{ls:inp:limit} applies to $V_d=V^G_d$ and gives a limit structure $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$ of $\mathfrak W'$ along $(V^G_d)_d$. By Proposition~\ref{ls:inp:points}, the points $F(d)$, $H(\varphi)$ of $\mathcal N$ defined there satisfy (a), (b) of Corollary~\ref{wf:cor:bundle}; by that corollary (with Proposition~\ref{wf:inp:exist}) there is a bundle $B$ over $\mathcal N$ with
\[
 B^1_F(d)=F(d)=\operatorname{low}\bigl((Y_G(\F_pd,d'))_{d'}\bigr)\quad(0\ne d\in V),\qquad B^1_H(\varphi)=H(\varphi)=\pi_*H_G(\varphi)\quad(\varphi\in\Phi_p),
\]
which are (O1) and (O2). So $(\mathfrak N,B)$ is a step datum at $(D,\eta,l,G)$.
\end{proof}

\subsection{The points of a step datum}\label{lu:sss:points}
We prove Proposition~\ref{ls:inp:points}: the points $F(d)=\operatorname{low}((Y_G(\F_pd,d'))_{d'})$ and $H(\varphi)=\pi_*H_G(\varphi)$ satisfy (a), (b) of Corollary~\ref{wf:cor:bundle}. We first prove that the pairing with $V^G_d$ is additive on the points $Y_G(N,d)$ (Lemma~\ref{lu:inp:add}), by the digit cones of \S\ref{l5:sss:cone}, and extend this to two levels (Lemma~\ref{lu:lem:add}).

We first collect identities in $\mathfrak W'$ at a level $d_0$: an opposite pair $(A_{d_0},C_{d_0})$ splitting all points $Y_G(N,d)$, and an expression of $H_G(\varphi)$ through it (Lemma~\ref{lu:lem:W}); then two rules for $\operatorname{low}$ on additive pairs (Lemma~\ref{lu:lem:low}); then the images in $\mathcal N$ (Lemma~\ref{lu:lem:N}); then the invariance of the joint data (Lemma~\ref{lu:lem:inv}), with Proposition~\ref{mp:inp:inv}; and finally (X2)--(X5).

\emph{Setting.} $j\in\N$, $G$ is a good assignment of length $j$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$ is a limit structure of $\mathfrak W'$ along $(V_d)_d$, $V_d=V^G_d$; $x_0=G^\uparrow$, $x_1=\mathcal EG$, $T_k=S_{e_k}$, $I(d)=I^{(q_j)}_{\iota_2}(d)=\{f^{(q_j)}_{2k}:k<d\}$, $\Delta^\flat=\Delta^\flat_{\eta,l}$, $m_G=j\,h(\eta)$, $\Lambda=\log p$, $\delta_w$ as in \eqref{l4:eq:defs}, and $Y^d_N=Y_G(N,d)$ for subspaces $N\subseteq V_{<d}$.

No step datum is fixed. The results of \S\S\ref{l4:sss:comp}--\ref{l9:sss:calc} cited below (Lemmas~\ref{l5:lem:G}, \ref{l7:lem:low}, \ref{l8:lem:ext}, \ref{l8:lem:mix}, \ref{l8:lem:Y}, \ref{l9:lem:tail}, Proposition~\ref{l4:prop:iso} and the proofs of Lemma~\ref{l9:lem:H} and of Lemmas~\ref{lt:lem:pos}, \ref{lt:lem:lower}(1) up to the use of the bundle) use of the step datum only the limit structure $\mathfrak N$, and of $G$ only (L1)--(L6); so they apply here.

In detail: Lemma~\ref{l7:lem:low} uses (N1), (N2), \eqref{l4:eq:pilip} and $\pi_*0=0$, which follows from Lemma~\ref{rp:lem:monotone} alone (proof of Lemma~\ref{l2:lem:basic}(1)); Lemmas~\ref{l5:lem:G}(1) and~\ref{l8:lem:ext}(1) use from Lemma~\ref{l2:lem:basic}(2) only $G\preceq\mathfrak p$ and (F1), (F2) for $G^\uparrow$, and Lemma~\ref{l8:lem:ext}(3) uses in addition $\|G(A)\|^2=j\,h(\eta)$ and \eqref{sa:eq:complement} for $G$ (proof of Lemma~\ref{sa:lem:ladder}); none of these proofs involves the step datum; Lemma~\ref{l8:lem:Y}(2) refers to Proposition~\ref{l7:prop:equiv} and its proof only for the reduction $\bar h$ of $h$ modulo $p$; the proofs of Lemmas~\ref{l8:lem:mix}, \ref{l8:lem:Y}, \ref{l9:lem:tail}, \ref{l9:lem:H} and of Proposition~\ref{l4:prop:iso} use only $G$, $(\mathfrak W',F)$ and the limit structure. For $d_0\in\N$ and $N\subseteq V_{<d_0}$ put
\[
 \kappa_{d_0}(N)=d_0\,m_G+\dim N\cdot\Lambda,\qquad A_{d_0}=Y^{d_0}_{V_{<d_0}}=\mathop{\boxplus}_{k<d_0}x_1(T_k),\qquad C_{d_0}=\Bigl(\mathop{\boxplus}_{k<d_0}\Delta^\flat(T_k)\Bigr)\boxplus\theta_{I(d_0)}
\]
($(1,[d_0])$ represents $(V_{<d_0},d_0)$, Lemma~\ref{l8:lem:Y}(1)). For a finite form $\varphi$ and $d_0\in\N$ with $\varphi(e_k)=0$ $(k\ge d_0)$ put $K^{d_0}_\varphi=\ker\varphi\cap V_{<d_0}$.

\begin{lemma}[Additivity of pairings with $V^G_d$]\label{lu:inp:add}
In the setting above, let $d\in\N$ and let $N,N'\subseteq V_{<d}$ be subspaces. Then $\delta_{V_d}(Y^d_N,Y^d_{N'})=0$, i.e.\ $\langle V_d,Y^d_N\boxplus Y^d_{N'}\rangle=\langle V_d,Y^d_N\rangle+\langle V_d,Y^d_{N'}\rangle$.
\end{lemma}

The proof compares $V_d$ with the digit cones $\mathcal K_d(g,\beta)$ of Definition~\ref{l5:def:cone}, which are stable under $\boxplus$ (Lemma~\ref{l5:lem:closed}) and on which the pairing with $V_d$ is bounded above (Proposition~\ref{l5:prop:upper}). Definition~\ref{l5:def:cone}, Lemmas~\ref{l5:lem:split}, \ref{l5:lem:lin}, \ref{l5:lem:explicit}, \ref{l5:lem:closed} and Proposition~\ref{l5:prop:upper} involve only $G$, $(\mathfrak W',F)$ and the points $V^G_d$, and no step datum; Lemma~\ref{l5:lem:G}(1) uses from Lemma~\ref{l2:lem:basic}(2) only (F1), (F2) for $G^\uparrow$ and $G\preceq\mathfrak p$, whose proofs there do not use the step datum.

\begin{proof}[Proof of Lemma~\ref{lu:inp:add}]
\emph{Common representatives.} As in the proof of Lemma~\ref{l8:lem:Y}(3) (a basis of $V_{<d}$ adapted to $N\cap N'$, $N$, $N'$, lifted to $g$), there are a $d$-block $g$ and $\sigma,\sigma'\subseteq[d]$ such that $(g,\sigma)$ represents $(N,d)$ and $(g,\sigma')$ represents $(N',d)$. Put $Z_k=S_{g(e_k)}$ $(k<d)$, $c_k=[k\in\sigma]$, $c'_k=[k\in\sigma']$. By Lemma~\ref{l8:lem:Y}(1) and Lemma~\ref{l8:lem:mix}(1),
\[
 Y^d_N=\mathop{\boxplus}_{k<d}x_{c_k}(Z_k),\qquad Y^d_{N'}=\mathop{\boxplus}_{k<d}x_{c'_k}(Z_k),
\]
in any order of summation.

\emph{One summand.} Let $k<d$, $c\in\{0,1\}$, $a=g(e_k)$ and $u=x_c(S_a)$. We show $u\in\mathcal K_d(g,\mathbb 1_{\{k\}})$. Both $x_0$ and $x_1$ are equivariant with $x_c\preceq\mathfrak p$: for $x_0$ by Lemma~\ref{l5:lem:G}(1); for $x_1=\mathcal E_1G$ by Lemma~\ref{s4:lem:mono} with $c=1$ and $x=G$, whose hypotheses hold by (L1) and Lemma~\ref{l2:lem:basic}(2) (as in the proof of Lemma~\ref{l8:lem:ext}(1)).

As $g$ is a $d$-block, $a\in\sum_{i<d}R_je_i$, so $S_a$ is uniform and depends on $I(d)=I_{\iota_2}(d)$, and $u$, measurable with respect to $S_a$ by equivariance, is supported on $I(d)$; this gives (K1), as $I(d)$ contains no $f_{2l+1}$, and (K2) by Lemma~\ref{ex:inp:box}.

For (K3), $v=v_{\iota_1}(g,\mathbb 1_{\{k\}})=n_{\iota_1,g,k}=\mathfrak p(S_{\iota_1,a})$ (Definition~\ref{l5:def:cone}(1)). Let $\sigma_0$ be a shear for $d$. As $h\cdot E=E\circ h^{-1}$ is additive in $E$ and $a_i=0$ $(i\ge d)$,
\[
 \sigma_0\cdot S_a=\sum_{i<d}a_i(S_{2i}+S_{2i+1})=S_a+S_{\iota_1,a},\qquad \sigma_0\cdot S_{\iota_1,a}=S_{\iota_1,a}.
\]
The variables $S_a$ and $S_{\iota_1,a}=\rho^{\iota_1}(g)\cdot S_{\iota_1(k)}$ \eqref{l5:eq:rho} are uniform and depend on the disjoint sets $I_{\iota_2}(d)$, $I_{\iota_1}(d)$, so $(S_a,S_{\iota_1,a})$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)). By equivariance of $x_c$ and $\mathfrak p$ (Lemma~\ref{ex:lem:basic}(2)), Lemma~\ref{rp:lem:inner}(6) for $\sigma_0$ and $x_c\preceq\mathfrak p$ \eqref{iv:eq:Le},
\[
 \sigma_0\cdot(u\boxplus v)=x_c(S_a+S_{\iota_1,a})\boxplus\mathfrak p(S_{\iota_1,a})=x_c(S_a)\boxplus\mathfrak p(S_{\iota_1,a})=u\boxplus v .
\]

\emph{Sums.} By Lemma~\ref{l5:lem:closed}, applied along the iterated sums, and $\sum_{k<d}\mathbb 1_{\{k\}}=\mathbb 1_{[d]}$,
\[
 Y^d_N,\ Y^d_{N'}\in\mathcal K_d(g,\mathbb 1_{[d]}),\qquad Y^d_N\boxplus Y^d_{N'}\in\mathcal K_d(g,2\cdot\mathbb 1_{[d]}).
\]

\emph{Comparison.} By Proposition~\ref{l5:prop:upper} ($g$ a $d$-block, $\operatorname{supp}\mathbb 1_{[d]}=[d]$), $\langle V_d,Y^d_N\boxplus Y^d_{N'}\rangle\le2d\,m_G$. By Lemma~\ref{l8:lem:Y}(1),(3), $V_d=Y^d_0$ and $\langle V_d,Y^d_N\rangle=\langle V_d,Y^d_{N'}\rangle=d\,m_G$. With Lemma~\ref{rp:lem:inner}(3),
\[
 2d\,m_G=\langle V_d,Y^d_N\rangle+\langle V_d,Y^d_{N'}\rangle\le\langle V_d,Y^d_N\boxplus Y^d_{N'}\rangle\le2d\,m_G ,
\]
so $\delta_{V_d}(Y^d_N,Y^d_{N'})=0$.
\end{proof}

\begin{lemma}[Identities in $\mathfrak W'$]\label{lu:lem:W}
Let $1\le d_0\le d$ and $N,N'\subseteq V_{<d_0}$ be subspaces, $A=A_{d_0}$, $C=C_{d_0}$.
\begin{enumerate}
\item $Y^d_N=Y^{d_0}_N\boxplus R_d$ and $V_d=V_{d_0}\boxplus R_d$ with $R_d=\boxplus_{d_0\le k<d}x_0(T_k)$, which is centred and supported on $I(d)\smallsetminus I(d_0)$; $Y^{d_0}_N$ is centred and supported on $I(d_0)$. The sequence $(Y^{d'}_N)_{d'}$ is tight along $(V_{d'})_{d'}$.
\item $\langle Y^d_N,Y^{d_0}_{N'}\rangle=\kappa_{d_0}(N\cap N')$.
\item $A\boxplus C=0$; $Y^d_N$ is split by $(A,C)$, and $\langle Y^d_N,A\rangle=\kappa_{d_0}(N)$, $\langle Y^d_N,C\rangle=-\kappa_{d_0}(N)$.
\item $Y^{d_0}_N\boxplus Y^{d_0}_{N'}=Y^{d_0}_{N+N'}\boxplus Y^{d_0}_{N\cap N'}$.
\item For a finite form $\varphi$ with $\varphi(e_k)=0$ $(k\ge d_0)$, $H_G(\varphi)=Y^{d_0}_{K^{d_0}_\varphi}\boxplus C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $(g,\sigma)$ represent $(N,d_0)$ (Lemma~\ref{l8:lem:Y}(1)). As $g$ is a $d_0$-block, it is a $d$-block with $g(e_k)=e_k$ $(k\ge d_0)$, and $(g,\sigma)$ represents $(N,d)$; so $Y^d_N=X_c(Z)$ with $Z_k=S_{g(e_k)}$ $(k<d)$, $c_k=[k\in\sigma]$, and $Z_k=T_k$ for $k\ge d_0$.

By the order independence in Lemma~\ref{l8:lem:mix}(1) (Lemma~\ref{gm:lem:flat} with equal coefficient vectors, which allows any bracketing), $Y^d_N=X_{c|[d_0]}((Z_k)_{k<d_0})\boxplus R_d=Y^{d_0}_N\boxplus R_d$; for $N=0$ this is $V_d=V_{d_0}\boxplus R_d$.

By Lemma~\ref{l5:lem:G}(2) and Lemma~\ref{l8:lem:mix}(1), $R_d$ and $Y^{d_0}_N$ are centred and measurable with respect to $(T_k)_{d_0\le k<d}$, resp.\ $(Z_k)_{k<d_0}$, a function of $(T_k)_{k<d_0}$; hence they are supported on $I(d)\smallsetminus I(d_0)$, resp.\ $I(d_0)$. By Lemma~\ref{l9:lem:tail} for $(x,y)=(Y^{d_0}_N,V_{d_0})$ and $w=R_d$, for every $\varepsilon>0$ there is $A'$ with $T_{A'}(Y^d_N,V_d)\le\varepsilon$ for all $d\ge d_0$.

(2) By (1) and Corollary~\ref{id:cor:orth} ($R_d$ is centred, and $Y^{d_0}_N$, $Y^{d_0}_{N'}$, $Y^{d_0}_N\boxplus Y^{d_0}_{N'}$ are supported on $I(d_0)$), Lemma~\ref{id:lem:rect} for $(x,x',y,y')=(Y^{d_0}_N,Y^{d_0}_{N'},R_d,0)$ gives $\langle Y^d_N,Y^{d_0}_{N'}\rangle=\langle Y^{d_0}_N,Y^{d_0}_{N'}\rangle+\langle R_d,0\rangle$, and Lemma~\ref{l8:lem:Y}(3) gives the value.

(3) Put $I=I(d_0)$ and $D=\boxplus_{k<d_0}\Delta^\flat(T_k)$. As in Step~1 of the proof of Lemma~\ref{lt:lem:regroup} (now including $k=0$), the third identity of (PC3) for the centred pairs $(x_1(T_k),\Delta^\flat(T_k))$, \eqref{l8:eq:compl} and (PC2) give $A\boxplus D=\boxplus_{k<d_0}\mathfrak p(T_k)=\eta_I$.

The points $A$, $D$ are supported on $I$, hence split by $(\eta_I,\theta_I)$ (Lemma~\ref{ex:inp:box}); Lemma~\ref{gm:lem:assoc} for the opposite pair $(\theta_I,\eta_I)$ and Lemma~\ref{ex:lem:fpair}(1) give
\[
 A\boxplus C=A\boxplus(D\boxplus\theta_I)=(A\boxplus D)\boxplus\theta_I=\eta_I\boxplus\theta_I=0 .
\]
By (2) with $N'=V_{<d_0}$, $\langle Y^d_N,A\rangle=\kappa_{d_0}(N)$. As $C$ is supported on $I$ (Lemma~\ref{ex:lem:fpair}(1)), Lemma~\ref{id:lem:rect} for $(Y^{d_0}_N,C,R_d,0)$ gives $\langle Y^d_N,C\rangle=\langle Y^{d_0}_N,C\rangle$. $Y^{d_0}_N$ is supported on $I$, hence split by $(\theta_I,\eta_I)$; Lemma~\ref{l5:lem:split} for this pair gives $\langle Y^{d_0}_N,C\rangle=\langle Y^{d_0}_N,D\rangle-\langle Y^{d_0}_N,\eta_I\rangle$.

By Lemma~\ref{lt:lem:pos} for $x_{c_k}$ (Lemma~\ref{l8:lem:ext}(1),(2)) and Lemma~\ref{rp:lem:inner}(3), as in \eqref{lt:eq:Ypos}, $\langle Y^{d_0}_N,D\rangle\ge\sum_{k<d_0}\langle x_{c_k}(Z_k),D\rangle\ge0$; the computation of $\langle Y_m,\eta_I\rangle$ in the proof of Lemma~\ref{lt:lem:lower}(1), which uses of $(g,\sigma)$ only that it represents a pair $(N,m)$, gives $\langle Y^{d_0}_N,\eta_I\rangle=d_0m_G+|\sigma|\Lambda=\kappa_{d_0}(N)$.

Hence $\langle Y^d_N,A\rangle+\langle Y^d_N,C\rangle\ge0$; by Lemma~\ref{gm:lem:split}(2) for the opposite pair $(A,C)$ the sum is $\le0$, so it vanishes, $Y^d_N$ is split by $(A,C)$, and $\langle Y^d_N,C\rangle=-\kappa_{d_0}(N)$.

(4) Choose $(b_k)_{k<d_0}$, $\sigma,\sigma'\subseteq[d_0]$ and a $d_0$-block $g$ as in the proof of Lemma~\ref{l8:lem:Y}(3); then $(b_k)_{k\in\sigma\cup\sigma'}$ is a basis of $N+N'$, and by Lemma~\ref{l8:lem:Y}(1), with $Z_k=S_{g(e_k)}$, $Y^{d_0}_N=X_c(Z)$, $Y^{d_0}_{N'}=X_{c'}(Z)$, $Y^{d_0}_{N+N'}=X_{c\vee c'}(Z)$, $Y^{d_0}_{N\cap N'}=X_{c\wedge c'}(Z)$ ($c_k=[k\in\sigma]$, $c'_k=[k\in\sigma']$, componentwise maximum and minimum).

For a family $W=(W_k)_{k<r}$, $r\ge1$, jointly uniform modulo $q_j$, and $u,u'\in\{0,1\}^r$, we show by induction on $r$ that
\[
 X_u(W)\boxplus X_{u'}(W)=\boxplus_{k<r}\bigl(x_{u_k}(W_k)\boxplus x_{u'_k}(W_k)\bigr),
\]
the right side bracketed as $w_0\boxplus\bigl(\boxplus_{1\le k<r}w_k\bigr)$. For $r=1$ this is trivial. For $r\ge2$, $X_u(W)=x_{u_0}(W_0)\boxplus R_u$ and $X_{u'}(W)=x_{u'_0}(W_0)\boxplus R_{u'}$ (Lemma~\ref{l8:lem:mix}(1)), with $R_u=X_{(u_k)_{k\ge1}}((W_k)_{k\ge1})$, $R_{u'}$ likewise, measurable with respect to $(W_k)_{k\ge1}$, which is jointly uniform and independent of $W_0$.

The points $x_{u_0}(W_0)$, $x_{u'_0}(W_0)$ and their sum are centred (Lemma~\ref{l8:lem:ext}(3)); the third identity of (PC3) and the induction hypothesis for $(W_k)_{k\ge1}$ give
\[
 X_u(W)\boxplus X_{u'}(W)=\bigl(x_{u_0}(W_0)\boxplus x_{u'_0}(W_0)\bigr)\boxplus\bigl(R_u\boxplus R_{u'}\bigr)=\boxplus_{k<r}\bigl(x_{u_k}(W_k)\boxplus x_{u'_k}(W_k)\bigr).
\]
Apply this to $W=Z$, $r=d_0$. As $\{c_k,c'_k\}=\{(c\vee c')_k,(c\wedge c')_k\}$ and $\boxplus$ is commutative (Lemma~\ref{rp:lem:inner}(2)), the two sides of (4) are equal.

(5) In the proof of Lemma~\ref{l9:lem:H} replace $d=d_\varphi$ by $d_0$, with the same $i\in t$ and the same $m_a$; there $t=\{k:\varphi(e_k)\ne0\}\subseteq[d_0]$. The steps \emph{Start} and \emph{Removal} give $Y^{d_0}_{K^{d_0}_\varphi}\boxplus C=P([d_0])=P(t)$, and at $d_\varphi$ they give $H_G(\varphi)=P([d_\varphi])=P(t)$; the point $P(t)$ depends only on $t$, $i$ and $(m_a)$.
\end{proof}

\begin{lemma}[Additivity at two levels]\label{lu:lem:add}
Let $1\le d_0\le d$ and $N,N'\subseteq V_{<d_0}$ be subspaces. Then
\[
 \delta_{V_d}(Y^d_N,Y^d_{N'})=\delta_{V_d}(Y^d_N,Y^{d_0}_{N'})=\delta_{V_d}(Y^{d_0}_N,Y^{d_0}_{N'})=0.
\]
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{lu:inp:add} at level $d$. Write $Y=Y^{d_0}_N$, $Y'=Y^{d_0}_{N'}$, $V=V_{d_0}$ and $R=R_d$ (Lemma~\ref{lu:lem:W}(1)). The points $V$, $Y$, $Y'$ and their sums are supported on $I(d_0)$, and $R$, $0$, $R\boxplus R=2\cdot R$ (Lemma~\ref{rp:lem:inner}(2)) are centred and supported on $I(d)\smallsetminus I(d_0)$; by Corollary~\ref{id:cor:orth}, Lemma~\ref{id:lem:rect} applies to $(x,x',y,y')$ with $x,x'$ among these sums of $V,Y,Y'$ and $y,y'\in\{0,R\}$.

It gives $(Y\boxplus R)\boxplus Y'=(Y\boxplus Y')\boxplus R$ and, with $V_d=V\boxplus R$, $Y^d_N=Y\boxplus R$,
\[
 \begin{gathered}\langle V_d,Y^d_N\boxplus Y'\rangle=\langle V,Y\boxplus Y'\rangle+\|R\|^2,\qquad \langle V_d,Y^d_N\rangle=\langle V,Y\rangle+\|R\|^2,\\ \langle V_d,Y'\rangle=\langle V,Y'\rangle,\qquad \langle V_d,Y\boxplus Y'\rangle=\langle V,Y\boxplus Y'\rangle,\end{gathered}
\]
and $\langle V_d,Y\rangle=\langle V,Y\rangle$. Hence
\[
 \delta_{V_d}(Y^d_N,Y')=\delta_{V_d}(Y,Y')=\delta_{V}(Y,Y'),
\]
which vanishes by Lemma~\ref{lu:inp:add} at level $d_0$.
\end{proof}

By Lemma~\ref{lu:lem:W}(1), for a subspace $N\subseteq V$ of finite dimension the point
\[
 F_N=\operatorname{low}\bigl((Y^{d}_N)_{d}\bigr)
\]
is defined (the terms with $N\not\subseteq V_{<d}$ are irrelevant: by (N1), $\operatorname{low}x=\operatorname{low}y$ if $x_d=y_d$ for large $d$, as $\mathcal U$ contains the cofinite sets). So $F(d)=F_{\F_pd}$ and, by Lemma~\ref{l8:lem:Y}(1) and Lemma~\ref{l7:lem:low}(2), $F(0)=F_0=\operatorname{low}((V_d)_d)=0$.

\begin{lemma}[$\operatorname{low}$ on additive pairs]\label{lu:lem:low}
Let $x,y$ be sequences tight along $(V_d)_d$ and $u$ a point of $\mathfrak W'$.
\begin{enumerate}
\item If $\delta_{V_d}(x_d,y_d)=0$ for large $d$, then $\operatorname{dist}(\operatorname{low}x,\operatorname{low}y)=\lim_{\mathcal U}\operatorname{dist}(x_d,y_d)$.
\item If $\delta_{V_d}(x_d,u)=0$ for large $d$, then $\langle\operatorname{low}x,\pi_*u\rangle=\lim_{\mathcal U}\bigl(\langle x_d,u\rangle-\langle V_d,u\rangle\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{l4:lem:flat}(3) with $z=V_d$, $\operatorname{dist}(x_d\boxplus t\cdot V_d,y_d\boxplus t\cdot V_d)=\operatorname{dist}(x_d,y_d)$ for $t\ge0$, so $d_{V_d}(x_d,y_d)=\operatorname{dist}(x_d,y_d)$; apply (N1).

(2) Fix a large $d$ and write $x=x_d$, $V=V_d$. By Lemma~\ref{l4:lem:flat}(2), applied twice, $\delta_V(x,u)=0$ gives $\delta_u(V,x)=0$ and $\delta_x(u,V)=0$. By Lemma~\ref{l4:lem:flat}(1) with $w=x$, $\langle x,\alpha\cdot u\boxplus\beta\cdot V\rangle=\alpha\langle x,u\rangle+\beta\langle x,V\rangle$ $(\alpha,\beta\ge0)$.

By Lemma~\ref{l4:lem:plane}(1), $(u\boxplus V)\boxplus V=u\boxplus2\cdot V$, so $\delta_x(u\boxplus V,V)=(\langle x,u\rangle+2\langle x,V\rangle)-(\langle x,u\rangle+\langle x,V\rangle)-\langle x,V\rangle=0$, and Lemma~\ref{l4:lem:flat}(2) gives $\delta_V(x,u\boxplus V)=0$. As in (1), $d_V(x,u\boxplus V)=\operatorname{dist}(x,u\boxplus V)$. By Lemma~\ref{rp:lem:metric}(5), Lemma~\ref{rp:lem:inner}(3) and the linearity above,
\[
 \tfrac12\bigl(\operatorname{dist}(x,V)^2+\|u\|^2-\operatorname{dist}(x,u\boxplus V)^2\bigr)=\langle x,u\boxplus V\rangle-\langle x,V\rangle-\langle u,V\rangle=\langle x,u\rangle-\langle V,u\rangle .
\]
The sequence $(u\boxplus V_d)_d$ is tight (Lemma~\ref{l4:lem:tight}(2)) with $\operatorname{low}((u\boxplus V_d)_d)=\pi_*u$ (N2); (N1), Lemma~\ref{l7:lem:low}(2), $\|\pi_*u\|=\|u\|$ \eqref{l4:eq:pilip} and Lemma~\ref{rp:lem:metric}(5) give $\langle\operatorname{low}x,\pi_*u\rangle=\lim_{\mathcal U}$ of the left side.
\end{proof}

For $d_0\ge1$ and $N\subseteq V_{<d_0}$ put $a=\pi_*A_{d_0}$, $b=\pi_*C_{d_0}$, $P_N=\pi_*Y^{d_0}_N$ (all depending on $d_0$).

\begin{lemma}[Images in $\mathcal N$]\label{lu:lem:N}
Let $d_0\ge1$ and $N,N'\subseteq V_{<d_0}$ be subspaces.
\begin{enumerate}
\item $(a,b)$ is opposite, $\|a\|^2=\|b\|^2=\kappa_{d_0}(V_{<d_0})$; $F_N$ and $P_N$ are split by $(a,b)$, and
\[
 \langle F_N,a\rangle=-\langle F_N,b\rangle=\dim N\cdot\Lambda,\qquad \langle P_N,a\rangle=-\langle P_N,b\rangle=\kappa_{d_0}(N),\qquad \|F_N\|^2=\dim N\cdot\Lambda .
\]
\item $H(\varphi)=P_{K^{d_0}_\varphi}\boxplus b$ for every finite form $\varphi$ with $\varphi(e_k)=0$ $(k\ge d_0)$.
\item $\langle F_N,P_{N'}\rangle\ge\kappa_{d_0}(N\cap N')-d_0m_G$ and $\langle P_N,P_{N'}\rangle\ge\kappa_{d_0}(N\cap N')$.
\item The mean of $F_N$ is $0$.
\item $\langle F_N,F_{N'}\rangle=\dim(N\cap N')\Lambda$, and $F_N\boxplus F_{N'}=F_{N+N'}$ if $N\cap N'=0$;
\item if $N\cap N'=0$, then $\langle F_N,P_{N'}\rangle=0$;
\item $\pi_*(Y^{d_0}_N\boxplus Y^{d_0}_{N'})=P_N\boxplus P_{N'}$ and $P_N\boxplus P_{N'}=P_{N+N'}\boxplus P_{N\cap N'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $d\ge d_0$; write $A=A_{d_0}$, $C=C_{d_0}$. By Lemma~\ref{lu:lem:W}(3) for $N=0$ ($Y^d_0=V_d$), $\langle V_d,A\rangle=d_0m_G=-\langle V_d,C\rangle$, so $\delta_{V_d}(A,C)=\langle V_d,0\rangle-0=0$.

(1) By Proposition~\ref{l4:prop:iso}(1),(2), $a\boxplus b=\pi_*(A\boxplus C)=\pi_*0=0$ ($\|\pi_*0\|=0$ by \eqref{l4:eq:pilip}); $\|b\|=\|a\|=\|A\|$ (Lemma~\ref{gm:lem:split}(1), \eqref{l4:eq:pilip}) and $\|A\|^2=\kappa_{d_0}(V_{<d_0})$ (Lemma~\ref{l8:lem:Y}(3)).

By Lemma~\ref{lu:lem:W}(3), $\langle Y^d_N,A\rangle-\langle V_d,A\rangle=\dim N\cdot\Lambda$ and $\langle Y^d_N,C\rangle-\langle V_d,C\rangle=-\dim N\cdot\Lambda$; Lemma~\ref{l7:lem:low}(3) gives $\langle F_N,a\rangle\ge\dim N\cdot\Lambda$, $\langle F_N,b\rangle\ge-\dim N\cdot\Lambda$.

By Lemma~\ref{l7:lem:low}(4) and Lemma~\ref{lu:lem:W}(3), $\langle P_N,a\rangle\ge\kappa_{d_0}(N)$, $\langle P_N,b\rangle\ge-\kappa_{d_0}(N)$. By Lemma~\ref{gm:lem:split}(2) for $(a,b)$ both sums are $\le0$; so all four inequalities are equalities and $F_N$, $P_N$ are split. By Lemma~\ref{l7:lem:low}(2), Lemma~\ref{lu:lem:W}(1) and Lemma~\ref{l8:lem:Y}(3),
\[
 \|F_N\|^2=\lim_{\mathcal U}\operatorname{dist}(Y^d_N,V_d)^2=(d\,m_G+\dim N\cdot\Lambda)+d\,m_G-2d\,m_G.
\]

(2) By Lemma~\ref{lu:lem:W}(3), $V_d$ and $Y^{d_0}_K$ $(K=K^{d_0}_\varphi)$ are split by $(A,C)$, hence by $(C,A)$; Lemma~\ref{l5:lem:split} for the pair $(C,A)$ gives $\delta_{V_d}(Y^{d_0}_K,C)=0$. By the definition $H(\varphi)=\pi_*H_G(\varphi)$, Lemma~\ref{lu:lem:W}(5) and Proposition~\ref{l4:prop:iso}(1),(2), $H(\varphi)=\pi_*(Y^{d_0}_K\boxplus C)=P_K\boxplus b$.

(3) By Lemma~\ref{l7:lem:low}(3) and Lemma~\ref{lu:lem:W}(2), with $\langle V_d,Y^{d_0}_{N'}\rangle=\kappa_{d_0}(0)=d_0m_G$; and by Lemma~\ref{l7:lem:low}(4) and Lemma~\ref{l8:lem:Y}(3).

(4) For $s\in\R$ let $c_s$ be the point with steps $W$ on $(-\infty,s]$ and $0$ on $(s,\infty)$, in $\mathfrak W'$ or in $\mathcal N$; $c_s$ is invariant, $\nu_{z,c_s}=\operatorname{law}(z)\otimes\delta_s$, so $\langle z,c_s\rangle=s\bar z$ (proof of Lemma~\ref{id:lem:zero}).

As $\pi(W^1)=W^1_{\mathcal N}$ and $\pi$ maps the step $0$ of the point $0$ to the step $0$ ($\pi_*0=0$), $\pi_*c_s=c_s$. $Y^d_N$ and $V_d$ are centred (Lemma~\ref{lu:lem:W}(1)), so their means vanish (proof of Lemma~\ref{id:lem:zero}); Lemma~\ref{l7:lem:low}(3) with $u=c_s$, $r=0$ gives $s\,\overline{F_N}\ge0$ for $s=\pm1$.

(5) By Lemma~\ref{lu:inp:add} at level $d$, Lemma~\ref{lu:lem:low}(1) and Lemma~\ref{l8:lem:Y}(3), $\operatorname{dist}(F_N,F_{N'})^2=(\dim N+\dim N'-2\dim(N\cap N'))\Lambda$; with (1) and Lemma~\ref{rp:lem:metric}(5) this gives the pairing. Let
\[
 N\cap N'=0,\qquad X=F_N\boxplus F_{N'},\qquad Y=F_{N+N'}.
\]
By Lemma~\ref{rp:lem:inner}(3), $\|X\|^2=(\dim N+\dim N')\Lambda=\|Y\|^2$ and $\langle X,Y\rangle\ge\langle F_N,Y\rangle+\langle F_{N'},Y\rangle=(\dim N+\dim N')\Lambda$; so $\operatorname{dist}(X,Y)^2\le0$.

(6) By Lemma~\ref{lu:lem:add}, Lemma~\ref{lu:lem:low}(2) and Lemma~\ref{lu:lem:W}(2), $\langle F_N,P_{N'}\rangle=\kappa_{d_0}(0)-d_0m_G=0$.

(7) By Lemma~\ref{lu:lem:add} and Proposition~\ref{l4:prop:iso}(1),(2) for the pairs $(Y^{d_0}_N,Y^{d_0}_{N'})$ and $(Y^{d_0}_{N+N'},Y^{d_0}_{N\cap N'})$, and Lemma~\ref{lu:lem:W}(4).
\end{proof}

\begin{lemma}[Invariance of the joint data]\label{lu:lem:inv}
The joint data of $(x_\tau)_{\tau\in T}$, $T=V\sqcup\Phi_p$, $x_d=F(d)$, $x_\varphi=H(\varphi)$, are invariant under $G_p$ (Definition~\ref{mp:def:inv}).
\end{lemma}

\begin{proof}
Let $g\in G_p$, $\iota,\kappa$ finite, $t\in K^{\kappa\times\iota}$, $\tau\in T^\iota$, $\alpha\in\R^\iota$. Choose $d_0\ge1$ with $ge_k=g^{-1}e_k=e_k$ $(k\ge d_0)$, $\tau_i\in V_{<d_0}$ for $\tau_i\in V$, and $\tau_i(e_k)=0$ $(k\ge d_0)$ for $\tau_i\in\Phi_p$. Then $gV_{<d_0}=V_{<d_0}$, $g\tau_i\in V_{<d_0}$ resp.\ $(g\tau_i)(e_k)=\tau_i(g^{-1}e_k)=0$ $(k\ge d_0)$, and $K^{d_0}_{g\varphi}=g\,K^{d_0}_\varphi$.

For $\tau\in T$ with these properties put $u_\tau=F_{\F_p\tau}$ $(\tau\in V)$ and $u_\tau=P_{K^{d_0}_\tau}$ $(\tau\in\Phi_p)$; by Lemma~\ref{lu:lem:N}(2), $x_\tau=u_\tau$ $(\tau\in V)$ and $x_\tau=u_\tau\boxplus b$ $(\tau\in\Phi_p)$.

Lifting a basis (proof of Lemma~\ref{l8:lem:Y}) gives a $d_0$-block $h\in\Gamma_j$ with $\overline{h(e_k)}=ge_k$ $(k<d_0)$, so $\bar h=g$. Let $\psi=h\cdot$ on $\mathcal N$, an automorphism preserving normalized length. For $d\ge d_0$, $h$ is a $d$-block; by (N3) and Lemma~\ref{l8:lem:Y}(2), $\psi F_N=\operatorname{low}((h\cdot Y^d_N)_d)=F_{gN}$, and by \eqref{l6:eq:N3}, $\psi P_N=\pi_*(h\cdot Y^{d_0}_N)=P_{gN}$; in particular $\psi a=a$, and $\psi u_\tau=u_{g\tau}$.

By Lemma~\ref{lu:lem:N}(1), $(a,b)$ is opposite and the $u_\tau$ are split by it; by Lemma~\ref{gm:lem:split}(6) for $\psi$, $(a,\psi b)=(\psi a,\psi b)$ is opposite and $u_{g\tau}=\psi u_\tau$ is split by it. Let $\iota_1=\{i:\tau_i\in\Phi_p\}$, $\iota_0=\iota\smallsetminus\iota_1$ and $y_i=u_{g\tau_i}$.

Then $x_{g\tau_i}=y^b_i$, and, as $\psi$ commutes with $\boxplus$, $\psi x_{\tau_i}=y^{\psi b}_i$, in the notation of Proposition~\ref{mp:inp:inv}. As $\psi$ commutes with sums and images under matrices and preserves $\lambda$ (proof of the converse in Corollary~\ref{wf:cor:bundle}),
\[
 \lambda\Bigl(\sum_it_{\cdot i}(x_{\tau_i})_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}(y^{\psi b}_i)_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}(y^b_i)_{\ge\alpha_i}\Bigr)=\lambda\Bigl(\sum_it_{\cdot i}(x_{g\tau_i})_{\ge\alpha_i}\Bigr),
\]
the middle equality by Proposition~\ref{mp:inp:inv} for $(a,b,\psi b)$ and the points $y_i$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ls:inp:points}]
(a) $F(0)=0$ was shown above, and the invariance is Lemma~\ref{lu:lem:inv}. (b) Fix $d_0\ge2$ and use Lemma~\ref{lu:lem:N} at $d_0$; put $K_\varphi=K^{d_0}_\varphi$, $F_i=F(e_i)$, $H_i=H(e^*_i)$ $(i=0,1)$.

(X2) $\F_p(cd)=\F_pd$, so $F(cd)=F(d)$; $K_{c\varphi}=K_\varphi$, so $H(c\varphi)=H(\varphi)$ by Lemma~\ref{lu:lem:N}(2).

(X3) $\overline{F_0}=0$ by Lemma~\ref{lu:lem:N}(4). Let $i\in\{0,1\}$, $N=\F_pe_i$, $K=K_{e^*_i}$; $N\oplus K=V_{<d_0}$. By Lemma~\ref{lu:lem:N}(1), (6) and Lemma~\ref{gm:lem:split}(3), $F_N\boxplus P_K$ is split by $(a,b)$ with $\langle F_N\boxplus P_K,a\rangle=\Lambda+\kappa_{d_0}(K)=\kappa_{d_0}(V_{<d_0})=\|a\|^2$ and, by Lemma~\ref{rp:lem:inner}(3), $\|F_N\boxplus P_K\|^2=\Lambda+\kappa_{d_0}(K)+0$; so $\operatorname{dist}(F_N\boxplus P_K,a)^2=0$. By Lemma~\ref{gm:lem:assoc} for the pair $(b,a)$,
\[
 F_i\boxplus H_i=F_N\boxplus(P_K\boxplus b)=(F_N\boxplus P_K)\boxplus b=a\boxplus b=0 .
\]
(X4) By Lemma~\ref{lu:lem:N}(5), $\langle F_0,F_1\rangle=0$. Let $\{i,i'\}=\{0,1\}$. By Lemma~\ref{l5:lem:split} for $(b,a)$ and Lemma~\ref{lu:lem:N}(1),(3), $\langle F_i,H_{i'}\rangle=\langle F_i,P_{K_{e^*_{i'}}}\rangle+\langle F_i,b\rangle\ge(\kappa_{d_0}(\F_pe_i)-d_0m_G)-\Lambda=0$, and by (X3) and Lemma~\ref{gm:lem:split}(2), $\langle F_i,H_{i'}\rangle\le-\langle F_i,F_{i'}\rangle=0$.

With $P_i=P_{K_{e^*_i}}$, Lemma~\ref{l5:lem:split} for $(b,a)$ (the points $H_0$, $b$, $P_0$, $P_1$ are split), Lemma~\ref{lu:lem:N}(1),(3) and $\dim(K_{e^*_0}\cap K_{e^*_1})=d_0-2$,
\[
 \begin{aligned}\langle H_0,H_1\rangle&=\langle H_0,P_1\rangle+\langle H_0,b\rangle=\bigl(\langle P_1,P_0\rangle-\kappa_{d_0}(K_{e^*_1})\bigr)+\bigl(-\kappa_{d_0}(K_{e^*_0})+\|b\|^2\bigr)\\&\ge\bigl((d_0-2)-(d_0-1)-(d_0-1)+d_0\bigr)\Lambda=0,\end{aligned}
\]
and $\langle H_0,H_1\rangle\le-\langle H_0,F_1\rangle=0$ by (X3) at $i=1$. So the three pairings of (X4) vanish.

(X5) $\F_p(e_0+e_1)\cap\F_pe_1=0=\F_pe_0\cap\F_pe_1$ and both sums are $\operatorname{span}(e_0,e_1)$; by Lemma~\ref{lu:lem:N}(5),
\[
 F(e_0+e_1)\boxplus F(e_1)=F_{\operatorname{span}(e_0,e_1)}=F(e_0)\boxplus F(e_1).
\]
Let $\psi_0=e^*_0+e^*_1$ and $K_0,K_1,K_\psi$ the kernels of $e^*_0,e^*_1,\psi_0$ in $V_{<d_0}$; then $K_\psi+K_1=K_0+K_1=V_{<d_0}$ and $K_\psi\cap K_1=K_0\cap K_1$.

For points $Q,Q'$ split by $(a,b)$, Lemma~\ref{gm:lem:assoc} for $(b,a)$ (twice) and Lemma~\ref{rp:lem:inner}(2) give $(Q\boxplus b)\boxplus(Q'\boxplus b)=((Q\boxplus Q')\boxplus b)\boxplus b$. By Lemma~\ref{lu:lem:N}(2),(7),
\[
 H(\psi_0)\boxplus H_1=\bigl((P_{V_{<d_0}}\boxplus P_{K_0\cap K_1})\boxplus b\bigr)\boxplus b=H_0\boxplus H_1 .\qedhere
\]
\end{proof}


\subsection{Approximation of the weight \texorpdfstring{$\gamma_{\eta,l}$}{gammaeta,l}}\label{ls:sss:approx}
We prove a distance bound for lifts with a common coefficient (Lemma~\ref{ls:lem:dist}), the closedness of the sets of lifts under $L^2(m_p)$-convergence of the weights (Lemma~\ref{ls:lem:closed}), an integral bound for the projected companion weights (Lemma~\ref{ls:lem:int}), and deduce the existence of a lift with coefficient $1$ and weight $\gamma$ satisfying (St3) (Lemma~\ref{ls:lem:approx}). The approximation will be used to construct the steps in \S\ref{ls:sss:ladder}.

In Lemmas~\ref{ls:lem:dist}, \ref{ls:lem:closed} and~\ref{ls:lem:approx}, $j\in\N$, $G$ is a good assignment of length $j$, $\mathsf O=(\mathfrak N,B)$ is a step datum at $(D,\eta,l,G)$, and $\operatorname{Lift}(\varrho,\beta)$ is formed for $\mathsf O$. For a weight function $\beta$ put $\|\beta\|_2=(\int\beta^2\,dm_p)^{1/2}$, finite as $\beta$ is bounded on $[1,p)$ and $m_p([1,p))=\log p$.

\begin{lemma}[Distance of lifts]\label{ls:lem:dist}
Let $\varrho\ge0$, $x\in\operatorname{Lift}(\varrho,\beta)$, $x'\in\operatorname{Lift}(\varrho,\beta')$. Then for $L\in\mathfrak E^{(j+1)}_P$
\[
 \operatorname{dist}\bigl(x(L),x'(L)\bigr)^2\le\int(\beta-\beta')^2\,dm_p .
\]
\end{lemma}

\begin{proof}
Let
\[
 B=(\mathcal M_0,X,(X^{\beta''},m),\phi),\qquad E_0=S_{e_0}.
\]
By (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot E_0=L$; by (F1) and ($\Phi$5) of Proposition~\ref{rp:prop:points}, $\operatorname{dist}(x(L),x'(L))=\operatorname{dist}(u,u')$ with $u=x(E_0)$, $u'=x'(E_0)$. By Lemma~\ref{l6:lem:member}(1) ($g=1$, $i=0$), $u,u'\in\mathcal S_1$; by \eqref{l6:eq:iso}, \eqref{l4:eq:pilip} and Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(\pi_*u,\pi_*u')^2=\|\pi_*u\|^2+\|\pi_*u'\|^2-2\langle\pi_*u,\pi_*u'\rangle=\|u\|^2+\|u'\|^2-2\langle u,u'\rangle=\operatorname{dist}(u,u')^2 .
\]
By (F4) and ($\Phi$2), with $w=\varrho\cdot G'(e_0)$,
\[
 \operatorname{dist}(\pi_*u,\pi_*u')=\operatorname{dist}\bigl(w\boxplus B^\beta_F(e_0),\ w\boxplus B^{\beta'}_F(e_0)\bigr)\le\operatorname{dist}\bigl(B^\beta_F(e_0),B^{\beta'}_F(e_0)\bigr).
\]
$\phi_*$ preserves norms and pairings (Lemma~\ref{mp:lem:interp}(1)), hence distances; by Lemma~\ref{wf:lem:basic}(3) and $m=m_B=m_p$ (Proposition~\ref{pj:inp:datum}),
\[
 \operatorname{dist}\bigl(B^\beta_F(e_0),B^{\beta'}_F(e_0)\bigr)^2=\operatorname{dist}\bigl(X^\beta_F(e_0),X^{\beta'}_F(e_0)\bigr)^2=\int(\beta-\beta')^2\,dm_p .\qedhere
\]
\end{proof}

\begin{lemma}[Limits of lifts]\label{ls:lem:closed}
Let $\varrho\ge0$, $\beta_n$ $(n\in\N)$ and $\beta$ weight functions with $\|\beta_n-\beta\|_2\to0$, and $x_n\in\operatorname{Lift}(\varrho,\beta_n)$. Then $x(L)=\lim_nx_n(L)$ exists for every $L\in\mathfrak E^{(j+1)}_P$, and $x\in\operatorname{Lift}(\varrho,\beta)$.
\end{lemma}

\begin{proof}
\emph{Limit.} By Lemma~\ref{ls:lem:dist} and Minkowski's inequality, $\operatorname{dist}(x_n(L),x_m(L))\le\|\beta_n-\beta_m\|_2\le\|\beta_n-\beta\|_2+\|\beta_m-\beta\|_2$; so $(x_n(L))_n$ is a Cauchy sequence, and it converges as $\mathcal P(\mathfrak W')$ is complete (Lemma~\ref{rp:lem:densecomplete}(2)).

We check (F1)--(F5) for $x$; we use that $y\mapsto g\cdot y$ is an isometry ($\Phi$5), that $\boxplus$ is continuous by ($\Phi$2), that $|\langle a,w\rangle-\langle b,w\rangle|\le\operatorname{dist}(a,b)\|w\|$ (Lemma~\ref{qt:lem:pair}), and \eqref{l4:eq:pilip}.

(F1): $\beta$ is a weight function. For $g\in\mathcal G$, $g\cdot x(E)=\lim g\cdot x_n(E)=\lim x_n(g\cdot E)=x(g\cdot E)$; for an invariant point $y$, $\langle x(E),y\rangle=\lim\langle x_n(E),y\rangle\le0$.

(F2): for $(E,E')$ jointly uniform modulo $p^{j+1}$, $x_n(E+E')\boxplus\varrho\cdot\mathfrak p(E')=x_n(E)\boxplus\varrho\cdot\mathfrak p(E')$; let $n\to\infty$.

(F3): $\langle x(L),G^\uparrow(L)\rangle=\lim\langle x_n(L),G^\uparrow(L)\rangle=\varrho\,j\,h(\eta)$.

(F4): with $B=(\mathcal M_0,X,(X^{\beta''},m),\phi)$, as in the proof of Lemma~\ref{ls:lem:dist}, $\operatorname{dist}(B^{\beta_n}_F(e_0),B^\beta_F(e_0))=\|\beta_n-\beta\|_2\to0$. Hence, with $w=\varrho\cdot\pi_*G^\uparrow(S_{e_0})$,
\[
 \pi_*x(S_{e_0})=\lim_n\pi_*x_n(S_{e_0})=\lim_n\bigl(w\boxplus B^{\beta_n}_F(e_0)\bigr)=w\boxplus B^\beta_F(e_0).
\]
(F5): let $L\in\mathfrak E^{(j+1)}_P$, $\Xi=\Xi^{j+1}(L)$, and let $\beta_{n,i}$, $\beta_i$ $(i\le j)$ be the weights of (F5) for $(\varrho,\beta_n)$, $(\varrho,\beta)$. Then $\beta_{n,i}-\beta_i=c_i(\beta_n-\beta)$ with $c_0=1$ if $j=0$, and $c_0=1-\gamma$, $c_j=\gamma$, $c_i=0$ $(0<i<j)$ if $j\ge1$; in both cases $\sum_{i\le j}c_i^2=1$ ($\gamma^2=\gamma$). $D$ satisfies the conclusion of Proposition~\ref{ex:inp:dcone}(a) ($p\ge7$), so Lemma~\ref{ex:lem:digit}(3) and Lemma~\ref{rp:lem:metric}(5) give, for $\Delta_n=\Delta^{j+1}_{(\beta_{n,i})}(L)$, $\Delta=\Delta^{j+1}_{(\beta_i)}(L)$,
\[
 \operatorname{dist}(\Delta_n,\Delta)^2=\sum_{i\le j}\bigl(\kappa(\beta_{n,i},\beta_{n,i})+\kappa(\beta_i,\beta_i)-2\kappa(\beta_{n,i},\beta_i)\bigr)=\sum_{i\le j}\int c_i^2(\beta_n-\beta)^2\,dm_p=\|\beta_n-\beta\|_2^2 .
\]
For points $a,b,a',b'$ and $t\ge0$, ($\Phi$2) gives $\operatorname{dist}(a\boxplus t\cdot\Xi,b\boxplus t\cdot\Xi)\le\operatorname{dist}(a,a')+\operatorname{dist}(a'\boxplus t\cdot\Xi,b'\boxplus t\cdot\Xi)+\operatorname{dist}(b',b)$, so
\[
 d_\Xi(a,b)\le\operatorname{dist}(a,a')+d_\Xi(a',b')+\operatorname{dist}(b',b).
\]
With $a=x(L)$, $a'=x_n(L)$, $b=\Delta$, $b'=\Delta_n$ and $d_\Xi(x_n(L),\Delta_n)=0$ (F5 for $x_n$), $d_\Xi(x(L),\Delta)\le\operatorname{dist}(x(L),x_n(L))+\|\beta_n-\beta\|_2\to0$. So $x(L)\simeq_\Xi\Delta$.
\end{proof}

\begin{lemma}[Projected companion weights]\label{ls:lem:int}
For $\rho>0$,
\[
 \int\bigl(\min(l,\rho\tau)-l\gamma\bigr)^2\,dm_p\le\frac{l^2}{2\rho\,(1-\eta/4)}\le\frac{8}{15}\cdot\frac{l^2}\rho .
\]
\end{lemma}

\begin{proof}
Off $I$, $\tau=\gamma=0$ and the integrand vanishes. On $I$, by \eqref{ls:eq:kappa} and $\rho>0$,
\[
 \begin{aligned}
 \bigl(\min(l,\rho\tau)-l\bigr)^2&=\bigl((l-\rho\tau)^+\bigr)^2=\max\Bigl(\bigl((l-\rho(r_+-\mu))^+\bigr)^2,\bigl((l-2\rho(\mu-r_-))^+\bigr)^2\Bigr)\\
 &\le\bigl((l-\rho s)^+\bigr)^2+\bigl((l-2\rho s')^+\bigr)^2
 \end{aligned}
\]
with $s=r_+-\mu>0$, $s'=\mu-r_->0$. As $\mu^{-1}\le r_-^{-1}$ on $I\subseteq[1,p)$,
\[
\begin{aligned}
 \int\bigl(\min(l,\rho\tau)-l\gamma\bigr)^2dm_p&\le\frac1{r_-}\Bigl(\int_0^{l/\rho}(l-\rho s)^2ds+\int_0^{l/(2\rho)}(l-2\rho s)^2ds\Bigr)\\
 &=\frac1{r_-}\Bigl(\frac{l^3}{3\rho}+\frac{l^3}{6\rho}\Bigr)=\frac{l^2}{2\rho(1-\eta/4)} .
\end{aligned}
\]
As $0<\eta<\frac14$, $2(1-\eta/4)>\frac{15}8$.
\end{proof}

\begin{lemma}[The lift of weight $\gamma_{\eta,l}$]\label{ls:lem:approx}
Let $q\in\operatorname{Lift}(r_+,\tau)$. There is $\widehat G\in\operatorname{Lift}(1,\gamma)$ with
\[
 \operatorname{dist}\bigl((\mathcal K_l(\rho\cdot q))(E),\ l\cdot \widehat G(E)\bigr)^2\le\frac{l^2}\rho\qquad(\rho\ge1,\ E\in\mathfrak E^{(j+1)}_P).
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{pj:prop:proj}, $x_\rho=\mathcal K_l(\rho\cdot q)\in\operatorname{Lift}(l,\beta_\rho)$ with $\beta_\rho=\min(l,\rho\tau)$ for $\rho\ge1$; $l\gamma$ is a weight function, and $\|\beta_{n+1}-l\gamma\|_2^2\le l^2/(n+1)\to0$ by Lemma~\ref{ls:lem:int}. Lemma~\ref{ls:lem:closed} for $(x_{n+1})_{n\in\N}$ gives $q'\in\operatorname{Lift}(l,l\gamma)$.

Put $\widehat G=l^{-1}\cdot q'$; by Lemma~\ref{l2:lem:basic}(1) with $c=l^{-1}$, $\widehat G\in\operatorname{Lift}(1,\gamma)$, and $l\cdot \widehat G(E)=q'(E)$ by ($\Phi$1) ($(l\cdot(l^{-1}\cdot y))_{\ge a}=y_{\ge a}$). For $\rho\ge1$, Lemmas~\ref{ls:lem:dist} and~\ref{ls:lem:int} give
\[
 \operatorname{dist}\bigl(x_\rho(E),q'(E)\bigr)^2\le\|\beta_\rho-l\gamma\|_2^2\le\frac{l^2}\rho .\qedhere
\]
\end{proof}

\subsection{Pairing of lifts with partition points}\label{lt:sss:pair}
We prove that the pairing of a lift with the partition point is determined by its coefficient and its weight (Proposition~\ref{ls:inp:pair}). The proof compares, through the comparison map $\pi$ of the step datum, the partition point $\mathfrak p(S_{e_0})$ and its opposite factor point with the bundle point $B^\beta_F(e_0)$: a positivity estimate (Lemma~\ref{lt:lem:pos}), a regrouping of sums along the coordinates $S_{e_k}$ (Lemma~\ref{lt:lem:regroup}), the decompositions of the two points and their images (Lemmas~\ref{lt:lem:dec}, \ref{lt:lem:img}), and two lower bounds from the restricted generation of Corollary~\ref{l7:cor:half} (Lemma~\ref{lt:lem:lower}).

We work in the setting of \S\ref{lc:sss:lift} with the notation of \S\S\ref{l5:sss:cone}--\ref{l8:sss:gram}: $\mathsf O=(\mathfrak N,B)$, $\mathfrak N=(\mathcal N,\mathcal U,\pi,\operatorname{low})$, $B=(\mathcal M_0,X,(X^\gamma,m),\phi)$, $m_G=j\,h(\eta)$, $V_d=V^G_d$, $x_0=G^\uparrow$, $x_1=\mathcal EG$, $\Delta^\flat=\Delta^\flat_{\eta,l}$, $q_j=p^{j+1}$, $I_2(m)=I^{(q_j)}_{\iota_2}(m)$, and $f_l=f^{(q_j)}_l$, so that $S_{e_k}=S^{(q_j)}_{2k}$ is a bijective function of $\omega_{f_{2k}}$ and $I_2(m)=\{f_{2k}:k<m\}$. Put
\[
 T_k=S_{e_k},\quad E_0=T_0,\quad n=\mathfrak p(E_0)=\eta_{\{f_0\}},\quad n'=\theta_{\{f_0\}},\quad v=\Delta^\flat(E_0)\boxplus n',\quad u_2=x_1(E_0)\boxplus n',
\]
\[
 G'_0=G'(e_0)=\pi_*x_0(E_0),\quad N'=n'_{1,0}=\operatorname{low}\bigl((W_d)_d\bigr),\quad W_d=\mathop{\boxplus}_{1\le k<d}x_0(T_k),
\]
\[
 z_\beta=B^\beta_F(e_0),\qquad w_1=B^1_H(e^*_0),
\]
for weight functions $\beta$ (\S\ref{l7:sss:gen}; $W_d=W^{1,0}_d$). By $\phi_*$ (Lemma~\ref{mp:lem:interp}(1)), (W3), (W1), (X3) and Lemma~\ref{gm:lem:split}(2),(6) ($X^\beta_F(e_0)$ is split by the opposite pair $(X^1_F(e_0),X^1_H(e^*_0))$),
\begin{equation}\label{lt:eq:bundle}
 \langle z_\beta,z_1\rangle=\int\beta\,dm_B,\qquad \langle z_\beta,w_1\rangle=-\langle z_\beta,z_1\rangle=-\int\beta\,dm_B .
\end{equation}

\begin{lemma}[Positivity]\label{lt:lem:pos}
Let $x$ be an equivariant centred assignment of length $j+1$ with $x\preceq x$, $L\in\mathfrak E^{(j+1)}_P$, and $u$ a point measurable with respect to a variable $Z$ depending on a finite set. Then $\langle x(L),u\rangle\ge0$.
\end{lemma}

\begin{proof}
Let $L$ and $Z$ depend on the finite set $I$, choose $f=f^{(q_j)}_k\notin I$ and a bijection $b$ from the values of $\omega_f$ onto $R_j$, and put $D=b(\omega_f)\in\mathfrak E^{(j+1)}_P$. Then $D$ is independent of $(L,Z)$, $(L,D)$ is jointly uniform, and $L+D$ is uniform and independent of $(L,Z)$: for every value $(a,c)$ of $(L,Z)$,
\[
 \Pr(L+D=a',(L,Z)=(a,c))=q_j^{-1}\Pr((L,Z)=(a,c)).
\]

The points $x(L+D)$, $x(D)$ are centred and measurable with respect to $L+D$, resp.\ $D$, and $x(L)$, $u$ are measurable with respect to $(L,Z)$. The second identity of (PC3) for the independent pairs $(L+D,Z)$, $(D,Z)$, $(D,(L,Z))$ and the points $(x(L+D),0,0,u)$, $(x(D),0,0,u)$, $(x(D),0,x(L),u)$ gives
\[
 \langle x(L+D),u\rangle=\langle x(D),u\rangle=0,\qquad \langle x(D)\boxplus x(L),u\rangle=\langle x(L),u\rangle .
\]
By $x\preceq x$ at $(L,D)$, $x(L+D)\boxplus x(D)=x(L)\boxplus x(D)$; by Lemma~\ref{rp:lem:inner}(2),(3),
\[
 \langle x(L),u\rangle=\langle x(L+D)\boxplus x(D),u\rangle\ge\langle x(L+D),u\rangle+\langle x(D),u\rangle=0 .\qedhere
\]
\end{proof}

Lemma~\ref{lt:lem:pos} applies to $x=x_c$ $(c\in\{0,1\})$ by Lemma~\ref{l8:lem:ext}(1),(2). Hence, for $d,m\in\N$ with $0\ne d\in V_{<m}$, a pair $(g,\sigma)$ representing $(\F_pd,m)$, $Y_m=Y_G(\F_pd,m)=\boxplus_{\alpha<m}x_{c_\alpha}(S_{g(e_\alpha)})$ $(c_\alpha=[\alpha\in\sigma])$ (Lemma~\ref{l8:lem:Y}(1)) and $u$ measurable with respect to a variable depending on a finite set, Lemma~\ref{rp:lem:inner}(3) gives
\begin{equation}\label{lt:eq:Ypos}
 \langle Y_m,u\rangle\ge\sum_{\alpha<m}\langle x_{c_\alpha}(S_{g(e_\alpha)}),u\rangle\ge0 .
\end{equation}

\begin{lemma}[Regrouping]\label{lt:lem:regroup}
Let $m\ge1$, $I=I_2(m)$, $J=I\smallsetminus\{f_0\}$, $A=\boxplus_{1\le k<m}x_1(T_k)$, $B'=\boxplus_{1\le k<m}\Delta^\flat(T_k)$, and $y,z$ points supported on $\{f_0\}$. Then $A$, $B'$ do not depend on the order of summation, and
\[
 \bigl((y\boxplus A)\boxplus(z\boxplus B')\bigr)\boxplus\theta_I=(y\boxplus z)\boxplus n' .
\]
\end{lemma}

\begin{proof}
If $m=1$, then $A=B'=0$, $I=\{f_0\}$, and the assertion is $(y\boxplus z)\boxplus n'=(y\boxplus z)\boxplus n'$ (Lemma~\ref{rp:lem:inner}(2)). Let $m\ge2$. The variables $T_k$ $(1\le k<m)$ depend on the distinct factors $f_{2k}$, so they are jointly independent; $x_1(T_k)$, $\Delta^\flat(T_k)$ are centred and measurable with respect to $T_k$, and $x_1(T_k)\boxplus\Delta^\flat(T_k)=\mathfrak p(T_k)$ is centred \eqref{l8:eq:compl}, (PC1).

As in the proof of Lemma~\ref{l5:lem:G}(2), $A$ and $B'$ do not depend on the order and are centred; they are supported on $J$.

\emph{Step 1: $A\boxplus B'=\eta_J$.} As in the proof of Lemma~\ref{l5:lem:G}(5), the third identity of (PC3), applied successively to $(T_k,(T_{k'})_{k<k'<m})$ and the centred pairs $(x_1(T_k),\Delta^\flat(T_k))$, gives $A\boxplus B'=\boxplus_{1\le k<m}\mathfrak p(T_k)$, and by (PC2) this is $\mathfrak p((T_k)_{1\le k<m})=\eta_J$, as $(T_k)_{1\le k<m}$ is a bijective function of $\omega_J$.

\emph{Step 2.} By Corollary~\ref{id:cor:orth}, $\langle c,w\rangle=0$ for $c\in\{A,B',\eta_J\}$ (centred, supported on $J$) and $w\in\{y,z,y\boxplus z\}$ (supported on $\{f_0\}$). Lemma~\ref{id:lem:rect} for $(x,x',y,y')=(y,z,A,B')$ and Step~1 give $(y\boxplus A)\boxplus(z\boxplus B')=(y\boxplus z)\boxplus\eta_J$.

\emph{Step 3.} Put $w=y\boxplus z$. By Lemma~\ref{ex:lem:fpair}(1),(2),(3), $(\eta_J,\theta_J)$ is opposite, $\theta_I=n'\boxplus\theta_J$, and $w$, $n'$ are split by $(\eta_J,\theta_J)$, hence so are $w\boxplus\eta_J$ and $n'\boxplus w$ (Lemma~\ref{gm:lem:split}(3)).

Lemma~\ref{gm:lem:assoc} for the pair $(\theta_J,\eta_J)$ with $(u,P)=(w\boxplus\eta_J,n')$, then for the pair $(\eta_J,\theta_J)$ with $(u,P)=(n',w)$, Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{gm:lem:split}(4) give
\[
 (w\boxplus\eta_J)\boxplus\theta_I=\bigl((w\boxplus\eta_J)\boxplus n'\bigr)\boxplus\theta_J=\bigl((n'\boxplus w)\boxplus\eta_J\bigr)\boxplus\theta_J=n'\boxplus w .\qedhere
\]
\end{proof}

\begin{lemma}[Decompositions]\label{lt:lem:dec}
\begin{enumerate}
\item The points $x_0(E_0)$, $x_1(E_0)$, $\Delta^\flat(E_0)$, $n$, $n'$, $v$, $u_2$ are centred and supported on $\{f_0\}$, hence split by $(n,n')$, and $n\boxplus n'=0$. For $d\ge1$, $V_d$ is split by $(n,n')$, and $W_d$ is centred and supported on $I_2(d)\smallsetminus\{f_0\}$.
\item $x_1(E_0)\boxplus\Delta^\flat(E_0)=n$, $x_1(E_0)\boxplus v=0$, $v\boxplus u_2=n'$.
\item $H_G(e^*_0)=x_0(E_0)\boxplus v$.
\item For $m\ge1$, $u_2=\bigl(Y_G(V_{<m},m)\boxplus c_m\bigr)\boxplus\theta_{I_2(m)}$ with $c_m=\boxplus_{1\le k<m}\Delta^\flat(T_k)$.
\item For $d\ge1$: $\langle V_d,n\rangle=\langle V_d,x_0(E_0)\rangle=\langle V_d,x_1(E_0)\rangle=m_G$, $\langle V_d,\Delta^\flat(E_0)\rangle=\langle V_d,u_2\rangle=0$, $\langle V_d,n'\rangle=\langle V_d,v\rangle=-m_G$; $\langle x_0(E_0),n\rangle=m_G$, $\langle x_0(E_0),n'\rangle=\langle x_0(E_0),v\rangle=-m_G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $E_0$ depends on $\{f_0\}$ and $\Delta^\flat(E_0)$ is measurable with respect to $E_0^\flat$, hence with respect to $E_0$; so $x_0(E_0)$, $x_1(E_0)$, $\Delta^\flat(E_0)$, $n$ are measurable with respect to $E_0$, centred (Lemma~\ref{l8:lem:ext}(1), \S\ref{l8:sss:gram}, (PC1)) and supported on $\{f_0\}$; $n'$ is centred and supported on $\{f_0\}$, and $n\boxplus n'=0$ (Lemma~\ref{ex:lem:fpair}(1)).

By Lemma~\ref{ex:inp:box} these points are split by $(n,n')$, and so are $v$, $u_2$ (Lemma~\ref{gm:lem:split}(3)), which are supported on $\{f_0\}$. For an invariant point $w$ (supported on $\varnothing$, hence split by $(n,n')$), Lemma~\ref{l5:lem:split} for the opposite pair $(n',n)$ gives $\langle w,v\rangle=\langle w,\Delta^\flat(E_0)\rangle+\langle w,n'\rangle\le0$ and $\langle w,u_2\rangle=\langle w,x_1(E_0)\rangle+\langle w,n'\rangle\le0$; so $v,u_2$ are centred.

As $\rho_j(1)$ is the identity, $(n,n')=(n_{\iota_2,1,0},n'_{\iota_2,1,0})$, and $V_d\in\mathcal Q_{\iota_2,1}$ by Lemma~\ref{l5:lem:explicit}(1). $W_d$ is centred by Lemma~\ref{l5:lem:G}(2) for the jointly uniform family $(T_k)_{1\le k<d}$, and supported on $I_2(d)\smallsetminus\{f_0\}$.

(2) The first identity is \eqref{l8:eq:compl}. By (1) and Lemma~\ref{gm:lem:assoc} for the pair $(n',n)$ with $(u,P)=(x_1(E_0),\Delta^\flat(E_0))$ and with $(u,P)=(v,x_1(E_0))$, and Lemma~\ref{rp:lem:inner}(2),
\[
 x_1(E_0)\boxplus v=\bigl(x_1(E_0)\boxplus\Delta^\flat(E_0)\bigr)\boxplus n'=n\boxplus n'=0,\qquad v\boxplus u_2=\bigl(v\boxplus x_1(E_0)\bigr)\boxplus n'=0\boxplus n'=n' .
\]
(3) Let $D=d_{e^*_0}$; $D\ge1$ as $e^*_0(e_0)\ne0$. Then $\ker e^*_0\cap V_{<D}=\operatorname{span}\{\bar e_k:1\le k<D\}$ is represented by $(1,\{1,\dots,D-1\})$, so, with $A,B'$ of Lemma~\ref{lt:lem:regroup} for $m=D$, Lemma~\ref{l8:lem:Y}(1), Lemma~\ref{l8:lem:mix}(1) and the order independence of Lemma~\ref{lt:lem:regroup},
\[
 H_G(e^*_0)=\bigl(x_0(E_0)\boxplus A\bigr)\boxplus\bigl((\Delta^\flat(E_0)\boxplus B')\boxplus\theta_I\bigr),\qquad I=I_2(D).
\]
The points $x_0(E_0)\boxplus A$ and $\Delta^\flat(E_0)\boxplus B'$ are supported on $I$, hence split by $(\eta_I,\theta_I)$ (Lemma~\ref{ex:inp:box}); Lemma~\ref{gm:lem:assoc} for the pair $(\theta_I,\eta_I)$, Lemma~\ref{lt:lem:regroup} with $(y,z)=(x_0(E_0),\Delta^\flat(E_0))$, and Lemma~\ref{gm:lem:assoc} for $(n',n)$ with $(u,P)=(x_0(E_0),\Delta^\flat(E_0))$ give
\[
 H_G(e^*_0)=\bigl((x_0(E_0)\boxplus A)\boxplus(\Delta^\flat(E_0)\boxplus B')\bigr)\boxplus\theta_I=\bigl(x_0(E_0)\boxplus\Delta^\flat(E_0)\bigr)\boxplus n'=x_0(E_0)\boxplus v .
\]
(4) $(1,\{0,\dots,m-1\})$ represents $(V_{<m},m)$, so $Y_G(V_{<m},m)=x_1(E_0)\boxplus A$, and $c_m=B'=0\boxplus B'$; Lemma~\ref{lt:lem:regroup} with $(y,z)=(x_1(E_0),0)$ gives the assertion.

(5) $V_d=\boxplus_{k<d}x_0(T_k)$ is the sum of Lemma~\ref{l5:lem:G}(2) for $(T_k)_{k<d}$, so $\langle V_d,w\rangle=\langle x_0(E_0),w\rangle$ for $w$ measurable with respect to $E_0$; Lemma~\ref{l5:lem:G}(1), Lemma~\ref{l8:lem:ext}(3) and its proof give the values at $n$, $x_0(E_0)$, $x_1(E_0)$, $\Delta^\flat(E_0)$, and $\langle x_0(E_0),n\rangle=m_G$.

For $z\in\{V_d,x_0(E_0)\}$, which is split by $(n,n')$, Lemma~\ref{gm:lem:split}(2) gives $\langle z,n'\rangle=-\langle z,n\rangle=-m_G$, and Lemma~\ref{l5:lem:split} for the pair $(n',n)$ gives
\[
 \langle z,v\rangle=\langle z,\Delta^\flat(E_0)\rangle-m_G=-m_G,\qquad \langle V_d,u_2\rangle=\langle V_d,x_1(E_0)\rangle-m_G=0 .\qedhere
\]
\end{proof}

\begin{lemma}[Images under $\pi_*$]\label{lt:lem:img}
In the notation of \S\ref{lt:sss:pair},
\[
 \pi_*n=(G'_0\boxplus z_1)\boxplus\pi_*\Delta^\flat(E_0),\qquad \pi_*n\boxplus\pi_*n'=0,\qquad \pi_*n'=\pi_*v\boxplus\pi_*u_2,
\]
\[
 \langle G'_0,\pi_*n\rangle=m_G,\qquad \langle G'_0,\pi_*n'\rangle=\langle G'_0,\pi_*v\rangle=-m_G,\qquad w_1=G'_0\boxplus\pi_*v .
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{l4:prop:iso}(1),(2), for points $a,b$ of $\mathfrak W'$ with $\langle V_d,a\boxplus b\rangle=\langle V_d,a\rangle+\langle V_d,b\rangle$ for all large $d$,
\begin{equation}\label{lt:eq:add}
 \pi_*(a\boxplus b)=\pi_*a\boxplus\pi_*b,\qquad \langle\pi_*a,\pi_*b\rangle=\langle a,b\rangle .
\end{equation}
We check this condition with Lemma~\ref{lt:lem:dec}(5), $d\ge1$, for six pairs. $(x_1(E_0),\Delta^\flat(E_0))$: the sum is $n$, and $m_G=m_G+0$. $(n,n')$: the sum is $0$, and $0=m_G-m_G$. $(v,u_2)$: the sum is $n'$, and $-m_G=-m_G+0$. $(x_0(E_0),n')$: $V_d$ and $x_0(E_0)$ are split by $(n,n')$, so Lemma~\ref{l5:lem:split} for $(n',n)$ gives $\langle V_d,x_0(E_0)\boxplus n'\rangle=\langle V_d,x_0(E_0)\rangle+\langle V_d,n'\rangle$; for $(x_0(E_0),n)$, Lemma~\ref{l5:lem:split} for the pair $(n,n')$ gives $\langle V_d,x_0(E_0)\boxplus n\rangle=\langle V_d,x_0(E_0)\rangle+\langle V_d,n\rangle$. $(x_0(E_0),v)$: by Lemma~\ref{lt:lem:dec}(2), $(v,x_1(E_0))$ is opposite; by Lemma~\ref{lt:lem:dec}(5) and Lemma~\ref{l8:lem:ext}(3),
\[
 \langle V_d,x_1(E_0)\rangle+\langle V_d,v\rangle=0,\qquad \langle x_0(E_0),x_1(E_0)\rangle+\langle x_0(E_0),v\rangle=m_G-m_G=0,
\]
so $V_d$ and $x_0(E_0)$ are split by it (Lemma~\ref{gm:lem:split}(2)), and Lemma~\ref{l5:lem:split} gives $\langle V_d,x_0(E_0)\boxplus v\rangle=\langle V_d,x_0(E_0)\rangle+\langle V_d,v\rangle$.

Now \eqref{lt:eq:add} gives: $\pi_*n=\pi_*x_1(E_0)\boxplus\pi_*\Delta^\flat(E_0)$, and $\pi_*x_1(E_0)=G'_0\boxplus z_1$ by (F4) for $x_1\in\operatorname{Lift}(1,1)$ (Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic})) and $1\cdot y=y$; $\pi_*n\boxplus\pi_*n'=\pi_*0=0$; $\pi_*n'=\pi_*v\boxplus\pi_*u_2$; $\langle G'_0,\pi_*n\rangle=\langle x_0(E_0),n\rangle=m_G$, $\langle G'_0,\pi_*n'\rangle=\langle x_0(E_0),n'\rangle=-m_G$, $\langle G'_0,\pi_*v\rangle=\langle x_0(E_0),v\rangle=-m_G$; and, with (O2) and Lemma~\ref{lt:lem:dec}(3),
\[
 w_1=\pi_*H_G(e^*_0)=\pi_*(x_0(E_0)\boxplus v)=G'_0\boxplus\pi_*v.
\]
\end{proof}

\begin{lemma}[Two lower bounds]\label{lt:lem:lower}
\begin{enumerate}
\item $\langle\pi_*u,B^\gamma_F(d)\rangle\ge0$ for $u\in\{\Delta^\flat(E_0),u_2\}$, every weight function $\gamma$ and $0\ne d\in V$.
\item $\pi_*v=w_1\boxplus N'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We apply Corollary~\ref{l7:cor:half} to $y=\pi_*u$ and $i=1$. Let $0\ne d\in V$, and for $m$ with $d\in V_{<m}$ let $Y_m=Y_G(\F_pd,m)$ and $(g,\sigma)$ represent $(\F_pd,m)$, with $Z_\alpha=S_{g(e_\alpha)}$. By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}) and (O1), $(Y_m)_m$ is tight along $(V_m)_m$ and $B^1_F(d)=\operatorname{low}((Y_m)_m)$; by Lemma~\ref{lt:lem:dec}(5), $\langle V_m,u\rangle=0$.

We show $\langle Y_m,u\rangle\ge0$ for these $m$; then Lemma~\ref{l7:lem:low}(3) with $r=0$ gives $\langle B^1_F(d),\pi_*u\rangle\ge0$.

For $u=\Delta^\flat(E_0)$ this is \eqref{lt:eq:Ypos}. Let $u=u_2$, $I=I_2(m)$, $Y^{\rm f}=Y_G(V_{<m},m)$ and $c_m$ as in Lemma~\ref{lt:lem:dec}(4). $Y_m$ and $Y^{\rm f}\boxplus c_m$ are supported on $I$, hence split by $(\eta_I,\theta_I)$ (Lemma~\ref{ex:inp:box}). By Lemma~\ref{lt:lem:dec}(4), Lemma~\ref{l5:lem:split} for the pair $(\theta_I,\eta_I)$, Lemma~\ref{gm:lem:split}(2) and Lemma~\ref{rp:lem:inner}(3),
\[
 \langle Y_m,u_2\rangle=\langle Y_m,Y^{\rm f}\boxplus c_m\rangle-\langle Y_m,\eta_I\rangle\ge\langle Y_m,Y^{\rm f}\rangle+\langle Y_m,c_m\rangle-\langle Y_m,\eta_I\rangle .
\]
By Lemma~\ref{l8:lem:Y}(3), $\langle Y_m,Y^{\rm f}\rangle=m\,m_G+\log p$; by \eqref{lt:eq:Ypos} ($c_m$ is measurable with respect to $(T_k)_{k<m}$), $\langle Y_m,c_m\rangle\ge0$. As $g$ is an $m$-block, $Z=(Z_\alpha)_{\alpha<m}$ and $(T_k)_{k<m}$ are bijective functions of each other and of $\omega_I$, so $\eta_I=\mathfrak p(Z)=\boxplus_{\alpha<m}\mathfrak p(Z_\alpha)$ by (PC2), the $Z_\alpha$ being jointly uniform. For $L\in\mathfrak E^{(j+1)}_P$ and $c\in\{0,1\}$,
\[
 \langle x_c(L),\mathfrak p(L)\rangle=m_G+c\log p,\qquad x_c(L)\boxplus\mathfrak p(L)\text{ is centred}:
\]
for $c=0$ by Lemma~\ref{l5:lem:G}(1); for $c=1$ and $j\ge1$ by the second identity of (PC3) for the independent $U=\delta_0(L)$, $A=L^\flat$ and the points $(\mathfrak p(U),\mathfrak p(U),G(A),\mathfrak p(A))$, with $x_1(L)=\mathfrak p(U)\boxplus G(A)$, $\mathfrak p(L)=\mathfrak p(U)\boxplus\mathfrak p(A)$, \eqref{l8:eq:logp} and (L5) for $G$; for $c=1$, $j=0$ by $x_1(L)=\mathfrak p(L)$ and \eqref{l8:eq:logp}.

With $N$ of Lemma~\ref{ex:lem:boxY} for $Y=L$, an invariant $w$ and $x_c(L)$ are split by $(\mathfrak p(L),N)$, and Lemma~\ref{l5:lem:split} gives $\langle w,x_c(L)\boxplus\mathfrak p(L)\rangle=\langle w,x_c(L)\rangle+\langle w,\mathfrak p(L)\rangle\le0$. For a family $W=(W_\alpha)_{\alpha<r}$, $r\ge1$, jointly uniform modulo $q_j$, and $c\in\{0,1\}^r$, we show by induction on $r$
\[
 \Bigl\langle X_c(W),\boxplus_{\alpha<r}\mathfrak p(W_\alpha)\Bigr\rangle=\sum_{\alpha<r}\langle x_{c_\alpha}(W_\alpha),\mathfrak p(W_\alpha)\rangle .
\]
For $r=1$ both sides are $\langle x_{c_0}(W_0),\mathfrak p(W_0)\rangle$. For $r\ge2$ write $X_c(W)=x_{c_0}(W_0)\boxplus R$ (Lemma~\ref{l8:lem:mix}(1)) and $\boxplus_{\alpha<r}\mathfrak p(W_\alpha)=\mathfrak p(W_0)\boxplus R'$, where $R=X_{(c_\alpha)_{\alpha\ge1}}((W_\alpha)_{\alpha\ge1})$ and $R'=\boxplus_{1\le\alpha<r}\mathfrak p(W_\alpha)$ are measurable with respect to $(W_\alpha)_{\alpha\ge1}$, which is jointly uniform and independent of $W_0$ (Lemma~\ref{ex:lem:prob}(2)).

The points $x_{c_0}(W_0)$, $\mathfrak p(W_0)$ and $x_{c_0}(W_0)\boxplus\mathfrak p(W_0)$ are centred (Lemma~\ref{l8:lem:ext}(1), (PC1) and the display above), so the second identity of (PC3) and the induction hypothesis for $(W_\alpha)_{\alpha\ge1}$ give
\[
 \langle X_c(W),\mathfrak p(W_0)\boxplus R'\rangle=\langle x_{c_0}(W_0),\mathfrak p(W_0)\rangle+\langle R,R'\rangle=\sum_{\alpha<r}\langle x_{c_\alpha}(W_\alpha),\mathfrak p(W_\alpha)\rangle .
\]
For $W=Z$, $r=m$, with $Y_m=X_c(Z)$ and the display above,
\[
 \langle Y_m,\eta_I\rangle=\sum_{\alpha<m}\langle x_{c_\alpha}(Z_\alpha),\mathfrak p(Z_\alpha)\rangle=m\,m_G+|\sigma|\log p=m\,m_G+\log p .
\]
Hence $\langle Y_m,u_2\rangle\ge0$.

Let $\psi\in\Phi_p$ vanish below $1$. By (O2), Lemma~\ref{l7:lem:low}(4) and Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:equiv}) ($H_G(\psi)$ is supported on a finite set disjoint from $I_2(1)=\{f_0\}$), and by Corollary~\ref{id:cor:orth} ($u$ is centred and supported on $\{f_0\}$, Lemma~\ref{lt:lem:dec}(1)),
\[
 \langle\pi_*u,B^1_H(\psi)\rangle=\langle\pi_*u,\pi_*H_G(\psi)\rangle\ge\langle u,H_G(\psi)\rangle=0 .
\]
Corollary~\ref{l7:cor:half} gives (1).

(2) By Lemma~\ref{lt:lem:img}, $\langle\pi_*v,G'_0\rangle=-m_G$. The sequence $(W_d)_d$ is tight along $(V_d)_d$ and $N'=\operatorname{low}((W_d)_d)$ (Lemma~\ref{l7:lem:opp}(1)); by Corollary~\ref{id:cor:orth} and Lemma~\ref{lt:lem:dec}(1),(5), $\langle W_d,v\rangle-\langle V_d,v\rangle=0+m_G$, so Lemma~\ref{l7:lem:low}(3) gives $\langle\pi_*v,N'\rangle\ge m_G$.

As $(G'_0,N')$ is opposite (Lemma~\ref{l7:lem:opp}(2)), Lemma~\ref{gm:lem:split}(2) gives $\langle\pi_*v,G'_0\rangle+\langle\pi_*v,N'\rangle=0$, i.e.\ $\pi_*v$ is split by $(G'_0,N')$. By Lemma~\ref{gm:lem:split}(4), Lemma~\ref{rp:lem:inner}(2) and Lemma~\ref{lt:lem:img},
\[
 \pi_*v=(\pi_*v\boxplus G'_0)\boxplus N'=w_1\boxplus N' .\qedhere
\]
\end{proof}

\begin{proposition}[Pairing of lifts with partition points]\label{ls:inp:pair}
In the setting of \S\ref{lc:sss:lift}, let $\varrho\ge0$, $\beta:\R\to\R_{\ge0}$ and $x\in\operatorname{Lift}(\varrho,\beta)$. Then for $L\in\mathfrak E^{(j+1)}_P$
\[
 \langle\mathfrak p(L),x(L)\rangle=\varrho\,j\,h(\eta)+\int\beta\,dm_p .
\]
\end{proposition}

\begin{proof}
By (F1), $\beta$ is a weight function.

\emph{Step 1: $\langle z_\beta,\pi_*n\rangle=-\langle z_\beta,\pi_*n'\rangle=\int\beta\,dm_B$.} By the proof of Proposition~\ref{l7:prop:orth}(1) (Corollary~\ref{l7:cor:half} for $y\in\{G'_0,N'\}$), $\langle z_\beta,G'_0\rangle\ge0$ and $\langle z_\beta,N'\rangle\ge0$. By Lemmas~\ref{lt:lem:img}, \ref{lt:lem:lower}, Lemma~\ref{rp:lem:inner}(3) and \eqref{lt:eq:bundle},
\[
 \begin{aligned}
 \langle z_\beta,\pi_*n\rangle&\ge\langle z_\beta,G'_0\rangle+\langle z_\beta,z_1\rangle+\langle z_\beta,\pi_*\Delta^\flat(E_0)\rangle\ge\int\beta\,dm_B,\\
 \langle z_\beta,\pi_*n'\rangle&\ge\langle z_\beta,w_1\rangle+\langle z_\beta,N'\rangle+\langle z_\beta,\pi_*u_2\rangle\ge-\int\beta\,dm_B .
 \end{aligned}
\]
As $(\pi_*n,\pi_*n')$ is opposite (Lemma~\ref{lt:lem:img}), $\langle z_\beta,\pi_*n\rangle+\langle z_\beta,\pi_*n'\rangle\le0$ (Lemma~\ref{gm:lem:split}(2)). Hence both inequalities are equalities, and $z_\beta$ is split by $(\pi_*n,\pi_*n')$.

\emph{Step 2: the point $E_0$.} By Lemma~\ref{lt:lem:img}, $\langle G'_0,\pi_*n\rangle+\langle G'_0,\pi_*n'\rangle=0$, so $G'_0$ and $\varrho\cdot G'_0$ are split by $(\pi_*n,\pi_*n')$ (Lemma~\ref{gm:lem:split}(2),(3)). The point $x(E_0)$ is a $(1,\varrho\mathbb 1_{\{0\}})$-member, and $n=\mathfrak p(E_0)$ is a $(1,\mathbb 1_{\{0\}})$-member: Lemma~\ref{l6:lem:member}(1) applies to $x$ and to $\mathfrak p$ with $\varrho=1$, as $\mathfrak p$ is equivariant (Lemma~\ref{ex:lem:basic}(2)), $\mathfrak p\preceq\mathfrak p$ (for $(E,E')$ jointly uniform, $(E+E',E')$ and $(E,E')$ define the same partition, and (PC2) gives $\mathfrak p(E+E')\boxplus\mathfrak p(E')=\mathfrak p(E)\boxplus\mathfrak p(E')$), and $\langle\mathfrak p(L),G^\uparrow(L)\rangle=m_G$ (Lemma~\ref{l5:lem:G}(1)).

By \eqref{l6:eq:iso}, (F4), Lemma~\ref{gm:lem:split}(3), Lemma~\ref{rp:lem:inner}(1), Lemma~\ref{lt:lem:img} and Step~1,
\[
 \langle n,x(E_0)\rangle=\bigl\langle\pi_*n,\varrho\cdot G'_0\boxplus z_\beta\bigr\rangle=\varrho\langle\pi_*n,G'_0\rangle+\langle\pi_*n,z_\beta\rangle=\varrho\,m_G+\int\beta\,dm_B .
\]
By Proposition~\ref{pj:inp:datum}, $m_B=m_p$.

\emph{Step 3: general $L$.} By (H2) of Lemma~\ref{md:lem:hom} there is $\sigma\in\mathcal G$ with $\sigma\cdot E_0=L$; by (F1), Lemma~\ref{ex:lem:basic}(2) and as $\sigma$ preserves pairings, $\langle\mathfrak p(L),x(L)\rangle=\langle\sigma\cdot\mathfrak p(E_0),\sigma\cdot x(E_0)\rangle=\langle\mathfrak p(E_0),x(E_0)\rangle$.
\end{proof}

For $x=G^\uparrow$ ($\varrho=1$, $\beta=0$) Proposition~\ref{ls:inp:pair} is part of Lemma~\ref{l5:lem:G}(1). Proposition~\ref{pj:inp:datum} enters only in the last line of Step~2: without it the proof gives $\langle\mathfrak p(L),x(L)\rangle=\varrho\,j\,h(\eta)+\int\beta\,dm_B$.


\subsection{The next rung}\label{ls:sss:good}
We prove that $L_0=0$ is good (Lemma~\ref{ls:lem:base}), that lifts are invariant under units (Lemma~\ref{ls:lem:unit}), and that a lift with coefficient $1$ and weight $\gamma$ is good at the next level (Lemma~\ref{ls:lem:good}), with the pairing of lifts with partition points of Proposition~\ref{ls:inp:pair}.

\begin{lemma}[The first rung]\label{ls:lem:base}
The assignment $L_0=0$ of length $0$ is good.
\end{lemma}

\begin{proof}
Let $E\in\mathfrak E^{(0)}_P$ and $y$ invariant. (L1): $g\cdot0=0$ ($\Phi$5) and $\langle0,y\rangle=0$. (L2), (L3): both sides are equal ($0\boxplus0$ in (L3)). (L4): $\Xi^0(E)$ and $\Delta^0_\gamma(E)$ are empty sums, equal to $0$, and $0\simeq_00$. (L5): $\langle\mathfrak p(E),0\rangle=0=0\cdot h(\eta)$. (L6): $L_0^\uparrow=0$, and both sides of \eqref{iv:eq:Le} for $(0,\mathcal EL_0)$ are $0\boxplus(\mathcal EL_0)(E')$.
\end{proof}

\begin{lemma}[Units]\label{ls:lem:unit}
In the setting of \S\ref{lc:sss:lift}, let $\varrho\ge0$, $\beta:\R\to\R_{\ge0}$, $x\in\operatorname{Lift}(\varrho,\beta)$ and $u\in R_j^\times$. Then $x(uL)=x(L)$ for $L\in\mathfrak E^{(j+1)}_P$.
\end{lemma}

\begin{proof}
Let $h\in\Gamma_j$ with $h(e_0)=ue_0$, $h(e_k)=e_k$ $(k\ge1)$, $E_0=S_{e_0}$; then $S_{h(e_0)}=uE_0$, and $\bar u=u\bmod p\in\F_p^\times$.

\emph{Membership.} By Lemma~\ref{l6:lem:member}(1), $x(uE_0)$ is an $(h,\varrho\mathbb 1_{\{0\}})$-member and $x(E_0)$ a $(1,\varrho\mathbb 1_{\{0\}})$-member. The variables $S_{\iota_1,ue_0}=uS_{\iota_1(0)}$ and $S_{\iota_1(0)}$ are bijective functions of each other, so they define the same partition and $n_{\iota_1,h,0}=\mathfrak p(uS_{\iota_1(0)})=\mathfrak p(S_{\iota_1(0)})=n_{\iota_1,1,0}$; by Definition~\ref{l5:def:cone}(1), $v_{\iota_1}(h,\varrho\mathbb 1_{\{0\}})=\varrho\cdot n_{\iota_1,h,0}\boxplus0=v_{\iota_1}(1,\varrho\mathbb 1_{\{0\}})$ if $\varrho>0$, and both are empty sums if $\varrho=0$. By Lemma~\ref{l6:lem:member}(3), $x(uE_0)\in\mathcal S_1$.

\emph{Values.} By Lemma~\ref{l5:lem:G}(1), $G^\uparrow(uE_0)=G^\uparrow(E_0)$, so $G'(ue_0)=G'(e_0)$; by (X2) for the line-hyperplane system $X^\beta$ of $B=(\mathcal M_0,X,(X^{\beta''},m),\phi)$,
\[
 B^\beta_F(\bar ue_0)=\phi_*X^\beta_F(\bar ue_0)=B^\beta_F(e_0).
\]
Lemma~\ref{l6:lem:value} and (F4) give
\[
 \pi_*x(uE_0)=\varrho\cdot G'(ue_0)\boxplus B^\beta_F(\bar ue_0)=\varrho\cdot G'(e_0)\boxplus B^\beta_F(e_0)=\pi_*x(E_0),
\]
and \eqref{l6:eq:iso} gives $x(uE_0)=x(E_0)$. For $L\in\mathfrak E^{(j+1)}_P$ choose $\sigma\in\mathcal G$ with $\sigma\cdot E_0=L$ ((H2) of Lemma~\ref{md:lem:hom}); then $\sigma\cdot(uE_0)=uL$, and by (F1),
\[
 x(uL)=\sigma\cdot x(uE_0)=\sigma\cdot x(E_0)=x(L).
\]
\end{proof}

\begin{lemma}[Goodness of the next rung]\label{ls:lem:good}
In the setting of \S\ref{lc:sss:lift}, every $\widehat G\in\operatorname{Lift}(1,\gamma)$ is good (of length $j+1$).
\end{lemma}

\begin{proof}
(L1) is (F1). (L2) is Lemma~\ref{ls:lem:unit}. (L3): $\widehat G\preceq \widehat G$ by Lemma~\ref{l3:lem:order}(\ref{l3:lem:order:mono}) with $x=x'=\widehat G$.

(L4): the weights of (F5) for $(\varrho,\beta)=(1,\gamma)$ are, as $\gamma(1-\gamma)=0$ and $\gamma^2=\gamma$,
\[
 \gamma_i=\gamma\,[i<j]+\gamma(1-\gamma)\,[i=0]+\gamma\gamma\,[i=j]=\gamma\qquad(i\le j),
\]
so (F5) reads $\widehat G(L)\simeq_{\Xi^{j+1}(L)}\Delta^{j+1}_{\gamma}(L)$.

(L5): by Proposition~\ref{ls:inp:pair} and \eqref{ls:eq:kappa}, $\langle\mathfrak p(L),\widehat G(L)\rangle=j\,h(\eta)+\int\gamma\,dm_p=(j+1)\,h(\eta)$.

(L6): By Lemma~\ref{l2:lem:basic}(2) and Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic}), $G^\uparrow\in\operatorname{Lift}(1,0)$ and $\mathcal EG\in\operatorname{Lift}(1,1)$; as $0\le\gamma\le1$, Lemma~\ref{l3:lem:order}(\ref{l3:lem:order:mono}) gives
\[
 G^\uparrow\preceq \widehat G,\qquad \widehat G\preceq\mathcal EG ;
\]
by (F2) and Lemma~\ref{l2:lem:basic}(2), $\widehat G\preceq\mathfrak p$ and $G^\uparrow\preceq\mathfrak p$; $\widehat G$, $G^\uparrow$ are equivariant and centred by (F1). If $x\preceq y$ for assignments of length $i$, then $x^\uparrow\preceq y^\uparrow$: for $(E,E')$ jointly uniform modulo $p^{i+1}$, $(E^{[i]},E'^{[i]})$ is jointly uniform modulo $p^i$ and $(E+E')^{[i]}=E^{[i]}+E'^{[i]}$.

Hence, with $(\mathcal EG)^\uparrow=\mathcal E(G^\uparrow)$ (\S\ref{sc:sss:succ}, before Lemma~\ref{s4:lem:carry}),
\[
 \widehat G^\uparrow\preceq(\mathcal EG)^\uparrow=\mathcal E(G^\uparrow),\qquad \mathcal E(G^\uparrow)\preceq\mathcal E\widehat G,
\]
the second by Lemma~\ref{s4:lem:mono} ($c=1$, $x=G^\uparrow$, $x'=\widehat G$); the same lemma for $x=G^\uparrow$ and for $x=\widehat G$ shows that $\mathcal E(G^\uparrow)$ and $\mathcal E\widehat G$ are equivariant and centred; $\widehat G^\uparrow$ is equivariant. Lemma~\ref{sc:lem:comp} ($a=b=0$) gives $\widehat G^\uparrow\preceq\mathcal E\widehat G$.
\end{proof}

\subsection{Steps and ladders}\label{ls:sss:ladder}
We construct one step from a good assignment (Proposition~\ref{ls:prop:step}) and iterate it (Proposition~\ref{ls:prop:ladder}). We apply the resulting construction in \S\ref{gt:ss:gauss}.

\begin{proposition}[One step]\label{ls:prop:step}
For every $j\in\N$ and every good assignment $G$ of length $j$ there are assignments $G',q$ of length $j+1$ such that $G'$ is good and $(G,G',q)$ is a step at $(D,\eta,l)$ (Definition~\ref{fr:def:step}).
\end{proposition}

\begin{proof}
By Proposition~\ref{ls:prop:datum} there is a step datum $\mathsf O$ at $(D,\eta,l,G)$; we are in the setting of \S\ref{lc:sss:lift}. By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic}) and Lemma~\ref{l2:lem:basic}(1) with $c=l$,
\[
 x=l\cdot\mathcal EG\in\operatorname{Lift}(l,l)=\operatorname{Lift}(l,l\mathbb 1_\R).
\]

Proposition~\ref{sx:inp:sub} with $(\eta',l')=(\eta,l)$ and $S=\R$ gives $q\in\operatorname{Lift}(r_+,\mathbb 1_\R\tau)=\operatorname{Lift}(r_+,\tau)$; this is (St2). Lemma~\ref{ls:lem:approx} gives $\widehat G\in\operatorname{Lift}(1,\gamma)$ with (St3) for $G'=\widehat G$; $G'\in\operatorname{Lift}(1,\gamma)$ is (St1). So $(G,G',q)$ is a step at $(D,\eta,l)$ with the step datum $\mathsf O$, and $G'$ is good by Lemma~\ref{ls:lem:good}.
\end{proof}

\begin{proposition}[Ladders]\label{ls:prop:ladder}
Let $p\ge7$ be a prime, $(\mathfrak W',F)$ a dense filtered space with partition points over $\overline\F_p$, $D$ a digit filtration on it, and $\eta,l$ with $0<\eta<\frac14$, $2\le l$, $2l\le p$. Then there is a ladder on $D$ with width $\eta$ and parameter $l$. In particular Propositions~\ref{sa:inp:ladder} and~\ref{gt:inp:ladder} hold.
\end{proposition}

\begin{proof}
Let $\mathcal A_j$ be the set of good assignments of length $j$. By Proposition~\ref{ls:prop:step}, for every $j$ and $G\in\mathcal A_j$ we may choose $\Phi_j(G)\in\mathcal A_{j+1}$ and an assignment $Q_j(G)$ of length $j+1$ such that $(G,\Phi_j(G),Q_j(G))$ is a step at $(D,\eta,l)$. Put $L_0=0\in\mathcal A_0$ (Lemma~\ref{ls:lem:base}) and recursively
\[
 L_{j+1}=\Phi_j(L_j),\qquad q_j=Q_j(L_j)\qquad(j\in\N).
\]
Then $L_0=0$, $L_j\in\mathcal A_j$ gives (L1)--(L6) at every $i$, and $(L_i,L_{i+1},q_i)$ is a step at $(D,\eta,l)$, which is (L7). So $(L_i,q_i)_i$ is a ladder.

For Proposition~\ref{sa:inp:ladder}: let $l\in\Lambda$ and $P\in\mathcal P_J$; $(\mathfrak W'_P,F'_P)$ and $D_P$ are as in \S\ref{sa:sss:start} (from (IP1)), $p\ge7$ by Lemma~\ref{sa:lem:adm}(1), and $(\eta_1,l)$ satisfies $0<\eta_1<\frac14$, $2\le l$, $2l\le p$ by Lemma~\ref{sa:lem:adm}(2). The first part gives a ladder on $D_P$ with width $\eta_1$ and parameter $l$; these ladders form a two-width system for $l$ (Definition~\ref{sa:def:two}).

Proposition~\ref{gt:inp:ladder} is the first part for the interval pairs $(\eta,l)$ of \S\ref{gt:ss:gauss}, i.e.\ the pairs with \eqref{lc:eq:adm}.
\end{proof}

\subsection{Graded spaces along a point}\label{lx:sss:grade}
We construct, for a point $V$ of a filtered space $\mathcal M$ over $K$ and a finite set $\Gamma$ of cuts, the graded space $\operatorname{gr}_\Gamma\mathcal M$ of the chain of steps $V_{\ge a}$ $(a\in\Gamma)$ with its comparison map $R_\Gamma$ (Lemma~\ref{lx:lem:gr}), the shifts $T_c$ of its points (Lemma~\ref{lx:lem:shift}), increasing functions of a point (Lemma~\ref{lx:lem:fun}), and we prove $d_V(x,y)\le\operatorname{dist}(R_{\Gamma*}x,R_{\Gamma*}y)\le\operatorname{dist}^V_t(x,y)+2t\operatorname{dist}(V,V^\Gamma)$ (Proposition~\ref{lx:prop:one}). We use these graded spaces in \S\ref{lx:sss:limit}.

These are the one-point part of the proof of Proposition~\ref{ls:inp:limit} in \S\S\ref{lx:sss:limit}--\ref{ly:sss:interp}. We use Definitions~\ref{c0:def:lencat}, \ref{c0:def:filtered}, \ref{fr:def:comp}, the points, couplings and sums of \S\ref{rp:sss:points} and $\operatorname{dist}^\Xi_t$, $d_\Xi$ of Lemma~\ref{ex:inp:quot}.

\emph{Setting.} $\mathcal M=(W,\mathcal D,\operatorname{rel})$ is a filtered space over a field $K$ with lattice $\mathfrak L$, $V$ a point of $\mathcal M$, $\Gamma=\{a_1<\dots<a_r\}\subseteq\R$ with $r\ge1$, $a_0=-\infty$, $a_{r+1}=+\infty$, $I_k=[a_k,a_{k+1})\cap\R$ and
\[
 \begin{gathered}U_0=W,\qquad U_k=V_{\ge a_k}\ (1\le k\le r),\qquad U_{r+1}=0,\\ c_0=a_1-1,\quad c_k=a_k\ (1\le k\le r),\qquad f_\Gamma=\sum_{k\le r}c_k\mathbb 1_{I_k}.\end{gathered}
\]
So $U_0\supseteq U_1\supseteq\dots\supseteq U_{r+1}$, $c$ is increasing, $f_\Gamma$ is nondecreasing and right continuous, and $\{f_\Gamma\ge b\}=[a_{j(b)},\infty)\cap\R$ with $j(b)=\min\{j\le r:c_j\ge b\}$ ($j(b)=r+1$ if there is none). For finite $\iota$ write $U_k^\iota\in\mathcal D(\iota)$ for the $\iota$-th power; $tU_k^\iota\subseteq U_k^\kappa$ for $t\in K^{\kappa\times\iota}$ and $U_k^{\iota\sqcup\kappa}=U_k^\iota\times U_k^\kappa$.

\begin{definition}[Graded spaces]\label{lx:def:gr}
Let $W_{\operatorname{gr}}=\bigoplus_{k\le r}U_k/U_{k+1}$. For finite $\iota$ let $\mathcal D_{\operatorname{gr}}(\iota)$ be the set of subspaces $\bigoplus_{k\le r}A_k/U^\iota_{k+1}\subseteq W^\iota_{\operatorname{gr}}$ with $A_k\in\mathcal D(\iota)$, $U^\iota_{k+1}\subseteq A_k\subseteq U^\iota_k$; we write $A=(A_k)_k$ for it ($A_k$ is determined by $A$), and put $\operatorname{rel}_{\operatorname{gr}}(A,B)=\sum_{k\le r}\operatorname{rel}(A_k,B_k)$.

Let $\operatorname{gr}_\Gamma\mathcal M=(W_{\operatorname{gr}},\mathcal D_{\operatorname{gr}},\operatorname{rel}_{\operatorname{gr}})$ and, for $S\in\mathcal D(\iota)$,
\[
 R_\Gamma(S)=\bigl((S\cap U^\iota_k)+U^\iota_{k+1}\bigr)_{k\le r}\in\mathcal D_{\operatorname{gr}}(\iota).
\]
\end{definition}

\begin{lemma}[Graded spaces]\label{lx:lem:gr}
\begin{enumerate}
\item $\operatorname{gr}_\Gamma\mathcal M$ is a filtered space over $K$; for $A,B\in\mathcal D_{\operatorname{gr}}(\iota)$, $C\in\mathcal D_{\operatorname{gr}}(\kappa)$ and $t\in K^{\kappa\times\iota}$,
\[
 \begin{gathered}A\cap B=(A_k\cap B_k)_k,\quad A+B=(A_k+B_k)_k,\quad tA=(tA_k+U^\kappa_{k+1})_k,\\ t^{-1}C=(U^\iota_k\cap t^{-1}C_k)_k,\quad \lambda_{\operatorname{gr}}(A)=\sum_{k\le r}\bigl(\lambda(A_k)-\lambda(U^\iota_{k+1})\bigr).\end{gathered}
\]
\item $R=R_\Gamma$ is a comparison map $\mathcal M\to\operatorname{gr}_\Gamma\mathcal M$ (Definition~\ref{fr:def:comp}).
\item Let $\phi$ be an automorphism of $\mathcal M$ preserving normalized length with $\phi(U_k)=U_k$ $(k\le r)$. Then $\phi_{\operatorname{gr}}(A)=(\phi A_k)_k$ defines an automorphism of $\operatorname{gr}_\Gamma\mathcal M$ preserving normalized length, and $R\circ\phi=\phi_{\operatorname{gr}}\circ R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $U^\iota_k/U^\iota_{k+1}=(U_k/U_{k+1})^\iota$, the sets in $\mathcal D_{\operatorname{gr}}(\iota)$ are subspaces of $W^\iota_{\operatorname{gr}}$, and $A\mapsto(A_k)_k$ is injective. The intersection and sum are computed componentwise.

The image of $A_k/U^\iota_{k+1}$ under $t$ is $(tA_k+U^\kappa_{k+1})/U^\kappa_{k+1}$, and its preimage of $C_k/U^\kappa_{k+1}$ is $(U^\iota_k\cap t^{-1}C_k)/U^\iota_{k+1}$, as $tU^\iota_{k+1}\subseteq U^\kappa_{k+1}\subseteq C_k$; the components lie in $\mathcal D$ by (C1) and in the intervals $[U_{k+1},U_k]$.

With $0=(U^\iota_{k+1})_k$ this is (C1). (C2)--(C4) hold componentwise. (C5): by (C5) and (C3) in $\mathcal M$ and $A_k\subseteq U^\iota_k$,
\[
 \operatorname{rel}(tA_k+U^\kappa_{k+1}+C_k,C_k)=\operatorname{rel}(tA_k+C_k,C_k)=\operatorname{rel}(A_k,t^{-1}C_k)=\operatorname{rel}(A_k,U^\iota_k\cap t^{-1}C_k).
\]
(C6): let $(A^n)$ increase with $\sup_n\operatorname{rel}_{\operatorname{gr}}(A^n,A^0)<\infty$. For each $k$, (C6) in $\mathcal M$ gives $B_k$ with $\operatorname{rel}(A^n_k,B_k)=0$ and $\operatorname{rel}(B_k,A^n_k)\to0$; then $B'_k=B_k\cap U^\iota_k$ lies in $[U^\iota_{k+1},U^\iota_k]$, $\operatorname{rel}(A^n_k,B'_k)=\operatorname{rel}(A^n_k,B_k)=0$ by (C3), and $\operatorname{rel}(B'_k,A^n_k)\le\operatorname{rel}(B_k,A^n_k)$ (Lemma~\ref{md:lem:rules}(1)).

For decreasing $(A^n)$ use $B'_k=B_k+U^\iota_{k+1}\subseteq A^n_k$, with $\operatorname{rel}(A^n_k,B'_k)\le\operatorname{rel}(A^n_k,B_k)$. The formula for $\lambda_{\operatorname{gr}}(A)=\sum_k\operatorname{rel}(A_k,U^\iota_{k+1})$ is Lemma~\ref{c0:lem:lambda}(1); in particular $\lambda_{\operatorname{gr}}(W_{\operatorname{gr}})=\sum_k(\lambda(U_k)-\lambda(U_{k+1}))=1$, which gives (C7).

(2) $R$ is monotone. By modularity and $(S\cap U^\iota_k)\cap U^\iota_{k+1}=S\cap U^\iota_{k+1}$,
\[
 \lambda_{\operatorname{gr}}(RS)=\sum_{k\le r}\bigl(\lambda(S\cap U^\iota_k)-\lambda(S\cap U^\iota_{k+1})\bigr)=\lambda(S\cap W^\iota)-\lambda(S\cap0)=\lambda(S).
\]
$R(W^\iota)=(U^\iota_k)_k=W^\iota_{\operatorname{gr}}$, and $R(A\times B)=R(A)\times R(B)$ since $(A\times B)\cap U^{\iota\sqcup\kappa}_k=(A\cap U^\iota_k)\times(B\cap U^\kappa_k)$. For $A\in\mathcal D(\iota)$, $B\in\mathcal D(\kappa)$, as $tU^\iota_m\subseteq U^\kappa_m$,
\[
 t\bigl((A\cap U^\iota_k)+U^\iota_{k+1}\bigr)+U^\kappa_{k+1}\subseteq(tA\cap U^\kappa_k)+U^\kappa_{k+1},\qquad (t^{-1}B\cap U^\iota_k)+U^\iota_{k+1}\subseteq U^\iota_k\cap t^{-1}\bigl((B\cap U^\kappa_k)+U^\kappa_{k+1}\bigr),
\]
which are $tR(A)\subseteq R(tA)$ and $R(t^{-1}B)\subseteq t^{-1}R(B)$ by (1).

(3) $\phi$ commutes with $\cap$, $+$, matrices and preimages, so $\phi(U^\iota_k)=U^\iota_k$ ($U^\iota_k=\bigcap_ie_i^{-1}U_k$ with the coordinate covectors $e_i$) and $\phi$ maps $[U^\iota_{k+1},U^\iota_k]$ bijectively onto itself, preserving $\lambda$.

By (1), $\phi_{\operatorname{gr}}$ commutes with $0$, $W^\iota_{\operatorname{gr}}$, $\cap$, $+$, $t$, $t^{-1}$ and preserves $\lambda_{\operatorname{gr}}$; its inverse is $(\phi^{-1})_{\operatorname{gr}}$. Finally $\phi((S\cap U^\iota_k)+U^\iota_{k+1})=(\phi S\cap U^\iota_k)+U^\iota_{k+1}$.
\end{proof}

\emph{Points of $\operatorname{gr}_\Gamma\mathcal M$.} Let $y$ be a point of $\operatorname{gr}_\Gamma\mathcal M$; write $y_{\ge a}=(y^k_{\ge a})_k$. Greatest lower bounds of decreasing sequences in $\mathfrak L_{\operatorname{gr}}$ are computed componentwise: the componentwise greatest lower bound in $\mathfrak L$ (Lemma~\ref{c0:lem:lambda}(6)) lies in $[U_{k+1},U_k]$; likewise for joins.

For points $y,z$ and $k\le r$ put $m_k=\lambda(U_k)-\lambda(U_{k+1})$ and $F^k(a,b)=\lambda(y^k_{\ge-a}\cap z^k_{\ge-b})-\lambda(U_{k+1})$. On $[U_{k+1},U_k]$ the function $\lambda-\lambda(U_{k+1})$ is modular and strictly monotone, so the proof of Lemma~\ref{rp:lem:coupling} applies to $F^k$: there is a unique Borel measure $\nu^k_{y,z}$ on $\R^2$ of mass $m_k$ with
\begin{equation}\label{lx:eq:comp}
 \nu^k_{y,z}\bigl([a,\infty)\times[b,\infty)\bigr)=\lambda(y^k_{\ge a}\cap z^k_{\ge b})-\lambda(U_{k+1}),\qquad \nu_{y,z}=\sum_{k\le r}\nu^k_{y,z},
\end{equation}
the second identity by Lemma~\ref{lx:lem:gr}(1) and uniqueness in Lemma~\ref{rp:lem:coupling}. For $c'\in\R^{r+1}$ let $T_{c'}y$ have the steps $(T_{c'}y)_{\ge s}=(y^k_{\ge s+c'_k})_k$.

\begin{lemma}[Shifts]\label{lx:lem:shift}
Let $y,z$ be points of $\operatorname{gr}_\Gamma\mathcal M$, $c',c''\in\R^{r+1}$ and $x,x'$ points of $\mathcal M$.
\begin{enumerate}
\item $T_{c'}y$ is a point, $T_{c'}T_{c''}y=T_{c'+c''}y$, $T_0y=y$, and $\nu_{T_{c'}y,T_{c'}z}$ is the sum over $k$ of the images of $\nu^k_{y,z}$ under $(u,v)\mapsto(u-c'_k,v-c'_k)$; hence $\operatorname{dist}(T_{c'}y,T_{c'}z)=\operatorname{dist}(y,z)$.
\item $\nu^k_{R_*x,R_*x}$ is the image of the restriction of $\nu_{x,V}$ to $\R\times I_k$ under $(u,v)\mapsto(u,u)$. Hence $\operatorname{law}(T_cR_*x)$ is the image of $\nu_{x,V}$ under $(u,v)\mapsto u-f_\Gamma(v)$, and $\|T_cR_*x\|^2=\int(u-f_\Gamma(v))^2\,d\nu_{x,V}$.
\item If $\phi$ is as in Lemma~\ref{lx:lem:gr}(3), then $\phi_{\operatorname{gr}*}T_{c'}y=T_{c'}\phi_{\operatorname{gr}*}y$ and $\phi_{\operatorname{gr}*}R_*x=R_*\phi_*x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Each $s\mapsto y^k_{\ge s+c'_k}$ is decreasing and left continuous, so $T_{c'}y$ is decreasing and left continuous (componentwise lower bounds). By \eqref{lx:eq:comp} the quadrant values of the stated measure are $\sum_k(\lambda(y^k_{\ge a+c'_k}\cap z^k_{\ge b+c'_k})-\lambda(U_{k+1}))=\lambda_{\operatorname{gr}}((T_{c'}y)_{\ge a}\cap(T_{c'}z)_{\ge b})$.

For $z=y$ the marginal is $\sum_k$ (shifted marginals of $\nu^k_{y,y}$), a probability measure with finite second moment; so $\lambda_{\operatorname{gr}}((T_{c'}y)_{\ge a})\to1$ $(a\to-\infty)$ and $\to0$ $(a\to\infty)$, the join of the steps is $W_{\operatorname{gr}}$ and their meet is $0$ (strict monotonicity, Lemma~\ref{c0:lem:lambda}(6)), and $T_{c'}y$ is a point.

Uniqueness in Lemma~\ref{rp:lem:coupling} identifies the coupling, and $(u-v)^2$ is invariant under the diagonal shifts. Finally $((T_{c'}T_{c''}y)_{\ge s})^k=(T_{c''}y)^k_{\ge s+c'_k}=y^k_{\ge s+c'_k+c''_k}=((T_{c'+c''}y)_{\ge s})^k$ and $(T_0y)_{\ge s}=y_{\ge s}$.

(2) The $k$-th component of $R(x_{\ge a})$ is $(x_{\ge a}\cap U_k)+U_{k+1}$, and by modularity, $U_k=V_{\ge a_k}$ and \eqref{rp:eq:coupling},
\[
 \begin{aligned}\lambda\bigl((x_{\ge a}\cap x_{\ge b}\cap U_k)+U_{k+1}\bigr)-\lambda(U_{k+1})&=\lambda(x_{\ge\max(a,b)}\cap U_k)-\lambda(x_{\ge\max(a,b)}\cap U_{k+1})\\&=\nu_{x,V}\bigl(\{u\ge\max(a,b),\ v\in I_k\}\bigr).\end{aligned}
\]
By (1), $\operatorname{law}(T_cR_*x)=\sum_k$ (image of $\nu_{x,V}|_{\R\times I_k}$ under $u-c_k$), which is the image of $\nu_{x,V}$ under $u-f_\Gamma(v)$.

(3) $\phi_{\operatorname{gr}}$ acts componentwise; the second identity is Lemma~\ref{lx:lem:gr}(3) on steps.
\end{proof}

\begin{lemma}[Increasing functions of a point]\label{lx:lem:fun}
Let $h:\R\to\R$ be nondecreasing and right continuous with $|h(v)|\le C(1+|v|)$, put $\beta(b)=\inf\{v:h(v)\ge b\}\in[-\infty,\infty]$ and let $h(V)$ have the steps $h(V)_{\ge b}=V_{\ge\beta(b)}$ ($V_{\ge-\infty}=W$, $V_{\ge\infty}=0$).
\begin{enumerate}
\item $h(V)$ is a point; for every point $x$, $\nu_{x,h(V)}$ is the image of $\nu_{x,V}$ under $(u,v)\mapsto(u,h(v))$; for $h'$ of the same kind, $\nu_{h(V),h'(V)}$ is the image of $\operatorname{law}(V)$ under $v\mapsto(h(v),h'(v))$. For $t>0$ and $h=t\cdot\mathrm{id}$, $h(V)=t\cdot V$.
\item If $h$ is $L$-Lipschitz and $V'$ is a point, then $\operatorname{dist}(h(V),h(V'))\le L\operatorname{dist}(V,V')$.
\item If $h,g$ are nondecreasing and Lipschitz and $x$ is a point, then $x\boxplus(h+g)(V)=(x\boxplus h(V))\boxplus g(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) As $h$ is nondecreasing and right continuous, $\{h\ge b\}=[\beta(b),\infty)\cap\R$ (empty if $\beta(b)=\infty$). $\beta$ is nondecreasing; for $b_n\uparrow b$ let $\beta^*=\lim\beta(b_n)$: if $\beta^*$ is finite, $h(\beta^*)\ge b_n$ for all $n$, so $\beta(b)\le\beta^*$; if $\beta^*=-\infty$, $h\ge b_n$ everywhere for all $n$, so $\beta(b)=-\infty$.

Hence $\beta(b)=\lim_n\beta(b_n)$, and by left continuity of $V$ and $\bigwedge_aV_{\ge a}=0$, $h(V)_{\ge b}=\bigwedge_nh(V)_{\ge b_n}$. For $v_0\in\R$, $\beta(b)\le v_0$ if $b\le h(v_0)$ and $\beta(b)\ge v_0$ if $b>h(v_0)$; so $\lambda(h(V)_{\ge b})\ge\lambda(V_{\ge v_0})$ for $b\le h(v_0)$ and $\le\lambda(V_{\ge v_0})$ for $b>h(v_0)$, which tend to $1$, $0$ as $v_0\to\mp\infty$; so $h(V)$ is a filtration.

By \eqref{rp:eq:coupling},
\[
 \begin{gathered}
 \lambda(x_{\ge a}\wedge h(V)_{\ge b})=\nu_{x,V}(\{u\ge a,\ h(v)\ge b\}),\\
 \lambda(h(V)_{\ge a}\wedge h'(V)_{\ge b})=\lambda(V_{\ge\max(\beta(a),\beta'(b))})=\operatorname{law}(V)(\{h\ge a,h'\ge b\}).
 \end{gathered}
\]
The image measures have finite second moments by the growth bound, so $h(V)$ is a point and the couplings follow from uniqueness in Lemma~\ref{rp:lem:coupling}. For $h=t\cdot\mathrm{id}$, $\beta(b)=b/t$.

(2) As in (1),
\[
 \lambda(h(V)_{\ge a}\wedge h(V')_{\ge b})=\nu_{V,V'}(\{h(u)\ge a,\ h(v)\ge b\}),
\]
so $\nu_{h(V),h(V')}$ is the image of $\nu_{V,V'}$ under $h\times h$ and $\operatorname{dist}(h(V),h(V'))^2=\int(h(u)-h(v))^2\,d\nu_{V,V'}\le L^2\operatorname{dist}(V,V')^2$.

(3) Let first $x,V$ be step-finite, with the grid $\Gamma_0$, $F$, $f_1$, $f_2$ of the pair $(x,V)$ before Lemma~\ref{rp:lem:sum}. For a nondecreasing $h$, $\{j:h(\gamma_j)\ge b\}=\{j:\gamma_j\ge\beta(b)\}$, so by \eqref{rp:eq:levels} $h(V)_{\ge b}=F(\{h\circ f_2\ge b\})$, and $h(V)$ is step-finite. For nondecreasing $\phi_1,\phi_2:\Gamma_0\to\R$, Lemma~\ref{rp:lem:sum}(1) and $\bigvee_aF(D_a)=F(\bigcup_aD_a)$ give
\[
 \bigvee_aF(\{\phi_1\ge a\})\wedge F(\{\phi_2\ge s-a\})=F(\{\phi_1+\phi_2\ge s\})
\]
(a grid point $q$ lies in one of the sets of the union if and only if $\phi_1(q)+\phi_2(q)\ge s$; take $a=\phi_1(q)$). With $(\phi_1,\phi_2)=(f_1,h\circ f_2)$ and then $(f_1+h\circ f_2,g\circ f_2)$, and with $(f_1,(h+g)\circ f_2)$, both sides of (3) have the steps $F(\{f_1+(h+g)\circ f_2\ge s\})$; by Proposition~\ref{rp:prop:points}(1) the sums are $\boxplus$.

For general $x,V$ take step-finite $x_n\to x$, $V_n\to V$ (Lemma~\ref{rp:lem:densecomplete}(1)); by (2) and ($\Phi$2) both sides are limits of the corresponding sides for $(x_n,V_n)$.
\end{proof}

Put $V^\Gamma=f_\Gamma(V)$; its steps are $V^\Gamma_{\ge b}=U_{j(b)}$, it is step-finite, and by Lemma~\ref{lx:lem:fun}(1)
\begin{equation}\label{lx:eq:VG}
 \operatorname{dist}(V,V^\Gamma)^2=\int(v-f_\Gamma(v))^2\,d\operatorname{law}(V).
\end{equation}

\begin{proposition}[One point]\label{lx:prop:one}
In the setting above, let $x,y$ be points of $\mathcal M$ and $t\ge0$; write $R=R_\Gamma$.
\begin{enumerate}
\item $R_*(x\boxplus t\cdot V^\Gamma)=T_{-tc}R_*x$.
\item $d_V(x,y)\le\operatorname{dist}(R_*x,R_*y)\le\operatorname{dist}^V_t(x,y)+2t\operatorname{dist}(V,V^\Gamma)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $t>0$ and $x$ step-finite. The steps of $t\cdot V^\Gamma$ are $U_{j_t(b)}$, $j_t(b)=\min\{j:tc_j\ge b\}$; as in the derivation of \eqref{ex:eq:gradesum} (which uses only this form of the steps of $t\cdot\Xi_c$),
\[
 (x\boxplus t\cdot V^\Gamma)_{\ge s}=T:=\sum_{j\le r}X_j\cap U_j,\qquad X_j=x_{\ge s-tc_j},\quad X_0\subseteq\dots\subseteq X_r .
\]
As in the proof of Lemma~\ref{ex:lem:grade}(3), $(T\cap U_l)+U_{l+1}=(X_l\cap U_l)+U_{l+1}$ for $l\le r$, which is the $l$-th component of $R(x_{\ge s-tc_l})$, i.e.\ of $(T_{-tc}R_*x)_{\ge s}$. For $t=0$, (1) is $x\boxplus0=x$ and $T_0=\mathrm{id}$. For general $x$ take step-finite $x_n\to x$; both sides are $1$-Lipschitz in $x$ by Lemma~\ref{rp:lem:monotone}, ($\Phi$2) and Lemma~\ref{lx:lem:shift}(1).

(2) \emph{Upper bound.} By Lemma~\ref{lx:lem:shift}(1), (1), Lemma~\ref{rp:lem:monotone}, ($\Phi$2) and ($\Phi$1),
\[
 \begin{aligned}\operatorname{dist}(R_*x,R_*y)&=\operatorname{dist}\bigl(R_*(x\boxplus t\cdot V^\Gamma),R_*(y\boxplus t\cdot V^\Gamma)\bigr)\\&\le\operatorname{dist}(x\boxplus t\cdot V^\Gamma,y\boxplus t\cdot V^\Gamma)\le\operatorname{dist}^V_t(x,y)+2t\operatorname{dist}(V,V^\Gamma).\end{aligned}
\]

\emph{Lower bound for step-finite $x,y$.} Let $M>0$ with $x_{\ge a}=y_{\ge a}=W$ for $a\le-M$ and $=0$ for $a>M$; put $J=2M+1$, $\kappa=(0,1,\dots,r)$ and $f=J\sum_{k\le r}k\mathbb 1_{I_k}$, so $f(V)$ has the steps $U_{j'(b)}$, $j'(b)=\min\{j:Jj\ge b\}$, and (1) holds with $tc$ replaced by $J\kappa$, by the same proof: $R_*(x\boxplus f(V))=T_{-J\kappa}R_*x$.

By the formula for $T$ above, $(x\boxplus f(V))_{\ge s}=\sum_jx_{\ge s-Jj}\cap U_j$. Let $k=\min\{j\le r:s-Jj\le M\}$ ($k=r$ if there is none); for $j<k$, $x_{\ge s-Jj}=0$, and for $j>k$, $s-Jj\le M-J<-M$, so $x_{\ge s-Jj}=W$. Hence every step of $x\boxplus f(V)$, and likewise of $y\boxplus f(V)$, has the form
\[
 X=(A\cap U_k)+U_{k+1}\qquad(A\in\mathfrak L,\ k\le r).
\]
For $X$ of this form, the components of $R(X)$ are $U_{j+1}$ $(j<k)$, $X$ $(j=k)$, $U_j$ $(j>k)$. Let $Y=(B\cap U_m)+U_{m+1}$ with $k\le m$. If $k<m$, then $Y\subseteq U_{k+1}\subseteq X$ and $R(Y)\subseteq R(X)$, so $\lambda_{\operatorname{gr}}(RX\cap RY)=\lambda(Y)=\lambda(X\cap Y)$. If $k=m$, then $RX\cap RY=R(X\cap Y)$ componentwise, and $\lambda_{\operatorname{gr}}(R(X\cap Y))=\lambda(X\cap Y)$ by Lemma~\ref{lx:lem:gr}(2).

So the couplings of $(x\boxplus f(V),y\boxplus f(V))$ and of $(R_*(x\boxplus f(V)),R_*(y\boxplus f(V)))$ have the same quadrant values, and by Lemma~\ref{lx:lem:shift}(1)
\begin{equation}\label{lx:eq:exact}
 \operatorname{dist}(x\boxplus f(V),y\boxplus f(V))=\operatorname{dist}(T_{-J\kappa}R_*x,T_{-J\kappa}R_*y)=\operatorname{dist}(R_*x,R_*y).
\end{equation}
Let $0<\varepsilon<\min_{1\le k<r}(a_{k+1}-a_k)$ (any $\varepsilon>0$ if $r=1$), and let $h_\varepsilon$ equal $f$ outside $\bigcup_{1\le k\le r}[a_k-\varepsilon,a_k)$ and be linear on each $[a_k-\varepsilon,a_k]$ with values $J(k-1)$, $Jk$ at the ends. It is continuous, nondecreasing, bounded and $J/\varepsilon$-Lipschitz, and $|h_\varepsilon-f|\le J\mathbb 1_{E_\varepsilon}$, $E_\varepsilon=\bigcup_k[a_k-\varepsilon,a_k)$. By Lemma~\ref{lx:lem:fun}(1),
\[
 \operatorname{dist}(h_\varepsilon(V),f(V))^2=\int(h_\varepsilon-f)^2\,d\operatorname{law}(V)\le J^2\operatorname{law}(V)(E_\varepsilon)\xrightarrow[\varepsilon\to0]{}0 .
\]
For $t\ge J/\varepsilon$, $g=t\cdot\mathrm{id}-h_\varepsilon$ is nondecreasing and Lipschitz, and $t\cdot V=(h_\varepsilon+g)(V)$; by Lemma~\ref{lx:lem:fun}(3), ($\Phi$2) and \eqref{lx:eq:exact},
\[
 \begin{aligned}\operatorname{dist}^V_t(x,y)&=\operatorname{dist}\bigl((x\boxplus h_\varepsilon(V))\boxplus g(V),(y\boxplus h_\varepsilon(V))\boxplus g(V)\bigr)\\&\le\operatorname{dist}(x\boxplus f(V),y\boxplus f(V))+2\operatorname{dist}(h_\varepsilon(V),f(V)).\end{aligned}
\]
So $d_V(x,y)\le\operatorname{dist}(R_*x,R_*y)+2\operatorname{dist}(h_\varepsilon(V),f(V))$ (Lemma~\ref{ex:inp:quot}(1)); let $\varepsilon\to0$.

\emph{General $x,y$.} By Lemma~\ref{rp:lem:densecomplete}(1) choose step-finite points $x_k\to x$, $y_k\to y$, and put $\delta_k=\operatorname{dist}(x,x_k)+\operatorname{dist}(y,y_k)$. By Lemma~\ref{ex:inp:quot}(1), $|d_V(x,y)-d_V(x_k,y_k)|\le\delta_k$; by the triangle inequality and Lemma~\ref{rp:lem:monotone}, $\operatorname{dist}(R_*x_k,R_*y_k)\le\operatorname{dist}(R_*x,R_*y)+\operatorname{dist}(R_*x_k,R_*x)+\operatorname{dist}(R_*y_k,R_*y)\le\operatorname{dist}(R_*x,R_*y)+\delta_k$. With the step-finite case,
\[
\begin{aligned}
 &d_V(x,y)\le d_V(x_k,y_k)+\delta_k\le\operatorname{dist}(R_*x_k,R_*y_k)+\delta_k\\
 &\le\operatorname{dist}(R_*x,R_*y)+2\delta_k\longrightarrow\operatorname{dist}(R_*x,R_*y)\qquad(k\to\infty).
\end{aligned}
\]
\end{proof}

For $n\in\N$ let $\Gamma_0(n)=2^{-n}\Z\cap[-2^n,2^n]$ and let $\mathfrak F_n$ be the set of finite $\Gamma\supseteq\Gamma_0(n)$ such that consecutive elements of $\Gamma\cap(-\infty,2^n]$ differ by at most $2^{-n}$. Then $\mathfrak F_{n+1}\subseteq\mathfrak F_n$ ($\Gamma_0(n)\subseteq\Gamma_0(n+1)$, and consecutive elements of $\Gamma\cap(-\infty,2^n]$ are consecutive in $\Gamma\cap(-\infty,2^{n+1}]$), and for finite $\Gamma_1$ the set $\mathfrak F_n\cap\{\Gamma:\Gamma\supseteq\Gamma_1\}$ contains $\Gamma_0(n)\cup\Gamma_1\cup(2^{-n}\Z\cap[\min(\Gamma_1\cup\{0\}),2^n])$; so the sets $\mathfrak F_n$ and $\{\Gamma:\Gamma\supseteq\Gamma_1\}$ have the finite intersection property.

\begin{lemma}[Fine sets of cuts]\label{lx:lem:fine}
Let $V$ be a point and $\varepsilon>0$. There is $n_0$ with $\operatorname{dist}(V,V^\Gamma)\le\varepsilon$ for every $n\ge n_0$ and every $\Gamma\in\mathfrak F_n$.
\end{lemma}

\begin{proof}
Let $\Gamma\in\mathfrak F_n$, $A=2^n$, $\delta=2^{-n}$; so $\pm A\in\Gamma$ and $a_1=\min\Gamma\le-A\le-1$. Let $a_1\le v\le A$ and $a=f_\Gamma(v)=\max\{a'\in\Gamma:a'\le v\}$. If $a<A$, the successor $b$ of $a$ in $\Gamma$ satisfies $b\le A$ (as $A\in\Gamma$) and $b>v$, so $v-a<b-a\le\delta$; if $a=A$, then $v=a$. For $v>A$, $A\le f_\Gamma(v)\le v$, so $0\le v-f_\Gamma(v)\le|v|$.

For $v<a_1$, $f_\Gamma(v)=a_1-1<0$ and $|v|>A\ge1$; so $|v-f_\Gamma(v)|\le1\le|v|$ if $v\ge a_1-1$, and $|v-f_\Gamma(v)|=a_1-1-v\le|v|$ otherwise. Hence
\[
 (v-f_\Gamma(v))^2\le\delta^2+v^2\mathbb 1_{\{|v|\ge A\}},
\]
and by \eqref{lx:eq:VG}
\[
 \operatorname{dist}(V,V^\Gamma)^2\le4^{-n}+\int_{|v|\ge2^n}v^2\,d\operatorname{law}(V)\xrightarrow[n\to\infty]{}0 .\qedhere
\]
\end{proof}

\subsection{Ultraproducts and the limit structure}\label{lx:sss:limit}
We prove Proposition~\ref{ls:inp:limit}: we take ultraproducts of filtered spaces over $K$ (Lemma~\ref{lx:lem:ultra}, the version over $K$ of Lemma~\ref{md:lem:ultraZ}) and ultralimits of points (Lemma~\ref{lx:lem:upt}), iterate two ultrafilters (Lemma~\ref{lx:lem:iter}), and apply them to the graded spaces of \S\ref{lx:sss:grade} along the points $V_d$ and fine sets of cuts (Definition~\ref{lx:def:limit}).

The resulting tuple satisfies (N1)--(N3) of Definition~\ref{fr:def:limit} (Proposition~\ref{lx:prop:pre}); (N4) for it is proved in \S\ref{ly:sss:interp} (Proposition~\ref{lx:inp:interp}). For a family $(a_i)$ in a compact space and an ultrafilter $\mathcal U$, $\lim_{\mathcal U}a_i$ is its limit along $\mathcal U$.

\begin{lemma}[Ultraproducts over $K$]\label{lx:lem:ultra}
Let $(\mathcal M_i)_{i\in I}$ be filtered spaces over a field $K$, $\mathcal M_i=(W_i,\mathcal D_i,\operatorname{rel}_i)$, $\mathcal U$ an ultrafilter on $I$, and $s_0\supseteq s_1\supseteq\cdots$ sets in $\mathcal U$ with $\bigcap_ns_n=\varnothing$.
\begin{enumerate}
\item There are a filtered space $\mathcal N=(W_{\mathcal N},\mathcal D_{\mathcal N},\operatorname{rel}_{\mathcal N})$ over $K$ and surjective maps $\psi:\prod_i\mathcal D_i(\iota)\to\mathcal D_{\mathcal N}(\iota)$ commuting with $0$, $W^\iota$, $+$, $\cap$, images and preimages by matrices over $K$, with $\operatorname{rel}_{\mathcal N}(\psi A,\psi B)=\lim_{\mathcal U}\operatorname{rel}_i(A_i,B_i)$; $\psi A=\psi B$ if $A_i=B_i$ for all $i$ in a set in $\mathcal U$.
\item Let $\phi_i$ $(i\in s)$, $s\in\mathcal U$, be automorphisms of $\mathcal M_i$ preserving normalized length, and $\phi_i=\mathrm{id}$ $(i\notin s)$. Then $\phi_{\mathcal N}(\psi A)=\psi((\phi_iA_i)_i)$ is a well defined automorphism of $\mathcal N$ preserving normalized length; it depends only on the $\phi_i$ for $i$ in a set in $\mathcal U$, and $(\phi\phi')_{\mathcal N}=\phi_{\mathcal N}\phi'_{\mathcal N}$.
\item If $\pi_i:\mathcal M\to\mathcal M_i$ are comparison maps from a filtered space $\mathcal M$, then $\pi(S)=\psi((\pi_iS)_i)$ is a comparison map $\mathcal M\to\mathcal N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A filtered space satisfies (C1), (C2$'$), (C3)--(C5). The proof of Lemma~\ref{md:lem:ultraZ} uses of the ring only that $0$, $+$, $\cap$, images and preimages are computed coordinatewise in $\prod_iW_i$, and Lemmas~\ref{md:lem:rules} and~\ref{md:lem:strict}; Lemma~\ref{md:lem:rules} holds over $K$ with the same proof, Lemma~\ref{md:lem:strict} is stated for every commutative ring, and its hypotheses follow from (C2$'$) and Lemma~\ref{md:lem:pre}(2) (or Lemma~\ref{md:lem:rules}(2),(3) over $K$).

So that proof gives $\mathcal N$ satisfying (C1)--(C6) over $K$ with $\psi$ as stated; $W^\iota=t^{-1}0$ for the zero matrix $t$, and $\operatorname{rel}_{\mathcal N}(W_{\mathcal N},0)=\lim_{\mathcal U}\lambda_i(W_i)=1$ gives (C7) and $\lambda_{\mathcal N}(W_{\mathcal N})=1$. If $A_i=B_i$ on a set in $\mathcal U$, then
\[
 \operatorname{rel}_{\mathcal N}(\psi A,\psi B)=\operatorname{rel}_{\mathcal N}(\psi B,\psi A)=0,
\]
and (C2) gives $\psi A=\psi B$.

(2) As $\phi_i$ commutes with the operations and preserves $\lambda_i$, $\operatorname{rel}_i(\phi_iA_i,\phi_iB_i)=\operatorname{rel}_i(A_i,B_i)$; so $\psi A=\psi B$ implies $\psi(\phi A)=\psi(\phi B)$ by (C2), and $\phi_{\mathcal N}$ is well defined. It commutes with the operations, preserves $\lambda_{\mathcal N}$, and $(\phi^{-1})_{\mathcal N}$ is its inverse. The last assertions follow from the last assertion of (1).

(3) $\pi$ is monotone, $\lambda_{\mathcal N}(\pi S)=\lim_{\mathcal U}\lambda_i(\pi_iS)=\lambda(S)$ and $\pi(W^\iota)=W^\iota_{\mathcal N}$. As $A\times B=\operatorname{pr}_\iota^{-1}A\cap\operatorname{pr}_\kappa^{-1}B$ with the coordinate projections, $\psi$ commutes with $\times$, so $\pi(A\times B)=\pi A\times\pi B$. By monotonicity of $\psi$, the commutation of $\psi$ with images and preimages, and $t\pi_i(A)\subseteq\pi_i(tA)$, $\pi_i(t^{-1}B)\subseteq t^{-1}\pi_i(B)$,
\[
\begin{aligned}
 &t\pi(A)=\psi((t\pi_iA)_i)\subseteq\psi((\pi_i(tA))_i)=\pi(tA),\\
 &\pi(t^{-1}B)=\psi((\pi_i(t^{-1}B))_i)\subseteq\psi((t^{-1}\pi_iB)_i)=t^{-1}\pi(B).
\end{aligned}
\]
\end{proof}

In the situation of Lemma~\ref{lx:lem:ultra}, a family $(z_i)$ of points $z_i\in\mathcal P(\mathcal M_i)$, given for $i$ in a set in $\mathcal U$, is \emph{square integrable along $\mathcal U$} if for every $\varepsilon>0$ there are $A\ge0$ and $s\in\mathcal U$ with $\int_{|u|>A}u^2\,d\operatorname{law}(z_i)\le\varepsilon$ for $i\in s$. Then its \emph{ultralimit} $\lim_{\mathcal U}z_i$ is the family with the steps
\[
 \Bigl(\lim_{\mathcal U}z_i\Bigr)_{\ge a}=\bigwedge_{n\ge1}Z^0_{a-1/n},\qquad Z^0_b=\psi\bigl((z_{i,\ge b})_i\bigr)
\]
($z_{i,\ge b}=W_i$ for $i$ outside the domain), the greatest lower bound of a decreasing sequence (Lemma~\ref{c0:lem:lambda}(6)).

\begin{lemma}[Ultralimits of points]\label{lx:lem:upt}
In the situation of Lemma~\ref{lx:lem:ultra}, let $(z_i)$, $(w_i)$ be square integrable along $\mathcal U$, $Z=\lim_{\mathcal U}z_i$ and $Z'=\lim_{\mathcal U}w_i$.
\begin{enumerate}
\item $Z$ is a point of $\mathcal N$, and $\operatorname{dist}(Z,Z')=\lim_{\mathcal U}\operatorname{dist}(z_i,w_i)$.
\item If $(y_i)$ are points with $\lim_{\mathcal U}\operatorname{dist}(y_i,w_i)=0$, then $(y_i)$ is square integrable along $\mathcal U$ and $\lim_{\mathcal U}y_i=Z'$.
\item If $z_i=\pi_{i*}u$ for comparison maps $\pi_i:\mathcal M\to\mathcal M_i$ and a point $u$ of $\mathcal M$, then $Z=\pi_*u$ with $\pi$ as in Lemma~\ref{lx:lem:ultra}(3).
\item With $\phi_i$, $\phi_{\mathcal N}$ as in Lemma~\ref{lx:lem:ultra}(2), $(\phi_{i*}z_i)$ is square integrable along $\mathcal U$ and $\phi_{\mathcal N*}Z=\lim_{\mathcal U}\phi_{i*}z_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $A_0$, $s_*\in\mathcal U$ with $\int_{|u|>A_0}u^2\,d\operatorname{law}(z_i)\le1$ and the same for $w_i$ $(i\in s_*)$; so the couplings $\mu_i=\nu_{z_i,w_i}$ $(i\in s_*)$ lie in the set $\mathcal K$ of Borel probability measures $\mu$ on $\R^2$ with $\int(u^2+v^2)\,d\mu\le B=2A_0^2+2$. $\mathcal K$ is tight (Chebyshev) and closed for the weak topology ($\mu\mapsto\int\min(u^2+v^2,n)\,d\mu$ is continuous), hence compact and metrizable by Prokhorov's theorem; let $\mu=\lim_{\mathcal U}\mu_i\in\mathcal K$, so that $\int\varphi\,d\mu=\lim_{\mathcal U}\int\varphi\,d\mu_i$ for bounded continuous $\varphi$.

For a closed set $Q$ and continuous $0\le\varphi_m\le1$ decreasing to $\mathbb 1_Q$, $\lim_{\mathcal U}\mu_i(Q)\le\int\varphi_m\,d\mu\to\mu(Q)$; for an open set $G$, $\lim_{\mathcal U}\mu_i(G)\ge\mu(G)$. With $Q_{a,b}=[a,\infty)\times[b,\infty)$ and its interior $Q^\circ_{a,b}$, $G(a,b)=\lim_{\mathcal U}\mu_i(Q_{a,b})$ satisfies $\mu(Q^\circ_{a,b})\le G(a,b)\le\mu(Q_{a,b})$; as $Q^\circ_{a-1/n,b-1/n}\supseteq Q_{a,b}$ and $Q_{a-1/n,b-1/n}\downarrow Q_{a,b}$,
\[
 \lim_nG(a-\tfrac1n,b-\tfrac1n)=\mu(Q_{a,b}).
\]
On the other side, $Z^0$, $Z'^0$ are decreasing, greatest lower bounds of decreasing sequences commute with $\wedge$ (\S\ref{rp:sss:points}), and $\psi$ commutes with $\cap$; by Lemma~\ref{c0:lem:lambda}(6) and Lemma~\ref{lx:lem:ultra}(1),
\[
 \lambda_{\mathcal N}(Z_{\ge a}\wedge Z'_{\ge b})=\lim_n\lambda_{\mathcal N}\bigl(Z^0_{a-1/n}\wedge Z'^0_{b-1/n}\bigr)=\lim_n\lim_{\mathcal U}\lambda_i\bigl(z_{i,\ge a-1/n}\wedge w_{i,\ge b-1/n}\bigr)=\mu(Q_{a,b}).
\]
For $w_i=z_i$ this gives $\lambda_{\mathcal N}(Z_{\ge a})=\mu_1([a,\infty))$ with the first marginal $\mu_1$ of $\mu$. $Z$ is decreasing; it is left continuous, since $Z_{\ge c-1/(2n)}\subseteq Z^0_{c-1/n}$ gives $\bigwedge_nZ_{\ge c-1/(2n)}\subseteq Z_{\ge c}$; and $\lambda_{\mathcal N}(Z_{\ge a})\to1$, $0$ as $a\to\mp\infty$, so the join of its steps is $W_{\mathcal N}$ and the meet is $0$.

As $\mu_1$ has a finite second moment, $Z$ is a point, and by uniqueness in Lemma~\ref{rp:lem:coupling}, $\nu_{Z,Z'}=\mu$. Let $\varepsilon>0$, and $A$, $s$ as in the definition for $\varepsilon$, for both families. As $(u-v)^2\mathbb 1_{\{|u-v|>2A\}}\le4u^2\mathbb 1_{\{|u|>A\}}+4v^2\mathbb 1_{\{|v|>A\}}$, the bounded continuous function $\varphi_A=\min((u-v)^2,4A^2)$ satisfies $0\le\int((u-v)^2-\varphi_A)\,d\mu_i\le8\varepsilon$ $(i\in s)$. Hence
\[
 \lim_{\mathcal U}\operatorname{dist}(z_i,w_i)^2-8\varepsilon\le\int\varphi_A\,d\mu\le\lim_{\mathcal U}\operatorname{dist}(z_i,w_i)^2,
\]
and $\int\varphi_A\,d\mu\uparrow\operatorname{dist}(Z,Z')^2$ as $A\to\infty$ (monotone convergence; $A$ may be increased for fixed $\varepsilon$). So $\operatorname{dist}(Z,Z')^2=\lim_{\mathcal U}\operatorname{dist}(z_i,w_i)^2$.

(2) Under $\nu_{y_i,w_i}$, $u^2\mathbb 1_{\{|u|>2A\}}\le4v^2\mathbb 1_{\{|v|>A\}}+4(u-v)^2$, so $\int_{|u|>2A}u^2\,d\operatorname{law}(y_i)\le4\varepsilon+4\operatorname{dist}(y_i,w_i)^2$, which is $\le5\varepsilon$ on a set in $\mathcal U$. By (1), $\operatorname{dist}(\lim_{\mathcal U}y_i,Z')=0$.

(3) $\operatorname{law}(z_i)=\operatorname{law}(u)$ (Lemma~\ref{rp:lem:monotone}), so $(z_i)$ is square integrable along $\mathcal U$. $Z^0_b=\pi(u_{\ge b})$, and $\pi_*u$ is a filtration (Lemma~\ref{rp:lem:monotone} for the monotone map $\pi$ on the lattices, which preserves $\lambda$), so $Z_{\ge a}=\bigwedge_n\pi(u_{\ge a-1/n})=\pi(u_{\ge a})$.

(4) $\operatorname{law}(\phi_{i*}z_i)=\operatorname{law}(z_i)$, and $\phi_{\mathcal N}$ preserves greatest lower bounds and satisfies $\phi_{\mathcal N}Z^0_b=\psi((\phi_iz_{i,\ge b})_i)$.
\end{proof}

\begin{lemma}[Iterated ultrafilters]\label{lx:lem:iter}
Let $\mathcal U_1$ be an ultrafilter on a set $I_1$, $\mathcal U_2$ an ultrafilter on a set $I_2$, and $\mathcal U=\{s\subseteq I_1\times I_2:\ \{d:\{\Gamma:(d,\Gamma)\in s\}\in\mathcal U_2\}\in\mathcal U_1\}$. Then $\mathcal U$ is an ultrafilter, and for bounded $F:I_1\times I_2\to\R$, $\lim_{\mathcal U}F=\lim_{\mathcal U_1}L$ with $L(d)=\lim_{\mathcal U_2}F(d,\cdot)$.
\end{lemma}

\begin{proof}
$\varnothing\notin\mathcal U$, $\mathcal U$ is closed under supersets and finite intersections, and for every $s$ exactly one of $s$, its complement lies in $\mathcal U$, since this holds for each section in $\mathcal U_2$ and then in $\mathcal U_1$. Let $L^*=\lim_{\mathcal U_1}L$ and $\varepsilon>0$.

The set of $d$ with $|L(d)-L^*|<\varepsilon$ lies in $\mathcal U_1$, and for each such $d$ the set of $\Gamma$ with $|F(d,\Gamma)-L(d)|<\varepsilon$ lies in $\mathcal U_2$; so $\{|F-L^*|<2\varepsilon\}\in\mathcal U$.
\end{proof}

We return to the setting of \S\ref{fr:sss:step}: $p\ge7$, $K=\overline\F_p$, $(\mathfrak W',F)$, $j\in\N$, and the action of $\Gamma_j$ on $\mathfrak W'$ by the automorphisms $\rho_j(g)$, which preserve normalized length; $g\cdot y=\rho_j(g)_*y$ on points.

\begin{definition}[The limit tuple]\label{lx:def:limit}
Let $\mathbf V=(V_d)_{d\in\N}$ be points of $\mathfrak W'$ such that for every $g\in\Gamma_j$, $g\cdot V_d=V_d$ for all large $d$. Let $\mathfrak F$ be the set of finite nonempty subsets of $\R$, $\mathcal U_1$ an ultrafilter on $\N$ containing every cofinite set, $\mathcal U_2$ an ultrafilter on $\mathfrak F$ containing every set $\{\Gamma:\Gamma\supseteq\Gamma_0\}$ $(\Gamma_0\in\mathfrak F)$ and every $\mathfrak F_n$ $(n\in\N$, before Lemma~\ref{lx:lem:fine}; these sets have the finite intersection property$)$, and $\mathcal U$ on $I=\N\times\mathfrak F$ as in Lemma~\ref{lx:lem:iter}.

For $i=(d,\Gamma)\in I$ let $\mathcal M_i=\operatorname{gr}_\Gamma\mathfrak W'$ along $V_d$, $R_i=R_\Gamma$, $c^i=c$ (\S\ref{lx:sss:grade} for $(\mathcal M,V)=(\mathfrak W',V_d)$), and $\mathcal N$, $\psi$ as in Lemma~\ref{lx:lem:ultra}(1) with $s_n=\{(d,\Gamma):d\ge n\}$. Put $\pi(S)=\psi((R_iS)_i)$ and, for a sequence $x=(x_d)$ of points of $\mathfrak W'$, $z_i(x)=T_{c^i}R_{i*}x_d$ and
\[
 \operatorname{low}x=\lim_{\mathcal U}z_i(x)\quad\text{if $(z_i(x))_i$ is square integrable along $\mathcal U$},\qquad \operatorname{low}x=0\quad\text{otherwise}.
\]
For $g\in\Gamma_j$ let $s_g=\{(d,\Gamma):g\cdot V_d=V_d\}\in\mathcal U$, $g_i=\rho_j(g)_{\operatorname{gr}}$ $(i\in s_g$, Lemma~\ref{lx:lem:gr}(3)$)$, $g_i=\mathrm{id}$ otherwise, and let $g$ act on $\mathcal N$ by $(g_i)_{\mathcal N}$ (Lemma~\ref{lx:lem:ultra}(2)). The \emph{limit tuple} is $\mathfrak N(\mathcal U_1,\mathcal U_2)=(\mathcal N,\mathcal U_1,\pi,\operatorname{low})$.
\end{definition}

The definition is consistent: $s_n\in\mathcal U$ and $\bigcap_ns_n=\varnothing$; for $i\in s_g$, $\rho_j(g)(U_k)=(g\cdot V_d)_{\ge a_k}=U_k$, so Lemma~\ref{lx:lem:gr}(3) applies; $s_g\in\mathcal U$ as it contains $\{d\ge d_0\}\times\mathfrak F$; by \eqref{fr:eq:rho}, $(gg')_i=g_ig'_i$ for $i\in s_g\cap s_{g'}$, so by Lemma~\ref{lx:lem:ultra}(2) $g\mapsto(g_i)_{\mathcal N}$ is an action of $\Gamma_j$ on $\mathcal N$ by automorphisms preserving normalized length.

By Lemma~\ref{lx:lem:ultra}(3) and Lemma~\ref{lx:lem:gr}(2), $\pi$ is a comparison map $\mathfrak W'\to\mathcal N$. For $\varepsilon>0$ put
\[
 s(\varepsilon)=\bigl\{(d,\Gamma):\operatorname{dist}(V_d,V_d^\Gamma)\le\varepsilon\bigr\};
\]
by Lemma~\ref{lx:lem:fine} for $V=V_d$, each section $\{\Gamma:(d,\Gamma)\in s(\varepsilon)\}$ contains some $\mathfrak F_n\in\mathcal U_2$, so it lies in $\mathcal U_2$, so $s(\varepsilon)\in\mathcal U$.

\begin{proposition}[Limit tuples]\label{lx:prop:pre}
In Definition~\ref{lx:def:limit}, the limit tuple $(\mathcal N,\mathcal U_1,\pi,\operatorname{low})$ satisfies all requirements of Definition~\ref{fr:def:limit} except possibly (N4).
\end{proposition}

\begin{proof}
The structural requirements were checked after Definition~\ref{lx:def:limit}.

\emph{Square integrability.} Let $x$ be tight along $\mathbf V$, $\varepsilon>0$, and $A$, $d_0$ with $\int(|u-v|-A)_+^2\,d\nu_{x_d,V_d}\le\varepsilon$ $(d\ge d_0)$. By Lemma~\ref{lx:lem:shift}(2), $\operatorname{law}(z_i(x))$ is the image of $\nu_{x_d,V_d}$ under $w=u-f_\Gamma(v)$.

Since $w^2\mathbb 1_{\{|w|>4A\}}\le4(u-v)^2\mathbb 1_{\{|u-v|>2A\}}+4(v-f_\Gamma(v))^2$ and $(u-v)^2\mathbb 1_{\{|u-v|>2A\}}\le4(|u-v|-A)_+^2$, \eqref{lx:eq:VG} gives, for $i=(d,\Gamma)$ in $s'=s(\sqrt\varepsilon)\cap(\{d\ge d_0\}\times\mathfrak F)\in\mathcal U$,
\begin{equation}\label{lx:eq:sqint}
 \int_{|w|>4A}w^2\,d\operatorname{law}(z_i(x))\le16\varepsilon+4\operatorname{dist}(V_d,V_d^\Gamma)^2\le20\varepsilon,\qquad \|z_i(x)\|^2\le16A^2+20\varepsilon .
\end{equation}
So $(z_i(x))$ is square integrable along $\mathcal U$, and $\operatorname{low}x=\lim_{\mathcal U}z_i(x)$.

(N1) Let $x,y$ be tight, and $s'\in\mathcal U$, $B$ with $\|z_i(x)\|,\|z_i(y)\|\le B$ on $s'$ (by \eqref{lx:eq:sqint} for both, with $\varepsilon=1$). By Lemma~\ref{lx:lem:upt}(1) and Lemma~\ref{lx:lem:shift}(1),
\[
 \operatorname{dist}(\operatorname{low}x,\operatorname{low}y)=\lim_{\mathcal U}\operatorname{dist}(z_i(x),z_i(y))=\lim_{\mathcal U}F,\qquad F(d,\Gamma)=\min\bigl(\operatorname{dist}(R_{\Gamma*}x_d,R_{\Gamma*}y_d),2B\bigr),
\]
as $\operatorname{dist}(R_{i*}x_d,R_{i*}y_d)=\operatorname{dist}(z_i(x),z_i(y))\le2B$ on $s'$. Fix $d$. By Proposition~\ref{lx:prop:one}(2) for $(\mathfrak W',V_d)$, $d_{V_d}(x_d,y_d)\le\operatorname{dist}(R_{\Gamma*}x_d,R_{\Gamma*}y_d)\le\operatorname{dist}^{V_d}_t(x_d,y_d)+2t\varepsilon'$ for every $t\ge0$ and $\Gamma$ in the section of $s(\varepsilon')$, which lies in $\mathcal U_2$. Letting $\varepsilon'\to0$ and then $t\to\infty$ (Lemma~\ref{ex:inp:quot}(1)),
\[
 \lim_{\mathcal U_2}\operatorname{dist}(R_{\Gamma*}x_d,R_{\Gamma*}y_d)=d_{V_d}(x_d,y_d),\qquad L(d)=\lim_{\mathcal U_2}F(d,\cdot)=\min\bigl(d_{V_d}(x_d,y_d),2B\bigr).
\]
For $d$ in $\{d:\{\Gamma:(d,\Gamma)\in s'\}\in\mathcal U_2\}\in\mathcal U_1$ we get $d_{V_d}(x_d,y_d)\le2B$, so $L(d)=d_{V_d}(x_d,y_d)$ there. By Lemma~\ref{lx:lem:iter}, $\lim_{\mathcal U_1}d_{V_d}(x_d,y_d)$ exists in $\R$ and equals $\operatorname{dist}(\operatorname{low}x,\operatorname{low}y)$.

(N2) Let $u$ be a point and $x_d=u\boxplus V_d$. By Proposition~\ref{lx:prop:one}(1) with $t=1$ and Lemma~\ref{lx:lem:shift}(1), $T_cR_*(u\boxplus V_d^\Gamma)=R_*u$; by Lemma~\ref{rp:lem:monotone} and ($\Phi$2),
\[
 \operatorname{dist}(z_i(x),R_{i*}u)=\operatorname{dist}\bigl(T_cR_*(u\boxplus V_d),T_cR_*(u\boxplus V_d^\Gamma)\bigr)\le\operatorname{dist}(V_d,V_d^\Gamma)\le\varepsilon\qquad(i\in s(\varepsilon)).
\]
So $\lim_{\mathcal U}\operatorname{dist}(z_i(x),R_{i*}u)=0$. By Lemma~\ref{lx:lem:upt}(3), $(R_{i*}u)$ is square integrable along $\mathcal U$ with ultralimit $\pi_*u$; by Lemma~\ref{lx:lem:upt}(2), $(z_i(x))$ is square integrable along $\mathcal U$ and $\operatorname{low}x=\pi_*u$.

(N3) Let $g\in\Gamma_j$, $\phi=\rho_j(g)$ and $S\in\mathcal D'(\iota)$. For $i\in s_g$, $g_iR_i(S)=R_i(\phi S)$ by Lemma~\ref{lx:lem:gr}(3); so $g\cdot\pi(S)=\psi((g_iR_iS)_i)=\pi(g\cdot S)$ by Lemma~\ref{lx:lem:ultra}(1). Let $x$ be tight. For $i\in s_g$, Lemma~\ref{lx:lem:shift}(3) gives
\[
 g_{i*}z_i(x)=T_cR_{i*}\phi_*x_d=z_i(g\cdot x).
\]

By Lemma~\ref{lx:lem:upt}(4) (and the last assertion of Lemma~\ref{lx:lem:ultra}(1)), $(z_i(g\cdot x))$ is square integrable along $\mathcal U$ and
\[
 g\cdot\operatorname{low}x=\lim_{\mathcal U}z_i(g\cdot x)=\operatorname{low}(g\cdot x).
\]
\end{proof}

\subsection{Interpolation in limit tuples}\label{ly:sss:interp}
We prove that every limit tuple of Definition~\ref{lx:def:limit} satisfies (N4) (Proposition~\ref{lx:inp:interp}); with Proposition~\ref{lx:prop:pre} this proves Proposition~\ref{ls:inp:limit}. The proof has three parts. First, maps between filtered spaces which are compatible in one direction with the operations (lax maps, Definition~\ref{ly:def:lax}) carry the projective interpolation $\mathcal I$ of Proposition~\ref{gm:prop:satproj} into the interpolation of the image data (Lemma~\ref{ly:lem:lax}).

Second, applied to the inclusion of a subspace $S$ and to the components of the graded spaces of \S\ref{lx:sss:grade}, this gives $\Upsilon_{\mathcal I}(S)\ge\sum_v\Upsilon_{z_v}(S)$ with equality only if $\mathcal I$ commutes with restriction to $S$ (Lemma~\ref{ly:lem:restr}); the pairing hypothesis of (N4) forces equality at all steps of $V$ (Lemma~\ref{ly:lem:steps}), and then $R_{\Gamma*}$ commutes with $\mathcal I$ (Proposition~\ref{ly:prop:one}).

Third, ultralimits commute with $\mathcal I$ (Lemma~\ref{ly:lem:ultra}). We use the interpolation datum, $A_n$, $B_n$, $C^r_v$, $I^\sharp$, $\mathcal J^s$ and admissible tuples of \S\S\ref{rp:sss:interp}, \ref{gm:sss:model}, \ref{gm:sss:sat}, the functional $\Upsilon_z$ of Lemma~\ref{rp:lem:superadd}, the points $\mathbb 1_S$ of \S\ref{gm:sss:model}, and the rules \eqref{eq:relrules} for $\operatorname{rel}$.

Throughout, $K=\overline\F_p$ with $p$ odd, $N\subseteq\mathbb P^1(\F_p)$ is a node set, and $x\preceq y$ for points $x,y$ of one filtered space means $x_{\ge a}\subseteq y_{\ge a}$ for all $a$.

\begin{definition}[Lax maps]\label{ly:def:lax}
Let $\mathcal M_1$, $\mathcal M_2$ be filtered spaces over $K$. A \emph{lax map} $\varphi:\mathcal M_1\to\mathcal M_2$ is a family of monotone maps $\varphi=\varphi_\iota:\mathcal D_1(\iota)\to\mathcal D_2(\iota)$ ($\iota$ finite) and a constant $c_\varphi\ge0$ such that for $A,B\in\mathcal D_1(\iota)$, $C\in\mathcal D_1(\kappa)$ and $t\in K^{\kappa\times\iota}$
\[
 \begin{gathered}\varphi(0)=0,\qquad \varphi(A+B)\subseteq\varphi A+\varphi B,\qquad \varphi(tA)\subseteq t\varphi(A),\qquad \varphi(t^{-1}C)\subseteq t^{-1}\varphi(C),\\ \operatorname{rel}_2(\varphi A,\varphi B)\le c_\varphi\operatorname{rel}_1(A,B).\end{gathered}
\]
\end{definition}

For finitely many sets and matrices the first four rules extend to finite sums and to compositions; by monotonicity $\varphi(A\cap B)\subseteq\varphi A\cap\varphi B$. For $S'\in\mathfrak L_1$ and the coordinate projections $\operatorname{pr}_i$, $S'^{(m)}=\bigcap_i\operatorname{pr}_i^{-1}S'$, so $\varphi(S'^{(m)})\subseteq\varphi(S')^{(m)}$. If $(X_n)$ increases in $\mathcal D_1(\iota)$ with least upper bound $X$, then by \eqref{eq:relrules} and Lemma~\ref{c0:lem:lambda}(6)
\[
 \operatorname{rel}_2\Bigl(\varphi X,\bigvee_n\varphi X_n\Bigr)\le\operatorname{rel}_2(\varphi X,\varphi X_m)\le c_\varphi\bigl(\lambda_1(X)-\lambda_1(X_m)\bigr)\xrightarrow[m\to\infty]{}0,
\]
so $\varphi(\bigvee_nX_n)\subseteq\bigvee_n\varphi X_n$ by (C2).

\begin{lemma}[Lax maps and interpolation]\label{ly:lem:lax}
Let $\varphi:\mathcal M_1\to\mathcal M_2$ be a lax map and $s\in\mathbb P^1(K)$.
\begin{enumerate}
\item Let $x^{(n)}\to x$ in $\mathcal P(\mathcal M_1)$ and $y^{(n)}\to y$ in $\mathcal P(\mathcal M_2)$ with $\varphi(x^{(n)}_{\ge a})\subseteq y^{(n)}_{\ge a}$ for all $n,a$. Then $\varphi(x_{\ge a})\subseteq y_{\ge a}$ for all $a$.
\item Let $z=(z_v)_{v\in N}$, $z'=(z'_v)_{v\in N}$ be $r$-integral points of $\mathcal M_1$, $\mathcal M_2$ with $\varphi(z_{v,\ge b})\subseteq z'_{v,\ge b}$ for all $v,b$. Then $\varphi(I^\sharp(N,z,r;s)_{\ge a})\subseteq I^\sharp(N,z',r;s)_{\ge a}$ for all $a$.
\item Let $z=(z_v)_{v\in N}$, $z'=(z'_v)_{v\in N}$ be points of $\mathcal M_1$, $\mathcal M_2$ with $\varphi(z_{v,\ge b})\subseteq z'_{v,\ge b}$ for all $v,b$. Then $\varphi(\mathcal I(N,z;s)_{\ge a})\subseteq\mathcal I(N,z';s)_{\ge a}$ for all $a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\varepsilon>0$. By \eqref{eq:relrules}, the inclusion $\varphi(x^{(n)}_{\ge a-\varepsilon})\subseteq y^{(n)}_{\ge a-\varepsilon}$ and ($\Phi$3),
\[
 \begin{aligned}\operatorname{rel}_2\bigl(\varphi x_{\ge a},y_{\ge a-2\varepsilon}\bigr)&\le\operatorname{rel}_2\bigl(\varphi x_{\ge a},\varphi x^{(n)}_{\ge a-\varepsilon}\bigr)+\operatorname{rel}_2\bigl(y^{(n)}_{\ge a-\varepsilon},y_{\ge a-2\varepsilon}\bigr)\\&\le\varepsilon^{-2}\bigl(c_\varphi\operatorname{dist}(x,x^{(n)})^2+\operatorname{dist}(y^{(n)},y)^2\bigr)\xrightarrow[n\to\infty]{}0 .\end{aligned}
\]
So $\varphi(x_{\ge a})\subseteq y_{\ge a-2\varepsilon}$ for every $\varepsilon>0$, and $\varphi(x_{\ge a})\subseteq\bigwedge_ky_{\ge a-2/k}=y_{\ge a}$.

(2) Let $\mathfrak d=(N,z,r)$, $\mathfrak d'=(N,z',r)$; both have $\rho=|N|r$ and the same $\pi_N$. By the rules after Definition~\ref{ly:def:lax}, for $n\ge0$, $k\ge0$, $d\in\Z$,
\[
 \varphi\bigl(C^r_v(z_v)_n\bigr)\subseteq\sum_{j\le n}l_v^j\,\varphi\bigl((z_{v,\ge r-j})^{(n-j)}\bigr)\subseteq C^r_v(z'_v)_n,
\]
\[
 \varphi(A_n(\mathfrak d))\subseteq\bigcap_v\varphi\bigl(C^r_v(z_v)_n\bigr)\subseteq A_n(\mathfrak d'),
\]
\[
 \varphi(S_kA_n(\mathfrak d))\subseteq S_k\varphi(A_n(\mathfrak d))\subseteq S_kA_n(\mathfrak d'),
\]
\[
 \varphi(B_n(\mathfrak d,d))\subseteq\pi_N^{-1}\varphi\bigl(S_{n+2\rho-d_0}A_{d_0}(\mathfrak d)\bigr)\subseteq B_n(\mathfrak d',d)\quad(d\ge0),
\]
and $\varphi(B_n(\mathfrak d,d))=\varphi(0)=0$ for $d<0$. Hence $\varphi(\operatorname{ev}_sB_n(\mathfrak d,d))\subseteq\operatorname{ev}_sB_n(\mathfrak d',d)$, and by the rule for least upper bounds $\varphi(\bigvee_n\operatorname{ev}_sB_n(\mathfrak d,d))\subseteq\bigvee_n\operatorname{ev}_sB_n(\mathfrak d',d)$, which is the assertion with $d=\rho-\lceil a\rceil$.

(3) Let $D\in\N$ and $r_D=Dp^D$. By Definition~\ref{rp:def:interp}, $z^{[D]}_{v,\ge a}$ is $W$, $z_{v,\ge h_D(a)}$ or $0$ with $h_D(a)$ and the case depending only on $a$ and $D$; the same holds for $z'^{[D]}_v$, and $\varphi(0)=0$, so $\varphi(z^{[D]}_{v,\ge a})\subseteq z'^{[D]}_{v,\ge a}$, and by ($\Phi$1) the same holds for $p^D\cdot z^{[D]}_v$, $p^D\cdot z'^{[D]}_v$, which are $r_D$-integral.

By (2) at $\operatorname{Fr}^{-D}(s)$ and ($\Phi$1),
\[
 \varphi(\mathcal J^s(z^{[D]})_{\ge a})\subseteq\mathcal J^s(z'^{[D]})_{\ge a}.
\]
By \eqref{rp:eq:roundf} and Proposition~\ref{gm:prop:satproj}(2), $\mathcal J^s(z^{[D]})\to\mathcal I(N,z;s)$ and $\mathcal J^s(z'^{[D]})\to\mathcal I(N,z';s)$ as $D\to\infty$; apply (1).
\end{proof}

\emph{Restriction to a subspace.} Let $\mathcal M=(W,\mathcal D,\operatorname{rel})$ be a filtered space over $K$ and $S\in\mathfrak L$ with $\lambda(S)>0$. Let $\mathcal D_S(\iota)=\{A\in\mathcal D(\iota):A\subseteq S^\iota\}$ and $\operatorname{rel}_S=\lambda(S)^{-1}\operatorname{rel}$. Then $\mathcal M_S=(S,\mathcal D_S,\operatorname{rel}_S)$ is a filtered space over $K$: in the module $S$ the preimage of $C$ under $t$ is $S^\iota\cap t^{-1}C$, so (C1) holds; (C2)--(C4) are inherited; (C5) follows from (C5) in $\mathcal M$ and (C3), as $A\cap t^{-1}C=A\cap S^\iota\cap t^{-1}C$ for $A\subseteq S^\iota$; for (C6) replace the $B$ given by (C6) in $\mathcal M$ by $B\cap S^\iota$ (increasing case; $\operatorname{rel}(A_n,B\cap S^\iota)=\operatorname{rel}(A_n,B)$ by (C3) and $\operatorname{rel}(B\cap S^\iota,A_n)\le\operatorname{rel}(B,A_n)$ by modularity) or keep $B\subseteq A_n\subseteq S^\iota$ (decreasing case); and $\lambda_S(S)=1$.

For a point $y$ of $\mathcal M$ let $y|S$ have the steps $y_{\ge a}\cap S$. It is a point of $\mathcal M_S$: it decreases; $\bigwedge_k(y_{\ge a_k}\cap S)=y_{\ge a}\cap S$ for $a_k\uparrow a$ (\S\ref{rp:sss:points}); $\lambda(y_{\ge b}\cap S)=\nu_{y,\mathbb 1_S}([b,\infty)\times[1,\infty))$ tends to $\lambda(S)$ as $b\to-\infty$ and to $0$ as $b\to\infty$, so the join and meet of the steps are $S$ and $0$ (strict monotonicity); and $\lambda(S)\operatorname{law}(y|S)$ is the restriction of the first marginal of $\nu_{y,\mathbb 1_S}$ to $\{v=1\}$, which has a finite second moment.

By the definition of $\Upsilon_y$ in Lemma~\ref{rp:lem:superadd} and the layer cake formula $\bar x=\int_\R(\lambda(x_{\ge b})-[b\le0])\,db$,
\begin{equation}\label{ly:eq:mean}
 \lambda(S)\,\overline{y|S}=\Upsilon_y(S),\qquad\text{the mean of $y|S$ taken in $\mathcal M_S$}.
\end{equation}
For points $x\preceq x'$ of one filtered space, $\bar x'-\bar x=\int_\R(\lambda(x'_{\ge b})-\lambda(x_{\ge b}))\,db\ge0$, and if $\bar x=\bar x'$, then $\lambda(x_{\ge b})=\lambda(x'_{\ge b})$ for almost every $b$, hence for every $b$ by left continuity of laws, and $x=x'$ by Lemma~\ref{c0:lem:lambda}(3):
\begin{equation}\label{ly:eq:order}
 x\preceq x'\ \Longrightarrow\ \bar x\le\bar x',\quad\text{with equality only if }x=x'.
\end{equation}

\begin{lemma}[Restriction]\label{ly:lem:restr}
Let $z=(z_v)_{v\in N}$ be points of $\mathcal M$, $s\in\mathbb P^1(K)$, $\mathcal I=\mathcal I(N,z;s)$, $S\in\mathfrak L$ with $\lambda(S)>0$, and $\mathcal I_S=\mathcal I(N,(z_v|S)_v;s)$ computed in $\mathcal M_S$. Then $\mathcal I_S\preceq\mathcal I|S$ and $\Upsilon_{\mathcal I}(S)\ge\sum_v\Upsilon_{z_v}(S)$, with equality if and only if $\mathcal I_S=\mathcal I|S$.
\end{lemma}

\begin{proof}
The inclusion $\iota_S:\mathcal M_S\to\mathcal M$, $T\mapsto T$, is a lax map with $c_{\iota_S}=\lambda(S)$: it commutes with $0$, sums and images, preimages in $\mathcal M_S$ are $S^\iota\cap t^{-1}C\subseteq t^{-1}C$, and $\operatorname{rel}=\lambda(S)\operatorname{rel}_S$. As $z_{v,\ge b}\cap S\subseteq z_{v,\ge b}$, Lemma~\ref{ly:lem:lax}(3) gives $\mathcal I_{S,\ge a}\subseteq\mathcal I_{\ge a}$; as $\mathcal I_{S,\ge a}\subseteq S$, $\mathcal I_S\preceq\mathcal I|S$.

By Proposition~\ref{gm:prop:satproj}(3) in $\mathcal M_S$ and \eqref{ly:eq:mean}, $\lambda(S)\bar{\mathcal I}_S=\sum_v\Upsilon_{z_v}(S)$ and $\lambda(S)\overline{\mathcal I|S}=\Upsilon_{\mathcal I}(S)$; apply \eqref{ly:eq:order}.
\end{proof}

\begin{lemma}[Steps of a point]\label{ly:lem:steps}
Let $V$, $z=(z_v)_{v\in N}$ be points of $\mathcal M$, $s\in\mathbb P^1(K)$ and $\mathcal I=\mathcal I(N,z;s)$ with $\langle V,\mathcal I\rangle\le\sum_v\langle V,z_v\rangle$. Then $\Upsilon_{\mathcal I}(V_{\ge a})=\sum_v\Upsilon_{z_v}(V_{\ge a})$ for every $a\in\R$; hence $\mathcal I(N,(z_v|V_{\ge a})_v;s)=\mathcal I|V_{\ge a}$ whenever $\lambda(V_{\ge a})>0$.
\end{lemma}

\begin{proof}
Put $D(a)=\Upsilon_{\mathcal I}(V_{\ge a})-\sum_v\Upsilon_{z_v}(V_{\ge a})$; $D(a)\ge0$ by Lemma~\ref{ly:lem:restr} if $\lambda(V_{\ge a})>0$, and $D(a)=0$ if $V_{\ge a}=0$. By the proof of Lemma~\ref{rp:lem:superadd}(2), $\Upsilon_y(V_{\ge a})=\int u\,[v\ge a]\,d\nu_{y,V}$ for every point $y$, which is left continuous in $a$ by dominated convergence; so $D$ is left continuous.

By Lemma~\ref{rp:lem:superadd}(2) (integrable integrands), $\Upsilon_y(W)=\bar y$ and $\bar{\mathcal I}=\sum_v\bar z_v$ (Proposition~\ref{gm:prop:satproj}(3)),
\[
 0\ge\langle\mathcal I,V\rangle-\sum_v\langle z_v,V\rangle=\int_\R\Bigl(D(a)-[a\le0]\bigl(\bar{\mathcal I}-\textstyle\sum_v\bar z_v\bigr)\Bigr)\,da=\int_\R D(a)\,da .
\]
So $D=0$ almost everywhere, hence everywhere by left continuity. The last assertion is Lemma~\ref{ly:lem:restr}.
\end{proof}

\begin{proposition}[Interpolation along one point]\label{ly:prop:one}
In the setting of \S\ref{lx:sss:grade}, let $z=(z_v)_{v\in N}$ be points of $\mathcal M$ and $s\in\mathbb P^1(K)$ with $\langle V,\mathcal I(N,z;s)\rangle\le\sum_v\langle V,z_v\rangle$. Then, with $R=R_\Gamma$ and the right side computed in $\operatorname{gr}_\Gamma\mathcal M$,
\[
 R_*\mathcal I(N,z;s)=\mathcal I\bigl(N,(R_*z_v)_v;s\bigr).
\]
\end{proposition}

\begin{proof}
Write $\mathcal I=\mathcal I(N,z;s)$ and $\mathcal I'=\mathcal I(N,(R_*z_v)_v;s)$. Let $k\le r$. If $\lambda(U_k)=0$, then $U_k=U_{k+1}=0$ and the $k$-th components of all elements of $\mathcal D_{\operatorname{gr}}$ agree. Let $\lambda(U_k)>0$. For $T\in\mathcal D_{U_k}(\iota)$ let $\rho_k(T)\in\mathcal D_{\operatorname{gr}}(\iota)$ have the components $T+U^\iota_{k+1}$ at $k$ and $U^\iota_{j+1}$ at $j\ne k$.

By Lemma~\ref{lx:lem:gr}(1), $\rho_k$ is a lax map $\mathcal M_{U_k}\to\operatorname{gr}_\Gamma\mathcal M$ with $c_{\rho_k}=\lambda(U_k)$: $\rho_k(0)$ is the zero of $\operatorname{gr}_\Gamma\mathcal M$; $\rho_k(T+T')=\rho_kT+\rho_kT'$; $t\rho_k(T)=\rho_k(tT)$, as $tU^\iota_{j+1}\subseteq U^\kappa_{j+1}$; for $C\in\mathcal D_{U_k}(\kappa)$,
\[
 (U^\iota_k\cap t^{-1}C)+U^\iota_{k+1}\subseteq U^\iota_k\cap t^{-1}(C+U^\kappa_{k+1}),\qquad U^\iota_{j+1}\subseteq U^\iota_j\cap t^{-1}U^\kappa_{j+1},
\]
which is $\rho_k(t^{-1}C)\subseteq t^{-1}\rho_k(C)$; and by (C3), (C5) and \eqref{eq:relrules},
\[
 \operatorname{rel}_{\operatorname{gr}}(\rho_kX,\rho_kY)=\operatorname{rel}(X+U_{k+1}^\iota,Y+U_{k+1}^\iota)=\operatorname{rel}(X,Y+U^\iota_{k+1})\le\operatorname{rel}(X,Y)=\lambda(U_k)\operatorname{rel}_{U_k}(X,Y).
\]
Moreover $\rho_k(z_{v,\ge b}\cap U_k)\subseteq R(z_{v,\ge b})$, with equal $k$-th components. By Lemma~\ref{ly:lem:steps} for $U_k=V_{\ge a_k}$ ($k\ge1$; for $k=0$, $\mathcal M_{U_0}=\mathcal M$), $\mathcal I(N,(z_v|U_k)_v;s)=\mathcal I|U_k$. By Lemma~\ref{ly:lem:lax}(3) for $\rho_k$, $\rho_k(\mathcal I_{\ge a}\cap U_k)\subseteq\mathcal I'_{\ge a}$; its $k$-th component is $(\mathcal I_{\ge a}\cap U_k)+U_{k+1}$, the $k$-th component of $R(\mathcal I_{\ge a})$.

As this holds for all $k$, $R_*\mathcal I\preceq\mathcal I'$. By Lemma~\ref{rp:lem:monotone} and Lemma~\ref{lx:lem:gr}(2), $R_*$ preserves laws, so by Proposition~\ref{gm:prop:satproj}(3) (in $\mathcal M$ and in $\operatorname{gr}_\Gamma\mathcal M$)
\[
 \overline{R_*\mathcal I}=\bar{\mathcal I}=\sum_v\bar z_v=\sum_v\overline{R_*z_v}=\bar{\mathcal I}',
\]
and \eqref{ly:eq:order} gives $R_*\mathcal I=\mathcal I'$.
\end{proof}

\begin{lemma}[Ultralimits and interpolation]\label{ly:lem:ultra}
In the situation of Lemma~\ref{lx:lem:ultra} with $K=\overline\F_p$, let $s\in\mathbb P^1(\F_p)$ and, for $v\in N$, let $(y_{v,i})_i$ be square integrable along $\mathcal U$ with $Y_v=\lim_{\mathcal U}y_{v,i}$. Then $(\mathcal I(N,(y_{v,i})_v;s))_i$ is square integrable along $\mathcal U$ and
\[
 \lim_{\mathcal U}\mathcal I\bigl(N,(y_{v,i})_v;s\bigr)=\mathcal I\bigl(N,(Y_v)_v;s\bigr).
\]
\end{lemma}

\begin{proof}
Ultralimits depend only on the values on a set in $\mathcal U$ (Lemma~\ref{lx:lem:ultra}(1)); we use this without mention.

\emph{Step 1: integral families.} Let $r\in\N$ and $s_0\in\mathcal U$ with $y_{v,i}$ $r$-integral for $i\in s_0$ (put $y_{v,i}=0$ for $i\notin s_0$). If $(x_i)$ are $m$-integral, then $Z^0_{a-1/n}=\psi((x_{i,\ge\lceil a\rceil})_i)$ for $n>(a-\lceil a\rceil+1)^{-1}$, so $\lim_{\mathcal U}x_i$ is $m$-integral with steps $\psi((x_{i,\ge\lceil a\rceil})_i)$.

Let
\[
 \mathfrak d_i=(N,(y_{v,i})_v,r),\qquad \mathfrak d_Y=(N,Y,r),\qquad d\in\Z.
\]
Every set $C^r_v(\cdot)_n$, $A_n$, $S_kA_n$, $B_n(\cdot,d)$, $\operatorname{ev}_{s'}B_n(\cdot,d)$, $\operatorname{ev}_{s'}A_d$ is obtained from the steps of the data by finitely many operations $+$, $\cap$, images and preimages by matrices over $K$; by Lemma~\ref{lx:lem:ultra}(1), $\psi$ commutes with them, so $\psi((B_n(\mathfrak d_i,d))_i)=B_n(\mathfrak d_Y,d)$ and likewise for the others.

Put $F_i=I^\sharp(\mathfrak d_i;s)_{\ge\rho-d}$ and $F=I^\sharp(\mathfrak d_Y;s)_{\ge\rho-d}$. As $\psi$ is monotone, $\psi((F_i)_i)\supseteq\psi((\operatorname{ev}_sB_n(\mathfrak d_i,d))_i)=\operatorname{ev}_sB_n(\mathfrak d_Y,d)$ for all $n$, so $\psi((F_i)_i)\supseteq F$. Fix $s'\in\mathbb P^1(K)\smallsetminus N$.

By Lemma~\ref{gm:lem:satfib}(1) and Definition~\ref{rp:def:interp}, $\lambda(F_i)=\lambda_i(\operatorname{ev}_{s'}A_d(\mathfrak d_i))$ and $\lambda_{\mathcal N}(F)=\lambda_{\mathcal N}(\operatorname{ev}_{s'}A_d(\mathfrak d_Y))$; hence
\[
 \lambda_{\mathcal N}\bigl(\psi((F_i)_i)\bigr)=\lim_{\mathcal U}\lambda_i(F_i)=\lim_{\mathcal U}\lambda_i\bigl(\operatorname{ev}_{s'}A_d(\mathfrak d_i)\bigr)=\lambda_{\mathcal N}\bigl(\operatorname{ev}_{s'}A_d(\mathfrak d_Y)\bigr)=\lambda_{\mathcal N}(F),
\]
and $\psi((F_i)_i)=F$ by Lemma~\ref{c0:lem:lambda}(3). With the first remark and Lemma~\ref{gm:lem:Imono}(1),
\[
 \lim_{\mathcal U}\mathcal I(N,(y_{v,i})_v;s)=\lim_{\mathcal U}I^\sharp(\mathfrak d_i;s)=I^\sharp(\mathfrak d_Y;s)=\mathcal I(N,Y;s).
\]

\emph{Step 2: admissible families.} Let $D\in\N$ and $p^D\cdot y_{v,i}$ $r$-integral for $i\in s_0\in\mathcal U$. For $\vartheta>0$ and a square integrable family $(x_i)$, $\lim_{\mathcal U}\vartheta\cdot x_i=\vartheta\cdot\lim_{\mathcal U}x_i$: by ($\Phi$1) both steps at $a$ are greatest lower bounds of $c\mapsto\psi((x_{i,\ge c})_i)$, which is decreasing, along sequences increasing strictly to $a/\vartheta$, and two such sequences interlace.

By Lemma~\ref{gm:lem:Imono}(1) and $\operatorname{Fr}^{-D}(s)=s$, $\mathcal I(N,y_i;s)=p^{-D}\cdot I^\sharp(N,p^D\cdot y_i,r;s)$ for $i\in s_0$, with $y_i=(y_{v,i})_v$; $p^D\cdot Y_v=\lim_{\mathcal U}p^D\cdot y_{v,i}$ is $r$-integral, and Step~1 gives $\lim_{\mathcal U}\mathcal I(N,y_i;s)=p^{-D}\cdot I^\sharp(N,p^D\cdot Y,r;s)=\mathcal I(N,Y;s)$.

\emph{Step 3: general families.} Let $0<\varepsilon\le1$, and $A$, $s_1\in\mathcal U$ with $\int_{|u|>A}u^2\,d\operatorname{law}(y_{v,i})\le\varepsilon^2$ for $i\in s_1$ and all $v$; take $D\in\N$ with $D\ge A$ and $p^{-D}\le\varepsilon$. By \eqref{rp:eq:roundf}, $\operatorname{dist}(y_{v,i},y^{[D]}_{v,i})\le2\varepsilon$ for $i\in s_1$.

The points $y^{[D]}_{v,i}$ are admissible at $(D,Dp^D)$ and their laws lie in $[-D,D]$, so $(y^{[D]}_{v,i})_i$ is square integrable along $\mathcal U$; put $Y^D_v=\lim_{\mathcal U}y^{[D]}_{v,i}$. By Lemma~\ref{gm:lem:Imono}(1), $\mathcal I(N,y^{[D]}_i;s)=\mathcal J^s(y^{[D]}_i)$ is $p^{-D}$ times a $|N|Dp^D$-integral point, so its law lies in $[-B,B]$, $B=|N|D$.

For points $x,x'$ with $\operatorname{law}(x')\subseteq[-B,B]$, $u^2\le4(u-v)^2$ on $\{|u|>2B,\ |v|\le B\}$, so $\int_{|u|>2B}u^2\,d\operatorname{law}(x)\le4\operatorname{dist}(x,x')^2$. With $x=\mathcal I(N,y_i;s)$, $x'=\mathcal I(N,y^{[D]}_i;s)$ and Proposition~\ref{gm:prop:satproj}(3), $\operatorname{dist}(x,x')\le\sum_v\operatorname{dist}(y_{v,i},y^{[D]}_{v,i})\le2|N|\varepsilon$ and
\[
 \int_{|u|>2B}u^2\,d\operatorname{law}\bigl(\mathcal I(N,y_i;s)\bigr)\le16|N|^2\varepsilon^2\qquad(i\in s_1);
\]
so $(\mathcal I(N,y_i;s))_i$ is square integrable along $\mathcal U$. By Lemma~\ref{lx:lem:upt}(1), Step~2 and Proposition~\ref{gm:prop:satproj}(3),
\[
 \begin{aligned}\operatorname{dist}\Bigl(\lim_{\mathcal U}\mathcal I(N,y_i;s),\mathcal I(N,Y;s)\Bigr)&\le\lim_{\mathcal U}\operatorname{dist}\bigl(\mathcal I(N,y_i;s),\mathcal I(N,y^{[D]}_i;s)\bigr)\\&\quad+\operatorname{dist}\bigl(\mathcal I(N,Y^D;s),\mathcal I(N,Y;s)\bigr)\\&\le2|N|\varepsilon+\sum_v\lim_{\mathcal U}\operatorname{dist}(y^{[D]}_{v,i},y_{v,i})\le4|N|\varepsilon .\end{aligned}
\]
Let $\varepsilon\to0$.
\end{proof}

\begin{proposition}[Interpolation in limit tuples]\label{lx:inp:interp}
Let $j\in\N$ and $\mathbf V=(V_d)_d$ be as in Definition~\ref{lx:def:limit}. For all ultrafilters $\mathcal U_1$, $\mathcal U_2$ as in Definition~\ref{lx:def:limit}, the limit tuple $\mathfrak N(\mathcal U_1,\mathcal U_2)$ satisfies (N4) of Definition~\ref{fr:def:limit}.
\end{proposition}

\begin{proof}
Let $C\subseteq\mathbb P^1(\F_p)$ be finite, $z=(z_v)_{v\in C}$ points of $\mathfrak W'$, $s\in\mathbb P^1(\F_p)$, and $d_0$ with $\langle V_d,\mathcal I(C,z;s)\rangle\le\sum_v\langle V_d,z_v\rangle$ for $d\ge d_0$. For $i=(d,\Gamma)$ in $s_{d_0}=\{(d,\Gamma):d\ge d_0\}\in\mathcal U$, Proposition~\ref{ly:prop:one} for $(\mathcal M,V)=(\mathfrak W',V_d)$ gives
\[
 R_{i*}\mathcal I(C,z;s)=\mathcal I\bigl(C,(R_{i*}z_v)_v;s\bigr)\quad\text{in }\mathcal M_i .
\]
By Lemma~\ref{lx:lem:upt}(3), each family $(R_{i*}z_v)_i$ and the family $(R_{i*}\mathcal I(C,z;s))_i$ are square integrable along $\mathcal U$, with ultralimits $\pi_*z_v$ and $\pi_*\mathcal I(C,z;s)$. By Lemma~\ref{ly:lem:ultra} (with $\mathcal N$, $\psi$ of Definition~\ref{lx:def:limit}),
\[
 \pi_*\mathcal I(C,z;s)=\lim_{\mathcal U}R_{i*}\mathcal I(C,z;s)=\lim_{\mathcal U}\mathcal I\bigl(C,(R_{i*}z_v)_v;s\bigr)=\mathcal I\bigl(C,(\pi_*z_v)_v;s\bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ls:inp:limit}]
Let $\mathcal U_1$, $\mathcal U_2$ be ultrafilters as in Definition~\ref{lx:def:limit} (they exist: the sets in question have the finite intersection property). By Proposition~\ref{lx:prop:pre}, $\mathfrak N(\mathcal U_1,\mathcal U_2)$ satisfies (N1)--(N3) and the structural requirements of Definition~\ref{fr:def:limit}, and by Proposition~\ref{lx:inp:interp} it satisfies (N4); so it is a limit structure of $\mathfrak W'$ along $(V_d)_d$.
\end{proof}

\section{Gaussian data with the ladder identity}\label{gt:ss:gauss}
\sectionopening{We prove the statement of Proposition~\ref{gs:inp:gauss} relative to the existence of ladders at all interval pairs (Proposition~\ref{gt:inp:ladder}, which is Proposition~\ref{ls:prop:ladder}) and the monotonicity of ladders in the interval (Proposition~\ref{gt:inp:mono}, proved in \S\ref{gu:sss:mono}). In \S\ref{gt:sss:lad} we compare ladder points of different interval pairs at a common level (Proposition~\ref{gt:prop:gram}); in \S\ref{gt:sss:fam} we define families of points attached to weight functions, generated by ladder points, and compute their Gram numbers (Lemmas~\ref{gt:lem:cone}, \ref{gt:lem:fam}); in \S\ref{gt:sss:datum} we approximate a weight function by sums of interval weights (Lemma~\ref{gt:lem:approx}) and obtain the Gaussian datum as a limit (Proposition~\ref{gs:inp:gauss}). We use the ladders of Definition~\ref{iv:def:ladder}, the digit sums and the relation $\simeq_\Xi$ of \S\ref{mp:sss:defs}, the calculus of points (Lemmas~\ref{rp:lem:metric}, \ref{rp:lem:inner}, \ref{rp:lem:densecomplete}), the domination of families (Definition~\ref{ex:def:dom}, Lemma~\ref{ex:lem:dom}), the asymptotic distance and the comparison along $\simeq_\Xi$ (Lemmas~\ref{ex:inp:quot}, \ref{ex:lem:quot}), the cones of pairs (Lemma~\ref{ex:lem:cone}), the digit sums (Lemma~\ref{ex:lem:digit}, Proposition~\ref{ex:prop:bd}), positivity (Lemma~\ref{fb:lem:pos}), the lower estimate of Lemma~\ref{sa:lem:lo}, and the lifts of \S\ref{lc:sss:lift} (Lemmas~\ref{l2:lem:basic}, \ref{l3:lem:order}).}

\emph{Setting.} Throughout, $p\ge7$ is a prime, $(\mathfrak W,F)$ a dense filtered space with partition points over $\overline\F_p$ and $D$ a digit filtration on it. By Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep}, $(\mathfrak W,F)$ satisfies (PC1)--(PC4); by Proposition~\ref{ex:inp:dcone}, $m_D=m_p$ and the points $\Gamma_\gamma(e)$ are centred, so Lemma~\ref{ex:lem:digit}(3) applies, and the iterated sums of digit points may be formed in any order (Remark~\ref{ex:rem:order}).

Ladders and the notation $\mathfrak E^{(i)}$, $\mathfrak p$, $\preceq$, $x^\uparrow$ are those of \S\ref{iv:sss:defs} with $p$ in place of $P$: $\mathfrak E^{(i)}$ is the set of uniform $E:\Omega_0\to\Z/p^i\Z$ and $\mathfrak p(Z)=\eta(Z)$. Lemmas~\ref{sa:lem:lo}, \ref{l2:lem:basic}, \ref{l3:lem:order}, the identity \eqref{sa:eq:homog} and Proposition~\ref{ex:inp:dcone} are used for $(\mathfrak W,F)$, $D$ and $p$ in place of $(\mathfrak W',F)$, $D$ and $P$; their proofs use only \eqref{lc:eq:adm}, (PC1)--(PC3), density (Lemmas~\ref{ex:inp:box}, \ref{ex:lem:fpair}(3)), (H2) of Lemma~\ref{md:lem:hom} and the factor points of a dense filtered space with partition points.

A pair $(\eta,l)$ is an \emph{interval pair} if \eqref{lc:eq:adm} holds; $\mathrm{lo}_{\eta,l}=l(1-\frac\eta4)$, $\mathrm{hi}_{\eta,l}=l(1+\frac\eta2)$, so $I_{\eta,l}=(\mathrm{lo}_{\eta,l},\mathrm{hi}_{\eta,l})$ and $h(\eta)=\log(\mathrm{hi}_{\eta,l}/\mathrm{lo}_{\eta,l})$ \eqref{iv:eq:width}. Let $\mathcal J$ be the set of interval pairs with $I_{\eta,l}\subseteq U_p=(2,\frac p2)$.

For a weight function $f$ vanishing outside $[1,p)$ put $\|f\|^2=\int f^2\,dm_p$; so $\kappa(f,f')\le\|f\|\,\|f'\|$ and $\kappa_1(f)\le(\log p)^{1/2}\|f\|$, as $m_p([1,p))=\log p$.

For an assignment $x$ of length $k$ and $n\ge k$ let $x^{\uparrow n}$ be the assignment of length $n$
\begin{equation}\label{gt:eq:up}
 x^{\uparrow n}(E)=x\bigl(E^{[k]}\bigr)\qquad(E\in\mathfrak E^{(n)});
\end{equation}
so $x^{\uparrow k}=x$, $x^{\uparrow(k+1)}=x^\uparrow$ and $(x^{\uparrow n})^{\uparrow n'}=x^{\uparrow n'}$ $(n\le n')$, as $(E^{[n]})^{[k]}=E^{[k]}$.

\begin{proposition}[Ladders at all interval pairs]\label{gt:inp:ladder}
In the setting above, for every interval pair $(\eta,l)$ there is a ladder on $D$ with width $\eta$ and parameter $l$.
\end{proposition}

\begin{proof}
This is Proposition~\ref{ls:prop:ladder}.
\end{proof}

\begin{proposition}[Monotonicity of ladders in the interval]\label{gt:inp:mono}
In the setting above, let $(\eta,l)$, $(\eta',l')$ be interval pairs with $I_{\eta',l'}\subseteq I_{\eta,l}$, $(L_i,q_i)_i$ a ladder on $D$ with width $\eta$ and parameter $l$, and $(L'_i,q'_i)_i$ a ladder on $D$ with width $\eta'$ and parameter $l'$. Then $L'_j\preceq L_j$ for every $j\in\N$.
\end{proposition}

Proposition~\ref{gt:inp:mono} is proved in \S\ref{gu:sss:mono}, by induction on $j$: from $L'_j\preceq L_j$, the lift $q'_j$ of the step datum of $L'$ is dominated by a lift $q$ for the step datum of $L$ with the same coefficient and weight, obtained from the subtraction at the node $6$ (Proposition~\ref{sx:inp:sub}); the projections $\mathcal K_{l'}(\rho\cdot q'_j)$ are then dominated by $\mathcal K_{l'}(\rho\cdot q)$, hence by $l'\cdot L_{j+1}$, and (St3) for $L'$, in the limit $\rho\to\infty$, gives $l'\cdot L'_{j+1}\preceq l'\cdot L_{j+1}$.

The proof of \S\ref{gu:sss:mono} uses from \S\S\ref{gt:sss:lad}--\ref{gt:sss:datum} only Lemma~\ref{gt:lem:up}, whose proof does not use Proposition~\ref{gt:inp:mono}.

\subsection{Ladder points at a common level}\label{gt:sss:lad}
We collect the relations between interval pairs (Lemma~\ref{gt:lem:int}), the passage of relations between assignments to higher levels (Lemma~\ref{gt:lem:up}), the properties of ladder points at a common level (Lemma~\ref{gt:lem:lad}), the splitting of a ladder point along adjacent intervals (Lemma~\ref{gt:lem:split}), and the lower bound for the pairing of ladder points of two interval pairs (Proposition~\ref{gt:prop:gram}), in the setting of \S\ref{gt:ss:gauss}.

\begin{lemma}[Interval pairs]\label{gt:lem:int}
\begin{enumerate}
\item For $(\eta,l)\in\mathcal J$: $2\le\mathrm{lo}_{\eta,l}<\mathrm{hi}_{\eta,l}\le\frac p2$ and $5\,\mathrm{hi}_{\eta,l}<6\,\mathrm{lo}_{\eta,l}$.
\item If $2\le a<b\le\frac p2$ and $5b<6a$, then $(\eta,l)=\bigl(\frac{4(b-a)}{2a+b},\frac{2a+b}3\bigr)\in\mathcal J$ and $I_{\eta,l}=(a,b)$.
\item For interval pairs $(\eta,l)$, $(\eta',l')$ put $a=\max(\mathrm{lo}_{\eta,l},\mathrm{lo}_{\eta',l'})$, $b=\min(\mathrm{hi}_{\eta,l},\mathrm{hi}_{\eta',l'})$. Then $I_{\eta,l}\subseteq(1,p)$, $\kappa(\gamma_{\eta,l},\gamma_{\eta',l'})=\log(b/a)$ if $a<b$ and $=0$ if $b\le a$; $\kappa(\gamma_{\eta,l},\gamma_{\eta,l})=\kappa_1(\gamma_{\eta,l})=h(\eta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $I_{\eta,l}\subseteq(2,\frac p2)$ and $\eta>0$ give the first assertion; $6(1-\frac\eta4)-5(1+\frac\eta2)=1-4\eta>0$ gives the second.

(2) $2a+b>0$, $\eta>0$, and
\[
 \eta<\frac14\iff16(b-a)<2a+b\iff5b<6a.
\]
Further $l(1-\frac\eta4)=\frac{(2a+b)-(b-a)}3=a$ and $l(1+\frac\eta2)=\frac{(2a+b)+2(b-a)}3=b$; so
\[
 l>a\ge2,\qquad 2l<2b\le p,\qquad I_{\eta,l}=(a,b)\subseteq U_p.
\]

(3) $\mathrm{lo}_{\eta,l}\ge2\cdot\frac{15}{16}>1$ and $\mathrm{hi}_{\eta,l}\le\frac p2\cdot\frac98<p$. Hence $\gamma_{\eta,l}\gamma_{\eta',l'}=\mathbb 1_{(a,b)}$ is supported in $[1,p)$, and $\kappa(\gamma_{\eta,l},\gamma_{\eta',l'})=\int_a^b\mu^{-1}d\mu$ for $a<b$. For $(\eta',l')=(\eta,l)$, $\gamma_{\eta,l}^2=\gamma_{\eta,l}$, so
\[
 \kappa(\gamma_{\eta,l},\gamma_{\eta,l})=\kappa_1(\gamma_{\eta,l})=\log(\mathrm{hi}_{\eta,l}/\mathrm{lo}_{\eta,l})=h(\eta).
\]
\end{proof}

\begin{lemma}[Levels]\label{gt:lem:up}
Let $k\le n$ and $x,y$ assignments of length $k$.
\begin{enumerate}
\item If $x$ is equivariant (centred), so is $x^{\uparrow n}$, and then $x^{\uparrow n}(E)$ is measurable with respect to $E$.
\item If $x\preceq y$, then $x^{\uparrow n}\preceq y^{\uparrow n}$. If $x(A+pA')\boxplus y(A')=x(A)\boxplus y(A')$ for all $(A,A')$ jointly uniform modulo $p^k$, then $x^{\uparrow n}(E+pE')\boxplus y^{\uparrow n}(E')=x^{\uparrow n}(E)\boxplus y^{\uparrow n}(E')$ for all $(E,E')$ jointly uniform modulo $p^n$.
\item If $x\preceq y$, then $x(E+mE')\boxplus y(E')=x(E)\boxplus y(E')$ for $m\in\N$ and $(E,E')$ jointly uniform modulo $p^k$.
\item If $x$ is equivariant and centred and $x\preceq\mathfrak p$, then $x^{\uparrow n}\preceq\mathfrak p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $h\in\mathcal G$,
\[
 h\cdot E^{[k]}=E^{[k]}\circ h^{-1}=(h\cdot E)^{[k]},
\]
so $h\cdot x^{\uparrow n}(E)=x((h\cdot E)^{[k]})=x^{\uparrow n}(h\cdot E)$; centredness is pointwise. Measurability follows from equivariance (remark after Definition~\ref{ex:def:dom}).

(2) Let $(E,E')$ be jointly uniform modulo $p^n$. The reduction $(\Z/p^n\Z)^2\to(\Z/p^k\Z)^2$ is a surjective homomorphism, so $(E^{[k]},E'^{[k]})$ is jointly uniform modulo $p^k$, and $(E+cE')^{[k]}=E^{[k]}+cE'^{[k]}$ $(c\in\Z)$. The two relations at $(E^{[k]},E'^{[k]})$ are the assertions at $(E,E')$.

(3) Induction on $m$; $m=0$ is trivial. $(E+mE',E')$ is a bijective image of $(E,E')$, hence jointly uniform, and $x\preceq y$ at $(E+mE',E')$ gives
\[
 x(E+(m+1)E')\boxplus y(E')=x(E+mE')\boxplus y(E')=x(E)\boxplus y(E').
\]

(4) Let $(E,E')$ be jointly uniform modulo $p^n$, $A=E^{[k]}$, $B=E'^{[k]}$ and $U=\lfloor\tilde E'/p^k\rfloor\bmod p^{n-k}$. The pair $(B,U)$ is a bijective image of $E'$, so it is uniform, $B$ and $U$ are independent (Lemma~\ref{ex:lem:prob}(2)) and, by (PC2),
\[
 \mathfrak p(E')=\mathfrak p((B,U))=\mathfrak p(B)\boxplus\mathfrak p(U).
\]
 $E$ is independent of $E'$, so $A$ is uniform and independent of $(B,U)$, and so is $A+B$ (Lemma~\ref{ex:lem:prob}(2)).

For $L\in\{A+B,A\}$, $x(L)$ is centred and measurable with respect to $L$, and $\mathfrak p(B)$, $\mathfrak p(U)$ are measurable with respect to $(B,U)$ (Lemma~\ref{ex:lem:basic}(2)); Lemma~\ref{ex:lem:basic}(4) gives
\[
 x(L)\boxplus\mathfrak p(E')=(x(L)\boxplus\mathfrak p(B))\boxplus\mathfrak p(U).
\]
As $(A,B)$ is jointly uniform modulo $p^k$, $x\preceq\mathfrak p$ gives $x(A+B)\boxplus\mathfrak p(B)=x(A)\boxplus\mathfrak p(B)$. Hence $x^{\uparrow n}(E+E')\boxplus\mathfrak p(E')=x^{\uparrow n}(E)\boxplus\mathfrak p(E')$.
\end{proof}

\begin{lemma}[Ladder points]\label{gt:lem:lad}
Let $(\eta,l)$ be an interval pair, $\gamma=\gamma_{\eta,l}$, $(L_i,q_i)_i$ a ladder on $D$ with width $\eta$ and parameter $l$, $j\le n$, $x=L_j^{\uparrow n}$ and $E\in\mathfrak E^{(n)}$.
\begin{enumerate}
\item $x$ is equivariant and centred, $x(\beta E)=x(E)$ for $\beta\in(\Z/p^n\Z)^\times$, $x\preceq x$ and $x\preceq\mathfrak p$.
\item $\|x(E)\|^2=j\,h(\eta)$ and $\langle\mathfrak p(E),x(E)\rangle=j\,h(\eta)=j\,\kappa_1(\gamma)$.
\item If $n\ge1$, then $x(E)\simeq_{\Xi^n(E)}\Delta^n_{\gamma^{<j}}(E)$.
\item $\langle x(E),u\rangle\ge0$ for every point $u$ measurable with respect to a variable.
\item If $y$ is an equivariant assignment of length $n$ with $x\preceq y$, then $j\,h(\eta)\le\langle x(E),y(E)\rangle$.
\item For $j\le j'\le n$, $L_j^{\uparrow n}\preceq L_{j'}^{\uparrow n}$. For $i\in\{0,1\}$, $j,j'\le n$ with $j\le j'+i$ and $(E,E')$ jointly uniform modulo $p^n$,
\[
 L_j^{\uparrow n}(E+p^iE')\boxplus L_{j'}^{\uparrow n}(E')=L_j^{\uparrow n}(E)\boxplus L_{j'}^{\uparrow n}(E').
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For $i\in\N$, (L7) gives a step datum $\mathsf O_i$ at $(D,\eta,l,L_i)$ with $L_{i+1}\in\operatorname{Lift}(1,\gamma)$ for $\mathsf O_i$ (St1), and $L_i$ satisfies (L1)--(L6) at level $i$; so the setting of \S\ref{lc:sss:lift} holds with $G=L_i$, $\mathsf O=\mathsf O_i$.

(1) By (L1), (L2), (L3) and Lemma~\ref{gt:lem:up}(1),(2); for $\beta$ a unit modulo $p^n$, its residue $\bar\beta$ modulo $p^j$ is a unit and $(\beta E)^{[j]}=\bar\beta E^{[j]}$. Lemma~\ref{l2:lem:basic}(2) for $G=L_j$ gives $L_j\preceq\mathfrak p$, and Lemma~\ref{gt:lem:up}(4) gives $x\preceq\mathfrak p$.

(2) Lemma~\ref{l2:lem:basic}(2) gives $\|L_j(E^{[j]})\|^2=j\,h(\eta)$. Let $U=\lfloor\tilde E/p^j\rfloor\bmod p^{n-j}$. As in the proof of Lemma~\ref{ex:lem:mass}, $E^{[j]}$ and $U$ are independent and $\mathfrak p(E)=\mathfrak p(U)\boxplus\mathfrak p(E^{[j]})$ (PC2); $\mathfrak p(U)$ is centred (PC1) and $x(E)$ is measurable with respect to $E^{[j]}$. (PC3) with $(x,x',y,y')=(\mathfrak p(U),0,\mathfrak p(E^{[j]}),x(E))$, Lemma~\ref{rp:lem:inner}(2), (L5) and Lemma~\ref{gt:lem:int}(3) give
\[
 \langle\mathfrak p(E),x(E)\rangle=\langle\mathfrak p(U),0\rangle+\bigl\langle\mathfrak p(E^{[j]}),L_j(E^{[j]})\bigr\rangle=j\,h(\eta)=j\,\kappa_1(\gamma).
\]

(3) By (L4) and Lemma~\ref{ex:lem:digit}(2), $L_j(E^{[j]})\simeq_{\Xi^j(E^{[j]})}\Delta^j_\gamma(E^{[j]})=\Delta^n_{\gamma^{<j}}(E)$ (for $j=0$ both points are $0$). Both points are measurable with respect to $E^{[j]}$ ((1), Lemma~\ref{ex:lem:digit}(3)); Proposition~\ref{ex:prop:bd}(d) gives the assertion.

(4) By (1), $x$ is a centred equivariant family on $\Z/p^n\Z$ with $x\preccurlyeq x$; apply Lemma~\ref{fb:lem:pos}.

(5) By (1), $x$ is equivariant, centred and $x\preceq1\cdot\mathfrak p$; $y(E)\in\mathcal C_E$ by \eqref{sa:eq:homog}. For $F\in\mathfrak E^{(n)}$ independent of $E$, $(F,E)$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), and $x\preceq y$ gives $x(F+E)\boxplus y(E)=x(F)\boxplus y(E)$. For $n\ge1$, Lemma~\ref{sa:lem:lo} with $(q,\varrho,\delta,y)=(x,1,0,y(E))$ and (2) give $j\,h(\eta)=\|x(E)\|^2\le\langle x(E),y(E)\rangle$; for $n=0$, $j=0$ and $\langle0,y(E)\rangle=0$.

(6) Let $i+1\le n$. By Lemma~\ref{l2:lem:basic}(2), $L_i^\uparrow\in\operatorname{Lift}(1,0)$ for $\mathsf O_i$, and $L_{i+1}\in\operatorname{Lift}(1,\gamma)$ with $0\le\gamma$; Lemma~\ref{l3:lem:order}(1) gives $L_i^\uparrow\preceq L_{i+1}$, and Lemma~\ref{gt:lem:up}(2) gives $L_i^{\uparrow n}\preceq L_{i+1}^{\uparrow n}$.

Starting from $L_j^{\uparrow n}\preceq L_j^{\uparrow n}$ ((1)), Lemma~\ref{ex:lem:dom}(4) (the middle assignments are centred and equivariant, by (1)) gives $L_j^{\uparrow n}\preceq L_{j'}^{\uparrow n}$ by induction on $j'\ge j$. This is the identity for $i=0$, and Lemma~\ref{gt:lem:up}(3) with $m=p$ gives it for $i=1$, $j\le j'$.

Let $j=j'+1$. Lemma~\ref{l3:lem:order}(2) for $x=L_{j'+1}\in\operatorname{Lift}(1,\gamma)$ and $\varrho=\varrho'=1$ gives $L_{j'+1}(A+pA')\boxplus L_{j'}^\uparrow(A')=L_{j'+1}(A)\boxplus L_{j'}^\uparrow(A')$ for $(A,A')$ jointly uniform modulo $p^{j'+1}$; Lemma~\ref{gt:lem:up}(2) gives the identity, as $(L_{j'}^\uparrow)^{\uparrow n}=L_{j'}^{\uparrow n}$.
\end{proof}

\begin{lemma}[Adjacent intervals]\label{gt:lem:split}
Let $(\eta,l),(\eta',l'),(\eta'',l'')\in\mathcal J$ with
\[
 \mathrm{lo}_{\eta',l'}=\mathrm{lo}_{\eta,l},\qquad \mathrm{hi}_{\eta',l'}=\mathrm{lo}_{\eta'',l''},\qquad \mathrm{hi}_{\eta'',l''}=\mathrm{hi}_{\eta,l},
\]
$L,L',L''$ ladders on $D$ at these pairs, $1\le n$, $j\le n$ and $E\in\mathfrak E^{(n)}$. Put
\[
 x=L_j^{\uparrow n}(E),\qquad x'=L'^{\uparrow n}_j(E),\qquad x''=L''^{\uparrow n}_j(E).
\]
Then $x=x'\boxplus x''$, and $\langle u,x'\rangle\le\langle u,x\rangle$, $\langle u,x''\rangle\le\langle u,x\rangle$ for every point $u$ measurable with respect to a variable.
\end{lemma}

\begin{proof}
$I_{\eta',l'},I_{\eta'',l''}\subseteq I_{\eta,l}$. By Proposition~\ref{gt:inp:mono} and Lemma~\ref{gt:lem:up}(2), $L'^{\uparrow n}_j\preceq L_j^{\uparrow n}$ and $L''^{\uparrow n}_j\preceq L_j^{\uparrow n}$; Lemma~\ref{gt:lem:lad}(5) gives $\langle x',x\rangle\ge j\,h(\eta')$, $\langle x'',x\rangle\ge j\,h(\eta'')$. Let $\Xi=\Xi^n(E)$ and $\Xi'$ as in Proposition~\ref{ex:prop:bd}(b).

By Lemma~\ref{gt:lem:lad}(3), $x'\simeq_\Xi\Delta^n_{\gamma_{\eta',l'}^{<j}}(E)$ and $x''\simeq_\Xi\Delta^n_{\gamma_{\eta'',l''}^{<j}}(E)$, digit sums split by $(\Xi,\Xi')$ with pairing $j\,\kappa(\gamma_{\eta',l'},\gamma_{\eta'',l''})=0$ (Lemma~\ref{ex:lem:digit}(3), Lemma~\ref{gt:lem:int}(3)); Lemma~\ref{ex:lem:quot} gives $\langle x',x''\rangle\le0$.

As $h(\eta)=h(\eta')+h(\eta'')$, Lemma~\ref{gt:lem:lad}(2), Lemma~\ref{rp:lem:metric}(5) and Lemma~\ref{rp:lem:inner}(3) give
\[
\begin{aligned}
 \operatorname{dist}(x,x'\boxplus x'')^2&=\|x\|^2+\|x'\|^2+\|x''\|^2+2\langle x',x''\rangle-2\langle x,x'\boxplus x''\rangle\\
 &\le j\,h(\eta)+j\,h(\eta')+j\,h(\eta'')+0-2\bigl(j\,h(\eta')+j\,h(\eta'')\bigr)=0 .
\end{aligned}
\]
For $u$ as stated, Lemma~\ref{rp:lem:inner}(3) and Lemma~\ref{gt:lem:lad}(4) give $\langle u,x\rangle=\langle u,x'\boxplus x''\rangle\ge\langle u,x'\rangle+\langle u,x''\rangle$, and $\langle u,x'\rangle\ge0$, $\langle u,x''\rangle\ge0$ by Lemma~\ref{gt:lem:lad}(4); hence $\langle u,x\rangle\ge\max(\langle u,x'\rangle,\langle u,x''\rangle)$.
\end{proof}

\begin{proposition}[Pairings of ladder points]\label{gt:prop:gram}
Let $(\eta,l),(\eta',l')\in\mathcal J$, $L$, $L'$ ladders on $D$ at these pairs, $1\le n$, $j,j'\le n$ and $E\in\mathfrak E^{(n)}$. Then
\[
 \min(j,j')\,\kappa(\gamma_{\eta,l},\gamma_{\eta',l'})\le\bigl\langle L_j^{\uparrow n}(E),L'^{\uparrow n}_{j'}(E)\bigr\rangle .
\]
\end{proposition}

\begin{proof}
Both sides are symmetric (Lemma~\ref{rp:lem:inner}(1)); let $j\le j'$. Put $\mathrm{lo}=\mathrm{lo}_{\eta,l}$, $\mathrm{hi}=\mathrm{hi}_{\eta,l}$, $v=L'^{\uparrow n}_{j'}(E)$, measurable with respect to $E$ (Lemma~\ref{gt:lem:up}(1)), and $a,b$ as in Lemma~\ref{gt:lem:int}(3). If $b\le a$, the left side is $0$ and Lemma~\ref{gt:lem:lad}(4) gives the assertion.

Let $a<b$; so $\mathrm{lo}\le a<b\le\mathrm{hi}$, and every interval $(a',b')\subseteq[\mathrm{lo},\mathrm{hi}]$ with $a'<b'$ satisfies $2\le a'$, $b'\le\frac p2$ and $5b'\le5\,\mathrm{hi}<6\,\mathrm{lo}\le6a'$ (Lemma~\ref{gt:lem:int}(1)), so it is $I_{\eta'',l''}$ for some $(\eta'',l'')\in\mathcal J$ (Lemma~\ref{gt:lem:int}(2)), which carries a ladder by Proposition~\ref{gt:inp:ladder}.

\emph{Step 1.} There are $(\eta_1,l_1)\in\mathcal J$ with $I_{\eta_1,l_1}=(a,\mathrm{hi})$ and a ladder $L^1$ at it with $\langle u,L^{1\uparrow n}_j(E)\rangle\le\langle u,L_j^{\uparrow n}(E)\rangle$ for every point $u$ measurable with respect to a variable. If $a=\mathrm{lo}$, take $L^1=L$. If $a>\mathrm{lo}$, take pairs with intervals $(\mathrm{lo},a)$ and $(a,\mathrm{hi})$ and ladders at them; Lemma~\ref{gt:lem:split} gives the inequality.

\emph{Step 2.} Likewise, there are $(\eta_2,l_2)\in\mathcal J$ with $I_{\eta_2,l_2}=(a,b)$ and a ladder $L^2$ at it with $\langle u,L^{2\uparrow n}_j(E)\rangle\le\langle u,L^{1\uparrow n}_j(E)\rangle$: take $L^2=L^1$ if $b=\mathrm{hi}$, and otherwise split $(a,\mathrm{hi})$ into $(a,b)$ and $(b,\mathrm{hi})$ and apply Lemma~\ref{gt:lem:split}.

\emph{Step 3.} $I_{\eta_2,l_2}=(a,b)\subseteq I_{\eta',l'}$. By Proposition~\ref{gt:inp:mono} and Lemma~\ref{gt:lem:up}(2), $L^{2\uparrow n}_j\preceq L'^{\uparrow n}_j$, and by Lemma~\ref{gt:lem:lad}(6), $L'^{\uparrow n}_j\preceq L'^{\uparrow n}_{j'}$; as $L'^{\uparrow n}_j$ is centred and equivariant, Lemma~\ref{ex:lem:dom}(4) gives $L^{2\uparrow n}_j\preceq L'^{\uparrow n}_{j'}$. Lemma~\ref{gt:lem:lad}(5), Steps~2 and~1 with $u=v$, and Lemma~\ref{gt:lem:int}(3) give
\[
 j\,\kappa(\gamma_{\eta,l},\gamma_{\eta',l'})=j\log\frac ba=j\,h(\eta_2)\le\langle L^{2\uparrow n}_j(E),v\rangle\le\langle L^{1\uparrow n}_j(E),v\rangle\le\langle L_j^{\uparrow n}(E),v\rangle .\qedhere
\]
\end{proof}


\subsection{Families generated by ladder points}\label{gt:sss:fam}
We define the families of points attached to a weight function (Definition~\ref{gt:def:fam}), show that the pairs of ladder points and digit sums satisfy the hypotheses of the cone Lemma~\ref{ex:lem:cone} (Lemma~\ref{gt:lem:cone}), and derive the calculus and the Gram numbers of families (Lemma~\ref{gt:lem:fam}), in the setting of \S\ref{gt:ss:gauss}.

For $n\ge1$ and $E\in\mathfrak E^{(n)}$ let $\mathcal R_E$ be the set of the pairs
\[
 \bigl(L_i^{\uparrow n}(E),\ \Delta^n_{\gamma_{\eta,l}^{<i}}(E)\bigr)\qquad\text{and}\qquad\bigl(\mathfrak p(E),\ \mathfrak p(E)\bigr),
\]
$(\eta,l)\in\mathcal J$, $(L_i,q_i)_i$ a ladder on $D$ at $(\eta,l)$, $i\le n$; let $\operatorname{Sp}(\mathcal R_E)$ be as in Lemma~\ref{ex:lem:cone}.

\begin{definition}\label{gt:def:fam}
Let $\delta$ be a weight function supported in $U_p$. A \emph{$\delta$-family} is a sequence $X=(X_j)_{j\in\N}$ of assignments $X_j$ of length $j$ such that:
\begin{enumerate}
\item[(A1)] $X_j$ is equivariant and $X_j(\beta E)=X_j(E)$ for $E\in\mathfrak E^{(j)}$, $\beta\in(\Z/p^j\Z)^\times$;
\item[(A2)] for $n\ge j,j'$, $i\in\{0,1\}$ with $j\le j'+i$ and $(E,E')$ jointly uniform modulo $p^n$,
\[
 X_j^{\uparrow n}(E+p^iE')\boxplus X_{j'}^{\uparrow n}(E')=X_j^{\uparrow n}(E)\boxplus X_{j'}^{\uparrow n}(E');
\]
\item[(A3)] for $n\ge\max(j,1)$ and $E\in\mathfrak E^{(n)}$,
\[
 \bigl(X_j^{\uparrow n}(E),\Delta^n_{\delta^{<j}}(E)\bigr)\in\operatorname{Sp}(\mathcal R_E).
\]
\end{enumerate}
\end{definition}

\begin{lemma}[Cones of ladder points]\label{gt:lem:cone}
Let $n\ge1$, $E\in\mathfrak E^{(n)}$, $\Xi=\Xi^n(E)$ and $\Xi'$ as in Proposition~\ref{ex:prop:bd}(b). Then $\Xi,\Xi'$, $\mathcal B=\mathcal B_E$ and $\mathcal R=\mathcal R_E$ satisfy the hypotheses of Lemma~\ref{ex:lem:cone}. Hence, for $(x,y),(x',y')\in\operatorname{Sp}(\mathcal R_E)$: $y\in\mathcal B_E$, $x\simeq_\Xi y$, $\langle x,x'\rangle=\langle y,y'\rangle$, and $x$ is centred.
\end{lemma}

\begin{proof}
By Proposition~\ref{ex:prop:bd}(b) and Lemma~\ref{ex:lem:digit}(3), $\Xi,\Xi'$ are opposite and $\mathcal B_E$ is a flat set of points split by $(\Xi,\Xi')$; $\mathfrak p(E)=\Delta^n_1(E)\in\mathcal B_E$ (Lemma~\ref{ex:lem:digit}(2)). Closeness holds by Lemma~\ref{gt:lem:lad}(3) and trivially for $(\mathfrak p(E),\mathfrak p(E))$. Pairings: for ladder pairs at $(\eta,l)$, $i$ and $(\eta',l')$, $i'$, Lemma~\ref{ex:lem:digit}(3) and Proposition~\ref{gt:prop:gram} give
\[
 \bigl\langle\Delta^n_{\gamma_{\eta,l}^{<i}}(E),\Delta^n_{\gamma_{\eta',l'}^{<i'}}(E)\bigr\rangle=\min(i,i')\,\kappa(\gamma_{\eta,l},\gamma_{\eta',l'})\le\bigl\langle L_i^{\uparrow n}(E),L'^{\uparrow n}_{i'}(E)\bigr\rangle ;
\]
for a ladder pair and $(\mathfrak p(E),\mathfrak p(E))$, Lemma~\ref{ex:lem:digit}(2),(3) and Lemma~\ref{gt:lem:lad}(2) give
\[
 \bigl\langle\Delta^n_{\gamma_{\eta,l}^{<i}}(E),\Delta^n_1(E)\bigr\rangle=i\,\kappa(\gamma_{\eta,l},1)=i\,\kappa_1(\gamma_{\eta,l})=\bigl\langle L_i^{\uparrow n}(E),\mathfrak p(E)\bigr\rangle ;
\]
the pair $(\mathfrak p(E),\mathfrak p(E))$ with itself gives equality. Lemma~\ref{ex:lem:cone}(1) gives the assertions on $\operatorname{Sp}(\mathcal R_E)$ except centredness. An invariant point $q$ is split by $(\Xi,\Xi')$ (proof of Proposition~\ref{ex:prop:one}(2)); for $(x,y)\in\operatorname{Sp}(\mathcal R_E)$, Lemma~\ref{ex:lem:quot} and Lemma~\ref{ex:lem:digit}(3) give $\langle x,q\rangle\le\langle y,q\rangle\le0$.
\end{proof}

\begin{lemma}[Calculus of families]\label{gt:lem:fam}
Let $\delta,\delta'$ be weight functions supported in $U_p$ and $c\ge0$.
\begin{enumerate}
\item For $(\eta,l)\in\mathcal J$ and a ladder $(L_i,q_i)_i$ on $D$ at $(\eta,l)$, $(L_j)_j$ is a $\gamma_{\eta,l}$-family.
\item $(X_j)_j$ with $X_j(E)=0$ is a $0$-family.
\item If $X$ is a $\delta$-family, then $c\cdot X=(c\cdot X_j)_j$ is a $c\delta$-family.
\item If $X$ is a $\delta$-family and $X'$ a $\delta'$-family, then $X\boxplus X'=(E\mapsto X_j(E)\boxplus X'_j(E))_j$ is a $(\delta+\delta')$-family.
\item If $X$ is a $\delta$-family and $X'$ a $\delta'$-family, then for $n\ge\max(j,j',1)$ and $E\in\mathfrak E^{(n)}$: $X_j^{\uparrow n}(E)$ is centred, $X_j^{\uparrow n}(E)\simeq_{\Xi^n(E)}\Delta^n_{\delta^{<j}}(E)$,
\[
 \bigl\langle X_j^{\uparrow n}(E),X'^{\uparrow n}_{j'}(E)\bigr\rangle=\min(j,j')\,\kappa(\delta,\delta'),\qquad \bigl\langle\mathfrak p(E),X_j^{\uparrow n}(E)\bigr\rangle=j\,\kappa_1(\delta),
\]
\[
 \operatorname{dist}\bigl(X_j^{\uparrow n}(E),X'^{\uparrow n}_j(E)\bigr)^2=\operatorname{dist}\bigl(\Delta^n_{\delta^{<j}}(E),\Delta^n_{\delta'^{<j}}(E)\bigr)^2=j\,\|\delta-\delta'\|^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) (A1) is (L1), (L2); (A2) is Lemma~\ref{gt:lem:lad}(6); (A3) holds as the pair is in $\mathcal R_E$ ($i=j\le n$).

(2) $\mathcal G$ fixes $0$; both sides of (A2) are $0\boxplus0$; $\Delta^n_{0^{<j}}(E)=0$ (Lemma~\ref{ex:lem:digit}(3) with $c=0$) and $(0,0)\in\operatorname{Sp}(\mathcal R_E)$.

(3) $h\cdot(c\cdot y)=c\cdot(h\cdot y)$ (Lemma~\ref{rp:lem:inner}(6)) gives (A1); Lemma~\ref{ex:lem:basic}(1) applied to (A2) for $X$ gives (A2); $(c\cdot X_j^{\uparrow n}(E),c\cdot\Delta^n_{\delta^{<j}}(E))\in\operatorname{Sp}(\mathcal R_E)$ and $c\cdot\Delta^n_{\delta^{<j}}(E)=\Delta^n_{(c\delta)^{<j}}(E)$ (Lemma~\ref{ex:lem:digit}(3)) give (A3). The function $c\delta$ is a weight function supported in $U_p$.

(4) (A1): $h$ commutes with $\boxplus$. (A3): $\operatorname{Sp}(\mathcal R_E)$ is closed under $\boxplus$ and $\Delta^n_{\delta^{<j}}(E)\boxplus\Delta^n_{\delta'^{<j}}(E)=\Delta^n_{(\delta+\delta')^{<j}}(E)$ (Lemma~\ref{ex:lem:digit}(3)). (A2): for $n=0$ all arguments are constant and $E+p^iE'=E$. Let $n\ge1$, $(E,E')$ jointly uniform modulo $p^n$ and $M\in\{E+p^iE',E\}$; $(M,E')$ is jointly uniform, so $M,E'$ are independent (Lemma~\ref{ex:lem:prob}(2)).

Put
\[
 \begin{gathered}
 a=X_j^{\uparrow n}(M),\qquad a'=X'^{\uparrow n}_j(M),\qquad b=X_{j'}^{\uparrow n}(E'),\\
 b'=X'^{\uparrow n}_{j'}(E').
 \end{gathered}
\]
By (A3) at $M$ and Lemma~\ref{gt:lem:cone}, $a$, $a'$ and $a\boxplus a'$ are centred, as first coordinates of pairs in $\operatorname{Sp}(\mathcal R_M)$; $a,a'$ are measurable with respect to $M$ and $b,b'$ with respect to $E'$ (Lemma~\ref{gt:lem:up}(1)). (PC3) gives $(a\boxplus a')\boxplus(b\boxplus b')=(a\boxplus b)\boxplus(a'\boxplus b')$. By (A2) for $X$ and $X'$, the right side does not change when $M=E+p^iE'$ is replaced by $M=E$.

(5) By (A3) the following three pairs belong to $\operatorname{Sp}(\mathcal R_E)$:
\[
 (X_j^{\uparrow n}(E),\allowbreak\Delta^n_{\delta^{<j}}(E)),\quad (X'^{\uparrow n}_{j'}(E),\allowbreak\Delta^n_{\delta'^{<j'}}(E)),\quad (\mathfrak p(E),\mathfrak p(E)).
\]
Lemma~\ref{gt:lem:cone} gives centredness, closeness and equality of pairings with those of the digit sums, which are, by Lemma~\ref{ex:lem:digit}(2),(3),
\[
 \bigl\langle\Delta^n_{\delta^{<j}}(E),\Delta^n_{\delta'^{<j'}}(E)\bigr\rangle=\sum_{i<\min(j,j')}\kappa(\delta,\delta')=\min(j,j')\,\kappa(\delta,\delta'),
\]
\[
 \bigl\langle\Delta^n_1(E),\Delta^n_{\delta^{<j}}(E)\bigr\rangle=j\,\kappa(1,\delta)=j\,\kappa_1(\delta).
\]
By Lemma~\ref{rp:lem:metric}(5), for both pairs of points the squared distance is $j\bigl(\kappa(\delta,\delta)+\kappa(\delta',\delta')-2\kappa(\delta,\delta')\bigr)=j\|\delta-\delta'\|^2$.
\end{proof}


\subsection{The datum}\label{gt:sss:datum}
We approximate weight functions supported in $U_p$ by sums of interval weights (Lemma~\ref{gt:lem:approx}) and construct the Gaussian datum with the ladder identity as a limit of families (Proposition~\ref{gs:inp:gauss}), in the setting of \S\ref{gt:ss:gauss}.

\begin{lemma}[Approximation by interval weights]\label{gt:lem:approx}
Let $\gamma$ be a weight function supported in $U_p$ and $\varepsilon>0$. There are finitely many $(\eta_k,l_k)\in\mathcal J$ and $c_k\ge0$ $(k<K)$ with $\bigl\|\gamma-\sum_{k<K}c_k\gamma_{\eta_k,l_k}\bigr\|^2<\varepsilon$.
\end{lemma}

\begin{proof}
$\gamma$ is measurable, bounded on $[1,p)$ and vanishes outside $U_p$, so $\gamma\in L^2(m_p)$, and $m_p$ restricted to the open interval $U_p$ is a finite Borel measure. Continuous functions with compact support in $U_p$ are dense in $L^2(U_p,m_p)$; choose such an $f$ with $\|\gamma-f\|<\frac12\sqrt\varepsilon$. As $\gamma\ge0$, $|\gamma-f^+|\le|\gamma-f|$ for $f^+=\max(f,0)$, so $\|\gamma-f^+\|<\frac12\sqrt\varepsilon$.

Choose $2<\alpha<\beta<\frac p2$ with $f^+=0$ outside $(\alpha,\beta)$, let $\omega$ be a modulus of uniform continuity of $f^+$, and choose $1<\rho<\frac65$ with $\alpha/\rho>2$, $\beta\rho<\frac p2$ and $\omega(\beta(\rho-1))^2\log p<\frac\varepsilon4$. Put $a_k=\rho^{k-1}\alpha$ and let $K$ be least with $a_K\ge\beta$.

For $k<K$: $2<a_0\le a_k<a_{k+1}\le a_K<\beta\rho<\frac p2$ and $5a_{k+1}=5\rho a_k<6a_k$; Lemma~\ref{gt:lem:int}(2) gives $(\eta_k,l_k)\in\mathcal J$ with $I_{\eta_k,l_k}=(a_k,a_{k+1})$. Put $s=\sum_{k<K}f^+(a_k)\gamma_{\eta_k,l_k}$. For $\mu\in(a_k,a_{k+1})$,
\[
 |f^+(\mu)-s(\mu)|=|f^+(\mu)-f^+(a_k)|\le\omega(a_k(\rho-1))\le\omega(\beta(\rho-1)),
\]
as $a_k<\beta$.

For $\mu\notin[a_0,a_K]$, $f^+(\mu)=s(\mu)=0$, as $a_0<\alpha$ and $a_K\ge\beta$; the points $a_k$ form a null set. As $m_p(U_p)\le\log p$,
\[
 \|f^+-s\|^2\le\omega(\beta(\rho-1))^2\log p<\frac\varepsilon4,\qquad \|\gamma-s\|<\sqrt\varepsilon.
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gs:inp:gauss}]
\emph{Step 1: approximants.} Let $\gamma$ be a weight function supported in $U_p$ and $k\in\N$. By Lemma~\ref{gt:lem:approx} with $\varepsilon=\frac1{k+1}$ there is $\delta_k=\sum_{i<K}c_i\gamma_{\eta_i,l_i}$ with $(\eta_i,l_i)\in\mathcal J$, $c_i\ge0$ and $\|\gamma-\delta_k\|^2<\frac1{k+1}$.

By Proposition~\ref{gt:inp:ladder} there are ladders $L^{(i)}$ on $D$ at $(\eta_i,l_i)$, and by Lemma~\ref{gt:lem:fam}(1)--(4), $X^k=\boxplus_{i<K}c_i\cdot L^{(i)}$ (the $0$-family if $K=0$) is a $\delta_k$-family. Fix such $(\delta_k,X^k)_{k\in\N}$ for every $\gamma$.

\emph{Step 2: limits.} Let $j\in\N$, $E\in\mathfrak E^{(j)}$, $n=\max(j,1)$ and $E^\circ\in\mathfrak E^{(n)}$ with $(E^\circ)^{[j]}=E$ ($E^\circ=E$ if $j\ge1$; any uniform $E^\circ:\Omega_0\to\F_p$ if $j=0$). By Lemma~\ref{gt:lem:fam}(5) at $E^\circ$, for every $\delta'$-family $X'$,
\begin{equation}\label{gt:eq:dist}
 \operatorname{dist}\bigl(X^k_j(E),X'_j(E)\bigr)=\sqrt j\,\|\delta_k-\delta'\|\le\sqrt j\bigl(\|\delta_k-\gamma\|+\|\gamma-\delta'\|\bigr).
\end{equation}
For $X'=X^{k'}$ the right side tends to $0$ as $k,k'\to\infty$; by Lemma~\ref{rp:lem:densecomplete}(2), the limit
\[
 Z^j_\gamma(E)=\lim_{k\to\infty}X^k_j(E)
\]
exists. For $n\ge j$ and $E\in\mathfrak E^{(n)}$, $X^{k\uparrow n}_j(E)\to Z^{j\uparrow n}_\gamma(E)$ by \eqref{gt:eq:up}. We use: $\operatorname{dist}(a\boxplus b,a'\boxplus b')\le\operatorname{dist}(a,a')+\operatorname{dist}(b,b')$ (Lemma~\ref{rp:lem:inner}(5)); the pairing is continuous, by Lemma~\ref{rp:lem:metric}(5) and $\|a\|=\operatorname{dist}(a,0)$; $h\in\mathcal G$ acts by isometries; and, by the Cauchy--Schwarz inequality, $|\kappa(\delta_k,\delta'_k)-\kappa(\gamma,\gamma')|\le\|\delta_k-\gamma\|\,\|\delta'_k\|+\|\gamma\|\,\|\delta'_k-\gamma'\|\to0$ and $|\kappa_1(\delta_k)-\kappa_1(\gamma)|\le(\log p)^{1/2}\|\delta_k-\gamma\|\to0$, for the approximants $\delta'_k$ of a second weight function $\gamma'$.

\emph{Step 3: (S1)--(S7).} (S1): for $j=0$, \eqref{gt:eq:dist} with the $0$-family gives $X^k_0(E)=0$, so $Z^0_\gamma(E)=0$. (S2): $h\cdot Z^j_\gamma(E)=\lim h\cdot X^k_j(E)=\lim X^k_j(h\cdot E)=Z^j_\gamma(h\cdot E)$ by (A1); for an invariant point $y$, $\langle Z^j_\gamma(E),y\rangle=\lim\langle X^k_j(E),y\rangle\le0$, as $X^k_j(E)=X^{k\uparrow n}_j(E^\circ)$ is centred (Lemma~\ref{gt:lem:fam}(5)). (S3): (A1). (S4): (A2) for $X^k$ and continuity of $\boxplus$. (S5): let $j\ge1$, $E\in\mathfrak E^{(j)}$ and $\Xi=\Xi^j(E)$.

By Lemma~\ref{ex:inp:quot}(1), Lemma~\ref{gt:lem:fam}(5) at $n=j$ (with $\Delta^j_{\delta_k^{<j}}=\Delta^j_{\delta_k}$) and Lemma~\ref{ex:lem:digit}(3) for the last distance,
\[
 d_\Xi\bigl(Z^j_\gamma(E),\Delta^j_\gamma(E)\bigr)\le\operatorname{dist}\bigl(Z^j_\gamma(E),X^k_j(E)\bigr)+d_\Xi\bigl(X^k_j(E),\Delta^j_{\delta_k}(E)\bigr)+\operatorname{dist}\bigl(\Delta^j_{\delta_k}(E),\Delta^j_\gamma(E)\bigr),
\]
with middle term $0$ and last term $\sqrt j\,\|\delta_k-\gamma\|$ (as in Lemma~\ref{gt:lem:fam}(5)); letting $k\to\infty$ gives $Z^j_\gamma(E)\simeq_\Xi\Delta^j_\gamma(E)$. For $j=0$ both points are $0$. (S6): for $n\ge\max(j,j',1)$ and $E\in\mathfrak E^{(n)}$, Lemma~\ref{gt:lem:fam}(5) and Step~2 give
\[
 \bigl\langle Z^j_\gamma(E^{[j]}),Z^{j'}_{\gamma'}(E^{[j']})\bigr\rangle=\lim_k\bigl\langle X^{k\uparrow n}_j(E),X'^{k\uparrow n}_{j'}(E)\bigr\rangle=\lim_k\min(j,j')\,\kappa(\delta_k,\delta'_k)=\min(j,j')\,\kappa(\gamma,\gamma'),
\]
where $X'^k$ are the families of $\gamma'$; if $j=0$ or $j'=0$, both sides vanish by (S1). (S7): for $j\ge1$ and $E\in\mathfrak E^{(j)}$, $\langle\mathfrak p(E),Z^j_\gamma(E)\rangle=\lim_kj\,\kappa_1(\delta_k)=j\,\kappa_1(\gamma)$; for $j=0$ both sides vanish by (S1). So $S=(Z^j_\gamma)$ is a Gaussian datum on $D$.

\emph{Step 4: the ladder identity.} Let $(\eta,l)$ be as stated, i.e.\ $(\eta,l)\in\mathcal J$, $\gamma=\gamma_{\eta,l}$ (a weight function supported in $U_p$), $(L_i,q_i)_i$ a ladder on $D$ at $(\eta,l)$, $j\in\N$ and $E\in\mathfrak E^{(j)}$. By Lemma~\ref{gt:lem:fam}(1), $(L_i)_i$ is a $\gamma$-family, and \eqref{gt:eq:dist} gives
\[
 \operatorname{dist}(X^k_j(E),L_j(E))=\sqrt j\,\|\delta_k-\gamma\|\to0.
\]
Hence $Z^j_\gamma(E)=L_j(E)$.
\end{proof}

By Proposition~\ref{gs:inp:gauss}, any two ladders on $D$ with the same width $\eta$ and parameter $l$, $I_{\eta,l}\subseteq U_p$, have the same points $L_j(E)$, and $Z^j_{c\gamma_{\eta,l}}=c\cdot L_j$ for $c\ge0$ (Lemma~\ref{gt:lem:fam}(3) and Step~4 of the proof, applied to the $c\gamma_{\eta,l}$-family $c\cdot L$). Proposition~\ref{gt:inp:ladder} is used in \S\S\ref{gt:sss:lad}--\ref{gt:sss:datum} only in Step~1 of the proof of Proposition~\ref{gs:inp:gauss} and in Proposition~\ref{gt:prop:gram} (and in \S\ref{gv:sss:int} in the proof of Proposition~\ref{gv:prop:int}); Proposition~\ref{gt:inp:mono} only in Lemma~\ref{gt:lem:split} and Proposition~\ref{gt:prop:gram}.


\subsection{Monotonicity of ladders in the interval}\label{gu:sss:mono}
We prove Proposition~\ref{gt:inp:mono}: we collect products of families and their domination (Lemma~\ref{gu:lem:prod}), prove the monotonicity of the operators $\mathcal K_c$ (Lemma~\ref{gu:lem:K}) and of projected interpolations (Lemma~\ref{gu:lem:interp}), transfer the companion lift of a step to the step datum of a larger interval (Lemma~\ref{gu:lem:transfer}), and conclude by induction.

We work in the setting of \S\ref{gt:ss:gauss} and use the families and their domination (Definition~\ref{ex:def:dom}, Lemmas~\ref{ex:lem:prob}, \ref{ex:lem:dom}), the projections $P_Z$ onto the cones $\mathcal C_Z$ of measurable points (Lemmas~\ref{id:lem:proj}, \ref{pg:lem:crit}, \ref{mp:inp:pind}), the lifts of \S\ref{lc:sss:lift} (Lemmas~\ref{l2:lem:basic}, \ref{l3:lem:order}, \ref{l6:lem:uniq}), the projections of lifts (Lemma~\ref{pj:lem:cut}, Proposition~\ref{pj:prop:proj}), the subtraction at the node $6$ (Proposition~\ref{sx:inp:sub}), the operators $L_\theta$, $\mathcal K_\vartheta$ of Definition~\ref{sc:def:ops} with \eqref{sc:eq:Kchoice}, the extension $\mathcal E$ with Lemma~\ref{s4:lem:mono}, the interpolation $\mathcal I$ with Lemma~\ref{zs:lem:Imor}, Proposition~\ref{s6:inp:box}, Propositions~\ref{l9:prop:calc}, \ref{lt0:prop:lines} and Lemma~\ref{gt:lem:up}.

Definition~\ref{sc:def:ops}, \eqref{sc:eq:Kchoice}, Lemma~\ref{s4:lem:mono} and Proposition~\ref{s6:inp:box} are stated for $(\mathfrak W'_P,F'_P)$; their proofs use only that it is a dense filtered space with partition points over $\overline\F_p$, $p\ge7$, and we use them for $(\mathfrak W,F)$.

\emph{Conventions.} For a finite abelian group $\Gamma$, $\preceq$ denotes the domination $\preccurlyeq$ of Definition~\ref{ex:def:dom} for families on $\Gamma$; for $\Gamma=\Z/p^i\Z$ it is \eqref{iv:eq:Le}. For families $x$ on $\Gamma$, $y$ on $\Delta$ and an additive automorphism $e$ of $\Gamma$ put
\[
 (x\otimes y)(E)=x(E_1)\boxplus y(E_2)\quad(E=(E_1,E_2)\text{ uniform in }\Gamma\times\Delta),\qquad (x\circ e)(E)=x(e\circ E);
\]
$E_1$, $E_2$ are uniform and independent (Lemma~\ref{ex:lem:prob}(2)). For assignments $x,y$ of length $i$ and $s\in\Z$ let $\varphi_s(a,b)=(a+sb,b)$ on $(\Z/p^i\Z)^2$ and $\ell_s(x,y)=(x\otimes y)\circ\varphi_s$, so $\ell_s(x,y)(E_1,E_2)=x(E_1+sE_2)\boxplus y(E_2)$; in the notation \eqref{lc:eq:line}, $\mathcal X_{x,\varrho}(E_1,E_2;s)=\ell_s(x,\varrho\cdot G^\uparrow)(E_1,E_2)$. If $Z,Z'$ are independent and $a$, $b$ are centred points measurable with respect to $Z$, $Z'$, then
\begin{equation}\label{gu:eq:cent}
 a\boxplus b\ \text{is centred},\qquad P_\ast(a)=0 :
\end{equation}
an invariant point $z$ is measurable with respect to $Z'$, and the second identity of (PC3) for $(a,0,b,z)$ gives $\langle a\boxplus b,z\rangle=\langle a\boxplus b,0\boxplus z\rangle=\langle a,0\rangle+\langle b,z\rangle\le0$; and $c=P_\ast(a)$ is invariant with $\|c\|^2=\langle a,c\rangle\le0$ (Lemma~\ref{id:lem:proj}(2)).

\begin{lemma}[Products of families]\label{gu:lem:prod}
Let $\Gamma,\Delta$ be finite abelian groups, $x,x'$ equivariant families on $\Gamma$, $y,y'$ equivariant families on $\Delta$, and $e$ an additive automorphism of $\Gamma$.
\begin{enumerate}
\item $x\otimes y$ and $x\circ e$ are equivariant; if $x,y$ are centred, so are $x\otimes y$ and $x\circ e$. Moreover $x\preceq x'$ if and only if $x\circ e\preceq x'\circ e$.
\item If $x,y$ are centred and $((A,B),(A',B'))$ is jointly uniform in $\Gamma\times\Delta$, then
\[
 \bigl(x(A)\boxplus y(B)\bigr)\boxplus\bigl(x'(A')\boxplus y'(B')\bigr)=\bigl(x(A)\boxplus x'(A')\bigr)\boxplus\bigl(y(B)\boxplus y'(B')\bigr).
\]
\item If $x,y$ are centred, $x\preceq x'$ and $y\preceq y'$, then $x\otimes y\preceq x'\otimes y'$.
\item If $x,y,y'$ are centred and $x\otimes y\preceq x'\otimes y'$, then $x\preceq x'$.
\item If $x_k$ $(k\in\N)$ are families on $\Gamma$ with $x_k\preceq x'$ and $x_k(E)\to x(E)$ for every uniform $E$, then $x\preceq x'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $h\in\mathcal G$, $h\cdot E=E\circ h^{-1}$, so $h\cdot(E_1,E_2)=(h\cdot E_1,h\cdot E_2)$ and $h\cdot(e\circ E)=e\circ(h\cdot E)$; $h$ commutes with $\boxplus$. Centredness of $x\otimes y$ is \eqref{gu:eq:cent}. $(E,E')$ is jointly uniform if and only if $(e\circ E,e\circ E')$ is (a bijective image), and $e\circ(E+E')=e\circ E+e\circ E'$; this gives the last assertion, with $e^{-1}$ for the converse.

(2) $A,B,A',B'$ are jointly independent and uniform. $x(A)$, $y(B)$ and, by \eqref{gu:eq:cent}, $x(A)\boxplus y(B)$ are centred and measurable with respect to $(A,B)$; $x'(A')$, $y'(B')$ are measurable with respect to $(A',B')$. The third identity of (PC3) for $Z=(A,B)$, $Z'=(A',B')$ and $(x(A),y(B),x'(A'),y'(B'))$ is the assertion.

(3) Let $((A,B),(A',B'))$ be jointly uniform. Then so is $((A+A',B+B'),\allowbreak(A',B'))$ (Lemma~\ref{ex:lem:prob}(2)), and $(A,A')$, $(B,B')$ are jointly uniform. By (2) twice and $x\preceq x'$, $y\preceq y'$,
\[
\begin{aligned}
 (x\otimes y)(A+A',B+B')\boxplus(x'\otimes y')(A',B')&=\bigl(x(A+A')\boxplus x'(A')\bigr)\boxplus\bigl(y(B+B')\boxplus y'(B')\bigr)\\
 &=\bigl(x(A)\boxplus x'(A')\bigr)\boxplus\bigl(y(B)\boxplus y'(B')\bigr)\\
 &=(x\otimes y)(A,B)\boxplus(x'\otimes y')(A',B').
\end{aligned}
\]

(4) Let $(A,A')$ be jointly uniform in $\Gamma$. By Lemma~\ref{ex:lem:prob}(1) there is $(B,B')$ uniform in $\Delta^2$ and independent of $(A,A')$; so $A,A',B,B'$ are jointly independent and uniform, and $((A,B),(A',B'))$ is jointly uniform. For $(F,G)\in\{(A+A',B+B'),(A,B)\}$ put $w_F=x(F)\boxplus x'(A')$ and $c_G=y(G)\boxplus y'(B')$. The hypothesis and (2) give
\begin{equation}\label{gu:eq:wc}
 w_{A+A'}\boxplus c_{B+B'}=w_A\boxplus c_B .
\end{equation}
Let $\mathcal K=\mathcal C_{(A,A')}=\mathcal C_{(A+A',A')}$ (the two pairs are functions of each other). Then $w_F\in\mathcal K$, and $c_G$ is centred \eqref{gu:eq:cent} and measurable with respect to $V=(B,B')$, which is independent of $(A,A')$.

For $k\in\mathcal K$, the second identity of (PC3) for $Z=V$, $Z'=(A,A')$ and $(c_G,0,w_F,k)$ gives $\langle w_F\boxplus c_G,k\rangle=\langle c_G\boxplus w_F,0\boxplus k\rangle=\langle w_F,k\rangle$, in particular $\langle w_F\boxplus c_G,w_F\rangle=\|w_F\|^2$.

Lemma~\ref{pg:lem:crit} gives $P_{\mathcal K}(w_F\boxplus c_G)=w_F$, and \eqref{gu:eq:wc} gives $x(A+A')\boxplus x'(A')=x(A)\boxplus x'(A')$.

(5) For $(E,E')$ jointly uniform, $E+E'$ is uniform, and Lemma~\ref{rp:lem:inner}(5) gives
\[
 x(E+E')\boxplus x'(E')=\lim_kx_k(E+E')\boxplus x'(E')=\lim_kx_k(E)\boxplus x'(E')=x(E)\boxplus x'(E').\qedhere
\]
\end{proof}

\begin{lemma}[Monotonicity of $\mathcal K_c$]\label{gu:lem:K}
Let $i\ge1$, $c\ge0$, and $x,y$ equivariant centred assignments of length $i$ with $x\preceq y$, such that $\mathcal K_cx$ and $\mathcal K_cy$ are centred. Then $\mathcal K_cx\preceq\mathcal K_cy$.
\end{lemma}

\begin{proof}
\emph{Step 1: products.} Let $F,B,V,B'\in\mathfrak E^{(i)}$ be jointly independent, $u=x(B)\boxplus c\cdot\mathfrak p(F+B)$, $v=y(B')\boxplus c\cdot\mathfrak p(V+B')$, $a=(\mathcal K_cx)(F)$, $b=(\mathcal K_cy)(V)$. We show
\begin{equation}\label{gu:eq:Kprod}
 P_{(F,V)}(u\boxplus v)=a\boxplus b .
\end{equation}
$(F,B)$ and $(V,B')$ are jointly uniform, so $a=P_F(u)$, $b=P_V(v)$ by \eqref{sc:eq:Kchoice} (which uses only the equivariance of $x$, $y$ and $\mathfrak p$). $x(B)$ and $c\cdot\mathfrak p(F+B)$ are centred ((PC1), Lemma~\ref{ex:lem:basic}(3)) and measurable with respect to the independent $B$, $F+B$ (Lemma~\ref{ex:lem:prob}(2)); so $u$ is centred \eqref{gu:eq:cent}; with $y,V,B'$ in place of $x,F,B$ ($y(B')$, $c\cdot\mathfrak p(V+B')$ centred and measurable with respect to the independent $B'$, $V+B'$), $v$ is centred; $u\in\mathcal C_{(F,B)}$, $v\in\mathcal C_{(V,B')}$, $a\in\mathcal C_F$, $b\in\mathcal C_V$, and $a,b$ are centred.

Lemma~\ref{mp:inp:pind} for $(Z_1,Z_3,Z,x_1,u)=((V,B'),(F,B),F,v,u)$ and for $(F,(V,B'),V,a,v)$ gives
\[
 P_{((V,B'),F)}(v\boxplus u)=v\boxplus a,\qquad P_{(F,V)}(a\boxplus v)=a\boxplus b .
\]
Put
\[
 w=a\boxplus b\in\mathcal K=\mathcal C_{(F,V)}\subseteq\mathcal C_{((V,B'),F)}.
\]
For $k\in\mathcal K$, Lemma~\ref{id:lem:proj}(2) twice gives $\langle u\boxplus v,k\rangle\le\langle v\boxplus a,k\rangle\le\langle w,k\rangle$. By Lemma~\ref{rp:lem:inner}(3), the second identity of (PC3) for $Z=(V,B')$, $Z'=(F,B)$, $(v,0,u,a)$ and for $Z=(F,B)$, $Z'=(V,B')$, $(u,0,v,b)$, and Lemma~\ref{id:lem:proj}(2),
\[
 \langle u\boxplus v,w\rangle\ge\langle v\boxplus u,0\boxplus a\rangle+\langle u\boxplus v,0\boxplus b\rangle=\langle u,a\rangle+\langle v,b\rangle=\|a\|^2+\|b\|^2 ,
\]
and (PC3) for $Z=F$, $Z'=V$ and $(a,a,b,b)$ ($a\boxplus a=2\cdot a$ is centred, Lemma~\ref{ex:lem:basic}(3)) gives $\|w\|^2=\|a\|^2+\|b\|^2$. Lemma~\ref{pg:lem:crit} gives \eqref{gu:eq:Kprod}.

\emph{Step 2: a domination on pairs.} For $(E,E')$ jointly uniform, $E+E'$ and $E'$ are independent, and (PC2) gives $\mathfrak p(E+E')\boxplus\mathfrak p(E')=\mathfrak p((E+E',E'))=\mathfrak p((E,E'))=\mathfrak p(E)\boxplus\mathfrak p(E')$; with Lemma~\ref{ex:lem:dom}(1), $c\cdot\mathfrak p\preceq c\cdot\mathfrak p$, and $c\cdot\mathfrak p$ is equivariant and centred.

Let $\psi(e,b)=(b,e+b)$, an additive automorphism of $(\Z/p^i\Z)^2$, and $f_x=(x\otimes c\cdot\mathfrak p)\circ\psi$, $f_y=(y\otimes c\cdot\mathfrak p)\circ\psi$, so $f_x(E,B)=x(B)\boxplus c\cdot\mathfrak p(E+B)$. Lemma~\ref{gu:lem:prod}(3),(1) gives $f_x\preceq f_y$.

\emph{Step 3.} Let $(E,D)$ be jointly uniform modulo $p^i$. By Lemma~\ref{ex:lem:prob}(1) there is $(B,B')$ uniform in $(\Z/p^i\Z)^2$ and independent of $(E,D)$; so $E,B,D,B'$ are jointly independent, and so are $E+D,B+B',D,B'$ (a bijective image). $f_x\preceq f_y$ at $((E,B),(D,B'))$ gives $u_1\boxplus v=u_0\boxplus v$ with
\[
 u_1=x(B+B')\boxplus c\cdot\mathfrak p(E+D+B+B'),\qquad u_0=x(B)\boxplus c\cdot\mathfrak p(E+B),\qquad v=y(B')\boxplus c\cdot\mathfrak p(D+B').
\]
By \eqref{gu:eq:Kprod} for $(F,B,V,B')=(E+D,B+B',D,B')$ and $(E,B,D,B')$, and $\mathcal C_{(E+D,D)}=\mathcal C_{(E,D)}$,
\[
 (\mathcal K_cx)(E+D)\boxplus(\mathcal K_cy)(D)=P_{(E,D)}(u_1\boxplus v)=P_{(E,D)}(u_0\boxplus v)=(\mathcal K_cx)(E)\boxplus(\mathcal K_cy)(D).\qedhere
\]
\end{proof}

\begin{lemma}[Monotonicity of projected interpolations]\label{gu:lem:interp}
Let $\Gamma$ be a finite abelian group, $k\ge1$, $c_1,\dots,c_k\in\Z$ pairwise distinct modulo $p$, $N=\{\bar c_1,\dots,\bar c_k\}$, $s\in\Z$ with $\bar s\notin N$, $\theta\ge0$, $X_a,Y_a$ $(1\le a\le k)$ equivariant families on $\Gamma$ and $\Phi,\Psi$ families on $\Gamma$ such that, for uniform $E$ and jointly uniform $(E,E')$ in $\Gamma$, with $X_a(E)$, $Y_a(E)$ at the node $\bar c_a$:
\begin{enumerate}
\item[(i)] $\mathcal I\bigl(N,(X_a(E)\boxplus Y_a(E'))_a;\bar s\bigr)=\mathcal I\bigl(N,(X_a(E))_a;\bar s\bigr)\boxplus\mathcal I\bigl(N,(Y_a(E'))_a;\bar s\bigr)$;
\item[(ii)] the points $U(E)=\mathcal I(N,(X_a(E))_a;\bar s)$, $\Phi(E)$ and $\Psi(E)$ are centred, $L_\theta(U(E))=\Phi(E)$, and $L_\theta\bigl(\mathcal I(N,(Y_a(E))_a;\bar s)\bigr)=\Psi(E)$;
\item[(iii)] $X_a\preceq Y_a$ for every $a$.
\end{enumerate}
Then $\Phi\preceq\Psi$.
\end{lemma}

\begin{proof}
Let $(E,E')$ be jointly uniform, $M\in\{E+E',E\}$ and $w=\mathcal I(N,(Y_a(E'))_a;\bar s)$; $(M,E')$ is jointly uniform, so $M$ is independent of $E'$. By equivariance $X_a(M)\in\mathcal C_M$ and $Y_a(E')\in\mathcal C_{E'}$, so $U(M)\in\mathcal C_M$ and $w\in\mathcal C_{E'}$ (Lemma~\ref{zs:lem:Imor}).

Proposition~\ref{s6:inp:box} for $(T,Z,u,w)=(M,E',U(M),w)$, with $L_\theta(U(M))=\Phi(M)$ centred and $P_\ast(L_\theta(w))=P_\ast(\Psi(E'))=0$ \eqref{gu:eq:cent}, gives $L_\theta(U(M)\boxplus w)=\Phi(M)\boxplus\Psi(E')$. By (i) and (iii),
\[
\begin{aligned}
 \Phi(E+E')\boxplus\Psi(E')&=L_\theta\Bigl(\mathcal I\bigl(N,(X_a(E+E')\boxplus Y_a(E'))_a;\bar s\bigr)\Bigr)\\
 &=L_\theta\Bigl(\mathcal I\bigl(N,(X_a(E)\boxplus Y_a(E'))_a;\bar s\bigr)\Bigr)=\Phi(E)\boxplus\Psi(E').
\end{aligned}\qedhere
\]
\end{proof}

\begin{lemma}[Transfer of the companion lift]\label{gu:lem:transfer}
Let $(\eta,l)$, $(\eta',l')$ be interval pairs, $j\in\N$, $G$, $G'$ assignments of length $j$ satisfying (L1)--(L6) of Definition~\ref{iv:def:ladder} for $i=j$ with width and parameter $(\eta,l)$, resp.\ $(\eta',l')$, with $G'\preceq G$, and $\mathsf O$, $\mathsf O'$ step data at $(D,\eta,l,G)$, $(D,\eta',l',G')$. Put
\[
 R'=l'(1+\frac{\eta'}2),\qquad \theta'=l'(2-\frac{\eta'}2),\qquad \tau'=\tau_{\eta',l'}.
\]

If $q'$ is a lift for $\mathsf O'$ with coefficient $R'$ and weight $\tau'$, there is a lift $q$ for $\mathsf O$ with coefficient $R'$ and weight $\tau'$ such that $q'\preceq q$.
\end{lemma}

\begin{proof}
We write $\operatorname{Lift}$, $\mathcal X$ for $\mathsf O$ (with $G^\uparrow$) and $\operatorname{Lift}'$, $\mathcal X'$ for $\mathsf O'$ (with $G'^\uparrow$); the setting of \S\ref{lc:sss:lift} holds for both. Put $N_0=\{\bar0,\bar2,\bar3\}$; as $p\ge7$, $\bar0,\bar2,\bar3,\bar6$ are distinct.

\emph{Step 1: two subtractions.} By Proposition~\ref{l9:prop:calc}(\ref{lc:inp:calc:basic}) and Lemma~\ref{l2:lem:basic}(1), $f=l'\cdot\mathcal EG\in\operatorname{Lift}(l',l')$ and $f'=l'\cdot\mathcal EG'\in\operatorname{Lift}'(l',l')$ (constant weights). Proposition~\ref{sx:inp:sub} for $\mathsf O$, $(\eta',l')$, $S=\R$, $x=f$ gives $q\in\operatorname{Lift}(R',\tau')$, and for $\mathsf O'$, $(\eta',l')$, $S=\R$, $x=f'$ gives $q^\ast\in\operatorname{Lift}'(R',\tau')$, with
\begin{equation}\label{gu:eq:sub}
\begin{aligned}
 L_{\theta'}\Bigl(\mathcal I\bigl(N_0,\mathcal X_{f,l'}(E_1,E_2;\cdot);\bar6\bigr)\Bigr)&=\mathcal X_{q,R'}(E_1,E_2;6),\\
 L_{\theta'}\Bigl(\mathcal I\bigl(N_0,\mathcal X'_{f',l'}(E_1,E_2;\cdot);\bar6\bigr)\Bigr)&=\mathcal X'_{q^\ast,R'}(E_1,E_2;6)
\end{aligned}
\end{equation}
for $(E_1,E_2)$ jointly uniform modulo $p^{j+1}$. By Lemma~\ref{l6:lem:uniq}, $q^\ast=q'$.

\emph{Step 2: domination of the lines.} By (L1), $G,G'$ are equivariant and centred; by Lemma~\ref{l2:lem:basic}(2) for $G'$, $G'\preceq\mathfrak p$. Lemma~\ref{s4:lem:mono} with $c=1$ gives $\mathcal EG'\preceq\mathcal EG$, and Lemma~\ref{gt:lem:up}(2) gives $G'^\uparrow\preceq G^\uparrow$; by Lemma~\ref{ex:lem:dom}(1), $f'\preceq f$ and $t\cdot G'^\uparrow\preceq t\cdot G^\uparrow$ $(t\ge0)$.

The assignments $f,f',q,q'$, $t\cdot G^\uparrow$, $t\cdot G'^\uparrow$ are equivariant and centred ((F1); Lemma~\ref{l2:lem:basic}(1),(2)). On $\Gamma=(\Z/p^{j+1}\Z)^2$ put, for $c\in\{0,2,3\}$,
\[
 X_c=\ell_c(f',l'\cdot G'^\uparrow),\quad Y_c=\ell_c(f,l'\cdot G^\uparrow),\quad \Phi=\ell_6(q',R'\cdot G'^\uparrow),\quad \Psi=\ell_6(q,R'\cdot G^\uparrow).
\]
By Lemma~\ref{gu:lem:prod}(1),(3), these families are equivariant and centred, and $X_c\preceq Y_c$.

\emph{Step 3: Lemma~\ref{gu:lem:interp}} for $N_0$, $s=6$, $\theta'$. Let $(E,E')$ be jointly uniform in $\Gamma$, $E=(E_1,E_2)$. Then $(E_1,E_2)$ is jointly uniform modulo $p^{j+1}$ and independent of $E'$, and $Y_c(E')\in\mathcal C_{E'}$; Proposition~\ref{lt0:prop:lines}(\ref{lt0:prop:lines:split}) for $\mathsf O'$, $x=f'$, $\varrho=l'$, $Z=E'$, $y_c=Y_c(E')$ gives (i).

For (ii): $X_c(E)=\mathcal X'_{f',l'}(E_1,E_2;c)$, $\Phi(E)=\mathcal X'_{q',R'}(E_1,E_2;6)$, $Y_c(E)=\mathcal X_{f,l'}(E_1,E_2;c)$ and $\Psi(E)=\mathcal X_{q,R'}(E_1,E_2;6)$; $U(E)$ is centred by Proposition~\ref{lt0:prop:lines}(\ref{lt0:prop:lines:cent}) for $\mathsf O'$ ($k=3$), $\Phi(E)$, $\Psi(E)$ are centred by Step~2, the second line of \eqref{gu:eq:sub} with $q^\ast=q'$ gives $L_{\theta'}(U(E))=\Phi(E)$, and the first line gives $L_{\theta'}(\mathcal I(N_0,(Y_c(E))_c;\bar6))=\Psi(E)$. (iii) is Step~2.

Hence $\Phi\preceq\Psi$. By Lemma~\ref{gu:lem:prod}(1) for $e=\varphi_6$, $q'\otimes R'\cdot G'^\uparrow\preceq q\otimes R'\cdot G^\uparrow$, and Lemma~\ref{gu:lem:prod}(4) gives $q'\preceq q$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gt:inp:mono}]
Induction on $j$. For $j=0$, $L'_0=L_0=0$ and both sides of \eqref{iv:eq:Le} are $0\boxplus0$. Let $L'_j\preceq L_j$. By (L7), $(L_j,L_{j+1},q_j)$ and $(L'_j,L'_{j+1},q'_j)$ are steps with step data $\mathsf O$ at $(D,\eta,l,L_j)$ and $\mathsf O'$ at $(D,\eta',l',L'_j)$; $L_j$, $L'_j$ satisfy (L1)--(L6) at $i=j$, and the interval pairs satisfy \eqref{lc:eq:adm}.

Put $R'=l'(1+\frac{\eta'}2)$, $\tau'=\tau_{\eta',l'}$. By (St2), $q'_j$ is a lift for $\mathsf O'$ with coefficient $R'$ and weight $\tau'$; Lemma~\ref{gu:lem:transfer} gives a lift $q$ for $\mathsf O$ with coefficient $R'$ and weight $\tau'$ and $q'_j\preceq q$.

Let $\rho\ge1$, $x=\rho\cdot q'_j$, $y=\rho\cdot q$. By (F1), Lemma~\ref{l2:lem:basic}(1) and Lemma~\ref{ex:lem:dom}(1), $x,y$ are equivariant and centred, $x\preceq y$, and $y$ is a lift for $\mathsf O$ with coefficient $\rho R'$ and weight $\rho\tau'$. By Proposition~\ref{pj:prop:proj} for $\mathsf O'$, $\mathcal K_{l'}x$ is a lift for $\mathsf O'$, so it is equivariant and centred (F1).

By Remark~\ref{fr:rem:step}, $\tau'$ vanishes outside $I_{\eta',l'}\subseteq I_{\eta,l}$ and $\rho\tau'\le\rho\frac{\eta'l'}2\le\rho R'$; with $0<l'\le R'\le\rho R'$, Lemma~\ref{pj:lem:cut} for $\mathsf O$ and $(\varrho,\beta,c)=(\rho R',\rho\tau',l')$ gives $\mathcal K_{l'}y\in\operatorname{Lift}(l',l'\wedge\rho\tau')$, equivariant and centred.

Lemma~\ref{gu:lem:K} gives $\mathcal K_{l'}x\preceq\mathcal K_{l'}y$. By (St1) and Lemma~\ref{l2:lem:basic}(1), $l'\cdot L_{j+1}\in\operatorname{Lift}(l',l'\gamma_{\eta,l})$, and $l'\wedge\rho\tau'\le l'\gamma_{\eta,l}$ on $\R$ ($\le l'$ on $I_{\eta,l}$, $=0$ outside); Lemma~\ref{l3:lem:order}(\ref{l3:lem:order:mono}) gives $\mathcal K_{l'}y\preceq l'\cdot L_{j+1}$, and Lemma~\ref{ex:lem:dom}(4) gives
\[
 \mathcal K_{l'}(\rho\cdot q'_j)\preceq l'\cdot L_{j+1}\qquad(\rho\ge1).
\]
By (St3) for $L'$, $\operatorname{dist}\bigl((\mathcal K_{l'}((k+1)\cdot q'_j))(E),l'\cdot L'_{j+1}(E)\bigr)^2\le\frac{l'^2}{k+1}\to0$ for every $E\in\mathfrak E^{(j+1)}$. Lemma~\ref{gu:lem:prod}(5) gives $l'\cdot L'_{j+1}\preceq l'\cdot L_{j+1}$, and Lemma~\ref{ex:lem:dom}(1) with $t=1/l'$ and $\frac1{l'}\cdot(l'\cdot z)=z$ (Lemma~\ref{ex:lem:basic}(1)) gives $L'_{j+1}\preceq L_{j+1}$.
\end{proof}


\subsection{The interval relations at the primes}\label{gv:sss:int}
We prove the statement of Proposition~\ref{pl:inp:int} (Proposition~\ref{gv:prop:int}) for the Gaussian data with the ladder identity of Proposition~\ref{gs:inp:gauss} (Proposition~\ref{dg:prop:datum}), with the regular bundle structure of Corollary~\ref{jt:cor:reg}, relative to the propositions behind Proposition~\ref{dg:prop:datum}.

We prove a monotonicity of the elements $\mathfrak J(N,u)$ of Proposition~\ref{jt:inp:jet} (Lemma~\ref{gv:lem:Jmono}), derive from it the relation (IM) of Definition~\ref{pl:def:int} for every Gaussian datum (Proposition~\ref{gv:prop:IM}), reduce the relation for the lines of ladder points to the standard pair of a step (Lemma~\ref{gw:lem:Jfib}, Proposition~\ref{gw:prop:line}) and prove it there (Proposition~\ref{gx:prop:std}) from node-dependent translations (Lemmas~\ref{gx:lem:transl}, \ref{gx:lem:tr}), the interpolation of members at all points (Lemma~\ref{gx:lem:memint}) and the images of the node points under the comparison map (Lemma~\ref{gx:lem:nodes}, Proposition~\ref{gx:prop:img}), with the commutation of comparison maps with interpolation off $\mathbb P^1(\F_p)$ (Proposition~\ref{gv:inp:line}, proved in \S\ref{gy:sss:lax}), and obtain (IE), (IF) from it by the ladder identity; we also prove the superadditivity (I3) of the interpolation at all points of $\mathbb P^1(K)$, the nodes included (Lemma~\ref{gw:lem:I3}).

We use the jet structure of Theorem~\ref{jt:thm:jet} ((JS1), (JS2), (JS4), (JS5) of Definition~\ref{cv:def:jet}, (JT4) and \eqref{jt:eq:JS7}), the standard pair of \S\ref{lc:sss:lift}, the renamings of Lemma~\ref{md:lem:hom} and the transport of interpolations (Lemma~\ref{mp:lem:interp}), the notation of \S\ref{pl:ss:proj} (Definitions~\ref{pl:def:triples}, \ref{pl:def:int}), the cones $\mathcal K_Z$ of measurable points (\S\ref{mp:sss:defs}), the joint cones (Lemma~\ref{mp:lem:flatE}), positivity (Lemma~\ref{mp:lem:pos}), the calculus of Gaussian data in the weight (Proposition~\ref{ex:prop:one}(3)) and the calculus of points (Lemma~\ref{rp:lem:inner}).

\begin{lemma}[Monotonicity of interpolating elements]\label{gv:lem:Jmono}
Let $\mathcal M$ be a filtered space over $K=\overline\F_p$ ($p$ odd), $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ the jet structure of Theorem~\ref{jt:thm:jet}, $N\subseteq\mathbb P^1(\F_p)$ finite, and $z=(z_v)_{v\in N}$, $r=(r_v)_{v\in N}$ points of $\mathcal M$ with
\[
 \bigl\langle r_v,\mathcal I(N,z;t)\bigr\rangle\ge0\qquad(v\in N,\ t\in K).
\]
Put $z'_v=z_v\boxplus r_v$. Then $\|\mathfrak J(N,z)\|^2\le\langle\mathfrak J(N,z),\mathfrak J(N,z')\rangle$.
\end{lemma}

\begin{proof}
Put $\xi=\mathfrak J(N,z)$, $\xi'=\mathfrak J(N,z')$. By (JT4) (Proposition~\ref{jt:inp:jet}), $H(\xi)<\infty$, $E_N(z;\xi)=\|\xi\|^2$, $\xi(t)=\mathcal I(N,z;t)$ $(t\in\mathbb P^1(K))$, and $E_N(z';\xi)\le\langle\xi',\xi\rangle$.

Let $v\in N$ and $\varepsilon>0$. By (JS2) for $r_v^\flat$ and $\xi$ there is $t\in K$ (as $K$ is infinite) with $\langle r_v^\flat(t),\xi(t)\rangle\le\langle r_v^\flat,\xi\rangle+\varepsilon$; by (JS1), $r_v^\flat(t)=r_v$, so
\[
 \langle r_v^\flat,\xi\rangle\ge\bigl\langle r_v,\mathcal I(N,z;t)\bigr\rangle-\varepsilon\ge-\varepsilon .
\]
Hence $\langle r_v^\flat,\xi\rangle\ge0$, and (JS5) gives $J_v(z'_v,\xi)\ge J_v(z_v,\xi)+\langle r_v^\flat,\xi\rangle\ge J_v(z_v,\xi)$. Summing over $v\in N$,
\[
 \|\xi\|^2=E_N(z;\xi)=\sum_{v\in N}J_v(z_v,\xi)-H(\xi)\le\sum_{v\in N}J_v(z'_v,\xi)-H(\xi)=E_N(z';\xi)\le\langle\xi',\xi\rangle .\qedhere
\]
\end{proof}

\emph{Setting for (IM).} For the rest of this subsection up to Proposition~\ref{gv:prop:IM}, assume (DS) for $(\mathfrak W',F)$, $D$, $S$, $\gamma=\gamma_U$, $\mathrm{lam}$ (Definition~\ref{mp:def:DS}); then $(\mathfrak W',F)$ satisfies (PC1)--(PC3) (Proposition~\ref{ex:inp:pcalc}(1), Lemma~\ref{ex:inp:indep}) and Proposition~\ref{ex:inp:dcone} holds for it.

Let $m\ge0$, $n=m+1$, $(X,Y):\Omega_0\to R_m^2$ jointly uniform, $A=X+Y$ and $T=(X,Y)$; then $(A,Y)$ and $(X,Y)$ are jointly uniform, and $X$, $Y$, $A$ are uniform functions of the variable $T$. The bundle structure is that of Corollary~\ref{jt:cor:reg} on $\mathfrak W'$; $\mathfrak J(u)=\mathfrak J(N_3,u)$. For weight functions $\gamma'$ supported in $U_p$ we use $x_{\gamma'}$, $y_{\gamma'}$, $u^A_{\gamma'}=u^A_{\gamma'}(X,Y)$ and $u^B_{\gamma'}=u^B_{\gamma'}(X,Y)$ of \S\ref{pl:ss:proj}:
\[
 u^A_{\gamma'}=\bigl(x_{\gamma'}(X),\ x_{\gamma'}(A)\boxplus y_{\gamma'}(Y),\ x_{\gamma'}(Y)\bigr),\qquad u^B_{\gamma'}=\bigl(x_{\gamma'}(X)\boxplus y_{\gamma'}(Y),\ x_{\gamma'}(A),\ x_{\gamma'}(Y)\bigr).
\]

\begin{lemma}[Splitting and positivity of triples]\label{gv:lem:trip}
In the setting for (IM), let $\gamma',\delta$ be weight functions supported in $U_p$, and $u\in\{u^A,u^B\}$.
\begin{enumerate}
\item $u_{\gamma'+\delta,v}=u_{\gamma',v}\boxplus u_{\delta,v}$ for $v\in N_3$.
\item $u_{\gamma',v}\in\mathcal K_T$ for $v\in N_3$, and $\mathcal I(N_3,u_{\gamma'};t)\in\mathcal K_T$ for $t\in\mathbb P^1(K)$.
\item $\langle u_{\delta,v},w\rangle\ge0$ for $v\in N_3$ and every $w\in\mathcal K_T$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $E\in\{X,Y,A\}$ the points $x_{\gamma'}(E)=G^n_{\gamma',n}(E)$ and $y_{\gamma'}(E)=G^n_{\gamma',m}(E)$ lie in the cone $\mathcal K^\circ_E$ of Proposition~\ref{ex:prop:one}(2) (written $\mathcal K_E$ there), a flat set of points measurable with respect to $E$; as $E$ is a function of $T$, $\mathcal K^\circ_E\subseteq\mathcal K_E\subseteq\mathcal K_T$ (\S\ref{mp:sss:defs}).

(1) By Proposition~\ref{ex:prop:one}(3) at level $n$, for $E\in\{X,Y,A\}$,
\[
 x_{\gamma'+\delta}(E)=x_{\gamma'}(E)\boxplus x_\delta(E),\qquad y_{\gamma'+\delta}(E)=y_{\gamma'}(E)\boxplus y_\delta(E).
\]
This gives the components $x_{\gamma'+\delta}(X)$, $x_{\gamma'+\delta}(A)$ and $x_{\gamma'+\delta}(Y)$. For the jointly uniform family $(E_0,E_1)=(A,Y)$ (resp.\ $(X,Y)$) Lemma~\ref{mp:lem:flatE}(2) with $x_0=x_{\gamma'}(E_0)$, $x'_0=x_\delta(E_0)\in\mathcal K^\circ_{E_0}$ and $x_1=y_{\gamma'}(Y)$, $x'_1=y_\delta(Y)\in\mathcal K^\circ_Y$ gives
\[
 x_{\gamma'+\delta}(E_0)\boxplus y_{\gamma'+\delta}(Y)=\bigl(x_{\gamma'}(E_0)\boxplus y_{\gamma'}(Y)\bigr)\boxplus\bigl(x_\delta(E_0)\boxplus y_\delta(Y)\bigr),
\]
the middle component of $u^A$ (resp.\ the component at $0$ of $u^B$).

(2) $\mathcal K_T$ is a closed cone, closed under $\boxplus$ (\S\ref{mp:sss:defs}); so the components lie in $\mathcal K_T$. Let $h\in\mathcal G$ with $h\cdot T=T$. As $h$ acts by an automorphism preserving normalized length, Lemma~\ref{mp:lem:interp}(3) for $\varphi=h$ (the interpolations exist by Proposition~\ref{gm:prop:satproj}(2)) gives $h\cdot\mathcal I(N_3,u_{\gamma'};t)=\mathcal I(N_3,(h\cdot u_{\gamma',v})_v;t)=\mathcal I(N_3,u_{\gamma'};t)$.

(3) Each $u_{\delta,v}$ is $G^n_{\delta,n}(E)$ or $G^n_{\delta,n}(E)\boxplus G^n_{\delta,m}(Y)$ with $E\in\{X,Y,A\}$, a function of $T$. By Lemma~\ref{mp:lem:pos} for $T$, $\langle G^n_{\delta,k}(E),w\rangle\ge0$ for $k\in\{m,n\}$, and by Lemma~\ref{rp:lem:inner}(1),(3), $\langle a\boxplus b,w\rangle\ge\langle a,w\rangle+\langle b,w\rangle$.
\end{proof}

\begin{proposition}[Relation (IM) for every Gaussian datum]\label{gv:prop:IM}
In the setting for (IM), let $\gamma'\le\gamma''$ be weight functions supported in $U_p$. Then for $u\in\{u^A,u^B\}$
\[
 \|\mathfrak J(u_{\gamma'})\|^2\le\bigl\langle\mathfrak J(u_{\gamma'}),\mathfrak J(u_{\gamma''})\bigr\rangle .
\]
In particular (IM) of Definition~\ref{pl:def:int} holds for $(\mathfrak W',F)$, $D$, $S$, $U$, every jointly uniform $(X,Y)$ and every interval pair $(\eta,l)$ with $I_{\eta,l}\subseteq U$.
\end{proposition}

\begin{proof}
$\delta=\gamma''-\gamma'$ is measurable, $\ge0$, bounded on $[1,p)$ and $0$ outside $U_p$, so a weight function supported in $U_p$, and $\gamma''=\gamma'+\delta$. By Lemma~\ref{gv:lem:trip}(1), $u_{\gamma'',v}=u_{\gamma',v}\boxplus u_{\delta,v}$; by Lemma~\ref{gv:lem:trip}(2),(3), $\langle u_{\delta,v},\mathcal I(N_3,u_{\gamma'};t)\rangle\ge0$ for $v\in N_3$, $t\in K$.

Lemma~\ref{gv:lem:Jmono} for $\mathcal M=\mathfrak W'$, $N=N_3$, $z=u_{\gamma'}$, $r=u_\delta$ gives the inequality. For (IM) take $\gamma'=\gamma^\flat_{\eta,l}$ and $\gamma''=\gamma_U$; $\gamma^\flat_{\eta,l}\le\gamma_U$ for $I_{\eta,l}\subseteq U$ (\S\ref{pl:ss:proj}), and $u_{\gamma_U}\in\{u^A(X,Y),u^B(X,Y)\}$.
\end{proof}

The relations (IE) and (IF) concern the lines of ladder points. For a ladder $(L_i,q_i)_i$ on $D$ with width $\eta$ and parameter $l$, $j\in\N$ and $(X,Y):\Omega_0\to(\Z/p^{j+1}\Z)^2$ jointly uniform, let $x=\mathrm{lo}_{\eta,l}\cdot L_{j+1}$, $y=\mathrm{lo}_{\eta,l}\cdot L_j^\uparrow$ (assignments of length $j+1$), and let $u^A(x,y)$, $u^B(x,y)$ and $w_s(x,y)$ be the triples and points of Definition~\ref{pl:def:triples} at level $m=j$ with these $x,y$ in place of $x(\cdot),y(\cdot)$:
\[
 u^A(x,y)=\bigl(x(X),\ x(X+Y)\boxplus y(Y),\ x(Y)\bigr),\quad u^B(x,y)=\bigl(x(X)\boxplus y(Y),\ x(X+Y),\ x(Y)\bigr),
\]
\[
 w_s(x,y)=\bigl(x(X)\boxplus x(Y)\bigr)\boxplus\bigl(x(X+sY)\boxplus y(Y)\bigr)\qquad(0\le s<p).
\]

\begin{lemma}[Jets with equal fibres]\label{gw:lem:Jfib}
Let $\mathcal M$ be a filtered space over $K=\overline\F_p$ ($p$ odd), $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ the jet structure of Theorem~\ref{jt:thm:jet}, $N\subseteq\mathbb P^1(\F_p)$ finite, and $u=(u_v)_{v\in N}$, $u'=(u'_v)_{v\in N}$ points of $\mathcal M$ with $\mathcal I(N,u;t)=\mathcal I(N,u';t)$ for all but finitely many $t\in K$. Then $\mathfrak J(N,u)=\mathfrak J(N,u')$.
\end{lemma}

\begin{proof}
Put $\xi=\mathfrak J(N,u)$, $\xi'=\mathfrak J(N,u')$. By (JT4), $\xi(t)=\mathcal I(N,u;t)$ and $\xi'(t)=\mathcal I(N,u';t)$ for $t\in\mathbb P^1(K)$. Let $F\subseteq K$ be finite with $\xi(t)=\xi'(t)$ for $t\in K\smallsetminus F$. For such $t$, by (JS1),
\[
 \|\xi'\|=\|\xi'(t)\|=\|\xi(t)\|=\|\xi\|,\qquad \langle\xi(t),\xi'(t)\rangle=\|\xi(t)\|^2=\|\xi\|^2 .
\]
Let $\varepsilon>0$. By (JS2) there is a finite $F_\varepsilon\subseteq K$ with $|\langle\xi(t),\xi'(t)\rangle-\langle\xi,\xi'\rangle|\le\varepsilon$ for $t\in K\smallsetminus F_\varepsilon$; as $K$ is infinite, some $t\in K\smallsetminus(F\cup F_\varepsilon)$ gives $|\|\xi\|^2-\langle\xi,\xi'\rangle|\le\varepsilon$. Hence $\langle\xi,\xi'\rangle=\|\xi\|^2=\|\xi'\|^2$ and
\[
 \operatorname{dist}(\xi,\xi')^2=\|\xi\|^2+\|\xi'\|^2-2\langle\xi,\xi'\rangle=0 .\qedhere
\]
\end{proof}

\begin{lemma}[Superadditivity at all points]\label{gw:lem:I3}
Let $\mathcal M$ be a filtered space over $K=\overline\F_p$ ($p$ odd), $\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$ the jet structure of Theorem~\ref{jt:thm:jet}, $N\subseteq\mathbb P^1(\F_p)$ finite, $u=(u_v)_{v\in N}$ points of $\mathcal M$, $t\in\mathbb P^1(K)$ (in $N$ or not) and $y$ a point of $\mathcal M$. Then
\[
 \sum_{v\in N}\langle u_v,y\rangle\le\bigl\langle\mathcal I(N,u;t),y\bigr\rangle .
\]
\end{lemma}

\begin{proof}
Let $\zeta=y^\flat\in\mathfrak B=\mathcal P(\mathfrak A(\mathcal M))$. By (JS4), $H(\zeta)=0$ and $J_v(u_v,\zeta)=\langle u_v,y\rangle$, so $E_N(u;\zeta)=\sum_v\langle u_v,y\rangle$; by (JS1), $\zeta(t)=y$. The outer inequality of \eqref{jt:eq:JS7} gives $E_N(u;\zeta)\le\langle\mathcal I(N,u;t),\zeta(t)\rangle=\langle\mathcal I(N,u;t),y\rangle$.
\end{proof}

\emph{The standard pair of a step.} Let $(\eta,l)$ be an interval pair, $(L_i,q_i)_i$ a ladder on $D$ with width $\eta$ and parameter $l$, $j\in\N$ and $x$, $y$ as above. By (L7) of Definition~\ref{iv:def:ladder}, $(L_j,L_{j+1},q_j)$ is a step; fix the step datum $\mathsf O$ at $(D,\eta,l,L_j)$ witnessing (L7) (Definition~\ref{fr:def:step}).

Then the setting of \S\ref{lc:sss:lift} holds for $G=L_j$ and $\mathsf O$ ($L_j$ satisfies (L1)--(L6) for $i=j$, and $(\eta,l)$ satisfies \eqref{lc:eq:adm}), with $(\mathfrak W,F)$ in place of $(\mathfrak W',F)$ (Remark~\ref{lc:rem:generic} and the setting of \S\ref{gt:ss:gauss}). With $\varrho=\mathrm{lo}_{\eta,l}$,
\begin{equation}\label{gw:eq:lift}
 x\in\operatorname{Lift}\bigl(\varrho,\varrho\gamma_{\eta,l}\bigr),\qquad y=\varrho\cdot G^\uparrow,\qquad G^\uparrow\in\operatorname{Lift}(1,0),
\end{equation}
by (St1), Lemma~\ref{l2:lem:basic}(1),(2). Let $(S_{e_0},S_{e_1})$ be the standard pair of \S\ref{lc:sss:lift}, jointly uniform modulo $p^{j+1}$, and put
\[
 u^A_\circ=u^A(x,y),\qquad u^B_\circ=u^B(x,y),\qquad w^\circ_s=w_s(x,y)\qquad\text{at }(X,Y)=(S_{e_0},S_{e_1}).
\]
In the notation \eqref{lc:eq:line}, $u^A_{\circ,1}=X^\circ_1$, $u^B_{\circ,0}=X^\circ_0$ and $w^\circ_s=\bigl(x(S_{e_0})\boxplus x(S_{e_1})\bigr)\boxplus X^\circ_s$.

\emph{Notation at the standard pair.} Put $\gamma=\gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}}$, $c=\mathrm{lo}_{\eta,l}=\varrho$, $b=\mathrm{hi}_{\eta,l}$, $d_v=e_0+ve_1$ $(v\in\F_p)$, $d_\infty=e_1$, $B_v=B^{\varrho\gamma}_F(d_v)$ $(v\in N_3)$, $\beta_2=2\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}})$, and $V'=G'(e_0)\boxplus G'(e_1)$.

Let $g_1\in\Gamma_j$ be as in Lemma~\ref{l6:lem:shear} ($g_1(e_0)=e_0+e_1$, $g_1(e_k)=e_k$ for $k\ge1$) and $\tau\in\Gamma_j$ the exchange of $e_0,e_1$. For $h\in\Gamma_j$ and $k\in\{0,1\}$ let $G'_{h,k}=G'(h(e_k))$ and let $\mathcal Q_{h,k}$ be the set of points of $\mathcal N$ split by the opposite pair $(G'_{h,k},n'_{h,k})$ (Lemma~\ref{l7:lem:opp}(2)); so $\mathcal Q_{1,k}=\mathcal Q'_k$ of \S\ref{lt1:sss:std}.

In this subsection the interpolation $\mathcal I(N,u;t)$ is used at all $t\in\mathbb P^1(K)$, nodes included (Proposition~\ref{gm:prop:satproj}(2)), and \eqref{lt0:eq:Imove} holds at all $t\in\mathbb P^1(K)$ by Lemma~\ref{mp:lem:interp}(3).

\begin{lemma}[Translations with node-dependent coefficients]\label{gx:lem:transl}
Let $\mathcal M$ be a filtered space over $K$, $N\subseteq\mathbb P^1(\F_p)$, $t\in\mathbb P^1(K)$, $(n,n')$ opposite points, $z=(z_v)_{v\in N}$ points split by $(n,n')$ and $c_v\ge0$ $(v\in N)$. Then $\mathcal I(N,z;t)$ is split by $(n,n')$ and
\[
 \mathcal I\bigl(N,(z_v\boxplus c_v\cdot n)_v;t\bigr)=\mathcal I(N,z;t)\boxplus\Bigl(\sum_vc_v\Bigr)\cdot n .
\]
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{pl:lem:transl}. Let $k\in\N$, $k\ge1$. By \eqref{wl:eq:scal},
\[
 k^{-1}\cdot n\boxplus k^{-1}\cdot n'=k^{-1}\cdot(n\boxplus n')=0,
\]
and by Lemma~\ref{rp:lem:inner}(1), $\langle y,k^{-1}\cdot n\rangle+\langle y,k^{-1}\cdot n'\rangle=k^{-1}(\langle y,n\rangle+\langle y,n'\rangle)$; so $(k^{-1}\cdot n,k^{-1}\cdot n')$ is opposite and splits every point split by $(n,n')$ (Lemma~\ref{gm:lem:split}(2)).

If $c_v=q_v/k$ with $q_v\in\N$, then $q_v\cdot(k^{-1}\cdot n)=c_v\cdot n$ \eqref{wl:eq:scal}, and Lemma~\ref{pl:lem:transl} for the pair $(k^{-1}\cdot n,k^{-1}\cdot n')$ and $(q_v)_v$ gives the identity. For general $c_v$ take rationals $c_{v,m}\ge0$ with $c_{v,m}\to c_v$.

By Lemma~\ref{rp:lem:inner}(5),(1), $\operatorname{dist}(y\boxplus a\cdot n,y\boxplus a'\cdot n)\le|a-a'|\,\|n\|$; with Proposition~\ref{gm:prop:satproj}(3), both sides of the identity for $(c_{v,m})_v$ converge to those for $(c_v)_v$.
\end{proof}

\begin{lemma}[Two translations]\label{gx:lem:tr}
Let $h\in\Gamma_j$, $G'_k=G'_{h,k}$ and $\mathcal Q_k=\mathcal Q_{h,k}$ $(k=0,1)$.
\begin{enumerate}
\item $\mathcal Q_k$ contains $0$, $G'_0$, $G'_1$ and $B^\psi_F(d)$ for every weight function $\psi$ and $0\ne d\in V$, and it is closed under $\boxplus$ and $t\cdot$ $(t\ge0)$; for $b\ge0$, $b\cdot G'_k$ is $\mathcal Q_k$-linear, and $(u\boxplus u')\boxplus b\cdot G'_k=u\boxplus(u'\boxplus b\cdot G'_k)$ for $u,u'\in\mathcal Q_k$.
\item Let $N\subseteq\mathbb P^1(\F_p)$, $t\in\mathbb P^1(K)$, $z_v\in\mathcal Q_0\cap\mathcal Q_1$ and $a_v,b_v\ge0$ $(v\in N)$. Then $Z=\mathcal I(N,z;t)\in\mathcal Q_0\cap\mathcal Q_1$ and
\[
 \mathcal I\bigl(N,((z_v\boxplus a_v\cdot G'_0)\boxplus b_v\cdot G'_1)_v;t\bigr)=\Bigl(Z\boxplus\bigl(\textstyle\sum_va_v\bigr)\cdot G'_0\Bigr)\boxplus\bigl(\textstyle\sum_vb_v\bigr)\cdot G'_1 .
\]
\item For $a\ge0$: $a\cdot G'(e_0+e_1)\boxplus a\cdot G'(e_1)=a\cdot V'=a\cdot G'(e_0)\boxplus a\cdot G'(e_1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $0$, $G'_k$ and closure: Lemma~\ref{gm:lem:split}(3); $G'_{1-k}\in\mathcal Q_k$: Lemma~\ref{l7:lem:opp}(3); $B^\psi_F(d)\in\mathcal Q_k$: Proposition~\ref{l7:prop:orth}(1). Linearity: Lemma~\ref{l5:lem:lin}(4) with $\alpha=b$ ($b\cdot G'_k\boxplus0\cdot n'_{h,k}=b\cdot G'_k$, Lemma~\ref{rp:lem:inner}(1),(2)); the identity is Lemma~\ref{l5:lem:lin}(2).

(2) By (1), $z_v\boxplus a_v\cdot G'_0\in\mathcal Q_0\cap\mathcal Q_1$. Lemma~\ref{gx:lem:transl} for the pair $(G'_1,n'_{h,1})$, then for $(G'_0,n'_{h,0})$, gives
\[
 \begin{aligned}\mathcal I\bigl(N,((z_v\boxplus a_v\cdot G'_0)\boxplus b_v\cdot G'_1)_v;t\bigr)&=\mathcal I\bigl(N,(z_v\boxplus a_v\cdot G'_0)_v;t\bigr)\boxplus\bigl(\textstyle\sum_vb_v\bigr)\cdot G'_1\\
 &=\Bigl(Z\boxplus\bigl(\textstyle\sum_va_v\bigr)\cdot G'_0\Bigr)\boxplus\bigl(\textstyle\sum_vb_v\bigr)\cdot G'_1,\end{aligned}
\]
and $Z\in\mathcal Q_0\cap\mathcal Q_1$ by the first assertion of Lemma~\ref{gx:lem:transl}.

(3) The second identity is \eqref{wl:eq:scal}. For the first, let $g=g_1$ be as in Lemma~\ref{l6:lem:shear}, so $g(e_0)=e_0+e_1$, $g(e_1)=e_1$. By Lemma~\ref{l2:lem:basic}(1), Lemma~\ref{l6:lem:member}(1),(2), \eqref{l6:eq:iso} on $\overline{\mathcal S_g}$ and on $\overline{\mathcal S_1}$, and Lemma~\ref{l6:lem:shear}(2) with $\varrho=\varrho'=a$,
\[
\begin{aligned}
 a\cdot G'(e_0+e_1)\boxplus a\cdot G'(e_1)&=\pi_*\bigl(a\cdot G^\uparrow(S_{g(e_0)})\boxplus a\cdot G^\uparrow(S_{e_1})\bigr)\\
 &=\pi_*\bigl(a\cdot G^\uparrow(S_{e_0})\boxplus a\cdot G^\uparrow(S_{e_1})\bigr)=a\cdot G'(e_0)\boxplus a\cdot G'(e_1)
\end{aligned}
\]
(this is the computation in the last display of the proof of Lemma~\ref{lt1:lem:val} for $v=1$, which holds for every coefficient $a\ge0$).
\end{proof}

\begin{lemma}[Interpolation of members at all points]\label{gx:lem:memint}
Let $g\in\Gamma_j$, $N\subseteq\mathbb P^1(\F_p)$ finite and nonempty, $\beta_v:\N\to\R_{\ge0}$ with finite supports and $u_v$ a $(g,\beta_v)$-member $(v\in N)$, and $t\in\mathbb P^1(K)$. Then $U=\mathcal I(N,(u_v)_v;t)$ is a $(g,\sum_v\beta_v)$-member. If $t\in\mathbb P^1(\F_p)$, then $\pi_*U=\mathcal I(N,(\pi_*u_v)_v;t)$.
\end{lemma}

\begin{proof}
Put $\beta=\sum_v\beta_v$. Let $d$ be large: $g$ is a $d$-block, $\operatorname{supp}\beta\subseteq[d]$, $u_v\in\mathcal K_d(g,\beta_v)$ and $\langle V_d,u_v\rangle=m_G\sum_l\beta_v(l)$ for all $v$.

(K1) Let $u_v$ be supported on the finite set $I_v$ with $f_{2l+1}\notin I_v$ $(l\in\N)$, and $I=\bigcup_vI_v$. If $h\in\mathcal G$ acts through a finite set disjoint from $I$, then $h\cdot u_v=u_v$, and by Lemma~\ref{mp:lem:interp}(3) for the automorphism $h$ (the interpolations exist by Proposition~\ref{gm:prop:satproj}(2), as $N\subseteq\mathbb P^1(\F_p)$ and $t\in\mathbb P^1(K)$), $h\cdot U=\mathcal I(N,(h\cdot u_v)_v;t)=U$. So $U$ is supported on $I$, and $f_{2l+1}\notin I$.

(K2) $(\eta_{I_{\iota_2}(d)},\theta_{I_{\iota_2}(d)})$ is opposite (Lemma~\ref{ex:lem:fpair}(1)), and every $u_v$ is split by it ((K2) for $u_v$); by Lemma~\ref{pl:lem:transl} for $N\subseteq\mathbb P^1(\F_p)$ and $t\in\mathbb P^1(K)$, $U$ is split by it.

(K3) Let $\mathcal Q=\mathcal Q_{\iota_1,g}$, $\operatorname{supp}\beta=\{l_1,\dots,l_r\}$, $m_i=n_{\iota_1,g,l_i}$, $m'_i=n'_{\iota_1,g,l_i}$. Each $(m_i,m'_i)$ is opposite, $m_i\in\mathcal Q$, every point of $\mathcal Q$ is split by it, and $a\cdot m_i$ is $\mathcal Q$-linear for $a\ge0$ (Lemma~\ref{l5:lem:explicit}(1), Lemma~\ref{l5:lem:lin}(4)).

For $\beta'\ge0$ with $\operatorname{supp}\beta'\subseteq\operatorname{supp}\beta$, Definition~\ref{l5:def:cone}(1) ($\beta'(l)^-=0$, $0\cdot m'_i=0$), Lemma~\ref{l5:lem:explicit}(2) and Lemma~\ref{l5:lem:lin}(2),(3) give, for $z\in\mathcal Q$,
\[
 z\boxplus v_{\iota_1}(g,\beta')=\bigl(\cdots\bigl(z\boxplus\beta'(l_1)\cdot m_1\bigr)\boxplus\cdots\bigr)\boxplus\beta'(l_r)\cdot m_r ,
\]
with partial sums in $\mathcal Q$. By (K1) and Lemma~\ref{l5:lem:explicit}(1), $u_v\in\mathcal Q$; by Lemma~\ref{pl:lem:transl}, $U\in\mathcal Q$. Lemma~\ref{gx:lem:transl}, applied $r$ times with the coefficients $(\beta_v(l_i))_v$, and the display for $z=U$, $\beta'=\beta$ give
\[
 \mathcal I\bigl(N,(u_v\boxplus v_{\iota_1}(g,\beta_v))_v;t\bigr)=\bigl(\cdots(U\boxplus\beta(l_1)\cdot m_1)\boxplus\cdots\bigr)\boxplus\beta(l_r)\cdot m_r=U\boxplus v_{\iota_1}(g,\beta).
\]
For a shear $\sigma$ for $d$, \eqref{lt0:eq:Imove} and (K3) for the $u_v$ give $\sigma\cdot(U\boxplus v_{\iota_1}(g,\beta))=U\boxplus v_{\iota_1}(g,\beta)$. So $U\in\mathcal K_d(g,\beta)$.

\emph{Pairing.} By Lemma~\ref{gw:lem:I3} for $\mathcal M=\mathfrak W$, $y=V_d$, and Proposition~\ref{l5:prop:upper} for $U$,
\[
 m_G\sum_l\beta(l)=\sum_v\langle V_d,u_v\rangle\le\langle V_d,U\rangle\le m_G\sum_l\beta(l).
\]
So $U$ is a $(g,\beta)$-member, and $\langle V_d,U\rangle=\sum_v\langle V_d,u_v\rangle$ for all large $d$; for $t\in\mathbb P^1(\F_p)$, (N4) gives $\pi_*U=\mathcal I(N,(\pi_*u_v)_v;t)$.
\end{proof}

\begin{lemma}[Node points at the standard pair]\label{gx:lem:nodes}
\begin{enumerate}
\item $u^A_{\circ,0}=x(S_{e_0})$, $u^A_{\circ,1}=X^\circ_1$, $u^A_{\circ,\infty}=x(S_{e_1})$ are $(1,\varrho\mathbb 1_{\{0\}})$-, $(1,\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}))$-, $(1,\varrho\mathbb 1_{\{1\}})$-members, and
\[
 \pi_*u^A_{\circ,0}=\varrho\cdot G'(e_0)\boxplus B_0,\qquad \pi_*u^A_{\circ,1}=B_1\boxplus\varrho\cdot V',\qquad \pi_*u^A_{\circ,\infty}=\varrho\cdot G'(e_1)\boxplus B_\infty .
\]
\item $u^B_{\circ,0}=X^\circ_0$, $u^B_{\circ,1}=x(S_{e_0+e_1})$, $u^B_{\circ,\infty}=x(S_{e_1})$ are $(g_1,\varrho(\mathbb 1_{\{0\}}+\mathbb 1_{\{1\}}))$-, $(g_1,\varrho\mathbb 1_{\{0\}})$-, $(g_1,\varrho\mathbb 1_{\{1\}})$-members, and
\[
 \pi_*u^B_{\circ,0}=B_0\boxplus\varrho\cdot V',\qquad \pi_*u^B_{\circ,1}=\varrho\cdot G'(e_0+e_1)\boxplus B_1,\qquad \pi_*u^B_{\circ,\infty}=\varrho\cdot G'(e_1)\boxplus B_\infty .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
$S_{e_0}+vS_{e_1}=S_{e_0+ve_1}$, $X^\circ_v=x(S_{e_0+ve_1})\boxplus\varrho\cdot G^\uparrow(S_{e_1})$, and $x\in\operatorname{Lift}(\varrho,\varrho\gamma)$ \eqref{gw:eq:lift}. Memberships: Lemma~\ref{l6:lem:member}(1) for $(g,i)=(1,0),(1,1),(g_1,0),(g_1,1)$ ($g_1(e_0)=e_0+e_1$, $g_1(e_1)=e_1$), and Lemma~\ref{lt1:lem:val} for $X^\circ_1$, $X^\circ_0$, with Lemma~\ref{l6:lem:shear}(1) ($\varrho=\varrho'$, $m=1$) for $X^\circ_0$ as a $g_1$-member.

Values: Lemma~\ref{l6:lem:value} for $h=1$, $h=\tau$ ($\tau(e_0)=e_1=d_\infty$) and $h=g_1$; Lemma~\ref{lt1:lem:val} for $v=1$, $v=0$.
\end{proof}

\begin{proposition}[The two interpolations at the standard pair]\label{gx:prop:img}
Let $t\in\mathbb P^1(K)$, $U^A_t=\mathcal I(N_3,u^A_\circ;t)$, $U^B_t=\mathcal I(N_3,u^B_\circ;t)$ and $Z_t=\mathcal I(N_3,(B_v)_v;t)$. Then $U^A_t$ and $U^B_t$ are $(1,\beta_2)$-members,
\[
 \mathcal I\bigl(N_3,(\pi_*u^A_{\circ,v})_v;t\bigr)=\mathcal I\bigl(N_3,(\pi_*u^B_{\circ,v})_v;t\bigr)=Z_t\boxplus2\varrho\cdot V',
\]
and, if $t\in\mathbb P^1(\F_p)$, $\pi_*U^A_t=\pi_*U^B_t=Z_t\boxplus2\varrho\cdot V'$ and $U^A_t=U^B_t$.
\end{proposition}

\begin{proof}
\emph{Members.} The weights of Lemma~\ref{gx:lem:nodes}(1), resp.\ (2), add up to $\beta_2$. Lemma~\ref{gx:lem:memint} for $g=1$, resp.\ $g=g_1$, shows that $U^A_t$ is a $(1,\beta_2)$-member and $U^B_t$ a $(g_1,\beta_2)$-member, hence a $(1,\beta_2)$-member (Lemma~\ref{l6:lem:shear}(1) with $\varrho=\varrho'=2\varrho$).

\emph{The triple $u^A_\circ$.} Let $h=1$. By Lemma~\ref{gx:lem:tr}(1), $B_v\in\mathcal Q_{1,0}\cap\mathcal Q_{1,1}$. By commutativity, $0\cdot y=0$, $y\boxplus0=y$ (Lemma~\ref{rp:lem:inner}(1),(2)) and the display in the proof of Lemma~\ref{lt1:lem:tr},
\[
\begin{aligned}
 &\pi_*u^A_{\circ,0}=(B_0\boxplus\varrho\cdot G'(e_0))\boxplus0\cdot G'(e_1),\qquad \pi_*u^A_{\circ,1}=(B_1\boxplus\varrho\cdot G'(e_0))\boxplus\varrho\cdot G'(e_1),\\
 &\pi_*u^A_{\circ,\infty}=(B_\infty\boxplus0\cdot G'(e_0))\boxplus\varrho\cdot G'(e_1).
\end{aligned}
\]
Lemma~\ref{gx:lem:tr}(2) ($\sum_va_v=\sum_vb_v=2\varrho$) and the same display for $z=Z_t\in\mathcal Q'_0\cap\mathcal Q'_1$ give $\mathcal I(N_3,(\pi_*u^A_{\circ,v})_v;t)=(Z_t\boxplus2\varrho\cdot G'(e_0))\boxplus2\varrho\cdot G'(e_1)=Z_t\boxplus2\varrho\cdot V'$.

\emph{The triple $u^B_\circ$.} Let $h=g_1$, so $G'_{h,0}=G'(e_0+e_1)$, $G'_{h,1}=G'(e_1)$. By Lemma~\ref{gx:lem:tr}(3),(1) in $\mathcal Q_{h,1}$,
\[
 \pi_*u^B_{\circ,0}=B_0\boxplus\bigl(\varrho\cdot G'_{h,0}\boxplus\varrho\cdot G'_{h,1}\bigr)=(B_0\boxplus\varrho\cdot G'_{h,0})\boxplus\varrho\cdot G'_{h,1},
\]
and $\pi_*u^B_{\circ,1}=(B_1\boxplus\varrho\cdot G'_{h,0})\boxplus0\cdot G'_{h,1}$, $\pi_*u^B_{\circ,\infty}=(B_\infty\boxplus0\cdot G'_{h,0})\boxplus\varrho\cdot G'_{h,1}$. Lemma~\ref{gx:lem:tr}(2), then (1) and (3) with $a=2\varrho$, give
\[
 \mathcal I\bigl(N_3,(\pi_*u^B_{\circ,v})_v;t\bigr)=(Z_t\boxplus2\varrho\cdot G'_{h,0})\boxplus2\varrho\cdot G'_{h,1}=Z_t\boxplus\bigl(2\varrho\cdot G'_{h,0}\boxplus2\varrho\cdot G'_{h,1}\bigr)=Z_t\boxplus2\varrho\cdot V'.
\]
\emph{Points of $\mathbb P^1(\F_p)$.} Lemma~\ref{gx:lem:memint} gives $\pi_*U^A_t=\mathcal I(N_3,(\pi_*u^A_{\circ,v})_v;t)$ and $\pi_*U^B_t=\mathcal I(N_3,(\pi_*u^B_{\circ,v})_v;t)$. Both are $Z_t\boxplus2\varrho\cdot V'$, and $U^A_t,U^B_t\in\mathcal S_1$; \eqref{l6:eq:iso} gives $U^A_t=U^B_t$.
\end{proof}

At $t\in K\smallsetminus\F_p$ the condition of (N4) is not available. There we use the following property of comparison maps (Definition~\ref{fr:def:comp}), proved in \S\ref{gy:sss:lax}.

\begin{proposition}[Interpolation under comparison maps]\label{gv:inp:line}
Let $p$ be odd, $K=\overline\F_p$, $\mathcal M$, $\mathcal M'$ filtered spaces over $K$, $\pi:\mathcal M\to\mathcal M'$ a comparison map, $C\subseteq\mathbb P^1(\F_p)$ with $1\le|C|\le3$, $z=(z_v)_{v\in C}$ points of $\mathcal M$, $t\in\mathbb P^1(K)\smallsetminus C$, and
\[
 S=\|\mathcal I(C,z;t)\|,\qquad S'=\|\mathcal I(C,(\pi_*z_v)_v;t)\|.
\]
Then $S\le S'$ and
\[
 \operatorname{dist}\bigl(\pi_*\mathcal I(C,z;t),\ \mathcal I(C,(\pi_*z_v)_v;t)\bigr)\le\sqrt{2S(S'-S)}+\sqrt{S'^2-S^2}.
\]
In particular, if $S'\le S$, then $\pi_*\mathcal I(C,z;t)=\mathcal I(C,(\pi_*z_v)_v;t)$.
\end{proposition}

\begin{proof}
See \S\ref{gy:sss:lax}, after Lemma~\ref{gy:lem:E}.
\end{proof}

\begin{proposition}[Lines of ladder points at the standard pair]\label{gx:prop:std}
In the setting of \S\ref{gt:ss:gauss}, let $(\eta,l)$ be an interval pair, $(L_i,q_i)_i$ a ladder on $D$ with width $\eta$ and parameter $l$, $j\in\N$, $x=\mathrm{lo}_{\eta,l}\cdot L_{j+1}$, $y=\mathrm{lo}_{\eta,l}\cdot L_j^\uparrow$, and $u^A_\circ$, $u^B_\circ$, $w^\circ_s$ as above. Then:
\begin{enumerate}
\item $\mathcal I(N_3,u^A_\circ;t)=\mathcal I(N_3,u^B_\circ;t)$ for all $t\in\mathbb P^1(K)$;
\item $\operatorname{dist}\bigl(\mathcal I(N_3,u^A_\circ;\bar s),\,w^\circ_s\bigr)^2\le2(\eta l)^2h(\eta)$ for $s\in\{0,1,\dots,p-1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $t\in\mathbb P^1(\F_p)$ this is Proposition~\ref{gx:prop:img}. Let
\[
 t\in\mathbb P^1(K)\smallsetminus\mathbb P^1(\F_p),\qquad u\in\{u^A_\circ,u^B_\circ\},\qquad t_0=\bar2\in\mathbb P^1(\F_p).
\]
By Lemma~\ref{pl:lem:normconst} in $\mathfrak W$ and in $\mathcal N$, Proposition~\ref{gx:prop:img} at $t_0$ and \eqref{l4:eq:pilip},
\[
 \|\mathcal I(N_3,(\pi_*u_v)_v;t)\|=\|\mathcal I(N_3,(\pi_*u_v)_v;t_0)\|=\|\pi_*\mathcal I(N_3,u;t_0)\|=\|\mathcal I(N_3,u;t_0)\|=\|\mathcal I(N_3,u;t)\|.
\]
Proposition~\ref{gv:inp:line} for $\pi:\mathfrak W\to\mathcal N$, $C=N_3$ ($S'=S$) gives $\pi_*U^A_t=\mathcal I(N_3,(\pi_*u^A_{\circ,v})_v;t)$ and $\pi_*U^B_t=\mathcal I(N_3,(\pi_*u^B_{\circ,v})_v;t)$, which agree by Proposition~\ref{gx:prop:img}; as $U^A_t,U^B_t\in\mathcal S_1$, \eqref{l6:eq:iso} gives $U^A_t=U^B_t$.

(2) Let $0\le s<p$, $U=U^A_{\bar s}$ and $w=w^\circ_s$.

\emph{The point $U$.} By \eqref{lc:eq:adm}, $\eta<\frac14$, so $3c-2b=l(1-\frac74\eta)>0$. Put $\lambda_1=\mu\gamma$, $\lambda_3=(3c-\mu)\gamma$. By Lemma~\ref{lt3:lem:field} (stated for $N\subseteq\mathsf P$) for $N=N_3$, $k=3$, $\theta=c$ ($\theta\le c$, $3\theta\ge2b$), $\Phi_B(c\gamma;N_3,\bar s)=B^{\lambda_3}_F(d_{\bar s})\boxplus B^{\lambda_1}_F(e_1)$.

By Proposition~\ref{wl:inp:field}(2) with $y_v=0$ (Lemmas~\ref{wm:lem:bsplit}(3), \ref{wl:lem:zero}), $Z_{\bar s}=\Phi_B(c\gamma;N_3,\bar s)$. By Proposition~\ref{gx:prop:img}, $U$ is a $(1,\beta_2)$-member and
\[
 \pi_*U=\Phi\boxplus2\varrho\cdot V',\qquad \Phi=B^{\lambda_3}_F(d_{\bar s})\boxplus B^{\lambda_1}_F(e_1).
\]
\emph{The point $w$.} By Lemma~\ref{wl:lem:pairs} for the pairs $(\bar s,\infty)$, $(0,\infty)$, through $\phi_*$ as in the proof of Lemma~\ref{lt3:lem:field}, $B_{\bar s}\boxplus B_\infty=V^{c\gamma}_B=B_0\boxplus B_\infty$; Lemma~\ref{l6:lem:core} for $x'=x$, $m=s$, $(L,L')=(S_{e_0},S_{e_1})$ gives $x(S_{e_0})\boxplus x(S_{e_1})=x(E)\boxplus x(E')$ with $E=S_{e_0}+sS_{e_1}$, $E'=S_{e_1}$. $(E,E')$ is jointly uniform, so $E,E'$ are independent (Lemma~\ref{ex:lem:prob}(2)); the values of the equivariant assignments $x$, $2\cdot x$, $y$, $x\boxplus y$ at $E$ (resp.\ $E'$) are measurable with respect to $E$ (resp.\ $E'$); $x(E)\boxplus x(E)=(2\cdot x)(E)$ (Lemma~\ref{rp:lem:inner}(2)) and $x(E)$ are centred, by (F1) for $x$ and for $2\cdot x\in\operatorname{Lift}(2\varrho,2c\gamma)$ (Lemma~\ref{l2:lem:basic}(1)). (PC3) gives
\[
 w=\bigl(x(E)\boxplus x(E')\bigr)\boxplus\bigl(x(E)\boxplus y(E')\bigr)=(2\cdot x)(E)\boxplus(x\boxplus y)(E'),
\]
with $x\boxplus y\in\operatorname{Lift}(2\varrho,c\gamma)$ (Lemma~\ref{lt2:lem:box}, $y\in\operatorname{Lift}(\varrho,0)$). Lemma~\ref{lt3:lem:val} for $(2\cdot x,x\boxplus y)$, coefficient $2\varrho$ and $v=s$: $w$ is a $(1,\beta_2)$-member and
\[
 \pi_*w=\Psi\boxplus2\varrho\cdot V',\qquad \Psi=B^{2c\gamma}_F(d_{\bar s})\boxplus B^{c\gamma}_F(e_1).
\]
\emph{Distance.} By \eqref{l6:eq:iso} with Lemma~\ref{rp:lem:metric}(5), then Lemma~\ref{rp:lem:inner}(5) (with $1\cdot u=u$), $\lambda_3-2c\gamma=(c-\mu)\gamma$, $\lambda_1-c\gamma=(\mu-c)\gamma$, Lemma~\ref{wm:lem:gram}(1) and $m_B=m_p$ (Proposition~\ref{pj:inp:datum}),
\[
 \operatorname{dist}(U,w)=\operatorname{dist}(\pi_*U,\pi_*w)\le\operatorname{dist}(\Phi,\Psi)\le2\Bigl(\int_c^b\frac{(\mu-c)^2}\mu\,d\mu\Bigr)^{1/2}\le2\Bigl(\frac{(b-c)^3}{3c}\Bigr)^{1/2}\le c\,\eta\sqrt{2h(\eta)},
\]
the last step as follows: with $r=b/c=\frac{4+2\eta}{4-\eta}=e^{h(\eta)}$, $r-1=\frac{3\eta}{4-\eta}\le\frac45\eta$ (as $\eta<\frac14$), $r\le\frac65$ and $h(\eta)=\log r\ge1-\frac1r\ge\frac56(r-1)$, so
\[
 2(r-1)^3\le\tfrac{32}{25}\eta^2(r-1)\le\tfrac52\eta^2(r-1)\le3\eta^2h(\eta)\ \Longrightarrow\ 4\Bigl(\frac{(b-c)^3}{3c}\Bigr)=\frac{4c^2(r-1)^3}3\le2c^2\eta^2h(\eta).
\]
As $c<l$, $\operatorname{dist}(U,w)^2\le2c^2\eta^2h(\eta)\le2(\eta l)^2h(\eta)$.
\end{proof}

\begin{proposition}[Lines of ladder points]\label{gw:prop:line}
In the setting of \S\ref{gt:ss:gauss}, let $(\eta,l)$ be an interval pair, $(L_i,q_i)_i$ a ladder on $D$ with width $\eta$ and parameter $l$, $j\in\N$, $(X,Y):\Omega_0\to(\Z/p^{j+1}\Z)^2$ jointly uniform, and $x$, $y$ as above. With the bundle structure of Corollary~\ref{jt:cor:reg} on $\mathfrak W$:
\begin{enumerate}
\item $\mathfrak J(u^A(x,y))=\mathfrak J(u^B(x,y))$;
\item $\operatorname{dist}\bigl(\mathcal I(N_3,u^A(x,y);\bar s),\,w_s(x,y)\bigr)^2\le2(\eta l)^2h(\eta)$ for $s\in\{0,1,\dots,p-1\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
$(X,Y)$ and $(S_{e_0},S_{e_1})$ are uniform on $(\Z/p^{j+1}\Z)^2$ and depend on finite sets, so they have the same joint law, and (H2) of Lemma~\ref{md:lem:hom} gives $\sigma\in\mathcal G$ with $\sigma\cdot X=S_{e_0}$, $\sigma\cdot Y=S_{e_1}$ (Step~2 of the proof of Proposition~\ref{lt0:prop:lines} with $Z$ constant). For $c\in\Z$, $X+cY$ is uniform (Lemma~\ref{ex:lem:prob}(2)) and $\sigma\cdot(X+cY)=S_{e_0}+cS_{e_1}$.

By \eqref{gw:eq:lift} and (F1), $x$ and $G^\uparrow$ are equivariant; $\sigma$ acts on points by an isometry commuting with $\boxplus$ and $t\cdot$ (Lemma~\ref{rp:lem:inner}(6)), so $\sigma\cdot y(E)=\varrho\cdot G^\uparrow(\sigma\cdot E)=y(\sigma\cdot E)$ for uniform $E$, and
\[
 \sigma\cdot u^A_v(x,y)=u^A_{\circ,v},\qquad \sigma\cdot u^B_v(x,y)=u^B_{\circ,v}\quad(v\in N_3),\qquad \sigma\cdot w_s(x,y)=w^\circ_s\quad(0\le s<p).
\]
$\sigma$ acts on $\mathfrak W$ by an automorphism preserving normalized length; by Lemma~\ref{mp:lem:interp}(1),(3) (the interpolations exist by Proposition~\ref{gm:prop:satproj}(2)), $\sigma$ is injective on points and, for $t\in\mathbb P^1(K)$,
\[
 \sigma\cdot\mathcal I\bigl(N_3,u^A(x,y);t\bigr)=\mathcal I(N_3,u^A_\circ;t),\qquad \sigma\cdot\mathcal I\bigl(N_3,u^B(x,y);t\bigr)=\mathcal I(N_3,u^B_\circ;t).
\]
(1) By Proposition~\ref{gx:prop:std}(1) and the injectivity of $\sigma$, $\mathcal I(N_3,u^A(x,y);t)=\mathcal I(N_3,u^B(x,y);t)$ for all $t\in K$. Lemma~\ref{gw:lem:Jfib} for $\mathcal M=\mathfrak W$ and $N=N_3$ gives
\[
 \mathfrak J(u^A(x,y))=\mathfrak J(N_3,u^A(x,y))=\mathfrak J(N_3,u^B(x,y))=\mathfrak J(u^B(x,y)).
\]

(2) As $\sigma$ is an isometry on points, Proposition~\ref{gx:prop:std}(2) gives
\[
 \operatorname{dist}\bigl(\mathcal I(N_3,u^A(x,y);\bar s),w_s(x,y)\bigr)=\operatorname{dist}\bigl(\mathcal I(N_3,u^A_\circ;\bar s),w^\circ_s\bigr)\le\sqrt2\,\eta l\,h(\eta)^{1/2}.\qedhere
\]
\end{proof}

\begin{proposition}[Interval relations for the data at $P$]\label{gv:prop:int}
Let $(P,\tau)\in\mathcal S$ with $p=P\ge7$, let $(\mathfrak W'_P,F'_P)$, $D_P$ and $S_P$ be as in Proposition~\ref{dg:prop:datum}, with $S_P$ satisfying the identity of Proposition~\ref{gs:inp:gauss} for $D_P$, and $U=U_{\rm int}$.

Then (D-int) (Definition~\ref{pl:def:int}) holds at every level $m\ge0$ for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$ and $U$, with the regular bundle structure of Corollary~\ref{jt:cor:reg} on $\mathfrak W'_P$. Thus the statement of Proposition~\ref{pl:inp:int} holds under these hypotheses.
\end{proposition}

\begin{proof}
By Remark~\ref{mp:rem:effect}, (DS) holds for $(\mathfrak W'_P,F'_P)$, $D_P$, $S_P$, $\gamma=\gamma_{\rm int}=\gamma_U$ and $\mathrm{lam}=\lambda$. By Corollary~\ref{jt:cor:reg} the bundle structure is regular. Let $m\ge0$, $n=m+1$, $(X,Y):\Omega_0\to R_m^2$ jointly uniform and $(\eta,l)$ an interval pair with $I_{\eta,l}\subseteq U\subseteq U_p$. (IM) is Proposition~\ref{gv:prop:IM}.

For (IE), (IF): $(\eta,l)$ satisfies \eqref{lc:eq:adm}; by Proposition~\ref{gt:inp:ladder} for $(\mathfrak W'_P,F'_P)$ and $D_P$ there is a ladder $(L_i,q_i)_i$ on $D_P$ with width $\eta$ and parameter $l$. Put $c=\mathrm{lo}_{\eta,l}>0$, so $\gamma^\flat=\gamma^\flat_{\eta,l}=c\gamma_{\eta,l}$ with $\gamma_{\eta,l}=\mathbb 1_{I_{\eta,l}}$. For $k\in\N$ and uniform $E:\Omega_0\to\Z/p^k\Z$,
\[
 Z^k_{\gamma^\flat}(E)=c\cdot Z^k_{\gamma_{\eta,l}}(E)=c\cdot L_k(E):
\]
the second identity is that of Proposition~\ref{gs:inp:gauss}; the first is Proposition~\ref{ex:prop:one}(3) at level $k$ (with $G^k_{\cdot,k}=Z^k_\cdot$) for $k\ge1$, and (S1) for $k=0$. Hence, for uniform $E:\Omega_0\to\Z/p^n\Z$, by Definition~\ref{mp:def:datum} and \eqref{gt:eq:up},
\[
 x_{\gamma^\flat}(E)=Z^n_{\gamma^\flat}(E)=c\cdot L_{m+1}(E)=x(E),\qquad y_{\gamma^\flat}(E)=Z^m_{\gamma^\flat}\bigl(E^{[m]}\bigr)=c\cdot L_m\bigl(E^{[m]}\bigr)=y(E),
\]
with $x=c\cdot L_{m+1}$, $y=c\cdot L_m^\uparrow$ as before Lemma~\ref{gw:lem:Jfib} for $j=m$. All arguments in Definition~\ref{pl:def:triples} ($X$, $Y$, $X+Y$, $X+sY$) are uniform, so
\[
 \begin{gathered}
 u^A_{\gamma^\flat}(X,Y)=u^A(x,y),\qquad u^B_{\gamma^\flat}(X,Y)=u^B(x,y),\\
 w_{s,\gamma^\flat}(X,Y)=w_s(x,y).
 \end{gathered}
\]
Proposition~\ref{gw:prop:line}(1), (2) for $(\mathfrak W'_P,F'_P)$, $D_P$, the ladder $(L_i,q_i)_i$, $j=m$ and $(X,Y)$ are (IE) and (IF).
\end{proof}


\subsection{Transport of jets along comparison maps}\label{gy:sss:lax}
We prove Proposition~\ref{gv:inp:line}. A comparison map $\pi$ (Definition~\ref{fr:def:comp}) satisfies $t\,\pi(A)\subseteq\pi(tA)$ and $\pi(t^{-1}B)\subseteq t^{-1}\pi(B)$, so the images $\pi(\mathfrak b_e)$ of a graded system form a multiplicative family, in general not a graded system, and the maps $\varphi_\natural$ of Proposition~\ref{j2:prop:ops}(3) are not available; as $\pi(A+B)\supseteq\pi A+\pi B$, $\pi$ is not a lax map in the sense of Definition~\ref{ly:def:lax} either.

We saturate the images (Lemma~\ref{gy:lem:sys}), obtain a monotone map $\pi^\natural$ of bundle lattices which preserves $\operatorname{val}$, does not increase degrees and whose fibres approximate $\pi(x(s))$ cofinitely, $\mathrm d\bigl((\pi^\natural x)(s),\pi(x(s))\bigr)\to0$ (Lemma~\ref{gy:lem:lat}), prove that the energies $E_N$ do not decrease under $\pi^\natural$ (Lemma~\ref{gy:lem:E}), and combine this with (JT4) of Proposition~\ref{jt:inp:jet} and the jet identity outside the nodes (Proposition~\ref{jx:inp:taylor}).

We use the graded systems, their saturations and fibres (\S\ref{j2:sss:sys}), the bundle lattice $\mathfrak A(\mathcal M)$ and the degree (\S\ref{j2:sss:alat}, Definition~\ref{j2:def:deg}, Proposition~\ref{j2:prop:H}), the jet functionals (\S\S\ref{j4:sss:lat}, \ref{j4:sss:pt}) and the energies of \S\ref{j4:sss:js6}.

Throughout, $p$ is odd, $K=\overline\F_p$, $\pi:\mathcal M\to\mathcal M'$ is a comparison map of filtered spaces over $K$ with lattices $\mathfrak L$, $\mathfrak L'$ and normalized lengths $\lambda$, $\lambda'$, $\mathfrak A=\mathfrak A(\mathcal M)$, $\mathfrak A'=\mathfrak A(\mathcal M')$, and $\mathfrak B=\mathcal P(\mathfrak A)$, $\mathfrak B'=\mathcal P(\mathfrak A')$ carry the jet structures of Theorem~\ref{jt:thm:jet}.

For a finite $N\subseteq\mathbb P^1(K)$, points $z=(z_v)_{v\in N}$ and $\xi$ with $H(\xi)<\infty$, $E_N(z;\xi)=\sum_{v\in N}J_v(z_v,\xi)-H(\xi)$, and $\pi_*z=(\pi_*z_v)_v$. By Lemma~\ref{c0:lem:lambda}(3), $\lambda'(\pi0)=0$ gives $\pi(0)=0$. As $A+B=\sigma(A\times B)$ for the sum matrix $\sigma$, $\pi A+\pi B=\sigma(\pi A\times\pi B)=\sigma\pi(A\times B)\subseteq\pi(A+B)$; with monotonicity, the preservation of $\lambda$ and Lemma~\ref{c0:lem:lambda}(2), for $A,B\in\mathfrak L$
\begin{equation}\label{gy:eq:d}
 \lambda'(\pi A\cap\pi B)\ge\lambda(A\cap B),\qquad \lambda'(\pi A+\pi B)\le\lambda(A+B),\qquad \mathrm d(\pi A,\pi B)\le\mathrm d(A,B).
\end{equation}
For finite families, $\pi(\prod_iA_i)=\prod_i\pi(A_i)$. By Lemma~\ref{rp:lem:monotone}, $\operatorname{law}(\pi_*y)=\operatorname{law}(y)$, so $\|\pi_*y\|=\|y\|$, and $\pi_*(\vartheta\cdot y)=\vartheta\cdot\pi_*y$ $(\vartheta\ge0)$.

\begin{lemma}[Transported systems]\label{gy:lem:sys}
Let $\mathfrak b$ be a regular graded system on $\mathcal M$, $v=\operatorname{val}(\mathfrak b)$, $a_e=\pi(\mathfrak b_e)$ $(e\ge0)$, and let $\pi^\natural\mathfrak b=\hat a$ be the saturation of Lemma~\ref{j2:lem:sat}.
\begin{enumerate}
\item $a$ is multiplicative; $\pi^\natural\mathfrak b$ is a regular graded system on $\mathcal M'$ with $\pi(\mathfrak b_e)\subseteq(\pi^\natural\mathfrak b)_e$, $\operatorname{val}(\pi^\natural\mathfrak b)=v$ and $\deg(\pi^\natural\mathfrak b)\le\deg(\mathfrak b)$.
\item For every finite $T\subseteq\mathbb P^1(K)$, $\sum_{s\in T}\mathrm d\bigl((\pi^\natural\mathfrak b)(s),\pi(\mathfrak b(s))\bigr)\le2\deg(\mathfrak b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $\ell\in S_1$ the multiplication by $\ell$ is a matrix over $K$, so by Lemma~\ref{j2:lem:sys}(1) $\ell a_e\subseteq\pi(\ell\mathfrak b_e)\subseteq\pi(\mathfrak b_{e+1})=a_{e+1}$. By Lemma~\ref{j2:lem:sat}(1), $\hat a$ is a graded system with $a_e\subseteq\hat a_e$, and $q^{-1}a_{e+t}\subseteq\hat a_e$ for $q\in\mathcal H\cap S_t$.

For $s\in\mathbb P^1(K)$ and $n\ge0$, $\operatorname{ev}_s$ is a matrix over $K$ and $\operatorname{ev}_s\mathfrak b_n\subseteq\mathfrak b(s)$ (Lemma~\ref{j2:lem:sys}(2)); hence
\begin{equation}\label{gy:eq:ev}
 \operatorname{ev}_sa_n\subseteq\pi(\operatorname{ev}_s\mathfrak b_n)\subseteq\pi(\mathfrak b(s)),\qquad \lambda'(\operatorname{ev}_sa_n)\le\lambda'(\pi(\mathfrak b(s)))=v .
\end{equation}
By Lemma~\ref{j2:lem:sat}(2), Lemma~\ref{j2:lem:sys}(3) and $\lambda'(a_e)=\lambda(\mathfrak b_e)$,
\begin{equation}\label{gy:eq:two}
 ev-\deg(\mathfrak b)\le\lambda(\mathfrak b_e)=\lambda'(a_e)\le\lambda'(\hat a_e)\le ev .
\end{equation}
So $\lambda'(\hat a_e)/e\to v$, i.e.\ $\operatorname{val}(\hat a)=v$ (Lemma~\ref{j2:lem:sys}(3)), and
\[
 \deg(\hat a)=\sup_e(ev-\lambda'(\hat a_e))\le\deg(\mathfrak b).
\]

(2) Let $s\in\mathbb P^1(K)$ and $\ell\in S_1$ with $\ell(s)\ne0$. As $\operatorname{ev}_s(\ell f)=\ell(s)\operatorname{ev}_sf$ and $\ell a_n\subseteq a_{n+1}$, $(\operatorname{ev}_sa_n)_n$ increases; let $G(s)=\bigvee_n\operatorname{ev}_sa_n$, so $\lambda'(G(s))=\lim_n\lambda'(\operatorname{ev}_sa_n)$ (Lemma~\ref{c0:lem:lambda}(6)).

By \eqref{gy:eq:ev}, $G(s)\subseteq\pi(\mathfrak b(s))$, and $G(s)\subseteq\hat a(s)$ as $\operatorname{ev}_sa_n\subseteq\operatorname{ev}_s\hat a_n$. Both spaces have length $v$ (Lemma~\ref{j2:lem:sys}(2) with part~(1), and $\lambda'\circ\pi=\lambda$), so by Lemma~\ref{c0:lem:lambda}(2)
\[
 \mathrm d\bigl(\hat a(s),\pi(\mathfrak b(s))\bigr)=2v-2\lambda'\bigl(\hat a(s)\cap\pi(\mathfrak b(s))\bigr)\le2\bigl(v-\lambda'(G(s))\bigr).
\]
Let $t=|T|$, $q=\prod_{s\in T}l_s$ and $e\ge0$. Lemma~\ref{j2:lem:fib} for $A=a_{e+t}$, $\lambda'(\operatorname{ev}_sa_{e+t})\le\lambda'(G(s))$, $q^{-1}a_{e+t}\subseteq\hat a_e$ and \eqref{gy:eq:two} give
\[
 (e+t)v-\deg(\mathfrak b)\le\lambda'(a_{e+t})\le\sum_{s\in T}\lambda'(G(s))+\lambda'(\hat a_e)\le\sum_{s\in T}\lambda'(G(s))+ev,
\]
i.e.\ $\sum_{s\in T}(v-\lambda'(G(s)))\le\deg(\mathfrak b)$.
\end{proof}

\begin{lemma}[Transport on the bundle lattice]\label{gy:lem:lat}
For every $x\in\mathfrak A$ there is a unique $\pi^\natural x\in\mathfrak A'$ such that $\mathrm d\bigl((\pi^\natural x)(s),\pi(x(s))\bigr)$ tends to $0$ cofinitely. For $x,y\in\mathfrak A$:
\begin{enumerate}
\item $\pi^\natural$ is monotone, $\operatorname{val}(\pi^\natural x)=\operatorname{val}(x)$, $\pi^\natural W^\flat=W'^\flat$ and $\pi^\natural0^\flat=0^\flat$;
\item $\pi^\natural(\mathfrak b^{[f]})=(\pi^\natural\mathfrak b)^{[f]}$ for regular $\mathfrak b$ and $f\in\N$;
\item $\mathrm d_{\mathfrak A'}(\pi^\natural x,\pi^\natural y)\le\mathrm d_{\mathfrak A}(x,y)$;
\item $\deg(\pi^\natural x)\le\deg(x)$.
\end{enumerate}
For $\xi\in\mathfrak B$ let $\pi^\natural\xi$ have the steps $\pi^\natural(\xi_{\ge a})$. Then $\pi^\natural\xi\in\mathfrak B'$, $\operatorname{law}(\pi^\natural\xi)=\operatorname{law}(\xi)$, $\|\pi^\natural\xi\|=\|\xi\|$, $\operatorname{dist}(\pi^\natural\xi,\pi^\natural\eta)\le\operatorname{dist}(\xi,\eta)$ $(\eta\in\mathfrak B)$ and $H(\pi^\natural\xi)\le H(\xi)$.
\end{lemma}

\begin{proof}
\emph{Existence.} Let $x\in\mathfrak A$, $g(s)=\pi(x(s))$ and $\varepsilon>0$. Choose $f\in\N$ and a regular $\mathfrak b$ with $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon/2$ for all $s$ (Definition~\ref{j2:def:A}); $c=(\pi^\natural\mathfrak b)^{[f]}\in\mathfrak A'$ by Lemma~\ref{gy:lem:sys}(1) and Lemma~\ref{j2:lem:A1}(1). With $s'=\operatorname{Fr}^{-f}(s)$, Lemma~\ref{lem:symdist}(1) and \eqref{gy:eq:d},
\begin{equation}\label{gy:eq:approx}
 \mathrm d(c(s),g(s))\le\mathrm d\bigl((\pi^\natural\mathfrak b)(s'),\pi(\mathfrak b(s'))\bigr)+\mathrm d\bigl(\mathfrak b^{[f]}(s),x(s)\bigr),
\end{equation}
and the first term is $\le\varepsilon/2$ for all but finitely many $s$ by Lemma~\ref{gy:lem:sys}(2), as $\operatorname{Fr}^{-f}$ is bijective. Lemma~\ref{j2:lem:A1}(7) gives $b\in\mathfrak A'$ with $\mathrm d(b(s),g(s))\to0$ cofinitely.

\emph{Uniqueness.} If $b,b'\in\mathfrak A'$ both have this property, then $\mathrm d(b(s),b'(s))\to0$ cofinitely, so by Lemma~\ref{j2:lem:A1}(6) $\mathrm d(b(s),b'(s))\le\varepsilon$ for all $s$ and all $\varepsilon>0$, and $b=b'$.

(2) For $x=\mathfrak b^{[f]}$ the second term of \eqref{gy:eq:approx} vanishes; so $c$ has the property, and $c=\pi^\natural x$.

(1) If $x\le y$, then $\pi(x(s))\subseteq\pi(y(s))$, and by \eqref{eq:relrules} and $\operatorname{rel}\le\mathrm d$ (Lemma~\ref{c0:lem:lambda}(2)),
\[
 \operatorname{rel}'\bigl((\pi^\natural x)(s),(\pi^\natural y)(s)\bigr)\le\mathrm d\bigl((\pi^\natural x)(s),\pi(x(s))\bigr)+\mathrm d\bigl(\pi(y(s)),(\pi^\natural y)(s)\bigr)\longrightarrow0
\]
cofinitely; Lemma~\ref{j2:lem:A1}(6) gives $\pi^\natural x\le\pi^\natural y$. By Lemma~\ref{j2:lem:A1}(2) and Lemma~\ref{lem:symdist}(1), $|\operatorname{val}(\pi^\natural x)-\operatorname{val}(x)|=|\lambda'((\pi^\natural x)(s))-\lambda'(\pi(x(s)))|\le\mathrm d((\pi^\natural x)(s),\pi(x(s)))$ for every $s$, and the right side is arbitrarily small for suitable $s$, as $\mathbb P^1(K)$ is infinite.

As $\pi(W)=W'$ and $\pi(0)=0$, $W'^\flat$ and $0^\flat$ have the defining property for $W^\flat$ and $0^\flat$.

(3) By (1), $\pi^\natural x\vee\pi^\natural y\le\pi^\natural(x\vee y)$ and $\pi^\natural(x\wedge y)\le\pi^\natural x\wedge\pi^\natural y$, so by (1) and Definition~\ref{j2:def:deg}
\[
 \mathrm d_{\mathfrak A'}(\pi^\natural x,\pi^\natural y)\le\operatorname{val}(\pi^\natural(x\vee y))-\operatorname{val}(\pi^\natural(x\wedge y))=\mathrm d_{\mathfrak A}(x,y).
\]

(4) Let $\varepsilon>0$ and $(f,\mathfrak b)$ with $\mathrm d(x(s),\mathfrak b^{[f]}(s))\le\varepsilon$ for all $s$. By (2), Lemma~\ref{lem:symdist}(1) and \eqref{gy:eq:d}, for $\delta>0$ and all but finitely many $s$
\[
 \mathrm d\bigl((\pi^\natural x)(s),(\pi^\natural\mathfrak b)^{[f]}(s)\bigr)\le\mathrm d\bigl((\pi^\natural x)(s),\pi(x(s))\bigr)+\mathrm d\bigl(x(s),\mathfrak b^{[f]}(s)\bigr)+\mathrm d\bigl(\pi(\mathfrak b^{[f]}(s)),(\pi^\natural\mathfrak b^{[f]})(s)\bigr)\le\varepsilon+2\delta;
\]
by Lemma~\ref{j2:lem:A1}(6) this holds for all $s$, and $\delta\to0$ gives the bound $\varepsilon$ for all $s$. So $(f,\pi^\natural\mathfrak b)$ is a pair within $\varepsilon$ of $\pi^\natural x$, and $p^{-f}\deg(\pi^\natural\mathfrak b)\le p^{-f}\deg(\mathfrak b)$ by Lemma~\ref{gy:lem:sys}(1). Hence $I_{\pi^\natural x}(\varepsilon)\le I_x(\varepsilon)$ for all $\varepsilon$, and $\deg(\pi^\natural x)\le\deg(x)$.

\emph{Points.} $\mathfrak A$, $\mathfrak A'$ are length lattices (Lemma~\ref{jt:lem:blat}(1)), and $\pi^\natural$ is monotone with $\operatorname{val}\circ\pi^\natural=\operatorname{val}$ by (1); Lemma~\ref{jt:lem:transfer} (Lemma~\ref{rp:lem:monotone} and \eqref{jt:eq:monprod}) gives the assertions on points except the last, and by (4) $H(\pi^\natural\xi)=\int_\R\deg(\pi^\natural(\xi_{\ge a}))\,da\le\int_\R\deg(\xi_{\ge a})\,da=H(\xi)$.
\end{proof}

\begin{lemma}[Energies under transport]\label{gy:lem:E}
Let $N\subseteq\mathbb P^1(K)$ be finite, $z=(z_v)_{v\in N}$ points of $\mathcal M$ and $\xi\in\mathfrak B$ with $H(\xi)<\infty$. Then $H(\pi^\natural\xi)<\infty$ and
\[
 E_N(z;\xi)\le E_N(\pi_*z;\pi^\natural\xi),
\]
with the jet functionals and the degree of $\mathfrak B'$ on the right.
\end{lemma}

\begin{proof}
$H(\pi^\natural\xi)\le H(\xi)$ by Lemma~\ref{gy:lem:lat}. Let $r=|N|$.

\emph{Step 1: systems.} Let $R\ge1$, $w=(w_v)_{v\in N}$ with $R$-bounded points $w_v$ of $\mathcal M$, and $S_w$ as in Lemma~\ref{j4:lem:energy}(1); as $\pi(W)=W'$ and $\pi(0)=0$, the points $\pi_*w_v$ are $R$-bounded. We claim $S_w(\mathfrak b)\le S_{\pi_*w}(\pi^\natural\mathfrak b)$ for regular $\mathfrak b$.

By Lemma~\ref{j4:lem:energy}(1) ($q=2R$, charts $(\ell_v,m_v)$ at $v\in N$), for every regular graded system $\mathfrak b$, $S_w(\mathfrak b)=\int_{R-1}^R\lim_{e\to\infty}g_e(\mathfrak b,a)\,da$ with $g_e$, $D_e(a)=T_e^{-1}(\prod_vX_v(a))$ as there, the limit existing for $R-1<a\le R$.

Let $D'_e(a)$, $g'_e$ be formed in $\mathcal M'$ with $\pi_*w$ and the same charts. As $T_e$ is a matrix over $K$ and $\pi$ preserves products,
\[
 \pi(D_e(a))\subseteq T_e^{-1}\pi\Bigl(\prod_vX_v(a)\Bigr)=T_e^{-1}\Bigl(\prod_v\prod_{i<q}\pi\bigl((w_v)_{\ge a-i}\bigr)\Bigr)=D'_e(a).
\]
With Lemma~\ref{gy:lem:sys}(1), $\pi(\mathfrak b_e\cap D_e(a))\subseteq(\pi^\natural\mathfrak b)_e\cap D'_e(a)$, so $\lambda(\mathfrak b_e\cap D_e(a))\le\lambda'((\pi^\natural\mathfrak b)_e\cap D'_e(a))$; as $\operatorname{val}(\pi^\natural\mathfrak b)=\operatorname{val}(\mathfrak b)$, $g_e(\mathfrak b,a)\le g'_e(\pi^\natural\mathfrak b,a)$. Let $e\to\infty$ and integrate.

\emph{Step 2: elements of $\mathfrak A$.} Let the $z_v$ be bounded, and on $\mathfrak A^{\mathrm f}$, $\mathfrak A'^{\mathrm f}$ (the elements of finite degree) put $E(x)=\sum_vJ_v(z_v,x)-\deg(x)$ and $E'(x')=\sum_vJ_v(\pi_*z_v,x')-\deg(x')$. By Lemma~\ref{gy:lem:lat}(4), $\pi^\natural(\mathfrak A^{\mathrm f})\subseteq\mathfrak A'^{\mathrm f}$; we claim $E(x)\le E'(\pi^\natural x)$.

For $f\in\N$ and regular $\mathfrak b$ put $E_f(\mathfrak b)=\sum_vJ_v(z_v,\mathfrak b^{[f]})-p^{-f}\deg(\mathfrak b)$ and $E'_f(\mathfrak b')=\sum_vJ_v(\pi_*z_v,\mathfrak b'^{[f]})-p^{-f}\deg(\mathfrak b')$. By Lemma~\ref{j4:lem:energy}(2), $E_f(\mathfrak b)=p^{-f}S_w(\mathfrak b)$ and $E'_f(\pi^\natural\mathfrak b)=p^{-f}S_{\pi_*w}(\pi^\natural\mathfrak b)$ for the nodes $\operatorname{Fr}^{-f}(v)$ and $w_{\operatorname{Fr}^{-f}(v)}=p^f\cdot z_v$, as $p^f\cdot\pi_*z_v=\pi_*(p^f\cdot z_v)$; by Step~1, $E_f(\mathfrak b)\le E'_f(\pi^\natural\mathfrak b)$.

Let $x\in\mathfrak A^{\mathrm f}$. By Lemma~\ref{j4:lem:degsub}(2) there are $f_k\in\N$ and regular $\mathfrak b_k$ with $x_k=\mathfrak b_k^{[f_k]}$, $\mathrm d_{\mathfrak A}(x_k,x)\le\frac1k$ and $p^{-f_k}\deg(\mathfrak b_k)\le\deg(x)+\frac1k$.

By Lemma~\ref{gy:lem:lat}(2), (3), $\pi^\natural x_k=(\pi^\natural\mathfrak b_k)^{[f_k]}$ and $\mathrm d_{\mathfrak A'}(\pi^\natural x_k,\pi^\natural x)\le\frac1k$, and $\deg(\pi^\natural x_k)\le p^{-f_k}\deg(\pi^\natural\mathfrak b_k)$ by Lemma~\ref{j4:lem:degsub}(1). Hence
\[
 E'(\pi^\natural x_k)\ge E'_{f_k}(\pi^\natural\mathfrak b_k)\ge E_{f_k}(\mathfrak b_k)\ge\sum_vJ_v(z_v,x_k)-\deg(x)-\tfrac1k .
\]
The functions $J_v(z_v,\cdot)$, $J_v(\pi_*z_v,\cdot)$ are continuous for $\mathrm d_{\mathfrak A}$, $\mathrm d_{\mathfrak A'}$ (Proposition~\ref{j4:prop:lat}(2)), and $\deg(\pi^\natural x)\le\liminf_k\deg(\pi^\natural x_k)$ (Proposition~\ref{j2:prop:H}(1)); so
\[
 \begin{aligned}E'(\pi^\natural x)&\ge\lim_k\sum_vJ_v(\pi_*z_v,\pi^\natural x_k)-\liminf_k\deg(\pi^\natural x_k)=\limsup_kE'(\pi^\natural x_k)\\&\ge\sum_vJ_v(z_v,x)-\deg(x)=E(x).\end{aligned}
\]

\emph{Step 3: step-finite points.} Let the $z_v$ be bounded and $\xi$ step-finite and bounded with steps in $\mathfrak A^{\mathrm f}$. By Lemma~\ref{gy:lem:lat}(1), (4), $\pi^\natural\xi$ is step-finite and bounded with steps in $\mathfrak A'^{\mathrm f}$. By Lemma~\ref{j4:lem:energy}(3), in $\mathcal M$ and in $\mathcal M'$,
\[
 E_N(z;\xi)=\int_\R\bigl(E(\xi_{\ge a})-[a\le0]E(W^\flat)\bigr)\,da,\qquad E_N(\pi_*z;\pi^\natural\xi)=\int_\R\bigl(E'(\pi^\natural\xi_{\ge a})-[a\le0]E'(W'^\flat)\bigr)\,da .
\]
By Proposition~\ref{j4:prop:lat}(4) and Proposition~\ref{j2:prop:H}(2), $E(W^\flat)=\sum_v\langle z_v,\mathbf 1_W\rangle$ and $E'(W'^\flat)=\sum_v\langle\pi_*z_v,\mathbf 1_{W'}\rangle$, and $\langle y,\mathbf 1_W\rangle=\int_\R(\lambda(y_{\ge a})-[a\le0])\,da$ depends only on $\operatorname{law}(y)$ (Definition~\ref{j3:def:Jsys}); so $E(W^\flat)=E'(W'^\flat)$, and Step~2 gives $E_N(z;\xi)\le E_N(\pi_*z;\pi^\natural\xi)$.

\emph{Step 4: general $\xi$.} Let the $z_v$ be bounded, and let $\xi_k$ be step-finite bounded points with steps in $\mathfrak A^{\mathrm f}$, $\operatorname{dist}(\xi_k,\xi)\le\frac1k$ and $H(\xi_k)\le H(\xi)$ (Lemma~\ref{j4:lem:approxH}). Put $\Sigma(\zeta)=\sum_vJ_v(z_v,\zeta)$ on $\mathfrak B$ and $\Sigma'(\zeta')=\sum_vJ_v(\pi_*z_v,\zeta')$ on $\mathfrak B'$; they are continuous by Theorem~\ref{j4:thm:J}(1).

By Lemma~\ref{gy:lem:lat}, $\operatorname{dist}(\pi^\natural\xi_k,\pi^\natural\xi)\le\frac1k$, and $H(\pi^\natural\xi)\le\liminf_kH(\pi^\natural\xi_k)$ by Proposition~\ref{j2:prop:H}(4). With Step~3,
\[
 E_N(\pi_*z;\pi^\natural\xi)\ge\limsup_k\bigl(\Sigma'(\pi^\natural\xi_k)-H(\pi^\natural\xi_k)\bigr)\ge\limsup_kE_N(z;\xi_k)\ge\lim_k\Sigma(\xi_k)-H(\xi)=E_N(z;\xi).
\]

\emph{Step 5: general $z$.} For $R\ge1$, the $R$-bounded points $z_v^{(R)}$ of Definition~\ref{j4:def:Jpt} satisfy $\pi_*(z_v^{(R)})=(\pi_*z_v)^{(R)}$, as $\pi(W)=W'$ and $\pi(0)=0$. Apply Step~4 to $(z^{(R)}_v)_v$ and let $R\to\infty$ (Definition~\ref{j4:def:Jpt}(2)).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gv:inp:line}]
Put $u'=\pi_*z$, $\mathfrak J=\mathfrak J(C,z)\in\mathfrak B$, $\mathfrak J'=\mathfrak J(C,u')\in\mathfrak B'$ (Proposition~\ref{jt:inp:jet}) and $\zeta=\pi^\natural\mathfrak J$. By (JT4) and (JS1), $\mathfrak J(t)=\mathcal I(C,z;t)=:y$, $\mathfrak J'(t)=\mathcal I(C,u';t)$, $\|\mathfrak J\|=S$ and $\|\mathfrak J'\|=S'$; by Lemma~\ref{gy:lem:lat}, $\|\zeta\|=S$ and $H(\zeta)\le H(\mathfrak J)<\infty$.

\emph{Step 1.} By (JT4) in $\mathfrak B$, Lemma~\ref{gy:lem:E} for $N=C$ and (JT4) in $\mathfrak B'$,
\[
 S^2=E_C(z;\mathfrak J)\le E_C(u';\zeta)\le\langle\mathfrak J',\zeta\rangle .
\]
Hence $\operatorname{dist}(\zeta,\mathfrak J')^2=S^2+S'^2-2\langle\mathfrak J',\zeta\rangle\le S'^2-S^2$; in particular $S\le S'$. By the triangle inequality through $0$, $\operatorname{dist}(\zeta,\mathfrak J')\ge S'-S$, so $\langle\mathfrak J',\zeta\rangle\le\frac12(S^2+S'^2-(S'-S)^2)=SS'$.

\emph{Step 2.} Let $N=C\cup\{t\}$ ($t\notin C$), $z^+$ the family $z$ extended by $z^+_t=y$, and $u'^+=\pi_*z^+$. By (JT4) and Proposition~\ref{jx:inp:taylor} ($1\le|C|\le3$, $t\notin C$),
\[
 E_N(z^+;\mathfrak J)=E_C(z;\mathfrak J)+J_t(\mathfrak J(t),\mathfrak J)=2S^2 .
\]
By Lemma~\ref{gy:lem:E} for $N$, (JT4) in $\mathfrak B'$, (JT1) (Theorem~\ref{j4:thm:J}(4)) and Step~1,
\[
 2S^2\le E_N(u'^+;\zeta)=E_C(u';\zeta)+J_t(\pi_*y,\zeta)\le\langle\mathfrak J',\zeta\rangle+\langle\pi_*y,\zeta(t)\rangle\le SS'+\langle\pi_*y,\zeta(t)\rangle .
\]
As $\|\pi_*y\|=\|y\|=S$ (Lemma~\ref{rp:lem:monotone}) and $\|\zeta(t)\|=\|\zeta\|=S$ (JS1),
\[
 \operatorname{dist}(\pi_*y,\zeta(t))^2=2S^2-2\langle\pi_*y,\zeta(t)\rangle\le2S^2-2(2S^2-SS')=2S(S'-S).
\]

\emph{Step 3.} By Proposition~\ref{jt:prop:metric}(2) in $\mathfrak B'$ and Step~1,
\[
 \operatorname{dist}(\zeta(t),\mathfrak J'(t))\le\operatorname{dist}(\zeta,\mathfrak J')\le\sqrt{S'^2-S^2}.
\]
The triangle inequality gives the bound for $\operatorname{dist}(\pi_*y,\mathfrak J'(t))$. If $S'\le S$, then $S'=S$ and the bound is $0$.
\end{proof}


\section{Partition points at a prime and the per-prime data}\label{pd:ss:pd}
\sectionopening{We prove the statement of Proposition~\ref{dg:inp:pspace} of \S\ref{gs:sss:datum} directly from the functional data of Definition~\ref{md:def:fdata} and the local realization at $P$ (Proposition~\ref{pd:prop:pspace}, \S\ref{pd:sss:pspace}); the proof does not use Proposition~\ref{iv:inp:prime}. In \S\ref{pd:sss:prime} we construct the per-prime data of Proposition~\ref{iv:inp:prime} on the cores of $(\mathfrak W_P,F_P)$. We use the rational model of Definition~\ref{c0:def:char0data} and its construction in \S\S\ref{md:sss:int}--\ref{md:sss:asm}, the lattice categories of \S\ref{md:sss:lat}, the points of \S\ref{rp:sss:points}, and the reduced partition points $F_P$ of Definition~\ref{pp:def:FP}.}

\subsection{Partition points of the reduction}\label{pd:sss:pspace}
We prove that the reduction $\operatorname{red}_P$ commutes with sums and intersections of two steps of the map $F$ (Proposition~\ref{pd:prop:pair}), that it preserves the lengths of the images of the steps under the power substitution (Proposition~\ref{pd:prop:power}), and we deduce (P1)--(P6) of Definition~\ref{mp:def:pspace} for $(\mathfrak W_P,F_P)$ (Proposition~\ref{pd:prop:pspace}).

\emph{Setting.} Fix functional data with (Z1)--(Z7) and the rational model built from them (Definition~\ref{c0:def:char0data}); $\lambda=\lambda_\Q$. Let $P$ be a prime, $(T,U)=(T_P,U)$ the realization of $\Delta_P$ of Proposition~\ref{md:inp:realD} (constructed by Theorem~\ref{md:thm:realf}), $\operatorname{St}$ its realized steps, $\operatorname{loc}=\operatorname{loc}_P$ of Proposition~\ref{md:prop:int}, $\mathcal M_P$ and $\varrho_P$ the special fibre and the residue map of Lemma~\ref{md:lem:fibre} for $T$, and $\operatorname{red}^0_P=\varrho_P\circ\operatorname{loc}$ (Proposition~\ref{md:prop:red}). By Theorem~\ref{md:thm:ratmodel}(RM3), Proposition~\ref{md:prop:frob} and Definition~\ref{c0:def:char0data},
\begin{equation}\label{pd:eq:red}
 \operatorname{red}_P=\operatorname{bc}_2\circ\operatorname{bc}_1\circ\varrho_P\circ\operatorname{loc},
\end{equation}
where $\operatorname{bc}_1$ is the base change of Proposition~\ref{md:inp:bc} for $k=\F_P$ and $\mathcal M=\mathcal M_P$, with target $\overline{\mathcal M}{}^0_P$, and $\operatorname{bc}_2$ that for $k=\F_P$ and $\mathcal M=\overline{\mathcal M}{}^0_P|_{\F_P}$ (Lemma~\ref{md:lem:restr}), with target $\mathfrak W_P=\overline{\mathcal M}_P$.

Put $\operatorname{red}'_P=\operatorname{bc}_1\circ\operatorname{red}^0_P$. By (BC1)--(BC3), Lemma~\ref{md:lem:fibre}(2) and Proposition~\ref{md:prop:int}(1), (4), the maps $\operatorname{red}^0_P$, $\operatorname{red}'_P$, $\operatorname{red}_P$ are monotone and preserve normalized length, and $\varrho_P$, $\operatorname{bc}_1$, $\operatorname{bc}_2$ preserve sums.

In $T$ we use: $\operatorname{rel}(X,Y)=\operatorname{rel}(X+Y,Y)$, $\operatorname{rel}(X,Y)=\operatorname{rel}(X,X\cap Y)$ ((C3)), $\operatorname{rel}$ is increasing in the first and decreasing in the second argument, $\operatorname{rel}(X,Z)\le\operatorname{rel}(X,Y)+\operatorname{rel}(Y,Z)$, $\operatorname{rel}(X+X',Y)\le\operatorname{rel}(X,Y)+\operatorname{rel}(X',Y)$ and $\operatorname{rel}(tX,tY)\le\operatorname{rel}(X,Y)$ (Lemma~\ref{md:lem:rules}); $\operatorname{rel}(tS+B,B)=\operatorname{rel}(S,t^{-1}B)$ ((C5)); $\operatorname{rel}(X,Y)=0\iff X\subseteq Y$ ((C2)); $\operatorname{rel}(B,A)=\operatorname{ind}(B)-\operatorname{ind}(A)$ for $A\subseteq B$ in $\mathcal L(\iota)$ ((P5) of Proposition~\ref{md:inp:latcalc}). For $A,B\in\mathcal L(\iota)$, $A+B,A\cap B\in\mathcal L(\iota)$ (T1) and
\begin{equation}\label{pd:eq:indmod}
 \operatorname{ind}(A+B)+\operatorname{ind}(A\cap B)=\operatorname{ind}(A)+\operatorname{ind}(B),\qquad \operatorname{ind}(o^\iota)=0,
\end{equation}
since $\operatorname{ind}(A+B)-\operatorname{ind}(A)=\operatorname{rel}(A+B,A)=\operatorname{rel}(B,A)=\operatorname{rel}(B,A\cap B)=\operatorname{ind}(B)-\operatorname{ind}(A\cap B)$.

\emph{Integrable families and their lattices.} An \emph{integrable family} is a family $z=(z_b)_{b\in\R}$ in $\mathcal D_\Q(\{1\})$ with $z_{b'}\subseteq z_b$ for $b\le b'$ and $b\mapsto\lambda(z_b)-\mathbf 1_{b<0}$ integrable; put $m(z)=\int_\R(\lambda(z_b)-\mathbf 1_{b<0})\,db$. For integrable $z,z'$ and $c\in\R$ the families
\[
 (z\sqcup z')_b=z_b+z'_b,\qquad (z\sqcap z')_b=z_b\cap z'_b,\qquad z^{(c)}_b=z_{b-c},\qquad \mathbf 0_b=F(0)_b
\]
are integrable ($\mathbf 0_b=W_\Q$ for $b\le0$, $=0$ for $b>0$, by (Z1)): $\lambda(z_b)\le\lambda(z_b+z'_b)\le\lambda(z_b)+\lambda(z'_b)$ and $\lambda(z_b\cap z'_b)=\lambda(z_b)+\lambda(z'_b)-\lambda(z_b+z'_b)$ (Lemma~\ref{c0:lem:lambda}(2)). Hence
\begin{equation}\label{pd:eq:mmod}
 m(z\sqcup z')+m(z\sqcap z')=m(z)+m(z'),\qquad m(\mathbf 0)=0,\qquad (z\sqcup z')\sqcap\mathbf 0=(z\sqcap\mathbf 0)\sqcup(z'\sqcap\mathbf 0).
\end{equation}
For $x\in\mathcal P$, $F(x)=(F(x)_b)_b$ is integrable with $\lambda(F(x)_b)=\Pr(\|x\|Z\ge b)$ (Lemma~\ref{md:lem:Gpair}(2)).

\begin{lemma}[Lattices of integrable families]\label{pd:lem:N}
Let $z,z'$ be integrable families and $c\in\R$.
\begin{enumerate}
\item The set $\{\operatorname{sh}_{-b}\operatorname{loc}(z_b):b\in\R\}$ has a least upper bound $N(z)$ in $\mathcal C(\{1\})$; $N(z)\in\mathcal L(\{1\})$ and $\operatorname{ind}N(z)=m(z)$. If $z_b\subseteq z'_b$ for all $b$, then $N(z)\subseteq N(z')$.
\item $N(z^{(c)})=\operatorname{sh}_{-c}N(z)$, $N(F(x))=U(x)$ $(x\in\mathcal P)$, $N(\mathbf 0)=o$ and $N(z\sqcup\mathbf 0)=N(z)+o$.
\item $\operatorname{ind}(N(z)\cap o)=m(z\sqcap\mathbf 0)$.
\item If $\operatorname{ind}(N(z)+N(z'))=m(z\sqcup z')$, then $N(z)\cap N(z')=N(z\sqcap z')$ and
\[
 \operatorname{loc}(z_0+z'_0)\subseteq N(z\sqcup z')\cap o=(N(z)\cap o)+(N(z')\cap o).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $X_b=\operatorname{loc}(z_b)$ is pure and decreasing with $\lambda_T(X_b)=\lambda(z_b)$ (Proposition~\ref{md:prop:int}(1)); (P6) of Proposition~\ref{md:inp:latcalc} gives $N(z)$, $N(z)\in\mathcal L(\{1\})$ and $\operatorname{ind}N(z)=m(z)$. If $z_b\subseteq z'_b$, then $\operatorname{sh}_{-b}\operatorname{loc}(z_b)\subseteq\operatorname{sh}_{-b}\operatorname{loc}(z'_b)\subseteq N(z')$ (T3).

(2) $\operatorname{sh}_{-c}$ is a bijection of $\mathcal C(\{1\})$ preserving inclusion, with inverse $\operatorname{sh}_c$ (T3), and $\operatorname{sh}_{-b}\operatorname{loc}(z_{b-c})=\operatorname{sh}_{-c}\operatorname{sh}_{-(b-c)}\operatorname{loc}(z_{b-c})$; so it maps the least upper bound of the family for $z$ to that for $z^{(c)}$. $N(F(x))=U(x)$ by (U3) and $\operatorname{loc}(F(x)_b)=\operatorname{St}(x,b)$.

For $b\le0$, $\operatorname{sh}_{-b}\operatorname{loc}(W_\Q)=\operatorname{sh}_{-b}o\subseteq o$, and $\operatorname{loc}(0)=0$ (Proposition~\ref{md:prop:int}(4), (T3)); the member $o$ at $b=0$ is the largest, so $N(\mathbf 0)=o$.

For $b\le0$, $z_b+W_\Q=W_\Q$ and the member is $\operatorname{sh}_{-b}o\subseteq o$; for $b>0$, it is $\operatorname{sh}_{-b}\operatorname{loc}(z_b)\subseteq N(z)$. So $N(z\sqcup\mathbf 0)\subseteq N(z)+o\in\mathcal C(\{1\})$, and $N(z),N(\mathbf 0)\subseteq N(z\sqcup\mathbf 0)$ by (1).

(3) By \eqref{pd:eq:indmod}, (1), (2) and \eqref{pd:eq:mmod},
\[
 \operatorname{ind}(N(z)\cap o)=\operatorname{ind}N(z)+\operatorname{ind}o-\operatorname{ind}(N(z)+o)=m(z)-m(z\sqcup\mathbf 0)=m(z\sqcap\mathbf 0)-m(\mathbf 0)=m(z\sqcap\mathbf 0).
\]

(4) By (1), $N(z\sqcap z')\subseteq N(z)\cap N(z')$, both in $\mathcal L(\{1\})$, and by \eqref{pd:eq:indmod}, the hypothesis and \eqref{pd:eq:mmod},
\[
 \operatorname{ind}(N(z)\cap N(z'))=m(z)+m(z')-m(z\sqcup z')=m(z\sqcap z')=\operatorname{ind}N(z\sqcap z').
\]
By (P5), $\operatorname{rel}(N(z)\cap N(z'),N(z\sqcap z'))=0$, and equality holds by (C2). Put
\[
 n=N(z)\cap o,\qquad n'=N(z')\cap o,\qquad M=N(z\sqcup z')\cap o.
\]
By (1), $n+n'\subseteq M$, both in $\mathcal L(\{1\})$, and $n\cap n'=N(z\sqcap z')\cap o$. By \eqref{pd:eq:indmod}, (3) and \eqref{pd:eq:mmod} (with $(z\sqcap\mathbf 0)\sqcap(z'\sqcap\mathbf 0)=(z\sqcap z')\sqcap\mathbf 0$),
\[
 \operatorname{ind}(n+n')=m(z\sqcap\mathbf 0)+m(z'\sqcap\mathbf 0)-m((z\sqcap z')\sqcap\mathbf 0)=m\bigl((z\sqcap\mathbf 0)\sqcup(z'\sqcap\mathbf 0)\bigr)=m\bigl((z\sqcup z')\sqcap\mathbf 0\bigr)=\operatorname{ind}M .
\]
By (P5) and (C2), $n+n'=M$. Finally $\operatorname{loc}(z_0+z'_0)$ is the member at $b=0$ of the family of $z\sqcup z'$, so it lies in $N(z\sqcup z')$, and in $o$.
\end{proof}

\begin{proposition}[Two steps]\label{pd:prop:pair}
For $x,x'\in\mathcal P$ and $a,b\in\R$, with $A=F(x)_a$, $B=F(x')_b$,
\[
 \begin{gathered}
 \operatorname{loc}(A+B)=\operatorname{St}(x,a)+\operatorname{St}(x',b),\quad \operatorname{red}_P(A+B)=\operatorname{red}_PA+\operatorname{red}_PB,\\
 \operatorname{red}_P(A\cap B)=\operatorname{red}_PA\cap\operatorname{red}_PB .
 \end{gathered}
\]
\end{proposition}

\begin{proof}
Let $\tau\in\R$, $y=e^\tau x$, $y'=e^\tau x'$, $c=-e^\tau a$, $c'=-e^\tau b$, $z=F(y)^{(c)}$ and $z'=F(y')^{(c')}$. By (Z1), $z_0=F(y)_{e^\tau a}=A$ and $z'_0=B$; by Lemma~\ref{pd:lem:N}(2), $N(z)=\operatorname{sh}_{e^\tau a}U(e^\tau x)$ and $N(z')=\operatorname{sh}_{e^\tau b}U(e^\tau x')$, so that $N(z)\cap o=S_\tau(x,a)$, $N(z')\cap o=S_\tau(x',b)$ in the notation of \S\ref{md:sss:steps}.

Let $\mathfrak s=((1\ \ 1),(y,y'),(c,c'))$, admissible. Then $N(z)+N(z')=\Lambda_{\mathfrak s}$, and by (U1), (F2), Proposition~\ref{md:prop:pair} for $\mathfrak p(y,y';c'-c)$ and (Z2),
\[
 \operatorname{ind}(N(z)+N(z'))=\Delta_P(\mathfrak s)=\Delta_P\bigl(\mathfrak p(y,y';c'-c)\bigr)+c=J\bigl(\mathfrak p(y,y';c'-c)\bigr)+c=J(\mathfrak s)=m(z\sqcup z').
\]
Lemma~\ref{pd:lem:N}(4) gives, with $Y=\operatorname{loc}(A+B)$,
\[
 Y\subseteq S_\tau(x,a)+S_\tau(x',b)\qquad(\tau\in\R).
\]
Let $X=\operatorname{St}(x,a)$, $X'=\operatorname{St}(x',b)$ and $\varphi\ge0$. By the rules for $\operatorname{rel}$ recalled above,
\[
 \operatorname{rel}(Y,X+X'+\operatorname{sh}_\varphi o)\le\operatorname{rel}\bigl(S_\tau(x,a),X+\operatorname{sh}_\varphi o\bigr)+\operatorname{rel}\bigl(S_\tau(x',b),X'+\operatorname{sh}_\varphi o\bigr)\longrightarrow0\qquad(\tau\to\infty)
\]
by (U3). Hence $Y\subseteq X+X'+\operatorname{sh}_\varphi o$ for all $\varphi\ge0$ (C2), and $Y\subseteq X+X'$ by Lemma~\ref{md:lem:latbasic}(2). Conversely $X=\operatorname{loc}A\subseteq Y$ and $X'\subseteq Y$ by Proposition~\ref{md:prop:int}(1). This is the first identity. As $\varrho_P$, $\operatorname{bc}_1$, $\operatorname{bc}_2$ preserve sums, \eqref{pd:eq:red} gives the second.

For the third, $\operatorname{red}_P(A\cap B)\subseteq\operatorname{red}_PA\cap\operatorname{red}_PB$ by monotonicity, and by Lemma~\ref{c0:lem:lambda}(2) and the second identity,
\[
 \overline\lambda_P(\operatorname{red}_PA\cap\operatorname{red}_PB)=\lambda(A)+\lambda(B)-\lambda(A+B)=\lambda(A\cap B)=\overline\lambda_P(\operatorname{red}_P(A\cap B));
\]
equality holds by Lemma~\ref{c0:lem:lambda}(3).
\end{proof}

\begin{proposition}[Powers]\label{pd:prop:power}
Let $c$ be a power datum of length $m$ (Definition~\ref{mp:def:pspace}), $\rho,\kappa$ finite sets, $w\in\Z^{\rho\times\kappa}$, $y\in\mathcal P^{\kappa\times m}$ with $y_{ij}$ depending on $I_j$, and $a\in\R^\kappa$. Put $z_i=c(y_{i\cdot})$ and $z'_i=\sum_{j<m}y_{ij}$. Then, with $\lambda_T(S)=\operatorname{rel}(S,\operatorname{sh}_1o^\rho)$,
\[
 \lambda_T\Bigl(\sum_{i\in\kappa}w_{\cdot i}\operatorname{St}(z_i,a_i)\Bigr)=\lambda_T\Bigl(\sum_{i\in\kappa}w_{\cdot i}\operatorname{St}(z'_i,a_i)\Bigr).
\]
\end{proposition}

\begin{proof}
\emph{A lattice formula.} Let $\Lambda_w=\{u\in\Z^\kappa:wu\in P\Z^\rho\}$, a subgroup with $P\Z^\kappa\subseteq\Lambda_w\subseteq\Z^\kappa$, and $g\in\Z^{\kappa\times\kappa}$ a matrix whose columns form a basis of $\Lambda_w$; so $wg=Ph'$ and $P1_\kappa=gh$ with $h,h'$ integer matrices, and the image of $\bar g$ in $\F_P^\kappa$ is $\Lambda_w/P\Z^\kappa=\ker\bar w$. By the scalar law, $\operatorname{sh}_1o^\iota=Po^\iota$. We claim
\begin{equation}\label{pd:eq:gker}
 o^\kappa\cap w^{-1}(Po^\rho)=g\,o^\kappa,\qquad g\,o^\kappa\in\mathcal L(\kappa).
\end{equation}
Indeed $g\,o^\kappa\subseteq o^\kappa$ and $wg\,o^\kappa=Ph'o^\kappa\subseteq Po^\rho$. Conversely, $V=o/Po$ is an $\F_P$-vector space, and $V^\kappa\xrightarrow{\bar g}V^\kappa\xrightarrow{\bar w}V^\rho$ is exact, being $\F_P^\kappa\to\F_P^\kappa\to\F_P^\rho$ tensored with $V$; for $u\in o^\kappa$ with $wu\in Po^\rho$ there is $u'\in o^\kappa$ with $u-gu'\in Po^\kappa=gh\,o^\kappa\subseteq g\,o^\kappa$.

As $Po^\kappa\subseteq g\,o^\kappa$, $g\,o^\kappa=g\,o^\kappa+\operatorname{sh}_1o^\kappa\in\mathcal L(\kappa)$ by (T4).

Let $N_i\in\mathcal L(\{1\})$ $(i\in\kappa)$, $N=\bigoplus_iN_i\in\mathcal L(\kappa)$ (T8) and $A=o^\kappa\cap N=\bigoplus_i(o\cap N_i)$. Then $\sum_iw_{\cdot i}(o\cap N_i)=wA\subseteq o^\rho$, and by (C5), (C3), \eqref{pd:eq:gker}, (P5) and \eqref{pd:eq:indmod},
\begin{equation}\label{pd:eq:lamform}
\begin{aligned}
 \lambda_T(wA)&=\operatorname{rel}(wA+Po^\rho,Po^\rho)=\operatorname{rel}\bigl(A,w^{-1}(Po^\rho)\bigr)=\operatorname{rel}(A,N\cap g\,o^\kappa)\\
 &=\operatorname{ind}(N\cap o^\kappa)-\operatorname{ind}(N\cap g\,o^\kappa)=\operatorname{ind}(N+g\,o^\kappa)-\operatorname{ind}(N+o^\kappa)-\operatorname{ind}(g\,o^\kappa).
\end{aligned}
\end{equation}

\emph{Fixed $\tau$.} Let $\tau\in\R$, $\xi=e^\tau$ and $N_i=\operatorname{sh}_{\xi a_i}U(\xi z_i)$, so $o\cap N_i=S_\tau(z_i,a_i)$. With $(U2)$, $U(0)=o$, $N+t\,o^\kappa=\Lambda_{\mathfrak s_t}$ for $t\in\{g,1_\kappa\}$ and the admissible configuration $\mathfrak s_t=([1_\kappa\,|\,t],(\xi z_i)_i\sqcup0^\kappa,(-\xi a_i)_i\sqcup0^\kappa)$; so by (U1) and \eqref{pd:eq:lamform},
\[
 \lambda_T\Bigl(\sum_iw_{\cdot i}S_\tau(z_i,a_i)\Bigr)=\Delta_P(\mathfrak s_g)-\Delta_P(\mathfrak s_{1_\kappa})-\operatorname{ind}(g\,o^\kappa),
\]
and likewise for $z'$ with $\mathfrak s'_t$. The scaling $x\mapsto\xi x$ commutes with the action of $\mathcal G$, with $+$ and with rescaling, so $\xi z_i=c(\xi y_{i\cdot})$ and $\xi z'_i=\sum_j\xi y_{ij}$, with $\xi y_{ij}$ depending on $I_j$ (Lemma~\ref{md:lem:points}(2)); the point $0$ satisfies $0=c(0,\dots,0)=\sum_j0$ and depends on every $I_j$ (Lemma~\ref{md:lem:points}(1)). Hence (Z7)(d) for $f=\Delta_P$ gives $\Delta_P(\mathfrak s_t)=\Delta_P(\mathfrak s'_t)$, and
\begin{equation}\label{pd:eq:powtau}
 \lambda_T\Bigl(\sum_iw_{\cdot i}S_\tau(z_i,a_i)\Bigr)=\lambda_T\Bigl(\sum_iw_{\cdot i}S_\tau(z'_i,a_i)\Bigr)\qquad(\tau\in\R).
\end{equation}

\emph{Limit.} Let $X_i=\operatorname{St}(z_i,a_i)\subseteq S_\tau(z_i,a_i)$ (Proposition~\ref{md:prop:St}(3)), $X=\sum_iw_{\cdot i}X_i$ and $X_\tau=\sum_iw_{\cdot i}S_\tau(z_i,a_i)$. Then $\lambda_T(X)\le\lambda_T(X_\tau)$, and, as $w_{\cdot i}(X_i+Po)\subseteq X+Po^\rho$,
\[
 \lambda_T(X_\tau)\le\operatorname{rel}(X_\tau,X+Po^\rho)+\operatorname{rel}(X+Po^\rho,Po^\rho)\le\sum_i\operatorname{rel}\bigl(S_\tau(z_i,a_i),X_i+\operatorname{sh}_1o\bigr)+\lambda_T(X),
\]
which tends to $\lambda_T(X)$ as $\tau\to\infty$ by (U3). The same holds for $z'$, and \eqref{pd:eq:powtau} gives the assertion.
\end{proof}

\begin{proposition}[Partition points of the reduction]\label{pd:prop:pspace}
Let $P$ be a prime. The pair $(\mathfrak W_P,F_P)$, with the reduced partition points $F_P$ of Definition~\ref{pp:def:FP} and the action of $\mathcal G$ of (RQ) in Proposition~\ref{c0:prop:model}, is a filtered space with partition points (Definition~\ref{mp:def:pspace}). Moreover, for $x,x'\in\mathcal P$,
\[
 \nu_{F_P(x),F_P(x')}=\nu_{F(x),F(x')},\qquad \operatorname{dist}(F_P(x),F_P(x'))=\operatorname{dist}(F(x),F(x')).
\]
\end{proposition}

\begin{proof}
By (RQ), $\mathfrak W_P$ is a filtered space over $K=\overline\F_P$ with $\overline\lambda_P(\mathfrak W_P)=1$ on which $\mathcal G$ acts by automorphisms preserving normalized length; $F_P(x)$ is a point by Lemma~\ref{pp:lem:FP}(1).

By Proposition~\ref{pd:prop:pair},
\[
 \overline\lambda_P(F_P(x)_{\ge a}\cap F_P(x')_{\ge b})=\lambda(F(x)_a\cap F(x')_b),
\]
which gives the equality of couplings \eqref{rp:eq:coupling}, and the equality of distances by Lemma~\ref{rp:lem:metric}(5) (the norms are those of the laws, Lemma~\ref{pp:lem:FP}(1)). Let $x,x'\in\mathcal P$, $h\in\mathcal G$, $\xi>0$, $\varrho\ge0$.

(P1) and the scaling in (P2) are Lemma~\ref{pp:lem:FP}(2), (3).

\emph{Sums.} For points $u,u'$ of $\mathcal M_\Q$ whose steps are steps of $F(x'')$, $F(x''')$ for some $x'',x'''\in\mathcal P$, Proposition~\ref{pd:prop:pair} and Lemma~\ref{md:lem:monsum} give $(\operatorname{red}_P)_*(u\boxplus u')=(\operatorname{red}_P)_*u\boxplus(\operatorname{red}_P)_*u'$. For $x,x'$ depending on disjoint finite sets, (Z7)(b) gives $F_P(x+x')=(\operatorname{red}_P)_*(F(x)\boxplus F(x'))=F_P(x)\boxplus F_P(x')$; this is (P2).

(P3) By (Z7)(c) there are $p_0,q_0,r_0$ with $\lambda(F(x)_a\cap F(x')_b)=\Phi(p_0,q_0,r_0;a,b)$; by Proposition~\ref{pd:prop:pair} the same holds for $F_P$.

(P4) Let $x,x'$ depend on $I$ and be comparable on $I$, and $p_0,q_0,r_0$ as in (P4). By Lemma~\ref{md:lem:Gpair}(1), (2), $\lambda(F(x)_a\cap F(x')_b)=\Pr(G\ge a,G'\ge b)$ for a centred Gaussian vector $(G,G')$ with $\mathbb E(G-G')^2=\operatorname d(x,x')^2$ and $\mathbb EG^2=\operatorname d(x,0)^2$.

By (Z6) and Lemma~\ref{md:lem:Gpair}(3) at $\vartheta=0$, $\Xi(\operatorname d(x,x'),0)=\Xi(\operatorname{dist}_I(x,x'),0)$, and $\Xi(d,0)=d/\sqrt{2\pi}$, so $\operatorname d(x,x')=\operatorname{dist}_I(x,x')$.

The point $0$ depends on $I$, is comparable on $I$ with every point depending on $I$ (as $0(t)\vee\pi_I\in\{\pi_I,\top\}$), and $q_{0,I}=0$ on $(0,\log|\Omega_I|]$ (as $H_I(\pi_I)=\log|\Omega_I|$ and $H_I(\top)=0$). Hence $\mathbb EG^2=\langle x,x\rangle_I$, $\mathbb EG'^2=\langle x',x'\rangle_I$ and
\[
 \mathbb E(GG')=\tfrac12\bigl(\langle x,x\rangle_I+\langle x',x'\rangle_I-\operatorname{dist}_I(x,x')^2\bigr)=\langle x,x'\rangle_I .
\]
The vector $(p_0Z_1,q_0Z_1+r_0Z_2)$ is centred Gaussian with the same covariances $p_0^2$, $p_0q_0$, $q_0^2+r_0^2$, so $(G,G')$ has its law, and $\lambda(F(x)_a\cap F(x')_b)=\Phi(p_0,q_0,r_0;a,b)$. Proposition~\ref{pd:prop:pair} gives (P4) for $F_P$.

(P5) Let $x,x'$ depend on $I$. The steps of $\varrho\cdot F(1_I)$ are those of $F(\varrho1_I)$ for $\varrho>0$ (by (Z1)) and of $F(0)$ for $\varrho=0$; by (Z7)(b), the sums above and Lemma~\ref{rp:lem:monotone},
\[
 F_P(x^{\varrho,I})=(\operatorname{red}_P)_*\bigl(\varrho\cdot F(1_I)\boxplus F(x)\bigr)=\varrho\cdot F_P(1_I)\boxplus F_P(x).
\]
By the equality of distances and (Z7)(b), $\operatorname{dist}(F_P(x^{\varrho,I}),F_P(x'^{\varrho,I}))=\operatorname{dist}(F(x^{\varrho,I}),F(x'^{\varrho,I}))=\operatorname{dist}(F(x),F(x'))=\operatorname{dist}(F_P(x),F_P(x'))$.

(P6) Let $c$, $\rho,\kappa$, $y$, $a$ be as in (P6), $z_i=c(y_{i\cdot})$, $z'_i=\sum_jy_{ij}$, $A_i=F(z_i)_{a_i}$, $A'_i=F(z'_i)_{a_i}$. First let $u\in\F_P^{\rho\times\kappa}$ with an integer lift $w$. By Lemma~\ref{md:lem:fibre}(2), $\varrho_P(\bigoplus_iX_i)=\bigoplus_i\varrho_PX_i$ and $\varrho_P(wX)=\bar w\varrho_PX$, so $\sum_iu_{\cdot i}\operatorname{red}^0_PA_i=\varrho_P\bigl(\sum_iw_{\cdot i}\operatorname{St}(z_i,a_i)\bigr)$ and $\lambda_P\bigl(\sum_iu_{\cdot i}\operatorname{red}^0_PA_i\bigr)=\lambda_T\bigl(\sum_iw_{\cdot i}\operatorname{St}(z_i,a_i)\bigr)$; by Proposition~\ref{pd:prop:power},
\begin{equation}\label{pd:eq:P6FP}
 \lambda_P\Bigl(\sum_iu_{\cdot i}\operatorname{red}^0_PA_i\Bigr)=\lambda_P\Bigl(\sum_iu_{\cdot i}\operatorname{red}^0_PA'_i\Bigr).
\end{equation}
As $\operatorname{bc}_1(\bigoplus_iX_i)=\bigoplus_i\operatorname{bc}_1X_i$ ((BC1), (BC3) for the coordinate inclusions), (BC2), (BC3) carry \eqref{pd:eq:P6FP} to $\operatorname{red}'_P$. Now let $v\in K^{\rho\times\kappa}$, $k'\subset K$ the finite extension of $\F_P$ generated by its entries, $\beta$ an $\F_P$-basis of $k'$, $n=[k':\F_P]$ and $B=\bigoplus_i\operatorname{red}'_PA_i$.

By (BC1), (BC3),
\[
 \begin{gathered}
 \sum_iv_{\cdot i}\operatorname{red}_PA_i=v\operatorname{bc}_2(B),\\
 v^\beta B^{\oplus n}=\sum_{(i,j)\in\kappa\times[n]}(v^\beta)_{\cdot(i,j)}\operatorname{red}'_PA_i.
 \end{gathered}
\]
By (BC4),
\[
 n\,\overline\lambda_P\Bigl(\sum_iv_{\cdot i}\operatorname{red}_PA_i\Bigr)=\lambda\Bigl(\sum_{(i,j)}(v^\beta)_{\cdot(i,j)}\operatorname{red}'_PA_i\Bigr),
\]
with the normalized length of $\overline{\mathcal M}{}^0_P|_{\F_P}$, which is that of $\overline{\mathcal M}{}^0_P$ (Lemma~\ref{md:lem:restr}). The right side is the left side of \eqref{pd:eq:P6FP} for $\operatorname{red}'_P$, the matrix $v^\beta\in\F_P^{(\rho\times[n])\times(\kappa\times[n])}$ and the family $(y_{i\cdot},a_i)_{(i,j)\in\kappa\times[n]}$, which satisfies the hypotheses of (P6). The same holds with $A'_i$; this is (P6).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{dg:inp:pspace}]
This is Proposition~\ref{pd:prop:pspace}. By Corollary~\ref{ob:cor:core}, the core of $(\mathfrak W_P,F_P)$ of Proposition~\ref{ob:prop:core} is a core in the sense of Definition~\ref{rp:def:core}, whose generating steps in (Co2) are $F_P(x)_{\ge a}=\operatorname{red}_P(F(x)_a)$ $(x\in\mathcal P$, $a\in\R)$.
\end{proof}

\begin{remark}\label{pd:rem:pspace}
Proposition~\ref{pd:prop:pspace} holds at every prime $P$ and uses only the functional data, the realization at $P$ and the base changes; it does not use Proposition~\ref{iv:inp:prime}. In \cite{AAC}, the identity of lengths in Proposition~\ref{pd:prop:power} is obtained from a general principle for realizations (lengths of all lattice expressions in the objects $U(x)$ are determined by the values of the functional); formula \eqref{pd:eq:lamform} is the special case needed here.
\end{remark}

\subsection{The per-prime data}\label{pd:sss:prime}
We construct the data of Proposition~\ref{iv:inp:prime} at $P\in\mathcal P_J$ on the core of $(\mathfrak W_P,F_P)$. The interval points are ladder points, hence points of the Gaussian datum $S_P$ (Lemma~\ref{pe:lem:pts}); from the pairings and the domination relations of $S_P$ we prove the norm identity of (T1) and (T2) (Proposition~\ref{pe:prop:T12}), the independence and two-node identity (IP4) (Proposition~\ref{pd:inp:twonode}), the properties (C1)--(C3) of a comb formed from the points of $S_P$ (Proposition~\ref{pd:inp:comb}) and the comparison (IP3) (Proposition~\ref{pd:inp:compare}); the interpolation property (T3) is derived in Proposition~\ref{pd:inp:interval} from Proposition~\ref{pf:inp:mixed} (interpolation of the lines of mixed lifts, stated in the setting of \S\ref{lc:sss:lift}), and (IP1)--(IP4) are assembled in Proposition~\ref{pd:prop:prime}.

Proposition~\ref{gt:inp:ladder} (ladders) is Proposition~\ref{ls:prop:ladder} of \S\ref{ls:ss:ladder}; Propositions~\ref{gt:inp:mono} and~\ref{gs:inp:gauss} (monotonicity of ladders, and Gaussian data with the ladder identity) are proved in \S\ref{gt:ss:gauss}. The standing hypotheses of \S\ref{iv:ss:interval} are in force.

We use the measurable and centred points, families and domination of \S\ref{ex:sss:dom} (Definitions~\ref{ex:def:meas}, \ref{ex:def:pcalc}, \ref{ex:def:dom}, Lemmas~\ref{ex:lem:basic}, \ref{ex:lem:prob}, \ref{ex:lem:dom}), the flat sets of Lemma~\ref{gm:lem:flat}, the cones of one coordinate and the joint flat sets of \S\ref{ex:sss:cone} (Proposition~\ref{ex:prop:one}, Lemmas~\ref{ex:lem:gen}, \ref{ex:lem:joint}, Proposition~\ref{ex:prop:jnorm}) and the calculus of points of Lemmas~\ref{rp:lem:metric} and~\ref{rp:lem:inner}.

\emph{Construction.} Let $P\in\mathcal P_J$, $p=P$; so $p\ge J^{10}\ge\lambda^3$ and $p\ge7$. By Proposition~\ref{pd:prop:pspace}, $(\mathfrak W_P,F_P)$ is a filtered space with partition points. Let $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ and $\phi_P:\mathfrak W^{\rm c}_P\to\mathfrak W_P$ be its core and the inclusion (Proposition~\ref{ob:prop:core}); $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ is dense and $\phi_{P*}F^{\rm c}_P(x)=F_P(x)$.

Let $D^{\rm c}_P$ be the digit filtration on $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ of Proposition~\ref{dg:prop:digit} (for a weight family given by Proposition~\ref{wf:inp:exist}), and $S_P$ a Gaussian datum on $D^{\rm c}_P$ as in Proposition~\ref{gs:inp:gauss}. For $l\in\Lambda$ put
\begin{equation}\label{pd:eq:data}
 \mathfrak W'_{P,l}=\mathfrak W^{\rm c}_P,\qquad \varphi_{P,l}=\phi_P,\qquad F'_{P,l}=F^{\rm c}_P,\qquad D_{P,l}=D^{\rm c}_P .
\end{equation}

For $l\in\Lambda$, $2<c_l<b_l<p/2$, so $2\le l$ and $2l\le p$ by \eqref{iv:eq:cl}, and $0<\eta_0<\frac14$; so $(\eta_0,l)$ is an interval pair (\S\ref{gt:ss:gauss}). Fix by Proposition~\ref{gt:inp:ladder} a ladder $(L^{P,l}_i,q^{P,l}_i)_{i\in\N}$ on $D^{\rm c}_P$ with width $\eta_0$ and parameter $l$, and put
\begin{equation}\label{pd:eq:G}
 G^{P,l}_j(E)=L^{P,l}_j\bigl(E^{[j]}\bigr)\qquad(E\in\mathfrak E_P,\ j\le n),
\end{equation}
and $G^{P,l}_j=G^{P,l}_n$ for $j>n$ (only $j\le n$ enters (T1)--(T3), (IP1)--(IP4), so this convention is immaterial).

Put $\gamma_l=\gamma_{\eta_0,l}=\mathbb 1_{(c_l,b_l)}$ $(l\in\Lambda)$, and let $\mathfrak E_P$, jointly uniform families and variables be as in \S\S\ref{iv:sss:defs}, \ref{ex:sss:dom}.

\emph{The space at $P$.} By Proposition~\ref{ob:prop:core}(3), $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ is dense; by Proposition~\ref{ex:inp:pcalc}(1) and Lemma~\ref{ex:inp:indep} it satisfies (PC1)--(PC4). With this density, the digit filtration $D^{\rm c}_P$ and the Gaussian datum $S_P$, and as $p\ge\lambda^3$, Proposition~\ref{ob:prop:weight} gives the remaining conditions of (DS) of Definition~\ref{mp:def:DS}; so (DS) holds for $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$, $D^{\rm c}_P$, $S_P$, $\gamma_{\rm int}$ and $\mathrm{lam}=\lambda$.

For $E\in\mathfrak E_P$ let $G^n_{\gamma,i}(E)=Z^i_\gamma(E^{[i]})$ be the points of $S_P$ (Definition~\ref{mp:def:datum}) and $\mathcal K_E$ the cone of Proposition~\ref{ex:prop:one}(2) for $S=S_P$ ($n\ge1$); $\mathcal K_E$ is a flat set of centred points measurable with respect to $E$ and contains $G^n_{\gamma,i}(E)$ for $\gamma$ supported in $U_p$ and $i\le n$. For points $y_1,\dots,y_r$, $\boxplus_{k\le r}y_k=y_1\boxplus\bigl(\boxplus_{2\le k\le r}y_k\bigr)$, with the empty sum $0$.

\begin{lemma}[Ladder points]\label{pe:lem:pts}
Let $P\in\mathcal P_J$, $l,l'\in\Lambda$, $E\in\mathfrak E_P$ and $\gamma,\gamma'$ weight functions supported in $U_p$.
\begin{enumerate}
\item $G^{P,l}_i(E)=G^n_{\gamma_l,i}(E)\in\mathcal K_E$ for $0\le i\le n$.
\item $\langle G^n_{\gamma,i}(E),G^n_{\gamma',i'}(E)\rangle=\min(i,i')\,\kappa(\gamma,\gamma')$ for $i,i'\le n$, and $\kappa(\gamma_l,\gamma_{l'})=[l=l']\,h$; in particular $\langle G^{P,l}_i(E),G^{P,l'}_{i'}(E)\rangle=[l=l']\min(i,i')\,h$.
\item If $(E,E')$ is jointly uniform modulo $P^n$ and $i\le i'\le n$, then $G^n_{\gamma,i}(E+E')\boxplus G^n_{\gamma,i'}(E')=G^n_{\gamma,i}(E)\boxplus G^n_{\gamma,i'}(E')$.
\item Let $Z,Z'$ be independent variables, $u_1,\dots,u_r$ points of a flat set $\mathcal K$ of centred points measurable with respect to $Z$, and $v_1,\dots,v_r$ points measurable with respect to $Z'$. Then
\[
 \Bigl(\mathop{\boxplus}_{k\le r}u_k\Bigr)\boxplus\Bigl(\mathop{\boxplus}_{k\le r}v_k\Bigr)=\mathop{\boxplus}_{k\le r}(u_k\boxplus v_k).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $I_{\eta_0,l}=(c_l,b_l)\subseteq U_p$, $0<\eta_0<\frac14$, $2\le l$ and $2l\le p$, and $(L^{P,l}_i,q^{P,l}_i)_i$ is a ladder on $D^{\rm c}_P$ with width $\eta_0$ and parameter $l$; by Proposition~\ref{gs:inp:gauss}, $Z^i_{\gamma_l}=L^{P,l}_i$, so $G^n_{\gamma_l,i}(E)=L^{P,l}_i(E^{[i]})=G^{P,l}_i(E)$ by \eqref{pd:eq:G}. As $\gamma_l$ is supported in $U_p$, this point lies in $\mathcal K_E$.

(2) The first identity is (S6) at the level $n$. As the intervals $(c_l,b_l)$ are pairwise disjoint, $\kappa(\gamma_l,\gamma_{l'})=m_p\bigl((c_l,b_l)\cap(c_{l'},b_{l'})\bigr)=[l=l']\log(b_l/c_l)=[l=l']\,h$ by \eqref{iv:eq:cl}. With (1) this gives the last identity.

(3) This is (S4) with $i=0$ and $(j,j')=(i,i')$.

(4) Induction on $r$; for $r=0$ both sides are $0\boxplus0=0$ (Lemma~\ref{rp:lem:inner}(2)). Let $r\ge1$, $u'=\boxplus_{2\le k\le r}u_k\in\mathcal K$ and $v'=\boxplus_{2\le k\le r}v_k$, measurable with respect to $Z'$ (Lemma~\ref{ex:lem:basic}(2)). The points $u_1$, $u'$, $u_1\boxplus u'$ lie in $\mathcal K$, so (PC3) for $(u_1,u',v_1,v')$ and the induction hypothesis give
\[
 \Bigl(\mathop{\boxplus}_{k\le r}u_k\Bigr)\boxplus\Bigl(\mathop{\boxplus}_{k\le r}v_k\Bigr)=(u_1\boxplus u')\boxplus(v_1\boxplus v')=(u_1\boxplus v_1)\boxplus(u'\boxplus v')=\mathop{\boxplus}_{k\le r}(u_k\boxplus v_k).\qedhere
\]
\end{proof}

\begin{proposition}[Norms and mixed points]\label{pe:prop:T12}
Let
\[
 P\in\mathcal P_J,\qquad l\in\Lambda,\qquad E\in\mathfrak E_P,\qquad G_i=G^{P,l}_i.
\]
Then $\|G_j(E)\|^2=jh$ for $0\le j\le n$, and for $0\le j<n$, $0\le\alpha\le1$, the mixed point $M_{j,\alpha}(E)=(1-\alpha)\cdot G_j(E)\boxplus\alpha\cdot G_{j+1}(E)$ lies in $\mathcal K_E$ and
\[
 \|M_{j,\alpha}(E)\|^2=(j+\alpha^2)\,h\le(j+1)\,h,\qquad \operatorname{dist}\bigl(M_{j,\alpha}(E),G_{j+1}(E)\bigr)^2=(1-\alpha)^2h .
\]
\end{proposition}

\begin{proof}
The norm is Lemma~\ref{pe:lem:pts}(2) with $i=i'=j$, $l=l'$. $\mathcal K_E$ is closed under $t\cdot$ and $\boxplus$, so $M=M_{j,\alpha}(E)\in\mathcal K_E$. By flatness of $\mathcal K_E$, Lemma~\ref{rp:lem:inner}(1) and Lemma~\ref{pe:lem:pts}(2),
\[
\begin{aligned}
 \|M\|^2&=(1-\alpha)^2jh+2\alpha(1-\alpha)jh+\alpha^2(j+1)h=(j+\alpha^2)h,\\
 \langle M,G_{j+1}(E)\rangle&=(1-\alpha)jh+\alpha(j+1)h=(j+\alpha)h,
\end{aligned}
\]
and by Lemma~\ref{rp:lem:metric}(5),
\[
 \operatorname{dist}(M,G_{j+1}(E))^2=\bigl((j+\alpha^2)+(j+1)-2(j+\alpha)\bigr)h=(1-\alpha)^2h.
\]
\end{proof}

\emph{Mixed lifts.} In the setting of \S\ref{lc:sss:lift} (with $p$, $(\mathfrak W',F)$, $D$, $\eta$, $l$, $j$, $G$ and the step datum $\mathsf O$ there), let $\widehat G\in\operatorname{Lift}(1,\gamma_{\eta,l})$, and put
\begin{equation}\label{pf:eq:V}
 V_\alpha(L)=(1-\alpha)\cdot G^\uparrow(L)\boxplus\alpha\cdot\widehat G(L)\qquad(0\le\alpha\le1,\ L\in\mathfrak E^{(j+1)}_P),\qquad c=l\bigl(1-\tfrac\eta4\bigr),\quad b=l\bigl(1+\tfrac\eta2\bigr).
\end{equation}

\begin{proposition}[Mixed lifts]\label{pf:prop:mixed1}
In the setting above, $V_\alpha\in\operatorname{Lift}(1,\alpha\gamma_{\eta,l})$ for $0\le\alpha\le1$.
\end{proposition}
\begin{proof}This is Proposition~\ref{lt2:prop:mixed}.\end{proof}

\begin{proposition}[Interpolation of mixed lifts]\label{pf:inp:mixed}
In the setting above, let $(E_1,E_2)$ be jointly uniform modulo $p^{j+1}$, $k\ge1$, $N=\{\bar c_1,\dots,\bar c_k\}\subseteq\F_p$ with $0\le c_a<p$ pairwise distinct, $0\le s<p$ with $\bar s\notin N$, and $0\le\alpha\le1$ with $2e^{h(\eta)}\le k\alpha$. Put $x_v=c\cdot\bigl(V_\alpha(E_1+vE_2)\boxplus G^\uparrow(E_2)\bigr)$ $(v\in\Z)$ and $I=\mathcal I(N,(x_{c_a})_a;\bar s)$, with $x_{c_a}$ at the node $\bar c_a$. Then ($k\alpha\ge2e^{h(\eta)}\ge2$, so $0\le\alpha-\frac1k\le1$)
\[
 \|I\|^2=k^2\|x_s\|^2-2k\alpha\,c(b-c)+b^2-c^2,\qquad \operatorname{dist}\Bigl(\frac1{kc}\cdot I,\ V_{\alpha-1/k}(E_1+sE_2)\boxplus V_{1/k}(E_2)\Bigr)\le\frac{\eta\sqrt{2h(\eta)}}k .
\]
\end{proposition}
\begin{proof}This is Proposition~\ref{lt3:prop:mixed2}.\end{proof}

\begin{proposition}[Interpolation of ladder points]\label{pd:inp:interval}
For $P\in\mathcal P_J$ and $l\in\Lambda$, the maps $G_j=G^{P,l}_j$ $(j\in\N)$ of \eqref{pd:eq:G}, with the mixed points $M_{j,\alpha}$ of Proposition~\ref{pe:prop:T12}, satisfy (T3) of Definition~\ref{iv:def:comb}(2), read in $\mathfrak W^{\rm c}_P$.
\end{proposition}

\begin{proof}
Let $0\le j<n$, $k$, $c_1,\dots,c_k,s$, $\alpha$, $(E_1,E_2)$, $x_v$ and $I$ be as in (T3); put $c=c_l$, $b=b_l$, so $c=l(1-\frac{\eta_0}4)$, $b=l(1+\frac{\eta_0}2)$ and $h=h(\eta_0)$ by \eqref{iv:eq:cl}.

\emph{The step datum.} Let $(L_i,q_i)_i=(L^{P,l}_i,q^{P,l}_i)_i$. As in the construction, $p\ge7$, $0<\eta_0<\frac14$, $2\le l$, $2l\le p$, so \eqref{lc:eq:adm} holds; $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ is dense and $D^{\rm c}_P$ is a digit filtration on it. By (L7), $(L_j,L_{j+1},q_j)$ is a step at $(D^{\rm c}_P,\eta_0,l)$; let $\mathsf O$ be its step datum, at $(D^{\rm c}_P,\eta_0,l,L_j)$.

We apply the setting of \S\ref{lc:sss:lift} with $G=L_j$ ((L1)--(L6) at $i=j$) and $\widehat G=L_{j+1}\in\operatorname{Lift}(1,\gamma_{\eta_0,l})$ (St1), and form $V_\alpha$ by \eqref{pf:eq:V}; the constants $c,b$ of \eqref{pf:eq:V} are $c_l,b_l$.

\emph{Reduction to level $j+1$.} Put $A_a=E_a^{[j+1]}$ $(a=1,2)$. As in the proof of Corollary~\ref{lc:cor:line}, $(A_1,A_2)$ is jointly uniform modulo $p^{j+1}$. For $\sigma\in\Z$, $(E_1+\sigma E_2)^{[j+1]}=A_1+\sigma A_2$, $(E_1+\sigma E_2)^{[j]}=(A_1+\sigma A_2)^{[j]}$ and $E_2^{[j]}=A_2^{[j]}$; by \eqref{pd:eq:G},
\begin{equation}\label{pf:eq:red}
 M_{j,\beta}(E_1+\sigma E_2)=(1-\beta)\cdot L_j^\uparrow(A_1+\sigma A_2)\boxplus\beta\cdot L_{j+1}(A_1+\sigma A_2)=V_\beta(A_1+\sigma A_2),\qquad G_j(E_2)=L_j^\uparrow(A_2)
\end{equation}
for $0\le\beta\le1$, and $M_{j,\beta}(E_2)=V_\beta(A_2)$. Hence $x_v=c\cdot\bigl(V_\alpha(A_1+c_vA_2)\boxplus G^\uparrow(A_2)\bigr)$.

\emph{Representatives.} By (T3), $\frac2ke^h\le\alpha$, so $2e^{h(\eta_0)}\le k\alpha$, and $\alpha\ge\frac2k\ge\frac1k$. By Proposition~\ref{pf:prop:mixed1} and Lemma~\ref{l2:lem:basic}(1), $c\cdot V_\alpha\in\operatorname{Lift}(c,c\alpha\gamma_{\eta_0,l})$, and by Lemma~\ref{ex:lem:basic}(1) and \eqref{lc:eq:line},
\[
 c\cdot\bigl(V_\alpha(A_1+vA_2)\boxplus G^\uparrow(A_2)\bigr)=\mathcal X_{c\cdot V_\alpha,c}(A_1,A_2;v)\qquad(v\in\Z).
\]
Let $0\le r_v<p$ with $r_v\equiv c_v$ and $0\le s'<p$ with $s'\equiv s\pmod p$. By Lemma~\ref{lc:lem:mod}, $x_v=\mathcal X_{c\cdot V_\alpha,c}(A_1,A_2;r_v)=x'_{r_v}$, where $x'_u=c\cdot(V_\alpha(A_1+uA_2)\boxplus G^\uparrow(A_2))$ are the points of Proposition~\ref{pf:inp:mixed} for $(A_1,A_2)$; the $r_v$ are pairwise distinct, $\bar r_v=\bar c_v$, $\bar s'=\bar s\notin N=\{\bar c_v\}$, and $I=\mathcal I(N,(x'_{r_v})_v;\bar s')$.

So Proposition~\ref{pf:inp:mixed} applies to $(A_1,A_2)$, the $r_v$, $s'$ and $\alpha$:
\begin{equation}\label{pf:eq:two}
 \|I\|^2=k^2\|x'_{s'}\|^2-2k\alpha\,c(b-c)+b^2-c^2,\qquad \operatorname{dist}\Bigl(\frac1{kc}\cdot I,\ V_{\alpha-1/k}(A_1+s'A_2)\boxplus V_{1/k}(A_2)\Bigr)\le\frac{\eta_0\sqrt{2h}}k .
\end{equation}

\emph{Norms.} Let $u\in\Z$ and $X=E_1+uE_2$. The pair $(X,E_2)$ is jointly uniform (Lemma~\ref{ex:lem:prob}(2)), so $X$, $E_2$ are independent. By Proposition~\ref{pe:prop:T12}, $M_{j,\alpha}(X)\in\mathcal K_X$ is centred and measurable with respect to $X$, with $\|M_{j,\alpha}(X)\|^2=(j+\alpha^2)h$; $G_j(E_2)\in\mathcal K_{E_2}$ is measurable with respect to $E_2$, with $\|G_j(E_2)\|^2=jh$. (PC3) for $(M_{j,\alpha}(X),0,0,G_j(E_2))$ and Lemma~\ref{rp:lem:inner}(1),(2) give $\langle M_{j,\alpha}(X),G_j(E_2)\rangle=0$, and by Lemma~\ref{rp:lem:inner}(1),(3) and \eqref{pf:eq:red},
\[
 \bigl\|c\cdot\bigl(V_\alpha(A_1+uA_2)\boxplus G^\uparrow(A_2)\bigr)\bigr\|^2=c^2\bigl\|M_{j,\alpha}(X)\boxplus G_j(E_2)\bigr\|^2=c^2(2j+\alpha^2)h .
\]
For $u=c_v$ and $u=s'$ this gives $\|x_v\|^2=\|x'_{s'}\|^2=c^2(2j+\alpha^2)h$ $(1\le v\le k)$.

\emph{The first inequality.} By \eqref{pf:eq:two}, $c(b-c)\ge0$, $b^2-c^2\ge0$ and $\alpha\le1$,
\[
 (k\|x_v\|)^2-\|I\|^2=2k\alpha\,c(b-c)-(b^2-c^2)\le2k\,c(b-c)=2k\,c_l(b_l-c_l).
\]

\emph{The second inequality.} By Proposition~\ref{pf:prop:mixed1}, with $0\le\alpha-\frac1k\le1$ and $0\le\frac1k\le1$, $V_{\alpha-1/k}\in\operatorname{Lift}(1,(\alpha-\frac1k)\gamma_{\eta_0,l})$ and $V_{1/k}\in\operatorname{Lift}(1,\frac1k\gamma_{\eta_0,l})$.

Let $s_-=\min(s,s')$, $m=|s-s'|\in p\N$, $L=A_1+s_-A_2$, $L'=A_2$; $(L,L')$ is jointly uniform modulo $p^{j+1}$ (Lemma~\ref{ex:lem:prob}(2)), and $\bar m=0$, so the bundle identity of Lemma~\ref{l6:lem:core} holds trivially.

Lemma~\ref{l6:lem:core} with $\varrho=\varrho'=1$, $x=V_{\alpha-1/k}$, $x'=V_{1/k}$ gives
\[
 V_{\alpha-1/k}(A_1+sA_2)\boxplus V_{1/k}(A_2)=V_{\alpha-1/k}(A_1+s'A_2)\boxplus V_{1/k}(A_2).
\]
By \eqref{pf:eq:red} the left side is $M_{j,\alpha-1/k}(E_1+sE_2)\boxplus M_{j,1/k}(E_2)$, and \eqref{pf:eq:two} gives
\[
 \operatorname{dist}\Bigl(\frac1{kc_l}\cdot I,\ M_{j,\alpha-1/k}(E_1+sE_2)\boxplus M_{j,1/k}(E_2)\Bigr)\le\frac{\eta_0\sqrt{2h}}k .\qedhere
\]
\end{proof}

For $l\in\Lambda$ put $T_{P,l}=(G^{P,l}_j,q_j,f_j)_{j\in\N}$ with $q_j(E)=f_j(E)=0$; Definition~\ref{iv:def:comb}(2) imposes no condition on $q_j,f_j$. Of (T1) for $T_{P,l}$, all but the norm identity follow from the ladder: $G^{P,l}_0=L^{P,l}_0=0$; $(-E)^{[j]}=-E^{[j]}$, so (L2) with $\beta=-1$ gives $G^{P,l}_j(-E)=G^{P,l}_j(E)$; and $(g\cdot E)^{[j]}=g\cdot E^{[j]}$, so (L1) gives $g\cdot G^{P,l}_j(E)=G^{P,l}_j(g\cdot E)$.

\begin{corollary}[Interval structures]\label{pe:cor:T}
For $P\in\mathcal P_J$ and $l\in\Lambda$, $T_{P,l}$ is an interval structure at $(P,l)$ on $(\mathfrak W^{\rm c}_P,\phi_P)$.
\end{corollary}

\begin{proof}
By Proposition~\ref{ob:prop:core}(1), $(\mathfrak W^{\rm c}_P,\phi_P)$ is as in Definition~\ref{iv:def:comb}(2). (T1) is the paragraph above with Proposition~\ref{pe:prop:T12}, (T2) is Proposition~\ref{pe:prop:T12}, and (T3) is Proposition~\ref{pd:inp:interval}.
\end{proof}

\begin{proposition}[Two nodes]\label{pd:inp:twonode}
For $P\in\mathcal P_J$ and $l\in\Lambda$ the maps $G_i=G^{P,l}_i$ satisfy (IP4) of Proposition~\ref{iv:inp:prime}.
\end{proposition}

\begin{proof}
Let $(E_1,E_2)$ be jointly uniform modulo $P^n$, $c=c_l$, $A_\sigma=E_1+\sigma E_2$ $(\sigma\in\Z)$, $A=A_0$, $B=A_{-1}$ and $U(E)=G_{j+1}(E)\boxplus G_j(E)$ $(E\in\mathfrak E_P)$. The pairs $(A_\sigma,E_2)$, $(-E_2,A)$, $(E_2,B)$, $(A,B)$ are bijective images of $(E_1,E_2)$, hence jointly uniform, and their entries are independent (Lemma~\ref{ex:lem:prob}(2)). By Lemma~\ref{pe:lem:pts}(1), $G_i(E),U(E)\in\mathcal K_E$ are centred and measurable with respect to $E$.

\emph{Independence.} (PC3) for $(x,x',y,y')=(G_i(A_\sigma),0,0,G_{i'}(E_2))$ and Lemma~\ref{rp:lem:inner}(2) give
\[
 \langle G_i(A_\sigma),G_{i'}(E_2)\rangle=\langle G_i(A_\sigma),0\rangle+\langle0,G_{i'}(E_2)\rangle=0 .
\]

\emph{Step 1: $U\preceq U$.} Let $(E,E')$ be jointly uniform and $N\in\{E+E',E\}$; $N$ and $E'$ are independent. Lemma~\ref{pe:lem:pts}(4) with $(u_1,u_2)=(G_{j+1}(N),G_j(N))\in\mathcal K_N$, $(v_1,v_2)=(G_{j+1}(E'),G_j(E'))$ and Lemma~\ref{rp:lem:inner}(2) give
\[
 U(N)\boxplus U(E')=\bigl(G_{j+1}(N)\boxplus G_{j+1}(E')\bigr)\boxplus\bigl(G_j(N)\boxplus G_j(E')\bigr),
\]
and by Lemma~\ref{pe:lem:pts}(1),(3) with $i=i'$ both brackets are unchanged when $N=E+E'$ is replaced by $N=E$. So $U(E+E')\boxplus U(E')=U(E)\boxplus U(E')$. For $t\in\Z$ this at $(A_t,E_2)$ gives $U(A_{t+1})\boxplus U(E_2)=U(A_t)\boxplus U(E_2)$; hence $U(A_\sigma)\boxplus U(E_2)$ does not depend on $\sigma\in\Z$, and at $(E_2,B)$, as $E_2+B=A$, it gives $U(A)\boxplus U(B)=U(E_2)\boxplus U(B)$.

\emph{Step 2: the sum of two nodes.} By Lemma~\ref{pe:lem:pts}(1),(3) with $(i,i')=(j,j+1)$ at $(-E_2,A)$ and at $(E_2,B)$, and $G_j(-E_2)=G_j(E_2)$ ((T1)),
\[
 G_j(B)\boxplus G_{j+1}(A)=G_j(E_2)\boxplus G_{j+1}(A),\qquad G_j(A)\boxplus G_{j+1}(B)=G_j(E_2)\boxplus G_{j+1}(B).
\]
By Lemma~\ref{rp:lem:inner}(2),
\[
 q_0=c\cdot\bigl(G_{j+1}(A)\boxplus G_j(B)\bigr),\qquad q_{-1}=c\cdot\bigl(G_j(A)\boxplus G_{j+1}(B)\bigr).
\]
Lemma~\ref{ex:lem:basic}(1), Lemma~\ref{pe:lem:pts}(4) for the independent $A,B$ with $(u_1,u_2)=(G_{j+1}(A),G_j(A))$ and $(v_1,v_2)=(G_j(B),G_{j+1}(B))$, and Step~1 give
\begin{equation}\label{pe:eq:two}
 q_0\boxplus q_{-1}=c\cdot\bigl(U(A)\boxplus U(B)\bigr)=c\cdot\bigl(U(B)\boxplus U(E_2)\bigr)=c\cdot\bigl(U(A_\sigma)\boxplus U(E_2)\bigr)\qquad(\sigma\in\Z).
\end{equation}

\emph{Step 3: the identities.} Let $a=G_{j+1}(A_\sigma)$, $y=G_j(E_2)$, so $q_\sigma=c\cdot(a\boxplus y)$. By flatness of $\mathcal K_{A_\sigma}$, $\mathcal K_{E_2}$ and Lemma~\ref{pe:lem:pts}(2),
\[
 \langle a,U(A_\sigma)\rangle=(2j+1)h,\quad \langle y,U(E_2)\rangle=2jh,\]
\[
 \|U(A_\sigma)\|^2=\|U(E_2)\|^2=(4j+1)h,\quad \|a\|^2=(j+1)h,\quad \|y\|^2=jh .
\]
The points $a$, $U(A_\sigma)$, $a\boxplus U(A_\sigma)$, $2\cdot a$, $U(A_\sigma)\boxplus2\cdot a$ lie in $\mathcal K_{A_\sigma}$, and $y,U(E_2),2\cdot y$ are measurable with respect to $E_2$. By \eqref{pe:eq:two}, Lemma~\ref{rp:lem:inner}(1) and (PC3) for $(a,U(A_\sigma),y,U(E_2))$,
\[
 \langle q_\sigma,q_0\boxplus q_{-1}\rangle=c^2\bigl(\langle a,U(A_\sigma)\rangle+\langle y,U(E_2)\rangle\bigr)=(4j+1)c^2h=2\nu^2-c^2h .
\]
By Lemma~\ref{ex:lem:basic}(1) and its proof, $2\cdot q_\sigma=c\cdot(2\cdot a\boxplus2\cdot y)$ and $\operatorname{dist}(c\cdot u,c\cdot u')=c\operatorname{dist}(u,u')$; (PC3) for $(U(A_\sigma),2\cdot a,U(E_2),2\cdot y)$ and Lemma~\ref{rp:lem:metric}(5) give
\[
\begin{aligned}
 \operatorname{dist}(q_0\boxplus q_{-1},2\cdot q_\sigma)^2&=c^2\bigl(\operatorname{dist}(U(A_\sigma),2\cdot a)^2+\operatorname{dist}(U(E_2),2\cdot y)^2\bigr)\\
 &=c^2\bigl((4j+1)+4(j+1)-4(2j+1)+(4j+1)+4j-8j\bigr)h=2c^2h .
\end{aligned}\qedhere
\]
\end{proof}

\emph{The comb.} For a jointly uniform family $E=(E_\alpha)_{\alpha\in\sigma}$ modulo $P^n$ and a weight $a$ on $\sigma\times\Lambda\times\{0,\dots,n-1\}$ put
\begin{equation}\label{pe:eq:comb}
 \operatorname{comb}'_P(E,a)=\mathop{\boxplus}_{\alpha\in\sigma}x_\alpha(E,a),\qquad x_\alpha(E,a)=\mathop{\boxplus}_{(l,j)\in\Lambda\times\{0,\dots,n-1\}}a_{\alpha,l,j}\cdot G^{P,l}_{j+1}(E_\alpha),
\end{equation}
the outer sum in the order of summation of Definition~\ref{gm:def:functor} (as for $\zeta_{S_P}$) and the inner one in a fixed order of $\Lambda\times\{0,\dots,n-1\}$. By Lemma~\ref{pe:lem:pts}(1), $x_\alpha(E,a)\in\mathcal K_{E_\alpha}$.

\begin{proposition}[Combs]\label{pd:inp:comb}
Let $P\in\mathcal P_J$. The map $\operatorname{comb}'_P$ of \eqref{pe:eq:comb} satisfies (C1)--(C3) of Definition~\ref{iv:def:comb}(1), read in $\mathfrak W^{\rm c}_P$, and $\operatorname{comb}'_P(E,\delta_{(\ast,l,j)})=G^{P,l}_{j+1}(E)$ for $l\in\Lambda$, $0\le j<n$, $E\in\mathfrak E_P$.
\end{proposition}

\begin{proof}
Let $E=(E_\alpha)_{\alpha\in\sigma}$ be jointly uniform, enumerated $\alpha_1,\dots,\alpha_r$ in the order of summation. The variables $E_{\alpha_k}$ and $(E_{\alpha_{k+1}},\dots,E_{\alpha_r})$ are jointly uniform, hence independent (Lemma~\ref{ex:lem:prob}(2)), so Lemma~\ref{ex:lem:joint} applies with $Z_k=E_{\alpha_k}$ and $\mathcal K_k=\mathcal K_{E_{\alpha_k}}$.

For $\alpha\in\sigma$ the points $g^\alpha_{l,j}=G^{P,l}_{j+1}(E_\alpha)$ lie in the flat set $\mathcal K_{E_\alpha}$, and $x_\alpha(E,a)$ is obtained from them with the coefficient vector $(a_{\alpha,l,j})_{l,j}$. By flatness and Lemma~\ref{pe:lem:pts}(2),
\begin{equation}\label{pe:eq:combgram}
\begin{aligned}
 \langle x_\alpha(E,a),x_\alpha(E,a')\rangle&=\sum_{l,l'\in\Lambda}\sum_{j,j'<n}a_{\alpha,l,j}a'_{\alpha,l',j'}\langle g^\alpha_{l,j},g^\alpha_{l',j'}\rangle\\&=\sum_{l\in\Lambda}\sum_{j,j'<n}a_{\alpha,l,j}a'_{\alpha,l,j'}(\min(j,j')+1)\,h .
\end{aligned}
\end{equation}

(C1) $x_\alpha(E,a+a')$ and $x_\alpha(E,a)\boxplus x_\alpha(E,a')$ have the same coefficient vector, as do $x_\alpha(E,\vartheta a)$ and $\vartheta\cdot x_\alpha(E,a)$; Lemma~\ref{gm:lem:flat} gives their equality. By Lemma~\ref{ex:lem:joint}, $\operatorname{comb}'_P(E,a)\boxplus\operatorname{comb}'_P(E,a')=\boxplus_k\bigl(x_{\alpha_k}(E,a)\boxplus x_{\alpha_k}(E,a')\bigr)=\operatorname{comb}'_P(E,a+a')$, and by Lemma~\ref{ex:lem:basic}(1) (with $\vartheta\cdot0=0$),
\[
 \vartheta\cdot\operatorname{comb}'_P(E,a)=\boxplus_k\vartheta\cdot x_{\alpha_k}(E,a)=\operatorname{comb}'_P(E,\vartheta a).
\]

(C2) By Lemma~\ref{ex:lem:joint} and \eqref{pe:eq:combgram}, $\langle\operatorname{comb}'_P(E,a),\operatorname{comb}'_P(E,a')\rangle=\sum_k\langle x_{\alpha_k}(E,a),x_{\alpha_k}(E,a')\rangle$ is the sum of (C2). By Proposition~\ref{ex:prop:one}(2), $x_\alpha(E,a)$ is measurable with respect to $E_\alpha$ and $x_\alpha(E,a)\simeq_{\Xi^n(E_\alpha)}\Delta^n_{(\delta_{\alpha,i})}(E_\alpha)$ for weight functions $\delta_{\alpha,i}$; by Proposition~\ref{ex:prop:jnorm}, $\operatorname{comb}'_P(E,a)$ is normal, so its law is a centred Gaussian and has mean $0$.

(C3) Let $\sigma=\{\ast\}$, $a_{l,j}=a_{\ast,l,j}$, $\varrho\ge0$ and $\varrho_l=\sum_{j<n}a_{l,j}\le\varrho$ $(l\in\Lambda)$. As the intervals $(c_l,b_l)\subseteq U_p$ are pairwise disjoint, $\gamma^{\rm c}=\mathbb 1_p-\sum_l\gamma_l$ is a weight function supported in $U_p$. Consider the families on $\Z/P^n\Z$
\[
 x(E)=\operatorname{comb}'_P(E,a),\qquad y(E)=\mathop{\boxplus}_{(l,j)}a_{l,j}\cdot G^n_{\gamma_l,n}(E),\]
\[
 y'(E)=\Bigl(\mathop{\boxplus}_{l\in\Lambda}(\varrho-\varrho_l)\cdot G^n_{\gamma_l,n}(E)\Bigr)\boxplus\Bigl(\varrho\cdot G^n_{\gamma^{\rm c},n}(E)\boxplus\varrho\cdot\Delta^n_{\mathbb 1^{\rm c}_p}(E)\Bigr),
\]
with the order of \eqref{pe:eq:comb} in $y$. They are equivariant by (S2), (D1) and Lemma~\ref{rp:lem:inner}(6), and $x$ is centred ($x(E)\in\mathcal K_E$).

\emph{$x\preccurlyeq y$.} Let $(E,E')$ be jointly uniform and $N\in\{E+E',E\}$; $N$ and $E'$ are independent. Lemma~\ref{pe:lem:pts}(4) with $u_{(l,j)}=a_{l,j}\cdot G^n_{\gamma_l,j+1}(N)\in\mathcal K_N$, $v_{(l,j)}=a_{l,j}\cdot G^n_{\gamma_l,n}(E')$, Lemma~\ref{pe:lem:pts}(1) and Lemma~\ref{ex:lem:basic}(1) give
\[
 x(N)\boxplus y(E')=\mathop{\boxplus}_{(l,j)}a_{l,j}\cdot\bigl(G^n_{\gamma_l,j+1}(N)\boxplus G^n_{\gamma_l,n}(E')\bigr),
\]
and by Lemma~\ref{pe:lem:pts}(3) ($j+1\le n$) every term is the same for $N=E+E'$ and $N=E$.

\emph{$y\boxplus y'=\eta_\varrho$.} In the flat set $\mathcal K_E$ consider the points $g_l=G^n_{\gamma_l,n}(E)$, $r=G^n_{\gamma^{\rm c},n}(E)$ and $d=\Delta^n_{\mathbb 1^{\rm c}_p}(E)$. As $\mathbb 1_p=\sum_l\gamma_l+\gamma^{\rm c}$, Proposition~\ref{ex:prop:one}(3) (by induction on $|\Lambda|$) and Lemma~\ref{ex:lem:basic}(1) give $\varrho\cdot\eta(E)=\varrho\cdot\bigl(G^n_{\mathbb 1_p,n}(E)\boxplus d\bigr)$ with $G^n_{\mathbb 1_p,n}(E)$ obtained from $(g_l)_l$ and $r$ with all coefficients $1$; so $\varrho\cdot\eta(E)$ and $y(E)\boxplus y'(E)$ are obtained from $(g_l)_l,r,d$ with all coefficients $\varrho$ (for $g_l$: $\varrho_l+(\varrho-\varrho_l)$). Lemma~\ref{gm:lem:flat} gives $y(E)\boxplus y'(E)=\eta_\varrho(E)$.

By Lemma~\ref{ex:lem:gen}, $x\preccurlyeq\eta_\varrho$, and by Lemma~\ref{ex:lem:dom}(3), $\operatorname{dist}(x(E),x(E'))\le4\varrho\sqrt{H(E-E')}$ for $E,E'\in\mathfrak E_P$.

\emph{Interval points.} For $a=\delta_{(\ast,l,j)}$ all terms of $x_\ast(E,a)$ are $0\cdot g=0$ except $1\cdot G^{P,l}_{j+1}(E)=G^{P,l}_{j+1}(E)$ (Lemma~\ref{rp:lem:inner}(1),(2)); with $u\boxplus0=0\boxplus u=u$, $\operatorname{comb}'_P(E,\delta_{(\ast,l,j)})=G^{P,l}_{j+1}(E)$.
\end{proof}

Put $\operatorname{comb}_P(E,a)=\phi_{P*}\operatorname{comb}'_P(E,a)$.

\begin{proposition}[Comparison]\label{pd:inp:compare}
For $P\in\mathcal P_J$, the data $D^{\rm c}_P$, $S_P$ and $\operatorname{comb}_P$ above satisfy the inequality of (IP3) of Proposition~\ref{iv:inp:prime}.
\end{proposition}

\begin{proof}
Let $E=(E_\alpha)_{\alpha\in\sigma}$ be jointly uniform, $a\ge0$ a weight on $\sigma\times\{0,\dots,n-1\}$, $\tilde a_{\alpha,l,j}=a_{\alpha,j}c_l$, and $\gamma_{\rm st}=\sum_lc_l\gamma_l$. By \S\ref{ex:sss:cone} and \eqref{pe:eq:comb}, with the same order of summation over $\sigma$,
\[
 \zeta_{S_P}(E,a)=\mathop{\boxplus}_{\alpha\in\sigma}u_\alpha,\quad u_\alpha=\mathop{\boxplus}_{j<n}a_{\alpha,j}\cdot G^n_{\gamma_{\rm int},j+1}(E_\alpha),\qquad \operatorname{comb}'_P(E,\tilde a)=\mathop{\boxplus}_{\alpha\in\sigma}x_\alpha(E,\tilde a),
\]
and $u_\alpha,x_\alpha(E,\tilde a)\in\mathcal K_{E_\alpha}$, as $\gamma_{\rm int}$ is supported in $U_p$ (Proposition~\ref{ob:prop:weight}). Put $D_{jj'}=\min(j,j')+1\le n$ $(j,j'<n)$. By flatness, Lemma~\ref{pe:lem:pts}(1),(2) and bilinearity of $\kappa$,
\[
 \langle u_\alpha,u_\alpha\rangle=\sum_{j,j'}a_{\alpha,j}a_{\alpha,j'}D_{jj'}\kappa(\gamma_{\rm int},\gamma_{\rm int}),\quad \langle u_\alpha,x_\alpha\rangle=\sum_{j,j'}a_{\alpha,j}a_{\alpha,j'}D_{jj'}\kappa(\gamma_{\rm int},\gamma_{\rm st}),\]
\[
 \langle x_\alpha,x_\alpha\rangle=\sum_{j,j'}a_{\alpha,j}a_{\alpha,j'}D_{jj'}\kappa(\gamma_{\rm st},\gamma_{\rm st}),
\]
with $x_\alpha=x_\alpha(E,\tilde a)$, and Lemma~\ref{rp:lem:metric}(5) gives
\[
 \operatorname{dist}(u_\alpha,x_\alpha)^2=K\sum_{j,j'}a_{\alpha,j}a_{\alpha,j'}D_{jj'}\le nK\Bigl(\sum_ja_{\alpha,j}\Bigr)^2,\qquad K=\int(\gamma_{\rm int}-\gamma_{\rm st})^2\,dm_p .
\]
By Lemma~\ref{ex:lem:joint} (as in the proof of Proposition~\ref{pd:inp:comb}), the norms and the pairing of $\boxplus_\alpha u_\alpha$ and $\boxplus_\alpha x_\alpha$ are the sums over $\alpha$, so
\[
 \operatorname{dist}\bigl(\zeta_{S_P}(E,a),\operatorname{comb}'_P(E,\tilde a)\bigr)^2=\sum_\alpha\operatorname{dist}(u_\alpha,x_\alpha)^2\le nK\sum_\alpha\Bigl(\sum_ja_{\alpha,j}\Bigr)^2\le nK\,|a|_1^2 .
\]
On $(c_l,b_l)$,
\[
 \gamma_{\rm int}(\mu)-\gamma_{\rm st}(\mu)=\mu-c_l\in(0,b_l-c_l),
\]
and outside $U_{\rm int}=\bigcup_l(c_l,b_l)$ both functions vanish (Proposition~\ref{ob:prop:weight}, $d_l=b_l$). As $b_l-c_l=\frac34\eta_0l\le\eta_0\lambda$ ($l\le b_l\le\lambda$) and $m_p((c_l,b_l))=h$,
\[
 K\le\sum_{l\in\Lambda}(b_l-c_l)^2h\le(\eta_0\lambda)^2\,|\Lambda|\,h .
\]
As $\phi_{P*}$ is an isometry (Lemma~\ref{rp:lem:inner}(6)) and $\zeta^\circ_P(E,a)=\phi_{P*}\operatorname{comb}'_P(E,\tilde a)$, this is the inequality of (IP3).
\end{proof}

\begin{proposition}[Per-prime data]\label{pd:prop:prime}
The data $\operatorname{comb}_P$, \eqref{pd:eq:data}, $T_{P,l}$, $D^{\rm c}_P$, $S_P$ at $P\in\mathcal P_J$ satisfy (IP1)--(IP4); in particular Proposition~\ref{iv:inp:prime} holds.
\end{proposition}

\begin{proof}
\emph{Comb.} By Proposition~\ref{ob:prop:core}(2), $\phi_{P*}$ maps points of $\mathfrak W^{\rm c}_P$ to points of $\mathfrak W_P$ and commutes with $\boxplus$, $\vartheta\cdot$ and $\operatorname{dist}$; hence it preserves norms, inner products and laws, and (C1)--(C3) for $\operatorname{comb}'_P$ (Proposition~\ref{pd:inp:comb}) give (C1)--(C3) for $\operatorname{comb}_P$.

By Corollary~\ref{pe:cor:T}, $T_{P,l}$ is an interval structure at $(P,l)$ on $(\mathfrak W^{\rm c}_P,\phi_P)$.

(IP1) By Proposition~\ref{ob:prop:core}(3), $(\mathfrak W^{\rm c}_P,F^{\rm c}_P)$ is a dense filtered space with partition points and $\phi_{P*}F^{\rm c}_P(x)=F_P(x)$; $D^{\rm c}_P$ is a digit filtration on it (Proposition~\ref{dg:prop:digit}), $(L^{P,l}_i,q^{P,l}_i)$ a ladder on it with width $\eta_0$ and parameter $l$, and $G_i=G^{P,l}_i=L^{P,l}_i(E^{[i]})$ for $i\le n$ by \eqref{pd:eq:G}.

(IP2) By \eqref{iv:eq:G} and Proposition~\ref{pd:inp:comb},
\[
 \operatorname{comb}_P(E,\delta_{(\ast,l,j)})=\phi_{P*}G^{P,l}_{j+1}(E)=G_{P,l,j+1}(E).
\]

(IP3) The first clause is Proposition~\ref{dg:inp:pspace}. $D^{\rm c}_P$ is a digit filtration on the core and $S_P$ a Gaussian datum on it; the inequality is Proposition~\ref{pd:inp:compare}.

(IP4) is Proposition~\ref{pd:inp:twonode}.
\end{proof}

\begin{remark}\label{pd:rem:prime}
With the construction \eqref{pd:eq:data}, the description of the data in the paragraph after Proposition~\ref{iv:inp:prime} holds by definition: for every $l$, $(\mathfrak W'_{P,l},\varphi_{P,l})$ is the core with the inclusion, $D_{P,l}=D^{\rm c}_P$, and by Lemma~\ref{pe:lem:pts}(1) the points $Z^j_{\gamma_{\eta_0,l}}$ of $S_P$ are the ladder points $L^{P,l}_j$.

In \cite{AAC} the comb is assembled from the interval structures over $\Lambda$ and over the coordinates, the interval structure is obtained from the step data of the ladder, and the relations $G_j\preceq G_{j+1}$, $U\preceq U$ of the proof of Proposition~\ref{pd:inp:twonode} are derived from the order of lifts; here they follow from (S4) of the Gaussian datum $S_P$ with the ladder identity of Proposition~\ref{gs:inp:gauss}, and the comb is formed directly from the points of $S_P$.

In \cite{AAC}, (T3) is obtained from the step datum of $(L^{P,l}_j,L^{P,l}_{j+1},q^{P,l}_j)$ of (L7) as in the proof of Proposition~\ref{pd:inp:interval}, with the lift statement Proposition~\ref{pf:inp:mixed}.
\end{remark}

\clearpage
\paperpart{Extrapolation and the binary form argument}\label{part:end}
\medskip\noindent The two applications of Proposition~\ref{prop:primes} now separate. Extrapolation completes the approximation argument, while the binary form estimate gives the inequality uniform in the degree.

\section{Extrapolation and the final contradiction}\label{sec:final}
\sectionopening{We prove the final step of Theorem~\ref{th:B}: a long sequence of indices with large proximity sums cannot exist (Proposition~\ref{prop:final}). The argument combines four ingredients. The characteristic~$p$ zero estimate of Section~\ref{sec:witt} supplies Nullstellensatz chains at every large prime. The extrapolation lemma (Proposition~\ref{prop:extrap}) converts a Nullstellensatz chain and the vanishing of the spaces $\mathcal W_j$ into divisibility of a denominator by $p$. The prime selection of Section~\ref{sec:primes} supplies the vanishing. The Liouville inequality (Lemma~\ref{lem:liouville}) converts large proximity sums into algebraic integers of large norm. Section~\ref{sec:nf} uses Proposition~\ref{prop:final} to prove Theorem~\ref{th:B}.}

\subsection{Witt coordinates and vanishing spaces}\label{nf:heading507}
We specialize the notation of \S\ref{ss:wittfilt} to $K=\overline{\F}_p$ and define the spaces $\mathcal W_j$.

Fix a prime $p$, $K=\overline{\F}_p$, $W=\W(K)$, a length $n\ge1$ and $b=p^{n-1}$. The polynomial rings $\mathcal P_\iota$, the Witt vectors $\mathbf X_l$, the weights $\operatorname{wt}_\omega$, the spaces $\mathcal V_\omega(\gamma)$, $\mathcal V(\gamma)$, $\mathcal V^{\ge}(1)$, $\mathcal O_x(\gamma)$, $\mathcal R_k(r)$ and the map $\theta$ are those of \S\ref{ss:wittfilt} for this $K$, with $S$ a field containing $K$; in particular \eqref{eq:Vmult} holds, $\mathcal O_x(\gamma)\mathcal O_x(\gamma')\subseteq\mathcal O_x(\gamma+\gamma')$, $1\in\mathcal O_x(0)$, $\mathcal R_k(0)=0$, and $\theta(w)=w_0^{\,b}$ is a ring homomorphism $\W(S)\to S$.

For $f\in W[X_\iota]$ put $\operatorname{emb}(f)=\bar f\bigl((X_{l,0}^b)_l\bigr)$, where $\bar f$ is the reduction of $f$ modulo $p$. If the coefficients of $\bar f$ lie in $\F_p$ (for instance $f\in\Z[X_\iota]$, or $f=X_l$), then $\operatorname{ev}_x\operatorname{emb}(f)=\bar f\bigl((x_{l,0}^b)_l\bigr)=\bar f\bigl((x_{l,0})_l\bigr)^b=\theta(f(x))$; for general coefficients $c$ the two sides differ by $c\mapsto c^b$. In particular $\operatorname{ev}_x\operatorname{emb}(X_l)=\theta(x_l)$, and $\operatorname{emb}(X_l)\in\mathcal V(1)$.

For relations $r_i\in W[X_\iota]$ $(i\in\kappa)$ let $\mathbf r_i=r_i(\mathbf X)\in\W(\mathcal P_\iota)$, and let $\mathcal R^{\rm pol}_k(r)$ be the image under substitution of $\mathbf r$ of $\mathcal V^{\ge}(1)\cap\mathcal V(k)$ in the coordinates of $\kappa$ Witt vectors.

\begin{definition}\label{def:vanish}
Let $r=(r_i)_{i\in\kappa}$, $u:\N\to\iota$, $g:\N\to\N$, $\tau:\iota\to\R$, $\gamma:\N\to\R$ and $k\in\N$. Put $U_j=\operatorname{emb}(X_{u_j})^{g_j}$ and
\begin{equation}\label{eq:Wdef}
 \mathcal W_0=0,\qquad
 \mathcal W_{j+1}=\mathcal W_j+\Bigl(\mathcal V(k)\cap\mathcal V_\tau(\gamma_j)\cap\bigl(KU_j+\mathcal R^{\rm pol}_k(r)+\mathcal W_j\bigr)\mathcal V(k)\Bigr).
\end{equation}
We say that \emph{$\mathcal W_s$ vanishes at $z\in W^\iota$} if $\operatorname{ev}_z G=0$ for every $G\in\mathcal W_s$.
\end{definition}

The spaces increase with $j$, and by definition
\begin{equation}\label{eq:Wstep}
 B\in\mathcal V(k)\cap\mathcal V_\tau(\gamma_j),\quad B\in\bigl(KU_j+\mathcal R^{\rm pol}_k(r)+\mathcal W_j\bigr)\mathcal V(k)\ \Longrightarrow\ B\in\mathcal W_{j+1}.
\end{equation}

\subsection{Nullstellensatz chains}\label{nf:heading508}
We define the two kinds of chains used below: the chains of a rational system, which enter the extrapolation lemma, and the chains of a family of approximations, which Section~\ref{sec:witt} supplies.

\begin{definition}\label{def:chain}
Let $\alpha,\beta,\kappa$ be finite sets, $\mathrm{den},\mathrm{num}_l,\rho_i\in W[X_\alpha]$ $(l\in\beta,\ i\in\kappa)$, $u:\N\to\alpha$, $\tau:\alpha\sqcup\beta\to\R$, $\gamma:\N\to\R$ and $k,L\in\N$. A \emph{Nullstellensatz chain of length $L$} for these data exists if the following holds for every field $S\supseteq K$ and all $x\in\W(S)^{\alpha\sqcup\beta}$, $E\in\W(S)$ with
\[
 \mathrm{den}(x_\alpha)E=1,\qquad x_l=E\,\mathrm{num}_l(x_\alpha)\quad(l\in\beta).
\]
Put
\[
 \mathcal O=\mathcal O_{(E,x_\alpha)}(k),\qquad \mathcal R=\mathcal R_k(\rho(x_\alpha)).
\]
There are $K$-subspaces $\mathcal C_0=0,\mathcal C_1,\dots,\mathcal C_L$ of $S$ such that for $a<L$, $\mathcal C_{a+1}\subseteq\mathcal O$ and every $q\in\mathcal C_{a+1}$ admits $P,R\in\mathcal P_{\alpha\sqcup\beta}$ with
\begin{equation}\label{eq:chainstep}
\begin{gathered}
 P\in\mathcal V_\tau(\gamma_a)\cap\mathcal V(k),\qquad R\in\mathcal V(k),\\
 q\in K\,P(x)\,\mathcal O+(\mathcal C_a+\mathcal R)\mathcal O,\qquad
 P(x)-\theta(x_{u_a})R(x)\in(\mathcal C_a+\mathcal R)\mathcal O,
\end{gathered}
\end{equation}
and finally $1\in(\mathcal C_L+\mathcal R)\mathcal O$. Here $P(x)=\operatorname{ev}_xP$.
\end{definition}

Thus, modulo the relation monomials, the unit is reached in $L$ stages, and stage $a$ multiplies by an element of small $\tau$-weight which is congruent to $\theta(x_{u_a})$ times an element of bounded weight.

For the second kind of chain let $\mathcal A=(D,z,\beta,\rho)$ be a family of polynomials in $\Z[c_\gamma,t_\iota]$: $D$, $z_{j,f,i}$, $\beta_{j,f}$ and $\rho_i$, indexed by $j\in\mu$, $f\in\varphi$, $i\in\zeta$ and $i\in\kappa$. We say that $\mathcal A$ has size at most $g$ if all these polynomials have size at most $g$. The quotients $z_{j,f,\cdot}/D$ are the candidate points and $\beta_{j,f}/D$ the corresponding errors.

\begin{definition}\label{def:zchain}
Let $\mathcal A$ be a family, $c\in W^\gamma$, $j_\cdot:\N\to\mu$ and $k,L\in\N$. We say that $\mathcal A$ has a \emph{zero-estimate chain of length $L$ along $j_\cdot$ at $c$} if for every field $S\supseteq K$ and all $x\in\W(S)^\iota$, $E\in\W(S)$ with $D(c,x)E=1$ the following holds. Put $\mathcal O=\mathcal O_{(E,x)}(k)$, $\mathcal R=\mathcal R_k(\rho(c,x))$ and
\[
 \mathcal F_{a,f}=K\,\theta\bigl(E\,\beta_{j_a,f}(c,x)\bigr)\cdot\mathcal O_{(E\,z_{j_a,f,i}(c,x))_i}(k).
\]
There are $K$-subspaces $\mathcal C_0=0,\dots,\mathcal C_L$ with $\mathcal C_{a+1}\subseteq\mathcal O$,
\[
 \mathcal C_{a+1}\subseteq\mathcal F_{a,f}+(\mathcal C_a+\mathcal R)\mathcal O\quad\text{for every }f\in\varphi,
\]
and $1\in(\mathcal C_L+\mathcal R)\mathcal O$.
\end{definition}

Section~\ref{sec:nf} produces these chains, at every prime $p$ larger than the size parameter, from Proposition~\ref{prop:chain} (with $k$ the size parameter, which is at least the bound $(X_2+2)^{100}$ required there). In Proposition~\ref{prop:final} below their existence is a hypothesis.

\subsection{The graph Nullstellensatz}\label{nf:heading509}
Using the notation of \S\ref{nf:heading508}, we record the facts about the graph of $y=\mathrm{num}/\mathrm{den}$ in Witt coordinates that the extrapolation lemma uses.

Keep $\mathrm{den},\mathrm{num}$ as in Definition~\ref{def:chain}, of total degree at most $N$, and put
\[
 \delta=\operatorname{ev}\bigl(\mathrm{den}(\mathbf X_\alpha)\bigr)_0^{\,b}\in\mathcal P_\alpha,\qquad
 \mathbf{rel}_l=\mathrm{den}(\mathbf X_\alpha)\mathbf X_l-\mathrm{num}_l(\mathbf X_\alpha)\in\W(\mathcal P_{\alpha\sqcup\beta}).
\]
So $\delta\in\mathcal V(N)$ and $\operatorname{ev}_x\delta=\theta(\mathrm{den}(x_\alpha))$. A polynomial $A\in\mathcal P_{\alpha\sqcup\beta}$ \emph{vanishes on the graph} if $\operatorname{ev}_xA=0$ for every field $S\supseteq K$ and every $x\in\W(S)^{\alpha\sqcup\beta}$ with $\mathrm{den}(x_\alpha)_0\ne0$ and $\mathrm{den}(x_\alpha)x_l=\mathrm{num}_l(x_\alpha)$.

\begin{lemma}\label{lem:generic}
Suppose $\delta\ne0$. Let
\[
 \begin{gathered}
 \mathbb S=\operatorname{Frac}\mathcal P_\alpha,\qquad \xi_\alpha=\mathbf X_\alpha\in\W(\mathbb S)^\alpha,\qquad E=\mathrm{den}(\xi_\alpha)^{-1},\\
 \xi_l=E\,\mathrm{num}_l(\xi_\alpha).
 \end{gathered}
\]
If $A\in\mathcal P_{\alpha\sqcup\beta}$ and $\operatorname{ev}_\xi A=0$, then $A$ vanishes on the graph.
\end{lemma}

\begin{proof}
Since $\theta(\mathrm{den}(\xi_\alpha))=\delta\ne0$, $\mathrm{den}(\xi_\alpha)$ is a unit of $\W(\mathbb S)$, so $\xi$ is defined. Let $\mathcal P_\alpha^\delta=\mathcal P_\alpha[\delta^{-1}]\subseteq\mathbb S$. The Witt vector $\mathrm{den}(\xi_\alpha)$ has coordinates in $\mathcal P_\alpha$ and zeroth coordinate a unit of $\mathcal P_\alpha^\delta$, hence it is a unit of $\W(\mathcal P_\alpha^\delta)$, and the first $n$ coordinates of $\xi$ lie in $\mathcal P_\alpha^\delta$. Thus $\operatorname{ev}_\xi A\in\mathcal P_\alpha^\delta$.

Let $x$ be a point of the graph over $S$. The $K$-algebra map $\psi:\mathcal P_\alpha\to S$, $X_{l,h}\mapsto x_{l,h}$, sends $\delta$ to $\mathrm{den}(x_\alpha)_0^b\ne0$, so it extends to $\psi:\mathcal P_\alpha^\delta\to S$.

Since $\W$ and the truncation to length $n$ are functorial, $\W(\psi)$ maps $\mathrm{den}(\xi_\alpha)$ to $\mathrm{den}(x_\alpha)$ modulo coordinates of index $\ge n$, hence $E$ to $\mathrm{den}(x_\alpha)^{-1}$ and $\xi_l$ to $x_l$ in the first $n$ coordinates. Therefore
\[
 \operatorname{ev}_xA=\psi(\operatorname{ev}_\xi A)=\psi(0)=0.\qedhere
\]
\end{proof}

The inverses of Witt vectors with invertible zeroth coordinate have controlled denominators.

\begin{lemma}\label{lem:winv}
Let $S$ be a $K$-algebra, $A'\subseteq S$ a $K$-subalgebra, and $x,u\in\W(S)$ with $x_h,u_h\in A'$ $(h<n)$ and $x_0\in S^\times$. Then $x$ is a unit and the coordinates of $y=ux^{-1}$ satisfy $y_h\in x_0^{-(h+1)p^h}A'$ for $h<n$.
\end{lemma}

\begin{proof}
Put $F_d=x_0^{-d}A'$ $(d\in\Z)$. Then $F_d$ increases with $d$, $1\in F_0$ and $F_dF_{d'}\subseteq F_{d+d'}$, so Lemma~\ref{lem:wittfilt} applies with $\alpha=1$. We have
\[
 [x_0^{-1}]\in\mathcal W^1_1,\qquad x-[x_0]=V(x_1,x_2,\dots)\in\mathcal W^1_{-1},\qquad u\in\mathcal W^1_0,
\]
since $x_0^{-1}\in F_1$, $x_h\in F_0\subseteq F_{(h-1)p^h}$ $(h\ge1)$ and $u_h\in F_0$. Hence
\[
 c=[x_0^{-1}](x-[x_0])\in\mathcal W^1_0\cap V\W(S),\qquad x=[x_0](1+c).
\]
By \eqref{eq:VV}, $c^n\in V^n\W(S)$, so
\[
 x'=[x_0^{-1}]\sum_{m<n}(-c)^m\in\mathcal W^1_1,\qquad x'x\equiv1,\qquad ux^{-1}\equiv x'u\in\mathcal W^1_1\pmod{V^n\W(S)} .
\]
Here $x$ is a unit of $\W(S)$ because $x_0$ is a unit of $S$, and
\[
 x^{-1}-x'=x^{-1}(1-x'x)\in V^n\W(S).
\]
Membership in $\mathcal W^1_1$ depends only on the coordinates of index $<n$.
\end{proof}

The second fact is an operator which clears the denominators of the graph: a truncated Taylor expansion along the graph. For $A\in\mathcal P_{\alpha\sqcup\beta}$ and an exponent vector $I=(I_{l,h})$ $(l\in\alpha\sqcup\beta,\ h<n)$ let $D_IA\in\mathcal P_{\alpha\sqcup\beta}$ be the coefficient of $Y^I$ in $A(\mathbf X+\mathbf Y)$ (Witt sums, $\mathbf Y_l$ generic, as in Section~\ref{sec:witt}), and put
\[
 w(I)=\sum_{l,h}I_{l,h}p^h,\qquad |I|=w(I)/b,\qquad \omega(I)=\sum_{l,h}I_{l,h}\,\omega_lp^{h+1-n}.
\]
Let $\mathbf D=\mathrm{den}(\mathbf X_\alpha)\in\W(\mathcal P_\alpha)$, with zeroth coordinate $\mathbf D_0\in\mathcal P_\alpha$ (so $\delta=\mathbf D_0^{\,b}$; we write $\mathbf D_0$ to distinguish it from the coefficient $D_I$ with $I=0$), and
\begin{equation}\label{eq:adj}
 \mathrm{Adj}=\sum_{m<n}(-1)^m[\mathbf D_0]^{n-1-m}(\mathbf D-[\mathbf D_0])^m,\qquad \mathbf D\cdot\mathrm{Adj}=[\mathbf D_0]^n-\bigl([\mathbf D_0]-\mathbf D\bigr)^n\equiv[\mathbf D_0]^n\pmod{V^n},
\end{equation}
the congruence because $\mathbf D-[\mathbf D_0]\in V\W(\mathcal P_\alpha)$ and \eqref{eq:VV}. Put $\boldsymbol\nu_l=0$ for $l\in\alpha$, $\boldsymbol\nu_l=-\mathbf{rel}_l\cdot\mathrm{Adj}$ for $l\in\beta$, $\nu^I=\prod_{l,h}\boldsymbol\nu_{l,h}^{I_{l,h}}$, and define the $K$-linear map
\begin{equation}\label{eq:Tdef}
 T(A)=\sum_{|I|<1}D_IA\cdot \mathbf D_0^{\,n(b-w(I))}\,\nu^I .
\end{equation}

\begin{lemma}\label{lem:T}
Suppose $\delta\ne0$ and $\deg\mathrm{den},\deg\mathrm{num}_l\le N$. Then:
\begin{enumerate}
\item $T(QA)=Q\,T(A)$ for $Q\in\mathcal P_\alpha$, and $T(1)=\delta^{n}$.
\item If $0\le\omega_l\le t_0$ for all $l$, then
\[
 T\mathcal V_\omega(\gamma)\subseteq\mathcal V_\omega\bigl(\gamma+t_0(nN+1)\bigr)\subseteq\mathcal V_\omega\bigl(\gamma+t_0(nN+N+1)\bigr).
\]
\item If $b'\in\N$, $b'\ge1$, $A\in\mathcal V(b')$ and $A$ vanishes on the graph, then
\[
 \delta^{\,n(b'-1)}T(A)\in\mathcal R^{\rm pol}_{b'}(\mathbf{rel})\cdot\mathcal V(b'+nNb').
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Three facts on Witt polynomials.} (a) The coordinate $(\mathbf X+\mathbf Y)_{l,h}$ is isobaric of weight $p^h$ when $X_{l,i},Y_{l,i}$ have weight $p^i$ (proof of Lemma~\ref{lem:wittfilt}). Hence, if $A\in\mathcal V_\omega(\gamma)$, every monomial $X^JY^I$ of $A(\mathbf X+\mathbf Y)$ has $\omega(J)+\omega(I)\le\gamma$, i.e.
\begin{equation}\label{eq:DIweight}
 D_IA\in\mathcal V_\omega(\gamma-\omega(I)),\qquad\text{in particular } D_IA=0\ \text{if } A\in\mathcal V(b'),\ |I|>b' .
\end{equation}
(b) The coordinate $(\mathbf u\mathbf a)_h$ of a product is bihomogeneous of weight $p^h$ in the coordinates of $\mathbf u$ and of weight $p^h$ in those of $\mathbf a$ (replace $\mathbf u$ by $[\lambda]\mathbf u$, resp. $\mathbf a$ by $[\lambda]\mathbf a$). (c) Say that $\mathbf a\in\W(\mathcal P_{\alpha\sqcup\beta})$ has $\omega$-weight at most $C$ if $\mathbf a_h\in\mathcal V_\omega(Cp^{h+1-n})$ for $h<n$.

As in Proposition~\ref{prop:weights} (Lemma~\ref{lem:wittfilt} with $\alpha=0$ and $F_d=\mathcal V_\omega(dp^{1-n})$), these weights are maximal under sums and additive under products; $\mathbf X_l$ has $\omega$-weight $\omega_l$ and elements of $W$ have weight $0$. Hence, if $0\le\omega\le t_0$,
\[
 \mathbf D,\ [\mathbf D_0],\ \mathbf D-[\mathbf D_0]:\ t_0N,\qquad \mathrm{Adj}:\ (n-1)t_0N,\qquad \mathbf{rel}_l:\ t_0(N+1),\qquad \boldsymbol\nu_l:\ t_0(nN+1),
\]
so $\nu^I\in\mathcal V_\omega(t_0(nN+1)|I|)$ and $\mathbf D_0\in\mathcal V_\omega(t_0Np^{1-n})$.

(1) Since $\boldsymbol\nu_l=0$ for $l\in\alpha$, only $I$ supported on $\beta$ contribute to \eqref{eq:Tdef}. For such $I$ and $Q\in\mathcal P_\alpha$, the coefficient of $Y^I$ in $Q(\mathbf X_\alpha+\mathbf Y_\alpha)A(\mathbf X+\mathbf Y)$ is $Q\,D_IA$. Also $D_I1=0$ for $I\ne0$, so $T(1)=\mathbf D_0^{nb}=\delta^n$.

(2) Let $A\in\mathcal V_\omega(\gamma)$ and $|I|<1$. By \eqref{eq:DIweight} and (c), the term of $I$ in \eqref{eq:Tdef} has $\omega$-weight at most
\[
 \gamma-\omega(I)+t_0Nn(1-|I|)+t_0(nN+1)|I|\le\gamma+t_0nN+t_0|I|\le\gamma+t_0(nN+1).
\]

(3) \emph{Expansion along the graph.} Let $\xi$ be as in Lemma~\ref{lem:generic} and $\mathbb S^+=\operatorname{Frac}\mathcal P_{\alpha\sqcup\beta}\supseteq\mathbb S$, so that $\mathbf X_l\in\W(\mathbb S^+)$ for all $l$. In $\W(\mathbb S^+)$, \eqref{eq:adj} gives $\mathbf D^{-1}\equiv[\mathbf D_0^{-n}]\mathrm{Adj}$, hence $\xi_l-\mathbf X_l=-\mathbf D^{-1}\mathbf{rel}_l\equiv[\mathbf D_0^{-n}]\boldsymbol\nu_l\pmod{V^n}$ for $l\in\beta$, and $\xi_\alpha=\mathbf X_\alpha$.

Coordinatewise, $(\xi-\mathbf X)_{l,h}=\mathbf D_0^{-np^h}\boldsymbol\nu_{l,h}$. Substituting $\mathbf Y=\xi-\mathbf X$ in $A(\mathbf X+\mathbf Y)$ and using $\operatorname{ev}_\xi A=0$ and \eqref{eq:DIweight},
\[
 0=\delta^{nb'}\operatorname{ev}_\xi A=\sum_{|I|\le b'}D_IA\cdot \mathbf D_0^{\,n(bb'-w(I))}\,\nu^I .
\]
All terms lie in $\mathcal P_{\alpha\sqcup\beta}$, and $\mathcal P_{\alpha\sqcup\beta}\to\mathbb S^+$ is injective, so this holds in $\mathcal P_{\alpha\sqcup\beta}$. The terms with $|I|<1$ sum to $\delta^{n(b'-1)}T(A)$. Hence
\[
 \delta^{n(b'-1)}T(A)=-\sum_{1\le|I|\le b'}D_IA\cdot \mathbf D_0^{\,n(bb'-w(I))}\,\nu^I .
\]
\emph{Each term.} By (b), with $\boldsymbol\nu_l=\mathbf{rel}_l\cdot(-\mathrm{Adj})$, $\nu^I$ is a sum of products $m\cdot m'$, where $m$ is a monomial in the coordinates of the $\mathbf{rel}_l$ of weight $w(I)/b=|I|\in[1,b']$, so $m\in\mathcal R^{\rm pol}_{b'}(\mathbf{rel})$, and $m'$ is a monomial in the coordinates of $-\mathrm{Adj}$ of weight $w(I)$, so $m'\in\mathcal V((n-1)N|I|)$ by (c).

By \eqref{eq:DIweight},
\[
 D_IA\in\mathcal V(b'-|I|),\qquad \mathbf D_0^{n(bb'-w(I))}\in\mathcal V(nN(b'-|I|)).
\]
The cofactor of $m$ therefore lies in
\[
 \mathcal V\bigl(b'-|I|+nN(b'-|I|)+(n-1)N|I|\bigr)\subseteq\mathcal V(b'+nNb').\qedhere
\]
\end{proof}

The denominators of the generic point are controlled directly.

\begin{lemma}\label{lem:clear}
Suppose $\delta\ne0$, $\deg\mathrm{den},\deg\mathrm{num}_l\le N$, and let $\xi$ be as in Lemma~\ref{lem:generic}. Let $b'\in\N$.
\begin{enumerate}
\item If $y\in\mathcal O_{(E,\xi_\alpha)}(b')$, then $\delta^{\,nb'}y=Q$ in $\mathbb S$ for some $Q\in\mathcal V((nN+1)b')\cap\mathcal P_\alpha$.
\item $A\in\mathcal V(b') \Longrightarrow \operatorname{ev}_\xi A\in\mathcal O_{(E,\xi_\alpha)}((N+1)b')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \emph{The universal inverse.} Let $B=K[d_0,\dots,d_{n-1}]$ and $d=(d_0,\dots,d_{n-1},0,\dots)$. Lemma~\ref{lem:winv} with $S=B[d_0^{-1}]$, $A'=B$, $x=d$, $u=1$ gives $e=d^{-1}$ with $e_h\in d_0^{-(h+1)p^h}B$ $(h<n)$. Put $D_h=d_0^{(h+1)p^h}e_h\in B$. Replacing $d$ by $[\lambda]d$ replaces $e$ by $[\lambda^{-1}]e$, so $D_h$ is homogeneous of degree $hp^h$ when $d_j$ has degree $p^j$.

\emph{Specialization.} By Proposition~\ref{prop:weights}(2),(3), $\mathrm{den}(\mathbf X_\alpha)$ has weight at most $N$ over $\mathbf X_\alpha$; the coefficients lie in $W$, whose coordinates lie in $K\subseteq\mathcal V(0)$. So $d_j\mapsto\mathrm{den}(\mathbf X_\alpha)_j\in\mathcal V(Np^{j+1-n})$ maps $D_h$ into $\mathcal V(Nhp^{h+1-n})$ and $d_0$ into $\mathcal V(Np^{1-n})$, and in $\mathbb S$
\[
 E_h=\mathrm{den}(\mathbf X_\alpha)_0^{-(h+1)p^h}\,D_h\bigl(\mathrm{den}(\mathbf X_\alpha)\bigr)\qquad(h<n).
\]
\emph{Clearing.} $\mathcal O_{(E,\xi_\alpha)}(b')=\operatorname{ev}_{(E,\xi_\alpha)}\mathcal V(b')$ is spanned over $K$ by the elements $y=\prod_hE_h^{a_h}\cdot m$ with $m$ a monomial in the coordinates of $\mathbf X_\alpha$ and $\sum_ha_hp^{h+1-n}+\operatorname{wt}(m)\le b'$; and $\delta^{nb'}y_s=Q_s$ $(s\le s_0)$, $c_s\in K$ imply $\delta^{nb'}\sum_sc_sy_s=\sum_sc_sQ_s$, with $\mathcal V((nN+1)b')\cap\mathcal P_\alpha$ a $K$-subspace.

So it suffices to take such a $y$. Put
\[
 r=\sum_ha_h(h+1)p^h\le np^{n-1}\sum_ha_hp^{h+1-n}\le np^{n-1}b'.
\]
Since $\delta=\mathrm{den}(\mathbf X_\alpha)_0^{\,p^{n-1}}$,
\[
 \delta^{nb'}y=\mathrm{den}(\mathbf X_\alpha)_0^{\,np^{n-1}b'-r}\prod_hD_h\bigl(\mathrm{den}(\mathbf X_\alpha)\bigr)^{a_h}\cdot m\in\mathcal P_\alpha,
\]
of weight at most $Np^{1-n}(np^{n-1}b'-r)+N\sum_ha_hhp^{h+1-n}+\operatorname{wt}(m)=nNb'-N\sum_ha_hp^{h+1-n}+\operatorname{wt}(m)\le(nN+1)b'$.

(2) Over $(E,\xi_\alpha)$, the vectors $\xi_\alpha$ and $E$ have weight at most $1$, and $\mathrm{num}_l(\xi_\alpha)$ has weight at most $N$ (Proposition~\ref{prop:weights}(2),(3)). Hence $\xi_l=E\,\mathrm{num}_l(\xi_\alpha)$ has weight at most $N+1$, and Proposition~\ref{prop:weights}(4) gives
\[
 \operatorname{ev}_\xi\mathcal V(b')=\mathcal O_\xi(b')\subseteq\mathcal O_{(E,\xi_\alpha)}((N+1)b').
\]
\end{proof}

\begin{lemma}\label{lem:transfer}
Let $b'\in\N$, $b'\ge1$, $e\in\N$ with $eN\le b'$, $A\in\mathcal V(b')\subseteq\mathcal P_{\alpha\sqcup\beta}$ and $Q\in\mathcal V(b')\cap\mathcal P_\alpha$ with $\delta^e\operatorname{ev}_\xi A=Q$ in $\mathbb S$. Then
\[
 \delta^{\,e+n(2b'-1)}T(A)-\delta^{\,2nb'}Q\in\mathcal R^{\rm pol}_{2b'}(\mathbf{rel})\cdot\mathcal V(2b'+2nNb').
\]
\end{lemma}

\begin{proof}
Put $A'=\delta^eA-Q\in\mathcal V(2b')$. Then $\operatorname{ev}_\xi A'=0$, so $A'$ vanishes on the graph by Lemma~\ref{lem:generic}. Lemma~\ref{lem:T}(3) with $2b'$ gives
\[
 \delta^{n(2b'-1)}T(A')\in\mathcal R^{\rm pol}_{2b'}(\mathbf{rel})\mathcal V(2b'+2nNb').
\]
By Lemma~\ref{lem:T}(1),
\[
 T(A')=\delta^eT(A)-Q\,\delta^n,\qquad
 \delta^{n(2b'-1)}T(A')=\delta^{e+n(2b'-1)}T(A)-\delta^{2nb'}Q.\qedhere
\]
\end{proof}

\subsection{The extrapolation lemma}\label{nf:heading510}
Using the notation of \S\ref{nf:heading508}, we prove that a Nullstellensatz chain and the vanishing of $\mathcal W_{3L}$ at a zero of the system force $p\mid\mathrm{den}$. This replaces the binary form argument used over $\Q$.

Let $\mathrm{den},\mathrm{num}_l,\rho_i\in W[X_\alpha]$ and add two variables $X_{\mathsf a},X_{\mathsf u}$. The \emph{extended system} on $\iota^+=(\alpha\sqcup\beta)\sqcup\{\mathsf a,\mathsf u\}$ consists of
\begin{equation}\label{eq:extsys}
 \mathrm{den}\cdot X_l-\mathrm{num}_l\ (l\in\beta),\qquad \rho_i\ (i\in\kappa),\qquad X_{\mathsf u}-(1+X_{\mathsf a}\,\mathrm{den}).
\end{equation}
Write $r^+$ for this family and $\mathcal R^+_k=\mathcal R^{\rm pol}_k(r^+)$.

\begin{proposition}\label{prop:extrap}
Let $N,n,k,H,L,t\in\N$ with $n\ge1$, put
\[
 c_*=\bigl((N+n+k+t+2)(H+2)^L\bigr)^{10},\qquad k'\ge c_*^3 ,
\]
and let $\mathrm{den},\mathrm{num}_l,\rho_i\in W[X_\alpha]$ have total degree at most $N$. Let $\tau:\iota^+\to[0,t]$, $\gamma:\N\to\R$, $u:\N\to\alpha$, and assume a Nullstellensatz chain of length $L$ (Definition~\ref{def:chain}) for $(\mathrm{den},\mathrm{num},\rho,u,\tau|_{\alpha\sqcup\beta},\gamma,k)$. Build $\mathcal W_j$ from $r^+$ with $k'$ and the stages
\begin{equation}\label{eq:stages}
\begin{array}{c|c|c|c}
 j & u_j & g_j & \gamma_j\\\hline
 3a+1 & u_a & H(H+2)^a & (H+1)(H+2)^a\gamma_a+t(nN+N+1)\\
 j\not\equiv1\pmod 3 & \mathsf u & c_*+1 & c_*
\end{array}
\end{equation}
If $x\in W^{\iota^+}$ is a zero of \eqref{eq:extsys} and $\mathcal W_{3L}$ vanishes at $x$, then $\mathrm{den}(x_\alpha)_0=0$, that is, $p\mid\mathrm{den}(x_\alpha)$ in $W$.
\end{proposition}

The stages $3a+1$ carry the chain; the stages $3a$ and $3a+2$ divide by $\mathrm{den}$ (Lemma~\ref{lem:divide}). We first prove the two lemmas, then the proposition.

\begin{lemma}\label{lem:divide}
In the situation of Proposition~\ref{prop:extrap}, let $j\not\equiv1\pmod3$, $\epsilon\le c_*$, $K_0\le2c_*^2$ and $B\in\mathcal V(c_*)\cap\mathcal V_\tau(c_*)$ with
\[
 \delta^\epsilon B\in(\mathcal W_j+\mathcal R^+_{k'})\,\mathcal V(K_0).
\]
Then $B\in\mathcal W_{j+1}$.
\end{lemma}

\begin{proof}
Put $\mathsf U=\operatorname{emb}(X_{\mathsf u})$, $\mathsf A=\operatorname{emb}(X_{\mathsf a})$, both in $\mathcal V(1)$, $g=c_*+1$ and
\[
 \Sigma=\sum_{i<g}\mathsf U^i,\qquad C=\sum_{i<\epsilon}(1-\mathsf U^g)^i .
\]
The geometric sums give $(1-\mathsf U)\Sigma=1-\mathsf U^g$ and $1-(1-\mathsf U^g)^\epsilon=\mathsf U^gC$. Hence $1=\mathsf U^gC+\Sigma^\epsilon(1-\mathsf U)^\epsilon$ and
\begin{equation}\label{eq:split}
 B=\mathsf U^gCB+\Sigma^\epsilon(-\mathsf A)^\epsilon\,\delta^\epsilon B+\Sigma^\epsilon\bigl((1-\mathsf U)^\epsilon-(-\mathsf A\delta)^\epsilon\bigr)B .
\end{equation}
The relation $X_{\mathsf u}-(1+X_{\mathsf a}\mathrm{den})$ belongs to $r^+$. The zeroth coordinate of its Witt vector, raised to the power $b$, is $\mathsf U-1-\mathsf A\delta$, a monomial combination of weight $1$ in the coordinates of that vector, hence
\[
 (1-\mathsf U)-(-\mathsf A\delta)\in\mathcal R^+_{k'} .
\]
Since $x^\epsilon-y^\epsilon=(x-y)\sum_{i<\epsilon}x^iy^{\epsilon-1-i}$, the third term of \eqref{eq:split} lies in $\mathcal R^+_{k'}\mathcal V(2\epsilon g+c_*)$. The second term lies in $(\mathcal W_j+\mathcal R^+_{k'})\mathcal V(K_0+2\epsilon g)$ by hypothesis, and the first in $K\mathsf U^g\cdot\mathcal V(\epsilon g+c_*)$. All multiplier weights are at most
\[
 K_0+2\epsilon g+c_*\le2c_*^2+2c_*(c_*+1)+c_*=4c_*^2+3c_*\le5c_*^2\le k' ,
\]
since $c_*\ge2^{10}\ge5$ and $k'\ge c_*^3$. Now $U_j=\mathsf U^{g}$ for $j\not\equiv1$, so $B\in(KU_j+\mathcal R^+_{k'}+\mathcal W_j)\mathcal V(k')$. Also $B\in\mathcal V(k')\cap\mathcal V_\tau(\gamma_j)$ since $\gamma_j=c_*$. By \eqref{eq:Wstep}, $B\in\mathcal W_{j+1}$.
\end{proof}

Lemma~\ref{lem:divide} is the polynomial form of division by $\mathrm{den}$: where $\mathsf U$ vanishes to the order prescribed at stage $j$, one has $\mathsf A\delta\equiv-1$, so $\delta$ is invertible.

\begin{lemma}\label{lem:pigeon}
Let $u\in\mathcal V(1)$, $r_i\in\mathcal V(k)$ and $v_i\in\mathcal V(k+1)$ for $i<L'$, and let $e+m=L'$. Put
\[
 W'=\sum_{\substack{I\subseteq[L']\\|I|<m}}u^{\,L'-|I|-e}\prod_{i\notin I}r_i\prod_{i\in I}v_i,\qquad
 A=\sum_{\substack{I\subseteq[L']\\|I|\ge m}}\prod_{i\notin I}(ur_i)\prod_{i\in I}v_i .
\]
Then
\[
 \prod_{i<L'}(ur_i+v_i)=u^eW'+A,\qquad W'\in\mathcal V(L'(k+1)-e).
\]
\end{lemma}

\begin{proof}
Expand $\prod_i(ur_i+v_i)=\sum_I\prod_{i\notin I}(ur_i)\prod_{i\in I}v_i$. If $|I|<m$ the term has $L'-|I|>e$ factors $u$, and it equals $u^e$ times the corresponding term of $W'$. That term has weight at most $(L'-|I|-e)+(L'-|I|)k+|I|(k+1)\le L'(k+1)-e$ by \eqref{eq:Vmult}.
\end{proof}

In words: in a product of $e+m$ factors $ur_i+v_i$, every term of the expansion contains either more than $e$ factors $ur_i$ or at least $m$ factors $v_i$.

\begin{proof}[Proof of Proposition~\ref{prop:extrap}]
\emph{Step 0: reduction to the generic point.} If $\delta=0$ then $\theta(\mathrm{den}(x_\alpha))=\operatorname{ev}_x\delta=0$ and we are done. Let $\delta\ne0$ and let $\mathbb S,\xi,E$ be as in Lemma~\ref{lem:generic}. The point $(\xi,E)$ satisfies the hypotheses of Definition~\ref{def:chain}.

Fix the resulting chain $\mathcal C_0,\dots,\mathcal C_L\subseteq\mathbb S$ and write $\mathcal O(\gamma)=\mathcal O_{(E,\xi_\alpha)}(\gamma)$, $\mathcal R=\mathcal R_k(\rho(\xi_\alpha))$.

Let $\pi:\mathcal P_\alpha\to\mathcal P_{\iota^+}$ and $\pi':\mathcal P_{\alpha\sqcup\beta}\to\mathcal P_{\iota^+}$ be the inclusions; they preserve $\mathcal V_\omega(\gamma)$ for the restricted weights.

\emph{Constants.} Put $V=(N+2)(k+1)$, $\Lambda=2V(H+2)^{2L}$, $e_*=n\Lambda$ and
\[
 \Lambda_a=V\bigl((H+2)^{L+1}-(H+2)^{a+1}\bigr)+V(H+2)^L\qquad(0\le a\le L).
\]
These satisfy, the first inequality for $0\le a<L$ and the other two for $0\le a\le L$,
\begin{equation}\label{eq:Lambda}
 \Lambda_{a+1}+V(H+1)(H+2)^{a+1}\le\Lambda_a,\qquad \Lambda_a+(H+2)^a(N+1)k\le\Lambda,\qquad (H+2)^Lk\le\Lambda_L,
\end{equation}
by $(H+2)^{a+2}=(H+2)^{a+1}+(H+1)(H+2)^{a+1}$ and $(N+1)k\le V$: for $a<L$, $\Lambda_a+(H+2)^aV\le V(H+2)^{L+1}+V(H+2)^L\le2V(H+2)^{2L}$, and $\Lambda_L+(H+2)^L(N+1)k\le2V(H+2)^L\le\Lambda$. Moreover, with $s=N+n+k+t+2$ and $h=(H+2)^L$,
\begin{equation}\label{eq:cstar}
 (t+1)\bigl(4(n+1)(nN+1)\Lambda+nN+N+1\bigr)\le 9s^6h^2\le(sh)^{10}=c_* ,
\end{equation}
since $t+1,n+1\le s$, $nN+1,(N+2)(k+1),nN+N+1\le s^2$ and $9\le s^4$.

Put $\mathcal W^\sharp_j=(\mathcal W_j+\mathcal R^+_{k'})\mathcal V(c_*^2)$. Since $\mathcal C_a+\mathcal R\subseteq\mathcal O((N+1)k)$, we have $(\mathcal C_a+\mathcal R)^{(H+2)^a}\mathcal O(\Lambda_a)\subseteq\mathcal O(\Lambda)$ by \eqref{eq:Lambda}, and Lemma~\ref{lem:clear}(1) applies to its elements with $b'=\Lambda$.

\emph{Claim $\mathsf I(a)$, $0\le a\le L$.} For every $y\in(\mathcal C_a+\mathcal R)^{(H+2)^a}\mathcal O(\Lambda_a)$ and every $Q\in\mathcal P_\alpha$ with $Q=\delta^{e_*}y$ in $\mathbb S$, we have $\pi(Q)\in\mathcal W^\sharp_{3a}$.

\emph{Proof of $\mathsf I(0)$.} Here $y\in\mathcal R\,\mathcal O(\Lambda_0)$. The space $\mathcal R\,\mathcal O(\Lambda_0)$ is spanned by the products $y=\varrho o$ with $\varrho=\operatorname{ev}_\xi R_0$, $R_0$ a monomial of weight in $[1,k]$ in the coordinates of $\rho(\mathbf X_\alpha)$, and $o\in\mathcal O(\Lambda_0)$.

If $y=\sum_sc_sy_s$ with such $y_s$ and $Q_s\in\mathcal P_\alpha$, $Q_s=\delta^{e_*}y_s$ in $\mathbb S$ (Lemma~\ref{lem:clear}(1), as $y_s\in\mathcal O(\Lambda)$), then $Q=\sum_sc_sQ_s$ in $\mathcal P_\alpha$, as $\mathcal P_\alpha\to\mathbb S$ is injective; since $\mathcal W^\sharp_0$ is a $K$-subspace, it suffices to treat one such $y$ and the corresponding $Q$.

By Lemma~\ref{lem:clear}(1), $\delta^{e_*}o=Q_o$ with $Q_o\in\mathcal V((nN+1)\Lambda)$. Then $Q=R_0Q_o$ in $\mathbb S$ and, $\mathcal P_\alpha\to\mathbb S$ being injective, $Q=R_0Q_o$ in $\mathcal P_\alpha$; $\pi(R_0)\in\mathcal R^+_{k'}$ since the $\rho_i$ belong to $r^+$, and $(nN+1)\Lambda\le c_*^2$ by \eqref{eq:cstar}. Thus $\pi(Q)\in\mathcal W^\sharp_0$.

\emph{Proof of $\mathsf I(a)\Rightarrow\mathsf I(a+1)$.} Put $m=(H+2)^a$, $L'=(H+1)(H+2)^a$, so $(H+2)^{a+1}=m+L'$. Call $P\in\mathcal P_{\alpha\sqcup\beta}$ \emph{admissible} if $P\in\mathcal V_\tau(\gamma_a)\cap\mathcal V(k)$ and $\operatorname{ev}_\xi P-\theta(\xi_{u_a})\operatorname{ev}_\xi R\in(\mathcal C_a+\mathcal R)\mathcal O(k)$ for some $R\in\mathcal V(k)$, and let $\mathcal P^{\rm adm}$ be the span of the values $\operatorname{ev}_\xi P$. By \eqref{eq:chainstep},
\[
 \mathcal C_{a+1}+\mathcal R\subseteq\mathcal P^{\rm adm}\mathcal O(k)+(\mathcal C_a+\mathcal R)\mathcal O(k),
\]
and therefore
\[
 (\mathcal C_{a+1}+\mathcal R)^{m+L'}\mathcal O(\Lambda_{a+1})\subseteq\sum_{i=0}^{m+L'}\bigl(\mathcal P^{\rm adm}\mathcal O(k)\bigr)^i\bigl((\mathcal C_a+\mathcal R)\mathcal O(k)\bigr)^{m+L'-i}\mathcal O(\Lambda_{a+1}).
\]
Both $\mathcal P^{\rm adm}\mathcal O(k)$ and $(\mathcal C_a+\mathcal R)\mathcal O(k)$ lie in $\mathcal O(V)$.

\emph{Reduction to one term.} Let $y,Q$ be as in $\mathsf I(a+1)$ and $y=\sum_sy_s$ with each $y_s$ a term of one of the two kinds below. Each $y_s$ lies in $\mathcal O(\Lambda)$ (shown below), so Lemma~\ref{lem:clear}(1) with $b'=\Lambda$ gives $Q_s\in\mathcal P_\alpha$ with $\delta^{e_*}y_s=Q_s$ in $\mathbb S$.

Then $\delta^{e_*}y=\sum_sQ_s$, and $Q=\sum_sQ_s$ in $\mathcal P_\alpha$ as $\mathcal P_\alpha\to\mathbb S$ is injective. Since $\mathcal W^\sharp_{3a+3}$ is a $K$-subspace, it suffices to prove $\pi(Q_s)\in\mathcal W^\sharp_{3a+3}$ for each $s$.

\emph{Terms with $i\le L'$.} They lie in $(\mathcal C_a+\mathcal R)^m\mathcal O(mk+L'V+\Lambda_{a+1})\subseteq(\mathcal C_a+\mathcal R)^m\mathcal O(\Lambda_a)$ by \eqref{eq:Lambda}. By $\mathsf I(a)$ and $\mathcal W_{3a}\subseteq\mathcal W_{3a+3}$ they satisfy the conclusion of $\mathsf I(a+1)$.

\emph{Terms with $i>L'$.} They lie in the span of $\operatorname{ev}_\xi\bigl(\prod_{i<L'}P_i\bigr)\cdot z'$ with admissible $P_i$ and $z'\in\mathcal O(w')$, $(N+1)L'k+w'\le\Lambda$. Indeed, choose $L'$ of the $i$ factors from $\mathcal P^{\rm adm}\mathcal O(k)$; by Lemma~\ref{lem:clear}(2), $\operatorname{ev}_\xi P_i\in\mathcal O((N+1)k)$, and the remaining factors contribute $z'\in\mathcal O(w')$ with $w'=L'k+mV+\Lambda_{a+1}$ (the $L'$ cofactors in $\mathcal O(k)$ and $m$ further factors in $\mathcal O(V)$); as $(N+2)k\le V$,
\[
 (N+1)L'k+w'\le(m+L')V+\Lambda_{a+1}=(H+2)^{a+1}V+\Lambda_{a+1}\le\Lambda ,
\]
by the computation after \eqref{eq:Lambda} for $a+1<L$, and by $\Lambda_L+(H+2)^LV=2V(H+2)^L\le\Lambda$ for $a+1=L$. In particular these terms lie in $\mathcal O(\Lambda)$, as do the terms with $i\le L'$ (by \eqref{eq:Lambda}).

Fix such a product and write $P_i=\mathsf b r_i+v_i$ with $\mathsf b=\operatorname{emb}(X_{u_a})\in\mathcal V(1)$, $r_i=R_i\in\mathcal V(k)$ and $v_i=P_i-\mathsf bR_i\in\mathcal V(k+1)$, so that $\operatorname{ev}_\xi v_i\in(\mathcal C_a+\mathcal R)\mathcal O(k)$.

Lemma~\ref{lem:pigeon} with $e=H(H+2)^a$, $m=(H+2)^a$ gives $\prod_iP_i=\mathsf b^eW'+A$ with $W'\in\mathcal V(L'(k+1))$. Every term of $A$ contains at least $m$ factors $v_i$, and its other factors have values in $\mathcal O(V)$; since $\mathcal C_a+\mathcal R\subseteq\mathcal O((N+1)k)$,
\[
 \operatorname{ev}_\xi A\in(\mathcal C_a+\mathcal R)^m\mathcal O(L'V)\subseteq(\mathcal C_a+\mathcal R)^m\mathcal O(\Lambda_a)
\]
by \eqref{eq:Lambda}.

(i) \emph{The part $A$ lies in stage $3a+1$.} Clear the denominators of $\operatorname{ev}_\xi A$ by Lemma~\ref{lem:clear}(1): $\delta^{e'}\operatorname{ev}_\xi A=Q_A\in\mathcal V(b')$ with $b'=(nN+1)\Lambda$ and $e'\le n\Lambda$. By $\mathsf I(a)$, $\pi(Q_A\delta^{e_*-e'})\in\mathcal W^\sharp_{3a}$. Since $A\in\mathcal V(L'(k+1))\subseteq\mathcal V(b')$, $Q_A\in\mathcal V(b')$ and $e'N\le nN\Lambda\le b'$, Lemma~\ref{lem:transfer} gives
\[
 \delta^{e'+n(2b'-1)}T(A)=\delta^{2nb'}Q_A+\Delta_A,\qquad \Delta_A\in\mathcal R^{\rm pol}_{2b'}(\mathbf{rel})\,\mathcal V(2b'+2nNb');
\]
the Witt vectors $\mathbf{rel}_l$ are the relations $\mathrm{den}X_l-\mathrm{num}_l$ of $r^+$, so $\Delta_A\in\mathcal R^+_{k'}\mathcal V(2b'+2nNb')$ because $2b'\le k'$. Multiply by $\delta^{e_*-e'}\in\mathcal V((e_*-e')N)$ and put $\epsilon=e_*+n(2b'-1)$. With $\delta^{2nb'}\in\mathcal V(2nNb')$ and \eqref{eq:Vmult},
\[
\begin{aligned}
 &\delta^{\epsilon}\,\pi'(T(A))=\delta^{2nb'}\,\pi\bigl(Q_A\delta^{e_*-e'}\bigr)+\delta^{e_*-e'}\pi'(\Delta_A)\in(\mathcal W_{3a}+\mathcal R^+_{k'})\,\mathcal V(c_*^2+2nNb')\\&\qquad+\mathcal R^+_{k'}\,\mathcal V\bigl((2+2nN)b'+nN\Lambda\bigr).
\end{aligned}
\]
By \eqref{eq:cstar}, $c_*\ge4(n+1)b'$ and $c_*\ge nN+N+1$; with $\Lambda\le b'$ and $e'\le e_*=n\Lambda$ this gives
\[
\epsilon\le3nb'\le c_*,\qquad 2nNb'\le c_*^2,\qquad(2+2nN)b'+nN\Lambda\le(2+3nN)b'\le4(n+1)b'(nN+N+1)\le c_*^2 ,
\]
and therefore
\[
 \delta^{\epsilon}\,\pi'(T(A))\in(\mathcal W_{3a}+\mathcal R^+_{k'})\,\mathcal V(2c_*^2),\qquad \epsilon\le c_* .
\]
Since $A\in\mathcal V(L'(k+1))\subseteq\mathcal V_\tau(tL'(k+1))$ by \eqref{eq:Vmult} and $\tau\le t$, and $L'(k+1)\le\Lambda$, Lemma~\ref{lem:T}(2) with $\omega=\mathbf 1$ and with $\omega=\tau$, $t_0=t$, gives $T(A)\in\mathcal V(\Lambda+nN+1)\cap\mathcal V_\tau\bigl(t(\Lambda+nN+1)\bigr)\subseteq\mathcal V(c_*)\cap\mathcal V_\tau(c_*)$ by \eqref{eq:cstar}. Lemma~\ref{lem:divide} with $j=3a$ gives $\pi'(T(A))\in\mathcal W_{3a+1}$.

(ii) \emph{The product lies in stage $3a+2$.} By Lemma~\ref{lem:T}(1), $T(\mathsf b^eW')=\mathsf b^eT(W')$, and $\pi'(\mathsf b)=\operatorname{emb}(X_{u_{3a+1}})$, $g_{3a+1}=e$. Hence
\[
 \pi'\Bigl(T\bigl(\textstyle\prod_iP_i\bigr)\Bigr)\in K\,U_{3a+1}\,\mathcal V(k')+\mathcal W_{3a+1}\subseteq\bigl(KU_{3a+1}+\mathcal R^+_{k'}+\mathcal W_{3a+1}\bigr)\mathcal V(k').
\]
For the weights: $\prod_iP_i\in\mathcal V(L'k)\cap\mathcal V_\tau(L'\gamma_a)$, and by Lemma~\ref{lem:T}(2) with $t_0=t$,
\[
\begin{aligned}
 &T\Bigl(\prod_iP_i\Bigr)\in\mathcal V_\tau\bigl((H+1)(H+2)^a\gamma_a+t(nN+N+1)\bigr)=\mathcal V_\tau(\gamma_{3a+1}),\\
 &T\Bigl(\prod_iP_i\Bigr)\in\mathcal V(\Lambda+nN+N+1)\subseteq\mathcal V(k').
\end{aligned}
\]
By \eqref{eq:Wstep}, $\pi'\bigl(T(\prod_iP_i)\bigr)\in\mathcal W_{3a+2}$.

(iii) \emph{Return to $Q$ and division at stage $3a+2$.} Let $Q=\delta^{e_*}\operatorname{ev}_\xi\bigl(\prod_iP_i\bigr)z'$ with $Q\in\mathcal P_\alpha$. Put $L''=(N+1)L'k$. By Lemma~\ref{lem:clear} there are $Q_P\in\mathcal V((nN+1)L'')$ and $O'\in\mathcal V((nN+1)\Lambda)$ in $\mathcal P_\alpha$ with
\[
 \delta^{\,nL''}\operatorname{ev}_\xi\Bigl(\prod_iP_i\Bigr)=Q_P,\qquad \delta^{\,e_*}z'=O',\qquad\text{hence}\qquad Q_PO'=\delta^{\,nL''}Q .
\]
Lemma~\ref{lem:transfer} with $A=\prod_iP_i$, $e=nL''$ and $b''=(nN+1)L''+1$ gives $\Delta:=\delta^{\,nL''+n(2b''-1)}T(\prod_iP_i)-\delta^{\,2nb''}Q_P\in\mathcal R^{\rm pol}_{2b''}(\mathbf{rel})\mathcal V(2b''+2nNb'')$. Therefore
\[
 \delta^{\,2nb''+nL''}\pi(Q)=\pi'\Bigl(T\bigl(\textstyle\prod_iP_i\bigr)\Bigr)\,\pi(O')\,\delta^{\,nL''+n(2b''-1)}-\pi'(\Delta)\,\pi(O').
\]
Here $\prod_iP_i\in\mathcal V(L'k)\subseteq\mathcal V(b'')$, $Q_P\in\mathcal V(b'')$ and $nL''N\le b''$, as Lemma~\ref{lem:transfer} requires; $\operatorname{ev}_\xi\prod_iP_i\in\mathcal O(L'')$ by Lemma~\ref{lem:clear}(2), and $z'\in\mathcal O(w')\subseteq\mathcal O(\Lambda)$. By $L''\le\Lambda$, $\Lambda\ge4$, $b''\le(nN+1)\Lambda+1\le2(nN+1)\Lambda$ and \eqref{eq:cstar} ($c_*\ge4(n+1)(nN+1)\Lambda$, $c_*\ge nN+N+1$),
\[
\begin{aligned}
 &2nb''+nL''\le2n(nN+1)\Lambda+2n+n\Lambda\le4n(nN+1)\Lambda\le c_*,\qquad 2b''\le c_*\le k',\\
 &(nN+1)\Lambda+nN\bigl(L''+2b''\bigr)\le5(nN+1)^2\Lambda\le c_*^2,\\ &(2+2nN)b''+(nN+1)\Lambda\le5(nN+1)^2\Lambda\le c_*^2,
\end{aligned}
\]
with $\pi(O')\in\mathcal V((nN+1)\Lambda)$, $\delta\in\mathcal V(N)$ and $\mathcal R^{\rm pol}_{2b''}(\mathbf{rel})\subseteq\mathcal R^+_{k'}$. So the first term lies in $\mathcal W_{3a+2}\mathcal V(c_*^2)$ by (ii), and the second in $\mathcal R^+_{k'}\mathcal V(c_*^2)$.

Moreover $\pi(Q)\in\mathcal V(c_*)\cap\mathcal V_\tau(c_*)$: by Lemma~\ref{lem:clear}(1) for $\operatorname{ev}_\xi(\prod_iP_i)z'\in\mathcal O(\Lambda)$ and injectivity of $\mathcal P_\alpha\to\mathbb S$, $Q\in\mathcal V((nN+1)\Lambda)\subseteq\mathcal V_\tau(t(nN+1)\Lambda)$ by \eqref{eq:Vmult} and $\tau\le t$, and $(nN+1)\Lambda\le c_*$, $t(nN+1)\Lambda\le c_*$ by \eqref{eq:cstar}.

Lemma~\ref{lem:divide} with $j=3a+2$ gives $\pi(Q)\in\mathcal W_{3a+3}\subseteq\mathcal W^\sharp_{3a+3}$. This completes the induction.

\emph{Conclusion.} From $1\in(\mathcal C_L+\mathcal R)\mathcal O(k)$ we get $1=1^{(H+2)^L}\in(\mathcal C_L+\mathcal R)^{(H+2)^L}\mathcal O((H+2)^Lk)\subseteq(\mathcal C_L+\mathcal R)^{(H+2)^L}\mathcal O(\Lambda_L)$ by \eqref{eq:Lambda}. Claim $\mathsf I(L)$ with $y=1$, $Q=\delta^{e_*}$ gives
\[
 \pi(\delta)^{e_*}\in(\mathcal W_{3L}+\mathcal R^+_{k'})\mathcal V(c_*^2).
\]
Evaluate at $x$. Every element of $\mathcal W_{3L}$ vanishes at $x$ by hypothesis. The Witt vectors of the system \eqref{eq:extsys} vanish at $x$, so all their coordinates vanish and every element of $\mathcal R^+_{k'}$ vanishes at $x$. Therefore
\[
 0=\operatorname{ev}_x\pi(\delta)^{e_*}=\bigl(\mathrm{den}(x_\alpha)_0^{\,b}\bigr)^{e_*},
\]
and $\mathrm{den}(x_\alpha)_0=0$ since $K$ is a field and $be_*=bn\Lambda\ge1$.
\end{proof}

\subsection{Absence of Nullstellensatz chains at all large primes}\label{nf:heading511}
We show that an integral point satisfying the height and norm conditions below cannot have a Nullstellensatz chain at every large prime. The proof combines Proposition~\ref{prop:extrap} with the prime selection of Section~\ref{sec:primes}.

For $x\in\OO_F$ write $\lambda(x)=h_\infty(x)=\log\max(1,\overline{|x|})$ and $\nu(x)=\frac1d\log\max(1,|N_{F/\Q}x|)$, as in \eqref{eq:hnu}; recall $\nu(x)\le\lambda(x)$ for $x\ne0$, and $\mu_F=2d^2e^{\delta_F}$ from \eqref{eq:muF}. We use Proposition~\ref{prop:primes} with
\[
 G=\mathcal G_{0,1}=G_0^{[9]},\qquad G'=G_{\rm pr},\qquad G_{\rm pr}(y)=(y+2)^{6\cdot10^{18}} .
\]
The hypotheses of Proposition~\ref{prop:primes} on $(G,G')$ are monotonicity, $G\ge G_a^{[9]}$, which holds with $a=0$, and \eqref{eq:GGprimehyp}, i.e.
\begin{equation}\label{eq:GGprime}
 (2y+3)G(y)+1\le G'(y)\qquad(y\in\N);
\end{equation}
there $s\in\N$ is unrestricted. For our pair, \eqref{eq:GGprime} holds: with $Z=y+2$ and $E=11^{18}$, the bound $G_0^{[9]}(y)\le Z^{E}$ of Section~\ref{sec:notation} gives
\[
 (2y+3)\mathcal G_{0,1}(y)+1\le(2Z-1)Z^{E}+1\le2Z^{E+1}\le Z^{E+2}\le Z^{6\cdot10^{18}},
\]
since $E+2<5.6\cdot10^{18}$. Hence, by Propositions~\ref{inp:ratnf} and~\ref{inp:numerics}, Proposition~\ref{prop:primes} applies with $G'=G_{\rm pr}$ and
\begin{equation}\label{eq:rho1}
 \varrho_1=\frac1{(4k(y_1+k)+2)^{\mathcal G_{0,1}(y_1)}+1},\qquad 1\le(k+2)^{G_{\rm pr}(y_1)}\varrho_1,\qquad y_1=|\iota|+|\kappa|+n+s .
\end{equation}

The auxiliary unit of Lemma~\ref{lem:divide} must have large norm. Its existence follows from the covering lemma (Lemma~\ref{lem:covering}); the constant $\mu_F$ there is the one above.

\begin{lemma}\label{lem:aux}
Let $D\in\OO_F\setminus\{0\}$ and $X\ge2\delta_F(1)$. There is $a\in\OO_F$ with
\[
 \lambda(a)\le X+1,\qquad \nu(1+aD)\ge X-1 .
\]
\end{lemma}

\begin{proof}
Put $\tau_0=e^X$. Then
\[
 \log(3\mu_F)=\log6+2\log d+\delta_F\le2\delta_F(1)\le X,
\]
so $3\mu_F\le\tau_0$. Apply Lemma~\ref{lem:covering} to $I=D\OO_F$, $N_v=|D|_v$ (so $N(I)=|N_{F/\Q}D|=\prod_vN_v^{m_v}$) and the point $\xi\in F\otimes\R$ whose $v$-component is the positive real number $\tau_0|D|_v$. We get $a\in\OO_F$ with
\[
 \bigl|\tau_0|D|_v-\sigma_v(aD)\bigr|\le\mu_F|D|_v\qquad(v\mid\infty).
\]
For a complex number $Z$ and reals $c_0\ge0$, $r_0$ with $|c_0-Z|\le r_0$ one has $|1+Z|\ge\operatorname{Re}(1+Z)\ge1+c_0-r_0$ and $|Z|\le c_0+r_0$. With $Z=\sigma_v(aD)$, $c_0=\tau_0|D|_v$, $r_0=\mu_F|D|_v$:
\[
 |1+aD|_v\ge1+(\tau_0-\mu_F)|D|_v\ge\tfrac12\tau_0|D|_v,\qquad |a|_v|D|_v\le(\tau_0+\mu_F)|D|_v .
\]
Hence $|a|_v\le\tfrac43\tau_0\le e^{X+1}$, so $\lambda(a)\le X+1$, and
\[
 \nu(1+aD)\ge\frac1d\sum_{v\mid\infty}m_v\log|1+aD|_v\ge X-\log2+\frac1d\log|N_{F/\Q}D|\ge X-1,
\]
since $|N_{F/\Q}D|\ge1$.
\end{proof}

The following bound for values of polynomials of size at most $g$ (Section~\ref{sec:notation}) is used twice.

\begin{lemma}\label{lem:sizeval}
Let $P\in\Z[X_\iota]$ have size at most $g$. Then
\[
 \lambda(P(x))\le g\log2+g\max_{i}\lambda(x_i)\quad(x\in\OO_F^\iota),\qquad
 h(P(x))\le g\log2+g\sum_{i}h(x_i)\quad(x\in F^\iota).
\]
\end{lemma}

\begin{proof}
For a monomial $x^a$ with $|a|\le g$ and any place $v$, $|x^a|_v\le\prod_i\max(1,|x_i|_v)^{a_i}$, which is at most $\max_i\max(1,|x_i|_v)^g$ and at most $\prod_i\max(1,|x_i|_v)^g$. Hence
\[
 |P(x)|_v\le\|P\|_1\max_{|a|\le g}|x^a|_v\le2^g\max_{|a|\le g}|x^a|_v\quad(v\mid\infty),\qquad |P(x)|_w\le\max_{|a|\le g}|x^a|_w\quad(w\nmid\infty).
\]
Take $\log^+$; for the second bound multiply by $m_v/d$ and sum over all places, using $\sum_{v\mid\infty}m_v=d$.
\end{proof}

\begin{proposition}\label{prop:noprime}
Let $\Gamma_2(y)=(y+2)^{2\cdot10^{19}}$. Let $\gamma,\alpha,\beta,\kappa$ be finite sets, $\mathrm{den},\mathrm{num}_l,\rho_i\in\Z[c_\gamma,X_\alpha]$ of size at most $g$, $u:\N\to\alpha$, and $n,L,y\in\N$ with
\[
 n\ge1,\qquad n+L+|\alpha|+|\beta|+|\kappa|\le y\le g .
\]
Let $J>0$, $c\in\OO_F^\gamma$, $z\in\OO_F^{\alpha\sqcup\beta}$, $\tau:\alpha\sqcup\beta\to\R$, $\gamma'_a\ge0$ $(a<L)$ and $M\in\OO_F$ satisfy, with $\varrho=(g+2)^{-\Gamma_2(y)}$,
\begin{gather*}
 \delta_F(\Gamma_2(y))\le\varrho J,\quad \lambda(c_\gamma)\le\varrho J,\quad \lambda(z_l)\le\tau_lJ,\ \tau_l\le g,\quad D:=\mathrm{den}(c,z_\alpha)\ne0,\quad Dz_l=\mathrm{num}_l(c,z_\alpha),\\
 \rho_i(c,z_\alpha)=0,\qquad M\ne0,\ \nu(M)\le gJ,\qquad (\gamma'_a+1/g)J\le\nu(z_{u_a})\quad(a<L).
\end{gather*}
Then there are a prime $p>g$ and a ring homomorphism $\sigma:\OO_F\to W(\overline{\F}_p)$ with $\sigma(M)$ a unit such that no Nullstellensatz chain of length $L$ exists for $(\sigma\mathrm{den},\sigma\mathrm{num},\sigma\rho,u,\tau,\gamma',g)$, where $\sigma$ is applied to the coefficients after substituting $c$.
\end{proposition}

\begin{proof}
Assume the contrary: the chains exist at every $p>g$ and every $\sigma$ with $\sigma(M)$ a unit.

\emph{Step 1: the auxiliary unit.} Let $\mathcal G=\mathcal G_{0,1}$. We have $J\ge\delta_F(\Gamma_2(y))/\varrho\ge1$ and $\lambda(c_\gamma),\lambda(z_l)\le gJ$, so Lemma~\ref{lem:sizeval} gives
\[
 \lambda(D)\le g\log2+g^2J\le\mathcal G(g)(g+1)J.
\]
By Lemma~\ref{lem:aux} with $X=J+1$ (admissible because $2\delta_F(1)\le2\delta_F(\Gamma_2(y))\le2\varrho J\le J$) there is $a_0\in\OO_F$ with
\[
 \lambda(a_0)\le J+2,\qquad \nu(U)\ge J,\qquad \lambda(U)\le\bigl(\mathcal G(g)(g+1)+4\bigr)J,\qquad U:=1+a_0D .
\]

\emph{Step 2: parameters.} Put $S_0=\mathcal G_{0,1}(2g+4)$, $t=S_0(g+1)+g+4$, $H=g\bigl(g+t(ng+g+1)+1\bigr)$, $c_*=\bigl((2g+n+t+2)(H+2)^L\bigr)^{10}$ and $k'=c_*^3+t+2g+4$. Then $k'\ge c_*^3$, $c_*+1\le k'$ and $H(H+2)^a\le k'$ for $a<L$.

\emph{Step 3: the extended point.} On $\iota^+=(\alpha\sqcup\beta)\sqcup\{\mathsf a,\mathsf u\}$ put $\tilde z=(z,a_0,U)$ and $\tilde\tau=(\tau,\allowbreak\lambda(a_0)/J,\allowbreak\lambda(U)/J)$. Then $0\le\tilde\tau\le t$. The specialization $r^+$ of \eqref{eq:extsys} at $c$ vanishes at $\tilde z$, has degree at most $g+1\le2g+4\le k'$, and its coefficients have $\lambda\le S_0\varrho J$.

Indeed, each coefficient is $\pm1$ or the value at $c$ of a polynomial of size at most $g$ (a coefficient of $\mathrm{den}$, $\mathrm{num}_l$ or $\rho_i$ in the variables $X$). By Lemma~\ref{lem:sizeval} and $\varrho J\ge\delta_F(\Gamma_2(y))\ge1$,
\[
 \lambda\le g\log2+g\varrho J\le2g\varrho J\le S_0\varrho J .
\]

\emph{Step 4: stage inequalities.} Use the stages \eqref{eq:stages} with $N=k=g$ and $\gamma_a=\gamma'_a$. For $j=3a+1$, using $\gamma'_a\le\nu(z_{u_a})/J\le\lambda(z_{u_a})/J\le g$ and $H/g=g+t(ng+g+1)+1$,
\[
 H(H+2)^a\Bigl(\gamma'_a+\frac1g\Bigr)-(H+1)(H+2)^a\gamma'_a=(H+2)^a\Bigl(\frac Hg-\gamma'_a\Bigr)\ge t(ng+g+1)+1,
\]
so $\gamma_{3a+1}+1/k'\le g_{3a+1}\nu(z_{u_a})/J$. For $j\not\equiv1$,
\[
 (c_*+1)\nu(U)/J\ge c_*+1\ge\gamma_j+1/k'.
\]
Also $MD\ne0$ and, since $\nu$ is additive on nonzero integers and $\nu\le\lambda$,
\[
 \nu(MD)=\nu(M)+\nu(D)\le gJ+\lambda(D)\le\bigl(g+\mathcal G(g)(g+1)\bigr)J\le k'J.
\]

\emph{Step 5: prime selection.} Apply Proposition~\ref{prop:primes} (proved from Propositions~\ref{inp:ratnf} and~\ref{inp:numerics}) in the form \eqref{eq:rho1} with $(\iota,\kappa,n,s,k)=(\iota^+,\beta\sqcup\kappa\sqcup\{\ast\},n,3L,k')$, the data of Steps~3--4 and the modulus $MD$. Here
\[
 y_1=|\alpha|+2|\beta|+|\kappa|+n+3L+3\le3y+3 .
\]
Put $Y=g+2$, $Z=y+2$ and $E=11^{18}$; then $Y\ge Z\ge3$, $L+1<Z$ and $\mathcal G_{0,1}(b)\le(b+2)^E$. We claim
\begin{equation}\label{eq:step5}
 G_{\rm pr}(3y+3)\le \Gamma_2(y),\qquad S_0\,(k'+2)^{G_{\rm pr}(3y+3)}\le Y^{\Gamma_2(y)} .
\end{equation}
The first inequality follows from $(3y+5)^{6\cdot10^{18}}\le(3Z)^{6\cdot10^{18}}\le Z^{1.2\cdot10^{19}}$. For the second, using $n\le g$ and $Y\ge3$,
\begin{gather*}
 S_0\le(2Y+2)^E\le Y^{2E},\qquad t\le Y^{2E+1}+Y+2\le Y^{2E+2},\qquad ng+g+1\le Y^2,\\
 H\le Y\bigl(Y+Y^{2E+4}\bigr)\le Y^{2E+6},\qquad 2g+n+t+2\le Y^{2E+3},\\
 c_*\le Y^{10(2E+3)+10(2E+7)L}\le Y^{10(2E+7)(L+1)},\\
 k'+2\le Y^{30(2E+7)(L+1)}+Y^{2E+2}+2Y+2\le Y^{30(2E+7)(L+1)+1}\le Y^{61EZ}.
\end{gather*}
Hence, since $63E<3.6\cdot10^{20}<3^{44}\le Z^{44}$,
\[
 \log_Y\bigl(S_0(k'+2)^{G_{\rm pr}(3y+3)}\bigr)\le2E+61EZ\cdot Z^{1.2\cdot10^{19}}\le63E\,Z^{1+1.2\cdot10^{19}}\le Z^{2\cdot10^{19}}=\Gamma_2(y).
\]
By \eqref{eq:rho1}, the monotonicity of $G_{\rm pr}$ and \eqref{eq:step5},
\[
 S_0\varrho\le S_0Y^{-\Gamma_2(y)}\le(k'+2)^{-G_{\rm pr}(y_1)}\le\varrho_1,\qquad
 \delta_F(G_{\rm pr}(y_1))\le\delta_F(\Gamma_2(y))\le\varrho J\le\varrho_1J,
\]
where $\delta_F(B)$ increases with $B$. Thus the coefficients of $r^+$ have $\lambda\le S_0\varrho J\le\varrho_1J$; the heights, the degrees, the stage inequalities and $\nu(MD)\le k'J$ are Steps~2--4. Proposition~\ref{prop:primes} yields $p>k'$ and $\sigma$ with $\sigma(MD)$ a unit and $\mathcal W_{3L}$ vanishing at $\sigma(\tilde z)$.

\emph{Step 6: contradiction.} Since $\sigma(M)$ is a unit and $p>g$, the assumed chain exists at $(p,\sigma)$. The point $\sigma(\tilde z)$ is a zero of \eqref{eq:extsys} for $\sigma(\mathrm{den}),\sigma(\mathrm{num}),\sigma(\rho)$, and the stages are those of Proposition~\ref{prop:extrap} with $N=k=g$. Proposition~\ref{prop:extrap} gives $\sigma(D)_0=0$, contradicting that $\sigma(D)$ is a unit.
\end{proof}

\subsection{The Pad\'e system and the transfer of chains}\label{nf:heading512}
We encode the output of the Liouville lemma (Lemma~\ref{lem:liouville}) as a polynomial system, and we show that zero-estimate chains (Definition~\ref{def:zchain}) produce Nullstellensatz chains (Definition~\ref{def:chain}) for the product of these systems.

Fix a family $\mathcal A$ and $j\in\mu$. The variables of the $j$-th Pad\'e system are $c'_o$ $(o\in\{\ast\}\sqcup\gamma)$, $x_o$ $(o\in\{\ast\}\sqcup\iota)$, $n_{f,0},n_{f,1},y_f,g_f$ $(f\in\varphi)$, $U,M$, and the outputs $w_{f,s,i}$ $(f\in\varphi,\ s\in\{0,1\},\ i\in\zeta)$ and $\mu$. We say that a point is \emph{homogeneous over $(c,t)$} if $c'_o=c'_\ast c_o$ $(o\in\gamma)$ and $x_l=x_\ast t_l$ $(l\in\iota)$. At such a point write $D=D(c,t)$, $\beta_f=\beta_{j,f}(c,t)$, $z_{f,i}=z_{j,f,i}(c,t)$, $\Delta_f=D\prod_{f'\ne f}\beta_{f'}$ and
\[
 \Sigma_1=\sum_fy_fn_{f,1}^A\Delta_f,\qquad \Sigma_0=\sum_fg_fn_{f,0}^A\Delta_f .
\]

\begin{definition}\label{def:pade}
A \emph{Pad\'e system} of exponent $A$ for $\mathcal A$ at $j$ consists of polynomials $\mathrm{den},\mathrm{cof},\mathrm{num}_o$ over $\Z$ in the variables other than the outputs such that at every point homogeneous over $(c,t)$ in every commutative ring:
\begin{enumerate}
\item $\mathrm{den}$ is a unit if and only if $c'_\ast,x_\ast,D,\beta_f,n_{f,s},U,M,\Sigma_1$ are units;
\item $\mathrm{den}\cdot\prod_f\beta_f=\mathrm{cof}\cdot x_\ast^A\,M\,\Sigma_1$;
\item if $\mathrm{den}$ is a unit, then $\mathrm{den}\cdot w_o=\mathrm{num}_o$ for all outputs $o$ if and only if
\[
 Dw_{f,s,i}=n_{f,s}z_{f,i}\qquad\text{and}\qquad M\Sigma_1=U(\Sigma_0+\mu\Sigma_1).
\]
\end{enumerate}
\end{definition}

After division by $D$, resp.\ by $\prod_f\beta_f$, (3) states $w_{f,s,i}=n_{f,s}z_{f,i}/D$ and $M\Theta_1=U(\Theta_0+\mu\Theta_1)$ with $\Theta_1=\sum_fy_fn_{f,1}^A/(\beta_f/D)$ and $\Theta_0=\sum_fg_fn_{f,0}^A/(\beta_f/D)$. Such systems exist with controlled size; we construct them explicitly. Let $g_0\in\N$ with $\mathcal A$ of size at most $g_0$. For $P\in\Z[c_\gamma,t_\iota]$ of degree at most $g_0$ put
\[
 P^{\rm h}=(c'_\ast x_\ast)^{g_0}\,P\bigl(c'/c'_\ast,\ x/x_\ast\bigr),
\]
the polynomial obtained by replacing each monomial $c^at^b$ by $c'^a{c'_\ast}^{g_0-|a|}x^bx_\ast^{g_0-|b|}$. Thus $\deg P^{\rm h}\le2g_0$, $\|P^{\rm h}\|_1=\|P\|_1$, and $P^{\rm h}=(c'_\ast x_\ast)^{g_0}P(c,t)$ at every point homogeneous over $(c,t)$. Put
\[
 \Sigma_1^{\rm h}=\sum_fy_fn_{f,1}^AD^{\rm h}\prod_{f'\ne f}\beta_{f'}^{\rm h},\qquad \Sigma_0^{\rm h}=\sum_fg_fn_{f,0}^AD^{\rm h}\prod_{f'\ne f}\beta_{f'}^{\rm h},
\]
so that $\Sigma_s^{\rm h}=(c'_\ast x_\ast)^{g_0|\varphi|}\Sigma_s$ at homogeneous points. The \emph{standard} system is
\begin{gather*}
 \mathrm{den}=x_\ast^{A}\cdot\Pi\cdot M\,\Sigma_1^{\rm h},\qquad \Pi=c'_\ast x_\ast\,D^{\rm h}\prod_f\beta_f^{\rm h}\prod_{f,s}n_{f,s}\cdot U,\qquad
 \mathrm{cof}=\Pi\prod_f\beta_f^{\rm h},\\
 \mathrm{num}_{f,s,i}=\frac{\mathrm{den}}{D^{\rm h}}\,n_{f,s}\,z_{f,i}^{\rm h},\qquad
 \mathrm{num}_\mu=\frac{\mathrm{den}}{U\Sigma_1^{\rm h}}\bigl(M\Sigma_1^{\rm h}-U\Sigma_0^{\rm h}\bigr),
\end{gather*}
where the quotients are the products of the remaining factors.

\begin{lemma}\label{lem:padeexist}
Let $\mathcal A$ have size at most $g_0$ and $A+|\zeta|+|\varphi|\le g_0$. The standard system is a Pad\'e system of exponent $A$ for $\mathcal A$ at $j$, its polynomials have size at most $(g_0+2)^3\le\mathcal G_{0,1}(g_0)$, and $\mathrm{den}$ is the product of the factors $x_\ast$ ($A+1$ times), $c'_\ast$, $D^{\rm h}$, $\beta_f^{\rm h}$, $n_{f,s}$, $U$, $M$, $\Sigma_1^{\rm h}$.
\end{lemma}

\begin{proof}
\emph{(1).} A product in a commutative ring is a unit if and only if every factor is. If $c'_\ast,x_\ast$ are units, then $D^{\rm h}$, $\beta_f^{\rm h}$, $\Sigma_1^{\rm h}$ are units if and only if $D$, $\beta_f$, $\Sigma_1$ are.

\emph{(2).} At homogeneous points $\Sigma_1^{\rm h}\prod_f\beta_f=(c'_\ast x_\ast)^{g_0|\varphi|}\Sigma_1\prod_f\beta_f=\Sigma_1\prod_f\beta_f^{\rm h}$, hence
\[
 \mathrm{den}\prod_f\beta_f=x_\ast^A\,\Pi\,M\,\Sigma_1\prod_f\beta_f^{\rm h}=\mathrm{cof}\cdot x_\ast^AM\Sigma_1 .
\]
\emph{(3).} Let $\mathrm{den}$ be a unit; then so are its factors and $c'_\ast x_\ast$. Cancelling the unit $\mathrm{den}/D^{\rm h}$, resp. $\mathrm{den}/(U\Sigma_1^{\rm h})$, and then a power of $c'_\ast x_\ast$,
\begin{align*}
 \mathrm{den}\,w_{f,s,i}=\mathrm{num}_{f,s,i}&\iff D^{\rm h}w_{f,s,i}=n_{f,s}z^{\rm h}_{f,i}\iff Dw_{f,s,i}=n_{f,s}z_{f,i},\\
 \mathrm{den}\,\mu=\mathrm{num}_\mu&\iff U\Sigma_1^{\rm h}\mu=M\Sigma_1^{\rm h}-U\Sigma_0^{\rm h}\iff M\Sigma_1=U(\Sigma_0+\mu\Sigma_1).
\end{align*}
\emph{Size.} Put $G=g_0$; then $A,|\varphi|\le G$. Using $\deg PQ\le\deg P+\deg Q$, $\|PQ\|_1\le\|P\|_1\|Q\|_1$ and $\|P+Q\|_1\le\|P\|_1+\|Q\|_1$: $\Sigma_s^{\rm h}$ has degree at most $1+A+2G|\varphi|\le2G^2+G+1$ and norm at most $|\varphi|2^{G|\varphi|}\le2^{G^2+G}$; $\Pi$ has degree at most $2G^2+4G+3$ and norm at most $2^{G^2+G}$.

Hence $\mathrm{den},\mathrm{cof},\mathrm{num}_o$ have degree at most $4G^2+6G+6$ and norm at most $2^{2G^2+3G+1}$, and
\[
 4G^2+6G+6\le(G+2)^3\le G_0(G)\le\mathcal G_{0,1}(G).
\]
\end{proof}

The second fact bounds the weights of the inverses that occur at the points of a product of standard systems.

\begin{lemma}\label{lem:padeweights}
Let $\mathcal A$ and the standard systems $\mathrm{den}_j$ $(j\in\mu)$ have size at most $g$, with homogenization exponent $g_0\le g$, let $|\mu|\le g$, $0\le e\le g$, $c'\in W^{\{\ast\}\sqcup\gamma}$, and let $(x,E)$ satisfy $\prod_j\mathrm{den}_j(c',x)\cdot E=1$ in $\W(S)$.

Then $c'_\ast$ and $x_\ast$ are units, the point is homogeneous over $(c,t)$ with $c=c'/c'_\ast$, $t_l=x_l/x_\ast$, and $t_l$, $E'=D(c,t)^{-1}$, $(c'_\ast x_\ast)^{-e}$, $D(c,t)$, $\beta_{j,f}(c,t)$, $z_{j,f,i}(c,t)$ have weight at most $(g+2)^8$ over $(E,x)$. Each $\theta(\beta_{j,f}(c,t))$ has an inverse in $\mathcal O_{(E,x)}((g+2)^8)$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:weights}(2),(3), and since every element of $W$ has weight $0$ over $(E,x)$ (its coordinates lie in $K$, which has weight $0$), the value at $x$ of a polynomial of degree at most $d$ with coefficients in $W$ has weight at most $d$ over $(E,x)$, and $E$ has weight at most $1$. Let $\phi$ be one of the factors of some $\mathrm{den}_j$ listed in Lemma~\ref{lem:padeexist}.

Then $\phi^{-1}=E\cdot\mathrm{den}^\Pi/\phi$ with $\deg(\mathrm{den}^\Pi/\phi)\le|\mu|g$, so $\phi(x)$ is a unit and $\phi(x)^{-1}$ has weight at most $1+g^2$. In particular $c'_\ast\in W^\times$ (weight $0$) and $x_\ast$ is a unit. Since $P(c,t)=(c'_\ast x_\ast)^{-g_0}P^{\rm h}$ and $P(c,t)^{-1}=(c'_\ast x_\ast)^{g_0}(P^{\rm h})^{-1}$, Proposition~\ref{prop:weights}(3) gives the weights
\begin{gather*}
 t_l=x_lx_\ast^{-1}:\ 2+g^2,\qquad (c'_\ast x_\ast)^{-e}:\ e(1+g^2)\le g(1+g^2),\qquad D(c,t)^{-1},\ \beta_{j,f}(c,t)^{-1}:\ g+1+g^2,\\
 D(c,t),\ \beta_{j,f}(c,t),\ z_{j,f,i}(c,t):\ g(1+g^2)+g,
\end{gather*}
all at most $(g+2)^8$. Finally
\[
 \theta(w)^{-1}=\theta(w^{-1})=(w^{-1})_0^{\,p^{n-1}},
\]
and $(w^{-1})_0\in\mathcal O_{(E,x)}(Cp^{1-n})$ if $w^{-1}$ has weight at most $C$.
\end{proof}

\begin{lemma}\label{lem:padeid}
Let $\mathcal S$ be a commutative ring, let $q,\mathsf d,\mathsf e,M,U,\mu,\mathsf c,\mathsf x,\mathsf D,\mathsf w\in\mathcal S$, and for $f\in\varphi$ let $y_f,g_f,n_{f,0},n_{f,1},b_f,v_f,\varrho_f,\pi_f\in\mathcal S$. Assume
\begin{gather*}
 \mathsf d\mathsf e=1,\qquad v_fb_f=1,\qquad \mathsf D\mathsf w=1,\qquad q=\mathsf e\,b_f\varrho_f+\pi_f\quad(f\in\varphi),\\
 \mathsf D\prod_fb_f=\mathsf c\,\mathsf x^AM\Sigma_1',\qquad M\Sigma_1'=U(\Sigma_0'+\mu\Sigma_1'),
\end{gather*}
where $\Sigma_1'=\sum_fy_fn_{f,1}^A\mathsf d\prod_{f'\ne f}b_{f'}$ and $\Sigma_0'=\sum_fg_fn_{f,0}^A\mathsf d\prod_{f'\ne f}b_{f'}$. Put
\[
 P=M\sum_fy_fn_{f,1}^A\varrho_f,\qquad R=\sum_fg_fn_{f,0}^A\varrho_f+\mu\sum_fy_fn_{f,1}^A\varrho_f .
\]
Then
\begin{align}
 q&=P\cdot\mathsf c\,\mathsf x^A\mathsf w+\sum_f\pi_f\cdot\mathsf c\,\mathsf x^A\mathsf w\,My_fn_{f,1}^A\mathsf dv_f,\label{eq:padeq}\\
 P-UR&=-\sum_f\pi_f\cdot\mathsf dv_f\bigl(My_fn_{f,1}^A-Ug_fn_{f,0}^A-U\mu y_fn_{f,1}^A\bigr).\label{eq:padePR}
\end{align}
\end{lemma}

\begin{proof}
From $q=\mathsf eb_f\varrho_f+\pi_f$, $\mathsf d\mathsf e=1$ and $v_fb_f=1$ we get $\varrho_f=\mathsf dv_f(q-\pi_f)$. Since $\prod_{f'\ne f}b_{f'}\cdot\prod_{f'}v_{f'}=v_f$, for any $a_f$
\[
 \Bigl(\sum_fa_f\prod_{f'\ne f}b_{f'}\Bigr)\prod_{f'}v_{f'}=\sum_fa_fv_f .
\]
Hence $\sum_fa_f\varrho_f=q\sum_fa_f\mathsf dv_f-\sum_f\pi_fa_f\mathsf dv_f$, and with $a_f=My_fn_{f,1}^A$,
\[
 P=q\,M\Sigma_1'\prod_{f'}v_{f'}-\sum_f\pi_fMy_fn_{f,1}^A\mathsf dv_f .
\]
By the first identity of the hypothesis, $M\Sigma_1'\prod_{f'}v_{f'}=\mathsf D(\mathsf c\mathsf x^A)^{-1}$ in the sense that $\mathsf c\mathsf x^A\mathsf w\cdot M\Sigma_1'\prod v_{f'}=1$. Multiplying by $\mathsf c\mathsf x^A\mathsf w$ gives \eqref{eq:padeq}. Next, $P-UR=\sum_fa_f\varrho_f$ with $a_f=My_fn_{f,1}^A-Ug_fn_{f,0}^A-U\mu y_fn_{f,1}^A$, and $\sum_fa_f\mathsf d\prod_{f'\ne f}b_{f'}=M\Sigma_1'-U\Sigma_0'-U\mu\Sigma_1'$; so the identity for $\sum_fa_f\varrho_f$ gives
\[
 P-UR=q\bigl(M\Sigma_1'-U\Sigma_0'-U\mu\Sigma_1'\bigr)\prod_{f'}v_{f'}-\sum_f\pi_f\,\mathsf dv_f\bigl(My_fn_{f,1}^A-Ug_fn_{f,0}^A-U\mu y_fn_{f,1}^A\bigr),
\]
and the first term vanishes by the second identity of the hypothesis.
\end{proof}

A Witt vector $w\in\W(S)$ has \emph{weight at most $C$ over $x$} if $w_h\in\mathcal O_x(Cp^{h+1-n})$ for $h<n$. By Proposition~\ref{prop:weights}, such vectors are closed under Witt sums (maximal weight) and products (additive weight), and if all coordinates of $x'$ have weight at most $C$ over $x$, then $\mathcal O_{x'}(\gamma)\subseteq\mathcal O_x(C\gamma)$. The proof of the transfer uses two more facts on Witt vectors. The first one clears the denominator of a quotient $y=(xy)\cdot x^{-1}$.

\begin{lemma}\label{lem:homogW}
Let $R_0\in\mathcal V(k)\subseteq K[X_{l,h}:l\in\zeta,\ h<n]$. There is $R_0'\in K[X_{o,h}:o\in\{\ast\}\sqcup\zeta,\ h<n]$, homogeneous of weight $nk$, such that for every commutative $K$-algebra $S$, $x\in\W(S)$ and $y\in\W(S)^\zeta$,
\[
 \operatorname{ev}_{(x,(xy_l)_l)}R_0'=\theta(x)^{nk}\operatorname{ev}_yR_0 .
\]
\end{lemma}

\begin{proof}
\emph{The universal case.} Let $A=K[x_h,y_{l,h}:l\in\zeta,\ h<n]$ be a polynomial ring, $x=(x_0,\dots,x_{n-1},0,\dots)$, $y_l=(y_{l,0},\dots,y_{l,n-1},0,\dots)$, $u_l=xy_l\in\W(A)$, and let $A'\subseteq A$ be the $K$-subalgebra generated by the coordinates $u_{l,h},x_h$ $(h<n)$. Lemma~\ref{lem:winv} in $A[x_0^{-1}]$ gives $x_0^{(h+1)p^h}y_{l,h}=P_{l,h}(u,x)$ with $P_{l,h}$ a polynomial over $K$ in the coordinates of $u$ and $x$.

\emph{Homogeneity.} By Lemma~\ref{lem:winv} with $u=1$, the coordinates of $x^{-1}$ lie in $K[x_h][x_0^{-1}]$, and $y_l\equiv u_lx^{-1}$; so $A[x_0^{-1}]=A'[x_0^{-1}]$. Both rings have transcendence degree $n(|\zeta|+1)$ over $K$, and $A'$ is generated by $n(|\zeta|+1)$ elements; hence the $u_{l,h},x_h$ are algebraically independent.

Replacing $x$ by $[\lambda]x$ ($\lambda$ a new variable) multiplies $x_h$ and $u_{l,h}$ by $\lambda^{p^h}$ and fixes $y$. So $P_{l,h}$ is homogeneous of degree $(h+1)p^h$ when $X_{o,h}$ has degree $p^h$, i.e. of weight $(h+1)p^{h+1-n}\le np^{h+1-n}$.

\emph{Construction.} Write $R_0=\sum_Ir_IY^I$ with $|I|=\sum_{l,h}I_{l,h}p^{h+1-n}\le k$, and put $e_I=\sum_{l,h}I_{l,h}(h+1)p^h\le np^{n-1}|I|$. Define
\[
 R_0'=\sum_Ir_I\,X_{\ast,0}^{\,np^{n-1}k-e_I}\prod_{l,h}P_{l,h}(\mathbf X_l,\mathbf X_\ast)^{I_{l,h}} .
\]
Each term has weight $(np^{n-1}k-e_I)p^{1-n}+e_Ip^{1-n}=nk$. Specializing the universal identity along $A\to S$, $x_h\mapsto x_h$, $y_{l,h}\mapsto y_{l,h}$ (only the coordinates of index $<n$ enter), gives
\[
 \operatorname{ev}_{(x,(xy_l))}R_0'=x_0^{np^{n-1}k}\sum_Ir_Iy^I=\theta(x)^{nk}\operatorname{ev}_yR_0.
\]
\end{proof}

\begin{proposition}\label{prop:transfer}
Let $\mathcal A$ be a family of size at most $g$, $n\ge1$, $n+k+|\varphi|+|\mu|\le g$, and for each $j\in\mu$ the standard Pad\'e system $(\mathrm{den}_j,\mathrm{cof}_j,\mathrm{num}_j)$ of exponent $A=nk$, of size at most $g$ and with homogenization exponent $g_0\le g$, where $\mathcal A$ has size at most $g_0$ and $nk+|\zeta|+|\varphi|\le g_0$ (so that it is a Pad\'e system by Lemma~\ref{lem:padeexist}).

Let $e\le g$ and let $\rho'_i$ satisfy $\rho'_i=(c'_\ast x_\ast)^e\rho_i(c,t)$ at homogeneous points. Let $p$ be prime, $c'\in W^{\{\ast\}\sqcup\gamma}$ with $c'_o=c'_\ast c_o$ $(o\in\gamma)$, and assume that $\mathcal A$ has a zero-estimate chain of length $L$ along $j_\cdot$ at $c$ with this $k$. Let $\tau$ be weights and $s_j\ge0$, $s'_j$ with
\[
 \tau(n_{j,f,1})\le s_j,\qquad \tau(w_{j,f,1,i})\le s_j,\qquad \tau(y_{j,f})\le s'_j .
\]
Then for $k'\ge(g+2)^{20}$ the product system
\[
 \mathrm{den}^\Pi=\prod_j\mathrm{den}_j,\qquad \mathrm{num}^\Pi_{(j,o)}=\mathrm{num}_{j,o}\prod_{j'\ne j}\mathrm{den}_{j'},\qquad \rho',\qquad u_a=U_{j_a},
\]
specialized at $c'$, has a Nullstellensatz chain of length $L$ with bounds $\gamma_a=\tau(M_{j_a})+s'_{j_a}+nk\,s_{j_a}$ and $k'$.
\end{proposition}

\begin{proof}
Let $(x,E)$ be as in Definition~\ref{def:chain} for the product system and put $y=(E,x_\alpha)$, so that $\mathcal O=\mathcal O_y(k')$ in Definition~\ref{def:chain}. By Lemma~\ref{lem:padeweights} the point is homogeneous over $(c,t)$, and each $\mathrm{den}_j(x)$ divides the unit $\mathrm{den}^\Pi(x)$, so by Definition~\ref{def:pade}(1) all quantities listed there are units.

Also $x_{(j,o)}=E\prod_{j'\ne j}\mathrm{den}_{j'}\cdot\mathrm{num}_{j,o}$ gives $\mathrm{den}_jx_{(j,o)}=\mathrm{num}_{j,o}$, hence (3) holds for each $j$.

\emph{Chain.} Apply the zero-estimate chain at $(S,t,E')$ with $t,E'$ from Lemma~\ref{lem:padeweights}, and keep its spaces $\mathcal C_a$. By Lemma~\ref{lem:padeweights},
\[
 \mathcal O_{(E',t)}(k)\subseteq\mathcal O_y((g+2)^8k),\qquad \mathcal R_k(\rho(c,t))\subseteq\mathcal R_k(\rho'(x))\,\mathcal O_y((g+2)^8k),
\]
the latter because $\rho(c,t)=(c'_\ast x_\ast)^{-e}\rho'(x)$, a Witt product with a vector of weight at most $(g+2)^8$ (Lemma~\ref{lem:padeweights}), and the coordinates of a product are bihomogeneous of weight $p^h$ in the coordinates of each factor. Since $2(g+2)^8k+(g+2)^{12}\le(g+2)^{20}\le k'$, the conditions $\mathcal C_{a+1}\subseteq\mathcal O_y(k')$ and $1\in(\mathcal C_L+\mathcal R_{k'}(\rho'(x)))\mathcal O_y(k')$ follow.

\emph{One stage.} Fix $a<L$, $j=j_a$, $q\in\mathcal C_{a+1}$ and $\mathcal M=(\mathcal C_a+\mathcal R)\mathcal O_{(E',t)}(k)$. For each $f$,
\[
 q=\theta(E')\,\theta(\beta_f)\,\varrho_f+\pi_f,\qquad \varrho_f=\operatorname{ev}_{(E'z_{f,i})_i}R_f,\quad R_f\in\mathcal V(k),\quad \pi_f\in\mathcal M .
\]
Let $R_f'$ be the polynomial of Lemma~\ref{lem:homogW} for $R_f$, and write $R_f'(\mathbf w_{f,s})$ for $R_f'$ with $\mathbf X_\ast\mapsto\mathbf X_{n_{f,s}}$, $\mathbf X_i\mapsto\mathbf X_{w_{f,s,i}}$. By (3), $w_{f,s,i}=n_{f,s}E'z_{f,i}$, so
\[
 \theta(n_{f,s})^{nk}\varrho_f=\operatorname{ev}_{(n_{f,s},(w_{f,s,i})_i)}R_f' .
\]
Apply $\theta$ to the identities of Definition~\ref{def:pade}(2),(3) and use Lemma~\ref{lem:padeid} in $\mathcal S=S$ with
\[
 \mathsf d=\theta(D),\ \mathsf e=\theta(E'),\ b_f=\theta(\beta_f),\ \mathsf D=\theta(\mathrm{den}_j),\ \mathsf w=\theta(E\textstyle\prod_{j'\ne j}\mathrm{den}_{j'}),\ \mathsf c=\theta(\mathrm{cof}_j),\ \mathsf x=\theta(x_\ast),
\]
and $M,U,\mu,y_f,g_f,n_{f,s}$ replaced by their $\theta$-images. The output $\mu=x_{(j,\mu)}=E\,\mathrm{num}^\Pi_{(j,\mu)}(x_\alpha)$ is the only output coordinate entering below; $\mathrm{num}^\Pi_{(j,\mu)}$ has size at most $|\mu|g\le g^2$, so $\mu$ has weight at most $g^2+1\le(g+2)^2$ over $y$ and $\theta(\mu)\in\mathcal O_y((g+2)^2)$. The elements $P$, $R$ of Lemma~\ref{lem:padeid} are values at $x$ of the polynomials
\[
\begin{gathered}
 P^\sharp=\operatorname{emb}(M)\sum_f\operatorname{emb}(y_f)R_f'(\mathbf w_{f,1}),\\
 R^\sharp=\sum_f\operatorname{emb}(g_f)R_f'(\mathbf w_{f,0})+\operatorname{emb}(\mu)\sum_f\operatorname{emb}(y_f)R_f'(\mathbf w_{f,1}).
\end{gathered}
\]
By \eqref{eq:padeq}, $q\in K\,P^\sharp(x)\mathcal O_y(k')+\mathcal M\mathcal O_y((g+2)^{12})$, since $\mathsf c\mathsf x^{nk}\mathsf w$ and the factors $My_fn_{f,1}^{nk}\mathsf dv_f$ lie in $\mathcal O_y((g+2)^3)$ and $\mathcal O_y(2(g+2)^3+2(g+2)^8)$ respectively. By \eqref{eq:padePR} and $\theta(U_j)=\operatorname{ev}_x\operatorname{emb}(X_{U_j})$,
\[
 P^\sharp(x)-\operatorname{ev}_x\operatorname{emb}(X_{u_a})\,R^\sharp(x)\in\mathcal M\,\mathcal O_y((g+2)^{12}).
\]
For the weights: $P^\sharp,R^\sharp\in\mathcal V(nk+2)\subseteq\mathcal V(k')$, and $P^\sharp\in\mathcal V_\tau(\tau(M_j)+s'_j+nk\,s_j)$ because $R_f'(\mathbf w_{f,1})$ has weight $nk$ in variables of $\tau$-weight at most $s_j$. This is \eqref{eq:chainstep} with $\gamma_a=\tau(M_{j_a})+s'_{j_a}+nk\,s_{j_a}$.
\end{proof}

\subsection{The Liouville inequality}\label{nf:heading513}
Using the notation of \S\ref{sec:primes}, we prove that large proximity sums produce an algebraic integer $U$ of large norm and controlled house. This is the only step where the places of $F$ enter individually.

For $\beta\in(F^\times)^\varphi$ and choice functions $a:M_F^\infty\to\varphi$, $b:M_F^0\to\varphi$ recall the proximity sum
\[
 \Theta(\beta;a,b)=-\sum_{v\mid\infty}m_v\log|\beta_{a(v)}|_v-\sum_{w}\log|\beta_{b(w)}|_w .
\]
If $a,b$ are constant, $\Theta=0$ by the product formula. The three following statements are consequences of the covering lemma of Section~\ref{sec:primes}.

Below, $\max_i$ is over $i\in\zeta$, with $\max_i(\cdot)=0$ if $\zeta=\emptyset$. For $z\in F^\zeta$ let $\mathfrak d(z)=\{m\in\OO_F:\ mz_i\in\OO_F\ (i\in\zeta)\}$. It is a nonzero integral ideal with $\ord_{\mathfrak p}\mathfrak d(z)=\max(0,\max_i(-\ord_{\mathfrak p}z_i))$, and $\mathfrak d(z)^{-1}=\OO_F+\sum_iz_i\OO_F$. Put $h(1:z)=\frac1d\sum_vm_v\log\max(1,\max_i|z_i|_v)$. Then
\begin{gather}
 N\mathfrak d(z)=\prod_{w\nmid\infty}\max\bigl(1,\max_i|z_i|_w\bigr),\qquad
 N\mathfrak d(z)\prod_{v\mid\infty}\max\bigl(1,\max_i|z_i|_v\bigr)^{m_v}=e^{d\,h(1:z)},\label{eq:dnorm}\\
 h(1:z)\le\sum_ih(z_i),\qquad \log(3\mu_F)\le2\delta_F(1),\qquad \log(9\mu_F^2)\le4\delta_F(1),\label{eq:muFbounds}
\end{gather}
the last two by $\log(3\mu_F)=\log6+2\log d+\delta_F$, $\log(9\mu_F^2)=\log36+4\log d+2\delta_F$ and $\log36<4$.

\begin{lemma}\label{lem:gon}
Let $\varphi,\zeta$ be finite sets.
\begin{enumerate}
\item \emph{Denominators.} If $z\in F^\zeta$ and $\sum_ih(z_i)+2\delta_F(1)\le\nu_0$, there are $n_0,n_1\in\OO_F\setminus\{0\}$ with $n_sz_i\in\OO_F$, $\lambda(n_s),\lambda(n_sz_i)\le\nu_0$, $\log|n_1|_v\ge\nu_0-2$ at every $v\mid\infty$ with $\max_i|z_i|_v\le1$, and $\sum_{w\in\mathcal S}-\log|n_0|_w\le2d\,\delta_F(1)$ for every finite set $\mathcal S$ of finite places with $\max_i|z_i|_w\le1$ on $\mathcal S$.
\item \emph{Dominance.} For $x\in F^\varphi$ there is $y\in\OO_F^\varphi$ with $\lambda(y_f)\le(|\varphi|+2)\delta_F(1)$ and $|x_f|_v\le|\sum_{f'}y_{f'}x_{f'}|_v$ for all $v\mid\infty$, $f\in\varphi$.
\item \emph{Integral representation.} For $x\in F^\varphi$ there are $g\in\OO_F^\varphi$, $U,M,\mu\in\OO_F$ with $U,M\ne0$, $\lambda(M)\le4\delta_F(1)$, $\lambda(U),\lambda(\mu),\lambda(g_f)\le\sum_fh(x_f)+(|\varphi|+5)\delta_F(1)$, $M=U(\sum_fg_fx_f+\mu)$ and $|Ux_f|_w\le1$ for all finite $w$ and all $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mathfrak d=\mathfrak d(z)$ in (1) and $\mathfrak d=\mathfrak d(x)$ in (3), and $\Sigma=\sum h$ for the sum of the heights of the given family.

(1) \emph{The element $n_1$.} Put $X'=\nu_0-\log(3\mu_F)\ge\Sigma\ge h(1:z)$ and $N_v=e^{X'}/\max(1,\max_i|z_i|_v)$. By \eqref{eq:dnorm}, $\prod_vN_v^{m_v}\ge N\mathfrak d$. Corollary~\ref{cor:balancedideal} with $I=\mathfrak d$ gives $n_1\in\mathfrak d$ with $\mu_FN_v\le|n_1|_v\le3\mu_FN_v$. Hence $n_1z_i\in\OO_F$,
\[
 |n_1|_v,\ |n_1z_i|_v\le3\mu_Fe^{X'}=e^{\nu_0},\qquad
 \max_i|z_i|_v\le1\ \Longrightarrow\ \log|n_1|_v\ge\log\mu_F+X'=\nu_0-\log3 .
\]
\emph{The element $n_0$.} Put $N_v=e^{h(1:z)}/\max(1,\max_i|z_i|_v)$, so $\prod_vN_v^{m_v}=N\mathfrak d$ by \eqref{eq:dnorm}. Corollary~\ref{cor:balancedideal} gives $n_0\in\mathfrak d$ with $|n_0|_v\le3\mu_FN_v$. Then $\lambda(n_0),\lambda(n_0z_i)\le h(1:z)+\log(3\mu_F)\le\nu_0$ and $|N_{F/\Q}n_0|\le(3\mu_F)^dN\mathfrak d$. The ideal $n_0\mathfrak d^{-1}$ is integral, and $\ord_w\mathfrak d=0$ for $w\in\mathcal S$. Therefore
\[
 \sum_{w\in\mathcal S}-\log|n_0|_w=\sum_{w\in\mathcal S}\ord_w(n_0\mathfrak d^{-1})\log N\mathfrak p_w\le\log N(n_0\mathfrak d^{-1})\le d\log(3\mu_F)\le2d\,\delta_F(1).
\]

(2) Enumerate $\varphi=\{f_1,\dots,f_m\}$ and put $s_0=0$, $s_k=s_{k-1}+y_{f_k}x_{f_k}$. Given $s_{k-1}$, let $\xi\in F\otimes\R$ have $v$-component $2\mu_F\,\epsilon_v$, where $\epsilon_v$ is the complex number of modulus $1$ with $\epsilon_v\sigma_v(x_{f_k})=|x_{f_k}|_v\cdot\sigma_v(s_{k-1})/|s_{k-1}|_v$ (with $\sigma_v(s_{k-1})/|s_{k-1}|_v:=1$ if $s_{k-1}$ vanishes at $v$, and $\epsilon_v=1$ if $x_{f_k}=0$).

Lemma~\ref{lem:covering} with $I=\OO_F$, $N_v=1$ gives $y_{f_k}\in\OO_F$ with $|y_{f_k}-\xi|_v\le\mu_F$. Then $|y_{f_k}|_v\le3\mu_F$, so $\lambda(y_{f_k})\le2\delta_F(1)$, and
\[
 |s_k|_v\ge\bigl|s_{k-1}+\xi x_{f_k}\bigr|_v-\mu_F|x_{f_k}|_v=|s_{k-1}|_v+\mu_F|x_{f_k}|_v\ge\max\bigl(|s_{k-1}|_v,|x_{f_k}|_v\bigr).
\]
By induction $|s_m|_v\ge|x_f|_v$ for all $f$ and $v\mid\infty$.

(3) Put $\rho=(N\mathfrak d)^{1/d}$; by \eqref{eq:dnorm}, $\log\rho\le h(1:x)\le\Sigma$.

\emph{$U$.} Corollary~\ref{cor:balancedideal} with $I=\mathfrak d$, $N_v=\rho$ gives $U\in\mathfrak d$ with $\mu_F\rho\le|U|_v\le3\mu_F\rho$. So $U\ne0$, $Ux_f\in\OO_F$, i.e. $|Ux_f|_w\le1$, and $\lambda(U)\le\Sigma+2\delta_F(1)$.

\emph{$M$.} The ideal $\mathfrak b=U\mathfrak d^{-1}=U\OO_F+\sum_fUx_f\OO_F$ is integral with $N\mathfrak b=|N_{F/\Q}U|/N\mathfrak d\le(3\mu_F)^d$. Corollary~\ref{cor:balancedideal} with $I=\mathfrak b$, $N_v=(N\mathfrak b)^{1/d}$ gives $0\ne M\in\mathfrak b$ with $|M|_v\le9\mu_F^2$, so $\lambda(M)\le4\delta_F(1)$, and $M/U=\mu^0+\sum_fg^0_fx_f$ with $\mu^0,g^0_f\in\OO_F$.

\emph{Reduction of $g^0$.} Fix $f$ and put $N_v=e^\Sigma/\max(1,|x_f|_v)$. By \eqref{eq:dnorm},
\[
 N\mathfrak d\prod_{v\mid\infty}\max(1,|x_f|_v)^{m_v}\le\prod_{f'\in\varphi}\ \prod_{\text{all }v}\max(1,|x_{f'}|_v)^{m_v}=e^{d\Sigma}=\prod_{v\mid\infty}e^{m_v\Sigma},
\]
so $N\mathfrak d\le\prod_vN_v^{m_v}$. Lemma~\ref{lem:covering} with $I=\mathfrak d$ gives $a_f\in\mathfrak d$ with $|g^0_f-a_f|_v\le\mu_FN_v$. Put
\[
 g_f=g^0_f-a_f,\qquad \mu=\mu^0+\sum_fa_fx_f=\frac MU-\sum_fg_fx_f .
\]
Then $\mu\in\OO_F$ since $a_f\in\mathfrak d$, and $M=U(\sum_fg_fx_f+\mu)$. Moreover $|g_f|_v\le\mu_Fe^\Sigma$, $|g_fx_f|_v\le\mu_Fe^\Sigma$ and, using $\rho\ge1$,
\[
 |\mu|_v\le\frac{9\mu_F^2}{\mu_F\rho}+|\varphi|\mu_Fe^\Sigma\le(|\varphi|+9)\mu_Fe^\Sigma .
\]
With $\log\mu_F\le2\delta_F(1)$, $\log(|\varphi|+9)\le|\varphi|+3$ and $\delta_F(1)\ge1$ we get $\lambda(g_f),\lambda(\mu)\le\Sigma+(|\varphi|+5)\delta_F(1)$.
\end{proof}

\begin{lemma}\label{lem:liouville}
Let $A\in\N$, $C\ge0$ and $N_0=\lceil100(A+2)(|\zeta|+|\varphi|+2)^2(C+1)\rceil$. Let $J\ge\delta_F(1)$, $z\in F^{\varphi\times\zeta}$, $\beta\in(F^\times)^\varphi$ with $h(z_{f,i}),h(\beta_f)\le CJ$, and choice functions $a,b$ with $|z_{a(v),i}|_v\le1$ and $|z_{b(w),i}|_w\le1$ $(i\in\zeta)$. There are $n_{f,s},w_{f,s,i},y_f,g_f,U,M,\mu\in\OO_F$ and $\nu_*,\nu'_*\le N_0J$ with
\begin{gather*}
 n_{f,s}\ne0,\quad w_{f,s,i}=n_{f,s}z_{f,i},\quad \lambda(n_{f,s}),\lambda(w_{f,s,i})\le\nu_*,\quad \lambda(y_f)\le\nu'_*,\\
 \lambda(g_f),\lambda(U),\lambda(\mu)\le N_0J,\quad \lambda(M)\le N_0\delta_F(1),\quad U,M\ne0,\\
 \Theta_1:=\sum_fy_f\frac{n_{f,1}^A}{\beta_f}\ne0,\qquad M\Theta_1=U\Bigl(\sum_fg_f\frac{n_{f,0}^A}{\beta_f}+\mu\Theta_1\Bigr),
\end{gather*}
and
\begin{equation}\label{eq:liouville}
 \nu'_*+A\nu_*+\frac1d\,\Theta(\beta;a,b)\le\nu(U)+N_0\,\delta_F(1).
\end{equation}
\end{lemma}

\begin{proof}
Put $\nu_*=(|\zeta|C+2)J$. Then $\sum_ih(z_{f,i})+2\delta_F(1)\le\nu_*$, and Lemma~\ref{lem:gon}(1) gives $n_{f,s}$ and $w_{f,s,i}$ for each $f$. Lemma~\ref{lem:gon}(2) with $x_f=n_{f,1}^A/\beta_f$ gives $y$, and we put $\nu'_*=(|\varphi|+2)\delta_F(1)$. Then $\Theta_1=\sum_fy_fx_f$ satisfies $|\Theta_1|_v\ge|x_{a(v)}|_v>0$, so $\Theta_1\ne0$, and by the choice of $n_{a(v),1}$,
\[
 \log|\Theta_1|_v\ge A(\nu_*-2)-\log|\beta_{a(v)}|_v\qquad(v\mid\infty).
\]
Multiplying by $m_v$ and summing, with $\sum_vm_v=d$,
\begin{equation}\label{eq:liouinf}
 \sum_{v\mid\infty}m_v\log|\Theta_1|_v\ge dA(\nu_*-2)-\sum_{v\mid\infty}m_v\log|\beta_{a(v)}|_v .
\end{equation}
Lemma~\ref{lem:gon}(3) with $x_f=n_{f,0}^A/(\beta_f\Theta_1)$ gives $g,U,M,\mu$ with $M=U(\sum_fg_fx_f+\mu)$; multiplying by $\Theta_1$ gives the stated identity. At a finite place $w$, $|U\,n_{b(w),0}^A/(\beta_{b(w)}\Theta_1)|_w\le1$ gives
\[
 \log|U|_w\le-A\log|n_{b(w),0}|_w+\log|\beta_{b(w)}|_w+\log|\Theta_1|_w .
\]
Sum over the finite set $\mathcal S$ of places where $U$, $\Theta_1$ or some $\beta_f$ is not a unit (outside $\mathcal S$ the terms $\log|U|_w$, $\log|\beta_{b(w)}|_w$, $\log|\Theta_1|_w$ vanish, and the terms $-A\log|n_{b(w),0}|_w\ge0$ are summed over $\mathcal S$ only), split $\mathcal S$ according to the value of $b$, and use Lemma~\ref{lem:gon}(1) on each part:
\begin{equation}\label{eq:lioufin}
 \sum_w\log|U|_w\le2dA|\varphi|\delta_F(1)+\sum_w\log|\beta_{b(w)}|_w+\sum_w\log|\Theta_1|_w .
\end{equation}
By the product formula,
\[
 \sum_w\log|\Theta_1|_w=-\sum_vm_v\log|\Theta_1|_v,\qquad \log|N_{F/\Q}U|=\sum_vm_v\log|U|_v=-\sum_w\log|U|_w.
\]
Combining with \eqref{eq:liouinf} and \eqref{eq:lioufin},
\[
 \log|N_{F/\Q}U|\ge dA(\nu_*-2)+\Theta(\beta;a,b)-2dA|\varphi|\delta_F(1),
\]
or equivalently,
\[
 \frac1d\Theta(\beta;a,b)+A\nu_*\le\nu(U)+2A+2A|\varphi|\delta_F(1).
\]
Adding $\nu'_*=(|\varphi|+2)\delta_F(1)$ gives \eqref{eq:liouville}, since
\[
 2A+(2A|\varphi|+|\varphi|+2)\delta_F(1)
 \le(2A+2A|\varphi|+|\varphi|+2)\delta_F(1)\le N_0\delta_F(1).
\]

\emph{House bounds.} The bounds on $n_{f,s},w_{f,s,i},y_f$ hold by construction, $\nu_*,\nu'_*\le N_0J$ since $J\ge\delta_F(1)$, and $\lambda(M)\le4\delta_F(1)\le N_0\delta_F(1)$. For $g_f,U,\mu$ we bound $h(\Theta_1)$ through a common denominator of the $\beta_f^{-1}$; note $|\varphi|\ge1$ since $\Theta_1\ne0$. Put $\nu_1=(|\varphi|C+2)J$.

Since $h(\beta_f^{-1})=h(\beta_f)\le CJ$, Lemma~\ref{lem:gon}(1) with $\nu_0=\nu_1$ gives
\[
 D_\beta\in\OO_F\setminus\{0\},\qquad q_f=D_\beta\beta_f^{-1}\in\OO_F,\qquad
 \max\{\lambda(D_\beta),\lambda(q_f)\}\le\nu_1\quad(f\in\varphi).
\]
Using $\lambda(xy)\le\lambda(x)+\lambda(y)$ and $\lambda(\sum_{i\le m}x_i)\le\max_i\lambda(x_i)+\log m$, we obtain
\[
 \Theta_1=\frac{S}{D_\beta},\qquad S=\sum_fy_fn_{f,1}^Aq_f\in\OO_F,\qquad \lambda(S)\le\nu'_*+A\nu_*+\nu_1+\log|\varphi| .
\]
Since $h\le\lambda$ on $\OO_F$, $h(a/b)\le h(a)+h(b)$ and $h(n_{f,0})\le\nu_*$,
\[
 h(\Theta_1)\le\nu'_*+A\nu_*+2\nu_1+\log|\varphi|,\qquad h\Bigl(\frac{n_{f,0}^A}{\beta_f\Theta_1}\Bigr)\le A\nu_*+CJ+h(\Theta_1).
\]
Put $q=|\zeta|+|\varphi|+2\ge3$. From $C\ge0$ and $J\ge\delta_F(1)\ge1$: $\nu_*,\nu_1\le q(C+1)J$ and $\nu'_*,\log|\varphi|\le qJ$. Lemma~\ref{lem:gon}(3) therefore gives
\begin{align*}
 \lambda(g_f),\lambda(U),\lambda(\mu)&\le\sum_fh\Bigl(\frac{n_{f,0}^A}{\beta_f\Theta_1}\Bigr)+(|\varphi|+5)\delta_F(1)\\
 &\le|\varphi|\bigl(2A\nu_*+CJ+2\nu_1+\nu'_*+\log|\varphi|\bigr)+(|\varphi|+5)J\\
 &\le(2A+5)q^2(C+1)J+2qJ\le4(A+2)q^2(C+1)J\le N_0J.
\end{align*}
\end{proof}

The product formula is used twice: for $\Theta_1$, to move its archimedean size to the finite places, and for $U$, to read off its norm. Smallness of $\beta_{a(v)}$ and $\beta_{b(w)}$ thus becomes largeness of $\nu(U)$ while the house of $U$ stays $O(J)$.

\subsection{The final contradiction}\label{nf:heading514}
Using the notation of \S\ref{nf:heading508}, we combine the preceding results.

\begin{proposition}\label{prop:final}
Let $\Gamma_3(y)=(y+2)^{10^{20}}$. Let $\mathcal A=(D,z,\beta,\rho)$ be a family of size at most $g$ with index sets $\gamma,\iota,\zeta,\varphi,\mu,\kappa$, $\mu\ne\emptyset$, let $n\ge1$, $L\in\N$, $j_\cdot:\N\to\mu$ and $y\in\N$ with
\[
 n+L+|\iota|+|\kappa|+|\mu|(|\varphi|+1)(|\zeta|+1)\le y\le g,\qquad |\gamma|\le g ,
\]
and assume that for every prime $p>g$ and every $c\in W^\gamma$ the family $\mathcal A$ has a zero-estimate chain of length $L$ along $j_\cdot$ at $c$ with $k=g$ (Definition~\ref{def:zchain}). Let $c\in F^\gamma$, $t\in F^\iota$ and $J$ satisfy
\[
 (g+2)^{\Gamma_3(y)}\bigl(H(c)+\delta_F(\Gamma_3(y))\bigr)\le J,\qquad h(t_l)\le gJ,
\]
$D(c,t)\ne0$, $\beta_{j,f}(c,t)\ne0$, $\rho_i(c,t)=0$, and let $a_j:M_F^\infty\to\varphi$, $b_j:M_F^0\to\varphi$ satisfy
\[
 \Bigl|\frac{z_{j,a_j(v),i}(c,t)}{D(c,t)}\Bigr|_v\le1,\qquad \Bigl|\frac{z_{j,b_j(w),i}(c,t)}{D(c,t)}\Bigr|_w\le1\qquad(i\in\zeta) .
\]
Then there is $l<L$ with
\[
 d\,J>\Theta\Bigl(\frac{\beta_{j_l}(c,t)}{D(c,t)};a_{j_l},b_{j_l}\Bigr).
\]
\end{proposition}

\begin{proof}
Assume $dJ\le\Theta_l:=\Theta(\beta_{j_l}/D;a_{j_l},b_{j_l})$ for all $l<L$.

\emph{Step 1: heights.} Put $H_0=2g(g^2+2)$. We have
\[
 J\ge\delta_F(\Gamma_3(y))\ge1,\qquad \sum_\gamma h(c_\gamma)\le H(c)\le J,\qquad \sum_lh(t_l)\le|\iota|gJ\le g^2J.
\]
By Lemma~\ref{lem:sizeval} and $h(a/b)\le h(a)+h(b)$ (the product formula gives $h(b^{-1})=h(b)$),
\[
 h\Bigl(\frac{z_{j,f,i}}D\Bigr),\ h\Bigl(\frac{\beta_{j,f}}D\Bigr)\le2\bigl(g\log2+g(J+g^2J)\bigr)\le H_0J .
\]

\emph{Step 2: Liouville.} For each $j\in\mu$ apply Lemma~\ref{lem:liouville} to $z_{j,f,i}/D$, $\beta_{j,f}/D$, $a_j,b_j$ with $A=ng$ and $C=H_0$. Write $n_{j,f,s},w_{j,f,s,i},y_{j,f},g_{j,f},U_j,M_j,\mu_j$, $\nu_{*,j},\nu'_{*,j}$ for the output and $N_0$ for the constant.

\emph{Step 3: common denominators.} Lemma~\ref{lem:gon}(1) with $\nu_0=\sum_\gamma h(c_\gamma)+2\delta_F(1)$, resp. $\nu_0=\sum_lh(t_l)+2\delta_F(1)$, gives $m_c,m_t\in\OO_F\setminus\{0\}$ with $c^\sharp=m_cc$, $t^\sharp=m_tt$ integral and
\[
 \lambda(m_c),\lambda(c^\sharp_\gamma)\le H(c)+2\delta_F(1)\le3(g+2)^{-\Gamma_3(y)}J,\qquad \lambda(m_t),\lambda(t^\sharp_l)\le(g^2+2)J .
\]
Put
\[
 c'=(m_c,c^\sharp),\qquad x_\ast=m_t,\qquad x_l=t^\sharp_l.
\]
This point is homogeneous over $(c,t)$.

\emph{Step 4: the integral point.} Put $E=11^{18}$, $g'=(g+2)^{2E+2}$ and $g''=(g'+2)^{20}$. For each $j$ take the standard Pad\'e system of exponent $A=ng$ of Lemma~\ref{lem:padeexist} with $g_0=(n+3)g\ge A+|\zeta|+|\varphi|$; its size is at most $(g_0+2)^3\le(g+2)^6\le(g+2)^{2E}$.

The product system of Proposition~\ref{prop:transfer} has the parameters $c'$, the shared variables $x$, and for each $j$ the remaining variables of Definition~\ref{def:pade}; its outputs are $w_{j,f,s,i}$, $\mu_j$.

Its polynomials have size at most $|\mu|(g+2)^{2E}\le g'$; $\rho'_i=(c'_\ast x_\ast)^g\rho_i(c'/c'_\ast,x/x_\ast)$ is a polynomial of size at most $2g$ since $\deg\rho_i\le g$. With $|\mu|(4|\varphi|+3+2|\varphi||\zeta|)\le4|\mu|(|\varphi|+1)(|\zeta|+1)$ the number $y'$ of Proposition~\ref{prop:noprime} satisfies
\[
 y'=n+L+(1+|\iota|)+|\mu|(4|\varphi|+2)+|\mu|(2|\varphi||\zeta|+1)+|\kappa|\le5y+1\le g'' .
\]
Let $z^\Pi$ consist of $x$ and, for each $j$, the output of Step~2 placed in the variables of Definition~\ref{def:pade}. Since $F$ is a field, Definition~\ref{def:pade}(1) gives $\mathrm{den}_j(z^\Pi)\ne0$: indeed $m_c,m_t,D,\beta_f,n_{f,s},U,M\ne0$ and $\Sigma_1=\prod_f\beta_f\cdot\Theta_1\ne0$, where $\Theta_1$ is formed with $\beta_f/D$.

The identity of Lemma~\ref{lem:liouville}, multiplied by $\prod_f\beta_f$, is $M\Sigma_1=U(\Sigma_0+\mu\Sigma_1)$, and $w_{f,s,i}=n_{f,s}z_{f,i}/D$; so Definition~\ref{def:pade}(3) gives $\mathrm{den}^\Pi z^\Pi_{(j,o)}=\mathrm{num}^\Pi_{(j,o)}$. Also $\rho'(z^\Pi)=(m_cm_t)^g\rho(c,t)=0$. Put $\tau=\lambda/J$ on every coordinate, $s_j=\nu_{*,j}/J$, $s'_j=\nu'_{*,j}/J$.

We check the hypotheses of Proposition~\ref{prop:noprime} with size parameter $g''$, $y'$, $J$ and with $m_c$ in the role of the modulus $M$, except the stage inequality. Let $\varrho'=(g''+2)^{-\Gamma_2(y')}$ and $Z=y+2$. Since $y\ge n+|\mu|\ge2$ we have $Z\ge4$, hence $5\le Z^{3/2}$. Since $g''+2\le(g+2)^{50E}$, $\Gamma_2(y')\le(5Z)^{2\cdot10^{19}}\le Z^{5\cdot10^{19}}$ and $51E<2.9\cdot10^{20}<3^{43}\le Z^{43}$,
\[
 3(g''+2)^{\Gamma_2(y')}\le(g+2)^{51E\,Z^{5\cdot10^{19}}}\le(g+2)^{Z^{43+5\cdot10^{19}}}\le(g+2)^{Z^{10^{20}}}=(g+2)^{\Gamma_3(y)},
\]
and $\Gamma_2(y')\le \Gamma_3(y)$. Hence
\[
 \delta_F(\Gamma_2(y'))\le\delta_F(\Gamma_3(y))\le\varrho'J,\qquad \lambda(c'_o)\le3(g+2)^{-\Gamma_3(y)}J\le\varrho'J.
\]
By Step~3 and Lemma~\ref{lem:liouville}, every coordinate of $z^\Pi$ has $\tau\le\max(g^2+2,N_0)\le g''$, using $A+2=ng+2\le g^2+2$, $|\zeta|+|\varphi|+2\le(|\varphi|+1)(|\zeta|+1)+1\le y+1\le g+1$, hence
\[
 \begin{gathered}
 (A+2)(|\zeta|+|\varphi|+2)^2\le(g^2+2)(g+1)^2\le(g+2)^4,\\
 N_0\le100(g+2)^4(2g^3+4g+1)+1\le g''.
 \end{gathered}
\]
Finally $\nu(m_c)\le\lambda(m_c)\le J\le g''J$, and the system relations hold by the preceding paragraph.

\emph{Step 5: stage inequality.} Put $\gamma'_l=\bigl(\lambda(M_{j_l})+\nu'_{*,j_l}+ng\,\nu_{*,j_l}\bigr)/J$ and $u_l=U_{j_l}$. By \eqref{eq:liouville} and $\Theta_l/d\ge J$,
\[
 \lambda(M_{j_l})+\nu'_{*,j_l}+ng\,\nu_{*,j_l}+J\le\nu(U_{j_l})+2N_0\delta_F(1).
\]
Since $\lambda(M_{j_l})\le N_0\delta_F(1)$, $4N_0\delta_F(1)\le4N_0(g+2)^{-\Gamma_3(y)}J\le J$ and $g''\ge2$,
\[
 \Bigl(\gamma'_l+\frac1{g''}\Bigr)J\le\nu(U_{j_l})+2N_0\delta_F(1)-\Bigl(1-\frac1{g''}\Bigr)J\le\nu(U_{j_l}) .
\]
This is the only use of the assumption on the proximity sums.

\emph{Step 6: contradiction.} Proposition~\ref{prop:noprime} gives a prime $p>g''$ and $\sigma$ with $\sigma(m_c)$ a unit such that the product system, specialized at $\sigma(c')$, has no Nullstellensatz chain of length $L$ with bounds $\gamma'$ and $k=g''$.

On the other hand, $\sigma(c'_\gamma)=\sigma(m_c)\cdot\bigl(\sigma(m_c)^{-1}\sigma(c^\sharp_\gamma)\bigr)$ and $p>g$, so the hypothesis gives a zero-estimate chain of $\mathcal A$ at $\sigma(m_c)^{-1}\sigma(c^\sharp)$ with $k=g$.

Proposition~\ref{prop:transfer}, with size parameter $g'$ (the Pad\'e systems have size at most $g'$ and homogenization exponent $g_0=(n+3)g\le g'$, $\mathcal A$ has size at most $g\le g_0$ and $A+|\zeta|+|\varphi|\le g_0$ with $A=ng$ by Step~4, $\rho'$ is formed with $e=g\le g'$, and $n+g+|\varphi|+|\mu|\le g'$), $s_j=\nu_{*,j}/J$, $s'_j=\nu'_{*,j}/J$ and $k'=g''=(g'+2)^{20}$, gives a Nullstellensatz chain with exactly the bounds $\gamma'_l=\tau(M_{j_l})+s'_{j_l}+ng\,s_{j_l}$ and $k=g''$. This is a contradiction.
\end{proof}

\begin{remark}
Over $\Q$ the zero-estimate chain is replaced by an explicit binary form, and Proposition~\ref{prop:extrap} reduces to the statement that the form lies in the first two spaces $\mathcal W_1,\mathcal W_2$. For a number field the chain has arbitrary length $L$, and every stage of the chain uses three stages $\mathcal W_{3a},\mathcal W_{3a+1},\mathcal W_{3a+2}$: one for the factor $\operatorname{emb}(X_{u_a})^{H(H+2)^a}$ and two for division by $\mathrm{den}$.
\end{remark}

\section{Proof of Proposition~\ref{inp:red-cubic}}\label{sec:cubic}
\sectionopening{We deduce Proposition~\ref{inp:red-cubic} from a radical inequality for squarefree binary forms (Proposition~\ref{prop:cb-binary}). That inequality is proved by contradiction: an auxiliary configuration of algebraic integers attached to $G$, $a$, $b$ satisfies the hypotheses of $\mathrm{Van}_{\ne0}$ of Section~\ref{sec:primes}, and the resulting prime contradicts a membership in the vanishing space $\mathcal W_2$ of Section~\ref{sec:final}. We use $N_G$ and $v_{E,C}$ from \S\ref{ssec:red-alldeg}, the Witt vector calculus of Section~\ref{sec:witt}, and $\mathrm{Van}_{\ne0}$, \eqref{eq:hnu}, \eqref{eq:nuh}, \eqref{eq:muF} from Section~\ref{sec:primes}. The letters $k$, $r$, $n$, $K$, $P$, $Q$, $\Phi$ of Section~\ref{sec:reduction} are not used here; in this section they denote the local parameters of \eqref{eq:cb-params}--\eqref{eq:cb-EC}.}

Throughout, $q\ge3$ and $t\ge0$ are integers, $\delta=1/(t+1)$, and for $x\in\OO_F$ we use $h_\infty(x)=\log^+\overline{|x|}$ and $\nu(x)=\frac1d\log^+|N_{F/\Q}x|$ from \eqref{eq:hnu}. For a binary form $G$ write $G_j(X,Y)=G(X-jY,Y)$ $(j\in\N)$, and $g_G(T)=G(1,T)$.

\subsection{Reduction to binary forms}\label{nf:heading516}
We state the radical inequality for binary forms and deduce Proposition~\ref{inp:red-cubic} from it.

\begin{proposition}\label{prop:cb-binary}
Let $q\ge3$, $t\ge0$. There are integers $E=E(q,t)\ge1$ and $C=C(q,t)$ such that the following holds. Let $G\in\OO_F[X,Y]$ be homogeneous of degree $q$ and squarefree over $F$, let $H\ge0$ with $h_\infty(c)\le H$ for every coefficient $c$ of $G$, and let $a,b\in\OO_F$ with $b\ne0$ and $G(a,b)\ne0$. Then
\[
 C\,H+C\,\delta_F(E)\le h(a/b)\ \Longrightarrow\ \Bigl(q-2-\frac1{t+1}\Bigr)h(a/b)\le N_G(a,b).
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{inp:red-cubic} from Proposition~\ref{prop:cb-binary}]
Take $q=3$, $G=XY(X-Y)$ and $t+1$ in place of $t$; put $E_t=E(3,t+1)$, $C_t=C(3,t+1)$. $G$ is squarefree, and its coefficients $0,\pm1$ have $h_\infty=0$, so $H=0$ is allowed. For $a,b\in\OO_F$ with $b\ne0$ and $ab(a-b)\ne0$ we have $G(a,b)\ne0$, and $v_{E_t,C_t}(F)=C_t\delta_F(E_t)$. Hence $h(a/b)\ge v_{E_t,C_t}(F)$ implies $(1-\frac1{t+2})h(a/b)\le N_{XY(X-Y)}(a,b)$. The bounds $E_t\le T_1(2^{13}(t+2))$ and $C_t\le T_2(2^{16}(t+2))$ are Proposition~\ref{cb:constants} below.
\end{proof}

\subsection{Parameters}\label{nf:heading517}
We fix the integer parameters of the proof of Proposition~\ref{prop:cb-binary} and record the inequalities between them.
Fix $q\ge3$, $t\ge0$, $\delta=1/(t+1)$, and put
\begin{equation}\label{eq:cb-params}
\begin{gathered}
 s_0=7q+40,\qquad r=6q(t+1),\qquad l=6(t+1)(q+1)(s_0+1),\qquad m=4^{\lfloor(l+q+5)/2\rfloor}-1,\\
 \ell=8(m+1)^2,\qquad K=4q(m+1),\qquad \kappa=\bigl(16(m+1)^2(l+s_0-1)+1\bigr)^{4m+2},
\end{gathered}
\end{equation}
and
\begin{equation}\label{eq:cb-g}
\begin{gathered}
 g_0=\ell(l-2s_0-1),\qquad P=Kg_0,\qquad g_1=8(P+\kappa+1),\\
 c_0=2\ell(l+s_0),\qquad c_1=\ell\bigl((r-1)l-(s_0+1)r\bigr),\\
 k=100\,q\,r^4\bigl(K+(m+1)c_0+P+64(P+\kappa+1)\bigr),\\ n=m+1,\qquad a_*=\max(r^2+11,\ m+1).
\end{gathered}
\end{equation}
Since $l\ge24(s_0+1)\ge4s_0+2$, $r\ge18$ and $q\ge3$,
\begin{equation}\label{eq:cb-ineqpar}
 l-2s_0-1\ge\tfrac l2,\qquad c_0+g_0=\ell(3l-1)\le6\ell l\le P,\qquad \frac{2q}r=\frac\delta3,\qquad c_1\le r\ell l,
\end{equation}
\begin{equation}\label{eq:cb-kbig}
 q+r^4+K+1\le k,\quad a_*\le k,\quad 10(2K+9q)\le k,\quad 90q\le k,\quad g_0,g_1\le k,\quad 2\bigl(15P+17\kappa+16\bigr)\le k .
\end{equation}
Here $0<n=m+1\le a_*\le3a_*\le54a_*^2$. Proposition~\ref{inp:ratnf} with $a=54a_*^2$, Proposition~\ref{prop:ratcoord} with $B=B^{\rm rat}_{n,54a_*^2}$, $e_0=E_n$, $a=3a_*$ (sizes at most $6(3a_*)^2=54a_*^2$), and Proposition~\ref{prop:balancing} with $B=B^\sharp$, $e_0=E_n$, $a=a_*$ give: $\mathrm{Van}_{\ne0}$ holds above $B^\flat_{n,a_*}$ (\eqref{pr:eq:Bflat}, and \eqref{ea:eq:Bchain} with $y=a_*$) with exponent $E_n$ and size $a_*$. Put $Q=B^\flat_{n,a_*}(k)$ and
\begin{equation}\label{eq:cb-EC}
 E(q,t)=E_n,\qquad C(q,t)=\Phi=100(q+r)^5(3P+9+Q)+Q .
\end{equation}

\subsection{Three auxiliary lemmas}\label{nf:heading518}
We prove Lemmas~\ref{lem:cb-disc}, \ref{lem:cb-hensel} and~\ref{lem:cb-unit} on squarefree forms and on units of $\W(\overline{\F}_p)$. We combine the three estimates in \S\ref{nf:heading521}.

\begin{lemma}\label{lem:cb-disc}
Let $G'\in\OO_F[X,Y]$ be homogeneous of degree $q$, squarefree over $F$, with $G'(0,1)\ne0$ and $h_\infty(c)\le B$ for its coefficients, $B\ge0$. There are $0\ne\Delta\in\OO_F$ and $u,w\in\OO_F[T]$ with
\[
 u\,g_{G'}+w\,g_{G'}'=\Delta,\qquad h_\infty(\Delta)\le8q^2(B+1).
\]
\end{lemma}

\begin{proof}
$g=g_{G'}$ has degree $q$ and leading coefficient $G'(0,1)\ne0$. Since $G'$ is squarefree and $X\nmid G'$, $g$ has $q$ distinct roots, so $\Delta=\operatorname{Res}(g,g')\ne0$. The resultant is an $\OO_F[T]$-combination $ug+wg'$ (adjugate of the Sylvester matrix), and it is the determinant of a $(2q-1)\times(2q-1)$ matrix whose entries are coefficients of $g$ or $g'$, of absolute value at most $qe^B$ at each $v\mid\infty$. Hence
\[
 \log|\Delta|_v\le\log(2q-1)!+(2q-1)(\log q+B)\le(2q-1)(2\log(2q)+B)\le8q^2(B+1). \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:cb-hensel}
In the situation of Lemma~\ref{lem:cb-disc}, let $\sigma:\OO_F\to\W=\W(\overline{\F}_p)$ be a ring homomorphism with $\sigma(G'(0,1))$ and $\sigma(\Delta)$ units. There are $\theta_1,\dots,\theta_q\in\W$ with pairwise distinct residues $\theta_{v,0}$ and
\[
 \sigma G'=\sigma(G'(0,1))\prod_{v=1}^q(Y-\theta_vX).
\]
\end{lemma}

\begin{proof}
Let $\bar g\in\overline{\F}_p[T]$ be the reduction of $\sigma g$. Its leading coefficient $\overline{\sigma(G'(0,1))}$ is nonzero, so $\deg\bar g=q$, and $\bar u\bar g+\bar w\bar g'=\overline{\sigma(\Delta)}\ne0$ shows that $\bar g$ has $q$ distinct simple roots in $\overline{\F}_p$. $\W$ is a complete discrete valuation ring with residue field $\overline{\F}_p$, so by Hensel's lemma each simple root lifts to a root $\theta_v\in\W$ of $\sigma g$.

The $\theta_v$ are distinct, $\W$ is a domain, and $\deg\sigma g=q$, so $\sigma g=\sigma(G'(0,1))\prod_v(T-\theta_v)$. Homogenizing, $\sigma G'(X,Y)=X^q\sigma g(Y/X)$ gives the assertion.
\end{proof}

\begin{lemma}\label{lem:cb-unit}
Let $p$ be a prime, $n\ge1$, $z\in\W(\overline{\F}_p)$ a unit, and $E\in\N$. Then $\operatorname{emb}(X)^E$ ($\operatorname{emb}$ as in \S\ref{sec:final}) does not vanish at the Witt coordinates of $z$.
\end{lemma}

\begin{proof}
The value is $(z_0^{p^{n-1}})^E$, and $z_0\ne0$ because $z$ is a unit.
\end{proof}

\subsection{The auxiliary configuration}\label{ss:cb-config}
We construct the configuration of algebraic integers attached to $G$, $a$, $b$ (Proposition~\ref{cb:config}). This configuration enters the argument of \S\ref{nf:heading521}.
Let $\iota_r=\{X_0,\dots,X_9\}\sqcup\{Y_0,\dots,Y_{r^2}\}$ and $\epsilon(0)=r$, $\epsilon(i)=i$ $(1\le i\le r^2)$. Note $\epsilon(0)=\epsilon(r)$: the distinct variables $Y_0$, $Y_r$ carry the same exponent, and no relation between them is used (in the proof of Proposition~\ref{cb:config} the value at $Y_0$ comes from the trivial ideal $\mathfrak U_0=\OO_F$). For a binary form $G'$ of degree $q$ and $s_*,n_*,M_*\in\OO_F$ define the five relations $\rho=\rho(G',s_*,n_*,M_*)$:
\begin{align*}
 \rho_1&=s_*^rG'(X_0,X_1)-X_2^rX_3, &
 \rho_2&=n_*G'(X_0,X_1)-X_6\prod_iY_i^{\epsilon(i)},\\
 \rho_3&=X_4X_2+X_5X_7-s_*, &
 \rho_4&=X_7-X_0^K\prod_iY_i^{\epsilon(i)-1},\\
 \rho_5&=X_8X_0+X_9X_1-M_* .
\end{align*}
Let $u(0)=X_7$, $u(1)=X_0$ be the two marked variables.

\begin{proposition}[Auxiliary configuration]\label{cb:config}
Let $r\ge2$, $K\in\N$, $G$, $H$, $a$, $b$ as in Proposition~\ref{prop:cb-binary} (without the squarefree condition), $h=h(a/b)$, $N=N_G(a,b)$, and
\[
 o=100(q+r)^5\bigl(H+\delta_F(1)\bigr)\le h .
\]
There are $j\in\N$, $A\in\R$, $z\in\OO_F^{\iota_r}$ and $s_*,n_*,M_*\in\OO_F$ such that, with $G'=G_j$:
\begin{enumerate}
\item $\rho_i(G',s_*,n_*,M_*)(z)=0$ $(1\le i\le5)$, and $G'(0,1)\ne0$;
\item $s_*,n_*,M_*,z_{X_0},z_{X_7}\ne0$;
\item $r\,h_\infty(s_*),\ h_\infty(n_*),\ h_\infty(M_*),\ h_\infty(c)\le o$ for every coefficient $c$ of $G'$;
\item $0\le A\le qh+o$;
\item $h_\infty(z_{X_0}),h_\infty(z_{X_1})\le h+o$, $\ h-o\le\nu(z_{X_0})$;
\item $r\,h_\infty(z_{X_2})\le qh-A+o$, $\ h_\infty(z_{X_3})\le A+o$;
\item $K(h-o)+(1-\frac2r)A-N-o\le\nu(z_{X_7})$;
\item $h_\infty(z_x)\le(K+q+1)(h+o)$ for all $x\in\iota_r$.
\end{enumerate}
\end{proposition}

Item (7) is the only place where $N$ enters.

For the proof put
\[
 \ell_F=\log(3\mu_F),\qquad L=\log\bigl(2(d+q+1)\bigr),\qquad \delta_F(1)=1+\log d+\delta_F .
\]
Since $d\ge1$ and $\delta_F\ge0$, \eqref{eq:muF} gives
\begin{equation}\label{eq:cb-ellF}
 \mu_F\ge2,\qquad \ell_F\le\log6+2\log d+\delta_F\le2\delta_F(1),\qquad L\le\log(2q+4)+\log d\le(q+2)\delta_F(1),
\end{equation}
using $d+q+1\le d(q+2)$. For $x,y\in\OO_F$ we use $h_\infty(xy)\le h_\infty(x)+h_\infty(y)$, $h_\infty(x+y)\le\max(h_\infty(x),h_\infty(y))+\log2$, and \eqref{eq:nuh}. For nonzero $x,y\in\OO_F$ we have $|N_{F/\Q}x|,|N_{F/\Q}y|\ge1$, hence $\nu(xy)=\nu(x)+\nu(y)$. For $0\ne x\in\OO_F$ put $n(x)=\frac1d\sum_{\mathfrak p\mid x}\log N\mathfrak p$. For $x,y\in\OO_F$, not both $0$, let $N(x,y)=N\bigl((x,y)\bigr)$ be the norm of the ideal $(x,y)$.

\begin{lemma}\label{lem:cb-normal}
Let $a,b\in\OO_F$, $b\ne0$, $h=h(a/b)$. There is $0\ne\lambda\in F$ with $a_1=\lambda a$, $b_1=\lambda b\in\OO_F$,
\[
 \mu_F e^h\le\max(|a_1|_v,|b_1|_v)\le3\mu_F e^h\quad(v\mid\infty),\qquad \log N(a_1,b_1)\le d\,\ell_F .
\]
\end{lemma}

\begin{proof}
Let
\[
 I=(a,b),\qquad N_v=e^h/\max(|a|_v,|b|_v).
\]
Since $a,b$ are integral,
\[
 d\,h(a/b)=\sum_{v\mid\infty}m_v\log\max(|a|_v,|b|_v)-\log N(I),\qquad\text{so}\qquad \prod_vN_v^{m_v}=N(I)^{-1}=N(I^{-1}).
\]
Corollary~\ref{cor:balancedideal} for $I^{-1}$ gives $\lambda\in I^{-1}$ with $\mu_F N_v\le|\lambda|_v\le3\mu_F N_v$. Then $a_1,b_1\in\lambda I\subset\OO_F$, the first bound follows, and
\[
 N(a_1,b_1)=N(\lambda I)=|N_{F/\Q}\lambda|\,N(I)\le(3\mu_F)^d\prod_vN_v^{m_v}N(I)=(3\mu_F)^d. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:cb-shift}
Let $G\ne0$ be homogeneous of degree $q$ with coefficients of house at most $e^H$, and let $a,b,h,a_1,b_1$ be as in Lemma~\ref{lem:cb-normal}, with $G(a,b)\ne0$ and $L\le h$. There is $j\in\{0,\dots,d+q\}$ such that $x=a_1+jb_1$, $y=b_1$, $G'=G_j$, $g=G'(x,y)$ satisfy:
\begin{enumerate}
\item $G'(0,1)\ne0$, $g=G(a_1,b_1)\ne0$, $y\ne0$;
\item $|x|_v\ge1$ and $\log|x|_v\ge h-L$ for all $v\mid\infty$; hence $\nu(x)\ge h-L$;
\item $h_\infty(x)\le h+\ell_F+L$, $h_\infty(y)\le h+\ell_F$, $\log N(x,y)\le d\,\ell_F$;
\item $h_\infty(g)\le H+\log(q+1)+q(h+\ell_F)$, and $h_\infty(c)\le H+\log(q+1)+qL$ for every coefficient $c$ of $G'$;
\item $n(g)\le N_G(a,b)+\ell_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Choice of $j$.} Put $\varepsilon=1/(2(d+q+1))$ and $M_v=\max(|a_1|_v,|b_1|_v)$. If $0\le j<j'\le d+q$ and $|a_1+jb_1|_v,|a_1+j'b_1|_v<\varepsilon M_v$, then
\[
 |b_1|_v<2\varepsilon M_v<M_v,\qquad |a_1|_v<\varepsilon M_v+(d+q)\,2\varepsilon M_v<M_v,
\]
a contradiction. Thus each of the at most $d$ archimedean places excludes at most one $j$. Since $G\ne0$ is homogeneous, $G(X,1)\ne0$ has at most $q$ roots, so at most $q$ values of $j$ have $G(-j,1)=0$. Among the $d+q+1$ values some $j$ satisfies $G_j(0,1)=G(-j,1)\ne0$ and $|x|_v\ge\varepsilon M_v\ge\varepsilon\mu_F e^h$ for all $v$. Hence $\log|x|_v\ge h+\log\mu_F-L\ge h-L\ge0$. Averaging with the weights $m_v/d$ gives $\nu(x)\ge h-L$.

\emph{Values.} $G_j(a_1+jb_1,b_1)=G(a_1,b_1)=\lambda^qG(a,b)\ne0$, and $y=\lambda b\ne0$.

\emph{Sizes.} $|y|_v\le3\mu_F e^h$, $|x|_v\le(j+1)3\mu_F e^h$ and $j+1\le d+q+1$; also $(x,y)=(a_1,b_1)$. $g$ is a sum of $q+1$ terms $c_ia_1^ib_1^{q-i}$ with $|c_ia_1^ib_1^{q-i}|_v\le e^H(3\mu_F e^h)^q$. The coefficients of $(X-jY)^iY^{q-i}$ have absolute values summing to $(1+j)^i$, so every coefficient of $G_j$ has absolute value at most $(q+1)e^H(d+q+1)^q$ at every $v\mid\infty$.

\emph{Radical.} Let $\mathfrak p\mid g$. If $\mathfrak p\mid(a_1,b_1)$, the contribution of all such $\mathfrak p$ is at most $\frac1d\log N(a_1,b_1)\le\ell_F$. Otherwise $\min(\ord_{\mathfrak p}a_1,\ord_{\mathfrak p}b_1)=0<\ord_{\mathfrak p}g$. With $c_{\mathfrak p}=\ord_{\mathfrak p}\lambda$,
\[
 \ord_{\mathfrak p}G(a,b)-q\min(\ord_{\mathfrak p}a,\ord_{\mathfrak p}b)=\ord_{\mathfrak p}g-qc_{\mathfrak p}-q\bigl(\min(\ord_{\mathfrak p}a_1,\ord_{\mathfrak p}b_1)-c_{\mathfrak p}\bigr)=\ord_{\mathfrak p}g>0,
\]
so $\mathfrak p$ is counted in $N_G(a,b)$.
\end{proof}

\begin{lemma}\label{lem:cb-rpower}
Let $r\ge1$ and $0\ne g\in\OO_F$. There are $\beta,\zeta,s_*\in\OO_F$ with $\zeta\beta=s_*\ne0$ and
\[
 h_\infty(s_*)\le2\ell_F,\qquad r\,h_\infty(\beta)\le h_\infty(g)-\nu(g)+2r\ell_F,\qquad h_\infty(g\zeta^r)\le\nu(g)+r\ell_F .
\]
\end{lemma}

\begin{proof}
Let $N_v=(e^{\nu(g)}/|g|_v)^{1/r}$; then
\[
 \prod_vN_v^{m_v}=(e^{d\nu(g)}/|N_{F/\Q}g|)^{1/r}=1=N(\OO_F).
\]
Corollary~\ref{cor:balancedideal} gives $\zeta\in\OO_F$ with $\mu_F N_v\le|\zeta|_v\le3\mu_F N_v$, so $|g\zeta^r|_v\le(3\mu_F)^re^{\nu(g)}$. Also
\[
 \nu(\zeta)\le\log(3\mu_F)+\frac1d\sum_vm_v\log N_v=\ell_F.
\]
Corollary~\ref{cor:multiplier} gives $\beta\ne0$ with $s_*=\zeta\beta$ being $e^{\nu(\zeta)}$-balanced, so $|s_*|_v\le3\mu_F e^{\ell_F}=(3\mu_F)^2$. Finally
\[
 |\beta|_v=\frac{|s_*|_v}{|\zeta|_v}\le\frac{9\mu_F^2}{\mu_F N_v}=9\mu_F\Bigl(\frac{|g|_v}{e^{\nu(g)}}\Bigr)^{1/r},
\]
and $\log(9\mu_F)\le2\ell_F$. If $h_\infty(\beta)=0$, the second bound follows from $\nu(g)\le h_\infty(g)$ \eqref{eq:nuh} and $\ell_F\ge0$. Otherwise choose $v$ with $h_\infty(\beta)=\log|\beta|_v>0$; then
\[
 r\,h_\infty(\beta)\le r\log(9\mu_F)+\log|g|_v-\nu(g)\le h_\infty(g)-\nu(g)+2r\ell_F .
\]
\end{proof}

\begin{lemma}\label{lem:cb-bezout3}
Let $\beta,\zeta,s_*\in\OO_F$ with $\zeta\beta=s_*$, and $\varphi\in\OO_F$ with $|\varphi|_v\ge1$ for all $v\mid\infty$. There are $\zeta',\rho'\in\OO_F$ with
\[
 \zeta'\beta+\rho'\varphi=s_*,\qquad h_\infty(\zeta')\le h_\infty(\varphi)+\ell_F,\qquad h_\infty(\rho')\le h_\infty(\beta)+h_\infty(s_*)+\ell_F .
\]
\end{lemma}

\begin{proof}
Corollary~\ref{cor:division} gives $c$ with $\zeta'=\zeta-c\varphi$, $|\zeta'|_v\le\mu_F|\varphi|_v$. Put $\rho'=c\beta$. Then $\zeta'\beta+\rho'\varphi=\zeta\beta=s_*$ and
\[
 |\rho'|_v=\frac{|s_*-\zeta'\beta|_v}{|\varphi|_v}\le|s_*|_v+\mu_F|\beta|_v\le(1+\mu_F)\max(1,|s_*|_v)\max(1,|\beta|_v). \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:cb-idealfactor}
Let $r\ge2$ and $0\ne g\in\OO_F$. There are $u_0,\dots,u_{r^2},n_*,y'\in\OO_F$ with $n_*\ne0$, $|u_i|_v\ge1$ for all $i$ and $v\mid\infty$, and
\begin{gather*}
 n_*g=y'\prod_iu_i^{\epsilon(i)},\qquad h_\infty(n_*)\le(r^4+1)\ell_F,\qquad h_\infty(y')\le h_\infty(g)+(r^4+1)\ell_F,\\
 h_\infty(u_i)\le\nu(g)+\ell_F,\qquad h_\infty\Bigl(\prod_iu_i^{\epsilon(i)-1}\Bigr)\le\nu(g)+r^4\ell_F,\\ \nu\Bigl(\prod_iu_i^{\epsilon(i)-1}\Bigr)\ge\Bigl(1-\frac2r\Bigr)\nu(g)-n(g).
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Ideals.} For $\mathfrak p\mid g$ let $v=\ord_{\mathfrak p}g$, $s=\lceil v/r\rceil$, $e=\lfloor v/s\rfloor$. Then $1\le e\le r$, $es\le v$ and
\[
 (e-1)s\ge v-2s+1\ge\Bigl(1-\frac2r\Bigr)v-1 .
\]
Let $\mathfrak U_e=\prod_{e_{\mathfrak p}=e}\mathfrak p^{s_{\mathfrak p}}$ for $1\le e\le r$, and $\mathfrak U_0=\OO_F$, $\mathfrak U_e=\OO_F$ for $r<e\le r^2$. Then $\prod_{0\le i\le r^2}\mathfrak U_i^{\epsilon(i)}=\prod_{e\le r}\mathfrak U_e^{e}$ divides $g$, and summing over $\mathfrak p$,
\begin{equation}\label{eq:cb-Ufactor}
 \frac1d\sum_i(\epsilon(i)-1)\log N\mathfrak U_i\ge\Bigl(1-\frac2r\Bigr)\nu(g)-n(g),\qquad \frac1d\sum_i\epsilon(i)\log N\mathfrak U_i\le\nu(g).
\end{equation}

\emph{Elements.} Corollary~\ref{cor:balancedideal} with $N_v=N(\mathfrak U_i)^{1/d}$ gives $u_i\in\mathfrak U_i$ with $\mu_F N(\mathfrak U_i)^{1/d}\le|u_i|_v\le3\mu_F N(\mathfrak U_i)^{1/d}$. Hence $|u_i|_v\ge1$, $h_\infty(u_i)\le\ell_F+\frac1d\log N\mathfrak U_i\le\ell_F+\nu(g)$, $\nu(u_i)\ge\frac1d\log N\mathfrak U_i$, and $u_i\OO_F=\mathfrak U_i\mathfrak c_i$ with $N\mathfrak c_i\le(3\mu_F)^d$.

With $S=\sum_i\epsilon(i)=r+\frac{r^2(r^2+1)}2\le r^4$, put $\mathfrak c=\prod_i\mathfrak c_i^{\epsilon(i)}$, so $N\mathfrak c\le(3\mu_F)^{dS}$. Corollary~\ref{cor:balancedideal} with $N_v=N(\mathfrak c)^{1/d}$ gives $0\ne n_*\in\mathfrak c$ with $|n_*|_v\le(3\mu_F)^{S+1}$. Then
\[
 n_*g\in\mathfrak c\prod_i\mathfrak U_i^{\epsilon(i)}\cdot\frac{g\OO_F}{\prod_i\mathfrak U_i^{\epsilon(i)}}\subset\Bigl(\prod_iu_i^{\epsilon(i)}\Bigr)\OO_F,
\]
so $y'=n_*g/\prod_iu_i^{\epsilon(i)}\in\OO_F$ and $|y'|_v\le|n_*|_v|g|_v$.

\emph{Bounds.} By \eqref{eq:cb-Ufactor} and $\sum_i(\epsilon(i)-1)\le r^4$,
\begin{gather*}
 h_\infty\Bigl(\prod_iu_i^{\epsilon(i)-1}\Bigr)\le\sum_i(\epsilon(i)-1)\Bigl(\ell_F+\frac{\log N\mathfrak U_i}d\Bigr)\le r^4\ell_F+\nu(g),\\ \nu\Bigl(\prod_iu_i^{\epsilon(i)-1}\Bigr)\ge\sum_i(\epsilon(i)-1)\frac{\log N\mathfrak U_i}d. \qedhere
\end{gather*}
\end{proof}

\begin{lemma}\label{lem:cb-bezout2}
Let $x,y\in\OO_F$ with $|x|_v\ge1$ for all $v\mid\infty$ and $\log N(x,y)\le d\,\ell_F$. There are $s',t',M_*\in\OO_F$ with
\[
 s'x+t'y=M_*\ne0,\qquad h_\infty(M_*)\le2\ell_F,\qquad h_\infty(t')\le h_\infty(x)+\ell_F,\qquad h_\infty(s')\le h_\infty(y)+3\ell_F .
\]
\end{lemma}

\begin{proof}
Corollary~\ref{cor:balancedideal} with $I=(x,y)$, $N_v=N(I)^{1/d}\le3\mu_F$ gives $0\ne M_*\in I$ with $|M_*|_v\le9\mu_F^2$; write $M_*=s''x+t''y$. Corollary~\ref{cor:division} gives $c$ with $t'=t''-cx$, $|t'|_v\le\mu_F|x|_v$. Put $s'=s''+cy$. Then $s'x+t'y=M_*$ and
\[
 |s'|_v=\frac{|M_*-t'y|_v}{|x|_v}\le9\mu_F^2+\mu_F|y|_v\le(3\mu_F)^3\max(1,|y|_v). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cb:config}]
By \eqref{eq:cb-ellF}, with $o=100(q+r)^5(H+\delta_F(1))$,
\begin{equation}\label{eq:cb-osmall}
 L+\ell_F\le o,\qquad H+\log(q+1)+(q+r^4+2r+1)\ell_F+qL\le o,\qquad L\le o\le h .
\end{equation}
Let $a_1,b_1$ be as in Lemma~\ref{lem:cb-normal}, and $j,x,y,G'=G_j,g$ as in Lemma~\ref{lem:cb-shift}. Put $A=\nu(g)$, and
\begin{align*}
 &z_{X_0}=x,\quad z_{X_1}=y,\quad z_{X_2}=\beta,\quad z_{X_3}=g\zeta^r &&\text{(Lemma~\ref{lem:cb-rpower})},\\
 &z_{Y_i}=u_i,\quad z_{X_6}=y' &&\text{(Lemma~\ref{lem:cb-idealfactor})},\\
 &z_{X_7}=x^K\textstyle\prod_iu_i^{\epsilon(i)-1},\quad z_{X_4}=\zeta',\quad z_{X_5}=\rho' &&\text{(Lemma~\ref{lem:cb-bezout3}, $\varphi=z_{X_7}$)},\\
 &z_{X_8}=s',\quad z_{X_9}=t' &&\text{(Lemma~\ref{lem:cb-bezout2})}.
\end{align*}
Lemma~\ref{lem:cb-bezout3} applies since $|x|_v,|u_i|_v\ge1$ give $|z_{X_7}|_v\ge1$.

(1) $\rho_1(z)=s_*^rg-\beta^r\zeta^rg=0$; $\rho_2,\rho_3,\rho_4,\rho_5$ vanish by construction; $G'(0,1)\ne0$ by Lemma~\ref{lem:cb-shift}(1).

(2) $s_*,n_*,M_*\ne0$ by construction; $|x|_v\ge1$ and $|z_{X_7}|_v\ge1$.

(3) By the Lemmas and \eqref{eq:cb-osmall}: $r\,h_\infty(s_*)\le2r\ell_F$, $h_\infty(n_*)\le(r^4+1)\ell_F$, $h_\infty(M_*)\le2\ell_F$, $h_\infty(c)\le H+\log(q+1)+qL$, all at most $o$.

(4) $0\le\nu(g)\le h_\infty(g)\le qh+H+\log(q+1)+q\ell_F\le qh+o$.

(5) $h_\infty(x)\le h+\ell_F+L\le h+o$, $h_\infty(y)\le h+o$, $\nu(x)\ge h-L\ge h-o$.

(6) $r\,h_\infty(\beta)\le h_\infty(g)-A+2r\ell_F\le qh-A+o$ and $h_\infty(g\zeta^r)\le A+r\ell_F\le A+o$.

(7) By additivity of $\nu$, Lemma~\ref{lem:cb-idealfactor} and Lemma~\ref{lem:cb-shift}(2),(5),
\[
 \nu(z_{X_7})=K\nu(x)+\nu\Bigl(\prod_iu_i^{\epsilon(i)-1}\Bigr)\ge K(h-L)+\Bigl(1-\frac2r\Bigr)A-N-\ell_F\ge K(h-o)+\Bigl(1-\frac2r\Bigr)A-N-o .
\]

(8) Put $R=H+\log(q+1)+q\ell_F$, so $h_\infty(g)\le qh+R$ and $A\le qh+R$. Then
\begin{align*}
 h_\infty(z_{X_7})&\le K(h+\ell_F+L)+qh+R+r^4\ell_F, & h_\infty(z_{X_4})&\le h_\infty(z_{X_7})+\ell_F,\\
 h_\infty(z_{X_5})&\le h_\infty(\beta)+3\ell_F\le qh+R+5\ell_F, & h_\infty(z_{X_6})&\le qh+R+(r^4+1)\ell_F,\\
 h_\infty(z_{X_8})&\le h+4\ell_F,\quad h_\infty(z_{X_9})\le h+2\ell_F+L, & h_\infty(z_{Y_i})&\le qh+R+\ell_F,
\end{align*}
and $z_{X_0},\dots,z_{X_3}$ are bounded by (5), (6). By \eqref{eq:cb-osmall}, $K(\ell_F+L)\le Ko$ and $R+(r^4+1)\ell_F\le o$, so each bound is at most $(K+q)h+(K+1)o\le(K+q+1)(h+o)$.
\end{proof}

\subsection{The stage data}\label{nf:heading520}
We define the weights and stage data of the configuration and prove Lemmas~\ref{cb:count}, \ref{cb:form} and~\ref{cb:orders}, the last one from Lemmas~\ref{cb:ord1} and~\ref{cb:ord2}. The formula for the stage parameters is used in \S\ref{nf:heading521}.
For $h>0$, $o\ge0$, $A\in\R$ and $J>0$ define $\tau=\tau(h,o,A,J):\iota_r\to\R$ by
\begin{equation}\label{eq:cb-tau}
 \tau_{X_0}=\tau_{X_1}=\frac{h+o}J,\quad \tau_{X_2}=\frac{qh-A+o}{rJ},\quad \tau_{X_3}=\frac{A+o}J,\quad \tau_x=\frac{(K+q+1)(h+o)}J\ \text{otherwise}.
\end{equation}
For $\tau:\iota_r\to\R$ put
\[
 \chi(\tau)=\max\Bigl(\tau_{X_0},\tau_{X_1},\frac{r\tau_{X_2}+\tau_{X_3}}q\Bigr),\qquad \gamma_0(\tau)=(P+c_0)\chi(\tau)-c_1\tau_{X_2},\qquad \gamma_1(\tau)=(P+\kappa)\chi(\tau),
\]
and let $g=(g_0,g_1)$.

\begin{lemma}\label{lem:cb-stagenum}
Let $h>0$, $o\ge0$, $(3P+8)o\le h$, $0\le A\le qh+o$, $N\le(q-2-\delta)h$, $J=10(2K+9q)h$ and $\tau=\tau(h,o,A,J)$. Then $\gamma_0(\tau),\gamma_1(\tau)\ge0$ and
\[
 \gamma_0(\tau)+\frac1k\le g_0\,\frac{K(h-o)+(1-\frac2r)A-N-o}{J},\qquad \gamma_1(\tau)+\frac1k\le g_1\,\frac{h-o}{J}.
\]
\end{lemma}

\begin{proof}
Since $q\ge2$, $(qh+2o)/q\le h+o$, so
\[
 J\chi(\tau)=h+o,\qquad J\gamma_0=(P+c_0)(h+o)-\frac{c_1}r(qh-A+o).
\]
Also $o\le h/8$, $3Po\le h$ and $J/k\le h$ by \eqref{eq:cb-kbig}.

\emph{Stage $0$.} Put $c_A=\frac{c_1}r-g_0(1-\frac2r)=\ell\bigl(s_0+\frac{l-4s_0-2}r\bigr)\ge0$ and
\[
 \Psi=g_0\Bigl(K(h-o)+\bigl(1-\tfrac2r\bigr)A-N-o\Bigr)-J\gamma_0=P(h-o)-(P+c_0)(h+o)+\frac{c_1}r(qh+o)-c_AA-g_0N-g_0o .
\]
By $A\le qh+o$, $N\le(q-2-\delta)h$ and $\frac{2q}r=\frac\delta3$,
\begin{align*}
 \Psi&\ge-2Po-c_0(h+o)+g_0\Bigl(1-\frac2r\Bigr)(qh+o)-g_0(q-2-\delta)h-g_0o\\
 &=\Bigl(2g_0-c_0+\frac{2\delta}3g_0\Bigr)h-\Bigl(2P+c_0+\frac2rg_0\Bigr)o\ge\Bigl(2g_0-c_0+\frac{2\delta}3g_0\Bigr)h-(2P+c_0+g_0)o .
\end{align*}
Here $2g_0-c_0=-2\ell(3s_0+1)$ and, since $l=6(t+1)(q+1)(s_0+1)$,
\[
 \frac{2\delta}3g_0=\ell\Bigl(4(q+1)(s_0+1)-\frac{2(2s_0+1)}{3(t+1)}\Bigr)\ge\ell(14s_0+15).
\]
With \eqref{eq:cb-ineqpar}, $(2P+c_0+g_0)o\le3Po\le h$, so $\Psi\ge\ell(8s_0+13)h-h\ge h\ge J/k$.

\emph{Stage $1$.} $J\gamma_1+J/k\le(P+\kappa)\frac98h+h\le7(P+\kappa+1)h\le g_1(h-o)$.

\emph{Signs.} $J\gamma_1=(P+\kappa)(h+o)\ge0$, as $\kappa>0$ and $P=Kg_0\ge K\ell l/2>0$ by \eqref{eq:cb-ineqpar}. By $A\ge0$, $c_1\le r\ell l$, $P\ge2q\ell l$ and $o\le h$,
\[
 J\gamma_0\ge Ph-\ell l(qh+o)\ge2q\ell lh-q\ell lh-\ell lh\ge0. \qedhere
\]
\end{proof}

Let $p$ be a prime, $\Bbbk=\overline{\F}_p$, $\W=\W(\Bbbk)$, Witt length $n=m+1$ and $b=p^{m}$ (in this subsection $b$ denotes $p^m$, not the element $b\in\OO_F$ of Proposition~\ref{prop:cb-binary}), with $\mathcal P_{\iota_r}$, $\mathcal V$, $\mathcal V_\tau$, $\operatorname{emb}$, $\mathcal R^{\rm pol}_k$ and $\mathcal W_j$ as in Section~\ref{sec:final}, where the field $\Bbbk$ is denoted $K$ (here $K=4q(m+1)$ as in \eqref{eq:cb-params}).

Let $\psi:\Bbbk[X_l:l\in\iota_r]\to\mathcal P_{\iota_r}$ be the $\Bbbk$-algebra homomorphism $X_l\mapsto X_{l,0}^b$. Since $\operatorname{wt}(X_{l,0}^b)=bp^{1-n}=1$,
\begin{equation}\label{eq:cb-psi}
 \psi(X_l)=\operatorname{emb}(X_l),\qquad \psi(Q)\in\mathcal V(\deg Q)\qquad(Q\in \Bbbk[X_l:l\in\iota_r]).
\end{equation}
For units $g_*,s_*,n_*,M_*\in\W$ and $\theta_1,\dots,\theta_q\in\W$ put $G^\theta=g_*\prod_v(Y-\theta_vX)$, $\rho^\theta=\rho(G^\theta,s_*,n_*,M_*)$ and $\mathcal W_j=\mathcal W_j(\rho^\theta,u,g,\tau,\gamma(\tau);k)$.

Let $\mathcal P_2$ be the coordinate ring of two Witt vectors $\boldsymbol\xi=(\boldsymbol\xi_0,\boldsymbol\xi_1)$ of length $n$ over $\Bbbk$, with coordinates $\xi_{i,h}$ $(i\in\{0,1\},\ h\le m)$ and monomials $\xi^J=\prod_{i,h}\xi_{i,h}^{J_{i,h}}$, with $D_I$ and $|I|$ as in Sections~\ref{sec:witt} and~\ref{sec:final}, and let $\mathcal P_3$ be the coordinate ring of three Witt vectors $(\mathbf A,\mathbf U,\mathbf V)$.

For $\vartheta\in\W$ and $e\ge1$ let $\sigma_{\vartheta,e}=(\mathbf A,\vartheta\mathbf A+\mathbf U^e\mathbf V)$, and for $R\in\mathcal P_2$ write $R(\sigma_{\vartheta,e})\in\mathcal P_3$ for the value at this pair. For $\theta=(\theta_1,\dots,\theta_q)$ and $s\in\R$ let $\mathcal A_\theta(s)\subset\mathcal P_2$ be the space of $R\in\mathcal V(2\ell(l+s))$ such that for all $v\le q$, $1\le e\le r^2$ and all $I$, every monomial of $(D_IR)(\sigma_{\theta_v,e})$ has degree $\deg_{U_0}$ in $U_0$ with
\begin{equation}\label{eq:cb-ord}
 \frac{\deg_{U_0}}{p^m}\ge\ell\bigl((e-1)l-se\bigr)-(e+m+1)|I| .
\end{equation}
Put $\mathcal A_\theta=\mathcal A_\theta(s_0)$, and for $\delta'\in\N$ let $\mathcal A_\theta\mathcal V(\delta')$ be the $\Bbbk$-span of the products $RA$ with $R\in\mathcal A_\theta$, $A\in\mathcal V(\delta')$.

For the construction of an element of $\mathcal A_\theta(s_0-1)$ let $y_{i,h}$ $(i\in\{0,1\},\ 0\le h\le m)$ be indeterminates, let $\langle y_i\rangle=(1,y_{i,1},\dots,y_{i,m},0,\dots)$ be the principal unit with higher coordinates $y_{i,h}$, and for $e\ge1$ put
\[
 \mathbf z^{(e)}=\bigl([y_{0,0}]\,\langle y_0\rangle^e,\ [y_{1,0}]\,\langle y_1\rangle\bigr)\in\W\bigl(\Bbbk[y_{i,h}]\bigr)^2 .
\]
For $R\in\mathcal P_2$ and $v\le q$ let $R^{(v)}(\mathbf Z_0,\mathbf Z_1)=R(\mathbf Z_1,\mathbf Z_0+\theta_v\mathbf Z_1)$, so that $R(\sigma_{\theta_v,e})=R^{(v)}(\mathbf U^e\mathbf V,\mathbf A)$.

\begin{lemma}[Count of conditions]\label{cb:count}
Let the parameters be those of \eqref{eq:cb-params}, \eqref{eq:cb-g}, let $p$ be a prime and $\theta_1,\dots,\theta_q\in\W$. There is $0\ne R\in\mathcal V(2\ell(l+s_0-3))\subset\mathcal P_2$ such that for all $v\le q$ and $e\ge1$, every monomial $\prod_{i,h}y_{i,h}^{a_{i,h}}$ of $R^{(v)}(\mathbf z^{(e)})$ satisfies
\[
 \text{(a)}\ \ a_{0,0},a_{1,0}\ge l\ell b,\qquad\text{(b)}\ \ \sum_{h\ge1}a_{0,h}\,p^h\le(l+s_0-3)\ell b+2\ell be .
\]
\end{lemma}

The proof is a weighted count of linear conditions on the coefficients of $R$, as in Lemmas~\ref{lem:siegel} and~\ref{lem:count}.

\begin{proof}
\emph{Notation.} Put $T=\ell b$, $\bar c=s_0-3=7q+37$, $\bar u=3q+16$ and $\bar H=\lfloor(l+q+5)/2\rfloor$, so that $m+1=4^{\bar H}$ and, by $\ell=8(m+1)^2$,
\begin{equation}\label{eq:cb-cntpar}
 2^{l+q+4}\le m+1\le2^{l+q+5},\qquad 2\bar H+2\bar u\le l+\bar c,\qquad \sum_{h\le m}(h+2)p^h\le(m+1)(m+2)p^m\le T .
\end{equation}
Write $R^{(v)}$ as a polynomial in the coordinates $Z_{i,h}$ $(i\in\{0,1\},\ h\le m)$ of $(\mathbf Z_0,\mathbf Z_1)$. For exponent vectors $J$ of the $Z_{i,h}$ and $\mathbf a$ of the $y_{i,h}$ put
\begin{gather*}
 \operatorname{wt}_i(J)=\sum_hJ_{i,h}p^h,\qquad \omega(J)=\sum_{i,h}J_{i,h}(h+1)p^h,\\
 \varpi(\mathbf a)=a_{0,0}+a_{1,0}+\sum_{i,\,h\ge1}a_{i,h}\,hp^h,\qquad \mathbf a^+=\sum_{h\ge1}a_{0,h}p^h .
\end{gather*}

\emph{Weights of the substitutions.} We claim, for every exponent vector $J'$ of $\mathcal P_2$, $v\le q$ and $e\ge1$,
\begin{equation}\label{eq:cb-cntW}
 \operatorname{coeff}_{Z^J}\bigl((\xi^{J'})^{(v)}\bigr)\ne0\Rightarrow\omega(J)\le\omega(J'),\qquad \operatorname{coeff}_{y^{\mathbf a}}\bigl((\xi^{J'})^{(v)}(\mathbf z^{(e)})\bigr)\ne0\Rightarrow\varpi(\mathbf a)\le\omega(J').
\end{equation}
For the first, let $F_d\subseteq\Bbbk[Z_{i,h}]$ be the span of the $Z^J$ with $\omega(J)\le d$ ($F_d=0$ for $d<0$); then $1\in F_0$ and $F_dF_{d'}\subseteq F_{d+d'}$. Since $Z_{i,h}\in F_{(1+h)p^h}$ and the coordinates of $\theta_v$ lie in $F_0$, Lemma~\ref{lem:wittfilt} with $\alpha=1$ gives $\mathbf Z_i\in\mathcal W^1_1$, $\theta_v\in\mathcal W^1_0$, hence $\mathbf Z_1,\ \mathbf Z_0+\theta_v\mathbf Z_1\in\mathcal W^1_1$: their coordinates $h$ lie in $F_{(1+h)p^h}$, and $(\xi^{J'})^{(v)}\in F_{\omega(J')}$.

For the second, let $F_d\subseteq\Bbbk[y_{i,h}]$ be the span of the $y^{\mathbf a}$ with $\varpi(\mathbf a)\le d$. The coordinates of $\langle y_i\rangle$ are $1\in F_0$ and $y_{i,h}\in F_{hp^h}$, and those of $[y_{i,0}]$ are $y_{i,0}\in F_1$ and $0$; so $\langle y_i\rangle\in\mathcal W^1_0$, $[y_{i,0}]\in\mathcal W^1_1$, and $\mathbf z^{(e)}_0=[y_{0,0}]\langle y_0\rangle^e$, $\mathbf z^{(e)}_1=[y_{1,0}]\langle y_1\rangle$ lie in $\mathcal W^1_1$.

As $\varpi$ is additive, $1\in F_0$ and $F_dF_{d'}\subseteq F_{d+d'}$ for these $F_d$. The substitution $\mathbf Z_i\mapsto\mathbf z^{(e)}_i$ is a ring homomorphism and commutes with the Witt operations, so $(\xi^{J'})^{(v)}(\mathbf z^{(e)})$ is formed from $\mathbf z^{(e)}_1$, $\mathbf z^{(e)}_0+\theta_v\mathbf z^{(e)}_1$ as $(\xi^{J'})^{(v)}$ is formed from $\mathbf Z_1$, $\mathbf Z_0+\theta_v\mathbf Z_1$.

By Lemma~\ref{lem:wittfilt}, $\mathbf z^{(e)}_1,\ \mathbf z^{(e)}_0+\theta_v\mathbf z^{(e)}_1\in\mathcal W^1_1$, i.e.\ their coordinates $h$ lie in $F_{(1+h)p^h}$; hence $(\xi^{J'})^{(v)}(\mathbf z^{(e)})\in F_{\omega(J')}$.

\emph{Conditions.} The unknowns are the coefficients $r_J$ of $R=\sum_Jr_J\xi^J$, $J$ ranging over all exponent vectors of $\mathcal P_2$. Let $\mathcal C=\mathcal C_1\sqcup\mathcal C_2\sqcup\mathcal C_3$, with $i\in\{0,1\}$, $v\le q$, $e\ge1$ and
\begin{align*}
 \mathcal C_1&=\{(i,J):\operatorname{wt}_i(J)>(l+\bar c)T\}, &\mathcal C_2&=\{(v,i,J):\operatorname{wt}_i(J)<lT\},\\
 \mathcal C_3&=\{(v,e,\mathbf a):a_{0,0},a_{1,0}\ge lT,\ \mathbf a^+>(l+\bar c)T+2Te\}, &&
\end{align*}
and the linear forms $\lambda_\gamma$ and weights $w(\gamma)$
\begin{align*}
 \gamma\in\mathcal C_1&: &\lambda_\gamma(R)&=r_J, &w(\gamma)&=\omega(J),\\
 \gamma\in\mathcal C_2&: &\lambda_\gamma(R)&=\operatorname{coeff}_{Z^J}R^{(v)}, &w(\gamma)&=\omega(J),\\
 \gamma\in\mathcal C_3&: &\lambda_\gamma(R)&=\operatorname{coeff}_{y^{\mathbf a}}R^{(v)}(\mathbf z^{(e)}), &w(\gamma)&=\varpi(\mathbf a).
\end{align*} Each $\lambda_\gamma$ is $\Bbbk$-linear in $(r_J)$, and by \eqref{eq:cb-cntW}
\begin{equation}\label{eq:cb-cntM}
 \lambda_\gamma(\xi^J)\ne0\ \Longrightarrow\ w(\gamma)\le\omega(J).
\end{equation}
Let $R\ne0$ with $\lambda_\gamma(R)=0$ for all $\gamma\in\mathcal C$. By $\mathcal C_1$, $\operatorname{wt}_0(J)+\operatorname{wt}_1(J)\le2(l+\bar c)T$ on the support, i.e.\ $R\in\mathcal V(2\ell(l+s_0-3))$. By $\mathcal C_2$, every monomial $Z^J$ of $R^{(v)}$ has $\operatorname{wt}_i(J)\ge lT$. Coordinate $h$ of $\mathbf z^{(e)}_i$ is $y_{i,0}^{p^h}$ times a polynomial in the $y_{\cdot,h'}$, $h'\ge1$, so
\[
 Z^J(\mathbf z^{(e)})=y_{0,0}^{\operatorname{wt}_0(J)}\,y_{1,0}^{\operatorname{wt}_1(J)}\cdot(\text{polynomial in }y_{\cdot,h'},\ h'\ge1),
\]
and every monomial of $R^{(v)}(\mathbf z^{(e)})$ satisfies (a). Then $\mathcal C_3$ gives (b).

\emph{Existence.} Let $0<x<1$ and
\[
 \Xi=\sum_Jx^{\omega(J)}=\prod_{i,h}(1-x^{(h+1)p^h})^{-1}\in(0,\infty).
\]
We show below that
\begin{equation}\label{eq:cb-cntsum}
 \Sigma:=\sum_{\gamma\in\mathcal C}x^{w(\gamma)}<\Xi
\end{equation}
for a suitable $x$. Put $A_s=\#\{J:\omega(J)\le s\}<\infty$ and $C_s=\#\{\gamma:w(\gamma)\le s\}\in\N\cup\{\infty\}$. Then $\sum_sx^sA_s=(1-x)^{-1}\Xi$ and $\sum_sx^sC_s=(1-x)^{-1}\Sigma$, so $C_s<A_s$ for some $s$. The $C_s$ conditions $\lambda_\gamma$, $w(\gamma)\le s$, on the $A_s$ unknowns $r_J$, $\omega(J)\le s$, have a nonzero solution $R=\sum_{\omega(J)\le s}r_J\xi^J$.

For $w(\gamma)>s$, \eqref{eq:cb-cntM} gives $\lambda_\gamma(R)=\sum_Jr_J\lambda_\gamma(\xi^J)=0$. So $R$ satisfies all conditions.

\emph{Three elementary inequalities.} For $0<y<1$ and integers $1\le c\le d$, and for $N\ge1$,
\begin{equation}\label{eq:cb-cntE}
 \frac{1-y^d}{1-y^c}\le\frac dc,\qquad (d+1)\,y^{d+1}\bigl(1-y^{d}\bigr)\le d\,\bigl(1-y^{d+1}\bigr),\qquad \Pi_N:=\prod_{h<N}\frac{2h+2}{2h+1}\le2\sqrt N .
\end{equation}
The first holds because $\frac{1-y^d}{d}=(1-y)\frac1d\sum_{j<d}y^j$ decreases in $d$. The second follows from $1-y^d\le d(1-y)$ and $1-y^{d+1}\ge(d+1)y^d(1-y)$. For the third, $\Pi_1^2=4$ and $\Pi_{N+1}^2\le4N\frac{(2N+2)^2}{(2N+1)^2}\le4(N+1)$, since $4N(N+1)\le(2N+1)^2$.

Fix $z\in(0,1)$ with $z^{2T}=\frac12$ and put $x=z^2$, so $x^T=\frac12$. For $h\le m$ write $z_h=z^{p^h}$.

\emph{Lower tails.} For each $i$,
\begin{equation}\label{eq:cb-cntT1}
 \sum_{\operatorname{wt}_i(J)<lT}x^{\omega(J)}\le2^{1-q-4}\,\Xi .
\end{equation}
Indeed $\operatorname{wt}_i(J)<lT$ gives $x^{\operatorname{wt}_i(J)}\ge x^{lT}=2^{-l}$, so the left side is at most
\[
 2^l\sum_Jx^{\omega(J)+\operatorname{wt}_i(J)}=2^l\,\Xi\prod_{h\le m}\frac{1-x^{(h+1)p^h}}{1-x^{(h+2)p^h}}\le2^l\,\Xi\,\frac{(m+1)!}{(m+2)!}\,x^{-\sum_h(h+2)p^h}\le\frac{2^{l+1}}{m+2}\,\Xi
\]
by the second inequality of \eqref{eq:cb-cntE} with $y=x^{p^h}$, $d=h+1$, and by \eqref{eq:cb-cntpar}. Now $m+2\ge2^{l+q+4}$.

\emph{Upper tails.} For $u\in\N$ and each $i$,
\begin{equation}\label{eq:cb-cntT2}
 2^u\sum_{\operatorname{wt}_i(J)>2uT}x^{\omega(J)}\le2^{\bar H+1}\Xi .
\end{equation}
Indeed $\operatorname{wt}_i(J)>2uT$ gives $2^u\le z^{-\operatorname{wt}_i(J)}$, and $2\omega(J)-\operatorname{wt}_i(J)\ge0$, so the left side is at most
\[
 \sum_Jz^{2\omega(J)-\operatorname{wt}_i(J)}=\Xi\prod_{h\le m}\frac{1-z_h^{2h+2}}{1-z_h^{2h+1}}\le\Xi\,\Pi_{m+1}\le2\sqrt{m+1}\,\Xi=2^{\bar H+1}\Xi .
\]

\emph{Pole tails.} For $u\in\N$,
\begin{equation}\label{eq:cb-cntT3}
 2^{u+2l}\sum_{\substack{a_{0,0},a_{1,0}\ge lT\\ \mathbf a^+>2uT}}x^{\varpi(\mathbf a)}\le2^{\bar H+1}(m+1)^2\,\Xi .
\end{equation}
Write $\mathbf a=\mathbf a'+\mathbf s$ with $s_{0,0}=s_{1,0}=lT$ and all other $s_{i,h}=0$. Then
\[
 \varpi(\mathbf a)=\varpi(\mathbf a')+2lT,\qquad \mathbf a^+=\mathbf a'^+,\qquad x^{2lT}=2^{-2l}.
\]
As $\mathbf a'^+>2uT$ gives $2^u=z^{-2uT}\le z^{-\mathbf a'^+}$ and $x=z^2$, the left side is $2^u\sum_{\mathbf a'^+>2uT}z^{2\varpi(\mathbf a')}$, hence at most
\[
 \sum_{\mathbf a'}z^{2\varpi(\mathbf a')-\mathbf a'^+}=\prod_i\frac1{1-z^2}\prod_{1\le h\le m}\frac1{(1-z_h^{2h-1})(1-z_h^{2h})}\le\Xi\prod_{1\le h\le m}\frac{2h+2}{2h-1}\cdot\frac{2h+2}{2h}
\]
by the first inequality of \eqref{eq:cb-cntE}, since
\[
 \Xi=\prod_i(1-z^2)^{-1}\prod_{i,\,1\le h\le m}(1-z_h^{2h+2})^{-1}.
\]
Finally
\[
 \begin{gathered}
 \prod_{h=1}^m\frac{2h+2}{2h}=m+1,\\
 \prod_{h=1}^m\frac{2h+2}{2h-1}=\prod_{k<m}\frac{2k+2}{2k+1}\cdot\frac{2k+4}{2k+2}=(m+1)\Pi_m\le2^{\bar H+1}(m+1).
 \end{gathered}
\]

\emph{Proof of \eqref{eq:cb-cntsum}.} By \eqref{eq:cb-cntpar}, $(l+\bar c)T\ge2(\bar H+\bar u)T$ and $(l+\bar c)T+2Te\ge2(\bar H+\bar u+e)T$. Hence \eqref{eq:cb-cntT2} with $u=\bar H+\bar u$, \eqref{eq:cb-cntT1}, and \eqref{eq:cb-cntT3} with $u=\bar H+\bar u+e$ give
\begin{align*}
 \sum_{\mathcal C_1}x^{w}&\le2\cdot2^{-\bar H-\bar u}2^{\bar H+1}\Xi=2^{-3q-14}\Xi,\qquad \sum_{\mathcal C_2}x^{w}\le2q\cdot2^{-q-3}\Xi\le\tfrac18\Xi,\\
 \sum_{\mathcal C_3}x^{w}&\le q\sum_{e\ge1}2^{-\bar H-\bar u-e-2l}\,2^{\bar H+1}(m+1)^2\,\Xi\le q\,2^{1-\bar u-2l}\,2^{2(l+q+5)}\Xi=q\,2^{-q-5}\Xi\le\tfrac1{64}\Xi,
\end{align*}
using $q2^{-q}\le\frac12$. Thus $\Sigma\le(2^{-23}+\frac18+\frac1{64})\Xi<\Xi$.
\end{proof}

\begin{lemma}[Auxiliary polynomial in two Witt vectors]\label{cb:auxP}
Let the parameters be those of \eqref{eq:cb-params}, \eqref{eq:cb-g}, let $p>r^2$ and let $\theta_1,\dots,\theta_q\in\W$. Then the element $R$ of Lemma~\ref{cb:count} satisfies $0\ne R\in\mathcal A_\theta(s_0-1)$.
\end{lemma}

\begin{proof}
\emph{Weight.} $R\in\mathcal V(2\ell(l+s_0-3))\subset\mathcal V(2\ell(l+s_0-1))$.

Fix $v\le q$ and $1\le e\le r^2$; then $p\nmid e$. Put
\[
 \mu_1=l\ell b,\qquad \mu_2=(l+s_0-3)\ell b,\qquad N_0=e\mu_1-\mu_2-2\ell be.
\]

\emph{Fields.} Let $\lambda_{i,h}$ $(i\in\{0,1\},\ h\le m)$ be further indeterminates, $k_2=\Bbbk(A_h,V_h,U_{h'},\lambda_{i,h}:h\le m,\ 1\le h'\le m)$, $\mathfrak u=U_0$, $S=k_2((\mathfrak u))$, and let $\operatorname{ord}$ be the $\mathfrak u$-adic valuation. For $d\in\Z$ let $F_d=\{f\in S:\operatorname{ord}f\ge-d\}$.

Then $F_d\subseteq F_{d'}$ for $d\le d'$, $1\in F_0$ and $F_dF_{d'}\subseteq F_{d+d'}$, so Lemma~\ref{lem:wittfilt} with $\alpha=0$ applies: the sets $\mathcal W^0_\gamma=\{a\in\W(S):\operatorname{ord}a_h\ge-\gamma p^h\ (h<n)\}$ are additive groups with $\mathcal W^0_\gamma\mathcal W^0_{\gamma'}\subseteq\mathcal W^0_{\gamma+\gamma'}$, and Witt vectors over $\Bbbk$ lie in $\mathcal W^0_0$.

\emph{Reduction to a divisibility.} Let $\varepsilon_i\in\W(S)$ have coordinates $\varepsilon_{i,h}=\mathfrak u^{(e+m+1)p^h}\lambda_{i,h}$, and $x=\sigma_{\theta_v,e}$. By definition of $D_I$ and since $\sum_{i,h}I_{i,h}(e+m+1)p^h=(e+m+1)b|I|$,
\[
 R(x+\varepsilon)=\sum_I(D_IR)(x)\,\mathfrak u^{(e+m+1)b|I|}\,\lambda^I .
\]
We show $\operatorname{ord}R(x+\varepsilon)\ge N_0$. Comparing coefficients of $\lambda^I$ then gives $\operatorname{ord}(D_IR)(x)\ge N_0-(e+m+1)b|I|$. As $(D_IR)(x)\in\Bbbk[\mathbf A,\mathbf U,\mathbf V]$, every monomial has $\deg_{U_0}\ge N_0-(e+m+1)b|I|$, and since $s_0-3\le(s_0-3)e$,
\[
 \frac{N_0}b-(e+m+1)|I|=\ell\bigl(le-l-(s_0-3)-2e\bigr)-(e+m+1)|I|\ge\ell\bigl((e-1)l-(s_0-1)e\bigr)-(e+m+1)|I|,
\]
which is \eqref{eq:cb-ord} with $s=s_0-1$.

\emph{The pair.} $R(x+\varepsilon)=R^{(v)}(\mathbf Z_0,\mathbf Z_1)$ with
\[
 \mathbf Z_1=\mathbf A+\varepsilon_0,\qquad \mathbf Z_0=\mathbf U^e\mathbf V+\eta,\qquad \eta=\varepsilon_1-\theta_v\varepsilon_0\in\mathcal W^0_{-(e+m+1)} .
\]
Write $\mathbf U=[\mathfrak u]\tilde{\mathbf U}$ with the principal unit $\tilde{\mathbf U}$, $\tilde U_h=U_h\mathfrak u^{-p^h}$, so $\tilde{\mathbf U}\in\mathcal W^0_1$. By Lemma~\ref{lem:principal}(1), $\tilde{\mathbf U}^{-e}=\tilde{\mathbf U}^{b-e}$ ($b=p^m\ge p>r^2\ge e$) in $\W_n(S)$, and by Lemma~\ref{lem:principal}(2) its coordinate $h$ has order at least $-hp^h\ge-mp^h$; so $\tilde{\mathbf U}^{-e}\in\mathcal W^0_m$. With $[\mathfrak u^{-e}]\in\mathcal W^0_e$,
\[
 \mathbf V':=\mathbf V+[\mathfrak u^{-e}]\,\tilde{\mathbf U}^{-e}\eta,\qquad [\mathfrak u^{-e}]\tilde{\mathbf U}^{-e}\eta\in\mathcal W^0_{e+m-(e+m+1)}=\mathcal W^0_{-1},
\]
so $\mathbf V'\in\mathcal W^0_0$ and $c:=V'_0=V_0+O(\mathfrak u)$ is a unit of $k_2[[\mathfrak u]]$. Moreover $\mathbf U^e\mathbf V'=\mathbf U^e\mathbf V+\eta=\mathbf Z_0$. Let $\tilde{\mathbf V}'=[c^{-1}]\mathbf V'$, a principal unit with coordinates in $k_2[[\mathfrak u]]$. Choose $\phi\in\N$ with $\phi e\equiv1\pmod b$ and put $\pi=\tilde{\mathbf U}\,\tilde{\mathbf V}'^{\,\phi}$. By Lemma~\ref{lem:principal}(1), $\pi^e=\tilde{\mathbf U}^e\tilde{\mathbf V}'$, hence
\[
 \mathbf Z_0=[\mathfrak u^ec]\,\pi^e\quad\text{in }\W_n(S).
\]
By Lemma~\ref{lem:principal}(2a), each monomial of $\pi_h$ uses coordinates $\tilde U_{h'}$ of total weight $\sum c_{h'}p^{h'}\le p^h$, and the coordinates of $\tilde{\mathbf V}'$ have order $\ge0$; so $\operatorname{ord}\pi_h\ge-p^h$.

As $\mathbf A\in\mathcal W^0_0$ and $\varepsilon_0\in\mathcal W^0_{-(e+m+1)}\subseteq\mathcal W^0_0$, $\mathbf Z_1=\mathbf A+\varepsilon_0\in\mathcal W^0_0$, so $Z_{1,h}\in k_2[[\mathfrak u]]$; the coordinate $0$ of a sum of Witt vectors is the sum of the coordinates $0$, so $d:=Z_{1,0}=A_0+\mathfrak u^{e+m+1}\lambda_{0,0}$, a unit of $k_2[[\mathfrak u]]$ as $0\ne A_0\in k_2$.

Since $[d](a_h)_h=(d^{p^h}a_h)_h$, $\mathbf Z_1=[d]\,\tilde{\mathbf Z}_1$ with $\tilde Z_{1,h}=Z_{1,h}d^{-p^h}\in k_2[[\mathfrak u]]$.

\emph{Specialization.} The $\Bbbk$-algebra map $y_{0,0}\mapsto \mathfrak u^ec$, $y_{0,h}\mapsto\pi_h$, $y_{1,0}\mapsto d$, $y_{1,h}\mapsto\tilde Z_{1,h}$ $(h\ge1)$ sends $\mathbf z^{(e)}$ to $(\mathbf Z_0,\mathbf Z_1)$ in $\W_n(S)$, hence $R^{(v)}(\mathbf z^{(e)})$ to $R(x+\varepsilon)$. A monomial $\prod y_{i,h}^{a_{i,h}}$ of $R^{(v)}(\mathbf z^{(e)})$ goes to an element of order at least
\[
 e\,a_{0,0}-\sum_{h\ge1}a_{0,h}\,p^h\ge e\mu_1-\mu_2-2\ell be=N_0
\]
by Lemma~\ref{cb:count}(a),(b). Hence $\operatorname{ord}R(x+\varepsilon)\ge N_0$.
\end{proof}

The next two lemmas show that $\mathcal A_\theta(s)$ is stable under homogeneous components and, up to the shift $s\mapsto s+1$, under the translation coefficients $D_I$. Recall that $D_I$ maps polynomials homogeneous of weight $\gamma$ to polynomials homogeneous of weight $\gamma-|I|$ (zero if $|I|>\gamma$), and that for exponent vectors $I,J$
\begin{equation}\label{eq:cb-DD}
 D_JD_IR=\sum_{|H|=|I|+|J|}c_{H}\,D_HR,\qquad c_H\in\F_p,
\end{equation}
by comparing coefficients of $Z^JZ'^I$ in $R((\boldsymbol\xi+\mathbf Z)+\mathbf Z')=R(\boldsymbol\xi+(\mathbf Z+\mathbf Z'))$ (proof of Lemma~\ref{lem:Ictrans}); the $c_H$ lie in $\F_p$ because the Witt addition polynomials have integer coefficients.

\begin{lemma}\label{cb:Ader}
Let
\[
 s\in\R,\qquad R\in\mathcal A_\theta(s),\qquad 2(m+1)|I|\le\ell.
\]
Then $D_IR\in\mathcal A_\theta(s+1)$. In particular $D_IR\in\mathcal A_\theta(s+1)$ whenever $|I|\le4m+3$.
\end{lemma}

\begin{proof}
\emph{Weight.} $D_IR\in\mathcal V(2\ell(l+s))\subset\mathcal V(2\ell(l+s+1))$.

\emph{Orders.} Let $v\le q$, $1\le e\le r^2$ and $J$ be given. By \eqref{eq:cb-DD}, $(D_JD_IR)(\sigma_{\theta_v,e})$ is an $\F_p$-combination of the $(D_HR)(\sigma_{\theta_v,e})$ with $|H|=|I|+|J|$. Since $e+m+1\le2(m+1)e$ and $2(m+1)|I|\le\ell$,
\begin{align*}
 \ell\bigl((e-1)l-se\bigr)-(e+m+1)(|I|+|J|)&\ge\ell\bigl((e-1)l-se\bigr)-\ell e-(e+m+1)|J|\\
 &=\ell\bigl((e-1)l-(s+1)e\bigr)-(e+m+1)|J| .
\end{align*}
Finally $2(m+1)(4m+3)\le8(m+1)^2=\ell$.
\end{proof}

\begin{lemma}\label{cb:Ahom}
Let $s\in\R$ and $R\in\mathcal A_\theta(s)$, and let $R_\gamma$ be the homogeneous component of $R$ of weight $\gamma$. Then $R_\gamma\in\mathcal A_\theta(s)$.
\end{lemma}

\begin{proof}
The monomials of $R_\gamma$ are monomials of $R$, so $R_\gamma\in\mathcal V(2\ell(l+s))$. Give $A_h,V_h$ the weight $p^h/b$ and $U_h$ the weight $0$. Let $\lambda$ be an indeterminate. Since $\vartheta[\lambda]\mathbf A+\mathbf U^e[\lambda]\mathbf V=[\lambda](\vartheta\mathbf A+\mathbf U^e\mathbf V)$ and $([\lambda]\mathbf w)_h=\lambda^{p^h}\mathbf w_h$, a polynomial $S\in\mathcal P_2$ homogeneous of weight $\gamma'$ satisfies
\[
 S(\sigma_{\vartheta,e})\bigl([\lambda]\mathbf A,\mathbf U,[\lambda]\mathbf V\bigr)=\lambda^{\gamma'b}\,S(\sigma_{\vartheta,e})(\mathbf A,\mathbf U,\mathbf V),
\]
so every monomial of $S(\sigma_{\vartheta,e})$ has weight $\gamma'$ in $(\mathbf A,\mathbf V)$. Now $D_IR=\sum_\gamma D_IR_\gamma$ with $D_IR_\gamma$ homogeneous of weight $\gamma-|I|$. Hence the polynomials $(D_IR_\gamma)(\sigma_{\theta_v,e})$, $\gamma$ varying, have pairwise disjoint sets of monomials, and each monomial of $(D_IR_\gamma)(\sigma_{\theta_v,e})$ is a monomial of $(D_IR)(\sigma_{\theta_v,e})$. So \eqref{eq:cb-ord} passes from $R$ to $R_\gamma$.
\end{proof}

\begin{lemma}[Binary form]\label{cb:form}
Let the parameters be those of \eqref{eq:cb-params}, \eqref{eq:cb-g}, let $p>\max(r^2,\kappa)$ and let $\theta_1,\dots,\theta_q\in\W$ have pairwise distinct residues. There are $\delta'\le\kappa$ and a nonzero homogeneous $f\in \Bbbk[X,Y]$ of degree $\delta'$ with $f(\xi_{0,0}^b,\xi_{1,0}^b)\in\mathcal A_\theta\,\mathcal V(\delta')$.
\end{lemma}

\begin{proof}
\emph{A homogeneous element.} Lemma~\ref{cb:auxP} gives $0\ne R\in\mathcal A_\theta(s_0-1)$. Choose $\gamma$ with $R_\gamma\ne0$. By Lemma~\ref{cb:Ahom}, $R_\gamma\in\mathcal A_\theta(s_0-1)$, and $R_\gamma$ is homogeneous of weight $\gamma\le N_1:=2\ell(l+s_0-1)$.

\emph{Elimination.} By \eqref{eq:cb-params}, $\kappa=(N_1+1)^{4m+2}$. Since $N_1\ge16(m+1)^2\ge2m+3$, we have $2n+2\le N_1+1$ and $(2m)!\le(2m)^{2m}\le(N_1+1)^{2m}$, so
\[
 \kappa(m,N_1)=(2n+2)\,N_1\,(2m)!\,(N_1+1)^{2m}\le(N_1+1)^{4m+2}=\kappa<p .
\]
Proposition~\ref{prop:homelim} for the two vectors $\boldsymbol\xi_0,\boldsymbol\xi_1$ gives a nonzero homogeneous $f$ of degree $\delta'\le\kappa$ and $A_1,\dots,A_{i_0}\in\mathcal P_2$, $|I_1|,\dots,|I_{i_0}|\le4m+3$, with
\[
 f(\xi_{0,0}^b,\xi_{1,0}^b)=\sum_iA_i\,D_{I_i}R_\gamma .
\]

\emph{Weights of the multipliers.} The left side is homogeneous of weight $\delta'$, and $D_{I_i}R_\gamma$ is homogeneous of weight $\gamma-|I_i|\ge0$ or zero. Dropping the terms with $D_{I_i}R_\gamma=0$ and replacing each remaining $A_i$ by its homogeneous component of weight $\delta'-\gamma+|I_i|\le\delta'$ preserves the identity. Hence $A_i\in\mathcal V(\delta')$.

\emph{Membership.} By Lemma~\ref{cb:Ader}, $D_{I_i}R_\gamma\in\mathcal A_\theta(s_0)=\mathcal A_\theta$. Therefore $f(\xi_{0,0}^b,\xi_{1,0}^b)\in\mathcal A_\theta\mathcal V(\delta')$.
\end{proof}

For the orders along the factorization let $\iota:\mathcal P_2\to\mathcal P_{\iota_r}$ be the $\Bbbk$-algebra homomorphism $\xi_{0,h}\mapsto X_{X_0,h}$, $\xi_{1,h}\mapsto X_{X_1,h}$, where $X_{x,h}$ is coordinate $h$ of the variable $x\in\iota_r$, also written $X_{i,h}$ for $x=X_i$; it preserves weights, and
\begin{equation}\label{eq:cb-iota}
 \psi\bigl(f(X_0,X_1)\bigr)=\iota\bigl(f(\xi_{0,0}^b,\xi_{1,0}^b)\bigr)\qquad(f\in\Bbbk[X,Y]).
\end{equation}
Put $\psi_Y=\prod_iY_i^{\epsilon(i)-1}\in\Bbbk[X_l:l\in\iota_r]$, so $\psi(\psi_Y)\in\mathcal V(r^4)$ since $\sum_i(\epsilon(i)-1)\le r^4$. Write $\mathcal R=\mathcal R^{\rm pol}_k(\rho^\theta)$. For a $\Bbbk$-subspace $\mathcal N\subset\mathcal P_{\iota_r}$ and $c\ge0$ let $\mathcal N\mathcal V(c)$ be the span of the products; then $(\mathcal N\mathcal V(c))\mathcal V(c')\subset\mathcal N\mathcal V(c+c')$.

\begin{lemma}\label{cb:rel34}
For $\rho^\theta$ as above,
\[
 \psi(X_4X_2+X_5X_7)-s_{*,0}^{\,b},\qquad \psi(X_7)-\psi(X_0)^K\psi(\psi_Y),\qquad \psi(X_8X_0+X_9X_1)-M_{*,0}^{\,b}\qquad\in\mathcal R .
\]
\end{lemma}

\begin{proof}
The zeroth coordinate is a ring homomorphism $\W(\mathcal P_{\iota_r})\to\mathcal P_{\iota_r}$, so the zeroth coordinates of $\rho^\theta_3(\mathbf X)$, $\rho^\theta_4(\mathbf X)$, $\rho^\theta_5(\mathbf X)$ are $X_{4,0}X_{2,0}+X_{5,0}X_{7,0}-s_{*,0}$, $X_{7,0}-X_{0,0}^K\prod_iX_{Y_i,0}^{\epsilon(i)-1}$ and $X_{8,0}X_{0,0}+X_{9,0}X_{1,0}-M_{*,0}$.

Since $\Bbbk$ has characteristic $p$, their $b$-th powers are the three displayed elements. They are the images of $Y_{3,0}^b$, $Y_{4,0}^b$, $Y_{5,0}^b\in\mathcal V^{\ge}(1)\cap\mathcal V(k)$ (weight $bp^{1-n}=1\le k$), so they lie in $\mathcal R$ by the definition of $\mathcal R^{\rm pol}_k$ (\S\ref{ssec:vanstatement}).
\end{proof}

\begin{lemma}\label{cb:combine}
Let $\mathcal N\subset\mathcal P_{\iota_r}$ be a $\Bbbk$-subspace, let $0\ne s\in\Bbbk$, $K',G,g\in\N$, $c,\Psi\ge0$, and let $a,z,\beta,\varrho,\varphi\in\mathcal V(1)$, $\psi'\in\mathcal V(\Psi)$, $w\in\mathcal V(c)$, $E\in\mathcal P_{\iota_r}$ with
\[
 z\beta+\varrho\varphi-s\in\mathcal N,\qquad \varphi-a^{K'}\psi'\in\mathcal N,\qquad a^{K'G}E-\beta^gw\in\mathcal N\mathcal V(c),\qquad E\in\bigl(\Bbbk\psi'^G+\mathcal N\bigr)\mathcal V(c).
\]
Then
\[
 w\in\bigl(\Bbbk\varphi^G+\mathcal N\bigr)\mathcal V\bigl(c+2g+2G+K'G+G(K'+\Psi+1)\bigr).
\]
\end{lemma}

\begin{proof}
Put $u=z\beta+\varrho\varphi\in\mathcal V(2)$, and write $E=\psi'^Gd+e'$ with $d\in\mathcal V(c)$, $e'\in\mathcal N\mathcal V(c)$, and $\Delta=a^{K'G}E-\beta^gw\in\mathcal N\mathcal V(c)$. Splitting the binomial expansion of $(z\beta+\varrho\varphi)^{g+G}$ at the exponent $g$ of $z\beta$,
\[
 u^{g+G}=(z\beta)^gA+(\varrho\varphi)^GB,\qquad A\in\mathcal V(2G),\quad B\in\mathcal V(2g).
\]
With $S_1=\sum_{i<g+G}s^iu^{g+G-1-i}\in\mathcal V(2(g+G))$ and $S_2=\sum_{i<G}(a^{K'}\psi')^i\varphi^{G-1-i}\in\mathcal V((G-1)(K'+\Psi+1))$,
\[
 s^{g+G}=u^{g+G}-(u-s)S_1,\qquad (a^{K'}\psi')^G=\varphi^G-(\varphi-a^{K'}\psi')S_2 .
\]
Substituting $\beta^gw=a^{K'G}(\psi'^Gd+e')-\Delta$ and $a^{K'G}\psi'^G=(a^{K'}\psi')^G$,
\begin{align*}
 s^{g+G}w={}&-(u-s)S_1w-z^gA\,\Delta+z^gA\,a^{K'G}e'-(\varphi-a^{K'}\psi')\,S_2\,z^gA\,d\\
 &+\varphi^G\bigl(z^gA\,d+\varrho^GB\,w\bigr).
\end{align*}
With $z^gA\in\mathcal V(g+2G)$ and $a^{K'G}\in\mathcal V(K'G)$, the first four terms lie in $\mathcal N\mathcal V(c')$ for $c'$ equal to $c+2(g+G)$, $c+g+2G$, $c+g+2G+K'G$ and $c+g+2G+(G-1)(K'+\Psi+1)$, and the last term lies in $\varphi^G\mathcal V(c+2g+2G)$. All these weights are at most $c+2g+2G+K'G+G(K'+\Psi+1)$. Divide by $s^{g+G}\ne0$.
\end{proof}

The next two lemmas, on single homogeneous elements of $\mathcal A_\theta$, are the number field analogues of the inclusion $\mathcal A\subseteq\mathcal W_1$ of the rational case \cite{abcQ}: Witt translation of $R$ along $\rho_1$, respectively along $\rho_2$ followed by the fifth relation $\rho_5$, and the orders \eqref{eq:cb-ord}.

We first prove five auxiliary statements. Put $k_0=\lfloor k/16\rfloor$. Write $\mathbf X_x=(X_{x,0},\dots,X_{x,m},0,\dots)\in\W(\mathcal P_{\iota_r})$ $(x\in\iota_r)$ for the generic Witt vectors, so that $\iota(R)=R(\mathbf X_{X_0},\mathbf X_{X_1})$ and $\rho^\theta_i(\mathbf X)\in\W(\mathcal P_{\iota_r})$. For $\omega:\iota_r\to\R_{\ge0}$ and $\Lambda\ge0$, say that $\mathbf a\in\W(\mathcal P_{\iota_r})$ has \emph{$\omega$-weight at most $\Lambda$} if $\mathbf a_h\in\mathcal V_\omega(\Lambda p^h/b)$ for $h\le m$; for $\omega=\mathbf 1$ we say \emph{weight at most $\Lambda$} ($\mathcal V_{\mathbf 1}=\mathcal V$).

By fact (c) in the proof of Lemma~\ref{lem:T} (Lemma~\ref{lem:wittfilt} with $\alpha=0$ and $F_x=\mathcal V_\omega(x/b)$; for $\alpha=0$ its proof uses only the isobaric property of the Witt polynomials and \eqref{eq:VV}, so real indices $x$ are allowed), these weights are maximal under sums and additive under products; $\mathbf X_x$ has $\omega$-weight $\omega_x$, elements of $\W$ have weight $0$, and $[c]$ has $\omega$-weight $\Lambda$ if $c\in\mathcal V_\omega(\Lambda/b)$, since $[c]_h=c^{p^h}$. For $R\in\mathcal P_2$ and $\mathbf x,\mathbf t\in\W(\mathcal P_{\iota_r})^2$ put
\[
 \mathrm T_R(\mathbf x;\mathbf t)=\sum_{|I|<1}(D_IR)(\mathbf x)\,\mathbf t^I,\qquad \mathbf t^I=\prod_{i,h}\mathbf t_{i,h}^{\,I_{i,h}} .
\]

\begin{lemma}[Inverse up to a Teichm\"uller power]\label{cb:winv}
Let
\[
 \begin{gathered}
 \mathbf y\in\W(\mathcal P_{\iota_r}),\qquad c=\mathbf y_0,\qquad \mathbf z=\mathbf y-[c],\\
 \mathbf w=\sum_{i=0}^m[c]^{m-i}(-\mathbf z)^i.
 \end{gathered}
\]
Then $(\mathbf y\mathbf w)_h=c^{(m+1)p^h}$ for $h\le m$, and the coordinates of $\mathbf w$ are polynomials in those of $\mathbf y$. If $\mathbf y$ has $\omega$-weight at most $\Lambda$, then $c\in\mathcal V_\omega(\Lambda/b)$ and $\mathbf w$ has $\omega$-weight at most $m\Lambda$.
\end{lemma}

\begin{proof}
$\mathbf y\mathbf w=([c]-(-\mathbf z))\sum_{i\le m}[c]^{m-i}(-\mathbf z)^i=[c^{m+1}]-(-\mathbf z)^{m+1}$. The zeroth coordinate is a ring homomorphism, so $\mathbf z_0=0$ and $\mathbf z=\sum_{i\ge1}V^i[\mathbf z_i]$; by \eqref{eq:VV}, $\mathbf z^{m+1}\in V^{m+1}\W(\mathcal P_{\iota_r})$, and by \eqref{eq:addhigh} adding it does not change the coordinates $h\le m$.

The weights: $\mathbf y_0\in\mathcal V_\omega(\Lambda/b)$, so $[c]$ and $\mathbf z$ have $\omega$-weight at most $\Lambda$, and each $[c]^{m-i}(-\mathbf z)^i$ at most $m\Lambda$.
\end{proof}

\begin{lemma}[Weights of truncated translations]\label{cb:tweight}
Let $\omega\ge0$, $\Lambda,\mu\ge0$, $R\in\mathcal P_2\cap\mathcal V(\mu)$, and let the four components of $\mathbf x,\mathbf t\in\W(\mathcal P_{\iota_r})^2$ have $\omega$-weight at most $\Lambda$. Then $\mathrm T_R(\mathbf x;\mathbf t)\in\mathcal V_\omega(\Lambda\mu)$.
\end{lemma}

\begin{proof}
By \eqref{eq:DIweight}, $D_IR\in\mathcal V(\mu-|I|)$. A monomial $\xi^J$ of weight $|J|$ goes to $\prod\mathbf x_{i,h}^{J_{i,h}}\in\mathcal V_\omega(\Lambda|J|)$, and $\mathbf t^I\in\mathcal V_\omega(\Lambda|I|)$. Hence each term lies in $\mathcal V_\omega(\Lambda(\mu-|I|)+\Lambda|I|)$.
\end{proof}

Let $g_*,s_*,n_*,M_*\in\W$ be units and $\theta_1,\dots,\theta_q\in\W$. For $v\le q$ put
\[
 \mathbf y_v=g_*\prod_{u\ne v}\bigl(\mathbf X_{X_1}-\theta_u\mathbf X_{X_0}\bigr),\qquad c_v=(\mathbf y_v)_0,\qquad \mathbf L_v=[c_v^{m+1}]\,\mathbf X_{X_0},
\]
and let $\mathbf w_v$ be the element of Lemma~\ref{cb:winv} for $\mathbf y_v$. Then $G^\theta(\mathbf X_{X_0},\mathbf X_{X_1})=\mathbf y_v(\mathbf X_{X_1}-\theta_v\mathbf X_{X_0})$; $\mathbf y_v$ has $\omega$-weight at most $(q-1)\max(\omega_{X_0},\omega_{X_1})$; and the coordinates of $c_v$, $\mathbf w_v$, $\mathbf L_v$ are polynomials in $X_{0,h},X_{1,h}$.

\begin{lemma}[Translation along a relation]\label{cb:transl}
Let $j\le5$, $c'\in\W$ and $\mathbf Y\in\W(\mathcal P_{\iota_r})$ with $G^\theta(\mathbf X_{X_0},\mathbf X_{X_1})=c'\rho^\theta_j(\mathbf X)+\mathbf Y$. Let $v\le q$, let $R\in\mathcal P_2$ be homogeneous of weight $\mu\le D$, where $D\in\N$, $D\le k$, and put
\[
 \mathbf x_v=\bigl(\mathbf L_v,\ \theta_v\mathbf L_v+\mathbf Y\mathbf w_v\bigr),\qquad \mathbf t_v=\bigl(0,\ c'\rho^\theta_j(\mathbf X)\,\mathbf w_v\bigr),\qquad T_v=\mathrm T_R(\mathbf x_v;\mathbf t_v).
\]
If both components of $\mathbf x_v$ have weight at most $\Lambda$, then
\[
 c_v^{\,b(m+1)D}\,\iota(R)-c_v^{\,(m+1)b(D-\mu)}\,T_v\in\mathcal R\,\mathcal V\bigl((\Lambda+(m+1)q)D\bigr).
\]
\end{lemma}

\begin{proof}
\emph{The translation.} Multiplying $G^\theta(\mathbf X_{X_0},\mathbf X_{X_1})=\mathbf y_v(\mathbf X_{X_1}-\theta_v\mathbf X_{X_0})$ by $\mathbf w_v$ and using Lemma~\ref{cb:winv},
\[
 [c_v^{m+1}]\mathbf X_{X_1}\equiv\theta_v\mathbf L_v+\mathbf Y\mathbf w_v+c'\rho^\theta_j(\mathbf X)\mathbf w_v,\qquad\text{i.e.}\qquad \bigl([c_v^{m+1}]\mathbf X_{X_0},[c_v^{m+1}]\mathbf X_{X_1}\bigr)\equiv\mathbf x_v+\mathbf t_v
\]
modulo $V^{m+1}$. $R$ involves only coordinates $h\le m$, and $R([\lambda]\boldsymbol\xi_0,[\lambda]\boldsymbol\xi_1)=\lambda^{b\mu}R(\boldsymbol\xi_0,\boldsymbol\xi_1)$ since $([\lambda]\mathbf a)_h=\lambda^{p^h}\mathbf a_h$. Specializing $R(\boldsymbol\xi+\mathbf Z)=\sum_I(D_IR)(\boldsymbol\xi)\mathbf Z^I$ ($\mathbf Z$ a generic pair) at $\mathbf x_v,\mathbf t_v$,
\[
 c_v^{\,(m+1)b\mu}\,\iota(R)=R(\mathbf x_v+\mathbf t_v)=T_v+\sum_{|I|\ge1}(D_IR)(\mathbf x_v)\,\mathbf t_v^I .
\]
\emph{The terms $|I|\ge1$.} $D_IR=0$ unless $|I|\le\mu\le k$ by \eqref{eq:DIweight}, and $\mathbf t_v^I=0$ unless $I$ is supported on the second component. By fact (b) in the proof of Lemma~\ref{lem:T}, with $\mathbf u=c'\mathbf w_v$, $(\mathbf u\,\rho^\theta_j(\mathbf X))_h$ is a sum of products of a monomial in the coordinates of $\rho^\theta_j(\mathbf X)$ and a monomial in those of $\mathbf u$, both of weight $p^h$.

So $\mathbf t_v^I$ is a sum of products $\mathfrak m\,\mathfrak m'$ with $\mathfrak m$ the value at $\rho^\theta(\mathbf X)$ of a monomial of weight $|I|\in[1,k]$, hence $\mathfrak m\in\mathcal R$, and $\mathfrak m'\in\mathcal V(m(q-1)|I|)$ by Lemma~\ref{cb:winv} ($\mathbf y_v$ has weight at most $q-1$). Moreover $(D_IR)(\mathbf x_v)\in\mathcal V(\Lambda(\mu-|I|))$ as in Lemma~\ref{cb:tweight}. Hence
\[
 c_v^{\,(m+1)b\mu}\,\iota(R)-T_v\in\mathcal R\,\mathcal V\bigl((\Lambda+mq)\mu\bigr).
\]
Multiply by $c_v^{(m+1)b(D-\mu)}\in\mathcal V((m+1)(q-1)(D-\mu))$.
\end{proof}

\begin{lemma}[Divisibility]\label{cb:divis}
Let $R\in\mathcal A_\theta$, $v\le q$, $1\le e\le r^2$, $x\in\iota_r$, $\mathbf L,\mathbf U\in\W(\mathcal P_{\iota_r})$ and $N'\in\N$ with $N'\le\ell((e-1)l-s_0e)-(e+m+1)$. Then for every $\mathbf t\in\W(\mathcal P_{\iota_r})^2$,
\[
 \mathrm T_R\bigl((\mathbf L,\ \theta_v\mathbf L+\mathbf X_x^{\,e}\mathbf U);\mathbf t\bigr)\in\operatorname{emb}(X_x)^{N'}\,\mathcal P_{\iota_r}.
\]
\end{lemma}

\begin{proof}
Let $\phi:\Bbbk[A_h,U_h,V_h]\to\mathcal P_{\iota_r}$ be the $\Bbbk$-algebra homomorphism $A_h\mapsto\mathbf L_h$, $U_h\mapsto X_{x,h}$, $V_h\mapsto\mathbf U_h$. Witt operations commute with $\phi$, and $\phi(\mathbf A),\phi(\mathbf V)$ agree with $\mathbf L,\mathbf U$ in the coordinates $h\le m$, so
\[
 \phi(\sigma_{\theta_v,e})\equiv(\mathbf L,\theta_v\mathbf L+\mathbf X_x^e\mathbf U)\pmod{V^{m+1}}.
\]

Since $D_IR$ involves only coordinates $h\le m$, $(D_IR)(\mathbf L,\theta_v\mathbf L+\mathbf X_x^e\mathbf U)=\phi\bigl((D_IR)(\sigma_{\theta_v,e})\bigr)$. For $|I|<1$, by \eqref{eq:cb-ord} every monomial of $(D_IR)(\sigma_{\theta_v,e})$ has
\[
 \deg_{U_0}\ge b\bigl(\ell((e-1)l-s_0e)-(e+m+1)|I|\bigr)\ge bN',
\]
and $\phi$ maps it into $X_{x,0}^{bN'}\mathcal P_{\iota_r}=\operatorname{emb}(X_x)^{N'}\mathcal P_{\iota_r}$.
\end{proof}

\begin{lemma}[Powers of linear factors]\label{cb:factor}
Let $\Bbbk$ be a field and $S_D\subset\Bbbk[X_0,X_1]$ the space of forms of degree $D$ ($S_D=0$ for $D<0$).
\begin{enumerate}
\item If $A,B$ are coprime forms of degrees $a,b$ and $D\ge a+b-1$, then $S_{D-a}\times S_{D-b}\to S_D$, $(U,V)\mapsto UA+VB$, is onto.
\item Let $q\ge1$, $0\ne\bar g\in\Bbbk$, $\bar\theta_1,\dots,\bar\theta_q\in\Bbbk$ pairwise distinct, $M_v=\bar g\prod_{u\ne v}(X_1-\bar\theta_uX_0)$, and $C,D'\in\N$ with $qC\le D'$. Every $f\in S_{D'}$ is $\sum_vh_vM_v^C$ with $h_v\in S_{D'-(q-1)C}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The kernel is $\{(TB,-TA):T\in S_{D-a-b}\}$, so the image has dimension $(D-a+1)+(D-b+1)-\max(D-a-b+1,0)=D+1=\dim S_D$.

(2) Induction on $q$; the case $q=1$ is $f=(f\bar g^{-C})M_1^C$. For $q\ge2$ let $A=\prod_{u<q}(X_1-\bar\theta_uX_0)^C$, $B=(X_1-\bar\theta_qX_0)^C$, coprime of degrees $(q-1)C$, $C$. By (1) with $D=D'\ge qC$, $f=UA+VB$ with $U\in S_{D'-(q-1)C}$, $V\in S_{D'-C}$, and $D'-C\ge(q-1)C$. By induction (with $\bar g=1$ and $\bar\theta_1,\dots,\bar\theta_{q-1}$), $V=\sum_{v<q}h'_v\prod_{u<q,\,u\ne v}(X_1-\bar\theta_uX_0)^C$ with $h'_v\in S_{D'-(q-1)C}$.

Since $A=\bar g^{-C}M_q^C$ and $B\prod_{u<q,u\ne v}(X_1-\bar\theta_uX_0)^C=\bar g^{-C}M_v^C$, take $h_q=\bar g^{-C}U$, $h_v=\bar g^{-C}h'_v$.
\end{proof}

\emph{Application to $c_v$.} The zeroth coordinate is a ring homomorphism and $\Bbbk$ has characteristic $p$, so with $\bar g=g_{*,0}^b\ne0$, $\bar\theta_u=\theta_{u,0}^b$ (pairwise distinct, as $x\mapsto x^b$ is injective) and $M_v$ as in Lemma~\ref{cb:factor}(2),
\begin{equation}\label{eq:cb-cv}
 c_v^{\,b}=\Bigl(g_{*,0}\prod_{u\ne v}(X_{1,0}-\theta_{u,0}X_{0,0})\Bigr)^b=\psi(M_v),\qquad c_v\in\mathcal V\bigl((q-1)/b\bigr).
\end{equation}
Since $5s_0+2\le l$, $q(m+1)c_0=2q(m+1)\ell(l+s_0)\le4q(m+1)\ell(l-2s_0-1)=P$. Hence Lemma~\ref{cb:factor}(2) with $C=(m+1)c_0$, $D'=P$ and \eqref{eq:cb-cv} give, for $0\le i\le P$, forms $h_{v,i}$ of degree $P-(q-1)(m+1)c_0$ with
\begin{equation}\label{eq:cb-Psplit}
 \operatorname{emb}(X_0)^i\operatorname{emb}(X_1)^{P-i}=\sum_v\psi(h_{v,i})\,c_v^{\,b(m+1)c_0}.
\end{equation}
Put $X_*=K+(m+1)c_0+P+64(P+\kappa+1)$. By \eqref{eq:cb-g}, $k=100qr^4X_*$, so $k/16\ge6qr^4X_*+1$ and
\begin{equation}\label{eq:cb-k0X}
 k_0\ge k/16-1\ge6qr^4X_*,
\end{equation}
hence
\begin{equation}\label{eq:cb-k0b}
 2P+\bigl(3(m+1)q+r^4+r\bigr)c_0\le k_0,\qquad (P+c_0)(r+1)\le k_0 .
\end{equation}

\begin{lemma}[Order along $\rho_1$]\label{cb:ord1}
Let the parameters be those of \eqref{eq:cb-params}, \eqref{eq:cb-g}, let $g_*,s_*,n_*,M_*\in\W$ be units, let $\theta_1,\dots,\theta_q\in\W$ have pairwise distinct residues, and let $R\in\mathcal A_\theta$ be homogeneous. There is $w\in\mathcal V(k_0)$ with
\[
 \operatorname{emb}(X_0)^P\,\iota(R)-\operatorname{emb}(X_2)^{c_1}\,w\in\mathcal R\,\mathcal V(k_0),\qquad w\in\mathcal V_\tau(\gamma_0(\tau))\ \ \text{for all }\tau:\iota_r\to\R_{\ge0}.
\]
\end{lemma}

\begin{proof}
If $R=0$ take $w=0$. Otherwise $R$ is homogeneous of weight $\mu\le c_0\le k$, since $\mathcal A_\theta\subseteq\mathcal V(c_0)$.

\emph{Translation.} Let $c'=s_*^{-r}$ and $\mathbf Y=c'\mathbf X_{X_2}^r\mathbf X_{X_3}$. Then $G^\theta(\mathbf X_{X_0},\mathbf X_{X_1})=c'\rho^\theta_1(\mathbf X)+\mathbf Y$. For $\tau\ge0$ and $\chi=\chi(\tau)$, the $\tau$-weights are at most
\[
 \mathbf y_v:(q-1)\chi,\quad \mathbf w_v:m(q-1)\chi,\quad \mathbf L_v,\ \theta_v\mathbf L_v:\Lambda_\tau,\quad \mathbf Y:r\tau_{X_2}+\tau_{X_3}\le q\chi,\quad \mathbf Y\mathbf w_v,\ c'\rho^\theta_1(\mathbf X)\mathbf w_v:\Lambda_\tau,
\]
with $\Lambda_\tau=((m+1)(q-1)+1)\chi$, since $\rho^\theta_1(\mathbf X)=s_*^rG^\theta(\mathbf X_{X_0},\mathbf X_{X_1})-\mathbf X_{X_2}^r\mathbf X_{X_3}$ has $\tau$-weight at most $q\chi$ and $q+m(q-1)=(m+1)(q-1)+1$. For $\tau=\mathbf 1$ the components of $\mathbf x_v$ have weight at most $\max((m+1)(q-1)+1,\ r+1+m(q-1))\le(m+1)q+r$. Lemma~\ref{cb:transl} with $j=1$, $D=c_0$ gives
\begin{equation}\label{eq:cb-o1a}
 c_v^{\,b(m+1)c_0}\,\iota(R)-c_v^{\,(m+1)b(c_0-\mu)}\,T_v\in\mathcal R\,\mathcal V\bigl((2(m+1)q+r)c_0\bigr).
\end{equation}
\emph{Divisibility.} $\mathbf Y\mathbf w_v=\mathbf X_{X_2}^{\,r}\mathbf U_v$ with $\mathbf U_v=c'\mathbf X_{X_3}\mathbf w_v$, and $2\le r\le r^2$. Since $\ell r\ge r+m+1$,
\[
 c_1=\ell\bigl((r-1)l-s_0r\bigr)-\ell r\le\ell\bigl((r-1)l-s_0r\bigr)-(r+m+1).
\]
Lemma~\ref{cb:divis} with $e=r$, $x=X_2$, $N'=c_1$ gives $T_v=\operatorname{emb}(X_2)^{c_1}R_v$ with $R_v\in\mathcal P_{\iota_r}$.

\emph{Definition of $w$.} Put $w=\sum_v\psi(h_{v,P})\,c_v^{(m+1)b(c_0-\mu)}R_v$. By \eqref{eq:cb-Psplit} with $i=P$ and \eqref{eq:cb-o1a},
\[
 \begin{aligned}\operatorname{emb}(X_0)^P\iota(R)-\operatorname{emb}(X_2)^{c_1}w&=\sum_v\psi(h_{v,P})\Bigl(c_v^{\,b(m+1)c_0}\iota(R)-c_v^{\,(m+1)b(c_0-\mu)}T_v\Bigr)\\&\in\mathcal R\,\mathcal V\bigl(P+(2(m+1)q+r)c_0\bigr),\end{aligned}
\]
and $P+(2(m+1)q+r)c_0\le k_0$ by \eqref{eq:cb-k0b}.

\emph{Weights of $w$.} Let $\tau\ge0$. By Lemma~\ref{cb:tweight} with $\Lambda=\Lambda_\tau$, $T_v\in\mathcal V_\tau(\Lambda_\tau\mu)$, and $c_v\in\mathcal V_\tau((q-1)\chi/b)$, so
\[
 c_v^{(m+1)b(c_0-\mu)}T_v\in\mathcal V_\tau\bigl((m+1)(q-1)\chi(c_0-\mu)+\Lambda_\tau\mu\bigr)\subseteq\mathcal V_\tau\bigl(((m+1)(q-1)+1)c_0\chi\bigr).
\]
The monomials of $\operatorname{emb}(X_2)^{c_1}Q$ are those of $Q$ multiplied by $X_{2,0}^{bc_1}$, of $\tau$-weight $c_1\tau_{X_2}$. Hence
\[
 c_v^{(m+1)b(c_0-\mu)}R_v\in\mathcal V_\tau(((m+1)(q-1)+1)c_0\chi-c_1\tau_{X_2}).
\]
Finally $\psi(h_{v,P})\in\mathcal V_\tau((P-(q-1)(m+1)c_0)\chi)$, so
\[
 w\in\mathcal V_\tau\bigl((P+c_0)\chi-c_1\tau_{X_2}\bigr)=\mathcal V_\tau(\gamma_0(\tau)).
\]
For $\tau=\mathbf 1$, $\chi(\mathbf 1)\le r+1$, so $w\in\mathcal V((P+c_0)(r+1))\subseteq\mathcal V(k_0)$ by \eqref{eq:cb-k0b}.
\end{proof}

\begin{lemma}[Order along $\rho_2$]\label{cb:ord2}
Under the hypotheses of Lemma~\ref{cb:ord1},
\[
 \iota(R)\in\bigl(\Bbbk\,\psi(\psi_Y)^{g_0}+\mathcal R\bigr)\mathcal V(k_0).
\]
\end{lemma}

\begin{proof}
Let $R\ne0$, of weight $\mu\le c_0$, and put $\mathcal Z=(\Bbbk\,\psi(\psi_Y)^{g_0}+\mathcal R)\mathcal V(k_0)$, $\Lambda'=(m+1)q+r^4+r$.

\emph{Translation.} Let $c''=n_*^{-1}$ and $\mathbf Y=c''\mathbf X_{X_6}\prod_i\mathbf X_{Y_i}^{\epsilon(i)}$. Then $G^\theta(\mathbf X_{X_0},\mathbf X_{X_1})=c''\rho^\theta_2(\mathbf X)+\mathbf Y$. $\mathbf Y$ has weight $1+\sum_i\epsilon(i)=1+r+\frac{r^2(r^2+1)}2\le r^4+r$, so the components of $\mathbf x_v$ have weight at most $\max((m+1)(q-1)+1,\ r^4+r+m(q-1))\le\Lambda'$; since $\rho^\theta_2(\mathbf X)=n_*G^\theta(\mathbf X_{X_0},\mathbf X_{X_1})-\mathbf X_{X_6}\prod_i\mathbf X_{Y_i}^{\epsilon(i)}$ has weight at most $\max(q,r^4+r)$, the second component of $\mathbf t_v$ has weight at most $\max(q,r^4+r)+m(q-1)\le\Lambda'$. Lemma~\ref{cb:transl} with $j=2$, $D=c_0$ gives
\begin{equation}\label{eq:cb-o2a}
 c_v^{\,b(m+1)c_0}\,\iota(R)-c_v^{\,(m+1)b(c_0-\mu)}\,T_v\in\mathcal R\,\mathcal V\bigl((\Lambda'+(m+1)q)c_0\bigr).
\end{equation}
\emph{Divisibility.} Let $i\le r^2$ with $e:=\epsilon(i)\ge2$; then $e\le r^2$, and $\mathbf Y\mathbf w_v=\mathbf X_{Y_i}^{\,e}\mathbf U_{v,i}$ with
\[
 \mathbf U_{v,i}=c''\mathbf X_{X_6}\prod_{i'\ne i}\mathbf X_{Y_{i'}}^{\epsilon(i')}\mathbf w_v.
\]
Since $\ell\ge m+3$,
\[
 \ell\bigl((e-1)l-s_0e\bigr)-(e-1)g_0=\ell\bigl((e-2)s_0+e-1\bigr)\ge\ell(e-1)\ge e+m+1 .
\]
Lemma~\ref{cb:divis} with $x=Y_i$, $N'=(e-1)g_0$ gives $T_v\in X_{Y_i,0}^{\,b(\epsilon(i)-1)g_0}\mathcal P_{\iota_r}$. The variables $X_{Y_i,0}$ are distinct, so $T_v$ is divisible by their product $\prod_iX_{Y_i,0}^{b(\epsilon(i)-1)g_0}=\psi(\psi_Y)^{g_0}$: $T_v=\psi(\psi_Y)^{g_0}R'_v$.

Division by a monomial does not raise weights, so by Lemma~\ref{cb:tweight} $R'_v\in\mathcal V(\Lambda'\mu)$, and $R_v:=c_v^{(m+1)b(c_0-\mu)}R'_v\in\mathcal V(\Lambda'c_0)$ by \eqref{eq:cb-cv}. With \eqref{eq:cb-o2a},
\[
 c_v^{\,b(m+1)c_0}\,\iota(R)\in\psi(\psi_Y)^{g_0}\,\mathcal V(\Lambda'c_0)+\mathcal R\,\mathcal V\bigl((\Lambda'+(m+1)q)c_0\bigr).
\]
\emph{All monomials of degree $P$.} By \eqref{eq:cb-Psplit}, for $0\le i\le P$,
\[
 \operatorname{emb}(X_8)^i\operatorname{emb}(X_9)^{P-i}\operatorname{emb}(X_0)^i\operatorname{emb}(X_1)^{P-i}\,\iota(R)\in\bigl(\Bbbk\,\psi(\psi_Y)^{g_0}+\mathcal R\bigr)\mathcal V\bigl(2P+(\Lambda'+(m+1)q)c_0\bigr)\subseteq\mathcal Z
\]
by \eqref{eq:cb-k0b}. Let
\[
 \Sigma=\operatorname{emb}(X_8)\operatorname{emb}(X_0)+\operatorname{emb}(X_9)\operatorname{emb}(X_1)\in\mathcal V(2).
\]
The binomial expansion gives $\Sigma^P\iota(R)\in\mathcal Z$.

\emph{The fifth relation.} With $\bar c=M_{*,0}^b\ne0$, $\Sigma-\bar c=\psi(X_8X_0+X_9X_1)-\bar c\in\mathcal R$ by Lemma~\ref{cb:rel34}. Then
\[
 \bar c^{\,P}\iota(R)=\Sigma^P\iota(R)-(\Sigma-\bar c)\sum_{i<P}\Sigma^i\bar c^{\,P-1-i}\,\iota(R),
\]
and the last term lies in $\mathcal R\,\mathcal V(2P+c_0)\subseteq\mathcal Z$. Divide by $\bar c^{\,P}$.
\end{proof}

\begin{lemma}[Orders along the factorization]\label{cb:orders}
Let the parameters be those of \eqref{eq:cb-params}, \eqref{eq:cb-g} (so $q\ge1$, $r\ge2$, $5s_0+2\le l$), let $g_*,s_*,n_*,M_*\in\W$ be units, let $\theta_1,\dots,\theta_q\in\W$ have pairwise distinct residues, and let $f$ be as in Lemma~\ref{cb:form}. There are $w_1,\dots,w_{N''},A_1,\dots,A_{N''}\in\mathcal P_{\iota_r}$ with
\begin{gather*}
 \psi\bigl(X_0^Pf(X_0,X_1)\bigr)-\sum_j\operatorname{emb}(X_2)^{c_1}w_jA_j\in\mathcal R^{\rm pol}_k(\rho^\theta)\,\mathcal V(2k_0),\\
 A_j\in\mathcal V(\kappa),\qquad w_j\in\mathcal V(2k_0)\cap\bigl(\Bbbk\operatorname{emb}(X_7)^{g_0}+\mathcal R^{\rm pol}_k(\rho^\theta)\bigr)\mathcal V(4k_0),\\
 w_j\in\mathcal V_\tau(\gamma_0(\tau))\ \ \text{for all }\tau:\iota_r\to\R_{\ge0}.
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Numerics.} By \eqref{eq:cb-k0X}, $k_0\ge6qr^4X_*\ge6r^4X_*$. Hence $\kappa\le k_0$, $k\ge1$, and, using $c_1\le r\ell l\le r(m+1)c_0$ by \eqref{eq:cb-ineqpar}, $g_0\le P=Kg_0$ and $r^4+1\le2r^4$,
\begin{equation}\label{eq:cb-k0}
 2c_1+2g_0+Kg_0+g_0(K+r^4+1)\le2r^4\bigl((m+1)c_0+3P\bigr)\le3k_0 .
\end{equation}

\emph{Decomposition.} By hypothesis $f(\xi_{0,0}^b,\xi_{1,0}^b)=\sum_iR_iA'_i$ with $R_i\in\mathcal A_\theta$ and $A'_i\in\mathcal V(\delta')$. Write $R_i=\sum_\gamma R_{i,\gamma}$ with homogeneous components $R_{i,\gamma}$; by Lemma~\ref{cb:Ahom}, $R_{i,\gamma}\in\mathcal A_\theta$. Index the pairs $(i,\gamma)$ by $j$ and put $A_j=\iota(A'_i)\in\mathcal V(\delta')\subset\mathcal V(\kappa)$. By \eqref{eq:cb-iota},
\[
 \psi\bigl(X_0^Pf(X_0,X_1)\bigr)=\sum_j\operatorname{emb}(X_0)^P\,\iota(R_{i,\gamma})\,A_j .
\]

\emph{Each term.} Lemma~\ref{cb:ord1} for $R_{i,\gamma}$ gives $w_j\in\mathcal V(k_0)\subset\mathcal V(2k_0)$ with $w_j\in\mathcal V_\tau(\gamma_0(\tau))$ and $\operatorname{emb}(X_0)^P\iota(R_{i,\gamma})-\operatorname{emb}(X_2)^{c_1}w_j\in\mathcal R\mathcal V(k_0)$. Multiplying by $A_j$ and summing,
\[
 \psi\bigl(X_0^Pf(X_0,X_1)\bigr)-\sum_j\operatorname{emb}(X_2)^{c_1}w_jA_j\in\mathcal R\mathcal V(k_0+\kappa)\subset\mathcal R\mathcal V(2k_0).
\]

\emph{The second membership.} Apply Lemma~\ref{cb:combine} with $\mathcal N=\mathcal R$, $s=s_{*,0}^b\ne0$, $a=\operatorname{emb}(X_0)$, $z=\operatorname{emb}(X_4)$, $\beta=\operatorname{emb}(X_2)$, $\varrho=\operatorname{emb}(X_5)$, $\varphi=\operatorname{emb}(X_7)$, $\psi'=\psi(\psi_Y)$, $\Psi=r^4$, $K'=K$, $G=g_0$, $g=c_1$, $c=k_0$, $E=\iota(R_{i,\gamma})$.

Its hypotheses are Lemma~\ref{cb:rel34}, Lemma~\ref{cb:ord1} (note $a^{KG}=\operatorname{emb}(X_0)^P$) and Lemma~\ref{cb:ord2}. By \eqref{eq:cb-k0} the resulting weight is at most $4k_0$, so $w_j\in(\Bbbk\operatorname{emb}(X_7)^{g_0}+\mathcal R)\mathcal V(4k_0)$.
\end{proof}

\begin{lemma}\label{cb:stage0}
Let $p>k$, let $g_*,s_*,n_*,M_*\in\W$ be units, let $\theta_1,\dots,\theta_q\in\W$ have pairwise distinct residues, and let $\tau\ge0$. There are $\delta'\le\kappa$ and a nonzero homogeneous $f\in \Bbbk[X,Y]$ of degree $\delta'$ with
\[
 \psi\bigl(X_0^Pf(X_0,X_1)\bigr)\in\bigl(\mathcal W_1+\mathcal R^{\rm pol}_k(\rho^\theta)\bigr)\,\mathcal V(k/2).
\]
\end{lemma}

\begin{proof}
Since $p>k\ge\max(r^2,\kappa)$, Lemma~\ref{cb:form} gives $f,\delta'$, and Lemma~\ref{cb:orders} gives $w_j,A_j$. As $k_0=\lfloor k/16\rfloor$, $4k_0\le k/4\le k$. By \eqref{eq:cb-g}, $q,r\ge1$ and $K,P,\kappa,c_0\ge0$, $k\ge100\,r(m+1)c_0\ge100\,c_1$ (as $c_1\le r\ell l\le r(m+1)c_0$) and $k\ge6400(P+\kappa+1)\ge6400\,\kappa$; hence
\[
 2k_0+c_1+\kappa\le\frac k8+\frac k{100}+\frac k{6400}\le\frac k2 .
\]

\emph{$w_j\in\mathcal W_1$.} $w_j\in\mathcal V(2k_0)\subset\mathcal V(k)$, $w_j\in\mathcal V_\tau(\gamma_0)$ and $w_j\in(\Bbbk\operatorname{emb}(X_7)^{g_0}+\mathcal R^{\rm pol}_k)\mathcal V(4k_0)\subset(\Bbbk\operatorname{emb}(X_7)^{g_0}+\mathcal R^{\rm pol}_k)\mathcal V(k)$. By \eqref{eq:Wstep} with $\mathcal W_0=0$, $w_j\in\mathcal W_1$.

\emph{Sum.} $\operatorname{emb}(X_2)^{c_1}A_j\in\mathcal V(c_1+\kappa)\subset\mathcal V(k/2)$, so $\sum_jw_j\operatorname{emb}(X_2)^{c_1}A_j\in\mathcal W_1\mathcal V(k/2)$, and the difference lies in $\mathcal R^{\rm pol}_k\mathcal V(2k_0)\subset\mathcal R^{\rm pol}_k\mathcal V(k/2)$.
\end{proof}

\begin{lemma}\label{lem:cb-homogbezout}
Let $\Bbbk$ be a field, $0\ne f\in \Bbbk[X_0,X_1]$ homogeneous of degree $\delta'$, $\Gamma>\delta'$ an integer and $c\in \Bbbk^\times$. There are $Q_1,Q_2,Q_3\in \Bbbk[X_0,X_1,X_8,X_9]$ with $\deg Q_1\le2\Gamma$, $\deg Q_2\le \Gamma+\delta'$, $\deg Q_3\le2\Gamma+\delta'$ and
\[
 c^\Gamma X_0^{\delta'}=f\,Q_1+X_0^\Gamma\,Q_2+(X_8X_0+X_9X_1-c)\,Q_3 .
\]
\end{lemma}

\begin{proof}
\emph{Graded part.} Write $f=X_0^if'$ with $X_0\nmid f'$, $e=\deg f'=\delta'-i$, and $\Gamma'=\Gamma-i\ge1$. Since $f'$ and $X_0^{\Gamma'}$ are coprime, Lemma~\ref{cb:factor}(1) shows that every $X_0^\alpha X_1^\beta$ with $\alpha+\beta=D\ge e+\Gamma'-1$ equals $Af'+BX_0^{\Gamma'}$ with $\deg A=D-e$, $\deg B=D-\Gamma'$.

\emph{Identity.} Put $\varrho=X_8X_0+X_9X_1-c$. Then
\[
 c^\Gamma=(X_8X_0+X_9X_1)^\Gamma-\varrho\,\Sigma,\qquad \Sigma=\sum_{j<\Gamma}c^{\Gamma-1-j}(X_8X_0+X_9X_1)^j,\quad \deg\Sigma\le2\Gamma-2 .
\]
Expand $X_0^e(X_8X_0+X_9X_1)^\Gamma=\sum_{\alpha+\beta=\Gamma}\binom\Gamma\alpha X_8^\alpha X_9^\beta X_0^{e+\alpha}X_1^\beta$. Each $X_0^{e+\alpha}X_1^\beta$ has degree $D=e+\Gamma\ge e+\Gamma'-1$, so it is $A_{\alpha}f'+B_{\alpha}X_0^{\Gamma'}$ with $\deg A_\alpha=\Gamma$ and $\deg B_\alpha=e+i=\delta'$. Multiplying by $X_0^i$,
\[
 c^\Gamma X_0^{\delta'}=f\sum_\alpha\tbinom\Gamma\alpha X_8^\alpha X_9^\beta A_\alpha+X_0^\Gamma\sum_\alpha\tbinom\Gamma\alpha X_8^\alpha X_9^\beta B_\alpha-\varrho\,X_0^{\delta'}\Sigma. \qedhere
\]
\end{proof}

\begin{proposition}\label{cb:aux}
Let $p>k$, let $g_*,s_*,n_*,M_*\in\W$ be units, let $\theta_1,\dots,\theta_q\in\W$ have pairwise distinct residues, and let $\tau\ge0$. With $\delta'\le\kappa$ from Lemma~\ref{cb:stage0},
\[
 \operatorname{emb}(X_0)^{P+\delta'}\in\mathcal W_2 .
\]
\end{proposition}

\begin{proof}
Let $f,\delta'$ be as in Lemma~\ref{cb:stage0}, $\Gamma=g_1-P=7P+8\kappa+8>\delta'$, and $c=M_{*,0}^{\,b}\ne0$.

\emph{Membership.} By Lemma~\ref{cb:rel34}, $\psi(X_8X_0+X_9X_1-c)\in\mathcal R^{\rm pol}_k(\rho^\theta)$. Multiply the identity of Lemma~\ref{lem:cb-homogbezout} in $\Bbbk[X_0,X_1,X_8,X_9]\subset\Bbbk[X_l:l\in\iota_r]$ by $X_0^P$ and apply $\psi$:
\[
 c^\Gamma\operatorname{emb}(X_0)^{P+\delta'}=\psi(X_0^Pf)\,\psi(Q_1)+\operatorname{emb}(X_0)^{g_1}\psi(Q_2)+\psi(X_8X_0+X_9X_1-c)\,\psi(X_0^PQ_3).
\]
By \eqref{eq:cb-psi} and \eqref{eq:cb-kbig}, $\psi(Q_1),\psi(Q_2),\psi(X_0^PQ_3)\in\mathcal V(P+2\Gamma+\kappa)\subset\mathcal V(k/2)$. By Lemma~\ref{cb:stage0} and \eqref{eq:Vmult}, the three terms lie in $(\mathcal W_1+\mathcal R^{\rm pol}_k)\mathcal V(k)$, $\Bbbk U_1\mathcal V(k)$ with $U_1=\operatorname{emb}(X_0)^{g_1}$ as in \eqref{eq:Wdef}, and $\mathcal R^{\rm pol}_k\mathcal V(k)$. Since $c\ne0$,
\[
 \operatorname{emb}(X_0)^{P+\delta'}\in\bigl(\Bbbk U_1+\mathcal R^{\rm pol}_k(\rho^\theta)+\mathcal W_1\bigr)\mathcal V(k).
\]

\emph{Weights.} $\operatorname{emb}(X_0)^{P+\delta'}=X_{0,0}^{b(P+\delta')}$ has weight $P+\delta'\le k$ and $\tau$-weight $(P+\delta')\tau_{X_0}\le(P+\kappa)\chi(\tau)=\gamma_1$. By \eqref{eq:Wstep}, $\operatorname{emb}(X_0)^{P+\delta'}\in\mathcal W_2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:cb-binary}}\label{nf:heading521}
Using the notation of \S\ref{nf:heading516}, we apply $\mathrm{Van}_{\ne0}$ to the configuration and derive a contradiction.
\begin{proof}[Proof of Proposition~\ref{prop:cb-binary}]
Let $G,H,a,b$ be as in the Proposition with $\Phi H+\Phi\,\delta_F(E_n)\le h:=h(a/b)$, and assume, for a contradiction, that
\begin{equation}\label{eq:cb-bad}
 N:=N_G(a,b)<(q-2-\delta)h .
\end{equation}
\emph{Step 1: sizes.} Put $o=100(q+r)^5(H+\delta_F(1))$. Since $\delta_F(1)\le\delta_F(E_n)$, $H\ge0$ and $\delta_F(1)\ge1$,
\[
 (3P+9+Q)\,o+Q\bigl(H+\delta_F(1)\bigr)=\Phi\bigl(H+\delta_F(1)\bigr)\le h,
\]
so $o\ge100$, $(3P+8)o\le h$, $o\le h$ and $Q\,o\le h$. Also $Q\,\delta_F(E_n)\le\Phi\,\delta_F(E_n)\le h$.

\emph{Step 2: configuration.} Proposition~\ref{cb:config} with $r,K$ gives $j,A,z,s_*,n_*,M_*$ and $G'=G_j$. $G'$ is homogeneous of degree $q$ and squarefree. Lemma~\ref{lem:cb-disc} with $B=o$ gives $\Delta$, $u$, $w$ with $h_\infty(\Delta)\le8q^2(o+1)$.

\emph{Step 3: the weights.} Let $J=10(2K+9q)h$, so $J>0$, $8(K+q+1)h\le J$ and $90qh\le J$, and let $\tau=\tau(h,o,A,J)$ be given by \eqref{eq:cb-tau}. By Proposition~\ref{cb:config}(4)--(8), $h_\infty(z_x)\le\tau_xJ$ and $\tau_x\ge0$. Since $o\le h$, $r\ge2$ and $0\le A\le qh+o$, every $\tau_x$ is at most $2(K+q+1)h/J\le\frac14$.

\emph{Step 4: the relations.} Each $\rho_i=\rho_i(G',s_*,n_*,M_*)$ has degree at most $q+r^4+K+1\le k$. Its coefficients are products of a coefficient of $G'$ with $s_*^r$ or $n_*$, or $\pm1$, $\pm s_*$, $\pm M_*$; by Proposition~\ref{cb:config}(3), $h_\infty\le r\,h_\infty(s_*)+o\le2o$. Hence $Q\,h_\infty(\text{coefficient})\le2Qo\le2h\le J$.

\emph{Step 5: the stages.} Let $u$ be the marked variables of \S\ref{ss:cb-config} ($u(0)=X_7$, $u(1)=X_0$), $g=(g_0,g_1)$ and $\gamma=\gamma(\tau)$. Then $g_i\le k$ by \eqref{eq:cb-kbig}, $z_{X_7},z_{X_0}\ne0$ by Proposition~\ref{cb:config}(2), and Lemma~\ref{lem:cb-stagenum} (with \eqref{eq:cb-bad} and Step~1) and Proposition~\ref{cb:config}(5),(7) give
\[
 0\le\gamma_i,\qquad \gamma_i+\frac1k\le g_i\,\frac{\nu(z_{u(i)})}J\qquad(i=0,1).
\]

\emph{Step 6: the modulus.} Put $M'=s_*n_*M_*\,z_{X_0}\,G'(0,1)\,\Delta\ne0$. Using $\nu(xy)=\nu(x)+\nu(y)$, $\nu\le h_\infty$, $h_\infty(G'(0,1))\le o$ and Steps 1--2,
\[
 \nu(M')\le\frac or+o+o+(h+o)+o+8q^2(o+1)\le(8q^2+6)\,2h\le90q\cdot90qh\le kJ .
\]

\emph{Step 7: the prime.} Apply $\mathrm{Van}_{\ne0}(F,\iota_r,\{1,\dots,5\},n,2,k,Q,J)$: the sizes are $|\iota_r|=r^2+11\le a_*$, $5\le a_*$, $2\le a_*\le k$ by \eqref{eq:cb-kbig}; the threshold $Q\,\delta_F(E_n)\le h\le J$ holds by Step 1; and Steps 3--6 give the remaining hypotheses of Definition~\ref{def:primestmt}. We obtain a prime $p>k$ and $\sigma:\OO_F\to\W(\overline{\F}_p)$ with $\sigma(M')$ a unit and
\begin{equation}\label{eq:cb-van}
 \mathcal W_2\bigl(\sigma\rho,u,g,\tau,\gamma;k\bigr)\mid_{\sigma(z)}=0 .
\end{equation}
In particular $\sigma(s_*),\sigma(n_*),\sigma(M_*),\sigma(z_{X_0}),\sigma(G'(0,1)),\sigma(\Delta)$ are units.

\emph{Step 8: contradiction.} By Lemma~\ref{lem:cb-hensel}, $\sigma G'=G^\theta$ with $g_*=\sigma(G'(0,1))$ and $\theta_v$ with distinct residues, so $\sigma\rho=\rho(G^\theta,\sigma s_*,\sigma n_*,\sigma M_*)$. Since $p>k$, Proposition~\ref{cb:aux} gives $\delta'\le\kappa$ with $\operatorname{emb}(X_0)^{P+\delta'}\in\mathcal W_2(\sigma\rho,u,g,\tau,\gamma;k)$.

By \eqref{eq:cb-van} it vanishes at $\sigma(z)$, contrary to Lemma~\ref{lem:cb-unit} (with exponent $P+\delta'$) applied to the unit $\sigma(z_{X_0})$. Hence \eqref{eq:cb-bad} fails.
\end{proof}

\subsection{The constants}\label{nf:heading522}
We bound the thresholds and prove the bounds on $E_t$ and $C_t$ used in Proposition~\ref{inp:red-cubic}.
\begin{lemma}[Explicit thresholds]\label{cb:numerics}
Let $x\ge20$, $0<n\le a\le2^x$ and $k\le T_2(2x+100)$. Then $E_n\le2^{3x+48}$ and $B^\flat_{n,a}(k)\le T_2(36x+284)$.
\end{lemma}

\begin{proof}
We use \eqref{ea:eq:consts}, \eqref{ea:eq:explicit} and \eqref{ea:eq:Bchain} with $y=a$, and write $\lg z=\log_2z$ for $z>0$. Put
\[
 U=2^{2x+100},\qquad \Lambda=2^{9x+129},\qquad a_1=54a^2,\qquad b=5a_1^2,\qquad \beta=b^2 .
\]
Every quantity below is nondecreasing in $k$, so we may assume $k=T_2(2x+100)=2^U$. Then
\[
 a_1\le2^{2x+6},\qquad b\le2^{4x+15},\qquad \beta\le2^{8x+30},\qquad \beta+2\le2^{8x+31},\qquad 8x+31\le2^x .
\]

\emph{$E_n$.} $\lambda_n=84n+94+\max(n,2000)\le85\cdot2^x+2094\le2^{x+7}$. Since $12000\le2^{14}$ and $530\le2^{10}$,
\[
 E_n=12000\,n\,(530\lambda_n)^2\le2^{14}\cdot2^x\cdot2^{2x+34}=2^{3x+48}.
\]

\emph{The argument of $k^\sharp$.} Put $k_1=8k^2$, $k_2=1000k_1^8$ and $K=k^\sharp_{a_1,n}(k_2)=(2k_2+2)^{P}$, $P=P_{a_1,n}$. Then
\[
 \lg(k_1)\le2U+3,\qquad \lg(2k_2+2)\le16U+36\le2^{2x+105},
\]
\[
 P\le(4a_1+14)(2a_1+3)a_1n+10(a_1+2)\le2^{2x+9}\cdot2^{2x+8}\cdot2^{2x+6}\cdot2^x+2^{2x+10}\le2^{7x+24},
\]
hence
\[
 2\le K,\qquad \lg(K)\le P\,\lg(2k_2+2)\le2^{9x+129}=\Lambda .
\]

\emph{$A_b(K)$.} Let $\kappa,E,A',H,Y$ be the quantities of \eqref{ea:eq:explicit} for the index $b$ and the argument $K$; thus $\beta=b^2$ and $\kappa=20K^4$. Then $\lg(\kappa)\le5+4\Lambda\le5\Lambda$, and
\[
 \lg\bigl(10^4\beta^2(2\beta)^\beta\bigr)\le14+2(8x+30)+\beta(8x+31)\le2^{9x+30}+16x+74 .
\]
Since $2\le E$ and $2^{9x+30}+24x+113\le\Lambda$,
\begin{align*}
 \lg(E)&\le\lg\bigl(100(\beta+1)\kappa\bigr)+\lg\bigl(2\cdot10^4\beta^2(2\beta)^\beta\kappa\bigr)\le10\Lambda+2^{9x+30}+24x+113\le11\Lambda,\\
 \lg(A')&\le\lg\bigl(12\,b(\beta+2)E\bigr)\le4+(4x+15)+(8x+31)+11\Lambda\le12\Lambda,
\end{align*}
using $5+(\beta+2)E+2\beta\le3(\beta+2)E$. Next, $(25+\beta)\lg(3)\le2(\beta+25)\le(\beta+2)\Lambda$, so
\begin{align*}
 \lg(H)&=8\beta\bigl((25+\beta)\lg(3)+(\beta+2)\lg(E)\bigr)\le96\,\beta(\beta+2)\Lambda\le2^{16x+68}\Lambda,\\
 \lg(Y)&=\lg(7b\beta)+\lg(H)+3\lg(E)+2\lg(A')\le\lg(H)+58\Lambda\le2^{16x+69}\Lambda,\\
 \lg\bigl(A_b(K)\bigr)&\le\lg\bigl(200\beta bE^3A'\bigr)+2\beta\,\lg(Y)\le46\Lambda+2^{24x+100}\Lambda\le2^{24x+101}\Lambda .
\end{align*}

\emph{$B^{\rm len}$ and $B^{\rm rat}$.} By \eqref{ea:eq:Bchain},
\[
 \lg\bigl(B^{\rm len}_{n,b}(K)\bigr)=E_n\,\lg\bigl(200(2KA_b(K))^3\bigr)\le2^{3x+48}\bigl(8+3(1+\Lambda+2^{24x+101}\Lambda)\bigr)\le2^{27x+151}\Lambda=2^{36x+280},
\]
\[
 \lg\bigl(B^{\rm rat}_{n,a_1}(k_2)\bigr)=\lg\bigl((B^{\rm len}_{n,b}(K)+1)K\bigr)\le1+2^{36x+280}+\Lambda\le2^{36x+281}.
\]

\emph{$B^\sharp$ and $B^\flat$.} With $B^\sharp(k_1)=\bigl(10^4k_1^8(B^{\rm rat}_{n,a_1}(k_2)+1)\bigr)^2$ and $B^\flat_{n,a}(k)=100k^2(B^\sharp(k_1)+1)$,
\begin{align*}
 \lg\bigl(B^\sharp(k_1)\bigr)&\le2\bigl(14+8(2U+3)+1+2^{36x+281}\bigr)\le2^{36x+283},\\
 \lg\bigl(B^\flat_{n,a}(k)\bigr)&\le7+2U+1+2^{36x+283}\le2^{36x+284}.
\end{align*}
Hence $B^\flat_{n,a}(k)\le2^{2^{36x+284}}=T_2(36x+284)$.
\end{proof}

\begin{proposition}\label{cb:constants}
For $q=3$ and every $t\ge0$, the integers $E_t=E(3,t+1)$ and $C_t=C(3,t+1)$ of \eqref{eq:cb-EC} satisfy $E_t\le T_1(2^{13}(t+2))$ and $C_t\le T_2(2^{16}(t+2))$.
\end{proposition}

\begin{proof}
By \eqref{eq:cb-params} with $(q,t+1)$: $s_0=61$, $r=18(t+2)$, $l=1488(t+2)$, so $l\ge2976$ is even, $r\le2^l$, $l+60\le2^l$, and
\[
 m+1=2^{l+8},\qquad \ell=2^{2l+19},\qquad K=12(m+1)\le2^{l+12}.
\]
\emph{Sizes.} $16(m+1)^2(l+60)+1\le2^{3l+21}$ and $4m+2\le2^{l+10}$, so $\kappa\le2^{(3l+21)2^{l+10}}\le2^{2^{2l+10}}$. Next $P=Kg_0\le2^{l+12}\cdot2^{2l+19}\cdot2^l=2^{4l+31}$ and $(m+1)c_0\le2^{4l+28}$. Hence
\[
 k\le300\,r^4\bigl(2^{4l+40}+64\kappa\bigr)\le2^{4l+9}\cdot2^{2^{2l+10}+7}\le2^{2^{2l+11}} .
\]
Put $x=l+9$. Then
\[
 n=m+1\le2^x,\qquad a_*=\max(r^2+11,m+1)\le2^x,\qquad k\le T_2(2x+100).
\]

\emph{$E_t$.} By Lemma~\ref{cb:numerics}, $E_t=E_n\le2^{3l+75}$, and $3l+75=4464(t+2)+75\le2^{13}(t+2)$.

\emph{$C_t$.} By Lemma~\ref{cb:numerics}, $1\le Q\le T_2(36l+608)$. Since $3+r\le2^l$ and $3P+10\le2^{4l+33}$,
\[
 \Phi\le200(3+r)^5(3P+10)\,Q\le2^{9l+41}\,T_2(36l+608)\le T_2(36l+609),
\]
and $36l+609=53568(t+2)+609\le2^{16}(t+2)$.
\end{proof}

\begingroup
\small
\phantomsection

\endgroup
\par\Needspace{4\baselineskip}
\bigskip
\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}